\documentclass[11pt,leqno]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}
\usepackage{textcomp}
\usepackage[french,german,english]{babel}
\frenchsetup{StandardLayout=true}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Georg Frobenius, Mathematical Papers 1871–1917. Original text with an AI translation into English},
pdfsubject={The papers of Frobenius on group characters, finite groups, matrices, bilinear and quadratic forms, theta functions, differential equations and number theory, with Dedekind's letters to him, in German with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Georg Frobenius; with Ludwig Stickelberger (1877, 1879, 1880, 1882) and Issai Schur (1906); letters by Richard Dedekind},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\immediate\pdfobj{[0 0 0]}\edef\Light@border{\the\pdflastobj\space 0 R}
\def\Hy@StartlinkName#1#2{\pdfstartlink attr{/Border \Light@border}user{/Subtype/Link/Dest(#2)}\relax}
\def\hyper@anchorstart#1{}\let\hyper@anchorend\@empty
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Frobenius-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{de}
\newcommand{\Other}{en}
\newcommand{\HereName}{Original}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{de,en}
\csdef{L@de@code}{ORIGINAL}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Frobenius}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hskip 8pt plus 1fil\Go{list-1}{Contents}\hskip 7pt\Go{glossary}{Glossary}\hskip 7pt\Go{symbols}{Notation}\hskip 14pt\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Frobenius}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}Year\hfil\makebox[\PageCol][r]{Original}\makebox[\PageCol][r]{English}}\par\vskip 6pt\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PlacePrint}[5]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3}{#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NFolio}[2]{\AtKey{\Here-f-#1-#2}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\makeatother
\input{frob}
\UnitName{de}{F01}{1871\enspace Entwicklung analytischer Functionen in Reihen}
\UnitName{de}{F02}{1872\enspace Algebraische Auflösbarkeit der Gleichungen}
\UnitName{de}{F03}{1873a\enspace Integration der linearen Differentialgleichungen}
\UnitName{de}{F04}{1873b\enspace Irreductibilität linearer Differentialgleichungen}
\UnitName{de}{F05}{1874a\enspace Die Determinante mehrerer Functionen}
\UnitName{de}{F06}{1874b\enspace Vertauschung von Argument und Parameter}
\UnitName{de}{F07}{1875a\enspace Determinanten und Geometrie des Maasses}
\UnitName{de}{F08}{1875b\enspace Algebraisch integrirbare Differentialgleichungen}
\UnitName{de}{F09}{1875c\enspace Die regulären Integrale}
\UnitName{de}{F10}{1877a\enspace Das Pfaffsche Problem}
\UnitName{de}{F11}{1877b\enspace Zur Theorie der elliptischen Functionen}
\UnitName{de}{F101}{1877c\enspace Quadratische Formen beliebig vieler Variabeln}
\UnitName{de}{F12}{1878a\enspace Lineare Substitutionen und bilineare Formen}
\UnitName{de}{F13}{1878b\enspace Adjungirte lineare Differentialausdrücke}
\UnitName{de}{F14}{1879a\enspace Homogene totale Differentialgleichungen}
\UnitName{de}{F15}{1879b\enspace Die schiefe Invariante}
\UnitName{de}{F16}{1879c\enspace Lineare Formen mit ganzen Coefficienten}
\UnitName{de}{F17}{1879d\enspace Gruppen von vertauschbaren Elementen}
\UnitName{de}{F18}{1880a\enspace Lineare Formen, ganze Coefficienten (Forts.)}
\UnitName{de}{F19}{1880b\enspace Addition, Multiplication elliptischer Functionen}
\UnitName{de}{F20}{1880c\enspace Transformation der Thetafunctionen}
\UnitName{de}{F21}{1880d\enspace Das Additionstheorem der Thetafunctionen}
\UnitName{de}{F22}{1880e\enspace Die Leibnitzsche Reihe}
\UnitName{de}{F23}{1881\enspace Näherungsbrüche von Potenzreihen}
\UnitName{de}{F24}{1882a\enspace Differentiation der elliptischen Functionen}
\UnitName{de}{F25}{1882b\enspace Elliptische Functionen zweiter Art}
\UnitName{de}{F26}{1883\enspace Principale Transformation der Thetafunctionen}
\UnitName{de}{F27}{1884a\enspace Gruppen von Thetacharakteristiken}
\UnitName{de}{F28}{1884b\enspace Thetafunctionen mehrerer Variabeln}
\UnitName{de}{F29}{1884c\enspace Theorie der Jacobischen Functionen}
\UnitName{de}{F30}{1884d\enspace Theorie der Jacobischen Functionen. Abh. 2}
\UnitName{de}{F31}{1885\enspace Constante Factoren der Thetareihen}
\UnitName{de}{F32}{1886\enspace Die 28 Doppeltangenten}
\UnitName{de}{F33}{1887a\enspace Neuer Beweis des Sylowschen Satzes}
\UnitName{de}{F34}{1887b\enspace Congruenz nach einem Doppelmodul}
\UnitName{de}{F35}{1888a\enspace Die Jacobischen Covarianten}
\UnitName{de}{F102}{1888b\enspace Das Verschwinden der geraden Thetafunctionen}
\UnitName{de}{F36}{1889\enspace Die Jacobischen Functionen dreier Variabeln}
\UnitName{de}{F37}{1890\enspace Theorie der biquadratischen Formen}
\UnitName{de}{F103}{1891\enspace Potentialfunctionen und Hessesche Determinante}
\UnitName{de}{F38}{1892\enspace Differentialparameter in der Theorie der Flächen}
\UnitName{de}{F39}{1893a\enspace Auflösbare Gruppen}
\UnitName{de}{F40}{1893b\enspace Antrittsrede}
\UnitName{de}{F104}{1893c\enspace Gedächtnissrede auf Kronecker}
\UnitName{de}{F41}{1894a\enspace Elementartheiler der Determinanten}
\UnitName{de}{F42}{1894b\enspace Das Trägheitsgesetz der quadratischen Formen}
\UnitName{de}{F43}{1894c\enspace Das Trägheitsgesetz (Fortsetzung)}
\UnitName{de}{F45}{1895a\enspace Endliche Gruppen}
\UnitName{de}{F46}{1895b\enspace Verallgemeinerung des Sylowschen Satzes}
\UnitName{de}{F47}{1895c\enspace Auflösbare Gruppen. II}
\UnitName{de}{F48}{1896a\enspace Cogrediente Transformationen bilinearer Formen}
\UnitName{de}{F49}{1896b\enspace Vertauschbare Matrizen}
\UnitName{de}{F50}{1896c\enspace Primideale eines Körpers und seine Gruppe}
\UnitName{de}{F91}{1896d\enspace Gruppencharaktere}
\UnitName{de}{F92}{1896e\enspace Die Primfactoren der Gruppendeterminante}
\UnitName{de}{F105}{1896f\enspace Scharen bilinearer Formen}
\UnitName{de}{F93}{1897\enspace Darstellung der endlichen Gruppen}
\UnitName{de}{F94}{1898\enspace Charaktere einer Gruppe und ihrer Untergruppen}
\UnitName{de}{F95}{1899a\enspace Composition der Charaktere}
\UnitName{de}{F96}{1899b\enspace Darstellung der endlichen Gruppen. II}
\UnitName{de}{F97}{1900\enspace Die Charaktere der symmetrischen Gruppe}
\UnitName{de}{F98}{1901a\enspace Die Charaktere der alternirenden Gruppe}
\UnitName{de}{F51}{1901b\enspace Auflösbare Gruppen. III}
\UnitName{de}{F52}{1901c\enspace Auflösbare Gruppen. IV}
\UnitName{de}{F53}{1901d\enspace Auflösbare Gruppen. V}
\UnitName{de}{F54}{1902a\enspace Gruppen des Grades p oder p+1}
\UnitName{de}{F55}{1902b\enspace Primitive Gruppen der Classe n–1}
\UnitName{de}{F106}{1902c\enspace Gruppen der Ordnung \(p^\alpha q^\beta\)}
\UnitName{de}{F56}{1903a\enspace Die Einheiten der symmetrischen Gruppe}
\UnitName{de}{F57}{1903b\enspace Die Primfactoren der Gruppendeterminante. II}
\UnitName{de}{F99}{1903c\enspace Hyperkomplexe Größen}
\UnitName{de}{F100}{1903d\enspace Hyperkomplexe Größen. II}
\UnitName{de}{F58}{1903e\enspace Ein Fundamentalsatz der Gruppentheorie}
\UnitName{de}{F59}{1904\enspace Charaktere der mehrfach transitiven Gruppen}
\UnitName{de}{F60}{1905\enspace Zur Theorie der linearen Gleichungen}
\UnitName{de}{F61}{1906a\enspace Die reellen Darstellungen der endlichen Gruppen}
\UnitName{de}{F62}{1906b\enspace Äquivalenz der Gruppen linearer Substitutionen}
\UnitName{de}{F63}{1906c\enspace Trägheitsgesetz der quadratischen Formen. II}
\UnitName{de}{F64}{1907\enspace Ein Fundamentalsatz der Gruppentheorie. II}
\UnitName{de}{F65}{1908\enspace Matrizen aus positiven Elementen}
\UnitName{de}{F66}{1909a\enspace Matrizen aus positiven Elementen. II}
\UnitName{de}{F67}{1909b\enspace Der Fermatsche Satz}
\UnitName{de}{F68}{1910a\enspace Die mit einer Matrix vertauschbaren Matrizen}
\UnitName{de}{F69}{1910b\enspace Der Fermatsche Satz. II}
\UnitName{de}{F71}{1910c\enspace Bernoullische Zahlen und Eulersche Polynome}
\UnitName{de}{F72}{1911a\enspace Der Rang einer Matrix}
\UnitName{de}{F73}{1911b\enspace Der Rang einer Matrix. II}
\UnitName{de}{F74}{1911c\enspace Bieberbachs Beweis eines Satzes von Jordan}
\UnitName{de}{F75}{1911d\enspace Unitäre Matrizen}
\UnitName{de}{F76}{1911e\enspace Unzerlegbare diskrete Bewegungsgruppen}
\UnitName{de}{F77}{1911f\enspace Die 32 Kristallklassen}
\UnitName{de}{F107}{1911g\enspace Gegenseitige Reduktion algebraischer Körper}
\UnitName{de}{F78}{1912a\enspace Ein Satz von Carathéodory}
\UnitName{de}{F79}{1912b\enspace Matrizen aus nicht negativen Elementen}
\UnitName{de}{F80}{1912c\enspace Stridsbergs Beweis des Waringschen Satzes}
\UnitName{de}{F81}{1912d\enspace Quadratische Formen und viele Primzahlen}
\UnitName{de}{F82}{1913a\enspace Reduktion der indefiniten quadratischen Formen}
\UnitName{de}{F83}{1913b\enspace Die Markoffschen Zahlen}
\UnitName{de}{F84}{1914a\enspace Das quadratische Reziprozitätsgesetz}
\UnitName{de}{F85}{1914b\enspace Das quadratische Reziprozitätsgesetz. II}
\UnitName{de}{F86}{1914c\enspace Der Fermatsche Satz. III}
\UnitName{de}{F87}{1915\enspace Der gemischte Flächeninhalt zweier Ovale}
\UnitName{de}{F88}{1916\enspace Die Kompositionsreihe einer Gruppe}
\UnitName{de}{F89}{1917\enspace Zerlegbare Determinanten}
\UnitName{de}{F90}{Letters\enspace Dedekinds Briefe an Frobenius}
\UnitName{en}{F01}{1871\enspace Expansion of Analytic Functions in Series}
\UnitName{en}{F02}{1872\enspace Algebraic Solvability of Equations}
\UnitName{en}{F03}{1873a\enspace Integration of Linear Differential Equations}
\UnitName{en}{F04}{1873b\enspace Irreducibility of Linear Differential Equations}
\UnitName{en}{F05}{1874a\enspace The Determinant of Several Functions}
\UnitName{en}{F06}{1874b\enspace Interchange of Argument and Parameter}
\UnitName{en}{F07}{1875a\enspace Determinants and Metric Geometry}
\UnitName{en}{F08}{1875b\enspace Algebraically Integrable Differential Equations}
\UnitName{en}{F09}{1875c\enspace Regular Integrals}
\UnitName{en}{F10}{1877a\enspace Pfaff's Problem}
\UnitName{en}{F11}{1877b\enspace On the Theory of Elliptic Functions}
\UnitName{en}{F101}{1877c\enspace Quadratic Forms in Any Number of Variables}
\UnitName{en}{F12}{1878a\enspace Linear Substitutions and Bilinear Forms}
\UnitName{en}{F13}{1878b\enspace Adjoint Linear Differential Expressions}
\UnitName{en}{F14}{1879a\enspace Homogeneous Total Differential Equations}
\UnitName{en}{F15}{1879b\enspace The Skew Invariant}
\UnitName{en}{F16}{1879c\enspace Linear Forms with Integer Coefficients}
\UnitName{en}{F17}{1879d\enspace Groups of Commuting Elements}
\UnitName{en}{F18}{1880a\enspace Linear Forms with Integer Coefficients (cont.)}
\UnitName{en}{F19}{1880b\enspace Addition and Multiplication of Elliptic Functions}
\UnitName{en}{F20}{1880c\enspace Transformation of Theta Functions}
\UnitName{en}{F21}{1880d\enspace The Addition Theorem for Theta Functions}
\UnitName{en}{F22}{1880e\enspace Leibniz's Series}
\UnitName{en}{F23}{1881\enspace Convergents of Power Series}
\UnitName{en}{F24}{1882a\enspace Differentiation of Elliptic Functions}
\UnitName{en}{F25}{1882b\enspace Elliptic Functions of the Second Kind}
\UnitName{en}{F26}{1883\enspace Principal Transformation of Theta Functions}
\UnitName{en}{F27}{1884a\enspace Groups of Theta Characteristics}
\UnitName{en}{F28}{1884b\enspace Theta Functions of Several Variables}
\UnitName{en}{F29}{1884c\enspace Theory of Jacobian Functions}
\UnitName{en}{F30}{1884d\enspace Theory of Jacobian Functions. Paper 2}
\UnitName{en}{F31}{1885\enspace Constant Factors of Theta Series}
\UnitName{en}{F32}{1886\enspace The 28 Bitangents}
\UnitName{en}{F33}{1887a\enspace A New Proof of Sylow's Theorem}
\UnitName{en}{F34}{1887b\enspace Congruence with Respect to a Double Modulus}
\UnitName{en}{F35}{1888a\enspace The Jacobian Covariants}
\UnitName{en}{F102}{1888b\enspace The Vanishing of the Even Theta Functions}
\UnitName{en}{F36}{1889\enspace Jacobian Functions of Three Variables}
\UnitName{en}{F37}{1890\enspace Theory of Biquadratic Forms}
\UnitName{en}{F103}{1891\enspace Potential Functions with Vanishing Hessian}
\UnitName{en}{F38}{1892\enspace Differential Parameters in the Theory of Surfaces}
\UnitName{en}{F39}{1893a\enspace Solvable Groups}
\UnitName{en}{F40}{1893b\enspace Inaugural Address}
\UnitName{en}{F104}{1893c\enspace Memorial Address on Kronecker}
\UnitName{en}{F41}{1894a\enspace Elementary Divisors of Determinants}
\UnitName{en}{F42}{1894b\enspace The Law of Inertia of Quadratic Forms}
\UnitName{en}{F43}{1894c\enspace The Law of Inertia (continued)}
\UnitName{en}{F45}{1895a\enspace Finite Groups}
\UnitName{en}{F46}{1895b\enspace Generalization of Sylow's Theorem}
\UnitName{en}{F47}{1895c\enspace Solvable Groups. II}
\UnitName{en}{F48}{1896a\enspace Cogredient Transformations of Bilinear Forms}
\UnitName{en}{F49}{1896b\enspace Commuting Matrices}
\UnitName{en}{F50}{1896c\enspace Prime Ideals of a Field and Its Group}
\UnitName{en}{F91}{1896d\enspace Group Characters}
\UnitName{en}{F92}{1896e\enspace The Prime Factors of the Group Determinant}
\UnitName{en}{F105}{1896f\enspace Pencils of Bilinear Forms}
\UnitName{en}{F93}{1897\enspace Representation of Finite Groups}
\UnitName{en}{F94}{1898\enspace Characters of a Group and of Its Subgroups}
\UnitName{en}{F95}{1899a\enspace Composition of Characters}
\UnitName{en}{F96}{1899b\enspace Representation of Finite Groups. II}
\UnitName{en}{F97}{1900\enspace The Characters of the Symmetric Group}
\UnitName{en}{F98}{1901a\enspace The Characters of the Alternating Group}
\UnitName{en}{F51}{1901b\enspace Solvable Groups. III}
\UnitName{en}{F52}{1901c\enspace Solvable Groups. IV}
\UnitName{en}{F53}{1901d\enspace Solvable Groups. V}
\UnitName{en}{F54}{1902a\enspace Groups of Degree p or p+1}
\UnitName{en}{F55}{1902b\enspace Primitive Groups of Class n–1}
\UnitName{en}{F106}{1902c\enspace Groups of Order \(p^\alpha q^\beta\)}
\UnitName{en}{F56}{1903a\enspace Characteristic Units of the Symmetric Group}
\UnitName{en}{F57}{1903b\enspace The Prime Factors of the Group Determinant. II}
\UnitName{en}{F99}{1903c\enspace Hypercomplex Quantities}
\UnitName{en}{F100}{1903d\enspace Hypercomplex Quantities. II}
\UnitName{en}{F58}{1903e\enspace A Fundamental Theorem of Group Theory}
\UnitName{en}{F59}{1904\enspace Characters of Multiply Transitive Groups}
\UnitName{en}{F60}{1905\enspace On the Theory of Linear Equations}
\UnitName{en}{F61}{1906a\enspace The Real Representations of Finite Groups}
\UnitName{en}{F62}{1906b\enspace Equivalence of Groups of Linear Substitutions}
\UnitName{en}{F63}{1906c\enspace The Law of Inertia of Quadratic Forms. II}
\UnitName{en}{F64}{1907\enspace A Fundamental Theorem of Group Theory. II}
\UnitName{en}{F65}{1908\enspace Matrices with Positive Elements}
\UnitName{en}{F66}{1909a\enspace Matrices with Positive Elements. II}
\UnitName{en}{F67}{1909b\enspace Fermat's Theorem}
\UnitName{en}{F68}{1910a\enspace The Matrices That Commute with a Matrix}
\UnitName{en}{F69}{1910b\enspace Fermat's Theorem. II}
\UnitName{en}{F71}{1910c\enspace Bernoulli Numbers and Euler Polynomials}
\UnitName{en}{F72}{1911a\enspace The Rank of a Matrix}
\UnitName{en}{F73}{1911b\enspace The Rank of a Matrix. II}
\UnitName{en}{F74}{1911c\enspace Bieberbach's Proof of a Theorem of Jordan}
\UnitName{en}{F75}{1911d\enspace Unitary Matrices}
\UnitName{en}{F76}{1911e\enspace Indecomposable Discrete Groups of Motions}
\UnitName{en}{F77}{1911f\enspace The 32 Crystal Classes}
\UnitName{en}{F107}{1911g\enspace Mutual Reduction of Algebraic Fields}
\UnitName{en}{F78}{1912a\enspace A Theorem of Carathéodory}
\UnitName{en}{F79}{1912b\enspace Matrices with Nonnegative Elements}
\UnitName{en}{F80}{1912c\enspace Stridsberg's Proof of Waring's Theorem}
\UnitName{en}{F81}{1912d\enspace Quadratic Forms Representing Many Primes}
\UnitName{en}{F82}{1913a\enspace Reduction of Indefinite Quadratic Forms}
\UnitName{en}{F83}{1913b\enspace The Markoff Numbers}
\UnitName{en}{F84}{1914a\enspace The Law of Quadratic Reciprocity}
\UnitName{en}{F85}{1914b\enspace The Law of Quadratic Reciprocity. II}
\UnitName{en}{F86}{1914c\enspace Fermat's Theorem. III}
\UnitName{en}{F87}{1915\enspace The Mixed Area of Two Ovals}
\UnitName{en}{F88}{1916\enspace The Composition Series of a Group}
\UnitName{en}{F89}{1917\enspace Decomposable Determinants}
\UnitName{en}{F90}{Letters\enspace Dedekind's Letters to Frobenius}

\begin{document}
\shorthandoff{"}
\Drop{cover}{0}{Georg Frobenius}
\noindent\Series{READING EDITION, ORIGINAL AND ENGLISH}\hfill{\sffamily\small\color{Sea}1871 to 1917}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Georg Frobenius}\par
\vskip 6mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Mathematische Abhandlungen\par}
\vskip 1.5mm
\noindent{\Large\itshape\color{Ink}Mathematical Papers\par}
\vskip 4.5mm
\noindent{\large\color{Ink}1871--1917, after the first printings, with Dedekind's letters to him\par}
\vskip 5mm\Rule\vskip 4.5mm
\noindent{\large In March 1896 Richard Dedekind told Frobenius of a determinant that he had formed from the elements of a group. Out of the answer grew the theory of group characters and of the representation of groups, which Frobenius built up in the papers of the next years. They stand here with all that went before and came after: series and linear differential equations, Pfaff's problem, matrices and bilinear forms, the elementary divisors, theta functions and the twenty-eight bitangents, the memorial address on Kronecker, Sylow's theorem and solvable groups, the prime ideals of a field and the substitutions of its group, matrices with positive elements, Fermat's theorem and the Markoff numbers. Two of the papers on groups he wrote with Issai Schur, four on elliptic functions and on commuting elements with Ludwig Stickelberger.\par}
\vskip 5mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 7pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{de-1}{Original text, AI-transcribed}{German (one note is in French), after the first printings}
\ReadingChoice{en-1}{English translation}{AI translation of all the papers}
\endgroup
\vskip 6mm
\noindent\begin{minipage}[t]{.55\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents: the papers year by year}\par\smallskip
\Go{list-2}{The papers by subject}\par\smallskip
\Go{en-F12}{Linear substitutions and bilinear forms (1878)}\par\smallskip
\Go{en-F91}{Group characters (1896)}\par\smallskip
\Go{en-F92}{The factors of the group determinant (1896)}\par\smallskip
\Go{en-F79}{Matrices with nonnegative elements (1912)}\par\smallskip
\Go{en-F90}{Dedekind's letters}\par
\end{minipage}\hfill
\begin{minipage}[t]{.43\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the first printings}\par\smallskip
\Go{remarks}{Remarks on some theorems}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same section in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language. References to formulas, sections and other papers in the volume are links.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The papers in the order of the years}
\THead
\URow{F01}{1871}{Ueber die Entwicklung analytischer Functionen in Reihen, die nach gegebenen Functionen fortschreiten}{On the Expansion of Analytic Functions in Series of Given Functions}{\emph{Journal für die reine und angewandte Mathematik} 73 (1871), pp.~1–30}
\URow{F02}{1872}{Ueber die algebraische Auflösbarkeit der Gleichungen, deren Coefficienten rationale Functionen einer Variablen sind}{On the Algebraic Solvability of Equations Whose Coefficients Are Rational Functions of One Variable}{\emph{Journal für die reine und angewandte Mathematik} 74 (1872), pp.~254–272}
\URow{F03}{1873a}{Ueber die Integration der linearen Differentialgleichungen durch Reihen}{On the Integration of Linear Differential Equations by Series}{\emph{Journal für die reine und angewandte Mathematik} 76 (1873), pp.~214–235}
\URow{F04}{1873b}{Ueber den Begriff der Irreductibilität in der Theorie der linearen Differentialgleichungen}{On the Concept of Irreducibility in the Theory of Linear Differential Equations}{\emph{Journal für die reine und angewandte Mathematik} 76 (1873), pp.~236–270}
\URow{F05}{1874a}{Ueber die Determinante mehrerer Functionen einer Variabeln}{On the Determinant of Several Functions of One Variable}{\emph{Journal für die reine und angewandte Mathematik} 77 (1874), pp.~245–257}
\URow{F06}{1874b}{Ueber die Vertauschung von Argument und Parameter in den Integralen der linearen Differentialgleichungen }{On the Interchange of Argument and Parameter in the Integrals of Linear Differential Equations}{\emph{Journal für die reine und angewandte Mathematik} 78 (1874), pp.~93–96}
\URow{F07}{1875a}{Anwendungen der Determinantentheorie auf die Geometrie des Maasses}{Applications of the Theory of Determinants to Metric Geometry}{\emph{Journal für die reine und angewandte Mathematik} 79 (1875), pp.~185–247}
\URow{F08}{1875b}{Ueber algebraisch integrirbare lineare Differentialgleichungen}{On Algebraically Integrable Linear Differential Equations}{\emph{Journal für die reine und angewandte Mathematik} 80 (1875), pp.~183–193}
\URow{F09}{1875c}{Ueber die regulären Integrale der linearen Differentialgleichungen}{On the Regular Integrals of Linear Differential Equations}{\emph{Journal für die reine und angewandte Mathematik} 80 (1875), pp.~317–333}
\URow{F10}{1877a}{Ueber das Pfaffsche Problem}{On Pfaff's Problem}{\emph{Journal für die reine und angewandte Mathematik} 82 (1877), pp.~230–315}
\URow{F11}{1877b}{Zur Theorie der elliptischen Functionen}{On the Theory of Elliptic Functions}{With Ludwig Stickelberger. \emph{Journal für die reine und angewandte Mathematik} 83 (1877), pp.~175–179}
\URow{F101}{1877c}{Note sur la théorie des formes quadratiques à un nombre quelconque de variables}{Note on the Theory of Quadratic Forms in Any Number of Variables}{\emph{Comptes rendus hebdomadaires des séances de l’Académie des sciences} 85 (1877), pp.~131–133}
\URow{F12}{1878a}{Ueber lineare Substitutionen und bilineare Formen}{On Linear Substitutions and Bilinear Forms}{\emph{Journal für die reine und angewandte Mathematik} 84 (1878), pp.~1–63}
\URow{F13}{1878b}{Ueber adjungirte lineare Differentialausdrücke}{On Adjoint Linear Differential Expressions}{\emph{Journal für die reine und angewandte Mathematik} 85 (1878), pp.~185–213}
\URow{F14}{1879a}{Ueber homogene totale Differentialgleichungen}{On Homogeneous Total Differential Equations}{\emph{Journal für die reine und angewandte Mathematik} 86 (1879), pp.~1–19}
\URow{F15}{1879b}{Ueber die schiefe Invariante einer bilinearen oder quadratischen Form}{On the Skew Invariant of a Bilinear or Quadratic Form}{\emph{Journal für die reine und angewandte Mathematik} 86 (1879), pp.~44–71}
\URow{F16}{1879c}{Theorie der linearen Formen mit ganzen Coefficienten}{Theory of Linear Forms with Integer Coefficients}{\emph{Journal für die reine und angewandte Mathematik} 86 (1879), pp.~146–208}
\URow{F17}{1879d}{Ueber Gruppen von vertauschbaren Elementen}{On Groups of Commuting Elements}{With Ludwig Stickelberger. \emph{Journal für die reine und angewandte Mathematik} 86 (1879), pp.~217–262}
\URow{F18}{1880a}{Theorie der linearen Formen mit ganzen Coefficienten (Fortsetzung)}{Theory of Linear Forms with Integer Coefficients (Continuation)}{\emph{Journal für die reine und angewandte Mathematik} 88 (1880), pp.~96–116}
\URow{F19}{1880b}{Ueber die Addition und Multiplication der elliptischen Functionen}{On the Addition and Multiplication of Elliptic Functions}{With Ludwig Stickelberger. \emph{Journal für die reine und angewandte Mathematik} 88 (1880), pp.~146–184}
\URow{F20}{1880c}{Zur Theorie der Transformation der Thetafunctionen}{On the Theory of the Transformation of Theta Functions}{\emph{Journal für die reine und angewandte Mathematik} 89 (1880), pp.~40–46}
\URow{F21}{1880d}{Ueber das Additionstheorem der Thetafunctionen mehrerer Variabeln}{On the Addition Theorem for Theta Functions of Several Variables}{\emph{Journal für die reine und angewandte Mathematik} 89 (1880), pp.~185–220}
\URow{F22}{1880e}{Ueber die Leibnitzsche Reihe}{On Leibniz's Series}{\emph{Journal für die reine und angewandte Mathematik} 89 (1880), pp.~262–264}
\URow{F23}{1881}{Ueber Relationen zwischen den Näherungsbrüchen von Potenzreihen}{On Relations between the Convergents of Power Series}{\emph{Journal für die reine und angewandte Mathematik} 90 (1881), pp.~1–17}
\URow{F24}{1882a}{Ueber die Differentiation der elliptischen Functionen nach den Perioden und Invarianten}{On the Differentiation of Elliptic Functions with Respect to the Periods and Invariants}{With Ludwig Stickelberger. \emph{Journal für die reine und angewandte Mathematik} 92 (1882), pp.~311–327}
\URow{F25}{1882b}{Ueber die elliptischen Functionen zweiter Art}{On Elliptic Functions of the Second Kind}{\emph{Journal für die reine und angewandte Mathematik} 93 (1882), pp.~53–68}
\URow{F26}{1883}{Ueber die principale Transformation der Thetafunctionen mehrerer Variabeln}{On the Principal Transformation of Theta Functions of Several Variables}{\emph{Journal für die reine und angewandte Mathematik} 95 (1883), pp.~264–296}
\URow{F27}{1884a}{Ueber Gruppen von Thetacharakteristiken}{On Groups of Theta Characteristics}{\emph{Journal für die reine und angewandte Mathematik} 96 (1884), pp.~81–99}
\URow{F28}{1884b}{Ueber Thetafunctionen mehrerer Variabeln}{On Theta Functions of Several Variables}{\emph{Journal für die reine und angewandte Mathematik} 96 (1884), pp.~100–122}
\URow{F29}{1884c}{Ueber die Grundlagen der Theorie der Jacobischen Functionen}{On the Foundations of the Theory of Jacobian Functions}{\emph{Journal für die reine und angewandte Mathematik} 97 (1884), pp.~16–48}
\URow{F30}{1884d}{Ueber die Grundlagen der Theorie der Jacobischen Functionen. Abhandlung 2}{On the Foundations of the Theory of Jacobian Functions. Paper 2}{\emph{Journal für die reine und angewandte Mathematik} 97 (1884), pp.~188–223}
\URow{F31}{1885}{Ueber die constanten Factoren der Thetareihen}{On the Constant Factors of Theta Series}{\emph{Journal für die reine und angewandte Mathematik} 98 (1885), pp.~244–263}
\URow{F32}{1886}{Ueber die Beziehungen zwischen den 28 Doppeltangenten einer ebenen Curve vierter Ordnung}{On the Relations among the 28 Bitangents of a Plane Curve of Order Four}{\emph{Journal für die reine und angewandte Mathematik} 99 (1886), pp.~275–314}
\URow{F33}{1887a}{Neuer Beweis des Sylowschen Satzes}{A New Proof of Sylow's Theorem}{\emph{Journal für die reine und angewandte Mathematik} 100 (1887), pp.~179–181}
\URow{F34}{1887b}{Ueber die Congruenz nach einem aus zwei endlichen Gruppen gebildeten Doppelmodul}{On Congruence with Respect to a Double Modulus Formed from Two Finite Groups}{\emph{Journal für die reine und angewandte Mathematik} 101 (1887), pp.~273–299}
\URow{F35}{1888a}{Ueber die Jacobischen Covarianten der Systeme von Berührungskegelschnitten einer Curve vierter Ordnung}{On the Jacobian Covariants of the Systems of Contact Conics of a Curve of Order Four}{\emph{Journal für die reine und angewandte Mathematik} 103 (1888), pp.~139–183}
\URow{F102}{1888b}{Ueber das Verschwinden der geraden Thetafunctionen}{On the Vanishing of the Even Theta Functions}{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften und der Georg-Augusts-Universität zu Göttingen}, 1888, pp.~67–74}
\URow{F36}{1889}{Ueber die Jacobischen Functionen dreier Variabeln}{On the Jacobian Functions of Three Variables}{\emph{Journal für die reine und angewandte Mathematik} 105 (1889), pp.~35–100}
\URow{F37}{1890}{Theorie der biquadratischen Formen}{Theory of Biquadratic Forms}{\emph{Journal für die reine und angewandte Mathematik} 106 (1890), pp.~125–188}
\URow{F103}{1891}{Ueber Potentialfunctionen, deren Hesse'sche Determinante verschwindet}{On Potential Functions Whose Hessian Determinant Vanishes}{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften und der Georg-Augusts-Universität zu Göttingen}, 1891, pp.~323–338}
\URow{F38}{1892}{Ueber die in der Theorie der Flächen auftretenden Differentialparameter}{On the Differential Parameters That Occur in the Theory of Surfaces}{\emph{Journal für die reine und angewandte Mathematik} 110 (1892), pp.~1–36}
\URow{F39}{1893a}{Über auflösbare Gruppen}{On Solvable Groups}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1893, pp.~337–345}
\URow{F40}{1893b}{Antrittsrede}{Inaugural Address}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1893, pp.~626–628}
\URow{F104}{1893c}{Gedächtnissrede auf Leopold Kronecker}{Memorial Address on Leopold Kronecker}{\emph{Abhandlungen der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1893, pp.~3–22}
\URow{F41}{1894a}{Über die Elementartheiler der Determinanten}{On the Elementary Divisors of Determinants}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1894, pp.~31–44}
\URow{F42}{1894b}{Über das Trägheitsgesetz der quadratischen Formen}{On the Law of Inertia of Quadratic Forms}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1894, pp.~241–256}
\URow{F43}{1894c}{Über das Trägheitsgesetz der quadratischen Formen (Fortsetzung)}{On the Law of Inertia of Quadratic Forms (Continuation)}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1894, pp.~407–431}
\URow{F45}{1895a}{Über endliche Gruppen}{On Finite Groups}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1895, pp.~163–194}
\URow{F46}{1895b}{Verallgemeinerung des Sylow'schen Satzes}{Generalization of Sylow's Theorem}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1895, pp.~981–993}
\URow{F47}{1895c}{Über auflösbare Gruppen. II}{On Solvable Groups. II}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1895, pp.~1027–1044}
\URow{F48}{1896a}{Über die cogredienten Transformationen der bilinearen Formen}{On the Cogredient Transformations of Bilinear Forms}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1896, pp.~7–16}
\URow{F49}{1896b}{Über vertauschbare Matrizen}{On Commuting Matrices}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1896, pp.~601–614}
\URow{F50}{1896c}{Über Beziehungen zwischen den Primidealen eines algebraischen Körpers und den Substitutionen seiner Gruppe}{On Relations between the Prime Ideals of an Algebraic Field and the Substitutions of Its Group}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1896, pp.~689–703}
\URow{F91}{1896d}{Über Gruppencharaktere}{On Group Characters}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1896, pp.~985–1021}
\URow{F92}{1896e}{Über die Primfactoren der Gruppendeterminante}{On the Prime Factors of the Group Determinant}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1896, pp.~1343–1382}
\URow{F105}{1896f}{Zur Theorie der Scharen bilinearer Formen}{On the Theory of Pencils of Bilinear Forms}{\emph{Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich} 41 (1896), Jubelband, part~2, pp.~20–23}
\URow{F93}{1897}{Über die Darstellung der endlichen Gruppen durch lineare Substitutionen}{On the Representation of Finite Groups by Linear Substitutions}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1897, pp.~994–1015}
\URow{F94}{1898}{Über Relationen zwischen den Charakteren einer Gruppe und denen ihrer Untergruppen}{On Relations between the Characters of a Group and Those of Its Subgroups}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1898, pp.~501–515}
\URow{F95}{1899a}{Über die Composition der Charaktere einer Gruppe}{On the Composition of the Characters of a Group}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1899, pp.~330–339}
\URow{F96}{1899b}{Über die Darstellung der endlichen Gruppen durch lineare Substitutionen. II}{On the Representation of Finite Groups by Linear Substitutions. II}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1899, pp.~482–500}
\URow{F97}{1900}{Über die Charaktere der symmetrischen Gruppe}{On the Characters of the Symmetric Group}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1900, pp.~516–534}
\URow{F98}{1901a}{Über die Charaktere der alternirenden Gruppe}{On the Characters of the Alternating Group}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1901, pp.~303–315}
\URow{F51}{1901b}{Über auflösbare Gruppen. III}{On Solvable Groups. III}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1901, pp.~849–857}
\URow{F52}{1901c}{Über auflösbare Gruppen. IV}{On Solvable Groups. IV}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1901, pp.~1216–1230}
\URow{F53}{1901d}{Über auflösbare Gruppen. V}{On Solvable Groups. V}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1901, pp.~1324–1329}
\URow{F54}{1902a}{Über Gruppen des Grades \(p\) oder \(p+1\)}{On Groups of Degree \(p\) or \(p+1\)}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1902, pp.~351–369}
\URow{F55}{1902b}{Über primitive Gruppen des Grades \(n\) und der Classe \(n-1\)}{On Primitive Groups of Degree \(n\) and Class \(n-1\)}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1902, pp.~455–459}
\URow{F106}{1902c}{ÜBER GRUPPEN DER ORDNUNG \(p^\alpha q^\beta\)}{On Groups of Order \(p^\alpha q^\beta\)}{\emph{Acta mathematica} 26 (1902), pp.~189–198}
\URow{F56}{1903a}{Über die charakteristischen Einheiten der symmetrischen Gruppe}{On the Characteristic Units of the Symmetric Group}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1903, pp.~328–358}
\URow{F57}{1903b}{Über die Primfactoren der Gruppendeterminante. II}{On the Prime Factors of the Group Determinant. II}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1903, pp.~401–409}
\URow{F99}{1903c}{Theorie der hyperkomplexen Größen}{Theory of Hypercomplex Quantities}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1903, pp.~504–537}
\URow{F100}{1903d}{Theorie der hyperkomplexen Größen. II}{Theory of Hypercomplex Quantities. II}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1903, pp.~634–645}
\URow{F58}{1903e}{Über einen Fundamentalsatz der Gruppentheorie}{On a Fundamental Theorem of Group Theory}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1903, pp.~987–991}
\URow{F59}{1904}{Über die Charaktere der mehrfach transitiven Gruppen}{On the Characters of Multiply Transitive Groups}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1904, pp.~558–571}
\URow{F60}{1905}{Zur Theorie der linearen Gleichungen}{On the Theory of Linear Equations}{\emph{Journal für die reine und angewandte Mathematik} 129 (1905), pp.~175–180}
\URow{F61}{1906a}{Über die reellen Darstellungen der endlichen Gruppen}{On the Real Representations of Finite Groups}{With Issai Schur. \emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1906, pp.~186–208}
\URow{F62}{1906b}{Über die Äquivalenz der Gruppen linearer Substitutionen}{On the Equivalence of Groups of Linear Substitutions}{With Issai Schur. \emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1906, pp.~209–217}
\URow{F63}{1906c}{Über das Trägheitsgesetz der quadratischen Formen. II}{On the Law of Inertia of Quadratic Forms. II}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1906, pp.~657–663}
\URow{F64}{1907}{Über einen Fundamentalsatz der Gruppentheorie. II}{On a Fundamental Theorem of Group Theory. II}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1907, pp.~428–437}
\URow{F65}{1908}{Über Matrizen aus positiven Elementen}{On Matrices with Positive Elements}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1908, pp.~471–476}
\URow{F66}{1909a}{Über Matrizen aus positiven Elementen. II}{On Matrices with Positive Elements. II}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1909, pp.~514–518}
\URow{F67}{1909b}{Über den Fermatschen Satz}{On Fermat's Theorem}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1909, pp.~1222–1224}
\URow{F68}{1910a}{Über die mit einer Matrix vertauschbaren Matrizen}{On the Matrices That Commute with a Matrix}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1910, pp.~3–15}
\URow{F69}{1910b}{Über den Fermatschen Satz. II}{On Fermat's Theorem. II}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1910, pp.~200–208}
\URow{F71}{1910c}{Über die Bernoullischen Zahlen und die Eulerschen Polynome}{On the Bernoulli Numbers and the Euler Polynomials}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1910, pp.~809–847}
\URow{F72}{1911a}{Über den Rang einer Matrix}{On the Rank of a Matrix}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1911, pp.~20–29}
\URow{F73}{1911b}{Über den Rang einer Matrix. II}{On the Rank of a Matrix. II}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1911, pp.~128–129}
\URow{F74}{1911c}{Über den von L. Bieberbach gefundenen Beweis eines Satzes von C. Jordan}{On the Proof Found by L. Bieberbach of a Theorem of C. Jordan}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1911, pp.~241–248}
\URow{F75}{1911d}{Über unitäre Matrizen}{On Unitary Matrices}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1911, pp.~373–378}
\URow{F76}{1911e}{Über die unzerlegbaren diskreten Bewegungsgruppen}{On the Indecomposable Discrete Groups of Motions}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1911, pp.~654–665}
\URow{F77}{1911f}{Gruppentheoretische Ableitung der 32 Kristallklassen}{Group-Theoretic Derivation of the 32 Crystal Classes}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1911, pp.~681–691}
\URow{F107}{1911g}{Gegenseitige Reduktion algebraischer Körper}{Mutual Reduction of Algebraic Fields}{\emph{Mathematische Annalen} 70 (1911), pp.~457–458}
\URow{F78}{1912a}{Ableitung eines Satzes von Carathéodory aus einer Formel von Kronecker}{Derivation of a Theorem of Carathéodory from a Formula of Kronecker}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1912, pp.~16–31}
\URow{F79}{1912b}{Über Matrizen aus nicht negativen Elementen}{On Matrices with Nonnegative Elements}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1912, pp.~456–477}
\URow{F80}{1912c}{Über den Stridsbergschen Beweis des Waringschen Satzes}{On Stridsberg's Proof of Waring's Theorem}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1912, pp.~666–670}
\URow{F81}{1912d}{Über quadratische Formen, die viele Primzahlen darstellen}{On Quadratic Forms That Represent Many Prime Numbers}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1912, pp.~966–980}
\URow{F82}{1913a}{Über die Reduktion der indefiniten binären quadratischen Formen}{On the Reduction of Indefinite Binary Quadratic Forms}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1913, pp.~202–211}
\URow{F83}{1913b}{Über die Markoffschen Zahlen}{On the Markoff Numbers}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1913, pp.~458–487}
\URow{F84}{1914a}{Über das quadratische Reziprozitätsgesetz}{On the Law of Quadratic Reciprocity}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1914, pp.~335–349}
\URow{F85}{1914b}{Über das quadratische Reziprozitätsgesetz. II}{On the Law of Quadratic Reciprocity. II}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1914, pp.~484–488}
\URow{F86}{1914c}{Über den Fermatschen Satz. III}{On Fermat's Theorem. III}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1914, pp.~653–681}
\URow{F87}{1915}{Über den gemischten Flächeninhalt zweier Ovale}{On the Mixed Area of Two Ovals}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1915, pp.~387–404}
\URow{F88}{1916}{Über die Kompositionsreihe einer Gruppe}{On the Composition Series of a Group}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1916, pp.~542–547}
\URow{F89}{1917}{Über zerlegbare Determinanten}{On Decomposable Determinants}{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1917, pp.~274–277}
\URow{F90}{Letters}{Aus Briefen Dedekinds an Frobenius}{From Dedekind's Letters to Frobenius}{Richard Dedekind, \emph{Gesammelte mathematische Werke}, volume~II (Braunschweig: Vieweg, 1931), pp.~414–442}
\clearpage
\Drop{list-2}{0}{Contents by subject}
\Banner{CONTENTS}{The papers by subject}
\Subhead{Differential equations}
\SubRow{F03}{1873a}{On the Integration of Linear Differential Equations by Series}
\SubRow{F04}{1873b}{On the Concept of Irreducibility in the Theory of Linear Differential Equations}
\SubRow{F05}{1874a}{On the Determinant of Several Functions of One Variable}
\SubRow{F06}{1874b}{On the Interchange of Argument and Parameter in the Integrals of Linear Differential Equations}
\SubRow{F08}{1875b}{On Algebraically Integrable Linear Differential Equations}
\SubRow{F09}{1875c}{On the Regular Integrals of Linear Differential Equations}
\SubRow{F10}{1877a}{On Pfaff's Problem}
\SubRow{F13}{1878b}{On Adjoint Linear Differential Expressions}
\SubRow{F14}{1879a}{On Homogeneous Total Differential Equations}
\Subhead{Series, elliptic and theta functions, and the curve of order four}
\SubRow{F01}{1871}{On the Expansion of Analytic Functions in Series of Given Functions}
\SubRow{F02}{1872}{On the Algebraic Solvability of Equations Whose Coefficients Are Rational Functions of One Variable}
\SubRow{F11}{1877b}{On the Theory of Elliptic Functions}
\SubRow{F19}{1880b}{On the Addition and Multiplication of Elliptic Functions}
\SubRow{F20}{1880c}{On the Theory of the Transformation of Theta Functions}
\SubRow{F21}{1880d}{On the Addition Theorem for Theta Functions of Several Variables}
\SubRow{F22}{1880e}{On Leibniz's Series}
\SubRow{F23}{1881}{On Relations between the Convergents of Power Series}
\SubRow{F24}{1882a}{On the Differentiation of Elliptic Functions with Respect to the Periods and Invariants}
\SubRow{F25}{1882b}{On Elliptic Functions of the Second Kind}
\SubRow{F26}{1883}{On the Principal Transformation of Theta Functions of Several Variables}
\SubRow{F27}{1884a}{On Groups of Theta Characteristics}
\SubRow{F28}{1884b}{On Theta Functions of Several Variables}
\SubRow{F29}{1884c}{On the Foundations of the Theory of Jacobian Functions}
\SubRow{F30}{1884d}{On the Foundations of the Theory of Jacobian Functions. Paper 2}
\SubRow{F31}{1885}{On the Constant Factors of Theta Series}
\SubRow{F32}{1886}{On the Relations among the 28 Bitangents of a Plane Curve of Order Four}
\SubRow{F35}{1888a}{On the Jacobian Covariants of the Systems of Contact Conics of a Curve of Order Four}
\SubRow{F102}{1888b}{On the Vanishing of the Even Theta Functions}
\SubRow{F36}{1889}{On the Jacobian Functions of Three Variables}
\Subhead{Matrices, bilinear and quadratic forms, determinants}
\SubRow{F101}{1877c}{Note on the Theory of Quadratic Forms in Any Number of Variables}
\SubRow{F12}{1878a}{On Linear Substitutions and Bilinear Forms}
\SubRow{F15}{1879b}{On the Skew Invariant of a Bilinear or Quadratic Form}
\SubRow{F16}{1879c}{Theory of Linear Forms with Integer Coefficients}
\SubRow{F18}{1880a}{Theory of Linear Forms with Integer Coefficients (Continuation)}
\SubRow{F37}{1890}{Theory of Biquadratic Forms}
\SubRow{F41}{1894a}{On the Elementary Divisors of Determinants}
\SubRow{F42}{1894b}{On the Law of Inertia of Quadratic Forms}
\SubRow{F43}{1894c}{On the Law of Inertia of Quadratic Forms (Continuation)}
\SubRow{F48}{1896a}{On the Cogredient Transformations of Bilinear Forms}
\SubRow{F49}{1896b}{On Commuting Matrices}
\SubRow{F105}{1896f}{On the Theory of Pencils of Bilinear Forms}
\SubRow{F60}{1905}{On the Theory of Linear Equations}
\SubRow{F63}{1906c}{On the Law of Inertia of Quadratic Forms. II}
\SubRow{F65}{1908}{On Matrices with Positive Elements}
\SubRow{F66}{1909a}{On Matrices with Positive Elements. II}
\SubRow{F68}{1910a}{On the Matrices That Commute with a Matrix}
\SubRow{F72}{1911a}{On the Rank of a Matrix}
\SubRow{F73}{1911b}{On the Rank of a Matrix. II}
\SubRow{F75}{1911d}{On Unitary Matrices}
\SubRow{F78}{1912a}{Derivation of a Theorem of Carathéodory from a Formula of Kronecker}
\SubRow{F79}{1912b}{On Matrices with Nonnegative Elements}
\SubRow{F89}{1917}{On Decomposable Determinants}
\Subhead{Finite groups}
\SubRow{F17}{1879d}{On Groups of Commuting Elements}
\SubRow{F33}{1887a}{A New Proof of Sylow's Theorem}
\SubRow{F34}{1887b}{On Congruence with Respect to a Double Modulus Formed from Two Finite Groups}
\SubRow{F39}{1893a}{On Solvable Groups}
\SubRow{F45}{1895a}{On Finite Groups}
\SubRow{F46}{1895b}{Generalization of Sylow's Theorem}
\SubRow{F47}{1895c}{On Solvable Groups. II}
\SubRow{F51}{1901b}{On Solvable Groups. III}
\SubRow{F52}{1901c}{On Solvable Groups. IV}
\SubRow{F53}{1901d}{On Solvable Groups. V}
\SubRow{F54}{1902a}{On Groups of Degree \(p\) or \(p+1\)}
\SubRow{F55}{1902b}{On Primitive Groups of Degree \(n\) and Class \(n-1\)}
\SubRow{F106}{1902c}{On Groups of Order \(p^\alpha q^\beta\)}
\SubRow{F56}{1903a}{On the Characteristic Units of the Symmetric Group}
\SubRow{F57}{1903b}{On the Prime Factors of the Group Determinant. II}
\SubRow{F58}{1903e}{On a Fundamental Theorem of Group Theory}
\SubRow{F59}{1904}{On the Characters of Multiply Transitive Groups}
\SubRow{F61}{1906a}{On the Real Representations of Finite Groups}
\SubRow{F62}{1906b}{On the Equivalence of Groups of Linear Substitutions}
\SubRow{F64}{1907}{On a Fundamental Theorem of Group Theory. II}
\SubRow{F74}{1911c}{On the Proof Found by L. Bieberbach of a Theorem of C. Jordan}
\SubRow{F76}{1911e}{On the Indecomposable Discrete Groups of Motions}
\SubRow{F77}{1911f}{Group-Theoretic Derivation of the 32 Crystal Classes}
\SubRow{F88}{1916}{On the Composition Series of a Group}
\Subhead{Group characters and hypercomplex quantities}
\SubRow{F91}{1896d}{On Group Characters}
\SubRow{F92}{1896e}{On the Prime Factors of the Group Determinant}
\SubRow{F93}{1897}{On the Representation of Finite Groups by Linear Substitutions}
\SubRow{F94}{1898}{On Relations between the Characters of a Group and Those of Its Subgroups}
\SubRow{F95}{1899a}{On the Composition of the Characters of a Group}
\SubRow{F96}{1899b}{On the Representation of Finite Groups by Linear Substitutions. II}
\SubRow{F97}{1900}{On the Characters of the Symmetric Group}
\SubRow{F98}{1901a}{On the Characters of the Alternating Group}
\SubRow{F99}{1903c}{Theory of Hypercomplex Quantities}
\SubRow{F100}{1903d}{Theory of Hypercomplex Quantities. II}
\Subhead{Number theory}
\SubRow{F50}{1896c}{On Relations between the Prime Ideals of an Algebraic Field and the Substitutions of Its Group}
\SubRow{F67}{1909b}{On Fermat's Theorem}
\SubRow{F69}{1910b}{On Fermat's Theorem. II}
\SubRow{F71}{1910c}{On the Bernoulli Numbers and the Euler Polynomials}
\SubRow{F107}{1911g}{Mutual Reduction of Algebraic Fields}
\SubRow{F80}{1912c}{On Stridsberg's Proof of Waring's Theorem}
\SubRow{F81}{1912d}{On Quadratic Forms That Represent Many Prime Numbers}
\SubRow{F82}{1913a}{On the Reduction of Indefinite Binary Quadratic Forms}
\SubRow{F83}{1913b}{On the Markoff Numbers}
\SubRow{F84}{1914a}{On the Law of Quadratic Reciprocity}
\SubRow{F85}{1914b}{On the Law of Quadratic Reciprocity. II}
\SubRow{F86}{1914c}{On Fermat's Theorem. III}
\SubRow{F90}{Letters}{From Dedekind's Letters to Frobenius}
\Subhead{Geometry and potential functions; the addresses of 1893}
\SubRow{F07}{1875a}{Applications of the Theory of Determinants to Metric Geometry}
\SubRow{F103}{1891}{On Potential Functions Whose Hessian Determinant Vanishes}
\SubRow{F38}{1892}{On the Differential Parameters That Occur in the Theory of Surfaces}
\SubRow{F40}{1893b}{Inaugural Address}
\SubRow{F104}{1893c}{Memorial Address on Leopold Kronecker}
\SubRow{F87}{1915}{On the Mixed Area of Two Ovals}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{de}{en}{Original}{English}
\bookmark[dest=Frobenius-de-1,level=0]{AI-transcribed original text}
% Georg Frobenius, the mathematical papers of 1871 to 1917, and Richard Dedekind's letters to him. Original text, in German (F101 in French), after the first printings.
% AI transcription from the page photographs: read by Claude Opus 5.6 at effort low and, independently, by Claude Haiku 5.5 at effort high or Claude Sonnet 5.6 at effort low; the differences decided on
% the photographs; assembled and checked by Claude Opus 5.6 at effort max, 24 December 2026. CC0 1.0.
% part 1 of original.tex
\selectlanguage{german}\frenchspacing
\selectlanguage{german}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{F01}{1}{1871. Entwicklung analytischer Functionen in Reihen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 73 (1871), pp.~1–30}
\NFolio{F01}{1}\ChapTitle{Ueber die Entwicklung analytischer Functionen in Reihen, die nach gegebenen Functionen fortschreiten.}
\Center{(Von Herrn \emph{G. Frobenius}.)}
\ShortRule
Von den unendlichen Reihen, deren allgemeines Glied das Product einer beliebigen Constante \(c_n\) und einer bestimmten Function einer complexen Variabeln \(F_nx\) ist, sind, so viel ich weiss, ausser den Potenzreihen nur die, welche nach Kreisfunctionen, Kugelfunctionen oder Cylinderfunctionen fortschreiten, bisher ausführlich behandelt worden\Fn{In der Theorie der Facultätenreihen ist es noch immer nicht gelungen, die nothwendigen und hinreichenden Bedingungen für die Entwickelbarkeit einer Function zu finden.}. Zwei andere Systeme von Functionen, welche etwas allgemeiner und reicher an Eigenthümlichkeiten sind als die eben erwähnten, will ich im folgenden untersuchen. Im ersten Beispiele werde ich für \(F_nx\) das Product der ersten \(n\) Factoren eines unendlichen Productes, im zweiten den \(n\)\textsuperscript{ten} Näherungszähler oder den \(n\)\textsuperscript{ten} Näherungsnenner eines unendlichen Kettenbruchs wählen.

\Head{\SecMark{F01-s1}{§ 1}§. 1.}
Sind \(a_0\), \(a_1\), \(\ldots\) constante Grössen, die für endliche Werthe des Index ebenfalls endlich sind, und ist
\[P_0x=1,\quad P_nx=(x-a_0)(x-a_1)\ldots(x-a_{n-1}),\]
so gelten die Recursionsformeln:
\[P_{n+1}x+a_nP_nx=xP_nx,\quad \frac{1}{P_nx}+\frac{a_n}{P_{n+1}x}=\frac{x}{P_{n+1}x}\qquad(n=0,1,\ldots).\]
Werden vom Gebiete der Variabeln \(y\) die Punkte \(0\), \(a_0\), \(a_1\), \(\ldots\) ausgeschlossen, und wird gesetzt
\[S=\sum_0^{n-1}\frac{P_\nu x}{P_{\nu+1}y},\] \NFolio{F01}{2}so ergiebt sich aus diesen Formeln:
\[\begin{gathered}xS=\sum_0^{n-1}\frac{xP_\nu x}{P_{\nu+1}y}=\sum_0^{n-1}\frac{P_{\nu+1}x}{P_{\nu+1}y}+\sum_0^{n-1}\frac{a_\nu P_\nu x}{P_{\nu+1}y},\\ yS=\sum_0^{n-1}\frac{yP_\nu x}{P_{\nu+1}y}=\sum_0^{n-1}\frac{P_\nu x}{P_\nu y}+\sum_0^{n-1}\frac{a_\nu P_\nu x}{P_{\nu+1}y},\\ (y-x)S=1-\frac{P_nx}{P_ny},\end{gathered}\]
woraus folgt:
\[\sum_0^{n-1}\frac{P_\nu x}{P_{\nu+1}y}=\frac{1}{y-x}\left(1-\frac{P_nx}{P_ny}\right).\]

Weiter lässt sich die Untersuchung nicht führen, ohne dass über die Grössen \(a_0\), \(a_1\), \(\ldots\) noch weitere beschränkende Annahmen gemacht werden. Ich werde daher zunächst voraussetzen, dass die Reihe \(\sum a_\nu\) unbedingt convergent ist.

Fällt \(x\) mit keinem der Werthe \(0\), \(a_0\), \(a_1\), \(\ldots\) zusammen, und werden die absoluten Beträge von \(x\), \(a_0\), \(a_1\), \(\ldots\) mit \(\xi\), \(\alpha_0\), \(\alpha_1\), \(\ldots\) bezeichnet, so ist, weil der absolute Betrag einer Summe nicht grösser ist als die Summe der absoluten Beträge,\Fn{Von zwei complexen Grössen nenne ich diejenige die grössere, welche den grösseren absoluten Werth hat.}
\[P_nx=x^n\left(1-\frac{a_0}{x}\right)\cdots\left(1-\frac{a_{n-1}}{x}\right)<x^n\left(1+\frac{\alpha_0}{\xi}\right)\cdots\left(1+\frac{\alpha_{n-1}}{\xi}\right)<x^n\prod_0^\infty\left(1+\frac{\alpha_\nu}{\xi}\right).\]
Weil aber die Summe \(\sum\alpha_\nu\) convergent ist, so convergirt auch das Product
\[\prod\left(1+\frac{\alpha_\nu}{\xi}\right)\]
gegen einen endlichen von Null verschiedenen Werth \(g\), und mithin ist für alle Werthe von \(n\)\FA{q-F01-1-1}
\[P_nx<gx^n.\tag{1.}\]
In dieser Ungleichheit hat \(g\) für alle Punkte \(x\) eines um den Nullpunkt beschriebenen Kreises denselben Werth.

Unter den Grössen \(a_0\), \(a_1\), \(\ldots\) kann es, weil ihre Summe convergent ist, nur eine endliche Anzahl geben, deren absolute Beträge gleich \(\xi\) sind, falls es überhaupt solche giebt. Sei \(a_\lambda\) eine beliebige, deren absoluter Werth gleich \(\xi\), \(a_\mu\) irgend eine, deren absoluter Werth von \(\xi\) verschieden ist. Dann wird auf demselben Wege wie eben nachgewiesen, dass, wenn der von Null verschiedene endliche absolute Betrag des Ausdrucks
\[\prod\left(1-\frac{a_\lambda}{x}\right)\prod\left(1-\frac{\alpha_\mu}{\xi}\right)\] \NFolio{F01}{3}mit \(h\) bezeichnet wird, für alle Werthe von \(n\)\FA{q-F01-1-2}
\[P_nx>hx^n\tag{2.}\]
ist. Falls \(\xi\) von \(\alpha_0\), \(\alpha_1\), \(\ldots\) verschieden, ist \(h\) in dieser Ungleichheit für alle dem absoluten Betrage nach gleichen Werthe von \(x\) dieselbe Grösse.

In einem von \(0\), \(a_0\), \(a_1\), \(\ldots\) verschiedenen Punkte \(x\) liegt also für jeden Werth von \(n\) der Quotient \(\frac{P_nx}{x^n}\) zwischen zwei bestimmten Grenzen, deren untere nicht Null, und deren obere nicht unendlich ist. Daher nenne ich die beiden Functionensysteme
\[P_0x,\quad P_1x,\ldots\quad\text{und}\quad x^0,\quad x^1,\ldots\]
für diesen Werth von \(x\) \emph{äquivalent} und drücke ihre \emph{Aequivalenz} aus durch die Formel\FA{q-F01-1-3}
\[P_nx\sim x^n,\tag{3.}\]
welche gültig ist, so lange \(P_nx\) und \(x^n\) von Null verschieden sind. Die Aequivalenz \Go{de-q-F01-1-3}{(3.)} ersetzt die beiden Ungleichheiten \Go{de-q-F01-1-1}{(1.)} und \Go{de-q-F01-1-2}{(2.)}.

Die Anzahl derjenigen unter den Grössen \(a_0\), \(a_1\), \(\ldots\), welche nicht kleiner sind, als eine beliebig angenommene Grösse \(\varrho\), ist endlich, etwa gleich \(m\). Hat das Product dieser \(m\) Grössen den Werth \(p\), so ist für \(n>m\) \(P_n0<\frac{p}{\sigma^m}\sigma^n\)\Sic{f001}. Wenn die Reihe \(\sum c_\nu x^\nu\) nicht absolut divergent ist, so sei \(\sigma\) grösser als Null und kleiner als der Radius ihres Convergenzkreises. Da dann alle Glieder der convergenten Reihe \(\sum c_\nu\sigma^\nu\) kleiner sein müssen als eine gewisse Grösse \(q\), so ist \(c_n<\frac{q}{\sigma^n}\). Wählt man also \(\varrho<\sigma\), so ist die Reihe \(\sum_m^\infty c_\nu P_\nu0<\frac{pq}{\sigma^m}\sum_m^\infty\frac{\varrho^\nu}{\sigma^\nu}\)\Sic{f002} und mithin convergent. Hieraus und aus der Aequivalenz \Go{de-q-F01-1-3}{(3.)} folgt aber, dass für jeden von \(a_0\), \(a_1\), \(\ldots\) verschiedenen Werth von \(x\) die beiden Reihen
\[\sum c_\nu P_\nu x\quad\text{und}\quad\sum c_\nu x^\nu\]
zugleich convergiren und divergiren.

Sei \(a_m\) die letzte der Grössen \(a_0\), \(a_1\), \(\ldots\), welche einen bestimmten Werth \(a\) hat. Dann ist
\[\sum_0^\infty c_\nu P_\nu x=\sum_0^mc_\nu P_\nu x+P_{m+1}x\sum_{m+1}^\infty c_\nu\frac{P_\nu x}{P_{m+1}x}.\]
Aus dem eben bewiesenen folgt, dass die Reihe \(\sum_{m+1}^\infty c_\nu\frac{P_\nu x}{P_{m+1}x}\) für jeden von \(a_{m+1}\), \(a_{m+2}\), \(\ldots\) verschiedenen Werth von \(x\) zugleich mit \(\sum c_\nu x^\nu\) convergent und divergent ist. Liegt also \(a\) innerhalb des Convergenzkreises der Reihe \NFolio{F01}{4}\(\sum c_\nu x^\nu\), so convergirt \(\sum_{m+1}^\infty c_\nu\frac{P_\nu x}{P_{m+1}x}\) für \(x=a_m\) gegen einen endlichen Werth, und das Product von \(P_{m+1}x\) in diese Reihe ist gleich Null. Daher bricht \(\sum c_\nu P_\nu x\) für \(x=a\) ab und ist mithin convergent. Wenn aber \(a\) ausserhalb des Convergenzkreises der Reihe \(\sum c_\nu x^\nu\) liegt, so lässt sich über das Verhalten von \(\sum c_\nu P_\nu x\) im Punkte \(a\) nichts allgemeines angeben\Fn{Vergl. \emph{Gauss} Werke, Band III, pag. 143.}. Aus allen diesen Erörterungen ergiebt sich der Satz: \emph{Der Convergenzbereich der Reihe \(\sum c_\nu P_\nu x\) ist, wenn \(\sum a_\nu\) convergent ist, ein Kreis um den Nullpunkt, dessen Radius dem des Convergenzkreises der Reihe \(\sum c_\nu x^\nu\) gleich ist.}

\Head{\SecMark{F01-s2}{§ 2}§. 2.}
Seien \(\xi\), \(\alpha_0\), \(\alpha_1\), \(\ldots\), \(\gamma_0\), \(\gamma_1\), \(\ldots\) die absoluten Beträge von \(x\), \(a_0\), \(a_1\), \(\ldots\), \(c_0\), \(c_1\), \(\ldots\), und sei
\[Q_n\xi=(\xi+\alpha_0)(\xi+\alpha_1)\ldots(\xi+\alpha_{n-1}).\]
Wenn für einen bestimmten Werth \(a\) von \(x\), dessen absoluter Werth \(\alpha\) ist, die Reihe \(\sum c_\nu P_\nu x\) convergirt, so gilt dasselbe von \(\sum c_\nu x^\nu\) und \(\sum\gamma_\nu\xi^\nu\), also auch von \(\sum\gamma_\nu Q_\nu\xi\). Daher liegen alle Glieder der Reihe \(\sum\gamma_\nu Q_\nu\alpha\) unterhalb einer bestimmten Grenze \(g\), oder es ist
\[\gamma_\nu<\frac{g}{Q_\nu\alpha}.\]
Mithin ist
\[\sum_n^\infty c_\nu P_\nu x<\sum_n^\infty\gamma_\nu Q_\nu\xi<g\sum_n^\infty\frac{Q_\nu\xi}{Q_\nu\alpha}.\]
Sind \(p\), \(q\), \(r\) drei positive Grössen und ist \(p>q\), so ist auch
\[\frac{p}{q}>\frac{p+r}{q+r}.\]
Wenn also \(\xi<\alpha\) ist\Rem{1}, so ist
\[\frac{Q_\nu\xi}{Q_\nu\alpha}<\left(\frac{\xi}{\alpha}\right)^\nu,\]
und daher
\[\sum_n^\infty c_\nu P_\nu x<g\sum_n^\infty\left(\frac{\xi}{\alpha}\right)^\nu=\frac{g\alpha}{\alpha-\xi}\left(\frac{\xi}{\alpha}\right)^n.\]
Ist nun \(\alpha'<\alpha\), so lässt sich eine bestimmte Zahl \(n\) von der Beschaffenheit angeben, dass dieser Ausdruck für \emph{alle} Werthe von \(\xi\), welche nicht grösser als \(\alpha'\) sind, kleiner ist als eine beliebig angenommene Grösse \(\varepsilon\). Daraus fliesst der Satz: \emph{Innerhalb eines um den Nullpunkt beschriebenen Kreises, dessen Radius} \NFolio{F01}{5}\emph{kleiner ist als der Convergenzradius der Reihe \(\sum c_\nu P_\nu x\) ist dieselbe in gleichem Grade convergent.} Nach bekannten Sätzen der Functionentheorie ergeben sich hieraus die wichtigen Folgerungen: 1) Die Reihe \(\sum c_\nu P_\nu x\) stellt innerhalb ihres Convergenzbezirkes eine stetige Function dar, welche sich, wenn \(a\) ein bestimmter Punkt im Innern dieses Bereiches ist, in eine nach ganzen positiven Potenzen von \(x-a\) fortschreitende convergente Reihe entwickeln lässt, also den Charakter einer ganzen Function hat. 2) Die Reihe kann differentiirt und integrirt werden, und zwar dadurch, dass die betreffenden Operationen an den einzelnen Gliedern ausgeführt werden.

Wenn \(y\) einen von \(0\), \(a_0\), \(a_1\), \(\ldots\) verschiedenen Werth hat, so folgt aus der Aequivalenz \Go{de-q-F01-1-3}{(3.)} in \Go{de-F01-s1}{§. 1}, dass die beiden Reihen
\[\sum\frac{c_\nu}{y^{\nu+1}}\quad\text{und}\quad\sum\frac{c_\nu}{P_{\nu+1}y}\]
zugleich convergiren und divergiren. Haben aber \(k\) von den Grössen \(a_0\), \(a_1\), \(\ldots\) den Werth \(a\), der im Convergenzbereiche der Reihe \(\sum\frac{c_\nu}{y^{\nu+1}}\) liegt, so ergiebt sich, wie eben, dass \(\sum\frac{c_\nu(y-a)^k}{P_{\nu+1}y}\) in der Umgebung von \(a\) endlich und stetig ist. Daher kann die Reihe in denjenigen unter den Punkten \(a_0\), \(a_1\), \(\ldots\), welche innerhalb ihres Convergenzbereiches liegen, falls sie nicht endlich bleibt, nur so unendlich werden, wie eine rationale Function, und muss, weil die durch sie dargestellte Function eine analytische ist, die keine hebbaren Unstetigkeiten bietet, gegen den wahren Werth dieser Function convergiren.

\Head{\SecMark{F01-s3}{§ 3}§. 3.}
Ich nehme an, dass die Function \(fy\) ausserhalb des mit dem Radius \(\varrho\) um den Nullpunkt beschriebenen Kreises, den ich mit \(C\varrho\) bezeichnen will, den Charakter einer rationalen Function habe, beständig endlich sei und im unendlichen verschwinde. Wenn dann \(y\) ausserhalb \(C\varrho\) liegt und von \(a_0\), \(a_1\), \(\ldots\) verschieden ist, \(x\) den sich im positiven Sinne um den Nullpunkt windenden Kreis \(C\varrho'\) \((\varrho<\varrho'<y)\) durchläuft, so gilt die \emph{Cauchy}sche Gleichung
\[fy=\frac{1}{2\pi i}\int\frac{fx\,dx}{y-x}.\]
Daher folgt aus der in \Go{de-F01-s1}{§. 1} entwickelten Identität\FA{q-F01-3-1}
\[\frac{1}{y-x}=\sum_0^{n-1}\frac{P_\nu x}{P_{\nu+1}y}+\frac{1}{y-x}\frac{P_nx}{P_ny}\tag{1.}\] \NFolio{F01}{6}die Gleichung
\[fy=\sum_0^{n-1}\frac{c_\nu}{P_{\nu+1}y}+\frac{1}{2\pi i}\int\frac{fx\,dx}{y-x}\frac{P_nx}{P_ny},\]
wenn gesetzt wird
\[c_\nu=\frac{1}{2\pi i}\int fxP_\nu x\,dx.\]
Sind \(\xi\), \(\eta\), \(\alpha_0\), \(\alpha_1\), \(\ldots\) die absoluten Beträge von \(x\), \(y\), \(a_0\), \(a_1\), \(\ldots\), und ist \(0<\varepsilon<\frac{\eta-\xi}{2}\), so müssen von einem bestimmten Index \(m\) an die Grössen \(\alpha_m\), \(\alpha_{m+1}\), \(\ldots\) alle kleiner sein als \(\varepsilon\). Daher ist für \(n>m\)
\[\frac{(x-a_m)(x-a_{m+1})\ldots(x-a_n)}{(y-a_m)(y-a_{m+1})\ldots(y-a_n)}<\frac{(\xi+\alpha_m)(\xi+\alpha_{m+1})\ldots(\xi+\alpha_n)}{(\eta-\alpha_m)(\eta-\alpha_{m+1})\ldots(\eta-\alpha_n)}<\left(\frac{\xi+\varepsilon}{\eta-\varepsilon}\right)^{n-m},\]
welcher Ausdruck, weil \(\xi+\varepsilon<\eta-\varepsilon\) ist, bei wachsendem \(n\) unendlich klein wird. Daher nähert sich der Quotient \(\frac{P_nx}{P_ny}\), wie auch aus den Betrachtungen des \Go{de-F01-s1}{§. 1} folgt, der Grenze Null, und zwar für alle Punkte \(x\) des Kreises \(C\varrho'\) in gleichem Maasse. Mithin sinkt auch der Rest
\[\frac{1}{2\pi i}\int\frac{fx\,dx}{y-x}\frac{P_nx}{P_ny}\]
bei wachsendem \(n\) unter jeden angebbaren Werth herab, und es ist
\[fy=\sum_0^\infty\frac{c_\nu}{P_{\nu+1}y}.\]

Wenn sich eine Function auf zwei verschiedene Weisen durch eine derartige Reihe darstellen liesse, so würde sich durch Subtraction der beiden Darstellungen eine Entwicklung der Null ergeben, \(\sum\frac{c_\nu}{P_{\nu+1}y}=0\), welche ausserhalb des grösseren der Convergenzkreise der beiden gleichwerthigen Reihen convergirte. Multiplicirt man mit \(y\) (oder \(y-a_0\)), und lässt man, was die Convergenz der Reihe erlaubt, \(y\) über alle Grenzen wachsen, so sieht man, dass \(c_0\) kleiner als jede beliebige Grösse, also gleich Null ist. Ebenso zeigt man, dass \(c_1\), \(c_2\), \(\ldots\) sämmtlich verschwinden. Daher lässt sich \(fy\) nur auf eine einzige Weise nach diesen Functionen entwickeln.

Wenn ferner die Reihe \(\sum\frac{c_\nu}{P_{\nu+1}y}\) ausserhalb der Curve \(C\varrho\) convergirt, ausserhalb deren von den Punkten \(a_0\), \(a_1\), \(\ldots\) gelegen sind \(a_\alpha\), \(a_\beta\), \(\ldots\), so stellt sie eine Function dar, die den Charakter einer rationalen hat und ausserhalb \(C\varrho\) nur in den Punkten \(a_\alpha\), \(a_\beta\), \(\ldots\) von einer gewissen Ordnung unendlich gross werden kann. Verliert also \(fy\) auf der Curve \(C\varrho\) den Charakter \NFolio{F01}{7}einer rationalen Function, oder wird es in einem Punkte \(a\), der unter \(a_\alpha\), \(a_\beta\), \(\ldots\) weniger als \(k\)mal vorkommt, von der \(k\)\textsuperscript{ten} Ordnung unendlich, so kann die Convergenz der Reihe \(\sum\frac{c_\nu}{P_{\nu+1}y}\) nicht über \(C\varrho\) hinausreichen. Denn sonst würde die analytische Function \(\sum\frac{c_\nu}{P_{\nu+1}y}\) nicht innerhalb des ganzen Convergenzbereiches dieser Reihe, sondern nur ausserhalb \(C\varrho\) mit der analytischen Function \(fy\) übereinstimmen, während doch eine in einem Theile der Ebene analytisch definirte Function darüber hinaus nur auf eine einzige Weise stetig und eindeutig fortgesetzt werden kann. Findet sich aber \(a\) unter \(a_0\), \(a_1\), \(\ldots\) nicht weniger als \(k\)mal, so muss die Reihe auch wirklich über \(C\varrho\) hinaus convergiren, vorausgesetzt, dass auf dieser Curve keine andern Punkte liegen, die eine weitere Convergenz verhindern. Denn es lässt sich alsdann \(fy\) auf die Form bringen
\[fy=\frac{g_0}{(y-a)^k}+\frac{g_1}{(y-a)^{k-1}}+\cdots+\frac{g_{k-1}}{y-a}+gy.\]
Da \(gy\) für \(y=a\) nicht mehr unendlich wird, so convergirt die Reihe für \(gy\) über \(C\varrho\) hinaus. Die Reihe aber, in welche sich \(\frac{1}{(y-a)^\varkappa}\) \((\varkappa=1,\penalty300 2,\penalty300 \ldots k)\) entwickeln lässt, besteht nur aus einer endlichen Gliederzahl. Denn ist \(a_{n-1}\) die \(\varkappa\)\textsuperscript{te} der Grössen \(a_0\), \(a_1\), \(\ldots\), welche gleich \(a\) ist, so erhält man, indem man die Gleichung \Go{de-q-F01-3-1}{(1.)} \(\varkappa-1\) mal nach \(x\) differentiirt und dann \(x=a\) setzt,
\[\frac{1}{(y-a)^\varkappa}=\frac{1}{1\ldotp2\ldots\varkappa-1}\sum_{\varkappa-1}^{n-1}\frac{P_\nu^{(\varkappa-1)}a}{P_{\nu+1}y}.\tag{2.}\]

Nach diesen Erörterungen lässt sich, wenn \(fy\) hinreichend bekannt ist, der wahre Convergenzbezirk der Reihe \(\sum\frac{c_\nu}{P_{\nu+1}y}\) leicht vor der Ausführung der Entwicklung angeben.

\Head{\SecMark{F01-s4}{§ 4}§. 4.}
Wenn die Function \(fx\) innerhalb des Kreises \(C\varrho\) und nicht darüber hinaus den Charakter einer ganzen Function hat, \(x\) in diesem Bereiche liegt, \(y\) die sich im positiven Sinne um den Nullpunkt windende Linie \(C\varrho'\) \((\varrho>\varrho'>x)\) durchläuft, und keiner der Punkte \(a_0\), \(a_1\), \(\ldots\) auf \(C\varrho'\) oder zwischen \(C\varrho\) und \(C\varrho'\) liegt, so folgt aus dem \emph{Cauchy}schen Satze
\[fx=\frac{1}{2\pi i}\int\frac{fy\,dy}{y-x}\] \NFolio{F01}{8}und aus der Formel \Go{de-q-F01-3-1}{(1.)} in \Go{de-F01-s3}{§. 3} die Gleichung
\[fx=\sum_0^{n-1}c_\nu P_\nu x+\frac{1}{2\pi i}\int\frac{fy\,dy}{y-x}\frac{P_nx}{P_ny},\]
wenn
\[c_\nu=\frac{1}{2\pi i}\int\frac{fy\,dy}{P_{\nu+1}y}\]
gesetzt wird, und daraus wie in \Go{de-F01-s3}{§. 3}
\[fx=\sum_0^\infty c_\nu P_\nu x.\]
Diese Reihe convergirt innerhalb der Curve \(C\varrho\) und divergirt, was durch eine ähnliche Betrachtung wie in \Go{de-F01-s3}{§. 3} gezeigt wird, ausserhalb derselben.

Sei nicht nur \(\varrho>\varrho'>x\), sondern auch \(\varrho>\varrho''>x\), und seien, was bei hinreichend kleinen Werthen von \(x\) stets möglich ist, \(\varrho'\) und \(\varrho''\) so gewählt, dass in dem ringförmigen, von den Kreisen \(C\varrho'\) und \(C\varrho''\) eingeschlossenen Theile der Ebene einige der Punkte \(a_0\), \(a_1\), \(\ldots\) liegen. Endlich habe das Integral
\[\frac{1}{2\pi i}\int\frac{fy\,dy}{P_{\nu+1}y}\]
über \(C\varrho'\) ausgedehnt den Werth \(c'_\nu\), über \(C\varrho''\) genommen den Werth \(c''_\nu\). Dann sind \(c'_\nu\) und \(c''_\nu\) im allgemeinen von einander verschieden, und es ergiebt sich aus den beiden Gleichungen
\[fx=\sum c'_\nu P_\nu x\quad\text{und}\quad fx=\sum c''_\nu P_\nu x,\]
wenn \(c'_\nu-c''_\nu=c_\nu\) gesetzt wird,
\[\sum c_\nu P_\nu x=0.\]
Da aus dieser Formel ersichtlich ist, dass sich jede Function auf mehrere verschiedene Weisen entwickeln lässt, so entsteht die Aufgabe, die \emph{sämmtlichen} Darstellungen einer und derselben Function zu finden, welche offenbar gelöst ist, wenn alle Entwicklungen der Null angegeben sind. Wenn mehrere \emph{Nullentwicklungen} gefunden sind, so ergiebt sich eine neue dadurch, dass jene mit willkürlichen Constanten multiplicirt und zu einander addirt werden. Die so erhaltene heisst \emph{abhängig} von denen, aus welchen sie auf die angegebene Weise zusammengesetzt ist. Von einander \emph{unabhängig} heissen dagegen die Nullentwicklungen \(S\), \(S'\), \(\ldots\), wenn die Constanten \(h\), \(h'\), \(\ldots\) nicht so bestimmt werden können, dass in der Reihe \(hS+h'S'+\ldots\) alle Coefficienten verschwinden. Durch diese Bemerkung wird die vorgelegte Aufgabe in das elegantere Problem transformirt, \emph{ein vollständiges System von einander unabhängiger Nullentwicklungen aufzustellen.}

\NFolio{F01}{9}Ich werde zeigen, dass die Anzahl der von einander unabhängigen Nullentwicklungen, auf welche sich die sämmtlichen innerhalb eines bestimmten endlichen Kreises und darüber hinaus convergirenden zurückführen lassen, eine endliche ist. Unter dieser Voraussetzung lässt sich dass\Sic{f003} eben genannte Problem noch genauer fassen. Sind überhaupt \(S_1\), \(S_2\), \(\ldots\) \(S_n\) mehrere innerhalb der Bereiche \(C_1\), \(C_2\), \(\ldots\) \(C_n\) unbedingt convergirende Reihen, sind keine zwei dieser Bezirke einander gleich, und sind sie so beschaffen, dass jeder vorhergehende den folgenden vollständig einschliesst, so convergirt die Reihe \(S=h_1S_1+h_2S_2+\cdots+h_nS_n\), falls \(h_n\) von Null verschieden ist, innerhalb \(C_n\) und nicht weiter, weil sonst auch \(S-h_1S_1-\cdots-h_{n-1}S_{n-1}=h_nS_n\) über \(C_n\) hinaus convergiren würde. Decken sich aber die Convergenzbezirke der Reihen \(S_1\) und \(S_2\), so kann der Convergenzbereich von \(h_1S_1+h_2S_2\) weiter sein. --- Betrachtet man also die sämmtlichen Kreise \(C\varrho\), welche als Convergenzgrenzen von Nullentwicklungen erscheinen, und ordnet man jedem dieser Kreise eine der Nullentwicklungen zu, welche bis zu ihm und nicht über ihn hinaus convergiren, so sind diese sämmtlich von einander unabhängig. Daher ist die Anzahl der Convergenzgrenzen aller Nullentwicklungen, welche innerhalb eines bestimmten Bereiches \(C\varrho\) und darüber hinaus convergiren, nicht grösser, als die Anzahl der von einander unabhängigen Nullentwicklungen, durch welche sich jene sämmtlich linear ausdrücken lassen; mithin ist die Anzahl der Convergenzkreise von Nullentwicklungen, welche grösser sind als ein bestimmter Kreis \(C\varrho\), ebenfalls eine endliche. Seien \(C_1\), \(C_2\), \(\ldots\) die Kreise, welche überhaupt als Convergenzgrenzen von Nullentwicklungen auftreten, und sei \(C_1>C_2>\ldots\). Betrachtet man zuerst nur die Nullentwicklungen, die innerhalb \(C_1\) convergiren, so lassen sie sich auf eine endliche Anzahl von einander unabhängiger \(S_1\), \(S'_1\), \(\ldots\) zurückführen. Fasst man dann alle Nullentwicklungen in's Auge, welche innerhalb \(C_2\) oder weiter convergiren, so lassen sie sich linear ausdrücken durch \(S_1\), \(S'_1\), \(\ldots\) und einige neue \(S_2\), \(S'_2\), \(\ldots\), von denen keine von den übrigen und \(S_1\), \(S'_1\), \(\ldots\) abhängt. Fährt man so fort, so erhält man ein vollständiges System von einander unabhängiger Nullentwicklungen, das ich ein \emph{Fundamentalsystem} nennen will, und das sich durch folgende charakteristische Eigenschaften auszeichnet:

1. Jede aus den Reihen eines Fundamentalsystems zusammengesetzte Nullentwicklung convergirt innerhalb des Bereiches, innerhalb dessen die zu ihrer Darstellung gebrauchten Reihen des Fundamentalsystems sämmtlich convergiren \emph{und nicht weiter.}

\NFolio{F01}{10}2. Zur Darstellung einer gegebenen Nullentwicklung kommen nur die Reihen eines Fundamentalsystems zur Verwendung, welche innerhalb desselben Bereiches wie die gegebene oder weiter convergiren.

3. Die Anzahl der willkürlichen Constanten, welche eine innerhalb eines gegebenen Bereiches convergirende Nullentwicklung enthalten kann, ist gleich der Anzahl der Reihen eines Fundamentalsystems, welche innerhalb dieses Bereiches oder darüber hinaus convergiren.

Wenn umgekehrt ein System von einander unabhängiger Nullentwicklungen die in einem dieser drei Sätze ausgesprochene Eigenschaft besitzt, so ist es ein Fundamentalsystem.

Nach diesen Erörterungen kehre ich noch einmal zum ursprünglichen Problem zurück, die sämmtlichen Entwicklungen einer gegebenen Function \(fx\) zu finden, die den im Anfang dieses §. angegebenen Bedingungen genügt. Keine dieser unendlich vielen Darstellungen kann über \(C\varrho\) hinaus convergiren, weil sonst \(fx\) auch auf der Linie \(C\varrho\) stets den Charakter einer ganzen Function haben müsste. Ist \(S\) die ganz bestimmte oben angegebene Reihe für \(fx\), und sind \(S_1\), \(S'_1\), \(\ldots\), \(S_2\), \(S'_2\), \(\ldots\), \(\ldots\) die innerhalb \(C_1\), \(C_2\), \(\ldots\) convergirenden Nullentwicklungen eines Fundamentalsystems, so ist jede andere Darstellung der Function von der Form \(S+h_1S_1+h'_1S'_1+\cdots+h_nS_n+h'_nS'_n+\cdots=S'\). Wenn die Constanten \(h\), \(h'\), \(\ldots\), deren Index gleich \(n\) ist, nicht alle gleich Null sind, die aber, deren Index grösser als \(n\) ist, sämmtlich verschwinden, so convergirt diese Reihe, falls \(C_n\geq C\varrho\) ist, innerhalb \(C\varrho\) und nicht weiter; ist aber \(C_n<C\varrho\), so convergirt sie nur innerhalb \(C_n\). Denn wäre \(S'\) weiter convergent, so wäre es auch \(S'-h_1S_1-h'_1S'_1-\cdots-h_{n-1}S_{n-1}-h'_{n-1}S'_{n-1}-\cdots=h_nS_n+h'_nS'_n+\cdots\), was zwar bei einem beliebigen System von einander unabhängiger Nullentwicklungen möglich ist, nicht aber bei einem Fundamentalsystem. Daraus ergiebt sich der Satz: \emph{Die sämmtlichen Darstellungen einer gegebenen Function convergiren entweder innerhalb des Kreises, über den hinaus sie nicht mehr überall den Charakter einer ganzen Function hat oder innerhalb eines Convergenzbereiches einer Reihe eines Fundamentalsystems von einander unabhängiger Nullentwicklungen, der kleiner ist als jener Kreis.}

Ich gehe jetzt an die Lösung des entwickelten Problems.

\Head{\SecMark{F01-s5}{§ 5}§. 5.}
Wenn die Nullentwicklung \(\sum c_\nu P_\nu x\) zur Grenze ihres Convergenzbereiches den Kreis \(C\varrho\) hat, so können die Punkte \(a_0\), \(a_1\), \(\ldots\) nicht sämmtlich \NFolio{F01}{11}innerhalb dieser Curve liegen; denn sonst fände man, indem man nach einander \(x=a_0\), \(a_1\), \(\ldots\) setzte, \(c_0=0\), \(c_1=0\), \(\ldots\). Es kann auch nur eine endliche Anzahl derselben nicht innerhalb jener Linie liegen; denn sonst wäre die Reihe \(\sum a_\nu\) nicht convergent. Sei also \(a_n\) unter den nicht im Innern liegenden der, dessen Index am grössten ist. Setzt man
\[Rx=-\sum_0^nc_\nu\frac{P_\nu x}{P_{n+1}x},\quad Q_\nu x=\frac{P_{n+\nu}x}{P_{n+1}x},\]
so gelten von dem Systeme der Functionen \(Q_1x\), \(Q_2x\), \(\ldots\) dieselben Sätze, wie von dem der Functionen \(P_0x\), \(P_1x\), \(\ldots\), und es ist
\[Rx=\sum_1^\infty c_{n+\nu}Q_\nu x,\]
welche Reihe nur convergirt, so lange sich \(x\) innerhalb \(C\varrho\) bewegt. In denen der Punkte \(a_0\), \(a_1\), \(\ldots\) \(a_n\), welche etwa im Innern von \(C\varrho\) liegen, hat \(Rx\) einen endlichen Werth, weil sonst der Convergenzbereich der Reihe \(\sum_1^\infty c_{n+\nu}Q_\nu x\) enger sein müsste. Wenn nun keiner der Punkte \(a_0\), \(a_1\), \(\ldots\) \(a_n\) auf der Linie \(C\varrho\) läge, und wenn dann \(a_\alpha\) einer der ausserhalb befindlichen wäre, dessen absoluter Betrag \(\varrho'\) ein Minimum, so liesse sich eine Darstellung \(Rx=\sum_1^\infty c'_{n+\nu}Q_\nu x\) finden, die innerhalb \(C\varrho'\) convergirte, und weil \(\varrho'>\varrho\) wäre, würden die Differenzen \(c_{n+\nu}-c'_{n+\nu}\) nicht sämmtlich verschwinden. Mithin würde die Nullentwicklung \(\sum_1^\infty(c_{n+\nu}-c'_{n+\nu})Q_\nu x\) zur Grenze ihres Convergenzbereiches die Curve \(C\varrho\) haben, innerhalb deren \(a_{n+1}\), \(a_{n+2}\), \(\ldots\) sämmtlich liegen; was aus dem oben angeführten Grunde unmöglich ist. Daraus folgt: \emph{Nur solche Kreise können Convergenzbereiche von Nullentwicklungen begrenzen, welche durch einen der Punkte \(a_0\), \(a_1\), \(\ldots\) hindurchgehen.}

Nach \Go{de-F01-s4}{§. 4} kann \(\frac{1}{a_n-x}\) in eine Reihe von der Form \(\sum_1^\infty c_{n\,n+\nu}Q_\nu x\) entwickelt werden, welche im Innern des durch den Punkt \(a_n\) gehenden Kreises convergirt. Daraus ergiebt sich durch Multiplication mit \(P_{n+1}x\) die in demselben Bereiche convergirende Nullentwicklung
\[S_n\equiv\sum_n^\infty c_{n\,\nu}P_\nu x,\]
in der \(c_{n\,n}=1\) ist, und die ich \emph{zu \(a_n\) gehörig} nennen will. Verschwinden alle Coefficienten der Reihe \(h_0S_0+h_1S_1+\cdots\), so ist \(h_0\) als der von \(P_0x\) gleich \(0\), \(h_1\) in Folge dessen als der von \(P_1x\) gleich \(0\) u. s. w., und daher sind die Nullentwicklungen \(S_0\), \(S_1\), \(\ldots\) von einander unabhängig.

Sei ferner \(Sx\equiv\sum c_\nu P_\nu x\) irgend eine Nullentwicklung, welche innerhalb eines gewissen Kreises \(C\varrho\) convergirt, seien \(a_\alpha\), \(a_\beta\), \(\ldots\) die nicht im Innern dieser Curve gelegenen unter den Punkten \(a_0\), \(a_1\), \(\ldots\), deren Anzahl eine \NFolio{F01}{12}endliche ist, und \(a_\lambda\), \(a_\mu\), \(\ldots\) \((\lambda<\mu<\ldots)\) die übrigen im Innern von \(C\varrho\) liegenden. Es müssen dann die Gleichungen bestehen \(Sa_\lambda=0\), aus der sich ein ganz bestimmter Ausdruck für \(c_\lambda\) durch \(a_\alpha\), \(a_\beta\)\Sic{f004}, \(\ldots\) ergiebt, sodann, wenn \(a_\mu\) von \(a_\lambda\) verschieden, \(Sa_\mu=0\), wenn aber \(a_\mu=a_\lambda\), \(S'a_\mu=0\), aus der \(c_\mu\) durch dieselben Grössen ausgedrückt gefunden wird u. s. w. Daher müssen in zwei innerhalb \(C\varrho\) convergirenden Nullentwicklungen, in welchen die Coefficienten von \(P_\alpha x\), \(P_\beta x\), \(\ldots\) einander gleich sind, auch alle übrigen gleichstelligen Coefficienten übereinstimmen. Nun können aber durch lineare Gleichungen, die eine successive Auflösung gestatten (und deren Determinante gleich 1 ist) die Constanten \(h_\alpha\), \(h_\beta\), \(\ldots\) so bestimmt werden, dass in der innerhalb \(C\varrho\) convergirenden Reihe \(h_\alpha S_\alpha+h_\beta S_\beta+\cdots\) die Coefficienten von \(P_\alpha x\), \(P_\beta x\), \(\ldots\) beliebig gegebene Werthe \(c_\alpha\), \(c_\beta\), \(\ldots\) annehmen. Dann stimmen aber alle gleichnamigen Coefficienten der Reihen \(S\) und \(h_\alpha S_\alpha+h_\beta S_\beta+\cdots\) überein. Daher ist das System der von einander unabhängigen Nullentwicklungen \(S_0\), \(S_1\), \(\ldots\) vollständig, und weil zum Ausdruck von \(S\) nur diejenigen unter den Reihen \(S_0\), \(S_1\), \(\ldots\) gebraucht werden, welche innerhalb \(C\varrho\) oder darüber hinaus convergiren, ein Fundamentalsystem.

Auf die Behandlung der Reihen von der Form
\[\sum_0^\infty c_\nu P_\nu x+\frac{c'_\nu}{P_{\nu+1}x}\]
gehe ich hier nicht ein. Die in ihrer Theorie anzuwendenden Methoden werde ich später (\Go{de-F01-s10}{§. 10} und 11) erörtern.

\Head{\SecMark{F01-s6}{§ 6}§. 6.}
Den Fall, in welchem die Summe der Grössen \(a_0\), \(a_1\), \(\ldots\) convergirt, habe ich jetzt vollständig durchgeführt. Zwei andere Fälle will ich noch kurz berühren, wenngleich es mir nicht gelungen ist, sie eben so erschöpfend zu behandeln.

Wenn die Reihe \(\sum\frac{1}{a_\nu}\) unbedingt convergent ist, so werde ich der Bequemlichkeit wegen setzen
\[P_nx=\left(1-\frac{x}{a_0}\right)\left(1-\frac{x}{a_1}\right)\cdots\left(1-\frac{x}{a_{n-1}}\right).\]
Weil unter der gemachten Annahme das Product
\[Px=\prod_0^\infty\left(1-\frac{x}{a_\nu}\right)\] \NFolio{F01}{13}für endliche Werthe von \(x\) convergirt, so folgt aus der Formel
\[\frac{1}{x-y}\left(1-\frac{P_nx}{P_ny}\right)=\sum_0^{n-1}\frac{P_\nu x}{a_\nu P_{\nu+1}y}\]
die Gleichung
\[\frac{1}{x-y}\left(1-\frac{Px}{Py}\right)=\sum_0^\infty\frac{P_\nu x}{a_\nu P_{\nu+1}x}.\text{\Sic{f005}}\]
Es ist nicht ein Mangel dieser Methode, dass man nicht zu einer Entwicklung von \(\frac{1}{y-x}\) gelangt: dieser Ausdruck lässt sich gar nicht in eine nach solchen Functionen fortschreitende Reihe entwickeln. Denn falls \(x\) mit keinem der Punkte \(a_0\), \(a_1\), \(\ldots\) zusammenfällt, so ist bei Anwendung der Bezeichnungen des \Go{de-F01-s1}{§. 1} für alle Werthe von \(n\)
\[P_nx<\prod_0^\infty\left(1+\frac{\xi}{\alpha_\nu}\right)\quad\text{und}\quad>\prod\left(1-\frac{x}{a_\lambda}\right)\left(1-\frac{\xi}{\alpha_\mu}\right),\]
und mithin sind die beiden Reihen
\[\sum c_\nu P_\nu x\quad\text{und}\quad\sum c_\nu\]
zugleich convergent und divergent. Daher convergirt die Reihe \(\sum c_\nu P_\nu x\) entweder gar nicht oder überall im Endlichen. Da ferner in allen Punkten \(x\) innerhalb eines mit dem Radius \(\varrho\) um den Nullpunkt beschriebenen Kreises für alle Werthe von \(n\)
\[P_nx<\prod_0^\infty\left(1+\frac{\varrho}{\alpha_\nu}\right)\]
ist, so überzeugt man sich leicht, dass, wenn \(\sum c_\nu\) convergirt, die Reihe \(\sum c_\nu P_\nu x\) innerhalb jedes endlichen Bereiches gleichmässig convergirt. Daher muss die durch sie dargestellte Function im Endlichen überall den Charakter einer ganzen Function haben, und mithin kann \(\frac{1}{y-x}\) nicht in eine derartige Reihe entwickelt werden. Wenn \(x\) eine die Punkte \(a_0\), \(a_1\), \(\ldots\) \(a_n\) im positiven Sinne einfach umwindende geschlossene Curve durchläuft, so ist
\[\frac{1}{2\pi i}\int\frac{P_nx\,dx}{a_nP_{n+1}x}=-1,\quad\frac{1}{2\pi i}\int\frac{P_\nu x\,dx}{P_{n+1}x}=0\qquad(\nu\gtrless n).\]
Ist also
\[fx=\sum_0^\infty c_\nu P_\nu x\]
so muss, weil diese Reihe dadurch integrirt werden kann, dass die Integration an ihren einzelnen Gliedern ausgeführt wird, die Gleichung bestehen
\[c_\nu=-\frac{1}{2\pi i}\int\frac{fy\,dy}{a_\nu P_{\nu+1}y}\] \NFolio{F01}{14}und
\[\sum_0^{n-1}c_\nu P_\nu x=\frac{1}{2\pi i}\int fy\,dy\left(\frac{1}{y-x}-\frac{1}{y-x}\frac{P_nx}{P_ny}\right)\]
und mithin
\[\sum_n^\infty c_\nu P_\nu x=\frac{1}{2\pi i}\int\frac{fy\,dy}{y-x}\frac{P_nx}{P_ny}.\]
Die Function \(fx\), die im Endlichen überall den Charakter einer ganzen Function hat, kann also in eine Reihe von der Form \(\sum c_\nu P_\nu x\) entwickelt werden oder nicht, je nachdem das Integral
\[\int\frac{fy\,dy}{(y-x)P_ny},\]
in dem der Weg von \(y\) die Punkte \(a_0\), \(a_1\), \(\ldots\) \(a_{n-1}\) einschliesst, bei wachsendem \(n\) gegen Null convergirt oder nicht.

\Head{\SecMark{F01-s7}{§ 7}§. 7.}
In dem Falle, in welchem \(a_0\), \(a_1\), \(\ldots\) über alle Grenzen hinaus wachsen, ohne dass \(\sum\frac{1}{a_\nu}\) convergirt, lässt sich oft folgendes Theorem mit Vortheil anwenden, dass\Sic{f006} ich einer Vorlesung des Herrn \emph{Weierstrass} über elliptische Functionen entnehme:

\emph{„Wenn positive Zahlen \(m\) existiren, für welche \(\sum\frac{1}{a_\nu^m}\) convergirt, und unter ihnen \(n\) die kleinste ist, und wenn}
\[g(x,a)=\frac{x}{a}+\frac{x^2}{2a^2}+\cdots+\frac{x^{n-1}}{(n-1)a^{n-1}}\]
\emph{gesetzt wird, so convergirt das Product}
\[\prod\left(1-\frac{x}{a_\nu}\right)e^{g(x,a_\nu)}\]
\emph{für alle endlichen Werthe von \(x\).“}

Um dies zu beweisen, muss man zeigen, dass, wenn
\[1-\varphi_\nu x=\left(1-\frac{x}{a_\nu}\right)e^{g(x,a_\nu)}\]
ist, die Reihe \(\sum\varphi_\nu x\) convergirt. Da
\[\varphi'_\nu x=\frac{x^{n-1}}{a_\nu^n}e^{g(x,a_\nu)}\quad\text{und}\quad\varphi_\nu0=0\]
ist, so ist
\[\varphi_\nu x=\frac{1}{a_\nu^n}\int_0^xx^{n-1}e^{g(x,a_\nu)}dx\] \NFolio{F01}{15}und mithin
\[\varphi_\nu x\sim\frac{1}{a_\nu^n}.\]
Wenn also \(\sum\frac{1}{a_\nu^n}\) convergirt, so ist auch \(\sum\varphi_\nu x\) convergent.

Wird z. B.
\[P_nx=\left(1-\frac{x}{1}\right)\left(1-\frac{x}{2}\right)\cdots\left(1-\frac{x}{n}\right)\]
gesetzt, so ist
\[P_nx=\left[\left(1-\frac{x}{1}\right)e^{\frac{x}{1}}\left(1-\frac{x}{2}\right)e^{\frac{x}{2}}\ldots\left(1-\frac{x}{n}\right)e^{\frac{x}{n}}\right]e^{-x\left(1+\frac{1}{2}+\ldots+\frac{1}{n}\right)}\]
oder
\[P_nx\sim e^{-x\left(1+\frac{1}{2}+\ldots+\frac{1}{n}\right)},\]
und weil
\[1+\frac{1}{2}+\cdots+\frac{1}{n}-\operatorname{lg}n\]
für alle Werthe von \(n\) zwischen \(1\) und \(\frac{1}{2}\) liegt
\[P_nx\sim\frac{1}{n^x}.\]

Wenn daher \(x\) zur rechten von \(y\) liegt, d. h., wenn der reelle Theil von \(x-y\) positiv ist, so ist
\[\frac{1}{x-y}=\sum_0^\infty\frac{P_\nu x}{(\nu+1)P_{\nu+1}y}.\]
Es ist klar, dass jede ganze Function \(n\)\textsuperscript{ten} Grades \(gx\) in eine Reihe von der Form \(\sum_0^nc_\nu P_\nu x\) entwickelt werden kann. Wenn ferner \(hx\) in der Umgebung des Unendlichkeitspunktes den Charakter einer rationalen Function hat, so lässt es sich zerlegen in eine ganze Function \(gx\) und eine Function \(fx\), die für \(x=\infty\) verschwindet. Es liege \(x\) zur rechten aller singulären Punkte von \(fx\), von denen es durch die der Ordinatenaxe parallele Gerade \(C\) getrennt werde, und es durchlaufe \(y\) eine zur linken von \(C\) liegende geschlossene Curve, die alle singulären Punkte von \(fx\) im positiven Sinne umwinde. Dann ist
\[\begin{gathered}fx=\sum_0^{n-1}c_\nu P_\nu x+\frac{1}{2\pi i}\int\frac{fy\,dy}{x-y}\frac{P_nx}{P_ny}.\\ c_\nu=\frac{1}{2\pi i}\int\frac{fy\,dy}{(\nu+1)P_{\nu+1}y}\end{gathered}\]
und
\[fx=\sum_0^\infty c_\nu P_\nu x.\] \NFolio{F01}{16}Mithin kann jede Function, die in der Umgebung des unendlich fernen Punktes den Charakter einer rationalen hat, in eine nach den ganzen Functionen \(P_nx\) fortschreitende und zur rechten aller singulären Punkte convergirende Reihe entwickelt werden.

Zur Ermittlung der Nullentwicklungen \(\sum c_\nu P_\nu x\) genügen die im \Go{de-F01-s5}{§. 5} gegebenen Erörterungen.

\ShortRule
\Head{\SecMark{F01-s8}{§ 8}§. 8.}
Ich gehe jetzt zu einer andern Klasse von Functionensystemen über, welche bei der Kettenbruchentwicklung gegebener Functionen auftreten. Unter der Annahme, dass keine der Grössen \(a_0\), \(a_1\), \(\ldots\) verschwindet oder für endliche Werthe des Index unendlich gross wird, und dass der Kettenbruch
\[R_0x=\cfrac{1}{a_0x-\cfrac{1}{a_1x-\cfrac{1}{a_2x-\ldots}}}\]
in einem gewissen Theile der Ebene convergent ist, bezeichne ich den \(n\)\textsuperscript{ten} Näherungswerth mit \(\frac{P_nx}{Q_nx}\) und den Rest \(\frac{R_nx}{Q_nx}\), so dass die Gleichungen bestehen:
\[\begin{gathered}R_0x=\frac{P_nx}{Q_nx}+\frac{R_nx}{Q_nx}\\ \begin{array}{ll}P_{n+1}x+P_{n-1}x=a_nxP_nx\,(n=1,2,\ldots)&P_0=0,\ P_1=1,\ \ldots\\ Q_{n+1}x+Q_{n-1}x=a_nxQ_nx\,(n=0,1,\ldots)&Q_{-1}=0,\ Q_0=1,\ \ldots\\ R_{n+1}x+R_{n-1}x=a_nxR_nx\,(n=0,1,\ldots)&R_{-1}=0,\ \ldots\end{array}\end{gathered}\text{\Sic{f007}}\]

Wenn daher gesetzt wird
\[S=\sum_0^na_\nu Q_\nu xR_\nu y,\]
so ist
\[\begin{gathered}xS=\sum_0^n(a_\nu xQ_\nu x)R_\nu y=\sum_0^n(Q_{\nu+1}x+Q_{\nu-1}x)R_\nu y,\\ yS=\sum_0^nQ_\nu x(a_\nu yR_\nu y)=\sum_0^nQ_\nu x(R_{\nu+1}y+R_{\nu-1}y),\\ (y-x)S=1+Q_nxR_{n+1}y-Q_{n+1}xR_ny.\end{gathered}\]
Auf diesem höchst einfachen Wege ergiebt sich folgendes System von Formeln:\NFolio{F01}{17}
\[\begin{array}{lcrl}\sum a_\nu P_\nu xP_\nu y&=&&\frac{P_nxP_{n+1}y-P_{n+1}xP_ny}{y-x}\\ \sum a_\nu P_\nu xQ_\nu y&=&\frac{1}{y-x}+&\frac{P_nxQ_{n+1}y-P_{n+1}xQ_ny}{y-x}\\ \sum a_\nu P_\nu xR_\nu y&=&\frac{R_0y}{y-x}+&\frac{P_nxR_{n+1}y-P_{n+1}xR_ny}{y-x}\\ \sum a_\nu Q_\nu xQ_\nu y&=&&\frac{Q_nxQ_{n+1}y-Q_{n+1}xQ_ny}{y-x}\\ \sum a_\nu Q_\nu xR_\nu y&=&\frac{1}{y-x}+&\frac{Q_nxR_{n+1}y-Q_{n+1}xR_ny}{y-x}\\ \sum a_\nu R_\nu xR_\nu y&=&\frac{R_0x-R_0y}{y-x}+&\frac{R_nxR_{n+1}y-R_{n+1}xR_ny}{y-x}\\ \sum a_\nu(P_\nu x)^2&=&&P_nxP'_{n+1}x-P_{n+1}xP'_nx\\ \sum a_\nu P_\nu xQ_\nu x&=&&P_nxQ'_{n+1}x-P_{n+1}xQ'_nx\\ \sum a_\nu P_\nu xR_\nu x&=&R'_0x+&P_nxR'_{n+1}x-P_{n+1}xR'_nx\\ \sum a_\nu(Q_\nu x)^2&=&&Q_nxQ'_{n+1}x-Q_{n+1}xQ'_nx\\ \sum a_\nu Q_\nu xR_\nu x&=&&Q_nxR'_{n+1}x-Q_{n+1}xR'_nx\\ \sum a_\nu(R_\nu x)^2&=&-R'_0x+&R_nxR'_{n+1}x-R_{n+1}xR'_nx.\end{array}\]
Dieselben Formeln gelten, wenn \(P_nx\), \(Q_nx\) und \(R_nx\) sich auf den allgemeineren Kettenbruch
\[\cfrac{1}{a_0x+b_0-\cfrac{1}{a_1x+b_1-\cfrac{1}{a_2x+b_2-\cdots}}}\]
beziehen.

\(P_nx\) und \(Q_nx\) sind ganze Functionen \((n-1)\)\textsuperscript{ten} und \(n\)\textsuperscript{ten} Grades. Unter der Voraussetzung, dass sich \(R_0x\) in eine nach absteigenden Potenzen von \(x\) fortschreitende, in der Umgebung des Punktes \(x=\infty\) convergente Reihe entwickeln lässt, deren Anfangsglied dann \(\frac{1}{a_0x}\) ist, kann \(R_nx\) vermöge der Gleichung
\[R_nx=R_0xQ_nx-P_nx\]
ebenfalls nach absteigenden Potenzen von \(x\) in eine Reihe entwickelt werden, welche mit der \(-(n+1)\)\textsuperscript{ten} Potenz anfängt und für endliche Werthe des Index wenigstens denselben Convergenzbereich hat wie die Reihe für \(R_0x\).

\Head{\SecMark{F01-s9}{§ 9}§. 9.}
Ich will nun untersuchen, welche Schlüsse sich aus den gefundenen Formeln ziehen lassen, wenn\NFolio{F01}{18}
\[R_0x=\frac{F(\alpha,\beta+1,\gamma+1,x^{-2})}{xF(\alpha,\beta,\gamma,x^{-2})}\]
gesetzt wird. In dieser Gleichung bezeichnet \(F(\alpha,\penalty300 \beta,\penalty300 \gamma,\penalty300 x)\) wie gewöhnlich die hypergeometrische Function, welche innerhalb des mit dem Radius 1 um den Nullpunkt beschriebenen Kreises durch die Potenzreihe
\[1+\frac{\alpha\beta}{\gamma}x+\frac{\alpha(\alpha+1)\beta(\beta+1)}{\gamma(\gamma+1)}\frac{x^2}{1\ldotp2}+\cdots\]
definirt ist. \(R_0x\) aber bedeutet hier und im Folgenden nur den Zweig der Function \(\frac{F(\alpha,\beta+1,\gamma+1,x^{-2})}{xF(\alpha,\beta,\gamma,x^{-2})}\), welcher durch den Kettenbruch dargestellt wird, also in der ganzen Ebene mit Ausnahme der die Punkte \(+1\) und \(-1\) verbindenden Geraden, die ich die Strecke \(C1\) nennen will, den Charakter einer rationalen Function hat und im Unendlichen verschwindet. Dagegen ist festzuhalten, dass auf der Linie \(C1\) sowohl \(R_0x\) als auch \(R_1x\), \(R_2x\), \(\ldots\) überhaupt nicht definirt sind.

In diesem Beispiele ist \(a_0=1\) und
\[\begin{aligned}a_{2n-1}&=\frac{(\beta+1)\ldots(\beta+n-1)(\gamma-\alpha+1)\ldots(\gamma-\alpha+n-1)}{\alpha\ldots(\alpha+n-1)(\gamma-\beta)\ldots(\gamma-\beta+n-1)}\gamma(\gamma+2n-1),\\ a_{2n}&=\frac{\alpha\ldots(\alpha+n-1)(\gamma-\beta)\ldots(\gamma-\beta+n-1)}{(\beta+1)\ldots(\beta+n)(\gamma-\alpha+1)\ldots(\gamma-\alpha+n)}\frac{\gamma+2n}{\gamma}.\end{aligned}\]
Ich nehme an, dass \(\alpha\), \(\gamma\), \(\gamma-\beta\) nicht verschwinden, und dass \(\alpha\), \(\beta\), \(\gamma\), \(\gamma-\alpha\), \(\gamma-\beta\) keine negative ganze Zahlen sind. Nach \Go{de-F01-s7}{§. 7} ist
\[(x+1)(x+2)\ldots(x+n)\sim1\ldotp2\ldots n\ldotp n^x\]
und daher, weil \((n-1)^x\sim n^x\) ist,
\[a_{2n-1}\sim\frac{1\ldotp2\ldots n-1\ldotp n^\beta\ldotp1\ldotp2\ldots n-1\ldotp n^{\gamma-\alpha}}{1\ldotp2\ldots n-1\ldotp n^\alpha\ldotp1\ldotp2\ldots n-1\ldotp n^{\gamma-\beta}}\cdot n=n^{-2\alpha+2\beta+1}.\]
Auf diesem Wege ergiebt sich, wenn
\[N=n^{\alpha-\beta-\frac{1}{2}}\quad\text{oder}\quad=n^{-\alpha+\beta+\frac{1}{2}}\]
gesetzt wird, je nachdem \(n\) ungerade oder gerade ist, die Aequivalenz
\[a_n\sim N^{-2}.\]

Von den Wurzeln der Gleichung \(1-2xz+z^2=0\), deren Product gleich 1 ist, werde die, welche \(>1\) ist, mit \(x+\sqrt{x^2-1}=\varphi x\) und die, welche \(<1\) ist, mit \(x-\sqrt{x^2-1}=(\varphi x)^{-1}\) bezeichnet. Aus den Untersuchungen des Herrn \emph{Thomé} über die Convergenz des Kettenbruchs \(R_0x\)\Fn{Dieses Journal, Band 66 pag. 322 und Band 67 pag. 299.} lässt sich, wenn noch
\[S_nx=\frac{R_nx}{R_0x}\] \NFolio{F01}{19}gesetzt wird, nachstehende Folgerung ziehen: Die Reihen\FA{q-F01-9-1}
\[\sum c_\nu P_\nu x\quad\text{und}\quad\sum c_\nu N(\varphi x)^\nu,\tag{1.}\]
\[\FA{q-F01-9-2}\mathopen{}\sum c_\nu Q_\nu x\quad\text{und}\quad\sum c_\nu N(\varphi x)^\nu,\tag{2.}\]
\[\FA{q-F01-9-3}\mathopen{}\sum c_\nu R_\nu x\quad\text{und}\quad\sum c_\nu N(\varphi x)^{-\nu},\tag{3.}\]
\[\FA{q-F01-9-4}\mathopen{}\sum c_\nu S_\nu x\quad\text{und}\quad\sum c_\nu N(\varphi x)^{-\nu}\tag{4.}\]
haben, falls der Radius des Convergenzkreises der Reihe \(\sum c_\nu x^\nu\) von 1 verschieden ist, dieselben Convergenzbereiche. Doch sind vom Gebiete der Grösse \(x\) in \Go{de-q-F01-9-3}{(3.)} und \Go{de-q-F01-9-4}{(4.)} die Strecke \(C1\), auf der \(R_nx\) unn\Sic{f008} \(S_nx\) keine Bedeutung haben, und ausserdem in \Go{de-q-F01-9-1}{(1.)} und \Go{de-q-F01-9-4}{(4.)} die Punkte \(u\), in denen \(R_0x\) ausserhalb \(C1\) verschwindet, und in \Go{de-q-F01-9-2}{(2.)} und \Go{de-q-F01-9-3}{(3.)} die Punkte \(v\), in denen es ausserhalb \(C1\) unendlich wird, auszuschliessen.

Aus der linearen Differentialgleichung zweiter Ordnung, der die hypergeometrische Function genügt, lässt sich schliessen, dass die Gleichung \(F(\alpha,\penalty300 \beta,\penalty300 \gamma,\penalty300 x)=0\) keine mehrfachen Wurzeln hat. Daraus und aus der Formel
\[\beta\gamma F(\alpha,\beta,\gamma,x)-\beta(\gamma-\alpha)F(\alpha,\beta+1,\gamma+1,x)=\gamma(1-x)\frac{dF(\alpha,\beta,\gamma,x)}{dx}\]
folgt, dass die beiden Gleichungen
\[F(\alpha,\beta,\gamma,x)=0\quad\text{und}\quad F(\alpha,\beta+1,\gamma+1,x)=0\]
keine Wurzel gemeinsam haben.

Ist \(u\) eine ausserhalb \(C1\) gelegene Wurzel der Gleichung
\[F(\alpha,\beta+1,\gamma+1,x^{-2})=0\]
und \(v\) eine derselben Bedingung genügende Wurzel der Gleichung
\[F(\alpha,\beta,\gamma,x^{-2})=0\FnM,\]\FnT{Herr \emph{Thomé} hat (dieses Journal, Band 67, pag. 309) gezeigt, dass wenigstens für gewisse Werthe der Elemente \(\alpha\), \(\beta\), \(\gamma\) solche Wurzeln existiren.}
so folgt aus den Formeln
\[P_nx+R_nx=R_0xQ_nx\quad\text{und}\quad\frac{P_nx}{R_0x}+S_nx=Q_nx,\]
dass
\[P_nu=-R_nu\quad\text{und}\quad Q_nv=S_nv\]
ist. Daher sind die Reihen
\[\begin{gathered}\sum c_\nu P_\nu u\quad\text{und}\quad\sum c_\nu N(\varphi u)^{-\nu},\\ \sum c_\nu Q_\nu v\quad\text{und}\quad\sum c_\nu N(\varphi v)^{-\nu}\end{gathered}\]
zugleich convergent und divergent.

Auf demselben Wege wie in \Go{de-F01-s2}{§. 2} lässt sich zeigen, dass die Reihen \NFolio{F01}{20}\Go{de-q-F01-9-1}{(1.)} \Go{de-q-F01-9-2}{(2.)} \Go{de-q-F01-9-3}{(3.)} und \Go{de-q-F01-9-4}{(4.)} für alle Punkte eines ganz innerhalb ihres Convergenzgebietes liegenden Bereichs denselben Grad der Convergenz haben, und daraus lassen sich dann dieselben Folgerungen ziehen wie in dem genannten §.

Wenn einer der Punkte \(v\) innerhalb des Convergenzbezirks der Reihe \(\sum c_\nu R_\nu x\) liegt, so bleibt die Reihe \(\sum c_\nu S_\nu x=\sum c_\nu\frac{R_\nu x}{R_0x}\) in der Umgebung von \(v\) endlich und stetig, und daher kann im Punkte \(v\) die erstere Reihe, wenn sie nicht endlich bleibt, nur von der ersten Ordnung unendlich werden und convergirt auch für \(x=v\) gegen den wahren Werth der durch sie dargestellten analytischen Function.

Die Ellipse mit den Brennpunkten \(+1\) und \(-1\) und den Halbaxen \(\frac{1}{2}(\varrho+\varrho^{-1})\) und \(\frac{1}{2}(\varrho-\varrho^{-1})\), auf welcher der absolute Betrag von \(\varphi x\) den constanten Werth \(\varrho\) hat, werde mit \(C\varrho\) bezeichnet. Ist dann \(\varrho\) der Radius des Convergenzkreises der Reihe \(\sum c_\nu x^\nu\), so convergiren die Reihen \Go{de-q-F01-9-1}{(1.)} und \Go{de-q-F01-9-2}{(2.)}, wenn \(\varrho>1\), innerhalb der Ellipse \(C\varrho\), und die Reihen \Go{de-q-F01-9-3}{(3.)} und \Go{de-q-F01-9-4}{(4.)} wenn \(\varrho<1\), ausserhalb der Ellipse \(C\varrho^{-1}\) und nicht weiter.

Aus den in \Go{de-F01-s8}{§. 8} gefundenen Formeln ergeben sich nun die folgenden Gleichungen:
\[\begin{array}{lcll}\sum a_\nu P_\nu xR_\nu y&=&\frac{R_0y}{y-x}&\varphi x<\varphi y\\ \sum a_\nu Q_\nu xR_\nu y&=&\frac{1}{y-x}&\varphi x<\varphi y\\ \sum a_\nu R_\nu xR_\nu y&=&\frac{R_0x-R_0y}{y-x}&\varphi x>1,\ \varphi y>1\\ \sum a_\nu\int_x^\infty(R_\nu x)^2dx&=&R_0x&\varphi x>1\\ \sum a_\nu P_\nu uP_\nu x&=&0&\varphi x<\varphi u\text{ und }x=u'\\ \sum a_\nu P_\nu uQ_\nu x&=&\frac{1}{x-u}&\varphi x<\varphi u\text{ und }x=v\\ \sum a_\nu P_\nu uR_\nu x&=&\frac{R_0x}{x-u}&\varphi x>1.\\ \sum a_\nu Q_\nu vP_\nu x&=&\frac{1}{v-x}&\varphi x<\varphi v\text{ und }x=u\\ \sum a_\nu Q_\nu vQ_\nu x&=&0&\varphi x<\varphi v\text{ und }x=v'\\ \sum a_\nu Q_\nu vR_\nu x&=&\frac{1}{x-v}&\varphi x>1\\ \sum a_\nu(P_\nu u)^2&=&-R'_0u&\sum a_\nu P_\nu uP_\nu u'=0\\ \sum a_\nu(Q_\nu v)^2&=&\left(\frac{1}{R_0x(x-v)}\right)_{x=v}&\sum a_\nu Q_\nu vQ_\nu v'=0.\end{array}\]

\NFolio{F01}{21}In diesen Formeln ist \(u'\) ein von \(u\) verschiedener Werth, für welchen \(R_0x\) verschwindet, und \(v'\) ein von \(v\) verschiedener, für welchen es unendlich wird.

In eine Reihe von der Form \(\sum c_\nu R_\nu y\) kann eine Function nur auf eine einzige Weise entwickelt werden, wie sich aus Betrachtungen, die der Methode der unbestimmten Coefficienten zu Grunde liegen, leicht ergiebt. (Vergl. \Go{de-F01-s3}{§. 3}.) Wenn \(fy\) ausserhalb der Ellipse \(C\varrho\) den Charakter einer rationalen Function hat, beständig endlich ist und im unendlichen verschwindet, und wenn \(y\) ausserhalb \(C\varrho\) liegt, und \(x\) die Linie \(C\varrho'\) \((\varrho<\varrho'<\varphi y)\) im positiven Sinne durchläuft, so ist
\[\begin{gathered}fy=\sum_0^nc_\nu R_\nu y+\frac{1}{2\pi i}\int\frac{Q_nxR_{n+1}y-Q_{n+1}xR_ny}{y-x}fx\,dx,\\ c_\nu=\frac{a_\nu}{2\pi i}\int Q_\nu xfx\,dx\end{gathered}\text{\Sic{f009}}\]
und
\[fy=\sum_0^nc_\nu R_\nu y,\text{\Sic{f010}}\]
und diese Reihe convergirt sicher ausserhalb \(C\varrho\) und auch nicht weiter, es sei denn, dass \(fy\) über \(C\varrho\) hinaus den Charakter einer rationalen Function hat und auf dieser Linie nur in einem Punkte \(v\) unendlich von der ersten Ordnung wird. In diesem Falle kann der Convergenzbereich der die Function darstellenden Reihe nicht durch die Curve \(C\varrho\) begrenzt sein, weil die Reihe
\[\frac{1}{y-v}=\sum a_\nu Q_\nu vR_\nu y\]
in der ganzen Ebene mit Ausnahme der Strecke \(C1\) convergirt. (Vergl. \Go{de-F01-s3}{§. 3}.)

Werden über \(fx\), \(x\) und \(y\) ähnliche Annahmen gemacht, wie im Anfange des \Go{de-F01-s4}{§. 4}, so ist
\[\begin{gathered}fx=\sum_0^nc_\nu Q_\nu x+\frac{1}{2\pi i}\int\frac{Q_nxR_{n+1}y-Q_{n+1}xR_ny}{y-x}fy\,dy,\\ c_\nu=\frac{a_\nu}{2\pi i}\int fyR_\nu y\,dy\end{gathered}\text{\Sic{f011}}\]
und
\[fx=\sum_0^\infty c_\nu Q_\nu x,\]
und diese Reihe convergirt innerhalb \(C\varrho\) und nicht weiter.

Wenn endlich \(fx\) in dem von den Ellipsen \(C\varrho\) und \(C\varrho_0\) \((\varrho>\varrho_0)\) begrenzten ringförmigen Stücke der Ebene den Charakter einer ganzen Function hat, und \(x\) in diesem Gebiete liegt, so bestimme man zwei Grössen \(\varrho'\) und \NFolio{F01}{22}\(\varrho'_0\) so, dass
\[\varrho>\varrho'>\varphi x>\varrho'_0>\varrho_0\]
ist, und zwischen \(C\varrho\) und \(C\varrho'\) keiner der Punkte \(v\) liegt. Durchlaufen dann \(y\) und \(y_0\) die Curven \(C\varrho'\) und \(C\varrho'_0\) im positiven Sinne, so ist
\[fx=\frac{1}{2\pi i}\int\frac{fy\,dy}{y-x}+\frac{1}{2\pi i}\int\frac{fy_0\,dy_0}{x-y_0},\]
mithin
\[fx=\sum_0^\infty c_\nu Q_\nu x+c'_\nu R_\nu x,\]
wenn gesetzt wird
\[c_\nu=\frac{a_\nu}{2\pi i}\int fyR_\nu y\,dy\quad\text{und}\quad c'_\nu=\frac{a_\nu}{2\pi i}\int fy_0Q_\nu y_0dy_0.\]
Diese Reihe divergirt ausserhalb \(C\varrho\) und convergirt nicht innerhalb \(C\varrho_0\) ausser in dem oben erwähnten Falle.

\Head{\SecMark{F01-s10}{§ 10}§. 10.}
Zu jeder ausserhalb der Strecke \(C1\) liegenden Wurzel \(v\) der Gleichung \(R_0x=\infty\) \emph{gehört} eine Nullentwicklung
\[\sum a_\nu Q_\nu vQ_\nu x=0,\]
welche innerhalb der Ellipse, auf welcher \(v\) liegt, convergirt und nicht weiter. Die Anzahl der Punkte \(v\), die ausserhalb einer bestimmten Ellipse \(C\varrho\) \((\varrho>1)\) liegen, ist eine endliche. Denn weil \(R_0x\) in der Umgebung des Unendlichkeitspunktes in eine nach absteigenden Potenzen von \(x\) fortschreitende convergente Reihe entwickelt werden kann, so liegen alle Wurzeln der Gleichung \(R_0x=\infty\), die der obigen Bedingung genügen, in einem endlichen Theile der Ebene, nämlich innerhalb des Convergenzkreises jener Reihe und ausserhalb \(C\varrho\). Eine Function kann aber, wie Herr \emph{Weierstrass} gezeigt hat\Fn{Dieses Journal Band 52, pag. 334.}, in einem endlichen Bereiche, in dessen Innern \emph{und an dessen Grenze} sie überall den Charakter einer rationalen hat, nur an einer endlichen Anzahl von Stellen unendlich werden. Sei nun
\[S\equiv\sum c_\nu Q_\nu x\]
irgend eine Nullentwicklung, die innerhalb der Ellipse \(C\varrho\) convergirt, seien \(v_1\), \(v_2\), \(\ldots\) \(v_n\) die nicht innerhalb \(C\varrho\) liegenden Wurzeln der Gleichung \(R_0x=\infty\), \(S_1\), \(S_2\), \(\ldots\) \(S_n\) die zu ihnen gehörigen Nullentwicklungen, \(v_{n+1}\), \(v_{n+2}\), \(\ldots\) \NFolio{F01}{23}die übrigen Wurzeln, die im Innern von \(C\varrho\) liegen. Durch die Reihe \(\sum c_\nu R_\nu x\), welche in der ganzen Ebene mit Aussnahme\Sic{f012} der Strecke \(C1\) convergirt, wird eine Function \(Rx\) definirt, die ausserhalb \(C1\) überall den Charakter einer rationalen hat und nur für die Werthe \(x=v_1\), \(v_2\), \(\ldots\) \(v_n\) und \(v_{n+1}\), \(v_{n+2}\), \(\ldots\) von der ersten Ordnung unendlich werden kann. Die Reihe \(\sum c_\nu P_\nu x\) convergirt innerhalb der Ellipse \(C\varrho\), und wenn \(x\) auf einen ausserhalb \(C1\) und innerhalb \(C\varrho\) gelegenen Theil der Ebene, in dem keiner der Punkte \(v_{n+1}\), \(v_{n+2}\), \(\ldots\) liegt, beschränkt wird, so folgt aus den Gleichungen
\[P_nx+R_nx=R_0xQ_nx\quad\text{und}\quad\sum c_\nu Q_\nu x=0,\]
dass nicht nur
\[Rx=\sum c_\nu R_\nu x,\tag{1.}\]
sondern auch\FA{q-F01-10-2}
\[Rx=-\sum c_\nu P_\nu x\tag{2.}\]
ist. Weil aber \(\sum c_\nu P_\nu x\) innerhalb \(C\varrho\) eine analytische Function darstellt, und \(Rx\) als eine analytische Function definirt ist, so muss die Gleichung \Go{de-q-F01-10-2}{(2.)}, die in einem Theile des Innern von \(C\varrho\) gültig ist, für alle Punkte dieses Bereiches bestehen. Daher muss die Function \(Rx\) erstens für \(x=v_{n+1}\), \(v_{n+2}\), \(\ldots\) endlich sein und zweitens überall innerhalb \(C\varrho\) den Charakter einer rationalen haben. Sie hat also in der ganzen unendlichen Ebene den Charakter einer rationalen Function und muss mithin nach einem bekannten Satze der Functionentheorie eine rationale Function sein, die, weil sie nur in den Punkten \(v_1\), \(v_2\), \(\ldots\) \(v_n\) von der ersten Ordnung unendlich werden kann und im unendlichen verschwindet, nothwendig die Form hat
\[Rx=\frac{h_1}{x-v_1}+\frac{h_2}{x-v_2}+\cdots+\frac{h_n}{x-v_n}.\]
Da aber
\[\frac{1}{x-v}=\sum a_\nu Q_\nu vR_\nu x\]
ist, so ergiebt sich
\[Rx=\sum c_\nu R_\nu x=\sum a_\nu(h_1Q_\nu v_1+\cdots+h_nQ_\nu v_n)R_\nu x.\]
Daher muss
\[c_\nu=a_\nu(h_1Q_\nu v_1+\cdots+h_nQ_\nu v_n)\]
sein, und mithin stimmen die beiden Reihen
\[S\quad\text{und}\quad h_1S_1+\cdots+h_nS_n\]
in ihren Coefficienten überein. Es ist also bewiesen, dass das System \(S_1\), \(S_2\ldots\) vollständig ist.

Wären nun diese Nullentwicklungen nicht von einander unabhängig, \NFolio{F01}{24}könnten also die Constanten \(h_1\), \(h_2\), \(\ldots\) so bestimmt werden, dass alle Coefficienten des Ausdrucks \(h_1S_1+\cdots+h_nS_n\) verschwänden, oder dass für alle Werthe von \(\nu\)
\[h_1Q_\nu v_1+\cdots+h_nQ_\nu v_n=0\]
wäre, so müsste auch
\[\sum a_\nu(h_1Q_\nu v_1+\cdots+h_nQ_\nu v_n)R_\nu x=\frac{h_1}{x-v_1}+\cdots+\frac{h_n}{x-v_n}\]
identisch verschwinden, was, wenn nicht \(h_1\), \(h_2\), \(\ldots\) \(h_n\) sämmtlich Null sind, unmöglich ist. Dass \(S_1\), \(S_2\), \(\ldots\) \(S_n\) von einander unabhängig sind, folgt auch daraus, dass die Determinante
\[\sum\pm Q_0v_1Q_1v_2\ldots Q_{n-1}v_n\]
von Null verschieden ist. Denn sie ist gleich dem Producte aus den Coefficienten der höchsten Potenzen der Functionen \(Q_0x\), \(Q_1x\), \(\ldots\) \(Q_{n-1}x\) und aus den Differenzen der Grössen \(v_1\), \(v_2\), \(\ldots\) \(v_n\).

Daher bilden \(S_1\), \(S_2\), \(\ldots\) ein vollständiges System von einander unabhängiger Nullentwicklungen, welches, da zur Darstellung einer beliebigen Nullentwicklung \(S\) nur die unter den Reihen \(S_1\), \(S_2\), \(\ldots\) zur Verwendung kommen, die in demselben Bereiche wie \(S\) oder weiter convergiren, ein Fundamentalsystem ist.

Sei \(S\) irgend eine Nullentwicklung, welche innerhalb der Ellipse \(C\varrho\) convergirt, ausserhalb divergirt. Läge nun auf der Linie \(C\varrho\) keiner der Punkte \(v\), so würde, wenn \(v_1\), \(v_2\), \(\ldots\) \(v_n\) ausserhalb \(C\varrho\) lägen, und \(S_1\), \(S_2\), \(\ldots\) \(S_n\) zu ihnen gehörten, \(S\) auf die Form \(h_1S_1+\cdots+h_nS_n\) gebracht werden können und mithin über \(C\varrho\) hinaus convergiren. Daraus folgt: \emph{Nur solche Ellipsen begrenzen Convergenzbereiche von Nullentwicklungen, welche durch einen der Punkte \(v_1\), \(v_2\), \(\ldots\) \(v_n\) hindurchgehen.}

Sei
\[S'\equiv\sum c_\nu Q_\nu x-c'_\nu R_\nu x\]
eine zwischen den Curven \(C\varrho\) und \(C\varrho_0\) \((\varrho>\varrho_0)\) convergirende Nullentwicklung. Setzt man
\[Rx=\sum_0^\infty c_\nu Q_\nu x,\]
so ist auch
\[Rx=\sum_0^\infty c'_\nu R_\nu x.\]
Da mithin diese Function wegen der ersten Gleichung innerhalb \(C\varrho\), wegen der zweiten ausserhalb \(C\varrho_0\) und daher wegen beider in der ganzen Ebene den Charakter einer rationalen hat, so muss sie eine rationale Function sein, die wegen der ersten Gleichung innerhalb \(C\varrho\) stets endlich ist, wegen der \NFolio{F01}{25}zweiten nur in den nicht innerhalb \(C\varrho\) liegenden Punkten \(v_1\), \(v_2\), \(\ldots\) \(v_n\) von der ersten Ordnung unendlich werden kann und für \(x=\infty\) verschwindet. Also ist
\[Rx=\frac{h'_1}{x-v_1}+\cdots+\frac{h'_n}{x-v_n}\]
und
\[\sum c'_\nu R_\nu x=\sum a_\nu(h'_1Q_\nu v_1+\cdots+h'_nQ_\nu v_n)R_\nu x,\]
also
\[c'_\nu=a_\nu(h'_1Q_\nu v_1+\cdots+h'_nQ_\nu v_n).\]
Ist ferner \(R_\nu^0v\) das constante Glied in der Entwicklung von \(R_\nu x\) nach Potenzen von \(x-v\), so ist
\[\frac{1}{x-v}=\sum a_\nu R_\nu^0vQ_\nu x,\]
und diese Reihe convergirt im Innern der Ellipse, auf welcher \(v\) liegt. Daher ist
\[\sum c_\nu Q_\nu x=\sum a_\nu(h'_1R_\nu^0v_1+\cdots+h'_nR_\nu^0v_n)Q_\nu x\]
und mithin
\[c_\nu=a_\nu(h'_1R_\nu^0v_1+\cdots+h'_nR_\nu^0v_n+h_1Q_\nu v_1+\cdots+h_nQ_\nu v_n).\]
Setzt man also
\[S_\lambda\equiv\sum a_\nu Q_\nu v_\lambda Q_\nu x\quad\text{und}\quad S'_\lambda=\sum a_\nu(R_\nu^0v_\lambda Q_\nu x-Q_\nu v_\lambda R_\nu x),\]
so ist klar, dass das System der Nullentwicklungen \(S_1\), \(S_2\), \(\ldots\), \(S'_1\), \(S'_2\), \(\ldots\) vollständig ist.

Werden aber die Constanten \(h_1\), \(\ldots\) \(h_n\), \(h'_1\), \(\ldots\) \(h'_n\) so bestimmt, dass alle Coefficienten des Ausdrucks
\[h_1S_1+\cdots+h_nS_n+h'_1S'_1+\cdots+h'_nS'_n\]
verschwinden, so ist der Coefficient von \(-a_\nu R_\nu x\) gleich \(h'_1Q_\nu v_1+\cdots+h'_nQ_\nu v_n=0\), und mithin ist \(h'_1=0\), \(\ldots\) \(h'_n=0\); daher sind alle Coefficienten der Reihe \(h_1S_1+\cdots+h_nS_n\) gleich Null, und deshalb ist \(h_1=0\), \(\ldots\) \(h_n=0\). Daher bilden \(S_1\), \(S_2\), \(\ldots\) \(S'_1\), \(S'_2\), \(\ldots\) ein vollständiges System von einander unabhängiger Nullentwicklungen und zwar aus demselben Grunde wie oben ein Fundamentalsystem. Ferner gilt der Satz: \emph{Die Convergenzbereiche von Nullentwicklungen werden begrenzt entweder von einer Ellipse, die durch einen der Punkte \(v\) geht, oder von einer solchen Ellipse und der Strecke \(C1\).}

Auf die Theorie der Reihen
\[\sum c_\nu P_\nu x\quad\text{und}\quad\sum c_\nu S_\nu x,\]
welche nach denselben Methoden behandelt werden kann, wie die der Reihen
\[\sum c_\nu Q_\nu x\quad\text{und}\quad\sum c_\nu R_\nu x,\]
gehe ich hier nicht ein.

\NFolio{F01}{26}\Head{\SecMark{F01-s11}{§ 11}§. 11.}
Nachdem ich die Theorie der Nullentwicklungen in den beiden durchgeführten Beispielen auf besonderen Wegen abgeleitet habe, will ich zum Schluss noch eine Methode erwähnen, die in beiden Fällen zum Ziele führt. Zu dem Zwecke stelle ich zunächst die Voraussetzungen, die ihrer Anwendung zu Grunde liegen, und die in den beiden behandelten Beispielen erfüllt sind, kurz zusammen.

1) Die Punkte, in welchen der absolute Betrag einer gewissen Function \(\varphi x\) einen constanten Werth \(\varrho\) hat, mögen eine geschlossene Curve \(C\varrho\) bilden, innerhalb deren die Function beständig kleiner, und ausserhalb deren sie überall grösser als \(\varrho\) sei. Ist dann \(\varrho'>\varrho\), so wird die Linie \(C\varrho\) von \(C\varrho'\) vollständig eingeschlossen; denn alle Punkte, in denen \(\varphi x\leq\varrho\) ist, genügen auch der Bedingung \(\varphi x<\varrho'\). Liegt \(\varphi x\) für alle Werthe von \(x\) zwischen \(\varrho_1\) und \(\varrho_2\) \((\varrho_1<\varrho_2)\), und erfüllt die Gesammtheit der Curven \(C\varrho\) die ganze Ebene, so ist der \emph{Minimalbereich} \(C\varrho_1\) keine Fläche, sondern aus Linien und Punkten zusammengesetzt, während \(C\varrho_2\) keinen Punkt im endlichen hat. Die Reihen\FA{q-F01-11-1}
\[\sum c_\nu F_\nu x\quad\text{und}\quad\sum c_\nu(\varphi x)^\nu,\tag{1.}\]
\[\FA{q-F01-11-2}\mathopen{}\sum c_\nu G_\nu x\quad\text{und}\quad\sum c_\nu(\varphi x)^{-\nu}\tag{2.}\]
mögen dieselben Convergenzbereiche haben. Ist daher \(\varrho\) der Radius des Convergenzkreises der Reihe \(\sum c_\nu z^\nu\), so convergirt \Go{de-q-F01-11-1}{(1.)}, falls \(\varrho\) zwischen \(\varrho_1\) und \(\varrho_2\) liegt, innerhalb \(C\varrho\) und \Go{de-q-F01-11-2}{(2.)}, falls \(\varrho^{-1}\) zwischen denselben Grenzen liegt, ausserhalb \(C\varrho^{-1}\). Im Allgemeinen bilden die Linien \(C\varrho\) ein System confocaler Curven, das durch die Gleichung \(z=\varphi x\) in ein System um den Nullpunkt der \(z\)-Ebene beschriebener concentrischer Kreise abgebildet wird.

2) Für endliche Werthe des Index mögen die Functionen \(F_0x\), \(F_1x\), \(\ldots\) im endlichen überall den Charakter ganzer Functionen haben, während ihr Verhalten im unendlichen unbestimmt gelassen wird, und \(G_0x\), \(G_1x\), \(\ldots\) ausserhalb des Minimalbereichs \(C\varrho_1\) den Charakter rationaler Functionen besitzen und für \(x=\infty\) verschwinden, während über ihre Beschaffenheit in \(C\varrho_1\) nichts festgesetzt wird. Seien \(v_1\), \(v_2\), \(\ldots\) die Punkte, für welche irgend eine der Functionen \(G_0x\), \(G_1x\), \(\ldots\) ausserhalb \(C\varrho_1\) unendlich wird, so geordnet, dass \(\varphi v_1\geq\varphi v_2\geq\ldots\) ist. Ich nehme an, dass ausserhalb jedes endlichen Bereiches \(C\varrho\) nur eine endliche Anzahl der Punkte \(v\) liegt. Die Functionen \(G_0x\), \(G_1x\), \(\ldots\) können in einem bestimmten Punkte \(v\) von verschiedener Ordnung unendlich \NFolio{F01}{27}werden und zwar für endliche Werthe des Index nur von einer endlichen. Ich setze voraus, dass es für die Grössen dieser Ordnungen ein Maximum \(k\) giebt, das ich die Ordnungszahl des Punktes \(v\) nennen will.

Aus den Annahmen über die Art der Convergenz der Reihen \Go{de-q-F01-11-1}{(1.)} und \Go{de-q-F01-11-2}{(2.)} und über die Beschaffenheit der Functionen \(F_nx\) und \(G_nx\) folgt auf dem in \Go{de-F01-s2}{§. 2} eingeschlagenen Wege, dass diese Reihen für alle Punkte eines innerhalb ihres Convergenzbezirks liegenden Bereichs denselben Grad der Convergenz besitzen.

3) Ist \(x\) von \(v\) verschieden und \(\varphi x<\varphi y\), so sei\FA{q-F01-11-3}
\[\frac{1}{y-x}=\sum F_\nu xG_\nu y.\tag{3.}\]
Ist aber \(k\) die Ordnungszahl von \(v\), \(\varkappa\leq k\) und
\[F_\nu^\varkappa v=\frac{1}{1\ldotp2\ldots\varkappa}(D_x^\varkappa F_\nu x)_{x=v},\]
so sei die Reihe\FA{q-F01-11-4}
\[\frac{1}{(y-v)^\varkappa}=\sum F_\nu^{\varkappa-1}vG_\nu y\tag{4.}\]
in der ganzen Ebene mit Ausnahme des Minimalbereichs oder auch mit Einschluss desselben convergent.

4) Nach den Functionen \(G_0x\), \(G_1x\), \(\ldots\) lasse sich eine gegebene Function nur auf eine einzige Weise entwickeln.

Diese Annahmen genügen, um die Theorie der Nullentwicklungen von der Form der Reihe \Go{de-q-F01-11-1}{(1.)} vollständig begründen zu können.

Die Curve \(C\varrho\) gehe durch den Punkt \(v\), dessen Ordnungszahl \(k\) sei, \(x\) liege im Innern von \(C\varrho\), \(\varrho'\) werde so gewählt, dass \(\varrho>\varrho'>\varphi x\) ist, \(y\) durchlaufe einen um \(v\) beschriebenen Kreis, der ganz ausserhalb \(C\varrho'\) liegt und keinen von \(v\) verschiedenen Punkt \(v'\) einschliesst. Wird dann die Gleichung \Go{de-q-F01-11-3}{(3.)} mit \((y-v)^{\varkappa-1}\) multiplicirt und nach \(y\) integrirt, so ergiebt sich
\[\sum G_{\nu\varkappa}vF_\nu x=0,\]
wenn \(G_{\nu\varkappa}v\) der Coefficient von \((y-v)^{-\varkappa}\) in der Entwicklung von \(G_\nu y\) nach Potenzen von \(y-v\) ist. Diese Reihe convergirt sicher, wenn \(x\) innerhalb \(C\varrho\) liegt. Ich will sie, wenn \(v=v_\lambda\) ist, mit \(S_{\lambda\varkappa}\) bezeichnen und die \(\varkappa\)\textsuperscript{te} zu \(v_\lambda\) gehörige Nullentwicklung nennen.

Sei \(C\varrho_0\) eine Linie, welche die Punkte \(v\) sämmtlich einschliesst, und seien \(v_1\), \(v_2\), \(\ldots\) \(v_n\) diejenigen unter diesen Punkten, welche nicht innerhalb einer bestimmten Curve \(C\varrho\) \((\varrho<\varrho_0)\) liegen; sei \(\varrho'<\varrho\) und so gewählt, dass weder auf \(C\varrho'\), noch zwischen \(C\varrho\) und \(C\varrho'\) ein Punkt \(v\) liege. Die Variabeln \NFolio{F01}{28}\(x_0\) und \(x\) mögen im positiven Sinne die Linien \(C\varrho_0\) und \(C\varrho'\), \(x_1\), \(x_2\), \(\ldots\) \(x_n\) aber Kreise durchlaufen, welche um \(v_1\), \(v_2\), \(\ldots\) \(v_n\) mit so kleinen Radien beschrieben sind, dass jeder nur einen einzigen der Punkte \(v\) einschliesst. Dann folgt aus \Go{de-q-F01-11-3}{(3.)}
\[G_\mu y=\sum\left(\frac{1}{2\pi i}\int F_\nu x_0G_\mu x_0dx_0\right)G_\nu y.\]
Da sich aber nach den Functionen \(G_0y\), \(G_1y\), \(\ldots\) eine Function nur auf eine einzige Weise entwickeln lässt, so ergiebt sich daraus die Gleichung
\[\frac{1}{2\pi i}\int F_\nu x_0G_\mu x_0dx_0=\varepsilon,\]
in der \(\varepsilon\) gleich 0 oder 1 ist, je nachdem \(\nu\) von \(\mu\) verschieden ist, oder nicht. Nun ist aber
\[\int F_\nu x_0G_\mu x_0dx_0=\int F_\nu xG_\mu x\,dx+\int F_\nu x_1G_\mu x_1dx_1+\cdots+\int F_\nu x_nG_\mu x_ndx_n.\]
Sind also \(k_1\), \(k_2\), \(\ldots\) \(k_n\) die Ordnungszahlen von \(v_1\), \(v_2\), \(\ldots\) \(v_n\), so besteht die Gleichung
\[\begin{gathered}-\frac{1}{2\pi i}\int F_\nu xG_\mu x\,dx=F_\nu^0v_1G_{\mu1}v_1+F_\nu^1v_1G_{\mu2}v_1+\cdots+F_\nu^{k_1-1}v_1G_{\mu k_1}v_1+\cdots\\ +F_\nu^0v_nG_{\mu1}v_n+\cdots+F_\nu^{k_n-1}v_nG_{\mu k_n}v_n-\varepsilon=\sideset{}{'}\sum F_\nu^{\varkappa-1}v_\lambda G_{\mu\varkappa}v_\lambda-\varepsilon.\end{gathered}\]
Ist nun \(S\equiv\sum c_\nu F_\nu x\) irgend eine Nullentwicklung, die innerhalb \(C\varrho\) convergirt, so erhält man durch Multiplication mit \(G_\mu x\) und Integration über \(C\varrho'\)
\[\sum c_\nu\sideset{}{'}\sum F_\nu^{\varkappa-1}v_\lambda G_{\mu\varkappa}v_\lambda-c_\mu=0.\]
Da die Reihe \(\sum F_\nu^{\varkappa-1}vG_\nu x\) in der ganzen Ebene ausserhalb des Minimalbereichs \(C\varrho_1\) convergirt, so ist, wenn \(\varrho_1<\varrho'_1<\varrho'<\varrho\) gewählt wird, \(\sum F_\nu^{\varkappa-1}v{\varrho'_1}^{-\nu}\) convergent und daher \(F_\nu^{\varkappa-1}v<g{\varrho'_1}^\nu\); und da \(C\varrho\) den Convergenzbereich der Reihe \(\sum c_\nu F_\nu x\) begrenzt, so ist \(\sum c_\nu{\varrho'}^\nu\) convergent und daher \(c_\nu<h{\varrho'}^{-\nu}\). Mithin ist die Reihe \(\sum c_\nu F_\nu^{\varkappa-1}v<gh\sum{\varrho'_1}^\nu\ldotp{\varrho'}^{-\nu}\) und deshalb convergent. Setzt man also
\[\sum c_\nu F_\nu^{\varkappa-1}v_\lambda=h_{\lambda\varkappa},\]
so hat \(h_{\lambda\varkappa}\) einen ganz bestimmten endlichen Werth, und es ist
\[c_\mu=\sideset{}{'}\sum h_{\lambda\varkappa}G_{\mu\varkappa}v_\lambda.\]
Daher stimmen die Coefficienten der Reihe \(S\) mit denen des Ausdrucks
\[\sideset{}{'}\sum h_{\lambda\varkappa}S_{\lambda\varkappa}\]
überein, und das System der zu den Punkten \(v\) gehörenden Nullentwicklungen ist vollständig.

Aus der in der ganzen Ebene mit Ausnahme des Minimalbereichs convergirenden Reihe \Go{de-q-F01-11-4}{(4.)} ergeben sich durch Coefficientenvergleichung oder geschlossene \NFolio{F01}{29}Integration die Gleichungen
\[\begin{array}{ll}\sum F_\nu^{\varkappa-1}vG_{\nu\varkappa}v=1&\\ \sum F_\nu^{\varkappa-1}vG_{\nu\lambda}v=0&(\lambda\gtrless\varkappa)\\ \sum F_\nu^{\varkappa-1}vG_{\nu\lambda}v'=0&(\lambda=1,2,\ldots k'.)\end{array}\]
Werden also die Constanten \(h_{\lambda\varkappa}\) so bestimmt, dass alle Coefficienten der Reihe
\[\sideset{}{'}\sum h_{\lambda\varkappa}S_{\lambda\varkappa}\]
verschwinden, so muss für alle Werthe von \(\mu\)
\[\sideset{}{'}\sum h_{\lambda\varkappa}G_{\mu\varkappa}v_\lambda=0\]
sein. Multiplicirt man diese Gleichung mit \(F_\mu^{\varkappa-1}v_\lambda\) und summirt man nach \(\mu\), so erhält man
\[h_{\lambda\varkappa}=0.\]
Mithin bilden die Reihen \(S_{\lambda\varkappa}\) ein vollständiges System von einander unabhängiger Nullentwicklungen und zwar ein Fundamentalsystem.

Geht \(C\varrho\) durch \(v_\lambda\), so ist oben gezeigt, dass \(S_{\lambda\varkappa}\) innerhalb dieser Linie sicher convergirt. Wenn nun die Reihe noch über \(C\varrho\) hinaus convergirte, so liesse sie sich linear durch die Nullentwicklungen ausdrücken, welche zu den nicht innerhalb\Sic{f013} \(C\varrho\) liegenden Punkten \(v\) gehören. Da sich \(v_\lambda\) unter diesen nicht befindet, so wäre die Reihe \(S_{\lambda\varkappa}\) von einer Anzahl von ihr verschiedener Nullentwicklungen des aufgestellten Fundamentalsystems abhängig, was nicht der Fall ist. Daher muss \(S_{\lambda\varkappa}\) ausserhalb \(C\varrho\) divergiren. Da nun der Convergenzbezirk jeder beliebigen Nullentwicklung mit dem irgend einer Reihe eines Fundamentalsystems übereinstimmen muss, so gilt der Satz: \emph{Nur solche Curven \(C\varrho\) begrenzen Convergenzbereiche von Nullentwicklungen, welche durch einen der Punkte \(v\) hindurchgehen.}

Sei ferner \(\sum c_\nu F_\nu x-c'_\nu G_\nu x\) irgend eine Nullentwicklung, welche zwischen den Curven \(C\varrho\) und \(C\varrho_0\) \((\varrho>\varrho_0)\) convergirt, seien \(v_1\), \(v_2\), \(\ldots\) \(v_n\) die nicht innerhalb \(C\varrho\) gelegenen Punkte \(v\), und sei \(\varrho'<\varrho\), \(>\varrho_0\) und so gewählt, dass zwischen \(C\varrho\) und \(C\varrho'\) kein Punkt \(v\) liegt. Mit \(F_\nu^\varkappa v\) und \(G_\nu^\varkappa v\) mögen die Coefficienten von \((x-v)^\varkappa\) in der Entwicklung von \(F_\nu x\) und \(G_\nu x\), mit \(G_{\nu\varkappa}v\) der Coefficient von \((x-v)^{-\varkappa}\) in der von \(G_\nu x\) nach Potenzen von \(x-v\) bezeichnet werden. Multiplicirt man dann die Gleichung
\[\sum c_\nu F_\nu x-c'_\nu G_\nu x=0\]
mit \(G_\mu x\) und integrirt über \(C\varrho'\), so erhält man
\[c_\mu-\sum c_\nu\sideset{}{'}\sum F_\nu^{\varkappa-1}v_\lambda G_{\mu\varkappa}v_\lambda-\sum c'_\nu\sideset{}{'}\sum G_\nu^{\varkappa-1}v_\lambda G_{\mu\varkappa}v_\lambda-\sum c'_\nu\sideset{}{'}\sum G_{\nu\varkappa}v_\lambda G_\mu^{\varkappa-1}v_\lambda=0.\] \NFolio{F01}{30}Setzt man also
\[\sum c_\nu F_\nu^{\varkappa-1}v_\lambda+c'_\nu G_\nu^{\varkappa-1}v_\lambda=h_{\lambda\varkappa}\quad\text{und}\quad\sum c'_\nu G_{\nu\varkappa}v_\lambda=h'_{\lambda\varkappa},\]
so ist
\[c_\mu=\sideset{}{'}\sum h_{\lambda\varkappa}G_{\mu\varkappa}v_\lambda+h'_{\lambda\varkappa}G_\mu^{\varkappa-1}v_\lambda\]
und
\[\sum c_\nu F_\nu x=\sideset{}{'}\sum h'_{\lambda\varkappa}G_\nu^{\varkappa-1}v_\lambda F_\nu x=\sideset{}{'}\sum\frac{h'_{\lambda\varkappa}}{(x-v_\lambda)^\varkappa}.\]
Da aber nach den Functionen \(G_0x\), \(G_1x\), \(\ldots\) eine Function nur auf eine einzige Weise entwickelt werden kann, so folgt aus
\[\sum c'_\nu G_\nu x=\sideset{}{'}\sum\frac{h'_{\lambda\varkappa}}{(x-v_\lambda)^\varkappa}=\sideset{}{'}\sum h'_{\lambda\varkappa}\sum F_\nu^{\varkappa-1}v_\lambda G_\nu x\]
die Gleichung
\[c'_\nu=\sideset{}{'}\sum h'_{\lambda\varkappa}F_\nu^{\varkappa-1}v_\lambda.\]
Setzt man also
\[S_{\lambda\varkappa}\equiv\sum G_{\nu\varkappa}v_\lambda F_\nu x\quad\text{und}\quad S'_{\lambda\varkappa}\equiv\sum G_\nu^{\varkappa-1}v_\lambda F_\nu x-F_\nu^{\varkappa-1}v_\lambda G_\nu x,\]
so bilden diese Reihen ein vollständiges System von einander unabhängiger Nullentwicklungen und zwar ein Fundamentalsystem. Zugleich ergiebt sich, dass \(C\varrho\) durch einen der Punkte \(v\) hindurchgehen, und \(C\varrho_0\), wenn nicht \(c'_0\), \(c'_1\), \(\ldots\) sämmtlich verschwinden, der Minimalbereich sein muss.

Berlin, im October 1870.

\selectlanguage{german}\frenchspacing
\UnitStart{F02}{1}{1872. Algebraische Auflösbarkeit der Gleichungen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 74 (1872), pp.~254–272}
\NFolio{F02}{254}\ChapTitle{Ueber die algebraische Auflösbarkeit der Gleichungen, deren Coefficienten rationale Functionen einer Variablen sind.}
\Center{(Von Herrn \emph{G. Frobenius}.)}
\ShortRule
Ein grosser Theil der Untersuchungen über die Auflösbarkeit der algebraischen Gleichungen durch Wurzelgrössen beschäftigt sich nicht sowohl mit der Werthbestimmung der einzelnen Wurzeln als mit der Ermittelung ihrer gegenseitigen Beziehungen. Dazu sind alle Betrachtungen zu rechnen, welche sich auf den Begriff der Irreductibilität und die Lehre von den Substitutionen stützen, während diejenigen davon auszuschliessen sind, welche von der Auflösungsmethode der Gleichungen mittelst der \emph{Lagrange}schen Resolvente Gebrauch machen. Die bezeichneten algebraischen Untersuchungen haben eine grosse Aehnlichkeit mit den analytischen Betrachtungen, bei denen die Grössen als nicht unabhängig von der Lage existirend angesehen werden, und diese Bemerkung legt den Gedanken nahe, jene abstracte Theorie möchte in dem besonderen Falle, wo die Coefficienten der Gleichung rationale Functionen einer Variablen sind, an Fasslichkeit und Anschaulichkeit dadurch gewinnen, dass sie in das der Analysis so bequeme geometrische Gewand eingekleidet würde. Der Ausführung des eben genannten Gedankens, auf den ich durch Betrachtungen über die durch algebraische Functionen integrirbaren linearen Differentialgleichungen geführt wurde, sind die folgenden Zeilen gewidmet, die nicht neue Resultate bringen, sondern nur eine bekannte Lehre von einer neuen Seite beleuchten wollen.

Je ausschliesslicher man bei diesen Untersuchungen auf die Ortsverhältnisse der betrachteten Grössen sein Augenmerk richtet, um so geringer sind die Hülfsmittel, mit denen man zum Ziele gelangt. Eine Probe, wie weit man dabei von Massverhältnissen absehen, und mit wie wenigen Vorbereitungen man auskommen kann, ist in \Go{de-F02-s1}{§. 1} gegeben, wo sofort zur Ermittelung der von \emph{Galois} entdeckten Relation zwischen den Wurzeln der \NFolio{F02}{255}auflösbaren Gleichungen von einem Primzahlgrade geschritten wird. Die folgenden Paragraphen enthalten fast nur die Zergliederung der im ersten angewandten Methode in ihre einzelnen Momente und die Uebersetzung der dort gebrauchten geometrischen Ausdrücke in die Sprache der Algebra und erfordern namentlich zur Erreichung des letzteren Zwecks die Kenntniss der in \Go{de-F02-s3}{§. 3} entwickelten Hülfssätze aus der Analysis.

\Head{\SecMark{F02-s1}{§ 1}§. 1.}
Unter einer durch Wurzelgrössen ausdrückbaren algebraischen Function \(y\) der unbeschränkt Veränderlichen \(x\), deren Werthe wir uns durch die Punkte einer unbegrenzten Ebene repräsentirt denken, verstehen wir eine Grösse, die aus der Variablen und mehreren Constanten durch die in endlicher Anzahl angewandten Operationen der Addition, Subtraction, Multiplication, Division und Ausziehung von Wurzeln mit Primzahlexponenten gebildet ist. Die Stellen, an denen die Function unendlich gross wird, oder zwei im Allgemeinen verschiedene Werthe derselben einander gleich werden, sollen \emph{singuläre} Stellen genannt und ein für alle Mal von dem Bereiche der Variablen ausgeschlossen werden. Wird dann für einen bestimmten Werth \(a\) von \(x\) über die Werthe der Wurzeln, welche zur Berechnung von \(y\) ausgezogen werden müssen, eine beliebige Festsetzung getroffen, und wird ferner eine stetige Aenderung der Function mit der Variablen postulirt, so erhält die Function sammt allen in ihrem Ausdrucke vorkommenden Wurzeln in jedem Punkte der Ebene einen Werth, der eindeutig definirt ist, wenn der Weg gegeben ist, auf dem die Variable von dem Anfangspunkte \(a\) ausgehend zu jenem Punkte gelangt. Beschreibt also \(x\) von \(a\) aus eine geschlossene Strecke, so geht der Anfangswerth \(y_0\) von \(y\) in einen ganz bestimmten anderen Werth dieser Function über, und die Anzahl der Werthe, welche \(y\) so für \(x=a\) annehmen kann, ist, da alle in den Ausdruck von \(y\) eingehenden Wurzeln nur eine endliche Anzahl von Werthen haben, ebenfalls eine endliche. Zwischen diesen verschiedenen Werthen bestehen aber gewisse Beziehungen, die sich in einem besonderen Falle folgendermassen zusammenfassen lassen:

\emph{Wenn die Anzahl der Werthe, welche eine durch Wurzelgrössen ausdrückbare algebraische Function einer Variablen an einer nicht singulären} \NFolio{F02}{256}\emph{Stelle dadurch annimmt, dass die Veränderliche von diesem Punkte ausgehend alle möglichen durch keinen singulären Punkt hindurchführenden geschlossenen Linien beschreibt, eine Primzahl ist, so bleiben auf allen Wegen, auf denen zwei dieser Werthe keine Aenderung erfahren, auch die übrigen sämmtlich ungeändert.}

Die in dem Ausdruck von \(y\) vorkommenden Wurzeln, deren Exponenten wir als Primzahlen voraussetzen dürfen, ordnen wir so, dass auf die ersten Plätze in einer beliebigen Reihenfolge diejenigen zu stehen kommen, welche aus rationalen Functionen von \(x\) gezogen sind, auf die nächsten die, deren Radicanden rationale Functionen der Variablen und einer oder mehrerer aus rationalen Functionen von \(x\) gezogener Wurzeln sind, wieder in einer willkürlichen Aufeinanderfolge u. s. w. Wir beschränken dann die Veränderlichkeit des Punktes \(x\) in der Weise, dass wir ihn von \(a\) aus nur solche geschlossenen Linien beschreiben lassen, auf denen jene Wurzeln bis zu einer bestimmten \(R=S^{\frac{1}{p}}\) hin keine Aenderung erleiden. In diesem Ausdrucke bedeutet \(p\) eine Primzahl und \(S\) eine rationale Function von \(x\) und einigen der vor \(R\) stehenden Wurzeln. Alsdann sind zwei Fälle möglich: Der Anfangswerth \(y_0\) kann sich entweder immer noch in alle Werthe verwandeln, die er bei freier Bewegung der Veränderlichen zu erlangen vermochte, oder nur noch in eine gewisse Anzahl derselben. Nimmt \(R\) in der oben beschriebenen Reihe die letzte Stelle ein, so kehrt die Function auf allen geschlossenen Wegen zu ihrem Anfangswerthe zurück. Daher muss, wenn man der Reihe nach bei der ersten, zweiten, dritten Wurzel u. s. w. stehen bleibt, endlich einmal der zweite Fall eintreten. Ist \(R\) diejenige Wurzel, bei welcher dies zuerst geschieht, so gestatten wir bis auf weiteres der Veränderlichen nur solche von \(a\) anfangenden geschlossenen Wege, auf denen sich die vor \(R\) stehenden Wurzeln nicht ändern. Trotz der Beschränkung, die der Variablen damit auferlegt ist, kann dann die Function von dem Werthe \(y_0\) ausgehend immer noch in jeden andern der Werthe, die sie an der Stelle \(a\) hat, übergehen. Es giebt aber einen Werth \(y_1\), den \(y\) nicht mehr in dem Punkte \(a\) erreichen kann, ohne dass auf dem Wege, auf dem dies erfolgt, \(R\) eine Aenderung erfährt, also, da \(R^p\) seinen Anfangswerth wieder annimmt, in \(\varrho R\) übergeht, wo \(\varrho\) eine primitive \(p\)\textsuperscript{te} Wurzel der Einheit ist. Wir bezeichnen mit \(A\) einen bestimmten Weg, auf dem \(y_0\) in \(y_1\) und \(R\) in \(\varrho R\) übergeht.

\NFolio{F02}{257}Wenn sich auf einem beliebigen Wege \(B\), auf dem \(y_0\) ungeändert bleibt, \(R\) in \(\sigma R\) verwandelt, so muss, wofern nicht \(\sigma=1\) ist, \(\varrho=\sigma^\beta\) sein. Durchläuft dann \(x\) erst die Strecke \(B\) in umgekehrter Richtung \(\beta\) Mal und darauf die Strecke \(A\), einen Weg, den wir in leicht verständlicher Weise mit \(B^{-\beta}A\) bezeichnen wollen, so erleidet \(R\) keine Aenderung, während \(y\) von \(y_0\) ausgehend zu \(y_1\) gelangt. Da aber nicht auf demselben Wege \(R\) in sich selbst und \(y_0\) in \(y_1\) übergehen kann, so muss \(\sigma=1\) sein, also \(R\) auf einer Linie, auf der sich \(y_0\) nicht ändert, ebenfalls ungeändert bleiben.

Beschreibt man alle Linien, auf denen \(R\) keine Aenderung erfährt, so möge \(y_0\) in die Werthe
\[y_0,\ y_{01},\ \cdots\ y_{0\,q-1}\]
übergehen. Wenn sich diese auf dem Wege \(A^\alpha\) in
\[y_\alpha,\ y_{\alpha1},\ \cdots\ y_{\alpha\,q-1}\]
verwandeln, so stellen die Grössen \(y_{\alpha\beta}\), falls \(\alpha\) die Zahlen von \(0\) bis \(p-1\) und \(\beta\) die von \(0\) bis \(q-1\) durchläuft, alle Werthe dar, welche \(y\) an der Stelle \(a\) annehmen kann. Denn ist \(B\) ein beliebiger der dem Punkte \(x\) gestatteten Wege, und verwandelt sich \(R\) auf ihm in \(\varrho^\alpha R(\alpha<p)\), so geht \(y_0\) auf dem Wege \(BA^{-\alpha}\), weil \(R\) auf ihm ungeändert bleibt, in \(y_{0\beta}(\beta<q)\) und mithin auf \(B\) in \(y_{\alpha\beta}\) über. Die genannten Werthe sind ferner sämmtlich von einander verschieden. Denn ist \(y_{\alpha\beta}=y_{\gamma\delta}\), und sind \(B_\beta\) und \(B_\delta\) bestimmte Wege, auf denen \(y_0\) in \(y_{0\beta}\) und \(y_{0\delta}\), \(R\) aber in sich selbst übergeht, so bleibt \(y_0\), also auch \(R\), auf der Linie \(B_\beta A^\alpha A^{-\gamma}B_\delta^{-1}\) ungeändert. Da sich folglich \(R\) auf dem Wege \(A^{\alpha-\gamma}\) nicht ändert, so ist \(\alpha=\gamma\). Wenn man aber die Veränderliche mit dem Anfangswerthe \(y_{\alpha\beta}=y_{\alpha\delta}\) von \(y\) den Weg \(A^{-\alpha}\) durchlaufen lässt, so gelangt man zu dem ganz bestimmten Endwerthe \(y_{0\beta}=y_{0\delta}\), und in Folge dieser Gleichung ist \(\beta=\delta\). Die Anzahl der Werthe, welche \(y\) im Punkte \(a\) annehmen kann, ist also \(pq\). Setzen wir voraus, dass sie eine Primzahl ist, so muss \(q=1\) sein, und \(y_0\) auf einem Wege, auf dem \(R\) keine Aenderung erleidet, ebenfalls ungeändert bleiben.

Ist \(B\) ein Weg, auf dem sich \(y_0\), also auch \(R\) nicht ändert, so kehrt \(R\), also auch \(y_0\) auf dem Wege \(A^\alpha BA^{-\alpha}\) zu seinem Anfangswerthe zurück, und daher erfährt \(y_\alpha\) auf dem Wege \(B\) keine Aenderung. Wir gelangen so zu dem Ergebnisse, dass auf einem Wege, auf welchem \(y_0\) und die vor \(R\) stehenden Grössen die Werthe, von denen sie ausgegangen sind, wieder annehmen, auch die anderen \(p-1\) Werthe der Function \(y\) ungeändert bleiben müssen.

\NFolio{F02}{258}Wir lassen jetzt die Schranken, welche wir der Veränderlichkeit des Punktes \(x\) gesetzt haben, allmälig fallen. Ist \(Q\) die Wurzel, welche in der oben bezeichneten Reihe ihren Platz unmittelbar vor \(R\) hat, so sei \(B\) ein Weg, auf dem sich die vor \(Q\) stehenden Grössen nicht ändern. Wenn auf ihm \(y_0\) in \(y_\beta\) und \(y_1\) in \(y_{\alpha+\beta}\) übergeht, so erfahren auf der Linie
\[BA^\alpha B^{-1}A^{-1}=C\]
weder \(y_0\) noch die vor \(R\) stehenden Grössen eine Aenderung, und daher bleiben auch \(y_1\), \(y_2\), \(\ldots\) \(y_{p-1}\) ungeändert. Folglich geht auf der Strecke
\[A^{-1}C^{-1}BA^\alpha=B\]
\(y_2\) in \(y_{2\alpha+\beta}\), mithin \(y_3\) in \(y_{3\alpha+\beta}\) und allgemein \(y_\lambda\) in \(y_{\alpha\lambda+\beta}\) über, wo die Indices nach dem Modul \(p\) zu nehmen sind.

Ist \(P\) die Wurzel, welche den Platz zunächst vor \(Q\) einnimmt, so sei jetzt \(B\) ein Weg, auf dem sich die vor \(P\) stehenden Grössen nicht ändern. Wenn auf ihm \(y_0\) in \(y_\beta\) und \(y_1\) in \(y_{\alpha+\beta}\) übergeht, so erfahren auf der Linie
\[BA^\alpha B^{-1}A^{-1}=C\]
weder \(y_0\) noch die vor \(Q\) stehenden Grössen eine Aenderung. Würde sich \(y_1\) auf ihr ändern, also in \(y_\gamma\) übergehen, dessen Index \(\gamma>1\) ist, so würde sich nach dem eben Bewiesenen \(y_\lambda\) in \(y_{\gamma\lambda}\) verwandeln. Es gäbe dann eine Zahl \(\mu\), welche der Congruenz
\[\gamma\mu+1\equiv\mu\;\mathrm{mod}\;p\]
genügte, und wenn \(y_\mu\) auf der Linie \(B\) in \(y_\nu\) überginge, so würde \(y_\nu\) auf der Strecke
\[B^{-1}CAB=A^\alpha\]
unverändert bleiben, während es sich doch in \(y_{\nu+\alpha}\) verwandelt. Auf der Linie \(C\) nimmt also \(y_1\) seinen Anfangswerth wieder an und folglich auch \(y_2\), \(y_3\), \(\ldots\) \(y_{p-1}\). Daraus schliesst man, wie oben, dass \(y_\lambda\) auf dem Wege \(B\) in \(y_{\alpha\lambda+\beta}\) übergeht.

Indem man so fortfährt, findet man, dass das eben gewonnene Resultat auch richtig bleibt, wenn die Wahl der Linie \(B\) gar keiner Beschränkung unterliegt. Bleiben daher auf irgend einem Wege \(y_0\) und \(y_1\) ungeändert, ist also \(\beta=0\) und \(\alpha=1\), so erfahren auch \(y_2\), \(y_3\), \(\ldots\) \(y_{p-1}\) auf ihm keine Aenderung.

\NFolio{F02}{259}\Head{\SecMark{F02-s2}{§ 2}§. 2.}
Nach einem Fundamentalsatze der Algebra lässt sich jede rationale symmetrische Function der Wurzeln einer algebraischen Gleichung als eine rationale Function der Coefficienten der Gleichung darstellen. Damit aber eine rationale Function der Wurzeln einer Gleichung durch die bekannten Grössen rational ausgedrückt werden könne, ist es nicht immer erforderlich, dass sie symmetrisch sei, d. h. durch keine Substitution der Wurzeln eine Aenderung erfahre. Es genügt schon, wie \emph{Galois} bemerkt hat, wenn sie durch keine Substitution eines gewissen Systems conjugirter Substitutionen, das man daher auch das der Gleichung eigene conjugirte System genannt hat, geändert wird, und diese Bedingung ist nicht nur hinreichend, sondern auch nothwendig. Die Ordnung des so bestimmten conjugirten Systems kann dadurch erniedrigt werden, dass einige irrationale Grössen unter die bekannten aufgenommen, oder, wie \emph{Galois} dies bezeichnet, der Gleichung adjungirt werden. Die Eigenschaften dieses conjugirten Systems, das in der Theorie der durch Wurzelgrössen auflösbaren Gleichungen eine so grosse Rolle spielt, wollen wir für den Fall entwickeln, dass die Coefficienten der Gleichung rationale Functionen einer Variablen sind. Dabei werden wir aber eine andere Definition als die eben erwähnte zu Grunde legen.

Ist \(f(x,y)\) eine ganze Function von \(x\) und \(y\), die als Function der letzteren Variablen betrachtet keinen quadratischen Divisor hat und vom \(n\)\textsuperscript{ten} Grade ist, so nennen wir die Werthe von \(x\), für welche zwei Wurzeln \(y\) der Gleichung \(f(x,y)=0\) einander gleich sind, oder eine unendlich gross ist, die \emph{singulären} Stellen der durch diese Gleichung definirten algebraischen Function \(y\) von \(x\). Unter der \emph{Umgebung} eines bestimmten singulären oder nicht singulären Punktes verstehen wir die Fläche des Kreises, welcher durch den dem Punkte zunächst gelegenen singulären Punkt geht. Ist \(a\) eine beliebige nicht singuläre Stelle, so lassen sich die \(n\) Werthe von \(y\), welche einem Punkte \(x\) in der Umgebung von \(a\) entsprechen, durch \(n\) in dieser Umgebung convergente, nach ganzen Potenzen von \(x-a\) fortschreitende Reihen darstellen. Eine solche Reihe nennen wir nach dem Vorgange des Herrn \emph{Weierstrass} ein \emph{Element} der algebraischen Function \(y\). Beschreibt jetzt \(x\) von \(a\) aus eine geschlossene Linie, die durch keinen singulären \NFolio{F02}{260}Punkt hindurchführt, so kann eins jener \(n\) Functionenelemente, da es nicht aufhören darf, der gegebenen Gleichung Genüge zu leisten, wenn es sich ändert, nur in ein anderes von ihnen übergehen. Es können sich aber nicht zwei verschiedene Wurzeln in dieselbe dritte verwandeln. Denn sonst würde diese auf dem umgekehrten Wege in jede der beiden ersteren übergehen. Eine solche Unbestimmtheit könnte aber nur in dem von uns ausgeschlossenen Falle eintreten, wo der von der Veränderlichen beschriebene Weg durch einen singulären Punkt hindurchführt. Wenn also \(x\) von \(a\) aus eine geschlossene Strecke beschreibt, so erfahren die Wurzeln der betrachteten Gleichung eine bestimmte Substitution. Stellt man sich daher vor, dass \(x\) von \(a\) aus der Reihe nach alle möglichen geschlossenen Linien beschreibt, so ergeben sich für diese Wurzeln eine gewisse Anzahl von Substitutionen. Sind \(S\) und \(T\) zwei derselben, \(A\) und \(B\) die Wege, auf denen sie erhalten werden, so befindet sich auch \(TS\) unter ihnen, da sie auf dem Wege \(AB\) erhalten wird. Mithin bilden diese Substitutionen ein conjugirtes System, das, wie man sich leicht überzeugt, von der Wahl des Ausgangspunktes \(a\) ganz unabhängig ist, und das wir \emph{das conjugirte System der Gleichung \(f(x,y)=0\)} nennen.

Seien \(z\), \(z'\), \(\ldots\) Elemente algebraischer Functionen von \(x\), für die \(a\) kein singulärer Punkt ist, so dass wir sie uns durch Reihen, die nach ganzen Potenzen von \(x-a\) fortschreiten, dargestellt denken können. Lässt man \(x\) von \(a\) aus alle geschlossenen Linien beschreiben, auf denen diese Functionenelemente keine Aenderung erleiden, so erfahren die Wurzeln der gegebenen Gleichung eine gewisse Anzahl von Substitutionen, welche sämmtlich in ihrem conjugirten Systeme enthalten sind. Wenn \(S\) und \(T\) zwei dieser Substitutionen sind, die auf den Wegen \(A\) und \(B\) erhalten werden, so ist auch \(TS\) unter ihnen, da es auf dem Wege \(AB\) erhalten wird, auf dem sich jene Reihen nicht ändern. Mithin bilden diese Substitutionen ein conjugirtes System, welches wir das conjugirte System der Gleichung \(f(x,y)=0\) nennen, wenn ihr die Functionenelemente \(z\), \(z'\), \(\ldots\) \emph{adjungirt} sind. Ehe wir die Eigenschaften des conjugirten Systems einer Gleichung, der mehrere algebraische Functionen adjungirt sind, untersuchen können, müssen wir zwei Hülfssätze aus der Analysis entwickeln, welche für den Fall, dass sich die Anzahl der adjungirten Functionenelemente auf Null reducirt, bekannte Theoreme der Functionentheorie sind.

\NFolio{F02}{261}\Head{\SecMark{F02-s3}{§ 3}§. 3.}
I. \emph{Sind \(y\), \(z\), \(z'\), \(\ldots\) Elemente algebraischer Functionen von \(x\), welche in der Umgebung eines für keine dieser Functionen singulären Punktes \(a\) eindeutig definirt sind, und bleibt \(y\) ungeändert, wenn \(x\) von \(a\) ausgehend alle möglichen geschlossenen durch keinen singulären Punkt hindurchführenden Wege durchläuft, auf denen \(z\), \(z'\), \(\ldots\) keine Aenderung erfahren, so lässt sich \(y\) durch \(x\), \(z\), \(z'\), \(\ldots\) rational ausdrücken.}

II. \emph{Sind \(z\), \(z'\), \(\ldots\) Elemente algebraischer Functionen von \(x\), die in der Umgebung eines nicht singulären Punktes \(a\) eindeutig bestimmt sind, und ist \(f(x,y)\) eine unzerlegbare ganze Function von \(y\), deren Coefficienten rationale Functionen von \(x\), \(z\), \(z'\), \(\ldots\) sind, so giebt es von \(a\) ausgehende geschlossene Wege, auf denen \(z\), \(z'\), \(\ldots\) ungeändert bleiben, und eine in der Umgebung von \(a\) eindeutig definirte Wurzel der Gleichung \(f(x,y)=0\) in eine beliebige andere eben da eindeutig definirte Wurzel derselben Gleichung übergeht.}

Wir nehmen zuerst an, dass nur ein Functionenelement \(z\) gegeben ist. Dies genüge einer irreductiblen Gleichung \(m\)\textsuperscript{ten} Grades, \(\varphi(x,z)=0\), deren übrige Wurzeln in der Umgebung von \(a\) durch die Functionenelemente
\[z_1,\ z_2,\ \ldots\ z_{m-1}\]
dargestellt sein mögen. Da die Gleichung \(\varphi(x,z)=0\) irreductibel ist, so giebt es nach einem zuerst von \emph{Puiseux} aufgestellten und bewiesenen Satze \(m-1\) Wege
\[A_1,\ A_2,\ \ldots\ A_{m-1},\]
auf denen \(z\) in die anderen Wurzeln übergeht. Auf ihnen möge sich \(y\) in
\[y_1,\ y_2,\ \cdots\ y_{m-1}\]
verwandeln, wo \(y_\alpha\) nicht von \(y_\beta\) verschieden zu sein braucht. Beschreibt \(x\) von \(a\) ausgehend eine beliebige geschlossene Linie \(A\), und gelangt \(z_\alpha\) auf ihr zu dem Werthe \(z_\beta\), so erfährt \(z\) und daher der Voraussetzung nach auch \(y\) auf dem Wege \(A_\alpha AA_\beta^{-1}=B\) keine Aenderung. Auf der Strecke \(A=A_\alpha^{-1}BA_\beta\) geht also \(y_\alpha\) in \(y_\beta\) und demnach \(z_\alpha^\lambda y_\alpha\) in \(z_\beta^\lambda y_\beta\) über. Wenn daher \(x\) den Weg \(A\) durchläuft, so werden die Grössen
\[z^\lambda y,\ z_1^\lambda y_1,\ \ldots\ z_{m-1}^\lambda y_{m-1}\]
in derselben Weise unter einander vertauscht, wie
\[z,\ z_1,\ \ldots\ z_{m-1}.\] \NFolio{F02}{262}Da mithin die algebraische Function
\[z^\lambda y+z_1^\lambda y_1+\cdots+z_{m-1}^\lambda y_{m-1}=t_\lambda\]
auf keinem der von \(a\) ausgehenden geschlossenen Wege eine Aenderung erleidet, so muss sie eine rationale Function von \(x\) sein. Wird in den \(m\) Gleichungen, welche aus der eben gefundenen erhalten werden, indem der Zahl \(\lambda\) die Werthe von \(0\) bis \(m-1\) ertheilt werden, \(z_\alpha\) mit \(z_\beta\) vertauscht, so vertauschen sich nur die Werthe, die sich aus ihnen für \(y_\alpha\) und \(y_\beta\) berechnen lassen, während der Werth, der sich aus ihnen für \(y\) ergiebt, ungeändert bleibt. Daher ist \(y\) eine symmetrische Function von
\[z_1,\ z_2,\ \cdots\ z_{m-1},\]
den Wurzeln der Gleichung
\[\frac{\varphi(x,s)}{s-z}=0,\]
und lässt sich folglich durch \(x\) und \(z\) rational ausdrücken.

Um jetzt den zweiten Satz für den Fall zu beweisen, dass nur ein Functionenelement adjungirt ist, nehmen wir an, es seien
\[y_1,\ y_2,\ \cdots\ y_{n-1}\]
diejenigen Wurzeln der Gleichung \(f(x,y)=0\), in welche ihre Wurzel \(y\) übergehen kann, ohne dass \(z\) sich ändert, und
\[A_1,\ A_2,\ \ldots\ A_{n-1}\]
bestimmte Wege, auf denen sich \(y\) unter der genannten Bedingung in diese Wurzeln verwandelt. Ist dann \(A\) irgend ein Weg, auf dem sich \(z\) nicht ändert, so ist auch \(A_\alpha A\) ein solcher Weg. Da mithin \(y\) auf ihm in eine der Wurzeln
\[y,\ y_1,\ \cdots\ y_{n-1}\]
etwa in \(y_\beta\) übergeht, so gelangt \(y_\alpha\) auf der Strecke \(A\) zu dem Werthe \(y_\beta\). Da ferner auf dieser Linie keine zwei Wurzeln in dieselbe dritte übergehen können, so erfahren jene \(n\) Wurzeln auf ihr eine bestimmte Substitution. Daher bleibt eine symmetrische Function derselben auf jedem Wege, auf dem \(z\) keine Aenderung erleidet, ebenfalls ungeändert und ist mithin eine rationale Function von \(x\) und \(z\). Daher genügen sie einer Gleichung \(n\)\textsuperscript{ten} Grades, deren Coefficienten rational durch \(x\) und \(z\) ausdrückbar sind. Da aber der Annahme nach \(f(x,y)\) keinen Divisor hat, dessen Coefficienten rationale Functionen von \(x\) und \(z\) sind, so muss die Gleichung \(f(x,y)=0\) vom \(n\)\textsuperscript{ten} Grade sein, und mithin \(y\), ohne dass \(z\) eine Aenderung erfährt, in jede andere Wurzel derselben übergehen können.

\NFolio{F02}{263}Jetzt möge der Gleichung für \(y\) bereits ein Functionenelement \(z'\) adjungirt sein, und ihr ein neues, \(z\), adjungirt werden, eine Wurzel einer irreductiblen Gleichung \(m\)\textsuperscript{ten} Grades \(\varphi(x,\penalty300 z',\penalty300 z)=0\). Mit Benutzung des eben bewiesenen Satzes, dass es Wege giebt, auf denen \(z\), ohne dass \(z'\) sich ändert, in jede andere Wurzel dieser Gleichung übergeht, ergiebt sich auf dieselbe Weise wie oben, dass
\[yz^\lambda+y_1z_1^\lambda+\cdots+y_{m-1}z_{m-1}^\lambda=t_\lambda\]
auf allen geschlossenen Wegen, auf denen \(z'\) keine Aenderung erfährt, ungeändert bleibt und mithin eine rationale Function von \(x\) und \(z'\) ist. Daraus folgt wieder leicht, dass sich \(y\) durch \(x\), \(z\) und \(z'\) rational ausdrücken lässt. Mit Hülfe dieses Satzes wird dann der zweite Satz für den Fall bewiesen, dass zwei Functionenelemente adjungirt sind, mit dessen Hülfe der erste für den Fall, dass drei adjungirt sind, u. s. w.

\Head{\SecMark{F02-s4}{§ 4}§. 4.}
Wenn die Substitutionen eines conjugirten Systems es gestatten, ein Element an die Stelle jedes andern zu setzen, so nennen wir nach \emph{Cauchy} das System \emph{transitiv}, im entgegengesetzten Falle \emph{intransitiv}. Wenn die Substitutionen es gestatten, \(\mu\) bestimmte Elemente auf die Plätze von \(\mu\) beliebigen andern zu bringen, so nennen wir das System \(\mu\) \emph{Mal transitiv}. Mit Benutzung dieser Ausdrücke lässt sich der zweite Satz des vorigen Paragraphen auch folgendermassen aussprechen:

I. \emph{Das conjugirte System einer irreductiblen Gleichung ist transitiv.}

Ist die Gleichung \(f(x,y)=0\) aber reductibel, und ist \(g(x,y)\) ein irreductibler Divisor ihrer linken Seite, so kann eine Wurzel der Gleichung \(g(x,y)=0\) auf Wegen, auf denen sich die adjungirten Irrationalen nicht ändern, dieser Gleichung zu genügen nicht aufhören und daher nur in eine andere Wurzel derselben Gleichung übergehen. Denn nach einem Satze der Functionentheorie müssen mehrere in der Umgebung eines bestimmten Punktes definirte Functionenelemente, zwischen denen eine algebraische Gleichung besteht, dieselbe auch noch befriedigen, wenn die Veränderliche einen beliebigen Weg durchläuft, welcher durch keine Stelle hindurchführt, an der für eins jener Functionenelemente die Entwickelbarkeit nach ganzen positiven Potenzen der Aenderungen der Variablen aufhört. Wenn also \(f(x,y)\) keinen quadratischen Divisor hat, so kann sich eine Wurzel \NFolio{F02}{264}der Gleichung \(f(x,y)=0\)\Sic{f014} nicht in eine Wurzel der Gleichung \(\frac{f(x,y)}{g(x,y)}=0\) verwandeln, und mithin ist das conjugirte System einer reductiblen Gleichung, die nicht für alle Werthe der Veränderlichen zwei gleiche Wurzeln hat, intransitiv. Daher lässt der vorige Satz folgende Umkehrung zu:

II. \emph{Wenn das conjugirte System einer Gleichung, deren linke Seite keinen quadratischen Divisor hat, transitiv ist, so ist die Gleichung irreductibel.}

Nach einem Satze von \emph{Cauchy} ist die Ordnung \(m\) eines \(\mu\) Mal transitiven Systems conjugirter Substitutionen von \(n\) Elementen ein Vielfaches von \(n(n-1)\ldots(n-\mu+1)\) und die des conjugirten Systems, welches von den \(\mu\) bestimmte Elemente nicht verrückenden Substitutionen jenes Systems gebildet wird, gleich \(\frac{m}{n(n-1)\ldots(n-\mu+1)}\). Daraus fliesst der Satz:

III. \emph{Die Ordnung des conjugirten Systems einer irreductiblen Gleichung ist ein Vielfaches ihres Grades, und wird, wenn ihr eine ihrer Wurzeln adjungirt wird, durch ihren Grad getheilt.}

Aus dem Satze von \emph{Cauchy} über die Zahlen, welche die Ordnung eines intransitiven Systems darstellen können, ergiebt sich ferner:

IV. \emph{Die Ordnung des conjugirten Systems einer reductiblen Gleichung ohne quadratischen Theiler ist durch die Ordnungen der conjugirten Systeme ihrer irreductiblen Divisoren theilbar und in dem Producte dieser Ordnungen enthalten.}

Eine Verallgemeinerung der drei ersten Theoreme dieses Paragraphen bildet der leicht zu beweisende Satz:

V. \emph{Wenn zwischen den ersten \(\lambda+1(\lambda=0,\penalty300 1,\penalty300 \ldots\mu-1)\) von \(\mu\) Wurzeln einer Gleichung \(n\)\textsuperscript{ten} Grades keine Gleichung besteht, die in Bezug auf die \((\lambda+1)\)\textsuperscript{te} von einem geringeren als dem \((n-\lambda)\)\textsuperscript{ten} Grade ist, so ist das conjugirte System der Gleichung \(\mu\) Mal transitiv, und seine Ordnung ist ein Vielfaches von \(n(n-1)\ldots(n-\mu+1)\) und wird, wenn der Gleichung jene \(\mu\) Wurzeln adjungirt werden, durch \(n(n-1)\ldots(n-\mu+1)\) getheilt. Wenn dann zwischen jenen \(\mu\) Wurzeln und einer \((\mu+1)\)\textsuperscript{ten} eine Gleichung besteht, die in Bezug auf diese von einem geringeren als dem \((n-\mu)\)\textsuperscript{ten} Grade ist, so ist das System genau \(\mu\) Mal transitiv.}

Den Schluss dieser Reihe von Sätzen bildet endlich das Theorem:

VI. \emph{Damit das conjugirte System einer Gleichung \(n\)\textsuperscript{ten} Grades von} \NFolio{F02}{265}\emph{der Ordnung \(1\ldotp2\ldots n\) sei, ist erforderlich und hinreichend, dass eine bestimmte Wurzel nicht durch weniger als \(n-1\) andere rational ausgedrückt werden könne.}

\Head{\SecMark{F02-s5}{§ 5}§. 5.}
Der Gleichung \(n\)\textsuperscript{ten} Grades \(f(x,y)=0\), die keinen quadratischen Divisor habe, mögen mehrere Elemente algebraischer Functionen, \(z'\), \(z''\), \(\ldots\), adjungirt sein, welche in der Umgebung eines Punktes \(a\) eindeutig definirt sind, den wir so wählen, dass er für keine der im Laufe der Untersuchung vorkommenden algebraischen Functionen eine Singularität besitzt. Dann darf die Veränderliche \(x\) im Folgenden nur solche von \(a\) ausgehenden geschlossenen Linien durchlaufen, die durch keinen singulären Punkt gehen, und auf denen die der Gleichung bereits adjungirten Irrationalen keine Aenderung erfahren. Sei \(\varphi(x,z)=0\) eine irreductible Gleichung \(m\)\textsuperscript{ten} Grades, deren Coefficienten rationale Functionen von \(x\), \(z'\), \(z''\), \(\ldots\) sind, \(z_0\) ein dieser Gleichung genügendes, in der Umgebung von \(a\) eindeutig definirtes Functionenelement. Wird jetzt der Gleichung \(f(x,y)=0\) noch die Irrationale \(z_0\) adjungirt, so möge \(\Gamma\) ihr conjugirtes System werden.

Durchläuft der Punkt \(x\) alle ihm gestatteten Wege, auf denen die Wurzeln der Gleichung \(f(x,y)=0\) sämmtlich ungeändert bleiben, so geht \(z_0\) in eine bestimmte Anzahl anderer Wurzeln der Gleichung \(\varphi(x,z)=0\) über, die wir mit
\[z_0,\ z_{01},\ \cdots\ z_{0q-1}\tag{\(Z_0\)}\]
bezeichnen wollen. Sei \(B_\beta\) ein bestimmter Weg, auf dem sich \(z_0\) in \(z_{0\beta}\) verwandelt, ohne dass die Wurzeln der Gleichung \(f(x,y)=0\) eine Aenderung erfahren. Enthält die Gruppe \(Z_0\) die Wurzeln nicht sämmtlich, so sei \(z_1\) eine der übrigen Wurzeln. Da die Gleichung \(\varphi(x,z)=0\) irreductibel ist, so giebt es einen Weg \(A_1\), auf dem \(z_0\) in \(z_1\) übergeht. Auf diesem mögen sich die Wurzeln der Gruppe \(Z_0\) in
\[z_1,\ z_{11},\ \cdots\ z_{1q-1}\tag{\(Z_1\)}\]
verwandeln. Indem man so fortfährt, bringt man die Wurzeln der Gleichung \(\varphi(x,z)=0\) in \(p\) Gruppen:\NFolio{F02}{266}
\[\begin{array}{lllll}z_0,&z_{01},&\ldots&z_{0q-1},&(Z_0)\\ z_1,&z_{11},&\ldots&z_{1q-1},&(Z_1)\\ \dots&\dots&\dots&\dots&\dots\\ z_{p-1},&z_{p-11},&\ldots&z_{p-1q-1}.&(Z_{p-1})\end{array}\]
Dabei ist angenommen, dass die erste Wurzel \(z_\alpha\) der Gruppe \(Z_\alpha\) nicht in einer der vorhergehenden Gruppen enthalten ist, und dass sich die Gruppe \(Z_\alpha\) aus \(Z_0\) ergiebt, indem \(x\) einen bestimmten Weg \(A_\alpha\) durchläuft.

Besteht nun die Gleichung \(z_{\alpha\beta}=z_{\gamma\delta}\), in der wir \(\alpha\) als nicht kleiner als \(\gamma\) voraussetzen dürfen, so bleibt \(z_0\) auf dem Wege \(B_\beta A_\alpha A_\gamma^{-1}B_\delta^{-1}\) ungeändert, und daher werden die Wurzeln der Gleichung \(f(x,y)=0\) auf ihm einer Substitution \(T\) des conjugirten Systems \(\Gamma\) unterworfen. Da sich diese Wurzeln aber auf den Wegen \(B_\beta\) und \(B_\delta\) nicht ändern, so müssen sie die Substitution \(T\) auf dem Wege \(A_\alpha A_\gamma^{-1}\) erfahren. Nun giebt es aber einen Weg \(B\), auf dem die Substitution \(T\) erhalten wird, ohne dass \(z_0\) sich ändert. Da dann die Wurzeln der Gleichung \(f(x,y)=0\) auf der Strecke \(B^{-1}A_\alpha A_\gamma^{-1}\) keine Aenderung erleiden, so geht \(z_0\) auf ihr in eine Wurzel \(z_{0\lambda}\) der Gruppe \(Z_0\) über, mithin auf der Strecke \(B^{-1}A_\alpha\) in \(z_{\gamma\lambda}\), und daher ist \(z_\alpha=z_{\gamma\lambda}\). Nun ist \(\alpha\) nicht kleiner als \(\gamma\), und wenn \(\alpha\) grösser ist als \(\gamma\), so ist \(z_\alpha\) nicht in der Gruppe \(Z_\gamma\) enthalten. Daher ist \(\alpha=\gamma\) und \(z_{\alpha\beta}=z_{\alpha\delta}\). Da aber zwei verschiedene Wurzeln, \(z_{0\beta}\) und \(z_{0\delta}\), auf dem Wege \(A_\alpha\) nicht in dieselbe dritte \(z_{\alpha\beta}=z_{\alpha\delta}\) übergehen können, so muss \(\beta=\delta\) sein. Mithin kommt in jenen \(p\) Gruppen von je \(q\) Functionenelementen keine Wurzel der Gleichung \(m\)\textsuperscript{ten} Grades \(\varphi(x,z)=0\) öfter als ein Mal vor, und daher ist \(m=pq\).

Ist \(B\) ein bestimmter Weg, auf dem, ohne dass die Wurzeln der Gleichung \(f(x,y)=0\) eine Substitution erfahren, \(z_0\) in \(z'_0\) übergeht, und ist \(A\) irgend ein Weg, auf dem \(z_0\) ungeändert bleibt, so erleidet \(z'_0\) auf der Strecke \(B^{-1}AB\) keine Aenderung. Auf ihr wird aber dieselbe Substitution der \(y\) erhalten wie auf \(A\). Ist aber \(A'\) ein beliebiger Weg, auf dem sich \(z'_0\) nicht ändert, so ist \(BA'B^{-1}\) ein Weg, auf dem \(z_0\) ungeändert bleibt, und dieselbe Substitution der \(y\) wie auf \(A'\) erhalten wird. Daher wird der Gleichung \(f(x,y)=0\) dasselbe conjugirte System \(\Gamma\) eigen, welche Wurzel der Gruppe \(Z_0\) ihr auch adjungirt wird.

Ist \(A\) ein Weg, auf dem \(z_{\alpha\beta}\) keine Aenderung erleidet, so bleibt \(z_{0\beta}\) auf der Strecke \(A_\alpha AA_\alpha^{-1}=B\) ungeändert, und folglich werden die \(y\) auf ihr einer Substitution \(T\) des Systems \(\Gamma\) unterworfen. Ist also \(S_\alpha\) die auf dem \NFolio{F02}{267}Wege \(A_\alpha\) erhaltene Substitution, so erfahren die \(y\) auf der Strecke \(A=A_\alpha^{-1}BA_\alpha\) die Substitution \(S_\alpha TS_\alpha^{-1}\). Alle Substitutionen von dieser Form bilden aber ein dem Systeme \(\Gamma\) ähnliches conjugirtes System \(\Gamma_\alpha\), das von dem Werthe von \(\beta\) ganz unabhängig ist. Das Ergebniss der bisherigen Erwägungen lässt sich so aussprechen:

I. \emph{Die Wurzeln der Gleichung \(\varphi(x,z)=0\) zerfallen in \(p\) Gruppen von je \(q\) Wurzeln. Das conjugirte System, das der Gleichung \(f(x,y)=0\) eigen wird, wenn ihr eine Wurzel der irreductiblen Hülfsgleichung adjungirt wird, ist für alle Wurzeln einer Gruppe dasselbe. Die \(p\) conjugirten Systeme, welche erhalten werden, wenn aus jeder Gruppe eine Wurzel adjungirt wird, sind einander ähnlich.}

Dieses Theorem ist das erste einer Reihe von vier Sätzen. Um den Zusammenhang derselben deutlicher hervortreten zu lassen, sprechen wir es noch einmal in einer anderen Form aus:

II. \emph{Durchläuft \(x\) alle Wege, auf denen eine Wurzel der Gruppe \(Z_\alpha\) ungeändert bleibt, so erfahren die Wurzeln der Gleichung \(f(x,y)=0\) alle Substitutionen des conjugirten Systems \(\Gamma_\alpha\) und keine anderen.}

Daran schliesst sich zunächst der Satz:

III. \emph{Durchläuft \(x\) alle Wege, auf denen die Wurzeln der Gleichung \(f(x,y)=0\) keine Aenderung erfahren, so geht eine Wurzel der Gruppe \(Z_\alpha\) in jede andere derselben Gruppe, aber in keine einer andern Gruppe über.}

Ist \(B\) ein bestimmter Weg, auf dem, ohne dass die \(y\) eine Substitution erfahren, \(z_0\) in die Wurzel \(z'_0\) der Gruppe \(Z_0\) übergeht, und ist \(A\) irgend ein Weg, auf dem die \(y\) keine Aenderung erleiden, so bleiben sie auch auf der Strecke \(BA\) ungeändert, und daher geht \(z_0\) auf ihr in eine Wurzel \(z''_0\) der Gruppe \(Z_0\) über. Auf der Strecke \(A\) muss sich also \(z'_0\) in \(z''_0\) verwandeln. Da demnach auf einem Wege, auf dem die \(y\) keine Substitution erfahren, eine Wurzel der Gruppe \(Z_0\) nur in eine andere derselben Gruppe übergehen kann, so muss sich \(z_{0\beta}\) auf der Strecke \(A_\alpha BA_\alpha^{-1}\) in \(z_{0\gamma}\), und daher \(z_{\alpha\beta}\) auf \(B\) in \(z_{\alpha\gamma}\) verwandeln. Sind ferner \(z_{\alpha\beta}\) und \(z_{\alpha\gamma}\) zwei beliebige Wurzeln der Gruppe \(Z_\alpha\), so geht auf dem Wege \(A_\alpha^{-1}B_\beta^{-1}B_\gamma A_\alpha\), auf dem sich die \(y\) nicht ändern, \(z_{\alpha\beta}\) in \(z_{\alpha\gamma}\) über.

IV. \emph{Durchläuft \(x\) alle Wege, auf denen die Wurzeln der Gruppe \(Z_\alpha\) in einander übergehen, so erfahren die Wurzeln der Gleichung \(f(x,y)=0\) alle Substitutionen des conjugirten Systems \(\Gamma_\alpha\) und keine anderen.}

\NFolio{F02}{268}Ist \(A\) irgend ein Weg, auf dem eine Wurzel der Gruppe \(Z_\alpha\) in eine beliebige andere derselben Gruppe übergeht, so giebt es einen Weg \(B\), auf dem dasselbe geschieht, ohne dass die \(y\) sich ändern. Dann bleibt jene Wurzel auf der Strecke \(AB^{-1}\) ungeändert, und daher erfahren die \(y\) auf ihr, also auch auf \(A\), eine Substitution des Systems \(\Gamma_\alpha\).

V. \emph{Durchläuft \(x\) alle Wege, auf denen die Wurzeln der Gleichung \(f(x,y)=0\) eine Substitution des conjugirten Systems \(\Gamma_\alpha\) erfahren, so geht eine Wurzel der Gruppe \(Z_\alpha\) in jede andere derselben Gruppe, aber in keine einer andern Gruppe über.}

Ist \(A\) irgend ein Weg, auf dem eine Substitution des Systems \(\Gamma_\alpha\) erhalten wird, so giebt es einen Weg \(B\), auf dem dasselbe geschieht, ohne dass \(z_{\alpha\beta}\) sich ändert. Dann bleiben auf der Strecke \(B^{-1}A\) die \(y\) ungeändert, und daher geht \(z_{\alpha\beta}\) auf ihr, also auch auf \(A\) in eine andere Wurzel der Gruppe \(Z_\alpha\) über.

\Head{\SecMark{F02-s6}{§ 6}§. 6.}
I. \emph{Wenn eine irreductible Gleichung dadurch reductibel wird, dass ihr alle Wurzeln einer anderen Gleichung adjungirt werden, so sind die irreductiblen Gleichungen, in die sie zerfällt, alle von demselben Grade. Die Coefficienten jeder von diesen Gleichungen lassen sich ohne Benutzung der Wurzeln der Hülfsgleichung durch eine ihrer eigenen Wurzeln rational ausdrücken.}

Nach dem Satze III \Go{de-F02-s5}{§. 5} kann eine Wurzel der Gruppe \(Z_\alpha\) nur in eine andere Wurzel derselben Gruppe übergehen, wenn der irreductiblen Gleichung \(\varphi(x,z)=0\) alle Wurzeln der Gleichung \(f(x,y)=0\) adjungirt werden. Eine symmetrische Function der in der Gruppe \(Z_\alpha\) enthaltenen Wurzeln bleibt mithin auf allen Wegen, die dem Punkte \(x\) dann noch gestattet sind, ungeändert und lässt sich daher durch \(x\) und die adjungirten Functionenelemente rational ausdrücken. Folglich genügen die Wurzeln der Gruppe \(Z_\alpha\) einer Gleichung \(q\)\textsuperscript{ten} Grades, deren Coefficienten rationale Functionen von \(x\) und den adjungirten Functionenelementen sind, und die irreductibel ist, weil eine Wurzel der Gruppe \(Z_\alpha\), ohne dass sich die \(y\) ändern, in jede andere Wurzel derselben Gruppe übergehen kann. Durchläuft \(x\) irgend einen Weg, auf dem \(z_{\alpha\beta}\) ungeändert bleibt, so erfahren die \(y\) eine Substitution des conjugirten Systems \(\Gamma_\alpha\), und mithin geht jede Wurzel \NFolio{F02}{269}der Gruppe \(Z_\alpha\) in eine andere derselben Gruppe über. Daher erleiden die Coefficienten der Gleichung \(q\)\textsuperscript{ten} Grades, welcher die Wurzeln der Gruppe \(Z_\alpha\) genügen, auf einem Wege, auf dem sich \(z_{\alpha\beta}\) nicht ändert, ebenfalls keine Aenderung und lassen sich also durch \(x\) und \(z_{\alpha\beta}\) rational ausdrücken. Aus den beiden Theilen des eben bewiesenen Satzes lassen sich zwei Folgerungen ziehen:

II. \emph{Wenn eine irreductible Gleichung, deren Grad eine Primzahl ist, dadurch reductibel wird, dass ihr alle Wurzeln einer andern Gleichung adjungirt werden, so wird sie dadurch aufgelöst.}

III. \emph{Wenn eine Gleichung, deren conjugirtes System mehr als ein Mal transitiv ist, dadurch reductibel wird, dass ihr alle Wurzeln einer andern Gleichung adjungirt werden, so wird sie dadurch aufgelöst.}

Denn wäre \(q>1\), so müsste, wie eben gezeigt ist, auf einem Wege, auf dem eine Wurzel \(z_\alpha\) der Gruppe \(Z_\alpha\) ungeändert bleibt, eine andere in ihr enthaltene Wurzel \(z'_\alpha\) wieder in eine derselben Gruppe angehörige Wurzel übergehen. Da aber das conjugirte System der Gleichung \(\varphi(x,z)=0\) mehr als ein Mal transitiv ist, so giebt es einen Weg, auf dem \(z_\alpha\) in sich selbst und \(z'_\alpha\) in eine beliebige andere Wurzel dieser Gleichung übergeht. Mithin müsste \(q=m\) sein, was der Voraussetzung widerspricht.

IV. \emph{Zerfällt die linke Seite einer irreductiblen Gleichung, wenn ihr alle Wurzeln einer andern Gleichung adjungirt werden, in \(p\) unzerlegbare Factoren, so wird die Ordnung des conjugirten Systems der letzteren, wenn ihr eine Wurzel der ersteren adjungirt wird, durch \(p\) getheilt.}

Ist \(A\) ein beliebiger Weg, und ist \(z_{\alpha\beta}\) die Wurzel, in welche \(z_0\) auf ihm übergeht, so erfolgt auf der Strecke \(AA_\alpha^{-1}=B\), weil sich \(z_0\) auf ihr in \(z_{0\beta}\) verwandelt, eine Substitution \(T\) des Systems \(\Gamma\). Ist also \(S_\alpha\) die auf \(A_\alpha\) erhaltene Substitution, so erfahren die \(y\) auf dem Wege \(A=BA_\alpha\) die Substitution \(S_\alpha T\). Sind ferner \(T\) und \(T'\) zwei Substitutionen von \(\Gamma\), und ist \(S_\alpha T=S_\beta T'\), so ergiebt sich auf dem Wege \(A_\alpha A_\beta^{-1}\) die Substitution \(S_\beta^{-1}S_\alpha=T'T^{-1}\), die in dem Systeme \(\Gamma\) enthalten ist. Also geht \(z_0\) auf ihm in eine Wurzel \(z_{0\gamma}\) der Gruppe \(Z_0\) und mithin auf \(A_\alpha\) in \(z_{\beta\gamma}\) über. Folglich ist \(\alpha=\beta\) und daher auch \(T=T'\). Sind demnach
\[T_0,\ T_1,\ \ldots\ T_{r-1}\]
die Substitutionen von \(\Gamma\), so besteht das conjugirte System der Gleichung \(f(x,y)=0\) aus den Substitutionen\NFolio{F02}{270}
\[\begin{array}{cccc} T_0, & T_1, & \ldots & T_{r-1}, \\ S_1T_0, & S_1T_1, & \ldots & S_1T_{r-1}, \\ \dots & \dots & \dots & \dots \\ S_{p-1}T_0, & S_{p-1}T_1, & \ldots & S_{p-1}T_{r-1}, \end{array}\]
und mithin ist seine Ordnung gleich \(pr\). Damit ist die Behauptung erwiesen, in welcher der Satz III \Go{de-F02-s4}{§. 4} als ein specieller Fall enthalten ist. Eine interessante Anwendung dieser beiden Theoreme giebt der folgende Satz:

V. \emph{Wenn eine irreductible Gleichung, deren Grad \(n\) eine Primzahl ist, dadurch reductibel wird, dass ihr eine Wurzel einer irreductiblen Gleichung \(m\)\textsuperscript{ten} Grades adjungirt wird, so ist \(n\) ein Divisor von \(m\).}

Die Ordnung des conjugirten Systems der irreductiblen Gleichung \(n\)\textsuperscript{ten} Grades ist durch \(n\) theilbar. Zerfällt sie, wenn ihr eine Wurzel einer irreductiblen Hülfsgleichung \(m\)\textsuperscript{ten} Grades adjungirt wird, in mehrere irreductible Factoren von den Graden \(a\), \(b\), \(c\), \(\ldots\), so ist, wie leicht zu sehen, die Ordnung des conjugirten Systems der nunmehr reductiblen Gleichung ein Divisor von \(1\ldotp 2\ldots a\ldotp 1\ldotp 2\ldots b\ldotp 1\ldotp 2\ldots c\ldots\) und mithin, da \(n\) eine Primzahl ist, und \(a\), \(b\), \(c\), \(\ldots\) sämmtlich kleiner als \(n\) sind, nicht mehr durch \(n\) theilbar. Nun ist aber die Ordnung des ihr gegenwärtig eigenen conjugirten Systems ein Divisor der Ordnung des ihr vorher eigenen. Also muss die letztere dadurch, dass der Gleichung \(n\)\textsuperscript{ten} Grades die Wurzel der Hülfsgleichung adjungirt ist, durch ein Vielfaches von \(n\) getheilt worden sein. Die Zahl, durch welche sie getheilt wird, ist aber ein Divisor von \(m\), und daher muss auch \(n\) in \(m\) enthalten sein.

VI. \emph{Wenn sich das conjugirte System einer Gleichung, \(G\), dadurch auf das conjugirte System \(\Gamma\) reducirt, dass ihr alle Wurzeln einer andern Gleichung adjungirt werden, so wird das System \(\Gamma\) dadurch nicht geändert, dass in den Cyclen aller seiner Substitutionen irgend eine Substitution von \(G\) ausgeführt wird.}

Ist \(A\) ein beliebiger der dem Punkte \(x\) gestatteten Wege und \(B\) ein Weg, auf dem ausser den bereits adjungirten Irrationalen noch die Wurzeln der Hülfsgleichung ungeändert bleiben, so wird auf \(A\) eine Substitution \(S\) von \(G\) und auf \(B\) eine Substitution \(T\) von \(\Gamma\) erhalten. Da die Wurzeln der Hülfsgleichung auf der Strecke \(A^{-1}BA\) ebenfalls keine Aenderung erleiden, so muss die auf ihr bewirkte Substitution \(STS^{-1}\) in dem Systeme \(\Gamma\) enthalten sein. Diese wird aber bekanntlich erhalten, indem die Substitution \(S\) in den Cyclen von \(T\) ausgeführt wird.

\NFolio{F02}{271}VII. \emph{Wenn sich das conjugirte System einer Gleichung, \(G\), dadurch auf das conjugirte System \(\Gamma\) reducirt, dass ihr eine Wurzel einer irreductiblen Gleichung adjungirt wird, und wenn sich alle Wurzeln der letzteren durch eine von ihnen rational ausdrücken lassen, so wird das System \(\Gamma\) dadurch nicht geändert, dass in den Cyclen aller seiner Substitutionen irgend eine Substitution von \(G\) ausgeführt wird.}

Sind \(z_0\) und \(z_1\) zwei Wurzeln der irreductiblen Hülfsgleichung, so giebt es einen Weg \(A\), auf dem \(z_0\) in \(z_1\) übergeht. Auch kann eine Zahl \(r\) von der Beschaffenheit gefunden werden, dass \(z_0\) auf \(A^r\) zu ihrem Anfangswerthe zurückkehrt. Ist dann \(B\) irgend ein Weg, auf dem \(z_1\) keine Aenderung erleidet, so bleibt, wenn die Veränderliche die Linie \(ABA^{-1}=C\) beschreibt, \(z_0\) ungeändert, also auch \(z_1\), falls es sich durch \(x\) und \(z_0\) rational ausdrücken lässt. Mithin erfährt \(z_0\) und daher auch \(z_1\) auf der Strecke \(ACA^{-1}=A^2BA^{-2}\) ebenfalls keine Aenderung. Da folglich \(z_1\) auf der Linie \(A^{r-1}BA^{-(r-1)}\), wie eine wiederholte Anwendung dieses Schlusses zeigt, in sich selbst, auf \(A^{r-1}\) aber in \(z_0\) übergeht, so muss \(z_0\) auf einem Wege \(B\), auf dem \(z_1\) keine Aenderung erfährt, ebenfalls ungeändert bleiben.

Nun sind der Annahme nach alle Wurzeln der Hülfsgleichung rationale Functionen von \(x\) und \(z_0\). Beschreibt also die Veränderliche alle Linien, auf denen eine dieser Wurzeln keine Aenderung erleidet, so hat sie auch alle Wege durchlaufen, auf denen alle Wurzeln ihre Anfangswerthe wieder annehmen. Mithin reducirt sich das conjugirte System einer Gleichung \(G\), wenn ihr eine Wurzel der Hülfsgleichung adjungirt wird, auf das nämliche conjugirte System \(\Gamma\), wie wenn ihr alle Wurzeln derselben adjungirt werden, und damit ist der behauptete Satz auf den vorigen zurückgeführt.

VIII. \emph{Das conjugirte System, das einer Gleichung eigen wird, wenn ihr eine rationale Function ihrer Wurzeln adjungirt wird, besteht aus denjenigen Substitutionen des ihr vorher eigenen conjugirten Systems, durch welche jene Function nicht geändert wird.}

Dieser Satz ist eine unmittelbare Folge der Definition, die von dem conjugirten Systeme einer Gleichung, der gewisse algebraische Functionen adjungirt sind, aufgestellt worden ist. Es bleibt also noch übrig, die Uebereinstimmung dieser Definition mit der von \emph{Galois} gegebenen nachzuweisen. Dies geschieht durch den Satz:

IX. \emph{Jede rationale Function der Wurzeln einer Gleichung, welche} \NFolio{F02}{272}\emph{durch die Substitutionen ihres conjugirten Systems nicht geändert wird, lässt sich durch die bekannten Grössen rational ausdrücken, und jede rationale Function der Wurzeln, welche sich durch die bekannten Grössen rational ausdrücken lässt, wird durch die Substitutionen ihres conjugirten Systems nicht geändert.}

Wenn die Veränderliche von einem nicht singulären Punkte aus alle geschlossenen Strecken durchläuft, die ihr gestattet sind, so erfahren die Wurzeln der gegebenen Gleichung die Substitutionen ihres conjugirten Systems. Eine rationale Function der Wurzeln, welche durch diese Substitutionen nicht geändert wird, ist folglich eine algebraische Function, die auf allen geschlossenen Linien ihren ursprünglichen Werth wieder erlangt, und mithin eine rationale Function der unabhängigen Variablen und der adjungirten Irrationalen. Lässt sich umgekehrt eine rationale Function der Wurzeln durch die bekannten Grössen rational ausdrücken, so erfährt sie auf keinem Wege, den die Veränderliche durchlaufen darf, und da die Wurzeln der gegebenen Gleichung auf solchen Wegen allen Substitutionen ihres conjugirten Systems unterworfen werden, durch keine dieser Substitutionen eine Aenderung.

Berlin, im October 1871.

\selectlanguage{german}\frenchspacing
\UnitStart{F03}{1}{1873a. Integration der linearen Differentialgleichungen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 76 (1873), pp.~214–235}
\ChapTitle{Ueber die Integration der linearen Differentialgleichungen durch Reihen}
\NFolio{F03}{214}Wenn alle Integrale einer homogenen linearen Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung in der Umgebung einer bestimmten Stelle, für die wir der Einfachheit halber den Nullpunkt der Constructionsebene wählen wollen, die Eigenschaft haben, mit einer gewissen Potenz der Variablen \(x\) multiplicirt, endlich zu bleiben, so muss dieselbe, wie zuerst Herr \emph{Fuchs} (dieses Journal, Bd. 66, S. 146 und Bd. 68, 360) und nachher auf einem kürzeren Wege Herr \emph{Thomé} (dieses Journal Bd. 74, S. 200) bewiesen hat, für alle Werthe von \(x\), die eine gewisse Grenze nicht überschreiten, die Gestalt
\[p(x)x^{\lambda}y^{(\lambda)}+p_1(x)x^{\lambda-1}y^{(\lambda-1)}+\cdots+p_{\lambda}(x)y = 0\]
haben, wo \(y^{(\varkappa)}\) die \(\varkappa\)\textsuperscript{te} Ableitung von \(y\) nach \(x\) bedeutet, \(p(x)\), \(p_1(x)\), \(\ldots\) \(p_{\lambda}(x)\) nach ganzen positiven Potenzen von \(x\) fortschreitende convergente Reihen sind, und \(p(x)\) für \(x=0\) nicht verschwindet. Hat umgekehrt eine lineare Differentialgleichung die angegebene Form, so werden auch alle ihre Integrale, mit einer bestimmten Potenz von \(x\) multiplicirt, endlich und haben daher in Folge der allgemeinen Gestalt der Integrale linearer Differentialgleichungen (vergl. d. Abh. d. Herrn \emph{Fuchs}, dieses Journal Bd. 66, S. 136) in der Umgebung des Nullpunktes die Form
\[y = x^{\varrho}\sum\limits_{\nu}{}_0^{\infty}\,(g_{\nu}^{(\varkappa)}+g_{\nu}^{(\varkappa-1)}\log x+g_{\nu}^{(\varkappa-2)}(\log x)^2+\cdots+g_{\nu}(\log x)^{\varkappa})x^{\nu},\]
wo \(\varrho\) eine Wurzel einer gewissen, aus den Coefficienten der Differentialgleichung leicht zu bildenden Gleichung \(\lambda\)\textsuperscript{ten} Grades \(f(\varrho)=0\) ist, und die Grössen \(g_0^{(\varkappa)}\), \(g_0^{(\varkappa-1)}\), \(\ldots\) \(g_0\) nicht sämmtlich verschwinden.

Um zu zeigen, dass den \(\lambda\) Wurzeln dieser Gleichung wirklich \(\lambda\) von einander unabhängige Integrale entsprechen, vertheilt Herr \emph{Fuchs} (dieses Journal, Bd. 68, S. 362) dieselben in Gruppen, in der Weise, dass er alle diejenigen Wurzeln zu einer Gruppe zusammenfasst, die sich nur um reelle ganze Zahlen unterscheiden. Sind dann \(\varrho_0\), \(\varrho_1\), \(\ldots\) \(\varrho_{\mu}\) die Wurzeln einer Gruppe, so geordnet, dass, wenn \(\alpha<\beta\) ist, \(\varrho_{\alpha}-\varrho_{\beta}\) eine positive ganze Zahl \NFolio{F03}{215}ist, so beweist er zunächst, dass der Wurzel \(\varrho_0\) ein Integral von der Form
\[y_0 = x^{\varrho_0}\sum g_{\nu}x^{\nu}\]
entspricht. Zu dem Zwecke vergleicht er die gegebene Differentialgleichung mit einer andern, die durch eine Reihe von der Form
\[\sum c_{\nu}x^{\nu}\]
befriedigt wird, in welcher \(c_{\nu}\) dem absoluten Betrage nach grösser als \(g_{\nu}\) ist. Indem er dann mittelst der letzteren Differentialgleichung die Berechnung der Coefficienten \(c_{\nu}\) wirklich ausführt und aus ihren Werthen den Radius \(R\) des Convergenzbereiches der zweiten Reihe bestimmt, schliesst er, dass wenigstens innerhalb des mit dem Radius \(R\) um den Nullpunkt beschriebenen Kreises auch die Reihe für \(y_0\) convergent ist. Nun macht er in der gegebenen Differentialgleichung die Substitution
\[y = y_0\int z\,dx\]
und wendet auf die lineare Differentialgleichung \((\lambda-1)\)\textsuperscript{ter} Ordnung, die er für \(z\) findet, dieselben Schlüsse an.

Diese Beweismethode ist dieselbe, welche Herr \emph{Weierstrass} benutzt hat, um allgemein die Existenz der Integrale für alle algebraischen Differentialgleichungen nachzuweisen. Daher war zu erwarten, dass bei den linearen einfachere Methoden zum Ziele führen würden. Indem ich diesen Gedanken verfolgte, fand ich, dass sich bei irgend einer Differentialgleichung von der oben angegebenen Form die Coefficienten der sie befriedigenden Reihen ebenso einfach berechnen lassen, und dass aus ihren Werthen der Convergenzbereich dieser Reihen mit wenig grösserer Mühe bestimmt werden kann, wie bei der speciellen Differentialgleichung, mit welcher Herr \emph{Fuchs} die allgemeine vergleicht. Auch zeigte sich, dass sich auf diesem Wege die den Wurzeln einer Gruppe entsprechenden Integrale, in deren Entwickelungen meist Logarithmen auftreten, ohne Benutzung von Differentialgleichungen niedrigerer Ordnung direct berechnen lassen, und dass auch bei diesen Reihen aus der Form der Coefficienten die Ausdehnung des Convergenzbezirkes mit Leichtigkeit erschlossen werden kann.

\Head{\SecMark{F03-s1}{§ 1}§. 1.}
Wenn über die Coefficienten der Differentialgleichung\FA{q-F03-1-1}
\[p(x)x^{\lambda}y^{(\lambda)}+p_1(x)x^{\lambda-1}y^{(\lambda-1)}+\cdots+p^{\lambda}(x)y = 0,\text{\Sic{f015}} \tag{1.}\] \NFolio{F03}{216}deren linke Seite wir mit \(P(y)\) bezeichnen wollen, die oben gemachten Annahmen gelten, denen zufolge alle ihre Integrale in der Umgebung des Nullpunktes, mit einer bestimmten Potenz von \(x\) multiplicirt, endlich werden, so bleiben diese Voraussetzungen auch bestehen, wenn man die Gleichung durch \(p(x)\) dividirt. Zur Vereinfachung der Beweise nehmen wir daher zunächst an, dass \(p(x)=1\) ist. Wir setzen in die Differentialgleichung \Go{de-q-F03-1-1}{(1.)} für \(y\) eine Reihe von der Form\FA{q-F03-1-2}
\[g(x,\varrho) = \sum g_{\nu}x^{\varrho+\nu} \tag{2.}\]
ein. Der Summationsbuchstabe \(\nu\) durchläuft hier und im Folgenden, wenn die Grenzen der Summation nicht ausdrücklich angegeben sind, die Zahlen von \(0\) bis \(\infty\). Man übersieht zunächst leicht, dass
\[P(\sum g_{\nu}x^{\varrho+\nu}) = \sum g_{\nu}P(x^{\varrho+\nu})\]
ist. Nun ist aber
\[P(x^{\varrho}) = x^{\varrho}f(x,\varrho),\]
wenn
\[f(x,\varrho) = \varrho(\varrho-1)\ldots(\varrho-\lambda+1)p(x)+\varrho(\varrho-1)\ldots(\varrho-\lambda+2)p_1(x)+\cdots+p_{\lambda}(x) \tag{3.}\]
gesetzt wird. Folglich ist
\[P(g(x,\varrho)) = \sum g_{\nu}f(x,\varrho+\nu)x^{\varrho+\nu}.\]
Da sich \(p_1(x)\), \(p_2(x)\), \(\ldots\) \(p_{\lambda}(x)\) in convergente, nach ganzen positiven Potenzen von \(x\) fortschreitende Reihen entwickeln lassen, so convergirt auch die Reihe
\[f(x,\varrho) = \sum f_{\nu}(\varrho)x^{\nu}, \tag{4.}\]
deren Coefficienten ganze Functionen höchstens \(\lambda\)\textsuperscript{ten} Grades von \(\varrho\) sind. Daher nimmt die linke Seite der Differentialgleichung \Go{de-q-F03-1-1}{(1.)}, wenn für \(y\) die Function \(g(x,\varrho)\) eingesetzt wird, die Gestalt
\[\sum(g_{\nu}f(\varrho+\nu)+g_{\nu-1}f_1(\varrho+\nu-1)+\cdots+g_1f_{\nu-1}(\varrho+1)+gf_{\nu}(\varrho))x^{\varrho+\nu}\]
an. (Vergl. d. Abh. des Herrn \emph{Fuchs} dieses Journal Bd. 68 S. 375.) Soll also die Reihe \Go{de-q-F03-1-2}{(2.)} die Differentialgleichung befriedigen, so müssen ihre Coefficienten durch die Recursionsformeln\FA{q-F03-1-5}
\[\left\{\begin{aligned}&gf(\varrho) = 0,\\&g_1f(\varrho+1)+gf_1(\varrho) = 0, \quad \text{u. s. w.,}\\&g_{\nu}f(\varrho+\nu)+g_{\nu-1}f_1(\varrho+\nu-1)+\cdots+g_1f_{\nu-1}(\varrho+1)+gf_{\nu}(\varrho) = 0\end{aligned}\right. \tag{5.}\]
bestimmt werden. Nehmen wir an, dass \(gx^{\varrho}\) das wirkliche Anfangsglied der \NFolio{F03}{217}Reihe \Go{de-q-F03-1-2}{(2.)} ist, also \(g\) von Null verschieden ist, so muss \(\varrho\), weil \(gf(\varrho)=1\)\Sic{f016} ist, eine Wurzel der Gleichung \(\lambda\)\textsuperscript{ten} Grades \(f(\varrho)=0\) sein. Da es aber vortheilhaft ist, wenn man \(\varrho\) zunächst als variabel betrachten kann, so wollen wir vorläufig von der Gleichung \(gf(\varrho)=0\) absehen, und indem wir unter \(g\) eine willkürliche Function von \(\varrho\) verstehen, \(g_1\), \(g_2\), \(\ldots\) mittelst der Formel \Go{de-q-F03-1-5}{(5.)} als Functionen von \(\varrho\) bestimmen. Man erkennt leicht, dass \(g_\nu(\varrho)\) von der Form
\[g_\nu(\varrho) = \frac{g(\varrho)h_\nu(\varrho)}{f(\varrho+1)f(\varrho+2)\ldots f(\varrho+\nu)} \tag{6.}\]
ist, wo \(h_\nu(\varrho)\) eine ganze Function von \(\varrho\) bedeutet. Für diese findet man durch Auflösung des Gleichungssystems, das man aus der Formel \Go{de-q-F03-1-5}{(5.)} erhält, indem man für \(\nu\) der Reihe nach die Zahlen \(1,\penalty300  2,\penalty300  \ldots \nu\) setzt, den Werth
\[(-1)^\nu \ldotp h_\nu(\varrho) = \begin{vmatrix} f_1(\varrho+\nu-1) & f_2(\varrho+\nu-2) & \ldots & f_{\nu-1}(\varrho+1) & f_\nu(\varrho) \\ f(\varrho+\nu-1) & f_1(\varrho+\nu-2) & \ldots & f_{\nu-2}(\varrho+1) & f_{\nu-1}(\varrho) \\ 0 & f(\varrho+\nu-2) & \ldots & f_{\nu-3}(\varrho+1) & f_{\nu-2}(\varrho) \\ \dots & \dots & \dots & \dots & \dots \\ 0 & 0 & \ldots & f(\varrho+1) & f_1(\varrho) \end{vmatrix}. \tag{7.}\]

Wir beschränken die Veränderlichkeit von \(\varrho\) auf die Umgebungen der Wurzeln der Gleichung \(f(\varrho)=0\). Diese Bereiche können wir, wie leicht zu sehen, da die Wurzeln der Gleichung \(f(\varrho)=0\) alle dem absoluten Betrage nach unter einer gewissen Grenze liegen, so klein wählen, dass die Nenner der rationalen Functionen \(g_\nu(\varrho)\) in dem Gebiete der Variabeln \(\varrho\) nur für Wurzeln der Gleichung \(f(\varrho)=0\) verschwinden. Aber auch letzteres kann man durch eine passende Verfügung über die willkürliche Function \(g(\varrho)\) verhindern. Werden nämlich die Wurzeln der Gleichung \(f(\varrho)=0\) auf die oben angegebene Weise in Gruppen vertheilt, und ist das Maximum der Differenz zweier Wurzeln irgend einer Gruppe gleich \(\varepsilon\), so braucht man nur
\[g(\varrho) = f(\varrho+1)f(\varrho+2)\ldots f(\varrho+\varepsilon)C(\varrho) \tag{8.}\]
zu setzen, wo \(\varphi(\varrho)\)\Sic{f017} eine willkürliche Function von \(\varrho\) ist.

Alsdann sind die Functionen \(g_\nu(\varrho)\) für alle in Betracht kommenden Werthe von \(\varrho\) endlich, und wenn die Reihe \Go{de-q-F03-1-2}{(2.)} convergent ist, so ist \(y=g(x,\varrho)\) ein Integral der Differentialgleichung
\[P(y) = f(\varrho)g(\varrho)x^\varrho.\]
Es kommt nun zunächst darauf an, die Convergenz der Reihe \Go{de-q-F03-1-2}{(2.)} nachzuweisen.

\NFolio{F03}{218}\Head{\SecMark{F03-s2}{§ 2}§. 2.}
Wenn \(\nu>\varepsilon\) ist, so kann \(f(\varrho+\nu+1)\) für keinen Werth im Gebiete der Veränderlichen \(\varrho\) verschwinden, und daher ergiebt sich aus der Formel \Go{de-q-F03-1-5}{(5.)} die Gleichung
\[g_{\nu+1} = -\frac{1}{f(\varrho+\nu+1)}(g_\nu f_1(\varrho+\nu)+g_{\nu-1}f_2(\varrho+\nu-1)+\cdots+gf_{\nu+1}(\varrho)).\]
Bezeichnet man die absoluten Beträge der Functionen \(f_\nu(\varrho)\) und \(g_\nu(\varrho)\) mit \(F_\nu(\varrho)\) und \(G_\nu(\varrho)\), so folgt daraus, weil der absolute Werth einer Summe nicht grösser ist, als die Summe der absoluten Werthe der Summanden,
\[G_{\nu+1} \leq \frac{1}{F(\varrho+\nu+1)}(G_\nu F_1(\varrho+\nu)+G_{\nu-1}F_2(\varrho+\nu-1)+\cdots+GF_{\nu+1}(\varrho)).\]
Sei \(R\) der Radius eines um den Nullpunkt beschriebenen Kreises, der beliebig wenig kleiner ist, als der, innerhalb dessen \(p_1(x)\), \(p_2(x)\), \(\ldots\) \(p_\lambda(x)\) sämmtlich convergiren. Dann sind die Reihen
\[f(x,\varrho) = \sum f_\nu(\varrho)x^\nu\]
und
\[f'(x,\varrho) = \sum (\nu+1)f_{\nu+1}(\varrho)x^\nu\]
ebenfalls für alle Werthe von \(x\), die dem absoluten Betrage nach nicht grösser als \(R\) sind, convergent. Wenn daher \(M(\varrho)\) der grösste Werth ist, den der absolute Betrag von \(f'(x,\varrho)\) auf der Peripherie des mit dem Radius \(R\) um den Nullpunkt beschriebenen Kreises annimmt, so ist nach einem bekannten Satze
\[F_{\nu+1}(\varrho) < \frac{1}{\nu+1}M(\varrho)R^{-\nu} < M(\varrho)R^{-\nu}\]
und folglich
\[G_{\nu+1} < \frac{1}{F(\varrho+\nu+1)}(G_\nu M(\varrho+\nu)+G_{\nu-1}M(\varrho+\nu-1)R^{-1}+\cdots+GM(\varrho)R^{-\nu}).\]
Bezeichnet man die rechte Seite dieser Ungleichheit mit \(a_{\nu+1}\), so ist
\[a_{\nu+1} = \frac{G_\nu M(\varrho+\nu)}{F(\varrho+\nu+1)}+\frac{a_\nu F(\varrho+\nu)}{RF(\varrho+\nu+1)}\]
oder da \(G_\nu<a_\nu\) ist,
\[a_{\nu+1} < a_\nu\left(\frac{M(\varrho+\nu)}{F(\varrho+\nu+1)}+\frac{1}{R}\frac{F(\varrho+\nu)}{F(\varrho+\nu+1)}\right).\]
Werden also die Grössen \(b_\nu(\nu>\varepsilon)\) mittelst der Recursionsformel
\[b_{\nu+1} = b_\nu\left(\frac{M(\varrho+\nu)}{F(\varrho+\nu+1)}+\frac{1}{R}\frac{F(\varrho+\nu)}{F(\varrho+\nu+1)}\right)\] \NFolio{F03}{219}berechnet, so ist bei passender Verfügung über \(b_\varepsilon\)
\[G_\nu < a_\nu < b_\nu.\]
Da aber \(f(\varrho)\) eine ganze Function \(\lambda\)\textsuperscript{ten} Grades von \(\varrho\) ist, so nähert sich bei wachsendem \(\nu\) der Quotient \(\frac{f(\varrho+\nu)}{f(\varrho+\nu+1)}\) und folglich auch sein absoluter Betrag \(\frac{F(\varrho+\nu)}{F(\varrho+\nu+1)}\) der Grenze Eins. Weil ferner \(p(x)=1\) angenommen, also \(f'(x,\varrho)\) eine ganze Function höchstens \((\lambda-1)\)\textsuperscript{ten} Grades von \(\varrho\) ist, und \(M(\varrho)\) das Maximum dieser Function für die Werthe von \(x\), deren absoluter Betrag gleich \(R\) ist, bedeutet, so ist leicht zu sehen, dass sich, wie auch am Ende dieses Paragraphen noch in aller Strenge erwiesen werden soll, \(\frac{M(\varrho+\nu)}{F(\varrho+\nu+1)}\) bei wachsendem \(\nu\) der Grenze Null nähert. Daher ist
\[\lim \frac{b_{\nu+1}}{b_\nu} = \frac{1}{R},\]
und mithin convergirt die Reihe \(\sum b_\nu x^\nu\) und folglich auch\FA{q-F03-2-2}
\[g(x,\varrho) = \sum g_\nu(\varrho)x^{\varrho+\nu} \tag{2.}\]
innerhalb des mit dem Radius \(R\) um den Nullpunkt beschriebenen Kreises.

Für die Folgerungen, die wir im nächsten Paragraphen aus dem eben gewonnenen Resultate ziehen wollen, ist es noch wichtig zu zeigen, dass die Reihe \Go{de-q-F03-2-2}{(2.)} für alle in Betracht kommenden Werthe von \(\varrho\) gleichmässig convergirt, dass sich also, wenn \(\delta\) eine beliebig gegebene kleine Grösse ist, eine endliche Zahl \(\varkappa\) angeben lässt, so dass der absolute Betrag der Summe
\[\sum\nolimits_{\varkappa}^{\infty} g_\nu(\varrho)x^{\varrho+\nu}\]
für alle gestatteten Werthe von \(\varrho\) kleiner als \(\delta\) ist. Zu dem Zwecke bezeichnen wir den absoluten Betrag von \(\varrho\) mit \(\sigma\) und die Maxima der absoluten Beträge der Functionen \(p'_1(x)\), \(p'_2(x)\), \(\ldots\) \(p'_\lambda(x)\) für die Werthe von \(x\) auf dem mit dem Radius \(R\) um den Nullpunkt beschriebenen Kreise mit \(M_1\), \(M_2\), \(\ldots\) \(M_\lambda\). Wird dann\Fn{Ich mache darauf aufmerksam, dass von hier an \(\varrho\) als unbeschränkt veränderlich aufzufassen ist, bis wieder \(\varrho+\nu\) als Argument auftritt.}
\[\psi(\sigma) = \sigma(\sigma+1)\ldots(\sigma+\lambda-2)M_1+\sigma(\sigma+1)\ldots(\sigma+\lambda-3)M_2+\cdots+M_\lambda\]
gesetzt, so ist
\[M(\varrho) < \psi(\sigma).\] \NFolio{F03}{220}Ferner ist \(f(\varrho)=\varrho^\lambda+(f(\varrho)-\varrho^\lambda)\), und da der absolute Betrag einer Summe nicht kleiner, als die Differenz der absoluten Beträge der Summanden ist, so ist
\[F(\varrho) \geq \sigma^\lambda-[f(\varrho)-\varrho^\lambda],\]
wo für den in die eckigen Klammern eingeschlossenen Ausdruck sein absoluter Betrag zu setzen ist. Es ist aber
\[f(\varrho) = \varrho(\varrho-1)\ldots(\varrho-\lambda+1)+p_1(0)\varrho(\varrho-1)\ldots(\varrho-\lambda+2)+\cdots+p_\lambda(0). \tag{9.}\]
Werden also die absoluten Beträge von \(p_1(0)\), \(p_2(0)\), \(\ldots\) \(p_\lambda(0)\) mit \(P_1\), \(P_2\), \(\ldots\) \(P_\lambda\) bezeichnet und wird
\[\varphi(\sigma) = \sigma(\sigma+1)\ldots(\sigma+\lambda-1)+P_1\sigma(\sigma+1)\ldots(\sigma+\lambda-2)+\cdots+P_\lambda-\sigma^\lambda\]
gesetzt, so ist
\[[f(\varrho)-\varrho^\lambda] < \varphi(\sigma)\]
und daher
\[F(\varrho) > \sigma^\lambda-\varphi(\sigma),\]
wenn nur \(\sigma\) gross genug gewählt wird, damit die rechte Seite dieser Ungleichheit positiv ist. Das ist aber stets zu erreichen, weil \(\varphi(\sigma)\) nur vom \((\lambda-1)\)\textsuperscript{ten} Grade ist.

Aus den entwickelten Ungleichheiten folgt
\[\frac{M(\varrho+\nu)}{F(\varrho+\nu+1)} < \frac{\psi[\varrho+\nu]}{[\varrho+\nu+1]^\lambda-\varphi[\varrho+\nu+1]}.\]
Nun ist aber
\[[\varrho+\nu]<\nu+\sigma \quad \text{und} \quad [\varrho+\nu+1]>\nu-\sigma,\]
und da die positiven Functionen \(\psi(\sigma)\) und \(\sigma^\lambda-\varphi(\sigma)\) von einer gewissen Grenze an beständig mit dem Argumente wachsen, so ist für hinreichend grosse Werthe von \(\nu\)
\[\frac{M(\varrho+\nu)}{F(\varrho+\nu+1)} < \frac{\psi(\nu+\sigma)}{(\nu-\sigma)^\lambda-\varphi(\nu-\sigma)}.\]
Der letztere Ausdruck nähert sich, da der Zähler eine ganze Function niedrigeren Grades von \(\nu\) ist als der Nenner, bei wachsendem \(\nu\) der Grenze \(0\). Damit ist zunächst der oben versprochene Nachweis gegeben, dass \(\lim \frac{M(\varrho+\nu)}{F(\varrho+\nu-1)}=0\)\Sic{f018} ist.

Da alle Wurzeln der Gleichung \(f(\varrho)=0\) in einem endlichen Bereiche liegen und \(\varrho\) sich nur in den nächsten Umgebungen derselben bewegen darf, so ist \(\sigma\) stets kleiner als eine bestimmte Grösse \(\tau\). Wenn \(\nu\) nur genügend \NFolio{F03}{221}gross ist, so ist
\[\frac{M(\varrho+\nu)}{F(\varrho+\nu+1)} < \frac{\psi(\nu+\tau)}{(\nu-\tau)^{\lambda}-\varphi(\nu-\tau)}\]
und
\[\frac{F(\varrho+\nu)}{F(\varrho+\nu+1)} < \frac{(\nu+\tau)^{\lambda}+\varphi(\nu+\tau)}{(\nu-\tau)^{\lambda}-\varphi(\nu-\tau)}.\]
Haben diese Ungleichheiten von dem Werthe \(\nu=\mu\) an Geltung, und werden die Grössen \(v_{\nu}\)\Sic{f019} von \(\nu=\mu\) an mittelst der Recursionsformel
\[c_{\nu+1} = c_{\nu}\left(\frac{\psi(\nu+\tau)}{(\nu-\tau)^{\lambda}-\varphi(\nu-\tau)}+\frac{1}{R}\,\frac{(\nu+\tau)^{\lambda}+\varphi(\nu+\tau)}{(\nu-\tau)^{\lambda}-\varphi(\nu-\tau)}\right)\]
berechnet, so ist, wenn \(c_{\mu}>b_{\mu}\) gewählt wird, auch \(b_{\nu}<c_{\nu}\). Da aber \(\lim\frac{c_{\nu+1}}{c_{\nu}}=\frac{1}{R}\) ist, so muss, wenn \(r\) beliebig wenig kleiner als \(R\) ist, die Reihe \(\sum c_{\nu}r^{\nu}\) convergent sein. Daher lässt sich eine endliche Anzahl von Gliedern so absondern, dass die Summe aller übrigen \(\sum_{\varkappa}^{\infty} c_{\nu}r^{\nu}\) kleiner als eine beliebig gegebene Grösse \(\delta r^{-\sigma}\) ist. Weil man \(\varkappa>\mu\) wählen kann, so ist so ist\Sic{f020} dann um so mehr
\[[\sum\nolimits_{\varkappa}^{\infty} g_{\nu}(\varrho)x^{\varrho+\nu}] < \delta\]
für sämmtliche Werthe von \(\varrho\) in den Umgebungen der Wurzeln der Gleichung \(f(\varrho)=0\) und für die Punkte \(x\) innerhalb des mit dem Radius \(r\) um den Nullpunkt beschriebenen Kreises.

Mithin ist die Reihe \Go{de-q-F03-2-2}{(2.)} für alle in Betracht kommenden Werthe von \(\varrho\) gleichmässig convergent und kann daher nach \(\varrho\) differentiirt werden, und zwar in der Weise, dass die Differentiation an ihren einzelnen Gliedern ausgeführt wird.

\Head{\SecMark{F03-s3}{§ 3}§. 3.}
Seien \(\varrho_0\), \(\varrho_1\), \(\ldots\) \(\varrho_{\mu}\) die zu einer Gruppe gehörigen \(\mu+1\) Wurzeln der Gleichung \(f(\varrho)=0\), so geordnet, dass, wenn \(\alpha<\beta\) ist, \(\varrho_{\alpha}-\varrho_{\beta}\) eine positive ganze Zahl ist. Von diesen Grössen können einige unter einander gleich sein. Sind \(\varrho_0\), \(\varrho_{\alpha}\), \(\varrho_{\beta}\), \(\varrho_{\gamma}\), \(\ldots\) die unter einander verschiedenen Wurzeln der Gruppe, so ist \(\varrho_0=\varrho_1=\cdots=\varrho_{\alpha-1}\) eine \(\alpha\)fache, \(\varrho_{\alpha}=\varrho_{\alpha+1}=\cdots=\varrho_{\beta-1}\) eine \((\beta-\alpha)\)fache, \(\varrho_{\beta}=\varrho_{\beta+1}=\cdots=\varrho_{\gamma-1}\) eine \((\gamma-\beta)\)fache u. s. w. Wurzel der Gleichung \(f(\varrho)=0\). Da wir
\[g(\varrho) = f(\varrho+1)f(\varrho+2)\ldots f(\varrho+\varepsilon)C(\varrho) \tag{8.}\]
gesetzt haben, und \(\varepsilon\geq\varrho_0-\varrho_{\mu}\) ist, so ist \(g(\varrho)\) für \(\varrho=\varrho_0=\varrho_1=\cdots=\varrho_{\alpha-1}\) von \NFolio{F03}{222}Null verschieden und verschwindet für \(\varrho=\varrho_{\alpha}=\varrho_{\alpha+1}=\cdots=\varrho_{\beta-1}\) von der \(\alpha\)\textsuperscript{ten}, für \(\varrho=\varrho_{\beta}=\varrho_{\beta+1}=\cdots=\varrho_{\gamma-1}\) von der \(\beta\)\textsuperscript{ten} u. s. w., allgemein also für \(\varrho=\varrho_{\varkappa}\) höchstens von der \(\varkappa\)\textsuperscript{ten} Ordnung. Dagegen verschwindet der Ausdruck \(f(\varrho)g(\varrho)x^{\varrho}\) für \(\varrho=\varrho_0=\varrho_1=\cdots=\varrho_{\alpha-1}\) von der \(\alpha\)\textsuperscript{ten}, für \(\varrho=\varrho_{\alpha}=\varrho_{\alpha+1}=\cdots=\varrho_{\beta-1}\) von der \(\beta\)\textsuperscript{ten} u. s. w. und allgemein für \(\varrho=\varrho_{\varkappa}\) wenigstens von der \((\varkappa+1)\)\textsuperscript{ten} Ordnung. Daher muss seine \(\varkappa\)\textsuperscript{te} Ableitung nach \(\varrho\) für \(\varrho=\varrho_{\varkappa}\) verschwinden.

Nun ist die Function \(g(x,\varrho)\) so bestimmt worden, dass
\[P(g(x,\varrho)) = f(\varrho)g(\varrho)x^{\varrho}\]
eine identische Gleichung ist. Wir differentiiren dieselbe \(\varkappa\) Mal nach \(\varrho\) und und\Sic{f021} setzen dann \(\varrho=\varrho_{\varkappa}\). Da die Differentiationen nach den beiden Variablen \(x\) und \(\varrho\) in willkürlicher Ordnung ausgeführt werden können, so ergiebt sich auf diese Weise, wenn man
\[\frac{d^{\varkappa}g(x,\varrho)}{d\varrho^{\varkappa}} = g^{(\varkappa)}(x,\varrho) \tag{10.}\]
setzt, die Gleichung
\[P(g^{(\varkappa)}(x,\varrho_{\varkappa})) = 0,\]
aus der hervorgeht dass
\[y = g^{\varkappa}(x,\varrho_{\varkappa})\text{\Sic{f022}} \tag{11.}\]
ein Integral der Differentialgleichung \(P(y)=0\) ist. Aus der Gleichung
\[g(x,\varrho) = x^{\varrho}\sum g_{\nu}(\varrho)x^{\nu} \tag{2.}\]
ergiebt sich in Folge der gleichmässigen Convergenz dieser Reihe die Gleichung\FA{q-F03-3-12}
\[\left\{\begin{aligned} g^{\varkappa}(x,\varrho_{\varkappa}) = x^{\varrho_{\varkappa}}\sum\Big(g_{\nu}^{(\varkappa)}(\varrho_{\varkappa})+\varkappa g_{\nu}^{(\varkappa-1)}(\varrho_{\varkappa})(\log x)+\frac{\varkappa(\varkappa-1)}{1\ldotp 2}g_{\nu}^{(\varkappa-2)}(\varrho_{\varkappa})(\log x)^2+\cdots \\ \cdots+g_{\nu}(\varrho_{\varkappa})(\log x)^{\varkappa}\Big)x^{\nu}. \end{aligned}\right.\text{\Sic{f023}} \tag{12.}\]
Da \(g(\varrho)\) für \(\varrho=\varrho_{\varkappa}\) höchstens von der \(\varkappa\)\textsuperscript{ten} Ordnung verschwinden kann, so können \(g(\varrho_{\varkappa})\), \(g^{(1)}(\varrho_{\varkappa})\), \(\ldots\) \(g^{(\varkappa)}(\varrho_{\varkappa})\) nicht alle gleich Null sein. Daraus folgt, dass dies Integral, um die von Herrn \emph{Fuchs} (dieses Journal Bd. 66, S. 155) gewählte Ausdrucksweise zu benutzen, zum Exponenten \(\varrho_{\varkappa}\) gehört.

Ist \(\varkappa<\alpha\), so ist \((\log x)^{\varkappa}\) in \(g^{(\varkappa)}(x,\varrho_{\varkappa})\) mit \(x^{\varrho_{\varkappa}}\sum g_{\nu}(\varrho_{\varkappa})x^{\nu}\) multiplicirt. Da \(g(\varrho_{\varkappa})=g(\varrho_0)\) ist, diese Reihe also nicht identisch verschwindet, so ist \(\varkappa\) der Exponent der höchsten in diesem Integrale wirklich auftretenden Potenz von \(\log x\). Indem man diesen Schluss fortsetzt, findet man, dass allgemein in den zu gleichen Wurzeln der Gleichung \(f(\varrho)=0\) gehörigen Integralen der Differentialgleichung \(P(y)=0\) die Exponenten der höchsten in ihnen vorkommenden \NFolio{F03}{223}Potenzen von \(\log x\) von einander verschieden sind. Daraus folgt, dass diese Integrale unter einander unabhängig sind, und da dasselbe von den zu verschiedenen Wurzeln gehörigen unmittelbar einleuchtet, so ergiebt sich schliesslich\Fn{Ausführlicher ist diese Schlussweise entwickelt in einer Abhandlung des Herrn \emph{Thomé}, dieses Journal Bd. 74, p. 195.}, dass die \(\lambda\) zu den einzelnen Wurzeln der Gleichung \(f(\varrho)=0\) gehörigen Integrale \(g^{(\varkappa)}(x,\varrho_{\varkappa})\) alle unter einander unabhängig sind.

Das Integral \(g^{(\varkappa)}(x,\penalty300 \varrho_{\varkappa})(\varkappa=0,\penalty300 1,\penalty300 \ldots\mu)\) ändert seine Form nicht, wenn dazu die Integrale \(g^{(\varkappa-1)}(x,\varrho_{\varkappa-1})\), \(\ldots\) \(g(x,\varrho_0)\), mit willkürlichen Constanten multiplicirt, hinzugefügt werden. Folglich enthält das allgemeinste zur Wurzel \(\varrho_{\varkappa}\) gehörige Integral \(\varkappa+1\) willkürliche Constanten. Geht \(g(x,\varrho)\) in \(h(x,\varrho)\) über, wenn der willkürlichen Function \(C(\varrho)\), welche in allen Coefficienten der Reihe \(\sum g_{\nu}(\varrho)x^{\varrho+\nu}\) als Factor auftritt, der constante Werth Eins ertheilt wird, so ist \(g(x,\penalty300 \varrho)=C(\varrho)h(x,\penalty300 \varrho)\) und daher
\[g^{(\varkappa)}(x,\varrho) = Ch^{(\varkappa)}(x,\varrho)+\varkappa C^{(1)}h^{(\varkappa-1)}(x,\varrho)+\cdots+C^{(\varkappa)}h(x,\varrho),\]
wo die oberen Indices die Ableitungen nach \(\varrho\) bezeichnen. Die Functionen \(h^{(\varkappa)}(x,\varrho_{\varkappa})\), \(h^{(\varkappa-1)}(x,\varrho_{\varkappa})\), \(\ldots\) \(h(x,\varrho_{\varkappa})\) sind, wie ich hier nicht weiter ausführen will, unter einander unabhängig, und daher enthält \(g^{(\varkappa)}(x,\varrho_{\varkappa})\) die \(\varkappa+1\) willkürlichen Constanten \(C\), \(C^{(1)}\), \(\ldots\) \(C^{(\varkappa)}\) und ist, auch ohne dass
\[g^{(\varkappa-1)}(x,\varrho_{\varkappa-1}),\quad \ldots\quad g(x,\varrho_0),\]
mit willkürlichen Constanten multiplicirt, ihm hinzugefügt werden, das allgemeinste zur Wurzel \(\varrho_{\varkappa}\) gehörige Integral.

Insbesondere enthält das zur Wurzel \(\varrho_0\) gehörige Integral \(g(x,\varrho_0)\) nur eine einzige willkürliche Constante. Mithin ist ein Integral der Differentialgleichung \(P(y)=0\) bis auf einen constanten Factor vollständig bestimmt durch die Bedingungen, dass es, durch \(x^{\varrho}\) dividirt, in der Umgebung des Nullpunktes eindeutig und für \(x=0\) selbst endlich sein soll, wenn \(\varrho\) der Gleichung \(f(\varrho)=0\) genügt, und von keiner anderen Wurzel derselben um eine positive ganze Zahl übertroffen wird.

Um zu vermeiden, dass die Coefficienten der Reihe \(g(x,\varrho)\) für einen Werth im Bereiche der Variablen \(\varrho\) unendlich gross werden, haben wir
\[g(\varrho) = f(\varrho+1)f(\varrho+2)\ldots f(\varrho+\varepsilon)C(\varrho) \tag{8.}\]
gesetzt und \(\varepsilon\) gleich dem Maximum der Differenz zwischen zwei Wurzeln \NFolio{F03}{224}irgend einer Gruppe gewählt. Wie leicht zu sehen, ist es aber auch gestattet, für \(\varepsilon\) irgend eine noch grössere ganze Zahl zu setzen. Dies ist besonders dann vortheilhaft, wenn man die Berechnung der Function \(g(x,\varrho)\) bis zu einer bestimmten Potenz von \(x\), etwa der \((\varrho+\varkappa)\)\textsuperscript{ten} wirklich ausführen will. Setzt man nämlich \(\varepsilon=\varkappa\), so werden die Coefficienten \(g_{\nu}(\varrho)\) sämmtlich ganze Functionen von \(\varrho\), und man entgeht so der Unbequemlichkeit, gebrochene Functionen von \(\varrho\) differentiiren zu müssen. Die Function \(C(\varrho)\) kann dann immer noch so gewählt werden, dass die willkürlichen Constanten die durch die Aufgabe vorgeschriebenen Werthe erhalten.

Eine andere Erleichterung der Rechnung ergiebt sich, wenn \(p(x)\) nicht mehr, wie bisher, gleich Eins angenommen wird. Sind nämlich die Coefficienten der Differentialgleichung rationale Functionen, so kann man sie alle auf denselben Nenner bringen und mit diesem die ganze Gleichung multipliciren. Dann sind \(p(x)\), \(p_1(x)\), \(\ldots\) \(p_{\lambda}(x)\) und folglich auch \(f(x,\varrho)\) sämmtlich ganze Functionen von \(x\). Wenn auch in diesem Falle die Functionen \(g_{\nu}(\varrho)\) mittelst der Recursionsformel\FA{q-F03-3-5}
\[g_{\nu}f(\varrho+\nu)+g_{\nu-1}f_1(\varrho+\nu-1)+\cdots+gf_{\nu}(\varrho) = 0 \tag{5.}\]
berechnet werden, so convergirt die Reihe \(g(x,\varrho)\) innerhalb eines um den Nullpunkt beschriebenen Kreises, in dessen Innern \(p(x)\) nirgends verschwindet. Der Beweis dieser Behauptung, auf den ich hier nicht näher eingehen will, lässt sich auf den in \Go{de-F03-s2}{§. 2} gegebenen Convergenzbeweis zurückführen. Die Berechnung der Coefficienten \(g_{\nu}(\varrho)\) wird bei der jetzigen Bedeutung von \(f(x,\varrho)\) darum einfacher, weil die Functionen \(f_{\nu}(\varrho)\), sobald \(\nu\) den Grad der ganzen Function \(f(x,\varrho)\) überschreitet, sämmtlich verschwinden.

\Head{\SecMark{F03-s4}{§ 4}§. 4.}
Aus der Formel \Go{de-q-F03-3-12}{(12.)} lassen sich mit Leichtigkeit die Bedingungen dafür herleiten, dass in dem zu einer Wurzel \(\varrho_{\varkappa}\) der Gleichung \(f(\varrho)=0\) gehörigen Integral der Differentialgleichung \(P(y)=0\) keine Logarithmen auftreten. (Vergl. die Herleitung dieser Bedingungen in der Abh. des Herrn \emph{Fuchs}, dieses Journal Bd. 68, S. 373--378.) Dazu ist zunächst erforderlich, dass die Gleichung \(f(\varrho)=0\) keine mehrfachen Wurzeln hat, da, wie oben gezeigt, von den zu \(\alpha\) unter einander gleichen Wurzeln gehörigen Integralen wenigstens \(\alpha-1\) Logarithmen enthalten. Die Wurzeln \(\varrho_0\), \(\varrho_1\), \(\ldots\) \(\varrho_{\mu}\) der \NFolio{F03}{225}Gruppe, zu welcher \(\varrho_\varkappa\) gehört, sind also in diesem Falle sämmtlich unter einander verschieden.

Da der durch die Gleichung \Go{de-q-F03-3-12}{(12.)} gegebene Ausdruck von \((g^{(\varkappa)}(x, \varrho_\varkappa))\) das allgemeinste zur Wurzel \(\varrho_\varkappa\) gehörige Integral darstellt, so ist, damit dasselbe keine Logarithmen enthalte, nothwendig und hinreichend, dass die Functionen \(g_\nu(\varrho)\) für \(\varrho = \varrho_\varkappa\) sämmtlich von der \(\varkappa\)\textsuperscript{ten} Ordnung verschwinden. Nun ist aber
\[g_\nu(\varrho) = \frac{g(\varrho) h_\nu(\varrho)}{f(\varrho+1) f(\varrho+2) \ldots f(\varrho+\nu)}, \tag{6.}\]
und \(g(\varrho)\) verschwindet für \(\varrho = \varrho_\varkappa\) von der \(\varkappa\)\textsuperscript{ten} Ordnung. Daher darf
\[\frac{h_\nu(\varrho)}{f(\varrho+1) f(\varrho+2) \ldots f(\varrho+\nu)} = H_\nu(\varrho)\]
für \(\varrho = \varrho_\varkappa\) nicht unendlich werden. Weil aber
\[H_\nu(\varrho) = \frac{g_\nu(\varrho)}{g(\varrho)}\]
ist, so ergiebt sich aus der Gleichung \Go{de-q-F03-3-5}{(5.)} für diese Functionen die Recursionsformel
\[H_\nu f(\varrho+\nu) + H_{\nu-1} f_1(\varrho+\nu-1) + \cdots + H f_\nu(\varrho) = 0.\]
Wenn also \(H_{\nu-1}\), \(H_{\nu-2}\), \(\ldots\) \(H\) für \(\varrho = \varrho_\varkappa\) alle endlich sind, so ist es auch \(H_\nu f(\varrho+\nu)\). Weil \(H = 1\) ist, so ist daher \(H_\nu(\varrho_\varkappa)\) für alle Werthe von \(\nu\) endlich, wenn es für diejenigen nicht unendlich wird, für welche \(\varrho_\varkappa + \nu\) gleich einer Wurzel der Gleichung \(f(\varrho) = 0\) ist, also für die Werthe \(\varrho_{\varkappa-1} - \varrho_\varkappa\), \(\varrho_{\varkappa-2} - \varrho_\varkappa\), \(\ldots\) \(\varrho_0 - \varrho_\varkappa\). Damit \(H_\nu(\varrho_\varkappa)\) für \(\nu = \varrho_{\varkappa-1} - \varrho_\varkappa\) endlich sei, ist nothwendig und hinreichend, dass \(h_\nu(\varrho)\) für \(\varrho = \varrho_\varkappa\) von der ersten Ordnung verschwindet. Für \(\nu = \varrho_{\varkappa-2} - \varrho_\varkappa\) und \(\varrho = \varrho_\varkappa\) ist dann
\[H_\nu(\varrho) f(\varrho+\nu) = \frac{h_\nu(\varrho)}{f(\varrho+1) f(\varrho+2) \ldots f(\varrho+\nu-1)}\]
endlich, und folglich verschwindet \(h_\nu(\varrho)\) von der ersten Ordnung. Damit \(H_\nu(\varrho)\) auch endlich sei, ist daher nur noch erforderlich, dass auch \(h'_\nu(\varrho_\varkappa)\) verschwindet. Indem man so fortfährt, findet man als nothwendige und hinreichende Bedingungen dafür, dass das zur Wurzel \(\varrho_\varkappa\) gehörige Integral keine Logarithmen enthalte, die folgende:

Bedeutet \(h_\nu(\varrho)\) die Determinante\NFolio{F03}{226}\FA{q-F03-4-7}
\[(-1)^\nu h_\nu(\varrho) = \begin{vmatrix} f_1(\varrho+\nu-1) & f_2(\varrho+\nu-2) & \ldots & f_{\nu-1}(\varrho+1) & f_\nu(\varrho) \\ f(\varrho+\nu-1) & f_1(\varrho+\nu-2) & \ldots & f_{\nu-2}(\varrho+1) & f_{\nu-1}(\varrho) \\ 0 & f(\varrho+\nu-2) & \ldots & f_{\nu-3}(\varrho+1) & f_{\nu-2}(\varrho) \\ \dots & \dots & \dots & \dots & \dots \\ 0 & 0 & \ldots & f(\varrho+1) & f_1(\varrho) \end{vmatrix}, \tag{7.}\]
so müssen die Gleichungen
\[\begin{array}{rcl} h_\nu(\varrho) = 0 & \text{für} & \nu = \varrho_{\varkappa-1} - \varrho_\varkappa, \\ h'_\nu(\varrho) = 0 & \text{für} & \nu = \varrho_{\varkappa-2} - \varrho_\varkappa, \\ \dots & \dots & \dots \\ h^{(\varkappa-1)}_\nu(\varrho) = 0 & \text{für} & \nu = \varrho_0 - \varrho_\varkappa \end{array}\]
durch den Werth \(\varrho = \varrho_\varkappa\) befriedigt werden.

\Head{\SecMark{F03-s5}{§ 5}§. 5.}
Die Integration der linearen Differentialgleichung \(P(y) = 0\) ist auf die Ermittlung der Function
\[g(x, \varrho) = \sum g_\nu(\varrho) x^{\varrho+\nu} \tag{2.}\]
zurückgeführt, welche ausser der Variablen \(x\) noch den veränderlichen Parameter \(\varrho\) enthält. Zur Berechnung der Coefficienten \(g_\nu(\varrho)\) fanden wir die Gleichung\FA{q-F03-5-5}
\[g_\nu(\varrho) f(\varrho+\nu) + g_{\nu-1}(\varrho) f_1(\varrho+\nu+1) + \cdots + g_1(\varrho) f_{\nu-1}(\varrho+1) + g(\varrho) f_\nu(\varrho) = 0.\text{\Sic{f024}} \tag{5.}\]
Aus dieser soll jetzt eine andere Recursionsformel entwickelt werden, welche ebenso bequem zur Bestimmung der Functionen \(g_\nu(\varrho)\) dienen kann.

Zu dem Zwecke führen wir die Bezeichnungen
\[G_\nu(\varrho) = \frac{g_\nu(\varrho)}{f(\varrho) g(\varrho)} \tag{13.}\]
und\FA{q-F03-5-14}
\[G(x, \varrho) = \sum G_\nu(\varrho) x^{\varrho+\nu} = \frac{g(x, \varrho)}{f(\varrho) g(\varrho)}\text{\Sic{f025}} \tag{15.}\]
ein. Die Function \(G(x, \varrho)\) ist, wenn \(\varrho\) veränderlich ist, vollständig durch die Bedingungen definirt, dass sie die Differentialgleichung
\[P(y) = x^\varrho\]
befriedigt, bei einem Umlaufe der Variablen \(x\) um den Nullpunkt in sich selbst, mit einer Constanten multiplicirt, übergeht und, durch \(x^\varrho\) dividirt, für \NFolio{F03}{227}\(x = 0\) den Werth
\[G(\varrho) = \frac{1}{f(\varrho)} \tag{15.}\]
annimmt. Die Coefficienten \(G_\nu(\varrho)\) der Reihe \Go{de-q-F03-5-14}{(14.)} können mittelst der identischen Gleichung
\[\sum G_\nu(\varrho) f(x, \varrho+\nu) x^{\varrho+\nu} = x^\varrho \tag{16.}\]
gefunden werden. Aus derselben ergiebt sich nämlich, dass
\[G(\varrho) = \frac{1}{f(\varrho)} \tag{15.}\]
ist, und dass für die Functionen \(G_\nu(\varrho)\) dieselbe Recursionsformel \Go{de-q-F03-5-5}{(5.)} wie für \(g_\nu(\varrho)\) besteht. Da aber diese Recursionsformel eine in Bezug auf \(\varrho\) identische Gleichung ist, so kann man darin für \(\varrho\) auch \(\varrho+1\), \(\varrho+2\) u. s. w. setzen. Auf diese Weise gelangt man zu den Gleichungen
\[\Shrink{0.922}{\left\{\begin{array}{lllll} G_\nu(\varrho) & f(\varrho+\nu) + G_{\nu-1}(\varrho) & f_1(\varrho+\nu-1) + \cdots + G_1(\varrho) & f_{\nu-1}(\varrho+1) + G(\varrho) f_\nu(\varrho) & = 0, \\ G_{\nu-1}(\varrho+1) & f(\varrho+\nu) + G_{\nu-2}(\varrho+1) & f_1(\varrho+\nu-1) + \cdots + G(\varrho+1) & f_{\nu-1}(\varrho+1) & = 0, \\ \dots & \dots & \dots & \dots & \dots \\ G_1(\varrho+\nu-1) & f(\varrho+\nu) + G(\varrho+\nu-1) & f_1(\varrho+\nu-1) & & = 0. \end{array}\right.} \tag{17.}\]
Diese multipliciren wir der Reihe nach mit \(f(\varrho)\), \(f_1(\varrho)\), \(\ldots\) \(f_{\nu-1}(\varrho)\) und addiren sie. Setzt man zur Abkürzung
\[f(\varrho) G_\nu(\varrho) + f_1(\varrho) G_{\nu-1}(\varrho+1) + \cdots + f_{\nu-1}(\varrho) G_1(\varrho+\nu-1) + f_\nu(\varrho) G(\varrho+\nu) = F_\nu,\]
so ergiebt sich auf diese Weise
\[F_\nu f(\varrho+\nu) + F_{\nu-1} f_1(\varrho+\nu-1) + \cdots + F_1 f_{\nu-1}(\varrho+1) + f(\varrho) G(\varrho) f_\nu(\varrho) = f(\varrho+\nu) G(\varrho+\nu) f_\nu(\varrho).\]
Da aber
\[f(\varrho) G(\varrho) = f(\varrho+\nu) G(\varrho+\nu) = 1\]
ist, so folgt aus der vorigen Gleichung
\[F_\nu f(\varrho+\nu) + F_{\nu-1} f_1(\varrho+\nu-1) + \cdots + F_1 f_{\nu-1}(\varrho+1) = 0.\]
Nun ist
\[F_1 = f(\varrho) G_1(\varrho) + f_1(\varrho) G(\varrho+1) = \frac{G_1(\varrho)}{G(\varrho)} + \frac{f_1(\varrho)}{f(\varrho+1)} = \frac{G_1(\varrho) f(\varrho+1) + G(\varrho) f_1(\varrho)}{G(\varrho) f(\varrho+1)} = 0.\]
Setzt man daher in der für \(F_\nu\) gefundenen Recursionsformel \(\nu = 2\), so zeigt sich, dass auch \(F_2 = 0\) ist u. s. w. Allgemein ist also \(F_\nu = 0\) oder
\[f(\varrho) G_\nu(\varrho) + f_1(\varrho) G_{\nu-1}(\varrho+1) + \cdots + f_{\nu-1}(\varrho) G_1(\varrho+\nu-1) + f_\nu(\varrho) G(\varrho+\nu) = 0. \tag{17*.}\]
Dies ist die zweite Form der Recursionsformel, mittelst deren man ebenfalls \(G_\nu(\varrho)\) und \(g_\nu(\varrho)\) berechnen kann.

\NFolio{F03}{228}Multiplicirt man sie mit \(x^{\varrho+\nu}\) und summirt dann nach \(\nu\), so erhält man\FA{q-F03-5-16s}
\[\sum f_\nu(\varrho)G(x,\varrho+\nu) = x^\varrho. \tag{16*.}\]
Ist \(f(x,\varrho)\) eine ganze Function von \(x\), so ist diese Gleichung, deren linke Seite dann nur eine endliche Summe ist, eine Functionalgleichung, der \(G(x,\varrho)\) genügen muss.

Aus dieser Gleichung werden wir im nächsten Paragraphen weitere Folgerungen ableiten. Um schon hier ihre Brauchbarkeit zu zeigen, wollen wir sie auf die beiden Fälle anwenden, wo \(f(x,\varrho)\) eine ganze Function 0\textsuperscript{ten} oder 1\textsuperscript{ten} Grades ist.

Im ersten Falle ist
\[P(y) = ax^\lambda y^{(\lambda)}+a_1x^{\lambda-1}y^{(\lambda-1)}+\cdots+a_\lambda y\]
mit den constanten Coefficienten \(a,\penalty300  a_1,\penalty300  \ldots a_\lambda\), also \(P(y)=0\) die bekannte, zuerst von Cauchy (Exercices, Bd. I., S. 262) behandelte Differentialgleichung. Die Formel \Go{de-q-F03-5-16s}{(16*.)} lautet für diesen Fall
\[f(\varrho)G(x,\varrho) = x^\varrho.\]
Daher genügt
\[g(x,\varrho) = g(\varrho)x^\varrho\]
der Differentialgleichung
\[P(y) = f(\varrho)g(\varrho)x^\varrho,\]
wo für \(g(\varrho)\) eine willkürliche Function \(C\) von \(\varrho\) genommen werden kann. Einer einfachen Wurzel \(\varrho\) der Gleichung
\[f(\varrho) = a_0\varrho(\varrho-1)\ldots(\varrho-\lambda+1)+a_1\varrho(\varrho-1)\ldots(\varrho-\lambda+2)+\cdots+a_\lambda = 0\text{\Sic{f026}}\]
entspricht daher das Integral \(Cx^\varrho\), einer \(\varkappa\)fachen
\[x^\varrho(C^{(\varkappa)}+C^{(\varkappa-1)}\log x+\cdots+C(\log x)^\varkappa).\]

Im zweiten Falle \Fn{Ueber diese Differentialgleichung vergleiche man die Abhandlung von \emph{Malmstèn}, dieses Journal, Bd. 39, S. 99.} ist
\[P(y) = (a+bx)x^\lambda y^{(\lambda)}+(a_1+b_1x)x^{\lambda-1}y^{(\lambda-1)}+\cdots+(a_\lambda+b_\lambda x)y,\]
wo die Constante \(a\) nicht verschwinden darf. Aus Gleichung \Go{de-q-F03-5-16s}{(16*.)} ergiebt sich die Relation
\[f(\varrho)G(x,\varrho)+f_1(\varrho)G(x,\varrho+1) = x^\varrho,\]
in welcher
\[\begin{aligned} f(\varrho) &= a\varrho(\varrho-1)\ldots(\varrho-\lambda+1)+a_1\varrho(\varrho-1)\ldots(\varrho-\lambda+2)+\cdots+a_\lambda, \\ f_1(\varrho) &= b\varrho(\varrho-1)\ldots(\varrho-\lambda+1)+b_1\varrho(\varrho-1)\ldots(\varrho-\lambda+2)+\cdots+b_\lambda \end{aligned}\] \NFolio{F03}{229}zu setzen ist. Daraus folgt die Gleichung
\[G(x,\varrho) = \frac{x^\varrho}{f(\varrho)}-\frac{f_1(\varrho)}{f(\varrho)}G(x,\varrho+1),\]
durch deren wiederholte Anwendung sich ergiebt:
\[\begin{aligned} G(x,\varrho) = {} & \sum_0^\varkappa(-1)^\nu\frac{f_1(\varrho)f_1(\varrho+1)\ldots f_1(\varrho+\nu-1)}{f(\varrho)f(\varrho+1)\ldots f(\varrho+\nu-1)}\frac{x^{\varrho+\nu}}{f(\varrho+\nu)} \\ & +(-1)^{\varkappa+1}\frac{f_1(\varrho)f_1(\varrho+1)\ldots f_1(\varrho+\varkappa)}{f(\varrho)f(\varrho+1)\ldots f(\varrho+\varkappa)}G(x,\varrho+\varkappa+1). \end{aligned}\]
Aehnlich wie in diesem Falle kann man immer, wenn \(f(x,\varrho)\) eine ganze Function von \(x\) ist, die Formel \Go{de-q-F03-5-16s}{(16*.)} zur Ermittlung des Restes der Reihe \(G(x,\varrho)\) benutzen. Da wir wissen, dass diese Reihe convergent ist, so muss ihr Rest bei wachsendem \(\varkappa\) unendlich klein werden, und daher ist schliesslich
\[G(x,\varrho) = \sum_0^\infty(-1)^\nu\frac{f_1(\varrho)f_1(\varrho+1)\ldots f_1(\varrho+\nu-1)}{f(\varrho)f(\varrho+1)\ldots f(\varrho+\nu-1)}\frac{x^{\varrho+\nu}}{f(\varrho+\nu)}.\]
Der Convergenzbereich dieser Reihe ist ein um den Nullpunkt beschriebener Kreis, in dessen Innern \(p(x)=a+b(x)\)\Sic{f027} nicht verschwindet, auf dessen Peripherie also der Punkt \(-\frac{a}{b}\) liegt.

Wenn man aus den beiden Gleichungen
\[\begin{aligned} f(\varrho)G(x,\varrho)+f_1(\varrho)\quad & G(x,\varrho+1) = x^\varrho, \\ f(\varrho+1)G(x,\varrho+1)+f_1(\varrho+1) & G(x,\varrho+2) = x^{\varrho+1} \end{aligned}\]
\(x^\varrho\) eliminirt, so erhält man
\[f(\varrho)xG(x,\varrho)-(f(\varrho+1)-f_1(\varrho)x)G(x,\varrho+1)+f_1(\varrho+1)G(x,\varrho+2) = 0\text{\Sic{f028}}\]
oder
\[\frac{G(x,\varrho+1)}{G(x,\varrho)} = \frac{f(\varrho)x}{f(\varrho+1)-f_1(\varrho)x+f_1(\varrho+1)\frac{G(x,\varrho+2)}{G(x,\varrho+1)}}.\]
Daraus ergiebt sich für
\[G(x,\varrho) = \frac{x^\varrho}{f(\varrho)+f_1(\varrho)\frac{G(x,\varrho+1)}{G(x,\varrho)}}\]
die Kettenbruchentwicklung \Fn{Vergl. \emph{Euler}, Introductio in Analysin infinitorum, Tom. I., Cap. 18, 373.}
\[G(x,\varrho) = \frac{x^\varrho}{f(\varrho)+\frac{f(\varrho)f_1(\varrho)x}{f(\varrho+1)-f_1(\varrho)x+\frac{f(\varrho+1)f_1(\varrho+1)x}{f(\varrho+2)-f_1(\varrho+1)x+\cdots}}}.\] \NFolio{F03}{230}Da dieser Kettenbruch mit der Reihe für \(G(x,\varrho)\) Glied für Glied übereinstimmt, so convergirt er für dieselben Werthe von \(x\), wie diese.

Ein specieller Fall der eben behandelten Reihe ist die hypergeometrische Reihe \(F(\alpha,\penalty300 \beta,\penalty300 \gamma,\penalty300 x)\), welche der Differentialgleichung
\[(1-x^2)x^2y''+(\gamma-(\alpha+\beta+1)x)xy'-\alpha\beta xy = 0\text{\Sic{f029}}\]
genügt.

\Head{\SecMark{F03-s6}{§ 6}§. 6.}
Wenn \(f(x,\varrho)\) keine ganze Function ist, so steht auf der linken Seite der Gleichung \Go{de-q-F03-6-16s}{(16*.)} eine unendliche Reihe. Um ihren Convergenzbereich zu ermitteln, müssen wir die Grenze suchen, der sich \(G(x,\varrho)\) bei wachsendem \(\varrho\) nähert. In dem Ausdrucke
\[f(\varrho)x^{-\varrho}G(x,\varrho)\]
ist der Coefficient von \(x^\nu\)
\[f(\varrho)G_\nu(\varrho) = \frac{h_\nu(\varrho)}{f(\varrho+1)f(\varrho+2)\ldots f(\varrho+\nu)},\]
wo die ganze Function \(h_\nu(\varrho)\) durch die Gleichung \Go{de-q-F03-4-7}{(7.)} in Form einer Determinante gegeben ist. Jedes Glied dieser Determinante ist ein Product von \(\nu\)-Factoren, das aus jeder Verticalreihe ein Element enthält, und hat daher die Form
\[\pm f_{\mu_1}(\varrho)f_{\mu_2}(\varrho+1)\ldots f_{\mu_\nu}(\varrho+\nu-1)\]
wo \(\mu_1,\penalty300  \mu_2,\penalty300  \ldots \mu_\nu\) Zahlen von 0 bis \(\nu\) sind. Setzt man
\[p(x) = \sum a_\nu x^\nu,\]
so ist
\[\lim\frac{f_{\mu_\varkappa}(\varrho+\varkappa-1)}{f(\varrho+\varkappa)} = \frac{a_{\mu_\varkappa}}{a}, \qquad (\varrho=\infty)\]
und folglich
\[\lim\frac{f_{\mu_1}(\varrho)f_{\mu_2}(\varrho+1)\ldots f_{\mu_\nu}(\varrho+\nu-1)}{f(\varrho+1)f(\varrho+2)\ldots f(\varrho+\nu)} = \frac{a_{\mu_1}a_{\mu_2}\ldots a_{\mu_\nu}}{a^\nu}.\]
Daher nähert sich \(f(\varrho)G_\nu(\varrho)\) bei wachsendem \(\varrho\) der Grenze
\[b_\nu = \frac{(-1)^\nu}{a^\nu}\begin{vmatrix} a_1 & a_2 & \ldots & a_{\nu-1} & a_\nu \\ a & a_1 & \ldots & a_{\nu-2} & a_{\nu-1} \\ 0 & a & \ldots & a_{\nu-3} & a_{\nu-2} \\ \dots & \dots & \dots & \dots & \dots \\ 0 & 0 & \ldots & a & a_1 \end{vmatrix}.\] \NFolio{F03}{231}Bedenkt man, wie die Gleichung \Go{de-q-F03-4-7}{(7.)} aus der Formel \Go{de-q-F03-5-5}{(5.)} abgeleitet wurde, so erhält man zur Berechnung von \(b_\nu\) die Recursionsformel
\[ab_\nu+a_1b_{\nu-1}+\cdots+a_\nu b = 0.\]

Mittelst derselben lässt sich der Beweis für die Convergenz der Reihe \(\sum b_\nu x^\nu\) nach der in \Go{de-F03-s2}{§. 2} angewandten Methode führen. Sind nämlich \(A_\nu\) und \(B_\nu\) die absoluten Beträge von \(a_\nu\) und \(b_\nu\), so ist
\[B_{\nu+1} \leq \frac{1}{A}(B_\nu A_1+B_{\nu-1}A_2+\cdots+BA_{\nu+1}).\]
Wenn nun für die Werthe von \(x\) auf dem mit dem Radius \(R\) um den Nullpunkt beschriebenen Kreise die Reihe für \(p(x)\) convergent ist, und der absolute Betrag dieser Function den Werth \(M\) nicht überschreitet, so ist
\[A_\nu < MR^{-\nu}\]
und folglich
\[B_{\nu+1} < \frac{M}{A}(B_\nu R^{-1}+B_{\nu-1}R^{-2}+\cdots+BR^{-(\nu+1)}).\]
Bezeichnet man die rechte Seite dieser Ungleichheit mit \(C_{\nu+1}\), so ist
\[C_{\nu+1} = \frac{MB_\nu}{AR}+\frac{C_\nu}{R}\]
oder, weil \(B_\nu<C_\nu\) ist
\[\frac{C_{\nu+1}}{C_\nu} < \frac{M+A}{AR}.\]
Daher convergirt die Reihe \(\sum C_\nu x^\nu\) und um so mehr \(\sum b_\nu x^\nu\) innerhalb des mit dem Radius \(\frac{AR}{M+A}\) um den Nullpunkt beschriebenen Kreises.

Nun ist aber
\[\sum a_\nu x^\nu\ldotp\sum b_\nu x^\nu = \sum(ab_\nu+a_1b_{\nu-1}+\cdots+a_\nu b)x^\nu = a,\]
da \(b=1\) ist. Folglich ist
\[\sum b_\nu x^\nu = \frac{a}{p(x)}\FnM\text{\Sic{f030}}\]\FnT{Beiläufig ergiebt sich daraus der Satz: \Par Wenn für die Werthe von \(x\) auf dem mit dem Radius \(R\) um den Nullpunkt beschriebenen Kreise die Reihe \(p(x)=\sum a_\nu x^\nu\) convergirt und dem absoluten Betrage nach die Grösse \(M\) nicht überschreitet und wenn ihr constantes Glied nicht verschwindet, sondern den absoluten Betrag \(A\) hat, so liegt keine Wurzel der Gleichung \(p(x)=0\) dem absoluten Betrage noch unter der Grenze \(\frac{AR}{M+A}\).} \NFolio{F03}{232}und daher
\[\lim G(x, \varrho) = \frac{a}{p(x)} \lim \frac{x^{\varrho}}{f(\varrho)}, \qquad (\varrho = \infty).\]
Zu demselben Resultat gelangt man auf folgendem\Fn{Diese Methode hat zuerst Herr \emph{Thomé} (dieses Journal Bd. 66, S. 329) angewendet, um die Grenze zu ermitteln, der sich die Näherungsnenner der \emph{Gaussischen} Kettenbrüche nähern.} Wege: Die Function \(G(x, \varrho)\) ist vollständig definirt durch die Bedingungen der Differentialgleichung \(P(y) = x^{\varrho}\) zu genügen und, durch \(x^{\varrho}\) dividirt, in der Umgebung des Nullpunktes eindeutig und für \(x = 0\) gleich \(\frac{1}{f(\varrho)}\) zu werden. Setzt man
\[y = \frac{x^{\varrho}}{f(\varrho)} z,\]
so nimmt die Differentialgleichung \(P(y) = x^{\varrho}\) die Form
\[\frac{p(x)}{f(\varrho)} x^{\lambda} z^{(\lambda)} + \frac{p_1(x, \varrho)}{f(\varrho)} x^{\lambda-1} z^{(\lambda-1)} + \cdots + \frac{p_{\lambda-1}(x, \varrho)}{f(\varrho)} x z^{(1)} + \frac{f(x, \varrho)}{f(\varrho)} z = 1,\]
wo \((p_{\varkappa}(x, \varrho))\)\Sic{f031} \((\varkappa = 1,\penalty300  2,\penalty300  \ldots \lambda - 1)\) eine ganze Function \(\varkappa\)\textsuperscript{ten} Grades von \(\varrho\) ist. Die Coefficienten dieser Differentialgleichung sind für alle Werthe von \(\varrho\), für die \(f(\varrho)\) nicht verschwindet, bestimmte, endliche Functionen von \(x\). Schliessen wir daher ausser den Wurzeln der Gleichung \(f(\varrho) = 0\) noch alle Grössen, welche um positive ganze Zahlen kleiner als diese Wurzeln sind, vom Gebiete von \(\varrho\) aus, so hat diese Differentialgleichung nach einem weiter unten angeführten Satze ein ganz bestimmtes Integral, welches in der Umgebung des Nullpunktes eindeutig ist und für \(x = 0\) den Werth 1 annimmt. Dasselbe bleibt, wie die im Anfang dieses Paragraphen angestellten Betrachtungen zeigen, nebst seinen Ableitungen endlich, wenn \(\varrho\) sich der Grenze \(\infty\) nähert. Setzen wir \(\varrho = \infty\), so lautet die Differentialgleichung, da der Coefficient von \(\varrho^{\lambda}\) in \(f(x, \varrho)\) gleich \(p(x)\) und in \(f(\varrho)\) gleich \(a\) ist
\[\frac{p(x)}{a} z = 1,\]
und daraus ergiebt sich wieder
\[\lim f(\varrho) x^{-\varrho} G(x, \varrho) = \frac{a}{p(x)}.\]
Die Annahme, dass \(p(x)\) von Eins verschieden ist, ist nur dann vortheilhaft, wenn dadurch \(f(x, \varrho)\) zu einer ganzen Function von \(x\) wird. Ist dies nicht der Fall, so soll \(p(x) = 1\) angenommen werden. Dann ist
\[\lim G(x, \varrho) = \lim \frac{x^{\varrho}}{f(\varrho)},\] \NFolio{F03}{233}und daher convergirt die Reihe\FA{q-F03-6-16s}
\[\sum f_{\nu}(\varrho) G(x, \varrho + \nu) = x^{\varrho} \tag{16*.}\]
ebenso weit, wie
\[\sum \frac{f_{\nu}(\varrho) x^{\varrho+\nu}}{f(\varrho + \nu)}\]
oder wie
\[\sum f_{\nu}(\varrho) x^{\nu} = f(x, \varrho),\]
d. h., innerhalb des Kreises, in dessen Innern auch \(G(x, \varrho)\), \(G(x, \varrho + 1)\), \(\ldots\) sämmtlich convergiren.

Damit diese Functionen in diesem Bereiche stets endlich bleiben, schliessen wir wie schon oben die Wurzeln der Gleichungen \(f(\varrho) = 0\), \(f(\varrho + 1) = 0\), \(\ldots\) vom Gebiete von \(\varrho\) aus. Wenn man dann die Gleichungen
\[\begin{gathered} \sum f_{\nu}(\varrho) G(x, \varrho + \nu) = x^{\varrho}, \\ \sum f_{\nu}(\varrho + 1) G(x, \varrho + \nu + 1) = x^{\varrho+1} \quad \text{u. s. w.} \end{gathered}\]
mit gewissen Coefficienten \(a\), \(a_1\), \(\ldots\) multiplicirt und addirt, so erhält man eine Gleichung von der Form
\[\sum a_{\nu} x^{\varrho+\nu} = \sum c_{\nu} G(x, \varrho + \nu).\]
Daraus schliesst man, dass eine Function, die, durch \(x^{\varrho}\) dividirt, in der Umgebung des Nullpunktes eindeutig ist und für \(x = 0\) den nicht verschwindenden Werth \(a\) annimmt, in eine Reihe von der Form \(\sum c_{\nu} G(x, \varrho + \nu)\) entwickelbar ist. Strenger lässt sich dieser Satz folgendermassen beweisen.

Ist \(H(x)\) eine Function, die, durch \(x^{\varrho}\) dividirt, in der Umgebung des Nullpunktes eindeutig ist und für \(x = 0\) nicht verschwindet, also von der Form \(\sum c_{\nu} x^{\varrho+\nu}\), und ist \(\varrho\) keine Wurzel der Gleichung \(f(\varrho) = 0\) noch um eine ganze Zahl kleiner als eine solche Wurzel, so ist eine Function \(F(x)\) vollständig bestimmt durch die Bedingungen, dass sie der Differentialgleichung
\[P(y) = H(x)\]
genügen und in der Umgebung des Nullpunktes in eine Reihe von der Form \(\sum a_{\nu} x^{\varrho+\nu}\) entwickelbar sein soll, in der \(a\) von Null verschieden ist. Denn diese Function \(F(x)\) genügt auch der homogenen linearen Differentialgleichung
\[H(x) \frac{dP(y)}{dx} - H'(x) P(y) = 0,\]
deren zum Nullpunkt gehörige determinirende Fundamentalgleichung nach einem Satze des Herrn \emph{Fuchs} (dieses Journal Bd. 68, S. 372) durch \(\varrho\) und \NFolio{F03}{234}die Wurzeln der Gleichung \(f(\varrho) = 0\) befriedigt wird. In Folge unserer Annahmen bildet \(\varrho\) entweder eine Gruppe für sich oder diejenige Wurzel einer Gruppe, deren reeller Theil am grössten ist. Das Integral dieser Differentialgleichung, welches zur Wurzel \(\varrho\) gehört, ist daher bis auf einen constanten Factor vollständig bestimmt.

Wenn umgekehrt die Function \(F(x)\) durch die Reihe
\[F(x) = \sum a_{\nu} x^{\varrho+\nu}\]
gegeben ist, in der \(a\) nicht verschwindet, und die in einem um den Nullpunkt beschriebenen Kreise convergirt, so ist die Reihe
\[P(F(x)) = \sum c_{\nu} x^{\varrho+\nu}\]
ebenfalls convergent und hat ein von Null verschiedenes Anfangsglied \(c = a f(\varrho)\). Eine Function, welche die Differentialgleichung
\[P(y) = \sum c_{\nu} x^{\varrho+\nu}\]
befriedigt und, durch \(x^{\varrho}\) dividirt, in der Umgebung des Nullpunktes eindeutig ist und für \(x = 0\) den Werth \(a = \frac{c}{f(\varrho)}\) annimmt, kann demnach von \(F(x)\) nicht verschieden sein. Alle diese Bedingungen erfüllt aber die Reihe
\[\sum c_{\nu} G(x, \varrho + \nu).\]
Denn sie convergirt in dem Bereiche, in welchem \(\sum c_{\nu} x^{\varrho+\nu}\) und \(G(x, \varrho)\) convergiren und genügt der Differentialgleichung
\[P(y) = \sum c_{\nu} x^{\varrho+\nu},\]
weil
\[P(\sum c_{\nu} G(x, \varrho + \nu)) = \sum c_{\nu} P(G(x, \varrho + \nu))\]
und
\[P(G(x, \varrho + \nu)) = x^{\varrho+\nu}\]
ist. Daher muss
\[F(x) = \sum c_{\nu} G(x, \varrho + \nu)\]
sein.

So folgt z. B. aus der in \Go{de-F03-s1}{§. 1} benutzten Relation
\[P(x^{\varrho}) = x^{\varrho} f(x, \varrho) = \sum f_{\nu}(\varrho) x^{\varrho+\nu}\]
die Gleichung
\[\sum f_{\nu}(\varrho) G(x, \varrho + \nu) = x^{\varrho}. \tag{16*.}\]
Dies ist eine einfache Verification der Formel, welche oben durch eine mühsame Rechnung abgeleitet wurde.

\NFolio{F03}{235}Wenn keine Wurzel der Gleichung \(f(\varrho) = 0\) eine positive ganze Zahl oder Null ist, so lässt sich jede in der Umgebung des Nullpunktes eindeutige und stetige Function von \(x\) in eine Reihe entwickeln, welche nach den Functionen
\[G(x, 0), \quad G(x, 1), \quad \ldots\]
fortschreitet und innerhalb eines um den Nullpunkt beschriebenen Kreises convergirt, in dessen Innern sowohl die zu entwickelnde Function als auch die Entwickelungsfunctionen eindeutig und stetig sind.

Berlin, den 15. April 1873.

\selectlanguage{german}\frenchspacing
\UnitStart{F04}{1}{1873b. Irreductibilität linearer Differentialgleichungen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 76 (1873), pp.~236–270}
\NFolio{F04}{236}\ChapTitle{Ueber den Begriff der Irreductibilität in der Theorie der linearen Differentialgleichungen.}
\Center{(Von Herrn \emph{G. Frobenius}.)}
\ShortRule
Das allgemeine Integral einer gewöhnlichen Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung hängt nicht von einer, sondern von \(\lambda+1\) unabhängigen Veränderlichen ab, von denen die eine, nach welcher die gesuchte Function in der gegebenen Gleichung differentiirt wird, die Variable genannt wird, die übrigen \(\lambda\) aber, welche nicht in die Differentialgleichung eingehen, als willkürliche Constanten bezeichnet werden. In Folge davon ist man gewohnt, eine Differentialgleichung als das Resultat der Elimination der willkürlichen Constanten aus einer Function und ihren Ableitungen aufzufassen.

In der neueren Zeit aber hat sich noch eine andere, von der früheren etwas abweichende Anschauung über die Differentialgleichungen geltend gemacht. Man bemerkte nämlich, dass, wenn ein so unbestimmter Ausdruck erlaubt ist, die Integrale der Differentialgleichungen meistens in höherem Maasse vieldeutig sind, als ihre Coefficienten, dass also, um bei dem einfachsten Falle stehen zu bleiben, die Integrale von Differentialgleichungen mit eindeutigen Coefficienten in der Regel mehrwerthige Functionen sind. Daher ist es jetzt auch gestattet, die Differentialgleichungen als Gleichungen aufzufassen, in deren Coefficienten die Vieldeutigkeit der sie befriedigenden Functionen ganz oder zum Theil verwischt erscheint, und die deshalb zur Definition mehrwerthiger Functionen in besonderer Weise geeignet sind.

Nach der ersten Anschauungsweise heisst eine Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung vollständig integriren: einen ihr genügenden Ausdruck angeben, der \(\lambda\) von einander unabhängige willkürliche Constanten enthält; nach der zweiten: den Verlauf der sie befriedigenden analytischen Functionen durch die ganze Ebene, insbesondere in der Umgebung der Verzweigungs- und Unstetigkeitswerthe verfolgen. Die erste Aufgabe hat für die angewandte, die zweite für die reine Analysis höheres Interesse. Indessen ist nicht zu verkennen, dass der Unterschied zwischen beiden Betrachtungsweisen nicht so gross ist, wie es vielleicht den Anschein hat, und mehr die Form als die Sache angeht.

\NFolio{F04}{237}Meine Bemühungen, den Begriff der Irreductibilität, welcher für die ganze Mathematik und namentlich für die Theorie der algebraischen Gleichungen von einer so hervorragenden Wichtigkeit ist, auch in die Lehre von den Differentialgleichungen einzuführen, blieben so lange erfolglos, als ich die frühere Anschauungsweise festhielt. Den Grund davon wird eine Vergleichung mit den algebraischen Gleichungen leicht aufhellen. So lange man deren linke Seite als ein Product von linearen Factoren auffasst, sind sie stets reductibel. Geht man dagegen von einer auf irgend eine Weise, z. B. durch einen periodischen Kettenbruch gegebenen irrationalen Zahl aus und fragt nach den algebraischen Gleichungen mit rationalen Coefficienten, denen sie genügt, so wird man sofort darauf geführt, die eine, welche in allen andern als Factor auftritt, als irreductibel, die übrigen aber als reductibel zu bezeichnen.

Von der zweiten Anschauung über die Differentialgleichungen ausgehend, nenne ich eine Differentialgleichung, deren Coefficienten in einem gewissen Theile der Ebene eindeutig definirte analytische Functionen sind, irreductibel, wenn sie mit keiner Differentialgleichung niedrigerer Ordnung oder bei gleicher Ordnung niedrigeren Grades, deren Coefficienten in demselben Flächenstück einwerthige analytische Functionen sind, ein Integral gemeinsam hat. Dieser Definition gemäss ist z. B. jede algebraische Differentialgleichung, unter deren Integralen sich algebraische Functionen befinden, reductibel, weil sie mit einer algebraischen Differentialgleichung nullter Ordnung Integrale gemeinsam hat.

Weil aber von der allgemeinen Theorie der Differentialgleichungen wenig mehr, als der Satz des Herrn \emph{Weierstrass} über die Existenz ihrer Integrale bekannt ist, so werde ich mich, um den Begriff der Irreductibilität zu erläutern, auf die Differentialgleichungen von einer höheren als der ersten Ordnung beschränken, deren Theorie allein genauer erforscht ist, auf die linearen. Und da es mir bei der Einführung eines neuen Begriffs weniger auf Allgemeinheit, als auf Genauigkeit ankommt, so werde ich nur die zuerst von Herrn \emph{Fuchs} (dieses Journal Bd. 66, S. 146) untersuchte merkwürdige Klasse von homogenen linearen Differentialgleichungen in den Kreis meiner Untersuchungen ziehen, deren Integrale nur eine endliche Anzahl singulärer Stellen haben und an jeder derselben, \(a\), mit einer endlichen Potenz von \(x-a\) \(\left(\text{oder } \frac{1}{x} \text{ für } a=\infty\right)\) multiplicirt, endlich bleiben. Wenn eine solche mit einer anderen von derselben Beschaffenheit aber niedrigerer Ordnung ein Integral \NFolio{F04}{238}gemeinsam hat, so soll sie reductibel, im entgegengesetzten Falle irreductibel genannt werden. Wo im Folgenden von einer linearen Differentialgleichung schlechthin gesprochen wird, soll stets eine solche darunter verstanden werden. Ehe ich aber an die Herleitung der Eigenschaften der irreductibeln linearen Differentialgleichungen gehen kann, muss ich zwei Hülfssätze beweisen, auf denen die weitere Entwicklung zum grössten Theile beruht.

\Head{\SecMark{F04-s1}{§ 1}§. 1.}
Die Functionen \(y_1\), \(y_2\), \(\ldots\) \(y_\lambda\) seien durch \(\lambda\) nach ganzen positiven Potenzen von \(x-x_0\) fortschreitende Reihen definirt, die innerhalb eines mit dem Radius \(r\) um den Punkt \(x_0\) beschriebenen Kreises sämmtlich convergiren. Wir beschränken alsdann die Veränderlichkeit von \(x\) vorläufig auf die Fläche dieses Kreises. Besteht zwischen diesen Functionen eine homogene lineare Gleichung mit constanten Coefficienten
\[c_1y_1+c_2y_2+\cdots+c_\lambda y_\lambda = 0,\]
so ergiebt sich, indem man dieselbe wiederholt differentiirt, und aus ihr und den \(\lambda-1\) ersten aus ihr abgeleiteten Gleichungen die Constanten \(c_1\), \(c_2\), \(\ldots\) \(c_\lambda\) eliminirt, das Verschwinden der Determinante
\[D = \sum\pm y_1y_2^{(1)}\ldots y_\lambda^{(\lambda-1)},\]
in der \(y_\alpha^{(\beta)}\) die \(\beta\)\textsuperscript{te} Ableitung von \(y_\alpha\) bedeutet. Aber auch umgekehrt folgt aus dem Verschwinden des Ausdrucks \(D\), den wir \emph{die Determinante der Functionen} \(y_1\), \(y_2\), \(\ldots\) \(y_\lambda\) nennen wollen, das Bestehen einer homogenen linearen Gleichung mit constanten Coefficienten zwischen den \(\lambda\) Functionen.

Um dies zu beweisen, nehmen wir zunächst an, dass die Unterdeterminante \((\lambda-1)\)\textsuperscript{ten} Grades, \(D'\), welche in der Entwicklung von \(D\) den Coefficienten von \(y_\lambda^{(\lambda-1)}\) bildet, nicht identisch verschwindet. Löst man dann die \(\lambda-1\) homogenen linearen Gleichungen
\[\left\{\begin{array}{llll} z_1y_1 & +z_2y_2 & +\cdots+z_\lambda y_\lambda & = 0, \\ z_1y_1^{(1)} & +z_2y_2^{(1)} & +\cdots+z_\lambda y_\lambda^{(1)} & = 0, \\ \dots & \dots & \dots & \\ z_1y_1^{(\lambda-2)} & +z_2y_2^{(\lambda-2)} & +\cdots+z_\lambda y_\lambda^{(\lambda-2)} & = 0 \end{array}\right. \tag{A.}\]
nach den Unbekannten \(z_1\), \(z_2\), \(\ldots\) \(z_\lambda\) auf, so erhält man gemäss unserer Voraussetzung für die Verhältnisse
\[\frac{z_1}{z_\lambda}, \quad \frac{z_2}{z_\lambda}, \quad \ldots \quad \frac{z_{\lambda-1}}{z_\lambda}\] \NFolio{F04}{239}völlig bestimmte endliche Functionen. Diese müssen in Folge der Annahme \(D=0\) auch die Gleichung
\[z_1y_1^{(\lambda-1)}+z_2y_2^{(\lambda-1)}+\cdots+z_\lambda y_\lambda^{(\lambda-1)} = 0\]
befriedigen. Mit Berücksichtigung derselben erhält man aus dem Gleichungssystem (A.) durch Differentiation das folgende:
\[\left\{\begin{array}{llll} z'_1y_1 & +z'_2y_2 & +\cdots+z'_\lambda y_\lambda & = 0, \\ z'_1y_1^{(1)} & +z'_2y_2^{(1)} & +\cdots+z'_\lambda y_\lambda^{(1)} & = 0, \\ \dots & \dots & \dots & \\ z'_1y_1^{(\lambda-2)} & +z'_2y_2^{(\lambda-2)} & +\cdots+z'_\lambda y_\lambda^{(\lambda-2)} & = 0, \end{array}\right. \tag{B.}\]
in welchem \(z'_\varkappa\) die Ableitung von \(z_\varkappa\) bezeichnet. Da aber durch die Gleichungen (A.) die Verhältnisse
\[\frac{z_1}{z_\lambda}, \quad \frac{z_2}{z_\lambda}, \quad \ldots \quad \frac{z_{\lambda-1}}{z_\lambda}\]
vollständig bestimmt werden, so müssen sich aus dem mit (A.) identischen Gleichungssystem (B.) für die Verhältnisse
\[\frac{z'_1}{z'_\lambda}, \quad \frac{z'_2}{z'_\lambda}, \quad \ldots \quad \frac{z'_{\lambda-1}}{z'_\lambda}\]
dieselben Werthe ergeben, oder es muss für \(\varkappa=1,\penalty300  2,\penalty300  \ldots \lambda-1\)
\[\frac{z_\varkappa}{z_\lambda}=\frac{z'_\varkappa}{z'_\lambda}, \quad \frac{d}{dx}\frac{z_\varkappa}{z_\lambda}=0, \quad \frac{z_\varkappa}{z_\lambda}=\frac{c_\varkappa}{c_\lambda}\]
sein, wenn \(c_1\), \(c_2\), \(\ldots\) \(c_\lambda\) Constanten sind, von denen \(c_\lambda\) willkürlich, aber von Null verschieden ist. Aus der ersten Gleichung des Systems (A.) folgt daher die Relation
\[c_1y_1+c_2y_2+\cdots+c_\lambda y_\lambda = 0. \tag{C.}\]

Wenn \(D'=0\) ist, aber die Unterdeterminante \((\lambda-2)\)\textsuperscript{ten} Grades \(D''\), welche in \(D'\) den Coefficienten von \(y_{\lambda-1}^{(\lambda-2)}\) bildet, nicht identisch verschwindet, so ergiebt sich auf demselben Wege eine Relation von der Form
\[c_1y_1+c_2y_2+\cdots+c_{\lambda-1}y_{\lambda-1} = 0,\]
in welcher \(c_{\lambda-1}\) von Null verschieden ist. Indem man so weiter schliesst, beweist man, dass aus der Annahme \(D=0\) stets eine Gleichung von der Form (C.) folgt, in welcher die Constanten \(c_1\), \(c_2\), \(\ldots\) \(c_\lambda\) nicht sämmtlich verschwinden, wenn man bedenkt, dass auch die Gleichung \(y_1=0\) unter dieser Form enthalten ist.

Im Folgenden sollen mehrere Functionen von einander unabhängig genannt \NFolio{F04}{240}werden, wenn zwischen ihnen keine homogene lineare Gleichung mit constanten Coefficienten besteht. Alsdann können wir den Satz aussprechen:

\emph{Wenn mehrere Functionen von einander unabhängig sind, so ist ihre Determinante von Null verschieden; wenn sie aber nicht von einander unabhängig sind, so ist ihre Determinante gleich Null.}

Derselbe ist zunächst nur für das Innere des mit dem Radius \(r\) um den Punkt \(x_0\) beschriebenen Kreises bewiesen. Nach einem bekannten Theorem der Functionentheorie ergiebt sich daraus seine Gültigkeit für alle Theile der Ebene, nach denen hin man die \(\lambda\) Functionen sämmtlich fortsetzen kann, vorausgesetzt, dass man unter \(y_1\), \(y_2\), \(\ldots\) \(y_\lambda\) stets simultane Werthe dieser Functionen versteht, d. h. solche, welche sie annehmen, wenn sie alle auf demselben Wege fortgesetzt werden.

Man leitet den bewiesenen Satz gewöhnlich aus der Theorie der linearen Differentialgleichungen ab. Es kam mir hier darauf an, ihn unabhängig von dieser Lehre zu begründen.

\Head{\SecMark{F04-s2}{§ 2}§. 2.}
Seien wieder eine oder mehrere Functionen \(u\), \(v\), \(w\), \(\ldots\) durch Reihen definirt, die nach ganzen positiven Potenzen von \(x-x_0\) fortschreiten und in der Umgebung des Punktes \(x_0\) convergiren. Wir nehmen an, dass dieselben sich über die ganze Ebene mit Ausschluss einer endlichen Anzahl singulärer Stellen fortsetzen lassen und an jedem singulären Punkte, \(a\), mit einer endlichen Potenz von \(x-a\) \(\left(\text{oder } \frac{1}{x} \text{ für } a=\infty\right)\) multiplicirt, endlich bleiben. Denkt man sich, dass die unabhängige Veränderliche \(x\) von \(x_0\) aus alle möglichen durch keinen singulären Punkt hindurchführenden geschlossenen Wege durchläuft, so gehen die gegebenen Functionenelemente in die sämmtlichen verschiedenen Zweige der Functionen \(u\), \(v\), \(w\), \(\ldots\) über. Von diesen setzen wir voraus, dass sie sich alle in der Form
\[c_1y_1+c_2y_2+\cdots+c_\lambda y_\lambda\]
darstellen lassen, wo \(c_1\), \(c_2\), \(\ldots\) \(c_\lambda\) Constanten sind und \(y_1\), \(y_2\), \(\ldots\) \(y_\lambda\) von einander unabhängige Zweige der Functionen \(u\), \(v\), \(w\), \(\ldots\) bezeichnen, oder, um diese im Folgenden oft wiederkehrende Bedingung kürzer auszudrücken, wir nehmen an, dass unter den verschiedenen Zweigen der Functionen \(u\), \(v\), \(w\), \(\ldots\) nur \(\lambda\) von einander unabhängige enthalten sind.

\NFolio{F04}{241}Setzt man nun
\[\sum\pm yy_1^{(1)}\ldots y_\lambda^{(\lambda)} = Dy^{(\lambda)}+D_1y^{(\lambda-1)}+\cdots+D_\lambda y,\]
so ist \(D\) als Determinante von \(\lambda\) unter einander unabhängigen Functionen von Null verschieden, und die lineare Differentialgleichung
\[P = y^{(\lambda)}+\frac{D_1}{D}y^{(\lambda-1)}+\cdots+\frac{D_\lambda}{D}y = 0\]
hat die Functionen \(y_1\), \(y_2\), \(\ldots\) \(y_\lambda\) und daher auch ihre linearen Verbindungen \(u\), \(v\), \(w\), \(\ldots\) zu particulären Integralen. Durchläuft \(x\) irgend einen geschlossenen Weg, so verwandelt sich \(y_\varkappa\) der Annahme nach in einen Ausdruck von der Form
\[c_{\varkappa1}y_1+c_{\varkappa2}y_2+\cdots+c_{\varkappa\lambda}y_\lambda,\]
und daher gehen \(D\), \(D_1\), \(\ldots\) \(D_\lambda\) nach dem Multiplicationstheorem der Determinanten in sich selbst über, multiplicirt mit der Determinante
\[C = \sum\pm c_{11}c_{22}\ldots c_{\lambda\lambda}.\]

Wenn die Constante \(C\) für irgend einen der geschlossenen Wege, die \(x\) durchlaufen kann, den Werth Null hätte, so würde \(D\) auf dieser Linie in \(CD=0\) übergehen und mithin ein Zweig der Function \(D\) identisch verschwinden. Dann müsste aber die analytische Function \(D\) überhaupt gleich Null sein, was nicht angeht. Da also \(C\) für jeden Weg einen bestimmten, von Null verschiedenen, endlichen Werth hat, so kann der Bruch \(\frac{CD_\varkappa}{CD}\) durch \(C\) gehoben werden, und folglich sind die Coefficienten der linearen Differentialgleichung \(P=0\) eindeutige Functionen von \(x\). Da sie aber ebenso wie \(u\), \(v\), \(w\), \(\ldots\) an jeder Stelle, \(a\), mit einer endlichen Potenz von \(x-a\) \(\left(\text{oder } \frac{1}{x} \text{ für } a=\infty\right)\) multiplicirt, endlich bleiben, so müssen sie rationale Functionen von \(x\) sein. Weil deren Nenner alle zusammen nicht unendlich oft verschwinden können, so besitzt die Differentialgleichung \(P=0\) nur eine endliche Anzahl singulärer Punkte\Fn{Die singulären Punkte einer linearen Differentialgleichung sind nicht identisch mit den singulären Punkten der sie befriedigenden Functionen. Die letzteren sind diejenigen Stellen, an denen die Entwickelbarkeit der Integrale, die ersteren diejenigen, an denen, falls der Coefficient der höchsten Ableitung gleich Eins ist, die Entwickelbarkeit der Coefficienten nach ganzen positiven Potenzen der Aenderung des Arguments aufhört. Zu den singulären Punkten der Differentialgleichung gehören ausser den singulären Punkten der Integrale noch die ausserwesentlich singulären Stellen. (Vergl. die Abh. des Herrn \emph{Fuchs}, dieses Journal, Bd. 68, S. 378.)} und hat mithin in Folge der Beschaffenheit \NFolio{F04}{242}ihrer Integrale die Form
\[y^{(\lambda)}+\frac{p_1}{p}y^{(\lambda-1)}+\frac{p_2}{p^2}y^{(\lambda-2)}+\cdots+\frac{p_\lambda}{p^\lambda}y = 0,\]
wo \(p\), \(p_1\), \(\ldots\) \(p_\lambda\) ganze Functionen sind, \(p\) keinen quadratischen Divisor hat, und \(p_\varkappa\), wenn \(p\) vom \(\mu\)\textsuperscript{ten} Grade ist, den \(\varkappa(\mu-1)\)\textsuperscript{ten} Grad nicht überschreitet. Damit ist der Satz bewiesen:

\emph{Wenn mehrere über die ganze Ebene fortsetzbare analytische Functionen nur eine endliche Anzahl singulärer Stellen haben und an jeder derselben, mit einer endlichen Potenz der Aenderung des Arguments multiplicirt, endlich bleiben, und wenn unter ihren verschiedenen Zweigen nur \(\lambda\) von einander unabhängige enthalten sind, so genügen sie einer linearen Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung.}

Functionen der angegebenen Art sind z. B. die Wurzeln einer algebraischen Gleichung, deren Coefficienten rationale Functionen einer Variablen sind. Von diesen gilt also der Satz:

\emph{Wenn sich die Wurzeln einer algebraischen Gleichung durch \(\lambda\) unter ihnen und nicht durch weniger als \(\lambda\) linear mit constanten Coefficienten ausdrücken lassen, so genügen sie einer linearen Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung.}

Man kann umgekehrt die Frage aufwerfen, unter welchen Bedingungen eine lineare Differentialgleichung algebraische Integrale hat. Wenn eine Differentialgleichung durch eine Wurzel \(y\) einer irreductibeln algebraischen Gleichung zwischen \(x\) und \(y\) befriedigt wird, so müssen ihr auch die sämmtlichen verschiedenen Zweige der Function \(y\), d. h. alle Wurzeln jener irreductibeln Gleichung genügen. Wenn diese sich durch \(\mu\) von ihnen linear mit constanten Coefficienten ausdrücken lassen, so genügt \(y\) einer linearen Differentialgleichung \(\mu\)\textsuperscript{ter} Ordnung, die nur algebraische Integrale hat, während die gegebene Differentialgleichung ausserdem noch andere haben kann. Die Frage nach der Integrabilität einer linearen Differentialgleichung durch algebraische Functionen zerlegt sich somit in die zwei Fragen, ob eine lineare Differentialgleichung mit einer andern niedrigerer Ordnung Integrale gemeinsam hat, und ob sie nur algebraische Functionen zu Integralen hat\Fn{Vergl. \emph{Abel}, oeuvres complètes, Tom. II., pag. 189.}. Und das erstere Problem ist es, auf das ich in diesem Aufsatze die Aufmerksamkeit zu lenken wünsche.

\NFolio{F04}{243}\Head{\SecMark{F04-s3}{§ 3}§. 3.}
Wir gehen nach diesen vorbereitenden Sätzen an die Exposition des in der Einleitung definirten Begriffs einer irreductibeln linearen Differentialgleichung.

Unter den sämmtlichen Zweigen einer Function, die einer linearen Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung mit eindeutigen Coefficienten genügt, können nicht mehr als \(\lambda\) von einander unabhängige enthalten sein. Befinden sich unter ihnen nur \(\mu\) solche, wo \(\mu<\lambda\) ist, so genügt die Function nach dem im \Go{de-F04-s2}{§. 2} entwickelten Satze einer linearen Differentialgleichung \(\mu\)\textsuperscript{ter} Ordnung, und mithin ist die gegebene Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung reductibel. Daraus folgt umgekehrt:

I. \emph{Die Anzahl der unter einander unabhängigen Zweige \Sperr{jedes} particulären Integrals einer irreductibeln linearen Differentialgleichung ist genau gleich der Ordnung der Differentialgleichung.}

Wenn aber die Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung reductibel ist und mit einer \(\mu\)\textsuperscript{ter} Ordnung \((\mu<\lambda)\) ein Integral gemeinsam hat, so befinden sich unter den verschiedenen Zweigen dieser Function, da sie einer linearen Differentialgleichung \(\mu\)\textsuperscript{ter} Ordnung genügt, nicht mehr als \(\mu\), jedenfalls also weniger als \(\lambda\) von einander unabhängige. Daraus schliesst man:

II. \emph{Unter den Integralen einer reductibeln linearen Differentialgleichung befinden sich stets einige, unter deren verschiedenen Zweigen weniger von einander unabhängige enthalten sind, als die Ordnung der Differentialgleichung angiebt.}

Wenn eine Function \(y\) eine lineare Differentialgleichung befriedigt, so genügen derselben auch die sämmtlichen verschiedenen Zweige dieser Function. Angenommen, \(y\) ist ein Integral einer irreductibeln Differentialgleichung \(\mu\)\textsuperscript{ter} Ordnung, so befinden sich unter ihren verschiedenen Zweigen genau \(\mu\) von einander unabhängige \(y_1\), \(y_2\), \(\ldots\) \(y_\mu\), durch die sich alle andern linear ausdrücken lassen. Wenn nun \(y\) noch einer andern Differentialgleichung, \(\lambda\)\textsuperscript{ter} Ordnung, genügt, so müssen auch \(y_1\), \(y_2\), \(\ldots\) \(y_\mu\) dieselbe befriedigen und folglich auch der Ausdruck \(c_1y_1+c_2y_2+\cdots+c_\mu y_\mu\), in dem die Constanten \(c_1\), \(c_2\), \(\ldots\) \(c_\mu\) ganz willkürlich sind, d. h., das allgemeine Integral der irreductibeln Differentialgleichung. Somit gilt der Satz:

III. \emph{Wenn eine lineare Differentialgleichung mit einer irreductibeln \Sperr{ein} Integral gemeinsam hat, so hat sie auch \Sperr{alle} Integrale mit ihr gemeinsam.}

Wenn eine Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung reductibel ist, so hat sie mit einer \(\mu\)\textsuperscript{ter} Ordnung \((\mu<\lambda)\) ein Integral \(y\) gemeinsam. Die verschiedenen \NFolio{F04}{244}Zweige dieser Function lassen sich durch einige von ihnen, \(y_1\), \(y_2\), \(\ldots\) \(y_\nu\), die unter einander unabhängig sind, linear ausdrücken. Ihre Anzahl \(\nu\) kann höchstens gleich \(\mu\) sein. Dann genügt \(y\) nach dem Satze des \Go{de-F04-s2}{§. 2} einer Differentialgleichung \(\nu\)\textsuperscript{ter} Ordnung, deren allgemeines Integral \(c_1y_1+c_2y_2+\cdots+c_\nu y_\nu\) ist. Jeder Differentialgleichung, der \(y\) genügt, müssen aber auch \(y_1\), \(y_2\), \(\ldots\) \(y_\nu\) genügen. Daher befriedigt \(c_1y_1+c_2y_2+\cdots+c_\nu y_\nu\) die reductible Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung. Daraus fliesst der Satz:

IV. \emph{Wenn eine lineare Differentialgleichung reductibel ist, so giebt es eine lineare Differentialgleichung niedrigerer Ordnung, mit der sie \Sperr{alle} Integrale gemeinsam hat.}

Die letztere kann wieder reductibel sein. Dann giebt es wieder eine lineare Differentialgleichung niedrigerer Ordnung, mit der sie alle Integrale gemeinsam hat, und wenn diese noch nicht irreductibel ist, auch für sie eine. Da aber die Ordnungen dieser verschiedenen Differentialgleichungen eine abnehmende Reihe bilden, die nicht mehr als \(\lambda\) Glieder enthalten kann, so schliesst man:

V. \emph{Wenn eine lineare Differentialgleichung reductibel ist, so giebt es eine oder mehrere irreductible Differentialgleichungen, mit denen sie alle Integrale gemeinsam hat.}

Ich mache aber gleich darauf aufmerksam, dass es hier nicht, wie bei den reductibeln algebraischen Gleichungen stets \emph{mehrere} irreductible Differentialgleichungen geben muss, mit denen eine reductible alle Integrale gemeinsam hat, und dass, wenn es mehrere giebt, die Summe ihrer Ordnungen kleiner sein kann, als die Ordnung der reductibeln Differentialgleichung.

\Head{\SecMark{F04-s4}{§ 4}§. 4.}
Wenn die lineare Differentialgleichung \(P=0\) mit der linearen Differentialgleichung niedrigerer Ordnung \(Q=0\) alle Integrale gemeinsam hat, so kann sie, da sie ausserdem Integrale hat, welche \(Q\) nicht annulliren, auch singuläre Stellen haben, an denen die Nenner der Coefficienten von \(Q\) nicht verschwinden. Umgekehrt kann aber auch die Differentialgleichung \(Q=0\), trotzdem alle ihre Integrale die Gleichung \(P=0\) befriedigen, singuläre Stellen haben, an denen die Coefficienten von \(P\) nicht unendlich werden. Ist \(a\) eine solche, so kann hier freilich kein Integral der Differentialgleichung \(Q=0\) unstetig werden oder sich verzweigen, da sonst auch ein Integral von \(P=0\) \NFolio{F04}{245}und folglich auch diese Differentialgleichung selbst an \(a\) einen singulären Punkt hätte. Daher muss \(a\) ein ausserwesentlich singulärer Punkt der Differentialgleichung \(Q=0\) sein.

Der Unterschied zwischen einem nicht singulären und einem ausserwesentlich singulären Punkte einer Differentialgleichung \(\mu\)\textsuperscript{ter} Ordnung \(Q=0\) besteht bekanntlich darin, dass an einer nicht singulären Stelle \(a\) sich \(\mu\) Integrale finden lassen, deren Entwickelungen nach ganzen positiven Potenzen von \(x-a\) der Reihe nach mit
\[(x-a)^0, \quad (x-a)^1, \quad \ldots \quad (x-a)^{\mu-1}\]
anfangen, an einer ausserwesentlich singulären Stelle \(a\) aber \(\mu\) Integrale, deren Entwickelungen nach ganzen positiven Potenzen von \(x-a\) mit
\[(x-a)^{\varrho_1}, \quad (x-a)^{\varrho_2}, \quad \ldots \quad (x-a)^{\varrho_\mu}\]
beginnen, wo die unter einander verschiedenen positiven ganzen Zahlen \(\varrho_1\), \(\varrho_2\), \(\ldots\) \(\varrho_\mu\) nicht mit den Zahlen \(0\), \(1\), \(\ldots\) \(\mu-1\) übereinstimmen, also nicht sämmtlich kleiner als \(\mu\) sind. Ist
\[\mathrm{Q} = y^{(\mu)}+q_1y^{(\mu-1)}+\cdots+q_\mu y\text{\Sic{f032}}\]
und
\[f(x, \varrho) = \varrho(\varrho-1)\ldots(\varrho-\mu+1)+(x-a)q_1\varrho(\varrho-1)\ldots(\varrho-\mu+2)+\cdots+(x-a)^\mu q_\mu,\]
so sind \(\varrho_1\), \(\varrho_2\), \(\ldots\) \(\varrho_\mu\) die Wurzeln der Gleichung \(\mu\)\textsuperscript{ten} Grades
\[f(a, \varrho) = 0,\]
welche Herr \emph{Fuchs} die zum singulären Punkte \(a\) gehörige \emph{determinirende Fundamentalgleichung} nennt. Wenn eine ihrer Wurzeln grösser als \(\lambda-1\) ist, so ist \(a\) auch für die Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung \(P=0\) ein ausserwesentlich singulärer Punkt. Daraus ergiebt sich der Satz:

I. \emph{Wenn eine lineare Differentialgleichung mit einer andern niedrigerer Ordnung alle Integrale gemeinsam hat, so sind alle singulären Punkte der letzteren, welche es nicht zugleich für die erstere sind, ausserwesentlich singuläre Punkte, für welche die Wurzeln der zugehörigen determinirenden Fundamentalgleichung kleiner als die Ordnung der ersten Differentialgleichung sind.}

Wenn eine Differentialgleichung reductibel ist, so giebt es eine Differentialgleichung niedrigerer Ordnung, mit welcher sie alle Integrale gemeinsam hat. Nun hat die letztere in der Umgebung einer singulären Stelle \(a\) stets solche Integrale, die bei einem Umlauf der Variablen um den Punkt \(a\) in sich selbst, mit einer Constanten multiplicirt, übergehen. Daher muss eins \NFolio{F04}{246}derjenigen Integrale der reductibeln Differentialgleichung, welchen dieselbe Eigenschaft zukommt, einer Differentialgleichung niedrigerer Ordnung genügen. Die Anzahl dieser Integrale ist im Allgemeinen eine endliche, wenn man zwei Integrale, deren Quotient constant ist, nicht als verschieden betrachtet. Wenn die reductible Differentialgleichung nicht gerade von dieser Regel eine Ausnahme macht, so kann man eine bestimmte Anzahl von ihren Integralen angeben, unter welchen sich die befinden müssen, die eine Differentialgleichung niedrigerer Ordnung befriedigen. Da dieser allgemeine Fall somit eine besondere Beachtung verdient, so stellen wir uns die Aufgabe, die Bedingungen zu ermitteln, unter denen er keine Ausnahme erleidet.

Wenn ein Integral einer linearen Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung bei einem Umlauf von \(x\) um \(a\) in sich selbst, mit \(r\) multiplicirt, übergeht, so ist \(r\) eine Wurzel einer bestimmten Gleichung \(\lambda\)\textsuperscript{ten} Grades, welche Herr \emph{Fuchs} die zum singulären Punkte \(a\) gehörige Fundamentalgleichung nennt. Ist \(r\) eine einfache Wurzel derselben, so giebt es nur ein einziges Integral, welches bei einem Umlauf der Variablen um \(a\) mit \(r\) multiplicirt wird (vergl. d. Abh. d. Herrn \emph{Fuchs}, dieses Journal, Bd. 66, S. 132, insbesondere das Gleichungssystem \Go{de-q-F04-7-5}{(5.)}). Ist aber \(r\) eine \((\varkappa+1)\)fache Wurzel, so entsprechen ihr genau \(\varkappa+1\) unter einander unabhängige Integrale. Diese haben in der Umgebung von \(a\) die Gestalt
\[y = \varphi_0+\varphi_1\log(x-a)+\cdots+\varphi_\varkappa(\log(x-a))^\varkappa,\]
wo \(\varphi_0\), \(\varphi_1\), \(\ldots\) \(\varphi_\varkappa\) Functionen sind, die bei einem Umlauf von \(x\) um \(a\) in sich selbst mit \(r\) multiplicirt übergehen, und die auch zum Theil identisch verschwinden können. Der Exponent der höchsten in diesen Integralen wirklich vorkommenden Potenz von \(\log(x-a)\) kann nicht grösser als \(\varkappa\) sein. Wenn er gleich \(\varkappa\) ist, so entspricht der Wurzel \(r\) nur ein einziges Integral, in dem keine Logarithmen vorkommen.

Dem Beweise dieser Behauptung schicken wir eine allgemeine Bemerkung voraus. Ist \(y_\mu\) ein Integral von der Form
\[y_\mu = \varphi_{\mu,0}+\varphi_{\mu,1}\log(x-a)+\cdots+\varphi_{\mu,\mu}(\log(x-a))^\mu,\]
wo \(\varphi_{\mu,\mu}\) von Null verschieden ist, so geht \(y_\mu\) bei einem Umlauf von \(x\) um \(a\) in \(y_\mu+2\pi i\mu y_{\mu-1}\)\Sic{f033} über, wo
\[y_{\mu-1} = \varphi_{\mu-1,0}+\varphi_{\mu-1,1}\log(x-a)+\cdots+\varphi_{\mu-1,\mu-1}(\log(x-a))^{\mu-1}\]
ist, und \(\varphi_{\mu-1,\mu-1}=\varphi_{\mu,\mu}\), also von Null verschieden ist. Da \(y_{\mu-1}\) ebenfalls ein Integral der Differentialgleichung sein muss, so schliessen wir daraus: Wenn \NFolio{F04}{247}der Wurzel \(r\) ein Integral entspricht, in welchem die höchste vorkommende Potenz von \(\log(x-a)\) die \(\mu\)\textsuperscript{te} ist, so entspricht ihr auch ein Integral, in welchem diese Potenz die \(\nu\)\textsuperscript{te} ist, wo \(\nu\) irgend eine Zahl von \(0\) bis \(\mu-1\) sein kann.

Wenn daher der Wurzel \(r\) ein Integral entspricht, in welchem die höchste auftretende Potenz von \(\log(x-a)\) die \(\varkappa\)\textsuperscript{te} ist, so entsprechen ihr \(\varkappa+1\) Integrale, \(y_0\), \(y_1\), \(\ldots\) \(y_\varkappa\), in denen diese Potenz der Reihe nach die \(0\)\textsuperscript{te}, \(1\)\textsuperscript{te}, \(\ldots\) \(\varkappa\)\textsuperscript{te} ist, und die desshalb unter einander unabhängig sind. Da einer \((\varkappa+1)\)fachen Wurzel \(r\) nicht mehr als \(\varkappa+1\) von einander unabhängige Integrale entsprechen, so muss sich jedes Integral, \(y'_0\), das bei einem Umlauf von \(x\) um \(a\) in sich selbst mit \(r\) multiplicirt, übergeht, in der Form
\[y'_0 = c_0y_0+c_1y_1+\cdots+c_\varkappa y_\varkappa\]
darstellen lassen. Vergleicht man auf beiden Seiten dieser Gleichung die Coefficienten von \((\log(x-a))^\varkappa\), so erkennt man, dass \(c_\varkappa=0\) ist; vergleicht man dann die von \((\log(x-a))^{\varkappa-1}\), so findet man, dass auch \(c_{\varkappa-1}=0\) ist, u. s. w. Daher ist \(y'_0=c_0y_0\), also von \(y_0\) nicht verschieden.

Damit umgekehrt die Differentialgleichung nur ein einziges Integral besitzt, welches bei einem Umlauf von \(x\) um \(a\) in sich selbst übergeht, multiplicirt mit der \((\varkappa+1)\)fachen Wurzel \(r\) der zu \(a\) gehörigen Fundamentalgleichung, darf der Exponent der höchsten Potenz von \(\log(x-a)\), welche in den der Wurzel \(r\) entsprechenden Integralen vorkommt, nicht kleiner als \(\varkappa\) sein. Sei, um dies zu beweisen, \(y_0\) das Integral, das bei einem Umlaufe von \(x\) um \(a\) mit \(r\) multiplicirt wird. Ist \(\varkappa>0\), so muss die Differentialgleichung noch andere zur Wurzel \(r\) gehörige Integrale haben, und da \(y_0\) das einzige Integral seiner Art sein soll, so müssen dieselben Logarithmen enthalten. Nach der oben gemachten Bemerkung muss aber, wenn der Wurzel \(r\) überhaupt Integrale mit Logarithmen entsprechen, sich unter ihnen auch eins von der Form
\[y_1 = \varphi_{1,0}+\varphi_{1,1}\log(x-a)\]
befinden. Da nach einem Satze des Herrn \emph{Fuchs} (dieses Journal Bd. 68, S. 356) der Coefficient der höchsten in einem Integrale auftretenden Potenz von \(\log(x-a)\) ebenfalls die Differentialgleichung befriedigt, und da derselbe bei einem Umlaufe von \(x\) um \(a\) mit \(r\) multiplicirt wird, so muss, bei passender Verfügung über den in \(y_1\) enthaltenen constanten Factor, \(\varphi_{1,1}=y_0\) und daher
\[y_1 = \varphi_{1,0}+y_0\log(x-a)\]
sein. Wenn noch ein zweites Integral existirt, in welchem die höchste vorkommende \NFolio{F04}{248}Potenz von \(\log(x-a)\) die erste ist, so hat es die Form
\[y'_1 = \varphi'_{1,0}+y_0\log(x-a).\]
Daher ist
\[y'_1-y_1=\varphi'_{1,0}-\varphi_{1,0}=c_0y_0,\]
weil diese Differenz zweier Integrale die Differentialgleichung befriedigt und bei einem Umlauf von \(x\) um \(a\) mit \(r\) multiplicirt wird. Jedes der Wurzel \(r\) entsprechende Integral, welches \(\log(x-a)\) nur in der ersten Potenz enthält, lässt sich also durch \(y_0\) und \(y_1\) linear ausdrücken. Wenn aber \(\varkappa>1\) ist, so entsprechen der Wurzel \(r\) mehr als zwei unter einander unabhängige Integrale. In diesen müssen also höhere Potenzen von \(\log(x-a)\) auftreten, und folglich giebt es unter ihnen auch eins von der Form
\[y_2 = \varphi_{2,0}+\varphi_{2,1}\log(x-a)+y_0(\log(x-a))^2.\]
Ist
\[y'_2 = \varphi'_{2,0}+\varphi'_{2,1}\log(x-a)+y_0(\log(x-a))^2\]
ein zweites von derselben Form, so ist
\[y'_2-y_2=(\varphi'_{2,0}-\varphi_{2,0})+(\varphi'_{2,1}-\varphi_{2,1})\log(x-a)=c_0y_0+c_1y_1.\]
Daher lassen sich alle Integrale, welche \(\log(x-a)\) höchstens in der zweiten Potenz enthalten, durch \(y_0\), \(y_1\), \(y_2\) linear ausdrücken. Indem man so weiter schliesst, erkennt man, dass wenn der Wurzel \(r\) nur ein einziges Integral ohne Logarithmen entsprechen soll, die höchste Potenz von \(\log(x-a)\), welche in den der Wurzel \(r\) entsprechenden Integralen vorkommt, die \(\varkappa\)\textsuperscript{te} sein muss. Wir können also den Satz aussprechen:

II. \emph{Damit eine lineare Differentialgleichung nur eine endliche Anzahl von Integralen besitzt, welche bei einem Umlauf der Variablen \(x\) um eine singuläre Stelle \(a\) in sich selbst, mit einer Constanten multiplicirt, übergehen, ist nothwendig und hinreichend, dass die Wurzeln der zum Punkte \(a\) gehörigen Fundamentalgleichung entweder alle unter einander verschieden sind, oder dass die höchste Potenz von \(\log(x-a)\), welche in den einer \((\varkappa+1)\)fachen Wurzel entsprechenden Integralen wirklich vorkommt, die \(\varkappa\)\textsuperscript{te} ist.}

Erinnert man sich nun des Ausgangspunktes dieser ganzen Entwickelung, so gelangt man zu dem Satze:

III. \emph{Wenn die Wurzeln der Fundamentalgleichung, welche zu einer singulären Stelle \(a\) einer reductibeln linearen Differentialgleichung gehört, alle unter einander verschieden sind, oder wenn die höchste Potenz von \(\log(x-a)\), welche in den einer \((\varkappa+1)\)fachen Wurzel entsprechenden Integralen vorkommt,} \NFolio{F04}{249}\emph{die \(\varkappa\)\textsuperscript{te} ist, so muss eins der Integrale, welche in der Umgebung von \(a\) keine Logarithmen enthalten, und deren Anzahl höchstens gleich der Ordnung der Differentialgleichung ist, einer Differentialgleichung niedrigerer Ordnung genügen.}

Wenn man nun eine Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung, die einen singulären Punkt von der angegebenen Beschaffenheit besitzt, integriren kann, d. h. wenn man den Verlauf ihrer Integrale durch die ganze Ebene zu verfolgen vermag, so wird man durch diesen Satz in den Stand gesetzt, die Frage, ob sie reductibel oder irreductibel ist, zu entscheiden. Man hat nämlich nur zu ermitteln, ob sich unter den Integralen, die bei einem Umlauf von \(x\) um \(a\) in sich selbst, mit einer Constanten multiplicirt, übergehen, eins befindet, unter dessen verschiedenen Zweigen weniger als \(\lambda\) von einander unabhängige enthalten sind. Zur Ausführung dieser Untersuchung ist nur die Kenntniss der linearen Relationen erforderlich, welche zwischen den Integralen der verschiedenen, den einzelnen singulären Punkten entsprechenden Fundamentalsysteme bestehen\Fn{Vergl. über diese Relationen d. Abh. d. Herrn \emph{Fuchs}, dieses Journal, Bd. 75 S. 212.}.

In besonders einfacher Weise lässt sich die Bedingung dafür, dass eine gegebene Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung mit einer \(\mu\)\textsuperscript{ter} Ordnung alle Integrale gemeinsam hat, angeben, wenn keine der zu den singulären Punkten gehörigen Fundamentalgleichungen mehrfache Wurzeln hat. Man verbinde eine Verzweigungsstelle \(a\) mit allen andern durch Linien \(L\), die durch keinen Verzweigungspunkt hindurchführen. Das bei der gemachten Annahme vollständig bestimmte System der Integrale, welche bei einem Umlauf um eine Verzweigungsstelle in sich selbst übergehen, multiplicirt mit den verschiedenen Wurzeln der zu ihr gehörigen Fundamentalgleichung, soll das diesem singulären Punkte entsprechende Fundamentalsystem genannt werden. Es seien \(y_1\), \(y_2\), \(\ldots\) \(y_\lambda\) die Integrale des zum Verzweigungspunkte \(a\), \(z_1\), \(z_2\), \(\ldots\) \(z_\lambda\) die des zu einem andern \(b\) gehörigen Fundamentalsystems, und es verwandle sich \(y_\varkappa\), wenn es von \(a\) längs der nach \(b\) führenden Linie \(L\) fortgesetzt wird, in \(c_{\varkappa,1}z_1+c_{\varkappa,2}z_2+\cdots+c_{\varkappa,\lambda}z_\lambda\). Alsdann müssen unter diesen \(\lambda\) linearen Ausdrücken \(\mu\) sein, welche von den \(\lambda\) Functionen \(z_1\), \(z_2\), \(\ldots\) \(z_\lambda\) nur \(\mu\) enthalten, oder es muss, bei passend gewählter Bezeichnung der Integrale, auf der Linie \(L\)
\[\begin{array}{ccl} y_1 & \text{in} & c_{1,1}z_1+c_{1,2}z_2+\cdots+c_{1,\mu}z_\mu, \\ y_2 & \text{in} & c_{2,1}z_1+c_{2,2}z_2+\cdots+c_{2,\mu}z_\mu, \\ \dots & \dots & \dots \\ y_\mu & \text{in} & c_{\mu,1}z_1+c_{\mu,2}z_2+\cdots+c_{\mu,\mu}z_\mu \end{array}\] \NFolio{F04}{250}übergehen, während die Coefficienten \(c_{1,\mu+1}\), \(c_{1,\mu+2}\), \(\ldots\) \(c_{1,\lambda}\), \(c_{2,\mu+1}\), \(\ldots\) \(c_{\mu,\lambda}\) sämmtlich verschwinden. Dass diese Bedingung für den auf den Linien \(L\) auszuführenden Uebergang von \(a\) zu jedem andern Verzweigungspunkte erfüllt wird, ist nothwendig und hinreichend, damit die gegebene Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung mit einer \(\mu\)\textsuperscript{ter} Ordnung alle Integrale gemeinsam hat.

Die Nothwendigkeit dieser Bedingung folgt aus dem oben entwickelten Satze, nach welchem, da keine der zu den Verzweigungspunkten gehörigen Fundamentalgleichungen mehrfache Wurzeln besitzt, \(\mu\) von den Integralen des jedem singulären Punkte entsprechenden Fundamentalsystems der Differentialgleichung \(\mu\)\textsuperscript{ter} Ordnung genügen müssen. Dass sie aber auch hinreichend ist, erkennt man, indem man jeden von einem Punkte \(a'\) in der Umgebung von \(a\) ausgehenden geschlossenen Weg nach der \emph{Puiseux}schen Methode durch eine Reihe von Elementarcontouren ersetzt, d. h. von geschlossenen Strecken, die von \(a'\) längs der \(a\) mit einem andern Verzweigungspunkt \(b\) verbindenden Linie \(L\) nach einem nahe vor \(b\) liegenden Punkte \(b'\) dieses Weges, dann von \(b'\) in einem sehr kleinen Kreise um \(b\) herum und zuletzt von \(b'\) längs \(L\) nach \(a'\) zurückführen.

Wenn demnach keine der zwei singulären Punkten einer linearen Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung zugehörigen Fundamentalgleichungen mehrfache Wurzeln hat, und wenn in den linearen Relationen, welche bei einer bestimmten Verbindung dieser beiden Stellen die Integrale des der einen entsprechenden Fundamentalsystems durch die Integrale des der andern entsprechenden ausdrücken, keiner der \(\lambda^2\) Coefficienten verschwindet, so ist die Differentialgleichung irreductibel. Dies ist auch schon der Fall, wenn sich unter den linearen Ausdrücken für die \(\lambda\) Integrale des dem ersten Punkte entsprechenden Fundamentalsystems nicht \(\mu\) finden lassen \((\mu=1,\penalty300  2,\penalty300  \ldots \lambda-1)\), welche nur \(\mu\) von den Integralen des dem zweiten Punkte entsprechenden enthalten.

\Head{\SecMark{F04-s5}{§ 5}§. 5.}
Als Beispiel für die eben entwickelte Lösung des aufgestellten Problems will ich die Differentialgleichung
\[x(1-x)y''+(\gamma-(\alpha+\beta+1)x)y-\alpha\beta y = 0\text{\Sic{f034}}\]
behandeln, der die hypergeometrische Reihe
\[F(\alpha, \beta, \gamma, x) = 1+\frac{\alpha\beta}{\gamma}x+\frac{\alpha(\alpha+1)\beta(\beta+1)}{\gamma(\gamma+1)1\ldotp 2}x^2+\cdots\]
genügt. Ihre singulären Stellen sind die Punkte \(0\), \(\infty\) und \(1\). Damit an \NFolio{F04}{251}keiner derselben in den Entwickelungen der Integrale Logarithmen auftreten, nehmen wir an, dass \(\gamma\), \(\alpha+\beta-\gamma\) und \(\alpha-\beta\) keine ganzen Zahlen sind. Alsdann hat keine der zu den Verzweigungspunkten gehörigen Fundamentalgleichungen mehrfache Wurzeln. Die den singulären Stellen entsprechenden Fundamentalsysteme werden gebildet\Fn{Die hier benutzten Eigenschaften der hypergeometrischen Reihe findet man in der Abhandlung des Herrn \emph{Kummer}, dieses Journal, Bd. 15, S. 52--60 und in \emph{Gauss}' Werken, Bd. 3, S. 207--220.}

für den Werth \(\infty\) von den Integralen
\[v=\left(\frac{1}{x}\right)^\alpha F\left(\alpha, \alpha-\gamma+1, \alpha-\beta+1, \frac{1}{x}\right), \quad v'=\left(\frac{1}{x}\right)^\beta F\left(\beta, \beta-\gamma+1, \beta-\alpha+1, \frac{1}{x}\right),\]

für den Werth \(0\) von
\[u=F(\alpha, \beta, \gamma, x), \quad u'=x^{1-\gamma}F(\alpha-\gamma+1, \beta-\gamma+1, 2-\gamma, x),\]

für den Werth \(1\) von
\[w=F(\alpha, \beta, \alpha+\beta-\gamma+1, 1-x), \quad w'=(1-x)^{\gamma-\alpha-\beta}F(\gamma-\alpha, \gamma-\beta, \gamma-\alpha-\beta+1, 1-x).\]

Um diese Functionen eindeutig definiren zu können, schliessen wir die negative Abscissenaxe vom Gebiete der Variabeln \(x\) (oder \(1-x\) bei \(w\) und \(w'\)) aus, indem wir längs derselben durch die Constructionsebene einen Schnitt führen. In der so entstandenen Fläche ist die Function \(\log(x)\) eindeutig definirt, wenn ihr im Punkte \(1\) der Werth \(0\) ertheilt wird, ebenso die Function \(x^n\) auch für gebrochene und irrationale Werthe des Exponenten, wenn dafür der durch die Gleichung
\[x^n = e^{n\log x}\]
bestimmte Werth genommen wird. Für die Stelle \(a\) wählen wir den Punkt \(1\), weil der Convergenzbereich der Reihen \(w\) und \(w'\) sowohl mit dem der Reihen \(u\) und \(u'\), als auch mit dem der Reihen \(v\) und \(v'\) ein Stück gemeinsam hat. Aus diesem Grunde ist es hier auch unnöthig, die Stelle \(1\) mit den Punkten \(0\) und \(\infty\) durch Linien zu verbinden. Zwischen den Integralen der den verschiedenen singulären Punkten entsprechenden Fundamentalsysteme bestehen dann folgende Relationen:
\[\begin{aligned} w &= \frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}u+\frac{\Pi(\alpha+\beta-\gamma)\Pi(\gamma-2)}{\Pi(\alpha-1)\Pi(\beta-1)}u', \\ w' &= \frac{\Pi(\gamma-\alpha-\beta)\Pi(-\gamma)}{\Pi(-\alpha)\Pi(-\beta)}u+\frac{\Pi(\gamma-\alpha-\beta)\Pi(\gamma-2)}{\Pi(\gamma-\alpha-1)\Pi(\gamma-\beta-1)}u', \\ w &= \frac{\Pi(\alpha+\beta-\gamma)\Pi(\beta-\alpha-1)}{\Pi(\beta-\gamma)\Pi(\beta-1)}v+\frac{\Pi(\alpha+\beta-\gamma)\Pi(\alpha-\beta-1)}{\Pi(\alpha-\gamma)\Pi(\alpha-1)}v', \\ w' &= \frac{\Pi(\gamma-\alpha-\beta)\Pi(\beta-\alpha-1)}{\Pi(-\alpha)\Pi(\gamma-\alpha-1)}v+\frac{\Pi(\gamma-\alpha-\beta)\Pi(\alpha-\beta-1)}{\Pi(-\beta)\Pi(\gamma-\beta-1)}v'. \end{aligned}\]

\NFolio{F04}{252}Diese Gleichungen sind für alle Punkte der Flächenstücke gültig, welche den Convergenzbereichen der auf ihrer rechten und auf ihrer linken Seite stehenden Reihen gemeinsam sind.

Damit die gegebene Differentialgleichung zweiter Ordnung reductibel ist, also mit einer erster Ordnung ein Integral gemeinsam hat, muss entweder in jedem der beiden Ausdrücke für \(w\) einer der Coefficienten verschwinden oder in jedem der beiden Ausdrücke für \(w'\). Da \(\Pi(x)\) für keinen endlichen Werth von \(x\) verschwindet und für alle negativen ganzen Zahlen unendlich gross wird, so zeigt der blosse Anblick der obigen Gleichungen, dass diese Bedingung erfüllt ist, wenn entweder \(\alpha\) (oder \(\beta\)) oder \(\gamma-\alpha\) (oder \(\gamma-\beta\)) eine ganze Zahl ist. Bedeutet \(\nu\) eine positive ganze Zahl oder Null, so ist demnach die gegebene Differentialgleichung in folgenden acht Fällen reductibel:

1) \(\alpha=\nu+1\). In Folge der bekannten Relation
\[F(\alpha, \beta, \gamma, x) = (1-x)^{\gamma-\alpha-\beta}F(\gamma-\alpha, \gamma-\beta, \gamma, x)\]
ist das Integral
\[u'=x^{1-\gamma}F(\alpha-\gamma+1, \beta-\gamma+1, 2-\gamma, x)=x^{1-\gamma}(1-x)^{\gamma-\alpha-\beta}F(1-\alpha, 1-\beta, 2-\gamma, x).\]

Da aber \(1-\alpha=-\nu\) ist, so bricht die Reihe \(F(1-\alpha,\penalty300  1-\beta,\penalty300  2-\gamma,\penalty300  x)\) ab und stellt eine ganze Function \(\nu\)\textsuperscript{ten} Grades dar. Die Gleichung
\[F(1-\alpha, 1-\beta, 2-\gamma, x) = 0\]
hat, wie man aus der linearen Differentialgleichung zweiter Ordnung ersehen kann, der ihre linke Seite genügt, keine mehrfachen Wurzeln. Daher ist
\[u' = Cx^{1-\gamma}(1-x)^{\gamma-\alpha-\beta}(x-a_1)(x-a_2)\ldots(x-a_\nu),\]
wo die Grössen \(0\), \(1\), \(a_1\), \(a_2\), \(\ldots\) \(a_\nu\) sämmtlich unter einander verschieden sind. Die Stellen \(a_1\), \(a_2\), \(\ldots\) \(a_\nu\) sind die ausserwesentlich singulären Punkte der Differentialgleichung erster Ordnung, welche von den Integralen \(u'\), \(v'\) und \(w'\), die sich nur um constante Factoren unterscheiden, befriedigt wird. Die Exponenten, zu denen das Integral der linearen Differentialgleichung erster Ordnung in den Umgebungen dieser Punkte gehört, sind dem oben entwickelten Satze gemäss kleiner als die Ordnung der reductibeln Differentialgleichung, also sämmtlich gleich \(1\).

2) \(\alpha=-\nu\). In diesem Falle ist
\[u = F(\alpha, \beta, \gamma, x)\]
eine ganze Function \(\nu\)\textsuperscript{ten} Grades, und die lineare Differentialgleichung erster Ordnung, der \(u\), \(v\) und \(w\) genügen, hat nur ausserwesentlich singuläre Stellen.

\NFolio{F04}{253}3) \(\gamma-\alpha=\nu+1\). In diesem Falle ist
\[u' = x^{1-\gamma}F(\alpha-\gamma+1, \beta-\gamma+1, 2-\gamma, x)\]
nebst \(v\) und \(w\) das Integral der Differentialgleichung erster Ordnung.

4) \(\gamma-\alpha=-\nu\). In diesem Falle genügt
\[w' = (1-x)^{\gamma-\alpha-\beta}F(\gamma-\alpha, \gamma-\beta, \gamma-\alpha-\beta+1, 1-x)\]
nebst \(u\) und \(v'\) der Differentialgleichung erster Ordnung.

Durch die Vertauschung von \(\alpha\) mit \(\beta\), bei welcher die Differentialgleichung ungeändert bleibt, ergeben sich daraus die übrigen vier Fälle. Die ermittelten Bedingungen lassen sich folgendermassen zusammenfassen:

I. \emph{Damit die \Sperr{Gauss}sche Differentialgleichung reductibel sei, ist nothwendig und hinreichend, dass eine der hypergeometrischen Reihen mit dem vierten Elemente \(x\), \(1-x\), \(\frac{1}{x}\), \(\frac{1}{1-x}\), \(\frac{x-1}{x}\), \(\frac{x}{x-1}\), welche, mit einer Potenz von \(x\) oder \(1-x\) multiplicirt, ihr genügen, nur aus einer endlichen Anzahl von Gliedern besteht.}

Um die Bedeutung dieser Bedingung in ein helleres Licht zu setzen, wollen wir als ein zweites Beispiel die allgemeine Differentialgleichung zweiter Ordnung mit drei singulären Punkten behandeln, dabei aber einen andern Weg einschlagen, der die Kenntniss der Relationen, die zwischen den Integralen der den verschiedenen Verzweigungspunkten entsprechenden Fundamentalsysteme bestehen, nicht voraussetzt. Diese Differentialgleichung, welche zuerst von \emph{Riemann} (Beiträge zur Theorie der durch die \emph{Gauss}sche Reihe \(F(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  x)\) darstellbaren Functionen) vollständig integrirt ist, besitzt die merkwürdige Eigenschaft, dass ihre Constanten vollständig bestimmt sind, wenn die Exponenten gegeben sind, zu welchen die Integrale der den singulären Punkten entsprechenden Fundamentalsysteme gehören. (Vergl. die Abh. des Herrn \emph{Fuchs}, dieses Journal, Bd. 66, S. 160.) Durch eine lineare Transformation der unabhängigen Veränderlichen kann man die drei singulären Stellen stets nach den Punkten \(0\), \(\infty\) und \(1\) verlegen. Sind dann \(\alpha\) und \(\alpha'\) die Wurzeln der zu \(0\), \(\beta\) und \(\beta'\) die der zu \(\infty\), \(\gamma\) und \(\gamma'\) die der zu \(1\) gehörigen determinirenden Fundamentalgleichung, so hat die Differentialgleichung die Gestalt
\[\Shrink{0.897}{\begin{aligned} & x^2(1-x)^2y''-((\alpha+\alpha'-1)+(\beta+\beta'+1)x)x(1-x)y' \\ & \qquad +(\alpha\alpha'+(\gamma\gamma'-\alpha\alpha'-\beta\beta')x+\beta\beta'x^2)y = 0. \end{aligned}}\]
Die Summe der Wurzeln der zu den singulären Punkten gehörigen determinirenden \NFolio{F04}{254}Fundamentalgleichungen ist nach einem Satze des Herrn \emph{Fuchs} (dieses Journal Bd. 66 S. 142 und 145) bei einer Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung mit \(\mu\) endlichen singulären Punkten gleich \((\mu-1)\frac{\lambda(\lambda-1)}{2}\). Daher muss
\[\alpha+\alpha'+\beta+\beta'+\gamma+\gamma' = 1\]
sein. Ein Integral einer linearen Differentialgleichung erster Ordnung geht auf jedem geschlossenen Wege in sich selbst, mit einer Constanten multiplicirt, über. Daher kann eine lineare Verbindung der beiden Integrale des zu einer singulären Stelle gehörigen Fundamentalsystems mit zwei Coefficienten, die beide von Null verschieden sind, nicht eine Differentialgleichung erster Ordnung befriedigen, es müsste denn die Differenz der beiden Exponenten eine ganze Zahl sein und trotzdem die Entwicklungen der Integrale keine Logarithmen enthalten. Wenn also die gegebene Differentialgleichung reductibel ist, so erkennt man daraus, dass, möge jene Differenz eine ganze Zahl sein oder nicht, stets das ihrer Integrale, welches einer Differentialgleichung erster Ordnung genügt, zu einem der beiden dem singulären Punkte entsprechenden Exponenten gehören muss. Die Bezeichnung der Wurzeln der zu den singulären Punkten gehörigen determinirenden Fundamentalgleichungen sei so gewählt, dass das der Differentialgleichung erster Ordnung genügende Integral in den Umgebungen der Punkte \(0\), \(\infty\), \(1\) zu den Exponenten \(\alpha\), \(\beta\), \(\gamma\) gehört.

Die allgemeine Form einer Differentialgleichung erster Ordnung ist
\[y'-\left(\frac{\alpha_1}{x-a_1}+\frac{\alpha_2}{x-a_2}+\cdots+\frac{\alpha_\mu}{x-a_\mu}\right)y = 0,\]
die ihres Integrals also
\[y = C(x-a_1)^{\alpha_1}(x-a_2)^{\alpha_2}\ldots(x-a_\mu)^{\alpha_\mu}.\]
Ihre singulären Stellen sind die Punkte \(a_1\), \(a_2\), \(\ldots\) \(a_\mu\), \(\infty\). Ist \(\alpha_0\) der Exponent, der zum Punkte \(\infty\) gehört, so ist
\[\alpha+\alpha_1+\cdots+\alpha_\mu = 0.\text{\Sic{f035}}\]
Die Differentialgleichung erster Ordnung, mit der die gegebene ein Integral gemeinsam hat, kann ausser den Punkten \(0\), \(\infty\) und \(1\) nur noch ausserwesentlich singuläre Stellen haben, deren Exponenten kleiner als \(2\), also gleich \(1\) sein müssen. Daher hat ihr Integral die Gestalt
\[y = Cx^\alpha(1-x)^\gamma(x-a_1)(x-a_2)\ldots(x-a_\nu),\]
wo die Grössen \(0\), \(1\), \(a_1\), \(\ldots\) \(a_\nu\) alle unter einander verschieden sind.

\NFolio{F04}{255}Da zum Punkte \(\infty\) der Exponent \(\beta\) gehört, und die Summe aller Exponenten gleich Null sein muss, so ist
\[\alpha+\beta+\gamma+\nu = 0\]
und daher
\[\alpha+\beta+\gamma=-\nu, \quad \alpha'+\beta'+\gamma'=\nu+1.\]
Dies ist also die nothwendige Bedingung dafür, dass die gegebene Differentialgleichung reductibel ist. Um zu zeigen, dass sie auch hinreichend ist, machen wir die Substitution
\[y = x^\alpha(1-x)^\gamma z.\]

Dann erhält man für \(z\) eine lineare Differentialgleichung zweiter Ordnung mit den drei singulären Stellen \(0\), \(\infty\) und \(1\). Sind \(a\) und \(a'\), \(b\) und \(b'\), \(c\) und \(c'\) die zugehörigen Exponenten, so ist
\[a+b+c=-\nu, \quad a'+b'+c'=\nu+1,\]
und da ausserdem
\[a=0, \quad a'=\alpha'-\alpha, \quad c=0, \quad c'=\gamma'-\gamma,\]
ist, so muss
\[b=-\nu, \quad b'=\beta'-\beta-\nu\]
sein. Daher lautet die Differentialgleichung, der \(z\) genügt,
\[x(1-x)z''+((\alpha-\alpha'+1)-(-\nu+\beta'-\beta-\nu+1)x)z'-(-\nu)(\beta'-\beta-\nu)z = 0.\]

Ihr genügt das Integral (vergl. d. Abh. von \emph{Riemann}, Art. VIII. S. 21)
\[u = F(-\nu, \beta'-\beta-\nu, \alpha-\alpha'+1, x),\]
also eine ganze Function ohne quadratischen Theiler, die in den Punkten \(0\) und \(1\) nicht verschwindet, wenn nicht etwa \(\alpha'-\alpha\) eine positive ganze Zahl ist.

In diesem Falle genügt ihr die ganze Function
\[v = x^\nu F\left(-\nu, \alpha'-\alpha-\nu, \beta-\beta'+1, \frac{1}{x}\right),\]
wenn nicht auch \(\beta'-\beta\) eine positive ganze Zahl ist. Alsdann wird sie befriedigt von der ganzen Function
\[w = F(-\nu, \beta'-\beta-\nu, \gamma-\gamma'+1, 1-x),\]
wenn nicht auch \(\gamma'-\gamma\) eine positive ganze Zahl ist. Da die Summe der drei Differenzen \(\alpha'-\alpha\), \(\beta'-\beta\) und \(\gamma'-\gamma\) gleich \(2\nu+1\) ist, so muss, wenn sie alle positiv und grösser als Null sind, wenigstens eine nicht grösser als \(\nu\) sein.

Ist dies \(\alpha'-\alpha\), so ist
\[u' = x^{\alpha'-\alpha}F(\alpha'-\alpha-\nu, \gamma-\gamma'+\nu+1, \alpha'-\alpha+1, x),\] \NFolio{F04}{256}ist es \(\beta'-\beta\), so ist
\[v' = x^{\nu+\beta'-\beta}F\left(\beta'-\beta-\nu, \gamma-\gamma'+\nu+1, \beta'-\beta+1, \frac{1}{x}\right),\text{\Sic{f036}}\]
ist es \(\gamma'-\gamma\), so ist
\[w' = (1-x)^{\gamma'-\gamma}F(\gamma'-\gamma-\nu, \alpha-\alpha'+\nu+1, \gamma'-\gamma+1, 1-x)\]
eine ganze Function, welche die Differentialgleichung befriedigt.

Wir gelangen also zu dem Resultate:

II. \emph{Damit die allgemeine (\Sperr{Riemann}sche) Differentialgleichung zweiter Ordnung mit drei singulären Punkten reductibel sei, ist es nothwendig und hinreichend, dass die Summe dreier Exponenten, unter denen sich von jedem singulären Punkte einer befindet, gleich einer ganzen Zahl ist.}

\Head{\SecMark{F04-s6}{§ 6}§. 6.}
Die in \Go{de-F04-s3}{§. 3} entwickelten Sätze, welche die Analogie zwischen den irreductibeln algebraischen Gleichungen und den irreductibeln linearen Differentialgleichungen ins Licht setzen, sind nach einer Methode bewiesen, welche sich bei algebraischen Gleichungen nur in dem speciellen Falle anwenden lässt, wenn ihre Coefficienten rationale Functionen einer Veränderlichen sind. Wir wollen sie jetzt auf einem anderen Wege herleiten, der mit dem bei algebraischen Gleichungen üblichen grössere Aehnlichkeit hat und weitere Aufschlüsse über den Charakter der reductibeln Differentialgleichungen giebt (Vergl. \emph{Libri}, dieses Journal, Bd. 10, S. 193, sowie die Abhandl. des Herrn \emph{Brassinne} im Anhange von \emph{Sturm}, Cours d'analyse (tome II., Note III.)).

Sind
\[P = y^{(\lambda)}+p_1y^{(\lambda-1)}+\cdots+p_\lambda y\]
und
\[Q = y^{(\mu)}+q_1y^{(\mu-1)}+\cdots+q_\mu y\]
zwei Differentialausdrücke, und ist \(\lambda\geq\mu\) und \(\lambda-\mu=\nu\), so kann man \(P\), wie leicht zu sehen, auf die Form
\[P = Q^{(\nu)}+r_1Q^{(\nu-1)}+\cdots+r_\nu Q+r_0R\]
bringen, wo \(Q^{(\varkappa)}\) die \(\varkappa\)\textsuperscript{te} Ableitung von \(Q\) nach \(x\), \(r_\varkappa\) eine rationale Function von \(x\), die auch Null sein kann, und \(R\) einen Differentialausdruck bedeutet, dessen Ordnung \(\varrho<\mu\) ist, und in welchem der Coefficient der höchsten Ableitung von \(y\) gleich \(1\) ist. Aus dieser Gleichung folgt, dass alle gemeinsamen Integrale der beiden Differentialgleichungen \(P=0\) und \(Q=0\) auch \(R\) \NFolio{F04}{257}annulliren. Da wir Gleichungen von derselben Gestalt noch mehrfach benutzen werden, so schreiben wir sie in der abgekürzten Form
\[P \equiv R \pmod{Q}.\]
In einer solchen Congruenz bedeuten \(P\), \(Q\) und \(R\) Differentialausdrücke, in denen der Coefficient der höchsten Ableitung von \(y\) gleich \(1\) ist, und deren Ordnungen \(\lambda\), \(\mu\), \(\varrho\) den Ungleichheiten
\[\lambda\geq\mu>\varrho\]
genügen. Wenn alle Integrale der Differentialgleichung \(Q=0\) auch \(P\) annulliren, so folgt aus der Congruenz
\[P \equiv R \pmod{Q},\]
dass sie auch sämmtlich die Differentialgleichung \(R=0\) befriedigen. Demnach hat die Differentialgleichung \(\varrho\)\textsuperscript{ter} Ordnung \(R=0\) \(\mu\) von einander unabhängige Integrale. Eine lineare Differentialgleichung mit eindeutigen Coefficienten kann aber nicht mehr von einander unabhängige Integrale besitzen als ihre Ordnung angiebt, ohne identisch zu verschwinden. (Vergl. \Go{de-F04-s1}{§. 1}.) Daraus folgt:

I. \emph{Wenn die Differentialgleichung \(P=0\) mit der Differentialgleichung \(Q=0\) alle Integrale gemeinsam hat, so lässt sich \(P\) in der Form}
\[P = Q^{(\nu)}+r_1Q^{(\nu-1)}+\cdots+r_\nu Q\]
\emph{darstellen, oder es ist}
\[P \equiv 0 \pmod{Q}.\]

Wenn die Differentialgleichung \(P=0\) mit der irreductibeln Differentialgleichung \(Q=0\) ein Integral \(y\) gemeinsam hat, so ist die Ordnung von \(Q\) nicht höher als die von \(P\). Ist dann
\[P \equiv R \pmod{Q},\]
so genügt \(y\) auch der Differentialgleichung \(R=0\). Da aber die irreductible Differentialgleichung \(Q=0\) mit der Differentialgleichung niedrigerer Ordnung \(R=0\) kein Integral gemeinsam haben kann, so muss \(R\) identisch verschwinden, und daher
\[P \equiv 0 \pmod{Q}\]
sein. Somit gilt der Satz:

II. \emph{Wenn eine lineare Differentialgleichung mit einer irreductibeln \Sperr{ein} Integral gemeinsam hat, so hat sie auch \Sperr{alle} Integrale mit ihr gemeinsam.}

Sind \(P\) und \(P_1\) zwei Differentialausdrücke von den Ordnungen \(\lambda\) und \(\lambda_1\), so kann man die Differentialgleichung, der die gemeinsamen Integrale der \NFolio{F04}{258}beiden Differentialgleichungen \(P=0\) und \(P_1=0\) genügen, nach der Methode des grössten gemeinsamen Divisors bestimmen. Dazu dienen, wenn \(\lambda\geq\lambda_1\) ist, die Congruenzen
\[\begin{array}{lll} P & \equiv P_2 & \pmod{P_1}, \\ P_1 & \equiv P_3 & \pmod{P_2}, \\ \dots & \dots & \dots \\ P_{\mu-1} & \equiv P_{\mu+1} & \pmod{P_\mu}. \end{array}\]
Ist \(\lambda_\varkappa\) die Ordnung von \(P_\varkappa\), so ist \(\lambda\geq\lambda_1>\lambda_2>\cdots\), und daher muss \(\lambda_\varkappa\) spätestens für \(\varkappa=1+\lambda_1\) verschwinden. Ist \(\lambda_{\mu+1}=0\), \(\lambda_\mu\) aber von Null verschieden, so ist \(P_{\mu+1}\) entweder gleich \(y\) oder gleich Null. Im ersten Falle werden die beiden Differentialgleichungen gemeinsam nur durch \(y=0\) befriedigt, d. h., sie haben kein Integral mit einander gemeinsam. Im andern Falle müssen alle gemeinsamen Integrale von \(P=0\) und \(P_1=0\) auch die Differentialgleichung \(P_\mu=0\) befriedigen und alle Integrale der letzteren auch den beiden ersteren genügen. Daraus folgt der Satz:

III. \emph{Wenn eine lineare Differentialgleichung reductibel ist, so giebt es eine lineare Differentialgleichung niedrigerer Ordnung, mit der sie \Sperr{alle} Integrale gemeinsam hat.}

Ist nun \(P=0\) eine reductible Differentialgleichung, und \(Q=0\) eine Differentialgleichung niedrigerer Ordnung, mit der sie alle Integrale gemeinsam hat, so ist
\[P \equiv 0 \pmod{Q}.\]
Die linke Seite jeder reductibeln Differentialgleichung hat daher die Form
\[P = Q^{(\nu)}+r_1Q^{(\nu-1)}+\cdots+r_\nu Q.\]

Bisher haben wir mit dem Buchstaben \(P\) einen Differentialausdruck bezeichnet. Jetzt soll derselbe als Operationssymbol benutzt werden. Wir schreiben nämlich
\[y^{(\lambda)}+p_1y^{(\lambda-1)}+\cdots+p_\lambda y = P(y),\]
so dass \(P\) eine an der Function \(y\) auszuführende Operation bezeichnet, nämlich
\[P(y) = \left(\frac{d^\lambda}{dx^\lambda}+p_1\frac{d^{\lambda-1}}{dx^{\lambda-1}}+\cdots+p_\lambda\right)(y).\]

Die Bedingung dafür, dass die Differentialgleichung \(P(y)=0\) mit \(Q(y)=0\) alle Integrale gemeinsam hat, die bisher durch die Congruenz \(P\equiv0 \pmod{Q}\) ausgedrückt wurde, kann jetzt auch in der Form
\[P(y) = R(Q(y))\] \NFolio{F04}{259}geschrieben werden, wo die Operation
\[R(y) = \left(\frac{d^\nu}{dx^\nu}+r_1\frac{d^{\nu-1}}{dx^{\nu-1}}+\cdots+r_\nu\right)(y)\]
an dem Differentialausdruck \(\mu\)\textsuperscript{ter} Ordnung \(Q(y)\) zu vollziehen und \(\lambda=\mu+\nu\) ist.

Ist \(w\) das allgemeine Integral der Differentialgleichung \(R(y)=0\) und \(u\) ein Integral der Differentialgleichung \(Q(y)=w\), so annullirt die Function \(u\) auch \(P(y)\), hat also nur eine endliche Anzahl singulärer Stellen und ist an jeder derselben, \(a\), mit einer endlichen Potenz von \(x-a\) \(\left(\text{oder } \frac{1}{x} \text{ für } a=\infty\right)\) multiplicirt, endlich. Dasselbe gilt demnach auch von der Function \(w=Q(u)\), und mithin hat auch \(R(y)=0\) die Form, welche hier stets für die linearen Differentialgleichungen vorausgesetzt wird.

Die Differentialgleichung \(Q(y)=w\) mit den \(\nu\) in \(w\) enthaltenen willkürlichen Constanten ist also für die reductible Differentialgleichung als Integralgleichung zu betrachten, aus der man jene durch Differentiation und Elimination der willkürlichen Constanten herleiten kann.

Wir können demnach das Resultat aussprechen:

IV. \emph{Wenn eine lineare Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung mit einer \(\mu\)\textsuperscript{ter} Ordnung \(Q(y)=0\) alle Integrale gemeinsam hat, so genügt jedes ihrer Integrale einer Differentialgleichung von der Form \(Q(y)=w\), in welcher \(w\) ein Integral einer bestimmten Differentialgleichung \((\lambda-\mu)\)\textsuperscript{ter} Ordnung ist.}

Umgekehrt ist jede lineare Differentialgleichung reductibel, wenn sie durch eine Differentialgleichung von der Form \(Q(y)=w\) integrirt wird. Diese Gestalt der Integralgleichungen ist die charakteristische Eigenschaft der reductibeln linearen Differentialgleichungen.

\Head{\SecMark{F04-s7}{§ 7}§. 7.}
Jeder lineare Differentialausdruck
\[P(y) = y^{(\lambda)}+p_1y^{(\lambda-1)}+\cdots+p_\lambda y\]
lässt sich auf die Form
\[P(y) = R(Q(y))\]
bringen, wo
\[Q(y) = y^{(\mu)}+q_1y^{(\mu-1)}+\cdots+q_\mu y\]
und
\[R(y) = y^{(\nu)}+r_1y^{(\nu-1)}+\cdots+r_\nu y\] \NFolio{F04}{260}zwei lineare Differentialausdrücke sind und \(\lambda=\mu+\nu\) ist, vorausgesetzt, dass man die Bedingung fallen lässt, dass die Coefficienten von \(Q(y)\) und \(R(y)\) rationale Functionen sein sollen. Indem man die Coefficienten derselben Ableitungen von \(y\) auf beiden Seiten der Gleichung \(P(y)=R(Q(y))\) einander gleich setzt, erhält man zur Bestimmung der \(\lambda\) unbekannten Functionen \(q_1\), \(q_2\), \(\ldots\) \(q_\mu\), \(r_1\), \(r_2\), \(\ldots\) \(r_\nu\) ebenso viele Differentialgleichungen. Damit dann die Differentialgleichung \(P(y)=0\) mit einer \(\mu\)\textsuperscript{ter} Ordnung von derselben Form alle Integrale gemeinsam hat, muss es möglich sein, diesen \(\lambda\) Differentialgleichungen durch \(\lambda\) rationale Functionen zu genügen.

Wir wollen auf dem angedeuteten Wege die Bedingung dafür ermitteln, dass die Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung \(P(y)=0\) mit einer \((\lambda-1)\)\textsuperscript{ter} Ordnung alle Integrale gemeinsam hat. Zu dem Zwecke ist es zunächst erforderlich, die \(\lambda\) Functionen \(q_1\), \(q_2\), \(\ldots\) \(q_{\lambda-1}\) und \(r\) so zu bestimmen, dass die Gleichung
\[\begin{gathered} y^{(\lambda)}+p_1y^{(\lambda-1)}+\cdots+p_\lambda y \\ = \frac{d}{dx}(y^{(\lambda-1)}+q_1y^{(\lambda-2)}+\cdots+q_{\lambda-1}y)+r(y^{(\lambda-1)}+q_1y^{(\lambda-2)}+\cdots+q_{\lambda-1}y) \end{gathered}\]
zu einer identischen wird. Setzt man
\[z=e^{\int rdx}, \quad z_1=q_1z, \quad \ldots \quad z_{\lambda-1}=q_{\lambda-1}z,\]
so nimmt dieselbe die Form
\[z(y^{(\lambda)}+p_1y^{(\lambda-1)}+\cdots+p_\lambda y) = \frac{d}{dx}(zy^{(\lambda-1)}+z_1y^{(\lambda-2)}+\cdots+z_{\lambda-1}y)\]
an, aus der man erkennt, dass \(z\) der Multiplicator (integrirende Factor) der Differentialgleichung \(P(y)=0\) ist. (Vergl. die Abh. des Herrn \emph{Thomé}, dieses Journal, Bd. 75, S. 272.) Zur Bestimmung von \(z_\varkappa\) erhält man die Gleichung
\[zp_\varkappa = \frac{dz_{\varkappa-1}}{dx}+z,\text{\Sic{f037}}\]
welche, wenn \(z_\lambda=0\) gesetzt wird, für \(\varkappa=1,\penalty300  2,\penalty300  \ldots \lambda\) gültig ist. Daraus ergiebt sich\FA{q-F04-7-1}
\[z_\varkappa = zp_\varkappa-\frac{d(zp_{\varkappa-1})}{dx}+\frac{d^2(zp_{\varkappa-2})}{dx^2}-\cdots+(-1)^\varkappa\frac{d^\varkappa z}{dx^\varkappa}. \tag{1.}\]
Da \(z_\lambda=0\) ist, so genügt \(z\) der linearen Differentialgleichung\FA{q-F04-7-2}
\[P'(z)=\frac{d^\lambda z}{dx^\lambda}-\frac{d^{\lambda-1}(zp_1)}{dx^{\lambda-1}}+\cdots+(-1)zp_\lambda=0.\text{\Sic{f038}} \tag{2.}\]
Damit die gegebene Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung \(P(y)=0\) mit einer \((\lambda-1)\)\textsuperscript{ter} Ordnung von derselben Form alle Integrale gemeinsam hat, müssen \NFolio{F04}{261}\(\frac{z'}{z}\), \(\frac{z_1}{z}\), \(\ldots\) \(\frac{z_{\lambda-1}}{z}\) rationale Functionen sein. In Folge der Relation
\[\frac{z_\varkappa}{z} = p_\varkappa-\frac{d}{dx}\left(\frac{z_{\varkappa-1}}{z}\right)-\frac{z_{\varkappa-1}}{z}\cdot\frac{z'}{z}\]
sind diese Bedingungen sämmtlich erfüllt, wenn \(\frac{z'}{z}\) eine rationale Function ist, oder genauer, wenn \(z\) einer linearen Differentialgleichung erster Ordnung von der hier vorausgesetzten Form genügt. Damit also eine lineare Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung mit einer \((\lambda-1)\)\textsuperscript{ter} Ordnung alle Integrale gemeinsam habe, ist nothwendig und hinreichend, dass die lineare Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung, der ihr Multiplicator genügt, mit einer erster Ordnung das Integral gemeinsam hat. Dieses Theorem ist ein specieller Fall des allgemeineren Satzes:

I. \emph{Wenn eine lineare Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung mit einer \(\mu\)\textsuperscript{ter} Ordnung alle Integrale gemeinsam hat, so hat die lineare Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung, der ihr Multiplicator genügt, mit einer \((\lambda-\mu)\)\textsuperscript{ter} Ordnung alle Integrale gemeinsam.}

Ehe wir denselben beweisen, wollen wir kurz an die Eigenschaften der Multiplicatoren einer linearen Differentialgleichung erinnern. Zu dem Zwecke sehen wir vorläufig von der Differentialgleichung \Go{de-q-F04-7-2}{(2.)} ab, verstehen unter \(z\) eine unbestimmte Function von \(x\), unter \(z_\varkappa\) den durch die Gleichung \Go{de-q-F04-7-1}{(1.)} definirten linearen Differentialausdruck \(\varkappa\)\textsuperscript{ter} Ordnung und setzen
\[P(y, z) = zy^{(\lambda-1)}+z_1y^{(\lambda-2)}+\cdots+z_\lambda y.\text{\Sic{f039}} \tag{3.}\]
Dieser Differentialausdruck, welcher zwei unbestimmte Functionen, \(y\) und \(z\), nebst ihren Ableitungen bis zur \((\lambda-1)\)\textsuperscript{ten} Ordnung enthält, ist sowohl in Bezug auf \(y\), \(y^{(1)}\), \(\ldots\) \(y^{(\lambda-1)}\), als auch in Bezug auf \(z\), \(z^{(1)}\), \(\ldots\) \(z^{(\lambda-1)}\) eine homogene lineare Function, in welcher der Coefficient von \(y^{(\lambda-1)}\) gleich \(z\) und der von \(z^{(\lambda-1)}\) gleich \((-1)^{\lambda-1}y\) ist. Seine charakteristische Eigenschaft besteht darin, dass, wenn \(v\) irgend ein Integral der Differentialgleichung \(P'(z)=0\) bedeutet,\FA{q-F04-7-4}
\[vP(y) = \frac{d}{dx}P(y, v) \tag{4.}\]
ist. Mithin wird die Differentialgleichung
\[\frac{d}{dx}P(y, z)-zP(y) = 0,\]
welche in Bezug auf \(z\) von der \(\lambda\)\textsuperscript{ten} Ordnung ist, und in welcher der Coefficient von \(z^{(\lambda)}\) gleich \((-1)^{\lambda-1}y\) ist, durch alle Integrale \(v\) der Differentialgleichung \(P'(z)=0\) befriedigt.

\NFolio{F04}{262}Zwei lineare Differentialgleichungen \(\lambda\)\textsuperscript{ter} Ordnung, welche dieselben Integrale haben, und in denen die Coefficienten der \(\lambda\)\textsuperscript{ten} Ableitungen der unbekannten Functionen übereinstimmen, müssen aber identisch sein, da ihre Differenz eine lineare Differentialgleichung \((\lambda-1)\)\textsuperscript{ter} Ordnung ist, die \(\lambda\) von einander unabhängige Integrale besitzt.

Daher ist die linke Seite der eben aufgestellten Differentialgleichung mit \((-1)^{\lambda-1}yP'(z)\) identisch, oder es ist\FA{q-F04-7-5}
\[\frac{d}{dx}P(y, z) = zP(y)-(-1)^\lambda yP'(z). \tag{5.}\]
Setzt man in dieser Identität für \(y\) irgend ein Integral \(u\) der Differentialgleichung \(P(y)=0\), so erhält man
\[(-1)^{\lambda-1}uP'(z) = \frac{d}{dx}P(u, z), \tag{6.}\]
entsprechend dem bekannten Satze, dass die Multiplicatoren der Differentialgleichung \(P'(z)=0\) die Integrale der ursprünglichen Differentialgleichung \(P(y)=0\) sind.

Nach diesen Vorbereitungen kehren wir zu der Voraussetzung zurück, dass die Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung \(P(y)=0\) mit einer \(\mu\)\textsuperscript{ter} Ordnung \(Q(y)=0\) alle Integrale gemeinsam hat oder dass
\[P(y) = R(Q(y)) \tag{7.}\]
ist. Wenn \(R'(z)\) und \(R(y, z)\) für \(R(y)\) dieselbe Bedeutung haben, wie \(P'(z)\) und \(P(y, z)\) für \(P(y)\), und wenn \(w\) irgend ein Integral der Differentialgleichung \(R'(z)=0\) ist, so ist \Go{de-q-F04-7-4}{(4.)}
\[wR(y) = \frac{d}{dx}(R(y, w)).\]
Ersetzt man in dieser Identität \(y\) durch \(Q(y)\), so erhält man
\[wP(y) = \frac{d}{dx}R(Q(y), w).\]

Daraus geht hervor, dass \(w\) ein Multiplicator von \(P(y)=0\) ist, also der Differentialgleichung \(P'(z)=0\) genügt. Dieselbe hat also mit der Differentialgleichung \((\lambda-\mu)\)\textsuperscript{ter} Ordnung \(R'(z)=0\) alle Integrale gemeinsam, womit das oben ausgesprochene Theorem bewiesen ist. Beiläufig ergiebt sich noch der Satz:

II. \emph{Wenn die lineare Differentialgleichung \(P(y)=0\) mit \(Q(y)=0\) alle Integrale gemeinsam hat und \(P(y)=R(Q(y))\) ist, so ist jeder Multiplicator von \(R(y)=0\) auch ein Multiplicator von \(P(y)=0\).}

Da die Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung \(P'(z)=0\) mit der \(\nu\)\textsuperscript{ter} Ordnung \NFolio{F04}{263}\(R'(z)=0\) alle Integrale gemeinsam hat, so ist \(P'(z)=S'(R'(z))\), wo \(S'(z)\) ein Differentialausdruck \(\mu\)\textsuperscript{ter} Ordnung ist. Ebenso aber, wie aus \(P(y)=R(Q(y))\) folgt \(P'(z)=S'(R'(z))\), ergiebt sich aus dieser Gleichung \(P(y)=T(S(y))\). Daher steht zu vermuthen, dass \(S(y)=Q(y)\) ist. Dies beweisen wir folgendermassen:

Die Identität \Go{de-q-F04-7-5}{(5.)} lautet für die Differentialgleichung \(R(y)=0\)
\[\frac{d}{dx}R(y, z) = zR(y)-(-1)^\nu yR'(z).\]
Ersetzt man darin \(y\) durch \(Q(y)\), so erhält man
\[(-1)^\nu R'(z)Q(y) = zP(y)-\frac{d}{dx}R(Q(y), z).\]
Nimmt man für \(z\) irgend ein Integral \(v\) der Differentialgleichung \(P'(z)=0\), so ergiebt sich daraus und aus Gleichung \Go{de-q-F04-7-4}{(4.)}
\[(-1)^\nu R'(v)Q(y) = \frac{d}{dx}[P(y, v)-R(Q(y), v)].\]
Folglich ist \(R'(v)\) ein Multiplicator der Differentialgleichung \(Q(y)=0\). Ist also \(Q'(z)=0\) die lineare Differentialgleichung \(\mu\)\textsuperscript{ter} Ordnung, der die Multiplicatoren von \(Q(y)=0\) genügen, so ist
\[Q'(R'(v)) = 0.\]
Mithin wird die lineare Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung
\[Q'(R'(z)) = 0,\]
in welcher der Coefficient von \(z^{(\lambda)}\) gleich Eins ist, durch alle Integrale \(v\) der Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung \(P'(z)=0\) befriedigt und muss daher mit derselben identisch sein.

Wir können folglich den Satz aussprechen:

III. \emph{Genügen die Multiplicatoren der linearen Differentialgleichungen}
\[P(y)=0, \quad Q(y)=0, \quad R(y)=0\]
\emph{den linearen Differentialgleichungen}
\[P'(y)=0, \quad Q'(y)=0, \quad R'(y)=0,\]
\emph{so muss, wenn}
\[P(y) = R(Q(y))\]
\emph{ist, auch}
\[P'(y) = Q'(R'(y))\]
\emph{sein.}

Um einen besseren Einblick in das Wesen dieses Satzes zu gewähren, \NFolio{F04}{264}will ich noch einen anderen Beweis für denselben mittheilen, der mehr rechnend verfährt. Ist \(\frac{1}{v_0}\) ein Integral der Differentialgleichung \(P(y)=0\), in welcher der Coefficient von \(y^{(\lambda)}\) nicht gleich Eins zu sein braucht, und setzt man
\[y = \frac{1}{v_0}\int zdx,\]
so ergiebt sich für \(z\) eine lineare Differentialgleichung \((\lambda-1)\)\textsuperscript{ter} Ordnung \(Q(z)=0\). Wird der Coefficient von \(z^{(\lambda-1)}\) in \(Q(z)\) gleich dem von \(y^{(\lambda)}\) in \(P(z)\)\Sic{f040}, dividirt durch \(v_0\), angenommen, so ist
\[P(y) = Q\left(\frac{dv_0y}{dx}\right).\]
Indem man diese Umformung wiederholt anwendet, bringt man \(P(y)\) auf die Form
\[P(y) = v_\lambda\frac{d}{dx}v_{\lambda-1}\frac{d}{dx}v_{\lambda-2}\cdots\frac{d}{dx}v_1\frac{d}{dx}v_0y.\]

Daher ist \(\frac{1}{v_\lambda}\) ein Multiplicator der Differentialgleichung \(P(y)=0\). Um aber ihre sämmtlichen Multiplicatoren zu ermitteln, ist es bei dieser Form von \(P(y)\) am einfachsten, das \emph{Lagrange}sche Verfahren der partiellen Integration anzuwenden. Es ist nämlich
\[\begin{gathered} \int zP(y)dx \\ = (v_\lambda z)\left(v_{\lambda-1}\frac{d}{dx}v_{\lambda-2}\cdots\frac{d}{dx}v_0y\right)-\int\left(v_{\lambda-1}\frac{d}{dx}v_\lambda z\right)\left(\frac{d}{dx}v_{\lambda-2}\frac{d}{dx}v_{\lambda-3}\cdots\frac{d}{dx}v_0y\right)dx. \end{gathered}\]
Setzt man daher zur Abkürzung
\[\begin{gathered} P(y, z) = \\ (v_\lambda z)\left(v_{\lambda-1}\frac{d}{dx}v_{\lambda-2}\cdots\frac{d}{dx}v_0y\right)-\left(v_{\lambda-1}\frac{d}{dx}v_\lambda z\right)\left(v_{\lambda-2}\frac{d}{dx}v_{\lambda-3}\cdots\frac{d}{dx}v_0y\right) \\ +\left(v_{\lambda-2}\frac{d}{dx}v_{\lambda-1}\frac{d}{dx}v_\lambda z\right)\left(v_{\lambda-3}\frac{d}{dx}v_{\lambda-4}\cdots\frac{d}{dx}v_0y\right)-\cdots+(-1)^{\lambda-1}\left(v_1\frac{d}{dx}v_2\cdots\frac{d}{dx}v_\lambda z\right)(v_0y) \end{gathered}\]
und
\[P'(z)=v_0\frac{d}{dx}v_1\frac{d}{dx}v_2\cdots\frac{d}{dx}v_\lambda z,\]
so gelangt man durch wiederholte Anwendung der partiellen Integration zu der Gleichung
\[\int zP(y)dx = P(y, z)+(-1)^\lambda\int yP'(z)dx\] \NFolio{F04}{265}oder
\[\frac{d}{dx}P(y, z) = zP(y)-(-1)^\lambda yP'(z).\]
Daher ist \(P'(z)=0\) die Differentialgleichung, der die Multiplicatoren von \(P(y)=0\) genügen müssen. Es gilt also der Satz:

IV. \emph{Die Multiplicatoren der linearen Differentialgleichung}
\[v_\lambda\frac{d}{dx}v_{\lambda-1}\frac{d}{dx}v_{\lambda-2}\cdots\frac{d}{dx}v_1\frac{d}{dx}v_0y = 0\]
\emph{genügen der linearen Differentialgleichung}
\[v_0\frac{d}{dx}v_1\frac{d}{dx}v_2\cdots\frac{d}{dx}v_{\lambda-1}\frac{d}{dx}v_\lambda y = 0.\]

Setzt man nun
\[\begin{aligned} Q(y) &= v_\mu\frac{d}{dx}v_{\mu-1}\cdots\frac{d}{dx}v_1\frac{d}{dx}v_0y, \\ R(y) &= v_\lambda\frac{d}{dx}v_{\lambda-1}\cdots\frac{d}{dx}v_{\mu+1}\frac{d}{dx}y, \end{aligned}\]
so ist
\[P(y) = R(Q(y)).\]
In Folge des eben hergeleiteten Satzes ist dann aber
\[\begin{aligned} Q'(z) &= v_0\frac{d}{dx}v_1\cdots\frac{d}{dx}v_{\mu-1}\frac{d}{dx}v_\mu z, \\ R'(z) &= \frac{d}{dx}v_{\mu+1}\cdots\frac{d}{dx}v_{\lambda-1}\frac{d}{dx}v_\lambda z \end{aligned}\]
und daher
\[P'(z) = Q'(R'(z)).\]
Umgekehrt kann man auch durch wiederholte Anwendung dieses Satzes das Theorem (IV.) ableiten.

\Head{\SecMark{F04-s8}{§ 8}§. 8.}
Wir wollen hier noch einen anderen Beweis für das erste Theorem des vorigen Paragraphen mittheilen, welcher dasselbe mit der in \Go{de-F04-s4}{§. 4} entwickelten Lösung unseres Problems in Zusammenhang bringt und über die Multiplicatoren einer linearen Differentialgleichung weitere Aufschlüsse giebt.

Sind \(y_1\), \(y_2\), \(\ldots\) \(y_\lambda\) irgend \(\lambda\) unter einander unabhängige Integrale der linearen Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung \(P(y)=0\), so sind die \(\lambda\) Functionen \NFolio{F04}{266}\(z_1\), \(z_2\), \(\ldots\) \(z_\lambda\), welche durch die Gleichungen\FA{q-F04-8-1}
\[z_1y_1+z_2y_2+\cdots+z_\lambda y_\lambda = 0, \tag{1.}\]
\[\FA{q-F04-8-2}\mathopen{}z_1y_1^{(1)}+z_2y_2^{(1)}+\cdots+z_\lambda y_\lambda^{(1)} = 0, \tag{2.}\]
\[\begin{array}{ccccc} \dots & \dots & \dots & \dots & \dots \end{array}\]
\[z_1y_1^{(\lambda-2)}+z_2y_2^{(\lambda-2)}+\cdots+z_\lambda y_\lambda^{(\lambda-2)} = 0, \tag{\(\lambda-1.\)}\]
\[z_1y_1^{(\lambda-1)}+z_2y_2^{(\lambda-1)}+\cdots+z_\lambda y_\lambda^{(\lambda-1)} = 1 \tag{\(\lambda.\)}\]
bestimmt sind, ebenfalls unter einander unabhängig. Denn bestände zwischen ihnen eine Relation von der Form\FA{q-F04-8-0}
\[z_1c_1+z_2c_2+\cdots+z_\lambda c_\lambda = 0, \tag{0.}\]
so würde sich aus den Gleichungen \Go{de-q-F04-8-0}{(0.)}, \Go{de-q-F04-8-1}{(1.)}, \(\ldots\) (\(\lambda-1.\)) ergeben, dass die Determinante
\[\sum\pm c_1y_2y_3^{(1)}\ldots y_{\lambda-1}^{(\lambda-3)}y_\lambda^{(\lambda-2)} = 0\]
wäre. Daher müsste auch ihre Ableitung
\[\sum\pm c_1y_2y_3^{(1)}\ldots y_{\lambda-1}^{(\lambda-3)}y_\lambda^{(\lambda-1)} = 0\]
sein. Dann würden aber die Gleichungen \Go{de-q-F04-8-0}{(0.)}, \Go{de-q-F04-8-1}{(1.)}, \(\ldots\) (\(\lambda-2.\)) zur Folge haben, dass auch der Ausdruck
\[z_1y_1^{(\lambda-1)}+z_2y_2^{(\lambda-1)}+\cdots+z_\lambda y_\lambda^{(\lambda-1)}\]
verschwände, während er doch den Werth \(1\) hat.

Die Functionen \(y_1\), \(\ldots\) \(y_{\varkappa-1}\), \(y_{\varkappa+1}\), \(\ldots\) \(y_\lambda\) genügen der linearen Differentialgleichung \((\lambda-1)\)\textsuperscript{ter} Ordnung
\[(\sum\pm y^{\lambda-1}y_1^{\lambda-2}\ldots y_{\varkappa-1}^{\lambda-\varkappa}y_{\varkappa+1}^{\lambda-\varkappa-1}\ldots y_\lambda):(\sum\pm y_1^{\lambda-2}\ldots y_{\varkappa-1}^{\lambda-\varkappa}y_{\varkappa+1}^{\lambda-\varkappa-1}\ldots y_\lambda) = 0,\text{\Sic{f041}\Sic{f042}}\]
deren linke Seite wir mit
\[Q(y) = y^{(\lambda-1)}+q_1y^{\lambda-2}+\cdots+q_{\lambda-1}y\text{\Sic{f043}}\]
bezeichnen wollen. Wenn man die Gleichungen \Go{de-q-F04-8-1}{(1.)}, \Go{de-q-F04-8-2}{(2.)}, \(\ldots\) (\(\lambda.\)) der Reihe nach mit \(q_{\lambda-1}\), \(q_{\lambda-2}\), \(\ldots\) \(q_1\), \(1\) multiplicirt und dann addirt, so erhält man
\[z_\varkappa Q(y_\varkappa)=1, \quad z_\varkappa=\frac{1}{Q(y_\varkappa)}.\]
Daher ist \(z_\varkappa\) ein Multiplicator der Differentialgleichung \(P(y)=0\). (Vergl. die Abh. des Herrn \emph{Thomé}, dieses Journal, Bd. 75, S. 271.) Denn die Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung
\[\frac{d}{dx}\frac{Q(y)}{Q(y_\varkappa)} = 0\]
wird durch die \(\lambda\) von einander unabhängigen Integrale \(y_1\), \(y_2\), \(\ldots\) \(y_\lambda\) der \NFolio{F04}{267}Differentialgleichung \(P(y)=0\) befriedigt und mithin ist
\[\frac{P(y)}{Q(y_\varkappa)} = \frac{d}{dx}\frac{Q(y)}{Q(y_\varkappa)}.\]
Die Functionen \(z_1\), \(z_2\), \(\ldots\) \(z_\lambda\) sind also \(\lambda\) unter einander unabhängige Multiplicatoren der Differentialgleichung \(P(y)=0\). Auch zu jedem andern System von \(\lambda\) unter einander unabhängigen Integralen \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_\lambda\) dieser Differentialgleichung kann man mittelst der Gleichungen \Go{de-q-F04-8-1}{(1.)}, \Go{de-q-F04-8-2}{(2.)}, \(\ldots\) (\(\lambda.\)) \(\lambda\) von einander unabhängige Multiplicatoren \(\zeta_1\), \(\zeta_2\), \(\ldots\) \(\zeta_\lambda\) ermitteln. Ist nun
\[y_\varkappa = a_{\varkappa1}\eta_1+a_{\varkappa2}\eta_2+\cdots+a_{\varkappa\lambda}\eta_\lambda, \tag{A.}\]
so ergiebt sich aus den Gleichungen \Go{de-q-F04-8-1}{(1.)}, \Go{de-q-F04-8-2}{(2.)}, \(\ldots\) (\(\lambda.\))
\[\begin{array}{ll} \sum(a_{1\varkappa}z_1+a_{2\varkappa}z_2+\cdots+a_{\lambda\varkappa}z_\lambda)\eta_\varkappa & = 0, \\ \sum(a_{1\varkappa}z_1+a_{2\varkappa}z_2+\cdots+a_{\lambda\varkappa}z_\lambda)\eta_\varkappa^{(1)} & = 0, \\ \dots & \dots \\ \sum(a_{1\varkappa}z_1+a_{2\varkappa}z_2+\cdots+a_{\lambda\varkappa}z_\lambda)\eta_\varkappa^{(\lambda-2)} & = 0, \\ \sum(a_{1\varkappa}z_1+a_{2\varkappa}z_2+\cdots+a_{\lambda\varkappa}z_\lambda)\eta_\varkappa^{(\lambda-1)} & = 1. \end{array}\]
Daher ist
\[a_{1\varkappa}z_1+a_{2\varkappa}z_2+\cdots+a_{\lambda\varkappa}z_\lambda = \zeta_\varkappa.\]
Bezeichnet man also in der Determinante \(\sum\pm a_{11}a_{22}\ldots a_{\lambda\lambda}\) den Coefficienten von \(a_{\alpha\beta}\), dividirt durch die Determinante, mit \(b_{\alpha\beta}\), so ist
\[z_\varkappa = b_{\varkappa1}\zeta_1+b_{\varkappa2}\zeta_2+\cdots+b_{\varkappa\lambda}\zeta_\lambda. \tag{B.}\]
Daraus schliesst man mit Hülfe des in \Go{de-F04-s2}{§. 2} bewiesenen Satzes, dass \(z_1\), \(z_2\), \(\ldots\) \(z_\lambda\) die Integrale einer linearen Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung \(P'(z)=0\) mit rationalen Coefficienten sind.

Wenn nun die Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung \(P(y)=0\) mit einer \(\mu\)\textsuperscript{ter} Ordnung von derselben Form \(Q(y)=0\) alle Integrale gemeinsam hat, so kann man in jedes Fundamentalsystem von Integralen der ersten Differentialgleichung \(\mu\) von einander unabhängige Integrale der zweiten aufnehmen. Sind aber \(y_1\), \(y_2\), \(\ldots\) \(y_\mu\) und \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_\mu\) zwei Fundamentalsysteme von Integralen der Differentialgleichung \(Q(y)=0\), so bestehen zwischen ihnen allein \(\mu\) lineare Relationen, und daher muss \(a_{\alpha\beta}=0\) sein, wenn \(\alpha<\mu+1\) und \(\beta>\mu\) ist. Mithin ist \(b_{\alpha\beta}=0\), wenn \(\alpha>\mu\) und \(\beta<\mu+1\) ist. Denn eine Determinante \((\lambda-1)\)\textsuperscript{ten} Grades muss identisch verschwinden, wenn in ihr alle Elemente, welche \(\mu\) Colonnen mit mehr als \(\lambda-1-\mu\) Zeilen gemeinsam haben, gleich Null sind. Zwischen \(z_{\mu+1}\), \(z_{\mu+2}\), \(\ldots\) \(z_\lambda\) und \(\zeta_{\mu+1}\), \(\zeta_{\mu+2}\), \(\ldots\) \(\zeta_\lambda\) \NFolio{F04}{268}bestehen also \(\lambda-\mu\) lineare Gleichungen. Da nun unter den sämmtlichen verschiedenen Zweigen der Functionen \(y_1\), \(y_2\), \(\ldots\) \(y_\mu\) nur \(\mu\) von einander unabhängige enthalten sind, so lassen sich alle Zweige der Functionen \(z_{\mu+1}\), \(z_{\mu+2}\), \(\ldots\) \(z_\lambda\) durch diese \(\lambda-\mu\) Zweige linear ausdrücken. Dieselben genügen daher einer linearen Differentialgleichung \((\lambda-\mu)\)\textsuperscript{ter} Ordnung, mit der die Differentialgleichung \(P'(z)=0\) alle Integrale gemeinsam hat.

\Head{\SecMark{F04-s9}{§ 9}§. 9.}
Bisher haben wir nur solche Differentialgleichungen betrachtet, deren Integrale nur eine endliche Anzahl singulärer Stellen haben, und an jeder derselben, \(a\), mit einer endlichen Potenz von \(x-a\) \(\left(\text{oder } \frac{1}{x} \text{ für } a=\infty\right)\) multiplicirt, endlich werden. Um den Satz, der hier noch bewiesen werden soll, nicht unnöthigen Beschränkungen unterwerfen zu müssen, wollen wir jetzt allgemein lineare Differentialgleichungen in Betracht ziehen, deren Coefficienten überall eindeutige Functionen sind, und eine solche irreductibel nennen, wenn sie mit keiner Differentialgleichung niedrigerer Ordnung, deren Coefficienten ebenfalls überall eindeutige Functionen sind, ein Integral gemeinsam hat. Die in den Paragraphen 2, 3 und 6 entwickelten Sätze lassen sich genau nach denselben Methoden auch für solche Differentialgleichungen beweisen.

Wenn eine Differentialgleichung \(P=0\) von der früher vorausgesetzten Form in dem früheren Sinne reductibel ist, so ist sie es auch in dem jetzigen Sinne. Wenn sie ferner nach der neuen Definition reductibel ist, so giebt es eine Differentialgleichung niedrigerer Ordnung, mit der sie alle Integrale gemeinsam hat, und die folglich zu der besonderen Klasse von Differentialgleichungen gehört, von der wir bis jetzt gehandelt haben. Daher ist die Differentialgleichung \(P=0\) auch in dem früheren Sinne reductibel. Daraus folgt, dass eine Differentialgleichung von der bisher betrachteten Form nach der jetzigen Definition reductibel oder irreductibel ist, je nachdem sie es nach der früheren war.

In der schon oben erwähnten Abhandlung beweist Herr \emph{Brassinne} den Satz, dass eine Differentialgleichung reductibel ist, wenn sie zwei Integrale \(y_0\) und \(y_1\) besitzt, zwischen denen die Beziehung \(y_1=xy_0\) besteht. Dieser Satz ist nur ein specieller Fall folgendes allgemeinen Theorems:

\emph{Wenn von zwei verschiedenen Integralen einer homogenen linearen} \NFolio{F04}{269}\emph{Differentialgleichung mit eindeutigen Coefficienten das eine ein homogener linearer Differentialausdruck mit eindeutigen Coefficienten von dem andern ist, so ist die Differentialgleichung reductibel.}

Seien \(q_0\), \(q_1\), \(\ldots\) \(q_\mu\) eindeutige Functionen von \(x\) und sei
\[Q(y) = q_0y^{(\mu)}+q_1y^{(\mu-1)}+\cdots+q_\mu y\]
ein homogener linearer Differentialausdruck \(\mu\)\textsuperscript{ter} Ordnung von \(y\). Seien ferner \(y_0\) und \(y_1\) zwei unter einander unabhängige Integrale der linearen Differentialgleichung
\[P(y) = p_0y^{(\lambda)}+p_1y^{(\lambda-1)}+\cdots+p_\lambda y = 0,\]
deren Coefficienten eindeutige Functionen von \(x\) sind. Zwischen diesen bestehe die Beziehung
\[y_1 = Q(y_0).\]
Wenn dann, wider die Behauptung des obigen Satzes, \(P(y)=0\) irreductibel ist, so hat die lineare Differentialgleichung \(P(Q(y))=0\) mit \(P(y)=0\) alle Integrale gemeinsam, weil sie eins, \(y_0\), mit ihr gemeinsam hat. Ist daher \(y\) irgend ein Integral der Differentialgleichung \(P(y)=0\), so ist auch \(Q(y)\) ein solches. Mithin wird diese Differentialgleichung durch die Functionen
\[y_0, \quad Q(y_0), \quad Q(Q(y_0))=Q^2(y_0), \quad Q(Q^2(y_0))=Q^3(y_0), \quad \ldots\]
befriedigt. Da sie aber nicht mehr als \(\lambda\) unter einander unabhängige Integrale haben kann, so muss es in der Reihe dieser Integrale eins, \(Q^\nu(y_0)\), geben, welches sich durch die vorhergehenden linear ausdrücken lässt, während diese noch unter einander unabhängig sind, oder es muss eine Gleichung von der Form
\[a_0y_0+a_1Q(y_0)+\cdots+a_\nu Q^\nu(y_0) = 0\]
bestehen, in der \(a_\nu\) von Null verschieden ist, während zwischen den Functionen
\[y_0, \quad y_1=Q(y_0), \quad \ldots \quad y_{\nu-1}=Q^{\nu-1}(y_0)\]
keine homogene lineare Relation mit constanten Coefficienten besteht. Die Zahl \(\nu\) muss, weil \(y_1\) der Annahme nach ein von \(y_0\) verschiedenes Integral ist, grösser als Eins sein. Ist \(\nu<\lambda\), so lassen sich \(\lambda-\nu\) Integrale, \(y_\nu\), \(y_{\nu+1}\), \(\ldots\) \(y_{\lambda-1}\) finden, welche zusammen mit \(y_0\), \(y_1\), \(\ldots\) \(y_{\nu-1}\) ein vollständiges System unter einander unabhängiger Integrale bilden. Wir setzen nun
\[f(r) = a_0+a_1r+\cdots+a_\nu r^\nu\]
und
\[\frac{f(r)-f(s)}{r-s} = f_1(r)+f_2(r)s+\cdots+f_\nu(r)s^{\nu-1},\] \NFolio{F04}{270}also
\[\begin{array}{ll} f_1(r) & = a_1+a_2r+\cdots+a_\nu r^{\nu-1}, \\ f_2(r) & = a_2+a_3r+\cdots+a_\nu r^{\nu-2}, \\ \dots & \dots \\ f_\nu(r) & = a_\nu. \end{array}\]
Ist ferner
\[R(y) = f_1(r)y+f_2(r)Q(y)+\cdots+f_\nu(r)Q^{\nu-1}(y),\]
so ist
\[R(Q(y)) = f_1(r)Q(y)+f_2(r)Q^2(y)+\cdots+f_\nu(r)Q^\nu(y).\]
Da aber
\[f_\nu(r)Q^\nu(y_0)=a_\nu Q^\nu(y_0)=-a_0y_0-a_1Q(y_0)-\cdots-a_{\nu-1}Q^{\nu-1}(y_0)\]
ist, so folgt aus der letzten Gleichung
\[\begin{aligned} R(Q(y_0)) &= -a_0y_0+(f_1(r)-a_1)Q(y_0)+\cdots+(f_{\nu-1}(r)-a_{\nu-1})Q^{\nu-1}(y_0) \\ &= r(f_1(r)y_0+f_2(r)Q(y_0)+\cdots+f_\nu(r)Q^{\nu-1}(y_0))-f(r)y_0. \end{aligned}\]
Ist daher \(r\) eine Wurzel der Gleichung \(f(r)=0\), so ist
\[R(Q(y_0)) = rR(y_0).\]
Mithin muss jedes Integral \(y\) der irreductibeln Differentialgleichung \(P(y)=0\) der Differentialgleichung
\[R(Q(y)) = rR(y)\]
genügen. Daher ist
\[R(y_2)=R(Q(Q(y_0)))=rR(Q(y_0))=r^2R(y)\text{\Sic{f044}}\]
und allgemein, wenn \(\varkappa<\nu\) ist
\[R(y_\varkappa) = r^\varkappa R(y_0).\]
Wenn nun die Variable \(x\) von einem bestimmten Punkte aus irgend einen geschlossenen Weg durchläuft, so muss sich \(y_0\) in einen Ausdruck von der Form
\[c_0y_0+c_1y_1+\cdots+c_{\nu-1}y_{\nu-1}+c_\nu y_\nu+\cdots+c_{\lambda-1}y_{\lambda-1}\]
verwandeln. Die Function \(R(y_0)\) geht auf diesem Wege in
\[(c_0+c_1r+\cdots+c_{\nu-1}r^{\nu-1})R(y_0)+c_\nu R(y_\nu)+\cdots+c_{\lambda-1}R(y_{\lambda-1})\]
über, und folglich lassen sich alle Zweige dieser Function durch
\[R(y_0), \quad R(y_\nu), \quad \ldots \quad R(y_{\lambda-1})\]
linear mit constanten Coefficienten ausdrücken. Daher befriedigt \(R(y_0)\) eine lineare Differentialgleichung höchstens \((\lambda-\nu+1)\)\textsuperscript{ter} Ordnung mit eindeutigen Coefficienten. Die Differentialgleichung \(P(y)=0\) hat demnach mit einer Differentialgleichung niedrigerer Ordnung ein Integral
\[R(y_0) = f_1(r)y_0+f_2(r)y_1+\cdots+f_\nu(r)y_{0-1}\text{\Sic{f045}}\]
gemeinsam, kann also nicht irreductibel sein.

Berlin, den 24. April 1873.

\selectlanguage{german}\frenchspacing
\UnitStart{F05}{1}{1874a. Die Determinante mehrerer Functionen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 77 (1874), pp.~245–257}
\NFolio{F05}{245}\ChapTitle{Ueber die Determinante mehrerer Functionen einer Variabeln.}
\Center{(Von Herrn \emph{G. Frobenius}.)}
\ShortRule
Zur Darstellung des allgemeinen Integrals einer completen linearen Differentialgleichung durch die Integrale der reducirten gebraucht man gewisse aus diesen Integralen und ihren Ableitungen rational gebildeten Ausdrücke, welche als Auflösungen eines Systems linearer Gleichungen die Form von Quotienten zweier Determinanten haben. Diese Ausdrücke sind, wie ich bemerkt habe, zugleich die Multiplicatoren der Differentialgleichung. Da durch diese Beobachtung die Beziehungen zwischen den Integralen und den Multiplicatoren einer linearen Differentialgleichung, welche in der letzten Zeit von den verschiedensten Seiten her die Aufmerksamkeit auf sich gelenkt haben, ein erhöhtes Interesse gewinnen, so scheint es mir der Mühe werth, dieselben kurz zusammenzustellen. Weil sie aber rein formaler Natur sind, so will ich sie auch, ohne wesentliche Benutzung analytischer Sätze aus der Theorie der linearen Differentialgleichungen, auf rein rechnendem Wege beweisen. Alsdann bilden sie eine Theorie der Determinanten, welche aus \(\lambda\) Functionen einer Veränderlichen und ihren Ableitungen bis zur \((\lambda-1)\)ten Ordnung gebildet sind, und welche an merkwürdigen Eigenschaften nicht minder reich sind, als die von \emph{Jacobi} ausführlich behandelten Functionaldeterminanten.

\Head{\SecMark{F05-s1}{§ 1}§. 1.}
Sind \(y_1\), \(y_2\), \(\cdots\) \(y_\lambda\) Functionen einer Veränderlichen \(x\), und ist \(y_\alpha^{(\beta)}\) die \(\beta\)te Ableitung von \(y_\alpha\), so nenne ich den Ausdruck
\[\sum\pm y_1y_2^{(1)}\cdots y_\lambda^{(\lambda-1)}=\begin{vmatrix} y_1 & y_2 & \cdots & y_\lambda \\ y_1^{(1)} & y_2^{(1)} & \cdots & y_\lambda^{(1)} \\ \dots & \dots & \dots & \dots \\ y_1^{(\lambda-1)} & y_2^{(\lambda-1)} & \cdots & y_\lambda^{(\lambda-1)} \end{vmatrix}\] \NFolio{F05}{246}die Determinante dieser \(\lambda\) Functionen und bezeichne ihn mit \(D(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda)\). Ist \(y\) eine Function von \(x\) und multiplicirt man die Determinante
\[\begin{vmatrix} y & 0 & 0 & \cdots & 0 \\ y^{(1)} & y & 0 & \cdots & 0 \\ y^{(2)} & 2y^{(1)} & y & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots \\ y^{\lambda(-1)} & (\lambda-1)y^{(\lambda-1)} & \frac{(\lambda-1)(\lambda-2)}{1\ldotp 2}y^{(\lambda-2)} & \cdots & y \end{vmatrix}=y^\lambda\text{\Sic{f046}\Sic{f047}\Sic{f048}}\]
mit \(D(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda)\), indem man ihre Zeilen mit den Colonnen der letzteren zusammensetzt, so gelangt man zu der Gleichung
\[D(y_1y, y_2y, \cdots y_\lambda y)=y^\lambda D(y_1, y_2, \cdots y_\lambda). \tag{1.}\]

Setzt man insbesondere \(y=\frac{1}{y_1}\), so verschwinden in der auf der linken Seite stehenden Determinante die Elemente der ersten Colonne bis auf das erste, welches gleich \(1\) wird, und daher reducirt sie sich auf die Determinante der \(\lambda-1\) Functionen
\[\frac{d}{dx}\frac{y_2}{y_1}=\frac{D(y_1, y_2)}{y_1^2}, \cdots \frac{d}{dx}\frac{y_\lambda}{y_1}=\frac{D(y_1, y_\lambda)}{y_1^2}.\]

Setzt man also
\[D(y_1, y_2)=y'_2, \cdots D(y_1, y_\lambda)=y'_\lambda,\]
so ist
\[D(y_1, y_2, \cdots y_\lambda)=\frac{1}{y_1^{\lambda-2}}D(y'_2, y'_3, \cdots y'_\lambda).\]

Aus dieser Formel ergiebt sich zunächst ein einfacher Beweis für das Theorem:

\emph{Wenn mehrere Functionen unter einander unabhängig sind, so ist ihre Determinante von Null verschieden; wenn sie aber nicht unter einander unabhängig sind, so ist ihre Determinante gleich Null.}

In diesem Satze sind, wie es in der Theorie der linearen Differentialgleichungen üblich ist, mehrere Functionen unter einander unabhängig genannt, wenn zwischen ihnen keine homogene lineare Gleichung mit constanten Coefficienten besteht. Der zweite Theil desselben ist leicht zu beweisen. Um auch den ersten Theil zu begründen, nehmen wir an, es sei für \(\lambda-1\) Functionen bewiesen, dass, wenn ihre Determinante verschwindet, zwischen ihnen eine lineare Relation besteht, und zeigen, dass dann für \NFolio{F05}{247}\(\lambda\) Functionen dasselbe gilt. Da die Richtigkeit der Behauptung für eine Function einleuchtet, so ist sie damit allgemein bewiesen.

Wenn \(y_1\) nicht identisch verschwindet, was einer linearen Relation zwischen \(y_1\), \(y_2\), \(\cdots\) \(y_\lambda\) gleichkommt, so folgt aus dem Verschwinden der Determinante \(D(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda)\), dass auch \(D(y'_2,\penalty300  y'_3,\penalty300  \cdots y'_\lambda)=0\) ist. Mithin besteht eine Gleichung von der Form
\[c_2y'_2+c_3y'_3+\cdots+c_\lambda y'_\lambda=0.\]

Durch Division mit \(y_1^2\) ergiebt sich daraus
\[c_2\frac{d}{dx}\frac{y_2}{y_1}+c_3\frac{d}{dx}\frac{y_3}{y_1}+\cdots+c_\lambda\frac{d}{dx}\frac{y_\lambda}{y_1}=0\]
und durch Integration
\[c_1y_1+c_2y_2+\cdots+c_\lambda y_\lambda=0,\]
womit die Behauptung erwiesen ist.

Aus der Formel
\[D(y_1, y_2, \cdots y_\lambda)=\frac{1}{y_1^{\lambda-2}}D(y'_2, y'_3, \cdots y'_\lambda)\]
folgt
\[\begin{gathered} D(y_1, y_2, y_3)=\frac{1}{y_1}D(y'_2, y'_3), \quad D(y_1, y_2, y_4)=\frac{1}{y_1}D(y'_2, y'_4), \cdots \\ D(y_1, y_2, y_\lambda)=\frac{1}{y_1}D(y'_2, y'_\lambda), \end{gathered}\]
ferner
\[D(y'_2, y'_3, \cdots y')=\frac{1}{{y'_2}^{\lambda-3}}D(D(y'_2, y'_3), D(y'_2, y'_4), \cdots D(y'_2, y'_\lambda)).\text{\Sic{f049}}\]

Indem man diese Formeln mit einander combinirt, gelangt man zu der Gleichung
\[D(y_1, y_2, \cdots y_\lambda)=\frac{1}{D(y_1, y_2)^{\lambda-3}}D(D(y_1, y_2, y_3), D(y_1, y_2, y_4), \cdots D(y_1, y_2, y_\lambda)).\]

Durch wiederholte Anwendung dieser Schlussweise findet man endlich den Satz:

\emph{Sind \(u_1\), \(u_2\), \(\cdots\) \(u_\mu\), \(v_1\), \(v_2\), \(\cdots\) \(v_\nu\) Functionen von \(x\) und ist}
\[w_1=D(u_1, u_2, \cdots u_\mu, v_1), w_2=D(u_1, u_2, \cdots u_\mu, v_2), \cdots w_\nu=D(u_1, u_2, \cdots u_\mu, v_\nu),\]
\emph{so ist}
\[D(u_1, u_2, \cdots u_\mu, v_1, v_2, \cdots v_\nu)=\frac{D(w_1, w_2, \ldots w_\nu)}{D(u_1, u_2, \ldots u_\mu)^{\nu-1}}. \tag{2.}\]

\NFolio{F05}{248}\Head{\SecMark{F05-s2}{§ 2}§. 2.}
Ein specieller Fall der eben entwickelten Formel ist die Gleichung
\[D(y_1, \cdots y_{\varkappa-1}, y_{\varkappa+1}, \cdots y_\lambda, y_\varkappa, y)=\frac{D(D(y_1, \ldots y_{\varkappa-1}, y_{\varkappa+1}, \ldots y_\lambda, y_\varkappa), D(y_1, \ldots y_{\varkappa-1}, y_{\varkappa+1}, \ldots y_\lambda, y))}{D(y_1, \ldots y_{\varkappa-1}, y_{\varkappa+1}, \ldots y_\lambda)},\]
welche sich auch in der Form\FA{q-F05-2-3}
\[\frac{D(y_1, \ldots y_{\varkappa-1}, y_{\varkappa+1}, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_\lambda)}\frac{D(y, y_1, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_\lambda)}=-\frac{d}{dx}\frac{D(y, y_1, \ldots y_{\varkappa-1}, y_{\varkappa+1}, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_\lambda)} \tag{3.}\]
schreiben lässt. Wir nehmen an, dass die Functionen \(y_1\), \(y_2\), \(\cdots\) \(y_\lambda\) unter einander unabhängig sind, und setzen zur Abkürzung\FA{q-F05-2-4}
\[z_\varkappa=(-1)^{\lambda+\varkappa}\frac{D(y_1, \ldots y_{\varkappa-1}, y_{\varkappa+1}, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_\lambda)}, \tag{4.}\]
\[P(y)=(-1)^\lambda\frac{D(y, y_1, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_\lambda)} \tag{5.}\]
\[P(y, z_\varkappa)=(-1)^{\varkappa-1}\frac{D(y, y_1, \ldots y_{\varkappa-1}, y_{\varkappa+1}, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_\lambda)}. \tag{6.}\]

Alsdann lautet die Gleichung \Go{de-q-F05-2-3}{(3.)}\FA{q-F05-2-7}
\[z_\varkappa P(y)=\frac{d}{dx}P(y, z_\varkappa). \tag{7.}\]

Die Determinante
\[\begin{vmatrix} y_1 & y_2 & \cdots & y_\lambda \\ y_1^{(1)} & y_2^{(1)} & \cdots & y_\lambda^{(1)} \\ \dots & \dots & \dots & \dots \\ y_1^{(\lambda-2)} & y_2^{(\lambda-2)} & \cdots & y_\lambda^{(\lambda-2)} \\ y_1^{(\varkappa)} & y_2^{(\varkappa)} & \cdots & y_\lambda^{(\varkappa)} \end{vmatrix}\]
hat, wenn \(\varkappa<\lambda-1\) ist, den Werth Null, wenn aber \(\varkappa=\lambda-1\) ist, den Werth \(D(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda)\). Indem man dieselbe nach den in der letzten Zeile stehenden Elementen entwickelt, gelangt man zu dem System der Gleichungen\FA{q-F05-2-8}
\[\left\{\begin{array}{llll} y_1z_1 & +y_2z_2 & +\cdots+y_\lambda z_\lambda & =0, \\ y_1^{(1)}z_1 & +y_2^{(1)}z_2 & +\cdots+y_\lambda^{(1)}z_\lambda & =0, \\ \dots & \dots & \dots & \dots, \\ y_1^{(\lambda-2)}z_1 & +y_2^{(\lambda-2)}z_2 & +\cdots+y_\lambda^{(\lambda-2)}z_\lambda & =0, \\ y_1^{(\lambda-1)}z_1 & +y_2^{(\lambda-1)}z_2 & +\cdots+y_\lambda^{(\lambda-1)}z_\lambda & =1. \end{array}\right. \tag{8.}\]

Setzt man
\[s_{\alpha,\beta}=y_1^{(\alpha)}z_1^{(\beta)}+y_2^{(\alpha)}z_2^{(\beta)}+\cdots+y_\lambda^\alpha z_\lambda^{(\beta)},\text{\Sic{f050}} \tag{9.}\] \NFolio{F05}{249}so kann man dieselben kürzer in der Form
\[s_{0,0} = 0,\; s_{1,0} = 0, \cdots\; s_{\lambda-2,0} = 0,\; s_{\lambda-1,0} = 1\]
darstellen. Nun ist aber
\[\begin{aligned} \frac{d\,s_{\varkappa-1,0}}{dx} &= s_{\varkappa,0} + s_{\varkappa-1,1}, \\ \frac{d^2\,s_{\varkappa-2,0}}{dx^2} &= s_{\varkappa,0} + 2 s_{\varkappa-1,1} + s_{\varkappa-2,2}, \\ \dots\quad &\quad\dots\quad\dots\quad\dots\quad\dots \\ \frac{d^\varkappa s_{0,0}}{dx^\varkappa} &= s_{\varkappa,0} + \varkappa s_{\varkappa-1,1} + \frac{\varkappa(\varkappa-1)}{1\ldotp 2} s_{\varkappa-2,2} + \cdots + s_{0,\varkappa}. \end{aligned}\]

Ist \(\varkappa < \lambda - 1\), so ergiebt sich aus diesen Gleichungen, dass allgemein \(s_{\alpha,\beta} = 0\) ist, wenn \(\alpha + \beta < \lambda - 1\) ist. Wenn \(\varkappa = \lambda - 1\) gesetzt wird, so folgt aus ihnen mit Hülfe der bekannten Identität
\[(1 - 1)^\mu = 1 - \mu + \frac{\mu(\mu-1)}{1\ldotp 2} - \cdots + (-1)^\mu = 0,\]
dass \(s_{\lambda-1,0},\penalty300  s_{\lambda-2,1},\penalty300  \cdots\) abwechselnd gleich \(+1\) und \(-1\) sind. Ist endlich \(\varkappa = \lambda\), so schliesst man auf dieselbe Weise, dass \(s_{\lambda,0} = -s_{\lambda-1,1} = +s_{\lambda-2,2} = \cdots = (-1)^\lambda s_{0,\lambda}\) ist. Es gilt also der Satz:

\emph{Der Ausdruck}\FA{q-F05-2-9b}
\[s_{\alpha,\beta} = y_1^{(\alpha)} z_1^{(\beta)} + y_2^{(\alpha)} z_2^{(\beta)} + \cdots + y_\lambda^{(\alpha)} z_\lambda^{(\beta)} \tag{9.}\]
\emph{ist, wenn \(\alpha + \beta < \lambda - 1\) ist, gleich Null, und wenn \(\alpha + \beta = \lambda - 1\) ist, gleich \((-1)^\beta\).}

Unter den soeben entwickelten Relationen befinden sich die Gleichungen\FA{q-F05-2-10}
\[\left\{\begin{array}{lllllll} z_1 & y_1 + & z_2 & y_2 + & \cdots + & z_\lambda & y_\lambda = 0, \\ z_1^{(1)} & y_1 + & z_2^{(1)} & y_2 + & \cdots + & z_\lambda^{(1)} & y_\lambda = 0, \\ \dots & & \dots & & \cdots & \dots & \dots, \\ z_1^{(\lambda-2)} & y_1 + & z_2^{(\lambda-2)} & y_2 + & \cdots + & z_\lambda^{(\lambda-2)} & y_\lambda = 0, \\ z_1^{(\lambda-1)} & y_1 + & z_2^{(\lambda-1)} & y_2 + & \cdots + & z_\lambda^{(\lambda-1)} & y_\lambda = (-1)^{\lambda-1}. \end{array}\right. \tag{10.}\]

Wäre \(D(z_1,\penalty300  z_2,\penalty300  \cdots z_\lambda) = 0\), so würde aus den Gleichungen \(s_{0,0} = 0\), \(s_{0,1} = 0,\penalty300  \cdots s_{0,\lambda-2} = 0\) folgen, dass auch \(s_{0,\lambda-1}\) verschwände, während dieser Ausdruck doch den Werth \((-1)^{\lambda-1}\) hat. Daher sind die Functionen \(z_1,\penalty300  z_2,\penalty300  \cdots z_\lambda\) unter einander unabhängig. Vergleicht man die Gleichungen \Go{de-q-F05-2-8}{(8.)} mit den Gleichungen \Go{de-q-F05-2-10}{(10.)}, so erkennt man, dass die Beziehung zwischen den Functionen \(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda\) und \(z_1,\penalty300  z_2,\penalty300  \cdots z_\lambda\) eine reciproke ist, abgesehen vom \NFolio{F05}{250}Vorzeichen bei geradem \(\lambda\). Aus jeder Relation zwischen diesen beiden Systemen von Functionen kann man daher eine neue herleiten, indem man
\[\text{mit}\quad \begin{array}{llll} y_1, \cdots & y_\lambda, & z_1, \cdots & z_\lambda \\ (-1)^{\lambda-1} z_1, \cdots & (-1)^{\lambda-1} z_\lambda & y_1, \cdots & y_\lambda \end{array}\]
vertauscht. Auf diese Weise ergiebt sich z. B. aus der Gleichung \Go{de-q-F05-2-4}{(4.)}\FA{q-F05-2-11}
\[y_\varkappa = (-1)^{\varkappa-1} \frac{D(z_1, z_2, \ldots z_{\varkappa-1}, z_{\varkappa+1}, \ldots z_\lambda)}{D(z_1, z_2, \ldots z_\lambda)}. \tag{11.}\]
In Folge dessen nennen wir \(z_1,\penalty300  z_2,\penalty300  \cdots z_\lambda\) die den Functionen \(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda\) \emph{adjungirten} Functionen \Fn{Ich hatte ursprünglich den Ausdruck „reciproke Functionen“ gebraucht, habe ihn aber mit dem Ausdruck „adjungirte Functionen“ vertauscht, nachdem die Arbeit des Herrn \emph{Fuchs} (dieses Journ. Bd. 76) zu meiner Kenntniss gekommen war.}.

\Head{\SecMark{F05-s3}{§ 3}§. 3.}
Wenn man durch zeilenweise Zusammensetzung das Product der beiden Determinanten
\[
\]
bildet, deren eine gleich \(D(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda)\), und deren andere gleich \(D(z_{\varkappa+1},\penalty300  z_{\varkappa+2},\penalty300  \cdots z_\lambda)\) ist, so erhält man
\[%
.\]

Da in dieser Determinante alle Elemente verschwinden, welche die ersten \(\varkappa\) Zeilen mit den letzten \(\lambda - \varkappa\) Colonnen gemeinsam haben, so reducirt sie sich auf das Product der beiden Determinanten
\[%
.\]

\NFolio{F05}{251}Die erste ist gleich \(D(y_1,\penalty300  y_2,\penalty300  \cdots y_\varkappa)\). In der andern verschwinden alle Elemente auf der linken Seite der Diagonale, die von rechts oben nach links unten führt. Daher ist in ihrer Entwicklung das einzige nicht verschwindende Glied
\[(-1)^{\frac{1}{2}(\lambda-\varkappa)(\lambda-\varkappa-1)} s_{\lambda-1,0}\, s_{\lambda-2,1} \cdots s_{\varkappa,\lambda-\varkappa-1} = 1.\]
Wir gelangen so zu der Gleichung
\[D(y_1, y_2, \cdots y_\lambda)\, D(z_{\varkappa+1}, z_{\varkappa+2}, \cdots z_\lambda) = D(y_1, y_2, \cdots y_\varkappa).\]
Setzt man \(\varkappa = 0\), so lautet dieselbe\FA{q-F05-3-12}
\[D(y_1, y_2, \cdots y_\lambda)\, D(z_1, z_2, \cdots z_\lambda) = 1. \tag{12.}\]

Daraus geht wieder hervor, dass, wenn \(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda\) unter einander unabhängig sind, auch zwischen \(z_1,\penalty300  z_2,\penalty300  \cdots z_\lambda\) keine lineare Relation bestehen kann. Als Resultat dieser Entwicklung können wir die Sätze aussprechen:

\emph{Das Product aus der Determinante mehrerer Functionen und der Determinante der ihnen adjungirten Functionen ist gleich 1.}

\emph{Bedeutet \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \varrho,\penalty300  \sigma,\penalty300  \tau,\penalty300  \cdots\) eine Permutation der Zahlen \(1,\penalty300  2,\penalty300  \cdots \lambda\), so ist}
\[D(y_\alpha, y_\beta, y_\gamma, \cdots) = \varepsilon\, D(z_\varrho, z_\sigma, z_\tau, \cdots)\, D(y_1, y_2, \cdots y_\lambda) \tag{13.}\]
\emph{und}
\[D(z_\alpha, z_\beta, z_\gamma, \cdots) = \varepsilon\, D(y_\varrho, y_\sigma, y_\tau, \cdots)\, D(z_1, z_2, \cdots z_\lambda), \tag{14.}\]
\emph{wo \(\varepsilon = +1\) oder \(-1\) ist, je nachdem die Permutation zur ersten oder zweiten Klasse gehört.}

Aus diesem Satze ergiebt sich ein einfacher Beweis für die Formel \Go{de-q-F05-3-2}{(2.)}. Sind nämlich die den Functionen
\[u_1, u_2, \cdots u_\mu, v_1, v_2, \cdots v_\nu\]
adjungirten Functionen
\[u_1', u_2', \cdots u_\mu', v_1', v_2', \cdots v_\nu',\]
und setzt man
\[w_\varkappa = D(u_1, u_2, \cdots u_\mu, v_\varkappa),\]
so ist auch
\[w_\varkappa = (-1)^{\varkappa-1} D(v_1', v_2' \cdots v_{\varkappa-1}', v_{\varkappa+1}', \cdots v_\nu')\, D(u_1, u_2, \cdots u_\mu, v_1, v_2, \cdots v_\nu).\]

Sind ferner die den Functionen \(v_1',\penalty300  v_2',\penalty300  \cdots v_\nu'\) adjungirten Functionen \(v_1'',\penalty300  v_2'',\penalty300  \cdots v_\nu''\), so ist
\[\begin{gathered} v_\varkappa'' = (-1)^{\nu+\varkappa} \frac{D(v_1', v_2', \ldots v_{\varkappa-1}', v_{\varkappa+1}', \ldots v_\nu')}{D(v_1', v_2', \ldots v_\nu')} \\ = \frac{(-1)^{\nu-1} w_\varkappa}{D(v_1', v_2', \ldots v_\nu')\, D(u_1, u_2, \ldots u_\mu, v_1, v_2, \ldots v_\nu)} = \frac{(-1)^{\nu-1} w_\varkappa}{D(u_1, u_2, \ldots u_\mu)}. \end{gathered}\] \NFolio{F05}{252}Daher ist
\[\begin{gathered} \frac{D(u_1, u_2, \ldots u_\mu, v_1, v_2, \ldots v_\nu)}{D(u_1, u_2, \ldots u_\mu)} = \frac{1}{D(v_1', v_2', \ldots v_\nu')} = D(v_1'', v_2'', \cdots v_\nu'') \\ = \frac{D(w_1, w_2, \ldots w_\nu)}{(D(u_1, u_2, \ldots u_\mu))^\nu}, \end{gathered}\]
oder\FA{q-F05-3-2}
\[D(u_1, u_2, \cdots u_\mu, v_1, v_2, \cdots v_\nu) = \frac{D(w_1, w_2, \ldots w_\nu)}{(D(u_1, u_2, \ldots u_\mu))^{\nu-1}}. \tag{2.}\]

\Head{\SecMark{F05-s4}{§ 4}§. 4.}
Bisher haben wir nur von den Grössen \(z_\varkappa\) gehandelt. Jetzt wenden wir uns zur Betrachtung der Ausdrücke
\[P(y, z_\varkappa) = (-1)^{\varkappa-1} \frac{D(y, y_1, \ldots y_{\varkappa-1}, y_{\varkappa+1}, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_\lambda)}. \tag{6.}\]
Die Determinante
\[\begin{vmatrix} y & y_1 & \cdots & y_\lambda \\ y^{(1)} & y_1^{(1)} & \cdots & y_\lambda^{(1)} \\ \dots & \dots & \dots & \dots \\ y^{(\lambda-1)} & y_1^{(\lambda-1)} & \cdots & y_\lambda^{(\lambda-1)} \\ y^{(\varkappa)} & y_1^{(\varkappa)} & \cdots & y_\lambda^{(\varkappa)} \end{vmatrix}\]
verschwindet identisch, wenn \(\varkappa < \lambda\) ist. Entwickelt man sie nach den in der letzten Zeile stehenden Elementen, so gelangt man zu der Gleichung
\[y^{(\varkappa)} D(y_1, y_2, \cdots y_\lambda) - y_1^{(\varkappa)} D(y, y_2, \cdots y_\lambda) + \cdots + (-1)^\lambda y_\lambda^{(\varkappa)} D(y, y_1, \cdots y_{\lambda-1}) = 0.\]
Daraus ergiebt sich durch Division mit \(D(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda)\)\FA{q-F05-4-15}
\[y^{(\varkappa)} = y_1^{(\varkappa)} P(y, z_1) + y_2^{(\varkappa)} P(y, z_2) + \cdots + y_\lambda^{(\varkappa)} P(y, z_\lambda) \qquad (\varkappa < \lambda). \tag{15.}\]

Wir stellen uns nun die Aufgabe, eine Function \(P(y, z)\) zu bilden, welche sowohl in Bezug auf \(y\), als auch in Bezug auf \(z\) ein homogener linearer Differentialausdruck \((\lambda-1)\)ter Ordnung ist und für \(z = z_\varkappa\) den Werth \(P(y, z_\varkappa)\) annimmt. Setzt man
\[P(y, z) = Yz + Y_1 z^{(1)} + \cdots + Y_{\lambda-1} z^{(\lambda-1)},\]
wo \(Y,\penalty300  Y_1,\penalty300  \cdots Y_{\lambda-1}\) homogene lineare Differentialausdrücke \((\lambda-1)\)ter Ordnung von \(y\) bedeuten, so hat man zur Bestimmung dieser \(\lambda\) unbekannten Coefficienten die \(\lambda\) linearen Gleichungen
\[P(y, z_\varkappa) = Y z_\varkappa + Y_1 z_\varkappa^{(1)} + \cdots + Y_{\lambda-1} z_\varkappa^{(\lambda-1)},\]
deren Determinante \(D(z_1,\penalty300  z_2,\penalty300  \cdots z_\lambda)\) von Null verschieden ist. Daher ist die Function \(P(y, z)\) durch die Bedingungen, denen sie genügen soll, vollständig bestimmt. Um sie bequem zu ermitteln, schlagen wir den Weg ein, \NFolio{F05}{253}auf dem man die \emph{Lagrange}sche Interpolationsformel herzuleiten pflegt. Wir bilden zuerst einen homogenen bilinearen Differentialausdruck, der für \(z = z_1,\penalty300  \cdots z_{\varkappa-1},\penalty300  z_{\varkappa+1},\penalty300  \cdots z_\lambda\) verschwindet und für \(z = z_\varkappa\) den Werth \(P(y, z_\varkappa)\) hat. Ein solcher ist
\[D(y, y_1, \cdots y_{\varkappa-1}, y_{\varkappa+1}, \cdots y_\lambda)\, D(z, z_1, \cdots z_{\varkappa-1}, z_{\varkappa+1}, \cdots z_\lambda).\]
Indem wir dann die sämmtlichen so gebildeten Ausdrücke zusammenzählen, erhalten wir
\[\begin{gathered} P(y, z) = D(y, y_2, y_3, \cdots y_\lambda)\, D(z, z_2, z_3, \cdots z_\lambda) \\ + D(y, y_1, y_3, \cdots y_\lambda)\, D(z, z_1, z_3, \cdots z_\lambda) + \cdots + D(y, y_1, y_2, \cdots y_{\lambda-1})\, D(z, z_1, z_2, \cdots z_{\lambda-1}). \end{gathered} \tag{16.}\]
Daraus folgt\FA{q-F05-4-17}
\[P(y_\varkappa, z) = (-1)^{\varkappa-1} \frac{D(z, z_1, \ldots z_{\varkappa-1}, z_{\varkappa+1}, \ldots z_\lambda)}{D(z_1, z_2, \ldots z_\lambda)}. \tag{17.}\]

Für diese Ausdrücke gelten die den Relationen \Go{de-q-F05-4-15}{(15.)} analogen Gleichungen
\[z^{(\varkappa)} = z_1^{(\varkappa)} P(y_1, z) + z_2^{(\varkappa)} P(y_2, z) + \cdots + z^{(\varkappa)} P(y_\lambda, z) \qquad (\varkappa < \lambda).\text{\Sic{f051}} \tag{18.}\]

Aus der Gleichung \Go{de-q-F05-2-3}{(3.)} ergiebt sich
\[\frac{D(z_1 \ldots z_{\varkappa-1}, z_{\varkappa+1}, \ldots z_\lambda)}{D(z_1, z_2, \ldots z_\lambda)} \cdot \frac{D(z, z_1, \ldots z_\lambda)}{D(z_1, z_2 \ldots z_\lambda)} = -\frac{d}{dz} \frac{D(z, z_1 \ldots z_{\varkappa-1}, z_{\varkappa+1}, \ldots z_\lambda)}{D(z_1, z_2, \ldots z_\lambda)}.\text{\Sic{f052}}\]

Daher folgt aus den Gleichungen \Go{de-q-F05-2-11}{(11.)} und \Go{de-q-F05-4-17}{(17.)} wenn man noch
\[P'(z) = (-1)^\lambda \frac{D(z, z_1, \ldots z_\lambda)}{D(z_1, z_2, \ldots z_\lambda)} \tag{19.}\]
setzt,\FA{q-F05-4-20}
\[y_\varkappa P'(z) = (-1)^{\lambda-1} \frac{d}{dx} P(y_\varkappa, z). \tag{20.}\]

\Head{\SecMark{F05-s5}{§ 5}§. 5.}
Die Ausdrücke \(P(y)\) und \(P'(z)\) sind als Determinantenquotienten definirt, und die Function \(P(y, z)\) ist als eine Summe von Determinantenproducten dargestellt. Wir wollen jetzt alle diese Ausdrücke auf die Form von Determinanten bringen.

In Folge der Gleichung \Go{de-q-F05-3-12}{(12.)} ist
\[P(y) = (-1)^\lambda \frac{D(y, y_1, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_\lambda)} = (-1)^\lambda D(y, y_1, \cdots y_\lambda)\, D(z_1, z_2, \cdots z_\lambda)\]
oder gleich
\[(-1)^\lambda
. \tag{22.}\]

Die Gleichung \Go{de-q-F05-4-15}{(15.)} geht, wenn man, wie oben,
\[-P(y, z) + Yz + Y_1 z^{(1)} + \cdots + Y_{\lambda-1} z^{(\lambda-1)} = 0\]
setzt, in
\[-y^{(\varkappa)} + Y s_{\varkappa,0} + Y_1 s_{\varkappa,1} + \cdots + Y_{\lambda-1} s_{\varkappa,\lambda-1}\text{\Sic{f053}}\]
über. Indem man aus diesen \(\lambda + 1\) homogenen linearen Gleichungen die \(\lambda + 1\) Grössen
\[-1, Y, Y_1, \cdots Y_{\lambda-1}\]
eliminirt, findet man die Gleichung
\[%
 = 0.\]

Auf der linken Seite ist der Coefficient von \(P(y, z)\) die Determinante \(\sum \pm s_{0,0}\, s_{1,1} \cdots s_{\lambda-1,\lambda-1}\). In derselben verschwinden alle Elemente oberhalb der Diagonale, welche von rechts oben nach links unten führt. Daher reducirt sie sich auf das Glied
\[(-1)^{\frac{1}{2}\lambda(\lambda-1)} s_{0,\lambda-1}\, s_{1,\lambda-2} \cdots s_{\lambda-1,0} = 1.\]

Mithin ist\FA{q-F05-5-23}
\[P(y, z) = - %
. \tag{23.}\]

Die Gleichungen \Go{de-q-F05-2-7}{(7.)} und \Go{de-q-F05-4-20}{(20.)} geben den Werth der Ableitung von \(P(y, z)\) an, wenn entweder \(y\) einen der Werthe \(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda\) oder \(z\) einen \NFolio{F05}{255}der Werthe \(z_1,\penalty300  z_2,\penalty300  \cdots z_\lambda\) hat. Allgemein lässt sich diese Ableitung folgendermaassen berechnen:

In der Gleichung \Go{de-q-F05-5-23}{(23.)}, welche nach \(x\) differentiirt werden soll, denke man sich für \(s_{\alpha,\beta}\) seinen Werth aus Formel \Go{de-q-F05-2-9b}{(9.)} eingesetzt. Alsdann möge die Ableitung der Determinante auf der rechten Seite der Gleichung \Go{de-q-F05-5-23}{(23.)} wenn \(z,\penalty300  z_1,\penalty300  \cdots z_\lambda\) als constant betrachtet werden, den Werth \(P_1\), wenn aber \(y,\penalty300  y_1,\penalty300  \cdots y_\lambda\) als constant betrachtet werden, den Werth \(P_2\) haben. Nach einem bekannten Satze der Differentialrechnung ist unter diesen Voraussetzungen
\[\frac{d}{dx} P(y, z) = P_1 + P_2.\]

In dieser Gleichung ist
\[P_1 = - \begin{vmatrix} 0 & z & \cdots & z^{(\lambda-2)} & z^{(\lambda-1)} \\ y & s_{0,0} & \cdots & s_{0,\lambda-2} & s_{0,\lambda-1} \\ \dots & \dots & \dots & \dots & \dots \\ y^{(\lambda-2)} & s_{\lambda-2,0} & \cdots & s_{\lambda-2,\lambda-2} & s_{\lambda-2,\lambda-1} \\ y^{(\lambda)} & s_{\lambda,0} & \cdots & s_{\lambda,\lambda-2} & s_{\lambda,\lambda-1} \end{vmatrix}, P_2 = - \begin{vmatrix} 0 & z & \cdots & z^{(\lambda-2)} & z^{(\lambda)} \\ y & s_{0,0} & \cdots & s_{0,\lambda-2} & s_{0,\lambda} \\ \dots & \dots & \dots & \dots & \dots \\ y^{(\lambda-2)} & s_{\lambda-2,0} & \cdots & s_{\lambda-2,\lambda-2} & s_{\lambda-2,\lambda} \\ y^{(\lambda-1)} & s_{\lambda-1,0} & \cdots & s_{\lambda-1,\lambda-2} & s_{\lambda-1,\lambda} \end{vmatrix}.\]

Die Determinante
\[(-1)^\lambda \begin{vmatrix} z & 0 & z & \cdots & z^{(\lambda-1)} \\ s_{0,0} & y & s_{0,0} & \cdots & s_{0,\lambda-1} \\ \dots & \dots & \dots & \dots & \dots \\ s_{\lambda,0} & y^{(\lambda)} & s_{\lambda,0} & \cdots & s_{\lambda,\lambda-1} \end{vmatrix}\]
verschwindet identisch, weil die Elemente der ersten Colonne mit denen der dritten übereinstimmen. Entwickelt man sie nach den in der ersten Colonne stehenden Elementen, von denen nur drei von Null verschieden sind, so erhält man
\[z\, P(y) - s_{\lambda-1,0}\, P_1 + s_{\lambda,0}\, P(y, z) = 0.\]

Auf ähnliche Weise gelangt man zu der Gleichung
\[y\, P(z) - s_{0,\lambda-1}\, P_2 + s_{0,\lambda}\, P(y, z) = 0.\text{\Sic{f054}}\]
Nun ist aber
\[s_{\lambda-1,0} = 1,\; s_{0,\lambda-1} = (-1)^{\lambda-1},\; s_{0,\lambda} = (-1)^\lambda s_{\lambda,0}.\]

Mithin ergiebt sich aus den vorigen Gleichungen
\[\frac{d}{dx} P(y, z) = z\, P(y) - (-1)^\lambda y\, P'(z). \tag{24.}\]

\NFolio{F05}{256}\Head{\SecMark{F05-s6}{§ 6}§. 6.}
Von den entwickelten Relationen wollen wir einige Anwendungen auf die Theorie der linearen Differentialgleichungen machen. Aus den Gleichungen \Go{de-q-F05-2-7}{(7.)} und \Go{de-q-F05-2-11}{(11.)} ergiebt sich unmittelbar der Satz:

\emph{Von zwei Systemen adjungirter Functionen enthält jedes die Multiplicatoren der linearen Differentialgleichung, deren Integrale die Functionen des andern sind, und in welcher der Coefficient der höchsten Ableitung gleich eins ist.}

Ist daher
\[P(y) = \frac{d^\lambda y}{dx^\lambda} + p_1 \frac{d^{\lambda-1} y}{dx^{\lambda-1}} + \cdots + p_\lambda y, \tag{25.}\]
so ist
\[P'(z) = \frac{d^\lambda z}{dx^\lambda} - \frac{d^{\lambda-1}(p_1 z)}{dx^{\lambda-1}} + \cdots + (-1)^\lambda p_\lambda z \tag{26.}\]
und
\[\begin{gathered} P(y, z) = z \frac{d^{\lambda-1} y}{dx^{\lambda-1}} + \left(p_1 z - \frac{dz}{dx}\right) \frac{d^{\lambda-2} y}{dx^{\lambda-2}} + \left(p_2 z - \frac{d(p_1 z)}{dx} + \frac{d^2 z}{dx^2}\right) \frac{d^{\lambda-3} y}{dx^{\lambda-3}} \\ + \cdots + \left(p_{\lambda-1} z - \frac{d(p_{\lambda-2} z)}{dx} + \cdots + (-1)^{\lambda-1} \frac{d^{\lambda-1} z}{dx^{\lambda-1}}\right) y. \end{gathered} \tag{27.}\]

Ist \(p\) eine gegebene Function von \(x\), und ist \(y\) ein Integral der completen linearen Differentialgleichung
\[P(y) = p,\]
so folgt aus den Gleichungen \Go{de-q-F05-2-7}{(7.)} und \Go{de-q-F05-4-15}{(15.)}
\[y^{(\varkappa)} = y_1^{(\varkappa)} \int z_1\, p\, dx + y_2^{(\varkappa)} \int z_2\, p\, dx + \cdots + y_\lambda^{(\varkappa)} \int z_\lambda\, p\, dx.\]

Daraus ergiebt sich der Satz:

\emph{Sind \(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda\) von einander unabhängige Integrale der homogenen linearen Differentialgleichung \(\lambda\)ter Ordnung \(P(y) = 0\), in welcher der Coefficient der höchsten Ableitung gleich 1 ist, und sind \(z_1,\penalty300  z_2,\penalty300  \cdots z_\lambda\) die ihnen adjungirten Functionen, so ist}
\[y = y_1 \int z_1\, p\, dx + y_2 \int z_2\, p\, dx + \cdots + y_\lambda \int z_\lambda\, p\, dx\]
\emph{das allgemeine Integral der vollständigen linearen Differentialgleichung \(P(y) = p\).}

Die Formel \Go{de-q-F05-2-3}{(3.)} lautet für \(\varkappa = \lambda\)
\[\frac{D(y, y_1, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_\lambda)} = - \frac{D(y_1, y_2, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_{\lambda-1})} \frac{d}{dx} \frac{D(y, y_1, \ldots y_{\lambda-1})}{D(y_1, y_2, \ldots y_\lambda)}.\]

\NFolio{F05}{257}Setzt man zur Abkürzung
\[D_\varkappa = D(y_1, y_2, \cdots y_\varkappa),\; D_0 = 1,\]
so gelangt man durch wiederholte Anwendung dieser Formel zu der Gleichung\FA{q-F05-6-28}
\[P(y) = \frac{D_\lambda}{D_{\lambda-1}} \frac{d}{dx} \frac{D_{\lambda-1}^2}{D_\lambda D_{\lambda-2}} \frac{d}{dx} \cdots \frac{d}{dx} \frac{D_1^2}{D_2 D_0} \frac{d}{dx} \frac{y}{D_1}. \tag{28.}\]

Für \(\varkappa = 1\) ergiebt sich aus der Formel (2.)\Sic{f055}
\[\frac{D(z, z_1, \ldots z_\lambda)}{D(z_1, z_2, \ldots z_\lambda)} = - \frac{D(z_1, z_2, \ldots z_\lambda)}{D(z_2, z_3, \ldots z_\lambda)} \frac{d}{dx} \frac{D(z, z_2, \ldots z_\lambda)}{D(z_1, z_2, \ldots z_\lambda)}.\]

Bedenkt man, dass
\[D(z_{\varkappa+1}, z_{\varkappa+2}, \cdots z_\lambda) = \frac{D_\varkappa}{D_\lambda}\]
ist, so findet man durch wiederholte Anwendung dieser Formel die Gleichung\FA{q-F05-6-29}
\[P'(z) = \frac{1}{D_1} \frac{d}{dx} \frac{D_1^2}{D_2 D_0} \frac{d}{dx} \cdots \frac{d}{dx} \frac{D_{\lambda-1}^2}{D_\lambda D_{\lambda-2}} \frac{d}{dx} \frac{D_\lambda z}{D_{\lambda-1}}. \tag{29.}\]

Den in den Gleichungen \Go{de-q-F05-6-28}{(28.)} und \Go{de-q-F05-6-29}{(29.)} enthaltenen Satz kann man so aussprechen:

\emph{Die Multiplicatoren der linearen Differentialgleichung}
\[v_\lambda \frac{d}{dx} v_{\lambda-1} \frac{d}{dx} \cdots \frac{d}{dx} v_1 \frac{d}{dx} v_0\, y = 0\]
\emph{genügen der linearen Differentialgleichung}
\[v_0 \frac{d}{dx} v_1 \frac{d}{dx} \cdots \frac{d}{dx} v_{\lambda-1} \frac{d}{dx} v_\lambda\, z = 0.\]

Berlin, im Juni 1873.

\selectlanguage{german}\frenchspacing
\UnitStart{F06}{1}{1874b. Vertauschung von Argument und Parameter}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 78 (1874), pp.~93–96}
\NFolio{F06}{93}\ChapTitle{Ueber die Vertauschung von Argument und Parameter in den Integralen der linearen Differentialgleichungen \Fn{Diese Abhandlung erschien zuerst als Gelegenheitsschrift am 31. Oct. 1873 zur Feier des fünfzigjährigen Jubiläums des Herrn Director \emph{Bonnell}.}.}
\Center{(Von Herrn \emph{G. Frobenius}.)}
\ShortRule
Der Satz über die Vertauschung von Argument und Parameter in den mit Logarithmen behafteten Integralen der algebraischen Functionen ist bereits von \emph{Abel} (Oeuvres complètes, tom. II., pag. 58) auf die Integrale von Functionen ausgedehnt worden, welche homogene lineare Differentialgleichungen mit rationalen Functionen als Coefficienten befriedigen. \emph{Jacobi} (dieses Journal, Bd. 32, S. 189) hat dem Resultate eine elegantere Form gegeben, und in der neuesten Zeit hat Herr \emph{Fuchs} (dieses Journal, Bd. 76, S. 177) an dasselbe neue Untersuchungen angeknüpft. Beim Studium der \emph{Jacobi}schen Arbeit machte ich die Bemerkung, dass die in seiner etwas complicirten Formel auftretenden Ausdrücke eine sehr einfache Bedeutung haben, dass sie nämlich die bekannten Darstellungen der Integrale gewisser completer linearer Differentialgleichungen durch die Integrale der reducirten sind. Ich will hier jenen Satz in der Form, auf die ich ihn gebracht habe, kurz herleiten, ohne auf die Entwickelungen, mittelst deren es mir gelungen ist, in den Sinn der \emph{Jacobi}schen Formel einzudringen, näher einzugehen, und ohne die in seiner Abhandlung theils bewiesenen, theils vorausgesetzten Relationen zu benutzen.

Wenn man die beiden gewöhnlichen linearen Differentialgleichungen\FA{q-F06-0-1}
\[P_x(y) = p_0(x) y + p_1(x) \frac{dy}{dx} + \cdots + p_\lambda(x) \frac{d^\lambda y}{dx^\lambda} \qquad \text{und} \tag{1.}\]
\[P'_{x'}(z) = q_0(x') z + q_1(x') \frac{dz}{dx'} + \cdots + q_\lambda(x') \frac{d^\lambda z}{dx'^\lambda} \tag{2.}\]
vollständig integriren kann, so kann man auch das allgemeine Integral der partiellen Differentialgleichung\FA{q-F06-0-3}
\[P_x P'_{x'}(w) = 0 \tag{3.}\]
angeben. Bilden nämlich \(y_1,\penalty300  y_2,\penalty300  \ldots y_\lambda\) ein vollständiges System von einander unabhängiger Integrale der Differentialgleichung \Go{de-q-F06-0-1}{(1.)}, und sind \(f'_1,\penalty300  f'_2,\penalty300  \ldots f'_\lambda\) willkürliche Functionen von \(x'\), so ist \(f'_1 y_1 + f'_2 y_2 + \cdots + f'_\lambda y_\lambda\) ihr allgemeines Integral, und daher genügt \(w\) der Differentialgleichung\FA{q-F06-0-4}
\[P_{x'}(w) = f'_1 y_1 + f'_2 y_2 + \cdots + f'_\lambda y_\lambda.\text{\Sic{f056}} \tag{4.}\]

\NFolio{F06}{94}Ist \(\zeta'_\varkappa\) eine Function von \(x'\) allein, welche die Differentialgleichung \(P'_{x'}(z) = f'_\varkappa\) befriedigt, also, ebenso wie \(f'_\varkappa\), eine willkürliche Function von \(x'\), so ist \(\zeta'_1 y_1 + \zeta'_2 y_2 + \cdots + \zeta'_\lambda y_\lambda\) ein particuläres Integral der Differentialgleichung \Go{de-q-F06-0-4}{(4.)}, da wir annehmen können, dass \(y_1,\penalty300  y_2,\penalty300  \ldots y_\lambda\) die Variable \(x'\) nicht enthalten. Wenn also \(z'_1,\penalty300  z'_2,\penalty300  \ldots z'_\lambda\) von einander unabhängige Integrale der Differentialgleichung \(P'_{x'}(z) = 0\) und \(\eta_1,\penalty300  \eta_2,\penalty300  \ldots \eta_\lambda\) willkürliche Functionen von \(x\) sind, so ist
\[w = \zeta'_1 y_1 + \cdots + \zeta'_\lambda y_\lambda + \eta_1 z'_1 + \cdots + \eta_\lambda z'_\lambda \tag{5.}\]
das allgemeine \(2\lambda\) willkürliche Functionen enthaltende Integral von \Go{de-q-F06-0-4}{(4.)} und folglich auch von der partiellen Differentialgleichung \Go{de-q-F06-0-3}{(3.)}.

Wenn \(p_0(x),\penalty300  p_1(x),\penalty300  \ldots p_\lambda(x)\) ganze Functionen von \(x\) sind, so kann man
\[P_x\left(\frac{1}{x - x'}\right),\]
falls dem absoluten Betrage nach \(x' < x\) ist, in eine nach ganzen positiven Potenzen von \(x'\) fortschreitende Reihe entwickeln, die positive Potenzen von \(x\) nur in endlicher, negative aber in unendlicher Anzahl enthält. Ist
\[\sum C_{\alpha\beta} x^\alpha x'^\beta\]
das Aggregat der Glieder mit positiven Exponenten, so kommt \(C_{\alpha\beta}\) in dem Gliede
\[P_x\left(\frac{x'^\beta}{x^{\beta+1}}\right)\]
vor und ist gleich dem Coefficienten von \(x^\alpha\) in
\[P_x\left(\frac{1}{x^{\beta+1}}\right).\]
Beschreibt also \(\xi\) einen den Nullpunkt der Constructionsebene im positiven Sinne einfach umwindenden Kreis, so ist
\[C_{\alpha\beta} = \frac{1}{2\pi i} \int P_\xi\left(\frac{1}{\xi^{\beta+1}}\right) \frac{d\xi}{\xi^{\alpha+1}}. \tag{6.}\]

Das Aggregat der Potenzen von \(x\) mit negativen Exponenten ist der Coefficient von \(\xi^{-1}\) in der Entwickelung des Ausdrucks
\[\frac{1}{x - \xi} P_\xi\left(\frac{1}{\xi - x}\right)\text{\Sic{f057}}\]
nach Potenzen von \(\xi\), falls dem absoluten Werthe nach \(x > \xi > x'\) angenommen wird. Jenes Aggregat ist also gleich
\[\frac{1}{2\pi i} \int \frac{1}{x - \xi} P_\xi\left(\frac{1}{\xi - x'}\right) d\xi.\]

Der Werth dieses Integrals lässt sich leicht ermitteln. Es ist nämlich eine Summe von \(\lambda + 1\) Gliedern von der Form
\[\frac{1}{2\pi i} \int \frac{p_\varkappa(\xi)}{x - \xi} \frac{d^\varkappa}{d\xi^\varkappa} \left(\frac{1}{\xi - x'}\right) d\xi = \frac{(-1)^\varkappa}{2\pi i} \int \frac{p_\varkappa(\xi)}{x - \xi} \frac{d^\varkappa}{dx'^\varkappa} \left(\frac{1}{\xi - x'}\right) d\xi.\]

\NFolio{F06}{95}Nun ist aber, da \(x\) ausserhalb und \(x'\) innerhalb des von \(\xi\) beschriebenen Kreises liegt,
\[\frac{p_\varkappa(x')}{x - x'} = \frac{1}{2\pi i} \int \frac{p_\varkappa(\xi)}{x - \xi} \frac{d\xi}{\xi - x'}\]
und daher
\[\frac{d^\varkappa}{dx'^\varkappa} \left(\frac{p_\varkappa(x')}{x - x'}\right) = \frac{1}{2\pi i} \int \frac{p_\varkappa(\xi)}{x - \xi} \frac{d^\varkappa}{dx'^\varkappa} \left(\frac{1}{\xi - x'}\right) d\xi.\]

Setzt man also
\[P'_{x'}(z) = -p_0(x') z + \frac{d(p_1(x') z)}{dx'} - \cdots + (-1)^{\lambda-1} \frac{d^\lambda(p_\lambda(x') z)}{dx'^\lambda}, \tag{7.}\]
so ist das zu berechnende Integral gleich
\[P'_{x'}\left(\frac{1}{x' - x}\right).\]

Wir gelangen so zu der von \emph{Jacobi} gefundenen Formel\FA{q-F06-0-8}
\[P_x\left(\frac{1}{x - x'}\right) - P'_{x'}\left(\frac{1}{x' - x}\right) = \sum C_{\alpha\beta} x^\alpha x'^\beta. \tag{8.}\]

Wenn man bei der Entwickelung der linken Seite dieser Gleichung \(x' > x\) annimmt, so erhält man für \(C_{\alpha\beta}\) noch die Bestimmung
\[C_{\alpha\beta} = \frac{1}{2\pi i} \int P'_\xi\left(\frac{1}{\xi^{\alpha+1}}\right) \frac{d\xi}{\xi^{\beta+1}}.\text{\Sic{f058}} \tag{9.}\]

Wir nehmen jetzt an, dass die Functionen
\[F(x, x') \quad\text{und}\quad F'(x', x)\]
den vollständigen linearen Differentialgleichungen
\[P_x(y) = \frac{1}{x - x'} \quad\text{und}\quad P'_{x'}(z) = \frac{1}{x' - x}\]
genügen. Dann ist
\[u = F(x, x') - F'(x', x)\]
eine Lösung der partiellen Differentialgleichung
\[P_x P'_{x'}(u) = P'_{x'}\left(\frac{1}{x - x'}\right) - P_x\left(\frac{1}{x' - x}\right).\]

Sind ferner
\[F_\alpha(x) \quad\text{und}\quad F'_\beta(x')\]
Integrale der Differentialgleichungen
\[P_x(y) = x^\alpha \quad\text{und}\quad P'_{x'}(z) = x'^\beta,\]
so befriedigt die Function
\[v = \sum C_{\alpha\beta} F_\alpha(x) F'_\beta(x')\]
die partielle Differentialgleichung
\[P_x P'_{x'}(v) = \sum C_{\alpha\beta} x^\alpha x'^\beta.\]

In Folge der Gleichung \Go{de-q-F06-0-8}{(8.)} ist daher \(w = u - v\) eine Lösung der partiellen \NFolio{F06}{96}Differentialgleichung
\[P_x P'_{x'}(w) = 0,\]
und mithin ist
\[F(x, x') - F'(x', x) = \sum C_{\alpha\beta} F_\alpha(x) F'_\beta(x') + \zeta'_1 y_1 + \cdots + \zeta'_\lambda y_\lambda + \eta_1 z'_1 + \cdots + \eta_\lambda z'_\lambda.\]

Es sei nun über die in den Functionen \(F_\alpha(x)\) und \(F'_\beta(x')\) enthaltenen willkürlichen Constanten eine bestimmte Verfügung getroffen. Dann können, da
\[F(x, x') - \zeta'_1 y_1 - \cdots - \zeta'_\alpha y_\lambda \quad\text{und}\quad F'(x', x) + \eta_1 z'_1 + \cdots + \eta_\lambda z'_\lambda\text{\Sic{f059}}\]
die allgemeinen Integrale der Differentialgleichungen
\[P_x(y) = \frac{1}{x - x'} \quad\text{und}\quad P'_{x'}(z) = \frac{1}{x' - x}\]
sind, die Functionen \(F(x, x')\) und \(F'(x', x)\) stets so gewählt werden, dass\FA{q-F06-0-10}
\[F(x, x') - F'(x', x) = \sum C_{\alpha\beta} F_\alpha(x) F'_\beta(x') \tag{10.}\]
wird. Umgekehrt überzeugt man sich leicht, dass, wenn \(F(x, x')\) und \(F'(x', x)\) eindeutig definirt sind, die Functionen \(F_\alpha(x)\) und \(F'_\beta(x')\) stets so gewählt werden können, dass die Gleichung \Go{de-q-F06-0-10}{(10.)} erfüllt wird. Da nun eine Gleichung zwischen zwei Ausdrücken, die vieldeutige Grössen enthalten, wenn sie vollkommen ist, keinen anderen Sinn haben kann, als dass jedem Werthe der linken Seite ein Werth der rechten, und umgekehrt, entspricht, so haben wir den Satz bewiesen:

\emph{Wenn}
\[P_x(y) = p_0(x) y + p_1(x) \frac{dy}{dx} + \cdots + p_\lambda(x) \frac{d^\lambda y}{dx^\lambda}\]
\emph{und}
\[P'_{x'}(z) = -p_0(x') z + \frac{d(p_1(x') z)}{dx'} - \cdots + (-1)^{\lambda-1} \frac{d^\lambda(p_\lambda(x') z)}{dx'^\lambda}\]
\emph{ist, und wenn die Functionen}
\[F(x, x'), \qquad F'(x', x), \qquad F_\alpha(x), \qquad F'_\beta(x')\]
\emph{die Differentialgleichungen}
\[P_x(y) = \frac{1}{x - x'}, \qquad P'_{x'}(z) = \frac{1}{x' - x}, \qquad P_x(y) = x^\alpha, \qquad P'_{x'}(z) = x'^\beta\]
\emph{befriedigen, so ist}
\[F(x, x') - F'(x', x) = \sum C_{\alpha\beta} F_\alpha(x) F'_\beta(x'),\]
\emph{wo die Summationsbuchstaben der endlichen Doppelsumme von Null an alle positiven Werthe durchlaufen, für welche}
\[C_{\alpha\beta} = \frac{1}{2\pi i} \int P_\xi\left(\frac{1}{\xi^{\beta+1}}\right) \frac{d\xi}{\xi^{\alpha+1}} = \frac{1}{2\pi i} \int P'_\xi\left(\frac{1}{\xi^{\alpha+1}}\right) \frac{d\xi}{\xi^{\beta+1}}\text{\Sic{f060}}\]
\emph{einen nicht verschwindenden Werth hat.}

Berlin, im Mai 1873.

\selectlanguage{german}\frenchspacing
\UnitStart{F07}{1}{1875a. Determinanten und Geometrie des Maasses}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 79 (1875), pp.~185–247}
\NFolio{F07}{185}\ChapTitle{Anwendungen der Determinantentheorie auf die Geometrie des Maasses.}
\Center{(Von Herrn \emph{G. Frobenius}.)}
\ShortRule
Im Jahre 1868 wurde ich durch eine von der philosophischen Facultät der Berliner Universität gestellte Preisfrage dazu veranlasst, mich mit den Anwendungen der Determinantentheorie auf die Geometrie des Maasses zu beschäftigen, und ich schrieb damals über diesen Gegenstand einige Abhandlungen, von deren Veröffentlichung ich bisher durch anderweitige Arbeiten abgehalten war. Inzwischen kam mir die Abhandlung des Herrn \emph{Darboux}, Sur les relations entre les groupes de points, de cercles et de sphères dans le plan et dans l'espace, (Annales de l'Ecole Normale, 2\textsuperscript{e} Série, Tome I, année 1872 pag. 323) zu Gesicht, gerade während ich dabei war, einen kurzen Abriss aus meinen Untersuchungen zusammenzustellen. In dieser fand ich einen grossen Theil der von mir behandelten metrischen Relationen und geometrischen Constructionen auf eine sehr elegante und originelle Weise entwickelt. Während indessen bei Herrn \emph{Darboux} die geometrischen Constructionen mit den metrischen Relationen in keiner Verbindung stehen, ist es gerade einer der Hauptzwecke meiner Arbeit, zu zeigen, wie sich aus wenigen metrischen Beziehungen die Auflösungen complicirter geometrischer Aufgaben mit der grössten Leichtigkeit und Einfachheit ablesen lassen.

Theils aus diesem Grunde und theils wegen der Schwierigkeit, diejenigen meiner Resultate, welche in jener Abhandlung nicht enthalten sind, abgetrennt von den übrigen darzustellen, will ich meine Entwicklungen hier im Auszuge mittheilen.

Da die Relationen, welche in der Ebene bestehen, auf demselben Wege gefunden werden, wie die entsprechenden im Raume, so will ich auf sie nicht näher eingehen, dafür aber vor den räumlichen Gebilden die auf der Kugeloberfläche betrachten. Ich citire die dritte Auflage der Determinantentheorie des Herrn \emph{Baltzer} mit B. und die Abhandlung des Herrn \emph{Darboux} mit D.

\NFolio{F07}{186}\Head{\SecMark{F07-h425}{I. Relationen in Systemen von Kreisen, Punkten und Hauptkreisen auf der Kugel}I.}
\Head{Relationen in Systemen von Kreisen, Punkten und Hauptkreisen auf der Kugel.}
\Head{\SecMark{F07-s1}{§ 1}§. 1.}
Ein Kreis auf einer Kugel vom Radius 1 hat zwei sphärische Mittelpunkte, die Gegenpunkte sind, und vier sphärische Radien, von denen sich je zwei demselben Centrum zugehörige zu \(2\pi\) ergänzen. Sind Centrum und Radius eines Kreises gegeben, so verstehen wir unter seinem Innern denjenigen der beiden von ihm begrenzten Theile der Kugeloberfläche, auf dem sein Centrum liegt, oder den andern, jenachdem sein Radius kleiner oder grösser als \(\pi\) ist, und unter seinem positiven Drehungssinn den entgegengesetzten des Zeigers einer Uhr, welche im Innern des Kreises auf der Kugeloberfläche liegt. Sei \(F\) einer der beiden Schnittpunkte von zwei sich schneidenden Kreisen, und seien \(G\) und \(H\) die Punkte, welche auf den beiden Kreisen im positiven Sinne unmittelbar auf \(F\) folgen. Geht man dann dem festgesetzten Drehungssinne gemäss von der Tangente \(FG\) zur Tangente \(FH\) über, so beschreibt man den Winkel, den die beiden Kreise am Punkte \(F\) einschliessen. Nun lehrt die Anschauung, dass die Winkel, welche zwei Kreise an ihren beiden Schnittpunkten einschliessen, einander zu \(2\pi\) ergänzen. Trotzdem können wir von \emph{dem} Winkel zweier Kreise reden, so lange wir nur den Cosinus des Winkels in Betracht ziehen. Wenn andere Functionen des Winkels gebraucht werden, so wollen wir, falls die Centralaxe der beiden Kreise gegeben ist, einen ihrer beiden Schnittpunkte, z. B. den links von der Centralaxe liegenden, vor dem andern bevorzugen. Ist dieser \(F\), und verbindet man ihn mit den Mittelpunkten \(A\) und \(B\) durch diejenigen Hauptbögen, welche gleich den Radien der beiden Kreise sind, so ist der Winkel \(AFB\) gleich dem von den beiden Kreisen gebildeten Winkel.

Wenn daher \(\varphi\) der Winkel zweier sich schneidenden Kreise mit den Radien \(r\) und \(s\) und \(a\) ihre Centralaxe ist, so ist
\[\sin r \sin s \cos \varphi = \cos a - \cos r \cos s. \tag{1.}\]
Für den Fall nicht reeller Schnittpunkte oder nicht reeller Kreise wird der Winkel \(\varphi\) durch diese Gleichung bis auf das Vorzeichen definirt. Ist der zweite Kreis ein Hauptkreis, so ist \(\sin r \cos \varphi = \cos a\), oder wenn \(p\) den Abstand des Centrums des Kreises \(r\) von dem Hauptkreise bezeichnet,
\[\cos \varphi = \frac{\sin p}{\sin r}. \tag{2.}\] \NFolio{F07}{187}Der Abstand eines Punktes von einem Hauptkreise ist positiv oder negativ zu nehmen, je nachdem der Punkt auf derselben Seite des Hauptkreises liegt, wie dessen Pol oder nicht. Ist der erste Kreis ein Punkt und der zweite ein Hauptkreis, so ist demnach
\[\lim \sin r \cos \varphi = \sin p. \tag{3.}\]
Ist der zweite Kreis ein Punkt, und \(\tau\) die Länge der von ihm an den ersten gelegten sphärischen Tangente, so ist \(\cos a = \cos r \cos \tau\) und daher
\[\lim \sin s \cos \varphi = -2 \cot r \sin^2 \frac{\tau}{2}. \tag{4.}\]
Sind beide Kreise Punkte und \(\tau\) ihr Abstand, so ist
\[\lim \sin r \sin s \cos \varphi = -2 \sin^2 \frac{\tau}{2}. \tag{5.}\]
Die Relationen, welche in Systemen von Kreisen gelten, enthalten daher die, welche in Gruppen von Punkten, Kreisen und Hauptkreisen bestehen, als specielle Fälle unter sich.

Zum Coordinatendreieck wählen wir ein dreirechtwinkliges Dreieck, dessen erste, zweite und dritte Ecke dem positiven Drehungssinne gemäss auf einander folgen. Unter den Coordinaten eines Punktes verstehen wir die Cosinus seiner sphärischen Abstände von den Ecken des Coordinatendreiecks.

\Head{\SecMark{F07-s2}{§ 2}§. 2.}
In einem Systeme von fünf Kreisen nenne ich \(r_\varkappa\) den Radius des \(\varkappa\)\textsuperscript{ten} Kreises und \(x_\varkappa,\penalty300  y_\varkappa,\penalty300  z_\varkappa\) die Coordinaten seines Centrums. In einem zweiten Systeme bezeichne ich die analogen Grössen mit Strichen. Ist dann \(c_{\varkappa\lambda}\) der Cosinus der Centralaxe des \(\varkappa\)\textsuperscript{ten} Kreises im ersten und des \(\lambda\)\textsuperscript{ten} im zweiten System und \(\varphi_{\varkappa\lambda}\) der Winkel, unter dem sich diese beiden Kreise schneiden, so ist
\[\sin r_\varkappa \sin r'_\lambda \cos \varphi_{\varkappa\lambda} = c_{\varkappa\lambda} - \cos r_\varkappa \cos r'_\varkappa = x_\varkappa x'_\lambda + y_\varkappa y'_\lambda + z_\varkappa z'_\lambda - \cos r_\varkappa \cos r'_\lambda.\text{\Sic{f061}}\]
Man bilde nun das Product der beiden identisch verschwindenden Determinanten
\[(0, x, y, z, \cos r)(0, x', y', z', -\cos r').\]
Diese Symbole bezeichnen Determinanten, deren Zeilen man erhält, indem man den in ihnen vorkommenden Grössen der Reihe nach die Indices 1, 2, \(\ldots\) 5 ertheilt. Alsdann erkennt man, dass\FA{q-F07-2-6}
\[\sum \pm \cos \varphi_{11} \ldots \cos \varphi_{55} = 0 \tag{6.}\] \NFolio{F07}{188}ist, und dass auch in zwei Systemen von mehr als fünf Kreisen die analogen Determinanten verschwinden. Dieselbe Gleichung findet man, indem man in der Determinante
\[\begin{vmatrix} 1 & \cos r'_1 & \ldots & \cos r'_5 \\ \cos r_1 & c_{11} & \ldots & c_{15} \\ \dots & \dots & \dots & \dots \\ \cos r_5 & c_{51} & \ldots & c_{55} \end{vmatrix},\]
welche in Folge der bekannten Relation (B. §. 17, 3)\FA{q-F07-2-7}
\[\sum \pm c_{11} \ldots c_{44} = 0 \tag{7.}\]
verschwindet, die Elemente der ersten Zeile, mit \(\cos r_\varkappa\) multiplicirt, von denen der \((\varkappa+1)\)\textsuperscript{ten} subtrahirt.

Haben die vier ersten Kreise des ersten Systems denselben Orthogonalkreis \(R\), und nimmt man diesen zum letzten Kreise des zweiten Systems, so verschwinden in der Determinante \Go{de-q-F07-2-6}{(6.)} die Elemente der letzten Colonne bis auf das letzte, und daher besteht zwischen den Winkeln, in denen vier Kreise mit gemeinsamem Potenzcentrum von vier beliebigen andern geschnitten werden, die Relation\FA{q-F07-2-8}
\[\sum \pm \cos \varphi_{11} \ldots \cos \varphi_{44} = 0. \tag{8.}\]
Ist \(R'\) der Orthogonalkreis der drei ersten Kreise des zweiten Systems, und wird \(R'\) von \(R\) rechtwinklig geschnitten, so kann man \(R'\) zum vierten Kreise des ersten Systems wählen. Da dann in der Determinante \Go{de-q-F07-2-8}{(8.)} die Elemente der letzten Zeile bis auf das letzte verschwinden, so besteht zwischen den Winkeln zweier Systeme von Kreisen, deren Orthogonalkreise sich rechtwinklig schneiden, die Relation\FA{q-F07-2-9}
\[\sum \pm \cos \varphi_{11} \cos \varphi_{22} \cos \varphi_{33} = 0. \tag{9.}\]
Die Bedingung, dass \(R\) mit \(R'\) einen rechten Winkel bildet, ist erfüllt, wenn die Kreise des zweiten Systems dieselbe Potenzlinie haben, weil dann unter ihren unzählig vielen Orthogonalkreisen stets einer ist, der \(R\) rechtwinklig schneidet, ferner wenn die Mittelpunkte der drei Kreise des zweiten Systems auf einem Hauptkreise liegen, der durch den Mittelpunkt von \(R\) geht, oder wenn sich die drei Kreise des zweiten Systems mit \(R\) in einem Punkte schneiden, oder wenn die sechs Kreise beider Systeme durch einen Punkt gehen. Ist das zweite System mit dem ersten identisch, so bleibt nur noch der letzte Fall möglich, und daher ist alsdann die Gleichung \Go{de-q-F07-2-9}{(9.)} die Bedingung \NFolio{F07}{189}dafür, dass sich die drei Kreise in einem Punkte schneiden. Die gewonnenen Resultate lassen sich in dem Satze zusammenfassen:

\emph{Die Determinante, gebildet aus den Cosinus der Winkel, in denen \(n\) Kreise von \(n\) andern geschnitten werden, verschwindet, wenn \(n > 4\) ist, unbedingt; wenn \(n = 4\) ist, falls die vier Kreise des einen Systems dasselbe Potenzcentrum haben; wenn \(n = 3\) ist, falls sich die Orthogonalkreise der beiden Systeme rechtwinklig schneiden.}

Einen speciellen Fall der Formel \Go{de-q-F07-2-9}{(9.)} will ich gleich hier erwähnen. Wenn die drei Kreise des ersten Systems dieselbe Potenzlinie haben, und \(r'_1\) und \(r'_2\) mit \(r_1\) und \(r_2\) zusammenfallen, \(r'_3\) aber ein beliebiger Kreis ist, der die Kreise \(r_1,\penalty300  r_2,\penalty300  r_3\) in den Winkeln \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\) schneidet, so ist
\[\begin{vmatrix} 1 & \cos(r_1 r_2) & \cos \varphi_1 \\ \cos(r_2 r_1) & 1 & \cos \varphi_2 \\ \cos(r_3 r_1) & \cos(r_3 r_2) & \cos \varphi_3 \end{vmatrix} = 0,\]
wo \((r_1 r_2)\) den Winkel der Kreise \(r_1\) und \(r_2\) bezeichnet. In dieser Determinante ist der Coefficient von \(\cos \varphi_1\)
\[-(\cos(r_3 r_1) - \cos(r_3 r_2) \cos(r_2 r_1)) = \sin(r_3 r_2) \sin(r_2 r_1),\]
weil ganz allgemein \((r_3 r_1) = (r_3 r_2) + (r_2 r_1)\) ist. Lässt man den Factor \(\sin(r_1 r_2)\) weg, so erhält man zwischen den Winkeln, in denen drei Kreise mit gemeinsamer Potenzlinie von einem beliebigen vierten geschnitten werden, die Beziehung
\[\sin(r_2 r_3) \cos \varphi_1 + \sin(r_3 r_1) \cos \varphi_2 + \sin(r_1 r_2) \cos \varphi_3 = 0. \tag{10.}\]
Ist z. B. \(\varphi_3 = \frac{\pi}{2}\), so ist
\[\frac{\sin(r_1 r_3)}{\cos \varphi_1} = \frac{\sin(r_2 r_3)}{\cos \varphi_2}, \tag{11.}\]
in Worten:

\emph{Die Sinus der Winkel, unter denen alle Kreise eines Büschels einen unter ihnen schneiden, verhalten sich wie die Cosinus der Winkel, unter denen sie einen Orthogonalkreis desselben schneiden.}

Daraus folgt:

\emph{Die Kreise, welche mit einem bestimmten Kreise einen rechten Winkel bilden, schneiden die Kreise, welche durch zwei feste Punkte desselben gehen, unter Winkeln von proportionalen Cosinus.}

\emph{Die Kreise, welche durch zwei feste Punkte eines bestimmten Kreises} \NFolio{F07}{190}\emph{gehen, schneiden die Kreise, welche mit diesem Kreise einen rechten Winkel bilden, unter Winkeln von proportionalen Cosinus.}

Auf die Umkehrungen dieser Sätze komme ich unten (\Go{de-F07-s5}{§. 5}) zurück. Hier möge noch folgende Bemerkung Platz finden. Sind \(A,\penalty300  B,\penalty300  C\) die Mittelpunkte der Kreise \(r_1,\penalty300  r_2,\penalty300  r_3\), und ist \(F\) einer ihrer Schnittpunkte, so ist in den Dreiecken \(ACF\) und \(BCF\)
\[\frac{\sin(r_1 r_3)}{\sin(ACF)} = \frac{\sin(AC)}{\sin(AF)} \quad\text{und}\quad \frac{\sin(r_2 r_3)}{\sin(BCF)} = \frac{\sin(BC)}{\sin(BF)}.\]
Wenn aber die gemeinschaftliche Centralaxe der betrachteten Kreise stets in einerlei Sinn durchlaufen wird, so ist \(ACF = BCF\). Folglich ist
\[\frac{\sin(r_1 r_3)}{\sin(r_2 r_3)} = \frac{\sin(AC)}{\sin(CB)} : \frac{\sin(AF)}{\sin(FB)},\]
und daher, wenn \(D\) der Aehnlichkeitspunkt der beiden Kreise \(r_1\) und \(r_2\) ist,
\[\frac{\sin(r_1 r_3)}{\sin(r_2 r_3)} = \frac{\sin(AC)}{\sin(CB)} : \frac{\sin(AD)}{\sin(DB)}\]
oder mit Anwendung der gewöhnlichen Bezeichnung des Doppelverhältnisses
\[\frac{\cos \varphi_1}{\cos \varphi_2} = (ABCD). \tag{12.}\]
Wir haben also den Satz:

\emph{Das Potenzcentrum aller Kreise, welche zwei gegebene Kreise unter Winkeln schneiden, deren Cosinus in einem constanten Verhältniss stehen, theilt, verbunden mit dem Aehnlichkeitspunkt der beiden Kreise, ihre Centralaxe nach einem Doppelverhältniss, das jenem constanten Verhältnisse gleich ist.}

Wir knüpfen noch einmal an die Formel \Go{de-q-F07-2-9}{(9.)} an. Wenn zwischen den Winkeln, in denen drei gegebene Kreise von drei anderen Kreisen geschnitten werden, die Beziehung\FA{q-F07-2-13}
\[\cos \varphi_{\varkappa 3} = k_1 \cos \varphi_{\varkappa 1} + k_2 \cos \varphi_{\varkappa 2} \tag{13.}\]
besteht, in der \(k_1\) und \(k_2\) zwei von \(\varkappa\) unabhängige Parameter sind, so ist \(\sum \pm \cos \varphi_{11} \cos \varphi_{22} \cos \varphi_{33} = 0\), und daher bildet der Orthogonalkreis \(R\) der gegebenen Kreise mit dem Orthogonalkreise \(R'\) der Schnittkreise einen rechten Winkel. Lässt man also den dritten Schnittkreis \(r'_3\) der Bedingung \Go{de-q-F07-2-13}{(13.)} gemäss variiren, so bleibt der Kreis \(R'\) ungeändert, weil er durch die Bedingung, die beiden ersten Schnittkreise und den Kreis \(R\) rechtwinklig zu schneiden, vollständig bestimmt ist. Daraus ergiebt sich der Satz:

\emph{Alle Kreise, welche drei gegebene Kreise unter Winkeln schneiden, deren Cosinus dieselben drei linearen Functionen von den Cosinus der Winkel} \NFolio{F07}{191}\emph{sind, in denen die drei gegebenen Kreise von zwei bestimmten Kreisen geschnitten werden, haben mit dem Orthogonalkreise der gegebenen Kreise dasselbe Potenzcentrum.}

\Head{\SecMark{F07-s3}{§ 3}§. 3.}
Wir stellen uns jetzt die Aufgabe, zu ermitteln, welche Werthe die linken Seiten der im vorigen Paragraphen behandelten Gleichungen in dem Falle annehmen, dass die Bedingungen, unter denen sie verschwinden, nicht erfüllt sind.

Sind 1, 2 und 3 drei Punkte deren \(\varkappa\)\textsuperscript{ter} die Coordinaten \(x_\varkappa,\penalty300  y_\varkappa,\penalty300  z_\varkappa\) hat, so nenne ich nach \emph{v. Staudt}s Vorgange den Ausdruck
\[m = \sin(123) = \sum \pm x_1 y_2 z_3\]
den Sinus des sphärischen Dreiecks (123). Sind 1, 2, 3, 4 die Mittelpunkte von vier Kreisen, so setze ich\FA{q-F07-3-14}
\[m_1 = \sin(432),\quad m_2 = \sin(413),\quad m_3 = \sin(421),\quad m_4 = \sin(123), \tag{14.}\]
wobei eine dem \emph{Möbius}schen „Gesetz der Kanten“ (B. §. 17, 2) analoge Regel befolgt ist. In einem zweiten System von vier Kreisen bezeichne ich die entsprechenden Grössen mit Strichen. Ferner setze ich\FA{q-F07-3-15}
\[r_{\varkappa\lambda} = \sin r_\varkappa \sin r'_\lambda \cos \varphi_{\varkappa\lambda} = c_{\varkappa\lambda} - \cos r_\varkappa \cos r'_\lambda. \tag{15.}\]
Alsdann gelangt man durch Multiplication der beiden Determinanten
\[(x, y, z, \cos r) = -(m_1 \cos r_1 + \cdots + m_4 \cos r_4)\text{\Sic{f062}}\]
und
\[(x', y', z', -\cos r') = (m'_1 \cos r'_1 + \cdots + m'_4 \cos r'_4)\text{\Sic{f063}}\]
zu der Gleichung\FA{q-F07-3-16}
\[\sum \pm r_{11} \ldots r_{44} = -(m_1 \cos r_1 + \cdots + m_4 \cos r_4)(m'_1 \cos r'_1 + \cdots + m'_4 \cos r'_4). \tag{16.}\]

Dieselbe Formel findet man, indem man die Determinante \(\sum \pm r_{11} \ldots r_{44}\) auf die Form
\[\begin{vmatrix} 1 & \cos r'_1 & \ldots & \cos r'_4 \\ \cos r_1 & c_{11} & \ldots & c_{14} \\ \dots & \dots & \dots & \dots \\ \cos r_4 & c_{41} & \ldots & c_{44} \end{vmatrix}\]
bringt und dann nach den in der ersten Zeile und Colonne stehenden Elementen entwickelt (B. §. 3, 16 u. §. 16, 2 u. 3).

Aus der Gleichung \Go{de-q-F07-3-16}{(16.)} ergiebt sich wieder für zwei Systeme von \NFolio{F07}{192}fünf Kreisen die Relation\FA{q-F07-3-6}
\[\sum \pm r_{11} \ldots r_{55} = 0. \tag{6.}\]
Denn diese Determinante fünften Grades ist (B. §. 6, 1) die vierte Wurzel aus der Determinante des adjungirten Systems. In letzterer sind aber zufolge der Gleichung \Go{de-q-F07-3-16}{(16.)} die Elemente von je zwei parallelen Reihen proportional, und daher verschwindet sie identisch.

Um aus der Formel \Go{de-q-F07-3-16}{(16.)} weitere Folgerungen ziehen zu können, müssen wir den Ausdruck
\[m_1 \cos r_1 + \cdots + m_4 \cos r_4\]
genauer untersuchen. Wenn die Punkte 1, 2 und 3 auf einem Hauptkreise liegen, so ist \(m_4 = 0\). Diesem Hauptkreise ertheilen wir diejenige Richtung, in welcher man sich vom Punkte 1 nach dem Punkte 2 bewegen muss, wenn man den Punkt 3 nicht passiren will. Durch diese Festsetzung ist das Zeichen des Abstandes \(h\) des Punktes 4 von dem Hauptkreise bestimmt. Die drei Abschnitte, in welche der Hauptkreis durch die Punkte 1, 2 und 3 getheilt wird, und deren Summe \(2\pi\) beträgt, nennen wir
\[a_1 = (23),\quad a_2 = (31),\quad a_3 = (12).\]
Alsdann ist
\[m_\varkappa = \sin a_\varkappa \sin h \qquad (\varkappa = 1, 2, 3)\]
und daher
\[m_1 \cos r_1 + \cdots + m_4 \cos r_4 = \sin h (\sin a_1 \cos r_1 + \cdots + \sin a_3 \cos r_3).\]

Wenn die Punkte 1, 2 und 3 nicht auf einem Hauptkreise liegen, so benutzen wir zur Umformung des betrachteten Ausdrucks die bekannte Relation (B. §. 17, 3)\FA{q-F07-3-17}
\[c_1 m_1 + \cdots + c_4 m_4 = 0, \tag{17.}\]
in welcher \(c_1, \ldots c_4\) die Cosinus der Abstände eines beliebigen Punktes von den Punkten 1, \(\ldots\) 4 bedeuten. Sind \(\tau_1, \ldots \tau_4\) die von diesem Punkte an die Kreise gezogenen Tangenten, so ist
\[c_\varkappa = \cos r_\varkappa \cos \tau_\varkappa\]
und folglich\FA{q-F07-3-18}
\[m_1 \cos r_1 \cos \tau_1 + \cdots + m_4 \cos r_4 \cos \tau_4 = 0. \tag{18.}\]
Ist der willkürliche Punkt das Centrum des Orthogonalkreises der drei ersten Kreise, dessen Radius wir mit \(R_4\) bezeichnen, so ist \(\tau_1 = \tau_2 = \tau_3 = R_4\) und daher mit Weglassung des Index 4\FA{q-F07-3-19}
\[m_1 \cos r_1 + \cdots + m_4 \cos r_4 = -m \sin r \operatorname{tang} R \cos(rR), \tag{19.}\] \NFolio{F07}{193}wo \((rR)\) den Winkel der beiden Kreise \(r\) und \(R\) bezeichnet. Wenn sich \(R\) dem Werthe \(\frac{1}{2}\pi\) nähert, so wird gleichzeitig \(\operatorname{tang} R = \infty\) und \(m = 0\). Die Grenze des eben betrachteten Ausdrucks ist dann, wie oben gezeigt,
\[\sin h (\sin a_1 \cos r_1 + \cdots + \sin a_3 \cos r_3).\]
Lassen wir die beiden Kreise \(r\) und \(R\) zusammenfallen, so ist daher
\[\lim m \operatorname{tang} R = -(\sin a_1 \cos r_1 + \cdots + \sin a_3 \cos r_3). \tag{20.}\]

Wenn von den vier Mittelpunkten keine drei auf einem Hauptkreise liegen, so ergiebt sich aus der Gleichung \Go{de-q-F07-3-19}{(19.)}, dass der Ausdruck
\[m_\varkappa \sin r_\varkappa \operatorname{tang} R_\varkappa \cos(r_\varkappa R_\varkappa) \tag{21.}\]
denselben Werth hat, wenn man \(\varkappa = 1,\penalty300  2,\penalty300  3,\penalty300 \) oder 4 setzt. Da die Beziehung eines Systems von vier Kreisen zu dem Systeme ihrer vier Orthogonalkreise eine reciproke ist, so ist, wenn \(M_\varkappa\) in dem Systeme der Orthogonalkreise dieselbe Bedeutung hat, wie \(m_\varkappa\) in dem Systeme der gegebenen Kreise, auch
\[M_\varkappa \sin R_\varkappa \operatorname{tang} r_\varkappa \cos(r_\varkappa R_\varkappa) \tag{22.}\]
und daher auch
\[\frac{m_\varkappa \cos r_\varkappa}{M_\varkappa \cos R_\varkappa} \tag{23.}\]
eine constante Grösse. In Folge davon ergeben sich aus der Gleichung \Go{de-q-F07-3-18}{(18.)} die Relationen
\[\sum \frac{\cos \tau_\varkappa}{\operatorname{tang} r_\varkappa \operatorname{tang} R_\varkappa \cos(r_\varkappa R_\varkappa)} = 0 \quad\text{und}\quad \sum M_\varkappa \cos R_\varkappa \cos \tau_\varkappa = 0, \tag{24.}\]
und wenn \(T_1, \ldots T_4\) die von dem willkürlichen Punkte an die Kreise \(R_1, \ldots R_4\) gezogenen Tangenten sind,
\[\sum \frac{\cos T_\varkappa}{\operatorname{tang} r_\varkappa \operatorname{tang} R_\varkappa \cos(r_\varkappa R_\varkappa)} = 0 \quad\text{und}\quad \sum m_\varkappa \cos r_\varkappa \cos T_\varkappa = 0. \tag{25.}\]

Mit Hülfe der Formel \Go{de-q-F07-3-19}{(19.)} kann man die Gleichung \Go{de-q-F07-3-16}{(16.)} auf die Form\FA{q-F07-3-26}
\[\sum \pm r_{11} \ldots r_{44} = -m \sin r \operatorname{tang} R \cos(rR)\, m' \sin r' \operatorname{tang} R' \cos(r'R') \tag{26.}\]
bringen. Haben die vier Kreise des ersten Systems denselben Orthogonalkreis, so ist auch \(\cos(rR) = 0\), und daher\FA{q-F07-3-27}
\[\sum \pm r_{11} \ldots r_{44} = 0 \tag{27.}\]
oder\FA{q-F07-3-28}
\[m_1 \cos r_1 + \cdots + m_4 \cos r_4 = 0, \tag{28.}\]
wie sich aus \Go{de-q-F07-3-18}{(18.)} unmittelbar ergiebt, indem man den willkürlichen Punkt \NFolio{F07}{194}mit dem Centrum des Orthogonalkreises zusammenfallen lässt. Aus der Formel \Go{de-q-F07-3-16}{(16.)} geht noch hervor, dass die Gleichung \Go{de-q-F07-3-27}{(27.)} stets erfüllt ist, wenn die vier Kreise des einen Systems Hauptkreise sind.

Die Relation \Go{de-q-F07-3-26}{(26.)} kann noch eleganter geschrieben werden. Wenn drei Kreise \(r_1,\penalty300  r_2,\penalty300  r_3\) von einem Kreise \(r (= r'_4)\) in den Winkeln \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\) und drei andere Kreise \(r'_1,\penalty300  r'_2,\penalty300  r'_3\) von einem Kreise \(r' (= r_4)\) in den Winkeln \(\varphi'_1,\penalty300  \varphi'_2,\penalty300  \varphi'_3\) geschnitten werden, so ist\FA{q-F07-3-29}
\[\begin{vmatrix} \cos(rr') & \sin r'_1 \cos \varphi'_1 & \ldots & \sin r'_3 \cos \varphi'_3 \\ \sin r_1 \cos \varphi_1 & r_{11} & \ldots & r_{13} \\ \dots & \dots & \dots & \dots \\ \sin r_3 \cos \varphi_3 & r_{31} & \ldots & r_{33} \end{vmatrix} = -m \operatorname{tg} R\; m' \operatorname{tg} R' \cos(rR') \cos(r'R). \tag{29.}\]
Sind die Kreise \(r\) und \(r'\) insbesondere die Orthogonalkreise der beiden betrachteten Systeme von drei Kreisen, so ist\FA{q-F07-3-30}
\[\sum \pm r_{11} r_{22} r_{33} = -m \operatorname{tang} R\; m' \operatorname{tang} R' \cos(RR'), \tag{30.}\]
oder wenn \(A\) die Centralaxe der beiden Orthogonalkreise ist,
\[\sum \pm r_{11} r_{22} r_{33} = mm' \left(1 - \frac{\cos A}{\cos R \cos R'}\right). \tag{31.}\]
Durch Division der Formeln \Go{de-q-F07-3-30}{(30.)} und \Go{de-q-F07-3-29}{(29.)} ergiebt sich die Gleichung\FA{q-F07-3-32}
\[\frac{\sum \pm \cos \varphi_{11} \cos \varphi_{22} \cos \varphi_{33}}{\sum \pm \cos \varphi_{11} \ldots \cos \varphi_{44}} = \frac{\cos(RR')}{\cos(r_4 R) \cos(r'_4 R')}. \tag{32.}\]
Sind \(R_1, \ldots R_4\) und \(R'_1, \ldots R'_4\) die Orthogonalkreise von zwei Systemen von vier Kreisen, und ist \(R_{\varkappa\lambda} = \sin R_\varkappa \sin R'_\lambda \cos(R_\varkappa R'_\lambda)\), so zeigt die Gleichung \Go{de-q-F07-3-30}{(30.)}, dass die Determinante \(\sum \pm R_{11} \ldots R_{44}\) bis auf einen leicht heraustretenden Factor gleich der zu \(\sum \pm r_{11} \ldots r_{44}\) adjungirten Determinante ist. Indessen mag es hier genügen, auf die Relationen, die sich aus dieser Bemerkung ergeben, hingewiesen zu haben.

Werden vier Kreise mit gemeinsamem Orthogonalkreise \(R\) von vier beliebigen anderen geschnitten, so ist nach Gleichung \Go{de-q-F07-3-27}{(27.)}
\[\begin{vmatrix} r_{11} & \ldots & r_{13} & \sin r_1 \cos \varphi_1 \\ \dots & \dots & \dots & \dots \\ r_{41} & \ldots & r_{43} & \sin r_4 \cos \varphi_4 \end{vmatrix} = 0,\]
wo \(\varphi_\varkappa\) für \(\varphi_{\varkappa 4}\) geschrieben ist. Mit Hülfe der Formel \Go{de-q-F07-3-30}{(30.)} kann man diese Gleichung nach den in der letzten Colonne stehenden Elementen entwickeln und erhält nach Unterdrückung des Factors \(m' \operatorname{tang} R' \cos(RR')\) zwischen den Winkeln, in denen vier Kreise mit demselben Potenzcentrum von einem \NFolio{F07}{195}beliebigen anderen geschnitten werden, die Relation\FA{q-F07-3-33}
\[m_1 \sin r_1 \cos \varphi_1 + \cdots + m_4 \sin r_4 \cos \varphi_4 = 0. \tag{33.}\]
Wendet man diese auf vier beliebige Schnittkreise an, so erhält man vier lineare Gleichungen, aus denen wieder die Formel \Go{de-q-F07-3-27}{(27.)} resultirt. Die Gleichung \Go{de-q-F07-3-33}{(33.)} besteht auch zwischen den Winkeln, in denen vier beliebige Kreise von einem Hauptkreise geschnitten werden.

\Head{\SecMark{F07-s4}{§ 4}§. 4.}
Wir wenden uns jetzt zu den Formeln, welche aus den bisher entwickelten durch Polarisation gefunden werden. Wenn der Cosinus des Winkels, unter dem sich zwei Kreise schneiden, gleich Eins ist, so sagen wir, dass sich die beiden Kreise berühren. Demnach hat jede Tangente eines Kreises eine bestimmte Richtung, und folglich haben zwei Kreise nur zwei gemeinschaftliche Tangenten. Um die Länge von einer derselben zu bestimmen, muss man sie von ihrem Berührungspunkte mit dem ersten Kreise in positiver Richtung bis zu ihrem Berührungspunkte mit dem zweiten Kreise durchlaufen. Ist daher \(\tau\) die Länge der einen gemeinschaftlichen Tangente, so ist die Länge der anderen \(2\pi - \tau\). Mithin ist der Cosinus der gemeinschaftlichen Tangente eine eindeutig definirte Function.

Ist \(a\) die Centralaxe der beiden Kreise \(r\) und \(s\), so ist
\[\cos r \cos s \cos \tau = \cos a - \sin r \sin s. \tag{34.}\]
Ist der Kreis \(s\) ein Hauptkreis, \(p\) der Abstand des Mittelpunktes des Kreises \(r\) von demselben und \(\varphi\) der Winkel \((rs)\), so ist
\[\lim \cos s \cos \tau = -2 \operatorname{tang} r \cos^2 \frac{1}{2}\varphi.\text{\Sic{f064}} \tag{35.}\]
Sind \(r\) und \(s\) beide Hauptkreise, so ist
\[\lim \cos r \cos s \cos \tau = -2 \cos^2 \frac{1}{2}\varphi.\text{\Sic{f065}} \tag{36.}\]

Ist in zwei Systemen von fünf (oder mehr) Kreisen \(\tau_{\varkappa\lambda}\) die gemeinsame Tangente der Kreise \(r_\varkappa\) und \(r'_\lambda\), so ist\FA{q-F07-4-37}
\[\sum \pm \cos \tau_{11} \ldots \cos \tau_{55} = 0. \tag{37.}\]
Unter der Aehnlichkeitsaxe dreier Kreise verstehen wir den Hauptkreis, welcher sie unter gleichen Winkeln schneidet. Daher ist die Aehnlichkeitsaxe die Polare des Potenzcentrums der drei Polarkreise, d. h. des Punktes, von welchem aus die Tangenten an die drei Polarkreise gleich lang sind. Der Polarkreis des Orthogonalkreises dreier Kreise ist ein Kreis, dessen gemeinsame \NFolio{F07}{196}Tangenten mit den drei Polarkreisen Quadranten sind, und den wir daher ihren \emph{Quadrantenkreis} nennen wollen. Da das Potenzcentrum der Mittelpunkt des Orthogonalkreises ist, so gelten die Sätze:

\emph{Das Centrum des Quadrantenkreises dreier Kreise ist der Pol ihrer Aehnlichkeitsaxe, und sein Radius ist das Complement des Winkels, unter dem die Aehnlichkeitsaxe die drei Kreise schneidet.}

\emph{Der Quadrantenkreis dreier Kreise ist derjenige Parallelkreis ihrer Aehnlichkeitsaxe, dessen Breite gleich dem Winkel ist, unter dem die Aehnlichkeitsaxe die drei Kreise schneidet.}

\emph{Die Hauptkreise, welche mit drei gegebenen Kreisen die Aehnlichkeitsaxe gemeinsam haben, umhüllen ihren Quadrantenkreis.}

Wenn nun in Gleichung \Go{de-q-F07-4-37}{(37.)} die vier ersten Kreise des ersten Systems dieselbe Aehnlichkeitsaxe haben, so haben sie auch denselben Quadrantenkreis. Nimmt man diesen zum fünften Kreise des zweiten Systems, so erhält man zwischen den gemeinsamen Tangenten von vier Kreisen mit derselben Aehnlichkeitsaxe und vier beliebigen andern Kreisen die Relation
\[\sum \pm \cos \tau_{11} \ldots \cos \tau_{44} = 0. \tag{38.}\]
Endlich sagt die Gleichung
\[\sum \pm \cos \tau_{11} \cos \tau_{22} \cos \tau_{33} = 0 \tag{39.}\]
aus, dass der Quadrantenkreis der Kreise des einen Systems mit den Kreisen des andern Systems dieselbe Aehnlichkeitsaxe hat. Diese Bedingung ist stets erfüllt, wenn die Kreise des einen Systems denselben Aehnlichkeitspunkt haben, also dieselben beiden Hauptkreise berühren. Zwischen den Tangenten, welche ein beliebiger Kreis mit drei Kreisen gemeinsam hat, die denselben Aehnlichkeitspunkt haben, ergiebt sich daraus die Relation
\[\sin \tau_{23} \cos \tau_1 + \sin \tau_{31} \cos \tau_2 + \sin \tau_{12} \cos \tau_3 = 0. \tag{40.}\]

Ist \(\tau_3 = \frac{1}{2}\pi\), so ist folglich
\[\frac{\cos \tau_1}{\cos \tau_2} = \frac{\sin \tau_{13}}{\sin \tau_{23}}. \tag{41.}\]
Um diese Gleichung einfacher deuten zu können, construiren wir die Polare des Centrums von \(r_3\), die wir auch den Aequatorialkreis von \(r_3\) nennen. Diese ist die Aehnlichkeitsaxe des Schnittkreises und der beiden Hauptkreise, welche die gemeinsamen Tangenten der Kreise \(r_1,\penalty300  r_2,\penalty300  r_3\) bilden. Wenn einer dieser beiden Hauptkreise jene Aehnlichkeitsaxe in \(O\) schneidet und die beiden Kreise \(r_1\) und \(r_2\) in \(O_1\) und \(O_2\) berührt, so ist \(OO_1 = \frac{1}{2}\pi \pm \tau_{13}\) \NFolio{F07}{197}und \(OO_2 = \frac{1}{2}\pi \pm \tau_{23}\) und daher
\[\frac{\cos \tau_1}{\cos \tau_2} = \frac{\cos(OO_1)}{\cos(OO_2)}, \tag{42.}\]
in Worten:

\emph{Wenn ein Kreis mit zwei Hauptkreisen dieselbe Aehnlichkeitsaxe hat, so verhalten sich die Cosinus der Tangenten, die er mit allen die beiden Hauptkreise berührenden Kreisen gemeinsam hat, wie die Cosinus der Abstände der Berührungspunkte mit einem der beiden Hauptkreise von dessen Schnittpunkte mit jener Aehnlichkeitsaxe.}

Daraus ergeben sich die Sätze:

\emph{Die Kreise, welche einen bestimmten Hauptkreis zur Aehnlichkeitsaxe haben, haben mit den Kreisen, welche zwei unter jenen Kreisen enthaltene Hauptkreise berühren, Tangenten von proportionalen Cosinus gemeinsam.}

\emph{Die Kreise, welche zwei feste Hauptkreise berühren, haben mit den Kreisen, welche mit jenen Hauptkreisen dieselbe Aehnlichkeitsaxe haben, Tangenten von proportionalen Cosinus gemeinsam.}

\emph{Die Aehnlichkeitsaxe aller Kreise, welche mit zwei gegebenen Kreisen Tangenten gemeinsam haben, deren Cosinus in einem constanten Verhältniss stehen, theilt, verbunden mit der Potenzlinie der beiden Kreise, den Winkel ihrer Aequatorialkreise nach einem Doppelverhältniss, das jenem constanten Verhältnisse gleich ist.}

Endlich ergiebt sich der Satz:

\emph{Alle Kreise, welche mit drei gegebenen Kreisen Tangenten gemeinsam haben, deren Cosinus dieselben drei linearen Functionen von den Cosinus der Tangenten sind, welche die drei gegebenen Kreise mit zwei bestimmten Kreisen gemeinsam haben, besitzen zusammen mit der Aehnlichkeitsaxe der gegebenen Kreise dieselbe Aehnlichkeitsaxe.}

Ist \(c_{\varkappa\lambda}\) der Cosinus der Centralaxe der Kreise \(r_\varkappa\) und \(r'_\lambda\), und
\[t_{\varkappa\lambda} = \cos r_\varkappa \cos r'_\lambda \cos \tau_{\varkappa\lambda} = c_{\varkappa\lambda} - \sin r_\varkappa \sin r'_\lambda, \tag{43.}\]
so ist\FA{q-F07-4-44}
\[\sum \pm t_{11} \ldots t_{44} = -(m_1 \sin r_1 + \cdots + m_4 \sin r_4)(m'_1 \sin r'_1 + \cdots + m'_4 \sin r'_4). \tag{44.}\]
Sind \(p_1, \ldots p_4\) die Abstände der Mittelpunkte der Kreise des ersten Systems von einem beliebigen Hauptkreise, so ist
\[m_1 \sin p_1 + \cdots + m_4 \sin p_4 = 0. \tag{45.}\]
Schneidet dieser Hauptkreis den Kreis \(r_\varkappa\) unter dem Winkel \(\varphi_\varkappa\), so ist
\[\sin p_\varkappa = \cos \varphi_\varkappa \sin r_\varkappa\] \NFolio{F07}{198}und daher
\[m_1 \sin r_1 \cos \varphi_1 + \cdots + m_4 \sin r_4 \cos \varphi_4 = 0. \tag{46.}\]
Sei \(T\) die Aehnlichkeitsaxe der Kreise \(r_1,\penalty300  r_2,\penalty300  r_3\) und zugleich die Grösse des Winkels, unter dem dieselbe die drei Kreise schneidet. Indem man dann den willkürlichen Hauptkreis mit \(T\) zusammenfallen lässt, erhält man mit Weglassung des Index 4\FA{q-F07-4-47}
\[m \sin r_1 + \cdots + m_4 \sin r_4 = m \sin r \left(1 - \frac{\cos(rT)}{\cos T}\right),\text{\Sic{f066}} \tag{47.}\]
wo \((rT)\) den Winkel der Kreise \(r\) und \(T\) bezeichnet. Daher ist\FA{q-F07-4-48}
\[\sum \pm t_{11} \ldots t_{44} = 0 \tag{48.}\]
sowohl, wie Formel \Go{de-q-F07-4-44}{(44.)} zeigt, wenn die Kreise des einen Systems Punkte sind, als auch, wie aus Formel \Go{de-q-F07-4-47}{(47.)} hervorgeht, wenn die Kreise des einen Systems dieselbe Aehnlichkeitsaxe haben. Nach \Go{de-q-F07-4-47}{(47.)} haben endlich vier Kreise dieselbe Aehnlichkeitsaxe unter der Bedingung\FA{q-F07-4-48s}
\[m_1 \sin r_1 + \cdots + m_4 \sin r_4 = 0. \tag{48*.}\]

Sind \(\tau_1,\penalty300  \tau_2,\penalty300  \tau_3\) die gemeinsamen Tangenten eines Kreises \(r\) mit den Kreisen \(r_1,\penalty300  r_2,\penalty300  r_3\) und \(\tau'_1,\penalty300  \tau'_2,\penalty300  \tau'_3\) die eines Kreises \(r'\) mit den Kreisen \(r'_1,\penalty300  r'_2,\penalty300  r'_3\), und ist \(\tau\) die gemeinsame Tangente der Kreise \(r\) und \(r'\), so ist\FA{q-F07-4-49}
\[\left\{\begin{aligned} & \begin{vmatrix} \cos \tau & \cos r'_1 \cos \tau'_1 & \ldots & \cos r'_3 \cos \tau'_3 \\ \cos r_1 \cos \tau_1 & t_{11} & \ldots & t_{13} \\ \dots & \dots & \dots & \dots \\ \cos r_3 \cos \tau_3 & t_{31} & \ldots & t_{33} \end{vmatrix} \\ & = -m \operatorname{tang} r\; m' \operatorname{tang} r' \left(1 - \frac{\cos(r'T)}{\cos T}\right) \left(1 - \frac{\cos(rT')}{\cos T'}\right). \end{aligned}\right. \tag{49.}\]

Sind in dieser Formel \(r\) und \(r'\) die Quadrantenkreise der Kreise der beiden Systeme, \(C\) ihre Centralaxe, also der Winkel der beiden Aehnlichkeitsaxen, so ist
\[\cos r \cos r' \cos \tau = \cos C - \sin r \sin r'\]
oder
\[\sin T \sin T' \cos \tau = \cos C - \cos T \cos T'.\]
Da ferner der Abstand des Centrums von \(r'\) von dem Hauptkreise \(T\) gleich \(\frac{1}{2}\pi - C\) ist, so ist
\[\cos(r'T) = \frac{\cos C}{\sin r'} = \frac{\cos C}{\cos T'}.\]
Setzt man diese Werthe ein, so erhält man
\[\sum \pm t_{11} t_{22} t_{33} = -mm' \left(1 - \frac{\cos C}{\cos T \cos T'}\right).\text{\Sic{f067}} \tag{50.}\] \NFolio{F07}{199}Liegen die Mittelpunkte der drei Kreise des ersten Systems auf einem Hauptkreise, so ist die rechte Seite dieser Formel mit Hülfe der Grenzgleichung
\[\lim m \operatorname{tang} T = \sin a_1 \sin r_1 + \sin a_2 \sin r_2 + \sin a_3 \sin r_3 \tag{51.}\]
umzuformen.

Zwischen den gemeinsamen Tangenten von vier Kreisen mit derselben Aehnlichkeitsaxe und einem beliebigen anderen Kreise ergiebt sich aus Formel \Go{de-q-F07-4-48}{(48.)} die Relation
\[m_1 \cos r_1 \cos \tau_1 + \cdots + m_4 \cos r_4 \cos \tau_4 = 0. \tag{52.}\]
Dieselbe Gleichung besteht zwischen den von einem Punkte an vier beliebige Kreise gezogenen Tangenten.

\Head{\SecMark{F07-s5}{§ 5}§. 5.}
Um von der Fruchtbarkeit dieser Untersuchungen eine Vorstellung zu geben, wollen wir zeigen, dass die Formel \Go{de-q-F07-5-30}{(30.)} vollständig zur Lösung des Problems ausreicht, einen Kreis zu construiren, der drei gegebene Kreise unter gegebenen Winkeln schneidet.

Gegeben seien die Kreise \(r_1,\penalty300  r_2,\penalty300  r_3\), die sich nicht in einem Punkte schneiden. Zwei Kreise \(r = r'_1\) und \(s = r'_2\) mögen den Kreis \(r_\varkappa\) in den Winkeln \(\varphi_\varkappa = \varphi_{\varkappa 1}\) und \(\psi_\varkappa = \varphi_{\varkappa 2}\) schneiden. Ferner sei \(r'_3\) ein Kreis, der nicht durch einen Schnittpunkt der Kreise \(r\) und \(s\) hindurchgeht, sonst aber ganz willkürlich liegt. Schneidet \(r'_3\) den Kreis \(r_\varkappa\) unter dem Winkel \(\varphi_{\varkappa 3}\), so ist\FA{q-F07-5-30}
\[\sum \pm r_{11} r_{22} r_{33} = -m \operatorname{tang} R\; m' \operatorname{tang} R' \cos(RR'). \tag{30.}\]
Ist also \(\cos(RR') = 0\), so verschwindet auch \(\sum \pm r_{11} r_{22} r_{33}\), und daher müssen in dieser Determinante, falls der Kreis \(r'_3\) keiner weiteren Beschränkung unterworfen werden soll, die Elemente der beiden ersten Colonnen proportional sein. Es muss also\FA{q-F07-5-53}
\[\frac{\cos \varphi_1}{\cos \psi_1} = \frac{\cos \varphi_2}{\cos \psi_2} = \frac{\cos \varphi_3}{\cos \psi_3} = k \tag{53.}\]
sein, wo \(k\) ein von dem Werthe des Index unabhängiger Parameter ist. Umgekehrt folgt aus diesen Gleichungen, dass die Determinante und mithin auch \(\cos(RR')\) verschwindet, da in Folge der gemachten Annahmen sowohl \(m \operatorname{tang} R\), als auch \(m' \operatorname{tang} R'\) von Null verschieden ist. Wegen der Willkürlichkeit des Kreises \(r'_3\) besagt die Gleichung \(\cos(RR') = 0\), dass jeder \NFolio{F07}{200}Kreis \(R'\), welcher \(r\) und \(s\) orthogonal schneidet, auch mit \(R\) einen rechten Winkel bildet, oder dass die Kreise \(r\), \(s\) und \(R\) dieselbe Potenzlinie haben. Hält man die Kreise \(r_1,\penalty300  r_2,\penalty300  r_3\) und \(s\) fest, lässt aber \(r\) alle Kreise durchlaufen, welche der Bedingung \Go{de-q-F07-5-53}{(53.)} genügen, so geht \(r\) stets durch die Schnittpunkte von \(R\) und \(s\). Hält man aber \(r\), \(s\) und \(r_1\) fest, und lässt \(r_2\) und \(r_3\) unter der Beschränkung \Go{de-q-F07-5-53}{(53.)} variiren, so bleibt \(R\) fest, weil dieser Kreis durch die Bedingungen, durch die Schnittpunkte von \(r\) und \(s\) zu gehen und \(r_1\) orthogonal zu schneiden, völlig bestimmt ist. Wir haben also die Sätze:

\emph{Alle Kreise, welche drei gegebene Kreise unter Winkeln von proportionalen Cosinus schneiden, gehen durch zwei feste Punkte ihres Orthogonalkreises.}

\emph{Alle Kreise, welche zwei gegebene Kreise unter Winkeln von proportionalen Cosinus schneiden, schneiden einen bestimmten durch deren Schnittpunkte gehenden Kreis rechtwinklig.}

Die Umkehrungen dieser Sätze sind schon am Ende des \Go{de-F07-s2}{§. 2} erwähnt. Auch ist daselbst gezeigt, dass
\[k = \frac{\sin(rR)}{\sin(sR)} = (ABCD) \tag{54.}\]
ist, wenn \(A\), \(B\) und \(C\) die Mittelpunkte der Kreise \(r\), \(s\) und \(R\) sind und \(D\) der Aehnlichkeitspunkt der Kreise \(r\) und \(s\) ist.

Um über die Lage der beiden im ersten Satze vorkommenden festen Punkte des Kreises \(R\) genaueren Aufschluss zu erhalten, suchen wir die Potenzlinie des Büschels der Kreise zu bestimmen, welche die drei gegebenen Kreise unter Winkeln von proportionalen Cosinus schneiden. Dieselbe ist derjenige Kreis des Büschels, der ein Hauptkreis ist. Wählen wir diesen Kreis für \(s\), und nennen \(p_1,\penalty300  p_2,\penalty300  p_3\) die Abstände der Mittelpunkte der Kreise \(r_1,\penalty300  r_2,\penalty300  r_3\) von \(s\), so ist
\[\cos \psi_\varkappa = \frac{\sin p_\varkappa}{\sin r_\varkappa}\]
und daher
\[k = \frac{\sin r_\varkappa \cos \varphi_\varkappa}{\sin p_\varkappa}.\]
Wir construiren drei mit den Kreisen \(r_\varkappa\) concentrische Kreise, deren Radien \(r'_\varkappa\) durch die Gleichung
\[\sin r'_\varkappa = \sin r_\varkappa \cos \varphi_\varkappa \tag{55.}\]
bestimmt sind. Dieselben werden, wie leicht zu sehen, von den Sehnen umhüllt, \NFolio{F07}{201}welche die Kreise \(r_\varkappa\) bezüglich unter den Winkeln \(\varphi_\varkappa\) schneiden. Alsdann ist
\[\frac{\sin p_\varkappa}{\sin r'_\varkappa} = \frac{1}{k},\]
der Hauptkreis \(s\) schneidet also die drei Hülfskreise \(r'_1,\penalty300  r'_2,\penalty300  r'_3\) unter gleichen Winkeln und ist daher ihre Aehnlichkeitsaxe. Aus dieser Betrachtung ergiebt sich der Satz:

\emph{Variiren drei Winkel so, dass sich die Verhältnisse ihrer Cosinus nicht ändern, so umhüllen die Sehnen, welche drei gegebene Kreise bezüglich unter diesen drei Winkeln schneiden, drei veränderliche Kreise mit fester Aehnlichkeitsaxe; und alle Kreise, welche die drei gegebenen Kreise unter diesen drei Winkeln schneiden, gehen durch die Schnittpunkte ihres Orthogonalkreises mit jener Aehnlichkeitsaxe.}

Ist \(F\) ein Schnittpunkt der Kreise \(r\) und \(r_\varkappa\), die den Winkel \(\varphi_\varkappa\) bilden, so schneidet die in \(F\) an \(r\) gelegte Tangente den Kreis \(r_\varkappa\) unter dem Winkel \(\varphi_\varkappa\), ist also auch eine Tangente des Kreises \(r'_\varkappa\). Ist daher \(2\tau_\varkappa\) die Länge der Sehne, welche den Kreis \(r_\varkappa\) unter dem Winkel \(\varphi_\varkappa\) schneidet, so sind \(\tau_1,\penalty300  \tau_2,\penalty300  \tau_3\) die Tangenten, welche der Kreis \(r\) mit den Kreisen \(r'_1,\penalty300  r'_2,\penalty300  r'_3\) gemeinsam hat. Da folglich das eben behandelte Problem von der polaren Aufgabe nicht wesentlich verschieden ist, und wir durch deren Lösung über die Lage des Kreises \(r\) neue Aufschlüsse erhalten müssen, so wollen wir die zu den gewonnenen Resultaten polaren Sätze kurz durchgehen.

\emph{Alle Kreise, welche mit drei gegebenen Kreisen Tangenten von proportionalen Cosinus gemeinsam haben, berühren zwei feste Hauptkreise, welche mit den drei gegebenen Kreisen dieselbe Aehnlichkeitsaxe haben.}

\emph{Alle Kreise, welche mit zwei gegebenen Kreisen Tangenten von proportionalen Cosinus gemeinsam haben, werden von einem bestimmten zu deren Centralaxe normalen Hauptkreise unter denselben Winkeln geschnitten wie die gemeinsamen Tangenten der beiden Kreise.}

\emph{Variiren drei Bogen so, dass sich die Verhältnisse ihrer Cosinus nicht ändern, so beschreiben die Punkte, welche auf den Tangenten dreier gegebenen Kreise bezüglich um diese Bogen von den Berührungspunkten entfernt liegen, drei veränderliche Kreise mit festem Potenzcentrum; und alle Kreise, welche mit den drei gegebenen Kreisen Tangenten von der Länge dieser Bogen gemeinsam haben, berühren die beiden durch jenes Potenzcentrum gehenden} \NFolio{F07}{202}\emph{Hauptkreise, welche mit den drei gegebenen Kreisen dieselbe Aehnlichkeitsaxe haben.}

Nunmehr ist die Aufgabe, einen Kreis zu construiren, welcher drei gegebene Kreise \(r_1,\penalty300  r_2,\penalty300  r_3\) unter den Winkeln \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\) schneidet (oder mit drei gegebenen Kreisen \(r'_1,\penalty300  r'_2,\penalty300  r'_3\) die Tangenten \(\tau_1,\penalty300  \tau_2,\penalty300  \tau_3\) gemeinsam hat), vollständig gelöst. Man construire drei Hülfskreise \(r'_1,\penalty300  r'_2,\penalty300  r'_3\), die Enveloppen der Sehnen, welche die drei gegebenen Kreise bezüglich unter den Winkeln \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\) schneiden. (Man construire drei Hülfskreise \(r_1,\penalty300  r_2,\penalty300  r_3\), die Orte der Punkte, welche auf den Tangenten der drei gegebenen Kreise bezüglich um die Bogen \(\tau_1,\penalty300  \tau_2,\penalty300  \tau_3\) von den Berührungspunkten entfernt liegen.) Sei \(R\) der Orthogonalkreis der Kreise \(r_1,\penalty300  r_2,\penalty300  r_3\), \(T'\) die Aehnlichkeitsaxe der Kreise \(r'_1,\penalty300  r'_2,\penalty300  r'_3\) und zugleich die Grösse des Winkels, unter dem sie diese Kreise schneidet, und seien \(F\) und \(G\) die Schnittpunkte des Orthogonalkreises mit der Aehnlichkeitsaxe. Durch das Centrum von \(R\) ziehe man die beiden Hauptkreise \(f\) und \(g\), welche mit der Aehnlichkeitsaxe den Winkel \(T'\) bilden. Alsdann sind die beiden Kreise \(r\) und \(r'\), welche durch \(F\) und \(G\) gehen und \(f\) und \(g\) berühren, die verlangten Kreise. Die beiden mit ihnen concentrischen Kreise, deren Radien \(r\) und \(2\pi - r'\) sind, nennen wir \emph{conjugirte Schnittkreise.}

Aus den entwickelten Sätzen ergeben sich noch zwei andere, weniger symmetrische Constructionen.

Man lege durch \(F\) und \(G\) einen beliebigen Kreis \(s\), welcher die Kreise \(R,\penalty300  r_1,\penalty300  r_2,\penalty300  r_3\) in den Winkeln \(\psi,\penalty300  \psi_1,\penalty300  \psi_2,\penalty300  \psi_3\) schneide, construire einen Winkel \(\varphi\) gemäss der Proportion
\[\frac{\sin \varphi}{\sin \psi} = \frac{\cos \varphi_\varkappa}{\cos \psi_\varkappa}, \tag{56.}\]
so ist der durch \(F\) und \(G\) gehende Kreis, welcher mit \(R\) den Winkel \(\varphi\) einschliesst, der verlangte.

Oder:

Man construire irgend einen Kreis, welcher \(f\) und \(g\) berührt. Dieser habe mit den Kreisen \(r'_1,\penalty300  r'_2,\penalty300  r'_3\) die Tangenten \(\sigma_1,\penalty300  \sigma_2,\penalty300  \sigma_3\) gemeinsam, und sein Berührungspunkt \(Q\) mit \(f\) sei von dem Punkte \(O\), in dem sich \(f\) und \(T'\) schneiden, um \(OQ = \sigma\) entfernt. Construirt man dann den Bogen \(\tau\) gemäss der Proportion
\[\frac{\cos \tau}{\cos \sigma} = \frac{\cos \tau_\varkappa}{\cos \sigma_\varkappa}, \tag{57.}\] \NFolio{F07}{203}so ist unter den Kreisen, die \(f\) und \(g\) berühren, derjenige der verlangte, welcher \(f\) in dem Punkte \(P\) berührt, dessen Entfernung von \(O\), \(OP = \tau\) ist.

Wir betrachten noch einige besonders interessante Fälle, in denen die Proportion \Go{de-q-F07-5-53}{(53.)} erfüllt ist. Wie schon erwähnt, nennen wir zwei Kreise \(r\) und \(s\), welche drei gegebene Kreise unter supplementären Winkeln schneiden, conjugirte Schnittkreise. Für solche ist \(\cos \varphi_\varkappa = -\cos \psi_\varkappa\) und daher \(\sin(rR) = \sin(Rs)\). Wäre \((rR) = \pi - (Rs)\), also \((rs) = \pi\), so würden die Kreise \(r\) und \(s\), da sie durch \(F\) und \(G\) gehen, zusammenfallen und sich nur durch den Drehungssinn unterscheiden. Daher ist \((rR) = (Rs)\). Da ferner \((ABCD) = -1\) ist, so haben wir die Sätze:

\emph{Der Orthogonalkreis dreier Kreise geht durch die Schnittpunkte von je zwei conjugirten Schnittkreisen und halbirt die von ihnen gebildeten Winkel.}

\emph{Das Potenzcentrum dreier Kreise ist der innere Aehnlichkeitspunkt von je zwei conjugirten Schnittkreisen.}

In dem ersten derselben ist die Lösung der Aufgabe enthalten, zu einem Schnittkreise dreier gegebenen Kreise den conjugirten zu construiren.

Für den Fall, dass die Winkel \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\) (oder die Tangenten \(\tau_1,\penalty300  \tau_2,\penalty300  \tau_3\)) unter einander gleich sind, ergeben sich ferner die Sätze:

\emph{Alle Kreise, von denen drei gegebene Kreise unter gleichen Winkeln geschnitten werden, gehen durch die Schnittpunkte ihres Orthogonalkreises mit ihrer Aehnlichkeitsaxe.}

\emph{Alle Kreise, welche mit zwei gegebenen Kreisen gleiche Winkel bilden, schneiden den Kreis rechtwinklig, welcher durch deren Schnittpunkte geht und ihren Aehnlichkeitspunkt zum Centrum hat.}

\emph{Alle Kreise, welche mit drei gegebenen Kreisen Tangenten von gleicher Länge gemeinsam haben, berühren die beiden, durch deren Potenzcentrum gehenden Hauptkreise, welche mit jenen dieselbe Aehnlichkeitsaxe haben.}

\emph{Alle Kreise, welche mit zwei gegebenen Kreisen Tangenten von gleicher Länge gemeinsam haben, werden von ihrer Potenzlinie unter demselben Winkel geschnitten, wie die gemeinsamen Tangenten der beiden gegebenen Kreise.}

Alle diese Sätze gelten auch umgekehrt. Man kann mit ihrer Hülfe den Kreis construiren, welcher vier gegebene Kreise unter gleichen Winkeln schneidet. Bestimmt man nämlich für je drei derselben die Schnittpunkte ihres Orthogonalkreises mit ihrer Aehnlichkeitsaxe, so liegen die acht erhaltenen Punkte auf dem gesuchten Kreise. Sein Centrum ist der Schnittpunkt \NFolio{F07}{204}der vier Normalen, welche von den Potenzcentren je dreier der gegebenen Kreise auf ihre Aehnlichkeitsaxe gefällt sind.

Wenn der Kreis \(r\) mit den drei gegebenen Kreisen \(r_1,\penalty300  r_2,\penalty300  r_3\) sowohl gleiche Winkel bildet, als auch gleiche Tangenten gemeinsam hat, so muss er sie in Folge der Relation
\[\operatorname{tang} \tau_\varkappa = \sin \varphi_\varkappa \operatorname{tang} r_\varkappa \tag{58.}\]
alle drei berühren, wofern nicht die Radien der gegebenen Kreise unter einander gleich sind. Daher gilt der Satz:

\emph{Die beiden Berührungskreise dreier gegebenen Kreise gehen durch die Schnittpunkte ihres Orthogonalkreises mit ihrer Aehnlichkeitsaxe und berühren die beiden vom Potenzcentrum ausgehenden Hauptkreise, welche mit den drei gegebenen Kreisen die Aehnlichkeitsaxe gemeinsam haben.}

Daraus ergiebt sich ohne Mühe die \emph{Gergonne}sche Construction: Seien \(S\) und \(T\) das Potenzcentrum und die Aehnlichkeitsaxe der drei gegebenen Kreise, \(\varrho\) und \(\varrho'\) ihre Berührungskreise und \(L\) und \(M\) deren Berührungspunkte mit dem Kreise \(r_1\). Da \(S\) der Aehnlichkeitspunkt der beiden Kreise \(\varrho\) und \(\varrho'\) ist, so liegen \(L\), \(M\) und \(S\) auf einem Hauptkreise, der Aehnlichkeitsaxe von \(\varrho\), \(\varrho'\) und \(r_1\). Da ferner \(T\) die Potenzlinie der beiden Kreise \(\varrho\) und \(\varrho'\) ist, so schneiden sich die beiden Tangenten des Kreises \(r_1\) in \(L\) und \(M\) in einem Punkte von \(T\), dem Potenzcentrum von \(\varrho\), \(\varrho'\) und \(r_1\). Folglich liegt der Pol von \(LM\) bezüglich des Kreises \(r_1\) auf \(T\) und daher der Pol von \(T\) bezüglich \(r_1\) auf \(LM\). Also sind \(L\) und \(M\) die Schnittpunkte des Kreises \(r_1\) und der Verbindungslinie des Potenzcentrums der drei gegebenen Kreise mit dem Pole ihrer Aehnlichkeitsaxe bezüglich des Kreises \(r_1\).

\Head{\SecMark{F07-s6}{§ 6}§. 6.}
Wir wenden uns jetzt zu einer genaueren Betrachtung der Relation \Go{de-q-F07-3-6}{(6.)}. Wenn vier Kreise \(r_1, \ldots r_4\) von einem fünften \(r\) in den Winkeln \(\varphi_1, \ldots \varphi_4\) und vier andere Kreise \(r'_1, \ldots r'_4\) von einem fünften \(r'\) in den Winkeln \(\varphi'_1, \ldots \varphi'_4\) geschnitten werden, so hat man zufolge \Go{de-q-F07-3-6}{(6.)} zur Berechnung des Winkels \(\varphi\), unter dem sich \(r\) und \(r'\) schneiden, die Gleichung
\[\begin{vmatrix} \cos \varphi & \cos \varphi'_1 & \ldots & \cos \varphi'_4 \\ \cos \varphi_1 & \cos \varphi_{11} & \ldots & \cos \varphi_{14} \\ \dots & \dots & \dots & \dots \\ \cos \varphi_4 & \cos \varphi_{41} & \ldots & \cos \varphi_{44} \end{vmatrix} = 0.\]
Entwickelt man die Determinante mit Hülfe der Formel \Go{de-q-F07-3-32}{(32.)} nach den in \NFolio{F07}{205}der ersten Zeile und Colonne stehenden Elementen, so erhält man\FA{q-F07-6-59}
\[\cos \varphi = \sum \frac{\cos(R_\varkappa R'_\lambda)}{\cos(r_\varkappa R_\varkappa) \cos(r'_\lambda R'_\lambda)} \cos \varphi_\varkappa \cos \varphi'_\lambda. \tag{59.}\]
Wenn insbesondere die Kreise des zweiten Systems \((r'_\varkappa)\) mit den Orthogonalkreisen der Kreise des ersten Systems \((R_\varkappa)\) und folglich die Kreise \(r_\varkappa\) mit den Kreisen \(R'_\varkappa\) zusammenfallen, so nimmt diese Gleichung die einfache Gestalt an
\[\cos \varphi = \sum \frac{\cos \varphi_\varkappa \cos \varphi'_\varkappa}{\cos(r_\varkappa R_\varkappa)}. \tag{60.}\]
Zu einem Systeme von fünf Kreisen \((r_\varkappa)\) construire man ein zweites, dessen Kreise \((r'_\varkappa)\) die des ersten, jedesmal mit Ausschluss von einem, unter gleichen Winkeln \((\varphi_\varkappa)\) schneiden. Bezeichnet man den Winkel \((r_\varkappa r'_\varkappa)\) mit \(\psi_\varkappa\), so ist
\[\begin{vmatrix} \cos \psi_1 & \cos \varphi_2 & \ldots & \cos \varphi_5 \\ \cos \varphi_1 & \cos \psi_2 & \ldots & \cos \varphi_5 \\ \dots & \dots & \dots & \dots \\ \cos \varphi_1 & \cos \varphi_2 & \ldots & \cos \psi_5 \end{vmatrix} = 0.\]
Nun ist aber
\[\begin{vmatrix} a_1 & 1 & \ldots & 1 \\ 1 & a_2 & \ldots & 1 \\ \dots & \dots & \dots & \dots \\ 1 & 1 & \ldots & a_n \end{vmatrix} = (a_1 - 1) \ldots (a_n - 1) \left(\frac{1}{a_1 - 1} + \cdots + \frac{1}{a_n - 1} + 1\right),\]
und daher
\[\sum \frac{\cos \varphi_\varkappa}{\cos \varphi_\varkappa - \cos \psi_\varkappa} = 1. \tag{61.}\]
Wenn der Kreis \(r\) die vier Kreise \(r_1, \ldots r_4\) unter demselben Winkel \(\varphi\) schneidet, so erhält man aus Formel \Go{de-q-F07-6-59}{(59.)} zur Berechnung dieses Winkels die Gleichung
\[\frac{1}{\cos^2 \varphi} = \sum \frac{\cos(R_\varkappa R_\lambda)}{\cos(r_\varkappa R_\varkappa) \cos(r_\lambda R_\lambda)}. \tag{62.}\]
Einen bequemeren Ausdruck, in dem die Orthogonalkreise nicht vorkommen, findet man durch directe Anwendung der Formel \Go{de-q-F07-3-6}{(6.)}. Aus dieser folgt nämlich
\[\begin{vmatrix} \frac{1}{\cos^2 \varphi} & 1 & \ldots & 1 \\ 1 & \cos \varphi_{11} & \ldots & \cos \varphi_{14} \\ \dots & \dots & \dots & \dots \\ 1 & \cos \varphi_{41} & \ldots & \cos \varphi_{44} \end{vmatrix} = 0\] \NFolio{F07}{206}oder
\[\begin{vmatrix} 1 & 1 & \ldots & 1 \\ 1 & \cos \varphi_{11} & \ldots & \cos \varphi_{14} \\ \dots & \dots & \dots & \dots \\ 1 & \cos \varphi_{41} & \ldots & \cos \varphi_{44} \end{vmatrix} \begin{aligned} &= -\operatorname{tang}^2 \varphi \sum \pm \cos \varphi_{11} \ldots \cos \varphi_{44} \\ &= \left(\frac{\operatorname{tang} \varphi (m_1 \cos r_1 + \cdots + m_4 \cos r_4)}{\sin r_1 \ldots \sin r_4}\right)^2. \end{aligned}\]
Zieht man in der Determinante auf der linken Seite die Elemente der ersten Zeile von denen der übrigen ab, so geht sie in
\[16 \sum \pm \sin^2 \frac{\varphi_{11}}{2} \cdots \sin^2 \frac{\varphi_{44}}{2}\]
über und kann (B. §. 3, 17) in vier Factoren zerlegt werden. Setzt man daher zur Abkürzung
\[\Pi(a \pm b \pm c) = (a + b + c)(a + b - c)(a - b + c)(a - b - c),\]
so erhält man zur Berechnung des Winkels \(\varphi\) die Gleichung
\[\left\{\begin{gathered} \operatorname{tang} \varphi (m_1 \cos r_1 + \cdots + m_4 \cos r_4) \\ = 4 \sin r_1 \ldots \sin r_4 \sqrt{\Pi\left(\sin \frac{\varphi_{12}}{2} \sin \frac{\varphi_{34}}{2} \pm \sin \frac{\varphi_{13}}{2} \sin \frac{\varphi_{42}}{2} \pm \sin \frac{\varphi_{14}}{2} \sin \frac{\varphi_{23}}{2}\right)}. \end{gathered}\right. \tag{63.}\]
Der Radius \(r\) des Kreises, der die vier gegebenen Kreise unter demselben Winkel \(\varphi\) schneidet, ist leicht zu finden. Lässt man nämlich in der Gleichung \Go{de-q-F07-3-17}{(17.)} den willkürlichen Punkt mit dem Mittelpunkte von \(r\) zusammenfallen, so ist
\[c_\varkappa = \sin r \sin r_\varkappa \cos \varphi + \cos r \cos r_\varkappa\]
und daher
\[\sum m_\varkappa (\sin r_\varkappa \cos \varphi + \cos r_\varkappa \operatorname{cotg} r) = 0\]
oder
\[\frac{\operatorname{cotg} r}{\cos \varphi} = -\frac{m_1 \sin r_1 + \cdots + m_4 \sin r_4}{m_1 \cos r_1 + \cdots + m_4 \cos r_4}. \tag{64.}\]
Daraus ergiebt sich wieder die Bedingung \Go{de-q-F07-3-28}{(28.)}, unter der die vier Kreise denselben Orthogonalkreis, und die Bedingung \Go{de-q-F07-4-48s}{(48*.)}, unter der sie dieselbe Aehnlichkeitsaxe haben.

Ist \(s\) der Radius des Kreises, welcher mit den gegebenen Kreisen Tangenten von gleicher Länge gemeinsam hat, so führt die polare Betrachtung zu der Formel
\[\frac{\operatorname{tang} s}{\cos \tau} = -\frac{m_1 \cos r_1 + \cdots + m_4 \cos r_4}{m_1 \sin r_1 + \cdots + m_4 \sin r_4}, \tag{65.}\]
woraus sich noch die merkwürdige Relation
\[\frac{\operatorname{tang} s}{\operatorname{tang} r} = \cos \varphi \cos \tau \tag{66.}\] \NFolio{F07}{207}ergiebt. Zur Bestimmung von \(\tau\) dient die Gleichung
\[\left\{\begin{gathered} \operatorname{tang} \tau (m_1 \sin r_1 + \cdots + m_4 \sin r_4) \\ = 4 \cos r_1 \ldots \cos r_4 \sqrt{\Pi\left(\sin \frac{\tau_{12}}{2} \sin \frac{\tau_{34}}{2} \pm \sin \frac{\tau_{13}}{2} \sin \frac{\tau_{42}}{2} \pm \sin \frac{\tau_{14}}{2} \sin \frac{\tau_{23}}{2}\right)}. \end{gathered}\right. \tag{67.}\]
Die Bedingung dafür, dass vier Kreise von demselben fünften berührt werden, ist daher, wie auch Herr \emph{Darboux} (D. p. 347) angegeben hat,
\[\sin \frac{\varphi_{12}}{2} \sin \frac{\varphi_{34}}{2} \pm \sin \frac{\varphi_{13}}{2} \sin \frac{\varphi_{42}}{2} \pm \sin \frac{\varphi_{14}}{2} \sin \frac{\varphi_{23}}{2} = 0 \tag{68.}\]
oder
\[\sin \frac{\tau_{12}}{2} \sin \frac{\tau_{34}}{2} \pm \sin \frac{\tau_{13}}{2} \sin \frac{\tau_{42}}{2} \pm \sin \frac{\tau_{14}}{2} \sin \frac{\tau_{23}}{2} = 0. \tag{69.}\]

Wir schliessen hier gleich einige verwandte Formeln an. Ist \(\varrho\) ein Berührungskreis von drei gegebenen Kreisen \(r_1,\penalty300  r_2,\penalty300  r_3\), so ist nach Formel \Go{de-q-F07-3-29}{(29.)}
\[\begin{vmatrix} 1 & 1 & \ldots & 1 \\ 1 & \cos \varphi_{11} & \ldots & \cos \varphi_{13} \\ \dots & \dots & \dots & \dots \\ 1 & \cos \varphi_{31} & \ldots & \cos \varphi_{33} \end{vmatrix} = -\left(\frac{m \operatorname{tang} R \cos(\varrho R)}{\sin r_1 \sin r_2 \sin r_3}\right)^2.\]
Zieht man in dieser Determinante die Elemente der ersten Zeile von denen der übrigen ab, so erhält man die Gleichung\FA{q-F07-6-70}
\[4 \sin r_1 \sin r_2 \sin r_3 \sin \frac{\varphi_{23}}{2} \sin \frac{\varphi_{31}}{2} \sin \frac{\varphi_{12}}{2} = m \operatorname{tang} R \cos(\varrho R). \tag{70.}\]
Das weggelassene Vorzeichen \(\pm\) bezieht sich darauf, dass die beiden Berührungskreise den Orthogonalkreis unter complementären\Sic{f068} Winkeln schneiden. Sind die drei Kreise Hauptkreise, so geht \Go{de-q-F07-6-70}{(70.)} in eine bekannte Formel über (\emph{Baltzer}, El. d. Math., Buch II., §. 5, 12).

In ähnlicher Weise ergiebt sich aus Formel \Go{de-q-F07-4-49}{(49.)} die Gleichung
\[4 \cos r_1 \cos r_2 \cos r_3 \sin \frac{\tau_{23}}{2} \sin \frac{\tau_{31}}{2} \sin \frac{\tau_{12}}{2} = m \operatorname{tang} \varrho \left(1 - \frac{\cos(\varrho T)}{\cos T}\right). \tag{71.}\]

\Head{\SecMark{F07-s7}{§ 7}§. 7.}
Für zwei Systeme von vier Kreisen erhält man durch Multiplication der beiden verschwindenden Determinanten
\[\begin{vmatrix} 0 & 0 & 0 & 0 & -1 \\ 0 & x_1 & y_1 & z_1 & \cos r_1 \\ \dots & \dots & \dots & \dots & \dots \end{vmatrix} \begin{vmatrix} 0 & 0 & 0 & 0 & 1 \\ 0 & x'_1 & y'_1 & z'_1 & -\cos r'_1 \\ \dots & \dots & \dots & \dots & \dots \end{vmatrix}\] \NFolio{F07}{208}die Relation\FA{q-F07-7-72}
\[\begin{vmatrix} -1 & \cos r'_1 & \ldots & \cos r'_4 \\ \cos r_1 & r_{11} & \ldots & r_{14} \\ \dots & \dots & \dots & \dots \\ \cos r_4 & r_{41} & \ldots & r_{44} \end{vmatrix} = 0 \tag{72.}\]
oder\FA{q-F07-7-73}
\[\begin{vmatrix} -1 & \cot r'_1 & \ldots & \cot r'_4 \\ \cot r_1 & \cos \varphi_{11} & \ldots & \cos \varphi_{14} \\ \dots & \dots & \dots & \dots \\ \cot r_4 & \cos \varphi_{41} & \ldots & \cos \varphi_{44} \end{vmatrix} = 0. \tag{73.}\]
Auch verschwinden alle ähnlich gebildeten Determinanten höheren Grades. Indem man in der Determinante \Go{de-q-F07-7-72}{(72.)} die erste Zeile, mit \(\cos r_\varkappa\) multiplicirt, zur \((\varkappa+1)\)\textsuperscript{ten} addirt, erkennt man, dass jene Formel von der Gleichung \Go{de-q-F07-2-7}{(7.)} nicht verschieden ist.

Auf demselben Wege, auf dem die Formel \Go{de-q-F07-6-59}{(59.)} gefunden wurde, ergiebt sich aus \Go{de-q-F07-7-73}{(73.)} die Gleichung
\[\sum \frac{\cos(R_\varkappa R'_\lambda)}{\cos(r_\varkappa R_\varkappa) \cos(r'_\lambda R'_\lambda)} \cot r_\varkappa \cot r'_\lambda + 1 = 0, \tag{74.}\]
oder wenn die Kreise des zweiten Systems die des ersten, jedesmal mit Ausnahme von einem, rechtwinklig schneiden,
\[\sum \frac{1}{\operatorname{tang} r_\varkappa \operatorname{tang} R_\varkappa \cos(r_\varkappa R_\varkappa)} + 1 = 0. \tag{75.}\]

Durch Transformation der Gleichung
\[\sum \pm c_{11} c_{22} c_{33} = mm' \tag{76.}\]
oder durch Multiplication der Determinanten
\[\begin{vmatrix} 0 & 0 & 0 & -1 \\ x_1 & y_1 & z_1 & \cos r_1 \\ \dots & \dots & \dots & \dots \end{vmatrix} \begin{vmatrix} 0 & 0 & 0 & 1 \\ x'_1 & y'_1 & z'_1 & -\cos r'_1 \\ \dots & \dots & \dots & \dots \end{vmatrix}\]
erhält man für zwei Systeme von drei Kreisen die Relation
\[\begin{vmatrix} -1 & \cos r'_1 & \ldots & \cos r'_3 \\ \cos r_1 & r_{11} & \ldots & r_{13} \\ \dots & \dots & \dots & \dots \\ \cos r_3 & r_{31} & \ldots & r_{33} \end{vmatrix} = -mm'. \tag{77.}\]
Ist \(r'_3 (r_3)\) die Centralaxe der Kreise \(r_1\) und \(r_2\) (\(r'_1\) und \(r'\)\Sic{f069}), deren Länge wir \NFolio{F07}{209}mit \(a\) \((a')\) bezeichnen, so ist
\[m = \sin a \cos(aa'),\quad m' = \sin a' \cos(aa')\]
und daher
\[\begin{vmatrix} -1 & \cos r'_1 & \cos r'_2 \\ \cos r_1 & r_{11} & r_{12} \\ \cos r_2 & r_{21} & r_{22} \end{vmatrix} = -\sin a \sin a' \cos(aa'). \tag{78.}\]
Durch die polare Betrachtung findet man die Formeln
\[\begin{vmatrix} -1 & \sin r'_1 & \ldots & \sin r'_4 \\ \sin r_1 & t_{11} & \ldots & t_{14} \\ \dots & \dots & \dots & \dots \\ \sin r_4 & t_{41} & \ldots & t_{44} \end{vmatrix} = 0 \tag{79.}\]
oder
\[\begin{vmatrix} -1 & \operatorname{tang} r'_1 & \ldots & \operatorname{tang} r'_4 \\ \operatorname{tang} r_1 & \cos \tau_{11} & \ldots & \cos \tau_{14} \\ \dots & \dots & \dots & \dots \\ \operatorname{tang} r_4 & \cos \tau_{41} & \ldots & \cos \tau_{44} \end{vmatrix} = 0. \tag{80.}\]
Ferner ist
\[\begin{vmatrix} -1 & \sin r'_1 & \ldots & \sin r'_3 \\ \sin r_1 & t_{11} & \ldots & t_{13} \\ \dots & \dots & \dots & \dots \\ \sin r_3 & t_{31} & \ldots & t_{33} \end{vmatrix} = -mm' \tag{81.}\]
und
\[\begin{vmatrix} -1 & \sin r'_1 & \sin r'_2 \\ \sin r_1 & t_{11} & t_{12} \\ \sin r_2 & t_{21} & t_{22} \end{vmatrix} = -\sin a \sin a' \cos(aa'). \tag{82.}\]

\Head{\SecMark{F07-s8}{§ 8}§. 8.}
Drei Kreise \(r_1,\penalty300  r_2,\penalty300  r_3\) mögen von einem vierten \(r (= r'_0)\) in den Winkeln \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\) und drei andere \(r'_1,\penalty300  r'_2,\penalty300  r'_3\) von einem vierten \(r' (= r_0)\) in den Winkeln \(\varphi'_1,\penalty300  \varphi'_2,\penalty300  \varphi'_3\) geschnitten werden. Setzt man in der Relation
\[\sum \pm c_{00} \ldots c_{33} = 0 \tag{7.}\]
zwischen den Cosinus der Centralaxen dieser beiden Systeme von vier Kreisen
\[\begin{aligned} c_{00} &= r_{00} + \cos r_0 \cos r'_0 = \sin r \sin r' \cos(rr') + \cos r \cos r', \\ c_{\varkappa 0} &= r_{\varkappa 0} + \cos r_\varkappa \cos r'_0 = \sin r \sin r_\varkappa \cos \varphi_\varkappa + \cos r \cos r_\varkappa, \\ c_{0\lambda} &= r_{0\lambda} + \cos r_0 \cos r'_\lambda = \sin r' \sin r'_\lambda \cos \varphi'_\lambda + \cos r' \cos r'_\lambda, \end{aligned}\] \NFolio{F07}{210}so erhält man die Gleichung\FA{q-F07-8-83}
\[\begin{vmatrix} \cos(rr') + \cot r \cot r' & \sin r'_1 \cos \varphi'_1 + \cos r'_1 \cot r' & \ldots & \sin r'_3 \cos \varphi'_3 + \cos r'_3 \cot r' \\ \sin r_1 \cos \varphi_1 + \cos r_1 \cot r & c_{11} & \ldots & c_{13} \\ \dots & \dots & \dots & \dots \\ \sin r_3 \cos \varphi_3 + \cos r_3 \cot r & c_{31} & \ldots & c_{33} \end{vmatrix} = 0. \tag{83.}\]

Wir nehmen an, dass in keinem der beiden Systeme die Mittelpunkte der drei Kreise auf einem Hauptkreise liegen. Sind
\[a_1 = (23),\quad a_2 = (31),\quad a_3 = (12)\]
die Centralaxen im ersten und \(a'_1,\penalty300  a'_2,\penalty300  a'_3\) die im zweiten Systeme, so setzen wir
\[a_{\varkappa\lambda} = \frac{\sin a_\varkappa \sin a'_\lambda \cos(a_\varkappa a'_\lambda)}{mm'} \tag{84.}\]
oder
\[a_{\varkappa\lambda} = \frac{1}{\sin a'_\varkappa \sin a_\lambda} \frac{\cos(a_\varkappa a'_\lambda)}{\sin(a_\varkappa a_\lambda) \sin(a'_\varkappa a'_\lambda)} \tag{85.}\]
oder endlich
\[a_{\varkappa\lambda} = \frac{\cos(h_\varkappa h'_\lambda)}{\sin h_\varkappa \sin h'_\lambda}, \tag{86.}\]
wenn \(h_\varkappa\) und \(h'_\lambda\) in den von den Mittelpunkten gebildeten Dreiecken die zu den Seiten \(a_\varkappa\) und \(a'_\lambda\) gehörigen Höhen sind. Alsdann sind
\[\sum \pm c_{11} c_{22} c_{33} = mm' \quad\text{und}\quad \sum \pm a_{11} a_{22} a_{33} = \frac{1}{mm'}\]
reciproke Determinanten, d. h. \(a_{\varkappa\lambda} (c_{\varkappa\lambda})\) ist der Coefficient von \(c_{\varkappa\lambda} (a_{\varkappa\lambda})\) in der ersten (zweiten) Determinante, dividirt durch die ganze Determinante. Daher erhält man, indem man die Determinante \Go{de-q-F07-8-83}{(83.)} nach den in der ersten Zeile und Colonne stehenden Elementen entwickelt, die Gleichung\FA{q-F07-8-87}
\[\left\{\begin{gathered} \sum a_{\varkappa\lambda} (\sin r_\varkappa \cos \varphi_\varkappa + \cos r_\varkappa \cot r)(\sin r'_\lambda \cos \varphi'_\lambda + \cos r'_\lambda \cot r') \\ = \cos(rr') + \cot r \cot r' = \frac{\cos a}{\cos r \cos r'}, \end{gathered}\right.\text{\Sic{f070}} \tag{87.}\]
wo \(a\) die Centralaxe der beiden Kreise \(r\) und \(r'\) ist.

Sind die Winkel \(\varphi_\varkappa\) und \(\varphi'_\lambda\) alle gleich \(\frac{1}{2}\pi\), also \(r = R\) und \(r' = R'\), und ist \(A\) die Centralaxe der Kreise \(R\) und \(R'\), so ergeben sich aus den Formeln \Go{de-q-F07-8-83}{(83.)} und \Go{de-q-F07-8-87}{(87.)} die Relationen
\[\begin{vmatrix} \frac{\cos A}{\cos R \cos R'} & \cos r'_1 & \ldots & \cos r'_3 \\ \cos r_1 & c_{11} & \ldots & c_{13} \\ \dots & \dots & \dots & \dots \\ \cos r_3 & c_{31} & \ldots & c_{33} \end{vmatrix} = 0 \tag{88.}\] \NFolio{F07}{211}und\FA{q-F07-8-89}
\[\sum a_{\varkappa\lambda} \cos r'_\varkappa \cos r'_\lambda = \frac{\cos A}{\cos R \cos R'}.\text{\Sic{f071}} \tag{89.}\]

Sind die Winkel \(\varphi_\varkappa = \frac{1}{2}\pi\), die Winkel \(\varphi'_\lambda\) einander gleich, und \(r' = \frac{1}{2}\pi\), also \(r = R\) und \(\varphi'_\lambda = T'\), und ist \(B\) der Abstand des Potenzcentrums der Kreise des ersten Systems von der Aehnlichkeitsaxe der Kreise des zweiten Systems, so ist
\[\begin{vmatrix} \frac{\sin B}{\cos R \cos T'} & \sin r'_1 & \ldots & \sin r'_3 \\ \cos r_1 & c_{11} & \ldots & c_{13} \\ \dots & \dots & \dots & \dots \\ \cos r_3 & c_{31} & \ldots & c_{33} \end{vmatrix} = 0 \tag{90.}\]
oder\FA{q-F07-8-91}
\[\sum a_{\varkappa\lambda} \cos r_\varkappa \sin r'_\lambda = \frac{\sin B}{\cos R \cos T'}. \tag{91.}\]

Ist endlich \(C\) der Winkel, unter dem die Aehnlichkeitsaxe der Kreise des ersten die der Kreise des zweiten Systems schneidet, so ist
\[\begin{vmatrix} \frac{\cos C}{\cos T \cos T'} & \sin r'_1 & \ldots & \sin r'_3 \\ \sin r_1 & c_{11} & \ldots & c_{13} \\ \dots & \dots & \dots & \dots \\ \sin r_3 & c_{31} & \ldots & c_{33} \end{vmatrix} = 0 \tag{92.}\]
oder\FA{q-F07-8-93}
\[\sum a_{\varkappa\lambda} \sin r_\varkappa \sin r'_\lambda = \frac{\cos C}{\cos T \cos T'}. \tag{93.}\]

Mit Hülfe der Formel \Go{de-q-F07-8-89}{(89.)} kann man die Gleichung \Go{de-q-F07-8-87}{(87.)} auf die Gestalt\FA{q-F07-8-94}
\[\left\{\begin{aligned} & \cot r \cot r' \operatorname{tang} R \operatorname{tang} R' \cos(RR') + \cot r \sum a_{\varkappa\lambda} \cos r_\varkappa \sin r'_\lambda \cos \varphi'_\lambda \\ & + \cot r' \sum a_{\varkappa\lambda} \sin r_\varkappa \cos \varphi_\varkappa \cos r'_\lambda + \sum a_{\varkappa\lambda} \sin r_\varkappa \cos \varphi_\varkappa \sin r'_\lambda \cos \varphi'_\lambda = \cos(rr') \end{aligned}\right. \tag{94.}\]
bringen. Nimmt man für den Kreis \(r\) den Orthogonalkreis \(R\), so ist daher\FA{q-F07-8-95}
\[\sum a_{\varkappa\lambda} \cos r_\varkappa \sin r'_\lambda \cos \varphi'_\lambda = \cot r' (\operatorname{tg} R \operatorname{tg} r' \cos(Rr') - \operatorname{tg} R \operatorname{tg} R' \cos(RR')). \tag{95.}\]

Setzt man diesen Werth in die Gleichung \Go{de-q-F07-8-94}{(94.)} ein, so ergiebt sich endlich noch\FA{q-F07-8-96}
\[\left\{\begin{aligned} & \sum a_{\varkappa\lambda} \sin r_\varkappa \cos \varphi_\varkappa \sin r'_\lambda \cos \varphi'_\lambda = \cot r \cot r' (\operatorname{tg} r \operatorname{tg} r' \cos(rr') + \\ & \operatorname{tg} R \operatorname{tg} R' \cos(RR') - \operatorname{tg} r \operatorname{tg} R' \cos(rR') - \operatorname{tg} R \operatorname{tg} r' \cos(Rr')) \end{aligned}\right. \tag{96.}\] \NFolio{F07}{212}oder
\[\sum a_{\varkappa\lambda} \sin r_\varkappa \cos \varphi_\varkappa \sin r'_\lambda \cos \varphi'_\lambda = -\operatorname{tg} R \operatorname{tg} R' \begin{vmatrix} 0 & \cot r' & \cot R' \\ \cot r & \cos(rr') & \cos(rR') \\ \cot R & \cos(Rr') & \cos(RR') \end{vmatrix}. \tag{97.}\]

Nimmt man in den Gleichungen \Go{de-q-F07-8-95}{(95.)} und \Go{de-q-F07-8-96}{(96.)} für \(r\) und \(r'\) die Radien der Berührungskreise, so werden ihre linken Seiten mit denen der Gleichungen \Go{de-q-F07-8-91}{(91.)} und \Go{de-q-F07-8-93}{(93.)} identisch. Indessen will ich auf die Relationen, die sich aus dieser Bemerkung ergeben, hier nicht näher eingehen, da sie sich alle aus den in \Go{de-F07-s5}{§. 5} entwickelten Sätzen direct beweisen lassen.

Aus den Gleichungen \Go{de-q-F07-8-91}{(91.)} und \Go{de-q-F07-8-93}{(93.)} kann noch eine andere Gruppe von Formeln hergeleitet werden, wie ich durch ein Beispiel erläutern will. Die Aehnlichkeitsaxe dreier, mit den Kreisen \(r_1,\penalty300  r_2,\penalty300  r_3\) concentrischen Kreise, deren Radien \(r_1,\penalty300  2\pi - r_2,\penalty300  2\pi - r_3\) sind, nennen wir eine innere Aehnlichkeitsaxe der Kreise \(r_1,\penalty300  r_2,\penalty300  r_3\). Schneidet sie den Kreis \(r_1\) unter dem Winkel \(T_1\), so bildet sie mit \(r_2\) und \(r_3\) den Winkel \(\pi - T_1\). Aus der Formel \Go{de-q-F07-8-91}{(91.)} ergiebt sich nun der Satz:

\emph{Sind \(B,\penalty300  B_1,\penalty300  B_2,\penalty300  B_3\) die Abstände eines beliebigen Punktes von den Aehnlichkeitsaxen \(T,\penalty300  T_1,\penalty300  T_2,\penalty300  T_3\) dreier Kreise, so ist}
\[\frac{\sin B}{\cos T} + \frac{\sin B_1}{\cos T_1} + \frac{\sin B_2}{\cos T_2} + \frac{\sin B_3}{\cos T_3} = 0. \tag{98.}\]

Daraus folgt:

\emph{Die Cosinus der Winkel, unter denen drei Kreise von zweien ihrer vier Aehnlichkeitsaxen geschnitten werden, verhalten sich wie die Sinus der Abstände derselben von dem Schnittpunkte der beiden andern Aehnlichkeitsaxen.}

\Head{\SecMark{F07-s9}{§ 9}§. 9.}
Wir lassen jetzt das zweite System von drei Kreisen mit dem ersten zusammenfallen. Werden die drei Kreise \(r_1,\penalty300  r_2,\penalty300  r_3\) von einem Kreise \(r\) in den Winkeln \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\) und von einem Kreise \(s\) in den Winkeln \(\psi_1,\penalty300  \psi_2,\penalty300  \psi_3\) geschnitten, so ist\FA{q-F07-9-99}
\[\left\{\begin{gathered} \cot r \cot s \operatorname{tg}^2 R + \cot r \sum a_{\varkappa\lambda} \cos r_\varkappa \sin r_\lambda \cos \psi_\lambda + \cot s \sum a_{\varkappa\lambda} \cos r_\varkappa \sin r_\lambda \cos \varphi_\lambda \\ + \cot r \cot s \sum a_{\varkappa\lambda} \sin r_\varkappa \cos \varphi_\varkappa \sin r_\lambda \cos \psi_\lambda = \cos(rs), \end{gathered}\right.\text{\Sic{f072}} \tag{99.}\]
oder, indem man die beiden ersten Summen mit Hülfe der Formel \Go{de-q-F07-8-95}{(95.)} eliminirt,\NFolio{F07}{213}
\[\left\{\begin{gathered} \sum a_{\varkappa\lambda} \sin r_\varkappa \cos \varphi_\varkappa \sin r_\lambda \cos \psi_\lambda \\ = \cos(rs) + \operatorname{tg}^2 R \cot r \cot s - \operatorname{tg} R (\cot r \cos(sR) + \cot s \cos(rR)). \end{gathered}\right. \tag{100.}\]

Man kann jene beiden Summen noch auf eine andere Art eliminiren. Lässt man nämlich die beiden Kreise \(r\) und \(s\) zusammenfallen, so erhält man zur Berechnung des Radius eines Kreises, welcher drei gegebene Kreise unter den Winkeln \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\) schneidet, die quadratische Gleichung
\[\cot^2 r \operatorname{tg}^2 R + 2 \cot r \sum a_{\varkappa\lambda} \cos r_\varkappa \sin r_\lambda \cos \varphi_\lambda + \sum a_{\varkappa\lambda} \sin r_\varkappa \cos \varphi_\varkappa \sin r_\lambda \cos \varphi_\lambda = 1. \tag{101.}\]

Werden ihre Wurzeln mit \(r\) und \(2\pi - r'\) bezeichnet, sind also \(r\) und \(r'\) die Radien zweier conjugirten Schnittkreise, so ist daher
\[\sum a_{\varkappa\lambda} \cos r_\varkappa \sin r_\lambda \cos \varphi_\lambda = \operatorname{tg}^2 R \frac{\cot r' - \cot r}{2} \tag{102.}\]
und
\[\sum a_{\varkappa\lambda} \cos r_\varkappa \sin \varphi_\varkappa \cos r_\lambda \sin \varphi_\lambda = 1 - \operatorname{tg}^2 R \cot r \cot r'.\text{\Sic{f073}} \tag{103.}\]
Mit Hülfe der Relation (102.) kann man die Gleichung \Go{de-q-F07-9-99}{(99.)} auf die Form
\[\sum a_{\varkappa\lambda} \sin r_\varkappa \cos \varphi_\varkappa \sin r_\lambda \cos \psi_\lambda = \cos(rs) - \operatorname{tg}^2 R \frac{\cot r \cot s' + \cot s \cot r'}{2} \tag{104.}\]
bringen. Daraus folgt, indem man \(s = R\) setzt,
\[\cos(rR) = \operatorname{tg} R \frac{\cot r + \cot r'}{2}, \tag{105.}\]
eine Relation, mittelst deren jede der beiden Formeln (100.) und (104.) aus der andern abgeleitet werden kann. Ferner ergiebt sich aus der Gleichung (104.) der Satz:

\emph{Der Winkel zweier Schnittkreise von drei gegebenen Kreisen ist gleich dem Winkel der beiden conjugirten Schnittkreise.}

Aus den hier entwickelten Formeln lassen sich alle in \Go{de-F07-s5}{§. 5} erhaltenen Resultate von neuem ableiten, wobei sich eine grosse Anzahl von metrischen Relationen für die dort behandelte Figur ergeben. Ich will hier nur einzelne Hauptpunkte herausgreifen.

Zu drei gegebenen Kreisen \(r_1,\penalty300  r_2,\penalty300  r_3\) construire man drei Hülfskreise \(r'_1,\penalty300  r'_2,\penalty300  r'_3\), die Enveloppen der Sehnen, welche die drei gegebenen Kreise bezüglich unter den Winkeln \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\) schneiden. Dann ist
\[\sin r_\varkappa \cos \varphi_\varkappa = \sin r'_\varkappa, \tag{55.}\]
und daher nimmt die Gleichung (101.) die Form an
\[\cot^2 r \operatorname{tg}^2 R + 2 \cot r \sum a_{\varkappa\lambda} \cos r_\varkappa \sin r'_\lambda + \sum a_{\varkappa\lambda} \sin r'_\varkappa \sin r'_\lambda = 1.\]
Ist \(B\) der Abstand des Potenzcentrums der gegebenen Kreise von der Aehnlichkeitsaxe \NFolio{F07}{214}\(T'\) der Hülfskreise, so ist demnach in Folge der Formeln \Go{de-q-F07-8-91}{(91.)} und \Go{de-q-F07-8-93}{(93.)}
\[\cot^2 r \operatorname{tang}^2 R + 2 \cot r \frac{\sin B}{\cos R \cos T'} + \operatorname{tang}^2 T' = 0. \tag{106.}\]

Wenn es möglich sein soll, dieser Gleichung durch drei Werthe \(r\), \(s\) und \(t\) zu genügen, so müssen ihre Coefficienten verschwinden. Dies ist aber, wie leicht zu sehen, nur der Fall, wenn die Kreise \(r_1,\penalty300  r_2,\penalty300  r_3\) durch dieselben beiden Punkte gehen. Betrachten wir also die Kreise \(r,\penalty300  s,\penalty300  t\) als die gegebenen und \(r_1,\penalty300  r_2,\penalty300  r_3\) als drei Schnittkreise, so folgt daraus, dass alle Kreise, welche drei gegebene Kreise unter gleichen Winkeln schneiden, durch dieselben beiden Punkte gehen. Da zu diesen Schnittkreisen auch der Orthogonalkreis und die Aehnlichkeitsaxe der Kreise \(r,\penalty300  s,\penalty300  t\) gehören, so ergiebt sich wieder der Satz:

\emph{Alle Kreise, welche von drei gegebenen Kreisen unter gleichen Winkeln geschnitten werden, gehen durch die Schnittpunkte ihres Orthogonalkreises mit ihrer Aehnlichkeitsaxe.}

Wenn die Kreise \(r_1,\penalty300  r_2,\penalty300  r_3\) von dem Kreise \(s\) unter den Winkeln \(\psi_1,\penalty300  \psi_2,\penalty300  \psi_3\) und von dem Kreise \(s'\) unter den supplementären Winkeln geschnitten werden, so ist
\[\sum a_{\varkappa\lambda} \cos r_\varkappa \sin r_\lambda \cos \psi_\lambda = \operatorname{tang}^2 R \frac{\cot s' - \cot s}{2}. \tag{102.}\]
Ist \(s_\varkappa\) der Radius eines Kreises, welcher den Kreis \(r_\varkappa\) unter dem Winkel \(\psi_\varkappa\), \(r_\lambda\) und \(r_\mu\) aber unter den Winkeln \(\pi - \psi_\lambda\) und \(\pi - \psi_\mu\) schneidet, und ist \(s'_\varkappa\) der Radius des conjugirten Schnittkreises, so sind \(s,\penalty300  \ldots s_3,\penalty300  s',\penalty300  \ldots s'_3\) die Radien der acht Kreise, welche die drei gegebenen Kreise unter den Winkeln \(\psi_1,\penalty300  \psi_2,\penalty300  \psi_3\) schneiden, falls der Sinn, in dem die letzteren zu durchlaufen sind, unbestimmt gelassen wird. Aus der Formel (102.) ergiebt sich nun die Relation
\[\cot s + \cot s_1 + \cot s_2 + \cot s_3 = \cot s' + \cot s'_1 + \cot s'_2 + \cot s'_3. \tag{107.}\]
Insbesondere gilt der Satz:

\emph{Construirt man die acht Kreise, welche drei gegebene Kreise berühren, so ist die Summe der Cotangenten der Radien der vier Kreise, welche eine gerade Anzahl der gegebenen Kreise positiv berühren, gleich der Summe der Cotangenten der Radien der vier Kreise, welche eine ungerade Anzahl der gegebenen Kreise positiv berühren.}

\NFolio{F07}{215}Auf ähnliche Weise ergiebt sich aus der Formel (104.) die Relation
\[\left\{\begin{gathered} \cos(rs) + \cos(rs_1) + \cos(rs_2) + \cos(rs_3) \\ = \cos(rs') + \cos(rs'_1) + \cos(rs'_2) + \cos(rs'_3). \end{gathered}\right. \tag{108.}\]

\Head{\SecMark{F07-s10}{§ 10}§. 10.}
Zum Schluss erwähnen wir noch einige specielle Fälle, die man aus den entwickelten Formeln erhält, indem man die gegebenen Kreise alle oder zum Theil in Punkte oder Hauptkreise übergehen lässt.

Bilden die beiden Kreise \(r\) und \(s\) den Winkel \(\varphi\), so ist, wenn \(s\) in einen Punkt übergeht,
\[\lim \sin s \cos \varphi = -2 \cot r \sin^2 \frac{1}{2}\tau, \tag{4.}\]
wo \(\tau\) die von diesem Punkte an \(r\) gelegte Tangente ist. Daher besteht zwischen den Tangenten, welche von fünf Punkten an fünf Kreise gelegt werden können, nicht nur die Gleichung \Go{de-q-F07-4-37}{(37.)}, sondern auch nach Formel \Go{de-q-F07-3-6}{(6.)} die Relation
\[\sum \pm \sin^2 \frac{\tau_{11}}{2} \cdots \sin^2 \frac{\tau_{55}}{2} = 0. \tag{109.}\]
Reduciren sich die fünf Kreise auch auf Punkte, so ist diese Gleichung nicht verschieden von der bekannten Relation zwischen den Quadraten der Strecken, welche fünf Punkte einer Kugel mit fünf anderen Punkten derselben (oder einer anderen) Kugel verbinden.

Für zwei Systeme von vier Punkten ist nach \Go{de-q-F07-3-16}{(16.)}
\[\sum \pm \sin^2 \frac{\tau_{11}}{2} \cdots \sin^2 \frac{\tau_{44}}{2} = -\frac{1}{16}(m_1 + \cdots + m_4)(m'_1 + \cdots + m'_4), \tag{110.}\]
wie für den Fall, dass das zweite System von dem ersten nicht verschieden ist, bereits \emph{Joachimsthal} angegeben hat (B. §. 16, 7). In diesem Falle lässt sich die Determinante auf der linken Seite in vier Factoren zerlegen, und man erhält als Bedingung dafür, dass vier Punkte auf einem Kreise liegen, die Gleichung
\[\sin \frac{\tau_{12}}{2} \sin \frac{\tau_{34}}{2} \pm \sin \frac{\tau_{13}}{2} \sin \frac{\tau_{42}}{2} \pm \sin \frac{\tau_{14}}{2} \sin \frac{\tau_{23}}{2} = 0, \tag{111.}\]
welche mit dem Ptolemäischen Lehrsatze identisch ist. Dieselbe Bedingung wird durch die leicht zu verificirende Gleichung
\[m_1 + \cdots + m_4 = 0 \tag{112.}\]
ausgedrückt.

\NFolio{F07}{216}Für zwei Systeme von drei Punkten ist \Go{de-q-F07-5-30}{(30.)}
\[\sum \pm \sin^2 \frac{\tau_{11}}{2} \sin^2 \frac{\tau_{22}}{2} \sin^2 \frac{\tau_{33}}{2} = \frac{1}{8} m \operatorname{tang} R\; m' \operatorname{tang} R' \cos(RR'), \tag{113.}\]
wo \(R\) und \(R'\) die Radien der umgeschriebenen Kreise der von den beiden Punktgruppen gebildeten Dreiecke sind. Fallen die beiden Systeme zusammen, so geht diese Formel in eine bekannte Gleichung über (vgl. \Go{de-F07-s6}{§. 6}).

Sind \(p_1,\penalty300  p_2,\penalty300  p_3\) die Abstände dreier Punkte von einem Hauptkreise und \(p'_1,\penalty300  p'_2,\penalty300  p'_3\) die dreier anderen Punkte von einem anderen Hauptkreise, so findet man nach Formel \Go{de-q-F07-8-96}{(96.)} den von diesen beiden Hauptkreisen gebildeten Winkel \(\varphi\) aus der Gleichung
\[\sum a_{\varkappa\lambda} \sin p_\varkappa \sin p'_\lambda = \cos \varphi. \tag{114.}\]
Werden die Seiten eines Dreiecks von einem Kreise \(r\) in den Winkeln \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\) und die eines anderen Dreiecks von einem Kreise \(r'\) in den Winkeln \(\varphi'_1,\penalty300  \varphi'_2,\penalty300  \varphi'_3\) geschnitten, und ist \(a\) die Centralaxe der beiden Kreise, so ist nach \Go{de-q-F07-10-87}{(87.)}
\[\sum a_{\varkappa\lambda} \cos \varphi_\varkappa \cos \varphi'_\lambda = \frac{\cos a}{\cos r \cos r'},\text{\Sic{f074}} \tag{115.}\]
wo sich die Ausdrücke \(a_{\varkappa\lambda}\) auf die beiden Gruppen von Punkten beziehen, welche von den Polen der Dreiecksseiten gebildet werden. Daraus ergeben sich die bekannten Gleichungen für die Radien der einem sphärischen Dreieck ein- und angeschriebenen Kreise.

\Head{\SecMark{F07-h545}{II. Relationen in Systemen von Kugeln, Punkten und Ebenen}II.}
\Head{Relationen in Systemen von Kugeln, Punkten und Ebenen.}
\Head{\SecMark{F07-h547}{§ 1}§. 1.}
Unter dem Winkel \(\varphi\) zweier Kugeln mit reellen Radien \(r\) und \(s\) und einer reellen Schnittcurve verstehen wir den Winkel zweier nach demselben Punkte der Schnittcurve führenden Radien oder dessen Nebenwinkel, je nachdem \(r\) und \(s\) gleiche oder entgegengesetzte Zeichen haben. Da folglich das Quadrat der Centralaxe zweier solchen Kugeln
\[d = r^2 + s^2 - 2rs \cos \varphi \tag{1.}\]
ist, so soll der Winkel zweier Kugeln, die sich nicht in reellen Punkten schneiden, oder die selbst imaginär sind, durch diese Gleichung definirt werden. Geht die zweite Kugel in einen Punkt über, so ist
\[\lim s \cos \varphi = \frac{d - r^2}{-2r} = -\frac{t}{2r}, \tag{2.}\] \NFolio{F07}{217}wo \(t\) die Potenz des Punktes in Bezug auf die Kugel \(r\) ist. Reducirt sich auch die erste Kugel auf einen Punkt, so ist
\[\lim r s \cos\varphi = -\frac{d}{2}, \tag{3.}\]
wo \(d\) das Quadrat der Entfernung der beiden Punkte ist. Ist die zweite Kugel eine Ebene, und ist \(p\) ihr Abstand von dem Mittelpunkte der ersten Kugel, so ist
\[\cos\varphi = \frac{p}{r}. \tag{4.}\]
Geht daher die erste Kugel in einen Punkt über, so ist
\[\lim r \cos\varphi = p. \tag{5.}\]

In einem Systeme von sechs Kugeln nenne ich \(r_\varkappa\) den Radius der \(\varkappa\)\textsuperscript{ten} Kugel und \(x_\varkappa\), \(y_\varkappa\), \(z_\varkappa\) die orthogonalen Coordinaten ihres Centrums. In einem zweiten Systeme bezeichne ich die analogen Grössen mit Strichen. Ist dann \(d_{\varkappa\lambda}\) das Quadrat der Centralaxe der \(\varkappa\)\textsuperscript{ten} Kugel im ersten und der \(\lambda\)\textsuperscript{ten} im zweiten Systeme und \(\varphi_{\varkappa\lambda}\) der Winkel, unter dem sich diese beiden Kugeln schneiden, so ist
\[\begin{aligned} r_\varkappa r'_\lambda \cos\varphi_{\varkappa\lambda} &= \tfrac{1}{2}(r_\varkappa^2+r'^2_\lambda-d_{\varkappa\lambda}) \\ &= x_\varkappa x'_\lambda+y_\varkappa y'_\lambda+z_\varkappa z'_\lambda+\tfrac{1}{2}(r_\varkappa^2-x_\varkappa^2-y_\varkappa^2-z_\varkappa^2+r'^2_\lambda-x'^2_\lambda-y'^2_\lambda-z'^2_\lambda). \end{aligned}\]
Durch Multiplication der beiden identisch verschwindenden Determinanten
\[(0, x, y, z, 1, \tfrac{1}{2}(r^2-x^2-y^2-z^2))(0, x', y', z', \tfrac{1}{2}(r'^2-x'^2-y'^2-z'^2), 1)\]
ergiebt sich daher zwischen den Winkeln zweier Systeme von sechs Kugeln die Relation
\[\sum \pm \cos\varphi_{11} \ldots \cos\varphi_{66} = 0. \tag{6.}\]
Zwischen den Winkeln, in denen fünf Kugeln mit gemeinsamem Potenzcentrum von fünf beliebigen andern geschnitten werden, besteht die Gleichung\FA{q-F07-1-7}
\[\sum \pm \cos\varphi_{11} \ldots \cos\varphi_{55} = 0. \tag{7.}\]

Ferner ist (Man vergleiche zum Beweise die analogen Herleitungen auf Seite 188.) die Bedingung\FA{q-F07-1-8}
\[\sum \pm \cos\varphi_{11} \ldots \cos\varphi_{44} = 0 \tag{8.}\]
nothwendig und hinreichend dafür, dass die Orthogonalkugel \(R\) der vier Kugeln des ersten Systems mit der Orthogonalkugel \(R'\) derer des zweiten einen rechten Winkel bildet. Sie ist stets erfüllt, wenn die vier Kugeln des einen Systems dieselbe Potenzlinie haben. (D. p. 352.)

\NFolio{F07}{218}Endlich ist\FA{q-F07-1-9}
\[\sum \pm \cos\varphi_{11} \ldots \cos\varphi_{33} = 0, \tag{9.}\]
wenn die Centralebenen der beiden Systeme auf einander senkrecht stehen, was z. B. stets bewirkt werden kann, wenn die Kugeln des einen Systems dieselbe Potenzebene haben. Wir können also den Satz aussprechen:

\emph{Die Determinante, gebildet aus den Cosinus der Winkel, in denen \(n\) Kugeln von \(n\) anderen geschnitten werden, verschwindet, wenn \(n > 5\) ist, unbedingt; wenn \(n = 5\) ist, falls die fünf Kugeln des einen Systems dasselbe Potenzcentrum haben; wenn \(n = 4\) ist, falls sich die Orthogonalkugeln der beiden Systeme rechtwinklig schneiden; wenn \(n = 3\) ist, falls die Centralebenen der beiden Systeme auf einander senkrecht stehen.}

Der letzte Theil dieses Satzes ist nicht umkehrbar.

\Head{\SecMark{F07-h554}{§ 2}§. 2.}
Wir betrachten jetzt das Product der beiden Determinanten
\[(x, y, z, 1, \tfrac{1}{2}(r^2-x^2-y^2-z^2))(x', y', z', \tfrac{1}{2}(r'^2-x'^2-y'^2-z'^2), 1),\]
welches gleich
\[\sum \pm r_{11} \ldots r_{55}\]
ist, wenn
\[r_{\varkappa\lambda} = r_\varkappa r'_\lambda \cos\varphi_{\varkappa\lambda}\]
gesetzt wird.

Den ersten Factor entwickeln wir nach den in der letzten, den zweiten nach den in der vorletzten Colonne stehenden Elementen. Seien 1, 2, \(\ldots\) 5 die Mittelpunkte der fünf Kugeln des ersten Systems,
\[v_1 = (2345), \quad v_2 = (3451), \quad \ldots \quad v_5 = (1234)\]
die Volumina der von ihnen gebildeten Tetraeder, \(t_\varkappa\) die Potenz des Coordinatenanfangs, d. h. eines beliebigen Punktes, in Bezug auf die \(\varkappa\)\textsuperscript{te} Kugel.

Dann ist
\[(x, y, z, 1, \tfrac{1}{2}(r^2-x^2-y^2-z^2)) = v_1 t_1+\cdots+v_5 t_5.\text{\Sic{f075}}\]
Beschreibt man um den Coordinatenanfang eine beliebige Kugel mit dem Radius \(r\), welche die Kugeln \(r_1\), \(\ldots\) \(r_5\) unter den Winkeln \(\varphi_1\), \(\ldots\) \(\varphi_5\) schneidet, so ist in Folge der bekannten Relation\FA{q-F07-2-10b}
\[v_1+\cdots+v_5 = 0 \tag{10.}\]
der Ausdruck
\[v_1 t_1+\cdots+v_5 t_5 = v_1(t_1-r^2)+\cdots+v_5(t_5-r^2) = -2r(v_1 r_1 \cos\varphi_1+\cdots+v_5 r_5 \cos\varphi_5).\]

\NFolio{F07}{219}Daher gelangt man auf dem angedeuteten Wege zu der Formel (D. p. 364)\FA{q-F07-2-11b}
\[\left\{ \begin{gathered} \sum \pm r_{11} \ldots r_{55} \\ = -36 r r'(v_1 r_1 \cos\varphi_1+\cdots+v_5 r_5 \cos\varphi_5)(v'_1 r'_1 \cos\varphi'_1+\cdots+v'_5 r'_5 \cos\varphi'_5). \end{gathered} \right. \tag{11.}\]
Da folglich in der zu \(\sum \pm r_{11} \ldots r_{66}\) adjungirten Determinante die Elemente von je zwei parallelen Reihen proportional sind, so verschwindet dieselbe identisch, und daher ist auch ihre fünfte Wurzel
\[\sum \pm r_{11} \ldots r_{66} = 0. \tag{6.}\]

Aus der Gleichung \Go{de-q-F07-2-11b}{(11.)} ergiebt sich der Satz:

\emph{Sind \(v_1\), \(\ldots\) \(v_5\) die Volumina der von den Mittelpunkten fünf gegebener Kugeln \(r_1\), \(\ldots\) \(r_5\) gebildeten Tetraeder und \(\varphi_1\), \(\ldots\) \(\varphi_5\) die Winkel, unter denen dieselben von einer willkürlichen Kugel \(r\) geschnitten werden, so ist der Ausdruck}
\[r(v_1 r_1 \cos\varphi_1+\cdots+v_5 r_5 \cos\varphi_5) = k \tag{12.}\]
\emph{von der Lage und Grösse dieser Kugel unabhängig.}

In Folge dessen verschwindet der Ausdruck, wenn die fünf gegebenen Kugeln dieselbe Orthogonalkugel haben, da seine Glieder einzeln verschwinden, wenn man für \(r\) die Orthogonalkugel wählt. Somit ergiebt sich aus der Identität \Go{de-q-F07-2-11b}{(11.)} wieder die Bedingungsgleichung \Go{de-q-F07-2-7}{(7.)}.

Wenn die fünf Kugeln kein gemeinsames Potenzcentrum haben, und \(R_\varkappa\) der Radius der Kugel ist, welche sie alle mit Ausnahme der \(\varkappa\)\textsuperscript{ten} rechtwinklig schneidet, so erhält man, indem man den willkürlichen Punkt mit dem Mittelpunkte der Kugel \(R_\varkappa\) zusammenfallen lässt,
\[r(v_1 r_1 \cos\varphi_1+\cdots+v_5 r_5 \cos\varphi_5) = v_\varkappa r_\varkappa R_\varkappa \cos(r_\varkappa R_\varkappa),\]
wo \((r_\varkappa R_\varkappa)\) der von den Kugeln \(r_\varkappa\) und \(R_\varkappa\) gebildete Winkel ist.

Daraus geht hervor, dass der Ausdruck\FA{q-F07-2-12s}
\[v_\varkappa r_\varkappa R_\varkappa \cos(r_\varkappa R_\varkappa) = k \tag{12*.}\]
für alle Werthe des Index \(\varkappa\) denselben Werth hat.

Mit Hülfe der eben ausgeführten Umformung kann die Gleichung \Go{de-q-F07-2-11b}{(11.)} auf die Gestalt
\[\sum \pm r_{11} \ldots r_{55} = -36 r R \cos(r R) v r' R' \cos(r' R') v' \tag{13.}\]
gebracht werden, wo auf der rechten Seite der Index \(\varkappa\) weggelassen ist. Wenn daher vier Kugeln \(r_1\), \(\ldots\) \(r_4\) von einer fünften \(r(= r'_5)\) in den Winkeln \(\varphi_1\), \(\ldots\) \(\varphi_4\) und vier andere \(r'_1\), \(\ldots\) \(r'_4\), von einer fünften \(r'(= r_5)\) \NFolio{F07}{220}in den Winkeln \(\varphi'_1\), \(\ldots\) \(\varphi'_4\) geschnitten werden, so ist\FA{q-F07-2-14}
\[\begin{vmatrix} \cos(r r') & r'_1 \cos\varphi'_1 & \ldots & r'_4 \cos\varphi'_4 \\ r_1 \cos\varphi_1 & r_{11} & \ldots & r_{14} \\ \dots & \dots & \dots & \dots \\ r_4 \cos\varphi_4 & r_{41} & \ldots & r_{44} \end{vmatrix} = -36 v R v' R' \cos(r R') \cos(r' R). \tag{14.}\]
Sind die Kugeln \(r\) und \(r'\) insbesondere die Orthogonalkugeln \(R\) und \(R'\) der beiden betrachteten Systeme von vier Kugeln, so ist (D. p. 356)\FA{q-F07-2-15}
\[\sum \pm r_{11} \ldots r_{44} = -36 v v' R R' \cos(R R'). \tag{15.}\]
Lässt man die Kugeln in Punkte übergehen, so ergeben sich als specielle Fälle dieser Relation die von Herrn \emph{Siebeck} (dieses Journal Bd. 62) entwickelten Sätze über das Product zweier Tetraedervolumina mit den Radien ihrer umgeschriebenen Kugeln. Durch Division der Formeln \Go{de-q-F07-2-15}{(15.)} und \Go{de-q-F07-2-14}{(14.)} ergiebt sich\FA{q-F07-2-16}
\[\frac{\sum \pm \cos\varphi_{11} \ldots \cos\varphi_{44}}{\sum \pm \cos\varphi_{11} \ldots \cos\varphi_{55}} = \frac{\cos(R_5 R'_5)}{\cos(r_5 R_5) \cos(r'_5 R'_5)}. \tag{16.}\]
In der Gleichung \Go{de-q-F07-2-15}{(15.)} wählen wir zur vierten Kugel des zweiten (ersten) Systems die Centralebene der drei ersten Kugeln des ersten (zweiten) Systems. Ist \(a(a')\) der Inhalt des von den Mittelpunkten der drei ersten Kugeln des ersten (zweiten) Systems gebildeten Dreiecks und \(\varphi\) der Winkel \((aa')\), so ist
\[\lim \frac{v}{r'_4} = 3a \cos\varphi \quad \text{und} \quad \lim \frac{v'}{r_4} = 3a' \cos\varphi.\text{\Sic{f076}\Sic{f077}}\]
Ist \(P(P')\) der Punkt, in dem die Potenzlinie der drei Kugeln des ersten (zweiten) Systems von der Centralebene der drei Kugeln des zweiten (ersten) geschnitten wird, \(t(t')\) die gemeinschaftliche Potenz des Punktes \(P(P')\) in Bezug auf die Kugeln des ersten (zweiten) Systems und \(d\) das Quadrat der Entfernung der Punkte \(P\) und \(P'\), so ist
\[-2 R R' \cos(R R') = d-t-t'\]
und daher
\[\sum \pm r_{11} r_{22} r_{33} = 2aa' \cos(aa')(d-t-t'). \tag{17.}\]

Zum Schluss erwähnen wir noch einige Folgerungen, die sich aus dem in diesem Paragraphen gefundenen Satze\FA{q-F07-2-12c}
\[v_1 r_1 \cos\varphi_1+\cdots+v_5 r_5 \cos\varphi_5 = \frac{k}{r} \tag{12.}\]
ziehen lassen, wo \(k\) eine von der Lage und Grösse der Kugel \(r\) unabhängige \NFolio{F07}{221}Constante bezeichnet. Aus der Formel \Go{de-q-F07-2-12s}{(12*.)} und aus der Identität \Go{de-q-F07-2-10b}{(10.)} ergiebt sich
\[\frac{1}{r_1 R_1 \cos(r_1 R_1)}+\cdots+\frac{1}{r_5 R_5 \cos(r_5 R_5)} = 0. \tag{18.}\]
Nimmt man für die Kugel \(r\) eine Ebene und bezeichnet man ihren Abstand von dem Mittelpunkt der Kugel \(r_\varkappa\) mit \(p_\varkappa\), so ist \(r_\varkappa \cos\varphi_\varkappa = p_\varkappa\) und daher folgt aus Formel \Go{de-q-F07-2-12c}{(12.)}
\[v_1 p_1+\cdots+v_5 p_5 = 0, \tag{19.}\]
wie man direct beweist, indem man diese Ebene zur \(yz\)-Ebene macht und die Determinante
\[(x, 1, x, y, z) = 0\]
nach den in der ersten Colonne stehenden Elementen entwickelt.

Ist die willkürliche Ebene die Aehnlichkeitsebene \(T_5\) der vier ersten Kugeln, d. h. die Ebene, welche diese vier Kugeln alle unter demselben Winkel \(T_5\) schneidet, so ist
\[v_1 r_1+\cdots+v_5 r_5 = v_5 r_5+\frac{v_1 p_1+\cdots+v_4 p_4}{\cos T_5} = v_5 r_5\left(1-\frac{\cos(r_5 T_5)}{\cos T_5}\right).\]
Das Zeichen \(T_5\) bedeutet zugleich die Grösse des Winkels, unter dem die vier ersten Kugeln von ihrer Aehnlichkeitsebene geschnitten werden, und die Stellung dieser Ebene, ebenso wie das Zeichen \(r\) sowohl für eine Kugel als auch für die Grösse ihres Radius gebraucht ist. Daher bedeutet \((r_5 T_5)\) den Winkel der Kugel \(r_5\) und der Ebene \(T_5\).

In Folge der eben entwickelten Gleichung haben fünf Kugeln dieselbe Aehnlichkeitsebene unter der Bedingung
\[v_1 r_1+\cdots+v_5 r_5 = 0. \tag{20.}\]

Wenn in der Relation \Go{de-q-F07-2-12c}{(12.)} die Kugel \(r\) mit der Kugel \(\varrho_5\) zusammenfällt, welche die Kugeln \(r_1\), \(\ldots\) \(r_4\) berührt, so ist mit Weglassung des Index 5
\[\frac{k}{\varrho} = v_1 r_1+\cdots+v_4 r_4+v r \cos(r \varrho) = v r\left(\cos(r \varrho)-\frac{\cos(r T)}{\cos T}\right),\]
und daher nach Formel \Go{de-q-F07-2-12s}{(12*.)}
\[R \cos(r R) = \varrho \cos(r \varrho)-\frac{\varrho}{\cos T} \cos(r T). \tag{21.}\]
Da \(R\), \(T\) und \(\varrho\) nur von der Lage und Grösse der vier ersten Kugeln abhängen, \NFolio{F07}{222}so bedeutet \(r\) in dieser Gleichung eine willkürliche Kugel. Indem man diese der Reihe nach mit \(R\), \(T\) und \(\varrho\) zusammenfallen lässt, erhält man drei Gleichungen, aus denen sich durch Elimination von \(\cos(R\varrho)\) und \(\cos(T\varrho)\) ergiebt
\[R^2 \cdot \frac{1}{\varrho^2}+\frac{2B}{\cos T} \cdot \frac{1}{\varrho}+\operatorname{tang}^2(T) = 0, \tag{22.}\]
wo \(B = R \cos(R T)\) den Abstand des Potenzcentrums von der Aehnlichkeitsebene bezeichnet.

Construirt man um die Mittelpunkte der vier ersten Kugeln vier Hülfskugeln mit den Radien
\[r'_1 = r_1 \cos\varphi_1, \quad \ldots \quad r'_4 = r_4 \cos\varphi_4,\]
so ist
\[\frac{k}{r} = v_1 r'_1+\cdots+v_4 r'_4+v_5 r_5 \cos(r r_5) = v_5 r_5\left(\cos(r r_5)-\frac{\cos(r_5 T')}{\cos(T')}\right),\]
wo \(T'\) die Aehnlichkeitsebene der Kugeln \(r'_1\), \(\ldots\) \(r'_4\) bedeutet. Eliminirt man aus dieser Gleichung und der Formel \Go{de-q-F07-2-12s}{(12*.)} die Constante \(k\), so erhält man
\[R \cos(s R) = r \cos(r s)-\frac{r}{\cos T'} \cos(s T'), \tag{21*.}\]
wo \(r_5 = s\) und \(R_5 = R\) gesetzt ist. Lässt man in dieser Relation die willkürliche Kugel \(s\) der Reihe nach mit \(R\), \(T'\) und \(r\) zusammenfallen, so erhält man drei Gleichungen, aus denen sich durch Elimination von \(\cos(r R)\) und \(\cos(r T')\) ergiebt\FA{q-F07-2-22s}
\[R^2 \cdot \frac{1}{r^2}+\frac{2B}{\cos T'} \cdot \frac{1}{r}+\operatorname{tang}^2 T' = 0, \tag{22*.}\]
wo \(B = R \cos(R T')\) den Abstand des Potenzcentrums der gegebenen Kugeln von der Aehnlichkeitsebene der Hülfskugeln bezeichnet. Auf die Gleichung \Go{de-q-F07-2-22s}{(22*.)}, welche zur Berechnung der Radien der beiden Kugeln dient, die vier gegebene Kugeln \(r_1\), \(\ldots\) \(r_4\) unter gegebenen Winkeln \(\varphi_1\), \(\ldots\) \(\varphi_4\) schneiden, komme ich unten (\Go{de-F07-s9}{§. 9}) noch einmal zurück.

Wenn in der Relation \Go{de-q-F07-2-11b}{(11.)} die fünf Kugeln in Punkte übergehen, so lautet sie
\[\sum \pm d_{11} \ldots d_{55} = 288(v_1 d_1+\cdots+v_5 d_5)(v'_1 d'_1+\cdots+v'_5 d'_5), \tag{23.}\]
wo \(d_1\), \(\ldots\) \(d_5\) (\(d'_1\), \(\ldots\) \(d'_5\)) die Quadrate der Abstände eines beliebigen Punktes von den fünf Punkten des ersten (zweiten) Systems bedeuten. Daraus ergiebt sich der Satz:

\NFolio{F07}{223}\emph{Sind \(v_1\), \(\ldots\) \(v_5\) die Volumina der von fünf Punkten gebildeten Tetraeder, und ist \(d_\varkappa\) das Quadrat der Entfernung eines beliebigen Punktes vom \(\varkappa\)\textsuperscript{ten} Punkte, so ist der Ausdruck}
\[v_1 d_1+\cdots+v_5 d_5 = k\]
\emph{von der Lage dieses Punktes unabhängig und verschwindet, wenn die fünf Punkte auf einer Kugel liegen.}

Diesen Satz hat \emph{Möbius} im 26. Bande dieses Journals aus der von \emph{Lagrange} entdeckten Eigenschaft des Schwerpunktes abgeleitet. Lässt man den willkürlichen Punkt mit dem Mittelpunkt der dem Tetraeder \(v_5\) umschriebenen Kugel \(R_5\) zusammenfallen, so erhält man
\[k = (v_1+\cdots+v_4)R^2+v_5 d_5 = v_5(d_5-R_5^2) = v_5 t_5,\text{\Sic{f078}}\]
wo \(t_5\) die Potenz des fünften Punktes in Bezug auf die Kugel \(R_5\) bedeutet. Daraus folgt (vergl. \emph{Bauer}, Bemerkungen über einige Determinanten geometrischer Bedeutung, Sitzungsberichte d. math. phys. Classe d. Acad. d. Wissenschaften zu München, Jahrgang 1872, p. 351):

\emph{In einem System von fünf Punkten ist das Product aus dem Volumen des von irgend vier derselben gebildeten Tetraeders und der Potenz des fünften in Bezug auf die diesem Tetraeder umschriebene Kugel constant.}

Aus der Gleichung \(t_1 v_1 = \cdots = t_5 v_5\) und der Formel \Go{de-q-F07-2-10b}{(10.)} folgt
\[\frac{1}{t_1}+\cdots+\frac{1}{t_5} = 0,\]

D. h. \emph{Die Summe der reciproken Potenzen jedes von fünf gegebenen Punkten in Bezug auf die durch die vier anderen gehende Kugel ist gleich Null.}

\Head{\SecMark{F07-h576}{§ 3}§. 3.}
Wenn in der Formel \Go{de-q-F07-1-9}{(9.)} die drei Kugeln \(r_1\), \(r_2\), \(r_3\) dieselbe Potenzebene haben, \(r'_1\) und \(r'_2\) mit \(r_1\) und \(r_2\) zusammenfallen, \(r'_3\) aber eine beliebige Kugel ist, die mit \(r_1\), \(r_2\), \(r_3\) die Winkel \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) bildet, so ist
\[\begin{vmatrix} 1 & \cos(r_1 r_2) & \cos\varphi_1 \\ \cos(r_2 r_1) & 1 & \cos\varphi_2 \\ \cos(r_3 r_1) & \cos(r_3 r_2) & \cos\varphi_3 \end{vmatrix} = 0,\]
oder nach Unterdrückung des Factors \(\sin(r_1 r_2)\)
\[\sin(r_2 r_3) \cos\varphi_1+\sin(r_3 r_1) \cos\varphi_2+\sin(r_1 r_2) \cos\varphi_3 = 0, \tag{24.}\]
wo man für \((r_2 r_3)\), \((r_3 r_1)\) und \((r_1 r_2)\), um sie von ihren Ergänzungen zu \(2\pi\) \NFolio{F07}{224}zu unterscheiden, die Winkel der Kreise nehmen muss, in denen die drei Kugeln von einer durch ihre gemeinsame Centralaxe gehenden Ebene geschnitten werden.

Wenn in der Formel \Go{de-q-F07-1-8}{(8.)} die vier Kugeln \(r_1\), \(\ldots\) \(r_4\) dieselbe Potenzlinie haben, \(r'_1\), \(r'_2\), \(r'_3\) mit \(r_1\), \(r_2\), \(r_3\) zusammenfallen, \(r'_4\) aber eine beliebige Kugel ist, die \(r_1\), \(\ldots\) \(r_4\) in den Winkeln \(\varphi_1\), \(\ldots\) \(\varphi_4\) schneidet, so ist
\[\begin{vmatrix} 1 & \cos(r_1 r_2) & \cos(r_1 r_3) & \cos\varphi_1 \\ \cos(r_2 r_1) & 1 & \cos(r_2 r_3) & \cos\varphi_2 \\ \cos(r_3 r_1) & \cos(r_3 r_2) & 1 & \cos\varphi_3 \\ \cos(r_4 r_1) & \cos(r_4 r_2) & \cos(r_4 r_3) & \cos\varphi_4 \end{vmatrix} = 0.\]
oder nach Unterdrückung des Factors \(\sin(r_1 r_2 r_3)\)
\[\left\{ \begin{aligned} \sin(r_4 r_3 r_2) \cos\varphi_1+\sin(r_4 r_1 r_3) \cos\varphi_2+\sin(r_4 r_2 r_1) \cos\varphi_3 & \\ +\sin(r_1 r_2 r_3) \cos\varphi_4 = 0. & \end{aligned} \right. \tag{25.}\]
Hier bedeutet \(\sin(r_1 r_2 r_3)\) den Sinus der von den drei Radien gebildeten Ecke, welche einen der beiden gemeinsamen Schnittpunkte der vier gegebenen Kugeln mit den Mittelpunkten der Kugeln \(r_1\), \(r_2\), \(r_3\) verbinden. Vertauscht man den einen Schnittpunkt mit dem andern, so wechselt \(\sin(r_1 r_2 r_3)\) das Zeichen. Die vier in der letzten Formel vorkommenden Sinus beziehen sich alle auf denselben Schnittpunkt.

Werden fünf Kugeln mit gemeinsamem Potenzcentrum von fünf beliebigen andern geschnitten, so ist nach Formel \Go{de-q-F07-1-7}{(7.)}
\[\begin{vmatrix} r_{11} & \ldots & r_{14} & r_1 \cos\varphi_1 \\ \dots & \dots & \dots & \dots \\ r_{51} & \ldots & r_{54} & r_5 \cos\varphi_5 \end{vmatrix} = 0,\]
wo \(\varphi_\varkappa\) für \(\varphi_{\varkappa 5}\) geschrieben ist. Entwickelt man diese Determinante mit Hülfe der Relation \Go{de-q-F07-3-15}{(15.)} nach den in der letzten Colonne stehenden Elementen, so erhält man nach Unterdrückung des Factors \(-36 R v'_5 R'_5 \cos(R R'_5)\) die Gleichung
\[v_1 r_1 \cos\varphi_1+\cdots+v_5 r_5 \cos\varphi_5 = 0, \tag{26.}\]
die oben aus der Beziehung \Go{de-q-F07-2-12c}{(12.)} abgeleitet worden ist.

Werden fünf Kugeln \(r_1\), \(\ldots\) \(r_5\) von einer sechsten \(r\) in den Winkeln \(\varphi_1\), \(\ldots\) \(\varphi_5\) und fünf andere Kugeln \(r'_1\), \(\ldots\) \(r'_5\) von einer sechsten \(r'\) in den Winkeln \(\varphi'_1\), \(\ldots\) \(\varphi'_5\) geschnitten, so hat man nach Formel \Go{de-q-F07-3-6}{(6.)} zur Berechnung des Winkels \((r r') = \varphi\) die Gleichung\NFolio{F07}{225}
\[\begin{vmatrix} \cos\varphi & \cos\varphi'_1 & \ldots & \cos\varphi'_5 \\ \cos\varphi_1 & \cos\varphi_{11} & \ldots & \cos\varphi_{15} \\ \dots & \dots & \dots & \dots \\ \cos\varphi_5 & \cos\varphi_{51} & \ldots & \cos\varphi_{55} \end{vmatrix} = 0.\]
Entwickelt man diese Determinante mit Hülfe der Formel \Go{de-q-F07-3-16}{(16.)} nach den in der ersten Zeile und Colonne stehenden Elementen, so erhält man die Gleichung\FA{q-F07-3-27b}
\[\cos\varphi = \sum \frac{\cos(R_\varkappa R'_\lambda)}{\cos(r_\varkappa R_\varkappa) \cos(r'_\lambda R'_\lambda)} \cos\varphi_\varkappa \cos\varphi'_\lambda. \tag{27.}\]
Wenn insbesondere die Kugeln des zweiten Systems die des ersten, jedes Mal mit Ausnahme von einer, rechtwinklig schneiden, so ist
\[\cos\varphi = \sum \frac{\cos\varphi_\varkappa \cos\varphi'_\varkappa}{\cos(r_\varkappa R_\varkappa)}. \tag{28.}\]
Construirt man zu einem System von sechs Kugeln ein zweites, dessen Kugeln die des ersten, jedes Mal mit Ausschluss von einer, unter gleichen Winkeln \((\varphi_\varkappa)\) schneiden, und bezeichnet man den Winkel \((r_\varkappa r'_\varkappa)\) mit \(\psi_\varkappa\), so ist
\[\sum \frac{\cos\varphi_\varkappa}{\cos\varphi_\varkappa-\cos\psi_\varkappa} = 1. \tag{29.}\]

Wenn die Kugel \(r\) die fünf Kugeln \(r_1\), \(\ldots\) \(r_5\) unter demselben Winkel \(\varphi\) schneidet, so erhält man aus Formel \Go{de-q-F07-3-27b}{(27.)} zur Berechnung dieses Winkels die Gleichung
\[\frac{1}{\cos^2\varphi} = \sum \frac{\cos(R_\varkappa R_\lambda)}{\cos(r_\varkappa R_\varkappa) \cos(r_\lambda R_\lambda)}. \tag{30.}\]
Durch directe Anwendung der Formel \Go{de-q-F07-3-6}{(6.)} findet man für \(\varphi\) die Gleichung\FA{q-F07-3-31b}
\[3k \operatorname{tang}\varphi = 2r_1 \ldots r_5 \sqrt{\left(-2 \sum \pm \sin^2 \frac{\varphi_{11}}{2} \cdots \sin^2 \frac{\varphi_{55}}{2}\right)}, \tag{31.}\]
in der \(k\) dieselbe Bedeutung hat, wie in Gleichung \Go{de-q-F07-2-12c}{(12.)}. Für den Radius \(r\) findet man aus \Go{de-q-F07-2-12c}{(12.)}
\[r = \frac{k}{\cos\varphi(v_1 r_1+\cdots+v_5 r_5)}. \tag{32.}\]

Aus \Go{de-q-F07-3-31b}{(31.)} folgt, dass fünf Kugeln von derselben Kugel berührt werden unter der Bedingung (D. p. 369)
\[\sum \pm \sin^2 \frac{\varphi_{11}}{2} \cdots \sin^2 \frac{\varphi_{55}}{2} = 0. \tag{31*.}\]

Wenn der Cosinus des Winkels, den zwei Kugeln bilden, gleich 1 \NFolio{F07}{226}ist, so sagen wir, dass die Kugeln sich berühren. Ist \(\varrho\) eine Berührungskugel der Kugeln \(r_1\), \(\ldots\) \(r_4\), so ist nach Formel \Go{de-q-F07-3-14}{(14.)}
\[\begin{vmatrix} 1 & 1 & \ldots & 1 \\ 1 & \cos\varphi_{11} & \ldots & \cos\varphi_{14} \\ \dots & \dots & \dots & \dots \\ 1 & \cos\varphi_{41} & \ldots & \cos\varphi_{44} \end{vmatrix} = -\left(\frac{6v R \cos(R\varrho)}{r_1 \ldots r_4}\right)^2\]
oder unter Anwendung der in I. \Go{de-F07-s6}{§. 6} gebrauchten Umformung
\[\left\{ \begin{gathered} 3v R \cos(R\varrho) \\ = 2r_1 \ldots r_4 \sqrt{-\Pi\left(\sin\frac{\varphi_{12}}{2} \sin\frac{\varphi_{34}}{2} \pm \sin\frac{\varphi_{13}}{2} \sin\frac{\varphi_{42}}{2} \pm \sin\frac{\varphi_{14}}{2} \sin\frac{\varphi_{23}}{2}\right)}. \end{gathered} \right. \tag{33.}\]

\Head{\SecMark{F07-h584}{§ 4}§. 4.}
Unter dem Innern einer Kugel verstehen wir den Raum, in welchem ihr Centrum liegt, oder den, in welchem es nicht liegt, je nachdem ihr Radius positiv oder negativ ist. Die innere Normale betrachten wir als die positive Normale sowohl der Kugel als ihrer Berührungsebene in dem Fusspunkte. Der Winkel zweier Kugeln ist der Winkel ihrer positiven Normalen in einem gemeinschaftlichen Punkte. Zwei auf einander liegende Ebenen nennen wir nur dann zusammenfallend, wenn ihre positiven Normalen gleiche (nicht entgegengesetzte) Richtungen haben. Diesen Definitionen gemäss umhüllen die gemeinsamen Berührungsebenen zweier Kugeln nicht zwei, sondern nur einen Berührungskegel, dessen Spitze der Aehnlichkeitspunkt der beiden Kugeln ist. Ferner haben drei Kugeln nur eine Aehnlichkeitsaxe, die gerade Linie, welche sie unter gleichen Winkeln schneidet, und vier Kugeln nur eine Aehnlichkeitsebene, die Ebene, welche mit ihnen gleiche Winkel bildet.

Ist \(t\) das Quadrat der gemeinsamen Tangente zweier Kugeln \(r\) und \(s\), \(\varphi\) ihr Winkel und \(d\) das Quadrat ihrer Centralaxe, so ist ganz allgemein
\[t = d-(r-s)^2 = 4rs \sin^2 \tfrac{1}{2}\varphi. \tag{34.}\]

Ist die erste Kugel ein Punkt, so ist \(t\) dessen Potenz in Bezug auf die andere Kugel. Sind beide Kugeln Punkte, so ist \(t\) das Quadrat ihrer Entfernung. Ist \(s\) eine Ebene und \(p\) ihr Abstand von dem Centrum von \(r\), so ist
\[\lim \frac{t}{s} = 4r \sin^2 \tfrac{1}{2}\varphi = 2(r-p). \tag{35.}\]
Geht \(r\) in einen Punkt über, so ist daher
\[\lim \frac{t}{s} = -2p. \tag{36.}\] \NFolio{F07}{227}Sind \(r\) und \(s\) Ebenen, so ist
\[\lim \frac{t}{rs} = 4 \sin^2 \tfrac{1}{2}\varphi. \tag{37.}\]

Ist in zwei Systemen von sechs Kugeln \(t_{\varkappa\lambda}\) das Quadrat der gemeinsamen Tangente der \(\varkappa\)\textsuperscript{ten} Kugel des ersten und der \(\lambda\)\textsuperscript{ten} des zweiten Systems, so erhält man durch Multiplication der beiden Determinanten
\[
\]
zwischen den gemeinsamen Tangenten zweier Systeme von sechs Kugeln die Gleichung (D. p. 366)
\[%
 = 0. \tag{38.}\]

Für zwei Systeme von fünf Kugeln ergiebt sich durch Multiplication der Determinanten
\[%
 = 576(v_1 r_1+\cdots+v_5 r_5)(v'_1 r'_1+\cdots+v'_5 r'_5). \tag{39.}\]

Nun ist aber mit Weglassung des Index 5
\[v_1 r_1+\cdots+v_5 r_5 = v r\left(1-\frac{\cos(r T)}{\cos T}\right),\]
wo \(T\) die Aehnlichkeitsebene der vier ersten Kugeln ist. Daher nimmt die Gleichung \Go{de-q-F07-4-39b}{(39.)} die Gestalt an\FA{q-F07-4-40b}
\[%
 = 576 v v' r r'\left(1-\frac{\cos(r T)}{\cos T}\right)\left(1-\frac{\cos(r' T')}{\cos T'}\right). \tag{40.}\] \NFolio{F07}{228}Die Determinante, welche man durch Zusammensetzung der beiden Systeme von Elementen
\[%
\text{\Sic{f079}}\]
erhält, ist gleich der Summe von sechs Determinantenproducten, von denen die beiden letzten verschwinden. Das vierte hat den Werth \(-36vv'\) und die Summe der drei ersten ist unter Anwendung der Bezeichnungen des \Go{de-F07-s8}{§. 8} gleich \(36vv' \sum a_{\varkappa\lambda} r_\varkappa r'_\lambda\). Nun ist aber, wie wir später zeigen werden,
\[\sum a_{\varkappa\lambda} r_\varkappa r'_\lambda = \frac{\cos C}{\cos T \cos T'}, \tag{76.}\]
wo \(C\) den Winkel der beiden Aehnlichkeitsebenen \(T\) und \(T'\) bezeichnet. Daher gelangen wir zu dem Resultate\FA{q-F07-4-41b}
\[\begin{vmatrix} 0 & 1 & \ldots & 1 \\ 1 & t_{11} & \ldots & t_{14} \\ \dots & \dots & \dots & \dots \\ 1 & t_{41} & \ldots & t_{44} \end{vmatrix} = 288vv'\left(1-\frac{\cos C}{\cos T \cos T'}\right). \tag{41.}\]
Aus der Gleichung \Go{de-q-F07-4-40b}{(40.)} ergiebt sich zwischen den Tangenten, welche fünf Kugeln mit derselben Aehnlichkeitsebene mit fünf beliebigen anderen gemeinsam haben, die Beziehung
\[\begin{vmatrix} 0 & 1 & \ldots & 1 \\ 1 & t_{11} & \ldots & t_{15} \\ \dots & \dots & \dots & \dots \\ 1 & t_{51} & \ldots & t_{55} \end{vmatrix} = 0. \tag{42.}\]

Wenn in der Formel \Go{de-q-F07-4-41b}{(41.)} die Mittelpunkte der vier Kugeln des ersten Systems auf einer Ebene liegen, so ist \(v = 0\), gleichzeitig aber \(\cos T = 0\) ausser in dem Falle, wo die vier Kugeln dieselbe Aehnlichkeitsaxe haben, und wo \(T\) unbestimmt ist. Zwischen den Tangenten, welche vier Kugeln mit derselben Aehnlichkeitsaxe mit vier beliebigen anderen Kugeln gemeinsam haben, besteht daher die Relation
\[\begin{vmatrix} 0 & 1 & \ldots & 1 \\ 1 & t_{11} & \ldots & t_{14} \\ \dots & \dots & \dots & \dots \\ 1 & t_{41} & \ldots & t_{44} \end{vmatrix} = 0. \tag{43.}\] \NFolio{F07}{229}Wenn in diesem Falle die drei ersten Kugeln des ersten Systems denselben Aehnlichkeitspunkt haben, so kann für \(r_4\) jede beliebige Kugel genommen werden. Wählt man dafür die gemeinsame Berührungsebene der drei ersten Kugeln des zweiten Systems, so erhält man die Relation
\[\begin{vmatrix} 0 & 1 & \ldots & 1 \\ 1 & t_{11} & \ldots & t_{13} \\ \dots & \dots & \dots & \dots \\ 1 & t_{31} & \ldots & t_{33} \end{vmatrix} = 0. \tag{44.}\]

\Head{\SecMark{F07-h592}{§ 5}§. 5.}
Zwischen den Winkeln, in denen vier gegebene Kugeln von vier andern geschnitten werden, möge die Beziehung\FA{q-F07-5-45}
\[\cos\varphi_{\varkappa 4} = k_1 \cos\varphi_{\varkappa 1}+k_2 \cos\varphi_{\varkappa 2}+k_3 \cos\varphi_{\varkappa 3} \tag{45.}\]
bestehen, wo \(k_1\), \(k_2\), \(k_3\) drei von \(\varkappa\) unabhängige Parameter sind. Alsdann ist
\[\sum \pm \cos\varphi_{11} \ldots \cos\varphi_{44} = 0\]
und daher nach Formel \Go{de-q-F07-2-15}{(15.)} \(\cos(R R') = 0\). Daher ist \(R'\) die Orthogonalkugel der vier Kugeln \(r'_1\), \(r'_2\), \(r'_3\) und \(R\), bleibt also ungeändert, wenn \(r'_4\) gemäss der Bedingung \Go{de-q-F07-5-45}{(45.)} variirt.

\emph{Alle Kugeln, welche vier gegebene Kugeln unter Winkeln schneiden, deren Cosinus dieselben vier homogenen linearen Functionen von den Cosinus der Winkel sind, in denen die vier gegebenen Kugeln von drei bestimmten Kugeln geschnitten werden, haben mit der Orthogonalkugel der gegebenen Kugeln dasselbe Potenzcentrum.}

Ist die Kugel \(r'_4\) willkürlich und ist\FA{q-F07-5-46}
\[\cos\varphi_\varkappa = k_1 \cos\varphi_{\varkappa 1}+k_2 \cos\varphi_{\varkappa 2},\text{\Sic{f080}} \tag{46.}\]
so ist wieder \(\cos(R R') = 0\), und daher schneidet jede Kugel \(R'\), welche mit \(r'_1\), \(r'_2\), \(r'_3\) einen rechten Winkel bildet, auch \(R\) orthogonal oder die Kugeln \(r'_1\), \(r'_2\), \(r'_3\) und \(R\) haben dieselbe Potenzlinie. Da diese schon durch die Kugeln \(r'_1\), \(r'_2\) und \(R\) bestimmt ist, so erhält man, indem man die Kugel \(r'_3\) gemäss der Bedingung \Go{de-q-F07-5-46}{(46.)} variiren lässt, den Satz:

\emph{Alle Kugeln, welche vier gegebene Kugeln unter Winkeln schneiden, deren Cosinus dieselben vier homogenen linearen Functionen von den Cosinus der Winkel sind, unter denen die vier gegebenen Kugeln von zwei bestimmten Kugeln geschnitten werden, gehen durch zwei feste Punkte der Orthogonalkugel der gegebenen Kugeln.}

\NFolio{F07}{230}Auf analoge Weise ergeben sich aus der Formel \Go{de-q-F07-4-41b}{(41.)} die Sätze:

\emph{Wenn die \(\varkappa\)\textsuperscript{te} von vier gegebenen Kugeln mit drei festen Kugeln die Tangenten \(\sqrt{t_{\varkappa 1}}\), \(\sqrt{t_{\varkappa 2}}\), \(\sqrt{t_{\varkappa 3}}\) und mit einer veränderlichen Kugel die Tangente \(\sqrt{t_\varkappa}\) gemeinsam hat, und wenn}
\[t_\varkappa = \frac{k_1 t_{\varkappa 1}+k_2 t_{\varkappa 2}+k_3 t_{\varkappa 3}+k_4}{k_1+k_2+k_3} \tag{47.}\]
\emph{ist, so hat die veränderliche Kugel mit den drei festen Kugeln eine feste Aehnlichkeitsebene.}

\emph{Wenn die \(\varkappa\)\textsuperscript{te} von vier gegebenen Kugeln mit zwei festen Kugeln die Tangenten \(\sqrt{t_{\varkappa 1}}\) und \(\sqrt{t_{\varkappa 2}}\) und mit einer veränderlichen Kugel die Tangente \(\sqrt{t_\varkappa}\) gemeinsam hat, und wenn}
\[t_\varkappa = \frac{k_1 t_{\varkappa 3}+k_2 t_{\varkappa 2}+k_3}{k_1+k_2}\text{\Sic{f081}} \tag{48.}\]
\emph{ist, so hat die veränderliche Kugel mit den beiden festen Kugeln eine feste Aehnlichkeitsaxe.}

Wir wenden uns jetzt zu der Lösung der beiden Probleme, eine Kugel zu finden, die vier gegebene Kugeln unter gegebenen Winkeln schneidet, oder die mit ihnen Tangenten von gegebener Länge gemeinsam hat.

Wenn in der Formel \Go{de-q-F07-2-15}{(15.)} \(r'_3\) und \(r'_4\) willkürliche Kugeln sind, so ist \(R'\) irgend eine Orthogonalkugel der Kugeln \(r'_1\) und \(r'_2\), die wir hier mit \(r\) und \(s\) bezeichnen wollen. Die Winkel \(\varphi_{\varkappa 1}\) und \(\varphi_{\varkappa 2}\) mögen \(\varphi_\varkappa\) und \(\psi_\varkappa\) heissen. Ist dann\FA{q-F07-5-49}
\[\frac{\cos\varphi_1}{\cos\psi_1} = \frac{\cos\varphi_2}{\cos\psi_2} = \frac{\cos\varphi_3}{\cos\psi_3} = \frac{\cos\varphi_4}{\cos\psi_4} = k, \tag{49.}\]
so ist \(\sum \pm \cos\varphi_{11} \ldots \cos\varphi_{44} = 0\) und daher \(\cos(R R') = 0\). Daher bildet jede Kugel \(R'\), die \(r\) und \(s\) rechtwinklig schneidet, auch mit \(R\) einen rechten Winkel, und mithin haben die Kugeln \(r\), \(s\) und \(R\) dieselbe Potenzebene. Indem man die Kugel \(s\) gemäss der Bedingung \Go{de-q-F07-5-49}{(49.)} variiren lässt, erhält man den Satz:

\emph{Alle Kugeln, welche vier gegebene Kugeln unter Winkeln von proportionalen Cosinus schneiden, gehen durch einen festen Kreis ihrer Orthogonalkugel.}

Man zeigt leicht, dass\FA{q-F07-5-50}
\[k = \frac{\sin(r R)}{\sin(s R)} = (A B C D) \tag{50.}\]
ist, wenn \(A\), \(B\), \(C\) die Mittelpunkte der Kugeln \(r\), \(s\), \(R\) und \(D\) der Aehnlichkeitspunkt der Kugeln \(r\) und \(s\) ist. Unter den Kugeln, welche \NFolio{F07}{231}durch die Schnittcurve von \(r\) und \(R\) gehen, befindet sich auch eine Ebene. Wählt man diese für die Kugel \(s\) und nennt man \(p_1\), \(\ldots\) \(p_4\) ihre Abstände von den Mittelpunkten der Kugeln \(r_1\), \(\ldots\) \(r_4\), so ist
\[\cos\psi_\varkappa = \frac{p_\varkappa}{r_\varkappa}, \quad k = \frac{r_\varkappa \cos\varphi_\varkappa}{p_\varkappa}.\]
Wir construiren vier mit den gegebenen concentrische Kugeln mit den Radien
\[r'_\varkappa = r_\varkappa \cos\varphi_\varkappa. \tag{51.}\]
Diese werden von den Ebenen umhüllt, welche die gegebenen Kugeln bezüglich unter den Winkeln \(\varphi_1\), \(\ldots\) \(\varphi_4\) schneiden. Alsdann ist
\[\frac{p_\varkappa}{r'_\varkappa} = \frac{1}{k},\]
oder die Ebene \(s\) schneidet die vier Hülfskugeln unter gleichen Winkeln und ist daher ihre Aehnlichkeitsebene.

\emph{Variiren vier Winkel so, dass sich die Verhältnisse ihrer Cosinus nicht ändern, so umhüllen die Ebenen, welche vier gegebene Kugeln bezüglich unter diesen Winkeln schneiden, vier veränderliche Kugeln mit fester Aehnlichkeitsebene, und eine Kugel, welche die gegebenen Kugeln bezüglich unter diesen Winkeln schneidet, geht durch den Schnittpunkt\Sic{f082} ihrer Orthogonalkugel mit jener Aehnlichkeitsebene.}

Ist \(F\) ein Schnittpunkt der Kugeln \(r\) und \(r_\varkappa\), die den Winkel \(\varphi_\varkappa\) bilden, so schneidet die in \(F\) an die Kugel \(r\) gelegte Berührungsebene die Kugel \(r_\varkappa\) unter dem Winkel \(\varphi_\varkappa\), ist also eine Berührungsebene der Kugel \(r'_\varkappa\). Ist daher \(\sqrt{t_\varkappa}\) der Radius des Kreises, in welchem diese Ebene die Kugel \(r_\varkappa\) schneidet, so sind \(t_1\), \(\ldots\) \(t_4\) die Quadrate der Tangenten, welche die Kugel \(r\) mit den Kugeln \(r'_1\), \(\ldots\) \(r'_4\) gemeinsam hat.

Wir brechen jetzt diese Untersuchung für einen Augenblick ab und wenden uns zur Formel \Go{de-q-F07-4-41b}{(41.)}. In dieser betrachten wir die Kugeln \(r'_1\), \(\ldots\) \(r'_4\) als gegeben, \(r_3\) und \(r_4\) als willkürlich und bezeichnen \(r_1\) und \(r_2\) mit \(r\) und \(s\), \(t_{1\varkappa}\) und \(t_{2\varkappa}\) mit \(t_\varkappa\) und \(u_\varkappa\). Ist dann\FA{q-F07-5-52}
\[t_1-u_1 = t_2-u_2 = t_3-u_3 = t_4-u_4 = k, \tag{52.}\]
so verschwindet die Determinante auf der linken Seite der Formel \Go{de-q-F07-4-41b}{(41.)} und daher ist
\[\cos C = \cos T \cos T',\]
wo \(T\) irgend eine Ebene bedeutet, welche die Kugeln \(r\) und \(s\) unter gleichen Winkeln schneidet, also durch ihren Aehnlichkeitspunkt geht. Ist \(T\) \NFolio{F07}{232}insbesondere eine ihrer gemeinsamen Berührungsebenen, so ist
\[\cos C = \cos T'.\]
Die gemeinsamen Berührungsebenen der Kugeln \(r\) und \(s\) haben also mit den gegebenen Kugeln \(r'_1\), \(\ldots\) \(r'_4\) die Aehnlichkeitsebene \(T'\) gemeinsam, d. h. sie werden von derselben unter dem Winkel \(T'\) geschnitten. Daher steht die Centralaxe der Kugeln \(r\) und \(s\) auf der Ebene \(T'\) senkrecht, und ihr gemeinsamer Berührungskegel bildet mit ihr den Winkel \(T'\). Derselbe ändert sich folglich nicht, wenn die Kugel \(r\) fest bleibt, \(s\) aber gemäss der Bedingung \Go{de-q-F07-5-52}{(52.)} variirt.

\emph{Alle Kugeln, welche mit vier gegebenen Kugeln Tangenten gemeinsam haben, deren Quadrate sich um dieselbe Grösse unterscheiden, haben denselben Aehnlichkeitspunkt, und ihre gemeinsamen Berührungsebenen haben mit den gegebenen Kugeln dieselbe Aehnlichkeitsebene.}

Eine der Gleichung \Go{de-q-F07-5-50}{(50.)} analoge Beziehung erhält man durch folgende Betrachtung. Ist \(r'\) irgend eine Kugel, welche mit den gegebenen Kugeln \(r'_1\), \(\ldots\) \(r'_4\) dieselbe Aehnlichkeitsebene hat, und sind \(t\) und \(u\) die Quadrate der Tangenten, welche die Kugeln \(r\) und \(s\) mit \(r'\) gemeinsam haben, so ist \(t-u = k\). Für \(r'\) kann man die Kugel wählen, welche durch die Schnittcurve des oben erwähnten Kegels mit der Ebene \(T'\) geht und diesen Kegel berührt, da diese, ebenso wie der Kegel die Ebene \(T'\) unter dem Winkel \(T'\) schneidet. Ist \(O\) der Schnittpunkt einer Kante des Kegels mit \(T'\) und sind \(P\) und \(Q\) ihre Berührungspunkte mit \(r\) und \(s\), so ist \(OP^2 = t\), \(OQ^2 = u\) und
\[t-u = t_\varkappa-u_\varkappa. \tag{53.}\]

Unter den Kugeln, welche jenen Kegel berühren, befindet sich auch ein Punkt \(S\), die Spitze des Kegels. Wählt man diesen für \(s\), so ist
\[u_\varkappa = d_\varkappa-r'^2_\varkappa,\]
wo \(d_\varkappa\) das Quadrat der Entfernung des Punktes \(S\) von dem Centrum des Kreises\Sic{f083} \(r'_\varkappa\) ist. Construirt man vier mit den Kugeln \(r'_\varkappa\) concentrische Kugeln, deren Radien \(r_\varkappa\) durch die Gleichung
\[r_\varkappa^2 = t_\varkappa+r'^2_\varkappa \tag{54.}\]
bestimmt sind, so ist
\[k = t_\varkappa-u_\varkappa = -(d_\varkappa-r'^2_\varkappa).\text{\Sic{f084}}\]
Es sind also die Tangenten, die sich von \(S\) an die Kugeln \(r_1\), \(\ldots\) \(r_4\) ziehen lassen, von gleicher Länge, oder \(S\) ist das Potenzcentrum der Kugeln \(r_1\), \(\ldots\) \(r_4\).

\NFolio{F07}{233}\emph{Variiren vier Strecken so, dass sich die Differenzen ihrer Quadrate nicht ändern, so beschreiben die Punkte, welche auf den Tangenten von vier gegebenen Kugeln bezüglich um diese Strecken von den Berührungspunkten entfernt liegen, vier veränderliche Kugeln mit festem Potenzcentrum; und eine Kugel, welche mit den vier gegebenen Kugeln Tangenten von der Länge dieser Strecken gemeinsam hat, berührt die durch jenes Potenzcentrum gehenden Ebenen, welche mit den gegebenen Kugeln dieselbe Aehnlichkeitsaxe\Sic{f085} haben.}

Aus den entwickelten Sätzen ergeben sich drei Constructionen der Kugel \(r\), welche vier gegebene Kugeln \(r_1\), \(\ldots\) \(r_4\) unter gegebenen Winkeln \(\varphi_1\), \(\ldots\) \(\varphi_4\) schneidet (mit vier gegebenen Kugeln \(r'_1\), \(\ldots\) \(r'_4\) Tangenten von gegebener Länge \(\sqrt{t_1}\), \(\ldots\) \(\sqrt{t_4}\) gemeinsam hat), von denen wir hier nur eine ausführen wollen.

Man construire die Hülfskugeln \(r'_1\), \(\ldots\) \(r'_4\), die Enveloppen der Ebenen, welche die gegebenen Kugeln bezüglich unter den Winkeln \(\varphi_1\), \(\ldots\) \(\varphi_4\) schneiden. (Man construire die Hülfskugeln \(r_1\), \(\ldots\) \(r_4\), die Orte der Punkte, welche auf den Tangenten der gegebenen Kugeln bezüglich um die Strecken \(\sqrt{t_1}\), \(\ldots\) \(\sqrt{t_4}\) von den Berührungspunkten entfernt liegen.) Durch das Centrum der Orthogonalkugel \(R\) der Kugeln \(r_1\), \(\ldots\) \(r_4\) lege man einen geraden Kegel, dessen Kanten mit der Aehnlichkeitsebene \(T'\) der Kugeln \(r'_1\), \(\ldots\) \(r'_4\) den Winkel \(T'\) bilden. Alsdann sind die beiden Kugeln \(r\) und \(r'\), welche diesen Kegel berühren und durch die Schnittcurve der Ebene \(T'\) mit der Kugel \(R\) gehen, die verlangten.

Die beiden mit ihnen concentrischen Kugeln, deren Radien \(r\) und \(-r'\) sind, welche also die gegebenen Kugeln unter supplementären Winkeln schneiden, nennen wir \emph{conjugirte Schnittkugeln}. Von diesen beweist man, wie in I. \Go{de-F07-s5}{§. 5} die Sätze:

\emph{Die Orthogonalkugel von vier Kugeln geht durch die Schnittcurve von je zwei conjugirten Schnittkugeln und halbirt die von ihnen gebildeten Winkel.}

\emph{Das Potenzcentrum von vier Kugeln ist der innere Aehnlichkeitspunkt von je zwei conjugirten Schnittkugeln.}

Ferner ergeben sich die Sätze:

\emph{Alle Kugeln, welche vier gegebene Kugeln unter gleichen Winkeln schneiden, gehen durch die Schnittcurve ihrer Orthogonalkugel mit ihrer Aehnlichkeitsebene.}

\emph{Alle Kugeln, welche drei gegebene Kugeln unter gleichen Winkeln schneiden, haben deren Aehnlichkeitsaxe zur Potenzlinie.}

\NFolio{F07}{234}\emph{Alle Kugeln, welche zwei gegebene Kugeln unter gleichen Winkeln schneiden, haben deren Aehnlichkeitspunkt zum Potenzcentrum.}

\emph{Alle Kugeln, welche mit vier gegebenen Kugeln Tangenten von gleicher Länge gemeinsam haben, berühren den durch deren Potenzcentrum gehenden Kegel, dessen Berührungsebenen mit den gegebenen Kugeln dieselbe Aehnlichkeitsebene haben.}

\emph{Alle Kugeln, welche mit drei gegebenen Kugeln Tangenten von gleicher Länge gemeinsam haben, haben deren Potenzlinie zur Aehnlichkeitsaxe.}

\emph{Alle Kugeln, welche mit zwei gegebenen Kugeln Tangenten von gleicher Länge gemeinsam haben, haben deren Potenzebene zur Aehnlichkeitsebene.}

Endlich ergiebt sich daraus:

\emph{Die beiden Berührungskugeln von vier gegebenen Kugeln gehen durch die Schnittcurve ihrer Orthogonalkugel mit ihrer Aehnlichkeitsebene und berühren die durch das Potenzcentrum gehenden Ebenen, welche mit den vier gegebenen Kugeln die Aehnlichkeitsebene gemeinsam haben.}

Auf dem am Ende des \Go{de-F07-s5}{§. 5}, I. angegebenen Wege ergiebt sich aus diesem Satze die \emph{Gergonne}sche Lösung des \emph{Apollonius}schen Berührungsproblems.

\Head{\SecMark{F07-h626}{§ 6}§. 6.}
Für ein System von sechs und ein zweites von fünf Kugeln erhält man durch Multiplication der Determinanten
\[\begin{vmatrix} 0 & x_1 & y_1 & z_1 & 1 & \tfrac{1}{2}(r_1^2-x_1^2-y_1^2-z_1^2) \\ 0 & x_2 & y_2 & z_2 & 1 & \tfrac{1}{2}(r_2^2-x_2^2-y_2^2-z_2^2) \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & x_6 & y_6 & z_6 & 1 & \tfrac{1}{2}(r_6^2-x_6^2-y_6^2-z_6^2) \end{vmatrix} \begin{vmatrix} 0 & 0 & 0 & 0 & 1 & 0 \\ 0 & x'_1 & y'_1 & z'_1 & \tfrac{1}{2}(r'^2_1-x'^2_1-y'^2_1-z'^2_1) & 1 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & x'_5 & y'_5 & z'_5 & \tfrac{1}{2}(r'^2_5-x'^2_5-y'^2_5-z'^2_5) & 1 \end{vmatrix}\]
die Relation
\[\begin{vmatrix} 1 & r_{11} & \ldots & r_{15} \\ 1 & r_{21} & \ldots & r_{25} \\ \dots & \dots & \dots & \dots \\ 1 & r_{61} & \ldots & r_{65} \end{vmatrix} = 0. \tag{55.}\]
Für ein System von fünf und ein zweites von vier Kugeln ergiebt sich auf dem in \Go{de-F07-s2}{§. 2} angegebenen Wege durch Multiplication der Determinanten\NFolio{F07}{235}
\[\begin{vmatrix} x_1 & y_1 & z_1 & 1 & \tfrac{1}{2}(r_1^2-x_1^2-y_1^2-z_1^2) \\ x_2 & y_2 & z_2 & 1 & \tfrac{1}{2}(r_2^2-x_2^2-y_2^2-z_2^2) \\ \dots & \dots & \dots & \dots & \dots \\ x_5 & y_5 & z_5 & 1 & \tfrac{1}{2}(r_5^2-x_5^2-y_5^2-z_5^2) \end{vmatrix} \begin{vmatrix} 0 & 0 & 0 & 1 & 0 \\ x'_1 & y'_1 & z'_1 & \tfrac{1}{2}(r'^2_1-x'^2_1-y'^2_1-z'^2_1) & 1 \\ \dots & \dots & \dots & \dots & \dots \\ x'_4 & y'_4 & z'_4 & \tfrac{1}{2}(r'^2_4-x'^2_4-y'^2_4-z'^2_4) & 1 \end{vmatrix}\]
die Gleichung\FA{q-F07-6-56}
\[\begin{vmatrix} 1 & r_{11} & \ldots & r_{14} \\ 1 & r_{21} & \ldots & r_{24} \\ \dots & \dots & \dots & \dots \\ 1 & r_{51} & \ldots & r_{54} \end{vmatrix} = -36v'r(v_1 r_1 \cos\varphi_1+\cdots+v_5 r_5 \cos\varphi_5), \tag{56.}\]
wo, wie in \Go{de-F07-s2}{§. 2}, \(\varphi_1\), \(\ldots\) \(\varphi_5\) die Winkel sind, unter denen die Kugeln \(r_1\), \(\ldots\) \(r_5\) von einer beliebigen Kugel \(r\) geschnitten werden. Für den Fall, dass die Radien der Kugeln verschwinden, geht diese Relation in eine von Herrn \emph{Bauer} in der oben (\Go{de-F07-s2}{§. 2}) citirten Abhandlung (S. 345) entwickelte Formel über. Ist \(r\) die Orthogonalkugel \(R\) der vier ersten Kugeln des ersten Systems, so ist
\[r(v_1 r_1 \cos\varphi_1+\cdots+v_5 r_5 \cos\varphi_5) = v r_5 R \cos(r_5 R).\]
Dividirt man daher die Gleichung \Go{de-q-F07-6-56}{(56.)} durch \(r_5\), so erhält man\FA{q-F07-6-57}
\[\begin{vmatrix} \frac{1}{r'} & r'_1 \cos\varphi'_1 & \ldots & r'_4 \cos\varphi'_4 \\ 1 & r_{11} & \ldots & r_{14} \\ \dots & \dots & \dots & \dots \\ 1 & r_{41} & \ldots & r_{44} \end{vmatrix} = -36vv' R \cos(r' R), \tag{57.}\]
wo \(\varphi'_1\), \(\ldots\) \(\varphi'_4\) die Winkel sind, in denen die Kugeln des zweiten Systems von der Kugel \(r'\) \((= r_5)\) geschnitten werden. Ist \(r'\) insbesondere die Aehnlichkeitsebene \(T'\) der vier Kugeln des zweiten Systems, so ist\FA{q-F07-6-58}
\[\begin{vmatrix} 0 & r'_1 & \ldots & r'_4 \\ 1 & r_{11} & \ldots & r_{14} \\ \dots & \dots & \dots & \dots \\ 1 & r_{41} & \ldots & r_{44} \end{vmatrix} = -36vv' \frac{B}{\cos T'}, \tag{58.}\]
wo \(B\) der Abstand des Potenzcentrums der Kugeln des ersten von der Aehnlichkeitsebene derer des zweiten Systems ist. Die Gleichung \Go{de-q-F07-6-58}{(58.)} hat die Form
\[\frac{B}{\cos T'} = k_1 r'_1+\cdots+k_4 r'_4,\]
wo die Grössen \(k_1\), \(\ldots\) \(k_4\) ungeändert bleiben, wenn die Radien \(r'_1\), \(\ldots\) \(r'_4\) ihre Zeichen wechseln. Aus dieser Bemerkung ergeben sich für die acht \NFolio{F07}{236}Aehnlichkeitsebenen von vier Kugeln eine Reihe von Beziehungen, auf die ich hier nicht näher eingehen will.

Ist in der Gleichung \Go{de-q-F07-6-57}{(57.)} die vierte Kugel des zweiten Systems \(r'_4\) die Orthogonalkugel \(r\)\Sic{f086} der Kugeln des ersten Systems, so folgt aus ihr die Formel
\[\begin{vmatrix} 1 & r_{11} & \ldots & r_{13} \\ \dots & \dots & \dots & \dots \\ 1 & r_{41} & \ldots & r_{43} \end{vmatrix} = -12v f' R \cos(f' R), \tag{59.}\]
wo \(f'\) die Fläche des von den Mittelpunkten der Kugeln des zweiten Systems gebildeten Dreiecks und \((f' R)\) der Winkel ist, den die Ebene dieses Dreiecks mit der Kugel \(R\) bildet.

\Head{\SecMark{F07-h629}{§ 7}§. 7.}
Für zwei Systeme von fünf Kugeln erhält man durch Multiplication der beiden Determinanten
\[\begin{vmatrix} 0 & 0 & 0 & 0 & 0 & 1 \\ 0 & x_1 & y_1 & z_1 & 1 & \tfrac{1}{2}(r_1^2-x_1^2-y_1^2-z_1^2) \\ \dots & \dots & \dots & \dots & \dots & \dots \end{vmatrix} \begin{vmatrix} 0 & 0 & 0 & 0 & 1 & 0 \\ 0 & x'_1 & y'_1 & z'_1 & \tfrac{1}{2}(r'^2_1-x'^2_1-y'^2_1-z'^2_1) & 1 \\ \dots & \dots & \dots & \dots & \dots & \dots \end{vmatrix}\]
die Relation (D. p. 364)\FA{q-F07-7-60}
\[\begin{vmatrix} 0 & 1 & \ldots & 1 \\ 1 & r_{11} & \ldots & r_{15} \\ \dots & \dots & \dots & \dots \\ 1 & r_{51} & \ldots & r_{55} \end{vmatrix} = 0. \tag{60.}\]
Diese ist zwar nicht verschieden von der bekannten Relation (B. §. 16, 13) zwischen den Quadraten der Strecken, welche fünf Punkte des Raumes mit fünf anderen verbinden, aber weit brauchbarer für die verschiedenartigsten Anwendungen, da sie zwei mal fünf unbestimmte Parameter \(r_1\), \(\ldots\) \(r_5\), \(r'_1\), \(\ldots\) \(r'_5\) enthält, denen man endliche, verschwindende oder unendlich grosse Werthe beilegen kann. Wenn man durch diese dividirt, so nimmt die Formel \Go{de-q-F07-7-60}{(60.)} die Gestalt an (D. p. 383)\FA{q-F07-7-61}
\[\begin{vmatrix} 0 & \frac{1}{r'_1} & \ldots & \frac{1}{r'_5} \\ \frac{1}{r_1} & \cos\varphi_{11} & \ldots & \cos\varphi_{15} \\ \dots & \dots & \dots & \dots \\ \frac{1}{r_5} & \cos\varphi_{51} & \ldots & \cos\varphi_{55} \end{vmatrix} = 0. \tag{61.}\] \NFolio{F07}{237}Seien \(R_1\), \(\ldots\) \(R_5\) die Orthogonalkugeln der fünf Kugeln des ersten Systems, \(V_1\), \(\ldots\) \(V_5\) die Volumina der von den Mittelpunkten der Orthogonalkugeln gebildeten Tetraeder, und sei
\[R_{\varkappa\lambda} = R_\varkappa R'_\lambda \cos(R_\varkappa R'_\lambda).\]
Entwickelt man die Relation \Go{de-q-F07-7-60}{(60.)} mit Hülfe der Formel \Go{de-q-F07-2-15}{(15.)} nach den in der ersten Zeile und Colonne stehenden Elementen, so erhält man die Gleichung\FA{q-F07-7-62}
\[\sum v_\varkappa v'_\lambda R_{\varkappa\lambda} = 0. \tag{62.}\]
Da die Kugeln \(r_1\), \(\ldots\) \(r_5\) die Orthogonalkugeln der Kugeln \(R_1\), \(\ldots\) \(R_5\) sind, so ist auch
\[\sum V_\varkappa V'_\lambda r_{\varkappa\lambda} = 0. \tag{63.}\]
Dividirt man die Relation \Go{de-q-F07-7-61}{(61.)} durch \(\sum \pm \cos\varphi_{11} \ldots \cos\varphi_{55}\) und entwickelt sie mit Hülfe der Formel \Go{de-q-F07-2-16}{(16.)} nach den in der ersten Zeile und Colonne stehenden Elementen, so findet man\FA{q-F07-7-64}
\[\sum \frac{\cos(R_\varkappa R'_\lambda)}{\cos(r_\varkappa R_\varkappa) \cos(r'_\lambda R'_\lambda)} \frac{1}{r_\varkappa r'_\lambda} = 0. \tag{64.}\]
Ebenso ist
\[\sum \frac{\cos(r_\varkappa r'_\lambda)}{\cos(r_\varkappa R_\varkappa) \cos(r'_\lambda R'_\lambda)} \frac{1}{R_\varkappa R'_\lambda} = 0. \tag{65.}\]
Fallen die Kugeln \(r'_\varkappa\) mit den Kugeln \(R_\varkappa\) zusammen, so nehmen die Formeln \Go{de-q-F07-7-62}{(62.)} und \Go{de-q-F07-7-64}{(64.)} die Gestalt an
\[\sum v_\varkappa V_\varkappa r_\varkappa R_\varkappa \cos(r_\varkappa R_\varkappa) = 0 \tag{66.}\]
und (D. p. 384)
\[\sum \frac{1}{r_\varkappa R_\varkappa \cos(r_\varkappa R_\varkappa)} = 0. \tag{67.}\]
Durch Multiplication der beiden Determinanten
\[\begin{vmatrix} 0 & 0 & 0 & 0 & 1 \\ x_1 & y_1 & z_1 & 1 & \tfrac{1}{2}(r_1^2-x_1^2-y_1^2-z_1^2) \\ \dots & \dots & \dots & \dots & \dots \end{vmatrix} \begin{vmatrix} 0 & 0 & 0 & 1 & 0 \\ x'_1 & y'_1 & z'_1 & \tfrac{1}{2}(r'^2_1-x'^2_1-y'^2_1-z'^2_1) & 1 \\ \dots & \dots & \dots & \dots & \dots \end{vmatrix}\]
erhält man die Relation (D. p. 356)\FA{q-F07-7-68}
\[\begin{vmatrix} 0 & 1 & \ldots & 1 \\ 1 & r_{11} & \ldots & r_{14} \\ \dots & \dots & \dots & \dots \\ 1 & r_{41} & \ldots & r_{44} \end{vmatrix} = -36vv'. \tag{68.}\] \NFolio{F07}{238}Wir dividiren die letzte Zeile (Colonne) durch \(r_4\) \((r'_4)\) und wählen für \(r'_4\) \((r_4)\) die Centralebene der drei ersten Kugeln des ersten (zweiten) Systems. Ist \(f(f')\) die Fläche des von den Mittelpunkten der Kugeln des ersten (zweiten) Systems gebildeten Dreiecks, so ist
\[\lim \frac{v}{r'_4} = \tfrac{1}{3} f \cos(ff'), \quad \lim \frac{v'}{r_4} = \tfrac{1}{3} f' \cos(ff')\]
und daher (D. p. 361)\FA{q-F07-7-69}
\[\begin{vmatrix} 0 & 1 & \ldots & 1 \\ 1 & r_{11} & \ldots & r_{13} \\ \dots & \dots & \dots & \dots \\ 1 & r_{31} & \ldots & r_{33} \end{vmatrix} = -4ff' \cos(ff'). \tag{69.}\]
Wir dividiren die letzte Zeile (Colonne) durch \(r_3(r'_3)\). Sei \(l(l')\) die Centralaxe der Kugeln \(r_1\) und \(r_2\) (\(r'_1\) und \(r'_2\)). Wir construiren die gerade Linie, welche \(l\) und \(l'\) rechtwinklig schneidet, und beschreiben um einen Punkt derselben eine Kugel, \(r'_3(r_3)\), welche durch die Mittelpunkte von \(r_1\) und \(r_2\) (\(r'_1\) und \(r'_2\)) geht. Dann ist \(\cos(ff') = \cos(ll')\), und wenn jener Punkt ins Unendliche rückt
\[\lim \frac{f}{r'_3} = \tfrac{1}{2} l, \quad \lim \frac{f'}{r_3} = \tfrac{1}{2} l'\]
und daher\FA{q-F07-7-70}
\[\begin{vmatrix} 0 & 1 & 1 \\ 1 & r_{11} & r_{12} \\ 1 & r_{21} & r_{22} \end{vmatrix} = -ll' \cos(ll'). \tag{70.}\]

\Head{\SecMark{F07-h631}{§ 8}§. 8.}
Wenn vier Kugeln \(r_1\), \(\ldots\) \(r_4\) von einer fünften \(r\) unter den Winkeln \(\varphi_1\), \(\ldots\) \(\varphi_4\) und vier andere Kugeln \(r'_1\), \(\ldots\) \(r'_4\) von einer fünften \(r'\) unter den Winkeln \(\varphi'_1\), \(\ldots\) \(\varphi'_4\) geschnitten werden, so ist nach Formel \Go{de-q-F07-7-60}{(60.)}
\[\begin{vmatrix} \cos(r r') & \frac{1}{r'} & r'_1 \cos\varphi'_1 & \ldots & r'_4 \cos\varphi'_4 \\ \frac{1}{r} & 0 & 1 & \ldots & 1 \\ r_1 \cos\varphi_1 & 1 & r_{11} & \ldots & r_{14} \\ \dots & \dots & \dots & \dots & \dots \\ r_4 \cos\varphi_4 & 1 & r_{41} & \ldots & r_{44} \end{vmatrix} = 0.\]
Diese Determinante entwickeln wir mit Hülfe der Formeln \Go{de-q-F07-2-15}{(15.)}, \Go{de-q-F07-6-57}{(57.)}, \Go{de-q-F07-7-68}{(68.)} \NFolio{F07}{239}und \Go{de-q-F07-7-69}{(69.)} nach den in der ersten Zeile und Colonne stehenden Elementen. Die Seitenflächen des von den Mittelpunkten 1, 2, 3, 4 der Kugeln \(r_1\), \(\ldots\) \(r_4\) gebildeten Tetraeders \(v = (1234)\) seien
\[a_1 = (432), \quad a_2 = (413), \quad a_3 = (421), \quad a_4 = (123), \tag{71.}\]
die zugehörigen Höhen \(h_1\), \(\ldots\) \(h_4\). In dem zweiten Systeme mögen die analogen Grössen mit Strichen bezeichnet werden. Ferner sei \((a_\varkappa a'_\lambda)\) der Winkel der positiven Normalen der Ebenen \(a_\varkappa\) und \(a'_\lambda\) und
\[a_{\varkappa\lambda} = \frac{a_\varkappa a'_\lambda \cos(a_\varkappa a'_\lambda)}{9vv'} = \frac{\cos(h_\varkappa h'_\lambda)}{h_\varkappa h'_\lambda}. \tag{72.}\]
Dann gelangt man auf dem angedeuteten Wege zu der Formel
\[\left\{ \begin{gathered} \sum a_{\varkappa\lambda} r_\varkappa \cos\varphi_\varkappa r'_\lambda \cos\varphi'_\lambda \\ = \frac{1}{r r'}(r r' \cos(r r')+R R' \cos(R R')-r R' \cos(r R')-R r' \cos(R r')) \end{gathered} \right. \tag{73.}\]
oder
\[\sum a_{\varkappa\lambda} r_\varkappa \cos\varphi_\varkappa r'_\lambda \cos\varphi'_\lambda = -R R' \begin{vmatrix} 0 & \frac{1}{r'} & \frac{1}{R'} \\ \frac{1}{r} & \cos(r r') & \cos(r R') \\ \frac{1}{R} & \cos(R r') & \cos(R R') \end{vmatrix} \tag{74.}\]
oder endlich mit Hülfe der Gleichung \Go{de-q-F07-7-70}{(70.)}
\[\sum a_{\varkappa\lambda} r_\varkappa \cos\varphi_\varkappa r'_\lambda \cos\varphi'_\lambda = \frac{ll' \cos(ll')}{r r'}, \tag{75.}\]
wo \(l\) die Centralaxe der Kugeln \(r\) und \(R\) und \(l'\) die der Kugeln \(r'\) und \(R'\) bedeutet.

Sind die Kugeln \(r\) und \(r'\) insbesondere die Aehnlichkeitsebenen \(T\) und \(T'\) der beiden Systeme von vier Kugeln, so ist\FA{q-F07-8-76}
\[\sum a_{\varkappa\lambda} r_\varkappa r'_\lambda = \frac{\cos C}{\cos T \cos T'}, \tag{76.}\]
wo \(C\) der von den Aehnlichkeitsebenen gebildete Winkel ist.

\Head{\SecMark{F07-h634}{§ 9}§. 9.}
Fallen in der Formel \Go{de-q-F07-7-60}{(60.)} die beiden Systeme zusammen, so erhält man zur Berechnung des Radius \(r\) einer Kugel, welche vier gegebene Kugeln \(r_1\), \(\ldots\) \(r_4\) unter gegebenen Winkeln \(\varphi_1\), \(\ldots\) \(\varphi_4\) schneidet, die quadratische Gleichung\NFolio{F07}{240}\FA{q-F07-9-77}
\[\begin{vmatrix} 1 & \frac{1}{r} & r_1 \cos\varphi_1 & \ldots & r_4 \cos\varphi_4 \\ \frac{1}{r} & 0 & 1 & \ldots & 1 \\ r_1 \cos\varphi_1 & 1 & r_{11} & \ldots & r_{14} \\ \dots & \dots & \dots & \dots & \dots \\ r_4 \cos\varphi_4 & 1 & r_{41} & \ldots & r_{44} \end{vmatrix} = 0. \tag{77.}\]
In dieser Gleichung ist der Coefficient von \(\frac{1}{r^2}\) nach Formel \Go{de-q-F07-2-15}{(15.)} gleich \(36v^2 R^2\). Das constante Glied ist, nach den Formeln \Go{de-q-F07-7-68}{(68.)} und \Go{de-q-F07-7-69}{(69.)} entwickelt
\[36v^2\left(\sum a_{\varkappa\lambda} r_\varkappa \cos\varphi_\varkappa r_\lambda \cos\varphi_\lambda-1\right).\]
Construirt man vier mit den Kugeln \(r_\varkappa\) concentrische Hülfskugeln, deren Radien \(r'_\varkappa = r_\varkappa \cos\varphi_\varkappa\) sind, so ist dieser Ausdruck nach Formel \Go{de-q-F07-8-76}{(76.)} bis auf den Factor \(36v^2\)
\[\sum a_{\varkappa\lambda} r'_\varkappa r'_\lambda-1 = \frac{1}{\cos^2 T'}-1 = \operatorname{tang}^2 T',\]
wenn \(T'\) die Aehnlichkeitsebene der Hülfskugeln ist. Endlich ist der Coefficient von \(-\frac{2}{r}\) gleich
\[\begin{vmatrix} 0 & r'_1 & \ldots & r'_4 \\ 1 & r_{11} & \ldots & r_{14} \\ \dots & \dots & \dots & \dots \\ 1 & r_{41} & \ldots & r_{44} \end{vmatrix}.\]
Wenn man in dieser Determinante die Elemente der ersten Colonne, mit \(\tfrac{1}{2}(r_\lambda^2-r'^2_\lambda)\) multiplicirt, von denen der \((\lambda+1)\)\textsuperscript{ten} Colonne subtrahirt, so wird deren \((\varkappa+1)\)\textsuperscript{tes} Element
\[r_{\varkappa\lambda}-\tfrac{1}{2}(r_\lambda^2-r'^2_\lambda) = \tfrac{1}{2}(r_\varkappa^2+r_\lambda^2-d_{\varkappa\lambda})-\tfrac{1}{2}(r_\lambda^2-r'^2_\lambda) = r_\varkappa r'_\lambda \cos(r_\varkappa r'_\lambda).\]
Daher hat die Determinante nach Formel \Go{de-q-F07-6-58}{(58.)} den Werth
\[-36v^2 \frac{B}{\cos T'},\]
wo \(B\) der Abstand des Centrums von \(R\) von der Ebene \(T'\) ist. Daher nimmt die quadratische Gleichung \Go{de-q-F07-9-77}{(77.)} die Form an (20.)\Sic{f087}
\[R^2 \frac{1}{r^2}+\frac{2B}{\cos T'} \frac{1}{r}+\operatorname{tang}^2 T' = 0. \tag{78.}\]
Ihre Wurzeln bezeichnen wir mit \(r\) und \(-r'\), so dass \(r\) und \(r'\) die Radien \NFolio{F07}{241}zweier conjugirten Schnittkugeln sind. Dann ist
\[\frac{1}{r}-\frac{1}{r'} = -\frac{2B}{R^2 \cos T'} \tag{79.}\]
und
\[\frac{1}{r r'} = -\frac{\operatorname{tang}^2 T'}{R^2}. \tag{80.}\]
Aus der Determinantenform dieser Coefficienten geht hervor, dass\FA{q-F07-9-81}
\[\frac{1}{r}-\frac{1}{r'} = k_1 r_1+\cdots+k_4 r_4 \tag{81.}\]
und\FA{q-F07-9-82}
\[\frac{1}{r r'} = \sum k_{\varkappa\lambda} r_\varkappa r_\lambda+\frac{1}{R^2} \tag{82.}\]
ist, wo die Grössen \(k_\varkappa\) und \(k_{\varkappa\lambda}\) ungeändert bleiben, wenn die Radien \(r_1\), \(\ldots\) \(r_4\) ihre Zeichen wechseln. Aus dieser Bemerkung ergeben sich fünf Relationen zwischen den Radien der 16 Kugeln, welche vier gegebene Kugeln unter gegebenen Winkeln schneiden, insbesondere vier gegebene Kugeln berühren (wobei die Radien der gegebenen Kugeln nicht, wie bisher stets vorausgesetzt wurde, bis auf das Vorzeichen genau gegeben sind). Die eine dieser Relationen, die sich aus der Formel \Go{de-q-F07-9-82}{(82.)} ergiebt, ist in dem Satze enthalten:

\emph{Die Summe der reciproken Producte der Radien zweier conjugirten Berührungskugeln, welche eine gerade Anzahl der gegebenen Kugeln positiv berühren, ist gleich der Summe der reciproken Producte der Radien zweier conjugirten Berührungskugeln, welche eine ungerade Anzahl der gegebenen Kugeln positiv berühren.}

Durch die Mittheilung dieses Satzes wurde Herr \emph{Schubert} veranlasst, auch die andern vier Relationen aufzusuchen, die sich aus der Formel \Go{de-q-F07-9-81}{(81.)} ergeben. (Zeitschrift für Math. und Phys. 1869, S. 506). Auf die einfachste Form gebracht, lassen sich dieselben in dem Satze zusammenfassen:

\emph{Die Summe der reciproken Radien von vier Berührungskugeln, unter denen keine zwei conjugirte sind, und von denen zusammen jede der gegebenen Kugeln zwei Mal positiv und zwei Mal negativ berührt wird, ist gleich der Summe der reciproken Radien der vier conjugirten Berührungskugeln.}

\Head{\SecMark{F07-h639}{§ 10}§. 10.}
Aus den in \Go{de-F07-s1}{§. 1} ausgeführten Erörterungen und den Formeln \Go{de-q-F07-7-60}{(60.)} und \Go{de-q-F07-7-61}{(61.)} ergiebt sich der allgemeine Satz:

\emph{Sind zwei Systeme von fünf Elementen, Punkten, Ebenen oder Kugeln,} \NFolio{F07}{242}\emph{gegeben und bezeichnet \(b_{\varkappa\lambda}\), wenn das \(\varkappa\)\textsuperscript{te} Element des ersten und das \(\lambda\)\textsuperscript{te} des zweiten Systems Punkte sind, das Quadrat ihrer Entfernung, wenn sie ein Punkt und eine Ebene sind, den senkrechten Abstand, wenn ein Punkt und eine Kugel, die Potenz, wenn zwei Ebenen, den negativen halben Cosinus ihres Winkels, wenn eine Kugel und eine Ebene, den Cosinus ihres Winkels multiplicirt mit dem Radius, wenn zwei Kugeln, den negativen doppelten Cosinus, multiplicirt mit den Radien, ist ferner \(b_{00} = 0\) und \(b_{\varkappa 0}(b_{0\varkappa})\) gleich 0 oder 1, je nachdem das \(\varkappa\)\textsuperscript{te} Element des ersten (zweiten) Systems eine Ebene ist, oder nicht, so ist}\FA{q-F07-10-83}
\[\sum \pm b_{00} b_{11} \ldots b_{55} = 0. \tag{83.}\]
Sind z. B. \(t_1\), \(\ldots\) \(t_4\) die Potenzen eines Punktes in Bezug auf vier Kugeln, \(t'_1\), \(\ldots\) \(t'_4\) die eines andern Punktes in Bezug auf vier andere Kugeln, so hat man zur Berechnung des Quadrates der Entfernung \(d\) dieser beiden Punkte von einander die Gleichung
\[\begin{vmatrix} 0 & -2 & 1 & \ldots & 1 \\ -2 & -2d & t'_1 & \ldots & t'_4 \\ 1 & t_1 & r_{11} & \ldots & r_{14} \\ \dots & \dots & \dots & \dots & \dots \\ 1 & t_4 & r_{41} & \ldots & r_{44} \end{vmatrix} = 0. \tag{84.}\]

Wenn von den beiden Systemen von fünf Elementen das eine nur Punkte und das andere nur Punkte und Ebenen enthält, so lässt sich der obige Satz durch Einführung einer eigenthümlichen Art zu messen folgendermassen erweitern:

\emph{Ist ein System von fünf Punkten und ein zweites System von fünf Punkten oder Ebenen gegeben, und ist \(b_{\varkappa\lambda}\), wenn das \(\lambda\)\textsuperscript{te} Element des zweiten Systems ein Punkt ist, das Quadrat seiner Entfernung von dem \(\varkappa\)\textsuperscript{ten} Punkte des ersten Systems, dividirt durch das Quadrat des ihrer Verbindungslinie parallelen Halbmessers eines festen Ellipsoids, wenn es aber eine Ebene ist, ihr Abstand von jenem Punkte, dividirt durch den Abstand der parallelen Berührungsebene vom Centrum des Ellipsoids, ist ferner \(b_{00} = 0\), \(b_{\varkappa 0} = 1\) und \(b_{0\varkappa} = 0\) oder 1, je nachdem das \(\varkappa\)\textsuperscript{te} Element des zweiten Systems eine Ebene ist oder nicht, so ist}
\[\sum \pm \beta_{00} \beta_{11} \ldots \beta_{55} = 0.\text{\Sic{f088}} \tag{85.}\]

Ein specieller Fall, der in diesem allgemeinen Satze nicht enthalten ist, ist der folgende: Sind vier Punkte und eine Ebene gegeben, und ist \(\partial_{\varkappa\lambda}\) das Quadrat der Entfernung des \(\varkappa\)\textsuperscript{ten} vom \(\lambda\)\textsuperscript{ten}, dividirt durch das Quadrat \NFolio{F07}{243}des ihrer Verbindungslinie parallelen Halbmessers eines festen Ellipsoids, und \(\pi_\varkappa\) der Abstand des \(\varkappa\)\textsuperscript{ten} Punktes von der Ebene, dividirt durch den Abstand des Centrums jenes Ellipsoids von der parallelen Berührungsebene, so ist
\[\begin{vmatrix} -\tfrac{1}{2} & 0 & \pi_1 & \ldots & \pi_4 \\ 0 & 0 & 1 & \ldots & 1 \\ \pi_1 & 1 & \partial_{11} & \ldots & \partial_{14} \\ \dots & \dots & \dots & \dots & \dots \\ \pi_4 & 1 & \partial_{41} & \ldots & \partial_{44} \end{vmatrix} = 0. \tag{86.}\]

Wenn in jedem der beiden Systeme von fünf Punkten oder Ebenen ein Punkt enthalten ist, so kann die Determinante sechsten Grades in der Relation \Go{de-q-F07-10-83}{(83.)} in eine Determinante vierten Grades transformirt werden. Ist nämlich in zwei Systemen von vier Ebenen \(c_{\varkappa\lambda}\) der Cosinus des Winkels zwischen der \(\varkappa\)\textsuperscript{ten} Ebene des ersten und der \(\lambda\)\textsuperscript{ten} Ebene des zweiten Systems, so ist\FA{q-F07-10-7}
\[\sum \pm c_{11} \ldots c_{44} = 0, \tag{7.}\]
eine Gleichung, die aus der Relation \Go{de-q-F07-10-83}{(83.)} hervorgeht, indem man in beiden Systemen für die vier ersten Elemente Ebenen, für das fünfte aber eine Kugel wählt. Wir nehmen zu dem ersten Systeme von vier Ebenen noch einen Punkt \(P\), zu dem zweiten noch einen Punkt \(P'\) hinzu. Dann kann man die \(\varkappa\)\textsuperscript{te} Ebene des ersten Systems durch einen Punkt \(P_\varkappa\) ersetzen, dessen Verbindungslinie mit \(P\) auf der Ebene senkrecht steht. Ist nämlich \(PP_\varkappa = r_\varkappa\), und multiplicirt man die \(\varkappa\)\textsuperscript{te} Zeile der Determinante \Go{de-q-F07-10-7}{(7.)} mit \(r_\varkappa\), so wird das \(\lambda\)\textsuperscript{te} Element dieser Zeile \(r_\varkappa c_{\varkappa\lambda}\) oder gleich der Differenz der Abstände der Punkte \(P_\varkappa\) und \(P\) von der \(\lambda\)\textsuperscript{ten} Ebene des zweiten Systems. Diese Ebene kann man ebenfalls durch einen Punkt \(P'_\lambda\) ersetzen, dessen Verbindungslinie mit \(P'\) auf ihr senkrecht steht. Multiplicirt man die \(\lambda\)\textsuperscript{te} Colonne der Determinante \Go{de-q-F07-10-7}{(7.)} mit \(r'_\lambda = P'P'_\lambda\), so wird das \(\lambda\)\textsuperscript{te} Element der \(\varkappa\)\textsuperscript{ten} Zeile \(r_\varkappa r'_\lambda c_{\varkappa\lambda}\). Wir haben also den Satz:

\emph{Sind zwei Systeme von vier Elementen, Punkten oder Ebenen, gegeben, zu denen die Punkte \(P\) und \(P'\) als fünfte hinzukommen, und ist \(c_{\varkappa\lambda}\), wenn das \(\varkappa\)\textsuperscript{te} Element des ersten und das \(\lambda\)\textsuperscript{te} des zweiten Ebenen sind, der Cosinus ihres Winkels, wenn sie Punkte \(P_\varkappa\) und \(P'_\lambda\) sind, das Product der Strecken \(PP_\varkappa\) und \(P'P'_\lambda\) mit dem Cosinus ihres Winkels, wenn das eine ein Punkt \(P_\varkappa(P'_\lambda)\) und das andere eine Ebene ist, die Differenz der Abstände der Punkte \(P_\varkappa\) und \(P\) (\(P'_\lambda\) und \(P'\)) von jener Ebene, so ist}\FA{q-F07-10-87}
\[\sum \pm c_{11} \ldots c_{44} = 0. \tag{87.}\]

\NFolio{F07}{244}\Head{\SecMark{F07-s11}{§ 11}§. 11.}
Wir erwähnen noch einige specielle Fälle der entwickelten allgemeinen Sätze. Sind \(d_1\), \(\ldots\) \(d_4\) die Quadrate der Entfernungen eines Punktes von den Ecken eines Tetraeders \(v\) und \(d'_1\), \(\ldots\) \(d'_4\) die Quadrate der Entfernungen eines anderen Punktes von den Ecken eines anderen Tetraeders \(v'\), so erhält man zur Berechnung des Quadrats der Entfernung \(d\) dieser beiden Punkte von einander die Gleichung
\[
. \tag{88.}\]

Sind \(d_1\), \(\ldots\) \(d_4\) die Quadrate der Entfernungen eines Punktes von den Ecken des ersten Tetraeders und \(p'_1\), \(\ldots\) \(p'_4\) die Abstände einer Ebene von den Ecken des zweiten, und ist \(p\) der Abstand des Punktes von der Ebene, so ist
\[%
. \tag{89.}\]

Sind \(p_1\), \(\ldots\) \(p_4\) die Abstände einer Ebene von den Ecken des ersten Tetraeders und \(p'_1\), \(\ldots\) \(p'_4\) die einer anderen Ebene von den Ecken des zweiten, so hat man zur Berechnung des Winkels \(\varphi\), den diese beiden Ebenen einschliessen, die Gleichung
\[%
. \tag{90.}\]
Aus geometrischen Gründen ist klar, dass diese Relation nur von den Differenzen der Abstände abhängen kann. Setzt man
\[p_\varkappa-p_4 = q_\varkappa \quad \text{und} \quad p'_\varkappa-p'_4 = q'_\varkappa,\]
bezeichnet man die Kanten (41), (42), (43) des ersten (zweiten) Tetraeders \NFolio{F07}{245}mit \(r_1\), \(r_2\), \(r_3\) (\(r'_1\), \(r'_2\), \(r'_3\)) und setzt
\[c_{\varkappa\lambda} = r_\varkappa r'_\lambda \cos(r_\varkappa r'_\lambda),\]
so können die eben aufgestellten Relationen transformirt werden in
\[%
. \tag{91.}\]

Mit Hülfe der in \Go{de-F07-s8}{§. 8} eingeführten Bezeichnungen kann man diese Determinanten nach den in der ersten Zeile und Colonne stehenden Elementen entwickeln und erhält
\[\cos\varphi = \sideset{}{_1^4}\sum\limits_{\varkappa,\lambda} a_{\varkappa\lambda} p_\varkappa p'_\lambda \quad \text{und} \quad \cos\varphi = \sideset{}{_1^3}\sum\limits_{\varkappa,\lambda} a_{\varkappa\lambda} q_\varkappa q'_\lambda. \tag{92.}\]
(Vergl. Formel (67\Sic{f089}.).) Die zweite Relation kann man mittelst der Gleichung (B. §. 17, 2)
\[a_{\varkappa 1}+a_{\varkappa 2}+a_{\varkappa 3}+a_{\varkappa 4} = 0\]
aus der ersten ableiten. Mit Hülfe derselben kann man die erste auch auf die Form bringen\Rem{2}
\[\cos\varphi = -\sum a_{\varkappa\lambda}(p_\varkappa-p_\lambda)(p'_\varkappa-p'_\lambda) \qquad (\varkappa < \lambda). \tag{93.}\]
Sind in einem rechtwinkligen Coordinatensysteme \(x_\varkappa\), \(y_\varkappa\), \(z_\varkappa\) (\(x'_\varkappa\), \(y'_\varkappa\), \(z'_\varkappa\)) die Coordinaten der \(\varkappa\)\textsuperscript{ten} Ecke des ersten (zweiten) Tetraeders, und lässt man die beiden Ebenen der Reihe nach mit den drei Coordinatenebenen zusammenfallen, so erhält man drei Gleichungen, deren erste
\[\sum a_{\varkappa\lambda}(x_\varkappa-x_\lambda)(x'_\varkappa-x'_\lambda) = -1\]
ist. Ist daher \(b_{\varkappa\lambda}\) das Product der beiden Kanten, welche in den beiden Tetraedern die \(\varkappa\)\textsuperscript{ten} Ecken mit den \(\lambda\)\textsuperscript{ten} verbinden, multiplicirt mit dem Cosinus des von ihnen gebildeten Winkels, so erhält man durch Addition dieser drei Gleichungen
\[\sum a_{\varkappa\lambda} b_{\varkappa\lambda} = -3 \qquad (\varkappa < \lambda). \tag{94.}\]

Sind \(d_{23}\), \(d_{31}\) und \(d_{12}\) die Quadrate der Seiten eines Dreiecks, \(p_1\), \(p_2\), \(p_3\) die Abstände einer und \(p'_1\), \(p'_2\), \(p'_3\) die einer anderen Ebene von den drei Ecken, so hat man zur Berechnung des Winkels \(\varphi\) der beiden Ebenen die Gleichung\NFolio{F07}{246}
\[\begin{vmatrix} -\tfrac{1}{2} & -\tfrac{1}{2} \cos\varphi & 0 & p_1 & p_2 & p_3 \\ -\tfrac{1}{2} \cos\varphi & -\tfrac{1}{2} & 0 & p'_1 & p'_2 & p'_3 \\ 0 & 0 & 0 & 1 & 1 & 1 \\ p_1 & p'_1 & 1 & 0 & d_{12} & d_{13} \\ p_2 & p'_2 & 1 & d_{21} & 0 & d_{23} \\ p_3 & p'_3 & 1 & d_{31} & d_{32} & 0 \end{vmatrix} = 0. \tag{95.}\]
Auch diese Relation enthält nur die Differenzen der Abstände. Ist \(q_\varkappa = p_\varkappa-p_3\) und \(q'_\varkappa = p'_\varkappa-p'_3\), so ist
\[\begin{vmatrix} 1 & \cos\varphi & q_1 & q_2 \\ \cos\varphi & 1 & q'_1 & q'_2 \\ q_1 & q'_1 & c_{11} & c_{12} \\ q_2 & q'_2 & c_{21} & c_{23} \end{vmatrix} = 0,\text{\Sic{f090}} \tag{96.}\]
wo \(c_{11} = d_{13}\), \(c_{22} = d_{23}\), und wenn die Seiten des Dreiecks mit \(a_1 = \sqrt{d_{23}}\), \(a_2 = \sqrt{d_{31}}\), \(a_3 = \sqrt{d_{12}}\) bezeichnet werden, \(c_{12} = a_2 a_1 \cos(a_2 a_1)\)\Sic{f091} gesetzt ist. Sei ferner
\[a_{\varkappa\lambda} = a_\varkappa a_\lambda \cos(a_\varkappa a_\lambda),\]
wo \((a_\varkappa a_\lambda)\) den Winkel der positiven Richtungen der Seiten \(a_\varkappa\) und \(a_\lambda\) (also den Aussenwinkel des Dreiecks) bezeichnet. Dann ergiebt sich durch Entwickelung dieser Determinanten
\[\left\{ \begin{aligned} & \quad \sum a_{\varkappa\lambda}(q_\varkappa q_\lambda-2q_\varkappa q'_\lambda \cos\varphi+q'_\varkappa q'_\lambda) = 4f^2 \sin^2\varphi+(q_1 q'_2-q'_1 q_2)^2 \\ & \text{und} \\ & \quad \sum a_{\varkappa\lambda}(p_\varkappa p_\lambda-2p_\varkappa p'_\lambda \cos\varphi+p'_\varkappa p'_\lambda) = 4f^2 \sin^2\varphi+P^2, \end{aligned} \right. \tag{97.}\]
wo zur Abkürzung
\[P = \begin{vmatrix} 1 & p_1 & p'_1 \\ 1 & p_2 & p'_2 \\ 1 & p_3 & p'_3 \end{vmatrix}\]
gesetzt ist.

Betrachten wir endlich drei Ebenen und zwei Punkte. Sei \(\varphi_{\varkappa\lambda}\) der Winkel der \(\varkappa\)\textsuperscript{ten} und der \(\lambda\)\textsuperscript{ten} Ebene, \(p_\varkappa\) \((p'_\varkappa)\) der Abstand des ersten (zweiten) Punktes von der \(\varkappa\)\textsuperscript{ten} Ebene und \(d\) das Quadrat der Entfernung der beiden Punkte. Dann ist\NFolio{F07}{247}
\[\begin{vmatrix} 0 & -\tfrac{1}{2}d & 1 & p_1 & p_2 & p_3 \\ -\tfrac{1}{2}d & 0 & 1 & p'_1 & p'_2 & p'_3 \\ 1 & 1 & 0 & 0 & 0 & 0 \\ p_1 & p'_1 & 0 & 1 & \cos\varphi_{12} & \cos\varphi_{13} \\ p_2 & p'_2 & 0 & \cos\varphi_{21} & 1 & \cos\varphi_{23} \\ p_3 & p'_3 & 0 & \cos\varphi_{31} & \cos\varphi_{32} & 1 \end{vmatrix} = 0. \tag{98.}\]
Setzt man \(q_\varkappa = p_\varkappa-p'_\varkappa\), so kann man diese Gleichung auf die Form
\[\begin{vmatrix} d & q_1 & q_2 & q_3 \\ q_1 & 1 & \cos\varphi_{12} & \cos\varphi_{13} \\ q_2 & \cos\varphi_{21} & 1 & \cos\varphi_{23} \\ q_3 & \cos\varphi_{31} & \cos\varphi_{32} & 1 \end{vmatrix} = 0 \tag{99.}\]
bringen. Sei \(m\) der Sinus der von den Normalen der drei Ebenen gebildeten Ecke, \(r_1\), \(r_2\), \(r_3\) die Richtungen ihrer Schnittlinien, \(\alpha_1 = \sin\varphi_{23}\), \(\alpha_2 = \sin\varphi_{31}\), \(\alpha_3 = \sin\varphi_{12}\) und
\[\alpha_{\varkappa\lambda} = \frac{\alpha_\varkappa \alpha_\lambda \cos(r_\varkappa r_\lambda)}{m^2},\]
so ergiebt sich durch Entwicklung dieser Determinante die Gleichung
\[\sum \alpha_{\varkappa\lambda} q_\varkappa q_\lambda = d. \tag{100.}\]

Berlin, im Mai 1874.

\selectlanguage{german}\frenchspacing
\UnitStart{F08}{1}{1875b. Algebraisch integrirbare Differentialgleichungen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 80 (1875), pp.~183–193}
\NFolio{F08}{183}\ChapTitle{Ueber algebraisch integrirbare lineare Differentialgleichungen.}
\Center{(Von Herrn \emph{G. Frobenius}.)}
\ShortRule
\Head{\SecMark{F08-s1}{§ 1}§. 1.}
Eine homogene lineare Differentialgleichung mit eindeutigen Coefficienten, deren Integrale sämmtlich algebraische Functionen der Variabeln sind, gehört zu der allgemeineren, zuerst von Herrn \emph{Fuchs} (dieses Journal Bd. 66, pag. 146) untersuchten Klasse von linearen Differentialgleichungen, die nur eine endliche Anzahl singulärer Stellen haben und an jeder derselben endlich bleiben, wenn sie mit einer endlichen Potenz der Aenderung des Arguments (d. h. wenn die Stelle \(a\) im Endlichen liegt, \(x-a\), wenn sie aber im Unendlichen liegt, \(\left.\frac{1}{x}\right)\) multiplicirt werden. Daher hat sie die Form
\[P = p_0 p^\lambda y^{(\lambda)}+p_1 p^{\lambda-1} y^{(\lambda-1)}+\cdots+p_\lambda y = 0,\]
wo \(p\) eine für die singulären Werthe verschwindende ganze Function \(\mu\)\textsuperscript{ten} Grades ohne quadratischen Theiler und \(p_\varkappa\) eine ganze Function höchstens \(\varkappa(\mu-1)\)\textsuperscript{ten} Grades ist.

Wenn ein Zweig \(y_1\) einer algebraischen Function eine lineare Differentialgleichung mit eindeutigen Coefficienten befriedigt, so müssen ihr auch alle übrigen Zweige dieser Function Genüge leisten, d. h. alle Wurzeln der irreductibeln Gleichung, deren eine Wurzel \(y_1\) ist, und deren Coefficienten rationale Functionen von \(x\) sind. Es muss sich daher, falls alle Integrale einer solchen Differentialgleichung \(\lambda\)\textsuperscript{ter} Ordnung algebraisch sind, eine algebraische Gleichung vom Grade \(\nu(\geq \lambda)\) in Bezug auf \(y\) und ohne quadratischen Theiler angeben lassen, deren Coefficienten rationale Functionen von \(x\) sind, und von deren Wurzeln \(\lambda\) ein vollständiges System von einander unabhängiger Integrale bilden, während sich die übrigen \(\nu-\lambda\) durch jene \(\lambda\) Wurzeln linear mit constanten Coefficienten ausdrücken lassen. Sind \(y_1\), \(y_2\), \(\ldots\) \(y_\nu\) die Wurzeln jener Gleichung, so können die Constanten \(c_1\), \(c_2\), \(\ldots\) \(c_\nu\) auf unzählig viele Weisen so gewählt werden, dass die \(1 \ldotp 2 \ldots \nu\) Werthe, welche die Function \(y = c_1 y_1+c_2 y_2+\cdots+c_\nu y_\nu\) dadurch annimmt, dass die \(\nu\) Wurzeln auf alle möglichen Weisen unter einander vertauscht \NFolio{F08}{184}werden, sämmtlich von einander verschieden sind. Alsdann lassen sich aber nach einem bekannten Satze von \emph{Abel} und \emph{Galois} \(y_1\), \(y_2\), \(\ldots\) \(y_\nu\) und mithin auch ihre linearen Verbindungen als rationale Functionen von \(y\) und \(x\) darstellen. Wir gelangen so zu dem Ergebniss:

\emph{Wenn alle Integrale einer homogenen linearen Differentialgleichung mit eindeutigen Coefficienten algebraische Functionen sind, so besitzt sie ein Integral, durch welches sich alle andern rational ausdrücken lassen.}

Dieser Satz giebt Veranlassung zu der Frage, in welchem Umfange seine Umkehrung richtig sei, oder bestimmter gefasst, zu dem Problem, alle Functionen \(y\) zu finden, welche einer Differentialgleichung von der Form \(P = 0\) genügen, deren Integrale \emph{nicht} alle algebraische Functionen sind, sich aber doch sämmtlich durch \(y\) rational ausdrücken lassen. Die Lösung dieser Aufgabe muss uns zu einer charakteristischen Eigenschaft der algebraisch integrirbaren linearen Differentialgleichungen führen.

\Head{\SecMark{F08-s2}{§ 2}§. 2.}
\Sperr{Lemma}: \emph{Wenn sich alle Zweige einer \Sperr{transcendenten} analytischen Function durch einen unter ihnen rational ausdrücken lassen, so lassen sie sich alle durch denselben linear ausdrücken.}

\Sperr{Beweis}: Ist \(y\) ein Element einer transcendenten analytischen Function von \(x\), so muss jede algebraische Gleichung zwischen \(x\) und \(y\) eine Identität sein, also gültig bleiben, wenn unter \(y\) eine von \(x\) unabhängige Variable verstanden wird. Wenn nun \(y\) auf einer durch keinen singulären Punkt hindurchführenden geschlossenen Linie \(A\) in \(z\) übergeht, so muss \(z\), falls es ein von \(y\) verschiedenes Element der betrachteten analytischen Function ist, der Annahme nach eine rationale Function von \(y\) sein,
\[z = f(y),\]
deren Coefficienten rationale Functionen von \(x\) sind. Geht \(y\) auf dem in umgekehrter Richtung durchlaufenen Wege \(A\), den wir mit \(A^{-1}\) bezeichnen, in \(u\) über, so ist auch \(u = g(y)\) eine rationale Function von \(y\) und \(x\). Dann nimmt \(u\) auf dem Wege \(A\) den Werth \(y\) an. Nun nimmt aber \(u = g(y)\) auf dem Wege \(A\), auf dem sich \(y\) in \(z\) verwandelt, den Werth \(g(z)\) an. Daher muss
\[y = g(z)\]
sein. Aus den beiden ermittelten Relationen ergiebt sich die algebraische \NFolio{F08}{185}Gleichung
\[y = g(f(y))\]
zwischen \(x\) und \(y\), welche nach der Voraussetzung identisch gelten muss. Folglich muss auch, wenn \(y\) und \(z\) zwei von \(x\) unabhängige Variabeln sind, die Gleichung \(z = f(y)\) durch die Gleichung \(y = g(z)\) aufgelöst werden. Von zwei unbeschränkt veränderlichen Grössen kann aber nur dann jede eine rationale Function der andern sein, wenn jede eine lineare Function der andern ist. Daher lassen sich alle Zweige der untersuchten transcendenten Function linear durch \(y\) ausdrücken.

\Head{\SecMark{F08-s3}{§ 3}§. 3.}
Wenn die Integrale der linearen Differentialgleichung \(P = 0\) nicht sämmtlich algebraische Functionen sind, sich aber alle durch das Integral \(y\) rational ausdrücken lassen, so kann \(y\) keine algebraische Function sein. Auch darf es keine eindeutige Function sein. Denn eine eindeutige Function, die nur eine endliche Anzahl singulärer Stellen hat und an jeder derselben endlich bleibt, wenn sie mit einer endlichen Potenz der Aenderung der Variabeln multiplicirt wird, ist eine rationale Function. \(y\) aber ist keine algebraische, also auch keine rationale Function. Da nun alle Zweige der mehrwerthigen transcendenten Function, welche durch das Element \(y\) bestimmt ist, ebenfalls die Differentialgleichung \(P = 0\) befriedigen, so müssen sie sich alle rational durch \(y\) ausdrücken lassen, und folglich nach dem eben bewiesenen Lemma ganze oder gebrochene lineare Functionen von \(y\) sein.

Auf einem geschlossenen Wege \(A\) verwandle sich \(y\) in einen Ausdruck von der Form \(y_1 = ky+r\), in welchem \(k\) und \(r\) rationale Functionen von \(x\) sind. Dann geht \(y\), wenn \(x\) die Strecke \(A\) zwei Mal hintereinander durchläuft, also auf einem Wege, den wir mit \(A^2\) bezeichnen wollen, in \(y_2 = k(ky+r)+r = k^2 y+(k+1)r\), auf dem Wege \(A^3\) in \(y_3 = k^3 y+(k^2+k+1)r\) u. s. w. über. Da diese Functionen nicht alle unter einander unabhängig sein können, so besteht zwischen einer gewissen Anzahl von ihnen eine lineare Gleichung mit constanten Coefficienten \(cy+c_1 y_1+\cdots+c_\nu y = 0\)\Sic{f092}, die als algebraische Gleichung zwischen \(x\) und \(y\) eine Identität sein muss. In derselben muss also der Coefficient von \(y\), \(c+c_1 k+c_2 k^2+\cdots+c k^\nu = 0\)\Sic{f093} sein. Daher ist \(k\), als Wurzel einer algebraischen Gleichung mit constanten Coefficienten, eine constante Grösse. Dieselbe ist von Null verschieden, \NFolio{F08}{186}da sonst die rationale Function \(y_1 = r\) auf dem Wege \(A^{-1}\) in die transcendente Function \(y\) übergehen würde. Wenn demnach \(y\) auf einem geschlossenen Wege in eine ganze lineare Function \(ky+r\) übergeht, so ist \(k\) eine von Null verschiedene Constante. Wir untersuchen zuerst den Fall, wo alle Zweige der Function \(y\) diese Form haben, sodann den, wo einige Zweige gebrochene lineare Functionen von \(y\) sind.

\Head{\SecMark{F08-s4}{§ 4}§. 4.}
Sind \(y\) und \(ky+r\) zwei Integrale der Differentialgleichung \(P = 0\), so muss auch \(r\) dieselbe befriedigen. Wenn nun \(x\) von einer bestimmten Ausgangsstelle an andere und andere geschlossene Wege durchläuft, so nimmt sowohl die Constante \(k\), als auch die rationale Function \(r\) in den Ausdrücken \(ky+r\), in die \(y\) übergeht, andere und andere Werthe an. Da aber die Functionen \(r\) sämmtlich der Differentialgleichung \(P = 0\) genügen, so müssen sie sich durch eine gewisse Anzahl unter ihnen \(r_1\), \(r_2\), \(\ldots\) \(r_\nu\), die unter einander unabhängig sind, linear ausdrücken lassen. Die verschiedenen Zweige der Function \(y\) haben daher alle die Form
\[ky+k_1 r_1+k_2 r_2+\cdots+k_\nu r_\nu\]
und folglich die der Function
\[t = \begin{vmatrix} y^{(\nu)} & y^{(\nu-1)} & \ldots & y \\ r_1^{(\nu)} & r_1^{(\nu-1)} & \ldots & r_1 \\ r_2^{(\nu)} & r_2^{(\nu-1)} & \ldots & r_2 \\ \dots & \dots & \dots & \dots \\ r_\nu^{(\nu)} & r_\nu^{(\nu-1)} & \ldots & r_\nu \end{vmatrix} : \begin{vmatrix} r_1^{(\nu-1)} & \ldots & r_1 \\ r_2^{(\nu-1)} & \ldots & r_2 \\ \dots & \dots & \dots \\ r_\nu^{(\nu-1)} & \ldots & r_\nu \end{vmatrix} = y^{(\nu)}+q_1 y^{(\nu-1)}+\cdots+q_\nu y\]
alle die Form \(kt\). Diese Function ist, da \(r_1\), \(r_2\), \(\ldots\) \(r_\nu\) unter einander unabhängig sind, nicht identisch unendlich, und da auch \(y\), \(r_1\), \(r_2\), \(\ldots\) \(r_\nu\) unter einander unabhängig sind, nicht identisch Null. Demnach ist \(\frac{d\log t}{dx}\) eine überall eindeutig definirte Function und folglich, weil sie an jeder Stelle endlich bleibt, wenn sie mit einer endlichen Potenz der Aenderung der Variabeln multiplicirt wird, eine rationale Function von \(x\). Dieselbe muss, weil \(t\) die eben erwähnte Eigenschaft gleichfalls besitzt, die Form
\[\frac{\alpha_1}{x-a_1}+\frac{\alpha_2}{x-a_2}+\cdots+\frac{\alpha_\mu}{x-a_\mu}\]
haben. Daher ist
\[t = \alpha(x-a_1)^{\alpha_1}(x-a_2)^{\alpha_2} \ldots (x-a_\mu)^{\alpha_\mu}.\]

\NFolio{F08}{187}Nun genügt \(y\) der completen linearen Differentialgleichung
\[y^{(\nu)}+q_1 y^{(\nu-1)}+\cdots+q_\nu y = t,\]
und die Functionen \(r_1\), \(r_2\), \(\ldots\) \(r_\nu\) bilden ein vollständiges System von einander unabhängiger Integrale der reducirten Differentialgleichung
\[y^{(\nu)}+q_1 y^{(\nu-1)}+\cdots+q_\nu y = 0.\]

Sind daher \(s_1\), \(s_2\), \(\ldots\) \(s_\nu\) die ihnen adjungirten Functionen, so ist nach bekannten Regeln (\emph{Baltzer}, Determinanten §. 9, \Go{de-F08-s4}{4}. Vergl. dieses Journal Bd. 77 pag. 256)
\[y = r_1 \int s_1 t\,dx+r_2 \int s_2 t\,dx+\cdots+r_\nu \int s_\nu t\,dx = T.\]

Umgekehrt überzeugt man sich leicht davon, dass der für die Function \(y\) ermittelte Ausdruck \(T\) allen an sie gestellten Anforderungen genügt, er müsste denn eine algebraische Function darstellen.

Die charakteristische Eigenschaft der Function \(T\) besteht darin, dass sich alle ihre Zweige in der Form \(kT+r\) darstellen lassen. Es ist also noch zu ermitteln, unter welchen Bedingungen eine Function \(y\), die auf jedem geschlossenen Wege in einen Ausdruck von der Form \(ky+r\) übergeht, einer algebraischen Gleichung genügt. In diesem Falle muss für jeden Weg, für welchen \(k = 1\) ist, \(r = 0\) sein. Denn ginge \(y\) auf der Linie \(A\) in \(y+r\) über, so würde es sich auf \(A^2\) in \(y+2r\), auf \(A^3\) in \(y+3r\) u. s. w. verwandeln, also unzählig viele Werthe annehmen, folglich keine algebraische Function sein. Daher können wir \(r = (1-k)u\) setzen. Wenn dann \(y\) auf dem Wege \(A\) in \(ky+(1-k)u\) übergeht, so verwandelt es sich auf \(A^2\) in \(k^2 y+(1-k^2)u\), auf \(A^3\) in \(k^3 y+(1-k^3)u\) u. s. w. Da eine algebraische Function, wenn die Variable einen geschlossenen Weg mehrmals durchläuft, schliesslich wieder zu dem Ausgangswerthe zurückkehrt, so muss es eine Zahl \(\alpha\) geben, für welche \(k^\alpha y+(1-k^\alpha)u = y\) oder \((1-k^\alpha)(y-u) = 0\) ist. Dann ist entweder \(y = u\) eine rationale, also eindeutige Function und folglich für alle Wege \(k = 1\), oder es ist \(1-k^\alpha = 0\) und folglich \(k\) eine Einheitswurzel. Geht \(y\) auf dem Wege \(A\) in \(ky+(1-k)u\) und auf \(B\) in \(ly+(1-l)v\) über, wo \(k\) und \(l\) von Eins verschieden sein mögen, so lassen sich die beiden Einheitswurzeln \(k\) und \(l\) als Potenzen einer einzigen Einheitswurzel \(\varrho\) darstellen, \(k = \varrho^\alpha\), \(l = \varrho^\beta\), und man kann \(\varrho\) so wählen, dass \(\alpha\) und \(\beta\) keinen Divisor gemeinsam haben. Denn wäre \(\gamma\) ihr grösster gemeinsamer Divisor, so brauchte man nur \(\varrho\) durch \(\varrho^\gamma\) zu ersetzen. Bestimmt \NFolio{F08}{188}man dann zwei ganze Zahlen \(\alpha'\) und \(\beta'\) so, dass \(\alpha\alpha'+\beta\beta' = 1\) ist, so geht \(y\) auf dem Wege \(A^{\alpha'} B^{\beta'} = C\) in einen Ausdruck von der Form \(\varrho y+(1-\varrho)w\) über. Daher verwandelt es sich auf dem Wege \(C^\alpha A^{-1}\) in \(y+(1-\varrho^\alpha)(w-u)\) und auf \(C^\beta B^{-1}\) in \(y+(1-\varrho^\beta)(w-v)\). Da in diesen Ausdrücken die Coefficienten von \(y\) gleich Eins sind, so müssen die von \(y\) unabhängigen Glieder verschwinden. Nun ist aber vorausgesetzt, dass \(k = \varrho^\alpha\) und \(l = \varrho^\beta\) von Eins verschieden sind. Daher ist \(w = u\) und \(w = v\) und folglich \(v = u\). Oder wenn \(y\) auf irgend einem Wege \(A\) in \(ky+(1-k)u\) übergeht, so ist \(u\) für alle Wege eine und dieselbe Function. Wenn also der Ausdruck \(T\) eine algebraische Function darstellen soll, so muss in demselben \(\nu = 1\) sein.

Auf einem Wege, auf dem \(y\) den Werth \(ky+(1-k)u\) annimmt, geht \(y-u\) in \(k(y-u)\) über. Da keiner der Exponenten, zu denen die verschiedenen Einheitswurzeln \(k\) gehören, den Grad der irreductibeln Gleichung, der \(y\) genügt, überschreiten darf, so kann eine Zahl \(\varkappa\) so bestimmt werden, dass \(k^\varkappa\) für alle Werthe von \(k\) gleich 1 ist. Dann ist \((y-u)^\varkappa = v\) eine eindeutige algebraische, also eine rationale Function. Folglich ist \(y = u+\sqrt[\varkappa]{v}\). Damit also der Ausdruck \(T\) eine algebraische Function darstellt, muss
\[r = 1, \quad r_1 = u, \quad s_1 = \frac{1}{u}, \quad t = u \frac{d}{dx} \sqrt[\varkappa]{w}\text{\Sic{f094}}\]
sein, wo \(u\) und \(w\) \(\left(= \frac{v}{u^\varkappa}\right)\) rationale Functionen sind.

\Head{\SecMark{F08-s5}{§ 5}§. 5.}
Wir nehmen jetzt an, dass sich unter den verschiedenen Zweigen der Function \(y\) auch solche befinden, die sich als \emph{gebrochene} lineare Functionen von \(y\) darstellen lassen. Diese können wir auf die Form \(s+\frac{v}{y-u}\) bringen, wo \(s\), \(u\) und \(v\) rationale Functionen von \(x\) sind, von denen \(v\) nicht identisch verschwinden kann, da sonst die transcendente Function \(y\) in die rationale Function \(s\) übergehen könnte.

Die sämmtlichen Zweige der Function \(y\) lassen sich durch eine gewisse Anzahl von ihnen linear ausdrücken, zwischen denen selbst keine lineare Gleichung mit constanten Coefficienten besteht. In einem solchen vollständigen Systeme unter einander unabhängiger Functionen mögen sich
\[y_1 = s_1+\frac{v_1}{y-u_1}, \quad y_2 = s_2+\frac{v_2}{y-u_2}, \quad \cdots \quad y_\nu = s_\nu+\frac{v_\nu}{y-u_\nu}\]
als gebrochene, \(y_{\nu+1}\), \(y_{\nu+2}\), \(\ldots\) als ganze Functionen von \(y\) darstellen lassen. \NFolio{F08}{189}Ist dann \(s+\frac{v}{y-u}\) irgend eine andere gebrochene Function, in welche \(y\) auf dem Wege \(A\) übergeht, so ist
\[s+\frac{v}{y-u} = c_1 y_1+c_2 y_2+\cdots+c_\nu y_\nu+c_{\nu+1} y_{\nu+1}+c_{\nu+2} y_{\nu+2}+\cdots,\]
und diese Gleichung muss, als algebraische Gleichung zwischen \(x\) und \(y\), identisch gelten. Daher muss \(u\) einer der Functionen \(u_1\), \(u_2\), \(\ldots\) \(u_\nu\) gleich sein. Denn sonst gäbe es, da jede der Gleichungen \(u-u_1 = 0\), \(u-u_2 = 0\), \(\ldots\) \(u-u_\nu = 0\) nur eine endliche Anzahl von Wurzeln hätte, unzählig viele Werthe von \(x\), für die \(u\) mit keiner der Functionen \(u_1\), \(u_2\), \(\ldots\) \(u_\nu\) gleichwerthig wäre. Für jeden dieser Werthe fände man aus der obigen Gleichung, indem man sie nach Potenzen von \(y-u\) entwickelt und die Coefficienten von \(\frac{1}{y-u}\) auf beiden Seiten vergleicht, \(v = 0\). Als rationale Function müsste daher \(v\), da es für unzählig viele Werthe verschwände, identisch Null sein, was nicht angeht. Daher muss \(u\) einer der Functionen \(u_1\), \(u_2\), \(\ldots\) \(u_\nu\) gleich sein, und ebenso \(s\), weil \(y\) auf dem Wege \(A^{-1}\) in \(u+\frac{v}{y-s}\) übergeht.

Die ganzen linearen Functionen von \(y\), in die sich \(y\) verwandeln kann, sind von der Form \(ky+r\), wo \(r\) eine rationale Function und \(k\) eine von Null verschiedene Constante ist. Es kommt darauf an zu zeigen, dass diese Constante unendlich viele verschiedene Werthe annimmt, wenn \(x\) der Reihe nach alle möglichen geschlossenen Linien durchläuft, auf denen \(y\) in eine ganze lineare Function von \(y\) übergeht. Verwandelt sich \(y\) auf dem Wege \(A\) in \(s+\frac{v}{y-u}\) und auf einem anderen Wege \(A'\) in \(s'+\frac{v'}{y-u}\), wo \(u\) für beide Wege dieselbe Function sei, so nimmt es auf dem Wege \(A' A^{-1}\) den Werth
\[s'+\frac{v'}{u+\frac{v}{y-s}-u} = \frac{v'}{v} y-\frac{v'}{v} s+s'\]
an, und da dies eine ganze lineare Function von \(y\) ist, so ist der Coefficient \(\frac{v'}{v}\) von \(y\) eine Constante \(k\) oder es ist \(v' = kv\). Wäre nun \(k\) nur einer endlichen Anzahl von Werthen fähig, so könnte demnach auch die Function \(v\) in allen vorkommenden gebrochenen linearen Functionen von \(y\), in denen \(u\) die nämliche Bedeutung hat, nur eine endliche Anzahl von Werthen annehmen. Da auch \(s\) und \(u\) nur eine endliche Anzahl von Werthen haben \NFolio{F08}{190}können, so würde es überhaupt nur eine endliche Anzahl gebrochener Functionen von \(y\) geben, in die \(y\) übergehen könnte. Verwandelt sich \(y\) auf dem Wege \(A\) in \(s+\frac{v}{y-u}\) und auf \(B\) in \(ky+r\), so geht es auf \(AB\) in \(s+\frac{v}{ky+r-u}\) über und folglich ist \(\frac{u-r}{k} = u'\), wo jede der beiden Grössen \(u\) und \(u'\) einen der Werthe \(u_1\), \(u_2\), \(\ldots\) \(u_\nu\) hat. Daher könnte auch \(r\) nur eine endliche Anzahl verschiedener Werthe annehmen. Es könnte also \(y\) überhaupt nur in eine endliche Anzahl verschiedener Werthe übergehen. Durchläuft \(x\) irgend einen durch keinen singulären Punkt hindurchführenden geschlossenen Weg \(C\), so werden die verschiedenen Zweige der Function \(y\) nur unter einander vertauscht. Denn wenn sowohl \(y_\alpha\) als auch \(y_\beta\) in \(y_\gamma\) übergingen, so würde \(y_\gamma\) auf \(C^{-1}\) sowohl in \(y_\alpha\) als auch in \(y_\beta\) übergehen und daher \(y_\alpha = y_\beta\) sein. Eine ganze rationale symmetrische Function der verschiedenen Zweige der Function \(y\) wäre also eine eindeutige und folglich nach einem schon öfter angewandten Schlusse eine rationale Function von \(x\). Mithin wäre \(y\) eine Wurzel einer algebraischen Gleichung, deren Coefficienten rationale Functionen von \(x\) wären. Da aber \(y\) eine transcendente Function ist, so muss die Zahl der Werthe von \(k\) unbegrenzt sein.

Nun giebt es nur eine endliche Anzahl von Einheitswurzeln, welche zu einem Exponenten gehören, der eine gewisse Grenze, z. B. \(\nu\), nicht überschreitet. Daher muss eine Linie \(B\) existiren, auf der \(y\) in \(ky+r\) übergeht, wo \(k\) keine solche Einheitswurzel ist. Verwandelt sich \(y\) auf dem Wege \(A\) in \(ky+r\)\Sic{f095}, so geht es auf \(AB\) in
\[s+\frac{k^{-1}v}{y-k^{-1}(u-r)}, \quad \text{auf } AB^2 \text{ in} \quad s+\frac{k^{-2}v}{y-k^{-2}(u-(1+k)r)}\]
u. s. w. über. Da folglich jeder der Ausdrücke
\[u, \quad k^{-1}(u-r), \quad k^{-2}(u-(1+k)r), \quad k^{-2}(u-(1+k+k^2)r), \quad \ldots\text{\Sic{f096}}\]
einer der Functionen \(u_1\), \(u_2\), \(\ldots\) \(u_\nu\) gleich sein muss, so besteht eine Gleichung von der Form
\[k^{-\alpha}(u-(1+k+k^2+\cdots+k^{\alpha-1})r) = k^{-\beta}(u-(1+k+k^2+\cdots+k^{\beta-1})r),\]
in der \(\alpha\) und \(\beta\) zwei von einander verschiedene ganze Zahlen zwischen Null und \(\nu\) bedeuten. Daraus folgt
\[(k^\alpha-k^\beta)(r-(1-k)u) = 0,\]
und da \(k\) keine Einheitswurzel ist, deren Exponent \(\leq \nu\) ist,
\[u = \frac{r}{1-k}.\] \NFolio{F08}{191}Indem man alle Linien \(A\), auf denen \(y\) in eine gebrochene lineare Function von \(y\) übergeht, mit der Linie \(B\) zusammenstellt, erkennt man, dass für jede derselben der Ausdruck \(u\) eine und dieselbe Function bedeutet. Da \(y\) auf dem Wege \(A^{-1}\) in \(u+\frac{v}{y-s}\) übergeht, so ist auch \(s = u\). Die verschiedenen Werthe von \(v\) können sich daher, wie schon oben gezeigt, nur durch constante Factoren von einander unterscheiden, und demnach sind alle gebrochenen Functionen, in die sich \(y\) verwandeln kann, von der Form \(u+\frac{kv}{y-u}\), wo \(u\) und \(v\) in allen dieselbe Bedeutung haben.

Geht \(y\) auf der Linie \(A\) in \(u+\frac{v}{y-u}\) und auf \(B\) in \(ky+r\) über, so nimmt es auf \(AB\) den Werth \(u+\frac{k^{-1}v}{y-k^{-1}(u-r)}\) an und daher ist \(k^{-1}(u-r) = u\) oder \(r = (1-k)u\). Alle verschiedenen Werthe von \(y\) sind daher in einer der beiden Formen \(ky+(1-k)u\) und \(u+\frac{kv}{y-u}\) enthalten, wo nur die Constante \(k\) für die verschiedenen Zweige verschiedene, und zwar unzählig viele Werthe hat. Alle Zweige der Function \(y-u\) haben somit eine der beiden Formen \(k(y-u)\) oder \(\frac{kv}{y-u}\), und alle Zweige der Function \(\frac{y-u}{\sqrt{v}} = z\) eine der beiden Formen \(kz\) oder \(\frac{k}{z}\). Folglich ist \(\left(\frac{d\log z}{dx}\right)^2 = w\) eine eindeutige und mithin eine rationale Function von \(x\). Damit aber \(z\) an jeder Stelle endlich bleibt, wenn es mit einer endlichen Potenz der Aenderung des Arguments multiplicirt wird, muss diese rationale Function die Form
\[w = \frac{w_2}{w_0^2}\]
haben, wo \(w_0\) eine ganze Function \(\mu\)\textsuperscript{ten} Grades ohne quadratischen Theiler und \(w_2\) eine ganze Function höchstens \((2\mu-2)\)\textsuperscript{ten} Grades bedeutet. Umgekehrt ist leicht zu zeigen, dass der für die Function \(y\) ermittelte Ausdruck
\[y = u+\sqrt{v} e^{\int \sqrt{w}\,dx} = U\]
allen an sie gestellten Anforderungen genügt, wofern er nicht eine algebraische Function darstellt.

In diesem Falle ist auch \(z = e^{\int \sqrt{w}\,dx}\) eine algebraische Function. Dieselbe ist dadurch charakterisirt, dass alle ihre Zweige die Form \(kz\) oder \(\frac{k}{z}\) haben. Damit sie algebraisch sei, muss eine Zahl \(\varkappa\) so bestimmt werden \NFolio{F08}{192}können, dass \(k^\varkappa\) für alle vorkommenden Werthe von \(k\) gleich 1 ist. (Vergl. \Go{de-F08-s4}{§. 4}.) Dann kann \(z^\varkappa\) auf einem Wege, auf dem es sich ändert, nur in \(z^{-\varkappa}\) übergehen, und daher ist \(z^\varkappa+z^{-\varkappa} = 2t\) eine eindeutige algebraische, also eine rationale Function von \(x\). Demnach ist
\[y = u+\sqrt{v} \sqrt[\varkappa]{t+\sqrt{t^2-1}}.\]
(Vergl. \emph{Abel}, œuvres complètes, tom. I. p. 33.)

\Head{\SecMark{F08-s6}{§ 6}§. 6.}
Wir sind zu dem Resultate gelangt, dass eine Differentialgleichung von der Form \(P = 0\) algebraisch integrirbar ist, wenn sie ein Integral besitzt, durch welches sich alle ihre andern Integrale rational ausdrücken lassen, es sei denn, dass dieses Integral eine der beiden Formen \(T\) oder \(U\) hat. Dies Ergebniss lässt sich in einem besonders wichtigen Falle eleganter aussprechen.

Eine Differentialgleichung von der Form \(P = 0\) nenne ich irreductibel, wenn sie mit keiner Differentialgleichung niedrigerer Ordnung von derselben Form ein Integral gemeinsam hat, im entgegengesetzten Falle reductibel (siehe dieses Journal Bd. 76 pag. 236). Die Differentialgleichung, der \(T\) genügt, wird auch durch \(r_1\), \(r_2\), \(\ldots\) \(r_\nu\) befriedigt. Jede dieser rationalen Functionen genügt aber einer Differentialgleichung erster Ordnung von der Form \(P = 0\). Solange also \(\nu\) von Null verschieden ist, genügt \(T\) einer reductibeln Differentialgleichung. Ist aber \(\nu = 0\), so ist \(T = t\) und genügt einer Differentialgleichung erster Ordnung von der Form \(P = 0\).

Die Differentialgleichung, der \(U\) genügt, wird auch durch Ausdrücke von der Form \(kU+(1-k)u\) befriedigt, in denen \(k\), falls \(U\) eine transcendente Function ist, unzählig viele Werthe annehmen kann. Daher genügt ihr auch die rationale Function \(u\) und folglich ist sie reductibel, so lange \(u\) von Null verschieden ist. Ist aber \(u = 0\), so genügt \(y = \sqrt{v} e^{\int \sqrt{w}\,dx}\) der Differentialgleichung
\[\left(\frac{d\log\left(\frac{y}{\sqrt{v}}\right)}{dx}\right)^2 = w\]
oder der linearen Differentialgleichung zweiter Ordnung
\[\frac{d^2 y}{dx^2}-\left(\frac{v'}{v}+\tfrac{1}{2}\frac{w'}{w}\right)\frac{dy}{dx}+\left(\tfrac{3}{4}\left(\frac{v'}{v}\right)^2-\tfrac{1}{2}\frac{v''}{v}+\tfrac{1}{4}\frac{v'w'}{vw}-w\right)y = 0.\] \NFolio{F08}{193}Es lässt sich zeigen, dass dieselbe, falls \(y\) eine transcendente Function ist, nur reductibel ist, wenn \(w\) ein Quadrat ist. Aus unsern Betrachtungen ergiebt sich nun der Satz:

\emph{Wenn eine irreductible lineare Differentialgleichung \(P = 0\) von einer höheren als der zweiten Ordnung ein Integral besitzt, durch welches sich alle andern rational ausdrücken lassen, so sind alle ihre Integrale algebraische Functionen.}

Berlin, den 15. Januar 1875.

\selectlanguage{german}\frenchspacing
\UnitStart{F09}{1}{1875c. Die regulären Integrale}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 80 (1875), pp.~317–333}
\NFolio{F09}{317}\ChapTitle{Ueber die regulären Integrale der linearen Differentialgleichungen.}
\Center{(Von Herrn \emph{G. Frobenius}.)}
\ShortRule
Die Integrale einer homogenen linearen Differentialgleichung, deren Coefficienten in der Umgebung des Nullpunktes eindeutige analytische Functionen sind, haben die Form\Fn{\emph{Fuchs}, dieses Journal Bd. 66 pag. 16.}
\[x^{\varrho}(u_0(lx)^{\varkappa}+u_1(lx)^{\varkappa-1}+\cdots+u_{\varkappa}),\]
wo \(u_0\), \(u_1\), \(\ldots\) \(u_{\varkappa}\) nach ganzen positiven und negativen Potenzen von \(x\) in Reihen entwickelt werden können, oder sie sind lineare Verbindungen mehrerer Ausdrücke von der angegebenen Gestalt. Die Coefficienten jener Potenzreihen hat man bisher nur in dem Falle ermitteln können, wenn sie negative Potenzen der Variabeln nur in endlicher Anzahl enthalten. Dergleichen Integrale sind daher \emph{reguläre} Integrale genannt worden\Fn{\emph{Thomé}, dieses Journal Bd. 75 pag. 266.}. Nachdem Herr \emph{Fuchs} eingehend diejenigen Differentialgleichungen behandelt hatte, welche ausschliesslich reguläre Integrale enthalten, hat Herr \emph{Thomé} die Untersuchung auch auf solche ausgedehnt, welche nur eine beschränkte Anzahl regulärer Integrale haben, und ist dabei zu einigen bemerkenswerthen Ergebnissen gelangt. Der Begriff der Irreductibilität, welchen ich in die Theorie der linearen Differentialgleichungen eingeführt habe\Fn{Dieses Journal Bd. 76 pag. 236.}, gestattete mir, einige seiner Sätze auf eine sehr einfache Weise und ohne die mindeste Rechnung abzuleiten. Den Weg, welchen ich dabei eingeschlagen habe, gedenke ich hier kurz mitzutheilen. Der besseren Uebersicht wegen schicke ich in den drei ersten Paragraphen einige formale Betrachtungen voraus.

\Head{\SecMark{F09-s1}{§ 1}§. 1.}
Wir beschäftigen uns im folgenden mit Differentialgleichungen von der Form\NFolio{F09}{318}
\[P_0y+P_1Dy+\cdots+P_{\alpha}D^{\alpha}y=0,\]
deren Coefficienten in der Umgebung des Nullpunktes den Charakter rationaler Functionen haben, also nach ganzen Potenzen von \(x\) in Reihen entwickelt werden können, welche negative Potenzen nur in endlicher Anzahl enthalten. Wo ich daher von Differentialgleichungen schlechthin spreche, sind stets \Sperr{lineare von der angegebenen Gestalt} darunter zu verstehen. Die linke Seite derselben bezeichne ich mit \(P(y)\) oder auch nur mit \(P\).

Setzt man in dem Differentialausdruck \(P(y)\) an die Stelle der unbestimmten Function \(y\) die Function \(x^{\varrho}\), so erhält man einen Ausdruck \(P(x^{\varrho})\), den ich die \emph{charakteristische Function} der Differentialgleichung \(P=0\) oder des Differentialausdrucks \(P\) nennen werde. Ebenso, wie \(P_0\), \(P_1\), \(\ldots\) \(P_{\alpha}\) kann auch
\[x^{-\varrho}P(x^{\varrho})=P_0+P_1x^{-1}\varrho+\cdots+P_{\alpha}x^{-\alpha}\varrho(\varrho-1)\ldots(\varrho-\alpha+1)\]
nach aufsteigenden Potenzen von \(x\) in eine Reihe entwickelt werden, die negative Potenzen nur in endlicher Anzahl enthält, und deren Coefficienten ganze Functionen höchstens \(\alpha\)\textsuperscript{ten} Grades von \(\varrho\) sind. Den Coefficienten des Anfangsgliedes dieser Reihe \(f(\varrho)\), nenne ich die \emph{determinirende Function}\Fn{Die Gleichung \(f(\varrho)=0\) ist von Herrn \emph{Fuchs} (dieses Journal Bd. 68 pag. 15) die „\emph{determinirende Fundamentalgleichung}“ genannt worden. Ich schlage vor, dafür kurz „\emph{determinirende Gleichung}“ zu sagen. Damit ist ihre Bedeutung hinlänglich hervorgehoben, und zugleich der Vortheil gewonnen, ihre linke Seite „\emph{determinirende Function}“ nennen zu können. Ist \(\beta\) der Grad von \(f(\varrho)\), so nennt Herr \emph{Thomé} (dieses Journal Bd. 75 pag. 267) die Zahl \(\alpha-\beta=h\) den „\emph{charakteristischen Index}“ der Differentialgleichung \(P=0\). Indessen scheint es mir überflüssig, für den Grad jener Function einen besonderen Namen einzuführen.} der Differentialgleichung \(P=0\) oder des Differentialausdrucks \(P\).

Wenn ein Differentialausdruck \(P(y)\) gegeben ist, so ist auch seine charakteristische Function \(P(x^{\varrho})\) bekannt. Umgekehrt ist aber auch durch die charakteristische Function, d. h. durch eine ganze Function von \(\varrho\), multiplicirt mit \(x^{\varrho}\), der Differentialausdruck vollständig bestimmt. Denn eine ganze Function von \(\varrho\) kann man stets und nur auf eine Weise auf die Form
\[g(\varrho)=\sum a_{\nu}\varrho(\varrho-1)\ldots(\varrho-\nu+1)\]
bringen. Ist nämlich \(\Delta g(\varrho)=g(\varrho+1)-g(\varrho)\), so ist
\[a_{\nu}=\left[\frac{\Delta^{\nu}g(\varrho)}{1\ldotp2\ldots\nu}\right]_{\varrho=0}.\] \NFolio{F09}{319}Ist also \(f(x,\varrho)\) eine ganze Function von \(\varrho\), deren Coefficienten Functionen von \(x\) sind, so ist der Differentialausdruck, dessen charakteristische Function \(x^{\varrho}f(x,\varrho)\) ist,
\[\sum\frac{\Delta^{\nu}f(x,\varrho)}{1\ldotp2\ldots\nu}D^{\nu}y,\text{\Sic{f097}}\]
wo sich das Zeichen \(\Delta\) auf den Parameter \(\varrho\) bezieht, und nach Ausführung der Operation \(\varrho=0\) zu setzen ist\Fn{Mit Hülfe dieser Bemerkung kann man einige häufig gebrauchte Umformungen linearer Differentialgleichungen leicht ausführen. Geht z. B. der Differentialausdruck \(P_x(y)\equiv P_0y+P_1D_xy+\cdots+P_{\alpha}D_x^{\alpha}y\) durch die Substitution \(x=t^{-1}\) in \(Q_t(y)\) über, so ist \(P_x(x^{-\varrho})\equiv Q_t(t^{\varrho})\). Ist daher \(P_x(x^{-\varrho})=x^{\varrho}f(x,\varrho)\)\Sic{f098} die charakteristische Function des Ausdrucks \(P\), so ist \(Q_t(t^{\varrho})=t^{\varrho}f(t^{-1},-\varrho)\) die des transformirten Ausdrucks. Bringt man diese auf die Form \(\sum Q_{\nu}\varrho(\varrho-1)\ldots(\varrho-\nu+1)\), so ist \(Q_t(y)\equiv Q_0y+Q_1tD_ty+\cdots+Q_{\alpha}t^{\alpha}D_t^{\alpha}y\). In ähnlicher Weise kann man die Substitutionen \(x=\log t\) und \(x=e^t\) durchführen.}.

Um von der charakteristischen und der determinirenden Function einer Differentialgleichung ein anschaulicheres Bild zu erhalten, denke ich mir dieselbe, was durch Multiplication mit einer geeigneten Potenz von \(x\) stets möglich ist, auf die Form
\[A(y)\equiv A_0y+A_1xDy+\cdots+A_{\alpha}x^{\alpha}D^{\alpha}y=0\FnM\]\FnT{Wir bedienen uns des Zeichens \(\equiv\), um die Identität von zwei Differentialausdrücken zu bezeichnen.}
gebracht, wo die Reihen \(A_0\), \(A_1\), \(\ldots\) \(A_{\alpha}\) nur positive Potenzen von \(x\) enthalten und für \(x=0\) nicht sämmtlich verschwinden. Diese Form der linken Seite einer Differentialgleichung will ich ihre \emph{Normalform} nennen. Die charakteristische Function des Differentialausdrucks \(A\)
\[A(x^{\varrho})=x^{\varrho}(A_0+A_1\varrho+\cdots+A_{\alpha}\varrho(\varrho-1)\ldots(\varrho-\alpha+1))\]
enthält, durch \(x^{\varrho}\) dividirt, nur positive Potenzen von \(x\) und verschwindet für \(x=0\) nicht identisch. Ihr constantes Glied ist die determinirende Function. Umgekehrt ist leicht zu sehen, dass ein Differentialausdruck die Normalform hat, wenn seine charakteristische Function jene beiden Bedingungen erfüllt. Von diesem Kriterium werde ich in den nächsten Paragraphen Gebrauch machen.

\Head{\SecMark{F09-s2}{§ 2}§. 2.}
Ist
\[A(y)\equiv P_0y+P_1Dy+\cdots+P_{\alpha}D^{\alpha}y\]
ein homogener linearer Differentialausdruck, so heisst
\[\Alpha(\eta)\equiv P_0\eta-D(P_1\eta)+\cdots+(-1)^{\alpha}D^{\alpha}(P_{\alpha}\eta)\] \NFolio{F09}{320}der \emph{adjungirte} Differentialausdruck\Fn{\emph{Fuchs}, dieses Journal Bd. 76 pag. 183.}. Bekanntlich ist
\[\eta A(y)-y\Alpha(\eta)\equiv DP(y,\eta),\]
wo \(P(y,\eta)\) sowohl in Bezug auf \(y\), als auch in Bezug anf\Sic{f099} \(\eta\) ein homogener linearer Differentialausdruck ist. Die Coefficienten dieses bilinearen Differentialausdrucks sind ganze lineare Functionen von \(P_0\), \(P_1\), \(\ldots\) \(P_{\alpha}\) und ihren Ableitungen. Setzt man in der obigen Identität \(y=x^{-\varrho-\nu-1}\) und \(\eta=x^{\varrho}\), wo \(\nu\) eine positive oder negative ganze Zahl ist, so erhält man
\[x^{\varrho}A(x^{-\varrho-\nu-1})-x^{-\varrho-\nu-1}\Alpha(x^{\varrho})=DP(x^{-\varrho-\nu-1},x^{\varrho}).\]
Die linke Seite dieser Gleichung, in welcher nur \Sperr{ganze} Potenzen von \(x\) vorkommen, ist also die Ableitung einer Potenzreihe, enthält folglich \(x^{-1}\) nicht. Ist aber
\[A(x^{\varrho})=\sum f_{\lambda}(\varrho)x^{\varrho+\lambda}\]
die charakteristische Function von \(A\), so ist der Coefficient von \(x^{-1}\) in \(x^{\varrho}A(x^{-\varrho-\nu-1})\) gleich \(f_{\nu}(-\varrho-\nu-1)\); und ist
\[\Alpha(x^{\varrho})=\sum\varphi_{\lambda}(\varrho)x^{\varrho+\lambda}\]
die charakteristische Function von \(\Alpha\), so ist der Coefficient von \(x^{-1}\) in \(x^{-\varrho-\nu-1}\Alpha(x^{\varrho})\) gleich \(\varphi_{\nu}(\varrho)\). Daher ist\Fn{Vergl. \emph{Jacobi}, Mathematische Werke, Bd. I, pag. 369.}
\[\varphi_{\nu}(\varrho)=f_{\nu}(-\varrho-\nu-1),\quad f_{\nu}(\varrho)=\varphi_{\nu}(-\varrho-\nu-1),\]
oder es ist
\[\Alpha(x^{\varrho})=\sum f_{\nu}(-\varrho-\nu-1)x^{\varrho+\nu}\]
die charakteristische Function des adjungirten Differentialausdrucks, durch deren Angabe dieser Differentialausdruck, wie oben gezeigt, völlig bestimmt ist.

Wenn \(A\) die Normalform hat, so verschwindet \(f_{\nu}(\varrho)\) für negative \(\nu\), aber nicht für \(\nu=0\). Dasselbe gilt von \(\varphi_{\nu}(\varrho)=f_{\nu}(-\varrho-\nu-1)\) und folglich hat nach dem am Ende des vorigen Paragraphen entwickelten Kriterium auch \(\Alpha(\eta)\) die Normalform\Fn{Vergl. \emph{Fuchs}, dieses Journal Bd. 76 pag. 180.}. Zwischen den determinirenden Functionen beider Differentialausdrücke bestehen alsdann die Beziehungen\Fn{Vergl. \emph{Fuchs}, dieses Journal Bd. 76 pag. 180. \emph{Thomé}, dieses Journal Bd. 76. pag. 284.}
\[\varphi(\varrho)=f(-\varrho-1),\quad f(\varrho)=\varphi(-\varrho-1).\]
Die beiden determinirenden Functionen sind demnach von gleichem Grade\Fn{\emph{Thomé}, dieses Journal Bd. 75 pag. 276.}.

\NFolio{F09}{321}Beiläufig will ich noch erwähnen, dass sich die ermittelte Relation zwischen den beiden charakteristischen Functionen
\[A(x^{\varrho})=x^{\varrho}f(x,\varrho)\quad\text{und}\quad\Alpha(x^{\varrho})=x^{\varrho}\varphi(x,\varrho)\]
auf die elegante Form
\[\varphi(x,\varrho)=\sum\frac{x^{\nu}}{1\ldotp2\ldots\nu}D^{\nu}\Delta^{\nu}f(x,-\varrho-1)\]
bringen lässt, wo sich das Zeichen \(D\) auf die Variable \(x\) und das Zeichen \(\Delta\) auf den Parameter \(\varrho\) bezieht.

\Head{\SecMark{F09-s3}{§ 3}§. 3.}
Sind \(A\) und \(B\) zwei Differentialausdrücke, so bezeichne ich mit \(AB\equiv C\) den Differentialausdruck, den man erhält, indem man die durch das Zeichen \(A\) ausgedrückte Operation auf den Ausdruck \(B\) anwendet, und nenne \(C\) aus \(A\) und \(B\) (in dieser Reihenfolge) \emph{zusammengesetzt}. Wenn die Coefficienten von \(A\) und \(B\), wie wir hier voraussetzen, in der Umgebung des Nullpunktes den Charakter rationaler Functionen haben, so gilt dies auch von den Coefficienten von \(C\). Sind
\[\begin{aligned}A(x^{\varrho})&=x^{\varrho}f(x,\varrho)=\sum f_{\lambda}(\varrho)x^{\varrho+\lambda},\\B(x^{\varrho})&=x^{\varrho}g(x,\varrho)=\sum g_{\mu}(\varrho)x^{\varrho+\mu},\\C(x^{\varrho})&=x^{\varrho}h(x,\varrho)=\sum h_{\nu}(\varrho)x^{\varrho+\nu}\end{aligned}\]
die charakteristischen Functionen dieser Differentialausdrücke, so ist
\[C(x^{\varrho})=AB(x^{\varrho})=A(\sum g_{\mu}(\varrho)x^{\varrho+\mu})=\sum g_{\mu}(\varrho)A(x^{\varrho+\mu})\]
oder
\[\sum\limits_{\nu}h_{\nu}(\varrho)x^{\nu}=\sum\limits_{\lambda,\mu}f_{\lambda}(\varrho+\mu)g_{\mu}(\varrho)x^{\lambda+\mu}.\]

Daraus geht hervor, dass, wenn zwei der Differentialausdrücke \(A\), \(B\), \(C\) die Normalform haben, auch der dritte sie haben muss. Indem man dann auf beiden Seiten dieser Gleichung \(x=0\) setzt, erhält man zwischen den determinirenden Functionen der drei Differentialausdrücke die Relation
\[h(\varrho)=f(\varrho)\ldotp g(\varrho).\]
Wir sprechen diese für die Theorie der linearen Differentialgleichungen sehr wichtige Beziehung in Form eines Satzes so aus\Fn{Vergl. \emph{Thomé}, dieses Journal Bd. 76, pag. 284 unten und 285 oben. Ein specieller Fall dieses Satzes ist bereits von Herrn \emph{Fuchs} (dieses Journal Bd. 68, pag. 20, Satz II.) gegeben worden.}:

\emph{Ist ein Differentialausdruck aus zweien oder mehreren Differentialausdrücken} \NFolio{F09}{322}\emph{in der Normalform zusammengesetzt, so hat er ebenfalls die Normalform, und seine determinirende Function ist das Product aus den determinirenden Functionen seiner Bestandtheile.}

Der Grad von \(h(\varrho)\) ist demnach die Summe der Grade von \(f(\varrho)\) und \(g(\varrho)\)\Fn{\emph{Thomé}, dieses Journal, Bd. 76, pag. 282.}. Beiläufig erwähne ich noch, dass sich die zwischen den charakteristischen Functionen von \(A\), \(B\) und \(C\) ermittelte Beziehung auf die Form
\[h(x,\varrho)=\sum\frac{x^{\nu}}{1\ldotp2\ldots\nu}\Delta^{\nu}f(x,\varrho)\ldotp D^{\nu}g(x,\varrho)\]
bringen lässt.

\Head{\SecMark{F09-s4}{§ 4}§. 4.}
Nach diesen formalen Betrachtungen wenden wir uns jetzt zu dem eigentlichen Gegenstande unserer Untersuchung. Herr \emph{Fuchs}\Fn{Dieses Journal Bd. 66, pag. 19 und Bd. 75, pag. 206.} hat gezeigt, dass die Aufgabe der Integration der linearen Differentialgleichungen auf die Lösung von zwei Problemen zurückkommt, die, wie es bis jetzt den Anschein hat, völlig von einander unabhängig sind. Das erste besteht darin, den Charakter der Integrale der Differentialgleichung in der Umgebung der singulären Stellen zu ergründen, das andere darin, die linearen Beziehungen zu ermitteln, welche zwischen zwei, in den Umgebungen von zwei singulären Punkten definirten, vollständigen Systemen von einander unabhängiger Integrale bestehen. Die Fragen, welche ich in meiner Abhandlung „\emph{\Go{de-F04}{Ueber den Begriff der Irreductibilität in der Theorie der linearen Differentialgleichungen}}“ (dieses Journal Bd. 76, pag. 236) angeregt habe, stehen in engster Beziehung zu dem zweiten Probleme. An dieser Stelle dagegen handelt es sich ausschliesslich um das erste Problem, um die Untersuchung einer linearen Differentialgleichung von der in §. 4\Sic{f100} angegebenen Gestalt in der Umgebung einer bestimmten Stelle, für welche ich der Einfachheit halber den Nullpunkt gewählt habe. Dies ist der durchgreifende Unterschied zwischen dem Begriff der Irreductibilität, den ich hier benutzen werde, und dem in der eben citirten Abhandlung definirten Begriffe.

Eine lineare Differentialgleichung, deren Coefficienten in der Umgebung des Nullpunktes den Charakter rationaler Functionen haben, nenne ich \emph{reductibel}, wenn sie mit einer linearen Differentialgleichung niedrigerer Ordnung, deren Coefficienten in der Umgebung des Nullpunktes denselben \NFolio{F09}{323}Charakter haben, ein Integral gemeinsam hat, im entgegengesetzten Falle \emph{irreductibel}. Die meisten der Sätze und Beweise, welche ich in der oben erwähnten Abhandlung gegeben habe, gelten auch für diesen abweichenden Begriff der Irreductibilität. Die Einführung dieses Begriffs hat den Zweck, das oben angeführte erste Problem wieder in zwei Aufgaben zu zerspalten, nämlich erstens\Fn{Ein specieller Fall dieser Aufgabe ist bereits von Herrn \emph{Thomé} behandelt worden (dieses Journal Bd. 76, pag. 292), nämlich die Frage, ob eine gegebene Differentialgleichung mit einer von der ersten Ordnung ein Integral gemeinsam hat.}, zu erkennen, ob eine gegebene Differentialgleichung reductibel ist oder nicht und zweitens, die Natur der Integrale der irreductibeln Differentialgleichungen zu ermitteln.

In dieser Abhandlung wollen wir uns aber nur mit einem bemerkenswerthen Falle der ersten Aufgabe beschäftigen, zu welchem man durch folgende Betrachtungen gelangt. Wenn eine Differentialgleichung \(C=0\) ein reguläres Integral besitzt, so hat sie auch eins von der Form \(x^{\varrho}v\), wo \(v\) eine nach ganzen positiven Potenzen von \(x\) fortschreitende Reihe ist, die für \(x=0\) nicht verschwindet\Fn{\emph{Fuchs}, dieses Journal Bd. 68, pag. 4 und 5.}. Dies genügt aber der Differentialgleichung erster Ordnung
\[B_1\equiv(\varrho v+xv')y-xvDy=0,\]
und daher ist die gegebene Differentialgleichung reductibel. Als ein besonderer Fall der ersten Aufgabe bietet sich demnach die zuerst von Herrn \emph{Thomé} aufgeworfene Frage dar, wie eine Differentialgleichung beschaffen sein muss, damit sich unter ihren Integralen auch reguläre befinden.

\Head{\SecMark{F09-s5}{§ 5}§. 5.}
Wenn man einen Ausdruck von der Form
\[w=x^{\varrho}(w_0(lx)^{\varkappa}+w_1(lx)^{\varkappa-1}+\cdots+w_{\varkappa}),\]
wo \(w_0\), \(w_1\), \(\ldots\) \(w_{\varkappa}\) in der Umgebung des Nullpunktes den Charakter rationaler Functionen haben, in einen Differentialausdruck \(B\) einsetzt, so erhält man, wie leicht zu übersehen,
\[B(w)=u=x^{\varrho}(u_0(lx)^{\varkappa}+u_1(lx)^{\varkappa-1}+\cdots+u_{\varkappa}),\]
wo \(u_0\), \(u_1\), \(\ldots\) \(u_{\varkappa}\) in der Umgebung des Nullpunktes ebenfalls den Charakter \NFolio{F09}{324}rationaler Functionen haben\Fn{Die wirkliche Ausrechnung gestaltet sich am einfachsten mit Hülfe der aus der Gleichung \(B(x^{\varrho})=x^{\varrho}g(x,\varrho)\) durch \(\varkappa\)fache Differentiation nach \(\varrho\) abgeleiteten Gleichung \(B(x^{\varrho}(lx)^{\varkappa})=D_{\varrho}^{\varkappa}(x^{\varrho}g(x,\varrho))\).}. Wenn daher in dem Ausdrucke
\[v=x^{\sigma}(v_0(lx)^{\lambda}+v_1(lx)^{\lambda-1}+\cdots+v_{\lambda})\]
die nach ganzen Potenzen von \(x\) fortschreitenden Reihen \(v_0\), \(v_1\), \(\ldots\) \(v_{\lambda}\) insgesammt oder zum Theil negative Potenzen in unendlicher Anzahl enthalten, so kann die Differentialgleichung \(B=v\) kein reguläres Integral haben. Denn hätte sie eins, \(y=w\), so wäre \(u=v\) und daher\Fn{\emph{Fuchs}, dieses Journal, Bd. 68, pag. 4. \emph{Thomé}, dieses Journal, Bd. 74, pag. 195.}
\[\varkappa=\lambda,\quad x^{\varrho}u_0=x^{\sigma}v_0,\quad x^{\varrho}u_1=x^{\sigma}v_1,\quad\ldots,\]
was den Annahmen widerspricht.

Die Integrale der Differentialgleichung \(AB=0\) genügen entweder der Differentialgleichung \(B=0\) oder, wenn man mit \(u\) irgend ein Integral der Differentialgleichung \(A=0\) bezeichnet, der Differentialgleichung \(B=u\). Seien \(v_1\), \(v_2\), \(\ldots\) \(v_{\mu}\) die von einander unabhängigen \emph{regulären} Integrale der Differentialgleichung \(B=0\) und \(v_1\), \(v_2\), \(\ldots\) \(v_{\mu}\), \(w_1\), \(w_2\), \(\ldots\) \(w_{\nu}\) die von \(AB=0\). Dann sind \(B(w_1)=u_1\), \(\ldots\) \(B(w_{\nu})=u_{\nu}\) Integrale, und zwar nach der obigen Bemerkung reguläre Integrale der Differentialgleichung \(A=0\). Dieselben sind unter einander unabhängig. Denn wäre \(c_1u_1+\cdots+c_{\nu}u_{\nu}=0\), so wäre \(B(c_1w_1+\cdots+c_{\nu}w_{\nu})=0\) und folglich \(c_1w_1+\cdots+c_{\nu}w_{\nu}\) ein Integral, und zwar ein reguläres Integral der Differentialgleichung \(B=0\). Daher wäre
\[c_1w_1+\cdots+c_{\nu}w_{\nu}=b_1v_1+\cdots+b_{\mu}v_{\mu},\]
während doch diese Functionen unter einander unabhängig sein sollen. Die Differentialgleichung \(A=0\) hat also wenigstens \(\nu\) reguläre Integrale, und damit ist der Satz bewiesen:

1. \emph{Die Differentialgleichung \(AB=0\) hat nicht weniger reguläre Integrale als \(B=0\) und nicht mehr als \(A=0\) und \(B=0\) zusammen.}

Die beiden Grenzen für die Zahl der regulären Integrale von \(AB=0\) fallen zusammen, wenn \(A=0\) gar keine regulären Integrale hat. Daraus folgt:

2. \emph{Wenn die Differentialgleichung \(A=0\) keine regulären Integrale hat, so genügen die regulären Integrale von \(AB=0\) sämmtlich der Differentialgleichung \(B=0\).}

Ferner ergeben sich die Folgerungen:

\NFolio{F09}{325}3. \emph{Eine aus mehreren Differentialgleichungen zusammengesetzte Differentialgleichung hat nicht mehr reguläre Integrale als die einzelnen Differentialgleichungen, aus denen sie besteht, zusammen.}

4. \emph{Setzt man mehrere Differentialgleichungen zusammen, die keine regulären Integrale haben, so erhält man wieder eine Differentialgleichung, die keine regulären Integrale hat.}

Wenn die Differentialgleichung \(\gamma\)\textsuperscript{ter} Ordnung \(C=0\) ein reguläres Integral hat, so hat sie, wie am Ende des vorigen Paragraphen bemerkt wurde, mit einer Differentialgleichung erster Ordnung \(B_1=0\) ein reguläres Integral gemeinsam. Daher lässt sich \(C\) auf die Form\Fn{Vgl. dieses Journal Bd. 76, p. 257.}
\[C\equiv A'B_1\]
bringen, wo \(A'\) ein Differentialausdruck \((\gamma-1)\)\textsuperscript{ter} Ordnung ist. Wenn \(A'=0\) auch ein reguläres Integral hat, so ist wieder
\[A'\equiv A''B_2,\]
wo \(B_2=0\) eine Differentialgleichung erster Ordnung mit einem regulären Integrale, und \(A''\) ein Differentialausdruck \((\gamma-2)\)\textsuperscript{ter} Ordnung ist. Indem man so fortfährt, bringt man \(C\) auf die Form
\[C\equiv AB,\]
wo
\[B\equiv B_{\beta}B_{\beta-1}\ldots B_2B_1\]
ist und \(B_1=0\), \(\ldots\) \(B_{\beta}=0\) Differentialgleichungen erster Ordnung mit einem regulären Integrale sind, \(A=0\) aber eine Differentialgleichung \((\gamma-\beta)\)\textsuperscript{ter} Ordnung ohne reguläre Integrale ist. Nach Satz 2 genügen daher die regulären Integrale der Differentialgleichung \(C=0\) sämmtlich der Differentialgleichung \(B=0\). Soll also \(C=0\) lauter reguläre Integrale haben, so muss \(C\equiv B\) sein.

5. \emph{Eine Differentialgleichung, die nur reguläre Integrale hat, lässt sich aus lauter Differentialgleichungen erster Ordnung zusammensetzen, deren jede ein reguläres Integral hat.}

Dieser Satz gilt auch umgekehrt. Denn der Differentialgleichung \(B=0\) genügt erstens das (reguläre) Integral \(y_1\) von \(B_1=0\). Ferner genügt ihr, wenn \(z\) das (reguläre) Integral von \(B_2=0\) ist, das Integral der Differentialgleichung \(B_1=z\). Dies ist aber, wenn \(w\) der Coefficient von \(Dy\) in \NFolio{F09}{326}\(B_1\) ist, nach der Formel für die Integration completer linearer Differentialgleichungen erster Ordnung
\[y=y_1\int\frac{z}{w}\frac{dx}{y_1},\]
also ebenfalls ein reguläres Integral\Fn{\emph{Fuchs}, dieses Journal Bd. 66, pag. 35.}. Indem man so weiter schliesst, erhält man den Satz:

6. \emph{Setzt man Differentialgleichungen erster Ordnung, deren jede ein reguläres Integral hat, zusammen, so erhält man eine Differentialgleichung, die lauter reguläre Integrale hat.}

Wir haben vorher gezeigt, dass jeder Differentialausdruck \(C\), der überhaupt durch ein reguläres Integral annullirt wird, auf die Form \(AB\) gebracht werden kann, wo \(A=0\) keine regulären Integrale hat, und \(B=0\) aus lauter Differentialgleichungen erster Ordnung zusammengesetzt ist, deren jede ein reguläres Integral hat. Nach Satz 6. hat daher \(B=0\) nur reguläre Integrale und nach 2. hat \(C=0\) ausser den Integralen von \(B=0\) weiter kein reguläres Integral. Wir gelangen so zu den wichtigen Sätzen:

7. \emph{Die regulären Integrale einer linearen Differentialgleichung, deren Coefficienten in der Umgebung des Nullpunktes den Charakter rationaler Functionen haben, genügen für sich wieder einer linearen Differentialgleichung von derselben Beschaffenheit.}

8. \emph{Ist \(B=0\) die Differentialgleichung, der die regulären Integrale der Differentialgleichung \(C=0\) genügen, und bringt man \(C\) auf die Form \(AB\), so hat die Differentialgleichung \(A=0\) keine regulären Integrale.}

Wenn \(A=0\) und \(B=0\) zwei Differentialgleichungen sind, die lauter reguläre Integrale haben, so lassen sie sich nach Satz 5. aus lauter Differentialgleichungen erster Ordnung zusammensetzen, deren jede ein reguläres Integral hat. Dasselbe gilt demnach auch von der Differentialgleichung \(AB=0\), und daher hat dieselbe nach Satz 6. lauter reguläre Integrale. Als Verallgemeinerung von 6. erhalten wir daher den Satz:

9. \emph{Setzt man mehrere Differentialgleichungen zusammen, die lauter reguläre Integrale haben, so erhält man wieder eine Differentialgleichung, die nur reguläre Integrale hat.}

Hat \(B=0\) lauter reguläre Integrale, \(A\) aber nicht, so kann man \(A\) nach Satz 7. auf die Form \(SR\) bringen, wo \(R=0\) lauter reguläre Integrale \NFolio{F09}{327}hat, \(S=0\) aber keins. Dann ist \(C\equiv AB\equiv S(RB)\), und die regulären Integrale von \(C=0\) genügen nach Satz 2. sämmtlich der Differentialgleichung \(RB=0\). Diese aber hat nach Satz 9. lauter reguläre Integrale. Daraus ergiebt sich der Satz:

10. \emph{Wenn die Differentialgleichung \(B=0\) lauter reguläre Integrale hat, so hat \(AB=0\) genau so viel, wie \(A=0\) und \(B=0\) zusammengenommen.}

Zum Schluss will ich noch für den Satz 7. einen zweiten Beweis mittheilen. Sei \(u=x^{\varrho}(u_0z^{\varkappa}+u_1z^{\varkappa-1}+\cdots+u_{\varkappa})\) eine ganze Function \(\varkappa\)\textsuperscript{ten} Grades von \(z\), und seien \(\Delta u\), \(\Delta^2u\), \(\ldots\) ihre Differenzen. Bedeuten \(u_0\), \(u_1\), \(\ldots\) \(u_{\varkappa}\) Functionen von \(x\), die in der Umgebung des Nullpunktes den Charakter rationaler Functionen haben, und setzt man \(z=\frac{lx}{2\pi i}\), so ist \(u\) die Form eines regulären Integrals einer Differentialgleichung \(C=0\). Dasselbe geht, falls \(x\) den Nullpunkt einmal umkreist, in \(r(u+\Delta u)\) über \((r=e^{2\pi i\varrho})\), bei einem nochmaligen Umlaufe in \(r^2(u+2\Delta u+\Delta^2u)\) u. s. w.\Fn{\emph{Hamburger}, dieses Journal, Bd. 76, pag. 122.}. Daher sind auch \(\Delta u\), \(\Delta^2u\), \(\ldots\) Integrale von \(C=0\) und zwar, wie aus ihrer Form hervorgeht, reguläre. Alle Werthe, in die \(u\) übergehen kann, ohne dass \(x\) die Umgebung des Nullpunktes verlässt, lassen sich durch \(u\), \(\Delta u\), \(\Delta^2u\), \(\ldots\) linear mit constanten Coefficienten ausdrücken, sind also wieder reguläre Integrale. Da ein beliebiges reguläres Integral die Gestalt \(au+bv+cw+\cdots\) hat, wo \(a\), \(b\), \(c\), \(\ldots\) Constanten sind, und \(v\), \(w\), \(\ldots\) Functionen von derselben Beschaffenheit wie \(u\), so kann ein reguläres Integral bei einem Umlaufe von \(x\) um den Nullpunkt immer nur wieder in ein reguläres übergehen.

Betrachtet man nun die Gesammtheit der regulären Integrale von \(C=0\), so müssen sie sich alle durch eine gewisse Anzahl unter ihnen \(y_1\), \(y_2\), \(\ldots\) \(y_{\beta}\), die unter einander unabhängig sind, linear ausdrücken lassen. Jedes derselben, \(y_{\varkappa}\), geht bei einem Umlaufe des Argumentes \(x\) um den Nullpunkt wieder in ein reguläres Integral, also in einen Ausdruck von der Form \(c_{\varkappa1}y_1+\cdots+c_{\varkappa\beta}y_{\beta}\) über. Daher sind\Fn{Vgl. dieses Journal Bd. 76, pag. 241.} die Coefficienten des Differentialausdrucks
\[B\equiv\begin{vmatrix}y&y_1&\ldots&y_{\beta}\\Dy&Dy_1&\ldots&Dy_{\beta}\\\dots&\dots&\dots&\dots\\D^{\beta}y&D^{\beta}y_1&\ldots&D^{\beta}y_{\beta}\end{vmatrix}:\begin{vmatrix}y_1&\ldots&y_{\beta}\\Dy_1&\ldots&Dy_{\beta}\\\dots&\dots&\dots\\D^{\beta-1}y_1&\ldots&D^{\beta-1}y_{\beta}\end{vmatrix}\] \NFolio{F09}{328}in der Umgebung des Nullpunktes eindeutige Functionen und bleiben, wie aus ihrer Zusammensetzung hervorgeht, endlich, wenn sie mit einer gewissen Potenz von \(x\) multiplicirt werden, haben also den Charakter rationaler Functionen. Damit ist Satz 7. bewiesen.

Ich will noch erwähnen, dass sich mehrere Sätze dieses Paragraphen auch als Eigenschaften der adjungirten Differentialgleichung ausdrücken lassen mit Hülfe des Reciprocitätssatzes der linearen Differentialgleichungen, den ich gleichzeitig mit Herrn \emph{Thomé} gefunden\Fn{Dieses Journal Bd. 76, pag. 263; \emph{Thomé}, dieses Journal Bd. 76, pag. 277.} habe, und den ich auf die elegante Form gebracht habe:

11. \emph{Sind \(\Alpha\) und \(\Beta\) die adjungirten Differentialausdrücke von \(A\) und \(B\), so ist \(\Beta\Alpha\) der adjungirte Differentialausdruck von \(AB\).}

Oder allgemeiner:

\emph{Ist ein Differentialausdruck aus mehreren zusammengesetzt, so ist der adjungirte Differentialausdruck aus den adjungirten in der umgekehrten Reihenfolge zusammengesetzt.}

Mit Hülfe desselben folgert man z. B. aus Satz 5. und 6.:

12. \emph{Wenn eine Differentialgleichung lauter reguläre Integrale hat, so hat auch die adjungirte Differentialgleichung lauter reguläre Integrale.}

Ein sehr einfacher Beweis des erwähnten Reciprocitätssatzes, bei dem die \emph{Integrale} der Differentialgleichung gar nicht in Betracht kommen, beruht auf folgenden Ueberlegungen:

1) Wenn die Differentialausdrücke
\[A\equiv A_0y+A_1Dy+\cdots+A_{\alpha}D^{\alpha}y\]
und
\[\Alpha\equiv\Alpha_0y+\Alpha_1Dy+\cdots+\Alpha_{\alpha}D^{\alpha}y\]
adjungirt sind, so ist
\[A\equiv\Alpha_0y-D(\Alpha_1y)+\cdots+(-1)^{\alpha}D^{\alpha}(\Alpha_{\alpha}y)\]
und
\[\Alpha=A_0y-D(A_1y)+\cdots+(-1)^{\alpha}D^{\alpha}(A_{\alpha}y).\]

Ist daher \(v\) eine Function von \(x\), so ist
\[A(vy)=\Alpha_0vy-D(\Alpha_1vy)+\cdots+(-1)^{\alpha}D^{\alpha}(\Alpha_{\alpha}vy).\]
Der adjungirte Differentialausdruck von \(A(vy)\) ist demnach
\[\Alpha_0vy+\Alpha_1vDy+\cdots+\Alpha_{\alpha}vD^{\alpha}y=v\Alpha(y).\]

\NFolio{F09}{329}2) Der adjungirte Differentialausdruck von
\[A(D^{\varkappa}y)\equiv A_0D^{\varkappa}y+A_1D^{1+\varkappa}y+\cdots+A_{\alpha}D^{\alpha+\varkappa}y\]
ist
\[(-1)^{\varkappa}D^{\varkappa}(A_0y)+(-1)^{\varkappa+1}D^{\varkappa+1}(A_1y)+\cdots+(-1)^{\varkappa+\alpha}D^{\varkappa+\alpha}(A_0y)\equiv(-1)^{\varkappa}D^{\varkappa}\Alpha(y).\text{\Sic{f101}}\]
Daher ist zu \(A(vD^{\varkappa}y)\) der adjungirte Differentialausdruck
\[(-1)^{\varkappa}D^{\varkappa}(v\Alpha(y)).\]

3) Sind \(\Alpha\) und \(\Beta\) adjungirt zu \(A\) und \(B\), so ist unmittelbar klar, dass \(\Alpha+\Beta\) adjungirt ist zu \(A+B\)\Fn{\emph{Hesse}, dieses Journal Bd. 54, pag. 232.}. Dasselbe gilt von einer grösseren Anzahl von Differentialausdrücken. Ist daher
\[B\equiv B_0y+B_1Dy+\cdots+B_{\beta}D^{\beta}y,\]
so ist
\[AB\equiv A(B_0y)+A(B_1Dy)+\cdots+A(B_{\beta}D^{\beta}y)\]
und daher der adjungirte Differentialausdruck
\[B_0\Alpha(y)-D(B_1\Alpha(y))+\cdots+(-1)^{\beta}D^{\beta}(B_{\beta}\Alpha(y))\equiv\Beta\Alpha(y).\]

Nachdem so der Satz für zwei Differentialausdrücke bewiesen ist, lässt er sich ohne weiteres auf mehrere ausdehnen.

\Head{\SecMark{F09-s6}{§ 6}§. 6.}
Wir schicken den folgenden Untersuchungen einige Bemerkungen über Differentialgleichungen erster Ordnung
\[B\equiv uy+vxDy=0\]
voraus, deren linke Seite wir in der Normalform voraussetzen. Die Werthe \(u_0\), \(v_0\), welche \(u\) und \(v\) für \(x=0\) annehmen, sind daher endlich und nicht beide Null. Das Integral von \(B=0\) ist
\[y=e^{-\int\frac{u\,dx}{vx}}.\]
Ist daher \(v_0\) von Null verschieden, so ist \(y\) von der Form \(x^{c}F(x)\), wo \(F(x)\) eine nach ganzen positiven Potenzen von \(x\) fortschreitende Reihe ist, die für \(x=0\) nicht verschwindet; \(y\) ist also ein reguläres Integral. Wenn aber \(v\) für \(x=0\) von der \(n\)\textsuperscript{ten} Ordnung verschwindet, so ist \(y\) von der Form\NFolio{F09}{330}
\[e^{\frac{c_n}{x^n}+\cdots+\frac{c_1}{x}}x^{c}F(x),\]
also kein reguläres Integral. Die charakteristische Function des Differentialausdrucks \(B\) ist \(x^{\varrho}(u+v\varrho)\), seine determinirende Function \(u_0+v_0\varrho\). Dieselbe ist im ersten Falle eine ganze Function ersten Grades von \(\varrho\), im anderen Falle eine Constante.

Wenn eine Differentialgleichung nur reguläre Integrale hat, so lässt sie sich nach Satz 5. des vorigen Paragraphen aus lauter Differentialgleichungen erster Ordnung zusammensetzen, deren jede ein reguläres Integral hat. Die determinirende Function einer jeden ist daher vom ersten Grade, und da nach \Go{de-F09-s3}{§. 3}. die determinirende Function der gegebenen Differentialgleichung das Product aller dieser determinirenden Functionen ersten Grades ist, so ist ihr Grad der Ordnung der Differentialgleichung gleich.

1. \emph{Wenn eine Differentialgleichung lauter reguläre Integrale hat, so ist der Grad ihrer determinirenden Function ihrer Ordnung gleich}\Fn{\emph{Fuchs}, dieses Journal Bd. 66, pag. 26 und Bd. 68, pag. 8. \emph{Thomé}, dieses Journal Bd. 74, pag. 200.}.

Bekanntlich ist die gefundene Bedingung nicht nur nothwendig, sondern auch hinreichend, und kommt die Begründung der Umkehrung des eben aufgestellten Satzes auf einen Convergenzbeweis hinaus\Fn{\emph{Fuchs}, dieses Journal Bd. 66, pag. 29. Vergl. auch dieses Journal Bd. 76, pag. 218.}.

Wenn die Differentialgleichung \(C=0\) unter ihren Integralen \(\beta\) reguläre hat, so lässt sich \(C\) nach \Go{de-F09-s5}{§. 5}, Satz 7. auf die Form \(AB\) bringen, wo \(A=0\) keine und \(B=0\) lauter reguläre Integrale hat. Die determinirende Function \(g(\varrho)\) der Differentialgleichung \(\beta\)\textsuperscript{ter} Ordnung \(B=0\) ist daher vom \(\beta\)\textsuperscript{ten} Grade.

Ist \(f(\varrho)\) die determinirende Function von \(A\), so ist die von \(C\equiv AB\) nach dem in \Go{de-F09-s3}{§. 3} bewiesenen Satze
\[h(\varrho)=f(\varrho)\ldotp g(\varrho),\]
und daher ist der Grad von \(h(\varrho)\) wenigstens gleich \(\beta\). Daraus folgt\Fn{\emph{Thomé}, dieses Journal Bd. 74, pag. 204, Bd. 75, pag. 268.}:

2. \emph{Die Anzahl der regulären Integrale einer linearen Differentialgleichung ist nicht grösser als der Grad ihrer determinirenden Function.}

Von einem Ausdruck
\[x^{\varrho}(u_0(lx)^{\varkappa}+u_1(lx)^{\varkappa-1}+\cdots+u_{\varkappa}),\]
in dem die nach ganzen positiven Potenzen von \(x\) fortschreitenden Reihen \NFolio{F09}{331}\(u_0\), \(u_1\), \(\ldots\) \(u_{\varkappa}\) für \(x=0\) nicht sämmtlich verschwinden, sagen wir, er \emph{gehöre zum Exponenten} \(\varrho\)\Fn{\emph{Fuchs}, dieses Journal Bd. 66, pag. 35.}. Da die Differentialgleichung \(B=0\) nur reguläre Integrale hat, so kann man ein vollständiges System von einander unabhängiger Integrale angeben, die der Reihe nach zu den Wurzeln der determinirenden Gleichung \(g(\varrho)=0\) von \(B\) gehören. Weil aber \(h(\varrho)=f(\varrho)g(\varrho)\) ist, so sind die Wurzeln der Gleichung \(g(\varrho)=0\) \(\beta\) von den Wurzeln der Gleichung \(f(\varrho)=0\)\Sic{f102}. Es ergiebt sich also der Satz\Fn{\emph{Thomé}, dieses Journal Bd. 74, pag. 210.}:

3. \emph{Die regulären Integrale einer linearen Differentialgleichung gehören zu eben so vielen Wurzeln ihrer determinirenden Gleichung.}

Wenn die Anzahl \(\beta\) der regulären Integrale von \(C=0\) gleich dem Grade von \(h(\varrho)\) ist, so muss \(f(\varrho)\) eine Constante sein. Diese Bedingung lässt sich umkehren: Die determinirende Function einer Differentialgleichung \(\gamma\)\textsuperscript{ter} Ordnung \(C=0\) sei vom \(\beta\)\textsuperscript{ten} Grade, und \(C\) lasse sich auf die Form \(AB\) bringen, wo \(A\) von der \((\gamma-\beta)\)\textsuperscript{ten} Ordnung ist und zur determinirenden Function eine Constante hat, während über \(B\) nichts vorausgesetzt ist. Dann kann man daraus schliessen, dass \(C=0\) genau \(\beta\) reguläre Integrale hat. Denn weil \(C\) von der \(\gamma\)\textsuperscript{ten} und \(A\) von der \((\gamma-\beta)\)\textsuperscript{ten} Ordnung ist, so ist \(B\) von der \(\beta\)\textsuperscript{ten} Ordnung; und weil \(f(\varrho)\) eine Constante und \(h(\varrho)\) vom \(\beta\)\textsuperscript{ten} Grade ist, so ist \(g(\varrho)\) vom \(\beta\)\textsuperscript{ten} Grade. Nach der Umkehrung von Satz 1. hat daher \(B=0\) lauter reguläre Integrale. Die Differentialgleichung \(A=0\) aber, deren determinirende Function vom nullten Grade ist, kann nach Satz 2. reguläre Integrale nicht haben. Folglich hat nach \Go{de-F09-s5}{§. 5}, \Go{de-F09-s2}{2}. die Differentialgleichung \(C\equiv AB=0\) genau \(\beta\) reguläre Integrale.

Die eben gefundene nothwendige und hinreichende Bedingung lässt sich am bequemsten mit Hülfe der adjungirten Differentialgleichung ausdrücken. Sind nämlich \(\Alpha\), \(\Beta\) und \(\Gamma\) die adjungirten Differentialausdrücke von \(A\), \(B\) und \(C\), so folgt aus der Gleichung \(C\equiv AB\) nach dem Reciprocitätssatze
\[\Gamma\equiv\Beta\Alpha.\]
Ferner sind nach \Go{de-F09-s2}{§. 2}. die determinirenden Functionen von \(A\) und \(\Alpha\) von gleichem Grade, also beide Constanten. Es gilt also der Satz\Fn{\emph{Thomé}, dieses Journal Bd. 76, pag. 285.}:

4. \emph{Damit eine Differentialgleichung \(\gamma\)\textsuperscript{ter} Ordnung, deren determinirende Function vom \(\beta\)\textsuperscript{ten} Grade ist, genau \(\beta\) reguläre Integrale habe, ist nothwendig} \NFolio{F09}{332}\emph{und hinreichend, dass die adjungirte Differentialgleichung mit einer Differentialgleichung \((\gamma-\beta)\)\textsuperscript{ter} Ordnung, deren determinirende Function eine Constante ist, alle Integrale gemeinsam habe.}

Ist z. B. \(\beta=\gamma-1\), soll also \(C=0\) genau \(\gamma-1\) reguläre Integrale haben, so kann \(h(\varrho)\) nicht von einem niedrigeren als dem \((\gamma-1)\)\textsuperscript{ten} Grade sein, aber auch nicht von einem höheren. Denn sonst wäre \(h(\varrho)\) vom \(\gamma\)\textsuperscript{ten} Grade, und \(C=0\) hätte lauter reguläre Integrale. Nach den Bemerkungen, die ich am Anfang dieses Paragraphen über die Gestalt der Integrale der Differentialgleichungen erster Ordnung gemacht habe, kann man demnach den Zusatz aussprechen\Fn{\emph{Thomé}, dieses Journal Bd. 75, pag. 278.}:

5. \emph{Damit die Anzahl der regulären Integrale einer linearen Differentialgleichung \(\gamma\)\textsuperscript{ter} Ordnung genau gleich \(\gamma-1\) sei, ist nothwendig und hinreichend, dass ihre determinirende Function vom \((\gamma-1)\)\textsuperscript{ten} Grade sei, und dass die adjungirte Differentialgleichung ein Integral von der Form}
\[e^{\frac{c_n}{x^n}+\cdots+\frac{c_1}{x}}\sum\limits_{\nu}{}_0^{\infty}a_{\nu}x^{\varrho+\nu}\]
\emph{besitze.}

\Head{\SecMark{F09-s7}{§ 7}§. 7.}
Da sich uns im Laufe unserer Untersuchung keine irreductibeln Differentialgleichungen dargeboten haben, so dürfte es nicht überflüssig sein, zu zeigen, dass es überhaupt solche giebt. Sei \(h(x,\varrho)\) eine ganze Function \(\gamma\)\textsuperscript{ten} Grades von \(\varrho\), deren Coefficienten in der Umgebung des Nullpunktes den Charakter ganzer Functionen haben und für \(x=0\) nicht sämmtlich verschwinden. Dann giebt es, wie in \Go{de-F09-s1}{§. 1} gezeigt wurde, eine Differentialgleichung \(\gamma\)\textsuperscript{ter} Ordnung \(C=0\), deren charakteristische Function \(C(x^{\varrho})=x^{\varrho}h(x,\varrho)\) ist. Nun sei \(h(x,\varrho)=\sum h_{\nu}(\varrho)x^{\nu}\) so gewählt, dass \(h(\varrho)=1\) und \(h_1(\varrho)\) vom \(\gamma\)\textsuperscript{ten} Grade ist. \(C\) hat dann die Gestalt
\[C_0y+C_1x^2Dy+C_2x^3D^2y+\cdots+C_{\gamma}x^{\gamma+1}D^{\gamma}y,\]
wo \(C_0\) und \(C_{\gamma}\) für \(x=0\) nicht verschwinden. Wäre diese Differentialgleichung reductibel, so gäbe es eine Differentialgleichung niedrigerer Ordnung \(B=0\), mit der sie alle Integrale gemeinsam hätte\Fn{Dieses Journal Bd. 76, pag. 244 und pag. 258.}, und es wäre \(C\equiv AB\), wo die Ordnungen \(\alpha\) und \(\beta\) von \(A\) und \(B\) kleiner als \(\gamma\) sind, und \(\alpha+\beta=\gamma\) \NFolio{F09}{333}ist. Unter Anwendung der Bezeichnungen des \Go{de-F09-s3}{§. 3} wäre dann
\[\sum h_{\nu}(\varrho)x^{\nu}=\sum f_{\lambda}(\varrho+\mu)g_{\mu}(\varrho)x^{\lambda+\mu},\]
also
\[\begin{aligned}h(\varrho)&=f(\varrho)g(\varrho),\\h_1(\varrho)&=f(\varrho+1)g_1(\varrho)+g(\varrho)f_1(\varrho)\quad\text{u. s. w.}\end{aligned}\]
Da \(h(\varrho)\) eine Constante ist, so wären nach der ersten Gleichung auch \(f(\varrho)\) und \(g(\varrho)\) Constanten, und daher wäre nach der zweiten eine ganze Function \(\gamma\)\textsuperscript{ten} Grades \(h_1(\varrho)\) gleich einer ganzen Function, deren Grad die grösste der beiden Zahlen \(\alpha\) und \(\beta\) nicht übersteigt, was nicht angeht. Damit ist die Existenz von irreductibeln Differentialgleichungen beliebiger Ordnung nachgewiesen.

Berlin, den 22. April 1875.

\selectlanguage{german}\frenchspacing
\UnitStart{F10}{1}{1877a. Das Pfaffsche Problem}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 82 (1877), pp.~230–315}
\NFolio{F10}{230}\ChapTitle{Ueber das \emph{Pfaff}sche Problem.}
\Center{(Von Herrn \emph{Frobenius} in Zürich.)}
\ShortRule
\Head{\SecMark{F10-h769}{Einleitung}\Sperr{Einleitung.}}
Das \emph{Pfaff}sche Problem ist nach den Vorarbeiten \emph{Jacobi}s (dieses Journal Bd. 2, S. 347; Bd. 17, S. 128; Bd. 29, S. 236) hauptsächlich von Herrn \emph{Natani} (dieses Journal Bd. 58, S. 301) und von \emph{Clebsch} (dieses Journal Bd. 60, S. 193, Bd. 61, S. 146) zum Gegenstand eingehender Untersuchungen gemacht worden. In seiner ersten Arbeit führt \emph{Clebsch} die Lösung der Aufgabe auf die Integration mehrerer Systeme homogener linearer partieller Differentialgleichungen zurück mittelst einer indirecten Methode, von der er später (Bd. 61, S. 146) selbst sagt, dass sie nicht vollständig geeignet sei, die Natur der betreffenden Gleichungen ins rechte Licht zu setzen. Desshalb hat er in der zweiten Arbeit die Aufgabe auf einem andern directen Wege angegriffen, aber nur solche Differentialgleichungen
\[X_1 dx_1 + X_2 dx_2 + \cdots + X_p dx_p = 0\]
behandelt, für welche die Determinante der Grössen
\[a_{\alpha\beta} = \frac{\partial X_\alpha}{\partial x_\beta} - \frac{\partial X_\beta}{\partial x_\alpha}\]
von Null verschieden ist.

Es scheint mir wünschenswerth, dass auch der allgemeinere Fall, in welchem diese Determinante nebst einer Anzahl ihrer partialen Determinanten verschwindet, durch eine ähnliche directe Methode erledigt werde, um so mehr, als ich für diesen Fall aus den citirten Arbeiten nicht die Ueberzeugung gewinnen kann, dass die für die Integration der \emph{Pfaff}schen Differentialgleichung entwickelten Methoden wirklich zum Ziele führen müssen. (Vergl. \Go{de-F10-s22}{§ 22}, Anm. I, \Go{de-F10-s23}{§ 23}, Anm. I.). Unter der erwähnten Annahme kommt man gleich beim ersten Schritte zur Lösung des Problems nicht auf eine einzige, sondern auf ein System mehrerer homogener linearer partieller Differentialgleichungen. Ein solches muss aber gewissen Integrabilitätsbedingungen genügen, wenn es ein von einer Constanten verschiedenes Integral haben soll (Vgl. z. B. \emph{Clebsch}, dieses Journal Bd. 65, S. 257). \emph{Clebsch} sagt (Bd. 60, S. 196), in der \emph{Natani}schen Arbeit sei nicht gezeigt worden, wie \NFolio{F10}{231}man von den auftretenden simultanen Systemen ein Integral finden könne, ein Vorwurf, den er später (Bd. 61, S. 146, Anm.) wieder zurücknimmt. Ich vermisse aber bei beiden Autoren, falls die Determinante \(|a_{\alpha\beta}|\) verschwindet, einen strengen Beweis für die Verträglichkeit der zu integrirenden partiellen Differentialgleichungen.

\emph{Clebsch} unterscheidet bei dem \emph{Pfaff}schen Problem zwei Fälle, welche er den \emph{determinirten} und den \emph{indeterminirten} nennt. Die Bedingungen für das Eintreten des ersteren sind von \emph{Jacobi} (Bd. 29, S. 242) und von Herrn \emph{Natani} (Bd. 58, S. 316) entwickelt worden. Die Kriterien aber, mit Hülfe deren man jene beiden Fälle von einander unterscheiden kann, hat \emph{Clebsch} nicht richtig erkannt. Er scheint den Unterschied in Folgendem gesucht zu haben: Wenn in dem System \(a_{\alpha\beta}\) der höchste Grad nicht verschwindender Unterdeterminanten gleich \(2m\) ist (Bd. 60, S. 208), so tritt der determinirte Fall ein; wenn dieser Grad aber \(2m+1\) ist (l. c. S. 218), der indeterminirte. Ich werde aber zeigen, dass in einer Determinante, in welcher alle partialen Determinanten \((2m+2)\)\textsuperscript{ten} Grades Null sind, auch diejenigen \((2m+1)\)\textsuperscript{ten} Grades sämmtlich verschwinden müssen. Wäre also die von \emph{Clebsch} angegebene Unterscheidung richtig, so würde der indeterminirte Fall überhaupt nicht eintreten können.

Die linke Seite einer linearen Differentialgleichung erster Ordnung wird von \emph{Clebsch} zum Zwecke der Integration auf eine kanonische Form zurückgeführt, die sich durch grosse formale Einfachheit auszeichnet. Indem ich aber darauf ausging, die Berechtigung der aufgestellten kanonischen Formen aus inneren Gründen herzuleiten (Vgl. \emph{Kronecker}, Berl. Monatsberichte 1874, Januar, über Schaaren von quadratischen Formen, S. 16), kam ich auf eine neue Weise, das \emph{Pfaff}sche Problem zu formuliren, die ich zunächst auseinandersetzen will.

\Head{\SecMark{F10-s1}{§ 1. Neue Formulirung des Pfaffschen Problems}§. 1. Neue Formulirung des \emph{Pfaff}schen Problems.}
In dem linearen Differentialausdruck erster Ordnung\FA{q-F10-1-1}
\[a_1 dx_1 + \cdots + a_n dx_n = \sum a dx \tag{1.}\]
seien \(a_1, \ldots a_n\) gegebene (analytische) Functionen der unabhängigen Variablen \(x_1, \ldots x_n\). Da hier die Untersuchung in solcher Allgemeinheit geführt werden soll, dass kein specieller Fall von ihr ausgeschlossen bleibt, so können z. B. \(a_n, \ldots a_{k+1}\) Null sein, und \(x_n, \ldots x_{k+1}\) in \(a_1, \ldots a_k\) nicht vorkommen, \NFolio{F10}{232}so dass der betrachtete Ausdruck in Wirklichkeit nur \(k\) Variable enthält.

Wir transformiren den Differentialausdruck \Go{de-q-F10-1-1}{(1.)} durch Gleichungen\FA{q-F10-1-2}
\[x_\alpha = \varphi_\alpha(x'_1, \ldots x'_n), \qquad (\alpha = 1, \ldots n) \tag{2.}\]
welche die Veränderlichkeit von \(x_1, \ldots x_n\) nicht beschränken, in denen also \(\varphi_1, \ldots \varphi_n\) \(n\) unabhängige (analytische) Functionen von \(x'_1, \ldots x'_n\) sind. Dann sind auch umgekehrt\FA{q-F10-1-2s}
\[x'_\alpha = \varphi'_\alpha(x_1, \ldots x_n) \tag{2*.}\]
\(n\) unabhängige Functionen von \(x_1, \ldots x_n\). Setzt man
\[x_{\alpha\beta} = \frac{\partial x_\alpha}{\partial x'_\beta}, \quad x'_{\alpha\beta} = \frac{\partial x'_\alpha}{\partial x_\beta},\]
so ist\FA{q-F10-1-3}
\[dx_\alpha = \sum\limits_{\beta} x_{\alpha\beta} dx'_\beta \tag{3.}\]
und\FA{q-F10-1-3s}
\[dx'_\alpha = \sum\limits_{\beta} x'_{\alpha\beta} dx_\beta, \tag{3*.}\]
und durch die Substitutionen \Go{de-q-F10-1-2}{(2.)} und \Go{de-q-F10-1-3}{(3.)} geht der Differentialausdruck \Go{de-q-F10-1-1}{(1.)} in einen andern von der Form\FA{q-F10-1-1s}
\[a'_1 dx'_1 + \cdots + a'_n dx'_n = \sum a' dx' \tag{1*.}\]
über, in welchem \(a'_1, \ldots a'_n\) Functionen der neuen Variablen \(x'_1, \ldots x'_n\) sind, während sich durch die inversen Substitutionen \Go{de-q-F10-1-2s}{(2*.)} und \Go{de-q-F10-1-3s}{(3*.)} der Differentialausdruck \Go{de-q-F10-1-1s}{(1*.)} in \Go{de-q-F10-1-1}{(1.)} verwandelt.

Zwei lineare Differentialausdrücke erster Ordnung, welche auf diese Weise in einander transformirt werden können, sollen \emph{äquivalent} genannt werden.

Es könnte allgemeiner scheinen, zwei Differentialausdrücke \Go{de-q-F10-1-1}{(1.)} und \Go{de-q-F10-1-1s}{(1*.)}, in denen die Anzahl der Grössen \(x\) derjenigen der Grössen \(x'\) nicht nothwendig gleich zu sein braucht, äquivalent zu nennen, wenn es möglich ist, zwischen den unter sich unabhängigen Variablen \(x\) und den unter sich ebenfalls unabhängigen Variablen \(x'\) solche Relationen aufzustellen, dass identisch\FA{q-F10-1-4}
\[\sum a dx = \sum a' dx' \tag{4.}\]
wird. Es lässt sich aber leicht zeigen, dass zwei nach dieser Definition äquivalente Differentialausdrücke auch stets durch Substitutionen von der Form \Go{de-q-F10-1-2}{(2.)} und \Go{de-q-F10-1-3}{(3.)} in einander übergeführt werden können. Denn ist etwa die Anzahl \(k\) der Variablen \(x\) kleiner als die Anzahl \(n\) der Variablen \(x'\), so füge man zu den ersteren noch \(n-k\) neue unabhängige Variable hinzu, die in dem Differentialausdruck \Go{de-q-F10-1-1}{(1.)} nicht vorkommen. Die Relationen \NFolio{F10}{233}zwischen den Veränderlichen \(x\) und \(x'\) sollen die Veränderlichkeit der Grössen \(x\) (und ebenso die der Grössen \(x'\)) nicht beschränken. Es darf sich also aus ihnen keine von den Grössen \(x'\) (oder \(x\)) freie Gleichung allein zwischen den Variablen \(x\) (oder \(x'\)) herleiten lassen. Wenn durch diese Relationen, unter denen \(p\) unabhängige seien, die Gleichung \Go{de-q-F10-1-4}{(4.)} eine identische wird, so bleibt sie es auch, wenn man zu ihnen noch \(n-p\) andere (etwa lineare) hinzufügt. Diese kann man stets so wählen (am einfachsten in der Form \(x_\alpha=x'_\beta\)), dass sie zusammen mit den \(p\) gegebenen Relationen die Veränderlichkeit der \(n\) Grössen \(x\) (oder \(x'\)) nicht beschränken. Löst man die so gebildeten \(n\) Gleichungen nach einem der beiden Variablensysteme auf, so nehmen die Transformationsgleichungen die Gestalt \Go{de-q-F10-1-2}{(2.)} oder \Go{de-q-F10-1-2s}{(2*.)} an.

Umgekehrt wollen wir uns nun, wenn \Go{de-q-F10-1-1}{(1.)} und \Go{de-q-F10-1-1s}{(1*.)} zwei \emph{gegebene} Differentialausdrücke bedeuten, die Aufgabe stellen, zu entscheiden, ob sie äquivalent sind oder nicht, und falls sie es sind, die weitere Aufgabe, alle Substitutionen zu finden, durch welche der eine in den anderen übergeht.

\Head{\SecMark{F10-s2}{§ 2. Die bilineare Covariante}§. 2. Die bilineare Covariante.}
Wenn die Differentialausdrücke \Go{de-q-F10-1-1}{(1.)} und \Go{de-q-F10-1-1s}{(1*.)} äquivalent sind, und durch die Substitutionen \Go{de-q-F10-1-2}{(2.)} oder \Go{de-q-F10-1-2s}{(2*.)} in einander übergehen, so muss die Gleichung \Go{de-q-F10-1-4}{(4.)} richtig bleiben, wenn man unter \(x_1, \ldots x_n\) irgend welche Functionen einer oder mehrerer unabhängigen Variablen \(u,\penalty300  v,\penalty300  \ldots\) und unter \(x'_1, \ldots x'_n\) die durch die Gleichungen \Go{de-q-F10-1-2s}{(2*.)} bestimmten Functionen derselben Variablen versteht.

Es muss also
\[\sum a\frac{\partial x}{\partial u}=\sum a'\frac{\partial x'}{\partial u},\quad \sum a\frac{\partial x}{\partial v}=\sum a'\frac{\partial x'}{\partial v}\]
sein und daher auch
\[\frac{\partial}{\partial v}\left(\sum a\frac{\partial x}{\partial u}\right)-\frac{\partial}{\partial u}\left(\sum a\frac{\partial x}{\partial v}\right)=\frac{\partial}{\partial v}\left(\sum a'\frac{\partial x'}{\partial u}\right)-\frac{\partial}{\partial u}\left(\sum a'\frac{\partial x'}{\partial v}\right)\]
oder ausgerechnet
\[\sum\limits_{\alpha,\beta}\left(\frac{\partial a_\alpha}{\partial x_\beta}-\frac{\partial a_\beta}{\partial x_\alpha}\right)\frac{\partial x_\alpha}{\partial u}\frac{\partial x_\beta}{\partial v}=\sum\limits_{\alpha,\beta}\left(\frac{\partial a'_\alpha}{\partial x'_\beta}-\frac{\partial a'_\beta}{\partial x'_\alpha}\right)\frac{\partial x'_\alpha}{\partial u}\frac{\partial x'_\beta}{\partial v}.\]

Setzt man
\[\begin{aligned}\frac{\partial x_\alpha}{\partial u}&=u_\alpha,&\frac{\partial x_\alpha}{\partial v}&=v_\alpha,\quad\ldots\\ \frac{\partial x'_\alpha}{\partial u}&=u'_\alpha,&\frac{\partial x'_\alpha}{\partial v}&=v'_\alpha,\quad\ldots\end{aligned}\] \NFolio{F10}{234}so können \(u_\alpha,\penalty300  v_\alpha,\penalty300  \ldots\) als ganz willkürliche, von den übrigen vorkommenden Grössen völlig unabhängige Variable betrachtet werden, wie man am einfachsten einsieht, indem man für \(x_\alpha\) die lineare Function \(u_\alpha u+v_\alpha v+\cdots\) mit willkürlichen Constanten \(u_\alpha,\penalty300  v_\alpha,\penalty300  \ldots\) setzt. Zufolge der Gleichungen \Go{de-q-F10-1-3}{(3.)} und \Go{de-q-F10-1-3s}{(3*.)} sind sie mit \(u'_\alpha,\penalty300  v'_\alpha,\penalty300  \ldots\) durch die Gleichungen\FA{q-F10-2-5}
\[u_\alpha=\sum\limits_{\beta}x_{\alpha\beta}u'_\beta,\quad v_\alpha=\sum\limits_{\beta}x_{\alpha\beta}v'_\beta,\quad\ldots \tag{5.}\]
\[\FA{q-F10-2-5s}\mathopen{}u'_\alpha=\sum\limits_{\beta}x'_{\alpha\beta}u_\beta,\quad v'_\alpha=\sum\limits_{\beta}x'_{\alpha\beta}v_\beta,\quad\ldots\qquad(\alpha=1, 2, \ldots n), \tag{5*.}\]
verbunden. Setzt man ferner zur Abkürzung
\[a_{\alpha\beta}=\frac{\partial a_\alpha}{\partial x_\beta}-\frac{\partial a_\beta}{\partial x_\alpha},\quad a'_{\alpha\beta}=\frac{\partial a'_\alpha}{\partial x'_\beta}-\frac{\partial a'_\beta}{\partial x'_\alpha}, \tag{6.}\]
so zeigen die entwickelten Formeln, dass durch die Substitutionen \Go{de-q-F10-2-5}{(5.)} oder \Go{de-q-F10-2-5s}{(5*.)} nicht nur\FA{q-F10-2-7}
\[\sum a_\alpha u_\alpha=\sum a'_\alpha u'_\alpha, \tag{7.}\]
sondern gleichzeitig auch\FA{q-F10-2-8}
\[\sum a_{\alpha\beta}u_\alpha v_\beta=\sum a'_{\alpha\beta}u'_\alpha v'_\beta \tag{8.}\]
wird. Diese Gleichungen werden vermöge der Substitutionen \Go{de-q-F10-2-5}{(5.)} oder \Go{de-q-F10-2-5s}{(5*.)} zu identischen, wenn die Variablen \(x_1, \ldots x_n\) und \(x'_1, \ldots x'_n\) und ihre Functionen \(a_\alpha,\penalty300  a'_\alpha,\penalty300  a_{\alpha\beta},\penalty300  a'_{\alpha\beta},\penalty300  x_{\alpha\beta},\penalty300  x'_{\alpha\beta}\) sämmtlich durch \(u,\penalty300  v,\penalty300  \ldots\) ausgedrückt werden, also auch, wenn für \(u,\penalty300  v,\penalty300  \ldots\) wieder Functionen von irgend welchen anderen Variablen gesetzt werden. Nimmt man nun die Anzahl der unabhängigen Variablen \(u,\penalty300  v,\penalty300  \ldots\) gleich \(n\) und für \(x_1, \ldots x_n\) unabhängige Functionen derselben, so können auch umgekehrt \(u,\penalty300  v,\penalty300  \ldots\) wieder als Functionen von \(x_1, \ldots x_n\) dargestellt werden. Die Grössen \(a_\alpha,\penalty300  a_{\alpha\beta},\penalty300  x'_{\alpha\beta}\) werden dann wieder die gegebenen Functionen von \(x_1, \ldots x_n\); die Grössen \(a'_\alpha,\penalty300  a'_{\alpha\beta},\penalty300  x_{\alpha\beta}\) aber müssen mittelst der Gleichungen \Go{de-q-F10-1-2s}{(2*.)} als Functionen von \(x_1, \ldots x_n\) dargestellt werden, damit die Gleichungen \Go{de-q-F10-2-7}{(7.)} und \Go{de-q-F10-2-8}{(8.)} vermöge der Substitutionen \Go{de-q-F10-2-5}{(5.)} oder \Go{de-q-F10-2-5s}{(5*.)} zu identischen werden.

Damit die Differentialausdrücke \Go{de-q-F10-1-4}{(4.)} äquivalent seien, ist demnach die algebraische Aequivalenz der Formen \Go{de-q-F10-2-7}{(7.)} und \Go{de-q-F10-2-8}{(8.)} eine nothwendige Bedingung. Es wird sich aber zeigen, dass sie auch die hinreichende Bedingung ist.

Die Grössen \(u_1, \ldots u_n\) und \(v_1, \ldots v_n\) bedeuten offenbar die Verhältnisse der nach zwei verschiedenen Richtungen genommenen Differentiale der Variablen \(x_1, \ldots x_n\). Da also, wenn \(d\) und \(\delta\) Differentiale nach verschiedenen \NFolio{F10}{235}Richtungen bezeichnen,
\[\sum a_{\alpha\beta}dx_\alpha\delta x_\beta=\sum a'_{\alpha\beta}dx'_\alpha\delta x'_\beta\]
ist, so soll der bilineare Differentialausdruck
\[\delta(\sum a\,dx)-d(\sum a\,\delta x)=\sum(\delta a\,dx-da\,\delta x)=\sum a_{\alpha\beta}dx_\alpha\delta x_\beta \tag{9.}\]
die \emph{bilineare Covariante} des Differentialausdrucks \Go{de-q-F10-1-1}{(1.)} genannt werden. (Vgl. \emph{Lipschitz}, dieses Journal, Bd. 70, S. 73.)

Nunmehr zerfällt die ganze Untersuchung in zwei Theile. Zunächst sind die nothwendigen und hinreichenden Bedingungen für die algebraische Aequivalenz zweier Formenpaare, bestehend aus einer linearen und aus einer alternirenden bilinearen Form, zu untersuchen. Sodann ist festzustellen, ob weitere analytische Bedingungen nothwendig sind, damit zwei gegebene lineare Differentialausdrücke (und daher auch ihre bilinearen Covarianten) in einander transformirt werden können. (Vgl. \emph{Christoffel}, dieses Journal, Bd. 70, S. 60.) Bei der ersten Untersuchung ist demnach das Hauptaugenmerk darauf zu richten, für zwei äquivalente Formenpaare \emph{alle} Substitutionen zu ermitteln, durch welche das eine in das andere übergeht. Denn nur so wird man in den Stand gesetzt zu entscheiden, ob sich unter ihnen auch solche befinden, welche geeignet sind, zwei Differentialausdrücke \Go{de-q-F10-1-1}{(1.)} und \Go{de-q-F10-1-1s}{(1*.)} in einander zu transformiren.

Wir schicken daher der Hauptuntersuchung zwei vorbereitende Abschnitte voraus, einen algebraischen über die Aequivalenz der oben genannten Formenpaare und einen analytischen über die Integrabilitätsbedingungen für ein System linearer Differentialgleichungen erster Ordnung.

\ShortRule
\NFolio{F10}{236}\Head{\SecMark{F10-h789}{Ueber lineare Gleichungen und alternirende bilineare Formen}Ueber lineare Gleichungen und alternirende bilineare Formen.}
\Head{\SecMark{F10-s3}{§ 3. Ueber adjungirte Systeme homogener linearer Gleichungen}§. 3. Ueber adjungirte Systeme homogener linearer Gleichungen.}
Gegeben seien \(m\) unabhängige homogene lineare Gleichungen\FA{q-F10-3-10}
\[a_1^{(\mu)}u_1+\cdots+a_n^{(\mu)}u_n=0,\qquad(\mu=1, \ldots m) \tag{10.}\]
zwischen den \(n(>m)\) Unbekannten \(u_1, \ldots u_n\). Ist
\[a_1u_1+\cdots+a_nu_n=0\]
irgend eine lineare Verbindung derselben, so rechnen wir sie auch zum System \Go{de-q-F10-3-10}{(10.)}. Auch kann dies System durch \(m\) unabhängige lineare Verbindungen seiner Gleichungen ersetzt werden. Die Determinanten \(m\)\textsuperscript{ten} Grades, die sich aus den Coefficienten \(a_\alpha^{(\mu)}\) bilden lassen, und die wegen der Unabhängigkeit der Gleichungen nicht sämmtlich verschwinden, werden bei einer solchen Umformung alle mit demselben von Null verschiedenen Factor multiplicirt.

Sind \(A_1, \ldots A_n\) und \(B_1, \ldots B_n\) irgend zwei \emph{particuläre} Lösungen der Gleichungen \Go{de-q-F10-3-10}{(10.)}, so ist auch \(aA_1+bB_1, \ldots aA_n+bB_n\) eine Lösung. Mehrere particuläre Lösungen
\[A_1^{(\varkappa)},\quad\ldots\quad A_n^{(\varkappa)},\qquad(\varkappa=1, \ldots k)\]
sollen daher \emph{unabhängig} oder \emph{verschieden} heissen, wenn \(c_1A_\alpha^{(1)}+\cdots+c_kA_\alpha^{(k)}\) nicht für \(\alpha=1, \ldots n\) verschwinden kann, ohne dass \(c_1, \ldots c_k\) sämmtlich gleich Null sind, mit andern Worten, wenn die \(k\) linearen Formen \(A_1^{(k)}u_1+\cdots+A_n^{(k)}u_n\)\Sic{f103} unabhängig sind.

Da die Determinanten \(m\)\textsuperscript{ten} Grades der Grössen \(a_\alpha^{(\mu)}\) nicht alle verschwinden, so kann man die Grössen \(U_\alpha^{(\nu)}\) so wählen, dass die Determinante
\[D=\begin{vmatrix}a_1^{(1)}&\ldots&a_n^{(1)}\\ \dots&\dots&\dots\\ a_1^{(m)}&\ldots&a_n^{(m)}\\ U_1^{(1)}&\ldots&U_n^{(1)}\\ \dots&\dots&\dots\\ U_1^{(n-m)}&\ldots&U_n^{(n-m)}\end{vmatrix}\]
von Null verschieden ist. Bezeichnet man mit \(A_\alpha^{(\nu)}\) den Coefficienten von \(U_\alpha^{(\nu)}\) in \(D\), so ist\FA{q-F10-3-11}
\[a_1^{(\mu)}A_1^{(\nu)}+\cdots+a_n^{(\mu)}A_n^{(\nu)}=0,\qquad(\mu=1, \ldots m; \nu=1, \ldots n-m), \tag{11.}\]
und daher sind\FA{q-F10-3-12}
\[A_1^{(\nu)}, \ldots A_n^{(\nu)},\qquad(\nu=1, \ldots n-m) \tag{12.}\]
\(n-m\) Lösungen der Gleichungen \Go{de-q-F10-3-10}{(10.)}.

\NFolio{F10}{237}Ist \(\varkappa,\penalty300  \ldots \lambda,\penalty300  \varrho,\penalty300  \ldots \sigma\) eine positive Permutation der Zahlen \(1, \ldots n\), so sollen die Determinante \(m\)\textsuperscript{ten} Grades \(\sum \pm a^{(1)}_{\varkappa} \ldots a^{(m)}_{\lambda}\) und die Determinante \((n-m)\)\textsuperscript{ten} Grades \(\sum \pm A^{(1)}_{\varrho} \ldots A^{(n-m)}_{\sigma}\) \emph{complementäre} Determinanten der beiden Elementensysteme \(a^{(\mu)}_{\alpha}\) und \(A^{(\nu)}_{\alpha}\) genannt werden. Nach einem bekannten Satze ist die letztere Determinante das Product aus der ersteren in \(D^{n-m-1}\). Die Determinanten \(m\)\textsuperscript{ten} Grades des Systems \(a^{(\mu)}_{\alpha}\) verhalten sich daher, wie die complementären Determinanten \((n-m)\)\textsuperscript{ten} Grades des Systems \(A^{(\nu)}_{\alpha}\). Da die Determinanten \(m\)\textsuperscript{ten} Grades des Systems \(a^{(\mu)}_{\alpha}\) nicht sämmtlich verschwinden, und \(D\) von Null verschieden ist, so sind auch die Determinanten \((n-m)\)\textsuperscript{ten} Grades des Systems \(A^{(\nu)}_{\alpha}\) nicht alle Null, und daher sind die \(n-m\) Lösungen \Go{de-q-F10-3-12}{(12.)} unabhängig.

Mehr als \(n-m\) verschiedene Lösungen können aber die Gleichungen \Go{de-q-F10-3-10}{(10.)} nicht haben. Denn sind \(B^{(\nu)}_1,\penalty300  \ldots B^{(\nu)}_n (\nu = 1,\penalty300  \ldots n-m+1)\) \(n-m+1\) Lösungen, und ist \(c_1 B^{(1)}_{\alpha} + \cdots + c_{n-m+1} B^{(n-m+1)}_{\alpha} = B_{\alpha}\), so ist auch \(B_1, \ldots B_n\) eine Lösung. Unter den Determinanten \(m\)\textsuperscript{ten} Grades des Systems \(a^{(\mu)}_{\alpha}\) sei etwa \(M = \sum \pm a^{(1)}_1 \ldots a^{(m)}_m\) von Null verschieden. Ueber die Constanten \(c_1, \ldots c_{n-m+1}\) kann man so verfügen, dass irgend \(n-m\) der Grössen \(B_1, \ldots B_n\) gleich Null sind, weil \(n-m\) homogene lineare Gleichungen mit \(n-m+1\) Unbekannten \(c_1, \ldots c_{n-m+1}\) stets eine Lösung zulassen. Macht man aber \(B_{m+1} = \cdots = B_n = 0\), so folgt aus den \(m\) linearen Gleichungen \(a^{(\mu)}_1 B_1 + \cdots + a^{(\mu)}_m B_m = 0\) mit nicht verschwindender Determinante \(M\), dass auch \(B_1 = \cdots = B_m = 0\) ist. Folglich sind die \(n-m+1\) Lösungen \(B^{(\nu)}_1, \ldots B^{(\nu)}_n\) nicht unabhängig. Mithin haben \(m\) unabhängige homogene lineare Gleichungen zwischen \(n\) Unbekannten genau \(n-m\) verschiedene Lösungen, und daher haben irgend \(m\) homogene lineare Gleichungen zwischen \(n\) Unbekannten wenigstens \(n-m\) verschiedene Lösungen.

Sind \(c_1, \ldots c_{n-m}\) \emph{willkürliche Constanten}, so soll
\[A_1 = \sum c_{\nu} A^{(\nu)}_1, \quad \ldots \quad A_n = \sum c_{\nu} A^{(\nu)}_n\]
die \emph{allgemeinste Lösung} der Gleichungen \Go{de-q-F10-3-10}{(10.)} heissen. Aus ihr kann jede particuläre Lösung erhalten werden, indem man den willkürlichen Constanten bestimmte Werthe ertheilt. Sind daher \(B^{(\nu)}_1,\penalty300  \ldots B^{(\nu)}_n (\nu = 1,\penalty300  \ldots n-m)\) irgend \(n-m\) verschiedene Lösungen, so ist \(B^{(\nu)}_{\alpha} = c_{\nu,1} A^{(1)}_{\alpha} + \cdots + c_{\nu,n-m} A^{(n-m)}_{\alpha}\), und die Determinanten \((n-m)\)\textsuperscript{ten} Grades des Systems \(B^{(\nu)}_{\alpha}\) unterscheiden sich von den entsprechenden des Systems \(A^{(\nu)}_{\alpha}\) nur durch den von Null verschiedenen Factor \(|c_{\varrho\sigma}|\). Daher verhalten sie sich, wie die complementären Determinanten \(m\)\textsuperscript{ten} Grades des Systems \(a^{(\mu)}_{\alpha}\).

\NFolio{F10}{238}Bedeuten von nun an die Grössen \Go{de-q-F10-3-12}{(12.)} irgend \(n-m\) verschiedene Lösungen der Gleichungen \Go{de-q-F10-3-10}{(10.)}, so sind\FA{q-F10-3-13}
\[A^{(\nu)}_1 u_1 + \cdots + A^{(\nu)}_n u_n = 0 \tag{13.}\]
\(n-m\) unabhängige homogene lineare Gleichungen zwischen den Unbekannten \(u_1, \ldots u_n\), und zufolge der Relationen \Go{de-q-F10-3-11}{(11.)} sind
\[a^{(\mu)}_1, \ldots a^{(\mu)}_n \qquad (\mu = 1, \ldots m) \tag{14.}\]
\(m\) verschiedene Lösungen derselben. Die beiden Systeme linearer Gleichungen \Go{de-q-F10-3-10}{(10.)} und \Go{de-q-F10-3-13}{(13.)}, und ebenso die Systeme ihrer Coefficienten \(a^{(\mu)}_{\alpha}\) und \(A^{(\nu)}_{\alpha}\) sollen einander \emph{zugeordnet} oder \emph{adjungirt} genannt werden. Zwischen ihren allgemeinsten Lösungen besteht die Relation
\[a_1 A_1 + \cdots + a_n A_n = 0. \tag{11*.}\]
Die Coefficienten des einen Gleichungssystems sind die Lösungen des andern. Die Determinanten \(m\)\textsuperscript{ten} Grades des Systems \(a^{(\mu)}_{\alpha}\) verhalten sich, wie die complementären Determinanten \((n-m)\)\textsuperscript{ten} Grades des zugeordneten Systems \(A^{(\nu)}_{\alpha}\). Allgemeiner lässt sich zeigen, dass, wenn \(k > n-m\) ist, jede aus \(n-k\) \((< m)\) Colonnen des Systems \(a^{(\mu)}_{\alpha}\) gebildete partiale Determinante \((n-k)\)\textsuperscript{ten} Grades bis auf eine Potenz von \(D\) eine lineare homogene Function der aus den übrigen \(k\) Colonnen des zugeordneten Systems \(A^{(\nu)}_{\alpha}\) gebildeten Determinanten \((n-m)\)\textsuperscript{ten} Grades ist\Fn{Wenn man die \(m\) linearen Formen \Go{de-q-F10-3-10}{(10.)} durch irgend eine lineare Substitution und die \(n-m\) linearen Formen \Go{de-q-F10-3-13}{(13.)} durch die transponirte Substitution transformirt, so erhält man wieder zwei Systeme zugeordneter linearer Formen.}.

Richtet man in dem System der \(n-m\) verschiedenen Lösungen \Go{de-q-F10-3-12}{(12.)} der Gleichungen \Go{de-q-F10-3-10}{(10.)} sein Augenmerk nicht auf die Werthe aller Unbekannten, sondern nur auf die einer gewissen Anzahl \(u_1, \ldots u_k\), so fragt es sich, ob auch die Lösungen
\[A^{(\nu)}_1, \quad \ldots \quad A^{(\nu)}_k \qquad (\nu = 1, \ldots n-m) \tag{\(\alpha\).}\]
unabhängig sind. Diese Frage hat nur dann eine Bedeutung, wenn \(k \geq n-m\) ist. Die Bedingungen, unter denen alsdann jene Lösungen nicht unabhängig sind, ergeben sich ohne weiteres aus dem letzten Satze, lassen sich aber auch leicht direct ableiten. Ist \(A_{\alpha} = \sum\limits_{\nu} c_{\nu} A^{(\nu)}_{\alpha}\), so ist \(A_1, \ldots A_n\) eine Lösung der Gleichungen \Go{de-q-F10-3-10}{(10.)}. Da die Lösungen (\(\alpha\).) nicht unabhängig sind, so kann man die Constanten \(c_1, \ldots c_{n-m}\) so bestimmen, dass \(A_1, \ldots A_k\) Null sind. Folglich genügen die Grössen \(A_{k+1}, \ldots A_n\) den Gleichungen
\[a^{(\mu)}_{k+1} u_{k+1} + \cdots + a^{(\mu)}_n u_n = 0 \qquad (\mu = 1, \ldots m) \tag{\(\beta\).}\] \NFolio{F10}{239}und sind, weil die Lösungen \Go{de-q-F10-3-12}{(12.)} unabhängig sind, nicht sämmtlich Null. Daher müssen in dem Elementensystem
\[\left\{\begin{array}{ccc} a^{(1)}_{k+1} & \ldots & a^{(1)}_n \\ \dots & \dots & \dots \\ a^{(m)}_{k+1} & \ldots & a^{(m)}_n \end{array}\right. \tag{\(\gamma\).}\]
alle Determinanten \((n-k)\)\textsuperscript{ten} Grades verschwinden.

Wenn umgekehrt in dem System (\(\gamma\).) alle Determinanten \((n-k)\)\textsuperscript{ten} Grades verschwinden, so sind in \emph{jedem} System von \(n-m\) verschiedenen Lösungen die Werthe der ersten \(k\) Unbekannten nicht unabhängig. Denn unter jener Voraussetzung sind (Vgl. \Go{de-F10-s4}{§. 4}.) die Gleichungen (\(\beta\).) unter einander verträglich, und daher kann man eine particuläre Lösung der Gleichungen \Go{de-q-F10-3-10}{(10.)} erhalten, indem man \(A_1 = \cdots = A_k = 0\) setzt und \(A_{k+1}, \ldots A_n\) aus den Gleichungen (\(\beta\).) bestimmt. Da sich diese particuläre Lösung aus jedem System \Go{de-q-F10-3-12}{(12.)} von \(n-m\) verschiedenen Lösungen zusammensetzen lassen muss, so können die Constanten \(c_1, \ldots c_{n-m}\) so bestimmt werden, dass \(c_1 A^{(1)}_{\alpha} + \cdots + c_{n-m} A^{(n-m)}_{\alpha}\) für \(\alpha = 1, \ldots k\) verschwindet.

\Head{\SecMark{F10-s4}{§ 4. Ueber den Zusammenhang der partialen Determinanten eines Elementensystems}§. 4.}
\Head{Ueber den Zusammenhang der partialen Determinanten eines Elementensystems.}
In dem nach Zeilen und Colonnen geordneten Elementensystem \(a_{\alpha\beta}\), in welchem die Anzahl der Zeilen derjenigen der Colonnen nicht gleich zu sein braucht, sei eine partiale Determinante \(m\)\textsuperscript{ten} Grades, etwa \(M = \sum \pm a_{11} \ldots a_{mm}\), von Null verschieden. Damit dann die partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades sämmtlich verschwinden, ist nach einem Satze des Herrn \emph{Kronecker} (\emph{Baltzer}, Det. §. 4, 7; dieses Journal Bd. 72, S. 152) nur erforderlich, dass alle diejenigen Null sind, deren Elemente man erhält, indem man zu den Elementen von \(M\) die irgend einer Zeile und Colonne des Systems \(a_{\alpha\beta}\) hinzufügt, also alle Determinanten
\[\begin{vmatrix} a_{11} & \ldots & a_{1m} & a_{1\sigma} \\ \dots & \dots & \dots & \dots \\ a_{m1} & \ldots & a_{mm} & a_{m\sigma} \\ a_{\varrho 1} & \ldots & a_{\varrho m} & a_{\varrho\sigma} \end{vmatrix},\]
wo man für \(\varrho\) und \(\sigma\) nur alle Paare von Zahlen, die grösser als \(m\) sind, zu setzen braucht.

\NFolio{F10}{240}Alsdann ist
\[\begin{vmatrix} a_{11} & \ldots & a_{1m} & a_{11} A_1 + \cdots + a_{1n} A_n \\ \dots & \dots & \dots & \dots \\ a_{m1} & \ldots & a_{mm} & a_{m1} A_1 + \cdots + a_{mn} A_n \\ a_{\alpha 1} & \ldots & a_{\alpha m} & a_{\alpha 1} A_1 + \cdots + a_{\alpha n} A_n \end{vmatrix} = 0,\]
als eine homogene lineare Function von \(A_1, \ldots A_n\), deren Coefficienten theils identisch, theils nach Voraussetzung verschwinden. (\emph{Kronecker}, \emph{Baltzer}, Det. §. 8, 3).

Ist nun \(A_1, \ldots A_n\) eine Lösung der Gleichungen
\[a_{\mu 1} u_1 + \cdots + a_{\mu n} u_n = 0, \qquad (\mu = 1, \ldots m) \tag{\(\alpha\).}\]
so reducirt sich die obige Gleichung auf \(M(a_{\alpha 1} A_1 + \cdots + a_{\alpha n} A_n) = 0\). Da \(M\) von Null verschieden ist, so müssen folglich alle Lösungen der Gleichungen (\(\alpha\).) auch die Gleichungen
\[a_{\alpha 1} u_1 + \cdots + a_{\alpha n} u_n = 0 \qquad (\alpha = 1, \ldots m, \; m+1, m+2, \ldots) \tag{\(\beta\).}\]
befriedigen. Weil aber die \(m\) unabhängigen Gleichungen (\(\alpha\).) \(n-m\) verschiedene Lösungen haben, so haben auch die Gleichungen (\(\beta\).) \(n-m\) unabhängige Lösungen.

Wenn umgekehrt mehr als \(m\) Gleichungen zwischen \(n\) \((> m)\) Variablen \(n-m\) verschiedene Lösungen haben, so müssen in dem System der Coefficienten alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden. Denn nimmt man irgend \(m+1\) dieser Gleichungen, so könnten dieselben, wenn nicht alle Determinanten \((m+1)\)\textsuperscript{ten} Grades ihrer Coefficienten verschwänden, wenn sie also unabhängig wären, nicht mehr als \(n-m-1\) verschiedene Lösungen besitzen.

Seien nun \(A^{(\nu)}_1, \ldots A^{(\nu)}_n\) \((\nu = 1, \ldots n-m)\) irgend \(n-m\) verschiedene Lösungen der Gleichungen (\(\alpha\).), also auch der Gleichungen (\(\beta\).). Greift man irgend \(m\) dieser Gleichungen heraus, so sind dieselben entweder unabhängig oder nicht. Im ersteren Falle verhalten sich die Determinanten \(m\)\textsuperscript{ten} Grades, die sich aus ihren Coefficienten bilden lassen, wie die complementären Determinanten \((n-m)\)\textsuperscript{ten} Grades der Lösungen \(A^{(\nu)}_{\alpha}\). Aber auch im andern Falle bleibt dieser Satz richtig, weil dann die partialen Determinanten \(m\)\textsuperscript{ten} Grades der Coefficienten alle verschwinden. Wir ziehen daraus den Schluss: (Vgl. \emph{Kronecker}, Berl. Monatsberichte, 1874, April, Ueber die congruenten Transf. etc., letzte Seite.)

I. \emph{In einem Elementensystem, in welchem alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden, verhalten sich die aus irgend \(m\) Zeilen gebildeten} \NFolio{F10}{241}\emph{partialen Determinanten \(m\)\textsuperscript{ten} Grades, wie die entsprechenden aus irgend \(m\) andern Zeilen gebildeten partialen Determinanten \(m\)\textsuperscript{ten} Grades.}

Entsprechend heissen hier solche Determinanten \(m\)\textsuperscript{ten} Grades, die aus den nämlichen \(m\) Colonnen (in derselben Reihenfolge) gebildet sind. Sind also \(P\) und \(Q\) zwei aus \(m\) bestimmten Zeilen gebildete Determinanten \(m\)\textsuperscript{ten} Grades, und \(P'\) und \(Q'\) die entsprechenden aus \(m\) beliebigen andern Zeilen gebildeten Determinanten, so ist \(PQ' = P'Q\). Wenn daher \(P'\) und \(Q\) beide von Null verschieden sind, so kann auch \(P\) nicht verschwinden. Daraus ergiebt sich der Satz:

II. \emph{Kann man aus einem Elementensystem, in welchem alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden, \(m\) Zeilen und \(m\) Colonnen so auswählen, dass weder in den \(m\) Zeilen noch in den \(m\) Colonnen alle partialen Determinanten \(m\)\textsuperscript{ten} Grades gleich Null sind, so muss auch die diesen Zeilen und Colonnen gemeinschaftliche partiale Determinante \(m\)\textsuperscript{ten} Grades von Null verschieden sein.}

Dieser Satz lässt sich auch in folgender Weise herleiten. In dem Elementensystem \(a_{\alpha\beta}\) seien alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades Null. Ferner sei \(M = \sum \pm a_{11} \ldots a_{mm} = 0\). In den ersten \(m\) Zeilen möge sich aber auch eine von Null verschiedene Determinante \(m\)\textsuperscript{ten} Grades befinden. In Folge der letzten Annahme müssen alle Werthe von \(u_1, \ldots u_n\), welche den Gleichungen (\(\alpha\).) genügen, auch die Gleichungen (\(\beta\).) befriedigen. Nun kann man aber den Gleichungen (\(\alpha\).) genügen, indem man \(u_{m+1} = \cdots = u_n = 0\) setzt, und \(u_1, \ldots u_m\) aus den Gleichungen \(a_{\mu 1}u_1 + \cdots + a_{\mu m}u_m = 0\) \((\mu = 1, \ldots m)\) bestimmt, die nach der Voraussetzung \(M = 0\) mit einander verträglich sind. Da die so erhaltenen Werthe auch den Gleichungen (\(\beta\).) genügen, so muss
\[a_{\alpha 1}u_1 + \cdots + a_{\alpha m}u_m = 0 \qquad (\alpha = 1, \ldots m, m+1, m+2, \ldots)\]
sein. Folglich müssen in dem System
\[a_{\alpha 1}, \ldots a_{\alpha m} \qquad (\alpha = 1, \ldots m, m+1, m+2, \ldots)\]
alle Determinanten \(m\)\textsuperscript{ten} Grades verschwinden. Sind also nicht alle Determinanten \(m\)\textsuperscript{ten} Grades in diesem System Null, so kann man daraus umgekehrt den Schluss ziehen, dass \(M\) von Null verschieden sein muss, womit Satz II. bewiesen ist.

Nehmen wir jetzt an, dass das System \(a_{\alpha\beta}\) aus gleich viel Zeilen und Colonnen besteht und symmetrisch \((a_{\alpha\beta} = a_{\beta\alpha})\) oder alternirend \((a_{\alpha\beta} = -a_{\beta\alpha}, a_{\alpha\alpha} = 0)\) ist. Dann sind die partialen Determinanten \(m\)\textsuperscript{ten} Grades, die aus irgend \(m\) \NFolio{F10}{242}Zeilen gebildet sind, denen, die aus den gleichnamigen \(m\) Colonnen gebildet sind, der Reihe nach bis auf das Zeichen gleich. Nennt man also eine partiale Determinante, deren Diagonale nur Elemente aus der Diagonale der ganzen Determinante enthält, eine Hauptunterdeterminante, so ergiebt sich aus Satz II. die Folgerung:

III. \emph{Wenn in der Determinante eines symmetrischen oder eines alternirenden Systems alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden, so muss in jedem System von \(m\) Zeilen, in welchem irgend eine partiale Determinante \(m\)\textsuperscript{ten} Grades nicht verschwindet, auch die Hauptunterdeterminante von Null verschieden sein.}

In jedem System von \(m\) Zeilen, in welchem die Hauptunterdeterminante Null ist, müssen also auch alle andern partialen Determinanten \(m\)\textsuperscript{ten} Grades verschwinden. Dies tritt stets ein, wenn das System \(a_{\alpha\beta}\) alternirend und \(m\) ungerade ist. Denn alsdann sind die Hauptunterdeterminanten \(m\)\textsuperscript{ten} Grades schiefe Determinanten unpaaren Grades, und daher identisch Null. Daraus ergeben sich die Sätze:

IV. \emph{Ist in einer schiefen Determinante \(m\) der höchste Grad nicht verschwindender Unterdeterminanten, so ist \(m\) nothwendig eine gerade Zahl und unter den nicht verschwindenden partialen Determinanten \(m\)\textsuperscript{ten} Grades befinden sich auch Hauptunterdeterminanten.}

V. \emph{Wenn in einer schiefen Determinante die partialen Determinanten \(2r\)\textsuperscript{ten} Grades alle verschwinden, so sind auch die \((2r-1)\)\textsuperscript{ten} Grades sämmtlich Null.}

Da diese Eigenschaften der schiefen Determinanten für die folgenden Untersuchungen von grosser Wichtigkeit sind, so wollen wir sie noch auf einem andern Wege ableiten.

\Head{\SecMark{F10-s5}{§ 5. Schiefe Determinanten}§. 5.}
\Head{Schiefe Determinanten.}
Ist \(A_{\alpha\beta}\) der Coefficient von \(a_{\alpha\beta}\) in der verschwindenden Determinante \(M = \sum \pm a_{11} \ldots a_{mm}\), so ist \(A_{\alpha\alpha}A_{\beta\beta} = A_{\alpha\beta}A_{\beta\alpha}\). Ist nun \(M\) eine schiefe Determinante und \(m\) eine gerade Zahl \((= 2r)\), so ist \(A_{\alpha\beta} = -A_{\beta\alpha}\) und \(A_{\alpha\alpha} = A_{\beta\beta} = 0\). Daher ist \(A_{\alpha\beta} = 0\). Oder:

Die Determinante \(M\) ist das Quadrat einer ganzen Function von \(a_{\alpha\beta}\). Wenn sie also Null ist, so verschwindet sie von der zweiten Ordnung, und daher ist auch ihre Ableitung \(\frac{\partial M}{\partial a_{\alpha\beta}} = 2A_{\alpha\beta} = 0\). Wenn also eine schiefe \NFolio{F10}{243}Determinante \(2r\)\textsuperscript{ten} Grades verschwindet, so sind auch ihre partialen Determinanten \((2r-1)\)\textsuperscript{ten} Grades sämmtlich Null.

Den (\emph{Pfaff}schen) Ausdruck, dessen Quadrat die Determinante \(M\) ist, und in welchem das Glied \(a_{12}a_{34} \ldots a_{m-1,m}\) den Coefficienten \(+1\) hat, bezeichnen wir nach \emph{Jacobi} mit \((1,\penalty300  2,\penalty300  \ldots m)\). Für solche Ausdrücke gilt ein dem Determinantensatze des Herrn \emph{Kronecker} ganz analoges Theorem:

I. \emph{Wenn der Pfaffsche Ausdruck \(r\)\textsuperscript{ten} Grades \((1,\penalty300  2,\penalty300  \ldots 2r)\) von Null verschieden ist, aber alle Ausdrücke \((r+1)\)\textsuperscript{ten} Grades verschwinden, die man aus \((1,\penalty300  2,\penalty300  \ldots 2r,\penalty300  \varrho,\penalty300  \sigma)\) erhält, indem man für \(\varrho\), \(\sigma\) alle verschiedenen Paare ungleicher Zahlen setzt, die grösser als \(2r\) sind, so verschwinden alle Ausdrücke \((\alpha,\penalty300  \beta,\penalty300  \gamma \ldots)\) vom \((r+1)\)\textsuperscript{ten} Grade.}

Dieser Satz ergiebt sich aus dem allgemeineren Satze:

II. \emph{Wenn in einer schiefen Determinante eine Hauptunterdeterminante \(2r\)\textsuperscript{ten} Grades von Null verschieden ist, aber alle Hauptunterdeterminanten \((2r+2)\)\textsuperscript{ten} Grades verschwinden, welche man aus jener erhält, indem man irgend zwei Zeilen und die gleichnamigen Colonnen hinzufügt, so verschwinden alle partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades.}

Sei \(m = 2r\), sei \(M = \sum \pm a_{11} \ldots a_{mm} = (1,\penalty300  2,\penalty300  \ldots m)^2\) von Null verschieden und sei für alle verschiedenen Paare ungleicher Zahlen \(\varrho\), \(\sigma\), die grösser als \(2r\) sind,
\[\begin{vmatrix} a_{11} & \ldots & a_{1m} & a_{1\varrho} & a_{1\sigma} \\ \dots & \dots & \dots & \dots & \dots \\ a_{m1} & \ldots & a_{mm} & a_{m\varrho} & a_{m\sigma} \\ a_{\varrho 1} & \ldots & a_{\varrho m} & a_{\varrho\varrho} & a_{\varrho\sigma} \\ a_{\sigma 1} & \ldots & a_{\sigma m} & a_{\sigma\varrho} & a_{\sigma\sigma} \end{vmatrix} = (1, 2, \ldots m, \varrho, \sigma)^2 = 0.\]

Da der Grad dieser verschwindenden schiefen Determinante \(2r+2\) eine gerade Zahl ist, so sind nach dem oben bewiesenen Satze auch ihre partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades alle Null, z. B. ist der Coefficient von \(a_{\sigma\varrho}\)
\[\begin{vmatrix} a_{11} & \ldots & a_{1m} & a_{1\sigma} \\ \dots & \dots & \dots & \dots \\ a_{m1} & \ldots & a_{mm} & a_{m\sigma} \\ a_{\varrho 1} & \ldots & a_{\varrho m} & a_{\varrho\sigma} \end{vmatrix} = 0,\]
falls \(\varrho\) von \(\sigma\) verschieden ist. Ist \(\varrho = \sigma\), so verschwindet diese Determinante identisch. Nach dem Satze des Herrn \emph{Kronecker} folgt aber daraus, dass \NFolio{F10}{244}alle partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades verschwinden. Daher verschwinden auch alle partialen Determinanten \((2r+2)\)\textsuperscript{ten} Grades, und folglich auch die Quadratwurzeln aus den Hauptunterdeterminanten \((2r+2)\)\textsuperscript{ten} Grades, die \emph{Pfaff}schen Ausdrücke \((r+1)\)\textsuperscript{ten} Grades \((\alpha,\penalty300  \beta,\penalty300  \gamma \ldots)\).

Ferner ergiebt sich, dass das Verschwinden aller Hauptunterdeterminanten \((2r+2)\)\textsuperscript{ten} Grades auch das aller partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades nach sich zieht, vorausgesetzt, dass eine Hauptunterdeterminante \(2r\)\textsuperscript{ten} Grades von Null verschieden ist. Sollte keine Hauptunterdeterminante \(2r\)\textsuperscript{ten} Grades von Null verschieden sein, dagegen irgend eine Hauptunterdeterminante \((2r-2)\)\textsuperscript{ten} Grades, so würde sich auf dieselbe Weise ergeben, dass alle partialen Determinanten \((2r-1)\)\textsuperscript{ten} Grades und folglich auch alle \((2r+1)\)\textsuperscript{ten} Grades verschwänden. Indem man diesen Schluss weiter fortsetzt, gelangt man zu dem Satze:

III. \emph{Wenn in einer schiefen Determinante alle Hauptunterdeterminanten \(2r\)\textsuperscript{ten} Grades Null sind, so verschwinden auch alle partialen Determinanten \((2r-1)\)\textsuperscript{ten} Grades.}

Wenn man in der schiefen Determinante
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1 \\ \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n \\ -a_1 & \ldots & -a_n & 0 \end{vmatrix} \tag{\(\alpha\).}\]
die letzte Colonne weglässt, und wenn in dem übrig bleibenden Elementensysteme
\[\left\{\begin{array}{ccc} a_{11} & \ldots & a_{1n} \\ \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} \\ -a_1 & \ldots & -a_n \end{array}\right. \tag{\(\beta\).}\]
alle partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades verschwinden, so sind in der Determinante \((\alpha.)\) alle partialen Determinanten \((2r+2)\)\textsuperscript{ten} Grades Null, als lineare homogene Functionen von partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades des Systems \((\beta.)\). Nach Satz III. verschwinden daher auch alle partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades der Determinante \((\alpha.)\). Damit also in der Determinante \((\alpha.)\) alle partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades verschwinden, ist nothwendig und hinreichend, dass dies in dem System \((\beta.)\) der Fall ist.

\NFolio{F10}{245}In der schiefen Determinante \(\sum \pm a_{11} \ldots a_{nn}\) sei der höchste Grad nicht verschwindender Unterdeterminanten \(m = 2r\). Dann haben die linearen Gleichungen
\[a_{\alpha 1} u_1 + \cdots + a_{\alpha n} u_n = 0 \qquad (\alpha = 1, \ldots n) \tag{\(\gamma\).}\]
\(n-m\) verschiedene Lösungen. Je nachdem für alle diese Lösungen auch
\[a_1 u_1 + \cdots + a_n u_n = 0 \tag{\(\delta\).}\]
ist, oder nicht, d. h. je nachdem die Gleichung \((\delta.)\) eine lineare Combination der Gleichungen \((\gamma.)\) ist, oder nicht, sind auch in dem System \((\beta.)\) und folglich auch in der Determinante \((\alpha.)\) alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades Null, oder nicht.

\Head{\SecMark{F10-s6}{§ 6. Simultane Transformation einer bilinearen Form und mehrerer Paare linearer Formen}§. 6. Simultane Transformation einer bilinearen Form und mehrerer Paare linearer Formen.}
Die bilineare Form
\[W = \sum a_{\alpha\beta} u_\alpha v_\beta\]
gehe durch Substitutionen
\[u_\alpha = \sum\limits_{\beta} x_{\alpha\beta} u'_\beta, \quad v_\alpha = \sum\limits_{\beta} y_{\alpha\beta} v'_\beta, \tag{\(\alpha\).}\]
deren Determinanten von Null verschieden seien, in
\[W' = \sum a'_{\alpha\beta} u'_\alpha v'_\beta\]
über. Dann ist (\emph{Weierstrass}, Berl. Monatsberichte, 1868, Mai, S. 311) jede partiale Determinante \(m\)\textsuperscript{ten} Grades des einen der beiden Coefficientensysteme \(a_{\alpha\beta}\) und \(a'_{\alpha\beta}\) eine homogene lineare Function der partialen Determinanten \(m\)\textsuperscript{ten} Grades des andern. Daher sind alle partialen Determinanten \(m\)\textsuperscript{ten} Grades des Systems \(a'_{\alpha\beta}\) Null oder von Null verschieden, je nachdem es die des Systems \(a_{\alpha\beta}\) sind. Der höchste Grad nicht verschwindender Unterdeterminanten ist folglich für beide Systeme derselbe.

Ausser der bilinearen Form sei noch ein Paar linearer Formen
\[\sum\limits_{\alpha} a_{\alpha,n+1} u_\alpha \quad \text{und} \quad \sum\limits_{\beta} a_{n+1,\beta} v_\beta\]
gegeben, welche durch die Substitutionen \((\alpha.)\) in
\[\sum a'_{\alpha,n+1} u'_\alpha \quad \text{und} \quad \sum a'_{n+1,\beta} v'_\beta\]
übergehen mögen. Dann verwandelt sich die bilineare Form\Fn{Die Methode, welche ich hier zur Untersuchung der simultanen Transformation einer bilinearen Form und eines oder mehrerer Paare linearer Formen gebraucht habe, ist bereits von Herrn \emph{Stickelberger} (De problemate quodam ad duarum formarum bilinearium vel quadraticarum transformationem pertinente. Diss. inaug. Berolini 1874. pag. 10) und von Herrn \emph{Darboux} (\emph{Liouv.} Journ. Ann. 1874, p. 351) angewendet.}:\NFolio{F10}{246}
\[\sum\limits_{\alpha,\beta}{}_1^n a_{\alpha\beta} u_\alpha v_\beta + v_{n+1} \sum\limits_{\alpha}{}_1^n a_{\alpha,n+1} u_\alpha + u_{n+1} \sum\limits_{\beta}{}_1^n a_{n+1,\beta} v_\beta + a_{n+1,n+1} u_{n+1} v_{n+1},\]
wo \(a_{n+1,n+1}\) eine willkürliche Grösse ist, oder kürzer die Form
\[\sum\limits_{\alpha,\beta}{}_1^{n+1} a_{\alpha\beta} u_\alpha v_\beta\]
durch jene Substitutionen, verbunden mit
\[u_{n+1} = u'_{n+1}, \quad v_{n+1} = v'_{n+1},\]
in
\[\sum\limits_{\alpha,\beta}{}_1^{n+1} a'_{\alpha\beta} u'_\alpha v'_\beta,\]
wo \(a'_{n+1,n+1} = a_{n+1,n+1}\) ist. Daher muss nicht nur in der Determinante \(n\)\textsuperscript{ten} Grades \(\sum \pm a_{11} \ldots a_{nn}\), sondern auch in der \((n+1)\)\textsuperscript{ten} Grades \(\sum \pm a_{11} \ldots a_{nn} a_{n+1,n+1}\) der höchste Grad nicht verschwindender Unterdeterminanten invariant sein. Sind ausser der bilinearen Form noch \(k\) Paare linearer Formen
\[\sum\limits_{\alpha} a_{\alpha,n+\varkappa} u_\alpha \quad \text{und} \quad \sum\limits_{\beta} a_{n+\varkappa,\beta} v_\beta \qquad (\varkappa = 1, \ldots k)\]
gegeben, welche durch die Substitutionen \((\alpha.)\) in
\[\sum a'_{\alpha,n+\varkappa} u'_\alpha \quad \text{und} \quad \sum a'_{n+\varkappa,\beta} v'_\beta\]
übergehen, so verwandelt sich die bilineare Form
\[\sum\limits_{\alpha,\beta}{}_1^{n+k} a_{\alpha\beta} u_\alpha v_\beta,\]
in welcher die Grössen \(a_{n+\varkappa,n+\lambda}\) willkürlich sind, durch jene Substitutionen verbunden mit
\[u_{n+\varkappa} = u'_{n+\varkappa}, \quad v_{n+\varkappa} = v'_{n+\varkappa}, \qquad (\varkappa = 1, \ldots k)\]
in
\[\sum\limits_{\alpha,\beta}{}_1^{n+k} a'_{\alpha\beta} u'_\alpha v'_\beta,\]
wo \(a'_{n+\varkappa,n+\lambda} = a_{n+\varkappa,n+\lambda}\) ist. Daher muss auch in der Determinante
\[\sum \pm a_{11} \ldots a_{nn} a_{n+1,n+1} \ldots a_{n+k,n+k}\]
der höchste Grad nicht verschwindender Unterdeterminanten invariant sein. Z. B. muss dies in der Determinante
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_{1,n+1} & \ldots & a_{1,n+k} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_{n,n+1} & \ldots & a_{n,n+k} \\ a_{n+1,1} & \ldots & a_{n+1,n} & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n+k,1} & \ldots & a_{n+k,n} & 0 & \ldots & 0 \end{vmatrix}\]
der Fall sein, in der die willkürlichen Grössen gleich Null gesetzt sind.

\NFolio{F10}{247}\Head{\SecMark{F10-s7}{§ 7. Simultane congruente Transformation einer alternirenden bilinearen und einer linearen Form. Die Invariante p}§. 7. Simultane congruente Transformation einer alternirenden bilinearen und einer linearen Form. Die Invariante \(p\).}
Wenn die alternirende bilineare Form
\[W = \sum\limits_{\alpha,\beta}{}_1^n a_{\alpha\beta} u_\alpha v_\beta\]
durch \emph{congruente} (\emph{Kronecker}, Berl. Monatsberichte, 1874, April) Substitutionen von nicht verschwindender Determinante\FA{q-F10-7-5}
\[u_\alpha = \sum\limits_{\beta} x_{\alpha\beta} u'_\beta, \quad v_\alpha = \sum\limits_{\beta} x_{\alpha\beta} v'_\beta \qquad (\alpha = 1, \ldots n) \tag{5.}\]
in
\[W' = \sum a'_{\alpha\beta} u'_\alpha v'_\beta\]
übergeht, so ist auch \(W'\) eine alternirende bilineare Form. Geht durch diese Substitution die lineare Form
\[U = \sum\limits_{\alpha} a_\alpha u_\alpha\]
in
\[U' = \sum a'_\alpha u'_\alpha\]
über, so soll das Formenpaar \(U\), \(W\) dem Formenpaar \(U'\), \(W'\) \emph{äquivalent} heissen.

Sind umgekehrt zwei Formenpaare, jedes bestehend aus einer linearen und aus einer alternirenden bilinearen Form, gegeben, so soll entschieden werden, ob sie äquivalent sind, oder nicht, und im ersteren Falle sollen alle Substitutionen gefunden werden, durch welche das erste Formenpaar in das zweite übergeht. Da die Coefficienten \(a_\alpha\) alle Null sein können, so enthält diese Aufgabe das Problem der congruenten Transformation einer alternirenden bilinearen Form als speciellen Fall.

Durch die Substitution \Go{de-q-F10-7-5}{(5.)} geht auch die lineare Form \(\sum -a_\beta v_\beta\) in \(\sum -a'_\beta v'_\beta\) über. Aus den Erörterungen in \Go{de-F10-s6}{§. 6} folgt daher, dass in den beiden Determinanten\FA{q-F10-7-15}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} \\ \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} \end{vmatrix} \tag{15.}\]
und\FA{q-F10-7-16}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1 \\ \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n \\ -a_1 & \ldots & -a_n & 0 \end{vmatrix} \tag{16.}\]
die höchsten Grade nicht verschwindender Unterdeterminanten Invarianten sind.

\NFolio{F10}{248}In der schiefen Determinante \Go{de-q-F10-7-15}{(15.)} ist der höchste Grad nicht verschwindender Unterdeterminanten \(m\) eine gerade Zahl \(2r\), und unter den von Null verschiedenen partialen Determinanten \(m\)\textsuperscript{ten} Grades befinden sich auch Hauptunterdeterminanten (\Go{de-F10-s4}{§. 4}, IV.). Wo es nöthig ist, können wir daher ohne Beschränkung der Allgemeinheit annehmen, dass
\[M = \sum \pm a_{11} \ldots a_{mm}\]
von Null verschieden ist.

In der schiefen Determinante \Go{de-q-F10-7-16}{(16.)} sind dann alle partialen Determinanten \((m+3)\)\textsuperscript{ten} Grades Null. Es ist nun \emph{erstens} möglich, dass auch die \((m+2)\)\textsuperscript{ten} Grades sämmtlich verschwinden. Dann müssen, da \(m+2\) eine gerade Zahl ist, auch die \((m+1)\)\textsuperscript{ten} Grades alle Null sein, während die \(m\)\textsuperscript{ten} Grades offenbar nicht alle Null sind. Oder es ist \emph{zweitens} möglich, dass in der Determinante \Go{de-q-F10-7-16}{(16.)} die partialen Determinanten \((m+2)\)\textsuperscript{ten} Grades nicht alle verschwinden. Ausser diesen beiden Fällen ist kein dritter möglich.

Dieser zwischen den beiden oben gefundenen Invarianten bestehende Zusammenhang ermöglicht es, sie auf eine einzige Invariante zurückzuführen. Der höchste Grad nicht verschwindender Unterdeterminanten ist für die Determinante \Go{de-q-F10-7-15}{(15.)} in beiden Fällen \(2r\), für die Determinante \Go{de-q-F10-7-16}{(16.)} aber im ersten Falle \(2r\), im anderen \(2r+2\). Das arithmetische Mittel aus diesen beiden Invarianten, das wir mit \(p\) bezeichnen wollen, ist im ersten Falle \(2r\), also gerade, im anderen \(2r+1\), also ungerade. Daher muss auch umgekehrt der höchste Grad nicht verschwindender Unterdeterminanten, falls \(p\) gerade ist, für \Go{de-q-F10-7-15}{(15.)} und \Go{de-q-F10-7-16}{(16.)} gleich \(p\), wenn \(p\) aber ungerade ist, für \Go{de-q-F10-7-15}{(15.)} gleich \(p-1\) und für \Go{de-q-F10-7-16}{(16.)} gleich \(p+1\) sein. Das arithmetische Mittel \(p\) aus den höchsten Graden der in \Go{de-q-F10-7-15}{(15.)} und \Go{de-q-F10-7-16}{(16.)} nicht verschwindenden Unterdeterminanten ist demnach eine Invariante, welche die oben genannten Invarianten beide ersetzt. Ich werde aber zeigen, dass für die Aequivalenz zweier Formenpaare die Uebereinstimmung der Invariante \(p\) nicht nur eine nothwendige, sondern auch die hinreichende Bedingung ist. Nennen wir daher die Gesammtheit der Formenpaare, welche mit einem gegebenen äquivalent sind, eine \emph{Classe} von Formenpaaren, so können wir alle Formenpaare mit der Invariante \(p\) zur \(p\)\textsuperscript{ten} Classe rechnen.

Der Unterschied zwischen Formenpaaren gerader und ungerader Classe lässt sich, wenn man \(a_{\alpha 0} = a_{\alpha}\) und \(a_{0\beta} = -a_{\beta}\) setzt, nach \Go{de-F10-s5}{§. 5}, (I.) kurz so charakterisiren (Vgl. \emph{Jacobi}, dieses Journal, Bd. 29, S. 242, \emph{Natani}, dieses Journal, Bd. 58, S. 316):

\NFolio{F10}{249}Ist der \emph{Pfaff}sche Ausdruck \(r\)\textsuperscript{ten} Grades
\[(1, 2, \ldots m) \tag{I.}\]
von Null verschieden, während die \emph{Pfaff}schen Ausdrücke \((r+1)\)\textsuperscript{ten} Grades
\[(1, 2, \ldots m, \varrho, \sigma) = 0 \tag{II.}\]
sind, wo für \(\varrho\), \(\sigma\) alle verschiedenen Paare ungleicher Zahlen von \(m+1\) bis \(n\) zu setzen sind, so ist die Invariante \(p\) gleich \(m(=2r)\) oder \(m+1(=2r+1)\), je nachdem die \emph{Pfaff}schen Ausdrücke \((r+1)\)\textsuperscript{ten} Grades
\[(1, 2, \ldots m, \varrho, 0), \qquad (\varrho = m+1, \ldots n) \tag{III.}\]
alle oder nicht alle verschwinden.

Ist \(m = n\), so ist \(p(=n)\) immer gerade, und die Bedingungen (II.) und (III.) fallen weg. Ist \(m = n-1\), so fallen die Bedingungen (II.) weg, und \(p\) ist gerade \((=n-1)\) oder ungerade \((=n)\), je nachdem der Ausdruck (III.) verschwindet oder nicht (\emph{Jacobi}, dieses Journal Bd. 2, S. 356).

Ist in der Determinante \Go{de-q-F10-7-15}{(15.)} \(m\) der höchste Grad nicht verschwindender Unterdeterminanten, so lassen sich die \(n\) Formen
\[a_{\alpha 1} u_1 + \cdots + a_{\alpha n} u_n, \qquad (\alpha = 1, \ldots n)\]
welche die Ableitungen von \(-W\) nach \(v_1, \ldots v_n\) sind, alle aus \(m\) unter ihnen linear zusammensetzen. Nach der Bemerkung am Ende des \Go{de-F10-s5}{§. 5} ist in der Determinante \Go{de-q-F10-7-16}{(16.)} der höchste Grad nicht verschwindender Unterdeterminanten \(m\) oder \(m+2\), je nachdem sich die Form
\[U = a_1 u_1 + \cdots + a_n u_n\]
aus jenen Formen linear zusammensetzen lässt, oder nicht.

Wenn die Determinante \Go{de-q-F10-7-15}{(15.)} der bilinearen Form \(W\) nicht verschwindet, so sind ihre \(n\) Ableitungen \(n\) unabhängige Linearformen von \(n\) Variablen, und jede andere Linearform derselben Variablen lässt sich aus ihnen zusammensetzen. In Bezug auf eine bilineare Form \(W\) von verschwindender Determinante aber zerfallen die Linearformen \(U\) in zwei Gruppen. Für die Formen der einen Gruppe ist der höchste Grad nicht verschwindender Unterdeterminanten in \Go{de-q-F10-7-16}{(16.)} ebenso gross, wie in \Go{de-q-F10-7-15}{(15.)}. Sie bilden mit \(W\) ein Formenpaar gerader Classe, und lassen sich aus den Ableitungen von \(W\) linear zusammensetzen. Für die Formen der anderen Gruppe ist der höchste Grad nicht verschwindender Unterdeterminanten in \Go{de-q-F10-7-16}{(16.)} um zwei grösser, als in \Go{de-q-F10-7-15}{(15.)}. Sie bilden mit \(W\) ein Formenpaar ungerader Invariante und lassen sich nicht aus den Ableitungen von \(W\) linear zusammensetzen.

\NFolio{F10}{250}\Head{\SecMark{F10-s8}{§ 8. Die Aequivalenz der Formenpaare von gerader Invariante p = 2r}§. 8.}
\Head{Die Aequivalenz der Formenpaare von gerader Invariante \(p = 2r\).}
Um zu beweisen, dass die Uebereinstimmung der Invariante \(p\), die wir zunächst als gerade \((=m=2r)\) voraussetzen wollen, für zwei Formenpaare nicht nur eine nothwendige, sondern auch die hinreichende Aequivalenzbedingung ist, kommt es darauf an, eine Substitution zu finden, durch welche das eine in das andere übergeht. Eine solche pflegt man mit Hülfe der zugehörigen Formen abzuleiten (\emph{Aronhold}, dieses Journal Bd. 62 S. 316). Dies beruht darauf, dass man zu einer zugehörigen Form die transformirte kennt, ohne dass man die Substitution zu kennen braucht, durch welche das eine Formensystem in das andere übergeht. Wir werden uns hier von einem ganz ähnlichen Gedanken leiten lassen.

Wenn die Substitution \Go{de-q-F10-7-5}{(5.)} gegeben ist, so kann man zu einer beliebigen linearen Form \(\sum c_{\alpha} u_{\alpha}\) die transformirte Form \(\sum c'_{\alpha} u'_{\alpha}\) finden. Umgekehrt kann man aber auch, falls man eine hinreichende Anzahl von linearen Formen aufzufinden vermag, zu denen man ohne Kenntniss der Substitution \Go{de-q-F10-7-5}{(5.)} die transformirten angeben kann, die Gleichungen \(\sum c_{\alpha} u_{\alpha} = \sum c'_{\alpha} u'_{\alpha}\) zur Ermittlung der Substitution \Go{de-q-F10-7-5}{(5.)} benutzen. Zu solchen linearen Functionen gelangt man im vorliegenden Falle durch folgende Ueberlegung.

Wenn durch die Substitution \Go{de-q-F10-7-5}{(5.)} nicht nur die bilineare Form \(W\) in \(W'\) und die lineare Form \(U\) in \(U'\) übergeht, sondern auch die linearen Formen
\[U_{\varrho} = a_1^{(\varrho)} u_1 + \cdots + a_n^{(\varrho)} u_n \qquad (\varrho = 1, 2, \ldots)\]
sich in
\[U'_{\varrho} = a_1^{(\varrho)\prime} u'_1 + \cdots + a_n^{(\varrho)\prime} u'_n\]
verwandeln, so muss nach \Go{de-F10-s6}{§. 6} in der Determinante
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1 & a_1^{(1)} & \ldots & a_1^{(k)} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n & a_n^{(1)} & \ldots & a_n^{(k)} \\ -a_1 & \ldots & -a_n & 0 & 0 & \ldots & 0 \\ -a_1^{(1)} & \ldots & -a_n^{(1)} & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -a_1^{(k)} & \ldots & -a_n^{(k)} & 0 & 0 & \ldots & 0 \end{vmatrix} \tag{\(\alpha\).}\]
der höchste Grad nicht verschwindender Unterdeterminanten derselbe sein, wie in der analogen aus den Coefficienten der transformirten Formen gebildeten Determinante. Sind die linearen Formen \(U_{\varrho}\) ganz beliebige, so \NFolio{F10}{251}wird jener Grad im Allgemeinen eine Zahl \(l\) sein, auf deren Ermittlung hier nichts ankommt. Für specielle Linearformen kann er aber auch kleiner als \(l\) sein, und dann ist er für die transformirten Formen ebenfalls kleiner als \(l\). Genügen also die Coefficienten der Formen \(U_{\varrho}\) den Gleichungen, welche ausdrücken, dass jener Grad kleiner als \(l\) ist, so genügen die Coefficienten von \(U'_{\varrho}\) Gleichungen, die aus den Coefficienten von \(W'\) und \(U'\) ebenso zusammengesetzt sind, wie jene Gleichungen aus den Coefficienten von \(W\) und \(U\). Die Anzahl dieser Gleichungen ist um so grösser, je kleiner der höchste Grad nicht verschwindender Unterdeterminanten in (\(\alpha\).) ist. Da er nicht kleiner als \(m\) sein kann, so wollen wir möglichst viele unabhängige Linearformen \(U_{\varrho}\) so zu bestimmen suchen, dass jener Grad in (\(\alpha\).) gleich \(m\) ist\Fn{Herr \emph{Darboux} (\emph{Liouv.} Journ. Ann. 1874 p. 350) hat Determinanten von der Form (\(\alpha\).) in die Untersuchung der Aequivalenz quadratischer Formen eingeführt. Er lässt aber die Formen \(U_{\varrho}\) allgemein, d. h. verfügt so über dieselben, dass in (\(\alpha\).) der höchste Grad nicht verschwindender Unterdeterminanten möglichst gross ist.}.

Die Anzahl solcher Formen kann nicht grösser als \(r\) sein. Denn ist in der Determinante (\(\alpha\).) \(k = r+1\), und sind alle partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades Null, so verschwinden auch alle Hauptunterdeterminanten \((2r+2)\)\textsuperscript{ten} Grades. Z. B. ist, wenn \(\alpha,\penalty300  \beta,\penalty300  \ldots \varepsilon\) irgend \(r+1\) verschiedene Zahlen von 1 bis \(n\) sind,
\[\begin{vmatrix} a_{\alpha\alpha} & \ldots & a_{\alpha\varepsilon} & a_{\alpha}^{(1)} & \ldots & a_{\alpha}^{(r+1)} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varepsilon\alpha} & \ldots & a_{\varepsilon\varepsilon} & a_{\varepsilon}^{(1)} & \ldots & a_{\varepsilon}^{(r+1)} \\ -a_{\alpha}^{(1)} & \ldots & -a_{\varepsilon}^{(1)} & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ -a_{\alpha}^{(r+1)} & \ldots & -a_{\varepsilon}^{(r+1)} & 0 & \ldots & 0 \end{vmatrix} = \begin{vmatrix} a_{\alpha}^{(1)} & \ldots & a_{\varepsilon}^{(1)} \\ \dots & \dots & \dots \\ a_{\alpha}^{(r+1)} & \ldots & a_{\varepsilon}^{(r+1)} \end{vmatrix}^2 = 0.\]
In dem System \(a_{\alpha}^{(\varrho)}\) sind also alle Determinanten \((r+1)\)\textsuperscript{ten} Grades Null, und daher sind die Formen \(U_1, \ldots U_{r+1}\) nicht unabhängig. Ich werde aber beweisen, dass sich stets \(r\) unabhängige Formen \(U_1, \ldots U_r\) so bestimmen lassen, dass in der Determinante\FA{q-F10-8-17}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1 & a_1^{(1)} & \ldots & a_1^{(r)} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n & a_n^{(1)} & \ldots & a_n^{(r)} \\ -a_1 & \ldots & -a_n & 0 & 0 & \ldots & 0 \\ -a_1^{(1)} & \ldots & -a_n^{(1)} & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -a_1^{(r)} & \ldots & -a_n^{(r)} & 0 & 0 & \ldots & 0 \end{vmatrix} \tag{17.}\] \NFolio{F10}{252}alle partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades verschwinden. Daraus folgt aber auf die nämliche Weise wie oben, dass die Formen \(U\), \(U_1\ldots U_r\) nicht unabhängig sind, also, da \(U_1\ldots U_r\) unabhängig sind, dass zwischen ihnen eine Relation von der Form\FA{q-F10-8-18}
\[U = c_1U_1+\cdots+c_rU_r \tag{18.}\]
besteht. Ich werde nun zweitens beweisen, dass in dieser Relation \(c_1, \ldots c_r\) beliebig \emph{gegebene} Werthe haben können, mit zwei Einschränkungen, die dadurch bedingt sind, dass \(U\) eine gegebene Form ist, und dass \(U_1\ldots U_r\) unabhängig sein sollen. Wenn nämlich die Coefficienten von \(U\) nicht alle Null sind, so dürfen \(c_1, \ldots c_r\) nicht alle gleich Null angenommen werden; wenn aber \(U\) identisch verschwindet, so müssen \(c_1, \ldots c_r\) alle Null sein, und die Relation \Go{de-q-F10-8-18}{(18.)} muss sich auf \(U=0\) reduciren.

Da in der Determinante \Go{de-q-F10-7-16}{(16.)} \(m\) der höchste Grad nicht verschwindender Unterdeterminanten ist, so haben die Gleichungen
\[\left\{\begin{aligned} &a_{\alpha1}u_1+\cdots+a_{\alpha n}u_n+a_\alpha u=0, \qquad (\alpha=1,\ldots n)\\ &a_1u_1+\cdots+a_nu_n=0 \end{aligned}\right. \tag{\(\beta\).}\]
\(n+1-m\) unabhängige Lösungen. In denselben sind auch die Werthe der ersten \(n\) Unbekannten unabhängig, es müssten denn \(a_1, \ldots a_n\) alle verschwinden (\Go{de-F10-s3}{§. 3}.). In diesem Falle ergeben sich aus den Gleichungen (\(\beta\).) \(n-m\) verschiedene Werthe für \(u_1, \ldots u_n\).

Damit nun auch in der schiefen Determinante
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1 & a_1^{(1)}\\ \dots & \dots & \dots & \dots & \dots\\ a_{n1} & \ldots & a_{nn} & a_n & a_n^{(1)}\\ -a_1 & \ldots & -a_n & 0 & 0\\ -a_1^{(1)} & \ldots & -a_n^{(1)} & 0 & 0 \end{vmatrix}, \tag{\(\gamma\).}\]
welche eine Zeile und Colonne mehr enthält als \Go{de-q-F10-7-16}{(16.)}, alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden, ist nach den Erörterungen am Ende des \Go{de-F10-s5}{§. 5} nothwendig und hinreichend, dass die Gleichung
\[a_1^{(1)}u_1+\cdots+a_n^{(1)}u_n = 0\]
durch alle Lösungen der Gleichungen (\(\beta\).) befriedigt wird. Die Coefficienten
\[a_1^{(1)}, \ldots a_n^{(1)} \tag{\(\delta\).}\]
müssen also allen Gleichungen genügen, welche
\[A_1u_1+\cdots+A_nu_n = 0 \tag{\(\varepsilon\).}\] \NFolio{F10}{253}darstellt, wenn für \(A_1, \ldots A_n\) der Reihe nach alle Werthe gesetzt werden, die sich aus den Gleichungen (\(\beta\).) für die \(n\) ersten Unbekannten ergeben. Die Anzahl dieser Gleichungen ist höchstens \(n+1-m\), die Anzahl ihrer Lösungen also mindestens \(n-(n+1-m)=m-1\). Unter denselben befindet sich zufolge der letzten Gleichung (\(\beta\).) auch \(a_1, \ldots a_n\). Hat nun die Relation \Go{de-q-F10-8-18}{(18.)} die Gestalt \(U=0\), so nehme man für (\(\delta\).) eine beliebige Lösung der Gleichungen (\(\varepsilon\).). Hat dagegen jene Relation die Gestalt \(U=c_1U_1\), wo \(c_1\) von Null verschieden ist, so muss man
\[a_1^{(1)}=\frac{a_1}{c_1}, \ldots a_n^{(1)}=\frac{a_n}{c_1}\]
setzen. Hat die Relation \Go{de-q-F10-8-18}{(18.)} aber keine dieser beiden Gestalten, so nehme man für (\(\delta\).) eine von \(a_1, \ldots a_n\) unabhängige Lösung. Dann ist in der Determinante (\(\gamma\).) \(m\) der höchste Grad nicht verschwindender Unterdeterminanten.

Es seien nun bereits \(k\) unabhängige Formen \(U_1, \ldots U_k\) so bestimmt, dass in der Determinante (\(\alpha\).) alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden. Wenn ferner die Relation \Go{de-q-F10-8-18}{(18.)} die Gestalt \(U=c_1U_1+\cdots+c_kU_k\) hat, wo \(c_1, \ldots c_k\) auch alle oder zum Theil Null sein können, so sei ihr bereits Genüge geschehen. Hat sie aber nicht diese Gestalt, so seien \(U_1, \ldots U_k\) auch von \(U\) unabhängig.

Alsdann haben die Gleichungen
\[\left\{\begin{aligned} &a_{\alpha1}u_1+\cdots+a_{\alpha n}u_n+a_\alpha u+a_\alpha^{(1)}u_{n+1}+\cdots+a_\alpha^{(k)}u_{n+k}=0, \qquad (\alpha=1,\ldots n)\\ &a_1u_1+\cdots+a_nu_n=0,\\ &a_1^{(\varkappa)}u_1+\cdots+a_n^{(\varkappa)}u_n=0 \qquad (\varkappa=1,\ldots k) \end{aligned}\right. \tag{\(\zeta\).}\]
\(n+1+k-m\) verschiedene Lösungen. Damit dann auch in der Determinante
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1 & a_1^{(1)} & \ldots & a_1^{(k)} & a_1^{(k+1)}\\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots\\ a_{n1} & \ldots & a_{nn} & a_n & a_n^{(1)} & \ldots & a_n^{(k)} & a_n^{(k+1)}\\ -a_1 & \ldots & -a_n & 0 & 0 & \ldots & 0 & 0\\ -a_1^{(1)} & \ldots & -a_n^{(1)} & 0 & 0 & \ldots & 0 & 0\\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots\\ -a_1^{(k)} & \ldots & -a_n^{(k)} & 0 & 0 & \ldots & 0 & 0\\ -a_1^{(k+1)} & \ldots & -a_n^{(k+1)} & 0 & 0 & \ldots & 0 & 0 \end{vmatrix}\]
alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden, ist nothwendig \NFolio{F10}{254}und hinreichend, dass alle Lösungen der Gleichungen (\(\zeta\).) auch die Gleichung
\[a_1^{(k+1)}u_1+\cdots+a_n^{(k+1)}u_n = 0\]
befriedigen. Es muss also
\[a_1^{(k+1)}, \ldots a_n^{(k+1)} \tag{\(\eta\).}\]
allen Gleichungen genügen, die man aus
\[A_1u_1+\cdots+A_nu_n = 0 \tag{\(\vartheta\).}\]
erhält, indem man für \(A_1, \ldots A_n\) der Reihe nach alle Werthe setzt, die sich für die ersten \(n\) Unbekannten aus den Gleichungen (\(\zeta\).) ergeben. Die Anzahl der Gleichungen (\(\vartheta\).) beträgt höchstens \(n+1+k-m\); sie haben daher wenigstens \(n-(n+1+k-m)=m-k-1\) verschiedene Lösungen. Zufolge der letzten \(k+1\) Gleichungen (\(\zeta\).) befinden sich darunter
\[a_1, \ldots a_n, \tag{\(\iota\).}\]
\[a_1^{(\varkappa)}, \ldots a_n^{(\varkappa)} \qquad (\varkappa=1,\ldots k). \tag{\(\varkappa\).}\]
Wenn die Relation \Go{de-q-F10-8-18}{(18.)} die Gestalt \(U=c_1U_1+\cdots+c_kU_k\) hat, so sind von diesen \(k+1\) Lösungen nur die \(k\) letzten unabhängig. Die Gleichungen (\(\vartheta\).) haben dann noch \(m-2k-1\) von diesen verschiedene Lösungen, also mindestens eine, so lange \(k<r\) ist. Irgend eine dieser \(m-2k-1\) Lösungen nehme man für (\(\eta\).).

Wenn die Relation \Go{de-q-F10-8-18}{(18.)} aber die Gestalt \(U=c_1U_1+\cdots+c_kU_k+c_{k+1}U_{k+1}\) hat, wo \(c_{k+1}\) von Null verschieden ist, so ist nach den getroffenen Festsetzungen die Lösung (\(\iota\).) von den \(k\) Lösungen (\(\varkappa\).) unabhängig. Daher ist auch die Lösung
\[a_1^{(k+1)}=\frac{a_1-c_1a_1^{(1)}-\cdots-c_ka_1^{(k)}}{c_{k+1}}, \ldots a_n^{(k+1)}=\frac{a_n-c_1a_n^{(1)}-\cdots-c_ka_n^{(k)}}{c_{k+1}}\]
von den \(k\) Lösungen (\(\varkappa\).) unabhängig, und muss für (\(\eta\).) genommen werden, damit der Relation \Go{de-q-F10-8-18}{(18.)} genügt wird. Dieser Fall tritt, wenn nicht schon vorher, spätestens für \(k=r-1\) ein.

Ist aber \(k<r-1\), so ist noch der dritte Fall möglich, dass die Relation \Go{de-q-F10-8-18}{(18.)} keine der beiden erwähnten Gestalten hat. Dann sind nach der Annahme die \(k+1\) Lösungen (\(\iota\).) und (\(\varkappa\).) unabhängig, und die Gleichungen (\(\vartheta\).) haben noch \(m-2k-2(>0)\) von diesen verschiedene Lösungen, von denen man irgend eine für (\(\eta\).) nehmen kann.

Da man also immer, so lange \(k<r\) ist, noch eine neue von \(U_1, \ldots U_k\) unabhängige Form \(U_{k+1}\) finden kann, welche den gestellten Bedingungen \NFolio{F10}{255}Genüge leistet, so ist damit bewiesen, dass sich \(r\) unabhängige lineare Formen \(U_1, \ldots U_r\) so bestimmen lassen, dass in der Determinante \Go{de-q-F10-8-17}{(17.)} \(m\) der höchste Grad nicht verschwindender Unterdeterminanten ist, und dass zwischen ihnen und der Form \(U\) eine vorgeschriebene Relation \Go{de-q-F10-8-18}{(18.)} besteht.

\Head{\SecMark{F10-s9}{§ 9. Die reducirte Form der Formenpaare gerader Classe}§. 9. Die reducirte Form der Formenpaare gerader Classe.}
Da die Formen \(U_1, \ldots U_r\) unabhängig sind, so sind die partialen Determinanten \(r\)\textsuperscript{ten} Grades ihrer Coefficienten nicht alle Null. Sei etwa
\[R = \sum\pm a_1^{(1)}\ldots a_r^{(r)}\]
von Null verschieden. Dann ist auch die partiale Determinante \(2r\)\textsuperscript{ten} Grades
\[\begin{vmatrix} a_{11} & \ldots & a_{1r} & a_1^{(1)} & \ldots & a_1^{(r)}\\ \dots & \dots & \dots & \dots & \dots & \dots\\ a_{r1} & \ldots & a_{rr} & a_r^{(1)} & \ldots & a_r^{(r)}\\ -a_1^{(1)} & \ldots & -a_r^{(1)} & 0 & \ldots & 0\\ \dots & \dots & \dots & \dots & \dots & \dots\\ -a_1^{(r)} & \ldots & -a_r^{(r)} & 0 & \ldots & 0 \end{vmatrix} = R^2\]
der Determinante \Go{de-q-F10-8-17}{(17.)} von Null verschieden. Dagegen verschwinden in der Determinante
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1^{(1)} & \ldots & a_1^{(r)}\\ \dots & \dots & \dots & \dots & \dots & \dots\\ a_{n1} & \ldots & a_{nn} & a_n^{(1)} & \ldots & a_n^{(r)}\\ -a_1^{(1)} & \ldots & -a_n^{(1)} & 0 & \ldots & 0\\ \dots & \dots & \dots & \dots & \dots & \dots\\ -a_1^{(r)} & \ldots & -a_n^{(r)} & 0 & \ldots & 0 \end{vmatrix},\]
welche eine Unterdeterminante von \Go{de-q-F10-8-17}{(17.)} ist, alle partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades. Unter den Gleichungen
\[a_{\alpha1}u_1+\cdots+a_{\alpha n}u_n+a_\alpha^{(1)}u_{n+1}+\cdots+a_\alpha^{(r)}u_{n+r} = 0, \qquad (\alpha=1,\ldots n) \tag{\(\alpha\).}\]
\[a_1^{(\varrho)}u_1+\cdots+a_n^{(\varrho)}u_n = 0 \qquad (\varrho=1,\ldots r) \tag{\(\beta\).}\]
sind daher nur \(2r\), die \(r\) ersten und die \(r\) letzten, unter einander unabhängig. Um sie aufzulösen, kann man für \(u_1, \ldots u_n\) irgend eine Lösung der Gleichungen (\(\beta\).) nehmen. Denn da \(R\) von Null verschieden ist, kann man immer aus den \(r\) ersten Gleichungen (\(\alpha\).) dazu passende Werthe von \(u_{n+1}, \ldots u_{n+r}\) finden. Sind nun
\[\begin{array}{cccccc} A_1, & \ldots & A_n, & A_{n+1}, & \ldots & A_{n+r}\\ B_1, & \ldots & B_n, & B_{n+1}, & \ldots & B_{n+r} \end{array}\] \NFolio{F10}{256}irgend zwei Lösungen der Gleichungen (\(\alpha\).) und (\(\beta\).), sind also
\[A_1, \ldots A_n \quad \text{und} \quad B_1, \ldots B_n\]
irgend zwei Lösungen der Gleichungen (\(\beta\).), so ist
\[\begin{aligned} &a_{\alpha 1} B_1 + \cdots + a_{\alpha n} B_n + a_\alpha^{(1)} B_{n+1} + \cdots + a_\alpha^{(r)} B_{n+r} = 0, \qquad (\alpha = 1, \ldots n) \\ &a_1^{(\varrho)} A_1 + \cdots + a_n^{(\varrho)} A_n = 0 \qquad (\varrho = 1, \ldots r). \end{aligned}\]
Multiplicirt man daher die \(n\) ersten Gleichungen der Reihe nach mit \(A_1, \ldots A_n\) und addirt sie, so erhält man in Folge der \(r\) letzten Gleichungen
\[\sum\limits_{\alpha,\beta}{}_1^n a_{\alpha\beta} A_\alpha B_\beta = 0.\]
Es verschwindet also die bilineare Form \(W\), wenn man für die Variablen irgend zwei Lösungen der Gleichungen \(U_1 = 0, \ldots U_r = 0\) setzt.

Es lässt sich leicht zeigen, dass diese Gleichungen die kleinste Anzahl congruenter linearer Relationen bilden, die zwischen den Variablen der bilinearen Form \(W\) bestehen müssen, damit sie verschwindet. Denn sei \(W = \sum a_{\alpha\beta} u_\alpha v_\beta\) eine bilineare Form, die nicht alternirend zu sein braucht, und über deren Determinante vorläufig nichts vorausgesetzt wird. Seien ferner
\[U_\varrho = a_1^{(\varrho)} u_1 + \cdots + a_n^{(\varrho)} u_n \qquad (\varrho = 1, \ldots r)\]
\(r\) unabhängige lineare Formen, wo \(r\) zunächst eine unbestimmte Zahl ist. Wir nehmen an, dass \(W = 0\) ist, wenn für die Variablen irgend zwei Lösungen der Gleichungen \(U_1 = 0, \ldots U_r = 0\) gesetzt werden.

Ist dann \(B_1, \ldots B_n\) irgend eine Lösung dieser Gleichungen, ist also
\[a_1^{(\varrho)} B_1 + \cdots + a_n^{(\varrho)} B_n = 0, \qquad (\varrho = 1, \ldots r) \tag{\(\gamma\).}\]
so ist
\[\sum\limits_{\alpha} (\sum\limits_{\beta} a_{\alpha\beta} B_\beta) u_\alpha\]
eine lineare Form, welche verschwindet, wenn die Formen \(U_1, \ldots U_r\) sämmtlich Null sind. Daher müssen sich \(r\) Multiplicatoren \(B_{n+1}, \ldots B_{n+r}\) so bestimmen lassen, dass
\[\sum\limits_{\alpha} (\sum\limits_{\beta} a_{\alpha\beta} B_\beta) u_\alpha = -B_{n+1} U_1 - \cdots - B_{n+r} U_r\]
ist. Die Werthe der Multiplicatoren bestimmen sich aus \(r\) der \(n\) Gleichungen
\[\sum\limits_{\beta} a_{\alpha\beta} B_\beta + a_\alpha^{(1)} B_{n+1} + \cdots + a_\alpha^{(r)} B_{n+r} = 0, \qquad (\alpha = 1, \ldots n) \tag{\(\delta\).}\]
welche so auszuwählen sind, dass in ihnen die Determinante \(r\)\textsuperscript{ten} Grades \NFolio{F10}{257}der Coefficienten \(a_\alpha^{(\varrho)}\) nicht verschwindet. Die so bestimmten Werthe genügen dann auch den übrigen \(n-r\) Gleichungen (\(\delta\).). Die Gleichungen (\(\gamma\).) und (\(\delta\).) sind zusammen \(n+r\) Gleichungen zwischen den Grössen \(B_1,\penalty300  \ldots B_n,\penalty300  B_{n+1},\penalty300  \ldots B_{n+r}\), und alle Werthe der Unbekannten, welche \(2r\) dieser Gleichungen (nämlich die \(r\) Gleichungen (\(\gamma\).) und passende \(r\) der Gleichungen (\(\delta\).)) befriedigen, genügen auch den übrigen \(n-r\). Daher müssen in der aus den Coefficienten dieser Gleichungen gebildeten Determinante
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1^{(1)} & \ldots & a_1^{(r)} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n^{(1)} & \ldots & a_n^{(r)} \\ -a_1^{(1)} & \ldots & -a_n^{(1)} & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ -a_1^{(r)} & \ldots & -a_n^{(r)} & 0 & \ldots & 0 \end{vmatrix}\]
alle partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades verschwinden. Wenn daher in der Determinante \(\sum \pm a_{11} \ldots a_{nn}\), welche eine partiale Determinante jener Determinante ist, \(m\) der höchste Grad nicht verschwindender Unterdeterminanten ist, so ist es nicht möglich, weniger als \(\frac{m}{2}\) oder \(\frac{m+1}{2}\) congruente lineare Relationen zwischen den Variablen \(u_1, \ldots u_n\) und \(v_1, \ldots v_n\) so zu bestimmen, dass die bilineare Form \(W\) verschwindet.

Nach dieser Abschweifung kehren wir zu unseren ursprünglichen Annahmen zurück. Seien \(U'_{r+1}, \ldots U'_n\) irgend \(n-r\) lineare Formen von \(u_1, \ldots u_n\), welche zusammen mit \(U_1, \ldots U_r\) \(n\) unabhängige Formen bilden. Die nämlichen Formen mit den Variablen \(v_1, \ldots v_n\) mögen mit \(V_1,\penalty300  \ldots V_r,\penalty300  V'_{r+1},\penalty300  \ldots V'_n\) bezeichnet werden. Führt man diese Grössen als neue Variable in \(W\) ein, und bezeichnet in der transformirten Form den Factor von \(U_\varrho\) mit \(V_{r+\varrho}\) und den von \(V_\varrho\) mit \(-U_{r+\varrho}\), so wird
\[W = \sum\limits_{\varrho}{}_1^r U_\varrho V_{r+\varrho} - U_{r+\varrho} V_\varrho + W_1,\]
wo \(W_1\) eine bilineare Form von \(U'_{r+1},\penalty300  \ldots U'_n; V'_{r+1},\penalty300  \ldots V'_n\) ist, die identisch verschwindet. Denn sie wird, ebenso wie \(W\), gleich Null, wenn die \(2r\) Grössen \(U_\varrho\) und \(V_\varrho\) verschwinden, also ohne dass zwischen ihren Variablen eine Relation besteht.

Da die auf \(W\) angewendete Substitution eine congruente war, so bleibt \(W\) eine alternirende Form. In einer solchen unterscheiden sich aber \NFolio{F10}{258}die Factoren von \(U_\varrho\) und \(-V_\varrho\) nur durch die Bezeichnung der Variablen, d. h. die Coefficienten der linearen Function \(V_{r+\varrho}\) der Variablen \(U_1,\penalty300  \ldots U_r,\penalty300  U'_{r+1},\penalty300  \ldots U'_n\)\Sic{f104} stimmen mit den Coefficienten der linearen Function \(U_{r+\varrho}\) der Variablen \(V_1,\penalty300  \ldots V_r,\penalty300  V'_{r+1},\penalty300  \ldots V'_n\)\Sic{f105} der Reihe nach überein. Daher muss auch, wenn, durch die ursprünglichen Variablen ausgedrückt,
\[U_{r+\varrho} = a_1^{(r+\varrho)} u_1 + \cdots + a_n^{(r+\varrho)} u_n\]
ist,
\[V_{r+\varrho} = a_1^{(r+\varrho)} v_1 + \cdots + a_n^{(r+\varrho)} v_n\]
sein.

Die Gleichung\FA{q-F10-9-18}
\[U = c_1 U_1 + \cdots + c_r U_r \tag{18.}\]
und die Gleichung\FA{q-F10-9-19}
\[W = \sum\limits_{\varrho}{}_1^r U_\varrho V_{r+\varrho} - U_{r+\varrho} V_\varrho \tag{19.}\]
enthalten eine eigenthümliche Umgestaltung des gegebenen Formenpaares. Ehe wir aber weitere Folgerungen daraus ziehen, wollen wir kurz die Frage erledigen, ob die Formen \(U\) und \(W\) noch in einer anderen, als der hier gelehrten Weise auf die Formen \Go{de-q-F10-9-18}{(18.)} und \Go{de-q-F10-9-19}{(19.)} reducirt werden können.

Sei \(r\) eine vorläufig beliebige Zahl, und seien
\[U_\varrho = a_1^{(\varrho)} u_1 + \cdots + a_n^{(\varrho)} u_n \qquad (\varrho = 1, \ldots 2r)\]
\(2r\) lineare Formen, die zunächst nicht unabhängig zu sein brauchen. Ist ferner
\[V_\varrho = a_1^{(\varrho)} v_1 + \cdots + a_n^{(\varrho)} v_n,\]
so ist
\[\sum\limits_{\varrho}{}_1^r U_\varrho V_{r+\varrho} - U_{r+\varrho} V_\varrho = \sum\limits_{\alpha,\beta}{}_1^n a_{\alpha\beta} u_\alpha v_\beta\]
eine alternirende bilineare Form. Ausserdem betrachten wir die lineare Form
\[\sum\limits_{\varrho}{}_1^r c_\varrho U_\varrho = \sum\limits_{\alpha}{}_1^n a_\alpha u_\alpha,\]
wo \(c_1, \ldots c_r\) gegebene Constanten sind.

Die Coefficienten dieser beiden Formen sind durch die Gleichungen
\[\begin{aligned} a_{\alpha\beta} &= \sum\limits_{\varrho}{}_1^r a_\alpha^{(\varrho)} a_\beta^{(r+\varrho)} - a_\alpha^{(r+\varrho)} a_\beta^{(\varrho)}, \\ a_\alpha &= \sum\limits_{\varrho}{}_1^r c_\varrho a_\alpha^{(\varrho)} \end{aligned}\]
bestimmt. Durch zeilenweise Zusammensetzung der beiden Elementensysteme\NFolio{F10}{259}
\[\begin{array}{cccccc} a_1^{(1)} & \ldots & a_1^{(r)} & a_1^{(r+1)} & \ldots & a_1^{(2r)} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_n^{(1)} & \ldots & a_n^{(r)} & a_n^{(r+1)} & \ldots & a_n^{(2r)} \\ 0 & \ldots & 0 & c_1 & \ldots & c_r \\ 0 & \ldots & 0 & 1 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & 0 & 0 & \ldots & 1 \\ -1 & \ldots & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & -1 & 0 & \ldots & 0 \end{array} \qquad \begin{array}{cccccc} a_1^{(r+1)} & \ldots & a_1^{(2r)} & -a_1^{(1)} & \ldots & -a_1^{(r)} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_n^{(r+1)} & \ldots & a_n^{(2r)} & -a_n^{(1)} & \ldots & -a_n^{(r)} \\ c_1 & \ldots & c_r & 0 & \ldots & 0 \\ 1 & \ldots & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & 1 & 0 & \ldots & 0 \\ 0 & \ldots & 0 & 1 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & 0 & 0 & \ldots & 1 \end{array}\]
erhält man daher die Determinante\FA{q-F10-9-20}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1 & a_1^{(1)} & \ldots & a_1^{(r)} & a_1^{(r+1)} & \ldots & a_1^{(2r)} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n & a_n^{(1)} & \ldots & a_n^{(r)} & a_n^{(r+1)} & \ldots & a_n^{(2r)} \\ -a_1 & \ldots & -a_n & 0 & 0 & \ldots & 0 & c_1 & \ldots & c_r \\ -a_1^{(1)} & \ldots & -a_n^{(1)} & 0 & 0 & \ldots & 0 & 1 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -a_1^{(r)} & \ldots & -a_n^{(r)} & 0 & 0 & \ldots & 0 & 0 & \ldots & 1 \\ -a_1^{(r+1)} & \ldots & -a_n^{(r+1)} & -c_1 & -1 & \ldots & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -a_1^{(2r)} & \ldots & -a_n^{(2r)} & -c_r & 0 & \ldots & -1 & 0 & \ldots & 0 \end{vmatrix}. \tag{20.}\]

Da jedes der beiden Systeme, aus denen diese Determinante zusammengesetzt ist, nur \(2r\) Colonnen enthält, so müssen in derselben alle partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades verschwinden.

Dieser Satz lässt sich leicht umkehren. Wenn in der Determinante \Go{de-q-F10-9-20}{(20.)} alle partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades verschwinden, so gilt dies auch für das Elementensystem, das man aus \Go{de-q-F10-9-20}{(20.)} durch Unterdrückung der \((n+1)\)\textsuperscript{ten} Colonne erhält. Die aus den letzten \(2r\) Zeilen und Colonnen gebildete Determinante ist gleich 1, also nicht 0. Bestimmt man daher die Werthe der Unbekannten
\[v_1, \ldots v_n, -V_{r+1}, \ldots -V_{2r}, V_1, \ldots V_r\]
aus \(2r\) linearen Gleichungen, deren Coefficienten die Elemente der letzten \(2r\) Zeilen jenes Elementensystems sind, so genügen dieselben auch jeder Gleichung, deren Coefficienten die Elemente irgend einer Zeile desselben \NFolio{F10}{260}bilden. Aus den \(2r\) Gleichungen
\[a_1^{(\varrho)}v_1+\cdots+a_n^{(\varrho)}v_n = V_\varrho \qquad (\varrho=1, \ldots 2r)\]
folgen also die Gleichungen
\[\begin{aligned} a_1v_1+\cdots+a_nv_n &= c_1V_1+\cdots+c_rV_r, \\ a_{\alpha1}v_1+\cdots+a_{\alpha n}v_n &= a_\alpha^{(1)}V_{r+1}+\cdots+a_\alpha^{(r)}V_{2r}-a_\alpha^{(r+1)}V_1-\cdots-a_\alpha^{(2r)}V_r \qquad (\alpha=1, \ldots n). \end{aligned}\]

Multiplicirt man die letztere mit \(u_\alpha\) und summirt nach \(\alpha\), so erhält man, wenn man noch zur Abkürzung
\[a_1^{(\varrho)}u_1+\cdots+a_n^{(\varrho)}u_n = U_\varrho \qquad (\varrho=1, \ldots 2r)\]
setzt,\FA{q-F10-9-19b}
\[\underset{\alpha,\beta}{\sum\nolimits_1^n} a_{\alpha\beta}u_\alpha v_\beta = \underset{\varrho}{\sum\nolimits_1^r} U_\varrho V_{r+\varrho}-U_{r+\varrho}V_\varrho. \tag{19.}\]

Da die Determinante (11.\Sic{f106}) eine Unterdeterminante von \Go{de-q-F10-9-20}{(20.)} ist, so müssen auch in ihr alle partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades verschwinden. Daraus ergiebt sich leicht, dass auf dem oben angegebenen Wege alle Transformationen der Formen \(U\) und \(W\) in die Formen \Go{de-q-F10-9-18}{(18.)} und \Go{de-q-F10-9-19b}{(19.)} gefunden werden.

\Head{\SecMark{F10-s10}{§ 10. Allgemeinste Transformation zweier Formenpaare von gleicher Invariante p=2r in einander}§. 10.}
\Head{Allgemeinste Transformation zweier Formenpaare von gleicher Invariante \(p=2r\) in einander.}
Unter den im vorigen Paragraphen gemachten Voraussetzungen müssen in der Determinante \Go{de-q-F10-7-15}{(15.)}, die eine Unterdeterminante von \Go{de-q-F10-9-20}{(20.)} ist, alle partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades verschwinden, weil sie durch Zusammensetzung der beiden Elementensysteme
\[\begin{array}{cccccc} a_1^{(1)} & \ldots & a_1^{(r)} & a_1^{(r+1)} & \ldots & a_1^{(2r)} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_n^{(1)} & \ldots & a_n^{(r)} & a_n^{(r+1)} & \ldots & a_n^{(2r)} \end{array} \qquad \begin{array}{cccccc} a_1^{(r+1)} & \ldots & a_1^{(2r)} & -a_1^{(1)} & \ldots & -a_1^{(r)} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_n^{(r+1)} & \ldots & a_n^{(2r)} & -a_n^{(1)} & \ldots & -a_n^{(r)} \end{array}\]
entsteht. Wenn in diesen Systemen die Determinanten \(2r\)\textsuperscript{ten} Grades sämmtlich Null wären, wenn also die \(2r\) Formen \(U_1, \ldots U_{2r}\) nicht unabhängig wären, so würden auch in \Go{de-q-F10-7-15}{(15.)} alle partialen Determinanten \(2r\)\textsuperscript{ten} Grades verschwinden. Ist also \(2r\) gleich dem höchsten Grade \(m\) der in \Go{de-q-F10-7-15}{(15.)} nicht verschwindenden Unterdeterminanten, so müssen jene \(2r\) Formen unabhängig sein. Folglich ist die rechte Seite der Gleichung \Go{de-q-F10-9-19b}{(19.)} eine alternirende bilineare Form der \(2\ldotp 2r\) \emph{unabhängigen} Variablen \(U_1, \ldots U_{2r}\); \(V_1, \ldots V_{2r}\), \NFolio{F10}{261}während die rechte Seite von \Go{de-q-F10-9-18}{(18.)} eine lineare Form von \(U_1, \ldots U_r\) ist. Diese Formen sollen die \emph{reducirten Formen} von \(U\) und \(W\) genannt werden.

Bei dieser Reduction ist weiter keine Annahme über das gegebene Formenpaar gemacht worden, als dass seine Invariante \(p\) den Werth \(m=2r\) habe. Ist also ein zweites Formenpaar derselben Invariante gegeben, so lässt es sich auf die Gestalt
\[\begin{aligned} \sum a'_{\alpha\beta}u'_\alpha v'_\beta &= \underset{\varrho}{\sum\nolimits_1^r} U'_\varrho V'_{r+\varrho}-U'_{r+\varrho}V'_\varrho, \\ \sum a'_\alpha u'_\alpha &= \underset{\varrho}{\sum\nolimits_1^r} c_\varrho U'_\varrho \end{aligned}\]
bringen, wo \(U'_1, \ldots U'_{2r}\) \(2r\) unabhängige lineare Formen von \(u'_1, \ldots u'_n\), und \(V'_1, \ldots V'_{2r}\) die nämlichen Formen von \(v'_1, \ldots v'_n\) sind, und wo man für \(c_1, \ldots c_r\) dieselben Grössen nehmen kann, wie in \Go{de-q-F10-9-18}{(18.)}\Fn{Sollten \(a_1, \ldots a_n\) alle Null sein, so wäre dies nur möglich, wenn auch \(a'_1, \ldots a'_n\) alle verschwinden.}.

Setzt man daher
\[U_\varrho=U'_\varrho \quad \text{und} \quad V_\varrho=V'_\varrho \qquad (\varrho=1, \ldots 2r),\]
so wird das erste Formenpaar mit dem zweiten identisch. Da \(U_1, \ldots U_{2r}\) (und ebenso \(U'_1, \ldots U'_{2r}\)) unabhängig sind, so kann man zu diesen \(2r\) linearen Formen noch \(n-2r\) andere \(U_{2r+1}, \ldots U_n\) (\(U'_{2r+1}, \ldots U'_n\)) hinzufügen, die mit ihnen zusammen \(n\) unabhängige Formen von \(u_1, \ldots u_n\) (\(u'_1, \ldots u'_n\)) bilden. Löst man dann die Gleichungen
\[U_\alpha = U'_\alpha \qquad (\alpha=1, \ldots n)\]
nach \(u_1, \ldots u_n\) oder \(u'_1, \ldots u'_n\) auf, so erhält man eine Substitution, welche mit der congruenten die beiden gegebenen Formenpaare in einander überführt. Folglich ist für zwei Formenpaare die Uebereinstimmung der Invariante \(p=2r\) die hinreichende Aequivalenzbedingung\Fn{Dazu kommt noch selbstverständlich die Bedingung, dass zugleich mit \(a_1, \ldots a_n\) auch \(a'_1, \ldots a'_n\) alle verschwinden.}.

Es ist leicht zu beweisen, dass auf diesem Wege alle (congruenten) Transformationen der beiden Formenpaare in einander gefunden werden. Denn sei \Go{de-q-F10-7-5}{(5.)} irgend eine Substitution, vermöge deren
\[\sum a_{\alpha\beta}u_\alpha v_\beta=\sum a'_{\alpha\beta}u'_\alpha v'_\beta \quad \text{und} \quad \sum a_\alpha u_\alpha=\sum a'_\alpha u'_\alpha\] \NFolio{F10}{262}wird. Dann lassen sich, wenn \(c_1, \ldots c_r\) gegebene Constanten sind, \(2r\) unabhängige lineare Formen \(U'_\varrho\) von \(u'_1, \ldots u'_n\) so bestimmen, dass
\[\sum a'_{\alpha\beta}u'_\alpha v'_\beta=\sum U'_\varrho V'_{r+\varrho}-U'_{r+\varrho}V'_\varrho \quad \text{und} \quad \sum a'_\alpha u'_\alpha=\sum c_\varrho U'_\varrho\]
ist, wo \(V'_\varrho\) dieselbe Function von \(v'_1, \ldots v'_n\) ist, wie \(U'_\varrho\) von \(u'_1, \ldots u'_n\). Wenn nun \(U'_\varrho\) und \(V'_\varrho\) durch die inverse Substitution \Go{de-q-F10-2-5s}{(5*.)} in \(U_\varrho\) und \(V_\varrho\) übergehen, so verwandeln sich diese Gleichungen durch dieselbe in
\[\sum a_{\alpha\beta}u_\alpha v_\beta=\sum U_\varrho V_{r+\varrho}-U_{r+\varrho}V_\varrho \quad \text{und} \quad \sum a_\alpha u_\alpha=\sum c_\varrho U_\varrho.\]
Nach \Go{de-F10-s9}{§. 9} sind daher die Functionen \(U_\varrho\) und \(V_\varrho\) unter denen enthalten, welche durch das in \Go{de-F10-s8}{§. 8} und §. \Go{de-F10-s9}{9} angegebene Verfahren gefunden werden. Zu den aus \Go{de-q-F10-7-5}{(5.)} folgenden \(2r\) Gleichungen \(U_\varrho=U'_\varrho\) kann man stets noch \(n-2r\) hinzufügen, welche zusammen mit jenen \(2r\) die Gleichungen \Go{de-q-F10-7-5}{(5.)} vollständig ersetzen. Bringt man also von zwei gegebenen Formenpaaren das eine in einer bestimmten und das andere in der allgemeinsten Weise auf die reducirte Form, so enthalten die Gleichungen
\[U_\varrho = U'_\varrho \qquad (\varrho=1, \ldots 2r)\]
die allgemeinste (congruente) Transformation der beiden Formenpaare in einander. Jede Transformation kann folglich auf eine solche Gestalt gebracht werden, dass sie nur \(p(=2r)\) nothwendige, dagegen \(n-p\) überflüssige Gleichungen enthält, welche fortgelassen werden können, ohne dass die Substitution aufhört, das eine Formenpaar in das andere überzuführen.

\Head{\SecMark{F10-s11}{§ 11. Die Aequivalenz der Formenpaare von ungerader Invariante p=2r+1}§. 11.}
\Head{Die Aequivalenz der Formenpaare von ungerader Invariante \(p=2r+1\).}
Der Fall, dass die Invariante \(p\) des gegebenen Formenpaars eine ungerade Zahl \(m+1=2r+1\) ist, dass also in der Determinante \Go{de-q-F10-7-15}{(15.)} \(m\), in \Go{de-q-F10-7-16}{(16.)} aber \(m+2\) der höchste Grad nicht verschwindender Unterdeterminanten ist, lässt sich leicht auf den eben behandelten zurückführen. In diesem Falle gehört die lineare Form \(U\) zu der zweiten der in \Go{de-F10-s7}{§. 7} näher charakterisirten Gruppen, lässt sich aber leicht durch Subtraction einer anderen linearen Form
\[U_0 = a_1^{(0)}u_1+\cdots+a_n^{(0)}u_n\]
in eine Form der ersten Gruppe verwandeln.

Man kann z. B. \(U_0=U\) nehmen. Die allgemeinste derartige Form erhält man aber, indem man \(U_0-U\) gleich einer homogenen linearen Function der Ableitungen von \(W\) mit willkürlichen Coefficienten setzt. Da dann \NFolio{F10}{263}die Invariante des Formenpaares \(U-U_0\), \(W\) gleich \(2r\) ist, so kann man die linearen Formen
\[\begin{aligned} U_\varrho &= a_1^{(\varrho)}u_1+\cdots+a_n^{(\varrho)}u_n, \\ V_\varrho &= a_1^{(\varrho)}v_1+\cdots+a_n^{(\varrho)}v_n, \end{aligned} \qquad (\varrho = 1, \ldots 2r)\]
so bestimmen, dass\FA{q-F10-11-18s}
\[U = U_0+\sum\limits_{\varrho}{}_1^r c_\varrho U_\varrho, \tag{18*.}\]
\[\FA{q-F10-11-19s}\mathopen{}W = \sum\limits_{\varrho}{}_1^r U_\varrho V_{r+\varrho}-U_{r+\varrho}V_\varrho \tag{19*.}\]
wird, wo \(c_1, \ldots c_r\) beliebig gegebene Constanten sind, die im Falle \(U_0 = U\) alle gleich Null sein müssen, sonst aber nicht alle verschwinden dürfen. Wenn umgekehrt die Formen \(U\) und \(W\) in irgend einer Weise auf die Gestalt \Go{de-q-F10-11-18s}{(18*.)} und \Go{de-q-F10-11-19s}{(19*.)} gebracht sind, so ist die Invariante des Formenpaars \(U-U_0\), \(W\) gleich \(2r\), und daher wird \(U_0\) in der oben angegebenen Weise gefunden, und dann liefert das in \Go{de-F10-s8}{§. 8} und §. \Go{de-F10-s9}{9} angegebene Verfahren die Formen \(U_1, \ldots U_{2r}\). Der hier eingeschlagene Weg führt also zu der allgemeinsten Reduction des gegebenen Formenpaars auf die Formen \Go{de-q-F10-11-18s}{(18*.)} und \Go{de-q-F10-11-19s}{(19*.)}.

Aus diesen Gleichungen folgt aber, dass
\[\begin{aligned} a_{\alpha\beta} &= \sum\limits_{\varrho}{}_1^r a_\alpha^{(\varrho)}a_\beta^{(r+\varrho)}-a_\alpha^{(r+\varrho)}a_\beta^{(\varrho)}, \\ a_\alpha &= c_0+\sum\limits_{\varrho}{}_1^r c_\varrho a_\alpha^{(\varrho)} \end{aligned}\text{\Sic{f107}}\]
ist. Daher entsteht die Determinante \Go{de-q-F10-7-16}{(16.)} durch Zusammensetzung der beiden Elementensysteme
\[\begin{array}{cccccccc} 0 & a_1^{(0)} & a_1^{(1)} & \ldots & a_1^{(r)} & a_1^{(r+1)} & \ldots & a_1^{(2r)} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & a_n^{(0)} & a_n^{(1)} & \ldots & a_n^{(r)} & a_n^{(r+1)} & \ldots & a_n^{(2r)} \\ 1 & 0 & 0 & \ldots & 0 & c_1 & \ldots & c_r \end{array} \qquad \begin{array}{cccccccc} -a_1^{(0)} & 0 & a_1^{(r+1)} & \ldots & a_1^{(2r)} & -a_1^{(1)} & \ldots & -a_1^{(r)} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -a_n^{(0)} & 0 & a_n^{(r+1)} & \ldots & a_n^{(2r)} & -a_n^{(1)} & \ldots & -a_n^{(r)} \\ 0 & 1 & c_1 & \ldots & c_r & 0 & \ldots & 0. \end{array}\]
Da nun in der Determinante \Go{de-q-F10-7-16}{(16.)} der höchste Grad nicht verschwindender Unterdeterminanten \(2r+2\) ist, so können in diesen Systemen nicht alle Determinanten \((2r+2)\)\textsuperscript{ten} Grades verschwinden, und daher sind in dem Elementensystem
\[\begin{array}{ccccccc} a_\alpha^{(0)} & a_\alpha^{(1)} & \ldots & a_\alpha^{(r)} & a_\alpha^{(r+1)} & \ldots & a_\alpha^{(2r)} \end{array} \qquad (\alpha = 1, \ldots n)\]
nicht alle Determinanten \((2r+1)\)\textsuperscript{ten} Grades Null. Folglich sind die \(2r+1\) linearen Formen \(U_0,\penalty300  U_1,\penalty300  \ldots U_{2r}\) unabhängig, und die rechten Seiten der \NFolio{F10}{264}Gleichungen sind eine lineare und eine alternirende bilineare Form der \(2r+1\) \emph{unabhängigen} Variablen \(U_0,\penalty300  U_1,\penalty300  \ldots U_{2r}\). Dieselben sollen die \emph{reducirten Formen} von \(U\) und \(W\) genannt werden.

Nunmehr lassen sich die im vorigen Paragraphen für die Formenpaare gerader Invariante abgeleiteten Sätze ohne Weiteres auf die ungerader Invariante übertragen. Für zwei gegebene Formenpaare ist die Uebereinstimmung der Invariante \(p\) die hinreichende Aequivalenzbedingung. Die allgemeinste Transformation zweier Formenpaare \(p\)\textsuperscript{ter} Klasse in einander wird gefunden, indem man das eine in einer bestimmten, das andere in der allgemeinsten Weise auf die reducirte Form bringt, und dann die \(p\) Variablen der einen reducirten Form denen der andern der Reihe nach gleich setzt. Jede Substitution kann auf eine solche Gestalt gebracht werden, dass sie nur \(p\) nothwendige, dagegen \(n-p\) überflüssige Gleichungen enthält.

\Head{\SecMark{F10-s12}{§ 12. Ueber die Transformation einer bilinearen Form in eine andere mit weniger Variablen}§. 12.}
\Head{Ueber die Transformation einer bilinearen Form in eine andere mit weniger Variablen.}
Die Ableitungen der bilinearen Form
\[W = \sum\limits_{\alpha,\beta}{}_1^n a_{\alpha\beta}u_\alpha v_\beta\]
(die nicht alternirend zu sein braucht) mögen mit
\[U_\alpha = \frac{\partial W}{\partial u_\alpha} = \sum\limits_{\beta} a_{\alpha\beta}v_\beta, \quad V_\beta = \frac{\partial W}{\partial v_\beta} = \sum\limits_{\alpha} a_{\alpha\beta}u_\alpha\]
bezeichnet werden. Geht sie durch die Substitutionen
\[u_\alpha = \sum\limits_{\varkappa}{}_1^n x_{\alpha\varkappa}u'_\varkappa, \quad v_\beta = \sum\limits_{\lambda}{}_1^n y_{\beta\lambda}v'_\lambda, \tag{\(\alpha\).}\]
deren Determinanten von Null verschieden sind, in
\[W' = \sum a'_{\varkappa\lambda}u'_\varkappa v'_\lambda\]
über, so ist
\[a'_{\varkappa\lambda} = \sum\limits_{\alpha,\beta} a_{\alpha\beta}x_{\alpha\varkappa}y_{\beta\lambda},\]
oder wenn
\[\sum\limits_{\beta} a_{\alpha\beta}y_{\beta\lambda} = U_{\alpha\lambda}, \quad \sum\limits_{\alpha} a_{\alpha\beta}x_{\alpha\varkappa} = V_{\beta\varkappa}\]
gesetzt wird,
\[a'_{\varkappa\lambda} = \sum\limits_{\alpha} x_{\alpha\varkappa}U_{\alpha\lambda} = \sum\limits_{\beta} y_{\beta\lambda}V_{\beta\varkappa}.\]

Die Form \(W'\) möge nur die Variablen \(u'_1, \ldots u'_m\); \(v'_1, \ldots v'_m\) enthalten. Bezeichnet also \(\nu\) eine Zahl von \(m+1\) bis \(n\), \(\varkappa\) und \(\lambda\) aber Zahlen \NFolio{F10}{265}von 1 bis \(n\), so muss
\[a'_{\varkappa\nu} = 0, \quad a'_{\nu\lambda} = 0\]
sein. Da aber die Determinante \(|x_{\alpha\varkappa}|\) der \(n\) linearen Gleichungen
\[a'_{\varkappa\nu} = \sum\limits_{\alpha} x_{\alpha\varkappa}U_{\alpha\nu} = 0 \qquad (\varkappa = 1, \ldots n)\]
von Null verschieden ist, so muss
\[U_{\alpha\nu} = \sum\limits_{\beta} a_{\alpha\beta}y_{\beta\nu} = 0\]
sein, es müssen also
\[y_{1\nu}, \ldots y_{n\nu} \qquad (\nu = m+1, \ldots n) \tag{\(\beta\).}\]
\(n-m\) Lösungen der Gleichungen
\[U_\alpha = \sum\limits_{\beta} a_{\alpha\beta}v_\beta = 0 \qquad (\alpha = 1, \ldots n) \tag{\(\gamma\).}\]
sein. Da die Determinante \(n\)\textsuperscript{ten} Grades \(|y_{\beta\lambda}|\) von Null verschieden ist, so können auch nicht alle partialen Determinanten \((n-m)\)\textsuperscript{ten} Grades des Systems \(y_{\beta\nu}\) verschwinden, und daher sind die \(n-m\) Lösungen (\(\beta\).) unabhängig. Ebenso sind
\[x_{1\nu}, \ldots x_{n\nu} \qquad (\nu = m+1, \ldots n) \tag{\(\delta\).}\]
\(n-m\) unabhängige Lösungen der Gleichungen
\[V_\beta = \sum\limits_{\alpha} a_{\alpha\beta}u_\alpha = 0 \qquad (\beta = 1, \ldots n). \tag{\(\varepsilon\).}\]
Damit aber die Gleichungen (\(\gamma\).) oder (\(\varepsilon\).) \(n-m\) verschiedene Lösungen haben, müssen in dem Elementensystem \(a_{\alpha\beta}\) alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden.

Wenn umgekehrt diese Bedingung erfüllt ist, so haben die Gleichungen (\(\gamma\).) \(n-m\) verschiedene Lösungen (\(\beta\).) und die Gleichungen (\(\varepsilon\).) \(n-m\) verschiedene Lösungen (\(\delta\).). Da die Lösungen (\(\beta\).) unabhängig sind, so kann man die Grössen
\[y_{1\mu}, \ldots y_{n\mu} \qquad (\mu = 1, \ldots m)\]
so bestimmen, dass die Determinante \(n\)\textsuperscript{ten} Grades \(|y_{\beta\lambda}|\) nicht Null ist. Desgleichen kann man die Grössen
\[x_{1\mu}, \ldots x_{n\mu} \qquad (\mu = 1, \ldots m)\]
so wählen, dass \(|x_{\alpha\varkappa}|\) nicht verschwindet. Dann verwandelt sich die Form \(W\) durch die Substitutionen (\(\alpha\).) in eine Form \(W'\), welche nur noch \(m\) Variablen jeder Reihe enthält, und wie oben bewiesen, ist dies die allgemeinste Weise, eine bilineare Form, in deren Coefficientensysteme alle \NFolio{F10}{266}partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden, in eine andere von \(m\) Variablenpaaren zu transformiren.

Wenn die Form \(W\) symmetrisch oder alternirend ist, so sind die Gleichungen (\(\gamma\).) mit den Gleichungen (\(\varepsilon\).) identisch. Daher kann man zunächst
\[y_{\alpha\nu} = x_{\alpha\nu} \qquad (\nu = m+1, \ldots n)\]
und dann auch
\[y_{\alpha\mu} = x_{\alpha\mu} \qquad (\mu = 1, \ldots m)\]
wählen, so dass die Substitutionen (\(\alpha\).) congruent werden. (Vgl. \emph{Darboux}, \emph{Liouv}. Journ., Ann. 1874, p. 359--365.)

\ShortRule
\NFolio{F10}{267}\Head{\SecMark{F10-h891}{Ueber die Integrabilitätsbedingungen für ein System linearer Differentialgleichungen erster Ordnung}Ueber die Integrabilitätsbedingungen für ein System linearer Differentialgleichungen erster Ordnung.}
\Head{\SecMark{F10-s13}{§ 13. Ueber adjungirte Systeme totaler und partieller Differentialgleichungen}§. 13.}
\Head{Ueber adjungirte Systeme totaler und partieller Differentialgleichungen.}
Sei\FA{q-F10-13-21}
\[a_1^{(\mu)}dx_1+\cdots+a_n^{(\mu)}dx_n = 0 \qquad (\mu=1,\ \ldots\ m) \tag{21.}\]
ein System von \(m(<n)\) unabhängigen linearen Differentialgleichungen erster Ordnung, deren Coefficienten \(a_\alpha^{(\mu)}\) gegebene Functionen von \(x_1,\ \ldots\ x_n\) sind. Die Differentialgleichungen heissen unabhängig, wenn keine unter ihnen aus den anderen linear zusammengesetzt werden kann, oder wenn die Determinanten \(m\)\textsuperscript{ten} Grades der Coefficienten nicht alle verschwinden. Multiplicirt man sie mit irgend welchen Functionen von \(x_1,\ \ldots\ x_n\) und addirt sie, so sagen wir von einer solchen linearen Verbindung\FA{q-F10-13-22}
\[a_1dx_1+\cdots+a_ndx_n = 0, \tag{22.}\]
sie gehöre ebenfalls dem Systeme \Go{de-q-F10-13-21}{(21.)} an. Auch kann dieses Gleichungssystem durch irgend \(m\) unabhängige lineare Verbindungen seiner Gleichungen ersetzt werden.

Es kann sein, dass sich unter den linearen Verbindungen der Differentialausdrücke \Go{de-q-F10-13-21}{(21.)} auch eine findet, welche das vollständige Differential \(df\) einer Function \(f(x_1, \ldots\ x_n)\) ist. Dann nennen wir die Gleichung \(f=\alpha\), wo \(\alpha\) eine willkürliche Constante ist, ein Integral der Differentialgleichungen \Go{de-q-F10-13-21}{(21.)}. Mehrere Functionen \(f_1,\penalty300 \ f_2,\penalty300 \ \ldots\) sind bekanntlich unabhängig oder nicht, je nachdem ihre Differentiale \(df_1,\penalty300 \ df_2,\penalty300 \ \ldots\) unabhängige lineare Functionen der Differentiale \(dx_1,\ \ldots\ dx_n\) sind, oder nicht. Aus dieser Bemerkung folgt, dass \(m\) Differentialgleichungen \Go{de-q-F10-13-21}{(21.)} nicht mehr als \(m\) unabhängige (verschiedene) Integrale haben können. Denn es lassen sich überhaupt nicht mehr als \(m\) verschiedene Verbindungen der Differentialausdrücke \Go{de-q-F10-13-21}{(21.)} bilden, also auch nicht mehr als \(m\) solche, die vollständige Differentiale sind.

Ein System von \(m\) linearen Differentialgleichungen, das \(m\) unabhängige Integrale hat, soll ein \emph{vollständiges System} genannt werden. Ist \(m=n-1\) (oder \(n\)), so ist das System \Go{de-q-F10-13-21}{(21.)} stets ein vollständiges.

\NFolio{F10}{268}Je nachdem sich der Ausdruck
\[df = \frac{\partial f}{\partial x_1}dx_1+\cdots+\frac{\partial f}{\partial x_n}dx_n\]
linear aus den Ausdrücken \Go{de-q-F10-13-21}{(21.)} zusammensetzen lässt, oder nicht, verschwinden in dem Elementensystem\FA{q-F10-13-23s}
\[\left\{\begin{array}{ccc} a_1^{(1)} & \ldots & a_n^{(1)} \\ \dots & \dots & \dots \\ a_1^{(m)} & \ldots & a_n^{(m)} \\ \frac{\partial f}{\partial x_1} & \ldots & \frac{\partial f}{\partial x_n} \end{array}\right. \tag{23*.}\]
alle oder nicht alle Determinanten \((m+1)\)\textsuperscript{ten} Grades. Setzt man aber diese Determinanten gleich Null, so erhält man ein System homogener linearer partieller Differentialgleichungen (Vgl. \emph{Hamburger}, dieses Journal Bd. 81, S. 252), das demnach ebenso viele Lösungen hat, wie das System \Go{de-q-F10-13-21}{(21.)} Integrale. Damit aber alle Determinanten \((m+1)\)\textsuperscript{ten} Grades in \Go{de-q-F10-13-23s}{(23*.)} verschwinden, ist nothwendig und hinreichend, dass alle Werthe von \(u_1,\ \ldots\ u_n\), welche den Gleichungen\FA{q-F10-13-10}
\[a_1^{(\mu)}u_1+\cdots+a_n^{(\mu)}u_n = 0 \qquad (\mu=1,\ \ldots\ m) \tag{10.}\]
genügen, auch die Gleichung
\[\frac{\partial f}{\partial x_1}u_1+\cdots+\frac{\partial f}{\partial x_n}u_n = 0\]
befriedigen. Sind also\FA{q-F10-13-12}
\[A_1^{(\nu)},\ \ldots\ A_n^{(\nu)} \qquad (\nu=1,\ \ldots\ n-m) \tag{12.}\]
\(n-m\) verschiedene Lösungen der Gleichungen \Go{de-q-F10-13-10}{(10.)}, so sind\FA{q-F10-13-23}
\[A_1^{(\nu)}\frac{\partial f}{\partial x_1}+\cdots+A_n^{(\nu)}\frac{\partial f}{\partial x_n} = 0 \qquad (\nu=1,\ \ldots\ n-m) \tag{23.}\]
\(n-m\) unabhängige partielle Differentialgleichungen, denen jede Function \(f\) genügt, welche, gleich einer willkürlichen Constanten gesetzt, ein Integral der totalen Differentialgleichungen \Go{de-q-F10-13-21}{(21.)} bildet. Daher soll \Go{de-q-F10-13-23}{(23.)} oder \Go{de-q-F10-13-23s}{(23*.)} das dem System totaler Differentialgleichungen \Go{de-q-F10-13-21}{(21.)} \emph{adjungirte} oder \emph{zugehörige} System partieller Differentialgleichungen genannt werden. (Vgl. \emph{Boole}, Differential-Equations, Suppl. Vol. Chapt. XXV, p. 75--78.) Ist das System \Go{de-q-F10-13-21}{(21.)} ein vollständiges, so ist die Anzahl \(m\) der Lösungen der partiellen Differentialgleichungen \Go{de-q-F10-13-23}{(23.)} gleich der Differenz zwischen der Anzahl der unabhängigen Variablen \(n\) und der Anzahl der Gleichungen \(n-m\). \NFolio{F10}{269}Ein solches System wird nach \emph{Clebsch} (dieses Journal, Bd. 65, p. 258) ein vollständiges genannt.

Sei jetzt umgekehrt ein System von \(n-m\) unabhängigen partiellen Differentialgleichungen \Go{de-q-F10-13-23}{(23.)} gegeben. Zu demselben rechnen wir auch jede lineare Verbindung dieser Gleichungen. Haben dieselben eine Lösung \(f\), so haben die linearen Gleichungen\FA{q-F10-13-13}
\[A_1^{(\nu)}u_1+\cdots+A_n^{(\nu)}u_n = 0 \qquad (\nu=1,\ \ldots\ n-m) \tag{13.}\]
die Lösung
\[u_1 = \frac{\partial f}{\partial x_1},\ \ldots\ u_n = \frac{\partial f}{\partial x_n}.\]

Sind nun\FA{q-F10-13-14}
\[a_1^{(\mu)},\ \ldots\ a_n^{(\mu)} \qquad (\mu=1,\ \ldots\ m) \tag{14.}\]
\(m\) unabhängige Lösungen der Gleichungen \Go{de-q-F10-13-13}{(13.)}, so lässt sich aus ihnen jede particuläre Lösung, also auch die eben erwähnte, linear zusammensetzen. Folglich lässt sich der Ausdruck
\[\frac{\partial f}{\partial x_1}dx_1+\cdots+\frac{\partial f}{\partial x_n}dx_n\]
aus den Ausdrücken
\[a_1^{(\mu)}dx_1+\cdots+a_n^{(\mu)}dx_n \qquad (\mu=1,\ \ldots\ m)\]
linear zusammensetzen, und daher ist nach der obigen Definition die Gleichung \(f=\alpha\) ein Integral der Differentialgleichungen \Go{de-q-F10-13-21}{(21.)}. Da dieselben gebildet werden, indem jede Lösung der linearen Gleichungen \Go{de-q-F10-13-13}{(13.)} in die Gleichung
\[dx_1u_1+\cdots+dx_nu_n = 0\]
eingesetzt wird, so können sie auch erhalten werden, indem die Determinanten \((n-m+1)\)\textsuperscript{ten} Grades des Elementensystems\FA{q-F10-13-21s}
\[\left\{\begin{array}{ccc} A_1^{(1)} & \ldots & A_n^{(1)} \\ \dots & \dots & \dots \\ A_1^{(n-m)} & \ldots & A_n^{(n-m)} \\ dx_1 & \ldots & dx_n \end{array}\right. \tag{21*.}\]
gleich Null gesetzt werden.

Das Gleichungssystem \Go{de-q-F10-13-21}{(21.)} oder \Go{de-q-F10-13-21s}{(21*.)} soll das dem System partieller \NFolio{F10}{270}Differentialgleichungen \Go{de-q-F10-13-23}{(23.)} \emph{zugeordnete} oder \emph{adjungirte} System totaler Differentialgleichungen genannt werden.

Die Anzahl der Lösungen der partiellen Differentialgleichungen \Go{de-q-F10-13-23}{(23.)} ist gleich der Anzahl der Integrale der zugeordneten totalen Differentialgleichungen \Go{de-q-F10-13-21}{(21.)}. Je nachdem die einen ein vollständiges System bilden oder nicht, bilden auch die anderen ein solches oder nicht. Die Bedingungen dafür, dass das System totaler Differentialgleichungen \Go{de-q-F10-13-21}{(21.)} oder das adjungirte System partieller Differentialgleichungen \Go{de-q-F10-13-23}{(23.)} ein vollständiges ist, sollen die \emph{Integrabilitätsbedingungen} genannt werden.

\Head{\SecMark{F10-s14}{§ 14. Ableitung der Integrabilitätsbedingungen aus der Jacobi-Clebschschen Theorie der partiellen Differentialgleichungen}§. 14.}
\Head{Ableitung der Integrabilitätsbedingungen aus der \emph{Jacobi-Clebsch}schen Theorie der partiellen Differentialgleichungen.}
Damit das System partieller Differentialgleichungen \Go{de-q-F10-13-23}{(23.)} ein vollständiges sei, ist nach \emph{Jacobi} und \emph{Clebsch} (dieses Journal, Bd. 65, S. 258) die folgende Bedingung nothwendig und hinreichend.

Sind
\[\begin{aligned} A(f) &= A_1\frac{\partial f}{\partial x_1}+\cdots+A_n\frac{\partial f}{\partial x_n} = 0, \\ B(f) &= B_1\frac{\partial f}{\partial x_1}+\cdots+B_n\frac{\partial f}{\partial x_n} = 0 \end{aligned}\]
irgend zwei der Differentialgleichungen \Go{de-q-F10-13-23}{(23.)} (oder lineare Verbindungen derselben), so muss auch
\[A(B(f))-B(A(f)) = (A(B_1)-B(A_1))\frac{\partial f}{\partial x_1}+\cdots+(A(B_n)-B(A_n))\frac{\partial f}{\partial x_n} = 0\]
dem Systeme angehören. Es müssen also alle Werthe
\[u_1 = a_1,\ \ldots\ u_n = a_n,\]
welche den Gleichungen \Go{de-q-F10-13-13}{(13.)} genügen, auch die Gleichung
\[\sum\limits_{\alpha}(A(B_\alpha)-B(A_\alpha))a_\alpha = 0\]
befriedigen, welche ausgerechnet
\[\sum\limits_{\alpha,\beta}\left(A_\beta\frac{\partial B_\alpha}{\partial x_\beta}-B_\beta\frac{\partial A_\alpha}{\partial x_\beta}\right)a_\alpha = 0\]
lautet. Nun ist aber
\[\sum A_\alpha a_\alpha = 0, \quad \sum B_\alpha a_\alpha = 0\] \NFolio{F10}{271}und daher
\[\sum\limits_{\alpha}\frac{\partial A_\alpha}{\partial x_\beta}a_\alpha=-\sum\limits_{\alpha}A_\alpha\frac{\partial a_\alpha}{\partial x_\beta},\quad \sum\limits_{\alpha}\frac{\partial B_\alpha}{\partial x_\beta}a_\alpha=-\sum\limits_{\alpha}B_\alpha\frac{\partial a_\alpha}{\partial x_\beta}.\]

An Stelle der obigen Gleichung kann man also setzen
\[-\sum\limits_{\alpha,\beta}A_\beta B_\alpha\frac{\partial a_\alpha}{\partial x_\beta}+\sum\limits_{\alpha,\beta}B_\beta A_\alpha\frac{\partial a_\alpha}{\partial x_\beta}=0,\]
oder wenn man zur Abkürzung
\[a_{\alpha\beta}=\frac{\partial a_\alpha}{\partial x_\beta}-\frac{\partial a_\beta}{\partial x_\alpha}\tag{6.}\]
setzt,
\[\sum a_{\alpha\beta}A_\alpha B_\beta=0.\]

In dieser Gleichung braucht man für \(A_1, \ldots A_n\); \(B_1, \ldots B_n\) nur je zwei verschiedene Reihen der Grössen \Go{de-q-F10-13-12}{(12.)} und für \(a_1, \ldots a_n\) nur der Reihe nach die Grössen \Go{de-q-F10-13-14}{(14.)} zu nehmen. Dann ist sie auch (Vgl. \emph{Clebsch}, dieses Journal Bd. 65, S. 258) erfüllt, wenn man
\[a_\alpha=\sum\limits_{\mu}m_\mu a_\alpha^{(\mu)},\quad A_\alpha=\sum\limits_{\varrho}r_\varrho A_\alpha^{(\varrho)},\quad B_\alpha=\sum\limits_{\sigma}s_\sigma A_\alpha^{(\sigma)}\]
setzt. Denn ihre linke Seite geht, wenn man
\[a_{\alpha\beta}^{(\mu)}=\frac{\partial a_\alpha^{(\mu)}}{\partial x_\beta}-\frac{\partial a_\beta^{(\mu)}}{\partial x_\alpha}\tag{6*.}\]
setzt, in
\[\sum\left(m_\mu a_{\alpha\beta}^{(\mu)}r_\varrho A_\alpha^{(\varrho)}s_\sigma A_\beta^{(\sigma)}+\left(a_\alpha^{(\mu)}\frac{\partial m_\mu}{\partial x_\beta}-a_\beta^{(\mu)}\frac{\partial m_\mu}{\partial x_\alpha}\right)r_\varrho A_\alpha^{(\varrho)}s_\sigma A_\beta^{(\sigma)}\right)\]
über, wo sich die Summation auf alle Indices erstreckt. Dieser Ausdruck ist aber aus den Summen
\[\sum\limits_{\alpha,\beta}a_{\alpha\beta}^{(\mu)}A_\alpha^{(\varrho)}A_\beta^{(\sigma)},\quad \sum\limits_{\alpha}a_\alpha^{(\mu)}A_\alpha^{(\varrho)},\quad \sum\limits_{\beta}a_\beta^{(\mu)}A_\beta^{(\sigma)}\]
linear zusammengesetzt, von denen die erste nach der Annahme, die beiden anderen nach Gleichung \Go{de-q-F10-3-11}{(11.)} verschwinden.

Damit das System totaler Differentialgleichungen \Go{de-q-F10-13-21}{(21.)} ein vollständiges sei, ist also nothwendig und hinreichend, dass die \(m\) alternirenden bilinearen Formen (Covarianten)
\[W_\mu=\sum\limits_{\alpha,\beta}a_{\alpha\beta}^{(\mu)}u_\alpha v_\beta\]
verschwinden, wenn für die Variablen irgend zwei Lösungen der linearen \NFolio{F10}{272}Gleichungen \Go{de-q-F10-13-10}{(10.)} gesetzt werden. Bedeutet \Go{de-q-F10-13-22}{(22.)} (wie stets im Folgenden) irgend eine der Gleichungen \Go{de-q-F10-13-21}{(21.)} oder eine lineare Verbindung derselben, so verschwindet dann auch die Covariante
\[W=\sum a_{\alpha\beta}u_\alpha v_\beta,\]
wenn zwischen den Variablen die linearen Gleichungen \Go{de-q-F10-13-10}{(10.)} nebst den congruenten bestehen.

\Head{\SecMark{F10-s15}{§ 15. Directe Ableitung der Integrabilitätsbedingungen nach Deahna}§. 15.}
\Head{Directe Ableitung der Integrabilitätsbedingungen nach \emph{Deahna}.}
Das im vorigen Paragraphen erhaltene Resultat hat \emph{Deahna} (dieses Journal, Bd. 20, S. 340) direct ohne Zurückführung der totalen Differentialgleichungen auf partielle abgeleitet. Sein Beweis ist, in einer mehr symmetrischen und algebraischen Form dargestellt, der folgende.

Haben die totalen Differentialgleichungen \Go{de-q-F10-13-21}{(21.)} \(m\) verschiedene Integrale \(f_1=\alpha_1, \ldots f_m=\alpha_m\), so nehme man zu den \(m\) unabhängigen Functionen \(f_1, \ldots f_m\) noch \(n-m\) andere Functionen \(t_1, \ldots t_{n-m}\) von \(x_1, \ldots x_n\) hinzu, welche zusammen mit jenen \(n\) unabhängige Functionen bilden. Dann sind auch \(x_1, \ldots x_n\) \(n\) unabhängige Functionen von \(f_1, \ldots f_m\), \(t_1, \ldots t_{n-m}\), und folglich ist die Determinante
\[\sum\pm\frac{\partial x_1}{\partial f_1}\cdots\frac{\partial x_m}{\partial f_m}\frac{\partial x_{m+1}}{\partial t_1}\cdots\frac{\partial x_n}{\partial t_{n-m}}\]
von Null verschieden. Daher können in den letzten \(n-m\) Colonnen dieser Determinante, d. h. in dem Elementensystem \(\frac{\partial x_\alpha}{\partial t_\nu}\) nicht alle partialen Determinanten \((n-m)\)\textsuperscript{ten} Grades verschwinden. Es gehe nun der Differentialausdruck \Go{de-q-F10-15-22}{(22.)} in
\[g_1df_1+\cdots+g_mdf_m+h_1dt_1+\cdots+h_{n-m}dt_{n-m}\]
über, wenn man \(f_1, \ldots f_m\), \(t_1, \ldots t_{n-m}\) an Stelle von \(x_1, \ldots x_n\) als unabhängige Variable einführt. Da \Go{de-q-F10-15-22}{(22.)} verschwindet, wenn \(df_1, \ldots df_m\) Null sind, so muss
\[h_1dt_1+\cdots+h_{n-m}dt_{n-m}=0\]
sein, ohne dass zwischen den Variablen \(t_1, \ldots t_{n-m}\) eine Relation besteht, es muss also
\[h_\nu=a_1\frac{\partial x_1}{\partial t_\nu}+\cdots+a_n\frac{\partial x_n}{\partial t_\nu}=0\qquad(\nu=1, \ldots n-m)\tag{\(\alpha\).}\] \NFolio{F10}{273}sein. Folglich muss auch (Vgl. \Go{de-F10-s2}{§. 2})
\[\frac{\partial}{\partial t_\sigma}\left(\sum\limits_{\alpha}a_\alpha\frac{\partial x_\alpha}{\partial t_\varrho}\right)-\frac{\partial}{\partial t_\varrho}\left(\sum\limits_{\alpha}a_\alpha\frac{\partial x_\alpha}{\partial t_\sigma}\right)=\sum\limits_{\alpha,\beta}a_{\alpha\beta}\frac{\partial x_\alpha}{\partial t_\varrho}\frac{\partial x_\beta}{\partial t_\sigma}=0\tag{\(\beta\).}\]
sein.

Die Gleichungen (\(\alpha\).) und (\(\beta\).) gelten unter der Voraussetzung, dass in den Functionen \(a_\alpha\) und \(a_{\alpha\beta}\) die Variablen \(x_1, \ldots x_n\) durch \(t_1, \ldots t_{n-m}\), \(\alpha_1, \ldots \alpha_m\) ausgedrückt sind. Wenn aber ihre linken Seiten als Functionen der \(n\) unabhängigen Variablen \(t_1, \ldots t_{n-m}\), \(\alpha_1, \ldots \alpha_m\) identisch verschwinden, so müssen sie es auch, wenn man an Stelle dieser Variablen Functionen von irgend welchen andern, z. B. \(f_\mu(x_1\ldots x_n)\) für \(\alpha_\mu\) und für \(t_\nu\) seinen Ausdruck in \(x_1, \ldots x_n\) einsetzt. Dann erhalten aber die Zeichen \(a_\alpha\) und \(a_{\alpha\beta}\) wieder ihre ursprüngliche Bedeutung, während \(\frac{\partial x_\alpha}{\partial t_\nu}\) in eine Function von \(x_1, \ldots x_n\) übergeht, die wir mit \(x_\alpha^{(\nu)}\) bezeichnen wollen. Diese Functionen genügen identisch den Gleichungen
\[a_1x_1^{(\nu)}+\cdots+a_nx_n^{(\nu)}=0,\tag{\(\gamma\).}\]
\[\sum\limits_{\alpha,\beta}a_{\alpha\beta}x_\alpha^{(\varrho)}x_\beta^{(\sigma)}=0.\tag{\(\delta\).}\]
Da die erste derselben die \(m\) Gleichungen
\[a_1^{(\mu)}x_1^{(\nu)}+\cdots+a_n^{(\mu)}x_n^{(\nu)}\qquad(\mu=1, \ldots m)\text{\Sic{f108}}\]
repräsentirt, so sind
\[x_1^{(\nu)}, \ldots x_n^{(\nu)}\qquad(\nu=1, \ldots n-m)\tag{\(\gamma\).}\]
\(n-m\) Lösungen der Gleichungen \Go{de-q-F10-13-10}{(10.)}. Die Determinanten \((n-m)\)\textsuperscript{ten} Grades der Grössen \(x_\alpha^{(\nu)}\) sind Functionen von \(x_1, \ldots x_n\). Wären sie identisch Null, so würden sie es auch bleiben, wenn man für \(x_1, \ldots x_n\) ihre Ausdrücke in \(t_1, \ldots t_{n-m}\), \(f_1, \ldots f_m\) setzen würde. Die Determinanten \((n-m)\)\textsuperscript{ten} Grades der Ableitungen \(\frac{\partial x_\alpha}{\partial t_\nu}\), in welche die Grössen \(x_\alpha^{(\nu)}\) durch diese Substitution übergehen, sind aber nicht alle Null. Daher sind die \(n-m\) Lösungen (\(\gamma\).) unabhängig, und jede andere Lösung der Gleichungen \Go{de-q-F10-13-10}{(10.)} lässt sich aus ihnen linear zusammensetzen. Sind also \(A_1, \ldots A_n\); \(B_1, \ldots B_n\) irgend zwei Lösungen dieser Gleichungen, so ist
\[A_\alpha=\sum\limits_{\varrho}r_\varrho x_\alpha^{(\varrho)},\qquad B_\beta=\sum\limits_{\sigma}s_\sigma x_\beta^{(\sigma)}\]
und daher
\[\sum\limits_{\alpha,\beta}a_{\alpha\beta}A_\alpha B_\beta=\sum\limits_{\varrho,\sigma}r_\varrho s_\sigma(\sum\limits_{\alpha,\beta}a_{\alpha\beta}x_\alpha^{(\varrho)}x_\beta^{(\sigma)})=0.\] \NFolio{F10}{274}Sollen also die Differentialgleichungen \Go{de-q-F10-13-21}{(21.)} ein vollständiges System bilden, so muss die Covariante
\[W = \sum a_{\alpha\beta} u_\alpha v_\beta\]
(welche \(m\) bilineare Formen \(W_1, \ldots W_m\) repräsentirt) verschwinden, wenn für die Variablen irgend zwei Lösungen der Gleichungen \Go{de-q-F10-13-10}{(10.)} gesetzt werden.

Dass die als nothwendig erkannten Bedingungen auch hinreichend sind, beweist \emph{Deahna} folgendermassen:

Wie oben gezeigt, bleiben diese Bedingungen erfüllt, wenn die gegebenen \(m\) Differentialgleichungen \Go{de-q-F10-13-21}{(21.)} durch \(m\) unabhängige lineare Verbindungen derselben ersetzt werden. Sie bleiben aber auch, weil die Formen \(W\) nach \Go{de-F10-s2}{§. 2} Covarianten sind, bestehen, wenn an Stelle von \(x_1, \ldots x_n\) neue Variable \(x'_1, \ldots x'_n\) eingeführt werden. Ich werde nun zeigen, dass es durch Anwendung dieser beiden Umformungen möglich ist, den gegebenen Differentialgleichungen \(m\) andere zu substituiren, welche eine Variable weniger enthalten.

Zunächst betrachte ich den speciellen Fall, in welchem das Differential einer bestimmten Variablen, etwa \(dx_n\), in allen Gleichungen \Go{de-q-F10-13-21}{(21.)} den Coefficienten Null hat. Unter den Determinanten \(m\)\textsuperscript{ten} Grades der Grössen \(a^{(\mu)}_\alpha\), die nicht alle verschwinden, sei
\[M = \sum \pm a^{(1)}_1 \ldots a^{(m)}_m\]
von Null verschieden. Sind dann \(a_1, \ldots a_m\) beliebig gegebene Grössen, so kann man stets eine lineare Verbindung der Differentialausdrücke \Go{de-q-F10-13-21}{(21.)} bilden, in welcher die Coefficienten von \(dx_1, \ldots dx_m\) die Werthe \(a_1, \ldots a_m\) haben, da zu dem Ende nur \(m\) lineare Gleichungen von nicht verschwindender Determinante \(M\) aufzulösen sind. Man kann folglich eine lineare Verbindung der gegebenen Differentialgleichungen\FA{q-F10-15-22}
\[a_1 dx_1 + \cdots + a_m dx_m + a_{m+1} dx_{m+1} + \cdots + a_{n-1} dx_{n-1} = 0 \tag{22.}\]
bilden, in welcher \(a_1, \ldots a_m\) die Variable \(x_n\) nicht enthalten. Dann muss die bilineare Form
\[W = \sum a_{\alpha\beta} u_\alpha v_\beta\]
für jedes Paar von Lösungen der Gleichungen \Go{de-q-F10-13-10}{(10.)} verschwinden. In einer solchen Lösung ist aber der Werth von \(v_n\) ganz willkürlich, weil \(v_n\) in allen Gleichungen \Go{de-q-F10-13-10}{(10.)} den Coefficienten Null hat. Daher muss in \(W\) \NFolio{F10}{275}der Factor von \(v_n\)
\[\frac{\partial a_{m+1}}{\partial x_n} u_{m+1} + \cdots + \frac{\partial a_{n-1}}{\partial x_n} u_{n-1} \tag{\(\delta\).}\]
verschwinden, wenn \(u_1, \ldots u_{n-1}\) den Gleichungen
\[a^{(\mu)}_1 u_1 + \cdots + a^{(\mu)}_{n-1} u_{n-1} = 0 \qquad (\mu = 1, \ldots m)\]
genügen. Bei der Auflösung dieser Gleichungen kann man aber, da \(M\) von Null verschieden ist, den Grössen \(u_{m+1}, \ldots u_{n-1}\) völlig willkürliche Werthe ertheilen. Daher müssen in der linearen Form (\(\delta\).) die Coefficienten \(\frac{\partial a_\alpha}{\partial x_n} = 0\) sein. In dem Ausdruck \Go{de-q-F10-15-22}{(22.)} kommt also die Variable \(x_n\) überhaupt nicht mehr vor.

Sind nun \(b^{(\sigma)}_\varrho\) \((\varrho,\penalty300  \sigma = 1,\penalty300  \ldots m)\) \(m^2\) solche Functionen von \(x_1, \ldots x_{n-1}\), dass die Determinante \(|b^{(\sigma)}_\varrho|\) von Null verschieden ist (z. B. \(b^{(\sigma)}_\varrho\) gleich \(0\) oder \(-1\), je nachdem \(\varrho\) und \(\sigma\) verschieden oder gleich sind), so kann man \(m\) lineare Verbindungen der Differentialgleichungen \Go{de-q-F10-13-21}{(21.)} bilden, in deren \(\sigma\)\textsuperscript{ter} der Coefficient von \(dx_\varrho\) gleich \(b^{(\sigma)}_\varrho\) ist. Dieselben sind unter einander unabhängig, weil \(|b^{(\sigma)}_\varrho|\) nicht verschwindet, und enthalten die Variable \(x_n\) nicht mehr, weil die Coefficienten der Differentiale \(dx_1, \ldots dx_m\) von \(x_n\) frei sind.

Auf den somit erledigten speciellen Fall lässt sich der allgemeine durch Einführung neuer Variablen zurückführen. Dies ist klar für \(m = n-1\). Denn führt man die \(n-1\) Integrale an Stelle von \(n-1\) Variablen ein, so kommt in den transformirten Differentialausdrücken das Differential der \(n\)\textsuperscript{ten} Variablen nicht mehr vor. Den Fall \(m < n-1\) führt man auf den Fall \(m = n-1\) zurück, indem man zu den gegebenen \(m\) Differentialgleichungen noch \(n-m-1\) andere (z. B. \(dx_{m+2} = 0, \ldots dx_n = 0\)) hinzunimmt, mit anderen Worten:

Sei \(A_1, \ldots A_n\) irgend eine Lösung der Gleichungen \Go{de-q-F10-13-10}{(10.)}, in der etwa \(A_n\) von Null verschieden sei. Dann haben die Differentialgleichungen
\[dx_1 : dx_2 : \ldots : dx_n = A_1 : A_2 : \ldots : A_n\]
\(n-1\) Integralgleichungen, die \(n-1\) willkürliche Constanten \(x'_1, \ldots x'_{n-1}\) enthalten, und die auf die Form
\[x_\alpha = \varphi_\alpha(x_n, x'_1, \ldots x'_{n-1}) \qquad (\alpha = 1, \ldots n-1) \tag{\(\varepsilon\).}\]
gebracht werden können. Da folglich
\[dx_1 : \ldots : dx_{n-1} : dx_n = \frac{\partial \varphi_1}{\partial x_n} : \ldots : \frac{\partial \varphi_{n-1}}{\partial x_n} : 1\] \NFolio{F10}{276}ist, so ist auch
\[A_1 : \ldots : A_{n-1} : A_n = \frac{\partial \varphi_1}{\partial x_n} : \ldots : \frac{\partial \varphi_{n-1}}{\partial x_n} : 1,\]
und da \(A_1, \ldots A_n\) den Gleichungen \Go{de-q-F10-13-10}{(10.)} genügen, und
\[a_1 u_1 + \cdots + a_n u_n = 0\]
eine lineare Combination derselben ist, so ist
\[a_1 \frac{\partial \varphi_1}{\partial x_n} + \cdots + a_{n-1} \frac{\partial \varphi_{n-1}}{\partial x_n} + a_n = 0,\]
falls man in den Functionen \(a_1, \ldots a_n\) für die Variablen \(x_1, \ldots x_{n-1}\) die Ausdrücke \(\varphi_1, \ldots \varphi_{n-1}\) einsetzt. Führt man nun an Stelle von \(x_1, \ldots x_{n-1}\) mittelst der Gleichungen (\(\varepsilon\).) die Grössen \(x'_1, \ldots x'_{n-1}\) als neue Variable ein, so wird
\[a_1 dx_1 + \cdots + a_n dx_n = a'_1 dx'_1 + \cdots + a'_{n-1} dx'_{n-1} + a'_n dx'_n,\]
wo
\[a'_n = a_1 \frac{\partial \varphi_1}{\partial x_n} + \cdots + a_{n-1} \frac{\partial \varphi_{n-1}}{\partial x_n} + a_n = 0\]
ist. Die neuen Differentialgleichungen enthalten demnach \(dx_n\) nicht mehr, lassen sich also durch \(m\) unabhängige lineare Verbindungen ersetzen, in denen \(x_n\) überhaupt nicht mehr vorkommt.

Durch wiederholte Anwendung dieses Verfahrens führt man die \(m\) gegebenen Differentialgleichungen \Go{de-q-F10-13-21}{(21.)} zwischen \(n\) Variablen auf \(m\) Differentialgleichungen zwischen \(m\) unabhängigen Variablen \(f_1, \ldots f_m\) zurück,
\[h^{(\mu)}_1 df_1 + \cdots + h^{(\mu)}_m df_m = 0 \qquad (\mu = 1, \ldots m), \tag{\(\zeta\).}\]
welche, wenn \(f_1, \ldots f_m\) durch \(x_1, \ldots x_n\) ausgedrückt werden, lineare Combinationen der Gleichungen \Go{de-q-F10-13-21}{(21.)} sind. Da die \(m\) Ausdrücke (\(\zeta\).) unabhängig sind, so lassen sich auch umgekehrt \(df_1, \ldots df_m\) aus ihnen, also auch aus den Ausdrücken \Go{de-q-F10-13-21}{(21.)} linear zusammensetzen. Es giebt also \(m\) unabhängige lineare Verbindungen der Ausdrücke \Go{de-q-F10-13-21}{(21.)}, welche vollständige Differentiale sind, und daher bilden die Differentialgleichungen \Go{de-q-F10-13-21}{(21.)} ein vollständiges System.

\Head{\SecMark{F10-h921}{§ 15. Zweite Form der Integrabilitätsbedingungen}§. 15.}
\Head{Zweite Form der Integrabilitätsbedingungen.}
Wir haben bereits in \Go{de-F10-s9}{§. 9} die Bedingungen ermittelt, die nothwendig und hinreichend sind, damit die bilineare Form
\[W = \sum a_{\alpha\beta} u_\alpha v_\beta\] \NFolio{F10}{277}verschwindet, wenn für die Variablen irgend zwei Lösungen der linearen Gleichungen \Go{de-q-F10-13-10}{(10.)} gesetzt werden. Dieselben lassen sich dahin zusammenfassen, dass in der Determinante\FA{q-F10-15-24}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a^{(1)}_1 & \ldots & a^{(m)}_1 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a^{(1)}_n & \ldots & a^{(m)}_n \\ -a^{(1)}_1 & \ldots & -a^{(1)}_n & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ -a^{(m)}_1 & \ldots & -a^{(m)}_n & 0 & \ldots & 0 \end{vmatrix} \tag{24.}\]
alle partialen Determinanten \((2m+1)\)\textsuperscript{ten} Grades verschwinden.

Zu dieser zweiten Form der Integrabilitätsbedingungen (in der für die Coefficienten von \(W\) der Reihe nach die von \(W_1, \ldots W_m\) zu setzen sind) kann man direct auf folgendem Wege gelangen. Sind \(df_1, \ldots df_m\) \(m\) verschiedene Verbindungen der \(m\) Differentialausdrücke \Go{de-q-F10-13-21}{(21.)}, so sind auch umgekehrt letztere \(m\) unabhängige Combinationen von \(df_1, \ldots df_m\),
\[a^{(\mu)}_1 dx_1 + \cdots + a^{(\mu)}_n dx_n = g^{(\mu)}_1 df_1 + \cdots + g^{(\mu)}_m df_m. \tag{\(\alpha\).}\]
Sollte das gegebene System von Differentialgleichungen ausser den \(m\) unabhängigen Gleichungen \Go{de-q-F10-13-21}{(21.)} noch andere
\[a^{(\lambda)}_1 dx_1 + \cdots + a^{(\lambda)}_n dx_n = 0 \qquad (\lambda = m+1, \ldots l)\]
enthalten, die lineare Verbindungen derselben sind, so sollen dieselben \emph{überzählige} genannt werden. (Vgl. \emph{Christoffel}, dieses Journal Bd. 68, p. 247.) Da sich ihre linken Seiten auch aus \(df_1, \ldots df_m\) linear zusammensetzen lassen, so bestehen auch für \(\mu = m+1, \ldots l\) Gleichungen von der Form (\(\alpha\).) aus denen folgt, dass
\[a^{(\mu)}_\alpha = g^{(\mu)}_1 \frac{\partial f_1}{\partial x_\alpha} + \cdots + g^{(\mu)}_m \frac{\partial f_m}{\partial x_\alpha} \qquad (\mu = 1, \ldots m, m+1, \ldots l)\]
ist. Ist endlich \Go{de-q-F10-15-22}{(22.)} irgend eine der Differentialgleichungen \Go{de-q-F10-13-21}{(21.)} oder eine lineare Verbindung derselben, so ist auch \(a_\alpha\) von der Form
\[a_\alpha = g_1 \frac{\partial f_1}{\partial x_\alpha} + \cdots + g_m \frac{\partial f_m}{\partial x_\alpha},\]
und folglich ist
\[a_{\alpha\beta} = \frac{\partial a_\alpha}{\partial x_\beta} - \frac{\partial a_\beta}{\partial x_\alpha} = \sum\limits_{\mu} \frac{\partial f_\mu}{\partial x_\alpha} \frac{\partial g_\mu}{\partial x_\beta} - \frac{\partial f_\mu}{\partial x_\beta} \frac{\partial g_\mu}{\partial x_\alpha}. \tag{\(\beta\).}\]
Durch Zusammensetzung der beiden Elementensysteme\NFolio{F10}{278}
\[\begin{array}{cccccc} \frac{\partial f_1}{\partial x_1} & \ldots & \frac{\partial f_m}{\partial x_1} & \frac{\partial g_1}{\partial x_1} & \ldots & \frac{\partial g_m}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ \frac{\partial f_1}{\partial x_n} & \ldots & \frac{\partial f_m}{\partial x_n} & \frac{\partial g_1}{\partial x_n} & \ldots & \frac{\partial g_m}{\partial x_n} \\ 0 & \ldots & 0 & g_1^{(1)} & \ldots & g_m^{(1)} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & 0 & g_1^{(l)} & \ldots & g_m^{(l)} \end{array} \qquad \begin{array}{cccccc} \frac{\partial g_1}{\partial x_1} & \ldots & \frac{\partial g_m}{\partial x_1} & -\frac{\partial f_1}{\partial x_1} & \ldots & -\frac{\partial f_m}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ \frac{\partial g_1}{\partial x_n} & \ldots & \frac{\partial g_m}{\partial x_n} & -\frac{\partial f_1}{\partial x_n} & \ldots & -\frac{\partial f_m}{\partial x_n} \\ g_1^{(1)} & \ldots & g_m^{(1)} & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ g_1^{(l)} & \ldots & g_m^{(l)} & 0 & \ldots & 0 \end{array}\]
entsteht daher die Determinante\FA{q-F10-15-24s}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1^{(1)} & \ldots & a_1^{(l)} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n^{(1)} & \ldots & a_n^{(l)} \\ -a_1^{(1)} & \ldots & -a_n^{(1)} & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ -a_1^{(l)} & \ldots & -a_n^{(l)} & 0 & \ldots & 0 \end{vmatrix}. \tag{24*.}\]

Da jedes der beiden Elementensysteme nur \(2m\) Colonnen enthält, so müssen in dieser Determinante alle partialen Determinanten \((2m+1)\)\textsuperscript{ten} Grades verschwinden.

\Head{\SecMark{F10-s16}{§ 16. Dritte Form der Integrabilitätsbedingungen}§. 16. Dritte Form der Integrabilitätsbedingungen.}
Unter den Determinanten \(m\)\textsuperscript{ten} Grades des Systems \(a_{\alpha}^{(\mu)}\), die nicht alle verschwinden, sei, wie oben
\[M = \sum \pm a_1^{(1)} \ldots a_m^{(m)}\]
von Null verschieden. Dann ist die partiale Determinante \(2m\)\textsuperscript{ten} Grades der Determinante \Go{de-q-F10-15-24}{(24.)}
\[\begin{vmatrix} a_{11} & \ldots & a_{1m} & a_1^{(1)} & \ldots & a_1^{(m)} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{m1} & \ldots & a_{mm} & a_m^{(1)} & \ldots & a_m^{(m)} \\ -a_1^{(1)} & \ldots & -a_m^{(1)} & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ -a_1^{(m)} & \ldots & -a_m^{(m)} & 0 & \ldots & 0 \end{vmatrix} = M^2\]
nicht Null. Damit also alle partialen Determinanten \((2m+1)\)\textsuperscript{ten} Grades derselben verschwinden, ist nach \Go{de-F10-s5}{§. 5} nothwendig und hinreichend, dass die Hauptunterdeterminanten \((2m+2)\)\textsuperscript{ten} Grades Null sind, die man aus\NFolio{F10}{279}
\[\begin{vmatrix} a_{11} & \ldots & a_{1m} & a_{1\varrho} & a_{1\sigma} & a_1^{(1)} & \ldots & a_1^{(m)} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{m1} & \ldots & a_{mm} & a_{m\varrho} & a_{m\sigma} & a_m^{(1)} & \ldots & a_m^{(m)} \\ a_{\varrho 1} & \ldots & a_{\varrho m} & a_{\varrho\varrho} & a_{\varrho\sigma} & a_{\varrho}^{(1)} & \ldots & a_{\varrho}^{(m)} \\ a_{\sigma 1} & \ldots & a_{\sigma m} & a_{\sigma\varrho} & a_{\sigma\sigma} & a_{\sigma}^{(1)} & \ldots & a_{\sigma}^{(m)} \\ -a_1^{(1)} & \ldots & -a_m^{(1)} & -a_{\varrho}^{(1)} & -a_{\sigma}^{(1)} & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -a_1^{(m)} & \ldots & -a_m^{(m)} & -a_{\varrho}^{(m)} & -a_{\sigma}^{(m)} & 0 & \ldots & 0 \end{vmatrix} = 0 \tag{\(\alpha\).}\]
erhält, indem man für \(\varrho\) und \(\sigma\) alle verschiedenen Paare ungleicher Zahlen von \(m+1\) bis \(n\) setzt. Daraus geht hervor, dass das System \Go{de-q-F10-13-21}{(21.)} ein vollständiges ist, wenn die \(\frac{(n-m)(n-m-1)}{2}\) Systeme
\[a_1^{(\mu)}dx_1 + \cdots + a_m^{(\mu)}dx_m + a_{\varrho}^{(\mu)}dx_{\varrho} + a_{\sigma}^{(\mu)}dx_{\sigma} = 0 \qquad (\mu = 1, \ldots m), \tag{\(\beta\).}\]
wo \(x_{m+1}, \ldots x_n\) mit Ausschluss von \(x_{\varrho}\), \(x_{\sigma}\) als Constante zu betrachten sind, vollständige sind. Nun sind aber die Determinanten (\(\alpha\).) Quadrate. Anstatt die Ausdrücke, deren Quadrate sie sind, zu berechnen, wollen wir diese dritte Form der Integrabilitätsbedingungen auf einem anderen Wege ableiten.

Wir betrachten zunächst den Fall \(m = n-2\), auf welchen sich nach der eben gemachten Bemerkung der allgemeine Fall zurückführen lässt. \(n-2\) unabhängige lineare Formen von \(n\) Variablen
\[a_1^{(\mu)}u_1 + \cdots + a_n^{(\mu)}u_n \qquad (\mu = 1, \ldots n-2)\]
haben eine bilineare zugehörige Form
\[\begin{vmatrix} a_1^{(1)} & \ldots & a_n^{(1)} \\ \dots & \dots & \dots \\ a_1^{(n-2)} & \ldots & a_n^{(n-2)} \\ U_1 & \ldots & U_n \\ V_1 & \ldots & V_n \end{vmatrix} = \sum A_{\alpha\beta}U_{\alpha}V_{\beta}\FnM,\]\FnT{Da diese Form das Zeichen wechselt, wenn man \(U_1, \ldots U_n\) mit \(V_1, \ldots V_n\) vertauscht, so ist sie eine alternirende, es ist also \(A_{\alpha\alpha} = 0\) und \(A_{\alpha\beta} = -A_{\beta\alpha}\). Wählt man, was möglich ist, die \(2n\) Grössen \(a_{\alpha}^{(n-1)}\) und \(a_{\alpha}^{(n)}\) \((\alpha = 1, \ldots n)\) so, dass die Determinante \(N = \sum \pm a_1^{(1)} \ldots a_n^{(n)}\) nicht verschwindet, so geht jene Form durch die Substitution \(U_{\alpha} = a_{\alpha}^{(1)}U'_1 + \cdots + a_{\alpha}^{(n)}U'_n\) \((\alpha = 1, \ldots n)\) (und die congruente) in eine andere über \((N(U'_{n-1}V'_n - U'_nV'_{n-1}))\), welche nur zwei Variablenpaare enthält. Daher müssen (§. 12) die partialen Determinanten dritten und höheren Grades des Systems \(A_{\alpha\beta}\) verschwinden. Die Quadratwurzeln aus den Hauptunterdeterminanten vierten Grades liefern die bekannte Relation \[A_{\alpha\beta}A_{\gamma\delta} + A_{\alpha\gamma}A_{\delta\beta} + A_{\alpha\delta}A_{\beta\gamma} = 0.\]} \NFolio{F10}{280}wo \(U_1, \ldots U_n\); \(V_1, \ldots V_n\) Variable sind, die den Veränderlichen \(u_1, \ldots u_n\) contragredient, d. h. durch die transponirte Substitution zu transformiren sind. Sind aber \(\sum A_{\alpha\beta}U_{\alpha}V_{\beta}\) und \(\sum a_{\alpha\beta}u_{\alpha}v_{\beta}\) eine Contravariante und eine Covariante eines Formensystems, so ist (Vgl. z. B. \emph{Aronhold}, dieses Journal, Bd. 62, S. 339) \(\sum A_{\alpha\beta}a_{\alpha\beta}\) eine Invariante desselben. Sind nun
\[f_1 = \alpha_1, \ldots f_{n-2} = \alpha_{n-2}\]
\(n-2\) unabhängige Integrale der Differentialgleichungen \Go{de-q-F10-13-21}{(21.)}, so geht der Ausdruck \Go{de-q-F10-15-22}{(22.)} durch die Substitution \(f_1 = x'_1, \ldots f_{n-2} = x'_{n-2}\) in \(a'_1dx'_1 + \cdots + a'_{n-2}dx'_{n-2}\) über, wo \(a'_{n-1} = a'_n = 0\) und daher auch \(a'_{n-1,n} = \frac{\partial a'_{n-1}}{\partial x'_n} - \frac{\partial a'_n}{\partial x'_{n-1}} = 0\) ist. Folglich verschwindet für die \(n-2\) Differentialausdrücke, in welche die Ausdrücke \Go{de-q-F10-13-21}{(21.)} durch diese Substitution übergehen, die Invariante \(\sum A'_{\alpha\beta}a'_{\alpha\beta}\), da die Determinanten \(A'_{\alpha\beta}\) mit Ausnahme von \(A'_{n-1,n}\) verschwinden, diese aber mit \(a'_{n-1,n}\) multiplicirt ist. Wenn aber diese Invariante für das transformirte Formensystem verschwindet, so muss auch für das ursprüngliche System
\[\sum A_{\alpha\beta}a_{\alpha\beta} = 0 \tag{25*.}\]
sein\Fn{Ueber den genauen Sinn der oben gebrauchten Namen bemerke ich noch folgendes: Gehen die Differentialausdrücke \Go{de-q-F10-13-21}{(21.)} und \Go{de-q-F10-15-22}{(22.)} durch die Substitutionen \Go{de-q-F10-1-2}{(2.)} und \Go{de-q-F10-1-3}{(3.)} in \(\sum\limits_{\alpha} a_{\alpha}^{(\mu)'}dx'_{\alpha}\) und \(\sum\limits_{\alpha} a'_{\alpha}dx'_{\alpha}\) über, so sind die aus den Coefficienten der ursprünglichen und der transformirten Differentialausdrücke zu berechnenden Functionen \(J = \sum A_{\alpha\beta}a_{\alpha\beta}\) und \(J' = \sum A'_{\alpha\beta}a'_{\alpha\beta}\) bis auf eine Potenz der Substitutionsdeterminante \(|x_{\alpha\beta}|\) nicht identisch gleich, wie dies in der Algebra der Fall ist, sondern nur vermöge der Gleichungen \Go{de-q-F10-1-2}{(2.)}. Wenn daher \(J' = 0\) ist, so kann man nur schliessen, dass \(J\) vermöge der Gleichungen \Go{de-q-F10-1-2}{(2.)} (d. h. als Function von \(x'_1, \ldots x'_n\)) gleich Null ist. Da aber diese Gleichungen die Veränderlichkeit von \(x_1, \ldots x_n\) nicht beschränken, so muss \(J\) auch als Function dieser Variablen identisch verschwinden.}.

Ist \(m < n-2\), so ist das System \Go{de-q-F10-13-21}{(21.)} ein vollständiges, wenn die sämmtlichen Systeme (\(\beta\).) es sind. Aus dieser Bemerkung ergeben sich (Vgl. \emph{Deahna}, dieses Journal Bd. 20, S. 348) die Integrabilitätsbedingungen in folgender Form: Ist \(M\) von Null verschieden, und ist
\[\begin{vmatrix} a_1^{(1)} & \ldots & a_m^{(1)} & a_{\varrho}^{(1)} & a_{\sigma}^{(1)} \\ \dots & \dots & \dots & \dots & \dots \\ a_1^{(m)} & \ldots & a_m^{(m)} & a_{\varrho}^{(m)} & a_{\sigma}^{(m)} \\ U_1 & \ldots & U_m & U_{\varrho} & U_{\sigma} \\ V_1 & \ldots & V_m & V_{\varrho} & V_{\sigma} \end{vmatrix} = \sum\limits_{\alpha,\beta} A_{\alpha\beta}^{(\varrho\sigma)}U_{\alpha}V_{\beta},\] \NFolio{F10}{281}so muss\FA{q-F10-16-25}
\[\sum\limits_{\alpha,\beta} A_{\alpha\beta}^{(\varrho\sigma)}a_{\alpha\beta}^{(\mu)} = 0 \qquad (\mu = 1, \ldots m) \tag{25.}\]
sein, wo für \(\varrho\), \(\sigma\) alle verschiedenen Paare ungleicher Zahlen von \(m+1\) bis \(n\) zu setzen sind. Die linken Seiten der Gleichungen \Go{de-q-F10-16-25}{(25.)} sind die Quadratwurzeln aus den alternirenden Determinanten (\(\alpha\).).

\Head{\SecMark{F10-s17}{§ 17. Neue Ableitung der Integrabilitätsbedingungen}§. 17. Neue Ableitung der Integrabilitätsbedingungen.}
Die drei Formen, in denen wir die Integrabilitätsbedingungen aufgestellt haben, können auch in der folgenden, sehr einfachen Weise erhalten werden. Die Differentialgleichungen \Go{de-q-F10-13-21}{(21.)} bilden ein vollständiges System, wenn sich \(m\) unter einander unabhängige lineare Verbindungen ihrer linken Seiten bilden lassen, welche vollständige Differentiale sind,
\[df_{\lambda} = \sum\limits_{\mu} G_{\mu}^{(\lambda)}(a_1^{(\mu)}dx_1 + \ldots + a_n^{(\mu)}dx_n) \qquad (\lambda = 1, \ldots m).\]
Setzt man den sich daraus ergebenden Werth \(\frac{\partial f_{\lambda}}{\partial x_{\alpha}} = \sum\limits_{\mu} G_{\mu}^{(\lambda)}a_{\alpha}^{(\mu)}\) in die Gleichung (\(\beta\).) \Go{de-F10-s15}{§. 15} ein, so erhält man
\[a_{\alpha\beta} = \sum\limits_{\lambda,\mu} \left(G_{\mu}^{(\lambda)}a_{\alpha}^{(\mu)}\frac{\partial g_{\lambda}}{\partial x_{\beta}} - G_{\mu}^{(\lambda)}a_{\beta}^{(\mu)}\frac{\partial g_{\lambda}}{\partial x_{\alpha}}\right),\]
oder wenn man zur Abkürzung \(\sum\limits_{\lambda} G_{\mu}^{(\lambda)}\frac{\partial g_{\lambda}}{\partial x_{\alpha}} = b_{\alpha}^{(\mu)}\) setzt,\FA{q-F10-17-26}
\[a_{\alpha\beta} = \sum\limits_{\mu} (a_{\alpha}^{(\mu)}b_{\beta}^{(\mu)} - a_{\beta}^{(\mu)}b_{\alpha}^{(\mu)}). \tag{26.}\]

Daraus folgt \Sperr{erstens}, dass die bilineare Form
\[\sum\limits_{\alpha,\beta} a_{\alpha\beta}u_{\alpha}v_{\beta} = \sum\limits_{\mu} [(\sum\limits_{\alpha} a_{\alpha}^{(\mu)}u_{\alpha})(\sum\limits_{\beta} b_{\beta}^{(\mu)}v_{\beta}) - (\sum\limits_{\beta} a_{\beta}^{(\mu)}v_{\beta})(\sum\limits_{\alpha} b_{\alpha}^{(\mu)}u_{\alpha})]\]
verschwindet, wenn man für die Variablen irgend zwei Lösungen der Gleichungen \Go{de-q-F10-13-10}{(10.)} setzt.

Ist \Sperr{zweitens} \(B_1, \ldots B_n\) irgend eine Lösung dieser Gleichungen, ist also
\[a_1^{(\mu)}B_1 + \cdots + a_n^{(\mu)}B_n = 0, \qquad (\mu = 1, \ldots m), \tag{\(\alpha\).}\]
so ergiebt sich aus \Go{de-q-F10-17-26}{(26.)} \(\sum\limits_{\beta} a_{\alpha\beta}B_{\beta} = \sum\limits_{\mu} a_{\alpha}^{(\mu)}(\sum\limits_{\beta} b_{\beta}^{(\mu)}B_{\beta})\), oder wenn man \NFolio{F10}{282}\(\sum\limits_{\beta} b_{\beta}^{(\mu)} B_{\beta} = -B_{n+\mu}\) setzt,
\[\sum\limits_{\beta} a_{\alpha\beta} B_{\beta} + \sum\limits_{\mu} a_{\alpha}^{(\mu)} B_{n+\mu} = 0. \qquad (\alpha = 1, \ldots n) \tag{\(\beta\).}\]
Aus den Gleichungen \((\beta.)\) und \((\alpha.)\) lässt sich aber, wie in \Go{de-F10-s9}{§. 9}, schliessen, dass in der Determinante \Go{de-q-F10-15-24}{(24.)} alle partialen Determinanten \((2m+1)\)\textsuperscript{ten} Grades verschwinden.

Der \Sperr{dritten} Form der Integrabilitätsbedingungen wollen wir eine mehr symmetrische Gestalt geben. Seien \(U_{\alpha}^{(\nu)}\) \((\alpha = 1,\penalty300  \ldots n; \nu = 1,\penalty300  \ldots n-m-2)\) willkürliche Grössen und sei
\[\begin{vmatrix} a_1^{(1)} & \ldots & a_n^{(1)} \\ \dots & \dots & \dots \\ a_1^{(m)} & \ldots & a_n^{(m)} \\ U_1^{(1)} & \ldots & U_n^{(1)} \\ \dots & \dots & \dots \\ U_1^{(n-m-2)} & \ldots & U_n^{(n-m-2)} \\ U_1 & \ldots & U_n \\ V_1 & \ldots & V_n \end{vmatrix} = \sum A_{\alpha\beta} U_{\alpha} V_{\beta}.\]
Da diese Determinante verschwindet, wenn man \(U_1, \ldots U_n\) gleich \(a_1^{(\mu)}, \ldots a_n^{(\mu)}\) setzt, so ist identisch \(\sum\limits_{\alpha,\beta} A_{\alpha\beta} a_{\alpha}^{(\mu)} V_{\beta} = 0\) und daher
\[\sum\limits_{\alpha} A_{\alpha\beta} a_{\alpha}^{(\mu)} = 0 \quad \text{und ebenso} \quad \sum\limits_{\beta} A_{\alpha\beta} a_{\beta}^{(\mu)} = 0.\]

Wenn man daher die Gleichung \Go{de-q-F10-17-26}{(26.)} mit \(A_{\alpha\beta}\) multiplicirt und nach \(\alpha\) und \(\beta\) summirt, so erhält man\FA{q-F10-17-25s}
\[\sum A_{\alpha\beta} a_{\alpha\beta} = 0. \tag{25*.}\]

Die linke Seite dieser Gleichung ist eine ganze Function der willkürlichen Grössen \(U_{\alpha}^{(\nu)}\). Da ihre Coefficienten einzeln verschwinden müssen, so fasst die Gleichung \Go{de-q-F10-17-25s}{(25*.)} die sämmtlichen Gleichungen \Go{de-q-F10-16-25}{(25.)} in eine zusammen.

Nach \Go{de-F10-s3}{§. 3} kann man stets zwei Lösungen der Gleichungen \Go{de-q-F10-13-10}{(10.)} so bestimmen, dass
\[A_{\alpha\beta} = A_{\alpha} B_{\beta} - A_{\beta} B_{\alpha}\]
ist, eine Bemerkung, mittelst deren sich die dritte Form der Integrabilitätsbedingungen unmittelbar auf die erste zurückführen lässt.

\NFolio{F10}{283}\Head{\SecMark{F10-s18}{§ 18. Eigenschaften vollständiger Systeme}§. 18. Eigenschaften vollständiger Systeme.}
Die Gleichungen
\[f_1 = \alpha_1, \ldots f_m = \alpha_m \tag{\(\alpha\).}\]
sind \(m\) verschiedene Integrale des vollständigen Systems \Go{de-q-F10-13-21}{(21.)}, wenn \(df_1, \ldots df_m\) \(m\) unabhängige lineare Verbindungen der Differentialausdrücke \Go{de-q-F10-13-21}{(21.)} oder die letzteren \(m\) unabhängige Verbindungen der ersteren sind. Folglich verhalten sich die Determinanten \(m\)\textsuperscript{ten} Grades der Coefficienten \(a_{\alpha}^{(\mu)}\), wie die entsprechenden Determinanten \(m\)\textsuperscript{ten} Grades der Ableitungen \(\frac{\partial f_{\mu}}{\partial x_{\alpha}}\), und eine solche Determinante des einen Systems, z. B. \(\sum \pm \frac{\partial f_1}{\partial x_1} \cdots \frac{\partial f_m}{\partial x_m}\), verschwindet oder nicht, je nachdem die entsprechende des andern \(\sum \pm a_1^{(1)} \ldots a_m^{(m)}\) Null ist oder nicht. Ist ferner \(k < m\), so ist eine aus den Elementen von irgend \(k\) Colonnen des einen der beiden Elementensysteme \(a_{\alpha}^{(\mu)}\) oder \(\frac{\partial f_{\mu}}{\partial x_{\alpha}}\) gebildete partiale Determinante \(k\)\textsuperscript{ten} Grades eine homogene lineare Verbindung derjenigen partialen Determinanten \(k\)\textsuperscript{ten} Grades, welche sich aus den entsprechenden \(k\) Colonnen des andern Systems bilden lassen. Es müssen also alle Determinanten \(k\)\textsuperscript{ten} Grades, die sich aus \(k\) Colonnen des einen Systems, etwa
\[\frac{\partial f_{\mu}}{\partial x_1} \cdots \frac{\partial f_{\mu}}{\partial x_k} \qquad (\mu = 1, \ldots m) \tag{\(\beta\).}\]
bilden lassen, verschwinden oder nicht, je nachdem alle Determinanten \(k\)\textsuperscript{ten} Grades, die sich aus den entsprechenden \(k\) Colonnen des andern Systems
\[a_1^{(\mu)} \ldots a_k^{(\mu)} \qquad (\mu = 1, \ldots m) \tag{\(\gamma\).}\]
bilden lassen, Null sind oder nicht.

Da die Functionen \(f_1, \ldots f_m\) der Variablen \(x_1, \ldots x_n\) unabhängig sind, so müssen sie auch, als Functionen gewisser \(m\) dieser Veränderlichen betrachtet, unabhängig sein. Nach solchen \(m\) Variablen lassen sich die Gleichungen \((\alpha.)\) auflösen. Es kann aber sein, dass es Gruppen von \(m\) Variablen giebt, in Bezug auf welche jene Functionen nicht unabhängig sind, es kann sogar der Fall eintreten, dass es Gruppen von \(k\) \((< m)\) Variablen giebt, in Bezug auf welche keine \(k\) jener Functionen unabhängig sind, nach \NFolio{F10}{284}welchen sich also die Gleichungen \((\alpha.)\) nicht auflösen lassen. Eine solche Gruppe bilden \(x_1, \ldots x_k\) oder nicht, je nachdem in dem System \((\beta.)\), und folglich auch in dem System \((\gamma.)\), alle Determinanten \(k\)\textsuperscript{ten} Grades verschwinden oder nicht. \(m\) verschiedene Integrale \((\alpha.)\) der Differentialgleichungen \Go{de-q-F10-13-21}{(21.)} lassen sich also nach \(k (\leq m)\) Variablen auflösen oder nicht, je nachdem sich die Differentialgleichungen nach den Differentialen dieser \(k\) Variablen auflösen lassen oder nicht.

Betrachten wir jetzt \(m+k\) unabhängige Differentialgleichungen
\[b_1^{(\lambda)} dx_1 + \cdots + b_{n+k}^{(\lambda)} dx_{n+k} = 0 \qquad (\lambda = 1, \ldots m+k) \tag{\(\delta\).}\]
zwischen \(n+k\) Variablen, die sich nach \(dx_{n+1}, \ldots dx_{n+k}\) auflösen lassen. Aus ihnen kann man durch Elimination dieser Differentiale genau \(m\) unabhängige Differentialgleichungen herleiten, welche \(dx_{n+1}, \ldots dx_{n+k}\) nicht enthalten. Wir wollen nun annehmen, dass sich aus \((\delta.)\) \(m\) verschiedene Differentialgleichungen zusammensetzen lassen, welche nicht nur von jenen Differentialen, sondern auch von den Variablen \(x_{n+1}, \ldots x_{n+k}\) selbst frei sind. Die Gleichungen \((\delta.)\) lassen sich dann durch \(m+k\) Verbindungen von der Form
\[a_1^{(\mu)} dx_1 + \cdots + a_n^{(\mu)} dx_n = 0 \qquad (\mu = 1, \ldots m), \tag{\(\varepsilon\).}\]
\[a_1^{(m+\varkappa)} dx_1 + \cdots + a_n^{(m+\varkappa)} dx_n = dx_{n+\varkappa} \qquad (\varkappa = 1, \ldots k) \tag{\(\zeta\).}\]
ersetzen, in denen die Coefficienten \(a_{\alpha}^{(\mu)}\) die Variablen \(x_{n+1}, \ldots x_{n+k}\) nicht mehr enthalten. Ich behaupte nun, dass die \(m\) Differentialgleichungen \((\varepsilon.)\) für sich ein vollständiges System bilden. Ist
\[a_1 dx_1 + \cdots + a_n dx_n = 0\]
irgend eine dieser Gleichungen oder eine von \(x_{n+1}, \ldots x_{n+k}\) freie lineare Verbindung derselben, so verschwindet ihre bilineare Covariante
\[W = \sum a_{\alpha\beta} u_{\alpha} v_{\beta}\]
für jedes Paar von Lösungen der \(m+k\) linearen Gleichungen
\[a_1^{(\mu)} u_1 + \cdots + a_n^{(\mu)} u_n = 0 \qquad (\mu = 1, \ldots m), \tag{\(\eta\).}\]
\[a_1^{(m+\varkappa)} u_1 + \cdots + a_n^{(m+\varkappa)} u_n = u_{n+\varkappa} \qquad (\varkappa = 1, \ldots k). \tag{\(\vartheta\).}\]
Nun kommen aber in \(W\) nur die ersten \(n\) Variablen jeder Reihe vor, und bei der Auflösung der \(m+k\) Gleichungen kann man die Werthe der ersten \(n\) Unbekannten allein aus den \(m\) Gleichungen \((\eta.)\) entnehmen, da sich aus \NFolio{F10}{285}\((\vartheta.)\) stets passende zugehörige Werthe für \(u_{n+1}, \ldots u_{n+k}\) ergeben. Da also \(W\) für irgend zwei Lösungen der Gleichungen \((\eta.)\) verschwindet, so bilden die \(m\) Differentialgleichungen \((\varepsilon.)\) ein vollständiges System. Weil sie von \(x_{n+1}, \ldots x_{n+k}\) frei sind, brauchen auch ihre Integrale \((\alpha.)\) diese Variablen nicht zu enthalten.

\emph{Wenn sich aus einem vollständigen System von \(m+k\) unabhängigen Differentialgleichungen \(m\) unabhängige Differentialgleichungen ableiten lassen, welche \(k\) Variable nicht enthalten, und wenn sich die gegebenen Differentialgleichungen nach den Differentialen dieser \(k\) Variablen auflösen lassen, so haben sie \(m\) verschiedene Integrale, welche diese \(k\) Variablen nicht enthalten.}

Machen wir jetzt die weitere Annahme, dass die Coefficienten der Differentialgleichungen \((\zeta.)\) die Variablen \(x_{n+1}, \ldots x_{n+k}\) auch nicht enthalten, so lassen sich nach Integration der Differentialgleichungen \((\varepsilon.)\) die Gleichungen \((\zeta.)\) einzeln durch Ausführung von Quadraturen integriren. Denn sei \(x\) irgend eine der Variablen \(x_{n+1}, \ldots x_{n+k}\) (oder eine lineare Verbindung derselben mit constanten Coefficienten) und sei
\[a_1 dx_1 + \cdots + a_n dx_n - dx = 0 \tag{\(\iota\).}\]
irgend eine der Differentialgleichungen \((\zeta.)\) (oder eine Verbindung). Da \((\varepsilon.)\) und \((\zeta.)\) zusammen ein vollständiges System bilden, so muss die bilineare Covariante von \((\iota.)\)
\[\sum a_{\alpha\beta} u_{\alpha} v_{\beta},\]
in welcher die Veränderlichen \(u_{n+1}, \ldots u_{n+k}\); \(v_{n+1}, \ldots v_{n+k}\) nicht vorkommen, gleich Null sein, wenn für die Variablen irgend zwei Lösungen der Gleichungen \((\eta.)\) und \((\vartheta.)\), oder, was dasselbe sagt, nur der Gleichungen \((\eta.)\) gesetzt werden.

Sind \(t_1, \ldots t_{n-m}\) Functionen von \(x_1, \ldots x_n\), welche zusammen mit \(f_1, \ldots f_m\) \(n\) unabhängige Functionen von \(x_1, \ldots x_n\) bilden, so sind auch \(x_1, \ldots x_n\) Functionen von \(t_1, \ldots t_{n-m}\), \(f_1, \ldots f_m\). Bezeichnet man mit \(x_{\alpha}^{(\nu)}\) das, was aus \(\frac{\partial x_{\alpha}}{\partial t_{\nu}}\) wird, wenn man darin \(x_1, \ldots x_n\) als Variable einführt, so sind nach \Go{de-F10-s14}{§. 14}\textsuperscript{\emph{a}}.\Fn{pag. 273; in der Ueberschrift des Paragraphen pag. 272 steht fälschlich \Go{de-F10-s15}{§. 15} statt \Go{de-F10-s14}{§. 14}\textsuperscript{\emph{a}}.}
\[x_1^{(\nu)}, \ldots x_n^{(\nu)} \qquad (\nu = 1, \ldots n-m)\]
\(n-m\) Lösungen der Gleichungen \((\eta.)\). Daher ist
\[\sum\limits_{\alpha,\beta} a_{\alpha\beta} x_{\alpha}^{(\varrho)} x_{\beta}^{(\sigma)} = 0,\] \NFolio{F10}{286}und folglich ist auch, wenn man \(x_1, \ldots x_n\) durch \(t_1,\penalty300  \ldots t_{n-m},\penalty300  f_1,\penalty300  \ldots f_m\) ausdrückt,
\[0 = \sum\limits_{\alpha,\beta} a_{\alpha\beta} \frac{\partial x_\alpha}{\partial t_\varrho} \frac{\partial x_\beta}{\partial t_\sigma} = \frac{\partial}{\partial t_\sigma} \left( \sum\limits_{\alpha} a_\alpha \frac{\partial x_\alpha}{\partial t_\varrho} \right) - \frac{\partial}{\partial t_\varrho} \left( \sum\limits_{\alpha} a_\alpha \frac{\partial x_\alpha}{\partial t_\sigma} \right).\]

Mithin ist
\[\sum\limits_{\nu} \left( \sum\limits_{\alpha} a_\alpha \frac{\partial x_\alpha}{\partial t_\nu} \right) dt_\nu\]
das vollständige Differential einer Function \(\psi(t_1,\penalty300  \ldots t_{n-m},\penalty300  f_1,\penalty300  \ldots f_m) = \varphi(x_1,\penalty300  \ldots x_n)\), falls bei der Differentiation \(f_1, \ldots f_m\) als Constante betrachtet werden, also gleich
\[\sum\limits_{\nu} \frac{\partial \psi}{\partial t_\nu} dt_\nu = d\varphi - \sum\limits_{\mu} \frac{\partial \psi}{\partial f_\mu} df_\mu,\]
und daher ist
\[a_1 dx_1 + \cdots + a_n dx_n - dx = g_1 df_1 + \cdots + g_m df_m + d(\varphi - x),\]
wo
\[g_\mu = \sum\limits_{\alpha} a_\alpha \frac{\partial x_\alpha}{\partial f_\mu} - \frac{\partial \psi}{\partial f_\mu}\]
ist. Folglich ist \(x - \varphi = \alpha\) ein Integral der Differentialgleichungen (\(\delta\).). Dasselbe wird nach Ermittlung der Integrale (\(\alpha\).) der Differentialgleichungen (\(\varepsilon\).) durch eine Quadratur gefunden. (Vgl. \emph{Natani}, dieses Journal, Bd. 58, S. 305.)

\Head{\SecMark{F10-s19}{§ 19. Beispiel eines vollständigen Systems}§. 19.}
\Head{Beispiel eines vollständigen Systems.}
\emph{Sind \(a_1, \ldots a_n\) irgend \(n\) Functionen von \(x_1, \ldots x_n\) und ist}
\[a_{\alpha\beta} = \frac{\partial a_\alpha}{\partial x_\beta} - \frac{\partial a_\beta}{\partial x_\alpha},\]
\emph{so bilden die Differentialgleichungen}\FA{q-F10-19-27}
\[a_{\alpha 1} dx_1 + \cdots + a_{\alpha n} dx_n = 0 \qquad (\alpha = 1, \ldots n) \tag{27.}\]
\emph{ein vollständiges System.}

Da dies für den Fall, dass die Determinante \(n\)\textsuperscript{ten} Grades \(|a_{\alpha\beta}|\) von Null verschieden ist, sich von selbst versteht, so nehmen wir an, in derselben sei \(m\) der höchste Grad nicht verschwindender Unterdeterminanten. Dann enthält das System \Go{de-q-F10-19-27}{(27.)} \(m\) unabhängige und \(n-m\) überzählige Differentialgleichungen. Sind
\[A_1, \ldots A_n; \quad B_1, \ldots B_n\]
irgend zwei Lösungen der linearen Gleichungen
\[a_{\alpha 1} u_1 + \cdots + a_{\alpha n} u_n = 0 \qquad (\alpha = 1, \ldots n), \tag{\(\alpha\).}\]
so ergiebt sich durch Differentiation von
\[\sum\limits_{\beta} a_{\alpha\beta} B_\beta = 0\] \NFolio{F10}{287}nach \(x_\gamma\) die Gleichung
\[\sum\limits_{\beta} \left( \frac{\partial a_{\alpha\beta}}{\partial x_\gamma} B_\beta + a_{\alpha\beta} \frac{\partial B_\beta}{\partial x_\gamma} \right) = 0.\]
Durch Multiplication mit \(A_\alpha\) und Summation nach \(\alpha\) erhält man daraus, weil
\[\sum\limits_{\alpha} a_{\alpha\beta} A_\alpha = 0\]
ist, die Relation
\[\sum\limits_{\alpha,\beta} \frac{\partial a_{\alpha\beta}}{\partial x_\gamma} A_\alpha B_\beta = 0,\]
welche mit Hülfe der Identität
\[\frac{\partial a_{\alpha\beta}}{\partial x_\gamma} + \frac{\partial a_{\beta\gamma}}{\partial x_\alpha} + \frac{\partial a_{\gamma\alpha}}{\partial x_\beta} = 0\]
auf die Form
\[\sum\limits_{\alpha,\beta} \left( \frac{\partial a_{\gamma\alpha}}{\partial x_\beta} - \frac{\partial a_{\gamma\beta}}{\partial x_\alpha} \right) A_\alpha B_\beta = 0\]
gebracht werden kann. Die bilinearen Covarianten der Differentialgleichungen \Go{de-q-F10-19-27}{(27.)}
\[W_\gamma = \sum\limits_{\alpha,\beta} \left( \frac{\partial a_{\gamma\alpha}}{\partial x_\beta} - \frac{\partial a_{\gamma\beta}}{\partial x_\alpha} \right) u_\alpha v_\beta \qquad (\gamma = 1, \ldots n)\]
verschwinden also, wenn für die Variablen irgend zwei Lösungen der Gleichungen (\(\alpha\).) gesetzt werden, und folglich ist das System \Go{de-q-F10-19-27}{(27.)} ein vollständiges.

Ueber die Beziehungen, in denen die Integrale der Differentialgleichungen \Go{de-q-F10-19-27}{(27.)} zu der Differentialgleichung \Go{de-q-F10-15-22}{(22.)} stehen, werden wir später handeln (\Go{de-F10-s27}{§. 27}).

\Head{\SecMark{F10-s20}{§ 20. Ueber unvollständige Systeme linearer Differentialgleichungen erster Ordnung}§. 20.}
\Head{Ueber unvollständige Systeme linearer Differentialgleichungen erster Ordnung.}
Ich schliesse diesen Abschnitt mit einigen Bemerkungen über unvollständige Systeme totaler Differentialgleichungen. Nimmt man zu den Differentialgleichungen \Go{de-q-F10-13-21}{(21.)}, die den Integrabilitätsbedingungen nicht genügen mögen, noch \(n-m-1\) Differentialgleichungen hinzu (am einfachsten ist es, die vollständigen Differentiale von \(n-m-1\) willkürlichen Functionen gleich Null zu setzen), welche zusammen mit \Go{de-q-F10-13-21}{(21.)} \(n-1\) unabhängige Differentialgleichungen bilden, so ist das so erhaltene System ein vollständiges. Es kann aber sein, dass das System \Go{de-q-F10-13-21}{(21.)} schon durch weniger als \(n-m-1\) Gleichungen zu einem vollständigen ergänzt werden kann. Ist \(r-m\) \((r \leq n-1)\) die kleinste Anzahl von Differentialgleichungen, welche dies leisten, so giebt es \(r\) Combinationen, \(df_1, \ldots df_r\) der \(m\) Differentialausdrücke \Go{de-q-F10-13-21}{(21.)} \NFolio{F10}{288}und der \(r-m\) sie ergänzenden, welche vollständige Differentiale sind; folglich lassen sich auch umgekehrt die Differentialausdrücke \Go{de-q-F10-13-21}{(21.)} aus \(df_1, \ldots df_r\) linear zusammensetzen
\[a_1^{(\mu)} dx_1 + \cdots + a_n^{(\mu)} dx_n = g_1^{(\mu)} df_1 + \cdots + g_r^{(\mu)} df_r,\]
und es ist klar, dass sie sich insgesammt nicht aus weniger vollständigen Differentialen zusammensetzen lassen. Die Aufgabe der Integration eines unvollständigen Systems besteht darin, die Integrale eines vollständigen Systems zu ermitteln, zu welchem jenes durch die möglich kleinste Anzahl von Gleichungen ergänzt ist\Fn{Nach \Go{de-F10-s13}{§. 13} heisst \(f = \alpha\) ein Integral des (vollständigen oder unvollständigen) Systems \Go{de-q-F10-13-21}{(21.)}, wenn \(df\) eine lineare Combination der Differentialausdrücke \Go{de-q-F10-13-21}{(21.)} ist. Die Integrale (in diesem Sinne) werden als simultane Lösungen der partiellen Differentialgleichungen \Go{de-q-F10-13-23}{(23.)} gefunden. In einem anderen Sinne von Integralen des unvollständigen Systems \Go{de-q-F10-13-21}{(21.)} zu sprechen, also etwa jede der Gleichungen \(f_1 = \alpha_1, \ldots f_r = \alpha_r\) \emph{ein} Integral zu nennen, halte ich nicht für zweckmässig. Dagegen werde ich sagen, die Differentialgleichungen \Go{de-q-F10-13-21}{(21.)} werden durch die endlichen Gleichungen \(f_1 = \alpha_1, \ldots f_r = \alpha_r\) integrirt.}.

Die Differentialgleichungen \Go{de-q-F10-13-21}{(21.)} verbunden mit \(df_1 = 0, \ldots df_r = 0\) bilden ein vollständiges System, welches \(r\) unabhängige und \(m\) überzählige Gleichungen enthält. Ist daher \Go{de-q-F10-15-22}{(22.)} irgend einer der Differentialausdrücke \Go{de-q-F10-13-21}{(21.)} oder eine lineare Verbindung derselben, und ist
\[a_{\alpha\beta} = \frac{\partial a_\alpha}{\partial x_\beta} - \frac{\partial a_\beta}{\partial x_\alpha},\]
so müssen nach \Go{de-q-F10-15-24s}{(24*.)} in der Determinante\FA{q-F10-20-28}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1^{(1)} & \ldots & a_1^{(m)} & \frac{\partial f_1}{\partial x_1} & \cdots & \frac{\partial f_r}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n^{(1)} & \ldots & a_n^{(m)} & \frac{\partial f_1}{\partial x_n} & \cdots & \frac{\partial f_r}{\partial x_n} \\ -a_1^{(1)} & \ldots & -a_n^{(1)} & 0 & \ldots & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -a_1^{(m)} & \ldots & -a_n^{(m)} & 0 & \ldots & 0 & 0 & \ldots & 0 \\ -\frac{\partial f_1}{\partial x_1} & \cdots & -\frac{\partial f_1}{\partial x_n} & 0 & \ldots & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -\frac{\partial f_r}{\partial x_1} & \cdots & -\frac{\partial f_r}{\partial x_n} & 0 & \ldots & 0 & 0 & \ldots & 0 \end{vmatrix} \tag{28.}\]
alle partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades verschwinden\Fn{Die bilinearen Covarianten der Differentialausdrücke \Go{de-q-F10-13-21}{(21.)} verschwinden in diesem Falle nur für je zwei von gewissen \(n-r\) unabhängigen Lösungen der linearen Gleichungen \Go{de-q-F10-13-10}{(10.)}.}. Nimmt \NFolio{F10}{289}man also für \Go{de-q-F10-15-22}{(22.)} die allgemeinste Combination der Differentialausdrücke \Go{de-q-F10-13-21}{(21.)}, und ist dann in der Determinante \Go{de-q-F10-15-24}{(24.)}, die eine partiale Determinante von \Go{de-q-F10-20-28}{(28.)} ist, \(2s\) der höchste Grad nicht verschwindender Unterdeterminanten, so kann \(r\) nicht kleiner als \(s\) sein. Für den Fall \(m = 1\) wird im folgenden Abschnitte bewiesen werden, dass \(r\) wirklich gleich \(s\) ist.

Wenn es umgekehrt möglich ist, \(r\) unabhängige Functionen \(f_1, \ldots f_r\) so zu bestimmen, dass in der Determinante \Go{de-q-F10-20-28}{(28.)} alle partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades verschwinden, so sind auch die Hauptunterdeterminanten \((2r+2)\)\textsuperscript{ten} Grades Null, z. B. ist, wenn \(\alpha,\penalty300  \beta,\penalty300  \ldots \varepsilon\) irgend \(r+1\) der Zahlen von 1 bis \(n\) bedeuten,
\[\begin{vmatrix} a_{\alpha\alpha} & \ldots & a_{\alpha\varepsilon} & a_\alpha^{(\mu)} & \frac{\partial f_1}{\partial x_\alpha} & \cdots & \frac{\partial f_r}{\partial x_\alpha} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varepsilon\alpha} & \ldots & a_{\varepsilon\varepsilon} & a_\varepsilon^{(\mu)} & \frac{\partial f_1}{\partial x_\varepsilon} & \cdots & \frac{\partial f_r}{\partial x_\varepsilon} \\ -a_\alpha^{(\mu)} & \ldots & -a_\varepsilon^{(\mu)} & 0 & 0 & \ldots & 0 \\ -\frac{\partial f_1}{\partial x_\alpha} & \cdots & -\frac{\partial f_1}{\partial x_\varepsilon} & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -\frac{\partial f_r}{\partial x_\alpha} & \cdots & -\frac{\partial f_r}{\partial x_\varepsilon} & 0 & 0 & \ldots & 0 \end{vmatrix} = \begin{vmatrix} a_\alpha^{(\mu)} & \ldots & a_\varepsilon^{(\mu)} \\ \frac{\partial f_1}{\partial x_\alpha} & \cdots & \frac{\partial f_1}{\partial x_\varepsilon} \\ \dots & \dots & \dots \\ \frac{\partial f_r}{\partial x_\alpha} & \cdots & \frac{\partial f_r}{\partial x_\varepsilon} \end{vmatrix}^2 = 0.\]
Es verschwinden also in dem Elementensysteme
\[\begin{array}{ccc} a_1^{(\mu)} & \ldots & a_n^{(\mu)} \\ \frac{\partial f_1}{\partial x_1} & \cdots & \frac{\partial f_1}{\partial x_n} \\ \dots & \dots & \dots \\ \frac{\partial f_r}{\partial x_1} & \cdots & \frac{\partial f_r}{\partial x_n} \end{array}\]
alle Determinanten \((r+1)\)\textsuperscript{ten} Grades, und daher sind die \(r+1\) Ausdrücke
\[\sum\limits_{\alpha} a_\alpha^{(\mu)} dx_\alpha, \quad \sum\limits_{\alpha} \frac{\partial f_1}{\partial x_\alpha} dx_\alpha, \quad \ldots \quad \sum\limits_{\alpha} \frac{\partial f_r}{\partial x_\alpha} dx_\alpha\]
nicht unabhängig. Da aber die \(r\) letzten es sind, so lässt sich der erste aus ihnen linear zusammensetzen\Fn{Aus der Annahme, die unabhängigen Functionen \(f_1, \ldots f_r\) lassen sich so bestimmen, dass in der Determinante \Go{de-q-F10-20-28}{(28.)} alle partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades verschwinden, würde sich diese Folgerung auch dann ziehen lassen, wenn das Zeichen \(a_{\alpha\beta}\) nicht die oben vorausgesetzte Bedeutung hätte, sondern eine ganz willkürliche Grösse bezeichnete. Vgl. \Go{de-F10-s23}{§. 23}, Anm. II.}
\[a_1^{(\mu)} dx_1 + \cdots + a_n^{(\mu)} dx_n = g_1^{(\mu)} df_1 + \cdots + g_r^{(\mu)} df_r.\]

\ShortRule
\NFolio{F10}{290}\Head{\SecMark{F10-h957}{Ueber die Transformation linearer Differentialausdrücke erster Ordnung}Ueber die Transformation linearer Differentialausdrücke erster Ordnung.}
\Head{\SecMark{F10-s21}{§ 21. Die Invariante p}§. 21.}
\Head{Die Invariante \(p\).}
Nach diesen Vorbereitungen wenden wir uns jetzt zu dem eigentlichen Gegenstande unserer Untersuchung, der Lösung des in \Go{de-F10-s1}{§. 1} aufgestellten Problems. Dabei werde ich mich so wenig wie möglich auf die Entwickelungen in den \Go{de-F10-s6}{§§. 6}--\Go{de-F10-s11}{11} stützen, und sie mehr als Parallele denn als Grundlage benutzen.

In \Go{de-F10-s2}{§. 2} ist gezeigt, dass zwei Differentialausdrücke \Go{de-q-F10-1-4}{(4.)} nur dann aequivalent sein können, wenn die Formen \Go{de-q-F10-2-7}{(7.)} und \Go{de-q-F10-2-8}{(8.)} aequivalent sind. Dazu ist aber nach \Go{de-F10-s7}{§. 7} erforderlich, dass in der Determinante \Go{de-q-F10-7-15}{(15.)} der bilinearen Covariante \(W\) des Differentialausdrucks \Go{de-q-F10-1-1}{(1.)} der höchste Grad nicht verschwindender Unterdeterminanten \(m\) derselbe sei, wie in der Determinante der bilinearen Covariante \(W'\) des transformirten Differentialausdrucks \Go{de-q-F10-1-1s}{(1*.)}\Fn{Zunächst kann man zwar nur schliessen: Unter der Voraussetzung, dass die Variablen \(x'_1, \ldots x'_n\) mittelst der Gleichungen \Go{de-q-F10-1-2s}{(2.*)} durch \(x_1, \ldots x_n\) ausgedrückt werden, verschwinden in der Determinante \(\sum \pm a'_{11}, \ldots a'_{nn}\) alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades. Eine Function von \(n\) unabhängigen Veränderlichen aber, welche verschwindet, wenn für dieselben \(n\) neue unabhängige Veränderliche eingeführt werden, muss identisch Null sein.}.

Wenn der Differentialausdruck \Go{de-q-F10-1-1}{(1.)} durch die Substitution \Go{de-q-F10-1-2}{(2.)} in \Go{de-q-F10-1-1s}{(1.*)} übergeht, so verwandelt sich der Differentialausdruck \(x_0 \sum a_\alpha dx_\alpha\) durch die nämliche Substitution, verbunden mit \(x_0 = x'_0\), in \(x'_0 \sum a'_\alpha dx'_\alpha\). Daher muss auch für die Determinante der bilinearen Covariante dieses Differentialausdrucks
\[\begin{vmatrix} x_0 a_{11} & \ldots & x_0 a_{1n} & a_1 \\ \dots & \dots & \dots & \dots \\ x_0 a_{n1} & \ldots & x_0 a_{nn} & a_n \\ -a_1 & \ldots & -a_n & 0 \end{vmatrix}\]
der höchste Grad nicht verschwindender Unterdeterminanten invariant sein, welches auch der Werth von \(x_0\) sei. Da aber, wie leicht zu sehen, in jeder partialen Determinante eine Potenz von \(x_0\) als Factor heraustritt, so genügt es, die unbestimmte Grösse \(x_0 = 1\) zu setzen.

\NFolio{F10}{291}Die beiden gefundenen Invarianten, die höchsten Grade der in \Go{de-q-F10-7-15}{(15.)} und \Go{de-q-F10-7-16}{(16.)} nicht verschwindenden Unterdeterminanten, lassen sich, wie in \Go{de-F10-s7}{§. 7}, durch eine, ihr arithmetisches Mittel \(p\), ersetzen. Auch hier wird es sich zeigen, dass die Uebereinstimmung der Invariante \(p\) nicht nur eine nothwendige, sondern auch die hinreichende Bedingung für die Aequivalenz zweier Differentialausdrücke ist. Nennt man also die Gesammtheit der Differentialausdrücke, in die sich ein bestimmter transformiren lässt, eine \emph{Klasse} von Differentialausdrücken, so können wir alle Ausdrücke von der Invariante \(p\) zur \(p\)\textsuperscript{ten} Klasse rechnen.

Auch hier wird sich die Nothwendigkeit herausstellen, die Differentialausdrücke von gerader und von ungerader Klasse getrennt zu behandeln. Die Kriterien, mittelst deren man diese beiden Fälle von einander unterscheiden kann, sind in \Go{de-F10-s7}{§. 7} ausführlich entwickelt\Fn{Es sind also diese Kriterien an die Stelle der von \emph{Clebsch} (Bd. 60, S. 218) angegebenen zu setzen, welche nach \Go{de-F10-s4}{§. 4}, Satz IV nicht richtig sein können.}. Um aber Wiederholungen zu vermeiden, werde ich zunächst die Differentialausdrücke gerader und ungerader Klasse zusammen betrachten, wenngleich die folgenden Untersuchungen nur für den Fall einer geraden Invariante zum Ziele führen.

\Head{\SecMark{F10-s22}{§ 22. Die zugehörigen partiellen Differentialgleichungen}§. 22.}
\Head{Die zugehörigen partiellen Differentialgleichungen.}
Ich setze voraus, dass in der alternirenden Determinante \Go{de-q-F10-7-16}{(16.)} \(m = 2r\) der höchste Grad nicht verschwindender Unterdeterminanten ist. In der Determinante \Go{de-q-F10-7-15}{(15.)} kann dann nach \Go{de-F10-s7}{§. 7} dieser Grad nur einen der beiden Werthe \(2r\) oder \(2r-2\) haben. Im ersten Fall ist die Invariante \(p\) gerade \((2r)\), im anderen ungerade \((2r-1)\).

Wenn die Substitution \Go{de-q-F10-1-2}{(2.)} gegeben ist, so kann man zu jeder Function \(f(x_1, \ldots x_n)\) die transformirte Function \(f'(x'_1, \ldots x'_n)\) berechnen. Umgekehrt kann man aber auch, falls man eine hinreichende Anzahl von Functionen \(f\) aufzufinden vermag, zu denen man ohne Kenntniss der Substitution \Go{de-q-F10-1-2}{(2.)} die transformirten Functionen \(f'\) anzugeben im Stande ist, die Gleichungen \(f = f'\) zur Ermittlung der Substitution \Go{de-q-F10-1-2}{(2.)} benutzen. Zu solchen Functionen gelangt man durch folgende Ueberlegung.

Sind \(z_1, \ldots z_k\) Functionen von \(x_1, \ldots x_n\), welche durch die Substitution \Go{de-q-F10-1-2}{(2.)} in \(z'_1, \ldots z'_k\) übergehen, so verwandelt sich der Differentialausdruck\NFolio{F10}{292}
\[x_0 \sum a_\alpha dx_\alpha + x_{n+1} dz_1 + \cdots + x_{n+k} dz_k = \sum b_\gamma dx_\gamma\]
durch jene Substitution, verbunden mit
\[x_0 = x'_0, \quad x_{n+\varkappa} = x'_{n+\varkappa} \qquad (\varkappa = 1, \ldots k)\]
in
\[x'_0 \sum a'_\alpha dx'_\alpha + x'_{n+1} dz'_1 + \cdots + x'_{n+k} dz'_k.\]
Setzt man also
\[b_{\alpha\beta} = \frac{\partial b_\alpha}{\partial x_\beta} - \frac{\partial b_\beta}{\partial x_\alpha},\]
so muss in der Determinante
\[\sum \pm b_{00} b_{11} \ldots b_{nn} b_{n+1,n+1} \ldots b_{n+k,n+k} \tag{\(\alpha\).}\]
der höchste Grad nicht verschwindender Unterdeterminanten invariant sein.

Nun ist aber, wenn \(\alpha, \beta\) Zahlen von 1 bis \(n\), und \(\varkappa, \lambda\) Zahlen von 1 bis \(k\) bedeuten,
\[b_0 = 0, \; b_\alpha = x_0 a_\alpha + x_{n+1} \frac{\partial z_1}{\partial x_\alpha} + \cdots + x_{n+k} \frac{\partial z_k}{\partial x_\alpha}, \; b_{n+\varkappa} = 0,\]
und daher
\[b_{\alpha\beta} = x_0 a_{\alpha\beta}, \; b_{\alpha 0} = a_\alpha, \; b_{\alpha,n+\lambda} = \frac{\partial z_\lambda}{\partial x_\alpha}, \; b_{n+\varkappa,0} = b_{n+\varkappa,n+\lambda} = 0. \tag{\(\beta\).}\]

Da folglich in jeder partialen Determinante von (\(\alpha\).) eine Potenz von \(x_0\) als Factor heraustritt, so genügt es, \(x_0 = 1\) zu setzen.

Es muss also in der Determinante
\[\begin{vmatrix} a_{11} & \cdots & a_{1n} & a_1 & \frac{\partial z_1}{\partial x_1} & \cdots & \frac{\partial z_k}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \cdots & a_{nn} & a_n & \frac{\partial z_1}{\partial x_n} & \cdots & \frac{\partial z_k}{\partial x_n} \\ -a_1 & \cdots & -a_n & 0 & 0 & \cdots & 0 \\ -\frac{\partial z_1}{\partial x_1} & \cdots & -\frac{\partial z_1}{\partial x_n} & 0 & 0 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -\frac{\partial z_k}{\partial x_1} & \cdots & -\frac{\partial z_k}{\partial x_n} & 0 & 0 & \cdots & 0 \end{vmatrix} \tag{\(\gamma\).}\]
der höchste Grad nicht verschwindender Unterdeterminanten derselbe sein, wie in der aus dem transformirten System analog gebildeten Determinante. Sind \(z_1, \ldots z_k\) ganz beliebige Functionen, so wird jener Grad im Allgemeinen eine gewisse Zahl \(l\) sein. Für specielle Functionen kann er aber auch kleiner als \(l\) sein, und dann ist er für die transformirten Functionen \NFolio{F10}{293}ebenfalls kleiner als \(l\). Genügen also die Functionen \(z_1, \ldots z_k\) den partiellen Differentialgleichungen, welche ausdrücken, dass jener Grad kleiner als \(l\) ist, so genügen \(z'_1, \ldots z'_k\) partiellen Differentialgleichungen, deren Coefficienten aus den Grössen \(a'_\alpha\) und ihren Ableitungen ebenso zusammengesetzt sind, wie die Coefficienten jener Differentialgleichungen aus den Grössen \(a_\alpha\) und ihren Ableitungen. Die Anzahl dieser Gleichungen ist um so grösser, je kleiner in (\(\gamma\).) der höchste Grad nicht verschwindender Unterdeterminanten ist. Da er nicht kleiner als \(m\) sein kann, so wollen wir möglichst viele unabhängige Functionen \(z_1, \ldots z_k\) so zu bestimmen suchen, dass jener Grad gleich \(m\) ist. Auf die nämliche Weise, wie in \Go{de-F10-s8}{§. 8} ergiebt sich, dass die Anzahl solcher Functionen nicht grösser als \(r\) sein kann. Ich werde aber zeigen, dass sich stets \(r\) unabhängige Functionen den gestellten Bedingungen gemäss bestimmen lassen.

Wir wollen annehmen, es seien bereits \(k\) unabhängige Functionen \(z_1, \ldots z_k\) (wo \(k<r\) ist und auch Null sein kann) so bestimmt, dass in der Determinante (\(\gamma\).) alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden. Damit dann auch in der Determinante
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1 & \frac{\partial z_1}{\partial x_1} & \ldots & \frac{\partial z_k}{\partial x_1} & \frac{\partial z_{k+1}}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n & \frac{\partial z_1}{\partial x_n} & \ldots & \frac{\partial z_k}{\partial x_n} & \frac{\partial z_{k+1}}{\partial x_n} \\ -a_1 & \ldots & -a_n & 0 & 0 & \ldots & 0 & 0 \\ -\frac{\partial z_1}{\partial x_1} & \ldots & -\frac{\partial z_1}{\partial x_n} & 0 & 0 & \ldots & 0 & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -\frac{\partial z_k}{\partial x_1} & \ldots & -\frac{\partial z_k}{\partial x_n} & 0 & 0 & \ldots & 0 & 0 \\ -\frac{\partial z_{k+1}}{\partial x_1} & \ldots & -\frac{\partial z_{k+1}}{\partial x_n} & 0 & 0 & \ldots & 0 & 0 \end{vmatrix} \tag{\(\delta\).}\]
alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden, ist nach der Bemerkung am Ende des \Go{de-F10-s5}{§. 5} nothwendig und hinreichend, dass \(f = z_{k+1}\) den partiellen Differentialgleichungen genügt, welche man aus\FA{q-F10-22-29}
\[A_1 \frac{\partial f}{\partial x_1} + \cdots + A_n \frac{\partial f}{\partial x_n} = 0 \tag{29.}\]
erhält, indem man für \(A_1, \ldots A_n\) alle Werthe setzt, die sich für die Unbekannten \(u_1, \ldots u_n\) aus den Gleichungen\NFolio{F10}{294}
\[\left\{ \begin{aligned} & a_{\alpha 1} u_1 + \cdots + a_{\alpha n} u_n + a_\alpha u + \frac{\partial z_1}{\partial x_\alpha} u_{n+1} + \cdots + \frac{\partial z_k}{\partial x_\alpha} u_{n+k} && = 0 \qquad (\alpha = 1, \ldots n) \\ & a_1 u_1 + \cdots + a_n u_n && = 0 \\ & \frac{\partial z_\varkappa}{\partial x_1} u_1 + \cdots + \frac{\partial z_\varkappa}{\partial x_n} u_n && = 0 \qquad (\varkappa = 1, \ldots k) \end{aligned} \right. \tag{\(\varepsilon\).}\]
ergeben. Die linken Seiten dieser partiellen Differentialgleichungen, welche bei der hier betrachteten Transformation die Stelle der zugehörigen Formen vertreten, sollen die dem Differentialausdruck \Go{de-q-F10-1-1}{(1.)} \emph{zugehörigen partiellen Differentialausdrücke} heissen. Zufolge der letzten \(k\) Gleichungen (\(\varepsilon\).) genügen den Differentialgleichungen \Go{de-q-F10-22-29}{(29.)} die Functionen \(z_1, \ldots z_k\). Es fragt sich nun, 1) ob sie noch eine von \(z_1, \ldots z_k\) unabhängige Lösung \(z_{k+1}\) haben, und wenn dies der Fall ist, 2) ob man für \(z_{k+1}\) jede beliebige von \(z_1, \ldots z_k\) unabhängige Lösung nehmen kann\Fn{Das letztere kommt nur dann in Frage, wenn man nach \(z_{k+1}\) noch eine weitere Function \(z_{k+2}\) zu bestimmen hat. Denn die Coefficienten der Differentialgleichungen, denen \(z_{k+2}\) genügen muss, hängen von dem gewählten Werthe von \(z_{k+1}\) ab. Es wäre daher wohl möglich, dass die Differentialgleichungen zur Bestimmung von \(z_{k+2}\) nur für specielle Werthe von \(z_{k+1}\) eine von \(z_1, \ldots z_{k+1}\) unabhängige simultane Lösung hätten.}.

Um diese Fragen zu erledigen, betrachte ich das System totaler Differentialgleichungen
\[\begin{gathered} b_{\alpha 0} dx_0 + b_{\alpha 1} dx_1 + \cdots + b_{\alpha n} dx_n + b_{\alpha, n+1} dx_{n+1} + \cdots + b_{\alpha, n+k} dx_{n+k} = 0 \\ (\alpha = 0, 1, \ldots n, n+1, \ldots n+k) \end{gathered}\]
oder zufolge der Gleichungen (\(\beta\).) das System (Vgl. \emph{Natani}, dieses Journal Bd. 58, S. 319--321.)\FA{q-F10-22-30}
\[\left\{ \begin{aligned} & x_0 a_{\alpha 1} dx_1 + \cdots + x_0 a_{\alpha n} dx_n + a_\alpha dx_0 + \frac{\partial z_1}{\partial x_\alpha} dx_{n+1} + \cdots + \frac{\partial z_k}{\partial x_\alpha} dx_{n+k} && = 0 \\ & && \alpha = (1, \ldots n) \\ & a_1 dx_1 + \cdots + a_n dx_n && = 0 \\ & \frac{\partial z_\varkappa}{\partial x_1} dx_1 + \cdots + \frac{\partial z_\varkappa}{\partial x_n} dx_n && = 0 \qquad (\varkappa = 1, \ldots k). \end{aligned} \right.\text{\Sic{f109}} \tag{30.}\]

Dasselbe ist nach \Go{de-F10-s19}{§. 19} ein vollständiges und enthält, da in der Determinante (\(\gamma\).) \(m\) der höchste Grad nicht verschwindender Unterdeterminanten ist, \(m\) unabhängige Gleichungen, hat also \(m\) verschiedene Integrale.

So lange \(k<r\) ist, lassen sich die Differentialgleichungen \Go{de-q-F10-22-30}{(30.)} nach \(dx_0,\penalty300  dx_{n+1},\penalty300  \ldots dx_{n+k}\) auflösen. Denn sonst würden nach \Go{de-F10-s18}{§. 18} in dem Elementensystem
\[a_\alpha, \quad \frac{\partial z_1}{\partial x_\alpha}, \quad \ldots \quad \frac{\partial z_k}{\partial x_\alpha} \qquad (\alpha = 1, \ldots n) \tag{\(\zeta\).}\] \NFolio{F10}{295}die Determinanten \((k+1)\)\textsuperscript{ten} Grades verschwinden. Die Ausdrücke
\[\sum a_\alpha dx_\alpha, \quad \sum \frac{\partial z_1}{\partial x_\alpha} dx_\alpha, \quad \ldots \quad \sum \frac{\partial z_k}{\partial x_\alpha}\text{\Sic{f110}}\]
würden also nicht unabhängig sein, und da die letzten \(k\) es sind, so würden sich die Multiplicatoren \(Z_1, \ldots Z_k\) so bestimmen lassen, dass
\[\sum a dx = Z_1 dz_1 + \cdots + Z_k dz_k \tag{\(\eta\).}\]
wäre. Dies erfordert aber, wie in \Go{de-F10-s24}{§. 24} nachgewiesen werden wird, dass in der Determinante \Go{de-q-F10-7-16}{(16.)} alle partialen Determinanten \((2k+1)\)\textsuperscript{ten} Grades verschwinden, ist also unmöglich, so lange \(k<r\) ist.

Da in der Determinante \Go{de-q-F10-7-16}{(16.)} \(m\) der höchste Grad nicht verschwindender Unterdeterminanten ist, so befinden sich bereits unter den ersten \(n+1\) der Differentialgleichungen \Go{de-q-F10-22-30}{(30.)} \(m\) unabhängige, aus denen alle andern linear zusammengesetzt sind. Aus diesen lassen sich \(m-k-1\) unabhängige Differentialgleichungen herleiten, welche die \(k+1\) Variablen \(x_0,\penalty300  x_{n+1},\penalty300  \ldots x_{n+k}\) nicht enthalten. Denn die \(k+1\) Gleichungen
\[\begin{aligned} & a_1 v_1 + \cdots + a_n v_n = 0 \\ & \frac{\partial z_\varkappa}{\partial x_1} v_1 + \cdots + \frac{\partial z_\varkappa}{\partial x_n} v_n = 0 \qquad (\varkappa = 1, \ldots k) \end{aligned}\]
sind, wie eben gezeigt, unter einander unabhängig, haben daher \(n-k-1\) verschiedene Lösungen
\[B_1^{(\varrho)} \quad \ldots \quad B_n^{(\varrho)} \qquad (\varrho = 1, \ldots n-k-1),\]
welche die Grössen \(x_0,\penalty300  x_{n+1},\penalty300  \ldots x_{n+k}\) nicht enthalten brauchen und sollen. Da die Determinanten \((n-k-1)\)\textsuperscript{ten} Grades der Grösseu\Sic{f111} \(B_\alpha^{(\varrho)}\) nicht alle verschwinden, so kann man die Grössen
\[B_1^{(\sigma)} \quad \ldots \quad B_n^{(\sigma)} \qquad (\sigma = n-k, \ldots n)\]
so wählen, dass die Determinante \(n\)\textsuperscript{ten} Grades \(|B_\alpha^{(\beta)}|\) von Null verschieden ist. Multiplicirt man nun die \(n\) ersten Gleichungen \Go{de-q-F10-22-30}{(30.)} der Reihe nach mit
\[B_1^{(\beta)} \quad \ldots \quad B_n^{(\beta)}, \qquad (\beta = 1, \ldots n-k-1, n-k, \ldots n),\]
so erhält man \(n\) Gleichungen von der Form
\[c_{\varrho 1} dx_1 + \cdots + c_{\varrho n} dx_n = 0 \qquad (\varrho = 1, \ldots n-k-1), \tag{\(\vartheta\).}\]
\[\left\{ \begin{aligned} & c_{\sigma 1} dx_1 + \cdots + c_{\sigma n} dx_n + c_\sigma dx_\sigma + c_{\sigma, n+1} dx_{n+1} + \cdots + c_{\sigma, n+k} dx_{n+k} = 0 \\ & \qquad (\sigma = n-k, \ldots n), \end{aligned} \right.\text{\Sic{f112}} \tag{\(\iota\).}\]
welche verbunden mit
\[a_1 dx_1 + \cdots + a_n dx_n = 0 \tag{\(\varkappa\).}\] \NFolio{F10}{296}die ersten \(n+1\) Gleichungen \Go{de-q-F10-22-30}{(30.)} vollständig ersetzen, da sich auch umgekehrt diese aus jenen linear zusammensetzen lassen. Unter den Gleichungen (\(\vartheta\).), (\(\iota\).) und (\(\varkappa\).) sind daher ebenso viele unabhängig, wie unter den ersten \(n+1\) Gleichungen \Go{de-q-F10-22-30}{(30.)}, also \(m\). Lässt man nun die \(k+1\) Gleichungen (\(\iota\).) weg, so sind unter den übrigen Gleichungen (\(\vartheta\).) und (\(\varkappa\).), die von \(x_0,\penalty300  x_{n+1},\penalty300  \ldots x_{n+k}\) frei sind, noch mindestens \(m-k-1\) unabhängig.

Wenn sich aber aus einem vollständigen Systeme von \(m\) unabhängigen Differentialgleichungen \(m-(k+1)\) unabhängige Differentialgleichungen ableiten lassen, welche \(k+1\) Variable nicht enthalten, und wenn sich die gegebenen Differentialgleichungen nach den Differentialen dieser \(k+1\) Variablen auflösen lassen, so haben sie \(m-k-1\) verschiedene Integrale, welche diese \(k+1\) Variablen nicht enthalten (\Go{de-F10-s18}{§. 18}). Ist nun \(f = \alpha\) irgend ein Integral der totalen Differentialgleichungen \Go{de-q-F10-22-30}{(30.)}, so ist \(f\) eine Lösung der partiellen Differentialgleichungen, die man aus
\[\frac{A_1}{x_0} \frac{\partial f}{\partial x_1} + \cdots + \frac{A_n}{x_0} \frac{\partial f}{\partial x_n} + A \frac{\partial f}{\partial x_0} + A_{n+1} \frac{\partial f}{\partial x_{n+1}} + \cdots + A_{n+k} \frac{\partial f}{\partial x_{n+k}} = 0\]
erhält, indem man für
\[A_1, \quad \ldots \quad A_n, \quad A, \quad A_{n+1}, \quad \ldots \quad A_{n+k}\]
der Reihe nach alle verschiedenen Lösungen der Gleichungen
\[\begin{aligned} & x_0 a_{\alpha 1} \frac{u_1}{x_0} + \cdots + x_0 a_{\alpha n} \frac{u_n}{x_0} + a_\alpha u + \frac{\partial z_1}{\partial x_\alpha} u_{n+1} + \cdots + \frac{\partial z_k}{\partial x_\alpha} u_{n+k} = 0 \qquad (\alpha = 1, \ldots n), \\ & a_1 \frac{u_1}{x_0} + \cdots + a_n \frac{u_n}{x_0} = 0, \\ & \frac{\partial z_\varkappa}{\partial x_1} \frac{u_1}{x_0} + \cdots + \frac{\partial z_\varkappa}{\partial x_n} \frac{u_n}{x_0} = 0 \qquad (\varkappa = 1, \ldots k), \end{aligned}\]
d. h. der Gleichungen (\(\varepsilon\).), setzt (\Go{de-F10-s13}{§. 13}). Ist \(f\) von \(x_0,\penalty300  x_{n+1},\penalty300  \ldots x_{n+k}\) unabhängig, ist also
\[\frac{\partial f}{\partial x_0} = 0, \quad \frac{\partial f}{\partial x_{n+1}} = 0, \quad \ldots \quad \frac{\partial f}{\partial x_{n+k}} = 0,\]
so genügt \(f\) den partiellen Differentialgleichungen \Go{de-q-F10-22-29}{(29.)}. Dieselben haben folglich \(m-k-1\) verschiedene Lösungen\Fn{Für den Fall, dass \(m = n+1\) ist, also dass \(n\) ungerade und die Determinante \Go{de-q-F10-7-16}{(16.)} von Null verschieden ist, verschwindet für \(k = 0\) die Determinante (\(\delta\).) identisch, und daher bleibt \(z_1\) ganz willkürlich. Dies ist aber auch der \emph{einzige} Fall, in welchem eine der Functionen \(z_\varrho\) völlig unbestimmt bleibt. Dass dieser Fall insofern als ein singulärer zu betrachten ist, hat schon \emph{Clebsch} (dieses Journal Bd. 60, S. 228) bemerkt.}.

\NFolio{F10}{297}Die Gleichungen (\(\varepsilon\).), unter denen \(m\) unabhängig sind, haben \(n+1+k-m\) verschiedene Lösungen. In denselben sind auch die Werthe von \(u_1, \ldots u_n\) unabhängig, da sonst (\Go{de-F10-s3}{§. 3}.) in dem Elementensystem (\(\zeta\).) die Determinanten \((k+1)\)\textsuperscript{ten} Grades verschwinden würden. Die Anzahl der Differentialgleichungen \Go{de-q-F10-22-29}{(29.)} beträgt daher \(n+1+k-m\). Da sie \(n-(n+1+k-m) = m-k-1\) Lösungen haben, so bilden sie ein vollständiges System. Sie werden, wie schon oben bemerkt, durch die Functionen \(z_1, \ldots z_k\) befriedigt. Sie haben daher \(m-2k-1\) von diesen und von einander unabhängige Lösungen, also mindestens eine, so lange \(k<r\) ist.

Bei diesem Beweise wurde über die Functionen \(z_1, \ldots z_k\) weiter nichts vorausgesetzt, als dass sie unabhängig sind, und dass in der Determinante (\(\gamma\).) alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden. Daher kann man für \(z_{k+1}\) eine ganz beliebige jener \(m-2k-1\) Lösungen nehmen. Dann sind \(z_1, \ldots z_{k+1}\) unabhängig, und in der Determinante (\(\delta\).) verschwinden alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades. Folglich bilden, falls \(k+1<r\) ist, die den Differentialgleichungen \Go{de-q-F10-22-29}{(29.)} analogen partiellen Differentialgleichungen, denen \(z_{k+2}\) genügen muss, wieder ein vollständiges System und haben eine von \(z_1, \ldots z_{k+1}\) unabhängige Lösung.

\Head{\SecMark{F10-s23}{§ 23. Die reducirte Form der Differentialausdrücke erster Ordnung}§. 23. Die reducirte Form der Differentialausdrücke erster Ordnung.}
Damit ist der Beweis geführt, dass sich \(r\) unabhängige Functionen \(z_1, \ldots z_r\) so bestimmen lassen, dass in der Determinante\FA{q-F10-23-31}
\[ \tag{31.}\]
alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden (S. unten Anm. I). Daher sind auch die Hauptunterdeterminanten \((m+2)\)\textsuperscript{ten} Grades Null: z. B. ist, wenn \(\alpha, \beta \ldots \varepsilon\) irgend \(r+1\) verschiedene Zahlen von 1 bis \(n\) sind:\NFolio{F10}{298}
\[%
^2 = 0.\]
Es verschwinden also alle Determinanten \((r+1)\)\textsuperscript{ten} Grades des Systems (S. unten Anm. II)
\[\left\{\begin{array}{ccc} a_1 & \ldots & a_n \\ \frac{\partial z_1}{\partial x_1} & \ldots & \frac{\partial z_1}{\partial x_n} \\ \dots & \dots & \dots \\ \frac{\partial z_r}{\partial x_1} & \ldots & \frac{\partial z_r}{\partial x_n} \end{array}\right. \tag{\(\alpha\).}\]
und folglich sind die \(r+1\) Ausdrücke
\[\begin{gathered} a_1\,dx_1+\cdots+a_n\,dx_n = \sum a\,dx \\ \frac{\partial z_\varrho}{\partial x_1}\,dx_1+\cdots+\frac{\partial z_\varrho}{\partial x_n}\,dx_n = dz_\varrho \qquad (\varrho = 1, \ldots r) \end{gathered}\]
nicht unabhängig. Da aber die \(r\) letzten es sind, so lassen sich (und zwar nur durch Auflösung linearer Gleichungen) die Multiplicatoren \(z_{r+1}, \ldots z_{2r}\) so bestimmen, dass\FA{q-F10-23-32}
\[\sum a\,dx = z_{r+1}\,dz_1+\cdots+z_{2r}\,dz_r \tag{32.}\]
ist. Die Functionen \(z_1, \ldots z_r\), mit deren Hülfe wir die Substitution \Go{de-q-F10-1-2}{(2.)} abzuleiten gedachten, haben uns also zunächst zu einer eigenthümlichen Umgestaltung des Differentialausdrucks \Go{de-q-F10-1-1}{(1.)} geführt. Ehe wir daraus weitere Folgerungen ziehen, wollen wir das gefundene Resultat umkehren.

\Sperr{Anm.} I. Wenn es sich um die Integration der Differentialgleichung \(\sum a\,dx = 0\) handelt, so scheinen mir die beiden folgenden Wege, der eine analytischer, der andere algebraischer Natur, die einfachsten zu sein.

Nach \Go{de-F10-s20}{§. 20} besteht die Integration dieser Differentialgleichung darin, dass sie durch die möglich kleinste Anzahl von Gleichungen zu einem vollständigen System ergänzt, und dieses integrirt wird. Sind \(z_1 = \gamma_1, \ldots z_r = \gamma_r\) die Integrale eines solchen vollständigen Systems, so sind \(z_1, \ldots z_r\) so zu \NFolio{F10}{299}bestimmen, dass in der Determinante \Go{de-q-F10-20-28}{(28.)}, welche für den Fall \emph{einer} Differentialgleichung in \Go{de-q-F10-23-31}{(31.)} übergeht, alle partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades verschwinden. Dass dies möglich ist, falls \(2r\) den höchsten Grad nicht verschwindender Unterdeterminanten in \Go{de-q-F10-7-16}{(16.)} bedeutet, ist in \Go{de-F10-s22}{§. 22} nachgewiesen.

Oder noch einfacher: Die gegebene Differentialgleichung integriren heisst, die kleinste Anzahl vollständiger Differentiale \(dz_1, \ldots dz_r\) angeben, welche verschwinden müssen, damit \(\sum a\,dx = 0\) ist. Bedeuten \(d\) und \(\delta\) Differentiale nach zwei Richtungen, so sind also
\[\begin{aligned} \frac{\partial z_\varrho}{\partial x_1}\,dx_1+\cdots+\frac{\partial z_\varrho}{\partial x_n}\,dx_n &= 0 \\ \frac{\partial z_\varrho}{\partial x_1}\,\delta x_1+\cdots+\frac{\partial z_\varrho}{\partial x_n}\,\delta x_n &= 0 \end{aligned} \qquad (\varrho = 1, \ldots r)\]
die kleinste Anzahl congruenter linearer Relationen, (deren linke Seiten vollständige Differentiale sind) die zwischen den Differentialen der unabhängigen Veränderlichen bestehen müssen, damit
\[\sum a\,dx = 0, \quad \sum a\,\delta x = 0\]
und daher auch
\[\delta \sum (a\,dx) - d(\sum a\,\delta x) = \sum a_{\alpha\beta}\,dx_\alpha\,\delta x_\beta = 0\]
ist. Die allgemeinste \emph{algebraische} Lösung dieser Aufgabe (bei der von der Bedingung abgesehen ist, dass die linken Seiten jener Relationen vollständige Differentiale sein sollen) ist in \Go{de-F10-s9}{§. 9} entwickelt. Sie kommt auf die Auflösung einer Anzahl linearer Gleichungen (\Go{de-F10-s8}{§. 8}, (\(\vartheta\).)) zurück. Es ist nun merkwürdig, dass sie zugleich die analytische Lösung des \emph{Pfaff}schen Problems in sich schliesst, d. h. dass die partiellen Differentialgleichungen \Go{de-q-F10-22-29}{(29.)}, welche an die Stelle jener algebraischen Gleichungen treten, sämmtlich vollständige Systeme bilden, wie in \Go{de-F10-s22}{§. 22} gezeigt ist. Unterlässt man diesen Nachweis, so löst man also nicht das \emph{Pfaff}sche Problem, sondern eine damit verwandte algebraische Aufgabe.

\Sperr{Anm.} II. \emph{Clebsch} beweist (dieses Journal Bd. 61, S. 151.) diesen Satz für den Fall \(m = n\) durch Multiplication dreier Determinanten und legt grosses Gewicht auf seinen Beweis. Wie man aber sieht, ist jene Multiplication ganz unnöthig.

Uebrigens lässt sich auch die Bemerkung, welche \emph{Clebsch} (dieses \NFolio{F10}{300}Journal Bd. 61, S. 165) für \(m = n\) macht, auf beliebige Werthe von \(m\) ausdehnen. Seien \(c_{\alpha\beta}\) irgend \(n^2\) Grössen, die der Bedingung genügen, dass in der Determinante
\[\begin{vmatrix} c_{11} & \ldots & c_{1n} & a_1 \\ \dots & \dots & \dots & \dots \\ c_{n1} & \ldots & c_{nn} & a_n \\ a_1 & \ldots & a_n & 0 \end{vmatrix}\]
\(m\) der höchste Grad nicht verschwindender Unterdeterminanten ist, und sei \(M\) eine von Null verschiedene partiale Determinante \(m\)\textsuperscript{ten} Grades. Es möge ferner möglich sein, \(r\left(\geq \frac{m-1}{2}\right)\) unabhängige Functionen \(z_1, \ldots z_r\) so zu bestimmen, dass in der Determinante \(C\), die man aus \Go{de-q-F10-23-31}{(31.)} durch Ersetzung von \(a_{\alpha\beta}\) durch \(c_{\alpha\beta}\) erhält, alle diejenigen partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden, deren Elemente man erhält, indem man zu denen von \(M\) die irgend einer Zeile und Colonne von \(C\) hinzusetzt. Nach dem in \Go{de-F10-s4}{§. 4} citirten Satze des Herrn \emph{Kronecker} verschwinden dann alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades, also auch die \((2r+2)\)\textsuperscript{ten} Grades. Daraus folgt dann, wie oben, dass in dem System (\(\alpha\).) alle Determinanten \((r+1)\)\textsuperscript{ten} Grades verschwinden.

Die hier mit \(c_{\alpha\beta}\) bezeichneten Grössen sind für den Fall \(m = n\) nicht mit denen identisch, die \emph{Clebsch} l. c. mit \(b_{\alpha\beta}\) bezeichnet, sondern sind die Elemente des adjungirten Systems. (\emph{Baltzer}, Det. §. 6.)

\Head{\SecMark{F10-s24}{§ 24. Allgemeinste Transformation eines Differentialausdrucks in die reducirte Form}§. 24. Allgemeinste Transformation eines Differentialausdrucks in die reducirte Form.}
Seien \(z_1, \ldots z_m\) irgend \(m = 2r\) Functionen von \(x_1, \ldots x_n\), die nicht unabhängig zu sein brauchen, und sei
\[\sum\limits_{\varrho}{}_1^r z_{r+\varrho}\,dz_\varrho = \sum\limits_{\alpha}{}_1^n a_\alpha\,dx_\alpha,\]
also
\[a_\alpha = \sum\limits_{\varrho} z_{r+\varrho}\frac{\partial z_\varrho}{\partial x_\alpha}\]
und daher
\[a_{\alpha\beta} = \frac{\partial a_\alpha}{\partial x_\beta}-\frac{\partial a_\beta}{\partial x_\alpha} = \sum\limits_{\varrho}\left(\frac{\partial z_\varrho}{\partial x_\alpha}\frac{\partial z_{r+\varrho}}{\partial x_\beta}-\frac{\partial z_{r+\varrho}}{\partial x_\alpha}\frac{\partial z_\varrho}{\partial x_\beta}\right).\]
Durch Zusammensetzung der beiden Elementensysteme\NFolio{F10}{301}
\[
\begin{array}{cccccc} \frac{\partial z_1}{\partial x_1} & \cdots & \frac{\partial z_r}{\partial x_1} & \frac{\partial z_{r+1}}{\partial x_1} & \cdots & \frac{\partial z_{2r}}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ \frac{\partial z_1}{\partial x_n} & \cdots & \frac{\partial z_r}{\partial x_n} & \frac{\partial z_{r+1}}{\partial x_n} & \cdots & \frac{\partial z_{2r}}{\partial x_n} \\ 0 & \ldots & 0 & z_{r+1} & \ldots & z_{2r} \\ 0 & \ldots & 0 & 1 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & 0 & 0 & \ldots & 1 \\ -1 & \ldots & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & -1 & 0 & \ldots & 0 \end{array} \qquad \begin{array}{cccccc} \frac{\partial z_{r+1}}{\partial x_1} & \cdots & \frac{\partial z_{2r}}{\partial x_1} & -\frac{\partial z_1}{\partial x_1} & \cdots & -\frac{\partial z_r}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ \frac{\partial z_{r+1}}{\partial x_n} & \cdots & \frac{\partial z_{2r}}{\partial x_n} & -\frac{\partial z_1}{\partial x_n} & \cdots & -\frac{\partial z_r}{\partial x_n} \\ z_{r+1} & \ldots & z_{2r} & 0 & \ldots & 0 \\ 1 & \ldots & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & 1 & 0 & \ldots & 0 \\ 0 & \ldots & 0 & 1 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & 0 & 0 & \ldots & 1 \end{array}\]
erhält man daher die Determinante\FA{q-F10-24-33}
\[%
. \tag{33.}\]
Da von jenen beiden Elementensystemen jedes nur \(m\) Colonnen enthält, so müssen in dieser Determinante alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden. Daraus ergeben sich die partiellen Differentialgleichungen für \(z_{r+1}, \ldots z_{2r}\), welche für den Fall \(m = n\) von \emph{Clebsch}, dieses Journal Bd. 61, S. 150, angegeben sind. Ferner zeigt sich, dass, wenn in der Determinante \Go{de-q-F10-7-16}{(16.)}, einer Unterdeterminante von \Go{de-q-F10-24-33}{(33.)}, nicht alle partialen Determinanten \((2r+1)\)\textsuperscript{ten} Grades verschwinden, der Ausdruck \Go{de-q-F10-1-1}{(1.)} nicht auf die Gestalt \Go{de-q-F10-23-32}{(32.)} gebracht werden kann, ein Resultat, von dem bereits in \Go{de-F10-s22}{§. 22} (Formel \(\eta\).) Gebrauch gemacht wurde. Endlich folgt, dass, wie auch der Differentialausdruck \Go{de-q-F10-1-1}{(1.)} auf die Gestalt \Go{de-q-F10-23-32}{(32.)} gebracht sei, immer \(z_1, \ldots z_r\) \NFolio{F10}{302}so bestimmt werden müssen, dass in der Determinante \Go{de-q-F10-23-31}{(31.)}, einer Unterdeterminante von \Go{de-q-F10-24-33}{(33.)}, alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden. Durch das in \Go{de-F10-s22}{§. 22} gelehrte Verfahren werden also \emph{alle} Functionen \(z_1, \ldots z_r\) gefunden, mittelst deren der Differentialausdruck \Go{de-q-F10-1-1}{(1.)} auf die Gestalt \Go{de-q-F10-23-32}{(32.)} reducirt werden kann.

\Head{\SecMark{F10-s25}{§ 25. Die Aequivalenz der Differentialausdrücke von gerader Invariante p = 2r}§. 25.}
\Head{Die Aequivalenz der Differentialausdrücke von gerader Invariante \(p = 2r\).}
Wir haben den bisherigen Untersuchungen die Annahme zu Grunde gelegt, dass in der Determinante \Go{de-q-F10-7-16}{(16.)} der höchste Grad nicht verschwindender Unterdeterminanten \(m = 2r\) ist. Unter dieser Voraussetzung ist die Invariante \(p\) des Differentialausdrucks \Go{de-q-F10-1-1}{(1.)} entweder \(2r\) oder \(2r-1\). Diese beiden Fälle wollen wir jetzt genauer discutiren.

Ist \(p = m = 2r\), so sind in der Determinante \Go{de-q-F10-7-15}{(15.)} die partialen Determinanten \(2r\)\textsuperscript{ten} Grades nicht alle Null. Da dieselbe durch Zusammensetzung der beiden Systeme
\[\frac{\partial z_1}{\partial x_\alpha} \cdots \frac{\partial z_r}{\partial x_\alpha} \quad \frac{\partial z_{r+1}}{\partial x_\alpha} \cdots \frac{\partial z_{2r}}{\partial x_\alpha} \qquad (\alpha = 1, \ldots n) \tag{\(\alpha\).}\]
und
\[\frac{\partial z_{r+1}}{\partial x_\beta} \cdots \frac{\partial z_{2r}}{\partial x_\beta} \quad -\frac{\partial z_1}{\partial x_\beta} \cdots -\frac{\partial z_r}{\partial x_\beta} \qquad (\beta = 1, \ldots n)\]
entsteht (Vgl. \emph{Clebsch}, Bd. 60, S. 203), so können in keinem derselben alle Determinanten \(2r\)\textsuperscript{ten} Grades verschwinden, und folglich sind die \(2r\) Functionen \(z_1, \ldots z_m\) unabhängig.

Hat nun der Differentialausdruck \Go{de-q-F10-1-1s}{(1*.)} ebenfalls die Invariante \(p = 2r\), so muss er sich in derselben Weise, in der sich \Go{de-q-F10-1-1}{(1.)} auf die Form\FA{q-F10-25-32}
\[\sum a dx = \sum\limits_{\varrho}{}_{1}^{r} z_{r+\varrho} dz_\varrho \tag{32.}\]
bringen lässt, auf die Gestalt\FA{q-F10-25-32s}
\[\sum a' dx' = \sum\limits_{\varrho} z'_{r+\varrho} dz'_\varrho \tag{32*.}\]
reduciren lassen, wo \(z'_1, \ldots z'_m\) ebenso wie \(z_1, \ldots z_m\) unter einander unabhängig sind. Die Substitution\FA{q-F10-25-34}
\[z_\mu = z'_\mu \qquad (\mu = 1, \ldots m), \tag{34.}\]
durch welche weder die Veränderlichkeit von \(x_1, \ldots x_n\) noch die von \(x'_1, \ldots x'_n\) beschränkt wird, führt also die beiden Differentialausdrücke \Go{de-q-F10-1-1}{(1.)} und \Go{de-q-F10-1-1s}{(1*.)} in einander über. Die Uebereinstimmung der Invariante \(p = 2r\) \NFolio{F10}{303}ist also die hinreichende Aequivalenzbedingung. Sind \(z_1, \ldots z_m\) unabhängige Veränderliche, so ist demnach der Ausdruck\FA{q-F10-25-35}
\[z_{r+1} dz_1 + \cdots + z_{2r} dz_r, \tag{35.}\]
in welchen sich alle Differentialausdrücke der Invariante \(2r\) transformiren lassen, eine \emph{reducirte Form} (im Sinne der Zahlentheorie), insofern er die Aequivalenz aller Formen der Invariante \(2r\) in Evidenz setzt, und darf daher mit Recht als \emph{Repräsentant} der Differentialausdrücke \(2r\)\textsuperscript{ter} Klasse hingestellt werden.

Bringt man \Go{de-q-F10-1-1s}{(1*.)} in einer bestimmten und \Go{de-q-F10-1-1}{(1.)} in der allgemeinsten Weise auf die reducirte Form, so stellen die Gleichungen \Go{de-q-F10-25-34}{(34.)} die allgemeinste Transformation\Fn{Von den Transformationen der reducirten Form in sich selbst will ich hier wenigstens eine, der \emph{Legendre}schen Substitution analoge, erwähnen. Ist \(\varkappa\) eine bestimmte der Zahlen von 1 bis \(r\) und
\[\sum\limits_{\varrho}{}_{1}^{r} \frac{z_\varrho z_{r+\varrho}}{z_{r+\varkappa}} = Z_\varkappa,\]
so ist
\[dZ_\varkappa = \sum z_\varrho d \frac{z_{r+\varrho}}{z_{r+\varkappa}} + \sum \frac{z_{r+\varrho}}{z_{r+\varkappa}} dz_\varrho.\]
Daraus ergiebt sich die Gleichung
\[\sum z_{r+\varrho} dz_\varrho = z_{r+\varkappa} dZ_\varkappa - \sum z_\varrho z_{r+\varkappa} d \frac{z_{r+\varrho}}{z_{r+\varkappa}},\]
deren rechte Seite, da \(d \frac{z_{r+\varkappa}}{z_{r+\varkappa}} = 0\) ist, nur aus \(r\) Gliedern besteht. In Folge dessen genügen die Quotienten \(\frac{z_{r+\varrho}}{z_{r+\varkappa}}\) den nämlichen partiellen Differentialgleichungen wie die Functionen \(z_\varrho\) selber.} der beiden aequivalenten Differentialausdrücke in einander dar, was sich auf die nämliche Weise, wie in \Go{de-F10-s11}{§. 11} beweisen lässt. Jede Substitution, welche \Go{de-q-F10-1-1}{(1.)} in \Go{de-q-F10-1-1s}{(1*.)} überführt, kann daher auf eine solche Form gebracht werden, dass sie nur \(p\) nothwendige, dagegen \(n-p\) überflüssige Gleichungen enthält.

Nehmen wir aber an, dass die Invariante \(p\) des Differentialausdrucks \Go{de-q-F10-1-1}{(1.)} gleich \(m-1 = 2r-1\) ist, so sind in der Determinante \Go{de-q-F10-7-15}{(15.)} alle partialen Determinanten \(2r\)\textsuperscript{ten} (und \((2r-1)\)\textsuperscript{ten}) Grades Null. Daher müssen auch in dem Systeme (\(\alpha\).) alle Determinanten \(2r\)\textsuperscript{ten} Grades verschwinden, und folglich besteht zwischen \(z_1, \ldots z_m\) eine Relation\Fn{Bestände zwischen \(z_1, \ldots z_m\) mehr als eine Relation, so würden in dem Systeme (\(\alpha\).) alle partialen Determinanten \((2r-1)\)\textsuperscript{ten} Grades Null sein. Es verschwänden also alle Determinanten \(2r\)\textsuperscript{ten} Grades in den beiden Systemen
\[\begin{array}{cccccc} \frac{\partial z_1}{\partial x_1} & \cdots & \frac{\partial z_r}{\partial x_1} & \frac{\partial z_{r+1}}{\partial x_1} & \cdots & \frac{\partial z_{2r}}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ \frac{\partial z_1}{\partial x_n} & \cdots & \frac{\partial z_r}{\partial x_n} & \frac{\partial z_{r+1}}{\partial x_n} & \cdots & \frac{\partial z_{2r}}{\partial x_n} \\ 0 & \ldots & 0 & z_{r+1} & & z_{2r} \end{array} \qquad \begin{array}{cccccc} \frac{\partial z_{r+1}}{\partial x_1} & \cdots & \frac{\partial z_{2r}}{\partial x_1} & -\frac{\partial z_1}{\partial x_1} & \cdots & -\frac{\partial z_r}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ \frac{\partial z_{r+1}}{\partial x_n} & \cdots & \frac{\partial z_{2r}}{\partial x_n} & -\frac{\partial z_1}{\partial x_n} & \cdots & -\frac{\partial z_r}{\partial x_n} \\ z_{r+1} & \ldots & z_{2r} & 0 & \ldots & 0 \end{array}\text{\Sic{f113}}\]
und daher auch in der aus ihnen zusammengesetzten Determinante \Go{de-q-F10-7-16}{(16.)}, wider die Voraussetzung. Dieser Beweis ist an die Stelle des unrichtigen Beweises von \emph{Clebsch} (Bd. 60, S. 218) zu setzen.}. Dieselbe enthält, weil \(z_1, \ldots z_r\) unabhängig sind, eine der Grössen \(z_{r+1}, \ldots z_m\), etwa \(z_m\), lässt sich also auf die Form\NFolio{F10}{304}
\[z_m = f(z_1, \ldots z_{m-1}) \tag{\(\beta\).}\]
bringen. Wird nun ein anderer Differentialausdruck \Go{de-q-F10-1-1s}{(1*.)} von der Invariante \(2r-1\) auf die Form \Go{de-q-F10-25-32s}{(32*.)} gebracht, wo
\[z'_m = f'(z'_1, \ldots z'_{m-1})\]
ist, so wird \(f'\) im Allgemeinen eine andere Function als \(f\) sein. Dann würden sich aber die Gleichungen \Go{de-q-F10-25-34}{(34.)} widersprechen und keine Transformation der beiden Differentialausdrücke in einander bilden. Da folglich der eingeschlagene Weg nur für Differentialausdrücke gerader Klasse zum Ziele führt\Fn{Zur Integration der Differentialgleichung \(\sum a\,dx = 0\) ist die angegebene Methode auch im Falle \(p = 2r-1\) brauchbar, und stimmt mit der zweiten Methode von \emph{Clebsch} (Bd. 60, §. 10, S. 224) überein. \emph{Clebsch} hebt nicht deutlich genug hervor, dass auf diesem Wege der Differentialausdruck \Go{de-q-F10-1-1}{(1.)} im Allgemeinen \Sperr{nicht} in der Weise auf die Gestalt \Go{de-q-F10-25-32}{(32.)} gebracht wird, dass die Relation (\(\beta\).) die Form \(z_m = 1\) hat.}, so wollen wir versuchen, den Fall einer ungeraden Invariante auf den einer geraden zurückzuführen.

\Head{\SecMark{F10-s26}{§ 26. Die Aequivalenz der Differentialausdrücke von ungerader Invariante p = 2r+1}§. 26. Die Aequivalenz der Differentialausdrücke von ungerader Invariante \(p = 2r+1\).}
Wir nehmen jetzt an, dass der höchste Grad nicht verschwindender Unterdeterminanten in der Determinante \Go{de-q-F10-7-15}{(15.)} gleich \(m = 2r\), in \Go{de-q-F10-7-16}{(16.)} aber gleich \(m+2\) ist, dass also die Invariante \(p\) des Differentialausdrucks \Go{de-q-F10-1-1}{(1.)} gleich \(2r+1\) ist. Um diesen Fall auf den einer geraden Invariante zurückzuführen, wollen wir \(a_1, \ldots a_n\) so ändern, dass der höchste Grad nicht verschwindender Unterdeterminanten in \Go{de-q-F10-7-15}{(15.)} gleich \(m\) bleibt, in \Go{de-q-F10-7-16}{(16.)} aber ebenfalls \(m\) wird. Die erste Bedingung wäre erfüllt, wenn die Elemente \(a_{\alpha\beta}\) der Determinante \Go{de-q-F10-7-15}{(15.)} ungeändert blieben. Dies ist nur dann der Fall, wenn \(a_1, \ldots a_n\) um die partiellen Ableitungen einer Function \(z_0\) von \(x_1, \ldots x_n\) geändert werden, also \(a_\alpha\) durch \(a_\alpha - \frac{\partial z_0}{\partial x_\alpha}\) ersetzt wird. Wir wollen also \NFolio{F10}{305}versuchen, eine Function \(z_0\) so zu bestimmen, dass in der Determinante\FA{q-F10-26-36}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & \left(a_1 - \frac{\partial z_0}{\partial x_1}\right) \\ \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & \left(a_n - \frac{\partial z_0}{\partial x_n}\right) \\ -\left(a_1 - \frac{\partial z_0}{\partial x_1}\right) & \cdots & -\left(a_n - \frac{\partial z_0}{\partial x_n}\right) & 0 \end{vmatrix} \tag{36.}\]
alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden. Gelingt dies, so ist
\[\left(a_1 - \frac{\partial z_0}{\partial x_1}\right)dx_1 + \cdots + \left(a_n - \frac{\partial z_0}{\partial x_n}\right)dx_n = \sum a\,dx - dz_0 \tag{\(\alpha\).}\]
ein Differentialausdruck \(2r\)\textsuperscript{ter} Klasse. Es lassen sich also \(m\) unabhängige Functionen \(z_1, \ldots z_m\) so ermitteln, dass\FA{q-F10-26-37}
\[\sum a\,dx = dz_0 + \underset{\varrho}{\sum\nolimits_1^r} z_{r+\varrho}\,dz_\varrho \tag{37.}\]
ist. Die \(r\) Functionen \(z_1, \ldots z_r\) sind so zu bestimmen, dass in der Determinante\FA{q-F10-26-38}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & \left(a_1 - \frac{\partial z_0}{\partial x_1}\right) & \frac{\partial z_1}{\partial x_1} & \cdots & \frac{\partial z_r}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & \left(a_n - \frac{\partial z_0}{\partial x_n}\right) & \frac{\partial z_1}{\partial x_n} & \cdots & \frac{\partial z_r}{\partial x_n} \\ -\left(a_1 - \frac{\partial z_0}{\partial x_1}\right) & \cdots & -\left(a_n - \frac{\partial z_0}{\partial x_n}\right) & 0 & 0 & \ldots & 0 \\ -\frac{\partial z_1}{\partial x_1} & \cdots & -\frac{\partial z_1}{\partial x_n} & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -\frac{\partial z_r}{\partial x_1} & \cdots & -\frac{\partial z_r}{\partial x_n} & 0 & 0 & \ldots & 0 \end{vmatrix} \tag{38.}\]
alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden. Die Functionen \(z_{r+1}, \ldots z_{2r}\) werden dann durch Auflösung linearer Gleichungen gefunden. Dies ist zugleich die allgemeinste Weise den Differentialausdruck \Go{de-q-F10-1-1}{(1.)} auf die Form \Go{de-q-F10-26-37}{(37.)} zu reduciren. Denn aus \Go{de-q-F10-26-37}{(37.)} folgt, dass (\(\alpha\).) ein Differentialausdruck \(2r\)\textsuperscript{ter} Klasse ist. Daher muss \(z_0\) so bestimmt werden, dass in \Go{de-q-F10-26-36}{(36.)} alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden. Ist aber \(z_0\) gefunden, so ergiebt sich die Behauptung aus \Go{de-F10-s24}{§. 24}. Es kommt also alles darauf an, zu beweisen, dass eine den gestellten Bedingungen genügende Function \(z_0\) existirt, und anzugeben, wie man alle derartigen \NFolio{F10}{306}Functionen findet. Dabei will ich gleich allgemeiner zu Werke gehen und zeigen, dass sich die \(r+1\) Functionen \(z_0,\penalty300  z_1,\penalty300  \ldots z_r\) in beliebiger Reihenfolge so bestimmen lassen, dass \(z_1, \ldots z_r\) unabhängig sind und in \Go{de-q-F10-26-38}{(38.)} alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden. Auf dem in \Go{de-F10-s22}{§. 22} angegebenen Wege findet man in der allgemeinsten Weise \(z_1, \ldots z_r\), wenn \(z_0\) bekannt ist, und allgemeiner \(z_{k+1}, \ldots z_r\) \((k < r)\), nachdem \(z_1, \ldots z_k\) und dann \(z_0\) ermittelt sind. Daher bleibt nur übrig zu zeigen, 1) dass man auch ohne zuerst \(z_0\) zu ermitteln, die Functionen \(z_1,\penalty300  z_2,\penalty300  \ldots\) den gestellten Bedingungen gemäss bestimmen kann, und 2) dass man, nachdem \(k\) dieser Functionen gefunden sind (wo \(k\) eine der Zahlen von 0 bis \(r\) ist), immer noch passende Werthe für \(z_0\) anzugeben im Stande ist. Zu dem Ende genügt es offenbar, die folgenden beiden Behauptungen zu beweisen.

Angenommen, \(k\) unabhängige Functionen \(z_1, \ldots z_k\) (wo \(k\) auch Null sein kann) seien bereits so bestimmt, dass in der Determinante
\[ \tag{\(\beta\).}\]
alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden. Dann kann man 1), so lange \(k < r\) ist, eine von \(z_1, \ldots z_k\) unabhängige Function \(z_{k+1}\) so bestimmen, dass auch in der Determinante
\[%
 \tag{\(\gamma\).}\] \NFolio{F10}{307}alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden, 2) wenn \(k \leq r\) ist, eine Function \(z_0\) so bestimmen, dass in der Determinante
\[%
 \tag{\(\delta\).}\]
alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden.

Da in der Determinante (\(\beta\).) \(m\) der höchste Grad nicht verschwindender Unterdeterminanten ist, so haben die Gleichungen
\[\left\{\begin{aligned} &a_{\alpha 1}u_1 + \cdots + a_{\alpha n}u_n + \frac{\partial z_1}{\partial x_\alpha}u_{n+1} + \cdots + \frac{\partial z_k}{\partial x_\alpha}u_{n+k} & &= 0 \qquad (\alpha = 1, \ldots n) \\ &\frac{\partial z_\varkappa}{\partial x_1}u_1 + \cdots + \frac{\partial z_\varkappa}{\partial x_n}u_n & &= 0 \qquad (\varkappa = 1, \ldots k) \end{aligned}\right. \tag{\(\varepsilon\).}\]
\(n+k-m\) verschiedene Lösungen. In denselben sind auch die Werthe von \(u_1, \ldots u_n\) unabhängig. Denn sonst würden (\Go{de-F10-s3}{§. 3}) in dem System
\[\frac{\partial z_1}{\partial x_\alpha} \cdots \frac{\partial z_k}{\partial x_\alpha} \qquad (\alpha = 1, \ldots n) \tag{\(\zeta\).}\]
alle Determinanten \(k\)\textsuperscript{ten} Grades verschwinden, während doch \(z_1, \ldots z_k\) als unabhängig vorausgesetzt sind.

1) Damit nun auch in (\(\gamma\).) alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden, ist nothwendig und hinreichend, dass \(f = z_{k+1}\) den \(n+k-m\) partiellen Differentialgleichungen genügt, welche man aus
\[A_1\frac{\partial f}{\partial x_1} + \cdots + A_n\frac{\partial f}{\partial x_n} = 0 \tag{\(\eta\).}\]
erhält, indem man für \(A_1, \ldots A_n\) der Reihe nach alle Werthe setzt, die sich für \(u_1, \ldots u_n\) aus den Gleichungen (\(\varepsilon\).) ergeben. Diesen Differentialgleichungen genügen aber alle von \(x_{n+1}, \ldots x_{n+k}\) freien Functionen, welche gleich willkürlichen Constanten gesetzt, Integrale der totalen Differentialgleichungen\NFolio{F10}{308}
\[\left\{\begin{aligned} &a_{\alpha 1}\,dx_1+\cdots+a_{\alpha n}\,dx_n+\frac{\partial z_1}{\partial x_\alpha}\,dx_{n+1}+\cdots+\frac{\partial z_k}{\partial x_\alpha}\,dx_{n+k} &&=0 \qquad (\alpha=1,\ \ldots\ n)\\ &\frac{\partial z_\varkappa}{\partial x_1}\,dx_1+\cdots+\frac{\partial z_\varkappa}{\partial x_n}\,dx_n &&=0 \qquad (\varkappa=1,\ \ldots\ k)\end{aligned}\right. \tag{\(\vartheta\).}\]
sind. Bedeuten \(\alpha\), \(\beta\) Zahlen von 1 bis \(n\) und \(\varkappa\), \(\lambda\) Zahlen von 1 bis \(k\), und setzt man
\[b_\alpha=a_\alpha+\frac{\partial z_1}{\partial x_\alpha}\,x_{n+1}+\cdots+\frac{\partial z_k}{\partial x_\alpha}\,x_{n+k},\quad b_{n+\varkappa}=0\]
und
\[b_{\alpha\beta}=\frac{\partial b_\alpha}{\partial x_\beta}-\frac{\partial b_\beta}{\partial x_\alpha},\]
so ist
\[b_{\alpha\beta}=a_{\alpha\beta},\quad b_{\alpha,n+\varkappa}=\frac{\partial z_\varkappa}{\partial x_\alpha},\quad b_{n+\varkappa,n+\lambda}=0.\]
Daher können die Differentialgleichungen (\(\vartheta\).) in der Form
\[\begin{gathered} b_{\alpha 1}\,dx_1+\cdots+b_{\alpha n}\,dx_n+b_{\alpha,n+1}\,dx_{n+1}+\cdots+b_{\alpha,n+k}\,dx_{n+k}=0\\ \qquad (\alpha=1,\ \ldots\ n,\ n+1,\ \ldots\ n+k)\end{gathered}\]
geschrieben werden. Nach \Go{de-F10-s19}{§. 19} folgt daraus, dass sie ein vollständiges System bilden.

Da in dem System (\(\zeta\).) nicht alle Determinanten \(k\)\textsuperscript{ten} Grades verschwinden, so lassen sich die Differentialgleichungen (\(\vartheta\).) nach \(dx_{n+1},\ \ldots\ dx_{n+k}\) auflösen. Unter den Differentialgleichungen (\(\vartheta\).) und zwar bereits unter den \(n\) ersten sind \(m\) unabhängig. Aus ihnen lassen sich, wie in \Go{de-F10-s22}{§. 22}, \(m-k\) von den Variablen \(x_{n+1},\ \ldots\ x_{n+k}\) freie herleiten. Nach \Go{de-F10-s18}{§. 18} haben sie daher \(m-k\) von diesen Variablen freie Integrale. Da folglich die \(n-(m-k)\) partiellen Differentialgleichungen (\(\eta\).) \(m-k\) unabhängige Lösungen haben, so bilden sie ein vollständiges System. Zu jenen \(m-k\) Lösungen gehören nach den letzten \(k\) Gleichungen (\(\varepsilon\).) die Functionen \(z_1,\ \ldots\ z_k\). Die Differentialgleichungen (\(\eta\).) haben daher \(m-2k\) von diesen und unter einander unabhängige Lösungen, also mindestens zwei, so lange \(k<r\) ist.

2) Damit in der Determinante (\(\delta\).) alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden, ist es nothwendig und hinreichend, dass alle Werthe von \(u_1,\ \ldots\ u_n\), welche den Gleichungen (\(\varepsilon\).) genügen, auch die Gleichung
\[\left(a_1-\frac{\partial z_0}{\partial x_1}\right)u_1+\cdots+\left(a_n-\frac{\partial z_0}{\partial x_n}\right)u_n=0\] \NFolio{F10}{309}befriedigen, oder wenn man
\[a_1u_1+\cdots+a_nu_n=u \tag{\(\iota\).}\]
setzt, die Gleichung
\[\frac{\partial z_0}{\partial x_1}\,u_1+\cdots+\frac{\partial z_0}{\partial x_n}\,u_n=u.\]
Es muss also \(x=z_0\) dem System nicht homogener linearer partieller Differentialgleichungen Genüge leisten, das man aus
\[A_1\frac{\partial x}{\partial x_1}+\cdots+A_n\frac{\partial x}{\partial x_n}=A \tag{\(\varkappa\).}\]
erhält, indem man für \(A,\penalty300 \ A_1,\penalty300 \ \ldots\ A_n\) der Reihe nach alle Werthe setzt, die sich aus den Gleichungen (\(\varepsilon\).) und (\(\iota\).) für \(u,\penalty300 \ u_1,\penalty300 \ \ldots\ u_n\) ergeben. Denkt man sich \(x\) als Function von \(x_1,\ \ldots\ x_n\) durch eine Gleichung \(f(x,\penalty300 \ x_1,\penalty300 \ \ldots\ x_n)=\alpha\) bestimmt, so genügt \(f\) dem System homogener partieller Differentialgleichungen
\[A\frac{\partial f}{\partial x}+A_1\frac{\partial f}{\partial x_1}+\cdots+A_n\frac{\partial f}{\partial x_n}=0.\]
Man muss also alle Lösungen dieser Differentialgleichungen ermitteln, welche \(x\) wirklich enthalten. Setzt man eine solche einer Constanten gleich, so ist sie (\Go{de-F10-s13}{§. 13}) ein von \(x_{n+1},\ \ldots\ x_{n+k}\) freies Integral des Systems totaler Differentialgleichungen, das von den Gleichungen (\(\vartheta\).), verbunden mit
\[a_1\,dx_1+\cdots+a_n\,dx_n-dx=0 \tag{\(\lambda\).}\]
gebildet wird. Man erhält also jede Lösung der partiellen Differentialgleichungen (\(\varkappa\).), indem man ein Integral der totalen Differentialgleichungen (\(\vartheta\).) und (\(\lambda\).), das die Variable \(x\), nicht aber \(x_{n+1},\ \ldots\ x_{n+k}\) enthält, nach \(x\) auflöst.

Die totalen Differentialgleichungen (\(\vartheta\).) haben \(m\) unabhängige Integrale, von denen \(m-k\)
\[f_{k+1}=\alpha_{k+1},\quad \ldots\quad f_m=\alpha_m \tag{\(\mu\).}\]
von \(x_{n+1},\ \ldots\ x_{n+k}\) frei sind. Nachdem sie ermittelt sind, werden nach \Go{de-F10-s18}{§. 18} für \(x_{n+1},\ \ldots\ x_{n+k}\) durch Quadraturen Ausdrücke von der Form
\[x_{n+1}=f_1+\alpha_1,\quad \ldots\quad x_{n+k}=f_k+\alpha_k \tag{\(\nu\).}\]
gefunden, in denen \(f_1,\ \ldots\ f_k\) Functionen von \(x_1,\ \ldots\ x_n\) sind. Die \(m-k\) \NFolio{F10}{310}Gleichungen (\(\mu\).) und die \(k\) Gleichungen (\(\nu\).) bilden \(m\) unabhängige Integrale der Differentialgleichungen (\(\vartheta\).). Wegen der Unabhängigkeit von \(f_{k+1},\ \ldots\ f_m\) ist es möglich \(n-(m-k)\) Functionen \(u,\penalty300 \ v,\penalty300 \ \ldots\) der Variablen \(x_1,\ \ldots\ x_n\) so zu wählen, dass \(f_{k+1},\penalty300 \ \ldots\ f_n,\penalty300 \ u,\penalty300 \ v,\penalty300 \ \ldots\)\Sic{f114} \(n\) unabhängige Functionen dieser Veränderlichen sind. Dann sind auch umgekehrt \(x_1,\ \ldots\ x_n\) Functionen jener Grössen, oder wegen (\(\mu\).) allein von \(u,\penalty300 \ v,\penalty300 \ \ldots\), und mittelst der Gleichungen (\(\nu\).) lassen sich auch \(x_{n+1},\ \ldots\ x_{n+k}\) durch diese Variablen ausdrücken. Die so bestimmten Functionen der Veränderlichen \(u,\penalty300 \ v,\penalty300 \ \ldots\) genügen den Gleichungen
\[\begin{aligned} &a_{\alpha 1}\frac{\partial x_1}{\partial v}+\cdots+a_{\alpha n}\frac{\partial x_n}{\partial v}+\frac{\partial z_1}{\partial x_\alpha}\,\frac{\partial x_{n+1}}{\partial v}+\cdots+\frac{\partial z_k}{\partial x_\alpha}\,\frac{\partial x_{n+k}}{\partial v}=0 &&\qquad (\alpha=1,\ \ldots\ n)\\ &\frac{\partial z_\varkappa}{\partial x_1}\,\frac{\partial x_1}{\partial u}+\cdots+\frac{\partial z_\varkappa}{\partial x_n}\,\frac{\partial x_n}{\partial u}=0 &&\qquad (\varkappa=1,\ \ldots\ k).\end{aligned}\]
Multiplicirt man die ersten \(n\) Gleichungen der Reihe nach mit \(\frac{\partial x_1}{\partial u},\ \ldots\ \frac{\partial x_n}{\partial u}\) und addirt sie, so erhält man in Folge der letzten \(k\) Gleichungen
\[\underset{\alpha,\beta}{\sum\nolimits_1^n}a_{\alpha\beta}\frac{\partial x_\alpha}{\partial u}\,\frac{\partial x_\beta}{\partial v}=0\]
oder
\[\frac{\partial}{\partial v}\left(\sum a_\alpha\frac{\partial x_\alpha}{\partial u}\right)-\frac{\partial}{\partial u}\left(\sum a_\alpha\frac{\partial x_\alpha}{\partial v}\right)=0.\]
Daher wird \(a_1\,dx_1+\cdots+a_n\,dx_n\) ein vollständiges Differential, wenn man für \(x_1,\ \ldots\ x_n\) ihre Ausdrücke in \(u,\penalty300 \ v,\penalty300 \ \ldots\) setzt. Durch Integration der Differentialgleichung (\(\lambda\).) ergiebt sich also eine Gleichung von der Form
\[x=\psi(u,\ v,\ \ldots)+\alpha,\]
oder weil \(u,\penalty300 \ v,\penalty300 \ \ldots\) Functionen von \(x_1,\ \ldots\ x_n\) \Sperr{allein} sind
\[x=\varphi(x_1,\ \ldots\ x_n)+\alpha.\]
Die so gefundenen Functionen \(\varphi\) sind die sämmtlichen Lösungen des Systems partieller Differentialgleichungen (\(\varkappa\).).

Da nunmehr die obigen Behauptungen beide bewiesen sind, so ist klar, dass man in beliebiger Reihenfolge die Functionen \(z_0,\penalty300 \ z_1,\penalty300 \ \ldots\ z_r\) so bestimmen kann, dass in \Go{de-q-F10-26-38}{(38.)} alle partialen Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden. Man kann z. B. erst \(z_1,\ \ldots\ z_r\) bestimmen und findet dann \(z_0\) durch eine Quadratur. Dies ist die von \emph{Clebsch} (Bd. 60, §. 9, S. 222) angegebene Methode.

Aus der Gleichung \Go{de-q-F10-26-37}{(37.)} ergiebt sich
\[a_\alpha=\frac{\partial z_0}{\partial x_\alpha}+\sum\limits_{\varrho}z_{r+\varrho}\frac{\partial z_\varrho}{\partial x_\alpha}\] \NFolio{F10}{311}und daher
\[a_{\alpha\beta}=\sum\limits_{\varrho}\frac{\partial z_\varrho}{\partial x_\alpha}\,\frac{\partial z_{r+\varrho}}{\partial x_\beta}-\frac{\partial z_{r+\varrho}}{\partial x_\alpha}\,\frac{\partial z_\varrho}{\partial x_\beta}.\]
Folglich entsteht die Determinante \Go{de-q-F10-7-16}{(16.)} durch Zusammensetzung der beiden Systeme
\[\begin{array}{cccccccc@{\qquad}cccccccc} 0 & \frac{\partial z_0}{\partial x_1} & \frac{\partial z_1}{\partial x_1} & \ldots & \frac{\partial z_r}{\partial x_1} & \frac{\partial z_{r+1}}{\partial x_1} & \ldots & \frac{\partial z_{2r}}{\partial x_1} & -\frac{\partial z_0}{\partial x_1} & 0 & \frac{\partial z_{r+1}}{\partial x_1} & \ldots & \frac{\partial z_{2r}}{\partial x_1} & -\frac{\partial z_1}{\partial x_1} & \ldots & -\frac{\partial z_r}{\partial x_1}\\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots\\ 0 & \frac{\partial z_0}{\partial x_n} & \frac{\partial z_1}{\partial x_n} & \ldots & \frac{\partial z_r}{\partial x_n} & \frac{\partial z_{r+1}}{\partial x_n} & \ldots & \frac{\partial z_{2r}}{\partial x_n} & -\frac{\partial z_0}{\partial x_n} & 0 & \frac{\partial z_{r+1}}{\partial x_n} & \ldots & \frac{\partial z_{2r}}{\partial x_n} & -\frac{\partial z_1}{\partial x_n} & \ldots & -\frac{\partial z_r}{\partial x_n}\\ 1 & 0 & 0 & \ldots & 0 & z_{r+1} & \ldots & z_{2r} & 0 & 1 & z_{r+1} & \ldots & z_{2r} & 0 & \ldots & 0. \end{array}\]
Da in \Go{de-q-F10-7-16}{(16.)} der höchste Grad nicht verschwindender Unterdeterminanten gleich \(m+2\) ist, so können in keinem dieser beiden Systeme alle Determinanten \((m+2)\)\textsuperscript{ten} Grades gleich Null sein. Demnach können in dem Systeme
\[\begin{array}{cccc} \frac{\partial z_0}{\partial x_\alpha} & \frac{\partial z_1}{\partial x_\alpha} & \ldots & \frac{\partial z_m}{\partial x_\alpha} \end{array} \qquad (\alpha=1,\ \ldots\ n)\]
nicht alle Determinanten \((m+1)\)\textsuperscript{ten} Grades verschwinden und folglich sind die \(m+1\) Functionen \(z_0,\penalty300 \ z_1,\penalty300 \ \ldots\ z_m\) unter einander unabhängig.

Nunmehr lassen sich aus der Gleichung \Go{de-q-F10-26-37}{(37.)} die nämlichen Folgerungen ziehen, wie in \Go{de-F10-s25}{§. 25} aus der Gleichung \Go{de-q-F10-25-32}{(32.)}. Alle Differentialausdrücke von der Invariante \(p=2r+1\) sind äquivalent. Ihre reducirte Form ist\FA{q-F10-26-39}
\[dz_0+z_{r+1}\,dz_1+\cdots+z_{2r}\,dz_r. \tag{39.}\]
Sie bilden die \((2r+1)\)\textsuperscript{te} Klasse, deren \emph{Repräsentant} der Ausdruck \Go{de-q-F10-26-39}{(39.)} ist, wenn in demselben \(z_0,\penalty300 \ z_1,\penalty300 \ \ldots\ z_{2r}\) unabhängige Veränderliche bedeuten. Die allgemeinste Transformation zweier Differentialausdrücke \(p\)\textsuperscript{ter} Klasse in einander wird gefunden, indem man den einen in einer bestimmten, den andern in der allgemeinsten Weise auf die reducirte Form bringt, und dann die \(p\) Variablen der einen reducirten Form denen der anderen der Reihe nach gleichsetzt. Jede Substitution, welche einen Differentialausdruck \(p\)\textsuperscript{ter} Klasse in einen anderen überführt, kann auf eine solche Form gebracht werden, dass sie nur \(p\) nothwendige, dagegen \(n-p\) überflüssige Gleichungen enthält.

Damit ist die Eintheilung der linearen Differentialausdrücke erster Ordnung in Klassen vollendet. Die Differentialausdrücke erster Klasse sind die vollständigen Differentiale; ihr Repräsentant ist \(dz_0\). Die zweiter Klasse \NFolio{F10}{312}können durch einen Factor zu einem vollständigen Differentiale gemacht werden; ihr Repräsentant ist \(z_2dz_1\), wo \(z_1\) und \(z_2\) unabhängig sind. Sind \(z_0,\penalty300  z_1,\penalty300  \ldots z_{2r}\) unabhängige Veränderliche, so repräsentirt \Go{de-q-F10-25-35}{(35.)} die Differentialausdrücke \(2r\)\textsuperscript{ter} und \Go{de-q-F10-26-39}{(39.)} die \((2r+1)\)\textsuperscript{ter} Klasse.

\Head{\SecMark{F10-s27}{§ 27. Transformation eines Differentialausdrucks in einen anderen mit weniger Variablen}§. 27. Transformation eines Differentialausdrucks in einen anderen mit weniger Variablen.}
\emph{Clebsch} hat gezeigt (dieses Journal, Bd. 61, S. 147), dass ein Differentialausdruck \(a_1dx_1+\cdots+a_mdx_m\), für welchen die Determinante \(\sum\pm a_{11}\ldots a_{mm}\) von Null verschieden ist, also \(m\) eine gerade Zahl \((=2r)\) ist, auf die Form \(z_{r+1}dz_1+\cdots+z_{2r}dz_r\) gebracht werden kann, in der \(z_1, \ldots z_m\) unabhängige Functionen von \(x_1, \ldots x_n\)\Sic{f115} sind. Wenn man dieses Resultat als bekannt voraussetzt, so lässt sich der Beweis des Satzes, dass für irgend zwei Differentialausdrücke die Uebereinstimmung der Invariante \(p\) die hinreichende Aequivalenzbedingung ist, leicht in der folgenden Weise führen, die eine Erweiterung der ursprünglichen \emph{Pfaff}schen Methode ist (Vgl. \Go{de-F10-s12}{§. 12}).

Ist in der Determinante \Go{de-q-F10-7-15}{(15.)} \(m(=2r)\) der höchste Grad nicht verschwindender Unterdeterminanten, so enthält das nach \Go{de-F10-s19}{§. 19} vollständige System\FA{q-F10-27-27}
\[a_{\alpha1}dx_1+\cdots+a_{\alpha n}dx_n=0 \qquad (\alpha=1, \ldots n) \tag{27.}\]
\(m\) unabhängige Differentialgleichungen, und hat \(m\) unabhängige Integrale \(y_\mu=\beta_\mu\,(\mu=1,\penalty300  \ldots m)\). Es ist nun möglich die \(n-m\) Functionen \(y_\nu\,(\nu=m+1,\penalty300  \ldots n)\) der Variablen \(x_1, \ldots x_n\) so zu wählen, dass \(y_1, \ldots y_n\) \(n\) unabhängige Functionen sind. (Ist z. B., was ohne Beschränkung der Allgemeinheit angenommen werden kann, \(\sum\pm a_{11}\ldots a_{mm}\) von Null verschieden, so sind (\Go{de-F10-s18}{§. 18}) \(y_1, \ldots y_m\), als Functionen von \(x_1, \ldots x_m\) betrachtet, unabhängig, und daher kann man \(y_\nu=x_\nu\) \((\nu=m+1, \ldots n)\) setzen.) Dann sind \(x_1, \ldots x_n\) \(n\) unabhängige Functionen von \(y_1, \ldots y_n\), welche den Gleichungen
\[a_{\alpha1}\frac{\partial x_1}{\partial y_\nu}+\cdots+a_{\alpha n}\frac{\partial x_n}{\partial y_\nu}=0 \qquad (\alpha=1, \ldots n;\ \nu=m+1, \ldots n) \tag{\(\alpha\).}\]
genügen. Nun gehe der Differentialausdruck \Go{de-q-F10-1-1}{(1.)}, wenn \(y_1, \ldots y_n\) als unabhängige Variable eingeführt werden, in
\[\sum a\,dx=b_1dy_1+\cdots+b_mdy_m+b_{m+1}dy_{m+1}+\cdots+b_ndy_n=\sum b_\mu dy_\mu+\sum b_\nu dy_\nu \tag{\(\beta\).}\]
über, wo\NFolio{F10}{313}
\[b_\gamma=\sum a\frac{\partial x}{\partial y_\gamma} \qquad (\gamma=1, \ldots n) \tag{\(\gamma\).}\]
ist, \(\mu\) (hier wie im Folgenden) die Zahlen von 1 bis \(m\), \(\nu\) die von \(m+1\) bis \(n\) durchläuft. Multiplicirt man die Gleichung (\(\alpha\).) mit \(\frac{\partial x_\alpha}{\partial y_\gamma}\) und summirt man nach \(\alpha\) von 1 bis \(n\), so erhält man
\[\sum\limits_{\alpha,\beta}a_{\alpha\beta}\frac{\partial x_\alpha}{\partial y_\gamma}\frac{\partial x_\beta}{\partial y_\nu}=0\]
oder
\[\frac{\partial}{\partial y_\nu}\left(\sum a\frac{\partial x}{\partial y_\gamma}\right)-\frac{\partial}{\partial y_\gamma}\left(\sum a\frac{\partial x}{\partial y_\nu}\right)=0\]
oder endlich nach (\(\gamma\).)
\[b_{\gamma\nu}=\frac{\partial b_\gamma}{\partial y_\nu}-\frac{\partial b_\nu}{\partial y_\gamma}=0 \qquad (\gamma=1, \ldots n;\ \nu=m+1, \ldots n). \tag{\(\delta\).}\]
Es verschwindet also \(b_{\alpha\beta}\), wenn eine der Zahlen \(\alpha\) oder \(\beta\) grösser als \(m\) ist. Von den partialen Determinanten \(m\)\textsuperscript{ten} Grades der Determinante \(n\)\textsuperscript{ten} Grades \(|b_{\alpha\beta}|\) kann daher nur \(\sum\pm b_{11}\ldots b_{mm}=B\) von Null verschieden sein. Da aber (\Go{de-F10-s21}{§. 21}.) in \(|b_{\alpha\beta}|\) der höchste Grad nicht verschwindender Unterdeterminanten ebenso gross ist, wie in \(|a_{\alpha\beta}|\), also gleich \(m\), so muss \(B\) von Null verschieden sein. Es sind jetzt zwei Fälle zu unterscheiden:

1) Der Ausdruck \Go{de-q-F10-1-1}{(1.)} lasse sich linear aus den Ausdrücken \Go{de-q-F10-27-27}{(27.)} zusammensetzen. Dann ist (\Go{de-F10-s7}{§. 7}) auch in der Determinante \Go{de-q-F10-7-16}{(16.)} \(m\) der höchste Grad nicht verschwindender Unterdeterminanten, und die Invariante \(p\) ist gleich \(2r\).

Aus den Gleichungen (\(\alpha\).) folgt in diesem Falle
\[b_\nu=a_1\frac{\partial x_1}{\partial y_\nu}+\cdots+a_n\frac{\partial x_n}{\partial y_\nu}=0.\]
Nach Formel (\(\delta\).) ist daher
\[\frac{\partial b_\gamma}{\partial y_\nu}=0\]
und nach Gleichung (\(\beta\).)
\[\sum a\,dx=\sum b_\mu dy_\mu,\]
wo \(b_1, \ldots b_m\) nur die Variablen \(y_1, \ldots y_m\) enthalten, und die Determinante \(B\) von Null verschieden ist. Nach dem als bekannt vorausgesetztem\Sic{f116} Satze von \emph{Clebsch} lassen sich daher \(m(=2r)\) unabhängige Functionen \(z_1, \ldots z_m\) von \NFolio{F10}{314}\(y_1, \ldots y_m\) so bestimmen, dass
\[\sum b_\mu dy_\mu=\sum\limits_{\varrho}{}_1^r z_{r+\varrho}dz_\varrho\]
ist. Drückt man \(y_1, \ldots y_m\) durch \(x_1, \ldots x_n\) aus, so sind \(z_1, \ldots z_m\) \(m\) unabhängige Functionen von \(x_1, \ldots x_n\), welche der Gleichung
\[\sum a\,dx=\sum\limits_{\varrho}{}_1^r z_{r+\varrho}dz_\varrho \tag{32.}\]
genügen.

2) Der Ausdruck \Go{de-q-F10-1-1}{(1.)} lasse sich nicht linear aus den Ausdrücken \Go{de-q-F10-27-27}{(27.)} zusammensetzen. Dann ist in der Determinante \Go{de-q-F10-7-16}{(16.)} \(m+2\) der höchste Grad nicht verschwindender Unterdeterminanten, und die Invariante \(p\) ist gleich \(2r+1\). Die Gleichungen (\(\delta\).) zeigen, dass \(\sum b_\nu dy_\nu\), wenn \(y_1, \ldots y_m\) als constant betrachtet werden, das vollständige Differential einer Function \(z_0\) von \(y_1, \ldots y_n\) ist, dass also
\[b_\nu=\frac{\partial z_0}{\partial y_\nu}, \qquad (\nu=m+1, \ldots n) \tag{\(\varepsilon\).}\]
\[\sum b_\nu dy_\nu=\sum\frac{\partial z_0}{\partial y_\nu}dy_\nu=dz_0-\sum\frac{\partial z_0}{\partial y_\mu}dy_\mu\]
und daher nach Gleichung (\(\beta\).)
\[\sum a\,dx=dz_0+\sum c_\mu dy_\mu \tag{\(\zeta\).}\]
ist, wo
\[c_\mu=b_\mu-\frac{\partial z_0}{\partial y_\mu} \qquad (\mu=1, \ldots m) \tag{\(\eta\).}\]
gesetzt ist. Da nach den Formeln (\(\varepsilon\).) und (\(\eta\).)
\[\frac{\partial b_\mu}{\partial y_\nu}-\frac{\partial b_\nu}{\partial y_\mu}=\frac{\partial c_\mu}{\partial y_\nu}\]
ist, so ergiebt sich aus Gleichung (\(\delta\).)
\[\frac{\partial c_\mu}{\partial y_\nu}=0.\]
Die Functionen \(c_1, \ldots c_m\) hängen also nur von \(y_1, \ldots y_m\) ab. Sind ferner \(\alpha\) und \(\beta\) beide kleiner\Sic{f117} als \(m\), so ist nach Formel (\(\eta\).)
\[c_{\alpha\beta}=\frac{\partial c_\alpha}{\partial y_\beta}-\frac{\partial c_\beta}{\partial y_\alpha}=b_{\alpha\beta}.\]
Folglich ist die Determinante
\[\sum\pm c_{11}\ldots c_{mm}=B,\] \NFolio{F10}{315}also von Null verschieden. Daher lassen sich \(m\) unabhängige Functionen \(z_1, \ldots z_m\) von \(y_1, \ldots y_m\) so bestimmen, dass
\[\sum c_\mu dy_\mu=\sum\limits_{\varrho}{}_1^r z_{r+\varrho}dz_\varrho\]
und folglich nach (\(\zeta\).)
\[\sum a\,dx=dz_0+\sum\limits_{\varrho}{}_1^r z_{r+\varrho}dz_\varrho \tag{37.}\]
wird. Die Unabhängigkeit der \(m+1\) Functionen \(z_0,\penalty300  z_1,\penalty300  \ldots z_m\) ist schon in \Go{de-F10-s26}{§. 26}, S. 311 aus der Voraussetzung bewiesen, dass in der Determinante \Go{de-q-F10-7-16}{(16.)} \(m+2\) der höchste Grad nicht verschwindender Unterdeterminanten ist.

Zürich, im September 1876.

\ShortRule
\Head{\SecMark{F10-h1018}{Druckfehler}\Sperr{Druckfehler}.}
S. 231, Z. 15 statt „in einer Determinante“ lese man „in einer schiefen Determinante.“

\selectlanguage{german}\frenchspacing
\UnitStart{F11}{1}{1877b. Zur Theorie der elliptischen Functionen}{1}
\Source{With Ludwig Stickelberger. \emph{Journal für die reine und angewandte Mathematik} 83 (1877), pp.~175–179}
\NFolio{F11}{175}\ChapTitle{Zur Theorie der elliptischen Functionen.}
\Center{(Von den Herren \emph{Frobenius} und \emph{Stickelberger} in Zürich.)}
\ShortRule
Die merkwürdige Formel, welche Herr \emph{Hermite} in einer kürzlich erschienenen Notiz über elliptische Functionen mitgetheilt hat (dieses Journal Bd. 82, S. 343), veranlasst uns, auf den Zusammenhang zwischen einigen verwandten Formeln hinzuweisen. Um von der allgemeinen Gleichung, von der wir ausgehen, zu der specielleren des Herrn \emph{Hermite} und von da zu der noch specielleren zu gelangen, welche Herr \emph{Kiepert}\Fn{\emph{Kiepert}, Wirkliche Ausführung der ganzzahligen Multiplication der elliptischen Functionen, dieses Journal Bd. 76, S. 21. Daselbst findet man die Definition der Functionen \(\sigma(u)\) und \(\wp(u)\), welche Herr \emph{Weierstrass} in die Theorie der elliptischen Functionen eingeführt hat, sowie eine kurze Zusammenstellung ihrer wichtigsten Eigenschaften. Betreffs der Formeln und Sätze aus dieser Theorie die wir im Folgenden gebrauchen werden, verweisen wir daher auf jene Abhandlung.} seiner Lösung des Multiplicationsproblems zu Grunde gelegt hat, bedienen wir uns eines Grenzüberganges, den wir zunächst allgemein darstellen wollen.

Seien
\[f_0(u),\quad f_1(u),\quad\ldots\quad f_n(u)\]
\(n+1\) nach ganzen positiven Potenzen von \(u\) geordnete convergente Reihen und
\[u_0,\quad u_1,\quad\ldots\quad u_n\]
irgend welche Werthe innerhalb ihres gemeinsamen Convergenzbereiches. Dann kann die Determinante \((n+1)\)\textsuperscript{ten} Grades
\[|f_{\alpha}(u_{\beta})|=F(u_0,u_1,\ldots u_n)\]
in eine nach Potenzen von \(u_0\), \(u_1\), \(\ldots\) \(u_n\) fortschreitende convergente Reihe entwickelt und diese als alternirende Function auf die Form
\[F=G(u_0,u_1,\ldots u_n)\prod(u_{\alpha}-u_{\beta})\]
gebracht werden, wo die symmetrische Function \(G\) ebenfalls eine nach \emph{positiven} Potenzen von \(u_0\), \(u_1\), \(\ldots\) \(u_n\) fortschreitende convergente Reihe ist. (In dem Differenzenproducte sollen hier und im Folgenden \(\alpha\) und \(\beta\) die Paare der Zahlen \(0,\penalty300 1,\penalty300 \ldots n\) so durchlaufen, dass \(\alpha>\beta\) ist.) Dann lässt sich der Werth, den die Function \(G(u_0,\penalty300 u_1,\penalty300 \ldots u_n)\) annimmt, wenn die \NFolio{F11}{176}\(n+1\) Variabeln alle gleich \(u\) gesetzt werden, leicht in Form einer Determinante angeben. Setzt man der Einfachheit halber, unter \(h\) eine kleine Grösse verstehend,
\[u_{\beta}=u+\beta h,\quad(\beta=0,1,\ldots n)\]
und bedient man sich der Bezeichnung
\[\Delta f(u)=f(u+h)-f(u),\]
so ist nach einem bekannten Determinantensatze
\[|f_{\alpha}(u_{\beta})|=|\Delta^{\beta}f_{\alpha}(u)|\]
und folglich
\[G=\frac{F}{\prod(u_{\alpha}-u_{\beta})}=\frac{1}{\prod(\alpha-\beta)}\left|\frac{\Delta^{\beta}f_{\alpha}(u)}{h^{\beta}}\right|.\]

Daraus erhält man, indem man \(h\) sich der Grenze 0 nähern lässt, die gesuchte Relation\FA{q-F11-0-1}
\[\lim\frac{F(u_0,u_1,\ldots u_n)}{\prod(u_{\alpha}-u_{\beta})}=\frac{1}{\prod(\alpha-\beta)}|f_{\alpha}^{(\beta)}(u)|.\tag{1.}\]

Auf der linken Seite sollen hier erst, nachdem der Quotient in eine nach positiven Potenzen von \(u_0\), \(u_1\), \(\ldots\) \(u_n\) fortschreitende Reihe entwickelt ist, die Argumente alle gleich \(u\) gesetzt werden.

Ein ähnliches Verfahren wenden wir jetzt auf die Determinante
\[R=\begin{vmatrix}0&1&\ldots&1\\1&\psi(u_0+v_0)&\ldots&\psi(u_0+v_n)\\\dots&\dots&\dots&\dots\\1&\psi(u_n+v_0)&\ldots&\psi(u_n+v_n)\end{vmatrix},\]
an, wo
\[\psi(u)=\frac{d\log\sigma(u)}{du}\]
ist. Die Differenz \(\psi(u+v)-\psi(u)\) ist eine doppelt periodische Function von \(u\). Indem man daher die Elemente der ersten Zeile von \(R\), mit \(\psi(u_0)\) multiplicirt, von denen der zweiten Zeile subtrahirt, erkennt man, dass diese Determinante eine doppelt periodische Function von \(u_0\) ist. Da sich der nämliche Schluss auf die übrigen in \(R\) eingehenden Variabeln anwenden lässt, so hat also diese Function von \(2n+2\) Argumenten die merkwürdige Eigenschaft in Bezug auf jedes derselben doppelt periodisch zu sein.

Die Function \(\psi(u)\) wird nur für \(u=0\) (und die congruenten Werthe) unendlich, und ihre Entwickelung nach aufsteigenden Potenzen von \(u\) beginnt \NFolio{F11}{177}mit \(\frac{1}{u}\). Als Function von \(u_0\) betrachtet, wird daher \(R\) nur für die \(n+1\) Werthe
\[u_0=-v_0,\quad-v_1,\quad\ldots\quad-v_n\]
und die congruenten unendlich gross von der ersten Ordnung. Dagegen verschwindet \(R\) offenbar für
\[u_0=u_1,\quad\ldots\quad u_n.\]

Nun wird aber eine elliptische Function\Fn{\emph{Elliptische Function} nennen wir nach Herrn \emph{Weierstrass} jede doppelt periodische Function, welche im Endlichen überall den Charakter einer rationalen hat, d. h. in der Umgebung jedes endlichen Werthes \(a\) in eine nach ganzen Potenzen von \(u-a\) geordnete convergente Reihe entwickelt werden kann, die negative Potenzen nur in endlicher Anzahl enthält.} für eben so viele Werthe Null wie unendlich, und es ist (nach dem \emph{Abel}schen Theorem) die Summe der Werthe, für welche sie verschwindet, der Summe der Werthe, für welche sie unendlich wird, congruent. (\emph{Briot} et \emph{Bouquet}, Fonctions elliptiques, II. éd., p. 241, Théor. III; p. 242, Théor. V. \emph{Kiepert}, l. c. S. 24 u. 25.) Folglich muss \(R\) noch für einen \((n+1)\)\textsuperscript{ten} Werth von \(u_0\) verschwinden, der aus der Gleichung
\[u_0+v_0+\cdots+u_n+v_n=0\]
zu berechnen ist. Nach einem bekannten Satze (\emph{Briot} et \emph{Bouquet}, p. 242, Théor. IV; p. 243, Théor. VI. \emph{Kiepert}, l. c.) ist daher jene Determinante bis auf einen von \(u_0\) unabhängigen Factor gleich
\[\frac{\sigma(u_0+v_0+\cdots+u_n+v_n)\sigma(u_1-u_0)\sigma(u_2-u_0)\ldots\sigma(u_n-u_0)}{\sigma(u_0+v_0)\sigma(u_0+v_1)\ldots\sigma(u_0+v_n)}.\]
Untersucht man in ähnlicher Weise ihre Abhängigkeit von den übrigen \(2n+1\) Argumenten, so ergiebt sich\Fn{Für \(n=1\) stimmt diese Formel im wesentlichen mit derjenigen überein, welche \emph{Jacobi} im 15. Bande dieses Journals (S. 204, 13) angegeben hat.} bis auf einen constanten Factor\FA{q-F11-0-2}
\[\left\{\begin{aligned}&-\begin{vmatrix}0&1&\ldots&1\\1&\frac{\sigma'(u_0+v_0)}{\sigma(u_0+v_0)}&\ldots&\frac{\sigma'(u_0+v_n)}{\sigma(u_0+v_n)}\\\dots&\dots&\dots&\dots\\1&\frac{\sigma'(u_n+v_0)}{\sigma(u_n+v_0)}&\ldots&\frac{\sigma'(u_n+v_n)}{\sigma(u_n+v_n)}\end{vmatrix}\\&=\frac{\sigma(u_0+v_0+\cdots+u_n+v_n)\prod\sigma(u_{\alpha}-u_{\beta})\prod\sigma(v_{\alpha}-v_{\beta})}{\prod\sigma(u_{\alpha}+v_{\beta})}.\end{aligned}\right.\tag{2.}\]
Im Nenner der rechten Seite ist das Product auf alle Paare der Zahlen von 0 bis \(n\) zu erstrecken, im Zähler nur auf solche, für welche \(\alpha>\beta\) ist.

\NFolio{F11}{178}Dass der constante Factor in der Gleichung \Go{de-q-F11-0-2}{(2.)} richtig angegeben ist, sieht man ohne weiteres für \(n=0\), und allgemein leicht durch den Schluss von \(n\) auf \(n+1\). Multiplicirt man nämlich auf der linken Seite die Elemente der letzten Zeile mit \(u_n+v_n\) und setzt dann \(u_n=-v_n\), so verschwinden sie mit Ausnahme des letzten, welches gleich 1 wird. Daher geht \(R\) in die analog aus den \(n\) Argumentenpaaren \(u_0\), \(v_0\), \(\ldots\) \(u_{n-1}\), \(v_{n-1}\) gebildete Determinante über. In dem Ausdrucke auf der rechten Seite der Gleichung (1.)\Sic{f118} ist für \(u_n=-v_n\)
\[\begin{gathered}\lim\frac{u_n+v_n}{\sigma(u_n+v_n)}=1,\\\frac{\sigma(u_n-u_{\beta})\sigma(v_n-v_{\beta})}{\sigma(v_n+u_{\beta})\sigma(u_n+v_{\beta})}=1\quad(\beta=0,1,\ldots n-1).\end{gathered}\]
Derselbe geht also ebenfalls in die analog aus den \(n\) Argumentenpaaren \(u_0\), \(v_0\), \(\ldots\) \(u_{n-1}\), \(v_{n-1}\) gebildete Function über.

In der Gleichung \Go{de-q-F11-0-2}{(2.)} setzen wir jetzt
\[v_{\beta}=\beta h\quad(\beta=0,1,\ldots n)\]
und formen ihre linke Seite nach der schon oben angewendeten Methode in eine Determinante um, deren \((\alpha+2)\)\textsuperscript{te} Zeile die Elemente
\[1,\quad\psi(u_{\alpha}),\quad\Delta\psi(u_{\alpha}),\quad\Delta^2\psi(u_{\alpha}),\quad\ldots\quad\Delta^n\psi(u_{\alpha})\]
enthält. Da bei dieser Transformation die Elemente der ersten Zeile
\[0,\quad1,\quad0,\quad0,\quad\ldots\quad0\]
werden, so reducirt sich die linke Seite auf eine Determinante \((n+1)\)\textsuperscript{ten} Grades, die wir in leicht verständlicher Weise mit
\[-R=|1,\quad\Delta\psi(u_{\alpha}),\quad\Delta^2\psi(u_{\alpha}),\quad\ldots\quad\Delta^n\psi(u_{\alpha})|\]
bezeichnen. Folglich ist
\[\begin{aligned}&\left|1,\quad\frac{\Delta\psi(u_{\alpha})}{h},\quad\frac{\Delta^2\psi(u_{\alpha})}{h^2},\quad\ldots\quad\frac{\Delta^n\psi(u_{\alpha})}{h^n}\right|\\&=\frac{\sigma(u_0+v_0+\cdots+u_n+v_n)\prod\sigma(u_{\alpha}-u_{\beta})}{\prod\sigma(u_{\alpha}+v_{\beta})}\prod\frac{\sigma(v_{\alpha}-v_{\beta})}{h},\end{aligned}\]
also, wenn \(h\) sich der Grenze Null nähert,
\[|1,\quad\psi'(u_{\alpha}),\quad\psi''(u_{\alpha}),\quad\ldots\quad\psi^{(n)}(u_{\alpha})|=\frac{\sigma(u_0+\cdots+u_n)\prod\sigma(u_{\alpha}-u_{\beta})\prod(\alpha-\beta)}{(\prod\sigma(u_{\alpha}))^{n+1}}.\]
Setzt man nach Herrn \emph{Weierstrass}
\[-\psi'(u)=-\frac{d^2\log\sigma(u)}{du^2}=\wp(u),\] \NFolio{F11}{179}so lautet diese Formel
\[\begin{vmatrix}1&\wp(u_0)&\wp'(u_0)&\ldots&\wp^{(n-1)}(u_0)\\1&\wp(u_1)&\wp'(u_1)&\ldots&\wp^{(n-1)}(u_1)\\\dots&\dots&\dots&\dots&\dots\\1&\wp(u_n)&\wp'(u_n)&\ldots&\wp^{(n-1)}(u_n)\end{vmatrix}=\frac{(-1)^n\prod(\alpha-\beta)\sigma(u_0+\cdots+u_n)\prod\sigma(u_{\alpha}-u_{\beta})}{(\prod\sigma(u_{\alpha}))^{n+1}}.\tag{3.}\]

Dies ist im wesentlichen die von Herrn \emph{Hermite} in dem oben citirten Schreiben angegebene Gleichung. Auf dieselbe wenden wir jetzt noch einmal den im Eingang auseinandergesetzten Grenzübergang an, indem wir in der Formel \Go{de-q-F11-0-1}{(1.)}
\[f_0(u)=1,\quad f_1(u)=\wp(u),\quad\ldots\quad f_n(u)=\wp^{(n-1)}(u)\]
wählen. Dann verschwinden in der Determinante \(|f_{\alpha}^{(\beta)}(u)|\) die Elemente der ersten Colonne mit Ausnahme des ersten, und sie reducirt sich auf eine Determinante \(n\)\textsuperscript{ten} Grades. Man gelangt daher zu der Formel des Herrn \emph{Kiepert} (l. c. S. 31, Formel (29\textsuperscript{\emph{a}}.))
\[\begin{vmatrix}\wp'(u)&\wp''(u)&\ldots&\wp^{(n)}(u)\\\wp''(u)&\wp'''(u)&\ldots&\wp^{(n+1)}(u)\\\dots&\dots&\dots&\dots\\\wp^{(n)}(u)&\wp^{(n+1)}(u)&\ldots&\wp^{(2n-1)}(u)\end{vmatrix}=\frac{(-1)^n(\prod(\alpha-\beta))^2\sigma((n+1)u)}{\sigma(u)^{(n+1)(n+1)}}.\tag{4.}\]

Zürich, den 10. März 1877.

\selectlanguage{french}\frenchspacing
\UnitStart{F101}{1}{1877c. Quadratische Formen beliebig vieler Variabeln}{1}
\Source{\emph{Comptes rendus hebdomadaires des séances de l’Académie des sciences} 85 (1877), pp.~131–133}
\NFolio{F101}{131}\ChapTitle{ANALYSE MATHÉMATIQUE. --- \emph{Note sur la théorie des formes quadratiques à un nombre quelconque de variables.} Extrait d'une Lettre de M. \textsc{Frobenius} à M. Hermite.}
« Vous avez répondu, il y a quelque temps, à une objection qui a été faite par M. Bachmann à vos formules, pour la transformation des formes quadratiques ternaires en elles-mêmes, en montrant que la seule exception possible était contenue dans le type général, lorsqu'on attribuait aux trois paramètres des valeurs qui devenaient infinies suivant une loi déterminée. J'ai réussi à étendre cette recherche au cas de \(n\) variables indépendantes, qui me semble offrir des difficultés d'un genre bien différent.

Pour simplifier, je me sers d'une notation symbolique. Si
\[\mathrm{A} = \sum a_{\alpha\beta} x_\alpha y_\beta \quad \text{et} \quad \mathrm{B} = \sum b_{\alpha\beta} x_\alpha y_\beta\]
sont deux formes bilinéaires données, je nomme la forme \(\sum \frac{\partial \mathrm{A}}{\partial y_k} \frac{\partial \mathrm{B}}{\partial x_k}\) leur produit, et je le désigne par \(\mathrm{AB}\). Vous voyez que cette opération n'est autre chose que la composition des substitutions linéaires que vous avez si souvent employée. De plus, je pose \(\mathrm{C} = \sum x_\alpha y_\alpha\) et je désigne par \(\mathrm{A}^{-1}\) la forme \(\mathrm{X}\) satisfaisant à l'équation \(\mathrm{AX} = \mathrm{C}\) qui n'a point de solution ou n'en \NFolio{F101}{132}a qu'une seule, suivant que le déterminant de la forme \(\mathrm{A}\) s'évanouit ou non. Enfin je nomme \emph{forme conjuguée de} \(\mathrm{A}\), et je désigne par \(\mathrm{A}'\) celle que l'on obtient en échangeant les variables \(x_1 y_1,\penalty300  \ldots,\penalty300  x_n y_n\).

En faisant usage de ces symboles, je puis énoncer le problème de la transformation d'une forme quadratique \(\sum s_{\alpha\beta} x_\alpha x_\beta\) en elle-même, de la manière suivante : « Étant donnée une forme bilinéaire symétrique \(\mathrm{S} = \sum s_{\alpha\beta} x_\alpha x_\beta\)\Sic{f745} \((\mathrm{S}' = \mathrm{S})\), dont le déterminant est différent de zéro, trouver toutes les formes \(\mathrm{U} = \sum u_{\alpha\beta} x_\alpha y_\beta\) (substitutions) dont le déterminant ne s'évanouit pas et qui satisfont à l'équation
\[\mathrm{U}'\mathrm{SU} = \mathrm{S}. \text{ »} \tag{1}\]
Lorsque le déterminant de \(\mathrm{C} + \mathrm{U}\) n'est pas nul, on a
\[\mathrm{U} = (\mathrm{S} + \mathrm{T})^{-1} (\mathrm{S} - \mathrm{T}), \tag{2}\]
où
\[\mathrm{T} = \mathrm{S}(\mathrm{C} + \mathrm{U})^{-1} (\mathrm{C} - \mathrm{U}) = (\mathrm{C} + \mathrm{U}')^{-1} (\mathrm{U}'\mathrm{S} - \mathrm{SU}) (\mathrm{C} + \mathrm{U})^{-1} \tag{3}\]
représente une forme alternée \((\mathrm{T}' = -\mathrm{T})\) quelconque, à coefficients finis, telle que le déterminant de \(\mathrm{S} + \mathrm{T}\) diffère de zéro.

En outre, chaque forme \(\mathrm{U}\) qui satisfait à l'équation (1), et dont le déterminant est \(+1\) (substitution propre) peut être réduite à
\[\mathrm{U} = \lim (\mathrm{S} + \mathrm{T}_h)^{-1} (\mathrm{S} - \mathrm{T}_h), \tag{4}\]
où \(\mathrm{T}_h = \sum t_{\alpha\beta} x_\alpha y_\beta\) désigne une forme alternée, dont les coefficients \(t_{\alpha\beta}\) sont des fonctions rationnelles d'un paramètre \(h\) et n'ont pas tous des valeurs finies pour \(h = 0\) lorsque le déterminant de \(\mathrm{C} + \mathrm{U}\) est nul.

Considérons d'abord le cas particulier où le déterminant de \(\mathrm{C} - \mathrm{U}\) diffère de zéro. Le nombre \(n\) étant nécessairement pair, imaginons une forme alternée quelconque \(\mathrm{H}\), dont le déterminant est différent de zéro ; on satisfait à l'équation (4) en posant
\[\mathrm{T}_h = \mathrm{S} [\mathrm{C} + \mathrm{U} + h (\mathrm{C} - \mathrm{U}) \mathrm{HS}]^{-1} (\mathrm{C} - \mathrm{U}). \tag{5}\]

La forme cherchée \(\mathrm{T}_h\) est encore plus compliquée lorsque le déterminant de \(\mathrm{C} - \mathrm{U}\) s'évanouit en même temps que celui de \(\mathrm{C} + \mathrm{U}\). Supposons que le déterminant de \(r\mathrm{C} - \mathrm{U}\) soit divisible par \((r\mathrm{C} + 1)^m\)\Sic{f746} et nommons \(\mathrm{A}\) le coefficient de \((r + 1)^{-1}\) dans le développement de la forme \((r\mathrm{C} - \mathrm{U})^{-1}\) par rapport aux puissances croissantes de \(r + 1\). On démontre que tous les mineurs de degré \(m + 1\) du déterminant de \(\mathrm{A}\) (et de degré \NFolio{F101}{133}\(n - m + 1\) du déterminant de \(\mathrm{C} - \mathrm{A}\)) sont égaux à zéro, tandis que ceux du degré \(m\) (resp. \(n - m\)) ne le sont pas tous. Il en résulte que l'on peut transformer ces formes en
\[\begin{aligned} \mathrm{A} &= \sum (f_{\mu 1} x_1 + \ldots + f_{\mu n} x_n) (g_{\mu 1} y_1 + \ldots + g_{\mu n} y_n) \quad (\mu = 1, 2, \ldots, m), \\ \mathrm{C} - \mathrm{A} &= \sum (f_{\nu 1} x_1 + \ldots + f_{\nu n} x_n) (g_{\nu 1} y_1 + \ldots + g_{\nu n} y_n) \quad (\nu = m + 1, \ldots, n). \end{aligned}\]

Si l'on pose maintenant
\[\mathrm{G} = \sum g_{\alpha\beta} x_\alpha y_\beta,\]
on trouve
\[\mathrm{GUG}^{-1} = \mathrm{U}_1 + \mathrm{U}_2, \quad \mathrm{G}'^{-1} \mathrm{SG}^{-1} = \mathrm{S}_1 + \mathrm{S}_2,\]
équations dans lesquelles les formes \(\mathrm{U}_1\), \(\mathrm{S}_1\) ne contiennent que les variables \(x_\mu y_\mu\) \((\mu = 1,\penalty300  \ldots,\penalty300  m)\) et \(\mathrm{U}_2\) \(\mathrm{S}_2\), que les variables \(x_\nu y_\nu\) \((\nu = m + 1, \ldots n)\). Le nombre \(m\) étant nécessairement pair, imaginons une forme alternée \(\mathrm{H}_1\) des variables \(x_\mu y_\mu\) dont le déterminant est différent de zéro. Posons enfin
\[\mathrm{C}_1 = \sum x_\mu y_\mu \quad (\mu = 1, \ldots, m), \quad \mathrm{C}_2 = \sum x_\nu y_\nu \quad (\nu = m + 1, \ldots, n).\]
La forme cherchée sera
\[\left\{ \begin{aligned} \mathrm{T}_h = \mathrm{G}' \{ \mathrm{S}_1 [\mathrm{C}_1 + \mathrm{U}_1 + h (\mathrm{C}_1 - \mathrm{U}_1) \mathrm{H}_1 \mathrm{S}_1]^{-1} (\mathrm{C}_1 - \mathrm{U}_1) & \\ + \mathrm{S}_2 (\mathrm{C}_2 + \mathrm{U}_2)^{-1} (\mathrm{C}_2 - \mathrm{U}_2) \} \mathrm{G}. & \end{aligned} \right. \tag{6}\]

Il est presque inutile d'observer que dans cette formule le signe \((\mathrm{C}_2 + \mathrm{U}_2)^{-1}\), par exemple, représente la forme \(\mathrm{X}_2\), qui satisfait à l'équation \((\mathrm{C}_2 + \mathrm{U}_2) \mathrm{X}_2 = \mathrm{C}_2\) (et non pas \(= \mathrm{C}\)).

Il vous sera facile de vérifier les résultats indiqués. Mes démonstrations, ainsi qu'un grand nombre de développements analogues et de corollaires qui en découlent, se trouveront dans un Mémoire qui sera inséré dans un des prochains numéros du journal de M. Borchardt.

De peur d'abuser de votre temps, je ne cite parmi les résultats que j'ai obtenus dans la théorie des substitutions linéaires que le suivant :

\emph{Le nombre des formes linéairement indépendantes \(\mathrm{X}\), qui sont permutables contre une forme donnée \(\mathrm{A}\), c'est-à-dire qui satisfont à l'équation \(\mathrm{AX} = \mathrm{XA}\), est égal à}
\[n + 2 (n_1 + n_2 + n_3 + \ldots),\]
\(n_k\) désignant le degré du plus grand commun diviseur des mineurs d'ordre \(n - k\) du déterminant de la forme \(r\mathrm{C} - \mathrm{A}\). »

\selectlanguage{german}\frenchspacing
\UnitStart{F12}{1}{1878a. Lineare Substitutionen und bilineare Formen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 84 (1878), pp.~1–63}
\NFolio{F12}{1}\ChapTitle{Ueber lineare Substitutionen und bilineare Formen.}
\Center{(Von Herrn \emph{Frobenius} in Zürich.)}
\ShortRule
In den Untersuchungen über die Transformation der quadratischen Formen in sich selbst hat man sich bisher auf die Betrachtung des allgemeinen Falles beschränkt, während die Ausnahmen, welche die Resultate in gewissen speciellen Fällen erfahren, nur für die ternären Formen erschöpfend behandelt worden sind (\emph{Bachmann}, dieses Journal Bd. 76, S. 331; \emph{Hermite}, dieses Journal Bd. 78, S. 325). Ich habe daher versucht, die Lücke zu ergänzen, die sich sowohl in dem Beweise der Formeln findet, welche die Herren \emph{Cayley} (dieses Journal Bd. 32, S. 119) und \emph{Hermite} (dieses Journal Bd. 47, S. 309) für die Coefficienten der Substitution gegeben haben, als auch in den Betrachtungen, welche Herr \emph{Rosanes} (dieses Journal Bd. 80, S. 52) über den Charakter der Transformation angestellt hat. Indem ich an Stelle der quadratischen Formen symmetrische bilineare Formen behandelte, wurde ich darauf geführt, meine Untersuchungen auch auf alternirende Formen auszudehnen. Ob für die Transformation jeder bilinearen Form mit cogredienten Variabeln in sich selbst ähnliche rationale Darstellungen existiren, ist eine Frage, die noch der Beantwortung harrt. Ist die Form eine allgemeine, d. h. sind die Wurzeln einer gewissen Gleichung alle unter einander verschieden, ist eine solche Darstellung von Herrn \emph{Christoffel} angegeben worden (dieses Journal Bd. 68, S. 260.)

Wird zunächst nur die eine Reihe der Variabeln einer bilinearen Form einer linearen Substitution unterworfen, so gehen in die Ausdrücke für die Coefficienten der transformirten Form die Coefficienten der ursprünglichen Form in der nämlichen Weise ein wie die Substitutionscoefficienten. Betrachtet man also die Form als einen Operandus und die Substitution als eine Operation, die mit der Form vorgenommen wird, so erscheint in dem Resultate der Unterschied zwischen Operandus und Operator in derselben Weise verwischt, wie beim Multipliciren der zwischen dem Multiplicandus und dem Multiplicator oder bei der Rechnung mit Quaternionen der zwischen einem System zweier Strecken im Raume und der Operation des Streckens und Drehens, welche ein solches System in ein anderes überführt. \NFolio{F12}{2}Diese Erwägungen leiteten mich darauf, statt der Transformation der bilinearen Formen die Zusammensetzung der linearen Substitutionen zu behandeln.

\Head{\SecMark{F12-s1}{§ 1. Multiplication}§. 1. Multiplication.}
1. Sind \(A\) und \(B\) zwei bilineare Formen der Variabeln \(x_1, \ldots x_n\); \(y_1, \ldots y_n\), so ist auch
\[P = \sum\nolimits_1^n \frac{\partial A}{\partial y_\varkappa} \frac{\partial B}{\partial x_\varkappa}\]
eine bilineare Form derselben Variabeln. Dieselbe nenne ich aus den Formen \(A\) und \(B\) (in dieser Reihenfolge) \emph{zusammengesetzt}\Fn{\emph{Borchardt}, Neue Eigenschaft der Gleichung, mit deren Hülfe man die saeculären Störungen der Planeten bestimmt. Dieses Journal Bd. 30, S. 38. \Par \emph{Cayley, Remarques sur la notation des fonctions algébriques.} Dieses Journal Bd. 50, S. 282. \Par \emph{Hesse}, Neue Eigenschaften der linearen Substitutionen, welche gegebene homogene Functionen des zweiten Grades in andere transformiren, die nur die Quadrate der Variabeln enthalten. Dieses Journal Bd. 57, S. 175. \Par \emph{Christoffel}, Theorie der bilinearen Formen. Dieses Journal Bd. 68, S. 253. \Par \emph{Rosanes}, Ueber die Transformation einer quadratischen Form in sich selbst. Dieses Journal Bd. 80, S. 52.}. Es werden im Folgenden nur solche Operationen mit bilinearen Formen vorgenommen, bei welchen sie bilineare Formen bleiben\Fn{Unter dem Bilde einer bilinearen Form fasse ich ein System von \(n^2\) Grössen zusammen, die nach \(n\) Zeilen und \(n\) Colonnen geordnet sind. Eine Gleichung zwischen zwei bilinearen Formen repräsentirt daher einen Complex von \(n^2\) Gleichungen. Ich werde bisweilen von dem Bilde der Form absehen und unter dem Zeichen \(A\) das System der \(n^2\) Grössen \(a_{\alpha\beta}\), unter der Gleichung \(A = B\) das System der \(n^2\) Gleichungen \(a_{\alpha\beta} = b_{\alpha\beta}\) verstehen.}. Ich werde z. B. eine Form mit einer Constanten (von \(x_1,\penalty300  y_1; \ldots x_n,\penalty300  y_n\) unabhängigen Grösse) multipliciren, zwei Formen addiren, eine Form, deren Coefficienten von einem Parameter abhängen, nach demselben differentiiren. Ich werde aber nicht zwei Formen mit einander multipliciren. Aus diesem Grunde kann kein Missverständniss entstehen, wenn ich die aus \(A\) und \(B\) zusammengesetzte Form \(P\) mit
\[AB = \sum \frac{\partial A}{\partial y_\varkappa} \frac{\partial B}{\partial x_\varkappa}\]
bezeichne, und sie das \emph{Product} der Formen \(A\) und \(B\), diese die \emph{Factoren} von \(P\) nenne. Für diese Bildung gilt

\(\alpha\)) das \emph{distributive} Gesetz:
\[\begin{gathered} A(B+C) = AB+AC, \qquad (A+B)C = AC+BC, \\ (A+B)(C+D) = AC+BC+AD+BD. \end{gathered}\] \NFolio{F12}{3}Sind \(a\) und \(b\) Constanten, so ist
\[\begin{gathered} (aA)B = A(aB) = a(AB), \\ (aA+bB)C = aAC+bBC. \end{gathered}\]

\(\beta\)) das \emph{associative} Gesetz:
\[(AB)C = A(BC),\]
daher diese Bildung kurz mit \(ABC\) bezeichnet werden kann. Denn \(AB\) entsteht, indem in \(A\) die Variabeln \(y_\varkappa\) durch \(\frac{\partial B}{\partial x_\varkappa}\), lineare Functionen von \(y_1, \ldots y_n\), ersetzt werden, oder indem in \(B\) die Variabeln \(x_\varkappa\) durch \(\frac{\partial A}{\partial y_\varkappa}\), lineare Functionen von \(x_1, \ldots x_n\), ersetzt werden. Die Form \((AB)C\) wird also gebildet, indem in \(B\) erst die Variabeln \(x_\varkappa\) durch die linearen Functionen \(\frac{\partial A}{\partial y_\varkappa}\) von \(x_1, \ldots x_n\) und dann die Variabeln \(y_\varkappa\) durch die linearen Functionen \(\frac{\partial C}{\partial x_\varkappa}\) von \(y_1, \ldots y_n\) ersetzt werden. Die Reihenfolge dieser beiden Substitutionen ist aber offenbar gleichgültig.

\(\gamma\)) es gilt aber nicht allgemein das \emph{commutative} Gesetz. Die Formen \(AB\) und \(BA\) sind im allgemeinen von einander verschieden. Ist \(AB = BA\), so heissen die Formen \(A\) und \(B\) mit einander \emph{vertauschbar}. Aus dem distributiven Gesetze folgt:

I. \emph{Ist jede der Formen \(A,\penalty300  B,\penalty300  C,\penalty300  \ldots\) mit jeder der Formen \(P,\penalty300  Q,\penalty300  R,\penalty300  \ldots\) vertauschbar, so ist auch die Form \(aA+bB+cC+\cdots\) mit der Form \(pP+qQ+rR+\cdots\) vertauschbar.}

Sind ferner \(B\) und \(C\) beide mit \(A\) vertauschbar, so folgt aus dem associativen Gesetze
\[A(BC) = (AB)C = (BA)C = B(AC) = B(CA) = (BC)A,\]
es ist also auch \(BC\) mit \(A\) vertauschbar. (Dies ist ein specieller Fall des \emph{Jacobi}-\emph{Poisson}schen Satzes aus der Theorie der partiellen Differentialgleichungen erster Ordnung.) Durch wiederholte Anwendung folgt daraus:

II. \emph{Ist jede Form einer Reihe mit jeder Form einer anderen Reihe vertauschbar, so ist auch jede aus den Formen der ersten Reihe zusammengesetzte Form mit jeder aus denen der anderen Reihe zusammengesetzten vertauschbar.}

Eine Form, welche aus mehreren Formen durch die Operationen der Zusammensetzung, Multiplication mit constanten Coefficienten und Addition \NFolio{F12}{4}(in endlicher Anzahl) gebildet ist, soll eine \emph{ganze Function} jener Formen genannt werden. Aus den obigen Sätzen folgt dann:

III. \emph{Ist jede Form einer Reihe mit jeder Form einer anderen Reihe vertauschbar, so ist auch jede ganze Function der Formen der ersten Reihe mit jeder ganzen Function der Formen der anderen Reihe vertauschbar.}

2. Die Form, welche aus \(A\) entsteht, indem die Variabeln \(x_1, \ldots x_n\) mit \(y_1, \ldots y_n\) vertauscht werden, heisst die \emph{conjugirte Form} von \(A\) (\emph{Jacobi}, dieses Journal Bd. 53, S. 265) und wird im Folgenden stets mit \(A'\) bezeichnet werden. Die conjugirte Form von \(aA\) ist \(aA'\), die von \(A+B\) ist \(A'+B'\). Die conjugirte Form von
\[AB = \sum \frac{\partial A}{\partial y_\varkappa} \frac{\partial B}{\partial x_\varkappa}\]
ist
\[\sum \frac{\partial A'}{\partial x_\varkappa} \frac{\partial B'}{\partial y_\varkappa} = B'A'.\]

IV. \emph{Ist eine Form aus mehreren zusammengesetzt, so ist die conjugirte Form aus den conjugirten in der umgekehrten Reihenfolge zusammengesetzt.}

Ist \(A\) mit \(B\) vertauschbar, so ist daher auch \(A'\) mit \(B'\) vertauschbar. Denn nimmt man in der Gleichung \(AB = BA\) auf beiden Seiten die conjugirten Formen, so erhält man \(B'A' = A'B'\).

Eine Form heisst \emph{symmetrisch}, wenn sie ihrer conjugirten gleich ist, \emph{alternirend}, wenn sie ihr entgegengesetzt gleich ist. Jede Form kann, und zwar nur in einer Weise, als Summe einer symmetrischen und einer alternirenden Form dargestellt werden. Denn ist \(A = S+T\), wo \(S\) symmetrisch und \(T\) alternirend ist, so ist \(A' = S-T\), und daher \(S = \frac{1}{2}(A+A')\), \(T = \frac{1}{2}(A-A')\).

Die Form \(A'A\) ist nach Satz II.\Sic{f119} symmetrisch. Der Coefficient von \(x_\alpha y_\alpha\) in derselben ist \(a_{1\alpha}^2+a_{2\alpha}^2+\cdots+a_{n\alpha}^2\). Sind daher die Coefficienten von \(A\) reell, so kann \(A'A\) nur dann identisch verschwinden, wenn \(A\) Null ist. Sind allgemeiner die entsprechenden Coefficienten \(a_{\alpha\beta}\) und \(b_{\alpha\beta}\) der Formen \(A\) und \(B\) conjugirte complexe Grössen, so kann \(AB'\) nur verschwinden, wenn \(A\) Null ist. Denn der Coefficient von \(x_\alpha y_\alpha\) ist in dieser Form \(a_{\alpha 1}b_{\alpha 1}+a_{\alpha 2}b_{\alpha 2}+\cdots+a_{\alpha n}b_{\alpha n}\).

3. Die Gleichung \(P = AB\) ist eine symbolische Zusammenfassung der \(n^2\) Gleichungen
\[p_{\alpha\beta} = \sum\limits_{\varkappa} a_{\alpha\varkappa} b_{\varkappa\beta} \qquad (\alpha, \beta = 1, 2, \ldots n).\] \NFolio{F12}{5}Mithin ist die Determinante von \(P\), die ich mit \(|P|\) bezeichnen werde, gleich dem Producte der Determinanten \(|A|\) und \(|B|\). Ferner ist jede partiale Determinante \(m\)\textsuperscript{ten} Grades von \(|P|\) eine Summe von Producten je einer partialen Determinante \(m\)\textsuperscript{ten} Grades von \(|A|\) und einer partialen Determinante \(m\)\textsuperscript{ten} Grades von \(|B|\). Durch wiederholte Anwendung dieser Sätze ergiebt sich:

V. \emph{Die Determinante eines Productes mehrerer Formen ist gleich dem Producte der Determinanten der Factoren; jede partiale Determinante \(m\)\textsuperscript{ten} Grades der Determinante eines Productes ist eine homogene lineare Function der partialen Determinanten \(m\)\textsuperscript{ten} Grades jedes einzelnen Factors.}

Daraus ergeben sich die Folgerungen:

VI. \emph{Wenn die Determinante eines Productes verschwindet, so muss auch die eines Factors verschwinden; wenn in einem Factor eines Productes alle partialen Determinanten \(m\)\textsuperscript{ten} Grades verschwinden, so verschwinden sie auch im Producte.}

Speciell ergiebt sich für \(m = 2\) und \(m = 1\):

VII. \emph{Wenn ein Factor eines Productes in zwei Linearfactoren zerfällt, so zerfällt auch das Product; wenn ein Factor eines Productes verschwindet, so ist auch das Product Null.}

Letzteres gilt aber nicht umgekehrt. Denn wenn z. B. \(A\) die Variabeln \(y_1, \ldots y_m\) und \(B\) die Variabeln \(x_{m+1} \ldots x_n\) nicht enthält, so ist \(AB = 0\).

Die Determinante von \(aA\) ist \(a^n|A|\).

Die Determinante der conjugirten Form \(A'\) ist der von \(A\) gleich. Die Gesammtheit der partialen Determinanten \(m\)\textsuperscript{ten} Grades von \(|A'|\) ist mit der Gesammtheit derer von \(|A|\) identisch.

\Head{\SecMark{F12-s2}{§ 2. Division}§. 2. Division.}
1. Ist \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) eine gegebene Form, so stellen wir uns die Aufgabe, alle Formen \(X = \sum x_{\alpha\beta} x_\alpha y_\beta\) zu bestimmen, welche der Gleichung \(AX = 0\) genügen. Dieselbe repräsentirt das System der \(n^2\) Gleichungen
\[a_{\alpha 1} x_{1\beta} + a_{\alpha 2} x_{2\beta} + \cdots + a_{\alpha n} x_{n\beta} = 0.\]

Ist daher die Determinante der Form \(A\) von Null verschieden, so müssen die Grössen \(x_{\alpha\beta}\) sämmtlich Null sein.

I. \emph{Ist \(AX = 0\) und die Determinante von \(A\) nicht Null, so ist \(X = 0\).}

\NFolio{F12}{6}Ist also die Determinante von \(C\) nicht Null, so folgt aus der Gleichung \(AC = BC\), dass \(A = B\) ist.

Soll \(AX = 0\) sein, so müssen die \(n\) Werthereihen
\[x_{1\beta}, \quad x_{2\beta}, \quad \ldots \quad x_{n\beta} \qquad (\beta = 1, 2, \ldots n)\]
Lösungen der \(n\) linearen Gleichungen\FA{q-F12-2-1}
\[a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n = 0 \qquad (\alpha = 1, 2 \ldots n) \tag{1.}\]
sein. Ist in der Determinante von \(A\) der höchste Grad nicht verschwindender Unterdeterminanten gleich \(m\), so haben diese Gleichungen \(n - m\) unabhängige Lösungen und nicht mehr. Daher kann in der Determinante von \(X\) der höchste Grad nicht verschwindender Unterdeterminanten nicht grösser als \(n - m\) sein, und es giebt Lösungen \(X\) der Gleichung \(AX = 0\), in deren Determinante jener Grad wirklich gleich \(n - m\) ist. Ist
\[X = P = \sum p_{\alpha\beta} x_\alpha y_\beta\]
eine solche Lösung, so befinden sich unter den Werthereihen
\[p_{1\varkappa}, \quad p_{2\varkappa}, \quad \ldots \quad p_{n\varkappa} \qquad (\varkappa = 1, 2, \ldots n)\]
\(n - m\) unabhängige (und \(m\) von diesen abhängige) Lösungen der linearen Gleichungen \Go{de-q-F12-2-1}{(1.)}. Daher lässt sich jede andere Lösung aus ihnen linear zusammensetzen. Ist also \(x_{1\beta},\penalty300  x_{2\beta},\penalty300  \ldots x_{n\beta}\) irgend eine Lösung der Gleichungen \Go{de-q-F12-2-1}{(1.)}, so ist
\[x_{1\beta} = \sum\limits_{\varkappa} p_{1\varkappa} q_{\varkappa\beta}, \quad \ldots \quad x_{n\beta} = \sum\limits_{\varkappa} p_{n\varkappa} q_{\varkappa\beta},\]
und folglich ist \(X = PQ\).

Ist umgekehrt \(X = P\) irgend eine particuläre Lösung der Gleichung \(AX = 0\) und \(Q\) eine willkürliche Form, so ist \(0 = (AP)Q = A(PQ)\), und mithin ist auch \(X = PQ\) eine Lösung jener Gleichung.

Wenn die Form \(PA = 0\) ist, so ist auch die conjugirte Form \(A'P' = 0\). Mithin sind die Lösungen der Gleichung \(XA = 0\) die conjugirten Formen von denen der Gleichung \(A'X = 0\). Ist also in der Determinante von \(A\) der höchste Grad nicht verschwindender Unterdeterminanten gleich \(m\), so ist in keiner Lösung der Gleichung \(XA = 0\) jener Grad grösser als \(n - m\). Es giebt aber Lösungen, für welche er wirklich gleich \(n - m\) ist. Ist \(P\) eine solche, und \(Q\) eine willkürliche Form, so ist \(X = QP\) die allgemeinste Lösung der Gleichung \(XA = 0\).

2. Wenn \(m = n - 1\) ist, wenn also die Determinante von \(A\) Null ist, während ihre ersten Unterdeterminanten nicht alle verschwinden, so \NFolio{F12}{7}zerfällt jede Lösung der Gleichung \(AX = 0\) oder \(XA = 0\) in zwei Linearfactoren.

Ist \(b_{\alpha\beta}\) der Coefficient von \(a_{\beta\alpha}\) in der Determinante der Form \(A\), so heisst die Form \(B = \sum b_{\alpha\beta} x_\alpha y_\beta\) die \emph{adjungirte Form} von \(A\). In dem Producte \(AB\) ist der Coefficient von \(x_\alpha y_\beta\) gleich \(a_{\alpha 1} b_{1\beta} + a_{\alpha 2} b_{2\beta} + \cdots + a_{\alpha n} b_{n\beta}\), also Null oder \(|A|\), je nachdem \(\alpha\) von \(\beta\) verschieden ist oder nicht; und dasselbe gilt von dem Producte \(BA\). Setzt man also, wie stets im Folgenden geschehen wird,
\[E = \sum x_\alpha y_\alpha,\]
so ist\FA{q-F12-2-2}
\[AB = BA = |A|E. \tag{2.}\]

Ist die Determinante von \(A\) Null, während ihre ersten Unterdeterminanten nicht alle verschwinden, so ist daher \(AB = BA = 0\), und \(B\) ist nicht identisch Null. Mithin zerfällt \(B\) in zwei Linearfactoren, und wenn \(Q\) eine willkürliche Form ist, so ist \(X = BQ\) (\(X = QB\)) die allgemeinste Lösung der Gleichung \(AX = 0\) (\(XA = 0\)).

3. Wenn die Determinante der Form \(A\) verschwindet, so ist es nicht möglich, der Gleichung\FA{q-F12-2-3}
\[AX = E \quad \text{oder} \quad XA = E \tag{3.}\]
zu genügen, weil die Determinante von \(E (= 1)\) gleich dem Producte der Determinanten von \(A\) und \(X\) sein muss.

Wenn aber die Determinante von \(A\) nicht verschwindet, so folgt aus \Go{de-q-F12-2-2}{(2.)}, dass \(X = B : |A|\) beiden Gleichungen genügt. Auch kann es keine andere Form geben, welche eine der beiden Gleichungen \Go{de-q-F12-2-3}{(3.)} befriedigt. Denn ist \(AX = E\) und \(AY = E\), so ist \(A(X - Y) = 0\) und daher \(X - Y = 0\) (I.). Die durch die Determinante dividirte adjungirte Form, oder die durch eine der beiden Gleichungen \Go{de-q-F12-2-3}{(3.)} eindeutig definirte Form soll die \emph{reciproke Form} von \(A\) genannt und mit \(A^{-1}\) bezeichnet werden. Aus den Gleichungen\FA{q-F12-2-4}
\[AA^{-1} = E, \quad A^{-1}A = E \tag{4.}\]
folgt, dass die Gleichung \(XA^{-1} = E\) durch die Form \(X = A\) befriedigt wird. Die reciproke Form von der reciproken Form ist daher wieder die ursprüngliche Form. Die conjugirte Form von \(AA^{-1} = E\) ist, da \(E\) symmetrisch ist, \((A^{-1})'A' = E\). Mithin ist \((A^{-1})' = (A')^{-1}\).

In Folge der Gleichungen \Go{de-q-F12-2-4}{(4.)} ist das Product der Determinanten von \(A\) und von \(A^{-1}\) gleich der Determinante von \(E\), also Eins. Die Determinante von \(A^{-1}\) ist demnach gleich \(|A|^{-1}\).

\NFolio{F12}{8}Aus der Definition der Zusammensetzung ergiebt sich, dass eine Form ungeändert bleibt, wenn sie mit \(E\) oder wenn \(E\) mit ihr zusammengesetzt wird, dass also
\[AE = EA = A \tag{5.}\]
ist.

Sind die Determinanten von \(A\) und \(B\) von Null verschieden, so ist \((AB)(B^{-1}A^{-1}) = A(BB^{-1})A^{-1} = AEA^{-1} = AA^{-1} = E\), es genügt also \(X = B^{-1}A^{-1}\) der Gleichung \((AB)X = E\) und ist folglich die reciproke Form von \(AB\).

II. \emph{Ist eine Form von nicht verschwindender Determinante aus mehreren zusammengesetzt, so ist die reciproke Form aus den reciproken Formen in der umgekehrten Reihenfolge zusammengesetzt.}

4. Ist die Determinante von \(A\) nicht Null, so hat die Gleichung \(AX = B\) stets eine Lösung \(X = A^{-1}B\) und keine andere. Ist aber jene Determinante Null, so hat sie nur unter gewissen Bedingungen eine Lösung, dann aber unzählig viele, die man aus einer erhält, indem man zu ihr die Lösungen der Gleichung \(AX = 0\) addirt. Jene Bedingungen lassen sich dahin zusammenfassen, dass alle Lösungen der linearen Gleichungen \(\frac{\partial A}{\partial y_1} = 0, \ldots \frac{\partial A}{\partial y_n} = 0\) auch die Gleichungen \(\frac{\partial B}{\partial y_1} = 0, \ldots \frac{\partial B}{\partial y_n} = 0\) befriedigen müssen, oder dass in dem Elementensystem
\[\begin{array}{cccccc} a_{11} & \ldots & a_{1n} & b_{11} & \ldots & b_{1n} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & b_{n1} & \ldots & b_{nn}, \end{array}\]
der höchste Grad nicht verschwindender Unterdeterminanten eben so gross sein muss, wie in der Determinante von \(A\).

5. Ist \(A\) mit \(B\) vertauschbar, und die Determinante von \(B\) nicht Null, so ist
\[AB^{-1} = (B^{-1}B)(AB^{-1}) = B^{-1}(BA)B^{-1} = B^{-1}(AB)B^{-1} = B^{-1}A,\]
und mithin ist \(A\) auch mit \(B^{-1}\) vertauschbar. Daher soll die Form
\[AB^{-1} = B^{-1}A = \frac{A}{B}\]
gesetzt und als der Quotient von \(A\) durch \(B\) bezeichnet werden. Bei Formen, die nicht vertauschbar sind, werden wir aber das Zeichen des Quotienten nicht anwenden.

Da die Determinante von \(B^{-1}\) gleich \(|B|^{-1}\) ist, so ist die Determinante eines Quotienten zweier Formen gleich dem Quotienten ihrer Determinanten. \NFolio{F12}{9}Die conjugirte Form von \(\frac{A}{B}\) ist \(\frac{A'}{B'}\). Sind die Determinanten von \(A\) und \(B\) beide von Null verschieden, so ist die reciproke Form von \(\frac{A}{B}\) gleich \(\frac{B}{A}\). Sind \(A\), \(B\), \(C\) irgend drei Formen, \(B\) und \(C\) von nicht verschwindender Determinante, so ist
\[\begin{aligned} AB^{-1} &= ACC^{-1}B^{-1} = (AC)(BC)^{-1}, \\ B^{-1}A &= B^{-1}C^{-1}CA = (CB)^{-1}(CA). \end{aligned}\]
Sind also je zwei dieser Formen vertauschbar, so ist
\[\frac{A}{B} = \frac{AC}{BC} = \frac{AC}{CB} = \frac{CA}{BC} = \frac{CA}{CB}.\]

\Head{\SecMark{F12-s3}{§ 3. Rationale Functionen}§. 3. Rationale Functionen.}
1. Die Form, welche man erhält, indem man \(\alpha\) mal \(A\) mit sich selbst zusammensetzt, wird mit \(A^{\alpha}\) bezeichnet und die \(\alpha\)\textsuperscript{te} \emph{Potenz} von \(A\) genannt. Durch wiederholte Anwendung des associativen Gesetzes ergiebt sich (vgl. \emph{Borchardt}, dieses Journal, Bd. 30, S. 42) die Formel\FA{q-F12-3-1}
\[A^{\alpha}A^{\beta} = A^{\beta}A^{\alpha} = A^{\alpha+\beta}. \tag{1.}\]
Dieselbe bleibt, wenn man
\[A^0 = E\]
setzt, nach \Go{de-F12-s2}{§. 2}., Formel \Go{de-q-F12-3-5}{(5.)} auch richtig, wenn einer der beiden Exponenten oder beide Null sind. Ist die Determinante von \(A\) nicht Null, so entsteht, indem \(\alpha\) mal \(A^{-1}\) mit sich selbst zusammengesetzt wird, eine Form, die mit \(A^{-\alpha}\) bezeichnet wird. Dann ist leicht zu zeigen, dass die Gleichung \Go{de-q-F12-3-1}{(1.)} auch für negative Werthe der Exponenten richtig bleibt. Mithin ist \(A^{-\alpha}\) die reciproke Form von \(A^{\alpha}\). Für positive und negative Werthe des Exponenten ist \(E^{\alpha} = E\). Ist \(a\) eine Constante, so ist \((aA)^{\alpha} = a^{\alpha}A^{\alpha}\).

Ist \(g(r) = a_0 + a_1 r + \cdots + a_m r^m\) eine ganze Function von \(r\), so heisst die Form \(a_0 A^0 + a_1 A^1 + \cdots + a_m A^m\) eine \emph{ganze Function \(m\)\textsuperscript{ten} Grades} von \(A\) und wird mit \(g(A)\) bezeichnet. Nach \Go{de-F12-s1}{§. 1}. Satz III. ist jede ganze Function \(g(A)\) von \(A\) mit jeder andern ganzen Function \(h(A)\) vertauschbar. Ist die Determinante von \(h(A)\) von Null verschieden, so heisst der Quotient \(\frac{g(A)}{h(A)}\) eine \emph{rationale Function} von \(A\), und wird, wenn \(\frac{g(r)}{h(r)} = f(r)\) ist, mit \(f(A)\) bezeichnet.

\NFolio{F12}{10}Nach \Go{de-F12-s1}{§. 1}. Satz IV. ist die conjugirte Form von \(A^{\alpha}\) gleich \(A'^{\alpha}\) und daher die von \(g(A) = \sum a_{\alpha}A^{\alpha}\) gleich \(g(A')\). Da ferner die conjugirte Form eines Quotienten gleich dem Quotienten der conjugirten Formen ist, so ist die conjugirte Form einer rationalen Function \(f(A)\) gleich \(f(A')\). Jede rationale Function einer symmetrischen Form ist wieder symmetrisch. Von einer alternirenden Form ist jede gerade Function symmetrisch, jede ungerade alternirend.

Ist \(A\) mit \(B\) vertauschbar, so ist auch jede ganze Function \(g(A)\) mit jeder ganzen Function \(G(B)\) vertauschbar (\Go{de-F12-s1}{§. 1}. Satz III.). Sind ferner die Determinanten der ganzen Functionen \(h(A)\) und \(H(B)\) von Null verschieden, so ist auch \((h(A))^{-1}\) mit \((H(B))^{-1}\) vertauschbar; folglich ist auch \(g(A)(h(A))^{-1}\) mit \(G(B)(H(B))^{-1}\) vertauschbar.

I. \emph{Sind zwei Formen vertauschbar, so ist auch jede rationale Function der einen mit jeder rationalen Function der andern vertauschbar.}

\emph{Je zwei rationale Functionen derselben Form sind mit einander vertauschbar.}

Nach \Go{de-F12-s1}{§. 1}. Satz V. ist die Determinante von \(A^{\alpha}\) gleich \(|A|^{\alpha}\). Da die Determinante von \(A^{-1}\) gleich \(|A|^{-1}\) ist, so gilt dies auch für negative Werthe des Exponenten. Die Determinante von \(rE - A\) ist eine ganze Function \(n\)\textsuperscript{ten} Grades von \(r\) und soll die \emph{charakteristische Determinante} oder \emph{Function} von \(A\) genannt werden (\emph{Cauchy}, Mémoire sur l'intégration des équations linéaires; Exerc. d'analyse et de phys. math. tome I., p. 53.). Ich setze
\[\varphi(r) = |rE - A| = (r - r_1)(r - r_2) \ldots (r - r_n),\]
bezeichne also mit \(r_1\), \(r_2\), \(\ldots\) \(r_n\) die Wurzeln der charakteristischen Gleichung von \(A\), jede so oft gezählt, wie ihre Ordnungszahl angiebt. Ist
\[g(r) = a_0 r^m + a_1 r^{m-1} + \cdots + a_m = a(s_1 - r) \ldots (s_m - r)\]
eine ganze Function von \(r\), so ist offenbar
\[g(A) = a_0 A^m + a_1 A^{m-1} + \cdots + a_m A^0 = a(s_1 E - A) \ldots (s_m E - A).\]

Da die Determinante eines Productes gleich dem Producte der Determinanten der Factoren ist, so ist folglich
\[\begin{gathered} |g(A)| = a^n |s_1 E - A| \ldots |s_m E - A| = a^n \varphi(s_1) \ldots \varphi(s_m) \\ = a(s_1 - r_1) \ldots (s_m - r_1) \ldots a(s_1 - r_n) \ldots (s_m - r_n) = g(r_1) \ldots g(r_n). \end{gathered}\]
Da ferner die Determinante eines Quotienten \(f(A) = \frac{g(A)}{h(A)}\) gleich dem Quotienten der Determinanten ist, so ist
\[|f(A)| = \frac{g(r_1) \ldots g(r_n)}{h(r_1) \ldots h(r_n)} = f(r_1) \ldots f(r_n).\]

\NFolio{F12}{11}II. \emph{Sind \(r_1\), \(r_2\), \(\ldots\) \(r_n\) die Wurzeln der charakteristischen Gleichung einer Form \(A\), so ist die Determinante einer rationalen Function \(f(A)\) von \(A\) gleich \(f(r_1)f(r_2) \ldots f(r_n)\).}

\emph{Die Determinante einer ganzen Function \(g(A)\) ist die Resultante von \(g(r)\) und der charakteristischen Function von \(A\).}

Wendet man den ersten Satz auf die Form \(rE - f(A)\) an, so ergiebt sich (vgl. \emph{Borchardt}, dieses Journal Bd. 30, S. 41), dass die Determinante derselben gleich \((r - f(r_1)) \ldots (r - f(r_n))\) ist:

III. \emph{Sind \(r_1\), \(r_2\), \(\ldots\) \(r_n\) die Wurzeln der charakteristischen Gleichung von \(A\), so sind \(f(r_1)\), \(f(r_2)\), \(\ldots\) \(f(r_n)\) die der charakteristischen Gleichung von \(f(A)\).}

2. Mehrere Formen \(A\), \(B\), \(C\), \(\ldots\) heissen \emph{unabhängig}, wenn die Gleichung \(aA + bB + cC + \cdots = 0\) erfordert, dass die Constanten \(a\), \(b\), \(c\), \(\ldots\) sämmtlich verschwinden. Da eine Form \(n^2\) Coefficienten hat, so giebt es genau \(n^2\) unabhängige Formen. Daher können die Potenzen einer Form nicht alle unabhängig sein. Seien \(A^0\), \(A^1\), \(\ldots\) \(A^{p-1}\) unabhängig, sei dagegen \(A^p\) mit ihnen durch eine Relation\FA{q-F12-3-2}
\[\psi(A) = a_0 A^0 + a_1 A^1 + \cdots + a_p A^p = 0 \tag{2.}\]
verbunden, wo \(a_p\) von Null verschieden ist, während die übrigen Coefficienten zum Theil oder alle verschwinden können. Setzt man diese (verschwindende) Form mit \(A^{\nu}\) zusammen, so erhält man
\[a_0 A^{\nu} + a_1 A^{\nu+1} + \cdots + a_p A^{\nu+p} = 0.\]

Wenn man daher die für hinreichend grosse Werthe von \(r\) convergente Reihe
\[S = \frac{A^0}{r} + \frac{A^1}{r^2} + \frac{A^2}{r^3} + \cdots\]
mit der ganzen Function \(p\)\textsuperscript{ten} Grades
\[\psi(r) = a_0 + a_1 r + \cdots + a_p r^p\]
multiplicirt, so heben sich die negativen Potenzen von \(r\), und man erhält eine ganze Function \((p-1)\)\textsuperscript{ten} Grades \(G(r)\) (d. h. eine Form, deren Coefficienten ganze Functionen \((p-1)\)\textsuperscript{ten} Grades von \(r\) sind).

Der rationale echte Bruch \(\frac{G(r)}{\psi(r)}\), der sich so für die recurrente Reihe \(S\) ergiebt, ist irreductibel. Denn wäre er gleich einem anderen, dessen Nenner \(\chi(r)\) vom Grade \(q < p\) wäre, so würde sich durch Multiplication \NFolio{F12}{12}von \(S\) mit \(\chi(r)\) und Coefficientenvergleichung ergeben, dass bereits zwischen \(A^0\), \(A^1\), \(\ldots\) \(A^q\) eine Gleichung bestände, wider die Voraussetzung.

Die Reihe \(S\) ist leicht zu summiren. Denn es ist
\[\begin{array}{lcrl} S\ A & = & & \frac{A}{r} + \frac{A^2}{r^2} + \cdots \\ SrE & = & A^0 + & \frac{A}{r} + \frac{A^2}{r^2} + \cdots \end{array}\]
und daher (vgl. \emph{Christoffel}, dieses Journal Bd. 68, S. 272.)
\[S(rE - A) = A^0 = E, \quad S = (rE - A)^{-1},\]
also
\[\frac{A^0}{r} + \frac{A^1}{r^2} + \frac{A^2}{r^3} + \cdots = (rE - A)^{-1} = \frac{F(r)}{\varphi(r)}, \tag{3.}\]
wo
\[(-1)^n F(r) = \begin{vmatrix} 0 & x_1 & \ldots & x_n \\ y_1 & a_{11} - r & \ldots & a_{1n} \\ \ldotp & \ldotp & \ldots & \ldotp \\ y_n & a_{n1} & \ldots & a_{nn} - r \end{vmatrix}, \quad (-1)^n \varphi(r) = \begin{vmatrix} a_{11} - r & \ldots & a_{1n} \\ \ldotp & \ldots & \ldotp \\ a_{n1} & \ldots & a_{nn} - r \end{vmatrix}\]
ist. Der grösste gemeinsame Theiler des Zählers und des Nenners von \(S\) ist der grösste gemeinsame Theiler der ersten Unterdeterminanten von \(\varphi(r)\). Ist derselbe eine ganze Function \(m\)\textsuperscript{ten} Grades von \(r\), so ist der Nenner \(\psi(r)\) des reducirten Bruches vom Grade \(n - m = p\). Nach den obigen Erörterungen sind daher unter den Formen \(A^0\), \(A^1\), \(A^2\), \(\ldots\) die ersten \(p\) unabhängig, alle folgenden von diesen abhängig.

Ist \(r = a\) eine \(\alpha\)fache Wurzel der charakteristischen Gleichung \(\varphi(r) = 0\) von \(A\), so ist der grösste gemeinsame Divisor der ersten Unterdeterminanten von \(\varphi(r)\) entweder nicht durch \(r - a\) theilbar, oder durch eine niedrigere Potenz als die \(\alpha\)\textsuperscript{te}. Daher verschwindet \(\varphi(r)\) für dieselben Werthe, wie \(\psi(r)\), nur möglicherweise für einige derselben von höherer Ordnung, und für einen Werth, für welchen \(\psi(r)\) nicht Null ist, kann auch \(\varphi(r)\) nicht verschwinden.

Ist die Determinante von \(A\) nicht Null, so kann das constante Glied von \(\psi(r)\) nicht verschwinden. Denn sonst erhielte man durch Zusammensetzung von \(\psi(A)\) mit \(A^{-1}\) eine ganze Function niedrigeren Grades von \(A\), die Null wäre. In diesem Falle sind unter allen positiven und negativen Potenzen von \(A\) irgend \(n - m = p\) auf einander folgende unabhängig, alle anderen von diesen abhängig.

\NFolio{F12}{13}3. Nach Formel \Go{de-q-F12-3-2}{(2.)} genügt jede Form \(A\) einer gewissen Gleichung, und der Grad der Gleichung niedrigsten Grades \(\psi(A)=0\) ist nicht grösser als \(n\). Ist \(f(r)\) eine durch \(\psi(r)\) theilbare ganze Function, \(f(r)=\psi(r)\chi(r)\), so ist \(f(A)=\psi(A)\chi(A)=0\). Da die charakteristische Function \(\varphi(r)\) durch \(\psi(r)\) theilbar ist, so ist folglich stets \(\varphi(A)=0\). Sind \(f(r)\) und \(g(r)\) irgend zwei ganze Functionen von \(r\), und ist \(h(r)\) ihr grösster gemeinsamer Divisor, so lassen sich zwei ganze Functionen \(F(r)\) und \(G(r)\) so bestimmen, dass \(f(r)G(r)-g(r)F(r)=h(r)\) ist. Daher ist auch \(f(A)G(A)-g(A)F(A)=h(A)\). Genügt also \(A\) den Gleichungen \(f(A)=0\) und \(g(A)=0\), so muss es auch die Gleichung \(h(A)=0\) befriedrigen\Sic{f120}.

Wenn daher \(A\) der Gleichung \(f(A)=0\) genügt, so muss \(f(r)\) durch \(\psi(r)\) theilbar sein. Denn wäre \(\chi(r)\) der grösste gemeinsame Divisor von \(f(r)\) und \(\psi(r)\), so wäre \(\chi(A)=0\), während doch \(\psi(A)=0\) die Gleichung niedrigsten Grades ist, der \(A\) genügt. Wenn eine rationale Function \(f(A)=\frac{g(A)}{h(A)}\) verschwindet, so muss \(g(A)=0\) sein, weil die Determinante von \((h(A))^{-1}\) von Null verschieden ist. Daher ist \(g(r)\) durch \(\psi(r)\) theilbar. Für eine \(\alpha\)fache Wurzel der Gleichung \(\psi(r)=0\) muss folglich \(f(r)\) nebst den ersten \(\alpha-1\) Ableitungen verschwinden.

Mit Hülfe der Gleichung \(p\)\textsuperscript{ten} Grades \(\psi(A)=0\) kann jede ganze Function von \(A\) als eine ganze Function höchstens \((p-1)\)\textsuperscript{ten} Grades dargestellt werden. Sei ferner \(f(A)=\frac{g(A)}{h(A)}\) irgend eine rationale Function von \(A\). Die Determinante von \(h(A)\) ist \(h(r_1)h(r_2)\ldots h(r_n)\). Da dieselbe von Null verschieden ist, so hat \(h(r)\) mit \(\varphi(r)\), also auch mit \(\psi(r)\) keinen Theiler gemeinsam. Daher lassen sich zwei ganze Functionen \(F(r)\) und \(G(r)\) so bestimmen, dass \(h(r)F(r)-\psi(r)G(r)=g(r)\) ist. Mithin ist auch \(h(A)F(A)-\psi(A)G(A)=g(A)\) oder, weil \(\psi(A)=0\) ist, \(F(A)=\frac{g(A)}{h(A)}\). Jede gebrochene rationale Function von \(A\) lässt sich also auch als ganze Function von \(A\) darstellen. Trotzdem werden wir uns der rationalen Functionen bedienen, weil in vielen Fällen die gebrochene Form bequemer ist.

Sei \(B=h(A)\) eine rationale Function von \(A\). Dieselbe ist gleich einer ganzen Function \(f(A)\). Da die rationale Function \(h(A)-f(A)\) verschwindet, so ist für jede Wurzel der Gleichung \(\psi(r)=0\) auch \(h(r)-f(r)=0\), und für eine \(\alpha\)fache Wurzel dieser Gleichung stimmen auch die ersten \(\alpha-1\) Ableitungen von \(h(r)\) und \(f(r)\) überein. Ist \(\psi(r)=(r-r_1)(r-r_2)\ldots(r-r_p)\), \NFolio{F12}{14}so ist \((f(r)-f(r_1))\ldots(f(r)-f(r_p))\) durch \(\psi(r)\) theilbar, und daher ist \((f(A)-f(r_1)E)\ldots(f(A)-f(r_p)E)=0\), oder \((B-h(r_1)E)\ldots(B-h(r_p)E)=0\). Daher genügt \(B\) ebenfalls einer Gleichung \(p\)\textsuperscript{ten} Grades. Wenn nun diese Form nicht einer Gleichung niedrigeren Grades genügt, so lässt sich auch \(A\) als rationale Function von \(B\) darstellen. Denn \(f(A)\), \((f(A))^2\), \((f(A))^3\), \(\ldots\) lassen sich als ganze Functionen höchstens \((p-1)\)\textsuperscript{ten} Grades \(f_1(A),\penalty300  f_2(A),\penalty300  f_3(A),\penalty300  \ldots\) darstellen. Betrachtet man in den \(p\) Gleichungen \(B^0=A^0\), \(B^1=f_1(A)\), \(\ldots\) \(B^{p-1}=f_{p-1}(A)\) die Formen \(A^0\), \(A^1\), \(\ldots\) \(A^{p-1}\) als die Unbekannten, so ist ihre Determinante nicht Null. Denn sonst würde zwischen ihren rechten Seiten eine Gleichung mit constanten Coefficienten bestehen, während \(B^0\), \(B^1\), \(\ldots\) \(B^{p-1}\) als unabhängig vorausgesetzt sind. Durch Auflösung dieser linearen Gleichungen ergiebt sich daher \(A=g(B)\), wo \(g(r)\) eine ganze Function ist.

Aus dieser Gleichung und aus \(B=f(A)\) folgt \(g(f(A))=A\). Daher ist \(g(f(r))-r\) durch \(\psi(r)\) theilbar. Sind \(a\) und \(b\) zwei verschiedene Wurzeln der Gleichung \(\psi(r)=0\), so sind folglich \(f(a)\) und \(f(b)\) verschieden, weil sonst auch \(g(f(a))=a\) und \(g(f(b))=b\) gleich sein würden. Ist ferner \(r\) eine mehrfache Wurzel jener Gleichung, so ist für dieselbe \(g'(f(r))f'(r)-1=0\) und daher ist \(f'(r)\) von Null verschieden. Es lässt sich zeigen, dass diese Bedingungen auch hinreichend sind, dass also der Satz gilt:

IV. \emph{Damit eine ganze Function \(g(r)\) so bestimmt werden könne, dass \(g(f(r))-r\) durch \(\psi(r)\) theilbar ist, wo \(f(r)\) und \(\psi(r)\) zwei gegebene ganze Functionen sind, ist nothwendig und hinreichend, dass \(f(r)\) für je zwei verschiedene Wurzeln der Gleichung \(\psi(r)=0\) verschiedene Werthe habe, und \(f'(r)\) für keine mehrfache Wurzel jener Gleichung verschwinde.}

Daraus ergiebt sich dann unmittelbar der Satz:

V. \emph{Ist \(\psi(A)=0\) die Gleichung niedrigsten Grades, der \(A\) genügt, und \(B=f(A)\) eine rationale Function von \(A\), so ist stets und nur dann auch \(A\) eine rationale Function von \(B\), wenn \(f(r)\) für die verschiedenen Wurzeln der Gleichung \(\psi(r)=0\) verschiedene Werthe hat und \(f'(r)\) für die mehrfachen Wurzeln jener Gleichung nicht verschwindet.}

Für diesen Satz wird sich später (\Go{de-F12-s7}{§. 7}.) aus der Formentheorie selbst ein einfacher Beweis ergeben. Daher will ich hier auf den Beweis des obigen algebraischen Hülfssatzes nicht näher eingehen.

4. Aus den entwickelten Sätzen ergiebt sich eine Methode, eine Form \(X\) zu bestimmen, welche einer gegebenen Gleichung \(f(X)=0\) genügt. Wir wollen dieselbe an ein Paar Beispielen erläutern.

\NFolio{F12}{15}Es giebt Formen, die nicht Null sind, von denen aber eine Potenz verschwindet. Ist \(X^p\) die niedrigste Potenz von \(X\), welche verschwindet, so ist auch jede höhere Potenz von \(X\) gleich Null. Ist \(\psi(X)=0\) die Gleichung niedrigsten Grades, der \(X\) genügt, so ist \(\psi(r)\) ein Divisor von \(r^p\), also eine Potenz von \(r\), folglich gleich \(r^p\); da die charakteristische Function \(\varphi(r)\) von \(X\) nur für Werthe verschwindet, für die auch \(\psi(r)=0\) ist, so muss \(\varphi(r)=r^n\) sein. Da umgekehrt stets \(\varphi(X)=0\) ist, so ergiebt sich der Satz:

VI. \emph{Damit eine Potenz einer Form verschwinde, ist nothwendig und hinreichend, dass ihre charakteristische Function gleich \(r^n\) ist.}

Da \(|X|^p=0\) ist, so ist auch \(|X|=0\). Wenn auch die ersten Unterdeterminanten von \(|X|\) sämmtlich verschwinden, und wenn \(r^m\) der grösste gemeinsame Divisor der ersten Unterdeterminanten von \(|rE-X|\) ist, so ist \(p=n-m\). Je nachdem daher \(p<n\) oder \(p=n\) ist, sind die ersten Unterdeterminanten von \(|X|\) alle oder nicht alle Null. Ist eine Potenz von \(X\) gleich Null, und ist \(k>1\), so ist von der Form \(X^k\) eine niedrigere als die \(n\)\textsuperscript{te} Potenz Null. Daher müssen in dieser Form die ersten Unterdeterminanten sämmtlich verschwinden.

Setzt man in der Gleichung \(\varphi(r)=r^n\) die Grösse \(r=-1\), so erhält man \(|X+E|=1\). Ist \(A\) eine Form, die mit \(X\) vertauschbar ist, und \(s\) eine unbestimmte Zahl, so ist auch \((A+sE)^{-1}\) mit \(X\) vertauschbar. Setzt man daher \((A+sE)^{-1}X=B\), so ist \(B^p=(A+sE)^{-p}X^p=0\), und folglich ist \(|B+E|=1\). Nun ist aber \((A+sE)(B+E)=X+A+sE\) und mithin
\[|X+A+sE|=|A+sE|.\]
Beide Seiten dieser Gleichung sind ganze Functionen von \(s\). Setzt man in denselben \(s=0\), so erhält man den Satz:

VII. \emph{Ist die Form \(A\) mit der Form \(X\) vertauschbar, von der eine Potenz verschwindet, so ist die Determinante von \(A+X\) der von \(A\) gleich.}

Als zweites Beispiel behandle ich die Aufgabe, die Formen zu bestimmen, unter deren Potenzen nur eine endliche Anzahl verschieden sind. Unter den Formen \(X^0\), \(X^1\), \(\ldots\) sei \(X^{\varkappa+\lambda}\) die erste, welche einer vorhergehenden gleich ist, und zwar sei \(X^{\varkappa+\lambda}=X^\varkappa\) oder \(X^\varkappa(X^\lambda-E)=0\). Ist \(\psi(X)=0\) die Gleichung niedrigsten Grades, der \(X\) genügt, so ist \(\psi(r)\) ein Divisor von \(r^\varkappa(r^\lambda-1)\), verschwindet also nur für \(r=0\) und für Einheitswurzeln und für letztere nur von der ersten Ordnung. Daher verschwindet auch die charakteristische Determinante \(\varphi(r)\) von \(X\) nur für \(r=0\) und für \NFolio{F12}{16}Einheitswurzeln; und ist \(a\) eine Einheitswurzel, für welche \(\varphi(r)\) von der \(\alpha\)\textsuperscript{ten} Ordnung verschwindet, so müssen die ersten Unterdeterminanten von \(\varphi(r)\) für \(r=a\) alle von der \((\alpha-1)\)\textsuperscript{ten} Ordnung verschwinden. Bedient man sich daher des Begriffs der Elementartheiler (\Go{de-F12-s6}{§. 6}.), so erhält man den Satz:

VIII. \emph{Damit unter den Potenzen einer Form nur eine endliche Anzahl verschieden seien, ist nothwendig und hinreichend, dass ihre charakteristische Determinante nur für den Werth Null und für Einheitswurzeln verschwindet, und dass diejenigen ihrer Elementartheiler, die für letztere verschwinden, sämmtlich einfach seien.}

5. Ist \(\varphi(r)\) die charakteristische Function der Form \(A\) und
\[\frac{\varphi(r)-\varphi(s)}{r-s} = \varphi_0(r)s^{n-1}+\varphi_1(r)s^{n-2}+\cdots+\varphi_{n-1}(r),\]
so ist
\[\frac{\varphi(r)E-\varphi(A)}{rE-A} = \varphi_0(r)A^{n-1}+\varphi_1(r)A^{n-2}+\cdots+\varphi_{n-1}(r)E,\]
oder weil \(\varphi(A)=0\) ist,\FA{q-F12-3-4}
\[\frac{E}{rE-A} = \frac{\varphi_0(r)}{\varphi(r)}A^{n-1}+\frac{\varphi_1(r)}{\varphi(r)}A^{n-2}+\cdots+\frac{\varphi_{n-1}(r)}{\varphi(r)}E. \tag{4.}\]

Man findet daher die Entwickelung von \((rE-A)^{-1}\) nach Potenzen von \(r-a\) oder nach irgend welchen Functionen von \(r\), indem man die Entwickelungen von \(\frac{\varphi_0(r)}{\varphi(r)}, \ldots\) in diese Formel einsetzt. Daraus folgt:

IX. \emph{In jeder Entwickelung von \((rE-A)^{-1}\) nach Functionen von \(r\), die nur in einer Weise möglich ist, sind die Coefficienten ganze Functionen von \(A\).}

Aus der Formel\FA{q-F12-3-5}
\[\frac{\varphi(r)E}{rE-A} = \varphi_0(A)r^{n-1}+\varphi_1(A)r^{n-2}+\cdots+\varphi_{n-1}(A) \tag{5.}\]
ergiebt sich der Satz:

X. \emph{Die adjungirte Form von \(rE-A\) ist eine ganze Function \((n-1)\)\textsuperscript{ten} Grades von \(r\), deren Coefficienten ganze Functionen von \(A\) sind.}

\Head{\SecMark{F12-s4}{§ 4. Differentiation}§. 4. Differentiation.}
Wenn die Coefficienten einer Form \(A=\sum a_{\alpha\beta}x_\alpha y_\beta\) Functionen eines Parameters \(r\) sind, so ist das Differential (die Ableitung) der Form \(dA=\sum(da_{\alpha\beta})x_\alpha y_\beta\) wieder eine bilineare Form. Ferner ist
\[d(AB)=d\sum\frac{\partial A}{\partial y_\varkappa}\frac{\partial B}{\partial x_\varkappa}=\sum\frac{\partial(dA)}{\partial y_\varkappa}\frac{\partial B}{\partial x_\varkappa}+\frac{\partial A}{\partial y_\varkappa}\frac{\partial(dB)}{\partial x_\varkappa}\] \NFolio{F12}{17}oder
\[d(AB)=(dA)B+A(dB). \tag{1.}\]
Daher ist
\[\begin{aligned} d(A^2) &= (dA)A+A(dA). \\ d(ABC) &= (dA)BC+A(dB)C+AB(dC). \\ d(A^\alpha) &= (dA)A^{\alpha-1}+A(dA)A^{\alpha-2}+A^2(dA)A^{\alpha-3}+\cdots+A^{\alpha-1}(dA). \end{aligned}\]
Ferner ist, da die Coefficienten der Form \(E\) von \(r\) unabhängig sind,
\[d(A^0) = dE = 0\]
und mithin
\[0=d(AA^{-1})=Ad(A^{-1})+(dA)A^{-1},\]
also
\[d(A^{-1}) = -A^{-1}(dA)A^{-1}. \tag{2.}\]
(\emph{Weierstrass, B. M.}\Fn{Mit \emph{B. M.} citire ich die Monatsberichte der Berliner Academie.} 1858, S. 214). Z. B. ist, wenn die Coefficienten von \(A\) nicht von \(r\) abhängen,\FA{q-F12-4-3}
\[\frac{d(rE-A)^{-1}}{dr}=-(rE-A)^{-1}E(rE-A)^{-1}=-(rE-A)^{-2}. \tag{3.}\]
Ferner ist, wenn die Coefficienten von \(A\) Functionen von \(r\) sind,
\[d(A^{-\alpha}) = -A^{-\alpha}(dA^\alpha)A^{-\alpha},\]
oder
\[-d(A^{-\alpha}) = A^{-\alpha}(dA)A^{-1}+A^{-(\alpha-1)}(dA)A^{-2}+\cdots+A^{-1}(dA)A^{-\alpha}.\]

\Head{\SecMark{F12-s5}{§ 5. Zerlegbare Formen}§. 5. Zerlegbare Formen.}
Wenn die Variabeln \(x_\alpha\), \(x_\beta\), \(\ldots\) in der Form \(A\) nicht vorkommen, so fehlen sie auch in \(AB\) und folglich auch in \(ABCD=A(BCD)\). Wenn die Variabeln \(y_\varkappa\), \(y_\lambda\), \(\ldots\) in \(D\) nicht vorkommen, so fehlen sie auch in \(CD\) und folglich auch in \(ABCD\).

I. \emph{In einem Producte fehlen die Variabeln \(x\), welche im ersten Factor, und die Variabeln \(y\), welche im letzten Factor nicht vorkommen.}

Ist \(A\) mit \(B\) vertauschbar, so fehlen in \(P=AB\) die Variabeln \(x\), und in \(P=BA\) die Variabeln \(y\), welche in \(A\) nicht vorkommen.

II. \emph{In dem Producte von zwei oder mehreren vertauschbaren Formen kommen alle die Variabeln nicht vor, welche in einem der Factoren fehlen.}

Eine Form heisst \emph{zerlegbar}, wenn sie die Summe mehrerer Formen ist, von denen nicht zwei ein Variabelnpaar gemeinsam haben. Sind also \(A_1+A_2+A_3+\cdots\) die \emph{Theile} der zerlegbaren Form \(A\), und kommt das Variabelnpaar \NFolio{F12}{18}\(x_1\), \(y_1\) in \(A_1\) vor (d. h. fehlen diese Veränderlichen nicht beide in \(A_1\)), so kommt weder \(x_1\) noch \(y_1\) in einer der Formen \(A_2\), \(A_3\), \(\ldots\) vor. Die Determinante einer zerlegbaren Form ist gleich dem Producte der Determinanten der einzelnen Theile. Die charakteristische Function einer zerlegbaren Form ist gleich dem Producte der charakteristischen Functionen der einzelnen Theile. Ist \(A\) in die Theile \(A_1+A_2+\cdots\) und \(B\) in \(B_1+B_2+\cdots\) zerlegbar, enthält \(B_1\) die nämlichen Variabelnpaare wie \(A_1\), \(B_2\) die nämlichen wie \(A_2\), u. s. w., so heisst \(B\) in derselben Weise zerlegbar wie \(A\). Dabei ist nicht nothwendig, dass \(B_\varrho\) die sämmtlichen Variabelnpaare, welche in \(A_\varrho\) vorkommen, wirklich enthalte.

Die Form \(E\) ist in jeder beliebigen Weise zerlegbar. Ist \(A\) zerlegbar, so ist die conjugirte Form \(A'\) in derselben Weise zerlegbar. Sind \(A\) und \(B\) in gleicher Weise zerlegbar, so ist auch \(A+B\) in derselben Weise zerlegbar. Sei \(A=\sum A_\varrho\) und \(B=\sum B_\varrho\), wo die entsprechenden Theile (welche die nämlichen Variabelnpaare enthalten) mit demselben Index bezeichnet sind. Dann ist, falls \(\varrho\) und \(\sigma\) verschieden sind, \(A_\varrho B_\sigma=0\), weil in \(B_\sigma\) alle Variabelnpaare fehlen, die in \(A_\varrho\) vorkommen. Mithin ist \(AB=\sum A_\varrho B_\varrho\). Da das Product \(A_\varrho B_\varrho\) nur solche Variabelnpaare enthält, welche in \(A_\varrho\) und \(B_\varrho\) vorkommen, so folgt daraus:

III. \emph{Sind mehrere Formen in gleicher Weise zerlegbar, so ist ihr Product in derselben Weise zerlegbar.}

Ist daher eine Form zerlegbar, so ist auch jede Potenz derselben in der nämlichen Weise zerlegbar. Ist die Determinante der Form von Null verschieden, so gilt dieser Satz auch für negative Potenzen. Denn da die Determinante der zerlegbaren Form \(A=\sum A_\varrho\) gleich dem Producte der Determinanten der einzelnen Theile ist, so ist unter der gemachten Voraussetzung auch die Determinante von \(A_\varrho\) nicht Null. Wird die Form \(E\) auf dieselbe Weise wie \(A\) in \(\sum E_\varrho\) zerlegt, so giebt es folglich eine Form \(B_\varrho\), welche der Gleichung \(A_\varrho B_\varrho=E_\varrho\) genügt, und dieselben Variabelnpaare enthält wie \(A_\varrho\) und \(E_\varrho\). Daher ist, falls \(\varrho\) und \(\sigma\) verschieden sind, \(A_\varrho B_\sigma=0\) und mithin
\[\sum A_\varrho\sum B_\varrho=\sum A_\varrho B_\varrho=\sum E_\varrho=E.\]
Es ist also die Form \(\sum B_\varrho=A^{-1}\) in derselben Weise wie \(A\) zerlegbar.

Sind zwei in derselben Weise zerlegbare Formen \(A=\sum A_\varrho\) und \(B=\sum B_\varrho\) vertauschbar, so ist \(\sum A_\varrho B_\varrho=\sum B_\varrho A_\varrho\) und daher \(A_\varrho B_\varrho=B_\varrho A_\varrho\). Da ferner \(A_\varrho B_\sigma=B_\sigma A_\varrho=0\) ist, so ist jeder Theil von \(A\) mit jedem Theile \NFolio{F12}{19}von \(B\) vertauschbar. Ist ferner die Determinante von \(B\) von Null verschieden, so ist \(A\) auch mit \(B^{-1}=\sum B_\varrho^{-1}\) vertauschbar, wo unter \(B_\varrho^{-1}\) diejenige Form \(Y_\varrho\) zu verstehen ist, welche der Gleichung \(A_\varrho Y_\varrho=E_\varrho\)\Sic{f121} (nicht \(E\)) genügt. Mithin ist \(\frac{A}{B}=\sum\frac{A_\varrho}{B_\varrho}\), wo das Zeichen \(\frac{A_\varrho}{B_\varrho}\) diejenige Form \(X_\varrho\) bezeichnet, welche die Gleichung \(A_\varrho=B_\varrho X_\varrho\) befriedigt. Da \(A^\alpha=\sum\limits_{\varrho}A_\varrho^\alpha\) ist, so ist auch \(\sum\limits_{\alpha}a_\alpha A^\alpha=\sum\limits_{\varrho}(\sum\limits_{\alpha}a_\alpha A_\varrho^\alpha)\), also, wenn \(g(r)\) eine ganze Function ist, \(g(A)=\sum g(A_\varrho)\). Ist \(h(A)\) eine andere ganze Function von nicht verschwindender Determinante, so ist auch \(h(A)=\sum h(A_\varrho)\) und daher\FA{q-F12-5-1}
\[f(A)=\frac{g(A)}{h(A)}=\sum\frac{g(A_\varrho)}{h(A_\varrho)}=\sum f(A_\varrho). \tag{1.}\]
Ist also eine Form zerlegbar, so ist jede rationale Function derselben in der nämlichen Weise zerlegbar.

\Head{\SecMark{F12-s6}{§ 6. Aequivalenz}§. 6. Aequivalenz.}
Eine Form \(B\) heisst einer Form \(A\) \emph{äquivalent}, wenn zwei Formen \(P\) und \(Q\) von nicht verschwindender Determinante bestimmt werden können, welche der Gleichung
\[PAQ = B\]
genügen, und welche ausserdem noch einer weiteren Beschränkung unterworfen sein können. Dieselbe muss aber der Art sein, dass \(A\) mit \(B\) äquivalent ist, wenn es \(B\) mit \(A\) ist, und dass zwei Formen, die einer dritten äquivalent sind, es auch unter einander sind. (Mündliche Mittheilung des Herrn \emph{Kronecker}). \(P\) und \(Q\) heissen die \emph{Substitutionen}, durch welche \(A\) in \(B\) übergeht. Alle Formen, die einer bestimmten äquivalent sind, bilden eine \emph{Klasse} von Formen.

Jene Beschränkung kann z. B. darin bestehen, dass \(P\) gleich \(Q\) oder \(Q'\) oder \(Q^{-1}\) sein soll\Fn{Ist \(P=Q'\), so heissen die beiden Substitutionen \emph{cogredient}, ist \(P=Q^{-1}\), so heissen sie \emph{contragredient}.}, oder dass \(P\) und \(Q\) einen Parameter nicht enthalten sollen, der in \(A\) und \(B\) vorkommt. Nachdem so der Begriff der Aequivalenz fixirt ist, heisst eine Form \emph{elementar} oder \emph{irreductibel}, wenn sie weder selbst zerlegbar, noch einer zerlegbaren äquivalent ist, \emph{reductibel} im entgegengesetzten Falle\Fn{Man überzeugt sich leicht, dass es durch eine endliche Anzahl algebraischer Operationen möglich ist zu entscheiden, ob eine numerisch gegebene Form irreductibel ist oder nicht. Ohne diesen Nachweis würden die obigen allgemeinen Definitionen vage sein.} (\emph{Kronecker, B. M.} 1874, S. 441). Aus dieser \NFolio{F12}{20}Definition folgt, dass jede Form einer solchen äquivalent ist, die in lauter elementare zerlegt werden kann, oder falls eine solche Form eine \emph{reducirte} genannt wird, dass sich in jeder Klasse reducirte Formen befinden. Ich will nun kurz die Resultate zusammenstellen, welche die Herren \emph{Weierstrass} und \emph{Kronecker} für einige besonders wichtige Arten der Aequivalenz erhalten haben (\emph{B. M.} 1868 und 1874.).

1) Ist \(r\) ein veränderlicher Parameter, der in den Formen \(A\) und \(B\) nicht vorkommt, so heisst die Gesammtheit der Formen \(rA-B\) eine \emph{Formenschaar.} Zwei Schaaren \(rA-B\) und \(rC-D\) heissen äquivalent, wenn zwei von \(r\) unabhängige Substitutionen \(P\), \(Q\) (von nicht verschwindender Determinante) so bestimmt werden können, dass
\[P(rA-B)Q = rC-D,\]
oder dass gleichzeitig
\[PAQ = C, \quad PBQ = D\]
ist. Giebt es vier von \(r\) unabhängige Formen \(K\), \(L\), \(M\), \(N\) von nicht verschwindender Determinante, welche die Gleichung
\[K(rA-B)L = M(rC-D)N\]
befriedigen, so ist die Schaar \(rA-B\) der Schaar \(rC-D\) äquivalent und geht durch die Substitutionen
\[P = M^{-1}K, \quad Q = LN^{-1}\]
in dieselbe über.

Damit zwei Formenschaaren äquivalent sind, ist nothwendig, dass die Elementartheiler ihrer Determinanten übereinstimmen. Diese Bedingung ist auch hinreichend, falls jene Determinanten nicht identisch verschwinden. Ist aber in der Determinante von \(rA-B\) der höchste Grad nicht verschwindender Unterdeterminanten gleich \(m\), so muss man je \(n-m\) unabhängige Lösungen der Gleichungen \((rA-B)X = 0\) und \(Y(rA-B) = 0\) ermitteln, deren Coefficienten ganze Functionen möglichst niedrigen Grades von \(r\) sind. Wenn dann für zwei Formenschaaren ausser den Elementartheilern noch diese Grade übereinstimmen, so sind sie äquivalent.

Damit eine Formenschaar irreductibel sei, ist nothwendig und hinreichend, dass die ersten Unterdeterminanten ihrer Determinante für keinen Werth von \(r\) sämmtlich verschwinden, und dass ihre Determinante entweder identisch oder nur für einen einzigen Werth von \(r\) Null ist.

Wenn zwei Formenschaaren \(rA-B\) und \(rC-D\) äquivalent sind, und wenn entweder die Formen \(A\), \(B\), \(C\), \(D\) alle symmetrisch oder alle alternirend \NFolio{F12}{21}sind, oder wenn \(A\) und \(C\) symmetrisch, \(B\) und \(D\) alternirend sind, oder wenn \(A\) und \(B\) und ebenso \(C\) und \(D\) conjugirte Formen sind, so können die beiden Schaaren durch \emph{cogrediente} Substitutionen in einander transformirt werden.

2) Zwei Formen \(A\) und \(B\) heissen \emph{ähnlich}, wenn sie durch \emph{contragrediente} Substitutionen in einander transformirt werden können, wenn also eine Substitution \(P\) so bestimmt werden kann, dass
\[P^{-1}AP = B\]
ist. Z. B. sind \(CD\) und \(DC\) ähnliche Formen, falls die Determinante von \(C\) oder \(D\) nicht verschwindet, weil
\[C^{-1}(CD)C = DC\]
ist. Da
\[P^{-1}EP = E\]
ist, so ist auch
\[P^{-1}(rE-A)P = rE-B.\]
Damit also \(A\) und \(B\) ähnlich seien, ist nothwendig und hinreichend, dass die Schaaren \(rE-A\) und \(rE-B\) äquivalent sind, oder dass die Elementartheiler der charakteristischen Functionen von \(A\) und \(B\) übereinstimmen. Mithin sind z. B. zwei conjugirte Formen \(A\) und \(A'\) stets einander ähnlich.

Die Elementartheiler der charakteristischen Function einer zerlegbaren Form sind die Elementartheiler der charakteristischen Functionen der einzelnen Theile zusammengenommen.

Damit eine Form mit contragredienten Variabeln irreductibel sei, ist nothwendig und hinreichend, dass ihre charakteristische Determinante nur für einen Werth verschwindet, und dass ihre ersten Unterdeterminanten für denselben nicht sämmtlich Null sind.

Wenn zwei symmetrische oder alternirende Formen ähnlich sind, so können sie durch orthogonale Substitutionen in einander transformirt werden.

Es ist möglich, eine Form \(A\) zu bilden, deren charakteristische Function beliebig vorgeschriebene Elementartheiler hat, \(\varphi(r) = (r-a)^{\alpha}(r-b)^{\beta}\ldots\), wo \(a\), \(b\), \(\ldots\) endliche Zahlen sind, die nicht verschieden zu sein brauchen, und \(\alpha+\beta+\cdots = n\) ist. Eine solche ist z. B.
\[\begin{gathered} a(x_1y_1+\cdots+x_{\alpha}y_{\alpha})+(x_1y_2+x_2y_3+\cdots+x_{\alpha-1}y_{\alpha}) \\ +b(x_{\alpha+1}y_{\alpha+1}+\cdots+x_{\alpha+\beta}y_{\alpha+\beta})+(x_{\alpha+1}y_{\alpha+2}+\cdots+x_{\alpha+\beta-1}y_{\alpha+\beta})+\cdots. \end{gathered}\]

\NFolio{F12}{22}3) Zwei Formen \(A\) und \(B\) heissen \emph{congruent}, wenn sie durch \emph{cogrediente} Substitutionen in einander transformirt werden können, wenn also eine Substitution \(P\) so bestimmt werden kann, dass
\[P'AP = B\]
ist \Fn{Beschränkt man sich, wie in der Theorie der algebraischen Gleichungen, auf solche Substitutionen, die Versetzungen sind, oder allgemeiner auf orthogonale Substitutionen, so fällt die Congruenz mit der Aehnlichkeit zusammen.}. Nimmt man auf beiden Seiten dieser Gleichung die conjugirten Formen, so erhält man
\[P'A'P = B'.\]
Daher ist auch
\[P'(rA-A')P = rB-B'.\]
Sind umgekehrt die Formenschaaren \(rA-A'\) und \(rB-B'\) äquivalent, so sind die Formen \(A\) und \(B\) congruent. Eine Form \(A\) mit cogredienten Variabeln ist stets und nur dann irreductibel, wenn die Determinante von \(rA-A'\) 1) identisch oder 2) nur für \(r = 1\) oder 3) nur für \(r = -1\) oder 4) nur für zwei reciproke Werthe, die nicht \(\pm 1\) sind, gleich Null ist, und in allen diesen Fällen ihre ersten Unterdeterminanten für keinen Werth von \(r\) sämmtlich verschwinden, oder wenn jene Determinante 5) nur für \(r = 1\) von der Ordnung \(4\varkappa\) Null ist, während der grösste gemeinsame Divisor ihrer ersten Unterdeterminanten gleich \((r-1)^{2\varkappa}\) ist, oder 6) nur für \(r = -1\) von der Ordnung \(4\varkappa+2\) Null ist, während der grösste gemeinsame Divisor ihrer ersten Unterdeterminanten gleich \((r+1)^{2\varkappa+1}\) ist, und wenn in diesen beiden Fällen ihre zweiten Unterdeterminanten für keinen Werth von \(r\) sämmtlich verschwinden (\emph{B. M.} 1874, S. 440). Dabei ist zu bemerken, dass die Anzahl der Variabeln in den Fällen 1) und 2) stets ungerade, in den Fällen 3) und 4) aber gerade ist. Damit hängt der für das Folgende wichtige Satz zusammen (\emph{B. M.} 1874, S. 441):

I. \emph{Die Elementartheiler der Determinante der Schaar \(uA+vA'\) von der Gestalt \((u+v)^{2\varkappa+1}\) oder \((u-v)^{2\varkappa}\) sind immer doppelt vorhanden.}

Es ist möglich, eine Schaar \(rA-A'\) mit conjugirten Grundformen zu bilden, deren Determinante vorgeschriebene Elementartheiler hat, vorausgesetzt, dass dieselben paarweise von gleichem Grade sind und für reciproke Werthe verschwinden, mit Ausnahme derjenigen, die für \(r = 1\) von einer ungeraden oder für \(r = -1\) von einer geraden Ordnung Null sind.

\NFolio{F12}{23}\Head{\SecMark{F12-s7}{§ 7. Aehnlichkeit}§. 7. Aehnlichkeit.}
Durch wiederholte Anwendung der Identitäten
\[P^{-1}(AB)P = (P^{-1}AP)(P^{-1}BP), \quad P^{-1}(aA+bB)P = aP^{-1}AP+bP^{-1}BP,\]
gelangt man zu dem Satze:

I. \emph{Um eine ganze Function mehrerer Formen durch contragrediente Substitutionen zu transformiren, kann man jede einzelne Form für sich transformiren und dann die ganze Function bilden.}

Sind \(A\) und \(B\) vertauschbare Formen, so ist
\[(P^{-1}AP)(P^{-1}BP) = P^{-1}(AB)P = P^{-1}(BA)P = (P^{-1}BP)(P^{-1}AP).\]

II. \emph{Wenn man zwei vertauschbare Formen durch die nämlichen contragredienten Substitutionen transformirt, so erhält man wieder zwei vertauschbare Formen.}

Ist \(g(A)\) eine ganze Function von \(A\), so ist nach Satz I.
\[P^{-1}g(A)P = g(P^{-1}AP).\]
Ist \(h(A)\) eine ganze Function von \(A\) mit nicht verschwindender Determinante, und \(f(A) = \frac{g(A)}{h(A)}\), so ist (\Go{de-F12-s2}{§. 2}, II.)
\[\begin{aligned} P^{-1}f(A)P &= (P^{-1}g(A)P)(P^{-1}(h(A))^{-1}P) = (P^{-1}g(A)P)(P^{-1}h(A)P)^{-1} \\ &= g(P^{-1}AP)(h(P^{-1}AP))^{-1} = f(P^{-1}AP), \end{aligned}\]
also
\[P^{-1}f(A)P = f(P^{-1}AP). \tag{1.}\]

Ist \(\psi(A) = 0\) eine Gleichung, der \(A\) genügt, und ist \(B = P^{-1}AP\) eine der Form \(A\) ähnliche Form, so ist
\[\psi(B) = P^{-1}\psi(A)P = 0.\]
Da auch umgekehrt aus \(\psi(B) = 0\) wieder \(\psi(A) = 0\) folgt, so ergiebt sich daraus, dass alle Formen derselben Klasse die nämlichen Gleichungen und speciell dieselbe Gleichung niedrigsten Grades befriedigen. Ist \(\psi(r)\) der Quotient der charakteristischen Determinante \(\varphi(r)\) der Form \(A\) durch den grössten gemeinsamen Divisor ihrer ersten Unterdeterminanten, so ist \(\psi(A) = 0\) die Gleichung niedrigsten Grades, der \(A\) genügt. Ist \(A\) eine elementare Form, so ist nach \Go{de-F12-s6}{§. 6}, \Go{de-F12-s2}{2}
\[\varphi(r) = |rE-A| = (r-a)^n,\]
und die ersten Unterdeterminanten von \(\varphi(r)\) verschwinden nicht alle für \NFolio{F12}{24}\(r = a\). Mithin ist \(\psi(r) = \varphi(r)\), und es ist
\[(A - aE)^n = 0\]
die Gleichung niedrigsten Grades, der \(A\) genügt.

III. \emph{Damit eine Form mit contragredienten Variabeln irreductibel sei, ist nothwendig und hinreichend, dass die linke Seite der Gleichung niedrigsten Grades, der sie genügt, die \(n^{te}\) Potenz einer linearen Function ist.}

Ist daher \(k > 1\), so verschwinden nach \Go{de-F12-s3}{§. 3}, VI. in der Determinante der Form \((A - aE)^k\) die ersten Unterdeterminanten, und daher ist diese Form keine elementare.

Ist \(n = 1\), so ist jede Form \(A\) und folglich auch jede rationale Function \(f(A)\) eine elementare Form. Sei nun \(n > 1\) und sei \(f(A)\) eine rationale Function der irreductibeln Form \(A\), also \(f(r)\) eine rationale Function von \(r\), deren Nenner für \(r = a\) nicht verschwindet (\Go{de-F12-s3}{§. 3}.). Dann ist (\Go{de-F12-s3}{§. 3}, II.) die charakteristische Function der Form \(f(A)\)
\[|rE - f(A)| = (r - f(a))^n.\]
Sei ferner
\[f(r) - f(a) = (r - a)^k g(r),\]
wo die rationale Function \(g(r)\) für \(r = a\) weder Null noch unendlich wird. Die Zahl \(k\) ist grösser als Eins oder gleich Eins, je nachdem \(f'(a)\) verschwindet, oder nicht. Dann ist
\[f(A) - f(a)E = (A - aE)^k g(A),\]
wo die Determinante von \(g(A)\) gleich \((g(a))^n\), also von Null verschieden ist. Daher ist (\Go{de-F12-s1}{§. 1}, V.) in der Determinante der Form \(f(A) - f(a)E\) der höchste Grad nicht verschwindender Unterdeterminanten ebenso gross, wie in der Determinante von \((A - aE)^k\). In der charakteristischen Function von \(f(A)\) verschwinden folglich für \(r = f(a)\) die ersten Unterdeterminanten alle oder nicht alle, je nachdem \(k > 1\) oder \(k = 1\) ist. Im ersten Falle ist also \(f(A)\) reductibel, im andern irreductibel.

IV. \emph{Damit eine rationale Function \(f(A)\) einer elementaren Form \(A\) irreductibel sei, ist nothwendig und hinreichend, dass entweder \(n = 1\) ist, oder wenn \(n > 1\) ist, \(f'(r)\) für die Wurzel der charakteristischen Gleichung von \(A\) nicht verschwindet.}

Ist jetzt \(A\) eine beliebige Form, so ist sie einer reducirten ähnlich, oder es kann eine Substitution \(P\) so bestimmt werden, dass
\[P^{-1}AP = \sum A_\varrho\] \NFolio{F12}{25}ist, wo \(A_1\), \(A_2\), \(\ldots\) elementare Formen sind, von denen nicht zwei ein Variabelnpaar gemeinsam haben. Ist \(f(A)\) eine rationale Function von \(A\), so ist folglich nach \Go{de-F12-s5}{§. 5}, \Go{de-q-F12-5-1}{(1.)}
\[P^{-1}f(A)P = f(P^{-1}AP) = f(\sum A_\varrho) = \sum f(A_\varrho).\]

Die Formen \(f(A_1)\), \(f(A_2)\), \(\ldots\) sind stets und nur dann elementar, wenn \(f'(r)\) für keinen Werth Null ist, für den ein mehrfacher Elementartheiler der charakteristischen Function \(\varphi(r)\) von \(A\) verschwindet. In diesem Falle ist also \(\sum f(A_\varrho)\) eine reducirte Form von \(f(A)\). Aus der Beziehung zwischen den elementaren Formen, in welche die reducirte einer gegebenen Form zerlegbar ist, und den Elementartheilern, in welche die charakteristische Function derselben zerfällt, ergiebt sich daher der Satz:

V. \emph{Sind \((r - a)^\alpha\), \((r - b)^\beta\), \(\ldots\) die Elementartheiler der charakteristischen Function von \(A\), ist \(f(A)\) eine rationale Function von \(A\), und ist \(f'(r)\) für keinen Werth Null, für welchen ein mehrfacher Elementartheiler verschwindet, so sind \((r - f(a))^\alpha\), \((r - f(b))^\beta\), \(\ldots\) die Elementartheiler der charakteristischen Function von \(f(A)\).}

Ist speciell die Determinante von \(A\) nicht Null, so sind \((r - a^k)^\alpha\), \((r - b^k)^\beta\), \(\ldots\) die Elementartheiler der charakteristischen Function von \(A^k\), und
\[\left(r - \frac{1}{a}\right)^\alpha, \quad \left(r - \frac{1}{b}\right)^\beta, \quad \ldots\]
die Elementartheiler derjenigen von \(A^{-1}\). Das letztere folgt auch daraus, dass wegen der Gleichung
\[rE - A = -A(E - rA^{-1})\]
die Formenschaaren \(rE - A\) und \(E - rA^{-1}\) äquivalent sind.

Sei \(a\) eine Wurzel der charakteristischen Gleichung \(\varphi(r) = 0\) der Form \(A\), sei in der Determinante von \(aE - A\) der höchste Grad nicht verschwindender Unterdeterminanten gleich \(n - k\), und sei \(l_\varkappa (\varkappa = 0,\penalty300  1,\penalty300  \ldots k - 1)\) der Exponent der höchsten Potenz von \(r - a\), die in allen Unterdeterminanten \((n - \varkappa)^{\text{ten}}\) Grades von \(\varphi(r)\) enthalten ist. Dann ist (\emph{Weierstrass, B. M.} 1868, S. 311 und 330)
\[l > l_1 > l_2 > \cdots > l_{k-1} > 0,\]
und es sind
\[(r - a)^{l - l_1}(r - a)^{l_1 - l_2} \ldots (r - a)^{l_{k-1}}\]
diejenigen Elementartheiler von \(\varphi(r)\), die für \(r = a\) verschwinden. Ferner ist
\[l - l_1 \geq l_1 - l_2 \geq \cdots \geq l_{k-1}.\] \NFolio{F12}{26}Sind daher \((r - a)^\alpha\), \((r - a)^{\alpha_1}\), \(\ldots\) die Elementartheiler von \(\varphi(r)\), die für \(r = a\) verschwinden, in irgend einer Reihenfolge, und ist \(\alpha\) die grösste der Zahlen \(\alpha\), \(\alpha_1\), \(\ldots\), so ist \(\alpha = l - l_1\). Sei \(b\) eine von \(a\) verschiedene Wurzel der Gleichung \(\varphi(r) = 0\), und \((r - b)^\beta\) der Elementartheiler höchsten Grades, der für \(r = b\) verschwindet u. s. w. Dann ist \(\psi(r) = (r - a)^\alpha (r - b)^\beta \ldots\) der Quotient der Determinante \(\varphi(r)\) durch den grössten gemeinsamen Divisor ihrer ersten Unterdeterminanten, und folglich ist \(\psi(A) = 0\) die Gleichung niedrigsten Grades, der \(A\) genügt.

VI. \emph{Bestimmt man für jede der verschiedenen Wurzeln der charakteristischen Gleichung einer Form \(A\) den Elementartheiler höchsten Grades, der für dieselbe verschwindet, und bezeichnet man das Product dieser Elementartheiler mit \(\psi(r)\), so ist \(\psi(A) = 0\) die Gleichung niedrigsten Grades, der \(A\) genügt.}

Beiläufig folgt daraus:

VII. \emph{Ist \(f(A) = 0\) eine Gleichung, der \(A\) genügt, und \(f(r) = 0\) eine Gleichung ohne mehrfache Wurzeln, so hat die charakteristische Function von \(A\) lauter einfache Elementartheiler.}

Denn da \(f(r)\) durch \(\psi(r)\) theilbar ist, so kann auch die Gleichung \(\psi(r) = 0\) keine mehrfachen Wurzeln haben. Die Zahlen \(\alpha\), \(\beta\), \(\ldots\) sind also alle gleich Eins, und daher sind die Exponenten aller Elementartheiler von \(\varphi(r)\) gleich Eins. Sei z. B. \(R\) eine orthogonale Form (\Go{de-F12-s12}{§. 12}.), also \(RR' = E\). Ist \(R\) zugleich symmetrisch, so ist \(R' = R\) und daher \(R^2 = E\). Daher sind die Elementartheiler von \(R\) alle einfach und verschwinden für \(r = \pm 1\). Ist dagegen \(R\) zugleich alternirend, so ist \(R' = -E\)\Sic{f122} und daher \(R^2 = -E\). Daher sind die Elementartheiler von \(R\) alle einfach und verschwinden für \(r = \pm i\). Da
\[|rE - R| = |rE - R'| = |rE + R| = (-1)^n |-rE - R|\]
ist, so verschwinden ebenso viele Elementartheiler für \(r = i\), wie für \(r = -i\).

VIII. \emph{Ist eine Form zugleich orthogonal und symmetrisch, so sind die Elementartheiler ihrer charakteristischen Function alle einfach, und verschwinden für die Werthe \(1\) und \(-1\).}

IX. \emph{Ist eine Form zugleich orthogonal und alternirend, so sind die Elementartheiler ihrer charakteristischen Function alle einfach, und verschwinden zur Hälfte für den Werth \(i\), zur Hälfte für \(-i\).}

Sei \(\psi(A) = 0\) die Gleichung niedrigsten Grades, der eine Form \(A\) genügt, und \(f(A)\) eine rationale Function von \(A\). Nach den Sätzen V. und VI. ist dann die Gleichung niedrigsten Grades, der \(f(A)\) genügt, stets und \NFolio{F12}{27}nur dann von\Sic{f123} einem niedrigeren Grade als \(\psi(A)\), wenn für einen Werth, für den ein mehrfacher Elementartheiler von \(\varphi(r)\) verschwindet, d. h. für eine mehrfache Wurzel der Gleichung \(\psi(r) = 0\), die Ableitung \(f'(r)\) von Null verschieden ist, und wenn \(f(r)\) nicht für zwei verschiedene Wurzeln der Gleichung \(\varphi(r) = 0\) (oder \(\psi(r) = 0\)) gleiche Werthe hat. Damit ist der bereits in \Go{de-F12-s3}{§. 3}. ausgesprochene Satz V. bewiesen.

Die Bedingungen, unter denen zwei Formen \(A\) und \(B\) ähnlich sind, unter denen also die Gleichung \(P^{-1}AP = B\) möglich ist, sind in \Go{de-F12-s6}{§. 6}, \Go{de-F12-s2}{2}. auseinandergesetzt worden. Ich knüpfe daran noch einige Bemerkungen über die Möglichkeit der Gleichung \(AP = PB\), falls die Determinante von \(P\) verschwindet. Damit zwei bilineare Formen durch zwei Substitutionen in einander transformirt werden können, die weiter keiner Beschränkung unterliegen, als dass ihre Determinanten nicht verschwinden, ist bekanntlich nothwendig und hinreichend, dass in den Determinanten der beiden Formen der höchste Grad nicht verschwindender Unterdeterminanten derselbe ist. Ist also \(m\) dieser Grad in der Determinante von \(P\), und setzt man
\[E_1 = \sum x_\mu y_\mu, \quad E_2 = \sum x_\nu y_\nu \qquad (\mu = 1, \ldots m; \; \nu = m + 1, \ldots n),\]
so können die Substitutionen \(U\), \(V\) von nicht verschwindender Determinante so bestimmt werden, dass
\[UPV = E_1\]
ist. Nun folgt aber aus \(AP = PB\) die Gleichung
\[(UAU^{-1})(UPV) = (UPV)(V^{-1}BV),\]
oder wenn man
\[UAU^{-1} = A_0, \quad V^{-1}BV = B_0\]
setzt,
\[A_0 E_1 = E_1 B_0.\]
Da \(E_1 E_2 = E_2 E_1 = 0\) und \(E_1^2 = E_1\) ist, so ergiebt sich daraus
\[E_1 A_0 E_1 = E_1 B_0 E_1, \quad E_2 A_0 E_1 = 0, \quad E_1 B_0 E_2 = 0,\]
oder wenn man
\[E_\varrho A_0 E_\sigma = A_{\varrho\sigma}, \quad E_\varrho B_0 E_\sigma = B_{\varrho\sigma}\]
setzt,
\[A_{11} = B_{11}, \quad A_{21} = 0, \quad B_{12} = 0.\]

Offenbar bedeutet \(A_{11}\) den Theil von \(A_0\), welcher nur die Variabeln \(x_\mu\), \(y_\mu\) \((\mu = 1, \ldots m)\) enthält, \(A_{12}\) den, welcher nur \(x_\mu\), \(y_\nu\) \((\nu = m + 1, \ldots n)\) \NFolio{F12}{28}enthält u. s. w. Nun zerfällt eine Determinante, in der alle Elemente verschwinden, welche \(m\) Colonnen mit \(n-m\) Zeilen gemeinsam haben, in das Product einer Determinante \(m^{\text{ten}}\) und einer \((n-m)^{\text{ten}}\) Grades. Da \(A_{21}=0\) ist, so ist folglich
\[|rE-A_0| = |rE_1-A_{11}||rE_2-A_{22}|,\]
also weil \(A\) und \(A_0\) ähnlich sind, auch
\[\begin{aligned} |rE-A| &= |rE_1-A_{11}||rE_2-A_{22}|, \\ |rE-B| &= |rE_1-B_{11}||rE_2-B_{22}|. \end{aligned}\]
Da \(A_{11}=B_{11}\) ist, so haben folglich die charakteristischen Functionen der Formen \(A\) und \(B\) einen gemeinsamen Theiler \(m^{\text{ten}}\) Grades.

X. \emph{Ist \(AP=PB\), so kann in der Determinante von \(P\) der höchste Grad nicht verschwindender Unterdeterminanten nicht grösser sein, als der Grad des grössten gemeinsamen Theilers der charakteristischen Functionen von \(A\) und \(B\).}

XI. \emph{Sind die charakteristischen Functionen von \(A\) und \(B\) theilerfremd, und ist \(AP=PB\), so ist \(P\) gleich Null.}

Auf die Bestimmung der Substitutionen, welche eine Form mit contragredienten Variabeln in sich selbst transformiren, oder was auf dasselbe hinauskommt, auf die Ermittelung der Formen, welche mit einer gegebenen vertauschbar sind, gehe ich hier nicht näher ein. Von den Ergebnissen, die ich darüber erhalten habe, führe ich nur die folgenden an:

XII. \emph{Sind die Formen \(A\) und \(B\) vertauschbar, so können die Wurzeln ihrer charakteristischen Gleichungen einander so zugeordnet werden, dass jede Wurzel der charakteristischen Gleichung von \(AB\) das Product von zwei entsprechenden Wurzeln jener Gleichungen ist.}

XIII. \emph{Wenn die ersten Unterdeterminanten der charakteristischen Determinante einer Form keinen Theiler gemeinsam haben, so sind die ganzen Functionen der Form die einzigen Formen, mit denen sie vertauschbar ist.}

XIV. \emph{Ist \(\psi(A)=0\) die Gleichung niedrigsten Grades, der \(A\) genügt, sind die Wurzeln \(r_1, \ldots r_p\) der Gleichung \(\psi(r)=0\) alle von einander verschieden, ist \(\frac{\psi(r)}{r-r_\lambda}=\psi_\lambda(r)\), und sind \(C_\lambda\) \((\lambda=1, \ldots p)\) willkürliche Formen, so stellt der Ausdruck}
\[\sum\psi_\lambda(A)C_\lambda\psi_\lambda(A)\]
\emph{alle Formen dar, welche mit \(A\) vertauschbar sind.}

\NFolio{F12}{29}XV. \emph{Ist in der charakteristischen Determinante einer Form der grösste gemeinsame Theiler der Unterdeterminanten \((n-\varkappa)^{\text{ten}}\) Grades vom Grade \(n_\varkappa\), so ist}
\[n+2(n_1+n_2+\cdots)\]
\emph{die Anzahl der linear unabhängigen Formen, die mit der Form vertauschbar sind.}

Für die Form \(E\) ist z. B. \(n_\varkappa=n-\varkappa\), und daher ist die obige Anzahl gleich
\[n+2((n-1)+(n-2)+\cdots+1) = n^2.\]

\Head{\SecMark{F12-s8}{§ 8. Transformation der bilinearen Formen in sich selbst}§. 8. Transformation der bilinearen Formen in sich selbst.}
Sei \(A\) eine beliebige Form, und seien \(P\), \(Q\) zwei Substitutionen, welche \(A\) in sich selbst transformiren, d. h. zwei Formen von nicht verschwindender Determinante, die der Gleichung\FA{q-F12-8-1}
\[PAQ = A \tag{1.}\]
genügen. Transformiren auch \(P_1\) und \(Q_1\) die Form \(A\) in sich selbst, so ist
\[(P_1P)A(QQ_1)=P_1(PAQ)Q_1=P_1AQ_1=A,\]
und mithin sind auch \(P_1P\), \(QQ_1\) zwei Substitutionen derselben Art. Daher transformiren auch \(P^\nu\), \(Q^\nu\) die Form \(A\) in sich selbst, auch wenn \(\nu\) eine negative Zahl ist, da
\[P^{-1}AQ^{-1}=P^{-1}(PAQ)Q^{-1}=A\]
ist. Aus der Gleichung \(P^\nu AQ^\nu=A\) folgt
\[P^\nu A=AQ^{-\nu},\quad (\sum a_\nu P^\nu)A=A(\sum a_\nu Q^{-\nu}),\]
also, wenn \(g(r)\) eine ganze Function von \(r\) ist,
\[g(P)A = Ag(Q^{-1}).\]
Ist \(h(r)\) eine andere ganze Function, so ist ebenso
\[h(P)A = Ah(Q^{-1}).\]
Aus diesen beiden Gleichungen folgt
\[\begin{aligned} h(P)g(P)A &= h(P)Ag(Q^{-1}), \\ g(P)h(P)A &= g(P)Ah(Q^{-1}), \end{aligned}\]
also, weil \(g(P)\) mit \(h(P)\) vertauschbar ist,
\[g(P)Ah(Q^{-1}) = h(P)Ag(Q^{-1}),\]
und daher, wenn die Determinanten von \(h(P)\) und \(h(Q^{-1})\) von Null verschieden sind,
\[(h(P))^{-1}g(P)A = Ag(Q^{-1})(h(Q^{-1}))^{-1},\] \NFolio{F12}{30}oder wenn man \(\frac{g(r)}{h(r)}=f(r)\) setzt,
\[f(P)A=Af(Q^{-1}),\quad f(P)A(f(Q^{-1}))^{-1}=A.\]

Sind also die Determinanten von \(f(P)\) und \(f(Q^{-1})\) von Null verschieden, so folgt aus dieser Gleichung der Satz:

I. \emph{Wenn die Form \(A\) durch die Substitutionen \(P\), \(Q\) in sich selbst übergeht, so wird sie auch durch die Substitutionen \(f(P)\), \((f(Q^{-1}))^{-1}\) in sich selbst transformirt.}

Ist also \(g(P^{-1})\) irgend eine rationale Function von \(P\), so ist
\[f(P)A=Af(Q^{-1}),\quad Ag(Q)=g(P^{-1})A\]
und daher
\[f(P)Ag(Q)=Af(Q^{-1})g(Q)=f(P)g(P^{-1})A. \tag{2.}\]
(Vgl. \emph{Rosanes}, dieses Journal Bd. 80, S. 70.)

Da \(f(P)\) mit \(P\) vertauschbar ist, so folgt aus \Go{de-q-F12-8-1}{(1.)}
\[P(f(P)Ag(Q))Q=f(P)(PAQ)g(Q)=f(P)Ag(Q).\]

II. \emph{Ist \(A\) eine Form, welche durch die Substitutionen \(P\), \(Q\) in sich selbst transformirt wird, so ist auch \(f(P)Ag(Q)\) eine solche Form.}

Sind \(U\) und \(V\) zwei Formen von nicht verschwindender Determinante, so folgt aus \Go{de-q-F12-8-1}{(1.)}
\[(UPU^{-1})(UAV)(V^{-1}QV) = (UAV),\]
oder wenn man
\[UAV=A_1,\quad UPU^{-1}=P_1,\quad V^{-1}QV=Q_1\]
setzt,
\[P_1A_1Q_1 = A_1.\]

III. \emph{Wenn eine Form durch zwei Substitutionen in sich selbst übergeht, so wird jede äquivalente Form durch zwei ähnliche Substitutionen in sich selbst transformirt.}

Ich gehe nun dazu über, die gegenseitigen Beziehungen zweier Substitutionen zu ermitteln, welche geeignet sind eine Form \(A\) in sich selbst zu transformiren, und nehme dabei zunächst an, dass die Determinante von \(A\) nicht Null ist. Dann folgt aus \Go{de-q-F12-8-1}{(1.)}
\[P = AQ^{-1}A^{-1}.\]

\NFolio{F12}{31}IV. \emph{Damit zwei Substitutionen geeignet seien, eine Form von nicht verschwindender Determinante in sich selbst zu transformiren, ist nothwendig und hinreichend, dass die eine der reciproken der anderen ähnlich ist.}

Ferner folgt aus \Go{de-q-F12-8-1}{(1.)}
\[(rE-P)AQ=rAQ-PAQ=rAQ-A=A(rQ-E).\]
Die Formenschaaren \(rE-P\) und \(rQ-E\) sind also äquivalent. Sind umgekehrt diese Schaaren äquivalent, so lassen sich zwei Formen \(A\) und \(B\) von nicht verschwindender Determinante so bestimmen, dass
\[A(rQ-E)B = rE-P\]
oder
\[AB=P,\quad AQB=E\]
ist. Daraus folgt
\[(PAQ)B=P(AQB)=P=(A)B,\]
also weil die Determinante von \(B\) nicht Null ist,
\[PAQ = A.\]

V. \emph{Damit die Substitutionen \(P\), \(Q\) geeignet seien, eine Form von nicht verschwindender Determinante in sich selbst zu transformiren, ist nothwendig und hinreichend, dass die Formenschaaren \(rE-P\) und \(rQ-E\) äquivalent sind.}

Ist also die charakteristische Function von \(P\), in Elementartheiler zerlegt, gleich
\[|rE-P| = (r-a)^\alpha(r-b)^\beta\ldots,\]
so ist
\[|rQ-E| = |Q|(r-a)^\alpha(r-b)^\beta\ldots,\]
oder wenn man \(r\) durch \(\frac{1}{r}\) ersetzt und mit \((-r)^n\) multiplicirt,
\[|rE-Q| = \left(r-\frac{1}{a}\right)^\alpha\left(r-\frac{1}{b}\right)^\beta\cdots.\]

VI. \emph{Damit zwei Substitutionen geeignet seien, eine Form von nicht verschwindender Determinante in sich selbst zu transformiren, ist nothwendig und hinreichend, dass die Elementartheiler ihrer charakteristischen Functionen einander so zugeordnet werden können, dass die entsprechenden von gleichem Grade sind und für reciproke Werthe verschwinden.}

Ich betrachte nun Substitutionen \(P\), \(Q\), welche eine Form \(A\) in sich selbst transformiren, in deren Determinante der höchste Grad nicht verschwindender \NFolio{F12}{32}Unterdeterminanten gleich \(m\) ist. Setzt man
\[E_1 = \sum x_\mu y_\mu, \quad E_2 = \sum x_\nu y_\nu, \qquad (\mu = 1, \ldots m; \; \nu = m+1, \ldots n)\]
so ist
\[E_1 + E_2 = E, \quad E_\varrho^2 = E_\varrho, \quad E_1 E_2 = E_2 E_1 = 0.\]

Da \(A\) und \(E_1\) äquivalent sind, so giebt es nach Satz III. zwei den Substitutionen \(P\), \(Q\) ähnliche Substitutionen \(P_0\), \(Q_0\), welche \(E_1\) in sich selbst transformiren. Aus der Gleichung
\[P_0 E_1 Q_0 = E_1\]
und den eben erwähnten Relationen folgt aber
\[(E_1 P_0 E_1)(E_1 Q_0 E_1) = E_1, \quad (E_\varrho P_0 E_1)(E_1 Q_0 E_\sigma) = 0,\]
falls \(\varrho\) und \(\sigma\) nicht beide gleich Eins sind. Setzt man (Vgl. \Go{de-F12-s7}{§. 7}, X.)
\[E_\varrho P_0 E_\sigma = P_{\varrho\sigma}, \quad E_\varrho Q_0 E_\sigma = Q_{\varrho\sigma},\]
so ist also
\[P_{11} Q_{11} = E_1, \quad P_{\varrho 1} Q_{1\sigma} = 0.\]

Da folglich das Product aus den Determinanten der Formen \(P_{11}\) und \(Q_{11}\) der Variabeln \(x_\mu\), \(y_\mu\) \((\mu = 1, \ldots m)\) gleich Eins ist, so verschwindet keine dieser beiden Determinanten. Daher folgt aus der Gleichung \(P_{11} Q_{12} = 0\), dass \(Q_{12} = 0\) ist, und aus \(P_{21} Q_{11} = 0\), dass \(P_{21} = 0\) ist.\Fn{Denn die Gleichung \(P_{11} Q_{12} = 0\) repräsentirt das Gleichungssystem
\[p_{\mu 1} q_{1\nu} + \cdots + p_{\mu m} q_{m\nu} = 0.\]
Setzt man \(\mu = 1, \ldots m\), so folgt aus diesen \(m\) Gleichungen von nicht verschwindender Determinante, dass
\[q_{1\nu}, \ldots q_{m\nu}\]
verschwinden (Vgl. \Go{de-F12-s2}{§. 2}, I.).} Mithin ist
\[\begin{aligned} |rE - P| &= |rE - P_0| = |rE_1 - P_{11}| \cdot |rE_2 - P_{22}|, \\ |rE - Q| &= |rE - Q_0| = |rE_1 - Q_{11}| \cdot |rE_2 - Q_{22}|. \end{aligned}\]
Da \(P_{11}\) und \(Q_{11}\) reciproke Formen der Variabeln \(x_\mu\), \(y_\mu\) sind, so folgt daraus (\Go{de-F12-s3}{§. 3}, III.):

VII. \emph{Damit zwei Substitutionen geeignet seien, eine Form in sich selbst zu transformiren, in deren Determinante der höchste Grad nicht verschwindender Unterdeterminanten gleich \(m\) ist, müssen ihre charakteristischen Gleichungen \(m\) reciproke Wurzeln haben.}

VIII. \emph{Wird eine Form durch zwei Substitutionen in sich selbst transformirt, so kann in ihrer Determinante der höchste Grad nicht verschwindender Unterdeterminanten nicht grösser sein, als die Anzahl der reciproken Wurzeln, welche die charakteristischen Gleichungen der beiden Substitutionen haben.}

\NFolio{F12}{33}IX. \emph{Wird eine Form durch zwei Substitutionen in sich selbst transformirt, deren charakteristische Gleichungen keine reciproken Wurzeln haben, so muss sie identisch verschwinden.}

Diese Sätze gelten auch für den Fall, dass in der Form \(A\) die Anzahl der Variabeln \(x_\alpha\) derjenigen der Variabeln \(y_\beta\) nicht gleich ist, und setzen überhaupt keinerlei Entsprechen zwischen den mit demselben Index bezeichneten Variabeln \(x_\alpha\), \(y_\alpha\) voraus.

\Head{\SecMark{F12-s9}{§ 9. Transformation der bilinearen Formen mit cogredienten Variabeln in sich selbst}§. 9. Transformation der bilinearen Formen mit cogredienten Variabeln in sich selbst.}
Sei \(A\) eine Form mit cogredienten Variabeln, \(P\) eine Substitution von nicht verschwindender Determinante, welche sie in sich selbst transformirt, also\FA{q-F12-9-1}
\[P'AP = A. \tag{1.}\]
Nimmt man auf beiden Seiten die conjugirten Formen, so erhält man\FA{q-F12-9-2}
\[P'A'P = A'. \tag{2.}\]
Aus den in \Go{de-F12-s8}{§. 8} entwickelten Sätzen ergiebt sich für diesen Fall: Ist \(A\) eine Form, welche durch die Substitution \(P\) in sich selbst transformirt wird, so ist auch
\[f(P')Ag(P) + f_1(P')A'g_1(P)\]
eine solche Form, wo \(f(r)\), \(g(r)\), \(\ldots\) rationale Functionen sind. Wenn mehrere Substitutionen eine Form in sich selbst transformiren, so muss auch jede aus ihnen zusammengesetzte Substitution die Form in sich selbst transformiren. Da z. B. \((-E)A(-E) = A\) ist, so muss, wenn \(P\) der Gleichung \Go{de-q-F12-9-1}{(1.)} genügt, auch \(-P\) dieselbe befriedigen.

Ist ferner \(g(r)\) eine rationale Function, so ist (\Go{de-F12-s8}{§. 8}, I.)
\[g(P')A(g(P^{-1}))^{-1} = A.\]
Ist nun
\[g(r) = r^k \frac{f(r)}{f(r^{-1})},\]
so ist
\[(g(P^{-1}))^{-1} = g(P).\]
Da \(g(P')\) die conjugirte Form von \(g(P)\) ist, so folgt daraus:

I. \emph{Ist \(P\) eine Substitution, welche die Form \(A\) in sich selbst transformirt, so ist auch}
\[P^k \frac{f(P)}{f(P^{-1})}\]
\emph{eine solche Substitution.}

\NFolio{F12}{34}Ist \(G\) eine Form von nicht verschwindender Determinante, so folgt aus \Go{de-q-F12-9-1}{(1.)} die Gleichung
\[(G'P'G'^{-1})(G'AG)(G^{-1}PG) = G'AG.\]
Setzt man
\[\begin{aligned} G'AG &= A_0, \\ G^{-1}PG &= P_0, \end{aligned}\]
so ist (\Go{de-F12-s1}{§. 1}, IV.)
\[G'P'G'^{-1} = P'_0,\]
und daher
\[P'_0 A_0 P_0 = A_0.\]

II. \emph{Wenn eine Substitution eine Form in sich selbst transformirt, so transformirt jede ähnliche Substitution eine congruente Form in sich selbst.}

Ist die Determinante von \(A\) nicht Null, so verschwindet auch die von \(A_0\) nicht. Ist \(A\) symmetrisch oder alternirend, so ist es auch \(A_0\).

Ist die Determinante von \(A\) nicht Null, so folgt aus der Gleichung \Go{de-q-F12-9-1}{(1.)}
\[P' = AP^{-1}A^{-1}, \quad (rE - P')AP = A(rP - E).\]
Die Form \(P'\) ist also der Form \(P^{-1}\) ähnlich, oder die Formenschaaren \(rE - P'\) und \(rP - E\) sind äquivalent. Nun sind aber (\Go{de-F12-s6}{§. 6}) \(P'\) und \(P\) ähnlich, weil die Elementartheiler ihrer charakteristischen Functionen übereinstimmen. Daraus ergiebt sich (Vgl. \Go{de-F12-s8}{§. 8}, Satz IV., V., VI.):

III. \emph{Damit eine Substitution \(P\) geeignet sei, eine Form von nicht verschwindender Determinante in sich selbst zu transformiren, ist nothwendig und hinreichend,}

\emph{dass sie der reciproken Substitution ähnlich ist,}
\emph{oder}

\emph{dass die Formenschaaren \(rE - P\) und \(rP - E\) äquivalent sind,}
\emph{oder}

\emph{dass die Elementartheiler ihrer charakteristischen Function paarweise von gleichem Grade sind und für reciproke Werthe verschwinden, mit Ausnahme derer, welche für den Werth \(1\) oder \(-1\) Null sind,}
\emph{oder}

\emph{dass ihre charakteristische Determinante und die grössten gemeinsamen Divisoren der Unterdeterminanten gleichen Grades derselben reciproke Functionen sind.}

\NFolio{F12}{35}Ist die Determinante von \(A\) nicht Null, so folgt aus \Go{de-q-F12-9-1}{(1.)}, dass das Quadrat der Determinante von \(P\) gleich Eins ist. Je nachdem diese Determinante, die ich mit \(\varepsilon\) bezeichne, den Werth \(+1\) oder \(-1\) hat, heisst die Transformation eine \emph{eigentliche} oder eine \emph{uneigentliche}. Das Product aller \(n\) Wurzeln der Gleichung \(|rE - P| = 0\) ist gleich \(\varepsilon\). Jeder von \(\pm 1\) verschiedenen Wurzel \(a\) entspricht eine Wurzel \(\frac{1}{a}\) und das Product von zwei solchen reciproken Wurzeln ist gleich \(+1\). Sind also \(p\) Wurzeln dieser Gleichung gleich \(+1\) und \(q\) gleich \(-1\), so ist das Product aller Wurzeln\FA{q-F12-9-3}
\[(-1)^q = \varepsilon, \tag{3.}\]
und weil \(n - p - q\) gleich der Anzahl\Sic{f124} der Paare reciproker Wurzeln, also gerade ist, so ist auch\FA{q-F12-9-4}
\[(-1)^{n-p} = \varepsilon. \tag{4.}\]
Ist \(\varepsilon = -1\), so ist daher \(q\) ungerade, also wenigstens Eins. Ist \(\varepsilon = -1\) und \(n\) gerade, so ist \(p\) ungerade.

IV. \emph{Ist \(P\) eine Substitution, welche eine Form von nicht verschwindender Determinante uneigentlich in sich selbst transformirt, so ist die Determinante von \(E + P\), und falls \(n\) gerade ist, auch die von \(E - P\) gleich Null.}

Ist \(n\) ungerade, so ist, falls \(\varepsilon = 1\) ist, \(p\) ungerade, und falls \(\varepsilon = -1\) ist, \(q\) ungerade. Daher ist \(\varepsilon\) eine Wurzel der charakteristischen Gleichung von \(P\), oder die Determinante von \(E - \varepsilon P\) ist gleich Null.

Aus \Go{de-F12-s8}{§. 8}, Satz VII. ergiebt sich ferner (Vgl. \emph{Rosanes}, dieses Journal Bd. 80, S. 64):

V. \emph{Damit eine Substitution geeignet sei, eine Form in sich selbst zu transformiren, in deren Determinante der höchste Grad nicht verschwindender Unterdeterminanten gleich \(m\) ist, muss ihre charakteristische Function durch eine reciproke Function \(m\)\textsuperscript{ten} Grades theilbar sein.}

Daran knüpfe ich noch die folgende Bemerkung, von der ich später Gebrauch machen werde. Sei \(A\) irgend eine Form, und \(P\) eine Substitution, welche sie in sich selbst transformirt, und welche in die beiden Theile \(P_1\) und \(P_2\) zerlegbar ist, deren erster nur die Variabeln \(x_\mu\), \(y_\mu\) \((\mu = 1, \ldots m)\) und deren anderer nur \(x_\nu\), \(y_\nu\) \((\nu = m+1, \ldots n)\) enthält. Setzt man
\[E_1 = \sum x_\mu y_\mu, \quad E_2 = \sum x_\nu y_\nu,\]
so ist dann
\[P_\varrho = E_\varrho P = P E_\varrho = E_\varrho P E_\varrho = E_\varrho P_\varrho = P_\varrho E_\varrho.\] \NFolio{F12}{36}Aus der Gleichung \Go{de-q-F12-9-1}{(1.)} folgt daher
\[E_\varrho A E_\sigma = E_\varrho(P' A P) E_\sigma = (E_\varrho P') A (P E_\sigma) = (P'_\varrho E_\varrho) A (E_\sigma P_\sigma),\]
oder wenn man \(E_\varrho A E_\sigma = A_{\varrho\sigma}\) setzt,
\[P'_\varrho A_{\varrho\sigma} P_\sigma = A_{\varrho\sigma}.\]
Ich mache nun die weitere Annahme, dass keine Wurzel der charakteristischen Gleichung von \(P_1\) einer Wurzel derjenigen von \(P_2\) reciprok ist. Da \(P_1\) und \(P'_1\), \(P_2\) und \(P'_2\) die nämliche charakteristische Function haben, so folgt aus \(P'_1 A_{12} P_2 = 0\)\Sic{f125} nach \Go{de-F12-s8}{§. 8}, Satz IX., dass \(A_{12} = 0\) ist, und aus \(P'_2 A_{21} P_1 = 0\)\Sic{f126}, dass \(A_{21} = 0\) ist. Mithin ist die Form \(A\) in \(A_{11} + A_{22}\) zerlegbar.

VI. \emph{Wird eine Form durch eine zerlegbare Substitution in sich selbst transformirt, und haben die charakteristischen Functionen der beiden Theile dieser Substitution keine reciproken Wurzeln, so ist die Form in der nämlichen Weise zerlegbar, wie die Substitution.}

Wenn die Determinante von \(A\) nicht verschwindet, und man auf beiden Seiten der Gleichung \Go{de-q-F12-9-1}{(1.)} die reciproken Formen nimmt, so erhält man \(P^{-1} A^{-1} P'^{-1} = A^{-1}\), also nach Gleichung \Go{de-q-F12-9-2}{(2.)} \((P^{-1} A^{-1} P'^{-1})(P' A' P) = A^{-1} A'\), oder wenn man
\[U = A^{-1} A' \tag{5.}\]
setzt,\Fn{Eine Substitution von der Gestalt \(\pm A^{-1} A'\) nennt Herr \emph{Rosanes} (dieses Journal Bd. 80, S. 61) \emph{antisymmetrisch.} Da \(-U\) aus \(U\) und \(-E\) zusammengesetzt ist, so ist diese Substitution im folgenden nicht besonders betrachtet worden.}
\[P^{-1} U P = U, \quad U P = P U.\]

VII. \emph{Damit eine Substitution geeignet sei, eine Form \(A\) von nicht verschwindender Determinante in sich selbst zu transformiren, muss sie mit \(A^{-1} A'\) vertauschbar sein.}

\(U\) selbst ist eine Substitution, welche \(A\) in sich selbst transformirt.\Fn{Allgemeiner sind, wenn die Determinanten der Formen \(A\) und \(B\) nicht verschwinden, \[P = A B^{-1}, \qquad Q = A^{-1} B,\] zwei Substitutionen, welche die Formenschaar \(A - rB\) in sich selbst transformiren.} Denn es ist
\[\begin{gathered} U = A^{-1} A', \qquad U' = A A'^{-1}, \\ U' A U = A(A'^{-1}(A A^{-1}) A') = A. \end{gathered}\]

VIII. \emph{Eine Form \(A\) von nicht verschwindender Determinante wird durch die Substitution \(A^{-1} A'\) eigentlich in sich selbst transformirt.}

\NFolio{F12}{37}\Head{\SecMark{F12-s10}{§ 10. Transformation der symmetrischen und der alternirenden Formen in sich selbst}§. 10. Transformation der symmetrischen und der alternirenden Formen in sich selbst.}
Sei \(A\) eine Form von nicht verschwindender Determinante, und sei
\[\begin{gathered} A + A' = 2S, \quad A - A' = 2T, \\ S + T = A, \qquad S - T = A'. \end{gathered}\]
Setzt man ferner\FA{q-F12-10-1}
\[U = A^{-1} A' = (S + T)^{-1}(S - T), \tag{1.}\]
so ist
\[A(E + U) = 2S, \quad A(E - U) = 2T,\]
oder\FA{q-F12-10-2}
\[(S + T)(E + U) = 2S, \quad (S + T)(E - U) = 2T. \tag{2.}\]
Nach \Go{de-F12-s9}{§. 9}, Satz VIII. ist nun
\[U' A U = A, \quad U' A' U = A'.\]
Daraus ergiebt sich durch Addition und Subtraction:
\[U' S U = S, \quad U' T U = T. \tag{3.}\]

I. \emph{Ist \(S\) eine gegebene symmetrische Form und \(T\) eine beliebige alternirende Form, für welche die Determinante von \(S + T\) nicht Null ist, so ist}
\[U = (S + T)^{-1}(S - T)\]
\emph{eine Substitution, welche die Form \(S\) eigentlich in sich selbst transformirt, und wenn die Determinante von \(S\) nicht verschwindet, so ist auch die von \(E + U\) nicht Null.}

II. \emph{Ist \(T\) eine gegebene alternirende Form und \(S\) eine beliebige symmetrische Form, für welche die Determinante von \(S + T\) nicht Null ist, so ist}
\[U = (S + T)^{-1}(S - T)\]
\emph{eine Substitution, welche die Form \(T\) eigentlich in sich selbst transformirt, und wenn die Determinante von \(T\) nicht verschwindet, so ist auch die von \(E - U\) nicht Null.}

Diese beiden Sätze lassen sich umkehren.\Fn{Die Sätze I. und III. sind von Herrn \emph{Hermite} entdeckt, dieses Journal, Bd. 47, S. 309. Vgl. auch \emph{Cayley,} dieses Journal, Bd. 50, S. 288 und \emph{Rosanes,} dieses Journal, Bd. 80, S. 66. Betreffs des Satzes II. vgl. \emph{Kronecker,} dieses Journal, Bd. 68, S. 282.}

III. \emph{Jede Substitution \(U\), welche eine symmetrische Form \(S\) von nicht verschwindender Determinante in sich selbst transformirt, und für welche die} \NFolio{F12}{38}\emph{Determinante von \(E + U\) nicht Null ist, lässt sich, und zwar nur in einer Weise, auf die Gestalt}
\[U = (S + T)^{-1}(S - T)\]
\emph{bringen, wo}\FA{q-F12-10-4}
\[T = S\frac{E - U}{E + U} \tag{4.}\]
\emph{eine (endliche) alternirende Form ist.}

IV. \emph{Jede Substitution \(U\), welche eine alternirende Form \(T\) von nicht verschwindender Determinante in sich selbst transformirt, und für welche die Determinante von \(E - U\) nicht Null ist, lässt sich, und zwar nur in einer Weise, auf die Gestalt}
\[U = (S + T)^{-1}(S - T)\]
\emph{bringen, wo}\FA{q-F12-10-5}
\[S = T\frac{E + U}{E - U} \tag{5.}\]
\emph{eine (endliche) symmetrische Form ist.}\Fn{Das Wort \emph{eigentlich,} das in den Sätzen I. und II. vorkommt, fehlt in III. und IV. Vgl. \Go{de-F12-s9}{§. 9}, Satz IV. Eine alternirende Form von nicht verschwindender Determinante lässt nur eigentliche Substitutionen in sich selbst zu, weil die Quadratwurzel aus der Determinante der Form eine rationale schiefe Invariante derselben ist.}

Seien vorläufig \(S\) und \(T\) beliebige Formen, die nicht symmetrisch oder alternirend zu sein brauchen, sei die Determinante von \(S + T\) nicht Null, und sei \(U\) durch die Gleichung \Go{de-q-F12-10-1}{(1.)} definirt. Daraus ergeben sich die Gleichungen \Go{de-q-F12-10-2}{(2.)}, und folglich kann, wenn die Determinante von \(S\) \([T]\) nicht verschwindet, auch die von \(E + U\) \([E - U]\) nicht Null sein. Ferner folgt aus \Go{de-q-F12-10-1}{(1.)}
\[(S + T)U = S - T, \quad SU + TU = S - T, \quad T + TU = S - SU,\]
\[\FA{q-F12-10-6}\mathopen{}T(E + U) = S(E - U). \tag{6.}\]
Daraus ergiebt sich, wenn die Determinante von \(S\) \([T]\), also auch die von \(E + U\) \([E - U]\) nicht verschwindet, die Gleichung \Go{de-q-F12-10-4}{(4.)} [\Go{de-q-F12-10-5}{(5.)}].

Ich behaupte nun, dass der Ausdruck auf der rechten Seite der Gleichung \Go{de-q-F12-10-4}{(4.)} stets eine alternirende Form ist, wenn \(S\) eine symmetrische Form und \(U\) eine Substitution ist, welche \(S\) in sich selbst transformirt, wenn also
\[U' S U = S\] \NFolio{F12}{39}ist. Denn jener Ausdruck hat nur eine Bedeutung, wenn die Determinante von \(E + U\) nicht verschwindet. Dann sind aber die Formen \(T\) und
\[T_0 = (E + U') T (E + U)\]
congruent. Nun ergiebt sich aber aus \Go{de-q-F12-10-4}{(4.)} die Gleichung \Go{de-q-F12-10-6}{(6.)} und daraus
\[T_0 = (E + U') S (E - U) = S + U' S - SU - U' S U = U' S - SU.\]
Die conjugirte Form des letzten Ausdrucks ist \(SU - U' S\). Folglich ist \(T_0\) alternirend, und mithin ist es auch die congruente Form \(T\).

In derselben Weise ergiebt sich der Beweis des Satzes IV. aus den Gleichungen
\[S_0 = (E - U') S (E - U) = (E - U') T (E + U) = TU - U' T.\]

Bevor ich die Gleichungen \Go{de-q-F12-10-1}{(1.)}, \Go{de-q-F12-10-4}{(4.)} und \Go{de-q-F12-10-5}{(5.)} genauer discutire, will ich sie dazu benutzen, den Charakter der Substitutionen zu ermitteln, welche geeignet sind, symmetrische [alternirende] Formen von nicht verschwindender Determinante in sich selbst zu transformiren. Wenn die Substitution \(P\) den Bedingungen des Satzes III., \Go{de-F12-s9}{§. 9} genügt, so giebt es eine Form \(A\) von nicht verschwindender Determinante, welche die Gleichung
\[P' A P = A\]
befriedigt, also auch die Gleichungen
\[P' A' P = A', \quad P'(A + A')P = A + A', \quad P'(A - A')P = A - A'.\]
Unter der gemachten Voraussetzung giebt es also auch eine symmetrische und eine alternirende Form, welche durch die Substitution \(P\) in sich selbst übergehen. Es kann aber die Determinante derselben verschwinden, es kann sogar eine der beiden Formen Null sein. Es fragt sich also, welches der Charakter einer Substitution ist, die eine symmetrische oder alternirende Form von nicht verschwindender Determinante in sich selbst transformirt. (Vgl. \emph{Rosanes,} dieses Journal, Bd. 80, S. 62.)

Ich mache zunächst die specielle Annahme, dass die charakteristische Function von \(P\) nur für einen Werth \(r = \varepsilon\) verschwindet, dessen Quadrat gleich Eins ist. Die Determinante der Form \(\varepsilon E + P\) ist demnach von Null verschieden. Ist nun \(S\) \([T]\) eine symmetrische [alternirende] Form von nicht verschwindender Determinante, welche durch die Substitution \(P\) in sich selbst transformirt wird, so ist \(U = \varepsilon P\) \([-\varepsilon P]\) eine Substitution, welche \(S\) \([T]\) in sich selbst verwandelt, und für welche die Determinante von \(E + U\) \([E - U]\) \NFolio{F12}{40}nicht verschwindet. Folglich ist\Fn{Will man diesen Satz nicht benutzen, so kann man den Beweis auch so führen: Sind \((r-\varepsilon)^{\alpha}(r-\varepsilon)^{\beta}\ldots\) die Elementartheiler der charakteristischen Function von \(P\), so sind \((r-\varepsilon^2)^{\alpha}(r-\varepsilon^2)^{\beta}\ldots=(r-1)^{\alpha}(r-1)^{\beta}\ldots\) die Elementartheiler derjenigen von \(P^2\) (\Go{de-F12-s7}{§. 7}, Satz V.). Nun ist aber
\[P'SP=S,\qquad [P'TP=T],\]
und daher
\[P'S(rE-P^2)=rP'S-SP.\quad [P'T(rE-P^2)=rP'T-TP].\]
Die conjugirte Form von \(B=P'S\) \([P'T]\) ist \(B'=SP\) \([-TP]\). Folglich ist die Schaar \(rE-P^2\) der Schaar \(rB-B'\) \([rB+B']\) mit conjugirten Grundformen äquivalent. Unter den Exponenten \(\alpha\), \(\beta\), \(\ldots\) müssen daher nach \Go{de-F12-s6}{§. 6}, I. die geraden [ungeraden] stets paarweise vorhanden sein.}
\[U=(S+T)^{-1}(S-T),\]
oder wenn man \(S+T=A\) setzt,
\[\begin{gathered}\varepsilon P=A^{-1}A',\qquad [-\varepsilon P=A^{-1}A'],\\ A(rE-P)=rA-\varepsilon A',\quad [A(rE-P)=rA+\varepsilon A'].\end{gathered}\]
In der Determinante der Schaar \(rA-\varepsilon A'\), \([rA+\varepsilon A']\) mit conjugirten Grundformen sind aber nach \Go{de-F12-s6}{§. 6}, I. die Elementartheiler von der Gestalt \((r-\varepsilon)^{2\varkappa}\), \([(r-\varepsilon)^{2\varkappa+1}]\) stets paarweise vorhanden. Dies ist daher auch bei der äquivalenten Schaar \(rE-P\) der Fall.

Nunmehr betrachte ich irgend eine Substitution \(P\), welche eine symmetrische Form in sich selbst transformirt. [Für alternirende Formen ist der Beweis derselbe.] Die charakteristische Function von \(P\) sei \(\varphi(r)=\varphi_1(r)\ldotp\varphi_2(r)\), wo \(\varphi_1(r)\) das Product aller Elementartheiler ist, die für \(r=\varepsilon\) verschwinden. \(\varphi_2(r)\) verschwindet also nicht für \(r=\varepsilon\), kann aber für \(r=-\varepsilon\) Null sein. Sei \(m\) der Grad von \(\varphi_1(r)\), sei \(P_1\) eine Form der Variabeln \(x_{\mu}\), \(y_{\mu}(\mu=1,\ldots m)\), deren charakteristische Function gleich \(\varphi_1(r)\) ist (und zwar in den Elementartheilern gleich), und sei \(P_2\) eine Form der Variabeln \(x_{\nu}\), \(y_{\nu}(\nu=m+1,\ldots n)\), deren charakteristische Function gleich \(\varphi_2(r)\) ist. Dann ist die charakteristische Function von \(P_0=P_1+P_2\) nach \Go{de-F12-s5}{§. 5} gleich \(\varphi(r)\), und folglich sind die Formen \(P\) und \(P_0\) ähnlich. Existirt also eine symmetrische Form \(S\) von nicht verschwindender Determinante, welche durch \(P\) in sich selbst transformirt wird, so giebt es nach \Go{de-F12-s9}{§. 9}, II. auch eine congruente Form \(S_0\), welche durch die Substitution \(P_0\) in sich selbst übergeht. Nun ist aber \(P_0\) zerlegbar, und die charakteristische Function des einen Theils verschwindet nur für \(r=\varepsilon\), die des anderen aber nicht für \(r=\frac{1}{\varepsilon}(=\varepsilon)\). Nach \Go{de-F12-s9}{§. 9}, VI. ist daher \(S_0\) in derselben Weise wie \(P_0\) in \(S_1+S_2\) zerlegbar. Die Determinante \NFolio{F12}{41}von \(S_0\) ist mithin das Product der Determinanten von \(S_1\) und \(S_2\). Da die erstere nicht Null ist, so können also auch die letzteren nicht verschwinden. Weil ferner \(S_0\) symmetrisch ist, so sind es auch \(S_1\) und \(S_2\). Endlich zerlegt sich die Gleichung \(P'_0S_0P_0=S_0\) in zwei, deren eine \(P'_1S_1P_1=S_1\) ist. Die symmetrische Form \(S_1\) von nicht verschwindender Determinante wird also durch die Substitution \(P_1\) in sich selbst transformirt, deren charakteristische Function nur für \(r=\varepsilon\) verschwindet. Daher müssen unter den Exponenten der Elementartheiler dieser Function die geraden stets paarweise vorhanden sein.

Ich behaupte nun, dass die gefundenen Bedingungen, zusammen mit denen des Satzes III., \Go{de-F12-s9}{§. 9}, auch hinreichend sind, dass also der Satz gilt:

V. \emph{Damit eine Substitution geeignet sei, eine symmetrische [alternirende] Form von nicht verschwindender Determinante in sich selbst zu transformiren, ist nothwendig und hinreichend, dass die Elementartheiler ihrer charakteristischen Function paarweise von gleichem Grade sind und für reciproke Werthe verschwinden, mit Ausnahme derer, welche für den Werth \(+1\) oder \(-1\) verschwinden und einen ungeraden [geraden] Exponenten haben.}

Beim Beweise beschränke ich mich wieder auf die symmetrischen Formen. Die charakteristische Function von \(P\) sei \(\varphi(r)=\varphi_1(r)\varphi_2(r)\), wo \(\varphi_1(r)\) das Product aller Elementartheiler ist, die für \(r=-1\) verschwinden. Unter den gemachten Voraussetzungen giebt es dann nach \Go{de-F12-s6}{§. 6}, \Go{de-F12-s3}{3} eine Formenschaar \(rA_1+A'_1\) der Variabeln \(x_{\mu}\), \(y_{\mu}(\mu=1,\ldots m)\), deren Determinante gleich der Function \(m\)\textsuperscript{ten} Grades \(\varphi_1(r)\) ist (auch in den Elementartheilern gleich), und eine Formenschaar \(rA_2-A'_2\) der Variabeln \(x_{\nu}\), \(y_{\nu}(\nu=m+1,\ldots n)\), deren Determinante gleich \(\varphi_2(r)\) ist. Da die Determinante von \(rA_1+A'_1\) nur für \(r=-1\) verschwindet, so ist die von \(A_1+A'_1=S_1\) nicht Null,\Fn{Ist \(m=0\), so erfährt der obige Beweis eine leicht anzubringende Modification.} und ebenso die Determinante von \(A_2+A'_2=S_2\), mithin auch die von \(S_1+S_2=S_0\). Setzt man ferner
\[-A_1^{-1}A'_1=P_1,\quad A_2^{-1}A'_2=P_2,\]
so ist
\[A_1(rE_1-P_1)=rA_1+A'_1,\quad A_2(rE_2-P_2)=rA_2-A'_2.\]
Daher ist die charakteristische Function von \(P_1\) gleich \(\varphi_1(r)\) und die von \(P_2\) gleich \(\varphi_2(r)\), also die von \(P_1+P_2=P_0\) gleich \(\varphi(r)\). Nun ist nach \Go{de-F12-s9}{§. 9}, VIII.
\[P'_1S_1P_1=S_1,\quad P'_2S_2P_2=S_2,\] \NFolio{F12}{42}mithin nach \Go{de-F12-s5}{§. 5}, III.
\[P'_0S_0P_0=S_0.\]
Es giebt demnach eine symmetrische Form \(S_0\) von nicht verschwindender Determinante, welche durch die Substitution \(P_0\) in sich selbst übergeht. Nach \Go{de-F12-s9}{§. 9}, II. wird folglich auch durch die Substitution \(P\), welche \(P_0\) ähnlich ist, eine der Form \(S_0\) congruente Form \(S\), also eine symmetrische Form von nicht verschwindender Determinante, in sich selbst transformirt.

Ich habe in diesem und dem vorigen Paragraphen die Eigenschaften entwickelt, welche die Elementartheiler der Determinante von \(rE-P\) haben, wenn \(P\) eine Substitution ist, die eine bilineare Form, speciell eine solche von nicht verschwindender Determinante und noch specieller eine symmetrische oder alternirende in sich selbst transformirt. Alle diese Eigenschaften haben auch die Elementartheiler der Determinante von \(rQ-P\), wenn \(P\) und \(Q\) zwei Substitutionen sind, welche die nämliche Form in sich selbst verwandeln. Dann ist nämlich auch \(PQ^{-1}\) eine solche Substitution, mithin haben die Elementartheiler der Determinante der Schaar
\[rE-PQ^{-1}=(rQ-P)Q^{-1}\]
die betreffenden Eigenschaften, also auch die der Determinante der äquivalenten Schaar \(rQ-P\).

\Head{\SecMark{F12-s11}{§ 11. Untersuchung der Grenzfälle}§. 11. Untersuchung der Grenzfälle.}
Dass die Substitution \(U\) die gegebene symmetrische Form \(S\) von nicht verschwindender Determinante in sich selbst überführt, wird durch ein System von \(\frac{1}{2}n(n+1)\) Gleichungen ausgedrückt, welche in Bezug auf die \(n^2\) Coefficienten \(u_{\alpha\beta}\) der Form \(U\) vom zweiten Grade sind, und welche in die Formel\FA{q-F12-11-1}
\[U'SU=S\tag{1.}\]
zusammengefasst sind. Die Lösungen dieser Gleichungen sind durch die Formel\FA{q-F12-11-2}
\[U=(S+T)^{-1}(S-T)\tag{2.}\]
gegeben, welche die Unbekannten \(u_{\alpha\beta}\) als rationale Functionen von \(\frac{1}{2}n(n-1)\) Parametern \(t_{\alpha\beta}\), den Coefficienten der willkürlichen Form \(T\), darstellt. Diese Parameter sind nur der Beschränkung unterworfen, endliche Werthe zu haben, und die Determinante von \(S+T\), den gemeinsamen Nenner jener rationalen Functionen, nicht zu annulliren; und die Formel \Go{de-q-F12-11-2}{(2.)} stellt nur \NFolio{F12}{43}endliche Lösungen des Gleichungssystems \Go{de-q-F12-11-1}{(1.)} dar, für welche die Determinante von \(E+U\) nicht verschwindet. Um eine tiefere Einsicht in das Wesen der Beziehungen zu gewinnen, welche zwischen den (durch Gleichung \Go{de-q-F12-11-1}{(1.)}) beschränkt veränderlichen Grössen \(u_{\alpha\beta}\) und den (nahezu) unbeschränkt veränderlichen Grössen \(t_{\alpha\beta}\) bestehen, ist es nothwendig die Natur der eben erwähnten Bedingungen genauer zu erwägen.

Die quadratischen Gleichungen \Go{de-q-F12-11-1}{(1.)} werden identisch erfüllt, wenn für die Grössen \(u_{\alpha\beta}\) ihre Werthe aus Formel \Go{de-q-F12-11-2}{(2.)} eingesetzt werden. Daher müssen sie, als algebraische Gleichungen, auch bestehen bleiben, wenn die Grössen \(t_{\alpha\beta}\) sich einem der ausgeschlossenen Werthsysteme nähern. Die unabhängigen Variabeln \(t_{\alpha\beta}\) und die abhängigen Variabeln \(u_{\alpha\beta}\) sind durch die Gleichung \Go{de-q-F12-11-2}{(2.)} oder durch die Gleichung\FA{q-F12-11-3}
\[(S+T)(E+U)=2S\tag{3.}\]
mit einander verbunden. So lange daher die Grössen \(t_{\alpha\beta}\) und \(u_{\alpha\beta}\) endliche Werthe haben, ist das Product der Determinanten von \(S+T\) und \(E+U\) nicht Null. Man lasse nun die Veränderlichen \(t_{\alpha\beta}\) sich einer Stelle nähern (d. h. man setze für die Grössen \(t_{\alpha\beta}\) rationale Functionen \emph{einer} Variabeln und lasse diese gegen einen Werth convergiren), wo die Determinante von \(S+T\) verschwindet. Dann kann die Gleichung \Go{de-q-F12-11-3}{(3.)} nur bestehen bleiben, wenn die Coefficienten von \(U\) nicht alle endlich bleiben. Auf diese Weise erhält man also aus der Formel \Go{de-q-F12-11-2}{(2.)} die unendlichen Lösungen des Gleichungssystems \Go{de-q-F12-11-1}{(1.)}. Man lege ferner in \Go{de-q-F12-11-2}{(2.)} den Variabeln \(t_{\alpha\beta}\) unendlich grosse Werthe bei (d. h. man setze für die Grössen \(t_{\alpha\beta}\) rationale Functionen \emph{eines} Parameters \(h\) und lasse diesen sich einem Werthe nähern, für welchen einige dieser Functionen oder alle unendlich werden). Dann muss man Substitutionen \(U\) erhalten, welche \(S\) in sich selbst transformiren, und welche, falls sie endlich sind, die Determinante von \(E+U\) annulliren. Denn wäre dieselbe nicht Null, so würden zufolge der Formel \Go{de-q-F12-11-3}{(3.)} (oder der Formel \Go{de-q-F12-10-4}{(4.)}, \Go{de-F12-s10}{§. 10}) die Coefficienten von \(T\) alle endlich sein. Allein es wird durch diese Ueberlegungen nicht entschieden, ob die Formel \Go{de-q-F12-11-2}{(2.)}, wenn man den Coefficienten \(t_{\alpha\beta}\) unendlich grosse Werthe ertheilt, \emph{alle} Substitutionen \(U\) darstellt, welche \(S\) in sich selbst transformiren, und für welche die Determinante von \(E+U\) verschwindet. Diese schwierige Frage wird durch folgenden Satz beantwortet:

I. \emph{Jede Substitution \(U\), welche eine symmetrische Form \(S\) von nicht verschwindender Determinante \Sperr{eigentlich} in sich selbst transformirt, und für} \NFolio{F12}{44}\emph{welche die Determinante von \(E+U\) verschwindet, lässt sich auf die Gestalt}
\[U=\lim(S+T_h)^{-1}(S-T_h),\qquad (h=0)\]
\emph{bringen, wo \(T_h\) eine alternirende Form ist, deren Coefficienten rationale Functionen von \(h\) sind.}

II. \emph{Jede Substitution \(U\), welche eine alternirende Form \(T\) von nicht verschwindender Determinante in sich selbst transformirt, und für welche die Determinante von \(E-U\) verschwindet, lässt sich auf die Gestalt}
\[U=\lim(S_h+T)^{-1}(S_h-T),\qquad (h=0)\]
\emph{bringen, wo \(S_h\) eine symmetrische Form ist, deren Coefficienten rationale Functionen von \(h\) sind.}

Beim Beweise des ersten Satzes betrachte ich zunächst den speciellen Fall, wo die Determinante von \(E-U\) nicht verschwindet. Dann ist (Vgl. den Beweis des Satzes III., \Go{de-F12-s10}{§. 10})
\[T=\frac{E+U}{E-U}S^{-1}\tag{4.}\]
eine alternirende Form, wie die Gleichungen
\[(E-U')STS(E-U)=(E-U')S(E+U)=SU-U'S\]
zeigen. In der Gleichung \Go{de-q-F12-9-4}{(4.)}, \Go{de-F12-s9}{§. 9}
\[(-1)^{n-p}=\varepsilon=|U|=+1\]
ist ferner die Anzahl \(p\) der Wurzeln \(+1\) der charakteristischen Gleichung von \(U\) gleich Null, und daher \(n\) gerade. Mithin ist es möglich eine alternirende Form \(H\) der \(n\) Variabelnpaare \(x_\alpha\), \(y_\alpha\) zu bilden, deren Determinante nicht verschwindet. Daher ist die Determinante der alternirenden Form \(T+2hH\) eine ganze Function des Parameters \(h\), die nicht identisch verschwindet, weil sie für hinreichend grosse Werthe von \(h\) nicht Null ist. Folglich ist auch
\[T_h=(T+2hH)^{-1}\tag{5.}\]
eine alternirende Form. Nun ist aber
\[\begin{aligned}(T+2hH)(S+T_h)&=TS+2hHS+E=\frac{E+U}{E-U}+E+2hHS\\&=\frac{2E}{E-U}+2hHS=2(E-U)^{-1}(E+h(E-U)HS),\end{aligned}\]
und daher
\[(S+T_h)^{-1}(T+2hH)^{-1}=\frac{1}{2}(E+h(E-U)HS)^{-1}(E-U).\] \NFolio{F12}{45}Ferner ist
\[\begin{aligned}(T+2hH)(S-T_h)&=TS+2hHS-E=\frac{E+U}{E-U}-E+2hHS\\&=\frac{2U}{E-U}+2hHS=2(E-U)^{-1}(U+h(E-U)HS).\end{aligned}\]
Durch Zusammensetzung beider Gleichungen ergiebt sich
\[(S+T_h)^{-1}(S-T_h)=(E+h(E-U)HS)^{-1}(U+h(E-U)HS).\tag{6.}\]
Die rechte Seite dieser Formel wird für keinen Werth von \(h\) illusorisch, der unter einer gewissen Grenze liegt, weil die Determinante der negativen Potenz, die in ihr vorkommt, für \(h=0\) gleich Eins wird. Lässt man nun \(h\) sich der Grenze Null nähern, so erhält man
\[\lim(S+T_h)^{-1}(S-T_h)=U.\]
Ich bemerke noch, dass sich \(T_h\) auf die Gestalt
\[T_h=S(E+U+2h(E-U)HS)^{-1}(E-U)\tag{7.}\]
bringen lässt, wo die Variation der Formel \Go{de-q-F12-10-4}{(4.)}, \Go{de-F12-s10}{§. 10} in Evidenz tritt.

Ich gehe nun zu dem allgemeineren Falle über, wo die charakteristische Function \(\varphi(r)\) von \(U\) sowohl für \(r=1\), als auch für \(r=-1\) verschwindet. Nach Gleichung \Go{de-q-F12-9-3}{(3.)}, \Go{de-F12-s9}{§. 9}
\[(-1)^q=\varepsilon=|U|=+1\]
verschwindet \(\varphi(r)\) für \(r=-1\) von einer geraden Ordnung \(q\), die ich hier mit \(m\) bezeichnen will. Sei \(\varphi(r)=\varphi_1(r)\varphi_2(r)\), wo \(\varphi_1(r)\) das Product der Elementartheiler von \(\varphi(r)\) ist, die für \(r=-1\) verschwinden. Sei \(U_1\) eine Form der Variabeln \(x_\mu\), \(y_\mu\) \((\mu=1,\ldots m)\), deren charakteristische Function (in den Elementartheilern) gleich \(\varphi_1(r)\) ist, und \(U_2\) eine Form der Variabeln \(x_\nu\), \(y_\nu\) \((\nu=m+1,\ldots n)\), deren charakteristische Function gleich \(\varphi_2(r)\) ist. Dann ist (vgl. den Beweis des Satzes V., §. 10.) \(U_0=U_1+U_2\) der Form \(U\) ähnlich. Ist
\[GUG^{-1}=U_0,\]
so ist die Form
\[G'^{-1}SG^{-1}=S_0\]
in der nämlichen Weise wie \(U_0\) in \(S_1+S_2\) zerlegbar und die Gleichung
\[U'_0S_0U_0=S_0\] \NFolio{F12}{46}zerfällt in die beiden Gleichungen
\[U'_1S_1U_1=S_1,\quad U'_2S_2U_2=S_2.\]
Da \(\varphi_1(r)\) nur für \(r=-1\) verschwindet, so ist die Determinante von \(E_1-U_1\) nicht Null, und da \(m\) eine gerade Zahl ist, so lässt sich eine alternirende Form \(H_1\) der \(m\) Variabelnpaare \(x_\mu\), \(y_\mu\) bilden, deren Determinante nicht verschwindet. Nun sind\FA{q-F12-11-8}
\[T_1=\frac{E_1+U_1}{E_1-U_1}S_1^{-1},\quad T_2=S_2\frac{E_2-U_2}{E_2+U_2}\tag{8.}\]
alternirende Formen, und folglich ist auch\FA{q-F12-11-9}
\[T_h=G'((T_1+2hH_1)^{-1}+T_2)G\tag{9.}\]
eine alternirende Form. Ferner ist
\[\begin{aligned}(S+T_h)&=G'(S_1+(T_1+2hH_1)^{-1}+S_2+T_2)G,\\(S-T_h)&=G'(S_1-(T_1+2hH_1)^{-1}+S_2-T_2)G\end{aligned}\]
und mithin (\Go{de-F12-s5}{§. 5}, III.)
\[\begin{gathered}(S+T_h)^{-1}(S-T_h)\\=G^{-1}[(S_1+(T_1+2hH_1)^{-1})^{-1}(S_1-(T_1+2hH_1)^{-1})+(S_2+T_2)^{-1}(S_2-T_2)]G,\end{gathered}\]
also
\[\lim(S+T_h)^{-1}(S-T_h)=G^{-1}(U_1+U_2)G=U.\]

Nach Herrn \emph{Kronecker} heisst ein System algebraischer Gleichungen, dessen Lösungen eine \(k\)fach ausgedehnte Mannigfaltigkeit bilden, \emph{irreductibel,} wenn jedes andere Gleichungssystem, das mit ihm eine \(k\)fach ausgedehnte Mannigfaltigkeit von Lösungen gemeinsam hat, durch alle seine Lösungen befriedigt wird. Daher kann das erhaltene Resultat auch so ausgesprochen werden:

III. \emph{Das System der \(\frac{1}{2}n(n+1)\) Gleichungen, dem die \(n^2\) Coefficienten einer Substitution genügen, welche eine gegebene symmetrische Form von nicht verschwindender Determinante in sich selbst transformirt, wird irreductibel, wenn ihm der Werth \(+1\) der Substitutionsdeterminante adjungirt wird.}

Sei, um diese Theorie an einem Beispiel zu erläutern, \(U\) eine eigentliche Substitution, deren charakteristische Function \(\varphi(r)\) nur für \(r=+1\) und \(-1\) verschwindet, und nur einfache Elementartheiler hat. Dann kann man \(U_1=-E_1\), \(U_2=E_2\) wählen, und daher ist nach Formel \Go{de-q-F12-11-8}{(8.)} \(T_1=0\) und \(T_2=0\), also \(T_h=G'(2hH_1)^{-1}G\), oder wenn man die von \(h\) unabhängige \NFolio{F12}{47}alternirende Form \(\frac{1}{2}G'H_1^{-1}G\) mit \(T\) bezeichnet, \(T_h=h^{-1}T\). Mithin ist
\[U=\lim(S+h^{-1}T)^{-1}(S-h^{-1}T)^{-1}=\lim(hS+T)^{-1}(hS-T).\text{\Sic{f127}}\]

Umgekehrt stellt dieser Ausdruck, falls \(T\) irgend eine alternirende Form bedeutet, für welche seine Coefficienten endlich sind, stets eine Substitution \(U\) der angegebenen Art dar. Ist die Determinante von \(T\) nicht Null, also \(n\) gerade, so ist \(U=T^{-1}(-T)=-E\). Verschwindet aber die Determinante von \(T\), so sei, nach aufsteigenden Potenzen von \(h\) entwickelt,\FA{q-F12-11-10}
\[(hS+T)^{-1}=Ah^{-\alpha}+Bh^{-\alpha+1}+\cdots,\tag{10.}\]
wo \(A\) nicht Null und \(\alpha\geq 1\) ist. Dann ist\FA{q-F12-11-11}
\[\begin{gathered}E=(Ah^{-\alpha}+Bh^{-\alpha+1}+\cdots)(T+hS)=ATh^{-\alpha}+(AS+BT)h^{-\alpha+1}+\cdots,\\(hS+T)^{-1}(hS-T)=-ATh^{-\alpha}+(AS-BT)h^{-\alpha+1}+\cdots.\end{gathered}\tag{11.}\]
Damit sich der letztere Ausdruck für \(h=0\) einer endlichen Grenze nähert, müssen die Coefficienten der negativen Potenzen von \(h\) verschwinden. Wäre also \(\alpha>1\), so müsste \(AS-BT=0\) und infolge von \Go{de-q-F12-11-11}{(11.)} auch \(AS+BT=0\) sein. Es würde also \(AS\), und weil die Determinante von \(S\) nicht verschwindet, auch \(A\) Null sein. Mithin ist \(\alpha=1\) und folglich nach \Go{de-q-F12-11-11}{(11.)}\FA{q-F12-11-12}
\[AS+BT=E,\tag{12.}\]
also
\[U=\lim(hS+T)^{-1}(hS-T)=AS-BT=2AS-E.\]
Aus der Entwickelung \Go{de-q-F12-11-10}{(10.)} folgt
\[E=(T+hS)(Ah^{-1}+\cdots)=TAh^{-1}+\cdots.\]
Daher ist \(TA=0\). Nun ist aber nach \Go{de-q-F12-11-12}{(12.)}
\[(AS+BT)A=A\]
und demnach
\[ASA=A.\]
Folglich ist
\[U^2=(2AS-E)^2=4(AS)^2-4AS+E=4(ASA-A)S+E=E.\]
Aus der Gleichung \(U^2=E\) folgt aber nach \Go{de-F12-s7}{§. 7}, VII., dass die Elementartheiler der charakteristischen Function von \(U\) sämmtlich einfach sind und für \(r=1\) oder \(-1\) verschwinden.

\NFolio{F12}{48}Wenn man \(T\) in der Gleichung \Go{de-q-F12-11-2}{(2.)} durch \(h^{-1}T\) ersetzt, so geht sie in\FA{q-F12-11-13}
\[U = (hS+T)^{-1}(hS-T) \tag{13.}\]
über und stellt die Coefficienten von \(U\) als homogene Functionen von \(\frac{1}{2}n(n-1)+1\) Grössen \(t_{\alpha\beta}\) und \(h\) dar. Legt man diesen Variabeln alle möglichen endlichen Werthe bei, so erhält man also auch noch nicht alle eigentlichen Substitutionen \(U\), welche \(S\) in sich selbst transformiren, sondern von den endlichen Substitutionen nur solche, deren charakteristische Function entweder nicht für \(r=-1\) verschwindet, oder nur einfache für \(r=-1\) und \(+1\) verschwindende Elementartheiler hat.

Nur bei \emph{ternären} Formen stellt der Ausdruck \Go{de-q-F12-11-13}{(13.)} bei endlichen Werthen von \(h\), \(t_{23}\), \(t_{31}\), \(t_{12}\) alle eigentlichen Substitutionen \(U\) dar\Fn{\emph{Bachmann}, dieses Journal, Bd. 76, S. 338; \emph{Hermite}, dieses Journal, Bd. 78, S. 328.}. Denn falls die charakteristische Function \(\varphi(r)\) von \(U\) für \(r=-1\) Null ist, verschwindet sie von einer geraden, also von der zweiten Ordnung, und da das Product der drei Wurzeln der Gleichung \(\varphi(r)=0\) gleich Eins ist, so ist die dritte Wurzel gleich Eins. Der Doppelwurzel \(-1\) kann nicht ein Elementartheiler zweiten Grades entsprechen, weil nach \Go{de-F12-s10}{§. 10}, V. die für \(r=-1\) verschwindenden Elementartheiler paaren Grades doppelt vorhanden sein müssen.

\Head{\SecMark{F12-s12}{§ 12. Orthogonale Formen}§. 12. Orthogonale Formen.}
Eine Form, die ihrer conjugirten reciprok ist, heisst eine orthogonale Form. Da jede Form mit ihrer reciproken vertauschbar ist, so ist eine orthogonale Form \(R\) mit ihrer conjugirten
\[R' = R^{-1}\]
vertauschbar und genügt den Gleichungen
\[R'R = RR' = E, \quad R'ER = E.\]
Da mithin die orthogonalen Substitutionen die symmetrische Form \(E\) in sich selbst transformiren, so ergiebt sich aus \Go{de-F12-s9}{§. 9} und \Go{de-F12-s10}{10}: Das Product mehrerer orthogonalen Formen ist wieder eine orthogonale Form. Ist \(R\) eine orthogonale Form und \(f(R)\) eine rationale Function von \(R\) mit nicht verschwindender Determinante, so ist auch \(R^k\frac{f(R')}{f(R)}\) eine orthogonale Form. Die Elementartheiler der charakteristischen Function einer orthogonalen Form sind paarweise von gleichem Grade und für reciproke Werthe Null, mit Ausnahme \NFolio{F12}{49}derjenigen, welche für den Werth \(+1\) oder \(-1\) verschwinden und einen ungeraden Exponenten haben. Die Elementartheiler von der Form \((r-1)^{2\varkappa}\) oder \((r+1)^{2\varkappa}\) sind also stets paarweise vorhanden. Ist umgekehrt \(\varphi(r)\) ein Product von Elementartheilern von der angegebenen Beschaffenheit, so giebt es eine orthogonale Form, deren charakteristische Function in die nämlichen Elementartheiler wie \(\varphi(r)\) zerfällt. Denn ist \(P\) irgend eine Form, deren charakteristische Function gleich \(\varphi(r)\) ist, so giebt es nach \Go{de-F12-s10}{§. 10}, V. eine symmetrische Form \(S\) von nicht verschwindender Determinante, welche durch die Substitution \(P\) in sich selbst transformirt wird. Die Form \(S\) ist aber der Form \(E\) congruent (nach dem Satze, dass jede quadratische Form von nicht verschwindender Determinante als eine Summe von \(n\) Quadraten unabhängiger Linearformen dargestellt werden kann). Nach \Go{de-F12-s9}{§. 9}, II. giebt es daher eine der Substitution \(P\) ähnliche Substitution \(R\), welche \(E\) in sich selbst transformirt, und da \(R\) und \(P\) ähnlich sind, so stimmen ihre charakteristischen Functionen in ihren Elementartheilern überein.

I. \emph{Ist \(A\) eine Form von nicht verschwindender Determinante, die mit ihrer conjugirten Form vertauschbar ist, so ist}
\[R = \frac{A'}{A}\]
\emph{eine eigentliche orthogonale Form.}

Denn die conjugirte Form von \(R\) ist \(R'=\frac{A}{A'}\) und daher ist \(RR'=E\).

II. \emph{Ist eine symmetrische Form \(S\) mit einer alternirenden \(T\) vertauschbar, und ist die Determinante von \(S+T\) nicht gleich Null, so ist}
\[R = \frac{S-T}{S+T}\]
\emph{eine eigentliche orthogonale Form.}

Denn zerfällt man die Form \(A\) des Satzes I. in \(S+T\), so ist \(A'=S-T\), und die Formen \(A\) und \(A'\) sind vertauschbar, oder nicht, je nachdem es \(S\) und \(T\) sind.

III. \emph{Ist \(T\) eine alternirende Form und \(f(T)\) eine rationale Function von \(T\) mit nicht verschwindender Determinante, so ist}
\[R = \frac{f(-T)}{f(T)}\]
\emph{eine eigentliche orthogonale Form.}

Denn die conjugirte Form von \(A=f(T)\) ist \(A'=f(-T)\), und diese beiden Formen sind mit einander vertauschbar (\Go{de-F12-s3}{§. 3}, I.).

\NFolio{F12}{50}IV. \emph{Ist \(T\) eine alternirende Form, und ist die Determinante von \(E+T\) nicht gleich Null, so ist}\FA{q-F12-12-1}
\[R = \frac{E-T}{E+T} \tag{1.}\]
\emph{eine eigentliche orthogonale Form, für welche die Determinante von \(E+R\) nicht verschwindet.}

Dieser Satz des Herrn \emph{Cayley} ergiebt sich aus II., weil \(E\) eine symmetrische Form ist, die mit jeder beliebigen Form vertauschbar ist, oder aus III., indem man \(f(r)=1+r\) setzt. Er ist besonders merkwürdig, weil er sich umkehren lässt. (Vgl. \Go{de-F12-s10}{§. 10}, III.). Denn aus Gleichung \Go{de-q-F12-12-1}{(1.)} folgt
\[\begin{aligned} R(E+T) &= E-T, \\ (E+R)(E+T) &= 2E. \end{aligned} \tag{2.}\]
Daher ist die Determinante der Form \(E+R\) von Null verschieden. Ferner ist
\[\begin{aligned} R+RT &= E-T, \\ T+RT &= E-R, \\ (E+R)T &= E-R, \\ T &= \frac{E-R}{E+R}. \end{aligned} \tag{3.}\]
Umgekehrt ist die rechte Seite dieser Gleichung, falls \(R\) irgend eine orthogonale Form ist, stets eine alternirende Form. Denn die conjugirte Form ist
\[\frac{E-R'}{E+R'} = \frac{(E-R')R}{(E+R')R} = \frac{R-E}{R+E} = -T.\]

V. \emph{Jede orthogonale Form \(R\), für welche die Determinante von \(E+R\) nicht verschwindet, lässt sich, und zwar nur in einer Weise, auf die Gestalt}
\[R = \frac{E-T}{E+T}\]
\emph{bringen, wo}
\[T = \frac{E-R}{E+R}\]
\emph{eine alternirende Form ist.}

Sind die Coefficienten von \(T\) reell, so sind es auch die von \(R\) und umgekehrt. Sind die Coefficienten von \(T\) rein imaginär, so ist die conjugirte complexe Grösse von \(T\) (die Variabeln als reell betrachtet) \(-T\) und die von \(R\)
\[\frac{E+T}{E-T} = R'.\] \NFolio{F12}{51}Mithin haben die conjugirten Coefficienten in \(R\), \(r_{\alpha\beta}\) und \(r_{\beta\alpha}\), conjugirte complexe Werthe, und umgekehrt.

Ist \(R\) eine orthogonale Form, und ist die Determinante von \(R+iE\) nicht gleich Null, so ist nach \Go{de-F12-s9}{§. 9}, I. auch\FA{q-F12-12-4}
\[R_0 = \frac{E+iR}{R+iE} \tag{4.}\]
eine solche, und es ist
\[T_0 = \frac{E-R_0}{E+R_0} = \frac{(E-R_0)(R+iE)}{(E+R_0)(R+iE)} = \frac{R+iE-E-iR}{R+iE+E+iR} = \frac{(i-1)(E-R)}{(i+1)(E+R)} = iT.\]
Ist also \(T\) reell, so ist \(T_0\) rein imaginär. Jeder orthogonalen Form mit reellen Coefficienten \(R\) entspricht also vermöge der Formel \Go{de-q-F12-12-4}{(4.)} eine orthogonale Form \(R_0\), deren conjugirte Coefficienten conjugirte complexe Grössen sind.

Ich wende mich nun zur Untersuchung des Charakters einer orthogonalen Form mit reellen Coefficienten.

Sei \(a\) eine Wurzel der charakteristischen Gleichung von \(R\). Die Form \((rE-R)^{-1}\) ist dann eine gebrochene rationale Function von \(r\), deren Nenner die charakteristische Function ist, und für \(r=a\) von einem höheren Grade verschwindet, als der Zähler. Beginnt ihre Entwickelung nach aufsteigenden Potenzen von \(r-a\) mit\FA{q-F12-12-5}
\[(rE-R)^{-1} = A(r-a)^{-\alpha}+\cdots, \tag{5.}\]
so hat unter den Elementartheilern der charakteristischen Function von \(R\), die für \(r=a\) verschwinden, derjenige vom höchsten Grade den Exponenten \(\alpha\). Setzt man auf beiden Seiten mit \(rE-R=(r-a)E-(R-aE)\) zusammen, so erhält man
\[E = -A(R-aE)(r-a)^{-\alpha}+\cdots\]
und daraus durch Coefficientenvergleichung
\[A(R-aE) = 0.\]
Sei \(b\) die conjugirte complexe Grösse zu \(a\) (also gleich \(a\), wenn \(a\) reell ist) und \(B\) die conjugirte complexe Form zu \(A\). Dann geht die Gleichung
\[AR = aA\]
durch Vertauschung von \(i\) mit \(-i\) in
\[BR = bB,\]
und diese durch Uebergang zu den conjugirten Formen in
\[R'B' = bB'\] \NFolio{F12}{52}über. Daher ist
\[(AR)(R'B') = abAB',\]
oder weil \(RR' = E\) ist,
\[AB'(1-ab) = 0.\]
Nun kann aber \(AB'\) nicht identisch verschwinden (\Go{de-F12-s1}{§. 1}., 2.). Daher ist
\[ab = 1.\]
Daraus ergiebt sich der Satz \Fn{\emph{Brioschi}, Liouv. Journal 19, p. 253. Der Beweis des Herrn \emph{Brioschi} stützt sich auf Satz V., ist also nicht anwendbar, wenn die Determinante von \(E+R\) verschwindet. Einen andern Beweis deutet Herr \emph{Schläfli}, dieses Journal, Bd. 65, S. 186 an. Die obige Beweismethode ist diejenige, mit Hülfe deren \emph{Cauchy} den analogen Satz über symmetrische Formen bewiesen hat.}:

VI. \emph{Die Wurzeln der charakteristischen Gleichung einer reellen orthogonalen Form liegen auf dem mit dem Radius Eins um den Nullpunkt beschriebenen Kreise.}

Sie sind daher complexe Grössen, falls sie nicht gleich \(\pm 1\) sind. Bezüglich der Wurzeln \(+1\) und \(-1\) gelten die Sätze, welche in \Go{de-F12-s9}{§. 9} für irgend welche cogrediente Transformationen einer bilinearen Form in sich selbst entwickelt sind.

Die Reihe \Go{de-q-F12-12-5}{(5.)} convergirt für die Punkte \(r\) innerhalb eines gewissen um \(a\) beschriebenen Kreises \emph{(Convergenzkreis)}. \(a\) selbst ist ein Punkt auf dem mit dem Radius Eins um den Nullpunkt beschriebenen Kreise \emph{(Einheitskreis)}. Ich beschränke nun die Veränderlichkeit von \(r\) auf das Stück der Peripherie des Einheitskreises, welches innerhalb des Convergenzkreises liegt. Aus Gleichung \Go{de-q-F12-12-5}{(5.)} ergiebt sich, wenn man beide Seiten mit
\[(r^{-1}R^{-1})^{-1} = rR\]
zusammensetzt,
\[(R'-r^{-1}E)^{-1} = rRA(r-a)^{-\alpha}+\cdots,\]
daraus durch Uebergang zu den conjugirten Formen
\[(R-r^{-1}E)^{-1} = rA'R'(r-a)^{-\alpha}+\cdots.\]
Vertauscht man nun \(i\) mit \(-i\), so erhält man, weil die conjugirte complexe Grösse von \(r\) gleich \(r^{-1}\) und die von \(a\) gleich \(a^{-1}\) ist,
\[\begin{aligned}(R-rE)^{-1} &= B'R'r^{-1}(r^{-1}-a^{-1})^{-\alpha}+\cdots,\\ (rE-R)^{-1} &= B'R'(-1)^{\alpha-1}a^{\alpha}r^{\alpha-1}(r-a)^{-\alpha}+\cdots,\end{aligned}\] \NFolio{F12}{53}oder wenn man \(r^{\alpha-1}\) nach Potenzen von \(r-a\) entwickelt und die Constante \((-1)^{\alpha-1}a^{2\alpha-1}\) mit \(c\) bezeichnet,
\[(rE-R)^{-1} = cB'R'(r-a)^{-\alpha}+\cdots.\]
Vergleicht man diese Entwickelung mit \Go{de-q-F12-12-5}{(5.)}, so findet man
\[\begin{aligned}A &= cB'R',\\ AA &= c(AB')R'.\end{aligned}\]
Da die Form \(AB'\) von Null verschieden ist, und die Determinante von \(R'\) nicht verschwindet, so kann folglich \(A^2\) nicht gleich Null sein.

Nun erhält man aber aus der Gleichung \Go{de-q-F12-12-5}{(5.)}, indem man sie nach \(r\) differentiirt (\Go{de-F12-s4}{§. 4}, \Go{de-q-F12-4-3}{(3.)})
\[-(rE-R)^{-2} = -\alpha A(r-a)^{-\alpha-1}+\cdots,\]
indem man sie aber mit sich selbst zusammensetzt,
\[(rE-R)^{-2} = A^2(r-a)^{-2\alpha}+\cdots.\]
Da \(A^2\) nicht verschwindet, so zeigt die Vergleichung der Exponenten der Anfangsglieder, dass
\[-2\alpha = -\alpha-1, \quad \alpha = 1\]
ist (Vgl. \emph{Weierstrass, B. M.} 1858, S. 215).

VII. \emph{Die charakteristische Function einer reellen orthogonalen Form hat lauter einfache Elementartheiler.}

Alle Sätze, die hier über die charakteristische Function einer orthogonalen Form entwickelt sind, gelten auch von der Determinante der Schaar \(rQ-P\), wo \(P\) und \(Q\) irgend zwei orthogonale Formen bedeuten.

Ist in der Formel \Go{de-q-F12-11-9}{(9.)}, \Go{de-F12-s11}{§. 11} die symmetrische Form \(S = E\) und die Substitution \(U\) eine eigentliche reelle orthogonale Substitution, so kann man, wie ich im nächsten Paragraphen zeigen werde, für \(G\) eine reelle orthogonale Form nehmen. Dann sind auch \(U_1\) und \(U_2\) reelle Formen, und mithin ist auch \(T_2\) reell. Da ferner die charakteristische Function der Form \(U_1\) der Variabeln \(x_\mu\), \(y_\mu\) \((\mu = 1, \ldots m)\) gleich \((r+1)^m\) ist, und in \(m\) einfache Elementartheiler zerfällt, so ist \(U_1\) der Form \(-E_1\) ähnlich, es giebt also eine Substitution \(P_1\), welche der Gleichung \(P_1^{-1}(-E_1)P_1 = U_1\) genügt, und daher ist \(U_1 = -E_1\) und folglich nach Formel \Go{de-q-F12-11-8}{(8.)}, \Go{de-F12-s11}{§. 11}. \(T_1 = 0\). Demnach ist
\[T_h = G'((2hH_1)^{-1}+T_2)G,\] \NFolio{F12}{54}wo man für \(H_1\) eine reelle Form wählen kann. Setzt man also
\[G'(2H_1)^{-1}G = H, \quad G'T_2G = T,\]
so sind \(H\) und \(T\) reelle alternirende Formen, und es ist
\[R = \lim \frac{h(E-T)-H}{h(E+T)+H}. \tag{6.}\]

\Head{\SecMark{F12-s13}{§ 13. Aehnliche orthogonale Formen}§. 13. Aehnliche orthogonale Formen.}
Sei \(A\) eine Form, deren charakteristische Function \(\varphi(r)\) für mehr als einen Werth verschwindet, sei \(a\) eine \(m\)-fache Wurzel der Gleichung \(\varphi(r) = 0\), sei \((r-a)^m = \varphi_1(r)\) und \(\varphi(r) = \varphi_1(r)\varphi_2(r)\). Sei \(\psi(A) = 0\) die Gleichung niedrigsten Grades, der \(A\) genügt, sei \(a\) eine \(k\)-fache Wurzel der Gleichung \(\psi(r) = 0\), sei \((r-a)^k = \psi_1(r)\) und \(\psi(r) = \psi_1(r)\psi_2(r)\). Dann ist in der Entwickelung nach aufsteigenden Potenzen von \(r-a\)\FA{q-F12-13-1}
\[(rE-A)^{-1} = \sum A_\lambda(r-a)^{\lambda-1} \tag{1.}\]
nach \Go{de-F12-s3}{§. 3} das Anfangsglied gleich \(A_{-k+1}(r-a)^{-k}\). Da die Coefficienten dieser Reihe nach \Go{de-F12-s3}{§. 3}, IX. ganze Functionen von \(A\) sind, so sind sie mit \(A\) und unter einander vertauschbar. Setzt man beide Seiten der Gleichung \Go{de-q-F12-13-1}{(1.)} mit \(rE-A = (r-a)E-(A-aE)\) zusammen, so erhält man
\[E = \sum(A_\lambda-A_{\lambda+1}(A-aE))(r-a)^\lambda\]
und daher\FA{q-F12-13-2}
\[A_\lambda = A_{\lambda+1}(A-aE) \qquad (\lambda \gtrless 0), \tag{2.}\]
\[A_0-E = A_1(A-aE). \tag{3.}\]
Durch wiederholte Anwendung derselben ergiebt sich, falls \(\lambda\) eine positive Zahl ist,\FA{q-F12-13-4}
\[A_{-\lambda} = A_0(A-aE)^\lambda, \tag{4.}\]
\[A_0-E = A_\lambda(A-aE)^\lambda \tag{5.}\]
und mithin
\[A_\lambda A_{-\lambda} = A_\lambda A_0(A-aE)^\lambda = A_0A_\lambda(A-aE)^\lambda = A_0(A_0-E).\]
Setzt man \(\lambda = k\) (oder \(> k\)), so ist \(A_{-k} = 0\) und daher \Fn{Die folgende Untersuchung der Form \(A_0\) lässt sich auch mit Hülfe der Formel \Go{de-q-F12-3-4}{(4.)} \Go{de-F12-s3}{§. 3} sehr einfach durchführen.}\FA{q-F12-13-6}
\[A_0^2-A_0 = 0. \tag{6.}\]
In der Reihe \Go{de-q-F12-13-1}{(1.)} sind die Coefficienten der negativen Potenzen \(A_{-k+1}, \ldots A_0\) sämmtlich von Null verschieden. Denn wäre einer derselben Null, so \NFolio{F12}{55}müssten nach \Go{de-q-F12-13-2}{(2.)} auch die vorhergehenden sämmtlich verschwinden. Ist nun \(\psi_0(A_0) = 0\) die Gleichung niedrigsten Grades, der \(A_0\) genügt, so ist \(\psi_0(r)\) nach Gleichung \Go{de-q-F12-13-6}{(6.)} ein Divisor von \(r(r-1)\). Da nicht \(A_0 = 0\) ist, so ist auch nicht \(\psi_0(r) = r\). Nach \Go{de-q-F12-13-4}{(4.)} ist ferner
\[0 = A_{-k} = A_0(A-aE)^k.\]
Wäre also \(\psi_0(r) = r-1\), also \(A_0-E = 0\), so wäre \((A-aE)^k = 0\) und folglich wäre nach \Go{de-F12-s3}{§. 3}, VI. die charakteristische Function von \(A-aE\) gleich \(r^n\) und die von \(A\) gleich \((r-a)^n\), während vorausgesetzt ist, dass \(\varphi(r)\) für mehr als einen Werth verschwindet. Mithin ist \Go{de-q-F12-13-6}{(6.)} die Gleichung niedrigsten Grades, der \(A_0\) genügt.

Da die Coefficienten der Reihe \Go{de-q-F12-13-1}{(1.)} ganze Functionen von \(A\) sind, so sei \(A_0 = f(A)\). Dann ist \(A_{-k} = f(A)(A-aE)^k = 0\), während für \(\varkappa < k\) die Form \(A_{-\varkappa} = f(A)(A-aE)^\varkappa\) nicht verschwindet. Es ist also \(f(r)(r-a)^k\) durch \(\psi(r) = (r-a)^k\psi_2(r)\) theilbar, und folglich \(f(r)\) durch \(\psi_2(r)\). Dagegen ist \(f(a)\) nicht Null, weil sonst auch für \(\varkappa < k\) die Function \(f(r)(r-a)^\varkappa\) durch \(\psi(r)\) theilbar wäre. Da \(\varphi_2(r)\) für die nämlichen Werthe Null ist, wie \(\psi_2(r)\), so verschwindet \(f(r)\) für die Wurzeln der Gleichung \((n-m)\)\textsuperscript{ten} Grades \(\varphi_2(r) = 0\), aber nicht für die Wurzel \(a\) der Gleichung \(m\)\textsuperscript{ten} Grades \(\varphi_1(r) = 0\). Nach \Go{de-F12-s3}{§. 3}, II. ist daher die charakteristische Function \(\varphi_0(r)\) der Form \(A_0 = f(A)\) genau durch die \((n-m)\)\textsuperscript{te} Potenz von \(r\) theilbar. Nun verschwindet aber \(\varphi_0(r)\) nur für Werthe, für welche auch \(\psi_0(r) = 0\) ist, also nur für \(r = 0\) und 1. Folglich ist \(\varphi_0(r) = (r-1)^mr^{n-m}\), also \(f(a) = 1\). Die Determinante der Form \(rE-A_0\) ist demnach durch \(r^{n-m}\) theilbar, ihre ersten Unterdeterminanten aber nach dem Bildungsgesetze von \(\psi_0(r) = (r-1)r\) sämmtlich durch \(r^{n-m-1}\). Mithin sind ihre zweiten Unterdeterminanten alle durch \(r^{n-m-2}\) theilbar u. s. w., und folglich ist in der Determinante von \(A_0\) der höchste Grad nicht verschwindender Unterdeterminanten gleich \(m\). Ebenso lässt sich zeigen, dass dieser Grad in der Determinante von \(E-A_0\) gleich \(n-m\) ist. Daher sind \(A_0\) und \(E-A_0\) den Formen
\[E_1 = \sum_1^m x_\mu y_\mu, \quad E_2 = \sum_{m+1}^n x_\nu y_\nu\]
äquivalent oder lassen sich auf die Gestalt
\[\begin{aligned}A_0 &= \sum_1^m(p_{1\mu}x_1+\cdots+p_{n\mu}x_n)(q_{\mu 1}y_1+\cdots+q_{\ n}y_n),\\ E-A_0 &= \sum_{m+1}^n(p_{1\nu}x_1+\cdots+p_{n\nu}x_n)(q_{\nu 1}y_1+\cdots+q_{\nu n}y_n)\end{aligned}\text{\Sic{f128}}\]
bringen. Durch Addition dieser Gleichungen erhält man, wenn man
\[\sum p_{\alpha\beta}x_\alpha y_\beta = P, \quad \sum q_{\alpha\beta}x_\alpha y_\beta = Q\]
setzt,
\[E = PQ, \quad Q = P^{-1}.\] \NFolio{F12}{56}Folglich ist
\[A_0 = PE_1P^{-1}, \quad E-A_0 = PE_2P^{-1}.\]
Da \(A\) mit \(A_0\) vertauschbar ist, so ist auch nach \Go{de-F12-s7}{§. 7}, II.
\[B = P^{-1}AP\]
mit
\[E_1 = P^{-1}A_0P, \quad E_2 = P^{-1}(E-A_0)P\]
vertauschbar. Von den Formen
\[E_1B = B_1, \quad E_2B = B_2\]
enthält daher nach \Go{de-F12-s5}{§. 5}, II. die erste nur die Variabeln \(x_\mu\), \(y_\mu\) \((\mu = 1, \ldots m)\), die andere nur \(x_\nu\), \(y_\nu\) \((\nu = m+1, \ldots n)\). Mithin ist
\[B = EB = (E_1+E_2)B = E_1B+E_2B\]
eine zerlegbare Form. Nun ist aber
\[\begin{aligned} B_1 &= E_1B = P^{-1}A_0PP^{-1}AP = P^{-1}A_0AP, \\ B_2 &= E_2B = P^{-1}(E-A_0)PP^{-1}AP = P^{-1}(E-A_0)AP. \end{aligned}\]
Daher ist die charakteristische Function von \(B_1\) gleich der von \(A_0A = Af(A)\). Da \(rf(r)\) für die Wurzeln der Gleichung \(\varphi_2(r) = 0\) verschwindet, für \(r = a\) aber gleich \(a\) ist, so ist folglich
\[|rE-B_1| = (r-a)^m r^{n-m}.\]
Da ferner \(rE-B_1\) in \((rE_1-B_1)+rE_2\) zerlegbar ist, so ist
\[|rE-B_1| = |rE_1-B_1||rE_2| = |rE_1-B_1|r^{n-m}\]
und daher
\[|rE_1-B_1| = (r-a)^m = \varphi_1(r).\]

Die charakteristische Function von \(B\) ist ebenso wie die der ähnlichen Form \(A\) gleich \(\varphi(r)\). Da nun \(B\) in \(B_1+B_2\) zerlegbar ist, so ist
\[\varphi(r) = \varphi_1(r)\varphi_2(r) = |rE_1-B_1||rE_2-B_2|\]
und daher
\[|rE_2-B_2| = \varphi_2(r).\]
Ist speciell \(A_0\) eine symmetrische Form, so kann man (nach dem bekannten Satze über die Zerlegung einer quadratischen Form in eine Summe von Quadraten)
\[\begin{aligned} A_0 &= \sum(p_{1\mu}x_1+\cdots+p_{n\mu}x_n)(p_{1\mu}y_1+\cdots+p_{n\mu}y_n), \\ E-A_0 &= \sum(p_{1\nu}x_1+\cdots+p_{n\nu}x_n)(p_{1\nu}y_1+\cdots+p_{n\nu}y_n) \end{aligned}\] \NFolio{F12}{57}setzen. Demnach ist \(P^{-1} = Q = P'\), also \(P\) eine orthogonale Substitution. Ist \(A_0\) reell, so kann man auch \(P\) reell wählen. Denn da man eine quadratische Form, in deren Determinante \(m\) der höchste Grad nicht verschwindender Unterdeterminanten ist, stets in eine Summe von \(m\) reellen positiven oder negativen Quadraten verwandeln kann, so kann man \(P\) so wählen, dass
\[p_{1\mu}, \quad p_{2\mu}, \quad \ldots \quad p_{n\mu}\]
für die Werthe von \(\mu\), für die sie nicht alle reell sind, sämmtlich rein imaginär werden. Da aber \(P\) eine orthogonale Form ist, so ist dies unmöglich, weil sonst nicht
\[p_{1\mu}^2+\cdots+p_{n\mu}^2 = 1\]
sein würde.

Ist \(A\) eine orthogonale Form \(R\), für welche die Determinante von \(E+R\) verschwindet, und \(a = -1\), so folgt aus der Gleichung\FA{q-F12-13-7}
\[\frac{E}{rE-R} = \sum A_\lambda(r+1)^{\lambda-1} \tag{7.}\]
durch Uebergang zu den conjugirten Formen
\[\frac{E}{rE-R'} = \sum A'_\lambda(r+1)^{\lambda-1}.\]
Nun kann man \(r\) so nahe an \(-1\) nehmen, dass auch \(\frac{1}{r}\) in der Umgebung dieser Stelle liegt. Ersetzt man \(r\) durch \(\frac{1}{r}\) und erweitert links mit \(R\), so erhält man
\[\frac{R}{R-rE} = \sum A'_\lambda(r+1)^{\lambda-1}r^{-\lambda}.\]
oder
\[\frac{E}{r}-\frac{E}{rE-R} = \sum A'_\lambda(r+1)^{\lambda-1}r^{-\lambda-1}.\]
Ist \(\lambda\) eine negative Zahl \(-\varkappa\), oder eine positive Zahl, so kommt in der Entwicklung von \((r+1)^{-\varkappa-1}r^{\varkappa-1}\) oder \((r+1)^{\lambda-1}r^{-\lambda-1}\) nach aufsteigenden Potenzen von \(r+1\) die \((-1)\)\textsuperscript{te} Potenz nicht vor. Ist \(\lambda = 0\), so fängt die Entwicklung von \(\frac{1}{r(r+1)}\) mit \(-\frac{1}{r+1}\) an. Durch Vergleichung der letzten Entwicklung mit \Go{de-q-F12-13-7}{(7.)} ergiebt sich daher \(A'_0 = A_0\). Mithin ist \(A_0\) eine symmetrische Form, und man kann für \(P\) eine orthogonale Substitution wählen. Eine orthogonale Form \(R\), deren charakteristische Function für \(r = -1\) verschwindet, \NFolio{F12}{58}kann also durch eine orthogonale Substitution \(P\) in zwei zerlegt werden, von deren charakteristischen Functionen die eine für \(r = -1\) nicht Null ist, die andere nur für \(r = -1\) verschwindet. In der Formel \Go{de-q-F12-11-9}{(9.)}, \Go{de-F12-s11}{§. 11} kann man daher, falls \(S = E\) und \(U = R\) ist, für \(G\) eine orthogonale Substitution wählen.

Mit Hülfe dieser Entwicklungen will ich nun über zwei ähnliche orthogonale Formen \(R\) und \(S\) einen Satz herleiten, der für reelle Formen bereits von Herrn \emph{Schläfli} angegeben ist (dieses Journal Bd. 65, S. 185). Ist die Determinante von \(E+R\), also auch die von \(E+S\) nicht Null, so kann man zwei alternirende Formen \(T\) und \(U\) so bestimmen, dass
\[R = \frac{E-T}{E+T}, \quad S = \frac{E-U}{E+U}\]
ist. Nach der Voraussetzung sind die beiden Schaaren
\[rE-\frac{E-T}{E+T}, \quad rE-\frac{E-U}{E+U}\]
und daher auch die ihnen äquivalenten Schaaren
\[r(E+T)-(E-T), \quad r(E+U)-(E-U)\]
einander äquivalent. Da diese Schaaren aber conjugirte Grundformen haben, so können sie nach \Go{de-F12-s6}{§. 6}, \Go{de-F12-s1}{1}. durch cogrediente Substitutionen in einander transformirt werden, oder es kann \(G\) so bestimmt werden, dass
\[G'(r(E+T)-(E-T))G = r(E+U)-(E-U),\]
also für \(r = -1\)
\[G'G = E\]
ist. Demnach ist \(G\) eine orthogonale Substitution.

Verschwindet aber die Determinante von \(rE-R\), also auch die von \(rE-U\)\Sic{f129}, für \(r = -1\) von der \(m\)\textsuperscript{ten} Ordnung, so kann man zwei orthogonale Substitutionen \(P\) und \(Q\) so bestimmen, dass
\[P'RP = R_1+R_2, \quad Q'SQ = S_1+S_2\]
ist, wo \(R_1\) und \(S_1\) ähnliche orthogonale Formen der Variabeln \(x_\mu\), \(y_\mu\) \((\mu = 1, \ldots m)\) sind, deren charakteristische Function nur für \(r = -1\) verschwindet, \(R_2\) und \(S_2\) aber solche der Variabeln \(x_\nu\), \(y_\nu\) \((\nu = m+1, \ldots n)\) sind, deren charakteristische Function nicht für \(r = -1\) Null ist. Mithin giebt es zwei orthogonale Substitutionen \(G_1\) und \(G_2\), deren erste \(-R_1\) in \(-S_1\) und deren andere \(R_2\) in \(S_2\) transformirt. Setzt man also \(P(G_1+G_2)Q^{-1} = G\), so ist \(G'RG = S\) und \(G\) als Product von drei orthogonalen Formen wieder eine solche.

\emph{Sind zwei orthogonale Formen ähnlich, so sind sie auch congruent und können durch orthogonale Substitutionen in einander transformirt werden.}

\NFolio{F12}{59}\Head{\SecMark{F12-s14}{§ 14. Complexe Zahlen}§. 14. Complexe Zahlen.}
Aus dem Algorithmus der Zusammensetzung von Formen, d. h. von Systemen aus \(n^2\) Grössen, die nach \(n\) Zeilen und \(n\) Colonnen geordnet sind, kann man unzählig viele andere Algorithmen herleiten. Mehrere unabhängige Formen \(E\), \(E_1\), \(\ldots\) \(E_m\) bilden ein \emph{Formensystem}, wenn sich die Producte von je zweien derselben aus den Formen des Systems linear zusammensetzen lassen. Ist dann \(A = \sum a_\varkappa E_\varkappa\) und \(B = \sum b_\varkappa E_\varkappa\), so lässt sich \(AB\) auf die Gestalt \(\sum c_\varkappa E_\varkappa\) bringen. Besonders bemerkenswerth sind solche Systeme reeller Formen, bei denen die Determinante von \(\sum a_\varkappa E_\varkappa\) für reelle Werthe\Fn{Statt der Realitätsbedingung können auch andere Beschränkungen für die Coefficienten aufgestellt werden, z. B., dass sie ganze Zahlen oder ganze, ganzzahlige Functionen gewisser Irrationalitäten sind.} von \(a\), \(a_1\), \(\ldots\) \(a_m\) nicht verschwinden kann, ohne dass diese Coefficienten sämmtlich Null sind. In diesem Falle heisst die Form \(\sum a_\varkappa E_\varkappa\) ein \emph{Zahlencomplex} oder auch eine \emph{complexe Zahl}, \(E\), \(E_1\), \(\ldots\) \(E_m\) heissen die \emph{Einheiten}, und die Determinante der Form die \emph{Norm} der complexen Zahl. Da die Norm eines Productes gleich dem Producte der Normen der Factoren ist, so kann unter den gemachten Voraussetzungen ein Product nicht verschwinden, ohne dass einer seiner Factoren Null ist.

Umgekehrt kann man auch diese Eigenschaft als Definition eines Systems complexer Zahlen benutzen. Denn sei \(A = \sum a_\varkappa E_\varkappa\) eine Form des Systems, deren Determinante Null ist. Wenn dann \(\psi(A) = 0\) die Gleichung niedrigsten Grades ist, der \(A\) genügt, so verschwindet die charakteristische Function dieser Form und daher auch \(\psi(r)\) für \(r = 0\). Ist \(\psi(r) = r\chi(r)\), so gehört \(\chi(A)\) als ganze Function von \(A\) mit reellen Coefficienten dem betrachteten Formensysteme an, und verschwindet nicht, weil \(\chi(r)\) von niedrigerem Grade ist als \(\psi(r)\). Dagegen ist \(A\chi(A) = \psi(A) = 0\). Hat nun das betrachtete Formensystem die Eigenschaft, dass ein Product nicht verschwinden kann, ohne dass einer der Factoren Null ist, so folgt aus dieser Gleichung, dass \(A = 0\) ist. Wenn also die Determinante einer Form des Systems Null ist, so muss die Form selbst verschwinden.

Es ist leicht alle möglichen Systeme complexer Zahlen zu construiren. Seien \(E\), \(E_1\), \(\ldots\) \(E_m\) die unabhängigen Einheiten eines solchen Systems, sei \(A = \sum a_\varkappa E_\varkappa\) irgend eine Zahl desselben und sei \(\psi(A) = 0\) die Gleichung niedrigsten Grades, der \(A\) genügt. Dann muss \(\psi(r)\) vom ersten oder \NFolio{F12}{60}zweiten Grade sein. Denn sonst könnte man \(\psi(r)\) und entsprechend \(\psi(A)=0\) in (reelle) Factoren des ersten oder zweiten Grades zerlegen, und es würde ein Product verschwinden, ohne dass einer der Factoren Null wäre (\emph{Hoüel, Théorie des quantités complexes, num.} 402). Ist \(\psi(r)\) vom ersten Grade, so ist \(\psi(A)=A-aE=0\), also \(A=aE\). Ist \(\psi(r)\) vom zweiten Grade, ohne in (reelle) Factoren ersten Grades zerlegbar zu sein, so ist
\[\psi(A)=A^2-2pA+(p^2+q^2)E=0,\]
also wenn man \(A=pE+qJ\) setzt, \(J^2=-E\). Man kann daher die Einheiten so ausgewählt denken, dass sie mit Ausnahme von \(E\) einzeln der Gleichung\FA{q-F12-14-1}
\[X^2=-E \tag{1.}\]
genügen. Dann ist das Quadrat der Determinante von \(X\) gleich \((-1)^n\), also ist, da die Coefficienten dieser Form als reell vorausgesetzt sind, \(n\) eine gerade Zahl, sobald \(m>0\) ist.

Ist \(m=1\) und \(J\) eine der Gleichung \Go{de-q-F12-14-1}{(1.)} genügende Form, so sind, da \(E\) und \(J\) vertauschbar sind, auch je zwei der Zahlen \(aE+bJ\) vertauschbar \emph{(gewöhnliche complexe Zahlen)}. Ein solches Formensystem ist z. B. für \(n=2\)
\[E=xy+x'y',\quad J=xy'-x'y.\]
Denn da \(E\) eine symmetrische und \(J\) eine alternirende Einheit ist, so ist die conjugirte Form von \(A=aE+bJ\) gleich \(A'=aE-bJ\), und daher ist
\[AA'=(a^2+b^2)E.\]
Mithin ist das Quadrat der Determinante von \(A\) gleich \((a^2+b^2)^2\), jene Determinante kann also nur verschwinden, wenn \(a=b=0\), also \(A=0\) ist. Ist \(a^2+b^2=1\), so ist die complexe Zahl \(aE+bJ\) eine orthogonale Form.

Sodann ergiebt sich aus Gleichung \Go{de-q-F12-14-1}{(1.)}, dass \(m\) nicht gleich 2 sein kann. Denn sonst müsste sich das Product \(E_1E_2\) durch die drei Einheiten \(E\), \(E_1\), \(E_2\) linear ausdrücken lassen,
\[E_1E_2=aE+bE_1+cE_2.\]
Durch Multiplication mit \(E_2\) würde sich folglich ergeben
\[-E_1=aE_2+bE_1E_2-cE\]
und daraus durch Elimination von \(E_1E_2\)
\[(ab-c)E+(b^2+1)E_1+(bc+a)E_2=0,\]
also wegen der Unabhängigkeit der drei Einheiten \(b^2+1=0\), während doch \(b\) eine reelle Zahl ist.

\NFolio{F12}{61}Sei nun \(m>2\) und seien \(E_\varkappa\) und \(E_\lambda\) zwei unter einander und von \(E\) unabhängige Einheiten, welche der Gleichung \Go{de-q-F12-14-1}{(1.)} genügen. Dann befriedigen die complexen Zahlen \(E_\varkappa+E_\lambda\) und \(E_\varkappa-E_\lambda\) ebenso, wie alle anderen, Gleichungen ersten oder zweiten Grades. Wegen der Unabhängigkeit der drei Einheiten \(E\), \(E_\varkappa\), \(E_\lambda\) können aber jene Gleichungen nicht vom ersten Grade sein. Seien daher
\[\begin{aligned}(E_\varkappa+E_\lambda)^2+a(E_\varkappa+E_\lambda)+bE&=0,\\(E_\varkappa-E_\lambda)^2+a'(E_\varkappa-E_\lambda)+b'E&=0\end{aligned}\]
die Gleichungen zweiten Grades, denen diese Formen genügen. Durch Addition derselben ergiebt sich zufolge der Gleichung \Go{de-q-F12-14-1}{(1.)}
\[(a+a')E_\varkappa+(a-a')E_\lambda+(b+b'-4)E=0,\]
also wegen der Unabhängigkeit der drei Einheiten \(a=a'=0\). Demnach reducirt sich die erste der obigen Gleichungen auf
\[(E_\varkappa+E_\lambda)^2+bE=0,\]
oder wenn man \(2-b=2s_{\varkappa\lambda}=2s_{\lambda\varkappa}\) setzt, auf
\[E_\varkappa E_\lambda+E_\lambda E_\varkappa=2s_{\varkappa\lambda}E.\]
Diese Gleichung bleibt, falls man \(s_{\varkappa\varkappa}=-1\) setzt, auch für \(\varkappa=\lambda\) gültig.

Sind nun \(u_1,\ldots u_m\) unbestimmte (reelle) Zahlen, und ist
\[U=\sum\limits_{\varkappa}{}_1^m u_\varkappa E_\varkappa\]
eine complexe Zahl, so kann
\[U^2=\sum u_\varkappa u_\lambda E_\varkappa E_\lambda=(\sum s_{\varkappa\lambda}u_\varkappa u_\lambda)E\]
nicht verschwinden, ohne dass \(u_1,\ldots u_m\) sämmtlich Null sind. Folglich ist die quadratische Form \(\sum s_{\varkappa\lambda}u_\varkappa u_\lambda\) eine definite Form von nicht verschwindender Determinante, und weil \(s_{\varkappa\varkappa}=-1\) ist, eine negative Form. Sie lässt sich daher durch eine (reelle) lineare Substitution
\[u_\varkappa=\sum\limits_{\lambda}a_{\varkappa\lambda}v_\lambda\]
in eine Summe von \(m\) negativen Quadraten verwandeln,
\[\sum s_{\varkappa\lambda}u_\varkappa u_\lambda=-\sum v_\lambda^2.\]
Setzt man nun\FA{q-F12-14-2}
\[J_\lambda=\sum\limits_{\varkappa}a_{\varkappa\lambda}E_\varkappa, \tag{2.}\]
so ist
\[U=\sum u_\varkappa E_\varkappa=\sum v_\lambda J_\lambda,\] \NFolio{F12}{62}demnach
\[U^2=(-\sum v_\lambda^2)E=\sum v_\varkappa v_\lambda J_\varkappa J_\lambda\]
und folglich
\[J_\varkappa^2=-E,\quad J_\varkappa J_\lambda=-J_\lambda J_\varkappa. \tag{3.}\]

Mit Hülfe dieser Gleichungen ist leicht zu zeigen, dass \(m\) nicht grösser als 3 sein kann. Denn sind \(J_1\), \(J_2\), \(J_\varkappa\) drei verschiedene der Einheiten \Go{de-q-F12-14-2}{(2.)}, so ist
\[\begin{gathered}(J_1J_2J_\varkappa)^2=J_1J_2(J_\varkappa J_1)J_2J_\varkappa=-J_1J_2(J_1J_\varkappa)J_2J_\varkappa\\=+J_1^2J_2J_\varkappa J_2J_\varkappa=-J_2J_\varkappa J_2J_\varkappa=+J_2^2J_\varkappa^2=E,\end{gathered}\]
mithin
\[(J_1J_2J_\varkappa+E)(J_1J_2J_\varkappa-E)=0,\]
und folglich, weil einer der beiden Factoren verschwinden muss,
\[J_1J_2J_\varkappa=\pm E,\]
woraus sich durch Multiplication mit \(J_\varkappa\)
\[J_1J_2=\mp J_\varkappa\]
ergiebt. Die Vorzeichen der Einheiten \(J_\varkappa(\varkappa=3,\penalty300 4,\penalty300 \ldots m)\), über welche noch beliebig verfügt werden kann, mögen so gewählt werden, dass in diesen Gleichungen das obere Vorzeichen gilt. Wäre dann \(m>3\), so würde \(J_1J_2=-J_3=-J_4\) sein, während doch \(J_3\) und \(J_4\) unabhängig sein sollen.

Der Fall \(m=3\) ist dagegen möglich. Denn die Einheiten
\[\begin{aligned}E&=xy+x_1y_1+x_2y_2+x_3y_3,\\J_1&=xy_1-x_1y+x_2y_3-x_3y_2,\\J_2&=xy_2-x_2y+x_3y_1-x_1y_3,\\J_3&=xy_3-x_3y+x_1y_2-x_2y_1\end{aligned}\]
genügen den Gleichungen
\[\begin{gathered}\begin{array}{ccc}J_1^2=-E,&J_2^2=-E,&J_3^2=-E,\\J_2J_3=-J_3J_2=-J_1,&J_3J_1=-J_1J_3=-J_2,&J_1J_2=-J_2J_1=-J_3,\end{array}\\J_1J_2J_3=E.\end{gathered}\]

Da ferner \(J_1\), \(J_2\), \(J_3\) alternirende Formen sind, so ist die conjugirte Form von \(A=aE+\sum a_\varkappa J_\varkappa\) gleich \(A'=aE-\sum a_\varkappa J_\varkappa\). Das Product beider ist
\[AA'=(aE)^2-(\sum a_\varkappa J_\varkappa)^2=a^2E-a_1^2J_1^2-\cdots-a_1a_2(J_1J_2+J_2J_1)-\cdots,\]
also
\[AA'=(\sum_0^3 a_\mu^2)E.\] \NFolio{F12}{63}Mithin ist das Quadrat der Determinante von \(A\) gleich \((\sum a_\mu^2)^4\), jene Determinante kann also nur verschwinden, wenn \(a_\mu=0\) \((\mu=0,\penalty300 1,\penalty300 2,\penalty300 3)\), also \(A=0\) ist. Ist \(\sum a_\mu^2=1\), so ist \(AA'=E\) und daher \(A\) eine orthogonale Form.

Wir sind also zu dem Resultate gelangt, dass ausser den reellen Zahlen \((m=0)\), den imaginären Zahlen \((m=1)\) und den Quaternionen \((m=3)\) keine andern complexen Zahlen in dem oben definirten Sinne existiren.

Zürich, im Mai 1877.

\selectlanguage{german}\frenchspacing
\UnitStart{F13}{1}{1878b. Adjungirte lineare Differentialausdrücke}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 85 (1878), pp.~185–213}
\NFolio{F13}{185}\ChapTitle{Ueber adjungirte lineare Differentialausdrücke.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
Bei seinen Untersuchungen über die zweite Variation der einfachen Integrale gelangte \emph{Jacobi} zu einigen Theoremen über lineare Differentialausdrücke, welche ausser von vielen andern namentlich von \emph{Hesse} (dieses Journal Bd. 54 S. 227) abgeleitet und weiter ausgeführt worden sind\Fn{Die ältere Literatur findet man bei \emph{Hesse} (l. c.), die neuere bei Herrn \emph{Mayer}, dieses Journal Bd. 69, S. 238. Vergl. ferner \emph{Horner}, Quarterly Journal No. 55, (1876, Oct.) S. 218.}. Die zum Theil umständlichen Rechnungen, welche diese Beweise erfordern, lassen sich ganz umgehen, indem man den Differentialausdruck, welchen man nach Herrn \emph{Fuchs} (dieses Journal Bd. 76 S. 183) den \emph{adjungirten} eines andern zu nennen pflegt, nicht durch seine formale Darstellung, sondern durch seine charakteristische Eigenschaft definirt, einen gewissen bilinearen Differentialausdruck zu einem vollständigen Differential zu machen. Auf diesem Wege ergeben sich auch leicht die zuerst von \emph{Clebsch} angegebenen Relationen zwischen den in die reducirte Form der zweiten Variation eingehenden Constanten, Relationen, welche \emph{Hesse} nur in einer wenig entwickelten Form aufgestellt hatte. Ich werde zuerst die erwähnten Sätze für gewöhnliche Differentialausdrücke ableiten, dann ihre Anwendung auf die Umformung der zweiten Variation kurz angeben, endlich einige jener Sätze auf partielle Differentialausdrücke ausdehnen.

\Head{\SecMark{F13-s1}{§ 1. Ueber die Zusammensetzung linearer Differentialausdrücke}§. 1. Ueber die Zusammensetzung linearer Differentialausdrücke.}
Sind \(A_0\), \(A_1\), \(\ldots\) \(A_n\) bestimmte (gegebene) Functionen, \(u\) aber eine unbestimmte Function von \(x\), so nenne ich den Ausdruck\FA{q-F13-1-1}
\[A_0u+A_1Du+A_2D^2u+\cdots+A_nD^nu\tag{1.}\]
einen (homogenen) linearen Differentialausdruck und bezeichne ihn mit \(A(u)\) oder auch kurz mit \(A\). Im letzteren Falle bedeutet also \(A\) den Ausdruck selbst, während es im ersteren ein Operationssymbol ist. Ersetzt man die Function \(u\) in dem Ausdruck \(A(u)\) durch einen linearen Differentialausdruck \(B(u)\), so erhält man wieder einen linearen Differentialausdruck \(A(B(u))\), \NFolio{F13}{186}welchen ich aus \(A\) und \(B\) (in dieser Reihenfolge) \emph{zusammengesetzt} nenne und mit \(AB(u)\) oder auch kurz mit \(AB\) bezeichne (Vgl. dieses Journal, Bd. 80, S. 321). Seine Ordnung ist die Summe der Ordnungen von \(A\) und \(B\).

I. \emph{Der Coefficient der höchsten Ableitung eines zusammengesetzten Differentialausdrucks ist das Product aus den Coefficienten der höchsten Ableitungen seiner Theile.}

Aus dieser einfachen Bemerkung ergeben sich eine Reihe von Folgerungen. Ein Differentialausdruck heisst (identisch) Null, wenn alle seine Coefficienten Null sind. Setzt man mehrere Differentialausdrücke zusammen, deren keiner Null ist, so erhält man wieder einen Differentialausdruck, der nicht verschwindet. Denn nach dem obigen Satze ist der Coefficient der höchsten Ableitung von Null verschieden. Wenn daher ein zusammengesetzter Differentialausdruck verschwindet, so muss einer seiner Theile Null sein. Ist \(AB=0\) und \(A\) nicht Null, so ist \(B=0\). Ist \(ABC=0\), und sind \(A\) und \(C\) nicht Null, so ist \(B=0\). Ist \(AC=BC\) (oder \(CA=CB\)) und ist \(C\) nicht Null, so ist \(A=B\). Ist z. B. \(DA=DB\) (wo \(D\) das Ableitungszeichen ist), so ist \(A=B\).

Ein linearer Differentialausdruck der unbestimmten Function \(u\), dessen Coefficienten lineare Differentialausdrücke einer andern unbestimmten Function \(v\) sind, heisst ein \emph{bilinearer Differentialausdruck} und wird mit \(A(u,v)\) bezeichnet. Er heisst \emph{symmetrisch}, wenn \(A(u,\penalty300 v)=A(v,\penalty300 u)\), \emph{alternirend}, wenn \(A(u,\penalty300 v)=-A(v,\penalty300 u)\) ist. Die Summe der Ordnungen der Ableitungen von \(u\) und \(v\), die in einem bestimmten Gliede von \(A(u,v)\) mit einander multiplicirt sind, wird die \emph{Dimension} dieses Gliedes genannt.

\Head{\SecMark{F13-s2}{§ 2. Definition adjungirter linearer Differentialausdrücke}§. 2. Definition adjungirter linearer Differentialausdrücke.}
Bezeichnet \(A(u)\) den Differentialausdruck \Go{de-q-F13-1-1}{(1.)}, so heisst\FA{q-F13-2-2}
\[(A_0u)-D(A_1u)+D^2(A_2u)-\cdots+(-1)^nD^n(A_nu)\tag{2.}\]
der \emph{adjungirte Differentialausdruck} von \(A\) und wird im Folgenden stets mit \(A'(u)\) oder \(A'\) bezeichnet werden. Wir werden indessen von dieser Definition wenig Gebrauch machen, sondern den adjungirten Differentialausdruck durch eine charakteristische Eigenschaft desselben definiren, die wir, da sie die Grundlage der folgenden Untersuchungen bildet, kurz ableiten wollen.

Zum Ausgangspunkte nehmen wir die bekannte leicht zu verificirende Formel:\NFolio{F13}{187}
\[D\sum\limits_{\lambda}{}_0^{\nu-1}(-1)^{\nu-1-\lambda}D^{\lambda}u\ldotp D^{\nu-1-\lambda}v=vD^{\nu}u-u(-1)^{\nu}D^{\nu}v,\tag{\(\alpha\).}\]
auf welcher die Methode der partiellen Integration beruht. Der Differentialausdruck \(vD^{\nu}u-u(-1)^{\nu}D^{\nu}v\) ist also das vollständige Differential eines bilinearen Differentialausdrucks
\[P_{\nu}(u,v)=\sum\limits_{\lambda}{}_0^{\nu-1}(-1)^{\nu-1-\lambda}D^{\lambda}u\ldotp D^{\nu-1-\lambda}v,\tag{\(\beta\).}\]
dessen Glieder alle von der \((\nu-1)\)\textsuperscript{ten} Dimension sind und abwechselnd die Coefficienten \(+1\) und \(-1\) haben. Ersetzt man \(v\) in (\(\alpha\).) durch das Product \(A_{\nu}v\), so erhält man
\[v(A_{\nu}D^{\nu}u)-u((-1)^{\nu}D^{\nu}(A_{\nu}v))=DP_{\nu}(u,A_{\nu}v).\tag{\(\gamma\).}\]
Wird der bilineare Differentialausdruck \(P_{\nu}(u,A_{\nu}v)\), der sowohl in Bezug auf \(u\), als auch in Bezug auf \(v\) von der \((\nu-1)\)\textsuperscript{ten} Ordnung ist, nach den Ableitungen von \(u\) und \(v\) geordnet, so ist die höchste vorkommende Dimension die \((\nu-1)\)\textsuperscript{te} und die Glieder dieser Dimension haben abwechselnd die Coefficienten \(+A_{\nu}\) und \(-A_{\nu}\).

Der Differentialausdruck\FA{q-F13-2-3}
\[\sum\limits_{\nu}{}_1^nP_{\nu}(u,A_{\nu}v)=\sum\limits_{\nu}{}_1^n\sum\limits_{\lambda}{}_0^{\nu-1}(-1)^{\nu-1-\lambda}D^{\lambda}u\ldotp D^{\nu-1-\lambda}(A_{\nu}v)=\sum\limits_{\lambda,\mu}(-1)^{\mu}D^{\lambda}u\ldotp D^{\mu}(A_{\lambda+\mu+1}v)\tag{3.}\]
soll der den Ausdruck \(A(u)\) \emph{begleitende bilineare Differentialausdruck} genannt\Fn{Sind die Coefficienten von \(A\) in einem gewissen Bereiche eindeutige Functionen der complexen Variabeln \(x\), so erfahren \(n\) unabhängige Integrale \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) der Differentialgleichung \(A=0\), wenn \(x\) eine innerhalb dieses Bereiches liegende geschlossene Curve durchläuft, eine lineare Substitution mit constanten Coefficienten. Es lassen sich dann \(n\) unabhängige Integrale \(v_0\), \(v_1\), \(\ldots\) \(v_{n-1}\) der Differentialgleichung \(A'=0\) so bestimmen, dass sie auf diesem Wege die transponirte Substitution erfahren, also den Grössen \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) contragredient sind (dieses Journal Bd. 76 S. 194 und S. 267). Aus diesem Grunde wird \(A'\) der zugehörige oder adjungirte Ausdruck von \(A\) genannt. (Aus dieser Bemerkung ergeben sich z. B. ohne weiteres die Sätze, welche Herr \emph{Jürgens}, dieses Journal Bd. 80, S. 150 über die Fundamentalsysteme adjungirter Differentialgleichungen abgeleitet hat.) Der Ausdruck \(A(u,v)\) ist demnach denjenigen algebraischen Gebilden zu vergleichen, welche Herr \emph{Aronhold} Zwischenformen, Herr \emph{Sylvester} Concomitanten genannt hat. Daher nenne ich ihn den begleitenden bilinearen Differentialausdruck.} und mit \(A(u,v)\) bezeichnet werden. Er ist in Bezug auf \(u\) und \(v\) von der \((n-1)\)\textsuperscript{ten} Ordnung und die höchste vorkommende Dimension ist ebenfalls \emph{nur} die \((n-1)\)\textsuperscript{te}. Die Glieder der \((n-1)\)\textsuperscript{ten} Dimension haben abwechselnd die Coefficienten \(+A_n\) und \(-A_n\). Die Coefficienten sowohl von \(A'(u)\) als auch von \(A(u,v)\) sind lineare Differentialausdrücke der Coefficienten von \(A(u)\).

\NFolio{F13}{188}Summirt man die Gleichung (\(\gamma\).) nach \(\nu\), so erhält man zwischen den Differentialausdrücken \Go{de-q-F13-1-1}{(1.)}, \Go{de-q-F13-2-2}{(2.)} und \Go{de-q-F13-2-3}{(3.)} die Relation\Fn{\emph{Jacobi}, dieses Journal Bd. 32, S. 189.}\FA{q-F13-2-4}
\[vA(u)-uA'(v)=DA(u,v).\tag{4.}\]
Wenn umgekehrt \(A(u)\) und \(B(u)\) zwei solche Differentialausdrücke sind, dass \(vA(u)-uB(v)\) die Ableitung eines bilinearen Differentialausdrucks \(C(u,v)\) ist, so ist \(B(u)=A'(u)\) und \(C(u,\penalty300 v)=A'(u,\penalty300 v)\)\Sic{f130}. Denn subtrahirt man die Gleichung \Go{de-q-F13-2-4}{(4.)} von der Gleichung
\[vA(u)-uB(v)=DC(u,v),\]
so erhält man
\[u(A'(v)-B(v))=D(C(u,v)-A(u,v)).\tag{\(\delta\).}\]
Denkt man sich für \(v\) irgend eine bestimmte Function gesetzt, so ist \(C(u,\penalty300 v)-A(u,\penalty300 v)\) ein homogener linearer Differentialausdruck von \(u\). Wäre er nicht identisch Null, sondern wäre die höchste Ableitung von \(u\), welche in ihm wirklich vorkommt, die \(m\)\textsuperscript{te}, so wäre die höchste Ableitung von \(u\), welche in seiner Ableitung wirklich vorkommt, die \((m+1)\)\textsuperscript{te}, also nach Gleichung (\(\delta\).) \(m+1=0\), während doch \(m\) nicht negativ sein kann.

\Head{\SecMark{F13-s3}{§ 3. Die Reciprocität adjungirter Differentialausdrücke}§. 3. Die Reciprocität adjungirter Differentialausdrücke.}
Aus der charakteristischen Eigenschaft \Go{de-q-F13-2-4}{(4.)}, durch welche wir von nun an den adjungirten Differentialausdruck definiren können, lassen sich alle seine Eigenschaften mit Leichtigkeit ablesen. Unmittelbar folgt aus derselben der \emph{Lagrange}sche Satz, dass der adjungirte Ausdruck von \(A'\) gleich \(A\) ist.

Geht ferner durch Einführung einer neuen unabhängigen Variabeln \(x'\) an Stelle von \(x\) der Ausdruck \(A\) in (den linearen Differentialausdruck) \(P\), \(A'\) in \(Q\) und \(A(u,v)\) in \(R(u,v)\) über, so ist
\[vP(u)-uQ(v)=\frac{dR(u,v)}{dx'}\frac{dx'}{dx},\]
oder wenn man mit \(\frac{dx}{dx'}\) multiplicirt und \(v\) durch \(v\frac{dx'}{dx}\) ersetzt:
\[vP(u)-uQ\left(v\frac{dx'}{dx}\right)\frac{dx}{dx'}=\frac{d}{dx'}R\left(u,v\frac{dx'}{dx}\right).\]
Der adjungirte Differentialausdruck von \(P(u)\) ist daher \(Q\left(u\frac{dx'}{dx}\right)\frac{dx}{dx'}\), der begleitende bilineare Differentialausdruck \(R\left(u,v\frac{dx'}{dx}\right)\).

\NFolio{F13}{189}Ist \(B\) ein linearer Differentialausdruck, \(B'\) der adjungirte, \(B(u,v)\) der begleitende bilineare Ausdruck, so ist
\[vB(u)-uB'(v)=DB(u,v).\]
Ersetzt man \(v\) durch \(A'(v)\), so erhält man
\[A'(v)\ldotp B(u)-uB'A'(v)=DB(u,A'(v)).\]
Ersetzt man in der Gleichung \Go{de-q-F13-2-4}{(4.)} \(u\) durch \(B(u)\), so findet man
\[vAB(u)-B(u)\ldotp A'(v)=DA(B(u),v).\]
Durch Addition dieser Gleichungen ergiebt sich
\[vAB(u)-uB'A'(v)=D[A(B(u),v)+B(u,A'(v))].\]
Daraus folgt:

I. \emph{Ist \(P=AB\), so ist \(P'=B'A'\) und}
\[P(u,v)=A(B(u),v)+B(u,A'(v)).\]
Durch wiederholte Anwendung dieses Satzes findet man das allgemeinere Ergebniss, dass der adjungirte Ausdruck von \(ABC\ldots\) gleich \(\ldots C'B'A'\) ist.

II. \emph{Ist ein Differentialausdruck aus mehreren zusammengesetzt, so ist der adjungirte Ausdruck aus den adjungirten in der umgekehrten Reihenfolge zusammengesetzt.}

Weil ich mich vielfach auf diesen Satz beziehen werde, will ich ihn den \emph{Reciprocitätssatz} nennen. (Vgl. dieses Journal, Bd. 76, S. 263 und S. 277; Bd. 77, S. 257; Bd. 80, S. 328.)

Sowohl aus der charakteristischen Gleichung \Go{de-q-F13-2-4}{(4.)} als auch aus der formalen Darstellung \Go{de-q-F13-2-2}{(2.)} und \Go{de-q-F13-2-3}{(3.)} ist unmittelbar ersichtlich der Satz von \emph{Hesse} (dieses Journal, Bd. 54, S. 232):

III. \emph{Der adjungirte lineare (und der begleitende bilineare) Differentialausdruck einer Summe ist gleich der Summe der adjungirten linearen (und der begleitenden bilinearen) Differentialausdrücke der einzelnen Summanden.}

Mit Hülfe des Reciprocitätssatzes und des \emph{Hesse}schen Satzes ist es leicht, zu einem Differentialausdruck, in welcher Form er auch gegeben sein mag, den adjungirten zu bestimmen. Der adjungirte Ausdruck von \(au\), wo \(a\) eine bestimmte Function von \(x\) bedeutet, ist \(au\), der von \(Du\) ist \(-Du\). Daher ist der adjungirte Ausdruck von \(a\ldotp A(u)\) gleich \(A(au)\)\Sic{f131} und der von \(DA(u)\) gleich \(-AD(u)\)\Sic{f132}.

Zu einem bilinearen Differentialausdruck \(A(u,v)\) kann man auf zwei verschiedene Weisen den adjungirten bilden, entweder indem man \(v\) als \NFolio{F13}{190}unbestimmte Function betrachtet, und für \(u\) einen bestimmten Werth gesetzt denkt, oder indem man \(u\) als unbestimmt ansieht. In dem ersteren Sinne sei \(A'(u,v)\) der adjungirte Ausdruck von \(A(u,v)\). Denkt man sich dann in der Gleichung \Go{de-q-F13-2-4}{(4.)} für \(u\) eine bestimmte Function gesetzt, und berechnet zu beiden Seiten die adjungirten Ausdrücke, so erhält man die Formel\FA{q-F13-3-5}
\[vA(u)-A(uv)=-A'(u,Dv).\tag{5.}\]
Nimmt man darin für \(u\) ein Integral \(\frac{1}{c_0}\) der Differentialgleichung \(A(u)=0\), und ersetzt man \(v\) durch \(c_0v\), so findet man
\[A(v)=A'\left(\frac{1}{c_0},Dc_0v\right),\]
oder wenn man die Bezeichnung
\[A'\left(\frac{1}{c_0},v\right)=A_1(v)\]
einführt,
\[A(v)=A_1D(c_0v).\]
Auf dieselbe Weise kann man den Differentialausdruck \((n-1)\)\textsuperscript{ter} Ordnung \(A_1(v)\) auf die Gestalt
\[A_1(v)=A_2D(c_1v)\]
bringen, wo \(\frac{1}{c_1}\) ein Integral der Differentialgleichung \(A_1(v)=0\) und \(A_2(v)\) ein Differentialausdruck \((n-2)\)\textsuperscript{ter} Ordnung ist. Indem man so fortfährt, bringt man den Ausdruck \(A\) schliesslich auf die Form
\[A(u)=c_nDc_{n-1}Dc_{n-2}\ldots c_2Dc_1Dc_0u,\tag{6.}\]
in welcher er aus lauter Differentialausdrücken erster Ordnung zusammengesetzt ist. Nach dem Reciprocitätssatze ist der adjungirte Ausdruck dazu
\[A'(u)=(-1)^nc_0Dc_1Dc_2\ldots c_{n-2}Dc_{n-1}Dc_nu.\tag{7.}\]

\Head{\SecMark{F13-s4}{§ 4. Differentialausdrücke, die ihren adjungirten gleich sind}§. 4. Differentialausdrücke, die ihren adjungirten gleich sind.}
Nach dem Reciprocitätssatze ist der adjungirte Differentialausdruck von \(A'A(u)\) gleich \(A'A(u)\), und wenn \(a\) eine bestimmte Function von \(x\) ist, der von \(A'aA(u)\) gleich \(A'aA(u)\)\Fn{Der adjungirte Differentialausdruck von \(A'DA(u)\) ist \(-A'DA(u)\).}.

Sei umgekehrt \(P(u)\) ein beliebiger Differentialausdruck \(m\)\textsuperscript{ter} Ordnung, der seinem adjungirten gleich ist. Ist der Coefficient der höchsten Ableitung \NFolio{F13}{191}in \(P\) gleich \(p\), so ist er in \(P'\) gleich \((-1)^mp\). Soll also \(P=P'\) sein, so muss \(m\) gerade sein (\(=2n\)). Seien \(P_0(u)\), \(P_1(u)\), \(\ldots\) \(P_n(u)\) \(n+1\) beliebig gewählte Differentialausdrücke, \(P_{\nu}(u)\) von der \(\nu\)\textsuperscript{ten} Ordnung. Sei \(q\) der Coefficient von \(D^nu\) in \(P_n(u)\) und \(p_n\) durch die Gleichung
\[p=(-1)^nq^2p_n\]
bestimmt. Dann ist in dem Ausdruck \(P'_np_nP_n(u)\) der Coefficient von \(D^{2n}u\) gleich \(p\), und daher ist der Ausdruck
\[P(u)-P'_np_nP_n(u)\]
höchstens von der \((2n-1)\)\textsuperscript{ten} Ordnung. Da er aber seinem adjungirten gleich und folglich von gerader Ordnung ist, so kann er höchstens von der \((2n-2)\)\textsuperscript{ten} Ordnung sein (Vgl. \emph{Hesse}, dieses Journal, Bd. 54, S. 234). Sei \(p'\) der Coefficient von \(D^{2n-2}u\) in demselben, \(q'\) der von \(D^{n-1}u\) in \(P_{n-1}\) und
\[p'=(-1)^{n-1}q'^2p_{n-1},\]
so ist
\[P(y)-P'_np_nP_n(u)-P'_{n-1}p_{n-1}P_{n-1}(u)\text{\Sic{f133}}\]
ein Differentialausdruck der seinem adjungirten gleich und höchstens von der \((2n-4)\)\textsuperscript{ten} Ordnung ist. Indem man so weiter rechnet, bringt man zuletzt \(P\) auf die Form\Fn{In ähnlicher Weise kann man jeden Ausdruck, der seinem adjungirten entgegengesetzt gleich ist, auf die Form \[\pm P'_np_nDp_nP_n(u)\pm P'_{n-1}p_{n-1}Dp_{n-1}P_{n-1}(u)+\cdots\pm P'_0p_0Dp_0P_0(u)\] bringen (\emph{Jacobi}, dieses Journal, Bd. 32, S. 196).}\FA{q-F13-4-8}
\[P(u)=P'_np_nP_n(u)+P'_{n-1}p_{n-1}P_{n-1}(u)+\cdots+P'_0p_0P_0(u).\tag{8.}\]
Ist z. B. \(P_{\nu}(u)=D^{\nu}u\), also \(P'_{\nu}(u)=(-1)^{\nu}D^{\nu}u\), so erkennt man daraus, dass jeder Differentialausdruck, der seinem adjungirten gleich ist, auf die Form\FA{q-F13-4-9}
\[P(u)=p_0u-Dp_1Du+D^2p_2D^2u-\cdots+(-1)^nD^np_nD^nu\tag{9.}\]
gebracht werden kann (\emph{Jacobi}, dieses Journal, Bd. 17, S. 71).

Seit \emph{Jacobi} hat man nun umgekehrt jeden Ausdruck, von dem man beweisen wollte, dass er seinem adjungirten gleich ist, in dieser Form darzustellen gesucht. Da dies aber meistens nicht ohne weitläuftige Rechnungen möglich ist, und da überdies diese Form, wie schon ihre Verallgemeinerung \Go{de-q-F13-4-8}{(8.)} zeigt, nur ein unwesentliches Merkmal solcher Differentialausdrücke ist, so werde ich von derselben im folgenden keinen Gebrauch machen.

\NFolio{F13}{192}In der Form \Go{de-q-F13-4-8}{(8.)} oder \Go{de-q-F13-4-9}{(9.)} lässt sich ein Differentialausdruck, der seinem adjungirten gleich ist, durch rationale Operationen und durch Differentiation darstellen. Wichtiger dagegen ist die Entdeckung \emph{Jacobi}s, dass man jeden solchen Differentialausdruck mit Hülfe von Integrationen auf die Gestalt \(A'A(u)\), oder wenn es in reeller Form geschehen soll, auf die Gestalt \(A'aA(u)\) bringen kann.

Der \emph{Jacobi}sche Beweis dieses Theorems lässt sich mit Hülfe des Reciprocitätssatzes in folgender einfachen Weise darstellen:

Sei \(P(u)\) ein Ausdruck \(2n\)\textsuperscript{ter} Ordnung, der seinem adjungirten gleich ist, \(P(u,v)\) der begleitende bilineare Ausdruck. Dann ist\FA{q-F13-4-10}
\[vP(u)-uP(v)=DP(u,v).\tag{10.}\]
Die linke Seite ändert ihr Vorzeichen, wenn man \(u\) mit \(v\) vertauscht. Daher ist
\[DP(u,v)=D(-P(v,u)),\]
und folglich nach \Go{de-F13-s1}{§. 1}
\[P(u,v)=-P(v,u).\]

I. \emph{Ist ein Differentialausdruck seinem adjungirten gleich, so ist der begleitende bilineare Differentialausdruck alternirend}\Fn{Ist ein Differentialausdruck seinem adjungirten entgegengesetzt gleich, so ist der begleitende bilineare Differentialausdruck symmetrisch.}.

Demnach verschwindet \(P(u,v)\), wenn \(u=v\) ist. Nimmt man in der Gleichung \Go{de-q-F13-4-10}{(10.)} für \(v\) ein Integral \(\frac{1}{c_0}\) der Differentialgleichung \(P(v)=0\), so erhält man
\[P(u)=c_0DP\left(u,\frac{1}{c_0}\right).\]
Da der Differentialausdruck \((2n-1)\)\textsuperscript{ter} Ordnung \(P\left(u,\frac{1}{c_0}\right)\) für \(u=\frac{1}{c_0}\) verschwindet, so lässt er sich (\Go{de-F13-s3}{§. 3}.) auf die Form \(P_1D(c_0u)\) bringen, wo \(P_1(u)\) ein Differentialausdruck \((2n-2)\)\textsuperscript{ter} Ordnung ist, und folglich ist
\[P(u)=c_0DP_1Dc_0u.\]
Nimmt man auf beiden Seiten den adjungirten Ausdruck, so erhält man nach dem Reciprocitätssatze
\[P(u)=c_0DP'_1Dc_0u,\]
und daher
\[c_0DP'_1Dc_0u=c_0DP_1Dc_0u,\] \NFolio{F13}{193}also nach \Go{de-F13-s1}{§. 1}
\[P'_1=P_1.\]
Ist nun \(\frac{1}{c_1}\) ein Integral der Differentialgleichung \(P_1=0\), so ist
\[P_1(u)=c_1DP_2Dc_1u,\]
wo \(P_2\) ein Differentialausdruck \((2n-4)\)\textsuperscript{ten} Grades ist, der seinem adjungirten gleich ist. Indem man so weiter schliesst, bringt man den gegebenen Ausdruck auf die Form
\[P(u)=c_0Dc_1Dc_2\ldots Dc_{n-1}DcDc_{n-1}\ldots c_2Dc_1Dc_0u.\]
Da der Coefficient \(p\) der höchsten Ableitung eines zusammengesetzten Differentialausdrucks \(P\) gleich dem Producte aus den Coefficienten der höchsten Ableitungen seiner Theile ist, so ist
\[p=c_0c_1\ldots c_{n-1}cc_{n-1}\ldots c_1c_0=c(c_0c_1\ldots c_{n-1})^2.\]
Wenn daher die Coefficienten von \(P\) alle reell sind, und bei der Umformung nur reelle Integrale verwendet sind, so hat \(c\) dasselbe Vorzeichen, wie \(p\). Sei \(a\) eine beliebige Function, die mit \((-1)^np\) dasselbe Vorzeichen hat, und
\[c=(-1)^nac_n^2.\]
Setzt man dann
\[c_nDc_{n-1}\ldots c_1Dc_0u=A(u),\tag{6.}\]
so ist
\[A'(u)=(-1)^nc_0Dc_1\ldots c_{n-1}Dc_n(u),\tag{7.}\]
und daher
\[P(u)=A'aA(u).\tag{11.}\]
Am einfachsten ist es \(a=\pm1\) zu setzen, oder wenn es sich nicht um reelle Ausdrücke handelt, \(a=1\). Soll aber der Coefficient der höchsten Ableitung in \(A\) gleich Eins sein, so muss man\FA{q-F13-4-12}
\[a=(-1)^np\tag{12.}\]
wählen.

\Head{\SecMark{F13-s5}{§ 5. Neuer Beweis des Jacobischen Satzes}§. 5. Neuer Beweis des \emph{Jacobi}schen Satzes.}
Aus der Gleichung \Go{de-q-F13-5-11}{(11.)} folgt, dass die \(n\) Integrale der Differentialgleichung \(A=0\) sämmtlich auch der Differentialgleichung \(P=0\) Genüge leisten. Es wird sich aber zeigen, dass sie nicht \(n\) beliebige Integrale von \(P=0\) sind, sondern gewisse Bedingungen erfüllen müssen. Es ist jedoch \NFolio{F13}{194}schwierig, diese Bedingungen in ihrer einfachsten Form auf dem soeben durchgeführten Wege zu finden\Fn{Ein Mittel dazu ist in der Anmerkung I. zu \Go{de-F13-s6}{§. 6} angedeutet.}. Ich will deshalb den \emph{Jacobi}schen Satz noch auf eine andere Weise ableiten, wobei sich jene Relationen ohne weiteres ergeben.

Ersetzt man in der Gleichung \Go{de-q-F13-2-4}{(4.)} \(v\) durch \(aA(v)\), so erhält man, wenn man sich der Bezeichnung \Go{de-q-F13-5-11}{(11.)} bedient,
\[aA(v)A(u)-uP(v)=DA(u,aA(v)).\]
Vertauscht man \(u\) mit \(v\) und zieht die neue Gleichung von der ursprünglichen ab, so ergiebt sich
\[vP(u)-uP(v)=D(A(u,aA(v))-A(v,aA(u))).\]
Daraus folgt nicht nur, dass der Differentialausdruck \(P\) seinem adjungirten gleich ist, sondern auch, dass der begleitende bilineare Differentialausdruck
\[P(u,v)=A(u,aA(v))-A(v,aA(u))\]
ist. Die rechte Seite dieser Gleichung verschwindet aber, wenn \(u\) und \(v\) irgend zwei Integrale der Differentialgleichung \(A=0\) sind. Folglich muss \(P(u,v)=0\) sein, wenn \(u\) und \(v\) beide der Differentialgleichung \(A=0\) genügen.

Sei jetzt umgekehrt \(P\) irgend ein Differentialausdruck \(2n\)\textsuperscript{ter} Ordnung, der seinem adjungirten gleich ist. Dann ist, wie oben gezeigt, der begleitende bilineare Differentialausdruck \(P(u,v)\) alternirend. Ich behaupte nun, dass sich \(n\) unabhängige Integrale der Differentialgleichung \(P=0\) finden lassen, von denen je zwei den Ausdruck \(P(u,v)\) annulliren. Seien nämlich \(a_0\), \(a_1\), \(\ldots\) \(a_{2n-1}\) irgend \(2n\) unabhängige Integrale von \(P=0\) und sei
\[P(a_{\alpha},a_{\beta})=a_{\alpha\beta}.\]
Da \(P(u,v)\) alternirend ist, so ist \(a_{\alpha\beta}=-a_{\beta\alpha}\) und \(a_{\alpha\alpha}=0\). Da ferner nach Gleichung \Go{de-q-F13-4-10}{(10.)}
\[DP(a_{\alpha},a_{\beta})=a_{\beta}P(a_{\alpha})-a_{\alpha}P(a_{\beta})=0\]
ist, so ist \(a_{\alpha\beta}\) eine Constante. Seien nun \(x_0\), \(x_1\), \(\ldots\) \(x_{2n-1}\) und \(y_0\), \(y_1\), \(\ldots\) \(y_{2n-1}\) willkürliche Constante und
\[u=\sum\limits_{\alpha}{}_0^{2n-1}a_{\alpha}x_{\alpha},\quad v=\sum\limits_{\beta}{}_0^{2n-1}a_{\beta}y_{\beta},\]
irgend zwei Integrale der Differentialgleichung \(P=0\). Dann ist
\[P(u,v)=\sum\limits_{\alpha\beta}a_{\alpha\beta}x_{\alpha}y_{\beta}=Z\]
eine alternirende bilineare Form. Ich werde im nächsten Paragraphen verschiedene \NFolio{F13}{195}Wege angeben, \(n\) unabhängige Werthereihen\FA{q-F13-5-13}
\[x_0^{(\nu)},\quad x_1^{(\nu)},\quad\ldots\quad x_{2n-1}^{(\nu)}\qquad(\nu=0,1,\ldots n-1)\tag{13.}\]
zu finden, von denen je zwei die Form \(Z\) annulliren. Dann sind
\[u_{\nu}=\sum\limits_{\alpha}{}_0^{2n-1}x_{\alpha}^{(\nu)}a_{\alpha}\qquad(\nu=0,1,\ldots n-1)\]
\(n\) unabhängige Integrale der Differentialgleichung \(P=0\), welche paarweise der Gleichung \(P(u,v)=0\) genügen.\Fn{Um die \(n\) unabhängigen Functionen \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) zu definiren, braucht man ausser den \(\frac{n(n-1)}{2}\) Gleichungen \(P(u_{\mu},u_{\nu})=0\) (\(\mu,\penalty300 \nu=0,\penalty300 1,\penalty300 \ldots n-1\)) nicht noch die \(n\) Gleichungen \(P(u_{\nu})=0\) (\(\nu=0,\penalty300 1,\penalty300 \ldots n-1\)), sondern nur eine derselben, etwa \(P(u_0)=0\).}

Sind aber irgend \(n\) unabhängige Functionen \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) gegeben, so kann man eine Differentialgleichung \(n\)\textsuperscript{ter} Ordnung \(A=0\) bilden, der sie genügen. Soll der Coefficient der höchsten Ableitung von \(A\) gleich Eins sein, so ist\FA{q-F13-5-14}
\[A(u)=\sum\pm u_0u'_1\ldots u_{n-1}^{(n-1)}u^{(n)}:\sum\pm u_0u'_1\ldots u_{n-1}^{(n-1)}.\tag{14.}\]

Wenn ferner alle Integrale einer Differentialgleichung \(n\)\textsuperscript{ter} Ordnung \(A=0\) eine Differentialgleichung \(2n\)\textsuperscript{ter} Ordnung \(P=0\) befriedigen, so kann man \(P\) auf die Form
\[P=BA\]
bringen, wo \(B\) ein Differentialausdruck \(n\)\textsuperscript{ter} Ordnung ist (Vgl. dieses Journal, Bd. 76, S. 257). Ist \(B'\) der adjungirte Ausdruck von \(B\) und \(B(u,v)\) der begleitende bilineare Differentialausdruck, so ist
\[vB(u)-uB'(v)=DB(u,v).\]
Ersetzt man \(u\) durch \(A(u)\), so erhält man
\[vP(u)-A(u)B'(v)=DB(A(u),v).\]
Vertauscht man \(u\) mit \(v\) und zieht die neue Gleichung von der ursprünglichen ab, so ergiebt sich
\[vP(u)-uP(v)-A(u)B'(v)+A(v)B'(u)=D[B(A(u),v)-B(A(v),u)],\]
oder wegen \Go{de-q-F13-4-10}{(10.)}
\[A(v)B'(u)-A(u)B'(v)=D[B(A(u),v)-B(A(v),u)-P(u,v)]=DC(u,v).\]

Der Ausdruck \(C(u,v)\) verschwindet seiner Zusammensetzung nach, wenn für \(u\) und \(v\) irgend zwei der Functionen \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) gesetzt werden, welche einzeln \(A(u)\) und paarweise \(P(u,v)\) annulliren. Seine Ableitung \NFolio{F13}{196}ist \(A(v)B'(u)-A(u)B'(v)\), also in Bezug auf \(u\) und \(v\) höchstens von der \(n\)\textsuperscript{ten} Ordnung. Daher kann \(C(u,v)\) in Bezug auf \(u\) und \(v\) höchstens von der \((n-1)\)\textsuperscript{ten} Ordnung sein (\Go{de-F13-s1}{§. 1}). Wenn aber der Differentialausdruck \((n-1)\)\textsuperscript{ter} Ordnung \(C(u_{\nu},v)\) für \(n\) unabhängige Functionen \(v=u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) verschwindet, so muss er identisch verschwinden. Folglich muss, welche bestimmte Function auch für \(v\) gesetzt wird, der Ausdruck \(C(u,v)\), der in Bezug auf \(u\) von der \((n-1)\)\textsuperscript{ten} Ordnung ist, für \(u=u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) und daher identisch verschwinden. Somit ist
\[A(v)B'(u)-A(u)B'(v)=0,\]
oder es ist
\[\frac{B'(u)}{A(u)}=\frac{B'(v)}{A(v)}\]
ein von der Wahl der unbestimmten Function \(u\) unabhängiger Ausdruck, d. h. eine bestimmte Function \(a\). Ist aber
\[B'(u)=aA(u),\]
so ist nach dem Reciprocitätssatze
\[B(u)=A'(au),\]
und daher\FA{q-F13-5-11}
\[P(u)=A'aA(u).\tag{11.}\]
Nimmt man für \(A\) den Ausdruck \Go{de-q-F13-5-14}{(14.)}, in dem der Coefficient der höchsten Ableitung Eins ist, so muss man für \(a\) die Function \Go{de-q-F13-4-12}{(12.)} wählen.

\Head{\SecMark{F13-s6}{§ 6. Hülfssatz über alternirende bilineare Formen}§. 6. Hülfssatz über alternirende bilineare Formen.}
Zur Vervollständigung des eben geführten Beweises ist noch zu zeigen, wie man \(n\) unabhängige Werthereihen \Go{de-q-F13-5-13}{(13.)} findet, welche paarweise die alternirende bilineare Form
\[Z=\sum\limits_{\alpha,\beta}{}_0^{2n-1}a_{\alpha\beta}x_{\alpha}y_{\beta}\]
annulliren. Am einfachsten ist es, sie successive zu ermitteln. Man nehme die Grössen
\[x_0^{(0)},\quad x_1^{(0)},\quad\ldots\quad x_{2n-1}^{(0)}\]
willkürlich an (aber nicht alle Null). Da \(Z\) alternirend ist, so befriedigen sie die lineare Gleichung
\[\sum\limits_{\alpha}(\sum\limits_{\beta}a_{\alpha\beta}x_{\beta}^{(0)})x_{\alpha}=0.\]
Für \(x_0^{(1)}\), \(x_1^{(1)}\), \(\ldots\) \(x_{2n-1}^{(1)}\) nehme man irgend eine zweite, von der vorigen unabhängige Lösung dieser Gleichung u. s. w. Hat man bereits \(m\) unabhängige \NFolio{F13}{197}Werthereihen
\[x_0^{(\mu)},\quad x_1^{(\mu)},\quad\ldots\quad x_{2n-1}^{(\mu)}\qquad(\mu=0,1,\ldots m-1)\]
bestimmt, welche den \(m\) linearen Gleichungen
\[\sum\limits_{\alpha}(\sum\limits_{\beta}a_{\alpha\beta}x_{\beta}^{(\mu)})x_{\alpha}=0\]
genügen, so muss \(x_0^{(m)}\), \(x_1^{(m)}\), \(\ldots\) \(x_{2n-1}^{(m)}\) eine neue, von jenen \(m\) unabhängige Lösung dieser Gleichungen sein. Nun haben \(m\) homogene lineare Gleichungen zwischen \(2n\) Unbekannten mindestens \(2n-m\) unabhängige Lösungen, also ausser den \(m\) bereits bekannten noch \(2n-2m\), demnach wenigstens 2, so lange \(m<n\) ist.

Der Auseinandersetzung einer \emph{zweiten} Methode zur Ermittlung der Grössen \Go{de-q-F13-5-13}{(13.)} schicke ich den Beweis des Satzes voran, dass die Determinante \(|a_{\alpha\beta}|\) von Null verschieden ist. Der bilineare Differentialausdruck
\[P(u,v)=\sum p_{\varkappa\lambda}D^{\varkappa}uD^{\lambda}v\]
ist in Bezug auf \(u\) und \(v\) von der \((2n-1)\)\textsuperscript{ten} Ordnung. Da er kein Glied von einer höheren als der \((2n-1)\)\textsuperscript{ten} Dimension enthält, so ist \(p_{\varkappa\lambda}=0\), wenn \(\varkappa+\lambda>2n-1\) ist. Daher reducirt sich die Determinante \(|p_{\varkappa\lambda}|\) auf ein Glied
\[|p_{\varkappa\lambda}|=(-1)^np_{2n-1,0}p_{2n-2,1}\cdots p_{0,2n-1},\]
oder weil die Glieder der \((2n-1)\)\textsuperscript{ten} Dimension abwechselnd gleich \(+p\) und \(-p\) sind, auf
\[|p_{\varkappa\lambda}|=p^{2n}.\]
Ferner ist
\[a_{\alpha\beta}=P(a_{\alpha},a_{\beta})=\sum\limits_{\varkappa,\lambda}p_{\varkappa\lambda}a_{\alpha}^{(\varkappa)}a_{\beta}^{(\lambda)},\]
und daher
\[|a_{\alpha\beta}|=|p_{\alpha\beta}|\ldotp|a_{\alpha}^{(\varkappa)}|^2=(p^n\ldotp|a_{\alpha}^{(\varkappa)}|)^2.\]
Die Determinante der bilinearen Form \(Z\) ist also von Null verschieden.\Fn{Daraus folgt, dass es nicht mehr als \(n\) unabhängige Werthereihen \Go{de-q-F13-5-13}{(13.)} giebt, welche paarweise \(Z\) annulliren (Vgl. dieses Journal, Bd. 82, S. 256).} Durch lineare Substitutionen kann man folglich \(Z\) auf die Form
\[Z=\sum\limits_{\nu}{}_0^{n-1}X_{\nu}Y'_{\nu}-X'_{\nu}Y_{\nu}\]
reduciren; wo \(X_{\nu}\), \(X'_{\nu}\) (\(\nu=0,\penalty300 1,\penalty300 \ldots n-1\)) \(2n\) unabhängige homogene lineare Functionen von \(x_0\), \(x_1\), \(\ldots\) \(x_{2n-1}\) und \(Y_{\nu}\), \(Y'_{\nu}\) die nämlichen Functionen von \(y_0\), \(y_1\), \(\ldots\) \(y_{2n-1}\) bedeuten. Die Grössen \Go{de-q-F13-5-13}{(13.)} genügen daher den gestellten Bedingungen, wenn sie die \(n\) linearen Gleichungen \(X_{\nu}=0\) befriedigen, \NFolio{F13}{198}welche wirklich \(2n-n\) unabhängige Lösungen besitzen, oder allgemeiner (\emph{Clebsch}, dieses Journal, Bd. 55, S. 344), wenn sie aus den \(n\) Gleichungen
\[X'_{\mu}=\sum\limits_{\nu}{}_0^{n-1}c_{\mu\nu}X_{\nu}\quad(\mu=0,1,\ldots n-1)\]
bestimmt werden, wo
\[c_{\mu\nu}=c_{\nu\mu}\]
\(\frac{n(n+1)}{2}\) willkürliche Constanten sind.

Endlich kann man \emph{drittens} auch auf folgende Weise \(n\) Integrale \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) ermitteln, welche paarweise die Gleichung \(P(u,v)=0\) befriedigen. Sei \(x'\) ein für die Differentialgleichung \(P=0\) nicht singulärer Punkt und \(e_{\alpha}\) das Integral derselben, dessen Entwicklung in der Umgebung von \(x'\) mit
\[e_{\alpha}=\frac{(x-x')^{\alpha}}{1\ldotp2\ldots\alpha}+e_{\alpha,2n}(x-x')^{2n}+\cdots\qquad(\alpha=0,1,\ldots2n-1)\]
beginnt. Dann ist \(e_{\alpha}^{(\varkappa)}\) (\(\alpha,\penalty300 \varkappa=0,\penalty300 1,\penalty300 \ldots2n-1\)) für \(x=x'\) gleich 0 oder 1, je nachdem \(\alpha\) von \(\varkappa\) verschieden, oder gleich \(\varkappa\) ist. Da der Ausdruck
\[P(e_{\alpha},e_{\beta})=\sum\limits_{\varkappa,\lambda}p_{\varkappa\lambda}e_{\alpha}^{(\varkappa)}e_{\beta}^{(\lambda)}\]
constant ist, so bleibt er ungeändert, wenn der Variabeln \(x\) der Werth \(x'\) beigelegt wird. Folglich ist er gleich dem Werthe, den \(p_{\alpha\beta}\) für \(x=x'\) hat, also Null, wenn \(\alpha+\beta>2n-1\) ist.

Daher genügen \(e_n\), \(e_{n+1}\), \(\ldots\) \(e_{2n-1}\) paarweise der Gleichung \(P(u,v)=0\), und ebenso je zwei lineare Verbindungen derselben. Man kann also für \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) irgend \(n\) unabhängige Integrale wählen, deren Entwicklungen nach Potenzen von \(x-x'\) nicht mit einer niedrigeren als der \(n\)\textsuperscript{ten} Potenz anfangen.

\Sperr{Anmerkung} I. Die Relationen zwischen den Constanten \Go{de-q-F13-5-13}{(13.)} sind von \emph{Clebsch} gefunden worden, während ihre einfachste Gestalt \emph{Hesse} entgangen war. Bei der Bedeutung, welche die Arbeit von \emph{Hesse} hat, ist es vielleicht von Interesse, genau den Punkt zu kennen, welchen er übersehen hatte.

Sei \(u_0=\frac{1}{c_0}\) ein Integral, also auch ein Multiplicator der Differentialgleichung \(P=0\). Dann ist \(P(u)=c_0DQ_1(u)\), wo der Differentialausdruck \((2n-1)\)\textsuperscript{ter} Ordnung \(Q_1(u)\) für \(u=\frac{1}{c_0}\) verschwindet, also auf die Form \(Q_1(u)=P_1Dc_0u\) gebracht werden kann. Zur weiteren Reduction darf man nicht ein beliebiges zweites Integral \(u_1\) von \(P=0\) benutzen, sondern ein \NFolio{F13}{199}solches, für welches zugleich \(Q_1=0\) ist. Dann ist \(\frac{1}{c_1}=Dc_0u_1\) ein Integral von \(P_1=0\), also auch (\Go{de-F13-s4}{§. 4}) ein Multiplicator von \(P_1\) und folglich auch von \(Q_1\). Mithin ist \(Q_1=c_1DQ_2\), und \(Q_2(u)=P_2Dc_1Dc_0u\). Ist dann \(u_2\) ein solches von \(u_0\) und \(u_1\) unabhängiges Integral von \(P=0\), für welches zugleich \(Q_2=0\) ist, so ist \(\frac{1}{c_2}=Dc_1Dc_0u_2\) ein Integral von \(P_2=0\), also auch ein Multiplicator von \(P_2\) und folglich auch von \(Q_2\). Mithin ist \(Q_2=c_2DQ_3\) u. s. w.

Die Gleichung \(Q_1(u_1)=0\) ist eine Relation zwischen \(u_0\) und \(u_1\), die Gleichung \(Q_2(u_2)=0\) zerfällt in zwei Relationen zwischen \(u_0\), \(u_1\), \(u_2\), \(Q_3(u_3)=0\) in drei zwischen \(u_0\), \(u_1\), \(u_2\), \(u_3\), u. s. w. (\emph{Hesse}, Bd. 54, S. 253). Der Grund, wesshalb die Bemühungen \emph{Hesse}s, diese wenig durchsichtige Form jener Relationen zu vervollkommnen, scheiterten, lag darin, dass ihm die eigenthümliche Zusammensetzung der Differentialausdrücke \(Q_1\), \(Q_2\), \(Q_3\), \(\ldots\) entging. Der Ausdruck \((2n-m)\)\textsuperscript{ter} Ordnung \(Q_m\) kann nämlich auf die Form
\[Q_m(u)=v_0P(u,u_0)+v_1P(u,u_1)+\cdots+v_{m-1}P(u,u_{m-1})\]
gebracht werden, wo die Verhältnisse der Functionen \(v_0\), \(v_1\), \(\ldots\) \(v_{m-1}\) schon dadurch bestimmt sind, dass \(Q_m\) nur von der \((2n-m)\)\textsuperscript{ten} Ordnung ist, dass also auf der rechten Seite die Coefficienten von \(D^{2n-1}u\), \(D^{2n-2}u\), \(\ldots\) \(D^{2n-m+1}u\) verschwinden müssen. Bis auf einen Factor ist daher \(Q_m\) gleich
\[\begin{vmatrix}P(u,u_0)&P(u,u_1)&\ldots&P(u,u_{m-1})\\u_0&u_1&\ldots&u_{m-1}\\u_0^{(1)}&u_1^{(1)}&\ldots&u_{m-1}^{(1)}\\\dots&\dots&\dots&\dots\\u_0^{(m-2)}&u_1^{(m-2)}&\ldots&u_{m-1}^{(m-2)}\end{vmatrix},\]
und \(v_0\), \(v_1\), \(\ldots\) \(v_{m-1}\) verhalten sich wie die Functionen, welche ich (dieses Journal, Bd. 77, S. 250) die \emph{adjungirten} von \(u_0\), \(u_1\), \(\ldots\) \(u_{m-1}\) genannt habe. Dieselben sind folglich (l. c. p. 249) unter einander unabhängig. Nun muss \(u_m\) der Gleichung \(Q_m(u)=0\) genügen, oder es muss
\[v_0P(u_m,u_0)+v_1P(u_m,u_1)+\cdots+v_{m-1}P(u_m,u_{m-1})=0\]
sein. Da aber die Grössen \(P(u_m,u_{\mu})\) Constante sind, so erfordert diese Gleichung wegen der Unabhängigkeit von \(v_0\), \(v_1\), \(\ldots\) \(v_{m-1}\), dass
\[P(u_m,u_{\mu})=0,\quad(\mu=0,1,\ldots m-1;\;m=0,1,\ldots n-1)\]
ist. Dies ist die Gestalt, welche \emph{Clebsch} den Relationen gegeben hat.

\NFolio{F13}{200}\Sperr{Anmerkung} II. Die Coefficienten der linearen Differentialgleichung \(m\)\textsuperscript{ter} Ordnung \(P=0\) seien analytische Functionen, welche in der Umgebung einer nicht singulären Stelle \(x_0\) durch convergente nach ganzen positiven Potenzen von \(x-x_0\) fortschreitende Reihen definirt seien. Eine von \(x_0\) ausgehende und nach \(x_0\) zurückkehrende Linie \(L\) soll im folgenden nur dann eine \emph{geschlossene} genannt werden, wenn die Coefficienten von \(P\) durch einen diese Linie umgebenden in sich zurücklaufenden Flächenstreifen (von endlicher Breite) simultan fortgesetzt werden können, ohne den Charakter rationaler Functionen zu verlieren, und auf diesem Wege wieder in die ursprünglichen Functionenelemente übergehen. Durchläuft \(x\) eine solche Linie \(L\), so verwandeln sich \(m\) unabhängige Integrale \(a_0\), \(a_1\), \(\ldots\) \(a_{m-1}\) der Differentialgleichung \(P=0\) in \(m\) unabhängige lineare Verbindungen \(a'_0\), \(a'_1\), \(\ldots\) \(a'_{m-1}\) mit constanten Coefficienten, erfahren also eine lineare Substitution \(a_{\alpha}=\sum\limits_{\beta}k_{\alpha\beta}a'_{\beta}\), welche ich die der Linie \(L\) \emph{entsprechende} Substitution \(K\) nenne. Wählt man statt der Functionen \(a_0\), \(a_1\), \(\ldots\) \(a_{m-1}\) irgend \(m\) andere unabhängige Integrale, so sind dieselben lineare Verbindungen der ersteren (\(h_{\alpha0}a_0+\cdots+h_{\alpha,m-1}a_{m-1}\)) und erfahren folglich auf der Linie \(L\) eine der Substitution \(K\) \emph{ähnliche} Substitution. (\(H^{-1}KH\); vergl. dieses Journal Bd. 84, S. 21 und 23). Einer geschlossenen Linie \(L\) entspricht also nicht eine bestimmte Substitution, sondern eine ganze \emph{Klasse} ähnlicher Substitutionen. Eine solche ist aber vollständig bestimmt, wenn ihre charakteristische Determinante, in Elementartheiler zerlegt, gegeben ist. In Bezug auf eine lineare Differentialgleichung entspricht also jeder geschlossenen Linie eine gewisse in bestimmte Elementartheiler zerfallende charakteristische Function.

Sei nun \(P(u)\) ein Differentialausdruck, welcher dem adjungirten Ausdruck gleich ist, und bedienen wir uns der nämlichen Bezeichnungen wie oben. Auf der geschlossenen Linie \(L\) gehe das Integral \(u=\sum x_{\alpha}a_{\alpha}\) in \(u'=\sum x'_{\alpha}a_{\alpha}\) und das Integral \(v=\sum y_{\alpha}a_{\alpha}\) in \(v'=\sum y'_{\alpha}a_{\alpha}\) über. Dann sind die \(2n\) Constanten \(x'_{\alpha}\) lineare Functionen der Constanten \(x_{\alpha}\) und die lineare Substitution, durch welche die Grössen \(x_{\alpha}\) in \(x'_{\alpha}\) übergehen, ist derjenigen contragredient, welche die \(2n\) Integrale \(a_{\alpha}\) auf der Linie \(L\) erfahren. Ist nämlich \(a_{\alpha}=\sum\limits_{\beta}k_{\alpha\beta}a'_{\beta}\), so ist \(x'_{\beta}=\sum\limits_{\alpha}k_{\alpha\beta}x_{\alpha}\) und ebenso \(y'_{\beta}=\sum\limits_{\alpha}k_{\alpha\beta}y_{\alpha}\). Nun geht der bilineare Ausdruck
\[P(u,v)=\sum a_{\alpha\beta}x_{\alpha}y_{\beta}=Z\quad\text{in}\quad P(u',v')=\sum a_{\alpha\beta}x'_{\alpha}y'_{\beta}=Z'\]
über. Da aber \(P(u,v)\) eine von \(x\) unabhängige Grösse ist, so kann sie \NFolio{F13}{201}auf der Linie \(L\) keine Aenderung erfahren, und folglich muss \(Z=Z'\) sein. Die lineare Substitution, welche die Grössen \(x_{\alpha}\) in \(x'_{\alpha}\) überführt, hat also die Eigenschaft eine alternirende bilineare Form mit cogredienten Variabeln von nicht verschwindender Determinante in sich selbst zu transformiren. Folglich müssen (dieses Journal Bd. 84, S. 41) die Elementartheiler ihrer charakteristischen Function paarweise von gleichem Grade sein und für reciproke Werthe verschwinden, ausser denen, welche für die Werthe \(\pm1\) Null sind. Unter den letzteren müssen aber die, welche einen ungeraden Exponenten haben, ebenfalls paarweise vorhanden sein. Die nämlichen Eigenschaften muss daher auch die charakteristische Determinante der contragredienten Substitution \(K\) haben (l. c. S. 25 und 21). Dies folgt auch daraus, dass durch die Substitution \(K\) die reciproke Form von \(Z\) in sich selbst transformirt wird.

\emph{Die Elementartheiler der charakteristischen Function, welche einem geschlossenen Wege in Bezug auf eine Differentialgleichung entspricht, die ihrer adjungirten gleich [entgegengesetzt gleich] ist, müssen paarweise von gleichem Grade sein und für reciproke Werthe verschwinden, mit Ausnahme derer, welche für die Werthe \(\pm1\) Null sind und einen geraden [ungeraden] Exponenten haben.}

\Head{\SecMark{F13-s7}{§ 7. Umformung einer Determinante}§. 7. Umformung einer Determinante.}
Da die Determinante der Functionen \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) in der Variationsrechnung eine wichtige Rolle spielt, so wollen wir sie etwas eingehender untersuchen.

Sei \(b_{\alpha\beta}\) der Coefficient von \(a_{\beta\alpha}\) in der nicht verschwindenden Determinante \(2n\)\textsuperscript{ten} Grades \(|a_{\alpha\beta}|\), dividirt durch die ganze Determinante, und sei
\[Y=\sum b_{\alpha\beta}x_{\alpha}y_{\beta}\]
die adjungirte Form von \(Z\), also ebenfalls eine alternirende Form. Seien ferner\FA{q-F13-7-15}
\[y_0^{(\nu)},\quad y_1^{(\nu)},\quad\ldots\quad y_{2n-1}^{(\nu)}\qquad(\nu=0,1,\ldots n-1)\tag{15.}\]
\(n\) unabhängige Werthereihen, welche paarweise \(Y\) annulliren. Dann behaupte ich, dass je zwei Lösungen der \(n\) unabhängigen linearen Gleichungen
\[\sum\limits_{\alpha}{}_0^{2n-1}y_{\alpha}^{(\nu)}x_{\alpha}=0\qquad(\nu=0,1,\ldots n-1)\tag{\(\varrho\).}\]
die Form \(Z\) annulliren. Denn vermöge der Gleichungen
\[\sum\limits_{\alpha,\beta}b_{\alpha\beta}y_{\alpha}^{(\mu)}y_{\beta}^{(\nu)}=0\qquad(\mu,\nu=0,1,\ldots n-1)\tag{\(\alpha\).}\]
sind die Ausdrücke
\[x_{\alpha}^{(\mu)}=\sum\limits_{\beta}b_{\alpha\beta}y_{\beta}^{(\mu)}\qquad(\alpha=0,1,\ldots2n-1;\;\mu=0,1,\ldots n-1)\tag{\(\sigma\).}\] \NFolio{F13}{202}\(n\) unabhängige Lösungen der Gleichungen (\(\varrho\).), da
\[\sum\limits_{\alpha}x_{\alpha}^{(\mu)}y_{\alpha}^{(\nu)}=0\qquad(\mu,\nu=0,1,\ldots n-1)\tag{\(\beta\).}\]
ist. Durch Auflösung der Gleichungen (\(\sigma\).) ergiebt sich aber
\[y_{\alpha}^{(\nu)}=\sum\limits_{\beta}a_{\alpha\beta}x_{\beta}^{(\nu)}.\tag{\(\tau\).}\]
Multiplicirt man diese Gleichung mit \(x_{\alpha}^{(\mu)}\) und summirt nach \(\alpha\), so erhält man wegen (\(\beta\).)
\[\sum\limits_{\alpha,\beta}a_{\alpha\beta}x_{\alpha}^{(\mu)}x_{\beta}^{(\nu)}=0.\tag{\(\gamma\).}\]
Da die durch die Gleichungen (\(\sigma\).) definirten \(n\) Werthereihen \(x_{\alpha}^{(\nu)}\) unabhängig sind, und da die \(n\) unabhängigen linearen Gleichungen (\(\varrho\).) zwischen \(2n\) Unbekannten nicht mehr als \(2n-n\) unabhängige Lösungen haben, so ist jede Lösung derselben eine lineare Verbindung der \(n\) Lösungen (\(\sigma\).). Weil aber, wie die Formeln (\(\gamma\).) zeigen, die \(n\) Werthereihen (\(\sigma\).) paarweise die Form \(Z\) annulliren, so müssen auch, da \(Z\) alternirend ist, je zwei lineare Verbindungen derselben die nämliche Eigenschaft besitzen. Die \(n\) Werthereihen \Go{de-q-F13-5-13}{(13.)} annulliren also auch dann paarweise die Form \(Z\), wenn sie nicht durch die Formeln (\(\sigma\).) gegeben, sondern als irgend \(n\) unabhängige Lösungen der Gleichungen (\(\varrho\).) definirt werden, d. h. die Gleichungen (\(\alpha\).) und (\(\beta\).) ziehen stets die Gleichungen (\(\gamma\).) nach sich (auch ohne Vermittlung der Gleichungen (\(\sigma\).) oder (\(\tau\).)). Ebenso folgen aus den Gleichungen (\(\gamma\).) und (\(\beta\).) die Gleichungen (\(\alpha\).) (aber nicht etwa aus (\(\alpha\).) und (\(\gamma\).) die Gleichungen (\(\beta\).)). Zwei Grössensysteme \Go{de-q-F13-5-13}{(13.)} und \Go{de-q-F13-7-15}{(15.)}, welche durch die Gleichungen (\(\beta\).) mit einander verknüpft sind, habe ich \emph{adjungirte} genannt (dieses Journal, Bd. 82, S. 238) und von denselben gezeigt, dass die Determinanten \(n\)\textsuperscript{ten} Grades des einen (\(x_{\alpha}^{(\nu)}\)) bis auf einen gemeinschaftlichen von Null verschiedenen Factor den complementären Determinanten \(n\)\textsuperscript{ten} Grades des andern (\(y_{\alpha}^{(\nu)}\)) gleich sind.

I. \emph{Wenn \(n\) unabhängige Werthereihen paarweise eine alternirende bilineare Form von \(2n\) Variabelnpaaren mit nicht verschwindender Determinante annulliren, so annulliren die \(n\) Reihen der ihnen adjungirten Grössen paarweise die adjungirte Form.}

Die Determinante \(n\)\textsuperscript{ten} Grades der Grössen
\[u_{\mu}^{(\nu)}=\sum\limits_{\alpha}{}_0^{2n-1}x_{\alpha}^{(\mu)}a_{\alpha}^{(\nu)}\qquad(\mu,\nu=0,1,\ldots n-1)\tag{\(\delta\).}\]
lässt sich nach dem erweiterten Multiplicationstheorem in eine Summe von Producten je einer Determinante \(n\)\textsuperscript{ten} Grades des Systems \(a_{\alpha}^{(\nu)}\) und der entsprechenden des Systems \(x_{\alpha}^{(\nu)}\) zerlegen. Die Determinante\NFolio{F13}{203}\FA{q-F13-7-16}
\[\begin{vmatrix}y_0^{(0)}&y_1^{(0)}&\ldots&y_{2n-1}^{(0)}\\\dots&\dots&\dots&\dots\\y_0^{(n-1)}&y_1^{(n-1)}&\ldots&y_{2n-1}^{(n-1)}\\a_0&a_1&\ldots&a_{2n-1}\\\dots&\dots&\dots&\dots\\a_0^{(n-1)}&a_1^{(n-1)}&\ldots&a_{2n-1}^{(n-1)}\end{vmatrix}\tag{16.}\]
lässt sich nach dem \emph{Laplace}schen Determinantensatze in eine Summe von Producten je einer Determinante \(n\)\textsuperscript{ten} Grades des Systems \(a_{\alpha}^{(\nu)}\) und der complementären des Systems \(y_{\alpha}^{(\nu)}\) zerlegen. Da sich aber die Determinanten \(n\)\textsuperscript{ten} Grades des Systems \(x_{\alpha}^{(\nu)}\), wie die complementären des Systems \(y_{\alpha}^{(\nu)}\) verhalten, so ist die Determinante \(n\)\textsuperscript{ten} Grades \(|u_{\mu}^{(\nu)}|\) bis auf einen constanten Factor gleich der Determinante \(2n\)\textsuperscript{ten} Grades \Go{de-q-F13-7-16}{(16.)}. Zu demselben Resultate gelangt man, indem man \Go{de-q-F13-7-16}{(16.)} mit einer Determinante \(2n\)\textsuperscript{ten} Grades multiplicirt, deren \(n\) erste Zeilen von den Grössen \(x_{\alpha}^{(\nu)}\), und deren \(n\) letzte Zeilen von willkürlichen Constanten \(c_{\alpha}^{(\nu)}\) gebildet werden. Besonders bemerkenswerth ist bei dieser Umformung, dass die in \Go{de-q-F13-7-16}{(16.)} eingehenden Constanten \Go{de-q-F13-7-15}{(15.)} nicht durch die Gleichungen (\(\beta\).) auf die Constanten \Go{de-q-F13-5-13}{(13.)} zurückgeführt zu werden brauchen, sondern selbständig dadurch definirt werden können, dass sie paarweise die alternirende bilineare Form \(Y\) annulliren.

In besonders einfacher Weise erhält man ein System von Grössen \Go{de-q-F13-7-15}{(15.)}, wenn man für \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) das am Ende des \Go{de-F13-s6}{§. 6} erwähnte specielle System von \(n\) unabhängigen Integralen wählt, deren keines in der Entwicklung nach Potenzen von \(x-x'\) eine niedrigere als die \(n\)\textsuperscript{te} Potenz enthält. Setzt man nämlich in (\(\delta\).) \(x=x'\), so verschwindet die linke Seite dieser Gleichung, und folglich genügt man den Gleichungen (\(\beta\).), indem man für \(y_{\alpha}^{(\nu)}\) den Werth nimmt, den \(a_{\alpha}^{(\nu)}\) für \(x=x'\) annimmt (\emph{Mayer}, dieses Journal, Bd. 79, S. 257). Die so erhaltenen \(n\) Werthereihen sind unabhängig. Denn wenn alle Determinanten \(n\)\textsuperscript{ten} Grades dieser Grössen \(y_{\alpha}^{(\nu)}\) verschwänden, so würde die Determinante \(2n\)\textsuperscript{ten} Grades \(|a_{\alpha}^{(\beta)}|\) für \(x=x'\) verschwinden, mithin \(x'\) ein (wesentlich oder ausserwesentlich) singulärer Werth für die Differentialgleichung \(P=0\) sein.

\Head{\SecMark{F13-s8}{§ 8. Ueber die zweite Variation der einfachen Integrale}§. 8. Ueber die zweite Variation der einfachen Integrale.}
Sei
\[F=\int_{x_0}^{x_1}f(x,y,y^{(1)},\ldots y^{(m)})\,dx\]
ein bestimmtes Integral, das eine unbekannte Function \(y\) und deren Ableitungen \NFolio{F13}{204}bis zur \(m\)\textsuperscript{ten} enthält, \(u\) eine unbestimmte Function von \(x\), \(\varepsilon\) eine sehr kleine Zahl, und
\[\int_{x_0}^{x_1}f(x,y+\varepsilon u,y^{(1)}+\varepsilon u^{(1)},\ldots y^{(m)}+\varepsilon u^{(m)})\,dx=F+\varepsilon G+\frac{\varepsilon^2}{1\ldotp2}H+\cdots,\]
also
\[G=\int_{x_0}^{x_1}R(u)\,dx,\quad H=\int_{x_0}^{x_1}S(u,u)\,dx,\quad\ldots,\]
wo
\[R(u)=\sum\limits_{\nu}\frac{\partial f}{\partial y^{(\nu)}}D^{\nu}u,\quad S(u,v)=\sum\limits_{\mu,\nu}\frac{\partial^2f}{\partial y^{(\mu)}\partial y^{(\nu)}}D^{\mu}uD^{\nu}v,\quad\ldots\]
ist (Vgl. \emph{Hesse}, l. c. S. 227--229). Ist \(R'(u)\) der adjungirte Ausdruck des linearen Differentialausdrucks \(R(u)\), und \(R(u,v)\) der begleitende bilineare Ausdruck, so ist
\[vR(u)-uR'(v)=DR(u,v)\]
und daher für \(v=1\)
\[R(u)=uR'(1)+DR(u,1),\]
wo\FA{q-F13-8-17}
\[R'(1)=\sum(-1)^{\nu}D^{\nu}\left(\frac{\partial f}{\partial y^{(\nu)}}\right)\tag{17.}\]
ist. Mithin ist
\[G=\int_{x_0}^{x_1}R(u)\,dx=\int_{x_0}^{x_1}dR(u,1)+\int_{x_0}^{x_1}uR'(1)\,dx.\]

Daraus folgert man nun in der Variationsrechnung, dass das Integral \(F\) nur für solche Functionen \(y\) ein Maximum oder Minimum sein kann, welche der Differentialgleichung \(R'(1)=0\) oder\FA{q-F13-8-17s}
\[\frac{\partial f}{\partial y}-D\frac{\partial f}{\partial y^{(1)}}+D^2\frac{\partial f}{\partial y^{(2)}}-\cdots+(-1)^mD^m\frac{\partial f}{\partial y^{(m)}}=0\tag{17*.}\]
Genüge leisten. Unter \(y\) soll daher im folgenden die durch diese Differentialgleichung und die Nebenbedingungen des Problems bestimmte Function verstanden werden (\emph{Hesse}, l. c. S. 229).

Betrachten wir in dem \emph{symmetrischen} bilinearen Differentialausdruck \(S(u,v)\) die Function \(v\) als unbestimmt, so sei \(S'(u,v)\) der adjungirte Ausdruck, und \(S(u;v,w)\) der begleitende in \(v\) und \(w\) bilineare Differentialausdruck. Beide Ausdrücke sind auch in Bezug auf \(u\) linear (\Go{de-F13-s2}{§. 2}). Vertauscht man dann in der Gleichung
\[wS(u,v)-vS'(u,w)=DS(u;v,w)\tag{\(\alpha\).}\] \NFolio{F13}{205}\(u\) mit \(v\) und subtrahirt die ursprüngliche Gleichung von der neuen, so erhält man, da \(S(u,\penalty300 v)=S(v,\penalty300 u)\) ist,
\[vS'(u,w)-uS'(v,w)=D[S(v;u,w)-S(u;v,w)].\]
Daraus folgt, dass der Ausdruck \(S'(u,w)\), wenn man für \(w\) eine bestimmte Function setzt und \(u\) als unbestimmt betrachtet, mit seinem adjungirten identisch ist\Fn{Ist \(S(u_1,\penalty300 u_2,\penalty300 \ldots u_k)\) ein Differentialausdruck, der in Bezug auf jede der unbestimmten Functionen \(u_1\), \(u_2\), \(\ldots\) \(u_k\) linear (und homogen) ist, so kann man zunächst \(u_{\alpha}\) allein als unbestimmt betrachten und den adjungirten Ausdruck \(S_{\alpha}(u_1,\ldots u_k)\) berechnen; darin wieder allein \(u_{\beta}\) als unbestimmt ansehen und den adjungirten Ausdruck \(S_{\alpha\beta}\) ermitteln u. s. w. Die Relationen, die zwischen den Differentialausdrücken \(S_{\alpha}\), \(S_{\alpha\beta}\), \(S_{\alpha\beta\gamma}\), \(\ldots\) bestehen, lassen sich durch das nämliche Verfahren finden, mittelst dessen der obige specielle Satz abgeleitet worden ist.} (Vgl. den mühsamen Beweis von \emph{Hesse}, l. c. S. 233--239).

I. \emph{Ist \(S(u,v)\) ein symmetrischer bilinearer Differentialausdruck, \(S'(u,v)\) der adjungirte, wenn \(v\) als unbestimmt betrachtet wird, so ist der Ausdruck \(S'(u,v)\), wenn \(u\) als unbestimmt angesehen wird, mit seinem adjungirten identisch.}

Setzt man \(w=1\), so ist demnach der Ausdruck
\[S'(u,1)=P(u)=\sum\limits_{\mu,\nu}(-1)^{\nu}D^{\nu}\left(\frac{\partial^2f}{\partial y^{(\mu)}\partial y^{(\nu)}}D^{\mu}u\right)\tag{18.}\]
seinem adjungirten gleich.\Fn{Da der adjungirte Ausdruck von \(D^{\nu}u\) gleich \((-1)^{\nu}D^{\nu}u\) ist, so ist der von \((-1)^{\nu}D^{\nu}(f_{\mu\nu}D^{\mu}u)\) nach dem Reciprocitätssatze gleich \((-1)^{\mu}D^{\mu}(f_{\mu\nu}D^{\nu}u)\). Daraus ergiebt sich von neuem, dass der Ausdruck \(\sum(-1)^{\nu}D^{\nu}(f_{\mu\nu}D^{\mu}u)\) seinem adjungirten gleich ist, vorausgesetzt, dass \(f_{\mu\nu}=f_{\nu\mu}\) ist.} Daher ist er von gerader Ordnung (\(2n\)) und lässt sich (\Go{de-F13-s5}{§. 5}) auf die Form
\[P(u)=A'aA(u)\tag{11.}\]
bringen. Setzt man in der Gleichung
\[vA(u)-uA'(v)=DA(u,v),\tag{4.}\]
\(v=aA(u)\), so erhält man
\[a(A(u))^2-uP(u)=DA(u,aA(u)).\]
Setzt man ferner in der Gleichung (\(\alpha\).) \(u=v\) und \(w=1\), so ergiebt sich, da \(S'(u,1)\) mit \(P(u)\) bezeichnet ist,
\[S(u,u)-uP(u)=DS(u;u,1).\]
Durch Subtraction beider Gleichungen findet man endlich
\[S(u,u)=D[S(u;u,1)-A(u,aA(u))]+a(A(u))^2,\]
und daraus \emph{Jacobi}s Umformung der zweiten Variation
\[H=\int_{x_0}^{x_1}S(u,u)\,dx=\int_{x_0}^{x_1}d[S(u;u,1)-A(u,aA(u))]+\int_{x_0}^{x_1}a(A(u))^2dx.\tag{19.}\]

\NFolio{F13}{206}Bedeutet \(y\) eine unbestimmte Function, so ist \Go{de-q-F13-8-17}{(17.)} ein nicht linearer Differentialausdruck, dessen Ordnung höchstens gleich \(2m\) ist. Setzt man in demselben für \(y\) eine Function zweier unabhängigen Variabeln \(x\) und \(h\) und differentiirt nach \(h\), so erhält man\FA{q-F13-8-20}
\[\frac{\partial R'(1)}{\partial h}=\sum\limits_{\mu,\nu}(-1)^{\nu}D^{\nu}\left(\frac{\partial^2f}{\partial y^{(\mu)}\partial y^{(\nu)}}\frac{\partial y^{(\mu)}}{\partial h}\right)=P\left(\frac{\partial y}{\partial h}\right).\tag{20.}\]

Da die Ordnung des Ausdrucks \(P(u)\) gleich \(2n\) ist, so folgt daraus, dass auch \(R'(1)\) in Bezug auf \(y\) von der \(2n\)\textsuperscript{ten} Ordnung ist (Vgl. die Beispiele von \emph{Spitzer}, Sitzungsberichte der Wiener Akademie, 1854, S. 1014 und 1855, S. 41).

II. \emph{Die Ordnung der Differentialgleichung} \Go{de-q-F13-8-17s}{(17*.)} \emph{ist stets eine gerade Zahl.}

Ist \(y\) das allgemeine Integral derselben mit den \(2n\) willkürlichen Constanten \(h_0\), \(h_1\), \(\ldots\) \(h_{2n-1}\), so sind die \(2n\) Functionen
\[a_{\alpha}=\frac{\partial y}{\partial h_{\alpha}}\qquad(\alpha=0,1,\ldots2n-1)\]
linear unabhängig (\emph{Jacobi}, dieses Journal, Bd. 23, S. 55 und 56) und befriedigen wegen der Identität \Go{de-q-F13-8-20}{(20.)} die lineare Differentialgleichung \(P(u)=0\). Setzt man aus ihnen (\Go{de-F13-s6}{§. 6}) \(n\) unabhängige Integrale \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) zusammen, welche paarweise den begleitenden bilinearen Differentialausdruck \(P(u,v)\) (\(=S(v;u,\penalty300 1)-S(u;v,\penalty300 1)\)) annulliren, so ist der Ausdruck \(A(u)\) durch die Gleichung \Go{de-q-F13-5-14}{(14.)} und die Function \(a\) durch \Go{de-q-F13-4-12}{(12.)} gegeben. Ist \(\frac{\partial^2f}{\partial y^{(m)2}}\) von Null verschieden, so ist der Grad der Differentialgleichung \Go{de-q-F13-8-17s}{(17*.)} gleich \(2m\) und
\[a=\frac{\partial^2f}{\partial y^{(m)2}}.\]

\Head{\SecMark{F13-s9}{§ 9. Ueber adjungirte lineare partielle Differentialausdrücke}§. 9. Ueber adjungirte lineare partielle Differentialausdrücke.}
Die Beziehungen zwischen adjungirten linearen gewöhnlichen Differentialgleichungen lassen sich, so weit sie nicht die Integrale betreffen, auf partielle Differentialgleichungen ausdehnen.

Sind \(u\) und \(v\) zwei Functionen von \(x_1\), \(\ldots\) \(x_n\), so ist nach \Go{de-F13-s2}{§. 2}, (\(\alpha\).),
\[v\frac{\partial^{\nu_{\alpha}}u}{\partial x_{\alpha}^{\nu_{\alpha}}}-u(-1)^{\nu_{\alpha}}\frac{\partial^{\nu_{\alpha}}v}{\partial x_{\alpha}^{\nu_{\alpha}}}=\frac{\partial P}{\partial x_{\alpha}},\]
wo
\[P=\sum\limits_{\lambda}{}_0^{\nu_{\alpha}-1}(-1)^{\nu_{\alpha}-1-\lambda}\frac{\partial^{\lambda}u}{\partial x_{\alpha}^{\lambda}}\frac{\partial^{\nu_{\alpha}-1-\lambda}v}{\partial x_{\alpha}^{\nu_{\alpha}-1-\lambda}}\] \NFolio{F13}{207}ein bilinearer Differentialausdruck von \(u\) und \(v\) ist. Ersetzt man in dieser Gleichung
\[u\quad\text{durch}\quad\frac{\partial^{\nu_{\alpha+1}+\cdots+\nu_n}u}{\partial x_{\alpha+1}^{\nu_{\alpha+1}}\ldots\partial x_n^{\nu_n}},\]
und
\[v\quad\text{durch}\quad(-1)^{\nu_1+\cdots+\nu_{\alpha-1}}\frac{\partial^{\nu_1+\cdots+\nu_{\alpha-1}}v}{\partial x_1^{\nu_1}\ldots\partial x_{\alpha-1}^{\nu_{\alpha-1}}},\]
so erhält man
\[\begin{gathered}(-1)^{\nu_1+\cdots+\nu_{\alpha-1}}\frac{\partial^{\nu_1+\cdots+\nu_{\alpha-1}}v}{\partial x_1^{\nu_1}\ldots\partial x_{\alpha-1}^{\nu_{\alpha-1}}}\frac{\partial^{\nu_{\alpha}+\cdots+\nu_n}u}{\partial x_{\alpha}^{\nu_{\alpha}}\ldots\partial x_n^{\nu_n}}-(-1)^{\nu_1+\cdots+\nu_{\alpha}}\frac{\partial^{\nu_1+\cdots+\nu_{\alpha}}v}{\partial x_1^{\nu_1}\ldots\partial x_{\alpha}^{\nu_{\alpha}}}\frac{\partial^{\nu_{\alpha+1}+\cdots+\nu_n}u}{\partial x_{\alpha+1}^{\nu_{\alpha+1}}\ldots\partial x_n^{\nu_n}}\\=\frac{\partial Q_{\alpha}}{\partial x_{\alpha}}.\end{gathered}\]
Nimmt man für \(\alpha\) der Reihe nach die Zahlen \(1,\penalty300 2,\penalty300 \ldots n\) und zählt die betreffenden Gleichungen zusammen, so ergiebt sich
\[v\frac{\partial^{\nu_1+\cdots+\nu_n}u}{\partial x_1^{\nu_1}\ldots\partial x_n^{\nu_n}}-u(-1)^{\nu_1+\cdots+\nu_n}\frac{\partial^{\nu_1+\cdots+\nu_n}v}{\partial x_1^{\nu_1}\ldots\partial x_n^{\nu_n}}=\frac{\partial Q_1}{\partial x_1}+\cdots+\frac{\partial Q_n}{\partial x_n}.\]
Ersetzt man endlich noch \(v\) durch das Product aus \(v\) und einer bestimmten Function \(A_{\nu_1\ldots\nu_n}\), so findet man
\[v\left(A_{\nu_1\ldots\nu_n}\frac{\partial^{\nu_1+\cdots+\nu_n}u}{\partial x_1^{\nu_1}\ldots\partial x_n^{\nu_n}}\right)-u\left((-1)^{\nu_1+\cdots+\nu_n}\frac{\partial^{\nu_1+\cdots+\nu_n}(A_{\nu_1\ldots\nu_n}v)}{\partial x_1^{\nu_1}\ldots\partial x_n^{\nu_n}}\right)=\frac{\partial R_1}{\partial x_1}+\cdots+\frac{\partial R_n}{\partial x_n},\]
wo \(R_1\), \(\ldots\) \(R_n\) bilineare Differentialausdrücke von \(u\) und \(v\) sind.

Ist
\[A(u)=\sum A_{\nu_1\ldots\nu_n}\frac{\partial^{\nu_1+\cdots+\nu_n}u}{\partial x_1^{\nu_1}\ldots\partial x_n^{\nu_n}}\]
ein linearer (partieller) Differentialausdruck, so heisst
\[A'(u)=\sum(-1)^{\nu_1+\cdots+\nu_n}\frac{\partial^{\nu_1+\cdots+\nu_n}(A_{\nu_1\ldots\nu_n}u)}{\partial x_1^{\nu_1}\ldots\partial x_n^{\nu_n}}\]
der \emph{adjungirte} Differentialausdruck. Zwischen diesen beiden Differentialausdrücken findet man aus der letzten Formel durch Summation die Beziehung\FA{q-F13-9-21}
\[vA(u)-uA'(v)=\sum\frac{\partial A_{\nu}(u,v)}{\partial x_{\nu}},\tag{21.}\]
wo \(A_{\nu}(u,v)\) (\(\nu=1,\penalty300 2,\penalty300 \ldots n\)) \(n\) bilineare Differentialausdrücke von \(u\) und \(v\) sind.

Die Bedeutung dieser Gleichung beruht darauf, dass aus ihr umgekehrt geschlossen werden kann, \(A'(u)\) sei der adjungirte Ausdruck von \(A(u)\). \NFolio{F13}{208}Dies ist um so merkwürdiger, weil die bilinearen Ausdrücke \(A_\nu(u, v)\) durchaus nicht bestimmt sind, sondern mannichfache Formen annehmen können. Der Beweis jener Behauptung beruht auf dem Hülfssatze:

I. \emph{Sind \(A_1,\penalty300  A_2,\penalty300  \ldots A_n\) lineare Differentialausdrücke von \(u\), so ist in dem adjungirten Ausdruck von}
\[\frac{\partial A_1}{\partial x_1}+\frac{\partial A_2}{\partial x_2}+\cdots+\frac{\partial A_n}{\partial x_n}\]
\emph{der Coefficient von \(u\) gleich Null.}

Ist \(a\) eine bestimmte Function von \(x_1, \ldots x_n\), so ist
\[\frac{\partial}{\partial x_1}\left(a\frac{\partial^{\nu_1+\nu_2+\ldots+\nu_n}u}{\partial x_1^{\nu_1}\partial x_2^{\nu_2}\ldots\partial x_n^{\nu_n}}\right) = \frac{\partial a}{\partial x_1}\frac{\partial^{\nu_1+\nu_2+\ldots+\nu_n}u}{\partial x_1^{\nu_1}\partial x_2^{\nu_2}\ldots\partial x_n^{\nu_n}}+a\frac{\partial^{\nu_1+1+\nu_2+\ldots+\nu_n}u}{\partial x_1^{\nu_1+1}\partial x_2^{\nu_2}\ldots\partial x_n^{\nu_n}}.\]
Der adjungirte Differentialausdruck davon ist
\[(-1)^{\nu_1+\ldots+\nu_n}\left[\frac{\partial^{\nu_1+\nu_2+\ldots+\nu_n}\left(\frac{\partial a}{\partial x_1}u\right)}{\partial x_1^{\nu_1}\partial x_2^{\nu_2}\ldots\partial x_n^{\nu_n}}-\frac{\partial^{\nu_1+1+\nu_2+\ldots+\nu_n}au}{\partial x_1^{\nu_1+1}\partial x_2^{\nu_2}\ldots\partial x_n^{\nu_n}}\right],\]
verschwindet also für \(u = 1\). Ordnet man ihn daher nach den Ableitungen von \(u\), so ist der Coefficient von \(u\) gleich Null. Daraus ergiebt sich die obige Behauptung mittelst der Bemerkung, dass der adjungirte Ausdruck einer Summe gleich der Summe der adjungirten Ausdrücke der Summanden ist.

Seien nun \(A(u)\) und \(B(u)\) zwei lineare Differentialausdrücke, und seien irgend wie \(n\) bilineare Differentialausdrücke \(C_\nu(u, v)\) \((\nu = 1,\penalty300  2,\penalty300  \ldots n)\) so bestimmt, dass
\[vA(u)-uB(v) = \sum\frac{\partial C_\nu}{\partial x_\nu}\]
ist. Zieht man davon die Gleichung \Go{de-q-F13-9-21}{(21.)} ab, so erhält man
\[u(A'(v)-B(v)) = \sum\frac{\partial(C_\nu-A_\nu)}{\partial x_\nu}.\]
Denkt man sich für \(v\) eine bestimmte Function gesetzt, so sind beide Seiten dieser Gleichung lineare Differentialausdrücke von \(u\). Der adjungirte Ausdruck der linken Seite ist \(u(A'(v)-B(v))\). Im adjungirten Ausdruck der rechten Seite ist der Coefficient von \(u\) gleich Null. Folglich ist \(B(v) = A'(v)\).

Wir können daher den adjungirten Ausdruck eines andern von nun an durch die charakteristische Gleichung \Go{de-q-F13-9-21}{(21.)} definiren. Unmittelbar folgt aus derselben, dass der adjungirte Ausdruck von \(A'(u)\) gleich \(A(u)\) ist.

\NFolio{F13}{209}\Head{\SecMark{F13-s10}{§ 10. Der Reciprocitätssatz}§. 10. Der Reciprocitätssatz.}
Setzt man in der Gleichung\FA{q-F13-10-21}
\[vA(u)-uA'(v) = \sum\frac{\partial A_\nu(u, v)}{\partial x_\nu} \tag{21.}\]
\(B(u)\) an Stelle von \(u\), so erhält man
\[vAB(u)-B(u)A'(v) = \sum\frac{\partial A_\nu(B(u), v)}{\partial x_\nu}.\]

Setzt man ferner in der Gleichung
\[vB(u)-uB'(v) = \sum\frac{\partial B_\nu(u, v)}{\partial x_\nu}\]
\(A'(v)\) an Stelle von \(v\), so erhält man
\[A'(v)B(u)-uB'A'(v) = \sum\frac{\partial B_\nu(u, A'(v))}{\partial x_\nu}.\]

Durch Addition beider Gleichungen findet man
\[vAB(u)-uB'A'(v) = \sum\frac{\partial[A_\nu(B(u), v)+B_\nu(u, A'(v))]}{\partial x_\nu}.\]
Folglich ist \(B'A'\) der adjungirte Ausdruck von \(AB\).

I. \emph{Ist ein Differentialausdruck aus mehreren zusammengesetzt, so ist der adjungirte Ausdruck aus den adjungirten in der umgekehrten Reihenfolge zusammengesetzt.}

Der adjungirte Ausdruck von \(\frac{\partial A(u)}{\partial x_\alpha}\) ist daher \(-A'\left(\frac{\partial u}{\partial x_\alpha}\right)\), woraus ersichtlich ist, dass in demselben der Coefficient von \(u\) verschwindet.

In der Gleichung \Go{de-q-F13-10-21}{(21.)} denke man sich für \(u\) eine bestimmte Function gesetzt, und nehme auf beiden Seiten den adjungirten Ausdruck. Bezeichnet man mit \(A'_\nu(u, v)\) den adjungirten Ausdruck von \(A_\nu(u, v)\), wenn darin \(v\) als unbestimmte Function betrachtet wird, so erhält man\FA{q-F13-10-22}
\[vA(u)-A(uv) = -\sum A'_\nu\left(u, \frac{\partial v}{\partial x_\nu}\right). \tag{22.}\]

Aus dieser Gleichung lassen sich ähnliche Folgerungen ziehen, wie aus \Go{de-q-F13-3-5}{(5.)}. Hier wollen wir sie nur dazu benutzen, die allgemeinste Form der bilinearen Ausdrücke \(A_\nu(u, v)\) zu ermitteln. Ordnet man den bilinearen Differentialausdruck \(A(uv)-vA(u)\), der für \(v = 1\) verschwindet, nach den Ableitungen von \(v\), so möge sich ergeben
\[A(uv)-vA(u) = \sum\limits_\nu P_\nu(u)\frac{\partial v}{\partial x_\nu}+\sum\limits_{\nu,\alpha}P_{\nu\alpha}(u)\frac{\partial^2 v}{\partial x_\nu\partial x_\alpha}+\sum\limits_{\nu,\alpha,\beta}P_{\nu\alpha\beta}(u)\frac{\partial^3 v}{\partial x_\nu\partial x_\alpha\partial x_\beta}+\cdots,\] \NFolio{F13}{210}wo die Coefficienten lineare Differentialausdrücke von \(u\) sind. Und zwar bedeute \(P_{\nu\alpha}+P_{\alpha\nu}\), wenn \(\nu\) und \(\alpha\) verschieden sind, den auf irgend eine Weise in zwei Summanden zerlegten Coefficienten von \(\frac{\partial^2 v}{\partial x_\nu\partial x_\alpha}\), \(P_{\alpha\nu\nu}+P_{\nu\alpha\nu}+P_{\nu\nu\alpha}\) den beliebig in drei Theile zerlegten Coefficienten von \(\frac{\partial^3 v}{\partial x_\nu^2\partial x_\alpha}\), u. s. w. Auch braucht man die obige Entwicklung nicht mit den Gliedern der höchsten Ordnung, die wirklich vorkommen, zu schliessen, sondern kann noch beliebig viele Glieder höherer Ordnung hinzufügen, in denen die verschiedenen Coefficienten der nämlichen Ableitung Null zur Summe haben. Dann wird die Gleichung \Go{de-q-F13-10-22}{(22.)} identisch erfüllt, wenn man\FA{q-F13-10-23}
\[A_\nu(u, v) = P_\nu(u)v-\sum\limits_\alpha\frac{\partial(P_{\nu\alpha}(u)\ldotp v)}{\partial x_\alpha}+\sum\limits_{\alpha,\beta}\frac{\partial^2(P_{\nu\alpha\beta}(u)v)}{\partial x_\alpha\partial x_\beta}-\cdots \tag{23.}\]
setzt. Nimmt man aber in \Go{de-q-F13-10-22}{(22.)} auf beiden Seiten die adjungirten Ausdrücke in Bezug auf \(v\), so erhält man wieder die Gleichung \Go{de-q-F13-10-21}{(21.)}. Da ferner jeder beliebige bilineare Differentialausdruck in der Form \Go{de-q-F13-10-23}{(23.)} geschrieben werden kann, so braucht man nur den angegebenen Weg rückwärts zu durchlaufen, um sich zu überzeugen, dass \Go{de-q-F13-10-23}{(23.)} die allgemeinste Form der \(n\) bilinearen Differentialausdrücke ist, die in die Gleichung \Go{de-q-F13-10-21}{(21.)} eingehen.

\Head{\SecMark{F13-s11}{§ 11. Princip des letzten Multiplicators}§. 11. Princip des letzten Multiplicators.}
Ich wende mich jetzt zur Beantwortung der Frage, wie sich die Beziehungen zwischen adjungirten Differentialausdrücken gestalten, wenn an Stelle der unabhängigen Veränderlichen neue eingeführt werden. Zu dem Zwecke brauche ich die \emph{Jacobi}sche Formel, welche dem Princip des letzten Multiplicators zu Grunde liegt. Ich will daher in einer kurzen Digression eine neue Herleitung jener Formel mittheilen.

Wenn der (totale) lineare Differentialausdruck
\[a_1dx_1+\cdots+a_ndx_n = \sum a\,dx,\]
dessen Coefficienten Functionen von \(x_1, \ldots x_n\) sind, durch Einführung von \(n\) neuen unabhängigen Variabeln in \(\sum a'dx'\) übergeht, so verwandelt sich gleichzeitig der bilineare Differentialausdruck
\[\delta(\sum a\,dx)-d(\sum a\,\delta x) = \sum\limits_{\alpha,\beta}\left(\frac{\partial a_\alpha}{\partial x_\beta}-\frac{\partial a_\beta}{\partial x_\alpha}\right)dx_\alpha\delta x_\beta \tag{\(\alpha\).}\]
in \(\sum\left(\frac{\partial a'_\alpha}{\partial x'_\beta}-\frac{\partial a'_\beta}{\partial x'_\alpha}\right)dx'_\alpha\delta x'_\beta\), und heisst daher die \emph{bilineare Covariante} des linearen Differentialausdrucks (dieses Journal, Bd. 70, S. 73; Bd. 82, S. 235). \NFolio{F13}{211}Die Differentiale der ursprünglichen Variabeln sind mit denen der neuen durch die linearen Gleichungen
\[dx_\alpha = \sum\limits_\beta\frac{\partial x_\alpha}{\partial x'_\beta}dx'_\beta \qquad (\alpha = 1, 2, \ldots n)\]
verbunden, deren Determinante
\[\left|\frac{\partial x_\alpha}{\partial x'_\beta}\right| = D\]
sei. Durch jene Substitution mögen (Vgl. Bd. 82, S. 279) die \(n-2\) unabhängigen Differentialausdrücke
\[a_{\mu 1}dx_1+\cdots+a_{\mu n}dx_n \quad\text{in}\quad a'_{\mu 1}dx'_1+\cdots+a'_{\mu n}dx'_n \qquad (\mu = 1, 2, \ldots n-2)\]
übergehen. Seien \(u\) und \(v\) zwei unbestimmte Functionen von \(x_1, \ldots x_n\) und sei
\[W = \begin{vmatrix} \frac{\partial u}{\partial x_1} & \ldots & \frac{\partial u}{\partial x_n} \\ \frac{\partial v}{\partial x_1} & \ldots & \frac{\partial v}{\partial x_n} \\ a_{11} & \ldots & a_{1n} \\ \dots & \dots & \dots \\ a_{n-2,1} & \ldots & a_{n-2,n} \end{vmatrix} = \sum A_{\alpha\beta}\frac{\partial u}{\partial x_\alpha}\frac{\partial v}{\partial x_\beta}.\]
Da \(A_{\alpha\beta} = -A_{\beta\alpha}\) und \(A_{\alpha\alpha} = 0\) ist, so ist \(W\) ein alternirender bilinearer partieller Differentialausdruck. Bezeichnet \(W'\) die aus den transformirten Functionen \(u\), \(v\) und aus den Coefficienten der transformirten Formen analog gebildete Determinante, so ist
\[W' = WD.\]
Daher ist \(W\) eine \emph{Contravariante} der \((n-2)\) betrachteten Differentialausdrücke (\emph{Christoffel}, dieses Journal Bd. 70, S. 64). Ist aber (\(\alpha\).) eine Covariante und \(W\) eine Contravariante eines Formensystems, so ist (\emph{Aronhold}, dieses Journal Bd. 62 S. 339)
\[J = \frac{1}{2}\sum\limits_{\alpha,\beta}A_{\alpha\beta}\left(\frac{\partial a_\alpha}{\partial x_\beta}-\frac{\partial a_\beta}{\partial x_\alpha}\right) = \sum A_{\alpha\beta}\frac{\partial a_\alpha}{\partial x_\beta} = -\sum A_{\alpha\beta}\frac{\partial a_\beta}{\partial x_\alpha} \tag{\(\beta\).}\]
eine Invariante desselben; und wenn \(J'\) aus den Coefficienten der transformirten Formen ebenso zusammengesetzt ist, wie \(J\) aus denen der gegebenen, so ist
\[J' = JD.\]

\NFolio{F13}{212}Betrachten wir jetzt ein System von \(n-1\) unabhängigen Differentialausdrücken
\[a_{\mu 1}dx_1+\cdots+a_{\mu n}dx_n \qquad (\mu = 1, 2, \ldots n-1). \tag{\(\gamma\).}\]
Dieselben haben eine lineare Contravariante
\[U = \begin{vmatrix} \frac{\partial u}{\partial x_1} & \ldots & \frac{\partial u}{\partial x_n} \\ a_{11} & \ldots & a_{1n} \\ \dots & \dots & \dots \\ a_{n-1,1} & \ldots & a_{n-1,n} \end{vmatrix} = \sum A_\alpha\frac{\partial u}{\partial x_\alpha},\]
welche der ihnen \emph{adjungirte} partielle Differentialausdruck genannt wird (dieses Journal Bd. 82, S. 268). Mit der analogen Contravariante des transformirten Systems ist sie durch die Gleichung
\[U' = UD \tag{\(\delta\).}\]
verknüpft. Ferner sind nach (\(\beta\).) die \(n-1\) Ausdrücke
\[J_\mu = \sum\limits_{\alpha,\beta}\frac{\partial A_\alpha}{\partial a_{\mu\beta}}\frac{\partial a_{\mu\beta}}{\partial x_\alpha} \qquad (\mu = 1, 2, \ldots n-1)\]
Invarianten des Formensystems (\(\gamma\).), und folglich ist auch ihre Summe
\[J = \sum\limits_\mu J_\mu = \sum\limits_\alpha\sum\limits_{\mu,\beta}\frac{\partial A_\alpha}{\partial a_{\mu\beta}}\frac{\partial a_{\mu\beta}}{\partial x_\alpha} = \sum\limits_\alpha\frac{\partial A_\alpha}{\partial x_\alpha}\]
eine Invariante desselben, welche mit der nämlichen Invariante des transformirten Systems durch die Gleichung
\[J' = JD \tag{\(\varepsilon\).}\]
verbunden ist. Ist nun aber vermöge der angewendeten Substitution
\[U = A_1\frac{\partial u}{\partial x_1}+\cdots+A_n\frac{\partial u}{\partial x_n} = A'_1\frac{\partial u}{\partial x'_1}+\cdots+A'_n\frac{\partial u}{\partial x'_n},\]
so ist nach (\(\delta\).)
\[U' = (A'_1D)\frac{\partial u}{\partial x'_1}+\cdots+(A'_nD)\frac{\partial u}{\partial x'_n}\]
und daher
\[J' = \sum\frac{\partial(A'_\alpha D)}{\partial x'_\alpha},\]
also nach (\(\varepsilon\).)
\[\sum\frac{\partial(A'_\alpha D)}{\partial x'_\alpha} = D\sum\frac{\partial A_\alpha}{\partial x_\alpha}. \tag{24.}\]
(\emph{Jacobi}, dieses Journal Bd. 27, S. 243. Die obige Herleitung ist eine Verallgemeinerung der Methode, durch welche \emph{Jacobi}, l. c. S. 203, einen speciellen Fall des obigen Satzes begründet hat.)

\NFolio{F13}{213}Sind \(A_1, \ldots A_n\) lineare Differentialausdrücke einer unbestimmten Function, oder mehrfach lineare Differentialausdrücke mehrerer unbestimmten Functionen, so sind auch
\[A'_\alpha = \sum\limits_\beta A_\beta\frac{\partial x'_\alpha}{\partial x_\beta}, \qquad (\alpha = 1, 2, \ldots n)\]
lineare Differentialausdrücke.

Es mögen nun die in die Gleichung \Go{de-q-F13-10-21}{(21.)} eingehenden Differentialausdrücke \(A(u)\), \(A'(u)\), \(A_\nu(u, v)\) durch Einführung der neuen Variabeln in \(P(u)\), \(Q(u)\) und \(R_\nu(u, v)\) übergehen. Dann ist
\[vP(u)-uQ(v) = \sum\frac{\partial R_\nu(u, v)}{\partial x_\nu} = \frac{1}{D}\sum\frac{\partial(R'_\nu(u, v)\ldotp D)}{\partial x'_\nu},\]
wo \(R'_\nu(u, v)\) bilineare Differentialausdrücke sind, und die Substitutionsdeterminante \(D\) eine bestimmte Function von \(x'_1, \ldots x'_n\) ist. Multiplicirt man mit \(D\) und ersetzt \(v\) durch \(\frac{v}{D}\), so erhält man
\[vP(u)-u\left(Q\left(\frac{v}{D}\right)\ldotp D\right) = \sum\frac{\partial}{\partial x'_\nu}\left(R'_\nu\left(u, \frac{v}{D}\right)\ldotp D\right).\]
Folglich ist \(Q\left(\frac{u}{D}\right)\ldotp D\) der adjungirte Ausdruck von \(P(u)\).

Zürich, im Februar 1877.

\selectlanguage{german}\frenchspacing
\UnitStart{F14}{1}{1879a. Homogene totale Differentialgleichungen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 86 (1879), pp.~1–19}
\NFolio{F14}{1}\ChapTitle{Ueber homogene totale Differentialgleichungen.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
\Head{\SecMark{F14-s1}{§ 1}§. 1.}
Die Integration der totalen Differentialgleichungen zwischen drei Veränderlichen, welche der Integrabilitätsbedingung Genüge leisten, ist von \emph{Euler} an einer Reihe von Beispielen erläutert worden, in denen fast allen die Coefficienten homogene Functionen gleichen Grades sind. (Inst. calc. int. vol. III, 1--26.) Ich stelle mir desshalb hier die Aufgabe, überhaupt die Eigenschaften homogener totaler Differentialgleichungen zwischen \(n\) Veränderlichen zu untersuchen. Zu dem Ende schicke ich aus meiner Abhandlung \emph{\Go{de-F10}{Ueber das Pfaffsche Problem}} (dieses Journal Bd. 82, S. 230), die ich kurz mit \emph{A.} citiren werde, einige allgemeine Sätze voraus.

Jeder lineare Differentialausdruck\FA{q-F14-1-1}
\[a_1\,dx_1+a_2\,dx_2+\cdots+a_n\,dx_n = \sum a\,dx, \tag{1.}\]
in welchem \(a_1, \ldots a_n\) Functionen von \(x_1, \ldots x_n\) sind, kann auf eine der beiden Formen\FA{q-F14-1-2}
\[z_{r+1}\,dz_1+\cdots+z_{2r}\,dz_r \tag{2.}\]
oder\FA{q-F14-1-2s}
\[dz+z_{r+1}\,dz_1+\cdots+z_{2r}\,dz_r \tag{2*.}\]
gebracht werden, wo \(z, z_1 \ldots z_{2r}\) unabhängige Functionen von \(x_1, \ldots x_n\) bedeuten. Im ersten Falle heisst er von der \(2r\)ten, im andern von der \((2r+1)\)ten Klasse. Die Klasse \(p\) ist gleich der kleinsten Anzahl unabhängiger Variabeln, mittelst deren sich der Differentialausdruck darstellen lässt. Zu ihrer Berechnung dient die folgende Regel. Wenn in einer Determinante alle Unterdeterminanten \((m+1)\)ten Grades verschwinden, die \(m\)ten Grades aber nicht sämmtlich Null sind, so nenne ich \(m\) den \emph{Rang} der Determinante.

\NFolio{F14}{2}Ist nun\FA{q-F14-1-3}
\[a_{\alpha\beta} = \frac{da_\alpha}{dx_\beta}-\frac{da_\beta}{dx_\alpha}, \tag{3.}\]
und ist der Rang der schiefen Determinante\FA{q-F14-1-4}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} \\ \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} \end{vmatrix} \tag{4.}\]
gleich \(2r\), der Rang der schiefen Determinante\FA{q-F14-1-5}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1 \\ \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n \\ -a_1 & \ldots & -a_n & 0 \end{vmatrix} \tag{5.}\]
aber gleich \(2s\), so ist die Klasse des Differentialausdrucks \Go{de-q-F14-1-1}{(1.)}\FA{q-F14-1-6}
\[p = r+s. \tag{6.}\]

Bei jeder Transformation des Differentialausdrucks sind die Zahlen \(r\), \(s\) und daher auch \(p\) invariant. Die Invariante \(r\) kann auch definirt werden als die kleinste Anzahl cogredienter linearer Relationen, die zwischen den Variabeln \(u_1, \ldots u_n\); \(v_1, \ldots v_n\) bestehen müssen, damit die Form
\[W = \sum a_{\alpha\beta}\,u_\alpha v_\beta,\]
welche die \emph{bilineare Covariante} des Differentialausdrucks \Go{de-q-F14-1-1}{(1.)} heisst, verschwinde. Die Invariante \(s\) kann auch erklärt werden als die kleinste Anzahl cogredienter linearer Relationen, die zwischen den nämlichen Veränderlichen bestehen müssen, damit ausser der bilinearen Form \(W\) noch die linearen Formen
\[U = \sum a_\alpha u_\alpha, \qquad V = \sum a_\beta v_\beta\]
verschwinden. Zugleich ist \(s\) die Anzahl der Integrale der Differentialgleichung
\[a_1\,dx_1+\cdots+a_n\,dx_n = 0, \tag{7.}\]
d. h. die kleinste Anzahl vollständiger Differentiale, aus denen der Ausdruck \Go{de-q-F14-1-1}{(1.)} linear zusammengesetzt werden kann.

Zwischen den beiden Zahlen \(r\) und \(s\) besteht der Zusammenhang, dass \(s\) entweder gleich \(r\) oder gleich \(r+1\) ist. Mithin ergeben sich nach Gleichung \Go{de-q-F14-1-6}{(6.)} zwischen den Invarianten \(p\), \(r\), \(s\) die folgenden Beziehungen:

Ist \(s = r\), so ist \(p = 2r = 2s\), also gerade.

Ist \(s = r+1\), so ist \(p = 2r+1 = 2s-1\), also ungerade.

\NFolio{F14}{3}Ist \(p\) gerade, so ist \(r = \frac{p}{2}\) und \(s = \frac{p}{2}\).

Ist \(p\) ungerade, so ist \(r = \frac{p-1}{2}\) und \(s = \frac{p+1}{2}\).

Nach \emph{A.} \Go{de-F10-s7}{§. 7} ist die Klasse \(p\) des Differentialausdrucks \Go{de-q-F14-1-1}{(1.)} gerade oder ungerade, je nachdem sich die Form
\[V = a_1v_1+\cdots+a_nv_n\]
aus den Formen
\[V_\alpha = a_{\alpha 1}v_1+\cdots+a_{\alpha n}v_n \qquad (\alpha = 1, \ldots n)\]
linear zusammensetzen lässt oder nicht. Daraus folgt, dass \(p\) gerade oder ungerade ist, je nachdem sich die Gleichungen\FA{q-F14-1-8}
\[a_{\alpha 1}u_1+\cdots+a_{\alpha n}u_n+a_\alpha u = 0 \qquad (\alpha = 1, \ldots n) \tag{8.}\]
durch einen nicht verschwindenden Werth von \(u\) oder allein durch den Werth \(u = 0\) befriedigen lassen. Denn multiplicirt man die Gleichungen \Go{de-q-F14-1-8}{(8.)} oder, da \(a_{\alpha\beta} = -a_{\beta\alpha}\) ist, die Gleichungen
\[a_{1\beta}u_1+\cdots+a_{n\beta}u_n = a_\beta u \qquad (\beta = 1, \ldots n)\]
der Reihe nach mit \(v_1, \ldots v_n\) und addirt sie, so erhält man\FA{q-F14-1-8s}
\[V_1u_1+\cdots+V_nu_n = Vu. \tag{8*.}\]

Wenn daher den Gleichungen \Go{de-q-F14-1-8}{(8.)} durch einen von Null verschiedenen Werth von \(u\) genügt wird, so lässt sich \(V\) aus \(V_1, \ldots V_n\) linear zusammensetzen, und \(p\) ist gerade; lässt sich umgekehrt \(V\) aus \(V_1, \ldots V_n\) zusammensetzen, so besteht eine Gleichung von der Form \Go{de-q-F14-1-8s}{(8*.)}, in welcher \(u\) von Null verschieden ist, und daraus ergeben sich durch Vergleichung der Coefficienten von \(v_1, \ldots v_n\) die Gleichungen \Go{de-q-F14-1-8}{(8.)}. Folglich muss, wenn den Gleichungen \Go{de-q-F14-1-8}{(8.)} nur durch den Werth \(u = 0\) genügt werden kann, \(p\) ungerade sein. (Vgl. \emph{Christoffel}, dieses Journal Bd. 70, S. 242; \emph{Darboux}, \emph{Liouv.} Journ. 1874, p. 361.)

\Head{\SecMark{F14-s2}{§ 2}§. 2.}
Wenn man den Differentialausdruck \Go{de-q-F14-1-2}{(2.)} durch \(z_{r+\varrho}\) dividirt, so wird seine Klasse um 1 erniedrigt; wenn man aber den Ausdruck \Go{de-q-F14-1-2s}{(2*.)} mit \(w\) multiplicirt, und \(w\) eine von \(z, z_1 \ldots z_{2r}\) unabhängige Function von \(x_1, \ldots x_n\) ist, so wird seine Klasse um 1 erhöht. Wenn man von dem \NFolio{F14}{4}Ausdruck \Go{de-q-F14-1-2s}{(2*.)} \(dz\) subtrahirt, so wird seine Klasse um 1 vermindert; wenn man aber zu dem Ausdruck \Go{de-q-F14-1-2}{(2.)} \(dz\) addirt und \(z\) von \(z_1, \ldots z_{2r}\) unabhängig ist, so wird seine Klasse um 1 vermehrt. Diese Bemerkungen führen zu der Aufgabe, allgemein die Veränderungen zu untersuchen, welche die Klasse eines Differentialausdrucks erfährt, wenn derselbe mit einem Factor multiplicirt oder um ein vollständiges Differential vermehrt wird.

Sei\FA{q-F14-2-9}
\[w\sum a\,dx = \sum a'\,dx, \tag{9.}\]
und mögen die Zahlen \(p'\), \(r'\), \(s'\) für diesen Ausdruck dieselbe Bedeutung haben, wie \(p\), \(r\), \(s\) für den Ausdruck \Go{de-q-F14-1-1}{(1.)}. Dann ist \(s'\) die kleinste Anzahl congredienter\Sic{f134} linearer Relationen, die zwischen den Veränderlichen \(u_1, \ldots u_n\); \(v_1, \ldots v_n\) bestehen müssen, damit die linearen Formen
\[w\sum a_\alpha u_\alpha = wU, \qquad w\sum a_\beta v_\beta = wV\]
nebst der bilinearen Form
\[\begin{aligned} w\sum a_{\alpha\beta}u_\alpha v_\beta+\left(\sum\frac{\partial w}{\partial x_\beta}v_\beta\right)\left(\sum a_\alpha u_\alpha\right)&-\left(\sum\frac{\partial w}{\partial x_\alpha}u_\alpha\right)\left(\sum a_\beta v_\beta\right) \\ &= wW+\left(\sum\frac{\partial w}{\partial x_\beta}v_\beta\right)U-\left(\sum\frac{\partial w}{\partial x_\alpha}u_\alpha\right)V \end{aligned}\]
verschwinden. Da aber diese Formen genau für die nämlichen Werthe Null sind, wie \(U\), \(V\), \(W\), so ist \(s' = s\). Oder:

Die Zahl \(s\) ist die kleinste Anzahl vollständiger Differentiale, aus denen der Ausdruck \Go{de-q-F14-1-1}{(1.)} zusammengesetzt werden kann. Ist aber
\[\sum a\,dx = \sideset{}{_1^s}\sum\limits_\sigma g_\sigma\,df_\sigma,\]
so ist
\[\sum a'\,dx = \sideset{}{_1^s}\sum\limits_\sigma w\,g_\sigma\,df_\sigma.\]
Folglich ist die kleinste Anzahl vollständiger Differentiale, aus denen der Ausdruck \Go{de-q-F14-2-9}{(9.)} zusammengesetzt werden kann, \(s' \leq s\). Da aber \Go{de-q-F14-1-1}{(1.)} aus \Go{de-q-F14-2-9}{(9.)} durch Multiplication mit \(\frac{1}{w}\) entsteht, so ist auch \(s \leq s'\) und daher \(s' = s\). Folglich ist \(r'\) entweder gleich \(s\) oder gleich \(s-1\).

Ist also \(s = r\), so ist \(r'\) entweder gleich \(r\) oder gleich \(r-1\) und desshalb nach \Go{de-q-F14-1-6}{(6.)} \(p'\) entweder gleich \(p\) oder gleich \(p-1\).

\NFolio{F14}{5}Ist aber \(s = r+1\), so ist \(r'\) entweder gleich \(r+1\) oder \(r\), und daher \(p\)\Sic{f135} entweder gleich \(p+1\) oder \(p\).

Sei zweitens \(z\) eine Function von \(x_1, \ldots x_n\) und
\[\sum(a\,dx)+dz = \sum a'dx \tag{9*.}\]
und mögen wieder \(p'\), \(r'\), \(s'\) für diesen Ausdruck dasselbe bedeuten, wie \(p\), \(r\), \(s\) für \Go{de-q-F14-1-1}{(1.)}. Dann ist
\[a'_{\alpha\beta} = \frac{\partial a'_\alpha}{\partial x_\beta}-\frac{\partial a'_\beta}{\partial x_\alpha} = \frac{\partial}{\partial x_\beta}\left(a_\alpha+\frac{\partial z}{\partial x_\alpha}\right)-\frac{\partial}{\partial x_\alpha}\left(a_\beta+\frac{\partial z}{\partial x_\beta}\right) = a_{\alpha\beta}.\]

Da \(2r\) der Rang der Determinante \Go{de-q-F14-1-4}{(4.)} ist, so muss demnach \(r' = r\) sein. Folglich ist \(s'\) entweder gleich \(r\) oder gleich \(r+1\).

Ist also \(r = s\), so ist \(s'\) entweder gleich \(s\) oder gleich \(s+1\), und daher \(p'\) entweder gleich \(p\) oder gleich \(p+1\).

Ist aber \(r = s-1\), so ist \(s'\) entweder gleich \(s-1\) oder gleich \(s\) und daher \(p'\) entweder gleich \(p-1\) oder gleich \(p\). Es ergeben sich also die Sätze:

I. \emph{Wird ein Differentialausdruck mit einem Factor multiplicirt, so bleibt die Invariante \(s\) ungeändert; wird er um ein vollständiges Differential vermehrt, so bleibt die Invariante \(r\) ungeändert.}

II. \emph{Bleibt die Klasse eines Differentialausdrucks, wenn er mit einem Factor multiplicirt wird, nicht ungeändert, so wird sie, wenn sie gerade ist, um 1 erniedrigt, wenn sie ungerade ist, um 1 erhöht.}

III. \emph{Bleibt die Klasse eines Differentialausdrucks, wenn er um ein vollständiges Differential vermehrt wird, nicht ungeändert, so wird sie, wenn sie gerade ist, um 1 erhöht, wenn sie ungerade ist, um 1 erniedrigt.}

Da \(p\) die kleinste Anzahl unabhängiger Variabeln ist, mittelst deren der Ausdruck \Go{de-q-F14-1-1}{(1.)} dargestellt werden kann, so kann \(p\) nicht grösser als \(n\) sein. Mithin ergiebt sich aus den Sätzen II. und III. die Folgerung:

IV. \emph{Ist die Klasse eines Differentialausdrucks der Anzahl der unabhängigen Variabeln gleich, so bleibt sie, falls sie gerade ist, bei Vermehrung desselben um ein vollständiges Differential, falls sie ungerade ist, bei Multiplication desselben mit einem Factor ungeändert.}

\NFolio{F14}{6}\Head{\SecMark{F14-s3}{§ 3}§. 3.}
Ich nehme jetzt an, dass \(a_1, \ldots a_n\) homogene Functionen des nämlichen Grades \(g\) von \(x_1, \ldots x_n\) sind. Dann ist
\[\frac{\partial a_\alpha}{\partial x_1}x_1+\cdots+\frac{\partial a_\alpha}{\partial x_n}x_n = ga_\alpha.\]

Setzt man ferner\FA{q-F14-3-10}
\[a_1x_1+\cdots+a_nx_n = a, \tag{10.}\]
so ergiebt sich durch Differentiation nach \(x_\alpha\)
\[\frac{\partial a_1}{\partial x_\alpha}x_1+\cdots+\frac{\partial a_n}{\partial x_\alpha}x_n+a_\alpha = \frac{\partial a}{\partial x_\alpha}.\]
Durch Subtraction dieser beiden Gleichungen erhält man unter Anwendung der Bezeichnung \Go{de-q-F14-1-3}{(3.)}\FA{q-F14-3-11}
\[a_{\alpha 1}x_1+\cdots+a_{\alpha n}x_n = (g+1)a_\alpha-\frac{\partial a}{\partial x_\alpha}. \qquad (\alpha = 1, \ldots n) \tag{11.}\]

Sei nun zunächst \(a = 1\) (oder eine von Null verschiedene Constante). Da \(a\) eine homogene Function \((g+1)\)ten Grades ist, so muss in diesem Falle \(g+1 = 0\) sein. Die Gleichungen \Go{de-q-F14-3-10}{(10.)} und \Go{de-q-F14-3-11}{(11.)}
\[\begin{aligned} a_1x_1+\cdots+a_nx_n &= 1, \\ a_{\alpha 1}x_1+\cdots+a_{\alpha n}x_n &= 0 \qquad (\alpha = 1, \ldots n) \end{aligned}\]
zeigen, dass die linearen Formen \(V_\alpha\) für \(v_1 = x_1, \ldots v_n = x_n\) verschwinden, während \(V\) für dieses Werthsystem nicht verschwindet. Daher lässt sich \(V\) nicht aus den Formen \(V_1, \ldots V_n\) linear zusammensetzen, und folglich ist die Klasse \(p\) des Differentialausdrucks \Go{de-q-F14-1-1}{(1.)} ungerade.

I. \emph{Ist \(a = 1\), also \(g = -1\), so ist \(p\) ungerade.}

Ist aber \(a = 0\) und \(g\) nicht gleich \(-1\), so zeigen die Gleichungen \Go{de-q-F14-3-11}{(11.)}
\[a_{\alpha 1}x_1+\cdots+a_{\alpha n}x_n = (g+1)a_\alpha,\]
dass den linearen Gleichungen \Go{de-q-F14-1-8}{(8.)} durch einen von Null verschiedenen Werth \(u = g+1\) Genüge geschieht. Daher ist \(p\) gerade.

II. \emph{Ist \(a = 0\) und \(g\) nicht gleich \(-1\), so ist \(p\) gerade.}

\NFolio{F14}{7}Sei \(p\) gerade und \(a\) von Null verschieden, dann erfüllt der Ausdruck
\[\frac{1}{a}(a_1\,dx_1+\cdots+a_n\,dx_n)\]
die Voraussetzung des Satzes I. Daher ist seine Klasse ungerade, also, da \(p\) gerade ist, nicht gleich \(p\). Nach §. 3\Sic{f136}, II. ist sie folglich \(p-1\).

III. \emph{Die Klasse des Differentialausdrucks \(a_1\,dx_1+\cdots+a_n\,dx_n\), dessen Coefficienten homogene Functionen gleichen Grades sind, wird, wenn sie gerade ist, und wenn \(a = a_1x_1+\cdots+a_nx_n\) von Null verschieden ist, um 1 erniedrigt, indem derselbe durch \(a\) dividirt wird.}

Sei \(p\) ungerade und \(g\) nicht gleich \(-1\), dann kann man eine homogene Function \((g+1)\)ten Grades \(z\) so bestimmen, dass der (homogene) Differentialausdruck
\[a_1\,dx_1+\cdots+a_n\,dx_n-dz\]
die Voraussetzungen des Satzes II. erfüllt. Zu dem Ende muss
\[\left(a_1-\frac{\partial z}{\partial x_1}\right)x_1+\cdots+\left(a_n-\frac{\partial z}{\partial x_n}\right)x_n = 0\]
oder
\[a = a_1x_1+\cdots+a_nx_n = \frac{\partial z}{\partial x_1}x_1+\cdots+\frac{\partial z}{\partial x_\alpha}x_n = (g+1)z\text{\Sic{f137}}\]
sein. Dann ist die Klasse des neuen Differentialausdrucks gerade, also, da \(p\) ungerade ist, von \(p\) verschieden. Nach \Go{de-F14-s2}{§. 2}, III. ist sie daher gleich \(p-1\).

IV. \emph{Die Klasse des Differentialausdrucks \(a_1\,dx_1+\cdots+a_n\,dx_n\), dessen Coefficienten homogene Functionen \(g\)ten Grades sind, wird, wenn sie ungerade ist, und wenn \(g\) nicht gleich \(-1\) ist, um 1 erniedrigt, indem von demselben}
\[d\,\frac{a_1x_1+\cdots+a_nx_n}{g+1}\]
\emph{subtrahirt wird.}

Unter den in den Sätzen III. und IV. gemachten Annahmen kann man also die Klasse des Differentialausdrucks \Go{de-q-F14-1-1}{(1.)} um 1 reduciren. Die Annahmen sind aber der Art, dass die beiden Reductionen nicht nach einander ausgeführt werden können.

Für \(p = 1\) ergiebt sich aus Satz IV. die auch unmittelbar aus dem \emph{Euler}schen Satze über die homogenen Functionen ersichtliche Folgerung:

\NFolio{F14}{8}V. \emph{Ist der Differentialausdruck \Go{de-q-F14-1-1}{(1.)} ein vollständiges Differential und ist \(g\) nicht gleich \(-1\), so ist}
\[\int(a_1\,dx_1+\cdots+a_n\,dx_n) = \frac{1}{g+1}(a_1x_1+\cdots+a_nx_n).\]

Daraus fliesst als Corollar der Satz:

VI. \emph{Ist \(a = 0\), während \(a_1, \ldots a_n\) nicht alle verschwinden, so kann der Differentialausdruck \Go{de-q-F14-1-1}{(1.)} nur dann ein vollständiges Differential sein, wenn \(g = -1\) ist.}

Für \(p = 2\) ergiebt sich aus dem Satze III. die Folgerung:

VII. \emph{Wird die Differentialgleichung \(a_1\,dx_1+\cdots+a_n\,dx_n = 0\) durch eine einzige endliche Gleichung befriedigt, so ist dieselbe}
\[\int\frac{a_1\,dx_1+\cdots+a_n\,dx_n}{a_1x_1+\cdots+a_nx_n} = k,\]
\emph{vorausgesetzt, dass \(a_1x_1+\cdots+a_nx_n\) von Null verschieden ist.}

Die Klasse \(p\) des Differentialausdrucks \Go{de-q-F14-1-1}{(1.)} kann nicht grösser als \(n\) sein. Damit \(p = n\) sei, ist erforderlich und hinreichend, dass bei geradem \(n\) die Determinante \Go{de-q-F14-1-4}{(4.)} bei ungeradem \(n\) die Determinante \Go{de-q-F14-1-5}{(5.)} von Null verschieden sei. Ist \(a = 0\), so folgt aus den Gleichungen \Go{de-q-F14-3-10}{(10.)} und \Go{de-q-F14-3-11}{(11.)}
\[\begin{aligned} a_{\alpha 1}x_1+\cdots+a_{\alpha n}x_n &= (g+1)a_\alpha, \qquad (\alpha = 1, \ldots n) \\ a_1x_1+\cdots+a_nx_n &= 0, \end{aligned}\]
dass die Determinante \Go{de-q-F14-1-5}{(5.)} verschwindet.

VIII. \emph{Ist \(a = 0\) und \(n\) ungerade, so ist \(p < n\).}

Ist nicht nur \(a = 0\), sondern auch \(g = -1\), so folgt aus den Gleichungen \Go{de-q-F14-3-11}{(11.)}
\[a_{\alpha 1}x_1+\cdots+a_{\alpha n}x_n = 0, \qquad (\alpha = 1, \ldots n)\]
dass die Determinante \Go{de-q-F14-1-4}{(4.)} verschwindet.

IX. \emph{Ist \(a = 0\) und \(g = -1\), so ist \(p < n\).}

Die beiden Sätze VIII. und IX. können auch leicht aus der Identität
\[a_1\,dx_1+\cdots+a_n\,dx_n = a\frac{dx_1}{x_1}+x_1a_2\,d\frac{x_2}{x_1}+\cdots+x_1a_n\,d\frac{x_n}{x_1}\]
geschlossen werden.

\NFolio{F14}{9}Sei \(a = 0\), \(g\) nicht gleich \(-1\) und \(p = n\), also nach Satz II. \(n\) gerade. Ist dann \(w\) irgend eine homogene Function \((g+1)\)ten Grades, so erfüllt der Ausdruck
\[\frac{1}{w}(a_1\,dx_1+\cdots+a_n\,dx_n)\]
die Voraussetzungen des Satzes IX. Seine Klasse ist daher kleiner als \(n\), also nach \Go{de-F14-s2}{§. 2}, II gleich \(n-1\).

X. \emph{Ist \(a = 0\), \(g\) nicht gleich \(-1\), und \(p = n\), so wird die Klasse des Differentialausdrucks \Go{de-q-F14-1-1}{(1.)} um 1 erniedrigt, indem derselbe durch eine beliebige homogene Function \((g+1)\)ten Grades dividirt wird.}

\Head{\SecMark{F14-s4}{§ 4}§. 4.}
Die in \Go{de-F14-s3}{§. 3} entwickelten Sätze will ich jetzt in einigen Beispielen dazu benutzen, den Ausdruck \Go{de-q-F14-1-1}{(1.)} auf die reducirte Form \Go{de-q-F14-1-2}{(2.)} oder \Go{de-q-F14-1-2s}{(2.*)} zu bringen. Sind \(a_1, \ldots a_n\) ganze homogene lineare Functionen von \(x_1, \ldots x_n\),
\[a_\alpha = c_{1\alpha}x_1+c_{2\alpha}x_2+\cdots+c_{n\alpha}x_n, \qquad (\alpha = 1, 2, \ldots n)\]
so gelingt dies in vielen Fällen durch eine lineare Substitution.

1) Sei \(a_1x_1+\cdots+a_nx_n = 0\), also (\Go{de-F14-s3}{§. 3}, II.) \(p\) gerade \((= 2r)\). Dann ist \(a_1y_1+\cdots+a_ny_n\) eine alternirende bilineare Form von \(x_1, \ldots x_n\); \(y_1, \ldots y_n\), deren Determinante den Rang \(2r\) hat. Daher lässt sie sich (\emph{A.} \Go{de-F10-s9}{§. 9}.) auf die Form
\[a_1y_1+\cdots+a_ny_n = \sideset{}{_1^r}\sum\limits_\varrho X_\varrho Y_{r+\varrho}-X_{r+\varrho}Y_\varrho\]
reduciren, wo die Grössen \(X_\mu\) \((\mu = 1, \ldots 2r)\) unabhängige homogene lineare Functionen von \(x_1, \ldots x_n\) und die Grössen \(Y_\mu\) die nämlichen Functionen von \(y_1, \ldots y_n\) bedeuten. Ersetzt man daher \(y_\alpha\) durch \(dx_\alpha\), so erhält man
\[\sum a\,dx = \sideset{}{_1^r}\sum\limits_\varrho X_\varrho\,dX_{r+\varrho}-X_{r+\varrho}\,dX_\varrho = \sideset{}{_1^r}\sum\limits_\varrho X_\varrho^2\,d\,\frac{X_{r+\varrho}}{X_\varrho}.\]
(Vgl. \emph{Euler}, Inst. calc. int. vol. III, 13).

2) Sei \(p\) ungerade \((= 2r+1)\). Dann erfüllt (\Go{de-F14-s3}{§. 3}, IV.) der Ausdruck
\[a_1\,dx_1+\cdots+a_n\,dx_n-\frac{1}{2}\,da\] \NFolio{F14}{10}die Voraussetzungen der vorigen Nummer, und daher ist
\[a_1\,dx_1+\cdots+a_n\,dx_n = \frac{1}{2}\,da+\sum\limits_\varrho X_\varrho^2\,d\,\frac{X_{r+\varrho}}{X_\varrho}.\]
Die auf der rechten Seite dieser Gleichung vorkommenden \(2r+1\) Functionen sind unter einander unabhängig, weil sich der Ausdruck \Go{de-q-F14-1-1}{(1.)} nicht durch weniger als \(p = 2r+1\) unabhängige Variable darstellen lässt. Die Gleichung enthält die bekannte Zerlegung einer bilinearen Form in eine symmetrische und eine alternirende.

3) Sei \(p\) gerade \((= 2r)\) und kleiner als \(n\). Dann ist der Rang der Determinante \Go{de-q-F14-1-4}{(4.)} gleich \(2r\). Die Bezeichnung der Variabeln sei so gewählt, dass in den \(2r\) ersten Zeilen von \Go{de-q-F14-1-4}{(4.)} eine Unterdeterminante \(2r\)ten Grades von Null verschieden ist. Dann kann (\emph{A.} \Go{de-F10-s27}{§. 27}) die Reduction des Differentialausdrucks \Go{de-q-F14-1-1}{(1.)} mit der Integration des Systems von Differentialgleichungen
\[a_{\alpha 1}\,dx_1+\cdots+a_{\alpha n}dx_n = 0 \qquad (\alpha = 1, \ldots n)\]
begonnen werden, in welchem nur die \(2r\) ersten Gleichungen unabhängig sind. Da die Coefficienten \(a_{\alpha\beta}\) constant sind, so sind
\[a_{\mu 1}x_1+\cdots+a_{\mu n}x_n = k_\mu \qquad (\mu = 1, \ldots 2r)\]
\(2r\) unabhängige Integrale desselben. Wenn man daher die Grössen
\[y_\mu = a_{\mu 1}x_1+\cdots+a_{\mu n}x_n \qquad (\mu = 1, \ldots 2r)\]
als neue Variable einführt, so geht der Differentialausdruck \Go{de-q-F14-1-1}{(1.)} nach \emph{A.} \Go{de-F10-s27}{§. 27} in einen andern über, der nur die Variabeln \(y_1, \ldots y_{2r}\) enthält, und dessen Invariante \(p = 2r\) ist. (Vgl. \emph{Kronecker}, Monatsberichte der Berliner Akademie 1874, S. 402.)

4) Sei \(p = 2r = n\). Dann ist die Determinante \Go{de-q-F14-1-4}{(4.)} von Null verschieden. Ist also
\[a_1y_1+\cdots+a_ny_n = \sum c_{\alpha\beta}x_\alpha y_\beta,\]
so ist die Determinante \(|uc_{\alpha\beta}+vc_{\beta\alpha}|\) nicht identisch Null, weil sie für \(u = 1\), \(v = -1\) nicht verschwindet. Wir beschränken uns auf den Fall, dass die Elementartheiler dieser Determinante alle linear sind, dass also ein \(k\)facher Lineartheiler derselben zugleich ein \((k-1)\)facher Lineartheiler aller Unterdeterminanten \((n-1)\)ten Grades ist. Dann ist (\emph{Kronecker}, Monatsberichte, 1874, S. 440; d. J. Bd. 68, S. 275.)\NFolio{F14}{11}
\[\sum c_{\alpha\beta}x_\alpha y_\beta = \sideset{}{_1^r}\sum\limits_\varrho\lambda_\varrho X_\varrho Y_{r+\varrho}+\lambda_{r+\varrho}X_{r+\varrho}Y_\varrho,\]
wo
\[|uc_{\alpha\beta}+vc_{\beta\alpha}| = \sideset{}{_1^r}\prod\limits_\varrho(u\lambda_\varrho+v\lambda_{r+\varrho})(u\lambda_{r+\varrho}+v\lambda_\varrho)\]
die in ihre Elementartheiler zerlegte Determinante ist, die Grössen \(X_\alpha\) \((\alpha = 1, \ldots n)\) lineare Functionen von \(x_1, \cdots x_n\) und die Grössen \(Y_\alpha\) die nämlichen Functionen von \(y_1, \ldots y_n\) bedeuten. Daher ist
\[\sum a\,dx = \sideset{}{_1^r}\sum\limits_\varrho\lambda_\varrho X_\varrho\,dX_{r+\varrho}+\lambda_{r+\varrho}X_{r+\varrho}dX_\varrho = \sideset{}{_1^r}\sum\limits_\varrho X_\varrho^{1-\lambda_{r+\varrho}}X_{r+\varrho}^{1-\lambda_\varrho}\,d\left(X_\varrho^{\lambda_{r+\varrho}}X_{r+\varrho}^{\lambda_\varrho}\right).\]

\Head{\SecMark{F14-s5}{§ 5}§. 5.}
Als zweites Beispiel behandle ich die Differentialgleichung\FA{q-F14-5-12}
\[a_1\,dx_1+a_2\,dx_2+a_3\,dx_3 = 0, \tag{12.}\]
deren Coefficienten ganze homogene Functionen zweiten Grades sind. Da die Anzahl der unabhängigen Variabeln 3 ist, so kann \(p\) nur 1, 2 oder 3 sein. Ist \(p = 1\), so ergiebt sich das Integral aus \Go{de-F14-s3}{§. 3}, V., ist \(p = 2\) und \(a\) nicht Null, aus \Go{de-F14-s3}{§. 3}, VII. Auf den somit noch zu erledigenden Fall \(p = 2\), \(a = 0\) lässt sich auch der Fall \(p = 3\) nach \Go{de-F14-s3}{§. 3}, IV. zurückführen.

Sei also\FA{q-F14-5-13}
\[a_1x_1+a_2x_2+a_3x_3 = 0. \tag{13.}\]

Dann ist (\Go{de-F14-s3}{§. 3}, II, VIII) \(p\) gerade, also gleich 2. Mithin ist die Integrabilitätsbedingung\FA{q-F14-5-14}
\[a_1a_{23}+a_2a_{31}+a_3a_{12} = 0 \tag{14.}\]
eine Folge der Gleichung \Go{de-q-F14-5-13}{(13.)}. Sei \(h\) eine beliebige Constante und
\[A_1 = \frac{1}{3}a_{23}+hx_1, \qquad A_2 = \frac{1}{3}a_{31}+hx_2, \qquad A_3 = \frac{1}{3}a_{12}+hx_3.\]

Dann ist nach Gleichung \Go{de-q-F14-3-11}{(11.)}
\[3a_1 = a_{11}x_1+a_{12}x_2+a_{13}x_3 = 3(x_2A_3-x_3A_2),\]
also\FA{q-F14-5-15}
\[a_1 = x_2A_3-x_3A_2, \qquad a_2 = x_3A_1-x_1A_3, \qquad a_3 = x_1A_2-x_2A_1, \tag{15.}\]
wo die Grössen
\[A_\alpha = c_{1\alpha}x_1+c_{2\alpha}x_2+c_{3\alpha}x_3 \qquad (\alpha = 1, 2, 3)\]
lineare homogene Functionen von \(x_1,\penalty300  x_2,\penalty300  x_3\) sind. Sind umgekehrt \(A_1,\penalty300  A_2,\penalty300  A_3\) gegebene lineare Formen, so genügen die durch die Gleichungen \Go{de-q-F14-5-15}{(15.)} \NFolio{F14}{12}bestimmten homogenen Functionen zweiten Grades \(a_1,\penalty300  a_2,\penalty300  a_3\) der Gleichung \Go{de-q-F14-5-13}{(13.)}, also auch der Gleichung \Go{de-q-F14-5-14}{(14.)}, und folglich ist die Differentialgleichung \Go{de-q-F14-5-12}{(12.)} oder\FA{q-F14-5-12s}
\[\begin{vmatrix} dx_1 & dx_2 & dx_3 \\ x_1 & x_2 & x_3 \\ A_1 & A_2 & A_3 \end{vmatrix} = 0 \tag{12*.}\]
durch eine einzige endliche Gleichung integrabel, oder sie bildet für sich ein \emph{vollständiges System}. (\emph{A.} \Go{de-F10-s13}{§. 13}.) Mithin bilden auch die ihr \emph{adjungirten} partiellen Differentialgleichungen\FA{q-F14-5-16}
\[\left\{\begin{aligned} x_1\frac{\partial f}{\partial x_1}+x_2\frac{\partial f}{\partial x_2}+x_3\frac{\partial f}{\partial x_3} &= 0, \\ A_1\frac{\partial f}{\partial x_1}+A_2\frac{\partial f}{\partial x_2}+A_3\frac{\partial f}{\partial x_3} &= 0 \end{aligned}\right. \tag{16.}\]
ein vollständiges System, haben also eine gemeinsame Lösung \(f\), und man erhält das Integral der totalen Differentialgleichung \Go{de-q-F14-5-12}{(12.)}, indem man \(f\) gleich einer willkürlichen Constanten \(k\) setzt. Die erste partielle Differentialgleichung \Go{de-q-F14-5-16}{(16.)} sagt aus, dass \(f\) eine homogene Function nullten Grades ist. Die allgemeine Lösung der zweiten ist eine von \(t\) unabhängige Function von \(x_1,\penalty300  x_2,\penalty300  x_3\), welche vermöge der Integralgleichungen des Systems linearer Differentialgleichungen\FA{q-F14-5-17}
\[\frac{dx_\alpha}{dt} = A_\alpha \qquad (\alpha = 1, 2, 3) \tag{17.}\]
einer willkürlichen Constanten gleich wird. (Vgl. \emph{Allégret}, \emph{Comptes rendus tome} 83, p. 1171.) Allgemeiner gilt der Satz:

\emph{Sind \(A_1,\penalty300  A_2,\penalty300  A_3\) homogene Functionen gleichen Grades von \(x_1,\penalty300  x_2,\penalty300  x_3\), so giebt es eine von \(t\) unabhängige homogene Function nullten Grades \(f(x_1,\penalty300  x_2,\penalty300  x_3)\), welche vermöge der Integralgleichungen des Systems von Differentialgleichungen \Go{de-q-F14-5-17}{(17.)} einer willkürlichen Constanten gleich wird. Die Gleichung \(f = k\) ist zugleich das Integral der totalen Differentialgleichung \Go{de-q-F14-5-12s}{(12*.)}}

Bei der Integration der Differentialgleichungen \Go{de-q-F14-5-17}{(17.)} beschränken wir uns auf den Fall, wo die Wurzeln \(\lambda_1,\penalty300  \lambda_2,\penalty300  \lambda_3\) der Gleichung
\[\varphi(\lambda) = \begin{vmatrix} c_{11}-\lambda & c_{12} & c_{13} \\ c_{21} & c_{22}-\lambda & c_{23} \\ c_{31} & c_{32} & c_{33}-\lambda \end{vmatrix} = 0\]
alle von einander verschieden sind.

\NFolio{F14}{13}Sei
\[F(\lambda) = -\begin{vmatrix} 0 & x_1 & x_2 & x_3 \\ \xi_1 & c_{11}-\lambda & c_{12} & c_{13} \\ \xi_2 & c_{21} & c_{22}-\lambda & c_{23} \\ \xi_3 & c_{31} & c_{32} & c_{33}-\lambda \end{vmatrix},\]
wo \(\xi_1,\penalty300  \xi_2,\penalty300  \xi_3\) und \(\lambda\) constante Parameter sind. Vermöge der Integralgleichungen des Systems \Go{de-q-F14-5-17}{(17.)} ist \(F(\lambda)\) eine Function von \(t\). Ihre Ableitung (nach \(t\)) bildet man, indem man in der ersten Zeile \(x_\alpha\) durch \(\frac{dx_\alpha}{dt} = c_{1\alpha}x_1+c_{2\alpha}x_2+c_{3\alpha}x_3\) ersetzt. Nach leichten Reductionen erhält man
\[\frac{dF(\lambda)}{dt} = \lambda F(\lambda)+(x_1\xi_1+x_2\xi_2+x_3\xi_3)\varphi(\lambda)\]
und daher
\[\begin{aligned} \frac{dF(\lambda_\alpha)}{dt} &= \lambda_\alpha F(\lambda_\alpha), \\ F(\lambda_\alpha) &= k_\alpha e^{\lambda_\alpha t}. \qquad (\alpha = 1, 2, 3.) \end{aligned}\]

Sind \(\mu_1,\penalty300  \mu_2,\penalty300  \mu_3\) Constanten, so ist
\[F(\lambda_1)^{\mu_1}F(\lambda_2)^{\mu_2}F(\lambda_3)^{\mu_3} = ke^{(\lambda_1\mu_1+\lambda_2\mu_2+\lambda_3\mu_3)t}\]
ein allgemeineres Integral des Systems \Go{de-q-F14-5-17}{(17.)}. Damit dasselbe von \(t\) unabhängig sei, muss
\[\lambda_1\mu_1+\lambda_2\mu_2+\lambda_3\mu_3 = 0\]
sein, und damit die linke Seite eine homogene Function nullten Grades sei, muss
\[\mu_1+\mu_2+\mu_3 = 0\]
sein. Beiden Gleichungen genügen die Werthe
\[\mu_1 = \lambda_2-\lambda_3, \quad \mu_2 = \lambda_3-\lambda_1, \quad \mu_3 = \lambda_1-\lambda_2.\]

Folglich ist
\[F(\lambda_1)^{\lambda_2-\lambda_3}F(\lambda_2)^{\lambda_3-\lambda_1}F(\lambda_3)^{\lambda_1-\lambda_2} = k \tag{18.}\]
das Integral der totalen Differentialgleichung (13.)\Sic{f138}. (Vgl. \emph{Jacobi}, dieses Journ. Bd. 24, S. 1.)

\Head{\SecMark{F14-s6}{§ 6}§. 6.}
Zum Schluss behandle ich noch eine Verallgemeinerung der \emph{Jacobi}schen Differentialgleichung, zu der die folgenden Betrachtungen führen.

\NFolio{F14}{14}Sind zwei bilineare Formen von \(n\) Variabelnpaaren
\[A = \sum a_{\alpha\beta}x_\alpha\xi_\beta, \qquad B = \sum b_{\alpha\beta}x_\alpha\xi_\beta\]
gegeben, so nenne ich die bilineare Form
\[\sum\frac{\partial A}{\partial\xi_\varkappa}\frac{\partial B}{\partial x_\varkappa} = \sum\limits_{\alpha,\beta}(\sum\limits_\varkappa a_{\alpha\varkappa}b_{\varkappa\beta})x_\alpha\xi_\beta\]
aus \(A\) und \(B\) zusammengesetzt und bezeichne sie mit \((AB)\). (Vgl. meine Abhandlung: \emph{\Go{de-F12}{Ueber lineare Substitutionen und bilineare Formen}}, d. J. Bd. 84, S. 1.). Sei nun
\[\frac{\partial A}{\partial\xi_\alpha} = A_\alpha, \qquad \frac{\partial B}{\partial\xi_\alpha} = B_\alpha\]
und sei
\[A(f) = \sum A_\alpha\frac{\partial f}{\partial x_\alpha}, \qquad B(f) = \sum B_\alpha\frac{\partial f}{\partial x_\alpha},\]
wo jetzt die Zeichen \(A\) und \(B\) Operationssymbole sind, oder wo der homogene lineare partielle Differentialausdruck \(A(f)\) aus der bilinearen Form \(A\) entsteht, indem die Variabeln \(\xi_\alpha\) durch die Ableitungen \(\frac{\partial f}{\partial x_\alpha}\) ersetzt werden. Dann ist
\[\begin{gathered} A(B_\beta)-B(A_\beta) = \sum\limits_\alpha A_\alpha\frac{\partial B_\beta}{\partial x_\alpha}-B_\alpha\frac{\partial A_\beta}{\partial x_\alpha}, \\ \sum\limits_\beta(A(B_\beta)-B(A_\beta))\xi_\beta = \sum\frac{\partial A}{\partial\xi_\alpha}\frac{\partial B}{\partial x_\alpha}-\frac{\partial B}{\partial\xi_\alpha}\frac{\partial A}{\partial x_\alpha} = (AB)-(BA). \end{gathered}\]

Sind nun die Formen \(A\) und \(B\) \emph{vertauschbar}, d. h. ist \((AB) = (BA)\), so ist folglich
\[\begin{gathered} A(B_\beta)-B(A_\beta) = 0 \\ \sum\limits_\beta(A(B_\beta)-B(A_\beta))\frac{\partial f}{\partial x_\beta} = A(B(f))-B(A(f)) = 0. \end{gathered}\]

Sind also \(A,\penalty300  B,\penalty300  C,\penalty300  \ldots\) mehrere Formen, von denen je zwei vertauschbar sind, so bilden die partiellen Differentialgleichungen
\[A(f) = 0, \quad B(f) = 0, \quad C(f) = 0, \ldots\]
ein \emph{Jacobi}sches System. (\emph{Clebsch}, d. J. Bd. 65, S. 259.)

Sei \(A^{(r)}\) die bilineare Form, die man erhält, indem man \(A\) mit sich selbst \(r\) Mal zusammensetzt, und sei
\[A^{(0)} = x_1\xi_1+\cdots+x_n\xi_n = E.\]

\NFolio{F14}{15}Dann sind die Formen \(A^{(0)},\penalty300  A^{(1)},\penalty300  A^{(2)},\penalty300  \ldots\) paarweise mit einander vertauschbar. (d. J. Bd. 84, S. 10.) Setzt man also
\[A_\alpha^{(r)} = \frac{\partial A^{(r)}}{\partial\xi_\alpha},\]
so bilden die Differentialgleichungen
\[A_1^{(r)}\frac{\partial f}{\partial x_1}+\cdots+A_n^{(r)}\frac{\partial f}{\partial x_n} = 0 \qquad (r = 0, 1, 2 \ldots)\]
ein \emph{Jacobi}sches System. Ist
\[\varphi(\lambda) = \begin{vmatrix} a_{11}-\lambda & \ldots & a_{1n} \\ \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn}-\lambda \end{vmatrix},\]
so beschränke ich mich der Einfachheit halber auf den Fall, wo die \(n\) Wurzeln \(\lambda_1, \ldots \lambda_n\) der Gleichung \(\varphi(\lambda) = 0\) alle von einander verschieden sind. Dann sind, wie ich unten zeigen werde,
\[A_1^{(r)}\xi_1+\cdots+A_n^{(r)}\xi_n \qquad (r = 0, 1, \ldots n-1)\]
\(n\) unabhängige Linearformen von \(\xi_1, \ldots \xi_n\).

Wenn aber die \(n-1\) unabhängigen partiellen Differentialgleichungen
\[A_1^{(r)}\frac{\partial f}{\partial x_1}+\cdots+A_n^{(r)}\frac{\partial f}{\partial x_n} = 0 \qquad (r = 0, 1, \ldots n-2)\]
ein vollständiges System bilden, so ist (\emph{A.} \Go{de-F10-s13}{§. 13}) die ihnen \emph{adjungirte} totale Differentialgleichung\FA{q-F14-6-19}
\[\begin{vmatrix} dx_1 & \ldots & dx_n \\ A_1^{(0)} & \ldots & A_n^{(0)} \\ \dots & \dots & \dots \\ A_1^{(n-2)} & \ldots & A_n^{(n-2)} \end{vmatrix} = 0 \tag{19.}\]
durch eine einzige endliche Gleichung zu integriren.

Das Integral dieser Differentialgleichung, einer Verallgemeinerung der \emph{Jacobi}schen, findet man auf folgendem Wege.

Ist
\[F(\lambda) = -\begin{vmatrix} 0 & x_1 & \ldots & x_n \\ \xi_1 & a_{11}-\lambda & \ldots & a_{1n} \\ \dots & \dots & \dots & \dots \\ \xi_n & a_{n1} & \ldots & a_{nn}-\lambda \end{vmatrix}\] \NFolio{F14}{16}die \emph{adjungirte} Form von \(A-\lambda E\), so ist die aus diesen beiden zusammengesetzte Form
\[\left((A-\lambda E)F(\lambda)\right) = \varphi(\lambda)E,\]
oder es ist
\[\left(AF(\lambda)\right) = \lambda F(\lambda)+\varphi(\lambda)E\]
und folglich
\[\left(AF(\lambda_\alpha)\right) = \lambda_\alpha F(\lambda_\alpha).\]

Setzt man beide Seiten dieser Gleichung mit \(A\) zusammen, so erhält man
\[\left(A^2F(\lambda_\alpha)\right) = \lambda_\alpha\left(AF(\lambda_\alpha)\right) = \lambda_\alpha^2F(\lambda_\alpha),\]
und durch wiederholte Anwendung dieses Verfahrens findet man
\[\left(A^{(r)}F(\lambda_\alpha)\right) = \lambda_\alpha^rF(\lambda_\alpha),\]
oder
\[\sum\frac{\partial A^{(r)}}{\partial\xi_\varkappa}\frac{\partial F(\lambda_\alpha)}{\partial x_\varkappa} = \lambda_\alpha^rF(\lambda_\alpha).\]

Durch Multiplication der beiden Determinanten
\[\begin{vmatrix} dx_1 & \ldots & dx_n \\ A_1^{(0)} & \ldots & A_n^{(0)} \\ \dots & \dots & \dots \\ A_1^{(n-2)} & \ldots & A_n^{(n-2)} \end{vmatrix} \qquad \begin{vmatrix} \frac{\partial F(\lambda_1)}{\partial x_1} & \ldots & \frac{\partial F(\lambda_1)}{\partial x_n} \\ \frac{\partial F(\lambda_2)}{\partial x_1} & \ldots & \frac{\partial F(\lambda_2)}{\partial x_n} \\ \dots & \dots & \dots \\ \frac{\partial F(\lambda_n)}{\partial x_1} & \ldots & \frac{\partial F(\lambda_n)}{\partial x_n} \end{vmatrix},\]
deren zweite eine Constante ist, ergiebt sich daher aus der Differentialgleichung \Go{de-q-F14-6-19}{(19.)}
\[\begin{vmatrix} dF(\lambda_1) & \ldots & dF(\lambda_n) \\ F(\lambda_1) & \ldots & F(\lambda_n) \\ \lambda_1F(\lambda_1) & \ldots & \lambda_nF(\lambda_n) \\ \dots & \dots & \dots \\ \lambda_1^{n-2}F(\lambda_1) & \ldots & \lambda_n^{n-2}F(\lambda_n) \end{vmatrix} = 0\]
oder bis auf einen constanten Factor
\[F(\lambda_1)\ldots F(\lambda_n)\left[\frac{1}{\varphi'(\lambda_1)}\frac{dF(\lambda_1)}{F(\lambda_1)}+\cdots+\frac{1}{\varphi'(\lambda_n)}\frac{dF(\lambda_n)}{F(\lambda_n)}\right] = 0.\]

\NFolio{F14}{17}Folglich ist
\[F(\lambda_1)^{\frac{1}{\varphi'(\lambda_1)}}\ldots F(\lambda_n)^{\frac{1}{\varphi'(\lambda_n)}} = k \tag{20.}\]
das Integral der Differentialgleichung \Go{de-q-F14-6-19}{(19.)} und das Product \(F(\lambda_1)\ldots F(\lambda_n)\) ihr integrirender Divisor. Derselbe ist (Vgl. \emph{Hermite}, d. J. Bd. 47 S. 314, \emph{Hesse}, d. J. Bd. 57, S. 175.) bis auf einen constanten Factor gleich\FA{q-F14-6-21}
\[M = \begin{vmatrix} A_1^{(0)} & \ldots & A_n^{(0)} \\ \dots & \dots & \dots \\ A_1^{(n-1)} & \ldots & A_n^{(n-1)} \end{vmatrix}, \tag{21.}\]
wie sich aus der Formel
\[\begin{vmatrix} \frac{\partial A^{(0)}}{\partial\xi_1} & \ldots & \frac{\partial A^{(0)}}{\partial\xi_n} \\ \dots & \dots & \dots \\ \frac{\partial A^{(n-1)}}{\partial\xi_1} & \ldots & \frac{\partial A^{(n-1)}}{\partial\xi_n} \end{vmatrix}\begin{vmatrix} \frac{\partial F(\lambda_1)}{\partial x_1} & \ldots & \frac{\partial F(\lambda_1)}{\partial x_n} \\ \dots & \dots & \dots \\ \frac{\partial F(\lambda_n)}{\partial x_1} & \ldots & \frac{\partial F(\lambda_n)}{\partial x_n} \end{vmatrix} = F(\lambda_1)\ldots F(\lambda_n)\begin{vmatrix} 1 & \ldots & 1 \\ \dots & \dots & \dots \\ \lambda_1^{n-1} & \ldots & \lambda_n^{n-1} \end{vmatrix}\]
ergiebt. Aus derselben folgt auch die Unabhängigkeit der Linearformen
\[A_1^{(\nu)}\xi_1+\cdots+A_n^{(\nu)}\xi_n \qquad (\nu = 0, 1, \ldots n-1),\]
so lange die ersten Unterdeterminanten von \(\varphi(\lambda)\) keinen Divisor gemeinsam haben.

Durch Multiplication der beiden Determinanten
\[\begin{vmatrix} \frac{\partial A^{(0)}}{\partial\xi_1} & \ldots & \frac{\partial A^{(0)}}{\partial\xi_n} \\ \dots & \dots & \dots \\ \frac{\partial A^{(n-1)}}{\partial\xi_1} & \ldots & \frac{\partial A^{(n-1)}}{\partial\xi_n} \end{vmatrix}\begin{vmatrix} \frac{\partial A^{(0)}}{\partial x_1} & \ldots & \frac{\partial A^{(0)}}{\partial x_n} \\ \dots & \dots & \dots \\ \frac{\partial A^{(n-1)}}{\partial x_1} & \ldots & \frac{\partial A^{(n-1)}}{\partial x_n} \end{vmatrix},\]
deren erste gleich \(M\) und deren zweite eine Constante ist, zeigt sich endlich, dass der integrirende Divisor der Determinante
\[\begin{vmatrix} A^{(0)} & A^{(1)} & \ldots & A^{(n-1)} \\ A^{(1)} & A^{(2)} & \ldots & A^{(n)} \\ \dots & \dots & \dots & \dots \\ A^{(n-1)} & A^{(n)} & \ldots & A^{(2n-2)} \end{vmatrix} = (-1)^{\frac{n(n+1)}{2}}F(\lambda_1)\ldots F(\lambda_n)\text{\Sic{f139}}\]
gleich ist.

\NFolio{F14}{18}Dass der Ausdruck \Go{de-q-F14-6-21}{(21.)} den integrirenden Divisor der Differentialgleichung \Go{de-q-F14-6-19}{(19.)} darstellt, ist ein specieller Fall des folgenden Satzes, in welchem \(A_{\alpha\beta}\) \((\alpha,\penalty300  \beta = 1,\penalty300  2,\penalty300  \ldots n)\) irgend \(n^2\) Functionen von \(x_1, \ldots x_n\) bedeuten:

\emph{Wenn je zwei der \(n\) unabhängigen Differentialausdrücke}
\[A_\alpha(f) = A_{\alpha 1}\frac{\partial f}{\partial x_1}+\cdots+A_{\alpha n}\frac{\partial f}{\partial x_n} \qquad (\alpha = 1, \ldots n)\]
\emph{der Bedingung}
\[A_\alpha(A_\beta(f)) = A_\beta(A_\alpha(f))\]
\emph{genügen, so ist}\FA{q-F14-6-22}
\[\begin{vmatrix} A_{11} & \ldots & A_{1n} \\ \dots & \dots & \dots \\ A_{n-1,1} & \ldots & A_{n-1,n} \\ dx_1 & \ldots & dx_n \end{vmatrix} : \begin{vmatrix} A_{11} & \ldots & A_{1n} \\ \dots & \dots & \dots \\ \dots & \dots & \dots \\ A_{n1} & \ldots & A_{nn} \end{vmatrix} \tag{22.}\]
\emph{ein vollständiges Differential.}

Dieser Satz lässt sich, wenn man die Lehre von der Integration eines vollständigen Systems partieller Differentialgleichungen nicht benutzen will, folgendermassen beweisen: Da die \(n\) Differentialausdrücke \(A_\alpha(f)\) unabhängig sind, so ist die Determinante \(n\)ten Grades \(|A_{\alpha\beta}|\) von Null verschieden. Folglich kann man \(n\) Grössen \(a_1, \ldots a_n\) finden, welche den \(n\) Gleichungen
\[\begin{aligned} A_{\alpha 1}a_1+\cdots+A_{\alpha n}a_n &= 0 \qquad (\alpha = 1, 2, \ldots n-1) \\ A_{n1}a_1+\cdots+A_{nn}a_n &= 1 \end{aligned}\]
genügen. Dann wird behauptet, dass der Ausdruck
\[a_1\,dx_1+\cdots+a_n\,dx_n\]
ein vollständiges Differential ist, falls die Relationen
\[\sum\limits_\varkappa A_{\alpha\varkappa}\frac{\partial A_{\beta\lambda}}{\partial x_\varkappa}-A_{\beta\varkappa}\frac{\partial A_{\alpha\lambda}}{\partial x_\varkappa} = 0 \qquad (\alpha, \beta, \lambda = 1, \ldots n)\]
bestehen. Differentiirt man die Gleichung
\[\sum\limits_\lambda A_{\beta\lambda}a_\lambda = \text{const.} \qquad (\beta = 1, \ldots n)\]
nach \(x_\varkappa\), so ergiebt sich
\[-\sum\limits_\lambda A_{\beta\lambda}\frac{\partial a_\lambda}{\partial x_\varkappa} = \sum\limits_\lambda a_\lambda\frac{\partial A_{\beta\lambda}}{\partial x_\varkappa}.\]

\NFolio{F14}{19}Multiplicirt man mit \(A_{\alpha\varkappa}\) und summirt nach \(\varkappa\), so findet man
\[-\sum\limits_{\varkappa,\lambda}A_{\alpha\varkappa}A_{\beta\lambda}\frac{\partial a_\lambda}{\partial x_\varkappa} = \sum\limits_{\varkappa,\lambda}a_\lambda A_{\alpha\varkappa}\frac{\partial A_{\beta\lambda}}{\partial x_\varkappa}.\]

Vertauscht man \(\alpha\) mit \(\beta\) und zieht die neue Gleichung von der ursprünglichen ab, so erhält man
\[-\sum\limits_{\varkappa,\lambda}(A_{\alpha\varkappa}A_{\beta\lambda}-A_{\alpha\lambda}A_{\beta\varkappa})\frac{\partial a_\lambda}{\partial x_\varkappa} = \sum\limits_\lambda\left(a_\lambda\sum\limits_\varkappa\left(A_{\alpha\varkappa}\frac{\partial A_{\beta\lambda}}{\partial x_\varkappa}-A_{\beta\varkappa}\frac{\partial A_{\alpha\lambda}}{\partial x_\varkappa}\right)\right).\]

Die rechte Seite dieser Gleichung ist Null. Die linke lässt sich, wenn man nur über die Paare der Zahlen \(\varkappa, \lambda\) von 1 bis \(n\) summirt, für welche \(\varkappa > \lambda\) ist, auf die Gestalt
\[\sum\limits_{\varkappa,\lambda}(A_{\alpha\varkappa}A_{\beta\lambda}-A_{\alpha\lambda}A_{\beta\varkappa})\left(\frac{\partial a_\varkappa}{\partial x_\lambda}-\frac{\partial a_\lambda}{\partial x_\varkappa}\right) = 0\]
bringen. Die Determinante dieser \(\frac{n(n-1)}{2}\) homogenen linearen Gleichungen zwischen den \(\frac{n(n-1)}{2}\) Grössen \(\frac{\partial a_\varkappa}{\partial x_\lambda}-\frac{\partial a_\lambda}{\partial x_\varkappa}\) ist die \((n-1)\)te Potenz der Determinante \(n\)ten Grades \(|A_{\alpha\beta}|\), also von Null verschieden. Daher ist \(\frac{\partial a_\varkappa}{\partial x_\lambda} = \frac{\partial a_\lambda}{\partial x_\varkappa}\), also ist der Ausdruck \Go{de-q-F14-6-22}{(22.)} ein vollständiges Differential.

Zürich, im Juni 1877.

\selectlanguage{german}\frenchspacing
\UnitStart{F15}{1}{1879b. Die schiefe Invariante}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 86 (1879), pp.~44–71}
\NFolio{F15}{44}\ChapTitle{Ueber die schiefe Invariante einer bilinearen oder quadratischen Form.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
Zwei bilineare Formen \(A=\sum a_{\alpha\beta}x_\alpha y_\beta\) und \(B=\sum b_{\alpha\beta}x_\alpha y_\beta\) heissen \emph{congruent}, wenn \(A\) durch cogrediente lineare Substitutionen von nicht verschwindender Determinante in \(B\) transformirt werden kann. Da die nämlichen Substitutionen auch die Form \(A'=\sum a_{\beta\alpha}x_\alpha y_\beta\), welche die \emph{conjugirte} Form von \(A\) genannt wird, in die conjugirte Form \(B'\) von \(B\) überführen, so verwandeln sie auch die Schaar bilinearer Formen \(rA-A'\) in die Schaar \(rB-B'\) (\emph{Kronecker}, d. J. Bd. 68, S. 276). Bezeichnet man also die Substitutionsdeterminante mit \(p\) und allgemein die Determinante einer bilinearen Form \(G\) mit \(|G|\), so ist
\[|rB-B'|=|rA-A'|\,p^2.\tag{1.}\]
Wenn die Determinante der Schaar \(rA-A'\) identisch (für jeden Werth des Parameters \(r\)) Null ist, so ergiebt sich hieraus kein bestimmter Werth von \(p\). Verschwindet sie aber nicht, so folgt daraus die Gleichung
\[p^2=|rB-B'|:|rA-A'|.\tag{2.}\]
Folglich muss die rechte Seite dieser Formel von \(r\) unabhängig sein, und für alle die unzählig vielen Substitutionen, welche \(A\) in \(B\) transformiren, muss das Quadrat der Determinante den nämlichen Werth haben. Nun sind zwei Fälle möglich: Die Determinante \(p\) kann für alle jene Substitutionen entweder einen und denselben Werth haben, oder bald den einen, bald den andern von zwei entgegengesetzten Werthen. Ich stelle mir daher hier die Aufgabe, zu entscheiden, wann der erste und wann der zweite dieser beiden Fälle eintritt, und ferner im ersten Falle das Vorzeichen des Transformationsmoduls \(p\) zu ermitteln, ohne eine Substitution aufzusuchen, die \(A\) in \(B\) verwandelt.

\NFolio{F15}{45}Ebenso wie bei zwei congruenten bilinearen Formen, kann man auch bei zwei äquivalenten Schaaren quadratischer Formen nach dem Werthe der Substitutionsdeterminante fragen. Denn wird eine solche Formenschaar \(rA-B=\sum(ra_{\alpha\beta}-b_{\alpha\beta})x_\alpha x_\beta\), wo \(a_{\alpha\beta}=a_{\beta\alpha}\) und \(b_{\alpha\beta}=b_{\beta\alpha}\) ist, durch eine lineare Substitution in eine andere transformirt, so gilt auch hier der Satz, dass die Determinante der transformirten Schaar gleich derjenigen der ursprünglichen Schaar ist, multiplicirt mit dem Quadrate der Substitutionsdeterminante. Die Beantwortung dieser Frage erfordert ganz andere Hülfsmittel, wie die der oben aufgeworfenen. Während sich die Lösung der ersten Aufgabe im Wesentlichen auf den Satz stützt, dass eine schiefe Determinante von paarem Grade das Quadrat einer ganzen rationalen Function ihrer Elemente ist, beruht die Lösung der zweiten, die weit tiefer liegt, auf der Duplication einer gewissen in lineare Factoren zerlegbaren Form \(n\)ten Grades von \(n\) Variabeln, welche eine Contravariante der Schaar quadratischer Formen ist.

Ich citire im Folgenden die Abhandlung des Herrn \emph{Kronecker} „\emph{Ueber die congruenten Transformationen der bilinearen Formen}“, Berl. Mon. 1874, April, mit \emph{Kr.}, die vorangehende Abhandlung des Herrn \emph{Stickelberger} „\emph{Ueber Schaaren von bilinearen und quadratischen Formen}“ mit \emph{St.} und meine Abhandlung „\emph{\Go{de-F12}{Ueber lineare Substitutionen und bilineare Formen}}“, d. J. 84, mit \emph{Fr.}

\Head{\SecMark{F15-s1}{§ 1. Die Determinante der Transformation einer Form in sich selbst}§. 1.}
\Head{Die Determinante der Transformation einer Form in sich selbst.}
Alle Substitutionen, welche eine bilineare Form \(A\) mit cogredienten Variabeln in eine andere \(B\) überführen, werden erhalten, indem man mit einer derselben alle Substitutionen zusammensetzt, welche \(A\) in sich selbst transformiren. Die Moduln aller Transformationen von \(A\) in \(B\) haben daher einen und denselben oder zwei entgegengesetzte Werthe, je nachdem alle Substitutionen, welche \(A\) in sich selbst verwandeln, die Determinante \(+1\) haben (\emph{eigentliche} sind) oder zum Theil die Determinante \(-1\) haben (\emph{uneigentliche} sind).

\NFolio{F15}{46}Wird eine bilineare Form durch eine gewisse Substitution in sich selbst transformirt, so wird jede congruente Form durch eine \emph{ähnliche} Substitution in sich selbst verwandelt (\emph{Fr.} \Go{de-F12-s9}{§. 9}, II.). Da nun ähnliche Substitutionen gleiche Determinanten haben, so kann man bei der Ermittelung der Determinante der Substitutionen, welche eine Form in sich selbst überführen, die gegebene Form durch irgend eine congruente ersetzen.

1) Wenn die Determinante der Schaar \(rA-A'\) identisch verschwindet, so ist \(A\) einer \emph{zerlegbaren} (\emph{Fr.}, \Go{de-F12-s5}{§. 5}) Form \(A_1+A_2\) congruent, wo
\[A_1=x_1y_2+x_2y_3+\cdots+x_{m-1}y_m\]
ist und \(A_2\) nur die Variabeln \(x_\nu\), \(y_\nu\) \((\nu=m+1, \ldots n)\) enthält, und wo \(m\) eine ungerade Zahl ist (\emph{Kr.}, §. 3, IV, 1). Letztere Form geht nun in sich selbst über, wenn man
\[x_1,\quad x_2,\quad x_3,\quad x_4, \ldots x_m;\; x_{m+1}, \ldots x_n\]
der Reihe nach durch
\[px_1,\; \frac{1}{p}x_2,\; px_3,\; \frac{1}{p}x_4, \ldots px_m;\; x_{m+1}, \ldots x_n\]
ersetzt (und auf \(y_1,\penalty300  y_2,\penalty300  \ldots y_n\) die cogrediente Substitution anwendet). Der Modul dieser Transformation ist, weil \(m\) ungerade ist, gleich \(p\).

I. \emph{Wenn die Determinante der Schaar \(rA-A'\) mit conjugirten Grundformen identisch verschwindet, so kann die Form \(A\) durch eine Substitution in sich selbst transformirt werden, deren Determinante einen beliebig vorgeschriebenen von Null verschiedenen Werth hat}\Fn{Besteht zwischen den Ableitungen von \(rA-A'\) nach \(y_1, \ldots y_n\) eine lineare Relation mit constanten (von \(r\) unabhängigen) Coefficienten, so kann auch \(p=0\) sein, in allen andern Fällen aber muss \(p\) nothwendig von Null verschieden sein (Vgl. \emph{Kr.} §. 3, III).}.

2) Wenn die Determinante der Schaar \(rA-A'\) einen Elementartheiler \((r-1)^m\) hat, wo \(m\) eine ungerade Zahl ist, so ist \(A\) einer zerlegbaren Form \(A_1+A_2\) congruent, wo \(A_1\) nur die Variabeln \(x_\mu, y_\mu\) \((\mu=1, \ldots m)\) und \(A_2\) nur die Variabeln \(x_\nu, y_\nu\) \((\nu=m+1, \ldots n)\) enthält, und wo die Determinante von \(rA_1-A'_1\) nur den Elementartheiler \((r-1)^m\) hat (\emph{Kr.} §. 3, \NFolio{F15}{47}IV, 2). Diese Form geht in sich selbst über, wenn man die Variabeln \(x_\mu\) durch \(-x_\mu\) ersetzt und die Variabeln \(x_\nu\) ungeändert lässt. Der Modul dieser Transformation ist \((-1)^m=-1\).

II. \emph{Wenn die Determinante der Schaar \(rA-A'\) einen für \(r=1\) verschwindenden Elementartheiler mit ungeradem Exponenten hat, so lässt die Form \(A\) uneigentliche Transformationen in sich selbst zu.}

3) Wenn die Determinante der Schaar \(rA-A'\) den Elementartheiler \((r-a)^\alpha\) hat, und \(a\) nicht gleich \(\pm 1\) ist, so hat sie auch den Elementartheiler \((r-\frac{1}{a})^\alpha\). (Für \(a=0\) muss die Determinante von \(uA+vA'\), wenn sie den Elementartheiler \(u^\alpha\) hat, auch den Elementartheiler \(v^\alpha\) besitzen.) Ferner sind die Elementartheiler, welche für \(r=-1\) verschwinden und einen ungeraden Exponenten haben, stets paarweise vorhanden. (\emph{Kr.}, §. 3., IV., 3.) Ist daher \(F\) eine der elementaren Formen, in welche die Reducirte von \(A\) zerlegbar ist, so kann die Anzahl der Variabelnpaare von \(F\) nur dann ungerade sein, wenn die Determinante von \(rF-F'\) identisch oder für \(r=1\) verschwindet.

Ich nehme nun an, dass die Determinante der Schaar \(rA-A'\) weder identisch Null ist, noch einen für \(r=1\) verschwindenden Elementartheiler mit ungeradem Exponenten hat. Die Anzahl \(n\) der Variabelnpaare von \(A\), welche der Summe der Exponenten aller Elementartheiler von \(|rA-A'|\) gleich ist, muss dann eine gerade Zahl sein, und wird \(A\) irgendwie in eine zerlegbare Form \(A_1+A_2\) transformirt, so muss auch die Anzahl der Variabelnpaare von \(A_1\) gerade sein. Denn die Elementartheiler von \(|rA-A'|\) sind die von \(|rA_1-A'_1|\) und \(|rA_2-A'_2|\) zusammengenommen. (Vgl. \emph{St.} §. 2.)

Sei nun \(P\) eine Substitution, welche \(A\) in sich selbst transformirt (der Buchstabe \(P\) repräsentirt das System der \(n^2\) Substitutionscoefficienten \(p_{\alpha\beta}\)), und sei die \emph{charakteristische Function} von \(P\) (\emph{Fr.}, \Go{de-F12-s3}{§. 3}, 1) gleich \(\varphi(r)=\varphi_1(r)\varphi_2(r)\), wo \(\varphi_1(r)=(r+1)^m\) ist und \(\varphi_2(r)\) für \(r=-1\) nicht verschwindet (\(m\) kann auch Null sein). Dann ist \(P\) einer zerlegbaren Substitution \(P_0=P_1+P_2\) ähnlich, wo \(P_1\) und \(P_2\) bezüglich die charakteristischen Functionen \(\varphi_1(r)\) und \(\varphi_2(r)\) haben. Da die Form \(A\) durch die Substitution \(P\) in sich selbst übergeht, so giebt es eine mit \(A\) congruente Form \(A_0\), \NFolio{F15}{48}welche durch die ähnliche Substitution \(P_0\) in sich selbst transformirt wird (\emph{Fr.}, \Go{de-F12-s9}{§. 9}, II.). Weil aber die charakteristische Function \(\varphi_1(r)\) von \(P_1\) nur für \(r=-1\) verschwindet und die von \(P_2\) für den reciproken Werth von \(-1\) nicht Null ist, so muss die Form \(A_0\) in der nämlichen Weise, wie die Substitution \(P_0\) in zwei Theile \(A_1+A_2\) zerfallen, deren erster \(m\) Variabelnpaare enthält und durch \(P_1\) in sich selbst transformirt wird, während der andere die übrigen \(n-m\) Variabelnpaare enthält und durch \(P_2\) in sich selbst transformirt wird (\emph{Fr.}, \Go{de-F12-s9}{§. 9}, VI; \Go{de-F15-s8}{§. 8}, IX.). Nach den obigen Erörterungen muss daher die Anzahl \(m\) der Variabelnpaare von \(A_1\) eine gerade sein. Nun ist aber (\emph{Fr.}, \Go{de-F12-s9}{§. 9}, \Go{de-q-F12-9-3}{(3.)}), wenn \(-1\) eine \(m\)-fache Wurzel der Gleichung \(\varphi(r)=0\) ist, die Determinante \(p\) von \(P\) gleich \((-1)^m\). Folglich muss \(p=+1\) sein.

III. \emph{Wenn die Determinante der Schaar \(rA-A'\) weder identisch Null ist, noch einen für \(r=1\) verschwindenden Elementartheiler mit ungeradem Exponenten hat, so lässt die Form \(A\) nur eigentliche Transformationen in sich selbst zu.}

Unter den Voraussetzungen dieses Satzes sei \(B\) eine mit \(A\) congruente Form. Dann ist die Determinante einer Substitution \(P\), die \(A\) in \(B\) transformirt,
\[p=\sqrt{(|rB-B'|:|rA-A'|)},\tag{1.}\]
und zufolge des eben bewiesenen Satzes muss die Quadratwurzel stets denselben Werth haben, welche der unzählig vielen Substitutionen, die \(A\) in \(B\) verwandeln, auch für \(P\) gewählt werden mag. Diesen Werth der Quadratwurzel kann man finden, ohne dass man nöthig hätte, eine der Substitutionen \(P\) zu ermitteln. Ich werde nämlich eine von Null verschiedene rationale Function \(a\) der Coefficienten \(a_{\alpha\beta}\) angeben, welche mit der aus den Coefficienten \(b_{\alpha\beta}\) analog gebildeten Function \(b\) durch die Relation
\[b=ap\tag{2.}\]
verbunden ist. Diesen Ausdruck \(a\) nenne ich die \emph{schiefe Invariante} der Form \(A\).

Durch analoge Betrachtungen, wie oben über Schaaren bilinearer Formen mit conjugirten Grundformen angestellt worden sind, ergeben sich über Schaaren quadratischer Formen die Sätze:

\NFolio{F15}{49}IV. \emph{Wenn die Determinante einer Schaar quadratischer Formen identisch verschwindet, so kann die Schaar durch eine Substitution in sich selbst transformirt werden, deren Determinante einen beliebig vorgeschriebenen von Null verschiedenen Werth hat.}

Besteht zwischen den Ableitungen der Formenschaar eine lineare Relation mit constanten Coefficienten, so kann der Transformationsmodul auch Null sein, sonst aber muss er von Null verschieden sein.

V. \emph{Wenn die Determinante einer Schaar quadratischer Formen einen Elementartheiler mit ungeradem Exponenten hat, so lässt die Schaar uneigentliche Transformationen in sich selbst zu.}

VI. \emph{Wenn die Determinante einer Schaar quadratischer Formen nicht identisch Null ist, und wenn alle ihre Elementartheiler gerade Exponenten haben, so lässt die Schaar nur eigentliche Transformationen in sich selbst zu.}

\Head{\SecMark{F15-s2}{§ 2. Ermittelung der schiefen Invariante einer bilinearen Form in zwei speciellen Fällen}§. 2.}
\Head{Ermittelung der schiefen Invariante einer bilinearen Form in zwei speciellen Fällen.}
Eine bilineare Form \(A\), für welche die Determinante der Schaar \(rA-A'\) weder identisch Null ist, noch einen für \(r=1\) verschwindenden Elementartheiler mit ungeradem Exponenten hat, möge durch eine willkürliche Substitution \(P\) von nicht verschwindender Determinante \(p\) in die Form \(B\) übergehen. Kann man dann aus den Coefficienten von \(A\) einen von Null verschiedenen rationalen Ausdruck \(a\) bilden, der mit dem aus den Coefficienten von \(B\) analog gebildeten Ausdrucke \(b\) durch die Gleichung \(b^2=a^2p^2\) verbunden ist, so muss nothwendig \(b=+ap\) sein. Denn legt man den Veränderlichen \(p_{\alpha\beta}\) die Werthe 0 oder 1 bei, je nachdem \(\alpha\) von \(\beta\) verschieden oder gleich \(\beta\) ist, so ist \(p=1\) und \(b_{\alpha\beta}=a_{\alpha\beta}\), also \(b=+ap\). Ferner kann die rationale Function \(\frac{b}{ap}\) der \(n^2\) Variabeln \(p_{\alpha\beta}\), welche nur der Beschränkung unterworfen sind, eine von Null verschiedene Determinante \(p\) zu bilden, nach der Voraussetzung nur gleich \(+1\) oder \(-1\) sein, und weil sie sich stetig ändert, von dem Anfangswerthe \(+1\) niemals zu dem Werthe \(-1\) überspringen. (Vgl. \emph{Stickelberger} „\emph{Ueber reelle} \NFolio{F15}{50}\emph{orthogonale Substitutionen}“, §. 4; Programm der eidgenössischen polyt. Schule, 1877.)

In dem einfachsten Falle, wo die Determinante von \(rA-A'\) für \(r=1\) nicht verschwindet, folgt aus der Gleichung \Go{de-q-F15-2-1}{(1.)} der Einleitung, indem man \(r=1\) setzt,
\[|B-B'|=|A-A'|\,p^2.\]
Nun ist aber die von Null verschiedene schiefe Determinante \(|A-A'|\) das Quadrat einer ganzen Function \(a\) der Coefficienten \(a_{\alpha\beta}\), der \emph{Pfaff}schen Function\Fn{Unter der \emph{Pfaff}schen Function von \(\frac{n(n-1)}{2}\) Variabeln \(t_{\alpha\beta}=-t_{\beta\alpha}\), \((t_{\alpha\alpha}=0)\), wo \(n\) gerade ist, wird hier immer ein bestimmter Werth der Quadratwurzel aus der Determinante \(|t_{\alpha\beta}|\) verstanden, nämlich der, in welchem das Glied \(t_{12}\,t_{34}\ldots t_{n-1,n}\) den Coefficienten \(+1\) hat.} der Grössen \(a_{\alpha\beta}-a_{\beta\alpha}\), und die Determinante \(|B-B'|\) ist das Quadrat der \emph{Pfaff}schen Function \(b\) der Grössen \(b_{\alpha\beta}-b_{\beta\alpha}\). Der vorausgeschickten Bemerkung zufolge ist daher \(b=ap\), also \(a\) eine schiefe Invariante der Form \(A\)\Fn{Aus den obigen Betrachtungen folgt, dass eine alternirende Form, falls ihre Determinante nicht Null ist, nur eigentliche Transformationen in sich selbst zulässt. Verschwindet aber ihre Determinante, so kann der Modul einer Transformation der Form in sich selbst jeden beliebigen Werth (auch Null) haben. (Vgl. \emph{Fr.} \Go{de-F12-s10}{§. 10}, IV.)}.

Verschwindet aber die Determinante der Schaar \(rA-A'\) für \(r=1\), so werde ich zeigen, dass das Anfangsglied der Entwickelung von \(|rA-A'|\) nach aufsteigenden Potenzen von \(r-1\) das Quadrat einer rationalen, und zwar gebrochenen, Function \(a\) der Coefficienten \(a_{\alpha\beta}\) ist, oder genauer ausgedrückt, dass sich eine rationale Function der veränderlichen Grössen \(a_{\alpha\beta}\) angeben lässt, deren Quadrat gleich jenem Anfangsgliede wird, falls diese Variabeln solchen Beschränkungen unterworfen werden, dass die Determinante von \(rA-A'\) weder identisch Null ist, noch einen für \(r=1\) verschwindenden Elementartheiler mit ungeradem Exponenten hat.

Um die eigenthümliche Form, in welcher sich die schiefe Invariante \(a\) unter der gemachten Voraussetzung darstellt, deutlicher zur Anschauung zu bringen, schicke ich der allgemeinen Untersuchung die Betrachtung des speciellen Falls voraus, wo die für \(r=1\) verschwindenden Elementartheiler von \(|rA-A'|\) alle denselben (geraden) Exponenten \(e\) haben. Sei also diese \NFolio{F15}{51}Determinante genau durch die \(em\)te Potenz von \(r-1\) theilbar, der grösste gemeinsame Divisor ihrer ersten Unterdeterminanten durch die \(e(m-1)\)te, der ihrer zweiten Unterdeterminanten durch die \(e(m-2)\)te, u. s. w., der ihrer \((m-1)\)ten Unterdeterminanten durch die \(e\)te Potenz, während ihre \(m\)ten Unterdeterminanten nicht mehr alle für \(r=1\) verschwinden. Der Rang \(n-m\) einer schiefen Determinante \(|A-A'|\) ist stets eine gerade Zahl, und unter den von Null verschiedenen Unterdeterminanten \((n-m)\)ten Grades befinden sich auch Hauptunterdeterminanten (d. J. Bd. 82, S. 242, IV.). Daraus folgt erstens, dass \(m\) gerade ist, weil nach \Go{de-F15-s1}{§. 1}, \Go{de-F15-s3}{3} \(n\) gerade sein muss. Zweitens aber ergiebt sich daraus, dass sich die \(nm\) Grössen\FA{q-F15-2-1}
\[x_1^{(\mu)},\quad x_2^{(\mu)},\ldots x_n^{(\mu)}\qquad(\mu=1,2,\ldots m)\tag{1.}\]
so wählen lassen, dass die (schiefe) Determinante
\[\begin{vmatrix} a_{11}-a_{11} & \cdots & a_{1n}-a_{n1} & x_1^{(1)} & \cdots & x_1^{(m)} \\ \cdot & \cdots & \cdot & \cdot & \cdots & \cdot \\ a_{n1}-a_{1n} & \cdots & a_{nn}-a_{nn} & x_n^{(1)} & \cdots & x_n^{(m)} \\ -x_1^{(1)} & \cdots & -x_n^{(1)} & 0 & \cdots & 0 \\ \cdot & \cdots & \cdot & \cdot & \cdots & \cdot \\ -x_1^{(m)} & \cdots & -x_n^{(m)} & 0 & \cdots & 0 \end{vmatrix}=h_m=a_m^2\]
von Null verschieden ist. Denn wenn z. B. die Hauptunterdeterminante \((n-m)\)ten Grades \(|a_{m+\varkappa,\,m+\lambda}-a_{m+\lambda,\,m+\varkappa}|\) \((\varkappa,\penalty300 \lambda=1,\penalty300 2,\penalty300 \ldots n-m)\) von Null verschieden ist, so braucht man nur \(x_1^{(1)}=x_2^{(2)}=\cdots=x_m^{(m)}=1\) und sonst \(x_\alpha^{(\mu)}=0\) zu setzen.

Sei nun \(ra_{\alpha\beta}-a_{\beta\alpha}=c_{\alpha\beta}\) und
\[\begin{vmatrix} c_{11} & \cdots & c_{1n} & y_1 \\ \cdot & \cdots & \cdot & \cdot \\ c_{n1} & \cdots & c_{nn} & y_n \\ -x_1 & \cdots & -x_n & 0 \end{vmatrix}=W,\quad \begin{vmatrix} c_{11} & \cdots & c_{1n} & x_1^{(1)} & \cdots & x_1^{(m)} \\ \cdot & \cdots & \cdot & \cdot & \cdots & \cdot \\ c_{n1} & \cdots & c_{nn} & x_n^{(1)} & \cdots & x_n^{(m)} \\ -x_1^{(1)} & \cdots & -x_n^{(1)} & 0 & \cdots & 0 \\ \cdot & \cdots & \cdot & \cdot & \cdots & \cdot \\ -x_1^{(m)} & \cdots & -x_n^{(m)} & 0 & \cdots & 0 \end{vmatrix}=w_m,\] \NFolio{F15}{52}also \(|c_{\alpha\beta}|=w\). Bezeichnet man den Werth, den eine bilineare Form \(G\) annimmt, wenn man den Variabeln
\[x_1, \ldots x_n; \quad y_1, \ldots y_n\]
die Werthe
\[x_1^{(\varkappa)}, \ldots x_n^{(\varkappa)}; \quad x_1^{(\lambda)}, \ldots x_n^{(\lambda)}\]
beilegt, mit \(G_{\varkappa\lambda}\), so ist zufolge einer Identität, die ich \Go{de-F15-s3}{§. 3} ableiten werde, die Determinante \(m\)ten Grades\FA{q-F15-2-2}
\[|W_{\varkappa\lambda}|=w_m\,w^{m-1}. \tag{2.}\]
Beginnen die Entwickelungen von \(W\) und \(w\) nach aufsteigenden Potenzen von \(r-1\) mit
\[W=H(r-1)^{e(m-1)}+\cdots, \quad w=h(r-1)^{em}+\cdots,\]
so fängt die Entwickelung der rechten Seite dieser Gleichung mit
\[h_m\,h^{m-1}(r-1)^{em(m-1)}\]
an, und durch die Vergleichung der \(em(m-1)\)ten Potenzen auf beiden Seiten erhält man die Relation\FA{q-F15-2-3}
\[|H_{\varkappa\lambda}|=h_m\,h^{m-1}, \tag{3.}\]
aus welcher folgt, dass \(|H_{\varkappa\lambda}|\) von Null verschieden ist. Vertauscht man aber in der Determinante \(W\) die Variabeln \(x_1, \ldots x_n\) mit \(y_1, \ldots y_n\) und \(r\) mit \(\frac{1}{r}\), so geht sie, wie man durch Umstellung der Zeilen und Colonnen erkennt, in \(\frac{W}{(-r)^{n-1}}\) über, und daher ist
\[\frac{W}{(-r)^{n-1}}=H'\left(\frac{1}{r}-1\right)^{e(m-1)}+\cdots,\]
wo \(H'\) die conjugirte Form von \(H\) ist, oder weil \(n\) und \(e\) gerade sind,
\[W=-H'(r-1)^{e(m-1)}\,r^{n-1-e(m-1)}+\cdots,\]
und wenn man die rechte Seite nach Potenzen von \(r-1\) entwickelt,
\[W=-H'(r-1)^{e(m-1)}+\cdots.\]
Demnach ist \(H'=-H\), oder \(H\) eine alternirende Form, also \(H_{\varkappa\lambda}=-H_{\lambda\varkappa}\) und \(H_{\varkappa\varkappa}=0\), und folglich ist \(|H_{\varkappa\lambda}|\) das Quadrat der \emph{Pfaff}schen Function \(A_m\) der Grössen \(H_{\varkappa\lambda}\). Aus der Formel \Go{de-q-F15-2-3}{(3.)} ergiebt sich daher\FA{q-F15-2-4}
\[a=\sqrt{h}=h^{\frac{1}{2}m}\,\frac{a_m}{A_m}. \tag{4.}\] \NFolio{F15}{53}Da \(h\) der Coefficient des Anfangsgliedes von \(w\) ist, so ist dieser Gleichung zufolge \(\frac{a_m}{A_m}=\sqrt{\frac{h_m}{|H_{\varkappa\lambda}|}}\) von den Variabeln \Go{de-q-F15-2-1}{(1.)} unabhängig.

Wenn die Form \(A\) durch die Substitution \(P\) in \(B\) übergeht, und wenn die Grössen \Go{de-q-F15-2-1}{(1.)} durch die contragrediente Substitution transformirt werden, so ist \(w\) eine Invariante und \(W_{\varkappa\lambda}\) eine zugehörige Form von \(A\), und folglich ist \(w_m\) nach Formel \Go{de-q-F15-2-2}{(2.)} eine zugehörige Form mit mehreren Reihen unabhängiger Variabeln. Da diese Ausdrücke den Parameter \(r\) enthalten, so sind auch die Coefficienten ihrer Entwickelungen nach Potenzen von \(r-1\) Invarianten und zugehörige Formen. Auf der rechten Seite der Gleichung \Go{de-q-F15-2-4}{(4.)} ist daher \(h^{\frac{1}{2}m}\) eine (ganze) Potenz einer Invariante, und \(a_m\) und \(A_m\) sind rationale zugehörige Formen, deren Quotient eine Invariante ist. Wenn man daher für die mit \(A\) congruente Form \(B\), für welche die Determinante von \(rB-B'\) in die nämlichen Elementartheiler zerfällt, wie die von \(rA-A'\), die dem Ausdrucke \(a\) analoge Function \(b\) bildet, so kann man in derselben den Grössen \Go{de-q-F15-2-1}{(1.)} ganz beliebige Werthe beilegen, für welche die dem Ausdrucke \(h_m\) analoge Function von Null verschieden ist, und braucht nicht die Werthe zu nehmen, welche durch die (unbekannte) contragrediente Substitution von \(P\) aus den Grössen \Go{de-q-F15-2-1}{(1.)} hervorgehen. Da \(w\), also auch \(h\) bei der Transformation von \(A\) in \(B\) mit dem Quadrate der Substitutionsdeterminante multiplicirt wird, so ist \(b^2=a^2p^2\) und folglich
\[p=\frac{b}{a}. \tag{5.}\]

\Head{\SecMark{F15-s3}{§ 3. Sylvester’s Determinantensatz}§. 3. Sylvester’s Determinantensatz.}
Wird in der Determinante \(w\) der \(n^2\) Grössen \(c_{\alpha\beta}\) der Coefficient von \(c_{\beta\alpha}\) mit \(w_{\alpha\beta}\) bezeichnet, so ergeben sich, indem man die \(n\) linearen Gleichungen
\[w_{\alpha1}\,y_1+w_{\alpha2}\,y_2+\cdots+w_{\alpha n}\,y_n=\mathrm{Y}_\alpha\] \NFolio{F15}{54}auflöst, die Gleichungen
\[c_{\alpha1}\,\mathrm{Y}_1+c_{\alpha2}\,\mathrm{Y}_2+\cdots+c_{\alpha n}\,\mathrm{Y}_n=w\,y_\alpha.\]
Sind also \(z_{\varkappa\lambda}\) \((\varkappa,\penalty300  \lambda=1,\penalty300  2,\penalty300  \ldots m)\) willkürliche Grössen und setzt man
\[\begin{aligned} \mathrm{X}_\alpha^{(\varkappa)}&=w_{1\alpha}\,x_1^{(\varkappa)}+w_{2\alpha}\,x_2^{(\varkappa)}+\cdots+w_{n\alpha}\,x_n^{(\varkappa)},\\ \mathrm{Y}_\alpha^{(\varkappa)}&=w_{\alpha1}\,y_1^{(\varkappa)}+w_{\alpha2}\,y_2^{(\varkappa)}+\cdots+w_{\alpha n}\,y_n^{(\varkappa)},\\ W_{\varkappa\lambda}&=z_{\varkappa\lambda}\,w-\sum\limits_{\alpha,\beta}w_{\alpha\beta}\,x_\alpha^{(\varkappa)}\,y_\beta^{(\lambda)}=z_{\varkappa\lambda}\,w-\sum\limits_{\alpha,\beta}x_\alpha^{(\varkappa)}\,\mathrm{Y}_\beta^{(\lambda)}, \end{aligned}\text{\Sic{f140}}\]
so erhält man durch Zusammensetzung der beiden Determinanten
\[\begin{vmatrix} c_{11} & \cdots & c_{1n} & y_1^{(1)} & \cdots & y_1^{(m)}\\ \dots & \dots & \dots & \dots & \dots & \dots\\ c_{n1} & \cdots & c_{nn} & y_n^{(1)} & \cdots & y_n^{(m)}\\ x_1^{(1)} & \cdots & x_n^{(1)} & z_{11} & \cdots & z_{1m}\\ \dots & \dots & \dots & \dots & \dots & \dots\\ x_1^{(m)} & \cdots & x_n^{(m)} & z_{m1} & \cdots & z_{mm} \end{vmatrix}=w_m, \quad \begin{vmatrix} w_{11} & \cdots & w_{1n} & \mathrm{Y}_1^{(1)} & \cdots & \mathrm{Y}_1^{(m)}\\ \dots & \dots & \dots & \dots & \dots & \dots\\ w_{n1} & \cdots & w_{nn} & \mathrm{Y}_n^{(1)} & \cdots & \mathrm{Y}_n^{(m)}\\ 0 & \cdots & 0 & -w & \cdots & 0\\ \dots & \dots & \dots & \dots & \dots & \dots\\ 0 & \cdots & 0 & 0 & \cdots & -w \end{vmatrix}=(-1)^m w^{n-1+m}\]
die Determinante
\[\begin{vmatrix} w & \cdots & 0 & 0 & \cdots & 0\\ \dots & \dots & \dots & \dots & \dots & \dots\\ 0 & \cdots & w & 0 & \cdots & 0\\ \mathrm{X}_1^{(1)} & \cdots & \mathrm{X}_n^{(1)} & -W_{11} & \cdots & -W_{1m}\\ \dots & \dots & \dots & \dots & \dots & \dots\\ \mathrm{X}_1^{(m)} & \cdots & \mathrm{X}_n^{(m)} & -W_{m1} & \cdots & -W_{mm} \end{vmatrix}=(-1)^m\,w^n\,|W_{\varkappa\lambda}|,\]
und daher ist
\[|W_{\varkappa\lambda}|=w^{m-1}\,w_m.\]
Diese Formel, welche in vielen Untersuchungen über die Beziehungen zwischen Unterdeterminanten die wichtigsten Dienste leistet, ist von Herrn \emph{Sylvester}, Phil. Mag. 1851, April, gefunden worden. (Vgl. auch \emph{Kronecker}, d. J. Bd. 72, S. 152.)

\NFolio{F15}{55}\Head{\SecMark{F15-s4}{§ 4. Allgemeine Darstellung der schiefen Invariante einer bilinearen Form}§. 4. Allgemeine Darstellung der schiefen Invariante einer bilinearen Form.}
Wenn die Determinante der Schaar \(rA-A'\) nicht identisch verschwindet, und wenn der Factor \(r-1\) in derselben genau in der \(l\)ten Potenz enthalten ist, in dem grössten gemeinsamen Divisor ihrer ersten, zweiten, \(\ldots\) \((m-1)\)ten Unterdeterminanten bezüglich genau in der \(l_1\)ten, \(l_2\)ten, \(\ldots\) \(l_{m-1}\)ten Potenz, während ihre \(m\)ten Unterdeterminanten nicht alle für \(r=1\) verschwinden, so setze ich voraus, dass die Zahlen
\[l-l_1=e_1, \quad l_1-l_2=e_2, \ldots \quad l_{m-1}=e_m\]
gerade sind, oder was auf dasselbe hinauskommt, dass die Zahlen \(l_\mu\) sämmtlich gerade sind. Da die Elementartheiler von \(|rA-A'|\), welche für \(r=1\) verschwinden und einen geraden Exponenten haben, paarweise vorhanden sind (\emph{Kr.}, §. 3, IV, 2), so ist
\[e_1=e_2\geq e_3=e_4\geq e_5\ldots\geq e_{m-1}=e_m,\]
also \(m\) eine gerade Zahl.

Sei nun \(ra_{\alpha\beta}-a_{\beta\alpha}=c_{\alpha\beta}\), und sei
\[\begin{vmatrix} c_{11} & \cdots & c_{1n} & x_1^{(1)} & \cdots & x_1^{(\mu)} & y_1\\ \dots & \dots & \dots & \dots & \dots & \dots & \dots\\ c_{n1} & \cdots & c_{nn} & x_n^{(1)} & \cdots & x_n^{(\mu)} & y_n\\ -x_1^{(1)} & \cdots & -x_n^{(1)} & 0 & \cdots & 0 & 0\\ \dots & \dots & \dots & \dots & \dots & \dots & \dots\\ -x_1^{(\mu)} & \cdots & -x_n^{(\mu)} & 0 & \cdots & 0 & 0\\ -x_1 & \cdots & -x_n & 0 & \cdots & 0 & 0 \end{vmatrix}=W^{(\mu)}, \quad \begin{vmatrix} c_{11} & \cdots & c_{1n} & x_1^{(1)} & \cdots & x_1^{(\mu)}\\ \dots & \dots & \dots & \dots & \dots & \dots\\ c_{n1} & \cdots & c_{nn} & x_n^{(1)} & \cdots & x_n^{(\mu)}\\ -x_1^{(1)} & \cdots & -x_n^{(1)} & 0 & \cdots & 0\\ \dots & \dots & \dots & \dots & \dots & \dots\\ -x_1^{(\mu)} & \cdots & -x_n^{(\mu)} & 0 & \cdots & 0 \end{vmatrix}=w_\mu,\]
und seien \(H^{(\mu)}\) und \(h_\mu\) die Coefficienten der Anfangsglieder in den Entwickelungen von \(W^{(\mu)}\) und \(w_\mu\) nach aufsteigenden Potenzen von \(r-1\). Endlich möge der Werth, den eine bilineare Form \(G\) annimmt, wenn man den Variabeln
\[x_1, \ldots x_n; \quad y_1, \ldots y_n\]
die Werthe
\[x_1^{(\varkappa)}, \ldots x_n^{(\varkappa)}; \quad x_1^{(\lambda)}, \ldots x_n^{(\lambda)}\]
beilegt, mit \(G_{\varkappa\lambda}\) bezeichnet werden.

\NFolio{F15}{56}Nun ergiebt sich, wie in \Go{de-F15-s2}{§. 2}, dass der Coefficient \(H\) des Anfangsgliedes der Entwickelung von \(W\) nach aufsteigenden Potenzen von \(r-1\) eine alternirende Form ist, dass also \(H_{12}=-H_{21}\) und \(H_{11}=H_{22}=0\) ist. Wählt man ferner, was immer möglich ist, die Grössen
\[x_1^{(1)}, \ldots x_n^{(1)}; \quad x_1^{(2)}, \ldots x_n^{(2)}\]
so, dass die Determinante
\[\begin{vmatrix} c_{11} & \cdots & c_{1n} & x_1^{(2)} \\ \cdot & \cdots & \cdot & \cdot \\ c_{n1} & \cdots & c_{nn} & x_n^{(2)} \\ -x_1^{(1)} & \cdots & -x_n^{(1)} & 0 \end{vmatrix} = W_{12}\]
nicht durch eine höhere Potenz von \(r-1\) als die \(l_1\)te theilbar ist, so ist \(H_{12}\) von Null verschieden. Wenn man daher in der bekannten Relation\FA{q-F15-4-1}
\[W_{11}W_{22}-W_{12}W_{21}=w\,w_2 \tag{1.}\]
die linke Seite nach aufsteigenden Potenzen von \(r-1\) entwickelt, so ist
\[(H_{11}H_{22}-H_{12}H_{21})(r-1)^{2l_1}=(H_{12})^2(r-1)^{2l_1}\]
das wirkliche (von Null verschiedene) Anfangsglied. Da \(w\) genau durch die \(l\)te Potenz von \(r-1\) theilbar ist, so ist der Exponent der Potenz von \(r-1\), durch welche \(w_2\) theilbar ist, der Gleichung \Go{de-q-F15-4-1}{(1.)} zufolge genau gleich \(2l_1-l\), oder weil \(l-l_1=l_1-l_2\) ist, gleich \(l_2\), und aus der Formel
\[(H_{12})^2=h\,h_2,\]
die sich durch Coefficientenvergleichung aus \Go{de-q-F15-4-1}{(1.)} ergiebt, folgt, dass \(h\) ein Quadrat ist, falls \(h_2\) ein solches ist.

Auf \(h_2\) lassen sich nun die nämlichen Schlüsse anwenden, wie auf \(h\). Die Grössen
\[x_1^{(3)}, \ldots x_n^{(3)}; \quad x_1^{(4)}, \ldots x_n^{(4)}\]
können so gewählt werden, dass die Determinante
\[-\begin{vmatrix} c_{11} & \cdots & c_{1n} & x_1^{(2)} & x_1^{(1)} & x_1^{(4)} \\ \cdot & \cdots & \cdot & \cdot & \cdot & \cdot \\ c_{n1} & \cdots & c_{nn} & x_n^{(2)} & x_n^{(1)} & x_n^{(4)} \\ -x_1^{(1)} & \cdots & -x_n^{(1)} & 0 & 0 & 0 \\ -x_1^{(2)} & \cdots & -x_n^{(2)} & 0 & 0 & 0 \\ -x_1^{(3)} & \cdots & -x_n^{(3)} & 0 & 0 & 0 \end{vmatrix} = W_{34}^{(2)}\] \NFolio{F15}{57}nicht durch eine höhere Potenz von \(r-1\) als die \(l_3\)te theilbar ist. Denn unterdrückt man die beiden letzten Zeilen und Colonnen, so erhält man eine Determinante \(W_{12}\), die den Factor \(r-1\) genau in der \(l_1\)ten Potenz enthält; lässt man aber nur die letzte Zeile und Colonne weg, so ist die erhaltene Unterdeterminante, \(w_2\), wie oben gezeigt, genau durch die \(l_2\)te Potenz von \(r-1\) theilbar. Folglich ergiebt sich die Behauptung aus dem Satze \emph{St.}, §. 2, III. Alle weiteren Schlüsse bleiben dieselben und mithin ist
\[\left(H_{34}^{(2)}\right)^2=h_2h_4,\]
also \(h_4\) ein Quadrat, falls \(h_2\) es ist. Ebenso ist
\[\left(H_{56}^{(4)}\right)^2=h_4h_6, \ldots \left(H_{m-1,m}^{(m-2)}\right)^2=h_{m-2}\,h_m.\]
Da \(w_m\) für \(r=1\) nicht verschwindet, so wird \(h_m\) durch die nämliche Determinante, wie in \Go{de-F15-s2}{§. 2} dargestellt, ist also das Quadrat einer \emph{Pfaff}schen Function. Daher ist \(h\) das Quadrat eines aus rationalen Contravarianten rational zusammengesetzten Ausdrucks \(a\), welcher von den Variabeln \(x_\alpha^{(\mu)}\) unabhängig, also eine Invariante ist, weil \(h\) der Coefficient des Anfangsgliedes in der Entwicklung von \(w\) nach Potenzen von \(r-1\) ist.

Aehnlich wie in \Go{de-F15-s2}{§. 2} lässt sich auch hier die Berechnung der schiefen Invariante \(a\) dadurch vereinfachen, dass man nicht von \(h\) zu \(h_2\), von da zu \(h_4\) u. s. w. übergeht, sondern, falls
\[e_1=e_2=\cdots=e_\alpha>e_{\alpha+1}=e_{\alpha+2}=\cdots=e_\beta>e_{\beta+1}=\cdots\]
ist, gleich von \(h\) zu \(h_\alpha\), von da zu \(h_\beta\) u. s. w. Indem wir somit die Existenz einer schiefen Invariante unter den gemachten Voraussetzungen allgemein dargethan haben, sind wir zugleich zu einem neuen Beweise für den Satz III. \Go{de-F15-s1}{§. 1} gelangt. Das erhaltene Resultat kann als eine Verallgemeinerung des \emph{Cayley}schen Satzes, dass jede schiefe Determinante von paarem Grade das Quadrat einer rationalen Function ihrer Elemente ist, aufgefasst und in einer etwas veränderten Form folgendermassen ausgesprochen werden:

\emph{Ist \(s_{\alpha\beta}=s_{\beta\alpha}\), \(t_{\alpha\beta}=-t_{\beta\alpha}\), \(t_{\alpha\alpha}=0\), ist die Determinante \(|r\,s_{\alpha\beta}+t_{\alpha\beta}|\) nicht identisch Null, und haben ihre für \(r=0\) verschwindenden Elementartheiler alle einen geraden Exponenten, so ist in der Entwicklung dieser Determinante nach aufsteigenden Potenzen von \(r\) der Coefficient des Anfangsgliedes das Quadrat einer rationalen Function der Grössen \(s_{\alpha\beta}\) und \(t_{\alpha\beta}\).}

\NFolio{F15}{58}Ist speciell \(s_{\alpha\beta}=0\), falls \(\alpha\) von \(\beta\) verschieden ist, und \(s_{\alpha\alpha}\) für einige Werthe von \(\alpha\) gleich 1, für andere 0, so ist jenes Anfangsglied eine Summe von Hauptunterdeterminanten paaren Grades des Systems \(t_{\alpha\beta}\), also eine Summe von Quadraten ganzer Functionen, und diese Summe von Quadraten lässt sich unter den obigen Voraussetzungen als das Quadrat einer einzigen gebrochenen rationalen Function der Grössen \(t_{\alpha\beta}\) darstellen.

\Head{\SecMark{F15-s5}{§ 5. Ueber die zerlegbare Contravariante nten Grades einer Schaar bilinearer Formen von 2n Variabeln}§. 5.}
\Head{Ueber die zerlegbare Contravariante \(n\)ten Grades einer Schaar bilinearer Formen von \(2n\) Variabeln.}
Die schiefe Invariante einer Schaar quadratischer Formen, deren Determinante nicht identisch verschwindet und lauter Elementartheiler mit geraden Exponenten hat, ergiebt sich aus einer Formel der Lehre von der Composition der in lineare Factoren zerlegbaren Formen \(n\)ten Grades von \(n\) Variabeln. Diese Formel will ich ganz allgemein für eine Schaar von bilinearen Formen
\[C=rA-B=\sum c_{\alpha\beta}\,x_\alpha\,y_\beta=\sum(ra_{\alpha\beta}-b_{\alpha\beta})\,x_\alpha\,y_\beta\]
entwickeln, über welche ich nur die Voraussetzung mache, dass die Determinante \(a\) der Form \(A\) von Null verschieden ist. Ich setze
\[W_\nu=\begin{vmatrix} c_{11} & \ldots & c_{1n} & y_1^{(1)} & \ldots & y_1^{(\nu)} & y_1 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ c_{n1} & \ldots & c_{nn} & y_n^{(1)} & \ldots & y_n^{(\nu)} & y_n \\ x_1^{(1)} & \ldots & x_n^{(1)} & 0 & \ldots & 0 & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ x_1^{(\nu)} & \ldots & x_n^{(\nu)} & 0 & \ldots & 0 & 0 \\ x_1 & \ldots & x_n & 0 & \ldots & 0 & 0 \end{vmatrix}, \quad w_\nu=\begin{vmatrix} c_{11} & \ldots & c_{1n} & y_1^{(1)} & \ldots & y_1^{(\nu)} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ c_{n1} & \ldots & c_{nn} & y_n^{(1)} & \ldots & y_n^{(\nu)} \\ x_1^{(1)} & \ldots & x_n^{(1)} & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ x_1^{(\nu)} & \ldots & x_n^{(\nu)} & 0 & \ldots & 0 \end{vmatrix},\]
wo die Grössen \(x_\alpha^{(\varrho)}\), \(y_\alpha^{(\varrho)}\) \((\alpha=1,\penalty300  \ldots n;\ \varrho=1,\penalty300  \ldots \nu)\) so gewählt seien, dass \(w_\nu\) genau durch die \(l_\nu\)te Potenz von \(r-c\) theilbar ist, falls \(r-c\) ein \(l_\nu\)facher Lineartheiler aller \(\nu\)ten Unterdeterminanten von \(w\) ist. (\emph{St.} §. 2.)

\NFolio{F15}{59}Ist \(l_{\nu-1}-l_\nu=e_\nu\) und folglich \(l=e_1+e_2+\cdots\), so sei, nach aufsteigenden Potenzen von \(r-c\) entwickelt,
\[\begin{aligned} \frac{W}{w}&=\frac{Z_1}{(r-c)^{e_1}}+\frac{Z_2}{(r-c)^{e_1-1}}+\cdots+\frac{Z_{e_1}}{r-c}+T_0+T_1(r-c)+\cdots, \\ \frac{W_1}{w_1}&=\frac{Z_{e_1+1}}{(r-c)^{e_2}}+\frac{Z_{e_1+2}}{(r-c)^{e_2-1}}+\cdots+\frac{Z_{e_1+e_2}}{r-c}+\cdots, \\ \dots&\dots \end{aligned}\]
seien also \(Z_1\), \(Z_2\), \(\ldots\) \(Z_l\) (und zwar in irgend einer Reihenfolge) die Coefficienten aller negativen Potenzen in den Entwicklungen der Quotienten \(\frac{W_\nu}{w_\nu}\) \((\nu=1,\penalty300  2,\penalty300  \ldots)\)\Sic{f141} nach aufsteigenden Potenzen von \(r-c\). Ferner sei \(H_\nu\) der Coefficient des Anfangsgliedes, also der \(-e_\nu\)ten Potenz von \(r-c\), in der Entwicklung der Differenz \(\frac{W_\nu}{w_\nu}-\frac{W_{\nu-1}}{w_{\nu-1}}\).

Ist ferner \(c'\) eine von \(c\) verschiedene \(l'\)fache Wurzel der Gleichung \(w=0\), so mögen die (den Grössen \(x_\alpha^{(\nu)}\), \(y_\alpha^{(\nu)}\) analogen) Grössen \(x_\alpha^{(\nu)\prime}\), \(y_\alpha^{(\nu)\prime}\) so gewählt werden, dass die (der Determinante \(w_\nu\) entsprechende) Determinante \(w'_\nu\) nicht durch eine höhere Potenz von \(r-c'\) theilbar ist, als alle \(\nu\)ten Unterdeterminanten von \(w\), und es mögen die Coefficienten der negativen Potenzen von \(r-c'\) in den Entwicklungen der Ausdrücke \(\frac{W'_\nu}{w'_\nu}\) mit \(Z_{l+1}\), \(Z_{l+2}\), \(\ldots\) \(Z_{l+l'}\) bezeichnet werden, und die Coefficienten der Anfangsglieder der Differenzen \(\frac{W'_\nu}{w'_\nu}-\frac{W'_{\nu-1}}{w'_{\nu-1}}\) mit \(H'_\nu\), u. s. w. Auf diese Weise erhält man \(l+l'+l''+\cdots=n\) bilineare Formen \(Z_1\), \(Z_2\), \(\ldots\) \(Z_n\) der Variabeln \(x_\alpha\), \(y_\alpha\), die Coefficienten der negativen Potenzen von \(r-c\), \(r-c'\), \(r-c''\), \(\ldots\) in den Entwicklungen der Formen
\[\frac{W_\nu}{w_\nu},\ \frac{W'_\nu}{w'_\nu},\ \frac{W''_\nu}{w''_\nu}, \ldots \qquad (\nu=1, 2, \ldots)\text{\Sic{f142}}\]
nach aufsteigenden Potenzen, und ferner ein System von Formen \(H_1\), \(H_2\), \(\ldots\), \(H'_1\), \(H'_2\), \(\ldots\), deren jede einem der Elementartheiler \((r-c)^{e_1}\), \((r-c)^{e_2}\), \(\ldots\) \((r-c')^{e'_1}\), \((r-c')^{e'_2}\), \(\ldots\) der Determinante \(w\) zugeordnet ist.

\NFolio{F15}{60}Zwischen diesen Formen werde ich die Beziehung herleiten\FA{q-F15-5-1}
\[a\left|\frac{\partial Z_\alpha}{\partial y_\beta}\right|\;\left|\frac{\partial Z_\alpha}{\partial x_\beta}\right|=(-1)^{\sum\frac{1}{2}e(e-1)}\,\Pi(H^e),\tag{1.}\]
wo in dem Producte jede Form \(H\) den nämlichen Exponenten \(e\) hat, wie der entsprechende Elementartheiler von \(w\). (Vgl. \emph{Hermite}, d. J. Bd. 47, S. 314 und \emph{Hesse}, d. J. Bd. 57, S. 178.) Ich bemerke, dass die linke Seite dieser Formel ungeändert bleibt, wenn die Formen \(Z_1,\penalty300  Z_2,\penalty300  \ldots Z_n\) unter einander vertauscht werden, oder wenn einer derselben das entgegengesetzte Zeichen ertheilt wird, oder allgemeiner, wenn \(Z_\alpha\) durch \(k_{\alpha 1}Z_1+\cdots+k_{\alpha n}Z_n\) ersetzt wird und die Determinante der constanten Grössen \(k_{\alpha\beta}\) gleich \(\pm 1\) ist.

\Head{\SecMark{F15-s6}{§ 6. Ueber einen speciellen Fall des aufgestellten Satzes}§. 6. Ueber einen speciellen Fall des aufgestellten Satzes.}
Dem allgemeinen Beweise der Formel \Go{de-q-F15-5-1}{(1.)}, \Go{de-F15-s5}{§. 5} schicke ich die Betrachtung des speciellen Falles voraus, wo die ersten Unterdeterminanten von \(w\) keinen Divisor gemeinsam haben, also \(w_1\) für \(r=c,\penalty300  c',\penalty300  \ldots\) nicht verschwindet. Dabei werde ich zur Abkürzung der Darstellung die symbolische Bezeichnung anwenden, welche ich in der oben citirten Abhandlung (\emph{Fr.}) auseinandergesetzt habe.

Aus der Identität
\[(rA-B)\left((rA-B)^{-1}-(sA-B)^{-1}\right)(sA-B)=(sA-B)-(rA-B)=(s-r)A\]
(in welcher die Producte und Potenzen die \emph{Fr.} \Go{de-F12-s1}{§. 1} und \Go{de-F12-s2}{2} definirte Bedeutung haben) ergiebt sich\FA{q-F15-6-1}
\[-\frac{(rA-B)^{-1}-(sA-B)^{-1}}{r-s}=(rA-B)^{-1}A(sA-B)^{-1}.\tag{1.}\]

Sind \(c,\penalty300  c',\penalty300  \ldots\) die verschiedenen Wurzeln der Gleichung \(w=0\), ist \(w=a(r-c)^e(r-c')^{e'}\ldots\), und ist, in Partialbrüche zerlegt,
\[\begin{aligned}-\frac{W}{w}=(rA-B)^{-1}&=\frac{Z_1}{(r-c)^e}+\frac{Z_2}{(r-c)^{e-1}}+\cdots+\frac{Z_e}{r-c}\\&+\frac{Z_{e+1}}{(r-c')^{e'}}+\frac{Z_{e+2}}{(r-c')^{e'-1}}+\cdots+\frac{Z_{e+e'}}{r-c'}+\cdots,\end{aligned}\] \NFolio{F15}{61}so erhält man, indem man den Zähler der linken Seite der Formel \Go{de-q-F15-6-1}{(1.)} nach aufsteigenden Potenzen von \(r-c\) und \(s-c'\) entwickelt,
\[-\frac{1}{(r-c)-(s-c')+(c-c')}\left(\frac{Z_1}{(r-c)^e}+\cdots+\frac{Z_e}{r-c}+\cdots-\frac{Z_{e+1}}{(s-c')^{e'}}-\cdots\frac{Z_{e+e'}}{s-c'}-\cdots\right).\text{\Sic{f143}}\]
Da in der Entwicklung des ersten Factors nur positive Potenzen von \(r-c\) und \(s-c'\) vorkommen, so findet sich in der Entwicklung der linken Seite der Formel \Go{de-q-F15-6-1}{(1.)} keine negative Potenz von \(r-c\) mit einer negativen Potenz von \(s-c'\) multiplicirt. Da aber in der Entwicklung der rechten Seite dieser Formel
\[\left(\frac{Z_1}{(r-c)^e}+\cdots+\frac{Z_e}{r-c}+\cdots\right)A\left(\frac{Z_{e+1}}{(s-c')^{e'}}+\cdots+\frac{Z_{e+e'}}{s-c'}+\cdots\right)\]
derartige Glieder auftreten, so müssen ihre Coefficienten verschwinden, es muss also\FA{q-F15-6-2}
\[(Z_\alpha A Z_{e+\beta})=0\tag{2.}\]
sein (wo durch die Klammer der symbolische Charakter des Productes angedeutet werden soll).

Entwickelt man ferner die linke Seite der Formel \Go{de-q-F15-6-1}{(1.)} nach aufsteigenden Potenzen von \(r-c\) und \(s-c\), so erhält man
\[\begin{aligned}&\frac{1}{(r-c)(s-c)}\,\frac{1}{(r-c)^{-1}-(s-c)^{-1}}\Big[Z_1\left((r-c)^{-e}-(s-c)^{-e}\right)+\cdots\\&+Z_e\left((r-c)^{-1}-(s-c)^{-1}\right)\Big]-\frac{1}{(r-c)-(s-c)}\Big[T_0-T_0+T_1\left((r-c)-(s-c)\right)\\&+T_2\left((r-c)^2-(s-c)^2\right)+\cdots\Big]=\\&\frac{1}{(r-c)(s-c)}\Big[Z_1\left((r-c)^{-e+1}+(r-c)^{-e+2}(s-c)^{-1}+\cdots+(s-c)^{-e+1}\right)\\&+\cdots+Z_e\Big]-T_1-T_2\left((r-c)+(s-c)\right)-\cdots.\end{aligned}\]
Hier kommen keine Glieder vor, welche \(r-c\) und \(s-c\) in einer niedrigeren als der \(-(e+1)\)ten Dimension enthalten, und die Glieder gleicher Dimension haben alle denselben Coefficienten. Vergleicht man damit die Entwicklung der rechten Seite der Formel \Go{de-q-F15-6-1}{(1.)}, so erkennt man, dass\FA{q-F15-6-3}
\[(Z_\alpha A Z_\beta)=0\tag{3.}\]
ist, falls \(\alpha+\beta<e+1\) ist, dass aber\NFolio{F15}{62}\FA{q-F15-6-4}
\[(Z_1 A Z_e)=(Z_2 A Z_{e-1})=\cdots=(Z_e A Z_1)=Z_1=H\tag{4.}\]
ist. Zufolge der Formeln \Go{de-q-F15-6-2}{(2.)} zerfällt die Determinante \(n\)ten Grades
\[|(Z_\alpha A Z_\beta)|\qquad(\alpha, \beta=1, 2, \ldots n)\]
in das Product mehrerer Determinanten von den Graden \(e,\penalty300  e',\penalty300  \cdots\). In der ersten derselben vom Grade \(e\) sind wegen der Formel \Go{de-q-F15-6-4}{(4.)} alle Elemente der Nebendiagonale gleich \(H\), und wegen \Go{de-q-F15-6-3}{(3.)} alle Elemente links von dieser Diagonale gleich Null. Daher ist sie gleich \((-1)^{\frac{1}{2}e(e-1)}H^e\) (wo die Potenz nicht symbolisch gemeint ist), und folglich ist die betrachtete Determinante \(n\)ten Grades gleich
\[(-1)^{\sum\frac{1}{2}e(e-1)}\,\Pi\,H^e.\]

Weil aber
\[(Z_\alpha A Z_\beta)=\sum\limits_{\varkappa}\frac{\partial Z_\alpha}{\partial y_\varkappa}\,\frac{\partial(AZ_\beta)}{\partial x_\varkappa}\]
ist, so ist
\[|(Z_\alpha A Z_\beta)|=\left|\frac{\partial Z_\alpha}{\partial y_\beta}\right|\;\left|\frac{\partial(AZ_\alpha)}{\partial x_\beta}\right|,\]
und weil
\[(AZ_\alpha)=\sum\limits_{\varkappa}\frac{\partial A}{\partial y_\varkappa}\,\frac{\partial Z_\alpha}{\partial x_\varkappa},\quad\frac{\partial(AZ_\alpha)}{\partial x_\beta}=\sum\limits_{\varkappa}a_{\beta\varkappa}\,\frac{\partial Z_\alpha}{\partial x_\varkappa}\]
ist, so ist
\[\left|\frac{\partial(AZ_\alpha)}{\partial x_\beta}\right|=a\left|\frac{\partial Z_\alpha}{\partial x_\beta}\right|.\]
Damit ist die Formel \Go{de-q-F15-5-1}{(1.)} \Go{de-F15-s5}{§. 5} für den betrachteten speciellen Fall bewiesen.

\Head{\SecMark{F15-s7}{§ 7. Beweis des Satzes §. 5}§. 7. Beweis des Satzes §. 5.}
Bei dem allgemeinen Beweise der Formel \Go{de-q-F15-5-1}{(1.)} \Go{de-F15-s5}{§. 5} will ich die Formen \(Z_1,\penalty300  Z_2,\penalty300  \ldots Z_n\) etwas anders wie dort definiren, nämlich durch die Entwicklungen\NFolio{F15}{63}
\[\begin{aligned}\frac{W_1}{w_1}-\frac{W}{w}&=\frac{Z_1}{(r-c)^{e_1}}+\cdots+\frac{Z_{e_1}}{r-c}+\cdots,\\\frac{W_2}{w_2}-\frac{W_1}{w_1}&=\frac{Z_{e_1+1}}{(r-c)^{e_2}}+\cdots+\frac{Z_{e_1+e_2}}{r-c}+\cdots,\text{ u. s. w.}\end{aligned}\]
Die Abänderung kommt, wie leicht zu sehen, auf eine der am Ende des \Go{de-F15-s5}{§. 5} erwähnten Umformungen der linken Seite jener Formel hinaus.

Ist \(U_\nu\) die lineare Form der Variabeln \(x_1, \ldots x_n\), welche man aus \(W_{\nu-1}\) erhält, indem man \(y_\alpha=y_\alpha^{(\nu)}\) setzt, und \(V_\nu\) die lineare Form von \(y_1, \ldots y_n\), welche man aus \(W_{\nu-1}\) erhält, indem man \(x_\alpha=x_\alpha^{(\nu)}\) setzt, so ist (\emph{St.} §. 1. \Go{de-q-F15-7-1}{(1.)})
\[W_\nu w_{\nu-1}=W_{\nu-1}w_\nu-U_\nu V_\nu,\]
also
\[\frac{W_1}{w_1}-\frac{W}{w}=-\frac{U_1V_1}{w\,w_1}.\]
Sei
\[-ww_1=(r-c)^{l+l_1}p_1q_1,\]
wo \(p_1\) und \(q_1\) ganze Functionen von \(r\) oder nach ganzen positiven Potenzen von \(r-c\) fortschreitende Reihen sind, und sei
\[\begin{aligned}\frac{U_1}{p_1}&=(r-c)^{l_1}(\mathrm{X}_1+\mathrm{X}_2(r-c)+\cdots+\mathrm{X}_{l_1}(r-c)^{l_1}+\cdots)\\\frac{V_1}{q_1}&=(r-c)^{l_1}(\mathrm{Y}_1+\mathrm{Y}_2(r-c)+\cdots+\mathrm{Y}_{l_1}(r-c)^{l_1}+\cdots),\end{aligned}\]
wo \(X_\alpha\) eine lineare Function von \(x_1, \ldots x_n\) und \(Y_\alpha\) eine lineare Function von \(y_1, \ldots y_n\) ist. Dann ist
\[-\frac{U_1V_1}{w\,w_1}=\frac{1}{(r-c)^{e_1}}(\mathrm{X}_1+\mathrm{X}_2(r-c)+\cdots)(\mathrm{Y}_1+\mathrm{Y}_2(r-c)+\cdots)=\frac{Z_1}{(r-c)^{e_1}}+\frac{Z_2}{(r-c)^{e_1-1}}+\cdots,\]
also
\[Z_1=\mathrm{X}_1\mathrm{Y}_1=H_1,\qquad Z_\alpha=\mathrm{X}_1\mathrm{Y}_\alpha+\mathrm{X}_2\mathrm{Y}_{\alpha-1}+\cdots+\mathrm{X}_\alpha\mathrm{Y}_1.\]

Die Coefficienten \(Z_1,\penalty300  Z_2,\penalty300  \ldots Z_n\) aller negativen Potenzen von \(r-c\), \(r-c', \ldots\) in den Entwicklungen der Ausdrücke\FA{q-F15-7-1}
\[\frac{W_\nu}{w_\nu}-\frac{W_{\nu-1}}{w_{\nu-1}},\quad\frac{W'_\nu}{w'_\nu}-\frac{W'_{\nu-1}}{w'_{\nu-1}},\cdots\tag{1.}\]
lassen sich also durch \(n\) lineare Verbindungen \(X_\alpha\) der Variabeln \(x_\alpha\) und \NFolio{F15}{64}durch \(n\) Verbindungen \(Y_\alpha\) der Variabeln \(y_\alpha\) darstellen, und es ist (\emph{St.} §. 1) gezeigt worden, dass sowohl \(X_1, \ldots X_n\) als auch \(Y_1, \ldots Y_n\) unter einander unabhängige Linearformen sind\Fn{An der Schwierigkeit, die Unabhängigkeit dieser Linearformen direct zu beweisen, liegt es, dass der allgemeine Beweis der Formel \Go{de-q-F15-5-1}{(1.)} \Go{de-F15-s5}{§. 5} so viel umständlicher ist, als der des \Go{de-F15-s6}{§. 6} entwickelten speciellen Falles derselben.}.

Addirt man alle negativen Potenzen in den sämmtlichen Entwicklungen der Ausdrücke \Go{de-q-F15-7-1}{(1.)}, so erhält man die Partialbruchzerlegung von
\[\left(\frac{W_1}{w_1}-\frac{W}{w}\right)+\left(\frac{W_2}{w_2}-\frac{W_1}{w_1}\right)+\cdots=-\frac{W}{w}=(rA-B)^{-1}.\]
Entwickelt man daher diese Partialbrüche einzeln nach absteigenden Potenzen von \(r\), so setzt sich der Coefficient \(G\) von \(r^{-1}\) aus den Coefficienten von \((r-c)^{-1}\), \((r-c')^{-1}, \ldots\) in jenen verschiedenen Entwicklungen zusammen, ist also gleich
\[G=\sum(\mathrm{X}_1\mathrm{Y}_e+\mathrm{X}_2\mathrm{Y}_{e-1}+\cdots+\mathrm{X}_e\mathrm{Y}_1).\]
In der oben benutzten symbolischen Bezeichnung kann man die soeben ausgeführte Umformung folgendermassen ausdrücken: Sei \(P\) die Substitution, welche die Variabeln \(X_\alpha\) in \(x_\alpha\) überführt, und \(Q\) die Substitution, welche \(Y_\alpha\) in \(y_\alpha\) überführt. Dann ist\Fn{Wenn eine bilineare Form \(A=\sum a_{\alpha\beta}x_\alpha y_\beta\) durch lineare Substitutionen \(x_\alpha=p_{1\alpha}x'_1+\cdots+p_{n\alpha}x'_n\), \(y_\beta=q_{\beta1}y'_1+\cdots+q_{\beta n}y'_n\) in \(B=\sum b_{\alpha\beta}x'_\alpha y'_\beta\) übergeht, so ist \(b_{\alpha\beta}=\sum\limits_{\varkappa,\lambda}p_{\alpha\varkappa}a_{\varkappa\lambda}q_{\lambda\beta}\), also entsteht das System der Grössen \(b_{\alpha\beta}\) durch Zusammensetzung der drei Systeme \(p_{\alpha\beta}\), \(a_{\alpha\beta}\), \(q_{\alpha\beta}\). [\emph{Weierstrass}, Berl. Mon. 1868, §. 1, (9.)--(12.)] Bezeichnet man also die Systeme der Grössen \(a_{\alpha\beta}\), \(b_{\alpha\beta}\), \(p_{\alpha\beta}\), \(q_{\alpha\beta}\) mit den Buchstaben \(A\), \(B\), \(P\), \(Q\), so ist \(B=(PAQ)\). Dieselbe Gleichung gilt, wenn diese Buchstaben die bilinearen Formen \(\sum a_{\alpha\beta}x_\alpha y_\beta\), \(\sum b_{\alpha\beta}x_\alpha y_\beta\), \(\sum p_{\alpha\beta}x_\alpha y_\beta\), \(\sum q_{\alpha\beta}x_\alpha y_\beta\) bedeuten. Denn der Algorithmus der Zusammensetzung von bilinearen Formen, der oben benutzt ist, ist mit dem der Zusammensetzung von linearen Substitutionen identisch.}
\[\begin{aligned}&(PZ_1Q)=x_1y_1,\quad(PZ_\alpha Q)=x_1y_\alpha+x_2y_{\alpha-1}+\cdots+x_\alpha y_1,\\&(PZ_{e_1+1}Q)=x_{e_1+1}y_{e_1+1},\ldots,\end{aligned}\]
endlich ist der Coefficient von \(r^{-1}\) in der Entwicklung von \(P(rA-B)^{-1}Q\) nach absteigenden Potenzen von \(r\) gleich
\[(PGQ)=\sum(x_1y_e+x_2y_{e-1}+\cdots+x_ey_1).\]

\NFolio{F15}{65}Setzt man beide Seiten der Gleichung
\[(rA-B)^{-1}=\frac{G}{r}+\frac{G_1}{r^2}+\cdots\]
mit \(rA-B\) zusammen, so erhält man (\emph{Fr.} \Go{de-F12-s3}{§. 3})
\[E=(rA-B)\left(\frac{G}{r}+\frac{G_1}{r^2}+\cdots\right)\]
und daraus durch Vergleichung der constanten Glieder
\[E=(AG),\quad G=A^{-1},\]
also
\[(PA^{-1}Q)=\sum(x_1y_e+x_2y_{e-1}+\cdots+x_ey_1).\]

Folglich sind auch die reciproken Formen\Fn{Die reciproke Form der zerlegbaren Form \(\sum(x_1y_e+\cdots+x_ey_1)\) ist gleich der Summe der reciproken Formen der einzelnen Theile (\emph{Fr.} \Go{de-F12-s5}{§. 5}). Ist ferner
\[F=x_1y_n+x_2y_{n-1}+\cdots+x_ny_1,\]
so ist
\[F^2=\sum\frac{\partial F}{\partial y_\varkappa}\frac{\partial F}{\partial x_\varkappa}=x_1y_1+\cdots+x_ny_n=E\]
und folglich \(F=F^{-1}\).}
\[(Q^{-1}AP^{-1})=\sum(x_1y_e+x_2y_{e-1}+\cdots+x_ey_1)\]
einander gleich. Da das (symbolische) Product zweier Formen, welche kein Variabelnpaar gemeinsam haben, gleich Null ist, so ist, falls \(\varrho\leq e\) ist,
\[\begin{aligned}&(x_1y_\varrho+\cdots+x_\varrho y_1)\sum(x_1y_e+\cdots+x_ey_1)=(x_1y_\varrho+\cdots+x_\varrho y_1)(x_1y_e+\cdots+x_ey_1)\\&=x_\varrho y_e+x_{\varrho-1}y_{e-1}+\cdots+x_1y_{e-\varrho+1}.\end{aligned}\]

Wenn nun \(Z_\alpha\) und \(Z_\beta\) nicht in derselben Reihenentwicklung als Coefficienten vorkommen, so haben die Formen
\[(PZ_\alpha Q)=x_1y_\varrho+\cdots+x_\varrho y_1,\quad(PZ_\beta Q)=x_{\varkappa+1}y_{\varkappa+\sigma}+\cdots+x_{\varkappa+\sigma}y_{\varkappa+1}\]
kein Variabelnpaar gemeinsam und folglich ist
\[\begin{aligned}&(PZ_\alpha AZ_\beta Q)=(PZ_\alpha Q)(Q^{-1}AP^{-1})(PZ_\beta Q)=\\&(x_1y_\varrho+\cdots+x_\varrho y_1)\left(\sum(x_1y_e+\cdots+x_ey_1)\right)(x_{\varkappa+1}y_{\varkappa+\sigma}+\cdots+x_{\varkappa+\sigma}y_{\varkappa+1})=\\&(x_\varrho y_e+x_{\varrho-1}y_{e-1}+\cdots+x_1y_{e-\varrho+1})(x_{\varkappa+1}y_{\varkappa+\sigma}+\cdots+x_{\varkappa+\sigma}y_{\varkappa+1})=0,\end{aligned}\] \NFolio{F15}{66}also da die Determinanten von \(P\) und \(Q\) nicht verschwinden (\emph{Fr.} \Go{de-F12-s2}{§. 2}, I.):
\[(Z_\alpha AZ_\beta)=0.\]
Wenn aber \(Z_\alpha\) und \(Z_\beta\) in derselben Entwicklung als Coefficienten vorkommen, so ist
\[(PZ_\alpha Q)=x_1y_\alpha+\cdots+x_\alpha y_1,\quad(PZ_\beta Q)=x_1y_\beta+\cdots+x_\beta y_1\]
und folglich
\[\begin{aligned}&(PZ_\alpha AZ_\beta Q)=(PZ_\alpha Q)(Q^{-1}AP^{-1})(PZ_\beta Q)=\\&(x_1y_\alpha+\cdots+x_\alpha y_1)\left(\sum(x_1y_e+\cdots+x_ey_1)\right)(x_1y_\beta+\cdots+x_\beta y_1)=\\&(x_\alpha y_e+x_{\alpha-1}y_{e-1}+\cdots+x_1y_{e-\alpha+1})(x_1y_\beta+\cdots+x_\beta y_1).\end{aligned}\]
Ist \(e-\alpha+1>\beta\), oder \(\alpha+\beta<e+1\), so ist dies Product gleich Null und daher ist auch
\[(Z_\alpha AZ_\beta)=0.\]
Ist aber \(\alpha+\beta=e+1\), so ist jenes Product gleich
\[x_1y_1=(PZ_1Q)=(PHQ),\]
und daher ist
\[(Z_\alpha AZ_\beta)=H\qquad(\alpha+\beta=e+1).\]
Aus den entwickelten Relationen ergiebt sich die Formel \Go{de-q-F15-5-1}{(1.)} \Go{de-F15-s5}{§. 5} ganz in derselben Weise, wie im vorigen Paragraphen.

\Head{\SecMark{F15-s8}{§ 8. Die schiefe Invariante einer Schaar quadratischer Formen}§. 8.}
\Head{Die schiefe Invariante einer Schaar quadratischer Formen.}
Ich nehme jetzt an, dass \(c_{\alpha\beta}=c_{\beta\alpha}\) ist, und verstehe im Folgenden unter \(W_\nu\), \(Z_\alpha\), \(H\), \(A\), \(B\) die quadratischen Formen, in welche die bisher mit diesen Buchstaben bezeichneten bilinearen Formen übergehen, wenn man \(y_\alpha=x_\alpha\) und ausserdem \(y_\alpha^{(\nu)}=x_\alpha^{(\nu)}\) setzt (vgl. \emph{St.} §. 5. S. 39, 40). Dann geht die Formel \Go{de-q-F15-5-1}{(1.)} \Go{de-F15-s5}{§. 5} in
\[(-1)^{\sum\frac{e(e-1)}{2}}a\left|\frac{1}{2}\frac{\partial Z_\alpha}{\partial x_\beta}\right|^2=\Pi H^e\] \NFolio{F15}{67}über. Setzt man ferner voraus, dass die Zahlen \(e\) sämmtlich gerade sind (\Go{de-F15-s1}{§. 1}, VI.), so ist
\[\frac{e(e-1)}{2}\equiv\frac{e}{2}\pmod{2},\quad\sum e=n\]
und daher\FA{q-F15-8-1}
\[\sqrt{(-1)^{\frac{n}{2}}a}=\prod\left(H^{\frac{e}{2}}\right):\left|\frac{1}{2}\frac{\partial Z_\alpha}{\partial x_\beta}\right|.\tag{1.}\]

Wird die Schaar quadratischer Formen
\[rA-B=\sum(ra_{\alpha\beta}-b_{\alpha\beta})x_\alpha x_\beta\]
durch eine Substitution von der Determinante \(p\) in \(rL-M\) transformirt, so ist die Determinante von \(L\) gleich \(ap^2\). Bildet man daher für die transformirte Schaar, deren Determinante in die nämlichen Elementartheiler wie \(w\) zerfällt, den der rechten Seite von Formel \Go{de-q-F15-8-1}{(1.)} analogen Ausdruck, so ist derselbe gleich dem ursprünglichen Ausdruck, mit \(+p\) multiplicirt (\Go{de-F15-s2}{§. 2}). Dieser Ausdruck, welcher der Gleichung \Go{de-q-F15-8-1}{(1.)} zufolge von den sämmtlichen Variabeln \(x_\alpha\) und \(x_\alpha^{(\nu)}\), \(x_\alpha^{(\nu)'}, \ldots\) unabhängig sein muss, ist also eine schiefe Invariante der Formenschaar \(rA-B\).

Sei, um die Formel \Go{de-q-F15-8-1}{(1.)} an einem Beispiel zu erläutern, \(n=2\) und
\[A=ax^2+2bxy+cy^2,\quad B=\alpha x^2+2\beta xy+\gamma y^2.\]
Wenn die Determinante von \(rA-B\) für \(r=0\) verschwinden und nur den Elementartheiler \(r^2\) haben soll, so muss\FA{q-F15-8-2}
\[\alpha\gamma-\beta^2=0,\quad a\gamma+c\alpha-2b\beta=0\tag{2.}\]
sein, während \(\alpha\), \(\beta\), \(\gamma\) nicht sämmtlich verschwinden. Mittelst dieser Gleichungen bestätigt man leicht die Relationen\FA{q-F15-8-3}
\[\sqrt{b^2-ac}=\frac{a\beta-b\alpha}{\alpha}=\frac{a\gamma-c\alpha}{2\beta}=\frac{b\gamma-c\beta}{\gamma}=\frac{(ax+by)(\beta x+\gamma y)-(bx+cy)(\alpha x+\beta y)}{\alpha x^2+2\beta xy+\gamma y^2},\tag{3.}\]
wo von den ersten drei Quotienten wenigstens einer nicht die unbestimmte Form \(\frac{0}{0}\) hat\Fn{Nach \emph{Gauss}, Disqu. arithm. S. 244 und 249 (unten) ist, wenn man
\[\begin{aligned}\mathrm{X}&=pxx'+p'xy'+p''yx'+p'''yy'\\\mathrm{Y}&=qxx'+q'xy'+q''yx'+q'''yy'\end{aligned}\]
setzt, \[\begin{vmatrix} \frac{\partial X}{\partial x'} & \frac{\partial X}{\partial y'} \\ \frac{\partial Y}{\partial x'} & \frac{\partial Y}{\partial y'} \end{vmatrix} \begin{vmatrix} \frac{\partial X}{\partial x} & \frac{\partial X}{\partial y} \\ \frac{\partial Y}{\partial x} & \frac{\partial Y}{\partial y} \end{vmatrix} = - \begin{vmatrix} pY-qX & p'Y-q'X \\ p''Y-q''X & p'''Y-q'''X \end{vmatrix}\] die Identität, welche der Lehre von der Composition der binären quadratischen Formen zu Grunde liegt. Die Formel für die Duplication ergiebt sich daraus, wenn \(X\) und \(Y\) symmetrische bilineare (oder quadratische) Formen sind (l. c. S. 337). Setzt man für diesen Fall \(p=a\), \(p'=p''=b\), \(p'''=c\); \(q=\alpha\), \(q'=q''=\beta\), \(q'''=\gamma\); \(x'=x\), \(y'=y\), \(X=A\), \(Y=B\), so erhält man die Identität \[\frac{1}{4}\left(\frac{\partial A}{\partial x}\frac{\partial B}{\partial y}-\frac{\partial A}{\partial y}\frac{\partial B}{\partial x}\right)^2=(b^2-ac)B^2+(a\gamma+c\alpha-2b\beta)BA+(\beta^2-\alpha\gamma)A^2,\text{\Sic{f144}}\] aus der sich unter den Bedingungen \Go{de-q-F15-8-2}{(2.)} die Gleichung \Go{de-q-F15-8-3}{(3.)} ergiebt.}.

\NFolio{F15}{68}Mit Hülfe der Lehre von den mehrfachen Wurzeln und den symmetrischen Functionen lässt sich zeigen, dass sich die schiefe Invariante \Go{de-q-F15-8-1}{(1.)} durch die Coefficienten der Formen \(A\) und \(B\) rational ausdrücken lässt, dass also der Satz gilt:

\emph{Wenn die Elementartheiler der Determinante einer Schaar quadratischer Formen alle gerade Exponenten haben, so lässt sich die Quadratwurzel aus der Determinante jeder einzelnen Form der Schaar durch die Coefficienten der Grundformen rational ausdrücken.}

Anstatt aber auf den allgemeinen Beweis dieses Satzes einzugehen, will ich im nächsten Paragraphen für den speciellen Fall, dass die ersten Unterdeterminanten von \(w\) keinen Theiler gemeinsam haben, direct eine von den Wurzeln der Gleichung \(w=0\) unabhängige Darstellung der schiefen Invariante entwickeln.

\Head{\SecMark{F15-s9}{§ 9. Rationale Darstellung der schiefen Invariante}§. 9. Rationale Darstellung der schiefen Invariante.}
Die Resultante der beiden ganzen Functionen \(f(x)\) und
\[\varphi(x)=a(x-r_1)(x-r_2)\ldots(x-r_n),\]
wo \(r_1,\penalty300  r_2,\penalty300  \ldots r_n\) nicht alle verschieden zu sein brauchen, oder die Norm \NFolio{F15}{69}von \(f(r)\), lässt sich in folgender Form darstellen: Ist \(c_\nu\) der Coefficient von \(x^{-\nu-1}\) in der Entwicklung von \(\frac{f(x)}{\varphi(x)}\) nach absteigenden Potenzen von \(x\) und
\[\begin{vmatrix} c_0 & c_1 & \ldots & c_{n-1} \\ c_1 & c_2 & \ldots & c_n \\ \dots & \dots & \dots & \dots \\ c_{n-1} & c_n & \ldots & c_{2n-2} \end{vmatrix} = C,\]
so ist (vgl. \emph{Joachimsthal}, d. J. Bd. 48, S. 393)\FA{q-F15-9-1}
\[\Pi f(r)=(-1)^{\frac{n(n-1)}{2}}a^n C, \tag{1.}\]
wo das Product über alle Wurzeln der Gleichung \(\varphi(x)=0\) auszudehnen ist. Die Grössen \(c_\nu\) sind ganze Functionen der Coefficienten von \(f(x)\) und \(\varphi(x)\), dividirt durch eine Potenz von \(a\).

Ist \(\varphi(x)=a(\psi(x))^2\) das Quadrat einer ganzen Function, so lassen sich die Coefficienten von \(\psi(x)\) durch die von \(\varphi(x)\) rational ausdrücken. Ist \(n=2m\), \(d_\nu\) der Coefficient von \(x^{-\nu-1}\) in der Entwicklung von \(\frac{f(x)}{\psi(x)}\) nach absteigenden Potenzen von \(x\) und
\[\begin{vmatrix} d_0 & d_1 & \ldots & d_{m-1} \\ d_1 & d_2 & \ldots & d_m \\ \dots & \dots & \dots & \dots \\ d_{m-1} & d_m & \ldots & d_{2m-2} \end{vmatrix} = D,\]
so ist
\[\Pi' f(r)=\pm D,\]
wo das Product nur über die Wurzeln der Gleichung \(\psi(x)=0\) zu erstrecken ist, und folglich
\[\Pi f(r)=D^2.\]
Aus Formel \Go{de-q-F15-9-1}{(1.)} ergiebt sich daher der Satz:

\emph{Ist \(f(x)\) eine ganze Function und \(\varphi(x)\) das Quadrat einer ganzen} \NFolio{F15}{70}\emph{Function \(m\)ten Grades, und ist \(c_\nu\) der Coefficient von \(x^{-\nu-1}\) in der Entwicklung von \(\frac{f(x)}{\varphi(x)}\) nach absteigenden Potenzen von \(x\), so lässt sich die Determinante \(2m\)ten Grades \(|c_{\alpha+\beta-2}|\) als das Quadrat einer rationalen Function der Coefficienten von \(f(x)\) und \(\varphi(x)\) darstellen\Rem{3}, deren Nenner eine Potenz des Coefficienten von \(x^{2m}\) in \(\varphi(x)\) ist.}

Wenn in der Determinante \(w=\varphi(r)\) der bilinearen Form
\[C=rA-B=\sum(ra_{\alpha\beta}-b_{\alpha\beta})x_\alpha y_\beta\]
die ersten Unterdeterminanten keinen Divisor gemeinsam haben, so ist der Bruch
\[-\frac{W}{w}=(rA-B)^{-1}\]
als Function von \(r\) irreductibel. Ist \(Z_\nu\) der Coefficient von \(r^{-\nu-1}\) in der Entwicklung derselben nach absteigenden Potenzen von \(r\), so ergiebt sich aus der Formel \Go{de-q-F15-6-1}{(1.)} \Go{de-F15-s6}{§. 6}
\[\begin{gathered} \sum(Z_\alpha A Z_\beta)r^{-\alpha-1}s^{-\beta-1}=\frac{1}{rs}\sum Z_\nu\frac{r^{-\nu-1}-s^{-\nu-1}}{r^{-1}-s^{-1}}= \\ \frac{1}{rs}\sum Z_\nu(r^{-\nu}+r^{-\nu+1}s^{-1}+\cdots+s^{-\nu}) \end{gathered}\]
und daher
\[(Z_\alpha A Z_\beta)=Z_{\alpha+\beta}.\]
Mithin ist die Determinante
\[Z=\begin{vmatrix} Z_0 & Z_1 & \ldots & Z_{n-1} \\ Z_1 & Z_2 & \ldots & Z_n \\ \dots & \dots & \dots & \dots \\ Z_{n-1} & Z_n & \ldots & Z_{2n-2} \end{vmatrix}\]
gleich der Determinante
\[|(Z_\alpha A Z_\beta)|=a\left|\frac{\partial Z_\alpha}{\partial y_\beta}\right|\left|\frac{\partial Z_\alpha}{\partial x_\beta}\right|.\]
Ist nun \(w\) ein Quadrat, so ist nach dem obigen Lemma
\[Z=(-1)^{\frac{n}{2}}H^2,\] \NFolio{F15}{71}wo \(H\) eine rationale Function der Coefficienten von \(W\) und \(w\), also der Grössen \(a_{\alpha\beta}\), \(b_{\alpha\beta}\), \(x_\alpha\), \(y_\beta\) ist. Wenn nun \(c_{\alpha\beta}=c_{\beta\alpha}\) ist, und man \(y_\alpha=x_\alpha\) setzt, so ergiebt sich aus den entwickelten Formeln
\[\sqrt{(-1)^{\frac{n}{2}}a}=H:\left|\frac{1}{2}\frac{\partial Z_\alpha}{\partial x_\beta}\right| \tag{2.}\]
als rationale schiefe Invariante der Schaar quadratischer Formen \(rA-B\).

Zürich, im Februar 1878.

\selectlanguage{german}\frenchspacing
\UnitStart{F16}{1}{1879c. Lineare Formen mit ganzen Coefficienten}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 86 (1879), pp.~146–208}
\NFolio{F16}{146}\ChapTitle{Theorie der linearen Formen mit ganzen Coefficienten.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
Wenn die beiden bilinearen Formen
\[A' = \sum a'_{\alpha\beta} x_\alpha y_\beta, \quad A'' = \sum a''_{\alpha\beta} x_\alpha y_\beta\]
der Variabeln \(x_1,\penalty300  y_1,\penalty300  \cdots x_n,\penalty300  y_n\) durch die linearen Substitutionen
\[(P.) \quad x_\alpha = \sum\limits_{\gamma} p_{\gamma\alpha} x'_\gamma, \qquad (Q.) \quad y_\beta = \sum\limits_{\delta} q_{\beta\delta} y'_\delta\]
in die beiden Formen
\[B' = \sum b'_{\gamma\delta} x'_\gamma y'_\delta, \quad B'' = \sum b''_{\gamma\delta} x'_\gamma y'_\delta\]
transformirt werden, so geht die Form
\[A = r A' + A'' = \sum a_{\alpha\beta} x_\alpha y_\beta\]
mit dem unbestimmten Parameter \(r\) durch die nämlichen Substitutionen in
\[B = r B' + B'' = \sum b_{\gamma\delta} x'_\gamma y'_\delta\]
über. Sind die Determinanten der Substitutionen \(P\), \(Q\) von Null verschieden, so verwandeln die inversen Substitutionen
\[(R.) \quad x'_\gamma = \sum\limits_{\alpha} r_{\alpha\gamma} x_\alpha, \qquad (S.) \quad y'_\delta = \sum\limits_{\beta} s_{\delta\beta} y_\beta\]
die Form \(B\) wieder in \(A\). Giebt man dem Parameter \(r\) alle möglichen Werthe, so heisst die Gesammtheit der Formen \(rA' + A''\) eine \emph{Schaar} von Formen, und zwei Formenschaaren, welche in der angegebenen Weise gegenseitig in einander transformirt werden können, werden \emph{äquivalent} genannt. Wenn die Determinanten der Schaaren \(A\) und \(B\) nicht identisch verschwinden, so besteht nach Herrn \emph{Weierstrass} die nothwendige und hinreichende Bedingung der Aequivalenz darin, dass (für \(\lambda = 1,\penalty300  2,\penalty300  \ldots n\)) der grösste gemeinsame Divisor \(d_\lambda\) der Determinanten \(\lambda\)ten Grades von \(A\) demjenigen der Determinanten \(\lambda\)ten Grades von \(B\) gleich ist. Da die Gleichung \(A = B\) durch die Substitutionen \(P\) und \(S\) zu einer identischen wird, so ist
\[\sum\limits_{\alpha} p_{\gamma\alpha} a'_{\alpha\beta} = \sum\limits_{\delta} b'_{\gamma\delta} s_{\delta\beta}, \quad \sum\limits_{\alpha} p_{\gamma\alpha} a''_{\alpha\beta} = \sum\limits_{\delta} b''_{\gamma\delta} s_{\delta\beta}.\] \NFolio{F16}{147}Sind nun \(A\) und \(B\) äquivalent, so müssen diese \(2n^2\) homogenen linearen Gleichungen zwischen den \(2n^2\) Unbekannten \(p_{\gamma\alpha}\), \(s_{\delta\beta}\) eine verschwindende Determinante haben, und man muss den willkürlichen Constanten, welche in ihre allgemeinste Lösung eingehen, solche Werthe beilegen können, dass die Determinanten \(n\)ten Grades \(|p_{\gamma\alpha}|\) und \(|s_{\delta\beta}|\) von Null verschieden sind. So erhält man die Substitution \(P\) und durch Auflösung der linearen Gleichungen \(S\) die Substitution \(Q\).

Durch rationale Operationen kann man also entscheiden, ob zwei gegebene Formen äquivalent sind oder nicht, und durch rationale Operationen kann man im ersteren Falle alle Substitutionen finden, welche die eine in die andere transformiren. Dagegen gehen die Beweise, die mir für den Satz des Herrn \emph{Weierstrass} bekannt sind\Fn{\emph{Weierstrass, Monatsber. d. Berl. Ak.} 1868. --- \emph{Kronecker, ebenda} 1874. --- \emph{Camille Jordan, Compt. rend.} 1871, II. \emph{sém., p.} 787 und \emph{Liouv. Journ.} 1874, \emph{p.} 35. --- \emph{Darboux, Liouv. Journ.} 1874, \emph{p.} 347. --- \emph{Hamburger}, d. J. Bd. 76, S. 113.}, sämmtlich durch irrationale Operationen hindurch; denn sie beruhen auf der Transformation von \(A\) in eine reducirte Form, deren Coefficienten von den Wurzeln der Gleichung \(|a_{\alpha\beta}| = 0\) abhängen. Ich hatte mir daher schon vor langer Zeit die Aufgabe gestellt, für jenen Satz einen Beweis zu finden, in welchem nur rationale Operationen vorkommen. Die Lösung derselben (\Go{de-F16-s13}{§. 13}) gelang mir aber erst, nachdem ich das zahlentheoretische Problem behandelt hatte, welches den Gegenstand dieser Abhandlung bildet.

Ich betrachte in derselben die verschiedenen Gestalten, welche eine bilineare Form mit ganzzahligen Coefficienten annimmt, wenn man für beide Reihen von Variabeln (\Go{de-F16-s1}{§§. 1}--7) oder nur für die eine Reihe (\Go{de-F16-s12}{§. 12}) neue Variabeln einführt. In den \Go{de-F16-s8}{§§. 8}--\Go{de-F16-s11}{11} mache ich von der ersten Untersuchung Anwendungen auf die Theorie der linearen Gleichungen und Congruenzen, welche die Grundlage der zweiten Untersuchung bildet\Fn{Erst nach Vollendung dieser Arbeit kamen mir die Abhandlungen des Herrn \emph{Smith:} \Par \emph{On Systems of Linear Indeterminate Equations and Congruences, Phil. Trans. vol.} 151, \emph{p.} 293. \Par \emph{On the Arithmetical Invariants of a Rectangular Matrix, of which the Constituents are Integral Numbers, Proceedings of the London Math. Soc.} 1873, \emph{p.} 236. \Par \emph{On Systems of Linear Congruences, ebenda p.} 241. zu Gesicht. Die erste werde ich im folgenden mit \emph{Sm.} citiren.}.

\NFolio{F16}{148}\Head{\SecMark{F16-s1}{§ 1. Die Bedingungen der Aequivalenz bilinearer Formen}§. 1. Die Bedingungen der Aequivalenz bilinearer Formen.}
Gegeben sei ein endliches System \(A\) von Grössen \(a_{\alpha\beta}\) (\(\alpha = 1, \ldots m\); \(\beta = 1, \ldots n\)), die nach Zeilen und Colonnen geordnet sind. Wenn in demselben alle Determinanten \((l+1)\)ten Grades verschwinden, die \(l\)ten Grades aber nicht sämmtlich Null sind, so heisst \(l\) der \emph{Rang} des Systems. Sind die Elemente \(a_{\alpha\beta}\) reelle ganze Zahlen (oder ganze Functionen eines Parameters \(r\)), so sei \(d_\lambda\) der (positive) grösste gemeinsame Divisor aller Determinanten \(\lambda\)ten Grades von \(A\), falls \(\lambda \leq l\), und \(d_\lambda = 0\), falls \(\lambda > l\) ist. Da jede Determinante \(\lambda\)ten Grades eine homogene lineare Function von Determinanten \((\lambda - 1)\)ten Grades ist, so ist \(d_\lambda\) durch \(d_{\lambda-1}\) theilbar. Der Quotient \(e_\lambda = \frac{d_\lambda}{d_{\lambda-1}}\) (\(e_1 = d_1\), \(e_{l+\mu} = 0\)) heisst der \(\lambda\)te Elementartheiler des Systems \(A\). Ich werde zeigen, dass \(e_\lambda\) durch \(e_{\lambda-1}\) theilbar ist. Wenn daher die Werthe der \(l\) Elementartheiler von \(A\) in beliebiger Reihenfolge gegeben sind, so braucht man sie nur der Grösse nach zu ordnen, um zu wissen, welcher der \(\lambda\)te ist. Um eine bequeme und übersichtliche Vereinigung der Zahlen des Systems, zu welchen man noch beliebig viele Zeilen und Colonnen verschwindender Elemente hinzufügen kann, zu erhalten, will ich die Elemente der \(\alpha\)ten Zeile mit einer Variabeln \(x_\alpha\) und die der \(\beta\)ten Colonne mit \(y_\beta\) multipliciren und addiren und so das System \(A\) unter dem Bilde einer bilinearen Form
\[A = \sum a_{\alpha\beta} x_\alpha y_\beta\]
zusammenfassen, welche mit demselben Buchstaben bezeichnet werden wird, wie das System der Elemente \(a_{\alpha\beta}\) und als Repräsentant des Systems ihrer Coefficienten zu betrachten ist. Wenn die Form \(A\) durch die Substitutionen
\[(P.) \quad x_\alpha = \sum\limits_{\gamma} p_{\gamma\alpha} x'_\gamma, \qquad (Q.) \quad y_\beta = \sum\limits_{\delta} q_{\beta\delta} y'_\delta,\]
deren Coefficienten ganze Zahlen sind, in die Form
\[B = \sum b_{\gamma\delta} x'_\gamma y'_\delta\]
übergeht, so heisst \(B\) \emph{unter \(A\) enthalten.} Dabei kann die Anzahl der neuen Variabeln derjenigen der ursprünglichen gleich oder grösser oder kleiner \NFolio{F16}{149}sein. Werden mit \(P\) und \(Q\) die Systeme der Substitutionscoefficienten \(p_{\alpha\beta}\) und \(q_{\alpha\beta}\) oder auch die bilinearen Formen
\[P = \sum p_{\alpha\beta} x_\alpha y_\beta, \quad Q = \sum q_{\alpha\beta} x_\alpha y_\beta\]
bezeichnet, so sage ich, die Form \(A\) geht durch die Substitutionen \(P\), \(Q\) in \(B\) über. Dann besteht die identische Gleichung
\[\sum a_{\alpha\beta} \frac{\partial P}{\partial y_\alpha} \frac{\partial Q}{\partial x_\beta} = \sum b_{\alpha\beta} x_\alpha y_\beta\]
oder in der von mir eingeführten\Fn{„\emph{\Go{de-F12}{Ueber lineare Substitutionen und bilineare Formen}}“ d. J. Bd. 84. Ich werde diese Abhandlung im folgenden mit \emph{Fr.} citiren.} symbolischen Bezeichnung
\[P A Q = B.\]

Jede Determinante \(\lambda\)ten Grades des Systems \(B\) der Coefficienten der Form \(B\) ist eine homogene lineare Function der Determinanten \(\lambda\)ten Grades von \(A\), also durch \(d_\lambda\) theilbar. Folglich ist auch der grösste gemeinsame Divisor \(d'_\lambda\) der Determinanten \(\lambda\)ten Grades von \(B\) durch \(d_\lambda\) theilbar, und mithin der Rang von \(B\) nicht grösser als der Rang von \(A\). Zwei Formen, die sich gegenseitig enthalten, heissen \emph{äquivalent.} Sind \(A\) und \(B\) äquivalent, so ist also nicht nur \(d'_\lambda\) durch \(d_\lambda\), sondern auch \(d_\lambda\) durch \(d'_\lambda\) theilbar, mithin \(d_\lambda = d'_\lambda\), daher auch \(\frac{d_\lambda}{d_{\lambda-1}} = \frac{d'_\lambda}{d'_{\lambda-1}}\), und demnach der Rang von \(A\) gleich dem von \(B\). Ich werde beweisen, dass diese Bedingungen nicht nur erforderlich, sondern auch genügend sind, also der Satz gilt:

I. \emph{Damit zwei bilineare Formen äquivalent seien, ist nothwendig und hinreichend, dass die Elementartheiler der einen denen der andern der Reihe nach gleich sind.}

Ich werde aber im folgenden zunächst den Begriff der Aequivalenz etwas enger fassen. Ist die Anzahl der Variabeln \(x'_\gamma\) derjenigen der Variabeln \(x_\alpha\) gleich, so ist \(P = \sum p_{\alpha\beta} x_\alpha y_\beta\) eine Form von \(m^2\) Variabeln, deren Determinante ich mit \(|P| = |p_{\alpha\beta}|\) bezeichne und die \emph{Substitutionsdeterminante} oder den \emph{Transformationsmodul} nenne. Zwei Formen \(A\) und \(B\) sollen nun äquivalent heissen, wenn \(A\) durch Substitutionen in \(B\) übergeht, deren Determinanten gleich \(\pm 1\) (\emph{unimodular}) sind. Da dann die \NFolio{F16}{150}inversen Substitutionen, welche \(B\) in \(A\) verwandeln, auch ganze Coefficienten haben, so müssen zwei Formen, welche in diesem Sinne äquivalent sind, es auch in dem früheren sein. Ich werde aber zeigen, dass zwei Formen, die sich gegenseitig enthalten, auch stets durch unimodulare Substitutionen in einander transformirt werden können\Fn{Dabei muss man sich vorstellen, dass beide Formen von gleich vielen Variabeln abhängen; also wenn die eine weniger enthält, zu ihr noch Glieder mit verschwindenden Coefficienten hinzudenken.}, so dass sich die zweite engere Definition vollständig mit der ersten weiteren deckt.

\Head{\SecMark{F16-s2}{§ 2. Unimodulare Determinanten}§. 2. Unimodulare Determinanten.}
Da im folgenden vielfach von unimodularen Determinanten Gebrauch gemacht wird, so will ich hier kurz diejenige Construction derselben angeben, welche \emph{Gauss} (D. A., §. 279) gelehrt hat. Vier andere sind von \emph{Jacobi} (d. J. Bd. 69) auseinandergesetzt worden.

I. \emph{Ist \(m < n\), bewegen sich \(\alpha\) und \(\beta\) von \(1\) bis \(n\), \(\varkappa\) und \(\lambda\) von \(1\) bis \(m\), ist \(e_{\alpha\beta}\) gleich \(0\) oder \(1\)\Sic{f145}, je nachdem \(\alpha\) und \(\beta\) gleich oder verschieden sind, sind \(a_{\varkappa\alpha}\) \(m\) Zeilen und \(b_{\alpha\varkappa}\) \(m\) Colonnen von je \(n\) Zahlen, zwischen denen die Relationen}\FA{q-F16-2-1}
\[\sum\limits_{\varkappa} a_{\varkappa\alpha} b_{\alpha\lambda} = e_{\varkappa\lambda}\text{\Sic{f146}} \tag{1.}\]
\emph{bestehen, so kann man eine unimodulare Determinante \(n\)ten Grades \(|a_{\alpha\beta}| = 1\) construiren, in welcher der Coefficient von \(a_{\varkappa\alpha}\) gleich \(b_{\alpha\varkappa}\) ist.}

Da \(m < n\) ist, so giebt es \(n\) ganze Zahlen \(a_{\alpha}\) ohne gemeinsamen Theiler, welche den \(m\) homogenen linearen Gleichungen
\[\sum\limits_{\alpha} a_{\alpha} b_{\alpha\lambda} = 0 \qquad (\lambda = 1, 2, \ldots m)\]
genügen (vgl. d. J. Bd. 82, S. 236). Werden dann \(n\) Zahlen \(b_{\alpha}\) so bestimmt, dass
\[\sum\limits_{\alpha} a_{\alpha} b_{\alpha} = 1\]
ist, so sei
\[\sum\limits_{\alpha} a_{\varkappa\alpha} b_{\alpha} = h_{\varkappa}.\]

\NFolio{F16}{151}Setzt man nun
\[a_{m+1,\alpha} = a_{\alpha}, \quad b_{\alpha,m+1} = b_{\alpha} - \sum\limits_{\lambda} h_{\lambda} b_{\alpha\lambda},\]
so ist
\[\begin{gathered} \sum\limits_{\alpha} a_{m+1,\alpha} b_{\alpha\lambda} = 0 = e_{m+1,\lambda}, \\ \sum\limits_{\alpha} a_{\varkappa\alpha} b_{\alpha,m+1} = \sum\limits_{\alpha} a_{\varkappa\alpha} b_{\alpha} - \sum\limits_{\lambda} h_{\lambda} (\sum\limits_{\alpha} a_{\varkappa\alpha} b_{\alpha\lambda}) = h_{\varkappa} - \sum\limits_{\lambda} h_{\lambda} e_{\varkappa\lambda} = h_{\varkappa} - h_{\varkappa} = 0 = e_{\varkappa,m+1}. \\ \sum\limits_{\alpha} a_{m+1,\alpha} b_{\alpha,m+1} = \sum a_{\alpha} b_{\alpha} - \sum\limits_{\lambda} h_{\lambda} (\sum\limits_{\alpha} a_{\alpha} b_{\alpha\lambda}) = 1 = e_{m+1,m+1}. \end{gathered}\]
Es ist also zu den \(m\) Zeilen \(a_{\varkappa\alpha}\) eine \((m+1)\)te Zeile und zu den \(m\) Colonnen \(b_{\alpha\varkappa}\) eine \((m+1)\)te Colonne hinzugefügt, so dass die Gleichungen \Go{de-q-F16-2-1}{(1.)} für \(\varkappa,\penalty300  \lambda = 1,\penalty300  2,\penalty300  \ldots m,\penalty300  m+1\) gelten. Ist \(m+1 < n\), so kann man in derselben Weise eine \((m+2)\)te Zeile und Colonne hinzufügen, u. s. w., bis man zwei Systeme von \(n^2\) Grössen hat, zwischen denen für \(\varkappa,\penalty300  \lambda = 1,\penalty300  2 \ldots n\) die Gleichungen \Go{de-q-F16-2-1}{(1.)} bestehen.

Aus denselben folgt aber
\[|a_{\alpha\beta}| \; |b_{\alpha\beta}| = |e_{\alpha\beta}| = 1,\]
und folglich entweder
\[|a_{\alpha\beta}| = 1, \quad |b_{\alpha\beta}| = 1\]
oder
\[|a_{\alpha\beta}| = -1, \quad |b_{\alpha\beta}| = -1.\]

Da die Relationen \Go{de-q-F16-2-1}{(1.)} ungeändert bleiben, wenn man die Vorzeichen von \(a_{n\alpha}\) und \(b_{\alpha n}\) in die entgegengesetzten verwandelt, so kann man nach Belieben die einen oder die andern Gleichungen herstellen.

Sind also z. B. \(a_{\alpha}\), \(b_{\alpha}\) \(2n\) Zahlen, zwischen denen die Gleichung \(\sum a_{\alpha} b_{\alpha} = 1\) besteht, so kann man eine unimodulare Determinante angeben, deren erste Zeile die Zahlen \(a_{\alpha}\) bilden, und in welcher der Coefficient von \(a_{\alpha}\) gleich \(b_{\alpha}\) ist.

\Head{\SecMark{F16-s3}{§ 3. Auflösung der Gleichung aαβ xα yβ = f}§. 3. Auflösung der Gleichung \(\sum a_{\alpha\beta} x_{\alpha} y_{\beta} = f\).}
I. \emph{Ist \(f\) der grösste gemeinsame Divisor der Coefficienten der bilinearen Form \(A = \sum a_{\alpha\beta} x_{\alpha} y_{\beta}\), so ist die Gleichung \(A = f\) in ganzen Zahlen lösbar.}

Der Index \(\alpha\) möge die Zahlen von \(1\) bis \(m\), der Index \(\beta\) die von \(1\) bis \(n\) durchlaufen. Man nehme \(n\) beliebige Zahlen ohne gemeinsamen Theiler \(q_{\beta}\), für welche die \(m\) Ausdrücke
\[\sum\limits_{\beta} a_{\alpha\beta} q_{\beta} = h P_{\alpha}\] \NFolio{F16}{152}nicht sämmtlich verschwinden. Sei \(h\) der grösste gemeinsame Theiler derselben, also von Null verschieden, positiv und durch \(f\) theilbar. Weil dann die Zahlen \(P_{\alpha}\) keinen Divisor gemeinsam haben, so kann man die Zahlen \(p_{\alpha}\) so bestimmen, dass
\[\sum P_{\alpha} p_{\alpha} = 1, \quad \text{also} \; \sum a_{\alpha\beta} p_{\alpha} q_{\beta} = h\]
wird. Ist nun \(h = f\), so ist die Aufgabe gelöst. Ist aber \(h > f\), und ist \(h'\) der grösste gemeinsame Divisor der Zahlen
\[\sum\limits_{\alpha} a_{\alpha\beta} p_{\alpha} = h' Q_{\beta},\]
so ist
\[h' \sum Q_{\beta} q_{\beta} = h,\]
also \(h'\) ein Divisor von \(h\). Dann bestimme man die Zahlen \(q'_{\beta}\) so, dass
\[\sum Q_{\beta} q'_{\beta} = 1, \quad \text{also} \; \sum a_{\alpha\beta} p_{\alpha} q'_{\beta} = h'\]
wird. Ist \(h' < h\) und \(h''\) der grösste gemeinsame Divisor der Zahlen
\[\sum\limits_{\beta} a_{\alpha\beta} q'_{\beta} = h'' P'_{\alpha},\]
so ist
\[h'' \sum P'_{\alpha} p_{\alpha} = h',\]
also \(h''\) ein Divisor von \(h'\). Dann bestimme man die Zahlen \(p'_{\alpha}\) so, dass
\[\sum P'_{\alpha} p'_{\alpha} = 1, \quad \text{also} \; \sum a_{\alpha\beta} p'_{\alpha} q'_{\beta} = h''\]
wird. Ist \(h'' < h'\), so fahre man in derselben Weise fort.

Da nun die Zahlen \(h \geq h' \geq h'' \geq \cdots\) sämmtlich von Null verschieden, positiv und durch \(f\) theilbar sind, so muss einmal \(h^{(\nu)} = h^{(\nu+1)}\) werden. Spätestens muss, wenn \(h^{(\nu)} = f\) ist, auch \(h^{(\nu+1)} = f\) sein. Weil jede der Zahlen \(h,\penalty300  h',\penalty300  \ldots\) durch die Form \(A\) dargestellt ist, so ist im letzteren Falle bereits die Gleichung \(A = f\) gelöst.

Der Beschreibung des Weges, der im Falle \(h^{(\nu)} = h^{(\nu+1)}\) einzuschlagen ist, schicke ich folgende Bemerkungen voraus: Geht die Form \(A\), wenn man \(x_{\alpha}\) durch \(\sum\limits_{\gamma} p_{\gamma\alpha} x_{\gamma}\) und \(y_{\beta}\) durch \(\sum\limits_{\delta} q_{\beta\delta} y_{\delta}\) ersetzt, in \(B = \sum b_{\gamma\delta} x_{\gamma} y_{\delta}\) über, und sind beide Substitutionsdeterminanten gleich \(\pm 1\), so ist der grösste gemeinsame Divisor der Zahlen \(a_{\alpha\beta}\) gleich demjenigen der Zahlen \(b_{\gamma\delta}\), und aus jeder Lösung der Gleichung \(B = f\) ergiebt sich eine Lösung der Gleichung \(A = f\). Enthält ferner \(A = y_1 \sum a_{\alpha} x_{\alpha}\) nur eine Variable der einen Reihe, so löst man die Gleichung \(A = f\), indem man \(y_1 = 1\) setzt und \(\sum a_{\alpha} x_{\alpha} = f\) macht.

\NFolio{F16}{153}Sei nun der bequemeren Bezeichnung halber \(h = h'\), also
\[\sum\limits_{\beta} a_{\alpha\beta} q_{\beta} = h P_{\alpha}, \quad \sum\limits_{\alpha} a_{\alpha\beta} p_{\alpha} = h Q_{\beta}, \quad \sum\limits_{\alpha,\beta} a_{\alpha\beta} p_{\alpha} q_{\beta} = h.\]
Da die Zahlen \(q_{\beta}\) keinen Divisor gemeinsam haben, so kann man eine Determinante \(n\)ten Grades \(|q_{\beta\delta}| = 1\) bestimmen, in welcher die Elemente der ersten Colonne \(q_{\beta 1} = q_{\beta}\) sind, und ebenso eine Determinante \(m\)ten Grades \(|p_{\gamma\alpha}| = 1\), in welcher die Elemente der ersten Zeile \(p_{1\alpha} = p_{\alpha}\) sind. Geht nun \(A\) in \(B\) über, wenn man \(x_{\alpha}\) durch \(\sum\limits_{\gamma} p_{\gamma\alpha} x_{\gamma}\) und \(y_{\beta}\) durch \(\sum\limits_{\delta} q_{\beta\delta} y_{\delta}\) ersetzt, so ist
\[\begin{aligned} b_{11} &= \sum\limits_{\alpha,\beta} a_{\alpha\beta} p_{1\alpha} q_{\beta 1} = h, \\ b_{1\delta} &= \sum\limits_{\alpha,\beta} a_{\alpha\beta} p_{1\alpha} q_{\beta\delta} = h \sum\limits_{\beta} Q_{\beta} q_{\beta\delta} = h c_{1\delta}, \\ b_{\gamma 1} &= \sum\limits_{\alpha,\beta} a_{\alpha\beta} p_{\gamma\alpha} q_{\beta 1} = h \sum\limits_{\alpha} P_{\alpha} p_{\gamma\alpha} = h c_{\gamma 1}. \end{aligned}\]

Nun ist aber
\[b_{11} B = \frac{\partial B}{\partial y_1} \; \frac{\partial B}{\partial x_1} + B_1,\]
wo
\[B_1 = \sum (b_{11} b_{\gamma\delta} - b_{\gamma 1} b_{1\delta}) x_{\gamma} y_{\delta}\]
die Variabeln \(x_1, y_1\) nicht enthält. Mithin ist
\[B = h (x_1 + c_{21} x_2 + \cdots + c_{m1} x_m) (y_1 + c_{12} y_2 + \cdots + c_{1n} y_n) + \sum (b_{\gamma\delta} - b_{\gamma 1} c_{1\delta}) x_{\gamma} y_{\delta}.\]
Ersetzt man also
\[x_1 + c_{21} x_2 + \cdots + c_{m1} x_m\]
durch \(x_1\) und lässt \(x_2, \ldots x_m\) ungeändert (was eine unimodulare Substitution ist), ersetzt man desgleichen
\[y_1 + c_{12} y_2 + \cdots + c_{1n} y_n\]
durch \(y_1\), so geht \(B\) in
\[C = h x_1 y_1 + G\]
über, wo \(G = \sum g_{\gamma\delta} x_{\gamma} y_{\delta}\) die Variabeln \(x_1\), \(y_1\) nicht enthält. Den Fall, wo \(G\) identisch verschwindet, also \(h = f\) ist, haben wir bereits erledigt. Ist die Form \(G\) nicht gleich Null, so sei \(g\) der grösste gemeinsame Divisor ihrer Coefficienten. Nehmen wir nun an, dass für Formen \(G\), welche mindestens eine Variable jeder Reihe weniger enthalten als \(A\), die Aufgabe bereits gelöst ist, so kann man die Zahlen \(u_{\gamma}\), \(v_{\delta}\) so bestimmen, dass
\[\sum g_{\gamma\delta} u_{\gamma} v_{\delta} = g\]
wird. Da \(f\) der grösste gemeinsame Divisor von \(g\) und \(h\) ist, so kann \NFolio{F16}{154}man zwei Zahlen \(z\) und \(w\) finden, welche der Gleichung
\[hz + gw = f \text{ oder } hz + w \sum g_{\gamma\delta} u_\gamma v_\delta = f\]
genügen. Zerlegt man nun \(z\) irgend wie in zwei Factoren \(x_1 y_1\) und \(w\) in \(uv\) und setzt \(u u_\gamma = x_\gamma\), \(v v_\delta = y_\delta\), so erhält man eine Lösung der Gleichung \(C = f\), aus der sich eine Lösung der Gleichung \(A = f\) ableiten lässt.

Diese Methode, die Gleichung \(A = f\) zu lösen, ist dem Verfahren nachgebildet, welches \emph{Gauss} (D. A. 236) gelehrt hat (Vgl. Anm. 3.). Ich füge dazu noch die folgenden Bemerkungen:

1) Da \(\sum P_\alpha p_\alpha = 1\) und \(\sum Q_\beta q_\beta = 1\) ist, so kann man nach \Go{de-F16-s2}{§. 2} die Determinante \(|p_{\gamma\alpha}| = 1\) so bestimmen, dass nicht nur \(p_{1\alpha} = p_\alpha\), sondern auch der Coefficient von \(p_{1\alpha}\) in dieser Determinante gleich \(P_\alpha\) wird; und analog die Determinante \(|q_{\beta\delta}|\). Dann ist \(b_{\gamma 1} = b_{1\delta} = 0\) und \(A\) geht durch die Substitutionen \(P\), \(Q\) direct in \(h x_1 y_1 + G\) über, wo \(G\) die Variabeln \(x_1\), \(y_1\) nicht enthält.

2) Ebenso wie oben die Form \(A\) durch unimodulare Substitutionen in \(h_1 x_1 y_1 + A_1\) transformirt worden ist, wo \(A_1\) die Variabeln \(x_1\) \(y_1\) nicht enthält, kann die Form \(A_1\), falls sie nicht Null ist, in \(h_2 x_2 y_2 + A_2\) umgeformt werden, wo \(A_2\) die Variabeln \(x_1\), \(y_1\), \(x_2\), \(y_2\) nicht enthält u. s. w. Da man endlich zu einer verschwindenden Form gelangen muss, so wird \(A\) auf diese Weise schliesslich in
\[H = h_1 x_1 y_1 + h_2 x_2 y_2 + \cdots + h_l x_l y_l\]
transformirt. Die Coefficienten dieser der Form \(A\) äquivalenten Form \(H\) werden in \Go{de-F16-s6}{§. 6} genauer untersucht werden.

3) Ist der Rang \(l\) der Form \(A\) gleich 2, ist \(f = 1\), \(a_{\alpha\beta} = -a_{\beta\alpha}\), \(a_{\alpha\alpha} = 0\), \(m = n\), so muss in dem obigen Beweise, falls \(h > 1\) ist, bereits \(h' = 1\) sein. Denn setzt man zur Abkürzung
\[\sum a_{\alpha\beta} u_\alpha v_\beta = (uv), \text{ also } (uu) = 0, (uv) = -(vu),\]
so ist die schiefe Determinante vierten Grades
\[\sum \pm (xx)(yy)(pp)(qq) = 0,\]
als lineare Verbindung von lauter Determinanten vierten Grades von \(A\). Folglich ist auch ihre Quadratwurzel
\[(xy)(pq) + (xp)(qy) + (xq)(yp) = 0,\] \NFolio{F16}{155}oder es ist
\[hA = (\sum h P_\alpha x_\alpha)(\sum h' Q_\beta y_\beta) - (\sum h P_\beta y_\beta)(\sum h' Q_\alpha x_\alpha)\]
und mithin
\[a_{\alpha\beta} = h'(P_\alpha Q_\beta - P_\beta Q_\alpha).\]

Wenn also der grösste gemeinsame Divisor \(f\) der Coefficienten \(a_{\alpha\beta}\) gleich 1 ist, so muss \(h' = 1\) sein. Damit \(l = 2\) sei, also die Determinanten dritten Grades von \(A\) sämmtlich Null seien, ist nothwendig und hinreichend, dass die Hauptunterdeterminanten vierten Grades von \(A\), die Quadrate sind, alle verschwinden (d. J. Bd. 82, S. 244). Es ergiebt sich folglich der Satz:

II. \emph{Wenn die \(n^2\) Zahlen \(a_{\alpha\beta}\) keinen Theiler gemeinsam haben und den Gleichungen}
\[a_{\alpha\alpha} = 0, a_{\alpha\beta} + a_{\beta\alpha} = 0, a_{\alpha\beta} a_{\gamma\delta} + a_{\alpha\gamma} a_{\delta\beta} + a_{\alpha\delta} a_{\beta\gamma} = 0\]
\emph{genügen, so kann man \(2n\) Zahlen \(P_\alpha\), \(Q_\beta\) so bestimmen, dass \(a_{\alpha\beta} = P_\alpha Q_\beta - P_\beta Q_\alpha\) wird.}

Ist \(h' = 1\), so muss auch \(h'' = 1\) sein. Nun bleibt aber die soeben ausgeführte Rechnung ungeändert, wenn man für die Zahlen \(q_\beta\) die Zahlen \(q'_\beta\) und für die Zahlen \(P_\alpha\) die Zahlen \(P'_\alpha\) nimmt. Daraus folgt:

III. \emph{Wenn die \(n^2\) Zahlen \(a_{\alpha\beta}\) keinen Theiler gemeinsam haben und den Gleichungen}
\[a_{\alpha\alpha} = 0, a_{\alpha\beta} + a_{\beta\alpha} = 0, a_{\alpha\beta} a_{\gamma\delta} + a_{\alpha\gamma} a_{\delta\beta} + a_{\alpha\delta} a_{\beta\gamma} = 0\]
\emph{genügen, so kann man \(2n\) Zahlen \(p_\alpha\), \(q_\beta\) so bestimmen, dass, falls man \(\sum\limits_{\beta} a_{\alpha\beta} q_\beta = P_\alpha\) und \(\sum\limits_{\alpha} a_{\alpha\beta} p_\alpha = Q_\beta\) setzt, \(a_{\alpha\beta} = P_\alpha Q_\beta - P_\beta Q_\alpha\) wird.}

\Head{\SecMark{F16-s4}{§ 4. Auflösung der Gleichung aαβ xαyβ= f nach einer anderen Methode}§. 4. Auflösung der Gleichung \(\sum a_{\alpha\beta} x_\alpha y_\beta = f\) nach einer anderen Methode.}
I. \emph{Ist \(f\) der grösste gemeinsame Divisor der Zahlen \(a_{\alpha\beta}\), so kann man \(y_1,\penalty300  y_2,\penalty300  \ldots y_n\) so wählen, dass auch die Zahlen}
\[A_\alpha = a_{\alpha 1} y_1 + a_{\alpha 2} y_2 + \cdots + a_{\alpha n} y_n\]
\emph{keinen grösseren Divisor als \(f\) gemeinsam haben.}

Denn die Zahlen \(A_\alpha\) sind sämmtlich durch \(f\) theilbar, und wenn
\[\sum a_{\alpha\beta} x_\alpha y_\beta = \sum A_\alpha x_\alpha = f\]
ist, so können sie nicht alle durch eine grössere Zahl als \(f\) theilbar sein. \NFolio{F16}{156}Unabhängig von \Go{de-F16-s3}{§. 3} lässt sich der obige Satz folgendermassen\Fn{Der Fall, dass der Rang des Coefficientensystems gleich \(m \leq n\) ist, bietet hier besondere Vereinfachungen dar, so dass er auch ohne den Schluss von \(n - 1\) auf \(n\) leicht zu erledigen ist. Vgl. \emph{Sm.} p. 314.} beweisen:

Sind \(a_\alpha\), \(b_\alpha\) \(2m\) Zahlen ohne gemeinsamen Divisor, so kann man \(x\) so wählen, dass die \(m\) Zahlen \(a_\alpha x + b_\alpha\) nicht sämmtlich durch eine beliebig gegebene Primzahl \(p\) theilbar sind. Ist nämlich \(b_\alpha\) nicht durch \(p\) theilbar, und \(x \equiv 0 \pmod{p}\), so ist \(a_\alpha x + b_\alpha\) nicht durch \(p\) theilbar; haben aber \(b_1, \ldots b_m\) alle den Divisor \(p\), so können ihn \(a_1, \ldots a_m\) nicht sämmtlich haben; ist \(a_\alpha\) nicht durch \(p\) theilbar und \(x \equiv 1 \pmod{p}\), so ist \(a_\alpha x + b_\alpha\) nicht durch \(p\) theilbar. Sind \(p,\penalty300  q,\penalty300  \ldots\) mehrere Primzahlen, so kann man \(x\) auch so wählen, dass die \(m\) Zahlen \(a_\alpha x + b_\alpha\) durch keine derselben sämmtlich theilbar sind. Denn mehreren Congruenzen \(x \equiv 0\) oder \(1 \pmod{p}\), \(x \equiv 0\) oder \(1 \pmod{q}\), \(\ldots\) kann man gleichzeitig Genüge leisten. Ist daher \(d\) eine beliebig gegebene Zahl, so kann man der Grösse \(x\) einen solchen Werth ertheilen, dass die \(m + 1\) Zahlen \(a_\alpha x + b_\alpha\) und \(d\) keinen Divisor gemeinsam haben. Ein gemeinsamer Theiler der \(m\) Zahlen \(a_\alpha x + b_\alpha\) geht auch in die Determinanten
\[a_\alpha (a_\beta x + b_\beta) - a_\beta (a_\alpha x + b_\alpha) = a_\alpha b_\beta - a_\beta b_\alpha\]
auf. Sind dieselben nicht alle Null, ist \(d\) ihr grösster gemeinsamer Divisor, und haben die \(m + 1\) Zahlen \(a_\alpha x + b_\alpha\) und \(d\) keinen Theiler gemeinsam, so können folglich auch die \(m\) Zahlen \(a_\alpha x + b_\alpha\) für sich keinen Theiler gemeinsam haben. Mithin kann man \(x\) und \(y\) so wählen (z. B. \(y = 1\)), dass die \(m\) Zahlen \(a_\alpha x + b_\alpha y\) keinen Divisor gemeinsam haben.

Sind aber die Determinanten \(a_\alpha b_\beta - a_\beta b_\alpha\) sämmtlich Null, so ist \(a_\alpha x + b_\alpha y = c_\alpha (ax + by)\), wo \(c_\alpha\) der grösste gemeinsame Divisor von \(a_\alpha\) und \(b_\alpha\) ist. Da die \(2m\) Zahlen \(a_\alpha\), \(b_\alpha\) theilerfremd sind, so sind es auch die \(m\) Zahlen \(c_\alpha\) und ebenso die beiden Zahlen \(a\) und \(b\). Wählt man also \(x\) und \(y\) so, dass \(ax + by = 1\) wird, so haben die \(m\) Zahlen \(a_\alpha x + b_\alpha y\) auch in diesem Falle keinen Divisor gemeinsam. Ist allgemeiner \(f\) der grösste gemeinsame Divisor der \(2m\) Zahlen \(a_\alpha\), \(b_\alpha\), so kann man folglich den Variabeln \(x\), \(y\) solche Werthe ertheilen, dass \(f\) auch der grösste gemeinsame Divisor der \(m\) Zahlen \(a_\alpha x + b_\alpha y\) wird.

\NFolio{F16}{157}Nehmen wir nun an, der zu beweisende Satz sei für lineare Formen von \(n - 1\) Variabeln richtig. Ist dann \(g\) der grösste gemeinsame Theiler der Zahlen \(a_{\alpha\delta}\) (\(\alpha = 1,\penalty300  2,\penalty300  \ldots m\); \(\delta = 2,\penalty300  3,\penalty300  \ldots n\)), so kann man \(v_2,\penalty300  v_3,\penalty300  \ldots v_n\) so wählen, dass \(g\) auch der grösste gemeinsame Theiler der \(m\) Zahlen
\[b_\alpha = a_{\alpha 2} v_2 + a_{\alpha 3} v_3 + \cdots + a_{\alpha n} v_n\]
wird. Da dann \(f\) der grösste gemeinsame Divisor der \(2m\) Zahlen \(a_{\alpha 1}\), \(b_\alpha\) ist, so kann man \(y_1\), \(v\) so wählen, dass auch die \(m\) Zahlen \(a_{\alpha 1} y_1 + b_\alpha v\), oder wenn man \(v v_\delta = y_\delta\) setzt, die \(m\) Zahlen
\[A_\alpha = a_{\alpha 1} y_1 + a_{\alpha 2} y_2 + \cdots + a_{\alpha n} y_n\]
keinen grösseren Divisor als \(f\) gemeinsam haben.

Alsdann kann man die \(m\) Zahlen \(x_\alpha\) so bestimmen, dass
\[f = \sum A_\alpha x_\alpha = \sum a_{\alpha\beta} x_\alpha y_\beta\]
wird.

Ist \(f\) der grösste gemeinsame Divisor der Zahlen \(a_{\alpha\beta\gamma}\), so kann man die Zahlen \(z_\gamma\) so wählen, dass \(f\) auch der grösste gemeinsame Divisor der Zahlen \(\sum\limits_{\gamma} a_{\alpha\beta\gamma} z_\gamma = A_{\alpha\beta}\) wird. Alsdann kann man aber die Zahlen \(x_\alpha\), \(y_\beta\) so bestimmen, dass
\[f = \sum A_{\alpha\beta} x_\alpha y_\beta = \sum a_{\alpha\beta\gamma} x_\alpha y_\beta z_\gamma\]
wird. Durch wiederholte Anwendung dieses Schlusses ergiebt sich der Satz:

II. \emph{Eine Function, welche in Bezug auf mehrere Reihen von Variabeln homogen und linear ist, kann jeden beliebigen Werth annehmen, welcher durch den grössten gemeinsamen Divisor ihrer Coefficienten theilbar ist.}

\Head{\SecMark{F16-s5}{§ 5. Die Reduction einer bilinearen Form auf die Normalform}§. 5. Die Reduction einer bilinearen Form auf die Normalform.}
Den Variabeln \(x_1, \ldots x_m\); \(y_1, \ldots y_n\) der bilinearen Form
\[A = \sum a_{\alpha\beta} x_\alpha y_\beta,\]
deren Coefficienten den grössten gemeinsamen Divisor \(f_1\) haben, kann man solche Werthe \(x_\alpha = p_{1\alpha}\), \(y_\beta = q_{\beta 1}\) ertheilen, dass \(A = f_1\), also
\[\sum \frac{a_{\alpha\beta}}{f_1} p_{1\alpha} q_{\beta 1} = 1\]
wird. Daher sind die \(m\) Zahlen \(p_{1\alpha}\) ohne gemeinsamen Theiler und ebenso die \(n\) Zahlen \(q_{1\beta}\)\Sic{f147}, und folglich kann man eine Determinante \(m\)ten Grades \(|p_{\alpha\beta}| = 1\) und eine Determinante \(n\)ten Grades \(|q_{\alpha\beta}| = 1\) bilden.

\NFolio{F16}{158}Ist dann
\[P = \sum p_{\alpha\beta} x_\alpha y_\beta, \quad Q = \sum q_{\alpha\beta} x_\alpha y_\beta\]
und
\[\sum a_{\alpha\beta} \frac{\partial P}{\partial y_\alpha} \frac{\partial Q}{\partial x_\beta} = f_1 \sum g_{\alpha\beta} x_\alpha y_\beta = f_1 G,\]
so ist \(g_{11} = 1\), und mithin
\[G = \frac{\partial G}{\partial y_1} \frac{\partial G}{\partial x_1} + A_1,\]
wo die Form
\[A_1 = \sum (g_{\alpha\beta} - g_{\alpha 1} g_{1\beta}) x_\alpha y_\beta\]
die Variabeln \(x_1\), \(y_1\) nicht enthält. Ersetzt man
\[\frac{\partial G}{\partial y_1} = x_1 + g_{21} x_2 + \cdots + g_{m1} x_m\]
durch \(x_1\) und lässt \(x_2, \ldots x_m\) ungeändert (was eine unimodulare Substitution ist), ersetzt man desgleichen \(\frac{\partial G}{\partial x_1}\) durch \(y_1\), so erhält man die der Form \(A\) äquivalente Form
\[f_1 x_1 y_1 + f_1 A_1.\]

Wenn die Form \(A_1\) nicht identisch verschwindet, und der grösste gemeinsame Divisor ihrer Coefficienten gleich \(f_2\) ist, so kann sie auf die nämliche Weise in
\[f_2 x_2 y_2 + f_2 A_2\]
transformirt werden, wo \(A_2\) die Variabeln \(x_1\), \(y_1\), \(x_2\), \(y_2\) nicht enthält. Setzt man dies Verfahren so lange fort, bis man zu einer identisch verschwindenden Form \(A_l\) gelangt, so hat man \(A\) durch unimodulare Substitutionen in
\[F = f_1 x_1 y_1 + f_1 f_2 x_2 y_2 + f_1 f_2 f_3 x_3 y_3 + \cdots + f_1 f_2 \cdots f_l x_l y_l \tag{1.}\]
transformirt, oder wenn man
\[e_\lambda = f_1 f_2 \cdots f_\lambda \tag{2.}\]
setzt, in
\[F = e_1 x_1 y_1 + e_2 x_2 y_2 + e_3 x_3 y_3 + \cdots + e_l x_l y_l. \tag{3.}\]
Diese Form, in welcher \(e_\lambda\) von Null verschieden, positiv und durch \(e_{\lambda-1}\) theilbar ist, heisst die \emph{Reducirte} der Form \(A\). (Für den Fall \(l = m\) vgl. \emph{Sm.} p. 314.) Der Rang von \(F\) ist gleich \(l\), und weil \(e_\lambda\) durch \(e_{\lambda-1}\) theilbar ist, so ist der grösste gemeinsame Divisor aller Determinanten \(\lambda\)ten Grades von \(F\) gleich
\[d_\lambda = e_1 e_2 \cdots e_\lambda = f_1^\lambda f_2^{\lambda-1} \cdots f_\lambda. \tag{4.}\]

\NFolio{F16}{159}Folglich ist
\[e_\lambda = \frac{d_\lambda}{d_{\lambda-1}} \tag{5.}\]
der \(\lambda\)te Elementartheiler der Form
\[F = d_1 x_1 y_1 + \frac{d_2}{d_1} x_2 y_2 + \frac{d_3}{d_2} x_3 y_3 + \cdots + \frac{d_l}{d_{l-1}} x_l y_l. \tag{6.}\]

Da nun \(A\) der Form \(F\) äquivalent ist, so muss nach \Go{de-F16-s1}{§. 1} auch der Rang von \(A\) gleich \(l\) und der \(\lambda\)te Elementartheiler von \(A\) gleich \(e_\lambda\) sein. Aus der Gleichung
\[f_\lambda = \frac{e_\lambda}{e_{\lambda-1}} \tag{7.}\]
ergiebt sich daher der Satz:

I. \emph{Ist in einem System von ganzen Zahlen, die nach Zeilen und Colonnen geordnet sind, \(d_\lambda\) der grösste gemeinsame Divisor aller Determinanten \(\lambda\)ten Grades, so sind nicht nur die Quotienten \(\frac{d_\lambda}{d_{\lambda-1}} = e_\lambda\), sondern auch die Quotienten \(\frac{e_\lambda}{e_{\lambda-1}} = f_\lambda\) ganze Zahlen.}

Ist also \(d_1 = d_2 = \cdots = d_\varkappa = 1\), mithin \(e_1 = e_2 = \cdots = e_\varkappa = 1\) und \(f_1 = f_2 = \cdots = f_\varkappa = 1\) und ist \(d_{\varkappa+1} = e_{\varkappa+1} = f_{\varkappa+1}\) von 1 verschieden, so ist
\[\begin{aligned} & d_l > d_{l-1} > \cdots > d_{\varkappa+1} > d_\varkappa = d_{\varkappa-1} = \cdots = d_1 = 1, \\ & e_l \geq e_{l-1} \geq \cdots \geq e_{\varkappa+1} > e_\varkappa = e_{\varkappa-1} = \cdots = e_1 = 1. \end{aligned}\]

Zwei äquivalente Formen haben denselben Rang und dieselben Elementartheiler. Der Rang \(l\) ist durch die Elementartheiler in so fern mitbestimmt, als \(e_{l+1} = 0\) und \(e_l\) von Null verschieden ist. Da nun die Coefficienten von \(F\) die Elementartheiler von \(F\) sind, so können zwei Reducirte, falls sie nicht identisch sind, nicht äquivalent sein. Zwei Formen ferner, welche dieselben Elementartheiler besitzen, können durch unimodulare Substitutionen in die nämliche Reducirte, und folglich auch in einander transformirt werden. Mithin ist die Uebereinstimmung der Elementartheiler die nothwendige und hinreichende Bedingung für die Aequivalenz zweier Formen, oder die Zahlen \(e_1\), \(e_2, \ldots e_l\) bilden ein vollständiges System von Invarianten der Form \(A\).

\NFolio{F16}{160}Wenn z. B. zwei Formen denselben Rang \(l\) haben, und der grösste gemeinsame Divisor der Determinanten \(l\)ten Grades für beide das nämliche Product verschiedener Primzahlen ist, so sind sie äquivalent.

Nennt man die Form \(A' = \sum a_{\alpha\beta} y_\alpha x_\beta\) der Variabeln \(x_1, \ldots x_n\); \(y_1, \ldots y_m\) die \emph{conjugirte} Form von \(A\), so besitzen \(A\) und \(A'\) die nämlichen Elementartheiler. Folglich ist jede Form ihrer conjugirten äquivalent.

Wenn zwei Formen sich gegenseitig enthalten, so haben sie nach \Go{de-F16-s1}{§. 1} dieselben Elementartheiler, und können mithin durch unimodulare Substitutionen in einander transformirt werden.

Ist der Rang \(l\) der Form \(A\) kleiner als \(m\) oder \(n\), so ist \(A\) einer Form von \(l\) Variabelnpaaren, deren Determinante von Null verschieden ist, äquivalent (vgl. \Go{de-F16-s3}{§. 3}, Anm. 2). Ist aber \(l = m = n\), enthält also die Form \(A\) von jeder Reihe \(n\) Variabeln, und ist ihre Determinante \(\pm d\) von Null verschieden, so lässt sich \(A\) auf die Form
\[F = f_1 x_1 y_1 + f_1 f_2 x_2 y_2 + \cdots + f_1 f_2 \cdots f_n x_n y_n\]
reduciren, und es ist
\[d = f_1^n f_2^{n-1} \cdots f_n.\]

Die Zahl, welche angiebt, auf wie viele Arten \(d\) in dieser Weise dargestellt werden kann, ist daher die Anzahl \(h(d)\) der Klassen nicht äquivalenter Formen, in welche die bilinearen Formen der nicht verschwindenden Determinante \(n\)ten Grades \(\pm d\) zerfallen. Zerlegt man \(d\) in zwei theilerfremde Factoren \(d' d''\), so ist, wie leicht zu sehen, \(h(d) = h(d') \cdot h(d'')\). Ist \(a\) eine Primzahl und \(d = a^\alpha\), so kann \(d\) auf so viele Arten in der obigen Weise dargestellt werden, wie der Exponent auf die Form
\[\alpha = n\alpha_1 + (n-1)\alpha_2 + \cdots + \alpha_n\]
gebracht werden kann. Diese Anzahl ist der Coefficient von \(x^\alpha\) in der Reihenentwicklung
\[\frac{1}{(1-x)(1-x^2) \cdots (1-x^n)} = h_0 + h_1 x + h_2 x^2 + \cdots.\]

Sind folglich \(a\), \(b\), \(c, \ldots\) verschiedene Primzahlen, so zerfallen die Formen der Determinante \(\pm d = a^\alpha b^\beta c^\gamma \ldots\) in \(h_\alpha h_\beta h_\gamma \ldots\) Klassen (vgl. \emph{Cayley}, d. J. Bd. 50, S. 315). Diese Zahl ist von den Primzahlen, welche in \(d\) aufgehen, unabhängig und nur durch die Grade bestimmt, in welchen diese Primzahlen in \(d\) enthalten sind.

\NFolio{F16}{161}Ist die Determinante der Form \(A\) von \(n\) Variabelnpaaren nicht gleich Null, so heisst
\[A^{-1} = \begin{vmatrix} a_{\alpha\beta} & y_\alpha \\ x_\beta & 0 \end{vmatrix} : |a_{\alpha\beta}|\text{\Sic{f148}}\]
die \emph{reciproke} Form von \(A\) (\emph{Fr.} S. 7). Sind \(P\) und \(Q\) die Substitutionen, welche \(A\) in die reducirte Form
\[F = e_1 x_1 y_1 + e_2 x_2 y_2 + \cdots + e_n x_n y_n\]
transformiren, so folgt aus der Gleichung
\[P A Q = F\]
durch Uebergang zu den reciproken Formen und Multiplication mit der Constanten \(k\) (\emph{Fr.} \Go{de-F12-s2}{§. 2}, II)
\[Q^{-1} (k A^{-1}) P^{-1} = k F^{-1} = \frac{k}{e_1} x_1 y_1 + \frac{k}{e_2} x_2 y_2 + \cdots + \frac{k}{e_n} x_n y_n.\]
Ist \(k\) durch \(e_n\) theilbar\Fn{Nennt man einen Bruch \(a\) durch einen andern \(b\) theilbar, wenn der Quotient \(\frac{a}{b}\) eine ganze Zahl ist, so kann man den Begriff des grössten gemeinsamen Divisors (Masses) auch auf Brüche ausdehnen. Der Nenner des grössten gemeinsamen Divisors mehrerer Brüche ist der Generalnenner derselben. Demnach ist \(e_n e_{n-1} \ldots e_{\lambda+1} = \frac{d_n}{d_\lambda}\) der Generalnenner aller Determinanten \((n-\lambda)\)ten Grades von \(A^{-1}\).}, so sind die Coefficienten der Formen \(k A^{-1}\) und \(k F^{-1}\) ganze Zahlen. Ebenso sind die Coefficienten der unimodularen Substitutionen \(Q^{-1}\) und \(P^{-1}\) ganze Zahlen. Da ferner \(\frac{k}{e_\lambda}\) durch \(\frac{k}{e_{\lambda+1}}\) theilbar ist, so ist \(k F^{-1}\) die Reducirte von \(k A^{-1}\).

II. \emph{Ist \(e_\lambda\) der \(\lambda\)te Elementartheiler einer Form von \(n\) Variabelnpaaren mit nicht verschwindender Determinante und \(k\) durch \(e_n\) theilbar, so ist \(\frac{k}{e_{n-\lambda+1}}\) der \(\lambda\)te Elementartheiler der mit \(k\) multiplicirten reciproken Form.}

\Head{\SecMark{F16-s6}{§ 6. Einfache Elementartheiler und Systeme zusammengesetzter Elementartheiler}§. 6. Einfache Elementartheiler und Systeme zusammengesetzter Elementartheiler.}
Aus dem Satze I, \Go{de-F16-s5}{§. 5} ergiebt sich die Folgerung (vgl. \emph{Cayley}, d. J. Bd. 50, S. 314):

I. \emph{Ist eine Primzahl in dem grössten gemeinsamen Divisor aller Determinanten \(\lambda\)ten Grades eines Elementensystems im Grade \(\delta_\lambda\) enthalten, so sind} \NFolio{F16}{162}\emph{nicht nur die ersten, sondern auch die zweiten Differenzen der Zahlen \(\delta_\lambda\) nicht negativ.}

Ist also \(\varepsilon_\lambda = \delta_\lambda - \delta_{\lambda-1}\) und ist \(\delta_\varkappa = 0\), \(\delta_{\varkappa+1}\) nicht Null, so ist
\[\begin{gathered} \delta_l > \delta_{l-1} > \cdots > \delta_{\varkappa+1} > \delta_\varkappa = \delta_{\varkappa-1} = \cdots = \delta_1 = 0, \\ \varepsilon_l \geq \varepsilon_{l-1} \geq \cdots \geq \varepsilon_{\varkappa+1} > \varepsilon_\varkappa = \varepsilon_{\varkappa-1} = \cdots = \varepsilon_1 = 0. \end{gathered}\]
Jede Primzahl, welche in \(d_\lambda\) aufgeht, muss daher auch in \(e_\lambda\) enthalten sein, nur möglicherweise in einer niedrigeren Potenz. Ist, in Primfactoren zerlegt,
\[e_\lambda = a^{\alpha_\lambda} b^{\beta_\lambda} c^{\gamma_\lambda} \cdots,\]
so heissen \(a^{\alpha_\lambda}\), \(b^{\beta_\lambda}\), \(\ldots\) \((\lambda = 1,\penalty300  2,\penalty300  \ldots l)\) die \emph{einfachen Elementartheiler}\Fn{Herr \emph{Kronecker} (Monatsber. d. Berl. Ak. 1874, März) braucht diesen Namen in einem ganz andern Sinne, nämlich für einen Elementartheiler \(a^\alpha\), dessen Exponent \(\alpha = 1\) ist. Dafür kann man aber eben so bequem „Elementartheiler ersten Grades“ sagen, also einen besonderen Namen leicht entbehren.} des Systems \(A\), und es wird \(a\) die Grundzahl, \(\alpha\) der Grad des einfachen Elementartheilers \(a^\alpha\) genannt. Wenn die einfachen Elementartheiler \(a^\alpha\), \(a^{\alpha'}\), \(\ldots\) \(b^\beta\), \(\ldots\) in irgend einer Reihenfolge sämmtlich bekannt sind, so kann man aus ihnen zufolge der Ungleichheit \(\alpha_\lambda \geq \alpha_{\lambda-1}\) leicht die Elementartheiler \(e_\lambda\) zusammensetzen. Die höchsten Potenzen von \(a\), \(b\), \(\ldots\) sind die Factoren von \(e_l\), die nächsthöchsten die von \(e_{l-1}\), u. s. w. Diese Bemerkung will ich benutzen, um die Elementartheiler der Form
\[H = h_1 x_1 y_1 + h_2 x_2 y_2 + \cdots + h_l x_l y_l\]
vom Range \(l\) zu bestimmen, deren Coefficienten \(h_\lambda\) sämmtlich von Null verschieden sind. Eine in \(h_1 h_2 \ldots h_l = d_l\) aufgehende Primzahl \(a\) sei in \(h_\lambda\) in der Potenz \(\varrho_\lambda\) enthalten, die grösste der Zahlen \(\varrho_\lambda\) sei \(\alpha_l\), die nächstgrösste \(\alpha_{l-1}\) u. s. w. Dann enthält \(d_l\) die Primzahl \(a\) in der Potenz \(\alpha_1 + \alpha_2 + \cdots + \alpha_l\). Die Determinanten \((l-1)\)ten Grades von \(H\), welche nicht verschwinden, \(h_2 h_3, \cdots h_l\), \(h_1 h_3 \cdots h_l\), \(\cdots\) \(h_1 h_2 \cdots h_{l-1}\) enthalten die Primzahl \(a\) alle in der Potenz \(\alpha_1 + \alpha_2 + \cdots + \alpha_{l-1}\) und eine enthält sie in keiner höheren. Daher enthält sie der grösste gemeinsame Divisor \(d_{l-1}\) der Determinanten \((l-1)\)ten Grades von \(H\) in der nämlichen Potenz. Folglich ist \(\frac{d_l}{d_{l-1}} = e_l\) durch die \(\alpha_l\)te Potenz von \(a\) theilbar, ebenso \NFolio{F16}{163}\(\frac{d_{l-1}}{d_{l-2}} = e_{l-1}\) durch die \(\alpha_{l-1}\)te u. s. w. Mithin sind die Zahlen \(a^{\alpha_\lambda}\) \((\lambda = l,\penalty300  l-1,\penalty300  \ldots 1)\) oder in anderer Reihenfolge die Zahlen \(a^{\varrho_\lambda}\) die einfachen Elementartheiler von \(H\) mit der Grundzahl \(a\). Man findet also die einfachen Elementartheiler von \(H\), indem man jeden Coefficienten \(h_\lambda\) in Factoren zerlegt, die Potenzen verschiedener Primzahlen sind. Dann ist \(e_l\) das Product der höchsten Potenzen, in denen die verschiedenen Primzahlen in den Zahlen \(h_\lambda\) enthalten sind, \(e_{l-1}\) das Product der nächsthöchsten u. s. w., \(e_1\) das Product der niedrigsten Potenzen. Daher ist \(e_l\) das kleinste gemeinschaftliche Vielfache und \(e_1\) der grösste gemeinsame Divisor der Coefficienten \(h_\lambda\), und man erkennt so, dass der Begriff der Elementartheiler die Verallgemeinerung der Begriffe des kleinsten gemeinschaftlichen Vielfachen und des grössten gemeinsamen Divisors zweier Zahlen auf Systeme von mehr als zwei Zahlen bildet. Nennt man nun \(l\) Zahlen \(h_\lambda\) ein \emph{System zusammengesetzter Elementartheiler} der Form \(A\) vom Range \(l\), wenn die Potenzen verschiedener Primzahlen, deren Producte sie sind, die sämmtlichen einfachen Elementartheiler von \(A\) sind, so erhält man die Sätze:

II. \emph{Wird eine Form \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) irgendwie durch unimodulare Substitutionen in \(H = \sum h_\lambda x_\lambda y_\lambda\) transformirt, so ist die Anzahl der Variabelnpaare von \(H\) gleich dem Range von \(A\), und die Coefficienten von \(H\) bilden ein System zusammengesetzter Elementartheiler von \(A\).}

III. \emph{Bilden die Zahlen \(h_\lambda\) irgend ein System zusammengesetzter Elementartheiler einer Form, so ist ihr die Form \(\sum h_\lambda x_\lambda y_\lambda\) äquivalent.}

Eine Form heisst \emph{zerlegbar}, wenn sie die Summe von zwei oder mehreren Formen ist, die keine Variable gemeinsam haben. Hängt z. B. \(A'\) nur von den Variabeln \(x_1, \ldots x_r\); \(y_1, \ldots y_s\) und \(A''\) nur von den Variabeln \(x_{r+1}, \ldots x_m\); \(y_{s+1}, \ldots y_n\) ab, so ist \(A = A' + A''\) in die beiden Theile \(A'\) und \(A''\) zerlegbar. Jede von Null verschiedene Determinante \(\lambda\)ten Grades von \(A\) ist das Product einer Determinante \(\varkappa\)ten Grades von \(A'\) und einer \((\lambda-\varkappa)\)ten Grades von \(A''\). Der Rang einer zerlegbaren Form ist gleich der Summe der Rangzahlen der einzelnen Theile. Sind \(d_\lambda\), \(d'_\lambda\), \(d''_\lambda\) die grössten gemeinsamen Divisoren der Determinanten \(\lambda\)ten Grades in den Formen \(A\), \(A'\), \(A''\), so ist \(d_\lambda\) der grösste gemeinsame Divisor der Zahlen \(d'_\lambda\), \(d'_{\lambda-1} d''_1\), \(d'_{\lambda-2} d''_2\), \(\cdots\) \(d'_1 d''_{\lambda-1}\), \(d''_\lambda\).

\NFolio{F16}{164}Nach \Go{de-F16-s3}{§. 3} kann man, wenn \(k\) den Rang von \(A'\) und \(l-k\) den von \(A''\) bezeichnet, \(A'\) durch unimodulare Substitutionen in
\[H' = h_1 x_1 y_1 + h_2 x_2 y_2 + \cdots + h_k x_k y_k\]
und \(A''\) in
\[H'' = h_{k+1} x_{k+1} y_{k+1} + \cdots + h_l x_l y_l\]
transformiren, also \(A = A' + A''\) in
\[H = H' + H'' = h_1 x_1 y_1 + h_2 x_2 y_2 + \cdots + h_l x_l y_l.\]
Da äquivalente Formen die nämlichen einfachen Elementartheiler besitzen, so ergiebt sich daraus nach Satz II:

IV. \emph{Die einfachen Elementartheiler einer zerlegbaren Form sind diejenigen ihrer einzelnen Theile zusammengenommen.}

Sind z. B. \(q_\beta\) \(n\) beliebige Zahlen ohne gemeinsamen Theiler, für welche die \(m\) Ausdrücke \(\sum\limits_{\beta} a_{\alpha\beta} q_\beta = h P_\alpha\) nicht sämmtlich verschwinden, ist \(h\) ihr grösster gemeinsamer Divisor und \(\sum P_\alpha p_\alpha = 1\), so ist der grösste gemeinsame Divisor \(h'\) der \(n\) Zahlen \(\sum\limits_{\alpha} a_{\alpha\beta} p_\alpha = h' Q_\beta\) entweder gleich \(h\) oder ein Divisor von \(h\) (\Go{de-F16-s3}{§. 3}). Ist \(h' = h\), so ist \(A\) einer zerlegbaren Form \(C = h x_1 y_1 + G\) äquivalent, wo \(G\) die Variabeln \(x_1\), \(y_1\) nicht enthält. Die einfachen Elementartheiler von \(C\) sind daher die von \(G\) und die Potenzen verschiedener Primzahlen, welche in \(h\) aufgehen. Daraus folgt:

V. \emph{Ist \(h = \sum\limits_{\alpha,\beta} a_{\alpha\beta} p_\alpha q_\beta\) ein gemeinsamer Divisor der Zahlen \(\sum\limits_{\beta} a_{\alpha\beta} q_\beta\) und \(\sum\limits_{\alpha} a_{\alpha\beta} p_\alpha\), so sind die Potenzen verschiedener Primzahlen, deren Product \(h\) ist, einfache Elementartheiler des Systems \(a_{\alpha\beta}\).}

Genügt also \(h\) dieser Bedingung nicht, so muss nothwendig \(h' < h\) sein.

Sei, um für den Satz II. ein Beispiel zu geben, \(\varphi(m)\) eine aus der Zahl \(m\) nach irgend einer Regel berechnete ganze Zahl, und, wenn \(d\) alle Divisoren von \(m\) durchläuft,
\[\sum \varphi(d) = f(m).\]
Seien \(a_\lambda\) \((\lambda = 1,\penalty300  2,\penalty300  \ldots n)\) \(n\) verschiedene ganze Zahlen, unter denen alle Divisoren von \(m\) sind, falls \(m\) unter ihnen ist. Ist \(p_{\alpha\beta} = 1\), wenn \(a_\alpha\) in \(a_\beta\) aufgeht, sonst aber \(0\), so ist \(p_{\alpha\alpha} = 1\), und falls \(a_1 < a_2 < \cdots < a_n\) ist, \(p_{\alpha\beta} = 0\) für \(\alpha > \beta\). Daher ist die Determinante \(n\)ten Grades \(|p_{\alpha\beta}| = 1\), auch dann, wenn die Zahlen \(a_\lambda\) nicht der Grösse nach geordnet sind. Geht nun die quadratische Form \(\sum \varphi(a_\lambda) y_\lambda^2\) durch die unimodulare Substitution \NFolio{F16}{165}\(y_\lambda = \sum\limits_{\gamma} p_{\lambda\gamma} x_\gamma\) in \(\sum b_{\alpha\beta} x_\alpha x_\beta\) über, so ist \(b_{\alpha\beta} = \sum\limits_{\lambda} \varphi(a_\lambda) p_{\lambda\alpha} p_{\lambda\beta}\). Das Product \(p_{\lambda\alpha} p_{\lambda\beta}\) ist nur dann von Null verschieden und gleich \(1\), wenn \(a_\lambda\) sowohl in \(a_\alpha\) als auch in \(a_\beta\), also auch in den grössten gemeinsamen Divisor \(a_{\alpha\beta}\) der Zahlen \(a_\alpha\) und \(a_\beta\) aufgeht. Daher ist \(b_{\alpha\beta} = \sum \varphi(d)\), wo \(d\) alle Divisoren von \(a_{\alpha\beta}\) durchläuft, oder \(b_{\alpha\beta} = f(a_{\alpha\beta})\). Die quadratische Form \(\sum f(a_{\alpha\beta}) x_\alpha x_\beta\) ist also der Form \(\sum \varphi(a_\lambda) y_\lambda^2\) äquivalent (\emph{Smith, Proceedings of the London mathematical society, vol. VII, p.} 208). Ist \(a_\lambda = \lambda\) und \(\varphi(m)\) die Anzahl der Zahlen eines vollständigen Restsystems \(\pmod{m}\), die relativ prim zu \(m\) sind, so ist \(f(m) = m\). Ist also \(a_{\alpha\beta}\) der grösste gemeinsame Divisor von \(\alpha\) und \(\beta\), so sind \(\varphi(1)\), \(\varphi(2)\), \(\ldots\) \(\varphi(n)\) \(n\) zusammengesetzte Elementartheiler des Systems \(a_{\alpha\beta}\) und die quadratische Form \(\sum a_{\alpha\beta} x_\alpha x_\beta\) ist der Form \(\sum \varphi(\lambda) y_\lambda^2\) äquivalent\Fn{Ist \(a_{\alpha\beta\gamma\ldots\varkappa}\) der grösste gemeinsame Divisor der \(k\) \((\leq n)\) Zahlen \(a_\alpha\), \(a_\beta\), \(a_\gamma\), \(\ldots\) \(a_\varkappa\), so ist ebenso die Form \(k\)ten Grades \(\sum f(a_{\alpha\beta\gamma\ldots\varkappa}) x_\alpha x_\beta x_\gamma \ldots x_\varkappa\) der Form \(\sum \varphi(a_\lambda) y_\lambda^k\) äquivalent. Wenn man daher in einer algebraischen Invariante der ersteren Form diejenigen Coefficienten \(f(a_{\alpha\beta\gamma\ldots\varkappa})\), deren Indices nicht alle einander gleich sind, durch Null, und diejenigen, deren Indices alle gleich \(\lambda\) sind, durch \(\varphi(a_\lambda)\) ersetzt, so bleibt sie ungeändert.}.

\Head{\SecMark{F16-s7}{§ 7. Alternirende bilineare Formen}§. 7. Alternirende bilineare Formen.}
Ist \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) eine bilineare Form der Variabeln \(x_1, \ldots x_m\); \(y_1, \ldots y_n\), so stellt die Determinante
\[\begin{vmatrix} A & \frac{\partial A}{\partial y_1} & \cdots & \frac{\partial A}{\partial y_k} \\ \frac{\partial A}{\partial x_1} & a_{11} & \cdots & a_{1k} \\ \dots & \dots & \dots & \dots \\ \frac{\partial A}{\partial x_k} & a_{k1} & \cdots & a_{kk} \end{vmatrix}\]
eine von \(x_1\), \(y_1\), \(\ldots\) \(x_k\), \(y_k\) unabhängige bilineare Form dar. Diese Bemerkung will ich benutzen, um für den Fall, dass \(A\) eine alternirende Form, also \(a_{\alpha\beta} = -a_{\beta\alpha}\), \(a_{\alpha\alpha} = 0\), \(m = n\) ist, die Normalform \(F\) (\Go{de-F16-s5}{§. 5}) durch eine andere zu ersetzen.

\NFolio{F16}{166}Sei \(f_1\) der grösste gemeinsame Divisor der Coefficienten von \(A\), und seien \(x_\alpha = p_{1\alpha}\), \(y_\beta = p_{2\beta}\) Werthe, für welche
\[\sum a_{\alpha\beta}\, p_{1\alpha}\, p_{2\beta} = f_1\]
wird. Schreibt man diese Gleichung in der Gestalt
\[\sum \frac{a_{\alpha\beta}}{f_1}\, (p_{1\alpha}\, p_{2\beta} - p_{1\beta}\, p_{2\alpha}) = 1, \qquad (\alpha > \beta)\]
so sieht man, dass die Determinanten \(p_{1\alpha}\, p_{2\beta} - p_{1\beta}\, p_{2\alpha}\) nicht sämmtlich einen Divisor gemeinsam haben. Daher kann man (vgl. \Go{de-F16-s8}{§. 8}, VI.) \(n\,(n-2)\) Zahlen \(p_{3\alpha}, \ldots p_{n\alpha}\) so bestimmen, dass die Determinante \(n\)ten Grades \(|p_{\alpha\beta}| = 1\) wird. Dann ist
\[\sum a_{\alpha\beta}\, (p_{1\alpha}\, x_1 + \cdots + p_{n\alpha}\, x_n)\, (p_{1\beta}\, y_1 + \cdots + p_{n\beta}\, y_n) = f_1 \sum h_{\gamma\delta}\, x_\gamma\, y_\delta = f_1\, H\]
eine der Form \(A\) äquivalente Form, die alternirend ist, weil sie durch cogrediente Substitutionen aus \(A\) hervorgeht, und in der \(h_{12} = -h_{21} = 1\) ist.

Setzt man nun
\[A_1 = \begin{vmatrix} H & \frac{\partial H}{\partial y_1} & \frac{\partial H}{\partial y_2} \\ \frac{\partial H}{\partial x_1} & h_{11} & h_{12} \\ \frac{\partial H}{\partial x_2} & h_{21} & h_{22} \end{vmatrix} = \begin{vmatrix} H & \frac{\partial H}{\partial y_1} & \frac{\partial H}{\partial y_2} \\ \frac{\partial H}{\partial x_1} & 0 & 1 \\ \frac{\partial H}{\partial x_2} & -1 & 0 \end{vmatrix},\]
so ist
\[H = \frac{\partial H}{\partial y_2}\, \frac{\partial H}{\partial x_1} - \frac{\partial H}{\partial y_1}\, \frac{\partial H}{\partial x_2} + A_1,\]
und \(A_1\) nach dem oben erwähnten Satze von \(x_1,\penalty300  y_1,\penalty300  x_2,\penalty300  y_2\) unabhängig. Ersetzt man in der Form \(H\)
\[\begin{array}{rlll} \frac{\partial H}{\partial y_2} = & x_1 & & + h_{32}\, x_3 + \cdots + h_{n2}\, x_n \text{ durch } x_1, \\ -\frac{\partial H}{\partial y_1} = & & x_2 & + h_{13}\, x_3 + \cdots + h_{1n}\, x_n \text{ durch } x_2, \\ -\frac{\partial H}{\partial x_2} = & y_1 & & + h_{32}\, y_3 + \cdots + h_{n2}\, y_n \text{ durch } y_1, \\ \frac{\partial H}{\partial x_1} = & & y_2 & + h_{13}\, y_3 + \cdots + h_{1n}\, y_n \text{ durch } y_2, \end{array}\]
und lässt \(x_3,\penalty300  y_3,\penalty300  \ldots x_n,\penalty300  y_n\) ungeändert (was cogrediente unimodulare Substitutionen sind), so geht \(H\) in \(x_1\, y_2 - x_2\, y_1 + A_1\) über. Folglich lässt sich \(A\) durch cogrediente Substitutionen in
\[f_1\, (x_1\, y_2 - x_2\, y_1) + f_1\, A_1\] \NFolio{F16}{167}transformiren\Fn{Man kann die beiden obigen Transformationen in eine zusammenziehen, indem man nach \Go{de-F16-s2}{§. 2} die Zahlen \(p_{3\alpha}, \ldots p_{n\alpha}\) so bestimmt, dass \(\sum\limits_{\beta} \frac{a_{\alpha\beta}}{f_1}\, p_{2\beta}\) der Coefficient von \(p_{1\alpha}\) und \(\sum\limits_{\alpha} \frac{a_{\alpha\beta}}{f_1}\, p_{1\alpha}\) der Coefficient von \(p_{2\beta}\) in der Determinante \(n\)ten Grades \(|p_{\alpha\beta}| = 1\) wird.}, wo die Form \(A_1\) alternirend ist und die Variabeln \(x_1,\penalty300  y_1,\penalty300  x_2,\penalty300  y_2\) nicht enthält. Ist dieselbe nicht Null, und ist \(f_2\) der grösste gemeinsame Divisor ihrer Coefficienten, so kann sie auf die nämliche Weise in
\[f_2\, (x_3\, y_4 - x_4\, y_3) + f_2\, A_2\]
transformirt werden, wo \(A_2\) die Variabeln \(x_1,\penalty300  y_1,\penalty300  \ldots x_4,\penalty300  y_4\) nicht enthält. Setzt man dies Verfahren so lange fort, bis man zu einer verschwindenden Form gelangt, so hat man \(A\) durch cogrediente unimodulare Substitutionen in
\[\begin{aligned} G &= f_1\, (x_1\, y_2 - x_2\, y_1) + f_1 f_2\, (x_3 y_4 - x_4 y_3) + \cdots + f_1 f_2 \cdots f_l (x_{2l-1}\, y_{2l} - x_{2l}\, y_{2l-1}) \\ &= e_2\, (x_1\, y_2 - x_2\, y_1) + e_4\, (x_3\, y_4 - x_4\, y_3) + \cdots + e_{2l}\, (x_{2l-1}\, y_{2l} - x_{2l}\, y_{2l-1}) \end{aligned} \tag{1.}\]
transformirt. Der Rang von \(G\) ist \(2l\). Ist \(d_\lambda\) der grösste gemeinsame Divisor der Determinanten \(\lambda\)ten Grades von \(G\), so findet man entweder wie in \Go{de-F16-s5}{§. 5}, oder auch mit Hülfe des Satzes IV, \Go{de-F16-s6}{§. 6}
\[d_{2\lambda} = (e_2\, e_4 \cdots e_{2\lambda})^2 = (f_1^{\lambda}\, f_2^{\lambda-1} \cdots f_\lambda)^2 \tag{2.}\]
\[d_{2\lambda} = e_{2\lambda}\, d_{2\lambda-1}, \quad d_{2\lambda-1} = e_{2\lambda}\, d_{2\lambda-2}. \tag{3.}\]

Mithin ist\FA{q-F16-7-4}
\[d_{2\lambda}\, d_{2\lambda-2} = d_{2\lambda-1}^2, \tag{4.}\]
oder wenn man \(\frac{d_\lambda}{d_{\lambda-1}} = e_\lambda\) setzt,
\[e_{2\lambda} = e_{2\lambda-1}. \tag{5.}\]
Da die der Form \(G\) äquivalente Form \(A\) denselben Rang und dieselben Elementartheiler besitzt, so ergeben sich folglich die Sätze:

I. \emph{In einer schiefen Determinante ist der \(2\lambda\)te Elementartheiler dem \((2\lambda - 1)\)ten gleich, also der Rang stets eine gerade Zahl.}

II. \emph{In einer schiefen Determinante ist der grösste gemeinsame Divisor der Unterdeterminanten desselben paaren Grades ein Quadrat.}

\NFolio{F16}{168}III. \emph{Sind zwei alternirende Formen äquivalent, so können sie durch cogrediente Substitutionen in einander transformirt werden.}

Die Einfachheit des letzten Satzes scheint um so bemerkenswerther, je complicirter die Bedingungen sind, unter denen zwei symmetrische bilineare Formen durch cogrediente Substitutionen in einander transformirt werden können.

\Head{\SecMark{F16-s8}{§ 8. Lineare Gleichungen}§. 8. Lineare Gleichungen.}
Das in den \Go{de-F16-s5}{§§. 5} und \Go{de-F16-s6}{6} gewonnene Ergebniss lässt sich auch folgendermassen ausdrücken: Seien
\[A_\alpha = a_{\alpha1}\, x_1 + a_{\alpha2}\, x_2 + \cdots + a_{\alpha n}\, x_n \qquad (\alpha = 1, 2, \ldots m)\]
\(m\) Linearformen der Variabeln \(x_1,\penalty300  x_2,\penalty300  \ldots x_n\), und seien \(A'_\alpha\) \(m\) lineare Verbindungen derselben, durch welche sich auch umgekehrt die Formen \(A_\alpha\) (ganzzahlig) ausdrücken lassen
\[A_\alpha = b_{\alpha1}\, A'_1 + b_{\alpha2}\, A'_2 + \cdots + b_{\alpha m}\, A'_m.\]

Anstatt der gegebenen Variabeln mögen ferner durch eine unimodulare Substitution
\[x'_\beta = c_{\beta1}\, x_1 + c_{\beta2}\, x_2 + \cdots + c_{\beta n}\, x_n \qquad (\beta = 1, 2, \ldots n)\]
\(n\) neue Variabeln eingeführt werden. Ist nun \(l\) der Rang des Systems \(A\) der Coefficienten \(a_{\alpha\beta}\) und bilden die \(l\) Zahlen \(h_\lambda\) irgend ein System zusammengesetzter Elementartheiler von \(A\), so kann man jene beiden Umformungen so wählen, dass
\[A'_\lambda = h_\lambda\, x'_\lambda, \quad A'_{l+\mu} = 0 \qquad (\lambda = 1, 2, \ldots l)\]
wird. Man kann sie z. B. so einrichten, dass \(h_\lambda\) der \(\lambda\)te Elementartheiler von \(A\) wird, also \(h_\lambda\) durch \(h_{\lambda-1}\) theilbar. In dem Coefficientensystem der \(l\) Linearformen
\[x'_\lambda = c_{\lambda1}\, x_1 + c_{\lambda2}\, x_2 + \cdots + c_{\lambda n}\, x_n \qquad (\lambda = 1, 2, \ldots l)\]
haben die Determinanten \(l\)ten Grades keinen Divisor gemeinsam, weil die Determinante \(n\)ten Grades \(|c_{\alpha\beta}| = \pm 1\) eine homogene lineare Function jener Determinanten ist. Ebenso haben in den Gleichungen
\[A_\alpha = b_{\alpha1}\, A'_1 + b_{\alpha2}\, A'_2 + \cdots + b_{\alpha l}\, A'_l\]
die Determinanten \(l\)ten Grades der Coefficienten keinen Divisor gemeinsam. Es ergeben sich also die Sätze:

\NFolio{F16}{169}I. \emph{Ist \(l\) der Rang des Systems der \(m\) Linearformen}
\[A_\alpha = a_{\alpha1}\, x_1 + a_{\alpha2}\, x_2 + \cdots + a_{\alpha n}\, x_n,\]
\emph{und sind \(h_\lambda\) irgend \(l\) zusammengesetzte Elementartheiler derselben,}

1) \emph{so können die Formen durch unimodulare Substitutionen in}
\[A_\alpha = b_{\alpha1}\, h_1\, x'_1 + b_{\alpha2}\, h_2\, x'_2 + \cdots + b_{\alpha l}\, h_l\, x'_l\]
\emph{transformirt werden, wo die Determinanten \(l\)ten Grades des Coefficientensystems \(b_{\alpha\lambda}\) keinen Divisor gemeinsam haben;}

2) \emph{so giebt es \(l\) lineare Verbindungen dieser Formen}
\[A'_\lambda = h_\lambda\, (c_{\lambda1}\, x_1 + c_{\lambda2}\, x_2 + \cdots + c_{\lambda n}\, x_n),\]
\emph{in denen die Determinanten \(l\)ten Grades der Coefficienten \(c_{\lambda\beta}\) keinen Divisor gemeinsam haben, und aus denen sich auch umgekehrt die \(m\) Formen \(A_\alpha\) linear zusammensetzen lassen.}

Diese Sätze bilden die Grundlage für die Theorie der (ganzzahligen) linearen Gleichungen.

Sei zunächst \(m > n = l\). Angenommen, die Werthe der \(m\) Formen \(A_\alpha\) sind ganze Zahlen, während die Variabeln gebrochene Werthe haben \(x_\beta = \frac{a_\beta}{a}\), wo \(a,\penalty300  a_1,\penalty300  \ldots a_n\) keinen Theiler gemeinsam haben. Dann sind auch die Werthe der \(n\) Formen \(A'_\beta = h_\beta\, x'_\beta\) \((\beta = 1,\penalty300  2,\penalty300  \ldots n)\) ganze Zahlen, während \(x'_\beta = \frac{a'_\beta}{a}\) ist, wo \(a,\penalty300  a'_1,\penalty300  \ldots a'_n\) keinen Theiler gemeinsam haben. Da (\Go{de-F16-s6}{§. 6}) der \(n\)te Elementartheiler \(e_n\) von \(A\) das kleinste gemeinschaftliche Vielfache der \(n\) Zahlen \(h_\beta\) ist, so sind folglich auch die \(n\) Zahlen \(e_n\, \frac{a'_\beta}{a}\) ganz, und daher ist \(a\) ein Divisor von \(e_n\). Ist \(h_\lambda = e_\lambda\), so sind die Werthe der Formen \(A'_\beta\) ganze Zahlen, wenn man \(x'_n = \frac{1}{e_n}\) und sonst \(x'_\beta = 0\) setzt. Es giebt also wirklich Brüche mit dem Generalnenner \(e_n\), für welche die Formen \(A_\alpha\) ganzzahlige Werthe annehmen. Da, falls \(l < n\) ist, \(e_n = 0\) ist, so gilt allgemein der Satz:

II. \emph{Werden mehrere homogene lineare Functionen von \(n\) Variabeln ganzen Zahlen gleich, wenn man für die Variabeln Brüche setzt, so ist der \(n\)te Elementartheiler ihres Coefficientensystems durch den Generalnenner dieser Brüche theilbar.}

\NFolio{F16}{170}Sei zweitens \(n > m = l\), seien also
\[A_\alpha = a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n = 0 \qquad (\alpha = 1, 2, \ldots m)\]
\(m\) unabhängige lineare Gleichungen. Dieselben kann man durch \(m\) unabhängige lineare Verbindungen ersetzen, also auf die Form
\[h_\alpha (c_{\alpha 1} x_1 + c_{\alpha 2} x_2 + \cdots + c_{\alpha n} x_n) = 0\]
oder
\[C_\alpha = c_{\alpha 1} x_1 + c_{\alpha 2} x_2 + \cdots + c_{\alpha n} x_n = 0\]
bringen, wo die Determinanten \(m\)ten Grades der Coefficienten \(c_{\alpha\beta}\) keinen Divisor gemeinsam haben. Diese Gleichungen haben \(n - m\) unabhängige Lösungen
\[x_1 = b_{1\beta}, \quad x_2 = b_{2\beta}, \ldots \quad x_n = b_{n\beta}, \qquad (\beta = 1, 2, \ldots n - m)\]
die man als ganze Zahlen voraussetzen kann. Die allgemeinste rationale Lösung ist dann\FA{q-F16-8-1}
\[x_1 = \sum b_{1\beta} z_\beta, \quad x_2 = \sum b_{2\beta} z_\beta, \ldots x_n = \sum b_{n\beta} z_\beta, \tag{1.}\]
wo die Grössen \(z_\beta\) beliebige rationale Zahlen sind. Die \(n - m\) linearen Gleichungen
\[B_\beta = b_{1\beta} x_1 + b_{2\beta} x_2 + \cdots + b_{n\beta} x_n = 0\]
habe ich (d. J. Bd. 82, S. 236) den \(m\) Gleichungen \(A_\alpha = 0\) \emph{adjungirt} genannt. In zwei adjungirten Gleichungssystemen bilden die Coefficienten des einen ein vollständiges System unabhängiger Lösungen des andern. Ohne diese Beziehung zu ändern, kann man die Gleichungen \(B_\beta = 0\) durch \(n - m\) beliebige unabhängige lineare Verbindungen
\[D_\beta = d_{1\beta} x_1 + d_{2\beta} x_2 + \cdots + d_{n\beta} x_n = 0\]
ersetzen, z. B. durch solche, dass die Determinanten \((n - m)\)ten Grades der Coefficienten \(d_{\alpha\beta}\) keinen Divisor gemeinsam haben. Alle rationalen Lösungen der gegebenen Gleichungen werden dann auch durch die Formeln\FA{q-F16-8-2}
\[x_1 = \sum d_{1\beta} z_\beta, \quad x_2 = \sum d_{2\beta} z_\beta, \ldots x_n = \sum d_{n\beta} z_\beta \tag{2.}\]
dargestellt. Sind die Grössen \(z_\beta\) ganze Zahlen, so sind auch die Lösungen \Go{de-q-F16-8-1}{(1.)} oder \Go{de-q-F16-8-2}{(2.)} ganze Zahlen. Stellen die Formeln \Go{de-q-F16-8-1}{(1.)} auch ganzzahlige Lösungen dar, wenn man den Grössen \(z_\beta\) gebrochene Werthe ertheilt, so ist der Generalnenner dieser Brüche ein Divisor des \((n - m)\)ten Elementartheilers des Coefficientensystems \(b_{\alpha\beta}\). Da der \((n - m)\)te Elementartheiler \NFolio{F16}{171}des Coefficientensystems \(d_{\alpha\beta}\) gleich eins ist, so müssen die Formeln \Go{de-q-F16-8-2}{(2.)} sämmtliche ganzzahligen Lösungen für ganzzahlige Werthe der Grössen \(z_\beta\) darstellen. Mehrere ganzzahlige Lösungen bilden ein \emph{Fundamentalsystem,} wenn man jede ganzzahlige Lösung aus ihnen zusammensetzen kann, indem man sie mit ganzen Zahlen multiplicirt und addirt. Demnach ergiebt sich der Satz:

III. \emph{Damit mehrere Lösungen von \(m\) unabhängigen homogenen linearen Gleichungen zwischen \(n\) Unbekannten ein Fundamentalsystem bilden, ist nothwendig und hinreichend, dass die Determinanten \((n - m)\)ten Grades, die sich aus ihnen bilden lassen, keinen Divisor gemeinsam haben.}

Dabei kann die Anzahl der Lösungen gleich \(n - m\) oder auch grösser als \(n - m\) sein.

Endlich will ich ein Bild von der Gesammtheit der Werthe entwerfen, welche \(m\) lineare Formen für ganzzahlige Werthe der Variabeln annehmen können, also die Bedingungen suchen, unter denen die \(m\) nicht homogenen linearen Gleichungen\FA{q-F16-8-3}
\[a_{\alpha 0} + a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n = 0 \tag{3.}\]
durch ganzzahlige Werthe der Unbekannten befriedigt werden. Sei \(A\) das System der Coefficienten \(a_{\alpha 1}, \ldots a_{\alpha n}\) und \(C\) das der Coefficienten \(a_{\alpha 0},\penalty300  a_{\alpha 1},\penalty300  \ldots a_{\alpha n}\) \((\alpha = 1,\penalty300  2,\penalty300  \ldots m)\). Ich nehme irgend \(\mu\) der \(m\) Gleichungen \Go{de-q-F16-8-3}{(3.)} und bilde aus ihren Coefficienten alle Determinanten \(\mu\)ten Grades. Eine solche Determinante kann dann, wenn sie dem System \(C\) und nicht dem System \(A\) angehört, wenn sie also Elemente \(a_{\alpha 0}\) enthält, vermöge der Gleichungen \Go{de-q-F16-8-3}{(3.)} als eine lineare Verbindung von Determinanten von \(A\) dargestellt werden. In den betrachteten \(\mu\) Gleichungen ist also der grösste gemeinsame Divisor der Determinanten \(\mu\)ten Grades von \(C\) ebenso gross (d. h. nicht kleiner) wie derjenige der Determinanten \(\mu\)ten Grades von \(A\). Daher ist auch der grösste gemeinsame Divisor aller Determinanten \(\mu\)ten Grades von \(C\) gleich dem aller Determinanten \(\mu\)ten Grades von \(A\), und der Rang von \(C\) gleich dem Range \(l\) von \(A\). Diese Bedingungen sind aber nicht von einander unabhängig, sondern es gilt der Satz: (Für den Fall \(l = m\) vgl. \emph{Sm.} p. 310.)

IV. \emph{Damit mehrere nicht homogene lineare Gleichungen durch ganzzahlige Werthe der Unbekannten befriedigt werden können, ist nothwendig} \NFolio{F16}{172}\emph{und hinreichend, dass der Rang \(l\) und der grösste gemeinsame Divisor der Determinanten \(l\)ten Grades des Systems der Coefficienten der Unbekannten nicht geändert wird, wenn zu diesem System noch die constanten Glieder der Gleichungen hinzugefügt werden.}

Indem man die gegebenen Gleichungen durch lineare Verbindungen ersetzt und die Variabeln durch eine unimodulare Substitution transformirt, kann man sie auf die Gestalt\FA{q-F16-8-4}
\[a_1 + h_1 x'_1 = 0, \ldots \quad a_l + h_l x'_l = 0, \quad a_{l+1} = 0, \ldots a_m = 0 \tag{4.}\]
bringen, wo die Zahlen \(a_\alpha\) lineare Verbindungen der Zahlen \(a_{\alpha 0}\) sind. Bei dieser Umformung bleibt (\Go{de-F16-s1}{§. 1}) der Rang von \(A\) und von \(C\), und der grösste gemeinsame Divisor der Determinanten \(\lambda\)ten Grades von \(A\) und von \(C\) ungeändert. Da nun der Rang von \(C\) gleich \(l\) vorausgesetzt ist, so müssen auch in dem transformirten System die Determinanten \((l + 1)\)ten Grades
\[h_1 h_2 \ldots h_l a_{l+1}, \ldots \quad h_1 h_2 \ldots h_l a_m\]
verschwinden, also, weil \(h_1 h_2 \ldots h_l = d_l\) von Null verschieden ist, \(a_{l+1}, \ldots a_m\) gleich Null sein. Demnach enthalten die Gleichungen \Go{de-q-F16-8-4}{(4.)} keinen Widerspruch, und ihre Auflösung ist in rationalen Zahlen möglich. Die von Null verschiedenen Determinanten \(l\)ten Grades des transformirten Systems \(C\) sind
\[h_1 h_2 h_3 \ldots h_l, \; a_1 h_2 h_3 \ldots h_l, \; h_1 a_2 h_3 \ldots h_l, \ldots h_1 h_2 \ldots h_{l-1} a_l.\]
Da nach der Annahme ihr grösster gemeinsamer Divisor gleich \(h_1 h_2 \ldots h_l\) sein soll, so muss \(a_1\) durch \(h_1\), \(a_2\) durch \(h_2, \ldots a_l\) durch \(h_l\) theilbar sein. Folglich werden die Gleichungen \Go{de-q-F16-8-4}{(4.)}, also auch die Gleichungen \Go{de-q-F16-8-3}{(3.)} durch ganzzahlige Werthe der Unbekannten befriedigt. Ist \(d_l = 1\), so ergiebt sich die Folgerung:

V. \emph{Mehrere homogene lineare Functionen können, wenn in ihrem Coefficientensystem diejenigen Determinanten keinen Divisor gemeinsam haben, deren Grad gleich dem Range des Systems ist, alle ganzzahligen Werthe, welche den zwischen ihnen bestehenden linearen Relationen genügen, für ganzzahlige Werthe der Variabeln annehmen.}

Ich will den Satz IV. noch auf einem andern Wege beweisen, mich aber dabei auf den Fall beschränken, dass die \(m\) Formen \(A_\alpha\) unabhängig \NFolio{F16}{173}sind, also \(l = m \leq n\) ist. Geht die Form \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) durch die unimodularen Substitutionen
\[x'_\gamma = \sum\limits_{\alpha} b_{\alpha\gamma} x_\alpha, \quad y'_\gamma = \sum\limits_{\beta} c_{\gamma\beta} y_\beta\]
in \(H = \sum h_\gamma x'_\gamma y'_\gamma\) über, so ist \(a_{\alpha\beta} = \sum\limits_{\gamma} b_{\alpha\gamma} h_\gamma c_{\gamma\beta}\), also
\[\begin{vmatrix} a_{11} & \cdots & a_{1n} \\ \cdot & \cdots & \cdot \\ a_{m1} & \cdots & a_{mn} \\ c_{m+1,1} & \cdots & c_{m+1,n} \\ \cdot & \cdots & \cdot \\ c_{n1} & \cdots & c_{nn} \end{vmatrix} = \begin{vmatrix} b_{11} h_1 & \cdots & b_{1m} h_m & 0 & \cdots & 0 \\ \cdot & \cdots & \cdot & \cdot & \cdots & \cdot \\ b_{m1} h_1 & \cdots & b_{mm} h_m & 0 & \cdots & 0 \\ 0 & \cdots & 0 & 1 & \cdots & 0 \\ \cdot & \cdots & \cdot & \cdot & \cdots & \cdot \\ 0 & \cdots & 0 & 0 & \cdots & 1 \end{vmatrix} \begin{vmatrix} c_{11} & \cdots & c_{1n} \\ \cdot & \cdots & \cdot \\ \cdot & \cdots & \cdot \\ \cdot & \cdots & \cdot \\ \cdot & \cdots & \cdot \\ c_{n1} & \cdots & c_{nn} \end{vmatrix} = h_1 h_2 \cdots h_m = d_m.\]

II\Sic{f149}. \emph{Sind \(m\) Zeilen von je \(n (> m)\) ganzen Zahlen gegeben, so kann man zu ihnen \(n - m\) Zeilen von je \(n\) ganzen Zahlen so hinzufügen, dass die Determinante \(n\)ten Grades des ganzen Zahlensystems gleich dem grössten gemeinsamen Divisor der Determinanten \(m\)ten Grades des gegebenen Systems wird.}

Sei nun in den Gleichungen \Go{de-q-F16-8-3}{(3.)} der Rang von \(A\), also auch der von \(C\), gleich \(m\) und der grösste gemeinsame Divisor der Determinanten \(m\)ten Grades von \(A\) sowohl, wie von \(C\), gleich \(d\). Zu den \(m\) Zeilen von je \(n\) Elementen
\[a_{\alpha 1}, a_{\alpha 2}, \cdots a_{\alpha n} \qquad (\alpha = 1, 2, \ldots m)\]
füge man \(n - m\) Zeilen von je \(n\) Elementen
\[a_{\beta 1}, a_{\beta 2}, \cdots a_{\beta n} \qquad (\beta = m + 1, \ldots n)\]
so hinzu, dass die Determinante \(n\)ten Grades \(|a_{\alpha\beta}| = d\) wird. Dann bestimme man die Unbekannten \(x_\beta\) aus den \(m\) Gleichungen \Go{de-q-F16-8-3}{(3.)} verbunden mit den \(n - m\) Gleichungen
\[a_{\beta 0} + a_{\beta 1} x_1 + a_{\beta 2} x_2 + \cdots + a_{\beta n} x_n = 0 \qquad (\beta = m + 1, \ldots n),\]
wo \(a_{\beta 0}\) willkürliche Zahlen sind. So findet man
\[d\, x_\beta = - |a_{\gamma 1}, \cdots a_{\gamma, \beta-1}, \; a_{\gamma 0}, \; a_{\gamma, \beta+1}, \cdots a_{\gamma n}|.\]
Diese Determinante ist aber eine homogene lineare Verbindung von Determinanten \(m\)ten Grades des Systems \(C\), also durch \(d\) theilbar. Mithin ist \(x_\beta\) eine ganze Zahl. Dies ist zugleich die allgemeinste Lösung der Gleichungen \Go{de-q-F16-8-3}{(3.)} mit den \(n - m\) willkürlichen Constanten \(a_{m+1,0},\penalty300  \ldots a_{n0}\), und falls \(a_{10} = \cdots = a_{m0} = 0\) ist, die allgemeinste ganzzahlige Lösung der homogenen Gleichungen \(A_\alpha = 0\).

\NFolio{F16}{174}\Head{\SecMark{F16-s9}{§ 9. Moduln}§. 9. Moduln.}
Wenn in einem System von \(m\) unabhängigen Linearformen
\[K_\alpha = k_{\alpha 1} y_1 + k_{\alpha 2} y_2 + \cdots + k_{\alpha p} y_p \qquad (\alpha = 1, 2, \ldots m)\]
der grösste gemeinsame Divisor \(r\) der Determinanten \(m\)ten Grades grösser als 1 ist, so können dieselben nicht alle ganzen Zahlen für ganzzahlige Werthe der Variabeln darstellen. Die Gesammtheit der Werthsysteme, welche durch diese Formen dargestellt werden können, heisst ein Modul\Fn{\emph{Dedekind, Sur la théorie des nombres entiers algébriques, Paris} 1877. \Go{de-F16-s1}{§. 1}. Ich werde diese Schrift im folgenden mit \emph{Dk.} citiren.} und wird mit demselben Buchstaben \(K\) bezeichnet werden, wie das System der Coefficienten \(k_{\alpha\beta}\). Die Zahl \(m\) heisst der Rang des Moduls \(K\). Jedes System von \(m\) Zahlen, welches durch die Formen \(K_\alpha\) dargestellt werden kann, heisst congruent \(0 \pmod{K}\). Zwei Zahlensysteme \(a_\alpha\), \(b_\alpha\) heissen \emph{congruent} \(\pmod{K}\), in Zeichen \(a_\alpha \equiv b_\alpha \pmod{K}\), wenn \(a_\alpha - b_\alpha \equiv 0 \pmod{K}\) ist, wenn also die ganzen Zahlen \(y_\beta\) so bestimmt werden können, dass
\[a_\alpha = b_\alpha + k_{\alpha 1} y_1 + k_{\alpha 2} y_2 + \cdots + k_{\alpha p} y_p\]
ist. Wenn dies nicht möglich ist, so heissen die beiden Zahlensysteme \emph{incongruent} \(\pmod{K}\). Der Modul \(K\) bleibt ungeändert, wenn die Variabeln \(y_\beta\) durch eine unimodulare Substitution transformirt werden. Dadurch kann man stets erreichen, dass die Anzahl \(p\) der Variabeln \(y_\beta\) gleich dem Range \(m\) des Moduls \(K\) wird. Ist \(K_\alpha = k y_\alpha\), so bezeichne ich den Modul \(K\) einfach mit \(k\), nenne also zwei Zahlensysteme \(a_\alpha\), \(b_\alpha\) congruent \(\pmod{k}\), wenn \(a_\alpha \equiv b_\alpha \pmod{k}\) ist.

Sei die Determinante \(m\)ten Grades \(|p_{\alpha\beta}| = \pm 1\) und sei \(K'\) der von den \(m\) Linearformen
\[K'_\alpha = p_{\alpha 1} K_1 + p_{\alpha 2} K_2 + \cdots + p_{\alpha m} K_m\]
gebildete Modul. Lässt man jedem Systeme von \(m\) ganzen Zahlen \(x_\alpha\) durch die Gleichungen\FA{q-F16-9-1}
\[x'_\alpha = p_{\alpha 1} x_1 + p_{\alpha 2} x_2 + \cdots + p_{\alpha m} x_m \tag{1.}\]
ein System von \(m\) ganzen Zahlen \(x'_\alpha\) entsprechen, und entsprechen den \NFolio{F16}{175}Zahlensystemen \(a_\alpha\), \(b_\alpha\) die Systeme \(a'_\alpha\), \(b'_\alpha\), so entspricht dem Systeme \(a_\alpha - b_\alpha\) das System \(a'_\alpha - b'_\alpha\). Ist \(a_\alpha \equiv b_\alpha \pmod{K}\), so ist \(a'_\alpha \equiv b'_\alpha \pmod{K'}\) und umgekehrt; folglich müssen auch, wenn \(a_\alpha\) und \(b_\alpha\) \(\pmod{K}\) incongruent sind, \(a'_\alpha\) und \(b'_\alpha\) \(\pmod{K'}\) incongruent sein. Die Anzahl der \(\pmod{K}\) incongruenten Zahlensysteme ist daher der Anzahl der \(\pmod{K'}\) incongruenten gleich. Nun kann man durch passende Wahl der Formen \(K'_\alpha\) und ihrer Variabeln erreichen, dass \(K'_\alpha = k_\alpha y'_\alpha\) wird, wo \(k_1 k_2 \ldots k_m = r\) der grösste gemeinsame Divisor der Determinanten \(m\)ten Grades von \(K\) ist. Alle \(\pmod{K'}\) incongruenten Zahlensysteme erhält man aber, indem man \(x'_\alpha\) ein vollständiges Restsystem \(\mathrm{mod.}\;k_\alpha\) durchlaufen lässt. Die Anzahl derselben ist also gleich \(k_1 k_2 \ldots k_m = r\).

I. \emph{In Bezug auf einen Modul, der von \(m\) unabhängigen Linearformen gebildet wird, ist die Anzahl der incongruenten Zahlensysteme gleich dem grössten gemeinsamen Divisor der Determinanten \(m\)ten Grades, die sich aus den Coefficienten der Formen bilden lassen.}

Der \(m\)te Elementartheiler \(k\) von \(K\) ist das kleinste gemeinschaftliche Vielfache von \(k_1,\penalty300  k_2,\penalty300  \ldots k_m\). Entsprechen \(m\) beliebigen Zahlen \(x_\alpha\) durch die Gleichungen \Go{de-q-F16-9-1}{(1.)} die Zahlen \(x'_\alpha\), so entsprechen den Zahlen \(k x_\alpha\) die Zahlen \(k x'_\alpha\). Ist nun \(K'_\alpha = k_\alpha y'_\alpha\), so ist \(k x'_\alpha \equiv 0 \;\mathrm{mod.}\;K'\) und daher auch \(k x_\alpha \equiv 0 \;\mathrm{mod.}\;K\). Daraus folgt:

II. \emph{Ist \(k\) der \(m\)te Elementartheiler des Moduls \(K\) vom Range \(m\), so sind je zwei Zahlensysteme, welche \(\pmod{k}\) congruent sind, auch \(\pmod{K}\) congruent.}

Unter den unzählig vielen Zahlensystemen, welche die \(m\) linearen Formen
\[A_\alpha = a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n\]
darstellen können, sind nur eine endliche Anzahl \(\pmod{K}\) incongruent, weil es überhaupt nur \(r\) \(\pmod{K}\) incongruente Zahlensysteme giebt. Diese Anzahl wird, wenn \(A\) das System der Coefficienten der Formen \(A_\alpha\) ist, mit \((A, K)\) bezeichnet. Ebenso wird die Anzahl der \(\pmod{k}\) incongruenten Zahlensysteme, welche die Formen \(A_\alpha\) darstellen können, mit \((A, k)\) bezeichnet. (\emph{Dk.} §. 2, p. 15.) Diese Zahl bleibt ungeändert, wenn für \(x_1, \ldots x_n\) durch unimodulare Substitutionen neue Variable eingeführt werden. Ist ferner \(D\) das System der Coefficienten der \(m\) Formen\NFolio{F16}{176}
\[D_\alpha = a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n + k_{\alpha 1} x_{n+1} + \cdots + k_{\alpha p} x_{n+p},\]
so ist \((A,\penalty300  K) = (D,\penalty300  K)\). [\emph{Dk.} §. 2 : \((\mathfrak{b},\penalty300  \mathfrak{a}) = (\mathfrak{d},\penalty300  \mathfrak{a})\)]. Denn für jedes Werthsystem der Variabeln stellen die Formen \(A_\alpha\) und \(D_\alpha\) zwei Zahlensysteme dar, welche \(\pmod{K}\) congruent sind. Ist die Determinante \(m\)ten Grades \(|p_{\alpha\beta}| = \pm 1\) und \(D'\) das System der Coefficienten der \(m\) Formen
\[D'_\alpha = p_{\alpha 1} D_1 + p_{\alpha 2} D_2 + \cdots + p_{\alpha m} D_m\]
und \(K'\) der von den \(m\) Formen
\[K'_\alpha = p_{\alpha 1} K_1 + p_{\alpha 2} K_2 + \cdots + p_{\alpha m} K_m\]
gebildete Modul, so ist \((A,\penalty300  K) = (A',\penalty300  K')\)\Sic{f150}. Denn jedem durch die Formen \(D_\alpha\) darstellbaren Zahlensysteme entspricht ein durch die Formen \(D'_\alpha\) darstellbares und die Differenzen von zwei durch die Formen \(D_\alpha\) darstellbaren Zahlensystemen können durch die Formen \(K_\alpha\) dargestellt werden, oder nicht, je nachdem die Differenzen der entsprechenden Zahlensysteme durch die Formen \(K'_\alpha\) darstellbar sind oder nicht. Nach \Go{de-F16-s8}{§. 8}, I. kann man aber die Substitutionscoefficienten \(p_{\alpha\beta}\) so wählen, dass
\[D'_\alpha = h_\alpha (a'_{\alpha 1} x_1 + \cdots + a'_{\alpha n} x_n + k'_{\alpha 1} x_{n+1} + \cdots + k'_{\alpha p} x_{n+p}) = h_\alpha D''_\alpha,\]
und folglich
\[K'_\alpha = h_\alpha (k'_{\alpha 1} y_1 + \cdots + k'_{\alpha p} y_p) = h_\alpha K''_\alpha\]
wird, wo \(h_1 h_2 \ldots h_m = s\) der grösste gemeinsame Divisor der Determinanten \(m\)ten Grades von \(D\) ist, und die Determinanten \(m\)ten Grades des Coefficientensystems der Formen \(D''_\alpha\) keinen Divisor gemeinsam haben. Durch die Formen \(D''_\alpha\) kann daher nach \Go{de-F16-s8}{§. 8}, V. jedes beliebige System von \(m\) Zahlen \(b_\alpha\) dargestellt werden. Damit folglich die Zahlen \(c_\alpha\) durch die Formen \(D'_\alpha\) darstellbar seien, ist nothwendig und hinreichend, dass \(c_\alpha\) durch \(h_\alpha\) theilbar, also \(c_\alpha = h_\alpha b_\alpha\) sei. Sind ferner \(a_\alpha\) und \(b_\alpha\) zwei ganz beliebige Zahlensysteme, also \(h_\alpha a_\alpha\) und \(h_\alpha b_\alpha\) irgend zwei durch die Formen \(D'_\alpha\) darstellbare Zahlensysteme, so sind die Differenzen \(h_\alpha (a_\alpha - b_\alpha)\) durch die Formen \(K'_\alpha = h_\alpha K''_\alpha\) darstellbar oder nicht, je nachdem die Zahlen \(a_\alpha - b_\alpha\) durch die Formen \(K''_\alpha\) dargestellt werden können oder nicht. Folglich ist \((D', K')\) gleich der Anzahl der \(\pmod{K''}\) incongruenten Zahlensysteme, also nach Satz I. gleich dem grössten gemeinsamen Divisor der Determinanten \(m\)ten Grades des Coefficientensystems der Formen \(K''_\alpha\). \NFolio{F16}{177}Dieser aber ist gleich dem grössten gemeinsamen Divisor \(r\) der Determinanten \(m\)ten Grades von \(K'\), dividirt durch \(h_1 h_2 \ldots h_m = s\). Mithin ist
\[(A, K) = (D, K) = (D', K') = \frac{r}{s}.\]

III. \emph{Ist \(K\) das System der Coefficienten der \(m\) unabhängigen Linearformen}
\[K_\alpha = k_{\alpha 1} y_1 + k_{\alpha 2} y_2 + \cdots + k_{\alpha p} y_p\]
\emph{und \(A\) das System der Coefficienten der \(m\) Linearformen}
\[A_\alpha = a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n,\]
\emph{so wird die Anzahl \((A, K)\) der \(\pmod{K}\) incongruenten Zahlensysteme, welche die Formen \(A_\alpha\) darstellen können, gefunden, indem man den grössten gemeinsamen Divisor der Determinanten \(m\)ten Grades von \(K\) durch den grössten gemeinsamen Divisor der Determinanten \(m\)ten Grades des Systems}
\[a_{\alpha 1}, \cdots a_{\alpha n}, k_{\alpha 1}, \cdots k_{\alpha p} \qquad (\alpha = 1, 2, \ldots m)\]
\emph{dividirt.}

Zu einer andern Formulirung dieses Resultats gelangt man durch die folgende Betrachtung: Ist \(f(u,\penalty300  u_1,\penalty300  \ldots u_n)\) eine ganze Function mit ganzzahligen Coefficienten, welche in Bezug auf jede der Variabeln \(u_\alpha\) linear ist, so ist der grösste gemeinsame Divisor \(t\) aller durch diese Function darstellbaren Zahlen gleich dem grössten gemeinsamen Divisor der Coefficienten von \(f\). Denn ist \(f = u g(u_1,\penalty300  \ldots u_n) + h(u_1,\penalty300  \ldots u_n)\) für alle Werthe von \(u\) durch \(t\) theilbar, so erkennt man, indem man \(u = 0\) und \(1\) setzt, dass \(g\) und \(h\) durch \(t\) theilbar sein müssen. Ist also die Behauptung für Functionen von \(n\) Variabeln richtig, so ist sie demnach auch für Functionen von \(n + 1\) Variabeln bewiesen.

Man denke sich nun, nöthigenfalls durch Hinzufügung von Gliedern mit verschwindenden Coefficienten, die Anzahl \(n\) der Variabeln \(x_\beta\) gleich \(m\) oder grösser als \(m\) gemacht. Sind die willkürlichen ganzen Zahlen \(u_{\alpha\beta}\) \((\alpha = 1,\penalty300  2,\penalty300  \ldots p; \beta = 1,\penalty300  2,\penalty300  \ldots n)\) die Elemente des Systems \(U\), so sind \(a_{\alpha\beta} + k_{\alpha 1} u_{1\beta} + k_{\alpha 2} u_{2\beta} + \cdots + k_{\alpha p} u_{p\beta}\) die Elemente des Systems \(A + KU\). Alle Determinanten \(m\)ten Grades dieses Systems sind ganze Functionen der Variabeln \(u_{\alpha\beta}\), welche in Bezug auf jede derselben linear sind, und deren Coefficienten die sämmtlichen Determinanten \(m\)ten Grades von \(D\) sind. Nach Satz III. folgt daraus:

\NFolio{F16}{178}IV. \emph{Ist \(U\) eine willkürliche Form, so wird \((A, K)\) gefunden, indem man den grössten gemeinsamen Divisor der Determinanten \(m\)ten Grades von \(K\) durch denjenigen aller Determinanten \(m\)ten Grades der sämmtlichen Formen \(A + KU\) dividirt.}

Versteht man von nun an unter dem Zeichen \((A, K)\) den Quotienten \(\frac{r}{s}\) der grössten gemeinsamen Divisoren der Determinanten \(m\)ten Grades von \(K\) und \(D\), so hat dasselbe auch für den Fall eine Bedeutung, wo die Coefficienten von \(A\) und \(K\) gebrochene Werthe haben (\Go{de-F16-s5}{§. 5}, Anm.). Ist \(G\) ein System von \(m^2\) ganzen oder gebrochenen Zahlen \(g_{\alpha\beta}\), dessen Determinante \(g\) von Null verschieden ist, und sind \(K'\), \(A'\), \(D'\) die Coefficientensysteme der linearen Formen
\[\begin{aligned} K'_\alpha &= g_{\alpha 1} K_1 + g_{\alpha 2} K_2 + \cdots + g_{\alpha m} K_m, \\ A'_\alpha &= g_{\alpha 1} A_1 + g_{\alpha 2} A_2 + \cdots + g_{\alpha m} A_m, \\ D'_\alpha &= g_{\alpha 1} D_1 + g_{\alpha 2} D_2 + \cdots + g_{\alpha m} D_m, \end{aligned}\]
ist also symbolisch
\[K' = GK, \quad A' = GA, \quad D' = GD,\]
so ist jede Determinante \(m\)ten Grades von \(K'\) oder \(D'\) gleich der analogen Determinante von \(K\) oder \(D\), multiplicirt mit \(g\). Folglich ist
\[(A', K') = \frac{gr}{gs} = \frac{r}{s} = (A, K).\]

V. \emph{Ist die Determinante \(m\)ten Grades des Systems \(G\), dessen Elemente ganze oder gebrochene Zahlen sind, von Null verschieden, so ist}
\[(A, K) = (GA, GK).\]

Ist in dem Modul \(K\) die Anzahl der Variabeln \(p = m\), und ist \(g_{\alpha\beta}\) der Coefficient von \(k_{\beta\alpha}\) in der Determinante \(r\) des Systems \(K\), dividirt durch \(r\), also \(G = K^{-1}\), und setzt man\FA{q-F16-9-2}
\[g_{\alpha 1} a_{1\beta} + g_{\alpha 2} a_{2\beta} + \cdots + g_{\alpha m} a_{m\beta} = a'_{\alpha\beta}, \tag{2.}\]
so besteht das System \(D' = K^{-1}D\) aus den Elementen
\[\begin{array}{cccccccc} a'_{11} & a'_{12} & \cdots & a'_{1n} & 1 & 0 & \cdots & 0 \\ a'_{21} & a'_{22} & \cdots & a'_{2n} & 0 & 1 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a'_{m1} & a'_{m2} & \cdots & a'_{mn} & 0 & 0 & \cdots & 1. \end{array}\]

Die Determinanten \(m\)ten Grades dieses Systems sind die Zahl 1 und die Determinanten aller Grade des Systems \(A' = K^{-1}A\). Ist \(q\) der \NFolio{F16}{179}Generalnenner dieser Brüche, so ist der grösste gemeinsame Divisor derselben, weil die Zahl 1 darunter ist, gleich \(\frac{1}{q}\). Da die Determinante von \(K'\) gleich 1 ist, so ist folglich \((A', K') = q\). Es ergiebt sich also der Satz: (\emph{Dk.} §. 4, 4\textsuperscript{0}.)

VI. \emph{Der Generalnenner der Determinanten aller Grade des Systems \(K^{-1}A\) ist gleich \((A, K)\).}

Ist \(r'\) der grösste gemeinsame Divisor der Determinanten \((m-1)\)ten Grades und \(k\) der \(m\)te Elementartheiler von \(K\), so ist \(r = kr'\). Nimmt man jetzt für \(g_{\alpha\beta}\) den Coefficienten von \(k_{\beta\alpha}\) in \(r\), dividirt durch \(r'\), setzt also \(G = kK^{-1}\), so besteht das System \(D'\) unter Anwendung der Bezeichnung \Go{de-q-F16-9-2}{(2.)} aus den Elementen
\[\begin{array}{cccccccc} a'_{11} & a'_{12} & \cdots & a'_{1n} & k & 0 & \cdots & 0 \\ a'_{21} & a'_{22} & \cdots & a'_{2n} & 0 & k & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a'_{m1} & a'_{m2} & \cdots & a'_{mn} & 0 & 0 & \cdots & k, \end{array}\]
die sämmtlich ganze Zahlen sind.

VII. \emph{Ist \(k\) der \(m\)te Elementartheiler des Moduls \(K\) vom Range \(m\), so ist \((A,\penalty300  K) = (kK^{-1}A,\penalty300  k)\).}

Wir können uns daher im folgenden auf die Betrachtung des Moduls \(k\) beschränken. Für diesen ergeben sich zunächst aus den obigen allgemeinen Ergebnissen die speciellen Sätze:

VIII. \emph{Der Generalnenner der Determinanten aller Grade, die sich aus den Elementen \(\frac{a_{\alpha\beta}}{k}\) bilden lassen, ist gleich \((A, k)\).}

IX. \emph{Ist \(d_\lambda\) der grösste gemeinsame Divisor der Determinanten \(\lambda\)ten Grades von \(A\), so ist \((A, k)\) der Generalnenner der Brüche \(\frac{d_\lambda}{k^\lambda}\).}

X. \emph{Ist \(l\) der Rang von \(A\) oder grösser als derselbe, so wird \((A, k)\) gefunden, indem man \(k^l\) durch den grössten gemeinsamen Divisor der Zahlen}
\[k^l, \; k^{l-1} d_1, \; k^{l-2} d_2, \cdots d_l\]
\emph{dividirt.}

Sei \(\frac{d_\lambda}{d_{\lambda-1}} = e_\lambda\) der \(\lambda\)te Elementartheiler von \(A\) und sei \(a\) eine \NFolio{F16}{180}Primzahl, welche in \(k\) und \(e_\lambda\) in den Graden \(\varkappa\) und \(\varepsilon_\lambda\) enthalten ist. Da \(\varepsilon_1 \leq \varepsilon_2 \leq \varepsilon_3 \leq \cdots\) ist, so sei \(\varepsilon_\nu < \varkappa \leq \varepsilon_{\nu+1}\) (wo nöthigenfalls \(\varepsilon_1 = 0\)\Sic{f151} und \(\varepsilon_{l+1} = \infty\) gesetzt werden mag). Dann ist \(a\) in \(d_\lambda\) in der Potenz \(\varepsilon_1 + \varepsilon_2 + \cdots + \varepsilon_\lambda = \delta_\lambda\) und in dem Nenner des reducirten Bruches \(\frac{d_\lambda}{k^\lambda}\), falls \(\varkappa\lambda > \delta_\lambda\) in der Potenz \((\varkappa - \varepsilon_1) + (\varkappa - \varepsilon_2) + \cdots + (\varkappa - \varepsilon_\lambda)\), sonst aber gar nicht enthalten. Der Exponent der Potenz von \(a\), welche in den Generalnenner der Brüche \(\frac{d_\lambda}{k^\lambda}\) aufgeht, ist daher die grösste der Zahlen
\[(\varkappa - \varepsilon_1), \; (\varkappa - \varepsilon_1) + (\varkappa - \varepsilon_2), \; (\varkappa - \varepsilon_1) + (\varkappa - \varepsilon_2) + (\varkappa - \varepsilon_3), \cdots,\]
oder falls diese Zahlen sämmtlich negativ sein sollten, gleich Null. Da aber \(\varkappa - \varepsilon_1\), \(\varkappa - \varepsilon_2, \cdots \varkappa - \varepsilon_\nu\) positiv, dagegen \(\varkappa - \varepsilon_{\nu+1}\), \(\varkappa - \varepsilon_{\nu+2}\) Null oder negativ sind, so ist \((\varkappa - \varepsilon_1) + (\varkappa - \varepsilon_2) + \cdots + (\varkappa - \varepsilon_\nu)\) die grösste jener Zahlen. Ist \(s_\lambda\) der grösste gemeinsame Divisor von \(k\) und \(e_\lambda\), so ist \(a\) in \(\frac{k}{s_\lambda}\) in der Potenz \(\varkappa - \varepsilon_\lambda\) enthalten, falls \(\lambda \leq \nu\) ist, und gar nicht, falls \(\lambda > \nu\) ist, mithin in dem Producte \(\prod \left(\frac{k}{s_\lambda}\right)\) in der Potenz \((\varkappa - \varepsilon_1) + (\varkappa - \varepsilon_2) + \cdots + (\varkappa - \varepsilon_\nu)\). Folglich ist \((A, k) = \prod \left(\frac{k}{s_\lambda}\right)\) (vgl. \emph{Sm.} p. 320). Bilden die \(l\) Zahlen \(h_\lambda\) irgend ein System zusammengesetzter Elementartheiler von \(A\), und ist \(a\) in \(h_\lambda\) in der Potenz \(\varrho_\lambda\) enthalten, so sind die Zahlen \(\varrho_\lambda\) abgesehen von der Reihenfolge mit den Zahlen \(\varepsilon_\lambda\) identisch. Ist also \(p_\lambda\) der grösste gemeinsame Divisor von \(k\) und \(h_\lambda\), so ist auch \((A, k) = \prod \left(\frac{k}{p_\lambda}\right)\).

XI. \emph{Bilden die \(l\) Zahlen \(h_\lambda\) irgend ein System zusammengesetzter Elementartheiler der Form \(A\) vom Range \(l\), und ist \(p_\lambda\) der grösste gemeinsame Divisor, \(q_\lambda\) das kleinste gemeinschaftliche Vielfache von \(k\) und \(h_\lambda\), so ist}
\[(A, k) = \prod \left(\frac{k}{p_\lambda}\right) = \prod \left(\frac{q_\lambda}{h_\lambda}\right).\]

Ist z. B. \(k = e_\mu\), so ist \(s_\lambda = e_\lambda\), falls \(\lambda < \mu\), und \(s_\lambda = e_\mu\), falls \(\lambda > \mu\), mithin \((A, k) = \frac{k^\mu}{e_1 e_2 \cdots e_\mu}\), also\FA{q-F16-9-3}
\[(A, e_\mu) = \frac{e_\mu^\mu}{d_\mu} = \frac{e_\mu^{\mu-1}}{d_{\mu-1}}. \tag{3.}\]

\NFolio{F16}{181}\Head{\SecMark{F16-s10}{§ 10. Lineare Congruenzen}§. 10. Lineare Congruenzen.}
Sei \(K\) der Modul, welcher von den \(m\) unabhängigen Linearformen
\[K_\alpha = k_{\alpha 1} y_1 + k_{\alpha 2} y_2 + \cdots + k_{\alpha p} y_p\]
gebildet wird. Der Einfachheit halber werde ich meistens voraussetzen, dass die Anzahl der Variabeln \(p\) derjenigen der Formen \(m\) gleich gemacht worden ist. Die Lösungen der \(m\) homogenen linearen Congruenzen
\[A_\alpha = a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n \equiv 0 \pmod{K}\]
sind die Werthe der Unbekannten \(x_\beta\), welche den Gleichungen
\[D_\alpha = a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n + k_{\alpha 1} y_1 + \cdots + k_{\alpha p} y_p = 0\]
Genüge leisten. Dieselben haben \(n + p - m\), also wenn \(p = m\) ist, \(n\) unabhängige (ganzzahlige) Lösungen
\[x_1 = b_{1\beta}, \cdots x_n = b_{n\beta}, \; y_1 = l_{1\beta}, \cdots y_m = l_{m\beta}, \qquad (\beta = 1, 2, \ldots n)\]
welche so gewählt werden können, dass die Determinanten \(n\)ten Grades, die aus ihnen gebildet werden können, keinen Divisor gemeinsam haben. Die Formeln
\[x_1 = \sum b_{1\beta} z_\beta, \cdots x_n = \sum b_{n\beta} z_\beta, \; y_1 = \sum l_{1\beta} z_\beta, \cdots y_m = \sum l_{m\beta} z_\beta\]
stellen dann alle ganzzahligen Lösungen der Gleichungen \(D_\alpha = 0\) dar, wenn man für die Variabeln \(z_\beta\) alle möglichen ganzen Zahlen setzt. Mithin sind
\[x_1 = \sum b_{1\beta} z_\beta, \cdots x_n = \sum b_{n\beta} z_\beta\]
alle Lösungen der Congruenzen \(A_\alpha \equiv 0\). Die Determinanten \(m\)ten Grades des Elementensystems
\[a_{\alpha 1}, \cdots a_{\alpha n}, \; k_{\alpha 1}, \cdots k_{\alpha m} \qquad (\alpha = 1, \ldots m) \tag{\(D\).}\]
verhalten sich (d. J. Bd. 82, S. 237), wie die complementären Determinanten \(n\)ten Grades des Systems
\[b_{1\beta}, \cdots b_{n\beta}, \; l_{1\beta}, \cdots l_{m\beta} \qquad (\beta = 1, 2, \ldots n). \tag{\(D'\).}\]
Die letzteren haben keinen Divisor gemeinsam. Ist also der grösste gemeinsame Divisor der ersteren gleich \(s\), so ist jede Determinante \(n\)ten Grades von \(D'\) gleich der complementären Determinante \(m\)ten Grades von \(D\), dividirt durch \(s\). Ist daher \(r\) die Determinante \(m\)ten Grades des Systems \(K\) und \(q\) die Determinante \(n\)ten Grades \(|b_{\alpha\beta}|\), so ist (vgl. \emph{Dk.} §. 2 : \((\mathfrak{b},\penalty300  \mathfrak{a}) = (\mathfrak{b},\penalty300  \mathfrak{m})\))
\[q = \frac{r}{s} = (A, K).\] \NFolio{F16}{182}Sind umgekehrt
\[x_1 = b_{1\beta}, \cdots x_n = b_{n\beta}\]
\(n\) (oder mehr) Lösungen der Congruenzen \(A_\alpha \equiv 0\), deren Determinante (oder für die der grösste gemeinsame Divisor der Determinanten \(n\)ten Grades) gleich \((A, K)\) ist, und sind
\[y_1 = l_{1\beta}, \cdots y_m = l_{m\beta}\]
die Werthe der Variabeln \(y_\alpha\), welche mit jenen zusammen den Gleichungen \(D_\alpha = 0\) genügen, so erkennt man auf die nämliche Weise, dass die Determinanten \(n\)ten Grades des Systems \(D'\) keinen Divisor gemeinsam haben. Daraus folgt:

I. \emph{Ein System homogener linearer Congruenzen zwischen \(n\) Unbekannten besitzt \(n\) Lösungen, deren Determinante gleich der Anzahl der incongruenten Werthe ist, welche die linken Seiten der Congruenzen annehmen können.}

II. \emph{Damit sich aus mehreren Lösungen eines Systems von homogenen linearen Congruenzen zwischen \(n\) Unbekannten alle Lösungen linear zusammensetzen lassen, ist nothwendig und hinreichend, dass ihre Anzahl gleich \(n\) oder grösser als \(n\) ist, und dass der grösste gemeinsame Divisor der Determinanten \(n\)ten Grades, die sich aus ihnen bilden lassen, gleich der Anzahl der incongruenten Werthe ist, welche die linken Seiten der Congruenzen annehmen können.}

Die Lösungen der \(m\) nicht homogenen linearen Congruenzen\FA{q-F16-10-1}
\[a_{\alpha 0} + a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n \equiv 0 \pmod{K} \tag{1.}\]
sind die Lösungen der Gleichungen\FA{q-F16-10-2}
\[a_{\alpha 0} + a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n + k_{\alpha 1} y_1 + \cdots + k_{\alpha p} y_p = 0. \tag{2.}\]

Ich bezeichne das Coefficientensystem der Congruenzen \Go{de-q-F16-10-1}{(1.)} mit \(C\), der Gleichungen \Go{de-q-F16-10-2}{(2.)} mit \(F\) und behalte die Zeichen \(A\) und \(D\) in dem oben definirten Sinne bei. Die Systeme \(D\) und \(F\) haben denselben Rang \(m\). Damit also die Gleichungen \Go{de-q-F16-10-2}{(2.)} eine ganzzahlige Lösung besitzen, ist (\Go{de-F16-s8}{§. 8}, IV.) nothwendig und hinreichend, dass der grösste gemeinsame Divisor \(s\) der Determinanten \(m\)ten Grades von \(D\) demjenigen der Determinanten \(m\)ten Grades von \(F\) gleich ist. Dann ist \((A, K) = \frac{r}{s}\) und \((C, K) = \frac{r}{s}\), und mithin ist\FA{q-F16-10-3}
\[(A, K) = (C, K) \tag{3.}\] \NFolio{F16}{183}die für die Lösbarkeit der Congruenzen \Go{de-q-F16-10-1}{(1.)} erforderliche und genügende Bedingung (vgl. \emph{Sm.} p. 320). Aus einer Lösung findet man alle andern, indem man zu ihr alle Lösungen der homogenen Congruenzen \(A_\alpha \equiv 0\) hinzufügt.

III. \emph{Damit das System der nicht homogenen linearen Congruenzen}
\[a_{\alpha 0} + a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n \equiv 0 \pmod{K}\]
\emph{eine Lösung besitze, ist nothwendig und hinreichend, dass die Anzahl der \(\pmod{K}\) incongruenten Zahlensysteme, welche die Formen}
\[A_\alpha = a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n\]
\emph{darstellen können, ebenso gross ist, wie die Anzahl derer, welche durch die Formen}
\[C_\alpha = a_{\alpha 0} x_0 + a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n\]
\emph{darstellbar sind.}

Diesen Satz kann man auch leicht beweisen, ohne die Theorie der linearen Gleichungen zu benutzen. Jedes durch die Formen \(A_\alpha\) darstellbare Zahlensystem kann auch durch die Formen \(C_\alpha\) dargestellt werden, indem man \(x_0 = 0\) setzt. Daher ist \((A,\penalty300  K) \leq (C,\penalty300  K)\). Haben nun die Congruenzen \Go{de-q-F16-10-1}{(1.)} eine Lösung \(x_\alpha = a_\alpha\), so ist
\[a_{\alpha 1} (x_1 - a_1 x_0) + \cdots + a_{\alpha n} (x_n - a_n x_0) \equiv a_{\alpha 0} x_0 + a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n.\]
Jedes durch die Formen \(C_\alpha\) darstellbare Zahlensystem ist also einem durch die Formen \(A_\alpha\) darstellbaren congruent, und folglich ist \((A,\penalty300  K) = (C,\penalty300  K)\). Ist umgekehrt \((A,\penalty300  K) = (C,\penalty300  K)\), so muss jedes durch die Formen \(C_\alpha\) darstellbare Zahlensystem einem durch die Formen \(A_\alpha\) darstellbaren congruent sein. Denn sonst würde \((A,\penalty300  K) < (C,\penalty300  K)\) sein. Nun wird \(C_\alpha = - a_{\alpha 0}\), wenn man \(x_0 = -1\), \(x_1 = \cdots = x_n = 0\) setzt. Folglich muss auch \(A_\alpha \equiv - a_{\alpha 0}\) werden können.

Ist \(k\) der \(m\)te Elementartheiler von \(K\), und \(x_\alpha \equiv 0 \pmod{k}\), so ist auch
\[A_\alpha = a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n \equiv 0 \pmod{k}\]
und mithin (\Go{de-F16-s9}{§. 9}, II) auch \(A_\alpha \equiv 0 \pmod{K}\). Man könnte daher zwei Lösungen der Congruenzen \Go{de-q-F16-10-1}{(1.)}, welche \(\pmod{k}\) congruent sind, nicht als verschieden zählen. Anstatt aber hierauf näher einzugehen, will ich zeigen, \NFolio{F16}{184}wie man überhaupt die Congruenzen \Go{de-q-F16-10-1}{(1.)}, in denen auch \(a_{\alpha 0} = 0\) sein kann, auf andere in Bezug auf den Modul \(k\) zurückführen kann. Ist \(r\) die Determinante von \(K\) \((p = m)\), ist \(r'\) der grösste gemeinsame Divisor der Determinanten \((m-1)\)ten Grades von \(K\), also \(r = kr'\), und ist \(g_{\alpha\beta}\) der Coefficient von \(k_{\beta\alpha}\) in \(r\), dividirt durch \(r'\), so erhält man, indem man die Gleichungen \Go{de-q-F16-10-2}{(2.)} der Reihe nach mit \(g_{\alpha 1}, \cdots g_{\alpha m}\) multiplicirt und addirt
\[a'_{\alpha 0} + a'_{\alpha 1} x_1 + \cdots + a'_{\alpha n} x_n + k y_\alpha = 0,\]
wo
\[a'_{\alpha\beta} = g_{\alpha 1} a_{1\beta} + \cdots + g_{\alpha m} a_{m\beta}\]
ist. Diese Gleichungen oder, was auf dasselbe herauskommt, die Congruenzen
\[a'_{\alpha 0} + a'_{\alpha 1} x_1 + \cdots + a'_{\alpha n} x_n \equiv 0 \pmod{k}\]
werden, da die Determinante \(|g_{\alpha\beta}|\) von Null verschieden ist, genau durch die nämlichen Werthe befriedigt, wie die Gleichungen \Go{de-q-F16-10-2}{(2.)} oder die Congruenzen \Go{de-q-F16-10-1}{(1.)}. Wir können uns daher im folgenden auf die Betrachtung von Congruenzen \(\pmod{k}\) beschränken.

Die Anzahl \(p\) der \(\pmod{k}\) incongruenten Lösungen der homogenen linearen Congruenzen
\[A_\alpha = a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n \equiv 0 \pmod{k}\]
bezeichne ich mit \(|A, k|\). Lässt man jede der \(n\) Variabeln \(x_\beta\) ein vollständiges Restsystem \(\pmod{k}\) durchlaufen, so erhält man \(k^n\) Werthsysteme, unter denen immer Gruppen von \(p\) einander congruent sind. Die Anzahl der \(\pmod{k}\) incongruenten Werthsysteme, welche die Formen \(A_\alpha\) darstellen können, ist folglich \((A, k) = \frac{k^n}{p}\), oder es ist\FA{q-F16-10-4}
\[|A, k| \, (A, k) = k^n. \tag{4.}\]

Die nicht homogenen Congruenzen\FA{q-F16-10-5}
\[a_{\alpha 0} + a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n \equiv 0 \pmod{k} \tag{5.}\]
haben \(|A, k|\) oder \(0\) Lösungen, je nachdem \((A,\penalty300  k) = (C,\penalty300  k)\) oder \(< (C, k)\) ist. Ist \(l\) der Rang von \(A\), so ist der von \(C\) entweder \(l\) oder \(l + 1\). Sind \(d_\lambda\) und \(d'_\lambda\) die grössten gemeinsamen Divisoren der Determinanten \(\lambda\)ten Grades von \(A\) und \(C\), so ist \((A, k)\) gleich \(k^l\), dividirt durch den grössten gemeinsamen Divisor der Zahlen \(k^l\), \(k^{l-1} d_1, \ldots d_l\), und \((C, k)\) gleich \(k^{l+1}\) \NFolio{F16}{185}dividirt durch den grössten gemeinsamen Divisor \(t\) der Zahlen \(k^{l+1}\), \(k^l d'_1, \cdots k d'_l\), \(d'_{l+1}\) (wo auch \(d'_{l+1} = 0\) sein kann). Nehmen wir jetzt an, dass \(d_l\) relativ prim zu \(k\) ist, so ist \((A, k) = k^l\). Da das System \(A\) einen Theil des Systems \(C\) bildet, so ist \(d'_\lambda\) ein Divisor von \(d_\lambda\), also \(d'_l\) relativ prim zu \(k\), und mithin ist \(t\) der grösste gemeinsame Divisor von \(k\) und \(d'_{l+1}\). Damit nun \((A,\penalty300  k) = (C,\penalty300  k)\), also \(k^l = \frac{k^{l+1}}{t}\), \(t = k\) sei, ist erforderlich und genügend, dass \(d'_{l+1}\) durch \(k\) theilbar ist. Da \(d'_{l+1}\) durch \(d_l\) theilbar, und \(d_l\) relativ prim zu \(k\) ist, so ist dann schon \(\frac{d'_{l+1}}{d_l}\) durch \(k\) theilbar. Der Gleichung \Go{de-q-F16-10-4}{(4.)} zufolge ist für diesen Fall \(|A, k| = k^{n-l}\).

IV. \emph{Ist \(l\) der Rang des Systems der Coefficienten der Unbekannten in den nicht homogenen linearen Congruenzen}
\[a_{\alpha 0} + a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n \equiv 0 \pmod{k},\]
\emph{haben die Determinanten \(l\)ten Grades dieses Systems mit \(k\) keinen Divisor gemeinsam und sind die Determinanten \((l + 1)\)ten Grades des Systems aller Coefficienten durch \(k\) theilbar, so haben die Congruenzen \(k^{n-l}\) incongruente Lösungen.}

Obwohl zur Lösung der Congruenzen \Go{de-q-F16-10-5}{(5.)} die Entwicklungen des \Go{de-F16-s3}{§. 3} vollständig ausreichen würden, so scheint es mir doch angemessener, dazu eine analoge Untersuchung zu benutzen, in welcher der Begriff der Gleichheit durchgängig durch den der Congruenz ersetzt ist (\Go{de-F16-s11}{§. 11}). Hier will ich nur noch die folgende Bemerkung hinzufügen: Ist \(l\) der Rang von \(A\), und bilden die \(l\) Zahlen \(h_\lambda\) ein System zusammengesetzter Elementartheiler von \(A\), so kann man die Congruenzen \Go{de-q-F16-10-5}{(5.)} auf die Congruenzen\FA{q-F16-10-6}
\[a_1 + h_1 x'_1 \equiv 0, \cdots \quad a_l + h_l x'_l \equiv 0, \; a_{l+1} \equiv 0, \cdots \quad a_m \equiv 0 \pmod{k} \tag{6.}\]
zurückführen, wie in \Go{de-F16-s8}{§. 8} die Gleichungen \Go{de-q-F16-10-3}{(3.)} in die Gleichungen \Go{de-q-F16-10-4}{(4.)} transformirt worden sind. Ist der Rang von \(C\) auch gleich \(l\), so ist \(a_{l+\mu} = 0\). Ist er nicht gleich \(l\), so ist er gleich \(l + 1\). Der grösste gemeinsame Divisor der Determinanten \(l\)ten Grades von \(A\) ist \(d = h_1 h_2 \cdots h_l\), der grösste gemeinsame Divisor \(d'\) der Determinanten \((l + 1)\)ten Grades von \(C\) ist \NFolio{F16}{186}derjenige der Zahlen \(h_1 h_2 \cdots h_l a_{l+\mu}\) \((\mu = 1,\penalty300  2,\penalty300  \cdots m-l)\). Mithin ist \(\frac{d'}{d}\) der grösste gemeinsame Theiler der Zahlen \(a_{l+\mu}\). Damit nun die Congruenzen \Go{de-q-F16-10-6}{(6.)} sich nicht widersprechen, müssen die Zahlen \(a_{l+\mu}\) sämmtlich durch \(k\) theilbar sein, also auch ihr grösster gemeinsamer Divisor \(\frac{d'}{d}\).

V. \emph{Ist in einem System von nicht homogenen Congruenzen}
\[a_{\alpha 0} + a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n \equiv 0\]
\emph{der Rang des Systems aller Coefficienten gleich \(l+1\) und der grösste gemeinsame Divisor der Determinanten \((l+1)\)ten Grades gleich \(d'\), dagegen der Rang des Systems der Coefficienten der Unbekannten gleich \(l\) und der grösste gemeinsame Divisor der Determinanten \(l\)ten Grades in diesem Systeme gleich \(d\), so haben die Congruenzen keine Lösung, wenn der Modul nicht in \(\frac{d'}{d}\) aufgeht.}

Diese Bedingung ist, falls \(k\) relativ prim zu \(d\) ist, nach Satz IV. nicht nur nothwendig, sondern auch hinreichend, wie sich aus der Normalform \Go{de-q-F16-10-6}{(6.)} leicht bestätigen lässt. Haben z. B. die \(m+1\) Zahlen \(a_\alpha\) und \(k\) keinen Divisor gemeinsam, und sind die Determinanten \(a_\alpha b_\beta - a_\beta b_\alpha\) sämmtlich durch \(k\) theilbar, so haben die \(m\) Congruenzen \(a_\alpha x \equiv b_\alpha \pmod{k}\) eine und nur eine Lösung. Bestimmt man die Zahlen \(c_\alpha\) und \(j\) so, dass \(\sum a_\alpha c_\alpha + kj = 1\) wird, so ist \(x \equiv \sum b_\alpha c_\alpha\). (\emph{Arndt}, d. J. Bd. 56, S. 67). Mit Hülfe dieses Resultats lässt sich der Satz II, \Go{de-F16-s3}{§. 3} auch folgendermassen beweisen: Da die Zahlen \(a_{\alpha\beta}\) nicht sämmtlich verschwinden sollen, so sei \(a_{12}\) von Null verschieden und \(h\) der grösste gemeinsame Divisor der Zahlen \(a_{11},\penalty300  a_{12},\penalty300  \ldots a_{1n}\). Weil nun nach der Voraussetzung jenes Satzes
\[a_{1\alpha} a_{2\beta} - a_{1\beta} a_{2\alpha} = a_{12} a_{\alpha\beta}\]
ist, so sind, wenn man \(a_{12} = hk\) setzt, die Determinanten
\[\frac{a_{1\alpha}}{h} a_{2\beta} - \frac{a_{1\beta}}{h} a_{2\alpha} = k a_{\alpha\beta}\]
sämmtlich durch \(k\) theilbar. Daher kann man eine Zahl \(x = a\) bestimmen, welche den \(n\) Congruenzen
\[\frac{a_{1\alpha}}{h} x \equiv a_{2\alpha} \pmod{k}\]
genügt.

\NFolio{F16}{187}Setzt man dann
\[a_{1\alpha} = h P_\alpha, \quad a_{2\alpha} h - a_{1\alpha} a = hk Q_\alpha,\]
so ist
\[h^2 k (P_\alpha Q_\beta - P_\beta Q_\alpha) = h (a_{1\alpha} a_{2\beta} - a_{1\beta} a_{2\alpha}) = h^2 k a_{\alpha\beta},\]
also (vgl. \emph{Gauss}, D. A., §. 243)
\[a_{\alpha\beta} = P_\alpha Q_\beta - P_\beta Q_\alpha.\]

\Head{\SecMark{F16-s11}{§ 11. Die Aequivalenz bilinearer Formen in Bezug auf einen Modul}§. 11. Die Aequivalenz bilinearer Formen in Bezug auf einen Modul.}
Zwei Formen \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) und \(G = \sum g_{\alpha\beta} x_\alpha y_\beta\) der Variabeln \(x_1,\penalty300  \ldots x_m; y_1,\penalty300  \ldots y_n\) heissen \emph{congruent} \(\pmod{k}\), wenn \(a_{\alpha\beta} \equiv g_{\alpha\beta} \pmod{k}\) ist. Alle mit \(A\) congruenten Formen haben die Gestalt \(A + kU\), wo \(U = \sum u_{\alpha\beta} x_\alpha y_\beta\) eine Form mit willkürlichen Coefficienten ist. Wenn \(A\) durch die Substitutionen\FA{q-F16-11-1}
\[x_\alpha = \sum\limits_{\gamma} p_{\gamma\alpha} x'_\gamma, \quad y_\beta = \sum\limits_{\delta} q_{\beta\delta} y'_\delta \tag{1.}\]
in \(B + kD\) übergeht, so wird auch jede mit \(A\) congruente Form \(A + kU\) durch jene Substitutionen oder durch andere, deren Coefficienten ihren Coefficienten der Reihe nach congruent sind, in eine mit \(B\) congruente Form \(B + kV\) transformirt. Um dies Verhältniss kurz bezeichnen zu können, will ich sagen, \(A\) gehe durch die Substitutionen\FA{q-F16-11-2}
\[x_\alpha \equiv \sum\limits_{\gamma} p_{\gamma\alpha} x'_\gamma, \quad y_\beta \equiv \sum\limits_{\delta} q_{\beta\delta} y'_\delta \pmod{k} \tag{2.}\]
in \(B\) über, indem ich unter dem Zeichen \(x_\alpha \equiv \sum p_{\gamma\alpha} x'_\gamma\) irgend eine der Substitutionen \(x_\alpha = \sum (p_{\gamma\alpha} + k w_{\gamma\alpha}) x'_\gamma\) verstehe, deren Coefficienten und Determinanten \(\pmod{k}\) congruent sind. Sei nun jede der beiden Substitutionsdeterminanten
\[|p_{\gamma\alpha}| = p, \quad |q_{\beta\delta}| = q\]
relativ prim zu \(k\), sei
\[pp' \equiv 1, \quad qq' \equiv 1, \quad pp'qq' = 1 + kj,\]
und sei \(r_{\alpha\gamma}\) \([s_{\delta\beta}]\) das Product aus \(p'\) \([q']\) in den Coefficienten, mit dem \(p_{\gamma\alpha}\) \([q_{\beta\delta}]\) in der Determinante \(p\) \([q]\) multiplicirt ist. Dann geht \(B + kD\) durch die Substitutionen\FA{q-F16-11-3}
\[x'_\alpha = \sum\limits_{\gamma} r_{\gamma\alpha} x_\gamma, \quad y'_\beta = \sum s_{\beta\delta} y_\delta, \tag{3.}\] \NFolio{F16}{188}deren Determinanten \(p^{n-1} p'^n\)\Sic{f152} und \(q^{n-1} q'^n\) relativ prim zu \(k\) sind, in
\[pp'qq'A = A + k(jA) = A + kC\]
über, oder \(B\) wird durch die Substitutionen\FA{q-F16-11-4}
\[x'_\alpha \equiv \sum\limits_{\gamma} r_{\gamma\alpha} x_\alpha, \quad y'_\beta \equiv \sum\limits_{\delta} s_{\beta\delta} y_\delta \pmod{k}\text{\Sic{f153}} \tag{4.}\]
in \(A\) transformirt. Die Gleichungen \Go{de-q-F16-11-3}{(3.)} sind nicht die Lösungen der Gleichungen \Go{de-q-F16-11-1}{(1.)}, aber die Congruenzen \Go{de-q-F16-11-4}{(4.)} sind, falls die Variabeln ganzzahlige Werthe haben, die Lösungen der Congruenzen \Go{de-q-F16-11-2}{(2.)}.

Zwei Formen, von denen jede in eine der andern congruente Form durch Substitutionen übergeführt werden kann, deren Determinanten relativ prim zum Modul \(k\) sind, heissen \emph{äquivalent} \(\pmod{k}\). Ist \(A \equiv B \pmod{k}\), so sind die beiden Formen auch \(\pmod{k}\) äquivalent. Sind zwei Formen äquivalent (im Sinne des \Go{de-F16-s1}{§. 1}), so sind sie in Bezug auf jeden Modul äquivalent.

Eine Determinante \(\lambda\)ten Grades von \(A + kU\) ist eine ganze Function der Variabeln \(u_{\alpha\beta}\), welche in Bezug auf jede derselben linear ist. Der grösste gemeinsame Divisor aller Werthe dieser Function ist daher (\Go{de-F16-s9}{§. 9}) gleich dem grössten gemeinsamen Divisor ihrer Coefficienten. Diese aber sind 1) eine gewisse Determinante \(\lambda\)ten Grades \(d\) von \(A\), 2) jede erste Unterdeterminante von \(d\), multiplicirt mit \(k\), 3) jede zweite Unterdeterminante von \(d\), multiplicirt mit \(k^2\), u. s. w., \(\lambda + 1\)) die Zahl \(k^\lambda\). Bildet man also für jede mit \(A\) congruente Form sämmtliche Determinanten \(\lambda\)ten Grades, so ist der grösste gemeinsame Divisor \(r_\lambda\) aller dieser Determinanten gleich demjenigen der Zahlen
\[d_\lambda, \quad d_{\lambda-1} k, \quad d_{\lambda-2} k^2, \ldots k^\lambda, \tag{5.}\]
wo \(d_\lambda\) den grössten gemeinsamen Divisor der Determinanten \(\lambda\)ten Grades von \(A\) bezeichnet. Diese Zahl \(r_\lambda\) heisst der grösste gemeinsame Divisor der Determinanten \(\lambda\)ten Grades von \(A \pmod{k}\). Da die Determinanten \(\lambda\)ten Grades aller mit \(A\) congruenten Formen sämmtlich durch \(r_{\lambda-1}\) theilbar sind, so ist auch \(r_\lambda\) durch \(r_{\lambda-1}\) theilbar. Der Quotient \(\frac{r_\lambda}{r_{\lambda-1}} = s_\lambda\) heisst der \(\lambda\)te Elementartheiler von \(A \pmod{k}\). Ich werde beweisen, dass \(s_\lambda\) durch \(s_{\lambda-1}\) theilbar ist. Ist \(s_{l+1} \equiv 0 \pmod{k}\), \(s_l\) aber nicht, so heisst \(l\) der Rang von \(A \pmod{k}\).

\NFolio{F16}{189}Sei nun \(B\) eine der Form \(A \pmod{k}\) äquivalente Form und \(r'_\lambda\) der grösste gemeinsame Divisor der Determinanten \(\lambda\)ten Grades von \(B \pmod{k}\). Ist \(U\) eine willkürliche Form und geht \(A + kU\) durch die Substitutionen \Go{de-q-F16-11-1}{(1.)} in \(B + kV\) über, so wird \(B + kV\) durch die Substitutionen \Go{de-q-F16-11-3}{(3.)} in \((1 + kj)(A + kU)\) transformirt. Folglich ist jede Determinante \(\lambda\)ten Grades der letzteren Form eine lineare Verbindung von Determinanten \(\lambda\)ten Grades der Form \(B + kV\), also durch \(r'_\lambda\) theilbar. Daher ist auch der grösste gemeinsame Divisor der Determinanten \(\lambda\)ten Grades aller Formen \((1 + kj)(A + kU)\), also \((1 + kj)^\lambda r_\lambda\) durch \(r'_\lambda\) theilbar. Nun ist aber \(r'_\lambda\) ein Divisor von \(k^\lambda\), also relativ prim zu \(1 + kj\), und mithin ist \(r_\lambda\) durch \(r'_\lambda\) theilbar. Da sich ebenso zeigen lässt, dass auch \(r'_\lambda\) durch \(r_\lambda\) theilbar ist, so muss folglich \(r'_\lambda = r_\lambda\) sein. Die Zahlen \(r_\lambda\) und daher auch die Zahlen \(s_\lambda\) haben also für alle \(\pmod{k}\) äquivalenten Formen die nämlichen Werthe.

Dass auch umgekehrt zwei Formen \(\pmod{k}\) äquivalent sind, wenn sie in den Elementartheilern \(\pmod{k}\) übereinstimmen, lässt sich ganz in der nämlichen Weise, wie in den \Go{de-F16-s3}{§§. 3}--\Go{de-F16-s5}{5} zeigen. Um nicht die ganze Reihe der dort angestellten Betrachtungen noch einmal durchgehen zu müssen, ziehe ich es vor, den betreffenden Beweis auf das dort erhaltene Resultat zurückzuführen. Ist \(e_\mu\) der \(\mu\)te Elementartheiler von \(A\), so ist \(A\) der Form \(F = \sum e_\mu x_\mu y_\mu\) äquivalent. Da \(e_\mu\) durch \(e_{\mu-1}\) theilbar ist, so sei \(e_{l+1}\) durch \(k\) theilbar, \(e_l\) aber nicht. Dann ist \(F\) der Form \(G = \sum e_\lambda x_\lambda y_\lambda\) congruent, wo sich \(\lambda\) von 1 bis \(l\) bewegt. Ist \(s_\lambda\) der grösste gemeinsame Divisor von \(k\) und \(e_\lambda\), so kann man eine Zahl \(q_\lambda\) finden, welche der Congruenz \(e_\lambda y \equiv s_\lambda \pmod{k}\) genügt und relativ prim zu \(k\) ist. Denn ist \(b\) irgend eine bestimmte Wurzel der Congruenz \(\frac{e_\lambda}{s_\lambda} y \equiv 1 \pmod{\frac{k}{s_\lambda}}\), so ist \(q_\lambda = \frac{k}{s_\lambda} x + b\), und da \(b\) und \(\frac{k}{s_\lambda}\) theilerfremd sind, so kann man (\Go{de-F16-s4}{§. 4}) \(x\) so wählen, dass \(q_\lambda\) relativ prim zu \(k\) ist. Ersetzt man nun in \(G\) die Variabeln \(y_\lambda\) durch \(q_\lambda y_\lambda\), so führt man eine Substitution aus, deren Determinante \(q = q_1 q_2 \ldots q_l\) relativ prim zu \(k\) ist. Daher ist \(A\) der Form \(\sum e_\lambda q_\lambda x_\lambda y_\lambda\), und folglich auch der ihr congruenten Form
\[S = s_1 x_1 y_1 + s_2 x_2 y_2 + \cdots + s_l x_l y_l \tag{6.}\] \NFolio{F16}{190}\(\pmod{k}\) äquivalent. Da \(e_\lambda\) durch \(e_{\lambda-1}\) theilbar ist, so ist der grösste gemeinsame Divisor \(s_{\lambda-1}\) von \(k\) und \(e_{\lambda-1}\) auch ein gemeinsamer Divisor von \(k\) und \(e_\lambda\), und mithin ist \(s_\lambda\) durch \(s_{\lambda-1}\) theilbar. Weil ferner \(s_\lambda\) ein Divisor von \(k\) ist, so sind die Determinanten \(\lambda\)ten Grades aller Formen \(S+kW\), wo \(W\) eine willkürliche Form ist, durch \(s_1 s_2 \ldots s_\lambda = r_\lambda\) theilbar, und eine bestimmte Determinante \(\lambda\)ten Grades von \(S\) ist gleich \(r_\lambda\). Da \(A\) und \(S\) \(\pmod{k}\) äquivalent sind, so muss folglich \(r_\lambda\) auch der grösste gemeinsame Divisor der Determinanten \(\lambda\)ten Grades und \(s_\lambda = \frac{r_\lambda}{r_{\lambda-1}}\) der \(\lambda\)te Elementartheiler von \(A\) \(\pmod{k}\) sein. Daraus folgt zunächst:

I. \emph{Ist in einem System von ganzen Zahlen, die nach Zeilen und Colonnen geordnet sind, \(r_\lambda\) der grösste gemeinsame Divisor der Determinanten \(\lambda\)ten Grades \(\pmod{k}\), so sind nicht nur die Quotienten \(\frac{r_\lambda}{r_{\lambda-1}} = s_\lambda\), sondern auch die Quotienten \(\frac{s_\lambda}{s_{\lambda-1}}\) und \(\frac{k}{s_\lambda}\) ganze Zahlen.}

Dieser Satz lässt sich auch aus der Bemerkung schliessen, dass die Zahlen \(s_\lambda\) die Elementartheiler des Systems
\[\begin{array}{cccccccc} a_{11} & a_{12} & \cdots & a_{1n} & k & 0 & \cdots & 0 \\ a_{21} & a_{22} & \cdots & a_{2n} & 0 & k & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{m1} & a_{m2} & \cdots & a_{mn} & 0 & 0 & \cdots & k \end{array}\]
sind. Ferner ergiebt sich:

II. \emph{Ist \(d_\lambda\) der grösste gemeinsame Divisor der Determinanten \(\lambda\)ten Grades einer Form und \(r_\lambda\) derselbe \(\pmod{k}\), und ist \(e_\lambda\) der \(\lambda\)te Elementartheiler der Form und \(s_\lambda\) derselbe \(\pmod{k}\), so ist \(r_\lambda\) der grösste gemeinsame Divisor der Zahlen \(d_\lambda\), \(d_{\lambda-1}k\), \(d_{\lambda-2}k^2, \ldots k^\lambda\) und \(s_\lambda\) der von \(k\) und \(e_\lambda\).}

Die Uebereinstimmung der nach diesen beiden Regeln berechneten Zahlen \(r_\lambda\) und \(s_1 s_2 \ldots s_\lambda\) ist in \Go{de-F16-s9}{§. 9} direct bewiesen worden. Ist \(l\) der Rang von \(A\) (\Go{de-F16-s1}{§. 1}), so habe ich \(e_{l+\mu} = d_{l+\mu} = 0\) gesetzt. Entsprechend dem eben bewiesenen Satze werde ich, wenn \(l\) den Rang von \(A\) \(\pmod{k}\) bezeichnet, \(s_{l+\mu} = k\) und \(r_{l+\mu} = r_l k^\mu\) setzen.

Aus der Möglichkeit \(A\) auf eine Normalform \(S\) zu reduciren, deren Coefficienten die Elementartheiler von \(A\) \(\pmod{k}\) sind, ergiebt sich, wie \NFolio{F16}{191}in \Go{de-F16-s5}{§. 5}, dass die Uebereinstimmung der Elementartheiler \(\pmod{k}\) die hinreichende Bedingung für die Aequivalenz zweier Formen \(\pmod{k}\) ist. Die Variabeln \(x_\lambda\) der Form \(S\) sind die nämlichen wie die der Form \(F\), gehen also aus den Variabeln \(x_\lambda\) der Form \(A\) durch eine unimodulare Substitution hervor. Daraus folgt:

III. \emph{Zwei Formen, welche \(\pmod{k}\) äquivalent sind, können durch zwei Substitutionen in einander transformirt werden, von deren Determinanten die eine gleich eins, die andere relativ prim zu \(k\) ist.}

Ist der Rang von \(A\) (im Sinne des \Go{de-F16-s1}{§. 1}) gleich \(l\) und der Modul \(k = e_l\), so ist der grösste gemeinsame Divisor \(s_\lambda\) von \(k\) und \(e_\lambda\) gleich \(e_\lambda\). Daraus folgt:

IV. \emph{Haben zwei Formen denselben Rang \(l\) und denselben \(l\)ten Elementartheiler \(k\), und sind sie \(\pmod{k}\) äquivalent, so sind sie absolut äquivalent.}

V. \emph{Haben zwei Formen denselben Rang \(l\) und denselben \(l\)ten Elementartheiler \(k\), und sind sie \(\pmod{k}\) congruent, so sind sie äquivalent.}

Geht die Form \(A\) durch die Substitutionen \Go{de-q-F16-11-2}{(2.)} in \(B\) und diese durch die Substitutionen \Go{de-q-F16-11-4}{(4.)} in \(A\) über, und setzt man
\[\begin{aligned} A_\alpha &= a_{\alpha 1} y_1 + a_{\alpha 2} y_2 + \cdots + a_{\alpha n} y_n, \\ B_\alpha &= b_{\alpha 1} y'_1 + b_{\alpha 2} y'_2 + \cdots + b_{\alpha n} y'_n, \end{aligned}\]
so ist
\[B_\gamma \equiv \sum\limits_{\alpha} p_{\gamma\alpha} A_\alpha, \qquad A_\alpha \equiv \sum\limits_{\gamma} r_{\alpha\gamma} B_\gamma, \tag{7.}\]
\[\FA{q-F16-11-8}\mathopen{}y_\beta \equiv \sum\limits_{\delta} q_{\beta\delta} y'_\delta, \qquad y'_\delta \equiv \sum\limits_{\beta} s_{\delta\beta} y_\beta. \tag{8.}\]
Durch diese Congruenzen wird jedem Werthsysteme \(A_\alpha\) ein Werthsystem \(B_\alpha\) zugeordnet. Zwei congruenten Werthsystemen \(A_\alpha\) entsprechen zwei congruente Werthsysteme \(B_\alpha\) und umgekehrt. Folglich müssen auch zwei incongruenten Werthsystemen \(A_\alpha\) zwei incongruente Werthsysteme \(B_\alpha\) entsprechen. Durch die Formen \(B_\alpha\) können also ebenso viele \(\pmod{k}\) incongruente Zahlensysteme dargestellt werden, wie durch die Formen \(A_\alpha\).

VI. \emph{Sind die Formen \(A\) und \(B\) \(\pmod{k}\) äquivalent, so ist \((A,\penalty300  k) = (B,\penalty300  k)\).}

Sind also \(A\) und \(B\) absolut äquivalent, so ist \((A,\penalty300  k) = (B,\penalty300  k)\). Da z. B. \(A\) der conjugirten Form \(A' = \sum a_{\beta\alpha} x_\alpha y_\beta\) äquivalent ist (\Go{de-F16-s5}{§. 5}), so ist \((A,\penalty300  k) = (A',\penalty300  k)\):

\NFolio{F16}{192}VII. \emph{Die Anzahl der \(\pmod{k}\) incongruenten Zahlensysteme, welche die \(m\) Formen}
\[a_{\alpha 1} y_1 + a_{\alpha 2} y_2 + \cdots + a_{\alpha n} y_n\]
\emph{darstellen können, ist ebenso gross, wie die Anzahl der \(\pmod{k}\) incongruenten Zahlensysteme, welche durch die \(n\) Formen}
\[a_{1\beta} x_1 + a_{2\beta} x_2 + \cdots + a_{m\beta} x_m\]
\emph{darstellbar sind.}

Aus jeder Lösung der Congruenzen \(A_\alpha \equiv 0\) ergiebt sich durch die Formeln \Go{de-q-F16-11-8}{(8.)} eine Lösung der Congruenzen \(B_\alpha \equiv 0\) und umgekehrt. Da zwei congruenten Lösungen des einen Congruenzensystems zwei congruente Lösungen des andern entsprechen, so haben beide Systeme gleich viele Lösungen \(|A,\penalty300  k| = |B,\penalty300  k|\). Ist \(B\) die Normalform, so ist \(B_\lambda = s_\lambda y'_\lambda\), \(B_{l+\mu} = 0\). Die Anzahl der Lösungen dieser Congruenzen ist aber, weil \(k\) durch \(s_\lambda\) theilbar ist, gleich \(s_1 s_2 \ldots s_l k^{n-l}\), oder wenn man \(s_{l+\mu} = k\) setzt, \(s_1 s_2 \ldots s_n = r_n\). Bemerkt man noch, dass man zu den Congruenzen \(A_\alpha \equiv 0\) beliebig viele identische, also zu dem System \(A\) beliebig viele Zeilen von Elementen hinzufügen kann, die durch \(k\) theilbar sind, so kann man den Satz aussprechen:

VIII. \emph{Die Anzahl der incongruenten Lösungen der homogenen linearen Congruenzen}
\[a_{\alpha 1} y_1 + a_{\alpha 2} y_2 + \cdots + a_{\alpha n} y_n \equiv 0 \pmod{k}\]
\emph{ist gleich dem grössten gemeinsamen Divisor der Determinanten \(n\)ten Grades aller mit dem System \(A\) der Coefficienten \(a_{\alpha\beta}\) congruenten Systeme, oder wenn \(d_\lambda\) der grösste gemeinsame Divisor der Determinanten \(\lambda\)ten Grades und \(e_\lambda\) der \(\lambda\)te Elementartheiler von \(A\) und \(s_\lambda\) der grösste gemeinsame Divisor von \(k\) und \(e_\lambda\) ist, gleich dem grössten gemeinsamen Divisor der Zahlen \(k^n\), \(k^{n-1} d_1\), \(k^{n-2} d_2, \ldots d_n\) oder gleich \(s_1 s_2 \ldots s_n\).}

Mittelst der Relation \Go{de-q-F16-10-4}{(4.)}, \Go{de-F16-s10}{§. 10} ergeben sich daraus die verschiedenen in \Go{de-F16-s9}{§. 9} entwickelten Bestimmungen der Zahl \((A, k)\). Die Congruenzen \(s_\lambda y'_\lambda \equiv 0\) besitzen die \(n\) Lösungen
\[y'_1 = 0, \ldots y'_{\beta-1} = 0,\ y'_\beta = \frac{k}{s_\beta},\ y'_{\beta+1} = 0, \ldots y'_n = 0 \qquad (\beta = 1, 2, \ldots n),\] \NFolio{F16}{193}deren Determinante \(\prod \left(\frac{k}{s_\beta}\right) = (A, k)\) ist. Da man nach Satz III. annehmen kann, dass die Substitution \Go{de-q-F16-11-8}{(8.)} unimodular ist, so ergiebt sich daraus wieder der Satz I., \Go{de-F16-s10}{§. 10}. Ist der Rang von \(A\) gleich \(n\) und sind \(e_n\) und \(k\) theilerfremd, so ist \(s_n = 1\), \(s_\beta = 1\), \(r_n = 1\). Da jede Primzahl, welche in \(e_n\) aufgeht, auch in \(d_n\) enthalten ist, so folgt daraus:

IX. \emph{Ein System homogener linearer Congruenzen zwischen \(n\) Unbekannten wird stets und nur dann einzig und allein durch Werthe befriedigt, die congruent Null sind, wenn der grösste gemeinsame Divisor der Determinanten \(n\)ten Grades des Coefficientensystems zum Modul theilerfremd ist.}

Ist aber \(e_n = k\), so ist \(s_\beta = e_\beta\), \(r_\beta = d_\beta\). In Verbindung mit Satz I, \Go{de-F16-s10}{§. 10} und Formel \Go{de-q-F16-9-3}{(3.)}, \Go{de-F16-s9}{§. 9} folgt daraus:

X. \emph{Wenn in einem System homogener linearer Congruenzen zwischen \(n\) Unbekannten der grösste gemeinsame Divisor der Determinanten \(n\)ten Grades gleich \(d\) und derjenige der Determinanten \((n-1)\)ten Grades gleich \(d'\) ist, so haben die Congruenzen in Bezug auf den Modul \(k = \frac{d}{d'}\) genau \(d\) incongruente Lösungen, und besitzen ein System von \(n\) Lösungen, deren Determinante gleich \(\frac{k^n}{d}\) ist.}

Endlich lässt sich der Satz II, \Go{de-F16-s8}{§. 8} auch so aussprechen:

XI. \emph{Damit mehrere homogene lineare Congruenzen zwischen \(n\) Unbekannten durch \(n\) Zahlen befriedigt werden, welche keinen Theiler gemeinsam haben, ist nothwendig und hinreichend, dass der Modul in den \(n\)ten Elementartheiler des Coefficientensystems aufgeht.}

Sind mehrere Lösungen der Congruenzen
\[A_\alpha = a_{\alpha 1} y_1 + a_{\alpha 2} y_2 + \cdots + a_{\alpha n} y_n \equiv 0 \pmod{k}\]
gefunden,\FA{q-F16-11-9}
\[y_1 \equiv b_{1\beta}, \quad y_2 \equiv b_{2\beta}, \cdots y_n \equiv b_{n\beta}, \qquad (\beta = 1, 2, 3, \ldots), \tag{9.}\]
so kann man aus ihnen neue Lösungen\FA{q-F16-11-10}
\[y_1 \equiv \sum b_{1\beta} z_\beta, \quad y_2 \equiv \sum b_{2\beta} z_\beta, \cdots y_n \equiv \sum b_{n\beta} z_\beta \tag{10.}\]
zusammensetzen. Erhält man auf diese Weise alle incongruenten Lösungen, so heisst das System der Lösungen \Go{de-q-F16-11-9}{(9.)} ein \Sperr{Fundamentalsystem}, und \NFolio{F16}{194}die Congruenzen
\[B_\beta = b_{1\beta} x_1 + b_{2\beta} x_2 + \cdots + b_{n\beta} x_n \equiv 0 \pmod{k}\]
werden den Congruenzen \(A_\alpha \equiv 0\) \emph{adjungirt} genannt.

Zwischen den Coefficienten zweier adjungirten Systeme von Congruenzen bestehen die Relationen\FA{q-F16-11-11}
\[a_{\alpha 1} b_{1\beta} + a_{\alpha 2} b_{2\beta} + \cdots + a_{\alpha n} b_{n\beta} \equiv 0. \tag{11.}\]
Ist \(B\) das Coefficientensystem der Formen \(B_\beta\), so ist nach Satz VII. die Anzahl \((B, k)\) der \(\pmod{k}\) incongruenten Zahlensysteme, welche die Formen \(B_\beta\) darstellen können, gleich der Anzahl derer, welche durch die \(n\) Formen \Go{de-q-F16-11-10}{(10.)} der Variabeln \(z_\beta\) darstellbar sind. Diese Formen stellen für alle Werthe der Variabeln \(z_\beta\) Lösungen der Congruenzen \(A_\alpha \equiv 0\) dar. Dieselben besitzen aber \(|A, k|\) incongruente Lösungen. Bilden also die Lösungen \Go{de-q-F16-11-9}{(9.)} ein Fundamentalsystem, so müssen sich durch die Linearformen \Go{de-q-F16-11-10}{(10.)} \((B,\penalty300  k) = |A,\penalty300  k|\) Zahlensysteme darstellen lassen, welche \(\pmod{k}\) incongruent sind. Zufolge der Gleichungen (\Go{de-F16-s10}{§. 10}, \Go{de-q-F16-10-4}{(4.)})
\[|A, k|\ (A, k) = k^n, \quad |B, k|\ (B, k) = k^n \tag{12.}\]
wird daher die nothwendige und hinreichende Bedingung dafür, dass die Lösungen \Go{de-q-F16-11-9}{(9.)} der Congruenzen \(A_\alpha \equiv 0\) ein Fundamentalsystem bilden, durch jede der vier Gleichungen
\[\begin{array}{ll} |A, k| = (B, k), & (A, k) = |B, k|, \\ |A, k|\ |B, k| = k^n, & (A, k)\ (B, k) = k^n \end{array} \tag{13.}\]
ausgedrückt. In Verbindung mit den Relationen \Go{de-q-F16-11-11}{(11.)} folgt aus der Symmetrie dieser Gleichungen, dass die Zahlen
\[x_1 \equiv a_{\alpha 1}, \quad x_2 \equiv a_{\alpha 2}, \cdots x_n \equiv a_{\alpha n} \qquad (\alpha = 1, 2, 3, \ldots)\]
ein Fundamentalsystem von Lösungen der Congruenzen \(B_\beta \equiv 0\) bilden. Sind also die Formen \(B_\beta\) den Formen \(A_\alpha\) adjungirt, so sind auch die Formen \(A_\alpha\) den Formen \(B_\beta\) adjungirt.

\Head{\SecMark{F16-s12}{§ 12. Aequivalenz von Systemen linearer Formen}§. 12. Aequivalenz von Systemen linearer Formen.}
Wenn die \(m\) unabhängigen linearen Formen
\[A_\alpha = a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n \qquad (\alpha = 1, 2, \ldots m)\]
mit ganzzahligen Coefficienten durch die lineare Substitution
\[x_\beta = p_{\beta 1} y_1 + p_{\beta 2} y_2 + \cdots + p_{\beta n} y_n \qquad (\beta = 1, 2, \ldots n) \tag{\(P\).}\] \NFolio{F16}{195}von der Determinante \(\pm 1\), in die \(m\) Formen
\[B_\alpha = b_{\alpha 1} y_1 + b_{\alpha 2} y_2 + \cdots + b_{\alpha n} y_n\]
übergehen, so heissen die beiden Formensysteme \emph{äquivalent.} Durch die inverse Substitution
\[y_\beta = q_{\beta 1} x_1 + q_{\beta 2} x_2 + \cdots + q_{\beta n} x_n \tag{\(Q\).}\]
gehen dann die Formen \(B_\alpha\) in die Formen \(A_\alpha\) über, und es bestehen die Gleichungen\FA{q-F16-12-1}
\[b_{\alpha\beta} = a_{\alpha 1} p_{1\beta} + a_{\alpha 2} p_{2\beta} + \cdots + a_{\alpha n} p_{n\beta}, \tag{1.}\]
\[\FA{q-F16-12-2}\mathopen{}a_{\alpha\beta} = b_{\alpha 1} q_{1\beta} + b_{\alpha 2} q_{2\beta} + \cdots + b_{\alpha n} q_{n\beta}. \tag{2.}\]
Das System \(B\) der Coefficienten \(b_{\alpha\beta}\) ist also aus den Systemen \(A\) und \(P\) der Coefficienten \(a_{\alpha\beta}\) und \(p_{\alpha\beta}\) zusammengesetzt, und das System \(A\) aus \(B\) und \(Q\). Sind die \(m\) Formen \(A_\alpha\) den \(m\) Formen \(B_\alpha\) äquivalent, so sind auch irgend \(\mu\) der Formen \(A_\alpha\) den entsprechenden \(\mu\) Formen \(B_\alpha\) äquivalent. Sind \(A'\) und \(B'\) die Systeme der Coefficienten dieser zwei Mal \(\mu\) Formen, so ist jede Determinante \(\mu\)ten Grades von \(B'\) eine lineare Verbindung der Determinanten \(\mu\)ten Grades von \(A'\) und umgekehrt. Folglich ist der grösste gemeinsame Divisor der Determinanten \(\mu\)ten Grades von \(A'\) gleich dem der Determinanten \(\mu\)ten Grades von \(B'\). Die Gesammtheit dieser Bedingungen ist aber noch nicht hinreichend, damit die Formen \(A_\alpha\) und \(B_\alpha\) äquivalent seien, wie schon das Beispiel \(m = n = 2\), \(A_1 = ax\), \(A_2 = bx + cx'\) zeigt (vgl. \emph{Gauss,} D. A. 206).

Bezeichnet man das Coefficientensystem
\[a_{\alpha 1}, \cdots a_{\alpha n}, b_{\alpha 1}, \cdots b_{\alpha n} \qquad (\alpha = 1, 2, \ldots m)\]
mit \(D\), so lässt sich jede Determinante \(m\)ten Grades von \(D\) als eine lineare Verbindung von Determinanten \(m\)ten Grades von \(A\) [oder \(B\)] darstellen. Da ferner das System \(A\) [oder \(B\)] einen Theil von \(D\) bildet, so muss der grösste gemeinsame Divisor \(h\) der Determinanten \(m\)ten Grades in dem System \(D\) ebenso gross sein, wie in \(A\) [oder \(B\)]. Ich behaupte nun:

I. \emph{Damit die Formensysteme \(A_\alpha\) und \(B_\alpha\) äquivalent seien, ist nothwendig und hinreichend, dass der grösste gemeinsame Divisor der Determinanten \(m\)ten Grades in den drei Systemen \(A\), \(B\) und \(D\) den nämlichen Werth habe.}

\NFolio{F16}{196}Mit andern Worten (\Go{de-F16-s9}{§. 9}, III):

II. \emph{Damit die Formensysteme \(A_\alpha\) und \(B_\alpha\) äquivalent seien, ist nothwendig und hinreichend, dass \((A,\penalty300  B) = (B,\penalty300  A) = 1\) sei.}

Zu den \(m\) Zeilen des Systems \(A\) kann man \(n - m\) Zeilen von je \(n\) Elementen \(a_{\nu\beta}\) \((\nu = m + 1,\penalty300  \ldots n;\ \beta = 1,\penalty300  \ldots n)\) und zu den \(m\) Zeilen von \(B\) noch \(n - m\) Zeilen \(b_{\nu\beta}\) so hinzufügen, dass die Determinanten \(n\)ten Grades \(|a_{\alpha\beta}|\) und \(|b_{\alpha\beta}|\) gleich \(h\) werden (\Go{de-F16-s8}{§. 8}, VI). Wenn sich nun durch Auflösung der \(n\) Gleichungen\FA{q-F16-12-3}
\[a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n = b_{\alpha 1} y_1 + b_{\alpha 2} y_2 + \cdots + b_{\alpha n} y_n \tag{3.}\]
die Gleichungen\FA{q-F16-12-4}
\[x_\beta = p_{\beta 1} y_1 + p_{\beta 2} y_2 + \cdots + p_{\beta n} y_n \tag{4.}\]
ergeben, so ist die Determinante \(|p_{\alpha\beta}|\) gleich dem Quotienten der beiden Determinanten \(|a_{\alpha\beta}|\) und \(|b_{\alpha\beta}|\), also gleich 1. Setzt man ferner
\[r_{\alpha\beta} = |a_{\gamma 1}, \cdots a_{\gamma, \alpha - 1}, b_{\gamma\beta}, a_{\gamma, \alpha + 1}, \cdots a_{\gamma n}|,\]
so ist \(h p_{\alpha\beta} = r_{\alpha\beta}\). Nun ist aber \(r_{\alpha\beta}\) eine homogene lineare Function von Determinanten \(m\)ten Grades des Systems \(D\), also durch \(h\) theilbar, und mithin sind die Substitutionscoefficienten \(p_{\alpha\beta}\) sämmtlich ganze Zahlen. Endlich ist leicht zu sehen, dass auf dem angegebenen Wege die allgemeinste unimodulare Substitution gefunden wird, welche die Formen \(A_\alpha\) in die Formen \(B_\alpha\) transformirt.

Wenn eine Aequivalenzbedingung auf die Form \(i = j\) gebracht werden kann, wo \(i\) eine in bestimmter Weise eindeutig aus den Zahlen \(a_{\alpha\beta}\) und \(j\) die auf die nämliche Weise aus den Zahlen \(b_{\alpha\beta}\) berechnete Grösse bezeichnet, so heisst \(i\) eine \emph{Invariante} der Formen \(A_\alpha\). Die oben aufgestellten erforderlichen und genügenden Aequivalenzbedingungen sind nun in so fern unvortheilhaft, als sie nicht die Form \(i = j\) haben. Es fragt sich also, ob es möglich ist, ein System von nothwendigen und hinreichenden Aequivalenzbedingungen von der Form \(i = j\) zu ermitteln, d. h. ein vollständiges System von Invarianten der Formen \(A_\alpha\) aufzustellen.

Ist \(k\) irgend eine Zahl, so muss jede Lösung der \(n\) linearen Congruenzen\FA{q-F16-12-5}
\[a_{1\beta} z_1 + a_{2\beta} z_2 + \cdots + a_{m\beta} z_m \equiv 0 \pmod{k} \qquad (\beta = 1, 2, \ldots n) \tag{5.}\] \NFolio{F16}{197}zufolge der Gleichungen \Go{de-q-F16-12-1}{(1.)} auch den Congruenzen\FA{q-F16-12-6}
\[b_{1\beta} z_1 + b_{2\beta} z_2 + \cdots + b_{m\beta} z_m \equiv 0 \pmod{k} \tag{6.}\]
genügen, und jede Lösung der letzteren den Gleichungen \Go{de-q-F16-12-2}{(2.)} zufolge auch den ersteren. Man kann nun auf verschiedene Weisen solche Systeme von Congruenzen aufstellen, dass, wenn für sie die obige Bedingung erfüllt ist, auch stets die Formensysteme \(A_\alpha\) und \(B_\alpha\) äquivalent sein müssen. Ich will hier drei solche Systeme von Congruenzen angeben, das eine aus homogenen, die beiden andern aus nicht homogenen Congruenzen bestehend, welche in dem zweiten direct, in dem dritten nur die einen nach den andern aufgestellt werden können.

III. \emph{Damit die Formensysteme \(A_\alpha\) und \(B_\alpha\) äquivalent seien, ist nothwendig und hinreichend, dass ihre Coefficientensysteme den nämlichen \(m\)ten Elementartheiler \(k\) haben, und dass die Gesammtheit der (incongruenten) Lösungen der Congruenzen \Go{de-q-F16-12-5}{(5.)} mit der Gesammtheit derer der Congruenzen \Go{de-q-F16-12-6}{(6.)} übereinstimme.}

Die Anzahl der Lösungen der Congruenzen \Go{de-q-F16-12-5}{(5.)} [oder \Go{de-q-F16-12-6}{(6.)}] ist nach \Go{de-F16-s11}{§. 11}, X. gleich dem grössten gemeinsamen Divisor \(h\) \([h']\) der Determinanten \(m\)ten Grades des Systems \(A\) \([B]\). Wenn also die Lösungen der Congruenzen \Go{de-q-F16-12-5}{(5.)} und \Go{de-q-F16-12-6}{(6.)} der Reihe nach übereinstimmen, so muss auch \(h = h'\) sein. Nach \Go{de-F16-s11}{§. 11}, X. besitzen die Congruenzen \Go{de-q-F16-12-5}{(5.)} ein System von \(m\) Lösungen
\[z_1 = g_{\alpha 1}, z_2 = g_{\alpha 2}, \cdots z_m = g_{\alpha m},\]
dessen Determinante gleich \((A, k) = \frac{k^m}{h}\) ist. Man wähle nun ganz wie oben die Zahlen \(a_{\nu\beta}\) und \(b_{\nu\beta}\) so, dass die Determinanten \(n\)ten Grades \(|a_{\alpha\beta}| = |b_{\alpha\beta}| = h\) sind, und bestimme die Substitution \Go{de-q-F16-12-4}{(4.)} durch Auflösung der linearen Gleichungen \Go{de-q-F16-12-3}{(3.)}. Um dann zu zeigen, dass die Substitutionscoefficienten \(p_{\alpha\beta} = \frac{r_{\alpha\beta}}{h}\) ganze Zahlen sind, multiplicire ich die Determinante
\[\begin{vmatrix} g_{11} & \cdots & g_{1m} & 0 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ g_{m1} & \cdots & g_{mm} & 0 & \cdots & 0 \\ 0 & \cdots & 0 & 1 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \cdots & 0 & 0 & \cdots & 1 \end{vmatrix} = \frac{k^m}{h}\] \NFolio{F16}{198}mit der Determinante \(r_{\alpha\beta}\). In dem Producte ist das \(\nu\)te Element der \(\mu\)ten Zeile \((\mu \leq m)\)
\[g_{\mu 1}a_{1\nu} + g_{\mu 2}a_{2\nu} + \cdots + g_{\mu m}a_{m\nu},\]
oder wenn \(\nu = \alpha\) ist,
\[g_{\mu 1}b_{1\beta} + g_{\mu 2}b_{2\beta} + \cdots + g_{\mu m}b_{m\beta}.\]
Da diese Zahlen nach der Annahme sämmtlich durch \(k\) theilbar sind, so muss die betreffende Determinante, deren Werth \(r_{\alpha\beta}\frac{k^m}{h}\) ist, durch \(k^m\) und folglich \(r_{\alpha\beta}\) durch \(h\) theilbar sein.

Sei, um zu dem \Sperr{zweiten} Congruenzensystem überzugehen, \(h_\lambda\) der grösste gemeinsame Divisor der Determinanten \(\lambda\)ten Grades, die sich aus den ersten \(\lambda\) Zeilen des Systems \(A\) bilden lassen, und sei \(H_\mu\) das Elementensystem
\[\begin{array}{llll} a_{11} & a_{12} & \cdots & a_{1n} \\ a_{21}h_1 & a_{22}h_1 & \cdots & a_{2n}h_1 \\ a_{31}h_2 & a_{32}h_2 & \cdots & a_{3n}h_2 \\ \dots & \dots & \dots & \dots \\ a_{\mu 1}h_{\mu-1} & a_{\mu 2}h_{\mu-1} & \cdots & a_{\mu n}h_{\mu-1}. \end{array}\]
Da \(h_\lambda\) durch \(h_{\lambda-1}\) theilbar ist, so haben alle Elemente desselben den Divisor \(h_1\), und die Elemente der ersten Zeile keinen grössern Divisor gemeinsam; alle Determinanten zweiten Grades den Divisor \(h_1h_2 = g_2\) und die aus den Elementen der beiden ersten Zeilen gebildeten keinen grösseren Divisor gemeinsam. Betrachten wir allgemein eine Determinante \(\lambda\)ten Grades, gebildet aus den Elementen der Zeilen \(\varrho_1,\penalty300  \varrho_2,\penalty300  \ldots \varrho_\lambda\) \((\varrho_1 < \varrho_2 \ldots < \varrho_\lambda \leq \mu)\). Ist \(\varrho_1 > 1\), so enthält sie den Factor \(h_{\varrho_1-1}h_{\varrho_2-1} \ldots h_{\varrho_\lambda-1}\), ist also durch \(h_1h_2 \ldots h_\lambda = g_\lambda\) theilbar. Ist aber \(\varrho_1 = 1, \ldots \varrho_\varkappa = \varkappa\), \(\varrho_{\varkappa+1} > \varkappa+1\), so ist die betreffende Determinante nach Absonderung des Factors \(h_1h_2 \ldots h_{\varkappa-1}h_{\varrho_{\varkappa+1}-1} \ldots h_{\varrho_\lambda-1}\) eine homogene lineare Function von Determinanten \(\varkappa\)ten Grades, die aus den Elementen der \(\varkappa\) ersten Zeilen von \(A\) gebildet sind, also durch \(h_\varkappa\) theilbar. Mithin ist die Determinante durch \(h_1h_2 \ldots h_{\varkappa-1}h_\varkappa h_{\varkappa+1} \ldots h_\lambda = g_\lambda\) theilbar. Endlich haben die Determinanten \(\lambda\)ten Grades, die sich aus den Elementen der \(\lambda\) ersten Zeilen bilden lassen, keinen \NFolio{F16}{199}grösseren Divisor als \(g_\lambda\) gemeinsam. Daher ist \(\frac{g_\lambda}{g_{\lambda-1}} = h_\lambda\) der \(\lambda\)te Elementartheiler des Systems \(H_\mu\). Nun ist, wenn \(s_\alpha\) den grössten gemeinsamen Divisor von \(k\) und dem \(\alpha\)ten Elementartheiler \(e_\alpha\) des Systems \(A\) bezeichnet \((A, k) = \prod\left(\frac{k}{s_\alpha}\right)\). Folglich ist
\[\begin{aligned} (H_\mu, h_\mu) &= \frac{h_\mu}{h_1}\frac{h_\mu}{h_2} \cdots \frac{h_\mu}{h_{\mu-1}}\frac{h_\mu}{h_\mu}, \\ (H_{\mu-1}, h_\mu) &= \frac{h_\mu}{h_1}\frac{h_\mu}{h_2} \cdots \frac{h_\mu}{h_{\mu-1}}, \end{aligned}\]
also
\[(H_\mu, h_\mu) = (H_{\mu-1}, h_\mu).\]
Mithin sind nach \Go{de-F16-s10}{§. 10}, III die linearen Congruenzen
\[a_{1\beta}z_1 + a_{2\beta}h_1z_2 + \cdots + a_{\mu-1,\beta}h_{\mu-2}z_{\mu-1} + a_{\mu\beta}h_{\mu-1} \equiv 0 \pmod{h_\mu} \qquad (\beta = 1, 2, \ldots n) \tag{7.}\]
mit einander verträglich. Sei\FA{q-F16-12-8}
\[z_1 = h_{\mu 1}, \quad z_2 = h_{\mu 2}, \cdots z_{\mu-1} = h_{\mu,\mu-1} \tag{8.}\]
irgend eine Lösung derselben. Wenn dann \(h_\mu\) \((\mu = 1,\penalty300  2,\penalty300  \ldots m)\) auch der grösste gemeinsame Divisor der Determinanten \(\mu\)ten Grades ist, die sich aus den Elementen der \(\mu\) ersten Zeilen des Systems \(B\) bilden lassen, und die Zahlen \Go{de-q-F16-12-8}{(8.)} auch den Congruenzen
\[b_{1\beta}z_1 + b_{2\beta}h_1z_2 + \cdots + b_{\mu-1,\beta}h_{\mu-2}z_{\mu-1} + b_{\mu\beta}h_{\mu-1} \equiv 0 \pmod{h_\mu} \tag{9.}\]
genügen, so sind die Formensysteme \(A_\alpha\) und \(B_\alpha\) äquivalent.

Um dies zu beweisen, verfahren wir genau so wie oben. Multiplicirt man dann die Determinante
\[\begin{vmatrix} 1 & 0 & 0 & \cdots & 0 & 0 & \cdots & 0 \\ h_{21} & h_1 & 0 & \cdots & 0 & 0 & \cdots & 0 \\ h_{31} & h_1h_{32} & h_2 & \cdots & 0 & 0 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ h_{m1} & h_1h_{m2} & h_2h_{m3} & \cdots & h_{m-1} & 0 & \cdots & 0 \\ 0 & 0 & 0 & \cdots & 0 & 1 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & 0 & 0 & \cdots & 0 & 0 & \cdots & 1 \end{vmatrix} = h_1h_2 \ldots h_{m-1}\]
mit \(r_{\alpha\beta}\), so ist das \(\nu\)te Element der \(\mu\)ten Zeile \((\mu \leq m)\)\NFolio{F16}{200}
\[h_{\mu 1}a_{1\nu} + h_1h_{\mu 2}a_{2\nu} + h_2h_{\mu 3}a_{3\nu} + \cdots + h_{\mu-2}h_{\mu,\mu-1}a_{\mu-1,\nu} + h_{\mu-1}a_{\mu\nu}\]
oder für \(\nu = \alpha\)
\[h_{\mu 1}b_{1\beta} + h_1h_{\mu 2}b_{2\beta} + h_2h_{\mu 3}b_{3\beta} + \cdots + h_{\mu-2}h_{\mu,\mu-1}b_{\mu-1,\beta} + h_{\mu-1}b_{\mu\beta}.\]
Die Elemente der \(\mu\)ten Zeile sind also sämmtlich durch \(h_\mu\) theilbar, mithin die ganze Determinante, deren Werth \(r_{\alpha\beta}h_1h_2 \ldots h_{m-1}\) ist, durch \(h_1h_2 \ldots h_m\), und folglich \(r_{\alpha\beta}\) durch \(h_m = h\).

Das \Sperr{dritte} System von Congruenzen, zu welchem ich mich jetzt wende, werde ich dazu benutzen, jedes der beiden gegebenen Formensysteme auf ein drittes zu reduciren, dessen Coefficienten sämmtlich Invarianten sind. Ist \(\frac{h_\lambda}{h_{\lambda-1}} = k_\lambda\), und \(a_{1\beta} = k_1c_{1\beta}\), so haben die \(n\) Zahlen \(c_{1\beta}\) keinen Divisor gemeinsam und die Determinanten zweiten Grades des Systems \(c_{1\beta}\), \(a_{2\beta}\) den grössten gemeinsamen Divisor \(k_2\). Nach \Go{de-F16-s10}{§. 10}, IV haben daher die Congruenzen
\[c_{1\beta}z \equiv a_{2\beta} \pmod{k_2} \tag{10.}\]
eine und nur eine Lösung \(z \equiv k_{21} \pmod{k_2}\), wo \(k_{21}\) positiv und \(< k_2\) sein mag. Setzt man nun
\[a_{2\beta} - k_{21}c_{1\beta} = k_2c_{2\beta},\]
so haben die Determinanten zweiten Grades des Systems \(c_{1\beta}\), \(c_{2\beta}\) keinen Divisor gemeinsam und die Determinanten dritten Grades des Systems \(c_{1\beta}\), \(c_{2\beta}\), \(a_{3\beta}\) den grössten gemeinsamen Divisor \(k_3\). Folglich haben die Congruenzen
\[c_{1\beta}z + c_{2\beta}z' \equiv a_{3\beta} \pmod{k_3} \tag{11.}\]
eine und nur eine Lösung \(z \equiv k_{31}\), \(z' \equiv k_{32} \pmod{k_3}\), wo \(k_{31}\) und \(k_{32}\) positiv und \(< k_3\) seien. Setzt man dann
\[a_{3\beta} - k_{31}c_{1\beta} - k_{32}c_{2\beta} = k_3c_{3\beta},\]
so haben die Determinanten dritten Grades des Systems \(c_{1\beta}\), \(c_{2\beta}\), \(c_{3\beta}\) keinen Divisor gemeinsam und die Determinanten vierten Grades des Systems \(c_{1\beta}\), \(c_{2\beta}\), \(c_{3\beta}\), \(a_{4\beta}\) den grössten gemeinsamen Divisor \(k_4\). Folglich haben die Congruenzen
\[c_{1\beta}z + c_{2\beta}z' + c_{3\beta}z'' \equiv a_{4\beta} \pmod{k_4} \tag{12.}\]
eine und nur eine Lösung \(z \equiv k_{41}\), \(z' \equiv k_{42}\), \(z'' \equiv k_{43}\), u. s. w.

\NFolio{F16}{201}Auf diese Weise gelangt man zu den Gleichungen
\[a_{\alpha\beta} = k_{\alpha 1}c_{1\beta} + k_{\alpha 2}c_{2\beta} + \cdots + k_{\alpha,\alpha-1}c_{\alpha-1,\beta} + k_\alpha c_{\alpha\beta} \qquad (\alpha = 1, \ldots m; \; \beta = 1, \ldots n), \tag{13.}\]
wo die Determinanten \(m\)ten Grades des Systems \(c_{1\beta},\penalty300  c_{2\beta},\penalty300  \ldots c_{m\beta}\) keinen Divisor gemeinsam haben. Nach \Go{de-F16-s8}{§. 8}, VI kann man daher \(n - m\) Reihen von je \(n\) Elementen \(c_{m+1,\beta},\penalty300  \ldots c_{n\beta}\) so bestimmen, dass die Determinante \(n\)ten Grades \(|c_{\alpha\beta}| = 1\) wird. Durch die Substitution
\[c_{\alpha 1}x_1 + c_{\alpha 2}x_2 + \cdots + c_{\alpha n}x_n = u_\alpha \qquad (\alpha = 1, 2, \ldots n) \tag{14.}\]
gehen dann die Formen \(A_\alpha\) in
\[K_\alpha = k_{\alpha 1}u_1 + k_{\alpha 2}u_2 + \cdots + k_{\alpha,\alpha-1}u_{\alpha-1} + k_\alpha u_\alpha \qquad (\alpha = 1, 2, \ldots m) \tag{15.}\]
über. Ein System von \(m\) unabhängigen Linearformen kann also auf ein anderes reducirt werden, in welchem \(k_{\alpha\alpha}\) positiv und von Null verschieden, und falls \(\beta > \alpha\) ist, \(k_{\alpha\beta} = 0\), falls \(\beta < \alpha\) ist, \(k_{\alpha\beta}\) nicht negativ und \(< k_{\alpha\alpha}\) ist.

Sind die \(m\) Formen \(K_\alpha\) den \(m\) Formen
\[L_\alpha = l_{\alpha 1}v_1 + l_{\alpha 2}v_2 + \cdots + l_{\alpha,\alpha-1}v_{\alpha-1} + l_\alpha v_\alpha\]
äquivalent, so muss der grösste gemeinsame Divisor der Determinanten \(\lambda\)ten Grades, die sich aus den Elementen der \(\lambda\) ersten Zeilen bilden lassen, für beide Formensysteme derselbe, also \(k_1k_2 \ldots k_\lambda = l_1l_2 \ldots l_\lambda\) und mithin \(k_\lambda = l_\lambda\) sein. Aus der Gleichung \(k_1u_1 = k_1v_1\) folgt daher \(u_1 = v_1\); mithin aus der Gleichung
\[k_{21}u_1 + k_2u_2 = l_{21}u_1 + k_2v_2,\]
wenn man der Variabeln \(u_1\) den Werth 1 ertheilt, \(k_{21} \equiv l_{21} \pmod{k_2}\), also wenn auch \(l_{21}\) zwischen 0 und \(l_2\) liegt, \(k_{21} = l_{21}\), und daher der obigen Gleichung zufolge \(u_2 = v_2\). Aus der Gleichung
\[k_{31}u_1 + k_{32}u_2 + k_3u_3 = l_{31}u_1 + l_{32}u_2 + k_3v_3\]
folgt ebenso, indem man \(u_1 = 1\), \(u_2 = 0\) setzt, \(k_{31} = l_{31}\), und indem man \(u_1 = 0\), \(u_2 = 1\) setzt, \(k_{32} = l_{32}\), und daher \(u_3 = v_3\), u. s. w. Zwei \emph{reducirte Formensysteme} können also nicht äquivalent sein, ohne in den Coefficienten übereinzustimmen. Folglich bilden die Moduln \(k_\alpha\) und die Congruenzwurzeln \(k_{\alpha\beta}\) ein vollständiges System von Invarianten der Formen \(A_\alpha\), und \NFolio{F16}{202}diese Invarianten sind in so fern unabhängig, als sie nur gewissen Ungleichheitsbedingungen zu genügen haben, sonst aber beliebig angenommen werden können.

\Head{\SecMark{F16-s13}{§ 13. Aequivalenz von Schaaren bilinearer Formen}§. 13. Aequivalenz von Schaaren bilinearer Formen.}
Die Sätze, welche ich über Systeme \(A\) entwickelt habe, deren Elemente \(a_{\alpha\beta}\) ganze Zahlen sind, gelten auch für solche, deren Elemente ganze Functionen eines Parameters \(r\) sind. Zwei bilineare Formen \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) und \(B = \sum b_{\alpha\beta} x_\alpha y_\beta\) heissen äquivalent, wenn sie durch Substitutionen in einander übergeführt werden können, deren Coefficienten ganze Functionen von \(r\) sind, und deren Determinanten von \(r\) unabhängig und von Null verschieden sind. Damit zwei Formen äquivalent seien, ist nothwendig und hinreichend, dass sie dieselben Elementartheiler, also auch denselben Rang besitzen. Ist \(d_\lambda\) der grösste gemeinsame Divisor der Determinanten \(\lambda\)ten Grades von \(A\), so sind nicht nur die Quotienten \(\frac{d_\lambda}{d_{\lambda-1}} = e_\lambda\), sondern auch die Quotienten \(\frac{e_\lambda}{e_{\lambda-1}} = f_\lambda\) ganze Functionen. Ist \(l\) der Rang und \(e_\lambda\) der \(\lambda\)te Elementartheiler von \(A\), so lässt sich diese Form in \(F = e_1 x_1 y_1 + e_2 x_2 y_2 + \cdots + e_l x_l y_l\) transformiren, welche die Reducirte von \(A\) heisst. Sind zwei alternirende Formen äquivalent, so können sie durch cogrediente Substitutionen in einander transformirt werden. In einer alternirenden Form ist der \(2\lambda\)te Elementartheiler dem \((2\lambda-1)\)ten gleich, der Rang eine gerade Zahl, der grösste gemeinsame Divisor der Determinanten \(2\lambda\)ten Grades ein Quadrat.

Die Coefficienten der Substitutionen, welche zwei äquivalente Formen in einander transformiren, werden durch rationale Operationen aus den Coefficienten der Formen gefunden. Sind daher die Coefficienten der einzelnen Potenzen von \(r\) in den ganzen Functionen \(a_{\alpha\beta}\) und \(b_{\alpha\beta}\) algebraische Zahlen eines gewissen Körpers, so kann man \(A\) durch Substitutionen in \(B\) transformiren, deren Coefficienten demselben Körper angehören. Die Potenzen der irreductibeln Factoren, in welche sich \(e_\lambda\) zerlegen lässt, heissen die einfachen Elementartheiler von \(A\). Unter allen Umständen, d. h. auch wenn die Coefficienten der einzelnen Potenzen von \(r\) in \NFolio{F16}{203}\(a_{\alpha\beta}\) keine algebraischen Zahlen sind, kann man die Potenzen der verschiedenen Linearfactoren, deren Product \(e_\lambda\) ist, die einfachen Elementartheiler von \(A\) nennen. Die einfachen Elementartheiler einer zerlegbaren Form sind die der einzelnen Theile zusammengenommen.

Sind die Coefficienten der Form \(A\) ganze Functionen vom Grade \(\alpha\), so soll \(\alpha\) der Grad der Form \(A\) genannt werden. Eine Form \(\alpha\)ten Grades kann auf die Gestalt \(A = A_0 r^\alpha + A_1 r^{\alpha-1} + \cdots + A_\alpha\) gebracht werden, wo die bilinearen Formen \(A_\varkappa\) den Parameter \(r\) nicht enthalten, und die Coefficienten von \(A_0\) nicht sämmtlich verschwinden. Ich nehme jetzt an, dass die Anzahl \(m\) der Variabeln \(x_\alpha\) der Anzahl \(n\) der Variabeln \(y_\beta\) gleich ist. Wenn dann \(B = B_0 r^\beta + B_1 r^{\beta-1} + \cdots + B_\beta\) eine Form \(\beta\)ten Grades ist und die Determinante \(n\)ten Grades der Form \(B_0\) nicht verschwindet, so ist das (symbolische) Product \(AB = A_0 B_0 r^{\alpha+\beta} + (A_0 B_1 + A_1 B_0) r^{\alpha+\beta-1} + \cdots\) genau vom Grade \(\alpha + \beta\). Denn da die Determinante von \(B_0\) nicht verschwindet, so kann nicht \(A_0 B_0 = 0\) sein, ohne dass \(A_0 = 0\) wäre (\emph{Fr.} \Go{de-F12-s2}{§. 2}, I). Allgemeiner ist der Grad von \(ABC\) gleich der Summe der Grade von \(A\), \(B\) und \(C\), wenn in zwei der Factoren, z. B. in \(A\) und \(C\) die Determinanten der Formen, welche mit den höchsten Potenzen von \(r\) multiplicirt sind, nicht verschwinden. Ferner gilt der Satz:

I. \emph{Sind die bilinearen Formen \(A\) und \(B\) in Bezug auf den Parameter \(r\) von den Graden \(\alpha\) und \(\beta \leq \alpha\), und ist die Determinante der Form, welche den Coefficienten von \(r^\beta\) in \(B\) bildet, von Null verschieden, so giebt es eine und nur eine Form \(Q\) vom Grade \(\alpha - \beta\) und eine Form \(C\) von niedrigerem als dem \(\beta\)ten Grade, welche der Gleichung}
\[A = QB + C \text{ \emph{oder} } A = BQ + C\]
\emph{Genüge leisten.}

Ist \(\gamma = \alpha - \beta\), so ist die Form \(Q = Q_0 r^\gamma + Q_1 r^{\gamma-1} + \cdots + Q_\gamma\) so zu bestimmen, dass der Grad der Form \(A - QB = C\) kleiner als \(\beta\) wird. Daher muss
\[\begin{aligned} &A_0 = Q_0 B_0,\ A_1 = Q_1 B_0 + Q_0 B_1,\ A_2 = Q_2 B_0 + Q_1 B_1 + Q_0 B_2, \ldots \\ &A_\gamma = Q_\gamma B_0 + Q_{\gamma-1} B_1 + \cdots + Q_0 B_\gamma \end{aligned}\]
sein. Da die Determinante von \(B_0\) nicht verschwindet, so ergiebt sich aus diesen Gleichungen successive
\[Q_0 = A_0 B_0^{-1},\ Q_1 = (A_1 - Q_0 B_1) B_0^{-1} = A_1 B_0^{-1} - A_0 B_0^{-1} B_1 B_0^{-1}, \text{ u. s. w.}\]

\NFolio{F16}{204}Ganz analog findet man die Formen \(Q\) und \(C\), welche die Gleichung \(A = BQ + C\) befriedigen.

Seien nun \(A = A_0 r + A_1\) und \(B = B_0 r + B_1\) zwei Formen, die in Bezug auf \(r\) vom ersten Grade sind, und in denen die Determinanten von \(A_0\) und \(B_0\) nicht verschwinden. Dann ist der Rang von \(A\), wie von \(B\) gleich \(n\). Besitzen ferner beide Formen dieselben Elementartheiler, so sind sie äquivalent, und es können durch rationale Operationen zwei Substitutionen \(P_0\), \(Q_0\) so bestimmt werden, dass
\[P_0 A Q_0 = B\]
wird. Die Coefficienten von \(P_0\) und \(Q_0\) sind ganze Functionen von \(r\), ihre Determinanten aber sind von \(r\) unabhängig und von Null verschieden. Daher sind auch die Coefficienten der inversen Substitutionen
\[P_0^{-1} = R_0, \quad Q_0^{-1} = S_0\]
ganze Functionen von \(r\), und es bestehen die Gleichungen
\[P_0 A = B S_0, \quad A Q_0 = R_0 B.\]
Man bestimme nun die Formen \(P,\penalty300  P_1,\penalty300  \ldots S,\penalty300  S_1\) so, dass
\[\begin{aligned} &P_0 = B P_1 + P, \quad Q_0 = Q_1 B + Q, \\ &R_0 = A R_1 + R, \quad S_0 = S_1 A + S \end{aligned}\]
ist, und dass der Grad z. B. von \(R\) kleiner ist, als der von \(A\), also weil \(A\) und \(B\) vom ersten Grade sind, dass \(P,\penalty300  Q,\penalty300  R,\penalty300  S\) den Parameter \(r\) nicht enthalten. Dann ist
\[\begin{gathered} P_0 A = B S_0 = B P_1 A + P A = B S_1 A + B S, \\ B (P_1 - S_1) A = B S - P A. \end{gathered}\]
Wäre nun \(P_1 - S_1\) nicht Null, so wäre der Grad der linken Seite wenigstens gleich 2, während die rechte Seite nur vom ersten Grade sein kann. Daher muss \(P_1 = S_1\) und\FA{q-F16-13-1}
\[BS = PA \tag{1.}\]
sein. Die reciproke Form \(S_0\) von \(Q_0\) ist durch die Gleichung
\[Q_0 S_0 = E = x_1 y_1 + x_2 y_2 + \cdots + x_n y_n\]
definirt. Demnach ist
\[E = Q_0 S_1 A + Q_0 S = Q_0 S_1 A + Q_1 B S + Q S\] \NFolio{F16}{205}oder nach Gleichung \Go{de-q-F16-13-1}{(1.)}
\[E - QS = Q_0 S_1 A + Q_1 P A = (Q_0 S_1 + Q_1 P) A.\]
Wäre nun \(Q_0 S_1 + Q_1 P\) nicht Null, so wäre die rechte Seite mindestens vom ersten Grade, während die linke von \(r\) unabhängig ist. Mithin ist\FA{q-F16-13-2}
\[QS = E. \tag{2.}\]
\(S\) ist also die reciproke Form von \(Q\) und beider Determinanten sind von Null verschieden, weil ihr Product gleich eins, der Determinante von \(E_1\)\Sic{f154} ist. Aus den Gleichungen \Go{de-q-F16-13-1}{(1.)} und \Go{de-q-F16-13-2}{(2.)} ergiebt sich
\[PAQ = B, \tag{3.}\]
und weil die Determinante von \(B\) nicht verschwindet, so kann auch die von \(P\) nicht Null sein.

II. \emph{Wenn zwei Formen von nicht verschwindender Determinante, welche einen Parameter im ersten Grade enthalten, dieselben Elementartheiler besitzen, so können sie durch Substitutionen in einander transformirt werden, deren Coefficienten von dem Parameter unabhängig sind\Rem{4}.}

Dies ist der in der Einleitung besprochene Satz des Herrn \emph{Weierstrass} über die Aequivalenz von Schaaren bilinearer Formen. Sind \(A\) und \(B\) alternirende Formen, so kann man sie durch cogrediente Substitutionen in einander transformiren, also wenn man die conjugirte Form irgend einer Form \(C\) mit \(C'\) bezeichnet, \(Q_0 = P'_0\) voraussetzen (\emph{Fr.} S. 22). Vertauscht man dann in der Gleichung \(P_0 = B P_1 + P\) die Variabeln \(x_\alpha\), \(y_\alpha\) mit einander, so erhält man
\[P'_0 = P'_1 (-B) + P' = (-P'_1) B + P' = Q_0 = Q_1 B + Q\]
und daher \(Q_1 = -P'_1\) und \(Q = P'\). Wenn also zwei Schaaren alternirender Formen, deren Determinanten nicht verschwinden, dieselben Elementartheiler besitzen, so können sie durch cogrediente, von \(r\) unabhängige Substitutionen in einander transformirt werden.

Es fragt sich noch, ob es Formen ersten Grades giebt, welche beliebig vorgeschriebene Elementartheiler besitzen. Die Form
\[R = (r - a) (x_1 y_1 + \cdots + x_\varepsilon y_\varepsilon) - (x_1 y_2 + \cdots + x_{\varepsilon-1} y_\varepsilon)\]
hat die Determinante \(\varepsilon\)ten Grades \((r - a)^\varepsilon\). Von ihren Determinanten \((\varepsilon-1)\)ten Grades ist eine gleich 1, nämlich die der Form \(x_1 y_2 + \cdots + x_{\varepsilon-1} y_\varepsilon\). \NFolio{F16}{206}Daher hat \(R\) nur den einen Elementartheiler \((r-a)^{\varepsilon}\). Ebenso hat
\[R'=(r-a')(x_{\varepsilon+1}y_{\varepsilon+1}+\cdots+x_{\varepsilon+\varepsilon'}y_{\varepsilon+\varepsilon'})-(x_{\varepsilon+1}y_{\varepsilon+2}+\cdots+x_{\varepsilon+\varepsilon'-1}y_{\varepsilon+\varepsilon'})\]
nur den einen Elementartheiler \((r-a')^{\varepsilon'}\), u. s. w., wo \(a\), \(a'\), \(\ldots\) nicht alle verschieden zu sein brauchen. Da die einfachen Elementartheiler der zerlegbaren Form \(R+R'+\cdots\) die ihrer einzelnen Theile zusammen sind, so kann man folglich eine Form mit vorgeschriebenen einfachen Elementartheilern bilden\Fn{Die alternirende Form \((r-a)(x_1y_{2\varepsilon}-x_2y_{2\varepsilon-1}+\cdots-x_{2\varepsilon}y_1)-(x_1y_{2\varepsilon-2}-x_2y_{2\varepsilon-3}+\cdots-x_{2\varepsilon-2}y_1)\) hat die Determinante \(2\varepsilon\)ten Grades \((r-a)^{2\varepsilon}\) und von ihren Determinanten \((2\varepsilon-2)\)ten Grades ist eine gleich 1. Nach Formel \Go{de-q-F16-7-4}{(4.)}, \Go{de-F16-s7}{§. 7} ist daher der grösste gemeinsame Divisor ihrer Determinanten \((2\varepsilon-1)\)ten Grades gleich \((r-a)^{\varepsilon}\). Man kann daher auch eine alternirende Form ersten Grades mit vorgeschriebenen Paaren von Elementartheilern bilden.}.

Sind allgemeiner \(\varphi(r)\), \(\varphi_1(r)\), \(\ldots\) ganze Functionen von \(r\), deren Coefficienten algebraische Zahlen eines gewissen Körpers sind, und welche in diesem Körper irreductibel sind, so fragt es sich, ob es eine Form ersten Grades giebt, deren Coefficienten demselben Körper angehören, und welche die einfachen Elementartheiler \((\varphi(r))^{\varepsilon}\), \((\varphi_1(r))^{\varepsilon'}\), \(\ldots\) besitzt. Ist \(\varphi(r)=r^{\alpha}+a_1r^{\alpha-1}+\cdots+a_{\alpha}\), so ist
\[\varphi(r)=\begin{vmatrix} r+a_1 & -1 & 0 & 0 & \cdots & 0 \\ a_2 & r & -1 & 0 & \cdots & 0 \\ a_3 & 0 & r & -1 & \cdots & 0 \\ a_4 & 0 & 0 & r & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\alpha} & 0 & 0 & 0 & \cdots & r \end{vmatrix},\]
also gleich der Determinante der Form
\[r(x_1y_1+\cdots+x_{\alpha}y_{\alpha})+y_1(a_1x_1+\cdots+a_{\alpha}x_{\alpha})-(x_1y_2+\cdots+x_{\alpha-1}y_{\alpha}).\]

Mithin hat die Form von \(\alpha\varepsilon=\nu\) Variabelnpaaren\Fn{Die Glieder \(x_{\alpha}y_{\alpha+1}\), \(x_{2\alpha}y_{2\alpha+1}\), \(\ldots\), welche besonders zu beachten sind, haben nur der Symmetrie halber die Coefficienten \(-1\) erhalten. Man könnte ihnen auch irgend welche andere, von Null verschiedene, Coefficienten geben.}
\[\begin{aligned} &S=r(x_1y_1+\cdots+x_{\alpha}y_{\alpha}+x_{\alpha+1}y_{\alpha+1}+\cdots+x_{\nu}y_{\nu})+y_1(a_1x_1+\cdots+a_{\alpha}x_{\alpha})\\ &+y_{\alpha+1}(a_{\alpha+1}x_{\alpha+1}+\cdots+x_{2\alpha}y_{2\alpha})+\cdots+y_{\nu-\alpha+1}(a_{\nu-\alpha+1}x_{\nu-\alpha+1}+\cdots+x_{\nu}y_{\nu})\\ &-(x_1y_2+\cdots+x_{\alpha-1}y_{\alpha}+x_{\alpha}y_{\alpha+1}+x_{\alpha+1}y_{\alpha+2}+\cdots+x_{\nu-1}y_{\nu}) \end{aligned}\text{\Sic{f155}\Sic{f156}}\] \NFolio{F16}{207}die Determinante \(\nu\)ten Grades \((\varphi(r))^{\varepsilon}\). Da ferner von ihren Determinanten \((\nu-1)\)ten Grades eine gleich 1 ist, so besitzt \(S\) nur den einen Elementartheiler \((\varphi(r))^{\varepsilon}\). Ganz wie oben kann man nun eine (zerlegbare) Form \(S+S'+\cdots\) bilden, deren einfache Elementartheiler beliebig gegebene Potenzen irreductibler Functionen sind.

Die entwickelten Principien bleiben auch in dem Falle anwendbar, wo die Elemente \(a_{\alpha\beta}\) des Systems \(A\) ganze Functionen von \(r\) mit ganzzahligen Coefficienten sind, und zwei solche Functionen nicht als verschieden betrachtet werden, wenn ihre Coefficienten der Reihe nach in Bezug auf den Primzahlmodul \(p\) congruent sind. Haben die Determinanten \(\lambda\)ten Grades \(\pmod{p}\) den (primären) grössten gemeinsamen Divisor \(d_{\lambda}\), so heisst die durch die Congruenz \(d_{\lambda-1}e_{\lambda}\equiv d_{\lambda}\pmod{p}\) bestimmte ganze Function \(e_{\lambda}\) der \(\lambda\)te Elementartheiler von \(A\). Die Potenzen der verschiedenen primären Primfunctionen, deren Producte die Zahlen\Sic{f157} \(e_{\lambda}\) sind, heissen die einfachen Elementartheiler von \(A\). Zwei bilineare Formen werden äquivalent genannt, wenn die eine in eine der andern congruente Form durch Substitutionen übergeführt werden kann, deren Coefficienten ganze, ganzzahlige Functionen von \(r\) sind, und deren Determinanten \(\pmod{p}\) nicht verschwindenden Zahlen congruent sind.

Sind die äquivalenten Formen \(A=A_0r+A_1\) und \(B=B_0r+B_1\) vom ersten Grade in \(r\), ist \(m=n\), und ist die Determinante \(n\)ten Grades von \(A\) nicht für alle Werthe von \(r\) durch \(p\) theilbar, so kann \(A\) in \(B\) durch Substitutionen transformirt werden, deren Coefficienten von \(r\) unabhängig sind, und welche daher gleichzeitig \(A_0\) in \(B_0\) und \(A_1\) in \(B_1\) verwandeln. Sind \((\varphi(r))^{\varepsilon}\), \((\varphi_1(r))^{\varepsilon'}\), \(\ldots\) die einfachen Elementartheiler von \(A\), also \(\varphi(r)\), \(\varphi_1(r)\), \(\ldots\) Primfunctionen \(\pmod{p}\), so kann \(A\) auf eine Normalform von der Gestalt \(S+S'+\cdots\) reducirt werden, wo \(S\) die oben angegebene Bedeutung hat. Bedient man sich der von \emph{Galois} eingeführten complexen Zahlen, so kann man auch die Potenzen der verschiedenen Linearfactoren \((r-a)^{\varepsilon}\), \((r-a')^{\varepsilon'}\), \(\ldots\), in die sich die Functionen \(e_{\lambda}\) zerlegen lassen, die complexen einfachen Elementartheiler von \(A\) nennen und die bilineare Form \(A\), falls die Determinante von \(A_0\) nicht durch \(p\) theilbar ist, in
\[\sum((r-a)(x_1y_1+\cdots+x_{\varepsilon}y_{\varepsilon})-(x_1y_2+\cdots+x_{\varepsilon-1}y_{\varepsilon}))\] \NFolio{F16}{208}transformiren. Mit einer geringen Modification (welche ermöglicht, dass die Determinante von \(A_1\) durch \(p\) theilbar sein kann) ist dies die Normalform, auf welche Herr \emph{Camille Jordan} (\emph{traité des substitutions,} p. 114--126) die Form \(A_0r+A_1\) reducirt hat.

Zürich, April 1878.

\selectlanguage{german}\frenchspacing
\UnitStart{F17}{1}{1879d. Gruppen von vertauschbaren Elementen}{1}
\Source{With Ludwig Stickelberger. \emph{Journal für die reine und angewandte Mathematik} 86 (1879), pp.~217–262}
\NFolio{F17}{217}\ChapTitle{Ueber Gruppen von vertauschbaren Elementen.}
\Center{(Von den Herren \emph{Frobenius} und \emph{Stickelberger} in Zürich.)}
\ShortRule
Die Theorie der endlichen Gruppen von vertauschbaren Elementen haben einerseits \emph{Euler} und \emph{Gauss}, andererseits \emph{Lagrange} und \emph{Abel} begründet, jene in ihren zahlentheoretischen Untersuchungen über Potenzreste, diese in ihren algebraischen Arbeiten über die Auflösung der Gleichungen. Nach diesen grundlegenden Untersuchungen haben \emph{Gauss} und Herr \emph{Schering} die Theorie weiter entwickelt. \emph{Gauss} (\emph{Démonstration de quelques théorèmes concernant les périodes des classes des formes binaires du second degré, Werke}, Bd. II, S. 266) lehrt die Zerlegung einer Gruppe in primäre Gruppen, deren Ordnungen relative Primzahlen sind (\Go{de-F17-s4}{§. 4}), Herr \emph{Schering} (\emph{Die Fundamentalklassen der zusammensetzbaren arithmetischen Formen, Göttinger Abhandlungen, Bd.} 14.) ihre Zerlegung in elementare Gruppen, von deren Ordnungen jede durch die folgende theilbar ist (\Go{de-F17-s6}{§. 6}). Jene Zerlegung ist eine völlig bestimmte, diese aber kann auf verschiedene Weisen ausgeführt werden. Diese Bemerkung bildete den Ausgangspunkt unserer Untersuchung, indem sie uns zu der Frage führte, ob es gewisse allen diesen Zerlegungen gemeinsame Eigenschaften gäbe. Wir erkannten zunächst, dass die \Sperr{Ordnungen} der elementaren Gruppen, in die Herr \emph{Schering} die ganze Gruppe zerlegt, constante von der Wahl der partialen Gruppen unabhängige Zahlen sind. Indem wir dann durch Combination der \emph{Gauss}schen Zerlegung mit der \emph{Schering}schen zu den unzerlegbaren Bestandtheilen der Gruppe vordrangen, gelang es uns weiter, mit Hülfe einer schärferen Fassung des Begriffs der primitiven Wurzeln (\Go{de-F17-s3}{§. 3}) festzustellen, wie weit die irreductibeln Factoren einer Gruppe von einander unabhängig und wie weit sie abhängig sind.

\NFolio{F17}{218}Die Hauptschwierigkeit bei dieser Untersuchung bestand, ähnlich wie bei der Lehre von den complexen ganzen Zahlen, in der Umformung der Begriffe, welche die elementare Zahlentheorie darbietet. Während man z. B. dort eine Zahl eine Primzahl nennt, wenn sie nur durch 1 und sich selbst theilbar ist, mussten wir hier eine Gruppe irreductibel nennen, wenn sie nicht in zwei Factoren zerfällt werden kann, ohne dass einer derselben gleich der ganzen Gruppe ist (\Go{de-F17-s8}{§. 8}). Während man dort unter einer primitiven Wurzel der Congruenz \(x^n \equiv 1\) eine Zahl versteht, von der keine niedrigere Potenz, als die \(n\)te, congruent 1 ist, wurden wir hier darauf geführt, nur dann eine Wurzel jener Congruenz primitiv zu nennen, wenn keine niedrigere Potenz derselben, als die \(n\)te, ein \(n\)ter Potenzrest ist.

Nachdem wir das in \Go{de-F17-s1}{§. 1} entwickelte Problem in den \Go{de-F17-s2}{§§. 2}--\Go{de-F17-s9}{9} erledigt haben, ohne von der Zahlentheorie mehr als ihre ersten Elemente zu benutzen, führen wir in \Go{de-F17-s10}{§. 10} die ganze Lehre von den Gruppen auf die Theorie der linearen Formen mit ganzen Cofficienten\Sic{f158} (\emph{Moduln} im Sinne des Herrn \emph{Dedekind}) zurück. Um die abstracte Entwicklung möglichst bequem und fasslich darstellen zu können, knüpfen wir sie an die Untersuchung der Klassen von Zahlen an, die in Bezug auf einen gegebenen Modul incongruent und relativ prim zu demselben sind, ohne dabei von den speciellen Eigenschaften dieser Elemente Gebrauch zu machen. Die Theorie dieser Zahlenklassen haben wir dann in den \Go{de-F17-s11}{§§. 11} und \Go{de-F17-s12}{12} als Anwendung der allgemeinen Untersuchung kurz abgehandelt.

\Head{\SecMark{F17-s1}{§ 1. Definitionen}§. 1. Definitionen.}
Die \Sperr{Elemente} unserer Untersuchung sind die \(\varphi(M)\) Klassen von (reellen) ganzen Zahlen, welche in Bezug auf einen Modul \(M\) incongruent und relativ prim zu demselben sind. Zwei Elemente heissen \Sperr{gleich}, \(A = B\), wenn sie durch \(\pmod{M}\) congruente Zahlen repräsentirt werden. Eine Anzahl dieser Elemente bildet eine (endliche)\Fn{Es giebt auch Gruppen von unzählig vielen Elementen, z. B. bilden die Einheiten eines algebraischen Körpers, falls sie nicht sämmtlich Wurzeln aus 1 sind, eine unendliche Gruppe von endlichem Range.} \Sperr{Gruppe}, wenn das Product von je zweien derselben wieder unter ihnen enthalten ist. Z. B. bildet \NFolio{F17}{219}die Gesammtheit der \(\varphi(M)\) Zahlen eine endliche Gruppe\Fn{Es giebt auch Systeme von unzählig vielen Elementen, aus denen sich endliche Gruppen bilden lassen, z. B. die Einheitswurzeln aller Grade.}. Das Element \(E\) (so bezeichnen wir im folgenden die Zahlenklasse, deren Repräsentant 1 ist) heisst das \emph{Hauptelement}. Es bildet für sich eine Gruppe, welche wir mit \(\mathfrak{E}\) bezeichnen und die \emph{Hauptgruppe} nennen werden. Die Anzahl der verschiedenen Elemente, aus denen eine Gruppe besteht, heisst die \emph{Ordnung} der Gruppe. Eine Gruppe heisst \emph{primär}, wenn ihre Ordnung eine Potenz einer Primzahl ist.

Ist \(A\) ein Element einer Gruppe, so gehören auch alle Potenzen von \(A\) der Gruppe an. Dieselben können, da jede Gruppe nur eine endliche Anzahl von Elementen enthält, nicht alle von einander verschieden sein. Ist \(A^s = A^{s+t}\), so ist \(A^t = E\). Der Exponent der niedrigsten Potenz von \(A\), welche gleich \(E\) ist, heisst der Exponent, zu welchem \(A\) \emph{gehört.} Ist derselbe gleich \(e\), und setzt man \(A^{-1} = A^{e-1}\), so ist \(AA^{-1} = E (= A^0)\). Ist ferner \(A^t = E\), so muss \(t\) durch \(e\) theilbar sein. Denn ist \(t = ef + g\) und \(0 \leq g < e\), so ist \(E = (A^e)^f A^g = A^g\) und folglich \(g = 0\). Damit also \(A^r = A^s\) sei, ist nothwendig und hinreichend, dass \(r \equiv s \pmod{e}\) ist. Folglich ist die Zahl \(e\) die Ordnung der Gruppe, die von den Potenzen von \(A\) gebildet wird, und wird daher auch die \emph{Ordnung des Elementes \(A\)} genannt. (\emph{Cauchy, Mémoire sur les arrangements etc. p.} 157\emph{, Exerc. d'analyse et de phys. math. tom. III.})

Sind \(A,\penalty300  B,\penalty300  C,\penalty300  \ldots\) mehrere Elemente einer Gruppe, so gehören auch alle Elemente von der Form \(A^x B^y C^z \ldots\) der Gruppe an. Mehrere Elemente einer Gruppe bilden eine \emph{Basis} derselben, wenn sich aus ihnen durch Potenziren und Multipliciren alle Elemente der Gruppe zusammensetzen lassen. Besitzt eine Gruppe eine Basis von \(r\) Elementen und keine Basis von weniger als \(r\) Elementen, so heisst \(r\) der \emph{Rang} der Gruppe. Eine Gruppe heisst \emph{elementar,} wenn sie vom ersten Range ist, wenn sich also alle ihre Elemente als Potenzen von einem derselben darstellen lassen. Ein solches Element heisst ein \emph{primitives Element} der Gruppe.

Zwei Gruppen heissen gleich, \(\mathfrak{A} = \mathfrak{B}\), wenn sie dieselben Elemente \NFolio{F17}{220}enthalten. --- Multiplicirt man jedes Element einer Gruppe \(\mathfrak{A}\) mit jedem Elemente einer andern Gruppe \(\mathfrak{B}\), so bilden die Producte, soweit sie verschieden sind, wieder eine Gruppe, welche das \emph{Product} der Gruppen \(\mathfrak{A}\) und \(\mathfrak{B}\) heisst und mit \(\mathfrak{A}\mathfrak{B} (= \mathfrak{B}\mathfrak{A})\) bezeichnet wird. Multiplicirt man jedes Element von \(\mathfrak{A}\mathfrak{B}\) mit jedem Elemente der Gruppe \(\mathfrak{C}\), so bilden die Producte eine Gruppe \((\mathfrak{A}\mathfrak{B})\mathfrak{C} = \mathfrak{A}(\mathfrak{B}\mathfrak{C}) = \mathfrak{A}\mathfrak{B}\mathfrak{C}\). \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C}\) heissen die \emph{Factoren} des Productes \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\). Offenbar ist \(\mathfrak{A}\mathfrak{A} = \mathfrak{A}\).

Wenn alle Elemente der Gruppe \(\mathfrak{B}\) auch der Gruppe \(\mathfrak{A}\) angehören, so heisst \(\mathfrak{A}\) durch \(\mathfrak{B}\) \emph{theilbar}, oder \(\mathfrak{B}\) in \(\mathfrak{A}\) \emph{enthalten,} oder \(\mathfrak{B}\) ein \emph{Divisor} von \(\mathfrak{A}\). Jede Gruppe ist durch die Hauptgruppe \(\mathfrak{E}\) theilbar. Da die Gruppe \(\mathfrak{A}\mathfrak{B} = \mathfrak{C}\) das Product aus jedem Elemente von \(\mathfrak{A}\) in das Hauptelement \(E\) von \(\mathfrak{B}\) enthält, so ist \(\mathfrak{C}\) durch \(\mathfrak{A}\) theilbar. Ist umgekehrt \(\mathfrak{C}\) durch \(\mathfrak{A}\) theilbar, so kann man, und zwar in der Regel auf verschiedene Weisen, eine Gruppe \(\mathfrak{B}\) bestimmen, welche der Gleichung \(\mathfrak{A}\mathfrak{B} = \mathfrak{C}\) genügt. Offenbar erfüllt nämlich \(\mathfrak{B} = \mathfrak{C}\) diese Bedingung, weil \(\mathfrak{A}\mathfrak{C} = \mathfrak{C}\) ist, falls \(\mathfrak{A}\) in \(\mathfrak{C}\) aufgeht.

Alle Elemente, welche zwei oder mehrere Gruppen gemeinsam haben, bilden eine Gruppe, welche der \emph{grösste gemeinsame Divisor} jener Gruppen heisst. Zwei Gruppen, deren grösster gemeinsamer Divisor die Hauptgruppe ist, heissen \emph{theilerfremd.} Ist \(A\) ein Element von \(\mathfrak{A}\), und \(B\) ein Element von \(\mathfrak{B}\), und sind \(\mathfrak{A}\) und \(\mathfrak{B}\) theilerfremd, so kann die Gleichung \(AB = E\) nur bestehen, wenn \(A = B = E\) ist, da \(A = B^{-1}\) sowohl der Gruppe \(\mathfrak{A}\) als auch der Gruppe \(\mathfrak{B}\) angehört. Mehrere Gruppen heissen theilerfremd\Fn{Ist eine Gruppe zu zwei andern theilerfremd, so braucht sie zu ihrem Producte nicht theilerfremd zu sein. Ist z. B. der Modul \(M = 8\), und besteht die Gruppe \(\mathfrak{A}\) aus den Elementen 1, 3, \(\mathfrak{B}\) aus 1, 5, \(\mathfrak{C}\) aus 1, 7, so sind je zwei dieser Gruppen theilerfremd, während jede in dem Producte der beiden andern aufgeht.}, wenn das Product aus einem Elemente der ersten, einem der zweiten, einem der dritten, u. s. w., nicht gleich dem Hauptelemente sein kann, ohne dass jeder Factor für sich demselben gleich ist. Sind \(\mathfrak{A}\) und \(\mathfrak{B}\mathfrak{C}\mathfrak{D}\), \(\mathfrak{B}\) und \(\mathfrak{C}\mathfrak{D}\), \(\mathfrak{C}\) und \(\mathfrak{D}\) theilerfremd, so sind auch \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \mathfrak{D}\) theilerfremd. Mehrere Elemente \(A,\penalty300  B,\penalty300  C,\penalty300  \ldots\) heissen \emph{unabhängig,} wenn die elementaren Gruppen, deren Basen sie bilden, theilerfremd sind, wenn also die Gleichung \(A^x B^y C^z \ldots = E\) nur bestehen kann, falls \(A^x = B^y = C^z = \cdots = E\) ist.

\NFolio{F17}{221}Eine Gruppe \(\mathfrak{H}\) heisst in die Factoren \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) \emph{zerlegbar,} wenn \(\mathfrak{H} = \mathfrak{A}\mathfrak{B}\mathfrak{C}\ldots\) ist und \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) theilerfremd sind. Kann eine Gruppe nicht in zwei (theilerfremde) Factoren zerlegt werden, so heisst sie \emph{unzerlegbar} oder \emph{irreductibel.} Durch eine endliche Anzahl von Versuchen kann man entweder eine Zerlegung einer gegebenen Gruppe finden, oder sich von ihrer Irreductibilität überzeugen: Man ermittle zunächst alle Divisoren der Gruppe, indem man aus ihren Elementen alle möglichen Combinationen bildet, und aus denselben alle die ausscheidet, welche keine Gruppe bilden. Je zwei dieser Divisoren, die ausser \(E\) kein Element gemeinsam haben, multiplicire man mit einander, und sehe zu, ob eins dieser Producte gleich der ganzen Gruppe ist. Erhält man auf diese Weise eine Zerlegung der gegebenen Gruppe in zwei Factoren, so kann man jeden derselben in der nämlichen Art auf seine Zerlegbarkeit untersuchen. Ist \(\mathfrak{H}\) in \(\mathfrak{A}\mathfrak{B}\) zerlegbar, und ist keiner der beiden Factoren gleich \(\mathfrak{H}\), so muss \(\mathfrak{A}\) sowohl wie \(\mathfrak{B}\) weniger Elemente als \(\mathfrak{H}\) enthalten. Mithin muss man auf dem angegebenen Wege durch eine endliche Anzahl von Operationen zu einer Zerlegung der gegebenen Gruppe in lauter irreductible Factoren gelangen.

I. \emph{Eine Gruppe, die nicht irreductibel ist, kann in lauter irreductible Factoren zerlegt werden.}

Eine solche Zerlegung ist in der Regel auf viele verschiedene Weisen möglich. Wie man sie aber auch ausführen mag, man erhält doch stets die gleiche Anzahl von irreductibeln Factoren, und dieselben können einander in zwei verschiedenen Zerlegungen so zugeordnet werden, dass die entsprechenden Factoren von gleicher Ordnung sind. Der Beweis dieser Behauptung (\Go{de-F17-s8}{§. 8}), sowie die genaue Charakterisirung der irreductibeln Factoren einer zerlegbaren Gruppe (\Go{de-F17-s9}{§. 9}) bildet den Hauptgegenstand der folgenden Untersuchung.

Die obigen Definitionen und alle folgenden Entwicklungen bleiben auch richtig, wenn der Begriff der Gleichheit zweier Elemente etwas weiter gefasst wird, als bisher geschehen ist (vgl. \emph{Kronecker}, \emph{Auseinandersetzung einiger Eigenschaften der Klassenanzahl idealer complexer Zahlen, Berliner Monatsberichte} 1870, p. 881). Ist nämlich \(\mathfrak{M}\) eine bestimmte Gruppe, so wollen wir zwei Elemente in Bezug auf die Gruppe \(\mathfrak{M}\) einander gleich \NFolio{F17}{222}nennen, \(A = B\), wenn \(AB^{-1}\) in \(\mathfrak{M}\) enthalten ist. Alle Elemente von \(\mathfrak{M}\) selber sind dann gleich \(E\). Daher heisst \(\mathfrak{M}\) die \Sperr{Hauptgruppe}, weil sie bei dieser Bedeutung des Gleichheitsbegriffes die nämliche Rolle spielt, wie bei der engeren Bedeutung desselben die Gruppe \(\mathfrak{E}\). Sind die Elemente \(A\) und \(B\) der Gruppe \(\mathfrak{H}\) in Bezug auf \(\mathfrak{M}\) einander gleich, so ist \(AB^{-1}\) sowohl in \(\mathfrak{H}\) als auch in \(\mathfrak{M}\) enthalten, also auch in dem grössten gemeinsamen Divisor von \(\mathfrak{H}\) und \(\mathfrak{M}\). Bei der Betrachtung der relativen Gleichheit der Elemente einer Gruppe \(\mathfrak{H}\) in Bezug auf eine Gruppe \(\mathfrak{M}\) kann man sich daher auf den Fall beschränken, wo \(\mathfrak{M}\) ein Divisor von \(\mathfrak{H}\) ist. Die Elemente einer Gruppe \(\mathfrak{H}\) kann man also in Bezug auf jeden Divisor \(\mathfrak{M}\) von \(\mathfrak{H}\) in \emph{Geschlechter} eintheilen, indem man zwei Elemente zu demselben Geschlechte rechnet oder nicht, je nachdem sie in Bezug auf \(\mathfrak{M}\) gleich oder verschieden sind. Unter diesen Geschlechtern bildet nur ein einziges eine Gruppe, nämlich das der Elemente von \(\mathfrak{M}\), welches das \emph{Hauptgeschlecht} heisst.

Bestehen in Bezug auf \(\mathfrak{M}\) die Gleichungen \(A = B\) und \(C = D\), so ist auch \(AC = BD\), und aus den Gleichungen \(AC = BD\) und \(A = B\) ergiebt sich umgekehrt \(C = D\). Ist daher \(A = B\), so ist auch \(A^n = B^n\). Der Exponent der niedrigsten Potenz von \(A\), welche ein Element von \(\mathfrak{M}\) ist, heisst der Exponent, zu dem \(A\) in Bezug auf \(\mathfrak{M}\) gehört. Ist \(A = B\) in Bezug auf \(\mathfrak{M}\), so gehören \(A\) und \(B\) in Bezug auf \(\mathfrak{M}\) zu demselben Exponenten. Gehört \(A\) in Bezug auf \(\mathfrak{M}\) zum Exponenten \(e\), so ist der Exponent jeder Potenz von \(A\), die in \(\mathfrak{M}\) enthalten ist, ein Vielfaches von \(e\). Gehört ein Element \(H\) in Bezug auf die Gruppe \(\mathfrak{A}\) zum Exponenten \(a\) und in Bezug auf \(\mathfrak{B}\) zu \(b\), und ist \(\mathfrak{A}\) durch \(\mathfrak{B}\) theilbar, so ist \(b\) durch \(a\) theilbar. Denn \(H^b\) ist ein Element von \(\mathfrak{B}\), also auch von \(\mathfrak{A}\), und folglich geht \(a\) in \(b\) auf. Gehört daher \(H\) in Bezug auf \(\mathfrak{A}\) zum Exponenten \(a\), so geht \(a\) in der Ordnung von \(H\) auf.

Der Bequemlichkeit der Darstellung halber werden wir im folgenden die Beweise nur für die engere Bedeutung des Gleichheitsbegriffes führen, dagegen die hauptsächlichsten Sätze auch auf die weitere Bedeutung desselben übertragen.

\NFolio{F17}{223}\Head{\SecMark{F17-s2}{§ 2. Die Ordnung einer Gruppe}§. 2. Die Ordnung einer Gruppe.}
Seien \(a\), \(b\), \(c \ldots\) die Ordnungen der Gruppen \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C} \ldots\), und sei \(h\) die Ordnung ihres Productes \(\mathfrak{H} = \mathfrak{A}\mathfrak{B}\mathfrak{C}\ldots\). Multiplicirt man jedes der \(a\) Elemente von \(\mathfrak{A}\) mit jedem der \(b\) Elemente von \(\mathfrak{B}\) und die Producte mit jedem der \(c\) Elemente von \(\mathfrak{C}\) u. s. w., so erhält man \(abc\ldots\) Elemente. Findet sich unter diesen Producten ein Element mehrmals, so kommt auch jedes andere gleich oft unter ihnen vor. Denn sind \(A\), \(A_1\), \(A_2\) \([B,\penalty300  B_1,\penalty300  B_2;\ C,\penalty300  C_1,\penalty300  C_2; \ldots]\) Elemente von \(\mathfrak{A}\) \([\mathfrak{B}, \mathfrak{C} \ldots]\), zwischen welchen die Gleichungen
\[A_1^{-1}A_2 = A,\ B_1^{-1}B_2 = B, \ldots \text{ oder } A_2 = A_1A,\ B_2 = B_1B, \ldots\]
bestehen, so folgt aus der Gleichung \(A_1B_1C_1\ldots = A_2B_2C_2\ldots\) die Gleichung \(ABC\ldots = E\), und umgekehrt aus der letzteren Gleichung die erstere. Sind daher \(g\) unter jenen Producten gleich \(E\), so kommt auch jedes Element von \(\mathfrak{H}\) \(g\)mal unter ihnen vor. Mithin ist die Anzahl der wirklich verschiedenen Producte \(h = \frac{abc\ldots}{g}\), oder es ist
\[abc\ldots = gh.\]

I. \emph{Die Ordnung des Productes mehrerer Gruppen geht in dem Producte aus den Ordnungen der einzelnen Factoren auf.}

Sind die Gruppen \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C} \ldots\) theilerfremd, so kann die Gleichung \(ABC\ldots = E\) nur bestehen, wenn \(A = B = C\ldots = E\) ist, und mithin ist \(g = 1\). Sind die Gruppen nicht theilerfremd, so ist \(g > 1\). Daraus folgt (vgl. \emph{Cauchy}, l. c. p. 229):

I\textsuperscript{a}. \emph{Wenn eine Gruppe in mehrere Factoren zerlegbar ist, so ist ihre Ordnung gleich dem Producte der Ordnungen der einzelnen Factoren; und wenn die Ordnung eines Productes gleich dem Producte der Ordnungen der Factoren ist, so sind die Factoren theilerfremd.}

Ist \(\mathfrak{A}\) \([\mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \ldots]\) die Gruppe der Potenzen von \(A\) \([B,\penalty300  C,\penalty300  \ldots]\), und ist \(A^a = E\) \([B^b = E, C^c = E \ldots]\), so ist die Ordnung von \(\mathfrak{A}\) gleich der Ordnung von \(A\), also ein Divisor von \(a\). Daraus folgt:

I\textsuperscript{b}. \emph{Genügen die Elemente \(A\), \(B\), \(C \ldots\) der Basis einer Gruppe den} \NFolio{F17}{224}\emph{Gleichungen \(A^a = E\), \(B^b = E\), \(C^c = E \ldots\), so ist die Ordnung \(h\) der Gruppe ein Divisor von \(abc \ldots\).}

Ist daher \(p\) eine Primzahl, welche in der Ordnung \(h\) der Gruppe aufgeht, so muss eine der Zahlen \(a,\penalty300  b,\penalty300  c \ldots\) durch \(p\) theilbar sein. Sind speciell \(a,\penalty300  b,\penalty300  c \ldots\) die Exponenten, zu welchen \(A,\penalty300  B,\penalty300  C \ldots\) gehören, und ist \(a\) durch \(p\) theilbar, so gehört \(A^{\frac{a}{p}}\) zum Exponenten \(p\). Daraus ergiebt sich der Satz (\emph{Cauchy}, l. c. p. 250):

I\textsuperscript{c}. \emph{In einer Gruppe, deren Ordnung durch die Primzahl \(p\) theilbar ist, giebt es Elemente, welche zum Exponenten \(p\) gehören.}

Aus dem Satze I\textsuperscript{b}. ergeben sich ferner die Folgerungen:

I\textsuperscript{d}. \emph{Die Ordnung einer Gruppe \(r\)ten Ranges, deren Elemente sämmtlich der Gleichung \(X^k = E\) genügen, ist ein Divisor von \(k^r\).}

I\textsuperscript{e}. \emph{Die Ordnung einer Gruppe, deren Elemente sämmtlich der Gleichung \(X^k = E\) genügen, ist durch keine Primzahl theilbar, die nicht in \(k\) aufgeht.}

Die kleinste Zahl \(k\), welche die Eigenschaft hat, dass alle Elemente einer Gruppe die Gleichung \(X^k = E\) befriedigen, heisst die \Sperr{erste Invariante} dieser Gruppe.

I\textsuperscript{f}. \emph{Die Ordnung einer Gruppe ist durch keine Primzahl theilbar, die nicht in der ersten Invariante der Gruppe aufgeht.}

Sind \(A_1,\penalty300  A_2,\penalty300  \ldots A_a\) die Elemente der Gruppe \(\mathfrak{A}\), ist die Gruppe \(\mathfrak{C}\) durch \(\mathfrak{A}\) theilbar, und sind \(B_1, B_2 \ldots B_b\) die sämmtlichen in Bezug auf \(\mathfrak{A}\) verschiedenen Elemente der Gruppe \(\mathfrak{C}\), so sind die Producte \(A_\alpha B_\beta\) (\(\alpha = 1, 2 \ldots a\); \(\beta = 1, 2 \ldots b\)) alle (absolut) von einander verschieden und bilden die sämmtlichen Elemente von \(\mathfrak{C}\). Denn wäre \(A_\alpha B_\beta = A_\gamma B_\delta\), so wäre \(B_\beta B_\delta^{-1} = A_\alpha^{-1} A_\gamma = A_\varepsilon\), es wären also \(B_\beta\) und \(B_\delta\) in Bezug auf die Gruppe \(\mathfrak{A}\) einander gleich. Wäre ferner ein Element \(B\) der Gruppe \(\mathfrak{C}\) keinem der Producte \(A_\alpha B_\beta\) gleich, so wäre \(B\) keinem der Elemente \(B_\beta\) in Bezug auf \(\mathfrak{A}\) gleich; es wären also \(B_1, B_2 \ldots B_b\) nicht die sämmtlichen in Bezug auf \(\mathfrak{A}\) verschiedenen Elemente von \(\mathfrak{C}\). Mithin ist die Ordnung von \(\mathfrak{C}\) gleich \(ab\). Daraus ergiebt sich der Satz von \emph{Lagrange} (\emph{Réflexions sur la résolution algébrique des équations, No. 99. Oeuvres publiées par Serret, t. III.}):

\NFolio{F17}{225}II. \emph{Die Ordnung einer Gruppe ist durch die Ordnung jedes ihrer Divisoren theilbar.}

II\textsuperscript{a}. \emph{Jeder Divisor einer primären Gruppe ist wieder eine primäre Gruppe.}

Gehört das Element \(A\) der Gruppe \(\mathfrak{H}\) zum Exponenten \(e\), so ist die Gruppe der Potenzen von \(A\) ein Divisor von \(\mathfrak{H}\), dessen Ordnung gleich \(e\) ist.

II\textsuperscript{b}. \emph{Die Ordnung einer Gruppe ist durch die Ordnung jedes ihrer Elemente theilbar.}

Mehrere Zahlen heissen im Folgenden nur dann relativ prim, wenn je zwei derselben keinen gemeinsamen Theiler haben. Sind die Ordnungen \(a,\penalty300  b,\penalty300  c \ldots\) der Gruppen \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C} \ldots\) relative Primzahlen, so ist die Ordnung \(h\) ihres Productes durch jede der Zahlen \(a,\penalty300  b,\penalty300  c \ldots\), also auch durch ihr Product theilbar, und mithin ist \(h = abc \ldots\), da \(h\) nicht grösser als das Product sein kann. Nach Satz I\textsuperscript{a} sind daher die Gruppen \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C} \ldots\) theilerfremd.

III. \emph{Sind die Ordnungen mehrerer Gruppen theilerfremd, so sind die Gruppen theilerfremd.}

Für zwei Gruppen ergiebt sich der Satz auch daraus, dass die Ordnung eines gemeinsamen Divisors zweier Gruppen ein gemeinsamer Divisor der Ordnungen der beiden Gruppen sein muss.

\Head{\SecMark{F17-s3}{§ 3. Potenzen und primitive Wurzeln}§. 3. Potenzen und primitive Wurzeln.}
1. Alle Elemente einer Gruppe \(\mathfrak{H}\), welche der Gleichung \(X^k = E\) genügen, bilden eine Gruppe \(\mathfrak{K}\), die ein Divisor von \(\mathfrak{H}\) ist, und deren Ordnung wir mit \(|k, \mathfrak{H}|\) bezeichnen. Aus Satz I\textsuperscript{e}, \Go{de-F17-s2}{§. 2} ergiebt sich:

I. \emph{Die Zahl \(|k, \mathfrak{H}|\) ist durch keine Primzahl theilbar, die nicht in \(k\) aufgeht.}

Mithin ist \(|p^\pi, \mathfrak{H}|\) eine Potenz der Primzahl \(p\), wie auf einem ganz anderen Wege \emph{Gauss} (Werke, Bd. II, S. 266) bewiesen hat. --- Ist \(a\) durch \(b\) theilbar, so genügen alle Wurzeln der Gleichung \(X^b = E\) auch der Gleichung \(X^a = E\). Daher ist die Gruppe \(\mathfrak{A}\) der Wurzeln der Gleichung \NFolio{F17}{226}\(X^a = E\) durch die Gruppe \(\mathfrak{B}\) der Wurzeln der Gleichung \(X^b = E\) theilbar. Aus Satz II, \Go{de-F17-s2}{§. 2} ergiebt sich mithin:

II. \emph{Ist \(a\) durch \(b\) theilbar, so ist auch \(|a, \mathfrak{H}|\) durch \(|b, \mathfrak{H}|\) theilbar.}

Ist \(\mathfrak{H}\) in \(\mathfrak{A}\mathfrak{B}\mathfrak{C} \ldots\) zerlegbar, so ist jedes Element \(H\) von \(\mathfrak{H}\) das Product aus einem Elemente \(A\) von \(\mathfrak{A}\), einem Elemente \(B\) von \(\mathfrak{B}\), u. s. w., \(H = ABC \cdots\). Ist nun \(E = H^k = A^k B^k C^k \ldots\), so muss \(E = A^k = B^k = C^k = \cdots\) sein, weil die Gruppen \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C} \ldots\) als theilerfremd vorausgesetzt sind.

III. \emph{Ist die Gruppe \(\mathfrak{H}\) in die Factoren \(\mathfrak{A}\mathfrak{B}\mathfrak{C} \ldots\) zerlegbar, so kann eine Wurzel der Gleichung \(X^k = E\) in der Gruppe \(\mathfrak{H}\) stets und nur auf eine Weise als Product einer Wurzel dieser Gleichung in der Gruppe \(\mathfrak{A}\), einer Wurzel derselben in der Gruppe \(\mathfrak{B}\) etc. dargestellt werden, und es ist}
\[|k, \mathfrak{H}| = |k, \mathfrak{A}| \; |k, \mathfrak{B}| \; |k, \mathfrak{C}| \cdots.\]

Ist \(k\) gleich dem Producte der relativen Primzahlen \(abc \ldots\), und ist \(\mathfrak{A}\) \([\mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \ldots]\) die Gruppe der Elemente von \(\mathfrak{H}\), welche der Gleichung \(X^a = E\) \([X^b = E,\penalty300 \; X^c = E,\penalty300  \ldots]\) genügen, so sind \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \ldots\) theilerfremd. Denn ist \(ABC \ldots = E\), wo \(A\) \([B,\penalty300  C,\penalty300  \ldots]\) ein Element von \(\mathfrak{A}\) \([\mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \ldots]\) ist, so ist \(E = (ABC \ldots)^{\frac{k}{a}} = A^{\frac{k}{a}}\) und mithin auch \((A^a)^x (A^{\frac{k}{a}})^y = E\), also wenn man \(x\) und \(y\) so bestimmt, dass \(ax + \frac{k}{a} y = 1\) wird, \(A = E\), und ebenso \(B = C = \cdots = E\). (Dies Resultat kann auch aus dem Satze I in Verbindung mit dem Satze III, \Go{de-F17-s2}{§. 2} abgeleitet werden.) Das Product \(ABC \ldots = H\) befriedigt die Gleichung \(X^k = E\). Ist umgekehrt \(H\) irgend ein Element von \(\mathfrak{H}\), das dieser Gleichung genügt, ist, in Partialbrüche zerlegt, \(\frac{1}{k} = \frac{x}{a} + \frac{y}{b} + \frac{z}{c} + \cdots\), und setzt man \(H^{\frac{kx}{a}} = A\), \(H^{\frac{ky}{b}} = B, \ldots\), so ist \(A^a = E\), \(B^b = E, \ldots\) und \(ABC \ldots = H\). Daher ist die Gruppe \(\mathfrak{K}\), welche von den Elementen der Gruppe \(\mathfrak{H}\) gebildet wird, die der Gleichung \(X^k = E\) genügen, in die Gruppen \(\mathfrak{A}\mathfrak{B}\mathfrak{C} \ldots\) zerlegbar.

IV. \emph{Ist die Zahl \(k\) gleich dem Producte der relativen Primzahlen \(abc \ldots\), so kann eine Wurzel der Gleichung \(X^k = E\) in der Gruppe \(\mathfrak{H}\) stets und nur} \NFolio{F17}{227}\emph{auf eine Weise als Product einer Wurzel der Gleichung \(X^a = E\), einer Wurzel der Gleichung \(X^b = E\), etc. dargestellt werden, und es ist}
\[|k, \mathfrak{H}| = |a, \mathfrak{H}| \; |b, \mathfrak{H}| \; |c, \mathfrak{H}| \cdots.\]

2. Ein Element \(A\) von \(\mathfrak{H}\) heisst eine \(k\)te Potenz in der Gruppe \(\mathfrak{H}\), wenn es in \(\mathfrak{H}\) ein Element \(U\) giebt, das der Gleichung \(U^k = A\) genügt. Alle \(k\)ten Potenzen in \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{K}\), die ein Divisor von \(\mathfrak{H}\) ist, und deren Ordnung wir mit \((k, \mathfrak{H})\) bezeichnen. Ist \(U^k = A\) und \(V^k = A\), und ist \(U^{-1}V = W\), also \(V = UW\), so ist \(W^k = E\). Sind daher \(W_1\), \(W_2\), \(\ldots\) \(W_i\) alle Elemente von \(\mathfrak{H}\), die der Gleichung \(X^k = E\) genügen, und ist \(U\) eine Wurzel der Gleichung \(U^k = A\), so sind \(UW_1\), \(UW_2\), \(\ldots\) \(UW_i\) die sämmtlichen verschiedenen Wurzeln dieser Gleichung. Erhebt man alle \(h\) Elemente der Gruppe \(\mathfrak{H}\) auf die \(k\)te Potenz, so sind demnach je \(i\) dieser \(k\)ten Potenzen einander gleich, und mithin giebt es \(\frac{h}{i}\) verschiedene \(k\)te Potenzen in der Gruppe \(\mathfrak{H}\)\Fn{Sind die Elemente von \(\mathfrak{H}\) Klassen äquivalenter binärer quadratischer Formen derselben Determinante, so nennt \emph{Gauss} die Gruppe der zweiten Potenzen (d. h. der durch Duplication entstehenden Klassen) das Hauptgeschlecht und rechnet zwei Elemente zu demselben Geschlechte oder nicht, je nachdem sie in Bezug auf das Hauptgeschlecht gleich oder verschieden sind (vgl. \Go{de-F17-s1}{§. 1}). Nach dem Beweise des Satzes II, \Go{de-F17-s2}{§. 2} enthält jedes Geschlecht gleich viele Klassen, und daher ist die Anzahl der Geschlechter gleich dem Quotienten der Anzahl \(h\) sämmtlicher Klassen durch die Anzahl \((2, \mathfrak{H})\) der Klassen des Hauptgeschlechts. Die Elemente von \(\mathfrak{H}\), welche der Gleichung \(X^2 = E\) genügen, heissen die ambigen Klassen. Nach dem obigen Satze V ist folglich die Anzahl der Geschlechter der Anzahl der ambigen Klassen gleich (vgl. \emph{Disqu. arithm.} 258, 261, 287).}.

V. \emph{Das Product aus der Anzahl der \(k\)ten Potenzen in einer Gruppe und der Anzahl der Elemente, deren \(k\)te Potenzen gleich dem Hauptelemente sind, ist gleich der Ordnung der Gruppe:}
\[|k, \mathfrak{H}| \; (k, \mathfrak{H}) = h.\]

Ist \(\mathfrak{H}\) in \(\mathfrak{A}\mathfrak{B}\) zerlegbar, so kann jedes Element \(W\) \([C]\) von \(\mathfrak{H}\) und zwar nur auf eine Weise als Product eines Elementes \(U\) \([A]\) von \(\mathfrak{A}\) und eines Elementes \(V\) \([B]\) von \(\mathfrak{B}\) dargestellt werden. Ist nun \(C = W^k\), so ist \(AB = U^k V^k\) und folglich gehört das Element \(U^{-k}A = V^k B^{-1}\) sowohl der Gruppe \(\mathfrak{A}\) als auch der Gruppe \(\mathfrak{B}\) an, ist also, weil dieselben theilerfremd sind, gleich \(E\), und mithin ist \(A = U^k\) und \(B = V^k\).

\NFolio{F17}{228}VI. \emph{Jede \(k\)te Potenz in dem Producte mehrerer theilerfremden Gruppen ist das Product aus lauter \(k\)ten Potenzen in den einzelnen Factoren.}

VI\textsuperscript{a}. \emph{Sind zwei Gruppen theilerfremd, so ist ein Element der ersten, das eine \(k\)te Potenz in dem Producte der beiden Gruppen ist, auch eine \(k\)te Potenz in der ersten Gruppe.}

3. Ein Element der Gruppe \(\mathfrak{H}\), welches der Gleichung \(X^k = E\) genügt, heisst eine \emph{primitive Wurzel} dieser Gleichung \emph{in der Gruppe \(\mathfrak{H}\)}, wenn es in Bezug auf die Gruppe, die aus den \(k\)ten Potenzen in \(\mathfrak{H}\) besteht, zum Exponenten \(k\) gehört. Demnach darf keine niedrigere Potenz eines solchen Elementes als die \(k\)te (die gleich \(E\) ist) gleich einer \(k\)ten Potenz in \(\mathfrak{H}\) sein, und die Gleichung \(A^x = U^k\) nur dann durch ein Element \(U\) von \(\mathfrak{H}\) befriedigt werden, wenn \(x\) durch \(k\) theilbar ist.

VII. \emph{Sind \(\mathfrak{A}\) und \(\mathfrak{B}\) theilerfremd, so ist ein Element von \(\mathfrak{A}\), das eine primitive Wurzel der Gleichung \(X^k = E\) in der Gruppe \(\mathfrak{A}\) ist, auch eine primitive Wurzel dieser Gleichung in der Gruppe \(\mathfrak{A}\mathfrak{B}\).}

Denn ist \(A^t = W^k\), wo \(A\) der Gruppe \(\mathfrak{A}\) und \(W\) der Gruppe \(\mathfrak{A}\mathfrak{B}\) angehört, so ist nach Satz VI\textsuperscript{a} auch \(A^t = U^k\), wo \(U\) ein Element von \(\mathfrak{A}\) ist, und mithin ist, wenn \(A\) eine primitive Wurzel der Gleichung \(X^k = E\) in der Gruppe \(\mathfrak{A}\) ist, \(t\) durch \(k\) theilbar.

VIII. \emph{Ist \(k\) das Product der relativen Primzahlen \(abc\ldots\), so erhält man jede primitive Wurzel der Gleichung \(X^k = E\) in der Gruppe \(\mathfrak{H}\), indem man jede primitive Wurzel der Gleichung \(X^a = E\) mit jeder der Gleichung \(X^b = E\), die Producte mit jeder der Gleichung \(X^c = E\) etc. multiplicirt.}

Denn seien \(A\), \(B\), \(C\), \(\ldots\) primitive Wurzeln der Gleichungen \(X^a = E\), \(X^b = E\), \(X^c = E\), \(\ldots\) in der Gruppe \(\mathfrak{H}\) und sei \(H = ABC\ldots\). Ist dann \(H^t = U^k\), wo \(U\) ein Element von \(\mathfrak{H}\) ist, so ist \(H^{\frac{tk}{a}} = (ABC\ldots)^{\frac{tk}{a}} = A^{\frac{tk}{a}} = \left(U^{\frac{k^2}{a^2}}\right)^a\). Folglich ist \(t\frac{k}{a}\) durch \(a\), also \(t\) durch \(a\) theilbar. Ebenso ist \(t\) durch \(b\), \(c\), \(\ldots\) theilbar, also auch durch \(abc\ldots = k\), und mithin ist \(H\) eine primitive Wurzel der Gleichung \(X^k = E\). Ferner kann jede Wurzel \(H\) der Gleichung \(X^k = E\), und zwar nur auf eine Weise, als ein Product \(ABC\ldots\) je einer Wurzel der Gleichungen \(X^a = E\), \(X^b = E\), \(X^c = E\), \(\ldots\) \NFolio{F17}{229}dargestellt werden. Ist nun \(H\) eine primitive Wurzel der Gleichung \(X^k = E\), so ist auch \(A\) eine primitive Wurzel der Gleichung \(X^a = E\). Denn ist \(A^x = U^a\), so ist \(H^{\frac{xk}{a}} = (ABC\ldots)^{\frac{xk}{a}} = A^{\frac{xk}{a}} = U^k\). Folglich ist \(\frac{xk}{a}\) durch \(k\), also \(x\) durch \(a\) theilbar.

Mehrere primitive Wurzeln \(A\), \(B\), \(C\), \(\ldots\) der Gleichung \(X^k = E\) in der Gruppe \(\mathfrak{H}\) heissen von einander \emph{unabhängig}, wenn die Gruppe der Potenzen von \(A\), die der Potenzen von \(B\), u. s. w., und die Gruppe der \(k\)ten Potenzen in \(\mathfrak{H}\) theilerfremd sind. Demnach kann die Gleichung \(A^x B^y C^z \ldots = U^k\) nur dann durch ein Element \(U\) der Gruppe \(\mathfrak{H}\) befriedigt werden, wenn \(x\), \(y\), \(z\), \(\ldots\) sämmtlich durch \(k\) theilbar, also die Factoren der linken Seite einzeln gleich \(E\) sind. Die Methode, mittelst deren wir soeben den Satz VIII bewiesen haben, führt, auf Systeme unabhängiger primitiver Wurzeln angewendet, zu dem Resultate: Sind \(A_1\), \(A_2\), \(\ldots\) \(A_\varkappa\) [\(B_1\), \(B_2\), \(\ldots\) \(B_\varkappa\); \(C_1\), \(C_2\), \(\ldots\) \(C_\varkappa\); \(\ldots\)] \(\varkappa\) unabhängige primitive Wurzeln der Gleichung \(X^a = E\) [\(X^b = E\), \(X^c = E\), \(\ldots\)], und sind \(a\), \(b\), \(c\), \(\ldots\) relative Primzahlen, so sind \(A_1 B_1 C_1 \ldots = H_1\), \(A_2 B_2 C_2 \ldots = H_2\), \(\ldots\), \(A_\varkappa B_\varkappa C_\varkappa \ldots = H_\varkappa\) \(\varkappa\) unabhängige primitive Wurzeln der Gleichung \(X^{abc\cdots} = E\); sind umgekehrt \(H_1\), \(H_2\), \(\ldots\) \(H_\varkappa\) irgend \(\varkappa\) solche Wurzeln, und ist \(H_\varrho = A_\varrho B_\varrho C_\varrho \ldots\), so sind \(A_1\), \(A_2\), \(\ldots\) \(A_\varkappa\) \(\varkappa\) unabhängige primitive Wurzeln der Gleichung \(X^a = E\).

Ein System unabhängiger primitiver Wurzeln der Gleichung \(X^k = E\) in der Gruppe \(\mathfrak{H}\) heisst \emph{vollständig}, wenn es in \(\mathfrak{H}\) keine primitive Wurzel dieser Gleichung giebt, die von ihnen unabhängig ist. Wählt man für \(A\) eine beliebige primitive Wurzel der Gleichung \(X^k = E\), für \(B\) eine beliebige von \(A\) unabhängige, für \(C\) eine beliebige von \(A\) und \(B\) unabhängige, u. s. w., so erhält man in der allgemeinsten Weise ein vollständiges System unabhängiger primitiver Wurzeln der Gleichung \(X^k = E\) in der Gruppe \(\mathfrak{H}\). Ob jedes solche System aus gleich vielen Elementen besteht oder nicht, bleibt vorläufig dahingestellt (vgl. \Go{de-F17-s9}{§. 9}, I).

\Head{\SecMark{F17-s4}{§ 4. Zerlegung einer Gruppe in primäre Factoren}§. 4. Zerlegung einer Gruppe in primäre Factoren.}
Sind \(A_1\), \(A_2\), \(\ldots\) \(A_h\) die Elemente einer Gruppe \(h\)ter Ordnung \(\mathfrak{H}\), \NFolio{F17}{230}so sind auch \(A_1A_\alpha\), \(A_2A_\alpha\), \(\ldots\) \(A_hA_\alpha\) die sämmtlichen \(h\) verschiedenen Elemente derselben, können sich also nur durch die Anordnung\Fn{Bezeichnet man die Substitution, welche die Elemente \(A_1, \ldots A_h\) so unter einander vertauscht, dass sie der Reihe nach gleich \(A_1A_\alpha, \ldots A_hA_\alpha\) werden, mit \(S_\alpha\), so ist \(S_\alpha S_\beta = S_\beta S_\alpha\), und \(S_1 \ldots S_h\) bilden eine (transitive) Gruppe \(\mathfrak{M}\) von \(h\) (vertauschbaren) Substitutionen unter \(h\) Buchstaben. Man kann also die Elemente jeder endlichen Gruppe auch als Substitutionen auffassen. (Herr \emph{Camille Jordan} nennt die Gruppen \(\mathfrak{H}\) und \(\mathfrak{M}\) \emph{isomorph. Traité des substitutions}, p. 56; d. J. Bd. 84, S. 101.)} von \(A_1,\penalty300  A_2,\penalty300  \ldots A_h\) unterscheiden. Mithin ist \(A_1A_\alpha \ldots A_hA_\alpha = A_1 \ldots A_h\) und folglich \(A_\alpha^h = E\). --- Oder: Gehört das Element \(A\) der Gruppe \(\mathfrak{H}\) zum Exponenten \(e\), so ist nach Satz II\textsuperscript{b}, \Go{de-F17-s2}{§. 2} \(h\) durch \(e\) theilbar, und mithin folgt aus der Gleichung \(A^e = E\) die Gleichung \(A^h = E\).

I. \emph{Jedes Element einer Gruppe \(h\)ter Ordnung genügt der Gleichung \(X^h = E\) (\Sperr{Fermat}scher Satz).}

Daher ist \(|h, \mathfrak{H}| = h\). Ist \(h\) das Product der relativen Primzahlen \(ab\), so ist nach Satz IV, \Go{de-F17-s3}{§. 3} \(|a,\penalty300  \mathfrak{H}|\,|b,\penalty300  \mathfrak{H}| = |h,\penalty300  \mathfrak{H}| = h = ab\) und folglich, weil nach Satz I, \Go{de-F17-s3}{§. 3} \(|a, \mathfrak{H}|\) keine andern Primfactoren wie \(a\), und \(|b, \mathfrak{H}|\) keine andern wie \(b\) enthält, \(|a, \mathfrak{H}| = a\) und \(|b, \mathfrak{H}| = b\) (vgl. \emph{Gauss}, Werke, Bd. II, S. 267).

II. \emph{Ist \(h\) die Ordnung der Gruppe \(\mathfrak{H}\) und \(a\) ein Divisor von \(h\), der zu seinem complementären Divisor relativ prim ist, so ist \(|a, \mathfrak{H}| = a\).}

Ist daher \(h\) gleich dem Producte der relativen Primzahlen \(abc\ldots\), so ist die Gruppe \(\mathfrak{A}\) \([\mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \ldots]\) derjenigen Elemente von \(\mathfrak{H}\), welche die Gleichung \(X^a = E\) \([X^b = E,\penalty300  X^c = E,\penalty300  \ldots]\) befriedigen, genau von der Ordnung \(a\) \([b,\penalty300  c,\penalty300  \ldots]\). Da ferner jede Wurzel der Gleichung \(X^h = E\) und zwar nur auf eine Weise als Product je einer Wurzel der Gleichungen \(X^a = E\), \(X^b = E\), \(X^c = E \ldots\) dargestellt werden kann, so ist \(\mathfrak{H}\) in \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\ldots\) zerlegbar. Wird umgekehrt die Gruppe \(\mathfrak{H}\) der Ordnung \(abc\ldots\) irgendwie als Product von Gruppen \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \ldots\) der Ordnungen \(a,\penalty300  b,\penalty300  c \ldots\) dargestellt, so müssen alle Elemente von \(\mathfrak{A}\) nach Satz I der Gleichung \(X^a = E\) genügen.

III. \emph{Sind \(a,\penalty300  b,\penalty300  c,\penalty300  \ldots\) relative Primzahlen, so kann eine Gruppe der \(abc\ldots\)ten Ordnung stets und nur auf eine Weise in Factoren der \(a\)ten, \(b\)ten, \(c\)ten, \(\ldots\) Ordnung zerlegt werden.}

\NFolio{F17}{231}Nimmt man für \(a,\penalty300  b,\penalty300  c,\penalty300  \ldots\) die Potenzen verschiedener Primzahlen, deren Product \(h\) ist, so ergiebt sich daraus der folgende Satz, durch welchen die allgemeine Theorie der Gruppen auf die der primären Gruppen zurückgeführt wird:

IV. \emph{Eine Gruppe kann stets und nur auf eine Weise in lauter primäre Factoren zerlegt werden, deren Ordnungen relative Primzahlen sind.}

\Head{\SecMark{F17-s5}{§ 5. Der Rang einer Gruppe}§. 5. Der Rang einer Gruppe.}
Bilden \(A_1, A_2 \ldots A_p\) eine Basis der Gruppe \(\mathfrak{A}\) vom Range \(p\) und \(B_1, B_2 \ldots B_q\) eine Basis der Gruppe \(\mathfrak{B}\) vom Range \(q\), so bilden diese \(p + q\) Elemente zusammen eine Basis des Productes \(\mathfrak{A}\mathfrak{B}\). Daher ist der Rang dieser Gruppe \(r \leq p + q\).

I. \emph{Der Rang eines Productes ist nicht grösser als die Summe der Rangzahlen der Factoren.}

Bilden \(A_1, A_2 \ldots A_n\) eine Basis der Gruppe \(\mathfrak{A}\), und durchlaufen \(x_1, x_2 \ldots x_n\) alle positiven und negativen ganzen Zahlen, so stellt der Ausdruck \(A_1^{x_1} A_2^{x_2} \ldots A_n^{x_n}\) alle Elemente der Gruppe dar, und jedes einzelne unendlich oft. Um sämmtliche Darstellungen eines gegebenen Elementes aus einer derselben abzuleiten, muss man alle Lösungen der Gleichung\FA{q-F17-5-1}
\[A_1^{v_1} A_2^{v_2} \ldots A_n^{v_n} = E \tag{1.}\]
ermitteln. Sei \(\mathfrak{A}_\alpha\) die Gruppe mit der Basis \(A_1, A_2 \ldots A_{\alpha-1}\) \((\mathfrak{A}_1 = \mathfrak{E})\), gehöre \(A_\alpha\) in Bezug auf diese Gruppe zum Exponenten \(a_{\alpha\alpha}\), und sei\FA{q-F17-5-2}
\[A_\alpha^{a_{\alpha\alpha}} = A_1^{-a_{\alpha 1}} A_2^{-a_{\alpha 2}} \ldots A_{\alpha-1}^{-a_{\alpha,\alpha-1}}. \tag{2.}\]
Wenn dann \(x_1, x_2 \ldots x_n\) unabhängig von einander alle positiven und negativen ganzen Zahlen durchlaufen, so stellen die linearen Formen\FA{q-F17-5-3}
\[\left\{\begin{array}{lllllll} v_1 & = & a_{11}x_1 & + & a_{21}x_2 & + \cdots + & a_{n1}x_n \\ v_2 & = & & & a_{22}x_2 & + \cdots + & a_{n2}x_n \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ v_n & = & & & & & a_{nn}x_n \end{array}\right. \tag{3.}\]
alle Lösungen der Gleichung \Go{de-q-F17-5-1}{(1.)} dar. Denn gehört ein Element \(A\) einer Gruppe \(\mathfrak{A}\) (absolut oder in Bezug auf eine gegebene Gruppe \(\mathfrak{B}\)) zum Exponenten \NFolio{F17}{232}\(a\), und ist \(A^v = E\) (oder \(A^v\) in der Gruppe \(\mathfrak{B}\) enthalten), so ist \(v\) durch \(a\) theilbar, \(v = ax\). Damit ist, wenn \(n = 1\) ist, der obige Satz bereits bewiesen. Zufolge der Gleichung \Go{de-q-F17-5-1}{(1.)} oder
\[A_n^{v_n} = A_1^{-v_1} A_2^{-v_2} \ldots A_{n-1}^{-v_{n-1}}\]
ist \(A_n^{v_n}\) in der Gruppe \(\mathfrak{A}_n\) enthalten, und folglich muss \(v_n\) durch \(a_{nn}\) theilbar sein, \(v_n = a_{nn}x_n\). Durch Combination der Gleichung \Go{de-q-F17-5-1}{(1.)} mit der aus \Go{de-q-F17-5-2}{(2.)} folgenden Relation
\[A_1^{a_{n1}} A_2^{a_{n2}} \ldots A_n^{a_{nn}} = E\]
ergiebt sich ferner
\[A_1^{v_1-a_{n1}x_n} A_2^{v_2-a_{n2}x_n} \ldots A_{n-1}^{v_{n-1}-a_{n,n-1}x_n} = E.\]
Nehmen wir also an, der Satz sei für eine Basis von \(n-1\) Elementen bereits bewiesen, so ergiebt sich daraus seine Richtigkeit für eine Basis von \(n\) Elementen. Da ferner die Zahlen \(a_{11},\penalty300  a_{22},\penalty300  \ldots a_{nn}\) alle von Null verschieden sind, mithin die \(n\) Linearformen \Go{de-q-F17-5-3}{(3.)} nicht verschwinden können, ohne dass \(x_1, x_2 \ldots x_n\) sämmtlich gleich Null sind, so stellen sie jede Lösung der Gleichung \Go{de-q-F17-5-1}{(1.)} nur ein einziges Mal dar (vgl. \emph{Gauss}, Werke, Bd. II, S. 266).

Bedeutet in der obigen Entwicklung das Gleichheitszeichen nicht absolute Gleichheit, sondern nur relative, in Bezug auf eine gewisse Gruppe \(\mathfrak{B}\), so stellt, wenn man (absolut) \(A_1^{a_{\alpha 1}} A_2^{a_{\alpha 2}} \ldots A_\alpha^{a_{\alpha\alpha}} = B_\alpha\) setzt, der Ausdruck \(B_1^{x_1} B_2^{x_2} \ldots B_n^{x_n}\) alle Elemente von \(\mathfrak{A}\) dar, welche in \(\mathfrak{B}\) enthalten sind, also, wenn \(\mathfrak{B}\) ein Divisor von \(\mathfrak{A}\) ist, alle Elemente von \(\mathfrak{B}\), und mithin bilden \(B_1, B_2 \ldots B_n\) eine Basis der Gruppe \(\mathfrak{B}\). Ist folglich \(n\) der Rang von \(\mathfrak{A}\), so kann der Rang von \(\mathfrak{B}\) nicht grösser als \(n\) sein.

II. \emph{Der Rang eines Divisors einer Gruppe ist nicht grösser als der Rang der ganzen Gruppe.}

II\textsuperscript{a}. \emph{Jeder Divisor einer elementaren Gruppe ist wieder eine elementare Gruppe.}

Sind die Ordnungen \(a,\penalty300  b,\penalty300  c \ldots\) der Gruppen \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C} \ldots\) relative Primzahlen, so ist die Ordnung ihres Products \(\mathfrak{H} = \mathfrak{A}\mathfrak{B}\mathfrak{C} \ldots\) gleich \(h = abc\ldots\). Bilden ferner \(A_1, A_2 \ldots\) eine Basis von \(\mathfrak{A}\), \(B_1, B_2 \ldots\) eine Basis von \(\mathfrak{B}\) u. s. w., so bilden \(A_1B_1C_1 \ldots = H_1\), \(A_2B_2C_2 \ldots = H_2\) eine \NFolio{F17}{233}Basis von \(\mathfrak{H}\). Denn jedes Element \(H\) von \(\mathfrak{H}\) kann, und zwar nur auf eine Weise, als Product von Elementen
\[A = A_1^{a_1} A_2^{a_2} \ldots, \; B = B_1^{b_1} B_2^{b_2} \ldots, \; C = C_1^{c_1} C_2^{c_2} \ldots, \ldots,\]
die respective den Gruppen \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C} \ldots\) angehören, dargestellt werden. Da alle Elemente der Gruppe \(a\)ter Ordnung \(\mathfrak{A}\) nach Satz I, \Go{de-F17-s4}{§. 4} der Gleichung \(A^a = E\) genügen, so ist, wenn \(x \equiv y \pmod{a}\) ist, auch \(A^x = A^y\). Weil nun \(a,\penalty300  b,\penalty300  c \ldots\) relative Primzahlen sind, so kann man eine Zahl \(x_\varrho\) bestimmen, welche gleichzeitig die Congruenzen
\[x_\varrho \equiv a_\varrho \pmod{a}, \; x_\varrho \equiv b_\varrho \pmod{b}, \; x_\varrho \equiv c_\varrho \pmod{c} \ldots\]
befriedigt. Dann ist
\[A = A_1^{x_1} A_2^{x_2} \ldots, \; B = B_1^{x_1} B_2^{x_2} \ldots, \; C = C_1^{x_1} C_2^{x_2} \ldots, \ldots\]
und daher
\[H = ABC \ldots = H_1^{x_1} H_2^{x_2} \ldots.\]
Ist also unter den Gruppen \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \ldots\) wenigstens eine vom Range \(r\) und keine von höherem Range, so ist der Rang von \(\mathfrak{H}\) nicht grösser als \(r\). Nach Satz II ist er aber auch nicht kleiner als \(r\).

III. \emph{Der Rang eines Productes mehrerer Gruppen, deren Ordnungen relative Primzahlen sind, ist gleich dem Range derjenigen Factoren, welche vom höchsten Range sind.}

Sind die Ordnungen der Gruppen \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \ldots\) relative Primzahlen, gehören \(A_1, A_2 \ldots\) der Gruppe \(\mathfrak{A}\), \(B_1, B_2 \ldots\) der Gruppe \(\mathfrak{B}\) an u. s. w., und bilden \(H_1 = A_1 B_1 C_1 \ldots\), \(H_2 = A_2 B_2 C_2 \ldots\) u. s. w. eine Basis der Gruppe \(\mathfrak{H} = \mathfrak{A}\mathfrak{B}\mathfrak{C} \ldots\), so bilden \(A_1, A_2 \ldots\) eine Basis von \(\mathfrak{A}\). Denn ist \(A\) irgend ein Element von \(\mathfrak{A}\), so ist es auch ein Element von \(\mathfrak{H}\), kann also auf die Form \(A = H_1^{a_1} H_2^{a_2} \ldots\) gebracht werden. Da ferner \(a\) und \(\frac{h}{a}\) relative Primzahlen sind, so kann man eine Zahl \(x\) bestimmen, welche gleichzeitig die Congruenzen \(x \equiv 1 \pmod{a}\), \(x \equiv 0 \pmod{\frac{h}{a}}\) befriedigt. Dann ist
\[A = A^x = H_1^{a_1 x} H_2^{a_2 x} \ldots \equiv A_1^{a_1 x} A_2^{a_2 x} \ldots,\text{\Sic{f159}}\]
weil die \(\frac{h}{a}\)ten Potenzen von \(B_\varrho, C_\varrho \ldots\) sämmtlich gleich \(E\) sind. Aus diesen Entwicklungen ergiebt sich die Folgerung:

\NFolio{F17}{234}III\textsuperscript{a}. \emph{Das Product mehrerer elementaren Gruppen, deren Ordnungen relative Primzahlen sind, ist wieder eine elementare Gruppe. Das Product aus je einem Elemente jeder dieser Gruppen ist stets und nur dann ein primitives Element der Productgruppe, wenn jeder einzelne Factor ein primitives Element seiner Gruppe ist.}

\Head{\SecMark{F17-s6}{§ 6. Zerlegung einer Gruppe in elementare Gruppen}§. 6. Zerlegung einer Gruppe in elementare Gruppen.}
Das kleinste gemeinschaftliche Vielfache \(e\) mehrerer Zahlen \(a,\penalty300  b,\penalty300  c \ldots\) kann man in Factoren \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots\) zerlegen, die relative Primzahlen sind, und von denen \(\alpha\) in \(a\), \(\beta\) in \(b\), \(\gamma\) in \(c \ldots\) aufgeht (\emph{Gauss}, D. A., 73). Gehören nun \(A,\penalty300  B,\penalty300  C \ldots\) zu den Exponenten \(a,\penalty300  b,\penalty300  c \ldots\), so gehören \(A^{\frac{a}{\alpha}},\penalty300  B^{\frac{b}{\beta}},\penalty300  C^{\frac{c}{\gamma}} \ldots\) zu den Exponenten \(\alpha,\penalty300  \beta,\penalty300  \gamma \ldots\), und da diese relative Primzahlen sind, so gehört nach Satz III\textsuperscript{a}, \Go{de-F17-s5}{§. 5} \(A^{\frac{a}{\alpha}} B^{\frac{b}{\beta}} C^{\frac{c}{\gamma}} \ldots\) zu dem Exponenten \(e\).

I. \emph{Ist \(e\) das kleinste gemeinschaftliche Vielfache der Exponenten, zu welchen die Basiselemente einer Gruppe gehören, so ist die Ordnung jedes Elementes derselben ein Divisor von \(e\), und es giebt Elemente in der Gruppe, deren Ordnung gleich \(e\) ist.}

Daher ist \(e\) der grösste unter allen Exponenten, zu welchen Elemente von \(\mathfrak{H}\) gehören. Es muss folglich, wenn unter den Ordnungen aller Elemente einer Gruppe \(e\) die grösste ist, jede andere in \(e\) aufgehen, und mithin muss die \(e\)te Potenz jedes Elementes von \(\mathfrak{H}\) gleich \(E\) sein.

Alle diese Sätze gelten auch für die relative Gleichheit der Elemente. Ist unter allen Exponenten, zu welchen die Elemente von \(\mathfrak{H}\) in Bezug auf die Gruppe \(\mathfrak{A}\) [\(\mathfrak{B}\)] gehören, \(a\) [\(b\)] der grösste, und ist \(\mathfrak{A}\) durch \(\mathfrak{B}\) theilbar, so ist \(b\) durch \(a\) theilbar. Denn die \(b\)te Potenz jedes Elementes \(H\) von \(\mathfrak{H}\) ist in \(\mathfrak{B}\), also auch in \(\mathfrak{A}\) enthalten; gehört also \(H\) in Bezug auf die Gruppe \(\mathfrak{A}\) zum Exponenten \(a\), so muss nach \Go{de-F17-s1}{§. 1} \(a\) in \(b\) aufgehen.

Ist \(e_1\) der grösste der Exponenten, zu welchen die Elemente der Gruppe \(h\)ter Ordnung \(\mathfrak{H}\) gehören, so ist nach Satz II\textsuperscript{b}, \Go{de-F17-s2}{§. 2} die Zahl \(h\) \NFolio{F17}{235}durch \(e_1\) theilbar, und die \(e_1\)te Potenz jedes Elementes ist gleich \(E\). Gehört das Element \(H_1\) der Gruppe \(\mathfrak{H}\) zum Exponenten \(e_1\), und ist \(\mathfrak{H}_1\) die Gruppe der Potenzen von \(H_1\), so ist, falls \(h = e_1\) ist, \(\mathfrak{H} = \mathfrak{H}_1\). Ist aber \(h > e_1\), und ist \(e_2\) der grösste der Exponenten, zu welchen die Elemente von \(\mathfrak{H}\) in Bezug auf \(\mathfrak{H}_1\) gehören, so ist \(e_2 > 1\) und ein Divisor von \(e_1\), und die \(e_2\)te Potenz jedes Elementes von \(\mathfrak{H}\) ist ein Element von \(\mathfrak{H}_1\). Ist \(A\) ein Element der Gruppe \(\mathfrak{H}\), welches in Bezug auf \(\mathfrak{H}_1\) zum Exponenten \(e_2\) gehört, und \(A^{e_2} = H_1^a\), so ist
\[E = A^{e_1} = H_1^{ae_1:e_2},\]
folglich ist \(ae_1 : e_2\) durch \(e_1\), also \(a\) durch \(e_2\) theilbar. Setzt man daher \(AH_1^{-a:e_2} = H_2\), so ist \(H_2^{e_2} = E\), und da \(A\) und \(H_2\) in Bezug auf \(\mathfrak{H}_1\) einander gleich sind, so gehört \(H_2\) in Bezug auf \(\mathfrak{H}_1\) zu demselben Exponenten \(e_2\) wie \(A\). Die Gleichung \(H_1^{x_1} H_2^{x_2} = E\) oder \(H_2^{x_2} = H_1^{-x_1}\) kann daher nur dann bestehen, wenn \(x_2\) durch \(e_2\) theilbar, also \(H_2^{x_2} = E\), und folglich auch \(H_1^{x_1} = E\), also \(x_1\) durch \(e_1\) theilbar ist. Die Gruppe \(\mathfrak{H}_2\) der Potenzen von \(H_2\) ist folglich zur Gruppe \(\mathfrak{H}_1\) theilerfremd, und mithin ist die Ordnung der Gruppe \(\mathfrak{H}_1 \mathfrak{H}_2\) gleich \(e_1 e_2\). Da dieselbe ein Divisor von \(\mathfrak{H}\) ist, so ist \(h\) durch \(e_1 e_2\) theilbar. Ist \(h = e_1 e_2\), so ist \(\mathfrak{H} = \mathfrak{H}_1 \mathfrak{H}_2\). Ist aber \(h > e_1 e_2\), und ist \(e_3\) der grösste der Exponenten, zu welchen die Elemente von \(\mathfrak{H}\) in Bezug auf \(\mathfrak{H}_1 \mathfrak{H}_2\) gehören, so ist \(e_3 > 1\) und ein Divisor von \(e_2\), und die \(e_3\)te Potenz jedes Elementes von \(\mathfrak{H}\) ist ein Element von \(\mathfrak{H}_1 \mathfrak{H}_2\). Gehört \(B\) in Bezug auf \(\mathfrak{H}_1 \mathfrak{H}_2\) zum Exponenten \(e_3\), und ist \(B^{e_3} = H_1^a H_2^b\), so ist
\[H_2^{be_2:e_3} = B^{e_2} H_1^{-ae_2:e_3}.\]
Da die \(e_2\)te Potenz jedes Elementes \(B\) der Gruppe \(\mathfrak{H}_1\) angehört, so ist daher die \(be_2:e_3\)te Potenz von \(H_2\) ein Element von \(\mathfrak{H}_1\), und folglich ist, da \(H_2\) in Bezug auf \(\mathfrak{H}_1\) zum Exponenten \(e_2\) gehört, \(be_2 : e_3\) durch \(e_2\), also \(b\) durch \(e_3\) theilbar. Ferner ist
\[E = B^{e_1} = H_1^{ae_1:e_3} H_2^{be_1:e_3},\]
und folglich ist \(ae_1 : e_3\) durch \(e_1\), also \(a\) durch \(e_3\) theilbar. Setzt man daher \(BH_1^{-a:e_3} H_2^{-b:e_3} = H_3\), so ist \(H_3^{e_3} = E\), und \(H_3\) gehört in Bezug auf \(\mathfrak{H}_1 \mathfrak{H}_2\) zum Exponenten \(e_3\). Ist \(\mathfrak{H}_3\) die Gruppe der Potenzen von \(H_3\), so \NFolio{F17}{236}sind \(\mathfrak{H}_1 \mathfrak{H}_2\) und \(\mathfrak{H}_3\) theilerfremd, und \(h\) ist durch die Ordnung \(e_1 e_2 e_3\) der Gruppe \(\mathfrak{H}_1 \mathfrak{H}_2 \mathfrak{H}_3\) theilbar. Ist \(h = e_1 e_2 e_3\), so ist \(\mathfrak{H} = \mathfrak{H}_1 \mathfrak{H}_2 \mathfrak{H}_3\); ist \(h > e_1 e_2 e_3\), so setzt man das Verfahren fort. Da die Zahlen \(e_1, e_2 \ldots e_\varrho\) alle grösser als 1 sind und \(h\) durch ihr Product theilbar ist, so muss das Verfahren nach einer endlichen Anzahl von Schritten abbrechen. Mithin kann \(\mathfrak{H}\) in die Factoren \(\mathfrak{H}_1 \mathfrak{H}_2 \ldots \mathfrak{H}_r\) zerlegt werden, wo \(\mathfrak{H}_\varrho\) eine elementare Gruppe ist. Es kann also jedes Element von \(\mathfrak{H}\) auf die Form \(H_1^{x_1} H_2^{x_2} \ldots H_r^{x_r}\) gebracht werden, wo die Elemente \(H_1, H_2 \ldots H_r\) von einander unabhängig sind. Gehört \(H_\varrho\) zum Exponenten \(e_\varrho\), so ist von den Zahlen \(e_1, e_2 \ldots e_r\) jede durch die folgende theilbar\Fn{Die obige Deduction bildet den Hauptinhalt der in der Einleitung citirten Abhandlung des Herrn \emph{Schering} und ist von Herrn \emph{Kronecker} l. c. reproducirt worden. Eine andere Ableitung der obigen Resultate findet man in \Go{de-F17-s10}{§. 10}.}.

II. \emph{Jede Gruppe, die nicht elementar ist, kann in Factoren zerlegt werden, die elementare Gruppen sind, und man kann dieselben so wählen und anordnen, dass von ihren Ordnungen jede durch die folgende theilbar ist.}

\Head{\SecMark{F17-s7}{§ 7. Die Invarianten einer Gruppe}§. 7. Die Invarianten einer Gruppe.}
Ein System \(H_1,\penalty300  H_2,\penalty300  \ldots H_r\) von Elementen der Gruppe \(\mathfrak{H}\), soll eine \emph{normale Basis} dieser Gruppe heissen, wenn es folgende drei Eigenschaften hat:

1) Jedes Element von \(\mathfrak{H}\) kann auf die Form \(H_1^{x_1} H_2^{x_2} \ldots H_r^{x_r}\) gebracht werden,

2) die Gleichung \(H_1^{v_1} H_2^{v_2} \ldots H_r^{v_r} = E\) kann nur bestehen, wenn jeder einzelne Factor der linken Seite für sich gleich \(E\) ist,

3) gehört \(H_\varrho\) zum Exponenten \(e_\varrho\), so ist \(e_\varrho\) durch \(e_{\varrho+1}\) theilbar, und \(e_r > 1\).

Ist dann \(H_1^{x_1} \ldots H_r^{x_r} = H_1^{y_1} \ldots H_r^{y_r}\), so ist \(H_1^{x_1-y_1} \ldots H_r^{x_r-y_r} = E\) und daher \(x_1 \equiv y_1 \pmod{e_1} \ldots x_r \equiv y_r \pmod{e_r}\). Damit also das Element \(X = H_1^{x_1} \ldots H_r^{x_r}\) die Gleichung \(X^k = E\) befriedige, ist nothwendig und hinreichend, dass \(kx_\varrho \equiv 0 \pmod{e_\varrho}\) sei (\(\varrho = 1,\penalty300  2,\penalty300  \ldots r\)). Die Anzahl der \NFolio{F17}{237}\(\pmod{e_\varrho}\) incongruenten Lösungen der Congruenz \(kx_\varrho \equiv 0 \pmod{e_\varrho}\) ist gleich dem grössten gemeinsamen Divisor \(s_\varrho\) von \(k\) und \(e_\varrho\). Die Anzahl der verschiedenen Elemente von \(\mathfrak{H}\), welche der Gleichung \(X^k = E\) genügen, ist folglich gleich
\[|k, \mathfrak{H}| = s_1 s_2 \ldots s_r. \tag{1.}\]

Ist \(k\) gleich \(e_r\) oder ein Divisor von \(e_r\), so ist \(s_\varrho = k\) und daher \(|k, \mathfrak{H}| = k^r\). Da die Gruppe \(\mathfrak{H}\) eine Basis von \(r\) Elementen besitzt, so ist wenn mit \(q\) der Rang von \(\mathfrak{H}\) bezeichnet wird, \(q \leq r\). Ist ferner \(p\) der Rang der Gruppe \(\mathfrak{K}\), welche von den Elementen von \(\mathfrak{H}\) gebildet wird, die der Gleichung \(X^k = E\) genügen, so ist nach Satz II, \Go{de-F17-s5}{§. 5} \(p \leq q \leq r\). Die Ordnung \(|k, \mathfrak{H}|\) dieser Gruppe ist nach Satz I\textsuperscript{d}, \Go{de-F17-s2}{§. 2} ein Divisor von \(k^p\). Ist nun \(k = e_r\), so ist \(|k, \mathfrak{H}| = k^r\), demnach \(k^r\) ein Divisor von \(k^p\), und daher \(r \leq p\). Mithin ist \(p = q = r\)\Fn{Dass \(r\) der Rang von \(\mathfrak{H}\) ist, giebt Herr \emph{Kronecker} (Berl. Mon. Ber. 1877, S. 847) ohne nähere Begründung an.}. --- Ist \(k\) kein Divisor von \(e_r\), so ist \(s_r < k\) und \(s_\varrho \leq k\) \((\varrho = 1, 2 \ldots r-1)\) und daher \(|k, \mathfrak{H}| < k^r\). Daraus folgt:

I. \emph{Der Rang \(r\) einer Gruppe ist dadurch bestimmt, dass es Zahlen \(k > 1\) giebt, für welche \(|k, \mathfrak{H}| = k^r\) ist, und keine Zahl \(k\), für welche \(|k, \mathfrak{H}| > k^r\) ist.}

Daraus ergiebt sich die Folgerung (\emph{Gauss}, D. A., 84):

I\textsuperscript{a}. \emph{Damit eine Gruppe elementar sei, ist nothwendig und hinreichend, dass die Gleichung \(X^k = E\) für keinen Werth von \(k\) mehr als \(k\) Wurzeln in der Gruppe habe.}

Ist \(h = a^\alpha\) eine Potenz einer Primzahl \(a\), so ist auch \(e_r\) eine Potenz von \(a\), also durch \(a\) theilbar.

I\textsuperscript{b}. \emph{Der Rang \(r\) einer primären Gruppe, deren Ordnung eine Potenz der Primzahl \(a\) ist, wird durch die Gleichung \(|a, \mathfrak{H}| = a^r\) bestimmt.}

Nach Satz I ist die Zahl \(r\) von der Wahl der normalen Basis unabhängig. Dasselbe gilt von der Zahl \(e_r\); denn sie ist die grösste Zahl \(k\), für welche \(|k, \mathfrak{H}| = k^r\) ist, und nur wenn \(k\) ein Divisor von \(e_r\) ist, kann diese Gleichung stattfinden.

Ist \(k\) durch \(e_r\) theilbar und ein Divisor von \(e_{r-1}\), so ist \(s_r = e_r\), \NFolio{F17}{238}\(s_\varrho = k\) \((\varrho = 1,\penalty300  2,\penalty300  \ldots r-1)\) und daher \(|k, \mathfrak{H}| = e_r k^{r-1}\). Ist \(k\) nicht durch \(e_r\) theilbar, so ist \(s_r < e_r\), \(s_\varrho \leq k\) und folglich \(|k, \mathfrak{H}| < e_r k^{r-1}\). Ist \(k\) kein Divisor von \(e_{r-1}\), so ist \(s_r \leq e_r\), \(s_{r-1} < k\), \(s_\varrho \leq k\) \((\varrho = 1, 2 \ldots r-2)\) und daher \(|k, \mathfrak{H}| < e_r k^{r-1}\). Daher ist \(e_{r-1}\) die grösste Zahl \(k\), für welche \(|k, \mathfrak{H}| = e_r k^{r-1}\) ist, und nur wenn \(k\) ein Divisor von \(e_{r-1}\) und durch \(e_r\) theilbar ist, kann diese Gleichung stattfinden.

Allgemein ergiebt sich, nachdem \(e_r\), \(e_{r-1} \ldots e_{\varrho+1}\) unabhängig von der Wahl der normalen Basis definirt sind, \(e_\varrho\) durch die folgende Regel: \(e_\varrho\) ist die grösste Zahl \(k\), für welche\FA{q-F17-7-2}
\[|k, \mathfrak{H}| = e_r e_{r-1} \ldots e_{\varrho+1} k^\varrho \tag{2.}\]
ist, und nur wenn \(k\) ein Divisor von \(e_\varrho\) und durch \(e_{\varrho+1}\) theilbar ist, kann diese Gleichung stattfinden. Daher kann man \(e_\varrho\) auch als die grösste durch \(e_{\varrho+1}\) theilbare Zahl \(k\) definiren, welche der Gleichung \Go{de-q-F17-7-2}{(2.)} genügt.

Die Zahlen \(e_1, e_2 \ldots e_r\), deren Product gleich \(h\) ist, sind folglich von der Wahl der normalen Basis unabhängig; sie werden die \emph{Elementartheiler} der Ordnung \(h\) oder die \emph{Invarianten} der Gruppe \(\mathfrak{H}\)\Fn{Was wir eine elementare Gruppe nennen, bezeichnet \emph{Gauss} als eine reguläre Gruppe, und er nennt die Zahl \(e_2 e_3 \ldots e_r = \frac{h}{e_1}\) den Irregularitätsexponenten. Da indessen nicht nur die Ordnung \(h\) und ihr erster Elementartheiler \(e_1\), sondern auch alle übrigen Elementartheiler Invarianten sind, so schien es uns passend, von diesem Namen abzugehen. Das Problem, den Irregularitätsexponenten einer Determinante \(D\) zu bestimmen, über welches \emph{Gauss} (D. A. 306) einige Andeutungen giebt, wäre demnach genauer dahin zu präcisiren, die Klassenanzahl der Formen von der Determinante \(D\) in ihre Elementartheiler zu zerlegen. Vgl. \emph{Stephen Smith, Report of the 32. meeting of the Brit. Ass. for the adv. of science 1862. p. 524.}} genannt, und zwar \(e_\varrho\) die \(\varrho\)te Invariante. Es ist zweckmässig, falls \(\varrho > r\) ist, \(e_\varrho = 1\) zu setzen.

Wir haben oben zuerst \(e_r\), dann \(e_{r-1}\) u. s. w., zuletzt \(e_1\) unabhängig von der Wahl der normalen Basis definirt. Man kann diese Zahlen aber auch in der umgekehrten Reihenfolge charakterisiren: \(e_1\) ist die kleinste Zahl \(k\), für welche \((k, \mathfrak{H}) = 1\) ist, und nur wenn \(k\) ein Vielfaches von \(e_1\) ist, kann diese Gleichung bestehen. \(e_2\) ist die kleinste Zahl \(k\), für welche \((k, \mathfrak{H}) = \frac{e_1}{k}\) ist, und nur wenn \(k\) ein Vielfaches von \(e_2\) und ein Divisor von \(e_1\) ist, kann diese Gleichung bestehen. Allgemein ist \(e_{\varrho+1}\) die kleinste Zahl \(k\), für welche\NFolio{F17}{239}\FA{q-F17-7-3}
\[(k, \mathfrak{H}) = \frac{e_1 e_2 \ldots e_\varrho}{k^\varrho} \tag{3.}\]
ist, und nur wenn \(k\) ein Vielfaches von \(e_{\varrho+1}\) und ein Divisor von \(e_\varrho\) ist, kann diese Gleichung stattfinden; \(e_{\varrho+1}\) ist also der kleinste Divisor von \(e_\varrho\), welcher der Gleichung \Go{de-q-F17-7-3}{(3.)} genügt.

Ist \(\mathfrak{K}\) die Gruppe der \(k\)ten Potenzen in \(\mathfrak{H}\) und \(r_k\) der Rang von \(\mathfrak{K}\), also \(r_1 = r\), so kann man den Beweis für die Invarianz der Zahlen \(e_\varrho\), anstatt auf die Betrachtung der Ordnung \((k, \mathfrak{H})\) der Gruppe \(\mathfrak{K}\), auch auf die Betrachtung ihres Ranges \(r_k\) stützen. Ist \(q_\varrho\) das kleinste gemeinschaftliche Vielfache von \(k\) und \(e_\varrho\), so gehört \(H_\varrho^k\) zum Exponenten \(q_\varrho : k\). Ist \(k\) durch \(e_{s+1}\), aber nicht durch \(e_s\) theilbar, so stellt der Ausdruck
\[(H_1^{x_1} H_2^{x_2} \ldots H_r^{x_r})^k = (H_1^k)^{x_1} (H_2^k)^{x_2} \ldots (H_s^k)^{x_s}\]
alle Elemente von \(\mathfrak{K}\) dar, und folglich bilden \(H_1^k,\penalty300  H_2^k,\penalty300  \ldots H_s^k\) eine Basis von \(\mathfrak{K}\), und zwar eine normale, weil sie von einander unabhängig sind, \(q_\sigma : k\) durch \(q_{\sigma+1} : k\) theilbar und \(q_s : k > 1\) ist. Nach der obigen Entwicklung ist daher \(s\) der Rang von \(\mathfrak{K}\).

II. \emph{Ist \(e_\varrho\) die \(\varrho\)te Invariante einer Gruppe \(\mathfrak{H}\), und ist \(k\) durch \(e_{s+1}\), aber nicht durch \(e_s\) theilbar, so ist \(s\) der Rang der Gruppe der \(k\)ten Potenzen in \(\mathfrak{H}\).}

II\textsuperscript{a}. \emph{Ist der Rang der Gruppe der \(k\)ten Potenzen in einer Gruppe \(\mathfrak{H}\) kleiner als \(\varrho\), so ist \(k\) durch die \(\varrho\)te Invariante der Gruppe theilbar.}

Ist \(e_\lambda > e_{\lambda+1} = e_{\lambda+2} = \cdots = e_{\lambda+\mu} > e_{\lambda+\mu+1}\), so ist daher, falls \(k = e_{\lambda+1}\) ist, \(r_k = \lambda\), falls aber \(k < e_{\lambda+1}\) ist, \(r_k \geq \lambda + \mu\), und falls \(k = e_{\lambda+\mu+1}\) ist, \(r_k = \lambda + \mu\). Daraus folgt:

III. \emph{Ist \(e_\varrho\) die \(\varrho\)te Invariante einer Gruppe \(\mathfrak{H}\) und \(r_k\) der Rang der Gruppe der \(k\)ten Potenzen in \(\mathfrak{H}\), so sind, falls \(r_e\) um \(\mu\) kleiner ist als die kleinste der Zahlen \(r_1, r_2 \ldots r_{e-1}\), genau \(\mu\) der Zahlen \(e_\varrho\) gleich \(e\); ist aber \(r_e\) nicht kleiner als jede der Zahlen \(r_1, r_2 \ldots r_{e-1}\), so ist keine der Zahlen \(e_\varrho\) gleich \(e\).}

Mithin sind die Zahlen \(e_\varrho\) von der Wahl der normalen Basis unabhängig.

Ist \(k = e_\varrho\), so ist nach Satz II der Rang von \(\mathfrak{K}\) kleiner als \(\varrho\). Ist nun \(\mathfrak{H}'\) irgend ein Divisor von \(\mathfrak{H}\), und ist \(\mathfrak{K}'\) die Gruppe der \(k\)ten Potenzen \NFolio{F17}{240}in \(\mathfrak{H}'\), so ist auch \(\mathfrak{K}'\) ein Divisor von \(\mathfrak{K}\). Mithin ist nach Satz II, \Go{de-F17-s5}{§. 5} der Rang von \(\mathfrak{K}'\) nicht grösser als der Rang von \(\mathfrak{K}\), also ebenfalls kleiner als \(\varrho\). Nach Satz II\textsuperscript{a} ist folglich \(k\) durch die \(\varrho\)te Invariante \(e'_\varrho\) von \(\mathfrak{H}'\) theilbar.

IV. \emph{Die \(\varrho\)te Invariante eines Divisors einer Gruppe geht in der \(\varrho\)ten Invariante der Gruppe auf.}

Sind umgekehrt \(e'_1,\penalty300  e'_2,\penalty300  \ldots e'_s > 1\) irgend \(s\) Zahlen, von denen \(e'_\sigma\) in \(e'_{\sigma-1}\) und in \(e_\sigma\) aufgeht, so bilden \(H_1^{e_1 : e'_1},\penalty300  H_2^{e_2 : e'_2},\penalty300  \ldots H_s^{e_s : e'_s}\) eine normale Basis eines Divisors von \(\mathfrak{H}\), dessen \(\sigma\)te Invariante \(e'_\sigma\) ist.

\Sperr{Anmerkung.} Ist \(\mathfrak{F}\) die Gruppe derjenigen Elemente von \(\mathfrak{H}\), welche der Gleichung \(X^2 = E\) genügen, so ist die erste Invariante von \(\mathfrak{F}\) gleich 2 (ausser für \(\mathfrak{F} = \mathfrak{E}\)), und folglich sind auch alle übrigen gleich 2. Ist \(s\) der Rang dieser Gruppe, und bilden \(F_1, F_2 \ldots F_s\) eine normale Basis derselben, so stellt der Ausdruck \(F_1^{x_1} F_2^{x_2} \ldots F_s^{x_s}\) alle Elemente von \(\mathfrak{F}\) und jedes nur einmal dar, wenn man jeder der Variabeln \(x_\sigma\) unabhängig von den andern die Werthe 0 und 1 beilegt. Das Product aller Elemente von \(\mathfrak{F}\) ist daher gleich \((F_1 F_2 \ldots F_s) 2^{s-1}\)\Sic{f160}, also gleich \(E\), wenn \(s > 1\) ist, und gleich \(F_1\), wenn \(s = 1\) ist. Ist \(A\) ein Element von \(\mathfrak{H}\), welches nicht der Gleichung \(X^2 = E\) genügt, so genügt auch \(A^{-1}\) derselben nicht und ist von \(A\) verschieden; das Product dieser beiden Elemente ist gleich \(E\). Daraus ergiebt sich leicht der (\emph{Wilson}sche) Satz:

\emph{Das Product aller Elemente einer Gruppe ist gleich \(E\), ausser wenn es in dieser Gruppe nur ein einziges von \(E\) verschiedenes Element \(F\) giebt, das der Gleichung \(X^2 = E\) genügt; in diesem Falle ist jenes Product gleich \(F\).}

\Head{\SecMark{F17-s8}{§ 8. Zerlegung einer Gruppe in irreductible Factoren}§. 8. Zerlegung einer Gruppe in irreductible Factoren.}
Eine Gruppe, deren Ordnung durch mehr als eine Primzahl theilbar ist, kann nach \Go{de-F17-s4}{§. 4} in mehrere primäre Gruppen, und eine Gruppe, deren Rang \(r > 1\) ist, nach \Go{de-F17-s6}{§. 6} in \(r\) elementare Gruppen zerlegt werden. Damit also eine Gruppe unzerlegbar sei, ist nothwendig, dass ihre Ordnung eine Potenz einer Primzahl, \(p^\pi\), und ihr Rang gleich 1 ist. Diese Bedingungen sind aber auch hinreichend, es kann sogar eine Gruppe \(\mathfrak{H}\), welche sie erfüllt, nicht einmal als Product von zwei Factoren \(\mathfrak{A}\) und \(\mathfrak{B}\) \NFolio{F17}{241}dargestellt werden, ohne dass einer derselben gleich der ganzen Gruppe ist. Denn da \(\mathfrak{H}=\mathfrak{A}\mathfrak{B}\) durch \(\mathfrak{A}\) und \(\mathfrak{B}\) theilbar ist, so müssen nach Satz II, \Go{de-F17-s2}{§. 2} die Ordnungen von \(\mathfrak{A}\) und \(\mathfrak{B}\) Potenzen von \(p\), etwa \(p^{\alpha}\) und \(p^{\beta}\) sein, wo \(\alpha\) und \(\beta\) nicht grösser als \(\pi\) sind. Jedes Element \(H\) der Gruppe \(\mathfrak{H}\) ist das Product aus einem Elemente \(A\) von \(\mathfrak{A}\) und einem Elemente \(B\) von \(\mathfrak{B}\). Da nun nach Satz I, \Go{de-F17-s4}{§. 4} \(A^{p^{\alpha}}=E\) und \(B^{p^{\beta}}=E\) ist, so ist auch, falls \(\alpha\geq\beta\) ist, \(H^{p^{\alpha}}=E\). In der elementaren Gruppe \(\mathfrak{H}\) giebt es aber primitive Elemente, die zum Exponenten \(p^{\pi}\) gehören; wählt man für \(H\) ein solches, so erkennt man, dass \(\alpha\) nicht kleiner als \(\pi\) sein kann. Mithin muss \(\alpha=\pi\) und folglich \(\mathfrak{A}=\mathfrak{H}\) sein. Demzufolge kann man die Definition, welche wir in \Go{de-F17-s1}{§. 1} von einer unzerlegbaren Gruppe gegeben haben, auch durch die folgende ersetzen:

\emph{Eine Gruppe heisst unzerlegbar oder irreductibel, wenn sie nicht gleich dem Producte zweier Factoren sein kann, ohne dass einer derselben gleich der ganzen Gruppe ist.}

I. \emph{Damit eine Gruppe unzerlegbar sei, ist nothwendig und hinreichend, dass sie primär und elementar ist.}

Eine Gruppe \(\mathfrak{H}\), die nicht unzerlegbar ist, kann nach \Go{de-F17-s1}{§. 1} in lauter irreductible Factoren\FA{q-F17-8-1}
\[\mathfrak{H}=\mathfrak{A}_1\mathfrak{A}_2\ldots\mathfrak{B}_1\mathfrak{B}_2\ldots\mathfrak{C}_1\mathfrak{C}_2\ldots \tag{1.}\]
zerlegt werden. Die Ordnungen derselben seien\FA{q-F17-8-2}
\[a^{\alpha_1}, a^{\alpha_2}\ldots b^{\beta_1}, b^{\beta_2}\ldots c^{\gamma_1}, c^{\gamma_2}\ldots, \tag{2.}\]
wo \(a,\penalty300  b,\penalty300  c\ldots\) verschiedene Primzahlen bedeuten. Sind \(A_{\varrho},\penalty300  B_{\varrho},\penalty300  C_{\varrho}\ldots\) primitive Elemente der elementaren Gruppen \(\mathfrak{A}_{\varrho},\penalty300  \mathfrak{B}_{\varrho},\penalty300  \mathfrak{C}_{\varrho}\ldots\), so heissen sie auch primitive Elemente der Gruppe \(\mathfrak{H}\), und die von ihnen gebildete Basis\FA{q-F17-8-3}
\[A_1, A_2\ldots B_1, B_2\ldots C_1, C_2\ldots \tag{3.}\]
heisst eine \emph{reducirte Basis} der Gruppe \(\mathfrak{H}\). Setzt man nun
\[\mathfrak{A}_1\mathfrak{A}_2\ldots=\mathfrak{A},\ \mathfrak{B}_1\mathfrak{B}_2\ldots=\mathfrak{B},\ \mathfrak{C}_1\mathfrak{C}_2\ldots=\mathfrak{C}\ldots, \tag{4.}\]
\[\alpha_1+\alpha_2+\cdots=\alpha,\ \beta_1+\beta_2+\cdots=\beta,\ \gamma_1+\gamma_2+\cdots=\gamma\ldots, \tag{5.}\]
so sind \(a^{\alpha},\penalty300  b^{\beta},\penalty300  c^{\gamma}\ldots\) die Ordnungen der primären Gruppen \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C}\ldots\) und \(h=a^{\alpha}b^{\beta}c^{\gamma}\ldots\) die Ordnung ihres Productes \(\mathfrak{H}=\mathfrak{A}\mathfrak{B}\mathfrak{C}\ldots\). Wie also auch die Zerlegung \Go{de-q-F17-8-1}{(1.)} ausgeführt sein möge, so müssen doch nach \Go{de-F17-s4}{§. 4} die Gruppen \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C}\ldots\) stets die nämlichen sein.

\NFolio{F17}{242}Ist die Anzahl der irreductiblen Factoren \(\mathfrak{A}_1, \mathfrak{A}_2\ldots\) von \(\mathfrak{A}\) gleich \(r\), und denkt man sich dieselben so geordnet, dass die Zahlen \(\alpha_1, \alpha_2\ldots\alpha_r\) eine abnehmende Reihe bilden, so bilden \(A_1, A_2\ldots A_r\) eine normale Basis von \(\mathfrak{A}\), da \(\mathfrak{A}_1, \mathfrak{A}_2\ldots\mathfrak{A}_r\) theilerfremd sind, der Exponent \(a^{\alpha_{\varrho}}\), zu welchem \(A_{\varrho}\) gehört, durch \(a^{\alpha_{\varrho+1}}\) theilbar und \(a^{\alpha_r}>1\) ist. Der Rang \(r\) der Gruppe \(\mathfrak{A}\) und ihre \(\varrho\)te Invariante \(a^{\alpha_{\varrho}}\) sind daher nach \Go{de-F17-s7}{§. 7} unabhängig von der Art, wie \(\mathfrak{A}\) in die irreductiblen Factoren \(\mathfrak{A}_1, \mathfrak{A}_2\ldots\mathfrak{A}_r\) zerlegt worden ist. Nennt man also die Zahlen \Go{de-q-F17-8-2}{(2.)} die \emph{einfachen Elementartheiler der Ordnung}
\[h=a^{\alpha_1}a^{\alpha_2}\ldots b^{\beta_1}b^{\beta_2}\ldots c^{\gamma_1}c^{\gamma_2}\ldots\]
oder die \emph{primären Invarianten der Gruppe} \(\mathfrak{H}\), so kann man den Satz aussprechen:

II. \emph{Wie auch immer eine Gruppe in irreductible Factoren zerlegt wird, die Ordnungen dieser Factoren und ihre Anzahl haben stets dieselben Werthe.}

Wenn \(\mathfrak{H}\) in zwei Factoren \(\mathfrak{F}\mathfrak{G}\) zerlegt ist, so kann man, um \(\mathfrak{H}\) in irreductible Factoren zu zerlegen, \(\mathfrak{F}\) und \(\mathfrak{G}\) für sich zerlegen. Daraus folgt:

III. \emph{Die primären Invarianten einer zerlegbaren Gruppe sind die ihrer einzelnen Factoren zusammengenommen.}

Ist \(\mathfrak{H}\) in \(\mathfrak{F}\mathfrak{G}\) zerlegbar, und ist \(\mathfrak{G}\) eine elementare Gruppe der Ordnung \(g=pq\ldots\), wo \(p, q\ldots\) Potenzen verschiedener Primzahlen sind, so kann man \(\mathfrak{G}\) stets und nur auf eine Weise in primäre Gruppen der Ordnungen \(p, q\ldots\) zerlegen. Dieselben sind nach Satz II\textsuperscript{a}, \Go{de-F17-s5}{§. 5} elementar und folglich nach Satz I irreductibel. Daher sind \(p, q\ldots\) primäre Invarianten von \(\mathfrak{H}\). Eine Zahl \(g\) heisst (im weiteren Sinne) eine \emph{Invariante} der Gruppe \(\mathfrak{H}\), wenn die Potenzen verschiedener Primzahlen, deren Product diese Zahl ist, sämmtlich primäre Invarianten von \(\mathfrak{H}\) sind. Mithin ergiebt sich der Satz:

IV. \emph{Wird eine Gruppe irgendwie in zwei Factoren zerlegt, deren einer eine elementare Gruppe ist, so ist die Ordnung dieses Factors eine Invariante der Gruppe.}

Mehrere Zahlen \(g_1, g_2\ldots g_n\) bilden ein \emph{vollständiges System von Invarianten der Gruppe} \(\mathfrak{H}\) (oder ein \emph{vollständiges System zusammengesetzter Elementartheiler von \(h\)}), wenn die Potenzen verschiedener Primzahlen, \NFolio{F17}{243}deren Producte diese Zahlen sind, die sämmtlichen primären Invarianten von \(\mathfrak{H}\) sind. Demnach gilt ferner der Satz:

V. \emph{Wird eine Gruppe irgendwie in lauter elementare Factoren zerlegt, so bilden ihre Ordnungen ein vollständiges System von Invarianten der Gruppe.}

Ist \(g=a^{\alpha_{\varrho}}b^{\beta_{\sigma}}c^{\gamma_{\tau}}\ldots\) irgend eine Invariante von \(\mathfrak{H}\), und ist \(\mathfrak{A}_{\varrho}\mathfrak{B}_{\sigma}\mathfrak{C}_{\tau}\ldots=\mathfrak{G}\), und das Product der übrigen irreductibeln Factoren \Go{de-q-F17-8-1}{(1.)} von \(\mathfrak{H}\) gleich \(\mathfrak{F}\), so ist \(\mathfrak{H}\) in \(\mathfrak{F}\mathfrak{G}\) zerlegbar und nach Satz III\textsuperscript{a}, \Go{de-F17-s5}{§. 5} ist \(\mathfrak{G}\) eine elementare Gruppe der Ordnung \(g\).

VI. \emph{Eine Gruppe, von der \(g\) eine Invariante ist, kann in zwei Factoren zerlegt werden, deren einer eine elementare Gruppe der Ordnung \(g\) ist.}

VII. \emph{Bilden \(g_1, g_2\ldots g_n\) irgend ein vollständiges System von Invarianten einer Gruppe, so kann dieselbe in \(n\) elementare Factoren der Ordnungen \(g_1, g_2\ldots g_n\) zerlegt werden.}

Nennt man im weiteren Sinne eine Basis \(G_1, G_2\ldots G_n\) von \(\mathfrak{H}\) \emph{reducirt}, wenn ihre Elemente von einander unabhängig sind, so bilden also die Ordnungen \(g_1, g_2\ldots g_n\) der Elemente jeder reducirten Basis ein vollständiges System von Invarianten der Gruppe, und umgekehrt entspricht jedem vollständigen System von Invarianten \(g_1, g_2\ldots g_n\) eine reducirte Basis \(G_1, G_2\ldots G_n\).

Da man \(\mathfrak{H}\) in die elementaren Gruppen \(\mathfrak{H}_1, \mathfrak{H}_2\ldots\mathfrak{H}\)\Sic{f161} des \Go{de-F17-s6}{§. 6} zerlegen kann, so bilden \(e_1, e_2\ldots e_r\) ein vollständiges System von Invarianten der Gruppe \(\mathfrak{H}\). Zum Unterschiede von andern Systemen mag dasselbe das System der \emph{normalen Invarianten} genannt werden.

VIII. \emph{Zerlegt man die Elementartheiler der Ordnung einer Gruppe in Potenzen verschiedener Primzahlen, so erhält man die sämmtlichen primären Invarianten der Gruppe.}

Aus einem vollständigen System von Invarianten \(g_1, g_2\ldots g_n\) berechnet man die normalen Invarianten \(e_1, e_2\ldots e_r\) folgendermassen: Man zerlege zunächst jede der Zahlen \(g_{\nu}\) in Potenzen verschiedener Primzahlen \Go{de-q-F17-8-2}{(2.)}, die so erhaltenen einfachen Elementartheiler von \(h\) ordne man so, dass die Zahlen \(\alpha_1, \alpha_2\ldots\) eine abnehmende Reihe bilden (zu der man auch noch einige Nullen hinzufügen kann), ebenso die Zahlen \(\beta_1, \beta_2\ldots\); \NFolio{F17}{244}\(\gamma_1, \gamma_2\ldots\). Daraus, dass \(e_{\varrho}\) durch \(e_{\varrho+1}\) theilbar sein muss, ergiebt sich dann leicht, dass
\[e_{\varrho}=a^{\alpha_{\varrho}}b^{\beta_{\varrho}}c^{\gamma_{\varrho}}\ldots\]
ist. --- Ohne die Zahlen \(g_{\nu}\) in Primfactoren zu zerlegen, kann man aus ihnen die Zahlen \(e_{\varrho}\) auch folgendermassen berechnen (vgl. \emph{Frobenius}, dieses Journal Bd. 86, S. 163): Ist \(d_n\) der grösste gemeinsame Divisor der Zahlen \(g_1, g_2\ldots g_n\), ist \(d_{n-1}\) der grösste gemeinsame Divisor der Producte von je zweien derselben, allgemein \(d_{n-\lambda+1}\) der grösste gemeinsame Divisor der Producte von je \(\lambda\) derselben, und \(d_1=g_1g_2\ldots g_n=h\): Dann sind nicht nur die Quotienten \(\frac{d_{\lambda}}{d_{\lambda+1}}=e_{\lambda}\) \((d_n=e_n)\), sondern auch die Quotienten \(\frac{e_{\lambda}}{e_{\lambda+1}}\) ganze Zahlen, und die Zahlen \(e_1, e_2\ldots e_n\) sind, so weit sie grösser als 1 sind, die normalen Invarianten der Gruppe \(\mathfrak{H}\). Ist also der grösste gemeinsame Divisor von \(g_1, g_2\ldots g_n\) grösser als 1, so ist \(r=n\); ist er aber gleich 1, so ist \(r<n\).

Dass die Ordnungen \Go{de-q-F17-8-2}{(2.)} der irreductibeln Factoren, in welche die Gruppe \(\mathfrak{H}\) zerlegt werden kann, Invarianten sind, kann man unabhängig von den Entwicklungen des \Go{de-F17-s7}{§. 7} auch folgendermassen erkennen. Bilden \(G_1, G_2\ldots G_n\) irgend eine reducirte Basis von \(\mathfrak{H}\) (z. B. die Basis \Go{de-q-F17-8-3}{(3.)}), und gehört \(G_{\varrho}\) zum Exponenten \(g_{\varrho}\), so ergiebt sich wie in \Go{de-F17-s7}{§. 7}, dass die Anzahl der Wurzeln der Gleichung \(X^k=E\) in der Gruppe \(\mathfrak{H}\)
\[|k, \mathfrak{H}|=s_1s_2\ldots s_n\]
ist, wo \(s_{\nu}\) den grössten gemeinsamen Divisor von \(k\) und \(g_{\nu}\) bezeichnet. Ist \(a\) eine Primzahl, \(g_{\nu}\) genau durch \(a^{\alpha_{\nu}}\) theilbar, und ist \(\alpha_{\lambda}\geq\alpha\), \(\alpha_{\mu}<\alpha\), so ist, falls \(k=a^{\alpha}\) gesetzt wird, \(s_{\lambda}=a^{\alpha}\) und \(s_{\mu}=a^{\alpha_{\mu}}\), und falls \(k=a^{\alpha-1}\) genommen wird, \(s_{\lambda}=a^{\alpha-1}\) und \(s_{\mu}=a^{\alpha_{\mu}}\). Setzt man also
\[\frac{|a^{\alpha}, \mathfrak{H}|}{|a^{\alpha-1}, \mathfrak{H}|}=a^{\psi(\alpha)}, \tag{6.}\]
so giebt die Function \(\psi(\alpha)\) an, wie viele der Zahlen \(g_1, g_2\ldots g_n\) durch \(a^{\alpha}\) theilbar sind, und die Differenz \(\psi(\alpha)-\psi(\alpha+1)\) giebt an, wie viele jener Zahlen genau durch \(a^{\alpha}\) theilbar sind. Daraus folgt aber leicht, dass die Potenzen verschiedener Primzahlen \Go{de-q-F17-8-2}{(2.)}, deren Producte die Zahlen \NFolio{F17}{245}\(g_1, g_2 \ldots g_n\) sind, nur von der Constitution der Gruppe \(\mathfrak{H}\) und nicht von der Wahl der reducirten Basis \(G_1, G_2 \ldots G_n\) abhängen.

IX. \emph{Ist \(a\) eine Primzahl und \(|a^{\alpha}, \mathfrak{H}| = f(\alpha)\), so sind in jedem vollständigen Invariantensystem von \(\mathfrak{H}\)}
\[\frac{\log f(\alpha) - \log f(\alpha - 1)}{\log a}\]
\emph{Zahlen durch \(a^{\alpha}\) theilbar, und die Anzahl der primären Invarianten, welche gleich \(a^{\alpha}\) sind, ist}
\[\frac{2 \log f(\alpha) - \log f(\alpha + 1) - \log f(\alpha - 1)}{\log a}.\]

Nebenbei ergiebt sich die Folgerung, dass die Differenz \(\psi(\alpha) - \psi(\alpha + 1)\) niemals negativ ist:

X. \emph{Ist \(a\) eine Primzahl, und setzt man \((a^{\alpha}, \mathfrak{H}) = f(\alpha)\)\Sic{f162}, so ist nicht nur \(\frac{f(\alpha)}{f(\alpha - 1)} = g(\alpha)\), sondern auch \(\frac{g(\alpha)}{g(\alpha + 1)}\) eine ganze Zahl.}

Die Function \(\psi(\alpha)\)\Sic{f163} kann auch als die Anzahl derjenigen Wurzeln der Gleichung \(X^a = E\) erklärt werden, welche \(a^{\alpha-1}\)te Potenzen in der Gruppe \(\mathfrak{H}\) sind, oder als die Anzahl der verschiedenen Elemente, welche man erhält, indem man alle Wurzeln der Gleichung \(X^{a^{\alpha}} = E\) in der Gruppe \(\mathfrak{H}\) auf die \(a^{\alpha-1}\)te Potenz erhebt.

Wir knüpfen hieran noch die beiden folgenden leicht zu beweisenden Sätze:

XI. \emph{Die Anzahl der Elemente einer Gruppe \(\mathfrak{H}\), welche zum Exponenten \(k = a^{\alpha} b^{\beta} c^{\gamma} \ldots\) gehören, ist gleich}
\[\begin{aligned} &|k, \mathfrak{H}| - \sum \left|\frac{k}{a}, \mathfrak{H}\right| + \sum \left|\frac{k}{ab}, \mathfrak{H}\right| - \sum \left|\frac{k}{abc}, \mathfrak{H}\right| + \cdots = \\ &= \prod \{|a^{\alpha}, \mathfrak{H}| - |a^{\alpha-1}, \mathfrak{H}|\} = |k, \mathfrak{H}| \prod (1 - a^{-\psi(\alpha)}). \end{aligned}\]

XII. \emph{Ist \(k = a^{\alpha} b^{\beta} c^{\gamma} \ldots\), so ist die Anzahl der primitiven Wurzeln der Gleichung \(X^k = E\) gleich}
\[\prod \frac{|a^{\alpha}, \mathfrak{H}| \, |a^{\alpha}, \mathfrak{H}| - |a^{\alpha+1}, \mathfrak{H}| \, |a^{\alpha-1}, \mathfrak{H}|}{|a^{\alpha}, \mathfrak{H}|} = |k, \mathfrak{H}| \prod (1 - a^{\psi(\alpha+1) - \psi(\alpha)}).\]

\NFolio{F17}{246}\Head{\SecMark{F17-s9}{§ 9. Primitive Elemente einer Gruppe}§. 9. Primitive Elemente einer Gruppe.}
Indem wir zur Charakterisirung der Elemente einer Gruppe übergehen, welche geeignet sind, eine reducirte Basis derselben zu bilden, beschränken wir uns zunächst auf die Betrachtung einer primären Gruppe \(\mathfrak{A}\). Ist ihre Ordnung eine Potenz der Primzahl \(a\), so ist nach Satz II\textsuperscript{b}, \Go{de-F17-s2}{§. 2} auch die Ordnung jedes Elementes von \(\mathfrak{A}\) eine Potenz von \(a\). Ist \(a^{\alpha_1}\) die grösste dieser Ordnungen, so lege man der Zahl \(\alpha\) der Reihe nach die Werthe von \(\alpha_1\) bis 1 bei und untersuche für jeden derselben, ob die Gleichung\FA{q-F17-9-1}
\[X^{a^{\alpha}} = E \tag{1.}\]
primitive Wurzeln hat oder nicht (\Go{de-F17-s3}{§. 3}, 3). Im ersteren Falle ermittle man irgend ein vollständiges System unabhängiger primitiver Wurzeln derselben. Die Gesammtheit der so erhaltenen Elemente \(A_1, A_2 \ldots A_r\) nennen wir ein \emph{vollständiges System primitiver Elemente} von \(\mathfrak{A}\). Ordnet man dieselben so, dass ihre Ordnungen \(a^{\alpha_1},\penalty300  a^{\alpha_2},\penalty300  \ldots a^{\alpha_r}\) eine abnehmende Reihe bilden, und ist etwa\FA{q-F17-9-2}
\[\alpha_1 = \alpha_2 = \cdots = \alpha_{\xi} > \alpha_{\xi+1} = \cdots = \alpha_{\eta} > \alpha_{\eta+1} = \cdots = \alpha_{\zeta} > \alpha_{\zeta+1} \ldots, \tag{2.}\]
so bilden demnach \(A_1,\penalty300  A_2,\penalty300  \ldots A_{\xi}\) ein vollständiges System unabhängiger primitiver Wurzeln der Gleichung \Go{de-q-F17-9-1}{(1.)} für \(\alpha = \alpha_{\xi}\); \(A_{\xi+1}, \ldots A_{\eta}\) ein solches für \(\alpha = \alpha_{\eta}\); \(A_{\eta+1}, \ldots A_{\zeta}\) für \(\alpha = \alpha_{\zeta}\) u. s. w., und wenn \(\alpha\) keiner der Zahlen \Go{de-q-F17-9-2}{(2.)} gleich ist, so hat die Gleichung \Go{de-q-F17-9-1}{(1.)} keine primitive Wurzel.

Wir behaupten nun, dass die Gleichung\FA{q-F17-9-3}
\[A_1^{u_1} A_2^{u_2} \ldots A_r^{u_r} = U^{a^{\alpha}} \tag{3.}\]
nicht durch ein Element \(U\) der Gruppe \(\mathfrak{A}\) befriedigt werden kann, ohne dass die Exponenten der von \(E\) verschiedenen Factoren der linken Seite sämmtlich durch \(a^{\alpha}\) theilbar sind. Denn sei, nach Unterdrückung der dem Hauptelemente \(E\) gleichen Factoren, \(a^{\beta}\) die höchste in allen Exponenten \(u_{\varrho}\) aufgehende Potenz von \(a\), sei \(\lambda\) die kleinste Zahl, für welche \(u_{\lambda+1}\) genau durch \(a^{\beta}\) theilbar ist (so dass also \(u_1, \ldots u_{\lambda}\) die Primzahl \(a\) mindestens in der \((\beta + 1)\)ten Potenz enthalten), und sei \(\alpha_{\lambda+1} = \cdots = \alpha_{\mu} > \alpha_{\mu+1}\). Da \(A_{\lambda+1}^{u_{\lambda+1}}\) von \(E\) verschieden vorausgesetzt ist, so ist \(u_{\lambda+1}\) nicht durch \(a^{\alpha_{\lambda+1}}\) \NFolio{F17}{247}theilbar, also \(\alpha_{\lambda+1} (= \alpha_{\mu}) > \beta\). Erhebt man dann die Gleichung \Go{de-q-F17-9-3}{(3.)} auf die Potenz \(a^{\alpha_{\mu}-\beta-1}\), so erhält man eine Gleichung von der Form
\[A_1^{v_1} A_2^{v_2} \ldots A_r^{v_r} = U^{a^{\alpha_{\mu}+\alpha-\beta-1}}.\]
In derselben sind die Exponenten \(v_{\varrho}\) der von \(E\) verschiedenen Factoren der linken Seite alle durch \(a^{\alpha_{\mu}-1}\) theilbar, und folglich sind \(A_{\mu+1}^{v_{\mu+1}}, \ldots A_r^{v_r}\) gleich \(E\). Ferner enthalten \(v_1, \ldots v_{\lambda}\) die Primzahl \(a\) in der \(\alpha_{\mu}\)ten Potenz, \(v_1 = -a^{\alpha_{\mu}} w_1, \ldots v_{\lambda} = -a^{\alpha_{\mu}} w_{\lambda}\). Endlich sind \(v_{\lambda+1}, \ldots v_{\mu}\) durch \(a^{\alpha_{\mu}-1}\) theilbar und \(v_{\lambda+1}\) durch keine höhere Potenz von \(a\). Wäre nun \(\beta < \alpha\) und setzte man
\[A_1^{w_1} \ldots A_{\lambda}^{w_{\lambda}} U^{a^{\alpha-\beta-1}} = W,\]
so wäre
\[A_{\lambda+1}^{v_{\lambda+1}} \ldots A_{\mu}^{v_{\mu}} = W^{a^{\alpha_{\mu}}}\]
und \(A_{\lambda+1}^{v_{\lambda+1}}\) von \(E\) verschieden. Folglich wären die primitiven Wurzeln \(A_{\lambda+1}, \ldots A_{\mu}\) der Gleichung \(X^{a^{\alpha_{\mu}}} = E\) nicht von einander \Sperr{unabhängig}. Mithin muss \(\alpha \leq \beta\) sein.

Da die \(\alpha_1\)\Sic{f164}te Potenz jedes Elementes von \(\mathfrak{A}\) gleich \(E\) ist, so ergiebt sich aus dem erhaltenen Resultate für \(\alpha = \alpha_1\) die Folgerung, dass die Gleichung
\[A_1^{u_1} A_2^{u_2} \ldots A_r^{u_r} = E\]
nur bestehen kann, wenn jeder Factor der linken Seite für sich gleich \(E\) ist.

Die Gruppe \(\mathfrak{D}\), deren Basis die unabhängigen Elemente \(A_1, A_2 \ldots A_r\) bilden, ist ein Divisor von \(\mathfrak{A}\). In Bezug auf \(\mathfrak{D}\) gehört jedes Element von \(\mathfrak{A}\) zu einem gewissen Exponenten, der eine Potenz von \(a\) ist. Wenn \(a^{\alpha}\) der grösste dieser Exponenten ist, so ist die \(a^{\alpha}\)te Potenz jedes Elementes von \(\mathfrak{A}\) in \(\mathfrak{D}\) enthalten. Gehört das Element \(U\) von \(\mathfrak{A}\) in Bezug auf \(\mathfrak{D}\) zum Exponenten \(a^{\alpha}\), und ist \(U^{a^{\alpha}} = \prod (A_{\varrho}^{\mu_{\varrho}})\)\Sic{f165}, so sind, nach Unterdrückung der dem Hauptelemente gleichen Factoren des Productes, die Exponenten \(u_{\varrho}\) alle durch \(a^{\alpha}\) theilbar, \(u_{\varrho} = -a^{\alpha} v_{\varrho}\). Setzt man daher \(U \prod (A_{\varrho}^{v_{\varrho}}) = V\), so ist \(V^{a^{\alpha}} = E\), und \(V\) gehört ebenso wie \(U\) in Bezug auf \(\mathfrak{D}\) zum Exponenten \(a^{\alpha}\) (Vgl. \Go{de-F17-s6}{§. 6}). Wäre nun \(\alpha > 0\), so wäre \(V^v\) für \(0 < v < a^{\alpha}\) nicht in \(\mathfrak{D}\) enthalten, also, weil jede \(a^{\alpha}\)te Potenz der \NFolio{F17}{248}Gruppe \(\mathfrak{D}\) angehört, keine \(a^{\alpha}\)te Potenz. Mithin wäre \(V\) eine primitive Wurzel der Gleichung \Go{de-q-F17-9-1}{(1.)}, also \(\alpha\) gleich einer der Zahlen \Go{de-q-F17-9-2}{(2.)}. Sei \(\alpha = \alpha_{\lambda+1} = \cdots = \alpha_{\mu}\) und \(\alpha_{\lambda} > \alpha > \alpha_{\mu+1}\). Ist dann \(W\) irgend ein Element von \(\mathfrak{A}\), so sind \(A_{\lambda+1}, \ldots A_{\mu}\) und \(W^{a^{\alpha}}\) in \(\mathfrak{D}\) enthalten, und folglich kann, da \(V\) in Bezug auf \(\mathfrak{D}\) zum Exponenten \(a^{\alpha}\) gehört, die Gleichung \(V^v = A_{\lambda+1}^{u_{\lambda+1}} \ldots A_{\mu}^{u_{\mu}} W^{a^{\alpha}}\) nur bestehen, wenn \(v\) durch \(a^{\alpha}\) theilbar ist. Mithin wäre \(V\) eine von \(A_{\lambda+1}, \ldots A_{\mu}\) unabhängige primitive Wurzel der Gleichung \Go{de-q-F17-9-1}{(1.)}. Da aber nach der Annahme \(A_{\lambda+1}, \ldots A_{\mu}\) ein \Sperr{vollständiges} System primitiver Wurzeln derselben bilden, so muss \(\alpha = 0\) sein, also jedes Element von \(\mathfrak{A}\) der Gruppe \(\mathfrak{D}\) angehören und folglich \(\mathfrak{D} = \mathfrak{A}\) sein. Daher bilden die Elemente \(A_1, A_2 \ldots A_r\) eine Basis von \(A\)\Sic{f166}, und weil sie von einander unabhängig sind, eine reducirte Basis. Da die Zahlen \Go{de-q-F17-9-2}{(2.)} für jede reducirte Basis die nämlichen Werthe haben, so besteht jedes vollständige System unabhängiger primitiver Wurzeln aus gleich vielen Elementen.

Seien jetzt umgekehrt \(A_1, A_2 \ldots A_r\) die Elemente irgend einer reducirten Basis der primären Gruppe \(\mathfrak{A}\), so geordnet, dass ihre Ordnungen \(a^{\alpha_1}, a^{\alpha_2} \ldots a^{\alpha_r}\) eine abnehmende Reihe bilden. Damit dann \(X = A_1^{x_1} A_2^{x_2} \ldots A_r^{x_r}\) der Gleichung \Go{de-q-F17-9-1}{(1.)} genüge, ist nothwendig und hinreichend, dass, falls \(\alpha_{\lambda} > \alpha \geq \alpha_{\lambda+1}\) ist, \(x_1\) durch \(a^{\alpha_1-\alpha}, \ldots x_{\lambda}\) durch \(a^{\alpha_{\lambda}-\alpha}\) theilbar ist. Ist zunächst \(\alpha\) keiner der Zahlen \Go{de-q-F17-9-2}{(2.)} gleich, ist also \(\alpha_{\lambda} > \alpha > \alpha_{\lambda+1}\), so ist, wenn man\FA{q-F17-9-4}
\[A_1^{\frac{x_1}{a}} A_2^{\frac{x_2}{a}} \ldots A_{\lambda}^{\frac{x_{\lambda}}{a}} = U \tag{4.}\]
setzt, \(X^{a^{\alpha-1}} = U^{a^{\alpha}}\), und mithin hat die Gleichung \Go{de-q-F17-9-1}{(1.)} keine primitive Wurzel. Ist dagegen \(\alpha = \alpha_{\lambda+1} = \cdots = \alpha_{\mu}\) und \(\alpha_{\lambda} > \alpha > \alpha_{\mu+1}\), so bilden \(A_{\lambda+1}, \ldots A_{\mu}\) ein vollständiges System unabhängiger primitiver Wurzeln der Gleichung \Go{de-q-F17-9-1}{(1.)}. Denn ist \(A_{\lambda+1}^{x_{\lambda+1}} \ldots A_{\mu}^{x_{\mu}} = U^{a^{\alpha}}\) und \(U = A_1^{u_1} \ldots A_r^{u_r}\), so ist \(U^{a^{\alpha}} = A_1^{u_1 a^{\alpha}} \ldots A_{\lambda}^{u_{\lambda} a^{\alpha}}\), also \(A_1^{-u_1 a^{\alpha}} \ldots A_{\lambda}^{-u_{\lambda} a^{\alpha}} A_{\lambda+1}^{x_{\lambda+1}} \ldots A_{\mu}^{x_{\mu}} = E\). Daher müssen wegen der Unabhängigkeit der Elemente einer reducirten Basis \(A_{\lambda+1}^{x_{\lambda+1}}, \ldots A_{\mu}^{x_{\mu}}\) einzeln gleich \(E\) sein. Ist endlich \(X = A_1^{x_1} \ldots A_r^{x_r}\) irgend eine Wurzel der Gleichung \Go{de-q-F17-9-1}{(1.)}, so ist unter Anwendung der Bezeichnung \NFolio{F17}{249}\Go{de-q-F17-9-4}{(4.)} \(X^{a^{\alpha-1}} A_{\lambda+1}^{-a^{\alpha-1}x_{\lambda+1}} \ldots A_{\mu}^{-a^{\alpha-1}x_{\mu}} = U^{a^{\alpha}}\), und folglich ist \(X\) von \(A_{\lambda+1}, \ldots A_{\mu}\) nicht unabhängig. --- Man erhält also jede reducirte Basis einer primären Gruppe \(\mathfrak{A}\), indem man auf jede mögliche Art ein vollständiges System primitiver Elemente ermittelt.

Eine Gruppe \(\mathfrak{H}\) der Ordnung \(a^\pi f\), wo \(f\) nicht durch die Primzahl \(a\) theilbar ist, kann, und zwar nur auf eine Weise, in zwei Gruppen \(\mathfrak{A}\) und \(\mathfrak{F}\) der Ordnungen \(a^\pi\) und \(f\) zerlegt werden. Eine primitive Wurzel oder ein vollständiges System unabhängiger primitiver Wurzeln der Gleichung \Go{de-q-F17-9-1}{(1.)} in der Gruppe \(\mathfrak{A}\) ist es auch in der Gruppe \(\mathfrak{H}\). Demnach ergeben sich aus den obigen Entwicklungen zusammen mit den Erörterungen des \Go{de-F17-s3}{§. 3}, \Go{de-F17-s3}{3} die folgenden Sätze, in denen \(a\) eine Primzahl bedeutet:

I. \emph{Jedes vollständige System unabhängiger primitiver Wurzeln der Gleichung \(X^k = E\) in einer Gruppe besteht aus gleich vielen Elementen.}

II. \emph{Ist \(k\) keine Invariante der Gruppe \(\mathfrak{H}\), so hat die Gleichung \(X^k = E\) in derselben keine primitive Wurzel.}

III. \emph{Wenn in einem vollständigen Invariantensystem einer Gruppe \(\varkappa\) Invarianten gleich \(k\) und in keinem solchen Systeme mehr als \(\varkappa\) gleich \(k\) sind, so hat die Gleichung \(X^k = E\) genau \(\varkappa\) unabhängige primitive Wurzeln in der Gruppe.}

IV. \emph{Die zum Exponenten \(k\) gehörenden Elemente einer reducirten Basis einer Gruppe sind unabhängige primitive Wurzeln der Gleichung \(X^k = E\) in der Gruppe.}

V. \emph{Eine Gruppe, in welcher die Gleichung \(X^k = E\) eine oder mehrere unabhängige primitive Wurzeln hat, kann in zwei zerlegt werden, für deren eine jene Wurzeln eine reducirte Basis bilden.}

VI. \emph{Die Anzahl der unabhängigen primitiven Wurzeln der Gleichung \(X^{a^{\alpha}} = E\) ist gleich der Anzahl ihrer primären Invarianten, welche gleich \(a^{\alpha}\) sind.}

VII. \emph{Die zum Exponenten \(a^{\alpha}\) gehörenden Elemente einer reducirten Basis einer primären Gruppe bilden ein vollständiges System unabhängiger primitiver Wurzeln der Gleichung \(X^{a^{\alpha}} = E\) in der Gruppe.}

VIII. \emph{Sind \(\alpha_1 = \alpha_2 = \cdots = \alpha_{\xi} > \alpha_{\xi+1} = \cdots = \alpha_{\eta} > \alpha_{\eta+1} = \cdots \alpha_{\zeta} > \alpha_{\zeta+1} \cdots\)\Sic{f167} die Exponenten der Invarianten \(a^{\alpha_1}, \ldots a^{\alpha_r}\) einer primären Gruppe, und sind} \NFolio{F17}{250}\emph{\(A_1,\penalty300  A_2,\penalty300  \ldots A_{\xi}\) irgend \(\xi\) unabhängige primitive Wurzeln der Gleichung \(X^{a^{\alpha_{\xi}}} = E\), \(A_{\xi+1}, \ldots A_{\eta}\) irgend \(\eta - \xi\) solche Wurzeln der Gleichung \(X^{a^{\alpha_{\eta}}} = E\), u. s. w., so bilden \(A_1,\penalty300  A_2,\penalty300  \ldots A_r\) eine normale Basis der Gruppe.}

\Head{\SecMark{F17-s10}{§ 10. Die zugehörigen bilinearen Formen einer Gruppe}§. 10. Die zugehörigen bilinearen Formen einer Gruppe.}
Bilden die Elemente \(A_1, A_2 \ldots A_n\) eine Basis der Gruppe \(\mathfrak{H}\), sind \(s_{\delta\beta}\) \((\delta,\penalty300  \beta = 1,\penalty300  2 \ldots n)\) irgend \(n^2\) ganze Zahlen, deren Determinante gleich \(\pm 1\) ist, und ist \(q_{\beta\delta}\) der Coefficient von \(s_{\delta\beta}\) in der Determinante \(\pm |s_{\delta\beta}| = 1\), so ist jedes der beiden Systeme von \(n\) Gleichungen\FA{q-F17-10-1}
\[B_{\delta} = A_1^{s_{\delta 1}} A_2^{s_{\delta 2}} \ldots A_n^{s_{\delta n}}, \quad A_{\beta} = B_1^{q_{\beta 1}} B_2^{q_{\beta 2}} \ldots B_n^{q_{\beta n}} \tag{1.}\]
eine Folge des andern, und daher bilden \(B_1, B_2 \ldots B_n\) ebenfalls eine Basis von \(\mathfrak{H}\).

Sind
\[v_1 = a_{\alpha 1}, \; v_2 = a_{\alpha 2} \ldots, \; v_n = a_{\alpha n} \qquad (\alpha = 1, 2 \ldots m)\]
mehrere Lösungen der Gleichung\FA{q-F17-10-2}
\[A_1^{v_1} A_2^{v_2} \ldots A_n^{v_n} = E, \tag{2.}\]
so genügen ihr auch alle Zahlen, welche durch die linearen Formen\FA{q-F17-10-3}
\[v_1 = \sum a_{\alpha 1} x_{\alpha}, \; v_2 = \sum a_{\alpha 2} x_{\alpha} \ldots v_n = \sum a_{\alpha n} x_{\alpha} \tag{3.}\]
dargestellt werden, indem \(x_1, x_2 \ldots x_n\)\Sic{f168} unabhängig von einander alle positiven und negativen ganzen Zahlen durchlaufen; und man kann auf unzählig viele Weisen die Zahlen \(a_{\alpha\beta}\) so wählen, dass die linearen Formen \Go{de-q-F17-10-3}{(3.)} alle Lösungen der Gleichung \Go{de-q-F17-10-2}{(2.)} darstellen (eine specielle Weise, wo \(a_{\alpha\beta}\) für \(\alpha = \beta\) von Null verschieden und für \(\alpha < \beta\) gleich Null ist, haben wir in \Go{de-F17-s5}{§. 5} auseinandergesetzt). Alsdann sagen wir, die \(n\) linearen Formen \Go{de-q-F17-10-3}{(3.)} \Sperr{gehören} zur Basis \(A_1, A_2 \ldots A_n\).

I. \emph{\(n\) lineare Formen, welche zu einer Basis von \(n\) Elementen gehören, sind von einander unabhängig.}

Denn eine Gleichung \(k_1 v_1 + k_2 v_2 + \cdots + k_n v_n = 0\) mit constanten Coefficienten kann nicht bestehen, wenn dieselben nicht sämmtlich verschwinden. Gehört nämlich \(A_{\beta}\) zum Exponenten \(l_{\beta}\), so genügt man der \NFolio{F17}{251}Gleichung \Go{de-q-F17-10-2}{(2.)}, indem man \(v_{\beta} = l_{\beta}\) und, falls \(\delta\) von \(\beta\) verschieden ist, \(v_{\delta} = 0\) setzt. Mithin muss \(k_{\beta} l_{\beta} = 0\), und weil \(l_{\beta}\) von Null verschieden ist, \(k_{\beta} = 0\) sein. Aus der Unabhängigkeit der linearen Formen \Go{de-q-F17-10-3}{(3.)} folgt, dass \(m \geq n\) ist, und dass die Determinanten \(n\)ten Grades, die sich aus den Coefficienten der Formen bilden lassen, nicht sämmtlich verschwinden.

Sind \(p_{\gamma\alpha}\) \((\gamma,\penalty300  \alpha = 1,\penalty300  2 \ldots m)\) irgend \(m^2\) ganze Zahlen, deren Determinante gleich \(\pm 1\) ist, und ist \(r_{\alpha\gamma}\) der Coefficient von \(p_{\gamma\alpha}\) in der Determinante \(\pm |p_{\gamma\alpha}| = 1\), so ist jedes der beiden Systeme von je \(m\) Gleichungen\FA{q-F17-10-4}
\[x_{\alpha} = p_{1\alpha} x'_1 + p_{2\alpha} x'_2 + \cdots + p_{m\alpha} x'_m, \; x'_{\gamma} = r_{1\gamma} x_1 + r_{2\gamma} x_2 + \cdots + r_{m\gamma} x_m \tag{4.}\]
eine Folge des andern. Wenn daher die linearen Formen \Go{de-q-F17-10-3}{(3.)} durch die Substitutionen \Go{de-q-F17-10-4}{(4.)} in\FA{q-F17-10-5}
\[w_1 = \sum c_{\gamma 1} x'_{\gamma}, \; w_2 = \sum c_{\gamma 2} x'_{\gamma} \ldots w_n = \sum c_{\gamma n} x'_{\gamma} \tag{5.}\]
übergehen, so kann jedes Werthsystem, welches durch das eine der beiden Systeme von linearen Formen \Go{de-q-F17-10-3}{(3.)} und \Go{de-q-F17-10-5}{(5.)} dargestellt wird, auch durch das andere dargestellt werden. Es lässt sich zeigen, dass auch umgekehrt zwei Systeme von linearen Formen, welche genau die nämlichen Werthsysteme darstellen, stets durch unimodulare Substitutionen in einander transformirt werden können\Fn{Dabei muss man beide Systeme als von gleich vielen Variabeln abhängig ansehen, also wenn das eine in Wirklichkeit deren weniger enthält, sich vorstellen, dass die Coefficienten der fehlenden Variabeln gleich Null sind.}. Nennt man daher alle Formensysteme, in welche ein gegebenes System durch unimodulare Substitutionen transformirt werden kann, eine \emph{Klasse äquivalenter Formensysteme}, so ergiebt sich der Satz:

II. \emph{Die Systeme von \(n\) linearen Formen, welche zu einer Basis von \(n\) Elementen gehören, sind die sämmtlichen Individuen einer Klasse äquivalenter Formensysteme.}

Bilden \(A_1, A_2 \ldots A_n\) irgend eine Basis der Gruppe \(\mathfrak{H}\), und sind \Go{de-q-F17-10-3}{(3.)} irgend \(n\) lineare Formen, welche zu dieser Basis gehören, so heisst die bilineare Form
\[A = \sum a_{\alpha\beta} x_{\alpha} y_{\beta}\]
der \(m\) Variabeln \(x_1, x_2 \ldots x_m\) und der \(n\) Variabeln \(y_1, y_2 \ldots y_n\) eine zur \NFolio{F17}{252}Gruppe \(\mathfrak{H}\) \emph{gehörende} (ihr \emph{zugehörige} oder \emph{adjungirte}) bilineare Form. Die Ableitungen einer solchen Form\FA{q-F17-10-6}
\[v_1 = \frac{\partial A}{\partial y_1}, \quad v_2 = \frac{\partial A}{\partial y_2} \cdots v_n = \frac{\partial A}{\partial y_n} \tag{6.}\]
bilden ein System von linearen Formen, das zu einer gewissen aus \(n\) Elementen bestehenden Basis der Gruppe \(\mathfrak{H}\) gehört. Der Rang der Form \(A\) ist nach Satz I gleich \(n\).

III. \emph{Enthält eine zugehörige bilineare Form einer Gruppe \(m\) Variabeln der einen Reihe und \(n\) der andern Reihe, so ist der Rang der Form gleich der kleineren der beiden Zahlen \(m\) und \(n\).}

Sind die Variabeln \(x_{m+1},\penalty300  x_{m+2} \ldots [y_{n+1},\penalty300  y_{n+2} \ldots]\) von \(x_1, x_2 \ldots x_m\) \([y_1, y_2 \ldots y_n]\) unabhängig, so ist auch \(A + x_{m+1} y_{n+1} + x_{m+2} y_{n+2} + \cdots\) eine zur Gruppe \(\mathfrak{H}\) gehörende Form; denn ihre Ableitungen nach den Variabeln \(y\) gehören zu der Basis \(A_1,\penalty300  A_2 \ldots A_n,\penalty300  E,\penalty300  E \ldots\) der Gruppe \(\mathfrak{H}\).

Die bilineare Form \(A\) möge durch die unimodularen Substitutionen\Fn{Dabei ist es gleichgültig, ob die Variabeln \(x_{\alpha}\) der Substitution \Go{de-q-F17-10-7}{(7.)} sämmtlich in \(A\) vorkommen oder nicht; dagegen dürfen in derselben nicht mehr als \(n\) Variabeln \(y_{\beta}\) vorkommen.}\FA{q-F17-10-7}
\[x_{\alpha} = \sum\limits_{\gamma} p_{\gamma\alpha} x'_{\gamma}, \; y_{\beta} = \sum\limits_{\delta} q_{\beta\delta} y'_{\delta} \tag{7.}\]
in die bilineare Form
\[B = \sum b_{\gamma\delta} x'_{\gamma} y'_{\delta}\]
übergehen. Dann hängen die Ableitungen\FA{q-F17-10-8}
\[v'_1 = \frac{\partial B}{\partial y'_1}, \quad v'_2 = \frac{\partial B}{\partial y'_2} \cdots v'_n = \frac{\partial B}{\partial y'_n} \tag{8.}\]
der Form \(B\) mit den Ableitungen \Go{de-q-F17-10-6}{(6.)} der Form \(A\) durch die Gleichungen
\[\begin{aligned} v'_1 &= \sum q_{\beta 1} v_{\beta}, & v'_2 &= \sum q_{\beta 2} v_{\beta} \ldots & v'_n &= \sum q_{\beta n} v_{\beta} \\ v_1 &= \sum s_{\delta 1} v'_{\delta}, & v_2 &= \sum s_{\delta 2} v'_{\delta} \ldots & v_n &= \sum s_{\delta n} v'_{\delta} \end{aligned}\]
zusammen; mithin stellen die linearen Formen \Go{de-q-F17-10-8}{(8.)} alle Lösungen der Gleichung
\[B_1^{v'_1} B_2^{v'_2} \ldots B_n^{v'_n} = E\]
dar, wo die Elemente \(B_{\delta}\) durch die Gleichungen \Go{de-q-F17-10-1}{(1.)} definirt sind, also ebenfalls eine Basis der Gruppe \(\mathfrak{H}\) bilden. Nennt man also alle bilinearen \NFolio{F17}{253}Formen, in welche eine bestimmte Form durch unimodulare Substitutionen transformirt werden kann, eine Klasse äquivalenter Formen, und gehört die (von \(n\) Variabeln \(y\) abhängende) Form \(A\) zur Gruppe \(\mathfrak{H}\), so gehört auch jede (von nicht mehr als \(n\) Variabeln \(y\) abhängende) mit \(A\) äquivalente Form \(B\) zur Gruppe \(\mathfrak{H}\).

Ist nun \(e_\delta\) der \(\delta\)te Elementartheiler\Fn{Ist \(d_{n-\lambda+1}\) der grösste gemeinsame Divisor der Determinanten \(\lambda\)ten Grades von \(A\), so heisst \(d_\lambda : d_{\lambda+1} = e_\lambda\) der \(\lambda\)te Elementartheiler der Form \(A\).} der Form \(A\), so kann dieselbe durch unimodulare Substitutionen in
\[H = e_1 x_1 y_1 + e_2 x_2 y_2 + \cdots + e_n x_n y_n\]
übergeführt werden. Ist \(H_1, H_2 \ldots H_n\) die correspondirende Basis von \(\mathfrak{H}\), so kann die Gleichung\FA{q-F17-10-9}
\[H_1^{v_1} H_2^{v_2} \ldots H_n^{v_n} = E \tag{9.}\]
nur dann und muss stets dann bestehen, wenn \(v_1 = e_1 x_1\), \(v_2 = e_2 x_2 \ldots v_n = e_n x_n\), also \(v_1\) durch \(e_1\), \(v_2\) durch \(e_2 \ldots\), \(v_n\) durch \(e_n\) theilbar ist. Daher gehört \(H_\delta\) zum Exponenten \(e_\delta\), und die Gleichung \Go{de-q-F17-10-9}{(9.)} erfordert, dass jeder Factor der linken Seite für sich gleich \(E\) ist. Ist \(e_r > 1\) und \(e_{r+1} = 1\), und ist \(r < n\), so ist auch \(e_{r+2} = \cdots = e_n = 1\) und \(H_{r+1}, H_{r+2} \ldots H_n\) gehören zum Exponenten 1, sind also gleich \(E\). Mithin bilden die Elemente \(H_1, H_2 \ldots H_r\) schon für sich eine Basis der Gruppe \(\mathfrak{H}\) und zwar, da sie von einander unabhängig sind, und da \(e_\varrho\) durch \(e_{\varrho+1}\) theilbar und \(e_r > 1\) ist, eine normale Basis.

Damit ist der in \Go{de-F17-s6}{§. 6} abgeleitete Fundamentalsatz des Herrn \emph{Schering} von Neuem bewiesen. Da ferner in \Go{de-F17-s7}{§. 7} gezeigt worden ist, dass die Zahlen \(e_1, e_2 \ldots e_r\) für jede normale Basis dieselben Werthe haben, so ergiebt sich der Satz:

IV. \emph{Die Elementartheiler jeder bilinearen Form, die zu einer Gruppe gehört, sind, soweit sie von 1 verschieden sind, die normalen Invarianten der Gruppe.}

Da zwei bilineare Formen, welche denselben Rang und dieselben Elementartheiler haben, stets äquivalent sind, so folgt daraus (\emph{Frobenius}, dieses Journal Bd. 86, S. 159):

\NFolio{F17}{254}V. \emph{Alle bilinearen Formen desselben Ranges, die zu einer Gruppe gehören, sind äquivalent.}

Die zu einer Gruppe gehörenden bilinearen Formen \(n\)ten Ranges bilden also die sämmtlichen von \(n\) Variabeln \(y\) abhängenden Individuen einer Klasse äquivalenter bilinearer Formen.

Aus den auf Seite 177--179 dieses Bandes entwickelten Sätzen ergiebt sich, dass
\[(k, \mathfrak{H}) = (k, A)\]
ist, wenn \(A\) irgend eine bilineare Form ist, die zur Gruppe \(\mathfrak{H}\) gehört.

\Head{\SecMark{F17-s11}{§ 11. Die Reste der Potenzen rationaler ganzer Zahlen in Bezug auf einen zusammengesetzten Modul}§. 11. Die Reste der Potenzen rationaler ganzer Zahlen in Bezug auf einen zusammengesetzten Modul.}
Die Theorie der Gruppen wollen wir auf die Lehre von den Potenzresten für einen zusammengesetzten Modul
\[M = 2^\mu P P' P'' \ldots\]
anwenden, wo \(P,\penalty300  P',\penalty300  P'' \ldots\) gewisse Potenzen verschiedener ungerader Primzahlen sind. Ist die Anzahl derselben gleich \(\pi\), so sei \(n = \pi\), falls \(\mu = 0\) oder \(1\) ist, \(n = \pi + 1\), falls \(\mu = 2\) ist, und \(n = \pi + 2\), falls \(\mu > 2\) ist. Seien ferner\FA{q-F17-11-1}
\[g_1, g_2 \ldots g_n \tag{1.}\]
die Zahlen \(\varphi(P),\penalty300  \varphi(P'),\penalty300  \varphi(P'') \ldots\) und ausserdem, falls \(\mu = 2\) ist, die Zahl \(\varphi(4) = 2 (= g_1)\), und falls \(\mu > 2\) ist, die beiden Zahlen \(2 (= g_1)\) und \(2^{\mu-2} (= g_2)\). Ist \(g_\varrho = \varphi(P)\), so kann man, da \(P\) und \(\frac{M}{P}\) relative Primzahlen sind, eine Zahl \(G_\varrho\) finden, welche \(\pmod{P}\) einer primitiven Wurzel von \(P\) und \(\left(\text{mod. } \frac{M}{P}\right)\) der Zahl 1 congruent ist. Ist \(\mu = 2\), so sei \(G_1 \equiv 3 \pmod{4}\) und \(G_1 \equiv 1 \left(\text{mod. } \frac{M}{4}\right)\). Ist \(\mu > 2\), so sei \(G_2 \equiv 3\) oder \(5 \pmod{8}\) und \(G_2 \equiv 1 \left(\text{mod. } \frac{M}{2^\mu}\right)\); dann ist \(G_2^{2^{\mu-3}} = G\) eine der vier verschiedenen Wurzeln \(\pm 1\), \(2^{\mu-1} \pm 1\) der Congruenz \(X^2 \equiv 1 \pmod{2^\mu}\). (Ist \(\mu = 3\), so ist \(G \equiv G_2\), ist \(\mu > 3\), so ist \(G \equiv 2^{\mu-1} + 1\)). Ist \(G'\) eine der beiden \NFolio{F17}{255}von 1 und \(G\) verschiedenen Wurzeln, so sei \(G_1 \equiv G' \pmod{2^\mu}\) und \(G_1 \equiv 1 \left(\text{mod. } \frac{M}{2^\mu}\right)\). (Vgl. \emph{Gauss}, D. A. 90).

Da \(G_\varrho^{g_\varrho} \equiv 1 \pmod{P}\) und \(G_\varrho \equiv 1 \left(\text{mod. } \frac{M}{P}\right)\) ist, so ist \(G_\varrho^{g_\varrho} \equiv 1 \pmod{M}\). Ist umgekehrt \(G_\varrho^v \equiv 1 \pmod{M}\), so ist auch \(G_\varrho^v \equiv 1 \pmod{P}\) und daher ist \(v\) durch \(g_\varrho\) theilbar. Folglich gehört \(G_\varrho \pmod{M}\) zum Exponenten \(g_\varrho\). Ebenso gehört, falls \(\mu > 1\) ist, \(G_1\) zum Exponenten 2, und falls \(\mu > 2\) ist, \(G_2\) zum Exponenten \(2^{\mu-2}\).

Wir behaupten ferner, dass die Elemente \(G_1,\penalty300  G_2,\penalty300  \ldots G_n\) von einander unabhängig sind. Denn ist\FA{q-F17-11-2}
\[G_1^{v_1} G_2^{v_2} \ldots G_n^{v_n} \equiv 1 \pmod{M}, \tag{2.}\]
so besteht die nämliche Congruenz \(\pmod{P}\). Weil aber \(G_1, G_2 \ldots G_n\) mit Ausnahme von \(G_\varrho\) congruent \(1 \pmod{P}\) sind, so ist \(G_\varrho^{v_\varrho} \equiv 1 \pmod{P}\), und weil \(G_\varrho \equiv 1 \left(\text{mod. } \frac{M}{P}\right)\) ist, \(G_\varrho^{v_\varrho} \equiv 1 \pmod{M}\). Mithin reducirt sich die Congruenz \Go{de-q-F17-11-2}{(2.)}, falls \(\mu = 2\) ist, auf \(G_1^{v_1} \equiv 1 \pmod{M}\), und falls \(\mu > 2\) ist, auf \(G_1^{v_1} G_2^{v_2} \equiv 1 \pmod{M}\). Im letzteren Falle ist auch \(G_1^{v_1} G_2^{v_2} \equiv 1 \pmod{2^\mu}\). Erhebt man beide Seiten ins Quadrat, so erhält man, da \(G_1^2 \equiv 1 \pmod{2^\mu}\) ist, \(G_2^{2v_2} \equiv 1 \pmod{2^\mu}\). Daher ist \(2v_2\) durch \(2^{\mu-2}\) theilbar, also \(v_2 = -2^{\mu-3} v\). Mithin ist \(G_1^{v_1} \equiv G^v \pmod{2^\mu}\). Wäre nun \(v_1\) ungerade, so wäre \(G_1^{v_1} \equiv G_1 \equiv G^v \pmod{2^\mu}\). Da aber \(G^v\) zufolge der Congruenz \(G^2 \equiv 1 \pmod{2^\mu}\) nur einer der beiden Zahlen 1 oder \(G\) congruent sein kann, und \(G_1\) von diesen beiden verschieden vorausgesetzt ist, so kann \(v_1\) nicht ungerade sein. Ist aber \(v_1\) gerade, so ist \(G_1^{v_1} \equiv 1 \pmod{2^\mu}\), also auch \(\pmod{M}\), und mithin reducirt sich die Congruenz \Go{de-q-F17-11-2}{(2.)} auf \(G_2^{v_2} \equiv 1 \pmod{M}\).

Da folglich \(G_1, G_2 \ldots G_n\) unabhängig sind, und da \(G_\varrho\) zum Exponenten \(g_\varrho\) gehört, so stellt der Ausdruck \(X = G_1^{x_1} G_2^{x_2} \ldots G_n^{x_n}\), falls \(x_1, x_2 \ldots x_n\) alle ganzen Zahlen durchlaufen, \(g_1 g_2 \ldots g_n = \varphi(M) = h\), d. h. alle Klassen von Zahlen dar, die \(\pmod{M}\) verschieden und relativ prim zu \(M\) sind. Daher bilden \(G_1, G_2 \ldots G_n\) eine reducirte Basis der von diesen \(h\) Zahlenklassen gebildeten Gruppe \(\mathfrak{H}\), und \(g_1, g_2 \ldots g_n\) ein vollständiges System von Invarianten dieser Gruppe (\Go{de-F17-s8}{§. 8}). Da diese Zahlen alle durch 2 theilbar sind, so ist der Rang der Gruppe \(\mathfrak{H}\) gleich \(n\). Ist \(d_{n-\lambda+1}\) der \NFolio{F17}{256}grösste gemeinsame Divisor der Producte von je \(\lambda\) der Zahlen \Go{de-q-F17-11-1}{(1.)}, so ist nach \Go{de-F17-s8}{§. 8} \(\frac{d_\lambda}{d_{\lambda+1}} = e_\lambda\) \((d_n = e_n)\) der \(\lambda\)te Elementartheiler von \(h\)\Fn{Beispiele, an denen man diese Regel bestätigen kann, findet man bei \emph{Cayley, Specimen table \(M \equiv a^\alpha b^\beta \pmod{N}\) for any Prime or Composite Modulus, Quart. Journ. X. p.} 95--96.}. Ist \(s_\lambda\) der grösste gemeinsame Divisor von \(k\) und \(g_\lambda\), so ist
\[|k, \mathfrak{H}| = s_1 s_2 \ldots s_n\]
die Anzahl der verschiedenen Wurzeln der Congruenz \(X^k \equiv 1 \pmod{M}\), und
\[(k, \mathfrak{H}) = \frac{h}{s_1 s_2 \ldots s_n}\]
die Anzahl der verschiedenen \(k\)ten Potenzreste \(\pmod{M}\), z. B. ist \(|2, \mathfrak{H}| = 2^n\). Die Anzahl der Zahlen, die zum Exponenten \(k = a^\alpha b^\beta c^\gamma \ldots\) gehören, ist
\[|k, \mathfrak{H}| \, \Pi (1 - a^{-\psi(\alpha)}),\]
wo \(\psi(\alpha)\) angiebt, wie viele der Zahlen \Go{de-q-F17-11-1}{(1.)} durch \(a^\alpha\) theilbar sind. Ist z. B. \(k = e_1\), so ist, da \(e_1\) das kleinste gemeinschaftliche Vielfache der Zahlen \Go{de-q-F17-11-1}{(1.)} ist, \(|k, \mathfrak{H}| = g_1 g_2 \ldots g_n = h\), und \(\psi(\alpha)\) mindestens 1. Daher ist die Anzahl der Zahlen, die zum Exponenten \(e_1\) gehören, \(\geq h \, \Pi \left(1 - \frac{1}{a}\right) = \varphi(h) = \varphi(\varphi(M))\).

Wir wollen endlich noch zeigen, dass es Gruppen giebt, die beliebig vorgeschriebene Invarianten \(e_1, e_2 \ldots e_n\) haben. Da sich in einer arithmetischen Reihe, deren Anfangsglied und Differenz theilerfremd sind, unzählig viele Primzahlen finden, so kann man \(n\) verschiedene ungerade Primzahlen \(p_1, p_2 \ldots p_n\) bestimmen, die den Congruenzen \(p_\nu \equiv 1 \pmod{e_\nu}\) \((\nu = 1, 2 \ldots n)\) genügen. Ist dann \(M = p_1 p_2 \ldots p_n\), und haben \(G_1, G_2 \ldots G_n\) für diesen Modul die nämliche Bedeutung wie oben, und setzt man \(H_\nu \equiv G_\nu^{\frac{p-1}{e_\nu}} \pmod{M}\)\Sic{f169}, so besitzt die Gruppe mit der Basis \(H_1, H_2 \ldots H_n\) die Invarianten \(e_1, e_2 \ldots e_n\).

\Head{\SecMark{F17-s12}{§ 12. Die Reste der Potenzen complexer ganzer Zahlen}§. 12. Die Reste der Potenzen complexer ganzer Zahlen.}
Um die Theorie der Gruppen noch an einem zweiten Beispiele zu erläutern, betrachten wir eine Ordnung \(\mathfrak{o}\) der ganzen Zahlen eines algebraischen \NFolio{F17}{257}Körpers vom \(n\)ten Grade\Fn{Ueber die Begriffe und Sätze, von denen wir hier Gebrauch machen, vergleiche man die Arbeiten des Herrn \emph{Dedekind}: \emph{Vorlesungen über Zahlentheorie von Lejeune-Dirichlet}, 2. Aufl., Supplem. 10; \emph{Sur la théorie des nombres entiers algébriques} (\emph{Darboux}, bulletin 1\textsuperscript{re} sér. t. XI et 2\textsuperscript{e} sér. t. I); \emph{Ueber die Anzahl der Idealklassen in den verschiedenen Ordnungen eines endlichen Körpers}, Braunschweig 1877.}. Sei \(\mathfrak{p}\) ein Primideal \(f\)ten Grades in \(\mathfrak{o}\), also, wenn \(p\) die kleinste durch \(\mathfrak{p}\) theilbare rationale ganze Zahl ist, \(N(\mathfrak{p})=p^f\). Wir beschränken uns dabei auf den Fall, dass \(p>2\) und nicht durch \(\mathfrak{p}^2\) theilbar ist. (Letzteres tritt nur ein, wenn die Primzahl \(p\) in der Discriminante des Körpers aufgeht).

Sind \(A\) und \(B\) Zahlen der Ordnung \(\mathfrak{o}\) und ist \(A-B=P\), so ist nach dem binomischen Satze \(A^p\equiv B^p+P^p\pmod{p}\), also auch \(\pmod{\mathfrak{p}}\). Ist \(P\) nicht durch \(\mathfrak{p}\) theilbar, so ist auch \(P^p\) nicht durch \(\mathfrak{p}\) theilbar. Durch wiederholte Anwendung dieses Schlusses ergiebt sich der Satz:

I. \emph{Ist \(A-B\) nicht durch \(\mathfrak{p}\) theilbar, so ist auch \(A^{p^\mu}-B^{p^\mu}\) nicht durch \(\mathfrak{p}\) theilbar.}

Ist \(A-B=P\), so ist
\[A^m=B^m+mB^{m-1}P+\frac{m(m-1)}{1\ldotp 2}B^{m-2}P^2+\cdots+P^m.\]
Ist \(P\) genau durch \(\mathfrak{p}^\lambda\) theilbar (d. h. durch \(\mathfrak{p}^\lambda\) und nicht durch \(\mathfrak{p}^{\lambda+1}\)), wo \(\lambda>0\), und sind \(A\) und \(B\) nicht durch \(\mathfrak{p}\) theilbar, so ist, falls \(m\) nicht durch \(p\) theilbar ist,
\[A^m\equiv B^m\pmod{\mathfrak{p}^\lambda}\text{ und }A^m\equiv B^m+mB^{m-1}P\pmod{\mathfrak{p}^{\lambda+1}};\]
daher ist \(A^m-B^m\) durch \(\mathfrak{p}^\lambda\), aber nicht durch \(\mathfrak{p}^{\lambda+1}\) theilbar. Ist dagegen \(m=p\), so ist
\[A^p\equiv B^p\pmod{\mathfrak{p}^{\lambda+1}}\text{ und }A^p\equiv B^p+pB^{p-1}P\pmod{\mathfrak{p}^{\lambda+2}};\]
daher ist \(A^p-B^p\) durch \(\mathfrak{p}^{\lambda+1}\), aber nicht durch \(\mathfrak{p}^{\lambda+2}\) theilbar (dieses würde nicht richtig sein, wenn \(p=2\) oder durch \(\mathfrak{p}^2\) theilbar wäre). Indem man diesen Schluss wiederholt anwendet und mit dem vorigen combinirt, erhält man den Satz:

II. \emph{Ist \(A-B\) genau durch \(\mathfrak{p}^\lambda\) \((\lambda>0)\) theilbar, während \(A\) und \(B\) nicht durch \(\mathfrak{p}\) theilbar sind, und ist \(m\) genau durch \(p^\mu\) theilbar, so ist \(A^m-B^m\) genau durch \(\mathfrak{p}^{\lambda+\mu}\) theilbar.}

\NFolio{F17}{258}Jede Zahl \(A\) der Ordnung \(\mathfrak{o}\), welche nicht durch \(\mathfrak{p}\) theilbar ist, genügt der Congruenz \(A^{p^f-1}\equiv 1\pmod{p}\)\Sic{f170}. Nach Satz II ist daher \(A^{(p^f-1)p^{\mu-1}}\equiv 1\pmod{\mathfrak{p}^\mu}\). Es giebt ferner Zahlen \(B\) der Ordnung \(\mathfrak{o}\), welche \(\pmod{\mathfrak{p}}\) zum Exponenten \(p^f-1\) gehören, primitive Wurzeln des Primideals \(\mathfrak{p}\). Unter den Zahlen \(A\), welche der Congruenz \(A\equiv B\pmod{\mathfrak{p}}\) genügen, giebt es auch solche, für welche \(A^{p^f-1}-1\) nicht durch \(\mathfrak{p}^2\) theilbar ist. Denn erfüllt \(B\) selber diese Bedingung nicht, und ist \(P\) durch \(\mathfrak{p}\), aber nicht durch \(\mathfrak{p}^2\) theilbar, so wird dieselbe durch \(A=B+P\) befriedigt. Denn es ist
\[\begin{aligned}(B+P)^{p^f-1}-1&=B^{p^f-1}-1+(p^f-1)B^{p^f-2}P+\binom{p^f-1}{2}B^{p^f-3}P^2+\cdots\\&\equiv(p^f-1)B^{p^f-2}P\pmod{\mathfrak{p}^2},\end{aligned}\]
und mithin ist diese Zahl nicht durch \(\mathfrak{p}^2\) theilbar.

Ist nun \(A\) eine primitive Wurzel von \(\mathfrak{p}\), für welche \(A^{p^f-1}-1\) genau durch \(\mathfrak{p}\) theilbar ist, so ist \(A^{(p^f-1)p^\lambda}-1\) genau durch \(p^{\lambda+1}\)\Sic{f171} theilbar, also nur und stets dann durch \(\mathfrak{p}^\mu\), wenn \(\lambda\geq\mu-1\) ist. Daher ist \((p^f-1)p^{\mu-1}\) durch den Exponenten \(e\), zu welchem \(A\) in Bezug auf den Modul \(\mathfrak{p}^\mu\) gehört, theilbar. Ferner ist dieser Exponent \(e\), da \(A^e\equiv 1\pmod{\mathfrak{p}^\mu}\), also auch \(\pmod{\mathfrak{p}}\), und da \(A\) eine primitive Wurzel von \(\mathfrak{p}\) ist, durch \(p^f-1\) theilbar. Mithin ist \(e=(p^f-1)d\), wo \(d\) ein Divisor von \(p^{\mu-1}\), also eine Potenz von \(p\) und folglich gleich \(p^{\mu-1}\) ist. Demnach gehört \(A\) nach dem Modul \(\mathfrak{p}^\mu\) zum Exponenten \((p^f-1)p^{\mu-1}\). Umgekehrt muss das Element \(A\), wie leicht zu beweisen, wenn es nach dem Modul \(\mathfrak{p}^\mu\) zum Exponenten \((p^f-1)p^{\mu-1}\) gehört, eine solche primitive Wurzel von \(p\)\Sic{f172} sein, für welche \(A^{p^f-1}-1\) nicht durch \(\mathfrak{p}^2\) theilbar ist.

Die Anzahl der Klassen von Zahlen, welche \(\pmod{\mathfrak{p}^\mu}\) incongruent und relativ prim zu \(\mathfrak{p}^\mu\) sind, ist gleich
\[h=(p^f-1)p^{(\mu-1)f}.\]
Dieselben bilden eine Gruppe \(\mathfrak{H}\), deren Rang \(r\) und deren normale Invarianten \(e_1, e_2\ldots e_r\) seien. Der grösste Exponent, zu welchem irgend eine Zahl von \(\mathfrak{H}\) gehört, ist gleich
\[e_1=(p^f-1)p^{\mu-1}.\]
Da nun \(e_1e_2\ldots e_r=h\) ist, so ist folglich
\[e_2e_3\ldots e_r=p^{(\mu-1)(f-1)},\] \NFolio{F17}{259}also ist \(e_\varrho\) \((\varrho>1)\) eine Potenz von \(p\), deren Exponent, weil \(e_\varrho\) in \(e_1\) aufgeht, kleiner oder gleich \(\mu-1\) ist.

Ist \(X-1\) nicht durch \(\mathfrak{p}\) theilbar, so ist auch \(X^p-1\) nicht durch \(\mathfrak{p}\) theilbar; ist \(X-1\) genau durch \(\mathfrak{p}^{\mu-\lambda}\) theilbar \((\mu>\lambda)\), so ist \(X^p-1\) genau durch \(\mathfrak{p}^{\mu-\lambda+1}\) theilbar; damit daher \(X^p-1\) durch \(\mathfrak{p}^\mu\) \((\mu>1)\) theilbar sei, ist nothwendig und hinreichend, dass \(X-1\) durch \(\mathfrak{p}^{\mu-1}\) theilbar ist. Die Anzahl der Zahlen \(Y\), welche durch \(\mathfrak{p}^{\mu-1}\) theilbar und \(\pmod{\mathfrak{p}^\mu}\) incongruent sind, ist gleich
\[(\mathfrak{p}^{\mu-1},\mathfrak{p}^\mu)=\frac{N(\mathfrak{p}^\mu)}{N(\mathfrak{p}^{\mu-1})}=N(\mathfrak{p})=p^f.\]
Die Anzahl der \(\pmod{\mathfrak{p}^\mu}\) incongruenten Zahlen, welche \(\equiv 1\pmod{\mathfrak{p}^{\mu-1}}\) sind, ist daher ebenfalls gleich \(p^f\), und folglich hat die Congruenz \(X^p-1\equiv 0\pmod{\mathfrak{p}^\mu}\) genau \(p^f\) incongruente Wurzeln. Da aber \(e_r\) durch \(p\) theilbar ist, so muss diese Congruenz nach \Go{de-F17-s7}{§. 7} \(p^r\) verschiedene Wurzeln haben, und folglich ist \(r=f\). Demnach ist
\[e_2e_3\ldots e_r=(p^{\mu-1})^{r-1},\ e_\varrho\leq p^{\mu-1}\ (\varrho>1).\]
Wäre daher auch nur für einen einzigen Werth von \(\varrho\) die Invariante \(e_\varrho<p^{\mu-1}\), so könnte jene Gleichung nicht stattfinden. Die Gruppe \(\mathfrak{H}\) ist also vom Range \(f\) und ihre Invarianten sind\FA{q-F17-12-1}
\[e_1=(p^f-1)p^{\mu-1},\ e_2=p^{\mu-1}\ldots e_f=p^{\mu-1}.\tag{1.}\]

Ohne die allgemeine Theorie der Gruppen zu benutzen, kann man dieses Resultat auch folgendermassen ableiten (vgl. \emph{Lejeune-Dirichlet}, Untersuchungen über die Theorie der complexen Zahlen, \Go{de-F17-s2}{§. 2}; Abh. der Berl. Akad. 1841). Die Anzahl der Zahlen, welche durch \(\mathfrak{p}\) theilbar und \(\pmod{\mathfrak{p}^2}\) incongruent sind, ist gleich \((\mathfrak{p},\mathfrak{p}^2)=p^f\). Sei \(P_1\) eine solche durch \(\mathfrak{p}^2\) nicht theilbare Zahl und \(x\) eine rationale ganze Zahl; damit dann \(xP_1\) durch \(\mathfrak{p}^2\) theilbar sei, ist nothwendig und hinreichend, dass \(x\) durch \(\mathfrak{p}\), also auch durch \(p\) theilbar ist, weil \(p\) die kleinste rationale Zahl ist, in der \(\mathfrak{p}\) aufgeht. Die Congruenz \(xP_1\equiv yP_1\pmod{\mathfrak{p}^2}\) findet folglich nur und stets dann Statt, wenn \(x\equiv y\pmod{p}\) ist. Durchläuft also \(x\) alle rationalen ganzen Zahlen, so stellt \(xP_1\) genau \(p\) Zahlen dar, welche \(\pmod{\mathfrak{p}^2}\) incongruent sind, und man erhält dieselben, indem man \(x\) ein \NFolio{F17}{260}vollständiges Restsystem \(\pmod{p}\) durchlaufen lässt. Ist \(f = 1\), so sind dies alle Klassen von Zahlen, welche durch \(\mathfrak{p}\) theilbar und \(\pmod{\mathfrak{p}^2}\) incongruent sind. Ist aber \(f > 1\), so sei \(P_2\) eine weitere Zahl von dieser Beschaffenheit. Dann kann die Congruenz \(x_1 P_1 + x_2 P_2 \equiv 0 \pmod{\mathfrak{p}^2}\) nur bestehen, wenn \(x_1\) und \(x_2\) beide durch \(p\) theilbar sind. Denn wäre \(x_2\) nicht durch \(p\) theilbar und \(x_2 a + 1 \equiv 0 \pmod{p}\), so wäre auch \(0 \equiv a x_1 P_1 + a x_2 P_2 \equiv a x_1 P_1 - P_2 \pmod{\mathfrak{p}^2}\), während doch \(P_2\) nicht von der Form \(x P_1\) ist. Mithin ist \(x_2\) durch \(p\) theilbar, also \(x_1 P_1 \equiv - x_2 P_2 \equiv 0 \pmod{\mathfrak{p}^2}\), und daher auch \(x_1\) durch \(p\) theilbar. Wenn also jede der Zahlen \(x_1\), \(x_2\) ein vollständiges Restsystem \(\pmod{p}\) durchläuft, so stellt der Ausdruck \(x_1 P_1 + x_2 P_2\) genau \(p^2\) Zahlen dar, welche durch \(\mathfrak{p}\) theilbar und \(\pmod{\mathfrak{p}^2}\) incongruent sind. Ist \(f > 2\), so sei \(P_3\) eine weitere solche Zahl, welche nicht in dieser Form enthalten ist, u. s. w. Auf diesem Wege gelangt man zu einem System von \(f\) durch \(\mathfrak{p}\), aber nicht durch \(\mathfrak{p}^2\) theilbaren Zahlen \(P_1, P_2 \ldots P_f\), zwischen denen die Relation
\[x_1 P_1 + x_2 P_2 + \ldots + x_f P_f \equiv 0 \pmod{\mathfrak{p}^2}\]
nur bestehen kann, wenn \(x_1, x_2 \ldots x_f\) sämmtlich durch \(p\) theilbar sind. Durchläuft also jede der Zahlen \(x_1, x_2 \ldots x_f\) ein vollständiges Restsystem nach dem Modul \(p\), so stellt der Ausdruck \(x_1 P_1 + x_2 P_2 + \ldots + x_f P_f\) alle \(p^f\) durch \(p\)\Sic{f173} theilbaren Zahlen dar, welche \(\pmod{\mathfrak{p}^2}\) incongruent sind\Fn{Bilden \(A_1, A_2 \ldots A_n\) eine Basis des Moduls \(\mathfrak{p}\) und \(B_1, B_2 \ldots B_n\) eine Basis des Moduls \(\mathfrak{p}^2\), so kann man, weil \(\mathfrak{p}^2\) durch \(\mathfrak{p}\) theilbar ist, \(n^2\) (völlig bestimmte) rationale ganze Zahlen \(a_{\alpha\beta}\) finden, welche den Gleichungen
\[B_\alpha = a_{\alpha 1} A_1 + a_{\alpha 2} A_2 + \cdots + a_{\alpha n} A_n \qquad (\alpha = 1, 2 \ldots n)\]
genügen. Die Determinante dieser Zahlen ist
\[|a_{\alpha\beta}| = \frac{N(\mathfrak{p}^2)}{N(\mathfrak{p})} = p^f.\]
Nach den obigen Erörterungen sind die Elementartheiler dieser Determinante \(e_1 = p,\penalty300  \ldots e_f = p,\penalty300  e_{f+1} = 1 \ldots e_n = 1\). Man kann daher (\emph{Frobenius} l. c. S. 158.) durch unimodulare Substitutionen die Basis \(A_1, A_2 \ldots A_n\) in eine Basis \(P_1, P_2 \ldots P_n\) von \(\mathfrak{p}\) und die Basis \(B_1, B_2 \ldots B_n\) in eine Basis \(Q_1, Q_2 \ldots Q_n\) von \(\mathfrak{p}^2\) so umformen, dass
\[Q_1 = p P_1, \ldots Q_f = p P_f; \; Q_{f+1} = P_{f+1}, \ldots Q_n = P_n\]
ist.}.

Nun ist oben gezeigt worden, dass es eine Zahl \(H\) giebt, welche \(\pmod{\mathfrak{p}^\mu}\) zum Exponenten \((p^f - 1) p^{\mu-1}\) gehört. Setzt man \(H^{p^f - 1} = H_1\), \NFolio{F17}{261}so ist \(H_1 - 1\) durch \(\mathfrak{p}\), aber nicht durch \(\mathfrak{p}^2\) theilbar, kann also in der obigen Entwicklung für die Zahl \(P_1\) genommen werden. Zu dieser bestimme man die Zahlen \(P_2, P_3 \ldots P_f\) so, dass die Congruenz \(x_1 P_1 + x_2 P_2 + \cdots + x_f P_f \equiv 0 \pmod{\mathfrak{p}^2}\) nur stattfinden kann, wenn \(x_1, x_2 \ldots x_f\) sämmtlich durch \(p\) theilbar sind, und setze \(H_\varrho = 1 + P_\varrho\). Da \(H_\varrho - 1\) genau durch \(\mathfrak{p}\) theilbar ist, ist \(H_\varrho^{p^\lambda} - 1\) genau durch \(\mathfrak{p}^{\lambda+1}\), also nur und stets dann durch \(\mathfrak{p}^\mu\) theilbar, wenn \(\lambda \geq \mu - 1\) ist. Daher ist der Exponent, zu welchem \(H_\varrho \pmod{\mathfrak{p}^\mu}\) gehört, ein Divisor von \(p^{\mu-1}\), also eine Potenz von \(p\), und folglich gleich \(p^{\mu-1}\). Wir behaupten ferner, dass die Congruenz\FA{q-F17-12-2}
\[H^v H_2^{v_2} \ldots H_f^{v_f} \equiv 1 \pmod{\mathfrak{p}^\mu} \tag{2.}\]
nur bestehen kann, wenn jeder Factor der linken Seite für sich \(\equiv 1\) ist. Denn wenn diese Congruenz \(\pmod{\mathfrak{p}^\mu}\) besteht, so muss sie auch \(\pmod{\mathfrak{p}}\) gelten, und weil \(H_2 \equiv \ldots \equiv H_f \equiv 1 \pmod{\mathfrak{p}}\) ist, so ist folglich \(H^v \equiv 1 \pmod{\mathfrak{p}}\), also, da \(H \pmod{\mathfrak{p}}\) zum Exponenten \(p^f - 1\) gehört, \(v = (p^f - 1) v_1\), und mithin
\[H_1^{v_1} H_2^{v_2} \ldots H_f^{v_f} \equiv 1 \pmod{\mathfrak{p}^\mu}. \tag{3.}\]

Diese Congruenz kann aber nur bestehen, wenn \(v_1, v_2 \ldots v_f\) sämmtlich durch \(p^{\mu-1}\) theilbar sind. Denn sei \(p^{\mu-\lambda}\) die höchste Potenz von \(p\), welche in allen diesen Zahlen aufgeht, und sei \(v_\varrho\) gleich \(p^{\mu-\lambda} x_\varrho\), wo \(x_1, x_2 \ldots x_f\) nicht sämmtlich durch \(p\) theilbar sind. Dann muss nach Satz I und II\FA{q-F17-12-4}
\[H_1^{x_1} H_2^{x_2} \ldots H_f^{x_f} \equiv 1 \pmod{\mathfrak{p}^\lambda} \tag{4.}\]
sein. Nun ist aber nach dem binomischen Satze
\[H_\varrho^{x_\varrho} \equiv (1 + P_\varrho)^{x_\varrho} \equiv 1 + x_\varrho P_\varrho \pmod{\mathfrak{p}^2}\]
und daher
\[\begin{aligned} H_1^{x_1} H_2^{x_2} \ldots H_f^{x_f} &\equiv (1 + x_1 P_1)(1 + x_2 P_2) \ldots (1 + x_f P_f) \\ &\equiv 1 + x_1 P_1 + x_2 P_2 + \ldots + x_f P_f \pmod{\mathfrak{p}^2}. \end{aligned}\]
Wäre nun \(\lambda > 1\), so wäre zufolge der Congruenz \Go{de-q-F17-12-4}{(4.)}
\[H_1^{x_1} H_2^{x_2} \ldots H_f^{x_f} \equiv 1 \pmod{\mathfrak{p}^2},\]
und mithin wäre
\[x_1 P_1 + x_2 P_2 + \ldots + x_f P_f \equiv 0 \pmod{\mathfrak{p}^2};\] \NFolio{F17}{262}das ist aber nicht möglich, wenn \(x_1, x_2 \ldots x_f\) nicht sämmtlich durch \(p\) theilbar sind.

Da \(H\) zum Exponenten \((p^f - 1) p^{\mu-1}\) und \(H_\varrho\) zum Exponenten \(p^{\mu-1}\) gehört, und da die Congruenz \Go{de-q-F17-12-2}{(2.)} nur bestehen kann, wenn \(v\) durch \((p^f - 1) p^{\mu-1}\) und \(v_\varrho\) durch \(p^{\mu-1}\) theilbar ist, so stellt der Ausdruck
\[H^x H_2^{x_2} \ldots H_f^{x_f},\]
falls \(x_1,\penalty300  x_2,\penalty300  \ldots x_f\)\Sic{f174} alle rationalen ganzen Zahlen durchlaufen, genau \((p^f - 1) p^{(\mu-1)f}\), also sämmtliche Klassen von Zahlen dar, welche \(\pmod{\mathfrak{p}^\mu}\) incongruent und durch \(\mathfrak{p}\) nicht theilbar sind. Mithin bilden \(H, H_2 \ldots H_f\) eine normale Basis der Gruppe \(\mathfrak{H}\), und die Zahlen \Go{de-q-F17-12-1}{(1.)} sind die Invarianten dieser Gruppe.

Zürich, Juli 1878.

\selectlanguage{german}\frenchspacing
\UnitStart{F18}{1}{1880a. Lineare Formen, ganze Coefficienten (Forts.)}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 88 (1880), pp.~96–116}
\NFolio{F18}{96}\ChapTitle{Theorie der linearen Formen mit ganzen Coefficienten.}
\Center{(Fortsetzung der Abhandlung im 86. Bande dieses Journals.)}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
Nachdem ich im ersten Theile dieser Arbeit die Theorie der \emph{Aequivalenz} von bilinearen Formen behandelt habe, gehe ich zur Beantwortung der Frage über, welche Bedingungen nothwendig und hinreichend sind, damit eine Form unter einer andern \emph{enthalten} sei. Als Ausgangspunkt nehme ich die Theorie des relativen Enthaltenseins in Bezug auf einen Modul (\Go{de-F18-s14}{§. 14}--17), von der ich in \Go{de-F18-s18}{§. 18} Anwendungen auf die Lehre von den linearen Congruenzen mache, und auf die ich in \Go{de-F18-s21}{§. 21} die Theorie des absoluten Enthaltenseins zurückführe.

Ist \(k\) eine (positive) ganze Zahl und geht die bilineare Form \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) der \(m+n\) Variabeln\Fn{Enthält \(A\) genau \(\mu\) Variabeln \(x_1,\penalty300  x_2,\penalty300  \ldots x_\mu\), so kann man für \(m\) irgend eine Zahl wählen, die \(\geq \mu\) ist; die Zahlen \(m\) und \(n\) können also oberhalb gewisser Grenzen willkürlich angenommen werden. Bei jeder Form, mit der im Folgenden operirt wird, ist vorausgesetzt, dass in derselben über die Zahlen \(m\) und \(n\) eine bestimmte Festsetzung getroffen ist.} \(x_1, \ldots x_m\); \(y_1, \ldots y_n\) durch die linearen Substitutionen\FA{q-F18-0-1}
\[x_\alpha \equiv \sum\limits_{\gamma} p_{\gamma\alpha} x'_\gamma, \quad y_\beta \equiv \sum\limits_{\delta} q_{\beta\delta} y'_\delta \pmod{k} \tag{1.}\]
in \(B = \sum b_{\gamma\delta} x'_\gamma y'_\delta\) über (die Definition dieser kurzen Redewendung findet man im ersten Theile \Go{de-F16-s11}{§. 11}), so heisst die Form \(B\) \(\pmod{k}\) unter \(A\) \emph{enthalten}. Die Anzahl der neuen Variabeln kann der Anzahl der ursprünglichen gleich, sie kann aber auch kleiner oder grösser sein. Ist \(\pmod{k}\) \(B\) unter \(A\) und \(C\) unter \(B\) enthalten, so ist auch \(C\) unter \(A\) enthalten. Ist \(B\) \(\pmod{k}\) unter \(A\) enthalten, und ist \(h\) ein Divisor von \(k\), so ist \(B\) auch \(\pmod{h}\) unter \(A\) enthalten. Zwei Formen, die sich gegenseitig \(\pmod{k}\) enthalten, werden \(\pmod{k}\) \emph{äquivalent} genannt. Sind zwei Formen einer dritten äquivalent, so sind sie es auch unter einander. Die Gesammtheit der Formen, die einer bestimmten äquivalent sind, heisst eine \emph{Klasse} von Formen. Ist \(B\) unter \(A\) \NFolio{F18}{97}enthalten, so ist auch jede mit \(B\) äquivalente Form unter jeder mit \(A\) äquivalenten enthalten, oder es ist die durch \(B\) repräsentirte Formenklasse unter der durch \(A\) repräsentirten enthalten.

Sind \(A\) und \(B\) äquivalent, und geht \(A\) durch die Substitutionen \Go{de-q-F18-0-1}{(1.)} in \(B\), und \(B\) durch die Substitutionen\FA{q-F18-0-2}
\[x'_\gamma \equiv \sum\limits_{\alpha} r_{\alpha\gamma} x_\alpha, \quad y'_\delta \equiv \sum\limits_{\beta} s_{\delta\beta} y_\beta \pmod{k} \tag{2.}\]
in \(A\) über, so brauchen die Congruenzen \Go{de-q-F18-0-2}{(2.)} nicht die Auflösungen der Congruenzen \Go{de-q-F18-0-1}{(1.)} zu sein. Ich habe oben (\Go{de-F16-s11}{§. 11}) zwei Formen \(A\) und \(B\) nur dann \(\pmod{k}\) äquivalent genannt, wenn die Anzahl der Variabeln \(x'_\gamma\) \([y'_\delta]\) ebenfalls gleich \(m\) \([n]\) ist, d. h. wenn beide Formen als von gleich vielen Variabeln abhängig betrachtet werden, wenn ferner die Determinanten \(m\)\textsuperscript{ten} und \(n\)\textsuperscript{ten} Grades \(|p_{\gamma\alpha}|\) und \(|q_{\beta\delta}|\) relativ prim zu \(k\) sind, und die Congruenzen \Go{de-q-F18-0-2}{(2.)} die Auflösungen der Congruenzen \Go{de-q-F18-0-1}{(1.)} sind. Ich werde zeigen, dass sich diese engere Definition vollständig mit der hier gegebenen weiteren deckt.

\Head{\SecMark{F18-s14}{§ 14. Die Reduction der bilinearen Formen}§. 14. Die Reduction der bilinearen Formen.}
I. \emph{Ist eine Form in Bezug auf mehrere Reihen von Variabeln linear, so kann man den Variabeln solche Werthe ertheilen, dass die Form dem grössten gemeinsamen Divisor ihrer Coefficienten und des Moduls congruent wird, und dass die Variabeln jeder Reihe mit einer beliebig gegebenen Zahl keinen Divisor gemeinsam haben.}

Gegeben sei z. B. eine trilineare Form \(A = \sum a_{\alpha\beta\gamma} x_\alpha y_\beta z_\gamma\), welche in Bezug auf die \(r\) Variabeln \(x_\alpha\), die \(s\) Variabeln \(y_\beta\) und die \(t\) Variabeln \(z_\gamma\) homogen und linear ist. Der Modul sei \(k = p^\pi p'^{\pi'} \ldots\), wo \(p,\penalty300  p',\penalty300  \ldots\) verschiedene Primzahlen sind, der grösste gemeinsame Divisor des Moduls \(k\) und der sämmtlichen Coefficienten \(a_{\alpha\beta\gamma}\) sei \(f\). Damit dann \(A \equiv f \pmod{k}\) sei, ist nothwendig und hinreichend, dass diese Congruenz in Bezug auf jeden der Moduln \(p^\pi,\penalty300  p'^{\pi'},\penalty300  \ldots\) erfüllt wird. Sei \(p^\varrho\) die höchste Potenz von \(p\), welche in den Coefficienten \(a_{\alpha\beta\gamma}\) sämmtlich aufgeht. Ist \(\varrho < \pi\), so ist \(f\) genau durch \(p^\varrho\) theilbar. Ist also \(a_{\varkappa\lambda\mu}\) einer derjenigen Coefficienten, die genau durch \(p^\varrho\) theilbar sind, und setzt man
\[x_\varkappa \equiv 1, \quad y_\lambda \equiv 1, \quad \frac{a_{\varkappa\lambda\mu}}{p^\varrho} z_\mu \equiv \frac{f}{p^\varrho} \pmod{p^{\pi-\varrho}},\]
und falls \(\alpha,\penalty300  \beta,\penalty300  \gamma\) von \(\varkappa,\penalty300  \lambda,\penalty300  \mu\) verschieden sind,
\[x_\alpha \equiv 0, \quad y_\beta \equiv 0, \quad z_\gamma \equiv 0 \pmod{p^{\pi-\varrho}},\] \NFolio{F18}{98}so ist \(A = f \pmod{p^\pi}\)\Sic{f175}, und keine der drei Zahlen \(x_\varkappa,\penalty300  y_\lambda,\penalty300  z_\mu\) ist durch \(p\) theilbar. Ist aber \(\varrho \geq \pi\), so ist \(f\) durch \(p^\pi\) theilbar, und folglich ist für alle Werthe der Unbekannten \(A \equiv f \pmod{p^\pi}\). Man kann daher die Unbekannten \(x_\alpha\) \(\pmod{p}\) \(r\) Zahlen congruent setzen, die nicht sämmtlich durch \(p\) theilbar sind, und ebenso die Unbekannten \(y_\beta\) und die Unbekannten \(z_\gamma\). Auf dieselbe Weise verfahre man mit den Factoren \(p'^{\pi'},\penalty300  p''^{\pi''},\penalty300  \ldots\) des Moduls \(k\). Sind ferner \(q,\penalty300  q',\penalty300  \ldots\) beliebig gegebene von \(p,\penalty300  p',\penalty300  \ldots\) verschiedene Primzahlen, so setze man in jeder Reihe von Variabeln eine congruent \(1 \pmod{q}\), eine congruent \(1 \pmod{q'}\) u. s. w. So erhält man zur Bestimmung jeder einzelnen Variabeln ein System von Congruenzen, deren Moduln relative Primzahlen sind, und denen man daher allen gleichzeitig genügen kann. Die so gefundenen Werthe haben die Eigenschaft, dass die Variabeln jeder Reihe mit \(pp' \ldots qq' \ldots\) keinen Divisor gemeinsam haben.

z. B. ist eine Determinante \(n\)\textsuperscript{ten} Grades, in welcher die Elemente der ersten \(m\) \((< n)\) Zeilen gegebene Zahlen, die der letzten \(n-m\) Zeilen Variabeln sind, in Bezug auf die Elemente jeder dieser letzten Zeilen eine homogene lineare Function, und die Coefficienten dieser \((n-m)\)fach linearen Function sind die Determinanten \(m\)\textsuperscript{ten} Grades, die sich aus den Elementen der ersten \(m\) Zeilen bilden lassen. Ist daher \(f\) der grösste gemeinsame Divisor dieser Determinanten und des Moduls \(k\), so kann man den Elementen der \(n-m\) letzten Zeilen solche Werthe ertheilen, dass die ganze Determinante congruent \(f \pmod{k}\) wird. Ist speciell \(m = 1\), sind also \(n\) Zahlen \(p_1,\penalty300  p_2,\penalty300  \ldots p_n\) gegeben, die mit dem Modul den grössten gemeinsamen Divisor \(f\) haben, so kann man eine Determinante \(n\)\textsuperscript{ten} Grades \(|p_{\alpha\beta}| \equiv f \pmod{k}\) bilden, in welcher \(p_{1\beta} = p_\beta\) ist. Dieser Satz gilt aber nur unter der Voraussetzung, dass \(n > 1\) ist.

Sei jetzt \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) eine bilineare Form der \(m\) Variabeln \(x_1, \ldots x_m\) und der \(n\) Variabeln \(y_1, \ldots y_n\), sei \(f_1\) der grösste gemeinsame Divisor des Moduls \(k\) und der sämmtlichen Coefficienten \(a_{\alpha\beta}\), und seien \(x_\alpha \equiv p_{1\alpha}\) und \(y_\beta \equiv q_{\beta 1}\) Werthe, die der Congruenz \(A \equiv f_1 \pmod{k}\) genügen, und zwar solche Werthe, dass weder die \(m+1\) Zahlen \(p_{1\alpha}\) und \(k\), noch die \(n+1\) Zahlen \(q_{\beta 1}\) und \(k\) einen Divisor gemeinsam haben. Dann kann man, falls die Zahlen \(m\) und \(n\) beide grösser als 1 sind, eine Determinante \(m\)\textsuperscript{ten} Grades \(|p_{\gamma\alpha}| \equiv 1\) und eine Determinante \(n\)\textsuperscript{ten} Grades \(|q_{\beta\delta}| \equiv 1 \pmod{k}\) bilden. Durch die Substitutionen
\[x_\alpha \equiv \sum\limits_{\gamma} p_{\gamma\alpha} x'_\gamma, \quad y_\beta \equiv \sum\limits_{\delta} q_{\beta\delta} y'_\delta\] \NFolio{F18}{99}geht die Form \(A\) in
\[f_1 C = f_1 \sum c_{\gamma\delta} x'_\gamma y'_\delta\]
über, wo
\[f_1 c_{11} \equiv \sum\limits_{\alpha,\beta} p_{1\alpha} a_{\alpha\beta} q_{\beta 1} \equiv f_1 \pmod{k},\]
also \(c_{11} \equiv 1 \left(\text{mod.}\, \frac{k}{f_1}\right)\) ist. Mithin ist
\[C \equiv (x'_1 + c_{21} x'_2 + \cdots + c_{m1} x'_m)(y'_1 + c_{12} y'_2 + \cdots + c_{1n} y'_n) + A_1 \quad \left(\text{mod.}\, \frac{k}{f_1}\right),\]
wo
\[A_1 = \sum (c_{\gamma\delta} - c_{\gamma 1} c_{1\delta}) x'_\gamma y'_\delta\]
die Variabeln \(x'_1, y'_1\) nicht enthält. Setzt man daher
\[x'_1 + c_{21} x'_2 + \cdots + c_{m1} x'_m = x''_1, \quad y'_1 + c_{12} y'_2 + \cdots + c_{1n} y'_n = y''_1,\]
so geht \(C\) in \(x''_1 y''_1 + A_1\) über, und folglich lässt sich (wenn man die Striche bei den neuen Variabeln unterdrückt) \(A\) durch Substitutionen, deren Determinanten congruent \(1 \pmod{k}\) sind, in \(f_1 x_1 y_1 + f_1 A_1 \pmod{k}\) transformiren, wo \(A_1\) nur die Variabeln \(x_2, \ldots x_m\); \(y_2, \ldots y_n\) enthält.

Ist aber z. B. \(m = 1\), also
\[A = x_1 (a_{11} y_1 + a_{12} y_2 + \cdots + a_{1n} y_n),\]
so kann man nach Satz I. die Congruenz
\[a_{11} y_1 + a_{12} y_2 + \cdots + a_{1n} y_n \equiv f_1 \pmod{k}\]
durch \(n\) Zahlen \(y_\beta \equiv q_{\beta 1}\) befriedigen, die mit \(k\) keinen Divisor gemeinsam haben, und dann, falls \(n > 1\) ist, ganz wie oben verfahren, also, da \(p_{11} = 1\) ist, \(A\) durch Substitutionen, deren Determinanten congruent 1 sind, in \(f_1 x_1 y_1\) transformiren. Ist aber auch \(n = 1\), also \(q_{11}\) relativ prim zu \(k\), so geht \(A\) durch die Substitutionen \(x_1 \equiv x'_1, y_1 \equiv q_{11} y'_1\), deren Determinanten relativ prim zu \(k\) sind, in \(f_1 x'_1 y'_1\) über.

Sind die Coefficienten von \(f_1 A_1\) nicht sämmtlich durch \(k\) theilbar, und ist \(f_1 f_2\) der grösste gemeinsame Divisor dieser Coefficienten und des Moduls \(k\), so kann man \(f_1 A_1\) auf die nämliche Weise in
\[f_1 f_2 x_2 y_2 + f_1 f_2 A_2 \pmod{k}\]
transformiren, wo \(A_2\) nur die Variabeln \(x_3, \ldots x_m\); \(y_3, \ldots y_n\) enthält, und dies Verfahren kann man so lange fortsetzen, bis man zu einer Form \(f_1 f_2 \ldots f_r A_{r+1}\)\Sic{f176} gelangt, deren Coefficienten alle congruent Null \(\pmod{k}\) sind. Die Zahl \(r\) kann nicht grösser sein, als die kleinere der beiden Zahlen \(m\) und \(n\). Die Form \(A\) lässt sich also durch Substitutionen, deren Determinanten \NFolio{F18}{100}relativ prim zu \(k\) sind, in
\[G = f_1x_1y_1+f_1f_2x_2y_2+f_1f_2f_3x_3y_3+\cdots+f_1f_2\ldots f_rx_ry_r \pmod{k}\]
transformiren, oder wenn man
\[f_1f_2\ldots f_\varrho = g_\varrho\]
setzt, in
\[G = g_1x_1y_1+g_2x_2y_2+\cdots+g_rx_ry_r,\]
wo \(g_\varrho\) durch \(g_{\varrho-1}\) und \(k\) durch \(g_r\) theilbar und \(k>g_r\) ist. Nennt man also eine Form \(\sum g_{\varrho\sigma}x_\varrho y_\sigma\) der \(r+r\) Variabeln \(x_1,\penalty300  \ldots x_r;\ y_1,\penalty300  \ldots y_r\), in welcher \(g_{\varrho\sigma}=0\) ist, falls \(\varrho\) von \(\sigma\) verschieden ist, \(g_{\varrho\varrho}<k\) ein Divisor von \(k\) und durch \(g_{\varrho-1,\varrho-1}\) theilbar ist, eine \emph{reducirte Form} \(\pmod{k}\), so ist damit der Satz bewiesen:

II. \emph{Jede bilineare Form ist \(\pmod{k}\) einer reducirten Form äquivalent.}

Die Untersuchung, ob zwei reducirte Formen äquivalent sein können, stützt sich auf den Begriff des \emph{Ranges} einer Form \(\pmod{k}\).

\Head{\SecMark{F18-s15}{§ 15. Der Rang einer bilinearen Form in Bezug auf einen Modul}§. 15. Der Rang einer bilinearen Form in Bezug auf einen Modul.}
Zwei Systeme von je \(m\) linearen Formen heissen \(\pmod{k}\) congruent, wenn die Coefficienten des einen der Reihe nach den entsprechenden Coefficienten des andern congruent sind. Sie heissen \(\pmod{k}\) äquivalent, wenn jedes durch lineare Substitutionen in ein dem andern congruentes System transformirt werden kann.

I. \emph{\(m\) lineare Formen von beliebig vielen Variabeln sind \(\pmod{k}\) \(m\) andern äquivalent, die von höchstens \(m\) Variabeln abhängen.}

Sind
\[A_\alpha = a_{\alpha1}y_1+a_{\alpha2}y_2+\cdots+a_{\alpha n}y_n \qquad (\alpha = 1, 2, \ldots m)\]
\(m\) \((<n)\) lineare Formen, so kann die bilineare Form
\[A = \sum A_\alpha x_\alpha = \sum a_{\alpha\beta}x_\alpha y_\beta\]
durch Substitutionen
\[x'_\gamma \equiv \sum\limits_{\alpha} b_{\alpha\gamma}x_\alpha, \quad y_\beta \equiv \sum\limits_{\delta} q_{\beta\delta}y'_\delta, \qquad (\alpha, \gamma = 1, \ldots m;\ \beta, \delta = 1, \ldots n),\]
deren Determinanten relativ prim zu \(k\) sind, in eine reducirte Form \(\sum\limits_{\varrho}{}_1^r\, g_\varrho x'_\varrho y'_\varrho\) transformirt werden, wo \(r \leq m\) ist. Demnach ist
\[\sum\limits_{\beta} a_{\alpha\beta}q_{\beta\delta} \equiv b_{\alpha\delta}g_\delta \quad (\delta = 1, \ldots r), \qquad \sum\limits_{\delta} a_{\alpha\beta}q_{\beta\delta} \equiv 0 \quad (\delta = r+1, \ldots n),\text{\Sic{f177}}\]
und mithin gehen die \(m\) Formen \(A_\alpha\) durch die Substitution \(y_\beta \equiv \sum\limits_{\delta} q_{\beta\delta}y'_\delta\) in \NFolio{F18}{101}die \(m\) Formen
\[A'_\alpha \equiv b_{\alpha1}g_1y'_1+b_{\alpha2}g_2y'_2+\cdots+b_{\alpha r}g_ry'_r\]
über, welche von \(r \leq m\) Variabeln abhängen.

In einer Klasse \(\pmod{k}\) äquivalenter bilinearer Formen muss für diejenigen Formen, für welche die Anzahl \(m+n\) der Variabeln \(x_1,\penalty300  \ldots x_m;\ y_1,\penalty300  \ldots y_n\) ein Minimum ist, \(m=n\) sein. Denn ist in der Form \(A\) z. B. \(m<n\), so ist \(A\) einer reducirten Form äquivalent, die von höchstens \(m+m\), also von weniger als \(m+n\) Variabeln abhängt. Enthält eine Form einer Klasse \(r+r\) Variabeln und keine weniger als \(r+r\) Variabeln, so heisst \(r\) der \emph{Rang} der Klasse \(\pmod{k}\) und auch der Rang jeder einzelnen Form der Klasse.

Sei \(A\) eine Form vom Range \(r\) \(\pmod{k}\) und \(A' = \sum a_{\alpha\beta}x_\alpha y_\beta\) eine ihr \(\pmod{k}\) äquivalente Form von \(r+r\) Variabeln. Enthält \(A\) die Form \(B\), so kann auch \(A'\) durch lineare Substitutionen\FA{q-F18-15-1}
\[x_\alpha \equiv \sum\limits_{\gamma} p_{\gamma\alpha}x'_\gamma, \quad y_\beta \equiv \sum\limits_{\delta} q_{\beta\delta}y'_\delta \qquad (\alpha, \beta = 1, 2, \ldots r) \tag{1.}\]
in \(B\) transformirt werden. Ist die Anzahl der Variabeln \(x'_\gamma\) \([y'_\delta]\) nicht \(\leq r\), so können die \(r\) linearen Formen \(x_\alpha[y_\beta]\) durch Substitutionen\FA{q-F18-15-2}
\[x'_\gamma \equiv \sum\limits_{\varkappa} r_{\varkappa\gamma}x''_\varkappa, \quad y'_\delta \equiv \sum\limits_{\lambda} s_{\delta\lambda}y''_\lambda, \tag{2.}\]
deren Determinanten relativ prim zu \(k\) sind, in \(r\) Formen\FA{q-F18-15-3}
\[x_\alpha \equiv \sum\limits_{\varkappa} t_{\varkappa\alpha}x''_\varkappa, \quad y_\beta \equiv \sum\limits_{\lambda} u_{\beta\lambda}y''_\lambda \tag{3.}\]
transformirt werden, die von höchstens \(r\) Variabeln abhängen. Geht die Form \(B\) durch die Substitutionen \Go{de-q-F18-15-2}{(2.)} in \(B'\) über, so wird \(A'\) durch die aus \Go{de-q-F18-15-1}{(1.)} und \Go{de-q-F18-15-2}{(2.)} zusammengesetzte Substitution \Go{de-q-F18-15-3}{(3.)} in \(B'\) transformirt. Da aber die Congruenzen \Go{de-q-F18-15-3}{(3.)} höchstens \(r\) der Variabeln \(x''_\varkappa\) \([y''_\lambda]\) enthalten, die in den Congruenzen \Go{de-q-F18-15-2}{(2.)} vorkommen, so hängt die Form \(B'\) von höchstens \(r+r\) Variabeln ab, und mithin ist ihr Rang nicht grösser als \(r\). Da die Determinanten der Substitutionen \Go{de-q-F18-15-2}{(2.)} relativ prim zu \(k\) sind, so sind die Formen \(B\) und \(B'\) äquivalent, haben also denselben Rang. Daraus folgt:

II. \emph{Ist \(B\) \(\pmod{k}\) unter \(A\) enthalten, so ist der Rang von \(B\) \(\pmod{k}\) nicht grösser als der Rang von \(A\).}

Ist \(h\) ein Divisor von \(k\), so ist \(B\) auch \(\pmod{h}\) unter \(A\) enthalten, und daher ist der Rang von \(B\) \(\pmod{h}\) nicht grösser als der Rang von \(A\) \(\pmod{h}\). Ich werde zeigen (\Go{de-F18-s17}{§. 17}), dass auch umgekehrt der Satz gilt:

\NFolio{F18}{102}III. \emph{Damit \(B\) \(\pmod{k}\) unter \(A\) enthalten sei, ist nothwendig und hinreichend, dass in Bezug auf jeden Divisor von \(k\) der Rang von \(B\) nicht grösser als der Rang von \(A\) ist.}

IV. \emph{Damit zwei Formen \(\pmod{k}\) äquivalent seien, ist nothwendig und hinreichend, dass sie in Bezug auf jeden Divisor von \(k\) denselben Rang haben.}

Ich werde sogar nachweisen, dass diese Bedingung nicht für alle Divisoren von \(k\) erfüllt zu sein braucht, sondern nur für gewisse Divisoren von \(k\), welche ich die Invarianten von \(A\) \(\pmod{k}\) nennen werde. Diese Theoreme zeigen, welche Bedeutung der Begriff des Ranges in Bezug auf einen Modul für die Theorie der bilinearen Formen besitzt. Sie folgen unmittelbar aus dem Satze, dass, wenn
\[G = g_1x_1y_1+\cdots+g_rx_ry_r\]
irgend eine der Form \(A\) \(\pmod{k}\) äquivalente reducirte Form ist, die Zahl \(r\) gleich dem Range von \(A\) ist. Der Beweis desselben (\Go{de-F18-s17}{§. 17}) beruht auf der folgenden Untersuchung.

\Head{\SecMark{F18-s16}{§ 16. Die Anzahl der Reste eines Systems linearer Formen in Bezug auf einen Modul}§. 16. Die Anzahl der Reste eines Systems linearer Formen in Bezug auf einen Modul.}
Zwei Systeme von je \(n\) Zahlen \(a_1,\penalty300  a_2,\penalty300  \ldots a_n\) und \(b_1,\penalty300  b_2,\penalty300  \ldots b_n\) heissen \(\pmod{k}\) congruent, wenn gleichzeitig \(a_1 \equiv b_1\), \(a_2 \equiv b_2\), \(\ldots\) \(a_n \equiv b_n\) ist. Ist \(A = \sum a_{\alpha\beta}x_\alpha y_\beta\), so bezeichne ich die Anzahl der \(\pmod{k}\) incongruenten Werthsysteme, welche die \(m\) linearen Formen\FA{q-F18-16-1}
\[\frac{\partial A}{\partial x_\alpha} = A_\alpha = a_{\alpha1}y_1+a_{\alpha2}y_2+\cdots+a_{\alpha n}y_n \tag{1.}\]
darstellen können, mit \((A, k)\). Geht \(A\) durch die Substitutionen\FA{q-F18-16-2}
\[\begin{aligned} x_\alpha &\equiv p_{1\alpha}x'_1+p_{2\alpha}x'_2+\cdots+p_{r\alpha}x'_r, \\ y_\beta &\equiv q_{\beta1}y'_1+q_{\beta2}y'_2+\cdots+q_{\beta s}y'_s \pmod{k} \end{aligned} \tag{2.}\]
in \(B = \sum b_{\gamma\delta}x'_\gamma y'_\delta\) über, und setzt man
\[\frac{\partial B}{\partial x'_\gamma} = B_\gamma = b_{\gamma1}y'_1+b_{\gamma2}y'_2+\cdots+b_{\gamma s}y'_s,\]
so ist vermöge der Congruenzen \Go{de-q-F18-16-2}{(2.)}\FA{q-F18-16-3}
\[B_\gamma \equiv p_{\gamma1}A_1+p_{\gamma2}A_2+\cdots+p_{\gamma m}A_m. \tag{3.}\]
Sind nun \(b_1,\penalty300  b_2,\penalty300  \ldots b_r\) irgend \(r\) Zahlen, welche durch die \(r\) Formen \(B_\gamma\) \(\pmod{k}\) dargestellt werden, so giebt es Zahlen \(y'_1,\penalty300  y'_2,\penalty300  \ldots y'_s\), die den Congruenzen
\[b_{\gamma1}y'_1+b_{\gamma2}y'_2+\cdots+b_{\gamma s}y'_s \equiv b_\gamma \qquad (\gamma = 1, 2, \ldots r)\] \NFolio{F18}{103}Genüge leisten. Jedem dieser Werthsysteme entspricht durch die Formeln \Go{de-q-F18-16-2}{(2.)} ein bestimmtes Werthsystem \(y_1\), \(y_2\), \(\ldots\) \(y_n\) und mithin durch die Formeln \Go{de-q-F18-16-1}{(1.)} ein Werthsystem \(A_1 \equiv a_1\), \(A_2 \equiv a_2\), \(\ldots\) \(A_m \equiv a_m\). Jedem Werthsysteme, das durch die Formen \(B_\gamma\) dargestellt wird, entsprechen also ein oder mehrere Werthsysteme, die durch die Formen \(A_\alpha\) dargestellt werden (aber nicht umgekehrt). Sind \(b_\gamma\) und \(b'_\gamma\) zwei verschiedene Restsysteme der linearen Formen \(B_\gamma\), ist \(a_\alpha\) ein dem Systeme \(b_\gamma\) entsprechendes Restsystem der Formen \(A_\alpha\), \(a'_\alpha\) eins der dem Systeme \(b'_\gamma\) entsprechenden, so können die beiden Systeme von je \(m\) Zahlen \(a_\alpha\) und \(a'_\alpha\) nicht congruent sein. Denn sonst wäre zufolge der Relationen \Go{de-q-F18-16-3}{(3.)}
\[b_\gamma \equiv p_{\gamma 1} a_1 + \cdots + p_{\gamma m} a_m \equiv p_{\gamma 1} a'_1 + \cdots + p_{\gamma m} a'_m \equiv b'_\gamma.\]
Mithin ist die Anzahl der incongruenten Werthsysteme, die durch die Formen \(B_\gamma\) dargestellt werden können, \((B,\penalty300  k) \leq (A,\penalty300  k)\). Es lässt sich zeigen, dass sogar der Satz gilt:

I. \emph{Ist \(B \pmod{k}\) unter \(A\) enthalten, so ist \((A, k)\) durch \((B, k)\) theilbar.}

Enthalten \(A\) und \(B\) sich gegenseitig, so ist nicht nur \((B,\penalty300  k) \leq (A,\penalty300  k)\), sondern auch \((A,\penalty300  k) \leq (B,\penalty300  k)\).

II. \emph{Sind \(A\) und \(B \pmod{k}\) äquivalent, so ist \((A,\penalty300  k) = (B,\penalty300  k)\).}

Ist daher \(h\) ein Divisor von \(k\), so ist auch \((A,\penalty300  h) = (B,\penalty300  h)\). Ich werde beweisen, dass auch umgekehrt der Satz gilt:

III. \emph{Damit \(A\) und \(B \pmod{k}\) äquivalent seien, ist nothwendig und hinreichend, dass für jeden Divisor \(h\) von \(k\) die Zahl \((A,\penalty300  h) = (B,\penalty300  h)\) ist.}

Ist \(G = \sum g_\varrho x_\varrho y_\varrho\) eine reducirte Form, der \(A\) äquivalent ist, so ist \((A,\penalty300  k) = (G,\penalty300  k)\). Da \(G\) symmetrisch ist, so unterscheiden sich die Formen \(\frac{\partial G}{\partial x_\varrho}\) von den Formen \(\frac{\partial G}{\partial y_\varrho}\) nur durch die Bezeichnung der Variabeln, und mithin stellen die einen ebenso viele \(\pmod{k}\) incongruente Zahlensysteme dar, wie die andern. Daraus folgt:

IV. \emph{Die Anzahl der \(\pmod{k}\) incongruenten Zahlensysteme, welche die \(m\) Formen}
\[a_{\alpha 1} y_1 + a_{\alpha 2} y_2 + \cdots + a_{\alpha n} y_n \qquad (\alpha = 1, 2, \ldots m)\]
\emph{darstellen können, ist eben so gross wie die Anzahl der \(\pmod{k}\) incongruenten Zahlensysteme, welche die \(n\) Formen}
\[a_{1\beta} x_1 + a_{2\beta} x_2 + \cdots + a_{m\beta} x_m \qquad (\beta = 1, 2, \ldots n)\]
\emph{darstellen können.}

\NFolio{F18}{104}Da \(k\) durch \(g_\varrho\) theilbar ist, so ist die Anzahl der \(\pmod{k}\) incongruenten Zahlensysteme, welche die \(r\) Formen \(\frac{\partial G}{\partial x_\varrho} = g_\varrho y_\varrho\) darstellen können, gleich
\[(G, k) = \frac{k}{g_1} \frac{k}{g_2} \cdots \frac{k}{g_r},\]
und folglich ist auch
\[(A, k) = \Pi\left(\frac{k}{g_\varrho}\right).\]
Ist allgemeiner \(h\) ein Divisor von \(k\), und ist \(p_\varrho\) der grösste gemeinsame Divisor von \(h\) und \(g_\varrho\), so ist
\[(G, h) = \frac{h}{p_1} \frac{h}{p_2} \cdots \frac{h}{p_r}\]
und folglich, da \(A\) und \(G\) auch \(\pmod{h}\) äquivalent sind,
\[(A, h) = \Pi\left(\frac{h}{p_\varrho}\right).\]

\Head{\SecMark{F18-s17}{§ 17. Enthaltensein und Aequivalenz k}§. 17. Enthaltensein und Aequivalenz \(\pmod{k}\).}
Sei \(s\) der Rang der Form \(A \pmod{k}\), \(C\) eine der Form \(A\) äquivalente Form von \(s+s\) Variabeln, und
\[G = g_1 x_1 y_1 + g_2 x_2 y_2 + \cdots + g_r x_r y_r\]
eine reducirte Form von \(A\), also auch von \(C\). Ist \(h\) ein Divisor von \(k\), so können die \(s\) linearen Formen \(C_\sigma = \frac{\partial C}{\partial x_\sigma}\) ein Werthsystem \(c_1\), \(c_2\), \(\ldots\) \(c_s\), welches sie \(\pmod{k}\) darstellen können, auch \(\pmod{h}\) darstellen. Einem Reste \(\pmod{h}\) entsprechen \(\frac{k}{h}\) Reste, die \(\pmod{k}\) verschieden sind. Einem Restsystem \(c_1\), \(c_2\), \(\ldots\) \(c_s \pmod{h}\) entsprechen daher \(\left(\frac{k}{h}\right)^s\) Restsysteme, die \(\pmod{k}\) verschieden sind. Einem Werthsysteme \(c_1\), \(c_2\), \(\ldots\) \(c_s\), welches die Formen \(C_\sigma \pmod{h}\) darstellen, können folglich höchstens \(\left(\frac{k}{h}\right)^s\) \(\pmod{k}\) verschiedener\Sic{f178} Werthsysteme entsprechen, welche diese Formen \(\pmod{k}\) darstellen, und mithin ist
\[\frac{(C, k)}{(C, h)} \leq \left(\frac{k}{h}\right)^s.\]
Ist \(h = g_r\), so ist
\[(C, k) = \Pi\left(\frac{k}{g_\varrho}\right), \quad (C, h) = \Pi\left(\frac{h}{g_\varrho}\right),\]
und folglich
\[\frac{(C, k)}{(C, h)} = \left(\frac{k}{h}\right)^r.\] \NFolio{F18}{105}Daraus ergiebt sich, dass \(r \leq s\) ist. Da aber \(s\) der Rang von \(A\), also auch von \(G\) ist, und \(G\) von \(r+r\) Variabeln abhängt, so ist \(s \leq r\). Mithin ist \(r = s\) und folglich hat die Zahl \(r\) für jede reducirte Form von \(A\) den nämlichen Werth. Aus diesen Betrachtungen folgt:

I. \emph{Der Rang \(r\) einer Form \(A \pmod{k}\) ist dadurch bestimmt, dass es Divisoren \(h\) von \(k\) giebt, die kleiner als \(k\) sind und für welche}
\[\frac{(A, k)}{(A, h)} = \left(\frac{k}{h}\right)^r\]
\emph{ist, aber keinen Divisor \(h\) von \(k\), für welchen}
\[\frac{(A, k)}{(A, h)} > \left(\frac{k}{h}\right)^r\]
\emph{ist.}

Ist \(h\) ein Divisor von \(k\), ist \(p_\varrho\) der grösste gemeinsame Divisor von \(h\) und \(g_\varrho\) und ist \(y \equiv q_\varrho\) eine Wurzel der Congruenz \(g_\varrho y \equiv p_\varrho \pmod{h}\), so geht \(G\) durch die Substitution \(x_\varrho \equiv x'_\varrho\), \(y_\varrho \equiv q_\varrho y'_\varrho \pmod{h}\) in
\[Q \equiv p_1 x'_1 y'_1 + \cdots + p_r x'_r y'_r \pmod{h}\]
über. Da umgekehrt \(Q\) durch die Substitution
\[x'_\varrho \equiv x_\varrho, \quad y'_\varrho \equiv \frac{g_\varrho}{p_\varrho} y_\varrho\]
in \(G\) transformirt wird, so sind \(G\) und \(Q \pmod{h}\) äquivalent. Da \(g_\varrho\) durch \(g_{\varrho-1}\) theilbar ist, so ist auch \(p_\varrho\) durch \(p_{\varrho-1}\) theilbar. Da ferner \(h\) durch \(p_\varrho\) theilbar ist, so muss, falls \(p_{s+1} = h\) ist, auch
\[p_{s+2} = p_{s+3} = \cdots = p_r = h\]
sein. Ist nun \(p_s < h\), so ist \(Q\) (wenn man die Striche bei den neuen Variabeln unterdrückt) der Form
\[P = p_1 x_1 y_1 + p_2 x_2 y_2 + \cdots + p_s x_s y_s \pmod{h}\]
congruent. Diese aber ist, weil \(p_\varrho\) durch \(p_{\varrho-1}\) und \(h\) durch \(p_s\) theilbar und \(h > p_s\) ist, eine reducirte Form von \(A \pmod{h}\). Die Zahl \(s\) ist folglich der Rang von \(A \pmod{h}\), hat also für jede reducirte Form von \(A \pmod{h}\) denselben Werth. Sie ist dadurch bestimmt, dass \(g_{s+1}\) durch \(h\) theilbar ist, \(g_s\) aber nicht. Der Rang von \(A \pmod{h}\) ist also \(\geq \varrho\), falls \(g_\varrho\) nicht durch \(h\) theilbar ist und \(< \varrho\), falls \(g_\varrho\) durch \(h\) theilbar ist, und umgekehrt, wenn der Rang von \(A \pmod{h} < \varrho\) ist, so sind \(g_\varrho\), \(g_{\varrho+1}\), \(\ldots\) durch \(h\) theilbar, und wenn er \(\geq \varrho\) ist, so sind \(g_\varrho\), \(g_{\varrho-1}\), \(\ldots\) nicht durch \(h\) theilbar.

Sei \(A' \pmod{k}\) unter \(A\) enthalten und
\[G' = g'_1 x'_1 y'_1 + g'_2 x'_2 y'_2 + \cdots + g'_s x'_s y'_s\] \NFolio{F18}{106}eine reducirte Form von \(A'\). Ist dann \(h\) ein Divisor von \(k\), so ist \(G' \pmod{h}\) unter \(G\) enthalten und folglich ist nach Satz II, \Go{de-F18-s15}{§. 15} der Rang von \(G' \pmod{h}\) nicht grösser als der Rang von \(G\). Ist \(h = g_\varrho\), so ist der Rang von \(A \pmod{h} < \varrho\), und mithin ist auch der Rang von \(A' \pmod{h} < \varrho\). Daraus folgt aber, dass \(g'_\varrho\) durch \(h = g_\varrho\) theilbar ist. Ist umgekehrt \(g'_\varrho\) durch \(g_\varrho\) theilbar, so geht \(G\) durch die Substitutionen\FA{q-F18-17-1}
\[\begin{gathered} x_\varrho \equiv x'_\varrho \quad (\varrho = 1, 2, \ldots r) \pmod{k}, \\ y_\sigma \equiv \frac{g'_\varrho}{g_\varrho} y'_\sigma \quad (\sigma = 1, 2, \ldots s), \quad y_\tau \equiv 0 \ldotp y'_\tau \quad (\tau = s+1, \ldots r) \end{gathered}\text{\Sic{f179}} \tag{1.}\]
in \(G'\) über, und folglich ist \(A'\) unter \(A\) enthalten.

Ist speciell \(A = A'\), sind also \(G\) und \(G'\) zwei reducirte Formen von \(A\), so ist \(r = s\), und es ist nicht nur \(g'_\varrho\) durch \(g_\varrho\), sondern auch \(g_\varrho\) durch \(g'_\varrho\) theilbar und mithin ist \(g_\varrho = g'_\varrho\). Es giebt also in jeder Klasse nur eine reducirte Form, oder eine Klasse wird durch die Coefficienten der sie repräsentirenden Reducirten vollständig charakterisirt. Daher soll \(g_\varrho\) die \(\varrho\)\textsuperscript{te} \emph{Invariante von \(A \pmod{k}\)} genannt werden. Ich setze fest, dass, falls \(\varrho > r\) ist, \(g_\varrho = k\) sein soll.

Aus den obigen Erörterungen ergeben sich zunächst die Sätze III und IV, \Go{de-F18-s15}{§. 15}, I und III, \Go{de-F18-s16}{§. 16}. Ferner folgt aus ihnen:

II. \emph{Damit eine Form \(B \pmod{k}\) unter \(A\) enthalten sei, ist nothwendig und hinreichend, dass die \(\varrho\)\textsuperscript{te} Invariante von \(B \pmod{k}\) durch die \(\varrho\)\textsuperscript{te} Invariante von \(A \pmod{k}\) theilbar ist.}

III. \emph{Damit zwei Formen \(\pmod{k}\) äquivalent seien, ist nothwendig und hinreichend, dass die Invarianten der einen \(\pmod{k}\) der Reihe nach den Invarianten der andern gleich sind.}

IV. \emph{Ist \(g_\varrho\) die \(\varrho\)\textsuperscript{te} Invariante von \(A \pmod{k}\) und ist \(h\) ein Divisor von \(g_{s+1}\), der nicht in \(g_s\) aufgeht, so ist \(s\) der Rang von \(A \pmod{h}\).}

Aus dem letzten Satze ergiebt sich die Folgerung:

V. \emph{Ist \(g_\varrho\) die \(\varrho\)\textsuperscript{te} Invariante von \(A \pmod{k}\), durchläuft \(h\) der Reihe nach alle Divisoren von \(k\) vom grössten bis zum kleinsten, ist \(r_h\) der Rang von \(A \pmod{h}\), so ist, falls in der Reihe \(r_h\) \((h = k, \ldots 1)\) die Zahl \(r_g\) nicht kleiner ist, als alle vorangehenden Zahlen, keine der Invarianten \(g_\varrho\) gleich \(g\); falls aber \(r_g\) um \(\mu\) kleiner ist, als die kleinste der vorangehenden Zahlen, so sind genau \(\mu\) der Invarianten \(g_\varrho\) gleich \(g\).}

Nach \Go{de-F18-s14}{§. 14} kann die Form \(A\) in ihre reducirte Form \(G\) durch Substitutionen transformirt werden, deren Determinanten relativ prim zu \(k\) sind, \NFolio{F18}{107}und durch die inversen Substitutionen, deren Determinanten ebenfalls relativ prim zu \(k\) sind, geht \(G\) in \(A\) über. Sind nun \(A\) und \(B\) zwei äquivalente Formen und betrachtet man sie als von gleich vielen Variabeln \(x_\alpha\) und gleich vielen Variabeln \(y_\beta\) abhängig, so kann man \(A\) in \(G\) und \(G\) in \(B\) und folglich auch \(A\) in \(B\) durch Substitutionen transformiren, deren Determinanten relativ prim zu \(k\) sind.

VI. \emph{Sind zwei Formen \(\pmod{k}\) äquivalent, so können sie durch Substitutionen in einander transformirt werden, deren Determinanten relativ prim zu \(k\) sind.}

\Head{\SecMark{F18-s18}{§ 18. Adjungirte Systeme linearer Formen in Bezug auf einen Modul}§. 18. Adjungirte Systeme linearer Formen in Bezug auf einen Modul.}
Sei \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) eine bilineare Form und seien\FA{q-F18-18-1}
\[y_1 \equiv b_{1\beta}, \quad y_2 \equiv b_{2\beta}, \quad \ldots \quad y_n \equiv b_{n\beta} \pmod{k} \qquad (\beta = 1, 2, 3, \ldots) \tag{1.}\]
mehrere Lösungen der \(m\) homogenen linearen Congruenzen\FA{q-F18-18-2}
\[A_\mu = a_{\mu 1} y_1 + a_{\mu 2} y_2 + \cdots + a_{\mu n} y_n \equiv 0 \pmod{k} \qquad (\mu = 1, 2, \ldots m). \tag{2.}\]
Seien \(h_1\), \(h_2\), \(\ldots\) \(h_n\) die Invarianten der Form \(B = \sum b_{\alpha\beta} x_\alpha y_\beta\), also \(h_\nu = k\), falls \(\nu\) grösser als der Rang von \(B\) ist. Dann kann \(B\) durch Substitutionen
\[x'_\nu \equiv \sum\limits_{\alpha} r_{\alpha\nu} x_\alpha, \quad y_\beta \equiv \sum\limits_{\nu} q_{\beta\nu} y'_\nu,\]
deren Determinanten relativ prim zu \(k\) sind, in die der reducirten Form congruente Form
\[H = \sum h_\nu x'_\nu y'_\nu\]
transformirt werden, so dass also
\[\sum\limits_{\beta} b_{\alpha\beta} q_{\beta\nu} \equiv r_{\alpha\nu} h_\nu\]
ist. Weil nun nach der Voraussetzung
\[\sum\limits_{\alpha} a_{\mu\alpha} b_{\alpha\beta} \equiv 0\]
ist, so ist folglich auch
\[0 \equiv \sum\limits_{\alpha,\beta} a_{\mu\alpha} b_{\alpha\beta} q_{\beta\nu} \equiv \sum\limits_{\alpha} a_{\mu\alpha} r_{\alpha\nu} h_\nu,\]
oder wenn man
\[\sum\limits_{\alpha} a_{\mu\alpha} r_{\alpha\nu} \equiv a'_{\mu\nu}\]
setzt,
\[a'_{\mu\nu} h_\nu \equiv 0 \pmod{k}.\]

Weil \(k\) durch \(h_\nu\) theilbar ist, so ist daher
\[a'_{\mu\nu} = \frac{k}{h_\nu} t_{\mu\nu},\] \NFolio{F18}{108}wo die Grössen \(t_{\mu\nu}\) ganze Zahlen sind. Die Form
\[G' = \sum \frac{k}{h_\nu} x_\nu y_\nu\]
geht mithin durch die Substitutionen
\[x_\nu \equiv \sum\limits_{\mu} t_{\mu\nu} x'_\mu, \quad y_\nu \equiv y'_\nu\]
in
\[A' \equiv \sum t_{\mu\nu} \frac{k}{h_\nu} x'_\mu y'_\nu \equiv \sum a'_{\mu\nu} x'_\mu y'_\nu\]
über. Diese aber geht aus der Form \(A = \sum a_{\mu\beta} x_\mu y_\beta\) durch die Substitutionen
\[x_\mu \equiv x'_\mu, \quad y_\beta \equiv \sum\limits_{\nu} r_{\beta\nu} y'_\nu\]
hervor, deren Determinanten relativ prim zu \(k\) sind, ist also äquivalent mit \(A\). Da \(\frac{k}{h_\nu}\) durch \(\frac{k}{h_{\nu+1}}\) theilbar ist, so ist \(G'\), falls man die Glieder mit den Coefficienten \(k\) weglässt, eine reducirte Form, und folglich ist \(\frac{k}{h_{n-\nu+1}}\) die \(\nu\)\textsuperscript{te} Invariante von \(G'\). Seien \(g_1\), \(g_2\), \(\ldots\) \(g_n\) die Invarianten von \(A\), also \(g_\nu = k\), falls \(\nu\) grösser als der Rang von \(A\) ist. Da \(A'\), also auch \(A\), unter \(G'\) enthalten ist, so ist nach Satz II, \Go{de-F18-s17}{§. 17} \(g_\nu\) durch \(\frac{k}{h_{n-\nu+1}}\) oder \(g_\nu h_{n-\nu+1}\) durch \(k\) theilbar.

I. \emph{Sind \(g_1\), \(g_2\), \(\ldots\) \(g_n\) die Invarianten \(\pmod{k}\) des Coefficientensystems}
\[a_{\alpha 1}, \quad a_{\alpha 2}, \quad \ldots \quad a_{\alpha n} \qquad (\alpha = 1, 2, 3, \ldots)\]
\emph{und \(h_1\), \(h_2\), \(\ldots\) \(h_n\) die des Coefficientensystems}
\[b_{1\beta}, \quad b_{2\beta}, \quad \ldots \quad b_{n\beta} \qquad (\beta = 1, 2, 3, \ldots)\]
\emph{und ist}
\[a_{\alpha 1} b_{1\beta} + a_{\alpha 2} b_{2\beta} + \cdots + a_{\alpha n} b_{n\beta} \equiv 0 \pmod{k},\]
\emph{so ist \(g_\nu h_{n-\nu+1}\) durch \(k\) theilbar.}

Die homogenen linearen Congruenzen \Go{de-q-F18-18-2}{(2.)} werden, falls ihnen die Werthe \Go{de-q-F18-18-1}{(1.)} genügen, auch durch alle Werthe befriedigt, welche die linearen Formen\FA{q-F18-18-3}
\[y_1 \equiv \sum b_{1\beta} z_\beta, \quad y_2 \equiv \sum b_{2\beta} z_\beta, \quad \ldots \quad y_n \equiv \sum b_{n\beta} z_\beta \tag{3.}\]
annehmen können. Stellen diese Formen alle \(\pmod{k}\) incongruenten Lösungen der Congruenzen \Go{de-q-F18-18-2}{(2.)} dar, so heisst das System der Lösungen \Go{de-q-F18-18-1}{(1.)} ein \emph{Fundamentalsystem} und die linearen Formen
\[B_\beta = b_{1\beta} x_1 + b_{2\beta} x_2 + \cdots + b_{n\beta} x_n\]
heissen den Formen \(A_\alpha\) \emph{\(\pmod{k}\) adjungirt.} Die Anzahl der incongruenten \NFolio{F18}{109}Lösungen der Congruenzen \Go{de-q-F18-18-2}{(2.)} ist (\Go{de-F16-s11}{§. 11}, VIII) gleich \(\Pi g_\nu\), die Anzahl der incongruenten Reste der Formen \Go{de-q-F18-18-3}{(3.)} gleich \(\Pi \frac{k}{h_\nu}\). Damit also die Lösungen \Go{de-q-F18-18-1}{(1.)} ein Fundamentalsystem bilden, ist (\Go{de-F16-s11}{§. 11}) nothwendig und hinreichend, dass \(\Pi g_\nu = \Pi \frac{k}{h_\nu}\) oder
\[(g_1 h_n)(g_2 h_{n-1}) \ldots (g_n h_1) = k^n\]
ist. Da aber \(g_\nu h_{n-\nu+1}\) durch \(k\) theilbar, also \(\geq k\) ist, so kann diese Gleichung nicht anders bestehen, als wenn für alle Werthe von \(\nu\) \(g_\nu h_{n-\nu+1} = k\) ist.

II. \emph{Sind \(g_1\), \(g_2\), \(\ldots\) \(g_n\) die Invarianten eines Systems linearer Formen von \(n\) Variabeln \(\pmod{k}\), so sind \(\frac{k}{g_1}\), \(\frac{k}{g_2}\), \(\cdots\) \(\frac{k}{g_n}\) die Invarianten der ihnen \(\pmod{k}\) adjungirten Formen.}

Aus den obigen Erörterungen ergiebt sich leicht, dass die kleinste Anzahl von Lösungen, aus denen sich alle andern zusammensetzen lassen, gleich dem Range von \(B\) ist. Ist \(g_s = 1\) und \(g_{s+1} > 1\), also \(\frac{k}{g_s} = k\) und \(\frac{k}{g_{s+1}} < k\), so ist der Rang von \(B\) gleich \(n - s\). Mit Hülfe des Satzes II, \Go{de-F18-s19}{§. 19} ergiebt sich daraus:

III. \emph{Wenn in einem System homogener linearer Congruenzen \(\pmod{k}\) zwischen \(n\) Unbekannten die Determinanten \((s+1)\)\textsuperscript{ten} Grades und der Modul einen Divisor gemeinsam haben, die Determinanten \(s\)\textsuperscript{ten} Grades aber nicht, so besitzen die Congruenzen ein Fundamentalsystem von \(n - s\) Lösungen, aber kein Fundamentalsystem von weniger als \(n - s\) Lösungen.}

\Head{\SecMark{F18-s19}{§ 19. Die Beziehungen zwischen den Invarianten k und den Elementartheilern}§. 19. Die Beziehungen zwischen den Invarianten \(\pmod{k}\) und den Elementartheilern.}
Ist \(d_\lambda\) der grösste gemeinsame Divisor der Determinanten \(\lambda\)\textsuperscript{ten} Grades der Form \(A\) vom Range \(l\) (\Go{de-F16-s1}{§. 1}), und ist \(\frac{d_\lambda}{d_{\lambda-1}} = e_\lambda\) der \(\lambda\)\textsuperscript{te} Elementartheiler von \(A\) (also \(e_\lambda = 0\), falls \(\lambda > l\) ist), so kann \(A\) durch unimodulare Substitutionen in die Normalform
\[F = e_1 x_1 y_1 + e_2 x_2 y_2 + \cdots + e_l x_l y_l\]
transformirt werden. Ist \(e_{r+1}\) durch \(k\) theilbar, \(e_r\) aber nicht, und ist \(g_\varrho\) der grösste gemeinsame Divisor von \(k\) und \(e_\varrho\), so ergiebt sich auf demselben Wege, auf dem in \Go{de-F18-s17}{§. 17} die Aequivalenz der Formen \(G\) und \(P\) bewiesen ist, dass \(F\) der Form
\[G = g_1 x_1 y_1 + g_2 x_2 y_2 + \cdots + g_r x_r y_r \pmod{k}\]
äquivalent ist. Diese aber ist, weil \(g_\varrho\) durch \(g_{\varrho-1}\) und \(k\) durch \(g_r\) theilbar \NFolio{F18}{110}und \(k > g_r\) ist, die Reducirte von \(F\), also auch von \(A\) \(\pmod{k}\), und mithin ist \(r\) der Rang und \(g_\varrho\) die \(\varrho\)\textsuperscript{te} Invariante von \(A\) \(\pmod{k}\). Daraus folgt:

I. \emph{Ist der \((r+1)\)\textsuperscript{te} Elementartheiler einer Form durch \(k\) theilbar, der \(r\)\textsuperscript{te} aber nicht, so ist \(r\) der Rang der Form \(\pmod{k}\).}

II. \emph{Die \(\varrho\)\textsuperscript{te} Invariante einer Form \(\pmod{k}\) ist der grösste gemeinsame Divisor von \(k\) und dem \(\varrho\)\textsuperscript{ten} Elementartheiler der Form.}

Ist \(A' = A + kU\) eine der Form \(A\) congruente Form und ist \(e'_\varrho\) der \(\varrho\)\textsuperscript{te} Elementartheiler von \(A'\), so ist folglich \(g_\varrho\) auch der grösste gemeinsame Divisor von \(k\) und \(e'_\varrho\), und daher geht \(g_\varrho\) in die \(\varrho\)\textsuperscript{ten} Elementartheiler aller mit \(A\) congruenten Formen auf. Da \(\frac{e_\lambda}{g_\lambda}\) und \(\frac{k}{g_\lambda}\) relative Primzahlen sind, so kann man eine Zahl \(v_\lambda\) so bestimmen, dass \(\frac{e_\lambda + k v_\lambda}{g_\lambda}\) relativ prim zu \(e_l\) ist. Geht durch die unimodularen Substitutionen, welche \(F\) in \(A\) transformiren, die Form
\[V = v_1 x_1 y_1 + v_2 x_2 y_2 + \cdots + v_l x_l y_l\]
in \(U\) über, so ist die Form \(A + kU = A'\) der Form \(F + kV\) äquivalent, und daher bilden die \(l\) Zahlen \(e_\lambda + k v_\lambda\) ein System zusammengesetzter Elementartheiler von \(A'\) (\Go{de-F16-s6}{§. 6}). Zufolge der Regel, wie man aus einem solchen System die normalen Elementartheiler berechnet, ergiebt sich daraus, dass der \(\lambda\)\textsuperscript{te} Elementartheiler \(e'_\lambda\) von \(A'\) das Product aus \(g_\lambda\) in eine Zahl ist, die relativ prim zu \(e_l\), also auch zu \(e_\lambda\) ist. Daher ist \(g_\lambda\) der grösste gemeinsame Divisor von \(e_\lambda\) und \(e'_\lambda\).

III. \emph{Die \(\varrho\)\textsuperscript{te} Invariante einer Form \(A\) \(\pmod{k}\) ist der grösste gemeinsame Divisor der \(\varrho\)\textsuperscript{ten} Elementartheiler aller mit \(A\) \(\pmod{k}\) congruenten Formen.}

Desshalb habe ich die Zahl \(g_\varrho\) auch den \emph{\(\varrho\)\textsuperscript{ten} Elementartheiler \(\pmod{k}\)} von \(A\) genannt. In \Go{de-F16-s11}{§. 11} bin ich von der folgenden Definition ausgegangen:

IV. \emph{Der grösste gemeinsame Divisor \(\pmod{k}\) der Determinanten \(\lambda\)\textsuperscript{ten} Grades einer Form \(A\) ist der grösste gemeinsame Divisor der Determinanten \(\lambda\)\textsuperscript{ten} Grades aller mit \(A\) \(\pmod{k}\) congruenten Formen.}

Daraus habe ich den Satz abgeleitet:

V. \emph{Der grösste gemeinsame Divisor \(h_\lambda\) der Determinanten \(\lambda\)\textsuperscript{ten} Grades von \(A\) \(\pmod{k}\) ist der grösste gemeinsame Divisor der Zahlen}\FA{q-F18-19-1}
\[d_\lambda, \quad d_{\lambda-1} k, \quad d_{\lambda-2} k^2, \quad \ldots \quad k^\lambda. \tag{1.}\]

Mithin ist \(h_\lambda\) auch der grösste gemeinsame Divisor der Zahlen\FA{q-F18-19-2}
\[k d_{\lambda-1}, \quad k d_{\lambda-2} k, \quad k d_{\lambda-3} k^2, \quad \ldots \quad k d_1 k^{\lambda-2}, \quad k k^{\lambda-1}, \tag{2.}\]
\[\FA{q-F18-19-3}\mathopen{}e_\lambda d_{\lambda-1}, \quad e_\lambda d_{\lambda-2} k, \quad e_\lambda d_{\lambda-3} k^2, \quad \ldots \quad e_\lambda d_1 k^{\lambda-2}, \quad e_\lambda k^{\lambda-1}. \tag{3.}\] \NFolio{F18}{111}Denn die Zahlen \Go{de-q-F18-19-2}{(2.)} und die erste der Zahlen \Go{de-q-F18-19-3}{(3.)} sind zusammen die Zahlen \Go{de-q-F18-19-1}{(1.)}, und jede der übrigen Zahlen \Go{de-q-F18-19-3}{(3.)}, \(e_\lambda d_{\lambda-\varrho}k^{\varrho-1}\) ist ein Vielfaches einer der Zahlen \Go{de-q-F18-19-2}{(2.)}, \(d_{\lambda-\varrho+1}k^{\varrho-1}=e_{\lambda-\varrho+1}d_{\lambda-\varrho}k^{\varrho-1}\), weil \(e_\lambda\) durch \(e_{\lambda-\varrho+1}\) theilbar ist. Der grösste gemeinsame Divisor von den Zahlen \Go{de-q-F18-19-2}{(2.)} ist \(kh_{\lambda-1}\), der von den Zahlen \Go{de-q-F18-19-3}{(3.)} \(e_\lambda h_{\lambda-1}\), der von \(k\) und \(e_\lambda\) ist \(g_\lambda\), also ist der von den Zahlen \Go{de-q-F18-19-2}{(2.)} und \Go{de-q-F18-19-3}{(3.)} \(h_\lambda=g_\lambda h_{\lambda-1}\). Daraus folgt:

VI. \emph{Ist \(\pmod{k}\) \(g_\lambda\) der \(\lambda\)\textsuperscript{te} Elementartheiler und \(h_\lambda\) der grösste gemeinsame Divisor der Determinanten \(\lambda\)\textsuperscript{ten} Grades einer Form, so ist}
\[g_\lambda=\frac{h_\lambda}{h_{\lambda-1}},\quad h_\lambda=g_1g_2\ldots g_\lambda.\]

\Head{\SecMark{F18-s20}{§ 20. Transformation durch unimodulare Substitutionen}§. 20. Transformation durch unimodulare Substitutionen.}
I. \emph{Wenn die \(n\) Zahlen \(a_1\), \(a_2\), \(\ldots\) \(a_n\) und der Modul \(k\) keinen Divisor gemeinsam haben, und wenn \(n>1\) ist, so kann man \(n\) ihnen \(\pmod{k}\) congruente Zahlen finden, die unter sich keinen Divisor gemeinsam haben.}

In \Go{de-F16-s4}{§. 4} habe ich bewiesen, dass man, wenn die \(2n\) Zahlen \(a_\alpha\), \(b_\alpha\) keinen Divisor gemeinsam haben und die Determinanten \(a_\alpha b_\beta-a_\beta b_\alpha\) nicht sämmtlich verschwinden, eine Zahl \(x\) so bestimmen kann, dass die \(n\) Zahlen \(a_\alpha+b_\alpha x\) keinen Theiler gemeinsam haben. Sind also die \(n\) Zahlen \(a_\alpha\) nicht alle einander gleich, so kann man \(x\) so wählen, dass die \(n\) Zahlen \(a_\alpha+kx\) keinen Divisor gemeinsam haben. Sind sie aber alle gleich, so ersetze man sie zunächst durch \(n\) ihnen \(\pmod{k}\) congruente Zahlen, die nicht alle gleich sind.

Beiläufig bemerke ich, dass sich der eben benutzte Satz folgendermassen verallgemeinern lässt:

II. \emph{Wenn in einem System nicht homogener linearer Functionen die Determinanten zweiten Grades nicht sämmtlich verschwinden, so kann man den Variabeln solche Werthe ertheilen, dass die Werthe der Functionen keinen grösseren Divisor gemeinsam haben, als ihre Coefficienten.}

Die in \Go{de-F18-s14}{§. 14} ausgeführte Umformung beruht darauf, dass man \(m\) Zahlen \(p_\alpha\), die mit \(k\) keinen Divisor gemeinsam haben, und \(n\) Zahlen \(q_\beta\), die mit \(k\) keinen Divisor gemeinsam haben, so bestimmen kann, dass \(\sum a_{\alpha\beta}p_\alpha q_\beta\equiv f\) \(\pmod{k}\) wird, wo \(f\) der grösste gemeinsame Divisor von \(k\) und den Coefficienten \(a_{\alpha\beta}\) ist. Dabei kann man, falls \(m=1\) ist, \(p_1=1\) setzen. Ist nun \(m\geq 1\) und \(n>1\), so kann man nach Satz I die \(m\) Zahlen \(p_\alpha\) für sich ohne gemeinsamen Theiler voraussetzen und ebenso die \(n\) Zahlen \(q_\beta\). Ist \NFolio{F18}{112}aber \(m=n=1\), so kann man \(p_1=1\) und \(q_1\) relativ prim zu \(k\) wählen. Die Zahl \(q_1\) wird aus der Congruenz \(\frac{a_{11}}{f}y\equiv 1\pmod{\frac{k}{f}}\) gefunden, ist also nur \(\pmod{\frac{k}{f}}\) bestimmt.

Wenn aber die in \Go{de-F18-s14}{§. 14} benutzten \(m\) Zahlen \(p_{1\alpha}\) keinen Divisor gemeinsam haben, so kann man die dort construirte Determinante \(m\)\textsuperscript{ten} Grades \(|p_{\gamma\alpha}|\) nicht nur \(\equiv 1\), sondern nach Satz I, \Go{de-F16-s2}{§. 2} sogar \(=\pm 1\) wählen und folglich die ganze Umformung in \Go{de-F18-s14}{§. 14} mittelst unimodularer Substitutionen ausführen, ausgenommen, wenn man einmal auf eine Form \(A_\varrho\) von \(1+1\) Variabeln kommt. Dies kann aber, da \(A_\varrho\) als von \((m-\varrho)+(n-\varrho)\) Variabeln abhängig zu betrachten ist, nur bei dem letzten Schritte eintreten und auch dann nur, wenn \(m=n=r\) ist, also der \(n\)\textsuperscript{te} Elementartheiler von \(A\) nicht durch \(k\) theilbar ist. Dann kann man nur die eine der beiden Substitutionen unimodular machen. Wendet man auch in diesem Falle nur unimodulare Substitutionen an, so geht \(A\) in eine der Form
\[H=g_1x_1y_1+\cdots+g_{n-1}x_{n-1}y_{n-1}+g_ngx_ny_n\pmod{k}\]
congruente Form \(H+kV\) über, wo \(g_\nu\) die \(\nu\)\textsuperscript{te} Invariante von \(A\) \(\pmod{k}\) ist. Die Zahl \(g\) ist nicht \(\pmod{k}\), sondern nur \(\pmod{\frac{k}{g_n}}\) bestimmt. Ist die Determinante (\(n\)\textsuperscript{ten} Grades) von \(A\) gleich \(a\), so ist auch die von \(H+kV\) gleich \(a\), weil diese Form durch unimodulare Substitutionen aus \(A\) hervorgeht. Entwickelt man die Determinante von \(H+kV\) nach aufsteigenden Potenzen von \(k\), so ist das Anfangsglied \(g_1g_2\ldots g_ng\), und alle folgenden Glieder sind, weil \(k\) durch \(g_n\) und \(g_\nu\) durch \(g_{\nu-1}\) theilbar ist, durch \(g_1g_2\ldots g_{n-1}k\) theilbar. Mithin ist \(a\equiv g_1g_2\ldots g_ng\) \(\pmod{g_1g_2\ldots g_{n-1}k}\) oder
\[g\equiv\frac{a}{g_1\ldots g_{n-1}g_n}\pmod{\frac{k}{g_n}}.\]
Es ergeben sich also die Sätze:

III. \emph{Sind zwei bilineare Formen \(\pmod{k}\) äquivalent, so kann die eine durch unimodulare Substitutionen in eine der andern congruente transformirt werden, ausser wenn in ihnen die Anzahl der Variabeln jeder Reihe dem Range gleich ist.}

IV. \emph{Ist in zwei \(\pmod{k}\) äquivalenten bilinearen Formen die Anzahl der Variabeln jeder Reihe gleich dem Range \(n\), und ist \(h\) der grösste gemeinsame Divisor ihrer Determinanten \((n-1)\)\textsuperscript{ten} Grades \(\pmod{k}\), so ist, damit die eine durch unimodulare Substitutionen in eine der andern congruente transformirt} \NFolio{F18}{113}\emph{werden könne, nothwendig und hinreichend, dass ihre Determinanten \(n\)\textsuperscript{ten} Grades \(\pmod{hk}\) congruent sind.}

Ferner ergiebt sich, dass, wenn \(A\) und \(B\) \(\pmod{k}\) äquivalent sind, stets \(A\) in eine der Form \(B\) congruente Form durch zwei Substitutionen transformirt werden kann, deren eine unimodular ist. Dieser Satz lässt sich (vgl. \Go{de-F18-s17}{§. 17} \Go{de-q-F18-17-1}{(1.)}) so verallgemeinern:

V. \emph{Ist \(B\) \(\pmod{k}\) unter \(A\) enthalten, so kann \(A\) in eine der Form \(B\) congruente Form durch zwei Substitutionen transformirt werden, deren eine unimodular ist.}

Der Satz IV hat auch in der Theorie der absoluten Aequivalenz ein Analogon. Während man nämlich zwei äquivalente Formen im Allgemeinen durch zwei Substitutionen in einander transformiren kann, deren Determinanten beliebig gleich \(+1\) oder \(-1\) sind, muss in dem Falle, wo in beiden Formen die Anzahl der Variabeln jeder Reihe dem Range gleich ist, das Product der beiden Substitutionsdeterminanten gleich dem Quotienten aus den Determinanten beider Formen sein.

Ist \(A=\sum a_{\alpha\beta}x_\alpha y_\beta\) eine Form von \(n+n\) Variabeln, deren Determinante \(|a_{\alpha\beta}|\equiv 1\) \(\pmod{k}\) ist, so sind ihre Invarianten \(\pmod{k}\) \(g_\nu\) sämmtlich \(1\), und ebenso ist die Zahl \(g=1\). Daher lässt sich \(A\) durch unimodulare Substitutionen in \(H+kV\) transformiren, wo \(H=x_1y_1+\cdots+x_ny_n\) ist. Wenn durch die inversen Substitutionen, die ebenfalls unimodular sind, \(-V\) in \(U\) übergeht, so wird durch dieselbe\Sic{f180} \(H\) in \(A+kU\) transformirt, und folglich ist die Determinante \(|a_{\alpha\beta}+ku_{\alpha\beta}|=1\), weil sie aus drei unimodularen Determinanten zusammengesetzt ist.

VI. \emph{Ist eine Determinante congruent \(1\) \(\pmod{k}\), so kann man eine unimodulare Determinante construiren, deren Elemente denen der gegebenen Determinante der Reihe nach \(\pmod{k}\) congruent sind.}

\Head{\SecMark{F18-s21}{§ 21. Enthaltensein einer Form unter einer andern}§. 21. Enthaltensein einer Form unter einer andern.}
Wenn die Form \(A=\sum a_{\alpha\beta}x_\alpha y_\beta\) durch die Substitutionen
\[x_\alpha=\sum\limits_{\gamma}p_{\gamma\alpha}x'_\gamma,\quad y_\beta=\sum\limits_{\delta}q_{\beta\delta}y'_\delta\]
in \(A'=\sum a'_{\gamma\delta}x'_\gamma y'_\delta\) übergeht, so heisst \(A'\) (absolut) unter \(A\) enthalten. Zwei Formen, die sich gegenseitig enthalten, heissen äquivalent. In einer Klasse äquivalenter Formen enthalten diejenigen, welche die wenigsten Variabeln enthalten, von jeder Reihe gleich viele. Ist die Anzahl derselben gleich \NFolio{F18}{114}\(l+l\), so heisst \(l\) der Rang der Klasse und auch der Rang jeder Form der Klasse. Der Rang \(l\) einer Form \(A\) ist dadurch bestimmt, dass ihre Determinanten \((l+1)\)\textsuperscript{ten} Grades sämmtlich verschwinden, die \(l\)\textsuperscript{ten} Grades aber nicht sämmtlich. Ist \(A'\) unter \(A\) enthalten, so ist (\Go{de-F16-s1}{§. 1}) der Rang \(l'\) von \(A'\) nicht grösser als der Rang \(l\) von \(A\), und da dann \(A'\) auch in Bezug auf jeden Modul \(k\) unter \(A\) enthalten ist, nach Satz II, \Go{de-F18-s15}{§. 15}, auch der Rang von \(A'\) \(\pmod{k}\) nicht grösser als der von \(A\). Sind \(e_\lambda\) und \(e'_\lambda\) die \(\lambda\)\textsuperscript{ten} Elementartheiler, also
\[F = \sum e_\lambda x_\lambda y_\lambda \quad \text{und} \quad F' = \sum e'_\lambda x'_\lambda y'_\lambda\]
die Normalformen von \(A\) und \(A'\), so ist nach Satz I, \Go{de-F18-s19}{§. 19} der Rang von \(A\) \(\pmod{e_\lambda}\) kleiner als \(\lambda\), mithin auch der von \(A'\), und folglich ist nach demselben Satze \(e'_\lambda\) durch \(e_\lambda\) theilbar. Ist umgekehrt \(l' \leq l\) und \(e'_\lambda\) durch \(e_\lambda\) theilbar, so geht \(F\) durch die Substitutionen\FA{q-F18-21-1}
\[\begin{gathered} x_\lambda = x'_\lambda \quad (\lambda = 1, 2, \ldots l), \\ y_\mu = \frac{e'_\mu}{e_\mu} y'_\mu \quad (\mu = 1, 2, \ldots l'), \qquad y_\nu = 0 \ldotp y'_\nu \quad (\nu = l'+1, \ldots l) \end{gathered} \tag{1.}\]
in \(F'\) über. Daraus ergiebt sich der Satz (Einen speciellen Fall desselben giebt Herr \emph{Stephen Smith}, Phil. Trans. vol. 151, p. 320; Proc. of the Lond. math. soc., 1873 vol. IV, p. 244.):

I. \emph{Damit eine bilineare Form \(B\) unter einer andern \(A\) enthalten sei, ist nothwendig und hinreichend, dass der Rang von \(B\) nicht grösser ist als der Rang von \(A\), und dass der \(\lambda\)\textsuperscript{te} Elementartheiler von \(B\) durch den \(\lambda\)\textsuperscript{ten} Elementartheiler von \(A\) theilbar ist.}

Da man \(A\) in \(F\) und \(F'\) in \(A'\) durch unimodulare Substitutionen transformiren kann (\Go{de-F16-s5}{§. 5}), so ergiebt sich aus den Gleichungen \Go{de-q-F18-21-1}{(1.)} der Satz:

II. \emph{Ist \(B\) unter \(A\) enthalten, so kann \(A\) durch zwei Substitutionen in \(B\) transformirt werden, deren eine unimodular ist.}

Aus den Sätzen II, \Go{de-F18-s17}{§. 17} und II, \Go{de-F18-s19}{§. 19} folgt ferner:

III. \emph{Ist der Rang \(l\) der Form \(B\) nicht grösser als der von \(A\), ist der \(l\)\textsuperscript{te} Elementartheiler \(k\) von \(B\) durch den \(l\)\textsuperscript{ten} Elementartheiler von \(A\) theilbar, und ist \(B\) \(\pmod{k}\) unter \(A\) enthalten, so ist \(B\) auch absolut unter \(A\) enthalten.}

Sind \(A\) und \(B\) zwei bilineare Formen, so habe ich die Form
\[P = \sum \frac{\partial A}{\partial y_\varkappa} \frac{\partial B}{\partial x_\varkappa}\]
aus \(A\) und \(B\) zusammengesetzt genannt (dieses Journal Bd. 84 S. 2). Dieselbe wird aus \(A\) \([B]\) erhalten, indem man die Variabeln \(x_\alpha\) \([y_\beta]\) ungeändert \NFolio{F18}{115}lässt und die Variabeln \(y_\beta\) \([x_\alpha]\) durch \(\frac{\partial B}{\partial x_\beta}\) \(\left[\frac{\partial A}{\partial y_\alpha}\right]\) ersetzt, ist also sowohl unter \(A\) als auch unter \(B\) enthalten. Sind daher \(e_\lambda\), \(e'_\lambda\), \(e''_\lambda\) die \(\lambda\)\textsuperscript{ten} Elementartheiler von \(P\), \(A\), \(B\), so ist \(e_\lambda\) sowohl durch \(e'_\lambda\), als auch durch \(e''_\lambda\) theilbar. Ferner ist jede Determinante \(\lambda\)\textsuperscript{ten} Grades von \(P\) eine Summe von Producten je einer Determinante \(\lambda\)\textsuperscript{ten} Grades von \(A\) und einer von \(B\). Sind daher \(d_\lambda\), \(d'_\lambda\), \(d''_\lambda\) die grössten gemeinsamen Divisoren der Determinanten \(\lambda\)\textsuperscript{ten} Grades von \(P\), \(A\), \(B\), so ist \(d_\lambda\) durch \(d'_\lambda d''_\lambda\) theilbar. Daraus folgt:

IV. \emph{Der grösste gemeinsame Divisor der Determinanten \(\lambda\)\textsuperscript{ten} Grades einer Form, die aus mehreren zusammengesetzt ist, ist durch das Product aus den grössten gemeinsamen Divisoren der Determinanten \(\lambda\)\textsuperscript{ten} Grades dieser Formen theilbar; und der \(\lambda\)\textsuperscript{te} Elementartheiler jener Form ist durch das kleinste gemeinschaftliche Vielfache der \(\lambda\)\textsuperscript{ten} Elementartheiler dieser Formen theilbar.}

Ist \(f\) eine bestimmte Unterdeterminante \(\lambda\)\textsuperscript{ten} Grades von \(A\), so wird die Form \(B\) von \(\lambda+\lambda\) Variabeln, deren Determinante \(f\) ist, aus \(A\) erhalten, indem man \(\lambda\) Variabeln jeder Reihe ungeändert lässt, die übrigen gleich \(0\) setzt, und mithin ist \(B\) unter \(A\) enthalten. Ist also \(g\) der grösste gemeinsame Divisor der Determinanten \((\lambda-1)\)\textsuperscript{ten} Grades von \(B\), so ist nach Satz I der \(\lambda\)\textsuperscript{te} Elementartheiler \(\frac{f}{g}\) von \(B\) durch den \(\lambda\)\textsuperscript{ten} Elementartheiler \(e_\lambda\) von \(A\) theilbar. Sind die Unterdeterminanten \(\lambda\)\textsuperscript{ten} Grades von \(A\) in irgend einer Reihenfolge (dem absoluten Werthe nach) gleich \(f_1\), \(f_2\), \(f_3\), \(\ldots\), ist \(g_\alpha\) der grösste gemeinsame Divisor der Unterdeterminanten \((\lambda-1)\)\textsuperscript{ten} Grades von \(f_\alpha\) und \(\frac{f_\alpha}{g_\alpha} = h_\alpha\), so sind demnach die Zahlen \(h_1\), \(h_2\), \(h_3\), \(\ldots\), alle, und mithin auch ihr grösster gemeinsamer Divisor \(h\), durch \(e_\lambda\) theilbar.

Sind \(d_\lambda\) und \(d_{\lambda-1}\) die grössten gemeinsamen Divisoren der Determinanten \(\lambda\)\textsuperscript{ten} und \((\lambda-1)\)\textsuperscript{ten} Grades von \(A\), so ist \(g_\alpha\) durch \(d_{\lambda-1}\) und folglich \(\frac{f_\alpha}{d_{\lambda-1}}\) durch \(\frac{f_\alpha}{g_\alpha} = h_\alpha\), also auch durch \(h\) theilbar. Mithin geht \(h\) auch in dem grössten gemeinsamen Divisor aller Zahlen \(\frac{f_\alpha}{d_{\lambda-1}}\), in \(\frac{d_\lambda}{d_{\lambda-1}} = e_\lambda\) auf. Da demnach \(e_\lambda\) durch \(h\) und \(h\) durch \(e_\lambda\) theilbar ist, so ist \(h = e_\lambda\). (\emph{Stephen Smith}, Phil. Trans. vol. 151, p. 318; Proc. of the Lond. math. soc. 1873, vol. IV, p. 237.)

V. \emph{Dividirt man jede Determinante \(\lambda\)\textsuperscript{ten} Grades einer Form durch den grössten gemeinsamen Divisor ihrer ersten Unterdeterminanten, so ist der grösste gemeinsame Divisor aller dieser Quotienten gleich dem \(\lambda\)\textsuperscript{ten} Elementartheiler der Form.}

\NFolio{F18}{116}Ist eine Primzahl \(p\) in \(d_\lambda\), \(d_{\lambda-1}\), \(f_\alpha\), \(g_\alpha\) in den Graden \(\delta\), \(\delta'\), \(\delta+\varkappa\), \(\delta'+\varkappa'\) enthalten, so ist sie in \(e_\lambda\) und \(h_\alpha\) in den Graden \(\delta-\delta'\) und \(\delta-\delta'+\varkappa-\varkappa'\) enthalten. Da \(h_\alpha\) durch \(e_\lambda\) theilbar ist, so ist folglich \(\varkappa \geq \varkappa'\). Da \(\varkappa\) und \(\varkappa'\) nicht negativ sind, so muss daher, falls \(\varkappa = 0\) ist, auch \(\varkappa' = 0\) sein. Durch wiederholte Anwendung dieses Satzes ergiebt sich (\emph{Stephen Smith} l. c.)

II.\Sic{f181} \emph{Ist \(f\) eine Unterdeterminante \(\lambda\)\textsuperscript{ten} Grades einer Form \(A\), welche die Primzahl \(p\) in keiner höheren Potenz enthält, als sämmtliche Unterdeterminanten \(\lambda\)\textsuperscript{ten} Grades von \(A\), so giebt es auch unter den Unterdeterminanten \(\mu\)\textsuperscript{ten} Grades von \(f\) solche, die \(p\) in keiner höheren Potenz enthalten, als sämmtliche Unterdeterminanten \(\mu\)\textsuperscript{ten} Grades von \(A\).}

Die hier entwickelten Sätze lassen sich mit geringen Abänderungen (die namentlich den Ausdruck \((A, k)\) betreffen), auf den Fall übertragen, wo die Coefficienten \(a_{\alpha\beta}\) von \(A\) anstatt ganze Zahlen ganze Functionen eines Parameters \(s\) sind. Alsdann ergeben sich aus dem letzten Satze leicht die Resultate, welche Herr \emph{Stickelberger} in seiner Abhandlung \emph{Ueber Schaaren von bilinearen und quadratischen Formen}, dieses Journal Bd. 86, S. 20 gefunden hat.

Zürich, Januar 1879.

\selectlanguage{german}\frenchspacing
\UnitStart{F19}{1}{1880b. Addition, Multiplication elliptischer Functionen}{1}
\Source{With Ludwig Stickelberger. \emph{Journal für die reine und angewandte Mathematik} 88 (1880), pp.~146–184}
\NFolio{F19}{146}\ChapTitle{Ueber die Addition und Multiplication der elliptischen Functionen.}
\Center{(Von den Herren \emph{Frobenius} und \emph{Stickelberger} in Zürich.)}
\ShortRule
Die Entwickelung der Quadratwurzel aus einer ganzen Function vierten Grades in einen Kettenbruch ist von \emph{Jacobi} (dieses Journal Bd. 7, S. 41) mit Hülfe der Multiplication der elliptischen Functionen ausgeführt worden, nachdem schon vorher \emph{Abel} (dieses Journal Bd. 1, S. 185) auf den Zusammenhang dieser Kettenbruchentwickelung mit den elliptischen Integralen aufmerksam gemacht hatte. Die von \emph{Jacobi} ohne Beweis mitgetheilten Formeln sind von Herrn \emph{Borchardt} aus dem \emph{Abel}schen Theorem abgeleitet und auf die Kettenbruchentwickelung der Quadratwurzel aus einer beliebigen ganzen Function ausgedehnt worden (dieses Journal Bd. 48, S. 69). Nun sind aber andererseits von \emph{Jacobi} allgemeine Formeln für die Umwandlung einer Potenzreihe in einen Kettenbruch aufgestellt worden (dieses Journal Bd. 15, S. 119--124; Bd. 30, S. 148--156; vgl. auch \emph{Joachimsthal}, dieses Journal Bd. 48, S. 397). Um daher die Formeln für die Multiplication der elliptischen Functionen zu erhalten, haben wir einfach diese algebraischen und jene transcendenten Ausdrücke für die Elemente der Kettenbruchentwickelung der Quadratwurzel aus einer Function vierten Grades zusammengestellt. Auf diese Weise finden wir die Multiplicationsformeln sowohl in der Gestalt, wie sie Herr \emph{Brioschi} (Compt. Rend. t. 59, p. 770) angegeben hat, als auch in der wesentlich davon verschiedenen Form, in der sie Herr \emph{Kiepert} (dieses Journal Bd. 76, S. 21) entwickelt hat.

Die genaue Untersuchung des Falles, wo der Kettenbruch periodisch ist, hat uns auf eine merkwürdige Beziehung seiner Näherungsbrüche zur umgekehrten Transformation der elliptischen Functionen geführt. Bekanntlich lässt sich die Function\Fn{Ueber die im Folgenden benutzten Bezeichnungen des Herrn \emph{Weierstrass} vgl. \emph{Kiepert}, dieses Journal Bd. 76, S. 22.} \(\wp(u) = \wp(u; \omega, \omega')\) durch die Function \(\bar{\wp}(u) = \wp(u; \omega, n\omega')\) \NFolio{F19}{147}rational ausdrücken, und es ist umgekehrt \(\bar{\wp}(u)\) eine durch Wurzelgrössen ausdrückbare algebraische Function von \(\wp(u)\). Die von Herrn \emph{Kiepert} (dieses Journal Bd. 76, S. 40) gegebene Darstellung dieser Function leidet an dem Uebelstande, welchen \emph{Gauss} (Werke II, S. 249) an der \emph{Lagrange}schen Darstellung seiner Methode für die Auflösung der Kreistheilungsgleichungen gerügt hat. Herr \emph{Kiepert} findet den Ausdruck von \(\bar{\wp}(u)\) durch \(\wp(u)\) durch Differentiation einer Gleichung von der Gestalt
\[n\frac{\sigma'}{\sigma}(u; \omega, n\omega') = \frac{\sigma'}{\sigma}(u; \omega, \omega')+cu+R_1+R_2+\cdots+R_{n-1},\]
wo \(c\) eine Constante und \(R_\nu^n\) eine ganze Function von \(\wp(u)\) und \(\wp'(u)\) ist, für welche er einen sehr eleganten Ausdruck in Determinantenform ableitet. Nun lassen sich aber jene \(n\)\textsuperscript{ten} Wurzeln alle rational durch eine unter ihnen, etwa \(R_{n-1} = R\) ausdrücken, wie schon \emph{Jacobi} (dieses Journal Bd. 4, S. 191) angedeutet und Herr \emph{Sylow} (Forhandlingar i Vid. Selsk. i Christiania, 1864, S. 80) näher ausgeführt hat. Setzt man
\[R_\nu R^\nu = V_\nu = T_\nu-\frac{1}{2}\wp'(u)U_\nu, \quad R_{n-1}^n = V_{n-1},\]
so sind \(T_\nu\) und \(U_\nu\) ganze Functionen von \(\wp(u)\), und zwar ist \(\frac{T_\nu}{U_\nu}\) der \(\nu\)\textsuperscript{te} Näherungsbruch des Kettenbruches, in welchen sich die Reihe umwandeln lässt, die man durch Entwickelung von \(\frac{1}{2}\wp'(u)\) nach Potenzen von \(\wp(u)-\wp\left(\frac{2\omega}{n}\right)\) erhält.

Für den Zweck, welchem der hier betrachtete Kettenbruch dient, ist es gleichgültig, ob er convergent ist oder nicht; derselbe hat nur die Bedeutung einer symbolischen Zusammenfassung seiner sämmtlichen Näherungswerthe (vgl. \emph{Abel}, l. c. S. 198). Der \(n\)\textsuperscript{te} Näherungsbruch des Kettenbruches, den \emph{Abel} und \emph{Jacobi} für die Quadratwurzel aus einer ganzen Function vierten Grades von \(x\) entwickelt haben, kann a priori dadurch definirt werden, dass seine Entwickelung nach absteigenden Potenzen von \(x\) in den ersten \(2n+1\) Gliedern mit der entsprechenden Entwickelung der Wurzel übereinkommt. Man erhält also aus demselben keinen Näherungsbruch, dessen Entwickelung auf genau \(2n\) Glieder mit der Entwickelung der Wurzel übereinstimmt. Indem wir den Kettenbruch so umwandelten, dass er beide Arten von Näherungsbrüchen liefert, erreichten wir zugleich eine bedeutende formale Vereinfachung. Um von einem vollständigen Quotienten \(q\) zum folgenden \(q'\) zu gelangen, setzt \emph{Abel} \(q = v+\frac{1}{q'}\), wo \(q'\) für \(x = \infty\) \NFolio{F19}{148}unendlich gross wird, \(v\) also das Aggregat derjenigen Glieder in der Entwickelung von \(q\) nach absteigenden Potenzen von \(x\) ist, welche positive Potenzen von \(x\) enthalten, das constante Glied inbegriffen. Wir aber wählen für \(v\) nur das Glied der Entwickelung von \(q\), welches die höchste nicht negative Potenz von \(x\) enthält (also Null, wenn \(q\) für \(x = \infty\) verschwindet). Im Allgemeinen ist \(v\) bei \emph{Abel} von der Form \(ax+b\), bei uns abwechselnd von der Form \(ax\) oder \(b\).

Nach einer ähnlichen Methode wie die Multiplicationsformeln lassen sich auch die Additionsformeln für die elliptischen Functionen ableiten, indem man statt des Kettenbruches für \(y = \frac{1}{2}\wp'(u)\), d. h. statt der rationalen Functionen, deren Entwickelungen sich so enge als möglich an die Entwickelung von \(y\) anschliessen, solche rationale Functionen betrachtet, welche für möglichst viele verschiedene gegebene Werthe mit \(y\) übereinstimmen.

\Head{\SecMark{F19-s1}{§ 1. Umwandlung einer Potenzreihe in einen Kettenbruch}§. 1.}
\Head{Umwandlung einer Potenzreihe in einen Kettenbruch.}
Ist \(y = a_0+a_1x+a_2x^2+\cdots\) eine nach steigenden Potenzen von \(x\) geordnete Reihe, so kann man im Allgemeinen eine rationale Function \(\frac{T}{U}\) bestimmen, deren Zähler vom \(m\)\textsuperscript{ten} und deren Nenner vom \((n-1)\)\textsuperscript{ten} Grade ist, und deren Entwickelung nach steigenden Potenzen von \(x\) bis zur \((m+n-1)\)\textsuperscript{ten} Potenz mit \(y\) übereinstimmt, so dass also die Reihenentwickelung von \(\frac{T}{U}-y = \frac{V}{U}\) mit \(x^{m+n}\) beginnt; und es ist leicht zu sehen, dass es nie mehr als einen diesen Bedingungen genügenden Bruch geben kann. Ist\FA{q-F19-1-1}
\[T = t_0+t_1x+\cdots+t_mx^m, \quad U = u_0+u_1x+\cdots+u_{n-1}x^{n-1}, \tag{1.}\]
so ergeben sich aus der Voraussetzung
\[\begin{gathered} t_0+t_1x+\cdots+t_mx^m \\ = (a_0+a_1x+\cdots+a_{m+n-1}x^{m+n-1}+a'_{m+n}x^{m+n}+\cdots)(u_0+u_1x+\cdots+u_{n-1}x^{n-1}) \end{gathered}\]
die Gleichungen\FA{q-F19-1-2}
\[t_\mu = a_0u_\mu+a_1u_{\mu-1}+\cdots+a_\mu u_0 \qquad (\mu = 0, 1, \ldots m), \tag{2.}\]
\[\FA{q-F19-1-3}\mathopen{}0 = a_0u_\nu+a_1u_{\nu-1}+\cdots+a_\nu u_0 \qquad (\nu = m+1, \ldots m+n-1), \tag{3.}\]
in denen \(u_\lambda = 0\) zu setzen ist, falls \(\lambda > n-1\) ist. Diesen \(m+n\) homogenen linearen Gleichungen zwischen den \(m+n+1\) zu bestimmenden Coefficienten kann man stets durch Werthe der Unbekannten genügen, die nicht sämmtlich \NFolio{F19}{149}Null sind. Für besondere Werthe der Coefficienten \(a_\alpha\) kann der so gefundene Bruch \(\frac{T}{U}\) reductibel sein, oder es können die Coefficienten \(t_m\) oder \(u_{n-1}\) Null sein. Indessen können die Grössen \(u_\nu\) nicht alle Null sein, weil sonst den Gleichungen \Go{de-q-F19-1-2}{(2.)} zufolge auch die Grössen \(t_\mu\) sämmtlich verschwinden würden.

Die Functionen \(T\) und \(U\) bezeichnen wir für den Fall \(m = n\) mit \(T_{2n}\) und \(U_{2n}\), für den Fall \(m = n+1\) mit \(T_{2n+1}\) und \(U_{2n+1}\). Aus den Gleichungen \Go{de-q-F19-1-1}{(1.)}, \Go{de-q-F19-1-2}{(2.)} und \Go{de-q-F19-1-3}{(3.)} ergiebt sich\FA{q-F19-1-4}
\[\left\{\begin{aligned} (-1)^nc_{2n}U_{2n} &=
, \end{aligned}\right. \tag{4.}\]
wo \(c_{2n}\) und \(c_{2n+1}\) unbestimmte Constanten sind. Ueber dieselben verfügen wir so, dass der Coefficient von \(x^{n-1}\) in \(U_{2n}\) und der Coefficient von \(x^{n+1}\) in \(T_{2n+1}\) gleich 1 wird, wir setzen also\FA{q-F19-1-5}
\[(-1)^nc_{2n} = %
, \tag{5.}\]
und damit jene Verfügung statthaft sei, nehmen wir an, dass die Determinanten \Go{de-q-F19-1-5}{(5.)}, soweit sie in die Rechnung eingehen, sämmtlich von Null verschieden sind. Da den Formeln \Go{de-q-F19-1-4}{(4.)} zufolge\FA{q-F19-1-6}
\[U_n(0) = -\frac{c_{n-1}}{c_n} \tag{6.}\]
ist, so kann alsdann \(U_n\) für \(x = 0\) nicht verschwinden. Setzt man ferner
\[T_n-yU_n = V_n, \tag{7.}\] \NFolio{F19}{150}so ergeben sich aus den Formeln \Go{de-q-F19-1-4}{(4.)} die Gleichungen\FA{q-F19-1-8}
\[\left\{\begin{aligned} (-1)^{n+1}c_{2n}V_{2n} &= %
. \end{aligned}\right. \tag{8.}\]
Mithin fängt die Entwickelung von \(V_n\) mit \((-1)^n\frac{c_{n+1}}{c_n}x^n\) an. Ist endlich
\[(-1)^nb_{2n} = %
, \tag{9.}\]
so ist der Coefficient von \(x^n\) in \(T_{2n}\) gleich \(\frac{b_{2n}}{c_{2n}}\) und der Coefficient von \(x^{n-1}\) in \(U_{2n+1}\) gleich \(\frac{b_{2n+1}}{c_{2n+1}}\). Speciell ist
\[\begin{gathered} \begin{array}{lll} U_1 = 0, & U_2 = 1, & U_3 = \frac{1}{a_2}, \\ T_1 = x, & T_2 = a_0+a_1x, & T_3 = \frac{a_0+a_1x+a_2x^2}{a_2}, \\ V_1 = x, & V_2 = -a_2x^2-a_3x^3-\cdots, & V_3 = -\frac{a_3x^3+a_4x^4+\cdots}{a_2}, \end{array} \\ \begin{array}{llll} c_1 = 1, & c_2 = -1, & c_3 = a_2, & c_4 = a_3, \\ b_1 = 0, & b_2 = -a_1, & b_3 = 1, & b_5 = a_4. \end{array} \end{gathered}\]

Aus den beiden Gleichungen \(T_n-yU_n = V_n\), \(T_{n+1}-yU_{n+1} = V_{n+1}\) folgt \(T_nU_{n+1}-T_{n+1}U_n = V_nU_{n+1}-V_{n+1}U_n\). Die Entwickelung der linken Seite nach steigenden Potenzen von \(x\) hört mit dem Gliede \((-1)^{n+1}x^n\) auf, während die der rechten Seite mit \((-1)^{n+1}x^n\) anfängt. Folglich ist\FA{q-F19-1-10}
\[T_nU_{n+1}-T_{n+1}U_n = (-1)^{n+1}x^n. \tag{10.}\] \NFolio{F19}{151}Daher kann der grösste gemeinsame Divisor von \(T_n\) und \(U_n\) nur eine Potenz von \(x\) sein, also ist, da \(U_n\) für \(x = 0\) nicht verschwindet, der Bruch \(\frac{T_n}{U_n}\) irreductibel. Aus der Gleichung \Go{de-q-F19-1-10}{(10.)} und der analogen Gleichung \(T_{n-1}U_n-T_nU_{n-1} = (-1)^nx^{n-1}\) ergiebt sich \(T_n(U_{n+1}-xU_{n-1}) = U_n(T_{n+1}-xT_{n-1})\). Folglich ist die linke Seite durch \(U_n\) theilbar, und mithin ist, weil \(T_n\) und \(U_n\) theilerfremd sind, \(U_{n+1}-xU_{n-1}\) durch \(U_n\) theilbar, und weil jene Function nicht von höherem Grade ist als diese, so ist ihr Quotient eine Constante, die wir mit \(k_n\) bezeichnen werden. Demnach ist\FA{q-F19-1-11}
\[T_{n+1} = k_nT_n+xT_{n-1}, \tag{11.}\]
\[\FA{q-F19-1-12}\mathopen{}U_{n+1} = k_nU_n+xU_{n-1}, \tag{12.}\]
\[\FA{q-F19-1-13}\mathopen{}V_{n+1} = k_nV_n+xV_{n-1}. \tag{13.}\]

Setzt man in der Formel \Go{de-q-F19-1-12}{(12.)} \(x = 0\), so erhält man zufolge der Gleichung \Go{de-q-F19-1-6}{(6.)}\FA{q-F19-1-14}
\[k_n = \frac{c_n^2}{c_{n-1}c_{n+1}}, \quad k_1 = a_1, \quad k_2 = \frac{1}{a_2}. \tag{14.}\]
Vergleicht man, falls \(n\) ungerade ist, in der Formel \Go{de-q-F19-1-11}{(11.)}, und falls \(n\) gerade ist, in der Formel \Go{de-q-F19-1-12}{(12.)} die Coefficienten der höchsten Potenzen von \(x\), so findet man\FA{q-F19-1-15}
\[k_n = \frac{b_{n+1}}{c_{n+1}}-\frac{b_{n-1}}{c_{n-1}}, \quad k_1 = \frac{b_2}{c_2}, \quad k_2 = \frac{b_3}{c_3}, \tag{15.}\]
und mithin\FA{q-F19-1-16}
\[\frac{b_{n+1}}{c_{n+1}} = k_n+k_{n-2}+k_{n-4}+\cdots, \tag{16.}\]
wo die Reihe mit \(k_2\) oder \(k_1\) schliesst, je nachdem \(n\) gerade oder ungerade ist. Durch Vergleichung der beiden Werthe von \(k_n\) ergiebt sich die bekannte Determinantenrelation\FA{q-F19-1-17}
\[b_{n+1}c_{n-1}-b_{n-1}c_{n+1} = c_n^2. \tag{17.}\]

Setzt man\FA{q-F19-1-18}
\[W_n = -\frac{V_{n+1}}{V_n}, \quad W_1 = \frac{y-a_0-a_1x}{x}, \tag{18.}\]
so ergiebt sich aus Formel \Go{de-q-F19-1-13}{(13.)}\FA{q-F19-1-19}
\[W_{n-1} = \frac{x}{k_n+W_n}, \tag{19.}\]
und mithin die Kettenbruchentwickelung
\[\frac{y-a_0}{x} = k_1+\cfrac{x}{k_2+\cfrac{x}{k_3+\ddots+\cfrac{x}{k_n+W_n}}}. \tag{20.}\] \NFolio{F19}{152}Der \(n\)\textsuperscript{te} Näherungswerth des für \(y\) abgeleiteten Kettenbruchs ist den Recursionsformeln \Go{de-q-F19-1-11}{(11.)} und \Go{de-q-F19-1-12}{(12.)} zufolge
\[\frac{T_n}{U_n} = a_0+a_1x+\cfrac{x^2}{k_2+\cfrac{x}{k_3+\ddots+\cfrac{x}{k_{n-1}}}}. \tag{21.}\]

Für die Anwendung, die wir von dieser Untersuchung machen wollen, ist es von Wichtigkeit, einen speciellen Fall zu betrachten, in welchem die Grössen \(c_n\) nicht sämmtlich von Null verschieden sind. Die Coefficienten \(a_n\) seien Functionen einer Variabeln, und diese möge sich einem Werthe nähern, für welchen \(c_m\) verschwindet, \(c_{m-1}\) und \(c_{m+1}\) aber nicht, und für welchen die Grössen \(a_n\), so weit sie in Betracht kommen, alle endlich bleiben. Zufolge der Relationen \Go{de-q-F19-1-17}{(17.)}
\[b_{m+2}c_m-b_mc_{m+2} = c_{m+1}^2, \quad b_mc_{m-2}-b_{m-2}c_m = c_{m-1}^2,\]
also, da \(c_m = 0\) ist,\FA{q-F19-1-22}
\[-b_mc_{m+2} = c_{m+1}^2, \quad b_mc_{m-2} = c_{m-1}^2; \tag{22.}\]
sind unter dieser Annahme auch \(c_{m+2}\) und \(c_{m-2}\) von Null verschieden. Da die Functionen \(T_m\), \(U_m\), \(V_m\) Brüche mit dem Nenner \(c_m\) sind, so betrachten wir statt derselben ihre Zähler \((c_mT_m)\), \((c_mU_m)\), \((c_mV_m)\). Aus den Formeln \Go{de-q-F19-1-13}{(13.)} und \Go{de-q-F19-1-14}{(14.)} ergiebt sich
\[(c_mV_m) = \frac{c_{m-1}^2}{c_{m-2}}V_{m-1}+c_mxV_{m-2}, \quad V_{m+1} = \frac{c_m}{c_{m-1}c_{m+1}}(c_mV_m)+xV_{m-1},\]
also für \(c_m = 0\) nach \Go{de-q-F19-1-22}{(22.)}\FA{q-F19-1-23}
\[\left\{\begin{aligned} (c_mV_m) &= b_mV_{m-1}, \quad V_{m+1} = xV_{m-1}, \\ (c_mU_m) &= b_mU_{m-1}, \quad U_{m+1} = xU_{m-1}, \\ (c_mT_m) &= b_mT_{m-1}, \quad T_{m+1} = xT_{m-1} \end{aligned}\right. \tag{23.}\]
und mithin
\[\frac{T_{m-1}}{U_{m-1}} = \frac{(c_mT_m)}{(c_mU_m)} = \frac{T_{m+1}}{U_{m+1}}, \tag{24.}\]
\[\FA{q-F19-1-25}\mathopen{}T_{m-1}U_{m+2}-T_{m+2}U_{m-1} = (-1)^mx^m, \tag{25.}\]
\[V_{m+3} = k_{m+2}V_{m+2}+x^2V_{m-1}. \tag{26.}\]
Die Formel \Go{de-q-F19-1-23}{(23.)} zeigt, dass \((c_mV_m)\) nicht identisch Null ist. Aus der Formel \Go{de-q-F19-1-25}{(25.)} schliesst man mit Hülfe der Relationen
\[U_{m-1}(0) = -\frac{c_{m-2}}{c_{m-1}}, \quad U_{m+2}(0) = -\frac{c_{m+1}}{c_{m+2}}\] \NFolio{F19}{153}in derselben Weise wie oben, dass die Brüche \(\frac{T_{m-1}}{U_{m-1}}\) und \(\frac{T_{m+2}}{U_{m+2}}\) irreductibel sind.

Setzt man in Formel \Go{de-q-F19-1-13}{(13.)} für \(n\) der Reihe nach \(m-1\), \(m\) und \(m+1\) und eliminirt aus diesen drei Gleichungen \(V_m\) und \(V_{m+1}\), so erhält man
\[V_{m+2} = (k_{m-1}k_mk_{m+1}+(k_{m-1}+k_{m+1})x)V_{m-1}+(k_mk_{m+1}+x)xV_{m-2},\]
oder nach \Go{de-q-F19-1-14}{(14.)} und \Go{de-q-F19-1-15}{(15.)}
\[V_{m+2} = \left(\frac{c_{m-1}c_{m+1}}{c_{m-2}c_{m+2}}+\left(\frac{b_{m+2}}{c_{m+2}}-\frac{b_{m-2}}{c_{m-2}}\right)x\right)V_{m-1}+\left(\frac{c_mc_{m+1}}{c_{m-1}c_{m+2}}+x\right)xV_{m-2}.\]
Setzt man
\[\frac{c_{m-1}c_{m+1}}{c_{m-2}c_{m+2}} = k'_{m-1}, \quad \frac{b_{m+2}}{c_{m+2}}-\frac{b_{m-2}}{c_{m-2}} = k'_{m+1}, \tag{27.}\]
so ergiebt sich für \(c_m = 0\)\FA{q-F19-1-28}
\[V_{m+2} = (k'_{m-1}+k'_{m+1}x)V_{m-1}+x^2V_{m-2} \tag{28.}\]
und mithin
\[W_{m-2} = \frac{x^2}{k'_{m-1}+k'_{m+1}x+xW_{m+1}} = \frac{x^2}{k'_{m-1}+k'_{m+1}x+\cfrac{x^2}{k_{m+2}+W_{m+2}}}. \tag{29.}\]
Aus den Formeln \Go{de-q-F19-1-23}{(23.)} und \Go{de-q-F19-1-28}{(28.)} ergiebt sich die Gleichung
\[k'_{m-1}V_{m-1}+x^2V_{m-2} = V_{m+2}-k'_{m+1}V_{m+1}.\]
Bezeichnet man den gemeinsamen Werth dieser beiden Ausdrücke mit
\[V'_m = T'_m-yU'_m, \tag{30.}\]
so ist, da \(k_m = 0\) ist,
\[V'_m = k'_{m-1}V_{m-1}+x^2V_{m-2}, \quad V_{m+1} = k_mV'_m+xV_{m-1}, \quad V_{m+2} = k'_{m+1}V_{m+1}+V'_m, \tag{31.}\]
\[T_{m-1}U'_m-T'_mU_{m-1} = (-1)^mx^m, \quad T'_mU_{m+1}-T_{m+1}U'_m = (-1)^{m+1}x^{m+1}. \tag{32.}\]
Setzt man also
\[W'_{m-1} = -\frac{V'_m}{V_{m-1}}, \quad W'_m = -\frac{V_{m+1}}{V'_m}, \tag{33.}\]
so ist
\[W_{m-2} = \frac{x^2}{k'_{m-1}+W'_{m-1}}, \quad W'_{m-1} = \frac{x}{k_m+W'_m}, \quad W'_m = \frac{1}{k'_{m+1}+W_{m+1}}, \tag{34.}\]
\[W_{m-2} = \cfrac{x^2}{k'_{m-1}+\cfrac{x}{k_m+\cfrac{1}{k'_{m+1}+W_{m+1}}}}. \tag{35.}\]

\NFolio{F19}{154}\Head{\SecMark{F19-s2}{§ 2. Hülfssätze aus der Theorie der elliptischen Functionen}§. 2.}
\Head{Hülfssätze aus der Theorie der elliptischen Functionen.}
Unter einer \emph{elliptischen Function} verstehen wir jede doppelt periodische Function, die im Endlichen überall den Charakter einer rationalen hat (vgl. dieses Journal Bd. 83, S. 177). Die wichtigsten Formen, unter denen sich jede elliptische Function \(\varphi(u)\) darstellen lässt, sind die folgenden:

1. Wird \(\varphi(u)\) für \(u = v_1, \ldots v_n\) und die congruenten Werthe Null und für \(u = u_1, \ldots u_m\) unendlich (jeder Werth so oft gezählt, wie seine Ordnungszahl angiebt), so ist \(m = n > 1\) und \(\sum u_\alpha-\sum v_\alpha\) gleich einer Periode. Man kann daher die \(2n\) Grössen \(u_\alpha\) und \(v_\alpha\) durch congruente ersetzen, so dass\FA{q-F19-2-1}
\[u_1+u_2+\cdots+u_n = v_1+v_2+\cdots+v_n \tag{1.}\]
ist. Dann ist\FA{q-F19-2-2}
\[\varphi(u) = C\frac{\sigma(u-v_1)\sigma(u-v_2)\ldots\sigma(u-v_n)}{\sigma(u-u_1)\sigma(u-u_2)\ldots\sigma(u-u_n)}, \tag{2.}\]
wo \(C\) eine Constante ist (\emph{Hermite}, dieses Journal Bd. 32, S. 289). Z. B. ist\FA{q-F19-2-3}
\[\wp(u)-\wp(v) = \frac{\sigma(v+u)\sigma(v-u)}{\sigma(u)^2\sigma(v)^2}. \tag{3.}\]
Die Zahl \(n\) heisst der \emph{Grad} der elliptischen Function \(\varphi(u)\).

2. Sind \(\alpha\) der Grössen \(u_1, \ldots u_n\) congruent \(a\), \(\beta\) derselben congruent \(b\), u. s. w., und sind in den Entwickelungen von \(\varphi(u)\) nach Potenzen von \(u-a\), \(u-b\), \ldots
\[\begin{gathered} A\frac{1}{u-a}-A_0D\frac{1}{u-a}-\cdots-A_{\alpha-2}D^{\alpha-1}\frac{1}{u-a}, \\ B\frac{1}{u-b}-B_0D\frac{1}{u-b}-\cdots-B_{\beta-2}D^{\beta-1}\frac{1}{u-b}, \quad \ldots \end{gathered}\]
die Aggregate der negativen Potenzen, so ist\FA{q-F19-2-4}
\[A+B+C+\cdots = 0 \tag{4.}\]
und\FA{q-F19-2-5}
\[\left\{\begin{aligned} \varphi(u) = H&+A\frac{\sigma'}{\sigma}(u-a)+A_0\wp(u-a)+\cdots+A_{\alpha-2}\wp^{(\alpha-2)}(u-a) \\ &+B\frac{\sigma'}{\sigma}(u-b)+B_0\wp(u-b)+\cdots+B_{\beta-2}\wp^{(\beta-2)}(u-b)+\cdots, \end{aligned}\right. \tag{5.}\]
wo \(H\) eine Constante ist. Sind die \(n\) Werthe \(u_1, \ldots u_n\) alle incongruent, so ist der Coefficient von \(\frac{1}{u-u_1}\) in der Entwickelung von \(\varphi(u)\) gleich \(C\frac{\sigma(u_1-v_1)\ldots\sigma(u_1-v_n)}{\sigma(u_1-u_2)\ldots\sigma(u_1-u_n)}\), oder wenn man
\[f(u) = \sigma(u-u_1)\ldots\sigma(u-u_n), \quad g(u) = \sigma(u-v_1)\ldots\sigma(u-v_n)\] \NFolio{F19}{155}setzt, gleich \(\frac{g(u_1)}{f'(u_1)}\)\Sic{f182}. Aus der Formel \Go{de-q-F19-2-4}{(4.)} ergiebt sich daher, dass unter der Voraussetzung \Go{de-q-F19-2-1}{(1.)} die Relation
\[\frac{g(u_1)}{f'(u_1)}+\frac{g(u_2)}{f'(u_2)}+\cdots+\frac{g(u_n)}{f'(u_n)} = 0 \tag{6.}\]
besteht. Z. B. ist für \(n = 3\)\FA{q-F19-2-7}
\[\left\{\begin{gathered} \sigma(u+v)\sigma(u-v)\sigma(v'+v'')\sigma(v'-v'') \\ +\sigma(u+v')\sigma(u-v')\sigma(v''+v)\sigma(v''-v)+\sigma(u+v'')\sigma(u-v'')\sigma(v+v')\sigma(v-v') = 0. \end{gathered}\right. \tag{7.}\]

Sind \(u_1, \ldots u_n\) sämmtlich Null, wird also \(\varphi(u)\) nur für \(u = 0\) unendlich gross von der \(n\)\textsuperscript{ten} Ordnung, so ist den Gleichungen \Go{de-q-F19-2-4}{(4.)} und \Go{de-q-F19-2-5}{(5.)} zufolge
\[\varphi(u) = H+A_0\wp(u)+A_1\wp'(u)+\cdots+A_{n-2}\wp^{(n-2)}(u). \tag{8.}\]
Daher kann man die Potenzen von \(\wp(u)\) durch die geraden Ableitungen linear ausdrücken, und durch Auflösung dieser linearen Gleichungen \(\wp^{(2n-2)}(u)\) (und durch Differentiation auch \(\frac{\wp^{(2n-1)}(u)}{\wp'(u)}\)) als ganze Functionen \(n\)\textsuperscript{ten} Grades von \(\wp(u)\) darstellen. Mithin ist auch \(\varphi(u)\) eine ganze Function von \(\wp(u)\) und \(\wp'(u)\).

3. Jede elliptische Function \(\varphi(u)\) lässt sich als rationale Function von \(\wp(u)\) und \(\wp'(u)\), und wenn sie gerade ist, als rationale Function von \(\wp(u)\) allein darstellen. Denn nach Gleichung \Go{de-q-F19-2-2}{(2.)} ist \(\frac{\varphi(u)}{C}\) gleich dem Quotienten der beiden elliptischen Functionen
\[\frac{\sigma(u-v_1)\ldots\sigma(u-v_n)\sigma(u+v_1+\cdots+v_n)}{\sigma(u)^{n+1}}, \quad \frac{\sigma(u-u_1)\ldots\sigma(u-u_n)\sigma(u+u_1+\cdots+u_n)}{\sigma(u)^{n+1}},\]
welche nur für \(u = 0\) unendlich werden, und sich daher, wie eben gezeigt, als ganze Functionen von \(\wp(u)\) und \(\wp'(u)\) darstellen lassen. Dasselbe Resultat ergiebt sich aus der Formel \Go{de-q-F19-2-5}{(5.)} mit Hülfe der Additionstheoreme der Functionen \(\frac{\sigma'}{\sigma}(u)\), \(\wp(u)\) und \(\wp'(u)\), welche sich in den Satz zusammenfassen lassen: Ist \(u+v+w = 0\), so ist\FA{q-F19-2-9}
\[\left\{\begin{gathered} \frac{\sigma'}{\sigma}(u)+\frac{\sigma'}{\sigma}(v)+\frac{\sigma'}{\sigma}(w) = \sqrt{\wp(u)+\wp(v)+\wp(w)} \\ = -\frac{1}{2}\frac{\wp'(v)-\wp'(w)}{\wp(v)-\wp(w)} = -\frac{1}{2}\frac{\wp'(w)-\wp'(u)}{\wp(w)-\wp(u)} = -\frac{1}{2}\frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}. \end{gathered}\right. \tag{9.}\]

Wir wenden uns jetzt zur Untersuchung der speciellen Function\FA{q-F19-2-10}
\[P(u, v, w) = \frac{\sigma'}{\sigma}(u)+\frac{\sigma'}{\sigma}(v)+\frac{\sigma'}{\sigma}(w)-\frac{\sigma'}{\sigma}(u+v+w), \tag{10.}\]
welche in Bezug auf jedes der Argumente \(u\), \(v\), \(w\) eine elliptische Function \NFolio{F19}{156}zweiten Grades ist und das Zeichen wechselt, wenn \(u\), \(v\), \(w\) alle drei das Zeichen wechseln. Setzt man
\[u+v+w+s = 0, \tag{11.}\]
so ist\FA{q-F19-2-12}
\[P(u, v, w) = \frac{\sigma'}{\sigma}(u)+\frac{\sigma'}{\sigma}(v)+\frac{\sigma'}{\sigma}(w)+\frac{\sigma'}{\sigma}(s), \tag{12.}\]
und bleibt daher ungeändert, falls die drei Variabeln \(u\), \(v\), \(w\) durch irgend drei der vier Veränderlichen \(u\), \(v\), \(w\), \(s\) ersetzt werden; wir werden sie daher auch bisweilen mit \(P(u,\penalty300  v,\penalty300  w,\penalty300  s)\) bezeichnen. Als Function von \(u\) betrachtet wird \(P\) nur für \(u = 0\) und für \(u = -v-w\) unendlich gross von der ersten Ordnung, und verschwindet, wie leicht zu sehen, für \(u = -v\) und \(u = -w\), und für keinen andern Werth, da sie nur für zwei Werthe unendlich gross wird. Da endlich die Entwickelung von \(P\) nach Potenzen von \(u\) mit dem Gliede \(\frac{1}{u}\) anfängt, so ist nach Formel \Go{de-q-F19-2-2}{(2.)} (vgl. \emph{Jacobi}, dieses Journal Bd. 15, S. 204; \emph{Hermite}, Compt. rend. tom. 85, p. 731; \emph{Enneper}, Götting. Nachr. 1878, S. 550; \emph{Halphen}, Compt. rend. tom. 88, p. 416; vgl. auch dieses Journal Bd. 83, S. 177)\FA{q-F19-2-13}
\[P(u, v, w) = \frac{\sigma(v+w)\sigma(w+u)\sigma(u+v)}{\sigma(u)\sigma(v)\sigma(w)\sigma(u+v+w)}. \tag{13.}\]
Aus der Gleichung \Go{de-q-F19-2-10}{(10.)} folgt
\[\frac{dP(u, v, w)}{du} = \wp(u+v+w)-\wp(u),\]
und mithin
\[P(u, v, w) = \int\limits_{-v}^{u}(\wp(u+v+w)-\wp(u))du = \int\limits_{-w}^{u}(\wp(u+v+w)-\wp(u))du.\]
Subtrahirt man von der Formel \Go{de-q-F19-2-12}{(12.)} die Gleichung
\[0 = \frac{\sigma'}{\sigma}(u+v)+\frac{\sigma'}{\sigma}(w+s),\]
so erhält man vermöge der in \Go{de-q-F19-2-9}{(9.)} enthaltenen Formel\FA{q-F19-2-14}
\[\frac{\sigma'}{\sigma}(u+v) = \frac{\sigma'}{\sigma}(u)+\frac{\sigma'}{\sigma}(v)+\frac{1}{2}\frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}, \tag{14.}\]
\[\left\{\begin{gathered} -2P(u, v, w) = \frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}+\frac{\wp'(w)-\wp'(s)}{\wp(w)-\wp(s)} \\ = \frac{\wp'(u)-\wp'(w)}{\wp(u)-\wp(w)}+\frac{\wp'(v)-\wp'(s)}{\wp(v)-\wp(s)} = \frac{\wp'(u)-\wp'(s)}{\wp(u)-\wp(s)}+\frac{\wp'(v)-\wp'(w)}{\wp(v)-\wp(w)}. \end{gathered}\right. \tag{15.}\]
Der Ausdruck \(\frac{1}{P}\) wird, als Function von \(u\) betrachtet, für \(u = -v\) und \NFolio{F19}{157}\(u = -w\) unendlich gross von der ersten Ordnung, und der Coefficient von \(\frac{1}{u+v}\) in der Entwickelung nach Potenzen von \(u+v\) ist nach Formel \Go{de-q-F19-2-3}{(3.)} und \Go{de-q-F19-2-13}{(13.)} gleich \(\frac{1}{\wp(w)-\wp(v)}\). Daher ist
\[\frac{1}{P} = \frac{1}{\wp(w)-\wp(v)}\left(\frac{\sigma'}{\sigma}(u+v)-\frac{\sigma'}{\sigma}(u+w)\right)+H,\]
wo \(H\) von \(u\) unabhängig ist. Da \(\frac{1}{P}\) für \(u = 0\) verschwindet, so ist
\[-H = \frac{1}{\wp(w)-\wp(v)}\left(\frac{\sigma'}{\sigma}(v)-\frac{\sigma'}{\sigma}(w)\right),\]
und man erhält folglich mit Hülfe der Formel \Go{de-q-F19-2-14}{(14.)}
\[-\frac{2}{P} = \frac{1}{\wp(v)-\wp(w)}\left(\frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}-\frac{\wp'(u)-\wp'(w)}{\wp(u)-\wp(w)}\right), \tag{16.}\]
\[\left\{\begin{gathered} -\frac{2}{P} = \frac{\wp'(u)}{(\wp(u)-\wp(v))(\wp(u)-\wp(w))} \\ +\frac{\wp'(v)}{(\wp(v)-\wp(w))(\wp(v)-\wp(u))}+\frac{\wp'(w)}{(\wp(w)-\wp(u))(\wp(w)-\wp(v))}. \end{gathered}\right. \tag{17.}\]
Aus dieser Darstellung ergeben sich noch drei andere, indem man die Variabeln \(u\), \(v\), \(w\) durch irgend drei der vier Grössen \(u\), \(v\), \(w\), \(s\) ersetzt.

Nachdem wir so die Function \(P\) auf verschiedene Arten dargestellt haben, gehen wir zur Untersuchung der Relationen über, welche zwischen mehreren Functionen \(P\) mit verschiedenen Argumenten bestehen. Aus der Formel \Go{de-q-F19-2-12}{(12.)} ergiebt sich, wenn
\[u+u' = v+v' = w+w'\]
ist, die Gleichung\FA{q-F19-2-18}
\[P(v, v', -w, -w')+P(w, w', -u, -u')+P(u, u', -v, -v') = 0. \tag{18.}\]
Allgemeiner besteht, wenn
\[t+t' = u+u' = v+v' = w+w'\]
ist, die Relation\FA{q-F19-2-19}
\[\left\{\begin{gathered} P(t, t', -u, -u')P(v, v', -w, -w')+P(t, t', -v, -v')P(w, w', -u, -u') \\ +P(t, t', -w, -w')P(u, u', -v, -v') = 0. \end{gathered}\right. \tag{19.}\]
Denn betrachten wir in dem Ausdrucke links allein \(t\) und \(t' = a-t\) als variabel, dagegen alle andern Grössen, mithin auch \(a\), als constant, so stellt derselbe eine elliptische Function von \(t\) dar, welche nur für \(t = 0\) und \(t = a\), d. h. \(t' = 0\), unendlich gross von der ersten Ordnung werden kann. Da aber nach Formel \Go{de-q-F19-2-18}{(18.)} der Coefficient von \(\frac{1}{t}\) \(\left(\text{resp. }\frac{1}{t'}\right)\) in der Entwickelung \NFolio{F19}{158}nach Potenzen von \(t\) (resp. \(t'\)) gleich Null ist, und da eine elliptische Function, welche nicht unendlich gross wird, sich auf eine Constante reducirt, so ist der betrachtete Ausdruck von \(t\) unabhängig. Da derselbe überdies, wie leicht zu sehen, für \(t = u\) verschwindet, so ist er identisch gleich Null. Dasselbe Resultat lässt sich auch aus der Relation \Go{de-q-F19-2-7}{(7.)} ableiten.

Aus den Formeln \Go{de-q-F19-2-3}{(3.)} und \Go{de-q-F19-2-13}{(13.)} findet man ferner die Relationen\FA{q-F19-2-20}
\[P(u, v, w)P(u, -v, v+w) = \wp(u)-\wp(v), \tag{20.}\]
\[\FA{q-F19-2-21}\mathopen{}\frac{P(u, v+w, v-w)}{P(u, v, v)} = \frac{\wp(u+v)-\wp(w)}{\wp(v)-\wp(w)}. \tag{21.}\]
Durch Combination der Gleichungen \Go{de-q-F19-2-18}{(18.)} und \Go{de-q-F19-2-20}{(20.)} erhält man endlich
\[P(u, a, b)-P(v, a, b) = \frac{\wp(u)-\wp(v)}{P(u, v, a+b)}. \tag{22.}\]

\Head{\SecMark{F19-s3}{§ 3. Die Multiplication der elliptischen Functionen}§. 3.}
\Head{Die Multiplication der elliptischen Functionen.}
Ist \(y\) die Reihe, welche sich durch die Entwickelung der Function \(\frac{1}{2}\sqrt{4s^3-g_2s-g_3}\) nach Potenzen von \(s-s_0 = x\) ergiebt, so lässt sich der in \Go{de-F19-s1}{§. 1} definirte Ausdruck \(V_n\) mit Hülfe der Theorie der elliptischen Functionen a priori angeben. \(s_0\) bedeutet hier einen constanten Werth, für welchen die Quadratwurzel nicht gleich Null ist, und die Reihe \(y\) ist durch eine bestimmte Verfügung über ihr Anfangsglied \(a_0\), d. h. über das Zeichen der Quadratwurzel für \(s = s_0\), eindeutig definirt. Setzt man
\[\begin{gathered} s = \wp(u), \quad \sqrt{4s^3-g_2s-g_3} = \wp'(u), \\ s_0 = \wp(v), \quad \sqrt{4s_0^3-g_2s_0-g_3} = \wp'(v), \\ x = \wp(u)-\wp(v), \quad y = \frac{1}{2}\wp'(u), \end{gathered}\]
also
\[a_n = \frac{1}{2}\cdot\frac{1}{n!}\frac{d^n\wp'(v)}{d\wp(v)^n}, \tag{1.}\]
so liegt für kleine Werthe von \(x\) die Grösse \(u\) nahe bei \(v\) (und nicht bei \(-v\)).

Wir werden unten zeigen, dass für diesen Fall die Determinanten \Go{de-q-F19-1-5}{(5.)} \Go{de-F19-s1}{§. 1} nicht identisch verschwinden, und beschränken daher vorläufig \(s_0\) auf Werthe, für die keine der in Betracht kommenden Grössen \(c_n\) Null ist.

Unter diesen Voraussetzungen ist \(V_n = T_n-\frac{1}{2}\wp'(u)U_n\) eine ganze Function von \(\wp(u)\) und \(\wp'(u)\), deren Entwickelung nach aufsteigenden \NFolio{F19}{159}Potenzen von \(u\) den Festsetzungen zufolge, die wir über die Coefficienten der höchsten Potenzen von \(x\) in \(T_n\) und \(U_n\) getroffen haben, mit \(+\frac{1}{u^{n+1}}\) beginnt. Da also \(V_n\) nur für \(u = 0\) (und die congruenten Werthe) unendlich gross von der \((n+1)\)\textsuperscript{ten} Ordnung wird, so verschwindet es auch für genau \(n+1\) incongruente Werthe, deren Summe Null ist. Falls \(u\) hinreichend nahe bei \(v\) liegt, fängt die Entwickelung von \(V_n\) nach Potenzen von \(\wp(u)-\wp(v)\) mit der \(n\)\textsuperscript{ten} Potenz an. Daher sind \(n\) jener Werthe gleich \(v\), und mithin ist der \((n+1)\)\textsuperscript{te} gleich \(-nv\). Nach \Go{de-F19-s2}{§. 2}, \Go{de-F19-s1}{1} ist folglich\FA{q-F19-3-2}
\[V_n(u) = \frac{\sigma(v-u)^n\sigma(u+nv)}{\sigma(u)^{n+1}\sigma(v)^n\sigma(nv)} \tag{2.}\]
und demnach
\[V_n(-u) = (-1)^n\frac{\sigma(v+u)^n\sigma(u-nv)}{\sigma(u)^{n+1}\sigma(v)^n\sigma(nv)}, \tag{3.}\]
\[\FA{q-F19-3-4}\mathopen{}V_n(u)V_n(-u) = (\wp(v)-\wp(u))^n(\wp(nv)-\wp(u)). \tag{4.}\]
Da \(\wp(u)\) gerade und \(\wp'(u)\) ungerade ist, so ist
\[V_n(u) = T_n-\frac{1}{2}\wp'(u)U_n, \quad V_n(-u) = T_n+\frac{1}{2}\wp'(u)U_n, \tag{5.}\]
\[\FA{q-F19-3-6}\mathopen{}T_n = \frac{1}{2}(V_n(u)+V_n(-u)), \quad U_n = \frac{1}{\wp'(u)}(V_n(-u)-V_n(u)). \tag{6.}\]
Ferner ist nach Gleichung \Go{de-q-F19-1-18}{(18.)}, \Go{de-F19-s1}{§. 1}
\[W_n = \frac{\sigma(u-v)\sigma(u+(n+1)v)\sigma(nv)}{\sigma(u)\sigma(u+nv)\sigma(v)\sigma(n+1)v}, \tag{7.}\]
also nach \Go{de-F19-s2}{§. 2}\FA{q-F19-3-8}
\[\left\{\begin{aligned} W_n &= -P(u, -v, (n+1)v) = -\frac{\wp(u)-\wp(v)}{P(u, v, nv)} \\ &= \frac{\sigma'}{\sigma}(u+nv)-\frac{\sigma'}{\sigma}(u)-\frac{\sigma'}{\sigma}(n+1)v+\frac{\sigma'}{\sigma}(v) \\ &= \int\limits_{v}^{u}(\wp(u)-\wp(u+nv))du \\ &= \frac{1}{2}\frac{\wp'(u)-\wp'(nv)}{\wp(u)-\wp(nv)}-\frac{1}{2}\frac{\wp'(v)-\wp'(nv)}{\wp(v)-\wp(nv)}, \\ W_1 &= \frac{1}{2}\frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}-\frac{1}{2}\frac{\wp''(v)}{\wp'(v)}. \end{aligned}\right. \tag{8.}\]
Nach Formel \Go{de-q-F19-1-19}{(19.)}, \Go{de-F19-s1}{§. 1} ist
\[k_n+W_n(u) = \frac{\wp(u)-\wp(v)}{W_{n-1}(u)}, \tag{9.}\]
wo \(k_n\) eine Constante ist. Daraus ergiebt sich für \(u = \pm v\)
\[k_n = -W_n(-v) = \frac{\wp'(v)}{W'_{n-1}(v)}, \tag{10.}\] \NFolio{F19}{160}also\FA{q-F19-3-11}
\[\left\{\begin{aligned} k_n &= -P(v, v, (n-1)v) = -\frac{\sigma(nv)^2\sigma(2v)}{\sigma(n-1)v\,\sigma(n+1)v\,\sigma(v)^2} \\ &= \frac{\sigma'}{\sigma}(n+1)v-\frac{\sigma'}{\sigma}(n-1)v-2\frac{\sigma'}{\sigma}(v) = \frac{\wp'(v)}{\wp(v)-\wp(nv)}, \\ k_1 &= \frac{\sigma'}{\sigma}(2v)-2\frac{\sigma'}{\sigma}(v) = \frac{1}{2}\frac{\wp''(v)}{\wp'(v)}. \end{aligned}\right. \tag{11.}\]
Da
\[\wp'(v) = -\frac{\sigma(2v)}{\sigma(v)^4} \tag{12.}\]
ist, so ist folglich, falls man
\[\varphi_n(v) = \frac{\sigma(nv)}{\sigma(v)^{n^2}} \tag{13.}\]
setzt,
\[k_n = \frac{\wp'(v)\varphi_n(v)^2}{\varphi_{n-1}(v)\varphi_{n+1}(v)}. \tag{14.}\]
Vergleicht man damit die Formel \Go{de-q-F19-1-14}{(14.)}, \Go{de-F19-s1}{§. 1}, so erkennt man, dass die Gleichung\FA{q-F19-3-15}
\[c_n = \frac{\varphi_n(v)}{\wp'(v)^{\frac{n(n-1)}{2}}} \tag{15.}\]
für den Werth \(n\) des Index richtig ist, falls sie für alle kleineren Werthe desselben gilt, also allgemein gültig ist, weil \(c_1 = 1\), \(c_2 = -1\), \(\varphi_1 = 1\), \(\varphi_2 = -\wp'(v)\) ist. Nach Formel \Go{de-q-F19-3-11}{(11.)} ist
\[k_n+k_{n-2}+k_{n-4}+\cdots = \frac{\sigma'}{\sigma}(n+1)v-(n+1)\frac{\sigma'}{\sigma}v.\]

Durch Vergleichung dieser Formel mit \Go{de-q-F19-1-16}{(16.)}, \Go{de-F19-s1}{§. 1}, ergiebt sich
\[\frac{b_n}{c_n} = \frac{\sigma'}{\sigma}(nv)-n\frac{\sigma'}{\sigma}(v), \quad b_n = \frac{\varphi_n(v)}{\wp'(v)^{\frac{n(n-1)}{2}}}\left(\frac{\sigma'}{\sigma}(nv)-n\frac{\sigma'}{\sigma}(v)\right). \tag{16.}\]
Setzt man für \(b_n\) und \(c_n\) ihre Werthe ein, so erhält man demnach die folgenden Gleichungen: (vgl. \emph{Jacobi}, dieses Journal Bd. 4, S. 187; \emph{Abel}, Oeuvr. tom. II, p. 144; \emph{Cayley}, Phil. Trans. vol. 151, p. 225; \emph{Brioschi}, Rendiconti d. Ist. Lombardo, 1864, p. 344; Compt. rend. tom. 59, p. 770)
\[\frac{\sigma(2n+1)u}{\sigma(u)^{(2n+1)^2}} = \left|\frac{1}{2}\frac{\wp'(u)^{2\alpha+2\beta-1}}{(\alpha+\beta)!}\frac{d^{\alpha+\beta}\wp'(u)}{d\wp(u)^{\alpha+\beta}}\right| \qquad (\alpha, \beta = 1, \ldots n), \tag{17.}\]
\[(-1)^n\frac{\sigma(2nu)}{\sigma(u)^{4n^2}\wp'(u)} = \left|\frac{1}{2}\frac{\wp'(u)^{2\alpha+2\beta+1}}{(\alpha+\beta+1)!}\frac{d^{\alpha+\beta+1}\wp'(u)}{d\wp(u)^{\alpha+\beta+1}}\right| \qquad (\alpha, \beta = 1, \ldots n-1), \tag{18.}\]
\[\left\{\begin{aligned} &\frac{\sigma(2n+1)u}{\sigma(u)^{(2n+1)^2}\wp'(u)^3}\left(\frac{\sigma'}{\sigma}(2n+1)u-(2n+1)\frac{\sigma'}{\sigma}(u)\right) \\ &= \left|\frac{1}{2}\frac{\wp'(u)^{2\alpha+2\beta-1}}{(\alpha+\beta)!}\frac{d^{\alpha+\beta}\wp'(u)}{d\wp(u)^{\alpha+\beta}}\right| \qquad (\alpha, \beta = 2, \ldots n), \end{aligned}\right. \tag{19.}\]\NFolio{F19}{161}\FA{q-F19-3-20}
\[\left\{\begin{aligned} &(-1)^n\frac{\sigma(2nu)}{\sigma(u)^{4n^2}}\left(\frac{\sigma'}{\sigma}(2nu)-2n\frac{\sigma'}{\sigma}(u)\right) \\ &= \left|\frac{1}{2}\frac{\wp'(u)^{2\alpha+2\beta-3}}{(\alpha+\beta-1)!}\frac{d^{\alpha+\beta-1}\wp'(u)}{d\wp(u)^{\alpha+\beta-1}}\right| \qquad (\alpha, \beta = 1, \ldots n). \end{aligned}\right. \tag{20.}\]
Specielle Fälle dieser Formeln sind
\[\begin{gathered} \frac{\sigma(3u)}{\sigma(u)^3} = \frac{\wp'(u)^3}{4}\frac{d^2\wp'(u)}{d\wp(u)^2}, \quad \frac{\sigma(4u)}{\sigma(u)^{16}} = \frac{\wp'(u)^6}{12}\frac{d^3\wp'(u)}{d\wp(u)^3}, \\ \frac{\sigma(3u)}{\sigma(u)^3}\left(\frac{\sigma'}{\sigma}(3u)-3\frac{\sigma'}{\sigma}(u)\right) = \wp'(u)^3, \\ \frac{\sigma(5u)}{\sigma(u)^5}\left(\frac{\sigma'}{\sigma}(5u)-5\frac{\sigma'}{\sigma}(u)\right) = \frac{\wp'(u)^{10}}{48}\frac{d^4\wp'(u)}{d\wp(u)^4}. \end{gathered}\text{\Sic{f183}\Sic{f184}\Sic{f185}}\]

Es bleibt noch nachzuweisen, dass die Determinanten \Go{de-q-F19-1-5}{(5.)}, \Go{de-F19-s1}{§. 1} nicht identisch verschwinden. Dies kann geschehen mit Hülfe der folgenden Betrachtungen. Ist \(f_\varkappa(x)\) eine ganze Function \(\varkappa\)\textsuperscript{ten} Grades von \(x\), in welcher \(x^\varkappa\) den Coefficienten \(h_\varkappa\) hat, so ist die Determinante \(n\)\textsuperscript{ten} Grades
\[|f_\varkappa(x_\lambda)| = \prod h_\varkappa\ldotp\prod(x_\alpha-x_\beta), \qquad (\varkappa, \lambda = 0, 1, \ldots n-1),\]
wo sich das zweite Product auf alle Paare der Zahlen von 0 bis \(n-1\) erstreckt, für welche \(\alpha > \beta\) ist. Setzt man in dieser Formel
\[f_\varkappa(x) = \binom{x}{m+\varkappa}:\binom{x}{m},\]
wo
\[\binom{x}{m} = \frac{x(x-1)\ldots(x-m+1)}{1\ldotp 2\ldots m}\]
ist, so erhält man
\[\left|\binom{x_\lambda}{m+\varkappa}\right| = \prod\binom{x_\lambda}{m}\ldotp\prod\frac{x_\alpha-x_\beta}{m+\alpha-\beta}.\]
Ist speciell
\[x_\lambda = x+\lambda,\]
so wird
\[\left|\binom{x+\lambda}{m+\varkappa}\right| = \prod\binom{x+\lambda}{m}\ldotp\prod\frac{\alpha-\beta}{m+\alpha-\beta}.\]
Die linke Seite dieser Gleichung lässt sich durch Einführung der Bezeichnung
\[\Delta f(x) = f(x+1)-f(x)\]
in bekannter Weise auf die Gestalt \(\left|\Delta^\lambda\binom{x}{m+\varkappa}\right|\) bringen; und weil
\[\Delta\binom{x}{m} = \binom{x}{m-1}\]
ist, so ist folglich
\[\left|\binom{x}{m+\varkappa-\lambda}\right| = \prod\binom{x+\lambda}{m}\prod\frac{\alpha-\beta}{m+\alpha-\beta}.\] \NFolio{F19}{162}Ersetzt man endlich \(m\) durch \(m+n-1\), und vertauscht dann die Colonnen der Determinante so, dass die letzte zur ersten, die vorletzte zur zweiten u. s. w. wird, so erhält man\FA{q-F19-3-21}
\[\left|\binom{x}{m+\varkappa+\lambda}\right| = (-1)^{\frac{n(n-1)}{2}}\prod\binom{x+\lambda}{m+n-1}\ldotp\prod\frac{\alpha-\beta}{m+\alpha-\beta};\text{\Sic{f186}} \tag{21.}\]
diese Determinante verschwindet also für die ganzzahligen Werthe von \(x\) von \(-(n-1)\) an bis \(+(m+n-2)\), und ist für alle andern Werthe von \(x\) von Null verschieden.

Setzt man nun \(\wp(v)=s\), so fängt die Entwickelung des Ausdruckes \(\frac{1}{2}\wp'(v)=\sqrt{s^3-\frac{1}{4}g_2s-\frac{1}{4}g_3}\) nach fallenden Potenzen von \(s\) mit \(s^{\frac{3}{2}}\) an, also die von
\[\frac{1}{\mu!}\frac{d^{\mu}\wp'(v)}{2d\wp(v)^{\mu}} \quad\text{mit}\quad \binom{\frac{3}{2}}{\mu}s^{\frac{3}{2}-\mu},\]
und mithin z. B. diejenige der Determinante
\[c_{2n+1}=|a_{\varkappa+\lambda+2}|=\left|\frac{1}{(\varkappa+\lambda+2)!}\frac{d^{\varkappa+\lambda+2}\wp'(v)}{2d\wp(v)^{\varkappa+\lambda+2}}\right| \quad\text{mit}\quad \left|\binom{\frac{3}{2}}{\varkappa+\lambda+2}\right|s^{-\frac{n}{2}-n(n-1)}.\]
Der Coefficient dieses Gliedes ist daher gleich der Determinante \Go{de-q-F19-3-21}{(21.)} für \(x=\frac{3}{2}\), \(m=2\), und ist folglich von Null verschieden.

\Head{\SecMark{F19-s4}{§ 4. Ueber die Näherungswerthe des Kettenbruches für die Function '(u)}§. 4.}
\Head{Ueber die Näherungswerthe des Kettenbruches für die Function \(\wp'(u)\).}
Die Determinanten, welche wir in \Go{de-F19-s1}{§. 1} für die Functionen \(V_n\), \(T_n\), \(U_n\) entwickelt haben, lassen sich nach \emph{Jacobi} (dieses Journal Bd. 30, S. 150) in der folgenden eleganten Weise umformen. Setzt man
\[R_0=\frac{1}{2}\frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)},\quad P_0=\frac{1}{2}\frac{\wp'(v)}{\wp(u)-\wp(v)},\quad Q_0=\frac{1}{2}\wp'(v)(\wp(u)-\wp(v)), \tag{1.}\]
\[R_n=\frac{1}{n!}\frac{d^nR_0}{d\wp(v)^n},\quad P_n=\frac{1}{n!}\frac{d^nP_0}{d\wp(v)^n},\quad Q_n=\frac{1}{n!}\frac{d^nQ_0}{d\wp(v)^n}, \tag{2.}\]
so ergeben sich durch \(n\)-malige Differentiation der Gleichungen
\[\frac{1}{2}\wp'(v)=\frac{1}{2}\wp'(u)-(\wp(u)-\wp(v))R_0,\quad \frac{1}{2}\wp'(v)=(\wp(u)-\wp(v))P_0,\quad \frac{1}{2}\wp'(v)(\wp(u)-\wp(v))=Q_0\]
nach \(\wp(v)\) die Relationen
\[\left\{\begin{aligned} a_n&=R_{n-1}-(\wp(u)-\wp(v))R_n, & a_0&=\frac{1}{2}\wp'(u)-(\wp(u)-\wp(v))R_0,\\ a_n&=(\wp(u)-\wp(v))P_n-P_{n-1}, & a_0&=(\wp(u)-\wp(v))P_0,\\ a_n&(\wp(u)-\wp(v))-a_{n-1}=Q_n, & a_0&(\wp(u)-\wp(v))=Q_0. \end{aligned}\right. \tag{3.}\] \NFolio{F19}{163}Daraus folgt, wenn man wieder \(\wp(u)-\wp(v)=x\) setzt,
\[a_0+a_1x+\cdots+a_nx^n-\frac{1}{2}\wp'(u) = -x^{n+1}R_n, \tag{4.}\]
\[a_0+a_1x+\cdots+a_nx^n = x^{n+1}P_n. \tag{5.}\]
Indem man daher die Ausdrücke \(R_n\), \(P_n\), \(Q_n\) in die Determinanten \Go{de-q-F19-1-4}{(4.)} und \Go{de-q-F19-1-8}{(8.)}, \Go{de-F19-s1}{§. 1} einführt, erhält man die Formeln:
\[(-1)^{n-1}\frac{c_{2n}V_{2n}}{x^{n+1}}=\begin{vmatrix} R_1 & a_2 & \ldots & a_n\\ \dots & \dots & \dots & \dots\\ R_n & a_{n+1} & \ldots & a_{2n-1} \end{vmatrix},\quad -\frac{c_{2n+1}V_{2n+1}}{x^{n+2}}=\begin{vmatrix} R_2 & a_3 & \ldots & a_{n+1}\\ \dots & \dots & \dots & \dots\\ R_{n+1} & a_{n+2} & \ldots & a_{2n} \end{vmatrix}, \tag{6.}\]
\[\FA{q-F19-4-7}\mathopen{}\frac{c_{2n}V_{2n}}{x^{2n}}=\begin{vmatrix} R_1 & \ldots & R_n\\ \dots & \dots & \dots\\ R_n & \ldots & R_{2n-1} \end{vmatrix},\quad (-1)^n\frac{c_{2n+1}V_{2n+1}}{x^{2n+1}}=\begin{vmatrix} R_2 & \ldots & R_{n+1}\\ \dots & \dots & \dots\\ R_{n+1} & \ldots & R_{2n} \end{vmatrix}, \tag{7.}\]
\[(-1)^n\frac{c_{2n}T_{2n}}{x^{n+1}}=\begin{vmatrix} P_1 & a_2 & \ldots & a_n\\ \dots & \dots & \dots & \dots\\ P_n & a_{n+1} & \ldots & a_{2n-1} \end{vmatrix},\quad \frac{c_{2n+1}T_{2n+1}}{x^{n+2}}=\begin{vmatrix} P_2 & a_3 & \ldots & a_{n+1}\\ \dots & \dots & \dots & \dots\\ P_{n+1} & a_{n+2} & \ldots & a_{2n} \end{vmatrix}, \tag{8.}\]
\[(-1)^n\frac{c_{2n}T_{2n}}{x^{2n}}=\begin{vmatrix} P_1 & \ldots & P_n\\ \dots & \dots & \dots\\ P_n & \ldots & P_{2n-1} \end{vmatrix},\quad \frac{c_{2n+1}T_{2n+1}}{x^{2n+1}}=\begin{vmatrix} P_2 & \ldots & P_{n+1}\\ \dots & \dots & \dots\\ P_{n+1} & \ldots & P_{2n} \end{vmatrix}, \tag{9.}\]
\[(-1)^nc_{2n}U_{2n}=\begin{vmatrix} Q_3 & \ldots & Q_{n+1}\\ \dots & \dots & \dots\\ Q_{n+1} & \ldots & Q_{2n-1} \end{vmatrix},\quad c_{2n+1}U_{2n+1}=\begin{vmatrix} Q_4 & \ldots & Q_{n+2}\\ \dots & \dots & \dots\\ Q_{n+2} & \ldots & Q_{2n} \end{vmatrix}. \tag{10.}\]
Dass die Determinanten \Go{de-q-F19-4-7}{(7.)} für \(u=-2nv\), respective \(u=-(2n+1)v\) verschwinden, hat bereits Herr \emph{Brioschi} (Comptes Rendus t. 59, S. 771) angegeben.

Zu einer anderen Darstellung der Function \(V_n\) in Determinantenform gelangt man durch die folgenden Betrachtungen. Da \(V_n\) eine elliptische Function ist, welche nur für \(u=0\) und die congruenten Werthe unendlich gross von der \((n+1)\)\textsuperscript{ten} Ordnung wird, so lässt sie sich nach \Go{de-F19-s2}{§. 2}, \Go{de-F19-s2}{2} auf die Form
\[V_n = H+A_0\wp(u)+A_1\wp'(u)+\cdots+A_{n-1}\wp^{(n-1)}(u)\]
bringen. Weil sie für \(u=v\) verschwindet, ist
\[0 = H+A_0\wp(v)+A_1\wp'(v)+\cdots+A_{n-1}\wp^{(n-1)}(v)\]
und folglich
\[V_n = A_0(\wp(u)-\wp(v))+A_1(\wp'(u)-\wp'(v))+\cdots+A_{n-1}(\wp^{(n-1)}(u)-\wp^{(n-1)}(v)).\]
Da überdies \(V_n\) für unendlich kleine Werthe von \(u-v\) unendlich klein von der \(n\)\textsuperscript{ten} Ordnung wird, so ist
\[0=A\wp^{(\nu)}(v)+A_1\wp^{(\nu+1)}(v)+\cdots+A_{n-1}\wp^{(\nu+n-1)}(v) \qquad (\nu=1, 2, \ldots n-1).\text{\Sic{f187}}\] \NFolio{F19}{164}Endlich ist, weil die Entwickelung von \(V_n\) nach aufsteigenden Potenzen von \(u\) mit \(\frac{1}{u^{n+1}}\) anfängt,
\[A_{n-1} = \frac{(-1)^{n-1}}{n!}.\]
Aus diesen Gleichungen ergiebt sich
\[\left\{\begin{gathered} n!\,\frac{\sigma(v-u)^n\sigma(u+nv)}{\sigma(u)^{n+1}\sigma(v)^n\sigma(nv)}\\ =\begin{vmatrix} \wp(u)-\wp(v) & \wp'(v) & \ldots & \wp^{(n-1)}(v)\\ \wp'(u)-\wp'(v) & \wp''(v) & \ldots & \wp^{(n)}(v)\\ \dots & \dots & \dots & \dots\\ \wp^{(n-1)}(u)-\wp^{(n-1)}(v) & \wp^{(n)}(v) & \ldots & \wp^{(2n-2)}(v) \end{vmatrix}:\begin{vmatrix} \wp'(v) & \ldots & \wp^{(n-1)}(v)\\ \dots & \dots & \dots\\ \wp^{(n-1)}(v) & \ldots & \wp^{(2n-3)}(v) \end{vmatrix}. \end{gathered}\right. \tag{11.}\]
Für den Fall, dass \(v\) der \((n+1)\)\textsuperscript{te} Theil einer Periode ist, ist diese Formel von Herrn \emph{Kiepert} (dieses Journal Bd. 76, S. 35) angegeben worden.

Entwickelt man beide Seiten dieser Gleichung nach Potenzen von \(u-v\), und vergleicht die Coefficienten von \((u-v)^n\), so erhält man
\[-(n!)^2\frac{\sigma(n+1)v}{\sigma(v)^{(n+1)^2}}:\frac{\sigma(nv)}{\sigma(v)^{n^2}}=\begin{vmatrix} \wp'(v) & \ldots & \wp^{(n)}(v)\\ \dots & \dots & \dots\\ \wp^{(n)}(v) & \ldots & \wp^{(2n-1)}(v) \end{vmatrix}:\begin{vmatrix} \wp'(v) & \ldots & \wp^{(n-1)}(v)\\ \dots & \dots & \dots\\ \wp^{(n-1)}(v) & \ldots & \wp^{(2n-3)}(v) \end{vmatrix}.\]
Setzt man in dieser Formel für \(n\) der Reihe nach \(1,\penalty300  2,\penalty300  \ldots n-1\), und multiplicirt die so erhaltenen Gleichungen mit einander, so ergiebt sich (\emph{Kiepert}, l. c. S. 31; vgl. dieses Journal Bd. 83, S. 179)
\[(-1)^{n-1}(1!\,2!\ldots(n-1)!)^2\frac{\sigma(nu)}{\sigma(u)^{n^2}} = \begin{vmatrix} \wp'(u) & \ldots & \wp^{(n-1)}(u)\\ \dots & \dots & \dots\\ \wp^{(n-1)}(u) & \ldots & \wp^{(2n-3)}(u) \end{vmatrix}. \tag{12.}\]

Zwischen den verschiedenen Näherungswerthen des für \(\wp'(u)\) entwickelten Kettenbruches bestehen zahlreiche Relationen, von denen wir die hauptsächlichsten hier zusammenstellen wollen. Zu dem Ende ist es zweckmässig, auch für negative Werthe von \(n\)
\[V_n = \frac{\sigma(v-u)^n\sigma(u+nv)}{\sigma(u)^{n+1}\sigma(v)^n\sigma(nv)} \tag{13.}\]
zu setzen. Aus dieser Definition ergeben sich sofort die Relationen
\[V_{-n-1}(u)=\frac{\varphi_n(v)}{\varphi_{n+1}(v)}V_n(v-u), \tag{14.}\]
\[\FA{q-F19-4-15}\mathopen{}V_n(u)V_{-n}(u) = \wp(u)-\wp(nv). \tag{15.}\]
Nach Formel \Go{de-q-F19-3-4}{(4.)}, \Go{de-F19-s3}{§. 3} ist folglich\FA{q-F19-4-16}
\[V_n(-u) = -(\wp(v)-\wp(u))^nV_{-n}(u). \tag{16.}\] \NFolio{F19}{165}Bedient man sich ferner der Bezeichnung, die wir in \Go{de-F19-s2}{§. 2} eingeführt haben, so erhält man die Formel\FA{q-F19-4-17}
\[\frac{V_mV_n}{V_{m+n}} = P(u, mv, nv). \tag{17.}\]
Da \(V_{-1}=1\) und \(V_1=\wp(u)-\wp(v)\) ist, so folgt hieraus für \(m=\pm 1\)
\[\frac{V_{n+1}}{V_n}=P(u, -v, (n+1)v)=\frac{\wp(u)-\wp(v)}{P(u, v, nv)},\]
und mithin
\[V_n = (\wp(u)-\wp(v))P(u, -v, 2v)P(u, -v, 3v)\ldots P(u, -v, nv), \tag{18.}\]
\[\frac{(\wp(u)-\wp(v))^n}{V_n} = P(u, v, v)P(u, v, 2v)\ldots P(u, v, (n-1)v). \tag{19.}\]

Aus den Formeln \Go{de-q-F19-2-18}{(18.)} und \Go{de-q-F19-2-19}{(19.)}, \Go{de-F19-s2}{§. 2} ergiebt sich, wenn
\[a+a'=b+b'=c+c'=n\]
ist,
\[\left\{\begin{gathered} P(bv, b'v, -cv, -c'v)V_aV_{a'}+P(cv, c'v, -av, -a'v)V_bV_{b'}\\ +P(av, a'v, -bv, -b'v)V_cV_{c'} = 0, \end{gathered}\right. \tag{20.}\]
\[V_aV_{a'}-V_bV_{b'} = P(av, a'v, -bv, -b'v)V_n. \tag{21.}\]
Ersetzt man in der letzten Formel \(n\) durch \(n+m\), so geht sie für \(a=m\), \(a'=n\), \(b=m+n+1\), \(b'=-1\) in\FA{q-F19-4-22}
\[V_mV_n = P(v, mv, nv)V_{m+n}+V_{m+n+1} \tag{22.}\]
über. Es lässt sich also das Product je zweier Functionen \(V_n\) mit positiven Indices als lineare Verbindung solcher Grössen mit constanten Coefficienten darstellen\Fn{Da die Function \(V_n(u)\) nur für \(u=0\) unendlich wird und ihre Entwickelung nach Potenzen von \(u\) mit dem Gliede \(\frac{1}{u^{n+1}}\) anfängt, so lässt sich jede elliptische Function \(\varphi(u)\), die nur für \(u=0\) unendlich gross von der \(\nu\)\textsuperscript{ten} Ordnung wird, auf die Gestalt
\[\varphi(u) = A_0+A_1V_1(u)+\cdots+A_{\nu-1}V_{\nu-1}(u)\]
bringen. Durchläuft \(u\) einen hinreichend kleinen um den Nullpunkt beschriebenen Kreis, so ist für positive Werthe von \(m\) und \(n\)
\[\int V_n(u)V_{-n-1}(u)du=2i\pi,\quad \int V_m(u)V_{-n-1}(u)du=0,\quad (m\gtrless n)\]
und mithin ist
\[2i\pi A_n=\int\varphi(u)V_{-n-1}(u)du,\quad A_0=\varphi(v).\]}. Speciell ergiebt sich für \(m=1\) die Recursionsformel (vgl. \Go{de-F19-s1}{§. 1}, \Go{de-q-F19-1-13}{(13.)})
\[V_{n+1} = -P(v, v, (n-1)v)V_n+(\wp(u)-\wp(v))V_{n-1}. \tag{23.}\] \NFolio{F19}{166}Ersetzt man in der Formel \Go{de-q-F19-4-22}{(22.)} \(n\) durch \(-n\), so erhält man mit Benutzung von \Go{de-q-F19-4-16}{(16.)}
\[-V_m(u)V_n(-u) = (\wp(v)-\wp(u))^n(P(v, mv, -nv)V_{m-n}+V_{m-n+1}), \tag{24.}\]
\[2V_{n+1}(u)V_n(-u)=(\wp(v)-\wp(u))^n\left(\wp'(u)-\wp'(v)-\frac{\wp'(v)-\wp'(nv)}{\wp(v)-\wp(nv)}(\wp(u)-\wp(v))\right). \tag{25.}\]
Nun ist
\[V_n(u)=T_n-\frac{1}{2}\wp'(u)U_n,\quad V_n(-u)=T_n+\frac{1}{2}\wp'(u)U_n;\]
es zerfallen daher die beiden vorangehenden Gleichungen in die folgenden vier:
\[\frac{1}{4}\wp'(u)^2U_mU_n-T_mT_n = (\wp(v)-\wp(u))^n(P(v, mv, -nv)T_{m-n}+T_{m-n+1}), \tag{26.}\]
\[\FA{q-F19-4-27}\mathopen{}T_mU_n-U_mT_n = (\wp(v)-\wp(u))^n(P(v, mv, -nv)U_{m-n}+U_{m-n+1}), \tag{27.}\]
\[\left\{\begin{gathered} 2\left(\frac{1}{4}\wp'(u)^2U_nU_{n+1}-T_nT_{n+1}\right)\\ = (\wp(v)-\wp(u))^n\left(\wp'(v)+\frac{\wp'(v)-\wp'(nv)}{\wp(v)-\wp(nv)}(\wp(u)-\wp(v))\right), \end{gathered}\right. \tag{28.}\]
\[U_nT_{n+1}-U_{n+1}T_n = (\wp(v)-\wp(u))^n. \tag{29.}\]
Aus der Gleichung \Go{de-q-F19-4-27}{(27.)} ergiebt sich
\[\frac{U_{m-n+1}+P(v, mv, -nv)U_{m-n}}{U_{m-n}+P(v, mv, -(n+1)v)U_{m-n-1}} = k_{n+1}+\cfrac{x}{k_{n+2}+\ddots+\cfrac{x}{k_{m-1}}}. \tag{30.}\]
Aus den Formeln \Go{de-q-F19-2-21}{(21.)}, \Go{de-F19-s2}{§. 2} und \Go{de-q-F19-4-17}{(17.)} folgt
\[\frac{V_{m+n}V_{m-n}}{V_m^2}=\frac{\wp(u+mv)-\wp(nv)}{\wp(mv)-\wp(nv)},\quad \frac{V_{2n}}{V_n^2}=\frac{\wp(u+nv)-\wp(nv)}{\wp'(nv)}. \tag{31.}\]
Z. B. ist für \(m=1\) und \(m=-1\)
\[V_{1+n}V_{1-n}=(\wp(u)-\wp(v))^2\frac{\wp(u+v)-\wp(nv)}{\wp(v)-\wp(nv)},\quad V_{n-1}V_{-n-1}=\frac{\wp(u-v)-\wp(nv)}{\wp(v)-\wp(nv)},\]
und mithin ist in Folge der Gleichung \Go{de-q-F19-4-15}{(15.)}
\[\left\{\begin{aligned} \frac{V_{n+1}}{V_{n-1}} &= (\wp(u)-\wp(v))^2\frac{\wp(u+v)-\wp(nv)}{(\wp(u)-\wp(n-1)v)(\wp(v)-\wp(nv))}\\ &= \frac{(\wp(u)-\wp(n+1)v)(\wp(v)-\wp(nv))}{\wp(u-v)-\wp(nv)}. \end{aligned}\right. \tag{32.}\]
Aus diesen Recursionsformeln erhält man die Darstellungen (vgl. \emph{Jacobi}, dieses Journal Bd. 4, S. 190; \emph{Hermite}, dieses Journal Bd. 32, S. 287)
\[\left\{\begin{aligned} V_{2n} &= (\wp(u)-\wp(v))^{2n}\frac{\wp(u+v)-\wp(v)}{\wp'(v)}\prod\limits_{1}^{n-1}\frac{\wp(u+v)-\wp(2\lambda+1)v}{(\wp(v)-\wp(2\lambda+1)v)(\wp(u)-\wp(2\lambda v))}\\ &= -\frac{(\wp(u)-\wp(2v))\wp'(v)}{\wp(u-v)-\wp(v)}\prod\limits_{2}^{n}\frac{(\wp(u)-\wp(2\lambda v))(\wp(v)-\wp(2\lambda-1)v)}{\wp(u-v)-\wp(2\lambda-1)v},\\ V_{2n+1} &= (\wp(u)-\wp(v))^{2n+1}\prod\limits_{1}^{n}\frac{\wp(u+v)-\wp(2\lambda v)}{(\wp(v)-\wp(2\lambda v))(\wp(u)-\wp(2\lambda-1)v)}\\ &= (\wp(u)-\wp(v))\prod\limits_{1}^{n}\frac{(\wp(u)-\wp(2\lambda+1)v)(\wp(v)-\wp(2\lambda v))}{\wp(u-v)-\wp(2\lambda v)}. \end{aligned}\right. \tag{33.}\]

\NFolio{F19}{167}\Head{\SecMark{F19-s5}{§ 5. Ueber den Fall, wo der Kettenbruch periodisch wird}§. 5.}
\Head{Ueber den Fall, wo der Kettenbruch periodisch wird.}
Wir gehen nun dazu über, die Modificationen zu untersuchen, welche die in \Go{de-F19-s3}{§. 3} abgeleitete Kettenbruchentwickelung\FA{q-F19-5-1}
\[\frac{1}{2}\frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}=\frac{1}{2}\frac{\wp''(v)}{\wp'(v)}+\cfrac{\wp(u)-\wp(v)}{\cfrac{\wp'(v)}{\wp(v)-\wp(2v)}+\cfrac{\wp(u)-\wp(v)}{\cfrac{\wp'(v)}{\wp(v)-\wp(3v)}+\ddots+\cfrac{\wp(u)-\wp(v)}{\cfrac{\wp'(v)}{\wp(v)-\wp(\lambda v)}+W_{\lambda}}}} \tag{1.}\]
erfährt, wenn die Grössen \(c_{\mu}\) nicht sämmtlich von Null verschieden sind. Nach Formel \Go{de-q-F19-3-15}{(15.)} \Go{de-F19-s3}{§. 3} kann \(c_m\) nur dann Null sein, wenn \(mv\) eine Periode, d. h. gleich \(2\alpha\omega+2\beta\omega'\) ist, wo \(2\omega\) und \(2\omega'\) zwei Fundamentalperioden von \(\wp(u)\), und \(\alpha\) und \(\beta\) ganze Zahlen sind. Ist\FA{q-F19-5-2}
\[v = \frac{2\omega}{n} \tag{2.}\]
der genaue \(n\)\textsuperscript{te} Theil einer Periode\Fn{Eine Grösse \(v\) heisst ein \emph{genauer} \(n\)\textsuperscript{ter} Theil einer Periode, wenn nicht schon ein kleineres Vielfaches derselben als das \(n\)-fache einer Periode gleich ist. Nennt man eine Periode eine Fundamentalperiode, wenn kein Bruchtheil derselben gleich einer Periode ist, so ist jeder genaue \(n\)\textsuperscript{te} Theil einer Periode dem \(n\)\textsuperscript{ten} Theile einer Fundamentalperiode \(2\omega\) congruent, wie leicht aus dem Satze folgt: Wenn die Zahlen \(a\), \(b\), \(n\) keinen Divisor gemeinsam haben, so giebt es zwei den Zahlen \(a\), \(b \pmod{n}\) congruente Zahlen, die schon unter sich keinen Divisor gemeinsam haben. (Vgl. p. 111 dieses Bandes.)}, so ist mithin \(c_m\) stets und nur dann Null, wenn \(m\) durch \(n\) theilbar ist, und dann sind \(c_{m-1}\) und \(c_{m+1}\) von Null verschieden. In diesem Falle ist nach Formel \Go{de-q-F19-3-8}{(8.)}, \Go{de-F19-s3}{§. 3} \(W_{\lambda}=W_{\mu}\), falls \(\lambda\equiv\mu \pmod{n}\) ist, und nach Formel \Go{de-q-F19-3-11}{(11.)}, \Go{de-F19-s3}{§. 3} \(k_{\lambda}=k_{\mu}\), falls \(\lambda\equiv\pm\mu \pmod{n}\) ist. Die in \Go{de-F19-s1}{§. 1} für \(c_m=0\) zwischen \(W_{m-1}\)\Sic{f188} und \(W_{m+1}=W_1\) abgeleitete Relation kann man hier einfacher in folgender Weise erhalten. Da
\[\begin{aligned} W_1(u)&=\frac{1}{2}\frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}-\frac{1}{2}\frac{\wp''(v)}{\wp'(v)} &&=\frac{\sigma(u-v)\sigma(u+2v)}{\sigma(u)\sigma(u+v)\sigma(2v)},\\ W_{m-2}(u)&=\frac{\sigma(u-v)\sigma(u+(m-1)v)\sigma(m-2)v}{\sigma(u)\sigma(v)\sigma(u+(m-2)v)\sigma(m-1)v} &&=\frac{\sigma(u-v)^2\sigma(2v)}{\sigma(u)\sigma(v)^2\sigma(u-2v)} \end{aligned}\]
ist, so ist\FA{q-F19-5-3}
\[W_1(-u)W_{m-2}(u)=\frac{\sigma(u+v)\sigma(u-v)}{\sigma(u)^2\sigma(v)^2}=\wp(v)-\wp(u)=-x. \tag{3.}\] \NFolio{F19}{168}Setzt man ferner
\[k = \frac{1}{2}\frac{\wp'(v)}{\wp(u)-\wp(v)}+\frac{1}{2}\frac{\wp''(v)}{\wp'(v)}, \tag{4.}\]
so ist
\[k+W_1(u) = \frac{1}{2}\frac{\wp'(u)}{\wp(u)-\wp(v)}.\]
Vertauscht man hier \(u\) mit \(-u\) und addirt die neue Formel zur ursprünglichen, so erhält man
\[2k+W_1(u)+W_1(-u) = 0\]
und folglich nach \Go{de-q-F19-5-3}{(3.)}
\[W_{m-2} = \frac{x}{2k+W_{m+1}}, \tag{5.}\]
also\FA{q-F19-5-6}
\[\frac{1}{2}\frac{\wp'(u)}{\wp(u)-\wp(v)} = k+\cfrac{x}{k_2+\ddots+\cfrac{x}{k_{n-2}+\cfrac{x}{2k+\cfrac{x}{k_2+\cdots}}}} \tag{6.}\]
oder
\[\frac{1}{2}\frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}=\frac{1}{2}k'_1+\cfrac{x}{k_2+\ddots+\cfrac{x}{k_{n-2}+\cfrac{x^2}{k'_{n-1}+\cfrac{x}{k_n+\cfrac{1}{k'_{n+1}+\cfrac{x}{k_{n+2}+\cdots}}}}}}, \tag{7.}\]
wenn man, falls \(m\) durch \(n\) theilbar ist,
\[k'_{m-1}=\wp'(v),\quad k_m=0,\quad k'_{m+1}=\frac{\wp''(v)}{\wp'(v)} \tag{8.}\]
setzt. Speciell ist für \(n=3\)
\[\frac{1}{2}\frac{\wp'(u)}{\wp(u)-\wp(v)}=k+\cfrac{x}{2k+\cfrac{x}{2k+\cdots}}=\sqrt{k^2+x}.\]
Mit Hülfe der Formel
\[\sigma(u+2\alpha\omega+2\beta\omega') = (-1)^{\alpha\beta+\alpha+\beta}e^{2(\alpha\eta+\beta\eta')(u+\alpha\omega+\beta\omega')}\sigma(u) \tag{9.}\]
ergiebt sich aus der Gleichung \Go{de-q-F19-3-2}{(2.)}, \Go{de-F19-s3}{§. 3} unter der Annahme \Go{de-q-F19-5-2}{(2.)}\FA{q-F19-5-10}
\[V_{n-1}=\left(\frac{\sigma(v-u)}{\sigma(u)\sigma(v)}e^{\frac{2\eta u}{n}}\right)^n,\quad V_{\mu n+\nu} = V_{n-1}^{\mu}V_{\nu}. \tag{10.}\]
Damit der Kettenbruch \Go{de-q-F19-5-1}{(1.)} convergent sei, ist nothwendig und hinreichend, dass sich \(\frac{T_{\lambda}}{U_{\lambda}}-y=\frac{V_{\lambda}}{U_{\lambda}}\) oder nach Formel \Go{de-q-F19-3-6}{(6.)}, \Go{de-F19-s3}{§. 3} \(\frac{V_{\lambda}(u)}{V_{\lambda}(-u)-V_{\lambda}(u)}\) bei \NFolio{F19}{169}wachsendem \(\lambda\) der Grenze Null nähert, oder dass
\[\lim\frac{V_{\lambda}(u)}{V_{\lambda}(-u)}=0 \quad\text{oder}\quad \lim\left(\frac{\sigma(v-u)}{\sigma(v+u)}\right)^{\lambda}\frac{\sigma(\lambda v+u)}{\sigma(\lambda v-u)}=0\]
ist. Unter der Voraussetzung \Go{de-q-F19-5-2}{(2.)} reducirt sich diese Bedingung mit Hülfe der Formel \Go{de-q-F19-5-10}{(10.)} darauf, dass\FA{q-F19-5-11}
\[\frac{V_{n-1}(u)}{V_{n-1}(-u)} = \frac{T_{n-1}-\frac{1}{2}\wp'(u)U_{n-1}}{T_{n-1}+\frac{1}{2}\wp'(u)U_{n-1}} \tag{11.}\]
dem absoluten Werthe nach kleiner als 1 ist. Ist dieser Quotient für einen bestimmten Werth \(u=u'\) grösser als 1, so ist er für \(u=-u'\) kleiner als 1. Da nun die Elemente des für \(\wp'(u)\) erhaltenen Kettenbruchs nur von \(s=\wp(u)\) abhängen, und da \(\wp(u)\) eine gerade und \(\wp'(u)\) eine ungerade Function ist, so ist folglich der Kettenbruch \Go{de-q-F19-5-6}{(6.)} für alle Werthe von \(s\) convergent, für welche der Quotient \Go{de-q-F19-5-11}{(11.)} nicht dem absoluten Werthe nach gleich 1 ist, und zwar ist er gleich demjenigen der beiden Werthe der Quadratwurzel\FA{q-F19-5-12}
\[\frac{1}{2}\wp'(u)=\frac{1}{2}\sqrt{4s^3-g_2s-g_3}=\sqrt{(s-e_1)(s-e_2)(s-e_3)}, \tag{12.}\]
welcher dem bestimmten Näherungsbruche \(\frac{T_{n-1}}{U_{n-1}}\) näher liegt, als der andere. Da der Ausdruck \Go{de-q-F19-5-11}{(11.)} eine rationale Function von \(s\) und der Quadratwurzel \Go{de-q-F19-5-12}{(12.)} ist, so bilden die Werthe, für welche er dem absoluten Betrage nach gleich 1 ist, einen Zweig einer algebraischen Curve, auf welcher die Stellen \(e_1\), \(e_2\), \(e_3\) und der unendlich ferne Punkt liegen.

\Head{\SecMark{F19-s6}{§ 6. Die umgekehrte Transformation der elliptischen Functionen}§. 6.}
\Head{Die umgekehrte Transformation der elliptischen Functionen.}
Die berühmte \emph{Jacobi}sche Formel für die umgekehrte Transformation \(n\)\textsuperscript{ten} Grades der elliptischen Functionen (dieses Journal Bd. 4, S. 190) ist von Herrn \emph{Hermite} (dieses Journal Bd. 32, S. 287) und neuerdings von Herrn \emph{Kiepert} (dieses Journal Bd. 76, S. 40) abgeleitet worden. Wir reproduciren hier kurz die letztere Darstellung, legen aber zur Vereinfachung der Constantenbestimmungen statt der Function \(\frac{\sigma'}{\sigma}(u)\) die Function
\[\psi(u)=\psi(u;\,\omega, \omega')=\frac{\sigma'}{\sigma}(u;\,\omega, \omega')-\frac{\eta'u}{\omega'} \tag{1.}\]
zu Grunde. Dieselbe wird nur für die Werthe \(w=2\alpha\omega+2\beta\omega'\) unendlich gross von der ersten Ordnung, und ihre Entwickelung nach Potenzen von \NFolio{F19}{170}\(u-w\) beginnt mit \(\frac{1}{u-w}\). Sie ist nicht, wie \(\frac{\sigma'}{\sigma}(u)\) in Bezug auf \(\omega\) und \(\omega'\) symmetrisch, sondern hat die Periode \(2\omega'\),\FA{q-F19-6-2}
\[\psi(u+2\omega') = \psi(u). \tag{2.}\]
Setzt man ferner
\[R_{\nu}(u)=\frac{\sigma\left(u+\frac{2\nu\omega}{n}\right)}{\sigma(u)\sigma\left(\frac{2\nu\omega}{n}\right)}e^{-\frac{2\nu\eta u}{n}}, \qquad (\nu=1, 2, \ldots n-1), \tag{3.}\]
so ist
\[R_{\nu}(u+2\omega)=R_{\nu}(u),\quad R_{\nu}(u+2\omega')=\varrho^{-\nu}R_{\nu}(u),\quad \varrho=e^{\frac{2\pi i}{n}}. \tag{4.}\]
Die Function \(R_{\nu}(u)\) hat also die Perioden \(2\omega\) und \(2n\omega'\); sie wird ferner nur für die \(n\) Werthe
\[u=2\mu\omega' \qquad (\mu=0, 1, \ldots n-1) \tag{5.}\]
und die \(\pmod{2\omega, 2n\omega'}\) congruenten Werthe unendlich gross von der ersten Ordnung. Setzt man also
\[\bar{\wp}(u)=\wp(u;\,\omega, n\omega'),\quad \frac{\overline{\sigma'}}{\sigma}(u)=\frac{\sigma'}{\sigma}(u;\,\omega, n\omega'),\quad \bar{\psi}(u)=\psi(u;\,\omega, n\omega'), \tag{6.}\]
so ist nach \Go{de-F19-s2}{§. 2}, \Go{de-F19-s2}{2}
\[R_{\nu}(u)=A+\sum A_{\mu}\frac{\overline{\sigma'}}{\sigma}(u-2\mu\omega'),\quad \sum A_{\mu}=0\]
und folglich
\[R_{\nu}(u) = B+\sum A_{\mu}\bar{\psi}(u-2\mu\omega'),\]
wo zufolge der Formel \Go{de-q-F19-6-2}{(2.)} \(\mu\) statt der Zahlen \(0,\penalty300  1,\penalty300  \ldots n-1\) irgend ein vollständiges Restsystem \(\pmod{n}\) durchlaufen kann. Durch Vergleichung der Coefficienten von \(\frac{1}{u}\) ergiebt sich \(A_0=1\). Vermehrt man ferner \(u\) um \(2\omega'\), so erhält man
\[\varrho^{-\nu}(B+\sum A_{\mu}\bar{\psi}(u-2\mu\omega')=B+\sum A_{\mu}\psi(u+2\omega'-2\mu\omega')=B+\sum A_{\mu+1}\psi(u-2\mu\omega'),\text{\Sic{f189}\Sic{f190}\Sic{f191}}\]
und mithin
\[B=0,\quad A_{\mu+1}=\varrho^{-\nu}A_{\mu},\]
und folglich\FA{q-F19-6-7}
\[R_{\nu}(u) = \sum\limits_{\mu}\varrho^{-\mu\nu}\bar{\psi}(u-2\mu\omega'). \tag{7.}\]
In der nämlichen Weise findet man die Relation
\[\wp(u) = -C+\sum\bar{\wp}(u-2\mu\omega'),\]
und daraus durch Integration
\[\frac{\sigma'}{\sigma}(u) = Cu+D+\sum\frac{\overline{\sigma'}}{\sigma}(u-2\mu\omega').\] \NFolio{F19}{171}Folglich ist
\[\psi(u) = Au+B+\sum\bar{\psi}(u-2\mu\omega').\]
Zufolge der Relation
\[\bar{\psi}(-u-2\mu\omega')=-\bar{\psi}(u+2\mu\omega')=-\bar{\psi}(u-2(n-\mu)\omega')\]
wechselt die in dieser Formel vorkommende Summe ihr Zeichen, wenn \(u\) in \(-u\) übergeht, und da dasselbe mit \(\psi(u)\) und \(u\) der Fall ist, so muss \(B=0\) sein. Da ferner \(\psi(u)\) und \(\bar{\psi}(u)\) die Periode \(2n\omega'\) haben, so findet man, indem man \(u\) um \(2n\omega'\) vermehrt, dass auch \(A=0\) ist. Mithin ist\FA{q-F19-6-8}
\[\psi(u) = \sum\bar{\psi}(u-2\mu\omega'). \tag{8.}\]
Durch Auflösung der \(n\) Gleichungen \Go{de-q-F19-6-7}{(7.)} und \Go{de-q-F19-6-8}{(8.)} ergiebt sich nun die gesuchte Formel\FA{q-F19-6-9}
\[n\bar{\psi}(u-2\mu\omega') = \psi(u)+\sum\limits_{\nu}\varrho^{\mu\nu}R_{\nu}(u). \tag{9.}\]
Setzt man
\[v = \frac{2\omega}{n}, \tag{10.}\]
so ist der Gleichung \Go{de-q-F19-5-10}{(10.)}, \Go{de-F19-s5}{§. 5} zufolge
\[R=R_{n-1}(u)=\frac{\sigma(v-u)}{\sigma(u)\sigma(v)}e^{\frac{2\eta u}{n}}, \tag{11.}\]
und mithin nach Formel
\[\left\{\begin{aligned} V_{n-1}&=R^n, & V_{\nu}&=R_{\nu}R^{\nu},\\ R&=V_{n-1}^{\frac{1}{n}}, & R_{\nu}&=V_{\nu}R^{-\nu}. \end{aligned}\right. \tag{12.}\]
Demnach ist
\[n\bar{\psi}(u-2\mu\omega') = \psi(u)+\sum\limits_{\nu}\varrho^{\mu\nu}V_{\nu}R^{-\nu}, \tag{13.}\]
wo \(V_{\nu}=T_{\nu}-\frac{1}{2}\wp'(u)U_{\nu}\) eine ganze Function von \(\wp(u)=s\) und \(\wp'(u)=\sqrt{4s^3-g_2s-g_3}\) und \(R\) die \(n\)\textsuperscript{te} Wurzel aus einer ganzen Function dieser Grössen ist. Anstatt die verschiedenen \(n\)\textsuperscript{ten} Wurzeln \(R_{\nu}\), welche in die Formel \Go{de-q-F19-6-9}{(9.)} eingehen, durch eine unter ihnen rational auszudrücken, kann man auch die \(n-1\) Functionen \(R_{\nu}\) in der Umgebung der Stelle \(s=\infty\) simultan definiren. \(R_{\nu}^n=S_{\nu}\) ist nämlich eine ganze Function von \(s\) und \(\sqrt{4s^3-g_2s-g_3}\), deren Entwickelung nach absteigenden Potenzen von \(t=-\frac{\sqrt{4s^3-g_2s-g_3}}{2s}\) mit \(t^n\) anfängt; mithin beginnt die Entwickelung von \(S_{\nu}^{\frac{1}{n}}\) mit \(\varrho_{\nu}t\), wo \(\varrho_{\nu}\) eine \(n\)\textsuperscript{te} Wurzel der Einheit ist. Damit nun der Ausdruck \(\sum S_{\nu}^{\frac{1}{n}}\) gleich einem der \(n\) Werthe \(n\bar{\psi}(u-2\mu\omega')-\psi(u)\) sei, muss \(\varrho_{\nu}=\varrho_1^{\nu}\) sein.

\NFolio{F19}{172}Aus den in \Go{de-F19-s4}{§. 4} zwischen den Functionen \(V_{\nu}\) entwickelten Relationen ergeben sich ebenso viele Beziehungen zwischen den Wurzeln \(R_{\nu}\):
\[R_{\nu}(u)R_{\nu}(-u)=\wp(\nu v)-\wp(u),\quad R_{\nu}(u)R_{n-\nu}(u)=\wp(u)-\wp(\nu v), \tag{14.}\]
\[R_{\nu}(-u) = -R_{n-\nu}(u), \tag{15.}\]
\[\frac{R_{\alpha}R_{\beta}}{R_{\alpha+\beta}} = P(u, \alpha v, \beta v), \tag{16.}\]
\[\FA{q-F19-6-17}\mathopen{}R_{\alpha}R_{\beta} = P(v, \alpha v, \beta v)R_{\alpha+\beta}+RR_{\alpha+\beta+1}, \tag{17.}\]
\[\FA{q-F19-6-18}\mathopen{}R_{\alpha}R_{\beta} = \left(\frac{\sigma'}{\sigma}(\alpha v)-\frac{2\alpha\eta}{n}+\frac{\sigma'}{\sigma}(\beta v)-\frac{2\beta\eta}{n}\right)R_{\alpha+\beta}-\frac{dR_{\alpha+\beta}}{du}, \tag{18.}\]
\[RR_{\alpha+1} = \left(\frac{\sigma'}{\sigma}(\alpha+1)v-\frac{\sigma'}{\sigma}(v)-\frac{2\alpha\eta}{n}\right)R_{\alpha}-\frac{dR_{\alpha}}{du}. \tag{19.}\]
Die Formel \Go{de-q-F19-6-17}{(17.)} wird illusorisch, wenn \(\alpha+\beta=n\) oder \(n-1\) ist, die Formel \Go{de-q-F19-6-18}{(18.)} nur, wenn \(\alpha+\beta=n\) ist. Ist endlich
\[\alpha+\alpha'=\beta+\beta'=\gamma+\gamma'=\nu,\]
so ist
\[\left\{\begin{gathered} P(\beta v, \beta'v, -\gamma v, -\gamma'v)R_{\alpha}R_{\alpha'}+P(\gamma v, \gamma'v, -\alpha v, -\alpha'v)R_{\beta}R_{\beta'}\\ +P(\alpha v, \alpha'v, -\beta v, -\beta'v)R_{\gamma}R_{\gamma'}=0, \end{gathered}\right. \tag{20.}\]
\[R_{\alpha}R_{\alpha'}-R_{\beta}R_{\beta'} = P(\alpha v, \alpha'v, -\beta v, -\beta'v)R_{\nu}. \tag{21.}\]

\Head{\SecMark{F19-s7}{§ 7. Transformation der Kettenbruchentwickelung durch Einführung neuer Variabeln}§. 7.}
\Head{Transformation der Kettenbruchentwickelung durch Einführung neuer Variabeln.}
Zwischen den Variabeln \(s=\wp(u)\) und \(t=\wp'(u)\) besteht die Gleichung \(t^2=4s^3-g_2s-g_3\). Damit sich nun zwei durch eine algebraische Gleichung \(f(x, y)=0\) mit einander verbundene Grössen \(x\), \(y\) (bei passender Wahl der Invarianten \(g_2\) und \(g_3\)) rational durch \(s\), \(t\) und umgekehrt \(s\), \(t\) rational durch \(x\), \(y\) ausdrücken lassen, ist bekanntlich nothwendig und hinreichend, dass das Geschlecht der Gleichung \(f(x, y)=0\) gleich Eins ist. Ist diese Bedingung erfüllt, so kann man eine rationale Function \(H(x,\penalty300  y;\,x',\penalty300  y')\) von \(x\), \(y\) bilden, welche nur für zwei Werthepaare \(x'\), \(y'\) und \(x_0\), \(y_0\) unendlich gross von der ersten Ordnung wird (von diesen Werthepaaren werden wir \(x_0\), \(y_0\) als constant, \(x'\), \(y'\) aber als variabel betrachten)\Fn{Die im Folgenden benutzten Sätze sind den Vorlesungen des Herrn \emph{Weierstrass} über \emph{Abel}sche Functionen entnommen.}. Fügt man noch hinzu, dass diese Function für das Werthepaar \(a\), \(b\) verschwindet, und dass ihre Entwickelung nach aufsteigenden Potenzen von \(x-x'\) mit \(\frac{1}{x'-x}\) anfangen soll, so ist sie durch diese Bedingungen vollständig bestimmt, also \NFolio{F19}{173}auch in Bezug auf \(x'\), \(y'\) rational. Ist \(t\) eine rationale Function von \(x\), \(y\), welche in der Umgebung des Werthepaares \(x_0\), \(y_0\) unendlich klein von der ersten Ordnung wird, so lassen sich \(x\) und \(y\), also auch jede rationale Function von \(x\), \(y\), nach aufsteigenden Potenzen von \(t\) in Reihen entwickeln, welche nur ganze Potenzen enthalten. Beginnt die Entwickelung von \(H(x,\penalty300  y;\,x',\penalty300  y')\) mit \(H(x', y')t^{-1}\), so lässt sich zeigen, dass\FA{q-F19-7-1}
\[u=\int_{(x_0, y_0)}^{(x, y)}H(x, y)dx \tag{1.}\]
das Integral erster Gattung ist, und dass die Entwickelung desselben nach Potenzen von \(t\) mit \(t\) selbst anfängt. Wählt man diese Grösse \(u\) als Argument der elliptischen Function \(\wp(u,\penalty300  g_2,\penalty300  g_3)\), so kann man deren Invarianten \(g_2\) und \(g_3\), und zwar nur auf eine Weise, so bestimmen, dass sich \(x\), \(y\) rational durch \(s\), \(t\) und diese rational durch \(x\), \(y\) ausdrücken lassen.

Vermöge dieser wechselseitigen Beziehung mögen den Werthen:
\[u,\quad u',\quad v,\quad 0,\quad -nv\]
die Werthepaare
\[x, y,\quad x', y',\quad a, b,\quad x_0, y_0,\quad x_n, y_n\]
entsprechen; dann sind \(x_n\), \(y_n\) rational durch \(\wp(nv)\), \(\wp'(nv)\), diese rational durch \(\wp(v)\), \(\wp'(v)\), und diese wiederum rational durch \(a\), \(b\) ausdrückbar, und folglich sind \(x_n\), \(y_n\) rationale Functionen von \(a\), \(b\) (und \(x_0\), \(y_0\)). Ferner wird \(H(x,\penalty300  y;\,x',\penalty300  y')\) eine elliptische Function, für welche man mit Hülfe ihrer charakteristischen Eigenschaften den Ausdruck\FA{q-F19-7-2}
\[\frac{H(x, y;\,x', y')}{H(x', y')}=\frac{\sigma'}{\sigma}(u)-\frac{\sigma'}{\sigma}(u-u')-\frac{\sigma'}{\sigma}v+\frac{\sigma'}{\sigma}(v-u')=P(u, -v, v-u') \tag{2.}\]
erhält. Aus der Formel \Go{de-q-F19-3-8}{(8.)}, \Go{de-F19-s3}{§. 3} ergiebt sich demnach\FA{q-F19-7-3}
\[W_n = -\frac{H(x, y;\,x_n, y_n)}{H(x_n, y_n)}, \tag{3.}\]
und folglich nach Gleichung \Go{de-q-F19-3-11}{(11.)}, \Go{de-F19-s3}{§. 3}
\[k_n=\frac{H(x_1, y_1;\,x_n, y_n)}{H(x_n, y_n)},\quad k_1=\left[\frac{H(x, y;\,x_1, y_1)}{H(x_1, y_1)}\right]_{u_0}. \tag{4.}\]

In der Entwickelung der rechten Seite der Gleichung \Go{de-q-F19-7-2}{(2.)} nach Potenzen von \(u'\) ist der Coefficient von \(u'\) gleich \(-(\wp(u)-\wp(v))=-V_1\); indem man mit Benutzung der Gleichung \Go{de-q-F19-7-1}{(1.)} auch die linke Seite nach Potenzen von \(u'\) entwickelt, erhält man also \(V_1\) rational durch \(x\), \(y\) ausgedrückt. Ist z. B. das Werthepaar \(x_0\), \(y_0\) nicht singulär, und bedeutet \NFolio{F19}{174}\(H'(x,\penalty300  y;\,x',\penalty300  y')\) die Ableitung von \(H(x,\penalty300  y;\,x',\penalty300  y')\) nach \(x'\), so wird
\[V_1=\wp(u)-\wp(v)=-\frac{H'(x, y;\,x_0, y_0)}{H(x_0, y_0)^2}. \tag{5.}\]
Nachdem \(V_1\) bestimmt ist, findet man nach Formel \Go{de-q-F19-7-3}{(3.)} für \(V_n\) den Ausdruck
\[V_n = V_1\prod\limits_{1}^{n-1}{}_{\nu}\frac{H(x, y;\,x_{\nu}, y_{\nu})}{H(x_{\nu}, y_{\nu})}. \tag{6.}\]

Wir wenden jetzt die vorigen Entwickelungen auf den Fall an, wo die Gleichung zwischen \(x\) und \(y\) die Form
\[y^2=Ax^4+4Bx^3+6Cx^2+4Dx+E=F(x)\]
hat. Dann ist
\[H(x, y;\,x', y') = -\frac{1}{2y'}\left(\frac{y+y'}{x-x'}-\frac{y+y_0}{x-x_0}-\frac{b+y'}{a-x'}+\frac{b+y_0}{a-x_0}\right). \tag{7.}\]
Für \(t=\frac{2(x-x_0)}{y+y_0}\) wird \(H(x', y')=\frac{1}{y'}\) und mithin
\[u = \int_{(x_0, y_0)}^{(x, y)}\frac{dx}{y}. \tag{8.}\]
Die Invarianten dieses Integrales sind
\[g_2=AE-4BD+3C^2,\quad g_3=ACE+2BCD-AD^2-C^3-EB^2. \tag{9.}\]
Aus den obigen allgemeinen Formeln ergiebt sich also für diesen Fall, wenn zunächst \(x_0\) nicht eine Wurzel der Gleichung \(F(x)=0\) ist,
\[\left\{\begin{aligned} W_n &= \frac{1}{2}\left(\frac{y+y_n}{x-x_n}-\frac{y+y_0}{x-x_0}-\frac{b+y_n}{a-x_n}+\frac{b+y_0}{a-x_0}\right),\\ k_n &= -\frac{1}{2}\left(\frac{y_1+y_n}{x_1-x_n}-\frac{y_1+y_0}{x_1-x_0}-\frac{b+y_n}{a-x_n}+\frac{b+y_0}{a-x_0}\right),\\ k_1 &= -\frac{1}{2}\left(\qquad -\frac{y_1+y_0}{x_1-x_0}-\frac{b+y_1}{a-x_1}+\frac{b+y_0}{a-x_0}\right),\\ \wp(u)-\wp(v) &= \frac{1}{2}y_0\left(\frac{y+y_0}{(x-x_0)^2}-\frac{b+y_0}{(a-x_0)^2}\right)+\frac{1}{4}F'(x_0)\left(\frac{1}{x-x_0}-\frac{1}{a-x_0}\right). \end{aligned}\right. \tag{10.}\]
Ist aber \(x_0\) eine Wurzel der Gleichung \(F(x)=0\), so ist \(x\) eine gerade und \(y\) eine ungerade Function von \(u\); folglich ist \(x_1=a\), \(y_1=-b\) und daher
\[\left\{\begin{aligned} W_n &= \frac{1}{2}\left(\frac{y+y_n}{x-x_n}-\frac{y}{x-x_0}-\frac{b+y_n}{a-x_n}+\frac{b}{a-x_0}\right),\\ W_1 &= \frac{1}{2}\left(\frac{y-b}{x-a}-\frac{y}{x-x_0}-\frac{db}{da}+\frac{b}{a-x_0}\right),\\ k_n &= \frac{b}{a-x_n}-\frac{b}{a-x_0},\quad k_1 = \frac{1}{2}\frac{db}{da}-\frac{b}{a-x_0},\\ \wp(u)-\wp(v) &= \frac{1}{4}F'(x_0)\left(\frac{1}{x-x_0}-\frac{1}{a-x_0}\right). \end{aligned}\right. \tag{11.}\] \NFolio{F19}{175}Entwickelt man in diesen Formeln \(b\) nach absteigenden Potenzen von \(a\):
\[b = \sqrt{A}\,a^2+\frac{2B}{\sqrt{A}}a+\cdots\]
und lässt hierauf \(a\) unendlich gross werden, so erhält man
\[\left\{\begin{aligned} W_n &= \frac{1}{2}\left(\frac{y+y_n}{x-x_n}-\frac{y}{x-x_0}-\sqrt{A}(x_n-x_0)\right),\\ W_1 &= \frac{1}{2}\left(\sqrt{A}(x+x_0)+\frac{2B}{\sqrt{A}}-\frac{y}{x-x_0}\right),\\ k_n &= \sqrt{A}(x_n-x_0),\quad k_1 = -\frac{B}{\sqrt{A}}-\sqrt{A}\,x_0,\\ \wp(u)-\wp(v) &= \frac{1}{4}\frac{F'(x_0)}{x-x_0}. \end{aligned}\right. \tag{12.}\]

Ist speciell \(\sqrt{A}=1\), \(D=1\), \(E=0\), \(x_0=0\), so ergiebt sich die Kettenbruchentwickelung
\[\frac{1}{2x}\sqrt{x^4+4Bx^3+6Cx^2+4x} = \frac{1}{2}x+B-\cfrac{1:x}{k_2+\cfrac{1:x}{k_3+\ddots+\cfrac{1:x}{k_n+W_n}}}, \tag{13.}\]
in welcher \(k_n=x_n\) durch die Gleichung
\[\int_0^{k_n}\frac{dx}{y} = n\int_0^{\infty}\frac{dx}{y} \tag{14.}\]
bestimmt ist. Ist \(V_n\) der \(n\)\textsuperscript{te} Rest dieses Kettenbruches, so ist
\[xV_{n+1} = k_nxV_n+V_{n-1}.\]
Setzt man in dieser Relation für \(n\) der Reihe nach \(n+1\), \(n\), \(n-1\), und eliminirt aus den drei so erhaltenen Gleichungen \(V_{n+1}\) und \(V_{n-1}\), so erhält man (vgl. \emph{Möbius}, dieses Journal Bd. 6, S. 228)
\[k_{n-1}x^2V_{n+2} = (k_{n-1}k_nk_{n+1}x+k_{n-1}+k_{n+1})xV_n-k_{n+1}V_{n-2}\]
oder
\[x\frac{V_n}{V_{n-2}} = \cfrac{k_{n+1}}{(k_{n-1}k_nk_{n+1}x+k_{n-1}+k_{n+1})-k_{n-1}x\cfrac{V_{n+2}}{V_n}}.\]
Ferner ist
\[x\frac{V_3}{V_1}=k_2x\frac{V_2}{V_1}+1=k_2\left(\frac{1}{2}y-\frac{1}{2}x^2-Bx+\frac{1}{k_2}\right)\]
und, wie sich aus der Reihenentwickelung von \(y\) leicht ergiebt,
\[\frac{1}{k_2} = B^2-\frac{3}{2}C.\] \NFolio{F19}{176}Daher ist
\[\left\{\begin{gathered} \sqrt{x^4+4Bx^3+6Cx^2+4x}-(x^2+2Bx+3C-2B^2)\\ =\cfrac{2k_4:k_2}{(k_2k_3k_4x+k_2+k_4)-\cfrac{k_2k_6}{k_4k_5k_6x+k_4+k_6-\cfrac{k_4k_8}{k_6k_7k_8x+k_6+k_8-\ddots}}}\\ \ddots-\cfrac{k_{2n-4}k_{2n}}{k_{2n-2}k_{2n-1}k_{2n}x+k_{2n-2}+k_{2n}-k_{2n-2}x\cfrac{V_{2n+1}}{V_{2n-1}}}, \end{gathered}\right. \tag{15.}\]
wo
\[x\frac{V_{2n+1}}{V_{2n-1}}=-k_{2n}xW_{2n}+1=1-\frac{1}{2}k_{2n}\left(\frac{k_{2n}y}{x-k_{2n}}-k_{2n}x+\frac{y_{2n}x}{x-k_{2n}}\right)\text{\Sic{f192}\Sic{f193}}\]
ist. Dies ist der Kettenbruch, welchen \emph{Jacobi} in diesem Journal, Bd. 7, S. 41 angegeben hat.

\Head{\SecMark{F19-s8}{§ 8. Ueber Interpolation durch rationale Functionen}§. 8.}
\Head{Ueber Interpolation durch rationale Functionen.}
Ist \(y\) eine Function der Variabeln \(x\), und ist \(y_{\lambda}\) ihr Werth für \(x=x_{\lambda}\), so kann man im Allgemeinen eine, aber nie mehr als eine rationale Function
\[\frac{T}{U} = \frac{t_0+t_1x+\cdots+t_mx^m}{u_0+u_1x+\cdots+u_{n-1}x^{n-1}} \tag{1.}\]
bestimmen, deren Zähler vom \(m\)\textsuperscript{ten} und deren Nenner vom \((n-1)\)\textsuperscript{ten} Grade ist, und welche für \(x=x_1,\penalty300  x_2,\penalty300  \ldots x_{m+n}\) der Reihe nach die Werthe \(y_1,\penalty300  y_2,\penalty300  \ldots y_{m+n}\) annimmt. Zur Bestimmung der \(m+n+1\) Coefficienten von \(T\) und \(U\) dienen die \(m+n\) homogenen linearen Gleichungen\FA{q-F19-8-2}
\[t_0+t_1x_{\lambda}+\cdots+t_mx_{\lambda}^m=y_{\lambda}(u_0+u_1x_{\lambda}+\cdots+u_{n-1}x_{\lambda}^{n-1}) \qquad (\lambda=1, 2, \ldots m+n). \tag{2.}\]
Wenn \(y\) keine rationale Function von \(x\) ist, so sind in diesem Gleichungssystem für unbestimmte Werthe der Grössen \(x_{\lambda}\) alle Determinanten aller Grade von Null verschieden. Denn wäre \(D\) eine verschwindende Determinante niedrigsten Grades, so erhielte man, indem man \(D\) nach den Elementen einer Zeile entwickelte, eine Gleichung von der Form\FA{q-F19-8-3}
\[A_{\alpha}x_{\lambda}^{\alpha}+\cdots+A_{\beta}x_{\lambda}^{\beta} = 0 \tag{3.}\]
oder von der Form\FA{q-F19-8-4}
\[A_{\alpha}x_{\lambda}^{\alpha}+\cdots+A_{\beta}x_{\lambda}^{\beta} = y_{\lambda}(B_{\gamma}x_{\lambda}^{\gamma}+\cdots+B_{\delta}x_{\lambda}^{\delta}). \tag{4.}\]
In derselben sind \(A_{\alpha}\ldots A_{\beta}\), \(B_{\gamma}\ldots B_{\delta}\) Determinanten niedrigeren Grades als \(D\), also von Null verschieden. Da sie ferner von \(x_{\lambda}\) unabhängig sind, so \NFolio{F19}{177}kann man, ohne die Veränderlichkeit von \(x_{\lambda}\) zu beschränken, den in ihnen vorkommenden Variabeln bestimmte Werthe ertheilen, für welche keiner jener Coefficienten verschwindet. Die Gleichung \Go{de-q-F19-8-3}{(3.)} könnte dann nur für specielle Werthe von \(x_{\lambda}\) bestehen, die Gleichung \Go{de-q-F19-8-4}{(4.)} nur dann für alle Werthe von \(x_{\lambda}\), wenn \(y\) eine rationale Function von \(x\) wäre. --- Ferner kann \(U\) für \(x=x_{\lambda}\) nicht verschwinden. Denn sonst würde zufolge der Gleichungen \Go{de-q-F19-8-2}{(2.)} auch \(T\) für denselben Werth Null sein, also eine dieser \(m+n\) Gleichungen in zwei zerfallen. Man erhielte daher \(m+n+1\) Gleichungen zwischen ebenso vielen Unbekannten, und folglich müsste die Determinante dieser Gleichungen verschwinden. In derselben Weise wie vorhin zeigt man aber, dass dies nur dann für beliebige Werthe der Grössen \(x_{\lambda}\) eintreten kann, wenn \(y\) eine rationale Function von \(x\) ist.

Wir bezeichnen die Functionen \(T\), \(U\), falls \(m=n\) ist, mit \(T_{2n}\), \(U_{2n}\), falls \(m=n+1\) ist, mit \(T_{2n+1}\), \(U_{2n+1}\). Die ganzen Functionen \(T\), \(U\) sind bis auf einen constanten Factor genau bestimmt; wir verfügen über denselben so, dass der Coefficient von \(x^{n-1}\) in \(U_{2n}\) und der Coefficient von \(x^{n+1}\) in \(T_{2n+1}\) gleich 1 ist. Den Coefficienten von \(x^n\) in \(T_{2n}\) bezeichnen wir mit \(\frac{b_{2n}}{c_{2n}}\), den von \(x^{n-1}\) in \(U_{2n+1}\) mit \(\frac{b_{2n+1}}{c_{2n+1}}\). Speciell setzen wir
\[U_1=0,\quad U_2=1,\quad T_1=x-x_1,\quad T_2=\frac{(x-x_1)y_2-(x-x_2)y_1}{x_2-x_1}. \tag{5.}\]
Nach den getroffenen Festsetzungen verschwindet
\[T_n-yU_n = V_n \tag{6.}\]
für \(x=x_1,\penalty300  x_2,\penalty300  \ldots x_n\), und mithin verschwindet auch
\[T_nU_{n+1}-T_{n+1}U_n = V_nU_{n+1}-V_{n+1}U_n\]
für dieselben Werthe. Da aber dieser Ausdruck eine ganze Function \(n\)\textsuperscript{ten} Grades von \(x\) ist, in welcher \(x^n\) den Coefficienten \((-1)^{n+1}\) hat, so ist
\[T_nU_{n+1}-T_{n+1}U_n = (-1)^{n+1}(x-x_1)(x-x_2)\ldots(x-x_n), \tag{7.}\]
und folglich haben, da \(U_n\) für \(x=x_{\lambda}\) nicht verschwindet, \(T_n\) und \(U_n\) keinen Factor gemeinsam. Aus der letzten Formel und der analogen Gleichung
\[T_{n-1}U_n-T_nU_{n-1} = (-1)^n(x-x_1)(x-x_2)\ldots(x-x_{n-1})\]
folgt
\[T_n(U_{n+1}-(x-x_n)U_{n-1}) = U_n(T_{n+1}-(x-x_n)T_{n-1}).\] \NFolio{F19}{178}Daraus ergeben sich, wie in \Go{de-F19-s1}{§. 1}, die Recursionsformeln:\FA{q-F19-8-8}
\[\left\{\begin{aligned} T_{n+1} &= k_nT_n+(x-x_n)T_{n-1},\\ U_{n+1} &= k_nU_n+(x-x_n)U_{n-1},\\ V_{n+1} &= k_nV_n+(x-x_n)V_{n-1}. \end{aligned}\right. \qquad (n=2, 3, \ldots) \tag{8.}\]
Setzt man in der zweiten Formel \Go{de-q-F19-8-8}{(8.)} \(x=x_n\), so erhält man\FA{q-F19-8-9}
\[k_n=\frac{U_{n+1}(x_n)}{U_n(x_n)},\quad k_1=\frac{y_2-y_1}{x_2-x_1}. \tag{9.}\]
Vergleicht man, falls \(n\) gerade ist, in der zweiten, und falls \(n\) ungerade ist, in der ersten Formel \Go{de-q-F19-8-8}{(8.)} die Coefficienten der höchsten Potenzen von \(x\), so erhält man\FA{q-F19-8-10}
\[k_n=\frac{b_{n+1}}{c_{n+1}}-\frac{b_{n-1}}{c_{n-1}},\quad k_1=\frac{b_2}{c_2},\quad k_2=\frac{b_3}{c_3}, \tag{10.}\]
und daher\FA{q-F19-8-11}
\[\frac{b_{n+1}}{c_{n+1}} = k_n+k_{n-2}+k_{n-4}+\cdots. \tag{11.}\]

Setzt man
\[W_n=-\frac{V_{n+1}}{V_n},\quad W_1=\frac{y-y_1}{x-x_1}-k_1, \tag{12.}\]
so ist nach der dritten Formel \Go{de-q-F19-8-8}{(8.)}
\[W_{n-1} = \frac{x-x_n}{k_n+W_n}, \tag{13.}\]
\[\frac{y-y_1}{x-x_1} = k_1+\cfrac{x-x_2}{k_2+\cfrac{x-x_3}{k_3+\ddots+\cfrac{x-x_n}{k_n+W_n}}}. \tag{14.}\]

Die im Eingange dieses Paragraphen definirte rationale Function ist nach \emph{Cauchy} gleich
\[\frac{T}{U} = \frac{\sum y_1\cdots y_n\frac{(x-x_{n+1})\ldots(x-x_{n+m})}{[x_1, \ldots x_n, -x_{n+1}, \ldots x_{n+m}]}}{\sum y_1\cdots y_{n-1}\frac{(x_1-x)\ldots(x_{n-1}-x)}{[x_1, \ldots x_{n-1}, -x_n, \ldots x_{n+m}]}}, \tag{15.}\]
wo wir zur Abkürzung mit \([a_1,\penalty300  \ldots a_r,\penalty300  -b_1,\penalty300  \ldots b_s]\) das Product aller Differenzen \(a_{\varrho}-b_{\sigma}\) bezeichnet haben. Nach den oben getroffenen Festsetzungen ist daher:
\[(-1)^{\frac{n(n-1)}{2}}c_{2n}U_{2n} = \sum y_1\cdots y_{n-1}\frac{(x_1-x)\ldots(x_{n-1}-x)}{[x_1, \ldots x_{n-1}, -x_n, \ldots x_{2n}]}, \tag{16.}\]
\[(-1)^{\frac{n(n-1)}{2}}c_{2n}T_{2n} = \sum y_1\cdots y_n\frac{(x-x_{n+1})\ldots(x-x_{2n})}{[x_1, \ldots x_n, -x_{n+1}, \ldots x_{2n}]}, \tag{17.}\]
\[(-1)^{\frac{n(n+1)}{2}}c_{2n+1}U_{2n+1} = \sum y_1\cdots y_{n-1}\frac{(x_1-x)\ldots(x_{n-1}-x)}{[x_1, \ldots x_{n-1}, -x_n, \ldots x_{2n+1}]}, \tag{18.}\]
\[(-1)^{\frac{n(n+1)}{2}}c_{2n+1}T_{2n+1} = \sum y_1\cdots y_n\frac{(x-x_{n+1})\ldots(x-x_{2n+1})}{[x_1, \ldots x_n, -x_{n+1}, \ldots x_{2n+1}]}. \tag{19.}\]\NFolio{F19}{179}
\[(-1)^{\frac{(n-1)(n-2)}{2}}c_{2n} = \sum\frac{y_1\cdots y_{n-1}}{[x_1, \ldots x_{n-1}, -x_n, \ldots x_{2n}]}, \tag{20.}\]
\[(-1)^{\frac{n(n+1)}{2}}c_{2n+1} = \sum\frac{y_1\cdots y_n}{[x_1, \ldots x_n, -x_{n+1}, \ldots x_{2n+1}]}, \tag{21.}\]
\[(-1)^{\frac{n(n-1)}{2}}b_{2n} = \sum\frac{y_1\cdots y_n}{[x_1, \ldots x_n, -x_{n+1}, \ldots x_{2n}]}, \tag{22.}\]
\[\FA{q-F19-8-23}\mathopen{}(-1)^{\frac{(n+1)(n+2)}{2}}b_{2n+1} = \sum\frac{y_1\cdots y_{n-1}}{[x_1, \ldots x_{n-1}, -x_n, \ldots x_{2n+1}]}. \tag{23.}\]
Demnach ist
\[U_n(x_n)=(-1)^n\frac{c_{n-1}}{c_n},\quad U_n(x_{n-1})=(-1)^n\frac{c'_{n-1}}{c_n}, \tag{24.}\]
wo \(c'_{n-1}\) aus \(c_{n-1}\) hervorgeht, indem man das Werthepaar \(x_{n-1}\), \(y_{n-1}\) durch \(x_n\), \(y_n\) ersetzt. Zufolge der Formel \Go{de-q-F19-8-9}{(9.)} ist daher\FA{q-F19-8-25}
\[k_n = -\frac{c_nc'_n}{c_{n-1}c_{n+1}}. \tag{25.}\]
Durch Vergleichung dieses Ausdruckes mit \Go{de-q-F19-8-10}{(10.)} ergiebt sich die Relation
\[b_{n-1}c_{n+1}-b_{n+1}c_{n-1} = c_nc'_n. \tag{26.}\]

\Head{\SecMark{F19-s9}{§ 9. Die allgemeinen Additionstheoreme der elliptischen Functionen}§. 9.}
\Head{Die allgemeinen Additionstheoreme der elliptischen Functionen.}
Wir wenden jetzt die entwickelten Formeln auf den Fall an, wo
\[x=\wp(u),\quad y=\frac{1}{2}\wp'(u),\quad x_{\alpha}=\wp(u_{\alpha}),\quad y_{\alpha}=\frac{1}{2}\wp'(u_{\alpha}) \tag{1.}\]
ist. Dann ist (vgl. \Go{de-F19-s3}{§. 3}) \(V_n\) eine elliptische Function von \(u\), welche nur für \(u=0\) (und die congruenten Werthe) unendlich gross wird von der \((n+1)\)\textsuperscript{ten} Ordnung, und deren Entwickelung nach aufsteigenden Potenzen von \(u\) mit \(\frac{1}{u^{n+1}}\) anfängt. Folglich muss \(V_n\) auch genau für \(n+1\) incongruente Werthe verschwinden, deren Summe gleich Null ist; \(n\) derselben sind \(u_1,\penalty300  u_2,\penalty300  \ldots u_n\), der \((n+1)\)\textsuperscript{te} ist daher gleich \(-(u_1+u_2+\cdots+u_n)\); folglich ist
\[V_n(u) = \frac{\sigma(u_1-u)\sigma(u_2-u)\ldots\sigma(u_n-u)\sigma(u+u_1+\cdots+u_n)}{\sigma(u)^{n+1}\sigma(u_1)\sigma(u_2)\ldots\sigma(u_n)\sigma(u_1+u_2+\cdots+u_n)}, \tag{2.}\]
\[V_n(-u) = (-1)^n\frac{\sigma(u_1+u)\sigma(u_2+u)\ldots\sigma(u_n+u)\sigma(u-u_1-\cdots-u_n)}{\sigma(u)^{n+1}\sigma(u_1)\sigma(u_2)\ldots\sigma(u_n)\sigma(u_1+u_2+\cdots+u_n)}, \tag{3.}\]
\[V_n(u)V_n(-u)=(\wp(u_1)-\wp(u))(\wp(u_2)-\wp(u))\ldots(\wp(u_1+\cdots+u_n)-\wp(u)), \tag{4.}\]
\[T_n=\frac{1}{2}(V_n(u)+V_n(-u)),\quad U_n=\frac{1}{\wp'(u)}(V_n(-u)-V_n(u)). \tag{5.}\] \NFolio{F19}{180}Ferner ist
\[\left\{\begin{aligned} W_n=-\frac{V_{n+1}}{V_n}&=-P(u, -u_{n+1}, u_1+u_2+\cdots+u_{n+1})\\ &=-\frac{\wp(u)-\wp(u_{n+1})}{P(u, u_{n+1}, u_1+u_2+\cdots+u_n)}. \end{aligned}\right. \tag{6.}\]

Aus der Formel
\[k_n+W_n(u) = \frac{\wp(u)-\wp(u_n)}{W_{n-1}(u)}\]
ergiebt sich ferner
\[k_n=-W_n(-u_n)=-P(u_n, u_{n+1}, u_1+u_2+\cdots+u_{n-1}), \tag{7.}\]
\[k_1=\frac{1}{2}\frac{\wp'(u_1)-\wp'(u_2)}{\wp(u_1)-\wp(u_2)}=\frac{\sigma'}{\sigma}(u_1+u_2)-\frac{\sigma'}{\sigma}(u_1)-\frac{\sigma'}{\sigma}(u_2). \tag{8.}\]
Setzt man
\[\varphi(u_1, u_2, \ldots u_n)=\frac{\sigma(u_1+u_2+\cdots+u_n)\prod\sigma(u_{\alpha})^{n-2}}{\prod\sigma(u_{\alpha}+u_{\beta})},\quad \varphi(u_1)=1,\quad \varphi(u_1, u_2)=1, \tag{9.}\]
wo sich das Product im Nenner auf alle Combinationen von zwei verschiedenen der Zahlen \(1,\penalty300  2,\penalty300  \ldots n\) bezieht, so ist folglich
\[k_n = -\frac{\varphi(u_1\ldots u_{n-1}, u_n)\varphi(u_1\ldots u_{n-1}, u_{n+1})}{\varphi(u_1\ldots u_{n-1})\varphi(u_1\ldots u_{n-1}, u_n, u_{n+1})}. \tag{10.}\]
Angenommen nun, es sei für einen bestimmten Werth von \(n\)\FA{q-F19-9-11}
\[c_n = \varphi(u_1, u_2, \ldots u_n) \tag{11.}\]
und
\[c_{n-1} = \varphi(u_1, u_2, \ldots u_{n-1});\]
da \(c'_n\) aus \(c_n\) hervorgeht, indem man das Werthepaar \(x_n\), \(y_n\) durch \(x_{n+1}\), \(y_{n+1}\), also \(u_n\) durch \(u_{n+1}\) ersetzt, so ist dann auch
\[c'_n = \varphi(u_1\ldots u_{n-1}, u_{n+1}),\]
und aus der Formel \Go{de-q-F19-8-25}{(25.)} \Go{de-F19-s8}{§. 8} ergiebt sich dann, dass auch
\[c_{n+1} = \varphi(u_1, u_2, \ldots u_{n+1})\]
ist. Da nun \(c_1=\varphi(u_1)=1\), \(c_2=\varphi(u_1, u_2)=1\) ist, so ist folglich die Formel \Go{de-q-F19-9-11}{(11.)} allgemein richtig. Aus der Gleichung
\[k_n=\frac{\sigma'}{\sigma}(u_1+u_2+\cdots+u_{n+1})-\frac{\sigma'}{\sigma}(u_1+\cdots+u_{n-1})-\frac{\sigma'}{\sigma}(u_n)-\frac{\sigma'}{\sigma}(u_{n+1})\]
folgt
\[k_n+k_{n-2}+k_{n-4}+\cdots = \frac{\sigma'}{\sigma}(u_1+\cdots+u_{n+1})-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_{n+1}),\] \NFolio{F19}{181}und durch Vergleichung dieser Formel mit \Go{de-q-F19-8-11}{(11.)}, \Go{de-F19-s8}{§. 8} findet man somit
\[\frac{b_n}{c_n} = \frac{\sigma'}{\sigma}(u_1+\cdots+u_n)-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_n). \tag{12.}\]
Aus den Gleichungen (20.)---\Go{de-q-F19-8-23}{(23.)}, \Go{de-F19-s8}{§. 8} ergiebt sich demnach
\[\left\{\begin{gathered} (-1)^{\frac{(n-1)(n-2)}{2}}2^{n-1}\frac{\prod\sigma(u_{\alpha})^{2n-2}\sigma(u_1+\cdots+u_{2n})}{\prod\sigma(u_{\alpha}+u_{\beta})}\\ = \sum\frac{\wp'(u_1)\ldots\wp'(u_{n-1})}{[\wp(u_1), \ldots\wp(u_{n-1}), -\wp(u_n), \ldots\wp(u_{2n})]}, \end{gathered}\right. \tag{13.}\]
\[\left\{\begin{gathered} (-1)^{\frac{n(n+1)}{2}}2^n\frac{\prod\sigma(u_{\alpha})^{2n-1}\sigma(u_1+\cdots+u_{2n+1})}{\prod\sigma(u_{\alpha}+u_{\beta})}\\ = \sum\frac{\wp'(u_1)\ldots\wp'(u_n)}{[\wp(u_1), \ldots\wp(u_n), -\wp(u_{n+1}), \ldots\wp(u_{2n+1})]}, \end{gathered}\right. \tag{14.}\]
\[\left\{\begin{gathered} (-1)^{\frac{n(n-1)}{2}}2^n\frac{\prod\sigma(u_{\alpha})^{2n-2}\sigma(u_1+\cdots+u_{2n})}{\prod\sigma(u_{\alpha}+u_{\beta})}\left(\frac{\sigma'}{\sigma}(u_1+\cdots+u_{2n})\right.\\ \left.-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_{2n})\right) = \sum\frac{\wp'(u_1)\ldots\wp'(u_n)}{[\wp(u_1), \ldots\wp(u_n), -\wp(u_{n+1}), \ldots\wp(u_{2n})]}, \end{gathered}\right. \tag{15.}\]
\[\left\{\begin{gathered} (-1)^{\frac{(n+1)(n+2)}{2}}2^{n-1}\frac{\prod\sigma(u_{\alpha})^{2n-1}\sigma(u_1+\cdots+u_{2n+1})}{\prod\sigma(u_{\alpha}+u_{\beta})}\left(\frac{\sigma'}{\sigma}(u_1+\cdots+u_{2n+1})\right.\\ \left.-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_{2n+1})\right) = \sum\frac{\wp'(u_1)\ldots\wp'(u_{n-1})}{[\wp(u_1), \ldots\wp(u_{n-1}), -\wp(u_n), \ldots\wp(u_{2n+1})]}. \end{gathered}\right. \tag{16.}\]

Specielle Fälle dieser Formeln sind (vgl. \emph{Abel}, Oeuvres publ. par \emph{Holmboe}, t. II, p. 132, 133)
\[\begin{gathered} -2\frac{\sigma(u_1+u_2+u_3)\sigma(u_1)\sigma(u_2)\sigma(u_3)}{\sigma(u_2+u_3)\sigma(u_3+u_1)\sigma(u_1+u_2)} = \frac{\wp'(u_1)}{(\wp(u_1)-\wp(u_2))(\wp(u_1)-\wp(u_3))}\\ +\frac{\wp'(u_2)}{(\wp(u_2)-\wp(u_3))(\wp(u_2)-\wp(u_1))}+\frac{\wp'(u_3)}{(\wp(u_3)-\wp(u_1))(\wp(u_3)-\wp(u_2))},\\ 2\frac{\sigma(u_1+u_2+u_3+u_4)\sigma(u_1)^2\sigma(u_2)^2\sigma(u_3)^2\sigma(u_4)^2}{\sigma(u_1+u_2)\sigma(u_1+u_3)\ldots\sigma(u_3+u_4)}\\ = \frac{\wp'(u_1)}{(\wp(u_1)-\wp(u_2))(\wp(u_1)-\wp(u_3))(\wp(u_1)-\wp(u_4))}+\cdots\\ \cdots+\frac{\wp'(u_4)}{(\wp(u_4)-\wp(u_1))(\wp(u_4)-\wp(u_2))(\wp(u_4)-\wp(u_3))},\\ 2\frac{\sigma(u_1+\cdots+u_5)\sigma(u_1)^3\ldots\sigma(u_5)^3}{\sigma(u_1+u_2)\sigma(u_1+u_3)\ldots\sigma(u_4+u_5)}\left(\frac{\sigma'}{\sigma}(u_1+\cdots+u_5)-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_5)\right)\\ = \frac{\wp'(u_1)}{(\wp(u_1)-\wp(u_2))\ldots(\wp(u_1)-\wp(u_5))}+\cdots+\frac{\wp'(u_5)}{(\wp(u_5)-\wp(u_1))\ldots(\wp(u_5)-\wp(u_4))}. \end{gathered}\]

\NFolio{F19}{182}\Head{\SecMark{F19-s10}{§ 10. Andere Formen des Additionstheorems}§. 10.}
\Head{Andere Formen des Additionstheorems.}
Für die in \Go{de-F19-s8}{§. 8} definirte rationale Function \(\frac{T}{U}\) hat \emph{Jacobi} (dieses Journal Bd. 30, S. 127) mehrere sehr elegante Darstellungen in Determinantenform gegeben. Mittelst der Rechnungen, die wir soeben an der \emph{Cauchy}schen Interpolationsformel durchgeführt haben, erhält man aus jenen Darstellungen ebensoviele Formen für das Additionstheorem der elliptischen Functionen. Wir ziehen indessen vor, diese Formeln auf einem anderen Wege direct abzuleiten.

Herr \emph{Hermite} hat (dieses Journal Bd. 82, S. 343; vgl. dieses Journal Bd. 83, S. 179) die Formel gegeben\FA{q-F19-10-1}
\[|1, \wp(u_{\alpha}), \wp'(u_{\alpha}), \ldots\wp^{(n-2)}(u_{\alpha})|=\frac{(-1)^{n-1}\prod(\alpha-\beta)\prod\sigma(u_{\alpha}-u_{\beta})\sigma(u_1+\cdots+u_n)}{\prod\sigma(u_{\alpha})^n}. \tag{1.}\]
Die Determinante auf der linken Seite ist aus der einen hingeschriebenen Zeile zu bilden, indem man für \(\alpha\) der Reihe nach die Werthe \(1,\penalty300  2,\penalty300  \ldots n\) setzt. Die Producte im Zähler der rechten Seite sind auf alle Paare der Zahlen von 1 bis \(n\) zu erstrecken, für welche \(\alpha>\beta\) ist. Ersetzt man in dieser Formel \(u_1, \ldots u_n\) der Reihe nach durch \(u_1+v, \ldots u_n+v\), differentiirt dann nach \(v\) und setzt in der so erhaltenen Gleichung \(v=0\), so erhält man\FA{q-F19-10-2}
\[\left\{\begin{aligned} &|1, \wp(u_{\alpha}), \wp'(u_{\alpha}), \ldots\wp^{(n-3)}(u_{\alpha}), \wp^{(n-1)}(u_{\alpha})|\\ &= \frac{(-1)^{n-1}n\prod(\alpha-\beta)\prod\sigma(u_{\alpha}-u_{\beta})\sigma(u_1+\cdots+u_n)}{\prod\sigma(u_{\alpha})^n}\\ &\times\left(\frac{\sigma'}{\sigma}(u_1+\cdots+u_n)-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_n)\right). \end{aligned}\right. \tag{2.}\]
Nun ist \(\wp^{(2n)}(u)\) eine ganze Function \((n+1)\)\textsuperscript{ten} Grades von \(x=\wp(u)\), in welcher der Coefficient von \(x^{n+1}\) gleich \((2n+1)!\) ist (weil die Entwickelung von \(\wp(u)\) mit \(\frac{1}{u^2}\) anfängt); und \(\frac{\wp^{(2n+1)}(u)}{\wp'(u)}\) ist eine ganze Function \(n\)\textsuperscript{ten} Grades von \(x\), in welcher \(x^n\) den Coefficienten \(\frac{(2n+2)!}{2}\) hat. Ersetzt man in den Determinanten \Go{de-q-F19-10-1}{(1.)} und \Go{de-q-F19-10-2}{(2.)} die Ableitungen von \(\wp(u)\) durch diese Ausdrücke, so ergeben sich die folgenden Formeln, welche sich auch leicht unmittelbar aus dem \emph{Abel}schen Theorem ableiten lassen:\FA{q-F19-10-3}
\[\left\{\begin{gathered} |1, \wp(u_{\alpha}), \ldots\wp(u_{\alpha})^n, \wp'(u_{\alpha}), \wp(u_{\alpha})\wp'(u_{\alpha}), \ldots\wp(u_{\alpha})^{n-2}\wp'(u_{\alpha})|\\ = (-1)^{\frac{(n+1)(n+2)}{2}}2^{n-1}\frac{\prod\sigma(u_{\alpha}-u_{\beta})\sigma(u_1+\cdots+u_{2n})}{\prod\sigma(u_{\alpha})^{2n}}, \end{gathered}\right. \tag{3.}\]\NFolio{F19}{183}
\[\left\{\begin{gathered} |1, \wp(u_{\alpha}), \ldots\wp(u_{\alpha})^n, \wp'(u_{\alpha}), \wp(u_{\alpha})\wp'(u_{\alpha}), \ldots\wp(u_{\alpha})^{n-1}\wp'(u_{\alpha})|\\ = (-1)^{\frac{n(n-1)}{2}}2^n\frac{\prod\sigma(u_{\alpha}-u_{\beta})\sigma(u_1+\cdots+u_{2n+1})}{\prod\sigma(u_{\alpha})^{2n+1}}, \end{gathered}\right. \tag{4.}\]
\[\left\{\begin{gathered} |1, \wp(u_{\alpha}), \ldots\wp(u_{\alpha})^{n-1}, \wp'(u_{\alpha}), \wp(u_{\alpha})\wp'(u_{\alpha}), \ldots\wp(u_{\alpha})^{n-1}\wp'(u_{\alpha})|\\ = (-1)^{\frac{n(n+1)}{2}}2^n\frac{\prod\sigma(u_{\alpha}-u_{\beta})\sigma(u_1+\cdots+u_{2n})}{\prod\sigma(u_{\alpha})^{2n}}\\ \times\left(\frac{\sigma'}{\sigma}(u_1+\cdots+u_{2n})-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_{2n})\right), \end{gathered}\right. \tag{5.}\]
\[\FA{q-F19-10-6}\mathopen{}\left\{\begin{gathered} |1, \wp(u_{\alpha}), \ldots\wp(u_{\alpha})^{n+1}, \wp'(u_{\alpha}), \wp(u_{\alpha})\wp'(u_{\alpha}), \ldots\wp(u_{\alpha})^{n-2}\wp'(u_{\alpha})|\\ = (-1)^{\frac{(n-1)(n-2)}{2}}2^{n-1}\frac{\prod\sigma(u_{\alpha}-u_{\beta})\sigma(u_1+\cdots+u_{2n+1})}{\prod\sigma(u_{\alpha})^{2n+1}}\\ \times\left(\frac{\sigma'}{\sigma}(u_1+\cdots+u_{2n+1})-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_{2n+1})\right). \end{gathered}\right. \tag{6.}\]

Wir multipliciren die Determinante \Go{de-q-F19-10-3}{(3.)} mit der Determinante \(2n\)\textsuperscript{ten} Grades
\[\left|\frac{x_{\alpha}^{\beta-1}}{(x_{\alpha}-x_1)\ldots(x_{\alpha}-x_{2n})}\right|=\frac{(-1)^n}{\prod(x_{\alpha}-x_{\beta})}=\frac{\prod(\sigma u_{\alpha})^{4n-2}}{\prod\sigma(u_{\alpha}+u_{\beta})\sigma(u_{\alpha}-u_{\beta})}\]
und verfahren ähnlich mit den folgenden Determinanten. Mit Hülfe der \emph{Euler}schen Formeln ergeben sich so die Gleichungen:\FA{q-F19-10-7}
\[\left\{\begin{gathered} \left|\frac{\wp(u_1)^{\varkappa+\lambda}\wp'(u_1)}{(\wp(u_1)-\wp(u_2))\ldots(\wp(u_1)-\wp(u_{2n}))}+\cdots+\frac{\wp(u_{2n})^{\varkappa+\lambda}\wp'(u_{2n})}{(\wp(u_{2n})-\wp(u_1))\ldots(\wp(u_{2n})-\wp(u_{2n-1}))}\right|\\ (\varkappa, \lambda=0, 1, \ldots n-2)\\ = 2^{n-1}\frac{\prod\sigma(u_{\alpha})^{2n-2}\sigma(u_1+\cdots+u_{2n})}{\prod\sigma(u_{\alpha}+u_{\beta})}, \end{gathered}\right. \tag{7.}\]
\[\left\{\begin{gathered} \left|\frac{\wp(u_1)^{\varkappa+\lambda}\wp'(u_1)}{(\wp(u_1)-\wp(u_2))\ldots(\wp(u_1)-\wp(u_{2n+1}))}+\cdots+\frac{\wp(u_{2n+1})^{\varkappa+\lambda}\wp'(u_{2n+1})}{(\wp(u_{2n+1})-\wp(u_1))\ldots(\wp(u_{2n+1})-\wp(u_{2n}))}\right|\\ (\varkappa, \lambda=0, 1, \ldots n-1)\\ = (-1)^n2^n\frac{\prod(\sigma u_{\alpha})^{2n-1}\sigma(u_1+\cdots+u_{2n+1})}{\prod\sigma(u_{\alpha}+u_{\beta})}, \end{gathered}\right. \tag{8.}\]
\[\left\{\begin{gathered} \left|\frac{\wp(u_1)^{\varkappa+\lambda}\wp'(u_1)}{(\wp(u_1)-\wp(u_2))\ldots(\wp(u_1)-\wp(u_{2n}))}+\cdots+\frac{\wp(u_{2n})^{\varkappa+\lambda}\wp'(u_{2n})}{(\wp(u_{2n})-\wp(u_1))\ldots(\wp(u_{2n})-\wp(u_{2n-1}))}\right|\\ (\varkappa, \lambda=0, 1, \ldots n-1)\\ = 2^n\frac{\prod\sigma(u_{\alpha})^{2n-2}\sigma(u_1+\cdots+u_{2n})}{\prod\sigma(u_{\alpha}+u_{\beta})}\\ \times\left(\frac{\sigma'}{\sigma}(u_1+\cdots+u_{2n})-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_{2n})\right), \end{gathered}\right. \tag{9.}\]\NFolio{F19}{184}\FA{q-F19-10-10}
\[\left\{\begin{gathered} \left|\frac{\wp(u_1)^{\varkappa+\lambda}\wp'(u_1)}{(\wp(u_1)-\wp(u_2))\ldots(\wp(u_1)-\wp(u_{2n+1}))}+\cdots+\frac{\wp(u_{2n+1})^{\varkappa+\lambda}\wp'(u_{2n+1})}{(\wp(u_{2n+1})-\wp(u_1))\ldots(\wp(u_{2n+1})-\wp(u_{2n}))}\right|\\ (\varkappa, \lambda=0, 1, \ldots n-2)\\ = (-1)^n2^{n-1}\frac{\prod\sigma(u_{\alpha})^{2n-1}\sigma(u_1+\cdots+u_{2n+1})}{\prod\sigma(u_{\alpha}+u_{\beta})}\\ \times\left(\frac{\sigma'}{\sigma}(u_1+\cdots+u_{2n+1})-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_{2n+1})\right). \end{gathered}\right. \tag{10.}\]

Aus diesen Additionsformeln kann man auch wieder die Multiplicationsformeln (17.)---\Go{de-q-F19-3-20}{(20.)}, \Go{de-F19-s3}{§. 3} ableiten. Zu dem Zwecke muss man, ehe man die Variabeln \(u_{\alpha}\) alle gleich \(u\) werden lässt, entweder die Determinanten \Go{de-q-F19-10-7}{(7.)}---\Go{de-q-F19-10-10}{(10.)} in der Weise umformen, wie es \emph{Jacobi} (dieses Journal Bd. 30, S. 133) ausgeführt hat, oder (\emph{Cayley}, Phil. Trans., vol. 151, p. 230) in \Go{de-q-F19-10-3}{(3.)}---\Go{de-q-F19-10-6}{(6.)} die Elemente der \(\alpha\)\textsuperscript{ten} Zeile nach Potenzen von \(\wp(u_{\alpha})-\wp(u)\) entwickeln und die Determinanten dann durch das Differenzenproduct der Grössen \(\wp(u_{\alpha})\) dividiren.

Zürich, März 1879.

\selectlanguage{german}\frenchspacing
\UnitStart{F20}{1}{1880c. Transformation der Thetafunctionen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 89 (1880), pp.~40–46}
\NFolio{F20}{40}\ChapTitle{Zur Theorie der Transformation der Thetafunctionen.}
\Center{(Von Herrn \emph{Frobenius} in Zürich.)}
\ShortRule
Die Theorie der Transformation der Thetafunctionen von \(\varrho\) Variabeln führt auf lineare Substitutionen mit ganzen Coefficienten\FA{q-F20-0-1}
\[x_{\alpha}=a_{\alpha 1}x'_1+a_{\alpha 2}x'_2+\cdots+a_{\alpha,2\varrho}x'_{2\varrho} \qquad (\alpha=1, 2, \ldots 2\varrho), \tag{1.}\]
durch welche die alternirende bilineare Form von der Determinante 1
\[J=\sum\limits_{\nu}{}_1^{\varrho}(x_{\nu}y_{\varrho+\nu}-x_{\varrho+\nu}y_{\nu})=\sum i_{\alpha\beta}x_{\alpha}y_{\beta} \tag{2.}\]
in sich selbst, mit einer ganzen Zahl \(n\) multiplicirt, übergeführt wird. (\emph{Kronecker}, dieses Journal Bd. 68, S. 273; \emph{Weber}, Annali di Mat. Ser. II\textsuperscript{\emph{a}}, tom. IX p. 126, im folgenden mit \emph{W}. citirt.) Von einer solchen Substitution \Go{de-q-F20-0-1}{(1.)} oder von dem System ihrer Coefficienten \(a_{\alpha\beta}\) oder von der bilinearen Form \(A=\sum a_{\alpha\beta}x_{\alpha}y_{\beta}\) will ich der Kürze halber sagen, sie gehöre dem Typus \([n, \varrho]\) an. Bedient man sich der symbolischen Bezeichnung für die Zusammensetzung der Systeme, die ich in meiner Arbeit \emph{\Go{de-F12}{Ueber lineare Substitutionen und bilineare Formen}} (dieses Journal Bd. 84, S. 1; vgl. auch \emph{Laguerre}, Journ. de l'école polyt. tome 25, cah. 42, p. 215) angewendet habe, so wird die Form \(A\) durch die Gleichung\FA{q-F20-0-3}
\[A'JA = nJ \tag{3.}\]
definirt, wo \(A'\) die conjugirte Form von \(A\) ist. Dieselbe umfasst das System der \(\varrho(2\varrho-1)\) Gleichungen
\[\sum\limits_{\nu}{}_1^{\varrho}(a_{\nu\alpha}a_{\varrho+\nu,\beta}-a_{\varrho+\nu,\alpha}a_{\nu\beta})=ni_{\alpha\beta} \qquad (\alpha, \beta=1, 2, \ldots 2\varrho),\text{\Sic{f194}} \tag{3.}\]
wo \(i_{\alpha\beta}\) gleich \(+1\) oder \(-1\) ist, falls \(\beta-\alpha\) gleich \(+\varrho\) oder \(-\varrho\) ist, und \(i_{\alpha\beta}=0\) ist, falls \(\beta-\alpha\) nicht durch \(\varrho\) theilbar ist. Ist \(B\) eine Form vom Typus \([m, \varrho]\), ist also \(B'JB=mJ\), so ist \(B'(A'JA)B=B'nJB=mnJ\), oder weil \(B'A'=(AB)'\) ist, \((AB)'J(AB)=mnJ\), und mithin gehört \(AB\) dem Typus \([mn, \varrho]\) an. (\emph{W}. §. 2.) Sind daher \(P\) und \(Q\) vom Typus \([1, \varrho]\), so \NFolio{F20}{41}ist \(PAQ\) ebenso wie \(A\) vom Typus \([n, \varrho]\). Ist \(E=\sum\limits_{\alpha}{}_1^{2\varrho}x_{\alpha}y_{\alpha}\), so ist\FA{q-F20-0-4}
\[J^2=-E,\quad J^4=E,\quad J^3=J^{-1}=-J=J'. \tag{4.}\]
Nimmt man daher in der Gleichung \Go{de-q-F20-0-3}{(3.)} auf beiden Seiten die reciproken Formen, so erhält man \(A^{-1}JA'^{-1}=\frac{1}{n}J\), also \(nA(A^{-1}JA'^{-1})A'=AJA'\) oder
\[AJA' = nJ. \tag{5.}\]
Diese Gleichung umfasst das System der \(\varrho(2\varrho-1)\) Gleichungen (\emph{W}. §. 1, (8.))
\[\sum\limits_{\nu}{}_1^{\varrho}(a_{\alpha\nu}a_{\beta,\varrho+\nu}-a_{\alpha,\varrho+\nu}a_{\beta\nu}) = ni_{\alpha\beta}. \tag{5*.}\]
Eine alternirende Form \(J\) mit nicht verschwindender Determinante besitzt eine \emph{schiefe Invariante}, die \emph{Pfaff}sche Function, welche bei einer Transformation der Form mit der Substitutionsdeterminante multiplicirt wird, und eine homogene Function \(\varrho\)\textsuperscript{ten} Grades der Coefficienten von \(J\) ist. (Vgl. dieses Journal Bd. 86, S. 50). Ist daher die schiefe Invariante von \(J\) gleich \(\varepsilon\) (\(=\pm 1\)), so ist die von \(nJ\) gleich \(n'\varepsilon\)\Sic{f195}, und mithin\Fn{In der \emph{Theorie der Abelschen Functionen} von \emph{Clebsch} und \emph{Gordan} ist demnach die auf Seite 302 mit \(\varepsilon\) bezeichnete Grösse stets gleich \(+1\). Vgl. \emph{Weber}, Zeitschrift für Math. und Phys. Jahrg. 24, S. 96.} ist die Determinante von \(A\) gleich \(n^{\varrho}\). (\emph{W}. p. 128.)

Für die Construction ganzzahliger Systeme \(A\), deren Coefficienten den Gleichungen \Go{de-q-F20-0-4}{(4.)} genügen, ist mir bisher keine andere Methode bekannt, als die des Herrn \emph{Kronecker}, deren Princip die Reduction beliebiger Systeme auf gewisse elementare bildet. Diese Methode ist auch in der Arbeit des Herrn \emph{Weber} durchgängig benutzt worden. In meiner \emph{\Go{de-F16}{Theorie der linearen Formen mit ganzen Coefficienten}} (dieses Journal Bd. 86, S. 146) habe ich zur Ermittelung von unimodularen Determinanten die von \emph{Gauss} (D. A. §. 279) angegebene Methode gebraucht, deren Princip die successive simultane Bestimmung zweier reciproken Determinanten bildet. Es ist der Zweck dieser Arbeit zu zeigen, dass sich diese Methode ohne die geringste Abänderung auf die Construction der oben definirten speciellen Determinanten übertragen lässt.

\Head{\SecMark{F20-s1}{§ 1. Construction der Substitutionen vom Typus [1, ρ]}§. 1.}
\Head{Construction der Substitutionen vom Typus \([1, \varrho]\).}
\emph{Ist \(\sigma<\varrho\), bewegen sich \(\alpha\), \(\beta\) von 1 bis \(2\varrho\), und \(\varkappa\), \(\lambda\) von 1 bis \(\sigma\) und von \(\varrho+1\) bis \(\varrho+\sigma\), und sind \(a_{\varkappa\beta}\) irgend \(2\sigma\) Zeilen von je \(2\varrho\) Zahlen,} \NFolio{F20}{42}\emph{zwischen denen die Relationen}\FA{q-F20-1-6}
\[\sum\limits_{\nu}{}_1^{\varrho}(a_{\varkappa\nu}a_{\lambda,\varrho+\nu}-a_{\varkappa,\varrho+\nu}a_{\lambda\nu}) = i_{\varkappa\lambda} \tag{6.}\]
\emph{bestehen, so kann man \(2(\varrho-\sigma)\) Zeilen von je \(2\varrho\) Zahlen}
\[a_{\gamma\beta} \qquad (\gamma=\sigma+1, \ldots\varrho;\;\varrho+\sigma+1, \ldots 2\varrho)\]
\emph{bestimmen, welche mit den gegebenen Elementen ein System \(a_{\alpha\beta}\) vom Typus \([1, \varrho]\) bilden.}

Da \(2\sigma<2\varrho\) ist, so giebt es \(2\varrho\) ganze Zahlen \(a_{\beta}\) \emph{ohne gemeinsamen Theiler}, welche den \(2\sigma\) homogenen linearen Gleichungen\FA{q-F20-1-7}
\[\sum\limits_{\nu}{}_1^{\varrho}(a_{\varkappa\nu}a_{\varrho+\nu}-a_{\varkappa,\varrho+\nu}a_{\nu}) = 0 \tag{7.}\]
genügen. Werden dann \(2\varrho\) Zahlen \(b_{\beta}\) so bestimmt, dass\FA{q-F20-1-8}
\[\sum\limits_{\nu}(a_{\nu}b_{\varrho+\nu}-a_{\varrho+\nu}b_{\nu}) = 1 \tag{8.}\]
ist, so sei
\[\sum\limits_{\nu}(a_{\varkappa\nu}b_{\varrho+\nu}-a_{\varkappa,\varrho+\nu}b_{\nu}) = h_{\varkappa}.\]
Setzt man nun
\[a_{\sigma+1,\beta}=a_{\beta},\quad a_{\varrho+\sigma+1,\beta}=b_{\beta}-\sum\limits_{\mu}{}_1^{\sigma}(h_{\mu}a_{\varrho+\mu,\beta}-h_{\varrho+\mu}a_{\mu\beta}),\]
so ist
\[\begin{aligned} &\sum\limits_{\nu}{}_1^{\varrho}(a_{\varkappa\nu}a_{\sigma+1,\varrho+\nu}-a_{\varkappa,\varrho+\nu}a_{\sigma+1,\nu})=0=i_{\varkappa,\sigma+1},\\ &\sum\limits_{\nu}(a_{\varkappa\nu}a_{\varrho+\sigma+1,\varrho+\nu}-a_{\varkappa,\varrho+\nu}a_{\varrho+\sigma+1,\nu}) = \sum\limits_{\nu}(a_{\varkappa\nu}b_{\varrho+\nu}-a_{\varkappa,\varrho+\nu}b_{\nu})\\ &\qquad -\sum\limits_{\mu}h_{\mu}(\sum\limits_{\nu}a_{\varkappa\nu}a_{\varrho+\mu,\varrho+\nu}-a_{\varkappa,\varrho+\nu}a_{\varrho+\mu,\nu})+\sum\limits_{\mu}h_{\varrho+\mu}(\sum\limits_{\nu}a_{\varkappa\nu}a_{\mu,\varrho+\nu}-a_{\varkappa,\varrho+\nu}a_{\mu\nu})\\ &\qquad =h_{\varkappa}-\sum\limits_{\mu}h_{\mu}i_{\varkappa,\varrho+\mu}+\sum\limits_{\mu}h_{\varrho+\mu}i_{\varkappa\mu}=0=i_{\varkappa,\varrho+\sigma+1},\\ &\sum\limits_{\nu}(a_{\sigma+1,\nu}a_{\varrho+\sigma+1,\varrho+\nu}-a_{\sigma+1,\varrho+\nu}a_{\varrho+\sigma+1,\nu})=1-\sum\limits_{\mu}h_{\mu}i_{\sigma+1,\varrho+\mu}+\sum\limits_{\mu}h_{\varrho+\mu}i_{\sigma+1,\mu}=1=i_{\sigma+1,\varrho+\sigma+1}. \end{aligned}\]

Zu den \(2\sigma\) gegebenen Zeilen sind also 2 neue Zeilen von je \(2\varrho\) Zahlen so hinzugefügt, dass die Gleichungen \Go{de-q-F20-1-6}{(6.)} für
\[\varkappa, \lambda = 1, \ldots\sigma+1;\quad \varrho+1, \ldots\varrho+\sigma+1\]
gelten. Ist \(\sigma+1<\varrho\), so kann man in derselben Weise eine \((\sigma+2)\)\textsuperscript{te} und \((\varrho+\sigma+2)\)\textsuperscript{te} Zeile hinzufügen, u. s. w., bis man \(2\varrho\) Zeilen von je \(2\varrho\) Zahlen hat, zwischen denen für \(\varkappa,\penalty300  \lambda=1,\penalty300  2,\penalty300  \ldots 2\varrho\) die Gleichungen \Go{de-q-F20-1-6}{(6.)} bestehen.

Sind z. B. \(a_{\alpha}\), \(b_{\alpha}\) \(4\varrho\) Zahlen, zwischen denen die Gleichung
\[\sum(a_{\nu}b_{\varrho+\nu}-a_{\varrho+\nu}b_{\nu}) = 1\]
besteht, so kann man eine Determinante vom Typus \([1, \varrho]\) angeben, deren erste Zeile von den Elementen \(a_{\alpha}\), und deren \((\varrho+1)\)\textsuperscript{te} Zeile von den Elementen \(b_{\alpha}\) gebildet wird.

\NFolio{F20}{43}Nennt man die \(\nu\)\textsuperscript{te} und \((\varrho+\nu)\)\textsuperscript{te} Zeile des Systems \(a_{\alpha\beta}\) ein Paar von Zeilen, so ist es für die Anwendung der obigen Methode gleichgültig, in welcher Reihenfolge die einzelnen Paare oder die beiden Zeilen eines Paares bestimmt werden, aber nothwendig, dass die beiden Zeilen eines Paares unmittelbar nach einander ermittelt werden. Dem obigen Beweise zufolge ergeben sich aus den Gleichungen \Go{de-q-F20-1-6}{(6.)} für \(\varkappa,\penalty300  \lambda=1,\penalty300  2,\penalty300  \ldots 2\varrho\) durch Elimination der letzten \(\varrho-\sigma\) Paare für die ersten \(\sigma\) Paare keine andern Bedingungen als die Relationen \Go{de-q-F20-1-6}{(6.)} für \(\varkappa,\penalty300  \lambda=1,\penalty300  \ldots\sigma;\;\varrho+1,\penalty300  \ldots\varrho+\sigma\). (Vgl. die analogen Erörterungen, dieses Journal Bd. 82, S. 294 und 297.) Durch Elimination der letzten \(\varrho-\sigma-1\) Paare und der einen Zeile des \((\sigma+1)\)\textsuperscript{ten} Paares ergiebt sich aber für die andere Zeile noch die Bedingung, dass ihre Elemente keinen Divisor gemeinsam haben. Wollte man die Zeilen des Systems \(a_{\alpha\beta}\) in einer anderen Reihenfolge ermitteln, und z. B. damit anfangen, die beiden ersten Zeilen zu bestimmen, so würde es nicht genügen, dass die Elemente jeder Zeile ohne gemeinsamen Theiler sind und die Gleichung
\[\sum(a_{1,\nu}a_{2,\varrho+\nu}-a_{1,\varrho+\nu}a_{2\nu}) = 0\]
befriedigen, sondern es müssten auch noch die aus den Elementen beider Zeilen gebildeten Determinanten zweiten Grades keinen Divisor gemeinsam haben. Man müsste also ausser Gleichungen von der Form \Go{de-q-F20-1-7}{(7.)} oder \Go{de-q-F20-1-8}{(8.)} noch Systeme linearer Congruenzen lösen (Bd. 86, S. 186 und 200).

\Head{\SecMark{F20-s2}{§ 2. Construction der Substitutionen vom Typus [n, ρ]}§. 2.}
\Head{Construction der Substitutionen vom Typus \([n, \varrho]\).}
Den Variabeln \(x_1, \ldots x_{2\varrho}\); \(y_1, \ldots y_{2\varrho}\) der bilinearen Form
\[A = \sum a_{\alpha\beta}x_{\alpha}y_{\beta},\]
deren Coefficienten den grössten gemeinsamen Divisor \(f_1\) haben, kann man solche Werthe \(x_{\alpha}=p_{1\alpha}\), \(y_{\beta}=q_{\beta 1}\) ertheilen, dass \(A=f_1\), also
\[\sum\frac{a_{\alpha\beta}}{f_1}p_{1\alpha}q_{\beta 1} = 1\]
wird. Setzt man dann
\[\sum\limits_{\beta}\frac{a_{\alpha\beta}}{f_1}q_{\beta 1}=p_{\varrho+1,\alpha+\varrho} \text{ oder } -p_{\varrho+1,\alpha-\varrho},\quad \sum\limits_{\alpha}\frac{a_{\alpha\beta}}{f_1}p_{1\alpha}=q_{\beta+\varrho,\varrho+1} \text{ oder } -q_{\beta-\varrho,\varrho+1},\]
je nachdem \(\alpha\) (\(\beta\)) \(\leq\varrho\) oder \(>\varrho\) ist, so ist
\[\sum\limits_{\nu}{}_1^{\varrho}(p_{1\nu}p_{\varrho+1,\varrho+\nu}-p_{1,\varrho+\nu}p_{\varrho+1,\nu})=1,\quad \sum\limits_{\nu}{}_1^{\varrho}(q_{\nu 1}q_{\varrho+\nu,\varrho+1}-q_{\varrho+\nu,1}q_{\nu,\varrho+1})=1.\]
Mithin kann man zwei Systeme \(p_{\alpha\beta}\) und \(q_{\alpha\beta}\) vom Typus \([1, \varrho]\) construiren. \NFolio{F20}{44}Ist dann
\[P=\sum p_{\alpha\beta}x_{\alpha}y_{\beta},\quad Q=\sum q_{\alpha\beta}x_{\alpha}y_{\beta}\]
und
\[\sum a_{\alpha\beta}\frac{\partial P}{\partial y_{\alpha}}\frac{\partial Q}{\partial x_{\beta}}=\sum b_{\gamma\delta}x_{\gamma}y_{\delta}=B,\]
so ist
\[\begin{aligned} b_{\gamma 1}&=\sum\limits_{\alpha,\beta}a_{\alpha\beta}p_{\gamma\alpha}q_{\beta 1}=f_1\sum\limits_{\nu}(p_{\gamma\nu}p_{\varrho+1,\varrho+\nu}-p_{\gamma,\varrho+\nu}p_{\varrho+1,\nu})=i_{\gamma,\varrho+1}f_1,\\ b_{1\delta}&=\sum\limits_{\alpha,\beta}a_{\alpha\beta}p_{1\alpha}q_{\beta\delta}=f_1\sum\limits_{\nu}(q_{\varrho+\nu,\varrho+1}q_{\nu\delta}-q_{\nu,\varrho+1}q_{\varrho+\nu,\delta})=i_{\delta,\varrho+1}f_1. \end{aligned}\]
Es ist also \(b_{11}=f_1\), während alle andern Elemente der ersten Zeile und Colonne des Systems \(b_{\alpha\beta}\) verschwinden. Ist das System \(A\) vom Typus \([n, \varrho]\), so ist \(B\) von demselben Typus. Zufolge der Relationen
\[\sum\limits_{\nu}b_{1\nu}b_{\alpha,\varrho+\nu}-b_{1,\varrho+\nu}b_{\alpha\nu}=ni_{1\alpha},\quad \sum\limits_{\nu}b_{\nu 1}b_{\varrho+\nu,\beta}-b_{\varrho+\nu,1}b_{1\beta}=ni_{1\beta}\text{\Sic{f196}}\]
sind dann alle Elemente der \((\varrho+1)\)\textsuperscript{ten} Zeile und Colonne des Systems \(b_{\alpha\beta}\) mit Ausnahme von \(b_{\varrho+1,\varrho+1}\) gleich Null, und \(b_{\varrho+1,\varrho+1}=\frac{n}{f_1}\). Mithin ist
\[B = f_1x_1y_1+\frac{n}{f_1}x_{\varrho+1}y_{\varrho+1}+f_1A_1,\]
wo \(f_1A_1\) eine Form vom Typus \([n, \varrho-1]\) ist. Ist der grösste gemeinsame Divisor der Coefficienten von \(f_1A_1\) gleich \(f_1f_2\), so kann man \(A_1\)\Sic{f197} auf die nämliche Weise in
\[f_1f_2x_2y_2+\frac{n}{f_1f_2}x_{\varrho+2}y_{\varrho+2}+f_1f_2A_2\]
transformiren. Jede der beiden Substitutionen vom Typus \([1, \varrho-1]\), die dabei benutzt werden, kann man als eine Substitution vom Typus \([1, \varrho]\) auffassen, indem man sie in der Form
\[x_1=x'_1,\quad x_{\varrho+1}=x'_{\varrho+1},\quad x_2=0\ldotp x'_1+0\ldotp x'_{\varrho+1}+r_{22}x'_2+\cdots+r_{2,2\varrho}x'_{2\varrho},\quad \text{u. s. w.}\]
schreibt. Durch wiederholte Anwendung dieses Verfahrens wird, wenn man\FA{q-F20-2-9}
\[f_1f_2\ldots f_{\nu}=e_{\nu},\quad \frac{n}{f_1f_2\ldots f_{\nu}}=e_{2\varrho-\nu+1} \tag{9.}\]
setzt, die Form \(A\) in die \emph{Normalform}
\[F = e_1x_1y_1+\cdots+e_{\varrho}x_{\varrho}y_{\varrho}+e_{2\varrho}x_{\varrho+1}y_{\varrho+1}+\cdots+e_{\varrho+1}x_{2\varrho}y_{2\varrho}\]
transformirt\Fn{Daraus folgt, dass jede Transformation der Thetafunctionen aus solchen zusammengesetzt werden kann, deren Grad eine Primzahl ist (\emph{W}. p. 13 und 29).}. Der letzte Schritt besteht darin, dass eine Form \(e_{\varrho-1}A_{\varrho-1}\) vom Typus \((n, 1)\)\Sic{f198} in \(e_{\varrho}x_{\varrho}y_{\varrho}+e_{\varrho+1}x_{2\varrho}y_{2\varrho}\) umgeformt wird, wo \(e_{\varrho}=e_{\varrho-1}f_{\varrho}\) der grösste gemeinsame Divisor der Coefficienten von \(e_{\varrho-1}A_{\varrho-1}\) ist. Da derselbe \NFolio{F20}{45}bei dieser Transformation ungeändert bleibt, so ist \(e_{\varrho+1}\) durch \(e_{\varrho}\) theilbar. Den Gleichungen \Go{de-q-F20-2-9}{(9.)} zufolge ist daher von den Zahlen \(e_1,\penalty300  e_2,\penalty300  \ldots e_{2\varrho}\) jede durch die vorhergehende theilbar, und mithin ist \(e_{\alpha}\) der \(\alpha\)\textsuperscript{te} Elementartheiler der Determinante von \(A\) oder die \(\alpha\)\textsuperscript{te} Invariante der Form \(A\) (Bd. 86, S. 159). Der grösste gemeinsame Divisor der Determinanten \(\alpha\)\textsuperscript{ten} Grades von \(A\) ist folglich
\[d_{\alpha} = e_1e_2\ldots e_{\alpha},\]
und es bestehen die Relationen\FA{q-F20-2-10}
\[e_{\alpha}e_{2\varrho-\alpha+1}=n,\quad \frac{d_{2\varrho-\alpha}}{d_{\alpha}}=n^{\varrho-\alpha}. \tag{10.}\]
Nennt man zwei Formen, die gleiche Invarianten haben, \emph{äquivalent}, so kann von zwei äquivalenten Formen vom Typus \([n, \varrho]\) jede in die nämliche Normalform \(F\), und folglich auch jede in die andere durch Substitutionen vom Typus \([1, \varrho]\) transformirt werden. Bilden z. B. \(h_1,\penalty300  h_2,\penalty300  \ldots h_{2\varrho}\) irgend ein System zusammengesetzter Elementartheiler von \(A\) (Bd. 86, S. 162), zwischen denen die Relationen \(h_{\alpha}h_{2\varrho-\alpha+1}=n\) bestehen, so kann \(A\) durch Substitutionen vom Typus \([1, \varrho]\) in \(H=\sum h_{\alpha}x_{\alpha}y_{\alpha}\) umgeformt werden (\emph{W}. p. 138 u. 140).

Ist \(K\) irgend eine alternirende Form von \(2\varrho\) Variabelnpaaren mit der Determinante 1, so kann man \(J\) und \(K\) durch congrediente unimodulare Substitutionen in einander transformiren (Bd. 86, S. 167), oder man kann eine Form \(G\) mit der Determinante \(\pm 1\) bestimmen, welche der Gleichung
\[G'KG=J,\quad G'^{-1}JG^{-1}=K\]
genügt. Befriedigt nun \(C\) die Gleichung
\[C'KC = nK,\]
so genügt\FA{q-F20-2-11}
\[G^{-1}CG = A \tag{11.}\]
der Bedingung
\[A'JA = nJ,\]
ist also vom Typus \([n, \varrho]\). Da der Gleichung \Go{de-q-F20-2-11}{(11.)} zufolge \(C\) durch zwei unimodulare Substitutionen in \(A\) übergeht, so haben \(A\) und \(C\) die nämlichen Invarianten (Bd. 86, S. 149). Ist \(D\) eine der Form \(C\) äquivalente Form, welche ebenfalls die Gleichung
\[D'KD = nK\]
befriedigt, so genügt
\[G^{-1}DG = B\] \NFolio{F20}{46}der Bedingung
\[B'JB = nJ.\]
Mithin sind \(A\) und \(B\) zwei äquivalente Formen vom Typus \([n, \varrho]\), und man kann folglich zwei Substitutionen \(P\), \(Q\) bestimmen, die den Relationen
\[PAQ=B,\quad P'JP=J,\quad Q'JQ=J\]
genügen. Daher befriedigen die beiden unimodularen Substitutionen
\[GPG^{-1}=R,\quad GQG^{-1}=S\]
die Gleichungen
\[RCS=D,\quad R'KR=K,\quad S'KS=K.\]
Es ergiebt sich also der Satz:

\emph{Aus einer Substitution, welche eine alternirende bilineare Form mit der Determinante 1 in das \(n\)-fache ihrer selbst transformirt, erhält man alle äquivalenten, indem man sie mit je zwei Substitutionen zusammensetzt, welche diese Form in sich selbst verwandeln.}

Die Formel \Go{de-q-F20-2-10}{(10.)} lässt sich leicht direct beweisen. Sind \(G\) und \(H\) irgend zwei (ganzzahlige) unimodulare Formen von \(\nu\) Variabelnpaaren \(x_1\), \(y_1\), \(\ldots\) \(x_{\nu}\), \(y_{\nu}\), und \(P\) und \(Q\) zwei Substitutionen, welche \(G\) in \(nH\) transformiren, also der Gleichung
\[QGP = nH\]
genügen, so ist
\[nP^{-1} = H^{-1}QG.\]
Mithin sind die Elemente des Systems \(nP^{-1}\) ganze Zahlen, und dies System ist, da \(H^{-1}\) und \(G\) unimodular sind, dem System \(Q\) äquivalent. Ist aber \(e_{\alpha}\) die \(\alpha\)\textsuperscript{te} Invariante von \(P\), so ist \(\frac{n}{e_{\nu-\alpha+1}}\) die von \(nP^{-1}\) (Bd. 86, p. 161), also auch von \(Q\). Ist \(Q=P'\), so ist daher \(e_{\alpha}e_{\nu-\alpha+1}=n\). Daraus folgt:

\emph{Wenn zwei Substitutionen eine unimodulare bilineare Form von \(\nu\) Variabelnpaaren in das \(n\)-fache einer andern unimodularen Form transformiren, so ist das Product aus der \(\alpha\)\textsuperscript{ten} Invariante der einen und der \((\nu-\alpha+1)\)\textsuperscript{ten} Invariante der andern gleich \(n\).}

Zürich, Mai 1879.

\selectlanguage{german}\frenchspacing
\UnitStart{F21}{1}{1880d. Das Additionstheorem der Thetafunctionen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 89 (1880), pp.~185–220}
\NFolio{F21}{185}\ChapTitle{Ueber das Additionstheorem der Thetafunctionen mehrerer Variabeln.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
In seiner Arbeit: Ueber die Transformationstheorie der Thetafunctionen (Annali di Mat. Ser. II\textsuperscript{a}, tomo IX) zeigt Herr \emph{Weber}, dass sich die transformirten Thetafunctionen von \(\varrho\) Variabeln als ganze Functionen \(k\)\textsuperscript{ten} Grades der \(2^{2\varrho}\) ursprünglichen Thetafunctionen darstellen lassen, falls \(k\) den Grad der Transformation bezeichnet. Für den speciellen Fall \(\varrho=2\) ist es aber Herrn \emph{Hermite} (Compt. Rend. tom. 40, p. 485) gelungen, diesem Satze eine weit präcisere Fassung zu geben. Sind \(\vartheta_0\), \(\vartheta_1\), \(\vartheta_2\), \(\vartheta_3\) vier durch die \emph{Göpel}sche biquadratische Relation verbundene Thetafunctionen, und \(\Theta_0\), \(\Theta_1\), \(\Theta_2\), \(\Theta_3\) die transformirten Functionen mit den nämlichen Charakteristiken, so beweist er, dass sich die vier Functionen \(\Theta_{\alpha}\) als ganze Functionen \(k\)\textsuperscript{ten} Grades der vier Functionen \(\vartheta_{\alpha}\) darstellen lassen. Da dieser Satz, sowie das analoge die Multiplication betreffende Theorem, eins der wichtigsten Resultate der \emph{Hermite}schen Theorie bildet, so habe ich mich mit der Frage beschäftigt, ob auch für Thetafunctionen von mehr als zwei Variabeln ein ähnlicher Satz besteht. \emph{Hermite}s Beweis beruht einmal auf der Uebereinstimmung zweier auf ganz verschiedenen Wegen gefundenen ganzen Zahlen \(\left(\frac{k^2+1}{2}\right)\) und zweitens auf der Existenz der \emph{Göpel}schen Relation. Da mir die Verallgemeinerung dieses Beweisverfahrens mit grossen Schwierigkeiten verknüpft zu sein schien, so versuchte ich mein Ziel auf einem anderen Wege zu erreichen, und dies gelang mir mit Hülfe eines dem obigen \emph{Hermite}schen Satze analogen \emph{Additionstheorems} (\Go{de-F21-s3}{§. 3}). In \Go{de-F21-s2}{§. 2} definire ich als \emph{Göpel}sches System ein System von \(2^{\varrho}=r\) Charakteristiken und ihnen entsprechenden Functionen \(\vartheta_{\alpha}(u)\) (\(\alpha=0,\penalty300  1,\penalty300  \ldots r-1\)). In \Go{de-F21-s3}{§. 3} zeige ich dann, dass sich jedes der \(r\) Producte \(\vartheta_{\varkappa}(u+v)\vartheta_{\lambda}(u+w)\) durch die Grössen \(\vartheta_{\alpha}(u+v+w)\), \(\vartheta_{\alpha}(v+w)\), \(\vartheta_{\alpha}(u)\), \(\vartheta_{\alpha}(v)\), \(\vartheta_{\alpha}(w)\), \(\vartheta_{\alpha}(0)\) rational ausdrücken lässt (Formel (7.)). Wenn man nun in der Deduction des \NFolio{F21}{186}Herrn \emph{Weber} (pag. 155) statt des von ihm benutzten Additionstheorems das hier entwickelte anwendet, so ergiebt sich, dass sich jede der \(r\) transformirten Functionen \(\Theta_{\varkappa}\) als ganze Function \(k\)\textsuperscript{ten} Grades der \(r\) Functionen \(\vartheta_{\alpha}\) darstellen lässt. Aus unserem Additionstheorem (\Go{de-F21-s3}{§. 3}, \Go{de-q-F21-3-10}{(10.)}) ergiebt sich zugleich der analoge Satz über die Multiplication, ohne dass man dieselbe aus zwei supplementären Transformationen zusammenzusetzen brauchte.

Im zweiten Theile dieser Arbeit (\Go{de-F21-s5}{§§. 5}, 6) beschäftige ich mich mit der Formel, welche Herr \emph{Stahl} (dieses Journal, Bd. 88, S. 177\Sic{f199}) im Anschluss an die Arbeiten der Herren \emph{Weber} (Theorie der \emph{Abel}schen Functionen vom Geschlecht 3) und \emph{Nöther} (Math. Ann. Bd. 14, S. 248) entwickelt und als Additionstheorem der Thetafunctionen bezeichnet hat. Um zu dieser Formel zu gelangen, hat er zunächst ein System von \(2^{\varrho}+1\) Thetafunctionen zweiter Ordnung aufgestellt, zwischen denen nach \emph{Hermite}s Principien eine lineare Gleichung mit constanten Coefficienten bestehen muss, und dann die linearen Gleichungen ermittelt, welche zur Bestimmung dieser Coefficienten dienen. Auf die Auflösung dieser Gleichungen ist er aber nicht näher eingegangen, und seine Untersuchung ist sogar in so fern nicht ganz vollständig, als er nicht den Nachweis beigebracht hat, dass jene Gleichungen in allen Fällen auflösbar sind, d. h. dass ihre Determinante von Null verschieden ist. Eine genauere Untersuchung dieser Determinante vom Grade \(r=2^{\varrho-3}\) zeigte mir, dass sie in \(r\) Factoren zerfällt, welche homogene lineare Functionen von \(r\) Thetafunctionen sind, deren Coefficienten bei unbeschränkt veränderlichen Moduln nicht verschwinden. Da zwischen den Thetafunctionen keine lineare Relation mit constanten Coefficienten besteht, so ergiebt sich daraus, dass jene Gleichungen stets auflösbar sind, und aus der Beschaffenheit ihrer Determinante schloss ich, dass sich ihre Auflösung ohne Hülfe der Determinantentheorie in einfacher Weise ausführen lassen müsse.\Fn{Während des Druckes dieser Arbeit erschien die Abhandlung des Herrn \emph{Nöther}, \emph{Zur Theorie der Thetafunctionen von beliebig vielen Argumenten} (Math. Ann. Bd. 16, S. 270), in welcher die nämliche Untersuchung mit Hülfe der Determinantentheorie durchgeführt worden ist.}

Herr \emph{Stahl} hat seinen Untersuchungen ein gewisses System von \(2\varrho+1\) Charakteristiken zu Grunde gelegt, dessen Eigenschaften er in einer späteren Arbeit (dieses Journal Bd. 88, S. 273) genauer studirt hat, und auf welches \emph{Riemann} (\emph{Prym}, Zur Theorie der Functionen in einer zweiblättrigen \NFolio{F21}{187}Fläche, Denkschriften der schweiz. naturforschenden Ges. Bd. 22) und Herr \emph{Weierstrass} (\emph{Königsberger}, dieses Journal Bd. 64, S. 20) in ihren Untersuchungen über die hyperelliptischen Functionen gekommen waren. Die diesen Charakteristiken entsprechenden halben Perioden sind nämlich die Werthe der hyperelliptischen Integrale von einem Verzweigungspunkte bis zu den \(2\varrho+1\) übrigen. Dieses System von \(2\varrho+1\) Charakteristiken ist aber, wie die Untersuchung der speciellen Fälle \(\varrho=1,\penalty300  2,\penalty300  3,\penalty300  4\) gezeigt hat, ein specieller Fall eines Systems von \(2\varrho+2\) Charakteristiken, deren eine Null ist. Da durch die Zugrundelegung jenes Systems von \(2\varrho+1\) Charakteristiken die Symmetrie der Darstellung beeinträchtigt wird, so habe ich auch (\Go{de-F21-s5}{§. 5}) die Untersuchung über solche Charakteristikensysteme von neuem aufgenommen. Die Eigenschaft, durch welche Herr \emph{Stahl} das System der \(2\varrho+1\) Charakteristiken definirt, nämlich dass zwischen je zwei derselben die Beziehung \(|A, B|\equiv 1\) besteht (vergl. die Definitionen in \Go{de-F21-s1}{§. 1}), ist keine wesentliche Eigenschaft. Als wesentlich betrachte ich diejenigen Eigenschaften der Systeme von Charakteristiken, von denen die zwischen den Thetafunctionen bestehenden Relationen abhängen. Diese Relationen bleiben aber bestehen, wenn man auf die Thetafunctionen eine Transformation erster Ordnung anwendet, und wenn man ihre Argumente um halbe Perioden, d. h. ihre Charakteristiken alle um eine bestimmte Charakteristik vermehrt. Damit ein System von Charakteristiken \(A,\penalty300  A_1,\penalty300  A_2,\penalty300  \ldots\) durch Transformation erster Ordnung in ein anderes System von Charakteristiken \(B,\penalty300  B_1,\penalty300  B_2,\penalty300  \ldots\) übergeführt werden könne, sind die folgenden Bedingungen nothwendig und hinreichend: 1) \((A_{\alpha})=(B_{\alpha})\) (\(\alpha=0,\penalty300  1,\penalty300  2,\penalty300  \ldots\)), 2) \((AA_{\alpha}A_{\beta})=(BB_{\alpha}B_{\beta})\) (\(\alpha,\penalty300  \beta=1,\penalty300  2,\penalty300  3,\penalty300  \ldots\)). 3) Wenn die Summe einer geraden Anzahl der Charakteristiken \(A_{\alpha}\) Null ist, so muss auch die Summe der entsprechenden Charakteristiken \(B_{\alpha}\) verschwinden, und umgekehrt. --- Damit aber eine Charakteristik \(C\) so bestimmt werden könne, dass \(A,\penalty300  A_1,\penalty300  A_2,\penalty300  \ldots\) durch Transformation erster Ordnung in \(CB,\penalty300  CB_1,\penalty300  CB_2,\penalty300  \ldots\) übergehen, sind ausser den Bedingungen 3) nur noch gewisse Combinationen der Bedingungen 1) und 2) nothwendig und hinreichend, nämlich \((A,\penalty300  A_{\alpha},\penalty300  A_{\beta})=(B,\penalty300  B_{\alpha},\penalty300  B_{\beta})\). Mit Hülfe dieser Sätze schliesst man aus den obigen Erörterungen, dass die zwischen mehreren Functionen \(\vartheta[A_{\alpha}](u)\) bestehenden Relationen einzig und allein davon abhängen, welche Werthe (\(\pm 1\)) die Ausdrücke \((A,\penalty300  A_{\alpha},\penalty300  A_{\beta})\) haben, und ob die Summe einer geraden Anzahl der Charakteristiken \(A_{\alpha}\) verschwindet oder nicht. Nur diese Eigenschaften eines Systems von Charakteristiken \NFolio{F21}{188}sind daher als wesentliche zu betrachten. Auf die Beweise der hier angeführten Sätze gedenke ich nächstens zurückzukommen. Ich glaubte sie aber zum besseren Verständniss der folgenden Untersuchungen schon hier anführen zu müssen.

\Head{\SecMark{F21-s1}{§ 1. Definitionen}§. 1.}
\Head{\Sperr{Definitionen.}}
\emph{Charakteristik} heisst ein System von \(2\varrho\) ganzen Zahlen\FA{q-F21-1-1}
\[A =
, \tag{1.}\]
die in zwei Zeilen und \(\varrho\) Colonnen geordnet sind. Eine Charakteristik \(A\) heisst \emph{gerade} oder \emph{ungerade}, je nachdem der Ausdruck
\[|A| = \mu_1\nu_1+\mu_2\nu_2+\cdots+\mu_{\varrho}\nu_{\varrho}\]
gerade oder ungerade ist. Zwei Charakteristiken heissen \emph{gleich}, wenn ihre entsprechenden Zahlen gleich, \emph{congruent}, wenn dieselben mod. 2 congruent sind. Ueberhaupt ist bei allen im Folgenden benutzten Congruenzen, bei denen kein Modul angegeben ist, der Modul 2 zu ergänzen. Ist\FA{q-F21-1-2}
\[B = %
 \tag{2.}\]
eine zweite Charakteristik, so heisst die Charakteristik
\[%
\]
die \emph{Summe} von \(A\) und \(B\) und wird mit \(AB=BA\) oder auch mit \(A+B\) bezeichnet\Fn{Die sämmtlichen mod. 2 verschiedenen Charakteristiken bilden eine primäre \emph{Gruppe} vertauschbarer Elemente von der Ordnung \(2^{2\varrho}\) und vom Range \(2\varrho\), deren Elemente sämmtlich der Gleichung \(XX=O\) genügen. (vgl. dieses Journal Bd. 86, S. 217.)}. Setzt man
\[%
+\cdots.\]
Setzt man ferner
\[%
,\]
so ist \([A, B]\equiv 0\)\Sic{f200}.

Setzt man endlich
\[\left\{\begin{aligned} &|A, B, C|=|B, C|+|C, A|+|A, B|\equiv|AB, AC|\\ &\equiv|A|+|B|+|C|+|ABC|\equiv|BC|+|CA|+|AB|, \end{aligned}\right. \tag{6.}\]
so ist\FA{q-F21-1-7}
\[|A, B, C| \equiv |KA, KB, KC|, \tag{7.}\]
\[\FA{q-F21-1-8}\mathopen{}|B, C, D|+|C, D, A|+|D, A, B|+|A, B, C| \equiv 0. \tag{8.}\]
Ferner ist
\[|AA_1\ldots A_{2\lambda}| \equiv \sum|A_{\gamma}|+\sum|A_{\alpha}, A_{\beta}| \equiv \sum|A_{\gamma}|+\sum(|A, A_{\alpha}|+|A, A_{\beta}|+|A_{\alpha}, A_{\beta}|),\]
also\FA{q-F21-1-9}
\[|AA_1\ldots A_{2\lambda}| \equiv \sum|A_{\gamma}|+\sum|A, A_{\alpha}, A_{\beta}|, \tag{9.}\]
wo \(\alpha\), \(\beta\) alle Paare der Zahlen von 1 bis \(2\lambda\) durchlaufen.

Mehrere Charakteristiken heissen \emph{unabhängig}, wenn nicht die Summe irgend einer Anzahl derselben, \emph{wesentlich unabhängig}, wenn nicht die Summe einer \emph{geraden} Anzahl derselben congruent \(O\) ist. Sind \(A,\penalty300  B,\penalty300  C,\penalty300  \ldots\) wesentlich unabhängig, so sind es auch \(KA,\penalty300  KB,\penalty300  KC,\penalty300  \ldots\). Bildet man aus mehreren Charakteristiken \(A,\penalty300  B,\penalty300  C,\penalty300  \ldots\) die Summen irgend einer Anzahl derselben, \(O,\penalty300  A,\penalty300  B,\penalty300  \ldots AB,\penalty300  AC,\penalty300  \ldots ABC\ldots\), so heissen diese die \emph{Combinationen} der gegebenen Charakteristiken, bildet man aber nur die Summen einer \emph{ungeraden} Anzahl, so heissen diese ihre \emph{wesentlichen Combinationen}. Eine wesentliche Combination von wesentlichen Combinationen ist auch eine wesentliche Combination der gegebenen Charakteristiken. Die Combinationen von \(\lambda\) unabhängigen Charakteristiken sind \(2^{\lambda}\) verschiedene Charakteristiken, die wesentlichen Combinationen von \(\lambda\) wesentlich unabhängigen Charakteristiken sind \(2^{\lambda-1}\) verschiedene Charakteristiken. Unter allen \(2^{2\varrho}\) Charakteristiken befinden sich daher \(2\varrho\) unabhängige und \(2\varrho+1\) wesentlich unabhängige. Zwischen \(2\varrho+\varkappa\) Charakteristiken bestehen mindestens \(\varkappa\) Relationen. Zwischen mehreren wesentlich unabhängigen Charakteristiken kann höchstens eine Relation bestehen. Denn wären zwei Summen einer ungeraden Anzahl congruent \(O\), so wäre auch die Summe einer geraden Anzahl congruent \(O\).

Sind für ein System von Charakteristiken \(A,\penalty300  A_1,\penalty300  A_2,\penalty300  \ldots\) die Werthe \NFolio{F21}{190}der Ausdrücke \(|A_{\alpha}|\) und \(|AA_{\alpha}A_{\beta}|\) gegeben, so ist dadurch auch für jede wesentliche Combination \(P\) der Werth von \(|P|\) und für je drei wesentliche Combinationen \(P,\penalty300  Q,\penalty300  R\) der Werth von \(|P,\penalty300  Q,\penalty300  R|\) bestimmt. Denn zunächst ist
\[|A, A_{\alpha}, A_{\beta}| \equiv |A|+|A_{\alpha}|+|A_{\beta}|+|AA_{\alpha}A_{\beta}|.\]
Daraus ergiebt sich \(|P|\) mittelst der Formel \Go{de-q-F21-1-9}{(9.)}, und ebenso \(|Q|\), \(|R|\) und \(|PQR|\), weil auch \(PQR\) eine wesentliche Combination von \(A,\penalty300  A_1,\penalty300  A_2,\penalty300  \ldots\) ist. Alsdann ist \(|P,\penalty300  Q,\penalty300  R|\equiv|P|+|Q|+|R|+|PQR|\).

Die Fragen, welche sich auf die Anzahl der Charakteristiken beziehen, die gegebenen Bedingungen genügen, werde ich im Folgenden gleichmässig nach einer allgemeinen Methode behandeln, zu deren Erläuterung ich hier einige bekannte Sätze ableiten will.

I. \emph{Sind}
\[u_{\alpha} = a_{\alpha 1}x_1+a_{\alpha 2}x_2+\cdots+a_{\alpha\varrho}x_{\varrho} \qquad (\alpha=1, 2, \ldots\sigma)\]
\emph{\(\sigma \pmod{2}\) unabhängige lineare Formen der \(\varrho\) Variabeln \(x_1,\penalty300  x_2,\penalty300  \ldots x_{\varrho}\), und sind \(c_1,\penalty300  c_2,\penalty300  \ldots c_{\sigma}\) beliebige Zahlen, so haben die \(\sigma\) Congruenzen \(u_{\alpha}\equiv c_{\alpha}\) \(2^{\varrho-\sigma}\) verschiedene Lösungen.}

Ist \(\varphi\) die Anzahl ihrer Lösungen, so ist
\[2^{\sigma}\varphi = \sum(1+(-1)^{u_1+c_1})(1+(-1)^{u_2+c_2})\ldots(1+(-1)^{u_{\sigma}+c_{\sigma}}),\]
falls man jedem der Summationsbuchstaben \(x_1,\penalty300  x_2,\penalty300  \ldots x_{\varrho}\) die Werthe 0 und 1 beilegt. Denn genügt ein Werthsystem nicht den sämmtlichen Congruenzen \(u_{\alpha}\equiv c_{\alpha}\), so ist das entsprechende Glied der Summe gleich 0, genügt es ihnen aber, gleich \(2^{\sigma}\). Führt man auf der rechten Seite die Multiplication aus, so ist das erste Glied \(\sum 1=2^{\varrho}\), irgend ein anderes aber
\[\sum(-1)^{u_1+c_1+\cdots+u_{\lambda}+c_{\lambda}} = (-1)^{c_1+\cdots+c_{\lambda}}\sum(-1)^{a_1x_1+\cdots+a_{\varrho}x_{\varrho}},\]
falls man \(u_1+\cdots+u_{\lambda}=a_1x_1+\cdots+a_{\varrho}x_{\varrho}\) setzt. Da \(u_1,\penalty300  u_2,\penalty300  \ldots u_{\sigma} \pmod{2}\) unabhängig sind, so sind \(a_1, \ldots a_{\varrho}\) nicht sämmtlich gerade. Die letztere Summe ist aber gleich \((\sum(-1)^{a_1x_1})\ldots(\sum(-1)^{a_{\varrho}x_{\varrho}})\), und wenn \(a_1\) ungerade ist, so ist \(\sum(-1)^{a_1x_1}=0\). Mithin ist \(2^{\sigma}\varphi=2^{\varrho}\).

Ich bediene mich im Folgenden der Bezeichnungen
\[\binom{B}{A}=(-1)^{\begin{vmatrix} B\\ A \end{vmatrix}},\quad (A)=(-1)^{|A|},\quad (A, B)=(-1)^{|A, B|},\quad (A, B, C)=(-1)^{|A, B, C|}.\]
Die Zahl \(\varepsilon=(A)\), welche \(+1\) oder \(-1\) ist, je nachdem \(A\) gerade oder ungerade ist, nenne ich den \emph{Charakter} von \(A\).

\NFolio{F21}{191}II. \emph{Durchläuft \(R\) alle Charakteristiken, so ist}
\[\sum(R)=2^{\varrho},\quad \sum(KR)=2^{\varrho}, \tag{10.}\]
\emph{und falls \(A\) von \(O\) verschieden ist,}\FA{q-F21-1-11}
\[\sum(A, R)=0,\quad \sum(O, R)=2^{2\varrho}. \tag{11.}\]

Falls nämlich jeder der Buchstaben \(\mu_1, \ldots\mu_{\varrho}\), \(\nu_1, \ldots\nu_{\varrho}\) die Werthe 0 und 1 durchläuft, ist
\[\sum(R)=\sum(-1)^{\mu_1\nu_1+\cdots+\mu_{\varrho}\nu_{\varrho}}=(\sum(-1)^{\mu_1\nu_1})\ldots(\sum(-1)^{\mu_{\varrho}\nu_{\varrho}})=2^{\varrho}.\]
Ist \(K\) eine gegebene Charakteristik, so durchläuft \(KR\) gleichzeitig mit \(R\) alle Charakteristiken, nur in einer anderen Reihenfolge, und folglich ist \(\sum(KR)=\sum(R)=2^{\varrho}\). Ferner ist \((O, R)=1\) und mithin \(\sum(O, R)=2^{2\varrho}\). Endlich giebt es nach I. \(2^{2\varrho-1}\) Charakteristiken, für welche \((A, R)=1\), und ebenso viele, für welche \((A, R)=-1\) ist, und mithin ist \(\sum(A, R)=0\).

Ist \(\varphi(\varepsilon)\) die Anzahl der Charakteristiken vom Charakter \(\varepsilon\), so ist \(\varphi(1)+\varphi(-1)=2^{2\varrho}\) und \(\varphi(1)-\varphi(-1)=\sum(R)=2^{\varrho}\), folglich
\[\varphi(\varepsilon) = 2^{\varrho-1}(2^{\varrho}+\varepsilon). \tag{12.}\]

Sind \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \ldots\varepsilon_{\nu}\) gegebene Charaktere (d. h. gleich \(\pm 1\)), und ist \(\varphi\) die Anzahl der Lösungen der Congruenzen
\[(X_1)=\varepsilon_1,\quad (X_2)=\varepsilon_2,\quad \ldots\quad (X_{\nu})=\varepsilon_{\nu},\quad X_1X_2\ldots X_{\nu}\equiv A,\]
so ist nach \Go{de-q-F21-1-11}{(11.)}
\[2^{2\varrho+\nu}\varphi = \sum(R, AR_1R_2\ldots R_{\nu})(1+\varepsilon_1(R_1))(1+\varepsilon_2(R_2))\ldots(1+\varepsilon_{\nu}(R_{\nu})),\]
wo \(R,\penalty300  R_1,\penalty300  \ldots R_{\nu}\) unabhängig von einander alle Charakteristiken durchlaufen. Oder es ist
\[2^{2\varrho+\nu}\varphi = \sum\limits_{R}(R, A)[\sum\limits_{R_1}(R, R_1)(1+\varepsilon_1(R_1))]\ldots[\sum(R, R_{\nu})(1+\varepsilon_{\nu}(R_{\nu}))].\]

Ist \(R=O\), so ist
\[\sum(O, R_1)(1+\varepsilon_1(R_1))=2^{2\varrho}+\varepsilon_12^{\varrho}=2^{\varrho}(2^{\varrho}+\varepsilon_1).\]
Der entsprechende Theil der Summe ist also \(2^{\varrho\nu}(2^{\varrho}+\varepsilon_1)\ldots(2^{\varrho}+\varepsilon_{\nu})\). Ist \(R\) von \(O\) verschieden, so ist
\[\sum\limits_{R_1}(R, R_1)(1+\varepsilon_1(R_1))=\varepsilon_1(R)\sum(RR_1)=\varepsilon_1(R)2^{\varrho}.\]
Der entsprechende Theil der Summe ist also \(2^{\varrho\nu}\varepsilon_1\varepsilon_2\ldots\varepsilon_{\nu}\) multiplicirt mit \(\sum(R)^{\nu}(R, A)\), wo \(R\) alle Charakteristiken ausser \(O\) durchläuft, oder mit
\[\sum(R)^{\nu}(R, A)-1 = \psi-1,\]
wo \(R\) alle Charakteristiken durchläuft. Ist \(\nu\) ungerade, so ist
\[\psi=\sum(R)(R, A)=(A)\sum(AR)=(A)2^{\varrho}.\] \NFolio{F21}{192}Ist \(\nu\) gerade, so ist \(\psi=\sum(R, A)\). Demnach ist
\[\varphi = 2^{\varrho\nu-2\varrho-\nu}[(2^{\varrho}+\varepsilon_1)(2^{\varrho}+\varepsilon_2)\ldots(2^{\varrho}+\varepsilon_{\nu})+\varepsilon_1\varepsilon_2\ldots\varepsilon_{\nu}(\psi-1)], \tag{13.}\]
wo \(\psi=(A)2^{\varrho}\) ist, falls \(\nu\) ungerade, \(\psi=0\), falls \(\nu\) gerade und \(A\) von \(O\) verschieden, \(\psi=2^{2\varrho}\), falls \(\nu\) gerade und \(A=O\) ist. In dieser Formel sind auch alle die Zerlegungen von \(A\) in \(\nu\) Charakteristiken mitgezählt, in denen mehrere der Charakteristiken \(X_1,\penalty300  X_2,\penalty300  \ldots X_{\nu}\) einander congruent sind, und es sind auch die als verschieden gezählt, in denen sich die Summanden nur durch die Reihenfolge unterscheiden; z. B. ist die Anzahl der Zerlegungen einer von \(O\) verschiedenen Charakteristik in zwei von den Charakteren \(\varepsilon\) und \(\varepsilon'\) gleich \(2^{\varrho-2}(2^{\varrho}+\varepsilon+\varepsilon')\), also die Anzahl der Zerlegungen in eine gerade und eine ungerade gleich \(2^{2\varrho-2}\), und die Anzahl der Zerlegungen in zwei vom Charakter \(\varepsilon\) gleich \(2^{\varrho-2}(2^{\varrho-1}+\varepsilon)(=\frac{1}{2}\varphi)\). Auf einem ähnlichen Wege wie oben findet man die Anzahl der Zerlegungen einer gegebenen Charakteristik vom Charakter \(\varepsilon\) in drei verschiedene von den Charakteren \(\alpha\), \(\beta\), \(\gamma\) gleich
\[\frac{(2^{\varrho}-\varepsilon)(2^{\varrho}+\varepsilon+\alpha+\beta+\gamma)(2^{\varrho}+\varepsilon+\alpha\beta\gamma)(2^{\varrho}-\varepsilon-\alpha\beta\gamma)}{\pm 16(\alpha+\beta+\gamma)},\]
oder wenn man \(\alpha\beta\gamma+\alpha+\beta+\gamma=4\delta\) setzt, wo \(\delta\) eine ganze Zahl ist, gleich
\[\frac{(2^{\varrho}-\varepsilon)(2^{\varrho}-\varepsilon-\alpha\beta\gamma)(2^{\varrho-1}+\delta)(2^{\varrho-1}+\delta+\varepsilon)}{\pm 4(\alpha+\beta+\gamma)}.\]

Jeder Charakteristik \Go{de-q-F21-1-1}{(1.)} entspricht ein System simultaner halber Perioden
\[\frac{1}{2}\mu_1+\frac{1}{2}\sum\tau_{1\beta}\nu_{\beta},\quad \ldots\quad \frac{1}{2}\mu_{\varrho}+\frac{1}{2}\sum\tau_{\varrho\beta}\nu_{\beta},\]
welches im Folgenden ebenfalls mit \(A\) bezeichnet wird, und eine Thetafunction von \(\varrho\) Variabeln \(v_1,\penalty300  v_2,\penalty300  \ldots v_{\varrho}\)
\[\vartheta[A](v) = \sum e^{2i\pi\sum(v_{\alpha}+\frac{1}{2}\mu_{\alpha})(n_{\alpha}+\frac{1}{2}\nu_{\alpha})+i\pi\sum\tau_{\alpha\beta}(n_{\alpha}+\frac{1}{2}\nu_{\alpha})(n_{\beta}+\frac{1}{2}\nu_{\beta})}.\]
Ist \Go{de-q-F21-1-2}{(2.)} eine zweite Charakteristik, so ist
\[\begin{aligned} &\vartheta[ABB](v) = \binom{A}{B}\vartheta[A](v),\\ &\vartheta[A](v+B) = e^{-\frac{i\pi}{2}\sum\nu'_{\alpha}(\mu_{\alpha}+\mu'_{\alpha})-i\pi\sum\nu'_{\alpha}v_{\alpha}-\frac{i\pi}{4}\sum\tau_{\alpha\beta}\nu'_{\alpha}\nu'_{\beta}}\vartheta[AB](v),\\ &\vartheta[A](v+2B) = (A, B)e^{-2i\pi\sum\nu'_{\alpha}v_{\alpha}-i\pi\sum\tau_{\alpha\beta}\nu'_{\alpha}\nu'_{\beta}}\vartheta[A](v),\\ &\vartheta[A](v+C):\vartheta[B](v+C) = e^{-\frac{i\pi}{2}\begin{vmatrix} C\\ A \end{vmatrix}}\vartheta[AC](v):e^{-\frac{i\pi}{2}\begin{vmatrix} C\\ B \end{vmatrix}}\vartheta[BC](v),\\ &\vartheta[A](v+2C):\vartheta[B](v+2C) = (A, C)\vartheta[A](v):(B, C)\vartheta[B](v). \end{aligned}\] \NFolio{F21}{193}Für ein Product von der Form \(\vartheta[A](u)\vartheta[A](v)\vartheta[A](w)\) werde ich kurz \(\vartheta[A](u)(v)(w)\) schreiben. Am häufigsten wird dann im Folgenden die Formel
\[\vartheta[A](u+C)(v+C):\vartheta[B](u+C)(v+C)=\binom{C}{A}\vartheta[AC](u)(v):\binom{C}{B}\vartheta[BC](u)(v)\]
gebraucht werden. Ist \(\vartheta(v)\) irgend eine der \(2^{2\varrho}\) Functionen \(\vartheta[A](v)\), und sind \(h_1,\penalty300  h_2,\penalty300  \ldots h_{\varrho}\) beliebige Grössen, so bezeichne ich \(\sum\frac{\partial\vartheta}{\partial v_{\mu}}h_{\mu}\) mit \(\vartheta'(v)\) und \(\sum\frac{\partial^2\vartheta}{\partial v_{\mu}\partial v_{\nu}}h_{\mu}h_{\nu}\) mit \(\vartheta''(v)\).

\Head{\SecMark{F21-s2}{§ 2. Göpelsche Systeme von Charakteristiken}§. 2.}
\Head{\emph{Göpel}sche Systeme von Charakteristiken.}
Wir stellen uns die Aufgabe, ein System von Charakteristiken \(A,\penalty300  A_1,\penalty300  A_2,\penalty300  \ldots\) in der allgemeinsten Weise so zu bestimmen, dass zwischen je drei derselben die Relation\FA{q-F21-2-1}
\[|A_{\alpha}, A_{\beta}, A_{\gamma}| \equiv 0 \tag{1.}\]
besteht. Diese Bedingungen sind nicht unter einander unabhängig. Nach Formel \Go{de-q-F21-1-8}{(8.)}, \Go{de-F21-s1}{§. 1} sind sie sämmtlich erfüllt, falls zwischen je zwei der gegebenen Charakteristiken die Bedingung \(|A,\penalty300  A_{\alpha},\penalty300  A_{\beta}|\equiv 0\) besteht, oder wenn man
\[AA_{\alpha} \equiv P_{\alpha}, \tag{2.}\]
also speciell \(P\equiv O\) setzt, zwischen je zwei der Charakteristiken \(P_1,\penalty300  P_2,\penalty300  P_3,\penalty300  \ldots\) die Bedingung\FA{q-F21-2-3}
\[|P_{\alpha}, P_{\beta}| \equiv 0. \tag{3.}\]
Nun ist aber die Congruenz \(|P_1, P_2P_3|\equiv 0\) eine Folge aus den Congruenzen \(|P_1, P_2|\equiv 0\) und \(|P_1, P_3|\equiv 0\). Sind daher unter den Charakteristiken \(P_{\alpha}\) etwa \(P_1,\penalty300  P_2,\penalty300  \ldots P_{\mu}\) unabhängig, und alle anderen Combinationen derselben, so braucht die Relation \Go{de-q-F21-2-3}{(3.)} nur für alle Paare \(\alpha\), \(\beta\) der Zahlen von 1 bis \(\mu\) zu bestehen.

Sind \(P_1,\penalty300  P_2,\penalty300  \ldots P_{\lambda}\) irgend \(\lambda\) unabhängige Charakteristiken, die paarweise in der Beziehung \Go{de-q-F21-2-3}{(3.)} zu einander stehen, so haben die \(\lambda\) unabhängigen linearen Congruenzen \(|P_1,\penalty300  X|\equiv 0,\penalty300  \ldots |P_{\lambda},\penalty300  X|\equiv 0\) zwischen \(2\varrho\) Unbekannten \(2^{2\varrho-\lambda}\) Lösungen. Unter denselben befinden sich die \(2^{\lambda}\) Combinationen der gegebenen \(\lambda\) Charakteristiken. Mithin haben jene Congruenzen \(2^{2\varrho-\lambda}-2^{\lambda}=2^{\lambda}(2^{2(\varrho-\lambda)}-1)\) von \(P_1,\penalty300  P_2,\penalty300  \ldots P_{\lambda}\) unabhängige Lösungen. Diese Zahl ist positiv, wenn \(\lambda<\varrho\) ist, dagegen 0, wenn \(\lambda=\varrho\) ist. Die \NFolio{F21}{194}oben mit \(\mu\) bezeichnete Zahl kann daher \(=\varrho\), aber nicht \(>\varrho\) sein. Ist \(\mu=\varrho\), so heisst das System der \(\varrho+1\) wesentlich unabhängigen Charakteristiken \(A,\penalty300  A_1,\penalty300  \ldots A_{\varrho}\) und ihrer wesentlichen Combinationen ein \emph{Göpelsches System}, und \(A,\penalty300  A_1,\penalty300  \ldots A_{\varrho}\) heisst eine \emph{Basis} dieses Systems. Um eine solche Basis zu finden, wähle man \(A\) beliebig, was auf \(2^{2\varrho}\) Arten möglich ist, alsdann \(A_1\) von \(A\) (oder \(P_1\) von \(O\)) verschieden, was auf \(2^{2\varrho}-1\) Arten möglich ist, alsdann für \(A_2\) eine von \(A\) und \(A_1\) verschiedene Lösung der Congruenz \(|A,\penalty300  A_1,\penalty300  A_2|\equiv 0\), was auf \(2^{2\varrho-1}-2\) Arten möglich ist, u. s. w. Allgemein kann man, nachdem \(A,\penalty300  A_1,\penalty300  \ldots A_{\lambda}\) bestimmt sind, \(A_{\lambda+1}\) auf \(2^{\lambda}(2^{2(\varrho-\lambda)}-1)\) Arten wählen, also \(A_{\varrho}\) auf \(2^{\varrho+1}-2^{\varrho-1}\) Arten. Sind dann \(A_{\varrho+1},\penalty300  A_{\varrho+2},\penalty300  \ldots A_{r-1}\), wo
\[r = 2^{\varrho} \tag{4.}\]
gesetzt ist, die wesentlichen Combinationen jener Charakteristiken, so bilden \(A,\penalty300  A_1,\penalty300  \ldots A_{r-1}\) ein \emph{Göpel}sches System. Man erhält dasselbe auch, indem man zu allen Combinationen von \(P_1,\penalty300  P_2,\penalty300  \ldots P_{\varrho}\) die Charakteristik \(A\) hinzufügt.

Ist umgekehrt ein \emph{Göpel}sches System von \(r\) Charakteristiken \(A,\penalty300  A_1,\penalty300  \ldots A_{r-1}\) gegeben, so befinden sich unter ihnen, wie oben gezeigt, nicht mehr als \(\varrho+1\) wesentlich unabhängige, aber auch nicht weniger, weil die Anzahl der wesentlichen Combinationen von \(\mu+1\) solchen Charakteristiken gleich \(2^{\mu}\) ist. Um in der allgemeinsten Weise eine Basis \(A,\penalty300  A_1,\penalty300  \ldots A_{\varrho}\) des gegebenen Systems zu ermitteln, nehme man für \(A,\penalty300  A_1,\penalty300  A_2\) drei beliebige Charakteristiken desselben, so dass \(A\) auf \(r\), alsdann \(A_1\) auf \(r-1\), alsdann \(A_2\) auf \(r-2\) Arten gewählt werden kann. Alsdann kann die Charakteristik \(A_3\), da sie von \(A,\penalty300  A_1,\penalty300  A_2\) und \(AA_1A_2\) verschieden sein muss, auf \(r-4\) Arten gewählt werden; u. s. w. Allgemein darf \(A_{\lambda+1}\) keine wesentliche Combination der \(\lambda+1\) wesentlich unabhängigen Charakteristiken \(A,\penalty300  A_1,\penalty300  \ldots A_{\lambda}\) sein, kann also auf \(r-2^{\lambda}=2^{\lambda}(2^{\varrho-\lambda}-1)\) Arten gewählt werden. Aus diesen Erörterungen ergiebt sich, dass die Anzahl der \emph{Göpel}schen Systeme gleich
\[\frac{2^{2\varrho}(2^{2\varrho}-1)(2^{2\varrho-2}-1)(2^{2\varrho-4}-1)\ldots(2^2-1)2^{\frac{\varrho(\varrho-1)}{2}}}{2^{\varrho}(2^{\varrho}-1)(2^{\varrho-1}-1)(2^{\varrho-2}-1)\ldots(2-1)2^{\frac{\varrho(\varrho-1)}{2}}},\]
oder gleich\FA{q-F21-2-5}
\[2^{\varrho}(2^{\varrho}+1)(2^{\varrho-1}+1)\ldots(2^2+1)(2+1) \tag{5.}\]
ist.

\NFolio{F21}{195}Wir wenden uns jetzt zur Untersuchung der Frage, was für Charaktere die Charakteristiken eines \emph{Göpel}schen Systems haben können. Seien \(A,\penalty300  A_1,\penalty300  \ldots A_{\lambda}\) \(\lambda+1\) wesentlich unabhängige Charakteristiken eines solchen Systems. Sei \(AA_{\alpha}=P_{\alpha}\), sei \(\varepsilon=\pm 1\) ein gegebener Charakter und sei \(\psi(\varepsilon)\) die Anzahl der Charakteristiken \(A_{\lambda+1}=AX\), welche den Gleichungen\FA{q-F21-2-6}
\[(P_1, X)=1,\quad \ldots\quad (P_{\lambda}, X)=1,\quad (AX)=\varepsilon \tag{6.}\]
genügen. Dann ist
\[\psi(1)+\psi(-1) = 2^{2\varrho-\lambda}\]
und
\[2^{\lambda}(\psi(1)-\psi(-1)) = \sum(AR)(1+(P_1, R))(1+(P_2, R))\ldots(1+(P_{\lambda}, R)),\]
wo sich die Summe über alle Charakteristiken \(R\) erstreckt. Führt man auf der rechten Seite die Multiplication aus, so erhält man lauter Glieder von der Form
\[\sum(AR)(P_1, R)\ldots(P_{\varkappa}, R)=(A)(AP_1\ldots P_{\varkappa})\sum(AP_1\ldots P_{\varkappa}R)=(A)(AP_1\ldots P_{\varkappa})2^{\varrho}.\]
Ferner ist
\[(A)(AP_1\ldots P_{\varkappa})=(A)^{\varkappa}(AP_1)\ldots(AP_{\varkappa})=(A)^{\varkappa}(A_1)\ldots(A_{\varkappa}),\]
also wenn \(\varkappa\) gerade ist, \((A_1)\ldots(A_{\varkappa})\), und wenn \(\varkappa\) ungerade ist, \((A)(A_1)\ldots(A_{\varkappa})\), in beiden Fällen das Product einer geraden Anzahl der Charaktere \((A),\penalty300  (A_1),\penalty300  \ldots (A_{\lambda})\). Die doppelte Summe aller Producte einer geraden Anzahl dieser Charaktere ist aber gleich
\[(1+(A))(1+(A_1))\ldots(1+(A_{\lambda}))+(1-(A))(1-(A_1))\ldots(1-(A_{\lambda})).\]
Dieser Ausdruck ist \(2^{\lambda+1}\), wenn \(A,\penalty300  A_1,\penalty300  \ldots A_{\lambda}\) alle denselben Charakter haben, aber 0, wenn dies nicht der Fall ist. Ist also \(\delta=(A)\), falls \(A,\penalty300  A_1,\penalty300  \ldots A_{\lambda}\) alle denselben Charakter haben, und \(\delta=0\) im entgegengesetzten Falle, so ergiebt sich aus der obigen Deduction, dass
\[\psi(1)-\psi(-1) = 2^{\varrho}\delta^2\]
ist. Demnach ist
\[\psi(\varepsilon) = 2^{2\varrho-\lambda-1}+\varepsilon\delta^22^{\varrho-1}. \tag{7.}\]

Durchläuft \(V\) alle wesentlichen Combinationen von \(A,\penalty300  A_1,\penalty300  \ldots A_{\lambda}\), und ist \(\chi(\varepsilon)\) die Anzahl derjenigen unter ihnen, deren Charakter gleich \(\varepsilon\) ist, so ist \(\chi(1)-\chi(-1)=\sum(V)\). Nun ergiebt sich aber aus den Gleichungen \Go{de-q-F21-2-1}{(1.)}, dass
\[(V)=(A_{\alpha}A_{\beta}A_{\gamma}\ldots)=(A_{\alpha})(A_{\beta})(A_{\gamma})\ldots\]
ist, falls die Anzahl der Charakteristiken \(A_{\alpha},\penalty300  A_{\beta},\penalty300  A_{\gamma},\penalty300  \ldots\) ungerade ist. Mithin ist\NFolio{F21}{196}
\[2\sum(V) = (1+(A))(1+(A_1))\ldots(1+(A_{\lambda}))-(1-(A))(1-(A_1))\ldots(1-(A_{\lambda}))\]
und folglich \(\chi(1)-\chi(-1)=2^{\lambda}\delta\). Da ferner \(\chi(1)+\chi(-1)=2^{\lambda}\) ist, so ist\FA{q-F21-2-8}
\[\chi(\varepsilon) = 2^{\lambda-1}(1+\varepsilon\delta). \tag{8.}\]
Bezeichnet man also mit \(\varphi(\varepsilon)=\psi(\varepsilon)-\chi(\varepsilon)\) die Anzahl der von \(A,\penalty300  A_1,\penalty300  \ldots A_{\lambda}\) wesentlich unabhängigen Lösungen der Gleichungen \Go{de-q-F21-2-6}{(6.)}, so ist
\[\varphi(\varepsilon) = 2^{2\varrho-\lambda-1}+\varepsilon\delta^22^{\varrho-1}-2^{\lambda-1}-2^{\lambda-1}\varepsilon\delta.\]
Haben also die gegebenen Charakteristiken nicht alle denselben Charakter, so ist
\[\varphi(\varepsilon) = 2^{\lambda-1}(2^{\varrho-\lambda}+1)(2^{\varrho-\lambda}-1), \tag{9.}\]
also von \(\varepsilon\) unabhängig und positiv, so lange \(\lambda<\varrho\) ist. Haben sie aber alle denselben Charakter \(\delta(=\pm 1)\), so ist
\[\varphi(\varepsilon) = 2^{\lambda-1}(2^{\varrho-\lambda}-\delta)(2^{\varrho-\lambda}+\delta+\varepsilon). \tag{10.}\]
So lange \(\lambda<\varrho\) ist, ist dieser Ausdruck positiv, ausser wenn \(\delta=\varepsilon=-1\) und \(\lambda=\varrho-1\) ist. Daraus folgt:

I. \emph{Die \(\varrho+1\) Charakteristiken der Basis eines Göpelschen Systems können nicht alle ungerade sein, sonst aber beliebige Charaktere haben.}

Ist \(\lambda=\varrho\), so kann also \(\delta\) nicht \(-1\) sein. Ist \(\delta=0\), so ist \(\chi(\varepsilon)=2^{\varrho-1}\), ist \(\delta=1\), so ist \(\chi(1)=2^{\varrho}\), \(\chi(-1)=0\). Die Charakteristiken eines \emph{Göpel}schen Systems sind also entweder alle gerade, oder zur Hälfte gerade, zur Hälfte ungerade, je nachdem die Charakteristiken der Basis alle gerade oder zum Theil ungerade sind. Im letzteren Falle kann man als Basis stets ein System von \(\varrho\) geraden und einer ungeraden Charakteristik wählen. Denn sind \(A_1,\penalty300  A_2,\penalty300  \ldots A_{\lambda}\) \(\lambda\) wesentlich unabhängige gerade Charakteristiken des Systems, so ist die Anzahl ihrer wesentlichen Combinationen, die nach \Go{de-q-F21-2-8}{(8.)} sämmtlich gerade sind, gleich \(2^{\lambda-1}\), also \(<2^{\varrho-1}\), falls \(\lambda<\varrho\) ist. Es giebt daher in dem System noch gerade Charakteristiken, die von jenen wesentlich unabhängig sind. Sind nun von den Charakteristiken der Basis eines \emph{Göpel}schen Systems \(A_1,\penalty300  A_2,\penalty300  \ldots A_{\varrho}\) gerade und \(A\) ungerade, so sind die Summen einer ungeraden Anzahl der Charakteristiken \(A_1,\penalty300  A_2,\penalty300  \ldots A_{\varrho}\) die \(2^{\varrho-1}\) geraden, und die Summen einer geraden Anzahl, vermehrt um \(A\), die \(2^{\varrho-1}\) ungeraden Charakteristiken des Systems\Fn{Mit Hülfe des in der Einleitung erwähnten Satzes folgt daraus, dass durch Transformation erster Ordnung nicht nur jedes \emph{Göpel}sche System, dessen Charakteristiken alle gerade sind, in jedes andere derselben Art (und zwar auf \((2^{\varrho}-1)(2^{\varrho-1}-1)\ldots(2^2-1)2^{\varrho\varrho}\) Weisen), sondern auch jedes \emph{Göpel}sche System, dessen Charakteristiken theils gerade und theils ungerade sind, in jedes andere derselben Art (und zwar auf \((2^{\varrho-1}-1)(2^{\varrho-2}-1)\ldots(2^2-1)2^{\varrho\varrho}\) Weisen) transformirt werden kann.}.

\NFolio{F21}{197}Bilden \(A,\penalty300  A_1,\penalty300  \ldots A_{r-1}\) ein \emph{Göpel}sches System und ist \(C\) eine beliebige Charakteristik, so bilden nach Formel \Go{de-q-F21-1-7}{(7.)} \Go{de-F21-s1}{§. 1} auch \(CA,\penalty300  CA_1,\penalty300  \ldots CA_{r-1}\) ein \emph{Göpel}sches System. Die Gesammtheit der Systeme, welche auf diese Weise aus einem erhalten werden, indem man für \(C\) alle Charakteristiken setzt, nenne ich einen \emph{Complex Göpelscher Systeme}. Ist \(AA_{\alpha}=P_{\alpha}\), so ist auch \(P,\penalty300  P_1,\penalty300  \ldots P_{r-1}\) ein System des Complexes. Die Charakteristiken desselben bilden eine \emph{Gruppe}, d. h. die Summe von je zwei derselben ist wieder unter ihnen enthalten. Die Charakteristiken \(P_{\alpha},\penalty300  P_{\alpha}P_1,\penalty300  P_{\alpha}P_2,\penalty300  \ldots P_{\alpha}P_{r-1}\) unterscheiden sich daher von \(P,\penalty300  P_1,\penalty300  P_2,\penalty300  \ldots P_{r-1}\) nur durch die Anordnung. Da diese Gruppe von der Ordnung \(r\) eine Untergruppe der aus allen Charakteristiken gebildeten Gruppe von der Ordnung \(r^2\) ist, so lassen sich nach dem \emph{Lagrange}schen Fundamentalsatze der Gruppentheorie (vergl. dieses Journal Bd. 86, S. 224) \(\frac{r^2}{r}=r\) Charakteristiken \(B,\penalty300  B_1,\penalty300  \ldots B_{r-1}\) so bestimmen, dass\FA{q-F21-2-11}
\[B_{\alpha},\quad B_{\alpha}P_1,\quad B_{\alpha}P_2,\quad \ldots\quad B_{\alpha}P_{r-1}, \qquad (\alpha=0, 1, \ldots r-1) \tag{11.}\]
die sämmtlichen \(2^{2\varrho}\) Charakteristiken sind. Mithin ist die Anzahl der \emph{Göpel}schen Systeme eines Complexes \(2^{\varrho}\), folglich nach \Go{de-q-F21-2-5}{(5.)} die Anzahl der Complexe
\[(2^{\varrho}+1)(2^{\varrho-1}+1)\ldots(2^2+1)(2+1), \tag{12.}\]
und jede Charakteristik kommt in einem und nur in einem Systeme eines Complexes vor. Da jede \emph{Gruppe} die Charakteristik \(O\) enthalten muss, so ist daher \(P,\penalty300  P_1,\penalty300  \ldots P_{r-1}\) das einzige System des oben betrachteten Complexes, dessen Charakteristiken eine Gruppe bilden.

Seien \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \ldots\varepsilon_{\varrho}\) gegebene Charaktere (d. h. gleich \(\pm 1\)). Bilden \(A,\penalty300  A_1,\penalty300  \ldots A_{\varrho}\) eine Basis des betrachteten \emph{Göpel}schen Systems, so sind \(P_1,\penalty300  P_2,\penalty300  \ldots P_{\varrho}\) unabhängig, und mithin haben die linearen Congruenzen\FA{q-F21-2-13}
\[(P_1, X)=\varepsilon_1,\quad (P_2, X)=\varepsilon_2,\quad \ldots\quad (P_{\varrho}, X)=\varepsilon_{\varrho} \tag{13.}\]
\(2^{\varrho}\) Lösungen. Dieselben werden aus einer unter ihnen erhalten, indem man zu derselben die \(2^{\varrho}\) Lösungen der \(\varrho\) Congruenzen \((P_{\lambda}, X)=1\) hinzufügt. Diesen Congruenzen genügen aber die \(r\) Charakteristiken \(P,\penalty300  P_1,\penalty300  \ldots P_{r-1}\). Daher werden die Gleichungen \Go{de-q-F21-2-13}{(13.)} durch die sämmtlichen Charakteristiken eines bestimmten Systems des Complexes \Go{de-q-F21-2-11}{(11.)} befriedigt, und folglich ist jedes System dieses Complexes durch \(\varrho\) bestimmte Charaktere \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \ldots\varepsilon_{\varrho}\) charakterisirt. Besonders bemerkenswerth ist das System, für welches \(\varepsilon_{\lambda}=(P_{\lambda})\) ist, dessen Charakteristiken also den Congruenzen \(|P_{\lambda}, X|\equiv|P_{\lambda}|\) \NFolio{F21}{198}genügen. Da diese mit \((P_{\lambda}X)=(X)\) gleichbedeutend sind, so haben die Charakteristiken dieses Systems alle denselben Charakter, sind also nach Satz I. sämmtlich gerade. Da es nicht mehr als ein den Gleichungen \((P_{\lambda}, X)=(P_{\lambda})\) genügendes System des Complexes giebt, so folgt daraus:

II. \emph{Unter den \(2^{\varrho}\) Göpelschen Systemen eines Complexes giebt es eins, dessen Charakteristiken sämmtlich gerade sind, und \(2^{\varrho}-1\), deren Charakteristiken zur Hälfte gerade und zur Hälfte ungerade sind.}

Die Anzahl der \emph{Göpel}schen Systeme, die aus lauter geraden Charakteristiken bestehen, ist demzufolge
\[(2^{\varrho}+1)(2^{\varrho-1}+1)\ldots(2^2+1)(2+1), \tag{14.}\]
die Anzahl derjenigen, deren Charakteristiken zur Hälfte gerade und zur Hälfte ungerade sind,
\[(2^{\varrho}-1)(2^{\varrho}+1)(2^{\varrho-1}+1)\ldots(2^2+1)(2+1). \tag{15.}\]

Zwischen je zwei der Charakteristiken \(P,\penalty300  P_1,\penalty300  \ldots P_{r-1}\) besteht die Beziehung
\[\binom{P_{\alpha}}{P_{\beta}} = \binom{P_{\beta}}{P_{\alpha}}. \tag{16.}\]
Die vierte Einheitswurzel \(\sqrt{(P_{\alpha})}\) werden wir im Folgenden kurz mit \(\sqrt{P_{\alpha}}\) bezeichnen und über die Vorzeichen dieser \(r\) Wurzeln die folgende Verfügung treffen. Sei \(\sqrt{P}=1\), und mögen \(\sqrt{P_1},\penalty300  \sqrt{P_2},\penalty300  \ldots\sqrt{P_{\varrho}}\) beliebig gewählt werden, was auf \(r\) Weisen möglich ist. Sind \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots\) Zahlen von 1 bis \(\varrho\), so sei dann
\[\sqrt{P_{\alpha}P_{\beta}P_{\gamma}}\cdots = \sqrt{P_{\alpha}}\sqrt{P_{\beta}}\sqrt{P_{\gamma}}\cdots\binom{P_{\alpha}}{P_{\beta}}\binom{P_{\alpha}}{P_{\gamma}}\binom{P_{\beta}}{P_{\gamma}}\cdots,\text{\Sic{f201}}\]
also z. B.
\[\begin{gathered} \sqrt{P_{\alpha}P_{\beta}}=\sqrt{P_{\alpha}}\sqrt{P_{\beta}}\binom{P_{\alpha}}{P_{\beta}}=\sqrt{P_{\alpha}}\sqrt{P_{\beta}}\binom{P_{\beta}}{P_{\alpha}},\\ 1=\sqrt{P}=\sqrt{P_{\alpha}P_{\alpha}}=\sqrt{P_{\alpha}}\sqrt{P_{\alpha}}\binom{P_{\alpha}}{P_{\alpha}},\\ \sqrt{P_{\alpha}}=\sqrt{P_{\alpha}P_{\beta}P_{\beta}}=\sqrt{P_{\alpha}}\sqrt{P_{\beta}}\sqrt{P_{\beta}}\binom{P_{\alpha}}{P_{\beta}}\binom{P_{\alpha}}{P_{\beta}}\binom{P_{\beta}}{P_{\beta}}. \end{gathered}\]
Daraus folgt, dass allgemein, wenn \(\alpha\), \(\beta\) irgend zwei der Zahlen von 0 bis \(r-1\) bedeuten,\FA{q-F21-2-17}
\[\sqrt{P_{\alpha}P_{\beta}} = \sqrt{P_{\alpha}}\sqrt{P_{\beta}}\binom{P_{\beta}}{P_{\alpha}} \tag{17.}\]
ist, also der zwischen den Vorzeichen der Wurzeln \(\sqrt{P_{\alpha}}\) festgesetzte Zusammenhang von der Wahl der Basis unabhängig ist. Denn ist \(P_{\alpha}\equiv P_{\varkappa}P_{\lambda}\ldots\), \(P_{\beta}\equiv P_{\xi}P_{\eta}\ldots\), wo \(\varkappa,\penalty300  \lambda,\penalty300  \ldots,\penalty300  \xi,\penalty300  \eta,\penalty300  \ldots\) Zahlen von 1 bis \(\varrho\) sind, so ist\NFolio{F21}{199}
\[\begin{gathered} \sqrt{P_{\alpha}P_{\beta}}=\left[\sqrt{P_{\varkappa}}\sqrt{P_{\lambda}}\cdots\binom{P_{\lambda}}{P_{\varkappa}}\cdots\right]\left[\sqrt{P_{\xi}}\sqrt{P_{\eta}}\cdots\binom{P_{\eta}}{P_{\xi}}\cdots\right]\binom{P_{\xi}}{P_{\varkappa}}\binom{P_{\xi}}{P_{\lambda}}\binom{P_{\eta}}{P_{\varkappa}}\binom{P_{\eta}}{P_{\lambda}}\cdots\\ =\sqrt{P_{\alpha}}\sqrt{P_{\beta}}\binom{P_{\beta}}{P_{\alpha}}. \end{gathered}\]
Für \(\sqrt{P_{\alpha}}\) werde ich auch \(\sqrt{AA_{\alpha}}\) schreiben.

\Head{\SecMark{F21-s3}{§ 3. Das Additionstheorem}§. 3.}
\Head{Das Additionstheorem.}
Zwischen je \(2^{\varrho}+1\) Thetafunctionen zweiter Ordnung der Variabeln \(u_1,\penalty300  u_2,\penalty300  \ldots u_{\varrho}\), welche bei Vermehrung der Argumente um simultane halbe Perioden mit den nämlichen Exponentialfactoren multiplicirt werden, besteht eine homogene lineare Gleichung. Ist also \(A,\penalty300  A_1,\penalty300  \ldots A_{r-1}\) ein \emph{Göpel}sches System und ist \(AA_{\alpha}=P_{\alpha}\), so müssen sich Constanten \(c\), \(c_{\alpha}\), die nicht sämmtlich Null sind, so bestimmen lassen, dass
\[c\vartheta[A](u+v)(u-v) = \sum c_{\alpha}\vartheta[AP_{\alpha}](u+b)(u-b) \tag{\(\alpha\).}\]
ist. Setzt man \(u=a+P_{\beta}\), so erhält man zur Bestimmung der Constanten die Relation
\[c\vartheta[AP_{\beta}](a+v)(a-v) = \sum\limits_{\alpha}c_{\alpha}\binom{P_{\beta}}{P_{\alpha}}\vartheta[AP_{\alpha}P_{\beta}](a+b)(a-b). \tag{\(\beta\).}\]
Multiplicirt man mit \(\sqrt{P_{\beta}}\) und summirt nach \(\beta\) von 0 bis \(r-1\), so findet man
\[c\sum\limits_{\beta}\sqrt{P_{\beta}}\vartheta[AP_{\beta}](a+v)(a-v) = \sum\limits_{\alpha,\beta}c_{\alpha}\binom{P_{\beta}}{P_{\alpha}}\sqrt{P_{\beta}}\vartheta[AP_{\alpha}P_{\beta}](a+b)(a-b).\]
In der Doppelsumme auf der rechten Seite führe ich für \(\beta\) einen neuen Summationsbuchstaben \(\gamma\) ein, indem ich \(P_{\beta}=P_{\alpha}P_{\gamma}\) setze. Durchläuft dann für einen bestimmten Werth von \(\alpha\) der Buchstabe \(\beta\) die Zahlen von 0 bis \(r-1\), so durchläuft \(\gamma\) dieselben Zahlen, nur in einer anderen Reihenfolge. Durch diese Substitution geht daher jene Doppelsumme nach \Go{de-q-F21-2-17}{(17.)}, \Go{de-F21-s2}{§. 2} über in
\[\begin{aligned} &\sum\limits_{\alpha,\gamma}c_{\alpha}\binom{P_{\alpha}P_{\gamma}}{P_{\alpha}}\sqrt{P_{\alpha}P_{\gamma}}\vartheta[AP_{\gamma}](a+b)(a-b)\\ &= \sum\limits_{\alpha,\gamma}c_{\alpha}(P_{\alpha})\sqrt{P_{\alpha}}\sqrt{P_{\gamma}}\vartheta[AP_{\gamma}](a+b)(a-b)\\ &= \left(\sum\limits_{\alpha}\frac{c_{\alpha}}{\sqrt{P_{\alpha}}}\right)(\sum\limits_{\gamma}\sqrt{P_{\gamma}}\vartheta[AP_{\gamma}](a+b)(a-b)). \end{aligned}\]
Der Ausdruck \(\sum\sqrt{P_{\gamma}}\vartheta[AP_{\gamma}](a+b)(a-b)\) ist für unbestimmte Werthe der Argumente \(a\), \(b\) von Null verschieden. Denn setzt man \(a+b=x\), \(a-b=y\), und giebt den Variabeln \(y\) solche Werthe, dass die \(r\) Functionen \(\vartheta[AP_{\gamma}](y)\) \NFolio{F21}{200}nicht sämmtlich verschwinden, so ist \(\sum\sqrt{P_{\gamma}}\vartheta[AP_{\gamma}](x)(y)\) nicht für beliebige Werthe der Veränderlichen \(x\) gleich Null, weil zwischen den Thetafunctionen keine linearen Relationen bestehen\Fn{Ist nämlich \(\sum k_R\vartheta[R](u)=0\), so ergiebt sich durch Vermehrung von \(u\) um \(2S\)
\[\sum k_R(R, S)\vartheta[R](u)=0 \quad\text{oder}\quad \sum k_R(AR, S)\vartheta[R](u)=0;\]
durch Summation über alle Charakteristiken \(S\) folgt daraus \(k_A2^{2\varrho}\vartheta[A](u)=0\), also \(k_A=0\).}. Man kann daher durch jenen Ausdruck dividiren und erhält so
\[\sum\frac{c_{\beta}}{\sqrt{P_{\beta}}} = c\frac{\sum\sqrt{P_{\beta}}\vartheta[AP_{\beta}](a+v)(a-v)}{\sum\sqrt{P_{\gamma}}\vartheta[AP_{\gamma}](a+b)(a-b)}. \tag{\(\gamma\).}\]
Daraus ergiebt sich, da die Verhältnisse der Grössen \(c_{\beta}\) von \(a\) unabhängig sind, die Relation\Fn{Durch Transformation zweiter Ordnung geht dieselbe in eine Identität von der Form \((\varphi(u)\psi(v))(\varphi(a)\psi(b))=(\varphi(u)\psi(b))(\varphi(a)\psi(v))\) über.}\FA{q-F21-3-1}
\[\left\{\begin{aligned} &(\sum\sqrt{AA_{\alpha}}\vartheta[A_{\alpha}](u+v)(u-v))(\sum\sqrt{AA_{\alpha}}\vartheta[A_{\alpha}](a+b)(a-b))\\ &= (\sum\sqrt{AA_{\alpha}}\vartheta[A_{\alpha}](u+b)(u-b))(\sum\sqrt{AA_{\alpha}}\vartheta[A_{\alpha}](a+v)(a-v)). \end{aligned}\right. \tag{1.}\]

Multiplicirt man die Gleichung (\(\gamma\).) mit \(\sqrt{P_{\alpha}}\), so hat auf der linken Seite \(c_{\alpha}\) den Coefficienten 1. Die so erhaltene Gleichung stellt, weil man den Wurzeln \(\sqrt{P_1}, \ldots\sqrt{P_{\varrho}}\) beliebige Vorzeichen geben kann, \(r\) verschiedene Gleichungen dar. Zählt man dieselben zusammen, so erhält auf der linken Seite \(c_{\alpha}\) den Coefficienten \(r\), dagegen \(c_{\beta}\) den Coefficienten \(\mathrm{S}\frac{\sqrt{P_{\alpha}}}{\sqrt{P_{\beta}}}\), wo sich der Summationsbuchstabe \(\mathrm{S}\) auf die verschiedenen Vorzeichen bezieht, die man den Wurzeln beilegen kann. Dieser Ausdruck ist aber gleich \(\binom{P_{\alpha}P_{\beta}}{P_{\beta}}\mathrm{S}\sqrt{P_{\alpha}P_{\beta}}=0\), weil jede Wurzel (ausser \(\sqrt{P}=1\)) ebenso oft das positive wie das negative Vorzeichen erhält. Man erhält demnach
\[rc_{\alpha} = c\,\mathrm{S}\sqrt{P_{\alpha}}\frac{\sum\sqrt{P_{\beta}}\vartheta[AP_{\beta}](a+v)(a-v)}{\sum\sqrt{P_{\gamma}}\vartheta[AP_{\gamma}](a+b)(a-b)}.\]
Daher ist \(c\) von Null verschieden, weil sonst die Coefficienten \(c_{\alpha}\) sämmtlich Null wären. Setzt man den für \(c_{\alpha}\) gefundenen Ausdruck in (\(\alpha\).) ein, so findet man\Fn{Da jedes Glied der Summe \(\mathrm{S}\) von \(a\) und \(b\) unabhängig ist, so kann man diesen Argumenten auch in den verschiedenen Gliedern jener Summe verschiedene Werthe beilegen.}\FA{q-F21-3-2}
\[\left\{\begin{gathered} 2^{\varrho}\vartheta[A](u+v)(u-v)\\ = \mathrm{S}\frac{\sum\sqrt{AA_{\alpha}}\sqrt{AA_{\beta}}\vartheta[A_{\alpha}](u+b)(u-b)\vartheta[A_{\beta}](a+v)(a-v)}{\sum\sqrt{AA_{\gamma}}\vartheta[A_{\gamma}](a+b)(a-b)}. \end{gathered}\right. \tag{2.}\] \NFolio{F21}{201}Vermehrt man \(u\) um \(P_\varkappa\), so erhält man
\[r\vartheta[A_\varkappa](u+v)(u-v) = \mathrm{S}\frac{\sum\sqrt{P_\alpha}\sqrt{P_\beta}\binom{P_\varkappa}{P_\alpha}\vartheta[AP_\alpha P_\varkappa](u+b)(u-b)\vartheta[A_\beta](a+v)(a-v)}{\sum\sqrt{P_\gamma}\vartheta[A_\gamma](a+b)(a-b)}.\]
Ersetzt man rechts \(P_\alpha\) durch \(P_\alpha P_\varkappa\), so ergiebt sich\FA{q-F21-3-3}
\[\left\{\begin{aligned}&2^\varrho\vartheta[A_\varkappa](u+v)(u-v)\\ &= \mathrm{S}\frac{1}{\sqrt{AA_\varkappa}}\frac{\sum\sqrt{AA_\alpha}\sqrt{AA_\beta}\vartheta[A_\alpha](u+b)(u-b)\vartheta[A_\beta](a+v)(a-v)}{\sum\sqrt{AA_\gamma}\vartheta[A_\gamma](a+b)(a-b)}.\end{aligned}\right.\tag{3.}\]
In der Relation \Go{de-q-F21-3-1}{(1.)}
\[\begin{aligned}&\sum\sqrt{P_\alpha}\sqrt{P_\beta}\vartheta[A_\alpha](u+v)(u-v)\vartheta[A_\beta](a+b)(a-b)\\ &= \sum\sqrt{P_\alpha}\sqrt{P_\beta}\vartheta[A_\alpha](u+b)(u-b)\vartheta[A_\beta](a+v)(a-v)\end{aligned}\]
gebe man den Wurzeln alle möglichen Werthe und zähle die \(r\) so erhaltenen Gleichungen zusammen. Da \(\mathrm{S}\sqrt{P_\alpha}\sqrt{P_\beta} = r(P_\alpha)\) oder 0 ist, je nachdem \(\alpha\) und \(\beta\) gleich oder verschieden sind, so findet man so\FA{q-F21-3-4}
\[\left\{\begin{aligned}&\sum(AA_\alpha)\vartheta[A_\alpha](u+v)(u-v)(a+b)(a-b)\\ &= \sum(AA_\alpha)\vartheta[A_\alpha](u+b)(u-b)(a+v)(a-v).\end{aligned}\right.\tag{4.}\]
Die Charakteristiken \(B\), \(B_1\), \(\ldots\) \(B_{r-1}\) mögen dieselbe Bedeutung haben, wie in \Go{de-F21-s2}{§. 2} \Go{de-q-F21-2-11}{(11.)}, so dass \(A_\alpha B_\beta\), also auch \(AA_\alpha B_\beta \equiv P_\alpha B_\beta\) alle \(r^2\) Charakteristiken darstellt. Vermehrt man \(u\) und \(b\) um \(B_\beta\), so erhält man
\[\begin{aligned}&\sum\limits_\alpha(P_\alpha B_\beta)\vartheta[A_\alpha B_\beta](u+v)(u-v)(a+b)(a-b)\\ &= \sum\limits_\gamma(P_\gamma)(P_\gamma, B_\beta)\vartheta[A_\gamma](u+b)(u-b)(a+v)(a-v).\end{aligned}\]
Da \((P_\alpha, P_\beta) = 1\) ist, so ist \(\sum\limits_\alpha(P_\gamma, P_\alpha) = r\) und mithin
\[r\sum\limits_\beta(P_\gamma, B_\beta) = \sum\limits_{\alpha,\beta}(P_\gamma, P_\alpha)(P_\gamma, B_\beta) = \sum\limits_{\alpha,\beta}(P_\gamma, P_\alpha B_\beta) = \sum(P_\gamma, R),\]
wo \(R\) alle Charakteristiken durchläuft. Diese Summe aber ist \(r^2\) oder 0, je nachdem \(\gamma = 0\) oder von 0 verschieden ist. Summirt man daher in der obigen Gleichung nach \(\beta\) von 0 bis \(r-1\), so findet man
\[\begin{aligned}&r\vartheta[A](u+b)(u-b)(a+v)(a-v)\\ &= \sum\limits_{\alpha,\beta}(P_\alpha B_\beta)\vartheta[AP_\alpha B_\beta](u+v)(u-v)(a+b)(a-b)\end{aligned}\]
oder\FA{q-F21-3-5}
\[2^\varrho\vartheta[A](u+b)(u-b)(a+v)(a-v) = \sum(AR)\vartheta[R](u+v)(u-v)(a+b)(a-b),\tag{5.}\] \NFolio{F21}{202}wo \(R\) alle Charakteristiken durchläuft. Durch Vertauschung von \(a\) mit \(b\) ergiebt sich daraus
\[2^\varrho\vartheta[A](u+a)(u-a)(b+v)(b-v) = \sum(AR)(R)\vartheta[R](u+v)(u-v)(a+b)(a-b).\]
Je nachdem man diese beiden Gleichungen addirt oder subtrahirt, heben sich auf der rechten Seite alle Glieder, in denen \(R\) ungerade oder gerade ist. Man erhält also\FA{q-F21-3-6}
\[\left\{\begin{aligned}&2^{\varrho-1}[\vartheta[A](u+a)(u-a)(v+b)(v-b)+\varepsilon\vartheta[A](u+b)(u-b)(v+a)(v-a)]\\ &= \sum(A, R_\varepsilon)\vartheta[R_\varepsilon](u+v)(u-v)(a+b)(a-b),\end{aligned}\right.\tag{6.}\]
wo \(R_\varepsilon\) alle Charakteristiken vom Charakter \(\varepsilon(= \pm 1)\) durchläuft\Fn{Für \(\varrho = 1\) ist die Formel \Go{de-q-F21-3-4}{(4.)} mit der identisch, welche \emph{Jacobi} (dieses Journal Bd. 32, S. 177) der Herleitung der Additionstheoreme zu Grunde gelegt hat. Herr \emph{Weierstrass} (in seinen Vorlesungen) und die Herren \emph{Briot} und \emph{Bouquet} gehen für \(\varrho = 1\) von der Formel \Go{de-q-F21-3-6}{(6.)} aus.}.

Die Relationen \Go{de-q-F21-3-1}{(1.)} bis \Go{de-q-F21-3-6}{(6.)} lassen sich durch Einführung neuer Variabeln und durch Specialisirung auf andere Formen bringen. Die wichtigsten Substitutionen sind in der folgenden Tabelle zusammengestellt:

\FitTab{\begin{tabular}{c|c|c|c|c|c|c|c|c} \hline & \(u+v\) & \(u-v\) & \(a+b\) & \(a-b\) & \(u+b\) & \(u-b\) & \(a+v\) & \(a-v\) \\ \hline I & \(u+v+w\) & \(u-v\) & \(a+b+w\) & \(a-b\) & \(u+b+w\) & \(u-b\) & \(a+v+w\) & \(a-v\) \\ II & \(w\) & \(x\) & \(y\) & \(-z\) & \(\frac{w+x+y+z}{2}\) & \(\frac{w+x-y-z}{2}\) & \(\frac{w-x+y-z}{2}\) & \(-\frac{w-x-y+z}{2}\) \\ III & \(u+v\) & \(u+w\) & \(v+w\) & \(0\) & \(u+v+w\) & \(u\) & \(v\) & \(w\) \\ IV & \(u+v+w\) & \(u\) & \(v\) & \(w\) & \(u+v\) & \(u+w\) & \(v+w\) & \(0\) \end{tabular}}

Die so erhaltenen Formeln kann man weiter verallgemeinern, indem man jede der darin vorkommenden Variabeln um eine halbe Periode vermehrt. Macht man z. B. in der Formel \Go{de-q-F21-3-2}{(2.)} die Substitution III. und vermehrt dann \(v\) um \(P_\varkappa\) und \(w\) um \(P_\lambda\), so ergiebt sich
\[\left\{\begin{aligned}&2^\varrho\vartheta[A_\varkappa](u+v)\vartheta[A_\lambda](u+w)\\ &= \mathrm{S}\frac{\sum\sqrt{P_\alpha}\sqrt{P_\beta}i^{-\begin{vmatrix}P_\varkappa & P_\lambda\\ P_\alpha & P_\beta\end{vmatrix}}\vartheta[A_\alpha](u)\vartheta[A_\alpha P_\varkappa P_\lambda](u+v+w)\vartheta[A_\beta P_\varkappa](v)\vartheta[A_\beta P_\lambda](w)}{\sum\sqrt{P_\gamma}i^{-\begin{vmatrix}P_\varkappa P_\lambda\\ P_\gamma\end{vmatrix}}\vartheta[A_\gamma]\vartheta[A_\gamma P_\varkappa P_\lambda](v+w)}.\end{aligned}\right.\tag{7.}\]

Setzt man in den Formeln \Go{de-q-F21-3-1}{(1.)}, \Go{de-q-F21-3-3}{(3.)}, \Go{de-q-F21-3-4}{(4.)} und \Go{de-q-F21-3-5}{(5.)} \(a = b = 0\), so erhält man\FA{q-F21-3-8}
\[\left\{\begin{aligned}&(\sum\sqrt{AA_\alpha}\vartheta^2[A_\alpha])(\sum\sqrt{AA_\alpha}\vartheta[A_\alpha](u+v)(u-v))\\ &= (\sum\sqrt{AA_\alpha}\vartheta^2[A_\alpha](u))(\sum\sqrt{AA_\alpha}(A_\alpha)\vartheta^2[A_\alpha](v)),\end{aligned}\right.\tag{8.}\]\NFolio{F21}{203}
\[\sum(A, A_\alpha)\vartheta^2[A_\alpha]\vartheta[A_\alpha](u+v)(u-v) = \sum(A, A_\alpha)\vartheta^2[A_\alpha](u)\vartheta^2[A_\alpha](v),\tag{9.}\]
\[\FA{q-F21-3-10}\mathopen{}2^\varrho\vartheta[A_\varkappa](u+v)(u-v) = \mathrm{S}\frac{1}{\sqrt{AA_\varkappa}}\frac{\sum\sqrt{AA_\alpha}\sqrt{AA_\beta}(A_\beta)\vartheta^2[A_\alpha](u)\vartheta^2[A_\beta](v)}{\sum\sqrt{AA_\gamma}\vartheta^2[A_\gamma]},\tag{10.}\]
\[\FA{q-F21-3-11}\mathopen{}2^\varrho\vartheta^2[A](u)\vartheta^2[A](v) = \sum(A, S)\vartheta^2[S]\vartheta[S](u+v)(u-v),\tag{11.}\]
wo \(S\) alle geraden Charakteristiken durchläuft.

Setzt man in \Go{de-q-F21-3-3}{(3.)}, \Go{de-q-F21-3-5}{(5.)} und \Go{de-q-F21-3-6}{(6.)} \(a = v = 0\) (und \(b = v\)), so findet man
\[2^\varrho\vartheta^2[A_\varkappa](u) = \mathrm{S}\frac{1}{\sqrt{AA_\varkappa}}\frac{\sum\sqrt{AA_\alpha}\sqrt{AA_\beta}\vartheta[A_\alpha](u+v)(u-v)\vartheta^2[A_\beta]}{\sum\sqrt{AA_\gamma}(A_\gamma)\vartheta^2[A_\gamma](v)},\tag{12.}\]
\[2^\varrho\vartheta^2[A]\vartheta[A](u+v)(u-v) = \sum(AR)\vartheta^2[R](u)\vartheta^2[R](v),\tag{13.}\]
\[\left\{\begin{aligned}&2^{\varrho-1}(\vartheta^2[A]\vartheta[A](u+v)(u-v)+\varepsilon(A)\vartheta^2[A](u)\vartheta^2[A](v))\\ &= \sum(A, R_\varepsilon)\vartheta^2[R_\varepsilon](u)\vartheta^2[R_\varepsilon](v).\end{aligned}\right.\tag{14.}\]
Alle diese Formen kann man weiter specialisiren, indem man \(u = v\) setzt\Fn{Durch die Formel \Go{de-q-F21-3-11}{(11.)} wird dann z. B. für \(\varrho = 2\) die Tabelle ersetzt, welche Herr \emph{Rohn}, Math. Ann. Bd. 15, S. 336 gegeben hat.}.

\Head{\SecMark{F21-s4}{§ 4. Folgerungen aus dem Additionstheorem}§. 4. Folgerungen aus dem Additionstheorem.}
Ist \(B\) eine beliebige Charakteristik, und vermehrt man in der Formel \Go{de-q-F21-3-10}{(10.)}, \Go{de-F21-s3}{§. 3} (für \(\varkappa = 0\)) \(v\) um \(AB\), so erhält man
\[2^\varrho\vartheta[B](u+v)(u-v) = \mathrm{S}\frac{\sqrt{P_\alpha}\sqrt{P_\beta}\binom{B}{BP_\beta}\binom{P_\beta}{AP_\beta}\vartheta^2[AP_\alpha](u)\vartheta^2[BP_\beta](v)}{\sum\sqrt{P_\gamma}\vartheta^2[AP_\gamma]}.\text{\Sic{f202}}\tag{1.}\]
Für \(v = 0\) folgt daraus, dass sich die Quadrate aller \(2^{2\varrho}\) Thetafunctionen durch die Quadrate der \(2^\varrho\) Functionen \(\vartheta[A_\alpha](u)\) linear ausdrücken lassen. Ferner zeigt die Auflösung der Gleichungen (\(\beta\).), \Go{de-F21-s3}{§. 3}, dass zwischen den \(r\) Functionen \(\vartheta[A_\alpha](u)(u+w)\) keine lineare Relation existirt, deren Coefficienten von \(u\) unabhängig sind, und daraus ergiebt sich leicht, dass zwischen den \(r\) Functionen \(\vartheta[A_\alpha](u)\), falls ihre Periodicitätsmoduln nicht besonderen Bedingungen genügen, \emph{quadratische} Gleichungen nicht existiren. Dagegen bestehen zwischen denselben, falls \(\varrho > 1\) ist, \emph{biquadratische} Relationen. Bei der Herleitung derselben setze ich der Einfachheit halber voraus, dass die Charakteristiken \(A\), \(A_1\), \(\ldots\) \(A_{r-1}\) sämmtlich gerade sind, und will daher den Buchstaben \(A\) überall durch \(G\) ersetzen.

Seien \(G\), \(G'\), \(G''\) drei beliebige der \(r\) Charakteristiken \(G\), \(G_1\), \(\ldots\) \(G_{r-1}\) \NFolio{F21}{204}und sei \(G''' \equiv GG'G''\), also
\[GG'G''G''' = 2H.\tag{2.}\]
Setzt man \(GG_\alpha \equiv P_\alpha\), \(GG^{(\varkappa)} \equiv P^{(\varkappa)}\), so bilden \(P(\equiv O)\), \(P'\), \(P''\), \(P'''\) eine Untergruppe vierter Ordnung der Gruppe \(r\)\textsuperscript{ter} Ordnung \(P\), \(P_1\), \(\ldots\) \(P_{r-1}\). Mithin kann man
\[\frac{r}{4} = s\]
Charakteristiken dieser Gruppe \(P\), \(P_1\), \(\ldots\) \(P_{s-1}\) so bestimmen, dass die Summen
\[P^{(\varkappa)}P_\lambda,\qquad (\varkappa = 0, 1, 2, 3;\ \lambda = 0, 1, \ldots s-1)\]
alle \(r\) Charakteristiken jener Gruppe darstellen, also \(G^{(\varkappa)}P_\lambda\) die \(r\) Charakteristiken \(G\), \(G_1\), \(\ldots\) \(G_{r-1}\). Macht man in der Formel \Go{de-q-F21-3-4}{(4.)}, \Go{de-F21-s3}{§. 3} die Substitution I und setzt dann \(a = b = 0\), so erhält man
\[\sum(P_\alpha)\vartheta[GP_\alpha](0)(w)(u-v)(u+v+w) = \sum(P_\alpha)\vartheta[GP_\alpha](u)(u+w)(v)(v+w).\]
Setzt man hier \(w = P'\), \(v = u+P''\), so werden auf der rechten Seite je vier Glieder einander gleich, und es ergiebt sich
\[\sum\limits_\lambda\binom{HP_\lambda}{P_\lambda}(\prod\limits_\varkappa\vartheta[G^{(\varkappa)}P_\lambda])\left(\sum\limits_\varkappa\frac{\vartheta[G^{(\varkappa)}P_\lambda](2u)}{\vartheta[G^{(\varkappa)}P_\lambda]}\right) = 4\sum\limits_\lambda\binom{HP_\lambda}{P_\lambda}(\prod\limits_\varkappa\vartheta[G^{(\varkappa)}P_\lambda](u)).\]

Setzt man ferner in der Formel \Go{de-q-F21-3-10}{(10.)}, \Go{de-F21-s3}{§. 3} \(u = v\), so findet man
\[2^\varrho\vartheta[G^{(\varkappa)}P_\lambda](0)(2u) = \mathrm{S}\frac{1}{\sqrt{P^{(\varkappa)}P_\lambda}}\frac{(\sum\sqrt{P_\alpha}\vartheta^2[GP_\alpha](u))^2}{\sum\sqrt{P_\alpha}\vartheta^2[GP_\alpha]}.\]
Durch Combination dieser beiden Formeln erhält man
\[\left\{\begin{aligned}&2^{\varrho+2}\sum\limits_\lambda\binom{HP_\lambda}{P_\lambda}(\prod\limits_\varkappa\vartheta[G^{(\varkappa)}P_\lambda](u))\\ &= \mathrm{S}\sum\limits_\lambda\left\{\binom{HP_\lambda}{P_\lambda}(\prod\limits_\varkappa\vartheta[G^{(\varkappa)}P_\lambda])\left(\sum\limits_\varkappa\frac{1}{\sqrt{P^{(\varkappa)}P_\lambda}\vartheta^2[G^{(\varkappa)}P_\lambda]}\right)\right\}\frac{(\sum\sqrt{P_\alpha}\vartheta^2[GP_\alpha](u))^2}{\sum\sqrt{P_\alpha}\vartheta^2[GP_\alpha]},\end{aligned}\right.\tag{3.}\]
wo sich \(\alpha\) von 0 bis \(r-1\), \(\lambda\) von 0 bis \(s-1\), \(\varkappa\) von 0 bis 3 bewegt.

Ist z. B. \(\varrho = 2\) und \(G\), \(G_1\), \(G_2\), \(G_3\) irgend ein \emph{Göpel}sches System von vier geraden Charakteristiken, so ist\FA{q-F21-4-4}
\[\sum\frac{\vartheta[G_\varkappa](2u)}{\vartheta[G_\varkappa]} = 4\prod\frac{\vartheta[G_\varkappa](u)}{\vartheta[G_\varkappa]},\tag{4.}\]
\[4\vartheta[G_\varkappa](0)(2u) = \mathrm{S}\frac{1}{\sqrt{P_\varkappa}}\frac{(\sum\sqrt{P_\alpha}\vartheta^2[G_\alpha](u))^2}{\sum\sqrt{P_\alpha}\vartheta^2[G_\alpha]},\tag{5.}\]
\[\mathrm{S}\left(\sum\frac{1}{\sqrt{P_\varkappa}\vartheta^2[G_\varkappa]}\right)\frac{(\sum\sqrt{P_\varkappa}\vartheta^2[G_\varkappa](u))^2}{\sum\sqrt{P_\varkappa}\vartheta^2[G_\varkappa]} = 16\prod\frac{\vartheta[G_\varkappa](u)}{\vartheta[G_\varkappa]}.\tag{6.}\] \NFolio{F21}{205}Setzt man\Fn{Diese allgemeinen Formeln ersetzen die von Herrn \emph{Borchardt}, dieses Journal Bd. 83, S. 240 angegebene Tabelle.} für
\[\left\{\begin{array}{rlllll}\varkappa &= & 0, & 1, & 2, & 3\\ \sqrt[4]{P_\varkappa}\vartheta[G_\varkappa](u) &= & w, & x, & y, & z,\\ \sqrt[4]{P_\varkappa}\vartheta[G_\varkappa] &= & w_0, & x_0, & y_0, & z_0,\end{array}\right.\tag{7.}\]
wo \(\sqrt[4]{P_\varkappa}\) eine beliebige der beiden Quadratwurzeln aus \(\sqrt{P_\varkappa}\), und \(\sqrt{P_1}\), \(\sqrt{P_2}\) beliebige der Wurzeln aus \((P_1)\) und \((P_2)\) sind, so ist folglich
\[\sum\left(\frac{1}{w_0^2}+\frac{1}{\varepsilon x_0^2}+\frac{1}{\varepsilon'y_0^2}+\frac{1}{\varepsilon\varepsilon'z_0^2}\right)\frac{(w^2+\varepsilon x^2+\varepsilon'y^2+\varepsilon\varepsilon'z^2)^2}{(w_0^2+\varepsilon x_0^2+\varepsilon'y_0^2+\varepsilon\varepsilon'z_0^2)} = 16\frac{w\ x\ y\ z}{w_0x_0y_0z_0},\tag{8.}\]
wo sich die Summe über die Werthe \(\pm 1\) der Buchstaben \(\varepsilon\) und \(\varepsilon'\) erstreckt.

Diese Gleichung kann man, wie Herr \emph{Borchardt} gezeigt hat, auf die Gestalt\Fn{Ersetzt man in Formel \Go{de-q-F21-4-4}{(4.)} \(\tau\) durch \(2\tau\) und erhebt dann beide Seiten ins Quadrat, so wird sie mit \Go{de-q-F21-4-9}{(9.)} identisch.} bringen\FA{q-F21-4-9}
\[\left(\sum\frac{w^2+\varepsilon x^2+\varepsilon'y^2+\varepsilon\varepsilon'z^2}{w_0^2+\varepsilon x_0^2+\varepsilon'y_0^2+\varepsilon\varepsilon'z_0^2}\right)^2 = 16\prod\frac{w_0w+\varepsilon x_0x+\varepsilon'y_0y+\varepsilon\varepsilon'z_0z}{w_0^2+\varepsilon x_0^2+\varepsilon'y_0^2+\varepsilon\varepsilon'z_0^2},\tag{9.}\]
oder in Determinantenform
\[\begin{vmatrix}w^2 & x^2 & y^2 & z^2\\ x_0^2 & w_0^2 & z_0^2 & y_0^2\\ y_0^2 & z_0^2 & w_0^2 & x_0^2\\ z_0^2 & y_0^2 & x_0^2 & w_0^2\end{vmatrix}^2 = \begin{vmatrix}w_0w & x_0x & y_0y & z_0z\\ x_0x & w_0w & z_0z & y_0y\\ y_0y & z_0z & w_0w & x_0x\\ z_0z & y_0y & x_0x & w_0w\end{vmatrix}\begin{vmatrix}w_0^2 & x_0^2 & y_0^2 & z_0^2\\ x_0^2 & w_0^2 & z_0^2 & y_0^2\\ y_0^2 & z_0^2 & w_0^2 & x_0^2\\ z_0^2 & y_0^2 & x_0^2 & w_0^2\end{vmatrix}.\tag{10.}\]
Es ist also
\[\left(\mathrm{S}\frac{\sum\sqrt{P_\varkappa}\vartheta^2[G_\varkappa](u)}{\sum\sqrt{P_\varkappa}\vartheta^2[G_\varkappa]}\right)^2 = 16\mathrm{P}\frac{\sum\sqrt{P_\varkappa}\vartheta[G_\varkappa](0)(u)}{\sum\sqrt{P_\varkappa}\vartheta^2[G_\varkappa]},\tag{11.}\]
wo sich das Product über die verschiedenen Werthe der Quadratwurzeln \(\sqrt{P_\varkappa}\) erstreckt. Dass jeder Factor dieses Productes das Quadrat einer eindeutigen Function ist, erkennt man, indem man in der Formel \Go{de-q-F21-3-8}{(8.)} \Go{de-F21-s3}{§. 3} \(u = v\) setzt. Durch Combination beider Formeln erhält man die Relation
\[\mathrm{S}\frac{\sum\sqrt{P_\varkappa}\vartheta^2[G_\varkappa](2u)}{\sum\sqrt{P_\varkappa}\vartheta^2[G_\varkappa]} = 4\mathrm{P}\frac{\sum\sqrt{P_\varkappa}\vartheta^2[G_\varkappa](u)}{\sum\sqrt{P_\varkappa}\vartheta^2[G_\varkappa]}.\tag{12.}\]

Ich gehe nun zu Relationen zwischen den Ableitungen der Thetafunctionen über. Differentiirt man die Formel \Go{de-q-F21-3-2}{(2.)}, \Go{de-F21-s3}{§. 3} zwei Mal nach \(v\) und setzt dann \(v = 0\) (und \(b = 0\)), so findet man\NFolio{F21}{206}
\[\left\{\begin{aligned}&2^\varrho(\vartheta[A](u)\vartheta''[A](u)-\vartheta'[A](u)\vartheta'[A](u))\\ &= \mathrm{S}\frac{\sum\sqrt{AA_\alpha}\sqrt{AA_\beta}\vartheta^2[A_\alpha](u)(\vartheta[A_\beta](a)\vartheta''[A_\beta](a)-\vartheta'[A_\beta](a)\vartheta'[A_\beta](a))}{\sum\sqrt{AA_\gamma}\vartheta^2[A_\gamma](a)}.\end{aligned}\right.\tag{13.}\]

In der Formel \Go{de-q-F21-3-2}{(2.)}, \Go{de-F21-s3}{§. 3} mache man die Substitution I., setze dann \(w = P_\varkappa\) und vermehre \(u\) und \(b\) um \(AB\), wo \(B\) eine beliebige Charakteristik ist. So erhält man\FA{q-F21-4-14}
\[\left\{\begin{aligned}&2^\varrho\binom{ABP_\varkappa}{AB}\vartheta[B](u-v)\vartheta[BP_\varkappa](u+v)\\ &= \mathrm{S}\frac{\sum\sqrt{P_\alpha}\sqrt{P_\beta}\sqrt{\begin{matrix}P_\varkappa\\ P_\alpha\end{matrix}}\sqrt{\begin{matrix}P_\varkappa\\ P_\beta\end{matrix}}(AB, P_\alpha)\vartheta[AP_\alpha](u-b)\vartheta[AP_\alpha P_\varkappa](u+b)\vartheta[AP_\beta](a-v)\vartheta[AP_\beta P_\varkappa](a+v)}{\sum\sqrt{P_\gamma}\sqrt{\begin{matrix}P_\varkappa\\ P_\gamma\end{matrix}}\binom{P_\gamma}{AB}\vartheta[BP_\gamma](a-b)\vartheta[BP_\gamma P_\varkappa](a+b)}\end{aligned}\right.\tag{14.}\]
wo zur Abkürzung
\[\sqrt{\begin{matrix}P_\beta\\ P_\alpha\end{matrix}} = i^{-\begin{vmatrix}P_\beta\\ P_\alpha\end{vmatrix}}\]
gesetzt worden ist. Ueber die in dieser Formel auftretenden Summen bemerke ich Folgendes: Setzt man
\[\varphi(v) = \sum\limits_\beta\sqrt{P_\beta}\sqrt{\begin{matrix}P_\varkappa\\ P_\beta\end{matrix}}\vartheta[AP_\beta](a-v)\vartheta[AP_\beta P_\varkappa](a+v),\]
so ist
\[\varphi(-v) = \sum\limits_\beta\sqrt{P_\beta}\sqrt{\begin{matrix}P_\varkappa\\ P_\beta\end{matrix}}\vartheta[AP_\beta P_\varkappa](a-v)\vartheta[AP_\beta](a+v),\]
oder wenn man \(P_\beta = P_\varkappa P_\gamma\) setzt,
\[\varphi(-v) = \binom{A}{P_\varkappa}\sqrt{P_\varkappa}i^{-|P_\varkappa|}\sum\limits_\gamma\sqrt{P_\gamma}\sqrt{\begin{matrix}P_\varkappa\\ P_\gamma\end{matrix}}\vartheta[AP_\gamma](a-v)\vartheta[AP_\gamma P_\varkappa](a+v),\]
also
\[\varphi(-v) = \binom{A}{P_\varkappa}\sqrt{P_\varkappa}i^{-|P_\varkappa|}\varphi(v).\]
Die Function \(\varphi(v)\) ist demnach gerade oder ungerade, je nachdem
\[\sqrt{P_\varkappa} = \binom{A}{P_\varkappa}i^{|P_\varkappa|}\quad\text{oder}\quad\sqrt{P_\varkappa} = -\binom{A}{P_\varkappa}i^{|P_\varkappa|}\]
ist. Setzt man ferner
\[\psi(b) = \sum\limits_\gamma\sqrt{P_\gamma}\sqrt{\begin{matrix}P_\varkappa\\ P_\gamma\end{matrix}}\binom{P_\gamma}{AB}\vartheta[BP_\gamma](a-b)\vartheta[BP_\gamma P_\varkappa](a+b),\]
so findet man in der nämlichen Weise, dass
\[\psi(-b) = \binom{P_\varkappa}{A}(B, P_\varkappa)\sqrt{P_\varkappa}i^{-|P_\varkappa|}\psi(b)\] \NFolio{F21}{207}ist. Differentiirt man nun die Formel \Go{de-q-F21-4-14}{(14.)} nach \(v\) und setzt dann \(v = 0\), so wird auf der linken Seite
\[\vartheta[B](u-v)\vartheta[BP_\varkappa](u+v)\quad\text{durch}\quad\vartheta[B](u)\vartheta'[BP_\varkappa](u)-\vartheta'[B](u)\vartheta[BP_\varkappa](u)\]
und auf der rechten Seite
\[\vartheta[AP_\beta](a-v)\vartheta[AP_\beta P_\varkappa](a+v)\]
durch
\[\vartheta[AP_\beta](a)\vartheta'[AP_\beta P_\varkappa](a)-\vartheta'[AP_\beta](a)\vartheta[AP_\beta P_\varkappa](a)\]
ersetzt. Den Eigenschaften der Function \(\varphi(v)\) zufolge verschwindet in der so erhaltenen Formel die Hälfte der Glieder der Summe \(\mathrm{S}\), und es bleiben nur die Glieder übrig, in denen\FA{q-F21-4-15}
\[\sqrt{P_\varkappa} = -\binom{A}{P_\varkappa}i^{|P_\varkappa|}\tag{15.}\]
ist. Für diese Glieder ist also
\[\psi(-b) = -(AB, P_\varkappa)\psi(b).\]
Ich mache nun die Voraussetzung, dass die Charakteristik \(B\) der Bedingung \((AB, P_\varkappa) = -1\) oder
\[(A, A_\varkappa, B) = -1\tag{16.}\]
Genüge leistet. Dann erhält man, falls man in der eben angedeuteten Formel \(b = 0\) setzt, die Relation
\[\Shrink{0.952}{\left\{\begin{aligned}&2^\varrho\binom{ABP_\varkappa}{AB}(\vartheta[B](u)\vartheta'[BP_\varkappa](u)-\vartheta'[B](u)\vartheta[BP_\varkappa](u))\\ &= \mathrm{S}'\frac{\sum\sqrt{P_\alpha}\sqrt{P_\beta}\sqrt{\begin{matrix}P_\varkappa\\ P_\alpha\end{matrix}}\sqrt{\begin{matrix}P_\varkappa\\ P_\beta\end{matrix}}(AB, P_\alpha)\vartheta[A_\alpha](u)\vartheta[A_\alpha P_\varkappa](u)(\vartheta[A_\beta](a)\vartheta'[A_\beta P_\varkappa](a)-\vartheta'[A_\beta](a)\vartheta[A_\beta P_\varkappa](a))}{\sum\sqrt{P_\gamma}\sqrt{\begin{matrix}P_\varkappa\\ P_\gamma\end{matrix}}\binom{P_\gamma}{AB}\vartheta^2[BP_\gamma](a)},\end{aligned}\right.\text{\Sic{f203}}}\tag{17.}\]
wo sich die Summe \(\mathrm{S}'\) nur über die \(\frac{1}{2}r\) Glieder erstreckt, für welche die Bedingung \Go{de-q-F21-4-15}{(15.)} erfüllt ist. Jedes Glied dieser Summe ist für sich von \(a\) unabhängig.

Durch wiederholte Differentiation nach \(v\) findet man in ähnlicher Weise die von \emph{Göpel}, dieses Journal Bd. 35, S. 298 erwähnte Darstellung des Ausdrucks \(X\partial^nY-n_1\partial X\partial^{n-1}Y+n_2\partial^2X\partial^{n-2}Y-n_3\partial^3X\partial^{n-3}Y+\cdots\) als Function zweiten Grades der \(r\) Grössen \(\vartheta[A_\alpha](u)\).

\NFolio{F21}{208}\Head{\SecMark{F21-s5}{§ 5. Fundamentalsysteme von Charakteristiken}§. 5. Fundamentalsysteme von Charakteristiken.}
Damit zwischen je drei der Charakteristiken \(A\), \(A_1\), \(A_2\), \(\ldots\) die Relation\FA{q-F21-5-1}
\[|A_\alpha, A_\beta, A_\gamma| \equiv 1\tag{1.}\]
bestehe, ist nach Formel \Go{de-q-F21-1-8}{(8.)}, \Go{de-F21-s1}{§. 1} nothwendig und hinreichend, dass zwischen je zwei derselben die Beziehung \(|A,\penalty300  A_\alpha,\penalty300  A_\beta| \equiv 1\) oder, falls man
\[AA_\alpha = B_\alpha\tag{2.}\]
setzt, die Beziehung\FA{q-F21-5-3}
\[|B_\alpha, B_\beta| \equiv 1\tag{3.}\]
besteht. Ist \(C\) eine beliebige Charakteristik, so haben nach \Go{de-q-F21-1-7}{(7.)}, \Go{de-F21-s1}{§. 1} \(CA\), \(CA_1\), \(CA_2\), \(\ldots\) die nämliche Eigenschaft und speciell für \(C = A\) die Charakteristiken \(O\), \(B_1\), \(B_2\), \(\ldots\).

I. \emph{Wenn zwischen je drei Charakteristiken eines Systems die Beziehung} \Go{de-q-F21-5-1}{(1.)} \emph{besteht, so ist die Summe einer geraden Anzahl derselben von \(O\) verschieden, ausser etwa, wenn das System aus einer geraden Anzahl von Charakteristiken besteht, die Summe aller.}

Denn es ist
\[|AA_1\ldots A_{2\lambda-1}, AA_{2\lambda}| \equiv |B_1\ldots B_{2\lambda-1}, B_{2\lambda}| \equiv |B_1, B_{2\lambda}|+\cdots+|B_{2\lambda-1}, B_{2\lambda}| \equiv 1,\]
und folglich kann \(AA_1\ldots A_{2\lambda-1}\) nicht gleich \(O\) sein. Als Folgerung ergiebt sich daraus, dass die Charakteristiken eines solchen Systems alle von einander verschieden sind.

II. \emph{Wenn zwischen je zwei von \(\mu\) Charakteristiken die Relation} \Go{de-q-F21-5-3}{(3.)} \emph{besteht, so sind sie, falls \(\mu\) gerade ist, unabhängig; falls aber \(\mu\) ungerade ist, sind sie entweder unabhängig, oder ihre Summe ist Null, während je \(\mu-1\) von ihnen unabhängig sind.}

Denn zwischen je drei der Charakteristiken \(O\), \(B_1\), \(\ldots\) \(B_\mu\) besteht die Relation \Go{de-q-F21-5-1}{(1.)}, und die Summe einer ungeraden Anzahl der Charakteristiken \(B_1\), \(B_2\), \(\ldots\) \(B_\mu\) ist die Summe einer geraden Anzahl der Charakteristiken \(O\), \(B_1\), \(\ldots\) \(B_\mu\), unter denen sich \(O\) befindet.

III. \emph{Wenn zwischen je drei Charakteristiken eines Systems die Beziehung} \Go{de-q-F21-5-1}{(1.)} \emph{besteht, und ihre Anzahl ungerade ist, so besteht zwischen ihrer Summe und je zwei der gegebenen Charakteristiken die nämliche Beziehung.}

Denn ist \(A_{2\lambda+1} = AA_1\ldots A_{2\lambda}\), so ist
\[B_{2\lambda+1} \equiv B_1\ldots B_{2\lambda}\text{ und }|B_\alpha, B_{2\lambda+1}| = |B_\alpha, B_1|+\cdots+|B_\alpha, B_\alpha|+\cdots+|B_\alpha, B_{2\lambda}| \equiv 1.\]

\NFolio{F21}{209}Besteht zwischen je drei der Charakteristiken \(A\), \(A_1\), \(\ldots\) \(A_\mu\) die Relation \Go{de-q-F21-5-1}{(1.)}, so sind \(AA_1\), \(\ldots\) \(AA_{\mu-1}\) nach II. unabhängig, und folglich muss, da es nur \(2\varrho\) unabhängige Charakteristiken giebt, \(\mu-1 \leq 2\varrho\) sein. Ein System von \(2\varrho+2\) Charakteristiken \(A\), \(A_1\), \(\ldots\) \(A_{2\varrho+1}\), zwischen denen die Relationen \Go{de-q-F21-5-1}{(1.)} bestehen, heisst ein \emph{Fundamentalsystem}. Da zwischen \(2\varrho+1\) Charakteristiken mindestens eine Relation besteht, so können \(AA_1\), \(\ldots\) \(AA_{2\varrho+1}\) nicht unabhängig sein. Mithin muss nach Satz II. ihre Summe \(O\) sein.

IV. \emph{Die Summe der \(2\varrho+2\) Charakteristiken eines Fundamentalsystems ist congruent \(O\).}

Da zwischen \(2\varrho+2\) Charakteristiken mindestens zwei Relationen bestehen, und da die Summe einer geraden Anzahl der Charakteristiken \(A_\alpha\), ausser der Summe aller, von \(O\) verschieden ist, so muss es eine Relation von der Form \(AA_1\ldots A_{2\lambda} \equiv O\) geben. Dann ist auch \(A_{2\lambda+1}A_{2\lambda+2}\ldots A_{2\varrho+1} \equiv O\). Eine andere Summe einer ungeraden Anzahl kann aber nicht auch noch verschwinden, weil sonst auch die Summe einer geraden Anzahl Null wäre. Unter je \(2\varrho+1\) der \(2\varrho+2\) Charakteristiken eines Fundamentalsystems befinden sich daher \(2\varrho\) unabhängige, und je \(2\varrho+1\) solche Charakteristiken sind wesentlich unabhängig.

Unter Berücksichtigung der Sätze II. und III. kann man die Charakteristiken eines Fundamentalsystems successive ermitteln. Man wähle \(A\) beliebig, was auf \(2^{2\varrho}\) Arten möglich ist, alsdann \(A_1\) von \(A\) verschieden, was auf \(2^{2\varrho}-1\) Arten möglich ist. Setzt man \(AA_\alpha = B_\alpha\), so kann man für \(B_2\) irgend eine der \(2^{2\varrho-1}\) Lösungen der Congruenz \(|B_1, X| \equiv 1\) wählen. Dann muss \(B_3\) den beiden Congruenzen \(|B_1, X| \equiv 1\) und \(|B_2, X| \equiv 1\) genügen, welche, da nach Satz II. zwischen \(B_1\) und \(B_2\) keine Relation besteht, unabhängig sind, also \(2^{2\varrho-2}\) Lösungen haben. Eine derselben ist \(B_1B_2\). Diese ist, falls \(\varrho > 1\) ist, auszuschliessen, und mithin sind für \(B_3\) \(2^{2\varrho-2}-1\) Werthe zulässig. Dann sind nach Satz II. \(B_1\), \(B_2\), \(B_3\) unabhängig, und folglich haben die Congruenzen \(|B_1, X| \equiv 1\), \(|B_2, X| \equiv 1\), \(|B_3, X| \equiv 1\) \(2^{2\varrho-3}\) Lösungen, deren jede für \(B_4\) gewählt werden kann. Dann kann man für \(B_5\) jede der \(2^{2\varrho-4}\) Lösungen der vier unabhängigen Congruenzen \(|B_1, X| \equiv 1\), \(\ldots\) \(|B_4, X| \equiv 1\) nehmen, mit Ausnahme von \(B_1B_2B_3B_4\), falls \(\varrho > 2\) ist, u. s. w. Daraus folgt zunächst:

V. \emph{Wenn zwischen je drei von \(\mu\) Charakteristiken die Beziehung \(|A,\penalty300  B,\penalty300  C| \equiv 1\) besteht, und wenn ihre Summe, falls \(\mu\) gerade ist, nicht verschwindet, so können sie zu einem Fundamentalsysteme ergänzt werden.}

\NFolio{F21}{210}Ferner ergiebt sich, dass die Anzahl der Fundamentalsysteme
\[\frac{2^{2\varrho}(2^{2\varrho}-1)2^{2\varrho-1}(2^{2\varrho-2}-1)2^{2\varrho-3}(2^{2\varrho-4}-1)\ldots2^3(2^2-1)2}{1\ldotp2\ldotp3\ldotp4\ldots2\varrho+2}\]
oder gleich\FA{q-F21-5-4}
\[2^{2\varrho}\frac{(2^{2\varrho}-1)(2^{2\varrho-2}-1)\ldots(2^2-1)2^{\varrho\varrho}}{1\ldotp2\ldotp3\ldots2\varrho+2}\tag{4.}\]
ist. Durch \(2\varrho-1\) seiner Charakteristiken ist ein Fundamentalsystem vollständig bestimmt. \(2\varrho-2\) durch die Relationen \Go{de-q-F21-5-1}{(1.)} verknüpfte Charakteristiken, deren Summe nicht verschwindet, können auf zwei Arten zu einem Fundamentalsystem ergänzt werden, \(2\varrho-3\) auf sechs Arten. Zwei Fundamentalsysteme, die \(2\varrho-3\) Charakteristiken gemeinsam haben, haben stets noch eine \((2\varrho-2)\)\textsuperscript{te} Charakteristik gemeinsam. \(2\varrho+2-\lambda\) durch die Relationen \Go{de-q-F21-5-1}{(1.)} verbundene Charakteristiken, deren Summe, falls \(\lambda\) gerade ist, nicht verschwindet, können auf
\[\frac{1\ldotp2\ldotp(2^2-1)2^3(2^4-1)\ldots(2^{\lambda-1}-\delta)}{1\ldotp2\ldotp3\ldotp4\ldotp5\ldots\lambda}\tag{5.}\]
Arten zu einem Fundamentalsystem ergänzt werden, wo \(\delta = 0\) oder 1 ist, je nachdem \(\lambda\) gerade oder ungerade ist. Ist z. B. \(A = O\), so können \(B_1\), \(B_2\), \(\ldots\) \(B_{2\varrho+1}\) auf
\[\frac{(2^{2\varrho}-1)(2^{2\varrho-2}-1)\ldots(2^2-1)2^{\varrho\varrho}}{1\ldotp2\ldotp3\ldots2\varrho+1}\]
Arten so gewählt werden, dass zwischen je zweien die Relation \Go{de-q-F21-5-3}{(3.)} besteht.

Wie man aus einem Fundamentalsysteme alle übrigen ableiten kann, erkennt man durch folgende Betrachtung: Bilden \(A\), \(A_1\), \(\ldots\) \(A_{2\varrho+1}\) ein Fundamentalsystem, und bezeichnet man mit \(\sum\limits_\mu A\) eine Summe von \(\mu\) verschiedenen dieser \(2\varrho+2\) Charakteristiken, so kann jede Charakteristik und zwar auf vier Arten in der Form \(\sum\limits_\mu A\) dargestellt werden, wo \(\mu = 0,\penalty300  1,\penalty300  \ldots 2\varrho+2\) ist. Ist \(AA_\alpha = B_\alpha\) \((\alpha = 1,\penalty300  2,\penalty300  \ldots 2\varrho+1)\), so kann jede Charakteristik auf zwei Arten auf die Form \(\sum\limits_\mu B\) gebracht werden, wo \(\mu = 0,\penalty300  1,\penalty300  \ldots 2\varrho+1\) ist. In einer der beiden Darstellungen kommt \(B_1\) vor, in der anderen nicht. Mithin kann jede Lösung der Congruenzen \(|B_1, X| \equiv 1\), \(|B_2, X| \equiv 1\), \(\ldots\) \(|B_\lambda, X| \equiv 1\) in der Form \(X \equiv \sum\limits_\mu B = B_\alpha B_\beta B_\gamma\ldots\) vorausgesetzt werden, wo keiner der Indices \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots\) gleich 1 ist. Da \(|B_1,\penalty300  B_\alpha B_\beta B_\gamma\ldots| = |B_1,\penalty300  B_\alpha|+|B_1,\penalty300  B_\beta|+|B_1,\penalty300  B_\gamma|+\cdots \equiv \mu\) ist, so muss \(\mu\) ungerade sein. Da \(|B_2,\penalty300  B_\alpha B_\beta\ldots| = |B_2,\penalty300  B_\alpha|+|B_2,\penalty300  B_\beta|+\cdots \equiv \mu-1\) oder \(\mu\) ist, je nachdem einer der Indices \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) gleich 2 ist oder \NFolio{F21}{211}nicht, so ergiebt sich weiter, dass keiner der Indices \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) gleich 2 oder 3, u. s. w. oder \(\lambda\) sein darf. Mithin sind die wesentlichen Combinationen der Charakteristiken \(B_{\lambda+1}\), \(B_{\lambda+2}\), \(\ldots\) \(B_{2\varrho+1}\) die sämmtlichen Lösungen jener Congruenzen. Für \(A_{\lambda+1}\) kann man also jede wesentliche Combination von \(A_{\lambda+1}\), \(A_{\lambda+2}\), \(\ldots\) \(A_{2\varrho+1}\) wählen, ausser der Summe aller, wenn \(\lambda\) gerade ist. Daraus leitet man leicht den folgenden Satz ab.

VI. \emph{Sind \(A\), \(B\), \(C\), \(D\) vier Charakteristiken eines Fundamentalsystems, ist \(S\) ihre Summe, und ersetzt man diese vier durch \(SA\), \(SB\), \(SC\), \(SD\), während man die übrigen unverändert lässt, so erhält man wieder ein Fundamentalsystem. Durch wiederholte Anwendung dieser Operation erhält man aus einem Fundamentalsystem alle anderen.}

Will man auf diesem Wege ein gegebenes Fundamentalsystem in ein bestimmtes anderes überführen, so braucht man nur mit den Charakteristiken zu operiren, welche nicht gleichzeitig in beiden Systemen vorkommen. Sind allgemeiner \(A_1\), \(A_2\), \(\ldots\) \(A_{2\lambda}\) irgend \(2\lambda\) Charakteristiken eines Fundamentalsystems, ist \(S\) ihre Summe, und ersetzt man diese \(2\lambda\) durch \(SA_1\), \(SA_2\), \(\ldots\) \(SA_{2\lambda}\), während man die übrigen unverändert lässt, so erhält man wieder ein Fundamentalsystem. (Ist in dem alten System \(K\) und in dem neuen \(K'\) die Summe aller ungeraden Charakteristiken, so ist \(K' \equiv K+(\lambda-1)S\).)

Befinden sich unter den \(2\lambda+1\) Charakteristiken \(A\), \(A_1\), \(\ldots\) \(A_{2\lambda}\) eines Fundamentalsystems \(\varkappa\) ungerade und \(\varkappa'\) gerade, so ist nach Formel \Go{de-q-F21-1-9}{(9.)}, \Go{de-F21-s1}{§. 1}
\[|AA_1\ldots A_{2\lambda}| \equiv \sum|A_\gamma|+\sum|A, A_\alpha, A_\beta| \equiv \varkappa+\frac{2\lambda(2\lambda-1)}{2},\]
also weil \(\varkappa+\varkappa' = 2\lambda+1\) ist,
\[|AA_1\ldots A_{2\lambda}| \equiv \varkappa-\lambda \equiv \frac{\varkappa-\varkappa'+1}{2}.\tag{\(\alpha\).}\]
Befinden sich unter den \(2\varrho+2\) Charakteristiken \(A\), \(A_1\), \(\ldots\) \(A_{2\varrho+1}\) \(\nu\) ungerade, und ist \(K\) ihre Summe (oder die Summe der \(2\varrho+2-\nu\) geraden), so ist \(KAA_1\ldots A_\lambda\) eine Summe von \(\nu+\lambda+1\) Charakteristiken, also falls \(\lambda \equiv \nu\) ist, die Summe einer ungeraden Anzahl verschiedener Charakteristiken. Befinden sich unter \(A\), \(A_1\), \(\ldots\) \(A_\lambda\) \(\varkappa\) ungerade und \(\varkappa'\) gerade Charakteristiken, so ist \(KAA_1\ldots A_\lambda\) einer Summe von \(\nu-\varkappa\) ungeraden und \(\varkappa'\) geraden Charakteristiken \(A_\alpha\) congruent, und folglich ist
\[|KAA_1\ldots A_\lambda| \equiv \frac{(\nu-\varkappa)-\varkappa'+1}{2} = \frac{\nu-\lambda}{2}\qquad(\lambda \equiv \nu).\] \NFolio{F21}{212}Um diese Formel benutzen zu können, muss man den Rest von \(\nu \pmod{4}\) kennen. Die Anzahl aller Charakteristiken ist \(2^{2\varrho}\), die Anzahl der wesentlichen Combinationen der gegebenen \(2\varrho+2\) Charakteristiken \(2\ldotp2^{2\varrho}\). Da sich unter ihnen keine Charakteristik öfter als zwei Mal findet, so lässt sich jede Charakteristik auf zwei Arten als wesentliche Combination der Charakteristiken \(A_\alpha\) darstellen. Durchläuft also \(V\) alle diese Combinationen, so ist \(\sum(V) = 2^{\varrho+1}\). Ist \(V = AA_1\ldots A_{2\lambda}\), so ist, wie oben gezeigt, \((V) = (A)(A_1)\ldots(A_{2\lambda})(-1)^\lambda\) und mithin ist
\[\begin{aligned}2i\sum(V) &= (1+i(A))(1+i(A_1))\ldots(1+i(A_{2\varrho+1}))-(1-i(A))(1-i(A_1)\ldots(1-i(A_{2\varrho+1}))\\ &= (1-i)^\nu(1+i)^{2\varrho+2-\nu}-(1+i)^\nu(1-i)^{2\varrho+2-\nu} = 2^{\varrho+1}i^{\varrho-\nu+1}(1+(-1)^{\varrho-\nu}),\end{aligned}\text{\Sic{f204}\Sic{f205}}\]
also \(2 = i^{\varrho-\nu}(1+(-1)^{\varrho-\nu})\) und folglich\FA{q-F21-5-6}
\[\nu \equiv \varrho \pmod{4}.\tag{6.}\]

Demnach ist\FA{q-F21-5-7}
\[|KAA_1\ldots A_\lambda| \equiv \frac{\varrho-\lambda}{2},\qquad(\lambda \equiv \varrho).\tag{7.}\]
Durchläuft \(\mu\) nur diejenigen der Zahlen \(0,\penalty300  1,\penalty300  \ldots 2\varrho+2\), welche congruent \(\varrho+1\) sind, so stellt \(\sum\limits_\mu A\) und ebenso \(K+\sum\limits_\mu A\) jede Charakteristik zwei Mal dar. Behält man von diesen Formen nur die Hälfte bei, so stellen die Ausdrücke
\[K+\sum\limits_{\varrho-1}A,\quad K+\sum\limits_{\varrho-5}A,\quad K+\sum\limits_{\varrho-9}A,\quad\ldots\]
die
\[\binom{2\varrho+2}{\varrho-1}+\binom{2\varrho+2}{\varrho-5}+\binom{2\varrho+2}{\varrho-9}+\cdots = 2^{\varrho-1}(2^\varrho-1)\]
ungeraden, und die Ausdrücke
\[K+\sum\limits_{\varrho+1}A,\quad K+\sum\limits_{\varrho-3}A,\quad K+\sum\limits_{\varrho-7}A,\quad\ldots,\]
(falls man von der ersten Art die Hälfte weglässt) die
\[\frac{1}{2}\binom{2\varrho+2}{\varrho+1}+\binom{2\varrho+2}{\varrho-3}+\binom{2\varrho+2}{\varrho-7}+\cdots = 2^{\varrho-1}(2^\varrho+1)\]
geraden Charakteristiken dar.

Die Charakteristik \(K\) lässt sich durch ein System von \(2\varrho\) unabhängigen Congruenzen definiren. Ist \(\varrho\) gerade, so haben die Charakteristiken \(KA_\alpha\) alle denselben Charakter, also ist \(|KA_\alpha| \equiv |KA|\) oder\FA{q-F21-5-8}
\[|K, AA_\alpha| \equiv |A|+|A_\alpha|,\quad(\varrho \equiv 0),\quad(\alpha = 1, 2, \ldots 2\varrho).\tag{8.}\] \NFolio{F21}{213}Ist aber \(\varrho\) ungerade, so haben die Charakteristiken \(KA_{2\varrho+1}A_\alpha\) \((\alpha < 2\varrho+1)\) alle denselben Charakter, also ist\FA{q-F21-5-9}
\[|K, AA_\alpha| \equiv |AA_\alpha|+1,\quad(\varrho \equiv 1),\quad(\alpha = 1, 2, \ldots 2\varrho).\tag{9.}\]
Da die \(2\varrho\) Charakteristiken \(AA_\alpha\) unabhängig sind, so giebt es nicht mehr als eine diesen Bedingungen genügende Charakteristik \(K\), und diese muss daher der Summe aller ungeraden Charakteristiken des gegebenen Fundamentalsystems congruent sein.

Ist \(C\) eine beliebige Charakteristik, so bilden nach Formel \Go{de-q-F21-1-7}{(7.)}, \Go{de-F21-s1}{§. 1} \(CA\), \(CA_1\), \(\ldots\) \(CA_{2\varrho+1}\) ebenfalls ein Fundamentalsystem, und zwar ein von \(A\), \(A_1\), \(\ldots\) \(A_{2\varrho+1}\) verschiedenes, falls \(C\) von \(O\) verschieden und \(\varrho > 1\) ist. Denn wäre \(CA \equiv A_1\) (also \(CA_1 \equiv A\)), \(CA_2 \equiv A_3\), so wäre \(AA_1A_2A_3 \equiv O\). Die \(2^{2\varrho}\) Fundamentalsysteme, welche man aus einem erhält, indem man zu seinen Elementen der Reihe nach alle \(2^{2\varrho}\) Charakteristiken \(C\) addirt, nenne ich einen \emph{Complex} von Fundamentalsystemen. Nach \Go{de-q-F21-5-4}{(4.)} ist die Anzahl dieser Complexe gleich\FA{q-F21-5-10}
\[\frac{(2^{2\varrho}-1)(2^{2\varrho-2}-1)\ldots(2^2-1)2^{\varrho\varrho}}{1\ldotp2\ldotp3\ldots2\varrho+2}.\tag{10.}\]
Aus den Congruenzen \Go{de-q-F21-5-8}{(8.)} folgt
\[|CK, CACA_\alpha| \equiv |CA|+|CA_\alpha|\]
und aus den Congruenzen \Go{de-q-F21-5-9}{(9.)}
\[|K, CACA_\alpha| \equiv |CACA_\alpha|+1.\]
Die Summe aller ungeraden Charakteristiken des Fundamentalsystems \(CA\), \(CA_1\), \(\ldots\) \(CA_{2\varrho+1}\) ist daher, falls \(\varrho\) gerade ist, gleich \(CK\), und falls \(\varrho\) ungerade ist, gleich \(K\).

Durchläuft \(\nu\) nur diejenigen der Zahlen \(0,\penalty300  1,\penalty300  \ldots 2\varrho+2\), welche der Congruenz \(\nu \equiv \varrho \pmod{4}\) genügen, so stellt der Ausdruck \(K+\sum\limits_\nu A\), wie sich mittelst der Gleichung
\[\binom{2\varrho+2}{\varrho}+\binom{2\varrho+2}{\varrho+4}+\binom{2\varrho+2}{\varrho+8}+\cdots+\binom{2\varrho+2}{\varrho-4}+\binom{2\varrho+2}{\varrho-8}+\cdots = 2^{2\varrho}\]
leicht ergiebt, jede Charakteristik und jede nur einmal dar. Ist
\[C = KAA_1\ldots A_{\nu-1}\]
und \(\nu \equiv \varrho \pmod{4}\), so ist nach Formel \Go{de-q-F21-5-7}{(7.)}
\[|CA_\alpha| \equiv 1,\quad(\alpha = 0, 1, \ldots \nu-1),\quad|CA_\beta| \equiv 0,\quad(\beta = \nu, \nu+1, \ldots 2\varrho+1).\]
Unter den \(2\varrho+2\) Charakteristiken \(CA_\gamma\) sind also genau \(\nu\) ungerade enthalten. \NFolio{F21}{214}Ist also \(\nu\) irgend eine Zahl, die \(\leq 2\varrho+2\) und \(\equiv \varrho \pmod{4}\) ist, so kann man \(C\) auf \(\binom{2\varrho+2}{\nu}\) Arten so wählen, dass sich unter den \(2\varrho+2\) Charakteristiken \(CA_\gamma\) genau \(\nu\) ungerade befinden. Die Anzahl der Fundamentalsysteme, welche \(\nu\) ungerade und \(2\varrho+2-\nu\) gerade Charakteristiken enthalten, wird daher gefunden, indem man die Anzahl \Go{de-q-F21-5-10}{(10.)} der Complexe mit \(\binom{2\varrho+2}{\nu}\) multiplicirt.

VII. \emph{In jedem Fundamentalsysteme ist die Anzahl der ungeraden Charakteristiken \(\nu \equiv \varrho \pmod{4}\). Genügt \(\nu\) \((\leq 2\varrho+2)\) dieser Bedingung, so giebt es}
\[\frac{(2^{2\varrho}-1)(2^{2\varrho-2}-1)\ldots(2^2-1)2^{\varrho\varrho}}{1\ldotp2\ldotp3\ldots\nu\ldotp1\ldotp2\ldotp3\ldots2\varrho+2-\nu}\tag{11.}\]
\emph{Fundamentalsysteme, welche genau \(\nu\) ungerade Charakteristiken enthalten}\Fn{Betrachtet man zwei Fundamentalsysteme, deren jedes genau \(\nu\) ungerade Charakteristiken enthält, auch dann als verschieden, wenn sie sich nur durch die Anordnung der \(\nu\) ungeraden und der \(2\varrho+2-\nu\) geraden Charakteristiken unterscheiden, so ist die Anzahl der verschiedenen Systeme dieser Art\FA{q-F21-5-12}
\[(2^{2\varrho}-1)(2^{2\varrho-2}-1)\ldots(2^2-1)2^{\varrho\varrho}.\tag{12.}\] Dass diese Zahl von \(\nu\) unabhängig sein muss, ist leicht \emph{a priori} einzusehen. Denn da durch Transformation erster Ordnung ein Fundamentalsystem mit \(\nu\) ungeraden Charakteristiken in jedes andere derselben Art, und zwar nur auf eine Weise, übergeführt werden kann, so muss die Zahl \Go{de-q-F21-5-12}{(12.)} gleich der Anzahl der (mod. 2) verschiedenen Transformationen erster Ordnung sein.}, \emph{und in jedem Complexe von Fundamentalsystemen befinden sich \(\binom{2\varrho+2}{\nu}\) solche Systeme.}

Speciell kann man, falls \(\varrho\) gerade ist, \(C\), und zwar nur auf eine Weise (nämlich \(C = K\)), so wählen, dass die \(2\varrho+2\) Charakteristiken \(CA_\gamma\) alle gerade oder alle ungerade sind, je nachdem \(\varrho \equiv 0\) oder \(2 \pmod{4}\) ist, und falls \(\varrho\) ungerade ist, \(C\) auf \(2\varrho+2\) Arten so wählen, dass unter den Charakteristiken \(CA_\gamma\) \(2\varrho+1\) gerade oder \(2\varrho+1\) ungerade sind, je nachdem \(\varrho \equiv 1\) oder \(3 \pmod{4}\) ist.

Bei der oben auseinandergesetzten Construction eines Fundamentalsystems sind die einzelnen Charakteristiken successive ermittelt worden, ohne dass dabei ihr Charakter berücksichtigt worden ist. Zur Ergänzung jener Deduction dient die folgende Untersuchung:

Seien \(A\), \(A_1\), \(\ldots\) \(A_{\lambda-1}\) \(\lambda\) durch die Relationen \Go{de-q-F21-5-1}{(1.)} verbundene Charakteristiken, deren Summe, falls \(\lambda\) gerade ist, nicht verschwindet; sei \NFolio{F21}{215}\(AA_\alpha = B_\alpha\), \(\varepsilon\) ein gegebener Charakter und \(\varphi(\varepsilon)\) die Anzahl der Charakteristiken \(A_\lambda = AX\), welche den Gleichungen
\[(B_\alpha, X) = -1,\quad(AX) = \varepsilon,\qquad(\alpha = 1, 2, \ldots \lambda-1)\]
genügen. Dann ist
\[\varphi(1)+\varphi(-1) = 2^{2\varrho-\lambda+1}\]
und
\[2^{\lambda-1}(\varphi(1)-\varphi(-1)) = \sum(AR)(1-(B_1, R))(1-(B_2, R))\ldots(1-(B_{\lambda-1}, R)),\]
wo \(R\) alle Charakteristiken durchläuft. Führt man die Multiplication aus, so ist irgend ein Glied des Productes
\[\begin{aligned}(-1)^\xi\sum(AR)(B_\alpha, R)(B_\beta, R)\cdots &= (-1)^\xi(A)(AB_\alpha B_\beta\ldots)\sum(AB_\alpha B_\beta\ldots R)\\ &= (-1)^\xi(A)(AB_\alpha B_\beta\ldots)2^\varrho,\end{aligned}\]
wo \(\xi\) die Anzahl der Charakteristiken \(B_\alpha\), \(B_\beta\), \(\ldots\) bezeichnet. Nun ist aber vermöge der Relationen \Go{de-q-F21-5-1}{(1.)}
\[(-1)^\xi(A)(AB_\alpha B_\beta\ldots) = (-1)^{\frac{\xi(\xi+1)}{2}}(A)^\xi(A_\alpha)(A_\beta)\ldots,\]
also wenn \(\xi\) gerade ist, \((-1)^{\frac{\xi}{2}}(A_\alpha)(A_\beta)\ldots\), wenn \(\xi\) ungerade ist,
\[(-1)^{\frac{\xi+1}{2}}(A)(A_\alpha)(A_\beta)\ldots,\]
in beiden Fällen das Product einer geraden Anzahl \((2\eta)\) der Charaktere \((A)\), \((A_1)\), \(\ldots\) \((A_{\lambda-1})\), multiplicirt mit \((-1)^\eta\). Die doppelte Summe aller dieser Producte ist aber
\[\begin{aligned}&2\sum(-1)^\eta(A_\alpha)(A_\beta)\ldots\\ &= (1+i(A))(1+i(A_1))\ldots(1+i(A_{\lambda-1}))+(1-i(A))(1-i(A_1))\ldots(1-i(A_{\lambda-1})).\end{aligned}\]
Sind unter den Charakteristiken \(A\), \(A_1\), \(\ldots\) \(A_{\lambda-1}\) \(\varkappa\) ungerade und \(\lambda-\varkappa\) gerade, so ist diese Zahl gleich
\[(1-i)^\varkappa(1+i)^{\lambda-\varkappa}+(1+i)^\varkappa(1-i)^{\lambda-\varkappa} = (1-i)^\lambda(i^\varkappa+i^{\lambda-\varkappa}).\]
Folglich ist
\[\varphi(1)-\varphi(-1) = 2^{\varrho-\lambda}(1-i)^\lambda(i^\varkappa+i^{\lambda-\varkappa})\]
und mithin\Fn{Diese Formel umfasst einen grossen Theil der Resultate, welche die Herren \emph{Weber} und \emph{Nöther} für \(\varrho = 3\) und 4 entwickelt haben. Man kann sie auch finden, indem man \(A\), \(A_1\), \(\ldots\) \(A_{\lambda-1}\) in irgend einer bestimmten Art zu einem vollständigen Systeme \(A_\lambda\), \(A_{\lambda+1}\), \(\ldots\) \(A_{2\varrho+1}\) ergänzt. Die Lösungen der Gleichungen \((A,\penalty300  A_\alpha,\penalty300  X) = -1\) \((\alpha = 0,\penalty300  1,\penalty300  \ldots \lambda-1)\)\Sic{f206} sind dann die wesentlichen Combinationen der Charakteristiken \(A_\lambda\), \(A_{\lambda+1}\), \(\ldots\) \(A_{2\varrho+1}\), und man kann mittelst der Formel (\(\alpha\).) abzählen, wieviele derselben gerade oder ungerade sind. Beschwerlicher ist eine dritte Methode, welche sich auf die simultane Reduction der linearen Formen \(|B_\alpha, X|\) und der bilinearen Form \(|AX|\) stützt. Dieselbe ist in analogen Fragen von Herrn \emph{Camille Jordan} angewendet worden.}\NFolio{F21}{216}
\[\varphi(\varepsilon) = 2^{2\varrho-\lambda}+\varepsilon2^{\varrho-\lambda-1}(1-i)^\lambda(i\ +i^{\lambda-\varkappa}).\text{\Sic{f207}}\tag{13.}\]
Ist \(\lambda = 2\mu\) und \(\varkappa-\mu\) ungerade, so ist
\[\varphi(\varepsilon) = 2^{\varrho-\mu}2^{\varrho-\mu}.\]
Ist \(\lambda = 2\mu\) und \(\varkappa-\mu\) gerade, so ist
\[\varphi(\varepsilon) = 2^{\varrho-\mu}(2^{\varrho-\mu}+\varepsilon(-1)^{\frac{\varkappa-\mu}{2}}).\]
Für \(\lambda = 0\) ist diese Zahl zu halbiren. Ist \(\lambda = 2\mu+1\), so ist
\[\varphi(\varepsilon) = 2^{\varrho-\mu-1}(2^{\varrho-\mu}+\varepsilon(-1)^{\frac{(\varkappa-\mu)(\varkappa-\mu-1)}{2}}).\]
In diesem Falle ist \((AA_1\ldots A_{\lambda-1}) = (-1)^{\varkappa-\mu}\). Ist also \(\varepsilon = (-1)^{\varkappa-\mu}\), so genügt \(X = A_1\ldots A_{\lambda-1}\) den obigen Gleichungen. Diese Lösung ist aber, falls \(\lambda < 2\varrho+1\) ist, auszuschliessen, und folglich ist die Anzahl der für \(A_\lambda\) zulässigen Werthe nur
\[\varphi(\varepsilon)-1 = (2^{\varrho-\mu}-(-1)^{\frac{(\varkappa-\mu)(\varkappa-\mu+1)}{2}})(2^{\varrho-\mu-1}+(-1)^{\frac{(\varkappa-\mu)(\varkappa-\mu+1)}{2}}).\]

Die Zahl \(\varphi(\varepsilon)\) ist im Allgemeinen positiv. Indem man die Fälle durchgeht, wo sie verschwindet, findet man, dass die successive Ermittelung der Charakteristiken eines Fundamentalsystems bei vorgeschriebenen Charakteren stets und nur dann möglich ist, wenn die Anzahl \(\nu\) der ungeraden Charakteristiken die Bedingung \Go{de-q-F21-5-6}{(6.)} befriedigt.

\Head{\SecMark{F21-s6}{§ 6. Das Additionstheorem}§. 6. Das Additionstheorem.}
Gegeben sei ein Fundamentalsystem von \(2\varrho+2\) Charakteristiken \(A_1\), \(A_2\), \(\ldots\) \(A_{\varrho-3}\), \(B_1\), \(B_2\), \(\ldots\) \(B_{\varrho-3}\), \(H\), \(H_1\), \(\ldots\) \(H_7\). Sei \(P = O\), \(P_\nu = A_\nu B_\nu\) \((\nu = 1,\penalty300  2,\penalty300  \ldots \varrho-3)\),
\[r = 2^{\varrho-3},\tag{1.}\]
und \(P_{\varrho-2}\), \(P_{\varrho-1}\), \(\ldots\) \(P_{r-1}\) die Combinationen dieser \(\varrho-3\) Charakteristiken. Dann sind \(P\), \(P_1\), \(\ldots\) \(P_{r-1}\) verschieden und bilden eine Gruppe. Ferner ist
\[|P_1, P_2| = |A_1B_1, A_2B_2| \equiv |A_1B_1, A_1A_2|+|A_1B_1, A_1B_2| \equiv 0,\]
also auch
\[|P_1, P_2P_3| \equiv |P_1, P_2|+|P_1, P_3| \equiv 0,\]
und mithin besteht zwischen je zwei der \(r\) Charakteristiken \(P_\alpha\) die Beziehung\FA{q-F21-6-2}
\[|P_\alpha, P_\beta| \equiv 0,\quad\binom{P_\alpha}{P_\beta} = \binom{P_\beta}{P_\alpha}.\tag{2.}\] \NFolio{F21}{217}In der nämlichen Weise ergiebt sich, dass \(|H_\lambda H_\mu, P_\alpha| \equiv 0\) oder
\[|H_\lambda, P_\alpha| \equiv |H_\mu, P_\alpha|\tag{3.}\]
ist. Die Zahl \((H_\lambda, P_\alpha)\) ist also von \(\lambda\) unabhängig und wird daher im Folgenden mit \((H, P_\alpha)\) bezeichnet werden. Das Zeichen \(\sqrt{P_\alpha}\) definire ich in ähnlicher Weise, wie in \Go{de-F21-s2}{§. 2}, wähle also \(\sqrt{P} = 1\), \(\sqrt{P_1}\), \(\ldots\) \(\sqrt{P_{\varrho-3}}\) willkürlich, was auf \(2^{\varrho-3} = r\) Arten möglich ist, und die übrigen Vorzeichen so, dass für alle Paare \(\alpha\), \(\beta\) der Zahlen von 0 bis \(r-1\)
\[\sqrt{P_\alpha P_\beta} = \sqrt{P_\alpha}\sqrt{P_\beta}\binom{P_\beta}{P_\alpha}\tag{4.}\]
ist. Sei ferner \(K\) die Summe aller ungeraden Charakteristiken des gegebenen Fundamentalsystems und
\[G = KA_1A_2\ldots A_{\varrho-3}.\tag{5.}\]
Dann ist \(GP_1 \equiv KB_1A_2\ldots A_{\varrho-3}\), \(GP_1P_2 \equiv KB_1B_2A_3\ldots A_{\varrho-3}\), u. s. w., und mithin sind die Charakteristiken \(GP_\alpha\) sämmtlich Summen von \(\varrho-3\) Charakteristiken des Fundamentalsystems, vermehrt um \(K\), also nach \Go{de-q-F21-5-7}{(7.)}, \Go{de-F21-s5}{§. 5} alle gerade. Folglich ist auch \(GP_\alpha H_\lambda H_\lambda \equiv GP_\alpha\) gerade, dagegen ist \(GP_\alpha H_\lambda H_\mu\), falls \(\lambda\) von \(\mu\) verschieden ist, eine Summe von \(\varrho-1\) Charakteristiken des Fundamentalsystems, vermehrt um \(K\), also ungerade.

Nunmehr ergiebt sich, wie in \Go{de-F21-s3}{§. 3}, dass sich \(2^\varrho+1\) von \(u\) unabhängige Grössen \(a\) und \(b_{\alpha\lambda}\)\Sic{f208} \((\alpha = 0,\penalty300  1,\penalty300  \ldots r-1;\ \lambda = 0,\penalty300  1,\penalty300  \ldots 7)\), die nicht sämmtlich verschwinden, so bestimmen lassen, dass
\[a\vartheta[G](u-v)(u+v+w) = \sum\limits_{\lambda,\alpha}b_{\lambda\alpha}\vartheta[GH_\lambda P_\alpha](u)(u+w)\]
ist. Setzt man \(u = H_\mu P_\beta\), so erhält man zur Bestimmung der Constanten die Gleichungen
\[a\binom{H_\mu}{P_\beta}\vartheta[GH_\mu P_\beta](v)(v+w) = \sum\limits_\alpha b_{\mu\alpha}(G, H_\mu)\binom{H_\mu}{P_\alpha}\binom{P_\beta}{P_\alpha}\vartheta[GP_\alpha P_\beta](0)(w).\]
Setzt man
\[b_{\lambda\alpha} = (G, H_\lambda)\binom{H_\lambda}{P_\alpha}a_{\lambda\alpha},\]
so ist folglich
\[a\vartheta[G](u-v)(u+v+w) = \sum\limits_{\lambda,\alpha}a_{\lambda\alpha}(G, H_\lambda)\binom{H_\lambda}{P_\alpha}\vartheta[GH_\lambda P_\alpha](u)(u+w),\tag{\(\alpha\).}\]
wo für einen bestimmten Werth von \(\lambda\) die Verhältnisse der \(r+1\) Coefficienten \(a\), \(a_{\lambda\alpha}\) den \(r\) homogenen linearen Gleichungen
\[a\binom{H_\lambda}{P_\beta}\vartheta[GH_\lambda P_\beta](v)(v+w) = \sum\limits_\alpha a_{\lambda\alpha}\binom{P_\beta}{P_\alpha}\vartheta[GP_\alpha P_\beta](0)(w)\] \NFolio{F21}{218}genügen\Fn{Herr \emph{Stahl} bemerkt (dieses Journal Bd. 88, S. 127), dass in dem System der Gleichungen für die Grössen \(b_{\lambda\alpha}\) der Coefficient von \(b_{\lambda\alpha}\) in der \(\beta\)\textsuperscript{ten} und der von \(b_{\lambda\beta}\) in der \(\alpha\)\textsuperscript{ten} Gleichung bis auf das Vorzeichen einander gleich sind. Durch die obige Substitution der Grössen \(a_{\lambda\alpha}\) für die Grössen \(b_{\lambda\alpha}\) ist das betreffende Gleichungssystem nach Formel \Go{de-q-F21-6-2}{(2.)} in ein symmetrisches verwandelt worden.}. Multiplicirt man mit \(\sqrt{P_\beta}\) und summirt nach \(\beta\) von 0 bis \(r-1\), so erhält man, wie in \Go{de-F21-s3}{§. 3},
\[\begin{aligned}a\sum\limits_\beta\binom{H_\lambda}{P_\beta}\sqrt{P_\beta}\vartheta[GH_\lambda P_\beta](v)(v+w) &= \sum\limits_{\alpha,\beta}a_{\lambda\alpha}\binom{P_\beta}{P_\alpha}\sqrt{P_\beta}\vartheta[GP_\alpha P_\beta](0)(w)\\ &= \left(\sum\limits_\alpha\frac{a_{\lambda\alpha}}{\sqrt{P_\alpha}}\right)(\sum\limits_\gamma\sqrt{P_\gamma}\vartheta[GP_\gamma](0)(w)),\end{aligned}\]
also
\[\sum\limits_\alpha\frac{a_{\lambda\alpha}}{\sqrt{P_\alpha}} = a\frac{\sum\limits_\beta\binom{H_\lambda}{P_\beta}\sqrt{P_\beta}\vartheta[GH_\lambda P_\beta](v)(v+w)}{\sum\limits_\gamma\sqrt{P_\gamma}\vartheta[GP_\gamma](0)(w)}.\tag{\(\beta\).}\]
Aus dieser Formel wollen wir zunächst eine Folgerung ziehen. Vermehrt man in der Gleichung (\(\alpha\).) \(u\) um \(P_\varkappa\), so erhält man
\[a\vartheta[GP_\varkappa](u-v)(u+v+w) = \sum\limits_{\lambda,\alpha}a_{\lambda\alpha}(G, H_\lambda)\binom{H_\lambda}{P_\alpha}\binom{P_\varkappa}{H_\lambda P_\alpha}\vartheta[GH_\lambda P_\alpha P_\varkappa](u)(u+w).\]
Multiplicirt man mit \(\sqrt{P_\varkappa}\) und mit
\[(H, P_\varkappa) = (H_\lambda, P_\varkappa) = \binom{H_\lambda}{P_\varkappa}\binom{P_\varkappa}{H_\lambda}\]
und summirt nach \(\varkappa\) von 0 bis \(r-1\), so findet man
\[\begin{aligned}&a\sum\limits_\varkappa(H, P_\varkappa)\sqrt{P_\varkappa}\vartheta[GP_\varkappa](u-v)(u+v+w)\\ &= \sum\limits_{\lambda,\alpha,\varkappa}a_{\lambda\alpha}(G, H_\lambda)\binom{H_\lambda}{P_\alpha P_\varkappa}\binom{P_\varkappa}{P_\alpha}\sqrt{P_\varkappa}\vartheta[GH_\lambda P_\alpha P_\varkappa](u)(u+w).\end{aligned}\]
Ersetzt man auf der rechten Seite dieser Gleichung \(P_\varkappa\) durch \(P_\varkappa P_\alpha\) (vgl. \Go{de-F21-s3}{§. 3}), so geht dieselbe über in
\[\begin{aligned}&\sum a_{\lambda\alpha}(G, H_\lambda)\binom{H_\lambda}{P_\varkappa}(P_\alpha)\sqrt{P_\varkappa}\sqrt{P_\alpha}\vartheta[GH_\lambda P_\varkappa](u)(u+w)\\ &= \sum\limits_\lambda(G, H_\lambda)\left[\sum\limits_\alpha\frac{a_{\lambda\alpha}}{\sqrt{P_\alpha}}\right]\left[\sum\limits_\varkappa\binom{H_\lambda}{P_\varkappa}\sqrt{P_\varkappa}\vartheta[GH_\lambda P_\varkappa](u)(u+w)\right].\end{aligned}\]

Setzt man für \(\sum\frac{a_{\lambda\alpha}}{\sqrt{P_\alpha}}\) den Werth aus Gleichung (\(\beta\).) ein, so findet man\FA{q-F21-6-6}
\[\left\{\begin{aligned}&[\sum\limits_\alpha(H, P_\alpha)\sqrt{P_\alpha}\vartheta[GP_\alpha](u-v)(u+v+w)][\sum\limits_\beta\sqrt{P_\beta}\vartheta[GP_\beta](0)(w)]\\ &= \sum\limits_\lambda(G, H_\lambda)\left[\sum\limits_\alpha\binom{H_\lambda}{P_\alpha}\sqrt{P_\alpha}\vartheta[GH_\lambda P_\alpha](u)(u+w)\right]\left[\sum\limits_\beta\binom{H_\lambda}{P_\beta}\sqrt{P_\beta}\vartheta[GH_\lambda P_\beta](v)(v+w)\right].\end{aligned}\right.\tag{6.}\]

\NFolio{F21}{219}Aus der Gleichung (\(\beta\).) ergiebt sich ferner in ähnlicher Weise wie in \Go{de-F21-s3}{§. 3}
\[ra_{\lambda\alpha} = a\mathrm{S}\sqrt{P_\alpha}\frac{\sum\limits_\beta\binom{H_\lambda}{P_\beta}\sqrt{P_\beta}\vartheta[GH_\lambda P_\beta](v)(v+w)}{\sum\limits_\gamma\sqrt{P_\gamma}\vartheta[GP_\gamma](0)(w)},\]
wo sich der Summationsbuchstabe \(\mathrm{S}\) auf die \(r\) verschiedenen Vorzeichen bezieht, die man den Wurzeln \(\sqrt{P_1}\), \(\ldots\) \(\sqrt{P_{\varrho-3}}\) beilegen kann. Demnach erhält man
\[\left\{\begin{aligned}&2^{\varrho-3}\vartheta[G](u-v)(u+v+w)\\ &= \mathrm{S}\frac{\sum\limits_{\lambda,\alpha,\beta}(G, H_\lambda)\binom{H_\lambda}{P_\alpha P_\beta}\sqrt{P_\alpha}\sqrt{P_\beta}\vartheta[GH_\lambda P_\alpha](u)(u+w)\vartheta[GH_\lambda P_\beta](v)(v+w)}{\sum\limits_\gamma\sqrt{P_\gamma}\vartheta[GP_\gamma](0)(w)}.\end{aligned}\right.\tag{7.}\]

Vermehrt man \(u\) um \(P_\varkappa\), so findet man, wie in \Go{de-F21-s3}{§. 3}\FA{q-F21-6-8}
\[\left\{\begin{aligned}&2^{\varrho-3}(H, P_\varkappa)\vartheta[GP_\varkappa](u-v)(u+v+w)\\ &= \mathrm{S}\frac{1}{\sqrt{P_\varkappa}}\frac{\sum\limits_{\lambda,\alpha,\beta}(G, H_\lambda)\binom{H_\lambda}{P_\alpha P_\beta}\sqrt{P_\alpha}\sqrt{P_\beta}\vartheta[GH_\lambda P_\alpha](u)(u+w)\vartheta[GH_\lambda P_\beta](v)(v+w)}{\sum\limits_\gamma\sqrt{P_\gamma}\vartheta[GP_\gamma](0)(w)}.\end{aligned}\right.\tag{8.}\]

Multiplicirt man auf beiden Seiten mit \((P_\varkappa)\vartheta[GP_\varkappa](0)(w)\) und summirt nach \(\varkappa\) von 0 bis \(r-1\), so hebt sich in jedem Gliede der Summe \(\mathrm{S}\) der Nenner \(\sum\sqrt{P_\gamma}\vartheta[GP_\gamma](0)(w)\) gegen den hinzugekommenen Factor des Zählers. Da ferner \(\mathrm{S}\sqrt{P_\alpha}\sqrt{P_\beta} = 0\) ist, falls \(\alpha\) von \(\beta\) verschieden ist, dagegen \(\mathrm{S}\sqrt{P_\alpha}\sqrt{P_\alpha} = r(P_\alpha)\) ist, so erhält man die Gleichung\FA{q-F21-6-9}
\[\left\{\begin{aligned}&\sum\limits_\alpha(H, P_\alpha)(P_\alpha)\vartheta[GP_\alpha](0)(w)(u-v)(u+v+w)\\ &= \sum\limits_{\lambda,\alpha}(G, H_\lambda)(P_\alpha)\vartheta[GH_\lambda P_\alpha](u)(u+w)(v)(v+w).\end{aligned}\right.\tag{9.}\]
Die drei Gleichungen \Go{de-q-F21-6-6}{(6.)}, \Go{de-q-F21-6-8}{(8.)} und \Go{de-q-F21-6-9}{(9.)} sind wesentlich identisch, aus jeder derselben kann man leicht die beiden anderen ableiten. Ersetzt man \(v\) und \(w\) durch \(-v\) und \(v+w\), so nimmt die Relation \Go{de-q-F21-6-9}{(9.)} die Gestalt an\FA{q-F21-6-10}
\[\left\{\begin{aligned}&\sum\limits_\alpha(H, P_\alpha)(P_\alpha)\vartheta[GP_\alpha](0)(v+w)(w+u)(u+v)\\ &= \sum\limits_{\lambda,\alpha}(H_\lambda P_\alpha)\vartheta[GH_\lambda P_\alpha](u)(v)(w)(u+v+w).\end{aligned}\right.\tag{10.}\]

Ist z. B. für \(\varrho = 4\) \(A\), \(B\), \(H\), \(H_1\), \(\ldots\) \(H_7\) ein Fundamentalsystem, und ist \(K\) die Summe der ungeraden Charakteristiken desselben, so ist\FA{q-F21-6-11}
\[\left\{\begin{aligned}&\vartheta[KA](0)(v+w)(w+u)(u+v)-(AB)\vartheta[KB](0)(v+w)(w+u)(u+v)\\ &= \sum\limits_\lambda(AH_\lambda)\vartheta[KH_\lambda](u)(v)(w)(u+v+w)+(BH_\lambda)\vartheta[KABH_\lambda](u)(v)(w)(u+v+w),\end{aligned}\right.\tag{11.}\] \NFolio{F21}{220}oder wenn man jedes der drei Argumente \(u\), \(v\), \(w\) um \(A\) vermehrt,
\[\left\{\begin{aligned}&(A)\vartheta[KA](0)(v+w)(w+u)(u+v)-(B)\vartheta[KB](0)(v+w)(w+u)(u+v)\\ &= \sum\limits_\lambda(H_\lambda)[(A)\vartheta[KAH_\lambda](u)(v)(w)(u+v+w)-(B)\vartheta[KBH_\lambda](u)(v)(w)(u+v+w)].\end{aligned}\right.\tag{12.}\]

Die Charakteristiken \(KA\), \(KB\), \(KH_\lambda\) sind gerade, die Charakteristiken \(KABH_\lambda\) ungerade. Setzt man daher in \Go{de-q-F21-6-11}{(11.)} \(w = 0\) und \(B = H_8\), so erhält man
\[\vartheta[KA](0)(u)(v)(u+v) = \sum\limits_\lambda{}_0^8(AH_\lambda)\vartheta[KH_\lambda](0)(u)(v)(u+v),\]
oder anders ausgedrückt:

\emph{Bilden \(G\), \(G_1\), \(\ldots\) \(G_9\) ein Fundamentalsystem von zehn geraden Charakteristiken, so ist}
\[\sum\limits_\lambda{}_0^9[G, G_\lambda]\vartheta[G_\lambda](0)(u)(v)(u+v) = 0.\tag{13.}\]

Hier ist, falls \(\lambda\) von 0 verschieden ist, \([G,\penalty300  G_\lambda] = (G,\penalty300  G_\lambda)\), dagegen \([G, G] = -1\), d. h. es ist \([G_\beta,\penalty300  G_\gamma][G_\gamma,\penalty300  G_\alpha][G_\alpha,\penalty300  G_\beta] = -1\), auch wenn \(\alpha\), \(\beta\), \(\gamma\) nicht alle verschieden sind.

Setzt man \(v = 0\), so findet man
\[\sum\limits_\lambda{}_0^9[G, G_\lambda]\vartheta^2[G_\lambda](0)(u) = 0.\tag{14.}\]
Setzt man aber \(v = H = GG_1\ldots G_5\), so erhält man (\emph{Nöther}, l. c. S. 290)
\[\sum\limits_\lambda{}_0^5\binom{G_\lambda}{H}\vartheta[G_\lambda](0)(u)\vartheta[HG_\lambda](0)(u) = 0.\tag{15.}\]
Denn \(HG_\lambda\) ist gerade, falls \(\lambda = 0,\penalty300  1,\penalty300  \ldots 5\), und ungerade, falls \(\lambda = 6,\penalty300  7,\penalty300  8,\penalty300  9\).

In dieser Formel sind \(G\), \(G_1\), \(\ldots\) \(G_5\) irgend sechs gerade Charakteristiken, deren je drei eine ungerade Summe haben, und deren Summe \(H\) von \(O\) verschieden ist.

Ausser dem hier behandelten Systeme von Charakteristiken giebt es noch zwei andere, für welche sich ähnliche Formeln entwickeln lassen. Bei dem einen ist, falls \(A_1\), \(\ldots\) \(A_{\varrho-2}\), \(B_1\), \(\ldots\) \(B_{\varrho-2}\), \(H\), \(H_1\), \(H_2\), \(L\), \(M\), \(N\) ein Fundamentalsystem bilden, \(G = KLMNA_1\ldots A_{\varrho-2}\), \(H_3 = HH_1H_2\), \(P_\nu = A_\nu B_\nu\), bei dem andern, falls \(A_1\), \(\ldots\) \(A_{\varrho-1}\), \(B_1\), \(\ldots\) \(B_{\varrho-1}\), \(H\), \(H_1\), \(L\), \(M\) ein Fundamentalsystem bilden, \(G = KLMA_1\ldots A_{\varrho-1}\), \(P_\nu = A_\nu B_\nu\) zu setzen. Die Formeln \Go{de-q-F21-6-6}{(6.)} bis \Go{de-q-F21-6-10}{(10.)} gelten für das erste System, falls sich \(\lambda\) von 0 bis 3, \(\alpha\), \(\beta\) von 0 bis \(2^{\varrho-2}-1\) bewegen, für das zweite System, falls sich \(\lambda\) von 0 bis 1, \(\alpha\), \(\beta\) von 0 bis \(2^{\varrho-1}-1\) bewegen.

Zürich, Februar 1880.

\selectlanguage{german}\frenchspacing
\UnitStart{F22}{1}{1880e. Die Leibnitzsche Reihe}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 89 (1880), pp.~262–264}
\NFolio{F22}{262}\ChapTitle{Ueber die \emph{Leibnitz}sche Reihe.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
Das Paradoxon, welches in der aus der Reihenentwickelung
\[1-x+x^2-x^3+x^4-\cdots = \frac{1}{1+x}\]
geschlossenen Gleichung (ygl.\Sic{f209} \emph{Raabe,} dieses Journal Bd. 15, S. 356)
\[1-1+1-1+1-\cdots = \frac{1}{2}\]
liegt, hat bekanntlich \emph{Leibnitz (Epistola ad Christ. Wolfium circa scientiam infiniti; acta erud. Lips. suppl. tom. V)} so zu erklären versucht: Die Summe der \(n\) ersten Glieder dieser Reihe ist gleich \(0\) oder \(1\), je nachdem \(n\) gerade oder ungerade ist. Da es mithin ebenso wahrscheinlich ist, dass die Summe der unendlichen Reihe \(0\) oder \(1\) ist, so ist ihr Werth gleich dem arithmetischen Mittel aus \(0\) und \(1\) \emph{(cum ratio nulla sit pro paritate magis aut imparitate adeoque pro prodeunte \(0\) magis quam pro \(1\), fit admirabili naturae ingenio, ut transitu a finito ad infinitum simul fiat transitus a disjunctivo (iam cessante) ad unum (quod superest) positivum, inter disiunctiva medium). Leibnitz} behauptet also, allerdings ohne Beweis \emph{(hoc argumentandi genus, etsi Metaphysicum magis quam Mathematicum videatur, tamen firmum est)} den folgenden Satz, eine Verallgemeinerung eines bekannten \emph{Abel}schen Satzes (dieses Journal Bd. 1, S. 314):

\emph{Ist \(s_n=a_0+a_1+\cdots+a_n\) und nähert sich \(\frac{s_0+s_1+\cdots+s_{n-1}}{n}\) bei wachsendem \(n\) einer bestimmten endlichen Grenze \(M\), so ist die Reihe \(a_0+a_1x+a_2x^2+\cdots\) für die Werthe von \(x\) zwischen \(-1\) und \(+1\) convergent, und die durch sie dargestellte Function nähert sich, wenn \(x\) beständig zunehmend gegen \(1\) convergirt, dem Werthe \(M\) als Grenze.}

Die hier gebrauchten Zeichen bedeuten alle reelle Grössen. Die in dem Satze gemachte Voraussetzung hat folgenden Sinn: Ist \(\varepsilon\) eine beliebig kleine (positive) von Null verschiedene Grösse, so kann man \(n\) so gross \NFolio{F22}{263}wählen, dass die Ausdrücke
\[\frac{s_0+s_1+\cdots+s_{n+k-1}}{n+k}-M=\varepsilon_k \qquad (k=0,\ 1,\ 2,\ \ldots)\]
dem absoluten Werthe nach sämmtlich kleiner als \(\varepsilon\) sind. Da folglich
\[s_{n+k}=M+(n+k+1)\varepsilon_{k+1}-(n+k)\varepsilon_k \qquad (k=0,\ 1,\ 2,\ \ldots),\]
\[\FA{q-F22-0-1}\mathopen{}a_{n+k}=(n+k+1)\varepsilon_{k+1}-2(n+k)\varepsilon_k+(n+k-1)\varepsilon_{k-1} \qquad (k=1,\ 2,\ \ldots) \tag{1.}\]
und mithin \(a_{n+k}<4\varepsilon(n+k)\) ist, so ist die Reihe \(a_0+a_1x+a_2x^2+\cdots\) für die Werthe von \(x\) zwischen \(-1\) und \(+1\) convergent. Setzt man für die Werthe von \(x\) zwischen \(0\) und \(1\), die obere Grenze ausgeschlossen,
\[F(x)=a_0+a_1x+a_2x^2+\cdots=\lim(a_0+a_1x+\cdots+a_{n+k}x^{n+k}), \qquad (k=\infty), \tag{2.}\]
so ergiebt sich mit Hülfe der Relationen \Go{de-q-F22-0-1}{(1.)} und
\[s_n=a_0+a_1+\cdots+a_n=M+(n+1)\varepsilon_1-n\varepsilon_0\]
die Gleichung
\[\begin{gathered} F(x)=\lim\{M+(n+1)\varepsilon_1-n\varepsilon_0-a_0-a_1-\cdots-a_n+a_0+a_1x+\cdots+a_nx^n \\ +((n+2)\varepsilon_2-2(n+1)\varepsilon_1+n\varepsilon_0)x^{n+1}+((n+3)\varepsilon_3-2(n+2)\varepsilon_2+(n+1)\varepsilon_1)x^{n+2}+\cdots \\ \cdots+((n+k+1)\varepsilon_{k+1}-2(n+k)\varepsilon_k+(n+k-1)\varepsilon_{k-1})x^{n+k}\}, \end{gathered}\]
oder wenn man
\[G(x)=a_1x+\cdots+a_nx^n-a_1-\cdots-a_n-n\varepsilon_0(1-x^{n+1})+(n+1)\varepsilon_1(1-x^n) \tag{3.}\]
setzt,
\[\begin{gathered} F(x)=M+G(x)+\lim\{(n+1)\varepsilon_1(x^n-2x^{n+1}+x^{n+2}) \\ +(n+2)\varepsilon_2(x^{n+1}-2x^{n+2}+x^{n+3})+\cdots+(n+k)\varepsilon_k(x^{n+k-1}-2x^{n+k}+x^{n+k+1})\} \\ +\lim\{(n+k+1)\varepsilon_{k+1}x^{n+k}-(n+k)\varepsilon_kx^{n+k+1}\}. \end{gathered}\]
Da \(x<1\) ist, so nähert sich der letzte Theil bei wachsendem \(k\) der Grenze \(0\) und mithin ist, falls man
\[R=(1-x)^2((n+1)\varepsilon_1x^n+(n+2)\varepsilon_2x^{n+1}+(n+3)\varepsilon_3x^{n+2}+\cdots) \tag{4.}\]
setzt,\FA{q-F22-0-5}
\[F(x)=M+G(x)+R. \tag{5.}\]
Da die Grössen \(\varepsilon_k\) sämmtlich kleiner als \(\varepsilon\) sind, so ist dem absoluten Werthe nach
\[\begin{aligned} R &< \varepsilon(1-x)^2((n+1)x^n+(n+2)x^{n+1}+\cdots) \\ &< \varepsilon(1-x)^2(1+2x+3x^2+\cdots+(n+1)x^n+(n+2)x^{n+2}+\cdots)=\varepsilon, \end{aligned}\text{\Sic{f210}}\]
also\FA{q-F22-0-6}
\[R<\varepsilon. \tag{6.}\] \NFolio{F22}{264}Da die ganze Function \(G(x)\) für \(x=1\) verschwindet, so nähert sie sich stetig der Grenze \(0\), falls \(x\) gegen \(1\) convergirt. Mit dieser Bemerkung verbunden zeigen die Relationen \Go{de-q-F22-0-5}{(5.)} und \Go{de-q-F22-0-6}{(6.)}, dass sich \(F(x)\), falls \(x\) gegen \(1\) convergirt, der Grenze \(M\) nähert. Diese Behauptung hat nämlich folgenden Sinn: Ist \(\beta\) eine beliebig gegebene (positive) von Null verschiedene Grösse, so kann man eine Grösse \(\alpha\) so bestimmen, dass sich für alle Werthe von \(x\), die um weniger als \(\alpha\) von \(1\) verschieden sind (\(1\) selber ausgeschlossen), \(F(x)\) um weniger als \(\beta\) von \(M\) unterscheidet. Um dies einzusehen, zerlege man \(\beta\) in zwei positive, von Null verschiedene Theile \(\delta\) und \(\varepsilon\). Zu dem Werthe \(\varepsilon\) ermittle man in der oben angegebenen Weise die (endliche) ganze Zahl \(n\). Nunmehr bestimme man \(\alpha\) so, dass für alle Werthe von \(x\), die um weniger als \(\alpha\) von \(1\) verschieden sind, die (stetig gegen Null convergirende) ganze Function \((n+1)\)\textsuperscript{ten} Grades \(G(x)\) dem absoluten Werthe nach \(<\delta\) ist. Dann ist \(F(x)-M=G(x)+R<\delta+\varepsilon=\beta\). Den damit bewiesenen Satz kann man auch folgendermassen aussprechen:

\emph{Ist \(s_n\) eine von \(n\) abhängige Grösse, und nähert sich \(\frac{s_0+s_1+\cdots+s_{n-1}}{n}\) bei wachsendem \(n\) einer bestimmten endlichen Grenze, so nähert sich}
\[(1-x)(s_0+s_1x+s_2x^2+\cdots),\]
\emph{falls \(x\) beständig zunehmend gegen \(1\) convergirt, derselben Grenze.}

Zürich, October 1879.

\selectlanguage{german}\frenchspacing
\UnitStart{F23}{1}{1881. Näherungsbrüche von Potenzreihen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 90 (1881), pp.~1–17}
\NFolio{F23}{1}\ChapTitle{Ueber Relationen zwischen den Näherungsbrüchen von Potenzreihen.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
Die Aufgabe, eine rationale Function zu bestimmen, deren Zähler und Nenner von vorgeschriebenem Grade sind, und die für möglichst viele gegebene Werthe der Variabeln einer gegebenen Function gleich ist, ist zuerst von \emph{Cauchy} (Analyse alg. p. 528) gelöst und später ausführlicher von \emph{Jacobi} (dieses Journ. Bd. 30, S. 127) behandelt worden, welcher Zähler und Nenner auf die verschiedensten Weisen in Determinantenform darzustellen gelehrt hat. Dagegen ist er nicht auf die Relationen eingegangen, welche zwischen mehreren solchen Brüchen bestehen, deren Zähler und Nenner von verschiedenen Graden sind. Die wichtigsten Beziehungen dieser Art will ich hier kurz zusammenstellen, mich dabei aber der Einfachheit halber auf den Fall beschränken, wo die gegebenen Werthe der Variabeln alle in einen zusammenfallen. (\emph{Jacobi}, l. c. S. 149; vgl. auch \emph{Kronecker}, Monatsber. d. Berliner Ak. 1878, S. 97.)

\Head{\SecMark{F23-s1}{§ 1. Ueber die Näherungsbrüche von Potenzreihen}§. 1.}
\Head{Ueber die Näherungsbrüche von Potenzreihen.}
Ist eine nach aufsteigenden Potenzen der Variabeln \(x\) geordnete Reihe\FA{q-F23-1-1}
\[y = a_0+a_1x+a_2x^2+\cdots \tag{1.}\]
gegeben, so kann man zwei ganze Functionen, die nicht identisch verschwinden, und deren Grade nicht höher als \(\alpha\) und \(\beta\) sind,
\[T = t_0+t_1x+\cdots+t_\alpha x^\alpha, \quad U = u_0+u_1x+\cdots+u_\beta x^\beta,\]
so bestimmen, dass die Entwickelung von\FA{q-F23-1-2}
\[yU-T = V \tag{2.}\]
erst mit der \((\alpha+\beta+1)\)\textsuperscript{ten} Potenz von \(x\) anfängt. Denn zur Bestimmung \NFolio{F23}{2}der Coefficienten von \(U\) erhält man aus der gestellten Forderung die Gleichungen\FA{q-F23-1-3}
\[0 = a_{\nu+\alpha}u_0+a_{\nu+\alpha-1}u_1+\cdots+a_{\nu+\alpha-\beta}u_\beta \qquad (\nu = 1, 2, \ldots \beta), \tag{3.}\]
in denen, wie stets im Folgenden, \(a_{-1} = a_{-2} = \cdots = 0\) zu setzen ist, und diesen \(\beta\) homogenen linearen Gleichungen zwischen \(\beta+1\) Unbekannten kann man stets durch Werthe derselben genügen, die nicht sämmtlich Null sind. Alsdann sind die Coefficienten von \(T\)
\[t_\mu = a_\mu u_0+a_{\mu-1}u_1+\cdots+a_0u_\mu \qquad (\mu = 0, 1, \ldots \alpha).\]

Wenn die Determinanten \(\beta\)\textsuperscript{ten} Grades, die sich aus den Coefficienten der Gleichungen \Go{de-q-F23-1-3}{(3.)} bilden lassen, nicht alle verschwinden, so werden durch die entwickelten Relationen die Verhältnisse der Grössen \(u_\nu\) und mithin die Functionen \(T\), \(U\), \(V\) bis auf einen constanten Factor vollständig bestimmt. Wenn aber jene Determinanten sämmtlich Null sind, so genügen diesen Bedingungen alle linearen Verbindungen aus mehreren unabhängigen Functionen \(U\), deren jeder eine Function \(T\) und eine \(V\) entspricht. Welche dieser Functionen \(U\) man aber auch wählen mag, so sind doch die Verhältnisse \(T:U:V\) immer dieselben. Denn aus zwei Gleichungen von der Form \Go{de-q-F23-1-2}{(2.)}, \(Uy-T = V\) und \(U'y-T' = V'\) folgt \(TU'-T'U = UV'-U'V\). Da die Entwickelung der linken Seite dieser Gleichung nach aufsteigenden Potenzen von \(x\) mit der \((\alpha+\beta)\)\textsuperscript{ten} Potenz endigt, die der rechten aber mit der \((\alpha+\beta+1)\)\textsuperscript{ten} anfängt, so sind beide Seiten derselben Null, und mithin ist \(T:U:V = T':U':V'\).

Wir setzen nun
\[c_{\alpha\beta} = \begin{vmatrix} a_{\alpha-\beta+1} & a_{\alpha-\beta+2} & \ldots & a_\alpha \\ a_{\alpha-\beta+2} & a_{\alpha-\beta+3} & \ldots & a_{\alpha+1} \\ \dots & \dots & \dots & \dots \\ a_\alpha & a_{\alpha+1} & \ldots & a_{\alpha+\beta-1} \end{vmatrix}, \tag{4.}\]
\[\FA{q-F23-1-5}\mathopen{}T_{\alpha\beta} = \begin{vmatrix} a_{\alpha-\beta+1} & a_{\alpha-\beta+2} & \ldots & a_\alpha & a_{\alpha-\beta}x^\alpha+a_{\alpha-\beta-1}x^{\alpha-1}+\cdots \\ a_{\alpha-\beta+2} & a_{\alpha-\beta+3} & \ldots & a_{\alpha+1} & a_{\alpha-\beta+1}x^\alpha+a_{\alpha-\beta}x^{\alpha-1}+\cdots \\ \dots & \dots & \dots & \dots & \dots \\ a_{\alpha+1} & a_{\alpha+2} & \ldots & a_{\alpha+\beta} & a_\alpha x^\alpha+a_{\alpha-1}x^{\alpha-1}+\cdots \end{vmatrix}, \tag{5.}\]
\[\FA{q-F23-1-6}\mathopen{}U_{\alpha\beta} = \begin{vmatrix} a_{\alpha-\beta+1} & a_{\alpha-\beta+2} & \ldots & a_\alpha & x^\beta \\ a_{\alpha-\beta+2} & a_{\alpha-\beta+3} & \ldots & a_{\alpha+1} & x^{\beta-1} \\ \dots & \dots & \dots & \dots & \dots \\ a_{\alpha+1} & a_{\alpha+2} & \ldots & a_{\alpha+\beta} & 1 \end{vmatrix}, \tag{6.}\]\NFolio{F23}{3}\FA{q-F23-1-7}
\[V_{\alpha\beta} = \begin{vmatrix} a_{\alpha-\beta+1} & a_{\alpha-\beta+2} & \ldots & a_\alpha & a_{\alpha+1}x^{\alpha+\beta+1}+a_{\alpha+2}x^{\alpha+\beta+2}+\cdots \\ a_{\alpha-\beta+2} & a_{\alpha-\beta+3} & \ldots & a_{\alpha+1} & a_{\alpha+2}x^{\alpha+\beta+1}+a_{\alpha+3}x^{\alpha+\beta+2}+\cdots \\ \dots & \dots & \dots & \dots & \dots \\ a_{\alpha+1} & a_{\alpha+2} & \ldots & a_{\alpha+\beta} & a_{\alpha+\beta+1}x^{\alpha+\beta+1}+a_{\alpha+\beta+2}x^{\alpha+\beta+2}+\cdots \end{vmatrix}, \tag{7.}\]
also speciell\FA{q-F23-1-8}
\[\left\{\begin{aligned} & T_{\alpha 0} = a_\alpha x^\alpha+a_{\alpha-1}x^{\alpha-1}+\cdots+a_0, \quad V_{\alpha 0} = a_{\alpha+1}x^{\alpha+1}+a_{\alpha+2}x^{\alpha+2}+\cdots, \\ & U_{\alpha 0} = 1, \quad U_{\alpha 1} = a_\alpha-a_{\alpha+1}x, \\ & c_{\alpha 0} = 1, \quad c_{\alpha 1} = a_\alpha, \quad c_{0\beta} = (-1)^{\frac{\beta(\beta-1)}{2}}a_0^\beta, \quad T_{0\beta} = (-1)^{\frac{\beta(\beta-1)}{2}}a_0^{\beta+1}. \end{aligned}\right. \tag{8.}\]
Dann genügen die Functionen \(T = T_{\alpha\beta}\), \(U = U_{\alpha\beta}\), \(V = V_{\alpha\beta}\), falls sie nicht identisch verschwinden, den oben gestellten Forderungen. Ist ferner \(c_{\alpha\beta}\) von Null verschieden, so sind sie durch jene Bedingungen bis auf einen constanten Factor vollständig bestimmt\Fn{Dasselbe gilt, wenn \(c_{\alpha+1,\beta+1}\) von Null verschieden ist. Denn die \(\beta+1\) Determinanten \(\beta\)\textsuperscript{ten} Grades, die sich aus den Coefficienten der Gleichungen \Go{de-q-F23-1-3}{(3.)} bilden lassen, sind die den Elementen der letzten Zeile entsprechenden Unterdeterminanten der Determinante \((\beta+1)\)\textsuperscript{ten} Grades \(c_{\alpha+1,\beta+1}\).}. Da für \(x = 0\)\FA{q-F23-1-9}
\[U_{\alpha\beta}(0) = c_{\alpha\beta}, \quad T_{\alpha\beta}(0) = a_0c_{\alpha\beta} \tag{9.}\]
ist, so lässt sich, falls \(c_{\alpha\beta} = 0\) ist, der Bruch \(T_{\alpha\beta}:U_{\alpha\beta}\) durch \(x\) heben. Ist aber \(c_{\alpha\beta}\) von Null verschieden, so lässt er sich nicht durch \(x\) heben und auch nicht durch eine ganze Function \(u\), die für \(x = 0\) nicht verschwindet. Denn sonst wäre \(\frac{U_{\alpha\beta}}{u}y-\frac{T_{\alpha\beta}}{u} = \frac{V_{\alpha\beta}}{u}\), und die Entwickelung von \(\frac{V_{\alpha\beta}}{u}\) nach steigenden Potenzen von \(x\) würde mit \(x^{\alpha+\beta+1}\) anfangen. Die ganzen Functionen \(\frac{T_{\alpha\beta}}{u}\) und \(\frac{U_{\alpha\beta}}{u}\) würden also den obigen Bedingungen genügen, und ebenso \(\frac{T_{\alpha\beta}}{u}v\) und \(\frac{U_{\alpha\beta}}{u}v\), falls \(v\) eine willkürliche ganze Function von demselben Grade wie \(u\) wäre. Es würde also möglich sein, den Gleichungen \Go{de-q-F23-1-3}{(3.)} auf mehrere verschiedene Weisen zu genügen, und mithin müsste \(c_{\alpha\beta} = 0\) sein.

\emph{Damit der Bruch \(T_{\alpha\beta}:U_{\alpha\beta}\) irreductibel sei, ist nothwendig und hinreichend, dass \(c_{\alpha\beta}\) von Null verschieden ist.}

Da es mir vorzugsweise darauf ankommt, ein System von identischen Relationen zu entwickeln, so setze ich voraus, dass für alle in Betracht kommenden Werthe der Indices \(\alpha\) und \(\beta\) die Determinanten \(c_{\alpha\beta}\) von Null verschieden sind. Die so erhaltenen Identitäten sind dann allgemein gültig, \NFolio{F23}{4}falls nicht ein in ihnen vorkommender Nenner verschwindet. Für das Folgende ist noch die Bemerkung von Wichtigkeit, dass der Coefficient von
\[\begin{array}{lcccc} x^{\alpha} & \text{in} & T_{\alpha\beta} & \text{gleich} & (-1)^{\beta}c_{\alpha,\beta+1}, \\ x^{\beta} & \text{in} & U_{\alpha\beta} & \text{gleich} & (-1)^{\beta}c_{\alpha+1,\beta}, \\ x^{\alpha+\beta+1} & \text{in} & V_{\alpha\beta} & \text{gleich} & c_{\alpha+1,\beta+1} \end{array}\]
ist.

\Head{\SecMark{F23-s2}{§ 2. Algebraische Relationen zwischen den Zählern, Nennern und Resten der Näherungsbrüche}§. 2. Algebraische Relationen zwischen den Zählern, Nennern und Resten der Näherungsbrüche.}
Setzt man
\[\begin{gathered} c_{\alpha+1,\beta}T_{\alpha-1,\beta}-c_{\alpha,\beta+1}T_{\alpha,\beta-1}=T,\quad c_{\alpha+1,\beta}U_{\alpha-1,\beta}-c_{\alpha,\beta+1}U_{\alpha,\beta-1}=U, \\ c_{\alpha+1,\beta}V_{\alpha-1,\beta}-c_{\alpha,\beta+1}V_{\alpha,\beta-1}=V, \end{gathered}\]
so ist \(Uy-T=V\), es sind \(T\) und \(U\) ganze Functionen von den Graden \(\alpha\) und \(\beta\), und die Entwickelung von \(V\) fängt mit
\[(c_{\alpha+1,\beta}c_{\alpha,\beta+1}-c_{\alpha,\beta+1}c_{\alpha+1,\beta})x^{\alpha+\beta}+\cdots,\]
also erst mit der \((\alpha+\beta+1)\)\textsuperscript{ten} Potenz von \(x\) an. Daher ist \(T=hT_{\alpha\beta}\), \(U=hU_{\alpha\beta}\), \(V=hV_{\alpha\beta}\), wo \(h\) eine Constante ist. Vergleicht man in der ersten dieser drei Gleichungen die Coefficienten von \(x^{\alpha}\), so findet man \(h=c_{\alpha\beta}\). Es ergiebt sich also die Relation
\[c_{\alpha+1,\beta}T_{\alpha-1,\beta}-c_{\alpha,\beta+1}T_{\alpha,\beta-1}=c_{\alpha\beta}T_{\alpha\beta}\]
nebst den beiden analogen, die man aus der hingesetzten erhält, indem man \(T\) durch \(U\) oder \(V\) ersetzt. Wir werden noch mehrere Relationen entwickeln, die für die Functionen \(T\), \(U\), \(V\) in gleicher Weise gelten, und wollen uns daher der Kürze halber des Buchstabens \(S\) bedienen, um sowohl \(T\) als \(U\) als \(V\) zu bezeichnen. Statt der drei soeben abgeleiteten Formeln schreiben wir also die eine Gleichung\FA{q-F23-2-1}
\[c_{\alpha+1,\beta}S_{\alpha-1,\beta}-c_{\alpha,\beta+1}S_{\alpha,\beta-1}=c_{\alpha\beta}S_{\alpha\beta}.\tag{1.}\]
Setzt man in derselben \(S=U\) und \(x=0\), so erhält man die Beziehung\FA{q-F23-2-2}
\[c_{\alpha+1,\beta}c_{\alpha-1,\beta}-c_{\alpha,\beta+1}c_{\alpha,\beta-1}=c_{\alpha\beta}^2.\tag{2.}\]

Setzt man ferner
\[c_{\alpha,\beta+1}S_{\alpha+1,\beta}-c_{\alpha+1,\beta}S_{\alpha,\beta+1}=xS,\]
(wo auf der rechten Seite \(T\), \(U\) oder \(V\) zu setzen ist, je nachdem auf der linken der entsprechende Buchstabe steht), so sind nach Formel \Go{de-q-F23-1-9}{(9.)}, \Go{de-F23-s1}{§. 1} \NFolio{F23}{5}\(T\) und \(U\) \emph{ganze} Functionen vom \(\alpha\)\textsuperscript{ten} und \(\beta\)\textsuperscript{ten} Grade, und die Entwickelung von \(V=yU-T\) beginnt mit der \((\alpha+\beta+1)\)\textsuperscript{ten} Potenz von \(x\). Mithin ist \(S=hS_{\alpha\beta}\). Setzt man \(S=U\) und vergleicht die Coefficienten von \(x^{\beta+1}\), so erhält man \(h=c_{\alpha+1,\beta+1}\). Man gelangt so zu der ersten (und in ähnlicher Weise zu den beiden letzten) der drei folgenden Gleichungen:
\[c_{\alpha,\beta+1}S_{\alpha+1,\beta}-c_{\alpha+1,\beta}S_{\alpha,\beta+1}=c_{\alpha+1,\beta+1}xS_{\alpha\beta},\tag{3.}\]
\[\FA{q-F23-2-4}\mathopen{}c_{\alpha+1,\beta}S_{\alpha\beta}-c_{\alpha\beta}S_{\alpha+1,\beta}=c_{\alpha+1,\beta+1}xS_{\alpha,\beta-1},\tag{4.}\]
\[\FA{q-F23-2-5}\mathopen{}c_{\alpha,\beta+1}S_{\alpha\beta}-c_{\alpha\beta}S_{\alpha,\beta+1}=c_{\alpha+1,\beta+1}xS_{\alpha-1,\beta}.\tag{5.}\]

Von den Relationen, welche sich durch Combination dieser Gleichungen ergeben, erwähne ich nur die folgenden:
\[c_{\alpha\beta}c_{\alpha,\beta+1}S_{\alpha+1,\beta}-(c_{\alpha,\beta+1}c_{\alpha+1,\beta}+c_{\alpha\beta}c_{\alpha+1,\beta+1}x)S_{\alpha\beta}+c_{\alpha+1,\beta}c_{\alpha+1,\beta+1}xS_{\alpha-1,\beta}=0,\tag{6.}\]
\[c_{\alpha\beta}c_{\alpha+1,\beta}S_{\alpha,\beta+1}-(c_{\alpha,\beta+1}c_{\alpha+1,\beta}-c_{\alpha\beta}c_{\alpha+1,\beta+1}x)S_{\alpha\beta}+c_{\alpha,\beta+1}c_{\alpha+1,\beta+1}xS_{\alpha,\beta-1}=0,\tag{7.}\]
\[\left\{\begin{aligned} & c_{\alpha\beta}^2S_{\alpha+1,\beta+1}-(c_{\alpha\beta}c_{\alpha+1,\beta+1}+(c_{\alpha+1,\beta+2}c_{\alpha,\beta-1}-c_{\alpha+2,\beta+1}c_{\alpha-1,\beta})x)S_{\alpha\beta} \\ & \qquad\qquad +c_{\alpha+1,\beta+1}^2x^2S_{\alpha-1,\beta-1}=0. \end{aligned}\right.\tag{8.}\]

Multiplicirt man die Formel \Go{de-q-F23-2-4}{(4.)} mit \(S_{\alpha-1,\beta}\), die Formel \Go{de-q-F23-2-5}{(5.)} mit \(S_{\alpha,\beta-1}\) und subtrahirt sie von einander, so erhält man unter Berücksichtigung der Gleichung \Go{de-q-F23-2-1}{(1.)}\FA{q-F23-2-9}
\[S_{\alpha+1,\beta}S_{\alpha-1,\beta}-S_{\alpha,\beta+1}S_{\alpha,\beta-1}=S_{\alpha\beta}^2.\tag{9.}\]
Setzt man hier \(S=U\) und multiplicirt mit \(y\), so ergiebt sich in Verbindung mit der Relation \Go{de-q-F23-1-2}{(2.)}, \Go{de-F23-s1}{§. 1} die Gleichung
\[\begin{gathered} T_{\alpha+1,\beta}U_{\alpha-1,\beta}-U_{\alpha,\beta+1}T_{\alpha,\beta-1}-T_{\alpha\beta}U_{\alpha\beta}= \\ -V_{\alpha+1,\beta}U_{\alpha-1,\beta}+U_{\alpha,\beta+1}V_{\alpha,\beta-1}+V_{\alpha\beta}U_{\alpha\beta}. \end{gathered}\]
Die Entwickelung der linken Seite schliesst mit der \((\alpha+\beta)\)\textsuperscript{ten} Potenz von \(x\), während die der rechten mit \(c_{\alpha,\beta+1}c_{\alpha+1,\beta}x^{\alpha+\beta}\) anfängt. So ergiebt sich die erste der vier folgenden Gleichungen
\[T_{\alpha+1,\beta}U_{\alpha-1,\beta}-T_{\alpha,\beta-1}U_{\alpha,\beta-1}=T_{\alpha\beta}U_{\alpha\beta}+c_{\alpha,\beta+1}c_{\alpha+1,\beta}x^{\alpha+\beta},\text{\Sic{f211}}\tag{10.}\]
\[T_{\alpha-1,\beta}U_{\alpha+1,\beta}-T_{\alpha,\beta+1}U_{\alpha,\beta-1}=T_{\alpha\beta}U_{\alpha\beta}-c_{\alpha,\beta+1}c_{\alpha+1,\beta}x^{\alpha+\beta},\tag{11.}\]
\[T_{\alpha+1,\beta}U_{\alpha-1,\beta}-T_{\alpha,\beta+1}U_{\alpha,\beta-1}=T_{\alpha\beta}U_{\alpha\beta}+c_{\alpha\beta}c_{\alpha+1,\beta+1}x^{\alpha+\beta+1},\tag{12.}\]
\[T_{\alpha-1,\beta}U_{\alpha+1,\beta}-T_{\alpha,\beta-1}U_{\alpha,\beta+1}=T_{\alpha\beta}U_{\alpha\beta}-c_{\alpha\beta}c_{\alpha+1,\beta+1}x^{\alpha+\beta+1}.\tag{13.}\]

Aus den beiden Relationen
\[yU_{\alpha\beta}-T_{\alpha\beta}=V_{\alpha\beta},\quad yU_{\alpha+1,\beta}-T_{\alpha+1,\beta}=V_{\alpha+1,\beta}\]
findet man durch Elimination von \(y\)
\[T_{\alpha+1,\beta}U_{\alpha\beta}-T_{\alpha\beta}U_{\alpha+1,\beta}=U_{\alpha+1,\beta}V_{\alpha\beta}-U_{\alpha\beta}V_{\alpha+1,\beta}.\] \NFolio{F23}{6}Die Entwickelung der linken Seite hört mit der \((\alpha+\beta+1)\)\textsuperscript{ten} Potenz von \(x\) auf, während die der rechten mit \(c_{\alpha+1,\beta}c_{\alpha+1,\beta+1}x^{\alpha+\beta+1}\) anfängt. So gelangt man zu der ersten der sechs folgenden Gleichungen:
\[T_{\alpha+1,\beta}U_{\alpha\beta}-T_{\alpha\beta}U_{\alpha+1,\beta}=c_{\alpha+1,\beta}c_{\alpha+1,\beta+1}x^{\alpha+\beta+1},\tag{14.}\]
\[T_{\alpha,\beta+1}U_{\alpha\beta}-T_{\alpha\beta}U_{\alpha,\beta+1}=c_{\alpha,\beta+1}c_{\alpha+1,\beta+1}x^{\alpha+\beta+1},\tag{15.}\]
\[\FA{q-F23-2-16}\mathopen{}T_{\alpha+1,\beta+1}U_{\alpha\beta}-T_{\alpha\beta}U_{\alpha+1,\beta+1}=c_{\alpha+1,\beta+1}^2x^{\alpha+\beta+1},\tag{16.}\]
\[T_{\alpha,\beta+1}U_{\alpha+1,\beta}-T_{\alpha+1,\beta}U_{\alpha,\beta+1}=c_{\alpha+1,\beta+1}^2x^{\alpha+\beta+2},\tag{17.}\]
\[T_{\alpha+1,\beta}U_{\alpha-1,\beta}-T_{\alpha-1,\beta}U_{\alpha+1,\beta}=c_{\alpha,\beta+1}c_{\alpha+1,\beta}x^{\alpha+\beta}+c_{\alpha\beta}c_{\alpha+1,\beta+1}x^{\alpha+\beta+1},\tag{18.}\]
\[T_{\alpha,\beta+1}U_{\alpha,\beta-1}-T_{\alpha,\beta-1}U_{\alpha,\beta+1}=c_{\alpha,\beta+1}c_{\alpha+1,\beta}x^{\alpha+\beta}-c_{\alpha\beta}c_{\alpha+1,\beta+1}x^{\alpha+\beta+1}.\tag{19.}\]

Aus der Gleichung \Go{de-q-F23-2-16}{(16.)} ergiebt sich ein neuer Beweis für den in \Go{de-F23-s1}{§. 1} abgeleiteten Satz.

\Head{\SecMark{F23-s3}{§ 3. Ueber die Näherungsbrüche der Taylorschen Reihe}§. 3. Ueber die Näherungsbrüche der \emph{Taylor}schen Reihe.}
Sei \(y=f(s)\) eine Function der Variabeln \(s\), sei \(t\) eine unbestimmte Constante, von der \(y\) nicht abhängt und sei die Reihe \Go{de-q-F23-1-1}{(1.)}, \Go{de-F23-s1}{§. 1} die Entwickelung von \(y\) nach Potenzen von \(x=s-t\), also
\[a_n=\frac{f^n(t)}{\Pi(n)}.\tag{1.}\]
Bezeichnet das Operationssymbol \(D\) eine Differentiation nach dem Parameter \(t\), so ergiebt sich aus der Relation
\[yU_{\alpha\beta}-T_{\alpha\beta}=V_{\alpha\beta}\tag{2.}\]
die Gleichung
\[yD\frac{U_{\alpha\beta}}{c_{\alpha+1,\beta}}-D\frac{T_{\alpha\beta}}{c_{\alpha+1,\beta}}=D\frac{V_{\alpha\beta}}{c_{\alpha+1,\beta}}.\]
Da der Coefficient von \(x^{\beta}\) in \(U_{\alpha\beta}\) gleich \((-1)^{\beta}c_{\alpha+1,\beta}\) ist, so ist \(D\frac{U_{\alpha\beta}}{c_{\alpha+1,\beta}}\) eine ganze Function \((\beta-1)\)\textsuperscript{ten} Grades von \(x\). Ferner ist \(D\frac{T_{\alpha\beta}}{c_{\alpha+1,\beta}}\) eine ganze Function \(\alpha\)\textsuperscript{ten} Grades, und die Entwickelung von \(D\frac{V_{\alpha\beta}}{c_{\alpha+1,\beta}}\) beginnt mit der \((\alpha+\beta)\)\textsuperscript{ten} Potenz von \(x\). Mithin ist \(D\frac{S_{\alpha\beta}}{c_{\alpha+1,\beta}}=hS_{\alpha,\beta-1}\), wo \(h\) eine von \(s\) unabhängige Grösse ist. Setzt man \(S=V\), so erhält man durch Vergleichung der Coefficienten der Anfangsglieder \(h=-(\alpha+\beta+1)\frac{c_{\alpha+1,\beta+1}}{c_{\alpha+1,\beta}^2}\). Auf \NFolio{F23}{7}diesem Wege ergiebt sich die erste\Fn{Für die Gültigkeit dieser Formel ist, wie man mit Hülfe der Anmerkung in \Go{de-F23-s1}{§. 1} leicht direct beweisen kann, nur die Bedingung erforderlich, dass \(c_{\alpha+1,\beta}\) von Null verschieden ist.} der vier Formeln\FA{q-F23-3-3}
\[c^2_{\alpha+1,\beta}D\frac{S_{\alpha\beta}}{c_{\alpha+1,\beta}} = -(\alpha+\beta+1)c_{\alpha+1,\beta+1}S_{\alpha,\beta-1}, \tag{3.}\]
\[c^2_{\alpha,\beta+1}D\frac{S_{\alpha\beta}}{c_{\alpha,\beta+1}} = -(\alpha+\beta+1)c_{\alpha+1,\beta+1}S_{\alpha-1,\beta}, \tag{4.}\]
\[\FA{q-F23-3-5}\mathopen{}c^2_{\alpha+1,\beta}D\frac{S_{\alpha\beta}}{c_{\alpha+1,\beta}x^{\alpha+\beta+1}} = (\alpha+\beta+1)c_{\alpha\beta}\frac{S_{\alpha+1,\beta}}{x^{\alpha+\beta+2}}, \tag{5.}\]
\[\FA{q-F23-3-6}\mathopen{}c^2_{\alpha,\beta+1}D\frac{S_{\alpha\beta}}{c_{\alpha,\beta+1}x^{\alpha+\beta+1}} = (\alpha+\beta+1)c_{\alpha\beta}\frac{S_{\alpha,\beta+1}}{x^{\alpha+\beta+2}}. \tag{6.}\]
Setzt man in der Formel \Go{de-q-F23-3-6}{(6.)} \(\alpha=0\), so erhält man
\[D\frac{S_{0\beta}}{a_0^{\beta+1}x^{\beta+1}} = (-1)^{\beta}(\beta+1)\frac{S_{0,\beta+1}}{a_0^{\beta+2}x^{\beta+2}}\]
und daher
\[\frac{S_{0\beta}}{a_0^{\beta+1}x^{\beta+1}} = \frac{(-1)^{\frac{\beta(\beta-1)}{2}}}{\Pi(\beta)}D^{\beta}\frac{S_{00}}{a_0x}. \tag{7.}\]
Setzt man in der Formel \Go{de-q-F23-3-5}{(5.)} \(\beta=0\), so erhält man
\[D\frac{S_{\alpha0}}{x^{\alpha+1}} = (\alpha+1)\frac{S_{\alpha+1,0}}{x^{\alpha+2}}\]
und daher\FA{q-F23-3-8}
\[\frac{S_{\alpha0}}{x^{\alpha+1}} = \frac{1}{\Pi(\alpha)}D^{\alpha}\frac{S_{00}}{x}. \tag{8.}\]
Endlich ergiebt sich aus der Formel \(U_{\alpha1}=a_{\alpha}-a_{\alpha+1}x\)
\[DU_{\alpha1}=(\alpha+2)U_{\alpha+1,1}, \quad D(a_0x)=-U_{01}\]
und daher\FA{q-F23-3-9}
\[U_{\alpha1} = \frac{-1}{\Pi(\alpha+1)}D^{\alpha+1}(a_0x). \tag{9.}\]

Um von diesen Relationen (vgl. \emph{Jacobi}, l. c. S. 149--156) eine Anwendung zu machen, schicke ich die folgenden Bemerkungen voraus. Mit Hülfe der Gleichungen \Go{de-q-F23-1-8}{(8.)}, \Go{de-F23-s1}{§. 1} lassen sich die drei Formeln \Go{de-q-F23-1-5}{(5.)}, \Go{de-q-F23-1-6}{(6.)}, \Go{de-q-F23-1-7}{(7.)}, \Go{de-F23-s1}{§. 1} in eine vereinigen\FA{q-F23-3-10}
\[(-1)^{\beta}S_{\alpha\beta} =
. \tag{10.}\]
Setzt man in derselben \(S=V\) und\FA{q-F23-3-11}
\[a_n = \frac{V_{n-1,0}-V_{n0}}{x^n}, \tag{11.}\] \NFolio{F23}{8}so erhält man nach leichten Reductionen
\[x^{\alpha\beta}V_{\alpha\beta} = %
. \tag{12.}\]
In der nämlichen Weise findet man
\[(-1)^{\beta}x^{\alpha\beta}T_{\alpha\beta} = %
. \tag{13.}\]
Wenn man endlich in der Determinante für \(U_{\alpha\beta}\) jede Zeile, mit \(x\) multiplicirt, von der vorhergehenden subtrahirt, so erhält man\Fn{Damit diese Formeln allgemein gültig bleiben, ist für negative Werthe von \(n\) \(V_{n0}=y\), \(T_{n0}=0\), \(U_{-1,0}=-a_0x\)\Sic{f212}, \(U_{n0}=0\)\Sic{f213} zu setzen.}
\[U_{\alpha\beta} = %
. \tag{14.}\]
Mit Hülfe der Formeln \Go{de-q-F23-3-8}{(8.)} und \Go{de-q-F23-3-9}{(9.)} ergiebt sich aus diesen Relationen, wenn man
\[V=\frac{f(s)-f(t)}{s-t}, \quad T=\frac{f(t)}{s-t}, \quad U=f(t)(s-t) \tag{15.}\]
setzt\Fn{Für negative Werthe von \(n\) ist \(\frac{D^nT}{\Pi(n)}\) und \(\frac{D^nU}{\Pi(n)}\) durch \(0\), dagegen \(\frac{D^nV}{\Pi(n)}\) durch \(\frac{y}{x^{n+1}}\) zu ersetzen.}\FA{q-F23-3-16}
\[\frac{V_{\alpha\beta}}{x^{\alpha+\beta+1}} = %
, \tag{19.}\]
so ist
\[U_{\alpha\beta}=c_{\alpha\beta}-c'_{\alpha\beta}x+\cdots, \quad V_{\alpha\beta}=c_{\alpha+1,\beta+1}x^{\alpha+\beta+1}+c'_{\alpha+1,\beta+1}x^{\alpha+\beta+2}+\cdots. \tag{20.}\]
Vergleicht man daher in der Formel \Go{de-q-F23-3-6}{(6.)} für \(S=U\) die Coefficienten von \(x^{-\alpha-\beta-1}\), so ergiebt sich
\[\frac{Dc_{\alpha\beta}-(\alpha+\beta)c'_{\alpha\beta}}{c_{\alpha\beta}} = \frac{Dc_{\alpha,\beta+1}-(\alpha+\beta+1)c'_{\alpha,\beta+1}}{c_{\alpha,\beta+1}}.\]
Der Ausdruck auf der linken Seite ist mithin von \(\beta\) unabhängig, also gleich
\[\frac{Dc_{\alpha1}-(\alpha+1)c'_{\alpha1}}{c_{\alpha1}} = \frac{Da_{\alpha}-(\alpha+1)a_{\alpha+1}}{a_{\alpha}} = 0.\]
Demnach ist\FA{q-F23-3-21}
\[Dc_{\alpha\beta} = (\alpha+\beta)c'_{\alpha\beta}. \tag{21.}\]
Mit Hülfe dieser Relation ergeben sich aus den Gleichungen \Go{de-q-F23-3-3}{(3.)} bis \Go{de-q-F23-3-6}{(6.)} durch Coefficientenvergleichung die Formeln:\FA{q-F23-3-22}
\[c_{\alpha+1,\beta}Dc_{\alpha,\beta+1}-c_{\alpha,\beta+1}Dc_{\alpha+1,\beta} = (\alpha+\beta+1)c_{\alpha\beta}c_{\alpha+1,\beta+1}, \tag{22.}\]
\[c_{\alpha\beta}D\frac{c_{\alpha+1,\beta}}{\alpha+\beta+1}-c_{\alpha+1,\beta}D\frac{c_{\alpha\beta}}{\alpha+\beta} = c_{\alpha,\beta-1}c_{\alpha+1,\beta+1}, \tag{23.}\]
\[c_{\alpha\beta}D\frac{c_{\alpha,\beta+1}}{\alpha+\beta+1}-c_{\alpha,\beta+1}D\frac{c_{\alpha\beta}}{\alpha+\beta} = c_{\alpha-1,\beta}c_{\alpha+1,\beta+1}, \tag{24.}\]
\[c_{\alpha-1,\beta}Dc_{\alpha+1,\beta}-c_{\alpha,\beta-1}Dc_{\alpha,\beta+1} = \frac{\alpha+\beta+1}{\alpha+\beta}c_{\alpha\beta}Dc_{\alpha\beta}, \tag{25.}\]
\[\FA{q-F23-3-26}\mathopen{}c_{\alpha+1,\beta}Dc_{\alpha-1,\beta}-c_{\alpha,\beta+1}Dc_{\alpha,\beta-1} = \frac{\alpha+\beta-1}{\alpha+\beta}c_{\alpha\beta}Dc_{\alpha\beta}. \tag{26.}\]

Mit Hülfe der Formeln \Go{de-q-F23-3-16}{(16.)}, \Go{de-q-F23-3-17}{(17.)}, \Go{de-q-F23-3-18}{(18.)} lassen sich alle zwischen den Grössen \(c_{\alpha\beta}\) und ihren Ableitungen bestehenden Relationen auf die Functionen \(S_{\alpha\beta}\) übertragen. (Vgl. die Formeln \Go{de-q-F23-2-2}{(2.)} und \Go{de-q-F23-2-9}{(9.)}, \Go{de-F23-s2}{§. 2}). So ergiebt sich unter Anwendung des in der Formel \Go{de-q-F23-3-21}{(21.)} liegenden Satzes aus der Gleichung \Go{de-q-F23-3-16}{(16.)} durch Differentiation
\[\frac{DV_{\alpha\beta}}{(\alpha+\beta+1)x^{\alpha+\beta+1}}+\frac{V_{\alpha\beta}}{x^{\alpha+\beta+2}} = \begin{vmatrix} \frac{D^{\alpha-\beta}V}{\Pi(\alpha-\beta)} & \ldots & \frac{D^{\alpha-1}V}{\Pi(\alpha-1)} & \frac{D^{\alpha+1}V}{\Pi(\alpha+1)} \\ \dots & \dots & \dots & \dots \\ \frac{D^{\alpha}V}{\Pi(\alpha)} & \ldots & \frac{D^{\alpha+\beta-1}V}{\Pi(\alpha+\beta-1)} & \frac{D^{\alpha+\beta+1}V}{\Pi(\alpha+\beta+1)} \end{vmatrix}.\] \NFolio{F23}{10}Mit Hülfe der Formeln \Go{de-q-F23-3-8}{(8.)} und \Go{de-q-F23-3-11}{(11.)} folgt daraus nach leichten Reductionen
\[\frac{DV_{\alpha\beta}}{(\alpha+\beta+1)x^{\alpha+\beta+1}}+\frac{V_{\alpha\beta}}{x^{\alpha+\beta+2}} = \frac{V_{\alpha\beta}+xV'_{\alpha\beta}}{x^{\alpha+\beta+2}},\]
falls man
\[(-1)^{\beta}S'_{\alpha\beta} = \begin{vmatrix} x^{\beta}\quad S_{\alpha-\beta,0} & a_{\alpha-\beta+1} & \ldots & a_{\alpha-1} & a_{\alpha+1} \\ x^{\beta-1}S_{\alpha-\beta+1,0} & a_{\alpha-\beta+2} & \ldots & a_{\alpha} & a_{\alpha+2} \\ \dots & \dots & \dots & \dots & \dots \\ S_{\alpha0} & a_{\alpha+1} & \ldots & a_{\alpha+\beta-1} & a_{\alpha+\beta+1} \end{vmatrix} \tag{27.}\]
setzt. Daraus folgt zunächst für \(S=V\) die Relation\FA{q-F23-3-28}
\[DS_{\alpha\beta} = (\alpha+\beta+1)S'_{\alpha\beta}. \tag{28.}\]
Da dieselbe, falls man \(V_{\alpha\beta}=yU_{\alpha\beta}-T_{\alpha\beta}\) und \(V'_{\alpha\beta}=yU'_{\alpha\beta}-T'_{\alpha\beta}\) setzt, in Bezug auf \(y\) eine Identität sein muss, so ist sie auch für \(S=T\) oder \(U\) richtig.

Ebenso bleiben die Formeln \Go{de-q-F23-3-22}{(22.)} bis \Go{de-q-F23-3-26}{(26.)} gültig, falls man in denselben durchgehends \(c\) durch \(S\) und \(\alpha+\beta\) durch \(\alpha+\beta+1\) ersetzt.

Es ist leicht, die in den Formeln \Go{de-q-F23-3-21}{(21.)} und \Go{de-q-F23-3-28}{(28.)} enthaltenen Determinantensätze direct zu beweisen. Wir beschränken uns auf die letztere Gleichung für \(S=T\). Setzt man
\[a_{\varkappa0}=x^{\beta-\varkappa}T_{\alpha-\beta+\varkappa,0}, \quad a_{\varkappa\lambda}=a_{\alpha-\beta+\varkappa+\lambda}, \qquad (\varkappa=0, 1, \ldots \beta; \; \lambda=1, \ldots \beta),\]
so ist \((-1)^{\beta}T_{\alpha\beta}\) nach \Go{de-q-F23-3-10}{(10.)} gleich der aus diesen Elementen gebildeten Determinante \((\beta+1)\)\textsuperscript{ten} Grades. Bezeichnet man den Coefficienten von \(a_{\mu\nu}\) in dieser Determinante mit \(A_{\mu\nu}\), so ist
\[(-1)^{\beta}DT_{\alpha\beta} = \sum\limits_{\mu,\nu}A_{\mu\nu}da_{\mu\nu}.\text{\Sic{f214}}\]
Nun ist aber
\[\begin{aligned} Da_{\varkappa\lambda} &= (\alpha-\beta+\varkappa+\lambda+1)a_{\alpha-\beta+\varkappa+\lambda+1} = (\varkappa-\beta)a_{\varkappa+1,\lambda}+(\alpha+\lambda+1)a_{\varkappa,\lambda+1}, \\ Da_{\varkappa0} &= (\varkappa-\beta)a_{\varkappa+1,0}+(\alpha+1)x^{\alpha}a_{\varkappa1} \end{aligned}\]
und daher
\[\begin{aligned} (-1)^{\beta}DT_{\alpha\beta} = {} & \sum\limits_{\varkappa}{}_0^{\beta}(\varkappa-\beta)\sum\limits_{\lambda}{}_0^{\beta}A_{\varkappa\lambda}a_{\varkappa+1,\lambda}+(\alpha+1)x^{\alpha+1}\sum\limits_{\varkappa}{}_0^{\beta}A_{\varkappa0}a_{\varkappa1} \\ & +\sum\limits_{\lambda}{}_1^{\beta}(\alpha+\lambda+1)\sum\limits_{\varkappa}{}_0^{\beta}A_{\varkappa\lambda}a_{\varkappa,\lambda+1}. \end{aligned}\text{\Sic{f215}}\]
Die beiden ersten Theile dieses Ausdrucks sind Null, der dritte ist gleich
\[(\alpha+\beta+1)\sum\limits_{\varkappa}A_{\varkappa\beta}a_{\varkappa,\beta+1} = (-1)^{\beta}(\alpha+\beta+1)T'_{\alpha\beta}.\]

\NFolio{F23}{11}\Head{\SecMark{F23-s4}{§ 4. Integration der Differentialgleichung cαβ=0}§. 4. Integration der Differentialgleichung \(c_{\alpha\beta}=0\).}
Die Beweise der im vorigen Paragraphen entwickelten Identitäten beruhen auf der Voraussetzung, dass die Grössen \(c_{\alpha\beta}\) von Null verschieden sind. Ich will nun zeigen, dass die mit \(c_{\alpha\beta}\) bezeichnete Function der Variable \(t\) nicht identisch verschwinden kann, falls nicht \(y\) eine rationale Function von \(s\) ist, mit anderen Worten dass die allgemeine Lösung \(f(t)\) der Differentialgleichung \((\alpha+\beta-1)\)\textsuperscript{ter} Ordnung \(c_{\alpha\beta}=0\) eine rationale Function ist, deren Zähler vom \((\alpha-1)\)\textsuperscript{ten} und deren Nenner vom \((\beta-1)\)\textsuperscript{ten} Grade ist. Aus ihr erhält man jede Lösung, indem man den \(\alpha+\beta-1\) willkürlichen Coefficienten dieser Function bestimmte Werthe beilegt, so dass jene Differentialgleichung keine eigentlichen singulären Lösungen besitzt. Sei
\[y_n=\frac{1}{\Pi(n)}\,\frac{d^n y}{ds^n}\quad\text{oder}\quad y_n=0,\]
je nachdem \(n\) positiv oder negativ ist, sei
\[y_{\alpha\beta}=\begin{vmatrix} y_{\alpha-\beta+1} & \ldots & y_{\alpha} \\ \dots & \dots & \dots \\ y_{\alpha} & \ldots & y_{\alpha+\beta-1} \end{vmatrix},\]
und sei \(y=f(s)\) irgend eine der Differentialgleichung \(y_{\alpha\beta}=0\) genügende Function. Ich mache zunächst die Annahme, dass \(y\) nicht die Differentialgleichung \(y_{\alpha,\beta-1}=0\) befriedigt. Dies ist statthaft, weil letztere Differentialgleichung nur von der \((\alpha+\beta-2)\)\textsuperscript{ten} Ordnung ist, also nicht eine Folge der Differentialgleichung \((\alpha+\beta-1)\)\textsuperscript{ter} Ordnung \(y_{\alpha\beta}=0\) sein kann.

Nach dem Fundamentalsatze der Theorie der Differentialgleichungen giebt es bestimmte Werthe \(c\) von \(s\), in deren Umgebung \(y\) nach ganzen positiven Potenzen von \(s-c\) in eine convergente Reihe entwickelt werden kann. Ist \(t\) irgend ein Werth im Innern (nicht an der Grenze) des Convergenzbereiches dieser Reihe, so kann \(y\) auch nach ganzen positiven Potenzen von \(x=s-t\) entwickelt werden. Da nun \(y_{\alpha,\beta-1}\) nicht identisch Null ist, so kann man \(t\) so wählen, dass dieser Ausdruck für \(s=t\) nicht verschwindet, dass also \(c_{\alpha,\beta-1}\) von Null verschieden ist. Unter dieser Voraussetzung besteht nach Formel \Go{de-q-F23-3-3}{(3.)}, \Go{de-F23-s3}{§. 3} die Relation
\[c_{\alpha,\beta-1}^2\,D\,\frac{V_{\alpha-1,\beta-1}}{c_{\alpha,\beta-1}}=-(\alpha+\beta-1)c_{\alpha\beta}V_{\alpha-1,\beta-2},\] \NFolio{F23}{12}also weil \(c_{\alpha\beta}=0\) ist, \(D\,\frac{V_{\alpha-1,\beta-1}}{c_{\alpha,\beta-1}}=0\). Mithin ist \(\frac{V_{\alpha-1,\beta-1}}{c_{\alpha,\beta-1}}\) eine von \(t\) unabhängige Function von \(s\). Da ihre Entwickelung nach Potenzen von \(s-t\) erst mit der \((\alpha+\beta-1)\)\textsuperscript{ten} Potenz anfängt, so verschwindet sie für \(s=t\), und folglich, da sie von \(t\) unabhängig ist, identisch. Nach Gleichung \Go{de-q-F23-1-2}{(2.)}, \Go{de-F23-s1}{§. 1} ist also\Fn{\(U_{\alpha-1,\beta-1}\) ist nicht identisch Null, weil der Coefficient von \(x^{\beta-1}\) gleich \((-1)^{\beta-1}c_{\alpha,\beta-1}\) ist. Der Nenner ist also genau vom \((\beta-1)\)\textsuperscript{ten} Grade, während der Zähler von niedrigerem als dem \((\alpha-1)\)\textsuperscript{ten} Grade sein kann.}
\[y=\frac{T_{\alpha-1,\beta-1}}{U_{\alpha-1,\beta-1}}.\]
Wenn aber \(y_{\alpha,\beta-1}\) ebenfalls für \(y=f(s)\) verschwindet, dagegen \(y_{\alpha,\beta-2}\) von Null verschieden ist, so ergiebt sich in derselben Weise, dass
\[y=\frac{T_{\alpha-1,\beta-2}}{U_{\alpha-1,\beta-2}}\]
ist, u. s. w. Ist schliesslich
\[y_{\alpha 1}=\frac{1}{\Pi(\alpha)}\,\frac{d^{\alpha}y}{ds^{\alpha}}=0,\]
so ist \(y\) eine ganze Function höchstens \((\alpha-1)\)\textsuperscript{ten} Grades. In jedem Falle ist daher \(y\) eine rationale Function, deren Zähler von niedrigerem als dem \(\alpha\)\textsuperscript{ten} und deren Nenner von niedrigerem als dem \(\beta\)\textsuperscript{ten} Grade ist.

Umgekehrt genügt jede solche Function \(y=\frac{T}{U}\) der Differentialgleichung \(y_{\alpha\beta}=0\) (\emph{Jacobi}, l. c. S. 153). Denn ist \(t\) ein unbestimmter Werth von \(s\), für den \(U\) nicht verschwindet, und ist nach Potenzen von \(x=s-t\) entwickelt
\[U=u_0+u_1x+\cdots+u_{\beta-1}x^{\beta-1},\quad y=a_0+a_1x+a_2x^2+\cdots,\]
so folgen aus der Beziehung \(yU-T=0\) die \(\beta\) Gleichungen
\[u_{\beta-1}a_{\nu+\alpha-\beta}+u_{\beta-2}a_{\nu+\alpha-\beta+1}+\cdots+u_0a_{\nu+\alpha-1}\qquad(\nu=1,\,2,\,\ldots\,\beta).\text{\Sic{f216}}\]
Mithin ist die Determinante dieser Gleichungen \(c_{\alpha\beta}=0\), oder wenn man \(t\) durch \(s\) ersetzt, \(y_{\alpha\beta}=0\). Allgemeiner gilt der folgende Satz:

\emph{Ist \(a_n=\frac{f^n(t)}{\Pi(n)}\) oder Null, je nachdem \(n\) positiv oder negativ ist, ist in dem Elementensysteme}\FA{q-F23-4-1}
\[\left\{\begin{array}{llll} a_{\varkappa} & a_{\varkappa+1} & a_{\varkappa+2} & \ldots \\ a_{\varkappa+1} & a_{\varkappa+2} & a_{\varkappa+3} & \ldots \\ a_{\varkappa+2} & a_{\varkappa+3} & a_{\varkappa+4} & \ldots \\ \dots & \dots & \dots & \dots \end{array}\right.\tag{1.}\] \NFolio{F23}{13}\emph{die aus den ersten \(\lambda\,(>0)\) Zeilen und Colonnen gebildete Determinante identisch Null, und ist, falls \(\varkappa\) negativ ist, \(\lambda>-\varkappa\), so verschwinden in diesem Systeme alle Determinanten \(\lambda\)\textsuperscript{ten} und höheren Grades.}

Ist \(\lambda=-\varkappa+1\), so ist jene Determinante \(D=(-1)^{\frac{\lambda(\lambda-1)}{2}}a_0^{\lambda}\). Ist also \(D=0\), so ist \(a_0=0\) und folglich auch \(a_n=0\). Wir setzen daher voraus, dass \(\lambda>-\varkappa+1\) ist. Aus der Annahme \(D=0\) folgt, dass \(y=f(s)\) eine rationale Function ist, deren Zähler \(T\) vom \((\varkappa+\lambda-2)\)\textsuperscript{ten} und deren Nenner \(U\) vom \((\lambda-1)\)\textsuperscript{ten} Grade ist. Sei \(\beta\) eine hinlänglich grosse Zahl und \(\alpha=\beta+\varkappa-1\) \((\geq 0)\). Sucht man nun zwei ganze Functionen \(T'\) und \(U'\) vom \(\alpha\)\textsuperscript{ten} und \(\beta\)\textsuperscript{ten} Grade so zu bestimmen, dass die Entwickelung von \(yU'-T'\) nach Potenzen von \(x=s-t\) mit der \((\alpha+\beta+1)\)\textsuperscript{ten} Potenz anfängt, so erhält man zur Bestimmung der Coefficienten von \(U'\) die Gleichungen \Go{de-q-F23-1-3}{(3.)}, \Go{de-F23-s1}{§. 1}. Nun wird aber die gestellte Bedingung durch die Functionen \(T'=TH\), \(U'=UH\) befriedigt, wo \(H=h_0+h_1x+\cdots+h_{\beta-\lambda+1}x^{\beta-\lambda+1}\) \((\beta-\lambda+1\geq 0)\) eine willkürliche ganze Function \((\beta-\lambda+1)\)\textsuperscript{ten} Grades ist. Daher enthalten die Lösungen jener linearen Gleichungen zwischen \(\beta+1\) Unbekannten \(\beta-\lambda+2\) willkürliche Constanten, die, wie leicht zu sehen, unabhängig sind, und mithin müssen in dem Coefficientensysteme der Gleichungen alle Determinanten verschwinden, deren Grad höher als \((\beta+1)-(\beta-\lambda+2)=\lambda-1\) ist. In diesem Systeme ist der erste Coefficient \(a_{\alpha-\beta+1}=a_{\varkappa}\), der letzte \(a_{\alpha+\beta}=a_{2\beta+\varkappa-1}\). Indem man daher \(\beta\) genügend gross wählt, kann man bewirken, dass jede beliebig gegebene Determinante \(\lambda\)\textsuperscript{ten} Grades des Systems \Go{de-q-F23-4-1}{(1.)} dem betrachteten Gleichungssystem angehört.

\Head{\SecMark{F23-s5}{§ 5. Entwickelung von Potenzreihen in Kettenbrüche}§. 5. Entwickelung von Potenzreihen in Kettenbrüche.}
Wir setzen jetzt
\[c_{2n}=c_{n,n},\quad c_{2n+1}=c_{n+1,n},\quad b_{2n}=c_{n+1,n-1},\quad b_{2n+1}=c_{n,n+1},\]
also
\[\begin{aligned} c_{2n}&=\begin{vmatrix} a_1 & \ldots & a_n \\ \dots & \dots & \dots \\ a_n & \ldots & a_{2n-1} \end{vmatrix}, & c_{2n+1}&=\begin{vmatrix} a_2 & \ldots & a_{n+1} \\ \dots & \dots & \dots \\ a_{n+1} & \ldots & a_{2n} \end{vmatrix}, \\ b_{2n}&=\begin{vmatrix} a_3 & \ldots & a_{n+1} \\ \dots & \dots & \dots \\ a_{n+1} & \ldots & a_{2n-1} \end{vmatrix}, & b_{2n+1}&=\begin{vmatrix} a_0 & \ldots & a_n \\ \dots & \dots & \dots \\ a_n & \ldots & a_{2n} \end{vmatrix}. \end{aligned}\] \NFolio{F23}{14}Zwischen diesen Determinanten besteht nach Formel \Go{de-q-F23-2-2}{(2.)}, \Go{de-F23-s2}{§. 2} die Relation
\[b_{n+1}c_{n-1}-b_{n-1}c_{n+1} = (-1)^{n+1}c_n^2. \tag{1.}\]
Wir setzen ferner
\[\begin{aligned} T_{2n} &= (-1)^{n+1}\frac{T_{n,n-1}}{c_{2n}} = x^n+\cdots, \\ U_{2n} &= (-1)^{n+1}\frac{U_{n,n-1}}{c_{2n}} = \frac{b_{2n}}{c_{2n}}x^{n-1}+\cdots+(-1)^n\frac{c'_{2n-1}}{c_{2n}}x+(-1)^{n+1}\frac{c_{2n-1}}{c_{2n}}, \\ V_{2n} &= (-1)^{n+1}\frac{V_{n,n-1}}{c_{2n}} = (-1)^{n+1}\frac{c_{2n+1}}{c_{2n}}x^{2n}+(-1)^{n+1}\frac{c'_{2n+1}}{c_{2n}}x^{2n+1}+\cdots, \\ T_{2n+1} &= (-1)^n\frac{T_{nn}}{c_{2n+1}} = \frac{b_{2n+1}}{c_{2n+1}}x^n+\cdots, \\ U_{2n+1} &= (-1)^n\frac{U_{nn}}{c_{2n+1}} = x^n+\cdots+(-1)^{n-1}\frac{c'_{2n}}{c_{2n+1}}x+(-1)^n\frac{c_{2n}}{c_{2n+1}}, \\ V_{2n+1} &= (-1)^n\frac{V_{nn}}{c_{2n+1}} = (-1)^n\frac{c_{2n+2}}{c_{2n+1}}x^{2n+1}+(-1)^n\frac{c'_{2n+2}}{c_{2n+1}}x^{2n+2}+\cdots. \end{aligned}\]

Die Functionen \(T_n\), \(U_n\), \(V_n\) sind, falls \(c_n\) von Null verschieden ist, durch folgende Eigenschaften vollständig definirt: 1) Sie genügen der Gleichung
\[yU_n-T_n = V_n. \tag{2.}\]
2) Die Entwickelung von \(V_n\) nach steigenden Potenzen von \(x\) beginnt mit der \(n\)\textsuperscript{ten} Potenz. 3) \(T_n\) ist eine ganze Function vom Grade \(\frac{n}{2}\) oder \(\frac{n-1}{2}\), \(U_n\) eine solche vom Grade \(\frac{n-2}{2}\) oder \(\frac{n-1}{2}\), je nachdem \(n\) gerade oder ungerade ist. 4) Der Coefficient der höchsten Potenz von \(x\) ist, wenn \(n\) gerade ist, in \(T_n\), und wenn \(n\) ungerade ist, in \(U_n\) gleich 1.

Der Bruch \(\frac{T_n}{U_n}\) kann sich, falls \(c_n\) nicht verschwindet, nur durch eine Potenz von \(x\) heben lassen, und ist, falls \(c_n\) und \(c_{n-1}\) von Null verschieden sind, irreductibel. Ferner ist
\[T_nU_{n+1}-T_{n+1}U_n = (-x)^n, \tag{3.}\]
und wenn man\FA{q-F23-5-4}
\[k_n = \frac{b_{n+1}}{c_{n+1}}-\frac{b_{n-1}}{c_{n-1}} = (-1)^{n+1}\frac{c_n^2}{c_{n-1}c_{n+1}} \tag{4.}\]
setzt,
\[S_{n+1} = k_nS_n+xS_{n-1}. \tag{5.}\]

\NFolio{F23}{15}Speciell ist
\[\begin{array}{lll} c_0 = 1, & c_1 = 1, & c_2 = a_1, \quad \ldots \\ b_0 = 0, & b_1 = a_0, & b_2 = a_3, \quad \ldots \\ k_0 = a_0, & k_1 = \frac{1}{a_1}, & k_2 = -\frac{a_1^2}{a_2}, \quad \ldots \\ T_0 = 1, & T_1 = a_0, & T_2 = \frac{a_0+a_1x}{a_1}, \quad \ldots \\ U_0 = 0, & U_1 = 1, & U_2 = \frac{1}{a_1}, \quad \ldots \\ V_0 = -1, & V_1 = a_1x+a_2x^2+\cdots, & V_2 = \frac{a_2x^2+a_3x^3+\cdots}{a_2}, \quad \ldots \end{array}\text{\Sic{f217}\Sic{f218}}\]

Setzt man
\[W_n = -\frac{V_{n+1}}{V_n}, \tag{6.}\]
so ist
\[W_{n-1} = \frac{x}{k_n+W_n}, \tag{7.}\]
und folglich, weil \(W_0 = y-a_0 = y-k_0\) ist,
\[\begin{aligned} y &= k_0+\frac{x}{k_1+\frac{x}{k_2+\ddots+\frac{x}{k_n+W_n}}}, \\ \frac{T_n}{U_n} &= k_0+\frac{x}{k_1+\frac{x}{k_2+\ddots+\frac{x}{k_{n-1}}}}. \end{aligned} \tag{8.}\]

Wir kehren jetzt zu den in \Go{de-F23-s3}{§. 3} gemachten Annahmen zurück. Dann ergiebt sich aus den Formeln \Go{de-q-F23-3-3}{(3.)} bis \Go{de-q-F23-3-6}{(6.)}, \Go{de-F23-s3}{§. 3}\FA{q-F23-5-9}
\[DS_n = \frac{n}{k_n}S_{n-1}, \quad D\frac{S_n}{x^n} = \frac{n}{k_n}\frac{S_{n+1}}{x^{n+1}}. \tag{9.}\]
Durch wiederholte Anwendung der letzten Formel erhält man die Relationen\FA{q-F23-5-10}
\[\Pi(n-1)\frac{T_n}{x^n} = k_{n-1}Dk_{n-2}D\ldots Dk_1D\frac{k_0}{x}, \tag{10.}\]
\[\FA{q-F23-5-11}\mathopen{}\Pi(n-1)\frac{U_n}{x^n} = k_{n-1}Dk_{n-2}D\ldots Dk_1D\frac{1}{x}, \tag{11.}\]
\[\Pi(n-1)\frac{V_n}{x^n} = k_{n-1}Dk_{n-2}D\ldots Dk_1D\frac{f(s)-f(t)}{s-t}, \tag{12.}\] \NFolio{F23}{16}durch wiederholte Anwendung der ersten
\[V_n = -\Pi(n)\int_s^t\frac{dt}{k_n}\int_s^t\frac{dt}{k_{n-1}}\cdots\int_s^t\frac{dt}{k_1}.\]

Aus den Formeln
\[DU_{2n} = \frac{2n}{k_{2n}}U_{2n-1}, \quad DT_{2n+1} = \frac{2n+1}{k_{2n+1}}T_{2n}\]
ergiebt sich durch Vergleichung der Coefficienten der höchsten Potenzen von \(x\)
\[D\frac{b_n}{c_n} = \frac{n}{k_n}, \quad b_nDc_n-c_nDb_n = (-1)^nnc_{n-1}c_{n+1}. \tag{13.}\]
Aus dieser Gleichung und der Relation \Go{de-q-F23-5-4}{(4.)} folgt ferner die Formel
\[Dk_n = \frac{n+1}{k_{n+1}}-\frac{n-1}{k_{n-1}}, \quad Dk_0 = \frac{1}{k_1}, \quad Dk_1 = \frac{2}{k_2}, \quad \ldots \tag{14.}\]
mittelst deren die Grössen \(k_n\) successive berechnet werden können. In ähnlicher Weise findet man die Gleichungen
\[c_nD\frac{c_{n+1}}{n+1}-c_{n+1}D\frac{c_n}{n} = c_{n-1}c_{n+2}, \tag{15.}\]
\[c_{n-1}Db_{n+1}-b_{n-1}Dc_{n+1} = (-1)^{n+1}\frac{n+1}{n}c_nDc_n, \tag{16.}\]
\[b_{n+1}Dc_{n-1}-c_{n+1}Db_{n-1} = (-1)^{n+1}\frac{n-1}{n}c_nDc_n. \tag{17.}\]

Zum Schluss erwähne ich noch eine andere Darstellung der Functionen \(T_n\), \(U_n\), welche der Darstellung \Go{de-q-F23-5-10}{(10.)}, \Go{de-q-F23-5-11}{(11.)} gewissermassen reciprok ist. Die Function \(k_n\) der Variable \(t\) möge in \(h_n\) übergehen, wenn man \(t\) durch \(s\) ersetzt. Entwickelt man eine Function \(g\) der Variabeln \(s\) und \(t\) nach steigenden Potenzen von \(s-t\) in eine Reihe, deren Coefficienten Functionen von \(t\) sind, so soll das Aggregat der negativen Potenzen von \(s-t\) in dieser Reihe mit \([g]\) bezeichnet werden. Bedeutet endlich \(D\) eine Differentiation nach \(s\), so ist
\[\Pi(n-1)\frac{T_n}{(t-s)^n} = \left[hDh_1Dh_2\ldots Dh_{n-2}D\frac{h_{n-1}}{t-s}\right], \tag{18.}\]
\[\FA{q-F23-5-19}\mathopen{}\Pi(n-1)\frac{U_n}{(t-s)^n} = \left[\quad Dh_1Dh_2\ldots Dh_{n-2}D\frac{h_{n-1}}{t-s}\right]. \tag{19.}\]

Da das constante Glied in der Entwickelung von \(h_n\) gleich \(k_n\) ist, so ist
\[\left[\frac{k_n}{(t-s)^2}-D\frac{h_n}{t-s}\right] = 0,\] \NFolio{F23}{17}und weil in den Entwickelungen von \(h_1\), \(h_2\), \(\ldots\) nur positive Potenzen von \(s-t\) vorkommen, falls \(c_1\), \(c_2\), \(c_3\), \(\ldots\) von Null verschieden sind, und weil durch Differentiation von Reihen, die nur positive Potenzen von \(s-t\) enthalten, wieder solche Reihen entstehen, so ist
\[\left[Dh_1Dh_2\ldots Dh_{n-1}\left(\frac{k_n}{(t-s)^2}-D\frac{h_n}{t-s}\right)\right] = 0\]
oder
\[k_n\left[Dh_1Dh_2\ldots D\frac{h_{n-1}}{(t-s)^2}\right] = \left[Dh_1Dh_2\ldots Dh_{n-1}D\frac{h_n}{t-s}\right].\]
Angenommen nun, die Formel \Go{de-q-F23-5-19}{(19.)} sei gültig, wenn der Index von \(U\) gleich \(n\) ist. Dann ist die linke Seite der letzten Gleichung nach \Go{de-q-F23-5-9}{(9.)} gleich
\[-\Pi(n-1)k_n\frac{d}{dt}\frac{U_n}{(t-s)^n} = \Pi(n)\frac{U_{n+1}}{(t-s)^{n+1}}.\]
Mithin ist die Formel \Go{de-q-F23-5-19}{(19.)} auch gültig, wenn der Index von \(U\) gleich \(n+1\) ist. Da sie, wie leicht zu sehen, für \(n = 2\) richtig ist, so ist sie damit allgemein bewiesen. In den Entwickelungen der Ausdrücke
\[\begin{array}{ll} hDh_1\ldots Dh_{2n}\quad D\frac{h_{2n+1}}{t-s}, & hDh_1\ldots Dh_{2n-1}D\frac{h_{2n}}{t-s}, \\ \quad Dh_1\ldots Dh_{2n-2}D\frac{h_{2n-1}}{t-s}, & \quad Dh_1\ldots Dh_{2n-1}D\frac{h_{2n}}{t-s} \end{array}\]
sind demnach die Coefficienten von \(\frac{1}{x}\), \(\frac{1}{x^2}\), \(\cdots\) \(\frac{1}{x^n}\) gleich Null.

Zürich, October 1879.

\selectlanguage{german}\frenchspacing
\UnitStart{F24}{1}{1882a. Differentiation der elliptischen Functionen}{1}
\Source{With Ludwig Stickelberger. \emph{Journal für die reine und angewandte Mathematik} 92 (1882), pp.~311–327}
\NFolio{F24}{311}\ChapTitle{Ueber die Differentiation der elliptischen Functionen nach den Perioden und Invarianten.}
\Center{(Von den Herren \emph{Frobenius} in Zürich und \emph{Stickelberger} in Freiburg i. Br.)}
\ShortRule
Wir betrachten im Folgenden elliptische Functionen, in welchen nebst dem Argumente \(u\) auch die Perioden \(2\omega\) und \(2\omega'\) unabhängig veränderlich sind und nur der Beschränkung unterliegen, dass sie weder unendlich gross noch unendlich klein werden dürfen, und ihr Verhältniss nicht durch reelle Werthe hindurchgehen darf. Dann sind auch die zugehörigen Invarianten \(g_2\) und \(g_3\) unabhängige Variabeln, die alle endlichen Werthe annehmen dürfen, für welche die Discriminante \(g_2^3-27g_3^2\) von Null verschieden ist. Aus den Perioden findet man die Invarianten durch die Gleichungen
\[g_2 = 60\sideset{}{'}\sum\frac{1}{(2\nu\omega+2\nu'\omega')^4},\quad g_3 = 140\sideset{}{'}\sum\frac{1}{(2\nu\omega+2\nu'\omega')^6},\tag{1.}\]
wo die Summationsbuchstaben \(\nu\), \(\nu'\) alle Paare ganzer Zahlen von \(-\infty\) bis \(+\infty\) durchlaufen, mit Ausschluss des Paares 0, 0, oder wenn man
\[\tau = \frac{\omega'}{\omega},\quad h = e^{i\pi\tau}\tag{2.}\]
setzt, und annimmt, dass die Ordinate der complexen Grösse \(\tau\) positiv ist, durch die Gleichungen
\[\left(\frac{\omega}{\pi}\right)^4 12g_2 = 1+240\sum\nolimits_1^\infty\frac{\lambda^3h^{2\lambda}}{1-h^{2\lambda}},\quad\left(\frac{\omega}{\pi}\right)^6 216g_3 = 1-504\sum\nolimits_1^\infty\frac{\lambda^5h^{2\lambda}}{1-h^{2\lambda}}.\tag{3.}\]

Um die partiellen Differentialgleichungen zu finden, denen eine elliptische Function, als Function dreier Variabeln betrachtet, genügt, fassen wir sie zunächst als Function von \(u\), \(\omega\), \(\omega'\) auf, und transformiren dann die erhaltenen Differentialgleichungen durch Einführung der Variabeln \(g_2\), \(g_3\) für \(\omega\), \(\omega'\). Wir knüpfen daran eine Zusammenstellung der Differentialgleichungen, \NFolio{F24}{312}die zwischen den Perioden, den Invarianten, den Perioden der Integrale zweiter Gattung und den durch lineare Transformation der Perioden umgeformten Invarianten bestehen.

\Head{\SecMark{F24-s1}{§ 1. Die Perioden 2ω, 2ω' als unabhängige Variabeln}§ 1. Die Perioden \(2\omega\), \(2\omega'\) als unabhängige Variabeln.}
Ist \(\varphi(u)\) eine elliptische Function mit den Perioden \(2\omega\) und \(2\omega'\), und sind \(\alpha\) und \(\beta\) zwei ganze Zahlen, so ist
\[\varphi(u+2\alpha\omega+2\beta\omega') = \varphi(u).\]
Setzt man
\[\frac{\partial\varphi}{\partial\omega} = \varphi_1(u, \omega, \omega'),\quad\frac{\partial\varphi}{\partial\omega'} = \varphi_2(u, \omega, \omega'),\quad\frac{\partial\varphi}{\partial u} = \varphi'(u, \omega, \omega'),\]
so ergeben sich durch Differentiation jener Gleichung nach \(\omega\), \(\omega'\) und \(u\) die Relationen
\[\begin{aligned}\varphi_1(u+2\alpha\omega+2\beta\omega')+2\alpha\varphi'(u+2\alpha\omega+2\beta\omega') &= \varphi_1(u),\\ \varphi_2(u+2\alpha\omega+2\beta\omega')+2\beta\varphi'(u+2\alpha\omega+2\beta\omega') &= \varphi_2(u),\\ \varphi'(u+2\alpha\omega+2\beta\omega') &= \varphi'(u).\end{aligned}\]
Multiplicirt man diese Gleichungen der Reihe nach mit \(\omega\), \(\omega'\) und \(u\), und addirt sie, so erhält man
\[\begin{aligned}&\omega\varphi_1(u+2\alpha\omega+2\beta\omega')+\omega'\varphi_2(u+2\alpha\omega+2\beta\omega')+(u+2\alpha\omega+2\beta\omega')\varphi'(u+2\alpha\omega+2\beta\omega')\\ &= \omega\varphi_1(u)+\omega'\varphi_2(u)+u\varphi'(u).\end{aligned}\]
Setzt man
\[\mathrm{r}(u) = \frac{\sigma'(u)}{\sigma(u)},\tag{4.}\]
und multiplicirt man jene Gleichungen mit
\[\eta = \mathrm{r}(\omega),\quad\eta' = \mathrm{r}(\omega')\quad\text{und}\quad\mathrm{r}(u),\]
und addirt sie, so erhält man mit Berücksichtigung der Formel
\[\mathrm{r}(u+2\alpha\omega+2\beta\omega') = \mathrm{r}(u)+2\alpha\eta+2\beta\eta'\]
die Gleichung
\[\begin{aligned}&\eta\varphi_1(u+2\alpha\omega+2\beta\omega')+\eta'\varphi_2(u+2\alpha\omega+2\beta\omega')+\mathrm{r}(u+2\alpha\omega+2\beta\omega')\varphi'(u+2\alpha\omega+2\beta\omega')\\ &= \eta\varphi_1(u)+\eta'\varphi_2(u)+\mathrm{r}(u)\varphi'(u).\end{aligned}\]
Es ergiebt sich also der Satz:

I. \emph{Ist \(\varphi(u,\penalty300  \omega,\penalty300  \omega')\) eine elliptische Function mit den Perioden \(2\omega\) und \(2\omega'\), so sind}\NFolio{F24}{313}\FA{q-F24-1-5}
\[\omega\frac{\partial\varphi}{\partial\omega}+\omega'\frac{\partial\varphi}{\partial\omega'}+u\frac{\partial\varphi}{\partial u} = f(u),\tag{5.}\]
\[\FA{q-F24-1-6}\mathopen{}\eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'}+\mathrm{r}(u)\frac{\partial\varphi}{\partial u} = g(u)\tag{6.}\]
\emph{elliptische Functionen mit denselben Perioden.}

Betrachtet man in den Gleichungen \Go{de-q-F24-1-5}{(5.)} und \Go{de-q-F24-1-6}{(6.)} die Ableitungen \(\frac{\partial\varphi}{\partial\omega}\) und \(\frac{\partial\varphi}{\partial\omega'}\) als Unbekannte, so ist ihre Determinante\FA{q-F24-1-7}
\[\eta\omega'-\eta'\omega = +\frac{i\pi}{2},\tag{7.}\]
falls man, wie im Folgenden stets geschieht, voraussetzt, dass die Ordinate von \(\tau = \frac{\omega'}{\omega}\) positiv ist. Durch Auflösung jener Gleichungen ergiebt sich also
\[\begin{aligned}\frac{i\pi}{2}\frac{\partial\varphi}{\partial\omega} &= \omega'g(u)-\eta'f(u)+(\eta'u-\omega'\mathrm{r}(u))\varphi'(u),\\ -\frac{i\pi}{2}\frac{\partial\varphi}{\partial\omega'} &= \omega g(u)-\eta f(u)+(\eta u-\omega\mathrm{r}(u))\varphi'(u).\end{aligned}\]

Was die Ermittlung der Functionen \(f(u)\) und \(g(u)\) anbelangt, so können sie ausser etwa für \(u = 0\) nur für die nämlichen Werthe unendlich werden wie \(\varphi(u)\) selbst, und es ist leicht, wenn \(u_0\) einer dieser Werthe ist, in den Entwicklungen von \(f(u)\) und \(g(u)\) nach Potenzen von \(u-u_0\) die Coefficienten der negativen Potenzen aus der analogen Entwicklung von \(\varphi(u)\) zu berechnen. Durch diese Coefficienten ist aber eine elliptische Function nach einem bekannten Satze (d. J. Bd. 88, S. 154) bis auf eine additive Constante genau bestimmt.

Auf demselben Wege, auf dem oben der Satz I. bewiesen worden ist, gelangt man auch zu dem folgenden allgemeineren Satze:

II. \emph{Genügt die Function \(\varphi(u,\penalty300  \omega,\penalty300  \omega')\) den Gleichungen}
\[\varphi(u+2\omega) = m\varphi(u),\quad\varphi(u+2\omega') = m'\varphi(u),\tag{8.}\]
\emph{wo \(m\) und \(m'\) zwei von \(u\), \(\omega\), \(\omega'\) unabhängige Grössen sind, so befriedigen die Functionen}
\[\omega\frac{\partial\varphi}{\partial\omega}+\omega'\frac{\partial\varphi}{\partial\omega'}+u\frac{\partial\varphi}{\partial u},\quad\eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'}+\mathrm{r}(u)\frac{\partial\varphi}{\partial u}\]
\emph{dieselben Gleichungen.}

\Head{\SecMark{F24-s2}{§ 2. Die Invarianten g2, g3}§ 2. Die Invarianten \(g_2\), \(g_3\).}
Den eben entwickelten Satz wollen wir nunmehr auf den Fall anwenden, wo die mit \(\varphi(u)\) bezeichnete Function gleich \(\wp(u)\) ist. Diese \NFolio{F24}{314}Function wird nur für \(u = 0\) (und die congruenten Werthe) unendlich von der zweiten Ordnung, und ihre Entwicklung nach Potenzen von \(u\) beginnt mit
\[\wp(u) = \frac{1}{u^2}+\frac{g_2}{20}u^2+\frac{g_3}{28}u^4+\frac{g_2^2}{1200}u^6+\cdots.\tag{9.}\]
Die Function \(f(u)\) wird daher in diesem Falle nur für \(u = 0\) unendlich von der zweiten Ordnung, und die Anfangsglieder ihrer Entwicklung sind \(-\frac{2}{u^2}+au^2+\cdots\). Sie ist also gleich \(-2\wp(u)\). Da \(\mathrm{r}(u)\) ebenfalls nur für \(u = 0\) unendlich wird, und seine Entwicklung nach Potenzen von \(u\) mit
\[\mathrm{r}(u) = \frac{1}{u}-\frac{g_2}{60}u^3-\frac{g_3}{140}u^5-\frac{g_2^2}{8400}u^7-\cdots\tag{10.}\]
beginnt, so wird die Function \(g(u)\) nur für \(u = 0\) unendlich von der vierten Ordnung, und die Anfangsglieder ihrer Entwicklung sind
\[-\frac{2}{u^4}+\frac{2}{15}g_2+bu^2+\cdots.\]
Sie ist daher gleich
\[-\frac{1}{3}\wp''(u)+\frac{1}{6}g_2 = -2\wp(u)^2+\frac{1}{3}g_2.\]
Demnach ist\FA{q-F24-2-11}
\[\left\{\begin{aligned}\omega\frac{\partial\wp}{\partial\omega}+\omega'\frac{\partial\wp}{\partial\omega'}+u\frac{\partial\wp}{\partial u} &= -2\wp,\\ \eta\frac{\partial\wp}{\partial\omega}+\eta'\frac{\partial\wp}{\partial\omega'}+\mathrm{r}(u)\frac{\partial\wp}{\partial u} &= -2\wp^2+\frac{1}{3}g_2.\end{aligned}\right.\tag{11.}\]
Die erste dieser beiden Formeln ist auch leicht daraus zu erhalten, dass
\[\wp(u) = \frac{1}{u^2}+\sideset{}{'}\sum\left(\frac{1}{(u+2\nu\omega+2\nu'\omega')^2}-\frac{1}{(2\nu\omega+2\nu'\omega')^2}\right)\]
eine homogene Function \((-2)\)\textsuperscript{ten} Grades von \(u\), \(\omega\), \(\omega'\) ist.

Entwickelt man beide Seiten der Gleichungen \Go{de-q-F24-2-11}{(11.)} nach Potenzen von \(u\), so ergeben sich durch Vergleichung der Coefficienten der Anfangsglieder die Relationen\FA{q-F24-2-12}
\[\left\{\begin{aligned}&\omega\frac{\partial g_2}{\partial\omega}+\omega'\frac{\partial g_2}{\partial\omega'} = -4g_2,\quad\omega\frac{\partial g_3}{\partial\omega}+\omega'\frac{\partial g_3}{\partial\omega'} = -6g_3,\\ &\eta\frac{\partial g_2}{\partial\omega}+\eta'\frac{\partial g_2}{\partial\omega'} = -6g_3,\quad\eta\frac{\partial g_3}{\partial\omega}+\eta'\frac{\partial g_3}{\partial\omega'} = -\frac{g_2^2}{3}.\end{aligned}\right.\tag{12.}\]
Ist also \(\varphi(\omega, \omega')\) eine beliebige Function von \(\omega\) und \(\omega'\), so ist\FA{q-F24-2-13}
\[\left\{\begin{aligned}\omega\frac{\partial\varphi}{\partial\omega}+\omega'\frac{\partial\varphi}{\partial\omega'} &= -\left(4g_2\frac{\partial\varphi}{\partial g_2}+6g_3\frac{\partial\varphi}{\partial g_3}\right),\\ \eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'} &= -\frac{1}{3}\left(18g_3\frac{\partial\varphi}{\partial g_2}+g_2^2\frac{\partial\varphi}{\partial g_3}\right).\end{aligned}\right.\tag{13.}\]

\NFolio{F24}{315}Demnach folgt aus Satz I:

III. \emph{Ist \(\varphi(u,\penalty300  g_2,\penalty300  g_3)\) eine elliptische Function mit den Invarianten \(g_2\), \(g_3\), so sind}
\[\left\{\begin{aligned}&4g_2\frac{\partial\varphi}{\partial g_2}+6g_3\frac{\partial\varphi}{\partial g_3}-u\frac{\partial\varphi}{\partial u},\\ &18g_3\frac{\partial\varphi}{\partial g_2}+g_2^2\frac{\partial\varphi}{\partial g_3}-3\mathrm{r}(u)\frac{\partial\varphi}{\partial u}\end{aligned}\right.\tag{14.}\]
\emph{elliptische Functionen mit denselben Invarianten.}

Nimmt man in den Formeln \Go{de-q-F24-2-13}{(13.)} für \(\varphi\) die Discriminante und die absolute Invariante
\[g_6 = g_2^3-27g_3^2,\quad g = \frac{g_2^3}{g_6},\tag{15.}\]
so erhält man\FA{q-F24-2-16}
\[\left\{\begin{aligned}&\omega\frac{\partial g_6}{\partial\omega}+\omega'\frac{\partial g_6}{\partial\omega'} = -12g_6,\quad\omega\frac{\partial g}{\partial\omega}+\omega'\frac{\partial g}{\partial\omega'} = 0,\\ &\eta\frac{\partial g_6}{\partial\omega}+\eta'\frac{\partial g_6}{\partial\omega'} = 0,\quad\eta\frac{\partial g}{\partial\omega}+\eta'\frac{\partial g}{\partial\omega'} = -18\frac{g_2^2g_3}{g_6}.\end{aligned}\right.\tag{16.}\]

Setzt man ferner
\[\varpi = \mu\omega+\mu'\omega',\quad\tilde{\eta} = \mu\eta+\mu'\eta',\]
wo \(\mu\) und \(\mu'\) zwei willkürliche Constanten bedeuten, und nimmt in den Formeln \Go{de-q-F24-2-13}{(13.)} für \(\varphi\) die Grösse \(\varpi\), so erhält man\FA{q-F24-2-17}
\[4g_2\frac{\partial\varpi}{\partial g_2}+6g_3\frac{\partial\varpi}{\partial g_3} = -\varpi,\quad18g_3\frac{\partial\varpi}{\partial g_2}+g_2^2\frac{\partial\varpi}{\partial g_3} = -3\tilde{\eta}.\tag{17.}\]

Aus den Formeln \Go{de-q-F24-2-12}{(12.)} folgt
\[\begin{vmatrix}\eta\frac{\partial g_2}{\partial\omega}+\eta'\frac{\partial g_2}{\partial\omega'} & \eta\frac{\partial g_3}{\partial\omega}+\eta'\frac{\partial g_3}{\partial\omega'}\\ \omega\frac{\partial g_2}{\partial\omega}+\omega'\frac{\partial g_2}{\partial\omega'} & \omega\frac{\partial g_3}{\partial\omega}+\omega'\frac{\partial g_3}{\partial\omega'}\end{vmatrix} = \begin{vmatrix}6g_3 & \frac{g_2^2}{3}\\ 4g_2 & 6g_3\end{vmatrix}.\]
Wendet man auf die linke Seite das Multiplicationstheorem der Determinanten an, so ergiebt sich daraus bei Benutzung der üblichen Schreibweise für die Functionaldeterminanten\FA{q-F24-2-18}
\[\frac{\partial(g_2, g_3)}{\partial(\omega, \omega')} = -\frac{8}{3\pi i}g_6,\quad\frac{\partial(\omega, \omega')}{\partial(g_2, g_3)} = -\frac{3\pi i}{8}\frac{1}{g_6}.\tag{18.}\]
Durch Auflösung der Gleichungen \Go{de-q-F24-2-12}{(12.)}, \Go{de-q-F24-2-16}{(16.)} und \Go{de-q-F24-2-17}{(17.)} erhält man die Formeln\Fn{Die Formel \Go{de-q-F24-2-20}{(20.)} und die Formel \Go{de-q-F24-3-31}{(31.)} im folgenden Paragraphen sind auf einem andern Wege gefunden von Herrn \emph{Bruns, Ueber die Perioden der elliptischen Integrale erster und zweiter Gattung.} Dorpat 1875.}\NFolio{F24}{316}
\[\left\{\begin{aligned}\frac{3\pi i}{2}\frac{\partial g_2}{\partial\omega} &= 12g_2\eta'-18g_3\omega', & \frac{3\pi i}{2}\frac{\partial g_3}{\partial\omega} &= 18g_3\eta'-g_2^2\omega',\\ -\frac{3\pi i}{2}\frac{\partial g_2}{\partial\omega'} &= 12g_2\eta-18g_3\omega, & -\frac{3\pi i}{2}\frac{\partial g_3}{\partial\omega'} &= 18g_3\eta-g_2^2\omega,\end{aligned}\right.\tag{19.}\]
\[\FA{q-F24-2-20}\mathopen{}4g_6\frac{\partial\varpi}{\partial g_2} = 18g_3\tilde{\eta}-g_2^2\varpi,\quad4g_6\frac{\partial\varpi}{\partial g_3} = -12g_2\tilde{\eta}+18g_3\varpi,\tag{20.}\]
\[\FA{q-F24-2-21}\mathopen{}\left\{\begin{aligned}\frac{i\pi}{24}\frac{\partial\log(g_6)}{\partial\omega} &= \eta', & \frac{i\pi}{24}\frac{\partial\log(g_6)}{\partial\omega'} &= -\eta,\\ \frac{i\pi}{36}\frac{\partial g}{\partial\omega} &= -\frac{g_2^2g_3}{g_6}\omega', & \frac{i\pi}{36}\frac{\partial g}{\partial\omega'} &= \frac{g_2^2g_3}{g_6}\omega.\end{aligned}\right.\tag{21.}\]
Daraus folgt in Verbindung mit der Gleichung \Go{de-q-F24-1-7}{(7.)}\FA{q-F24-2-22}
\[\frac{i\pi}{24}d\log(g_6) = \eta'd\omega-\eta d\omega' = \omega'd\eta-\omega d\eta'.\tag{22.}\]
Beiläufig ergiebt sich aus diesen Formeln
\[\frac{\partial\eta}{\partial\omega}+\frac{\partial\eta'}{\partial\omega'} = 0,\quad\frac{\partial\omega}{\partial\eta}+\frac{\partial\omega'}{\partial\eta'} = 0.\tag{23.}\]

Um auch den Satz II. durch ein Beispiel zu erläutern, wollen wir die partielle Differentialgleichung ableiten, der die Function
\[\mathrm{q}(u) = \frac{\sigma(\mu\omega+\mu'\omega'-u)}{\sigma(\mu\omega+\mu'\omega')\sigma(u)}e^{(\mu\eta+\mu'\eta')u}\tag{24.}\]
genügt, falls \(\mu\) und \(\mu'\) zwei von \(\omega\) und \(\omega'\) unabhängige Grössen sind, und \(\mu\omega+\mu'\omega'\) nicht eine ganze Periode ist. Diese Function befriedigt die Gleichungen
\[\mathrm{q}(u+2\omega) = e^{-i\pi\mu'}\mathrm{q}(u),\quad\mathrm{q}(u+2\omega') = e^{i\pi\mu}\mathrm{q}(u),\tag{25.}\]
wird nur für \(u = 0\) (und die congruenten Werthe) unendlich gross, und ihre Entwicklung nach Potenzen von \(u\) beginnt mit
\[\mathrm{q}(u) = \frac{1}{u}-r-\frac{1}{2}(s-r^2)u+\cdots,\]
wo\FA{q-F24-2-26}
\[r = \mathrm{r}(\mu\omega+\mu'\omega')-(\mu\eta+\mu'\eta'),\quad s = \wp(\mu\omega+\mu'\omega')\tag{26.}\]
gesetzt ist. Nach Satz II. genügt daher die Function
\[\eta\frac{\partial\mathrm{q}}{\partial\omega}+\eta'\frac{\partial\mathrm{q}}{\partial\omega'}+\mathrm{r}(u)\frac{\partial\mathrm{q}}{\partial u}\]
denselben Gleichungen, sie wird ferner ebenfalls nur für \(u = 0\) unendlich, und die Anfangsglieder ihrer Entwickelung nach Potenzen von \(u\) sind
\[-\frac{1}{u^3}-\frac{1}{2}(s-r^2)\frac{1}{u}+\cdots.\] \NFolio{F24}{317}Einem bekannten Theorem von \emph{Hermite} zufolge (Compt. Rend. Bd. 85, p. 693) ist daher
\[\eta\frac{\partial\mathrm{q}(u)}{\partial\omega}+\eta'\frac{\partial\mathrm{q}(u)}{\partial\omega'}+\mathrm{r}(u)\frac{\partial\mathrm{q}(u)}{\partial u} = -\frac{1}{2}(\mathrm{q}''(u)+(s-r^2)\mathrm{q}(u))\]
oder nach Formel \Go{de-q-F24-2-13}{(13.)}
\[18g_3\frac{\partial\mathrm{q}(u)}{\partial g_2}+g_2^2\frac{\partial\mathrm{q}(u)}{\partial g_3} = \frac{3}{2}(\mathrm{q}''(u)+2\mathrm{r}(u)\mathrm{q}'(u)+(s-r^2)\mathrm{q}(u)).\tag{27.}\]

\Head{\SecMark{F24-s3}{§ 3. Die Perioden 2η, 2η'}§ 3. Die Perioden \(2\eta\), \(2\eta'\).}
Aus den Formeln \Go{de-q-F24-2-11}{(11.)} und \Go{de-q-F24-2-13}{(13.)} folgt\Fn{Die Art, wie Herr \emph{Weierstrass} in seinen Vorlesungen diese Differentialgleichungen ableitet, findet man von Herrn \emph{Simon}, dieses Journal Bd. 81, S. 311 auseinandergesetzt. Vgl. \emph{Weierstrass}, dieses Journal Bd. 52, S. 352.}\FA{q-F24-3-28}
\[18g_3\frac{\partial\wp(u)}{\partial g_2}+g_2^2\frac{\partial\wp(u)}{\partial g_3} = 3\mathrm{r}(u)\wp'(u)+6\wp(u)^2-g_2.\tag{28.}\]
Da \(\wp(u) = -\mathrm{r}'(u)\), \(\wp''(u) = 6\wp(u)^2-\frac{1}{2}g_2\) ist, so ist die rechte Seite gleich
\[-3(\mathrm{r}\mathrm{r}''+\mathrm{r}'^2)+\frac{3}{2}\wp''+\frac{1}{4}g_2.\text{\Sic{f219}}\]
Durch Integration ergiebt sich daher aus der obigen Gleichung\FA{q-F24-3-29}
\[18g_3\frac{\partial\mathrm{r}(u)}{\partial g_2}+g_2^2\frac{\partial\mathrm{r}(u)}{\partial g_3} = -3\mathrm{r}(u)\wp(u)-\frac{3}{2}\wp'(u)+\frac{1}{4}g_2u.\tag{29.}\]
Durch nochmalige Integration findet man daraus
\[18g_3\frac{\partial\log\sigma(u)}{\partial g_2}+g_2^2\frac{\partial\log\sigma(u)}{\partial g_3} = \frac{3}{2}\mathrm{r}(u)^2-\frac{3}{2}\wp(u)+\frac{1}{8}g_2u^2\]
oder\FA{q-F24-3-30}
\[18g_3\frac{\partial\sigma(u)}{\partial g_2}+g_2^2\frac{\partial\sigma(u)}{\partial g_3} = \frac{3}{2}\sigma''(u)+\frac{1}{8}g_2u^2\sigma(u).\tag{30.}\]
Setzt man
\[\frac{\partial\mathrm{r}}{\partial\omega} = \mathrm{r}_1(u, \omega, \omega'),\quad\frac{\partial\mathrm{r}}{\partial\omega'} = \mathrm{r}_2(u, \omega, \omega'),\]
so ist den Formeln \Go{de-q-F24-2-13}{(13.)}, \Go{de-q-F24-3-29}{(29.)} zufolge
\[\eta\mathrm{r}_1(u)+\eta'\mathrm{r}_2(u)+\mathrm{r}(u)\mathrm{r}'(u) = \frac{1}{2}\wp'(u)-\frac{1}{12}g_2u.\]
Für \(u = \omega\) erhält man daraus, weil \(\wp'(\omega) = 0\), \(\mathrm{r}(\omega) = \eta\) ist,
\[\eta(\mathrm{r}_1(\omega)+\mathrm{r}'(\omega))+\eta'\mathrm{r}_2(\omega) = -\frac{1}{12}g_2\omega\]
oder
\[\eta\frac{\partial\eta}{\partial\omega}+\eta'\frac{\partial\eta}{\partial\omega'} = -\frac{1}{12}g_2\omega.\] \NFolio{F24}{318}Aus dieser Gleichung und der analogen für \(\eta'\) ergiebt sich die zweite der Formeln\FA{q-F24-3-31}
\[\left\{\begin{aligned}\omega\frac{\partial\tilde{\eta}}{\partial\omega}+\omega'\frac{\partial\tilde{\eta}}{\partial\omega'} &= -\tilde{\eta}, & 4g_2\frac{\partial\tilde{\eta}}{\partial g_2}+6g_3\frac{\partial\tilde{\eta}}{\partial g_3} &= \tilde{\eta},\\ \eta\frac{\partial\tilde{\eta}}{\partial\omega}+\eta'\frac{\partial\tilde{\eta}}{\partial\omega'} &= -\frac{1}{12}g_2\varpi, & 18g_3\frac{\partial\tilde{\eta}}{\partial g_2}+g_2^2\frac{\partial\tilde{\eta}}{\partial g_3} &= \frac{1}{4}g_2\varpi.\end{aligned}\right.\tag{31.}\]
Mithin ist
\[\begin{vmatrix}\eta\frac{\partial\eta}{\partial\omega}+\eta'\frac{\partial\eta}{\partial\omega'} & \eta\frac{\partial\eta'}{\partial\omega}+\eta'\frac{\partial\eta'}{\partial\omega'}\\ \omega\frac{\partial\eta}{\partial\omega}+\omega'\frac{\partial\eta}{\partial\omega'} & \omega\frac{\partial\eta'}{\partial\omega}+\omega'\frac{\partial\eta'}{\partial\omega'}\end{vmatrix} = \begin{vmatrix}\frac{1}{12}g_2\omega & \frac{1}{12}g_2\omega'\\ \eta & \eta'\end{vmatrix}\]
oder nach \Go{de-q-F24-1-7}{(7.)}\FA{q-F24-3-32}
\[\frac{\partial(\eta, \eta')}{\partial(\omega, \omega')} = -\frac{1}{12}g_2,\quad\frac{\partial(\omega, \omega')}{\partial(\eta, \eta')} = -\frac{12}{g_2},\quad\frac{\partial(\eta, \eta')}{\partial(g_2, g_3)} = \frac{i\pi}{32}\frac{g_2}{g_6}.\tag{32.}\]
In Verbindung mit den Gleichungen \Go{de-q-F24-2-21}{(21.)} folgt daraus (vgl. \emph{Klein}, Math. Ann. Bd. XV S. 86.)
\[\frac{\partial^2\log g_6}{\partial\omega^2}\frac{\partial^2\log g_6}{\partial\omega'^2}-\left(\frac{\partial^2\log g_6}{\partial\omega\partial\omega'}\right)^2 = \frac{48}{\pi^2}g_2.\tag{33.}\]

Ist \(\varphi(\omega, \omega')\) eine Function von \(\omega\) und \(\omega'\), so ergiebt sich aus \Go{de-q-F24-2-21}{(21.)}
\[\eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'} = \frac{i\pi}{24}\frac{\partial(\log g_6, \varphi)}{\partial(\omega, \omega')} = \frac{i\pi}{24}\frac{\partial(\log g_6, \varphi)}{\partial(\eta, \eta')}\frac{\partial(\eta, \eta')}{\partial(\omega, \omega')},\]
also nach \Go{de-q-F24-2-22}{(22.)} und \Go{de-q-F24-3-32}{(32.)}
\[\eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'} = -\frac{1}{12}g_2\left(\omega\frac{\partial\varphi}{\partial\eta}+\omega'\frac{\partial\varphi}{\partial\eta'}\right)\tag{34.}\]
und folglich nach \Go{de-q-F24-2-13}{(13.)}
\[\omega\frac{\partial\varphi}{\partial\eta}+\omega'\frac{\partial\varphi}{\partial\eta'} = \frac{4}{g_2}\left(18g_3\frac{\partial\varphi}{\partial g_2}+g_2^2\frac{\partial\varphi}{\partial g_3}\right).\tag{35.}\]
Nimmt man für \(\varphi\) die Invarianten \(g_2\) und \(g_3\), so erhält man die zweite Reihe der Formeln
\[\left\{\begin{aligned}\eta\frac{\partial g_2}{\partial\eta}+\eta'\frac{\partial g_2}{\partial\eta'} &= 4g_2, & \eta\frac{\partial g_3}{\partial\eta}+\eta'\frac{\partial g_3}{\partial\eta'} &= 6g_3,\\ \omega\frac{\partial g_2}{\partial\eta}+\omega'\frac{\partial g_2}{\partial\eta'} &= 72\frac{g_3}{g_2}, & \omega\frac{\partial g_3}{\partial\eta}+\omega'\frac{\partial g_3}{\partial\eta'} &= 4g_2.\end{aligned}\right.\tag{36.}\]
Berechnet man aus den Formeln \Go{de-q-F24-3-31}{(31.)} die Werthe von \(\frac{\partial\tilde{\eta}}{\partial g_2}\) und \(\frac{\partial\tilde{\eta}}{\partial g_3}\), so findet man unter Berücksichtigung der Relationen \Go{de-q-F24-2-20}{(20.)} die Gleichungen
\[\frac{\partial\tilde{\eta}}{\partial g_3}+\frac{\partial\varpi}{\partial g_2} = 0,\quad12\frac{\partial\tilde{\eta}}{\partial g_2}+g_2\frac{\partial\varpi}{\partial g_3} = 0.\tag{37.}\] \NFolio{F24}{319}Daraus erhält man durch Elimination von \(\tilde{\eta}\) oder \(\varpi\) die Differentialgleichungen zweiter Ordnung (vgl. \emph{Borchardt}, dieses Journal Bd. 58, S. 134.)
\[\left\{\begin{aligned}&12\frac{\partial^2\varpi}{\partial g_2^2}-g_2\frac{\partial^2\varpi}{\partial g_3^2} = 0,\\ &12\frac{\partial^2\tilde{\eta}}{\partial g_2^2}-g_2\frac{\partial^2\tilde{\eta}}{\partial g_3^2}-\frac{12}{g_2}\frac{\partial\tilde{\eta}}{\partial g_2} = 0.\end{aligned}\right.\tag{38.}\]
Zu diesen Formeln gelangt man am bequemsten, indem man von der Darstellung von \(\omega\) und \(\eta\) durch geschlossene Integrale
\[2\omega = \int\frac{ds}{\sqrt{4s^3-g_2s-g_3}},\quad2\eta = -\int\frac{s\,ds}{\sqrt{4s^3-g_2s-g_3}}\tag{39.}\]
ausgeht.

Sei \(D\) das durch die Gleichungen\FA{q-F24-3-40}
\[\left\{\begin{aligned}D\varphi &= 18g_3\frac{\partial\varphi}{\partial g_2}+g_2^2\frac{\partial\varphi}{\partial g_3} = \frac{1}{3}\frac{\partial(g_6, \varphi)}{\partial(g_2, g_3)}\\ &= -3\left(\eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'}\right) = -\frac{i\pi}{8}\frac{\partial(\log g_6, \varphi)}{\partial(\omega, \omega')}\end{aligned}\right.\tag{40.}\]
definirte Operationssymbol. Setzt man in den Gleichungen \Go{de-q-F24-3-28}{(28.)}, \Go{de-q-F24-3-29}{(29.)}, \Go{de-q-F24-3-30}{(30.)} \(u = \mu\omega+\mu'\omega'\), wo \(\mu\), \(\mu'\) von \(\omega\), \(\omega'\) unabhängig sind, und benutzt man ausser den Bezeichnungen \Go{de-q-F24-2-26}{(26.)} noch die Abkürzungen
\[q = \sigma(\mu\omega+\mu'\omega')e^{-\frac{1}{2}(\mu\omega+\mu'\omega')(\mu\eta+\mu'\eta')},\quad t = \wp'(\mu\omega+\mu'\omega'),\tag{41.}\]
so erhält man die Formeln
\[\left\{\begin{aligned}D\log\mathrm{q} &= \frac{3}{2}r^2-\frac{3}{2}s, & Dr &= -3rs-\frac{3}{2}t,\\ Ds &= 3rt+6s^2-g_2, & Dt &= 3r(6s^2-\frac{1}{2}g_2)+9st.\end{aligned}\right.\text{\Sic{f220}}\tag{42.}\]

\Head{\SecMark{F24-s4}{§ 4. Das Periodenverhältniss und die absolute Invariante}§ 4. Das Periodenverhältniss und die absolute Invariante.}
Ist \(\varphi(\omega, \omega')\) eine homogene Function nullten Grades von \(\omega\) und \(\omega'\), also eine Function der einen Variabeln \(\tau = \frac{\omega'}{\omega}\), so ist
\[\eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'} = -\frac{d\varphi}{d\tau}\frac{\eta\omega'-\eta'\omega}{\omega^2} = \frac{\pi^2}{2\omega^2}\frac{d\varphi}{di\pi\tau}.\tag{\(\alpha\).}\]
Z. B. ist nach Formel \Go{de-q-F24-2-16}{(16.)}
\[\frac{dg}{di\pi\tau} = -\frac{36\omega^2}{\pi^2}\frac{g_2^2g_3}{g_6}.\tag{43.}\]
Daher ist\FA{q-F24-4-44}
\[18g_3\frac{\partial\varphi}{\partial g_2}+g_2^2\frac{\partial\varphi}{\partial g_3} = 54\frac{g_2^2g_3}{g_6}\frac{d\varphi}{dg}.\tag{44.}\]

\NFolio{F24}{320}Die Function
\[f = g_6^{\frac{1}{12}}\tag{45.}\]
ist eine eindeutige homogene Function \((-1)\)\textsuperscript{ten} Grades von \(\omega\) und \(\omega'\) und genügt nach \Go{de-q-F24-2-16}{(16.)} der Gleichung\FA{q-F24-4-46}
\[\eta\frac{\partial f}{\partial\omega}+\eta'\frac{\partial f}{\partial\omega'} = 0.\tag{46.}\]
Ist daher \(\varphi\) eine homogene Function \(\nu\)\textsuperscript{ten} Grades von \(\omega\) und \(\omega'\), so ist
\[f^\nu\left(\eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'}\right) = \eta\frac{\partial(\varphi f^\nu)}{\partial\omega}+\eta'\frac{\partial(\varphi f^\nu)}{\partial\omega'} = \frac{\pi^2}{2\omega^2}\frac{d(\varphi f^\nu)}{di\pi\tau}.\tag{\(\beta\).}\]

Nimmt man in dieser Formel \(\varphi = \frac{1}{\omega}\) und setzt man\FA{q-F24-4-47}
\[\psi(\tau) = \frac{\pi}{\omega f},\tag{47.}\]
so erhält man\FA{q-F24-4-48}
\[\frac{\eta\omega}{\pi^2} = -\frac{1}{2}\frac{d\log\psi(\tau)}{d(i\pi\tau)},\quad\frac{\eta}{\pi f} = -\frac{1}{2}\frac{d\psi(\tau)}{di\pi\tau}.\tag{48.}\]
In den folgenden Formeln dieses Paragraphen wollen wir der Einfachheit halber \(f = 1\) voraussetzen, so dass \(\omega\), \(\eta\), \(g_2\), \(g_3\) die Ausdrücke bedeuten, die bisher mit \(\omega f\), \(\eta f^{-1}\), \(g_2f^{-4}\), \(g_3f^{-6}\) bezeichnet worden sind. Dieselben sind also Functionen von \(\tau\) oder \(g\). Eine Function von \(\omega\) und \(\omega'\) oder von \(g_2\) und \(g_3\) kann nun zwar mittelst der Gleichung \(f = 1\) in verschiedene Formen gebracht werden. Aber zufolge der Relation \Go{de-q-F24-4-46}{(46.)} ist der Ausdruck
\[\eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'}\quad\text{oder}\quad18g_3\frac{\partial\varphi}{\partial g_2}+g_2^2\frac{\partial\varphi}{\partial g_3}\]
unabhängig von der Art, auf die \(\varphi\) durch \(\omega\), \(\omega'\) oder \(g_2\), \(g_3\) ausgedrückt ist.

Setzt man in der Formel \Go{de-q-F24-4-44}{(44.)} \(\varphi = \varpi\) oder \(\tilde{\eta}\), so erhält man nach \Go{de-q-F24-2-17}{(17.)} und \Go{de-q-F24-3-31}{(31.)}
\[18g_2^2g_3\frac{d\varpi}{dg} = -\tilde{\eta},\quad216g_2g_3\frac{d\tilde{\eta}}{dg} = \varpi.\tag{49.}\]
Durch Elimination von \(\tilde{\eta}\) oder \(\varpi\) ergiebt sich daraus (vgl. \emph{Bruns}, l. c. S. 5; \emph{Dedekind} dieses Journal Bd. 83, S. 280)
\[\left\{\begin{aligned}6g(g-1)\frac{d^2\varpi}{dg^2}+(7g-4)\frac{d\varpi}{dg}+\frac{1}{24}\varpi &= 0,\\ 6g(g-1)\frac{d^2\tilde{\eta}}{dg^2}+(5g-2)\frac{d\tilde{\eta}}{dg}+\frac{1}{24}\tilde{\eta} &= 0.\end{aligned}\right.\tag{50.}\]
Nimmt man in der Formel (\(\beta\).) \(\varphi = g_2\) oder \(g_3\), so findet man nach \Go{de-q-F24-2-12}{(12.)}
\[\psi(\tau)^2\frac{dg_2}{di\pi\tau} = -12g_3,\quad\psi(\tau)^2\frac{dg_3}{di\pi\tau} = -\frac{2}{3}g_2^2.\tag{51.}\] \NFolio{F24}{321}Nimmt man ferner \(\varphi = \eta\), so erhält man nach \Go{de-q-F24-3-31}{(31.)}
\[\frac{\pi^2}{2\omega^2}\frac{d\eta}{di\pi\tau} = \eta\frac{\partial\eta}{\partial\omega}+\eta'\frac{\partial\eta}{\partial\omega'} = -\frac{g_2}{12}\omega.\]
Daher ist
\[\frac{g_2}{12} = -\frac{\pi^2}{2\omega^3}\frac{d\eta}{d(i\pi\tau)},\]
oder, wenn man für \(\omega\) und \(\eta\omega\) ihre Werthe aus \Go{de-q-F24-4-47}{(47.)} und \Go{de-q-F24-4-48}{(48.)} einsetzt,\FA{q-F24-4-52}
\[\frac{1}{3}g_2 = \psi(\tau)^3\frac{d^2\psi(\tau)}{(di\pi\tau)^2}.\tag{52.}\]
Nimmt man endlich der Reihe nach \(\varphi = g_2\), \(g_3\), \(g_2^2\), \(g_2g_3\), u. s. w., so ergiebt sich nach analogen Umformungen\FA{q-F24-4-53}
\[\left\{\begin{aligned}4g_3 &= -\frac{1}{2}\psi(\tau)^4\frac{d^3(\psi(\tau)^2)}{(di\pi\tau)^3},\\ 3g_2^2 &= \frac{1}{3}\psi(\tau)^5\frac{d^4(\psi(\tau)^3)}{(di\pi\tau)^4},\\ \frac{1}{3}\cdot2^8g_2g_3 &= -\frac{1}{4}\psi(\tau)^6\frac{d^5(\psi(\tau)^4)}{(di\pi\tau)^5},\\ \frac{647}{9}g_2^3+32\ldotp37g_3^2 &= \frac{1}{5}\psi(\tau)^7\frac{d^6(\psi(\tau)^5)}{(di\pi\tau)^6},\\ 2^6\ldotp3^4g_2^2g_3 &= -\frac{1}{6}\psi(\tau)^8\frac{d^7(\psi(\tau)^6)}{(di\pi\tau)^7}.\end{aligned}\right.\tag{53.}\]
Allgemein ergiebt sich
\[\psi_n = \frac{(-1)^n}{n-1}\psi(\tau)^{n+1}\frac{d^n(\psi(\tau)^{n-1})}{(di\pi\tau)^n} = (-1)^n\psi(\tau)^{n+1}\frac{d^{n-1}(\psi(\tau)^{n-2}\psi'(\tau))}{i\pi(di\pi\tau)^{n-1}}\]
als eine ganze Function von \(\frac{g_2}{3}\) und \(4g_3\), deren Coefficienten positive ganze Zahlen sind, mit Hülfe der Recursionsformel
\[2\psi_n = -2\psi^2\frac{d\psi_{n-1}}{di\pi\tau}+\binom{n}{2}\psi_2\psi_{n-2}+\binom{n}{3}\psi_3\psi_{n-3}+\cdots+\binom{n}{2}\psi_{n-2}\psi_2,\tag{54.}\]
welche aus der \emph{Lagrange}schen Umkehrungsformel leicht abzuleiten ist\Fn{Allgemeiner ergeben sich aus dieser Formel, wenn \(u\) und \(v\) zwei Functionen von \(x\) sind, die Identitäten \[\begin{aligned}\sum\limits_\lambda{}_0^n\binom{n}{\lambda}\frac{1}{\lambda+1}D_x^\lambda(u^{\lambda+1})D_x^{n-\lambda}(u^{-\lambda-1}v) &= D_x^n(v),\\ \sum\limits_\lambda{}_0^n(-1)^\lambda\binom{n}{\lambda}\frac{1}{\lambda+1}u^{-\lambda-1}D_x^{n-\lambda}(vD_x^\lambda u^{\lambda+1}) &= D_x^n(v).\end{aligned}\]}. In dieser Gleichung ist
\[-\psi^2\frac{d\psi_{n-1}}{di\pi\tau} = +\frac{2}{3}\left(18g_3\frac{\partial\psi_{n-1}}{\partial g_2}+g_2^2\frac{\partial\psi_{n-1}}{\partial g_3}\right).\] \NFolio{F24}{322}Aus den Relationen \Go{de-q-F24-4-52}{(52.)} und \Go{de-q-F24-4-53}{(53.)} erhält man für \(\psi(\tau)\) die Differentialgleichung dritter Ordnung (vgl. \emph{Jacobi}, dieses Journal Bd. 36, S. 103)\FA{q-F24-4-55}
\[\left[3\psi(\tau)^3\frac{d^2\psi(\tau)}{(di\pi\tau)^2}\right]^3-27\left[\frac{1}{8}\psi(\tau)^4\frac{d^3(\psi(\tau)^2)}{(di\pi\tau)^3}\right]^2 = 1.\tag{55.}\]

\Head{\SecMark{F24-s5}{§ 5. Transformation der Perioden}§ 5. Transformation der Perioden.}
An Stelle der unabhängigen Variabeln \(\omega\), \(\omega'\) führen wir zwei neue Variabeln \(\Omega\), \(\Omega'\) ein mittelst der linearen Substitutionen\FA{q-F24-5-56}
\[\left\{\begin{aligned}\omega &= a\Omega+b\Omega',\\ \omega' &= c\Omega+d\Omega',\end{aligned}\right.\tag{56.}\]
deren Determinante
\[ad-bc = 1\tag{57.}\]
sein möge, und deren Coefficienten im übrigen willkürliche Grössen sind. Wir bezeichnen mit
\[\Eta,\quad\Eta',\quad\Tau,\quad G_2,\quad G_3,\quad G_6,\quad F,\quad G\]
die Ausdrücke, die aus \(\Omega\), \(\Omega'\) in der nämlichen Weise gebildet sind wie
\[\eta,\quad\eta',\quad\tau,\quad g_2,\quad g_3,\quad g_6,\quad f,\quad g\]
aus \(\omega\), \(\omega'\). Die Gleichung\Fn{Selbstverständlich wird der Fall ausgeschlossen, wo es keine Paare entsprechender Werthe \(\tau\) und \(\Tau\) mit positiven Ordinaten giebt, wie dies z. B. eintritt, wenn \(a\), \(b\), \(c\), \(d\) rein imaginär sind.}
\[\Eta\Omega'-\Eta'\Omega = \frac{i\pi}{2}\]
geht durch die Substitution \Go{de-q-F24-5-56}{(56.)} in
\[(a\Eta+b\Eta')\omega'-(c\Eta+d\Eta')\omega = \frac{i\pi}{2}\]
über. Vergleicht man diese mit der Relation \Go{de-q-F24-1-7}{(7.)}, so erkennt man, dass die durch die erste der beiden Gleichungen
\[\left\{\begin{aligned}a\Eta+b\Eta' &= \eta+G_1\omega,\\ c\Eta+d\Eta' &= \eta'+G_1\omega'\end{aligned}\right.\tag{58.}\]
definirte Grösse \(G_1\) auch der zweiten Genüge leistet. Ist daher \(\varphi\) eine Function von \(\omega\) und \(\omega'\), also auch von \(\Omega\) und \(\Omega'\), so ist\FA{q-F24-5-59}
\[\Eta\frac{\partial\varphi}{\partial\Omega}+\Eta'\frac{\partial\varphi}{\partial\Omega'} = \eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'}+G_1\left(\omega\frac{\partial\varphi}{\partial\omega}+\omega'\frac{\partial\varphi}{\partial\omega'}\right),\tag{59.}\] \NFolio{F24}{323}also speciell, wenn \(\varphi\) eine homogene Function \(\nu\)\textsuperscript{ten} Grades ist,
\[\Eta\frac{\partial\varphi}{\partial\Omega}+\Eta'\frac{\partial\varphi}{\partial\Omega'} = \eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'}+\nu G_1\varphi\]
oder nach \Go{de-q-F24-2-13}{(13.)}
\[18G_3\frac{\partial\varphi}{\partial G_2}+G_2^2\frac{\partial\varphi}{\partial G_3} = 18g_3\frac{\partial\varphi}{\partial g_2}+g_2^2\frac{\partial\varphi}{\partial g_3}-3\nu G_1\varphi.\tag{60.}\]
Setzt man in Gleichung \Go{de-q-F24-5-59}{(59.)} für \(\varphi\) auf der linken Seite \(a\Eta+b\Eta'\), auf der rechten \(\eta+G_1\omega\), so erhält man nach \Go{de-q-F24-3-31}{(31.)} und \Go{de-q-F24-3-40}{(40.)}\FA{q-F24-5-61}
\[G_2-g_2 = 12G_1^2+4DG_1.\tag{61.}\]
Setzt man in derselben Gleichung \(\varphi = G_2\), \(G_3\), \(G_6\), so findet man\FA{q-F24-5-62}
\[18G_3 = 12G_1G_2+DG_2,\tag{62.}\]
\[DG_3 = G_2^2-18G_1G_3,\tag{63.}\]
\[\FA{q-F24-5-64}\mathopen{}DG_6 = -36G_1G_6,\quad G_1 = -\frac{1}{36}D\log(G_6).\tag{64.}\]
Durch Elimination ergiebt sich daraus
\[9(G_3-g_3) = 6G_1g_2+72G_1^3+36G_1DG_1+2D^2G_1,\tag{65.}\]
\[D^3G_1+36G_1D^2G_1-54(DG_1)^2-33g_2DG_1+135g_3G_1-54g_2G_1^2 = 0,\tag{66.}\]

Aus der Gleichung \Go{de-q-F24-5-64}{(64.)} folgt die Relation\FA{q-F24-5-67}
\[G_1 = -\frac{1}{3}\frac{DF}{F},\tag{67.}\]
die sich in die beiden Gleichungen
\[\left\{\begin{aligned}-\frac{i\pi}{2}\frac{\partial\log F}{\partial\omega'} &= \eta+G_1\omega = a\Eta+b\Eta',\\ \frac{i\pi}{2}\frac{\partial\log F}{\partial\omega} &= \eta'+G_1\omega' = c\Eta+d\Eta'\end{aligned}\right.\tag{68.}\]
zerlegen lässt. Setzt man den Ausdruck \Go{de-q-F24-5-67}{(67.)} in \Go{de-q-F24-5-61}{(61.)} und \Go{de-q-F24-5-62}{(62.)} ein, so erhält man die eleganten Formeln
\[G_2-g_2 = \frac{4}{3}FD^2(F^{-1}),\tag{69.}\]
\[G_3-g_3 = \frac{1}{27}F^2D^3(F^{-2})-\frac{2}{9}g_2\frac{DF}{F}\tag{70.}\]
und daraus für \(F\) die Differentialgleichung dritter Ordnung
\[[3g_2+4FD^2(F^{-1})]^3-[27g_3-6g_2D\log F+F^2D^3(F^{-2})]^2 = 27F^{12}.\tag{71.}\]

Mit Hülfe der Formeln \Go{de-q-F24-2-18}{(18.)} und \Go{de-q-F24-5-56}{(56.)} ergiebt sich aus der Gleichung
\[\frac{\partial(G_2, G_3)}{\partial(g_2, g_3)} = \frac{\partial(G_2, G_3)}{\partial(\Omega, \Omega')}\frac{\partial(\Omega, \Omega')}{\partial(\omega, \omega')}\frac{\partial(\omega, \omega')}{\partial(g_2, g_3)}\]
die Relation
\[\frac{\partial(G_2, G_3)}{\partial(g_2, g_3)} = \frac{G_6}{g_6}.\tag{72.}\]

\NFolio{F24}{324}Ist \(y\) eine Function der Variabeln \(x\), sind \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) Constanten, und ist \(\alpha\delta-\beta\gamma\) von Null verschieden, so ist
\[(\alpha\delta-\beta\gamma)^n\frac{d^ny}{\left(d\frac{\gamma+\delta x}{\alpha+\beta x}\right)^n} = (\alpha+\beta x)^{n+1}\frac{d^n(\alpha+\beta x)^{n-1}y}{dx^n}.\tag{73.}\]
Mit Hülfe dieser Identität kann man in den Formeln, die sich aus \Go{de-q-F24-4-52}{(52.)}, \Go{de-q-F24-4-53}{(53.)} durch Ersetzung von \(\omega\), \(\omega'\) durch \(\Omega\), \(\Omega'\) ergeben, die Ableitungen nach \(\Tau\) auf solche nach \(\tau\) zurückführen. Setzt man
\[\Psi(\tau) = \frac{\pi}{\omega F} = (d-b\tau)\psi\left(\frac{-c+a\tau}{d-b\tau}\right),\tag{74.}\]
so erhält man auf diese Weise die Gleichungen\FA{q-F24-5-75}
\[\left\{\begin{aligned}\frac{1}{3}\frac{G_2}{F^4} &= \Psi(\tau)^3\frac{d^2\Psi(\tau)}{(di\pi\tau)^2},\\ 4\frac{G_3}{F^6} &= -\frac{1}{2}\Psi(\tau)^4\frac{d^3(\Psi(\tau)^2)}{(di\pi\tau)^3},\\ 3\frac{G_2^2}{F^8} &= \frac{1}{3}\Psi(\tau)^5\frac{d^4(\Psi(\tau)^3)}{(di\pi\tau)^4},\\ \frac{2^8}{3}\frac{G_2G_3}{F^{10}} &= -\frac{1}{4}\Psi(\tau)^6\frac{d^5(\Psi(\tau)^4)}{(di\pi\tau)^5},\quad\text{u. s. w.}\end{aligned}\right.\tag{75.}\]
Diese Relationen so wie auch die der Gleichung \Go{de-q-F24-4-48}{(48.)} entsprechende Beziehung
\[\frac{a\Eta+b\Eta'}{\pi F} = -\frac{1}{2}\frac{d\Psi(\tau)}{di\pi\tau}\tag{76.}\]
lassen sich direct herleiten mit Hülfe der Bemerkung, dass, wenn \(\varphi\) eine homogene Function nullten Grades von \(\omega\) und \(\omega'\) ist, nach \Go{de-q-F24-5-59}{(59.)}\FA{q-F24-5-77}
\[\eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'} = \Eta\frac{\partial\varphi}{\partial\Omega}+\Eta'\frac{\partial\varphi}{\partial\Omega'}\tag{77.}\]
ist. Aus den beiden ersten Gleichungen \Go{de-q-F24-5-75}{(75.)} folgt beiläufig, dass die Function \(\Psi(\tau)\), welche drei willkürliche Constanten enthält, das allgemeine Integral der Differentialgleichung \Go{de-q-F24-4-55}{(55.)} ist.

Aus den Formeln \Go{de-q-F24-4-44}{(44.)} und \Go{de-q-F24-5-77}{(77.)} ergiebt sich, wenn \(\varphi\) eine Function von \(\tau\) oder \(g\) ist, die Relation\FA{q-F24-5-78}
\[D\varphi = 54\frac{g_2^2g_3}{g_6}\frac{d\varphi}{dg} = 54\frac{G_2^2G_3}{G_6}\frac{d\varphi}{dG}.\tag{78.}\]
Setzt man in derselben \(\varphi = G\), so erhält man
\[DG = \frac{54G_2^2G_3}{G_6},\quad\frac{dG}{dg} = \frac{g_6G_2^2G_3}{g_2^2g_3G_6},\tag{79.}\] \NFolio{F24}{325}und mithin
\[G_2 = \frac{(DG)^2}{2^23^3G(G-1)},\quad\frac{G_2}{g_2} = \frac{g(g-1)}{G(G-1)}\left(\frac{dG}{dg}\right)^2,\tag{80.}\]
\[G_3 = \frac{(DG)^3}{2^33^6G^2(G-1)},\quad\frac{G_3}{g_3} = \frac{g^2(g-1)}{G^2(G-1)}\left(\frac{dG}{dg}\right)^3,\tag{81.}\]
\[F^2 = \frac{DG}{6\sqrt{3}G^{\frac{2}{3}}(G-1)^{\frac{1}{2}}},\quad\frac{F^2}{f^2} = \frac{g^{\frac{2}{3}}(g-1)^{\frac{1}{2}}}{G^{\frac{2}{3}}(G-1)^{\frac{1}{2}}}\frac{dG}{dg}.\tag{82.}\]
Setzt man zur Abkürzung
\[r = 6\sqrt{3}g^{\frac{2}{3}}(g-1)^{\frac{1}{2}},\quad R = 6\sqrt{3}G^{\frac{2}{3}}(G-1)^{\frac{1}{2}},\]
so ist nach \Go{de-q-F24-5-78}{(78.)}
\[D\varphi = f^2r\frac{d\varphi}{dg} = F^2R\frac{d\varphi}{dG},\]
also wenn man eine beliebige Function von \(g\) zur unabhängigen Variabeln wählt,
\[\frac{F^2}{f^2} = \frac{dG}{R}:\frac{dg}{r}.\]
Da \(D\varphi = 0\) ist, falls \(\varphi\) eine Function von \(f\) ist, so ist nach \Go{de-q-F24-5-67}{(67.)}
\[\begin{aligned}G_1 &= -\frac{1}{6}D\log\left(\frac{F^2}{f^2}\right) = \frac{1}{6}\left(D\left(\log\frac{dg}{r}\right)-D\left(\log\frac{dG}{R}\right)\right)\\ &= \frac{1}{6}\left(f^2r\frac{d}{dg}\left(\log\frac{dg}{r}\right)-F^2R\frac{d}{dG}\left(\log\frac{dG}{R}\right)\right),\end{aligned}\]
oder wenn man
\[p = r\frac{d^2g}{dg^2}-\frac{dr}{dg},\quad P = R\frac{d^2G}{dG^2}-\frac{dR}{dG}\]
setzt,
\[6G_1 = -D\log\frac{F^2}{f^2} = f^2p-F^2P.\]
Folglich ist
\[\begin{aligned}6DG_1 &= f^2Dp-F^2DP-PF^2D\log\left(\frac{F^2}{f^2}\right)\\ &= f^2Dp-F^2DP+PF^2(f^2p-F^2P).\end{aligned}\]
Setzt man diese Ausdrücke für \(G_1\) und \(DG_1\) in die Formel \Go{de-q-F24-5-61}{(61.)} ein, so findet man nach leichten Reductionen
\[3g_2+2f^2Dp+f^4p^2 = 3G_2+2F^2DP+F^4P^2,\]
oder weil
\[g_2 = \frac{f^4r^2}{3\ldotp36g(g-1)}\]
ist,
\[f^4r^2\left(\frac{1}{36g(g-1)}+\frac{p^2}{r^2}+\frac{2}{r}\frac{dp}{dg}\right) = F^4R^2\left(\frac{1}{36G(G-1)}+\frac{P^2}{R^2}+\frac{2}{R}\frac{dP}{dG}\right).\] \NFolio{F24}{326}Setzt man also
\[\begin{aligned}[][g] &= \frac{1}{36g(g-1)}+\frac{p^2}{r^2}+\frac{2}{r}\frac{dp}{dg}\\ &= \frac{1}{36g(g-1)}+\left(\frac{d\log dg}{dg}\right)^2+2\frac{d^2\log dg}{dg^2}-\left(\frac{d\log r}{dg}\right)^2-2\frac{d^2\log r}{dg^2}\\ &= 2\frac{d^3g}{dg^3}-3\left(\frac{d^2g}{dg^2}\right)^2+\frac{8}{9g^2}-\frac{23}{36g(g-1)}+\frac{3}{4(g-1)^2},\end{aligned}\]
so findet man mittelst der Relation
\[f^4r^2:F^4R^2 = dg^2:dG^2\]
die Differentialgleichung dritter Ordnung (\emph{Dedekind}, dieses Journal, Bd. 83, S. 280.)
\[[g]dg^2 = [G]dG^2.\tag{83.}\]

Sind die Verhältnisse der Constanten \(a\), \(b\), \(c\), \(d\) rational, so ist \(G_1\) (oder \(F\) oder \(G\)) Wurzel einer algebraischen Gleichung, deren Coefficienten rationale Functionen von \(g_2\), \(g_3\) (oder \(g_2\), \(g_3\), \(f\) oder \(g\)) sind. Mittelst dieser Gleichung kann man \(DG_1\) und \(D^2G_1\), und folglich mit Hülfe der Formeln \Go{de-q-F24-5-61}{(61.)}, \Go{de-q-F24-5-62}{(62.)} die Grössen \(G_2\) und \(G_3\) rational durch \(G_1\), \(g_2\), \(g_3\) ausdrücken.

Nach Formel \Go{de-q-F24-3-30}{(30.)} befriedigt die Function
\[\bar{\sigma}(u) = \sigma(u, \Omega, \Omega')\]
die Differentialgleichung
\[18G_3\frac{\partial\bar{\sigma}(u)}{\partial G_2}+G_2^2\frac{\partial\bar{\sigma}(u)}{\partial G_3} = \frac{3}{2}\bar{\sigma}''(u)+\frac{1}{8}G_2u^2\bar{\sigma}(u).\]
Nach \Go{de-q-F24-5-59}{(59.)} folgt daraus die Relation
\[D\bar{\sigma}(u) = \frac{3}{2}\bar{\sigma}''(u)-3G_1u\bar{\sigma}'(u)+\frac{1}{8}G_2u^2\bar{\sigma}(u)+3G_1\bar{\sigma}(u),\]
welche durch die Substitution
\[\bar{\sigma}(u) = e^{\frac{1}{2}G_1u^2}\varphi(u)\]
in
\[D\varphi(u) = \frac{3}{2}\varphi''(u)+\frac{9}{2}G_1\varphi(u)+\frac{1}{8}g_2u^2\varphi(u)\]
übergeht. Wir machen jetzt die specielle Annahme, dass
\[a = \frac{\alpha}{\sqrt{n}},\quad b = \frac{\beta}{\sqrt{n}},\quad c = \frac{\gamma}{\sqrt{n}},\quad d = \frac{\delta}{\sqrt{n}},\]
also
\[\alpha\delta-\beta\gamma = n\tag{84.}\]
ist, wo \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) ganze Zahlen sind und \(n\) eine positive ganze Zahl. Für diesen Fall wollen wir die oben eingeführte Bezeichnung dahin abändern, dass wir an Stelle von
\[\Omega,\quad\Omega',\quad u,\quad\varphi(u),\quad G_1,\quad G_2,\quad G_3\] \NFolio{F24}{327}durchgängig
\[\sqrt{n}\Omega,\quad\sqrt{n}\Omega',\quad\sqrt{n}u,\quad\sqrt{n}\varphi(u),\quad\frac{1}{n}G_1,\quad\frac{1}{n^2}G_2,\quad\frac{1}{n^3}G_3\]
schreiben. Dann ist
\[nD\varphi(u) = \frac{3}{2}\varphi''(u)+\frac{9}{2}G_1\varphi(u)+\frac{1}{8}n^2g_2u^2\varphi(u),\]
oder wenn man
\[\varphi(u) = \sigma(u)^n\chi(u)\]
setzt,
\[nD\chi(u) = \frac{3}{2}\chi''(u)+3n\frac{\sigma'(u)}{\sigma(u)}\chi'(u)+\frac{3}{2}n(n-1)\frac{\sigma'(u)^2-\sigma(u)\sigma''(u)}{\sigma(u)^2}\chi(u)+\frac{9}{2}G_1\chi(u).\]
Führt man jetzt an Stelle von \(u\) die Grösse \(s = \wp(u,\penalty300  \omega,\penalty300  \omega')\) als unabhängige Variable ein, und geht dadurch \(\chi(u,\penalty300  \omega,\penalty300  \omega')\) in \(B(s,\penalty300  g_2,\penalty300  g_3)\) über, so erhält man (\emph{Kiepert}, dieses Journal Bd. 88, S. 209):
\[\left\{\begin{aligned}&4nDB = 6(4s^3-g_2s-g_3)\frac{\partial^2B}{\partial s^2}\\ &-(12(2n-3)s^2-(4n-3)g_2)\frac{\partial B}{\partial s}+6(n(n-1)s+3G_1)B.\end{aligned}\right.\tag{85.}\]
Ist \(n = 2m+1\) eine ungerade Zahl, so ist bekanntlich \(B\) eine ganze Function \(m\)\textsuperscript{ten} Grades von \(s\)
\[B = s^m+B_1s^{m-1}+B_2s^{m-2}+\cdots+B_m.\]
Zwischen den Coefficienten dieser Function ergiebt sich aus der entwickelten Differentialgleichung die Recursionsformel
\[\left\{\begin{aligned}&6(2\mu+2)(2\mu+3)B_{\mu+1} = 4nDB_\mu-18G_1B_\mu\\ &-\frac{1}{2}(n-2\mu+1)(n+6\mu)g_2B_{\mu-1}+\frac{3}{2}(n-2\mu+1)(n-2\mu+3)g_3B_{\mu-2}.\end{aligned}\right.\tag{86.}\]
Insbesondere findet man mittelst der Formeln
\[G_2-n^2g_2 = 12G_1^2+4nDG_1,\quad18G_3 = 12G_1G_2+nDG_2,\]
welche an die Stelle von \Go{de-q-F24-5-61}{(61.)}, \Go{de-q-F24-5-62}{(62.)} treten, die Werthe
\[\begin{aligned}&2B_1 = -G_1,\quad240B_2 = 30G_1^2-G_2-(5n-6)g_2,\\ &3360B_3 = -70G_1^3+7G_1G_2+7(5n-18)G_1g_2-4G_3-4(14n-15)g_3.\end{aligned}\]

Zürich, April 1881.

\selectlanguage{german}\frenchspacing
\UnitStart{F25}{1}{1882b. Elliptische Functionen zweiter Art}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 93 (1882), pp.~53–68}
\NFolio{F25}{53}\ChapTitle{Ueber die elliptischen Functionen zweiter Art.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich)}
\ShortRule
Eine \emph{elliptische Function zweiter Art} wird nach Herrn \emph{Hermite} jede Function genannt, die im Endlichen überall den Charakter einer rationalen hat, und deren logarithmische Ableitung doppelt periodisch ist. (Comptes Rendus, tome 85). Sind \(2\omega\) und \(2\omega'\) die Perioden von \(\frac{\varphi'(u)}{\varphi(u)}\), so ist
\[\varphi(u+2\omega) = m\varphi(u),\quad\varphi(u+2\omega') = m'\varphi(u),\tag{1.}\]
wo \(m\) und \(m'\) zwei Constanten sind, welche die \emph{Multiplicatoren} von \(\varphi(u)\) heissen. Es erweist sich vortheilhaft, an ihrer Stelle zwei andere Constanten \(\mu\) und \(\mu'\) einzuführen, welche ich durch die Gleichungen
\[m = e^{-2\pi i\mu'},\quad m' = e^{2\pi i\mu}\tag{2.}\]
definire und die (den Perioden \(2\omega\) und \(2\omega'\) entsprechenden) \emph{Parameter} von \(\varphi(u)\) nenne. Dieselben können, ohne ihre Bedeutung zu ändern, beliebig um ganze Zahlen vermehrt oder vermindert werden.

Sind \(\nu\) und \(\nu'\) zwei ganze Zahlen, so ist\FA{q-F25-0-3}
\[\varphi(u+2\nu\omega+2\nu'\omega') = e^{2\pi i(\mu\nu'-\mu'\nu)}\varphi(u).\tag{3.}\]
Ist also
\[\begin{aligned}\omega_1 &= \alpha\omega+\beta\omega', & \varepsilon\mu &= \alpha\mu_1+\gamma\mu'_1,\\ \omega'_1 &= \gamma\omega+\delta\omega', & \varepsilon\mu' &= \beta\mu_1+\delta\mu'_1,\end{aligned}\]
wo \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) vier ganze Zahlen sind, und die Determinante \(\varepsilon = \alpha\delta-\beta\gamma\) von Null verschieden ist, so entsprechen den Perioden \(2\omega_1\), \(2\omega'_1\) die Parameter \(\mu_1\), \(\mu'_1\).

Sind \(\mu\), \(\mu'\) beide Null, so ist \(\varphi(u)\) eine elliptische Function erster Art. In der Theorie der elliptischen Functionen zweiter Art ist aber nicht nur dieser Fall als ein Ausnahmefall anzusehen, sondern allgemeiner der, wo \(2\mu\omega+2\mu'\omega'\) eine Periode ist, wo also zwei ganze Zahlen \(\nu\), \(\nu'\) so bestimmt werden können, dass \(\mu\omega+\mu'\omega' = \nu\omega+\nu'\omega'\) ist. (Vgl. \emph{Mittag-Leffler}, \NFolio{F25}{54}Comptes Rendus tome 90, p. 177.) Unter dieser Annahme ist nämlich, falls
\[\frac{a}{i\pi} = -\frac{\mu'-\nu'}{\omega} = \frac{\mu-\nu}{\omega'}\]
gesetzt wird, \(\varphi(u) = e^{au}\psi(u)\), wo \(\psi(u)\) eine doppeltperiodische Function ist. Diesen nur geringes Interesse darbietenden Fall schliesse ich hier ganz aus. Wenn im Folgenden gleichzeitig mehrere elliptische Functionen zweiter Art betrachtet werden, so wird, falls nicht ausdrücklich das Gegentheil gesagt ist, immer vorausgesetzt, dass sie nicht nur dieselben Perioden, sondern auch dieselben Parameter haben.

\Head{\SecMark{F25-s1}{§ 1. Allgemeine Eigenschaften}§ 1. Allgemeine Eigenschaften.}
Die \emph{Weierstrass}sche Function \(\sigma(u)\) genügt der Gleichung\FA{q-F25-1-4}
\[\sigma(u+2\nu\omega+2\nu'\omega') = (-1)^{\nu\nu'+\nu+\nu'}e^{2(\nu\eta+\nu'\eta')(u+\nu\omega+\nu'\omega')}\sigma(u),\tag{4.}\]
wo \(\nu\), \(\nu'\) zwei ganze Zahlen bedeuten. Zwischen den in diese Formel eingehenden Constanten besteht die Relation\FA{q-F25-1-5}
\[\eta\omega'-\eta'\omega = +\frac{i\pi}{2}\tag{5.}\]
oder \(-\frac{i\pi}{2}\), je nachdem die Ordinate der complexen Grösse \(\tau = \frac{\omega'}{\omega}\) positiv oder negativ ist. Wählt man \(2\omega\), \(2\omega'\) so, dass sie positiv ist, so genügt folglich die Function\FA{q-F25-1-6}
\[\mathrm{q}(u) = \frac{\sigma(2\mu\omega+2\mu'\omega'-u)}{\sigma(2\mu\omega+2\mu'\omega')\sigma(u)}e^{(2\mu\eta+2\mu'\eta')u}\tag{6.}\]
der Bedingung \Go{de-q-F25-0-3}{(3.)}, ist also eine elliptische Function zweiter Art mit den Parametern \(\mu\), \(\mu'\). Mit Hülfe derselben lässt sich die Theorie der elliptischen Functionen zweiter Art gänzlich auf die der Functionen erster Art zurückführen.

Die Function \(\mathrm{q}(u)\), welche ungeändert bleibt, falls \(\mu\), \(\mu'\) sich um ganze Zahlen ändern, wird nur für den Werth 0 (und die congruenten Werthe) unendlich gross von der ersten Ordnung, und ihre Entwicklung nach Potenzen von \(u\) beginnt mit \(\frac{1}{u}\); sie verschwindet nur für den Werth \(k = 2\mu\omega+2\mu'\omega'\).

Da der Quotient von je zwei elliptischen Functionen zweiter Art doppelt periodisch ist, so ist jede solche Function \(\varphi(u) = \mathrm{q}(u)\psi(u)\), wo \(\psi(u)\) eine elliptische Function erster Art ist. Wird \(\varphi(u)\) für keinen Werth \NFolio{F25}{55}von \(u\) unendlich, so kann \(\psi(u)\) nur für \(u = k\) unendlich gross von der ersten Ordnung werden. Eine elliptische Function \(\psi(u)\), die nicht für mehr als einen Werth unendlich wird, ist aber eine Constante. Da ferner für \(u = 0\) auch \(\psi(u) = 0\) ist, so verschwindet \(\psi(u)\) identisch.

I. \emph{Eine elliptische Function zweiter Art, die für keinen Werth unendlich gross wird, verschwindet identisch.}

Da die Function \(\varphi(u)\) im Endlichen überall den Charakter einer rationalen hat, so kann sie nur für eine endliche Anzahl incongruenter Werthe \(b_1\), \(b_2\), \(\ldots\) \(b_n\) unendlich gross werden, und nur für eine endliche Anzahl von Werthen \(a_1\), \(a_2\), \(\ldots\) \(a_m\) verschwinden. Die elliptische Function \(\psi(u)\) wird dann für die \(n+1\) Werthe \(b_1\), \(b_2\), \(\ldots\) \(b_n\), \(k\) unendlich und für die \(m+1\) Werthe \(a_1\), \(a_2\), \(\ldots\) \(a_m\), 0 gleich Null. Nun wird aber eine doppeltperiodische Function für ebenso viele Werthe Null wie unendlich, falls man jeden Werth so oft zählt, wie seine Ordnungszahl angiebt, und die Summe der Werthe, für die sie verschwindet, ist der Summe der Werthe, für die sie unendlich wird, congruent. Daraus folgt:

II. \emph{Eine elliptische Function zweiter Art wird für ebenso viele incongruente Werthe Null wie unendlich.}

III. \emph{Sind \(a_1\), \(a_2\), \(\ldots\) \(a_n\) die incongruenten Werthe, für die eine elliptische Function zweiter Art verschwindet, und \(b_1\), \(b_2\), \(\ldots\) \(b_n\) die Werthe, für die sie unendlich wird, so ist}\FA{q-F25-1-7}
\[\sum a-\sum b \equiv 2\mu\omega+2\mu'\omega'.\tag{7.}\]

Indem man die Grössen \(a\), \(b\) um Perioden oder die Parameter \(\mu\), \(\mu'\) um ganze Zahlen passend ändert, kann man immer bewirken, dass
\[\sum a-\sum b = 2\mu\omega+2\mu'\omega'\]
wird. Die beiden letzten Sätze können auch direct gefunden werden durch Berechnung des über den Rand eines Periodenparallelogramms erstreckten Integrals \(\int(u-c)\frac{\varphi'(u)}{\varphi(u)}du\), wo \(c\) eine unbestimmte Constante ist. Während also eine elliptische Function erster Art jeden beliebigen Werth innerhalb eines Periodenparallelogramms gleich oft annimmt, gilt dies bei den elliptischen Functionen zweiter Art allgemein nur von den Werthen 0 und \(\infty\). Die Zahl \(n\) möge die \emph{Ordnung} der Function \(\varphi(u)\) genannt werden. Ist
\[\sum a-\sum b = 2(\mu+\nu)\omega+2(\mu'+\nu')\omega',\tag{8.}\]
wo \(\nu\), \(\nu'\) ganze Zahlen sind, so ist\NFolio{F25}{56}\FA{q-F25-1-9}
\[\varphi(u) = C\frac{\sigma(u-a_1)\sigma(u-a_2)\ldots\sigma(u-a_n)}{\sigma(u-b_1)\sigma(u-b_2)\ldots\sigma(u-b_n)}e^{2((\mu+\nu)\eta+(\mu'+\nu')\eta')u},\tag{9.}\]
wo \(C\) eine Constante ist. Denn der Formel \Go{de-q-F25-1-4}{(4.)} zufolge ist die durch Gleichung \Go{de-q-F25-1-9}{(9.)} definirte Grösse \(C\) eine doppeltperiodische Function von \(u\), die für keinen Werth unendlich wird.

Die elliptische Function zweiter Art \(\varphi(u)\) möge für \(u = a\) von der \(\alpha\)\textsuperscript{ten}, für \(u = b\) von der \(\beta\)\textsuperscript{ten} u. s. w. Ordnung unendlich werden, und in ihren Entwicklungen in den Umgebungen der betreffenden Stellen mögen die Glieder, welche negative Potenzen der Aenderung des Arguments enthalten, die folgenden sein:
\[\begin{aligned}&A(u-a)^{-1}+A_1D(u-a)^{-1}+A_2D^2(u-a)^{-1}+\cdots+A_{\alpha-1}D^{\alpha-1}(u-a)^{-1},\\ &B(u-b)^{-1}+B_1D(u-b)^{-1}+B_2D^2(u-b)^{-1}+\cdots+B_{\beta-1}D^{\beta-1}(u-b)^{-1},\end{aligned}\]
u. s. w. Dann ist\FA{q-F25-1-10}
\[\left\{\begin{aligned}\varphi(u) &= A\mathrm{q}(u-a)+A_1\mathrm{q}'(u-a)+A_2\mathrm{q}''(u-a)+\cdots+A_{\alpha-1}\mathrm{q}^{(\alpha-1)}(u-a)\\ &+B\mathrm{q}(u-b)+B_1\mathrm{q}'(u-b)+B_2\mathrm{q}''(u-b)+\cdots+B_{\beta-1}\mathrm{q}^{(\beta-1)}(u-b)\\ &+\cdots.\end{aligned}\right.\tag{10.}\]
Denn die Differenz zwischen der rechten und linken Seite dieser Gleichung ist eine elliptische Function zweiter Art, die für keinen Werth unendlich wird, also nach Satz I. identisch Null. Diese Formel hat Herr \emph{Hermite} (l. c. pag. 693) durch Betrachtung des über den Rand eines Periodenparallelogramms erstreckten Integrals \(\int\mathrm{q}(u-v)\varphi(v)dv\) gefunden.

\Head{\SecMark{F25-s2}{§ 2. Addition und Multiplication}§ 2. Addition und Multiplication.}
Seien \(u_1\), \(v_1\), \(\ldots\) \(u_n\), \(v_n\) \(2n\) unabhängige Variabeln, und sei
\[Q = |\mathrm{q}(u_\alpha+v_\beta)|.\]
Betrachtet man zunächst alle in diesem Ausdrucke vorkommenden Grössen ausser \(u_1\) als constant, so ist er eine elliptische Function zweiter Art von \(u_1\), welche nur für die \(n\) Werthe \(-v_1\), \(-v_2\), \(\ldots\) \(-v_n\) unendlich wird, also auch für genau \(n\) Werthe verschwindet. \(n-1\) derselben sind \(u_2\), \(u_3\), \(\ldots\) \(u_n\). Der \(n\)\textsuperscript{te} Werth ist daher nach \Go{de-q-F25-1-7}{(7.)} gleich \(k-u_2-\cdots-u_n-v_1-v_2-\cdots-v_n\). Nach \Go{de-q-F25-1-9}{(9.)} ist folglich die Determinante \(Q\) bis auf einen von \(u_1\) unabhängigen Factor gleich
\[\mathrm{q}(u_1+v_1+\cdots+u_n+v_n)\sigma(u_1+v_1+\cdots+u_n+v_n)\frac{\sigma(u_1-u_2)\ldots\sigma(u_1-u_n)}{\sigma(u_1+v_1)\ldots\sigma(u_1+v_n)}.\] \NFolio{F25}{57}Indem man in ähnlicher Art ihre Abhängigkeit von \(u_2,\penalty300  \ldots u_n,\penalty300  v_1,\penalty300  \ldots v_n\) untersucht, findet man, bis auf einen constanten Factor genau,\FA{q-F25-2-11}
\[\left\{\begin{gathered} |\mathrm{q}(u_\alpha+v_\beta)| \\ = \mathrm{q}(u_1+v_1+\cdots+u_n+v_n)\,\sigma(u_1+v_1+\cdots+u_n+v_n)\,\frac{\Pi\sigma(u_\alpha-u_\beta)\,\Pi\sigma(v_\alpha-v_\beta)}{\Pi\sigma(u_\alpha+v_\beta)}. \end{gathered}\right. \tag{11.}\]
Im Nenner der rechten Seite durchlaufen \(\alpha\) und \(\beta\) unabhängig von einander die Zahlen von 1 bis \(n\), im Zähler nur solche Zahlenpaare, für welche \(\alpha > \beta\) ist. Dass der constante Factor in der Gleichung \Go{de-q-F25-2-11}{(11.)} richtig angegeben ist, erkennt man ohne Weiteres für \(n = 1\) und allgemein durch den Schluss von \(n-1\) auf \(n\). Multiplicirt man nämlich die Elemente der letzten Zeile von \(Q\) mit \(u_n+v_n\) und setzt dann \(u_n = -v_n\), so verschwinden sie mit Ausnahme des letzten, das gleich 1 wird, und daher geht \(Q\) in den analog aus den \(n-1\) Argumentenpaaren \(u_1,\penalty300  v_1,\penalty300  \ldots u_{n-1},\penalty300  v_{n-1}\) gebildeten Ausdruck über. Da dasselbe von der rechten Seite der Gleichung \Go{de-q-F25-2-11}{(11.)} gilt, so ist sie damit allgemein bewiesen.

Setzt man in der entwickelten Formel
\[2\mu\eta+2\mu'\eta' = 0 \quad \text{und} \quad 2\mu\omega+2\mu'\omega' = -w,\]
so erhält man\FA{q-F25-2-12}
\[\left|\frac{\sigma(u_\alpha+v_\beta+w)}{\sigma(u_\alpha+v_\beta)}\right| = \sigma(w)^{n-1}\sigma(u_1+v_1+\cdots+u_n+v_n)\,\frac{\Pi\sigma(u_\alpha-u_\beta)\,\Pi\sigma(v_\alpha-v_\beta)}{\Pi\sigma(u_\alpha+v_\beta)}.\text{\Sic{f221}} \tag{12.}\]
Die auf der linken Seite stehende Determinante \(R\) ist gleich
\[-\begin{vmatrix} -1 & 1 & \ldots & 1 \\ 0 & \frac{\sigma(u_1+v_1+w)}{\sigma(u_1+v_1)} & \ldots & \frac{\sigma(u_1+v_n+w)}{\sigma(u_1+v_n)} \\ \dots & \dots & \dots & \dots \\ 0 & \frac{\sigma(u_n+v_1+w)}{\sigma(u_n+v_1)} & \ldots & \frac{\sigma(u_n+v_n+w)}{\sigma(u_n+v_n)} \end{vmatrix}.\]
Setzt man zur Abkürzung
\[\mathrm{r}(u) = \frac{\sigma'(u)}{\sigma(u)} \tag{13.}\]
und entwickelt jedes Element nach Potenzen von \(w\) mittelst der Formel
\[\frac{\sigma(u+v+w)}{\sigma(u+v)} = 1+\mathrm{r}(u+v)w+\cdots,\]
zieht dann die erste Zeile der Determinante von allen folgenden ab, dividirt die Elemente der zweiten bis \((n+1)\)\textsuperscript{ten} Zeile durch \(w\) und multiplicirt die der ersten Colonne mit \(w\), so erhält man\NFolio{F25}{58}
\[R = -w^{n-1}\begin{vmatrix} -w & 1 & \ldots & 1 \\ 1 & \mathrm{r}(u_1+v_1)+\cdots & \ldots & \mathrm{r}(u_1+v_n)+\cdots \\ \dots & \dots & \dots & \dots \\ 1 & \mathrm{r}(u_n+v_1)+\cdots & \ldots & \mathrm{r}(u_n+v_n)+\cdots \end{vmatrix}.\]
Indem man daher auf beiden Seiten der Formel \Go{de-q-F25-2-12}{(12.)} die Coefficienten von \(w^{n-1}\) vergleicht, findet man die Relation
\[\left\{\begin{gathered} \begin{vmatrix} 0 & 1 & \ldots & 1 \\ 1 & \mathrm{r}(u_1+v_1) & \ldots & \mathrm{r}(u_1+v_n) \\ \dots & \dots & \dots & \dots \\ 1 & \mathrm{r}(u_n+v_1) & \ldots & \mathrm{r}(u_n+v_n) \end{vmatrix} \\ = \sigma(u_1+v_1+\cdots+u_n+v_n)\,\frac{\Pi\sigma(u_\alpha-u_\beta)\,\Pi\sigma(v_\alpha-v_\beta)}{\Pi\sigma(u_\alpha+v_\beta)}, \end{gathered}\right.\text{\Sic{f222}} \tag{14.}\]
welche Herr \emph{Stickelberger} mit mir zusammen in einer kleinen Notiz, dieses Journal Bd. 83, S. 175 direct entwickelt hat. Daselbst haben wir aus dieser Formel zwei andere abgeleitet, indem wir durch einen passenden Grenzübergang erst die Grössen \(v_1, \ldots v_n\) alle gleich Null und dann die Grössen \(u_1, \ldots u_n\) alle einander gleich werden liessen. Auf demselben Wege gelangt man von der Gleichung \Go{de-q-F25-2-11}{(11.)} zu den Relationen
\[\left\{\begin{gathered} |\mathrm{q}(u_\alpha), \quad \mathrm{q}'(u_\alpha), \quad \ldots \quad \mathrm{q}^{(n-1)}(u_\alpha)| \\ = \mathrm{q}(u_1+\cdots+u_n)\,\sigma(u_1+\cdots+u_n)\,\frac{\Pi(\alpha-\beta)\,\Pi\sigma(u_\alpha-u_\beta)}{\Pi\sigma(u_\alpha)^n}, \end{gathered}\right. \tag{15.}\]
\[\begin{vmatrix} \mathrm{q}(u) & \mathrm{q}'(u) & \ldots & \mathrm{q}^{(n-1)}(u) \\ \mathrm{q}'(u) & \mathrm{q}''(u) & \ldots & \mathrm{q}^{(n)}(u) \\ \dots & \dots & \dots & \dots \\ \mathrm{q}^{(n-1)}(u) & \mathrm{q}^{(n)}(u) & \ldots & \mathrm{q}^{(2n-2)}(u) \end{vmatrix} = \mathrm{q}(nu)\,\frac{\sigma(nu)}{\sigma(u)^{n^2}}\,\Pi(\alpha-\beta)^2. \tag{16.}\]

\Head{\SecMark{F25-s3}{§ 3. Multiplication und Division}§ 3.}
\Head{Multiplication und Division.}
In den folgenden Entwicklungen nehme ich an, dass \(2\mu\eta+2\mu'\eta' = 0\) ist. Setzt man ferner \(2\mu\omega+2\mu'\omega' = -v\), so ist
\[\mathrm{q}(u, v) = \frac{\sigma(u+v)}{\sigma(u)\sigma(v)} \tag{17.}\]
eine elliptische Function zweiter Art mit den Parametern
\[\mu = \frac{\eta' v}{i\pi}, \quad \mu' = -\frac{\eta v}{i\pi},\] \NFolio{F25}{59}welche ungeändert bleibt, wenn das Argument \(u\) mit dem Parameter \(v\) vertauscht wird. Ist \(n\) eine positive ganze Zahl, so sind folglich \(\mathrm{q}(u, nv)\) und \(\mathrm{q}(nu, v)\) elliptische Functionen zweiter Art mit den Perioden \(2\omega\), \(2\omega'\) und den Parametern \(n\mu\), \(n\mu'\). Die erste ist eine Function erster Ordnung, die nur für \(u = 0\) unendlich wird, die andere ist eine Function der Ordnung \(n^2\), und wird, falls man
\[\omega_{\alpha\beta} = \frac{2\alpha\omega+2\beta\omega'}{n}, \quad \eta_{\alpha\beta} = \frac{2\alpha\eta+2\beta\eta'}{n} \tag{18.}\]
setzt, für die Werthe \(u = -\omega_{\varkappa\lambda}\), wo jede der beiden Zahlen \(\varkappa\), \(\lambda\) ein vollständiges Restsystem \(\pmod{n}\) zu durchlaufen hat, unendlich von der ersten Ordnung. Nach Formel \Go{de-q-F25-1-10}{(10.)} ist daher
\[n\mathrm{q}(nu, v) = \sum\limits_{\varkappa,\lambda} C_{\varkappa\lambda}\mathrm{q}(u+\omega_{\varkappa\lambda}, nv).\]
Entwickelt man nach Potenzen von \(u+\omega_{\alpha\beta}\), so findet man durch Vergleichung der Coefficienten von \((u+\omega_{\alpha\beta})^{-1}\), dass \(C_{\alpha\beta} = e^{-(2\alpha\eta+2\beta\eta')v}\) ist. Mithin ist
\[\frac{n\sigma(nu+v)}{\sigma(nu)\sigma(v)} = \sum\limits_{\varkappa,\lambda} \frac{\sigma(nv+u+\omega_{\varkappa\lambda})}{\sigma(nv)\sigma(u+\omega_{\varkappa\lambda})}e^{-\eta_{\varkappa\lambda}nv}. \tag{19.}\]
Ersetzt man \(v\) durch \(v+\omega_{\alpha\beta}\), so erhält man allgemeiner\FA{q-F25-3-20}
\[\frac{n\sigma(nu+v+\omega_{\alpha\beta})}{\sigma(nu)\sigma(v+\omega_{\alpha\beta})}e^{-\eta_{\alpha\beta}nu} = \sum\limits_{\varkappa,\lambda} \varrho^{\alpha\lambda-\beta\varkappa}\frac{\sigma(nv+u+\omega_{\varkappa\lambda})}{\sigma(nv)\sigma(u+\omega_{\varkappa\lambda})}e^{-\eta_{\varkappa\lambda}nv}, \tag{20.}\]
wo\FA{q-F25-3-21}
\[\varrho = e^{\frac{2\pi i}{n}} \tag{21.}\]
ist. Vergleicht man in den Entwicklungen der beiden Seiten dieser Gleichung nach Potenzen von \(v\) die constanten Glieder, so ergiebt sich, falls \(\alpha\) und \(\beta\) beide Null sind,\FA{q-F25-3-22}
\[n\mathrm{r}(nu) = \sum\limits_{\varkappa,\lambda}(\mathrm{r}(u+\omega_{\varkappa\lambda})-\eta_{\varkappa\lambda}), \tag{22.}\]
falls aber \(\alpha\) und \(\beta\) nicht beide Null sind,\FA{q-F25-3-23}
\[\frac{n\sigma(\omega_{\alpha\beta}+nu)}{\sigma(\omega_{\alpha\beta})\sigma(nu)}e^{-\eta_{\alpha\beta}nu} = \sum\limits_{\varkappa,\lambda} \varrho^{\alpha\lambda-\beta\varkappa}(\mathrm{r}(u+\omega_{\varkappa\lambda})-\eta_{\varkappa\lambda}). \tag{23.}\]
Vergleicht man ferner in den Entwicklungen nach Potenzen von \(u\) die constanten Glieder, so findet man (bei Ersetzung von \(v\) durch \(u\))\FA{q-F25-3-24}
\[n(\mathrm{r}(u+\omega_{\alpha\beta})-\eta_{\alpha\beta}) = \mathrm{r}(nu)+\sideset{}{'}\sum\limits_{\varkappa,\lambda} \varrho^{\varkappa\beta-\lambda\alpha}\frac{\sigma(\omega_{\varkappa\lambda}+nu)}{\sigma(\omega_{\varkappa\lambda})\sigma(nu)}e^{-\eta_{\varkappa\lambda}nu},\text{\Sic{f223}} \tag{24.}\]
wo der Strich bei dem Summenzeichen andeuten soll, dass das Werthepaar \(\varkappa,\penalty300  \lambda = 0,\penalty300  0\) auszuschliessen ist. Will man diese Formeln, aus denen sich \NFolio{F25}{60}durch Differentiation nach \(u\) die \emph{Jacobi}schen Formeln für die Auflösung der Theilungsgleichungen ergeben, direct aus der Theorie der elliptischen Functionen ableiten, so muss man den \emph{Hermite}schen Satz (vgl. z. B. dieses Journal Bd. 88, S. 154, Formel \Go{de-q-F25-1-5}{(5.)}) auf die doppeltperiodischen Functionen
\[\mathrm{r}(nu)-n\mathrm{r}(u), \quad \frac{\sigma(\omega_{\alpha\beta}+nu)}{\sigma(\omega_{\alpha\beta})\sigma(nu)}e^{-\eta_{\alpha\beta}nu}\]
anwenden. So erhält man zunächst die \(n^2\) Gleichungen \Go{de-q-F25-3-22}{(22.)} und \Go{de-q-F25-3-23}{(23.)} und durch \emph{Auflösung} derselben die \(n^2\) Gleichungen \Go{de-q-F25-3-24}{(24.)}. Auf dem hier eingeschlagenen Wege wird die Auflösung solcher linearen Gleichungen vermieden, weil die \(n^2\) Relationen \Go{de-q-F25-3-20}{(20.)} die Eigenthümlichkeit haben, dass sich die aufgelösten Gleichungen aus den ursprünglichen durch Vertauschung der beiden Variabeln \(u\) und \(v\) ergeben.

Setzt man nun\FA{q-F25-3-25}
\[\left\{\begin{array}{lll} r_{\alpha\beta} = \mathrm{r}(\omega_{\alpha\beta})-\eta_{\alpha\beta}, & s_{\alpha\beta} = \wp(\omega_{\alpha\beta}), & t_{\alpha\beta} = \wp'(\omega_{\alpha\beta}), \\ r_{00} = 0, & s_{00} = 0, & t_{00} = 0, \end{array}\right. \tag{25.}\]
so findet man durch Entwicklung der Gleichungen \Go{de-q-F25-3-22}{(22.)} und \Go{de-q-F25-3-23}{(23.)} nach Potenzen von \(u\) und Vergleichung der Coefficienten der Anfangsglieder die Relationen\FA{q-F25-3-26}
\[nr_{\alpha\beta} = \sum\limits_{\varkappa,\lambda} \varrho^{\alpha\lambda-\beta\varkappa}r_{\varkappa\lambda}, \tag{26.}\]
\[\FA{q-F25-3-27}\mathopen{}\frac{1}{2}n^2(s_{\alpha\beta}-r^2_{\alpha\beta}) = \sum\limits_{\varkappa,\lambda} \varrho^{\alpha\lambda-\beta\varkappa}s_{\varkappa\lambda}, \tag{27.}\]
\[\frac{1}{3}n^3(t_{\alpha\beta}+3s_{\alpha\beta}r_{\alpha\beta}-r^3_{\alpha\beta}) = \sum\limits_{\varkappa,\lambda} \varrho^{\alpha\lambda-\beta\varkappa}t_{\varkappa\lambda}. \tag{28.}\]
Die Ausdrücke \Go{de-q-F25-3-25}{(25.)} bleiben ungeändert, wenn \(\alpha\), \(\beta\) durch congruente Zahlen \(\pmod{n}\) ersetzt werden. Ferner ist
\[r_{-\alpha,-\beta} = -r_{\alpha\beta}, \quad s_{-\alpha,-\beta} = s_{\alpha\beta}, \quad t_{-\alpha,-\beta} = -t_{\alpha\beta}. \tag{29.}\]
Ist daher \(n = 2k\) eine gerade Zahl, so ist \(r_{00} = r_{0k} = r_{k0} = r_{kk} = 0\). Von dieser Ausnahme abgesehen sind aber die Grössen \(r_{\alpha\beta}\) \(n^2\) \emph{verschiedene} Functionen der beiden Variabeln \(\omega\), \(\omega'\). Denn ist \(h = e^{i\pi\tau}\), so ist
\[\frac{\omega}{\pi}\mathrm{r}(u) = \frac{\eta u}{\pi}+\frac{1}{2}\cot\left(\frac{\pi u}{2\omega}\right)+2\sum_{\nu}{}_1^\infty \frac{h^{2\nu}}{1-h^{2\nu}}\sin\left(\frac{\nu\pi u}{\omega}\right). \tag{30.}\]
Diese Reihe\Fn{Dieselbe ergiebt sich durch Coefficientenvergleichung aus der Reihe \[\frac{2\omega}{\pi}\frac{\sigma(u+v)}{\sigma(u)\sigma(v)}e^{-\frac{\eta}{\omega}uv} = \cot\left(\frac{\pi u}{2\omega}\right)+\cot\left(\frac{\pi v}{2\omega}\right)+4\sum_{\varkappa,\lambda}{}_1^\infty h^{2\varkappa\lambda}\sin\frac{\pi}{\omega}(\varkappa u+\lambda v).\] (Vgl. die während des Druckes dieser Abhandlung erschienene Arbeit des Herrn \emph{Kronecker}, \Go{de-F11}{Zur Theorie der elliptischen Functionen}, Berliner Monatsber. 1881, S. 1165.)} ist convergent, falls \(u\) in dem Streifen der Constructionsebene \NFolio{F25}{61}liegt, der von zwei durch die Punkte \(2\omega'\) und \(-2\omega'\) zu der Verbindungslinie der Punkte 0 und \(\omega\) gezogenen Parallelen liegt.

Wählt man daher für \(\beta\) eine der Zahlen \(0,\penalty300  1,\penalty300  \ldots n-1\), so darf man \(u = \omega_{\alpha\beta}\) setzen. Entwickelt man die so erhaltene Reihe nach Potenzen von \(h^{\frac{2}{n}} = x\), so ergiebt sich
\[\frac{i\omega}{\pi}r_{\alpha\beta} = \sum_{\nu}{}_0^\infty c_\nu x^\nu.\]
Hier ist
\[c_0 = \frac{1}{2}\frac{1+\varrho^\alpha}{1-\varrho^\alpha} \quad \text{oder} \quad \frac{1}{2}-\frac{\beta}{n},\]
je nachdem \(\beta = 0\) oder von Null verschieden ist, und falls \(\nu > 0\) ist,
\[c_\nu = \sum\limits_{\delta} \varrho^{\frac{\alpha\nu}{\delta}}-\sum\limits_{\varepsilon} \varrho^{-\frac{\alpha\nu}{\varepsilon}},\]
wo \(\delta\) die (positiven) Divisoren von \(\nu\) durchläuft, welche \(\equiv \beta \pmod{n}\) sind, und \(\varepsilon\) die, welche \(\equiv -\beta\) sind. Die ersten Glieder der Entwicklung von \(\frac{i\omega}{\pi}r_{\alpha\beta}\) sind also, falls \(\beta = 0\) und \(\alpha\) von Null verschieden ist,
\[\frac{1}{2}\frac{1+\varrho^\alpha}{1-\varrho^\alpha}+\cdots,\]
falls \(\beta = \frac{n}{2}\) (also \(n\) gerade) ist,
\[(\varrho^\alpha-\varrho^{-\alpha})x^{\frac{n}{2}}+\cdots,\]
falls \(\beta\) eine der Zahlen \(1,\penalty300  2,\penalty300  \ldots n-1\) mit Ausschluss von \(\frac{n}{2}\) ist,
\[\left(\frac{1}{2}-\frac{\beta}{n}\right)+\varrho^\alpha x^\beta-\varrho^{-\alpha}x^{n-\beta}+\cdots.\]
Daher können die Differenzen der \(n^2\) Grössen \(r_{\alpha\beta}\) nicht identisch verschwinden, ausser wenn \(n\) gerade, und \(\alpha\), \(\beta\) gleich Null oder \(\frac{n}{2}\) sind.

Ferner ist\FA{q-F25-3-31}
\[r_{\alpha\beta} = t_{\alpha\beta}f(s_{\alpha\beta}), \quad r^2_{\alpha\beta} = g(s_{\alpha\beta}), \tag{31.}\]
wo \(f(s)\) und \(g(s)\) (von \(\alpha\), \(\beta\) unabhängige) rationale Functionen von \(s\) und \(g_2\) und \(g_3\) mit rationalen Zahlencoefficienten sind. Denn setzt man
\[\frac{\sigma(n-1)u}{\sigma(u)^{(n-1)^2}} = \varphi(u),\]
so ist
\[\frac{\varphi'}{\varphi}(\omega_{\alpha\beta}) = -n(n-1)r_{\alpha\beta}, \quad \frac{\varphi''}{\varphi}(\omega_{\alpha\beta}) = -n(n-1)^2r^2_{\alpha\beta}.\text{\Sic{f224}}\] \NFolio{F25}{62}Nun ist aber (vgl. \emph{Kiepert}, dieses Journal Bd. 76, S. 31)
\[\varphi(u) = \wp'(u)^\varepsilon G(\wp(u)),\]
wo \(\varepsilon = 0\) oder 1 ist, je nachdem \(n\) gerade oder ungerade ist, und \(G(s)\) eine ganze Function von \(s\), \(g_2\), \(g_3\) ist, und mithin ist
\[\frac{\varphi'(u)}{\varphi(u)} = \wp'(u)\left(\frac{\varepsilon\wp''(u)}{\wp'(u)^2}+\frac{G'(\wp(u))}{G(\wp(u))}\right), \quad \frac{\varphi''(u)}{\varphi(u)} = (2\varepsilon+1)\frac{G'(\wp(u))}{G(\wp(u))}+\wp'(u)^2G''(\wp(u)).\text{\Sic{f225}}\]

Ist \(\omega_{\alpha\beta}\) ein primitiver \(n\)\textsuperscript{ter} Theil einer Periode, so genügt \(s_{\alpha\beta}\) einer irreductibeln Gleichung vom Grade
\[m = \frac{1}{2}n^2\Pi\left(1-\frac{1}{p^2}\right),\]
wo \(p\) die verschiedenen in \(n\) aufgehenden Primzahlen durchläuft. In derselben ist der Coefficient der höchsten Potenz 1, und die der übrigen sind \emph{ganze} Functionen von \(g_2\) und \(g_3\). Weil nun die Grössen \(r^2_{\alpha\beta}\) rationale Functionen der Grössen \(s_{\alpha\beta}\) und ausserdem unter einander verschieden sind, so genügen sie ebenfalls einer irreductibeln Gleichung \(m\)\textsuperscript{ten} Grades, deren Coefficienten rationale Functionen von \(g_2\) und \(g_3\) mit rationalen Zahlencoefficienten sind, und es lassen sich auch die Grössen \(s_{\alpha\beta}\) und \(\frac{t_{\alpha\beta}}{r_{\alpha\beta}}\) durch die Grössen \(r^2_{\alpha\beta}\) rational ausdrücken. Aus Gleichung \Go{de-q-F25-3-27}{(27.)} folgt noch nach einem bekannten algebraischen Princip, dass auch die Coefficienten der Gleichung für \(r^2_{\alpha\beta}\), falls man den der höchsten Potenz gleich 1 voraussetzt, \emph{ganze} Functionen von \(g_2\) und \(g_3\) sind.

\Head{\SecMark{F25-s4}{§ 4. Transformation}§ 4.}
\Head{Transformation.}
Betrachtet man in der durch die Formel \Go{de-q-F25-1-6}{(6.)} definirten Function \(\mathrm{q}(u)\) die Grössen \(u\), \(\omega\), \(\omega'\), \(\mu\), \(\mu'\) als unabhängige Variabeln, und setzt man
\[\begin{gathered} \mathrm{q}(u) = \mathrm{q}(u, \omega, \omega', \mu, \mu'), \quad \sigma(u) = \sigma(u, \omega, \omega'), \quad \eta = \eta(\omega, \omega'), \quad \eta' = \eta'(\omega, \omega'), \\ \bar{\mathrm{q}}(u) = \mathrm{q}\left(u, \frac{\omega}{n}, \omega', \mu, \frac{\mu'}{n}\right), \quad \bar{\sigma}(u) = \sigma\left(u, \frac{\omega}{n}, \omega'\right), \quad \bar{\eta} = \eta\left(\frac{\omega}{n}, \omega'\right), \quad \bar{\eta}' = \eta'\left(\frac{\omega}{n}, \omega'\right), \end{gathered}\]
so ist
\[\eta\omega'-\eta'\omega = \bar{\eta}\omega'-\bar{\eta}'\frac{\omega}{n} = \frac{i\pi}{2},\]
und daher genügt die durch die erste der beiden Gleichungen\FA{q-F25-4-32}
\[\bar{\eta} = \eta+G_1\frac{\omega}{n}, \quad \bar{\eta}' = n\eta'+G_1\omega' \tag{32.}\] \NFolio{F25}{63}definirte Grösse \(G_1\) auch der andern. Da ferner
\[\bar{\mathrm{q}}\left(u+\frac{2\omega}{n}\right) = e^{-\frac{2\pi i\mu'}{n}}\bar{\mathrm{q}}(u)\]
ist, so ist
\[\bar{\mathrm{q}}(u+2\omega) = e^{-2\pi i\mu'}\bar{\mathrm{q}}(u), \quad \bar{\mathrm{q}}(u+2\omega') = e^{2\pi i\mu}\bar{\mathrm{q}}(u).\]
Betrachtet man also \(2\omega\), \(2\omega'\) als die Perioden von \(\bar{\mathrm{q}}(u)\), so sind \(\mu\), \(\mu'\) die ihnen entsprechenden Parameter. Unter dieser Voraussetzung ist aber die Function \(\bar{\mathrm{q}}(u)\) nicht mehr von der ersten, sondern von der \(n\)\textsuperscript{ten} Ordnung, und wird für die \(n\) Werthe \(u = -\frac{2\lambda\omega}{n}\), wo \(\lambda\) ein vollständiges Restsystem \(\pmod{n}\) zu durchlaufen hat, unendlich gross von der ersten Ordnung. Nach Formel \Go{de-q-F25-1-10}{(10.)} ist daher
\[\bar{\mathrm{q}}(u) = \sum\limits_{\lambda} C_\lambda\mathrm{q}\left(u+\frac{2\lambda\omega}{n}\right).\]
Entwickelt man nach Potenzen von \(u+\frac{2\alpha\omega}{n}\), so ergiebt sich durch Vergleichung der Coefficienten von \(\left(u+\frac{2\alpha\omega}{n}\right)^{-1}\), dass \(C_\alpha = e^{\frac{2\pi i\mu'\alpha}{n}}\), also
\[\bar{\mathrm{q}}(u) = \sum\limits_{\lambda} e^{\frac{2\pi i\mu'\lambda}{n}}\mathrm{q}\left(u+\frac{2\lambda\omega}{n}\right)\]
ist. Ist speciell
\[2\mu\eta+2\mu'\eta' = 0, \quad 2\mu\omega+2\mu'\omega' = -nv,\]
so ist nach \Go{de-q-F25-4-32}{(32.)}
\[2\mu\bar{\eta}+2\frac{\mu'}{n}\bar{\eta}' = -G_1v\]
und daher
\[\frac{\bar{\sigma}(u+v)}{\bar{\sigma}(u)\bar{\sigma}(v)}e^{-G_1uv} = \sum\limits_{\lambda} \frac{\sigma\left(nv+u+\frac{2\lambda\omega}{n}\right)}{\sigma(nv)\sigma\left(u+\frac{2\lambda\omega}{n}\right)}e^{-2\lambda\eta v}. \tag{33.}\]
Vermehrt man \(u\) um \(\frac{2\alpha\omega'}{n}\) und \(v\) um \(\frac{2\beta\omega'}{n}\), so erhält man\FA{q-F25-4-34}
\[\left\{\begin{gathered} \frac{\bar{\sigma}\left(u+v+\frac{2(\alpha+\beta)\omega'}{n}\right)}{\bar{\sigma}\left(u+\frac{2\alpha\omega'}{n}\right)\bar{\sigma}\left(v+\frac{2\beta\omega'}{n}\right)}e^{-G_1uv-\frac{2\bar{\eta}'}{n}\left(\beta u+\alpha v+\frac{2\alpha\beta\omega'}{n}\right)} \\ = \sum\limits_{\lambda} \varrho^{-\lambda\beta}\frac{\sigma(nv+u+\omega_{\lambda\alpha})}{\sigma(nv)\sigma(u+\omega_{\lambda\alpha})}e^{-\eta_{\lambda\alpha}nv}. \end{gathered}\right. \tag{34.}\] \NFolio{F25}{64}Vergleicht man in den Entwicklungen der beiden Seiten dieser Gleichung nach Potenzen von \(v\) die constanten Glieder, so ergiebt sich (vgl. \emph{Kiepert}, dieses Journal Bd. 76, S. 37), falls \(\beta = 0\) ist,
\[\bar{\mathrm{r}}\left(u+\frac{2\alpha\omega'}{n}\right)-G_1u-\frac{2\alpha\bar{\eta}'}{n} = \sum\limits_{\lambda}(\mathrm{r}(u+\omega_{\lambda\alpha})-\eta_{\lambda\alpha}), \tag{35.}\]
falls aber \(\beta\) von Null verschieden ist,
\[\frac{\bar{\sigma}\left(u+\frac{2(\alpha+\beta)\omega'}{n}\right)}{\bar{\sigma}\left(u+\frac{2\alpha\omega'}{n}\right)\bar{\sigma}\left(\frac{2\beta\omega'}{n}\right)}e^{-\frac{2\beta\bar{\eta}'}{n}\left(u+\frac{2\alpha\omega'}{n}\right)} = \sum\limits_{\lambda} \varrho^{-\lambda\beta}(\mathrm{r}(u+\omega_{\lambda\alpha})-\eta_{\lambda\alpha}). \tag{36.}\]
Vergleicht man ferner in den Entwicklungen nach Potenzen von \(u\) die constanten Glieder, so findet man (bei Ersetzung von \(v\) durch \(u\) und Vertauschung von \(\beta\) mit \(\alpha\)), falls \(\beta = 0\) ist,\FA{q-F25-4-37}
\[\bar{\mathrm{r}}\left(u+\frac{2\alpha\omega'}{n}\right)-G_1u-\frac{2\alpha\bar{\eta}'}{n} = \mathrm{r}(nu)+\sideset{}{'}\sum\limits_{\lambda} \varrho^{-\lambda\alpha}\frac{\sigma(nu+\omega_{\lambda0})}{\sigma(nu)\sigma(\omega_{\lambda0})}e^{-\eta_{\lambda0}nu}, \tag{37.}\]
falls aber \(\beta\) von Null verschieden ist,
\[\frac{\bar{\sigma}\left(u+\frac{2(\alpha+\beta)\omega'}{n}\right)}{\bar{\sigma}\left(u+\frac{2\alpha\omega'}{n}\right)\bar{\sigma}\left(\frac{2\beta\omega'}{n}\right)}e^{-\frac{2\beta\bar{\eta}'}{n}\left(u+\frac{2\alpha\omega'}{n}\right)} = \sum\limits_{\lambda} \varrho^{-\lambda\alpha}\frac{\sigma(nu+\omega_{\lambda\beta})}{\sigma(nu)\sigma(\omega_{\lambda\beta})}e^{-\eta_{\lambda\beta}nu}. \tag{38.}\]
Der Strich bei dem Summenzeichen in Formel \Go{de-q-F25-4-37}{(37.)} deutet an, dass der Werth \(\lambda = 0\) auszuschliessen ist. Entwickelt man diese Gleichungen nach Potenzen von \(u\) und vergleicht die constanten Glieder, so erhält man, falls \(\alpha\) und \(\beta\) von Null verschieden sind,
\[\left\{\begin{gathered} \frac{\bar{\sigma}\left(\frac{2(\alpha+\beta)\omega'}{n}\right)}{\bar{\sigma}\left(\frac{2\alpha\omega'}{n}\right)\bar{\sigma}\left(\frac{2\beta\omega'}{n}\right)}e^{-\frac{2\alpha\omega'}{n}\frac{2\beta\bar{\eta}'}{n}} = \sum\limits_{\lambda} \varrho^{-\lambda\alpha}r_{\lambda\beta} = \sum\limits_{\lambda} \varrho^{-\lambda\beta}r_{\lambda\alpha}, \\ \bar{\mathrm{r}}\left(\frac{2\alpha\omega'}{n}\right)-\frac{2\alpha\bar{\eta}'}{n} = \sum\limits_{\lambda} \varrho^{-\lambda\alpha}r_{\lambda0} = \sum\limits_{\lambda} r_{\lambda\alpha}, \end{gathered}\right. \tag{39.}\]
oder wenn man \(\beta\) durch \(-\beta\) ersetzt,\FA{q-F25-4-40}
\[\frac{\bar{\sigma}\left(\frac{2(\alpha-\beta)\omega'}{n}\right)}{\bar{\sigma}\left(\frac{2\alpha\omega'}{n}\right)\bar{\sigma}\left(\frac{2\beta\omega'}{n}\right)}e^{\frac{2\alpha\omega'}{n}\frac{2\beta\bar{\eta}'}{n}} = \sum\limits_{\lambda} \varrho^{\lambda\alpha}r_{\lambda\beta} = -\sum\limits_{\lambda} \varrho^{\lambda\beta}r_{\lambda\alpha}. \tag{40.}\] \NFolio{F25}{65}Vergleicht man in jenen Entwicklungen die Coefficienten von \(u\), so findet man durch passende Combination der erhaltenen Formeln die Gleichungen
\[\left\{\begin{gathered} 2\frac{\bar{\sigma}\left(\frac{2(\alpha+\beta)\omega'}{n}\right)}{\bar{\sigma}\left(\frac{2\alpha\omega'}{n}\right)\bar{\sigma}\left(\frac{2\beta\omega'}{n}\right)}e^{-\frac{2\alpha\omega'}{n}\frac{2\beta\bar{\eta}'}{n}}\left(2\bar{\mathrm{r}}\left(\frac{2(\alpha+\beta)\omega'}{n}\right)\right. \\ \left. -\bar{\mathrm{r}}\left(\frac{2\alpha\omega'}{n}\right)-\bar{\mathrm{r}}\left(\frac{2\beta\omega'}{n}\right)-\frac{2(\alpha+\beta)\bar{\eta}'}{n}\right) \\ = \sum \varrho^{-\lambda\beta}(nr^2_{\lambda\alpha}-(n+2)s_{\lambda\alpha}) = \sum \varrho^{-\lambda\alpha}(nr^2_{\lambda\beta}-(n+2)s_{\lambda\beta}), \end{gathered}\right. \tag{41.}\]
\[\FA{q-F25-4-42}\mathopen{}\left\{\begin{gathered} 2\frac{\bar{\sigma}\left(\frac{2(\alpha+\beta)\omega'}{n}\right)}{\bar{\sigma}\left(\frac{2\alpha\omega'}{n}\right)\bar{\sigma}\left(\frac{2\beta\omega'}{n}\right)}e^{-\frac{2\alpha\omega'}{n}\frac{2\beta\bar{\eta}'}{n}}\left(\bar{\mathrm{r}}\left(\frac{2\alpha\omega'}{n}\right)-\bar{\mathrm{r}}\left(\frac{2\beta\omega'}{n}\right)-\frac{2(\alpha-\beta)\bar{\eta}'}{n}\right) \\ = \sum \varrho^{-\lambda\beta}(nr^2_{\lambda\alpha}-(n-2)s_{\lambda\alpha}) = -\sum \varrho^{-\lambda\alpha}(nr^2_{\lambda\beta}-(n-2)s_{\lambda\beta}), \end{gathered}\right. \tag{42.}\]
\[\left\{\begin{gathered} \left(\bar{\mathrm{r}}\left(\frac{2\alpha\omega'}{n}\right)-\frac{2\alpha\bar{\eta}'}{n}\right)^2-3\bar{\wp}\left(\frac{2\alpha\omega'}{n}\right)-2G_1 \\ = \sum(nr^2_{\lambda\alpha}-(n+2)s_{\lambda\alpha}) = \sum \varrho^{-\lambda\alpha}(nr^2_{\lambda0}-(n+2)s_{\lambda0}), \end{gathered}\right. \tag{43.}\]
\[\left\{\begin{gathered} \left(\bar{\mathrm{r}}\left(\frac{2\alpha\omega'}{n}\right)-\frac{2\alpha\bar{\eta}'}{n}\right)^2+\bar{\wp}\left(\frac{2\alpha\omega'}{n}\right)+2G_1 \\ = \sum(nr^2_{\lambda\alpha}-(n-2)s_{\lambda\alpha}) = -\sum \varrho^{-\lambda\alpha}(nr^2_{\lambda0}-(n-2)s_{\lambda0}), \end{gathered}\right. \tag{44.}\]
\[\bar{\wp}\left(\frac{2\alpha\omega'}{n}\right)-\left(\bar{\mathrm{r}}\left(\frac{2\alpha\omega'}{n}\right)-\frac{2\alpha\bar{\eta}'}{n}\right)^2 = 2\sum \varrho^{-\lambda\alpha}s_{\lambda0} = n\sum(s_{\lambda\alpha}-r^2_{\lambda\alpha}), \tag{45.}\]
\[\bar{\wp}\left(\frac{2\alpha\omega'}{n}\right)+G_1 = \sum s_{\lambda\alpha} = \frac{n}{2}\sum \varrho^{-\lambda\alpha}(s_{\lambda0}-r^2_{\lambda0}), \tag{46.}\]
\[\frac{e^{\frac{2\alpha\omega'}{n}\frac{2\alpha\bar{\eta}'}{n}}}{\bar{\sigma}\left(\frac{2\alpha\omega'}{n}\right)^2} = \sum \varrho^{\lambda\alpha}s_{\lambda\alpha} = \frac{n}{n-2}\sum \varrho^{\lambda\alpha}r^2_{\lambda\alpha}, \tag{47.}\]
\[G_1 = \sum s_{\lambda0} = \frac{n}{n-2}\sum r^2_{\lambda0}. \tag{48.}\]

Der Formel \Go{de-q-F25-4-40}{(40.)} zufolge verschwindet, wenn man \(r_{\lambda1} = r_\lambda\) setzt, die ganze Function \(f(x) = \sum_{\lambda}{}_0^{n-1} r_\lambda x^\lambda\) für \(x = \varrho\), aber nicht für \(x = \varrho^\alpha\), falls \(\alpha\) von 1 und 0 verschieden ist. Ist also \(g(x) = \frac{x^n-1}{x-1}\), so haben die Gleichungen \(f(x) = 0\) und \(g(x) = 0\) nur die Wurzel \(x = \varrho\) gemeinsam. Der grösste gemeinsame Theiler von \(f(x)\) und \(g(x)\) ist daher eine ganze Function ersten Grades \(x-R(r_0,\penalty300  r_1,\penalty300  \ldots r_{n-1})\), wo \(R\) eine rationale Function mit rationalen \NFolio{F25}{66}Zahlencoefficienten bezeichnet, und mithin ist
\[\varrho = R(r_0, r_1, \ldots r_{n-1}). \tag{49.}\]
Die \(n\)\textsuperscript{ten} Einheitswurzeln lassen sich demnach als rationale Functionen der \(n\) Grössen \(r_\lambda\) und folglich nach \Go{de-q-F25-3-31}{(31.)} auch der \(2n\) Grössen \(s_{\lambda1}\), \(t_{\lambda1}\) darstellen (\emph{Sylow}, Forhandlinger etc. Christiania, 1871, S. 419; \emph{Kronecker}, Berliner Monatsber. 1875, S. 501.), und diese Darstellung bleibt möglich, welche speciellen endlichen Werthe die Invarianten \(g_2\), \(g_3\) haben mögen. Setzt man
\[\begin{vmatrix} 1 & x & x^2 & \ldots & x^{n-1} \\ 1 & 1 & 1 & \ldots & 1 \\ r_0 & r_1 & r_2 & \ldots & r_{n-1} \\ r_1 & r_2 & r_3 & \ldots & r_n \\ \dots & \dots & \dots & \dots & \dots \\ r_{n-3} & r_{n-2} & r_{n-1} & \ldots & r_{2n-4} \end{vmatrix} = \sum R_\lambda x^\lambda,\]
so ist
\[1 : \varrho : \varrho^2 : \ldots : \varrho^{n-1} = R_0 : R_1 : R_2 : \ldots : R_{n-1}. \tag{50.}\]

Dagegen verschwindet nach Formel \Go{de-q-F25-4-42}{(42.)} die Function
\[\sum(nr^2_{\lambda1}-(n-2)s_{\lambda1})x^\lambda\]
sowohl für \(x = \varrho\) wie für \(x = \varrho^{-1}\), aber (specielle Werthe der Invarianten ausgeschlossen) nicht für \(x = \varrho^\alpha\), falls \(\alpha\) von 1, \(-1\), 0 verschieden ist. Daher lässt sich \(\varrho+\varrho^{-1}\) durch die \(n\) Grössen \(s_{\lambda1}\) rational ausdrücken.

Aus den für die Transformation entwickelten Formeln kann man die in \Go{de-F25-s3}{§ 3} für die Multiplication und Division aufgestellten Formeln von neuem herleiten, entweder durch Zusammensetzung zweier supplementären Transformationen, oder viel einfacher mittelst der Bemerkung, dass die linke Seite der Relation \Go{de-q-F25-4-34}{(34.)} ungeändert bleibt, wenn man \(u\) mit \(v\) und \(\alpha\) mit \(\beta\) vertauscht. So gelangt man unmittelbar zu der Gleichung
\[\sum \varrho^{-\lambda\beta}\frac{\sigma(nv+u+\omega_{\lambda\alpha})}{\sigma(nv)\sigma(u+\omega_{\lambda\alpha})}e^{-\eta_{\lambda\alpha}nv} = \sum \varrho^{-\lambda\alpha}\frac{\sigma(nu+v+\omega_{\lambda\beta})}{\sigma(nu)\sigma(v+\omega_{\lambda\beta})}e^{-\eta_{\lambda\beta}nu}, \tag{51.}\]
aus der sich, indem man \(\alpha = 0,\penalty300  1,\penalty300  \ldots n-1\) setzt und die erhaltenen Gleichungen auflöst, die Formel \Go{de-q-F25-3-20}{(20.)} ergiebt. Speciell ist für \(v = u\)
\[\sum \varrho^{-\lambda\beta}\frac{\sigma((n+1)u+\omega_{\lambda\alpha})}{\sigma(u+\omega_{\lambda\alpha})}e^{-\eta_{\lambda\alpha}nu} = \sum \varrho^{-\lambda\alpha}\frac{\sigma((n+1)u+\omega_{\lambda\beta})}{\sigma(u+\omega_{\lambda\beta})}e^{-\eta_{\lambda\beta}nu} \tag{52.}\]
und für \(v = -u\) und Ersetzung von \(\beta\) durch \(-\beta\)\NFolio{F25}{67}
\[\sum \varrho^{\lambda\beta}\frac{\sigma((n-1)u-\omega_{\lambda\alpha})}{\sigma(u+\omega_{\lambda\alpha})}e^{\eta_{\lambda\alpha}nu} = -\sum \varrho^{\lambda\alpha}\frac{\sigma((n-1)u-\omega_{\lambda\beta})}{\sigma(u+\omega_{\lambda\beta})}e^{\eta_{\lambda\beta}nu}, \tag{53.}\]
also für \(\alpha = \beta\)
\[\sum \varrho^{\lambda\alpha}\frac{\sigma((n-1)u-\omega_{\lambda\alpha})}{\sigma(u+\omega_{\lambda\alpha})}e^{\eta_{\lambda\alpha}nu} = 0. \tag{54.}\]
Entwickelt man diese Gleichungen nach Potenzen von \(u\), so erhält man von neuem einige der bereits oben und in \Go{de-F25-s3}{§ 3} abgeleiteten Gleichungen, speciell die Relationen (\emph{Abel}, Précis etc. Introd. 6; \emph{Sylow}, Forhandlinger etc. Christiania 1864, S. 68; \emph{Kronecker}, l. c.)\FA{q-F25-4-55}
\[\sum \varrho^{-\lambda\beta}r_{\lambda\alpha} = \sum \varrho^{-\lambda\alpha}r_{\lambda\beta}, \tag{55.}\]
\[\FA{q-F25-4-56}\mathopen{}\sum \varrho^{\lambda\beta}r_{\lambda\alpha} = -\sum \varrho^{\lambda\alpha}r_{\lambda\beta}, \tag{56.}\]
\[\sum \varrho^{\lambda\alpha}r_{\lambda\alpha} = 0. \tag{57.}\]
Die Formeln \Go{de-q-F25-4-56}{(56.)} ergeben sich aus den Gleichungen \Go{de-q-F25-4-55}{(55.)}, indem man \(\beta\) durch \(-\beta\) und auf der rechten Seite \(\lambda\) durch \(-\lambda\) ersetzt. Ist
\[\sum \varrho^{\lambda\beta}r_{\lambda\alpha} = v_{\alpha\beta}, \quad \text{also} \quad \sum \varrho^{-\alpha\lambda}v_{\beta\lambda} = r_{\alpha\beta},\text{\Sic{f226}}\]
so ist
\[v_{\alpha\beta} = -v_{\beta\alpha}, \quad v_{-\alpha,-\beta} = -v_{\alpha\beta}.\]
Die Anzahl dieser Gleichungen ist, wie eine leichte Abzählung zeigt, \(\frac{3n^2+\varepsilon}{4}\), wo \(\varepsilon = 1\) oder 4 ist, je nachdem \(n\) ungerade oder gerade ist. Ebenso gross ist daher die Anzahl der Relationen \Go{de-q-F25-4-56}{(56.)}, verbunden mit den Gleichungen\FA{q-F25-4-58}
\[r_{-\alpha,-\beta} = -r_{\alpha\beta}. \tag{58.}\]
Die Anzahl der letzteren ist aber \(\frac{n^2+\varepsilon}{2}\). Daher ist die Anzahl der von einander unabhängigen Relationen \Go{de-q-F25-4-56}{(56.)}, die nicht mittelst der Gleichungen \Go{de-q-F25-4-58}{(58.)} aus einander hergeleitet werden können, \(\frac{n^2-\varepsilon}{4}\).

Ersetzt man in den Formeln \Go{de-q-F25-4-56}{(56.)} \(\omega\), \(\omega'\) durch \(-\omega'\), \(\omega\) (und \(\lambda\) durch \(-\lambda\)), so erhält man\FA{q-F25-4-59}
\[\sum \varrho^{-\beta\lambda}r_{\alpha\lambda} = -\sum \varrho^{-\alpha\lambda}r_{\beta\lambda}, \tag{59.}\]
weil \(\mathrm{r}(u,\penalty300  \omega,\penalty300  \omega') = \mathrm{r}(u,\penalty300  -\omega',\penalty300  \omega)\) ist. Doch sind diese Formeln lineare Combinationen der Gleichungen \Go{de-q-F25-4-56}{(56.)}, wie man leicht erkennt, indem man aus denselben zunächst durch Auflösung nach einer Grösse \(r_{\alpha\beta}\) die Relationen \Go{de-q-F25-3-26}{(26.)} herstellt, aus denen sich dann die Formeln \Go{de-q-F25-4-59}{(59.)} unmittelbar ergeben.

\NFolio{F25}{68}Den hier abgeleiteten Relationen zwischen den elliptischen Functionen und der Einheitswurzel \(\varrho\) liegt die Voraussetzung zu Grunde, dass die Ordinate der Grösse \(\tau\) positiv ist. Ist dieselbe negativ, so ist \(\varrho\) überall durch \(\varrho^{-1}\) zu ersetzen. Für alle nicht reellen Werthe von \(\tau\) bleiben also jene Formeln gültig, wenn \(\varrho\) statt durch die Gleichung \Go{de-q-F25-3-21}{(21.)} durch
\[\varrho = e^{\frac{4(\eta\omega'-\eta'\omega)}{n}} \tag{60.}\]
definirt wird.

Zürich, Juli 1881.

\selectlanguage{german}\frenchspacing
\UnitStart{F26}{1}{1883. Principale Transformation der Thetafunctionen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 95 (1883), pp.~264–296}
\NFolio{F26}{264}\ChapTitle{Ueber die principale Transformation der Thetafunctionen mehrerer Variabeln.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
In einer im Monatsbericht der Berliner Akademie vom October 1866 und nachher auch im 68. Bande dieses Journals abgedruckten Arbeit hat Herr \emph{Kronecker} das Problem behandelt, „die Bedingungen zu ermitteln, unter denen die von Herrn \emph{Weierstrass} mit \(\tau_{\alpha\beta}\) bezeichneten Parameter der Thetafunctionen transformirten Parametern \(\bar{\tau}_{\alpha\beta}\) gleich werden“. Mit Hülfe einer merkwürdigen Beziehung, welche er zwischen den Transformationen der Thetafunctionen und den „congruenten Transformationen bilinearer Formen“ gefunden hat, ist es ihm in seiner citirten Arbeit gelungen, die Parameter \(\tau_{\alpha\beta}\) durch \(\varrho\) Wurzeln einer Gleichung \(2\varrho\)\textsuperscript{ten} Grades auszudrücken, wobei er sich zunächst auf den Fall beschränkt, dass diese Gleichung lauter verschiedene Wurzeln hat. Nachdem er die Lösung der Aufgabe entwickelt hat, hebt er hervor, dass nicht alle daraus resultirenden Werthe der Parameter \(\tau_{\alpha\beta}\) die für die Convergenz der Thetareihen nothwendigen Bedingungen erfüllen; er hebt ferner hervor, dass, wenn die Gleichung gleiche Wurzeln enthält, die Grössen \(\tau\) theilweise unbestimmt bleiben, d. h. dass in diesem Falle gewisse Functionen von einer oder mehreren Variabeln existiren, die für \(\tau_{\alpha\beta}\) gesetzt der Aufgabe genügen. An diese Bemerkungen anknüpfend hat Herr \emph{Weber} (Annali di Mat. Ser. II, tom. 9, pag. 140) gezeigt, dass, falls die charakteristische Gleichung der gegebenen Transformation lauter einfache Wurzeln hat, ihr höchstens ein System von singulären Parametern entsprechen kann, das zugleich der Convergenzbedingung der Thetareihe genügt. Aber, fährt Herr \emph{Weber} fort, „es existirt, wie Beispiele zeigen, nicht immer ein solches Grössensystem“. Ich habe mir daher die Aufgabe gestellt, die nothwendigen und hinreichenden Bedingungen zu ermitteln, denen eine Transformation genügen muss, damit sie für gewisse Werthe der Parameter \(\tau_{\alpha\beta}\) eine \emph{„principale Transformation“} sein könne, d. h. eine solche Transformation, \NFolio{F26}{265}bei welcher die transformirten Parameter \(\bar{\tau}_{\alpha\beta}\) den ursprünglichen \(\tau_{\alpha\beta}\) gleich werden. Die Lösung ergiebt sich fast unmittelbar aus einer merkwürdigen Umformung der Beziehungen zwischen den ursprünglichen und den transformirten Parametern, die für den Fall von zwei Variabeln schon Herr \emph{Hermite} (Compt. Rend. tom. 40, pag. 785.) angegeben und allgemein Herr \emph{Laguerre} (Sur le calcul des systèmes linéaires, Journ. de l'éc. pol. cah. 42, pag. 215.) ausgeführt hat.

Nachdem ich in \Go{de-F26-s1}{§ 1} und \Go{de-F26-s2}{2} einige Hülfssätze aus der Algebra der bilinearen Formen und der Theorie der Thetafunctionen vorausgeschickt habe, entwickle ich in \Go{de-F26-s3}{§ 3} die charakteristischen Eigenschaften einer \emph{principalen} Transformation, und zeige dann in \Go{de-F26-s4}{§ 4} und \Go{de-F26-s5}{5}, wie man für eine den gefundenen Bedingungen genügende Transformation alle Systeme von Parametern finden kann, die den transformirten gleich werden. In den folgenden Paragraphen gebe ich lediglich weitere Ausführungen der vorhergehenden Entwicklung, und erläutere endlich die Theorie an einigen einfachen Beispielen.

\Head{\SecMark{F26-s1}{§ 1}§ 1.}
Sind \(c_{\alpha\beta}\) und \(c_{\beta\alpha}\) conjugirt complexe Grössen und ist \(c_{\alpha\alpha}\) reell, so lässt sich die bilineare Form
\[C = \sum_{\alpha,\beta}{}_1^n c_{\alpha\beta}x_\alpha y_\beta\]
in ähnlicher Weise behandeln, wie eine quadratische Form mit reellen Coefficienten. (\emph{Hermite}, d. J. Bd. 53, S. 183; \emph{Christoffel}, d. J. Bd. 63, S. 255.) Sind \(x_\alpha\) und \(y_\alpha\) conjugirt complexe Grössen, so ist der Werth der Form reell. Durch Substitutionen
\[x_\alpha = \sum\limits_{\varkappa} a_{\alpha\varkappa}x'_\varkappa, \quad y_\beta = \sum\limits_{\lambda} b_{\beta\lambda}y'_\lambda,\]
in denen \(a_{\alpha\beta}\) und \(b_{\alpha\beta}\) conjugirte Complexe sind, geht \(C\) in eine Form der neuen Variabeln über, in welcher wieder die conjugirten Coefficienten conjugirt complexe Grössen sind. Nennt man diese Form, falls die Substitutionsdeterminanten von Null verschieden sind, der Form \(C\) \emph{äquivalent}, so ist \(C\) einer Form von der Gestalt
\[G = \sum_{\alpha}{}_1^q x_\alpha y_\alpha-\sum_{\alpha}{}_{q+1}^r x_\alpha y_\alpha\]
äquivalent. In diese Normalform kann \(C\) auf unendlich viele Arten transformirt werden. Wie dies aber auch ausgeführt wird, so haben doch die \NFolio{F26}{266}beiden Zahlen \(q\) und \(r\) immer dieselben Werthe. Die Zahl \(r\) ist der \emph{Rang}\Fn{Wenn in einem System alle Determinanten \((r+1)\)\textsuperscript{ten} Grades verschwinden, die \(r\)\textsuperscript{ten} Grades aber nicht sämmtlich Null sind, so nenne ich \(r\) den Rang des Systems.} des Systems der Coefficienten von \(C\), das ich gleichfalls mit \(C\) bezeichne, die Zahl \(q\) heisst der \emph{Trägheitsindex} von \(C\). Damit zwei Formen äquivalent seien, ist es nothwendig und hinreichend, dass sie denselben Rang und Trägheitsindex haben. \(q\) und \(r\) sind also die einzigen Invarianten einer solchen Formenklasse.

Ich bediene mich im Folgenden der symbolischen Methoden für die Zusammensetzung linearer Systeme, die ich in meiner Arbeit \emph{\Go{de-F12}{Ueber lineare Substitutionen und bilineare Formen}} (dieses Journal Bd. 84, Seite 1) entwickelt habe, und werde diese Arbeit mit L. citiren. Ist \(A\) irgend eine Form oder ein System, so bezeichne ich mit \(A_0\) die Form oder das System, das aus \(A\) entsteht, indem man jeden Coefficienten durch den conjugirt complexen Werth ersetzt. Ebenso bezeichne ich, wenn \(m\) irgend eine Grösse ist, mit \(m_0\) oder \(m^{(0)}\) die conjugirt complexe Grösse. Dann ist die oben betrachtete Form \(C\) durch die Gleichung \(C_0 = C'\) oder \(C'_0 = C\) definirt, d. h. die conjugirt complexe Form ist zugleich die conjugirte Form; und durch eine Substitution mit dem Coefficientensystem \(R\) und die conjugirt complexe geht aus \(C\) die Form \(R'_0CR\) hervor. Ist \(R'_0CR = G\) die Normalform, deren Coefficienten reell sind, so ergiebt sich durch Vertauschung von \(i\) mit \(-i\) \(R'C_0R_0 = G\). Daher sind \(C\) und \(C_0\) beide der Form \(G\), also auch unter einander äquivalent. Ist \(r = n\), also die Determinante von \(C\) nicht Null, so ist \(C^{-1} = C_0'^{(-1)}C'_0C^{-1}\), also sind \(C^{-1}\) und \(C'_0 = C\) äquivalent. Demnach hat \(C^{-1}\) denselben Trägheitsindex, wie \(C\). Eine Form, die für conjugirt complexe Werthe der entsprechenden Variabeln nicht verschwinden kann, ohne dass die Veränderlichen sämmtlich Null sind, heisst eine \emph{definite Form}, eine \emph{positive}, wenn sie beständig positiv, eine \emph{negative}, wenn sie beständig negativ ist. Damit \(C\) eine positive Form sei, ist es nothwendig und hinreichend, dass \(q = r = n\) ist. Sie kann dann in
\[E = \sum_{\alpha}{}_1^n x_\alpha y_\alpha\]
transformirt werden, und die reciproke Form \(C^{-1}\) ist ebenfalls eine positive Form. Ist \(c_{\alpha\beta} = c_{\beta\alpha}\) reell, und ist \(\sum c_{\alpha\beta}z_\alpha z_\beta\) eine positive quadratische Form mit reellen Variabeln, so ist auch \(\sum c_{\alpha\beta}x_\alpha y_\beta\) eine positive Form im obigen Sinne. Ist \(c_{\alpha\beta} = -c_{\beta\alpha}\) rein imaginär, also \(c_{\alpha\alpha} = 0\), so ist der Rang \(r\) eine gerade Zahl, und es ist \(2q = r\). Denn da die beiden Formen \(C\) und \(C_0 = -C\) \NFolio{F26}{267}äquivalent sind, so ist auch die Normalform \(G\) von \(C\) äquivalent \(-G\). Beide haben also denselben Trägheitsindex \(q = r-q\).

Von besonderer Wichtigkeit sind die conjugirt complexen Substitutionen, welche die Form \(E\) in sich selbst transformiren, also der Gleichung \(R'_0ER = E\) oder
\[R'_0R = E \tag{1.}\]
genügen. Ist \(R\) reell, so ist sie eine orthogonale Substitution. Von einer solchen habe ich (L. \Go{de-F12-s12}{§ 12}) gezeigt, dass die Wurzeln ihrer charakteristischen Gleichung alle dem absoluten Betrage nach gleich 1 sind, und dass ihre charakteristische Determinante in lauter lineare Elementartheiler zerfällt. (Vgl. \emph{Stickelberger}, Ueber reelle orthogonale Substitutionen, Programm der polyt. Schule Zürich, 1877.) Der dort angegebene Beweis lässt sich aber ohne die mindeste Abänderung auf das hier betrachtete allgemeinere System \(R\) übertragen, und man erkennt so, dass die charakteristische Function von \(R\) die nämlichen Eigenschaften wie die einer reellen orthogonalen Substitution hat. Ist allgemeiner \(C\) eine positive Form, so kann sie in \(E\) transformirt werden, es kann also ein System \(K\) gefunden werden, das der Gleichung \(C = K'_0EK = K'_0K\) genügt. Ist \(S\) eine Substitution, die \(C\) in sich selbst transformirt, ist also \(S'_0CS = C\), so ist \(S'_0K'_0KS = K'_0K\), oder wenn man \(KSK^{-1} = R\), also \(K_0'^{(-1)}S'_0K'_0 = R'_0\) setzt, \(R'_0R = E\). Da \(R\) und \(S\) ähnlich sind, so stimmen ihre charakteristischen Determinanten in den Elementartheilern überein. So ergiebt sich der für die folgende Untersuchung fundamentale Satz:

I. \emph{Wenn eine Substitution nebst der conjugirt complexen Substitution eine positive Form, in welcher die conjugirten Coefficienten conjugirt complexe Grössen sind, in sich selbst transformirt, so zerfällt ihre charakteristische Determinante in lauter lineare Elementartheiler und verschwindet nur für Werthe vom absoluten Betrage 1.}

Zum Schluss entwickle ich noch einen Hülfssatz über Schaaren bilinearer Formen, den ich im Folgenden gebrauche (Vgl. \emph{Stickelberger} l. c. \Go{de-F26-s7}{§ 7}):

II. \emph{Verschwindet die Determinante der Formenschaar}
\[A+rB = \sum_{\varkappa,\lambda}{}_1^n(a_{\varkappa\lambda}+rb_{\varkappa\lambda})x_\varkappa y_\lambda\]
\emph{für \(r = 0\) genau von der \(m\)\textsuperscript{ten} Ordnung, und sind die dieser Wurzel entsprechenden Elementartheiler alle vom ersten Grade, sind ferner}
\[x_{\alpha1}, \ldots x_{\alpha n} \quad \text{\emph{und}} \quad y_{\alpha1}, \ldots y_{\alpha n} \qquad (\alpha = 1, 2, \ldots m)\]
\emph{\(m\) unabhängige Lösungen der beiden Systeme linearer Gleichungen}\NFolio{F26}{268}
\[\frac{\partial A}{\partial y_\lambda} = 0 \quad \text{\emph{und}} \quad \frac{\partial A}{\partial x_\lambda} = 0, \qquad (\lambda = 1, 2, \ldots n)\]
\emph{und ist}
\[B_{\alpha\beta} = \sum\limits_{\varkappa,\lambda} b_{\varkappa\lambda}x_{\alpha\varkappa}y_{\beta\lambda},\]
\emph{so ist die Determinante \(m\)\textsuperscript{ten} Grades \(|B_{\alpha\beta}|\) von Null verschieden.}

Beim Beweise will ich mich auf den Fall beschränken, den ich allein im Folgenden brauche, wo die Determinante \(n\)\textsuperscript{ten} Grades \(|A+rB|\) nicht identisch verschwindet. Zufolge der Voraussetzung über ihre für \(r = 0\) verschwindenden Elementartheiler ist der Rang von \(A\) gleich \(n-m\), und daher hat jedes der beiden obigen Gleichungssysteme genau \(m\) unabhängige Lösungen. Man wähle nun die Grössen \(x_{\alpha\lambda}\) und \(y_{\alpha\lambda}\) für \(\alpha = m+1, \ldots n\) so, dass die Determinanten \(n\)\textsuperscript{ten} Grades \(|x_{\varkappa\lambda}|\) und \(|y_{\varkappa\lambda}|\) nicht verschwinden, und transformire \(A+rB\) durch die Substitutionen
\[x_\varkappa = \sum_{\mu}{}_1^n x_{\mu\varkappa}X_\mu, \quad y_\lambda = \sum_{\nu}{}_1^n y_{\nu\lambda}Y_\nu\]
in \(\sum\limits_{\mu,\nu}(A_{\mu\nu}+rB_{\mu\nu})X_\mu Y_\nu\). Dann ist
\[A_{\mu\nu} = \sum\limits_{\varkappa,\lambda} a_{\varkappa\lambda}x_{\mu\varkappa}y_{\nu\lambda} = \sum\limits_{\varkappa} x_{\mu\varkappa}(\sum\limits_{\lambda} a_{\varkappa\lambda}y_{\nu\lambda}) = \sum\limits_{\lambda} y_{\nu\lambda}(\sum\limits_{\varkappa} a_{\varkappa\lambda}x_{\mu\varkappa}),\]
und mithin ist \(A_{\mu\nu} = 0\), falls eine der beiden Zahlen \(\mu\) oder \(\nu \leq m\) ist. Daher enthalten alle Elemente der \(m\) ersten Colonnen der Determinante \(|A_{\mu\nu}+rB_{\mu\nu}|\) den Factor \(r\), und sie selbst den Factor \(r^m\), und der andere Factor reducirt sich für \(r = 0\) auf das Product der beiden Determinanten \(|B_{\alpha\beta}| \ldotp |A_{\gamma\delta}|\) \((\alpha,\penalty300  \beta = 1,\penalty300  \ldots m; \gamma,\penalty300  \delta = m+1,\penalty300  \ldots n)\). Die Determinante der transformirten Formenschaar ist aber gleich dem Producte der beiden Substitutionsdeterminanten in die Determinante der ursprünglichen Schaar. In dieser aber ist, da sie für \(r = 0\) genau von der \(m\)\textsuperscript{ten} Ordnung verschwindet, der Coefficient von \(r^m\) von Null verschieden, und mithin kann die Determinante \(|B_{\alpha\beta}|\) nicht verschwinden.

\Head{\SecMark{F26-s2}{§ 2}§ 2.}
Ist \(G(u_1,\penalty300  \ldots u_\varrho,\penalty300  n_1,\penalty300  \ldots n_\varrho)\) eine ganze Function zweiten Grades von \(2\varrho\) Variabeln, und setzt man für \(n_1, \ldots n_\varrho\) alle Systeme ganzer Zahlen von \(-\infty\) bis \(+\infty\), so ist
\[\Theta(u_1, \ldots u_\varrho) = \sum e^{G(u_1, \ldots u_\varrho, n_1, \ldots n_\varrho)}\]
die allgemeinste Thetafunction von \(\varrho\) Variabeln. (Vgl. \emph{Schottky}, Abriss einer Theorie der \emph{Abel}schen Functionen von drei Variabeln.) Damit die Reihe convergent sei, ist nothwendig und hinreichend, dass, falls
\[G = i\pi\sum\limits_{\alpha,\beta} \tau_{\alpha\beta}n_\alpha n_\beta+i\pi\sum\limits_{\alpha,\beta} \sigma_{\alpha\beta}n_\alpha u_\beta+\cdots\] \NFolio{F26}{269}und \(\tau_{\alpha\beta} = \varphi_{\alpha\beta}+i\psi_{\alpha\beta}\) ist, die Form \(\Psi = \sum \psi_{\alpha\beta}n_\alpha n_\beta\) eine positive Form ist\Fn{Nach einem Satze des Herrn \emph{Weierstrass} (Berliner Monatsberichte 1858) verschwindet die Determinante \(|\varphi_{\alpha\beta}+r\psi_{\alpha\beta}|\) nur für reelle Werthe von \(r\), ist also für \(r = i\) von Null verschieden.}. Ist ferner die Determinante \(\varrho\)\textsuperscript{ten} Grades \(|\sigma_{\alpha\beta}| = 0\), so wird die Function, abgesehen von einem Exponentialfactor \(e^{g(u_1, \ldots u_\varrho)}\) aus einer allgemeineren Thetafunction erhalten, indem man für deren Variabeln lineare Functionen von \(\varrho\) anderen Variabeln mit verschwindender Determinante setzt. Ich nehme daher an, dass diese Determinante von Null verschieden ist. Die den Variabeln \(u_1, \ldots u_\varrho\) entsprechenden \(2\varrho\) Systeme simultaner halber Perioden \(\omega_{1\beta}, \ldots \omega_{\varrho\beta}\) \((\beta = 1, \ldots 2\varrho)\) der Function \(\Theta\) sind aus den linearen Gleichungen\FA{q-F26-2-1}
\[\sum\limits_{\lambda} \sigma_{\alpha\lambda}\omega_{\lambda\beta} = \varepsilon_{\alpha\beta}, \qquad (\alpha, \beta = 1, \ldots \varrho) \tag{1.}\]
\[\FA{q-F26-2-2}\mathopen{}\sum\limits_{\lambda} \omega_{\alpha\lambda}\tau_{\lambda\beta} = \omega_{\alpha,\varrho+\beta} \tag{2.}\]
zu berechnen, wo \(\varepsilon_{\alpha\beta} = 1\) oder 0 ist, je nachdem \(\alpha\) und \(\beta\) gleich oder verschieden sind. Aus den Gleichungen
\[\tau_{\alpha\beta} = \tau_{\beta\alpha} \tag{3.}\]
ergeben sich zwischen diesen Perioden die Relationen\FA{q-F26-2-4}
\[\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega_{\beta\lambda}) = 0. \tag{4.}\]
Da \(|\sigma_{\alpha\beta}|\) von Null verschieden ist, so ist es nach \Go{de-q-F26-2-1}{(1.)} auch \(|\omega_{\alpha\beta}|\). Um die Convergenzbedingung der Thetareihe durch die Perioden auszudrücken, setze ich
\[\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega^{(0)}_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\beta\lambda}) = -2ic_{\alpha\beta}, \tag{5.}\]
also \(c^{(0)}_{\alpha\beta} = c_{\beta\alpha}\). Sind \(x_1, \ldots x_\varrho\) complexe Variabeln und ist
\[\omega_\lambda = \sum\limits_{\alpha} x_\alpha\omega_{\alpha\lambda},\]
so ist nach \Go{de-q-F26-2-2}{(2.)}
\[\omega_{\varrho+\lambda} = \sum\limits_{\varkappa} \omega_\varkappa\tau_{\varkappa\lambda}, \quad \omega^{(0)}_{\varrho+\lambda} = \sum\limits_{\varkappa} \omega^{(0)}_\varkappa\tau^{(0)}_{\varkappa\lambda}\]
und mithin
\[\begin{gathered} -2i\sum\limits_{\alpha,\beta} c_{\alpha\beta}x_\alpha x^{(0)}_\beta = \sum\limits_{\lambda}(\omega_\lambda\omega^{(0)}_{\varrho+\lambda}-\omega_{\varrho+\lambda}\omega^{(0)}_\lambda) = \sum\limits_{\varkappa,\lambda}(\omega_\lambda\omega^{(0)}_\varkappa\tau^{(0)}_{\varkappa\lambda}-\omega^{(0)}_\lambda\omega_\varkappa\tau_{\varkappa\lambda}) \\ = \sum\limits_{\varkappa,\lambda}(\tau^{(0)}_{\varkappa\lambda}-\tau_{\varkappa\lambda})\omega_\varkappa\omega^{(0)}_\lambda, \end{gathered}\]
also\FA{q-F26-2-6}
\[\sum\limits_{\alpha,\beta} c_{\alpha\beta}x_\alpha x^{(0)}_\beta = \sum\limits_{\varkappa,\lambda} \psi_{\varkappa\lambda}\omega_\varkappa\omega^{(0)}_\lambda, \tag{6.}\]
und mithin ist die Form \(C = \sum c_{\alpha\beta}x_\alpha y_\beta\), in der \(c_{\alpha\beta}\) und \(c_{\beta\alpha}\) conjugirt complexe Grössen sind, eine positive Form.

\NFolio{F26}{270}Ist umgekehrt ein System von \(2\varrho\)\Sic{f227} Grössen \(\omega_{\alpha\beta}\) gegeben, das den Gleichungen \Go{de-q-F26-2-4}{(4.)} genügt, und für das \(C\) eine positive Form ist, so lässt sich eine convergente Thetareihe bilden, welche diese Grössen zu halben Perioden hat. Zunächst ist die Determinante \(\varrho\)\textsuperscript{ten} Grades \(|\omega_{\alpha\beta}|\) von Null verschieden. Denn sonst könnte man den Variabeln \(x_\alpha\) Werthe beilegen, die nicht sämmtlich verschwinden, für die aber die \(\varrho\) linearen Functionen \(\omega_\lambda\) \((\lambda = 1, \ldots \varrho)\) alle Null wären. Dann wäre auch \(\omega^{(0)}_\lambda = 0\), und folglich würde
\[C = \frac{i}{2}\sum\limits_{\lambda}(\omega_\lambda\omega^{(0)}_{\varrho+\lambda}-\omega_{\varrho+\lambda}\omega^{(0)}_\lambda)\]
verschwinden, wider die Voraussetzung. Daher kann man aus den Gleichungen \Go{de-q-F26-2-1}{(1.)} und \Go{de-q-F26-2-2}{(2.)} die Grössen \(\sigma_{\alpha\beta}\) und \(\tau_{\alpha\beta}\) berechnen. Setzt man dann in \Go{de-q-F26-2-4}{(4.)} für \(\omega_{\alpha,\varrho+\lambda}\) seinen Werth aus \Go{de-q-F26-2-2}{(2.)} ein, so erhält man
\[\sum\limits_{\varkappa,\lambda} \omega_{\alpha\varkappa}\omega_{\beta\lambda}(\tau_{\lambda\varkappa}-\tau_{\varkappa\lambda}) = 0,\]
und mithin, weil \(|\omega_{\alpha\beta}|\) von Null verschieden ist, \(\tau_{\lambda\varkappa} = \tau_{\varkappa\lambda}\). Da ferner \(\omega_1, \ldots \omega_\varrho\) \(\varrho\) von einander unabhängige Variabeln sind, so ist nach \Go{de-q-F26-2-6}{(6.)} die bilineare Form \(\sum \psi_{\varkappa\lambda}\omega_\varkappa\omega^{(0)}_\lambda\) mit conjugirt complexen Variabeln eine positive Form, also auch die quadratische Form \(\sum \psi_{\varkappa\lambda}n_\varkappa n_\lambda\) mit reellen Variabeln. Die nothwendige und hinreichende Bedingung für die Convergenz der Thetareihe besteht daher darin, dass \(C\) eine positive Form ist. In dieser für die Transformationstheorie besonders bequemen Gestalt ist sie schon von \emph{Riemann} (\emph{Abel}sche Functionen § 21) angegeben worden. (Vgl. auch \emph{Schläfli}, dieses Journal Bd. 76, S. 155, sowie den dieses Journal Bd. 94, S. 9 citirten Satz des Herrn \emph{Weierstrass}) Durch conjugirt complexe Substitutionen kann die Form \(C\) in \(E = \sum x_\alpha y_\alpha\) transformirt werden, in der \(c_{\alpha\beta} = \varepsilon_{\alpha\beta}\) ist. Eine lineare Transformation der Variabeln \(x_\alpha\) kann aber durch die contragrediente Transformation der Variabeln \(u_\alpha\) ersetzt werden. Da durch eine solche die Thetafunction wieder in eine Thetafunction übergeführt wird, so gilt der Satz:

III. \emph{Die Variabeln einer Thetafunction kann man so wählen, dass zwischen ihren Perioden nicht nur die Gleichungen} \Go{de-q-F26-2-4}{(4.)}, \emph{sondern auch die Relationen}
\[\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega^{(0)}_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\beta\lambda}) = -2i\varepsilon_{\alpha\beta} \tag{7.}\]
\emph{bestehen.}

\Head{\SecMark{F26-s3}{§ 3}§ 3.}
Die Relationen zwischen den Parametern \(\tau_{\alpha\beta}\) und \(\bar{\tau}_{\alpha\beta}\) zweier Thetafunctionen, deren zweite durch eine Transformation \(n\)\textsuperscript{ter} Ordnung aus der ersten entsteht, ergeben sich durch Elimination der \(\varrho^2\) Grössen \(\mu_{\alpha\beta}\) aus den \NFolio{F26}{271}Gleichungen\FA{q-F26-3-1}
\[a_{\alpha\beta}+\sum\limits_{\lambda} \tau_{\alpha\lambda}a_{\varrho+\lambda,\beta} = \mu_{\alpha\beta}, \quad a_{\alpha,\varrho+\beta}+\sum\limits_{\lambda} \tau_{\alpha\lambda}a_{\varrho+\lambda,\varrho+\beta} = \sum\limits_{\lambda} \mu_{\alpha\lambda}\bar{\tau}_{\lambda\beta}. \tag{1.}\]
Zwischen den in diese Relationen eingehenden ganzen Zahlen \(a_{\alpha\beta}\) bestehen die Beziehungen\FA{q-F26-3-2}
\[\sum\limits_{\lambda}(a_{\lambda\alpha}a_{\varrho+\lambda,\beta}-a_{\varrho+\lambda,\alpha}a_{\lambda\beta}) = ni_{\alpha\beta}, \quad \sum\limits_{\lambda}(a_{\alpha\lambda}a_{\beta,\varrho+\lambda}-a_{\alpha,\varrho+\lambda}a_{\beta\lambda}) = ni_{\alpha\beta}, \tag{2.}\]
wo \(i_{\alpha\beta} = +1\) oder \(-1\) ist, je nachdem \(\beta-\alpha = +\varrho\) oder \(-\varrho\) ist, und in jedem andern Falle \(i_{\alpha\beta} = 0\) ist. Ist \(J\) das System der \(4\varrho^2\) Grössen \(i_{\alpha\beta}\), so ist (vgl. d. J. Bd. 89, S. 40.)
\[J^2 = -E, \quad J^{-1} = J' = -J. \tag{3.}\]
Ist \(A\) das System der \(4\varrho^2\) Zahlen \(a_{\alpha\beta}\), so nenne ich die Transformation, durch welche die Parameter \(\tau_{\alpha\beta}\) in \(\bar{\tau}_{\alpha\beta}\) übergehen, der Kürze halber die Transformation \(A\). Die Formeln \Go{de-q-F26-3-2}{(2.)} können dann in\FA{q-F26-3-4}
\[A'JA = nJ, \quad AJA' = nJ \tag{4.}\]
zusammengefasst werden.

Sei nun in leicht verständlicher Bezeichnung (vgl. \emph{Laguerre} l. c.)
\[A = \begin{pmatrix} \Alpha & \Beta \\ \Gamma & \Delta \end{pmatrix}, \quad E = \begin{pmatrix} \Epsilon & 0 \\ 0 & \Epsilon \end{pmatrix}, \quad J = \begin{pmatrix} 0 & \Epsilon \\ \Epsilon & 0 \end{pmatrix},\text{\Sic{f228}}\]
wo die grossen griechischen Buchstaben Systeme von \(\varrho^2\) Grössen bezeichnen, nämlich \(\Epsilon\) die Grössen \(\varepsilon_{\alpha\beta}\), die gleich 1 oder 0 sind, je nachdem \(\alpha = \beta\) ist oder nicht, \(\Alpha\) die Grössen \(a_{\alpha\beta}\) \((\alpha,\penalty300  \beta = 1,\penalty300  2,\penalty300  \ldots \varrho)\), \(\Beta\) die Grössen \(a_{\alpha,\varrho+\beta}\) u. s. w., und wo 0 ein System von \(\varrho^2\) verschwindenden Elementen ist. Die Systeme \(\Alpha\), \(\Beta\), \(\Gamma\), \(\Delta\) nenne ich der Reihe nach den 1., 2., 3., 4. Quadranten des Systems \(A\). Da
\[A' =
\]
ist, so folgen aus \Go{de-q-F26-3-4}{(4.)} die Relationen\FA{q-F26-3-5}
\[\left\{\begin{array}{ll} \Alpha'\Gamma-\Gamma'\Alpha = 0, & \Alpha\Beta'-\Beta\Alpha' = 0, \\ \Beta'\Delta-\Delta'\Beta = 0, & \Gamma\Delta'-\Delta\Gamma' = 0, \\ \Alpha'\Delta-\Gamma'\Beta = n\Epsilon, & \Alpha\Delta'-\Beta\Gamma' = n\Epsilon, \\ \Delta'\Alpha-\Beta'\Gamma = n\Epsilon, & \Delta\Alpha'-\Gamma\Beta' = n\Epsilon. \end{array}\right. \tag{5.}\]
Sind \(\Mu\), \(\Tau\) und \(\bar{\Tau}\) die Systeme der Grössen \(\mu_{\alpha\beta}\), \(\tau_{\alpha\beta}\) und \(\bar{\tau}_{\alpha\beta}\), so ist den Gleichungen \Go{de-q-F26-3-1}{(1.)} zufolge\FA{q-F26-3-6}
\[\Alpha+\Tau\Gamma = \Mu, \quad \Beta+\Tau\Delta = \Mu\bar{\Tau}. \tag{6.}\] \NFolio{F26}{272}Durch Vertauschung von \(i\) mit \(-i\) ergiebt sich daraus
\[\Alpha+\Tau_0\Gamma = \Mu_0, \quad \Beta+\Tau_0\Delta = \Mu_0\bar{\Tau}_0,\]
und mithin ist
\[%
,\]
oder wenn man
\[P = %
\]
setzt,\FA{q-F26-3-7}
\[PA = M\bar{P}. \tag{7.}\]
Ist \(M\) ein (zerlegbares) System, in welchem der zweite und dritte Quadrant verschwinden, so ersetzt diese Gleichung die Beziehungen \Go{de-q-F26-3-1}{(1.)} zwischen den Parametern \(\tau_{\alpha\beta}\) und \(\bar{\tau}_{\alpha\beta}\) vollständig. Ist
\[\Tau = \Phi+i\Psi,\]
so ist
\[%
,\]
und mithin kann, da \(\Psi\) eine positive Form ist, die Determinante von \(P\) nicht verschwinden. Nach \Go{de-q-F26-3-7}{(7.)} ist daher die Determinante von \(M\), also auch die von \(\Mu\) von Null verschieden. Aus den Gleichungen \Go{de-q-F26-3-6}{(6.)} und den Relationen\FA{q-F26-3-8}
\[\Delta'-\bar{\Tau}\Gamma' = n\Mu^{-1}, \quad -\Beta'+\bar{\Tau}\Alpha' = n\Mu^{-1}\Tau, \tag{8.}\]
die sich mit Hülfe der Formeln \Go{de-q-F26-3-5}{(5.)} aus ihnen ableiten lassen, folgt daher, dass sich jedes der beiden Parametersysteme \(\tau_{\alpha\beta}\) und \(\bar{\tau}_{\alpha\beta}\) durch das andere rational ausdrücken lässt.

Aus \Go{de-q-F26-3-6}{(6.)} ergiebt sich durch den Uebergang zu den conjugirten und conjugirt complexen Systemen, weil das System \(\Tau\) symmetrisch ist,
\[\Alpha'+\Gamma'\Tau_0 = \Mu'_0, \quad \Beta'+\Delta'\Tau_0 = \bar{\Tau}_0\Mu'_0,\]
und mithin ist
\[\begin{aligned} \Mu(\bar{\Tau}-\bar{\Tau}_0)\Mu'_0 &= (\Mu\bar{\Tau})\Mu'_0-\Mu(\bar{\Tau}_0\Mu'_0) = (\Beta+\Tau\Delta)(\Alpha'+\Gamma'\Tau_0)-(\Alpha+\Tau\Gamma)(\Beta'+\Delta'\Tau_0) \\ &= (\Beta\Alpha'-\Alpha\Beta')+\Tau(\Delta\Alpha'-\Gamma\Beta')+(\Beta\Gamma'-\Alpha\Delta')\Tau_0+\Tau(\Delta\Gamma'-\Gamma\Delta')\Tau_0 = n(\Tau-\Tau_0) \end{aligned}\]
oder\FA{q-F26-3-9}
\[\Mu\bar{\Psi}\Mu'_0 = n\Psi. \tag{9.}\]

Haben die Parameter \(\tau_{\alpha\beta}\) solche speciellen Werthe, dass \(\tau_{\alpha\beta} = \bar{\tau}_{\alpha\beta}\) ist, so heisst die Transformation \(A\) eine \emph{principale Transformation}\Fn{Vergl. oben S. 264} und \(\Tau\) ein \emph{singuläres Parametersystem.}

\NFolio{F26}{273}In diesem Falle wird der Gleichung
\[\Mu\Psi\Mu'_0 = n\Psi \tag{10.}\]
zufolge die positive Form \(\Psi\) durch die Substitution \(\frac{1}{\sqrt{n}}\Mu\) und die conjugirt complexe in sich selbst transformirt. Daher zerfällt nach Satz I. die Determinante \(|\Mu-r\Epsilon|\) in lauter lineare Elementartheiler und verschwindet nur für Werthe, deren absoluter Betrag gleich \(\sqrt{n}\) ist. Dasselbe gilt von der conjugirt complexen Function \(|\Mu_0-r\Epsilon|\), also auch von der Determinante des Systems
\[M-rE = \begin{pmatrix} \Mu-r\Epsilon & 0 \\ 0 & \Mu_0-r\Epsilon \end{pmatrix},\]
weil die Elementartheiler einer zerlegbaren Determinante die der einzelnen Theile zusammengenommen sind (L. \Go{de-F12-s6}{§ 6}, \Go{de-F12-s2}{2}; vgl. auch dieses Journal Bd. 86, S. 164). Nun ist aber nach \Go{de-q-F26-3-7}{(7.)}, falls \(\Tau = \bar{\Tau}\), also \(P = \bar{P}\) ist,\FA{q-F26-3-11}
\[A-rE = P^{-1}(M-rE)P. \tag{11.}\]
Daher sind die Systeme \(A\) und \(M\) ähnlich, und folglich stimmt die Determinante
\[\varphi(r) = |A-rE| \tag{12.}\]
mit \(|M-rE|\) in den Elementartheilern überein. Daraus folgt:

IV. \emph{Wenn eine Transformation für ein bestimmtes Werthsystem der Parameter eine principale Transformation wird, so zerfällt ihre charakteristische Determinante in lauter lineare Elementartheiler und verschwindet nur für Werthe, deren absoluter Betrag gleich der Quadratwurzel aus dem Transformationsgrade ist.}

Hat also die Gleichung \(\varphi(r) = 0\) reelle Wurzeln, so müssen dieselben gleich \(\pm\sqrt{n}\) sein. Ist ferner \(m\) eine complexe Wurzel, so ist, da die Coefficienten von \(\varphi(r)\) reell sind, \(m_0 = \frac{n}{m}\) die conjugirt complexe Wurzel. Das Product dieser beiden Wurzeln ist die positive Zahl \(n\). Das Product aller Wurzeln der Gleichung \(\varphi(r) = 0\) ist \(|A| = n^\varrho\) (dieses Journal Bd. 89, S. 41), also positiv, und mithin ist auch das Product ihrer negativen reellen Wurzeln positiv. Folglich ist die Ordnung der Wurzel \(-\sqrt{n}\) eine gerade Zahl, und da der Grad von \(\varphi(r)\) gleich \(2\varrho\), also gerade ist, so muss auch die Ordnung der Wurzel \(+\sqrt{n}\) eine gerade Zahl sein. Sind also die Wurzeln der Gleichung \(\varphi(r) = 0\) alle unter einander verschieden, so kann keine von ihnen reell sein.

\NFolio{F26}{274}\Head{\SecMark{F26-s4}{§ 4}§ 4.}
Ehe ich dazu übergehe zu zeigen, dass die oben als nothwendig erkannten Bedingungen der principalen Transformation auch hinreichend sind, will ich die durch die Gleichungen\FA{q-F26-4-1}
\[a_{\alpha\beta}+\sum\limits_{\lambda} \tau_{\alpha\lambda}a_{\varrho+\lambda,\beta} = \mu_{\alpha\beta}, \quad a_{\alpha,\varrho+\beta}+\sum\limits_{\lambda} \tau_{\alpha\lambda}a_{\varrho+\lambda,\varrho+\beta} = \sum\limits_{\lambda} \mu_{\alpha\lambda}\tau_{\lambda\beta} \tag{1.}\]
bestimmte Beziehung zwischen den beiden Systemen \(A\) und \(\Tau\) genauer untersuchen. Seien \(m\) und \(m'\) zwei (verschiedene oder gleiche) Wurzeln der Gleichung \(\varphi(r) = 0\), und \(\omega_\lambda\) und \(\omega'_\lambda\) \((\lambda = 1,\penalty300  2,\penalty300  \ldots 2\varrho)\) Lösungen der beiden Systeme linearer Gleichungen\FA{q-F26-4-2}
\[\sum_{\lambda}{}_1^{2\varrho} \omega_\lambda a_{\lambda\beta} = m\omega_\beta \qquad (\beta = 1, 2, \ldots 2\varrho) \tag{2.}\]
und
\[\sum_{\lambda}{}_1^{2\varrho} \omega'_\lambda a_{\lambda\beta} = m'\omega'_\beta.\]
Dann ist
\[\begin{gathered} mm'\sum\limits_{\beta}(\omega_\beta\omega'_{\varrho+\beta}-\omega_{\varrho+\beta}\omega'_\beta) = \sum_{\lambda,\mu}{}_1^{2\varrho} \omega_\lambda\omega'_\mu(\sum\limits_{\beta} a_{\lambda\beta}a_{\mu,\varrho+\beta}-a_{\lambda,\varrho+\beta}a_{\mu\beta}) \\ = n\sum\limits_{\lambda}(\omega_\lambda\omega'_{\varrho+\lambda}-\omega_{\varrho+\lambda}\omega'_\lambda), \end{gathered}\]
und daher entweder \(mm' = n\) oder
\[\sum\limits_{\lambda}(\omega_\lambda\omega'_{\varrho+\lambda}-\omega_{\varrho+\lambda}\omega'_\lambda) = 0 \qquad (mm' \neq n). \tag{3.}\]
Da nach \Go{de-q-F26-4-2}{(2.)} auch \(\sum\limits_{\lambda} \omega^{(0)}_\lambda a_{\lambda\beta} = m_0\omega^{(0)}_\beta\) und da \(mm_0 = n\) ist, so ist folglich auch\FA{q-F26-4-3s}
\[\sum\limits_{\lambda}(\omega^{(0)}_\lambda\omega'_{\varrho+\lambda}-\omega^{(0)}_{\varrho+\lambda}\omega'_\lambda) = 0 \qquad (m' \neq m). \tag{3*.}\]
Ferner ist
\[m\sum\limits_{\beta}(a_{\alpha\beta}\omega_{\varrho+\beta}-a_{\alpha,\varrho+\beta}\omega_\beta) = \sum_{\lambda}{}_1^{2\varrho} \omega_\lambda(\sum_{\beta}{}_1^{\varrho} a_{\alpha\beta}a_{\lambda,\varrho+\beta}-a_{\alpha,\varrho+\beta}a_{\lambda\beta}),\]
also \(n\omega_{\varrho+\alpha}\), wenn \(\alpha \leq \varrho\), und \(-n\omega_{\alpha-\varrho}\), wenn \(\alpha > \varrho\) ist. Mithin ist, da \(mm_0 = n\) ist,
\[\sum\limits_{\lambda}(a_{\alpha\lambda}\omega_{\varrho+\lambda}-a_{\alpha,\varrho+\lambda}\omega_\lambda) = m_0\omega_{\varrho+\alpha}, \quad \sum\limits_{\lambda}(a_{\varrho+\alpha,\lambda}\omega_{\varrho+\lambda}-a_{\varrho+\alpha,\varrho+\lambda}\omega_\lambda) = -m_0\omega_\alpha. \tag{4.}\]
Multiplicirt man also die Gleichungen \Go{de-q-F26-4-1}{(1.)} mit \(\omega_{\varrho+\beta}\) und \(-\omega_\beta\) und addirt sie, so erhält man
\[m_0(\omega_{\varrho+\alpha}-\sum\limits_{\lambda} \omega_\lambda\tau_{\alpha\lambda}) = \sum\limits_{\beta} \mu_{\alpha\beta}\omega_{\varrho+\beta}-\sum\limits_{\beta,\lambda} \omega_\beta\tau_{\lambda\beta}\mu_{\alpha\lambda},\]
oder wenn man in der letzten Summe \(\beta\) und \(\lambda\) vertauscht und\FA{q-F26-4-5}
\[\sum\limits_{\lambda} \omega_\lambda\tau_{\lambda\beta}-\omega_{\varrho+\beta} = w_\beta \tag{5.}\] \NFolio{F26}{275}setzt,\FA{q-F26-4-6}
\[m_0w_\alpha = \sum\limits_{\beta} \mu_{\alpha\beta}w_\beta. \tag{6.}\]
Sei nun \(m\) eine \(\xi\)-fache Wurzel der Gleichung \(|\Mu-r\Epsilon| = 0\) und eine \(\eta\)-fache Wurzel der Gleichung \(|\Mu_0-r\Epsilon| = 0\), also nach Formel \Go{de-q-F26-3-11}{(11.)} \Go{de-F26-s3}{§ 3} eine \(\xi+\eta = \zeta\)-fache Wurzel der Gleichung \(|A-rE| = 0\). Da die Elementartheiler dieser Determinanten alle linear sind, so ist der Rang des Systems \(A-mE\) gleich \(2\varrho-\zeta\) und der von \(\Mu-m_0\Epsilon\) gleich dem von \(\Mu_0-m\Epsilon\), also gleich \(\varrho-\eta\). Mithin haben die Gleichungen \Go{de-q-F26-4-2}{(2.)} \(\zeta\) linear unabhängige Lösungen \(\omega_\lambda\) \((\lambda = 1, \ldots 2\varrho)\), und aus diesen ergeben sich mittelst der Formeln \Go{de-q-F26-4-5}{(5.)} ebenso viele Lösungen \(w_\beta\) \((\beta = 1, \ldots \varrho)\) der Gleichungen \Go{de-q-F26-4-6}{(6.)}. Da diese aber nur \(\eta\) linear unabhängige Lösungen besitzen, so müssen zwischen den \(\xi+\eta\) so erhaltenen Systemen von je \(\varrho\) Grössen \(w_\beta\) mindestens \(\xi\) lineare Relationen bestehen. Da man die \(\zeta\) Lösungen \(\omega_\lambda\) durch \(\zeta\) beliebige unabhängige lineare Verbindungen ersetzen kann, so kann man dieselben so wählen, dass \(\xi\) der entsprechenden Systeme von \(\varrho\) Grössen \(w_\beta\) verschwinden. Nennt man also diejenigen Lösungen \(\omega_\lambda\) der linearen Gleichungen \Go{de-q-F26-4-2}{(2.)}, für welche \(w_\beta = 0\) oder\FA{q-F26-4-7}
\[\sum\limits_{\lambda} \omega_\lambda\tau_{\lambda\beta} = \omega_{\varrho+\beta} \tag{7.}\]
ist, Lösungen erster Art, so entsprechen der Wurzel \(m\) mindestens \(\xi\) solche Lösungen.

Die Lösungen erster Art haben einige von den Werthen der Parameter \(\tau_{\alpha\beta}\) unabhängige Eigenschaften. Sind \(\omega_\lambda\) und \(\omega'_\lambda\) zwei solche Lösungen, gleichgültig, ob sie derselben oder verschiedenen Wurzeln der Gleichung \(\varphi(r) = 0\) entsprechen, so ist auch \(\sum\limits_{\lambda} \omega'_\lambda\tau_{\lambda\beta} = \omega'_{\varrho+\beta}\) und daher
\[\sum\limits_{\varkappa}(\omega_\varkappa\omega'_{\varrho+\varkappa}-\omega_{\varrho+\varkappa}\omega'_\varkappa) = \sum\limits_{\varkappa,\lambda}(\omega_\varkappa\omega'_\lambda\tau_{\lambda\varkappa}-\omega'_\varkappa\omega_\lambda\tau_{\lambda\varkappa}),\]
also weil \(\tau_{\varkappa\lambda} = \tau_{\lambda\varkappa}\) ist,\FA{q-F26-4-8}
\[\sum\limits_{\lambda}(\omega_\lambda\omega'_{\varrho+\lambda}-\omega_{\varrho+\lambda}\omega'_\lambda) = 0. \tag{8.}\]
Ist ferner \(\omega_\lambda\) eine Lösung erster Art, so folgt aus \Go{de-q-F26-4-7}{(7.)} und der conjugirt complexen Gleichung \(\sum \omega^{(0)}_\lambda\tau^{(0)}_{\lambda\beta} = \omega^{(0)}_{\varrho+\beta}\):
\[\begin{gathered} \sum\limits_{\varkappa}(\omega_\varkappa\omega^{(0)}_{\varrho+\varkappa}-\omega_{\varrho+\varkappa}\omega^{(0)}_\varkappa) = \sum\limits_{\varkappa,\lambda}(\omega_\varkappa\omega^{(0)}_\lambda\tau^{(0)}_{\lambda\varkappa}-\omega^{(0)}_\varkappa\omega_\lambda\tau_{\lambda\varkappa}) \\ = \sum(\tau^{(0)}_{\varkappa\lambda}-\tau_{\varkappa\lambda})\omega_\varkappa\omega^{(0)}_\lambda = -2i\sum \psi_{\varkappa\lambda}\omega_\varkappa\omega^{(0)}_\lambda, \end{gathered}\]
und daher ist\FA{q-F26-4-9}
\[\frac{i}{2}\sum\limits_{\lambda}(\omega_\lambda\omega^{(0)}_{\varrho+\lambda}-\omega_{\varrho+\lambda}\omega^{(0)}_\lambda) \tag{9.}\] \NFolio{F26}{276}niemals negativ und kann nur verschwinden, wenn die Grössen \(\omega_\varkappa\) \((\varkappa = 1, \ldots \varrho)\), also nach \Go{de-q-F26-4-7}{(7.)} auch die Grössen \(\omega_{\varrho+\varkappa}\) sämmtlich verschwinden. Ich will nun die verschiedenen Lösungen der Gleichungen \Go{de-q-F26-4-2}{(2.)} durch Hinzufügung eines ersten Index von einander unterscheiden. Seien etwa\FA{q-F26-4-10}
\[\omega_{\alpha\lambda} \qquad (\alpha = 1, 2, \ldots \xi; \lambda = 1, 2, \ldots 2\varrho) \tag{10.}\]
\(\xi\) der Wurzel \(m\) entsprechende unabhängige Lösungen erster Art und sei
\[\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega^{(0)}_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\beta\lambda}) = -2ic_{\alpha\beta},\]
also \(c^{(0)}_{\alpha\beta} = c_{\beta\alpha}\). Sind ferner \(x_1, \ldots x_\xi\) complexe Variabeln und ist
\[\sum_{\alpha}{}_1^\xi x_\alpha\omega_{\alpha\lambda} = \omega_\lambda,\]
so ist
\[\sum\limits_{\lambda}(\omega_\lambda\omega^{(0)}_{\varrho+\lambda}-\omega_{\varrho+\lambda}\omega^{(0)}_\lambda) = -2i\sum_{\alpha,\beta}{}_1^\xi c_{\alpha\beta}x_\alpha x^{(0)}_\beta = -2iX.\]
Die Form \(X\) ist also niemals negativ und verschwindet nur, wenn die \(2\varrho\) Grössen \(\omega_\lambda\) sämmtlich verschwinden, also da die \(\xi\) Lösungen \Go{de-q-F26-4-10}{(10.)} unabhängig sind, wenn die Variabeln \(x_\alpha\) alle Null sind. Mithin ist \(X\) eine positive Form vom Range \(\xi\).

Die Grösse \(m_0\) (die, falls \(m\) reell ist, gleich \(m\) ist) ist eine \(\eta\)-fache Wurzel der Gleichung \(|\Mu-r\Epsilon| = 0\), und folglich giebt es mindestens \(\eta\) der Wurzel \(m_0\) entsprechende Lösungen erster Art, d. h. Lösungen der Gleichungen
\[\sum\limits_{\lambda} \omega^{(0)}_\lambda a_{\lambda\beta} = m_0\omega^{(0)}_\beta,\]
die zugleich den Bedingungen
\[\sum\limits_{\lambda} \omega^{(0)}_\lambda\tau_{\lambda\beta} = \omega^{(0)}_{\varrho+\beta}\]
genügen. Die conjugirt complexen Grössen sind demnach Lösungen der Gleichungen \Go{de-q-F26-4-2}{(2.)}, für welche
\[\sum\limits_{\lambda} \omega_\lambda\tau^{(0)}_{\lambda\beta} = \omega_{\varrho+\beta} \tag{11.}\]
Dieselben\Sic{f229} sollen Lösungen zweiter Art genannt werden. Zwischen je zwei derselben besteht die Beziehung \Go{de-q-F26-4-8}{(8.)}. Der Ausdruck \Go{de-q-F26-4-9}{(9.)} ist für jede solche Lösung negativ und nur dann Null, wenn die \(2\varrho\) Grössen \(\omega_\lambda\) sämmtlich verschwinden; und für eine lineare Verbindung von \(\eta\) solchen Lösungen mit veränderlichen Coefficienten ist er eine negative Form \(-Y\) von \(\eta\) Variabelnpaaren.

Die Lösungen erster und die zweiter Art sind linear unabhängig von einander. Denn sonst wäre eine lineare Verbindung der Lösungen erster \NFolio{F26}{277}Art einer solchen der Lösungen zweiter Art gleich. Nun ist aber jede lineare Verbindung der Lösungen erster (zweiter) Art wieder eine Lösung erster (zweiter) Art. Es gäbe also eine Lösung, die zugleich von der ersten und der zweiten Art wäre. Dies ist aber unmöglich, weil der Ausdruck \Go{de-q-F26-4-9}{(9.)} für die Lösungen erster Art positiv, für die zweiter Art negativ und beide Mal von Null verschieden ist. Da nun \(\xi+\eta = \zeta\) ist, so giebt es folglich nicht mehr als \(\xi\) \((\eta)\) Lösungen erster (zweiter) Art, und diese zusammen sind \(\zeta\) linear unabhängige Lösungen der Gleichungen \Go{de-q-F26-4-2}{(2.)}.

Zur Bestimmung der Lösungen erster (oder zweiter) Art muss man ausser der Transformation \(A\) auch das Parametersystem \(\Tau\) kennen. Ist nur \(A\) gegeben, so existiren mitunter mehrere den Gleichungen \Go{de-q-F26-4-1}{(1.)} genügende Systeme \(\Tau\) und für zwei verschiedene \(\Tau\) können die einer Wurzel \(m\) entsprechenden Systeme von Lösungen erster Art verschieden ausfallen. Die Zerlegung der Zahl \(\zeta\) in die beiden Summanden \(\xi\) und \(\eta\) ist aber, wie ich jetzt zeigen will, von \(\Tau\) unabhängig und allein durch \(A\) bestimmt. Denn ist \(\omega'_\lambda\) eine Lösung erster und \(\omega_\lambda\) eine zweiter Art, so folgt aus den Gleichungen
\[\sum\limits_{\lambda} \omega'_\lambda\tau_{\lambda\beta} = \omega'_{\varrho+\beta} \quad \text{und} \quad \sum\limits_{\lambda} \omega^{(0)}_\lambda\tau_{\lambda\beta} = \omega^{(0)}_{\varrho+\beta}\]
die Beziehung
\[\sum\limits_{\lambda}(\omega'_\lambda\omega^{(0)}_{\varrho+\lambda}-\omega'_{\varrho+\lambda}\omega^{(0)}_\lambda) = 0. \tag{12.}\]
Sind demnach \(\omega_{\alpha\lambda}\) \((\lambda = 1, \ldots 2\varrho)\) für \(\alpha = 1, \ldots \xi\) die Lösungen erster und für \(\alpha = \xi+1, \ldots \zeta\) die zweiter Art, die der Wurzel \(m\) entsprechen, so ist
\[\sum\limits_{\lambda} \omega_{\alpha\lambda}\omega^{(0)}_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\beta\lambda} = 0,\]
falls von den beiden Zahlen \(\alpha\) und \(\beta\) die eine \(\leq\), die andere \(> \xi\) ist. Sind also \(x_1, \ldots x_\zeta\) Variabeln und ist
\[\omega_\lambda = \sum_{\alpha}{}_1^\zeta x_\alpha\omega_{\alpha\lambda},\]
so ist
\[\frac{i}{2}\sum\limits_{\lambda}(\omega_\lambda\omega^{(0)}_{\varrho+\lambda}-\omega_{\varrho+\lambda}\omega^{(0)}_\lambda) = X-Y,\]
wo \(X\) und \(Y\) positive Formen der Variabelnpaare \(x_\alpha\), \(x^{(0)}_\alpha\) sind, und \(X\) nur von den ersten \(\xi\), \(Y\) nur von den letzten \(\eta\) abhängt. Dies ist eine Form vom Range \(\zeta\) und dem Trägheitsindex \(\xi\). Ist aber \(\omega'_{\alpha\lambda}\) \((\alpha = 1,\penalty300  \ldots \zeta; \lambda = 1,\penalty300  \ldots 2\varrho)\) irgend ein System von \(\zeta\) unabhängigen Lösungen der Gleichungen \Go{de-q-F26-4-2}{(2.)}, so ist der analoge Ausdruck eine bilineare Form
\[Z = \sum_{\alpha,\beta}{}_1^\zeta c_{\alpha\beta}x_\alpha x^{(0)}_\beta,\] \NFolio{F26}{278}wo \(c^{(0)}_{\alpha\beta} = c_{\beta\alpha}\) ist. Diese ist aber, da die \(\zeta\) Lösungen \(\omega'_{\alpha\lambda}\) lineare Verbindungen der \(\zeta\) Lösungen \(\omega_{\alpha\lambda}\) sind, der Form \(X-Y\) äquivalent, und hat daher denselben Rang \(\zeta\) und denselben Trägheitsindex \(\xi\). Damit sind die Zahlen \(\xi\) und \(\eta = \zeta-\xi\) allein durch \(A\) ohne Hülfe von \(\Tau\) definirt.

Wählt man für die \(\xi\) Lösungen erster Art \Go{de-q-F26-4-10}{(10.)} irgend \(\xi\) unabhängige lineare Verbindungen derselben, so erhält man statt der Form \(X\) irgend eine äquivalente Form. Da \(X\) eine positive Form vom Range \(\xi\) ist, so kann man daher diese Lösungen so wählen, dass \(X = \sum_{\alpha}{}_1^\xi x_\alpha x^0_\alpha\)\Sic{f230} wird, oder dass sie den Bedingungen\FA{q-F26-4-13}
\[\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega^{(0)}_{\alpha,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\alpha\lambda}) = -2i, \tag{13.}\]
\[\FA{q-F26-4-14}\mathopen{}\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega^{(0)}_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\beta\lambda}) = 0 \tag{14.}\]
genügen. Sind dann \(\omega_{\alpha\lambda}\) \((\alpha = 1,\penalty300  2,\penalty300  \ldots \varrho; \lambda = 1,\penalty300  2,\penalty300  \ldots 2\varrho)\) die sämmtlichen \(\sum(\xi) = \varrho\) Lösungen erster Art, die den verschiedenen Wurzeln der Gleichung \(\varphi(r) = 0\) entsprechen, so genügen nach \Go{de-q-F26-4-3s}{(3*.)} und der eben getroffenen Festsetzung je zwei derselben der Gleichung \Go{de-q-F26-4-14}{(14.)} und jede einzelne der Gleichung \Go{de-q-F26-4-13}{(13.)}.

\Head{\SecMark{F26-s5}{§ 5}§ 5.}
Wenn die charakteristische Determinante \(\varphi(r)\) einer Transformation \(A\) in lauter lineare Elementartheiler zerfällt, und nur für Werthe vom absoluten Betrage \(\sqrt{n}\) verschwindet, so ist es nunmehr leicht zu zeigen, dass es stets Parametersysteme \(\Tau\) giebt, für welche sie eine principale Transformation wird, und wie diese Systeme sämmtlich gefunden werden. Ist \(m\) eine \(\zeta\)-fache Wurzel der Gleichung \(\varphi(r) = 0\), so haben die Gleichungen
\[\sum_{\lambda}{}_1^{2\varrho} x_\lambda a_{\lambda\beta} = mx_\beta \qquad (\beta = 1, 2, \ldots 2\varrho)\]
\(\zeta\) linearunabhängige Lösungen\FA{q-F26-5-1}
\[\omega_{\alpha1}, \ldots \omega_{\alpha\varrho}, \omega_{\alpha,\varrho+1}, \ldots \omega_{\alpha,2\varrho} \qquad (\alpha = 1, 2, \ldots \zeta). \tag{1.}\]

Da sich aus den Gleichungen \Go{de-q-F26-4-2}{(2.)} \Go{de-F26-s4}{§ 4} die Relationen \Go{de-q-F26-5-4}{(4.)} ergeben, so sind
\[\omega^{(0)}_{\alpha,\varrho+1}, \ldots \omega^{(0)}_{\alpha,2\varrho}, -\omega^{(0)}_{\alpha1}, \ldots -\omega^{(0)}_{\alpha\varrho} \qquad (\alpha = 1, 2, \ldots \zeta)\]
\(\zeta\) linear unabhängige Lösungen der Gleichungen
\[\sum_{\lambda}{}_1^{2\varrho} a_{\alpha\lambda}y_\lambda = my_\alpha \qquad (\alpha = 1, 2, \ldots 2\varrho).\] \NFolio{F26}{279}Setzt man also
\[\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega^{(0)}_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\beta\lambda}) = -2ic_{\alpha\beta},\]
so ist nach Satz II. die Determinante der bilinearen Form
\[Z = \sum_{\alpha,\beta}{}_1^\zeta c_{\alpha\beta}x_\alpha y_\beta\]
von Null verschieden. Wählt man für die Lösungen \Go{de-q-F26-5-1}{(1.)} irgend \(\zeta\) unabhängige lineare Verbindungen derselben, so erhält man statt der Form \(Z\) irgend eine äquivalente Form. Einer \(\zeta\)-fachen Wurzel \(m\) der Gleichung \(\varphi(r) = 0\) entspricht also eine bilineare Form \(Z\) vom Range \(\zeta\), oder vielmehr eine Klasse solcher Formen. Ich theile nun die \(2\varrho\) Wurzeln der Gleichung \(\varphi(r) = 0\) in zwei Gruppen von je \(\varrho\) Wurzeln, die ich Wurzeln erster und zweiter Art nenne. Ist nämlich \(\xi\) der Trägheitsindex der einer Wurzel \(m\) entsprechenden Form \(Z\), so zähle ich sie \(\xi\) Mal als Wurzel erster und \(\zeta-\xi = \eta\) Mal als Wurzel zweiter Art. Ist \(m\) reell, so kann man die Lösungen \Go{de-q-F26-5-1}{(1.)} reell wählen. Dann ist \(c_{\alpha\beta} = -c_{\beta\alpha}\) rein imaginär und mithin nach \Go{de-F26-s1}{§ 1} \(\zeta = 2\xi\). Daher ist \(m\) ebenso oft unter die Wurzeln erster, wie unter die zweiter Art zu rechnen. Ist \(m\) aber nicht reell, so bilden die den Lösungen \Go{de-q-F26-5-1}{(1.)} conjugirt complexen Werthe \(\omega^{(0)}_{\alpha\lambda}\) \(\zeta\) Lösungen der Gleichungen
\[\sum x_\lambda a_{\alpha\lambda} = m_0x_\alpha.\text{\Sic{f231}}\]
Folglich entspricht der Wurzel \(m_0\) die Form
\[-\sum c^{(0)}_{\alpha\beta}x_\alpha y_\beta = -\sum c_{\beta\alpha}x_\alpha y_\beta,\]
deren Trägheitsindex \(\eta\) ist. Daher sind \(\xi+\eta = \zeta\) Wurzeln erster und ebenso viele zweiter Art gleich \(m\) oder \(m_0\). Nach dem obigen Eintheilungsprincip erhält man also \(\varrho\) Wurzeln erster und \(\varrho\) zweiter Art, und wenn \(m_1, \ldots m_\varrho\) die erster Art sind, so sind die conjugirt complexen Grössen \(m^{(0)}_1, \ldots m^{(0)}_\varrho\) die zweiter Art.

Ich wähle nun die Lösungen \Go{de-q-F26-5-1}{(1.)} so, dass die der Wurzel \(m\) entsprechende Form
\[Z = \sum_{\alpha}{}_1^\xi x_\alpha y_\alpha-\sum_{\alpha}{}_1^\eta x_{\xi+\alpha}y_{\xi+\alpha}\]
wird, und dass die den Wurzeln \(m\) und \(m_0\) zugehörigen Lösungen conjugirt complexe Werthe haben. Sind dann \(\omega_{\alpha\lambda}\) \((\alpha = 1,\penalty300  2,\penalty300  \ldots 2\varrho; \lambda = 1,\penalty300  2,\penalty300  \ldots 2\varrho)\) die den sämmtlichen Wurzeln entsprechenden Lösungen, so ist nach Formel \Go{de-q-F26-4-3s}{(3*.)}, \Go{de-F26-s4}{§ 4} und der eben getroffenen Festsetzung über \(Z\) für je zwei verschiedene derselben
\[\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega^{(0)}_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\beta\lambda}) = 0 \tag{2.}\] \NFolio{F26}{280}und für jede einzelne Lösung
\[\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega^{(0)}_{\alpha,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\alpha\lambda}) = \mp 2i.\]
Nennt man eine dieser Lösungen von der ersten oder zweiten Art, je nachdem das obere oder untere Vorzeichen gilt, so befinden sich unter den einer Wurzel \(m\) entsprechenden Lösungen \(\xi\) erster und \(\eta\) zweiter Art, und man kann daher jeder Wurzel erster Art eine Lösung erster Art zuordnen, und der conjugirt complexen Wurzel zweiter Art die conjugirt complexe Lösung zweiter Art.

Entspricht der Wurzel erster Art \(m_\alpha\) die Lösung \(\omega_{\alpha\lambda}\) \((\alpha = 1, \ldots \varrho)\), so bestehen demnach die Relationen\FA{q-F26-5-3}
\[\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega_{\beta\lambda}) = 0, \tag{3.}\]
\[\FA{q-F26-5-4}\mathopen{}\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega^{(0)}_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\beta\lambda}) = -2i\varepsilon_{\alpha\beta} \tag{4.}\]
und\FA{q-F26-5-5}
\[\sum_{\lambda}{}_1^{2\varrho} \omega_{\alpha\lambda}a_{\lambda\beta} = m_\alpha\omega_{\alpha\beta} \qquad (\beta = 1, \ldots 2\varrho). \tag{5.}\]
Nach \Go{de-F26-s2}{§ 2} ist folglich die Determinante \(\varrho\)\textsuperscript{ten} Grades \(|\omega_{\alpha\beta}|\) von Null verschieden, und wenn man aus den Gleichungen\FA{q-F26-5-6}
\[\sum\limits_{\lambda} \omega_{\alpha\lambda}\tau_{\lambda\beta} = \omega_{\alpha,\varrho+\beta} \tag{6.}\]
die Unbekannten \(\tau_{\alpha\beta}\) berechnet, so ist \(\tau_{\alpha\beta} = \tau_{\beta\alpha}\) und der imaginäre Theil von \(\sum\limits_{\alpha,\beta} \tau_{\alpha\beta}n_\alpha n_\beta\) eine positive Form. Setzt man in die Gleichungen \Go{de-q-F26-5-5}{(5.)} für die Grössen \(\omega_{\alpha,\varrho+\beta}\) ihre Werthe aus \Go{de-q-F26-5-6}{(6.)}, so erhält man
\[\sum\limits_{\lambda} \omega_{\alpha\lambda}(a_{\lambda\beta}+\sum\limits_{\varkappa} \tau_{\lambda\varkappa}a_{\varrho+\varkappa,\beta}) = m_\alpha\omega_{\alpha\beta}, \quad \sum\limits_{\lambda} \omega_{\alpha\lambda}(a_{\lambda,\varrho+\beta}+\sum\limits_{\varkappa} \tau_{\lambda\varkappa}a_{\varrho+\varkappa,\varrho+\beta}) = m_\alpha\sum \omega_{\alpha\lambda}\tau_{\lambda\beta},\]
oder wenn man
\[a_{\alpha\beta}+\sum\limits_{\lambda} \tau_{\alpha\lambda}a_{\varrho+\lambda,\beta} = \mu_{\alpha\beta}, \quad a_{\alpha,\varrho+\beta}+\sum\limits_{\lambda} \tau_{\alpha\lambda}a_{\varrho+\lambda,\varrho+\beta} = \mu'_{\alpha\beta}\]
setzt,\FA{q-F26-5-7}
\[\sum\limits_{\lambda} \omega_{\alpha\lambda}\mu_{\lambda\beta} = m_\alpha\omega_{\alpha\beta}, \tag{7.}\]
\[\sum\limits_{\lambda} \omega_{\alpha\lambda}\mu'_{\lambda\beta} = \sum\limits_{\lambda} m_\alpha\omega_{\alpha\lambda}\tau_{\lambda\beta} = \sum\limits_{\varkappa,\lambda} \omega_{\alpha\varkappa}\mu_{\varkappa\lambda}\tau_{\lambda\beta}\]
oder
\[\sum\limits_{\lambda} \omega_{\alpha\lambda}(\mu'_{\lambda\beta}-\sum\limits_{\varkappa} \mu_{\lambda\varkappa}\tau_{\varkappa\beta}) = 0,\]
also, weil die Determinante \(|\omega_{\alpha\beta}|\) von Null verschieden ist,
\[\mu'_{\alpha\beta} = \sum\limits_{\lambda} \mu_{\alpha\lambda}\tau_{\lambda\beta}.\]
Damit ist die Existenz eines den Gleichungen \Go{de-q-F26-4-1}{(1.)} \Go{de-F26-s4}{§ 4} und der Convergenzbedingung \NFolio{F26}{281}der Thetareihe genügenden Systems von Parametern \(\tau_{\alpha\beta} = \tau_{\beta\alpha}\) dargethan. Aus den Gleichungen \Go{de-q-F26-5-7}{(7.)} folgt
\[\sum\limits_{\lambda} \omega_{\alpha\lambda}(\mu_{\lambda\beta}-r\varepsilon_{\lambda\beta}) = (m_\alpha-r)\omega_{\alpha\beta}\]
und mithin
\[|\omega_{\alpha\beta}||\mu_{\alpha\beta}-r\varepsilon_{\alpha\beta}| = |\omega_{\alpha\beta}|\Pi(m_\alpha-r).\]
Daher sind \(m_1, \ldots m_\varrho\) die Wurzeln der Gleichung \(|\Mu-r\Epsilon| = 0\) und \(m^{(0)}_1, \ldots m^{(0)}_\varrho\) die der Gleichung \(|\Mu_0-r\Epsilon| = 0\). Indem man die entwickelte Regel zur Bestimmung der Parameter \(\tau_{\alpha\beta}\) mit der im vorigen Paragraphen ausgeführten Analyse vergleicht, erkennt man, dass auf dem angegebenen Wege \emph{alle} Systeme \(\Tau\) gefunden werden, für die \(A\) principale Transformation ist. Ist demnach \(A\) eine den Eingangs angegebenen Bedingungen genügende Transformation, so gilt der Satz:

V. \emph{Entspricht jeder Wurzel \(m\) der charakteristischen Gleichung von \(A\) eine definite (positive oder negative) Form \(Z\), so giebt es ein und nur ein System \(\Tau\), für welches \(A\) principale Transformation ist; im entgegengesetzten Falle aber giebt es unzählig viele Systeme \(\Tau\). Im ersten Falle sind die Parameter \(\tau_{\alpha\beta}\) algebraische Zahlen, im andern lassen sie sich als rationale Functionen unabhängiger Variabeln mit algebraischen Zahlencoefficienten darstellen.}

Die Veränderlichkeit dieser Variabeln ist dann aber durch gewisse Ungleichheiten so einzuschränken, dass \(\Psi\) eine positive Form wird. Im ersten Falle hat die Gleichung \(\varphi(r) = 0\) keine reelle Wurzel, weil jeder solchen eine indefinite Form \(Z\) entspricht. Dieser Fall tritt stets ein, wenn die Wurzeln der Gleichung \(\varphi(r) = 0\) alle unter einander verschieden sind.

Aus den Gleichungen \Go{de-q-F26-5-3}{(3.)} und \Go{de-q-F26-5-4}{(4.)} folgt, dass man die Grössen \(\omega_{\alpha\beta}\) \((\alpha = 1,\penalty300  \ldots \varrho; \beta = 1,\penalty300  \ldots 2\varrho)\) als Perioden einer Thetafunction \(\Theta(u_1, \ldots u_\varrho)\) mit den Parametern \(\tau_{\alpha\beta}\) wählen kann. Setzt man
\[\omega_{\alpha\beta} = m_\alpha\bar{\omega}_{\alpha\beta},\]
so ist nach \Go{de-q-F26-5-5}{(5.)}\FA{q-F26-5-8}
\[\sum\limits_{\lambda} \bar{\omega}_{\alpha\lambda}a_{\lambda\beta} = \omega_{\alpha\beta}. \tag{8.}\]
Ist also
\[\Theta(m_1u_1, \ldots m_\varrho u_\varrho) = \bar{\Theta}(u_1, \ldots u_\varrho),\]
so hat die letztere Function die Perioden \(\bar{\omega}_{\alpha\beta}\), und ist daher den Formeln \Go{de-q-F26-5-8}{(8.)} zufolge eine transformirte \(n\)\textsuperscript{ter} Ordnung der Function \(\Theta\). Aus diesem Grunde heisst die Transformation \(A\) eine principale Transformation und \(m_1, \ldots m_\varrho\) die Multiplicatoren.

\NFolio{F26}{282}VI. \emph{Bei einer principalen Transformation sind die Multiplicatoren und die ihnen conjugirt complexen Grössen die \(2\varrho\) Wurzeln einer Gleichung \((2\varrho)\)\textsuperscript{ten} Grades, deren Coefficienten ganze Zahlen sind, der Coefficient der \((2\varrho)\)\textsuperscript{ten} Potenz 1, das constante Glied \(n^\varrho\). \Sperr{Alle Multiplicatoren haben denselben absoluten Betrag} \(\sqrt{n}\).}

Für den Fall \(n = 1\) ergiebt sich daraus eine merkwürdige Folgerung. Herr \emph{Kronecker} hat (dieses Journal Bd. 53, S. 173) gezeigt, dass die Wurzeln einer ganzzahligen Gleichung, in welcher der Coefficient der höchsten Potenz 1 ist, falls sie alle den absoluten Betrag 1 haben, sämmtlich Einheitswurzeln sein müssen. Daraus folgt:

VII. \emph{Bei einer principalen Transformation, die eine Transformation erster Ordnung ist, sind die Multiplicatoren sämmtlich Wurzeln der Einheit.}

Ist für ein Parametersystem \(\Tau\) jede der beiden Transformationen \(A\) und \(B\) eine principale, so ist nach Formel \Go{de-q-F26-3-11}{(11.)}, \Go{de-F26-s3}{§ 3}
\[A = P^{-1}MP, \quad B = P^{-1}NP\]
und mithin
\[AB = P^{-1}MPP^{-1}NP = P^{-1}(MN)P.\]
Da \(MN\) in derselben Weise zerlegbar ist, wie \(M\) und \(N\) (vgl. L. \Go{de-F12-s5}{§ 5}, III), so ist folglich \(AB\) ebenfalls eine principale Transformation, und folglich bilden alle Transformationen, die für ein gegebenes \(\Tau\) principale Transformationen sind, eine \emph{Gruppe}. Speciell ist, wenn \(h\) eine ganze Zahl ist, \(A^h\) und \(hA\) eine solche Transformation. Da ferner
\[nA^{-1} = P^{-1}(nM^{-1})P\]
ist, so ist auch die zu \(A\) supplementäre Transformation
\[nA^{-1} = J^{-1}A'J\]
eine principale Transformation (vgl. \Go{de-q-F26-3-8}{(8.)}, \Go{de-F26-s3}{§ 3}).

VIII. \emph{Die Multiplicatoren, die der supplementären Transformation entsprechen, sind die conjugirt complexen Grössen zu denen, die der ursprünglichen Transformation entsprechen.}

Ist \(C\) eine Transformation \(k\)\textsuperscript{ter} Ordnung, durch welche \(\Tau\) in \(\bar{\Tau}\) übergeht, so ist nach \Go{de-q-F26-3-7}{(7.)} \Go{de-F26-s3}{§ 3}
\[PC = N\bar{P}, \quad C^{-1}P^{-1} = \bar{P}^{-1}N^{-1},\]
wo in dem System \(N\) der zweite und dritte Quadrant verschwindet. Ist nun
\[A = P^{-1}MP,\] \NFolio{F26}{283}so ist
\[C^{-1}AC = C^{-1}P^{-1}MPC = \bar{P}^{-1}N^{-1}MN\bar{P},\]
also wenn man
\[kC^{-1}AC = \bar{A}, \quad kN^{-1}MN = \bar{M}\]
setzt,
\[\bar{A} = \bar{P}^{-1}\bar{M}\bar{P}.\]
Daher ist \(\bar{A}\) für das Parametersystem \(\bar{\Tau}\) eine principale Transformation. (Vgl. \emph{Kronecker}, l. c. S. 281). Da \(C'JC = kJ\) ist, so ist gleichzeitig
\[C^{-1}(kA)C = \bar{A} \quad \text{und} \quad C'(JA)C = (J\bar{A}),\]
es sind also nicht nur die Systeme \(kA\) und \(\bar{A}\) \emph{ähnlich}, sondern auch die Systeme \(JA\) und \(J\bar{A}\) \emph{congruent}. Betrachtet man zwei Parametersysteme als \emph{äquivalent}, wenn sie durch eine Transformation \emph{erster} Ordnung aus einander hervorgehen, so hat man demnach zwei Transformationen \(A\) und \(\bar{A}\) als \emph{äquivalent} anzusehen, falls zwischen ihnen die Beziehung
\[C^{-1}AC = \bar{A}, \quad C'(JA)C = J\bar{A}\]
besteht, wo \(C\) eine Transformation erster Ordnung ist. Da die Multiplicatoren die Wurzeln der Gleichung \(|\Mu-r\Epsilon| = 0\) sind, so folgt aus der Relation
\[N^{-1}MN = \bar{M}, \quad \Nu^{-1}\Mu\Nu = \bar{\Mu},\]
dass zwei äquivalenten Transformationen die nämlichen Multiplicatoren entsprechen. Die beiden Systeme \(A\) und \(\bar{A}\) haben also nicht nur dieselbe charakteristische Function \(\varphi(r)\), sondern es entspricht auch jeder mehrfachen Wurzel \(m\) der Gleichung \(\varphi(r) = 0\) in beiden der nämliche Trägheitsindex \(\xi\). (Vgl. \Go{de-F26-s8}{§ 8}.)

\Head{\SecMark{F26-s6}{§ 6}§ 6.}
Da das Theorem I das Fundament der ganzen folgenden Entwicklung bildet, so will ich hier für dasselbe noch einen zweiten Beweis mittheilen. Ist \(R = P+Qi\), so zerfällt die Gleichung
\[R'_0R = E, \quad (P'-iQ')(P+iQ) = E\]
in die beiden Gleichungen
\[P'P+Q'Q = E, \quad P'Q-Q'P = 0.\]
Ist also
\[W = \begin{pmatrix} P & -Q \\ Q & P \end{pmatrix}, \quad W' = \begin{pmatrix} P' & Q' \\ -Q' & P' \end{pmatrix},\] \NFolio{F26}{284}so ist
\[W'W = \begin{pmatrix} P'P+Q'Q & -P'Q+Q'P \\ -Q'P+P'Q & Q'Q+P'P \end{pmatrix} = \begin{pmatrix} E & 0 \\ 0 & E \end{pmatrix},\]
und mithin ist \(W\) ein reelles orthogonales System. Ist ferner
\[U = \begin{pmatrix} E & iE \\ iE & E \end{pmatrix},\]
so ist der Formel
\[\begin{pmatrix} E & iE \\ iE & E \end{pmatrix}\begin{pmatrix} E & -iE \\ -iE & E \end{pmatrix} = \begin{pmatrix} 2E & 0 \\ 0 & 2E \end{pmatrix}\]
zufolge die Determinante von \(U\) nicht gleich Null, und es ist
\[\begin{pmatrix} E & iE \\ iE & E \end{pmatrix}\begin{pmatrix} P & -Q \\ Q & P \end{pmatrix} = \begin{pmatrix} P+iQ & (P+iQ)i \\ (P-iQ)i & P-iQ \end{pmatrix} = \begin{pmatrix} P+iQ & 0 \\ 0 & P-iQ \end{pmatrix}\begin{pmatrix} E & iE \\ iE & E \end{pmatrix}\]
oder
\[UWU^{-1} = \begin{pmatrix} R & 0 \\ 0 & R_0 \end{pmatrix} = V.\]
Da die Systeme \(V\) und \(W\) ähnlich sind, so stimmen ihre charakteristischen Functionen in den Elementartheilern überein, und da \(V\) zerlegbar ist, so sind die Elementartheiler seiner charakteristischen Determinante die Elementartheiler derer von \(R\) und \(R_0\) zusammengenommen. Daher hat \(|R-rE|\) die nämlichen Eigenschaften, wie die charakteristische Function einer reellen orthogonalen Substitution.

Daraus hat sich in \Go{de-F26-s3}{§ 3} ergeben, dass die Wurzeln der Gleichung \((2\varrho)\)\textsuperscript{ten} Grades \(\varphi(r) = |A-rE| = 0\) alle dem absoluten Betrage nach gleich \(\sqrt{n}\) sein müssen. Damit dies der Fall sei, ist nothwendig und hinreichend, dass die Wurzeln der Gleichung \(\varrho\)\textsuperscript{ten} Grades \(\chi(s) = 0\), in welche \(\varphi(r)\) durch die Substitution \(r+\frac{n}{r} = s\) übergeht, alle reell sind und zwischen \(+2\sqrt{n}\) und \(-2\sqrt{n}\) liegen. Nach L. \Go{de-F12-s3}{§ 3} genügt \(s\) der Gleichung \(|A+nA^{-1}-sE| = 0\), und weil \((A+nA^{-1}-sE)J = AJ-J'A'-sJ\) und die Determinante dieser alternirenden Form ein Quadrat ist, so ist \(\chi(s)\) gleich der \emph{Pfaff}schen Function derselben:
\[\chi(s) = |AJ+JA'-sJ|^{\frac{1}{2}}.\]

\Head{\SecMark{F26-s7}{§ 7}§ 7.}
Die in \Go{de-F26-s3}{§ 3} angegebenen Relationen zwischen den Parametern \(\Tau\) und \(\bar{\Tau}\) lassen mannigfache Umformungen zu, von denen ich hier die wichtigsten zusammenstellen will. Setzt man\NFolio{F26}{285}
\[F = \begin{pmatrix} \Psi & 0 \\ 0 & \Psi \end{pmatrix},\]
so folgt aus der Formel \Go{de-q-F26-3-9}{(9.)} \Go{de-F26-s3}{§ 3} und der conjugirt complexen\FA{q-F26-7-1}
\[M\bar{F}M'_0 = nF, \tag{1.}\]
und mithin ist
\[M'_0F^{-1}M = n\bar{F}^{-1}, \quad \bar{P}'_0M'_0F^{-1}M\bar{P} = n\bar{P}'_0\bar{F}^{-1}\bar{P},\]
also weil nach \Go{de-q-F26-3-7}{(7.)} \Go{de-F26-s3}{§ 3}
\[PA = M\bar{P}, \quad A'P'_0 = \bar{P}'_0M'_0\]
ist,
\[A'P'_0F^{-1}PA = n\bar{P}'_0\bar{F}^{-1}\bar{P},\]
oder wenn man\FA{q-F26-7-2}
\[P'_0F^{-1}P = 2H \tag{2.}\]
setzt, (vgl. L. \Go{de-F12-s8}{§ 8}, III.)\FA{q-F26-7-3}
\[A'HA = n\bar{H}. \tag{3.}\]
Da \(F\) eine positive Form ist, so ist es nach \Go{de-F26-s1}{§ 1} auch \(F^{-1}\), mithin auch die nach \Go{de-q-F26-7-2}{(2.)} ihr äquivalente Form \(H\). Ist \(\bar{\Tau} = \Tau\), so wird demnach durch die Substitution \(\frac{1}{\sqrt{n}}A\) die positive Form \(H\) in sich selbst transformirt, und daraus ergiebt sich von neuem der Satz IV. Durch Zusammensetzung der drei Systeme auf der linken Seite der Gleichung \Go{de-q-F26-7-2}{(2.)} findet man\FA{q-F26-7-4}
\[H = \begin{pmatrix} \Psi^{-1} & \Psi^{-1}\Phi \\ \Phi\Psi^{-1} & \Phi\Psi^{-1}\Phi+\Psi \end{pmatrix}. \tag{4.}\]
Folglich ist \(H\) reell, also das Coefficientensystem einer positiven quadratischen Form. Da sich aus der Formel \Go{de-q-F26-7-3}{(3.)} auch umgekehrt wieder die Gleichungen \Go{de-q-F26-3-1}{(1.)} \Go{de-F26-s3}{§ 3} ableiten lassen (vgl. die Bemerkung zu Formel \Go{de-q-F26-7-15}{(15.)}), so enthält sie lediglich eine Umformung der Transformationsrelationen. Die Einführung der für die Transformationstheorie ausserordentlich wichtigen Function \(H\) ist, wie bereits in der Einleitung erwähnt, Herrn \emph{Hermite} zu verdanken.

Zu denselben Gleichungen gelangt man auch auf folgendem Wege. Nach \Go{de-q-F26-3-6}{(6.)} \Go{de-F26-s3}{§ 3} ist
\[
,\]
und daraus folgt durch Uebergang zu den conjugirten und conjugirt complexen Systemen
\[%
.\] \NFolio{F26}{286}Setzt man also\FA{q-F26-7-5}
\[G = %
\]
und mithin, weil nach \Go{de-q-F26-3-9}{(9.)}, \Go{de-F26-s3}{§ 3}
\[\Mu'_0\Psi^{-1}\Mu = n\bar{\Psi}^{-1}\]
ist,
\[A'GA = n\bar{G}. \tag{6.}\]
Durch Zusammensetzung der drei Systeme auf der rechten Seite der Gleichung \Go{de-q-F26-7-5}{(5.)} erhält man
\[G = %
, \tag{7.}\]
also nach \Go{de-q-F26-7-4}{(4.)}\FA{q-F26-7-8}
\[G = H+iJ. \tag{8.}\]
Der Formel \Go{de-q-F26-7-5}{(5.)} zufolge entsteht \(G\) aus der positiven Form \(F^{-1}\) durch conjugirt complexe Substitutionen von verschwindender Determinante. Demnach ist \(G = G'\)\Sic{f232}, also \(H = H'\), wie auch der Ausdruck \Go{de-q-F26-7-4}{(4.)} zeigt, und mithin\FA{q-F26-7-9}
\[G' = G_0 = H-iJ. \tag{9.}\]
Nun ist nach \Go{de-q-F26-7-5}{(5.)}
\[G' = %
,\]
und daher ist \(G'JG\) aus sieben Systemen zusammengesetzt, von denen die drei mittleren
\[%
\]
ergeben. Folglich ist\FA{q-F26-7-10}
\[G'JG = 0 \tag{10.}\]
und daher nach \Go{de-q-F26-7-8}{(8.)} und \Go{de-q-F26-7-9}{(9.)}\FA{q-F26-7-11}
\[HJH = J. \tag{11.}\]
Nach \Go{de-q-F26-7-5}{(5.)} kann die bilineare Form \(G\) und folglich auch \(2H = G+G'\) für conjugirt complexe Werthe der entsprechenden Variabeln nie negativ sein. Da ferner nach \Go{de-q-F26-7-11}{(11.)} die Determinante der Form \(H\) nicht verschwindet, so ist sie eine positive Form.

Zu der Formel \Go{de-q-F26-7-10}{(10.)} und den daran geknüpften Folgerungen kann man auch so gelangen: In der Determinante \(|G|\) verschwinden nach \Go{de-q-F26-7-5}{(5.)} alle Unterdeterminanten \((\varrho+1)\)\textsuperscript{ten} Grades. Daher verschwindet die Function \NFolio{F26}{287}\(|H+rJ|\) der Variabeln \(r\), in welcher der Coefficient von \(r^{2\varrho}\) gleich 1 ist, für \(r = \pm i\) mindestens von der \(\varrho\)\textsuperscript{ten} Ordnung, und da sie nur vom \((2\varrho)\)\textsuperscript{ten} Grade ist, auch nicht von höherer Ordnung. Folglich ist\FA{q-F26-7-12}
\[|H+rJ| = (r^2+1)^\varrho, \tag{12.}\]
also \(|H| = 1\) und von Null verschieden, und da alle Unterdeterminanten \((\varrho+1)\)\textsuperscript{ten} Grades von \(G\) verschwinden, so zerfällt die Determinante \Go{de-q-F26-7-12}{(12.)} in lauter lineare Elementartheiler. Da \((H+rJ)J = HJ-rE\) ist, so hat die charakteristische Determinante \(|HJ-rE|\) von \(HJ\) die nämlichen Eigenschaften, und mithin ist (L. \Go{de-F12-s3}{§ 3})
\[(HJ)^2 = -E \quad \text{oder} \quad HJH = J \quad \text{und} \quad (H-iJ)J(H+iJ) = 0.\]

Endlich kann man auch das entwickelte Formelsystem nach der folgenden Methode ableiten, bei der ich zur Abwechslung statt des aus den Perioden und den conjugirt complexen Grössen gebildeten Systems \(P\) das aus den reellen und imaginären Theilen der Perioden gebildete System
\[Q = \begin{pmatrix} \Epsilon & \Phi \\ 0 & \Psi \end{pmatrix} \tag{13.}\]
benutzen werde (Vgl. \emph{Laguerre}, l. c. VII.). Ist \(\Mu = \Kappa+\Lambda i\), so zerfallen die Relationen \Go{de-q-F26-3-6}{(6.)} \Go{de-F26-s3}{§ 3} in
\[\begin{array}{ll} \Alpha+\Phi\Gamma = \Kappa, & \Beta+\Phi\Delta = \Kappa\bar{\Phi}-\Lambda\bar{\Psi}, \\ \Psi\Gamma = \Lambda, & \Psi\Delta = \Lambda\bar{\Phi}+\Kappa\bar{\Psi}. \end{array}\]
Daher ist
\[\begin{pmatrix} \Epsilon & \Phi \\ 0 & \Psi \end{pmatrix}\begin{pmatrix} \Alpha & \Beta \\ \Gamma & \Delta \end{pmatrix} = \begin{pmatrix} \Kappa & \Kappa\bar{\Phi}-\Lambda\bar{\Psi} \\ \Lambda & \Lambda\Phi+\Kappa\bar{\Psi} \end{pmatrix} = \begin{pmatrix} \Kappa & -\Lambda \\ \Lambda & \Kappa \end{pmatrix}\begin{pmatrix} \Epsilon & \bar{\Phi} \\ 0 & \bar{\Psi} \end{pmatrix},\text{\Sic{f233}}\]
oder wenn man
\[K = \begin{pmatrix} \Kappa & -\Lambda \\ \Lambda & \Kappa \end{pmatrix}\]
setzt\FA{q-F26-7-14}
\[QA = K\bar{Q}. \tag{14.}\]
Ist
\[V = \begin{pmatrix} \Chi & \Upsilon \\ \Xi & \Eta \end{pmatrix}\]
irgend ein Elementensystem, so ist
\[J^{-1}VJ = \begin{pmatrix} \Eta & -\Xi \\ -\Upsilon & \Chi \end{pmatrix},\]
entsteht also aus \(V\), indem man den ersten Quadranten mit dem vierten und den zweiten mit dem dritten vertauscht, und die Vorzeichen der beiden \NFolio{F26}{288}letzteren umkehrt. Daher ist\FA{q-F26-7-15}
\[J^{-1}KJ = K, \quad JK = KJ, \tag{15.}\]
und zugleich ist, wenn \(\Kappa\) und \(\Lambda\) beliebig sind, \(K\) das allgemeinste mit \(J\) vertauschbare reelle System. Die beiden Gleichungen \Go{de-q-F26-7-14}{(14.)} und \Go{de-q-F26-7-15}{(15.)} ersetzen also vollständig die Transformationsbedingungen \Go{de-q-F26-3-6}{(6.)} \Go{de-F26-s3}{§ 3}. Aus ihnen und der Relation \(AJA' = nJ\) soll nun einmal \(Q\), das andere Mal \(K\) eliminirt werden. Nach \Go{de-q-F26-7-14}{(14.)} ist
\[\begin{gathered} A = Q^{-1}K\bar{Q}, \quad A' = \bar{Q}'K'Q'^{(-1)}, \\ nJ = AJA' = Q^{-1}K\bar{Q}J\bar{Q}'K'Q'^{(-1)}, \\ nQJQ' = K\bar{Q}J\bar{Q}'K', \end{gathered}\]
also wenn man mit \(J^{-1}\) multiplicirt und \(J^{-1}K = KJ^{-1}\) setzt,
\[nJ^{-1}QJQ' = K(J^{-1}\bar{Q}J\bar{Q}')K'.\]
Nun ist
\[(J^{-1}QJ)Q' = \begin{pmatrix} \Psi & 0 \\ -\Phi & \Epsilon \end{pmatrix}\begin{pmatrix} \Epsilon & 0 \\ \Phi & \Psi \end{pmatrix} = \begin{pmatrix} \Psi & 0 \\ 0 & \Psi \end{pmatrix},\]
also\FA{q-F26-7-16}
\[J^{-1}QJQ' = F \tag{16.}\]
und daher
\[K\bar{F}K' = nF. \tag{17.}\]
Aus dieser Relation, die wesentlich mit \Go{de-q-F26-7-1}{(1.)} identisch ist, leitet man leicht die Formel \Go{de-q-F26-3-9}{(9.)}, \Go{de-F26-s3}{§ 3} ab. Aus derselben folgt nun, wie oben,
\[K'F^{-1}K = n\bar{F}^{-1}, \quad (\bar{Q}'K')F^{-1}(K\bar{Q}) = n\bar{Q}'\bar{F}^{-1}\bar{Q},\]
also nach \Go{de-q-F26-7-14}{(14.)}
\[(A'Q')F^{-1}(QA) = n\bar{Q}'\bar{F}^{-1}\bar{Q},\]
und falls man\FA{q-F26-7-18}
\[H = Q'F^{-1}Q \tag{18.}\]
setzt,\FA{q-F26-7-19}
\[A'HA = n\bar{H}. \tag{19.}\]
Indem man die Reihe dieser Gleichungen rückwärts durchläuft, erhält man umgekehrt aus \Go{de-q-F26-7-19}{(19.)} die Formeln \Go{de-q-F26-7-14}{(14.)}. Aus \Go{de-q-F26-7-16}{(16.)} und \Go{de-q-F26-7-18}{(18.)} folgt
\[H = J^{-1}Q^{-1}JQ \tag{20.}\]
und mithin
\[HJH = J^{-1}Q^{-1}JQJJ^{-1}Q^{-1}JQ = J.\]

Ist das System der Parameter \(\Tau\) gegeben, so kann man alle Transformationen \(A\), die für dasselbe principale Transformationen sind, finden, indem \NFolio{F26}{289}man aus \(\Tau\) das System \(G\) berechnet, und dann alle ganzzahligen cogredienten Substitutionen sucht, die \(G\) in sich selbst, mit einer positiven ganzen Zahl multiplicirt, transformiren. Denn aus \(A'GA = nG\) ergeben sich durch Trennung des Reellen vom Imaginären die Gleichungen
\[A'HA = nH, \quad A'JA = nJ,\]
deren erste die Transformationen \Go{de-q-F26-3-6}{(6.)} \Go{de-F26-s3}{§ 3} ersetzt, und deren andere das System \(A\) charakterisirt.

\Head{\SecMark{F26-s8}{§ 8}§ 8.}
Um die charakteristische Function \(\varphi(r) = |rE-A|\) in die beiden Factoren \(|r\Epsilon-\Mu| \ldotp |r\Epsilon-\Mu_0|\) zu zerlegen, habe ich in \Go{de-F26-s4}{§ 4} jeder \(\zeta\)-fachen Wurzel \(m\) der Gleichung \(\varphi(r) = 0\) eine bilineare Form \(Z = Z'_0\) vom Range \(\zeta\) und vom Trägheitsindex \(\xi\) zugeordnet. Diese Form \(Z\) will ich jetzt genauer untersuchen. Da die Elementartheiler von \(rE-A\) alle vom ersten Grade sind, so ist, nach aufsteigenden Potenzen von \(r-m\) entwickelt\FA{q-F26-8-1}
\[(rE-A)^{-1} = \frac{U}{r-m}+\cdots. \tag{1.}\]
Von dem Residuum \(U\) habe ich (L. \Go{de-F12-s13}{§ 13}) gezeigt, dass es eine Form vom Range \(\zeta\) ist und der Gleichung\FA{q-F26-8-2}
\[U^2 = U \tag{2.}\]
genügt. Diese Formel ergiebt sich unmittelbar aus der Identität
\[(rE-A)^{-1}-(sE-A)^{-1} = (s-r)(rE-A)^{-1}(sE-A)^{-1}.\]
Multiplicirt man die Gleichung \Go{de-q-F26-8-1}{(1.)} mit \(rE-A = (r-m)E+mE-A\), so erhält man durch Coefficientenvergleichung\FA{q-F26-8-3}
\[AU = UA = mU. \tag{3.}\]
Ich beschränke nun die Veränderlichkeit von \(r\) auf das Stück der Peripherie des mit dem Radius \(\sqrt{n}\) um den Coordinatenanfang beschriebenen Kreises, welches innerhalb des Convergenzkreises der Reihe \Go{de-q-F26-8-1}{(1.)} liegt. Durch Aenderung des Vorzeichens von \(i\) ergiebt sich dann aus jener Entwicklung
\[\left(\frac{n}{r}E-A\right)^{-1} = \frac{U_0}{\frac{n}{r}-\frac{n}{m}}+\cdots, \quad (rE-nA^{-1})^{-1} = \frac{U_0Am}{n(r-m)}+\cdots,\]
und, weil nach \Go{de-q-F26-8-3}{(3.)} \(U_0A = m_0U_0\) ist,
\[\begin{gathered} (rE-nA^{-1})^{-1} = \frac{U_0}{r-m}+\cdots, \\ J^{-1}(rE-nA^{-1})^{-1}J = (rE-nJ^{-1}A^{-1}J)^{-1} = (rE-A')^{-1} = \frac{J^{-1}U_0J}{r-m}+\cdots, \end{gathered}\] \NFolio{F26}{290}also
\[(rE-A)^{-1} = \frac{J^{-1}U'_0J}{r-m}+\cdots\]
und daraus durch Vergleichung mit \Go{de-q-F26-8-1}{(1.)}\FA{q-F26-8-4}
\[J^{-1}U'_0J = U, \quad JU = U'_0J, \quad UJ = JU'_0. \tag{4.}\]
Nach \Go{de-q-F26-8-3}{(3.)} genügen die Elemente jeder Zeile des Systems \(U\), für \(\omega_1, \ldots \omega_{2\varrho}\) gesetzt, den Gleichungen \Go{de-q-F26-4-2}{(2.)}, \Go{de-F26-s4}{§ 4}, und da der Rang von \(U\) gleich \(\zeta\) ist, so erhält man aus \(\zeta\) passend gewählten Zeilen von \(U\) ein vollständiges System unabhängiger Lösungen jener Gleichungen. Daraus folgt, dass die in \Go{de-F26-s4}{§ 4} mit \(-2i\sum c_{\alpha\beta}x_\alpha y_\beta\) bezeichnete Form der Form \(UJU'_0\) äquivalent ist. Dieselbe ist nach \Go{de-q-F26-8-4}{(4.)} gleich \(UUJ\) und nach \Go{de-q-F26-8-2}{(2.)} gleich \(UJ\). Da die Determinante von \(J\) nicht verschwindet, so ist der Rang von \(UJ\) gleich dem von \(U\), also gleich \(\zeta\), ein neuer Beweis für den in \Go{de-F26-s5}{§ 5} gebrauchten Fall des Satzes II. Demnach kann man\FA{q-F26-8-5}
\[Z = iUJ = iJU'_0 \tag{5.}\]
setzen, und \(\xi\) ist der Trägheitsindex dieser Form vom Range \(\zeta\). Aus einem Determinantensatze, den ich dieses Journal Bd. 82, S. 241, II abgeleitet habe, ergiebt sich, dass mindestens eine Hauptunterdeterminante \(\zeta\)\textsuperscript{ten} Grades von \(Z\) nicht verschwindet. Man kann nun für \(Z\) auch die Form von \(\zeta\) Variabelnpaaren setzen, deren Coefficienten die Elemente dieser Hauptunterdeterminante sind, und die aus der obigen Form \(Z\) von \(2\varrho\) Variabelnpaaren entsteht, indem man gewisse \(2\varrho-\zeta\) derselben gleich Null setzt.

Die Form \Go{de-q-F26-8-5}{(5.)} ist nach L. S. 12 abgesehen von einem positiven Factor
\[Z = iD_r^{\zeta-1}\begin{vmatrix} 0 & x_1 & \ldots & x_\varrho & x_{\varrho+1} & \ldots & x_{2\varrho} \\ y_{\varrho+1} & a_{11}-r & \ldots & a_{1\varrho} & a_{1,\varrho+1} & \ldots & a_{1,2\varrho} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ y_{2\varrho} & a_{\varrho1} & \ldots & a_{\varrho\varrho}-r & a_{\varrho,\varrho+1} & \ldots & a_{\varrho,2\varrho} \\ -y_1 & a_{\varrho+1,1} & \ldots & a_{\varrho+1,\varrho} & a_{\varrho+1,\varrho+1}-r & \ldots & a_{\varrho+1,2\varrho} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ y_\varrho & a_{2\varrho,1} & \ldots & a_{2\varrho,\varrho} & a_{2\varrho,\varrho+1} & \ldots & a_{2\varrho,2\varrho}-r \end{vmatrix} : D^\zeta\varphi(r)\text{\Sic{f234}}\]
für \(r = m\). Ist \(\psi(r)\) das Product der verschiedenen Linearfactoren von \(\varphi(r)\), so ist \(\psi(A) = 0\) die Gleichung niedrigsten Grades, der \(A\) genügt (L. \Go{de-F12-s3}{§ 3}). Ist
\[\frac{\psi(r)-\psi(s)}{r-s} = \psi(r, s) = \psi(s, r),\]
so ist
\[(rE-A)^{-1} = \frac{\psi(A, r)}{\psi(r)}\] \NFolio{F26}{291}und mithin
\[U = \frac{\psi(A, m)}{\psi'(m)}.\]
Da \(\psi'(m)\psi'(m_0)\) positiv ist, so kann man demnach auch\FA{q-F26-8-6}
\[Z = i\psi'(m_0)\psi(A, m)J = i\psi'(m)J\psi(A', m_0) \tag{6.}\]
setzen.

Ueber die Zahl \(\xi\) ist noch Folgendes zu bemerken: Seien \(A\) und \(B\) zwei \emph{beliebige} den Gleichungen \(A'JA = J\) und \(B'JB = J\) genügende reelle Systeme, deren charakteristische Determinanten in lauter lineare Elementartheiler zerfallen. Damit dieselben \emph{ähnlich} seien (L. \Go{de-F12-s7}{§ 7}), ist dann nothwendig und hinreichend, dass sie gleiche charakteristische Functionen \(\varphi(r)\) haben. Ist diese Bedingung erfüllt, so giebt es unter den unzählig vielen Transformationen von \(A\) in \(B\), d. h. den der Gleichung \(Q^{-1}AQ = B\) genügenden Systemen auch stets solche, die ausserdem noch die Bedingung\FA{q-F26-8-7}
\[Q'JQ = J \tag{7.}\]
befriedigen. Man kann \(A\) auch immer durch reelle Transformationen \(Q\) in \(B\) transformiren, aber nicht immer durch solche, die zugleich reell sind und der Nebenbedingung \Go{de-q-F26-8-7}{(7.)} genügen, sondern damit dies der Fall sei, muss jeder Wurzel \(m\) der Gleichung \(\varphi(r) = 0\) in \(A\) und \(B\) der nämliche Trägheitsindex \(\xi\) entsprechen. In diesem Sinne sind die Zahlen \(\xi\) Invarianten des Systems \(A\).

\Head{\SecMark{F26-s9}{§ 9}§ 9.}
Zum Schluss will ich die entwickelte allgemeine Theorie an einigen speciellen Beispielen erläutern und werde zunächst den Fall untersuchen, wo die Multiplicatoren alle einander gleich sind. Sieht man von der gewöhnlichen Multiplication mit einer ganzen rationalen Zahl ab, so tritt dieser Fall nur ein, wenn die Gleichung \(\varphi(r) = 0\) zwei \(\varrho\)-fache complexe Wurzeln hat, und einer derselben \((m)\) eine positive, mithin der andern \((m_0)\) eine negative Form \(Z\) entspricht. Ist \(2m = p+qi\), so ist die in \Go{de-F26-s8}{§ 8} eingeführte Function\FA{q-F26-9-1}
\[\psi(r) = r^2-pr+n \tag{1.}\]
und mithin nach Formel \Go{de-q-F26-8-6}{(6.)}, \Go{de-F26-s8}{§ 8}
\[Z = q(A-m_0)J = q\begin{pmatrix} -\Beta & \Alpha-m_0\Epsilon \\ -\Delta+m_0\Epsilon & \Gamma \end{pmatrix}.\text{\Sic{f235}}\]
Aus der Gleichung \(Z = Z'_0\) folgt\FA{q-F26-9-2}
\[\Beta = \Beta', \quad \Gamma = \Gamma', \quad \Alpha+\Delta' = p\Epsilon. \tag{2.}\] \NFolio{F26}{292}Zu den nämlichen Relationen gelangt man mittelst der Gleichung
\[A^2-pA+nE = 0,\]
der \(A\) genügt (L. \Go{de-F12-s3}{§ 3}). Setzt man dieselbe mit \(JA'\) zusammen, so erhält man nach \Go{de-q-F26-3-4}{(4.)} \Go{de-F26-s3}{§ 3}
\[AJ+JA' = pJ,\]
und daraus die Formeln \Go{de-q-F26-9-2}{(2.)}. Die charakteristische Function von \(\Mu\) zerfällt in \(\varrho\) lineare Elementartheiler \(r-m\). Daher ist (L. \Go{de-F12-s3}{§ 3}, S. 12) \(\Mu = m\Epsilon\), also nach \Go{de-q-F26-3-6}{(6.)} \Go{de-F26-s3}{§ 3}
\[\Alpha+\Tau\Gamma = m\Epsilon, \quad \Beta+\Tau\Delta = m\Tau,\]
oder
\[\Tau\Gamma = m\Epsilon-\Alpha, \quad \Beta = \Tau(m\Epsilon-\Delta).\]
Aus diesen Gleichungen und den conjugirt complexen ergiebt sich
\[(\Tau-\Tau_0)\Gamma = (m-m_0)\Epsilon, \quad (\Tau^{-1}-\Tau_0^{-1})\Beta = \Tau^{-1}(\Tau_0-\Tau)\Tau_0^{-1}\Beta = (m-m_0)\Epsilon.\]
Folglich sind die Determinanten von \(\Beta\) und \(\Gamma\) und demnach auch die von \(m\Epsilon-\Alpha\) und \(m\Epsilon-\Delta\) von Null verschieden, und es ist\FA{q-F26-9-3}
\[\Tau = (m\Epsilon-\Alpha)\Gamma^{-1} = \Beta(m\Epsilon-\Delta)^{-1} = \Gamma^{-1}(\Delta-m_0\Epsilon) = (\Alpha-m_0\Epsilon)^{-1}\Beta. \tag{3.}\]
In Uebereinstimmung mit dem Satze V ist also, trotzdem die Gleichung \(\varphi(r) = 0\) zwei \(\varrho\)-fache Wurzeln hat, das System \(\Tau\) völlig bestimmt. Damit der eben behandelte Fall eintrete, ist ausser den Gleichungen \Go{de-q-F26-9-2}{(2.)} nothwendig und hinreichend, dass \(\Beta\) eine definite Form ist. Die Wurzel \(m\) ist dann so zu wählen, dass \(q\Beta\) eine negative Form wird.

\emph{Zweitens} betrachte ich den Fall \(\varrho = 2\) und
\[A = \left\{\begin{array}{cccc} p & 0 & a & b \\ 0 & p & b & c \\ -\frac{c}{k} & \frac{b}{k} & 0 & 0 \\ \frac{b}{k} & -\frac{a}{k} & 0 & 0 \end{array}\right\},\]
wo \(k\) ein gemeinsamer Divisor von \(a\), \(b\), \(c\), ferner \(p^2 < 4n\) und nach \Go{de-q-F26-3-2}{(2.)} \Go{de-F26-s3}{§ 3}\FA{q-F26-9-4}
\[ac-b^2 = kn \tag{4.}\]
ist. Ist \(k\) positiv, so ist \(\Beta\) eine definite Form, und mithin ist, wie eben gezeigt, für diejenige Wurzel der Gleichung \(\varphi(r) = 0\), für welche die Ordinate \NFolio{F26}{293}von \(am\) negativ ist, \(\xi = 2\), für die andere \(\xi = 0\). Ist aber \(k\) negativ, so ist \(\Beta\) eine indefinite Form, und daher ist für beide Wurzeln \(\xi = 1\). Da in diesem Beispiel
\[\Gamma = -n\Beta^{-1}, \quad \Alpha = p\Epsilon, \quad \Delta = 0\]
ist, so reduciren sich die Formeln \Go{de-q-F26-3-6}{(6.)} \Go{de-F26-s3}{§ 3} auf\FA{q-F26-9-5}
\[n\Tau\Beta^{-1}\Tau-p\Tau+\Beta = 0 \tag{5.}\]
oder durch Multiplication mit \(\Tau^{-1}\Beta\Tau^{-1}\)
\[n\Epsilon-p(\Beta\Tau^{-1})+(\Beta\Tau^{-1})^2 = 0,\]
also nach \Go{de-q-F26-9-1}{(1.)}\FA{q-F26-9-6}
\[\psi(\Beta\Tau^{-1}) = 0. \tag{6.}\]
Ist dies nicht die Gleichung niedrigsten Grades, der \(\Beta\Tau^{-1}\) genügt, so ist dieselbe (L. \Go{de-F12-s3}{§ 3}) \(\chi(\Beta\Tau^{-1}) = 0\), wo \(\chi(r)\) ein Divisor von \(\psi(r)\) ist, etwa \(\chi(r) = r-m\). Demnach ist den Formeln \Go{de-q-F26-9-3}{(3.)} entsprechend
\[m\Tau = \Beta, \tag{7.}\]
also \(\Beta\) eine definite Form und \(k\) positiv. Ist dagegen \Go{de-q-F26-9-6}{(6.)} die Gleichung niedrigsten Grades für \(\Beta\Tau^{-1}\), so ist \(|\Beta\Tau^{-1}-r\Epsilon| = \psi(r)\), also nach \Go{de-q-F26-9-4}{(4.)}
\[|r\Tau-\Beta| = k\psi(r) \tag{8.}\]
oder\FA{q-F26-9-9}
\[\tau_{11}c-2\tau_{12}b+\tau_{22}a = kp, \quad \tau_{11}\tau_{22}-\tau_{12}^2 = k. \tag{9.}\]
Indem man die Reihe dieser Gleichungen rückwärts durchläuft, erkennt man, dass aus den Formeln \Go{de-q-F26-9-9}{(9.)} auch wieder die Gleichung \Go{de-q-F26-9-5}{(5.)} folgt. Setzt man
\[\frac{m\tau_{12}-b}{m\tau_{11}-a} = -\lambda,\]
so ergiebt sich durch Auflösung der Gleichungen \Go{de-q-F26-9-9}{(9.)}, falls
\[f(\lambda) = a\lambda^2+2b\lambda+c \tag{10.}\]
ist,
\[\tau_{11} = \frac{a}{m}+\frac{k(m-m_0)}{f(\lambda)}, \quad \tau_{12} = \frac{b}{m}-\frac{k(m-m_0)}{f(\lambda)}\lambda, \quad \tau_{22} = \frac{c}{m}+\frac{k(m-m_0)}{f(\lambda)}\lambda^2, \tag{11.}\]
oder wenn \(\varkappa\) eine reelle Variable ist,
\[\tau_{11}\varkappa^2+2\tau_{12}\varkappa+\tau_{22} = \frac{f(\varkappa)}{m}+\frac{k(m-m_0)}{f(\lambda)}(\varkappa-\lambda)^2.\]
Subtrahirt man davon die conjugirt complexe Gleichung, so erkennt man, dass, falls \(2m = p+qi\) ist, für alle Werthe von \(\varkappa\)\FA{q-F26-9-12}
\[q\left[-\frac{f(\varkappa)}{n}+\frac{k\{(\varkappa-\lambda)^2f(\lambda_0)+(\varkappa-\lambda_0)^2f(\lambda)\}}{f(\lambda)f(\lambda_0)}\right] > 0 \tag{12.}\] \NFolio{F26}{294}sein muss. Ist
\[f(\varkappa, \lambda) = a\varkappa\lambda+b(\varkappa+\lambda)+c,\]
so ist der Ausdruck in der Klammer gleich
\[knf(\lambda_0)(\varkappa-\lambda)^2-f(\lambda)f(\varkappa, \lambda_0)^2.\]
Mithin ist die Determinante \((B^2-AC)\) dieser quadratischen Function von \(\varkappa\) gleich
\[f(\lambda, \lambda_0)^2f(\lambda)f(\lambda_0)kn,\]
also negativ, wenn \(k\) negativ ist. Derselbe Ausdruck ist aber auch gleich
\[f(\lambda, \lambda_0)[2nk(\varkappa-\lambda)(\varkappa-\lambda_0)-f(\varkappa)f(\lambda, \lambda_0)].\]
Da \(k\) negativ ist, so sind die Wurzeln der Gleichung \(f(\varkappa) = 0\) reell. Für eine solche ist aber der Klammerausdruck negativ. Also ist er eine negative Form von \(\varkappa\), und die Ungleichheit \Go{de-q-F26-9-12}{(12.)} ist für alle Werthe von \(\varkappa\) erfüllt, wenn
\[qf(\lambda, \lambda_0) < 0 \tag{13.}\]
ist. Es muss also \(\lambda\) innerhalb oder ausserhalb des mit dem Radius \(\frac{\sqrt{-kn}}{a}\) um den Punkt \(\frac{-b}{a}\) beschriebenen Kreises liegen, je nachdem \(aq\) positiv oder negativ ist. Man kann daher für \(m\) jede der beiden Wurzeln der Gleichung \(\varphi(r) = 0\) nehmen. Die Beschränkung der Veränderlichkeit von \(\lambda\) ist aber von der Wahl von \(m\) abhängig.

\emph{Drittens} betrachte ich den Fall, wo die Multiplicatoren alle reell, also gleich \(\pm\sqrt{n}\) sind. Dann genügt \(A\) der Gleichung \(A^2 = nE\) oder\FA{q-F26-9-14}
\[AJ = JA' = -J'A' = -(AJ)'. \tag{14.}\]
Demnach ist \(AJ\) eine alternirende Form, also ihre Determinante \(n^\varrho\) ein Quadrat. Also ist entweder \(\varrho\) gerade oder \(n\) ein Quadrat. Die Gleichung \Go{de-q-F26-9-14}{(14.)} zerfällt in
\[\Beta = -\Beta', \quad \Gamma = -\Gamma', \quad \Alpha' = \Delta. \tag{15.}\]
Ist z. B.
\[A = \left\{\begin{array}{cccc} b & a & 0 & 0 \\ -c & -b & 0 & 0 \\ 0 & 0 & b & -c \\ 0 & 0 & a & -b \end{array}\right\},\]
also
\[b^2-ac = n, \tag{16.}\]
so reduciren sich die Gleichungen \Go{de-q-F26-3-6}{(6.)}, \Go{de-F26-s3}{§ 3} auf \(\Alpha\Tau = \Tau\Alpha'\), und mithin sind die Grössen \(\tau_{\alpha\beta}\) nur der Bedingung\NFolio{F26}{295}
\[a\tau_{22}+2b\tau_{12}+c\tau_{11} = 0 \tag{17.}\]
unterworfen. Sind daher \(\alpha\) und \(\beta\) die beiden (reellen) Wurzeln der Gleichung \(a\lambda^2+2b\lambda+c = 0\), so kann man setzen
\[\tau_{11} = \varkappa+\lambda, \quad \tau_{12} = \alpha\varkappa+\beta\lambda, \quad \tau_{22} = \alpha^2\varkappa+\beta^2\lambda, \tag{18.}\]
und damit \(\Psi\) positiv sei, ist es nothwendig und hinreichend, dass die Ordinaten der complexen Variabeln \(\varkappa\) und \(\lambda\) positiv sind.

\emph{Endlich} will ich noch die Transformation
\[A = \left\{\begin{array}{cccccccc} -a & 1 & 0 & 0 & 0 & 0 & 0 & 0 \\ -b & 0 & 1 & 0 & 0 & 0 & 0 & 0 \\ -c & 0 & 0 & 1 & 0 & 0 & 0 & 0 \\ -d & 0 & 0 & 0 & 1 & a & b & c \\ 0 & 0 & 0 & 0 & 0 & n & 0 & 0 \\ 0 & 0 & 0 & 0 & 0 & 0 & n & 0 \\ 0 & 0 & 0 & 0 & 0 & 0 & 0 & n \\ -n & 0 & 0 & 0 & 0 & 0 & 0 & 0 \end{array}\right\}\]
untersuchen. Die Gleichungen \Go{de-q-F26-4-2}{(2.)}, \Go{de-F26-s4}{§ 4} sind für diesen Fall\FA{q-F26-9-19}
\[\left\{\begin{gathered} a\omega_1+b\omega_2+c\omega_3+d\omega_4+n\omega_8+m\omega_1 = 0, \\ \omega_1 = m\omega_2, \quad \omega_2 = m\omega_3, \quad \omega_3 = m\omega_4, \quad \omega_4 = m\omega_5, \\ a\omega_4+n\omega_5 = m\omega_6, \quad b\omega_4+n\omega_6 = m\omega_7, \quad c\omega_4+n\omega_7 = m\omega_8. \end{gathered}\right. \tag{19.}\]
Daher ist
\[\begin{gathered} \omega_1 = m^4, \quad \omega_2 = m^3, \quad \omega_3 = m^2, \quad \omega_4 = m, \quad \omega_5 = 1, \\ \omega_6 = m_0+a, \quad \omega_7 = m_0^2+am_0+b, \quad \omega_8 = m_0^3+am_0^2+bm_0+c \end{gathered}\]
und, falls
\[\varphi(r) = r^8+ar^7+br^6+cr^5+dr^4+cnr^3+bn^2r^2+an^3r+n^4\]
gesetzt wird, \(\varphi(m) = 0\). Ist \(m\) eine mehrfache Wurzel dieser Gleichung, so sind, weil die Gleichungen \Go{de-q-F26-9-19}{(19.)} nur eine Lösung zulassen, die entsprechenden Elementartheiler nicht alle vom ersten Grade. Ich nehme daher an, dass die Wurzeln dieser Gleichung alle einfach sind und dem absoluten Betrage nach gleich \(\sqrt{n}\). Nun ist
\[\sum_{\lambda}{}_1^4(\omega_\lambda\omega^{(0)}_{4+\lambda}-\omega_{4+\lambda}\omega^{(0)}_\lambda) = 4m^4+3am^3+2bm^2+cm-c\frac{n}{m}-2b\frac{n^2}{m^2}-3a\frac{n^3}{m^3}-\frac{4n^4}{m^4}.\]
Addirt man dazu \(m^{-4}\varphi(m) = 0\), so wird dieser Ausdruck gleich \(D_r(r^{-3}\varphi(r))\) für \(r = m\). Demnach muss \(m\) so gewählt werden, dass \(im^{-3}\varphi'(m)\) positiv \NFolio{F26}{296}ist, was immer für eine der beiden Wurzeln eines Paares conjugirt complexer Wurzeln eintritt. Diese Wurzeln erster Art seien \(m_\alpha\) \((\alpha = 1,\penalty300  2,\penalty300  3,\penalty300  4)\). Dann erhält man zur Bestimmung der Parameter \(\tau_{\alpha\beta}\) die Gleichungen\FA{q-F26-9-20}
\[\left\{\begin{aligned} m^4\tau_{11}+m^3\tau_{21}+m^2\tau_{31}+m\tau_{41} &= 1, \\ m^4\tau_{12}+m^3\tau_{22}+m^2\tau_{32}+m\tau_{42} &= m_0+a, \\ m^4\tau_{13}+m^3\tau_{23}+m^2\tau_{33}+m\tau_{43} &= m_0^2+am_0+b, \\ m^4\tau_{14}+m^3\tau_{24}+m^2\tau_{34}+m\tau_{44} &= m_0^3+am_0^2+bm_0+c \end{aligned}\right. \tag{20.}\]
für \(m = m_\alpha\). Der ersten zufolge ist identisch
\[(1-\tau_{11}x^4-\tau_{21}x^3-\tau_{31}x^2-\tau_{41}x) = \Pi\left(1-\frac{x}{m_\alpha}\right),\]
also, wenn man\FA{q-F26-9-21}
\[p = -\frac{1}{\Pi(m_\alpha)}, \quad q = \frac{\sum(m_\alpha)}{\Pi(m_\alpha)}, \quad r = -\sum\frac{1}{m_\alpha m_\beta}, \quad s = \sum\frac{1}{m_\alpha} \tag{21.}\]
setzt,
\[\tau_{11} = p, \quad \tau_{21} = q, \quad \tau_{31} = r, \quad \tau_{41} = s.\]
Reducirt man die folgenden Gleichungen \Go{de-q-F26-9-20}{(20.)}, in denen \(m_0 = \frac{n}{m}\) ist, mittelst der Gleichung \(1-pm^4-qm^3-rm^2-sm = 0\) auf den dritten Grad, so müssen alle ihre Coefficienten verschwinden, und man erhält so die Grössen \(\tau_{\alpha\beta}\) alle durch die vier Grössen \Go{de-q-F26-9-21}{(21.)} ausgedrückt. Sind \(n_1, \ldots n_4\) Variabeln, so lassen sich diese Ausdrücke in die identische Gleichung
\[\left\{\begin{aligned} p\sum \tau_{\varkappa\lambda}n_\varkappa n_\lambda = {}& (pn_1+qn_2+rn_3+sn_4)^2+n(pn_2+qn_3+rn_4)^2 \\ & +n^2(pn_3+qn_4)^2+n^3(pn_4)^2 \end{aligned}\right. \tag{22.}\]
zusammenfassen, und zwischen den Coefficienten von \(\varphi(r)\) und den Grössen \Go{de-q-F26-9-21}{(21.)} erhält man die Gleichungen
\[\begin{aligned} ap &= q-nps, \\ bp &= r-nqs-n^2pr, \\ cp &= s-nrs-n^2qr-n^3pq, \\ dp &= -1-ns^2-n^2r^2-n^3q^2-n^4p^2, \end{aligned}\]
welche sich auch leicht aus der Formel
\[(px^4+qx^3+rx^2+sx-1)(x^4-snx^3-rn^2x^2-qn^3x-pn^4) = p\varphi(x)\]
herleiten lassen.

Zürich, im Januar 1883.

\selectlanguage{german}\frenchspacing
\UnitStart{F27}{1}{1884a. Gruppen von Thetacharakteristiken}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 96 (1884), pp.~81–99}
\NFolio{F27}{81}\ChapTitle{Ueber Gruppen von Thetacharakteristiken.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
Unter den Thetafunctionen \(k^{\text{ten}}\) Grades von \(\varrho\) Variabeln, welche bei Vermehrung der Argumente um simultane Perioden mit den nämlichen Exponentialfactoren multiplicirt werden, sind genau \(k^{\varrho}\) linear unabhängig. Darunter giebt es auch solche, welche bereits den \(k^{\text{ten}}\) Theil einiger der ursprünglichen Perioden zu Perioden haben. Die Anzahl der linearunabhängigen unter diesen ist kleiner als \(k^{\varrho}\) und wird gleich 1 für die Functionen, welche Thetafunctionen ersten Grades mit den kleineren Perioden sind, also aus den Thetafunctionen ersten Grades mit den gegebenen Perioden durch eine Transformation \(k^{\text{ten}}\) Grades entstehen.

In der folgenden Arbeit beschränke ich mich (\Go{de-F27-s4}{§§ 4} und 5) auf die Betrachtung von Thetafunctionen \emph{zweiten} Grades, deren zweites logarithmisches Differential ungeändert bleibt, wenn das Argument um gewisse \emph{halbe} Perioden vermehrt wird, nachdem ich zur Vorbereitung (\Go{de-F27-s1}{§§ 1}--3) die aus den Thetacharakteristiken gebildeten \emph{Gruppen} untersucht habe. Mit Hülfe dieser Functionen gelangt man zu einer schärferen Einsicht in das Wesen der Formeln, welche die Herren \emph{Stahl} (dieses Journal Bd. 88), \emph{Nöther} (Math. Ann. Bd. 16) und \emph{Prym} (Untersuchungen über die \emph{Riemann}sche Thetaformel, Leipzig 1882) auf anderen Wegen gefunden haben. Ich bediene mich derselben Bezeichnungen wie in meiner Arbeit „\Go{de-F21}{Ueber das Additionstheorem der Thetafunctionen mehrerer Variabeln}“ (dieses Journal Bd. 89), die ich der Kürze halber mit \emph{T.} citiren werde.

\Head{\SecMark{F27-s1}{§ 1}§ 1.}
In der folgenden Untersuchung sind zwei Charakteristiken immer als gleich bezeichnet, wenn sie mod. 2 congruent sind. Alle Combinationen von \(\gamma\) unabhängigen Charakteristiken \(R_1\), \(R_2\), \(\ldots\) \(R_\gamma\) bilden nebst \(O\) eine \emph{Gruppe} \(\mathfrak{R}\) von \(c = 2^\gamma\) Charakteristiken. Die Zahl \(\gamma\) heisst der \emph{Rang}, die \NFolio{F27}{82}Zahl \(c\) die \emph{Ordnung} der Gruppe (dieses Journal Bd. 86, S. 219). Das System der \(\gamma\) Charakteristiken \(R_\lambda\) oder irgend ein anderes System von \(\gamma\) unabhängigen Charakteristiken der Gruppe heisst eine \emph{Basis} von \(\mathfrak{R}\). Allgemeiner nenne ich die \(2^\gamma\) wesentlichen Combinationen von \(\gamma+1\) wesentlich unabhängigen Charakteristiken \(C\), \(C_1\), \(\ldots\) \(C_\gamma\) ein \emph{vollständiges System} \(\mathfrak{C}\) vom Range \(\gamma\) und der Ordnung \(c\) und irgend \(\gamma+1\) wesentlich unabhängige Charakteristiken desselben eine Basis von \(\mathfrak{C}\). (Vgl. \emph{Prym}, l. c. S. 86). Damit ein vollständiges System eine Gruppe sei, ist nothwendig und hinreichend, dass es die Charakteristik \(O\) enthalte. Zählt man zu allen Charakteristiken eines vollständigen Systems eine bestimmte Charakteristik \(H\) hinzu, so erhält man wieder ein vollständiges System, das ich mit \(H\mathfrak{C}\) bezeichne. Die \(2^{2\varrho-\gamma}\) verschiedenen vollständigen Systeme, die auf diese Art aus einem erhalten werden, bilden einen Complex vollständiger Systeme. Unter denselben befindet sich nur eine einzige Gruppe, die sich ergiebt, wenn man für \(H\) irgend eine in \(\mathfrak{C}\) enthaltene Charakteristik wählt, und die aus allen Summen einer geraden Anzahl der Basischarakteristiken \(C\), \(C_1\), \(\ldots\) \(C_\gamma\) besteht. Sie soll die dem vollständigen Systeme \(\mathfrak{C}\) entsprechende Gruppe genannt werden.

Zwei Charakteristiken \(A\) und \(B\) heissen \emph{syzygetisch} oder \emph{azygetisch}, je nachdem \(|A, B| \equiv 0\) oder 1 ist. Um von den gegenseitigen Beziehungen der Charakteristiken einer Gruppe \(\mathfrak{R}\) eine genauere Vorstellung zu gewinnnen\Sic{f236}, untersuche man zunächst, ob es in \(\mathfrak{R}\) ausser \(O\) noch andere Charakteristiken \(P\) giebt, die mit allen Charakteristiken \(R_0\), \(R_1\), \(\ldots\) \(R_{c-1}\) von \(\mathfrak{R}\) syzygetisch sind, also den \(c\) Congruenzen\FA{q-F27-1-1}
\[|P, R_\lambda| \equiv 0 \qquad (\lambda = 0, 1, \ldots c-1) \tag{1.}\]
genügen. Dazu reicht es aus, dass \(P\) die \(\gamma\) unabhängigen Congruenzen
\[|P, R_\varkappa| \equiv 0 \qquad (\varkappa = 1, 2, \ldots \gamma)\]
befriedigt. Sind \(P\) und \(P'\) zwei ihnen genügende Charakteristiken, so ist auch \(PP'\) eine solche. Demnach bilden alle Charakteristiken \(P\) eine Gruppe \(\mathfrak{P}\), welche ich die \emph{syzygetische Untergruppe} von \(\mathfrak{R}\) nenne. Sind \(P_0\), \(P_1\), \(\ldots\) \(P_{a-1}\) die \(a = 2^\alpha\) Charakteristiken derselben, so besteht nach \Go{de-q-F27-1-1}{(1.)} zwischen je zwei derselben die Beziehung\FA{q-F27-1-2}
\[|P_\varkappa, P_\lambda| \equiv 0. \tag{2.}\]
Zwei Charakteristiken \(A\) und \(B\) heissen mod. \(\mathfrak{P}\) \emph{äquivalent}, wenn \(AB\) in \(\mathfrak{P}\) enthalten ist. Sind \(A\), \(A'\), \(B\), \(B'\) vier Charakteristiken von \(\mathfrak{R}\), und ist \(A \equiv A'\) und \(B \equiv B' \pmod{\mathfrak{P}}\), so ist nach \Go{de-q-F27-1-1}{(1.)} und \Go{de-q-F27-1-2}{(2.)}:\NFolio{F27}{83}
\[|A, B| \equiv |A', B'|.\]

Ist \(a < c\), so giebt es in \(\mathfrak{R}\) mindestens zwei azygetische Charakteristiken \(Q_1\) und \(Q_2\). Ist dann \(P\) irgend eine Charakteristik von \(\mathfrak{P}\), so ist \(PQ_1Q_2\) sowohl mit \(Q_1\) als auch mit \(Q_2\) azygetisch. Man untersuche nun, ob es in \(\mathfrak{R}\) eine Charakteristik \(Q_3\) giebt, die mit \(Q_1\) und \(Q_2\) azygetisch ist und nicht äquivalent \(Q_1Q_2 \pmod{\mathfrak{P}}\) ist; sodann eine Charakteristik \(Q_4\), die mit \(Q_1\), \(Q_2\) und \(Q_3\) azygetisch ist; ferner eine Charakteristik \(Q_5\), die mit \(Q_1\), \(Q_2\), \(Q_3\) und \(Q_4\) azygetisch ist und nicht ihrer Summe mod. \(\mathfrak{P}\) äquivalent ist u. s. w. Setzt man dies Verfahren so weit als möglich fort, so erhält man \(\beta\) Charakteristiken \(Q_1\), \(Q_2\), \(\ldots\) \(Q_\beta\) der Gruppe \(\mathfrak{R}\), die folgende Eigenschaften haben: I. Je zwei derselben sind azygetisch,\FA{q-F27-1-3}
\[|Q_\lambda, Q_\mu| \equiv 1 \qquad (\lambda \lessgtr \mu). \tag{3.}\]
II. \(Q_1Q_2 \ldots Q_{2\lambda+1}\) ist nicht in \(\mathfrak{P}\) enthalten. III. Es giebt in \(\mathfrak{R}\) keine mit \(Q_1\), \(\ldots\) \(Q_\beta\) azygetische Charakteristik, ausser
\[Q = Q_1Q_2 \ldots Q_\beta,\]
wenn \(\beta\) gerade ist.

Diese Charakteristiken sind \(\pmod{\mathfrak{P}}\) unabhängig, d. h. keine Combination derselben ist in \(\mathfrak{P}\) enthalten. Denn sei \(R\) eine Combination von \(\varkappa\) unter ihnen und zunächst \(\varkappa < \beta\). Ist dann \(Q_\lambda\) unter jenen \(\varkappa\) Charakteristiken enthalten, \(Q_\mu\) aber nicht, so ist \(|R, Q_\lambda| \equiv \varkappa-1\) und \(|R, Q_\mu| \equiv \varkappa\), also \(|R, Q_\lambda Q_\mu| \equiv 1\), und mithin ist \(R\) nicht in \(\mathfrak{P}\) enthalten. Ferner ist \(R = Q_1Q_2 \ldots Q_\beta\), wenn \(\beta\) ungerade ist, zufolge der Eigenschaft II., und wenn \(\beta\) gerade ist, zufolge der Congruenz \(|R, Q_1| \equiv 1\) nicht in \(\mathfrak{P}\) enthalten.

Wenn es in \(\mathfrak{R}\) eine Charakteristik \(R\) giebt, die sich nicht aus \(Q_1\), \(Q_2\), \(\ldots\) \(Q_\beta\) und den Charakteristiken von \(\mathfrak{P}\) zusammensetzen lässt, so sei etwa
\[|R, Q_1| \equiv 0, \ldots \quad |R, Q_\varkappa| \equiv 0, \quad |R, Q_{\varkappa+1}| \equiv 1, \ldots \quad |R, Q_\beta| \equiv 1.\]
Dann genügen \(S = RQ_1 \ldots Q_\varkappa\) und \(T = RQ_{\varkappa+1} \ldots Q_\beta\) den Congruenzen
\[|S, Q_\lambda| \equiv \varkappa-1, \quad |T, Q_\lambda| \equiv \beta-\varkappa \qquad (\lambda = 1, 2, \ldots \beta).\]
Der Eigenschaft III. zufolge sind daher \(\varkappa-1\) und \(\beta-\varkappa\) gerade, also \(\beta\) ungerade. Jede der etwa vorhandenen Charakteristiken \(R\) lässt sich also durch Hinzufügung einiger der Charakteristiken \(Q_\lambda\) so abändern, dass sie den Congruenzen\FA{q-F27-1-4}
\[|R, Q_\lambda| \equiv 0 \qquad (\lambda = 1, 2, \ldots \beta) \tag{4.}\]
genügt. Bilden \(P_1\), \(\ldots\) \(P_\alpha\) eine Basis von \(\mathfrak{P}\), so kann man folglich eine \NFolio{F27}{84}Anzahl den Gleichungen \Go{de-q-F27-1-4}{(4.)} genügender Charakteristiken \(R_1\), \(\ldots\) \(R_\delta\) so bestimmen, dass sie zusammen mit \(P_1\), \(\ldots\) \(P_\alpha\), \(Q_1\), \(\ldots\) \(Q_\beta\) eine Basis von \(\mathfrak{R}\) bilden. Die Charakteristik \(Q = Q_1 \ldots Q_\beta\) genügt dann nach \Go{de-q-F27-1-1}{(1.)} den Congruenzen
\[|Q, P_\lambda| \equiv 0, \qquad (\lambda = 1, 2, \ldots \alpha)\]
nach \Go{de-q-F27-1-4}{(4.)} den Congruenzen
\[|Q, R_\lambda| \equiv 0, \qquad (\lambda = 1, 2, \ldots \delta)\]
und weil \(\beta\) ungerade ist, nach \Go{de-q-F27-1-3}{(3.)} den Congruenzen
\[|Q, Q_\lambda| \equiv 0 \qquad (\lambda = 1, 2, \ldots \beta)\]
und mithin auch den Congruenzen \(|Q, R| \equiv 0\), wo \(R\) irgend eine Charakteristik von \(\mathfrak{R}\) ist. Demnach ist \(Q\) in der Gruppe \(\mathfrak{P}\) enthalten, im Widerspruch mit der Eigenschaft II. Folglich muss \(\delta = 0\) sein, und \(P_1\), \(\ldots\) \(P_\alpha\), \(Q_1\), \(\ldots\) \(Q_\beta\) bilden eine Basis von \(\mathfrak{R}\). Ferner muss \(\beta\) gerade sein, weil sonst \(Q\) mit allen Charakteristiken einer Basis von \(\mathfrak{R}\) syzygetisch und mithin in \(\mathfrak{P}\) enthalten wäre. Es ergiebt sich also der Satz:

I. \emph{Die Differenz zwischen dem Rang einer Gruppe und dem ihrer syzygetischen Untergruppe ist stets eine gerade Zahl.}

Ich will daher \(\beta\) durch \(2\beta\) ersetzen. Jede Gruppe hat demnach eine Basis, deren Charakteristiken den Congruenzen\FA{q-F27-1-5}
\[|P_\varkappa, P_\lambda| \equiv 0, \quad |P_\varkappa, Q_\lambda| \equiv 0, \quad |Q_\varkappa, Q_\lambda| \equiv 1 \tag{5.}\]
genügen, und welche ich eine \emph{normale Basis} nennen will. Ist z. B. \(\mathfrak{R}\) die aus allen \(2^{2\varrho}\) Charakteristiken gebildete Gruppe, so besteht \(\mathfrak{P}\) nach \emph{T.} S. 191 nur aus der Charakteristik \(O\). Daher giebt es \(2\varrho\) unabhängige Charakteristiken, von denen je zwei azygetisch sind.

Da die \(\alpha+2\beta\) Charakteristiken\FA{q-F27-1-6}
\[P_1, \ldots P_\alpha, \quad Q_1, \ldots Q_{2\beta} \tag{6.}\]
unabhängig sind, so kann man eine Charakteristik \(X = Q_{2\beta+1}\) finden, welche den Congruenzen
\[|P_1, X| \equiv 1, \quad |P_\varkappa, X| \equiv 0, \quad |Q_\lambda, X| \equiv 1 \qquad (\varkappa = 2, \ldots \alpha; \lambda = 1, \ldots 2\beta)\]
genügt. Dann befriedigt \(Q_{2\beta+1}P_1 = Q_{2\beta+2}\) dieselben Congruenzen, und die \(\alpha+2\beta+1\) Charakteristiken \(P_2\), \(\ldots\) \(P_\alpha\); \(Q_1\), \(\ldots\) \(Q_{2\beta+2}\) sind unabhängig. Denn bestände zwischen ihnen eine Relation, so könnten in derselben \(Q_{2\beta+1}\) und \(Q_{2\beta+2}\) nicht beide fehlen, weil die Charakteristiken \Go{de-q-F27-1-6}{(6.)} unabhängig sind, und aus demselben Grunde nicht beide zugleich vorkommen, da \(Q_{2\beta+1}Q_{2\beta+2} = P_1\) ist. Käme aber nur eine von ihnen vor, so wäre diese eine Combination \NFolio{F27}{85}der Charakteristiken \Go{de-q-F27-1-6}{(6.)}, also, wie alle diese Combinationen, mit \(P_1\) syzygetisch, wider die Voraussetzung.

In derselben Weise kann man \(P_2\) in eine Summe von zwei azygetischen Charakteristiken \(Q_{2\beta+3}\) und \(Q_{2\beta+4}\) zerlegen, die den Congruenzen
\[|P_2, X| \equiv 1, \quad |P_\varkappa, X| \equiv 0, \quad |Q_\lambda, X| \equiv 1 \qquad (\varkappa = 3, \ldots \alpha; \lambda = 1, \ldots 2\beta+2)\]
genügen. Indem man so fortfährt, erhält man den Satz:

II. \emph{Jede Gruppe hat eine Basis}
\[Q_1, Q_2, \ldots Q_{2\beta}, \quad P_1 = Q_{2\beta+1}Q_{2\beta+2}, \quad P_2 = Q_{2\beta+3}Q_{2\beta+4}, \ldots P_\alpha = Q_{2\beta+2\alpha-1}Q_{2\beta+2\alpha},\]
\emph{wo \(Q_1\), \(\ldots\) \(Q_{2\beta+2\alpha}\) unabhängige Charakteristiken sind, von denen je zwei azygetisch sind.}

Drei Charakteristiken \(A\), \(B\), \(C\) heissen syzygetisch oder azygetisch, je nachdem \(|A,\penalty300  B,\penalty300  C| \equiv 0\) oder 1 ist. Wenn die Charakteristiken zweier Systeme \(A\), \(A_1\), \(A_2\), \(\ldots\) und \(B\), \(B_1\), \(B_2\), \(\ldots\) einander paarweise entsprechen (\(A_\alpha\) und \(B_\alpha\)), und wenn für je drei Paare entsprechender Charakteristiken
\[|A_\alpha, A_\beta, A_\gamma| \equiv |B_\alpha, B_\beta, B_\gamma|\]
ist, und wenn die wesentlichen Relationen zwischen den Charakteristiken des einen Systems die nämlichen sind, wie die zwischen denen des andern, so heissen die beiden Systeme \emph{äquivalent} (\emph{T.} Einleitung). Da \(|O,\penalty300  A,\penalty300  B| = |A,\penalty300  B|\) ist, so reducirt sich die erste Bedingung, falls in beiden Systemen die Charakteristiken \(O\) und \(O\) einander entsprechen, auf die Congruenzen \(|A_\alpha,\penalty300  A_\beta| \equiv |B_\alpha,\penalty300  B_\beta|\) zwischen den unabhängigen Charakteristiken beider Systeme. Sei nun \(A_\lambda\) die Charakteristik, in welcher \(\mu_\lambda = 1\), \(\nu_\lambda = 0\), \(B_\lambda\) die, in welcher \(\mu_\lambda = 0\), \(\nu_\lambda = 1\) und beide Mal alle andern Zahlen \(\mu_\varkappa\) und \(\nu_\varkappa\) Null sind. Setzt man dann
\[Q_1 = B_1, \quad Q_2 = A_1B_1, \quad Q_3 = A_1B_2, \quad Q_4 = A_1A_2B_2,\]
allgemein
\[Q_{2\lambda-1} = A_1 \ldots A_{\lambda-1}B_\lambda, \quad Q_{2\lambda} = A_1 \ldots A_\lambda B_\lambda, \qquad (\lambda = 1, 2, \ldots \beta)\]
ferner
\[P_1 = A_{\beta+1}, \ldots P_\alpha = A_{\beta+\alpha},\]
so bestehen zwischen diesen Charakteristiken die Beziehungen \Go{de-q-F27-1-5}{(5.)}. Bildet man die Gruppe, deren Basis diese Charakteristiken bilden, so erhält man den Satz:

III. \emph{Zu jeder Gruppe von Charakteristiken giebt es eine äquivalente Gruppe, in welcher der Charakteristik \(O\) wieder \(O\) entspricht, und welche aus allen Charakteristiken besteht, in denen \(\mu_1\), \(\ldots\) \(\mu_{\alpha+\beta}\), \(\nu_1\), \(\ldots\) \(\nu_\beta\) die Werthe 0 und 1 haben, dagegen \(\mu_{\alpha+\beta+1}\), \(\ldots\) \(\mu_\varrho\), \(\nu_{\beta+1}\), \(\ldots\) \(\nu_\varrho\) gleich Null sind.}

\NFolio{F27}{86}\Head{\SecMark{F27-s2}{§ 2}§ 2.}
Da \(P_1\), \(\ldots\) \(P_\alpha\), \(Q_1\), \(\ldots\) \(Q_{2\beta}\) unabhängig sind, so haben die \(\alpha+2\beta\) Congruenzen
\[|X, P_\varkappa| \equiv 0, \quad |X, Q_\lambda| \equiv 0\]
\(2^{2\varrho-\alpha-2\beta}\) unabhängige\Sic{f237} Lösungen. Zu ihnen gehören die \(2^\alpha\) Charakteristiken von \(\mathfrak{P}\), und mithin ist \(2^{2\varrho-\alpha-2\beta} \geq 2^\alpha\) oder
\[\alpha+\beta \leq \varrho. \tag{1.}\]
Addirt man zu allen Charakteristiken von \(\mathfrak{R}\) eine willkürliche Charakteristik \(A\), so erhält man das vollständige System \(\mathfrak{A} = A\mathfrak{R}\). Ist \(g\) die Anzahl der geraden und \(h\) die der ungeraden Charakteristiken desselben, so ist \(g+h = 2^{\alpha+2\beta}\) und \(g-h = \sum(W)\), wo \(W\) alle Charakteristiken von \(\mathfrak{A}\) durchläuft. Ist \(AQ_\lambda = A_\alpha\)\Sic{f238}, so ist jede solche Charakteristik \(W\) das Product aus einer wesentlichen Combination \(V\) der Charakteristiken \(A\), \(A_1\), \(\ldots\) \(A_{2\beta}\) und irgend einer Combination \(U\) der Charakteristiken von \(\mathfrak{P}\). Da \(AV\) in \(\mathfrak{R}\) enthalten ist, so ist nach \Go{de-q-F27-1-1}{(1.)} \Go{de-F27-s1}{§ 1}
\[|U, AV| \equiv 0,\]
also
\[(W) = (UV) = (U)(V)(U, V) = (U)(U, A)(V)\]
und folglich
\[\sum(W) = (\sum(U)(U, A))(\sum(V)).\]
Nun ist aber
\[\sum(U)(U, A) = (1+(P_1)(P_1, A)) \ldots (1+(P_\alpha)(P_\alpha, A)) = 2^\alpha\varepsilon,\]
wo \(\varepsilon = 1\) ist, wenn für \(\lambda = 1\), 2, \(\ldots\) \(\alpha\) \((P_\lambda) = (P_\lambda, A)\) oder \((AP_\lambda) = (A)\) ist, dagegen \(\varepsilon = 0\) ist, wenn dies nicht der Fall ist. Da ferner nach \Go{de-q-F27-1-3}{(3.)} \Go{de-F27-s1}{§ 1} je drei der Charakteristiken \(A\), \(A_1\), \(\ldots\) \(A_{2\beta}\) azygetisch sind, so ist nach \emph{T.} S. 212
\[(AA_1 \ldots A_{2\lambda}) = (A)(A_1) \ldots (A_{2\lambda})(-1)^\lambda\]
und daher
\[2i\sum(V) = (1+i(A))(1+i(A_1)) \ldots (1+i(A_{2\beta}))-(1-i(A))(1-i(A_1)) \ldots (1-i(A_{2\beta})),\]
oder wenn \(\nu\) der Charakteristiken \(A_\lambda\) ungerade sind, gleich
\[(1-i)^\nu(1+i)^{2\beta+1-\nu}-(1+i)^\nu(1-i)^{2\beta+1-\nu},\]
und mithin
\[\sum(V) = (-1)^{\frac{(\beta-\nu)(\beta-\nu-1)}{2}}2^\beta.\]
Folglich ist\NFolio{F27}{87}
\[g-h = \varepsilon(-1)^{\frac{(\beta-\nu)(\beta-\nu-1)}{2}}2^{\alpha+\beta}. \tag{2.}\]
In dieser Formel ist \(\varepsilon = 1\), wenn alle Charakteristiken des Systems \(\mathfrak{A}\), die \emph{irgend} einer von ihnen mod. \(\mathfrak{P}\) äquivalent sind, denselben Charakter haben, sonst \(\varepsilon = 0\).

Sei \(\gamma = \alpha+2\beta\) und \(B\), \(B_1\), \(\ldots\) \(B_\gamma\) irgend eine Basis von \(\mathfrak{A}\), und sei \(f\) die Anzahl der Lösungen der Congruenzen\FA{q-F27-2-3}
\[(XB_\lambda) = (B_\lambda). \qquad (\lambda = 0, 1, \ldots \gamma) \tag{3.}\]
Dann ist
\[2^{\gamma+1}f = \sum\limits_{\alpha}(1+(B)(RB))(1+(B_1)(RB_1)) \ldots (1+(B_\gamma)(RB_\gamma)),\text{\Sic{f239}}\]
wo \(R\) alle Charakteristiken durchläuft. Entwickelt man das Product, so ist zunächst \(\sum 1 = 2^{2\varrho}\), ferner
\[\sum\limits_{R}(B_\varkappa)(RB_\varkappa)(B_\lambda)(RB_\lambda)(B_\mu)(RB_\mu) \ldots = \sum(R)^\xi(R, B_\varkappa B_\lambda B_\mu \ldots),\]
wo \(\xi\) die Anzahl der Charakteristiken \(B_\varkappa\), \(B_\lambda\), \(B_\mu \ldots\) bezeichnet. Ist \(\xi\) gerade, so ist \(B_\varkappa B_\lambda B_\mu \ldots\) nicht gleich \(O\), und daher die Summe gleich Null. Ist \(\xi\) ungerade, so ist sie gleich
\[(B_\varkappa B_\lambda B_\mu \ldots)\sum\limits_{R}(RB_\varkappa B_\lambda B_\mu \ldots) = (B_\varkappa B_\lambda B_\mu \ldots)2^\varrho.\]
Daher ist
\[2^{\gamma+1}f = 2^{2\varrho}+2^\varrho\sum(W),\]
wo \(W\) alle wesentlichen Combinationen von \(B\), \(B_1\), \(\ldots\) \(B_\gamma\), d. h. alle Charakteristiken von \(\mathfrak{A}\) durchläuft, oder
\[2^{\alpha+2\beta+1}f = 2^{2\varrho}+2^{\varrho+\alpha+\beta}\varepsilon(-1)^{\frac{(\beta-\nu)(\beta-\nu-1)}{2}}.\]
Ist \(\varepsilon = 1\) und \(\alpha+\beta = \varrho\), so ist
\[f = 2^{\varrho-\beta-1}(1+(-1)^{\frac{(\beta-\nu)(\beta-\nu-1)}{2}}).\]
Da den Gleichungen \Go{de-q-F27-2-3}{(3.)} stets die Charakteristik \(X = O\) genügt, so ist \(f \geq 1\). Mithin muss in diesem Falle \((\beta-\nu)(\beta-\nu-1)\) durch 4 theilbar sein, und folglich ist \(g-h = +2^\varrho\). Daher ergiebt sich der (für die Theorie der linearen Transformation wichtige) Satz:

IV. \emph{Ist \(g\) die Anzahl der geraden und \(h\) die der ungeraden Charakteristiken eines vollständigen Systems, so liegt \(g-h\) zwischen den Grenzen \(+2^\varrho\) und \(-2^{\varrho-1}\) und ist stets eine mit 1, 0 oder \(-1\) multiplicirte Potenz von 2, deren Exponent die halbe Summe des Ranges der dem System entsprechenden Gruppe und des Ranges ihrer syzygetischen Untergruppe ist.}

\NFolio{F27}{88}Ich habe \emph{T.} S. 196 gezeigt, dass die \(2^\varrho\) Charakteristiken eines \emph{Göpel}schen Systems entweder alle gerade, oder zur Hälfte gerade und zur Hälfte ungerade sind. Im letzteren Falle bilden die ungeraden Charakteristiken für sich ein vollständiges System, in dem \(g = 0\), \(h = 2^{\varrho-1}\), also \(g-h = -2^{\varrho-1}\) ist. Im ersteren Falle ist für das gesammte System \(g = 2^\varrho\), \(h = 0\), also \(g-h = +2^\varrho\). Die beiden oben für \(g-h\) gefundenen Grenzen sind also genau. Da
\[2^{\gamma+1}f = 2^{2\varrho}+2^\varrho(g-h)\]
ist, so liegt die Anzahl der Lösungen der Congruenzen \Go{de-q-F27-2-3}{(3.)} zwischen \(2^{2\varrho-\gamma}\) und \(2^{2\varrho-\gamma-2}\).

\Head{\SecMark{F27-s3}{§ 3}§ 3.}
Gegeben sei eine Gruppe \(\mathfrak{P}\) von \(n = 2^\nu\) Charakteristiken \(P_0\), \(P_1\), \(\ldots\) \(P_{n-1}\), von denen je zwei syzygetisch sind. Wir bestimmen dann alle Charakteristiken, die mit jeder Charakteristik von \(\mathfrak{P}\) syzygetisch sind. Bilden \(P_1\), \(\ldots\) \(P_\nu\) eine Basis von \(\mathfrak{P}\), so ist dazu nothwendig und hinreichend, dass eine solche Charakteristik den \(\nu\) unabhängigen Congruenzen
\[|Y, P_\lambda| \equiv 0 \qquad (\lambda = 1, 2, \ldots \nu)\]
genügt. Ihre Anzahl ist daher \(2^{2\varrho-\nu}\) und sie bilden eine Gruppe, von der \(\mathfrak{P}\) eine Untergruppe ist. Betrachtet man also zwei Lösungen nicht als verschieden, wenn sie mod. \(\mathfrak{P}\) äquivalent sind, so ist die Anzahl der verschiedenen Lösungen \(2^{2\varrho-2\nu}\), oder wenn man
\[\varrho = \nu+\sigma \tag{1.}\]
setzt, \(2^{2\sigma}\). Sind \(Q\) und \(R\) zwei dieser Lösungen, und ist
\[Q' \equiv Q, \quad R' \equiv R \pmod{\mathfrak{P}},\]
so ist
\[|Q, R| \equiv |Q', R'|.\]

Zählt man zu allen \(2^{2\sigma}\) Lösungen eine Charakteristik \(A\) hinzu, so erhält man ein vollständiges System \(\mathfrak{A}\), dessen Charakteristiken den Congruenzen
\[(X, P_\lambda) = (A, P_\lambda) \qquad (\lambda = 0, 1, \ldots n-1) \tag{2.}\]
genügen. Sind \(B\), \(C\), \(D\) irgend drei derselben und \(B'\), \(C'\), \(D'\) ihnen mod. \(\mathfrak{P}\) äquivalent, so ist
\[|B, C, D| \equiv |B', C', D'|.\]
Setzt man \((A, P_\lambda) = \varepsilon_\lambda\), so ist\NFolio{F27}{89}\FA{q-F27-3-3}
\[\varepsilon_\gamma = \varepsilon_\alpha\varepsilon_\beta, \quad \text{wenn} \quad P_\gamma = P_\alpha P_\beta \tag{3.}\]
ist. Dagegen können \(\varepsilon_1\), \(\ldots\) \(\varepsilon_\nu\) willkürlich gleich \(+1\) oder \(-1\) angenommen werden. Denn man kann immer \(A\) so bestimmen, dass es den \(\nu\) unabhängigen Congruenzen
\[(A, P_\lambda) = \varepsilon_\lambda \qquad (\lambda = 1, 2, \ldots \nu)\]
genügt. Das vollständige System \(\mathfrak{A}\) wird dann von allen Lösungen der Congruenzen
\[(X, P_\lambda) = \varepsilon_\lambda \qquad (\lambda = 0, 1, \ldots n-1) \tag{4.}\]
gebildet. Unter den so erhaltenen vollständigen Systemen ist besonders das bemerkenswerth, in welchem \(\varepsilon_\lambda = (P_\lambda)\) ist. Da \((P_\alpha, P_\beta) = +1\), also \((P_\alpha P_\beta) = (P_\alpha)(P_\beta)\) ist, so ist diese Annahme mit den Relationen \Go{de-q-F27-3-3}{(3.)} verträglich. Aus den Gleichungen
\[(X, P_\lambda) = (P_\lambda) \quad \text{oder} \quad (XP_\lambda) = (X)\]
folgt, dass alle Charakteristiken dieses Systems \(\mathfrak{A}\), die einer unter ihnen mod. \(\mathfrak{P}\) äquivalent sind, denselben Charakter haben.

Sind unter den mod. \(\mathfrak{P}\) verschiedenen Charakteristiken eines solchen Systems \(\mathfrak{A}\) \(g\) gerade und \(h\) ungerade, so ist \(g+h = 2^{2\sigma}\) und
\[2^{2\nu}(g-h) = \sum\limits_{R}(R)(1+(R, P_1)(P_1)) \ldots (1+(R, P_\nu)(P_\nu)),\]
wo \(R\) alle Charakteristiken durchläuft. Irgend ein Glied des entwickelten Productes hat die Form
\[(R)(R, P_\alpha)(P_\alpha)(R, P_\beta)(P_\beta)(R, P_\gamma)(P_\gamma) \ldots = (RP_\alpha P_\beta P_\gamma \ldots).\]
Da
\[\sum\limits_{R}(RP_\alpha P_\beta P_\gamma \ldots) = 2^\varrho\]
und die Anzahl der Glieder des entwickelten Productes \(2^\nu\) ist, so ist folglich
\[2^{2\nu}(g-h) = 2^{\varrho+\nu}\]
oder
\[g-h = 2^\sigma, \tag{5.}\]
also
\[g = 2^{\sigma-1}(2^\sigma+1), \quad h = 2^{\sigma-1}(2^\sigma-1). \tag{6.}\]
Ebenso gross ist die Anzahl der \(\sigma\)-reihigen Charakteristiken, die gerade oder ungerade sind.

Durchläuft \(S\) die mod. \(\mathfrak{P}\) verschiedenen Charakteristiken von \(\mathfrak{A}\), so ist also\FA{q-F27-3-7}
\[\sum(S) = 2^\sigma. \tag{7.}\] \NFolio{F27}{90}Durchlaufe ferner \(P\) die Charakteristiken von \(\mathfrak{P}\) und sei
\[f = \sum\limits_{P, S}(H, PS),\]
wo \(H\) irgend eine Charakteristik ist. Dann ist
\[2^\nu f = \sum\limits_{R}(H, R)(1+(R, P_1)(P_1)) \ldots (1+(R, P_\nu)(P_\nu)).\]
Irgend ein Glied des entwickelten Productes ist
\[(R, HP_\alpha P_\beta P_\gamma \ldots)(P_\alpha)(P_\beta)(P_\gamma) \ldots.\]
Nun ist aber
\[(P_\alpha)(P_\beta)(P_\gamma) \ldots = (P_\alpha P_\beta P_\gamma \ldots)\]
und
\[\sum(R, HP_\alpha P_\beta P_\gamma \ldots) = 2^{2\varrho},\]
wenn
\[H = P_\alpha P_\beta P_\gamma \ldots,\]
sonst aber gleich Null. Daher ist \(f = 0\), wenn \(H\) nicht in \(\mathfrak{P}\) enthalten ist, sonst aber \(f = 2^{2\varrho-\nu}(H)\). Gehört \(H\) der dem System \(\mathfrak{A}\) entsprechenden Gruppe an, ist also \(H \pmod{\mathfrak{P}}\) der Summe einer geraden Anzahl der Charakteristiken von \(\mathfrak{A}\) äquivalent, so ist \((H, P) = 1\). Mithin ist\FA{q-F27-3-8}
\[\sum\limits_{S}(H, S) = 0, \quad \sum\limits_{S}(P, S) = 2^{2\sigma}(P), \tag{8.}\]
wenn \(H\) nicht in \(\mathfrak{P}\) enthalten ist.

Besteht die Gruppe \(\mathfrak{P}\) nur aus der Charakteristik \(O\), so gehen die Formeln \Go{de-q-F27-3-7}{(7.)} und \Go{de-q-F27-3-8}{(8.)} in die Formeln \emph{T.} S. 191, \Go{de-q-F27-6-10}{(10.)} und (11.) über. Alle daselbst entwickelten Eigenschaften der Charakteristikensysteme sind dort aber aus diesen beiden Sätzen abgeleitet worden, und lassen sich daher auf die mod. \(\mathfrak{P}\) betrachteten Charakteristiken von \(\mathfrak{A}\) übertragen. Speciell giebt es in \(\mathfrak{A}\) \emph{Fundamentalsysteme} von \(2\sigma+2\) Charakteristiken, deren Summe \(O\) (d. h. in \(\mathfrak{P}\) enthalten) ist, und von denen je drei azygetisch sind, und über die Anzahl dieser Systeme bei vorgeschriebenen Charakteren gelten die \emph{T.} \Go{de-F21-s5}{§ 5} entwickelten Sätze.

Für \(\sigma = 1\) bilden die \(2^{2\sigma} = 4\) Charakteristiken von \(\mathfrak{A}\), von denen 1 ungerade und 3 gerade sind, ein Fundamentalsystem. Für \(\sigma = 2\) bilden die 6 ungeraden Charakteristiken, die sich unter den 16 Charakteristiken von \(\mathfrak{A}\) befinden, ein Fundamentalsystem, d. h. die Summe von je drei derselben ist gerade. Für \(\sigma = 3\) befinden sich in einem Fundamentalsystem \(A\), \(A_1\), \(\ldots\) \(A_7\) entweder 3 oder 7 ungerade. Die Summe \(G\) dieser ungeraden Charakteristiken ist gerade, dagegen sind, wenn \(\alpha\) und \(\beta\) verschieden sind, die 28 Charakteristiken \(GA_\alpha A_\beta\) sämmtlich ungerade.

\NFolio{F27}{91}\Head{\SecMark{F27-s4}{§ 4}§ 4.}
V. \emph{Ist \(\varphi(u)\) eine Thetafunction zweiten Grades, welche sich bei Vermehrung des Arguments um ganze Perioden ebenso ändert wie \(\vartheta^2[A](u)\), ausserdem aber die halben Perioden \(P\) und \(Q\) zu Perioden hat, so sind die denselben entsprechenden Charakteristiken syzygetisch.}

Unter einer Periode einer Thetafunction verstehe ich hier ein Grössensystem, welches für das zweite logarithmische Differential eine Periode (im gewöhnlichen Sinne) ist. Nach der Voraussetzung ist, wenn
\[P = \begin{pmatrix} \nu_1 \ldots \nu_\varrho \\ \mu_1 \ldots \mu_\varrho \end{pmatrix}, \quad Q = \begin{pmatrix} \nu'_1 \ldots \nu'_\varrho \\ \mu'_1 \ldots \mu'_\varrho \end{pmatrix}\]
ist,
\[\begin{aligned} \varphi(u+2P) &= e^{-4\pi i\sum\nu_\alpha u_\alpha-2\pi i\sum\tau_{\alpha\beta}\nu_\alpha\nu_\beta}\varphi(u), \\ \varphi(u+P) &= ce^{\sum a_\alpha u_\alpha}\varphi(u), \end{aligned}\]
wo \(c\), \(a_\alpha\) Constanten sind. Ersetzt man in der letzten Gleichung \(u\) durch \(u+P\), so erhält man
\[\varphi(u+2P) = c^2e^{2\sum a_\alpha u_\alpha+\frac{1}{2}\sum a_\alpha\mu_\alpha+\frac{1}{2}\sum\tau_{\alpha\beta}a_\alpha\nu_\beta},\text{\Sic{f240}}\]
und daher ist
\[a_\alpha = -2\pi i\nu_\alpha, \quad c = \sqrt{P}e^{-\frac{i\pi}{2}\sum\tau_{\alpha\beta}\nu_\alpha\nu_\beta},\]
wo \(\sqrt{P}\) eine der beiden Quadratwurzeln aus \((P)\) bedeutet. Demnach ist
\[\begin{aligned} \varphi(u+P) &= \sqrt{P}e^{-2\pi i\sum\nu_\alpha u_\alpha-\frac{i\pi}{2}\sum\tau_{\alpha\beta}\nu_\alpha\nu_\beta}\varphi(u), \\ \varphi(u+Q) &= \sqrt{Q}e^{-2\pi i\sum\nu'_\alpha u_\alpha-\frac{i\pi}{2}\sum\tau_{\alpha\beta}\nu'_\alpha\nu'_\beta}\varphi(u), \\ \varphi(u+PQ) &= \sqrt{PQ}e^{-2\pi i\sum(\nu_\alpha+\nu'_\alpha)u-\frac{i\pi}{2}\sum\tau_{\alpha\beta}(\nu_\alpha+\nu'_\alpha)(\nu_\beta+\nu'_\beta)}\varphi(u). \end{aligned}\text{\Sic{f241}}\]
Vermehrt man in der ersten Gleichung \(u\) um \(Q\), so findet man
\[\varphi(u+PQ) = \binom{P}{Q}\sqrt{P}\sqrt{Q}e^{-2\pi i\sum(\nu_\alpha+\nu'_\alpha)u-\frac{i\pi}{2}\sum\tau_{\alpha\beta}(\nu_\alpha+\nu'_\alpha)(\nu_\beta+\nu'_\beta)}\varphi(u).\text{\Sic{f242}}\]
Durch Vertauschung von \(P\) und \(Q\) ergiebt sich daraus
\[\binom{P}{Q} = \binom{Q}{P} \quad \text{oder} \quad (P, Q) = +1.\]
Ferner folgt aus den beiden letzten Gleichungen\NFolio{F27}{92}
\[\sqrt{PQ} = \sqrt{P}\sqrt{Q}\binom{P}{Q}.\]
Quadrirt man dieselbe, so erhält man \((PQ) = (P)(Q)\) oder \((P, Q) = 1\)\Fn{Sind \(P\) und \(Q\) azygetisch, so muss eine Thetafunction, die \(P\) und \(Q\) zu Perioden haben soll, mindestens vom vierten Grade sein.}.

Wenn also eine Thetafunction zweiten Grades gewisse halbe Perioden zu Perioden hat, so bilden die entsprechenden Charakteristiken eine Gruppe, von deren Elementen je zwei syzygetisch sind. Ist \(\mathfrak{P}\) eine Gruppe von derselben Art, wie im vorigen Paragraphen, so verstehe ich unter \(\sqrt{P_\alpha}\) (\(\alpha = 1,\penalty300  2,\penalty300  \ldots \nu\)) eine beliebige der beiden Wurzeln aus \((P_\alpha)\) und unter
\[\sqrt{P_\alpha P_\beta P_\gamma \ldots} \quad \text{den Ausdruck} \quad \sqrt{P_\alpha}\sqrt{P_\beta}\sqrt{P_\gamma} \ldots \binom{P_\alpha}{P_\beta}\binom{P_\alpha}{P_\gamma}\binom{P_\beta}{P_\gamma} \cdots\]
Nach \emph{T.} S. 198 ist dann auch, wenn \(\alpha\) und \(\beta\) irgend zwei der Indices von von\Sic{f243} 0 bis \(n-1\) bezeichnen,\FA{q-F27-4-1}
\[\sqrt{P_\alpha P_\beta} = \sqrt{P_\alpha}\sqrt{P_\beta}\binom{P_\alpha}{P_\beta}. \tag{1.}\]
Speciell ist, wenn \(P_0 = O\) ist, \(\sqrt{P_0} = +1\). Ist \(\sqrt{P_\lambda}\) (\(\lambda = 0,\penalty300  1,\penalty300  \ldots n-1\)) ein den Bedingungen \Go{de-q-F27-4-1}{(1.)} genügendes System der Wurzeln und \(\varepsilon_\lambda = \pm 1\), so genügt ihnen auch \(\varepsilon_\lambda\sqrt{P_\lambda}\), falls
\[\varepsilon_\alpha\varepsilon_\beta = \varepsilon_\gamma, \quad \text{wenn} \quad P_\alpha P_\beta = P_\gamma. \tag{2.}\]
Man kann also, wenn \(A\) eine beliebige Charakteristik ist, \(\varepsilon_\lambda\) gleich \((A, P_\lambda)\) oder \(\binom{P_\lambda}{A}\) oder \((P_\lambda)\) setzen. Das Product \(\vartheta[A](u+v)\vartheta[A](u-v)\) bezeichne ich (\emph{T.} S. 193) zur Abkürzung mit \(\vartheta[A](u+v)(u-v)\) oder noch kürzer mit \(\vartheta[A](u, v)\). Ich betrachte nun die Summe
\[\sum\limits_{\lambda}\binom{P_\lambda}{A}\sqrt{P_\lambda}\vartheta[AP_\lambda](u, v) = \varphi[A](u, v). \tag{3.}\]
Dieselbe ist eine Thetafunction zweiten Grades von \(u\) (und von \(v\)). Ist
\[P_\varkappa = \begin{pmatrix} \nu_1 \ldots \nu_\varrho \\ \mu_1 \ldots \mu_\varrho \end{pmatrix},\]
und vermehrt man \(u\) um die entsprechende halbe Periode (\emph{T.} S. 192), so erhält man
\[\varphi[A](u+P_\varkappa, v) = \chi_\varkappa\sum\limits_{\lambda}\binom{P_\lambda}{A}\binom{P_\varkappa}{P_\lambda A}\sqrt{P_\lambda}\vartheta[AP_\lambda P_\varkappa](u, v),\]
wo\NFolio{F27}{93}
\[\chi_\varkappa = e^{-i\pi\sum\mu_\alpha\nu_\alpha-2\pi i\sum\nu_\alpha u_\alpha-\frac{i\pi}{2}\tau_{\alpha\beta}\nu_\alpha\nu_\beta}\text{\Sic{f244}}\]
ist, also nur von \(u\) und \(P_\varkappa\), aber nicht von \(v\), \(A\), der Gruppe \(\mathfrak{P}\), und dem Vorzeichen der \(\sqrt{P_\lambda}\) abhängt. Ersetzt man in der letzten Summe \(P_\lambda\) durch \(P_\lambda P_\varkappa\), so wird dadurch, weil \(\mathfrak{P}\) eine Gruppe ist, nur die Reihenfolge der Summanden eine andere, und man erhält
\[\chi_\varkappa\sum\limits_{\lambda}\binom{P_\lambda}{A}\binom{P_\varkappa}{P_\varkappa P_\lambda}\sqrt{P_\varkappa P_\lambda}\vartheta[AP_\lambda](u, v)\]
oder nach \Go{de-q-F27-4-1}{(1.)}
\[\chi_\varkappa(P_\varkappa)\sqrt{P_\varkappa}\sum\limits_{\lambda}\binom{P_\lambda}{A}\sqrt{P_\lambda}\vartheta[AP_\lambda](u, v).\]
Demnach ist
\[\varphi[A](u+P_\varkappa, v) = \chi_\varkappa(P_\varkappa)\sqrt{P_\varkappa}\varphi[A](u, v). \tag{4.}\]
Sei jetzt \(\varphi(u)\) irgend eine Thetafunction zweiten Grades von \(u\), welche sich bei Vermehrung von \(u\) um ganze Perioden so ändert, dass \(\varphi(u) : \vartheta^2[A](u)\) ungeändert bleibt, ausserdem aber bei Vermehrung um die halben Perioden der Gruppe \(\mathfrak{P}\) so, dass \(\varphi(u) : \varphi[A](u, v)\) in sich selbst übergeht. Dieselbe genügt also den Gleichungen
\[\varphi(u+P_\varkappa) = \chi_\varkappa(P_\varkappa)\sqrt{P_\varkappa}\varphi(u) \qquad (\varkappa = 0, 1, \ldots n-1).\]

Zu den \(\nu\) unabhängigen Charakteristiken \(P_1\), \(\ldots\) \(P_\nu\) kann man \(\varrho-\nu = \sigma\) unabhängige Charakteristiken \(Q_1\), \(\ldots\) \(Q_\sigma\) so bestimmen, dass je zwei dieser \(\varrho\) Charakteristiken syzygetisch sind (\emph{T.} \Go{de-F21-s2}{§ 2}.). Sind dann \(Q_0\), \(Q_1 \ldots Q_{s-1}\) die \(s = 2^\sigma\) Combinationen von \(Q_1 \ldots Q_\sigma\), so bilden die \(2^\varrho\) Charakteristiken \(P_\alpha Q_\beta\) (\(\alpha = 0,\penalty300  1,\penalty300  \ldots n-1; \beta = 0,\penalty300  1,\penalty300  \ldots s-1\)) eine \emph{Göpel}sche Gruppe. Daher sind die \(2^\varrho\) Functionen \(\vartheta[P_\alpha Q_\beta](u, v)\) linear unabhängig, und mithin lässt sich \(\varphi(u)\) aus ihnen linear zusammensetzen
\[\varphi(u) = \sum\limits_{\alpha, \beta}c_{\alpha\beta}\vartheta[P_\alpha Q_\beta](u, v),\]
wo die Coefficienten \(c_{\alpha\beta}\) von \(u\) unabhängig sind. Vermehrt man \(u\) um \(P_\varkappa\), so erhält man
\[\varphi(u) = \sum\limits_{\alpha, \beta}c_{\alpha\beta}\binom{P_\varkappa}{P_\alpha Q_\beta}\sqrt{P_\varkappa}\vartheta[P_\alpha P_\varkappa Q_\beta](u, v),\]
und indem man alle diese Gleichungen zusammenzählt,
\[s\varphi(u) = \sum\limits_{\alpha, \beta, \varkappa}c_{\alpha\beta}\binom{P_\varkappa}{P_\alpha Q_\beta}\sqrt{P_\varkappa}\vartheta[P_\alpha P_\varkappa Q_\beta](u, v).\]
Ersetzt man \(P_\varkappa\) durch \(P_\varkappa P_\alpha\), so findet man\NFolio{F27}{94}
\[s\varphi(u) = \sum\limits_{\alpha, \beta, \varkappa}c_{\alpha\beta}\binom{P_\alpha P_\varkappa}{Q_\beta}(P_\alpha)\sqrt{P_\alpha}\sqrt{P_\varkappa}\vartheta[P_\varkappa Q_\beta](u, v),\]
oder wenn man
\[\sum\limits_{\alpha}c_{\alpha\beta}\binom{P_\alpha}{P_\alpha Q_\beta}\sqrt{P_\alpha} = sC_\beta\]
setzt,
\[\varphi(u) = \sum\limits_{\beta}C_\beta\left(\sum\limits_{\varkappa}\binom{P_\varkappa}{Q_\beta}\sqrt{P_\varkappa}\vartheta[Q_\beta P_\varkappa](u, v)\right)\]
oder
\[\varphi(u) = \sum\limits_{\beta}C_\beta\varphi[Q_\beta](u, v).\]
Die \(s\) Functionen \(\varphi[Q_\beta](u, v)\) der Variabeln \(u\) sind von einander unabhängig. Denn eine lineare Gleichung zwischen ihnen wäre eine solche zwischen den \(2^\varrho\) Functionen \(\vartheta[P_\alpha Q_\beta](u, v)\). Demnach lassen sich alle Functionen \(\varphi(u)\) von den oben angegebenen Eigenschaften aus \(s\) unter ihnen, die von einander unabhängig sind, linear zusammensetzen, und folglich besteht zwischen je \(s+1\) dieser Functionen eine lineare Gleichung mit constanten Coefficienten.

\Head{\SecMark{F27-s5}{§ 5}§ 5.}
Ist \(\mathfrak{R}\) irgend eine Gruppe von \(m = 2^\mu\) Charakteristiken \(R_0\), \(R_1\), \(R_2\), \(\ldots\), so bilden die \(2^{2\varrho-\mu}\) Lösungen \(S_0\), \(S_1\), \(S_2\), \(\ldots\) der \(m\) Congruenzen
\[|R_\varkappa, X| \equiv 0\]
ebenfalls eine Gruppe \(\mathfrak{S}\), welche die der Gruppe \(\mathfrak{R}\) \emph{adjungirte Gruppe} heisst (\emph{Prym}, l. c. S. 87). Die den Gruppen \(\mathfrak{R}\) und \(\mathfrak{S}\) gemeinsamen Charakteristiken bilden die syzygetische Untergruppe von \(\mathfrak{R}\) sowohl wie von \(\mathfrak{S}\). Sind \(A\) und \(B\) zwei beliebige Charakteristiken, so heissen dann \(\mathfrak{A} = A\mathfrak{R}\) und \(\mathfrak{B} = B\mathfrak{S}\) \emph{adjungirte vollständige Systeme}. Dieselben sind dadurch charakterisirt, dass jede Summe einer geraden Anzahl der Charakteristiken \(A\), \(A_1\), \(A_2\), \(\ldots\) von \(\mathfrak{A}\) mit jeder Summe einer geraden Anzahl der Charakteristiken \(B\), \(B_1\), \(B_2\), \(\ldots\) von \(\mathfrak{B}\) syzygetisch ist, also speciell
\[|A_\alpha A_\beta, B_\gamma B_\delta| \equiv 0\]
ist, und dass sich ihre Rangzahlen zu \(2\varrho\) ergänzen. Für zwei solche vollständigen Systeme hat Herr \emph{Prym} (l. c. S. 87) die Relation entwickelt\FA{q-F27-5-1}
\[\left\{ \begin{aligned} & 2^{\varrho-\mu}\sum(BA_\lambda)\vartheta[A_\lambda](u, v)\vartheta[A_\lambda](u', v') \\ = {} & (AB)\sum(AB_\lambda)\vartheta[B_\lambda](u, v')\vartheta[B_\lambda](u', v). \end{aligned} \right. \tag{1.}\] \NFolio{F27}{95}Ist \(\mathfrak{P}\) eine Untergruppe von \(\mathfrak{R}\), deren \(n = 2^\nu\) Charakteristiken \(P_0\), \(P_1\), \(\ldots\) \(P_{n-1}\) mit jeder Charakteristik von \(\mathfrak{R}\) syzygetisch sind, so ist \(\mathfrak{P}\) auch eine Untergruppe von \(\mathfrak{S}\) mit derselben Eigenschaft. Wählt man ferner \(A\) und \(B\) so, dass
\[|AB, P_\lambda| \equiv 0 \qquad (\lambda = 0, 1, \ldots n-1)\]
ist, so ist auch für je zwei Charakteristiken von \(\mathfrak{A}\) und \(\mathfrak{B}\)\FA{q-F27-5-2}
\[|A_\alpha, P_\lambda| \equiv |B_\beta, P_\lambda|. \tag{2.}\]
Durchläuft \(A_\alpha\) (\(\alpha = 0,\penalty300  1,\penalty300  \ldots 2^{\mu-\nu}-1\)) und \(B_\alpha\) (\(\alpha = 0,\penalty300  1,\penalty300  \ldots 2^{2\varrho-\mu-\nu}-1\)) nur die mod. \(\mathfrak{P}\) verschiedenen Charakteristiken von \(\mathfrak{A}\) und \(\mathfrak{B}\), so sind \(A_\alpha P_\lambda\) und \(B_\alpha P_\lambda\) alle Charakteristiken dieser beiden Systeme, und demnach lautet die Formel \Go{de-q-F27-5-1}{(1.)} nunmehr
\[\begin{aligned} & 2^{\varrho-\mu}\sum\limits_{\alpha, \lambda}(BA_\alpha P_\lambda)\vartheta[A_\alpha P_\lambda](u, v)\vartheta[A_\alpha P_\lambda](u', v') \\ = {} & (AB)\sum\limits_{\alpha, \lambda}(AB_\alpha P_\lambda)\vartheta[B_\alpha P_\lambda](u, v')\vartheta[B_\alpha P_\lambda](u', v). \end{aligned}\]
Vermehrt man \(u'\) um \(P_\varkappa\), so erhält man
\[\begin{aligned} & 2^{\varrho-\mu}\sum\limits_{\alpha, \lambda}(BA_\alpha P_\lambda)\binom{P_\varkappa}{A_\alpha P_\lambda}\vartheta[A_\alpha P_\lambda](u, v)\vartheta[A_\alpha P_\lambda P_\varkappa](u', v') \\ = {} & (AB)\sum\limits_{\alpha, \lambda}(AB_\alpha P_\lambda)\binom{P_\varkappa}{B_\alpha P_\lambda}\vartheta[B_\alpha P_\lambda](u, v')\vartheta[B_\alpha P_\lambda P_\varkappa](u', v). \end{aligned}\]
Multiplicirt man diese Gleichung mit \(\sqrt{P_\varkappa}\), summirt nach \(\varkappa\) von 0 bis \(n-1\) und ersetzt dann \(P_\varkappa\) durch \(P_\varkappa P_\lambda\), so findet man
\[\begin{aligned} & 2^{\varrho-\mu}\sum\limits_{\alpha}(BA_\alpha)\left[\sum\limits_{\lambda}(BA_\alpha, P_\lambda)\binom{P_\lambda}{A_\alpha}\sqrt{P_\lambda}\vartheta[A_\alpha P_\lambda](u, v)\right]\left[\sum\limits_{\varkappa}\binom{P_\varkappa}{A_\alpha}\sqrt{P_\varkappa}\vartheta[A_\alpha P_\varkappa](u', v')\right] \\ = {} & (AB)\sum\limits_{\alpha}(AB_\alpha)\left[\sum\limits_{\lambda}(AB_\alpha, P_\lambda)\binom{P_\lambda}{B_\alpha}\sqrt{P_\lambda}\vartheta[B_\alpha P_\lambda](u, v')\right]\left[\sum\limits_{\varkappa}\binom{P_\varkappa}{B_\alpha}\sqrt{P_\varkappa}\vartheta[B_\alpha P_\varkappa](u', v)\right]. \end{aligned}\]

Nach \Go{de-q-F27-5-2}{(2.)} ist \((BA_\alpha, P_\lambda) = +1\) und \((AB_\alpha, P_\lambda) = +1\). Ich ersetze ferner \(\mu\) durch \(\mu+\nu\), bezeichne also im Folgenden mit \(\mu\) nur die Anzahl der mod. \(\mathfrak{P}\) unabhängigen Charakteristiken von \(\mathfrak{R}\). Dann ist\FA{q-F27-5-3}
\[\left\{ \begin{aligned} & 2^{\sigma-\mu}\sum\limits_{\alpha}(BA_\alpha)\varphi[A_\alpha](u, v)\varphi[A_\alpha](u', v') \\ = {} & (AB)\sum\limits_{\alpha}(AB_\alpha)\varphi[B_\alpha](u, v')\varphi[B_\alpha](u', v). \end{aligned} \right. \tag{3.}\]
Speciell ergiebt sich für \(\mu = 0\) (und Abänderung der Bezeichnung)\FA{q-F27-5-4}
\[2^\sigma\varphi[A](u, v)\varphi[A](u', v') = \sum\limits_{\alpha}(AA_\alpha)\varphi[A_\alpha](u, v')\varphi[A_\alpha](u', v). \tag{4.}\]
Hier bedeutet \(A\) irgend eine Charakteristik, und \(A_\alpha\) durchläuft das System \NFolio{F27}{96}der \(2^{2\sigma}\) mod. \(\mathfrak{P}\) verschiedenen Charakteristiken, welche für alle Werthe von \(\alpha\) und \(\lambda\) den Congruenzen \(|A_\alpha,\penalty300  P_\lambda| \equiv |A,\penalty300  P_\lambda|\) genügen, also ein System, wie es in \Go{de-F27-s3}{§ 3} untersucht ist. Für \(\sigma = \varrho\) geht diese Formel in die über, welche Herr \emph{Prym} die \emph{Riemann}sche \emph{Thetaformel} genannt hat. In ähnlicher Weise, wie aus derselben die Gesammtheit der Thetarelationen abgeleitet werden kann, lässt sich die Formel \Go{de-q-F27-5-4}{(4.)} benutzen, um die Relationen zwischen den Functionen \(\varphi[A_\alpha](u, v)\) zu gewinnen, und es geht daraus hervor, dass diese von ähnlicher Beschaffenheit sind, wie die Relationen zwischen den Thetafunctionen von \(\sigma\) Variabeln.

\Head{\SecMark{F27-s6}{§ 6}§ 6.}
Für \(\sigma = 0\) ist die Gruppe \(\mathfrak{P}\) der \(2^\varrho\) Charakteristiken \(P_\lambda\) eine \emph{Göpel}sche Gruppe. Setzt man
\[\sum\sqrt{P_\lambda}\vartheta[AP_\lambda](u, v) = \varphi(u, v),\]
so besteht nach \Go{de-F27-s4}{§ 4} zwischen \(\varphi(u, v)\) und \(\varphi(u, v')\) eine lineare Relation \(\varphi(u,\penalty300  v) = c\varphi(u,\penalty300  v')\), wo \(c\) von \(u\) unabhängig ist, und mithin ist (vgl. \emph{T.} S. 200)
\[\varphi(u, v)\varphi(u', v') = \varphi(u, v')\varphi(u', v). \tag{1.}\]

Für \(\sigma = 1\) kann man nach \Go{de-F27-s3}{§ 3} zu der Gruppe \(\mathfrak{P}\) der \(2^{\varrho-1} = n\) Charakteristiken \(P_\lambda\) stets eine und mod. \(\mathfrak{P}\) nur eine Charakteristik \(A\) so bestimmen, dass die \(n\) Charakteristiken \(AP_\lambda\) sämmtlich ungerade werden (vgl. \emph{T.} S. 196). Nach \Go{de-F27-s4}{§ 4} besteht dann, wenn
\[\varphi(u, v) = \sum\sqrt{P_\lambda}\vartheta[AP_\lambda](u, v) = -\varphi(v, u)\]
gesetzt wird, zwischen den drei Functionen \(\varphi(u, v)\), \(\varphi(u, v')\) und \(\varphi(u, v'')\) eine lineare Relation, deren Coefficienten von \(u\) unabhängig sind. Die Verhältnisse derselben findet man, indem man der Reihe nach \(u = v\), \(v'\), \(v''\) setzt, und erhält so die Formel\FA{q-F27-6-2}
\[\varphi(u, v)\varphi(v', v'')+\varphi(u, v')\varphi(v'', v)+\varphi(u, v'')\varphi(v, v') = 0. \tag{2.}\]

Giebt man in dieser Gleichung den \(\sqrt{P_\lambda}\) alle möglichen Werthe und summirt die so erhaltenen Relationen, so findet man nach \emph{T.} S. 200:
\[\left\{ \begin{aligned} \sum\limits_{\lambda}(P_\lambda)[& \vartheta[AP_\lambda](u+v)(u-v)(v'+v'')(v'-v'') \\ {}+{} & \vartheta[AP_\lambda](u+v')(u-v')(v''+v)(v''-v) \\ {}+{} & \vartheta[AP_\lambda](u+v'')(u-v'')(v+v')(v-v')] = 0. \end{aligned} \right. \tag{3.}\]

Für \(\sigma = 2\) giebt es sechs mod. \(\mathfrak{P}\) verschiedene ungerade Charakteristiken \(A_1\), \(\ldots\) \(A_6\), für deren jede auch die \(n = 2^{\varrho-2}\) äquivalenten Charakteristiken \NFolio{F27}{97}\(A_\alpha P_\lambda\) sämmtlich ungerade sind (\Go{de-F27-s3}{§ 3}). Die Summe von drei verschiedenen unter ihnen ist gerade und die Summe aller sechs äquivalent \(O\). Ist\FA{q-F27-6-4}
\[A = A_1A_2A_3 \equiv A_4A_5A_6, \tag{4.}\]
so bilden \(AP_\lambda\), \(A_1P_\lambda\), \(A_2P_\lambda\), \(A_3P_\lambda\) ein vollständiges System vom Range \(\varrho\) und \(AP_\lambda\), \(A_4P_\lambda\), \(A_5P_\lambda\), \(A_6P_\lambda\) ein adjungirtes System. Nach Formel \Go{de-q-F27-5-3}{(3.)} \Go{de-F27-s5}{§ 5} ist daher
\[\begin{aligned} & \sideset{}{_0^3}\sum\limits_{\alpha}(AA_\alpha)\varphi[A_\alpha](u, v)\varphi[A_\alpha](u', v') \\ = {} & \varphi[A](u, v')\varphi[A](u', v)+\sideset{}{_4^6}\sum\limits_{\alpha}(AA_\alpha)\varphi[A_\alpha](u, v')\varphi[A_\alpha](u', v). \end{aligned}\]
Setzt man \(v = u'\), so verschwinden die Functionen \(\varphi[A_\alpha](u', v)\) (\(\alpha = 4,\penalty300  5,\penalty300  6\)), und man erhält (in abgeänderter Bezeichnung)\FA{q-F27-6-5}
\[\varphi[A](w, w)\varphi[A](u, v) = \sideset{}{_0^3}\sum\limits_{\alpha}(A, A_\alpha)\varphi[A_\alpha](u, w)\varphi[A_\alpha](v, w). \tag{5.}\]
Um ein System von Charakteristiken zu construiren, wie es hier vorausgesetzt wird, nehme man ein beliebiges Fundamentalsystem von \(2\varrho+2\) Charakteristiken \(H_1\), \(\ldots\) \(H_6\), \(R_1\), \(\ldots\) \(R_{\varrho-2}\), \(S_1\), \(\ldots\) \(S_{\varrho-2}\) und bezeichne mit \(K\) die Summe aller ungeraden Charakteristiken desselben. Ist \(R_\lambda S_\lambda = P_\lambda\), so bilde man die Gruppe \(\mathfrak{P}\), deren Basis \(P_1\), \(\ldots\) \(P_{\varrho-2}\) bilden. Setzt man dann \(KR_1 \ldots R_{\varrho-2} = G\), so sind \(GH_\alpha = A_\alpha\) sechs ungerade Charakteristiken, und die Summen von je drei derselben, die ich \(A_7\), \(A_8\), \(\ldots\) \(A_{16}\) nennen will, die zehn dazu gehörigen geraden Charakteristiken.

Für \(\varrho = 2\) geht die Formel \Go{de-q-F27-6-5}{(5.)} in das bekannte \emph{Weierstrass}sche Additionstheorem für die hyperelliptischen Functionen über. (\emph{Königsberger}, dieses Journal Bd. 64, S. 27). Wählt man in derselben an Stelle der drei ungeraden Charakteristiken \(A_1\), \(A_2\), \(A_3\) die drei anderen \(A_4\), \(A_5\), \(A_6\), so bleibt nach \Go{de-q-F27-6-4}{(4.)} die Charakteristik \(A\) ungeändert. Daher kann man aus den beiden Formeln die Differenz
\[\varphi[A](w, w)\varphi[A](u, v)-\varphi[A](u, w)\varphi[A](v, w)\]
eliminiren und erhält
\[\sideset{}{_1^3}\sum\limits_{\alpha}(A, A_\alpha)\varphi[A_\alpha](u, w)\varphi[A_\alpha](v, w) = \sideset{}{_4^6}\sum\limits_{\alpha}(A, A_\alpha)\varphi[A_\alpha](u, w)\varphi[A_\alpha](v, w).\]
Aus der Gleichung
\[(A_\alpha, A_\beta, A_\gamma) = (A_\alpha, A_\beta)(A_\alpha, A_\gamma)(A_\beta, A_\gamma) = -1\]
folgt
\[(A, A_2) = -(A, A_1)(A_1, A_2), \quad (A, A_4) = (A, A_1)(A_1, A_4).\]
Demnach kann man die obige Formel auf die Gestalt\NFolio{F27}{98}\FA{q-F27-6-6}
\[\sideset{}{_1^6}\sum\limits_{\alpha}\varepsilon_\alpha\varphi[A_\alpha](u, w)\varphi[A_\alpha](v, w) = 0 \tag{6.}\]
bringen, wo die Verhältnisse der Grössen \(\varepsilon_\alpha\) durch die Gleichungen
\[\varepsilon_\alpha^2 = 1, \quad \varepsilon_\alpha\varepsilon_\beta = -(A_\alpha A_\beta) \qquad (\alpha \neq \beta) \tag{7.}\]
bestimmt sind. Noch einfacher gelangt man zu dieser Relation mittelst der Formel \Go{de-q-F27-5-4}{(4.)}, \Go{de-F27-s5}{§ 5}
\[4\varphi[A_1](u, v)\varphi[A_1](u', v') = \sideset{}{_1^{16}}\sum\limits_{\alpha}(A_1A_\alpha)\varphi[A_\alpha](u, v')\varphi[A_\alpha](u', v).\]
Vertauscht man \(u'\) mit \(v\) und subtrahirt die neue Gleichung von der ursprünglichen, so heben sich rechts die zehn Glieder, in denen \(A_\alpha\) gerade ist, und man erhält
\[\begin{aligned} & 2(\varphi[A_1](u, v)\varphi[A_1](u', v')-\varphi[A_1](u, u')\varphi[A_1](v, v')) \\ = {} & \sideset{}{_1^6}\sum\limits_{\alpha}(A_1A_\alpha)\varphi[A_\alpha](u, v')\varphi[A_\alpha](u', v). \end{aligned}\]
Setzt man hier \(v = v'\), so findet man die Formel \Go{de-q-F27-6-6}{(6.)}. Giebt man den \(\sqrt{P_\lambda}\) alle möglichen Werthe und summirt die erhaltenen Gleichungen, so ergiebt sich die von Herrn \emph{Prym} (l. c. S. 106) entwickelte Formel
\[\sideset{}{_1^6}\sum\limits_{\alpha}\sideset{}{_0^{n-1}}\sum\limits_{\lambda}(\varepsilon_\alpha)(P_\lambda)\vartheta[A_\alpha P_\lambda](u, w)\vartheta[A_\alpha P_\lambda](v, w) = 0. \tag{8.}\]

Für \(\sigma = 3\) besteht \(\mathfrak{P}\) aus \(2^{\varrho-3} = n\) Charakteristiken. Sei, wie am Ende des \Go{de-F27-s3}{§ 3} \(A\), \(A_1\), \(\ldots\) \(A_7\) ein Fundamentalsystem von acht Charakteristiken und \(G\) die Summe aller ungeraden unter ihnen. Nach \Go{de-F27-s4}{§ 4} besteht zwischen den neun Functionen \(\varphi[G](u, v)\), \(\varphi[A_\alpha](u, w)\) eine lineare Relation
\[c\varphi[G](u, v) = \sideset{}{_0^7}\sum\limits_{\alpha}c_\alpha\varphi[A_\alpha](u, w).\]
Setzt man \(u = w+GA_\beta\), so verschwinden rechts alle Glieder mit Ausnahme von einem, und man erhält unter Berücksichtigung der Beziehungen \((A_\beta, P_\lambda) = (P_\lambda)\) und \((G, P_\lambda) = (P_\lambda)\)
\[c(G, A_\beta)\varphi[A_\beta](v, w) = c_\beta\varphi[G](w, w),\]
und mithin (\emph{T.} S. 218, \Go{de-q-F27-6-6}{(6.)})\FA{q-F27-6-9}
\[\varphi[G](w, w)\varphi[G](u, v) = \sum\limits_{\alpha}(G, A_\alpha)\varphi[A_\alpha](u, w)\varphi[A_\alpha](v, w). \tag{9.}\]
Daraus ergiebt sich wieder durch Summation über alle Werthe der \(\sqrt{P_\lambda}\) (\emph{T.} S. 219, \Go{de-q-F27-6-9}{(9.)})\FA{q-F27-6-10}
\[\left\{ \begin{aligned} & \sum\limits_{\lambda}(P_\lambda)\vartheta[GP_\lambda](0)(2w)(u+v)(u-v) \\ = {} & \sum\limits_{\alpha, \lambda}(G, A_\alpha)(P_\lambda)\vartheta[A_\alpha P_\lambda](u+w)(u-w)(v+w)(v-w). \end{aligned} \right. \tag{10.}\]
Um das eben betrachtete System von Charakteristiken herzustellen, nehme \NFolio{F27}{99}man (vgl. \emph{Stahl}, dieses Journal, Bd. 88) ein Fundamentalsystem \(R_1\), \(\ldots\) \(R_{\varrho-3}\), \(S_1\), \(\ldots\) \(S_{\varrho-3}\), \(H_0\), \(H_1\), \(\ldots\) \(H_7\), in dem \(K\) die Summe aller ungeraden Charakteristiken sei, setze \(R_\lambda S_\lambda = P_\lambda\) und wähle \(P_1\), \(\ldots\) \(P_{\varrho-3}\) als Basis der Gruppe \(\mathfrak{P}\). Ist dann
\[KR_1 \ldots R_{\varrho-3} = G, \quad GH_0H_\lambda = A_\lambda,\]
so sind die Charakteristiken \(GP_\lambda\) alle gerade, die Charakteristiken \(GA_\alpha A_\beta P_\lambda\) (\(\alpha \neq \beta\)) alle ungerade, und es ist
\[(A_\alpha, P_\lambda) = (P_\lambda),\]
also sind die oben geforderten Bedingungen sämmtlich erfüllt.

Zürich, April 1883.

\selectlanguage{german}\frenchspacing
\UnitStart{F28}{1}{1884b. Thetafunctionen mehrerer Variabeln}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 96 (1884), pp.~100–122}
\NFolio{F28}{100}\ChapTitle{Ueber Thetafunctionen mehrerer Variabeln.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
Wie in meinen Arbeiten \emph{\Go{de-F21}{Ueber das Additionstheorem der Thetafunctionen mehrerer Variabeln}} (dieses Journal Bd. 89) und \emph{\Go{de-F27}{Ueber Gruppen von Thetacharakteristiken}} (dieser Band S. 81), die ich der Kürze halber im Folgenden mit \emph{T.} und \emph{U.} citiren werde, bezeichne ich das System der \(\varrho\) Variabeln \(v^{(1)}\), \(v^{(2)}\), \(\ldots\) \(v^{(\varrho)}\) einer Thetafunction mit einem Buchstaben \(v\) und das System der halben Perioden
\[\frac{1}{2}\mu_1+\frac{1}{2}\sum\limits_{\beta}\tau_{1\beta}\nu_\beta, \quad \frac{1}{2}\mu_2+\frac{1}{2}\sum\limits_{\beta}\tau_{2\beta}\nu_\beta, \quad \ldots \quad \frac{1}{2}\mu_\varrho+\frac{1}{2}\sum\limits_{\beta}\tau_{\varrho\beta}\nu_\beta\]
mit einem Buchstaben \(R\). Die diesem System entsprechende Charakteristik bezeichne ich ebenfalls mit
\[R = \begin{pmatrix} \nu_1 & \nu_2 & \ldots & \nu_\varrho \\ \mu_1 & \mu_2 & \ldots & \mu_\varrho \end{pmatrix},\]
so dass also
\[\vartheta[R](v) = \sum e^{2\pi i\sum(v^{(\alpha)}+\frac{1}{2}\mu_\alpha)(n_\alpha+\frac{1}{2}\nu_\alpha)+i\pi\sum\tau_{\alpha\beta}(n_\alpha+\frac{1}{2}\nu_\alpha)(n_\beta+\frac{1}{2}\nu_\beta)}\]
ist. Ist \(r = 2^\varrho\), sind \(A\), \(B\), \(C\), \(\ldots\) die \(r^2\) verschiedenen Charakteristiken, \(x_A\), \(x_B\), \(x_C\), \(\ldots\) ebenso viele Parameter und \(u_0\), \(\ldots\) \(u_{r-1}\), \(v_0\), \(\ldots\) \(v_{r-1}\) \(2r\) unabhängige Variabelnsysteme, so zerfällt die Determinante \(r^{\text{ten}}\) Grades
\[|\sum\limits_{R}x_R\vartheta[R](u_\alpha+v_\beta)\vartheta[R](u_\alpha-v_\beta)| \qquad (\alpha, \beta = 0, 1, \ldots r-1),\]
wo \(R\) alle \(r^2\) Charakteristiken durchläuft, in zwei Factoren, von denen der eine nur von den Variabeln \(u_\alpha\) und \(v_\beta\), der andere nur von den Variabeln \(x_R\) abhängt. Der letztere ist eine ganze, ganzzahlige homogene Function \(r^{\text{ten}}\) Grades von \(r^2\) Variabeln \(x_R\), deren Eigenschaften mit denen der Charakteristiken in der engsten Beziehung stehen. Die Untersuchung dieser Function bildet den Hauptinhalt der folgenden Arbeit.

\Head{\SecMark{F28-s1}{§ 1}§ 1.}
Die Anzahl der linear unabhängigen Thetafunctionen zweiten Grades von \(\varrho\) Variabeln, welche bei Vermehrung der Argumente um simultane \NFolio{F28}{101}Perioden mit den nämlichen Exponentialfactoren multiplicirt werden, ist
\[r = 2^\varrho. \tag{1.}\]
Setzt man, wenn \(\vartheta(u)\) irgend eine der \(r^2\) Thetafunctionen ersten Grades ist,
\[\vartheta(u+v)\vartheta(u-v) = \vartheta(u, v),\]
so besteht daher, wenn \(m > r\) ist, zwischen den \(m\) Functionen
\[\vartheta(u, v_\beta) \qquad (\beta = 0, 1, \ldots m-1)\]
mindestens eine Relation \(\sum c_\beta\vartheta(u, v_\beta) = 0\), deren Coefficienten \(c_\beta\) von \(u\) unabhängig sind. Setzt man in derselben für \(u\) der Reihe nach die \(m\) Werthsysteme \(u_0\), \(u_1\), \(\ldots\) \(u_{m-1}\) ein, so erhält man \(m\) Gleichungen, aus denen folgt, dass die Determinante \(m^{\text{ten}}\) Grades\FA{q-F28-1-2}
\[|\vartheta(u_\alpha, v_\beta)| = 0 \qquad (\alpha, \beta = 0, 1, \ldots m-1; m > r) \tag{2.}\]
ist. Ist \(\vartheta(u)\) eine ungerade Function, so ist \(\vartheta(u,\penalty300  v) = -\vartheta(v,\penalty300  u)\). Folglich ist die Determinante \Go{de-q-F28-1-2}{(2.)} für \(u_\alpha = v_\alpha\) eine alternirende, also, wenn \(m\) gerade ist, das Quadrat einer \emph{Pfaff}schen Function. Ich bezeichne, wenn \(t_{\alpha\beta} = -t_{\beta\alpha}\), \(t_{\alpha\alpha} = 0\) ist, mit \(|t_{\alpha\beta}|^{\frac{1}{2}}\) diejenige Quadratwurzel aus der Determinante paaren Grades \(|t_{\alpha\beta}|\), in deren Entwicklung das Glied \(t_{12}t_{34} \ldots t_{m-1,m}\) den Coefficienten \(+1\) hat. Dann ist
\[|\vartheta(u_\alpha, u_\beta)|^{\frac{1}{2}} = 0. \tag{3.}\]
Diese Formel ist für den Fall \(m = r+2\) von Herrn \emph{Weierstrass} (Sitzungsber. d. Berl. Akad. 1882, S. 505.) angegeben worden.

Die Determinante \(r^{\text{ten}}\) Grades\FA{q-F28-1-4}
\[|\vartheta[A](u_\alpha, v_\beta)| \qquad (\alpha, \beta = 0, 1, \ldots r-1) \tag{4.}\]
ist für unbestimmte Werthe der \(2r\) Variabelnsysteme \(u_\alpha\), \(v_\beta\) von Null verschieden. Um dies zu zeigen, betrachte ich \(n\)\Sic{f245} Charakteristiken \(P_0\), \(P_1\), \(\ldots\) \(P_{n-1}\)\Sic{f246}, die eine \emph{Göpel}sche Gruppe \(\mathfrak{P}\) bilden (\emph{T.} \Go{de-F21-s2}{§ 2}), und setze in jener Determinante
\[u_\alpha = u+P_\alpha, \quad v_\beta = v+P_\beta.\]
Dann geht sie, abgesehen von einem (nicht verschwindenden) Exponentialfactor in\FA{q-F28-1-5}
\[\left|\binom{P_\alpha P_\beta}{P_\beta}\vartheta[AP_\alpha P_\beta](u, v)\right| \tag{5.}\]
über. Ich definire die Wurzeln \(\sqrt{P_\lambda}\) aus den Charakteren \((P_\lambda)\) in derselben Weise, wie \emph{T.} \Go{de-F21-s2}{§ 2}, S. 198, also so, dass\FA{q-F28-1-6}
\[\sqrt{P_\alpha P_\beta} = \sqrt{P_\alpha}\sqrt{P_\beta}\binom{P_\alpha}{P_\beta} \tag{6.}\]
ist. Ist \(\varepsilon_\lambda = \pm 1\) (\(\lambda = 0,\penalty300  1,\penalty300  \ldots r-1\)) und\NFolio{F28}{102}
\[\varepsilon_\gamma = \varepsilon_\alpha\varepsilon_\beta, \quad \text{wenn} \quad P_\gamma = P_\alpha P_\beta \tag{7.}\]
ist, so stellt \(\varepsilon_\lambda\sqrt{P_\lambda}\) alle \(r\) jenen Bedingungen genügenden Systeme der Wurzeln dar, falls \(\sqrt{P_\lambda}\) eins unter ihnen ist. Nun giebt es aber stets \(r\) Charakteristiken, die den \(r\) Bedingungen \((P_\lambda, X) = \varepsilon_\lambda\), unter denen nur \(\varrho\) unabhängig sind, Genüge leisten. Dieselben werden aus einer unter ihnen erhalten, indem man zu ihr alle Charakteristiken von \(\mathfrak{P}\) addirt, oder sind einander \(\pmod{\mathfrak{P}}\) äquivalent (\emph{U.} \Go{de-F27-s1}{§ 1}). Sind also \(Q_0\), \(Q_1\), \(\ldots\) \(Q_{r-1}\) die \(r\) \(\pmod{\mathfrak{P}}\) verschiedenen Charakteristiken, so stellt
\[P_\lambda^{(\varkappa)} = (Q_\varkappa, P_\lambda)\sqrt{P_\lambda} \qquad (\lambda = 0, 1, \ldots r-1) \tag{8.}\]
für die verschiedenen Werthe von \(\varkappa\) alle \(r\) Systeme der Wurzeln dar. Da nach \emph{T.} S. 201
\[\sum\limits_{\alpha}(Q_\alpha, P_\varkappa P_\lambda) = r \quad \text{oder} \quad 0 \tag{9.}\]
ist, je nachdem \(P_\varkappa = P_\lambda\) ist oder nicht, so ist die Determinante \(r^{\text{ten}}\) Grades \(|P_\lambda^{(\varkappa)}|\) von Null verschieden.

Setzt man mit derselben die Determinante \Go{de-q-F28-1-5}{(5.)} zusammen, so erhält man die aus den Elementen
\[\sum\binom{P_\lambda P_\beta}{P_\beta}P_\lambda^{(\alpha)}\vartheta[AP_\lambda P_\beta](u, v)\]
gebildete Determinante \(r^{\text{ten}}\) Grades. Ersetzt man (vergl. \emph{T.} S. 199) in dieser Summe \(P_\lambda\) durch \(P_\lambda P_\beta\), so findet man
\[P_\beta^{(\alpha)}\sum\limits_{\lambda}P_\lambda^{(\alpha)}\vartheta[AP_\lambda](u, v).\]
Mithin ist jene Determinante gleich
\[|P_\beta^{(\alpha)}| \ldotp \prod\limits_{\alpha}(\sum\limits_{\lambda}P_\lambda^{(\alpha)}\vartheta[AP_\lambda](u, v)),\]
und, wenn man mit \(\mathrm{P}\), wie \emph{T.} S. 205, ein über die \(r\) verschiedenen Werthsysteme der Wurzeln \(\sqrt{P_\lambda}\) erstrecktes Product bezeichnet, so ist folglich\FA{q-F28-1-10}
\[\left|\binom{P_\alpha P_\beta}{P_\beta}\vartheta[AP_\alpha P_\beta](u, v)\right| = \mathrm{P}(\sum\limits_{\lambda}\sqrt{P_\lambda}\vartheta[AP_\lambda](u, v)). \tag{10.}\]
Nun ist aber, weil zwischen den \(r^2\) Thetafunctionen ersten Grades keine Relation besteht,
\[\sum\sqrt{P_\lambda}\vartheta[AP_\lambda](u, v)\]
für unbestimmte Werthe \(u\), \(v\) von Null verschieden (\emph{T.} S. 199) und zwar auch dann, wenn die Parameter \(\tau_{\alpha\beta}\) irgend welche bestimmte \emph{endliche} Werthe haben. Ferner ist auch für \(u = v\) der Ausdruck
\[\sum\sqrt{P_\lambda}\vartheta[AP_\lambda](u, u)\] \NFolio{F28}{103}von Null verschieden, weil die Grössen \(\vartheta[AP_\lambda](0)\) (für unbestimmte Werthe der Parameter \(\tau_{\alpha\beta}\)) nicht sämmtlich verschwinden können (\emph{T.} S. 196). Daraus folgt, dass nicht nur die Determinante \Go{de-q-F28-1-4}{(4.)}, sondern auch die specielleren Determinanten
\[|\vartheta[A](u_\alpha, u_\beta)| \quad \text{und} \quad |\vartheta[AP_\alpha](u, v_\beta)|\]
von Null verschieden sind.

Folglich sind die \(r\) Functionen \(\vartheta[A](u, v_\beta)\) der Variabeln \(u\) für willkürliche Werthe der Constanten \(v\), \(v_1\), \(\ldots\) \(v_{r-1}\) von einander unabhängig, und daher lässt sich jede andere Thetafunction zweiten Grades \(\varphi(u)\) auf die Form
\[\varphi(u) = \sum c_\beta\vartheta[A](u, v_\beta)\]
bringen. Soll sie nun für die Werthe \(u = u_1\), \(u_2\), \(\ldots\) \(u_{r-1}\) verschwinden, so muss
\[\sum\limits_{\beta}c_\beta\vartheta[A](u_\alpha, v_\beta) = 0\]
sein, und mithin ist
\[\varphi(u) = c|\vartheta[A](u_\alpha, v_\beta)|,\]
wo \(c\) von \(u\) unabhängig ist. Ist \(C\) eine ungerade Charakteristik, so ist die \emph{Pfaff}sche Function
\[|\vartheta[C](u_\alpha, u_\beta)|^{\frac{1}{2}}\]
eine solche Function. Daher ist der Quotient
\[|\vartheta[C](u_\alpha, v_\beta)| : |\vartheta[C](u_\alpha, u_\beta)|^{\frac{1}{2}}\]
von \(u\) unabhängig. In derselben Weise ergiebt sich aber, dass er auch von \(u_1\), \(u_2\), \(\ldots\) \(u_{r-1}\) unabhängig ist. Um ihn zu bestimmen, kann man also \(u = v\), \(\ldots\) \(u_{r-1} = v_{r-1}\) setzen und erhält so die Formel
\[|\vartheta[C](u_\alpha, v_\beta)| = |\vartheta[C](u_\alpha, u_\beta)|^{\frac{1}{2}} \ldotp |\vartheta[C](v_\alpha, v_\beta)|^{\frac{1}{2}}. \tag{11.}\]

Vermehrt man die Argumente \(u_\alpha\) alle um dieselbe halbe Periode \(AC\), so ergiebt sich
\[|\vartheta[A](u_\alpha, v_\beta)| = (A, C)^{\frac{r}{2}}|\vartheta[C](u_\alpha, u_\beta)|^{\frac{1}{2}} \ldotp |\vartheta[C](v_\alpha, v_\beta)|^{\frac{1}{2}}.\]
Daher hat, wenn \(\varrho > 1\) ist,\FA{q-F28-1-12}
\[|\vartheta[A](u_\alpha, v_\beta)| = |\vartheta[B](u_\alpha, v_\beta)| \qquad (\varrho > 1) \tag{12.}\]
für alle Charakteristiken denselben Werth. Dagegen findet man für \(\varrho = 1\) durch zweimalige Anwendung der obigen Formel\FA{q-F28-1-13}
\[|\vartheta[A](u_\alpha, v_\beta)| = -(AB)|\vartheta[B](u_\alpha, v_\beta)| \qquad (\varrho = 1) \tag{13.}\]
vorausgesetzt, dass \(A\) und \(B\) verschieden sind. Aus den Relationen \Go{de-q-F28-1-10}{(10.)} und \Go{de-q-F28-1-12}{(12.)} ergiebt sich noch die Folgerung, dass der Ausdruck\NFolio{F28}{104}
\[\mathrm{P}(\sum\limits_{\lambda}\sqrt{P_\lambda}\vartheta[AP_\lambda](u, v)) = \mathrm{P}(\sum\limits_{\lambda}\sqrt{P_\lambda}\vartheta[BP_\lambda](u, v)) \tag{14.}\]
von der Charakteristik \(A\) unabhängig ist.

\Head{\SecMark{F28-s2}{§ 2}§ 2.}
Ist \(A\), \(B\), \(C\), \(\ldots\) ein gegebenes System von Charakteristiken, und \(R\) irgend eine derselben, und sind \(x_A\), \(x_B\), \(x_C\), \(\ldots\) unabhängige Veränderliche, so ergiebt sich, wie oben, dass die Determinante
\[|\sum\limits_{R}x_R\vartheta[R](u_\alpha, v_\beta)| = 0 \tag{1.}\]
ist, falls ihr Grad \(> r\) ist. Dagegen ist die Determinante \(r^{\text{ten}}\) Grades\FA{q-F28-2-2}
\[|\sum\limits_{R}x_R\vartheta[R](u_\alpha, v_\beta)| \qquad (\alpha, \beta = 0, 1, \ldots r-1) \tag{2.}\]
eine Thetafunction zweiten Grades von \(u\), die für \(u = u_1\), \(u_2\), \(\ldots\) \(u_{r-1}\) verschwindet. Mithin ist der Quotient
\[|\sum x_R\vartheta[R](u_\alpha, v_\beta)| : |\vartheta[A](u_\alpha, v_\beta)|\]
von \(u\) und ebenso von \(u_1\), \(\ldots\) \(u_{r-1}\), \(v\), \(v_1\), \(\ldots\) \(v_{r-1}\) unabhängig. Demnach zerfällt der Ausdruck \Go{de-q-F28-2-2}{(2.)} in drei Factoren, von denen der eine nur die Variabeln \(u_\alpha\), der andere nur die Variabeln \(v_\beta\) und der dritte nur die Variabeln \(x_R\) enthält. Den letzten bezeichne ich mit \(F(x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \ldots)\) oder auch kurz mit \(F[x_R]\). Durchläuft \(R\) alle \(r^2\) Charakteristiken, so ist \(F\) eine ganze homogene Function \(r^{\text{ten}}\) Grades von \(r^2\) Variabeln \(x_R\), und aus dieser allgemeinen Form erhält man alle speciellen Functionen \(F\), indem man einige der Variabeln gleich Null setzt.

Da die Function\FA{q-F28-2-3}
\[F[x_R] = |\sum\limits_{R}x_R\vartheta[R](u_\alpha, v_\beta)| : |\vartheta[A](u_\alpha, v_\beta)| \tag{3.}\]
von den Variabeln \(u_\alpha\) und \(v_\beta\) unabhängig ist, so kann man \(u_\alpha\) mit \(v_\alpha\) (\(\alpha = 0,\penalty300  1,\penalty300  \ldots r-1\)) vertauschen. Vertauscht man zugleich in den Determinanten die Zeilen mit den Colonnen, so findet man, weil
\[\vartheta[R](v, u) = (R)\vartheta[R](u, v)\]
ist,
\[F[x_R] = F[(R)x_R]. \tag{4.}\]
Wenn also \(kx_Ax_Bx_C \ldots\) irgend ein Glied von \(F\) ist, so muss
\[(A)(B)(C) \ldots = 1\]
sein. Vermehrt man in \Go{de-q-F28-2-3}{(3.)} die Variabeln \(u_\alpha\), \(v_\beta\) alle um die halbe Periode \(L\), so erhält man\NFolio{F28}{105}
\[F[x_R] = |\sum x_R(L, R)\vartheta[R](u_\alpha, v_\beta)| : |\vartheta[A](u_\alpha, v_\beta)|,\]
und mithin ist
\[F[x_R] = F[(L, R)x_R].\]
Ist also \(kx_Ax_Bx_C \ldots\) irgend ein Glied von \(F\), so ist \((L, ABC \ldots) = 1\). Diese Gleichung kann aber (\emph{T.} S. 191) nur dann für jede Charakteristik \(L\) bestehen, wenn \(ABC \ldots = O\) ist.

I. \emph{In jedem Gliede von \(F[x_R]\) ist die Summe der Charakteristiken, welche die Indices der Variabeln bilden, gleich \(O\), und das Product ihrer Charaktere gleich \(+1\).}

Ist daher \(\varepsilon_A\varepsilon_B\varepsilon_C \ldots = 1\), falls \(ABC \ldots = O\) ist, so ist
\[F[x_R] = F[\varepsilon_Rx_R].\]
Diesen Bedingungen genügt \(\varepsilon_R = \binom{L}{R}\) oder \(\binom{R}{L}\). Für \(\varrho = 1\) ist \(F\) eine quadratische Function von vier Variabeln \(x_A\), \(x_B\), \(x_C\), \(x_D\), welche nach dem letzten Satze die Producte \(x_Rx_S\) nicht enthalten kann. Die Quadrate \(x_R^2\) ergeben sich aus Formel \Go{de-q-F28-1-13}{(13.)} \Go{de-F28-s1}{§ 1}, und mithin ist
\[F[x_R] = x_A^2-(AB)x_B^2-(AC)x_C^2-(AD)x_D^2 \qquad (\varrho = 1). \tag{5.}\]
In diesem Falle hängt das Vorzeichen der durch die Gleichung \Go{de-q-F28-2-3}{(3.)} definirten Function \(F\) von der Wahl der Charakteristik \(A\) ab. Ist aber, wie von jetzt an stets vorausgesetzt wird, \(\varrho > 1\), so ist \(F\) nach Formel \Go{de-q-F28-1-12}{(12.)} \Go{de-F28-s1}{§ 1} auch von der Wahl von \(A\) unabhängig.

Vermehrt man in der Gleichung \Go{de-q-F28-2-3}{(3.)} die Variabeln \(u_\alpha\) alle um dieselbe halbe Periode \(A\), so erhält man
\[F[x_R] = \left|\sum x_R\binom{A}{R}\vartheta[AR](u_\alpha, v_\beta)\right| : \left|\vartheta[O](u_\alpha, v_\beta)\right|,\]
also nach Formel \Go{de-q-F28-1-12}{(12.)} \Go{de-F28-s1}{§ 1}, und weil \(F\) ungeändert bleibt, wenn man \(x_R\) durch \(\binom{A}{R}x_R\) ersetzt,
\[F[x_R] = |\sum x_{AR}\vartheta[R](u_\alpha, v_\beta)| : |\vartheta[A](u_\alpha, v_\beta)|,\]
und folglich\FA{q-F28-2-6}
\[F[x_R] = F[x_{AR}]. \tag{6.}\]

\Head{\SecMark{F28-s3}{§ 3}§ 3.}
Wir betrachten zunächst den Fall, wo \(R\) nicht alle \(r^2\) Charakteristiken, sondern nur ein \emph{vollständiges System} \(\mathfrak{A}\) (\emph{U.} \Go{de-F27-s1}{§ 1}) von \(r\) Charakteristiken \(A\), \(A_1\), \(\ldots\) \(A_{r-1}\) durchläuft. Ist \(AA_\lambda = Q_\lambda\), und setzt man in der Gleichung
\[F[x_R] = |\sum\limits_{\lambda}x_{A_\lambda}\vartheta[A_\lambda](u_\alpha, v_\beta)| : |\vartheta[A](u_\alpha, v_\beta)| \tag{1.}\] \NFolio{F28}{106}\(v_\beta = v+Q_\beta\), so erhält man
\[F = \left|\sum\limits_{\lambda}\binom{Q_\lambda}{Q_\beta}x_{AQ_\lambda}\vartheta[AQ_\lambda Q_\beta](u_\alpha, v)\right| : \left|\vartheta[A_\beta](u_\alpha, v)\right|.\]
Es lässt sich zeigen, worauf ich hier nicht näher eingehen will, dass zwischen den \(r\) Functionen \(\vartheta[A_\beta](u, v)\) (\(\beta = 0,\penalty300  1,\penalty300  \ldots r-1\)) der Variabeln \(v\) (für unbestimmte Werthe der Parameter \(\tau_{\alpha\beta}\)) keine lineare Gleichung mit constanten Coefficienten besteht, dass also die Determinante \(|\vartheta[A_\beta](u_\alpha, v)|\) von Null verschieden ist. Für den Fall, dass \(\mathfrak{A}\) ein \emph{Göpel}sches System ist, den ich hauptsächlich im Folgenden brauche, habe ich den Beweis dafür oben gegeben.

Die \(r\) Charakteristiken \(Q_\lambda\) bilden eine \emph{Gruppe}. Ersetzt man daher in der Determinante, die den Zähler von \(F\) bildet, \(Q_\lambda\) durch \(Q_\lambda Q_\beta\), so wird dadurch in jeder Summe nur die Reihenfolge der Summanden geändert. Mithin ist jene Determinante gleich
\[\left|\sum\limits_{\lambda}\binom{Q_\lambda Q_\beta}{Q_\beta}x_{AQ_\lambda Q_\beta}\vartheta[AQ_\lambda](u_\alpha, v)\right| = \left|\binom{Q_\alpha Q_\beta}{Q_\beta}x_{AQ_\alpha Q_\beta}\right|\left|\vartheta[A_\beta](u_\alpha, v)\right|,\]
und folglich ist\FA{q-F28-3-2}
\[F[x_R] = \left|\binom{Q_\alpha Q_\beta}{Q_\beta}x_{AQ_\alpha Q_\beta}\right|. \tag{2.}\]
In dem speciellen Falle, wo die Charakteristiken \(Q_\lambda = P_\lambda\) eine \emph{Göpel}sche Gruppe bilden, erhält man durch Zusammensetzung der in \Go{de-F28-s1}{§ 1} definirten Determinante \(|P_\beta^{(\alpha)}|\) mit \Go{de-q-F28-3-2}{(2.)} eine Determinante, deren Elemente gleich
\[\sum\limits_{\lambda}P_\lambda^{(\alpha)}\binom{P_\lambda P_\beta}{P_\beta}x_{AP_\lambda P_\beta}\]
sind, oder wenn man \(P_\lambda\) durch \(P_\lambda P_\beta\) ersetzt, gleich
\[P_\beta^{(\alpha)}\sum\limits_{\lambda}P_\lambda^{(\alpha)}x_{AP_\lambda}.\]
Mithin ist\FA{q-F28-3-3}
\[F[x_R] = \mathrm{P}(\sum\limits_{\lambda}\sqrt{P_\lambda}x_{A_\lambda}). \tag{3.}\]
Setzt man einige der Variabeln Null, so erkennt man, dass \(F[x_R]\) stets in lineare Factoren zerfällt, wenn je drei der von \(R\) durchlaufenen Charakteristiken syzygetisch sind (\emph{U.} \Go{de-F27-s1}{§ 1}).

Setzt man die Variabeln Null bis auf zwei, \(A\) und \(AP = B\), so erhält man\FA{q-F28-3-4}
\[F(x_A, x_B) = (x_A^2-(AB)x_B^2)^{\frac{r}{2}}. \tag{4.}\]
In dieser Formel sind \(A\) und \(B\) zwei ganz beliebige (verschiedene) Charakteristiken. Für \(v_\alpha = u_\alpha\) ist also\NFolio{F28}{107}
\[|x\vartheta[A](u_\alpha, u_\beta)+y\vartheta[B](u_\alpha, u_\beta)| = (x^2-(AB)y^2)^{\frac{r}{2}}|\vartheta[A](u_\alpha, u_\beta)|.\]
Sind \(A\) und \(B\) beide ungerade, so sind die Determinanten auf beiden Seiten dieser Gleichung alternirende, und mithin ergiebt sich durch Ausziehung der Quadratwurzel
\[|x\vartheta[A](u_\alpha, u_\beta)+y\vartheta[B](u_\alpha, u_\beta)|^{\frac{1}{2}} = (x^2-(AB)y^2)^{\frac{r}{4}}|\vartheta[A](u_\alpha, u_\beta)|^{\frac{1}{2}}.\]
Das Vorzeichen bestimmt man durch Vergleichung der Coefficienten von \(x^{\frac{r}{2}}\). Durch Vergleichung der Coefficienten von \(y^{\frac{r}{2}}\) findet man, dass, falls \(\varrho > 2\) ist, die \emph{Pfaff}sche Function\FA{q-F28-3-5}
\[|\vartheta[A](u_\alpha, u_\beta)|^{\frac{1}{2}} = |\vartheta[B](u_\alpha, u_\beta)|^{\frac{1}{2}} \qquad (\varrho > 2) \tag{5.}\]
für alle ungeraden Charakteristiken denselben Werth hat. Dagegen ist
\[|\vartheta[A](u_\alpha, u_\beta)|^{\frac{1}{2}} = -(AB)|\vartheta[B](u_\alpha, u_\beta)|^{\frac{1}{2}} \qquad (\varrho = 2) \tag{6.}\]
oder anders ausgedrückt:

II. \emph{Sind \(A_\alpha\) (\(\alpha = 0,\penalty300  1,\penalty300  \ldots 5\)) für \(\varrho = 2\) die sechs ungeraden Charakteristiken, so kann man die Verhältnisse der sechs Zahlen \(\varepsilon_\alpha\) so bestimmen, dass}
\[\varepsilon_\alpha^2 = 1, \quad \varepsilon_\alpha\varepsilon_\beta = -(A_\alpha A_\beta) \qquad (\alpha \neq \beta)\]
\emph{ist. Dann hat der Ausdruck}
\[\begin{aligned} \varepsilon_\alpha(& \vartheta[A_\alpha](u+u')(u-u')(u''+u''')(u''-u''') \\ {}+{} & \vartheta[A_\alpha](u+u'')(u-u'')(u'''+u')(u'''-u') \\ {}+{} & \vartheta[A_\alpha](u+u''')(u-u''')(u'+u'')(u'-u'')) \end{aligned}\]
\emph{für alle sechs ungeraden Charakteristiken denselben Werth.}

Durchläuft \(R\) für \(\varrho = 2\) alle Charakteristiken, so hat in der Function \(F[x_R]\) das Glied \(x_R^4\) nach \Go{de-q-F28-1-12}{(12.)} \Go{de-F28-s1}{§ 1} den Coefficienten 1, das Glied \(x_R^2x_S^2\), falls \(R\) und \(S\) verschieden sind, nach \Go{de-q-F28-3-4}{(4.)} den Coefficienten \(-2(RS)\) und das Glied \(x_Rx_Sx_Tx_{RST}\), falls \(R\), \(S\), \(T\) drei verschiedene syzygetische Charakteristiken sind, nach \Go{de-q-F28-3-3}{(3.)} den Coefficienten
\[8\binom{R}{S}\binom{S}{T}\binom{T}{R}(RST).\]
Dem Satze I. zufolge kommen aber in \(F\) nur Glieder von einer der drei Formen \(x_R^4\), \(x_R^2x_S^2\) und \(x_Rx_Sx_Tx_{RST}\) vor, und bei der letzten Form ist
\[(R)(S)(T)(RST) = 1 \quad \text{oder} \quad (R, S, T) = +1,\]
d. h. \(R\), \(S\), \(T\) sind syzygetisch. Mithin ist\FA{q-F28-3-7}
\[F[x_R] = \sum x_R^4-2\sum(RS)x_R^2x_S^2+8\sum\binom{R}{S}\binom{S}{T}\binom{T}{R}(RST)x_Rx_Sx_Tx_{RST} \qquad (\varrho = 2). \tag{7.}\]

\NFolio{F28}{108}\Head{\SecMark{F28-s4}{§ 4}§ 4.}
Durchläuft \(R\) alle \(r^2\) Charakteristiken, so ist \(F[x_R]\) bis auf einen von den Variabeln \(x_R\) unabhängigen Factor gleich der Determinante \(r^{\text{ten}}\) Grades
\[|\sum\limits_{R}x_R\vartheta[R](u_\xi, v_\eta)| \qquad (\xi, \eta = 0, 1, \ldots r-1).\]
Jener Factor muss so gewählt werden, dass der Coefficient von \(x_O^r\) in \(F\) gleich 1 wird. Bilden \(P_0\), \(P_1\), \(\ldots\) \(P_{r-1}\) eine \emph{Göpel}sche Gruppe \(\mathfrak{P}\) und sind \(Q_0\), \(Q_1\), \(\ldots\) \(Q_{r-1}\) \(r\) \(\pmod{\mathfrak{P}}\) verschiedene Charakteristiken, so kann jede Charakteristik \(R\), und zwar nur in einer Weise, auf die Form \(P_\lambda Q_\gamma\) (\(\lambda,\penalty300  \gamma = 0,\penalty300  1,\penalty300  \ldots r-1\)) gebracht werden, und mithin ist
\[\sum\limits_{R}x_R\vartheta[R](u, v) = \sum\limits_{\lambda, \gamma}x_{P_\lambda Q_\gamma}\vartheta[P_\lambda Q_\gamma](u, v).\]
Nun ist\FA{q-F28-4-1}
\[\sum\limits_{\alpha}(Q_\alpha, P_\varkappa P_\lambda) = r \quad \text{oder} \quad 0, \tag{1.}\]
je nachdem \(\varkappa = \lambda\) ist oder nicht (\emph{T.} S. 201), und folglich ist
\[r\sum\limits_{\lambda, \gamma}x_{P_\lambda Q_\gamma}\vartheta[P_\lambda Q_\gamma](u, v) = \sum\limits_{\varkappa, \lambda, \gamma}x_{P_\lambda Q_\gamma}\vartheta[P_\varkappa Q_\gamma](u, v)\left(\sum\limits_{\alpha}(Q_\alpha, P_\varkappa P_\lambda)\binom{P_\varkappa P_\lambda}{Q_\gamma}(P_\lambda)\sqrt{P_\varkappa}\sqrt{P_\lambda}\right).\]
Die Summe \(Q_\gamma Q_\alpha\) kann man auf die Form \(Q_\beta P'_\beta\) bringen, wo \(P'_\beta\) in der Gruppe \(\mathfrak{P}\) enthalten ist, und wenn man dem Index \(\gamma\) (für einen bestimmten Werth von \(\alpha\)) die Werthe von 0 bis \(r-1\) ertheilt, so durchläuft \(\beta\) dieselben Werthe, nur in einer andern Reihenfolge. \(P'_0\), \(P'_1\), \(\ldots\) \(P'_{r-1}\) sind irgend \(r\) verschiedene oder gleiche Charakteristiken aus der Gruppe \(\mathfrak{P}\). Ich führe nun in der obigen Summe für \(\gamma\) den neuen Summationsbuchstaben \(\beta\) ein, indem ich \(Q_\gamma = Q_\alpha Q_\beta P'_\beta\) setze. Dann geht sie über in
\[\sum\limits_{\varkappa, \lambda, \alpha, \beta}\binom{Q_\alpha}{P_\varkappa P_\lambda}\binom{P_\varkappa P_\lambda}{Q_\beta P'_\beta}(P_\lambda)\sqrt{P_\varkappa}\sqrt{P_\lambda}x_{P_\lambda P'_\beta Q_\alpha Q_\beta}\vartheta[P_\varkappa P'_\beta Q_\alpha Q_\beta](u, v),\]
oder wenn man \(P_\varkappa\) durch \(P_\varkappa P'_\beta\) und \(P_\lambda\) durch \(P_\lambda P'_\beta\) ersetzt, in
\[\sum\limits_{\varkappa, \lambda, \alpha, \beta}\binom{Q_\alpha}{P_\varkappa P_\lambda}\binom{P_\varkappa P_\lambda}{Q_\beta}(P_\lambda)\sqrt{P_\varkappa}\sqrt{P_\lambda}x_{P_\lambda Q_\alpha Q_\beta}\vartheta[P_\varkappa Q_\alpha Q_\beta](u, v).\]

Setzt man also
\[\binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\lambda}\binom{Q_\alpha}{P_\lambda}\binom{P_\lambda}{Q_\beta}(P_\lambda)\sqrt{P_\lambda}x_{P_\lambda Q_\alpha Q_\beta} = X_{\alpha\beta},\]
so ist
\[\sum\limits_{R}x_R\vartheta[R](u, v) = \sum\limits_{\alpha, \beta}X_{\alpha\beta}\left(\sum\limits_{\varkappa}\binom{Q_\alpha}{P_\varkappa}\binom{P_\varkappa Q_\alpha Q_\beta}{Q_\beta}\sqrt{P_\varkappa}\vartheta[P_\varkappa Q_\alpha Q_\beta](u, v)\right).\]
Nun ist aber (\emph{T.} S. 200)\NFolio{F28}{109}\FA{q-F28-4-2}
\[\left\{ \begin{aligned} & (\sum\sqrt{P_\varkappa}\vartheta[P_\varkappa](u, v))(\sum\sqrt{P_\varkappa}\vartheta[P_\varkappa](a, b)) \\ = {} & (\sum\sqrt{P_\varkappa}\vartheta[P_\varkappa](u, b))(\sum\sqrt{P_\varkappa}\vartheta[P_\varkappa](a, v)). \end{aligned} \right. \tag{2.}\]
Vermehrt man in dieser Gleichung \(u\) um \(Q_\alpha\) und \(v\) um \(Q_\beta\), so erhält man
\[\left\{ \begin{aligned} & \left(\sum\limits_{\varkappa}\binom{Q_\alpha}{P_\varkappa}\binom{P_\varkappa Q_\alpha Q_\beta}{Q_\beta}\sqrt{P_\varkappa}\vartheta[P_\varkappa Q_\alpha Q_\beta](u, v)\right)(\sum\limits_{\varkappa}\sqrt{P_\varkappa}\vartheta[P_\varkappa](a, b)) \\ = {} & \left(\sum\limits_{\varkappa}\binom{Q_\alpha}{P_\varkappa}\sqrt{P_\varkappa}\vartheta[P_\varkappa Q_\alpha](u, b)\right)\left(\sum\limits_{\varkappa}\binom{P_\varkappa Q_\beta}{Q_\beta}\sqrt{P_\varkappa}\vartheta[P_\varkappa Q_\beta](a, v)\right), \end{aligned} \right. \tag{3.}\]
und folglich
\[\begin{aligned} & (\sum\sqrt{P_\varkappa}\vartheta[P_\varkappa](a, b))(\sum\limits_{R}x_R\vartheta[R](u_\xi, v_\eta)) \\ = {} & \sum\limits_{\alpha, \beta}\left(\sum\limits_{\varkappa}\binom{Q_\alpha}{P_\varkappa}\sqrt{P_\varkappa}\vartheta[P_\varkappa Q_\alpha](u_\xi, b)\right)X_{\alpha\beta}\left(\sum\limits_{\varkappa}\binom{P_\varkappa Q_\beta}{Q_\beta}\sqrt{P_\varkappa}\vartheta[P_\varkappa Q_\beta](a, v_\eta)\right), \end{aligned}\]
also nach dem Multiplicationstheorem der Determinanten
\[\begin{aligned} & (\sum\sqrt{P_\varkappa}\vartheta[P_\varkappa](a, b))^r|\sum\limits_{R}\vartheta x_R[R](u_\xi, v_\eta)| \\ = {} & \left|\sum\limits_{\varkappa}\binom{Q_\alpha}{P_\varkappa}\sqrt{P_\varkappa}\vartheta[P_\varkappa Q_\alpha](u_\beta, b)\right| \ldotp \left|X_{\alpha\beta}\right| \ldotp \left|\sum\limits_{\varkappa}\binom{P_\varkappa Q_\beta}{Q_\beta}\sqrt{P_\varkappa}\vartheta[P_\varkappa Q_\beta](a, v_\alpha)\right|. \end{aligned}\text{\Sic{f247}}\]
Mithin ist, bis auf einen constanten Factor \(F = |X_{\alpha\beta}|\). Ist \(P_0 = O\), so ist \(P_\lambda Q_\alpha Q_\beta\) stets und nur dann gleich \(O\), wenn \(\lambda = 0\) und \(\alpha = \beta\) ist. Die letzte Gleichung ist daher, weil \(x_O^r = \prod\limits_{\alpha}x_{P_0Q_\alpha Q_\alpha}\) in der Determinante den Factor 1 hat, genau richtig. In der erhaltenen Formel kann man den Wurzeln \(\sqrt{P_\lambda}\) beliebige den Bedingungen \Go{de-q-F28-1-6}{(6.)} \Go{de-F28-s1}{§ 1} genügende Werthe ertheilen, also z. B. \(\sqrt{P_\lambda}\) durch \((P_\lambda)\sqrt{P_\lambda}\) ersetzen. Nach Gleichung \Go{de-q-F28-2-6}{(6.)} \Go{de-F28-s2}{§ 2} ist folglich, wenn \(A\) eine beliebige Charakteristik ist,\FA{q-F28-4-4}
\[F[x_R] = \left|\binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\lambda}\binom{Q_\alpha}{P_\lambda}\binom{P_\lambda}{Q_\beta}\sqrt{P_\lambda}x_{AP_\lambda Q_\alpha Q_\beta}\right| \qquad (\alpha, \beta = 0, 1, \ldots r-1). \tag{4.}\]

Die Coefficienten dieser Function sind ganze, ganzzahlige Functionen von \(\sqrt{P_1}\), \(\ldots\) \(\sqrt{P_\varrho}\), die ungeändert bleiben, wenn die Vorzeichen dieser Wurzeln umgekehrt werden, und mithin ganze Zahlen. Zu demselben Resultat gelangt man, indem man \(P_0\), \(P_1\), \(\ldots\) \(P_{r-1}\) gerade annimmt, z. B. indem man dafür alle Charakteristiken wählt, in denen \(\mu_1\), \(\ldots\) \(\mu_\varrho\) verschwinden. Demnach sind die Coefficienten von \(F\) auch von den Parametern \(\tau_{\alpha\beta}\) unabhängig (wie auch mittelst der partiellen Differentialgleichungen zweiter Ordnung, denen die Thetafunction genügt, leicht direct gezeigt werden kann). Speciell bleibt \(F\) ungeändert, wenn man die Parameter \(\tau_{\alpha\beta}\) durch solche anderen \NFolio{F28}{110}Parameter \(\bar{\tau}_{\alpha\beta}\) ersetzt, welche aus ihnen durch eine lineare Transformation hervorgehen. Verbindet man mit diesem Resultate die Formel \Go{de-q-F28-2-6}{(6.)} \Go{de-F28-s2}{§ 2}, so ergiebt sich nach \emph{T.} S. 187 und \emph{U.} \Go{de-F27-s1}{§ 1} der Satz:

III. \emph{Durchläuft \(R\) alle \(r^2\) Charakteristiken in der Reihenfolge \(R_0\), \(R_1\), \(R_2\), \(\ldots\) und \(S\) dieselben in der Reihenfolge \(S_0\), \(S_1\), \(S_2\), \(\ldots\), und sind diese beiden Systeme von Charakteristiken, wenn \(R_\alpha\) und \(S_\alpha\) als entsprechend betrachtet werden, äquivalent, so ist \(F[x_S] = F[\varepsilon_Rx_R]\), wo \(\varepsilon_R\) eine vierte Einheitswurzel ist.}

Nach Formel \Go{de-q-F28-4-4}{(4.)} ist \(F = |X_{\alpha\beta}|\), wenn
\[X_{\alpha\beta} = \binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\lambda}\binom{Q_\alpha}{P_\lambda}\binom{P_\lambda}{Q_\beta}\sqrt{P_\lambda}x_{P_\lambda Q_\alpha Q_\beta}\]
gesetzt wird. Ich will voraussetzen, dass die Charakteristiken \(Q_\gamma\) nicht nur mod. \(\mathfrak{P}\), sondern auch an und für sich eine Gruppe bilden. Ist \(P_1\), \(\ldots\) \(P_\varrho\) eine Basis von \(\mathfrak{P}\), und wählt man \(Q_1\), \(\ldots\) \(Q_\varrho\) so, dass sie zusammen mit \(P_1\), \(\ldots\) \(P_\varrho\) \(2\varrho\) unabhängige Charakteristiken sind, so bilden die Combinationen \(Q_0\), \(Q_1\), \(\ldots\) \(Q_{r-1}\) jener \(\varrho\) Charakteristiken eine Gruppe von der verlangten Beschaffenheit. Sind nun \(\mu\) und \(\nu\) zwei bestimmte der Indices von 0 bis \(r-1\), und multiplicirt man die obige Gleichung mit \(\binom{Q_\alpha Q_\beta}{Q_\beta}(Q_\alpha, P_\mu)\), giebt dann den Indices \(\alpha\), \(\beta\) alle Werthe, die der Bedingung \(Q_\alpha Q_\beta = Q_\nu\) genügen, und addirt die \(r\) so erhaltenen Gleichungen, so findet man
\[\sum\binom{Q_\nu}{Q_\beta}(Q_\alpha, P_\mu)X_{\alpha\beta} = \sum\limits_{\lambda}\binom{P_\lambda}{Q_\nu}\sqrt{P_\lambda}x_{P_\lambda Q_\nu}(\sum\limits_{\alpha}(Q_\alpha, P_\lambda P_\mu))\]
oder nach \Go{de-q-F28-4-1}{(1.)}
\[r\binom{P_\mu}{Q_\nu}\sqrt{P_\mu}x_{P_\mu Q_\nu} = \sum\binom{Q_\nu}{Q_\beta}(Q_\alpha, P_\mu)X_{\alpha\beta}.\]
Die Variabeln \(x_R\) und \(X_{\alpha\beta}\) lassen sich also gegenseitig linear durch einander ausdrücken. Da nun die Determinante \(|X_{\alpha\beta}|\), falls ihre Elemente unabhängige Variabeln sind, unzerlegbar ist, so lässt sich auch die Function \(F[x_R]\) der \(r^2\) Variabeln \(x_R\) nicht in Factoren zerlegen.

Durchläuft \(R\) nur die ungeraden Charakteristiken, und setzt man in der Formel \Go{de-q-F28-2-3}{(3.)} \Go{de-F28-s2}{§ 2} \(v_\alpha = u_\alpha\), so erhält man
\[F[x_R] = |\sum\limits_{R}x_R\vartheta[R](u_\alpha, u_\beta)| : |\vartheta[C](u_\alpha, u_\beta)|.\]
Ist \(C\) ebenfalls ungerade, so sind Zähler und Nenner alternirende Determinanten und mithin ist\NFolio{F28}{111}
\[\sqrt{F[x_R]} = |\sum\limits_{R}x_R\vartheta[R](u_\alpha, u_\beta)|^{\frac{1}{2}} : |\vartheta[C](u_\alpha, u_\beta)|^{\frac{1}{2}} \tag{5.}\]
eine rationale Function der Variabeln \(x_R\), die ich mit \(H[x_R]\) bezeichnen will. Allgemeiner ist \(F[x_R]\) das Quadrat einer rationalen Function, wenn eine Charakteristik \(A\) existirt, für welche die Charakteristiken \(AR\) sämmtlich ungerade sind. Für \(\varrho = 2\) ergiebt sich aus \Go{de-q-F28-3-7}{(7.)} \Go{de-F28-s3}{§ 3}, falls man die in Satz II. angewendeten Bezeichnungen benutzt
\[H[x_R] = \sum\varepsilon_Rx_R^2 = \pm(x_A^2-(AA_1)x_{A_1}^2-\cdots-(AA_5)x_{A_5}^2) \qquad (\varrho = 2), \tag{6.}\]
und dieselbe Formel gilt, wenn \(A\), \(A_1\), \(\ldots\) \(A_5\) irgend ein Fundamentalsystem bilden (\emph{T.} S. 209). Ist \(\varrho > 2\), so hat \(|\vartheta[C](u_\alpha, u_\beta)|^{\frac{1}{2}}\) nach \Go{de-q-F28-3-5}{(5.)} \Go{de-F28-s3}{§ 3} für alle ungeraden Charakteristiken denselben Werth, und man kann daher das Vorzeichen von \(H\) fixiren, indem man festsetzt, dass in dieser Function \(x_R^{\frac{r}{2}}\) den Coefficienten \(+1\) habe. Indem man alle \(u_\alpha\) um dieselbe halbe Periode \(L\) vermehrt, findet man, wie in \Go{de-F28-s2}{§ 2}, dass, wenn \(kx_Ax_Bx_C \ldots\) irgend ein Glied von \(H\) ist, \(ABC \ldots = O\) sein muss. Für \(\varrho = 3\) kann daher \(H\) nur Glieder von einer der drei Formen \(x_R^4\), \(x_R^2x_S^2\) und \(x_Rx_Sx_Tx_{RST}\) enthalten, und weil \(R\), \(S\), \(T\) und \(RST\) ungerade sind, so müssen im letzten Falle \(R\), \(S\), \(T\) drei syzygetische Charakteristiken sein. Die Coefficienten dieser Glieder ergeben sich aus der Formel \Go{de-q-F28-3-3}{(3.)} \Go{de-F28-s3}{§ 3}, und mithin ist
\[H[x_R] = \sum x_R^4-2\sum(RS)x_R^2x_S^2+8\sum\binom{R}{S}\binom{S}{T}\binom{T}{R}(RST)x_Rx_Sx_Tx_{RST} \qquad (\varrho = 3). \tag{7.}\]

Um allgemein \(H\) zu bestimmen, setze ich in Formel \Go{de-q-F28-4-4}{(4.)} \(x_R = 0\), falls \(R\) gerade ist. Ausserdem wähle ich \(A\) so, dass die Charakteristiken \(AP_\lambda\) alle gerade sind (\emph{T.} S. 198). Ist dann
\[X_{\alpha\beta} = \binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\lambda}\binom{Q_\alpha}{AP_\lambda}\binom{AP_\lambda}{Q_\beta}\sqrt{P_\lambda}x_{AP_\lambda Q_\alpha Q_\beta},\]
so ist
\[X_{\beta\alpha} = \binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\lambda}\binom{Q_\alpha}{AP_\lambda}\binom{AP_\lambda}{Q_\beta}(AP_\lambda Q_\alpha Q_\beta)x_{AP_\lambda Q_\alpha Q_\beta}.\text{\Sic{f248}}\]
Wenn nun \(x_{AP_\lambda Q_\alpha Q_\beta}\) nicht Null ist, so ist \((AP_\lambda Q_\alpha Q_\beta) = -1\), und mithin ist \(X_{\beta\alpha} = -X_{\alpha\beta}\). Folglich ist die Determinante \(|X_{\alpha\beta}|\) eine alternirende und
\[\sqrt{\prod(A, Q_\alpha)}H[x_R] = \left|\binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\lambda}\binom{Q_\alpha}{AP_\lambda}\binom{AP_\lambda}{Q_\beta}\sqrt{P_\lambda}x_{AP_\lambda Q_\alpha Q_\beta}\right|^{\frac{1}{2}}. \tag{8.}\]

\NFolio{F28}{112}\Head{\SecMark{F28-s5}{§ 5}§ 5.}
Ist
\[\begin{aligned} X_{\alpha\beta} &= \binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\varkappa}\binom{Q_\alpha}{P_\varkappa}\binom{P_\varkappa}{Q_\beta}(P_\varkappa)\sqrt{P_\varkappa}x_{P_\varkappa Q_\alpha Q_\beta}, \\ Y_{\alpha\beta} &= \binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\lambda}\binom{Q_\alpha}{P_\lambda}\binom{P_\lambda}{Q_\beta}\sqrt{P_\lambda}y_{P_\lambda Q_\alpha Q_\beta}, \end{aligned}\]
so ist
\[F[x_R] = |X_{\alpha\beta}|, \quad F[y_R] = |Y_{\alpha\beta}|.\]
Daher ist
\[F[x_R] \ldotp F[y_R] = |Z_{\alpha\beta}|,\]
wenn man setzt
\[Z_{\alpha\beta} = \sum\limits_{\gamma}X_{\gamma\alpha}Y_{\gamma\beta} = \sum\limits_{\varkappa, \lambda, \gamma}\binom{Q_\gamma}{Q_\alpha Q_\beta P_\varkappa P_\lambda}\binom{Q_\alpha P_\varkappa}{Q_\alpha}\binom{Q_\beta P_\lambda}{Q_\beta}(P_\varkappa)\sqrt{P_\varkappa}\sqrt{P_\lambda}x_{P_\varkappa Q_\gamma Q_\alpha}y_{P_\lambda Q_\gamma Q_\beta}.\]
Ersetzt man \(P_\lambda\) durch \(P_\lambda P_\varkappa\), so erhält man
\[Z_{\alpha\beta} = \sum\limits_{\varkappa, \lambda, \gamma}\binom{Q_\gamma}{Q_\alpha Q_\beta P_\lambda}\binom{Q_\alpha P_\varkappa}{Q_\alpha}\binom{Q_\beta P_\lambda P_\varkappa}{Q_\beta}\binom{P_\varkappa}{P_\lambda}\sqrt{P_\lambda}x_{P_\varkappa Q_\gamma Q_\alpha}y_{P_\varkappa P_\lambda Q_\gamma Q_\beta}.\]
Ersetzt man ferner, wie im \Go{de-F28-s4}{§ 4}, \(Q_\gamma\) durch \(Q_\gamma Q_\alpha P'_\gamma\) und dann \(P_\varkappa\) durch \(P_\varkappa P'_\gamma\), so findet man
\[Z_{\alpha\beta} = \binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\lambda}\binom{Q_\alpha}{P_\lambda}\binom{P_\lambda}{Q_\beta}\sqrt{P_\lambda}z_{P_\lambda Q_\alpha Q_\beta},\]
wo
\[z_{P_\lambda Q_\alpha Q_\beta} = \sum\limits_{\varkappa, \gamma}\binom{P_\varkappa Q_\gamma}{P_\lambda Q_\alpha Q_\beta}x_{P_\varkappa Q_\gamma}y_{P_\varkappa Q_\gamma P_\lambda Q_\alpha Q_\beta}\]
ist. Daraus folgt:

IV. \emph{Ist}
\[z_S = \sum\limits_{R}\binom{R}{S}x_Ry_{RS}, \tag{1.}\]
\emph{so ist}\FA{q-F28-5-2}
\[F[z_R] = F[x_R] \ldotp F[y_R]. \tag{2.}\]

Ist speciell \(x_R = y_R\), so ist
\[z_S = \sum\limits_{R}\binom{R}{S}x_Rx_{RS}.\]
Ersetzt man \(R\) durch \(RS\) und addirt die neue Gleichung zur ursprünglichen, so erhält man
\[2z_S = (1+(S))\sum\limits_{R}\binom{R}{S}x_Rx_{RS},\]
und demnach ist \(z_S = 0\), wenn \(S\) ungerade ist. Durchläuft also \(S\) nur die geraden, \(R\) aber alle Charakteristiken, so ist\NFolio{F28}{113}\FA{q-F28-5-3}
\[F[z_S] = F[x_R]^2, \quad \text{wenn} \quad z_S = \sum\limits_{R}\binom{R}{S}x_Rx_{RS} \tag{3.}\]
ist. Kennt man also \(F[x_S]\), so kann man mittelst dieser Formel die allgemeine Function \(F[x_R]\) finden.

Die Formeln \Go{de-q-F28-5-2}{(2.)} und \Go{de-q-F28-5-3}{(3.)} bleiben auch richtig, wenn \(R\) und \(S\) nur die Charakteristiken einer gegebenen Gruppe \(\mathfrak{R}\) durchlaufen. Um dies einzusehen, braucht man nur \(x_R\) und \(y_R\) gleich Null zu setzen, wenn \(R\) nicht der Gruppe \(\mathfrak{R}\) angehört, und zu bedenken, dass, falls \(S\) eine Charakteristik von \(\mathfrak{R}\) ist, \(S\mathfrak{R} = \mathfrak{R}\) ist, dass aber, falls \(S\) nicht in \(\mathfrak{R}\) enthalten ist, das System \(S\mathfrak{R}\) mit der Gruppe \(\mathfrak{R}\) keine Charakteristik gemeinsam hat.

\Head{\SecMark{F28-s6}{§ 6}§ 6.}
Gegeben sei ein System \(\mathfrak{A}\) von Charakteristiken \(A\), \(B\), \(C\), \(\ldots\), von denen je drei azygetisch sind, also der Bedingung
\[(A, B, C) = (AB)(AC)(BC) = -1\]
genügen (\emph{T.} S. 189; \emph{U.} \Go{de-F27-s1}{§ 1}). Ist \(\varepsilon_A = \pm 1\), und, falls \(B\) von \(A\) verschieden ist, \(\varepsilon_B = -(AB)\varepsilon_A\), so ist \(\varepsilon_B\varepsilon_C = (AB)(AC) = -(BC)\), also allgemein, wenn \(A\) und \(B\) irgend zwei verschiedene Charakteristiken von \(\mathfrak{A}\) sind,\FA{q-F28-6-1}
\[\varepsilon_A\varepsilon_A = 1, \quad \varepsilon_A\varepsilon_B = -(AB). \tag{1.}\]
Gehört \(R\) dem System \(\mathfrak{A}\) nicht an, so sei \(\varepsilon_R = 0\). Um \(F(x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \ldots)\) zu berechnen, setze ich in der Formel
\[F[x_R] = \left|\binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\varkappa}\binom{Q_\alpha}{P_\varkappa}\binom{P_\varkappa}{Q_\beta}(P_\varkappa)\sqrt{P_\varkappa}x_{P_\varkappa Q_\alpha Q_\beta}\right|\]
\(x_R = 0\), falls \(R\) nicht in \(\mathfrak{A}\) enthalten ist\Fn{Ertheilt man in dem Ausdruck \(P_\varkappa Q_\alpha Q_\beta\) dem \(\varkappa\) drei verschiedene Werthe, so erhält man drei syzygetische Charakteristiken. Daher besteht kein Element der obigen Determinante aus mehr als zwei Gliedern, und man kann, wenn \(A\), \(B\), \(C\), \(\ldots\) gegeben sind, die Charakteristiken \(P_\lambda\) und \(Q_\gamma\) immer so wählen, dass jedes Element, das nicht verschwindet, nur eine der Variabeln \(x_A\), \(x_B\), \(x_C\), \(\ldots\) enthält\Rem{5}.}. Multiplicirt man \(F\) mit
\[G = \left|\binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\lambda}\binom{Q_\alpha}{P_\lambda}\binom{P_\lambda}{Q_\beta}\sqrt{P_\lambda}\varepsilon_{P_\lambda Q_\alpha Q_\beta}x_{P_\lambda Q_\alpha Q_\beta}\right|,\]
so erhält man \(F \ldotp G = |Z_{\alpha\beta}|\), wo
\[Z_{\alpha\beta} = \sum\limits_{\varkappa, \lambda, \gamma}\binom{Q_\gamma}{Q_\alpha Q_\beta P_\varkappa P_\lambda}\binom{Q_\alpha P_\varkappa}{Q_\alpha}\binom{Q_\beta P_\lambda}{Q_\beta}(P_\varkappa)\sqrt{P_\varkappa}\sqrt{P_\lambda}\varepsilon_{P_\lambda Q_\gamma Q_\beta}x_{P_\varkappa Q_\gamma Q_\alpha}x_{P_\lambda Q_\gamma Q_\beta}.\] \NFolio{F28}{114}Wie in \Go{de-F28-s4}{§ 4} nehme ich an, dass die Charakteristiken \(Q_\gamma\) für sich eine Gruppe bilden. Ersetzt man dann \(Q_\gamma\) durch \(Q_\gamma Q_\alpha Q_\beta\), vertauscht \(\varkappa\) mit \(\lambda\), und addirt den so erhaltenen Ausdruck von \(Z_{\alpha\beta}\) zu dem ursprünglichen, so erhält man
\[\Shrink{0.945}{\begin{aligned} 2Z_{\alpha\beta} = {} & \sum\limits_{\varkappa, \lambda, \gamma}\binom{Q_\gamma}{Q_\alpha Q_\beta P_\varkappa P_\lambda}\binom{Q_\alpha P_\varkappa}{Q_\alpha}\binom{Q_\beta P_\lambda}{Q_\beta}(P_\varkappa)\sqrt{P_\varkappa}\sqrt{P_\lambda}\varepsilon_{P_\lambda Q_\gamma Q_\beta}x_{P_\varkappa Q_\gamma Q_\alpha}x_{P_\lambda Q_\gamma Q_\beta} \\ & \cdot[1+(Q_\alpha Q_\beta P_\varkappa P_\lambda)\varepsilon_{P_\varkappa Q_\gamma Q_\alpha}\varepsilon_{P_\lambda Q_\gamma Q_\beta}]. \end{aligned}}\]
Ist eine der beiden Charakteristiken \(P_\varkappa Q_\gamma Q_\alpha\) und \(P_\lambda Q_\gamma Q_\beta\) nicht in \(\mathfrak{A}\) enthalten, so ist \(x_{P_\varkappa Q_\gamma Q_\alpha}x_{P_\lambda Q_\gamma Q_\beta} = 0\). Gehören sie aber beide dem Systeme \(\mathfrak{A}\) an, so hat \(1+(Q_\alpha Q_\beta P_\varkappa P_\lambda)\varepsilon_{P_\varkappa Q_\gamma Q_\alpha}\penalty200 \varepsilon_{P_\lambda Q_\gamma Q_\beta}\), falls sie von einander verschieden sind, nach \Go{de-q-F28-6-1}{(1.)} den Werth Null, falls sie aber einander gleich sind, den Werth 2. Der letztere Fall tritt nur ein, wenn \(\alpha = \beta\) und \(\varkappa = \lambda\) ist. Ist also \(\alpha\) von \(\beta\) verschieden, so ist \(Z_{\alpha\beta} = 0\). Ist aber \(\alpha = \beta\), so bleiben von der Summe \(2Z_{\alpha\alpha}\) nur die Glieder übrig, in denen \(\varkappa = \lambda\) ist, und mithin ist
\[Z_{\alpha\alpha} = \sum\limits_{R}\varepsilon_Rx_R^2 = Z.\]
Folglich ist \(FG = Z^r\) und daher, weil \(Z\) nicht in Factoren zerlegbar ist, und \(x_A^r\) in \(F\) den Coefficienten 1 hat,
\[F[x_R] = (\sum\limits_{R}\varepsilon_Rx_R^2)^{\frac{r}{2}} \tag{2.}\]
oder
\[F(x_A, x_B, x_C, \ldots) = (x_A^2-(AB)x_B^2-(AC)x_C^2-\cdots)^{\frac{r}{2}}. \tag{3.}\]
Ist umgekehrt \(F\) für irgend ein System \(\mathfrak{A}\) von Charakteristiken eine Potenz einer quadratischen Function
\[F = (\sum k_{AB}x_Ax_B)^{\frac{r}{2}},\]
so ergiebt sich, indem man alle Variabeln bis auf zwei gleich Null setzt,
\[F(x_A, x_B) = (k_{AA}x_A^2+k_{BB}x_B^2+2k_{AB}x_Ax_B)^{\frac{r}{2}},\]
also nach \Go{de-q-F28-3-4}{(4.)} \Go{de-F28-s3}{§ 3}
\[k_{AB} = 0 \quad \text{und} \quad k_{BB} = -(AB)k_{AA}.\]
Ist \(C\) eine dritte Charakteristik von \(\mathfrak{A}\), so ist ebenso
\[k_{CC} = -(BC)k_{BB} \quad \text{und} \quad k_{AA} = -(CA)k_{CC},\]
und mithin
\[(BC)(CA)(AB) = -1.\]
Daher sind je drei Charakteristiken von \(\mathfrak{A}\) azygetisch.

\NFolio{F28}{115}Zerfällt dagegen \(F\) für ein System \(\mathfrak{A}\) von Charakteristiken \(A\), \(B\), \(C\), \(\ldots\) in lineare Factoren, so ist auch die Function dreier Variabeln \(F(x_A,\penalty300  x_B,\penalty300  x_C)\) ein Product von linearen Factoren. Daher können \(A\), \(B\), \(C\) nicht azygetisch sein, weil \(x_A^2-(AB)x_B^2-(AC)x_C^2\) unzerlegbar ist. In Verbindung mit Formel \Go{de-q-F28-3-3}{(3.)} \Go{de-F28-s3}{§ 3} folgt daraus:

V. \emph{Damit \(F[x_R]\) für ein System von Charakteristiken in lineare Factoren zerfalle, ist nothwendig und hinreichend, dass je drei der gegebenen Charakteristiken syzygetisch sind.}

\emph{Damit \(F[x_R]\) für ein System von Charakteristiken eine Potenz einer quadratischen Function sei, ist nothwendig und hinreichend, dass je drei der gegebenen Charakteristiken azygetisch sind.}

\Head{\SecMark{F28-s7}{§ 7}§ 7.}
Für die weitere Untersuchung der Function \(F\) erweist es sich als nothwendig, die bisher entwickelte Theorie zu verallgemeinern. Bilden \(P_0\), \(P_1\), \(\ldots\) \(P_{n-1}\) eine Gruppe \(\mathfrak{P}\) von \(n = 2^\nu\) Charakteristiken, von denen je zwei syzygetisch sind, und werden die Wurzeln \(\sqrt{P_\varkappa}\) in der nämlichen Art gewählt wie in \Go{de-F28-s1}{§ 1}, so hat (\emph{U.} \Go{de-F27-s4}{§ 4}) die Function\FA{q-F28-7-1}
\[\varphi[A](u, v) = \sum\limits_{\varkappa}\binom{P_\varkappa}{A}\sqrt{P_\varkappa}\vartheta[AP_\varkappa](u, v) \tag{1.}\]
die Eigenschaften
\[\varphi[A](u+P_\lambda, v) = \chi_\lambda(u)(P_\lambda)\sqrt{P_\lambda}\varphi[A](u, v), \tag{2.}\]
\[\FA{q-F28-7-3}\mathopen{}\varphi[A](u, v+P_\lambda) = \chi_\lambda(v)(A, P_\lambda)\sqrt{P_\lambda}\varphi[A](u, v), \tag{3.}\]
wo
\[\chi_\lambda(u) = e^{-i\pi\sum\mu_\alpha\nu_\alpha-2\pi i\sum\nu_\alpha u_\alpha-\frac{i\pi}{2}\sum\tau_{\alpha\beta}\nu_\alpha\nu_\beta}\]
ist, wenn
\[P_\lambda = \begin{pmatrix} \nu_1 \ldots \nu_\varrho \\ \mu_1 \ldots \mu_\varrho \end{pmatrix}\]
ist. Setzt man\FA{q-F28-7-4}
\[\nu+\sigma = \varrho, \quad 2^\sigma = s, \tag{4.}\]
so besteht zwischen je \(s+1\) Thetafunctionen zweiten Grades von \(u\), welche sich bei Vermehrung des Arguments um die halben Perioden der Gruppe \(\mathfrak{P}\) in derselben Weise ändern wie \(\varphi[A](u, v)\), eine lineare Relation, und daraus ergiebt sich, wie in \Go{de-F28-s1}{§ 1},\NFolio{F28}{116}
\[|\varphi[A](u_\xi, v_\eta)| = 0 \qquad (\xi, \eta = 0, 1, \ldots m-1; m > s). \tag{5.}\]
Ist aber \(m = s\), so zeigt man, wie in \Go{de-F28-s1}{§ 1}, dass die Determinante \(|\varphi[A](u_\xi, v_\eta)|\) von Null verschieden ist. Ist \(\sigma > 0\), so kann man (\emph{U.} \Go{de-F27-s3}{§ 3}) die Charakteristik \(C\) so bestimmen, dass die \(n\) Charakteristiken \(CP_\varkappa\) sämmtlich ungerade sind. Dann ergiebt sich, wie in \Go{de-F28-s1}{§ 1}, die Formel
\[|\varphi[C](u_\xi, v_\eta)| = |\varphi[C](u_\xi, u_\eta)|^{\frac{1}{2}} \ldotp |\varphi[C](v_\xi, v_\eta)|^{\frac{1}{2}} \qquad (\xi, \eta = 0, 1, \ldots s-1). \tag{6.}\]
Vermehrt man die Variabeln \(u_\xi\) alle um \(AC\) und ersetzt \(\sqrt{P_\varkappa}\) durch \((AC, P_\varkappa)\sqrt{P_\varkappa}\), so folgt daraus, dass die Determinante \(s^{\text{ten}}\) Grades \(|\varphi[A](u_\xi, v_\eta)|\) in das Product einer Function der Variabeln \(u_\xi\) und einer Function der Variabeln \(v_\eta\) zerfällt. Nach Formel \Go{de-q-F28-4-2}{(2.)} \Go{de-F28-s4}{§ 4} gilt dieser Satz auch für \(\sigma = 0\).

Seien \(A\), \(B\), \(C\), \(\ldots\) mehrere Charakteristiken, von denen je zwei den Bedingungen\FA{q-F28-7-7}
\[(A, P_\varkappa) = (B, P_\varkappa) \qquad (\varkappa = 0, 1, \ldots n-1) \tag{7.}\]
genügen. Ist \(R\) irgend eine dieser Charakteristiken, so ist der Quotient\FA{q-F28-7-8}
\[G[z_R] = |\sum\limits_{R}z_R\varphi[R](u_\xi, v_\eta)| : |\varphi[A](u_\xi, v_\eta)| \tag{8.}\]
eine ganze Function \(s^{\text{ten}}\) Grades der Variabeln \(z_A\), \(z_B\), \(z_C\), \(\ldots\), die von den Variabeln \(u_\xi\) und \(v_\eta\) unabhängig ist. (Die Bedingungen \Go{de-q-F28-7-7}{(7.)} sind der Formel \Go{de-q-F28-7-3}{(3.)} zufolge nothwendig. Sind sie nicht erfüllt, so ist jener Quotient nur von den Variabeln \(u_\xi\), aber nicht von den Variabeln \(v_\eta\) unabhängig.)

Bilden \(P_1\), \(\ldots\) \(P_\nu\) eine Basis von \(\mathfrak{P}\), so kann man \(\sigma\) Charakteristiken \(R_1\), \(\ldots\) \(R_\sigma\) so bestimmen, dass sie mit jenen zusammen \(\nu+\sigma = \varrho\) unabhängige Charakteristiken bilden, von denen je zwei syzygetisch sind (\emph{T.} S. 193). Sind dann \(R_0\), \(R_1\), \(\ldots\) \(R_{s-1}\) die \(s\) Combinationen von \(R_1\), \(\ldots\) \(R_\sigma\), so bilden die \(r = ns\) Charakteristiken \(P_\varkappa R_\lambda\) eine \emph{Göpel}sche Gruppe. Ist \(A\) eine beliebige Charakteristik, durchläuft \(R\) in \Go{de-q-F28-7-8}{(8.)} die Charakteristiken \(AR_\lambda\) (die den Bedingungen \Go{de-q-F28-7-7}{(7.)} genügen), und setzt man in jener Formel \(u_\xi = u+R_\xi\), so erhält man, wie in \Go{de-F28-s3}{§ 3},
\[\begin{aligned} G &= \left|\sum\limits_{\lambda}\binom{R_\xi}{R_\lambda}z_{AR_\lambda}\varphi[AR_\lambda R_\xi](u, v_\eta)\right| : |\varphi[AR_\xi](u, v_\eta)| \\ &= \left|\sum\limits_{\lambda}\binom{R_\xi}{R_\lambda R_\xi}z_{AR_\lambda R_\xi}\varphi[AR_\lambda](u, v_\eta)\right| : |\varphi[AR_\xi](u, v_\eta)|, \end{aligned}\]
also
\[G[z_R] = \left|\binom{R_\alpha}{R_\alpha R_\beta}z_{AR_\alpha R_\beta}\right| = P(\sum\limits_{\lambda}\sqrt{R_\lambda}z_{AR_\lambda}).\text{\Sic{f249}} \tag{9.}\] \NFolio{F28}{117}Setzt man die Variabeln \(z_R\) bis auf zwei gleich Null, so ist folglich
\[G(z_A, z_B) = (z_A^2-(AB)z_B^2)^{\frac{s}{2}}. \tag{10.}\]
In dieser Formel sind \(A\) und \(B\) irgend zwei den Bedingungen \Go{de-q-F28-7-7}{(7.)} genügende Charakteristiken, deren Summe nicht in \(\mathfrak{P}\) enthalten ist. Vergleicht man in derselben die Coefficienten von \(z_B^s\), so findet man
\[|\varphi[A](u_\xi, v_\eta)| = |\varphi[B](u_\xi, v_\eta)| \qquad (\sigma > 1), \tag{11.}\]
dagegen
\[|\varphi[A](u_\xi, v_\eta)| = -(AB)|\varphi[B](u_\xi, v_\eta)| \qquad (\sigma = 1). \tag{12.}\]

Die \(n\) Congruenzen\FA{q-F28-7-13}
\[|U, P_\varkappa| \equiv 0 \qquad (\varkappa = 0, 1, \ldots n-1), \tag{13.}\]
von denen \(\nu\) unabhängig sind, haben \(2^{2\varrho-\nu}\) Lösungen, die eine Gruppe \(\mathfrak{U}\) bilden, und von denen \(2\varrho-\nu\) unabhängig sind. Zu diesen gehören die \(\varrho\) Charakteristiken \(P_1\), \(\ldots\) \(P_\nu\), \(R_1\), \(\ldots\) \(R_\sigma\), also haben sie ausserdem noch \(\varrho-\nu = \sigma\) Lösungen \(S_1\), \(\ldots\) \(S_\sigma\), die unter einander und von jenen unabhängig sind. Sind dann \(S_0\), \(S_1\), \(\ldots\) \(S_{s-1}\) die Combinationen von \(S_1\), \(\ldots\) \(S_\sigma\), jede um eine beliebige der Charakteristiken \(R_\lambda\) vermehrt, so stellt der Ausdruck
\[U = S_\alpha P_\varkappa R_\lambda \qquad (\alpha, \lambda = 0, 1, \ldots s-1; \varkappa = 0, 1, \ldots n-1)\]
alle Lösungen der Congruenzen \Go{de-q-F28-7-13}{(13.)} dar, und die \(s^2\) Charakteristiken \(S_\alpha R_\lambda\) bilden eine Gruppe \(\mathfrak{V}\). Durchläuft \(V\) diese Gruppe, so soll der Quotient der beiden Determinanten \(s^{\text{ten}}\) Grades
\[G[z_V] = |\sum z_V\varphi[V](u_\xi, v_\eta)| : |\varphi[O](u_\xi, v_\eta)| \tag{14.}\]
bestimmt werden. Zu dem Zwecke berechne ich zunächst die Summe
\[f = \sum\limits_{\alpha}(S_\alpha, R_\lambda).\]
Da \((P_\beta R_\gamma, R_\lambda) = 1\) ist, so ist
\[rf = \sum\limits_{\alpha, \beta, \gamma}(S_\alpha P_\beta R_\gamma, R_\lambda) = \sum\limits_{U}(U, R_\lambda),\]
wo \(U\) alle Lösungen der Congruenzen \Go{de-q-F28-7-13}{(13.)} durchläuft. Mithin ist
\[rnf = \sum\limits_{T}(T, R_\lambda)(1+(T, P_1)) \ldots (1+(T, P_\nu)),\]
wo \(T\) alle \(r^2\) Charakteristiken durchläuft. Entwickelt man das Product, so ist irgend eine Theilsumme
\[\sum\limits_{T}(T, R_\lambda P_\alpha P_\beta P_\gamma \ldots) = 0,\] \NFolio{F28}{118}ausser wenn \(R_\lambda P_\alpha P_\beta P_\gamma \ldots = O\) ist, und dann ist jene Summe gleich \(r^2\). Dieser Fall tritt nur ein, wenn \(R_\lambda = O\) ist, da \(R_1\), \(\ldots\) \(R_\sigma\), \(P_1\), \(\ldots\) \(P_\nu\) von einander unabhängig sind und \(R_\lambda\) eine Combination von \(R_1\), \(\ldots\) \(R_\sigma\) ist. Demnach ist im Allgemeinen \(f = 0\), wenn aber \(R_\lambda = O\) ist, \(f = s\). Da die Charakteristiken \(R_0\), \(R_1\), \(\ldots\) \(R_{s-1}\) eine Gruppe bilden, so ist folglich\FA{q-F28-7-15}
\[\sum\limits_{\alpha}(S_\alpha, R_\varkappa R_\lambda) = s \quad \text{oder} \quad 0, \tag{15.}\]
je nachdem \(\varkappa = \lambda\) ist, oder nicht.

Da ferner die \(r\) Charakteristiken \(P_\varkappa R_\lambda\) eine \emph{Göpel}sche Gruppe bilden, so ist nach \Go{de-q-F28-4-2}{(2.)} \Go{de-F28-s4}{§ 4}
\[\begin{aligned} & \left(\sum\limits_{\varkappa, \lambda}\binom{P_\varkappa}{R_\lambda}\sqrt{P_\varkappa}\sqrt{R_\lambda}\vartheta[P_\varkappa R_\lambda](u, v)\right)\left(\sum\limits_{\varkappa, \lambda}\binom{P_\varkappa}{R_\lambda}\sqrt{P_\varkappa}\sqrt{R_\lambda}\vartheta[P_\varkappa R_\lambda](a, b)\right) \\ = {} & \left(\sum\limits_{\varkappa, \lambda}\binom{P_\varkappa}{R_\lambda}\sqrt{P_\varkappa}\sqrt{R_\lambda}\vartheta[P_\varkappa R_\lambda](u, b)\right)\left(\sum\limits_{\varkappa, \lambda}\binom{P_\varkappa}{R_\lambda}\sqrt{P_\varkappa}\sqrt{R_\lambda}\vartheta[P_\varkappa R_\lambda](a, v)\right). \end{aligned}\]
Vermehrt man \(u\) um \(S_\alpha\) und \(v\) um \(S_\beta\), so erhält man
\[\Shrink{0.962}{\begin{aligned} & \left(\sum\limits_{\varkappa, \lambda}\binom{P_\varkappa}{R_\lambda}\binom{S_\alpha}{P_\varkappa R_\lambda}\binom{P_\varkappa R_\lambda S_\alpha S_\beta}{S_\beta}\sqrt{P_\varkappa}\sqrt{R_\lambda}\vartheta[P_\varkappa R_\lambda S_\alpha S_\beta](u, v)\right)\left(\sum\limits_{\varkappa, \lambda}\binom{P_\varkappa}{R_\lambda}\sqrt{P_\varkappa}\sqrt{R_\lambda}\vartheta[P_\varkappa R_\lambda](a, b)\right) \\ = {} & \left(\sum\limits_{\varkappa, \lambda}\binom{P_\varkappa}{R_\lambda}\binom{S_\alpha}{P_\varkappa R_\lambda}\sqrt{P_\varkappa}\sqrt{R_\lambda}\vartheta[P_\varkappa R_\lambda S_\alpha](u, b)\right)\left(\sum\limits_{\varkappa, \lambda}\binom{P_\varkappa}{R_\lambda}\binom{P_\varkappa R_\lambda S_\beta}{S_\beta}\sqrt{P_\varkappa}\sqrt{R_\lambda}\vartheta[P_\varkappa R_\lambda S_\beta](a, v)\right) \end{aligned}}\]
und mithin\FA{q-F28-7-16}
\[\left\{ \begin{aligned} & \left(\sum\binom{S_\alpha}{R_\lambda}\binom{R_\lambda S_\alpha S_\beta}{S_\beta}\sqrt{R_\lambda}\varphi[R_\lambda S_\alpha S_\beta](u, v)\right)\left(\sum\sqrt{R_\lambda}\varphi[R_\lambda](a, b)\right) \\ = {} & \left(\sum\binom{S_\alpha}{R_\lambda}\sqrt{R_\lambda}\varphi[R_\lambda S_\alpha](u, b)\right)\left(\sum\binom{R_\lambda S_\beta}{S_\beta}\sqrt{R_\lambda}\varphi[R_\lambda S_\beta](a, v)\right). \end{aligned} \right. \tag{16.}\]
In ähnlicher Weise wie in \Go{de-F28-s4}{§ 4} aus den Gleichungen \Go{de-q-F28-7-1}{(1.)} und \Go{de-q-F28-7-3}{(3.)} die Formel \Go{de-q-F28-7-4}{(4.)} abgeleitet wurde, ergiebt sich hier aus den Gleichungen \Go{de-q-F28-7-15}{(15.)} und \Go{de-q-F28-7-16}{(16.)} die Relation
\[G[z_V] = \left|\binom{S_\alpha S_\beta}{S_\beta}\sum\limits_{\lambda}\binom{S_\alpha}{R_\lambda}\binom{R_\lambda}{S_\beta}\sqrt{R_\lambda}Z_{R_\lambda S_\alpha S_\beta}\right|.\text{\Sic{f250}} \tag{17.}\]
Dieser Ausdruck hängt nicht von den Vorzeichen der Wurzeln \(\sqrt{R_\lambda}\) ab. Besonders bemerkenswerth ist aber, dass er auch von den Vorzeichen der Wurzeln \(\sqrt{P_\varkappa}\) unabhängig ist. Dies würde nicht der Fall sein, wenn \(S_0\), \(S_1\), \(\ldots\) \(S_{s-1}\) nur in irgend einer Art so gewählt worden wären, dass der Ausdruck \(S_\alpha P_\varkappa R_\lambda\) alle Lösungen der Congruenzen \Go{de-q-F28-7-13}{(13.)} darstellt, sondern findet nur Statt, weil die Charakteristiken \(S_\alpha R_\varkappa\) an und für sich (und nicht nur mod. \(\mathfrak{P}\)) eine Gruppe bilden.

Sei \(A\) eine beliebige Charakteristik und durchlaufe \(S\) die Charakteristiken \NFolio{F28}{119}\(AS_\alpha R_\varkappa\), d. h. ein System \(\pmod{\mathfrak{P}}\) verschiedener Lösungen der Congruenzen
\[(S, P_\varkappa) = (A, P_\varkappa) \qquad (\varkappa = 0, 1, \ldots n-1), \tag{18.}\]
die so gewählt sind, dass sie ein vollständiges System bilden. Vermehrt man dann in der Formel
\[|\sum\limits_{V}z_V\varphi[V](u_\xi, v_\eta)| = \left|\binom{S_\alpha S_\beta}{S_\beta}\sum\limits_{\lambda}\binom{S_\alpha}{R_\lambda}\binom{R_\lambda}{S_\beta}\sqrt{R_\lambda}z_{R_\lambda S_\alpha S_\beta}\right| \ldotp |\varphi[O](u_\xi, v_\eta)|\]
die Variabeln \(u_\xi\) alle um \(A\) und ersetzt \(\sqrt{P_\varkappa}\) durch \((A, P_\varkappa)\sqrt{P_\varkappa}\) und \(\sqrt{R_\lambda}\) durch \(\binom{A}{R_\lambda}\sqrt{R_\lambda}\) und \(z_V\) durch \(\binom{A}{V}z_{AV}\), so erhält man
\[|\sum\limits_{V}z_{AV}\varphi[AV](u_\xi, v_\eta)| = \left|\binom{S_\alpha S_\beta}{S_\beta}\sum\limits_{\lambda}\binom{S_\alpha}{R_\lambda}\binom{R_\lambda}{S_\beta}\sqrt{R_\lambda}z_{AR_\lambda S_\alpha S_\beta}\right| \ldotp |\varphi[A](u_\xi, v_\eta)|\]
und mithin, weil \(AV = S\) ist,
\[G[z_S] = \left|\binom{S_\alpha S_\beta}{S_\beta}\sum\limits_{\lambda}\binom{S_\alpha}{R_\lambda}\binom{R_\lambda}{S_\beta}\sqrt{R_\lambda}z_{AR_\lambda S_\alpha S_\beta}\right|. \tag{19.}\]

\Head{\SecMark{F28-s8}{§ 8}§ 8.}
Nimmt man in der Formel \Go{de-q-F28-4-4}{(4.)} \Go{de-F28-s4}{§ 4} für die \(r\) Charakteristiken \(P_\mu\) (\(\mu = 0,\penalty300  1,\penalty300  \ldots r-1\)) die im vorigen Paragraphen definirten \(ns = r\) Charakteristiken \(P_\varkappa R_\lambda\) (\(\varkappa = 0,\penalty300  1,\penalty300  \ldots n-1; \lambda = 0,\penalty300  1,\penalty300  \ldots s-1\)), und ersetzt man \(\sqrt{P_\varkappa}\) durch \(\binom{P_\varkappa}{A}\sqrt{P_\varkappa}\), so erhält man
\[F[x_R] = \left|\binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\varkappa, \lambda}\binom{Q_\alpha}{P_\varkappa R_\lambda}\binom{P_\varkappa R_\lambda}{Q_\beta}\binom{P_\varkappa}{AR_\lambda}\sqrt{P_\varkappa}\sqrt{R_\lambda}x_{AP_\varkappa R_\lambda Q_\alpha Q_\beta}\right| \qquad (\alpha, \beta = 0, 1, \ldots r-1).\]

Wählt man die Charakteristiken \(S_\alpha\), wie im vorigen Paragraphen, so bilden die \(ns^2\) verschiedenen Charakteristiken \(U = S_\alpha P_\varkappa R_\lambda\) (\(\alpha,\penalty300  \lambda = 0,\penalty300  1,\penalty300  \ldots s-1; \varkappa = 0,\penalty300  1,\penalty300  \ldots n-1\)) eine Gruppe \(\mathfrak{U}\). Sind also \(T_\gamma\) (\(\gamma = 0,\penalty300  1,\penalty300  \ldots n-1\)) \(n = r^2 : ns^2\) \(\pmod{\mathfrak{U}}\) verschiedene Charakteristiken, so stellt der Ausdruck \(S_\alpha T_\gamma P_\varkappa R_\lambda\) alle \(r^2\) Charakteristiken dar, und daher kann man für die \(r\) Charakteristiken \(Q_\alpha\) (\(\alpha = 0,\penalty300  1,\penalty300  \ldots r-1\)) die \(sn\) Charakteristiken \(S_\alpha T_\gamma\) (\(\alpha = 0,\penalty300  1,\penalty300  \ldots s-1; \gamma = 0,\penalty300  1,\penalty300  \ldots n-1\)) wählen. Folglich ist
\[F[x_R] = \left|\binom{S_\alpha S_\beta T_\gamma T_\delta}{S_\beta T_\delta}\sum\limits_{\varkappa, \lambda}\binom{S_\alpha T_\gamma}{P_\varkappa R_\lambda}\binom{P_\varkappa R_\lambda}{S_\beta T_\delta}\binom{P_\varkappa}{AR_\lambda}\sqrt{P}\sqrt{R_\lambda}x_{AP_\varkappa R_\lambda S_\alpha S_\beta T_\gamma T_\delta}\right|.\text{\Sic{f251}}\]
Die Zeilen dieser Determinante bildet man, indem man \(\alpha\) die Werthe von 0 bis \(s-1\) und \(\gamma\) die von 0 bis \(n-1\) beilegt, die Colonnen, indem man \(\beta\) die Werthe von 0 bis \(s-1\) und \(\delta\) die von 0 bis \(n-1\) ertheilt.

\NFolio{F28}{120}Ich will nun \(F\) für den Fall berechnen, wo \(R\) nicht alle \(r^2\) Charakteristiken durchläuft, sondern nur die \(ns^2\) Lösungen der Congruenzen\FA{q-F28-8-1}
\[(R, P_\varkappa) = (A, P_\varkappa) \qquad (\varkappa = 0, 1, \ldots n-1). \tag{1.}\]
Zu dem Zwecke setze ich \(x_{AU} = 0\), wenn \(U\) nicht den Congruenzen \((U, P_\varkappa) = 1\) genügt, also nicht in der Form \(U = S_\alpha P_\varkappa R_\lambda\) dargestellt werden kann. Da die Charakteristiken \(T_\gamma\) \(\pmod{\mathfrak{U}}\) verschieden sind, so ist \(T_\gamma T_\delta\) nur dann in \(\mathfrak{U}\) enthalten, wenn \(\gamma = \delta\) ist. Mithin ist \(x_{AP_\varkappa R_\lambda S_\alpha S_\beta T_\gamma T_\delta} = 0\), ausser wenn \(\gamma = \delta\) ist. Folglich ist die obige Determinante \(r^{\text{ten}}\) Grades ein Product von \(n\) Determinanten \(s^{\text{ten}}\) Grades, deren \(\gamma^{\text{te}}\)
\[G_\gamma = \left|\binom{S_\alpha S_\beta}{S_\beta T_\gamma}\sum\limits_{\varkappa, \lambda}\binom{S_\alpha T_\gamma}{P_\varkappa R_\lambda}\binom{P_\varkappa R_\lambda}{S_\beta T_\gamma}\binom{P_\varkappa}{AR_\lambda}\sqrt{P_\varkappa}\sqrt{R_\lambda}x_{AP_\varkappa R_\lambda S_\alpha S_\beta}\right| \qquad (\alpha, \beta = 0, 1, \ldots s-1)\]
ist. Aus den Elementen der \(\alpha^{\text{ten}}\) Zeile kann man den Factor \(\binom{S_\alpha}{T_\gamma}\), aus denen der \(\beta^{\text{ten}}\) Colonne den Factor \(\binom{S_\beta}{T_\gamma}\) herausnehmen. Da ferner \((P_\varkappa, S_\alpha) = 1\), also \(\binom{S_\alpha}{P_\varkappa} = \binom{P_\varkappa}{S_\alpha}\) ist, so ist
\[G_\gamma = \left|\binom{S_\alpha S_\beta}{S_\beta}\sum\limits_{\varkappa, \lambda}\binom{P_\varkappa}{AS_\alpha S_\beta R_\lambda}(P_\varkappa, T_\gamma)\sqrt{P_\varkappa}\binom{S_\alpha}{R_\lambda}\binom{R_\lambda}{S_\beta}(R_\lambda, T_\gamma)\sqrt{R_\lambda}x_{AP_\varkappa R_\lambda S_\alpha S_\beta}\right|.\]
Setzt man also, falls \(S\) irgend eine der Charakteristiken \(AS_\alpha R_\lambda\) des vollständigen Systems \(A\mathfrak{V}\) ist,
\[z_S^{(\gamma)} = \sum\limits_{\varkappa}\binom{P_\varkappa}{S}(P_\varkappa, T_\gamma)\sqrt{P_\varkappa}x_{SP_\varkappa},\]
so ist
\[G_\gamma = \left|\binom{S_\alpha S_\beta}{S_\beta}\sum\limits_{\lambda}\binom{S_\alpha}{R_\lambda}\binom{R_\lambda}{S_\beta}(R_\lambda, T_\gamma)\sqrt{R_\lambda}z_{AR_\lambda S_\alpha S_\beta}^{(\gamma)}\right|.\]
Ich setze nun, wie im vorigen Paragraphen,
\[G[z_S] = \left|\binom{S_\alpha S_\beta}{S_\beta}\sum\limits_{\lambda}\binom{S_\alpha}{R_\lambda}\binom{R_\lambda}{S_\beta}\sqrt{R_\lambda}z_{AR_\lambda S_\alpha S_\beta}\right|.\]
Da dieser Ausdruck von der Wahl der Wurzeln \(\sqrt{R_\lambda}\) unabhängig ist, so kann man \(\sqrt{R_\lambda}\) durch \((R_\lambda, T_\gamma)\sqrt{R_\lambda}\) ersetzen, und mithin ist
\[G_\gamma = G[z_S^{(\gamma)}].\]
Ist \(\sqrt{P_\varkappa}\) ein den Bedingungen \Go{de-q-F28-1-6}{(6.)} \Go{de-F28-s1}{§ 1} genügendes System der Wurzeln, so stellt \((P_\varkappa, W)\sqrt{P_\varkappa}\), falls \(W\) alle Charakteristiken durchläuft, jedes solche System dar. Da nun jede Charakteristik \(W\) auf die Form \(S_\alpha T_\gamma P_\mu R_\lambda\) gebracht werden kann, und \((P_\varkappa, S_\alpha P_\mu R_\lambda) = 1\) ist, so stellt auch
\[(T_\gamma, P_\varkappa)\sqrt{P_\varkappa} = P_\varkappa^{(\gamma)} \tag{2.}\] \NFolio{F28}{121}jedes System der Wurzeln dar, und jedes nur einmal, weil die Anzahl \(n\) der Charakteristiken \(T_\gamma\) gleich der Anzahl der verschiedenen Systeme der Wurzeln \(\sqrt{P_\varkappa}\) ist. Ist also
\[z_S^{(\gamma)} = \sum\limits_{\varkappa}\binom{P_\varkappa}{S}P_\varkappa^{(\gamma)}x_{SP_\varkappa}, \tag{3.}\]
so ist
\[F[x_R] = \prod\limits_{\gamma}G[z_S^{(\gamma)}] \tag{4.}\]
oder\FA{q-F28-8-5}
\[F[x_R] = \mathrm{P}G\left[\sum\limits_{\varkappa}\binom{P_\varkappa}{S}\sqrt{P_\varkappa}x_{SP_\varkappa}\right], \tag{5.}\]
wo \(R\) alle Lösungen der Congruenzen \Go{de-q-F28-8-1}{(1.)} durchläuft, \(S\) nur die \(\pmod{\mathfrak{P}}\) verschiedenen, diese aber so gewählt, dass sie ein vollständiges System bilden.

Wir haben oben vorausgesetzt, dass die Gruppe \(\mathfrak{P}\) gegeben ist, und dazu das vollständige System \(A\mathfrak{U}\) bestimmt. Jetzt sei umgekehrt irgend ein System von Charakteristiken gegeben, und die Aufgabe gestellt, zu untersuchen, ob sich die entsprechende Function \(F[x_R]\) mittelst der Formel \Go{de-q-F28-8-5}{(5.)} in Factoren zerlegen lasse. Man ergänze das gegebene System durch Hinzufügung aller wesentlichen Combinationen seiner Charakteristiken zu einem vollständigen System und bilde die demselben entsprechende Gruppe \(\mathfrak{H}\). (\emph{U.} \Go{de-F27-s1}{§ 1}). Ist \(\gamma\) der Rang und \(H_1\), \(\ldots\) \(H_\gamma\) eine Basis von \(\mathfrak{H}\), so kommt es darauf an, Charakteristiken \(P_1\), \(\ldots\) \(P_\nu\) zu bestimmen, die von einander unabhängig sind, und unter sich und mit allen Charakteristiken von \(\mathfrak{H}\) syzygetisch sind. Ist \(\alpha\) der Rang der syzygetischen Untergruppe von \(\mathfrak{H}\) (\emph{U.} \Go{de-F27-s1}{§ 1}) und \(P_1\), \(\ldots\) \(P_\alpha\) eine Basis derselben, so genügen zunächst diese Charakteristiken der gestellten Bedingung. Ferner haben die \(\gamma\) unabhängigen Congruenzen
\[|X, H_\lambda| \equiv 0 \qquad (\lambda = 1, 2, \ldots \gamma)\]
\(2^{2\varrho-\gamma}\) Lösungen, unter denen sich die \(2^\alpha\) Combinationen von \(P_1\), \(\ldots\) \(P_\alpha\) befinden. Ist \(2\varrho-\gamma-\alpha > 0\), so sei \(P_{\alpha+1}\) irgend eine der \(2^{2\varrho-\gamma}-2^\alpha\) übrigen Lösungen. Dann sind die \(\gamma+1\) Congruenzen
\[|X, H_\lambda| \equiv 0, \quad |X, P_{\alpha+1}| \equiv 0\]
unabhängig und haben daher \(2^{2\varrho-\gamma-1}\) Lösungen, unter denen sich die \(2^{\alpha+1}\) Combinationen von \(P_1\), \(\ldots\) \(P_\alpha\), \(P_{\alpha+1}\) befinden. Ist also \(2\varrho-\gamma-\alpha > 2\), so haben sie noch \(2^{2\varrho-\gamma-1}-2^{\alpha+1}\) weitere Lösungen, von denen man irgend eine für \(P_{\alpha+2}\) wähle. Indem man so fortfährt, erhält man, da nach \emph{U.} \Go{de-F27-s1}{§ 1}, I die Zahl \(\alpha+\gamma\) gerade ist, \(\nu = \alpha+\frac{1}{2}(2\varrho-\gamma-\alpha)\) Charakteristiken \(P_1\), \(\ldots\) \(P_\nu\), die allen \NFolio{F28}{122}Bedingungen genügen. Aus dieser Betrachtung folgt: \(R\) durchlaufe ein System von Charakteristiken, unter denen sich \(\gamma+1\) wesentlich unabhängige befinden. Sei \(\alpha\) der Rang der syzygetischen Untergruppe der aus allen Summen einer geraden Anzahl der gegebenen Charakteristiken gebildeten Gruppe. Dann ist \(F[x_R]\) die \(2^{\varrho-\frac{1}{2}(\gamma+\alpha)}\)te Potenz einer Function, die in \(2^\alpha\) Factoren desselben Grades zerfällt\Fn{Im vorigen Bande dieses Journals habe ich eine Abhandlung „\emph{\Go{de-F26}{Ueber die principale Transformation der Thetafunctionen mehrerer Variabeln}}“ veröffentlicht. Ich benutze hier die Gelegenheit, um nachträglich auf eine Arbeit des Herrn \emph{Wiltheiss} „\emph{Ueber die complexe Multiplication hyperelliptischer Functionen zweier Argumente}“ aufmerksam zu machen, die im 21. Bande der Mathematischen Annalen während des Druckes meiner Abhandlung erschienen ist, und in welcher für den Fall zweier Variabeln einige der Resultate durch directe Rechnung erhalten sind, die ich dort für den Fall von beliebig vielen Variabeln abgeleitet habe. Indessen ist es dem Verfasser entgangen, dass in allen Fällen die absoluten Werthe von \(M_1\) und \(M_2\) gleich \(\sqrt{\varkappa}\) sein müssen.}.

Zürich, Mai 1883.

\selectlanguage{german}\frenchspacing
\UnitStart{F29}{1}{1884c. Theorie der Jacobischen Functionen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 97 (1884), pp.~16–48}
\ChapTitle{Ueber die Grundlagen der Theorie der Jacobischen Functionen}
\NFolio{F29}{16}Genügt eine eindeutige analytische Function \(\varphi(u_1, \ldots u_\varrho)\) von \(\varrho\) Variabeln einer Gleichung
\[\varphi(u_1+a_1, \ldots u_\varrho+a_\varrho) = e^{2\pi i(b+\sum b_\lambda u_\lambda)} \varphi(u_1, \ldots u_\varrho),\]
in welcher \(a_1,\penalty300  \ldots a_\varrho,\penalty300  b,\penalty300  b_1,\penalty300  \ldots b_\varrho\) Constanten sind, so nenne ich das System der Grössen \(a_1, \ldots a_\varrho\) eine \emph{Periode} der Function \(\varphi\) oder auch eine \emph{Periode erster Gattung,} das System der Grössen \(b_1, \ldots b_\varrho\) die ihr entsprechende \emph{Periode zweiter Gattung} und die durch die Gleichung \(b = c+\frac{1}{2}\sum a_\lambda b_\lambda\) definirte Constante \(c\) (nach dem Vorgange des Herrn \emph{Weierstrass}) den jener Periode entsprechenden \emph{Parameter.} Ist \(g(u_1, \ldots u_\varrho)\) eine ganze Function zweiten Grades, so genügt die Function \(e^{g(u_1, \ldots u_\varrho)}\), die ich eine \emph{Jacobische Function nullter Ordnung} nenne, für beliebige Werthe von \(a_1, \ldots a_\varrho\) einer Gleichung von der angegebenen Form. Hat die Function \(\varphi\) unendlich kleine, von Null verschiedene Perioden, d. h. solche, bei denen die Moduln \(a_1, \ldots a_\varrho\) alle unterhalb einer beliebig angenommenen Grenze liegen, so lassen sich die zweiten partiellen Ableitungen von \(\log\varphi\) einem bekannten \emph{Riemann}schen Satze zufolge (dieses Journal Bd. 71, S. 197) durch weniger als \(\varrho\) lineare Verbindungen der Variabeln \(u_1, \ldots u_\varrho\) ausdrücken, und zwar nach einer Erweiterung, die Herr \emph{Weierstrass} (Berliner Monatsberichte 1876) jenem Satze gegeben hat, alle durch die nämlichen Verbindungen. Daher ist \(\varphi\) das Product aus einer \emph{Jacobi}schen Function nullter Ordnung von \(u_1, \ldots u_\varrho\) und einer Function, welche durch eine lineare Substitution in eine Function von weniger als \(\varrho\) Variabeln transformirt werden kann. Umgekehrt hat eine Function dieser Art stets unendlich kleine Perioden. Ich schliesse diesen Fall von der folgenden Untersuchung aus.

\NFolio{F29}{17}Mehrere Perioden heissen \emph{unabhängig,} wenn keine von ihnen aus den anderen zusammengesetzt werden kann, indem man sie mit (ganzen oder gebrochenen) rationalen Zahlen multiplicirt und addirt. Befinden sich unter mehreren homogenen linearen Functionen von \(n\) Variabeln mit reellen Coefficienten nicht \(n\) von einander (algebraisch) unabhängige, so kann man den Variabeln solche ganzzahligen Werthe beilegen, dass die Werthe der Functionen alle unterhalb einer vorgeschriebenen Grenze liegen. Können also diese Functionen ausserdem für ganzzahlige Werthe der Variabeln nicht sämmtlich verschwinden, so können sie für solche Werthe unendlich klein werden. Daraus folgt der Satz:

I. \emph{Sind}
\[a_{1\alpha}, \ldots a_{\varrho\alpha} \qquad (\alpha = 1, \ldots \sigma)\]
\emph{\(\sigma\) unabhängige Perioden einer Function, die keine unendlich kleinen Perioden besitzt, und ist}
\[a_{\lambda\alpha} = a'_{\lambda\alpha}+ia''_{\lambda\alpha}, \quad a^{(0)}_{\lambda\alpha} = a'_{\lambda\alpha}-ia''_{\lambda\alpha},\]
\emph{so können in dem System von \(\sigma\) Zeilen und \(2\varrho\) Colonnen}
\[a'_{1\alpha}, \ldots a'_{\varrho\alpha}, \quad a''_{1\alpha}, \ldots a''_{\varrho\alpha}\]
\emph{und folglich auch in dem System}
\[a_{1\alpha}, \ldots a_{\varrho\alpha}, \quad a^{(0)}_{1\alpha}, \ldots a^{(0)}_{\varrho\alpha}\]
\emph{die Determinanten \(\sigma\)\textsuperscript{ten} Grades nicht sämmtlich verschwinden.}

Mithin muss
\[\sigma \leq 2\varrho\]
sein. Eine Function von \(\varrho\) Variabeln, die im Endlichen überall holomorph ist und genau \(2\varrho\) unabhängige Perioden besitzt, nenne ich eine \emph{Jacobi}sche Function \emph{vom Range \(\varrho\).} Eine solche kann nicht unendlich kleine Perioden haben. Denn sonst könnte man nach den Untersuchungen des Herrn \emph{Weierstrass} ein Grössensystem \(r_1, \ldots r_\varrho\) so bestimmen, dass \(a_1 = r_1 z, \ldots a_\varrho = r_\varrho z\) für willkürliche Werthe von \(z\) eine Periode der Function wäre, und daher hätte dieselbe beliebig viele unabhängige Perioden.

\Head{\SecMark{F29-s1}{§ 1. Gleichungen zwischen den Perioden}§ 1.}
\Head{Gleichungen zwischen den Perioden.}
Die Function \(e^{2\pi iz}\) bezeichne ich zur Abkürzung mit \(E[z]\). Ich betrachte im Folgenden Functionen von \(\varrho\) Variabeln, die im Endlichen überall holomorph sind, keine unendlich kleinen Perioden haben und \(\sigma\) (\(\leq 2\varrho\)) \NFolio{F29}{18}unabhängige Perioden besitzen, also \(\sigma\) Gleichungen von der Form\FA{q-F29-1-1}
\[\varphi(u_1+a_{1\alpha}, \ldots u_\varrho+a_{\varrho\alpha}) = E[c_\alpha+\sum\limits_{\lambda} b_{\lambda\alpha}(u_\lambda+\frac{1}{2}a_{\lambda\alpha})]\varphi(u_1, \ldots u_\varrho) \qquad (\alpha = 1, 2, \ldots \sigma) \tag{1.}\]
erfüllen. Es handelt sich darum, die Bedingungen zu ermitteln, welche die Constanten
\[a_{\lambda\alpha}, \quad b_{\lambda\alpha}, \quad c_\alpha \qquad (\lambda = 1, \ldots \varrho; \; \alpha = 1, \ldots \sigma)\]
befriedigen müssen, damit Functionen existiren, die den oben gestellten Forderungen genügen. Ist
\[\begin{aligned} \varphi(u_1+a_1, \ldots u_\varrho+a_\varrho) &= E[c+\sum b_\lambda(u_\lambda+\frac{1}{2}a_\lambda)]\varphi(u_1, \ldots u_\varrho), \\ \varphi(u_1+a'_1, \ldots u_\varrho+a'_\varrho) &= E[c'+\sum b'_\lambda(u_\lambda+\frac{1}{2}a'_\lambda)]\varphi(u_1, \ldots u_\varrho), \end{aligned}\]
so erhält man, indem man in der zweiten Gleichung \(u_1, \ldots u\)\Sic{f252} um \(a_1, \ldots a_\varrho\) vermehrt und dann die erste Gleichung benutzt,\FA{q-F29-1-2}
\[\left\{ \begin{gathered} \varphi(u_1+a_1+a'_1, \ldots u_\varrho+a_\varrho+a'_\varrho) \\ = E[c+c'+\sum(b_\lambda+b'_\lambda)(u_\lambda+\frac{1}{2}(a_\lambda+a'_\lambda))]E[\frac{1}{2}\sum(a_\lambda b'_\lambda-a'_\lambda b_\lambda)]\varphi(u_1, \ldots u_\varrho). \end{gathered} \right. \tag{2.}\]
Durch Vertauschung von \(a_1, \ldots a_\varrho\) mit \(a'_1, \ldots a'_\varrho\) folgt daraus, dass\FA{q-F29-1-3}
\[\sum\limits_{\lambda}(a_\lambda b'_\lambda-a'_\lambda b_\lambda) = k \tag{3.}\]
eine ganze Zahl ist. Demnach sind die \(\sigma^2\) Grössen
\[\sum\limits_{\lambda}(a_{\lambda\alpha}b_{\lambda\beta}-a_{\lambda\beta}b_{\lambda\alpha}) = k_{\alpha\beta} \qquad (\alpha, \beta = 1, \ldots \sigma) \tag{\(A.\)}\]
ganze Zahlen, zwischen denen die Beziehungen
\[k_{\alpha\beta} = -k_{\beta\alpha}, \quad k_{\alpha\alpha} = 0 \tag{4.}\]
bestehen.

Aus der Gleichung \Go{de-q-F29-1-2}{(2.)} ergiebt sich leicht die folgende allgemeine Formel: Sind \(n_1, \ldots n_\sigma\) ganze Zahlen, und ist
\[a_\lambda = \sum\limits_{\alpha} n_\alpha a_{\lambda\alpha}, \quad b_\lambda = \sum\limits_{\alpha} n_\alpha b_{\lambda\alpha}, \tag{5.}\]
so ist\FA{q-F29-1-6}
\[\varphi(u_1+a_1, \ldots u_\varrho+a_\varrho) = E[c+\sum\limits_{\lambda} b_\lambda(u_\lambda+\frac{1}{2}a_\lambda)]\varphi(u_1, \ldots u_\varrho), \tag{6.}\]
wo
\[c = \sum\limits_{\alpha} n_\alpha c_\alpha+\frac{1}{2}\sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta}n_\alpha n_\beta \tag{7.}\]
ist. Durch den Strich beim Summenzeichen wird angedeutet, dass nur über solche Werthepaare summirt werden soll, für welche \(\alpha < \beta\) ist.

\NFolio{F29}{19}\Head{\SecMark{F29-s2}{§ 2. Ungleichheitsbedingungen für die Perioden}§ 2. Ungleichheitsbedingungen für die Perioden.}
Sind \(v_1, \ldots v_\varrho\) Constanten, so hat die Function
\[\varphi(v_1+u_1, \ldots v_\varrho+u_\varrho) = \psi(u_1, \ldots u_\varrho)\]
dieselben Perioden wie \(\varphi(u_1, \ldots u_\varrho)\), dagegen die Parameter
\[w_\alpha = c_\alpha+\sum\limits_{\lambda} b_{\lambda\alpha}v_\lambda.\]
Sind \(\xi_1, \ldots \xi_\sigma\) reelle Veränderliche, ist
\[r_\lambda = \sum\limits_{\alpha} a_{\lambda\alpha}\xi_\alpha, \quad s_\lambda = \sum\limits_{\alpha} b_{\lambda\alpha}\xi_\alpha\]
und
\[E[-\frac{1}{2}\sum r_\lambda s_\lambda-\sum w_\alpha\xi_\alpha]\psi(r_1, \ldots r_\varrho) = L(\xi_1, \ldots \xi_\sigma),\]
so ist
\[L(\xi_1, \ldots \xi_\gamma+1, \ldots \xi_\sigma) = E[\frac{1}{2}\sum\limits_{\alpha} k_{\alpha\gamma}\xi_\alpha]L(\xi_1, \ldots \xi_\gamma, \ldots \xi_\sigma).\]
Der absolute Werth des ersten Factors der rechten Seite ist gleich 1. Weil ferner \(\varphi\) im Endlichen überall \emph{holomorph} ist, so liegen die Werthe, welche \(L(\xi_1, \ldots \xi_\sigma)\) annimmt, wenn sich jede der \(\sigma\) Variabeln \(\xi_\alpha\) zwischen den Grenzen 0 und 1 bewegt, alle unterhalb einer endlichen Grenze \(G\). Da aber der absolute Werth jener Function ungeändert bleibt, wenn eine dieser Variabeln um 1 vermehrt wird, so liegt der absolute Werth von \(L\) für alle reellen Werthe der Variabeln \(\xi_\alpha\) unterhalb derselben Grenze.

Ich betrachte nun zunächst den Fall, wo man den \(\varrho\) linearen Gleichungen\FA{q-F29-2-1}
\[\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha = 0 \tag{1.}\]
durch Werthe der \(\sigma\) Unbekannten \(x_\alpha\) genügen kann, die nicht sämmtlich verschwinden. Ist \(z\) irgend eine complexe Grösse, so sei \(z^{(0)}\) die conjugirt complexe Grösse. Dann können die \(\varrho\) Grössen\FA{q-F29-2-2}
\[\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha^{(0)} = r_\lambda \tag{2.}\]
nicht sämmtlich verschwinden. Denn sonst wäre
\[\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha = 0, \quad \sum\limits_{\alpha} a_{\lambda\alpha}^{(0)}x_\alpha = 0,\]
und folglich müssten die Grössen \(x_\alpha\) sämmtlich verschwinden, da nach Satz I. die aus den Coefficienten dieser \(2\varrho\) Gleichungen gebildeten Determinanten \(\sigma\)\textsuperscript{ten} Grades nicht alle Null sind. Setzt man nun \(x_\alpha+x_\alpha^{(0)} = \xi_\alpha\), so folgt aus den Gleichungen \Go{de-q-F29-2-1}{(1.)} und \Go{de-q-F29-2-2}{(2.)}
\[\sum\limits_{\alpha} a_{\lambda\alpha}\xi_\alpha = r_\lambda,\]
und folglich ist
\[\psi(r_1, \ldots r_\varrho) = E[\frac{1}{2}\sum r_\lambda s_\lambda+\sum w_\alpha\xi_\alpha]L,\] \NFolio{F29}{20}wo \(L\) dem absoluten Werthe nach kleiner ist als eine Grösse \(G\), die von der Wahl der Lösung \(x_\alpha\) unabhängig ist. Den Gleichungen \Go{de-q-F29-2-1}{(1.)} zufolge ist
\[\begin{aligned} &\sum\limits_{\lambda} r_\lambda s_\lambda = \sum\limits_{\alpha,\beta,\lambda} a_{\lambda\alpha}b_{\lambda\beta}(x_\alpha+x_\alpha^{(0)})(x_\beta+x_\beta^{(0)}) = \sum a_{\lambda\alpha}b_{\lambda\beta}x_\alpha^{(0)}(x_\beta+x_\beta^{(0)}) \\ &= \sum(a_{\lambda\alpha}b_{\lambda\beta}-a_{\lambda\beta}b_{\lambda\alpha})x_\alpha^{(0)}x_\beta+\sum a_{\lambda\alpha}b_{\lambda\beta}x_\alpha^{(0)}x_\beta^{(0)} = \sum k_{\alpha\beta}x_\alpha^{(0)}x_\beta+\sum a_{\lambda\alpha}b_{\lambda\beta}x_\alpha^{(0)}x_\beta^{(0)}. \end{aligned}\]
Setzt man also
\[\begin{gathered} \frac{1}{2}\sum a_{\lambda\alpha}b_{\lambda\beta}x_\alpha^{(0)}x_\beta^{(0)} = s, \quad \sum(w_\alpha-w_\alpha^{(0)})x_\alpha^{(0)} = w, \\ i\pi\sum k_{\alpha\beta}x_\alpha^{(0)}x_\beta = p, \quad E[\sum(w_\alpha x_\alpha+w_\alpha^{(0)}x_\alpha^{(0)}]L = K, \end{gathered}\text{\Sic{f253}}\]
so ist \(p\) eine reelle Grösse, und es ist
\[E[-s-w]\psi(r_1, \ldots r_\varrho) = e^pK.\]
Da der absolute Werth des ersten Factors von \(K\) gleich 1 ist, so ist auch \(K<G\).

Ist \(z\) eine complexe Variable, und genügen die Grössen \(x_\alpha\) den Bedingungen \Go{de-q-F29-2-1}{(1.)}, so genügen ihnen auch die Grössen \(x_\alpha z^{(0)}\). Ersetzt man aber \(x_\alpha\) durch \(x_\alpha z^{(0)}\), so gehen \(r_\lambda\), \(s\), \(w\), \(p\) in \(r_\lambda z\), \(sz^2\), \(wz\), \(pzz^{(0)}\) über. Ist also
\[\chi(z) = E[-sz^2-wz]\psi(r_1z, \ldots r_\varrho z),\]
so ist\FA{q-F29-2-3}
\[\chi(z) = e^{pzz_0}M,\text{\Sic{f254}} \tag{3.}\]
wo \(M\) dem absoluten Werthe nach kleiner ist als eine von \(z\) unabhängige Grösse \(G\).

Die Grössen \(v_1, \ldots v_\varrho\) kann man immer so wählen, dass \(\chi(z)\) nicht von \(z\) unabhängig ist. Denn sonst wäre für alle Werthe dieser Grössen \(\chi(z) = \chi(0)\) oder
\[E[-sz^2]\frac{\varphi(v_1+r_1z, \ldots v_\varrho+r_\varrho z)}{\varphi(v_1, \ldots v_\varrho)} = E[zw].\]
Die linke Seite dieser Gleichung ist eine im Endlichen überall meromorphe Function der \(\varrho\) complexen Variabeln \(v_\lambda\). Auf der rechten Seite ist \(w\) eine lineare Function der Veränderlichen \(v_\lambda\) und \(v_\lambda^{(0)}\). Aus dieser Gleichung würde daher zunächst folgen, dass \(w\) die Grössen \(v_\lambda^{(0)}\) nicht enthält, sondern eine lineare Function der Variabeln \(v_\lambda\) allein ist, \(w = t+\sum s_\lambda v_\lambda\). Dann müsste aber der Gleichung
\[\varphi(v_1+r_1z, \ldots v_\varrho+r_\varrho z) = E[tz+sz^2+z\sum s_\lambda v_\lambda]\varphi(v_1, \ldots v_\varrho)\]
zufolge die Function \(\varphi\) die Periode \(r_\lambda z\) haben, also, da \(r_1, \ldots r_\varrho\) nicht sämmtlich verschwinden und \(z\) willkürlich ist, unendlich kleine Perioden besitzen, wider die Voraussetzung.

Nach einem bekannten Satze der Functionentheorie kann eine Function, die im Endlichen überall holomorph und keine Constante ist, nicht für alle \NFolio{F29}{21}endlichen Werthe der Variabeln unterhalb einer bestimmten endlichen Grenze liegen\Fn{Herr \emph{Weierstrass} hat in seinen Vorlesungen diesen Satz in ähnlicher Art angewendet, um die Bedingungen der Convergenz der Thetareihen abzuleiten.}. Mit Hülfe desselben ergiebt sich aus der Gleichung \Go{de-q-F29-2-3}{(3.)}, dass \(p\) positiv ist. Denn wäre \(p\) negativ oder Null, so würde, da \(zz^{(0)}\) positiv ist, der absolute Werth der Function \(\chi(z)\) für alle endlichen Werthe von \(z\) unter der Grenze \(G\) liegen. Daraus folgt:

\emph{B. Genügen die \(\sigma\) complexen Variabeln \(x_\alpha\) den \(\varrho\) linearen Gleichungen}\FA{q-F29-2-1b}
\[\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha = 0 \qquad (\lambda = 1, \ldots \varrho), \tag{1.}\]
\emph{so ist der Ausdruck}\FA{q-F29-2-4}
\[i\sum\limits_{\alpha,\beta} k_{\alpha\beta}x_\alpha^{(0)}x_\beta \tag{4.}\]
\emph{beständig positiv und verschwindet nur, wenn jene Variabeln sämmtlich Null sind.}

Für den oben ausgeschlossenen Fall nämlich, wo die Gleichungen \Go{de-q-F29-2-1b}{(1.)} nur durch die Werthe \(x_\alpha = 0\) befriedigt werden können, ist dieser Satz selbstverständlich.

Mit einer geringen Abänderung lässt sich die obige Deduction auch auf den Fall anwenden, wo die Perioden \(a_{\lambda\alpha}\) nicht unabhängig sind, und führt zu dem allgemeineren Resultate:

\emph{B*. Genügen die \(\sigma\) complexen Variabeln \(x_\alpha\) den \(\varrho\) linearen Gleichungen}
\[\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha = 0 \qquad (\lambda = 1, \ldots \varrho),\]
\emph{so ist der Ausdruck \(i\sum k_{\alpha\beta}x_\alpha^{(0)}x_\beta\) beständig positiv und verschwindet nur für solche Werthe jener Variabeln, welche zugleich die \(\varrho\) linearen Gleichungen}
\[\sum\limits_{\alpha} a_{\lambda\alpha}^{(0)}x_\alpha = 0\]
\emph{befriedigen.}

Die gemeinschaftlichen Lösungen dieser \(2\varrho\) linearen Gleichungen sind, wie leicht zu sehen, lineare Combinationen der rationalen Lösungen der Gleichungen \Go{de-q-F29-2-1b}{(1.)}.

\Head{\SecMark{F29-s3}{§ 3. Folgerungen aus den Bedingungen A. und B}§ 3. Folgerungen aus den Bedingungen \emph{A.} und \emph{B.}}
Damit die Grössen \(a_{\lambda\alpha}\), \(b_{\lambda\alpha}\) die Perioden einer Function \(\varphi(u_1, \ldots u_\varrho)\) sein können, müssen sie den Gleichungen \emph{A.} und den Ungleichheiten \emph{B.} genügen. In diesen Bedingungen ist die in Satz I. ausgesprochene Eigenschaft bereits enthalten. Da\FA{q-F29-3-1}
\[i\sum\limits_{\alpha,\beta} k_{\alpha\beta}x_\alpha^{(0)}x_\beta = i\sum\limits_{\lambda}[(\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha^{(0)})(\sum\limits_{\beta} b_{\lambda\beta}x_\beta)-(\sum\limits_{\beta} a_{\lambda\beta}x_\beta)(\sum\limits_{\alpha} b_{\lambda\alpha}x_\alpha^{(0)})] \tag{1.}\] \NFolio{F29}{22}ist, so ist unter den Bedingungen\FA{q-F29-3-2}
\[\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha = 0 \tag{2.}\]
der Ausdruck\FA{q-F29-3-3}
\[i\sum\limits_{\alpha,\beta} k_{\alpha\beta}x_\alpha^{(0)}x_\beta = i\sum\limits_{\lambda}(\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha^{(0)})(\sum\limits_{\beta} b_{\lambda\beta}x_\beta). \tag{3.}\]
Wären nun in dem Systeme
\[a_{1\alpha}, \ldots a_{\varrho\alpha}, a_{1\alpha}^{(0)}, \ldots a_{\varrho\alpha}^{(0)} \qquad (\alpha = 1, \ldots \sigma) \tag{4.}\]
die Determinanten \(\sigma\)\textsuperscript{ten} Grades alle Null, so könnte man \(\sigma\) Grössen \(x_\alpha\) finden, die nicht sämmtlich Null sind und den \(2\varrho\) Gleichungen
\[\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha = 0, \quad \sum\limits_{\alpha} a_{\lambda\alpha}^{(0)}x_\alpha = 0\]
genügen. Daher wäre auch \(\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha^{(0)} = 0\), und mithin würde der Ausdruck \Go{de-q-F29-3-3}{(3.)} verschwinden. Dies widerspricht aber dem Satze \emph{B.} Daraus folgt noch, dass \(\sigma\) den Ungleichheiten \emph{B.} genügende Perioden nothwendig unabhängig sein müssen.

Ich entwickle nun einige weitere Sätze, die sich aus den Bedingungen \emph{A.} und \emph{B.} ergeben:

II. \emph{In dem System von \(\sigma\) Zeilen und \(2\varrho\) Colonnen}
\[a_{1\alpha}, \ldots a_{\varrho\alpha}, b_{1\alpha}, \ldots b_{\varrho\alpha} \qquad (\alpha = 1, \ldots \sigma) \tag{5.}\]
\emph{sind die Determinanten \(\sigma\)\textsuperscript{ten} Grades nicht alle Null.}

Denn sonst könnte man den \(2\varrho\) linearen Gleichungen
\[\sum\limits_{\beta} a_{\lambda\beta}x_\beta = 0, \quad \sum\limits_{\beta} b_{\lambda\beta}x_\beta = 0\]
durch \(\sigma\) Grössen \(x_\beta\) genügen, die nicht alle Null sind, und mithin würde der Ausdruck \Go{de-q-F29-3-1}{(1.)} verschwinden.

Mit Hülfe dieses Satzes kann man leicht einsehen, wesshalb sich für die Parameter \(c_\alpha\) keine Bedingungen ergeben. Sind nämlich \(g_\lambda\), \(h_\lambda\) Constanten, so hat die Function \(E[\sum g_\lambda u_\lambda]\varphi(h_1+u_1, \ldots h_\varrho+u_\varrho)\) die nämlichen Perioden wie \(\varphi\), dagegen die Parameter \(c'_\alpha = c_\alpha+\sum\limits_{\lambda}(a_{\lambda\alpha}g_\lambda+b_{\lambda\alpha}h_\lambda)\). Nach Satz II. kann man daher den Grössen \(g_\lambda\), \(h_\lambda\) solche Werthe ertheilen, dass die Parameter \(c'_\alpha\) beliebig gegebene Werthe erhalten.

III. \emph{Ist der Rang}\Fn{Vgl. dieses Journal, Bd. 86, S. 148.} \emph{des Systems}
\[a_{\lambda\alpha} \qquad (\lambda = 1, \ldots \varrho; \alpha = 1, \ldots \sigma)\]
\emph{gleich \(\nu\), und der des alternirenden Systems}
\[k_{\alpha\beta} \qquad (\alpha, \beta = 1, \ldots \sigma)\]
\emph{gleich \(2\varkappa\), so ist}
\[\varkappa+\nu \geq \sigma. \tag{6.}\]

\NFolio{F29}{23}Die linearen Formen
\[P_\lambda = \sum\limits_{\alpha} a_{\lambda\alpha} p_\alpha, \quad Q_\lambda = \sum\limits_{\alpha} a^{(0)}_{\lambda\alpha} q_\alpha, \quad R_\beta = \sum\limits_{\alpha} k_{\alpha\beta} r_\alpha, \quad S_\beta = p_\beta + q_\beta + r_\beta\]
können nicht sämmtlich verschwinden, ohne dass die Variabeln \(p_\alpha\), \(q_\alpha\), \(r_\alpha\) alle Null sind. Denn da
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta} p_\alpha q^{(0)}_\beta = \sum\limits_{\lambda} [(\sum\limits_{\alpha} a_{\lambda\alpha} p_\alpha)(\sum\limits_{\beta} b_{\lambda\beta} q^{(0)}_\beta) - (\sum\limits_{\beta} a_{\lambda\beta} q^{(0)}_\beta)(\sum\limits_{\alpha} b_{\lambda\alpha} p_\alpha)]\]
ist, so ist, wenn \(P_\lambda = 0\) und \(Q^{(0)}_\lambda = 0\) ist, auch
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta} p_\alpha q^{(0)}_\beta = 0.\]
Multiplicirt man daher die aus \(R_\beta = 0\) und \(S_\beta = 0\) folgende Gleichung
\[\sum\limits_{\alpha} k_{\alpha\beta} (p_\alpha + q_\alpha) = 0\]
mit \(q^{(0)}_\beta\) und summirt nach \(\beta\), so erhält man
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta} q_\alpha q^{(0)}_\beta = 0.\]

Aus dieser Relation und den Gleichungen \(Q^{(0)}_\lambda = 0\) folgt aber nach \emph{B.}, dass die Grössen \(q_\alpha\) sämmtlich verschwinden. Ebenso beweist man, dass auch die Grössen \(p_\alpha\) alle Null sind. Den Gleichungen \(S_\alpha = 0\) zufolge verschwinden daher auch die Grössen \(r_\alpha\).

Mithin ist die Anzahl der unabhängigen unter jenen linearen Formen der Anzahl der Variabeln \(3\sigma\) gleich. Nach den gemachten Annahmen sind von den Formen \(P_\lambda\) und \(Q_\lambda\) je \(\nu\) und von den Formen \(R_\lambda\)\Sic{f255} \(2\varkappa\) unabhängig (dass der Rang eines alternirenden Systems stets eine gerade Zahl ist, habe ich dieses Journal, Bd. 82, S. 242 gezeigt); ferner sind die \(\sigma\) Formen \(S_\beta\) unter einander unabhängig. Daher ist
\[2\nu + 2\varkappa + \sigma \geq 3\sigma \quad \text{oder} \quad \varkappa + \nu \geq \sigma.\]

Da \(\nu \leq \varrho\) und \(2\varkappa \leq \sigma\) ist, so folgt daraus
\[\varkappa \geq (\sigma - \varrho), \qquad \nu \geq \frac{1}{2}\sigma. \tag{7.}\]

IV. \emph{In dem System \(k_{\alpha\beta}\) sind die Determinanten \(2(\sigma - \varrho)\)\textsuperscript{ten} Grades nicht alle Null. In dem System \(a_{\lambda\alpha}\) sind die Determinanten vom Grade \(\frac{1}{2}\sigma\) oder \(\frac{1}{2}(\sigma + 1)\) nicht alle Null.}

Es wird sich zeigen, dass die Zahlen \(k_{\alpha\beta}\), an und für sich betrachtet, einer weiteren Einschränkung nicht unterliegen.

Ist \(\varkappa = 0\), so ist \(\nu \geq \sigma\). Da aber das System \(a_{\lambda\alpha}\) nur aus \(\sigma\) Colonnen besteht, so kann nicht \(\nu > \sigma\) sein. Mithin ist \(\nu = \sigma\) und folglich \(\sigma \leq \varrho\).

V. \emph{Sind für eine Function mit \(\sigma\) unabhängigen Perioden die Zahlen \(k_{\alpha\beta}\) sämmtlich Null, so können in dem System}
\[a_{\lambda\alpha} \qquad (\lambda = 1, \ldots \varrho;\ \alpha = 1, \ldots \sigma)\]
\emph{die Determinanten \(\sigma\)\textsuperscript{ten} Grades nicht alle verschwinden, und mithin ist \(\sigma \leq \varrho\).}

\NFolio{F29}{24}Dies kann man auch leicht direct einsehen. Wäre nämlich \(\nu < \sigma\), so könnte man \(\sigma\) Grössen \(x_\alpha\) finden, die nicht alle Null sind und den Gleichungen \Go{de-q-F29-3-2}{(2.)} genügen. Für diese müsste also der Ausdruck \Go{de-q-F29-3-1}{(1.)} einen von Null verschiedenen positiven Werth haben, während er nach der Annahme Null ist. Da ferner das System \(a_{\lambda\alpha}\) nur aus \(\varrho\) Colonnen\Sic{f256} besteht, so kann nur, wenn \(\sigma \leq \varrho\) ist, eine Determinante \(\sigma\)\textsuperscript{ten} Grades aus seinen Elementen von Null verschieden sein. Speciell ergiebt sich für \(\sigma = \varrho\) die Folgerung, dass die Determinante \(\varrho\)\textsuperscript{ten} Grades \(|a_{\lambda\alpha}|\) von Null verschieden ist. Ein Corollar des obigen Satzes ist das folgende Theorem, in welchem das Wort Periode in dem gewöhnlichen Sinne genommen ist (\(\varphi(u_1 + a_1,\penalty300  \ldots u_\varrho + a_\varrho) = \varphi(u_1,\penalty300  \ldots u_\varrho)\)):

VI. \emph{Eine Function von \(\varrho\) Variabeln, die im Endlichen überall holomorph ist, und keine unendlich kleinen Perioden hat, kann nicht mehr als \(\varrho\) unabhängige Perioden besitzen, und in jedem System von \(\sigma\) unabhängigen Perioden einer solchen Function sind die Determinanten \(\sigma\)\textsuperscript{ten} Grades nicht sämmtlich Null.}

\Head{\SecMark{F29-s4}{§ 4. Construction der Periodensysteme}§ 4. Construction der Periodensysteme.}
Ich gehe nun dazu über zu zeigen, wie man alle Systeme von Grössen\FA{q-F29-4-1}
\[a_{\lambda\alpha}, \quad b_{\lambda\alpha} \qquad (\lambda = 1, \ldots \varrho;\ \alpha = 1, \ldots \sigma) \tag{1.}\]
finden kann, welche die Bedingungen \emph{A.} und \emph{B.} befriedigen.

Sei \Go{de-q-F29-4-1}{(1.)} ein gegebenes System dieser Art. Ist \(\sigma < 2\varrho\), so seien \(k_{\alpha,\sigma+1}\) \((\alpha = 1, \ldots \sigma)\) \(\sigma\) ganze Zahlen, die nur der Einschränkung unterliegen, dass in dem alternirenden System \(k_{\gamma\delta}\) \((\gamma,\penalty300  \delta = 1,\penalty300  \ldots \sigma + 1)\) die Determinanten \(2(\sigma + 1 - \varrho)\)\textsuperscript{ten} Grades nicht sämmtlich verschwinden. (Vgl. Satz IV). Dann kann man, wie ich jetzt zeigen will, stets \(2\varrho\) Grössen \(a_{\lambda,\sigma+1}\), \(b_{\lambda,\sigma+1}\) finden, welche den Gleichungen\FA{q-F29-4-2}
\[\sum\limits_{\lambda} (a_{\lambda\alpha} b_{\lambda,\sigma+1} - a_{\lambda,\sigma+1} b_{\lambda\alpha}) = k_{\alpha,\sigma+1} \tag{2.}\]
genügen und die Ungleichheiten \emph{B.} befriedigen, falls man in denselben \(\sigma\) durch \(\sigma + 1\) ersetzt.

Zunächst kann man die Zahlen \(k_{\alpha,\sigma+1}\) stets so wählen, wie oben gefordert wurde. Da nämlich der Rang \(\tau\) des alternirenden Systems \(k_{\alpha\beta}\) \((\alpha,\penalty300  \beta = 1,\penalty300  \ldots \sigma)\) stets eine gerade Zahl ist, so ist er, wenn er \(> 2(\sigma - \varrho)\) ist, mindestens \(2(\sigma + 1 - \varrho)\), und daher kann man jene \(\sigma\) Zahlen ganz beliebig annehmen. Ist aber \(\tau = 2(\sigma - \varrho)\), so können in jenem System die \emph{Hauptdeterminanten} \NFolio{F29}{25}\(\tau\)\textsuperscript{ten} Grades nicht sämmtlich verschwinden (dieses Journal Bd. 82, S. 242). Sei etwa \(|k_{\alpha\beta}|\) \((\alpha,\penalty300  \beta = 1,\penalty300  \ldots \tau)\) von Null verschieden. Setzt man dann \(k_{\sigma,\sigma+1} = 1\) und sonst \(k_{\alpha,\sigma+1} = 0\), so ist die Determinante \((\tau + 2)\)\textsuperscript{ten} Grades
\[\begin{vmatrix} k_{11} & \ldots & k_{1\tau} & k_{1\sigma} & k_{1,\sigma+1} \\ \dots & \dots & \dots & \dots & \dots \\ k_{\tau 1} & \ldots & k_{\tau\tau} & k_{\tau\sigma} & k_{\tau,\sigma+1} \\ k_{\sigma 1} & \ldots & k_{\sigma\tau} & k_{\sigma\sigma} & k_{\sigma,\sigma+1} \\ k_{\sigma+1,1} & \ldots & k_{\sigma+1,\tau} & k_{\sigma+1,\sigma} & k_{\sigma+1,\sigma+1} \end{vmatrix} = \begin{vmatrix} k_{11} & \ldots & k_{1\tau} & k_{1\sigma} & 0 \\ \dots & \dots & \dots & \dots & \dots \\ k_{\tau 1} & \ldots & k_{\tau\tau} & k_{\tau\sigma} & 0 \\ k_{\sigma 1} & \ldots & k_{\sigma\tau} & k_{\sigma\sigma} & 1 \\ 0 & \ldots & 0 & -1 & 0 \end{vmatrix} = \begin{vmatrix} k_{11} & \ldots & k_{1\tau} \\ \dots & \dots & \dots \\ k_{\tau 1} & \ldots & k_{\tau\tau} \end{vmatrix}\]
von Null verschieden.

Im Folgenden möge sich der Index \(\lambda\) von 1 bis \(\varrho\), die Indices \(\alpha\), \(\beta\) von 1 bis \(\sigma\) und die Indices \(\gamma\), \(\delta\) von 1 bis \(\sigma + 1\) bewegen. Sei ferner \(\nu\) der Rang des Systems \(a_{\lambda\alpha}\) und \(2\varkappa\) der des Systems \(k_{\gamma\delta}\). Ich werde zwei Methoden entwickeln, die Grössen \(a_{\lambda,\sigma+1}\), \(b_{\lambda,\sigma+1}\) zu bestimmen, von denen die erste immer anwendbar ist, wenn \(\nu < \varrho\) ist, die zweite, wenn \(\varkappa > \sigma - \nu\) ist. Ist \(\nu = \varrho\), so ist nach der Festsetzung, die ich über die Zahlen \(k_{\alpha,\sigma+1}\) getroffen habe, \(\varkappa > \sigma - \nu\), und daher ist in diesem Falle immer die zweite Methode anwendbar, und nur diese. Ist \(\nu < \varrho\) und \(\varkappa > \sigma - \nu\), so können beide Methoden gebraucht werden, ist aber \(\nu < \varrho\) und \(\varkappa = \sigma - \nu\), nur die erste. (Nach Satz III. kann nicht \(\varkappa < \sigma - \nu\) sein.)

I. Ist \(\nu < \varrho\), so kann man eine Lösung der Gleichungen \Go{de-q-F29-4-2}{(2.)} finden, für welche der Rang des Systems \(a_{\lambda\gamma}\) gleich \(\nu + 1\) ist. Damit derselbe nämlich gleich \(\nu\) sei, ist nothwendig und hinreichend, dass jede Lösung der \(\sigma\) Gleichungen\FA{q-F29-4-3}
\[\sum\limits_{\lambda} a_{\lambda\alpha} w_\lambda = 0 \tag{3.}\]
auch der Gleichung \(\sum\limits_{\lambda} a_{\lambda,\sigma+1} w_\lambda = 0\) genügt. Wäre dies für jede Lösung \(a_{\lambda,\sigma+1}\), \(b_{\lambda,\sigma+1}\) der (nach Satz II. unabhängigen) Gleichungen \Go{de-q-F29-4-2}{(2.)} der Fall, so würde, wenn \(w_\lambda = b_\lambda\) irgend eine Lösung der Gleichungen \Go{de-q-F29-4-3}{(3.)} ist, die Gleichung \(W \equiv \sum\limits_{\lambda} b_\lambda u_\lambda = 0\) eine Folge der Gleichungen
\[W_\alpha \equiv \sum\limits_{\lambda} (b_{\lambda\alpha} u_\lambda - a_{\lambda\alpha} v_\lambda) + k_{\alpha,\sigma+1} = 0\]
sein, und daher wäre \(W\) eine lineare Combination der Functionen \(W_\alpha\),
\[W \equiv \sum p_\beta W_\beta,\]
es wäre also\FA{q-F29-4-4}
\[\sum\limits_{\beta} a_{\lambda\beta} p_\beta = 0, \tag{4.}\]
\[\FA{q-F29-4-5}\mathopen{}\sum\limits_{\beta} b_{\lambda\beta} p_\beta = b_\lambda. \tag{5.}\] \NFolio{F29}{26}Daher wäre
\[\sum\limits_{\beta} k_{\alpha\beta} p_\beta = \sum\limits_{\lambda} [a_{\lambda\alpha} (\sum\limits_{\beta} b_{\lambda\beta} p_\beta) - b_{\lambda\alpha} (\sum\limits_{\beta} a_{\lambda\beta} p_\beta)] = \sum\limits_{\lambda} a_{\lambda\alpha} b_\lambda = 0\]
und mithin auch\FA{q-F29-4-6}
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta} p^{(0)}_\alpha p_\beta = 0. \tag{6.}\]
Nach Satz \emph{B.} können die Gleichungen \Go{de-q-F29-4-4}{(4.)} und \Go{de-q-F29-4-6}{(6.)} aber nur bestehen, wenn die Grössen \(p_\beta\) sämmtlich verschwinden. Dann würden aber nach \Go{de-q-F29-4-5}{(5.)} auch die Grössen \(b_\lambda\) alle Null sein. Ist aber \(\nu < \varrho\), so kann man den Gleichungen \Go{de-q-F29-4-3}{(3.)} durch Werthe genügen, die nicht sämmtlich verschwinden.

Ist nun der Rang des Systems \(a_{\lambda\gamma}\) um 1 grösser als der des Systems \(a_{\lambda\alpha}\), so ist in jeder Lösung der Gleichungen\FA{q-F29-4-7}
\[\sum\limits_{\gamma} a_{\lambda\gamma} x_\gamma = 0 \tag{7.}\]
\(x_{\sigma+1} = 0\). Da nach der Voraussetzung für jede Lösung der Gleichungen \(\sum\limits_{\alpha} a_{\lambda\alpha} x_\alpha = 0\) der Ausdruck \(i \sum\limits_{\alpha,\beta} k_{\alpha\beta} x^{(0)}_\alpha x_\beta\) positiv ist, so ist auch für jede Lösung der Gleichungen \Go{de-q-F29-4-7}{(7.)} der Ausdruck\FA{q-F29-4-8}
\[i \sum\limits_{\gamma,\delta} k_{\gamma\delta} x^{(0)}_\gamma x_\delta \tag{8.}\]
positiv.

II. Ist \(\varkappa > \sigma - \nu\), so kann man eine Lösung der \(2\sigma\) Gleichungen\FA{q-F29-4-9}
\[\sum\limits_{\gamma} k_{\alpha\gamma} x_\gamma + \sum\limits_{\lambda} a_{\lambda\alpha} y_\lambda = 0, \quad \sum\limits_{\gamma} k_{\alpha\gamma} x_\gamma + \sum\limits_{\lambda} a^{(0)}_{\lambda\alpha} z_\lambda = 0 \tag{9.}\]
finden, in der \(x_{\sigma+1} = -1\) ist, und für welche der Ausdruck \Go{de-q-F29-4-8}{(8.)} positiv ist.

1. Die \(2\sigma\) linearen Formen
\[Y_\alpha \equiv \sum\limits_{\beta} k_{\alpha\beta} x_\beta + \sum\limits_{\lambda} a_{\lambda\alpha} y_\lambda, \quad Z_\alpha \equiv \sum\limits_{\beta} k_{\alpha\beta} x_\beta + \sum\limits_{\lambda} a^{(0)}_{\lambda\alpha} z_\lambda\]
der \(\sigma + 2\varrho\) Variabeln \(x_\beta\), \(y_\lambda\), \(z_\lambda\) sind von einander unabhängig. Denn ist \(\sum\limits_{\alpha} (p_\alpha Y_\alpha + q_\alpha Z_\alpha) \equiv 0\), so ist
\[\sum\limits_{\alpha} k_{\alpha\beta} (p_\alpha + q_\alpha) = 0, \quad \sum\limits_{\alpha} a_{\lambda\alpha} p_\alpha = 0, \quad \sum\limits_{\alpha} a^{(0)}_{\lambda\alpha} q_\alpha = 0.\]
Nach dem Beweise des Satzes III. \Go{de-F29-s3}{§ 3} folgt daraus, dass die Grössen \(p_\alpha\), \(q_\alpha\) sämmtlich verschwinden. Daher sind die \(2\sigma\) Gleichungen \Go{de-q-F29-4-9}{(9.)} unabhängig und haben Lösungen, in denen \(x_{\sigma+1}\) von Null verschieden ist.

2. Der Ausdruck \Go{de-q-F29-4-8}{(8.)} kann nicht für alle Lösungen der Gleichungen \Go{de-q-F29-4-9}{(9.)} verschwinden. Im entgegengesetzten Falle seien nämlich \(x_\gamma\), \(y_\lambda\), \(z_\lambda\) und \(u_\gamma\), \(v_\lambda\), \(w_\lambda\) zwei ihrer Lösungen, sei also
\[V_\alpha \equiv \sum\limits_{\gamma} k_{\alpha\gamma} u_\gamma + \sum\limits_{\lambda} a_{\lambda\alpha} v_\lambda = 0, \quad W_\alpha \equiv \sum\limits_{\gamma} k_{\alpha\gamma} u_\gamma + \sum\limits_{\lambda} a^{(0)}_{\lambda\alpha} w_\lambda = 0.\]
Dann ist, falls \(r\) eine willkürliche Grösse ist, auch \(x_\gamma + r u_\gamma\), \(y_\lambda + r v_\lambda\), \(z_\lambda + r w_\lambda\) \NFolio{F29}{27}eine Lösung derselben. Nach der gemachten Voraussetzung ist daher
\[\sum\limits_{\gamma,\delta} k_{\delta\gamma}(x^{(0)}_\delta+r^{(0)}u^{(0)}_\delta)(x_\gamma+ru_\gamma) = 0\]
und mithin auch
\[U \equiv \sum\limits_{\gamma,\delta} k_{\delta\gamma}x^{(0)}_\delta u_\gamma = 0.\]
Ist \(x_\gamma\), \(y_\lambda\), \(z_\lambda\) eine bestimmte Lösung der Gleichungen \Go{de-q-F29-4-9}{(9.)}, so verschwindet folglich die lineare Function \(U\) der Variabeln \(u_\gamma\), \(v_\lambda\), \(w_\lambda\) für alle Werthe, für welche die \(2\sigma\) linearen Functionen \(V_\alpha\), \(W_\alpha\) Null sind, und mithin ist \(U\) eine lineare Combination dieser Functionen
\[U \equiv \sum(p_\alpha V_\alpha+q_\alpha W_\alpha).\]
Zu jeder Lösung \(x_\gamma\), \(y_\lambda\), \(z_\lambda\) der Gleichungen \Go{de-q-F29-4-9}{(9.)} lassen sich also \(2\sigma\) Grössen \(p_\alpha\), \(q_\alpha\) so bestimmen, dass die Gleichungen bestehen\FA{q-F29-4-10}
\[\sum\limits_{\delta} k_{\delta\gamma}x^{(0)}_\delta = \sum\limits_{\alpha} k_{\alpha\gamma}(p_\alpha+q_\alpha), \tag{10.}\]
\[\FA{q-F29-4-11}\mathopen{}\sum\limits_{\alpha} a_{\lambda\alpha}p_\alpha = 0, \tag{11.}\]
\[\FA{q-F29-4-12}\mathopen{}\sum\limits_{\alpha} a^{(0)}_{\lambda\alpha}q_\alpha = 0 \quad \text{oder} \quad \sum\limits_{\alpha} a_{\lambda\alpha}q^{(0)}_\alpha = 0. \tag{12.}\]

Multiplicirt man die zweite Gleichung \Go{de-q-F29-4-9}{(9.)} mit \(q_\alpha\) und summirt nach \(\alpha\), so erhält man den Relationen \Go{de-q-F29-4-12}{(12.)} zufolge
\[\sum\limits_{\alpha,\gamma} k_{\alpha\gamma}x_\gamma q_\alpha = 0 \quad \text{oder} \quad \sum\limits_{\beta,\delta} k_{\delta\beta}x^{(0)}_\delta q^{(0)}_\beta = 0.\]

Wie im Beweise des Satzes III. \Go{de-F29-s3}{§ 3} ergiebt sich ferner aus den Gleichungen \Go{de-q-F29-4-11}{(11.)} und \Go{de-q-F29-4-12}{(12.)}
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta}p_\alpha q^{(0)}_\beta = 0.\]
Betrachtet man daher die ersten \(\sigma\) Gleichungen \Go{de-q-F29-4-10}{(10.)}
\[\sum\limits_{\delta} k_{\delta\beta}x^{(0)}_\delta = \sum\limits_{\alpha} k_{\alpha\beta}(p_\alpha+q_\alpha),\]
multiplicirt die \(\beta\)\textsuperscript{te} mit \(q^{(0)}_\beta\) und addirt, so erhält man
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta}q_\alpha q^{(0)}_\beta = 0.\]
Daraus folgt, wie oben, dass die Grössen \(q_\alpha\) sämmtlich Null sind. Ebenso zeigt man, dass die Grössen \(p_\alpha\) alle verschwinden. Folglich reduciren sich die Gleichungen \Go{de-q-F29-4-10}{(10.)} auf \(\sum\limits_{\delta} k_{\delta\gamma}x^{(0)}_\delta = 0\) oder\FA{q-F29-4-13}
\[\sum\limits_{\gamma} k_{\delta\gamma}x_\gamma = 0, \tag{13.}\]
und daher ist nach \Go{de-q-F29-4-9}{(9.)} auch\FA{q-F29-4-14}
\[\sum\limits_{\lambda} a_{\lambda\alpha}y_\lambda = 0, \quad \sum\limits_{\lambda} a^{(0)}_{\lambda\alpha}z_\lambda = 0. \tag{14.}\] \NFolio{F29}{28}Unter den Gleichungen \Go{de-q-F29-4-13}{(13.)} und \Go{de-q-F29-4-14}{(14.)} sind \(2\varkappa+2\nu\) von einander unabhängig. Da dieselben eine Folge der \(2\sigma\) unabhängigen Gleichungen \Go{de-q-F29-4-9}{(9.)} sind, so ist \(2\varkappa+2\nu \leq 2\sigma\) oder \(\varkappa \leq \sigma-\nu\), wider die oben gemachte Voraussetzung.

3. Die Gleichungen \Go{de-q-F29-4-9}{(9.)} haben nach 1. Lösungen\FA{q-F29-4-15}
\[x_\gamma = a_\gamma, \quad y_\lambda = b_\lambda, \quad z_\lambda = c_\lambda, \tag{15.}\]
in denen \(a_{\sigma+1}\) von Null verschieden ist, und nach 2. Lösungen \(x_\gamma = A_\gamma\), \(y_\lambda = B_\lambda\), \(z_\lambda = C_\lambda\), für welche der Ausdruck \Go{de-q-F29-4-8}{(8.)} nicht verschwindet. Sie haben auch Lösungen, die beide Eigenschaften in sich vereinigen. Denn wenn dies bei keiner der beiden obigen stattfindet und \(r\) eine unbestimmte Grösse ist, so tritt dieser Fall, wie leicht zu sehen, bei der Lösung
\[x_\gamma = a_\gamma+rA_\gamma, \quad y_\lambda = b_\lambda+rB_\lambda, \quad z_\lambda = c_\lambda+rC_\lambda\]
ein. Nehmen wir nun an, dass die Lösung \Go{de-q-F29-4-15}{(15.)} den beiden aufgestellten Forderungen genügt, so genügt ihnen auch, falls \(s\) eine von Null verschiedene Grösse ist, die Lösung \(x_\gamma = sa_\gamma\), \(y_\lambda = sb_\lambda\), \(z_\lambda = sc_\lambda\). Wir können daher weiter voraussetzen, dass \(a_{\sigma+1} = -1\) ist. Ist aber\FA{q-F29-4-16}
\[\sum\limits_{\gamma} k_{\alpha\gamma}a_\gamma + \sum\limits_{\lambda} a_{\lambda\alpha}b_\lambda = 0, \quad \sum\limits_{\gamma} k_{\alpha\gamma}a_\gamma + \sum\limits_{\lambda} a^{(0)}_{\lambda\alpha}c_\lambda = 0, \tag{16.}\]
so ist auch
\[\sum\limits_{\gamma} k_{\alpha\gamma}a^{(0)}_\gamma + \sum\limits_{\lambda} a_{\lambda\alpha}c^{(0)}_\lambda = 0, \quad \sum\limits_{\gamma} k_{\alpha\gamma}a^{(0)}_\gamma + \sum\limits_{\lambda} a^{(0)}_{\lambda\alpha}b^{(0)}_\lambda = 0;\]
es ist also auch \(x_\gamma = a^{(0)}_\gamma\), \(y_\lambda = c^{(0)}_\lambda\), \(z_\lambda = b^{(0)}_\lambda\) eine Lösung der Gleichungen \Go{de-q-F29-4-9}{(9.)}, welche die nämlichen Eigenschaften hat, wie die Lösung \Go{de-q-F29-4-15}{(15.)}. Da nun \(k_{\gamma\delta} = -k_{\delta\gamma}\) ist, so ist \(i\sum\limits_{\gamma,\delta} k_{\gamma\delta}a^{(0)}_\gamma a_\delta = -i\sum\limits_{\gamma,\delta} k_{\gamma\delta}a_\gamma a^{(0)}_\delta\), und mithin ist der Ausdruck \Go{de-q-F29-4-8}{(8.)} für die eine jener beiden Lösungen positiv.

4. Damit ist die Existenz eines Systems von Grössen \Go{de-q-F29-4-15}{(15.)} dargethan, welche den Gleichungen \Go{de-q-F29-4-16}{(16.)} genügen, von denen \(a_{\sigma+1} = -1\) ist, und für welche \(i\sum\limits_{\gamma,\delta} k_{\gamma\delta}a^{(0)}_\gamma a_\delta\) positiv ist. Ich setze nun\FA{q-F29-4-17}
\[a_{\lambda,\sigma+1} = \sum\limits_{\beta} a_{\lambda\beta}a_\beta, \quad b_{\lambda,\sigma+1} = \sum\limits_{\beta} b_{\lambda\beta}a_\beta+b_\lambda. \tag{17.}\]

Dann ist
\[\sum\limits_{\lambda}(a_{\lambda\alpha}b_{\lambda,\sigma+1}-b_{\lambda\alpha}a_{\lambda,\sigma+1}) = \sum\limits_{\lambda,\beta}[a_{\lambda\alpha}(b_{\lambda\beta}a_\beta+b_\lambda)-b_{\lambda\alpha}a_{\lambda\beta}a_\beta] = \sum\limits_{\beta} k_{\alpha\beta}a_\beta+\sum\limits_{\lambda} a_{\lambda\alpha}b_\lambda,\]
also nach der ersten Gleichung \Go{de-q-F29-4-16}{(16.)}
\[\sum\limits_{\lambda}(a_{\lambda\alpha}b_{\lambda,\sigma+1}-b_{\lambda\alpha}a_{\lambda,\sigma+1}) = k_{\alpha,\sigma+1}.\]

Ferner ist der Ausdruck \Go{de-q-F29-4-8}{(8.)} für alle Lösungen der Gleichungen \Go{de-q-F29-4-7}{(7.)} positiv. Für diejenigen Lösungen, in denen \(x_{\sigma+1} = 0\) ist, findet dies nach Voraussetzung statt. Der Ausdruck \Go{de-q-F29-4-8}{(8.)} wird ferner für alle Lösungen, in \NFolio{F29}{29}denen \(x_{\sigma+1}\) von Null verschieden ist, positiv sein, wenn er es für diejenigen ist, in denen \(x_{\sigma+1} = -1\) ist. Eine solche ist den Gleichungen \Go{de-q-F29-4-17}{(17.)} zufolge \(x_\gamma = a_\gamma\), wenn \(a_{\sigma+1} = -1\) ist. Die allgemeinste Lösung dieser Art ist daher \(x_\gamma = a_\gamma+u_\gamma\), falls \(u_{\sigma+1} = 0\) ist, und \(u_\alpha\) irgend eine Lösung der Gleichungen \(\sum\limits_{\alpha} a_{\lambda\alpha}u_\alpha = 0\) ist. Für solche Werthe \(u_\alpha\) ist aber \(i\sum\limits_{\alpha,\beta} k_{\alpha\beta}u^{(0)}_\alpha u_\beta\) oder, weil \(u_{\sigma+1} = 0\) ist, \(i\sum\limits_{\gamma,\delta} k_{\gamma\delta}u^{(0)}_\gamma u_\delta\) positiv. Multiplicirt man die zweite Gleichung \Go{de-q-F29-4-16}{(16.)} mit \(u^{(0)}_\alpha\) und summirt nach \(\alpha\), so erhält man \(\sum\limits_{\alpha,\gamma} k_{\alpha\gamma}a_\gamma u^{(0)}_\alpha = 0\), also weil \(u_{\sigma+1} = 0\) ist,
\[\sum\limits_{\gamma,\delta} k_{\gamma\delta}u^{(0)}_\gamma a_\delta = 0 \quad \text{und} \quad \sum\limits_{\gamma,\delta} k_{\gamma\delta}a^{(0)}_\gamma u_\delta = 0\]
und mithin
\[i\sum\limits_{\gamma,\delta} k_{\gamma\delta}x^{(0)}_\gamma x_\delta = i\sum k_{\gamma\delta}(a^{(0)}_\gamma+u^{(0)}_\gamma)(a_\delta+u_\delta) = i\sum k_{\gamma\delta}a^{(0)}_\gamma a_\delta+i\sum k_{\gamma\delta}u^{(0)}_\gamma u_\delta.\]

Als Summe von zwei positiven Grössen, deren erste nicht Null ist, ist dieser Ausdruck daher positiv und von Null verschieden.

Während das System von \(\sigma+1\) Perioden \(a_{\lambda\gamma}\), zu welchem das System von \(\sigma\) Perioden \(a_{\lambda\alpha}\) ergänzt ist, bei Anwendung der Methode I. vom Range \(\nu+1\) ist, ist es nach \Go{de-q-F29-4-17}{(17.)} bei Anwendung der Methode II. vom Range \(\nu\). Durch wiederholte Benutzung der entwickelten Regeln kann man irgend ein gegebenes System von Grössen \Go{de-q-F29-4-1}{(1.)}, das die Bedingungen \emph{A.} und \emph{B.} erfüllt, zu einem System von \(2\varrho\) Perioden\FA{q-F29-4-18}
\[a_{\lambda\alpha}, \quad b_{\lambda\alpha} \qquad (\lambda = 1, \ldots \varrho; \; \alpha = 1, \ldots 2\varrho) \tag{18.}\]
ergänzen, das diesen Bedingungen genügt, falls in ihnen \(\sigma\) durch \(2\varrho\) ersetzt wird, und, wie die Analyse des Problems zeigt, erhält man auf diese Weise alle Systeme von Grössen, welche die verlangten Eigenschaften haben.

\Head{\SecMark{F29-s5}{§ 5. Die bilineare Form kαβxαx'β}§ 5. Die bilineare Form \(\sum k_{\alpha\beta}x_\alpha x'_\beta\).}
Genügt die Function \(\varphi(u_1, \ldots u_\varrho)\) den Bedingungen \Go{de-q-F29-1-1}{(1.)} \Go{de-F29-s1}{§ 1}, sind \(s_{\varkappa\lambda} = s_{\lambda\varkappa}\), \(r_\lambda\) und \(q\) Constanten und ist
\[E[-\frac{1}{2}\sum\limits_{\varkappa,\lambda} s_{\varkappa\lambda}u_\varkappa u_\lambda-\sum\limits_{\lambda} r_\lambda u_\lambda-q]\varphi(u_1, \ldots u_\varrho) = \psi(u_1, \ldots u_\varrho),\]
so ist
\[\psi(u_1+a_{1\alpha}, \ldots u_\varrho+a_{\varrho\alpha}) = E[c'_\alpha+\sum\limits_{\lambda} b'_{\lambda\alpha}(u_\lambda+\frac{1}{2}a_{\lambda\alpha})]\psi(u_1, \ldots u_\varrho),\]
wo
\[b'_{\lambda\alpha} = b_{\lambda\alpha}-\sum\limits_{\varkappa} s_{\lambda\varkappa}a_{\varkappa\alpha}, \quad c'_\alpha = c_\alpha-\sum\limits_{\lambda} r_\lambda a_{\lambda\alpha} \tag{1.}\]
ist. Daher ist\NFolio{F29}{30}
\[k'_{\alpha\beta} = \sum\limits_{\lambda}(a_{\lambda\alpha}b'_{\lambda\beta}-a_{\lambda\beta}b'_{\lambda\alpha}) = \sum\limits_{\lambda}(a_{\lambda\alpha}b_{\lambda\beta}-a_{\lambda\beta}b_{\lambda\alpha})-\sum\limits_{\varkappa,\lambda}s_{\lambda\varkappa}a_{\lambda\alpha}a_{\varkappa\beta}+\sum\limits_{\varkappa,\lambda}s_{\lambda\varkappa}a_{\varkappa\alpha}a_{\lambda\beta} = k_{\alpha\beta},\]
da die beiden letzten Summen einander gleich sind\Fn{Haben allgemeiner zwei Functionen dieselben Perioden erster Gattung, so hat auch ihr Product dieselben Perioden. Die dieser Function zugehörige bilineare Form ist die Summe der den beiden gegebenen Functionen zugehörigen. Daraus ergiebt sich das obige Resultat mittelst der Bemerkung, dass die einer \emph{Jacobi}schen Function nullter Ordnung zugehörige bilineare Form identisch verschwindet.}.

Geht zweitens \(\varphi(u_1, \ldots u_\varrho)\) durch eine lineare Substitution
\[u_\varkappa = h_\varkappa+\sum\limits_{\lambda}h_{\varkappa\lambda}v_\lambda,\]
wo die Determinante \(\varrho\)\textsuperscript{ten} Grades \(|h_{\varkappa\lambda}|\) von Null verschieden ist, in \(\psi(v_1, \ldots v_\varrho)\) über, so ergiebt sich aus den Gleichungen \Go{de-q-F29-1-1}{(1.)} \Go{de-F29-s1}{§ 1}.
\[\psi(v_1+a'_{1\alpha}, \ldots v_\varrho+a'_{\varrho\alpha}) = E[c'_\alpha+\sum\limits_{\lambda}b'_{\lambda\alpha}(v_\lambda+\frac{1}{2}a'_{\lambda\alpha})]\psi(v_1, \ldots v_\varrho),\]
falls
\[a_{\varkappa\alpha} = \sum\limits_{\lambda}h_{\varkappa\lambda}a'_{\lambda\alpha}, \quad b'_{\varkappa\alpha} = \sum\limits_{\lambda}h_{\lambda\varkappa}b_{\lambda\alpha}, \quad c'_\alpha = c_\alpha+\sum\limits_{\lambda}h_\lambda b_{\lambda\alpha}, \tag{2.}\]
ist. Mithin ist
\[k'_{\alpha\beta} = \sum\limits_{\varkappa}(a'_{\varkappa\alpha}b'_{\varkappa\beta}-a'_{\varkappa\beta}b'_{\varkappa\alpha}) = \sum\limits_{\varkappa,\lambda}(a'_{\varkappa\alpha}h_{\lambda\varkappa}b_{\lambda\beta}-a'_{\varkappa\beta}h_{\lambda\varkappa}b_{\lambda\alpha}) = \sum\limits_{\lambda}(a_{\lambda\alpha}b_{\lambda\beta}-a_{\lambda\beta}b_{\lambda\alpha}) = k_{\alpha\beta}.\]

Bei den beiden eben ausgeführten Umformungen bleiben also die Zahlen \(k_{\alpha\beta}\) ungeändert, und folglich auch die Form \(\sum\limits_{\alpha,\beta}k_{\alpha\beta}x_\alpha x'_\beta\), welche ich die der Function \(\varphi\) \emph{zugehörige alternirende bilineare Form} nenne.

Sind \(g_{\alpha\beta}\) \(\sigma^2\) ganze Zahlen und ist
\[a'_{\lambda\alpha} = \sum\limits_{\gamma}a_{\lambda\gamma}g_{\gamma\alpha},\]
so sind auch \(a'_{\lambda\alpha}\) \(\sigma\) Perioden der Function \(\varphi\), und nach Formel (8.)\Sic{f257} \Go{de-F29-s1}{§ 1}. sind
\[b'_{\lambda\alpha} = \sum\limits_{\gamma}b_{\lambda\gamma}g_{\gamma\alpha}\]
die ihnen entsprechenden Perioden zweiter Gattung. Die diesen Perioden zugehörigen ganzen Zahlen \(k'_{\alpha\beta}\) sind
\[\begin{aligned} k'_{\alpha\beta} &= \sum\limits_{\lambda}(a'_{\lambda\alpha}b'_{\lambda\beta}-a'_{\lambda\beta}b'_{\lambda\alpha}) = \sum\limits_{\lambda,\gamma,\delta}(a_{\lambda\gamma}g_{\gamma\alpha}b_{\lambda\delta}g_{\delta\beta}-a_{\lambda\delta}g_{\delta\beta}b_{\lambda\gamma}g_{\gamma\alpha}) \\ &= \sum\limits_{\gamma,\delta}g_{\gamma\alpha}g_{\delta\beta}(\sum\limits_{\lambda}a_{\lambda\gamma}b_{\lambda\delta}-a_{\lambda\delta}b_{\lambda\gamma}) = \sum\limits_{\gamma,\delta}k_{\gamma\delta}g_{\gamma\alpha}g_{\delta\beta}. \end{aligned}\]

Ist daher
\[x_\gamma = \sum\limits_{\alpha}g_{\gamma\alpha}y_\alpha, \quad x'_\gamma = \sum\limits_{\alpha}g_{\gamma\alpha}y'_\alpha,\]
so ist
\[\sum\limits_{\alpha,\beta}k'_{\alpha\beta}y_\alpha y'_\beta = \sum\limits_{\gamma,\delta}k_{\gamma\delta}x_\gamma x'_\delta.\]
Daher ist die bilineare Form \(\sum k'_{\alpha\beta}y_\alpha y'_\beta\) unter der Form \(\sum k_{\alpha\beta}x_\alpha x'_\beta\) enthalten. \NFolio{F29}{31}(Vgl. dieses Journal Bd. 86, S. 165; Bd. 88, S. 114.) Ist speciell die Determinante \(\sigma\)\textsuperscript{ten} Grades \(|g_{\alpha\beta}| = \pm 1\), lassen sich also nicht nur die Perioden \(a'_{\lambda\alpha}\) aus den Perioden \(a_{\lambda\alpha}\), sondern auch diese aus jenen zusammensetzen, so sind die beiden bilinearen Formen äquivalent. Sind folglich die Perioden der Function \(\varphi\) noch nicht in bestimmter Weise gewählt, so gehört ihr nicht eine bestimmte alternirende Form, sondern eine ganze \emph{Klasse äquivalenter Formen} zu, und man kann die Perioden so wählen, dass der Function \(\varphi\) eine beliebig gegebene Form dieser Klasse zugehört.

\Head{\SecMark{F29-s6}{§ 6. Jacobische Functionen vom Range ρ}§ 6. \emph{Jacobi}sche Functionen vom Range \(\varrho\).}
Ich wende mich jetzt zu einer genaueren Untersuchung der \emph{Jacobi}schen Functionen, die \(\sigma = 2\varrho\) unabhängige Perioden haben. Setzt man \(b_{\lambda\alpha} = a_{\varrho+\lambda,\alpha}\), so besagen die Relationen \(A\)., dass die alternirende bilineare Form \(\sum\limits_{\lambda}{}_{1}^{\varrho}(y_\lambda y'_{\varrho+\lambda}-y_{\varrho+\lambda}y'_\lambda)\) durch die cogredienten Substitutionen\FA{q-F29-6-1}
\[y_\gamma = \sum\limits_{\alpha}a_{\gamma\alpha}x_\alpha, \quad y'_\gamma = \sum\limits_{\alpha}a_{\gamma\alpha}x'_\alpha \qquad (\gamma = 1, \ldots 2\varrho) \tag{1.}\]
in die Form \(\sum\limits_{\alpha,\beta}k_{\alpha\beta}x_\alpha x'_\beta\) übergeht. Daher ist (dieses Journal Bd. 86, S. 50) die \emph{Pfaff}sche Function der letzteren, die ich mit \(|k_{\alpha\beta}|^{\frac{1}{2}}\) bezeichne, gleich der \emph{Pfaff}schen Function der ersteren, die gleich \(+1\) ist, multiplicirt mit der Substitutionsdeterminante, also\FA{q-F29-6-2}
\[|a_{\alpha\beta}| = |k_{\alpha\beta}|^{\frac{1}{2}} = \pm l, \tag{2.}\]
wo \(l\) eine von Null verschiedene positive ganze Zahl ist.

VII. \emph{Die aus den Perioden erster und zweiter Gattung einer Jacobischen Function gebildete Determinante \(2\varrho\)\textsuperscript{ten} Grades ist stets eine von Null verschiedene ganze Zahl, deren absoluter Werth die \Sperr{Ordnung} der Jacobischen Function genannt wird.}

VIII. \emph{Die Determinante der einer Jacobischen Function zugehörigen alternirenden bilinearen Form ist gleich dem Quadrate der Ordnung der Function.}

Die Bedingungen \(A\). und \(B\). lassen sich für \emph{Jacobi}sche Functionen auf eine andere Form bringen, zu deren Entwickelung ich jetzt übergehe (vgl. das Citat aus den Untersuchungen des Herrn \emph{Weierstrass}, dieses Journal Bd. 94, S. 9). In der Determinante \(|k_{\alpha\beta}|\) sei\FA{q-F29-6-3}
\[l_{\alpha\beta} = -l_{\beta\alpha} \tag{3.}\]
die dem Elemente \(k_{\alpha\beta}\) entsprechende Unterdeterminante. Ist dann\NFolio{F29}{32}
\[X_\alpha = \sum\limits_{\beta}k_{\alpha\beta}x_\beta, \quad X'_\alpha = \sum\limits_{\beta}k_{\alpha\beta}x'_\beta,\]
so ist
\[l^2x_\beta = \sum\limits_{\alpha}l_{\alpha\beta}X_\alpha,\]
und daher nach \Go{de-q-F29-6-1}{(1.)}
\[\sum\limits_{\lambda}(y_\lambda y'_{\varrho+\lambda}-y_{\varrho+\lambda}y'_\lambda) = \sum\limits_{\alpha,\beta}k_{\beta\alpha}x_\beta x'_\alpha = \sum\limits_{\beta}x_\beta X'_\beta = \frac{1}{l^2}\sum\limits_{\alpha,\beta}l_{\alpha\beta}X_\alpha X'_\beta.\]
Nun ist aber
\[X_\alpha = \sum\limits_{\lambda,\beta}(a_{\lambda}a_{\varrho+\lambda,\beta}-a_{\lambda\beta}a_{\varrho+\lambda,\alpha})x_\beta = \sum\limits_{\lambda}(a_{\lambda\alpha}y_{\varrho+\lambda}-a_{\varrho+\lambda,\alpha}y_\lambda).\text{\Sic{f258}}\]
Die Function \(\sum\limits_{\alpha,\beta}l_{\alpha\beta}X_\alpha X'_\beta\) geht daher durch die Substitutionen
\[X_\alpha = \sum\limits_{\lambda}(a_{\lambda\alpha}y_{\varrho+\lambda}-b_{\lambda\alpha}y_\lambda), \quad X'_\alpha = \sum\limits_{\lambda}(a_{\lambda\alpha}y'_{\varrho+\lambda}-b_{\lambda\alpha}y'_\lambda)\]
in \(l^2\sum\limits_{\lambda}(y_\lambda y'_{\varrho+\lambda}-y_{\varrho+\lambda}y'_\lambda)\) über, und mithin ist
\[\left\{\begin{gathered} \sum\limits_{\alpha,\beta}l_{\alpha\beta}a_{\varkappa\alpha}a_{\lambda\beta} = 0, \quad \sum\limits_{\alpha,\beta}l_{\alpha\beta}b_{\varkappa\alpha}b_{\lambda\beta} = 0, \\ \sum\limits_{\alpha,\beta}l_{\alpha\beta}a_{\lambda\alpha}b_{\lambda\beta} = l^2, \quad \sum\limits_{\alpha,\beta}l_{\alpha\beta}a_{\varkappa\alpha}b_{\lambda\beta} = 0, \\ |l_{\alpha\beta}| = l^{4\varrho-2}. \end{gathered}\right. \qquad (\varkappa \neq \lambda) \tag{\(A'\).}\]

Nach dem Satze \(B\). ist der Ausdruck \(i\sum\limits_{\lambda}(\sum\limits_{\alpha}a_{\lambda\alpha}z^{(0)}_\alpha)(\sum\limits_{\beta}b_{\lambda\beta}z_\beta)\) positiv, wenn zwischen den \(2\varrho\) Variabeln \(z_\alpha\) die \(\varrho\) Gleichungen \(\sum\limits_{\alpha}a_{\lambda\alpha}z_\alpha = 0\) bestehen. Sind nun \(x_\lambda\) \((\lambda = 1, \ldots \varrho)\) \(\varrho\) unabhängige Variabeln, so kann man, da die Determinante \(l\) von Null verschieden ist, die \(2\varrho\) Grössen \(z_\alpha\) immer so bestimmen, dass sie den Gleichungen
\[\sum\limits_{\alpha}a_{\lambda\alpha}z_\alpha = 0, \quad \sum\limits_{\alpha}b_{\lambda\alpha}z_\alpha = x_\lambda\]
genügen. Setzt man nun \(A_\alpha = \sum\limits_{\lambda}a_{\lambda\alpha}x_\lambda\), so ist
\[A_\alpha = \sum\limits_{\lambda,\beta}a_{\lambda\alpha}b_{\lambda\beta}z_\beta = \sum\limits_{\lambda,\beta}(a_{\lambda\alpha}b_{\lambda\beta}-a_{\lambda\beta}b_{\lambda\alpha})z_\beta = \sum\limits_{\beta}k_{\alpha\beta}z_\beta\]
und mithin
\[l^2z_\beta = \sum\limits_{\alpha}l_{\alpha\beta}A_\alpha, \quad l^2z^{(0)}_\beta = \sum\limits_{\alpha}l_{\alpha\beta}A^{(0)}_\alpha.\]
Daher ist der Ausdruck
\[i\sum\limits_{\lambda}(\sum\limits_{\beta}a_{\lambda\beta}z^{(0)}_\beta)(\sum\limits_{\alpha}b_{\lambda\alpha}z_\alpha) = i\sum\limits_{\lambda,\beta}a_{\lambda\beta}z^{(0)}_\beta x_\lambda = i\sum\limits_{\beta}A_\beta z^{(0)}_\beta = \frac{i}{l^2}\sum\limits_{\alpha,\beta}l_{\alpha\beta}A^{(0)}_\alpha A_\beta\]
für alle Werthe der Variabeln \(x_\lambda\) positiv und verschwindet nur, wenn diese Variabeln sämmtlich Null sind. (Vgl. dieses Journal Bd. 95, S. 266.)

\(B'\). \emph{Ist}
\[A_\alpha = \sum\limits_{\lambda}a_{\lambda\alpha}x_\lambda \tag{4.}\] \NFolio{F29}{33}\emph{so ist der Ausdruck}\FA{q-F29-6-5}
\[i\sum\limits_{\alpha,\beta}l_{\alpha\beta}A^{(0)}_\alpha A_\beta = \sum\limits_{\varkappa,\lambda}(i\sum\limits_{\alpha,\beta}l_{\alpha\beta}a^{(0)}_{\varkappa\alpha}a_{\lambda\beta})x^{(0)}_\varkappa x_\lambda \tag{5.}\]
\emph{eine positive Form der \(\varrho\) conjugirt complexen Variabelnpaare \(x_\lambda\), \(x^{(0)}_\lambda\).}

Ist \(i\sum\limits_{\alpha,\beta}l_{\alpha\beta}a^{(0)}_{\varkappa\alpha}a_{\lambda\beta} = C_{\varkappa\lambda}\), so sind in der Form \(\sum\limits_{\varkappa,\lambda}C_{\varkappa\lambda}x^{(0)}_\varkappa x_\lambda\) die conjugirten Coefficienten \(C_{\varkappa\lambda}\) und \(C_{\lambda\varkappa}\) conjugirt complexe Grössen.

Die Sätze \(A'\). und \(B'\). sind den Sätzen \(A\). und \(B\). völlig äquivalent. Denn nach \Go{de-q-F29-6-3}{(3.)} ist \(\sum\limits_{\alpha,\beta}l_{\alpha\beta}A_\alpha A_\beta = 0\) und daher \(\sum\limits_{\alpha,\beta}l_{\alpha\beta}A^{(0)}_\alpha A_\beta = \sum\limits_{\alpha,\beta}l_{\alpha\beta}(A_\alpha+A^{(0)}_\alpha)A_\beta\). Nach \(B'\). können folglich die \(2\varrho\) Ausdrücke \(\sum\limits_{\alpha}l_{\alpha\beta}(A_\alpha+A^{(0)}_\alpha)\) nur verschwinden, wenn die Variabeln \(x_\lambda = 0\) sind. Ist also \(a_{\lambda\alpha} = p_{\lambda\alpha}+ip_{\varrho+\lambda,\alpha}\), \(x_\lambda = \xi_\lambda-i\xi_{\varrho+\lambda}\), so folgt aus den \(2\varrho\) Gleichungen \(\sum\limits_{\alpha}l_{\alpha\beta}(\sum\limits_{\gamma}p_{\gamma\alpha}\xi_\gamma) = 0\), dass die \(2\varrho\) Variabeln \(\xi_\gamma\) verschwinden, und mithin sind die Determinanten \(|p_{\alpha\beta}|\) und \(|l_{\alpha\beta}|\) von Null verschieden. Ferner ist den Gleichungen \(A'\). zufolge das Product aus der Determinante \(|l_{\alpha\beta}| = l^{4\varrho-2}\) in das Quadrat der Determinante \(2\varrho\)\textsuperscript{ten} Grades \(|a_{\alpha\beta}|\) gleich \(l^{4\varrho}\), und folglich kann auch die Determinante \(|a_{\alpha\beta}|\) nicht verschwinden. Nun braucht man nur die Entwicklungen dieses Paragraphen in umgekehrter Reihenfolge zu durchlaufen, um aus den Bedingungen \(A'\). und \(B'\). wieder die Bedingungen \(A\). und \(B\). zu erhalten.

Die Perioden \(a_{\lambda\alpha}\) kann man so wählen, dass an die Stelle der Form \(\sum k_{\alpha\beta}x_\alpha x'_\beta\) irgend eine ihr äquivalente Form tritt. Nun giebt es (dieses Journal Bd. 86, S. 167) in jeder Klasse eine Form von der Gestalt\FA{q-F29-6-6}
\[\sum\limits_{\lambda}k_\lambda(x_\lambda x'_{\varrho+\lambda}-x_{\varrho+\lambda}x'_\lambda), \tag{6.}\]
wo
\[l = \pm k_1k_2 \ldots k_\varrho \tag{7.}\]
ist. Die Potenzen der verschiedenen Primfactoren, in welche sich die Zahlen \(k_\lambda\) zerlegen lassen, sind völlig bestimmt und mögen die \emph{einfachen Elementartheiler der Ordnung \(l\)} heissen. Die \(\varrho\) Grössen \(k_\lambda\) heissen ein \emph{System zusammengesetzter Elementartheiler} oder kurz \emph{Elementartheiler von \(l\)}\Fn{Eine Thetafunction \(k\)\textsuperscript{ten} Grades ist eine \emph{Jacobi}sche Function, deren Ordnung \(k^\varrho\) in \(\varrho\) gleiche Elementartheiler \(k\) zerfällt.}. Man kann sie, und zwar nur auf eine Art, so wählen, dass jede von ihnen in der folgenden aufgeht\Fn{Ist \(l_\varrho = |k_{\alpha\beta}|^{\frac{1}{2}}\), \(l_{\varrho-1}\) der grösste gemeinsame Divisor der ersten partiellen Ableitungen dieser \emph{Pfaff}schen Function nach den einzelnen Elementen \(k_{\alpha\beta}\), \(l_{\varrho-2}\) der grösste gemeinsame Divisor ihrer zweiten Ableitungen u. s. w., so ist \(k_\varrho = \frac{l_\varrho}{l_{\varrho-1}}\), \(k_{\varrho-1} = \frac{l_{\varrho-1}}{l_{\varrho-2}}\) u. s. w. Die so definirte Zahl \(k_\lambda\) nenne ich die \(\lambda\)\textsuperscript{te} \emph{Invariante} der Form \(\sum k_{\alpha\beta}x_\alpha x'_\beta\).}.

\NFolio{F29}{34}Zwischen den Perioden, denen die Form \Go{de-q-F29-6-6}{(6.)} zugehört, bestehen die Relationen
\[\sum\limits_{\lambda}(a_{\lambda\gamma}b_{\lambda,\varrho+\gamma}-a_{\lambda,\varrho+\gamma}b_{\lambda\gamma})=k_\gamma,\quad \sum\limits_{\lambda}(a_{\lambda\alpha}b_{\lambda\beta}-a_{\lambda\beta}b_{\lambda\alpha})=0\qquad(\alpha-\beta\neq\pm\varrho). \tag{A.}\]
Ein solches Periodensystem nenne ich ein \emph{normales}. Da für dasselbe
\[l_{\gamma,\varrho+\gamma}=\frac{k}{k_\gamma},\quad l_{\alpha\beta}=0\qquad(\alpha-\beta\neq\pm\varrho)\text{\Sic{f259}}\]
ist, so ist ferner
\[\left\{\begin{aligned}&\sum\limits_{\gamma}\frac{1}{k_\gamma}(a_{\varkappa\gamma}a_{\lambda,\varrho+\gamma}-a_{\varkappa,\varrho+\gamma}a_{\lambda\gamma})=0,\quad \sum\limits_{\gamma}\frac{1}{k_\gamma}(b_{\varkappa\gamma}b_{\lambda,\varrho+\gamma}-b_{\varkappa,\varrho+\gamma}b_{\lambda\gamma})=0,\\ &\sum\limits_{\gamma}\frac{1}{k_\gamma}(a_{\lambda\gamma}b_{\lambda,\varrho+\gamma}-a_{\lambda,\varrho+\gamma}b_{\lambda\gamma})=1,\quad \sum\limits_{\gamma}\frac{1}{k_\gamma}(a_{\varkappa\gamma}b_{\lambda,\varrho+\gamma}-a_{\varkappa,\varrho+\gamma}b_{\lambda\gamma})=0\qquad(\varkappa\neq\lambda).\end{aligned}\right. \tag{A'.}\]

Endlich ist, falls \(A_\alpha\) dieselbe Bedeutung wie oben hat, der Ausdruck
\[i\sum\limits_{\gamma}\frac{1}{k_\gamma}(A^{(0)}_\gamma A_{\varrho+\gamma}-A^{(0)}_{\varrho+\gamma}A_\gamma) \tag{B'.}\]
eine positive Form. Nach Satz V. folgt aus \(A'\)., dass die Determinante \(\varrho\)\textsuperscript{ten} Grades \(|a_{\varkappa\lambda}|\) \((\varkappa,\penalty300  \lambda=1,\penalty300  \ldots \varrho)\) von Null verschieden ist, und ebenso jede Determinante \(\varrho\)\textsuperscript{ten} Grades \(|a_{\lambda\alpha}|\), falls \(\alpha\) solche \(\varrho\) der Zahlen \(1,\penalty300  2,\penalty300  \ldots 2\varrho\) durchläuft, von denen keine zwei um \(\varrho\) verschieden sind. Dieselbe Folgerung lässt sich auch leicht aus den Bedingungen \(B'\). ableiten.

\Head{\SecMark{F29-s7}{§ 7. Die Ungleichheiten B. und B'}§ 7. Die Ungleichheiten \(B\). und \(B'\).}
Man kann in mannigfacher Art \(\varrho\) Ungleichheiten angeben, die nothwendig und hinreichend sind, damit die Form \Go{de-q-F29-2-4}{(4.)}, \Go{de-F29-s2}{§ 2} unter den Bedingungen \Go{de-q-F29-2-1}{(1.)}, \Go{de-F29-s2}{§ 2} oder die Form \Go{de-q-F29-6-5}{(5.)}, \Go{de-F29-s6}{§ 6} eine positive sei. Besonders einfach ist das folgende Kriterium:

IX. \emph{Ist}
\[L_\lambda=i^{-\lambda}|a_{1\alpha}, \ldots a_{\varrho\alpha},\quad a^{(0)}_{1\alpha}, \ldots a^{(0)}_{\lambda\alpha},\quad b_{\lambda+1,\alpha}, \ldots b_{\varrho\alpha}|,\]
\emph{so ist erforderlich und genügend, dass die \(\varrho+1\) reellen Grössen \(L_0,\penalty300  L_1,\penalty300  \ldots L_\varrho\) von Null verschieden sind und dasselbe Vorzeichen haben.}

Ist \(\mu\) eine der Zahlen von 1 bis \(\varrho\), so muss für die Lösungen der \(2\varrho-1\) Gleichungen\FA{q-F29-7-1}
\[\sum\limits_{\alpha}a_{\lambda\alpha}x_\alpha=0\;(\lambda=1, \ldots \varrho),\quad \sum\limits_{\alpha}a^{(0)}_{\lambda\alpha}x_\alpha=0\;(\lambda=1, \ldots \mu-1),\quad \sum\limits_{\alpha}b_{\lambda\alpha}x_\alpha=0\;(\lambda=\mu+1, \ldots \varrho) \tag{1.}\]
der Ausdruck \Go{de-q-F29-2-4}{(4.)}, \Go{de-F29-s2}{§ 2} positiv sein. Da sich derselbe für diesen Fall auf \NFolio{F29}{35}\(i(\sum\limits_{\alpha}a_{\mu\alpha}x^{(0)}_\alpha)(\sum\limits_{\beta}b_{\mu\beta}x_\beta)\) reducirt, so ist folglich, wenn\FA{q-F29-7-2}
\[-i\sum\limits_{\alpha}a^{(0)}_{\mu\alpha}x_\alpha=p^{(0)},\quad \sum\limits_{\alpha}b_{\mu\alpha}x_\alpha=q \tag{2.}\]
gesetzt wird, \(pq\) positiv, also sind \(p\) und \(q\) von Null verschieden. Daher kann keine der beiden Determinanten \(L_\mu\) und \(L_{\mu-1}\) verschwinden, weil sonst für jede Lösung der Gleichungen \Go{de-q-F29-7-1}{(1.)} auch \(p^{(0)}=0\) oder \(q=0\) wäre. Aus \Go{de-q-F29-7-1}{(1.)} und \Go{de-q-F29-7-2}{(2.)} ergiebt sich\FA{q-F29-7-3}
\[L_\mu q=L_{\mu-1}p^{(0)}, \tag{3.}\]
und mithin ist
\[\frac{L_\mu}{L_{\mu-1}}=\frac{p^{(0)}}{q}=\frac{pp^{(0)}}{pq}\]
reell und positiv. Da \(L_0=\varepsilon l\) nach (2.)\Sic{f260} reell ist, so sind auch \(L_1, \ldots L_\varrho\) reell und von Null verschieden und haben das Vorzeichen \(\varepsilon\). Die nämlichen Eigenschaften haben alle Determinanten, welche aus
\[|a_{1\alpha}, \ldots a_{\varrho\alpha},\quad b_{1\alpha}, \ldots b_{\varrho\alpha}|=\varepsilon l\]
hervorgehen, wenn irgend welche der letzten \(\varrho\) Colonnen durch die entsprechenden Colonnen der Determinante
\[|a_{1\alpha}, \ldots a_{\varrho\alpha},\quad -ia^{(0)}_{1\alpha}, \ldots -ia^{(0)}_{\varrho\alpha}|\]
ersetzt werden, d. h. alle Coefficienten der Function\FA{q-F29-7-4}
\[|a_{1\alpha}, \ldots a_{\varrho\alpha},\quad b_{1\alpha}-ia^{(0)}_{1\alpha}u_1, \ldots b_{\varrho\alpha}-ia^{(0)}_{\varrho\alpha}u_\varrho|. \tag{4.}\]
Demnach sind die in dem oben aufgestellten Satze angegebenen Bedingungen nothwendig.

Ich nehme jetzt an, dieselben seien erfüllt. Da \(L_\mu\) von Null verschieden ist, so haben die Gleichungen \Go{de-q-F29-7-1}{(1.)}, von einem constanten Factor abgesehen, nur eine Lösung, die ich mit \(x_\alpha=x_{\alpha\mu}\) bezeichne. Dann ist\FA{q-F29-7-5}
\[\sum\limits_{\alpha}a_{\lambda\alpha}x_{\alpha\mu}=0\;(\lambda, \mu=1, \ldots \varrho),\quad \sum\limits_{\alpha}a_{\lambda\alpha}x^{(0)}_{\alpha\mu}=0\;(\lambda<\mu),\quad \sum\limits_{\alpha}b_{\lambda\alpha}x_{\alpha\mu}=0\;(\lambda>\mu). \tag{5.}\]
Da \(L_\lambda\) und \(L_{\lambda-1}\) nicht verschwinden, so sind auch
\[i\sum\limits_{\alpha}a_{\lambda\alpha}x^{(0)}_{\alpha\lambda}=p_\lambda,\quad \sum\limits_{\alpha}b_{\lambda\alpha}x_{\alpha\lambda}=q_\lambda\]
von Null verschieden, und da \(L_\lambda\) und \(L_{\lambda-1}\) dasselbe Vorzeichen haben, so ist \(p_\lambda q_\lambda\) nach \Go{de-q-F29-7-3}{(3.)} positiv.

Die \(\varrho\) Lösungen \(x_{\alpha\mu}\) der Gleichungen \Go{de-q-F29-2-1}{(1.)}, \Go{de-F29-s2}{§ 2} sind von einander unabhängig. Denn ist \(\sum\limits_{\mu}g_\mu x_{\alpha\mu}=0\), so erhält man durch Addition der \(\varrho-1\) Gleichungen \(g_\mu\sum\limits_{\alpha}a^{(0)}_{1\alpha}x_{\alpha\mu}=0\) \((\mu=2, \ldots \varrho)\) die Gleichung \(g_1p^{(0)}_1=0\) und folglich \(g_1=0\). Ebenso zeigt man, dass der Reihe nach \(g_2, \ldots g_\varrho\) verschwinden.

\NFolio{F29}{36}Da \(L_0\) von Null verschieden ist, so sind die \(\varrho\) Gleichungen \Go{de-q-F29-2-1}{(1.)}, \Go{de-F29-s2}{§ 2} unabhängig, haben also nicht mehr als \(\varrho\) unabhängige Lösungen. Sind daher \(z_1, \ldots z_\varrho\) Variable, so ist \(x_\alpha=\sum\limits_{\mu}x_{\alpha\mu}z_\mu\) ihre allgemeinste Lösung, und folglich ist
\[i\sum k_{\alpha\beta}x^{(0)}_\alpha x_\beta=i\sum k_{\alpha\beta}x^{(0)}_{\alpha\mu}z^{(0)}_\mu x_{\beta\nu}z_\nu,\]
oder wenn man
\[i\sum\limits_{\alpha,\beta}k_{\alpha\beta}x^{(0)}_{\alpha\mu}x_{\beta\nu}=h_{\mu\nu}\]
setzt,
\[i\sum\limits_{\alpha,\beta}k_{\alpha\beta}x^{(0)}_\alpha x_\beta=\sum\limits_{\mu,\nu}h_{\mu\nu}z^{(0)}_\mu z_\nu.\]
Ist \(\mu>\nu\), so ist
\[h_{\mu\nu}=i\sum\limits_{\lambda,\alpha,\beta}(a_{\lambda\alpha}b_{\lambda\beta}-a_{\lambda\beta}b_{\lambda\alpha})x^{(0)}_{\alpha\mu}x_{\beta\nu}=i\sum\limits_{\lambda}(\sum\limits_{\alpha}a_{\lambda\alpha}x^{(0)}_{\alpha\mu})(\sum\limits_{\beta}b_{\lambda\beta}x_{\beta\nu})=0,\]
weil nach \Go{de-q-F29-7-5}{(5.)} in jedem Gliede der Summe (nach \(\lambda\)) mindestens einer der beiden Factoren verschwindet. Ist \(\mu<\nu\), so ist \(h_{\mu\nu}=h^{(0)}_{\nu\mu}=0\). Ferner ist
\[h_{\mu\mu}=i\sum\limits_{\lambda}(\sum\limits_{\alpha}a_{\lambda\alpha}x^{(0)}_{\alpha\mu})(\sum\limits_{\beta}b_{\lambda\beta}x_{\beta\mu})=i(\sum\limits_{\alpha}a_{\mu\alpha}x^{(0)}_{\alpha\mu})(\sum\limits_{\beta}b_{\mu\beta}x_{\beta\mu})=p_\mu q_\mu,\]
und folglich ist
\[i\sum\limits_{\alpha,\beta}k_{\alpha\beta}x^{(0)}_\alpha x_\beta=\sum\limits_{\lambda}p_\lambda q_\lambda z^{(0)}_\lambda z_\lambda\]
eine positive Form der Variabelnpaare \(z_\lambda, z^{(0)}_\lambda\).

Multiplicirt man die Determinante \Go{de-q-F29-7-4}{(4.)} mit
\[|b_{1\alpha}, \ldots b_{\varrho\alpha},\quad -a_{1\alpha}, \ldots -a_{\varrho\alpha}|=\varepsilon l,\]
so erhält man\FA{q-F29-7-6}
\[|k_{\alpha\beta}+i\sum\limits_{\lambda}a^{(0)}_{\lambda\alpha}a_{\lambda\beta}u_\lambda| \tag{6.}\]
oder, wenn man \(u_\lambda=\frac{1}{v_\lambda}\) setzt,\FA{q-F29-7-7}
\[i^{-\varrho}\begin{vmatrix}k_{11}&\ldots&k_{1,2\varrho}&a_{11}&\ldots&a_{\varrho1}\\ \dots&\dots&\dots&\dots&\dots&\dots\\ k_{2\varrho,1}&\ldots&k_{2\varrho,2\varrho}&a_{1,2\varrho}&\ldots&a_{\varrho,2\varrho}\\ a^{(0)}_{11}&\ldots&a^{(0)}_{1,2\varrho}&iv_1&\ldots&0\\ \dots&\dots&\dots&\dots&\dots&\dots\\ a^{(0)}_{\varrho1}&\ldots&a^{(0)}_{\varrho,2\varrho}&0&\ldots&iv_\varrho\end{vmatrix}. \tag{7.}\]
Alle Coefficienten der Function \Go{de-q-F29-7-6}{(6.)} oder \Go{de-q-F29-7-7}{(7.)} sind also positiv, und dazu ist nothwendig und hinreichend, dass für \(\lambda=1, \ldots \varrho\) die Determinante\FA{q-F29-7-8}
\[i^{-\lambda}\begin{vmatrix}k_{11}&\ldots&k_{1,2\varrho}&a_{11}&\ldots&a_{\lambda1}\\ \dots&\dots&\dots&\dots&\dots&\dots\\ k_{2\varrho,1}&\ldots&k_{2\varrho,2\varrho}&a_{1,2\varrho}&\ldots&a_{\lambda,2\varrho}\\ a^{(0)}_{11}&\ldots&a^{(0)}_{1,2\varrho}&0&\ldots&0\\ \dots&\dots&\dots&\dots&\dots&\dots\\ a^{(0)}_{\lambda1}&\ldots&a^{(0)}_{\lambda,2\varrho}&0&\ldots&0\end{vmatrix} \tag{8.}\] \NFolio{F29}{37}positiv ist. Ist, wie in \Go{de-F29-s6}{§ 6}
\[C_{\mu\nu}=i\sum\limits_{\alpha,\beta}l_{\alpha\beta}a^{(0)}_{\mu\alpha}a_{\nu\beta},\]
so ist der Ausdruck \Go{de-q-F29-7-8}{(8.)} gleich
\[\frac{1}{l^{2\lambda-2}}|C_{\mu\nu}|\qquad(\mu, \nu=1, \ldots \lambda)\]
und der Ausdruck \Go{de-q-F29-7-7}{(7.)} gleich
\[\frac{1}{l^{2\varrho-2}}|C_{\mu\nu}+l^2v_\nu e_{\mu\nu}|\qquad(\mu, \nu=1, \ldots \varrho),\]
wo \(e_{\mu\nu}=1\) oder \(0\) ist, je nachdem \(\mu\) und \(\nu\) gleich oder verschieden sind. (Vgl. dieses Journal Bd. 86, S. 54.)

\Head{\SecMark{F29-s8}{§ 8. Bestimmung von Functionen mit vorgeschriebenen Perioden}§ 8. Bestimmung von Functionen mit vorgeschriebenen Perioden.}
Damit eine alternirende bilineare Form \(\sum k_{\alpha\beta}x_\alpha x'_\beta\) unter einer anderen \(\sum k'_{\alpha\beta}X_\alpha X'_\beta\) enthalten sei, ist nothwendig und hinreichend, dass jede Invariante der ersten durch die entsprechende der zweiten theilbar ist (dieses Journal Bd. 86, S. 165; Bd. 88, S. 114). Daher ist jede Form \(\sum k_{\alpha\beta}x_\alpha x'_\beta\) unter der Form \(\sum(X_\lambda X'_{\varrho+\lambda}-X_{\varrho+\lambda}X'_\lambda)\) enthalten, deren Invarianten gleich 1 sind. Sind \(X_\alpha=\sum\limits_{\beta}g_{\alpha\beta}x_\beta\), \(X'_\alpha=\sum\limits_{\beta}g_{\alpha\beta}X'_\beta\)\Sic{f261} die Substitutionen\Fn{Ist das Periodensystem \(a_{\lambda\alpha}\) ein normales, so kann man \(g_{\lambda\lambda}=k_\lambda\), \(g_{\varrho+\lambda,\varrho+\lambda}=1\) und, wenn \(\alpha\) von \(\beta\) verschieden ist, \(g_{\alpha\beta}=0\) setzen.}, welche diese Form in jene transformiren, so ist\FA{q-F29-8-1}
\[k_{\alpha\beta}=\sum\limits_{\lambda}(g_{\lambda\alpha}g_{\varrho+\lambda,\beta}-g_{\lambda\beta}g_{\varrho+\lambda,\alpha}), \tag{1.}\]
und die Substitutionsdeterminante ist
\[|g_{\alpha\beta}|=|k_{\alpha\beta}|^{\frac{1}{2}}=\pm l. \tag{2.}\]
Ist \(G\) das System der \(2\varrho\) linearen Formen
\[X_\alpha=\sum\limits_{\beta}g_{\alpha\beta}x_\beta, \tag{3.}\]
so heisst das System der \(2\varrho\) ganzen Zahlen \(X_\alpha\) \emph{congruent} \(0\pmod{G}\), wenn die ihnen entsprechenden Grössen \(x_\beta\) ganze Zahlen sind. Zwei Systeme von je \(2\varrho\) Zahlen \(Y_\alpha\) und \(Z_\alpha\) heissen ferner congruent \(\pmod{G}\), wenn das System \(Y_\alpha-Z_\alpha=X_\alpha\) congruent \(0\) ist. Die Anzahl der \(\pmod{G}\) incongruenten Zahlensysteme ist \(l\). (Dieses Journal Bd. 86, S. 175.)

Setzt man\FA{q-F29-8-4}
\[a_{\lambda\alpha}=\sum\limits_{\gamma}A_{\lambda\gamma}g_{\gamma\alpha},\quad b_{\lambda\alpha}=\sum\limits_{\gamma}B_{\lambda\gamma}g_{\gamma\alpha},\quad c_\alpha=\sum\limits_{\gamma}C_\gamma g_{\gamma\alpha}+\frac{1}{2}\sum\limits_{\varkappa}g_{\varkappa\alpha}g_{\varrho+\varkappa,\alpha}, \tag{4.}\] \NFolio{F29}{38}so ist\FA{q-F29-8-5}
\[\sum\limits_{\alpha} a_{\lambda\alpha}x_{\alpha} = \sum\limits_{\alpha} A_{\lambda\alpha}X_{\alpha}, \quad \sum\limits_{\alpha} b_{\lambda\alpha}x_{\alpha} = \sum\limits_{\alpha} B_{\lambda\alpha}X_{\alpha} \tag{5.}\]
und daher
\[\begin{aligned} \sum\limits_{\alpha,\beta} k_{\alpha\beta}x_{\alpha}x'_{\beta} &= \sum\limits_{\lambda}((\sum\limits_{\alpha} a_{\lambda\alpha}x_{\alpha})(\sum\limits_{\beta} b_{\lambda\beta}x'_{\beta}) - (\sum\limits_{\beta} a_{\lambda\beta}x'_{\beta})(\sum\limits_{\alpha} b_{\lambda\alpha}x_{\alpha})) \\ &= \sum\limits_{\lambda}((\sum\limits_{\alpha} A_{\lambda\alpha}X_{\alpha})(\sum\limits_{\beta} B_{\lambda\beta}X'_{\beta}) - (\sum\limits_{\beta} A_{\lambda\beta}X'_{\beta})(\sum\limits_{\alpha} B_{\lambda\alpha}X_{\alpha})) \\ &= \sum\limits_{\lambda,\alpha,\beta}(A_{\lambda\alpha}B_{\lambda\beta} - A_{\lambda\beta}B_{\lambda\alpha})X_{\alpha}X'_{\beta}. \end{aligned}\]
Nach der Voraussetzung ist aber\FA{q-F29-8-6}
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta}x_{\alpha}x'_{\beta} = \sum\limits_{\lambda}(X_{\lambda}X'_{\varrho+\lambda} - X_{\varrho+\lambda}X'_{\lambda}) = \sum\limits_{\alpha,\beta} i_{\alpha\beta}X_{\alpha}X'_{\beta}, \tag{6.}\]
wo \(i_{\lambda,\varrho+\lambda} = 1\), \(i_{\varrho+\lambda,\lambda} = -1\) und \(i_{\alpha\beta} = 0\) ist, wenn \(\alpha-\beta\) nicht gleich \(\pm\varrho\) ist. Mithin ist\FA{q-F29-8-7}
\[\sum\limits_{\lambda}(A_{\lambda\alpha}B_{\lambda\beta} - A_{\lambda\beta}B_{\lambda\alpha}) = i_{\alpha\beta}, \tag{7.}\]
oder wenn \(p_{\alpha}\), \(p'_{\alpha}\) ganze Zahlen sind und
\[\begin{aligned} A_{\lambda} &= \sum\limits_{\alpha} A_{\lambda\alpha}p_{\alpha}, & B_{\lambda} &= \sum\limits_{\alpha} B_{\lambda\alpha}p_{\alpha}, & C &= \sum\limits_{\alpha} C_{\alpha}p_{\alpha} + \frac{1}{2}\sum\limits_{\varkappa} p_{\varkappa}p_{\varrho+\varkappa}, \\ A'_{\lambda} &= \sum\limits_{\alpha} A_{\lambda\alpha}p'_{\alpha}, & B'_{\lambda} &= \sum\limits_{\alpha} B_{\lambda\alpha}p'_{\alpha}, & C' &= \sum\limits_{\alpha} C_{\alpha}p'_{\alpha} + \frac{1}{2}\sum\limits_{\varkappa} p'_{\varkappa}p'_{\varrho+\varkappa} \end{aligned}\]
gesetzt wird,\FA{q-F29-8-8}
\[\sum(A_{\lambda}B'_{\lambda} - B_{\lambda}A'_{\lambda}) = \sum(p_{\varkappa}p'_{\varrho+\varkappa} - p_{\varrho+\varkappa}p'_{\varkappa}). \tag{8.}\]
Da unter den Bedingungen \(\sum\limits_{\alpha} a_{\lambda\alpha}x_{\alpha} = 0\) die Form \(i\sum\limits_{\alpha,\beta} k_{\alpha\beta}x^{(0)}_{\alpha}x_{\beta}\) eine positive ist, so ist nach \Go{de-q-F29-8-5}{(5.)} und \Go{de-q-F29-8-6}{(6.)} auch unter den Bedingungen \(\sum\limits_{\alpha} A_{\lambda\alpha}X_{\alpha} = 0\) die Form \(i\sum\limits_{\lambda}(X^{(0)}_{\lambda}X_{\varrho+\lambda} - X^{(0)}_{\varrho+\lambda}X_{\lambda})\) eine positive. In derselben Weise wie in \Go{de-F29-s6}{§ 6} aus den Sätzen \(A\). und \(B\). die Sätze \(A'\). und \(B'\). hergeleitet sind, folgt daraus, dass\FA{q-F29-8-9}
\[i\sum\limits_{\varkappa,\lambda,\nu}(A^{(0)}_{\varkappa\nu}A_{\lambda,\varrho+\nu} - A^{(0)}_{\varkappa,\varrho+\nu}A_{\lambda\nu})x^{(0)}_{\varkappa}x_{\lambda} \tag{9.}\]
eine positive Form der \(\varrho\) Variabelnpaare \(x_{\lambda}\), \(x^{(0)}_{\lambda}\) ist. Mit Hülfe der in \Go{de-F29-s5}{§ 5} entwickelten Umformungen und der Theorie der Thetareihen kann man aber bekanntlich zeigen, dass es stets eine und, abgesehen von einem constanten Factor, nur eine \emph{Jacobi}sche Function (erster Ordnung) giebt, welche Grössen \(A_{\lambda\alpha}\), \(B_{\lambda\alpha}\), die den Bedingungen \Go{de-q-F29-8-7}{(7.)} und \Go{de-q-F29-8-9}{(9.)} genügen, zu Perioden erster und zweiter Gattung hat und beliebig vorgeschriebene Parameter \(C_{\alpha}\) besitzt. Dieselbe bezeichne ich mit \(\Theta(u_1,\penalty300  \ldots u_{\varrho}; C_1,\penalty300  \ldots C_{2\varrho})\) oder einfacher mit \(\Theta(u_{\lambda}, C_{\alpha})\).

Bezeichnet man die Function \(\varphi(u_1, \ldots u_{\varrho})\) kurz mit \(\varphi(u_{\lambda})\), und setzt man \Fn{Die folgende Entwicklung ist den Untersuchungen des Herrn \emph{Weierstrass} über die Thetafunctionen nachgebildet, die von Herrn \emph{Schottky} in seiner Schrift \emph{Abriss einer Theorie der Abelschen Functionen von drei Variabeln} mitgetheilt sind.}\NFolio{F29}{39}
\[\varphi(u_{\lambda}+A_{\lambda})E[-C-\sum B_{\lambda}(u_{\lambda}+\frac{1}{2}A_{\lambda})] = \varphi(u_1, \ldots u_{\varrho}; p_1, \ldots p_{2\varrho}) = \varphi(u_{\lambda}, p_{\alpha}),\]
so ergiebt sich mittelst der Gleichung \Go{de-q-F29-8-8}{(8.)}\FA{q-F29-8-10}
\[\varphi(u_{\lambda}+A_{\lambda}, p'_{\alpha}) = E[C+\sum B_{\lambda}(u_{\lambda}+\frac{1}{2}A_{\lambda})]\varphi(u_{\lambda}, p_{\alpha}+p'_{\alpha}). \tag{10.}\]
Ist das Zahlensystem \(p_{\alpha} \equiv 0 \pmod{G}\), ist also
\[p_{\alpha} = \sum\limits_{\beta} g_{\alpha\beta}n_{\beta},\]
so ist, wenn man
\[a_{\lambda} = \sum\limits_{\alpha} a_{\lambda\alpha}n_{\alpha}, \quad b_{\lambda} = \sum\limits_{\alpha} b_{\lambda\alpha}n_{\alpha}, \quad c = \sum\limits_{\alpha} c_{\alpha}n_{\alpha} + \frac{1}{2}\sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta}n_{\alpha}n_{\beta} \tag{11.}\]
setzt,\FA{q-F29-8-12}
\[A_{\lambda} = a_{\lambda}, \quad B_{\lambda} = b_{\lambda}, \quad C = c+g, \tag{12.}\]
wo
\[2g = \sum\limits_{\lambda} p_{\lambda}p_{\varrho+\lambda} - \sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta}n_{\alpha}n_{\beta} - \sum\limits_{\lambda,\alpha} g_{\lambda\alpha}g_{\varrho+\lambda,\alpha}n_{\alpha}\]
ist. Nach \Go{de-q-F29-8-1}{(1.)} ist
\[\begin{aligned} \sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta}n_{\alpha}n_{\beta} &= \sum\limits_{\lambda}\sideset{}{'}\sum\limits_{\alpha,\beta}(g_{\lambda\alpha}g_{\varrho+\lambda,\beta} - g_{\varrho+\lambda,\alpha}g_{\lambda\beta})n_{\alpha}n_{\beta} \\ &\equiv \sum\limits_{\lambda}\sideset{}{'}\sum\limits_{\alpha,\beta}(g_{\lambda\alpha}g_{\varrho+\lambda,\beta} + g_{\varrho+\lambda,\alpha}g_{\lambda\beta})n_{\alpha}n_{\beta} \pmod{2} \end{aligned}\]
und mithin
\[\begin{gathered} \sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta}n_{\alpha}n_{\beta} + \sum\limits_{\lambda,\alpha} g_{\lambda\alpha}g_{\varrho+\lambda,\alpha}n_{\alpha} \\ \equiv \sum\limits_{\lambda}(\sum\limits_{\alpha<\beta} g_{\lambda\alpha}g_{\varrho+\lambda,\beta}n_{\alpha}n_{\beta} + \sum\limits_{\alpha>\beta} g_{\lambda\alpha}g_{\varrho+\lambda,\beta}n_{\alpha}n_{\beta} + \sum\limits_{\alpha} g_{\lambda\alpha}g_{\varrho+\lambda,\alpha}n_{\alpha}^2) \\ = \sum\limits_{\lambda}\sum\limits_{\alpha,\beta} g_{\lambda\alpha}g_{\varrho+\lambda,\beta}n_{\alpha}n_{\beta} = \sum\limits_{\lambda} p_{\lambda}p_{\varrho+\lambda}, \end{gathered}\]
und folglich ist \(g\) eine ganze Zahl. Nun ist nach Gleichung \Go{de-q-F29-1-6}{(6.)}, \Go{de-F29-s1}{§ 1}
\[\begin{gathered} \varphi(u_{\lambda}+a_{\lambda}, p'_{\alpha}) = \varphi(u_{\lambda}+A'_{\lambda}+a_{\lambda})E[-C'-\sum B'_{\lambda}(u_{\lambda}+a_{\lambda}+\frac{1}{2}A'_{\lambda})] \\ = \varphi(u_{\lambda}+A'_{\lambda})E[c+\sum b_{\lambda}(u_{\lambda}+A'_{\lambda}+\frac{1}{2}a_{\lambda})-C'-\sum B'_{\lambda}(u_{\lambda}+a_{\lambda}+\frac{1}{2}A'_{\lambda})] \end{gathered}\]
und demnach, weil
\[\sum(a_{\lambda}B'_{\lambda} - b_{\lambda}A'_{\lambda}) = \sum(A_{\lambda}B'_{\lambda} - B_{\lambda}A'_{\lambda})\]
eine ganze Zahl ist,\FA{q-F29-8-13}
\[\varphi(u_{\lambda}+a_{\lambda}, p'_{\alpha}) = E[c+\sum b_{\lambda}(u_{\lambda}+\frac{1}{2}a_{\lambda})]\varphi(u_{\lambda}, p'_{\alpha}). \tag{13.}\]
Nennt man also zwei \emph{Jacobi}sche Functionen, welche dieselben Perioden und Parameter haben, \emph{gleichändrig} (in Bezug auf das betrachtete System von Perioden), so sind die Functionen \(\varphi(u_{\lambda}, p_{\alpha})\) und \(\varphi(u_{\lambda})\) gleichändrig. Aus den Gleichungen \Go{de-q-F29-8-10}{(10.)}, \Go{de-q-F29-8-12}{(12.)} und \Go{de-q-F29-8-13}{(13.)} folgt, dass \(\varphi(u_{\lambda},\penalty300  p_{\alpha}+p'_{\alpha}) = \varphi(u_{\lambda},\penalty300  p'_{\alpha})\) ist, wenn \(p_{\alpha} \equiv 0 \pmod{G}\) ist. Die Function \(\varphi(u_{\lambda}, p_{\alpha})\) bleibt also ungeändert, wenn die Zahlen \(p_{\alpha}\) durch congruente \(\pmod{G}\) ersetzt werden.

Seien nun \(n_{\beta}\) ganze Zahlen, \(N_{\alpha}\) die durch die Gleichungen
\[n_{\beta} = \sum\limits_{\alpha} g_{\alpha\beta}N_{\alpha}\] \NFolio{F29}{40}bestimmten rationalen Zahlen und
\[\sum\limits_{p_1, \ldots p_{2\varrho}} E[-\sum\limits_{\alpha} p_{\alpha}N_{\alpha}]\varphi(u_{\lambda}, p_{\alpha}) = \psi(u_{\lambda}),\]
wo das Zahlensystem \(p_{\alpha}\) irgend ein vollständiges Restsystem \(\pmod{G}\) durchläuft. Dann ist nach \Go{de-q-F29-8-10}{(10.)}
\[\psi(u_{\lambda}+A'_{\lambda}) = E[C'+\sum B'_{\lambda}(u_{\lambda}+\frac{1}{2}A'_{\lambda})]\sum E[-\sum\limits_{\alpha} p_{\alpha}N_{\alpha}]\varphi(u_{\lambda}, p_{\alpha}+p'_{\alpha}),\]
also, wenn man \(p_{\alpha}\) durch \(p_{\alpha}-p'_{\alpha}\) ersetzt,
\[\psi(u_{\lambda}+A'_{\lambda}) = E[C'+\sum N_{\alpha}p'_{\alpha}+\sum B'_{\lambda}(u_{\lambda}+\frac{1}{2}A'_{\lambda})]\psi(u_{\lambda}).\]
Ist \(p'_{\alpha} = 1\) und, wenn \(\beta\) von \(\alpha\) verschieden ist, \(p'_{\beta} = 0\), so ist folglich\FA{q-F29-8-14}
\[\psi(u_{\lambda}+A_{\lambda\alpha}) = E[C_{\alpha}+N_{\alpha}+\sum\limits_{\lambda} B_{\lambda\alpha}(u_{\lambda}+\frac{1}{2}A_{\lambda\alpha})]\psi(u_{\lambda}) \tag{14.}\]
und daher nach dem oben erwähnten Satze \(\psi(u_{\lambda}) = l \ldotp L_{n_1, \ldots n_{2\varrho}}\Theta(u_{\lambda},\penalty300  C_{\alpha}+N_{\alpha})\), wo \(L_{n_1, \ldots n_{2\varrho}}\) eine Constante ist.

Ist \(G'\) das System der \(2\varrho\) linearen Formen \(\sum\limits_{\alpha} g_{\alpha\beta}x_{\alpha}\), so sind, wenn \(n_{\beta} \equiv 0 \pmod{G'}\) ist, die Grössen \(N_{\alpha}\) ganze Zahlen, mithin ist \(E[-\sum p_{\alpha}N_{\alpha}] = 1\). Ist \(n_{\beta}\) irgend ein Zahlensystem, so bleibt daher \(E[-\sum p_{\alpha}N_{\alpha}]\) ungeändert, wenn dies System durch ein \(\pmod{G'}\) congruentes ersetzt wird. Ich setze nun in der Gleichung\FA{q-F29-8-15}
\[\sum\limits_{p_1, \ldots p_{2\varrho}} E[-\sum\limits_{\alpha} p_{\alpha}N_{\alpha}]\varphi(u_{\lambda}, p_{\alpha}) = l \ldotp L_{n_1, \ldots n_{2\varrho}}\Theta(u_{\lambda}, C_{\alpha}+N_{\alpha}) \tag{15.}\]
für \(n_{\beta}\) die verschiedenen Zahlensysteme irgend eines vollständigen Restsystems \(\pmod{G'}\) und addire die \(l\) so erhaltenen Gleichungen. Sind \(P_{\beta}\) die durch die Gleichungen
\[p_{\alpha} = \sum\limits_{\beta} g_{\alpha\beta}P_{\beta}\]
bestimmten rationalen Zahlen, so ist
\[\sum p_{\alpha}N_{\alpha} = \sum P_{\beta}n_{\beta}.\]
Ist \(p_{\alpha} \equiv 0 \pmod{G}\), so sind die Grössen \(P_{\beta}\) ganze Zahlen, und daher ist \(\sum p_{\alpha}N_{\alpha}\) eine ganze Zahl, also \(\sum\limits_{n_1, \ldots n_{2\varrho}} E[-\sum p_{\alpha}N_{\alpha}] = l\). Ist aber nicht \(p_{\alpha} \equiv 0 \pmod{G}\), so sind die Zahlen \(P_{\beta}\) nicht alle ganz. Ist \(P_{\gamma}\) gebrochen und ersetzt man in der Summe \(\sum\limits_{n_1, \ldots n_{2\varrho}} E[-\sum P_{\beta}n_{\beta}] = s\) \(n_{\gamma}\) durch \(n_{\gamma}-1\), so erhält man \(s = E[P_{\gamma}]s\) und daher \(s = 0\).

Durch Addition der \(l\) Gleichungen \Go{de-q-F29-8-15}{(15.)} ergiebt sich folglich\FA{q-F29-8-16}
\[\varphi(u_1, \ldots u_{\varrho}) = \sum\limits_{n_1, \ldots n_{2\varrho}} L_{n_1, \ldots n_{2\varrho}}\Theta(u_{\lambda}, C_{\alpha}+N_{\alpha}). \tag{16.}\]

Die Function \(\Theta(u_{\lambda}, C_{\alpha}+N_{\alpha})\) ist eine \emph{Jacobi}sche Function erster Ordnung mit den Perioden \(A_{\lambda\alpha}\), \(B_{\lambda\alpha}\) und den Parametern \(C_{\alpha}+N_{\alpha}\), dagegen eine \NFolio{F29}{41}\emph{Jacobi}sche Function \(l\)\textsuperscript{ter} Ordnung mit den Perioden \(a_{\lambda\alpha}\), \(b_{\lambda\alpha}\) und den Parametern \(c_\alpha\). Die \(l\) Functionen \(\Theta(u_\lambda, C_\alpha+N_\alpha)\) sind linear-unabhängig, wie man aus der obigen Entwicklung erkennt, indem man für \(\varphi(u_1, \ldots u_\varrho)\) eine Function wählt, die identisch Null ist. Folglich ergeben sich die Sätze:

X. \emph{Die Anzahl der linear-unabhängigen gleichändrigen Jacobischen Functionen ist ihrer Ordnung gleich.}

XI. \emph{Zwischen je \(l+1\) gleichändrigen Jacobischen Functionen \(l\)\textsuperscript{ter} Ordnung besteht eine homogene lineare Relation mit constanten Coefficienten.}

Eine ganze homogene Function \(n\)\textsuperscript{ten} Grades von irgend \(r\) mit \(\varphi\) gleichändrigen Functionen ist nach Formel \Go{de-q-F29-6-2}{(2.)}, \Go{de-F29-s6}{§ 6} eine \emph{Jacobi}sche Function der Ordnung \(l n^\varrho\). Die Anzahl der Glieder einer solchen ganzen Function ist \(\binom{n+r-1}{r-1}\). Ist diese Zahl grösser als \(l n^\varrho\), ist also
\[\left(1+\frac{1}{n}\right)\left(1+\frac{2}{n}\right)\cdots\left(1+\frac{r-1}{n}\right) > (r-1)!\, l n^{\varrho+1-r},\]
so kann man nach dem Satze XI. den Coefficienten der Function solche Werthe ertheilen, dass sie identisch verschwindet. Da sich die linke Seite jener Ungleichheit bei wachsendem \(n\) der Grenze 1, die rechte aber, falls \(r > \varrho+1\) ist, der Grenze 0 nähert, so kann man unter dieser Bedingung \(n\) immer so gross wählen, dass sie erfüllt ist. Daraus folgt der von Herrn \emph{Weierstrass} (Berliner Monatsberichte 1869) angegebene Satz:

XII. \emph{Zwischen je \(\varrho+2\) gleichändrigen Jacobischen Functionen vom Range \(\varrho\) besteht eine homogene algebraische Gleichung.}

Aus den obigen Entwicklungen, verbunden mit denen des \Go{de-F29-s4}{§ 4} geht hervor, dass die Bedingungen \emph{A.} und \emph{B.} nicht nur nothwendig, sondern auch hinreichend dafür sind, dass eine den \(\sigma\) Gleichungen \Go{de-q-F29-1-1}{(1.)}, \Go{de-F29-s1}{§ 1} genügende Function existirt. Denn zunächst ergänze man das System der \(\sigma\) Perioden \Go{de-q-F29-4-1}{(1.)}, \Go{de-F29-s4}{§ 4} nach den dort entwickelten Regeln zu einem System von \(2\varrho\) Perioden \Go{de-q-F29-4-18}{(18.)}, \Go{de-F29-s4}{§ 4}. Dann giebt es, wie oben gezeigt, eine Function \(\varphi\), welche den Gleichungen \Go{de-q-F29-1-1}{(1.)}, \Go{de-F29-s1}{§ 1} nicht nur für \(\alpha = 1, \ldots \sigma\), sondern sogar für \(\alpha = 1, \ldots 2\varrho\) genügt. Ergänzt man die \(\sigma\) gegebenen Perioden auf mehrere verschiedene Weisen zu \(2\varrho\) Perioden und die \(\sigma\) gegebenen Parameter zu \(2\varrho\) Parametern, und bildet jedes Mal Functionen \(\varphi\) mit diesen \(2\varrho\) Perioden und Parametern, so befriedigt auch eine lineare Verbindung derselben mit constanten Coefficienten die Gleichungen \Go{de-q-F29-1-1}{(1.)}, \Go{de-F29-s1}{§ 1}. Allgemeiner genügt man denselben, indem man in der Function \(\varphi(u_1, \ldots u_\varrho)\) die \NFolio{F29}{42}Grössen \(a_{\lambda\alpha}\), \(b_{\lambda\alpha}\), \(c_\alpha\) für \(\alpha = 1, \ldots \sigma\) als Constante, dagegen für \(\alpha = \sigma+1, \ldots 2\varrho\) als Variable betrachtet, deren Veränderlichkeit durch die Bedingungen \emph{A.} und \emph{B.} beschränkt ist, und das Product aus \(\varphi\) und einer willkürlichen Function dieser Variabeln zwischen solchen Grenzen integrirt, innerhalb deren die Bedingungen \emph{A.} und \emph{B.} niemals zu bestehen aufhören.

\Head{\SecMark{F29-s9}{§ 9. Primitive Perioden}§ 9. Primitive Perioden.}
Zur Vervollständigung des im vorigen Paragraphen erhaltenen Resultates ist noch nachzuweisen, dass es unter den mit \(\varphi\) gleichändrigen Functionen auch solche giebt, für welche die \(2\varrho\) Perioden \(a_{\lambda\alpha}\) primitive sind. Hat \(\varphi\) eine Periode, welche nicht eine ganzzahlige lineare Verbindung der Perioden \(a_{\lambda\alpha}\) ist, so muss sie doch eine Verbindung derselben sein, deren Coefficienten rationale Zahlen sind, weil \(\varphi\) nicht mehr als \(2\varrho\) unabhängige Perioden hat. Sei also\FA{q-F29-9-1}
\[a_\lambda = \frac{1}{n}\sum\limits_{\alpha} n_\alpha a_{\lambda\alpha} \tag{1.}\]
eine solche Periode, wo \(n\), \(n_1\), \(\ldots\) \(n_{2\varrho}\) keinen Divisor gemeinsam haben. Aus der Gleichung\FA{q-F29-9-2}
\[\varphi(u_1+a_1, \ldots u_\varrho+a_\varrho) = E[c+\sum b_\lambda(u_\lambda+\frac{1}{2}a_\lambda)]\varphi(u_1, \ldots u_\varrho) \tag{2.}\]
folgt
\[\varphi(u_1+na_1, \ldots u_\varrho+na_\varrho) = E[nc+\sum nb_\lambda(u_\lambda+\frac{1}{2}na_\lambda)]\varphi(u_1, \ldots u_\varrho).\]
Da nun andererseits der Formel \Go{de-q-F29-1-6}{(6.)}, \Go{de-F29-s1}{§ 1} zufolge
\[\varphi(u_1+na_1, \ldots u_\varrho+na_\varrho) = E[C+\sum\limits_{\lambda}(\sum\limits_{\alpha} n_\alpha b_{\lambda\alpha})(u_\lambda+\frac{1}{2}\sum\limits_{\alpha} n_\alpha a_{\lambda\alpha})]\varphi(u_1, \ldots u_\varrho)\]
ist, so ist\FA{q-F29-9-3}
\[b_\lambda = \frac{1}{n}\sum\limits_{\alpha} n_\alpha b_{\lambda\alpha}, \quad c = \frac{1}{n}(C+g), \tag{3.}\]
wo \(g\) eine ganze Zahl ist. Nach Formel \Go{de-q-F29-1-3}{(3.)}, \Go{de-F29-s1}{§ 1} müssen die Ausdrücke
\[\sum\limits_{\lambda}(a_{\lambda\alpha}b_\lambda-b_{\lambda\alpha}a_\lambda) = g_\alpha\]
ganze Zahlen sein. Nun ist aber
\[ng_\alpha = \sum\limits_{\lambda,\beta}(a_{\lambda\alpha}n_\beta b_{\lambda\beta}-b_{\lambda\alpha}n_\beta a_{\lambda\beta}) = \sum\limits_{\beta} k_{\alpha\beta}n_\beta\]
und daher, wenn \(\frac{l^2}{k}\) der grösste gemeinsame Divisor der Zahlen \(l_{\alpha\beta} = \frac{l^2}{k}l'_{\alpha\beta}\) (also \(k\) das kleinste gemeinschaftliche Vielfache der Elementartheiler \(k_1, \ldots k_\varrho\)) ist,
\[kn_\beta = n\sum\limits_{\alpha} l'_{\alpha\beta}g_\alpha.\] \NFolio{F29}{43}Die Zahlen \(kn\), \(kn_1\), \(\ldots\) \(kn_{2\varrho}\) sind demnach alle durch \(n\) theilbar und mithin ist es auch \(k\).

XIII. \emph{Hat die Function \(\varphi(u_1, \ldots u_\varrho)\) ausser den \(2\varrho\) Perioden \(a_{\lambda\alpha}\) noch eine Periode, von der sich erst das \(n\)-fache aus den gegebenen Perioden zusammensetzen lässt, so ist \(n\) ein Divisor von \(k\).}

Ist \(l = 1\), so ist auch \(k = 1\), und folglich sind die \(2\varrho\) Perioden einer \emph{Jacobi}schen Function erster Ordnung stets primitive.

Man kann voraussetzen, dass in der Gleichung \Go{de-q-F29-9-3}{(3.)} die Zahl \(g\) und in der Gleichung \Go{de-q-F29-9-1}{(1.)} die Zahlen \(n_\alpha\) alle positiv und kleiner als \(n\) sind, und dass die letzteren nicht sämmtlich verschwinden. Die in die Gleichung \Go{de-q-F29-9-2}{(2.)} eingehenden Constanten \(a_\lambda\), \(b_\lambda\), \(c\) können dann nur eine endliche Anzahl verschiedener Werthe annehmen. Sind \(\varphi_\lambda\) \((\lambda = 1, \ldots l)\) \(l\) unabhängige mit \(\varphi\) gleichändrige Functionen, so setze man in der Differenz
\[\varphi(u_1+a_1, \ldots u_\varrho+a_\varrho)-E[c+\sum\limits_{\lambda} b_\lambda(u_\lambda+\frac{1}{2}a_\lambda)]\varphi(u_1, \ldots u_\varrho)\]
für \(\varphi\) den Ausdruck \(\sum x_\lambda\varphi_\lambda\) ein, gebe den Constanten \(a_\lambda\), \(b_\lambda\), \(c\) die eben definirten Werthe und multiplicire die so erhaltenen Functionen. Wären nun die Perioden \(a_{\lambda\alpha}\) für keine der Functionen \(\varphi\) primitive, so müsste für jedes Werthsystem der \(l+\varrho\) Variabeln \(x_\lambda\), \(u_\varkappa\) einer der Factoren dieses Productes verschwinden. Da aber ein Product mehrerer analytischer Functionen nicht für alle Werthe der Variabeln verschwinden kann, ohne dass einer der Factoren identisch verschwindet, so müsste es unter den Perioden \(a_\lambda\) eine solche geben, dass die Gleichung \Go{de-q-F29-9-2}{(2.)} für jede Function \(\varphi\) erfüllt wäre. Ist in dem Ausdruck \Go{de-q-F29-9-1}{(1.)} dieser Periode \(a_\lambda\) etwa \(n_1\) von Null verschieden, so sind \(a_\lambda\), \(a_{\lambda 2}\), \(\ldots\) \(a_{\lambda,2\varrho}\) \(2\varrho\) unabhängige Perioden der \(l\) unabhängigen Functionen \(\varphi_1, \ldots \varphi_l\). Die aus ihnen und den entsprechenden Perioden zweiter Gattung gebildete Determinante ist \(l' = l\frac{n_1}{n}\), also \(l' < l\). Dies widerspricht aber dem Satze X., nach welchem die Anzahl der unabhängigen Functionen mit jenen Perioden nicht grösser als \(l'\) sein kann.

Daran knüpfe ich noch die folgende Bemerkung: Hat eine Function \(\varphi\) zwei Perioden
\[a_\lambda = \frac{1}{n}\sum\limits_{\alpha} n_\alpha a_{\lambda\alpha}, \quad a'_\lambda = \frac{1}{n'}\sum\limits_{\alpha} n'_\alpha a_{\lambda\alpha},\]
die sich nicht ganzzahlig aus den Perioden \(a_{\lambda\alpha}\) zusammensetzen lassen, so entsprechen ihnen die Perioden zweiter Gattung
\[b_\lambda = \frac{1}{n}\sum\limits_{\alpha} n_\alpha b_{\lambda\alpha}, \quad b'_\lambda = \frac{1}{n'}\sum\limits_{\alpha} n'_\alpha b_{\lambda\alpha}.\] \NFolio{F29}{44}Nach Formel \Go{de-q-F29-1-3}{(3.)}, \Go{de-F29-s1}{§ 1} muss nun der Ausdruck
\[\sum\limits_{\lambda}(a_\lambda b'_\lambda-a'_\lambda b_\lambda) = \frac{1}{nn'}\sum\limits_{\alpha,\beta}(n_\alpha a_{\lambda\alpha}n'_\beta b_{\lambda\beta}-n'_\beta a_{\lambda\beta}n_\alpha b_{\lambda\alpha}) = \frac{1}{nn'}\sum\limits_{\alpha,\beta} k_{\alpha\beta}n_\alpha n'_\beta\text{\Sic{f262}}\]
eine ganze Zahl sein, und mithin muss \(\sum\limits_{\alpha,\beta} k_{\alpha\beta}n_\alpha n'_\beta\) durch \(nn'\) theilbar sein. (Vgl. dieses Journal Bd. 96, S. 91.)

\Head{\SecMark{F29-s10}{§ 10. Gerade und ungerade Functionen}§ 10. Gerade und ungerade Functionen.}
Ersetzt man in der Gleichung \Go{de-q-F29-1-1}{(1.)}, \Go{de-F29-s1}{§ 1} \(u_\lambda\) durch \(-u_\lambda-a_{\lambda\alpha}\), so erhält man
\[\varphi(-u_1-a_{1\alpha}, \ldots -u_\varrho-a_{\varrho\alpha}) = E[-c_\alpha+\sum\limits_{\lambda} b_{\lambda\alpha}(u_\lambda+\frac{1}{2}a_{\lambda\alpha})]\varphi(-u_1, \ldots -u_\varrho).\]
Damit also \(\varphi\) eine gerade oder ungerade Function sei, muss\FA{q-F29-10-1}
\[2c_\alpha = h_\alpha \tag{1.}\]
sein, wo die Grössen \(h_\alpha\) ganze Zahlen sind. Ist diese Bedingung erfüllt, so ist \(\varphi(-u_1, \ldots -u_\varrho)\) mit \(\varphi(u_1, \ldots u_\varrho)\) gleichändrig.

Unter den betrachteten Functionen giebt es \(l\) unabhängige \(\varphi_\lambda(u_1, \ldots u_\varrho)\) \((\lambda = 1, \ldots l)\). Jede andere lässt sich linear aus ihnen zusammensetzen, also auch aus den \(2l\) geraden und ungeraden mit \(\varphi\) gleichändrigen Functionen
\[\varphi_\lambda(u_1, \ldots u_\varrho)+\varphi_\lambda(-u_1, \ldots -u_\varrho) \quad \text{und} \quad \varphi_\lambda(u_1, \ldots u_\varrho)-\varphi_\lambda(-u_1, \ldots -u_\varrho).\]
Befinden sich daher unter den \(l\) geraden \(g\) und unter den \(l\) ungeraden \(h\) unabhängige Functionen, so ist \(g+h \geq l\), und weil zwischen den \(g\) geraden und \(h\) ungeraden Functionen keine lineare Relation bestehen kann, auch \(g+h \leq l\), und mithin ist \(g+h = l\). Setzt man also \(g-h = m\), so ist
\[g = \frac{1}{2}(l+m) \quad \text{und} \quad h = \frac{1}{2}(l-m).\]

Die Function \(\Theta(u_\lambda, C_\alpha+N_\alpha)\) ist durch die Gleichungen \Go{de-q-F29-8-14}{(14.)}, \Go{de-F29-s8}{§ 8} bis auf einen constanten Factor genau bestimmt. Ist
\[n'_\beta = -n_\beta-h_\beta+\sum\limits_{\lambda} g_{\lambda\beta}g_{\varrho+\lambda,\beta} = \sum\limits_{\alpha} g_{\alpha\beta}N'_\alpha,\]
so genügt unter der Voraussetzung \Go{de-q-F29-10-1}{(1.)} die Function \(\Theta(u_\lambda, C_\alpha+N'_\alpha)\) denselben Bedingungen, wie die Function \(\Theta(-u_\lambda, C_\alpha+N_\alpha)\). Man kann daher in der einen dieser beiden Functionen den constanten Factor willkürlich wählen, in der andern so, dass
\[\Theta(u_\lambda, C_\alpha+N'_\alpha) = \Theta(-u_\lambda, C_\alpha+N_\alpha)\]
wird. Dies ist nur dann nicht möglich, wenn die Differenzen der Parameter \NFolio{F29}{45}dieser beiden Functionen \(N_\alpha-N'_\alpha=x_\alpha\) ganze Zahlen sind. Da
\[\sum\limits_{\alpha}g_{\alpha\beta}(N_\alpha-N'_\alpha)=n_\beta-n'_\beta=2n_\beta+2c_\beta-\sum\limits_{\lambda}g_{\lambda\beta}g_{\varrho+\lambda,\beta}\]
ist, so ist in diesem Falle nach \Go{de-q-F29-8-4}{(4.)}, \Go{de-F29-s8}{§ 8}
\[\sum\limits_{\alpha}g_{\alpha\beta}x_\alpha=2\sum\limits_{\alpha}g_{\alpha\beta}(N_\alpha+C_\alpha),\]
und mithin sind die doppelten Parameter der Function \(\Theta(u_\lambda, C_\alpha+N_\alpha)\)\FA{q-F29-10-2}
\[2(C_\alpha+N_\alpha)=x_\alpha\tag{2.}\]
ganze Zahlen. Bekanntlich ist dieselbe unter jener Bedingung gerade oder ungerade, je nachdem \(\sum x_\lambda x_{\varrho+\lambda}\) gerade oder ungerade ist. Sind unter diesen Functionen \(g'\) gerade und \(h'\) ungerade, so sind, wie sich aus Formel \Go{de-q-F29-8-16}{(16.)}, \Go{de-F29-s8}{§ 8} leicht ergiebt, die \(g'\) \([h']\) geraden [ungeraden] Functionen \(\Theta(u_\lambda, C_\alpha+N_\alpha)\), deren Parameter den Bedingungen \Go{de-q-F29-10-2}{(2.)} genügen, zusammen mit den Functionen \(\Theta(u_\lambda,\penalty300  C_\alpha+N_\alpha)+\Theta(u_\lambda,\penalty300  C_\alpha+N'_\alpha)\) \([\Theta(u_\lambda,\penalty300  C_\alpha+N_\alpha)-\Theta(u_\lambda,\penalty300  C_\alpha+N'_\alpha)]\), deren Parameter ihnen nicht genügen, die \(g\) \([h]\) geraden [ungeraden] Functionen, und folglich ist \(m=g-h=g'-h'\).

Zwischen den Zahlen \(n_\alpha\) und \(x_\alpha\) bestehen die Beziehungen
\[\sum\limits_{\alpha}g_{\alpha\beta}x_\alpha=2n_\beta+h_\beta-\sum\limits_{\lambda}g_{\lambda\beta}g_{\varrho+\lambda,\beta}.\]
Entsprechen in derselben Weise den Zahlen \(m_\alpha\) die Zahlen \(y_\alpha\), ist also
\[\sum\limits_{\alpha}g_{\alpha\beta}y_\alpha=2m_\beta+h_\beta-\sum\limits_{\lambda}g_{\lambda\beta}g_{\varrho+\lambda,\beta},\]
so ist
\[\sum\limits_{\alpha}g_{\alpha\beta}(x_\alpha-y_\alpha)=2(n_\beta-m_\beta).\]
Die Zahlensysteme \(m_\beta\) und \(n_\beta\) sind folglich \(\pmod{G'}\) congruent oder nicht, je nachdem die Differenzen \(x_\alpha-y_\alpha\) alle gerade sind oder nicht. Man erhält daher alle \(\pmod{G'}\) incongruenten Zahlensysteme \(n_\alpha\), denen ganzzahlige Werthe der Grössen \(x_\alpha\) entsprechen, indem man alle \(\pmod{2}\) incongruenten Zahlensysteme \(x_\alpha\) aufsucht, welche den Congruenzen\FA{q-F29-10-3}
\[\sum\limits_{\gamma}g_{\gamma\alpha}x_\gamma+\sum\limits_{\lambda}g_{\lambda\alpha}g_{\varrho+\lambda,\alpha}+h_\alpha\equiv 0\pmod{2}\tag{3.}\]
genügen. Dann ist \(m\) die Differenz zwischen der Anzahl derjenigen ihrer Lösungen, für welche der Ausdruck \(\sum x_\lambda x_{\varrho+\lambda}\) gerade ist, und derjenigen, für welche er ungerade ist. Bezeichnet man die linke Seite der Congruenz \Go{de-q-F29-10-3}{(3.)} mit \(v_\alpha\), so ist folglich \(2^{2\varrho}m\) gleich der Differenz zwischen der Anzahl der Werthe der \(4\varrho\) Grössen \(x_\gamma\), \(n_\alpha\), für welche der Ausdruck\FA{q-F29-10-4}
\[\sum\limits_{\lambda}x_\lambda x_{\varrho+\lambda}+\sum\limits_{\alpha}n_\alpha v_\alpha\tag{4.}\] \NFolio{F29}{46}gerade ist, und der Anzahl der Werthe, für welche er ungerade ist. Denn ist für ein bestimmtes Werthsystem \(x_\gamma\) eine der Functionen \(v_\alpha\), etwa \(v_\beta\), ungerade, so ist \(n_\beta v_\beta\) gerade oder ungerade, je nachdem \(n_\beta\) gerade oder ungerade ist, und daher ist der Theil jener Differenz, der diesem Werthsystem \(x_\gamma\) und beliebigen \(n_\alpha\) entspricht, gleich Null. Sind aber für ein Werthsystem \(x_\gamma\) die Functionen \(v_\alpha\) alle gerade, so ist der Ausdruck \Go{de-q-F29-10-4}{(4.)} congruent \(\sum x_\lambda x_{\varrho+\lambda}\). Die Differenz der den Congruenzen \(v_\alpha\equiv 0\) genügenden Werthe \(x_\gamma\), für welche dieser Ausdruck gerade oder ungerade ist, ist gleich \(m\), und da man jedes dieser Werthsysteme \(x_\gamma\) mit jedem der \(2^{2\varrho}\) Werthsysteme \(n_\alpha\) verbinden kann, so ist jene Differenz für den Ausdruck \Go{de-q-F29-10-4}{(4.)} gleich \(2^{2\varrho}m\). Derselbe ist \(\pmod{2}\) congruent
\[\sum\limits_{\lambda}x_\lambda x_{\varrho+\lambda}+\sum\limits_{\lambda,\alpha}(g_{\lambda\alpha}x_\lambda n_\alpha+g_{\varrho+\lambda,\alpha}x_{\varrho+\lambda}n_\alpha+g_{\lambda\alpha}g_{\varrho+\lambda,\alpha}n_\alpha^2)+\sum\limits_{\alpha}h_\alpha n_\alpha\]
und geht daher durch die Substitutionen
\[x_\lambda=z_\lambda+\sum\limits_{\alpha}g_{\varrho+\lambda,\alpha}n_\alpha,\quad x_{\varrho+\lambda}=z_{\varrho+\lambda}+\sum\limits_{\alpha}g_{\lambda\alpha}n_\alpha\]
in den Ausdruck
\[\sum\limits_{\lambda}z_\lambda z_{\varrho+\lambda}+\sideset{}{'}\sum\limits_{\alpha,\beta}\sum\limits_{\lambda}(g_{\lambda\alpha}g_{\varrho+\lambda,\beta}+g_{\lambda\beta}g_{\varrho+\lambda,\alpha})n_\alpha n_\beta+\sum\limits_{\alpha}h_\alpha n_\alpha\]
über, der nach Formel \Go{de-q-F29-8-1}{(1.)}, \Go{de-F29-s8}{§ 8} congruent
\[\sum\limits_{\lambda}z_\lambda z_{\varrho+\lambda}+\sideset{}{'}\sum\limits_{\alpha,\beta}k_{\alpha\beta}n_\alpha n_\beta+\sum\limits_{\alpha}h_\alpha n_\alpha\]
ist. Mithin ist
\[\begin{aligned}2^{2\varrho}m&=\sum\limits_{z_1,\ldots z_{2\varrho},n_1,\ldots n_{2\varrho}}(-1)^{\sum\limits_{\lambda}z_\lambda z_{\varrho+\lambda}+\sideset{}{'}\sum\limits_{\alpha,\beta}k_{\alpha\beta}n_\alpha n_\beta+\sum\limits_{\alpha}h_\alpha n_\alpha}\\&=\left(\sum\limits_{z_1,\ldots z_{2\varrho}}(-1)^{\sum\limits_{\lambda}z_\lambda z_{\varrho+\lambda}}\right)\left(\sum\limits_{n_1,\ldots n_{2\varrho}}(-1)^{\sideset{}{'}\sum\limits_{\alpha,\beta}k_{\alpha\beta}n_\alpha n_\beta+\sum\limits_{\alpha}h_\alpha n_\alpha}\right),\end{aligned}\]
wo jeder der Zahlen \(z_1, \ldots z_{2\varrho}\), \(n_1, \ldots n_{2\varrho}\) die Werthe 0 und 1 zu ertheilen sind. Da nun
\[\sum\limits_{z_1,\ldots z_{2\varrho}}(-1)^{\sum\limits_{\lambda}z_\lambda z_{\varrho+\lambda}}=\prod\limits_{\lambda}\left(\sum\limits_{z_\lambda,z_{\varrho+\lambda}}(-1)^{z_\lambda z_{\varrho+\lambda}}\right)=2^\varrho\]
ist, so ist folglich\Fn{Sind die Ausdrücke \[\sum z_\lambda z_{\varrho+\lambda},\ \sideset{}{'}\sum k_{\alpha\beta}n_\alpha n_\beta+\sum h_\alpha n_\alpha\text{ und }\sum z_\lambda z_{\varrho+\lambda}+\sideset{}{'}\sum k_{\alpha\beta}n_\alpha n_\beta+\sum h_\alpha n_\alpha\] für \(r\), \(s\), \(t\) Werthsysteme gerade und für \(u\), \(v\), \(w\) ungerade, so ist \(t=ru+sv\)\Sic{f263}, \(w=rv+su\) und mithin \(t-w=(r-u)(s-v)\). Sind die \(\varrho\) Zahlen \(z_{\varrho+\lambda}\) nicht alle gerade, so hat die Congruenz \(\sum z_{\varrho+\lambda}z_\lambda\equiv 0\) zwischen den \(\varrho\) Unbekannten \(z_\lambda\) ebenso viele Lösungen, wie die Congruenz \(\sum z_{\varrho+\lambda}z_\lambda\equiv 1\). Sind aber die \(\varrho\) Zahlen \(z_{\varrho+\lambda}\) alle gerade, so hat jene Congruenz \(2^\varrho\), diese keine Lösung, und folglich ist \(r-u=2^\varrho\).}\FA{q-F29-10-5}
\[2^\varrho m=\sum\limits_{n_1,\ldots n_{2\varrho}}(-1)^{\sideset{}{'}\sum\limits_{\alpha,\beta}k_{\alpha\beta}n_\alpha n_\beta+\sum\limits_{\alpha}h_\alpha n_\alpha}.\tag{5.}\] \NFolio{F29}{47}Ist das Periodensystem ein normales, so ist daher\FA{q-F29-10-6}
\[2^\varrho m=\sum\limits_{n_1,\ldots n_{2\varrho}}(-1)^{\sum\limits_{\lambda}(k_\lambda n_\lambda n_{\varrho+\lambda}+h_\lambda n_\lambda+h_{\varrho+\lambda}n_{\varrho+\lambda})},\tag{6.}\]
also
\[2^\varrho m=\prod\limits_{\lambda}\left(\sum\limits_{n_\lambda,n_{\varrho+\lambda}}(-1)^{(k_\lambda n_\lambda n_{\varrho+\lambda}+h_\lambda n_\lambda+h_{\varrho+\lambda}n_{\varrho+\lambda})}\right).\]
Ist \(k_\lambda\) gerade, so ist der \(\lambda\)\textsuperscript{te} Factor des Productes gleich
\[\left(\sum\limits_{n_\lambda}(-1)^{h_\lambda n_\lambda}\right)\left(\sum\limits_{n_{\varrho+\lambda}}(-1)^{h_{\varrho+\lambda}n_{\varrho+\lambda}}\right).\]
Sind also die Zahlen \(h_\lambda\) und \(h_{\varrho+\lambda}\) beide gerade, so ist er gleich \(4=(-1)^{h_\lambda h_{\varrho+\lambda}}4\). Ist aber auch nur eine der beiden Zahlen \(h_\lambda\), \(h_{\varrho+\lambda}\) ungerade, so ist er Null. Ist dagegen \(k_\lambda\) ungerade, so ist jener Factor gleich
\[(-1)^{h_\lambda h_{\varrho+\lambda}}\sum\limits_{n_\lambda,n_{\varrho+\lambda}}(-1)^{(n_\lambda+h_{\varrho+\lambda})(n_{\varrho+\lambda}+h_\lambda)}=(-1)^{h_\lambda h_{\varrho+\lambda}}2.\]

Sind folglich auch nur für ein einziges gerades \(k_\lambda\) die entsprechenden Zahlen \(h_\lambda\), \(h_{\varrho+\lambda}\) nicht beide gerade, so ist \(m=0\). Sind aber für jeden Index \(\lambda\), für den \(k_\lambda\) gerade ist, auch \(h_\lambda\) und \(h_{\varrho+\lambda}\) gerade, und sind \(\sigma\) der Zahlen \(k_\lambda\) ungerade und \(\varrho-\sigma\) gerade, so ist
\[2^\varrho m=(-1)^{\sum h_\lambda h_{\varrho+\lambda}}2^{\sigma+2(\varrho-\sigma)}\]
oder
\[m=(-1)^{\sum\limits_{\lambda}h_\lambda h_{\varrho+\lambda}}2^{\varrho-\sigma}.\tag{7.}\]
Aus der Gleichung \Go{de-q-F29-10-6}{(6.)} kann man die allgemeinere Formel \Go{de-q-F29-10-5}{(5.)} folgendermassen herleiten. Nach \Go{de-q-F29-1-6}{(6.)}, \Go{de-F29-s1}{§ 1} ist
\[\varphi(u_1+a_1, \ldots u_\varrho+a_\varrho)=(-1)^{\sideset{}{'}\sum\limits_{\alpha,\beta}k_{\alpha\beta}n_\alpha n_\beta+\sum\limits_{\alpha}h_\alpha n_\alpha}E[\sum b_\lambda(u_\lambda+\frac{1}{2}a_\lambda)]\varphi(u_1, \ldots u_\varrho),\]
und daher ist die Formel \Go{de-q-F29-10-5}{(5.)} gleichbedeutend mit\FA{q-F29-10-8}
\[2^\varrho m\varphi(u_1, \ldots u_\varrho)=\sum E[-\sum b_\lambda(u_\lambda+\frac{1}{2}a_\lambda)]\varphi(u_1+a_1, \ldots u_\varrho+a_\varrho).\tag{8.}\]
Hier durchläuft jede der Zahlen \(n_\alpha\) ein vollständiges Restsystem \(\pmod{2}\), und mithin durchläuft \(\frac{1}{2}a_\lambda\), \(\frac{1}{2}b_\lambda\) ein vollständiges System incongruenter halber Perioden. Folglich ist die Summe \Go{de-q-F29-10-8}{(8.)} und daher auch die Summe \Go{de-q-F29-10-5}{(5.)} von der Wahl des Periodensystems unabhängig. Besteht die Gleichung \Go{de-q-F29-10-5}{(5.)} also für ein normales Periodensystem, so folgt daraus ihre allgemeine Gültigkeit.

Nach dieser Formel ist \(2^\varrho m\) gleich der Differenz zwischen der Anzahl der Lösungen der Congruenzen \(\sideset{}{'}\sum k_{\alpha\beta}n_\alpha n_\beta+\sum h_\alpha n_\alpha\equiv 0\) und der Anzahl der \NFolio{F29}{48}Lösungen der Congruenzen \(\sideset{}{'}\sum k_{\alpha\beta}n_\alpha n_\beta+\sum h_\alpha n_\alpha\equiv 1\pmod{2}\). Mit Hülfe der Untersuchungen des Herrn \emph{Camille Jordan} über die Reduction quadratischer Congruenzen (Journal de \emph{Liouville} Sér. 2, tom. 17, p. 368) und der Sätze von \emph{H. J. Steffen\Sic{f264} Smith} über die arithmetischen Invarianten der Geschlechter quadratischer Formen (Proc. of the royal soc. of London, vol. XVI, p. 197) kann man diese Anzahlen bestimmen und gelangt so zu folgendem Resultat: Ist
\[r_{\alpha\alpha}=2h_\alpha,\quad r_{\alpha\beta}=r_{\beta\alpha}=k_{\alpha\beta}\qquad(\alpha<\beta),\]
und sind in dem symmetrischen System
\[r_{\alpha\beta}\qquad(\alpha,\beta=1,\ldots 2\varrho)\]
die Determinanten \((\tau+1)\)\textsuperscript{ten} Grades alle gerade, die \(\tau\)\textsuperscript{ten} Grades aber nicht alle, so ist \(\tau\) eine gerade Zahl \(2\sigma\), und unter den ungeraden Determinanten \((2\sigma)\)\textsuperscript{ten} Grades befinden sich auch Hauptdeterminanten. Dieselben sind sämmtlich congruent \((-1)^\sigma\pmod{4}\). Sei \(2t\) der grösste gemeinsame Divisor der Hauptdeterminanten \((2\sigma+1)\)\textsuperscript{ten} Grades des Systems \(r_{\alpha\beta}\). Ist dann \(t\) gerade, so sind die ungeraden Hauptdeterminanten \(2\sigma\)\textsuperscript{ten} Grades alle \(\pmod{8}\) unter einander congruent. Ist \(s\) irgend eine derselben (und ist \(s=1\) für \(\sigma=0\)), so ist
\[m=(-1)^{\frac{s^2-1}{8}}2^{\varrho-\sigma}\quad\text{oder}\quad 0,\tag{9.}\]
je nachdem \(t\) gerade oder ungerade ist.

Zürich, December 1883.

\ShortRule
\Center{Druck und Verlag von \Sperr{Georg Reimer} in Berlin.}
\selectlanguage{german}\frenchspacing
\UnitStart{F30}{1}{1884d. Theorie der Jacobischen Functionen. Abh. 2}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 97 (1884), pp.~188–223}
\NFolio{F30}{188}\ChapTitle{Ueber die Grundlagen der Theorie der \emph{Jacobi}schen Functionen.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\Head{\SecMark{F30-h2661}{Abhandlung 2}Abhandlung 2.}
\ShortRule
In dem ersten Theile dieser Arbeit, den ich im Folgenden mit \emph{J. F.} citiren werde, habe ich die Gleichungen und Ungleichheiten ermittelt, welche nothwendig und hinreichend sind, damit \(4\varrho^2\) Grössen die Perioden erster und zweiter Gattung einer \emph{Jacobi}schen Function vom Range \(\varrho\) sein können. Um die Ungleichheitsbedingungen zu erhalten, habe ich aus der gegebenen Function durch Einführung neuer Variabeln \(x_\alpha\) und Multiplication mit einer \emph{Jacobi}schen Function nullter Ordnung eine andere abgeleitet, deren Norm ungeändert bleibt, wenn irgend eine der Grössen \(x_\alpha\) um 1 vermehrt wird. Dieser Umstand veranlasste mich, jene Norm nach Potenzen der Variabeln \(E[x_\alpha]\) in eine unendliche Reihe zu entwickeln. Dabei gelangte ich zu einer merkwürdigen Darstellung der \emph{Jacobi}schen Functionen, welche zuerst Herr \emph{Kronecker} in seinen berühmten Untersuchungen über die complexe Multiplication der elliptischen Functionen entwickelt hat (\Go{de-F11}{Zur Theorie der elliptischen Functionen}, Sitzungsberichte der Berliner Akademie, April 1883, III. (\(C_0\))). In die gewöhnliche Darstellung einer \emph{Jacobi}schen Function vom Range \(\varrho\) durch eine \(\varrho\)-fach unendliche Reihe, deren Glieder \emph{Jacobi}sche Functionen nullter Ordnung sind, gehen die \(2\varrho\) Perioden in unsymmetrischer Weise ein, insofern die Vermehrung der Variabeln um \(\varrho\) der Perioden jedes Glied der Reihe ungeändert lässt (von einem gemeinsamen Exponentialfactor abgesehen), während die Vermehrung um eine der \(\varrho\) andern die verschiedenen Glieder der Reihe in einander überführt. Da für eine \emph{Jacobi}sche Function nullter Ordnung die Zahlen \(k_{\alpha\beta}\) sämmtlich verschwinden, muss man, um diese Reihenentwicklung zu erhalten, erst aus dem gegebenen Periodensystem ein solches ableiten, für das \(k_{\alpha\beta} = 0\) ist, falls beide Indices \(\leq \varrho\) sind. Die \NFolio{F30}{189}hier benutzte Darstellung einer solchen Function durch eine \(2\varrho\)-fach unendliche Reihe (\Go{de-F30-s2}{§ 2}--6) ist dagegen in Bezug auf alle Perioden symmetrisch, und setzt, was besonders bemerkenswerth ist, keinerlei arithmetische Umformungen voraus. Mit Hülfe derselben kann man daher den Satz, dass die Anzahl der linear unabhängigen gleichändrigen \emph{Jacobi}schen Functionen gleich der \emph{Quadratwurzel} aus der Determinante \(|k_{\alpha\beta}|\) ist (\Go{de-F30-s7}{§ 7}), und die Formeln für die Anzahl der linear unabhängigen Functionen, die gerade oder ungerade sind, (\Go{de-F30-s8}{§§ 8}, 9) fast ohne jede Hülfe der Theorie der linearen und alternirenden bilinearen Formen mit ganzen Coefficienten ableiten. Unentbehrlich ist nur ein arithmetischer Satz, der sich auf die Vergleichung zweier periodischen Gebiete bezieht, von denen das eine einen Theil des andern bildet. Der Vollständigkeit halber habe ich für denselben einen auf \emph{Dirichlets} Principien (dieses Journal Bd. 19, S. 329) beruhenden und nach seinen Andeutungen (dieses Journal Bd. 40, S. 216) ausgeführten \emph{analytischen} Beweis angegeben (\Go{de-F30-s1}{§ 1}).

Zum Schluss (\Go{de-F30-s10}{§§ 10}, 11) entwickle ich eine Formel, welche eine Verallgemeinerung der von Herrn \emph{Prym} als \emph{Riemann}sche \emph{Thetaformel} bezeichneten Relation ist.

\Head{\SecMark{F30-s1}{§ 1. Die Anzahl der in Bezug auf ein System von Moduln incongruenten Systeme von Zahlen}§ 1. Die Anzahl der in Bezug auf ein System von Moduln incongruenten Systeme von Zahlen.}
Ist die aus den \(\sigma^2\) ganzen Zahlen \(k_{\alpha\beta}(\alpha,\penalty300  \beta = 1,\penalty300  \ldots \sigma)\) gebildete Determinante \(\sigma\)-ten Grades von Null verschieden, so giebt es nur eine endliche Anzahl von Systemen rationaler Zahlen \(r_\alpha\), die den Ungleichheiten\FA{q-F30-1-1}
\[0 \leq r_\alpha < 1 \tag{1.}\]
genügen, und für welche die \(\sigma\) Ausdrücke\FA{q-F30-1-2}
\[\sum\limits_\alpha k_{\alpha\beta} r_\alpha = m_\beta \tag{2.}\]
ganze Zahlen sind. Denn den Ungleichheiten \Go{de-q-F30-1-1}{(1.)} zufolge liegen die Zahlen \(m_\beta\) zwischen bestimmten, von den Zahlen \(k_{\alpha\beta}\) abhängigen, endlichen Grenzen, zwischen denen es nur eine endliche Anzahl von Systemen ganzer Zahlen \(m_\beta\) giebt. Jedem derselben entspricht nur ein System von Zahlen \(r_\alpha\), das die Gleichungen \Go{de-q-F30-1-2}{(2.)} befriedigt, also höchstens ein solches System, das zugleich den Bedingungen \Go{de-q-F30-1-1}{(1.)} genügt. Ist \(t\) die Anzahl jener Grössensysteme \(r_\alpha\), sind \(n_1, \ldots n_\sigma\) ganze Zahlen und ist \(n_\alpha + r_\alpha = r'_\alpha\), so ist \(n_\alpha \leq r'_\alpha < n_\alpha + 1\) \NFolio{F30}{190}und die \(\sigma\) Ausdrücke \(\sum\limits_\alpha k_{\alpha\beta} r'_\alpha\) sind ganze Zahlen. Zugleich sind die \(t\) Systeme von Grössen \(r_\alpha\)\Sic{f265} die einzigen, welche diesen Bedingungen genügen. Ist also \(g\) eine positive ganze Zahl, so ist die Anzahl der Systeme von Grössen \(r_\alpha\), die den Ungleichheiten \(0 \leq r_\alpha < g\) genügen, und für welche die Ausdrücke \Go{de-q-F30-1-2}{(2.)} ganze Zahlen sind, \(T = tg^\sigma\). Setzt man \(r_\alpha = gx_\alpha\), \(m_\beta = gy_\beta\), so ist\FA{q-F30-1-3}
\[\sum\limits_\alpha k_{\alpha\beta} x_\alpha = y_\beta, \tag{3.}\]
und \(T\) ist die Anzahl der den Bedingungen
\[0 \leq x_\alpha < 1 \tag{4.}\]
genügenden Systeme von Grössen \(x_\alpha\), für welche die Ausdrücke \(gy_\beta\) ganze Zahlen sind. Daher ist, wenn \(g\) über alle Grenzen wächst,
\[t = \lim \frac{T}{g^\sigma} = \int \ldots \int dy_1 \ldots dy_\sigma,\]
wo die Grenzen des \(\sigma\)-fachen Integrals so zu wählen sind, dass die den Grössen \(y_\beta\) vermöge der Gleichungen \Go{de-q-F30-1-3}{(3.)} entsprechenden Grössen \(x_\alpha\) sich von 0 bis 1 bewegen. Führt man also die Grössen \(x_\alpha\) als Integrationsvariabeln ein, und bezeichnet man den absoluten Werth der Functionaldeterminante \(\left|\frac{\partial y_\alpha}{\partial x_\beta}\right| = |k_{\alpha\beta}|\) mit \(k\), so ist
\[t = \int_0^1 \ldots \int_0^1 k dx_1 \ldots dx_\sigma = k.\]
Die Anzahl der den Ungleichheiten \Go{de-q-F30-1-1}{(1.)} genügenden, oder allgemeiner die Anzahl der mod. 1 verschiedenen Grössensysteme \(r_\alpha\), für welche die Ausdrücke \Go{de-q-F30-1-2}{(2.)} ganze Zahlen sind, ist demnach gleich dem absoluten Werthe der Determinante \(|k_{\alpha\beta}|\).

\Head{\SecMark{F30-s2}{§ 2. Die Ungleichheitsbedingungen für die Perioden}§ 2. Die Ungleichheitsbedingungen für die Perioden.}
Ich nehme an, dass die Grössen
\[a_{\alpha\beta}, \quad b_{\alpha\beta} \qquad (\alpha, \beta = 1, \ldots 2\varrho)\]
folgenden Bedingungen genügen:

\emph{A.} Bewegt sich \(\lambda\) von 1 bis \(\varrho\), so ist\FA{q-F30-2-1}
\[\sum\limits_\lambda (a_{\lambda\alpha} b_{\lambda\beta} - b_{\lambda\alpha} a_{\lambda\beta}) = k_{\alpha\beta} \tag{1.}\]
und\FA{q-F30-2-2}
\[\sum\limits_\lambda (a_{\varrho+\lambda,\alpha} b_{\varrho+\lambda,\beta} - b_{\varrho+\lambda,\alpha} a_{\varrho+\lambda,\beta}) = -k_{\alpha\beta}, \tag{2.}\]
wo die Grössen \(k_{\alpha\beta}\) ganze Zahlen sind (\emph{J. F.} \Go{de-F29-s1}{§ 1}).

\NFolio{F30}{191}\emph{B.} Der Ausdruck\FA{q-F30-2-3}
\[i\sum\limits_{\alpha,\beta} k_{\alpha\beta} x_\alpha x_\beta^{(0)} \tag{3.}\]
ist unter den Bedingungen\FA{q-F30-2-4}
\[\sum\limits_\alpha a_{\lambda\alpha} x_\alpha = 0 \tag{4.}\]
eine negative Form (d. h. er verschwindet nur, wenn die Variabeln sämmtlich Null sind, und ist sonst beständig negativ), und unter den Bedingungen\FA{q-F30-2-5}
\[\sum\limits_\alpha a_{\varrho+\lambda,\alpha} x_\alpha = 0 \tag{5.}\]
eine positive Form (\emph{J. F.} \Go{de-F29-s2}{§ 2}).

Befriedigen die Grössen \(x_\alpha\) sowohl die Gleichungen \Go{de-q-F30-2-4}{(4.)} als auch die Gleichungen \Go{de-q-F30-2-5}{(5.)}, so ist daher die Form \Go{de-q-F30-2-3}{(3.)} sowohl negativ als auch positiv, also gleich Null, und folglich sind die Grössen \(x_\alpha\) sämmtlich Null. Da also den \(2\varrho\) Gleichungen \Go{de-q-F30-2-4}{(4.)} und \Go{de-q-F30-2-5}{(5.)} nur durch verschwindende Werthe der \(2\varrho\) Unbekannten \(x_\alpha\) genügt wird, so ist die aus ihren Coefficienten gebildete Determinante \(2\varrho\)-ten Grades\FA{q-F30-2-6}
\[|a_{\alpha\beta}| \tag{6.} \qquad (\alpha, \beta = 1, \ldots 2\varrho)\]
von Null verschieden. Folglich giebt es stets ein und nur ein System von Grössen \(c_{\alpha\beta}\), die den Gleichungen\FA{q-F30-2-7}
\[b_{\alpha\beta} = \sum\limits_\gamma c_{\alpha\gamma} a_{\gamma\beta} = \sum\limits_\lambda (c_{\alpha\lambda} a_{\lambda\beta} + c_{\alpha,\varrho+\lambda} a_{\varrho+\lambda,\beta}) \tag{7.}\]
genügen, wo sich \(\gamma\) von 1 bis \(2\varrho\) bewegt. Aus den Gleichungen \Go{de-q-F30-2-1}{(1.)} und \Go{de-q-F30-2-2}{(2.)} folgt \Fn{Dass unter den Voraussetzungen \Go{de-q-F30-2-8}{(8.)} die Determinante \Go{de-q-F30-2-6}{(6.)} von Null verschieden ist folgt auch aus \emph{J. F.} Satz V.}\FA{q-F30-2-8}
\[\sum\limits_\gamma (a_{\gamma\alpha} b_{\gamma\beta} - b_{\gamma\alpha} a_{\gamma\beta}) = 0. \tag{8.}\]

Mithin ist \(\sum\limits_{\gamma,\delta} a_{\gamma\alpha} c_{\gamma\delta} a_{\delta\beta} - \sum\limits_{\gamma,\delta} c_{\gamma\delta} a_{\delta\alpha} a_{\gamma\beta} = 0\), oder wenn man in der zweiten Summe \(\gamma\) mit \(\delta\) vertauscht, \(\sum\limits_{\gamma,\delta} a_{\gamma\alpha} a_{\delta\beta} (c_{\gamma\delta} - c_{\delta\gamma}) = 0\), und daher, weil die Determinante \Go{de-q-F30-2-6}{(6.)} von Null verschieden ist,\FA{q-F30-2-9}
\[c_{\alpha\beta} = c_{\beta\alpha}. \tag{9.}\]

Unter den \(2\varrho\) Bedingungen
\[\sum\limits_\alpha a_{\lambda\alpha} y_\alpha = 0, \quad \sum\limits_\alpha a_{\varrho+\lambda,\alpha} z_\alpha = 0\]
ist der Ausdruck
\[i\sum\limits_{\alpha,\beta} k_{\alpha\beta} z_\alpha z_\beta^{(0)} - i\sum\limits_{\alpha,\beta} k_{\alpha\beta} y_\alpha y_\beta^{(0)}\]
eine positive Form, weil jeder der beiden Summanden für sich eine solche \NFolio{F30}{192}ist. Setzt man \(y_\alpha = z_\alpha - x_\alpha\), so ergiebt sich daraus, dass die Form
\[i\sum\limits_{\alpha,\beta} k_{\alpha\beta} (z_\alpha x_\beta^{(0)} - z_\alpha^{(0)} x_\beta - x_\alpha x_\beta^{(0)}),\]
welche der imaginäre Theil der Form
\[-\sum\limits_{\alpha,\beta} k_{\alpha\beta} (z_\alpha x_\beta^{(0)} - \tfrac{1}{2} x_\alpha x_\beta^{(0)})\]
ist, unter den Bedingungen
\[\sum\limits_\alpha a_{\lambda\alpha} z_\alpha = \sum a_{\lambda\alpha} x_\alpha, \quad \sum a_{\varrho+\lambda,\alpha} z_\alpha = 0\]
eine positive ist. Durch diese Gleichungen wird, weil die Determinante \Go{de-q-F30-2-6}{(6.)} von Null verschieden ist, die Veränderlichkeit der Grössen \(x_\alpha\) nicht beschränkt. Nun ist aber
\[\begin{aligned} k_{\alpha\beta} = \sum\limits_\varkappa (\alpha_{\varkappa\alpha} b_{\varkappa\beta} - b_{\varkappa\alpha} a_{\varkappa\beta}) &= \sum\limits_{\varkappa,\lambda} a_{\varkappa\alpha} c_{\varkappa\lambda} a_{\lambda\beta} + \sum\limits_{\varkappa,\lambda} a_{\varkappa\alpha} c_{\varkappa,\varrho+\lambda} a_{\varrho+\lambda,\beta} \\ &\quad - \sum\limits_{\varkappa,\lambda} c_{\varkappa\lambda} a_{\lambda\alpha} a_{\varkappa\beta} - \sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} a_{\varrho+\lambda,\alpha} a_{\varkappa\beta}, \end{aligned}\text{\Sic{f266}}\]
oder weil nach \Go{de-q-F30-2-9}{(9.)} die erste Summe der dritten gleich ist,\FA{q-F30-2-10}
\[k_{\alpha\beta} = \sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} (a_{\varkappa\alpha} a_{\varrho+\lambda,\beta} - a_{\varkappa\beta} a_{\varrho+\lambda,\alpha}), \tag{10.}\]
und mithin
\[\sum\limits_\alpha k_{\alpha\beta} z_\alpha = \sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} (a_{\varrho+\lambda,\beta} \sum\limits_\alpha a_{\varkappa\alpha} z_\alpha - a_{\varkappa\beta} \sum\limits_\alpha a_{\varrho+\lambda,\alpha} z_\alpha) = \sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} a_{\varrho+\lambda,\beta} \sum\limits_\alpha a_{\varkappa\alpha} x_\alpha.\]
Folglich ist der imaginäre Theil des Ausdrucks
\[-\sum\limits_{\alpha,\beta} (\sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} a_{\varkappa\alpha} a_{\varrho+\lambda,\beta} - \tfrac{1}{2} k_{\alpha\beta}) x_\alpha x_\beta^{(0)} = \sum t_{\alpha\beta} x_\alpha x_\beta^{(0)}\]
eine positive Form. Da nach Gleichung \Go{de-q-F30-2-10}{(10.)} \(t_{\alpha\beta} = t_{\beta\alpha}\) ist, so ist auch, wenn man \(t_{\alpha\beta} = r_{\alpha\beta} + is_{\alpha\beta}\) setzt, \(s_{\alpha\beta} = s_{\beta\alpha}\). Ist \(x_\alpha = \xi_\alpha + i\eta_\alpha\), so ist
\[\sum\limits_{\alpha,\beta} s_{\alpha\beta} x_\alpha x_\beta^{(0)} = \sum s_{\alpha\beta} (\xi_\alpha + i\eta_\alpha)(\xi_\beta - i\eta_\beta) = \sum s_{\alpha\beta} \xi_\alpha \xi_\beta + \sum s_{\alpha\beta} \eta_\alpha \eta_\beta.\]
Damit also diese Form für conjugirt complexe Werthe der entsprechenden Variabeln eine positive sei, reicht es hin, dass die reelle quadratische Form \(\sum s_{\alpha\beta} n_\alpha n_\beta\) der reellen Variabeln \(n_\alpha\) eine positive ist. Demnach ist die Forderung \emph{B.} der Bedingung äquivalent, dass der imaginäre Theil des Ausdrucks
\[-\sum\limits_{\alpha,\beta} (\sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} a_{\varkappa\alpha} a_{\varrho+\lambda,\beta} - \tfrac{1}{2} k_{\alpha\beta}) n_\alpha n_\beta,\]
oder wenn man
\[\sum\limits_\alpha a_{\gamma\alpha} n_\alpha = a_\gamma, \quad \sum\limits_\alpha b_{\gamma\alpha} n_\alpha = b_\gamma \tag{11.}\]
setzt, der des Ausdrucks
\[-\sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} a_\varkappa a_{\varrho+\lambda}\]
eine positive Form ist. Aus den Gleichungen \Go{de-q-F30-2-7}{(7.)} folgt\NFolio{F30}{193}\FA{q-F30-2-12}
\[b_\gamma = \sum\limits_\alpha c_{\gamma\alpha} a_\alpha = \sum\limits_\lambda (c_{\gamma\lambda} a_\lambda + c_{\gamma,\varrho+\lambda} a_{\varrho+\lambda}). \tag{12.}\]
Daher ist der imaginäre Theil des Ausdrucks\FA{q-F30-2-13}
\[-\sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} a_\varkappa a_{\varrho+\lambda} = \sum\limits_{\varkappa,\lambda} c_{\varkappa\lambda} a_\varkappa a_\lambda - \sum\limits_\lambda a_\lambda b_\lambda = \sum\limits_{\varkappa,\lambda} c_{\varrho+\varkappa,\varrho+\lambda} a_{\varrho+\varkappa} a_{\varrho+\lambda} - \sum\limits_\lambda a_{\varrho+\lambda} b_{\varrho+\lambda} \tag{13.}\]
eine positive Form der reellen Variabeln \(n_\alpha\).

Geht also die quadratische Form \(2i\sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} u_\varkappa u_{\varrho+\lambda}\) der \(2\varrho\) Variabeln \(u_\alpha\), deren Determinante gleich \(|c_{\varkappa,\varrho+\lambda}|^2\) ist, durch die Substitution
\[u_\gamma = \sum\limits_\alpha a_{\gamma\alpha} x_\alpha \tag{14.}\]
in \(f(x_1, \ldots x_{2\varrho})\) über, so ist für reelle Werthe der Variabeln \(x_\alpha\) der reelle Theil von \(f\) eine positive Form. Die Determinante der quadratischen Form \(f\) ist \(D = |c_{\varkappa,\varrho+\lambda}|^2 |a_{\alpha\beta}|^2\). Nach Formel \Go{de-q-F30-2-7}{(7.)} ergiebt sich aber durch Zusammensetzung der beiden Determinanten
\[\begin{vmatrix} 1 & \ldots & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & 1 & 0 & \ldots & 0 \\ c_{11} & \ldots & c_{1\varrho} & c_{1,\varrho+1} & \ldots & c_{1,2\varrho} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ c_{\varrho 1} & \ldots & c_{\varrho\varrho} & c_{\varrho,\varrho+1} & \ldots & c_{\varrho,2\varrho} \end{vmatrix} \begin{vmatrix} a_{11} & \ldots & a_{1\varrho} & a_{1,\varrho+1} & \ldots & a_{1,2\varrho} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho 1} & \ldots & a_{\varrho\varrho} & a_{\varrho,\varrho+1} & \ldots & a_{\varrho,2\varrho} \\ a_{\varrho+1,1} & \ldots & a_{\varrho+1,\varrho} & a_{\varrho+1,\varrho+1} & \ldots & a_{\varrho+1,2\varrho} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{2\varrho,1} & \ldots & a_{2\varrho,\varrho} & a_{2\varrho,\varrho+1} & \ldots & a_{2\varrho,2\varrho} \end{vmatrix}\]
die Determinante
\[\begin{vmatrix} a_{11} & \ldots & a_{1,2\varrho} \\ \dots & \dots & \dots \\ a_{\varrho 1} & \ldots & a_{\varrho,2\varrho} \\ b_{11} & \ldots & b_{1,2\varrho} \\ \dots & \dots & \dots \\ b_{\varrho 1} & \ldots & b_{\varrho,2\varrho} \end{vmatrix} = \pm l,\]
und daher ist \(D = l^2\). Zu demselben Resultate kann man auch so gelangen: Setzt man
\[u_\gamma = \sum a_{\gamma\alpha} x_\alpha, \quad u'_\gamma = \sum a_{\gamma\alpha} x'_\alpha,\]
so ist nach Gleichung \Go{de-q-F30-2-10}{(10.)}
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta} x_\alpha x'_\beta = \sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} (u_\varkappa u'_{\varrho+\lambda} - u_{\varrho+\lambda} u'_\varkappa). \tag{15.}\]
Folglich ist die Determinante der letzteren bilinearen Form, mit dem Quadrate der Substitutionsdeterminante multiplicirt, gleich der Determinante der ersteren Form
\[|c_{\varkappa,\varrho+\lambda}|^2 |a_{\alpha\beta}|^2 = |k_{\alpha\beta}| = l^2.\]

\NFolio{F30}{194}Für die folgende Untersuchung ist von besonderer Wichtigkeit die \emph{Jacobi}sche Function nullter Ordnung
\[E[\tfrac{1}{2} \sum\limits_{\alpha,\beta} c_{\alpha\beta} u_\alpha u_\beta] = F(u_1, \ldots u_\varrho, u_{\varrho+1}, \ldots u_{2\varrho}), \tag{16.}\]
die ich auch kurz mit \(F(u_\lambda, u_{\varrho+\lambda})\) bezeichnen werde. Sind \(r_1, \ldots r_{2\varrho}\) beliebige Grössen, und setzt man\FA{q-F30-2-17}
\[A_\gamma = \sum\limits_\alpha a_{\gamma\alpha} r_\alpha, \quad B_\gamma = \sum\limits_\alpha b_{\gamma\alpha} r_\alpha, \tag{17.}\]
so ist nach Gleichung \Go{de-q-F30-2-12}{(12.)}\FA{q-F30-2-18}
\[F(u_\lambda + A_\lambda, u_{\varrho+\lambda} + A_{\varrho+\lambda}) = F(u_\lambda, u_{\varrho+\lambda}) E[\sum\limits_\gamma B_\gamma (u_\gamma + \tfrac{1}{2} A_\gamma)]. \tag{18.}\]
Ich bezeichne das System der \(2\varrho\) Grössen \(r_\alpha\) mit \(R\) und setze
\[\left\{ \begin{aligned} F[R](u_\lambda, u_{\varrho+\lambda}) &= F(u_\lambda + A_\lambda, u_{\varrho+\lambda}) E[-\sum\limits_\lambda B_\lambda (u_\lambda + \tfrac{1}{2} A_\lambda)] \\ &= F(u_\lambda, u_{\varrho+\lambda} - A_{\varrho+\lambda}) E[\sum\limits_\lambda B_{\varrho+\lambda} (u_{\varrho+\lambda} - \tfrac{1}{2} A_{\varrho+\lambda})]. \end{aligned} \right. \tag{19.}\]
Ist \(S\) das System der \(2\varrho\) Grössen \(s_\alpha\), und ist\FA{q-F30-2-20}
\[A'_\gamma = \sum\limits_\alpha a_{\gamma\alpha} s_\alpha, \quad B'_\gamma = \sum\limits_\alpha b_{\gamma\alpha} s_\alpha, \tag{20.}\]
so ist nach Gleichung \Go{de-q-F30-2-8}{(8.)}
\[\sum\limits_\gamma (A_\gamma B'_\gamma - B_\gamma A'_\gamma) = 0. \tag{21.}\]
Ich bediene mich im Folgenden der Bezeichnungen (vgl. dieses Journal Bd. 89, S. 190)
\[|R, S| = \sum\limits_\lambda (A_\lambda B'_\lambda - B_\lambda A'_\lambda) = -\sum\limits_\lambda (A_{\varrho+\lambda} B'_{\varrho+\lambda} - B_{\varrho+\lambda} A'_{\varrho+\lambda}) = \sum\limits_{\alpha,\beta} k_{\alpha\beta} r_\alpha s_\beta, \tag{22.}\]
\[\FA{q-F30-2-23}\mathopen{}[R, S] = E[\tfrac{1}{2} |R, S|], \quad (R, S) = E[|R, S|] = [R, S]^2, \tag{23.}\]
so dass
\[1 : [R, S] = [S, R] = [R, -S] = [-R, S] \tag{24.}\]
ist. Dann ist (vgl. die Entwicklungen des Herrn \emph{Weierstrass}, die Herr \emph{Schottky}, Abriss einer Theorie der \emph{Abel}schen Functionen von drei Variabeln, \Go{de-F30-s1}{§ 1} mittheilt.)\FA{q-F30-2-25}
\[\left\{ \begin{aligned} F[R+S](u_\lambda, u_{\varrho+\lambda}) &= [S, R] F[R](u_\lambda + A'_\lambda, u_{\varrho+\lambda}) E[-\sum\limits_\lambda B'_\lambda (u_\lambda + \tfrac{1}{2} A'_\lambda)] \\ &= [R, S] F[R](u_\lambda, u_{\varrho+\lambda} - A'_{\varrho+\lambda}) E[\sum\limits_\lambda B'_{\varrho+\lambda} (u_{\varrho+\lambda} - \tfrac{1}{2} A'_{\varrho+\lambda})] \end{aligned} \right. \tag{25.}\]
und\FA{q-F30-2-26}
\[F[R](u_\lambda + A'_\lambda, u_{\varrho+\lambda} + A'_{\varrho+\lambda}) = (R, S) F[R](u_\lambda, u_{\varrho+\lambda}) E[\sum\limits_\gamma B'_\gamma (u_\gamma + \tfrac{1}{2} A'_\gamma)]. \tag{26.}\]

\NFolio{F30}{195}\Head{\SecMark{F30-s3}{§ 3. Conjugirt complexe Jacobische Functionen}§ 3. Conjugirt complexe \emph{Jacobi}sche Functionen.}
Sind die Grössen \(a_{\lambda\alpha}\), \(b_{\lambda\alpha}(\lambda = 1,\penalty300  \ldots \varrho; \alpha = 1,\penalty300  \ldots 2\varrho)\) die \(2\varrho\) Perioden einer \emph{Jacobi}schen Function \(\varphi(u_1, \ldots u_\varrho)\), so werden die oben gemachten Voraussetzungen erfüllt, wenn man\FA{q-F30-3-1}
\[a_{\varrho+\lambda,\alpha} = a_{\lambda\alpha}^{(0)}, \quad b_{\varrho+\lambda,\alpha} = -b_{\lambda\alpha}^{(0)} \tag{1.}\]
setzt \Fn{Man kann jenen Voraussetzungen auch in folgender Art genügen: Da die beiden alternirenden bilinearen Formen \(\sum k_{\alpha\beta} x_\alpha x'_\beta\) und \(-\sum k_{\alpha\beta} y_\alpha y'_\beta\) die nämlichen Invarianten haben, so sind sie äquivalent (dieses Journal Bd. 86 S. 165), es giebt also cogrediente unimodulare Substitutionen \[x_\gamma = \sum\limits_\alpha g_{\gamma\alpha} y_\alpha, \quad x'_\gamma = \sum\limits_\alpha g_{\gamma\alpha} y'_\alpha,\] welche die erste in die zweite überführen. Dann erfüllen die Grössen \[a_{\varrho+\lambda,\alpha} = \sum\limits_\gamma a_{\lambda\gamma} g_{\gamma\alpha}, \quad b_{\varrho+\lambda,\alpha} = \sum\limits_\gamma b_{\lambda\gamma} g_{\gamma\alpha}\] die obigen Bedingungen. Eine Function \(\varphi\) mit den Perioden \(a_{\lambda\alpha}\), \(b_{\lambda\alpha}\) hat auch die Grössen \(a_{\varrho+\lambda,\alpha}\), \(b_{\varrho+\lambda,\alpha}\) zu Perioden. Ist \[\sum k_{\alpha\beta} x_\alpha x'_\beta = \sum k_\lambda (x_\lambda x'_{\varrho+\lambda} - x_{\varrho+\lambda} x'_\lambda)\] die Normalform, so geht sie durch die Substitutionen \[x_\lambda = -y_\lambda, \quad x_{\varrho+\lambda} = y_{\varrho+\lambda}\] und die cogredienten in \(-\sum k_{\alpha\beta} y_\alpha y'_\beta\) über.}. Alsdann ist nach \Go{de-q-F30-2-7}{(7.)} und \Go{de-q-F30-2-9}{(9.)} \Go{de-F30-s2}{§ 2}\FA{q-F30-3-2}
\[c_{\varkappa\lambda}^{(0)} = -c_{\varrho+\varkappa,\varrho+\lambda}, \quad c_{\varkappa,\varrho+\lambda}^{(0)} = -c_{\lambda,\varrho+\varkappa}. \tag{2.}\]
Man kann in diesem Falle die Ungleichheit \Go{de-q-F30-2-13}{(13.)} \Go{de-F30-s2}{§ 2} auf eine andere Form bringen, die ich hier direct ableiten will. Unter den Bedingungen
\[\sum\limits_\beta a_{\varrho+\varkappa,\beta} x_\beta = 0 \quad \text{oder} \quad \sum\limits_\beta a_{\varkappa\beta} x_\beta^{(0)} = 0\]
ist die Form
\[i\sum\limits_{\alpha,\beta} k_{\alpha\beta} x_\alpha x_\beta^{(0)} = i\sum\limits_{\varkappa,\alpha,\beta} a_{\varkappa\alpha} b_{\varkappa\beta} x_\alpha x_\beta^{(0)}\]
eine positive. Nach Formel \Go{de-q-F30-2-7}{(7.)} \Go{de-F30-s2}{§ 2} ist dieselbe aber gleich
\[i\sum\limits_{\varkappa,\alpha} a_{\varkappa\alpha} (\sum\limits_{\lambda,\beta} c_{\varkappa\lambda} a_{\lambda\beta} + c_{\varkappa,\varrho+\lambda} a_{\varrho+\lambda,\beta}) x_\alpha x_\beta^{(0)} = i\sum\limits_{\varkappa,\lambda,\alpha,\beta} c_{\varkappa,\varrho+\lambda} a_{\varkappa\alpha} a_{\lambda\beta}^{(0)} x_\alpha x_\beta^{(0)}.\]
Sind \(u_1, \ldots u_\varrho\) complexe Variabeln, so kann man, da die Determinante \Go{de-q-F30-2-6}{(6.)} \Go{de-F30-s2}{§ 2} von Null verschieden ist, immer \(2\varrho\) Grössen \(x_\alpha\) finden, die den Gleichungen
\[\sum\limits_\alpha a_{\lambda\alpha} x_\alpha = u_\lambda, \quad \sum\limits_\alpha a_{\lambda\alpha}^{(0)} x_\alpha = 0\]
genügen. Mithin ist der Ausdruck\FA{q-F30-3-3}
\[i\sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} u_\varkappa u_\lambda^{(0)}, \tag{3.}\] \NFolio{F30}{196}in dem die conjugirten Coefficienten \(ic_{\varkappa,\varrho+\lambda}\) und \(ic_{\lambda,\varrho+\varkappa}\) conjugirt complexe Grössen sind, eine positive Form.

Ist daher in der Determinante \(|ic_{\varkappa,\varrho+\lambda}|\) der Coefficient von \(ic_{\varkappa,\varrho+\lambda}\), dividirt durch die ganze Determinante, gleich \(C_{\lambda\varkappa} : l^2\), so ist auch die reciproke Form \(\sum C_{\varkappa\lambda} z_\varkappa^{(0)} z_\lambda\) eine positive (dieses Journal Bd. 95, S. 266). Die Grössen \(C_{\varkappa\lambda}\) kann man so berechnen: Setzt man\FA{q-F30-3-4}
\[\sum\limits_\alpha k_{\alpha\beta} x_\alpha = y_\beta, \quad \sum\limits_\alpha a_{\gamma\alpha} x_\alpha = u_\gamma, \tag{4.}\]
so ist nach Formel \Go{de-q-F30-2-10}{(10.)} \Go{de-F30-s2}{§ 2}
\[y_\beta = \sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} (u_\varkappa a_{\varrho+\lambda,\beta} - u_{\varrho+\lambda} a_{\varkappa\beta}),\]
oder wenn man\FA{q-F30-3-5}
\[\sum\limits_\varkappa c_{\varkappa,\varrho+\lambda} u_\varkappa = v_{\varrho+\lambda}, \quad \sum\limits_\lambda c_{\varkappa,\varrho+\lambda} u_{\varrho+\lambda} = -v_\varkappa \tag{5.}\]
setzt, \(y_\beta = \sum\limits_\delta a_{\delta\beta} v_\delta\). Ergiebt sich nun durch Auflösung der Gleichungen \Go{de-q-F30-3-4}{(4.)}
\[l^2 x_\alpha = \sum\limits_\beta l_{\alpha\beta} y_\beta,\]
so ist demnach
\[l^2 u_\gamma = \sum\limits_{\alpha,\beta,\delta} a_{\gamma\alpha} l_{\alpha\beta} a_{\delta\beta} v_\delta.\]

Nun folgt aber aus den Gleichungen \Go{de-q-F30-3-5}{(5.)}
\[l^2 u_\lambda = i\sum\limits_\varkappa C_{\varkappa\lambda} v_{\varrho+\varkappa}\]
undmithin ist
\[C_{\varkappa\lambda} = -i\sum\limits_{\alpha,\beta} l_{\alpha\beta} a_{\lambda\alpha} a_{\varkappa\beta}^{(0)} = i\sum\limits_{\alpha,\beta} l_{\alpha\beta} a_{\varkappa\alpha}^{(0)} a_{\lambda\beta}. \tag{6.}\]
Die Form \Go{de-q-F30-3-3}{(3.)} ist also die reciproke Form der Form \(\sum C_{\varkappa\lambda} z_\varkappa^{(0)} z_\lambda\), von der bereits \emph{J. F.} \Go{de-F29-s6}{§ 6} nachgewiesen ist, dass sie eine positive ist.

Da eine \emph{Jacobi}sche Function vom Range \(\varrho\) nicht mehr als \(2\varrho\) unabhängige Perioden haben kann, so lassen sich alle Perioden von \(\varphi\) und die conjugirt complexen Grössen in der Form \Go{de-q-F30-2-17}{(17.)}, \Go{de-F30-s2}{§ 2} darstellen, wo die Grössen \(r_\alpha\) rationale Zahlen sind. Nun folgt aber aus der Gleichung \Go{de-q-F30-2-7}{(7.)} \Go{de-F30-s2}{§ 2}
\[B_\alpha = \sum\limits_\gamma c_{\alpha\gamma} A_\gamma = \sum\limits_\lambda (c_{\alpha\lambda} A_\lambda + c_{\alpha,\varrho+\lambda} A_{\varrho+\lambda}). \tag{7.}\]
Setzt man hier für \(A_\lambda\), \(B_\lambda\) der Reihe nach irgend \(2\varrho\) unabhängige Perioden und für \(A_{\varrho+\lambda}\), \(-B_{\varrho+\lambda}\) die conjugirt complexen Grössen, so können auch die so erhaltenen \(2\varrho\) Gleichungen zur Bestimmung der Grössen \(c_{\alpha\beta}\) dienen. Diese Grössen sind daher unabhängig von der Art, wie die Perioden von \(\varphi\) durch primitive Perioden ausgedrückt werden, und man braucht zu ihrer Berechnung nicht die primitiven Perioden von \(\varphi\) zu kennen, sondern nur irgend ein System von \(2\varrho\) unabhängigen Perioden.

\NFolio{F30}{197}Sind die Grössen \(s_{\varkappa\lambda} = s_{\lambda\varkappa}\) Constanten, so ist \(E[-\frac{1}{2} \sum s_{\varkappa\lambda} u_\varkappa u_\lambda] \varphi(u_1, \ldots u_\varrho)\) eine \emph{Jacobi}sche Function mit denselben Perioden erster Gattung, wie \(\varphi\), und den Perioden zweiter Gattung
\[b'_{\lambda\alpha} = b_{\lambda\alpha} - \sum\limits_\varkappa s_{\lambda\varkappa} a_{\varkappa\alpha}.\]
Ist daher
\[s_{\varrho+\varkappa,\varrho+\lambda} = -s_{\varkappa\lambda}^{(0)}, \quad s_{\varkappa,\varrho+\lambda} = s_{\varrho+\lambda,\varkappa} = 0, \quad b'_{\varrho+\lambda,\alpha} = -b_{\lambda\alpha}^{\prime(0)},\]
so ist
\[b'_{\alpha\beta} = b_{\alpha\beta} - \sum\limits_\gamma s_{\alpha\gamma} a_{\gamma\beta}.\]
Setzt man also
\[b'_{\alpha\beta} = \sum\limits_\gamma c'_{\alpha\gamma} a_{\gamma\beta},\]
so ist
\[\sum c'_{\alpha\gamma} a_{\gamma\beta} = \sum\limits_\gamma (c_{\alpha\gamma} - s_{\alpha\gamma}) a_{\gamma\beta}\]
und mithin \(c'_{\alpha\gamma} = c_{\alpha\gamma} - s_{\alpha\gamma}\), also
\[c'_{\varkappa,\varrho+\lambda} = c_{\varkappa,\varrho+\lambda}, \quad c'_{\varkappa\lambda} = c_{\varkappa\lambda} - s_{\varkappa\lambda}. \tag{8.}\]
Ist daher \(s_{\varkappa\lambda} = c_{\varkappa\lambda}\), so wird \(c'_{\varkappa\lambda} = 0\) und nach \Go{de-q-F30-3-2}{(2.)} auch \(c'_{\varrho+\varkappa,\varrho+\lambda} = 0\).

Wird die Function \(\varphi\) durch die Substitution\FA{q-F30-3-9}
\[u_\varkappa = \sum h_{\varkappa\lambda} v_\lambda \tag{9.}\]
von nicht verschwindender Determinante in eine Function der Variabeln \(v_\lambda\) transformirt, so sind die Perioden derselben durch die Gleichungen
\[a_{\varkappa\alpha} = \sum\limits_\lambda h_{\varkappa\lambda} a'_{\lambda\alpha}, \quad b'_{\varkappa\alpha} = \sum\limits_\lambda h_{\lambda\varkappa} b_{\lambda\alpha}\]
bestimmt (\emph{J. F.} \Go{de-F29-s5}{§ 5}). Ist daher
\[h_{\varrho+\varkappa,\varrho+\lambda} = h_{\varkappa\lambda}^{(0)}, \quad h_{\varkappa,\varrho+\lambda} = h_{\varrho+\lambda,\varkappa} = 0, \quad a'_{\varrho+\lambda,\alpha} = a_{\lambda\alpha}^{\prime(0)}, \quad b'_{\varrho+\lambda,\alpha} = -b_{\lambda\alpha}^{\prime(0)},\]
so ist
\[a_{\alpha\beta} = \sum\limits_\gamma h_{\alpha\gamma} a'_{\gamma\beta}, \quad b'_{\alpha\beta} = \sum\limits_\gamma h_{\gamma\alpha} b_{\gamma\beta}.\]
Wenn nun die quadratische Form \(\sum c_{\alpha\beta} x_\alpha x_\beta\) durch die Substitution
\[x_\alpha = \sum\limits_\beta h_{\alpha\beta} y_\beta \quad \text{in} \quad \sum c'_{\gamma\delta} y_\gamma y_\delta\]
übergeht, so ist
\[c'_{\gamma\delta} = \sum\limits_{\alpha,\beta} c_{\alpha\beta} h_{\alpha\gamma} h_{\beta\delta}\]
und daher
\[\sum\limits_\delta c'_{\gamma\delta} a'_{\delta\varepsilon} = \sum\limits_{\alpha,\beta,\delta} c_{\alpha\beta} h_{\alpha\gamma} h_{\beta\delta} a'_{\delta\varepsilon} = \sum\limits_{\alpha,\beta} c_{\alpha\beta} h_{\alpha\gamma} a_{\beta\varepsilon} = \sum\limits_\alpha h_{\alpha\gamma} b_{\alpha\varepsilon} = b'_{\gamma\varepsilon},\]
also
\[\sum\limits_\gamma c'_{\alpha\gamma} a'_{\gamma\beta} = b'_{\alpha\beta}.\] \NFolio{F30}{198}Speciell geht daher die Form \(\sum c_{\varkappa\lambda} u_\varkappa u_\lambda\) durch die Substitution \Go{de-q-F30-3-9}{(9.)} in \(\sum c'_{\varkappa\lambda} v_\varkappa v_\lambda\) über und die Form \(i\sum c_{\varkappa,\varrho+\lambda} u_\varkappa u_\lambda^{(0)}\) durch jene Substitution und die conjugirt complexe in \(i\sum c'_{\varkappa,\varrho+\lambda} v_\varkappa v_\lambda^{(0)}\). Nun kann man aber eine positive Form \Go{de-q-F30-3-3}{(3.)}, in der die conjugirten Coefficienten conjugirt complexe Grössen sind, durch conjugirt complexe Substitutionen in \(\sum v_\lambda v_\lambda^{(0)}\) transformiren. Man kann also die Grössen \(h_{\varkappa\lambda}\) so wählen, dass \(ic'_{\lambda,\varrho+\lambda} = 1\) und sonst \(c'_{\varkappa,\varrho+\lambda} = 0\) wird. Multiplicirt man \(\varphi\) ausserdem mit einer \emph{Jacobi}schen Function nullter Ordnung, so kann man bewirken, dass \(c_{\alpha\beta} = 0\) wird, wenn \(\beta - \alpha\) nicht gleich \(\pm\varrho\) ist, und dass \(c_{\lambda,\varrho+\lambda} = c_{\varrho+\lambda,\lambda} = -i\) wird. Man gelangt daher zu folgendem Satz (vgl. dieses Journal Bd. 95, S. 270; ferner \emph{J. F.} \Go{de-F29-s7}{§ 7}):

I. \emph{Durch eine lineare Transformation der Variabeln und Multiplication mit einer Jacobischen Function nullter Ordnung kann man jede Jacobische Function in eine solche transformiren, in welcher zwischen den Perioden erster und zweiter Gattung die Beziehungen}
\[b_{\lambda\alpha} = -ia_{\lambda\alpha}^{(0)} \tag{10.}\]
\emph{bestehen.}

In diesem Falle ist
\[F(u_\lambda, u_{\varrho+\lambda}) = e^{2\pi\sum u_\lambda u_{\varrho+\lambda}} \tag{11.}\]
und
\[F[R](u_\lambda, u_{\varrho+\lambda}) = e^{2\pi\sum (u_\lambda u_{\varrho+\lambda} + A_\lambda u_{\varrho+\lambda} - A_\lambda^{(0)} u_\lambda - \frac{1}{2} A_\lambda A_\lambda^{(0)})}. \tag{12.}\]

\Head{\SecMark{F30-s4}{§ 4. Entwicklung der Jacobischen Functionen in Reihen}§ 4. Entwicklung der \emph{Jacobi}schen Functionen in Reihen.}
Die \emph{Jacobi}sche Function \(\varphi(u_1, \ldots u_\varrho)\) oder kurz \(\varphi(u_\lambda)\) genüge den \(2\varrho\) Gleichungen\FA{q-F30-4-1}
\[\varphi(u_\lambda + a_{\lambda\alpha}) = \varphi(u_\lambda) E[\sum\limits_\lambda b_{\lambda\alpha} (u_\lambda + \tfrac{1}{2} a_{\lambda\alpha}) + c_\alpha], \tag{1.}\]
und die \emph{Jacobi}sche Function \(\psi(u_{\varrho+1}, \ldots u_{2\varrho}) = \psi(u_{\varrho+\lambda})\) den \(2\varrho\) Gleichungen\FA{q-F30-4-2}
\[\psi(u_{\varrho+\lambda} + a_{\varrho+\lambda,\alpha}) = \psi(u_{\varrho+\lambda}) E[\sum\limits_\lambda b_{\varrho+\lambda,\alpha} (u_{\varrho+\lambda} + \tfrac{1}{2} a_{\varrho+\lambda,\alpha}) - c_\alpha]. \tag{2.}\]
Seien \(n_1, \ldots n_{2\varrho}\) ganze Zahlen und sei
\[a_\gamma = \sum\limits_\alpha a_{\gamma\alpha} n_\alpha, \quad b_\gamma = \sum\limits_\alpha b_{\gamma\alpha} n_\alpha, \quad c = \sum\limits_\alpha c_\alpha n_\alpha + \tfrac{1}{2} \sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta} n_\alpha n_\beta. \tag{3.}\]
Ist dann \(\Phi(u_1,\penalty300  \ldots u_\varrho,\penalty300  u_{\varrho+1},\penalty300  \ldots u_{2\varrho}) = \Phi(u_\lambda,\penalty300  u_{\varrho+\lambda})\) eine mit dem Producte \NFolio{F30}{199}\(\varphi(u_\lambda) \psi(u_{\varrho+\lambda})\) gleichändrige \emph{Jacobi}sche Function \Fn{Die dieser Function entsprechende bilineare Form ist \[\sum\limits_{\alpha,\beta} k_{\alpha\beta} (x_\alpha x'_\beta - x_{2\varrho+\alpha} x'_{2\varrho+\beta}).\] Seien \(g_{\alpha\beta}\) ganze Zahlen, die der Bedingung \(g_{\alpha\beta} - g_{\beta\alpha} = k_{\alpha\beta}\) genügen, sei z. B. \(g_{\alpha\beta} = k_{\alpha\beta}\), wenn \(\alpha < \beta\), und \(g_{\alpha\beta} = 0\), wenn \(\alpha > \beta\) ist. Dann geht jene Form durch die Substitution \[X_\alpha = x_\alpha + x_{2\varrho+\alpha}, \quad X_{2\varrho+\alpha} = \sum\limits_\beta (g_{\alpha\beta} x_\beta + g_{\beta\alpha} x_{2\varrho+\beta})\] in die Normalform \[\sum\limits_\alpha (X_\alpha X'_{2\varrho+\alpha} - X_{2\varrho+\alpha} X'_\alpha)\] über. Auf diesem Umstande beruht die Vereinfachung, welche durch die Einführung der Function \(\Phi\) vom Range \(2\varrho\) gewonnen wird.} der \(2\varrho\) Variabeln \(u_\gamma\), so ist demnach\FA{q-F30-4-4}
\[\Phi(u_\lambda + a_\lambda, u_{\varrho+\lambda}) = \Phi(u_\lambda, u_{\varrho+\lambda}) E[\sum b_\lambda (u_\lambda + \tfrac{1}{2} a_\lambda) + c], \tag{4.}\]
\[\FA{q-F30-4-5}\mathopen{}\Phi(u_\lambda, u_{\varrho+\lambda} + a_{\varrho+\lambda}) = \Phi(u_\lambda, u_{\varrho+\lambda}) E[\sum b_{\varrho+\lambda} (u_{\varrho+\lambda} + \tfrac{1}{2} a_{\varrho+\lambda}) - c] \tag{5.}\]
und folglich
\[\Phi(u_\lambda + a_\lambda, u_{\varrho+\lambda} + a_{\varrho+\lambda}) = \Phi(u_\lambda, u_{\varrho+\lambda}) E[\sum b_\gamma (u_\gamma + \tfrac{1}{2} a_\gamma)]. \tag{6.}\]
Macht man über die Perioden \(a_{\alpha\beta}\), \(b_{\alpha\beta}\) die Voraussetzungen \emph{A.} und \emph{B.} § 2, so ist nach Formel \Go{de-q-F30-2-18}{(18.)} \Go{de-F30-s2}{§ 2}
\[\frac{\Phi(u_\lambda + a_\lambda, u_{\varrho+\lambda} + a_{\varrho+\lambda})}{F(u_\lambda + a_\lambda, u_{\varrho+\lambda} + a_{\varrho+\lambda})} = \frac{\Phi(u_\lambda, u_{\varrho+\lambda})}{F(u_\lambda, u_{\varrho+\lambda})} = \Phi(u_\lambda, u_{\varrho+\lambda}) E[-\tfrac{1}{2} \sum c_{\alpha\beta} u_\alpha u_\beta].\]
Geht also dieser Quotient durch die Substitution\FA{q-F30-4-7}
\[u_\gamma = \sum\limits_\alpha a_{\gamma\alpha} x_\alpha \tag{7.}\]
in \(G(x_1, \ldots x_{2\varrho}) = G(x_\alpha)\) über, so ist \(G(x_\alpha + n_\alpha) = G(x_\alpha)\). Daher ist \(G\) eine eindeutige Function der \(2\varrho\) Variabeln \(E[x_\alpha]\), die für alle Werthsysteme, für welche keine dieser Grössen Null oder unendlich ist, holomorph ist. Sie lässt sich folglich in eine nach positiven und negativen Potenzen dieser Variabeln fortschreitende beständig convergirende Reihe entwickeln\FA{q-F30-4-8}
\[G(x_\alpha) = \sum K_{m_1 \ldots m_{2\varrho}} E[\sum m_\beta x_\beta], \tag{8.}\]
wo sich jeder der \(2\varrho\) Summationsbuchstaben \(m_\beta\) von \(-\infty\) bis \(+\infty\) bewegt. Jedes der Zahlensysteme \(m_\beta\) lässt sich, und zwar nur in einer Weise auf die Form
\[m_\beta = \sum\limits_\alpha k_{\alpha\beta} (r_\alpha + n_\alpha) \tag{9.}\]
bringen, wo \(r_1, \ldots r_{2\varrho}\) irgend ein bestimmtes System (mod. 1) verschiedener Brüche durchlaufen, für welche die \(2\varrho\) Ausdrücke \(\sum\limits_\alpha k_{\alpha\beta} r_\alpha\) ganze Zahlen sind, \NFolio{F30}{200}und wo die \(2\varrho\) Grössen \(n_\alpha\) ganze Zahlen sind, die sich von \(-\infty\) bis \(+\infty\) bewegen. Ist \(R\) das System der Brüche \(r_\alpha\) und \(N\) das System der ganzen Zahlen \(n_\alpha\), so ist daher
\[|R, N| = \sum\limits_{\alpha,\beta} k_{\alpha\beta} r_\alpha n_\beta\]
eine ganze Zahl, welches auch das System \(N\) sei, oder es ist für jedes System \(N\)\FA{q-F30-4-10}
\[(R, N) = 1, \quad [R, N] = [N, R]. \tag{10.}\]
Die Anzahl der (mod. 1) verschiedenen Zahlensysteme \(R\) ist nach \Go{de-F30-s1}{§ 1} gleich \(|k_{\alpha\beta}| = l^2\). Nun ist
\[\begin{aligned} \sum\limits_\beta k_{\alpha\beta} x_\beta &= \sum\limits_{\lambda,\beta} (a_{\lambda\alpha} b_{\lambda\beta} - b_{\lambda\alpha} a_{\lambda\beta}) x_\beta = \sum\limits_{\lambda,\beta,\gamma} a_{\lambda\alpha} c_{\lambda\gamma} a_{\gamma\beta} x_\beta - \sum\limits_{\lambda,\beta} b_{\lambda\alpha} a_{\lambda\beta} x_\beta \\ &= \sum\limits_{\lambda,\gamma} a_{\lambda\alpha} c_{\lambda\gamma} u_\gamma - \sum\limits_\lambda b_{\lambda\alpha} u_\lambda. \end{aligned}\]
Setzt man also
\[A_\gamma = \sum\limits_\alpha a_{\gamma\alpha} r_\alpha, \quad B_\gamma = \sum\limits_\alpha b_{\gamma\alpha} r_\alpha, \tag{11.}\]
so ist
\[\sum\limits_\beta m_\beta x_\beta = \sum\limits_{\alpha,\beta} k_{\alpha\beta} (r_\alpha + n_\alpha) x_\beta = \sum\limits_{\lambda,\alpha} c_{\lambda\alpha} (A_\lambda + a_\lambda) u_\alpha - \sum\limits_\lambda (B_\lambda + b_\lambda) u_\lambda.\]
Ferner ist
\[\begin{gathered} E[\tfrac{1}{2} \sum c_{\alpha\beta} u_\alpha u_\beta + \sum c_{\lambda\alpha} (A_\lambda + a_\lambda) u_\alpha + \tfrac{1}{2} \sum c_{\varkappa\lambda} (A_\varkappa + a_\varkappa)(A_\lambda + a_\lambda)] \\ = F(u_\lambda + A_\lambda + a_\lambda, u_{\varrho+\lambda}) = F[R+N](u_\lambda, u_{\varrho+\lambda}) E[\sum (B_\lambda + b_\lambda)(u_\lambda + \tfrac{1}{2} A_\lambda + \tfrac{1}{2} a_\lambda)]. \end{gathered}\]
Setzt man also\FA{q-F30-4-12}
\[K_{m_1 \ldots m_{2\varrho}} = L_{R+N} E[\tfrac{1}{2} \sum\limits_{\varkappa,\lambda} c_{\varkappa\lambda} (A_\varkappa + a_\varkappa)(A_\lambda + a_\lambda) - \tfrac{1}{2} \sum\limits_\lambda (A_\lambda + a_\lambda)(B_\lambda + b_\lambda),\text{\Sic{f267}} \tag{12.}\]
so ist
\[\Phi(u_\lambda, u_{\varrho+\lambda}) = \sum\limits_R \sum\limits_N L_{R+N} F[R+N](u_\lambda, u_{\varrho+\lambda}).\]
Sei \(N'\) das System der \(2\varrho\) ganzen Zahlen \(n'_\alpha\) und sei
\[a'_\gamma = \sum\limits_\alpha a_{\gamma\alpha} n'_\alpha, \quad b'_\gamma = \sum\limits_\alpha b_{\gamma\alpha} n'_\alpha, \quad c' = \sum\limits_\alpha c_\alpha n'_\alpha + \tfrac{1}{2} \sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta} n'_\alpha n'_\beta. \tag{13.}\]
Vermehrt man in der letzten Gleichung \(u_\lambda\) um \(a'_\lambda\), so ergiebt sich nach Formel \Go{de-q-F30-2-25}{(25.)} \Go{de-F30-s2}{§ 2}
\[\Phi(u_\lambda + a'_\lambda, u_{\varrho+\lambda}) = E[\sum b'_\lambda (u_\lambda + \tfrac{1}{2} a'_\lambda)] \sum\limits_R \sum\limits_N L_{R+N} [R+N, N'] F[R+N+N'](u_\lambda, u_{\varrho+\lambda})\]
oder, wenn man \(N\) durch \(N-N'\) ersetzt,
\[\Phi(u_\lambda + a'_\lambda, u_{\varrho+\lambda}) = E[\sum b'_\lambda (u_\lambda + \tfrac{1}{2} a'_\lambda) \sum\limits_R \sum\limits_N L_{R+N-N'} [R+N, N'] F[R+N](u_\lambda, u_{\varrho+\lambda}).\text{\Sic{f268}}\]
Nach Gleichung \Go{de-q-F30-4-4}{(4.)} ist aber
\[\Phi(u_\lambda + a'_\lambda, u_{\varrho+\lambda}) = E[\sum b'_\lambda (u_\lambda + \tfrac{1}{2} a'_\lambda) + c'] \sum\limits_R \sum\limits_N L_{R+N} F[R+N](u_\lambda, u_{\varrho+\lambda}).\] \NFolio{F30}{201}Setzt man also\FA{q-F30-4-14}
\[[N] = E[c] = E[\sum\limits_\alpha c_\alpha n_\alpha + \tfrac{1}{2} \sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta} n_\alpha n_\beta], \tag{14.}\]
so folgt daraus, weil eine Reihenentwicklung von der Form \Go{de-q-F30-4-8}{(8.)} nur in einer Weise möglich ist, \(L_{R+N-N'}[R+N, N'] = L_{R+N}[N']\), also für \(N' = N\)\FA{q-F30-4-15}
\[L_{R+N} = [R, N][-N] L_R. \tag{15.}\]
Setzt man also
\[\Psi(u_\lambda, u_{\varrho+\lambda}) = \sum\limits_N [-N] F[N](u_\lambda, u_{\varrho+\lambda}) \tag{16.}\]
und allgemeiner\FA{q-F30-4-17}
\[\Psi[R](u_\lambda, u_{\varrho+\lambda}) = \sum\limits_N [R, N][-N] F[R+N](u_\lambda, u_{\varrho+\lambda}), \tag{17.}\]
so ist\FA{q-F30-4-18}
\[\Phi(u_\lambda, u_{\varrho+\lambda}) = \sum\limits_R L_R \Psi[R](u_\lambda, u_{\varrho+\lambda}). \tag{18.}\]

Der Logarithmus des allgemeinen Gliedes der Reihe \Go{de-q-F30-4-17}{(17.)} ist eine Function zweiten Grades der sich von \(-\infty\) bis \(+\infty\) bewegenden Summationsbuchstaben \(n_\alpha\). Der quadratische Theil dieser Function ist \(i\pi(\sum c_{\varkappa\lambda} a_\varkappa a_\lambda - \sum a_\lambda b_\lambda)\). Da der reelle Theil dieses Ausdrucks nach \Go{de-q-F30-2-13}{(13.)} \Go{de-F30-s2}{§ 2} eine negative Form der reellen Variabeln \(n_\alpha\) ist, so ist die Reihe für alle endlichen Werthe der Grössen \(u_\alpha\) convergent und stellt eine im Endlichen überall holomorphe Function dieser Variabeln dar.

Ist \(f(u_1, \ldots u_\varrho) = f(u_\lambda)\) irgend eine Function von \(u_1, \ldots u_\varrho\), so genügt die Reihe
\[\sum\limits_N f(u_1 + a_1, \ldots u_\varrho + a_\varrho) = g(u_1, \ldots u_\varrho), \tag{19.}\]
falls sie convergent ist, offenbar den Bedingungen
\[g(u_1 + a_1, \ldots u_\varrho + a_\varrho) = g(u_1, \ldots u_\varrho).\]
Ist daher \(\varphi(u_\lambda)\) eine die Gleichungen \Go{de-q-F30-4-1}{(1.)} befriedigende Function, so genügt das Product \(\Phi(u_\lambda) = g(u_\lambda) \varphi(u_\lambda)\) denselben Gleichungen. Setzt man \(f(u_\lambda) = F(u_\lambda) : \varphi(u_\lambda)\), wo \(F(u_\lambda)\) irgend eine Function von \(u_1, \ldots u_\varrho\) ist, so wird
\[\Phi(u_\lambda) = \sum \frac{F(u_\lambda + a_\lambda)}{\varphi(u_\lambda + a_\lambda)} \varphi(u_\lambda),\]
also nach \Go{de-q-F30-4-4}{(4.)}\FA{q-F30-4-20}
\[\Phi(u_1, \ldots u_\varrho) = \sum\limits_N F(u_1 + a_1, \ldots u_\varrho + a_\varrho) E[-\sum b_\lambda (u_\lambda + \tfrac{1}{2} a_\lambda) - c]. \tag{20.}\]
Dabei ist vorausgesetzt, dass eine den Gleichungen \Go{de-q-F30-4-1}{(1.)} genügende Function existirt. Es ist aber leicht zu zeigen, dass die Reihe \Go{de-q-F30-4-20}{(20.)} stets, wenn sie \NFolio{F30}{202}convergent ist, die Bedingungen \Go{de-q-F30-4-1}{(1.)} erfüllt. Zunächst ist nämlich
\[\sideset{}{'}\sum k_{\alpha\beta} (n_\alpha + n'_\alpha)(n_\beta + n'_\beta) = \sideset{}{'}\sum k_{\alpha\beta} (n_\alpha n_\beta + n'_\alpha n'_\beta) + \sideset{}{'}\sum k_{\alpha\beta} (n_\alpha n'_\beta - n_\beta n'_\alpha) + 2\sideset{}{'}\sum k_{\alpha\beta} n_\beta n'_\alpha.\]
Die zweite dieser Summen ist aber gleich \(\sum\limits_{\alpha,\beta} k_{\alpha\beta} n_\alpha n'_\beta\), und daher ergiebt sich die Relation\FA{q-F30-4-21}
\[[N+N'] = [N][N'][N, N']. \tag{21.}\]
Vermehrt man daher in der Reihe \Go{de-q-F30-4-20}{(20.)} \(u_\lambda\) um \(a'_\lambda\) und ersetzt \(N\) durch \(N-N'\), so erhält man
\[\Phi(u_\lambda + a'_\lambda) = E[\sum b'_\lambda (u_\lambda + \tfrac{1}{2} a'_\lambda) + c'] \sum\limits_N [N, N'] E[\tfrac{1}{2} \sum (a_\lambda b'_\lambda - b_\lambda a'_\lambda)] f(u_\lambda + a_\lambda)\]
und folglich nach Formel \Go{de-q-F30-2-23}{(23.)} \Go{de-F30-s2}{§ 2}
\[\Phi(u_\lambda + a'_\lambda) = E[\sum b'_\lambda (u_\lambda + \tfrac{1}{2} a'_\lambda) + c'] \Phi(u_\lambda).\]

Nun lässt sich aber mittelst der Relationen \Go{de-q-F30-2-25}{(25.)} \Go{de-F30-s2}{§ 2} die Reihe \Go{de-q-F30-4-17}{(17.)} auf die Form
\[\Psi[R](u_\lambda, u_{\varrho+\lambda}) = \sum\limits_N F[R](u_\lambda + a_\lambda, u_{\varrho+\lambda}) E[-\sum b_\lambda (u_\lambda + \tfrac{1}{2} a_\lambda) - c] \tag{22.}\]
oder auf die Form
\[\Psi[R](u_\lambda, u_{\varrho+\lambda}) = \sum\limits_N F[R](u_\lambda, u_{\varrho+\lambda} - a_{\varrho+\lambda}) E[\sum b_{\varrho+\lambda} (u_{\varrho+\lambda} - \tfrac{1}{2} a_{\varrho+\lambda}) - c] \tag{23.}\]
bringen. Die Vergleichung dieser Reihen mit der Reihe \Go{de-q-F30-4-20}{(20.)} zeigt, dass \(\Psi[R](u_\lambda, u_{\varrho+\lambda})\) sowohl den Gleichungen \Go{de-q-F30-4-1}{(1.)} als auch den Gleichungen \Go{de-q-F30-4-2}{(2.)} genügt. Demnach stellt der Ausdruck \Go{de-q-F30-4-18}{(18.)} für willkürliche Werthe der Constanten \(L_R\) eine mit dem Producte \(\varphi(u_\lambda) \psi(u_{\varrho+\lambda})\) gleichändrige \emph{Jacobi}sche Function dar.

\Head{\SecMark{F30-s5}{§ 5. Charakteristiken}§ 5. Charakteristiken.}
Ein System \(R\) von \(2\varrho\) Zahlen \(r_\alpha\), für welche die \(2\varrho\) Ausdrücke \(\sum\limits_\alpha k_{\alpha\beta} r_\alpha\) ganze Zahlen sind, nenne ich eine \emph{Charakteristik}. Das einer Charakteristik \(R\) entsprechende System von Grössen \Go{de-q-F30-2-17}{(17.)} \Go{de-F30-s2}{§ 2}, das ich gleichfalls mit \(R\) bezeichne, nenne ich eine \emph{Periode}, sind die Grössen \(r_\alpha\) ganze Zahlen, eine ganze Periode, sind sie gebrochene Zahlen, eine Theilperiode. Die Gesammtheit aller ganzen Perioden bildet eine \emph{Gruppe} \(\mathfrak{O}\), d. h. sind \(N\) und \(N'\) irgend zwei derselben, so ist auch \(N+N'\) unter ihnen enthalten. Zwei Charakteristiken oder Perioden heissen \emph{congruent} mod. \(\mathfrak{O}\), wenn ihre Differenz in \(\mathfrak{O}\) enthalten ist. \emph{Syzygetisch} nenne ich \(R\) und \(S\), wenn
\[(R, S) = 1, \quad [R, S] = [S, R] \tag{1.}\]
ist. Nach Gleichung \Go{de-q-F30-4-10}{(10.)} \Go{de-F30-s4}{§ 4} sind die den Charakteristiken entsprechenden \NFolio{F30}{203}Perioden mit allen Perioden von \(\mathfrak{O}\) syzygetisch. Betrachtet man zwei Charakteristiken nur dann als verschieden, wenn sie mod. \(\mathfrak{O}\) incongruent sind, so bilden die Charakteristiken eine Gruppe von \(l^2\) Elementen, die ich mit \(\mathfrak{R}\) bezeichne. Diejenige Charakteristik, in der die Zahlen \(r_\alpha\) sämmtlich Null sind, bezeichne ich mit \(O\). In der Gruppe \(\mathfrak{R}\) giebt es eine Charakteristik, die in \(\mathfrak{O}\) enthalten oder die \(\equiv O \pmod{\mathfrak{O}}\) ist, und die folglich mit allen Charakteristiken von \(\mathfrak{R}\) syzygetisch ist. Ist \(R\) eine von \(O\) verschiedene Charakteristik der Gruppe \(\mathfrak{R}\), so muss mindestens eine der Zahlen \(r_\alpha\), etwa \(r_1\) gebrochen sein. Genügen dann die Zahlen \(s_\beta\) den Gleichungen
\[\sum\limits_\beta k_{1\beta} s_\beta = 1, \quad \sum\limits_\beta k_{\alpha\beta} s_\beta = 0 \qquad (\alpha > 1),\]
so ist
\[|R, S| = \sum\limits_{\alpha,\beta} k_{\alpha\beta} r_\alpha s_\beta = r_1,\]
also keine ganze Zahl. Eine Charakteristik \(R\) der Gruppe \(\mathfrak{R}\), die nicht \(\equiv O \pmod{\mathfrak{O}}\) ist, kann also nicht mit allen Charakteristiken von \(\mathfrak{R}\) syzygetisch sein. Die kleinste Zahl \(n\), für die \(nR\) in \(\mathfrak{O}\) enthalten ist (der Generalnenner der Brüche \(r_\alpha\)), nenne ich den \emph{Index}, zu welchem \(R\) (in Bezug auf \(\mathfrak{O}\)) gehört. Nach Gleichung \Go{de-q-F30-4-10}{(10.)} \Go{de-F30-s4}{§ 4} ändert der Ausdruck \((R, S)\) seinen Werth nicht, wenn \(R\) und \(S\) durch mod. \(\mathfrak{O}\) congruente Charakteristiken ersetzt werden. Da nun \(\mathfrak{R}\) eine Gruppe ist, so bleibt die Summe \(s = \sum\limits_R (R, S)\) ungeändert, wenn \(R\) durch \(R+T\) ersetzt wird, wo \(T\) irgend eine bestimmte Charakteristik von \(\mathfrak{R}\) ist, und mithin ist \(s = s(T, S)\). Ist nicht \(S \equiv O\), so kann man \(T\) so wählen, dass nicht \((T, S) = 1\) wird, und daher ist \(s = 0\). Ist aber \(S = O\), so ist \(s = l^2\). So gelangt man zu den Relationen\FA{q-F30-5-2}
\[\left\{ \begin{aligned} \sum\limits_R (R, S) &= 0, & \sum\limits_R (R, O) &= l^2, \\ \sum\limits_R (S, R) &= 0. & \sum\limits_R (O, R) &= l^2. \end{aligned} \right. \tag{2.}\]

Da ich die eben angewendete Schlussweise im Folgenden noch wiederholt gebrauchen werde, so will ich die Voraussetzungen, auf denen sie beruht, allgemein darlegen. Sei \(\mathfrak{A}\) eine Gruppe, \(\mathfrak{B}\) eine Untergruppe derselben. Die Anzahl \(k\) der mod. \(\mathfrak{B}\) verschiedenen Elemente von \(\mathfrak{A}\) sei eine endliche. Ist \(R\) irgend ein Element von \(\mathfrak{A}\), so sei \(\chi(R)\) eine von \(R\) abhängige Grösse, die ungeändert bleibt, wenn \(R\) durch ein mod. \(\mathfrak{B}\) äquivalentes Element ersetzt wird, und \(s = \sum \chi(R)\), wo \(R\) ein vollständiges System von \(k\) (mod. \(\mathfrak{B}\)) verschiedenen Elementen von \(\mathfrak{A}\) durchläuft. Ist \(S\) irgend ein \NFolio{F30}{204}bestimmtes Element von \(\mathfrak{A}\), so ist auch \(s = \sum\limits_R \chi(R+S)\). Ist nun speciell \(\chi(R+S) = \chi(R)\chi(S)\), so ist \(s = s\chi(S)\) und daher \(s = 0\), wenn nicht für jedes Element von \(\mathfrak{A}\) die Function \(\chi(S) = 1\) ist. Ist dies aber der Fall, so ist \(s = k\) (vgl. \emph{Weber}, Math. Ann. Bd. 20, S. 308.)

\Head{\SecMark{F30-s6}{§ 6. Die Functionen [R](uλ, uρ+λ)}§ 6. Die Functionen \(\Psi[R](u_\lambda, u_{\varrho+\lambda})\).}
Nach Formel \Go{de-q-F30-2-25}{(25.)} \Go{de-F30-s2}{§ 2} ist
\[\begin{aligned} F[R+N](u_\lambda, u_{\varrho+\lambda}) &= [R, N] F[N](u_\lambda + A_\lambda, u_{\varrho+\lambda}) E[-\sum B_\lambda (u_\lambda + \tfrac{1}{2} A_\lambda)] \\ &= [N, R] F[N](u_\lambda, u_{\varrho+\lambda} - A_{\varrho+\lambda}) E[\sum B_{\varrho+\lambda} (u_{\varrho+\lambda} - \tfrac{1}{2} A_{\varrho+\lambda})]. \end{aligned}\]
Der Relation \Go{de-q-F30-4-10}{(10.)} \Go{de-F30-s4}{§ 4} zufolge ergiebt sich daher aus der Gleichung \Go{de-q-F30-4-17}{(17.)} \Go{de-F30-s4}{§ 4}\FA{q-F30-6-1}
\[\left\{ \begin{aligned} \Psi[R](u_\lambda, u_{\varrho+\lambda}) &= \Psi(u_\lambda + A_\lambda, u_{\varrho+\lambda}) E[-\sum B_\lambda (u_\lambda + \tfrac{1}{2} A_\lambda)] \\ &= \Psi(u_\lambda, u_{\varrho+\lambda} - A_{\varrho+\lambda}) E[\sum B_{\varrho+\lambda} (u_{\varrho+\lambda} - \tfrac{1}{2} A_{\varrho+\lambda})]. \end{aligned} \right. \tag{1.}\]
Ist \(S\) die Periode \Go{de-q-F30-2-20}{(20.)} \Go{de-F30-s2}{§ 2}, so folgt daraus\FA{q-F30-6-2}
\[\Psi[R](u_\lambda + A'_\lambda, u_{\varrho+\lambda}) = [R, S] \Psi[R+S](u_\lambda, u_{\varrho+\lambda}) E[\sum B'_\lambda (u_\lambda + \tfrac{1}{2} A'_\lambda)], \tag{2.}\]
\[\FA{q-F30-6-3}\mathopen{}\Psi[R](u_\lambda, u_{\varrho+\lambda} + A'_{+\lambda}) = [R, S] \Psi[R-S](u_\lambda, u_{\varrho+\lambda}) E[\sum B'_{\varrho+\lambda} (u_{\varrho+\lambda} + \tfrac{1}{2} A'_{\varrho+\lambda})],\text{\Sic{f269}} \tag{3.}\]
und durch Combination dieser beiden Gleichungen, oder auch direct aus der Formel \Go{de-q-F30-2-26}{(26.)} \Go{de-F30-s2}{§ 2}\FA{q-F30-6-4}
\[\Psi[R](u_\lambda + A'_\lambda, u_{\varrho+\lambda} + A'_{\varrho+\lambda}) = (R, S) \Psi[R](u_\lambda, u_{\varrho+\lambda}) E[\sum B'_\gamma (u_\gamma + \tfrac{1}{2} A'_\gamma)]. \tag{4.}\]
Ist speciell \(S\) eine ganze Periode \(N\), so ist nach \Go{de-q-F30-4-4}{(4.)} \Go{de-F30-s4}{§ 4} und \Go{de-q-F30-6-2}{(2.)}\FA{q-F30-6-5}
\[\Psi[R+N](u_\lambda, u_{\varrho+\lambda}) = [R, N][N] \Psi[R](u_\lambda, u_{\varrho+\lambda}). \tag{5.}\]
Definirt man also das Verhältniss \(L_{R+N} : L_R\) durch die Gleichung \Go{de-q-F30-4-15}{(15.)} \Go{de-F30-s4}{§ 4}, so ist\FA{q-F30-6-6}
\[L_{R+N} \Psi[R+N](u_\lambda, u_{\varrho+\lambda}) = L_R \Psi[R](u_\lambda, u_{\varrho+\lambda}). \tag{6.}\]

Durch die Gleichungen \Go{de-q-F30-6-4}{(4.)} in Verbindung mit den Gleichungen \Go{de-q-F30-4-4}{(4.)} und \Go{de-q-F30-4-5}{(5.)} \Go{de-F30-s4}{§ 4} ist die \emph{Jacobi}sche Function \(\Psi[R](u_\lambda, u_{\varrho+\lambda})\) bis auf einen constanten Factor genau bestimmt. Denn ist \(\Phi(u_\lambda, u_{\varrho+\lambda})\) eine diesen Gleichungen genügende Function, so lässt sie sich zunächst nach Formel \Go{de-q-F30-4-18}{(18.)} \Go{de-F30-s4}{§ 4} auf die Form
\[\Phi(u_\lambda, u_{\varrho+\lambda}) = \sum\limits_T L_T \Psi[T](u_\lambda, u_{\varrho+\lambda})\]
bringen. Daraus folgt nach Formel \Go{de-q-F30-6-4}{(4.)}
\[\Phi(u_\lambda + A'_\lambda, u_{\varrho+\lambda} + A'_{\varrho+\lambda}) = E[\sum B'_\gamma (u_\gamma + \tfrac{1}{2} A'_\gamma)] \sum\limits_T L_T (T, S) \Psi[T](u_\lambda, u_{\varrho+\lambda}),\] \NFolio{F30}{205}und folglich, wenn \(\Phi\) den Gleichungen \Go{de-q-F30-6-4}{(4.)} genügt:
\[\Phi(u_\lambda, u_{\varrho+\lambda}) = \sum\limits_T L_T (T-R, S) \Psi[T](u_\lambda, u_{\varrho+\lambda}).\]
Setzt man für \(S\) alle \(l^2\) Charakteristiken und addirt die erhaltenen Gleichungen, so ist nach Formel \Go{de-q-F30-5-2}{(2.)} \Go{de-F30-s5}{§ 5} \(\sum\limits_S (T-R, S) = 0\), ausser wenn \(T = R\) ist, und mithin ist die Function \(\Phi(u_\lambda,\penalty300  u_{\varrho+\lambda}) = L_R \Psi[R](u_\lambda,\penalty300  u_{\varrho+\lambda})\), unterscheidet sich also von \(\Psi[R]\) nur um einen constanten Factor.

Zur vollständigen Bestimmung einer durch die Formel \Go{de-q-F30-4-18}{(18.)} \Go{de-F30-s4}{§ 4} dargestellten Function \(\Phi\) müssen ausser den Perioden \(a_{\gamma\alpha}\), \(b_{\gamma\alpha}\) und den Parametern \(c_\alpha\) noch die Werthe der \(l^2\) Constanten \(L_R\) gegeben sein. Dieselben lassen sich als \(2\varrho\)-fache Integrale darstellen. Aus der Gleichung \Go{de-q-F30-4-8}{(8.)} \Go{de-F30-s4}{§ 4} folgt nämlich\FA{q-F30-6-7}
\[K_{m_1 \ldots m_{2\varrho}} = \int_0^1 \ldots \int_0^1 G(x_\alpha) E[-\sum m_\beta x_\beta] dx_1 \ldots dx_{2\varrho}. \tag{7.}\]
Mittelst der Formel \Go{de-q-F30-4-12}{(12.)} \Go{de-F30-s4}{§ 4} ergiebt sich daraus\FA{q-F30-6-8}
\[L_R = \int_0^1 \ldots \int_0^1 \frac{\Phi(u_\lambda, u_{\varrho+\lambda})}{F[R](u_\lambda, u_{\varrho+\lambda})} dx_1 \ldots dx_{2\varrho}, \tag{8.}\]
wo die Grössen \(u_\alpha\) mittelst der Gleichungen \Go{de-q-F30-4-7}{(7.)} \Go{de-F30-s4}{§ 4} durch die Variabeln \(x_\alpha\) auszudrücken sind; z. B. ist\FA{q-F30-6-9}
\[\int_0^1 \ldots \int_0^1 \frac{\Psi(u_\lambda, u_{\varrho+\lambda})}{F(u_\lambda, u_{\varrho+\lambda})} dx_1 \ldots dx_{2\varrho} = 1. \tag{9.}\]
Sind \(k_1, \ldots k_{2\varrho}\) constante Grössen, und ersetzt man in der Gleichung \Go{de-q-F30-4-8}{(8.)} \Go{de-F30-s4}{§ 4} \(x_\alpha\) durch \(x_\alpha + k_\alpha\), so erkennt man, dass das Integral \Go{de-q-F30-6-7}{(7.)} seinen Werth nicht ändert, wenn jede der Integrationsvariabeln \(x_\alpha\) um eine Constante vermehrt wird. Mithin bleibt auch das Integral \Go{de-q-F30-6-9}{(9.)} ungeändert, wenn man zu jeder der Variabeln \(u_\alpha\) eine beliebige Constante addirt.

Will man die Function \(\Psi(u_\lambda, u_{\varrho+\lambda})\) durch die Variabeln \(x_\alpha\) ausdrücken, so bestimme man zunächst die Constanten \(p_{\alpha\beta}\) aus den Gleichungen
\[\sum\limits_\gamma a_{\lambda\gamma} p_{\gamma\alpha} = a_{\lambda\alpha}, \quad \sum\limits_\gamma a_{\varrho+\lambda,\gamma} p_{\gamma\alpha} = 0,\]
oder wenn man \(\sum\limits_\alpha p_{\gamma\alpha} n_\alpha = p_\gamma\) setzt,
\[\sum\limits_\gamma a_{\lambda\gamma} p_\gamma = a_\lambda, \quad \sum\limits_\gamma a_{\varrho+\lambda,\gamma} p_\gamma = 0. \tag{10.}\]
Dann folgt aus der Formel \Go{de-q-F30-2-10}{(10.)} \Go{de-F30-s2}{§ 2}
\[\sum\limits_\beta k_{\alpha\beta} p_\beta = \sum\limits_{\varkappa,\lambda,\beta} c_{\varkappa,\varrho+\lambda} (a_{\varkappa\alpha} a_{\varrho+\lambda,\beta} - a_{\varkappa\beta} a_{\varrho+\lambda,\alpha}) p_\beta = -\sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} a_\varkappa a_{\varrho+\lambda,\alpha}\] \NFolio{F30}{206}und mithin
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta} n_\alpha p_\beta = -\sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} a_\varkappa a_{\varrho+\lambda} = \sum\limits_{\varkappa,\lambda} c_{\varkappa\lambda} a_\varkappa a_\lambda - \sum\limits_\lambda a_\lambda b_\lambda.\]
Nach Formel \Go{de-q-F30-4-12}{(12.)} \Go{de-F30-s4}{§ 4} ist daher für \(R = O\)
\[K_{m_1 \ldots m_{2\varrho}} = L_N E[\tfrac{1}{2} \sum k_{\alpha\beta} n_\alpha p_\beta], \quad L_N = [-N] L_O.\]
Setzt man diesen Werth in die Gleichung \Go{de-q-F30-4-8}{(8.)} \Go{de-F30-s4}{§ 4} ein, so erhält man
\[\frac{\Psi(u_\lambda, u_{\varrho+\lambda})}{F(u_\lambda, u_{\varrho+\lambda})} = \sum\limits_N [-N] E[\sum\limits_{\alpha,\beta} k_{\alpha\beta} n_\alpha (x_\beta + \tfrac{1}{2} p_\beta)], \tag{11.}\]
wo
\[F(u_\lambda, u_{\varrho+\lambda}) = E[\tfrac{1}{2} \sum\limits_{\alpha,\beta,\gamma} a_{\gamma\alpha} b_{\gamma\beta} x_\alpha x_\beta] = E[\tfrac{1}{2} \sum\limits_{\alpha,\beta} b_{\alpha\beta} u_\alpha x_\beta] \tag{12.}\]
ist.

\Head{\SecMark{F30-s7}{§ 7. Die Anzahl der linear unabhängigen gleichändrigen Jacobischen Functionen}§ 7. Die Anzahl der linear unabhängigen gleichändrigen \emph{Jacobi}schen Functionen.}
Durchläuft \(R\) die \(l^2\) Charakteristiken, so stellt der Ausdruck \Go{de-q-F30-4-17}{(17.)} \Go{de-F30-s4}{§ 4} \(l^2\) Functionen dar, die von einander unabhängig sind. Denn durch \(F(u_\lambda, u_{\varrho+\lambda})\) dividirt, gehen sie in Potenzreihen der Variabeln \(E[x_\alpha]\) über, von denen nicht zwei ein System von Exponenten gemeinsam haben. Es giebt daher \(l^2\) und nach der Formel \Go{de-q-F30-4-18}{(18.)} \Go{de-F30-s4}{§ 4} nicht mehr als \(l^2\) linear unabhängige \emph{Jacobi}sche Functionen, die den Gleichungen \Go{de-q-F30-4-4}{(4.)} und \Go{de-q-F30-4-5}{(5.)} \Go{de-F30-s4}{§ 4} genügen.

Giebt man in einer dieser Functionen \(\Phi(u_\lambda, u_{\varrho+\lambda})\) den Variabeln \(u_{\varrho+\lambda}\) [oder \(u_\lambda\)] bestimmte Werthe, für welche sie nicht verschwindet, so stellt sie eine den Bedingungen \Go{de-q-F30-6-1}{(1.)} [oder \Go{de-q-F30-6-2}{(2.)}] \Go{de-F30-s4}{§ 4} genügende Function \(\varphi(u_\lambda)\) [oder \(\psi(u_{\varrho+\lambda})\)] dar. Es giebt also Functionen \(\varphi\) und \(\psi\), die jene Gleichungen befriedigen. Ist \(\varphi\) irgend eine der ersteren und \(\psi\) eine bestimmte der letzteren Functionen, so lässt sich das Product \(\varphi\psi\) in der Form \Go{de-q-F30-4-18}{(18.)} \Go{de-F30-s4}{§ 4} darstellen. Aus dieser Darstellung erkennt man, indem man die Grössen \(u_{\varrho+\lambda}\) als constant betrachtet, dass es nur eine endliche Anzahl linear unabhängiger \emph{Jacobi}scher Functionen \(\varphi(u_\lambda)\) giebt, \(\varphi_1, \ldots \varphi_n\), aus denen sich alle andern linear zusammensetzen lassen. Die Grössen \(a_{\varrho+\lambda,\alpha}\), \(b_{\varrho+\lambda,\alpha}\) seien jetzt durch die Gleichungen \Go{de-q-F30-3-1}{(1.)} \Go{de-F30-s3}{§ 3} definirt. Entwickelt man dann \(\varphi(u_\lambda)\) nach Potenzen von \(u_1, \ldots u_\varrho\) und ersetzt jeden Coefficienten durch die conjugirt complexe Grösse, so erhält man eine Function \(\varphi_0(u_\lambda)\), welche die Gleichungen
\[\varphi_0(u_\lambda + a_{\varrho+\lambda}) = E[\sum b_{\varrho+\lambda} (u_\lambda + \tfrac{1}{2} a_{\varrho+\lambda}) - c^{(0)}] \varphi_0(u_\lambda)\] \NFolio{F30}{207}befriedigt. Setzt man
\[E[\sum h_\lambda u_{\varrho+\lambda}] \varphi_0(g_\lambda + u_{\varrho+\lambda}) = \psi(u_{\varrho+\lambda}),\]
so kann man die Constanten \(g_\lambda\), \(h_\lambda\) so wählen, dass die Parameter dieser Function, welche dieselben Perioden erster und zweiter Gattung hat, wie \(\varphi_0\), beliebig vorgeschriebene Werthe erhalten, z. B. solche, dass \(\psi\) den Gleichungen \Go{de-q-F30-4-2}{(2.)} \Go{de-F30-s4}{§ 4} genügt (\emph{J. F.} \Go{de-F29-s3}{§ 3}). Gehen auf diese Weise aus den \(n\) Functionen \(\varphi_\mu(u_\lambda)\) \((\mu = 1, \ldots n)\) die \(n\) Functionen \(\psi_\mu(u_{\varrho+\lambda})\) hervor, so sind dieselben von einander unabhängig, und jede andere mit ihnen gleichändrige Function \(\psi\) ist eine lineare Verbindung derselben.

Ist nun \(\Phi(u_\lambda, u_{\varrho+\lambda})\) irgend eine die Gleichungen \Go{de-q-F30-4-4}{(4.)} und \Go{de-q-F30-4-5}{(5.)} \Go{de-F30-s4}{§ 4} befriedigende Function, so ist dieselbe, falls man die Grössen \(u_{\varrho+\lambda}\) als constant betrachtet, mit \(\varphi(u_\lambda)\) gleichändrig und lässt sich daher auf die Form \(\Phi(u_\lambda, u_{\varrho+\lambda}) = \sum L_\mu \varphi_\mu(u_\lambda)\) bringen, wo die Coefficienten \(L_\mu\) von den Variabeln \(u_\lambda\) unabhängig sind. Aus dieser Gleichung erhält man, indem man den Variabeln \(u_\lambda\) \(n\) \emph{willkürliche} Systeme von Werthen beilegt, \(n\) Gleichungen zwischen den Unbekannten \(L_\mu\), deren Determinante wegen der linearen Unabhängigkeit der Functionen \(\varphi_\mu(u_\lambda)\) nicht verschwindet. Durch Auflösung derselben erkennt man, dass die Grössen \(L_\mu\) mit \(\psi\) gleichändrige \emph{Jacobi}sche Functionen der Variabeln \(u_{\varrho+\lambda}\) sind. Mithin lässt sich jeder dieser Coefficienten auf die Form
\[L_\mu = \sum\limits_\nu L_{\mu\nu} \psi_\nu(u_{\varrho+\lambda})\]
bringen, und folglich ist
\[\Phi(u_\lambda, u_{\varrho+\lambda}) = \sum\limits_{\mu,\nu} L_{\mu\nu} \varphi_\mu(u_\lambda) \psi_\nu(u_{\varrho+\lambda}).\]
Die Anzahl der linear unabhängigen mit dem Producte \(\varphi \ldotp \psi\) gleichändrigen Functionen ist daher gleich \(n^2\). Da dieselbe aber, wie oben gezeigt, gleich \(l^2\) ist, so ist \(n = l\). Damit ist der Satz \emph{J. F.} \Go{de-F29-s8}{§ 8} aufs neue bewiesen.

\Head{\SecMark{F30-s8}{§ 8. Gerade und ungerade Functionen}§ 8. Gerade und ungerade Functionen.}
Damit die \emph{Jacobi}sche Function \(\varphi(u_\lambda)\) gerade oder ungerade sei, müssen die \(2\varrho\) Grössen\FA{q-F30-8-1}
\[2c_\alpha = h_\alpha \tag{1.}\]
ganze Zahlen sein. Ist diese Bedingung erfüllt, und ist \(g\) die Anzahl der geraden, \(h\) die der ungeraden linear unabhängigen mit \(\varphi\) gleichändrigen \NFolio{F30}{208}Functionen, so ist\FA{q-F30-8-2}
\[g + h = l. \tag{2.}\]
Sind \(\varphi_\mu(u_\lambda)\) \((\mu = 1, \ldots l)\) irgend \(l\) unabhängige mit \(\varphi\) gleichändrige Functionen, so sind unter den Functionen \(\varphi_\mu(u_\lambda) + \varphi_\mu(-u_\lambda)\) genau \(g\) und unter den Functionen \(\varphi_\mu(u_\lambda) - \varphi_\mu(-u_\lambda)\) genau \(h\) unabhängig (\emph{J. F.} \Go{de-F29-s10}{§ 10}). Multiplicirt man jede dieser Functionen mit \(l\) unabhängigen, den Bedingungen \Go{de-q-F30-4-2}{(2.)} \Go{de-F30-s4}{§ 4} genügenden Functionen \(\psi_\nu(u_{\varrho+\lambda})\), so erkennt man, dass unter den \(l^2\) Functionen \(\Psi[R](u_\lambda,\penalty300  u_{\varrho+\lambda}) + \Psi[R](-u_\lambda,\penalty300  u_{\varrho+\lambda})\) genau \(gl\) und unter den \(l^2\) Functionen \(\Psi[R](u_\lambda,\penalty300  u_{\varrho+\lambda}) - \Psi[R](-u_\lambda,\penalty300  u_{\varrho+\lambda})\) genau \(hl\) linear unabhängig sind.

Unter den Bedingungen \Go{de-q-F30-8-1}{(1.)} ist die Function \(\Psi(-u_\lambda, u_{\varrho+\lambda})\) mit \(\Psi(u_\lambda, u_{\varrho+\lambda})\) gleichändrig, und daher lassen sich die Coefficienten \(m_R\) so bestimmen, dass\FA{q-F30-8-3}
\[l\Psi(-u_\lambda, u_{\varrho+\lambda}) = \sum\limits_R m_R \Psi[R](u_\lambda, u_{\varrho+\lambda}) \tag{3.}\]
wird, wo \(R\) die \(l^2\) Elemente der Gruppe \(\mathfrak{R}\) durchläuft. Um \(m_R\) für alle Charakteristiken zu definiren, setze ich fest, dass das Product \(m_R \Psi[R](u_\lambda, u_{\varrho+\lambda})\) ungeändert bleiben soll, wenn \(R\) durch eine mod. \(\mathfrak{O}\) congruente Charakteristik ersetzt wird, setze ich also, da \([-N] = [N]\) ist,\FA{q-F30-8-4}
\[m_{R+N} = [R, N][N] m_R. \tag{4.}\]
Ist dann \(S\) eine bestimmte Charakteristik, so durchläuft \(R-S\) zugleich mit \(R\) die Gruppe \(\mathfrak{R}\), und mithin ist auch
\[l\Psi(-u_\lambda, u_{\varrho+\lambda}) = \sum\limits_R m_{R-S} \Psi[R-S](u_\lambda, u_{\varrho+\lambda}).\]
Vermehrt\Sic{f270} man \(u_{\varrho+\lambda}\) um \(A'_{\varrho+\lambda}\), so erhält man nach Gleichung \Go{de-q-F30-6-3}{(3.)} \Go{de-F30-s6}{§ 6}\FA{q-F30-8-5}
\[l\Psi[S](-u_\lambda, u_{\varrho+\lambda}) = \sum\limits_R m_{R-S} [S, R] \Psi[R](u_\lambda, u_{\varrho+\lambda}). \tag{5.}\]
Auch in dieser Summe bleibt jedes Glied ungeändert, wenn \(R\) durch eine congruente Charakteristik ersetzt wird. Sei nun \(e_{RS} = 0\), wenn \(R\) und \(S\) (mod. \(\mathfrak{O}\)) verschieden sind, dagegen
\[e_{R,R+N} = [R, N][N], \tag{6.}\]
also speciell \(e_{RR} = 1\). Dann ist
\[l(\Psi[S](u_\lambda, u_{\varrho+\lambda}) + \Psi[S](-u_\lambda, u_{\varrho+\lambda})) = \sum\limits_R (m_{R-S} [S, R] + le_{RS}) \Psi[R](u_\lambda, u_{\varrho+\lambda}).\]
Durchläuft \(S\) die Gruppe \(\mathfrak{R}\), so sind unter diesen \(l^2\) Functionen, wie oben gezeigt, genau \(lg\) linear unabhängig. Folglich ist der Rang (vgl. dieses Journal Bd. 86, S. 148) des Systems
\[m_{R-S} [S, R] + le_{RS},\] \NFolio{F30}{209}wo sowohl \(R\) als auch \(S\) die Gruppe \(\mathfrak{R}\) durchläuft, gleich \(lg\). Mithin verschwindet die Determinante \(|m_{R-S}[S, R] + xe_{RS}|\) für \(x = l\) mindestens von der Ordnung \(l^2 - lg = lh\). Ebenso zeigt man aber, dass sie für \(x = -l\) mindestens von der Ordnung \(lg\) verschwindet. Da sie nicht für mehr als \(l^2 = lg + lh\) Werthe verschwinden kann, so ist daher
\[|m_{R-S}[S, R] + xe_{RS}| = (x+l)^{lg} (x-l)^{lh}. \tag{7.}\]
Vergleicht man in dieser Relation die Coefficienten von \(x^{l^2-1}\), so erhält man, falls man \(m_O\) kurz mit \(m\) bezeichnet, \(l^2(g-h) = \sum m_{R-R} = l^2 m\) oder\FA{q-F30-8-8}
\[m = g - h. \tag{8.}\]
Der Gleichung \Go{de-q-F30-6-8}{(8.)} \Go{de-F30-s6}{§ 6} zufolge ist\FA{q-F30-8-9}
\[\frac{m}{l} = \int_0^1 \ldots \int_0^1 \frac{\Psi(-u_\lambda, u_{\varrho+\lambda})}{F(u_\lambda, u_{\varrho+\lambda})} dx_1 \ldots dx_{2\varrho}, \tag{9.}\]
wo
\[\Psi(-u_\lambda, u_{\varrho+\lambda}) = \sum [N] F[N](-u_\lambda, u_{\varrho+\lambda})\]
ist. Nun ist aber
\[\begin{gathered} F[N](-u_\lambda, u_{\varrho+\lambda}) : F(u_\lambda, u_{\varrho+\lambda}) \\ = E[-2\sum c_{\varkappa,\varrho+\lambda} u_\varkappa u_{\varrho+\lambda} + \sum c_{\varkappa,\varrho+\lambda} a_\varkappa u_{\varrho+\lambda} + \sum c_{\varkappa\lambda} (-u_\varkappa + \tfrac{1}{2} a_\varkappa) a_\lambda - \sum b_\varkappa (-u_\varkappa + \tfrac{1}{2} a_\varkappa)] \end{gathered}\]
und daher nach Gleichung \Go{de-q-F30-2-12}{(12.)} \Go{de-F30-s2}{§ 2}
\[\frac{\Psi(-u_\lambda, u_{\varrho+\lambda})}{F(u_\lambda, u_{\varrho+\lambda})} = \sum\limits_N [N] E[-2\sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} (u_\varkappa - \tfrac{1}{2} a_\varkappa)(u_{\varrho+\lambda} - \tfrac{1}{2} a_{\varrho+\lambda})].\]
Geht die quadratische Form \(2i\sum c_{\varkappa,\varrho+\lambda} u_\varkappa u_{\varrho+\lambda}\) durch die Substitution \Go{de-q-F30-4-7}{(7.)} \Go{de-F30-s4}{§ 4} in \(f(x_1, \ldots x_{2\varrho}) = f(x_\alpha)\) über, so ist
\[2i\sum c_{\varkappa,\varrho+\lambda} (u_\varkappa - \tfrac{1}{2} a_\varkappa)(u_{\varrho+\lambda} - \tfrac{1}{2} a_{\varrho+\lambda}) = f(x_\alpha - \tfrac{1}{2} n_\alpha),\]
und mithin (falls man \(N\) durch \(N'\) ersetzt)
\[\frac{\Psi(-u_\lambda, u_{\varrho+\lambda})}{F(u_\lambda, u_{\varrho+\lambda})} = \sum\limits_{N'} [N'] e^{-\pi 2f(x_\alpha - \frac{1}{2} n'_\alpha)}.\]
In dieser Summe setze ich \(n'_\alpha = n_\alpha + 2m_\alpha\), wo jede der Zahlen \(n_\alpha\) ein vollständiges Restsystem (mod. 2) durchläuft und jede der Zahlen \(m_\alpha\) sich von \(-\infty\) bis \(+\infty\) bewegt. Dann ergiebt sich
\[\frac{\Psi(-u_\lambda, u_{\varrho+\lambda})}{F(u_\lambda, u_{\varrho+\lambda})} = \sum\limits_N [N] (\sum\limits_M e^{-2\pi f(x_\alpha - \frac{1}{2} n_\alpha - m_\alpha)}).\]
Nun ist aber (\emph{Hermite}, \emph{Liouv.} Journ. 1858, p. 34; \emph{Weber}, dieses Journal Bd. 74, S. 67)\NFolio{F30}{210}
\[\begin{aligned} & \int_0^1 \ldots \int_0^1 \sum\limits_M e^{-\pi 2f(x_\alpha - \frac{1}{2} n_\alpha - m_\alpha)} dx_1 \ldots dx_{2\varrho} \\ &= \int_{-\infty}^{+\infty} \ldots \int_{-\infty}^{+\infty} e^{-\pi 2f(x_\alpha - \frac{1}{2} n_\alpha)} dx_1 \ldots dx_{2\varrho} \\ &= \int_{-\infty}^{+\infty} \ldots \int_{-\infty}^{+\infty} e^{-\pi 2f(x_\alpha)} dx_1 \ldots dx_{2\varrho} = \frac{1}{\sqrt{D}}, \end{aligned}\]
wo \(D\) die Determinante der quadratischen Form \(2f(x_\alpha)\) ist, deren reeller Theil für reelle Werthe der Variabeln eine positive Form ist. Da nach Formel \Go{de-q-F30-8-8}{(8.)} \(m\) von der Wahl der Perioden \(a_{\varrho+\lambda,\alpha}\) unabhängig ist, so kann man über dieselben die Voraussetzung \Go{de-q-F30-3-1}{(1.)} \Go{de-F30-s3}{§ 3} machen. Dann sind aber in der Form \(2i\sum c_{\varkappa,\varrho+\lambda} u_\varkappa u_{\varrho+\lambda}\) die Coefficienten \(ic_{\varkappa,\varrho+\lambda}\) und \(ic_{\lambda,\varrho+\varkappa}\) conjugirt complexe Grössen. Setzt man also für die Variabeln \(u_\lambda\) und \(u_{\varrho+\lambda}\) die conjugirt complexen Grössen \(\sum\limits_\alpha a_{\lambda\alpha} x_\alpha\) und \(\sum\limits_\alpha a_{\varrho+\lambda,\alpha} x_\alpha\), so erhält man einen reellen Ausdruck \(f(x_\alpha)\). Demnach sind alle Elemente des letzten Integrals positiv und folglich ist \(\sqrt{D}\) eine positive Grösse. Da nun in \Go{de-F30-s2}{§ 2} gezeigt ist, dass \(D = 2^{2\varrho} l^2\) ist, so ergiebt sich\FA{q-F30-8-10}
\[2^\varrho m = \sum [N] = \sum\limits_{n_1 \ldots n_{2\varrho}} (-1)^{\sum\limits_\alpha h_\alpha n_\alpha + \sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta} n_\alpha n_\beta}, \tag{10.}\]
wo jeder der Zahlen \(n_\alpha\) die Werthe 0 und 1 zu ertheilen sind. Die Charakteristiken von \(\mathfrak{O}\) bilden, falls man die mod. \(2\mathfrak{O}\) congruenten nicht als verschieden betrachtet, eine Gruppe von \(2^{2\varrho}\) Elementen, die ich mit \(\mathfrak{M}\) bezeichnen werde. Die Charakteristiken dieser Gruppe durchläuft \(N\) in der obigen Summe.

Aus der Gleichung \Go{de-q-F30-6-9}{(9.)} \Go{de-F30-s6}{§ 6} und aus den Gleichungen \Go{de-q-F30-8-2}{(2.)} und \Go{de-q-F30-8-9}{(9.)} ergeben sich die merkwürdigen Formeln
\[\left\{ \begin{aligned} \frac{2g}{l} &= \int_0^1 \ldots \int_0^1 \frac{\Psi(u_\lambda, u_{\varrho+\lambda}) + \Psi(-u_\lambda, u_{\varrho+\lambda})}{F(u_\lambda, u_{\varrho+\lambda})} dx_1 \ldots dx_{2\varrho}, \\ \frac{2h}{l} &= \int_0^1 \ldots \int_0^1 \frac{\Psi(u_\lambda, u_{\varrho+\lambda}) - \Psi(-u_\lambda, u_{\varrho+\lambda})}{F(u_\lambda, u_{\varrho+\lambda})} dx_1 \ldots dx_{2\varrho}. \end{aligned} \right. \tag{11.}\]

In ähnlicher Art wie oben lassen sich alle in die Formel \Go{de-q-F30-8-4}{(4.)} eingehenden Zahlen \(m_R\) bestimmen. Einfacher aber erkennt man ihre Bedeutung auf folgendem Wege. Jede den Gleichungen \Go{de-q-F30-4-1}{(1.)} \Go{de-F30-s4}{§ 4} genügende Function \(\varphi(u_\lambda)\) lässt sich (und zwar für \(l > 1\) auf verschiedene Arten) in der Form
\[\varphi(u_\lambda) = \sum\limits_S L_S \Psi[S](u_\lambda, u_{\varrho+\lambda})\] \NFolio{F30}{211}darstellen, wo \(S\) die \(l^2\) (mod. \(\mathfrak{O}\)) verschiedenen Charakteristiken durchläuft und \(L_S\) von den Variabeln \(u_\lambda\) unabhängig ist. Setzt man nun
\[\varphi[R](u_\lambda) = \varphi(u_\lambda + A_\lambda) E[-\sum B_\lambda (u_\lambda + \tfrac{1}{2} A_\lambda)], \tag{12.}\]
so ergeben sich in analoger Weise, wie aus den Gleichungen \Go{de-q-F30-6-1}{(1.)} \Go{de-F30-s6}{§ 6} die Gleichungen \Go{de-q-F30-6-2}{(2.)} und \Go{de-q-F30-6-5}{(5.)} \Go{de-F30-s6}{§ 6} abgeleitet worden sind, die Relationen
\[\varphi[R](u_\lambda + A'_\lambda) = [R, S] \varphi[R+S](u_\lambda) E[\sum B'_\lambda (u_\lambda + \tfrac{1}{2} A'_\lambda)], \tag{13.}\]
\[\FA{q-F30-8-14}\mathopen{}\varphi[R+N](u_\lambda) = [R, N][N] \varphi[R](u_\lambda). \tag{14.}\]
Vermehrt man also in der obigen Gleichung \(u_\lambda\) um \(A_\lambda\), so erhält man
\[\varphi[R](u_\lambda) = \sum\limits_S L_S [S, R] \Psi[R+S](u_\lambda, u_{\varrho+\lambda}).\]
Ersetzt man in der Summe \Go{de-q-F30-8-5}{(5.)} \(R\) durch \(R+S\), so findet man
\[l\Psi[S](-u_\lambda, u_{\varrho+\lambda}) = \sum\limits_R m_R [S, R] \Psi[R+S](u_\lambda, u_{\varrho+\lambda}).\]
Multiplicirt man diese Gleichung mit \(L_S\) und summirt nach \(S\), so ergiebt sich daher\FA{q-F30-8-15}
\[l\varphi(-u_\lambda) = \sum\limits_R m_R \varphi[R](u_\lambda). \tag{15.}\]
Die Zahlen \(m_R\) können also dadurch definirt werden, dass für jede den Gleichungen \Go{de-q-F30-4-1}{(1.)} \Go{de-F30-s4}{§ 4} genügende Function die Relation \Go{de-q-F30-8-15}{(15.)} besteht. Setzt man nun
\[\varphi(u_\lambda + \tfrac{1}{2} A_\lambda) E[-\tfrac{1}{2} \sum B_\lambda u_\lambda] = \chi(u_\lambda),\]
so ist
\[\chi(u_\lambda + a_\lambda) = [N, R] E[\sum b_\lambda (u_\lambda + \tfrac{1}{2} a_\lambda) + c] \chi(u_\lambda).\]
Diese Relation unterscheidet sich von der Gleichung \Go{de-q-F30-4-4}{(4.)} \Go{de-F30-s4}{§ 4} nur dadurch, dass an die Stelle der Parameter \(c_\alpha\) die Grössen \(c_\alpha + \frac{1}{2} \sum\limits_\beta k_{\alpha\beta} r_\beta\) getreten sind, die ebenfalls die Hälften ganzer Zahlen sind. Ferner ist
\[\chi[S](u_\lambda) = [R, S] \varphi[S](u_\lambda + \tfrac{1}{2} A_\lambda) E[-\tfrac{1}{2} \sum B_\lambda u_\lambda].\]
Vermindert man nun in der aus \Go{de-q-F30-8-3}{(3.)} folgenden Gleichung
\[l\varphi(-u_\lambda) = \sum\limits_S m_{R+S} \varphi[R+S](u_\lambda)\]
die Variabeln \(u_\lambda\) um \(\frac{1}{2} A_\lambda\), so erhält man
\[\begin{aligned} l\varphi(-u_\lambda + \tfrac{1}{2} A_\lambda) &= \sum\limits_S m_{R+S} \varphi[R+S](u_\lambda + \tfrac{1}{2} A_\lambda - A_\lambda) \\ &= E[-\sum B_\lambda u_\lambda] \sum\limits_S m_{R+S} \varphi[S](u_\lambda + \tfrac{1}{2} A_\lambda) \end{aligned}\text{\Sic{f271}}\]
und mithin
\[l\chi(-u_\lambda) = \sum\limits_S m_{R+S} \chi[S](u_\lambda). \tag{16.}\]

\NFolio{F30}{212}Folglich hat \(m_R\) für die Functionen \(\chi(u_\lambda)\) die nämliche Bedeutung, wie \(m\) für die Functionen \(\varphi(u_\lambda)\) und daher ist\FA{q-F30-8-17}
\[2^\varrho m_R = \sum\limits_N [R, N][N] = \sum\limits_{n_1 \ldots n_{2\varrho}} (-1)^{\sum\limits_\alpha h_\alpha n_\alpha + \sum\limits_{\alpha,\beta} k_{\alpha\beta} r_\alpha n_\beta + \sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta} n_\alpha n_\beta}. \tag{17.}\]

Aus den Gleichungen \Go{de-q-F30-8-15}{(15.)} und \Go{de-q-F30-8-17}{(17.)} folgt
\[2^\varrho l\varphi(-u_\lambda) = \sum\limits_{R,N} [R, N][N] \varphi[R](u_\lambda),\]
also nach Gleichung \Go{de-q-F30-8-14}{(14.)}
\[2^\varrho l\varphi(-u_\lambda) = \sum\limits_{R,N} \varphi[R+N](u_\lambda).\]
Man gelangt daher zu dem merkwürdigen Satze\Fn{Die Function \(\Phi(u_\lambda,\penalty300  u_{\varrho+\lambda}) = \sum\limits_P \Psi[P](-u_\lambda,\penalty300  u_{\varrho+\lambda})\) genügt, wie leicht zu zeigen, den Gleichungen \Go{de-q-F30-4-4}{(4.)} und \Go{de-q-F30-4-5}{(5.)} \Go{de-F30-s4}{§ 4} und \Go{de-q-F30-6-4}{(4.)} \Go{de-F30-s6}{§ 6} (für \(R = O\)), und kann sich daher nach \Go{de-F30-s6}{§ 6} von \(\Psi(u_\lambda, u_{\varrho+\lambda})\) nur um einen constanten Factor \(L\) unterscheiden. Vermehrt man in der erhaltenen Gleichung \(u_\lambda\) um \(A_\lambda\), setzt für \(R\) alle mod. \(2\mathfrak{O}\) verschiedenen Charakteristiken und addirt die so erhaltenen Gleichungen, so ergiebt sich \(L^2 = 2^{2\varrho} l^2\). Auf diesem Wege kann man also die Zahlen \(m_R\) nur bis auf ein gemeinsames Vorzeichen genau bestimmen.}:

II. \emph{Durchläuft \(P\) alle mod. 2 verschiedenen Systeme von Zahlen \(p_\alpha\), für welche die \(2\varrho\) Ausdrücke \(\sum\limits_\alpha k_{\alpha\beta} p_\alpha\) ganze Zahlen sind, so ist}
\[2^\varrho l\varphi(-u_\lambda) = \sum\limits_P \varphi[P](u_\lambda). \tag{18.}\]

\emph{Anmerkung:} Bei der Herleitung der Formel \Go{de-q-F30-8-10}{(10.)} ist die Bestimmung des Vorzeichens von \(\sqrt{D}\) die Hauptsache. Ich will daher zeigen, wie man dieselbe direct ausführen kann, ohne über die Grössen \(a_{\varrho+\lambda,\alpha}\) eine specielle Voraussetzung zu machen. Ist \(f(x_1, \ldots x_\sigma)\) eine quadratische Form mit complexen Coefficienten, aber reellen Variabeln, deren reeller Theil eine positive Form ist, so ist
\[\int_{-\infty}^{+\infty} \ldots \int_{-\infty}^{+\infty} e^{-\pi f(x_1, \ldots x_\sigma)} dx_1 \ldots dx_\sigma = \frac{1}{\sqrt{D}}, \tag{19.}\]
wo \(D\) die Determinante von \(f\) ist. Zufolge der über \(f\) gemachten Annahme lässt sich diese Function durch eine reelle Substitution in eine Form verwandeln, die nur die Quadrate der Variabeln enthält (\emph{Weierstrass}, Berliner Monatsber. 1858). Mit Hülfe dieser Umformung erhält man (wie Herr \emph{Weierstrass} in seinen Vorlesungen gezeigt hat) für das Vorzeichen von \(\sqrt{D}\) folgende Bestimmung: Ist \(f_0\) der zu \(f\) conjugirt complexe Ausdruck, so verschwindet die Determinante der Formenschaar \(f - sf_0\) nur für Werthe vom \NFolio{F30}{213}absoluten Betrage 1 und nicht für \(s = -1\). Durchläuft \(s\) diese \(\sigma\) Werthe, und bezeichnet man die \emph{Phase} \(\varphi\) einer complexen Grösse \(s = \varrho e^{i\varphi}\) mit \(Ph(s)\), so ist\FA{q-F30-8-20}
\[Ph(\sqrt{D}) = \tfrac{1}{4} \sum Ph(s), \tag{20.}\]
falls\FA{q-F30-8-21}
\[-\pi < Ph(s) < \pi \tag{21.}\]
ist.

Sind nun \(y_\alpha\) die durch die \(2\varrho\) linearen Gleichungen
\[\sum\limits_\alpha a_{\lambda\alpha} y_\alpha = -\sum\limits_\alpha a_{\lambda\alpha} x_\alpha, \quad \sum\limits_\alpha a_{\varrho+\lambda,\alpha} y_\alpha = \sum\limits_\alpha a_{\varrho+\lambda,\alpha} x_\alpha\]
bestimmten linearen Functionen der unabhängigen Variabeln \(x_\alpha\), so ist nach Gleichung \Go{de-q-F30-2-10}{(10.)} \Go{de-F30-s2}{§ 2}
\[\begin{aligned} \sum\limits_\beta k_{\alpha\beta} x_\beta &= \sum\limits_{\varkappa,\lambda,\beta} c_{\varkappa,\varrho+\lambda} (a_{\varkappa\alpha} a_{\varrho+\lambda,\beta} - a_{\varkappa\beta} a_{\varrho+\lambda,\alpha}) x_\beta \\ &= \sum c_{\varkappa,\varrho+\lambda} (a_{\varkappa\alpha} a_{\varrho+\lambda,\beta} + a_{\varkappa\beta} a_{\varrho+\lambda,\alpha}) y_\beta, \end{aligned}\]
also wenn man, wie in \Go{de-F30-s2}{§ 2},
\[-\tfrac{1}{2} \sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} (a_{\varkappa\alpha} a_{\varrho+\lambda,\beta} + a_{\varkappa\beta} a_{\varrho+\lambda,\alpha}) = t_{\alpha\beta} = t_{\beta\alpha} \tag{22.}\]
setzt,
\[\sum\limits_\beta k_{\alpha\beta} x_\beta = -2\sum\limits_\gamma t_{\alpha\gamma} y_\gamma.\]
Ebenso ergiebt sich
\[\sum\limits_\gamma k_{\gamma\delta} y_\gamma = 2\sum\limits_\beta t_{\beta\delta} x_\beta.\]
Eliminirt man aus diesen Gleichungen die Variabeln \(y_\gamma\), so erhält man
\[l^2 \sum\limits_\beta k_{\alpha\beta} x_\beta = -4\sum\limits_{\beta,\gamma,\delta} l_{\gamma\delta} t_{\alpha\gamma} t_{\beta\delta} x_\beta\]
und daher\Fn{Diese Gleichung zeigt, dass das System der Parameter \(t_{\alpha\beta}\) ein \emph{singuläres} ist, (vgl. dieses Journal Bd. 95, S. 272). In der That ist die Transformation, durch welche \(\Phi(u_\lambda, u_{\varrho+\lambda})\) in \(\Phi(-u_\lambda, u_{\varrho+\lambda})\) übergeht, eine \emph{principale}.}
\[l^2 k_{\alpha\beta} = -4\sum\limits_{\gamma,\delta} l_{\gamma\delta} t_{\alpha\gamma} t_{\beta\delta}. \tag{23.}\]
Daraus folgt
\[\sum\limits_{\gamma,\delta} l_{\gamma\delta} t_{\alpha\gamma} t_{\beta\delta} = \sum\limits_{\gamma,\delta} l_{\gamma\delta} t_{\alpha\gamma}^{(0)} t_{\beta\delta}^{(0)}\]
und mithin
\[\sum\limits_{\gamma,\delta} l_{\gamma\delta} (t_{\alpha\gamma} + st_{\alpha\gamma}^{(0)}) t_{\beta\delta} = \sum\limits_{\gamma,\delta} l_{\gamma\delta} t_{\alpha\gamma}^{(0)} (t_{\beta\delta}^{(0)} + st_{\beta\delta}).\]
Also ist
\[|t_{\alpha\beta}| \, |t_{\alpha\beta} + st_{\alpha\beta}^{(0)}| = |t_{\alpha\beta}^{(0)}| \, |t_{\alpha\beta}^{(0)} + st_{\alpha\beta}|\] \NFolio{F30}{214}eine reciproke Function\Fn{Ist \(t_{\alpha\beta} = r_{\alpha\beta} + is_{\alpha\beta}\), so ist \(|r_{\alpha\beta} + ts_{\alpha\beta}|\) eine gerade Function von \(t\).} von \(s\) (mit reellen Coefficienten). Setzt man nun \(f(x_1, \ldots x_{2\varrho}) = -2i\sum t_{\alpha\beta} x_\alpha x_\beta\), so ist jene Function, welche für \(s = -1\) nicht verschwindet, bis auf einen constanten Factor gleich der Determinante der Formenschaar \(f - sf_0\). Die von 1 verschiedenen Werthe, für welche diese Determinante Null ist, sind folglich paarweise reciproke Grössen. Da aber unter der Voraussetzung \Go{de-q-F30-8-21}{(21.)} \(Ph(s) + Ph\left(\frac{1}{s}\right) = 0\) und \(Ph(1) = 0\) ist, so ist nach Gleichung \Go{de-q-F30-8-20}{(20.)} auch \(Ph(\sqrt{D}) = 0\), also ist \(\sqrt{D}\) positiv.

\Head{\SecMark{F30-s9}{§ 9. Ueber die Zahlen mR}§ 9. Ueber die Zahlen \(m_R\).}
Die Entwicklungen des vorigen Paragraphen will ich noch durch einige arithmetische Erörterungen über die Zahlen \(m_R\) vervollständigen. Nach Gleichung \Go{de-q-F30-8-3}{(3.)} \Go{de-F30-s8}{§ 8} ist
\[l\Psi(-u_\lambda, u_{\varrho+\lambda}) = \sum\limits_R m_{R+S} \Psi[R+S](u_\lambda, u_{\varrho+\lambda}).\]
Vermindert man \(u_\lambda\) um \(A'_\lambda\), so erhält man\FA{q-F30-9-1}
\[l\Psi[S](-u_\lambda, u_{\varrho+\lambda}) = \sum\limits_R m_{R+S} [S, R] \Psi[R](u_\lambda, u_{\varrho+\lambda}) \tag{1.}\]
und daraus durch Vergleichung mit der Formel \Go{de-q-F30-8-5}{(5.)} \Go{de-F30-s8}{§ 8} \(m_{R+S} = m_{R-S}\) oder\FA{q-F30-9-1s}
\[m_{R+2U} = m_R, \tag{1*.}\]
wie auch direct aus dem Ausdruck \Go{de-q-F30-8-17}{(17.)} \Go{de-F30-s8}{§ 8} zu sehen ist. Mit Hülfe der Gleichung \Go{de-q-F30-8-4}{(4.)} \Go{de-F30-s8}{§ 8} ergiebt sich allgemeiner\FA{q-F30-9-2}
\[m_{R+2U+N} = [R, N][N] m_R. \tag{2.}\]
In der Formel \Go{de-q-F30-9-1s}{(1*.)} wähle ich für \(U\) eine Charakteristik, für welche \(2U = M\) in \(\mathfrak{O}\) enthalten ist. Nach Gleichung \Go{de-q-F30-4-10}{(10.)} \Go{de-F30-s4}{§ 4} ist daher\FA{q-F30-9-3}
\[[M, N] = 1 \quad \text{\emph{für jedes} } N \text{ \emph{in} } \mathfrak{O}, \tag{3.}\]
d. h. die Zahlen \(m_\alpha\) genügen den \(2\varrho\) Congruenzen
\[\sum\limits_\alpha k_{\alpha\beta} m_\alpha \equiv 0 \pmod{2}. \tag{4.}\]
Dann ist nach Formel \Go{de-q-F30-9-1s}{(1*.)} \(m_{R+M} = m_R\) und nach Formel \Go{de-q-F30-8-4}{(4.)} \Go{de-F30-s8}{§ 8}
\[m_{R+M} = [R, M][M] m_R.\]
Ist also nicht\FA{q-F30-9-5}
\[[R, M] = [M] \quad \text{\emph{für jede Lösung} } M \text{ \emph{der Gleichungen} (3.)}, \tag{5.}\] \NFolio{F30}{215}so ist \(m_R = 0\). Der Relation \Go{de-q-F30-8-3}{(3.)} \Go{de-F30-s8}{§ 8} zufolge können die Zahlen \(m_R\) nicht alle Null sein. Ist \(m_S\) von Null verschieden, so befriedigt \(S\) die Gleichungen \Go{de-q-F30-9-5}{(5.)}. Ist \(R\) irgend eine denselben genügende Charakteristik, und setzt man \(R - S = T\), so ist\FA{q-F30-9-6}
\[[T, M] = 1 \quad \text{\emph{für jede Lösung} } M \text{ \emph{der Gleichungen} (3.)}. \tag{6.}\]
Damit die Gleichung \Go{de-q-F30-9-3}{(3.)} für jedes Element \(N\) der Gruppe \(\mathfrak{O}\) und die Gleichungen \Go{de-q-F30-9-5}{(5.)} und \Go{de-q-F30-9-6}{(6.)} für jede Lösung \(M\) der Gleichungen \Go{de-q-F30-9-3}{(3.)} bestehe, reicht es hin, dass diese Relationen für alle mod. \(2\mathfrak{O}\) incongruenten Elemente \(N\) oder \(M\) stattfinden, d. h. für die Charakteristiken der in \Go{de-F30-s8}{§ 8} mit \(\mathfrak{M}\) bezeichneten Gruppe. Sei \(t\) die Anzahl der mod. \(2\mathfrak{O}\) incongruenten Lösungen \(M\) der Congruenzen \Go{de-q-F30-9-3}{(3.)}. Da sie durch \(M = O\) befriedigt werden, so ist \(t \geq 1\).

Sei nun \(T\) eine bestimmte Charakteristik, die den \(t\) Gleichungen \Go{de-q-F30-9-6}{(6.)} genügt, z. B. \(T = O\). Dann betrachte ich die Summe
\[\sum\limits_{M,N} [T-N, M] = \sum\limits_M ([T, M] \sum\limits_N [N, M]),\]
wo sowohl \(M\) wie \(N\) die \(2^{2\varrho}\) Elemente der Gruppe \(\mathfrak{M}\) durchlaufen. Nach den Entwicklungen am Ende des \Go{de-F30-s5}{§ 5} ist \(\sum\limits_N [N, M] = 0\), wenn \(M\) nicht den Gleichungen \Go{de-q-F30-9-3}{(3.)} genügt. Erfüllt \(M\) aber diese Bedingungen, so ist
\[\sum\limits_N [N, M] = 2^{2\varrho}\]
und zugleich der Voraussetzung nach \([T, M] = 1\). Mithin ist\FA{q-F30-9-7}
\[\sum\limits_{M,N} [T-N, M] = 2^{2\varrho} t. \tag{7.}\]
Für ein bestimmtes \(N\) ist aber nach \Go{de-F30-s5}{§ 5} \(\sum\limits_M [T-N, M] = 0\), falls nicht für jedes Element \(M\) der Gruppe \(\mathfrak{M}\) \([T-N, M] = 1\) ist. Da die Summe \Go{de-q-F30-9-7}{(7.)} von Null verschieden ist, so giebt es folglich solche Charakteristiken \(N\), dass für jedes \(M\) in \(\mathfrak{M}\) und daher auch für jedes \(M\) in \(\mathfrak{O}\) \([T-N, M] = 1\) oder \((\frac{1}{2}T - \frac{1}{2}N, M) = 1\) ist. Mithin ist \(\frac{1}{2}T - \frac{1}{2}N = U\) ein Element der Gruppe \(\mathfrak{R}\), oder es ist \(T = 2U + N\), also \(R = S + 2U + N\). Nach Formel \Go{de-q-F30-9-2}{(2.)} ist folglich \(m_R\) von Null verschieden und unterscheidet sich von \(m_S\) nur durch das Vorzeichen. Dagegen ist\FA{q-F30-9-8}
\[m_R = 0, \quad \text{\emph{wenn nicht} } R = S + 2U + N \tag{8.}\]
ist. Es ergiebt sich also der Satz:

III. \emph{Die Zahl \(m\) ist stets und nur dann von Null verschieden, wenn für jede Lösung der \(2\varrho\) Congruenzen}
\[\sum\limits_\beta k_{\alpha\beta} x_\beta \equiv 0 \pmod{2}\] \NFolio{F30}{216}\emph{auch}
\[\sum\limits_\alpha h_\alpha x_\alpha + \sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta} x_\alpha x_\beta \equiv 0\]
\emph{ist. Ist \(h_\alpha\) ein bestimmtes System von Zahlen, das diese Bedingungen befriedigt, so ist das allgemeinste ihnen genügende System}
\[h'_\alpha \equiv h_\alpha + \sum\limits_\beta k_{\alpha\beta} n_\beta \pmod{2},\]
\emph{wo \(n_1, \ldots n_{2\varrho}\) beliebige ganze Zahlen sind, und es ist die demselben entsprechende Zahl}
\[m' = m(-1)^{\sum h_\alpha n_\alpha + \sideset{}{'}\sum k_{\alpha\beta} n_\alpha n_\beta}.\]

Zu denselben Resultaten kann man auch auf folgendem Wege gelangen: Ersetzt man in den \(l^2\) Gleichungen \Go{de-q-F30-9-1}{(1.)} \(u_\lambda\) durch \(-u_\lambda\) und eliminirt aus den neuen Gleichungen und den ursprünglichen die Functionen \(\Psi[R](-u_\lambda, u_{\varrho+\lambda})\), so erhält man wegen der Unabhängigkeit der Functionen \(\Psi[R](u_\lambda, u_{\varrho+\lambda})\) die Relationen
\[\sum\limits_R [R, S-T] m_{R+S} m_{R+T} = l^2 e_{ST}, \tag{9.}\]
also wenn \(T = O\) ist und \(S\) durch \(2U-T\) ersetzt wird, nach Gleichung \Go{de-q-F30-9-1}{(1.)}
\[\sum\limits_R (R, U)[T, R] m_R m_{R+T} = l^2 e_{O,2U-T}.\]
Multiplicirt man mit \((U, S)\) und summirt nach \(U\) über alle Elemente der Gruppe \(\mathfrak{R}\), so findet man nach Formel \Go{de-q-F30-5-2}{(2.)} \Go{de-F30-s5}{§ 5}\FA{q-F30-9-10}
\[[T, S] m_S m_{S+T} = \sum\limits_U (U, S) e_{O,2U-T}. \tag{10.}\]
Giebt es keine Charakteristik, die der Bedingung \(2U \equiv T \pmod{\mathfrak{O}}\) oder \(T = 2U + N\) genügt, so ist für jede Charakteristik \(U\) \(e_{O,2U-T} = 0\) und mithin \(m_S m_{S+T} = 0\). Ist also \(m_S\) von Null verschieden, so ergiebt sich daraus die Formel \Go{de-q-F30-9-8}{(8.)}.

Für \(T = O\) folgt aus der Gleichung \Go{de-q-F30-9-10}{(10.)} \(m_R^2 = \sum\limits_U (U,\penalty300  R) e_{O,2U}\). Nun ist \(e_{O,2U} = [M]\), wenn \(2U = M\) in der Gruppe \(\mathfrak{O}\) enthalten ist, dagegen \(e_{O,2U} = 0\), wenn dies nicht der Fall ist, und mithin ist\FA{q-F30-9-11}
\[m_R^2 = \sum\limits_R [R, M][M],\text{\Sic{f272}} \tag{11.}\]
wo \(M\) die \(t\) (mod. \(2\mathfrak{O}\)) verschiedenen Lösungen der Gleichungen \Go{de-q-F30-9-3}{(3.)} durchläuft. Setzt man \([R, M][M] = \chi(M)\), so ist den Gleichungen \Go{de-q-F30-4-21}{(21.)} \Go{de-F30-s4}{§ 4} und \Go{de-q-F30-9-3}{(3.)} zufolge \(\chi(M+M') = \chi(M)\chi(M')\). Daher verschwindet die Summe \Go{de-q-F30-9-11}{(11.)}, wenn \(R\) nicht die Gleichungen \Go{de-q-F30-9-5}{(5.)} erfüllt. Ist dies aber der Fall, so ist\NFolio{F30}{217}
\[m_R^2 = t, \tag{12.}\]
also von Null verschieden, womit der Satz III. aufs neue bewiesen ist\Fn{\(t\) ist die Anzahl der (mod. 2) incongruenten Lösungen der \(2\varrho\) Congruenzen \(\sum\limits_\beta k_{\alpha\beta} n_\beta \equiv 0 \pmod{2}\). Sind also von diesen Congruenzen \(\tau\) unabhängig, oder sind in dem System \(k_{\alpha\beta}\) die Determinanten \((\tau+1)\)-ten Grades alle gerade, die \(\tau\)-ten Grades aber nicht alle, so ist \(t = 2^{2\varrho-\tau}\). Da \(h = m_R^2\)\Sic{f273} ein Quadrat ist, so ist \(\tau\) eine gerade Zahl \(2\sigma\), also \(m_R = \pm 2^{\varrho-\sigma}\).}.

Ich betrachte nun die Summe \(\sum\limits_{M,N} [R,\penalty300  M][M][M,\penalty300  N]\), wo sowohl \(M\) wie \(N\) die \(2^{2\varrho}\) Elemente der Gruppe \(\mathfrak{M}\) durchläuft. Da \(\sum\limits_N [M, N]\) nur dann von Null verschieden und zwar gleich \(2^{2\varrho}\) ist, wenn \(M\) die Gleichungen \Go{de-q-F30-9-3}{(3.)} befriedigt, so folgt aus der Gleichung \Go{de-q-F30-9-11}{(11.)}
\[2^{2\varrho} m_R^2 = \sum\limits_{M,N} [R, M][M][M, N],\]
oder wenn man \(M\) durch \(M+N\) ersetzt:
\[2^{2\varrho} m_R^2 = \sum\limits_{M,N} [R, M][M][R, N][N] = (\sum\limits_N [R, N][N])^2.\]
Durch die Formeln \Go{de-q-F30-9-8}{(8.)}, \Go{de-q-F30-9-2}{(2.)} und \Go{de-q-F30-9-11}{(11.)} sind die Zahlen \(m_R\) bis auf ein gemeinsames Vorzeichen genau bestimmt.

Aus der Gleichung \Go{de-q-F30-8-15}{(15.)} \Go{de-F30-s8}{§ 8} ergiebt sich
\[l\varphi[S](-u_\lambda) = \sum\limits_R m_{R+S} [S, R] \varphi[R](u_\lambda).\]
Daher ist
\[l\varphi[2R+S](-u_\lambda) = \sum\limits_T m_{2R+S+T} [2R+S, T] \varphi[T](u_\lambda),\]
also nach Gleichung \Go{de-q-F30-9-1}{(1.)}
\[l\varphi[2R+S](u_\lambda) = \sum\limits_T m_{S+T} (R, T)[S, T] \varphi[T](-u_\lambda).\]
Summirt man nach \(R\), so erhält man folglich
\[lm_S \varphi(-u_\lambda) = \sum\limits_R \varphi[2R+S](u_\lambda). \tag{13.}\]

\Head{\SecMark{F30-s10}{§ 10. Adjungirte Gruppen. Syzygetische Gruppen}§ 10. Adjungirte Gruppen. Syzygetische Gruppen.}
In der folgenden Untersuchung werden zwei Charakteristiken nur dann als verschieden betrachtet, wenn sie (mod. \(\mathfrak{O}\)) incongruent sind. Ist \(\mathfrak{P}\) eine Untergruppe von \(\mathfrak{R}\), so ist die Ordnung \(p\) von \(\mathfrak{P}\) (die Anzahl der Charakteristiken von \(\mathfrak{P}\)) ein Divisor der Ordnung von \(\mathfrak{R}\), \(l^2 = pq\). Durchläuft \(P\) die \(p\) Charakteristiken von \(\mathfrak{P}\) und \(Q\) ein vollständiges System (mod. \(\mathfrak{P}\)) verschiedener \NFolio{F30}{218}Charakteristiken von \(\mathfrak{R}\), deren Anzahl \(q\) ist, so durchläuft \(P+Q\) die Charakteristiken von \(\mathfrak{R}\). Unter den Charakteristiken \(Q\) ist eine und nur eine in \(\mathfrak{P}\) enthalten oder \(\equiv O \pmod{\mathfrak{P}}\). Alle Charakteristiken \(P'\), die mit jeder Charakteristik von \(\mathfrak{P}\) syzygetisch sind, also den Gleichungen\FA{q-F30-10-1}
\[(P, P') = 1 \tag{1.}\]
genügen, bilden eine Gruppe \(\mathfrak{P}'\), welche ich der Gruppe \(\mathfrak{P}\) \emph{adjungirt} nenne. (Vgl. d. J. Bd. 96, S. 94.) Sei \(p'\) die Ordnung von \(\mathfrak{P}'\), \(l^2 = p'q'\) und durchlaufe \(Q'\) ein vollständiges System von \(q'\) (mod. \(\mathfrak{P}'\)) verschiedenen Charakteristiken von \(\mathfrak{R}\).

Mittelst der am Ende des \Go{de-F30-s5}{§ 5} entwickelten Betrachtung ergiebt sich\FA{q-F30-10-2}
\[\sum\limits_{P'} (P', Q) = 0, \quad \sum\limits_{P'} (P', O) = p', \tag{2.}\]
falls \(Q\) nicht \(\equiv O \pmod{\mathfrak{P}}\) ist. Da sich ferner jede Charakteristik und zwar nur in einer Art auf die Form \(R = P+Q\) bringen lässt, so ist nach Gleichung \Go{de-q-F30-5-2}{(2.)} \Go{de-F30-s5}{§ 5} \(\sum\limits_{P,Q} (P',\penalty300  P+Q) = 0\), falls \(P'\) von \(O\) verschieden ist. Diese Summe ist aber gleich dem Producte \((\sum\limits_P (P',\penalty300  P))(\sum\limits_Q (P',\penalty300  Q))\), und da nach \Go{de-q-F30-10-1}{(1.)} der erste Factor von Null verschieden ist, so ist
\[\sum\limits_Q (P', Q) = 0, \quad \sum\limits_Q (O, Q) = q. \tag{3.}\]
Ist daher \(P'_0\) eine bestimmte der Charakteristiken \(P'\), und \(Q_0\) eine bestimmte der Charakteristiken \(Q\), so ist
\[\begin{gathered} \sum\limits_{Q,P'} (P'_0, Q)(Q, P')(P', Q_0) = \sum\limits_Q ((P'_0, Q) \sum\limits_{P'} (P', Q_0 - Q)) \\ = p'(P'_0, Q_0) = \sum\limits_{P'} ((P', Q_0) \sum\limits_Q (P'_0 - P', Q)) = q(P'_0, Q_0), \end{gathered}\]
also \(p' = q\) und folglich, weil \(l^2 = pq = p'q'\) ist,\FA{q-F30-10-4}
\[l^2 = pp'. \tag{4.}\]
Aus dieser Relation in Verbindung mit der aus \Go{de-q-F30-10-1}{(1.)} folgenden Gleichung \((P', P) = 1\) ergiebt sich, dass die adjungirte Gruppe von \(\mathfrak{P}'\) alle Charakteristiken von \(\mathfrak{P}\) und keine weiteren enthält. Jede der beiden Gruppen \(\mathfrak{P}\) und \(\mathfrak{P}'\) ist also die adjungirte der andern.

Eine Gruppe \(\mathfrak{P}\), die sich selbst adjungirt ist, heisst eine \emph{syzygetische} Gruppe. Die Ordnung einer solchen Gruppe ist nach \Go{de-q-F30-10-4}{(4.)} gleich \(l\). Von den Charakteristiken \(P_1, \ldots P_l\) der Gruppe \(\mathfrak{P}\) sind je zwei syzygetisch
\[(P_\alpha, P_\beta) = 1, \quad [P_\alpha, P_\beta] = [P_\beta, P_\alpha], \tag{5.}\]
und jede Charakteristik, die mit allen Charakteristiken von \(\mathfrak{P}\) syzygetisch \NFolio{F30}{219}ist, ist in \(\mathfrak{P}\) enthalten. Um eine solche Gruppe zu construiren, nehme man eine \emph{beliebige} Charakteristik \(P_1\), bestimme dann eine von \(P_1\) verschiedene Charakteristik \(P_2\), die der Gleichung \((P_1, P_2) = 1\) genügt, dann eine von \(P_1\) und \(P_2\) verschiedene \(P_3\), die den beiden Gleichungen \((P_1, P_3) = 1\) und \((P_2, P_3) = 1\) genügt, u. s. w. Nach Gleichung \Go{de-q-F30-10-4}{(4.)} muss es immer möglich sein, diesen Forderungen zu genügen, bis man \(l\) Charakteristiken gefunden hat. Durchläuft \(Q\) ein vollständiges System (mod. \(\mathfrak{P}\)) verschiedener Charakteristiken, so ist
\[\left\{ \begin{aligned} \sum\limits_Q (P, Q) &= 0, & \sum\limits_Q (O, Q) &= l, \\ \sum\limits_P (P, Q) &= 0, & \sum\limits_P (P, O) &= l. \end{aligned} \right. \tag{6.}\]

Die Elemente \(P_1, \ldots P_\nu\) mögen eine Basis der Gruppe \(\mathfrak{P}\) bilden und von einander unabhängig sein (dieses Journal Bd. 86, S. 220), jede Charakteristik von \(\mathfrak{P}\) lasse sich also auf die Form
\[P = m_1 P_1 + \cdots + m_\nu P_\nu\]
bringen, wo sich \(m_\lambda\) von 0 bis \(n_\lambda - 1\) bewegt, falls \(n_\lambda\) der Index ist, zu welchem \(P_\lambda\) gehört, und der Ausdruck \(P\) sei nur dann in \(\mathfrak{O}\) enthalten, wenn \(m_\lambda\) durch \(n_\lambda\) für \(\lambda = 1, \ldots \nu\) theilbar ist. Da \(n_\lambda P_\lambda\) eine Charakteristik von \(\mathfrak{O}\) ist, so ist das Symbol \([n_\lambda P_\lambda]\) durch die Gleichung \Go{de-q-F30-4-14}{(14.)} \Go{de-F30-s4}{§ 4} definirt. Unter dem Symbol \([P_\lambda]\) verstehe ich irgend eine Wurzel der Gleichung\FA{q-F30-10-7}
\[[P_\lambda]^{n_\lambda} = [n_\lambda P_\lambda] \qquad (\lambda = 1, \ldots \nu). \tag{7.}\]
Sei ferner \(P_\alpha + P_\beta + P_\gamma + \cdots\) irgend ein Element von \(\mathfrak{P}\), wo \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots\) gleiche oder verschiedene der Indices von 1 bis \(\nu\) bedeuten und \(P_\lambda\) nicht öfter als \((n_\lambda - 1)\)-mal vorkommt. Dann setze ich\FA{q-F30-10-8}
\[[P_\alpha + P_\beta + P_\gamma + \cdots] = [P_\alpha][P_\beta][P_\gamma] \ldots [P_\alpha, P_\beta][P_\alpha, P_\gamma][P_\beta, P_\gamma] \ldots. \tag{8.}\]
Ist endlich \(P+N\) eine Charakteristik, die \(\equiv P \pmod{\mathfrak{O}}\) ist, so sei\FA{q-F30-10-9}
\[[P+N] = [P][N][P, N]. \tag{9.}\]
Aus den Relationen \Go{de-q-F30-10-7}{(7.)}, \Go{de-q-F30-10-8}{(8.)} und \Go{de-q-F30-10-9}{(9.)} folgt, dass die Formel \Go{de-q-F30-10-8}{(8.)} auch gültig bleibt, wenn in der Summe \(P_\alpha + P_\beta + P_\gamma + \cdots\) die Charakteristik \(P_\lambda\) öfter als \(n_\lambda\)-mal vorkommt. Sind also \(P = P_\alpha + P_\beta + \cdots\) und \(P' = P_\varkappa + P_\lambda + \cdots\) irgend zwei Charakteristiken von \(\mathfrak{P}\), so ist
\[\begin{gathered} [P+P'] \\ = [P_\alpha][P_\beta] \ldots [P_\alpha, P_\beta] \ldots [P_\varkappa][P_\lambda] \ldots [P_\varkappa, P_\lambda] \ldots [P_\alpha, P_\varkappa][P_\alpha, P_\lambda] \ldots [P_\beta, P_\varkappa][P_\beta, P_\lambda] \ldots \\ = [P][P'][P, P'], \end{gathered}\] \NFolio{F30}{220}und aus \Go{de-q-F30-4-21}{(21.)} \Go{de-F30-s4}{§ 4} und \Go{de-q-F30-10-9}{(9.)} folgt, dass diese Formel auch gültig bleibt, wenn \(P\) und \(P'\) durch (mod. \(\mathfrak{O}\)) congruente Charakteristiken ersetzt werden. Demnach ist ganz allgemein (vgl. dieses Journal Bd. 89, S. 198)\FA{q-F30-10-10}
\[[P+P'] = [P][P'][P, P'], \tag{10.}\]
und folglich ist die Definition des Symbols \([P]\) von der Wahl der Basis der Gruppe \(\mathfrak{P}\) unabhängig.

Ist \(Q\) eine bestimmte Charakteristik, so bleiben die Formeln \Go{de-q-F30-4-14}{(14.)} \Go{de-F30-s4}{§ 4} und \Go{de-q-F30-10-10}{(10.)} bestehen, wenn \([P]\) durch \((P, Q)[P]\) ersetzt wird. Durchläuft \(Q\) ein vollständiges System (mod. \(\mathfrak{P}\)) verschiedener Elemente von \(\mathfrak{R}\), so erhält man auf diese Art jedes der \(l\) Systeme von Ausdrücken \([P]\), welche den oben aufgestellten Bedingungen genügen.

Endlich ist noch zu bemerken, dass nach Formel \Go{de-q-F30-8-14}{(14.)} \Go{de-F30-s8}{§ 8} und nach Formel \Go{de-q-F30-10-9}{(9.)} das Product \([-P] \varphi[P](u_\lambda)\) ungeändert bleibt, wenn \(P\) durch eine (mod. \(\mathfrak{O}\)) congruente Charakteristik ersetzt wird.

\Head{\SecMark{F30-s11}{§ 11. Relationen zwischen den Functionen [R](u, v)}§ 11. Relationen zwischen den Functionen \(\Psi[R](u, v)\).}
Die Variabeln, die ich bisher \(u_{\varrho+\lambda}\) genannt habe, bezeichne ich im Folgenden mit \(v_\lambda\). Ist \(u\) das System der \(\varrho\) Variabeln \(u_\lambda\) und \(v\) das der \(\varrho\) Variabeln \(v_\lambda\), so schreibe ich für \(\Psi[R](u_\lambda, v_\lambda)\) kurz \(\Psi[R](u, v)\). Ist ferner \(S\) die Periode \Go{de-q-F30-2-20}{(20.)} \Go{de-F30-s2}{§ 2}, so setze ich
\[\Psi[R](u+S, v) = \Psi[R](u_\lambda + A'_\lambda, v_\lambda)\]
und
\[\Psi[R](u, v+S) = \Psi[R](u_\lambda, v_\lambda + A'_{\varrho+\lambda}).\]
Seien ferner \(u'\) und \(v'\) die Systeme der Variabeln \(u'_\lambda\) und \(v'_\lambda\). Durchläuft \(P\) die \(l\) Charakteristiken einer syzygetischen Gruppe \(\mathfrak{P}\), und betrachtet man \(v\) und \(v'\) als Constanten, so sind \(\Psi(u, v')\) und die \(l\) Functionen \(\Psi[P](u, v)\) zusammen \(l+1\) den Gleichungen \Go{de-q-F30-4-1}{(1.)} \Go{de-F30-s4}{§ 4} genügende Functionen von \(u\). Zwischen denselben besteht daher eine lineare Relation
\[L\Psi(u, v') = \sum\limits_P L_P \Psi[P](u, v).\]
Vermehrt man \(u\) um \(P'\), so erhält man nach Formel \Go{de-q-F30-6-2}{(2.)} \Go{de-F30-s6}{§ 6}
\[L\Psi[P'](u, v') = \sum\limits_P L_P [P, P'] \Psi[P+P'](u, v)\]
oder nach Gleichung \Go{de-q-F30-10-10}{(10.)} \Go{de-F30-s10}{§ 10}
\[L[-P'] \Psi[P'](u, v') = \sum\limits_P [P] L_P [-P-P'] \Psi[P+P'](u, v)\] \NFolio{F30}{221}und daher
\[L\sum\limits_{P'} [-P'] \Psi[P'](u, v') = \sum\limits_{P,P'} [P] L_P [-P-P'] \Psi[P+P'](u, v).\]
Da sich das Product \([-P] \Psi[P](u, v)\) nicht ändert, wenn \(P\) durch eine (mod. \(\mathfrak{O}\)) congruente Charakteristik ersetzt wird, und da die Charakteristiken \(P\) eine Gruppe bilden, so bleibt die letzte Summe ungeändert, wenn man \(P'\) durch \(P'-P\) ersetzt. Dann erhält man
\[L\sum\limits_P [-P] \Psi[P](u, v') = (\sum\limits_P [P] L_P)(\sum\limits_P [-P] \Psi[P](u, v)).\]
Da zwischen den \(l^2\) Functionen \(\Psi[R](u, v)\) keine lineare Relation besteht, deren Coefficienten von \(u\) und \(v\) unabhängig sind, so ist \(\sum [-P] \Psi[P](u, v)\) für unbestimmte Werthe von \(u\) und \(v\) nicht gleich Null. Wäre nun \(L = 0\), so müsste auch \(\sum [P] L_P = 0\) sein. Nun kann man aber in der obigen Rechnung für \([P]\) überall \([P](P, Q)\) setzen. Multiplicirt man noch mit \((Q, P')\), wo \(P'\) eine Charakteristik von \(\mathfrak{P}\) ist, so wäre demnach
\[\sum\limits_P [P](P-P', Q) L_P = 0.\]
Setzt man für \(Q\) alle (mod. \(\mathfrak{P}\)) verschiedenen Charakteristiken und addirt die \(l\) so erhaltenen Gleichungen, so erhält man nach Gleichung \Go{de-q-F30-5-2}{(2.)} \Go{de-F30-s5}{§ 5} \(L_{P'} = 0\). Die \(l+1\) Constanten \(L\) und \(L_P\) können aber nicht sämmtlich verschwinden. Demnach folgt aus der entwickelten Formel, dass der Quotient
\[\sum [-P] \Psi[P](u, v') : \sum [-P] \Psi[P](u, v)\]
von \(u\) unabhängig ist. (Vgl. dieses Journal Bd. 89, S. 200.) Mithin ist\Fn{Nach \Go{de-q-F30-4-17}{(17.)} \Go{de-F30-s4}{§ 4} und \Go{de-q-F30-10-9}{(9.)} \Go{de-F30-s10}{§ 10} ist \(\sum\limits_P [-P] \Psi[P](u,\penalty300  v) = \sum\limits_{P,N} [-P-N] F[P+N](u,\penalty300  v)\).}
\[\left\{ \begin{aligned} & (\sum [-P] \Psi[P](u, v))(\sum [-P] \Psi[P](u', v')) \\ &= (\sum [-P] \Psi[P](u, v'))(\sum [-P] \Psi[P](u', v)). \end{aligned} \right. \tag{1.}\]
Ersetzt man \([P]\) durch \([P](P, Q)\) und führt man die Multiplication aus, so erhält man
\[\begin{aligned} & \sum\limits_{P,P'} (Q, P+P')[-P][-P'] \Psi[P](u, v) \Psi[P'](u', v') \\ &= \sum\limits_{P,P'} (Q, P+P')[-P][-P'] \Psi[P](u, v') \Psi[P'](u', v). \end{aligned}\]
Summirt man nach \(Q\), so bleiben nur die Glieder übrig, in denen \(P' = -P\) ist, und es ergiebt sich folglich\FA{q-F30-11-2}
\[\sum \Psi[P](u, v) \Psi[-P](u', v') = \sum \Psi[P](u, v') \Psi[-P](u', v). \tag{2.}\]
Vermehrt man \(u\) und \(v'\) um \(Q\), so folgt daraus\NFolio{F30}{222}
\[\sum\limits_P \Psi[P+Q](u, v) \Psi[-P-Q](u', v') = \sum\limits_P (P, Q) \Psi[P](u, v') \Psi[-P](u', v).\]
Multiplicirt man mit \((Q, P')\) und summirt nach \(Q\), so findet man
\[\sum\limits_{P,Q} (P+Q, P') \Psi[P+Q](u, v) \Psi[-P-Q](u', v') = l\Psi[P'](u, v') \Psi[-P'](u', v).\]
Hier durchläuft \(P+Q\) alle Elemente \(R\) der Gruppe \(\mathfrak{R}\), und \(P'\) ist irgend eine Charakteristik, die ich mit \(S\) bezeichnen will. Demnach ist\FA{q-F30-11-3}
\[l\Psi[S](u, v') \Psi[-S](u', v) = \sum\limits_R (R, S) \Psi[R](u, v) \Psi[-R](u', v'). \tag{3.}\]
Diese Relation ist eine Verallgemeinerung der Formel, welche Herr \emph{Prym} die \emph{Riemann}sche \emph{Thetaformel} genannt hat\Fn{Nach einer andern Richtung hin hat Herr \emph{Prym} diese Formel in seiner Arbeit \emph{Ableitung einer allgemeinen Thetaformel, Acta Math.} 3 verallgemeinert.}. Man kann auch direct zu derselben gelangen, da \(\Psi[S](u,\penalty300  v') \Psi[-S](u',\penalty300  v)\), wenn man \(u'\) und \(v'\) als constant betrachtet, eine mit \(\varphi(u)\psi(v)\) gleichändrige \emph{Jacobi}sche Function ist und sich daher durch die \(l^2\) Functionen \(\Psi[R](u, v)\) linear ausdrücken lässt. Ersetzt man in der letzten Summe \(R\) durch \(R+S\) und vermehrt dann \(u'\) um \(S+T\), so erhält man\FA{q-F30-11-4}
\[l\Psi[S](u, v') \Psi[T](u', v) = \sum\limits_R [R, S-T] \Psi[R+S](u, v) \Psi[-R+T](u', v'). \tag{4.}\]
Mit Hülfe dieser Formel kann man folgende Frage erledigen: Jede mit dem Producte \(\varphi(u)\psi(v)\) gleichändrige \emph{Jacobi}sche Function \(\Phi(u, v)\) kann in der Form \Go{de-q-F30-4-18}{(18.)} \Go{de-F30-s4}{§ 4} dargestellt werden. Wenn aber \(l > 1\) ist, so ist nicht jeder Ausdruck von dieser Form das Product aus einer Function von \(u\) und einer Function von \(v\). Damit dies der Fall sei, ist offenbar nothwendig und hinreichend, dass
\[\Phi(u, v) \Phi(u', v') = \Phi(u, v') \Phi(u', v)\]
oder
\[\sum\limits_{S,T} L_S L_T \Psi[S](u, v) \Psi[T](u', v') = \sum\limits_{S,T} L_S L_T \Psi[S](u, v') \Psi[T](u', v)\]
ist, also nach Formel \Go{de-q-F30-11-4}{(4.)}
\[\begin{aligned} & l\sum\limits_{S,T} L_S L_T \Psi[S](u, v) \Psi[T](u', v') \\ &= \sum\limits_{R,S,T} L_S L_T [R, S-T] \Psi[R+S](u, v) \Psi[-R+T](u', v'). \end{aligned}\]
Ersetzt man in der letzten Summe \(S\) durch \(S-R\) und \(T\) durch \(T+R\), so erhält man, falls man über die Grössen \(L_R\) die Voraussetzung \Go{de-q-F30-4-15}{(15.)} \Go{de-F30-s4}{§ 4} oder \Go{de-q-F30-6-6}{(6.)} \Go{de-F30-s6}{§ 6} macht,
\[\sum\limits_{S,T} \Psi[S](u, v) \Psi[T](u', v')(\sum\limits_R [R, S-T] L_{S-R} L_{T+R}).\] \NFolio{F30}{223}Wegen der Unabhängigkeit der Functionen \(\Psi[R](u, v)\) folgt daraus
\[lL_S L_T = \sum\limits_R [R, S-T] L_{S-R} L_{T+R}. \tag{5.}\]

Von den Folgerungen, die sich aus der Formel \Go{de-q-F30-11-3}{(3.)} ziehen lassen, erwähne ich hier noch die folgende.

Seien \(\mathfrak{P}\) und \(\mathfrak{P}'\) zwei adjungirte Gruppen von Charakteristiken, \(p\) und \(p'\) ihre Ordnungen, so dass
\[\sqrt{p} \sqrt{p'} = l \tag{6.}\]
ist, und sei \(P\) ein Element von \(\mathfrak{P}\), \(P'\) ein Element von \(\mathfrak{P}'\). Durchläuft \(Q\) ein vollständiges System (mod. \(\mathfrak{P}\)) verschiedener Charakteristiken, so stellt \(R = P+Q\) alle Elemente von \(\mathfrak{R}\) dar, und mithin ist nach Formel \Go{de-q-F30-11-3}{(3.)}
\[l\Psi[P'](u, v') \Psi[-P'](u', v) = \sum\limits_{P,Q} (Q, P') \Psi[P+Q](u, v) \Psi[-P-Q](u', v').\]
Summirt man nach \(P'\), so erhält man nach Gleichung \Go{de-q-F30-10-2}{(2.)} \Go{de-F30-s10}{§ 10} (vgl. \emph{Prym}, Untersuchungen über die \emph{Riemann}sche Thetaformel, Leipzig 1882)
\[\frac{1}{\sqrt{p}} \sum\limits_P \Psi[P](u, v) \Psi[-P](u', v') = \frac{1}{\sqrt{p'}} \sum\limits_{P'} \Psi[P'](u, v') \Psi[-P'](u', v), \tag{7.}\]
eine Verallgemeinerung der Formel \Go{de-q-F30-11-2}{(2.)}.

Zürich, Februar 1884.

\selectlanguage{german}\frenchspacing
\UnitStart{F31}{1}{1885. Constante Factoren der Thetareihen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 98 (1885), pp.~244–263}
\NFolio{F31}{244}\ChapTitle{Ueber die constanten Factoren der Thetareihen.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
In den \emph{Fundamenta nova} definirt \emph{Jacobi} die Thetafunctionen durch unendliche Producte, leitet aus dieser Darstellung ihre Periodicitätseigenschaften ab, und entwickelt sie mit Hülfe deren in unendliche Reihen. Die Coefficienten derselben erhält er auf diesem Wege nur bis auf einen gemeinsamen Factor genau. Die Bestimmung dieses Factors aber erfordert einen besonderen Kunstgriff. (Determinatio ipsius \(A\) artificia particularia poscit. § 63.) Derselbe besteht darin, dass er einen Ausdruck herstellt, der sich nicht ändert, wenn \(q\) durch \(q^2\) ersetzt wird, und daraus schliesst, dass er von \(q\) unabhängig ist. Einer ähnlichen Schwierigkeit begegnet \emph{Jacobi} in der Vorlesung, in welcher er die Theorie der elliptischen Functionen aus der Theorie der Thetareihen abgeleitet hat (Ges. Werke, Bd. I, S. 516), und hebt sie hier durch Bildung eines Ausdrucks, der beim Uebergange von \(q\) zu \(q^4\) ungeändert bleibt. Setzt man\FA{q-F31-0-1}
\[\vartheta\begin{bmatrix} \nu \\ \mu \end{bmatrix}(v) = \sum\limits_n e^{2\pi i(v + \frac{1}{2}\mu)(n + \frac{1}{2}\nu) + i\pi\tau(n + \frac{1}{2}\nu)^2} \tag{1.}\]
und dann (nach der von der \emph{Jacobi}schen abweichenden Bezeichnung des Herrn \emph{Weierstrass})
\[\vartheta_0 = \vartheta\begin{bmatrix} 1 \\ -1 \end{bmatrix}, \quad \vartheta_1 = \vartheta\begin{bmatrix} 1 \\ 0 \end{bmatrix}, \quad \vartheta_2 = \vartheta\begin{bmatrix} 0 \\ 0 \end{bmatrix}, \quad \vartheta_3 = \vartheta\begin{bmatrix} 0 \\ 1 \end{bmatrix}, \tag{2.}\]
so ergiebt sich die Bestimmung jener Constanten aus der Formel\FA{q-F31-0-3}
\[\vartheta'_0 = \pi\vartheta_1 \vartheta_2 \vartheta_3, \tag{3.}\]
wo zur Abkürzung \(\vartheta_1 = \vartheta_1(0)\) gesetzt ist. Diese Formel folgt also nicht daraus allein, dass die Thetafunctionen im Endlichen überall holomorph sind und den Gleichungen\FA{q-F31-0-4}
\[\vartheta\begin{bmatrix} \nu \\ \mu \end{bmatrix}(v+1) = (-1)^\nu \vartheta\begin{bmatrix} \nu \\ \mu \end{bmatrix}(v), \quad \vartheta\begin{bmatrix} \nu \\ \mu \end{bmatrix}(v+\tau) = (-1)^\mu e^{-i\pi(2v+\tau)} \vartheta\begin{bmatrix} \nu \\ \mu \end{bmatrix}(v) \tag{4.}\] \NFolio{F31}{245}genügen, sondern aus der speciellen Reihenform \Go{de-q-F31-0-1}{(1.)}, und sie dient zur Ermittlung des bei jener Definition unbestimmt bleibenden, von \(v\) unabhängigen Factors.

Setzt man für irgend eine Charakteristik
\[\frac{\partial^2 \vartheta(v)}{\partial v^2} - 4\pi i \frac{\partial \vartheta(v)}{\partial \tau} = \Theta(v),\]
so ergiebt sich aus den Gleichungen \Go{de-q-F31-0-4}{(4.)}, dass diese Function dieselben Eigenschaften hat wie \(\vartheta(v)\). Sie kann sich folglich von dieser nur durch einen von \(v\) unabhängigen Factor unterscheiden und demnach ist
\[\frac{\partial^2 \vartheta(v)}{\partial v^2} - 4\pi i \frac{\partial \vartheta(v)}{\partial \tau} = c\vartheta(v).\]
Für die specielle durch die Reihe \Go{de-q-F31-0-1}{(1.)} definirte Function ist bekanntlich \(c = 0\). Fügt man also zu den Bedingungen \Go{de-q-F31-0-4}{(4.)} noch die partielle Differentialgleichung\FA{q-F31-0-5}
\[\frac{\partial^2 \vartheta}{\partial v^2} - 4\pi i \frac{\partial \vartheta}{\partial \tau} = 0, \tag{5.}\]
so ist dadurch die Thetafunction bis auf einen numerischen Factor genau bestimmt. (Vgl. \emph{Clebsch} und \emph{Gordan}, \emph{Abel}sche Functionen § 90.) Anstatt also, wie \emph{Jacobi}, zum Beweise der Gleichung \Go{de-q-F31-0-3}{(3.)} die Reihe \Go{de-q-F31-0-1}{(1.)} zu benutzen, kann man dazu auch die partielle Differentialgleichung \Go{de-q-F31-0-5}{(5.)} verwenden. Diesen Weg, den zuerst Herr \emph{Weierstrass} in seinen Vorlesungen über die elliptischen Functionen eingeschlagen hat, werde ich im Folgenden benutzen. Nachdem ich in \Go{de-F31-s1}{§ 1} zwei von der Deduction des Herrn \emph{Weierstrass} nur wenig abweichende Beweise jener Formel entwickelt habe, wende ich in den folgenden Paragraphen die nämliche Methode an, um für Thetafunctionen von zwei und drei Variabeln und allgemein für hyperelliptische Thetafunctionen die analogen Formeln zu beweisen. Dabei bediene ich mich der Bezeichnungen, die ich in meiner Arbeit \emph{\Go{de-F21}{Ueber das Additionstheorem der Thetafunctionen mehrerer Variabeln}} (dieses Journal Bd. 89) entwickelt habe. Ich werde dieselbe im Folgenden mit \emph{T.} citiren. Sind
\[A = \begin{pmatrix} \nu_1 \ldots \nu_\varrho \\ \mu_1 \ldots \mu_\varrho \end{pmatrix}, \quad B = \begin{pmatrix} \nu'_1 \ldots \nu'_\varrho \\ \mu'_1 \ldots \mu'_\varrho \end{pmatrix}\]
zwei Charakteristiken, so ist die Function\FA{q-F31-0-6}
\[\vartheta[A](v) = \sum\limits_{n_1, \ldots n_\varrho} e^{2\pi i \sum\limits_\alpha (v^{(\alpha)} + \frac{1}{2}\mu_\alpha)(n_\alpha + \frac{1}{2}\nu_\alpha) + i\pi \sum\limits_{\alpha,\beta} \tau_{\alpha\beta} (n_\alpha + \frac{1}{2}\nu_\alpha)(n_\beta + \frac{1}{2}\nu_\beta)} \tag{6.}\]
bis auf einen von \(v\) unabhängigen Factor genau dadurch bestimmt, dass sie \NFolio{F31}{246}im Endlichen überall holomorph ist, und für jede Charakteristik \(B\) der Gleichung\FA{q-F31-0-7}
\[\vartheta[A](v+2B) = (A, B) e^{-2\pi i \sum\limits_\alpha \nu'_\alpha v^{(\alpha)} - i\pi \sum\limits_{\alpha,\beta} \tau_{\alpha\beta} \nu'_\alpha \nu'_\beta} \vartheta[A](v) \tag{7.}\]
genügt. Setzt man
\[D_\alpha \vartheta(v) = \frac{\partial \vartheta(v)}{\partial v^{(\alpha)}},\]
so genügt die Reihe \Go{de-q-F31-0-6}{(6.)} den partiellen Differentialgleichungen
\[D_\alpha^2 \vartheta - 4\pi i \frac{\partial \vartheta}{\partial \tau_{\alpha\alpha}} = 0, \quad D_\alpha D_\beta \vartheta - 2\pi i \frac{\partial \vartheta}{\partial \tau_{\alpha\beta}} = 0, \tag{8.}\]
während man aus den Relationen \Go{de-q-F31-0-7}{(7.)} nur schliessen kann, dass die Ausdrücke auf den linken Seiten dieser Gleichungen den nämlichen Relationen genügen.

Ist \(\nu \equiv \varrho \pmod{4}\) und \(\nu \leq 2\varrho + 2\), so giebt es Fundamentalsysteme von \(2\varrho + 2\) Charakteristiken, welche \(\nu\) ungerade und \(2\varrho + 2 - \nu\) gerade enthalten (\emph{T.} \Go{de-F21-s5}{§ 5}). Speciell giebt es daher Fundamentalsysteme von \(\varrho\) ungeraden und \(\varrho + 2\) geraden Charakteristiken. Ist \(\varrho < 4\), so sind durch die \(\varrho\) ungeraden Charakteristiken die dazu gehörigen \(\varrho + 2\) geraden, und durch die \(\varrho + 2\) geraden die dazu gehörigen \(\varrho\) ungeraden vollständig bestimmt, während dies für \(\varrho > 3\) nicht mehr der Fall ist. Z. B. sind für \(\varrho = 4\) zwar die vier ungeraden Charakteristiken durch die sechs geraden mitbestimmt; die vier ungeraden Charakteristiken aber können auf zwei Arten durch sechs gerade zu einem Fundamentalsystem ergänzt werden. Sind nun \(A_1, \ldots A_\varrho\) die \(\varrho\) ungeraden und \(B_1, \ldots B_{\varrho+2}\) die \(\varrho + 2\) geraden Charakteristiken eines Fundamentalsystems, so findet für \(\varrho = 1,\penalty300  2,\penalty300  3\) die Relation statt\FA{q-F31-0-9}
\[|D_\beta \vartheta[A_\alpha]| = \pm \pi^\varrho \prod\limits_\gamma \vartheta[B_\gamma] \qquad (\alpha, \beta = 1, \ldots \varrho; \gamma = 1, \ldots \varrho + 2). \tag{9.}\]
Dieselbe Relation gilt für einen beliebigen Werth von \(\varrho\), falls das Fundamentalsystem ein bestimmtes ist und die Parameter \(\tau_{\alpha\beta}\) den für die hyperelliptischen Functionen eigenthümlichen Bedingungen genügen.

Für \(\varrho = 2\) ist diese Beziehung von Herrn \emph{Rosenhain} ohne Beweis mitgetheilt worden (Mém. Sav. Etrang. XI.) und seinen Andeutungen nach durch eine Verallgemeinerung des oben erwähnten \emph{Jacobi}schen Verfahrens bewiesen worden. (Vgl. \emph{Weber}, dieses Journal Bd. 84, S. 338.) Dass für \(\varrho = 3\) eine ähnliche Gleichung existire, war aus der Formel zu vermuthen, welche Herr \emph{Weber} für das Verhältniss zweier Determinanten von der \NFolio{F31}{247}Form \Go{de-q-F31-0-9}{(9.)} gefunden hat. (\emph{Theorie der Abelschen Functionen vom Geschlecht 3;} S. 42.) Für die hyperelliptischen Thetafunctionen ist die obige Relation von Herrn \emph{Thomae} (dieses Journal Bd. 71, S. 218.) aus der Theorie der hyperelliptischen Integrale abgeleitet worden.

\Head{\SecMark{F31-s1}{§ 1. ρ= 1}§ 1. \(\varrho = 1\).}
Ist \(\varrho = 1\), so ist bekanntlich
\[\vartheta_1(v) \vartheta'_0(v) - \vartheta_0(v) \vartheta'_1(v) = c\vartheta_2(v) \vartheta_3(v), \tag{1.}\]
wo \(c\) eine Constante ist. Entwickelt man beide Seiten dieser Gleichung nach Potenzen von \(v\), so erhält man durch Vergleichung der Anfangsglieder
\[\vartheta_1 \vartheta'_0 = c\vartheta_2 \vartheta_3\]
und durch Vergleichung der Glieder zweiter Ordnung
\[\vartheta_1 \vartheta'''_0 + \vartheta''_1 \vartheta'_0 - 2\vartheta'_0 \vartheta''_1 = c(\vartheta_2 \vartheta''_3 + \vartheta''_2 \vartheta_3)\]
und daraus durch Elimination von \(c\)\FA{q-F31-1-2}
\[\frac{\vartheta'''_0}{\vartheta'_0} = \sum\limits_\gamma \frac{\vartheta''_\gamma}{\vartheta_\gamma} \qquad (\gamma = 1, 2, 3). \tag{2.}\]
Zufolge der partiellen Differentialgleichung (5.) der Einleitung ergiebt sich daraus
\[\frac{d\log\vartheta'_0}{d\tau} = \sum\limits_\gamma \frac{d\log\vartheta_\gamma}{d\tau},\]
und folglich ist
\[\vartheta'_0 = \varepsilon\pi \prod \vartheta_\gamma, \tag{3.}\]
wo \(\varepsilon\) eine numerische Constante ist. Durch Entwicklung nach Potenzen von \(e^{i\pi\tau}\) und Vergleichung der Anfangsglieder findet man \(\varepsilon = 1\). Zu der Gleichung \Go{de-q-F31-1-2}{(2.)} kann man auch gelangen, indem man von der Formel
\[\vartheta_0(2v) = c\vartheta_0(v) \vartheta_1(v) \vartheta_2(v) \vartheta_3(v) \tag{4.}\]
ausgeht und in den Entwicklungen beider Seiten die Glieder erster und dritter Ordnung vergleicht.

\Head{\SecMark{F31-s2}{§ 2. ρ= 2}§ 2. \(\varrho = 2\).}
Gegeben sei ein System von \(\alpha + 1\) wesentlich unabhängigen Charakteristiken nebst allen ihren wesentlichen Combinationen \(A,\penalty300  A_1,\penalty300  \ldots A_{a-1}\), wo \(a = 2^\alpha\) ist. Dann giebt es ein zweites System von \(\beta + 1\) wesentlich \NFolio{F31}{248}unabhängigen Charakteristiken nebst ihren wesentlichen Combinationen \(B,\penalty300  B_1,\penalty300  \ldots B_{b-1}\), wo \(b = 2^\beta\) und \(\alpha + \beta = 2\varrho\) ist, in der Art, dass zwischen je zwei Charakteristiken des ersten und je zwei des andern Systems die Beziehung\FA{q-F31-2-1}
\[(A_\varkappa A_\lambda, B_\mu B_\nu) = +1 \tag{1.}\]
besteht. Zwei solche vollständige Systeme habe ich \emph{adjungirte} genannt (dieses Journal Bd. 96 S. 94). Einer Formel des Herrn \emph{Prym} (Untersuchungen über die \emph{Riemann}sche Thetaformel, Leipzig 1882; Seite 87) zufolge ist dann\FA{q-F31-2-2}
\[\left\{ \begin{aligned} & 2^{\varrho-\alpha} \sum (BA_\lambda) \vartheta[A_\lambda](u+v)(u-v)(u'+v')(u'-v') \\ &= (AB) \sum (AB_\lambda) \vartheta[B_\lambda](u+v')(u-v')(u'+v)(u'-v). \end{aligned} \right. \tag{2.}\]
Ist speciell \(\alpha = \beta = \varrho\), so ist folglich\FA{q-F31-2-3}
\[\left\{ \begin{aligned} & \sum (BA_\lambda) \vartheta[A_\lambda](u+v)(u-v)(u'+v')(u'-v') \\ &= (AB) \sum (AB_\lambda) \vartheta[B_\lambda](u+v')(u-v')(u'+v)(u'-v). \end{aligned} \right. \tag{3.}\]
Seien jetzt \(v_\alpha\) \((\alpha = 0,\penalty300  1,\penalty300  \ldots 2^\varrho - 1)\) \(2^\varrho\) Systeme von Variabeln. Setzt man dann in jener Formel
\[u' = u, \quad v = v_\alpha, \quad v' = v_\beta\]
und bedient sich der Abkürzung
\[\vartheta(u, v) = \vartheta(u+v) \vartheta(u-v),\]
so erhält man
\[\sum\limits_\lambda (BA_\lambda) \vartheta[A_\lambda](u, v_\alpha) \vartheta[A_\lambda](u, v_\beta) = (AB) \sum\limits_\lambda (AB_\lambda) \vartheta[B_\lambda](u, v_\alpha) \vartheta[B_\lambda](u, v_\beta).\]
Nun ist aber die Determinante vom Grade \(2^\varrho\)
\[|\sum\limits_\lambda (BA_\lambda) \vartheta[A_\lambda](u, v_\alpha) \vartheta[A_\lambda](u, v_\beta)| \qquad (\alpha, \beta = 0, 1, \ldots 2^\varrho - 1)\]
gleich dem Producte der beiden Determinanten
\[|\vartheta[A_\lambda](u, v_\alpha)| |(BA_\lambda) \vartheta[A_\lambda](u, v_\beta)|,\]
und mithin ist
\[\prod (BA_\lambda) \ldotp |\vartheta[A_\alpha](u, v_\beta)|^2 = \prod (AB_\lambda) \ldotp |\vartheta[B_\alpha](u, v_\beta)|^2.\]
Aus dem Satze, den ich dieses Journal Bd. 96, S. 87 (Formel \Go{de-q-F31-2-2}{(2.)}) über die Anzahl der ungeraden Charakteristiken eines vollständigen Systems entwickelt habe, schliesst man leicht, dass in allen Fällen \(\prod (BA_\lambda) = \prod (AB_\lambda)\) ist. (Dasselbe Resultat ergiebt sich aus der letzten Formel selbst, indem man in derselben die Parameter \(\tau_{\alpha\beta}\) als rein imaginär und die Variabeln sämmtlich als reell voraussetzt, weil dann die Werthe der Thetafunctionen alle reell sind.) Demnach ist\FA{q-F31-2-4}
\[|\vartheta[A_\alpha](u, v_\beta)| = \pm |\vartheta[B_\alpha](u, v_\beta)| \qquad (\alpha, \beta = 0, 1, \ldots 2^\varrho - 1). \tag{4.}\] \NFolio{F31}{249}Für \(\varrho = 2\) seien \(A_1,\penalty300  A_2,\penalty300  A_3,\penalty300  B_1,\penalty300  B_2,\penalty300  B_3\) die sechs ungeraden Charakteristiken und \(A = A_1 A_2 A_3 \equiv B_1 B_2 B_3 = B\). Dann sind die Bedingungen \Go{de-q-F31-2-1}{(1.)} erfüllt, und mithin gilt die Formel \Go{de-q-F31-2-4}{(4.)}. Setzt man in derselben \(v_4 = u\), so verschwinden in beiden Determinanten die Elemente der letzten Colonne, bis auf eins, welches gleich \(\vartheta[A](0)(2u) = \vartheta[B](0)(2u)\) wird, und mithin ist
\[|\vartheta[A_\alpha](u, v_\beta)| = \pm |\vartheta[B_\alpha](u, v_\beta)| \qquad (\alpha, \beta = 1, 2, 3).\]
Vermehrt man \(u\) um eine beliebige halbe Periode, so erhält man also den Satz:

\emph{Bilden die sechs Charakteristiken \(A,\penalty300  A_1,\penalty300  A_2,\penalty300  B,\penalty300  B_1,\penalty300  B_2\) ein Fundamentalsystem, so ist}\FA{q-F31-2-5}
\[|\vartheta[A_\alpha](u, v_\beta)| = \pm |\vartheta[B_\alpha](u, v_\beta)| \qquad (\alpha, \beta = 0, 1, 2). \tag{5.}\]

Sind die sechs Charakteristiken eines Fundamentalsystems nicht alle ungerade, so sind vier derselben gerade und zwei ungerade. Seien \(B_1, B_2\) ungerade, \(B,\penalty300  A,\penalty300  A_1,\penalty300  A_2\) gerade. Entwickelt man dann beide Seiten der Gleichung \Go{de-q-F31-2-5}{(5.)} nach Potenzen von \(v-u,\penalty300  v_1-u,\penalty300  v_2-u\) und vergleicht die Coefficienten \Fn{Der Buchstabe \(u\) bedeutet das System der beiden Variabeln \(u', u''\).} von \((v'_1 - u')(v''_2 - u'')\), so erhält man
\[\prod \vartheta[A_\alpha] \ldotp |D_\beta \vartheta[A_\alpha](u)| = \pm \vartheta[B] \ldotp [B_1, B_2] \ldotp \prod \vartheta[B_\alpha](u) \qquad (\alpha, \beta = 0, 1, 2),\]
wo \(D_0 \vartheta(u) = \vartheta(u)\) und
\[[B_1, B_2] = |D_\beta \vartheta[B_\alpha]| \qquad (\alpha, \beta = 1, 2)\]
gesetzt ist. Die Determinante dritten Grades \(|D_\beta \vartheta[A_\alpha](u)|\) will ich die \emph{Determinante der drei Functionen} \(\vartheta[A_\alpha](u)\) nennen. Durch \((\vartheta[A](u))^3\) dividirt geht sie bekanntlich in die Functionaldeterminante der beiden Quotienten \(\frac{\vartheta[A_1](u)}{\vartheta[A](u)}\) und \(\frac{\vartheta[A_2](u)}{\vartheta[A](u)}\) über. Vermehrt man in der obigen Formel \(u\) um irgend eine halbe Periode, so erhält man den Satz:

\emph{Die Determinante dreier Thetafunctionen eines Fundamentalsystems ist bis auf einen constanten Factor gleich dem Producte der drei andern.}

In der Formel\FA{q-F31-2-6}
\[|\vartheta[A_\alpha](u), \quad D_1 \vartheta[A_\alpha](u), \quad D_2 \vartheta[A_\alpha](u)| = c \prod \vartheta[B_\alpha](u) \qquad (\alpha = 0, 1, 2) \tag{6.}\]
seien jetzt \(A_1, A_2\) ungerade, \(A,\penalty300  B,\penalty300  B_1,\penalty300  B_2\) gerade. Setzt man in derselben \(u = 0\), so erhält man
\[\vartheta[A] \ldotp [A_1, A_2] = c \prod \vartheta[B_\alpha].\] \NFolio{F31}{250}Ich entwickle nun beide Seiten jener Gleichung nach Potenzen von \(u\) (d. h. von \(u'\) und \(u''\)) und setze zur Abkürzung
\[D\vartheta = u' D_1 \vartheta + u'' D_2 \vartheta, \quad D^2 \vartheta = u'^2 D_1^2 \vartheta + 2u'u'' D_1 D_2 \vartheta + u''^2 D_2^2 \vartheta.\]
Vernachlässigt man die Glieder von höherer als der zweiten Ordnung, so erhält man
\[\begin{gathered} \\ = c \prod (\vartheta[B_\alpha] + \tfrac{1}{2} D^2 \vartheta[B_\alpha] + \cdots). \end{gathered}\]
In der Determinante links ziehe ich die Elemente der zweiten und dritten Colonne, mit \(u'\) und \(u''\) multiplicirt, von denen der ersten ab. Dann wird z. B. das zweite Element der ersten Colonne, mit Vernachlässigung der Glieder von höherer als der zweiten Ordnung,
\[D\vartheta[A_1] - u' D_1 \vartheta[A_1] - u'' D_2 \vartheta[A_1] = 0.\]
Demnach ist jene Determinante gleich
\[\begin{gathered} (\vartheta[A] - \tfrac{1}{2} D^2 \vartheta[A] + \cdots) \\ \times %
. \end{gathered}\]
Durch Vergleichung der Glieder zweiter Ordnung in der obigen Formel erhält man demnach
\[\begin{gathered} \vartheta[A] \left\{ %
 \right\} \\ - D^2 \vartheta[A] \ldotp [A_1, A_2] = c(\vartheta[B_1] \vartheta[B_2] D^2 \vartheta[B] + \vartheta[B_2] \vartheta[B] D^2 \vartheta[B_1] \\ + \vartheta[B] \vartheta[B_1] D^2 \vartheta[B_2]), \end{gathered}\]
oder wenn man den Werth von \(c\) einsetzt und die Zeichen \(A, B\) durch \(B_3, B_4\) ersetzt,
\[\begin{gathered} \left\{ %
 \\ = \sum\limits_\gamma{}_1^4 \frac{D^2 \vartheta[B_\gamma]}{\vartheta[B_\gamma]}. \end{gathered}\]
Beide Seiten dieser Gleichung sind quadratische Functionen von \(u'\) und \(u''\). Da deren Coefficienten einzeln übereinstimmen, so bleibt die Gleichung richtig, wenn man \(u'^2,\penalty300  u'u'',\penalty300  u''^2\) durch beliebige andere Grössen, z. B. durch \NFolio{F31}{251}\(d\tau_{11},\penalty300  d\tau_{12},\penalty300  d\tau_{22}\) ersetzt. Dann erhält man aber den Differentialgleichungen (8.) der Einleitung zufolge
\[d\log[A_1, A_2] = \sum\limits_\gamma d\log\vartheta[B_\gamma],\]
wo
\[d\vartheta = \frac{\partial \vartheta}{\partial \tau_{11}} d\tau_{11} + \frac{\partial \vartheta}{\partial \tau_{12}} d\tau_{12} + \frac{\partial \vartheta}{\partial \tau_{22}} d\tau_{22}\]
gesetzt ist. Durch Integration dieser Gleichung ergiebt sich
\[[A_1, A_2] = \varepsilon\pi^2 \prod \vartheta[B_\gamma], \tag{7.}\]
wo \(\varepsilon\) von den Parametern \(\tau_{\alpha\beta}\) unabhängig ist.

\Head{\SecMark{F31-s3}{§ 3. Hyperelliptische Functionen}§ 3. Hyperelliptische Functionen.}
Ist \(A,\penalty300  A_1,\penalty300  \ldots A_{2\varrho-1}\)\Sic{f274} ein Fundamentalsystem von \(2\varrho + 2\) Charakteristiken, \(K\) die Summe aller ungeraden Charakteristiken desselben und \(C_\nu\) die Summe von irgend \(\nu\) jener Charakteristiken, so ist \(KC_\nu\) gerade, falls \(\nu \equiv \varrho + 1 \pmod{4}\) ist, aber ungerade, falls \(\nu \equiv \varrho - 1\) ist. Setzt man für \(\nu\) nur Zahlen, die \(\equiv \varrho + 1 \pmod{2}\) sind, so kann man den Parametern \(\tau_{\alpha\beta}\) solche Werthe ertheilen, dass stets \(\vartheta[KC_\nu] = 0\) ist, falls \(\nu\) von \(\varrho + 1\) verschieden ist, dass aber die Grössen \(\vartheta[KC_{\varrho+1}]\) sämmtlich von Null verschieden sind.

Die \(2\varrho + 2\) Charakteristiken des gegebenen Fundamentalsystems will ich jetzt mit \(A,\penalty300  A_1,\penalty300  \ldots A_\varrho,\penalty300  B,\penalty300  B_1,\penalty300  \ldots B_\varrho\) bezeichnen. Ist dann
\[G = KAA_1 \ldots A_\varrho \equiv KBB_1 \ldots B_\varrho, \tag{1.}\]
so ist \(\vartheta[G]\) nicht gleich Null. Ist \(r = 2^\varrho\) und sind \(A_{\varrho+1}, \ldots A_{r-1}\) die wesentlichen Combinationen der Charakteristiken \(A,\penalty300  A_1,\penalty300  \ldots A_\varrho\) und \(B_{\varrho+1}, \ldots B_{r-1}\) die der Charakteristiken \(B,\penalty300  B_1,\penalty300  \ldots B_\varrho\), so sind die beiden vollständigen Systeme \(GBA_\lambda\) und \(GBB_\lambda\) \((\lambda = 0,\penalty300  1,\penalty300  \ldots r-1)\) adjungirt, und mithin ist nach Formel \Go{de-q-F31-2-3}{(3.)} \Go{de-F31-s2}{§ 2}
\[\begin{aligned} & \sum (BA_\lambda) \vartheta[GBA_\lambda](u+v)(u-v)(u'+v')(u'-v') \\ &= (AB) \sum (AB_\lambda) \vartheta[GBB_\lambda](u+v')(u-v')(u'+v)(u'-v). \end{aligned}\]
Da \(\vartheta[GBB_\lambda] = 0\) ist, wenn \(\lambda\) von 0 verschieden ist, so erhält man, wenn man \(v' = u\) setzt,
\[\sum (BA_\lambda) \vartheta[GBA_\lambda](u+v)(u-v)(u'+u)(u'-u) = \vartheta[G](0)(2u)(u'+v)(u'-v).\]
Da ferner \(\vartheta[GBA_\lambda] = 0\) ist, wenn \(\lambda > \varrho\) ist, so erhält man, wenn man \NFolio{F31}{252}\(u' = u\) setzt,
\[\vartheta[G](0)(2u)(u+v)(u-v) = \sum\limits_{\alpha}(BA_{\alpha})\vartheta[GBA_{\alpha}](0)(2u)(u+v)(u-v),\]
wo sich \(\alpha\) von 0 bis \(\varrho\) bewegt. In dieser Formel setze ich für \(v\) der Reihe nach \(\varrho+1\) verschiedene Werthsysteme \(v\), \(v_1\), \(\ldots\) \(v_{\varrho}\) ein. Aus den \(\varrho+1\) so erhaltenen Gleichungen folgt
\[\begin{aligned} &|\vartheta[GBA](u, v_{\beta}), \ldots \vartheta[GBA_{\varrho-1}](u, v_{\beta}), \quad \vartheta[GBA_{\varrho}](u, v_{\beta})| : \vartheta[G](0)(2u) \\ = \pm &|\vartheta[GBA](u, v_{\beta}), \ldots \vartheta[GBA_{\varrho-1}](u, v_{\beta}), \quad \vartheta[G](u, v_{\beta})| : \vartheta[GBA_{\varrho}](0)(2u), \end{aligned}\]
oder wenn man \(u\) um \(GB\) vermehrt,
\[\begin{aligned} &|\vartheta[A](u, v_{\beta}), \ldots \vartheta[A_{\varrho-1}](u, v_{\beta}), \vartheta[A_{\varrho}](u, v_{\beta})| : \vartheta[KA \ldots A_{\varrho-1}A_{\varrho}](0)(2u) \\ = \pm &|\vartheta[A](u, v_{\beta}), \ldots \vartheta[A_{\varrho-1}](u, v_{\beta}), \vartheta[B](u, v_{\beta})| : \vartheta[KA \ldots A_{\varrho-1}B](0)(2u). \end{aligned}\]
Durch wiederholte Anwendung dieser Formel findet man, dass der Quotient
\[|\vartheta[A](u, v_{\beta}), \ldots \vartheta[A_{\varrho}](u, v_{\beta})| : \vartheta[KA \ldots A_{\varrho}](0)(2u)\]
abgesehen vom Vorzeichen ungeändert bleibt, wenn man für \(A\), \(A_1\), \(\ldots\) \(A_{\varrho}\) irgend \(\varrho+1\) andere Charakteristiken des gegebenen Fundamentalsystems setzt. Mithin ist
\[\begin{aligned} &|\vartheta[A](u, v_{\beta}), \ldots \vartheta[A_{\varrho}](u, v_{\beta})| : \vartheta[KAA_1 \ldots A_{\varrho}](0)(2u) \\ = \pm &|\vartheta[B](u, v_{\beta}), \ldots \vartheta[B_{\varrho}](u, v_{\beta})| : \vartheta[KBB_1 \ldots B_{\varrho}](0)(2u) \end{aligned}\]
oder, weil \(AA_1 \ldots A_{\varrho} \equiv BB_1 \ldots B_{\varrho}\) ist,\FA{q-F31-3-2}
\[|\vartheta[A_{\alpha}](u, v_{\beta})| = \pm|\vartheta[B_{\alpha}](u, v_{\beta})| \qquad (\alpha, \beta = 0, 1, \ldots \varrho). \tag{2.}\]
Zu dieser Gleichung kann man auch auf folgendem Wege gelangen: Nach Formel \Go{de-q-F31-2-4}{(4.)} \Go{de-F31-s2}{§ 2} ist
\[|\vartheta[GA_{\varkappa}](u, v_{\lambda})| = \pm|\vartheta[GB_{\varkappa}](u, v_{\lambda})| \qquad (\varkappa, \lambda = 0, 1, \ldots r-1).\]
Setzt man in dieser Gleichung \(v_{\varrho+1} = A_{\varrho+1}\)\Sic{f275}, \(\ldots\) \(v_{r-1} = A_{r-1}\)\Sic{f276}, so erhält man
\[\begin{gathered} (\vartheta[G](0)(2u))^{r-\varrho-1}|\vartheta[GA_{\alpha}](u, v_{\beta})| = \pm\left|\binom{BB_{\lambda}}{AA_{\varkappa}}\vartheta[GA_{\varkappa}B_{\lambda}](0)(2u)\right| \ldotp |\vartheta[GB_{\alpha}](u, v_{\beta})| \\ (\alpha, \beta = 0, 1, \ldots \varrho; \varkappa, \lambda = \varrho+1, \ldots r-1). \end{gathered}\]
Setzt man aber \(v_{\varrho+1} = B_{\varrho+1}\)\Sic{f277}, \(\ldots\) \(v_{r-1} = B_{r-1}\)\Sic{f278}, so erhält man
\[\left|\binom{AA_{\varkappa}}{BB_{\lambda}}\vartheta[GA_{\varkappa}B_{\lambda}](0)(2u)\right| \ldotp |\vartheta[GA_{\alpha}](u, v_{\beta})| = \pm(\vartheta[G](0)(2u))^{r-\varrho-1}|\vartheta[GB_{\alpha}](u, v_{\beta})|.\]
Nun ist aber
\[\binom{AA_{\varkappa}}{BB_{\lambda}}\binom{BB_{\lambda}}{AA_{\varkappa}} = (AA_{\varkappa}, BB^{\lambda}) = 1, \quad \text{also} \quad \binom{AA_{\varkappa}}{BB_{\lambda}} = \binom{BB_{\lambda}}{AA_{\varkappa}}\text{\Sic{f279}}\]
und folglich\NFolio{F31}{253}
\[|\vartheta[GA_{\alpha}](u, v_{\beta})| = \pm|\vartheta[GB_{\alpha}](u, v_{\beta})|.\]
Durch Vermehrung von \(u\) um \(G\) ergiebt sich daraus die Formel \Go{de-q-F31-3-2}{(2.)}.

Vermehrt man in derselben \(u\) um \(H = KB_1 \ldots B_{\varrho}\), so werden die Charakteristiken \(HB\), \(HA\), \(\ldots\) \(HA_{\varrho}\) gerade, dagegen \(HB_1\), \(\ldots\) \(HB_{\varrho}\) ungerade. Aus der Formel
\[|\vartheta[HA_{\alpha}](u, v_{\beta})| = \pm|\vartheta[HB_{\alpha}](u, v_{\beta})|\]
erhält man dann in derselben Weise wie in \Go{de-F31-s2}{§ 2} die Relation
\[\prod\vartheta[HA_{\alpha}] \ldotp |D_{\beta}\vartheta[HA_{\alpha}](u)| = \vartheta[HB] \ldotp [HB_1, \ldots HB_{\varrho}]\prod\vartheta[HB_{\alpha}](u),\]
oder wenn man \(u\) um \(H\) vermehrt,\FA{q-F31-3-3}
\[|D_{\beta}\vartheta[A_{\alpha}](u)| = c\prod\vartheta[B_{\alpha}](u). \tag{3.}\]
Ich setze jetzt voraus, dass \(A_1\), \(\ldots\) \(A_{\varrho}\) ungerade sind, \(A\), \(B\), \(B_1\), \(\ldots\) \(B_{\varrho}\) aber gerade. Sollte dies bei dem ursprünglichen Fundamentalsystem nicht der Fall sein, so erreicht man es, indem man alle Charakteristiken um \(KA_1 \ldots A_{\varrho}\) vermehrt. (Die Bedingungen des hyperelliptischen Falles bleiben ungeändert, wenn alle Charakteristiken des gegebenen Fundamentalsystems um dieselbe Charakteristik vermehrt werden, wenn dieses Fundamentalsystem also durch irgend ein anderes des nämlichen \emph{Complexes} ersetzt wird). Setzt man dann in der Formel \Go{de-q-F31-3-3}{(3.)} \(u = 0\), so erhält man
\[\vartheta[A] \ldotp [A_1, \ldots A_{\varrho}] = c\prod\vartheta[B_{\alpha}].\]
Entwickelt man ferner beide Seiten nach Potenzen von \(u\) und vergleicht die Glieder zweiter Ordnung, so findet man, wie in \Go{de-F31-s2}{§ 2}
\[\begin{gathered} \begin{array}{rrrcr} & |D^2D_{\alpha}\vartheta[A_1], & D_{\alpha}\vartheta[A_2], & \ldots & D_{\alpha}\vartheta[A_{\varrho}]| \\ +| & D_{\alpha}\vartheta[A_1], & D^2D_{\alpha}\vartheta[A_2], & \ldots & D_{\alpha}\vartheta[A_{\varrho}]| \\ + & \dots & \dots & \dots & \dots \\ +| & D_{\alpha}\vartheta[A_1], & D_{\alpha}\vartheta[A_2], & \ldots & D^2D_{\alpha}\vartheta[A_{\varrho}]| \end{array} \\ = [A_1, A_2, \ldots A_{\varrho}]\sum\limits_{\gamma}{}_1^{\varrho+2}\frac{D^2\vartheta[B_{\gamma}]}{\vartheta[B_{\gamma}]}, \end{gathered}\]
wo \(A\), \(B\) durch \(B_{\varrho+1}\), \(B_{\varrho+2}\) ersetzt ist. In dieser Gleichung setze man für \(u^{(\alpha)}u^{(\beta)}\) das Differential \(d\tau_{\alpha\beta}\). Sind die Grössen \(\tau_{\alpha\beta}\) unabhängige Variabeln (deren Veränderlichkeit nur durch die Bedingungen der Convergenz der Thetareihe eingeschränkt ist), so ist dann
\[\sum\frac{D^2\vartheta[B_{\gamma}]}{\vartheta[B_{\gamma}]} = 4\pi i d\log\prod\vartheta[B_{\gamma}].\] \NFolio{F31}{254}Diese Gleichung bleibt bestehen, wenn die Veränderlichkeit der Grössen \(\tau_{\alpha\beta}\) durch irgend welche Relationen beschränkt wird, und demnach geht aus der obigen Formel die Relation
\[d\log[A_1, \ldots A_{\varrho}] = d\log\prod\vartheta[B_{\gamma}]\]
hervor und daraus durch Integration
\[[A_1, \ldots A_{\varrho}] = \varepsilon\pi^{\varrho}\prod\vartheta[B_{\gamma}], \tag{4.}\]
wo \(\varepsilon\) eine numerische Constante ist.

\Head{\SecMark{F31-s4}{§ 4}§ 4.}
\Center{\(\varrho = 3\).}
\emph{Bilden die drei ungeraden Charakteristiken \(A_1\), \(A_2\), \(A_3\) und die fünf geraden Charakteristiken \(B_1\), \(\ldots\) \(B_5\) ein Fundamentalsystem, und ist}
\[A = \sum A_{\alpha} \equiv \sum B_{\gamma},\]
\emph{so ist}\FA{q-F31-4-1}
\[|D_{\beta}\vartheta[A_{\alpha}](u)| : c = \sum\frac{\vartheta[B_{\gamma}](2u)}{\vartheta[B_{\gamma}]} - \frac{\vartheta[A](2u)}{\vartheta[A]} \qquad (\alpha, \beta = 0, \ldots 3; \quad \gamma = 1, \ldots 5), \tag{1.}\]
\emph{wo}
\[c = \frac{1}{4}\vartheta[A] \ldotp [A_1, A_2, A_3]\]
\emph{eine Constante ist.}

Die Determinante auf der linken Seite der Gleichung \Go{de-q-F31-4-1}{(1.)}, die ich mit \(\varphi(u)\) bezeichnen will, ist eine Thetafunction vierten Grades, die sich bei Vermehrung des Arguments um ganze Perioden ebenso ändert, wie \(\vartheta[G](2u)\), falls \(G\) irgend eine Charakteristik ist. Die \(4^{\varrho}\) gleichändrigen Functionen \(\vartheta[G](2u)\), die man erhält, indem man \(G\) alle Charakteristiken durchlaufen lässt, sind von einander unabhängig (\emph{T}. S. 200). Da es nicht mehr als \(4^{\varrho}\) solche Functionen giebt, so muss \(\varphi(u)\) eine lineare Verbindung derselben sein
\[\varphi(u) = \sum\limits_{G}c_G\vartheta[G](2u).\]
Da \(\varphi(u)\) gerade ist, so braucht \(G\) nur die 36 geraden Charakteristiken
\[A, \quad B_{\gamma}, \quad A_{\alpha}B_{\gamma}B_{\delta}\]
zu durchlaufen, wo sich \(\alpha\) von 1 bis 3 bewegt und \(\gamma\), \(\delta\) zwei verschiedene der Indices von 1 bis 5 bedeuten. Vermehrt man in jener Gleichung \(u\) um \(A_{\alpha}A_{\beta}\), wo \(\alpha\), \(\beta\) zwei verschiedene der Indices 1, 2, 3 sind, so erhält man\NFolio{F31}{255}
\[-\varphi(u) = \sum\limits_{G}c_G(G, A_{\alpha}, A_{\beta})\vartheta[G](2u),\]
und daher muss \((G,\penalty300  A_{\alpha},\penalty300  A_{\beta}) = -1\) sein. Da aber \((A_{\alpha}B_{\gamma}B_{\delta},\penalty300  A_{\alpha},\penalty300  A_{\beta}) = +1\) ist, so kann \(G\) nur eine der sechs Charakteristiken \(A\), \(B_{\gamma}\) sein, und folglich ist
\[\varphi(u) = -c\frac{\vartheta[A](2u)}{\vartheta[A]} + \sum\limits_{\gamma}c_{\gamma}\frac{\vartheta[B_{\gamma}](2u)}{\vartheta[B_{\gamma}]}.\]
Setzt man \(u = B_1B_2\), so verschwindet die Determinante, weil die drei Charakteristiken \(A_{\alpha}B_1B_2\) (\(\alpha = 1,\penalty300  2,\penalty300  3\)) gerade sind. Da ferner \((A,\penalty300  B_1B_2) = -(B_1,\penalty300  B_2)\) und \((B_{\gamma},\penalty300  B_1B_2) = -(B_1,\penalty300  B_2)\) ist, falls \(\gamma\) von 1 und 2 verschieden ist, aber gleich \(+(B_1, B_2)\), falls \(\gamma = 1\) oder 2 ist, so erhält man
\[c + c_1 + c_2 = c_3 + c_4 + c_5.\]
Ebenso ist
\[c + c_1 + c_3 = c_2 + c_4 + c_5\]
und folglich \(c_2 = c_3\) und allgemein \(c_{\gamma} = c_{\delta}\) und mithin auch \(c = c_{\gamma}\). So ergiebt sich die Formel \Go{de-q-F31-4-1}{(1.)} und, wenn man in derselben \(u = 0\) setzt, die Constante \(c\).

Ich entwickle nun beide Seiten der Gleichung \Go{de-q-F31-4-1}{(1.)} nach Potenzen von \(u\) und vergleiche die Glieder zweiter Ordnung. Ebenso wie in \Go{de-F31-s2}{§ 2} findet man
\[\begin{gathered} \begin{array}{rrrr} \Big\{ & |D^2D_{\alpha}\vartheta[A_1] & D_{\alpha}\vartheta[A_2] & D_{\alpha}\vartheta[A_3]| \\ +| & D_{\alpha}\vartheta[A_1] & D^2D_{\alpha}\vartheta[A_2] & D_{\alpha}\vartheta[A_3]| \\ +| & D_{\alpha}\vartheta[A_1] & D_{\alpha}\vartheta[A_2] & D^2D_{\alpha}\vartheta[A_3]| \end{array} \\ -\frac{D^2\vartheta[A]}{\vartheta[A]} \cdot [A_1, A_2, A_3]\Big\} : [A_1, A_2, A_3] = -\frac{D^2\vartheta[A]}{\vartheta[A]} + \sum\frac{D^2\vartheta[B_{\gamma}]}{\vartheta[B_{\gamma}]} \end{gathered}\]
und daher
\[d\log[A_1, A_2, A_3] = \sum d\log\vartheta[B_{\gamma}],\]
also\FA{q-F31-4-2}
\[[A_1, A_2, A_3] = \varepsilon\pi^3\prod\vartheta[B_{\gamma}]. \tag{2.}\]

In der Formel \Go{de-q-F31-4-1}{(1.)} sind \(A_1\), \(A_2\), \(A_3\) irgend drei ungerade Charakteristiken, deren Summe \(A_0\) gerade ist. Für drei ungerade Charakteristiken, deren Summe ungerade ist, besteht der folgende dem obigen Theorem analoge Satz:

\emph{Sind \(A_0\), \(A_1\), \(A_2\), \(A_3\) vier ungerade Charakteristiken, deren Summe Null ist, so ist}\NFolio{F31}{256}
\[\left\{ \begin{aligned} &\begin{vmatrix} \vartheta[A_0](u) & \vartheta[A_1](u) & \vartheta[A_2](u) & \vartheta[A_3](u) \\ D_1\vartheta[A_0](u) & D_1\vartheta[A_1](u) & D_1\vartheta[A_2](u) & D_1\vartheta[A_3](u) \\ D_2\vartheta[A_0](u) & D_2\vartheta[A_1](u) & D_2\vartheta[A_2](u) & D_2\vartheta[A_3](u) \\ D_3\vartheta[A_0](u) & D_3\vartheta[A_1](u) & D_3\vartheta[A_2](u) & D_3\vartheta[A_3](u) \end{vmatrix} \\ = &\begin{vmatrix} \vartheta[A_0](2u) & \vartheta[A_1](2u) & \vartheta[A_2](2u) & \vartheta[A_3](2u) \\ D_1\vartheta[A_0] & D_1\vartheta[A_1] & D_1\vartheta[A_2] & D_1\vartheta[A_3] \\ D_2\vartheta[A_0] & D_2\vartheta[A_1] & D_2\vartheta[A_2] & D_2\vartheta[A_3] \\ D_3\vartheta[A_0] & D_3\vartheta[A_1] & D_3\vartheta[A_2] & D_3\vartheta[A_3] \end{vmatrix}. \end{aligned} \right. \tag{3.}\]

\Head{\SecMark{F31-s5}{§ 5}§ 5.}
\Center{\(\varrho = 3\).}
Für die eben hergeleitete Formel \Go{de-q-F31-4-2}{(2.)}, \Go{de-F31-s4}{§ 4} will ich noch einen andern Beweis angeben, der zwar weit complicirter ist, aber eine grössere Analogie mit den vorhergehenden Entwicklungen darbietet. Bilden die acht Charakteristiken \(A_{\alpha}\), \(B_{\alpha}\) (\(\alpha = 0, \ldots 3\)) ein Fundamentalsystem und ist
\[P = \sum B_{\alpha} \equiv \sum A_{\alpha},\]
so sind die Charakteristiken \(A_{\alpha}P\) die wesentlichen Combinationen der \(A_{\alpha}\) und die Charakteristiken \(B_{\alpha}P\) die der \(B_{\alpha}\). Daher kann man in der Formel \Go{de-q-F31-2-4}{(4.)} \Go{de-F31-s2}{§ 2} \(A_{4+\alpha} = A_{\alpha}P\) und \(B_{4+\alpha} = B_{\alpha}P\) setzen. Ist \(K\) die Summe der ungeraden Charakteristiken des betrachteten Fundamentalsystems, und setzt man in jener Formel \(v_{4+\beta} = u + KA_{\beta}\), so verschwindet \(\vartheta[B_{\alpha}](u, v_{4+\beta})\) (\(\alpha,\penalty300  \beta = 0,\penalty300  \ldots 3\)) und folglich zerfällt die Determinante rechts in das Product zweier Determinanten vierten Grades. Ferner verschwindet
\[\vartheta[A_{\alpha}](u, v_{4+\beta}) \quad \text{und} \quad \vartheta[A_{\alpha}P](u, v_{4+\beta}),\]
falls \(\alpha\) von \(\beta\) verschieden ist. Mithin ergiebt sich
\[\begin{gathered} \begin{vmatrix} \vartheta[A](u, v) & \ldots & \vartheta[A_3](u, v) & \vartheta[AP](u, v) & \ldots & \vartheta[A_3P](u, v) \\ \dots & \dots & \dots & \dots & \dots & \dots \\ \vartheta[A](u, v_3) & \ldots & \vartheta[A_3](u, v_3) & \vartheta[AP](u, v_3) & \ldots & \vartheta[A_3P](u, v_3) \\ \vartheta[K](u, u) & \ldots & 0 & \binom{P}{KA}\vartheta[KP](u, u) & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & \vartheta[K](u, u) & 0 & \ldots & \binom{P}{KA_3}\vartheta[KP](u, u) \end{vmatrix} \\ = \pm|\vartheta[B_{\alpha}](u, v_{\beta})| \cdot \left|\binom{A_{\alpha}}{B_{\beta}}\vartheta[KPA_{\alpha}B_{\beta}](u, u)\right|. \end{gathered}\] \NFolio{F31}{257}Die linke Seite kann man leicht in eine Determinante vierten Grades umwandeln und erhält so
\[\begin{gathered} \left|\vartheta[KP](u, u)\vartheta[A_{\alpha}](u, v_{\beta}) - \binom{P}{KA_{\alpha}}\vartheta[K](u, u)\vartheta[A_{\alpha}P](u, v_{\beta})\right| \\ = \pm|\vartheta[B_{\alpha}](u, v_{\beta})| \ldotp \left|\binom{A_{\alpha}}{B_{\beta}}\vartheta[KPA_{\alpha}B_{\beta}](u, u)\right|. \end{gathered}\]
Setzt man \(v_{\beta} = u + KPA_{\beta}\), so verschwinden in der Determinante links die Elemente ausserhalb der Diagonale, und man findet daher
\[(\vartheta^2[K](u, u) - (P)\vartheta^2[KP](u, u))^4 = +\left|\binom{A_{\alpha}}{B_{\beta}}\vartheta[KPA_{\alpha}B_{\beta}](u, u)\right|^2.\]
Das Vorzeichen bestimmt man, indem man die Variabeln reell und die Parameter rein imaginär annimmt. Aus den beiden letzten Formeln folgt\FA{q-F31-5-1}
\[\left\{ \begin{aligned} &\left|\vartheta[KP](u, u)\vartheta[A_{\alpha}](u, v_{\beta}) - \binom{P}{KA_{\alpha}}\vartheta[K](u, u)\vartheta[A_{\alpha}P](u, v_{\beta})\right| \\ &\quad = \varepsilon(\vartheta^2[K](u, u) - (P)\vartheta^2[KP](u, u))^2|\vartheta[B_{\alpha}](u, v_{\beta})|, \end{aligned} \right. \tag{1.}\]
wo \(\varepsilon = \pm 1\) ist. Vermehrt man \(u\) um \(P\), so ergiebt sich daraus\FA{q-F31-5-2}
\[\left\{ \begin{aligned} &\left|\vartheta[K](u, u)\vartheta[A_{\alpha}](u, v_{\beta}) - \binom{P}{KA_{\alpha}P}\vartheta[KP](u, u)\vartheta[A_{\alpha}P](u, v_{\beta})\right| \\ &\quad = \varepsilon(P)(\vartheta^2[K](u, u) - (P)\vartheta^2[KP](u, u))^2|\vartheta[B_{\alpha}P](u, v_{\beta})|. \end{aligned} \right. \tag{2.}\]

Sind \(R\) und \(RP\) zwei verschiedene ungerade Charakteristiken, ist \(\sqrt{P}\) eine beliebige der beiden Quadratwurzeln aus \((P)\), und setzt man
\[\varphi(u, v) = \varphi[R](u, v) = \vartheta[R](u, v) + \binom{P}{R}\sqrt{P}\,\vartheta[RP](u, v),\]
so ist, wie ich dieses Journal Bd. 96, S. 116 (Formel \Go{de-q-F31-5-6}{(6.)}) gezeigt habe,
\[|\varphi(u_{\alpha}, v_{\beta})| = |\varphi(u_{\alpha}, u_{\beta})|^{\frac{1}{2}}|\varphi(v_{\alpha}, v_{\beta})|^{\frac{1}{2}} \qquad (\alpha, \beta = 0, \ldots 3).\]
Setzt man in dieser Gleichung \(u_{\alpha} = u + RA_{\alpha}\), wo \(A_{\alpha}\) (\(\alpha = 0, \ldots 3\)) irgend vier verschiedene Charakteristiken sind, so erhält man
\[\begin{gathered} |\vartheta[A_{\alpha}](u, v_{\beta}) + \binom{A_{\alpha}P}{P}\sqrt{P}\,\vartheta[A_{\alpha}P](u, v_{\beta})| = \binom{R}{P}\prod(A_{\alpha}) \\ \left|\vartheta[RA_{\alpha}A_{\beta}](u, u) + \binom{P}{RA_{\alpha}A_{\beta}}(A_{\alpha}, P)(P)\sqrt{P}\,\vartheta[RA_{\alpha}A_{\beta}P](u, u)\right|^{\frac{1}{2}}|\varphi(v_{\alpha}, v_{\beta})|^{\frac{1}{2}}. \end{gathered}\]
Sind jetzt \(A\), \(\ldots\) \(A_3\) vier Charakteristiken eines Fundamentalsystems und ist \(P\) ihre Summe, so hat
\[(A_{\alpha}, P) = -(P)\prod(A_{\alpha})\]
für alle vier Charakteristiken denselben Werth. Ersetzt man in der entwickelten \NFolio{F31}{258}Formel \(\sqrt{P}\) durch \((A, P)(P)\sqrt{P}\), so erhält man
\[|\varphi[A_{\alpha}](u, v_{\beta})| = \pm\left|(R, A_{\alpha})\binom{A_{\alpha}}{A_{\alpha}A_{\beta}}\varphi[RA_{\alpha}A_{\beta}](u, u)\right|^{\frac{1}{2}}|\psi(v_{\alpha}, v_{\beta})|^{\frac{1}{2}},\]
wo
\[\psi(u, v) = \vartheta[R](u, v) + \binom{P}{RP}(A, P)\sqrt{P}\,\vartheta[RP](u, v)\]
ist. Setzt man
\[\varphi_{\alpha\beta} = -\varphi_{\beta\alpha} = (R, A_{\alpha})\binom{A_{\alpha}}{A_{\alpha}A_{\beta}}\varphi[RA_{\alpha}A_{\beta}](u, u)\]
und wählt man \(R = KAA_1\), so verschwinden die Grössen \(\varphi_{\alpha\beta}\) bis auf \(\varphi_{01}\) und \(\varphi_{23}\), und daher wird
\[|\varphi_{\alpha\beta}|^{\frac{1}{2}} = \varphi_{01}\varphi_{23} = \pm\varphi[K](u, u)\varphi[KP](u, u).\]
Sei ferner
\[\begin{aligned} |\psi(v_{\alpha}, v_{\beta})|^{\frac{1}{2}} &= \psi(v, v_1)\psi(v_2, v_3) + \psi(v, v_2)\psi(v_3, v_1) + \psi(v, v_3)\psi(v_1, v_2) \\ &= \Phi + \Psi\sqrt{P}, \end{aligned}\]
wo \(\Phi\) und \(\Psi\) von \(\sqrt{P}\) unabhängig sind, also
\[\left\{ \begin{aligned} &\Phi = \vartheta[R](v+v_1)(v-v_1)(v_2+v_3)(v_2-v_3) + \vartheta[R](v+v_2)(v-v_2)(v_3+v_1)(v_3-v_1) \\ &+ \vartheta[R](v+v_3)(v-v_3)(v_1+v_2)(v_1-v_2) + (P)(\vartheta[RP](v+v_1)(v-v_1)(v_2+v_3)(v_2-v_3) \\ &+ \vartheta[RP](v+v_2)(v-v_2)(v_3+v_1)(v_3-v_1) + \vartheta[RP](v+v_3)(v-v_3)(v_1+v_2)(v_1-v_2)). \end{aligned} \right. \tag{3.}\]
Dann ist
\[\left\{ \begin{aligned} |\varphi[A_{\alpha}](u, v_{\beta})| = \varepsilon'(\Phi + \Psi\sqrt{P})&\left(\vartheta[K](u, u) + \binom{P}{K}\sqrt{P}\,\vartheta[KP](u, u)\right) \\ \cdot &\left(\vartheta[KP](u, u) + \binom{P}{KP}\sqrt{P}\,\vartheta[K](u, u)\right), \end{aligned} \right. \tag{4.}\]
wo \(\varepsilon' = \pm 1\) ist.

Die ganze Function vierten Grades der Variabeln \(r\)
\[\begin{gathered} \varepsilon'\left|\vartheta[A_{\alpha}](u, v_{\beta}) + \binom{P}{A_{\alpha}}r\vartheta[A_{\alpha}P](u, v_{\beta})\right| \\ -(\Phi + \Psi r)\left(\vartheta[K](u, u) + \binom{P}{K}r\vartheta[KP](u, u)\right)\left(\vartheta[KP](u, u) + \binom{P}{KP}r\vartheta[K](u, u)\right) \end{gathered}\]
verschwindet daher für \(r = \pm\sqrt{P}\) und ist folglich durch \(1 - (P)r^2\) theilbar, also gleich
\[(1 - (P)r^2)(\Lambda + Mr + Nr^2).\]
Durch Vergleichung der constanten Glieder und der Coefficienten von \(r^4\) ergiebt sich
\[\begin{aligned} \Lambda &= \varepsilon'|\vartheta[A_{\alpha}](u, v_{\beta})| - \Phi\vartheta[K](u, u)\vartheta[KP](u, u), \\ N &= -\varepsilon'|\vartheta[A_{\alpha}P](u, v_{\beta})|. \end{aligned}\] \NFolio{F31}{259}Setzt man ferner
\[r = -\binom{P}{K}\frac{\vartheta[K](u, u)}{\vartheta[KP](u, u)},\]
so erhält man nach Formel \Go{de-q-F31-5-1}{(1.)}
\[\begin{gathered} \varepsilon\varepsilon'(\vartheta^2[K](u, u) - (P)\vartheta^2[KP](u, u))|\vartheta[B_{\alpha}](u, v_{\beta})| \\ = -(P)\left(\Lambda\vartheta^2[KP](u, u) - M\binom{P}{K}\vartheta[KP](u, u)\vartheta[K](u, u) + N\vartheta^2[K](u, u)\right). \end{gathered}\]
Setzt man aber
\[r = -\binom{P}{KP}\frac{\vartheta[KP](u, u)}{\vartheta[K](u, u)},\]
so erhält man nach Formel \Go{de-q-F31-5-2}{(2.)}
\[\begin{gathered} \varepsilon\varepsilon'(P)(\vartheta^2[K](u, u) - (P)\vartheta^2[KP](u, u))|\vartheta[B_{\alpha}P](u, v_{\beta})| \\ = \Lambda\vartheta^2[K](u, u) - M\binom{P}{KP}\vartheta[K](u, u)\vartheta[KP](u, u) + N\vartheta^2[KP](u, u)). \end{gathered}\text{\Sic{f280}}\]
Durch Addition dieser beiden Gleichungen ergiebt sich
\[\varepsilon\varepsilon'|\vartheta[B_{\alpha}](u, v_{\beta})| + \varepsilon\varepsilon'(P)|\vartheta[B_{\alpha}P](u, v_{\beta})| = \Lambda - (P)N.\]
Substituirt man darin die oben erhaltenen Ausdrücke für \(\Lambda\) und \(N\) und ersetzt man \(\varepsilon\) und \(\varepsilon'\) durch \(-\varepsilon\varepsilon'\) und \(\varepsilon\), so erhält man\FA{q-F31-5-5}
\[\left\{ \begin{aligned} &\varepsilon|\vartheta[A_{\alpha}](u, v_{\beta})| + \varepsilon(P)|\vartheta[A_{\alpha}P](u, v_{\beta})| \\ &+ \varepsilon'|\vartheta[B_{\alpha}](u, v_{\beta})| + \varepsilon'(P)|\vartheta[B_{\alpha}P](u, v_{\beta})| \\ &= \vartheta[K](u, u)\vartheta[KP](u, u) \ldotp \Phi. \end{aligned} \right. \tag{5.}\]
Ist \(\vartheta\) eine ungerade Function, und entwickelt man den Ausdruck
\[\begin{gathered} \vartheta(v+v_1)(v-v_1)(v_2+v_3)(v_2-v_3) + \vartheta(v+v_2)(v-v_2)(v_3+v_1)(v_3-v_1) \\ + \vartheta(v+v_3)(v-v_3)(v_1+v_2)(v_1-v_2) \end{gathered}\]
nach Potenzen von \(v-u\), \(v_1-u\), \(v_2-u\), \(v_3-u\), so ist der Coefficient von \((v'_1-u')(v''_2-u'')(v'''_3-u''')\) gleich \(\vartheta(2u)\) mal
\[\begin{gathered} D_1\vartheta \ldotp (D_2\vartheta(2u) \ldotp D_3\vartheta - D_3\vartheta(2u) \ldotp D_2\vartheta) + D_2\vartheta \ldotp (D_3\vartheta(2u) \ldotp D_1\vartheta - D_1\vartheta(2u) \ldotp D_3\vartheta) \\ + D_3\vartheta \ldotp (D_1\vartheta(2u) \ldotp D_2\vartheta - D_2\vartheta(2u) \ldotp D_1\vartheta) = 0. \end{gathered}\]
Ich setze nun voraus, von den acht Charakteristiken \(A_{\alpha}\), \(B_{\alpha}\) seien \(B_1\), \(B_2\), \(B_3\) ungerade, dagegen \(B\), \(A\), \(\ldots\) \(A_3\) gerade. Dann ist \(BP\) gerade, während \(B_1P\), \(B_2P\), \(B_3P\), \(AP\), \(\ldots\) \(A_3P\) ungerade sind. Vergleicht man dann in den Entwicklungen beider Seiten der Gleichung \Go{de-q-F31-5-5}{(5.)} die Coefficienten von \((v'_1-u')(v''_2-u'')(v'''_3-u''')\), und ersetzt man \(2u\) durch \(u\), so erhält man
\[\begin{gathered} \varepsilon\prod\vartheta[A_{\alpha}]|D_{\beta}\vartheta[A_{\alpha}](u)| \\ = \varepsilon'\vartheta[B] \ldotp [B_1, B_2, B_3]\prod\vartheta[B_{\alpha}](u) + \varepsilon'(P)\vartheta[BP][B_1P, B_2P, B_3P]\prod\vartheta[B_{\alpha}P](u). \end{gathered}\] \NFolio{F31}{260}Vermehrt man \(u\) um eine beliebige halbe Periode, so erkennt man, dass, wenn die acht Charakteristiken \(A_{\alpha}\), \(B_{\alpha}\) irgend ein Fundamentalsystem bilden, eine Gleichung von der Form\FA{q-F31-5-6}
\[|D_{\beta}\vartheta[A_{\alpha}](u)| = a\prod\vartheta[B_{\alpha}](u) + b\prod\vartheta[B_{\alpha}P](u) \tag{6.}\]
besteht, in der \(a\) und \(b\) Constanten sind. Die vier Charakteristiken \(A_{\alpha}\) können auf zwei Arten zu einem Fundamentalsystem ergänzt werden, nämlich ausser durch die \(B_{\alpha}\) auch durch die \(B_{\alpha}P\). (\emph{T}. S. 211, Satz VI.) Die Formel \Go{de-q-F31-5-6}{(6.)} ist demnach für \(\varrho = 3\) das Analogon der für \(\varrho = 2\) geltenden Formel \Go{de-q-F31-2-6}{(6.)} \Go{de-F31-s2}{§ 2}.

Ich nehme jetzt an, \(A_1\), \(A_2\), \(A_3\) seien ungerade, dagegen \(A\), \(B\), \(\ldots\) \(B_3\) gerade. Dann sind die vier Charakteristiken \(B_{\alpha}P\) ungerade, und daher fängt die Entwicklung des Productes \(\prod\vartheta[B_{\alpha}P](u)\) mit den Gliedern der vierten Ordnung an. Vergleicht man daher in den Entwicklungen der beiden Seiten der Gleichung \Go{de-q-F31-5-6}{(6.)} die constanten Glieder und die Glieder zweiter Ordnung, so erhält man, wie in \Go{de-F31-s2}{§ 2}\FA{q-F31-5-7}
\[[A_1, A_2, A_3] = \varepsilon\pi^3\prod\vartheta[B_{\gamma}] \qquad (\gamma = 1, \ldots 5), \tag{7.}\]
wo \(A\), \(B\) durch \(B_4\), \(B_5\) ersetzt sind.

Zum Schluss will ich noch die Constanten \(a\) und \(b\) in der Formel \Go{de-q-F31-5-6}{(6.)} bestimmen. Ist wieder \(A_{\alpha}\), \(B_{\alpha}\) irgend ein Fundamentalsystem und \(K\) die Summe der ungeraden Charakteristiken desselben, so erhält man, indem man in \Go{de-q-F31-5-6}{(6.)} \(u\) einmal gleich \(KA\) und das andere Mal gleich \(KAP\) setzt,
\[\frac{b}{a} = \binom{P}{A}\frac{\vartheta[K][KAA_1, KAA_2, KAA_3]}{\vartheta[KP][KAA_1P, KAA_2P, KAA_3P]}.\]
Die drei ungeraden Charakteristiken \(KPAA_{\varkappa}\) (\(\varkappa = 1,\penalty300  2,\penalty300  3\)), deren Summe congruent \(K\) ist, bilden zusammen mit den fünf geraden Charakteristiken \(KP\), \(KPAB_{\alpha}\) ein Fundamentalsystem. Nach Formel \Go{de-q-F31-4-1}{(1.)} \Go{de-F31-s4}{§ 4} ist daher
\[\begin{gathered} |D_{\alpha}\vartheta[K](u), \quad D_{\alpha}\vartheta[KPAA_1](u), \quad D_{\alpha}\vartheta[KPAA_2](u), \quad D_{\alpha}\vartheta[KPAA_3](u)| : k \\ = \frac{\vartheta[KP](2u)}{\vartheta[KP]} - \frac{\vartheta[K](2u)}{\vartheta[K]} + \sum\limits_{\alpha}\frac{\vartheta[KPAB_{\alpha}](2u)}{\vartheta[KPAB_{\alpha}]}. \end{gathered}\]
Vermehrt man in dieser Gleichung \(u\) um \(P\), so erhält man
\[\begin{gathered} \binom{P}{A}\binom{K}{P}|D_{\alpha}\vartheta[KP](u), \quad D_{\alpha}\vartheta[KAA_1](u), \quad D_{\alpha}\vartheta[KAA_2](u), \quad D_{\alpha}\vartheta[KAA_3](u)| : k \\ = \frac{\vartheta[KP](2u)}{\vartheta[KP]} - \frac{\vartheta[K](2u)}{\vartheta[K]} - \sum\limits_{\alpha}\frac{\vartheta[KPAB_{\alpha}](2u)}{\vartheta[KPAB_{\alpha}]}. \end{gathered}\] \NFolio{F31}{261}Addirt man diese Gleichungen und setzt dann \(u = 0\), so findet man
\[\vartheta[K][KPAA_1, KPAA_2, KPAA_3] + \binom{P}{A}\binom{K}{P}\vartheta[KP][KAA_1, KAA_2, KAA_3] = 0.\]
Man kann diese Formel in abgeänderter Bezeichnung so aussprechen:

\emph{Zerlegt man eine von 0 verschiedene Charakteristik \(P\) auf drei verschiedene Arten in eine Summe von zwei ungeraden Charakteristiken}\Fn{Dass dann (für \(\varrho = 3\)) stets \(ABC\) gerade ist, hat schon \emph{Riemann} (Ges. Werke S. 468) angegeben.} \emph{\(A+PA\), \(B+PB\), \(C+PC\), so ist}
\[\frac{[AP, BP, CP]}{[A, B, C]} = -\binom{P}{ABCP}\frac{\vartheta[ABC]}{\vartheta[ABCP]}.\]
Demnach ist
\[\frac{b}{a} = -\binom{K}{P}\frac{\vartheta^2[K]}{\vartheta^2[KP]}\]
und folglich
\[|D_{\beta}\vartheta[A_{\alpha}](u)| = \varepsilon\pi^3\left(\vartheta^2[KP]\prod\vartheta[B_{\alpha}](u) - \binom{K}{P}\vartheta^2[K]\prod\vartheta[B_{\alpha}P](u)\right). \tag{8.}\]
Aus der Formel \Go{de-q-F31-5-7}{(7.)} ergiebt sich dann, dass \(\varepsilon = \pm 1\) ist.

\Head{\SecMark{F31-s6}{§ 6}§ 6.}
\Center{\(\varrho = 4\).}
Ich schliesse mit einigen Bemerkungen über den Fall \(\varrho = 4\). Sei \(A_1\), \(\ldots\) \(A_5\), \(B_1\), \(\ldots\) \(B_5\) ein Fundamentalsystem von zehn geraden Charakteristiken, und seien \(A\), \(A_6\), \(\ldots\) \(A_{15}\) die wesentlichen Combinationen der \(A_{\alpha}\), und \(B\), \(B_6\), \(\ldots\) \(B_{15}\) die der \(B_{\alpha}\), speciell \(A = A_1 \ldots A_5\) und \(B = B_1 \ldots B_5\), also \(A \equiv B\). Dann sind \(A\) und \(B\) gerade, dagegen \(A_6\), \(\ldots\) \(A_{15}\), \(B_6\), \(\ldots\) \(B_{15}\) ungerade. Nach Formel \Go{de-q-F31-2-3}{(3.)} \Go{de-F31-s2}{§ 2} ist
\[\begin{aligned} &\sum(AA_{\lambda})\vartheta[A_{\lambda}](u+v)(u-v)(u'+v')(u'-v') \\ = &\sum(AB_{\lambda})\vartheta[B_{\lambda}](u+v')(u-v')(u'+v)(u'-v), \end{aligned}\]
wo sich \(\lambda\) von 0 bis 15 bewegt. Setzt man \(u' = v' = u\), so ergiebt sich daraus
\[\sum(AA_{\lambda})\vartheta[A_{\lambda}](0)(2u)(u+v)(u-v) = \sum(AB_{\lambda})\vartheta[B_{\lambda}](0)(2u)(u+v)(u-v),\]
wo sich \(\lambda\) nur von 0 bis 5 bewegt. Da aber die dem Werthe \(\lambda = 0\) entsprechenden Glieder auf beiden Seiten übereinstimmen, so braucht sich \(\lambda\) nur von 1 bis 5 zu bewegen. Setzt man in dieser Formel \(v = u + AB_1\), \NFolio{F31}{262}so erhält man
\[\sum\binom{A_{\lambda}}{A}\binom{B_1}{A_{\lambda}}\vartheta[A_{\lambda}](0)(u)\vartheta[A_{\lambda}AB_1](0)(u) = \binom{B_1}{A}\vartheta[B_1](0)(u)\vartheta[A](0)(u).\]
Sei jetzt in abgeänderter Bezeichnung \(A_1\), \(\ldots\) \(A_4\), \(B_1\), \(\ldots\) \(B_6\) ein Fundamentalsystem von vier ungeraden und sechs geraden Charakteristiken und sei
\[P = \sum B_{\gamma} \equiv \sum A_{\alpha}.\]
Dann bilden
\[A_{\alpha}B_1B_2, \quad B_1, \quad B_2, \quad B_3P, \ldots B_6P\]
ein Fundamentalsystem von zehn geraden Charakteristiken. Man kann daher in der obigen Formel
\[A_{\alpha}, \quad A_5, \quad B_1, \quad A\]
durch
\[A_{\alpha}B_1B_2, \quad B_3P, \quad B_2, \quad B_3\]
ersetzen. Dann findet man
\[\begin{gathered} \sum\binom{A_{\alpha}B_1}{B_3}\binom{B_2}{B_1A_{\alpha}}\vartheta[A_{\alpha}B_1B_2](0)(u)\vartheta[A_{\alpha}B_1B_3](0)(u) \\ -\vartheta[B_2](0)(u)\vartheta[B_3](0)(u) + \binom{B_2}{P}\binom{P}{B_3}\vartheta[B_2P](0)(u)\vartheta[B_3P](0)(u) = 0. \end{gathered}\]
Vermehrt man \(u\) um \(B_1B_3\), so ergiebt sich daraus
\[\begin{aligned} &\sum\binom{B_1B_2B_3}{A_{\alpha}}\vartheta[A_{\alpha}B_1B_2]\vartheta[A_{\alpha}B_1B_3]\vartheta[A_{\alpha}B_2B_3](u)\vartheta[A_{\alpha}](u) \\ &\quad -\vartheta[B_2]\vartheta[B_3]\vartheta[B_1](u)\vartheta[B_1B_2B_3](u) \\ &\quad -(P)\vartheta[B_2P]\vartheta[B_3P]\vartheta[B_1P](u)\vartheta[B_4B_5B_6](u) = 0. \end{aligned}\]
Durch Vergleichung der Glieder erster Ordnung erhält man demnach
\[\begin{gathered} \sum\limits_{\alpha}\binom{B_1B_2B_3}{A_{\alpha}}\vartheta[A_{\alpha}B_2B_3]\vartheta[A_{\alpha}B_3B_1]\vartheta[A_{\alpha}B_1B_2]D_{\beta}\vartheta[A_{\alpha}] \\ -\vartheta[B_1]\vartheta[B_2]\vartheta[B_3]D_{\beta}\vartheta[B_1B_2B_3] - (P)\vartheta[B_1P]\vartheta[B_2P]\vartheta[B_3P]D_{\beta}\vartheta[B_4B_5B_6] = 0. \end{gathered}\]
Ebenso ist
\[\begin{gathered} \sum\limits_{\alpha}\binom{B_4B_5B_6}{A_{\alpha}}\vartheta[A_{\alpha}B_5B_6]\vartheta[A_{\alpha}B_6B_4]\vartheta[A_{\alpha}B_4B_5]D_{\beta}\vartheta[A_{\alpha}] \\ -(P)\vartheta[B_4P]\vartheta[B_5P]\vartheta[B_6P]D_{\beta}\vartheta[B_1B_2B_3] - \vartheta[B_4]\vartheta[B_5]\vartheta[B_6]D_{\beta}\vartheta[B_4B_5B_6] = 0. \end{gathered}\]
Diese Gleichungen liefern zwei verschiedene Lösungen der vier linearen Gleichungen
\[\sum\limits_{\alpha}D_{\beta}\vartheta[A_{\alpha}] \ldotp x_{\alpha} + D_{\beta}\vartheta[B_1B_2B_3] \ldotp x_5 + D_{\beta}\vartheta[B_4B_5B_6] \ldotp x_6 = 0 \qquad (\beta = 1, \ldots 4)\]
zwischen den sechs Unbekannten \(x_1\), \(\ldots\) \(x_6\). Bekanntlich verhalten sich die aus den Coefficienten der Gleichungen gebildeten Determinanten vierten \NFolio{F31}{263}Grades, wie die aus den Elementen der Lösungen gebildeten Determinanten zweiten Grades (dieses Journal Bd. 82, S. 237). Aus den beiden obigen Gleichungen folgt daher, dass
\[[A_1, A_2, A_3, A_4] = \varepsilon\pi^4(\prod\vartheta[B_{\gamma}] - \prod\vartheta[B_{\gamma}P]) \tag{1.}\]
ist, wo \(\varepsilon\) ein Proportionalitätsfactor ist, der abgesehen vom Vorzeichen ungeändert bleibt, wenn \(A_1\), \(\ldots\) \(A_4\) durch irgend vier andere der sechs Charakteristiken \(A_1\), \(\ldots\) \(A_4\), \(B_1B_2B_3\), \(B_4B_5B_6\) ersetzt werden und jedesmal für die \(B_{\gamma}\) sechs gerade Charakteristiken gesetzt werden, welche die gewählten vier ungeraden Charakteristiken zu einem Fundamentalsystem ergänzen. Durch wiederholte Anwendung dieser Formel findet man, dass \(\varepsilon^2\) für jedes Fundamentalsystem von vier ungeraden Charakteristiken \(A_{\alpha}\) und sechs geraden \(B_{\gamma}\) den nämlichen Werth hat. Es liegt daher die Vermuthung nahe, dass \(\varepsilon\) von den Parametern \(\tau_{\alpha\beta}\) unabhängig ist. Indessen ist es mir noch nicht gelungen, einen Beweis dafür zu finden.

Zürich, Juni 1884.

\selectlanguage{german}\frenchspacing
\UnitStart{F32}{1}{1886. Die 28 Doppeltangenten}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 99 (1886), pp.~275–314}
\NFolio{F32}{275}\ChapTitle{Ueber die Beziehungen zwischen den 28 Doppeltangenten einer ebenen Curve vierter Ordnung.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
Die Beziehungen zwischen den 28 Doppeltangenten einer ebenen Curve vierter Ordnung hat \emph{Hesse} (dieses Journal Bd. 49.) auf folgendem Wege gefunden: Die Gesammtheit der Flächen zweiten Grades, welche durch sieben gegebene Punkte \(P_0\), \(\ldots\) \(P_6\) und einen dadurch bestimmten achten Punkt \(P_7\) gehen, wird analytisch durch eine Gleichung \(G(x',\penalty300  x'',\penalty300  x'''; y^{(0)},\penalty300  y',\penalty300  y'',\penalty300  y''') = 0\) dargestellt, deren linke Seite in Bezug auf die Coordinaten \(y^{(\nu)}\) eine quadratische, in Bezug auf die Parameter \(x^{(\mu)}\) eine lineare homogene Function ist. Die Parameter derjenigen Flächen des Netzes, die in Kegel degeneriren, genügen einer Gleichung vierten Grades \(F(x',\penalty300  x'',\penalty300  x''') = 0\). Betrachtet man die Parameter als die Coordinaten eines Punktes in einer Ebene, so stellt diese Gleichung eine Curve vierter Ordnung \(F_4\) dar. Die Spitzen der in dem Flächennetz enthaltenen Kegel bilden eine Raumcurve sechster Ordnung, deren Punkte auf die angegebene Weise den Punkten von \(F_4\) eindeutig zugeordnet sind. Jede der 28 Geraden, welche zwei der Grundpunkte \(P_{\alpha}\) und \(P_{\beta}\) verbindet, schneidet die Raumcurve in zwei Punkten. Die ihnen entsprechenden Punkte von \(F_4\) sind die Berührungspunkte einer Doppeltangente.

Die Beziehung zwischen den Punkten der ebenen Curve vierter Ordnung und der Raumcurve sechster Ordnung ist von \emph{Hesse} auf rein analytischem Wege hergestellt. Die geometrische Deutung dieser Beziehung hat er sich dadurch erschwert, dass er sowohl die Grössen \(x^{(\mu)}\) als auch die Grössen \(y^{(\nu)}\) als Punktcoordinaten aufgefasst hat. Betrachtet man die \(y^{(\nu)}\) als Punktcoordinaten und die \(x^{(\mu)}\) als Liniencoordinaten (oder die \(y^{(\nu)}\) als Ebenencoordinaten und die \(x^{(\mu)}\) als Punktcoordinaten), so gelangt man zu derjenigen rein geometrischen Darstellung, welche Herr \emph{Sturm} (dieses Journal Bd. 70, S. 229) gegeben hat (oder der reciproken): Die Gesammtheit der \NFolio{F32}{276}Flächen zweiter Klasse, welche sieben gegebene Ebenen \(E_0\), \(\ldots\) \(E_6\) und eine dadurch bestimmte achte Ebene \(E_7\) berühren, wird ein \emph{Flächengewebe} genannt. Diejenigen Flächen des Gewebes, welche in Kegelschnitte degeneriren, berühren jede der acht Grundebenen in den Punkten einer Curve vierter Ordnung, z. B. \(E_0\) in den Punkten von \(F_4\). Die Ebenen dieser Kegelschnitte umhüllen eine developpable Fläche sechster Klasse \(F_6\). Jeder Berührungsebene von \(F_6\) ordne ich den Punkt von \(F_4\) zu, in welchem der in ihr liegende Kegelschnitt die Ebene \(E_0\) berührt. Dann sind die Punkte von \(F_4\) und die Ebenen von \(F_6\) einander gegenseitig eindeutig zugeordnet. Durch die Gerade \(G_{\alpha\beta}\), in welcher sich die Ebenen \(E_{\alpha}\) und \(E_{\beta}\) schneiden, gehen zwei Berührungsebenen von \(F_6\). Die ihnen entsprechenden Punkte von \(F_4\) sind die Berührungspunkte einer Doppeltangente \(G^{(0)}_{\alpha\beta}\). Die gemeinsamen Berührungsebenen der beiden Kegelschnitte in jenen beiden Berührungsebenen umhüllen eine Developpable vierter Klasse, welche in den Ebenenbüschel mit der Axe \(G_{\alpha\beta}\) und eine Developpable dritter Klasse \(D_{\alpha\beta}\) zerfällt. Die Doppeltangente \(G^{(0)}_{\alpha\beta}\) ist mithin die Gerade, längs welcher \(E_0\) von der Developpablen (\(G_{\alpha\beta}\), \(D_{\alpha\beta}\)) berührt wird. Daher ist \(G^{(0)}_{0\alpha} = G_{0\alpha}\) die Schnittlinie von \(E_0\) und \(E_{\alpha}\) und \(G^{(0)}_{\alpha\beta}\) (\(\alpha,\penalty300  \beta = 1,\penalty300  \ldots 7\)) die Gerade, längs welcher die Developpable dritter Klasse \(D_{\alpha\beta}\) die Ebene \(E_0\) berührt. Die gemeinsamen Berührungsebenen von irgend zwei Flächen des Gewebes umhüllen eine Developpable vierter Klasse, welche von einfach unendlich vielen Flächen des Gewebes berührt wird, der durch jene beiden bestimmten \emph{Flächenschaar}. In jeder solchen Flächenschaar befinden sich vier Kegelschnitte. Die einzigen in dem Gewebe enthaltenen Developpabeln vierter Klasse, welche zerfallen, sind die 28 Developpabeln (\(G_{\alpha\beta}\), \(D_{\alpha\beta}\)). (\emph{Sturm}, l. c. S. 224.)

Nachdem die \emph{Hesse}sche Darstellung so modificirt und der geometrischen Anschauung zugänglich gemacht ist, kann man leicht die Beziehung erkennen, in welcher sie zu den Untersuchungen von \emph{Aronhold} (Berliner Monatsber. 1864, S. 499) steht: Eine Developpable vierter Klasse des betrachteten Gewebes wird von jeder Ebene \(E\) in einer Curve vierter Klasse \(K\) geschnitten, welche die acht Schnittlinien von \(E\) mit den acht Grundebenen \(E_{\alpha}\) berührt. Ist \(E\) eine Berührungsebene der Developpabeln, so reducirt sich \(K\) auf eine Curve dritter Klasse. Ist endlich \(E\) eine der acht Grundebenen, z. B. \(E_0\), so hat die Curve dritter Klasse \(K\) nur noch sieben feste Tangenten, nämlich die Geraden \(G_{0\alpha}\). Unter den Tangenten von \(K\) ist besonders bemerkenswerth die Gerade \(T\), längs welcher \(E_0\) die betrachtete \NFolio{F32}{277}Developpable berührt. Ordnet man die Gerade \(T\) und die Curve \(K\) einander zu, so entspricht jeder Geraden \(T\) der Ebene \(E_0\) eine Curve dritter Klasse \(K\), welche die sieben festen Geraden \(G_{0\alpha}\) und die Gerade \(T\) berührt, und jeder Curve dritter Klasse des Curvengewebes mit den sieben Grundtangenten \(G_{0\alpha}\) eine bestimmte ihrer Tangenten \(T\). Unter den Curven dieses Gewebes giebt es 21, welche zerfallen in den Punkt, in dem sich zwei der sieben Grundtangenten \(G_{0\alpha}\) und \(G_{0\beta}\) schneiden, und den Kegelschnitt, der von den fünf anderen berührt wird. Dieselben sind die Schnitte der zerfallenden Developpabeln (\(G_{\alpha\beta}\), \(D_{\alpha\beta}\)) und der Ebene \(E_0\). Die 21 Geraden \(T\), welche diesen zerfallenden Curven \(K\) entsprechen, sind die 21 Doppeltangenten der durch die sieben gegebenen Doppeltangenten \(G_{0\alpha}\) bestimmten Curve \(F_4\). \emph{Die \Sperr{Aronhold}sche Figur ist also der Durchschnitt der \Sperr{Hesse-Sturm}schen Figur mit einer ihrer acht Grundebenen.}

Nun lässt sich aber, wie zuerst Herr \emph{Godt} (\emph{Inauguraldissertation: Ueber den Connex erster Ordnung und zweiter Klasse, Göttingen 1873, vgl. Clebsch-Lindemann, Vorlesungen über Geometrie, Abth. 7, Abschnitt VII}) bemerkt hat, die \emph{Aronhold}sche Theorie dadurch vereinfachen, dass man sie auf folgenden Satz basirt:

I. \emph{Sind in einer Ebene sieben gerade Linien gegeben, so geht durch jeden Punkt ein und nur ein Paar von geraden Linien, welche zusammen mit den sieben gegebenen die gemeinsamen Tangenten zweier Curven dritter Klasse bilden.}

\emph{Aronhold} geht davon aus, dass, wenn sieben Gerade gegeben sind, jede achte Gerade eine Schaar von Curven dritter Klasse bestimmt, die noch eine neunte Tangente gemeinsam haben. Diese beiden Tangenten und ihren Durchschnittspunkt nennt er das \emph{letzte Tangentenpaar} der Schaar und seinen \emph{Scheitel}. Die Gerade \(T\), welche einer Curve \(K\) des Gewebes entspricht, definirt er als den Ort der Scheitel der die Curve \(K\) berührenden letzten Tangentenpaare. Aber er erwähnt nicht, dass jeder Punkt der Ebene der Scheitel von nur \emph{einem} solchen Tangentenpaare ist, und er benutzt in seinen geometrischen und analytischen Entwicklungen immer nur die Zuordnung der Geraden \(T\) und der Curven \(K\), aber nicht die einfachere Zuordnung zwischen den letzten Tangentenpaaren und ihren Scheiteln. Wenn nun auch die geometrischen Sätze, die auf diesem Wege erhalten werden, nur wenig über die \emph{Aronhold}schen Resultate hinausgehen, so gewinnen doch, wie ich im Folgenden zeigen werde, die analytischen Entwicklungen durch \NFolio{F32}{278}diese Modification ausserordentlich an Einfachheit und Symmetrie. Ehe ich aber dazu übergehe, will ich auseinandersetzen, wie man die \emph{Hesse-Sturm}sche Darstellung in ähnlicher Weise vereinfachen kann, wie dies Herr \emph{Godt} mit der \emph{Aronhold}schen Theorie gethan hat.

\Head{\SecMark{F32-s1}{§ 1. Geometrische Entwicklung der Beziehungen zwischen den 28 Doppeltangenten}§ 1.}
\Head{Geometrische Entwicklung der Beziehungen zwischen den 28 Doppeltangenten.}
Nennt man die acht Punkte\Fn{Solche acht Punkte sind immer die Schnittpunkte dreier Flächen zweiter Ordnung, wie die Betrachtung der Polarfigur des Gewebes in Bezug auf jene Fläche zeigt.} \(P_0\), \(\ldots\) \(P_7\), in denen eine bestimmte Fläche zweiter Klasse eines Gewebes die acht Grundebenen \(E_0\), \(\ldots\) \(E_7\) berührt, \emph{entsprechende} Punkte, so sind je zwei der acht Ebenen collinear, so dass den Punkten einer Geraden in einer Grundebene auch in jeder andern die Punkte einer Geraden entsprechen. Speciell entspricht der Geraden \(G_{\alpha\beta}\) der Ebene \(E_{\alpha}\), in welcher \(E_{\alpha}\) von \(E_{\beta}\) geschnitten wird, dieselbe Gerade in der Ebene \(E_{\beta}\). Die 28 Geraden \(G^{(0)}_{\alpha\beta}\), welche den 28 Schnittlinien \(G_{\alpha\beta}\) in der Ebene \(E_0\) entsprechen, sind die 28 Doppeltangenten derjenigen Curve vierter Ordnung \(C_0\), welche bereits dadurch vollständig bestimmt ist, dass sie die sieben Geraden \(G_{01}\), \(\ldots\) \(G_{07}\) zu sieben solchen Doppeltangenten hat, von denen je drei \emph{azygetisch} sind. (\emph{Azygetisch} nenne ich drei Doppeltangenten, wenn ihre sechs Berührungspunkte nicht auf einem Kegelschnitt liegen. Vgl. dieses Journal Bd. 96, S. 85.) Da den Punkten der Geraden \(G_{\alpha\beta}\) in der Ebene \(E_{\alpha}\) die Punkte derselben Geraden in der Ebene \(E_{\beta}\) projectivisch entsprechen, so giebt es auf derselben zwei sich selbst entsprechende Punkte \(P_{\alpha\beta}\) und \(Q_{\alpha\beta}\). Die ihnen in der Ebene \(E_0\) correspondirenden Punkte sind die Berührungspunkte der Doppeltangente \(G^{(0)}_{\alpha\beta}\) mit der Curve vierter Ordnung \(C_0\).

Es ist leicht, diese Sätze geometrisch zu beweisen: Durch neun Berührungsebenen ist eine Fläche zweiter Klasse bestimmt. Fallen drei derselben zusammen, so ergiebt sich der Satz:

II. \emph{Eine Fläche zweiter Klasse ist im Allgemeinen vollständig bestimmt, wenn sieben ihrer Berührungsebenen gegeben sind und der Punkt, in dem sie eine derselben berührt.}

Eine Fläche eines Gewebes mit den acht Grundebenen \(E_0\), \(\ldots\) \(E_7\) ist folglich durch die Bedingung, die Ebene \(E_0\) in einem beliebig auf derselben gewählten Punkte \(P_0\) zu berühren, vollständig bestimmt. Durch einen \NFolio{F32}{279}der acht Punkte \(P_{\alpha}\), in denen eine Fläche des Gewebes die acht Ebenen \(E_{\alpha}\) berührt, sind also die übrigen eindeutig bestimmt.

In einem Flächengewebe giebt es unzählig viele Flächenschaaren. Die gemeinsamen Berührungsebenen der Flächen einer Schaar umhüllen eine Developpable vierter Klasse: Jede dieser Ebenen \(E\) wird von den Flächen der Schaar in den Punkten einer Geraden berührt, nämlich der Geraden, längs welcher \(E\) die Developpable berührt. Speciell berühren daher die Flächen einer in dem Gewebe enthaltenen Schaar jede der acht Grundebenen \(E_{\alpha}\) in den Punkten einer Geraden. Umgekehrt bilden alle Flächen des Gewebes, welche \(E_{\alpha}\) in den Punkten einer Geraden berühren, eine Schaar, weil die Gerade durch zwei ihrer Punkte und die Schaar durch zwei ihrer Flächen bestimmt ist. Die Flächen des Gewebes, welche eine der acht Grundebenen in den Punkten einer Geraden berühren, berühren daher auch jede andere Grundebene in den Punkten einer Geraden. Durchläuft also der Punkt \(P_{\alpha}\) in der Ebene \(E_{\alpha}\) eine Gerade, so durchläuft auch der entsprechende Punkt \(P_{\beta}\) in der Ebene \(E_{\beta}\) eine Gerade. Die acht Grundebenen sind folglich durch die obige Festsetzung über das Entsprechen ihrer Punkte collinear auf einander bezogen. (Vgl. \emph{Reye}, \emph{Geom. d. Lage}, 2. \emph{Aufl. Abth. II}, S. 230.)

Berührt eine Fläche des Gewebes die Ebene \(E_{\alpha}\) in einem Punkte \(P_{\alpha}\) auf der Geraden \(G_{\alpha\beta}\), so gehen durch diese Gerade drei Berührungsebenen an die Fläche, nämlich die Ebene \(E_{\beta}\) und die doppelt zu zählende Ebene \(E_{\alpha}\), und folglich liegt die Gerade \(G_{\alpha\beta}\) auf der Fläche, und jede durch \(G_{\alpha\beta}\) gehende Ebene berührt die Fläche in einem Punkte von \(G_{\alpha\beta}\). Speciell liegt daher der Punkt \(P_{\beta}\), in welchem die Fläche die Ebene \(E_{\beta}\) berührt, auf der Geraden \(G_{\alpha\beta}\). In den beiden projectivischen Punktreihen, die demnach auf dem Träger \(G_{\alpha\beta}\) vereinigt liegen, seien \(P_{\alpha\beta}\) und \(Q_{\alpha\beta}\) die sich selbst entsprechenden Punkte. Diejenige Fläche des Gewebes, welche die Ebene \(E_{\alpha}\) in \(P_{\alpha\beta}\) berührt, berührt dann auch die Ebene \(E_{\beta}\) in demselben Punkte. Eine Fläche zweiter Klasse aber, welche in einem Punkte \(P_{\alpha\beta}\) zwei verschiedene Berührungsebenen hat, ist ein Kegelschnitt, welcher die Schnittlinie \(G_{\alpha\beta}\) der beiden Ebenen berührt. Berührt umgekehrt ein Kegelschnitt, der eine Fläche zweiter Klasse des gegebenen Gewebes ist, die Ebene \(E_{\alpha}\) in einem Punkte \(P_{\alpha}\) auf der Geraden \(G_{\alpha\beta}\), so berührt er in diesem Punkte auch die Ebene \(E_{\beta}\). Denn würde er sie in einem andern Punkte \(P_{\beta}\) berühren, so hätte er drei Punkte mit der Ebene \(E_{\beta}\) gemeinsam, nämlich den \NFolio{F32}{280}Punkt \(P_{\alpha}\) und den doppelt zu zählenden Punkt \(P_{\beta}\), und er müsste daher ganz und gar in \(E_{\beta}\) liegen. In dieser Ebene liegt aber im Allgemeinen kein Kegelschnitt des Gewebes. Derselbe müsste nämlich die sieben von \(E_{\beta}\) verschiedenen Grundebenen \(E_{\lambda}\) berühren, also die sieben Geraden \(G_{\lambda\beta}\) zu Tangenten haben. Da aber sieben von den acht Ebenen willkürlich gewählt werden können, so berühren im Allgemeinen sechs der Geraden \(G_{\lambda\beta}\) nicht einen Kegelschnitt.

Ist \(G_{\alpha}\) eine beliebige Gerade der Ebene \(E_{\alpha}\), so bilden die Flächen des Gewebes, welche \(E_{\alpha}\) in den Punkten von \(G_{\alpha}\) berühren, eine Schaar. In derselben befinden sich vier Kegelschnitte, und daher liegen auf \(G_{\alpha}\) vier Punkte, in denen \(G_{\alpha}\) von Kegelschnitten des Gewebes berührt wird. Die Berührungspunkte aller Kegelschnitte des Gewebes mit der Ebene \(E_{\alpha}\) bilden folglich eine Curve vierter Ordnung \(C_{\alpha}\). Dieselbe hat nach den obigen Entwicklungen die sieben Geraden \(G_{\alpha\lambda}\) zu Doppeltangenten und wird von \(G_{\alpha\lambda}\) in den Punkten \(P_{\alpha\lambda}\) und \(Q_{\alpha\lambda}\) berührt.

Da die acht Curven \(C_{\alpha}\) projectivisch auf einander bezogen sind, so entspricht jeder Doppeltangente der Curve \(C_{\alpha}\) eine Doppeltangente der Curve \(C_{\beta}\). Insbesondere haben die beiden Curven \(C_{\alpha}\) und \(C_{\beta}\) die Doppeltangente \(G_{\alpha\beta}\) gemeinsam und werden von derselben in den nämlichen Punkten \(P_{\alpha\beta}\) und \(Q_{\alpha\beta}\) berührt. Entspricht der Geraden \(G_{\alpha\beta}\) in der Ebene \(E_{\alpha}\) (oder \(E_{\beta}\)) die Gerade \(G^{(\gamma)}_{\alpha\beta}\) in der Ebene \(E_{\gamma}\), so sind die sieben Geraden \(G_{0\alpha}\) (\(\alpha = 1, \ldots 7\)) und die 21 Geraden \(G^{(0)}_{\alpha\beta}\) (\(\alpha,\penalty300  \beta = 1,\penalty300  \ldots 7\)) die 28 Doppeltangenten der Curve \(C_0\). Dies Ergebniss lässt sich auch so aussprechen:

III. \emph{Alle Flächen des Gewebes, welche die Gerade \(G_{\alpha\beta}\) enthalten, berühren die Ebene \(E_{\gamma}\) in den Punkten der Doppeltangente \(G^{(\gamma)}_{\alpha\beta}\).}

Eine Fläche des Gewebes, welche durch den Schnittpunkt \(P_{\alpha\beta\gamma}\) der drei Ebenen \(E_{\alpha}\), \(E_{\beta}\), \(E_{\gamma}\) geht, muss eine der drei Geraden \(G_{\beta\gamma}\), \(G_{\gamma\alpha}\), \(G_{\alpha\beta}\) enthalten. Denn der von \(P_{\alpha\beta\gamma}\) an die Fläche gelegte Berührungskegel zerfällt in zwei Ebenenbüschel, deren Axen die beiden durch jenen Punkt gehenden Geraden der Fläche sind. Da \(E_{\alpha}\), \(E_{\beta}\), \(E_{\gamma}\) Berührungsebenen dieses Kegels sind, so gehören zwei dieser Ebenen, etwa \(E_{\alpha}\) und \(E_{\beta}\), einem der beiden Ebenenbüschel an (und die dritte dem andern). Daher ist ihre Schnittlinie \(G_{\alpha\beta}\) eine Gerade auf der Fläche. Daraus folgt:

IV. \emph{Alle Flächen des Gewebes, welche durch den Schnittpunkt der Grundebenen \(E_{\alpha}\), \(E_{\beta}\), \(E_{\gamma}\) gehen, berühren die Ebene \(E_{\lambda}\) in den Punkten der drei Doppeltangenten \(G^{(\lambda)}_{\beta\gamma}\), \(G^{(\lambda)}_{\gamma\alpha}\), \(G^{(\lambda)}_{\alpha\beta}\).}

\NFolio{F32}{281}Allgemeiner bilden, wenn \(P\) ein beliebiger Punkt des Raumes ist, die Berührungspunkte der Ebene \(E_0\) mit den durch \(P\) gehenden Flächen des Gewebes eine Curve dritter Ordnung, welche die Curve \(C_0\) in sechs Punkten berührt, die nicht auf einem Kegelschnitt liegen, und die zwölf Berührungspunkte von zwei solchen Berührungscurven dritter Ordnung, die den Punkten \(P\) und \(Q\) entsprechen, liegen auf einer Curve dritter Ordnung, dem Orte der Berührungspunkte derjenigen Flächen des Gewebes, für welche \(P\) und \(Q\) harmonische Pole sind\Fn{Ist die Fläche ein Kegelschnitt, so reducirt sich die Bedingung, dass \(P\) und \(Q\) harmonische Pole sind, darauf, dass einer der beiden Punkte in der Ebene des Kegelschnitts liegt. Durch \(P\) gehen die Ebenen von sechs Kegelschnitten und ebenso durch \(Q\). In Bezug auf diese zwölf in Kegelschnitte degenerirende Flächen sind \(P\) und \(Q\) harmonische Pole.}. Damit die einem Punkte \(P\) entsprechende Curve dritter Ordnung einen Doppelpunkt habe, ist nothwendig und hinreichend, dass \(P\) entweder in einer der acht Grundebenen liegt, oder auf einer gewissen Fläche achter Ordnung, der Singularitätenfläche des Liniencomplexes dritten Grades, welcher von den Geraden aller Flächen des Gewebes gebildet wird\Fn{Nach einer Angabe von \emph{Cayley} (\emph{Salmon}, Geom. of three dim. ed. 3, pag. 188, Anm.) ist die Discriminante der in \Go{de-F32-s7}{§ 7} mit \(H(x, y)\) bezeichneten Function dritten Grades von \(x'\), \(x''\), \(x'''\) gleich \(AB^2\), wo \(A\) und \(B\) ganze Functionen achten Grades von \(y^{(0)}\), \(y'\), \(y''\), \(y'''\) sind, und \(A = 0\) das Product der Gleichungen der acht Grundebenen ist, \(B = 0\) die Gleichung der oben erwähnten Singularitätenfläche.}. Einem Punkte \(P\) in der Ebene \(E_0\) entspricht eine Berührungscurve dritter Ordnung, welche \(P\) zum Doppelpunkt hat. Sind \(P\) und \(Q\) zwei Punkte in der Ebene \(E_0\), so liegen die zwölf Berührungspunkte der beiden ihnen entsprechenden Curven dritter Ordnung auf einer Curve dritter Ordnung, welche auch durch die beiden Punkte \(P\) und \(Q\) geht. Legt man durch die sechs Berührungspunkte einer solchen speciellen Berührungscurve dritter Ordnung (welche einem Punkte in der Ebene \(E_0\) entspricht) und durch ihren Doppelpunkt eine beliebige Curve dritter Ordnung, so schneidet diese die Curve \(C_0\) in sechs weiteren Punkten, in denen sie auch wieder von einer bestimmten Berührungscurve dieses speciellen Systems berührt wird.

Während in der \emph{Hesse}schen Theorie alle möglichen Berührungscurven dritter Ordnung (eines der 36 Systeme) auftreten, (welche den Punkten des Raumes eindeutig zugeordnet sind), werden in der Darstellung des Herrn \emph{Godt} nur die zuletzt erwähnten speciellen Berührungscurven benutzt, (welche den Punkten der Ebene \(E_0\) entsprechen). Nach Satz I entspricht \NFolio{F32}{282}jedem Punkte \(P\) der Ebene \(E_0\) ein Paar von geraden Linien, die sich in \(P\) schneiden. Dieselben sind die Schnittlinien von \(E_0\) mit der Fläche des Gewebes, welche \(E_0\) in \(P\) berührt. In der obigen Darstellung spielt daher der Satz II dieselbe Rolle, wie in der \emph{Godt}schen Theorie der Satz I, und diese Darstellung steht zu der von \emph{Godt} in derselben Beziehung, wie die \emph{Hesse-Sturm}sche Theorie zu der von \emph{Aronhold}.

\Head{\SecMark{F32-s2}{§ 2. Ueber das letzte Tangentenpaar, dessen Scheitel ein gegebener Punkt ist}§ 2.}
\Head{Ueber das letzte Tangentenpaar, dessen Scheitel ein gegebener Punkt ist.}
In Bezug auf ein gegebenes Coordinatendreieck bezeichne ich die Coordinaten eines Punktes \(x\) mit \(x'\), \(x''\), \(x'''\) und die einer Geraden \(u\) mit \(u'\), \(u''\), \(u'''\). Sind sieben (projectivisch unabhängige) Geraden gegeben, deren \(\lambda\)\textsuperscript{te} \(a_{\lambda}\) die Coordinaten \(a'_{\lambda}\), \(a''_{\lambda}\), \(a'''_{\lambda}\) hat, so definire ich sieben Constanten \(g_1\), \(\ldots\) \(g_7\) durch die identische Gleichung
\[|r_{\lambda}, a'^2_{\lambda}, a''^2_{\lambda}, a'''^2_{\lambda}, a''_{\lambda}a'''_{\lambda}, a'''_{\lambda}a'_{\lambda}, a'_{\lambda}a''_{\lambda}| = \sum g_{\lambda}r_{\lambda},\]
in welcher \(r_1\), \(\ldots\) \(r_7\) willkürliche Grössen sind, und die linke Seite die Determinante siebenten Grades bedeutet, deren Zeilen man aus der einen hingeschriebenen erhält, indem man \(\lambda = 1,\penalty300  2,\penalty300  \ldots 7\) setzt. Bezeichnet man eine homogene Function \(f(a',\penalty300  a'',\penalty300  a''')\) der Variabeln \(a'\), \(a''\), \(a'''\) kurz mit \(f(a)\), so sind die Verhältnisse der Grössen \(g_{\lambda}\) vollständig durch die Bedingung definirt, dass für \emph{jede} homogene Function zweiten Grades \(f_2(a)\) die Gleichung\FA{q-F32-2-1}
\[\sum g_{\lambda}f_2(a_{\lambda}) = 0 \tag{1.}\]
besteht. Die aus den Coordinaten dreier Geraden \(a\), \(b\), \(c\) gebildete Determinante bezeichne ich im Folgenden mit
\[(a, b, c) = \begin{vmatrix} a' & a'' & a''' \\ b' & b'' & b''' \\ c' & c'' & c''' \end{vmatrix}.\]
Setzt man dann
\[f_{\alpha\beta\gamma} = (a_{\alpha}, a_{\beta}, a_{\gamma}),\]
so ist\FA{q-F32-2-2}
\[\varepsilon g_{\lambda} = f_{\alpha\beta\gamma}f_{\alpha\beta'\gamma'}f_{\alpha'\beta\gamma'}f_{\alpha'\beta'\gamma} - f_{\alpha'\beta'\gamma'}f_{\alpha'\beta\gamma}f_{\alpha\beta'\gamma}f_{\alpha\beta\gamma'}, \tag{2.}\]
wo \(\varepsilon = +1\) oder \(-1\) ist, je nachdem \(\alpha,\penalty300  \alpha',\penalty300  \beta,\penalty300  \beta',\penalty300  \gamma,\penalty300  \gamma',\penalty300  \lambda\) eine eigentliche oder uneigentliche Permutation der Zahlen 1, 2, \(\ldots\) 7 ist.

Sind \(a_8\) und \(a_9\) zwei weitere gerade Linien, so besteht die nothwendige und hinreichende Bedingung dafür, dass es unendlich viele Curven dritter \NFolio{F32}{283}Klasse giebt, welche die neun Geraden \(a_{\nu}\) zu Tangenten haben, in der Möglichkeit, neun Grössen \(k_{\nu}\) so zu bestimmen, dass für \emph{jede} homogene Function dritten Grades \(f_3(a)\) die Gleichung\FA{q-F32-2-3}
\[\sum k_{\nu}f_3(a_{\nu}) = 0 \qquad (\nu = 1, \ldots 9) \tag{3.}\]
besteht. Setzt man in derselben \(f_3(a) = (x'a' + x''a'' + x'''a''')f_2(a)\), wo \(f_2(a)\) eine Function zweiten Grades ist, und\FA{q-F32-2-4}
\[x' = a''_8a'''_9 - a'''_8a''_9, \quad x'' = a'''_8a'_9 - a'_8a'''_9, \quad x''' = a'_8a''_9 - a''_8a'_9 \tag{4.}\]
die Coordinaten des Schnittpunktes der Geraden \(a_8\) und \(a_9\) sind, so erhält man
\[\sum\nolimits_1^7 k_{\lambda}x_{\lambda}f_2(a_{\lambda}) = 0,\]
wo
\[a'_{\lambda}x' + a''_{\lambda}x'' + a'''_{\lambda}x''' = x_{\lambda} \tag{5.}\]
ist. Aus der Gleichung \Go{de-q-F32-2-1}{(1.)} folgt mithin, dass sich die sieben Grössen \(k_{\lambda}x_{\lambda}\) wie die Grössen \(g_{\lambda}\) verhalten. Ich setze daher
\[k_{\lambda} = -\frac{g_{\lambda}}{x_{\lambda}} \qquad (\lambda = 1, \ldots 7).\]
Sind \(y'\), \(y''\), \(y'''\) die Coordinaten eines willkürlichen Punktes \(y\), ist
\[a'_{\lambda}y' + a''_{\lambda}y'' + a'''_{\lambda}y''' = y_{\lambda}, \tag{6.}\]
und setzt man in der Gleichung \Go{de-q-F32-2-3}{(3.)} \(f_3(a) = (y'a' + y''a'' + y'''a''')f_2(a)\), so erhält man\FA{q-F32-2-7}
\[\sum\frac{g_{\lambda}y_{\lambda}}{x_{\lambda}}f_2(a_{\lambda}) = k_8y_8f_2(a_8) + k_9y_9f_2(a_9). \tag{7.}\]
Sei \(h(y',\penalty300  y'',\penalty300  y''')\) eine willkürliche homogene Function zweiten Grades und
\[h_{\varkappa\lambda} = h_{\lambda\varkappa} = h(a''_{\varkappa}a'''_{\lambda} - a'''_{\varkappa}a''_{\lambda}, a'''_{\varkappa}a'_{\lambda} - a'_{\varkappa}a'''_{\lambda}, a'_{\varkappa}a''_{\lambda} - a''_{\varkappa}a'_{\lambda}). \tag{8.}\]
Nach Gleichung \Go{de-q-F32-2-7}{(7.)} ist dann
\[\sum\limits_{\lambda}h_{\varkappa\lambda}\frac{g_{\lambda}y_{\lambda}}{x_{\lambda}} = k_8y_8h_{\varkappa 8} + k_9y_9h_{\varkappa 9}\]
und daher
\[\sum\limits_{\varkappa,\lambda}h_{\varkappa\lambda}\frac{g_{\varkappa}y_{\varkappa}}{x_{\varkappa}}\frac{g_{\lambda}y_{\lambda}}{x_{\lambda}} = k_8y_8\sum\limits_{\varkappa}\frac{g_{\varkappa}y_{\varkappa}}{x_{\varkappa}}h_{\varkappa 8} + k_9y_9\sum\limits_{\varkappa}\frac{g_{\varkappa}y_{\varkappa}}{x_{\varkappa}}h_{\varkappa 9}.\]
Nach derselben Gleichung ist aber, weil \(h_{88} = h_{99} = 0\) ist und nach \Go{de-q-F32-2-4}{(4.)} \(h_{89} = h(x)\) ist,
\[\sum\limits_{\varkappa}\frac{g_{\varkappa}y_{\varkappa}}{x_{\varkappa}}h_{\varkappa 8} = k_9y_9h(x), \quad \sum\limits_{\varkappa}\frac{g_{\varkappa}y_{\varkappa}}{x_{\varkappa}}h_{\varkappa 9} = k_8y_8h(x)\]
und folglich
\[\sum\limits_{\varkappa,\lambda}h_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}y_{\varkappa}y_{\lambda}}{x_{\varkappa}x_{\lambda}} = 2k_8k_9y_8y_9h(x).\] \NFolio{F32}{284}Setzt man also\FA{q-F32-2-9}
\[\sum\limits_{\varkappa,\lambda}{}_1^7 h_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}y_{\varkappa}y_{\lambda}}{x_{\varkappa}x_{\lambda}} = -\frac{2L(x, y)h(x)}{\prod(x_{\lambda})}, \tag{9.}\]
so ist die ganze homogene Function zweiten Grades \(L(x, y)\) der Variabeln \(y'\), \(y''\), \(y'''\) bis auf einen constanten Factor gleich \(y_8y_9\), und \(L(x, y) = 0\) ist die Gleichung der beiden durch den Punkt \(x\) gehenden Geraden, welche zusammen mit den Geraden \(a_1\), \(\ldots\) \(a_7\) die gemeinsamen Tangenten zweier Curven dritter Klasse sind.

\Head{\SecMark{F32-s3}{§ 3. Jeder Punkt ist der Scheitel eines letzten Tangentenpaares}§. 3.}
\Head{Jeder Punkt ist der Scheitel eines letzten Tangentenpaares.}
Wird jetzt \(L(x, y)\) als Function der Coordinaten der beiden \emph{willkürlichen} Punkte \(x\) und \(y\) durch die Formel \Go{de-q-F32-2-9}{(9.)} \Go{de-F32-s2}{§ 2} definirt, so ist umgekehrt zu zeigen, dass die Gleichung \(L(x, y) = 0\), falls \(x\) ein beliebig gegebener Punkt ist, zwei gerade Linien darstellt, die sich in \(x\) schneiden, und zusammen mit den gegebenen Geraden \(a_1\), \(\ldots\) \(a_7\) die gemeinsamen Tangenten zweier Curven dritter Klasse sind. Zunächst behaupte ich, dass \(L(x, y)\) von der Wahl von \(h(x)\) unabhängig und in Bezug auf die Coordinaten von \(x\) eine \emph{ganze} Function dritten Grades ist. Um dies zu beweisen, nehme ich für \(h(x)\) das Product zweier linearen Functionen\FA{q-F32-3-1}
\[\sum\limits_{\nu}{}_1^3 a^{(\nu)}x^{(\nu)} = f(x), \quad \sum\limits_{\nu}{}_1^3 b^{(\nu)}x^{(\nu)} = g(x). \tag{1.}\]
Setzt man\FA{q-F32-3-2}
\[f_{\varkappa\lambda} = (a, a_{\varkappa}, a_{\lambda}), \quad g_{\varkappa\lambda} = (b, a_{\varkappa}, a_{\lambda}), \tag{2.}\]
so werde ich zunächst zeigen, dass der Ausdruck
\[(\prod\limits_{\lambda}x_{\lambda})\sum\limits_{\varkappa,\lambda}f_{\varkappa\lambda}g_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}y_{\varkappa}y_{\lambda}}{x_{\varkappa}x_{\lambda}} = M\]
als Function der Grössen \(a\) und \(x\) durch \(f(x)\) theilbar ist. Sind \(z\) und \(t\) willkürliche Punkte, und setzt man
\[\sum\limits_{\nu}a^{(\nu)}_{\lambda}z^{(\nu)} = z_{\lambda}, \quad \sum\limits_{\nu}a^{(\nu)}_{\lambda}t^{(\nu)} = t_{\lambda},\]
so ist
\[\begin{gathered} \begin{vmatrix} a' & a'' & a''' \\ a'_{\varkappa} & a''_{\varkappa} & a'''_{\varkappa} \\ a'_{\lambda} & a''_{\lambda} & a'''_{\lambda} \end{vmatrix} \begin{vmatrix} x' & x'' & x''' \\ z' & z'' & z''' \\ t' & t'' & t''' \end{vmatrix} = \begin{vmatrix} f(x) & x_{\varkappa} & x_{\lambda} \\ f(z) & z_{\varkappa} & z_{\lambda} \\ f(t) & t_{\varkappa} & t_{\lambda} \end{vmatrix} \\ = f(x)(z_{\varkappa}t_{\lambda} - z_{\lambda}t_{\varkappa}) + x_{\varkappa}(z_{\lambda}f(t) - t_{\lambda}f(z)) + x_{\lambda}(t_{\varkappa}f(z) - z_{\varkappa}f(t)), \end{gathered}\] \NFolio{F32}{285}und daher
\[\begin{aligned} (x, z, t)M = f(x)&\sum\limits_{\varkappa,\lambda}(z_{\varkappa}t_{\lambda} - z_{\lambda}t_{\varkappa})g_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}y_{\varkappa}y_{\lambda}}{x_{\varkappa}x_{\lambda}} \\ + &\sum\limits_{\lambda}\frac{g_{\lambda}y_{\lambda}}{x_{\lambda}}(z_{\lambda}f(t) - t_{\lambda}f(z))(\sum\limits_{\varkappa}g_{\varkappa}g_{\varkappa\lambda}y_{\varkappa}) \\ + &\sum\limits_{\varkappa}\frac{g_{\varkappa}y_{\varkappa}}{x_{\varkappa}}(t_{\varkappa}f(z) - z_{\varkappa}f(t))(\sum\limits_{\lambda}g_{\lambda}g_{\varkappa\lambda}y_{\lambda}). \end{aligned}\text{\Sic{f281}}\]
Auf der rechten Seite dieser Gleichung verschwindet aber das zweite und dritte Glied, weil nach Formel \Go{de-q-F32-2-1}{(1.)}, \Go{de-F32-s2}{§ 2}
\[\sum\limits_{\varkappa}g_{\varkappa}g_{\varkappa\lambda}y_{\varkappa} = 0, \quad \sum\limits_{\lambda}g_{\lambda}g_{\varkappa\lambda}y_{\lambda} = 0\]
ist, und daher zeigt dieselbe, dass \(M\) durch \(f(x)\) theilbar ist. Ebenso ist \(M\) durch \(g(x)\) theilbar. Setzt man also\FA{q-F32-3-3}
\[(\prod\limits_{\lambda}x_{\lambda})\sum\limits_{\varkappa,\lambda}f_{\varkappa\lambda}g_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}y_{\varkappa}y_{\lambda}}{x_{\varkappa}x_{\lambda}} = -2L(x, y)f(x)g(x), \tag{3.}\]
so ist \(L\) eine \emph{ganze} Function dritten Grades von \(x'\), \(x''\), \(x'''\), die von den Unbestimmten \(a'\), \(a''\), \(a'''\), \(b'\), \(b''\), \(b'''\) unabhängig ist. Entwickelt man daher nach den letzteren Grössen, so zerfällt die Gleichung \Go{de-q-F32-3-3}{(3.)} in sechs Gleichungen. Multiplicirt man diese mit willkürlichen Constanten und addirt sie, so erhält man die Gleichung \Go{de-q-F32-2-9}{(9.)} \Go{de-F32-s2}{§ 2}. In Bezug auf die Coordinaten jeder der sieben gegebenen Geraden ist \(L(x, y)\) eine ganze Function fünften Grades.

Die symmetrische bilineare Function
\[\sum\limits_{\varkappa,\lambda}h_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}y_{\varkappa}z_{\lambda}}{x_{\varkappa}x_{\lambda}} = -\frac{2L(x; y, z)h(x)}{\prod(x_{\lambda})} \tag{4.}\]
der beiden variabeln Punkte \(y\) und \(z\) geht für \(y = x\) in
\[\sum\limits_{\lambda}\frac{g_{\lambda}z_{\lambda}}{x_{\lambda}}(\sum\limits_{\varkappa}g_{\varkappa}h_{\varkappa\lambda})\]
über, und dieser Ausdruck verschwindet, weil nach \Go{de-q-F32-2-1}{(1.)} \Go{de-F32-s2}{§ 2} \(\sum\limits_{\varkappa}g_{\varkappa}h_{\varkappa\lambda} = 0\) ist. Die durch die Gleichung \Go{de-q-F32-2-9}{(9.)} \Go{de-F32-s2}{§ 2} definirte quadratische Function \(L(x, y)\) des Punktes \(y\) verschwindet folglich für \(y = x\) von der zweiten Ordnung. Daher ist \(L\) eine ganze Function zweiten Grades der Determinanten\FA{q-F32-3-5}
\[x''y''' - x'''y'' = tu', \quad x'''y' - x'y''' = tu'', \quad x'y'' - x''y' = tu''', \tag{5.}\]
deren Coefficienten lineare Functionen von \(x\) sind,
\[L(x, y) = t^2(V'x' + V''x'' + V'''x'''),\] \NFolio{F32}{286}wo \(V'\), \(V''\), \(V'''\) quadratische Functionen von \(u\) sind. Dieselben sind nicht vollständig bestimmt, sondern können durch \(V' + wu'\), \(V'' + wu''\), \(V''' + wu'''\) ersetzt werden, wo \(w\) eine beliebige lineare Function von \(u\) ist. Dagegen sind
\[X' = u''V''' - u'''V'', \quad X'' = u'''V' - u'V''', \quad X''' = u'V'' - u''V'\]
völlig bestimmte kubische Functionen von \(u\), zwischen denen die identische Gleichung\FA{q-F32-3-6}
\[u'X' + u''X'' + u'''X''' = 0 \tag{6.}\]
besteht. Den Gleichungen \Go{de-q-F32-3-5}{(5.)} genügt man, indem man\FA{q-F32-3-7}
\[x' = a''u''' - a'''u'', \quad x'' = a'''u' - a'u''', \quad x''' = a'u'' - a''u', \tag{7.}\]
\[\FA{q-F32-3-8}\mathopen{}y' = b''u''' - b'''u'', \quad y'' = b'''u' - b'u''', \quad y''' = b'u'' - b''u' \tag{8.}\]
setzt, wo \(a\) und \(b\) willkürliche Grössen sind, und die Determinante \((a,\penalty300  b,\penalty300  u)\) mit \(t\) bezeichnet. Mithin ist\FA{q-F32-3-9}
\[L(a''u''' - a'''u'', \ldots; b''u''' - b'''u'', \ldots) = (a, b, u)^2(a'X' + a''X'' + a'''X'''). \tag{9.}\]
Nach Formel \Go{de-q-F32-2-9}{(9.)} \Go{de-F32-s2}{§ 2} verschwindet \(L(x, y)\), wenn \(x_{\lambda} = y_{\lambda} = 0\) ist. Daher wird die Gleichung\FA{q-F32-3-10}
\[a'X' + a''X'' + a'''X''' = 0 \tag{10.}\]
durch jeden der sieben Werthe \(u = a_{\lambda}\) befriedigt. Der Identität \Go{de-q-F32-3-6}{(6.)} zufolge genügt ihr auch \(u = a\).

Die drei Functionen \(X'\), \(X''\), \(X'''\) sind linear unabhängig. Denn sonst könnte man \(a\) so wählen, dass die Gleichung \Go{de-q-F32-3-10}{(10.)} für alle Werthe von \(u\) erfüllt wäre. Der Gleichung \Go{de-q-F32-3-9}{(9.)} zufolge wäre daher \(L(x, y) = 0\), wenn \(y\) beliebig ist, \(x\) aber der Gleichung \(f(x) = \sum a^{(\nu)}x^{(\nu)} = 0\) genügt. Daher wäre \(L(x, y)\) durch \(f(x)\) theilbar. Da nun \(L(x, y)\) für \(y = x\) von der zweiten Ordnung verschwindet, so müsste sich der Quotient als ganze Function zweiten Grades der Determinanten \Go{de-q-F32-3-5}{(5.)} darstellen lassen, wäre also gleich \(t^2V\), wo \(V\) eine quadratische Function von \(u\) ist. Demnach wäre \(V^{(\nu)} = a^{(\nu)}V\) und mithin \(X' = (a''u''' - a'''u'')V, \ldots\)\Sic{f282}. Da nun die drei Functionen \(X^{(\nu)}\) für die sieben Werthe \(u = a_{\lambda}\) verschwinden, so müsste (da \(a\) mit einer der Geraden \(a_{\lambda}\) zusammenfallen könnte) der Kegelschnitt \(V = 0\) mindestens sechs der Geraden \(a_{\lambda}\) berühren. Ich habe aber vorausgesetzt, dass die sieben gegebenen Geraden projectivisch unabhängig sind.

Ist nun \(x\) ein beliebiger Punkt, so stellt die Gleichung \(L(x, y) = 0\) zwei gerade Linien dar, die ich das dem Punkte \(x\) entsprechende Linienpaar \NFolio{F32}{287}nennen werde. Ist \(u\) eine derselben (also die Verbindungslinie des festen Punktes \(x\) mit dem veränderlichen Punkte \(y\)), und ist \(a\) irgend eine durch \(x\), \(b\) irgend eine durch \(y\) gehende Gerade, so lassen sich \(x\) und \(y\) auf die Form \Go{de-q-F32-3-7}{(7.)} und \Go{de-q-F32-3-8}{(8.)} bringen, und mithin folgt aus der Gleichung \(L(x, y) = 0\) die Gleichung \Go{de-q-F32-3-10}{(10.)}. Jede der beiden durch die Gleichung \(L(x, y) = 0\) dargestellten Geraden berührt also alle Curven dritter Klasse, welche \Go{de-q-F32-3-10}{(10.)} darstellt, wenn man für \(a\) alle durch \(x\) gehenden Geraden nimmt. Da alle diese Curven auch die sieben gegebenen Geraden berühren, so ist damit gezeigt, dass für einen beliebigen Werth von \(x\) die Gleichung \(L(x, y) = 0\) zwei gerade Linien darstellt, die zusammen mit den sieben gegebenen Geraden unzählig viele Curven dritter Klasse berühren.

Setzt man in der identischen Gleichung \Go{de-q-F32-3-9}{(9.)} oder
\[L(a''u''' - a'''u'', \ldots; b''u''' - b'''u'', \ldots) = (a, b, u)^2(a, u, V)\]
für die willkürlichen Grössen \(a'\), \(a''\), \(a'''\) die Functionen \(V'\), \(V''\), \(V'''\), so erhält man
\[L(X; b''u''' - b'''u'', \ldots) = 0.\]
Die Function \(L(X, y)\) verschwindet also, wenn \(\sum u^{(\nu)}y^{(\nu)} = 0\) ist, und ist folglich durch \(\sum u^{(\nu)}y^{(\nu)}\) theilbar,\FA{q-F32-3-11}
\[L(X, y) = g_0(u'y' + u''y'' + u'''y''')(U'y' + U''y'' + U'''y'''), \tag{11.}\]
wo \(g_0\) eine Constante ist und \(U'\), \(U''\), \(U'''\) ganze Functionen achten Grades von \(u\) sind. Durch die Coordinaten einer der beiden Geraden \(u\), welche die Gleichung \(L(x, y) = 0\) repräsentirt, lassen sich also die der anderen \(U\) als ganze Functionen achten Grades darstellen. (\emph{Geiser}, dieses Journal Bd. 67, S. 80.). Der Punkt \(x\), in welchem die eine der beiden Geraden \(u\) von der anderen geschnitten wird, ist nach Gleichung \Go{de-q-F32-3-11}{(11.)} durch die Formel
\[\frac{x'}{X'} = \frac{x''}{X''} = \frac{x'''}{X'''}\]
bestimmt. Die beiden dem Punkte \(x\) entsprechenden Geraden \(u\) und \(U\) sind die beiden von \(a_1\), \(\ldots\) \(a_7\) verschiedenen Lösungen der Gleichungen
\[\frac{X'}{x'} = \frac{X''}{x''} = \frac{X'''}{x'''}.\]
Unter den Coordinaten des Schnittpunktes der beiden Geraden \(a_{\alpha}\) und \(a_{\beta}\) sollen in dem Falle, wo nicht nur ihre Verhältnisse in Betracht kommen, die Determinanten\NFolio{F32}{288}\FA{q-F32-3-12}
\[a''_{\alpha}a'''_{\beta} - a'''_{\alpha}a''_{\beta}, \quad a'''_{\alpha}a'_{\beta} - a'_{\alpha}a'''_{\beta}, \quad a'_{\alpha}a''_{\beta} - a''_{\alpha}a'_{\beta} \tag{12.}\]
verstanden werden, welche das Zeichen wechseln, wenn man \(\alpha\) mit \(\beta\) vertauscht. Setzt man diese Werthe für \(x'\), \(x''\), \(x'''\) in \(L(x, y)\) ein, so erhält man nach \Go{de-q-F32-2-9}{(9.)} \Go{de-F32-s2}{§ 2}\FA{q-F32-3-13}
\[L(x, y) = [\alpha, \beta, \alpha\beta]y_{\alpha}y_{\beta}, \tag{13.}\]
falls man zur Abkürzung
\[[\alpha, \beta, \alpha\beta] = -g_{\alpha}g_{\beta}\sideset{}{'}\prod\limits_{\lambda}(f_{\alpha\beta\lambda}) \tag{14.}\]
setzt, wo \(\lambda\) die fünf von \(\alpha\) und \(\beta\) verschiedenen Indices durchläuft.

Da \(L(x, y)\) für \(y = x\) von der zweiten Ordnung verschwindet, so ist\FA{q-F32-3-15}
\[L(x; y, z)^2 - L(x, y)L(x, z) = \frac{1}{4}(x, y, z)^2F(x), \tag{15.}\]
wo \(F(x)\) eine ganze Function vierten Grades von \(x\) ist. Im Schnittpunkte \Go{de-q-F32-3-12}{(12.)} der beiden Geraden \(a_{\alpha}\) und \(a_{\beta}\) hat dieselbe nach \Go{de-q-F32-3-13}{(13.)} den Werth\FA{q-F32-3-16}
\[[\alpha, \beta, \alpha\beta]^2. \tag{16.}\]
Wendet man also die Bezeichnungen \Go{de-q-F32-3-1}{(1.)} und \Go{de-q-F32-3-2}{(2.)} an, so hat der Ausdruck
\[V = F(x)f(x) + \frac{1}{2}\prod\limits_{\lambda}(x_{\lambda})\left(\sum\limits_{\varkappa,\lambda}f_{\varkappa\lambda}[\varkappa, \lambda, \varkappa\lambda]\frac{g_{\varkappa}g_{\lambda}}{x_{\varkappa}x_{\lambda}}\right)\]
im Schnittpunkte von \(a_{\alpha}\) und \(a_{\beta}\) den Werth Null. Die Curve fünften Grades \(V = 0\) hat daher mit der Geraden \(a_1\) die sechs Punkte gemeinsam, in denen diese von den Geraden \(a_2\), \(\ldots\) \(a_7\) geschnitten wird, und mithin ist \(V\) durch \(x_1\) theilbar, und ebenso durch \(x_2\), \(\ldots\) \(x_7\). Da aber die Function \(V\) nur vom fünften Grade ist, so verschwindet sie folglich identisch, und mithin ist\FA{q-F32-3-17}
\[-\frac{2f(x)F(x)}{\prod\limits_{\lambda}(x_{\lambda})} = \sum\limits_{\varkappa,\lambda}f_{\varkappa\lambda}[\varkappa, \lambda, \varkappa\lambda]\frac{g_{\varkappa}g_{\lambda}}{x_{\varkappa}x_{\lambda}}. \tag{17.}\]
Die Coefficienten von \(F(x)\) sind also ganze, ganzzahlige Functionen der Coordinaten der sieben gegebenen Geraden, in Bezug auf die Coordinaten jeder einzelnen vom zehnten Grade.

\Head{\SecMark{F32-s4}{§ 4. Analytische Darstellung der 28 Doppeltangenten durch sieben unter ihnen}§ 4.}
\Head{Analytische Darstellung der 28 Doppeltangenten durch sieben unter ihnen.}
Die Gleichung \Go{de-q-F32-2-9}{(9.)} \Go{de-F32-s2}{§ 2} zeigt, dass \(L(x, y)\), wenn \(y\) der Bedingung \(y_{\alpha} = 0\) genügt, durch \(x_{\alpha}\) theilbar ist. Ist daher \(y\) der Schnittpunkt der beiden Geraden \(y_{\alpha} = 0\) und \(y_{\beta} = 0\), so ist \(L\) durch \(x_{\alpha} \ldotp x_{\beta}\) theilbar. Der Quotient ist eine lineare Function von \(x\), die ich mit\NFolio{F32}{289}
\[x_{\alpha\beta} = x_{\beta\alpha} = a'_{\alpha\beta}x' + a''_{\alpha\beta}x'' + a'''_{\alpha\beta}x''' \tag{1.}\]
bezeichne. Dieselbe ist durch die Gleichung\FA{q-F32-4-2}
\[L(x; a''_{\alpha}a'''_{\beta} - a'''_{\alpha}a''_{\beta}, \ldots) = x_{\alpha}x_{\beta}x_{\alpha\beta} \tag{2.}\]
definirt\Fn{Das Vorzeichen von \(x_{\alpha\beta}\) ist mit Rücksicht auf die Gleichungen \Go{de-q-F32-10-15}{(15.)} und \Go{de-q-F32-10-16}{(16.)} \Go{de-F32-s10}{§ 10}, das von \(L(x, y)\) mit Rücksicht auf die Gleichung \Go{de-q-F32-8-16}{(16.)} \Go{de-F32-s8}{§ 8} gewählt.}. Damit diese Gleichung auch für \(\alpha = \beta\) richtig bleibt, setze ich \(x_{\alpha\alpha} = 0\). Nach Formel \Go{de-q-F32-2-9}{(9.)} \Go{de-F32-s2}{§ 2} ist
\[\frac{-2x_{67}h(x)}{\prod\limits_{\lambda}{}_1^5(x_{\lambda})} = \sum\limits_{\varkappa,\lambda}{}_1^5 h_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}f_{\varkappa 67}f_{\lambda 67}}{x_{\varkappa}x_{\lambda}}. \tag{3.}\]
Setzt man z. B., indem man auf die Symmetrie verzichtet, \(h(x) = x_4x_5\), so erhält man\Fn{In seiner Schrift: \emph{Abriss einer Theorie der \Sperr{Abel}schen Functionen von drei Variabeln} beweist Herr \emph{Schottky} (S. 45) die Existenz einer Thetafunction dritten Grades \[\xi^2L_{11} + 2\xi\eta L_{12} + 2\xi\zeta L_{13} + \eta^2L_{22} + 2\eta\zeta L_{23} + \zeta^2L_{33},\] welche für \[\xi = b_{\varkappa}c_{\lambda} - c_{\varkappa}b_{\lambda}, \quad \eta = c_{\varkappa}a_{\lambda} - a_{\varkappa}c_{\lambda}, \quad \zeta = a_{\varkappa}b_{\lambda} - b_{\varkappa}a_{\lambda}\] gleich \(\sigma_{\varkappa}\sigma_{\lambda}\sigma_{\varkappa\lambda}\) wird. Ersetzt man seine Zeichen \(\xi\), \(\eta\), \(\zeta\); \(u\), \(u'\), \(u''\); \(a_{\lambda}\), \(b_{\lambda}\), \(c_{\lambda}\) durch \(y'\), \(y''\), \(y'''\); \(x'\), \(x''\), \(x'''\), \(a'_{\lambda}\), \(a''_{\lambda}\), \(a'''_{\lambda}\), so zeigt die Formel \Go{de-q-F32-4-2}{(2.)}, dass \(L(x, y)\) das Aggregat der Glieder dritter Ordnung in der Entwicklung jener Thetafunction nach Potenzen von \(u\), \(u'\), \(u''\) ist. Die Formel \Go{de-q-F32-4-4}{(4.)} ist mit der von Herrn \emph{Schottky}, S. 35 entwickelten Gleichung (81.) identisch.}\FA{q-F32-4-4}
\[-x_{67} = g_2g_3f_{234}f_{235}f_{267}f_{367}x_1 + g_3g_1f_{314}f_{315}f_{367}f_{167}x_2 + g_1g_2f_{124}f_{125}f_{167}f_{267}x_3. \tag{4.}\]
Die Coefficienten von \(a_{\alpha\beta}\) sind also ganze ganzzahlige Functionen der Coordinaten der sieben gegebenen Geraden, in Bezug auf die von \(a_{\alpha}\) (und \(a_{\beta}\)) vom sechsten Grade, in Bezug auf die jeder der fünf andern Geraden vom fünften Grade.

Mit Hülfe der linearen Functionen \(x_{\alpha\beta}\) lässt sich die Function \(L(x, y)\) in einer sehr einfachen, aber unsymmetrischen Weise ausdrücken. (Vgl. \emph{Godt}, \emph{Lindemann} l. c. S. 1011.) Da sie für \(y = x\) von der zweiten Ordnung verschwindet, so lässt sie sich als ganze Function zweiten Grades der Determinanten
\[x_{\beta}y_{\gamma} - x_{\gamma}y_{\beta} = U_{\alpha}, \quad x_{\gamma}y_{\alpha} - x_{\alpha}y_{\gamma} = U_{\beta}, \quad x_{\alpha}y_{\beta} - x_{\beta}y_{\alpha} = U_{\gamma}\]
darstellen,
\[f^2_{\alpha\beta\gamma}L(x, y) = \sum\limits_{\mu,\nu}X_{\mu\nu}U_{\mu}U_{\nu} \qquad (\mu, \nu = \alpha, \beta, \gamma),\]
deren Coefficienten \(X_{\mu\nu}\) lineare Functionen von \(x\) sind. Setzt man \(y_{\alpha} = y_{\beta} = 0\), so erhält man\NFolio{F32}{290}
\[x_{\alpha}x_{\beta}x_{\alpha\beta} = X_{\alpha\alpha}x^2_{\beta} + X_{\beta\beta}x^2_{\alpha} - 2X_{\alpha\beta}x_{\beta}x_{\alpha}.\]
Daher ist \(X_{\alpha\alpha}\) durch \(x_{\alpha}\) theilbar, \(X_{\alpha\alpha} = k_{\alpha}x_{\alpha}\), wo \(k_{\alpha}\) eine Constante ist. Ebenso ist \(X_{\beta\beta} = k_{\beta}x_{\beta}\), \(X_{\gamma\gamma} = k_{\gamma}x_{\gamma}\) und folglich \(2X_{\alpha\beta} = k_{\alpha}x_{\beta} + k_{\beta}x_{\alpha} - x_{\alpha\beta}\). Mithin ist
\[f^2_{\alpha\beta\gamma}L(x, y) = -(x_{\beta\gamma}U_{\beta}U_{\gamma} + x_{\gamma\alpha}U_{\gamma}U_{\alpha} + x_{\alpha\beta}U_{\alpha}U_{\beta}) + (\sum k_{\mu}U_{\mu})(\sum x_{\nu}U_{\nu}),\]
also, weil \(\sum x_{\nu}U_{\nu} = 0\) ist,\FA{q-F32-4-5}
\[\left\{ \begin{gathered} f^2_{\alpha\beta\gamma}L(x, y) = x_{\beta\gamma}(x_{\alpha}y_{\beta} - x_{\beta}y_{\alpha})(x_{\alpha}y_{\gamma} - x_{\gamma}y_{\alpha}) \\ + x_{\gamma\alpha}(x_{\beta}y_{\gamma} - x_{\gamma}y_{\beta})(x_{\beta}y_{\alpha} - x_{\alpha}y_{\beta}) + x_{\alpha\beta}(x_{\gamma}y_{\alpha} - x_{\alpha}y_{\gamma})(x_{\gamma}y_{\beta} - x_{\beta}y_{\gamma}). \end{gathered} \right. \tag{5.}\]
Setzt man diesen Ausdruck in die Gleichung \Go{de-q-F32-3-15}{(15.)} \Go{de-F32-s3}{§ 3} ein, so erhält man\FA{q-F32-4-6}
\[\left\{ \begin{gathered} f^2_{\alpha\beta\gamma}F(x) = x^2_{\alpha}x^2_{\beta\gamma} + x^2_{\beta}x^2_{\gamma\alpha} + x^2_{\gamma}x^2_{\alpha\beta} - 2x_{\alpha\beta}x_{\alpha\gamma}x_{\beta}x_{\gamma} - 2x_{\beta\gamma}x_{\beta\alpha}x_{\gamma}x_{\alpha} \\ - 2x_{\gamma\alpha}x_{\gamma\beta}x_{\alpha}x_{\beta} = N(\sqrt{x_{\alpha}x_{\beta\gamma}} + \sqrt{x_{\beta}x_{\gamma\alpha}} + \sqrt{x_{\gamma}x_{\alpha\beta}}), \end{gathered} \right. \tag{6.}\]
wo \(N\) die Norm bedeutet. Daher sind die 21 Geraden \(a_{\alpha\beta}\) zusammen mit den sieben Geraden \(a_{\alpha}\) die 28 Doppeltangenten der Curve vierter Ordnung \(F(x) = 0\). Dieselbe ist nach Formel \Go{de-q-F32-3-17}{(17.)} \Go{de-F32-s3}{§ 3} durch die sieben Doppeltangenten \(a_{\alpha}\), welche willkürlich angenommen werden können, eindeutig bestimmt.

In symmetrischer Weise kann man die Function \(L(x, y)\) durch die Functionen \(x_{\alpha\beta}\) so ausdrücken: Ist \(k(y)\) eine beliebige ganze Function dritten Grades von \(y\) und \(k_{\alpha\beta}\) ihr Werth im Punkte \Go{de-q-F32-3-12}{(12.)} \Go{de-F32-s3}{§ 3}, so ist
\[\frac{-2L(x, y)k(y)}{\prod\limits_{\lambda}(y_{\lambda})} = \sum\limits_{\varkappa,\lambda}k_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}x_{\varkappa}x_{\lambda}x_{\varkappa\lambda}}{[\varkappa, \lambda, \varkappa\lambda]y_{\varkappa}y_{\lambda}}. \tag{7.}\]
Denn multiplicirt man die Differenz zwischen der linken und rechten Seite mit \(\prod(y_{\lambda})\), so erhält man eine ganze Function fünften Grades von \(y\), die nach \Go{de-q-F32-4-2}{(2.)} für \(y_{\alpha} = y_{\beta} = 0\) verschwindet und daher identisch Null ist. (Vgl. den Beweis der Formel \Go{de-q-F32-3-17}{(17.)} \Go{de-F32-s3}{§ 3}.)

\Head{\SecMark{F32-s5}{§ 5. Die Determinante dreier azygetischen Doppeltangenten}§ 5.}
\Head{Die Determinante dreier azygetischen Doppeltangenten.}
Schreibt man der Symmetrie halber für \(x_{\alpha}\) auch \(x_{\alpha 0} = x_{0\alpha}\) (\(x_{00} = 0\)), so nenne ich drei verschiedene Doppeltangenten \(a_{\varkappa\lambda}\), \(a_{\mu\nu}\), \(a_{\varrho\sigma}\) \emph{syzygetisch}, wenn die Anzahl der Indices 0, 1, 2, \(\ldots\) 7, welche unter den Indices \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\), \(\varrho\), \(\sigma\) unpaar mal vorkommen, gleich 0 oder 4 ist, \emph{azygetisch}, wenn sie gleich 2 oder 6 ist. Die Determinante\FA{q-F32-5-1}
\[(a_{\varkappa\lambda}, a_{\mu\nu}, a_{\varrho\sigma}) = [\varkappa\lambda, \mu\nu, \varrho\sigma] \tag{1.}\] \NFolio{F32}{291}lässt sich dann, wenn die drei betrachteten Doppeltangenten azygetisch sind, als Product aus den Determinanten dritten Grades \(f_{\alpha\beta\gamma}\) und den Determinanten sechsten Grades \(g_{\alpha}\) darstellen, wenn sie aber syzygetisch sind, nicht auf diese Weise, sondern nur als eine Summe von zwei solchen Producten.

Aus Formel \Go{de-q-F32-4-4}{(4.)} \Go{de-F32-s4}{§ 4} folgt\FA{q-F32-5-2}
\[[1, 2, 67] = -g_1g_2f_{167}f_{267}f_{123}f_{124}f_{125}. \tag{2.}\]
Mittelst der Formel \Go{de-q-F32-4-4}{(4.)} \Go{de-F32-s4}{§ 4} kann man alle Doppeltangenten durch drei unter ihnen ausdrücken und so die Determinanten \Go{de-q-F32-5-1}{(1.)} sämmtlich berechnen. Drückt man z. B. \(x_{12}\), \(x_{13}\), \(x_4\) durch \(x_4\), \(x_5\), \(x_6\) aus, oder was auf dasselbe hinauskommt, benutzt man die identische Gleichung
\[[4, 12, 13][4, 5, 6] = [4, 12, 5][4, 13, 6] - [4, 12, 6][4, 13, 5]\]
und setzt für die Determinanten auf der rechten Seite ihre Werthe aus der Formel \Go{de-q-F32-5-2}{(2.)} ein, so erhält man
\[[12, 13, 4] = g^2_4g_5g_6f_{412}f_{413}f_{467}f_{475}f_{456}(-f_{135}f_{126}f_{436}f_{425} + f_{426}f_{435}f_{125}f_{136}),\]
oder weil der Ausdruck in der Klammer nach Formel \Go{de-q-F32-2-2}{(2.)} \Go{de-F32-s2}{§ 2} gleich \(g_7\) ist,\FA{q-F32-5-3}
\[[12, 13, 4] = \varepsilon g^2_4g_5g_6g_7f_{412}f_{413}f_{467}f_{475}f_{456}. \tag{3.}\]
Der Factor \(\varepsilon\) ist gleich \(+1\) und ist (hier und im Folgenden) nur darum hinzugefügt, weil er in \(-1\) übergeht, falls man die Indices 1, 2, \(\ldots\) 7 durch eine uneigentliche Permutation derselben ersetzt.

Weiter findet man mittelst der Identität
\[[12, 13, 23][12, 5, 6] = [12, 13, 5][12, 23, 6] - [12, 13, 6][12, 23, 5],\]
falls man für die Determinanten auf der rechten Seite ihre Werthe aus der Formel \Go{de-q-F32-5-3}{(3.)} einsetzt,
\[[23, 31, 12]f_{356} = -g^2_4g^2_5g^2_6g^2_7f_{567}f_{467}f_{457}f_{456}(f_{315}f_{326} - f_{316}f_{325}),\]
also weil der Ausdruck in der Klammer gleich \(f_{312}f_{356}\) ist,\FA{q-F32-5-4}
\[[23, 31, 12] = -g^2_4g^2_5g^2_6g^2_7f_{123}f_{567}f_{467}f_{457}f_{456}. \tag{4.}\]
Endlich ergiebt sich aus der Identität
\[[12, 13, 14][12, 5, 6] = [12, 13, 5][12, 14, 6] - [12, 13, 6][12, 14, 5]\]
die Formel
\[[12, 13, 14] = g_3g_4g^2_5g^2_6g^2_7f_{567}(-f_{135}f_{146}f_{736}f_{745} + f_{746}f_{735}f_{145}f_{136}),\]
also weil der Ausdruck in der Klammer gleich \(g_2\) ist,\FA{q-F32-5-5}
\[[12, 13, 14] = \varepsilon g_2g_3g_4g^2_5g^2_6g^2_7f_{567}. \tag{5.}\]

\NFolio{F32}{292}Die übrigen Determinanten können auf diesem Wege nur durch ziemlich complicirte Umformungen erhalten werden. Deshalb schlage ich bei ihrer Berechnung einen anderen Weg ein. Benutzt man in der Formel \Go{de-q-F32-4-2}{(2.)} \Go{de-F32-s4}{§ 4} die Darstellung \Go{de-q-F32-4-5}{(5.)} \Go{de-F32-s4}{§ 4} der Function \(L(x, y)\), so erhält man
\[\begin{gathered} x_{23}(x_1f_{2\alpha\beta} - x_2f_{1\alpha\beta})(x_1f_{3\alpha\beta} - x_3f_{1\alpha\beta}) + x_{31}(x_2f_{3\alpha\beta} - x_3f_{2\alpha\beta})(x_2f_{1\alpha\beta} - x_1f_{2\alpha\beta}) \\ + x_{12}(x_3f_{1\alpha\beta} - x_1f_{3\alpha\beta})(x_3f_{2\alpha\beta} - x_2f_{3\alpha\beta}) = f^2_{123}x_{\alpha}x_{\beta}x_{\alpha\beta}, \end{gathered}\]
also weil
\[x_1f_{2\alpha\beta} - x_2f_{1\alpha\beta} = -x_{\alpha}f_{12\beta} + x_{\beta}f_{12\alpha}\]
ist,
\[\begin{gathered} x_{23}(x_{\alpha}f_{12\beta} - x_{\beta}f_{12\alpha})(x_{\alpha}f_{13\beta} - x_{\beta}f_{13\alpha}) + x_{31}(x_{\alpha}f_{23\beta} - x_{\beta}f_{23\alpha})(x_{\alpha}f_{21\beta} - x_{\beta}f_{21\alpha}) \\ + x_{12}(x_{\alpha}f_{31\beta} - x_{\beta}f_{31\alpha})(x_{\alpha}f_{32\beta} - x_{\beta}f_{32\alpha}) = f^2_{123}x_{\alpha}x_{\beta}x_{\alpha\beta}. \end{gathered}\]
Daraus folgt, dass der Ausdruck\FA{q-F32-5-6}
\[x_{23}f_{31\alpha}f_{12\alpha} + x_{31}f_{12\alpha}f_{23\alpha} + x_{12}f_{23\alpha}f_{31\alpha} = x_{\alpha}f_{123}f_{123\alpha} \tag{6.}\]
durch \(x_{\alpha}\) theilbar ist, dass also \(f_{123\alpha}\) eine Constante ist, die für \(\alpha = 1,\penalty300  2,\penalty300  3\) verschwindet. Setzt man \(x_{12} = x_{13} = 0\), so erhält man
\[[23, 31, 12]f_{31\alpha}f_{12\alpha} = [\alpha, 31, 12]f_{123}f_{123\alpha}\]
und daher nach \Go{de-q-F32-5-3}{(3.)} und \Go{de-q-F32-5-4}{(4.)}
\[\begin{aligned} f_{1234} &= g_5g_6g_7f_{567}, & f_{1235} &= -g_4g_6g_7f_{467}, \\ f_{1236} &= g_4g_5g_7f_{457}, & f_{1237} &= -g_4g_5g_6f_{456}. \end{aligned}\]
Daher ist z. B für \(\alpha = 4\) [vgl. \emph{Riemann}, \emph{Ges. Werke}, S. 465, Formel \Go{de-q-F32-5-17}{(17.)} und \Go{de-q-F32-5-18}{(18.)}]
\[\frac{x_{23}}{f_{234}} + \frac{x_{31}}{f_{314}} + \frac{x_{12}}{f_{124}} = \frac{g_5g_6g_7f_{567}f_{123}}{f_{234}f_{314}f_{124}}x_4. \tag{7.}\]
Setzt man den für \(x_{\alpha}\) gefundenen Ausdruck \Go{de-q-F32-5-6}{(6.)} und den analogen für \(x_{\beta}\) in die obige Formel ein, so erhält man\FA{q-F32-5-8}
\[\left\{ \begin{gathered} x_{23}(f_{31\alpha}f_{12\beta} + f_{31\beta}f_{12\alpha}) + x_{31}(f_{12\alpha}f_{23\beta} + f_{12\beta}f_{23\alpha}) + x_{12}(f_{23\alpha}f_{31\beta} + f_{23\beta}f_{31\alpha}) \\ = f_{123}(f_{123\alpha}x_{\beta} + f_{123\beta}x_{\alpha}) + f^2_{123}x_{\alpha\beta}. \end{gathered} \right. \tag{8.}\]
Z. B. ist für \(\alpha = 1\), \(\beta = 4\)\FA{q-F32-5-9}
\[f_{1234}x_1 + f_{134}x_{12} + f_{142}x_{13} + f_{123}x_{14} = 0 \tag{9.}\]
und für \(\alpha = 3\), \(\beta = 4\)
\[f_{314}x_{23} + f_{234}x_{31} = f_{123}x_{34} + f_{1234}x_3.\]
Nun ist aber nach \Go{de-q-F32-5-6}{(6.)}
\[(f_{314}x_{23} + f_{234}x_{31})f_{124} = f_{341}f_{342}x_{12} + f_{123}f_{1234}x_4.\] \NFolio{F32}{293}Daher ist\FA{q-F32-5-10}
\[f_{341}f_{342}x_{12} - f_{123}f_{124}x_{34} = f_{1234}(f_{124}x_3 - f_{123}x_4) = f_{1234}(f_{134}x_2 - f_{234}x_1). \tag{10.}\]
(vgl. \emph{Aronhold} l. c. S. 505.)
Setzt man in der Formel \Go{de-q-F32-5-8}{(8.)} für \(x_{\alpha}\) und \(x_{\beta}\) ihre Ausdrücke aus \Go{de-q-F32-5-6}{(6.)} ein, so erhält man
\[\begin{aligned} -f^2_{123}f_{123\alpha}f_{123\beta}x_{\alpha\beta} = &\ x_{23}(f_{31\alpha}f_{123\beta} - f_{31\beta}f_{123\alpha})(f_{12\alpha}f_{123\beta} - f_{12\beta}f_{123\alpha}) \\ &+ x_{31}(f_{12\alpha}f_{123\beta} - f_{12\beta}f_{123\alpha})(f_{23\alpha}f_{123\beta} - f_{23\beta}f_{123\alpha}) \\ &+ x_{12}(f_{23\alpha}f_{123\beta} - f_{23\beta}f_{123\alpha})(f_{31\alpha}f_{123\beta} - f_{31\beta}f_{123\alpha}). \end{aligned}\]
Nun ist aber für \(\alpha = 4\), \(\beta = 5\)
\[f_{124}f_{1235} - f_{125}f_{1234} = -(f_{124}f_{467}g_4 + f_{125}f_{567}g_5)g_6g_7.\]
Ferner ist nach Formel \Go{de-q-F32-2-1}{(1.)} \Go{de-F32-s2}{§ 2} \(\sum\limits_{\lambda}{}_1^7 g_{\lambda}f_{12\lambda}f_{\lambda 67} = 0\) oder
\[g_3f_{123}f_{367} + g_4f_{124}f_{467} + g_5f_{125}f_{567} = 0,\]
also
\[f_{124}f_{1235} - f_{125}f_{1234} = g_3g_6g_7f_{123}f_{367}.\]
Mithin ist\FA{q-F32-5-11}
\[\frac{g_4g_5f_{467}f_{567}}{g_1g_2g_3f_{167}f_{267}f_{367}}x_{45} = \frac{x_{23}}{g_1f_{167}} + \frac{x_{31}}{g_2f_{267}} + \frac{x_{12}}{g_3f_{367}}. \tag{11.}\]
Setzt man nunmehr in der Formel \Go{de-q-F32-5-10}{(10.)} \(x_1 = x_2 = 0\), so erhält man
\[[12, 1, 2]f_{341}f_{342} = [34, 1, 2]f_{123}f_{124},\]
also nach \Go{de-q-F32-5-2}{(2.)}\FA{q-F32-5-12}
\[[12, 1, 2] = -g_1g_2f_{123}f_{124}f_{125}f_{126}f_{127}. \tag{12.}\]
Zu dieser Relation kann man auch gelangen, indem man die für \(L(x, y)\) abgeleitete Darstellung \Go{de-q-F32-4-5}{(5.)} \Go{de-F32-s4}{§ 4} in die Formel \Go{de-q-F32-3-13}{(13.)} \Go{de-F32-s3}{§ 3} einsetzt.

Setzt man ferner in der Formel \Go{de-q-F32-5-10}{(10.)} \(x_1 = x_{12} = 0\), so erhält man
\[[34, 1, 12]f_{123}f_{124} = -f_{134}f_{1234}[2, 1, 12],\]
also nach \Go{de-q-F32-5-12}{(12.)}
\[[1, 12, 34] = -\varepsilon g_1g_2g_5g_6g_7f_{134}f_{567}f_{125}f_{126}f_{127}. \tag{13.}\]

Setzt man in der Formel \Go{de-q-F32-5-9}{(9.)} \(x_{12} = x_{13} = 0\), so ergiebt sich
\[f_{1234}[1, 12, 13] = -f_{123}[14, 12, 13],\]
also nach \Go{de-q-F32-5-5}{(5.)}
\[[1, 12, 13] = -g_2g_3g_4g_5g_6g_7f_{123}. \tag{14.}\]

Setzt man endlich in der Formel \Go{de-q-F32-5-11}{(11.)} \(x_{12} = x_{13} = 0\), so ergiebt sich
\[[45, 12, 13]g_4g_5f_{467}f_{567} = [23, 12, 13]g_2g_3f_{267}f_{367},\] \NFolio{F32}{294}und daher nach \Go{de-q-F32-5-4}{(4.)}
\[[12, 13, 45] = g_2g_3g_4g_5g^2_6g^2_7f_{123}f_{456}f_{457}f_{267}f_{367}. \tag{15.}\]

Die entwickelten Formeln lassen sich auf eine geringere Anzahl zurückführen, indem man folgende Abkürzung einführt. Sei \(f_{0\alpha\beta\gamma} = f_{\alpha\beta\gamma}\). Dieser Ausdruck wechselt das Zeichen, wenn man zwei der drei letzten Indices vertauscht. Ich setze fest, dass er auch das Zeichen wechseln soll, wenn man den Index 0 mit einem der drei letzten Indices vertauscht, so dass z. B. \(f_{\alpha\beta\gamma 0} = -f_{\alpha\beta\gamma}\) ist. Ferner sei\FA{q-F32-5-16}
\[f_{\alpha\beta\gamma\delta} = \varepsilon g_{\lambda}g_{\mu}g_{\nu}f_{\lambda\mu\nu}, \tag{16.}\]
wo \(\varepsilon = +1\) oder \(-1\) ist, je nachdem \(\alpha\beta\gamma\delta\lambda\mu\nu\) (oder \(\lambda\mu\nu\alpha\beta\gamma\delta\)) eine gerade oder ungerade Permutation der sieben Indices 1, 2, \(\ldots\) 7 ist. Dann wechselt auch \(f_{\alpha\beta\gamma\delta}\) das Zeichen, falls irgend zwei der Indices vertauscht werden. Setzt man\FA{q-F32-5-17}
\[g_0 = \prod\limits_{\lambda}{}_1^7(g_{\lambda}), \quad \sqrt{g_0} = \prod\limits_{\lambda}{}_1^7(\sqrt{g_{\lambda}}), \tag{17.}\]
so kann man die Gleichung \Go{de-q-F32-5-16}{(16.)} auf die symmetrische Form
\[\sqrt{g_{\alpha}}\sqrt{g_{\beta}}\sqrt{g_{\gamma}}\sqrt{g_{\delta}}f_{\alpha\beta\gamma\delta} = \varepsilon\sqrt{g_{\varkappa}}\sqrt{g_{\lambda}}\sqrt{g_{\mu}}\sqrt{g_{\nu}}f_{\varkappa\lambda\mu\nu}\]
bringen, wo \(\varepsilon = +1\) oder \(-1\) ist, je nachdem \(\alpha\beta\gamma\delta\varkappa\lambda\mu\nu\) (oder \(\varkappa\lambda\mu\nu\alpha\beta\gamma\delta\)) eine gerade oder ungerade Permutation der acht Indices 0, 1, \(\ldots\) 7 ist.

Bei Anwendung dieser Bezeichnungen kann man die oben entwickelten Formeln durch die drei folgenden ersetzen:\FA{q-F32-5-18}
\[g_{\alpha}[\alpha\beta, \alpha\gamma, \alpha\delta] = g_0f_{\alpha\beta\gamma\delta}, \tag{18.}\]
\[\FA{q-F32-5-19}\mathopen{}g_0[\beta\gamma, \gamma\alpha, \alpha\beta] = g_{\alpha}g_{\beta}g_{\gamma}\sideset{}{'}\prod\limits_{\lambda}(f_{\alpha\beta\gamma\lambda}), \tag{19.}\]
\[g_0[\alpha\beta, \varkappa\lambda, \varkappa\mu] = -g_{\varkappa}g_{\lambda}g_{\mu}f_{\varkappa\lambda\alpha\beta}f_{\varkappa\mu\alpha\beta}f_{\varkappa\lambda\mu\varrho}f_{\varkappa\lambda\mu\sigma}f_{\varkappa\lambda\mu\tau}. \tag{20.}\]
Dabei ist zu bemerken, dass
\[g_0 = \prod\limits_{\lambda}{}_0^7\sqrt{g_{\lambda}}\]
ist.

\Head{\SecMark{F32-s6}{§ 6. Die Determinante dreier syzygetischen Doppeltangenten}§ 6.}
\Head{Die Determinante dreier syzygetischen Doppeltangenten.}
Ich wende mich nun zu dem Falle, wo die betrachteten drei Doppeltangenten syzygetisch sind. Aus der Identität
\[[12, 23, 3][12, 4, 5] = [12, 23, 4][12, 3, 5] - [12, 23, 5][12, 3, 4]\]
erhält man\NFolio{F32}{295}
\[[12, 23, 3] = g_3g_4g_5g_6g_7f_{123}(-f_{423}f_{467}f_{537}f_{563} + f_{567}f_{523}f_{463}f_{437}).\]
Da
\[g_1 = -f_{423}f_{467}f_{527}f_{563} + f_{567}f_{523}f_{463}f_{427}\]
ist, so ist der Ausdruck in der Klammer gleich
\[\frac{\partial g_1}{\partial a'_2}a'_3 + \frac{\partial g_1}{\partial a''_2}a''_3 + \frac{\partial g_1}{\partial a'''_2}a'''_3,\]
wofür ich zur Abkürzung \(\left(\frac{\partial g_1}{\partial a_2}a_3\right)\) schreiben will. Demnach ist
\[[12, 23, 3] = g_3g_4g_5g_6g_7f_{123}\left(\frac{\partial g_1}{\partial a_2}a_3\right). \tag{1.}\]
Zwischen den hier auftretenden Verbindungen der Ableitungen der Ausdrücke \(g_{\lambda}\) besteht eine bemerkenswerthe Relation. Aus der Gleichung \Go{de-q-F32-2-1}{(1.)} \Go{de-F32-s2}{§ 2} folgt
\[\sum\limits_{\lambda}\left(a_{\alpha}\frac{\partial g_{\lambda}}{\partial a_{\beta}}\right)f_2(a_{\lambda}) + g_{\beta}\left(a_{\alpha}\frac{\partial f_2(a_{\beta})}{\partial a_{\beta}}\right) = 0.\]
Multiplicirt man diese Gleichung mit \(g_{\alpha}\), vertauscht dann \(\alpha\) und \(\beta\) und zieht die neue Gleichung von der ursprünglichen ab, so erhält man
\[\sum\limits_{\lambda}\left(g_{\alpha}\left(a_{\alpha}\frac{\partial g_{\lambda}}{\partial a_{\beta}}\right) - g_{\beta}\left(a_{\beta}\frac{\partial g_{\lambda}}{\partial a_{\alpha}}\right)\right)f_2(a_{\lambda}) = 0.\]
Da aber durch die Gleichung \Go{de-q-F32-2-1}{(1.)} \Go{de-F32-s2}{§ 2} die Verhältnisse der Grössen \(g_{\lambda}\) vollständig bestimmt sind, so hat folglich der Quotient
\[\frac{1}{g_{\lambda}}\left(g_{\alpha}\left(a_{\alpha}\frac{\partial g_{\lambda}}{\partial a_{\beta}}\right) - g_{\beta}\left(a_{\beta}\frac{\partial g_{\lambda}}{\partial a_{\alpha}}\right)\right)\]
für alle Werthe von \(\lambda\) denselben Werth. Setzt man \(\lambda = \alpha,\penalty300  \beta,\penalty300  \gamma\), so erhält man
\[\frac{1}{g_{\gamma}}\left(g_{\alpha}\left(a_{\alpha}\frac{\partial g_{\gamma}}{\partial a_{\beta}}\right) - g_{\beta}\left(a_{\beta}\frac{\partial g_{\gamma}}{\partial a_{\alpha}}\right)\right) = \left(a_{\alpha}\frac{\partial g_{\alpha}}{\partial a_{\beta}}\right) = -\left(a_{\beta}\frac{\partial g_{\beta}}{\partial a_{\alpha}}\right). \tag{2.}\]
Ferner ist
\[[12, 23, 34][12, 4, 45] = [12, 23, 4][12, 34, 45] - [12, 23, 45][12, 34, 4],\]
und daher
\[[12, 23, 34] = -g_1g_4g^2_5g^2_6g^2_7f_{567}(f_{125}f_{346}f_{167}f_{457} - f_{126}f_{345}f_{467}f_{157}). \tag{3.}\]
Ebenso folgt aus der Identität
\[[3, 2, 12][3, 4, 5] = [3, 2, 4][3, 12, 5] - [3, 2, 5][3, 12, 4]\]
die Gleichung
\[[12, 2, 3] = -g_3f_{123}(g_4f_{436}f_{437}f_{412}f_{523} + g_5f_{536}f_{537}f_{512}f_{423}), \tag{4.}\] \NFolio{F32}{296}und aus der Identität
\[[12, 34, 56][12, 1, 2] = [12, 34, 1][12, 56, 2] - [12, 34, 2][12, 56, 1]\]
die Gleichung
\[[12, 34, 56] = -g_1g_2g_3g_4g_5g_6g^2_7f_{127}f_{347}f_{567}(f_{134}f_{256} - f_{234}f_{156}), \tag{5.}\]
wobei zu bemerken ist, dass
\[\begin{gathered} f_{134}f_{256} - f_{234}f_{156} = f_{356}f_{412} - f_{456}f_{312} = f_{512}f_{634} - f_{612}f_{534} \\ = \begin{vmatrix} a''_1a'''_2 - a'''_1a''_2 & a''_3a'''_4 - a'''_3a''_4 & a''_5a'''_6 - a'''_5a''_6 \\ a'''_1a'_2 - a'_1a'''_2 & a'''_3a'_4 - a'_3a'''_4 & a'''_5a'_6 - a'_5a'''_6 \\ a'_1a''_2 - a''_1a'_2 & a'_3a''_4 - a''_3a'_4 & a'_5a''_6 - a''_5a'_6 \end{vmatrix}. \end{gathered}\]
Endlich ist
\[[12, 34, 5][12, 16, 26] = [12, 34, 16][12, 5, 26] - [12, 34, 26][12, 5, 16],\]
und daher
\[[12, 34, 5] = \varepsilon \ldotp g^2_5g_6g_7f_{125}f_{345}f_{567}(g_1f_{156}f_{157} + g_2f_{256}f_{257}). \tag{6.}\]

\Head{\SecMark{F32-s7}{§ 7. Das Gewebe von Flächen zweiter Klasse}§ 7.}
\Head{Das Gewebe von Flächen zweiter Klasse.}
Die drei unabhängigen linearen Gleichungen
\[\sum\limits_{\lambda}{}_1^7 g_{\lambda}a^{(\mu)}_{\lambda}u_{\lambda} = 0 \qquad (\mu = 1, 2, 3)\]
zwischen den sieben Unbekannten \(u_1\), \(\ldots\) \(u_7\) haben vier unabhängige Lösungen. Zufolge der Formel \Go{de-q-F32-2-1}{(1.)} \Go{de-F32-s2}{§ 2} sind
\[u_1 = a^{(\nu)}_1, \quad \ldots \quad u_7 = a^{(\nu)}_7 \qquad (\nu = 1, 2, 3)\]
drei derselben. Jene Gleichungen haben daher noch eine vierte von diesen unabhängige Lösung. Eine solche sei
\[u_1 = a^{(0)}_1, \quad \ldots \quad u_7 = a^{(0)}_7.\]
Dann ist \(\sum g_{\lambda}a^{(0)2}_{\lambda}\) von Null verschieden. Denn sonst hätten die vier unabhängigen Gleichungen
\[\sum\limits_{\lambda}{}_1^7 g_{\lambda}a^{(\mu)}_{\lambda}u_{\lambda} = 0 \qquad (\mu = 0, 1, 2, 3)\]
vier unabhängige Lösungen \(u_{\lambda} = a^{(\nu)}_{\lambda}\) (\(\nu = 0,\penalty300  1,\penalty300  2,\penalty300  3\)), was nicht möglich ist. Die Grössen \(a^{(0)}_{\lambda}\) kann man durch \(\sum\limits_{\nu}{}_0^3 k^{(\nu)}a^{(\nu)}_{\lambda}\) ersetzen, wo \(k\), \(k'\), \(k''\), \(k'''\) willkürliche Constanten sind, unter denen \(k\) von Null verschieden ist. Ueber \(k^2\) verfüge ich so, dass
\[\sum\limits_{\lambda}{}_1^7 g_{\lambda}a^{(0)2}_{\lambda} = -g_0\] \NFolio{F32}{297}wird. Setzt man noch\FA{q-F32-7-1}
\[a'_0 = a''_0 = a'''_0 = 0, \quad a^{(0)}_0 = 1, \tag{1.}\]
so ist dann\FA{q-F32-7-2}
\[\sum\limits_{\lambda}{}_0^7 g_{\lambda}a^{(\mu)}_{\lambda}a^{(\nu)}_{\lambda} = 0 \qquad (\mu, \nu = 0, 1, 2, 3). \tag{2.}\]
Da bisher nur \(k^2\) bestimmt ist, so kann man noch (abgesehen von der unbeschränkten Wahl der Constanten \(k'\), \(k''\), \(k'''\)) über das gemeinsame Vorzeichen der sieben Grössen \(a^{(0)}_1\), \(\ldots\) \(a^{(0)}_7\) beliebig verfügen.

Die vier unabhängigen Gleichungen\FA{q-F32-7-3}
\[\sum\limits_{\lambda}{}_0^7 g_{\lambda}a^{(\mu)}_{\lambda}u_{\lambda} = 0 \qquad (\mu = 0, 1, 2, 3) \tag{3.}\]
zwischen den acht Unbekannten \(u_0\), \(u_1\), \(\ldots\) \(u_7\) haben die vier unabhängigen Lösungen\FA{q-F32-7-4}
\[u_0 = a^{(\nu)}_0, \ldots u_7 = a^{(\nu)}_7 \qquad (\nu = 0, 1, 2, 3). \tag{4.}\]
Daher verhalten sich die aus den Coefficienten der Gleichungen gebildeten Determinanten vierten Grades, wie die complementären Determinanten vierten Grades aus den Elementen der Lösungen. Setzt man also
\[f_{\alpha\beta\gamma\delta} = (a_{\alpha}, a_{\beta}, a_{\gamma}, a_{\delta}),\]
so ist, wenn \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\) eine eigentliche Permutation der Indices 0, 1, \(\ldots\) 7 ist,\FA{q-F32-7-5}
\[g_0f_{\varkappa\lambda\mu\nu} = \varepsilon g_{\alpha}g_{\beta}g_{\gamma}g_{\delta}f_{\alpha\beta\gamma\delta}, \tag{5.}\]
wo \(\varepsilon\) für alle (eigentlichen) Permutationen denselben Werth hat. Daher ist auch
\[g_0f_{\alpha\beta\gamma\delta} = \varepsilon g_{\varkappa}g_{\lambda}g_{\mu}g_{\nu}f_{\varkappa\lambda\mu\nu},\]
und mithin, da \(g^2_0 = \prod\limits_{\lambda}{}_0^7(g_{\lambda})\) ist, \(\varepsilon^2 = 1\). Da \(\varepsilon\) zugleich mit \(k\) das Zeichen wechselt, so kann man \(k\) so wählen, dass \(\varepsilon = +1\) wird. Nach Gleichung \Go{de-q-F32-7-1}{(1.)} ist \(f_{0\alpha\beta\gamma} = f_{\alpha\beta\gamma}\) und folglich ist
\[f_{\alpha\beta\gamma\delta} = \varepsilon g_{\varkappa}g_{\lambda}g_{\mu}f_{\varkappa\lambda\mu},\]
wo \(\varepsilon = +1\) oder \(-1\) ist, je nachdem \(\alpha\beta\gamma\delta\varkappa\lambda\mu\) eine eigentliche oder uneigentliche Permutation der Indices 1, 2, \(\ldots\) 7 ist.

Wählt man in der Formel \Go{de-q-F32-2-3}{(3.)} \Go{de-F32-s2}{§ 2} für \(f_3(u)\) das Product
\[(\sum y^{(\nu)}u^{(\nu)})L(x; a''u''' - a'''u'', \ldots),\]
wo \(x\) und \(y\) zwei beliebige Punkte sind und \(a\) eine beliebige Gerade ist, so verschwindet \(f_3(a_8)\) und \(f_3(a_9)\), weil \(L(x, y)\) als Function von \(y\) gleich \(y_8y_9\) ist, also Null ist, wenn man für \(y\) einen Punkt der Geraden \(a_8\) oder \(a_9\) nimmt. Der Formel \Go{de-q-F32-2-7}{(7.)} \Go{de-F32-s2}{§ 2} zufolge erhält man daher
\[\sum\limits_{\lambda}{}_1^7\frac{g_{\lambda}}{x_{\lambda}}y_{\lambda}L(x; a''a'''_{\lambda} - a'''a''_{\lambda}, \ldots) = 0.\] \NFolio{F32}{298}Setzt man \(a = a_{\varkappa}\), so folgt daraus nach \Go{de-q-F32-4-2}{(2.)} \Go{de-F32-s4}{§ 4}
\[\sum\limits_{\lambda}{}_1^7 g_{\lambda}x_{\varkappa\lambda}y_{\lambda} = 0.\]
Wegen der Relation \Go{de-q-F32-2-1}{(1.)} \Go{de-F32-s2}{§ 2} gilt diese Gleichung, in der \(x\) und \(y\) zwei willkürliche Punkte sind, auch für \(\varkappa = 0\). Sie zerfällt in die drei Gleichungen
\[\sum\limits_{\lambda}{}_1^7 g_{\lambda}x_{\varkappa\lambda}a^{(\nu)}_{\lambda} = 0 \qquad (\nu = 1, 2, 3).\]
Da \(f_{\lambda 567}\) eine lineare Function von \(a^{(0)}_{\lambda}\), \(a'_{\lambda}\), \(a''_{\lambda}\), \(a'''_{\lambda}\) ist, in der \(a^{(0)}_{\lambda}\) den Coefficienten \(f_{567}\) hat, so ist daher
\[\sum\limits_{\lambda}{}_1^7 g_{\lambda}x_{\varkappa\lambda}f_{\lambda 567} = f_{567}\sum\limits_{\lambda}{}_1^7 g_{\lambda}x_{\varkappa\lambda}a^{(0)}_{\lambda}.\]
Die linke Seite ist aber für \(\varkappa = 1\) gleich
\[g_1g_2g_3g_4(x_{12}f_{134} + x_{13}f_{142} + x_{14}f_{123})\]
oder nach \Go{de-q-F32-5-9}{(9.)} \Go{de-F32-s5}{§ 5} gleich \(-g_0f_{567}x_1\). Daher ist \(\sum\limits_{\lambda}{}_1^7 g_{\lambda}x_{1\lambda}a^{(0)}_{\lambda} = -g_0x_{10}\) und allgemein
\[\sum\limits_{\lambda}{}_0^7 g_{\lambda}x_{\varkappa\lambda}a^{(0)}_{\lambda} = 0.\]
Der Gleichung \Go{de-q-F32-7-1}{(1.)} zufolge ist also\FA{q-F32-7-6}
\[\sum\limits_{\lambda}{}_0^7 g_{\lambda}x_{\varkappa\lambda}a^{(\mu)}_{\lambda} = 0 \qquad (\mu = 0, 1, 2, 3). \tag{6.}\]
Die Grössen \(x_{\varkappa\lambda}\) genügen also den vier Gleichungen \Go{de-q-F32-7-3}{(3.)} und lassen sich daher aus den vier Lösungen \Go{de-q-F32-7-4}{(4.)} derselben linear zusammensetzen. Für jeden Index \(\varkappa\) giebt es demnach vier völlig bestimmte von \(\lambda\) unabhängige Grössen \(x^{(\nu)}_{\varkappa}\), welche den Gleichungen\FA{q-F32-7-7}
\[x_{\varkappa\lambda} = \sum\limits_{\nu}{}_0^3 x^{(\nu)}_{\varkappa}a^{(\nu)}_{\lambda} \qquad (\varkappa, \lambda = 0, 1, \ldots 7) \tag{7.}\]
genügen. Setzt man diese Ausdrücke in die Gleichungen \Go{de-q-F32-7-6}{(6.)}, nämlich \(\sum\limits_{\varkappa}g_{\varkappa}a^{(\mu)}_{\varkappa}x_{\varkappa\lambda} = 0\), ein, so erhält man
\[\sum\limits_{\nu}{}_0^3 a^{(\nu)}_{\lambda}(\sum\limits_{\varkappa}{}_0^7 g_{\varkappa}a^{(\mu)}_{\varkappa}x^{(\nu)}_{\varkappa}) = 0.\]
Da diese Gleichung für \(\lambda = 0,\penalty300  1,\penalty300  \ldots 7\) gilt, so ist
\[\sum\limits_{\varkappa}{}_0^7 g_{\varkappa}a^{(\mu)}_{\varkappa}x^{(\nu)}_{\varkappa} = 0 \qquad (\mu, \nu = 0, 1, 2, 3).\]
Daher lässt sich \(x^{(\nu)}_{\varkappa}\) aus den vier Lösungen \Go{de-q-F32-7-4}{(4.)} der Gleichungen \Go{de-q-F32-7-3}{(3.)} linear zusammensetzen\FA{q-F32-7-8}
\[x^{(\nu)}_{\varkappa} = \sum\limits_{\mu}{}_0^3 x^{\mu,\nu}a^{(\mu)}_{\varkappa}. \tag{8.}\]
Setzt man dies in die Gleichung \Go{de-q-F32-7-7}{(7.)} ein, so findet man\NFolio{F32}{299}\FA{q-F32-7-9}
\[x_{\varkappa\lambda} = \sum\limits_{\mu,\nu}{}_0^3 x^{\mu,\nu}a^{(\mu)}_{\varkappa}a^{(\nu)}_{\lambda}. \tag{9.}\]
Da die Grössen \(x^{\mu,\nu}\) völlig bestimmt sind, und da \(x_{\varkappa\lambda} = x_{\lambda\varkappa}\) ist, so ist auch
\[x^{\mu,\nu} = x^{\nu,\mu}.\]
Für \(\varkappa = 0\) folgt aus den Gleichungen \Go{de-q-F32-7-7}{(7.)}, dass \(x^{(\nu)}_0 = x^{(\nu)}\) ist, und daher aus den Gleichungen \Go{de-q-F32-7-8}{(8.)}, dass \(x^{0,\nu} = x^{\nu,0} = x^{(\nu)}\), \(x^{0,0} = 0\) ist. Ersetzt man, was gestattet ist, die Grössen \(a^{(0)}_{\lambda}\) durch \(a^{(0)}_{\lambda} + \sum\limits_{\nu}{}_1^3 k^{(\nu)}a^{(\nu)}_{\lambda}\), wo \(k'\), \(k''\), \(k'''\) willkürliche Constanten sind, so geht \(x^{\mu,\nu}\) in \(x^{\mu,\nu} - k^{(\mu)}x^{(\nu)} - k^{(\nu)}x^{(\mu)}\) (\(\mu,\penalty300  \nu = 1,\penalty300  2,\penalty300  3\)) über, während \(x^{0,\nu}(= x^{(\nu)})\) ungeändert bleibt. Aus den Formeln \Go{de-q-F32-7-2}{(2.)} und \Go{de-q-F32-7-9}{(9.)} ergiebt sich die Gleichung\FA{q-F32-7-10}
\[\sum\limits_{\lambda}{}_0^7 g_{\lambda}x_{\alpha\lambda}y_{\beta\lambda} = 0 \qquad (\alpha, \beta = 0, 1, \ldots 7) \tag{10.}\]
und speciell
\[\sum\limits_{\lambda}{}_0^7 g_{\lambda}x_{\alpha\lambda}x_{\beta\lambda} = 0. \tag{11.}\]
Auf diese Identitäten bin ich ursprünglich durch Untersuchungen über die Thetafunctionen von drei Variabeln geführt worden. Die Thetarelationen (zweiten Grades), aus denen sie hervorgehen, sind in den bisherigen Darstellungen jener Theorie noch nicht enthalten.

Sind \(u^{(0)}\), \(u'\), \(u''\), \(u'''\) und \(v^{(0)}\), \(v'\), \(v''\), \(v'''\) unbestimmte Grössen, und setzt man
\[\sum\limits_{\mu,\nu}{}_0^3 x^{\mu,\nu}u^{(\mu)}u^{(\nu)} = G(x, u), \quad \sum\limits_{\mu,\nu}x^{\mu,\nu}u^{(\mu)}v^{(\nu)} = G(x; u, v),\]
so ist\FA{q-F32-7-12}
\[x_{\varkappa\lambda} = G(x; a_{\varkappa}, a_{\lambda}). \tag{12.}\]
Da \(x_{\lambda\lambda} = 0\) ist, so ist \(G(x, a_{\lambda}) = 0\). Durch diese Bedingungen, verbunden mit den Gleichungen \(x^{0,\nu} = x^{(\nu)}\), ist aber die Function \(G(x, u)\) vollständig bestimmt. Sind \(r_1\), \(\ldots\) \(r_7\) unbestimmte Grössen, so ist
\[\begin{gathered} \begin{vmatrix} u'^2 & u''^2 & u'''^2 & u''u''' & u'''u' & u'u'' & u^0(u'x' + u''x'' + u'''x''') & 0 \\ a'^2_1 & a''^2_1 & a'''^2_1 & a''_1a'''_1 & a'''_1a'_1 & a'_1a''_1 & a^{(0)}_1x_1 & r_1 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a'^2_7 & a''^2_7 & a'''^2_7 & a''_7a'''_7 & a'''_7a'_7 & a'_7a''_7 & a^{(0)}_7x_7 & r_7 \end{vmatrix} \\ = \frac{1}{2}(g_1r_1 + \cdots + g_7r_7)G(x, u). \end{gathered}\text{\Sic{f283}}\]
Betrachtet man \(a^{(0)}_{\lambda}\), \(a'_{\lambda}\), \(a''_{\lambda}\), \(a'''_{\lambda}\) als die Coordinaten einer Ebene \(E_{\lambda}\), so sind den Formeln \Go{de-q-F32-7-2}{(2.)} zufolge die acht Ebenen \(E_{\lambda}\) die gemeinsamen Berührungsebenen aller Flächen zweiter Klasse eines Gewebes, und \(G(x, u) = 0\) ist die Gleichung derjenigen Fläche des Gewebes, welche die Ebene \(E_0\) im Punkte \(x'\), \(x''\), \(x'''\) berührt. Die Formel\Fn{Diese bemerkenswerthe Darstellung der Doppeltangenten findet sich schon bei \emph{Hesse} l. c. S. 298, Formel (46.).} \Go{de-q-F32-7-12}{(12.)} enthält den Satz III \Go{de-F32-s1}{§ 1}.

\NFolio{F32}{300}Bewegen sich \(\mu\) und \(\nu\) von 0 bis 3, so ist nach Formel \Go{de-q-F32-7-9}{(9.)} die Determinante vierten Grades \(|x_{\mu\nu}| = |x^{\mu,\nu}||a^{(\nu)}_{\mu}|^2\), oder weil \(|a^{(\nu)}_{\mu}| = f_{123}\) und nach \Go{de-q-F32-4-6}{(6.)} \Go{de-F32-s4}{§ 4} \(|x_{\mu\nu}| = f^2_{123}F(x)\) ist,
\[|x^{\mu,\nu}| = F(x). \tag{13.}\]
Aus der Formel \Go{de-q-F32-7-12}{(12.)} folgt daher, dass, wenn \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) vier verschiedene Indices von 0 bis 7 sind, und ebenso \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\), die Determinante\FA{q-F32-7-14}
\[\begin{vmatrix} x_{\alpha\varkappa} & x_{\alpha\lambda} & x_{\alpha\mu} & x_{\alpha\nu} \\ x_{\beta\varkappa} & x_{\beta\lambda} & x_{\beta\mu} & x_{\beta\nu} \\ x_{\gamma\varkappa} & x_{\gamma\lambda} & x_{\gamma\mu} & x_{\gamma\nu} \\ x_{\delta\varkappa} & x_{\delta\lambda} & x_{\delta\mu} & x_{\delta\nu} \end{vmatrix} = f_{\alpha\beta\gamma\delta}f_{\varkappa\lambda\mu\nu}F(x) \tag{14.}\]
ist. Daraus ergiebt sich, dass der Rang des Systems
\[x_{\alpha\beta} \qquad (\alpha, \beta = 0, 1, \ldots 7), \tag{15.}\]
wenn \(x\) nicht auf der Curve \(F(x) = 0\) liegt, gleich vier ist, wenn \(x\) aber ein Punkt der Curve ist, gleich drei. Setzt man \((u,\penalty300  a_{\alpha},\penalty300  a_{\beta},\penalty300  a_{\gamma}) = u_{\alpha\beta\gamma}\), so ist
\[f_{\alpha\beta\gamma\delta}u^{(\nu)} = a^{(\nu)}_{\alpha}u_{\beta\gamma\delta} - a^{(\nu)}_{\beta}u_{\alpha\gamma\delta} + a^{(\nu)}_{\gamma}u_{\alpha\beta\delta} - a^{(\nu)}_{\delta}u_{\alpha\beta\gamma} \qquad (\nu = 0, 1, 2, 3),\]
und daher folgt aus \Go{de-q-F32-7-12}{(12.)}
\[f_{\alpha\beta\gamma\delta}f_{\varkappa\lambda\mu\nu}G(x; u, v) = x_{\alpha\varkappa}u_{\beta\gamma\delta}v_{\lambda\mu\nu} - x_{\alpha\lambda}u_{\beta\gamma\delta}v_{\varkappa\mu\nu} + \cdots + x_{\delta\nu}u_{\alpha\beta\gamma}v_{\varkappa\lambda\mu}. \tag{16.}\]
z. B. ist, wenn \((u,\penalty300  a_{\alpha},\penalty300  a_{\beta}) = u_{\alpha\beta} = -u_{0\alpha\beta}\) ist,
\[\left\{ \begin{aligned} f^2_{\alpha\beta\gamma}G(x, u) = &\ u_{\alpha\beta\gamma}(x_{\alpha}u_{\beta\gamma} + x_{\beta}u_{\gamma\alpha} + x_{\gamma}u_{\alpha\beta}) \\ &+ x_{\beta\gamma}u_{\gamma\alpha}u_{\alpha\beta} + x_{\gamma\alpha}u_{\alpha\beta}u_{\beta\gamma} + x_{\alpha\beta}u_{\beta\gamma}u_{\gamma\alpha}. \end{aligned} \right. \tag{17.}\]
Setzt man
\[\eta_{\lambda} = a^{(0)}_{\lambda}y^{(0)} + a'_{\lambda}y' + a''_{\lambda}y'' + a'''_{\lambda}y''', \quad \eta_0 = y^{(0)},\]
und ferner\FA{q-F32-7-18}
\[ = -2H(x, y), \tag{18.}\]
so ergiebt sich durch Multiplication dieser Determinante mit der Determinante
\[%
 = f_{\alpha\beta\gamma\delta}\] \NFolio{F32}{301}und der Determinante \(f_{\varkappa\lambda\mu\nu}\) die Gleichung
\[%
 = -2f_{\alpha\beta\gamma\delta}f_{\varkappa\lambda\mu\nu}H(x, y). \tag{19.}\]
Setzt man \(\alpha = \varkappa\), \(\beta = \lambda\), \(\gamma = \mu\), \(\delta = \nu\) und dann \(\eta_{\alpha} = \eta_{\beta} = \eta_{\gamma} = 0\), so erkennt man, dass für\FA{q-F32-7-20s}
\[y^{(0)} = %
 \quad \text{u. s. w.} \tag{20*.}\]
die Function \(H(x, y)\) den Werth\FA{q-F32-7-20}
\[H(x, y) = x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta} \tag{20.}\]
hat. Setzt man also \(y^{(0)} = 0\), so wird \(H(x, y)\) eine quadratische Function von \(y'\), \(y''\), \(y'''\), die für \(y_{\alpha} = y_{\beta} = 0\) gleich \(x_{\alpha}x_{\beta}x_{\alpha\beta}\) wird und daher mit \(L(x, y)\) identisch sein muss. In der That erhält man durch Entwicklung der Determinante
\[%
 = -2f^2_{\alpha\beta\gamma}L(x, y) \tag{21.}\]
die Darstellung \Go{de-q-F32-4-5}{(5.)} \Go{de-F32-s4}{§ 4}.

Setzt man in der Gleichung \Go{de-q-F32-7-18}{(18.)} \(y^{(0)} = 0\), so findet man
\[%
 = -2L(x, y) \tag{22.}\]
oder\FA{q-F32-7-23}
\[-2L(x, y) = x^{1,1}(x''y''' - x'''y'')^2 + 2x^{(1,2)}(x''y''' - x'''y'')(x'''y' - x'y''') + \cdots.\text{\Sic{f284}} \tag{23.}\]
Ich habe schon oben bemerkt, dass man \(L(x, y)\) als ganze Function zweiten \NFolio{F32}{302}Grades der Determinanten \(x''y''' - x'''y''\), \(x'''y' - x'y'''\), \(x'y'' - x''y'\) darstellen kann, deren Coefficienten lineare Functionen von \(x\) sind. Dieselben sind nicht vollständig bestimmt, sondern es kann, ohne dass der Ausdruck sich ändert, \(x^{\mu,\nu}\) durch \(x^{\mu,\nu} - k^{(\mu)}x^{(\nu)} - k^{(\nu)}x^{(\mu)}\) ersetzt werden. In derselben Weise ändern sich aber die Ausdrücke \(x^{\mu,\nu}\), wenn statt der sieben Grössen \(a^{(0)}_{\lambda}\) eine andere Lösung der Gleichungen, durch die sie in \Go{de-F32-s7}{§ 7} definirt sind, gewählt wird. Wenn man daher \(L(x, y)\) in irgend einer Art auf die Form \Go{de-q-F32-7-23}{(23.)} bringt, so erhält man immer passende Ausdrücke für die Functionen \(x^{\mu,\nu}\).

Zum Schluss dieses Abschnitts will ich noch zeigen, wie man aus den Formeln \Go{de-q-F32-3-16}{(16.)} \Go{de-F32-s3}{§ 3} und \Go{de-q-F32-7-2}{(2.)} eine symmetrische Darstellung der Function \(F(x)\) erhalten kann. Bedient man sich der Bezeichnung \Go{de-q-F32-3-2}{(2.)} \Go{de-F32-s3}{§ 3}, so ist
\[(\prod\limits_{\lambda}{}_1^7(x_{\lambda}))\sum\limits_{\varkappa,\lambda}{}_1^7 f_{\varkappa\lambda}g_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}y_{\varkappa\lambda}}{x_{\varkappa}x_{\lambda}} = M\]
eine ganze Function fünften Grades von \(x\), die durch \(f(x)g(x)\) theilbar ist. Denn multiplicirt man sie mit \((x,\penalty300  z,\penalty300  t)\), so erhält man, wie in \Go{de-F32-s3}{§ 3},
\[\begin{aligned} \frac{(x, z, t)M}{\prod(x_{\lambda})} = f(x)&\sum\limits_{\varkappa,\lambda}(z_{\varkappa}t_{\lambda} - z_{\lambda}t_{\varkappa})\frac{g_{\varkappa\lambda}g_{\varkappa}g_{\lambda}y_{\varkappa\lambda}}{x_{\varkappa}x_{\lambda}} \\ + &\sum\limits_{\lambda}\frac{g_{\lambda}}{x_{\lambda}}(z_{\lambda}f(t) - t_{\lambda}f(z))(\sum\limits_{\varkappa}g_{\varkappa}g_{\varkappa\lambda}y_{\varkappa\lambda}) \\ + &\sum\limits_{\varkappa}\frac{g_{\varkappa}}{x_{\varkappa}}(t_{\varkappa}f(z) - z_{\varkappa}f(t))(\sum\limits_{\lambda}g_{\lambda}g_{\varkappa\lambda}y_{\varkappa\lambda}). \end{aligned}\]

Nun ist aber
\[\sum\limits_{\lambda}g_{\lambda}g_{\varkappa\lambda}y_{\varkappa\lambda} = \sum\limits_{\lambda}{}_1^7 g_{\lambda}g_{\varkappa\lambda}G(y, a_{\varkappa}, a_{\lambda}).\]
In jedem Gliede dieser Summe ist \(g_{\lambda}\) mit einer Function zweiten Grades von \(a^{(0)}_{\lambda}\), \(a'_{\lambda}\), \(a''_{\lambda}\), \(a'''_{\lambda}\) multiplicirt, in welcher \(a^{(0)2}_{\lambda}\) nicht vorkommt, und daher verschwindet sie den Gleichungen \Go{de-q-F32-7-2}{(2.)} zufolge. Mithin ist \(M\) durch \(f(x)\) theilbar, und daraus schliesst man, wie in \Go{de-F32-s3}{§ 3}, dass
\[\sum\limits_{\varkappa,\lambda}h_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}y_{\varkappa\lambda}}{x_{\varkappa}x_{\lambda}} = -\frac{2M(x, y)h(x)}{\prod(x_{\lambda})}\]
ist, wo \(M(x, y)\) eine ganze Function dritten Grades von \(x\) und ersten Grades von \(y\) ist. Für \(y = x\) geht dieselbe in eine Function vierten Grades von \(x\) über, die, wie ihre Darstellung zeigt, für \(x_{\alpha} = x_{\beta} = 0\) den Werth \([\alpha,\penalty300  \beta,\penalty300  \alpha\beta]^2\) hat und daher nach \Go{de-F32-s3}{§ 3} mit \(F(x)\) identisch sein muss. Folglich ist
\[\sum\limits_{\varkappa,\lambda}{}_1^7 h_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}x_{\varkappa\lambda}}{x_{\varkappa}x_{\lambda}} = -\frac{2F(x)h(x)}{\prod(x_{\lambda})}. \tag{24.}\]

\NFolio{F32}{303}\Head{\SecMark{F32-s8}{§ 8. Die Wurzelfunctionen zweiter und dritter Ordnung}§ 8.}
\Head{Die Wurzelfunctionen zweiter und dritter Ordnung.}
Sind \(a_{\alpha\beta} = a_{\beta\alpha}\) (\(\alpha,\penalty300  \beta = 1,\penalty300  2,\penalty300  \ldots n\)) irgend welche Grössen, die ein symmetrisches System vom Range drei bilden, und sind \(u_1\), \(\ldots\) \(u_n\) Variabeln, so kann man die quadratische Form \(\sum a_{\alpha\beta}u_{\alpha}u_{\beta}\) durch lineare Substitutionen in \(2pq - 2r^2\) transformiren, wo \(p\), \(q\), \(r\) lineare Functionen von \(u_1\), \(\ldots\) \(u_n\) sind, etwa
\[p = \sum p^2_{\lambda}u_{\lambda}, \quad q = \sum q^2_{\lambda}u_{\lambda}, \quad r = \sum r_{\lambda}u_{\lambda}.\]
Demnach ist \(a_{\alpha\beta} = p^2_{\alpha}q^2_{\beta} + p^2_{\beta}q^2_{\alpha} - 2r_{\alpha}r_{\beta}\). Nimmt man nun weiter an, dass \(a_{\alpha\alpha} = 0\) ist, so ist \(p^2_{\alpha}q^2_{\alpha} = r^2_{\alpha}\). Wählt man die Vorzeichen der \(n\) Grössen \(p_{\alpha}\) beliebig, so kann man daher die der Grössen \(q_{\alpha}\) so wählen, dass \(r_{\alpha} = p_{\alpha}q_{\alpha}\) wird. Man kann also \(2n\) Grössen \(p_{\alpha}\), \(q_{\alpha}\) so bestimmen, dass
\[a_{\alpha\beta} = (p_{\alpha}q_{\beta} - p_{\beta}q_{\alpha})^2\]
wird. Setzt man nun \(\sqrt{a_{\alpha\beta}} = p_{\alpha}q_{\beta} - p_{\beta}q_{\alpha}\), so ist \(\sqrt{a_{\beta\alpha}} = -\sqrt{a_{\alpha\beta}}\) und in dem alternirenden System \(\sqrt{a_{\alpha\beta}}\) verschwinden alle Determinanten dritten Grades.

Ist \(x\), wie im Folgenden vorausgesetzt wird, ein Punkt auf der Curve \(F(x) = 0\), so verschwinden nach \Go{de-F32-s7}{§ 7} in dem System
\[x_{\alpha\beta} \qquad (\alpha, \beta = 0, 1, \ldots 7)\]
alle Determinanten vierten Grades und der Rang dieses Systems ist gleich drei. Daher kann man die Vorzeichen der Wurzeln\FA{q-F32-8-1}
\[\sqrt{x_{\alpha\beta}} \qquad (\alpha, \beta = 0, 1, \ldots 7) \tag{1.}\]
so wählen, dass ihr System alternirend und vom Range zwei wird, dass also zwischen diesen Wurzeln die Relationen
\[\sqrt{x_{\beta\alpha}} = -\sqrt{x_{\alpha\beta}}, \quad \sqrt{x_{\alpha\beta}}\sqrt{x_{\gamma\delta}} + \sqrt{x_{\alpha\gamma}}\sqrt{x_{\delta\beta}} + \sqrt{x_{\alpha\delta}}\sqrt{x_{\beta\gamma}} = 0 \tag{2.}\]
bestehen. Diese Gleichungen, durch welche der Zusammenhang zwischen den Wurzeln gegeben ist, bleiben ungeändert, wenn man in einer Zeile und der entsprechenden Colonne des Systems \Go{de-q-F32-8-1}{(1.)} die Vorzeichen umkehrt, oder wenn man allen Elementen desselben das entgegengesetzte Vorzeichen ertheilt. Daher können die Vorzeichen der Wurzeln \(\sqrt{x_{01}}\), \(\ldots\) \(\sqrt{x_{07}}\) und \(\sqrt{x_{12}}\) beliebig angenommen werden. Dadurch sind aber alle anderen Vorzeichen bestimmt zufolge den Formeln\FA{q-F32-8-3}
\[x_{12}x_{\beta} + x_{1\beta}x_2 - x_{2\beta}x_1 = 2\sqrt{x_{02}}\sqrt{x_{12}}\sqrt{x_{0\beta}}\sqrt{x_{1\beta}}, \quad \sqrt{x_{01}}\sqrt{x_{\alpha\beta}} = \sqrt{x_{0\alpha}}\sqrt{x_{1\beta}} - \sqrt{x_{0\beta}}\sqrt{x_{1\alpha}}. \tag{3.}\]

Nach den obigen Entwicklungen kann man 16 Grössen \(p_{\alpha}\), \(p'_{\alpha}\) so bestimmen, \NFolio{F32}{304}dass
\[\sqrt{x_{\alpha\beta}} = p_{\alpha}p'_{\beta} - p_{\beta}p'_{\alpha} \tag{4.}\]
wird. Man kann z. B.
\[p_{\alpha} = \frac{\sqrt{x_{0\alpha}}}{\sqrt{x_{01}}}, \quad p'_{\alpha} = \sqrt{x_{1\alpha}}\]
setzen, wo \(\sqrt{x_{1\alpha}}\) durch die Gleichung \Go{de-q-F32-8-3}{(3.)} definirt ist.

Ist \(y\) ebenfalls ein Punkt auf der Curve vierter Ordnung, und bestimmt man die Grössen \(q_{\alpha}\), \(q'_{\alpha}\) so, dass \(\sqrt{y_{\alpha\beta}} = q_{\alpha}q'_{\beta} - q_{\beta}q'_{\alpha}\) wird, so ist nach Gleichung \Go{de-q-F32-7-10}{(10.)} \Go{de-F32-s7}{§ 7}
\[\sum\limits_{\lambda}{}_0^7 g_{\lambda}(p_{\alpha}p'_{\lambda} - p_{\lambda}p'_{\alpha})^2(q_{\beta}q'_{\lambda} - q_{\lambda}q'_{\beta})^2 = 0.\]
Da diese Gleichung für alle Werthepaare \(\alpha,\penalty300  \beta = 0,\penalty300  1,\penalty300  \ldots 7\) besteht, so muss auch, wenn \(f(p,\penalty300  p'; q,\penalty300  q')\) eine beliebige homogene quadratische Function von \(p\), \(p'\) einerseits und von \(q\), \(q'\) andererseits ist,\FA{q-F32-8-5}
\[\sum g_{\lambda}f(p_{\lambda}, p'_{\lambda}; q_{\lambda}, q'_{\lambda}) = 0 \tag{5.}\]
sein, und folglich für jede homogene Function vierten Grades
\[\sum g_{\lambda}f_4(p_{\lambda}, q_{\lambda}) = 0.\text{\Sic{f285}} \tag{6.}\]
Nimmt man
\[f(p, p'; q, q') = (p_{\alpha}p' - pp'_{\alpha})(p_{\beta}p' - pp'_{\beta})(q_{\gamma}q' - qq'_{\gamma})(q_{\delta}q' - qq'_{\delta}),\]
wo \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) irgend vier gleiche oder verschiedene der Indices 0, 1, \(\ldots\) 7 sind, so erhält man\FA{q-F32-8-7}
\[\sum\limits_{\lambda}g_{\lambda}\sqrt{x_{\alpha\lambda}}\sqrt{x_{\beta\lambda}}\sqrt{y_{\gamma\lambda}}\sqrt{y_{\delta\lambda}} = 0. \tag{7.}\]
Diese Formel kann man als eine Verallgemeinerung der Gleichung \Go{de-q-F32-7-10}{(10.)} \Go{de-F32-s7}{§ 7} ansehen. Ist nämlich \(\alpha = \beta\) und \(\gamma = \delta\), so geht sie in \(\sum g_{\lambda}x_{\alpha\lambda}y_{\gamma\lambda} = 0\) über, und diese Gleichung muss in Bezug auf \(x\) (und ebenso auf \(y\)) eine identische sein, weil sie für alle Punkte der Curve \(F(x) = 0\) gilt und nur vom ersten Grade ist.

Sind die Indices \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) verschieden, so besteht die Summe \Go{de-q-F32-8-7}{(7.)} nur aus vier Gliedern. Setzt man für \(y\) einen Berührungspunkt der Doppeltangente \(y_{\gamma\varepsilon} = 0\), so erkennt man, dass zwischen je drei der Producte
\[\sqrt{x_{\alpha\lambda}}\sqrt{x_{\beta\lambda}},\]
wo \(\lambda\) die sechs von \(\alpha\) und \(\beta\) verschiedenen der Indices 0, 1, \(\ldots\) 7 durchläuft, eine lineare Gleichung besteht. Diese Gleichungen kann man auf folgendem Wege erhalten: Nach Formel \Go{de-q-F32-7-6}{(6.)} \Go{de-F32-s7}{§ 7} ist
\[\sum\limits_{\lambda}g_{\lambda}a^{(\nu)}_{\lambda}x_{\alpha\lambda} = 0 \qquad (\nu = 0, 1, 2, 3),\] \NFolio{F32}{305}also
\[\sum\limits_{\lambda}g_{\lambda}a^{(\nu)}_{\lambda}(p_{\alpha}p'_{\lambda} - p_{\lambda}p'_{\alpha})^2 = 0\]
und daher, wenn \(f_2(p, p')\) eine beliebige quadratische Function ist,
\[\sum\limits_{\lambda}g_{\lambda}a^{(\nu)}_{\lambda}f_2(p_{\lambda}, p'_{\lambda}) = 0.\]
Mithin ist\FA{q-F32-8-8}
\[\sum\limits_{\lambda}g_{\lambda}a^{(\nu)}_{\lambda}\sqrt{x_{\alpha\lambda}}\sqrt{x_{\beta\lambda}} = 0. \tag{8.}\]
Durch Combination dieser Gleichungen ergiebt sich
\[\sum\limits_{\lambda}g_{\lambda}f_{\lambda\varrho\sigma\tau}\sqrt{x_{\alpha\lambda}}\sqrt{x_{\beta\lambda}} = 0,\]
wo \(\lambda\) nur die drei von \(\alpha\), \(\beta\), \(\varrho\), \(\sigma\), \(\tau\) verschiedenen Indices durchläuft. Dieselben seien \(\gamma\), \(\delta\), \(\varepsilon\). Nach Formel \Go{de-q-F32-7-5}{(5.)} \Go{de-F32-s7}{§ 7} kann man die erhaltene Gleichung auch so schreiben:
\[f_{\alpha\beta\delta\varepsilon}\sqrt{x_{\alpha\gamma}}\sqrt{x_{\beta\gamma}} + f_{\alpha\beta\varepsilon\gamma}\sqrt{x_{\alpha\delta}}\sqrt{x_{\beta\delta}} + f_{\alpha\beta\gamma\delta}\sqrt{x_{\alpha\varepsilon}}\sqrt{x_{\beta\varepsilon}} = 0\]
oder in anderen Zeichen\FA{q-F32-8-9}
\[f_{\varkappa\lambda\beta\gamma}\sqrt{x_{\varkappa\alpha}}\sqrt{x_{\lambda\alpha}} + f_{\varkappa\lambda\gamma\alpha}\sqrt{x_{\varkappa\beta}}\sqrt{x_{\lambda\beta}} + f_{\varkappa\lambda\alpha\beta}\sqrt{x_{\varkappa\gamma}}\sqrt{x_{\lambda\gamma}} = 0. \tag{9.}\]

Ist \(x\) ein beliebiger Punkt, so ist nach \Go{de-q-F32-7-14}{(14.)} \Go{de-F32-s7}{§ 7}\FA{q-F32-8-10}
\[f^2_{\alpha\beta\gamma\delta}F(x) = N(\sqrt{x_{\alpha\beta}x_{\gamma\delta}} + \sqrt{x_{\alpha\gamma}x_{\delta\beta}} + \sqrt{x_{\alpha\delta}x_{\beta\gamma}}). \tag{10.}\]
Im Schnittpunkte (vgl. \Go{de-q-F32-3-12}{(12.)} \Go{de-F32-s3}{§ 3}) der Doppeltangenten \(x_{\alpha\gamma} = 0\) und \(x_{\beta\gamma} = 0\) ist daher nach \Go{de-q-F32-5-18}{(18.)} und \Go{de-q-F32-5-19}{(19.)}, \Go{de-F32-s5}{§ 5}
\[F(x) = (g_{\alpha}g_{\beta}\sideset{}{'}\prod\limits_{\lambda}f_{\alpha\beta\gamma\lambda})^2.\]
Die Norm der linken Seite der Gleichung \Go{de-q-F32-8-9}{(9.)} ist eine ganze Function vierten Grades, die für alle Punkte der Curve \(F(x) = 0\) verschwindet und sich daher von \(F(x)\) nur durch einen constanten Factor unterscheiden kann. Man findet denselben, indem man \(x_{\varkappa\alpha} = x_{\varkappa\beta} = 0\) setzt, und erhält so die Formel\FA{q-F32-8-11}
\[(f_{\varkappa\lambda\beta\gamma}f_{\varkappa\lambda\gamma\alpha}f_{\varkappa\lambda\alpha\beta})^2F(x) = N(f_{\varkappa\lambda\beta\gamma}\sqrt{x_{\varkappa\alpha}x_{\lambda\alpha}} + f_{\varkappa\lambda\gamma\alpha}\sqrt{x_{\varkappa\beta}x_{\lambda\beta}} + f_{\varkappa\lambda\alpha\beta}\sqrt{x_{\varkappa\gamma}x_{\lambda\gamma}}). \tag{11.}\]
Daraus ergiebt sich auch der Werth von \(F(x)\) in dem Schnittpunkte der beiden Doppeltangenten \(x_{\varkappa\alpha} = 0\) und \(x_{\lambda\beta} = 0\). Demnach hat die Function \(F(x)\) in den Schnittpunkten der Doppeltangenten folgende Werthe:\FA{q-F32-8-12}
\[\left\{ \begin{aligned} a_1, a_2 &: (g_1g_2f_{123}f_{124}f_{125}f_{126}f_{127})^2, \\ a_1, a_{12} &: (g_0g_2f_{123}f_{124}f_{125}f_{126}f_{127})^2, \\ a_{12}, a_{13} &: (g_2g_3g^3_4g^3_5g^3_6g^3_7f_{123}f_{567}f_{467}f_{457}f_{456})^2, \\ a_1, a_{23} &: (g^3_1g_4g_5g_6g_7f^3_{123}f_{145}f_{146}f_{147}f_{156}f_{157}f_{167})^2, \\ a_{12}, a_{34} &: (g_0g^2_5g^2_6g^2_7f^3_{567}f_{125}f_{126}f_{127}f_{345}f_{346}f_{347})^2. \end{aligned} \right. \tag{12.}\]

\NFolio{F32}{306}Schreibt man die Gleichung \Go{de-q-F32-8-8}{(8.)} in der Form
\[\sum\limits_{\lambda}g_{\lambda}a^{(\nu)}_{\lambda}\sqrt{x_{\lambda\alpha}}\sqrt{x_{\alpha\beta}}\sqrt{x_{\beta\lambda}} = 0,\]
so kann man daraus ähnliche Schlüsse ziehen, wie aus der Gleichung \Go{de-q-F32-7-6}{(6.)} \Go{de-F32-s7}{§ 7}. Man kann also vier Grössen \(u^{(0)}\), \(u'\), \(u''\), \(u'''\) so bestimmen, dass\FA{q-F32-8-13}
\[\sqrt{x_{\beta\gamma}}\sqrt{x_{\gamma\alpha}}\sqrt{x_{\alpha\beta}} = (u, a_{\alpha}, a_{\beta}, a_{\gamma}) = u_{\alpha\beta\gamma} \qquad (\alpha, \beta, \gamma = 0, 1, \ldots 7) \tag{13.}\]
wird. Um die geometrische Bedeutung der Ebene \(u\) zu erkennen, die dadurch einem Punkte \(x\) auf der Curve \(F(x) = 0\) zugeordnet ist, erhebe ich die erhaltene Gleichung ins Quadrat. Dann zeigt sie, dass die quadratische Function \((\sum\limits_{\nu}u^{(\nu)}y^{(\nu)})^2\) der Variabeln \(y^0\)\Sic{f286}, \(y'\), \(y''\), \(y'''\) in dem Schnittpunkte \Go{de-q-F32-7-20s}{(20*.)} \Go{de-F32-s7}{§ 7} der drei Ebenen \(\eta_{\alpha} = 0\), \(\eta_{\beta} = 0\), \(\eta_{\gamma} = 0\) den Werth \(x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}\) hat. Dadurch ist sie aber mehr als bestimmt. Da die Function \(H(x, y)\) nach \Go{de-q-F32-7-20}{(20.)} \Go{de-F32-s7}{§ 7} die nämliche Eigenschaft hat, so ist
\[H(x, y) = (\sum\limits_{\nu}u^{(\nu)}y^{(\nu)})^2.\]
In \Go{de-F32-s7}{§ 7} habe ich jedem Punkte \(x\) der Ebene \(E_0\) eine bestimmte Fläche zweiten Grades \(G(x, u) = 0\) oder \(H(x, y) = 0\) zugeordnet. Liegt \(x\) auf der Curve \(F(x) = 0\), so wird die Fläche \(G(x, u) = 0\) ein Kegelschnitt, und \(\sqrt{H(x, y)} = 0\) ist die Gleichung der Ebene desselben. Die Coordinaten der Ebene \(u\), in welcher der Kegelschnitt \(G(x, u) = 0\) liegt, genügen aber den Gleichungen \(\frac{\partial G}{\partial u^{(\mu)}} = 0\) oder\FA{q-F32-8-14}
\[\sum\limits_{\nu}{}_0^3 x^{\mu,\nu}u^{(\nu)} = 0 \qquad (\mu = 0, 1, 2, 3), \tag{14.}\]
deren erste besagt, dass die Ebene \(u\) durch den ihr entsprechenden Punkt \(x\) geht, und die man auch durch die Gleichungen
\[x_{\lambda\alpha}u_{\beta\gamma\delta} - x_{\lambda\beta}u_{\alpha\gamma\delta} + x_{\lambda\gamma}u_{\alpha\beta\delta} - x_{\lambda\delta}u_{\alpha\beta\gamma} = 0 \tag{15.}\]
ersetzen kann. Da sie in Bezug auf \(x\) und \(u\) linear sind, so lassen sich mit ihrer Hülfe die Variabelnsysteme \(x\) und \(u\) gegenseitig rational durch einander ausdrücken. Betrachtet man \(x\) als gegeben, so ist wegen der Bedingung \(F(x) = 0\) die vierte der Gleichungen \Go{de-q-F32-8-14}{(14.)} eine Folge der drei ersten. Betrachtet man \(u\) als gegeben und ordnet die Gleichungen nach \(x'\), \(x''\), \(x'''\), so ist, da diese Coordinaten nicht sämmtlich Null sind, die dritte und vierte Gleichung eine Folge der beiden ersten, oder es verschwinden die aus dem System ihrer Coefficienten gebildeten vier Determinanten dritten Grades. So ergeben sich die Bedingungen, welche die \NFolio{F32}{307}Veränderlichkeit von \(u\) beschränken. Geometrisch besagen dieselben, dass die Ebene \(u\) eine developpable Fläche sechster Klasse umhüllt.

Da die Function \(\sqrt{H(x, y)} = \sum u^{(\nu)}y^{(\nu)}\) im Punkte \(\eta_\alpha = \eta_\beta = \eta_\gamma = 0\) gleich \(\sqrt{x_{\beta\gamma}}\sqrt{x_{\gamma\alpha}}\sqrt{x_{\alpha\beta}}\) ist, so ist (vgl. \emph{Weber, Theorie der Abelschen Functionen vom Geschlecht} 3, S. 120, Formel \Go{de-q-F32-8-5}{(5.)}), wenn \(x\) auf der Curve \(F(x) = 0\) liegt, \(y\) aber ein beliebiger Punkt des Raumes ist,\FA{q-F32-8-16}
\[\left\{\begin{aligned} f_{\alpha\beta\gamma\delta}\sqrt{H(x, y)} = {} & \eta_\alpha\sqrt{x_{\gamma\delta}}\sqrt{x_{\delta\beta}}\sqrt{x_{\beta\gamma}} - \eta_\beta\sqrt{x_{\delta\alpha}}\sqrt{x_{\alpha\gamma}}\sqrt{x_{\gamma\delta}} \\ & + \eta_\gamma\sqrt{x_{\alpha\beta}}\sqrt{x_{\beta\delta}}\sqrt{x_{\delta\alpha}} - \eta_\delta\sqrt{x_{\beta\gamma}}\sqrt{x_{\gamma\alpha}}\sqrt{x_{\alpha\beta}} \end{aligned}\right. \tag{16.}\]
und speciell, wenn man \(\delta = 0\) und \(y^{(0)} = 0\) setzt,
\[f_{\alpha\beta\gamma}\sqrt{L(x, y)} = y_\alpha\sqrt{x_{\beta\gamma}}\sqrt{x_{0\beta}}\sqrt{x_{0\gamma}} + y_\beta\sqrt{x_{\gamma\alpha}}\sqrt{x_{0\gamma}}\sqrt{x_{0\alpha}} + y_\gamma\sqrt{x_{\alpha\beta}}\sqrt{x_{0\alpha}}\sqrt{x_{0\beta}}. \tag{17.}\]
Ausser den Formeln \Go{de-q-F32-8-3}{(3.)} und den daraus abgeleiteten giebt es noch eine weitere rationale Gleichung zwischen den Wurzeln \Go{de-q-F32-8-1}{(1.)}, durch welche, nachdem die sieben Wurzeln \(\sqrt{x_{0\alpha}}\) willkürlich angenommen sind, auch noch das Vorzeichen von \(\sqrt{x_{12}}\) bestimmt wird. Ehe ich aber zur Herleitung dieser Relation übergehen kann, muss ich einige Hülfsformeln aus der Theorie der Kegelschnitte entwickeln.

\Head{\SecMark{F32-s9}{§ 9. Bestimmung eines Kegelschnittes durch fünf seiner Tangenten}§ 9. Bestimmung eines Kegelschnittes durch fünf seiner Tangenten.}
Setzt man wie in \Go{de-F32-s7}{§ 7}
\[(u, a_\alpha, a_\beta) = u_{\alpha\beta} \qquad (\alpha, \beta = 1, 2, \ldots 5),\]
so hat nach \Go{de-q-F32-2-2}{(2.)} \Go{de-F32-s2}{§ 2} der Ausdruck
\[T(u) = 2f_{\alpha\beta\varepsilon}f_{\gamma\delta\varepsilon}u_{\alpha\gamma}u_{\delta\beta} - 2f_{\alpha\gamma\varepsilon}f_{\delta\beta\varepsilon}u_{\alpha\beta}u_{\gamma\delta} \tag{1.}\]
für alle eigentlichen Permutationen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) der Zahlen \(1,\penalty300  2,\penalty300  \ldots 5\) denselben Werth (und ist für \(u = a_6\) gleich \(-2g_7\), für \(u = a_7\) gleich \(2g_6\)). Die Gleichung \(T(u) = 0\) stellt die durch die fünf Tangenten \(a_1,\penalty300  a_2,\penalty300  \ldots a_5\) bestimmte Curve zweiter Klasse dar. Ist
\[T(u, v) = f_{\alpha\beta\varepsilon}f_{\gamma\delta\varepsilon}(u_{\alpha\gamma}v_{\delta\beta} + u_{\delta\beta}v_{\alpha\gamma}) - f_{\alpha\gamma\varepsilon}f_{\delta\beta\varepsilon}(u_{\alpha\beta}v_{\gamma\delta} + u_{\gamma\delta}v_{\alpha\beta}) \tag{2.}\]
die Polare von \(T(u)\), so ist\FA{q-F32-9-3}
\[T(a_\alpha, a_\beta) = f_{\alpha\beta\gamma}f_{\alpha\beta\delta}f_{\alpha\beta\varepsilon}f_{\gamma\delta\varepsilon} = t_{\alpha\beta} = t_{\beta\alpha}, \tag{3.}\]
wo \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) eine eigentliche Permutation der Zahlen \(1,\penalty300  2,\penalty300  \ldots 5\) ist. Die Gleichung des Berührungspunktes der Tangente \(a_\alpha\) mit der Curve \NFolio{F32}{308}\(T(u) = 0\) ist \(T(a_\alpha, u) = 0\). Ist \(x\) der Berührungspunkt, und setzt man
\[T(a_\alpha, u) = \sum x^{(\nu)}u^{(\nu)},\]
so erhält man für \(u = a_\beta\) die Gleichung \(t_{\alpha\beta} = x_\beta\). Die Coordinaten des Berührungspunktes der Tangente \(a_\alpha\) genügen also den Gleichungen
\[x_1 : x_2 : \ldots : x_5 = t_{\alpha 1} : t_{\alpha 2} : \ldots : t_{\alpha 5}.\]
Setzt man
\[x' = u''v''' - u'''v'', \quad x'' = u'''v' - u'v''', \quad x''' = u'v'' - u''v',\]
so wird\FA{q-F32-9-4}
\[T(u, v)^2 - T(u)T(v) = S(x) \tag{4.}\]
eine quadratische Function von \(x\), und \(S(x) = 0\) ist die Gleichung des Kegelschnitts \(T(u) = 0\) in Punktcoordinaten. Nach \Go{de-q-F32-9-3}{(3.)} und \Go{de-q-F32-9-4}{(4.)} ist im Schnittpunkte \Go{de-q-F32-3-12}{(12.)} \Go{de-F32-s3}{§ 3} der beiden Geraden \(a_\alpha\) und \(a_\beta\)
\[S(x) = t_{\alpha\beta}^2. \tag{5.}\]
Hat daher \(f(x)\) und \(f_{\varkappa\lambda}\) dieselbe Bedeutung wie in \Go{de-F32-s3}{§ 3}, so findet man auf dem Wege, auf dem dort die Formel (17.) erhalten wurde, die Gleichung
\[S(x)f(x) = \sideset{}{'}\sum f_{\alpha\beta}t_{\alpha\beta}f_{\gamma\delta\varepsilon}x_\gamma x_\delta x_\varepsilon. \tag{6.}\]
\(\gamma\), \(\delta\), \(\varepsilon\) durchläuft die zehn verschiedenen Tripel der Zahlen von 1 bis 5, und \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) ist jedes Mal eine eigentliche Permutation dieser Zahlen. Setzt man \(f(x) = x_5\), so erhält man
\[\left\{\begin{aligned} S(x) = {} & f_{125}f_{345}(t_{12}x_3x_4 + t_{34}x_1x_2) \\ & + f_{135}f_{425}(t_{13}x_4x_2 + t_{42}x_1x_3) \\ & + f_{145}f_{235}(t_{14}x_2x_3 + t_{23}x_1x_4). \end{aligned}\right. \tag{7.}\]
Die vorstehenden Formeln für die Functionen \(S\) und \(T\) sind für das Folgende ausreichend. Wegen der vielfachen Analogien, welche die Theorie dieser Ausdrücke mit der hier entwickelten Theorie darbietet, erwähne ich noch folgende Sätze: Die Function \(T\) lässt sich\Rem{6} auf die Form
\[f_{\alpha\beta\gamma}^2T(u) = t_{\beta\gamma}u_{\gamma\alpha}u_{\alpha\beta} + t_{\gamma\alpha}u_{\alpha\beta}u_{\beta\gamma} + t_{\alpha\beta}u_{\beta\gamma}u_{\gamma\alpha} \tag{8.}\]
bringen, und die Function \(S\) auf die Form
\[f_{\alpha\beta\gamma}^2S(x) = N(\sqrt{t_{\beta\gamma}x_\alpha} + \sqrt{t_{\gamma\alpha}x_\beta} + \sqrt{t_{\alpha\beta}x_\gamma}). \tag{9.}\]
Setzt man \(t_{\alpha\alpha} = 0\) und \(t_{0\alpha} = t_{\alpha 0} = x_\alpha\), so lassen sich Grössen \(p_\alpha\), \(q_\alpha\) \((\alpha = 0,\penalty300  1,\penalty300  \ldots 5)\) so bestimmen, dass
\[\sqrt{t_{\alpha\beta}} = p_\alpha q_\beta - p_\beta q_\alpha = -\sqrt{t_{\alpha\beta}}\text{\Sic{f287}} \tag{10.}\] \NFolio{F32}{309}wird, vorausgesetzt, dass \(x\) ein Punkt auf dem Kegelschnitt \(S(x) = 0\) ist. Demnach ist
\[\sqrt{t_{\alpha\beta}}\sqrt{t_{\gamma\delta}} + \sqrt{t_{\alpha\gamma}}\sqrt{t_{\delta\beta}} + \sqrt{t_{\alpha\delta}}\sqrt{t_{\beta\gamma}} = 0. \tag{11.}\]
Der Rang des Systems \(\sqrt{t_{\alpha\beta}}\) ist gleich 2, der des Systems \(t_{\alpha\beta}\) gleich 3, der des Systems \(\sqrt{t_{\alpha\beta}}^3\) gleich 4. Endlich ist die Determinante fünften Grades
\[|t_{\alpha\beta}^2| = 96\,\Pi(t_{\alpha\beta}) \qquad (\alpha, \beta = 1, \ldots 5).\]
Sind \(g_\lambda\) und \(h_\lambda\) willkürliche Constanten, so ist
\[\begin{vmatrix} 0 & 0 & 0 & g_1 & \ldots & g_5 \\ 0 & 0 & 0 & h_1 & \ldots & h_5 \\ 0 & 0 & 0 & x_1 & \ldots & x_5 \\ g_1 & h_1 & x_1 & t_{11} & \ldots & t_{15} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ g_5 & h_5 & x_5 & t_{51} & \ldots & t_{55} \end{vmatrix} = (g, h, a', a'', a''')^2S(x).\]
Setzt man
\[\sideset{}{'}\sum f_{\alpha\beta\gamma}f_{\delta\varepsilon}x_\alpha x_\beta x_\gamma y_\delta y_\varepsilon = f(x)L(x, y),\]
so ist \(L(x,\penalty300  y) = L(y,\penalty300  x)\) eine \emph{ganze} Function von \(x\), und \(L(x, y) = 0\) ist die Bedingung, dass die Verbindungslinie der beiden Punkte \(x\), \(y\) den Kegelschnitt \(S(x) = 0\) berührt. Die Beziehungen zwischen den Wurzeln lassen sich auch so definiren: Setzt man
\[f_{123}f_{124}f_{125}f_{134}f_{135}f_{145}f_{234}f_{235}f_{245}f_{345} = t,\]
so ist
\[t_{\beta\gamma}t_{\gamma\alpha}t_{\alpha\beta} = f_{\alpha\beta\gamma}^2t, \quad t_{\alpha\beta}t_{\alpha\gamma}t_{\alpha\delta}t_{\gamma\delta}t_{\delta\beta}t_{\beta\gamma} = t^2f_{\beta\gamma\delta}f_{\alpha\gamma\delta}f_{\alpha\beta\delta}f_{\alpha\beta\gamma}.\]
Aus diesen Gleichungen folgt, dass man die Wurzeln aus den Grössen
\[t_{\alpha\beta} \qquad (\alpha, \beta = 1, \ldots 5)\]
so wählen kann, dass
\[\sqrt{t_{\beta\gamma}}\sqrt{t_{\gamma\alpha}}\sqrt{t_{\alpha\beta}} = f_{\alpha\beta\gamma}\sqrt{t}\]
wird, wo \(\sqrt{t}\) eine beliebige der beiden Wurzeln aus \(t\) bedeutet.

\Head{\SecMark{F32-s10}{§ 10. Zweite Definition der Wurzelfunctionen}§ 10. Zweite Definition der Wurzelfunctionen.}
Der Ausdruck \(T\) wechselt das Zeichen, wenn die Indices \(1,\penalty300  2,\penalty300  \ldots 5\) durch eine uneigentliche Permutation derselben ersetzt werden, während \NFolio{F32}{310}der Ausdruck \(S\) bei allen Vertauschungen der Indices ungeändert bleibt. Ich bezeichne diese Ausdrücke jetzt mit \(T_{67} = -T_{76}\) und \(S_{67} = S_{76}\). Ist \(T_{67} = \sum\limits_{\mu,\nu} k_{\mu\nu}u^{(\mu)}u^{(\nu)}\), und ist die in \Go{de-F32-s2}{§ 2} definirte Function
\[L(x, y) = \sum\limits_{\mu,\nu} L_{\mu\nu}y^{(\mu)}y^{(\nu)} = (\sum U^{(\nu)}y^{(\nu)})(\sum V^{(\nu)}y^{(\nu)}),\]
so setze ich\FA{q-F32-10-1}
\[\sum\limits_{\mu,\nu} k_{\mu\nu}U^{(\mu)}V^{(\nu)} = \sum k_{\mu\nu}L_{\mu\nu} = R_{67} = -R_{76}. \tag{1.}\]
Vermöge der Gleichung \(L(x, y) = 0\) entspricht jedem Punkte \(x\) ein Linienpaar \(U\), \(V\), dessen Scheitel \(x\) ist. Die Curve dritten Grades \(R_{67}(x) = 0\) ist der Ort der Punkte, deren entsprechende Linienpaare in Bezug auf den Kegelschnitt \(T_{67}(u) = 0\) harmonische Polaren sind. In ähnlicher Weise definire ich, wenn \(\alpha\), \(\beta\) irgend zwei der Indices \(1,\penalty300  2,\penalty300  \ldots 7\) sind, die Ausdrücke
\[R_{\alpha\beta} = -R_{\beta\alpha}, \quad S_{\alpha\beta} = S_{\beta\alpha}, \quad T_{\alpha\beta} = -T_{\beta\alpha}. \tag{2.}\]
Die Grössen \(k_{\mu\nu}\) sind quadratische Functionen von \(a_5\), \(k_{\mu\nu} = \sum\limits_{\varrho,\sigma} k_{\mu\nu,\varrho\sigma}a_5^{(\varrho)}a_5^{(\sigma)}\), welche verschwinden, wenn \(a_5 = a_1,\penalty300  a_2,\penalty300  a_3,\penalty300  a_4\) wird. Setzt man diesen Ausdruck in die Formel \Go{de-q-F32-10-1}{(1.)} ein, so erhält man \(R_{67} = \sum\limits_{\varrho,\sigma} K_{\varrho\sigma}a_5^{(\varrho)}a_5^{(\sigma)}\), wo
\[K_{\varrho\sigma} = \sum\limits_{\mu,\nu} L_{\mu\nu}k_{\mu\nu,\varrho\sigma}\]
ist. Ebenso ist
\[-R_{57} = \sum\limits_{\varrho,\sigma} K_{\varrho\sigma}a_6^{(\varrho)}a_6^{(\sigma)}, \quad -R_{65} = \sum\limits_{\varrho,\sigma} K_{\varrho\sigma}a_7^{(\varrho)}a_7^{(\sigma)},\]
dagegen für \(\lambda = 1,\penalty300  2,\penalty300  3,\penalty300  4\) ist \(\sum\limits_{\varrho,\sigma} K_{\varrho\sigma}a_\lambda^{(\varrho)}a_\lambda^{(\sigma)} = 0\). Nun ist aber nach \Go{de-q-F32-2-1}{(1.)} \Go{de-F32-s2}{§ 2} \(\sum\limits_\lambda{}_1^7\, g_\lambda \sum\limits_{\varrho,\sigma} K_{\varrho\sigma}a_\lambda^{(\varrho)}a_\lambda^{(\sigma)} = 0\) und daher \(g_5R_{67} + g_6R_{75} + g_7R_{56} = 0\) und allgemein\FA{q-F32-10-3}
\[g_\alpha R_{\beta\gamma} + g_\beta R_{\gamma\alpha} + g_\gamma R_{\alpha\beta} = 0, \tag{3.}\]
und folglich auch\FA{q-F32-10-4}
\[R_{\alpha\beta}R_{\gamma\delta} + R_{\alpha\gamma}R_{\delta\beta} + R_{\alpha\delta}R_{\beta\gamma} = 0. \tag{4.}\]
In den Schnittpunkten der Geraden \(a_\alpha\) und \(a_\beta\) ist \(L(x,\penalty300  y) = [\alpha,\penalty300  \beta,\penalty300  \alpha\beta]y_\alpha y_\beta\). Ersetzt man darin \(y^{(\mu)}y^{(\nu)}\) durch \(k_{\mu\nu}\), so erkennt man nach Formel \Go{de-q-F32-9-3}{(3.)} \Go{de-F32-s9}{§ 9}, dass in diesem Punkte\FA{q-F32-10-5}
\[R_{67} = [\alpha, \beta, \alpha\beta]t_{\alpha\beta} \qquad (\alpha, \beta = 1, 2, \ldots 5) \tag{5.}\]
ist. Nach einem schon mehrfach benutzten Schlusse ist daher
\[R_{67}(x) = \sideset{}{'}\sum f_{\alpha\beta\gamma}[\delta, \varepsilon, \delta\varepsilon]x_\alpha x_\beta x_\gamma, \tag{6.}\]
wo \(\alpha\), \(\beta\), \(\gamma\) alle Tripel der Zahlen 1, 2, 3, 4, 5 durchläuft und \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) eine eigentliche Permutation dieser Zahlen ist. Ersetzt man in der Gleichung \Go{de-q-F32-4-5}{(5.)} \Go{de-F32-s4}{§ 4} \(y^{(\mu)}y^{(\nu)}\) durch \(k_{\mu\nu}\), so findet man\NFolio{F32}{311}
\[\left\{\begin{aligned} f_{123}^2R_{67} = {} & t_{23}x_1(x_1x_{23} - x_2x_{31} - x_3x_{12}) \\ & + t_{31}x_2(x_2x_{31} - x_3x_{12} - x_1x_{23}) \\ & + t_{12}x_3(x_3x_{12} - x_1x_{23} - x_2x_{31}). \end{aligned}\right. \tag{7.}\]
Um zu einer anderen Darstellung von \(R_{67}\) zu gelangen, betrachte ich die Function
\[\sideset{}{'}\sum f_{\alpha\beta\gamma}f_{\delta\varepsilon}x_\alpha x_\beta x_\gamma x_{\delta\varepsilon} - R_{67}(x)f(x) = V,\]
welche nach \Go{de-q-F32-10-5}{(5.)} im Punkte \(x_\delta = x_\varepsilon = 0\) \((\delta,\penalty300  \varepsilon = 1,\penalty300  2,\penalty300  \ldots 5)\) verschwindet. Ausserdem verschwindet aber \(V\) auch im Punkte \(x_\alpha = f = 0\). Denn ist z. B. \(\alpha = 5\), so ist für \(x_5 = f = 0\) der Ausdruck \(V = \sideset{}{'}\sum f_{\alpha\beta\gamma}f_{\delta\varepsilon}x_\alpha x_\beta x_\gamma x_{\delta\varepsilon}\), wo \(\alpha\), \(\beta\), \(\gamma\) nicht gleich 5 sein darf. Daher ist einer der beiden Indices \(\delta\), \(\varepsilon\) gleich 5, und folglich \(V = \sum f_{\alpha\beta\gamma}f_{\delta 5}x_\alpha x_\beta x_\gamma x_{\delta 5}\), wo \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) eine gerade Vertauschung der Indices 1, 2, 3, 4 ist. Nun ist aber identisch \(x_5f_{\gamma\delta} + x_\gamma f_{\delta 5} + x_\delta f_{5\gamma} = f_{5\gamma\delta}f\) und mithin, wenn \(x_5 = f = 0\) ist, \(\frac{f_{\delta 5}}{x_\delta} = \frac{f_{\gamma 5}}{x_\gamma}\) oder \(f_{\delta 5} = kx_\delta\), wo \(k\) für \(\delta = 1,\penalty300  2,\penalty300  3,\penalty300  4\) denselben Werth hat. Daher ist \(V = kx_1x_2x_3x_4\sum f_{\alpha\beta\gamma}x_{\delta 5}\). Nach \Go{de-q-F32-7-9}{(9.)} \Go{de-F32-s7}{§ 7} ist aber \(\sum f_{\alpha\beta\gamma}x_{\delta 5} = f_{1234}x_5\) und folglich, da \(x_5 = 0\) ist, \(V = 0\). Die Function vierten Grades \(V\) verschwindet also in den Schnittpunkten von je zwei der sechs Geraden \(x_1 = 0, \ldots x_5 = 0\), \(f = 0\) und ist daher identisch Null. Demnach ist
\[R_{67}(x)f(x) = \sideset{}{'}\sum f_{\alpha\beta\gamma}f_{\delta\varepsilon}x_\alpha x_\beta x_\gamma x_{\delta\varepsilon} \tag{8.}\]
und z. B. für \(f(x) = x_5\)\FA{q-F32-10-9}
\[\left\{\begin{aligned} R_{67}(x) = {} & f_{512}f_{534}(x_1x_2x_{34} + x_3x_4x_{12}) \\ & + f_{513}f_{542}(x_1x_3x_{42} + x_4x_2x_{13}) \\ & + f_{514}f_{523}(x_1x_4x_{23} + x_2x_3x_{14}). \end{aligned}\right. \tag{9.}\]

Setzt man nun\FA{q-F32-10-10}
\[P = (\sum\limits_{\mu,\nu} k_{\mu\nu}U^{(\mu)}U^{(\nu)})(\sum\limits_{\mu,\nu} k_{\mu\nu}V^{(\mu)}V^{(\nu)}), \tag{10.}\]
so ist
\[\begin{gathered} P = \sum\limits_{\varkappa,\lambda,\mu,\nu} k_{\varkappa\lambda}k_{\mu\nu}U^{(\varkappa)}U^{(\lambda)}V^{(\mu)}V^{(\nu)} \\ = \frac{1}{2}\sum k_{\varkappa\lambda}k_{\mu\nu}(U^{(\varkappa)}V^{(\mu)} + U^{(\mu)}V^{(\varkappa)})(U^{(\lambda)}V^{(\nu)} + U^{(\nu)}V^{(\lambda)}) \\ - (\sum k_{\varkappa\lambda}U^{(\varkappa)}V^{(\lambda)})(\sum k_{\mu\nu}U^{(\mu)}V^{(\nu)}) \end{gathered}\]
oder
\[P = 2\sum k_{\varkappa\lambda}k_{\mu\nu}L_{\varkappa\mu}L_{\lambda\nu} - (\sum k_{\varkappa\lambda}L_{\varkappa\lambda})^2. \tag{11.}\]

\NFolio{F32}{312}Ist \(x_\alpha = 0\) \((\alpha = 1,\penalty300  2,\penalty300  \ldots 5)\), so ist \(L(x, y)\) durch \(y_\alpha\) theilbar. Die Coordinaten \(U^{(\nu)}\), verhalten sich daher wie die Grössen \(a_\alpha^{(\nu)}\), und mithin ist \(P = 0\). Ist ferner \(x\) ein Punkt auf der Geraden \(x_{67} = 0\), so geht die Gerade \(U\) nach Formel \Go{de-q-F32-4-2}{(2.)} \Go{de-F32-s4}{§ 4} durch den Punkt \(y_6 = y_7 = 0\), berührt also diejenige Curve dritter Klasse mit den Tangenten \(a_1, \ldots a_7\), welche aus jenem Punkte und dem Kegelschnitt \(T_{67} = 0\) besteht. Nach der Bedeutung von \(L(x, y)\) muss daher auch die Gerade \(V\) diese Curve berühren, und da sie im Allgemeinen nicht mit \(U\) zusammenfällt, so muss sie eine Tangente des Kegelschnitts \(T_{67} = 0\) sein. Also ist \(\sum k_{\mu\nu}V^{(\mu)}V^{(\nu)} = 0\) und mithin auch \(P = 0\). Da \(P\) eine ganze Function sechsten Grades von \(x\) ist und für die Punkte der Geraden
\[x_1 = 0, \quad \ldots \quad x_5 = 0, \quad x_{67} = 0\]
verschwindet, so ist \(P = kx_1x_2x_3x_4x_5x_{67}\), wo \(k\) eine Constante ist. In dem Punkte \(x_6 = x_7 = 0\) ist daher \(P = -\frac{k}{g_6g_7}[6,\penalty300  7,\penalty300  67]^2\). In diesem Punkte ist aber \(L(x,\penalty300  y) = [6,\penalty300  7,\penalty300  67]y_6y_7\). Ferner ist
\[\sum k_{\mu\nu}a_6^{(\mu)}a_6^{(\nu)} = -2g_7, \quad \sum k_{\mu\nu}a_7^{(\mu)}a_7^{(\nu)} = 2g_6\]
und daher nach \Go{de-q-F32-10-10}{(10.)} \(P = -4g_6g_7[6,\penalty300  7,\penalty300  67]^2\). Folglich ist \(k = 4g_6^2g_7^2\) und mithin
\[P = 4g_6^2g_7^2x_1x_2x_3x_4x_5x_{67}.\]
Nun ist aber
\[L(x; y, z)^2 - L(x, y)L(x, z) = \frac{1}{4}(x, y, z)^2F(x)\]
oder
\[2\sum L_{\varkappa\mu}y^{(\varkappa)}z^{(\mu)}L_{\lambda\nu}y^{(\lambda)}z^{(\nu)} - 2(\sum L_{\mu\nu}y^{(\mu)}y^{(\nu)})(\sum L_{\mu\nu}z^{(\mu)}z^{(\nu)}) = \frac{1}{2}(x, y, z)^2F(x).\]
Ersetzt man in dieser Gleichung \(y^{(\mu)}y^{(\nu)}\) durch \(k_{\mu\nu}\) und \(z^{(\mu)}z^{(\nu)}\) ebenfalls durch \(k_{\mu\nu}\), so erhält man
\[2\sum L_{\varkappa\mu}L_{\lambda\nu}k_{\varkappa\lambda}k_{\mu\nu} - 2(\sum k_{\mu\nu}L_{\mu\nu})^2 = -S_{67}(x)F(x)\]
oder \Fn{Die Formeln \Go{de-q-F32-4-2}{(2.)} \Go{de-F32-s4}{§ 4} und \Go{de-q-F32-10-12}{(12.)} geben zwei verschiedene Wege an, mittelst der Function \(L(x, y)\) die Doppeltangente \(a_{\alpha\beta}\) zu erhalten. Nach der ersten Formel liegen die Scheitel der letzten Tangentenpaare, welche durch den Schnittpunkt der Geraden \(a_\alpha\) und \(a_\beta\) gehen, auf der Geraden \(a_{\alpha\beta}\), falls sie nicht auf \(a_\alpha\) oder \(a_\beta\) liegen. Nach der andern liegen die Scheitel der letzten Tangentenpaare, welche den Kegelschnitt \(S_{\alpha\beta} = 0\) berühren, auf der Geraden \(a_{\alpha\beta}\), falls sie nicht auf einer der fünf von \(a_\alpha\) und \(a_\beta\) verschiedenen der sieben Geraden \(a_1, \ldots a_7\) liegen. Diese beiden Resultate sind leicht aus einander abzuleiten. Denn wenn die eine der beiden letzten Tangenten durch den Schnittpunkt von \(a_\alpha\) und \(a_\beta\) geht, so berührt die andere den Kegelschnitt \(S_{\alpha\beta} = 0\), und umgekehrt.}\FA{q-F32-10-12}
\[(R_{67}(x))^2 - 4g_6^2g_7^2x_1x_2x_3x_4x_5x_{67} = S_{67}(x)F(x). \tag{12.}\] \NFolio{F32}{313}Dass der constante Factor von \(S_{67}\) ebenso gewählt ist wie in \Go{de-F32-s9}{§ 9}, erkennt man, indem man \(x_1 = x_2 = 0\) setzt. Aus dieser Formel ergiebt sich der Satz:

\emph{Die Berührungspunkte von fünf Doppeltangenten einer Curve vierter Ordnung, von denen je drei azygetisch sind, liegen auf einer Curve dritter Ordnung, auf der ausserdem die Berührungspunkte einer bestimmten sechsten Doppeltangente liegen. Solche sechs Doppeltangenten berühren einen Kegelschnitt in sechs Punkten, die ebenfalls auf jener Curve dritter Ordnung liegen.}

\emph{Die sechs Doppeltangenten \(a_1, \ldots a_5\), \(a_{67}\) berühren einen Kegelschnitt. Der Ort der Scheitel derjenigen (zu den sieben Grundtangenten \(a_1, \ldots a_7\)) letzten Tangentenpaare, welche in Bezug auf diesen Kegelschnitt Paare harmonischer Polaren sind, ist eine Curve dritter Ordnung, auf welcher die 18 Berührungspunkte jener sechs Doppeltangenten mit dem Kegelschnitt und mit der Curve vierter Ordnung liegen.}

Ist nun \(x\) ein Punkt auf der Curve \(F(x) = 0\), so verstehe ich unter \(\sqrt{x_{0\alpha}} = -\sqrt{x_{\alpha 0}}\) eine beliebige der beiden Quadratwurzeln aus \(x_\alpha\) und dann unter \(\sqrt{x_{\alpha\beta}}\) die, welche durch die Gleichung\FA{q-F32-10-13}
\[2g_\alpha g_\beta\frac{\sqrt{x_{\alpha\beta}}}{\sqrt{x_{0\alpha}}\sqrt{x_{0\beta}}} = \frac{R_{\alpha\beta}(x)}{\prod\limits_\lambda{}_1^7\sqrt{x_{0\lambda}}} \tag{13.}\]
bestimmt ist. Nach Formel \Go{de-q-F32-10-3}{(3.)} und \Go{de-q-F32-10-4}{(4.)} ist dann
\[\sqrt{x_{\alpha\beta}}\sqrt{x_{\gamma\delta}} + \sqrt{x_{\alpha\gamma}}\sqrt{x_{\delta\beta}} + \sqrt{x_{\alpha\delta}}\sqrt{x_{\beta\gamma}} = 0, \tag{14.}\]
und folglich sind die Wurzeln in der nämlichen Weise gewählt wie in \Go{de-F32-s8}{§ 8}. Zu den dortigen Bestimmungen ist aber noch eine weitere hinzugekommen, mit Hülfe deren jetzt eine neue Relation zweiten Grades zwischen den Wurzelfunctionen abgeleitet werden soll.

Aus der Formel \Go{de-q-F32-10-9}{(9.)} und der Gleichung
\[f_{512}f_{534} + f_{513}f_{542} + f_{514}f_{523} = 0\]
folgt
\[\begin{aligned} R_{67} = {} & f_{512}f_{534}(x_1(x_2x_{34} - x_4x_{23}) + x_3(x_4x_{12} - x_2x_{41})) \\ & + f_{513}f_{542}(x_1(x_3x_{24} - x_4x_{23}) + x_2(x_4x_{13} - x_3x_{41})). \end{aligned}\]
Nun ist aber, weil \(x\) auf der Curve \(F(x) = 0\) liegt,
\[\begin{aligned} x_2x_{34} - x_4x_{23} & = (\sqrt{x_{02}}\sqrt{x_{34}} + \sqrt{x_{04}}\sqrt{x_{23}})(\sqrt{x_{02}}\sqrt{x_{34}} - \sqrt{x_{04}}\sqrt{x_{23}}) \\ & = \sqrt{x_{03}}\sqrt{x_{24}}(\sqrt{x_{02}}\sqrt{x_{34}} - \sqrt{x_{04}}\sqrt{x_{23}}) \end{aligned}\]
und
\[x_4x_{12} - x_2x_{41} = -\sqrt{x_{01}}\sqrt{x_{24}}(\sqrt{x_{04}}\sqrt{x_{12}} - \sqrt{x_{02}}\sqrt{x_{41}})\] \NFolio{F32}{314}und daher
\[\begin{aligned} & x_1(x_2x_{34} - x_4x_{23}) + x_3(x_4x_{12} - x_2x_{41}) \\ & = \sqrt{x_{01}}\sqrt{x_{03}}\sqrt{x_{24}}(\sqrt{x_{02}}(\sqrt{x_{01}}\sqrt{x_{34}} + \sqrt{x_{03}}\sqrt{x_{41}}) - \sqrt{x_{04}}(\sqrt{x_{01}}\sqrt{x_{23}} + \sqrt{x_{03}}\sqrt{x_{12}})) \\ & = -2\sqrt{x_{01}}\sqrt{x_{02}}\sqrt{x_{03}}\sqrt{x_{04}}\sqrt{x_{13}}\sqrt{x_{24}}. \end{aligned}\]
Ebenso ist
\[x_1(x_3x_{24} - x_4x_{23}) + x_2(x_4x_{13} - x_3x_{41}) = -2\sqrt{x_{01}}\sqrt{x_{02}}\sqrt{x_{03}}\sqrt{x_{04}}\sqrt{x_{12}}\sqrt{x_{34}}\]
und folglich
\[R_{67} = 2\sqrt{x_{01}}\sqrt{x_{02}}\sqrt{x_{03}}\sqrt{x_{04}}(f_{512}f_{534}\sqrt{x_{13}}\sqrt{x_{42}} - f_{513}f_{542}\sqrt{x_{12}}\sqrt{x_{34}}),\]
also nach \Go{de-q-F32-10-13}{(13.)}\FA{q-F32-10-15}
\[\varepsilon g_6g_7\sqrt{x_{05}}\sqrt{x_{67}} = f_{512}f_{534}\sqrt{x_{13}}\sqrt{x_{42}} - f_{513}f_{542}\sqrt{x_{12}}\sqrt{x_{34}}, \tag{15.}\]
wo \(\varepsilon\) dieselbe Bedeutung hat wie in Formel \Go{de-q-F32-5-3}{(3.)} \Go{de-F32-s5}{§ 5}.

Vertauscht man 5 mit 6, so erhält man
\[\varepsilon g_5g_7\sqrt{x_{06}}\sqrt{x_{75}} = f_{612}f_{634}\sqrt{x_{13}}\sqrt{x_{42}} - f_{613}f_{642}\sqrt{x_{12}}\sqrt{x_{34}}.\]
Eliminirt man \(\sqrt{x_{13}}\sqrt{x_{42}}\), so findet man, da
\[f_{513}f_{542}f_{612}f_{634} - f_{613}f_{642}f_{512}f_{534} = \varepsilon g_7\]
ist,
\[g_5f_{512}f_{534}\sqrt{x_{06}}\sqrt{x_{75}} - g_6f_{612}f_{634}\sqrt{x_{05}}\sqrt{x_{67}} = \sqrt{x_{12}}\sqrt{x_{34}}\]
oder in anderen Zeichen\FA{q-F32-10-16}
\[g_1f_{145}f_{167}\sqrt{x_{02}}\sqrt{x_{31}} - g_2f_{245}f_{267}\sqrt{x_{01}}\sqrt{x_{23}} = \sqrt{x_{45}}\sqrt{x_{67}}. \tag{16.}\]

Aus den Gleichungen \Go{de-q-F32-8-12}{(12.)} \Go{de-F32-s8}{§ 8} und \Go{de-q-F32-10-15}{(15.)}, \Go{de-q-F32-10-16}{(16.)} folgt\FA{q-F32-10-17}
\[\left\{\begin{gathered} (g_5g_6g_7f_{567}f_{512}f_{534}f_{513}f_{542})^2F(x) \\ = N(f_{512}f_{534}\sqrt{x_{13}x_{42}} - f_{513}f_{542}\sqrt{x_{12}x_{34}} - g_6g_7\sqrt{x_{05}x_{67}}) \end{gathered}\right. \tag{17.}\]
und\FA{q-F32-10-18}
\[\left\{\begin{gathered} (g_1g_2f_{123}f_{145}f_{167}f_{245}f_{267})^2F(x) \\ = N(g_1f_{145}f_{167}\sqrt{x_{02}x_{31}} - g_2f_{245}f_{267}\sqrt{x_{01}x_{23}} - \sqrt{x_{45}x_{67}}). \end{gathered}\right. \tag{18.}\]

Die durch Vertauschung der Indices aus \Go{de-q-F32-8-10}{(10.)} und \Go{de-q-F32-8-11}{(11.)} \Go{de-F32-s8}{§ 8} und \Go{de-q-F32-10-17}{(17.)} und \Go{de-q-F32-10-18}{(18.)} hervorgehenden Formeln (vgl. \emph{Schottky}, l. c. S. 64) enthalten alle möglichen Darstellungen von \(F(x)\) als Norm einer Wurzelfunction zweiter Ordnung.

Zürich, Mai 1885.

\selectlanguage{german}\frenchspacing
\UnitStart{F33}{1}{1887a. Neuer Beweis des Sylowschen Satzes}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 100 (1887), pp.~179–181}
\NFolio{F33}{179}\ChapTitle{Neuer Beweis des \emph{Sylow}schen Satzes.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
Den Satz von \emph{Cauchy}, dass jede Gruppe, deren Ordnung durch eine Primzahl \(p\) theilbar ist, Elemente der Ordnung \(p\) enthält (Exerc. d'analyse et de phys. math. tom. III, pag. 250), hat Herr \emph{Sylow} dahin verallgemeinert, dass eine Gruppe, deren Ordnung durch die \(\nu\)\textsuperscript{te} Potenz einer Primzahl \(p\) theilbar ist, stets eine Untergruppe der Ordnung \(p^{\nu}\) enthält (Math. Ann. Bd. 5). Für die symmetrische Gruppe, deren Elemente die sämmtlichen \(n!\) Substitutionen von \(n\) Symbolen sind, hatte diesen Satz schon \emph{Cauchy} durch directe Bildung der Untergruppe bewiesen und aus diesem Lemma die Gültigkeit seines Satzes für eine beliebige endliche Gruppe abgeleitet. Der Umstand, dass Herr \emph{Sylow} in seiner Deduction den \emph{Cauchy}schen Satz als bekannt voraussetzt, hat Herrn \emph{Netto} veranlasst, einen anderen Beweis für den \emph{Sylow}schen Satz zu entwickeln, in welchem er direct an das \emph{Cauchy}sche Lemma anknüpft (Math. Ann. Bd. 13; \emph{Grunert}s Archiv, Bd. 62). Da indessen die symmetrische Gruppe, die in alle diese Beweise hineingezogen wird, dem Inhalte des \emph{Sylow}schen Satzes völlig fremd ist, so habe ich versucht, eine neue Herleitung für denselben zu finden, in der das \emph{Cauchy}sche Lemma nicht benutzt wird, und dies ist mir mit Hülfe der Methode gelungen, die Herr \emph{Sylow} (l. c. S. 588) zur Erforschung der Constitution der Gruppen, deren Ordnung eine Potenz einer Primzahl ist, angewendet hat.

Die Elemente jeder endlichen Gruppe kann man als Substitutionen auffassen (dieses Journal Bd. 86, S. 230). Indessen will ich gerade in Anbetracht des zu beweisenden Satzes diese Auffassung im Folgenden nicht zu Grunde legen. Gegeben seien mehrere \emph{Elemente}, die folgende Eigenschaften haben (vgl. \emph{Kronecker}, Berl. Monatsber. 1870, S. 882; \emph{Weber}, Math. Ann. Bd. 20, S. 302):

I. Je zwei Elemente \(A\) und \(B\) bestimmen in der angegebenen Reihenfolge \emph{eindeutig} ein drittes, welches mit \(AB\) bezeichnet wird.

\NFolio{F33}{180}II. Aus jeder der beiden Gleichungen \(AC = BC\) oder \(CA = CB\) folgt \(A = B\).

III. Für die Operation, durch welche \(AB\) aus \(A\) und \(B\) entspringt, gilt das \emph{associative} Gesetz \((AB)C = A(BC)\), aber nicht nothwendig das \emph{commutative} Gesetz \(AB = BA\).

IV. Die Anzahl der Elemente ist endlich.

Aus den drei ersten Bedingungen folgt, dass es nicht mehr als ein Element \(E\) (das \emph{Hauptelement}) geben kann, welches der Gleichung \(E^2 = E\) genügt, also für sich allein schon eine Gruppe bildet. Denn ist auch \(F = F^2\), so ist nach I. \((E^2)F = E(F^2)\) oder nach III. \(EEF = EFF\) und folglich nach II. \(E = F\). Ist \(A\) irgend ein Element, so ist dann auch \(AE^2 = AE\) und \(E^2A = EA\) und mithin \(AE = EA = A\). Dass ein solches Hauptelement wirklich existirt, ergiebt sich leicht aus IV.

Sei nun \(\mathfrak{H}\) eine aus den gegebenen Elementen gebildete \emph{Gruppe}, deren \emph{Ordnung} \(h\) durch die \(\nu\)\textsuperscript{te} (oder eine höhere) Potenz einer Primzahl \(p\) theilbar sei. Dann soll gezeigt werden, dass \(\mathfrak{H}\) eine Untergruppe enthält, deren Ordnung gleich \(p^{\nu}\) ist. Zur Vereinfachung der Darstellung will ich voraussetzen, dass der Satz für Gruppen, deren Ordnung kleiner als \(h\) ist, richtig ist. Diejenigen Elemente von \(\mathfrak{H}\), welche, wie z. B. das Hauptelement, mit jedem Elemente von \(\mathfrak{H}\) vertauschbar sind, bilden eine Untergruppe \(\mathfrak{G}\), deren Ordnung \(g\) ein Divisor von \(h\) ist. Ich unterscheide nun zwei Fälle:

1) \(g\) ist durch \(p\) theilbar. Seien \(A,\penalty300  B,\penalty300  C,\penalty300  \ldots\) die Elemente von \(\mathfrak{G}\), von denen nach der Definition dieser Gruppe je zwei mit einander vertauschbar sind, seien \(a,\penalty300  b,\penalty300  c,\penalty300  \ldots\) ihre Ordnungen und \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots\) veränderliche ganze Zahlen, die sich von \(0\) bis resp. \(a-1,\penalty300  b-1,\penalty300  c-1,\penalty300  \ldots\) bewegen. Dann stellt der Ausdruck \(A^{\alpha}B^{\beta}C^{\gamma}\ldots\) jedes Element von \(\mathfrak{G}\) und jedes gleich oft dar, nämlich ebenso oft, wie er das Hanptelement\Sic{f288} \(E\) darstellt. Daher ist das Product \(abc\ldots\) durch \(g\), also auch durch \(p\) theilbar, und folglich muss einer seiner Factoren durch \(p\) theilbar sein. Ist dies \(a\), so ist \(A^{\frac{a}{p}} = P\) ein von \(E\) verschiedenes Element von \(\mathfrak{H}\), dessen Ordnung gleich \(p\) ist. (Vgl. dieses Journal Bd. 86, S. 223). Betrachtet man jetzt (vgl. \emph{Kronecker}, l. c. S. 884; \emph{Camille Jordan}, Bull. de la soc. math. de France, tom. I pag. 46) zwei Elemente von \(\mathfrak{H}\) als (relativ) gleich, wenn sie sich nur durch eine Potenz von \(P\) unterscheiden, so sind auch für diese weitere Fassung des Gleichheitsbegriffes die Bedingungen I--IV erfüllt, weil \NFolio{F33}{181}jede Potenz von \(P\) mit jedem Elemente von \(\mathfrak{H}\) vertauschbar\Fn{Wären die Elemente von \(\mathfrak{H}\) nicht mit der aus den Potenzen von \(P\) gebildeten Gruppe vertauschbar, so würde nicht einmal die Bedingung I erfüllt sein.} ist, und die relativ verschiedenen Elemente von \(\mathfrak{H}\) bilden eine Gruppe, deren Ordnung \(\frac{h}{p} < h\) ist und folglich nach der gemachten Voraussetzung eine Untergruppe der Ordnung \(p^{\nu-1}\) enthält. Durchläuft \(Q\) die Elemente dieser Untergruppe und \(\lambda\) die Werthe von \(0\) bis \(p-1\), so sind die \(p^{\nu}\) Elemente \(P^{\lambda}Q\) absolut von einander verschieden und bilden eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(p^{\nu}\).

2) \(g\) ist nicht durch \(p\) theilbar. Zwei Elemente \(A\) und \(B\) nenne ich \emph{ähnlich} (in Bezug auf \(\mathfrak{H}\)), wenn es in \(\mathfrak{H}\) ein Element \(H\) giebt, das der Gleichung \(H^{-1}AH = B\) genügt. Alle Elemente, welche einem bestimmten und daher auch paarweise unter einander ähnlich sind, bilden eine \emph{Klasse} ähnlicher Elemente. Jedes der \(g\) Elemente \(A_1,\penalty300  A_2,\penalty300  \ldots A_g\) der Gruppe \(\mathfrak{G}\) bildet für sich eine Klasse. Ist\FA{q-F33-0-1}
\[A_1, \ldots A_g, \quad B_1, \ldots B_m \tag{1.}\]
ein vollständiges System nicht ähnlicher Elemente von \(\mathfrak{H}\), so bilden die mit \(B_{\mu}\) vertauschbaren Elemente von \(\mathfrak{H}\) eine Gruppe \(\mathfrak{G}_{\mu}\), deren Ordnung \(g_{\mu} < h\) ist. Denn sonst würde \(B_{\mu}\) der Gruppe \(\mathfrak{G}\) angehören. Durchläuft \(H\) die \(h\) Elemente der Gruppe \(\mathfrak{H}\), so durchläuft \(H^{-1}B_{\mu}H\) alle Elemente der durch \(B_{\mu}\) repräsentirten Klasse. Da \(g_{\mu}\) dieser \(h\) Elemente gleich \(B_{\mu}\) sind, so sind auch je \(g_{\mu}\) derselben einander gleich. Ist daher \(h_{\mu}\) die Anzahl der verschiedenen Elemente in \(\mathfrak{H}\), die \(B_{\mu}\) ähnlich sind, so ist\FA{q-F33-0-2}
\[g_{\mu}h_{\mu} = h. \tag{2.}\]
Da ferner jedes Element von \(\mathfrak{H}\) einem und nur einem der Elemente \Go{de-q-F33-0-1}{(1.)} ähnlich ist, so ist
\[h = g + h_1 + \cdots + h_m. \tag{3.}\]
Weil \(h\) durch \(p\) theilbar ist, \(g\) aber nicht, so können dieser Gleichung nach die Zahlen \(h_1, \ldots h_m\) nicht alle durch \(p\) theilbar sein. Ist aber \(h_{\mu}\) nicht durch \(p\) theilbar, so ist nach Gleichung \Go{de-q-F33-0-2}{(2.)} die Ordnung \(g_{\mu}\) der Gruppe \(\mathfrak{G}_{\mu}\) durch \(p^{\nu}\) theilbar. Da \(g_{\mu} < h\) ist, so enthält folglich \(\mathfrak{G}_{\mu}\), also auch \(\mathfrak{H}\) eine Untergruppe der Ordnung \(p^{\nu}\).

Zürich, März 1884.

\selectlanguage{german}\frenchspacing
\UnitStart{F34}{1}{1887b. Congruenz nach einem Doppelmodul}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 101 (1887), pp.~273–299}
\NFolio{F34}{273}\ChapTitle{Ueber die Congruenz nach einem aus zwei endlichen Gruppen gebildeten Doppelmodul.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
Auf die Untersuchungen aus der Theorie der \emph{Gruppen}, die den Inhalt dieser Arbeit bilden, bin ich durch das Studium der merkwürdigen Abhandlung des Herrn \emph{Kronecker} „Ueber die Irreductibilität von Gleichungen“ (Monatsber. der Berl. Akad. 1880, Seite 155) geführt worden, insbesondere durch den Versuch, die am Ende von Seite 157 angedeuteten Relationen aufzufinden. Ueber die betrachteten \emph{Elemente} mache ich diejenigen Voraussetzungen, die ich in meiner Arbeit „\Go{de-F33}{Neuer Beweis des \emph{Sylow}schen Satzes}“ (dieses Journal Bd. 100) zusammengestellt habe. Für den Fall, dass je zwei Elemente \emph{vertauschbar} sind, nennt Herr \emph{Kronecker} (Auseinandersetzung einiger Eigenschaften der Klassenanzahl idealer complexer Zahlen. Monatsber. 1870) zwei Elemente \(A\) und \(B\) \emph{äquivalent} oder \emph{congruent} in Bezug auf eine Gruppe \(\mathfrak{G}\),
\[A \sim B \pmod{\mathfrak{G}},\]
wenn \(AB^{-1}\) in \(\mathfrak{G}\) enthalten ist, wenn also \(A = GB\) ist, wo \(G\) ein Element der Gruppe \(\mathfrak{G}\) bedeutet. Herr \emph{Cam. Jordan} (Sur la limite de transitivité des groupes non alternés. Bull. de la Soc. Math. de France, T. I) wendet diese Definition auch in dem Falle an, wo die Elemente \(A\) und \(B\) mit der Gruppe \(\mathfrak{G}\) vertauschbar sind. Ich will sie hier benutzen, ohne über die Vertauschbarkeit der betrachteten Elemente und Gruppen eine Voraussetzung zu machen.

Die Anzahl der \(\pmod{\mathfrak{G}}\) verschiedenen Elemente einer gegebenen Gruppe \(\mathfrak{S}\) bezeichne ich mit \((\mathfrak{S}:\mathfrak{G})\). Ist \(\mathfrak{G}\) ein \emph{Divisor} von \(\mathfrak{S}\) (sind alle Elemente von \(\mathfrak{G}\) in \(\mathfrak{S}\) enthalten), so ist nach dem \emph{Lagrange}schen Satze \((\mathfrak{S}:\mathfrak{G}) = \frac{s}{g}\), wo \(s\) und \(g\) die Ordnungen der Gruppen \(\mathfrak{S}\) und \(\mathfrak{G}\) bezeichnen. Im allgemeinen Falle sei \(\mathfrak{D}\) der grösste gemeinsame Divisor von \(\mathfrak{S}\) und \(\mathfrak{G}\), \NFolio{F34}{274}und sei \(d\) seine Ordnung, also die Anzahl der Elemente, welche die Gruppen \(\mathfrak{S}\) und \(\mathfrak{G}\) gemeinsam haben. Sind dann \(A\) und \(B\) zwei Elemente von \(\mathfrak{S}\), so ist auch \(AB^{-1}\) in \(\mathfrak{S}\) enthalten. Ist ferner \(A \sim B \pmod{\mathfrak{G}}\), so ist \(AB^{-1}\) auch in \(\mathfrak{G}\) und folglich auch in \(\mathfrak{D}\) enthalten, und daher ist auch \(A \sim B \pmod{\mathfrak{D}}\). Mithin ist
\[(\mathfrak{S}:\mathfrak{G}) = (\mathfrak{S}:\mathfrak{D}) = \frac{s}{d}.\]

Für manche Untersuchungen kann es zweckmässig erscheinen, \(A \sim B \pmod{\mathfrak{G}}\) zu nennen, wenn \(A = BG\) und \(G(= B^{-1}A)\) ein Element von \(\mathfrak{G}\) ist. Diese Bemerkung weist darauf hin, dass der oben erklärte Congruenzbegriff nur ein specieller Fall eines allgemeineren, für die Untersuchung von Gruppen nicht vertauschbarer Elemente sehr wichtigen Begriffes ist. Sind \(\mathfrak{G}\) und \(\mathfrak{H}\) zwei Gruppen, so nenne ich ein Element \(B\) einem anderen Elemente \(A\) congruent \((\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\), wenn
\[GAH = B\]
ist, wo \(G\) der Gruppe \(\mathfrak{G}\) und \(H\) der Gruppe \(\mathfrak{H}\) angehört. Aus dieser Gleichung ergiebt sich \(A = G^{-1}BH^{-1}\). Da \(G^{-1}\) ein Element von \(\mathfrak{G}\) ist, so ist folglich \(A \sim B\;(\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\), wenn \(B \sim A\;(\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\) ist. Ist ferner \(A = G_1CH_1\) und \(B = G_2CH_2\), und setzt man \(G_2G_1^{-1} = G\) und \(H_1^{-1}H_2 = H\), so ist auch \(B = GAH\). Sind also zwei Elemente einem dritten congruent, so sind sie es auch unter einander. Ist nun \(\mathfrak{S}\) eine gegebene Gruppe, so nenne ich die Gesammtheit derjenigen Elemente von \(\mathfrak{S}\), welche einem bestimmten unter ihnen \((\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\) congruent sind, eine \emph{Klasse congruenter Elemente}. Von den Elementen einer solchen Klasse sind dann auch je zwei unter einander congruent, und die Klasse ist durch jedes ihrer Elemente vollständig bestimmt, oder es kann jedes ihrer Elemente als \emph{Repräsentant} der Klasse gewählt werden. Die Anzahl der Klassen, in welche die Elemente von \(\mathfrak{S}\) zerfallen, oder die Anzahl der \((\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\) incongruenten Elemente von \(\mathfrak{S}\) bezeichne ich mit \((\mathfrak{S}:\mathfrak{G}, \mathfrak{H})\).

\Head{\SecMark{F34-s1}{§ 1}§ 1.}
Aus der Gleichung \(GAH = B\) folgt \(H^{-1}A^{-1}G^{-1} = B^{-1}\). Ist also \(A \sim B\;(\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\), so ist \(A^{-1} \sim B^{-1}\;(\mathrm{modd.}\;\mathfrak{H}, \mathfrak{G})\), und bilden \(S_1,\penalty300  S_2,\penalty300  \ldots S_m\) ein vollständiges System incongruenter Elemente von \(\mathfrak{S}\) \((\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\), so \NFolio{F34}{275}bilden \(S_1^{-1},\penalty300  S_2^{-1},\penalty300  \ldots S_m^{-1}\) ein solches System \((\mathrm{modd.}\;\mathfrak{H}, \mathfrak{G})\). Mithin ist
\[(\mathfrak{S}:\mathfrak{G}, \mathfrak{H}) = (\mathfrak{S}:\mathfrak{H}, \mathfrak{G}). \tag{1.}\]

Wie ich in meiner oben citirten Arbeit gezeigt habe, giebt es in jedem Elementensystem eine und nur eine Gruppe der Ordnung 1, \emph{die Hauptgruppe}. Dieselbe besteht aus einem einzigen Elemente \(E\), dem \emph{Hauptelement}, welches eben dadurch, dass es schon für sich allein eine Gruppe bildet, vollständig charakterisirt ist. Ist \(\mathfrak{E}\) die Hauptgruppe, so ist die oben mit \((\mathfrak{S}:\mathfrak{G})\) bezeichnete Zahl gleich
\[(\mathfrak{S}:\mathfrak{G}) = (\mathfrak{S}:\mathfrak{G}, \mathfrak{E}) = (\mathfrak{S}:\mathfrak{E}, \mathfrak{G}) = \frac{s}{d}. \tag{2.}\]
Durch diese Gleichung wird die Einführung des Zeichens \((\mathfrak{S}:\mathfrak{G})\) auch für den Fall nicht vertauschbarer Elemente gerechtfertigt.

Aus der Gleichung \(GAH = B\) ergiebt sich ferner
\[(P^{-1}GP)(P^{-1}AQ)(Q^{-1}HQ) = P^{-1}BQ.\]
Sind daher \(P\) und \(Q\) zwei Elemente von \(\mathfrak{S}\), so bilden \(P^{-1}S_1Q, \ldots P^{-1}S_mQ\) ein vollständiges System incongruenter Elemente von \(\mathfrak{S}\) \((\mathrm{modd.}\;P^{-1}\mathfrak{G}P, Q^{-1}\mathfrak{H}Q)\), und folglich ist\FA{q-F34-1-3}
\[(\mathfrak{S}:\mathfrak{G}, \mathfrak{H}) = (\mathfrak{S}:P^{-1}\mathfrak{G}P, Q^{-1}\mathfrak{H}Q). \tag{3.}\]
Mit \(Q^{-1}\mathfrak{H}Q\) ist hier die (der Gruppe \(\mathfrak{H}\) \emph{ähnliche}) Gruppe bezeichnet, die von den Elementen \(Q^{-1}HQ\) gebildet wird, wo \(H\) die Elemente von \(\mathfrak{H}\) durchläuft. In ähnlicher Weise zeigt man, dass allgemein, auch wenn \(P\) nicht der Gruppe \(\mathfrak{S}\) angehört, die Gleichung gilt
\[(\mathfrak{S}:\mathfrak{G}, \mathfrak{H}) = (P^{-1}\mathfrak{S}P:P^{-1}\mathfrak{G}P, P^{-1}\mathfrak{H}P). \tag{4.}\]
Sei \(\mathfrak{G}'\) ein Divisor von \(\mathfrak{G}\) und \(\mathfrak{H}'\) ein Divisor von \(\mathfrak{H}\). Ist dann \(A \sim B\;(\mathrm{modd.}\;\mathfrak{G}', \mathfrak{H}')\), so ist offenbar auch \(A \sim B\;(\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\). Aus den verschiedenen Klassen, in welche die Elemente von \(\mathfrak{S}\) \((\mathrm{modd.}\;\mathfrak{G}', \mathfrak{H}')\) zerfallen, entstehen daher die Klassen \((\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\), indem sich mehrere Klassen in eine vereinigen. Daher ist\FA{q-F34-1-5}
\[(\mathfrak{S}:\mathfrak{G}, \mathfrak{H}) \leq (\mathfrak{S}:\mathfrak{G}', \mathfrak{H}'), \tag{5.}\]
und nur dann
\[(\mathfrak{S}:\mathfrak{G}, \mathfrak{H}) = (\mathfrak{S}:\mathfrak{G}', \mathfrak{H}'),\]
wenn je zwei Elemente von \(\mathfrak{S}\), die \((\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\) congruent sind, auch \((\mathrm{modd.}\;\mathfrak{G}', \mathfrak{H}')\) congruent sind.

\NFolio{F34}{276}Sei \(\mathfrak{N}\) ein gemeinsamer Divisor von \(\mathfrak{G}\), \(\mathfrak{H}\) und \(\mathfrak{S}\), \(n\) seine Ordnung, und sei die Gruppe \(\mathfrak{N}\) mit allen Elementen von \(\mathfrak{G}\), \(\mathfrak{H}\) und \(\mathfrak{S}\) vertauschbar. Betrachtet man jeden Complex von \(n\) Elementen der Gruppe \(\mathfrak{S}\), die einander \(\pmod{\mathfrak{N}}\) congruent sind, als \emph{ein} Element, so bilden diese \(\frac{s}{n}\) complexen Elemente eine Gruppe, die ich nach dem Vorgange des Herrn \emph{Jordan} (l. c. pag. 46) mit \(\frac{\mathfrak{S}}{\mathfrak{N}}\) bezeichne. Dann ist, wie leicht zu sehen,
\[(\mathfrak{S}:\mathfrak{G}, \mathfrak{H}) = \left(\frac{\mathfrak{S}}{\mathfrak{N}}:\frac{\mathfrak{G}}{\mathfrak{N}}, \frac{\mathfrak{H}}{\mathfrak{N}}\right).\]

Von besonderem Interesse ist der Fall, wo die Gruppen \(\mathfrak{G}\) und \(\mathfrak{H}\) Divisoren von \(\mathfrak{S}\) sind. Für diesen kann man die Zahl \(m = (\mathfrak{S}:\mathfrak{G}, \mathfrak{H})\) ermitteln, indem man untersucht, wie viele Male die Gleichung\FA{q-F34-1-6}
\[GSH = S \tag{6.}\]
befriedigt wird, wenn \(G\) alle Elemente der Gruppe \(\mathfrak{G}\), \(H\) die von \(\mathfrak{H}\) und \(S\) die von \(\mathfrak{S}\) durchläuft. Ist \(S_\lambda\) ein bestimmtes der \(s\) Elemente von \(\mathfrak{S}\), und \(d_\lambda\) die Anzahl der Lösungen der Gleichung \(GS_\lambda H = S_\lambda\), so ist diese Zahl gleich \(d_1 + d_2 + \cdots + d_s\). Nun seien\FA{q-F34-1-7}
\[S_1, \quad S_2, \quad \ldots \quad S_c \tag{7.}\]
die \(c\) Elemente von \(\mathfrak{S}\), die \(\sim S_1 (\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\) sind. Sind dann \(\alpha\) und \(\beta\) zwei verschiedene oder gleiche Indices von 1 bis \(c\), so giebt es in den Gruppen \(\mathfrak{G}\) und \(\mathfrak{H}\) zwei Elemente \(G_\alpha\) und \(H_\alpha\), die der Gleichung \(G_\alpha S_\alpha H_\alpha = S_1\) genügen, und zwei Elemente \(G_\beta\) und \(H_\beta\), die der Gleichung \(G_\beta S_\beta H_\beta = S_1\) genügen. Aus jeder Gleichung von der Form \(GS_1H = S_1\) folgt, wenn man \(G_\beta^{-1}GG_\alpha = G'\) und \(H_\alpha HH_\beta^{-1} = H'\) setzt, die Gleichung \(G'S_\alpha H' = S_\beta\), und umgekehrt aus jeder Gleichung dieser Form eine von der Form \(GS_1H = S_1\). Daher ist die Anzahl der Lösungen der Gleichung \(GS_\alpha H = S_\beta\), in welcher \(S_\alpha\) und \(S_\beta\) zwei gegebene Elemente der betrachteten Klasse sind, gleich \(d_1\), und speciell ist für \(\alpha = \beta\) die Zahl \(d_\alpha = d_1\). Durchläuft also \(G\) alle Elemente von \(\mathfrak{G}\) und \(H\) die von \(\mathfrak{H}\), so stellt \(GS_1H\) jedes der \(c\) Elemente \Go{de-q-F34-1-7}{(7.)} \(d_1\) Mal dar, und mithin ist \(cd_1 = gh\), wo \(g\) und \(h\) die Ordnungen der Gruppen \(\mathfrak{G}\) und \(\mathfrak{H}\) sind. Durchläuft jetzt \(G\) die Elemente von \(\mathfrak{G}\) und \(H\) die von \(\mathfrak{H}\), \(S\) aber nicht alle Elemente von \(\mathfrak{S}\), sondern nur die \(c\) Elemente \Go{de-q-F34-1-7}{(7.)}, so ist die Anzahl der Lösungen der Gleichung \Go{de-q-F34-1-6}{(6.)} gleich\FA{q-F34-1-8}
\[d_1 + d_2 + \cdots + d_c = cd_1 = gh. \tag{8.}\]
Da diese Anzahl für jede Klasse dieselbe ist, so ist folglich\NFolio{F34}{277}
\[d_1+d_2+\cdots+d_s = ghm, \tag{9.}\]
wo \(m\) die Anzahl der Klassen ist. Es ergiebt sich also der Satz:

I. \emph{Sind \(\mathfrak{G}\) und \(\mathfrak{H}\) zwei Untergruppen der Gruppe \(\mathfrak{S}\), durchläuft \(S\) alle Elemente von \(\mathfrak{S}\), \(G\) die von \(\mathfrak{G}\) und \(H\) die von \(\mathfrak{H}\), so ist die Anzahl der Lösungen der Gleichung \(GSH = S\) gleich \(ghm\), wo \(g\) die Ordnung von \(\mathfrak{G}\), \(h\) die von \(\mathfrak{H}\) bezeichnet, und wo \(m = (\mathfrak{S}:\mathfrak{G}, \mathfrak{H})\) die Anzahl der (modd. \(\mathfrak{G}\), \(\mathfrak{H}\)) incongruenten Elemente von \(\mathfrak{S}\) ist.}

Da gleichzeitig mit \(H\) auch \(H^{-1}\) die Elemente der Gruppe \(\mathfrak{H}\) durchläuft, so kann man in der Gleichung \Go{de-q-F34-1-6}{(6.)} auch \(H\) durch \(H^{-1}\) ersetzen, und erkennt so, dass auch die Anzahl der Lösungen der Gleichung\FA{q-F34-1-10}
\[GS = SH \quad\text{oder}\quad S^{-1}GS = H \tag{10.}\]
gleich \(ghm\) ist. Folglich ist \(d_\lambda\) die Anzahl der Lösungen der Gleichung
\[S_\lambda^{-1}GS_\lambda = H \tag{11.}\]
oder die Ordnung des grössten gemeinsamen Divisors der beiden Gruppen \(\mathfrak{H}\) und
\[\mathfrak{G}_\lambda = S_\lambda^{-1}\mathfrak{G}S_\lambda \qquad (\lambda = 1, 2, \ldots s). \tag{12.}\]
Ist \(\mathfrak{G}'\) eine Untergruppe von \(\mathfrak{G}\) und \(\mathfrak{H}'\) eine Untergruppe von \(\mathfrak{H}\), durchläuft \(G'\) die Elemente von \(\mathfrak{G}'\) und \(H'\) die von \(\mathfrak{H}'\), so ist jede Lösung der Gleichung \(G'SH' = S\) auch eine Lösung der Gleichung \(GSH = S\), und folglich ist für jene Gleichung die Anzahl der Lösungen nicht grösser als für diese. Ist also \(m' = (\mathfrak{S}:\mathfrak{G}', \mathfrak{H}')\), so ist\FA{q-F34-1-13}
\[g'h'm' \leq ghm, \qquad m' \geq m. \tag{13.}\]

\Head{\SecMark{F34-s2}{§ 2}§ 2.}
Jede der mannigfachen Arten, die Anzahl der Lösungen der Gleichung \Go{de-q-F34-1-6}{(6.)} oder \Go{de-q-F34-1-10}{(10.)} \Go{de-F34-s1}{§ 1} abzuzählen, führt zu einer Darstellung der Zahl \(m = (\mathfrak{S}:\mathfrak{G}, \mathfrak{H})\). Sind unter den \(s\) Zahlen \(d_1\), \(d_2\), \(\ldots\) \(d_s\) genau \(k_d\) gleich \(d\), so ist \(d_1+d_2+\cdots+d_s = k_1+2k_2+3k_3+\cdots\). Aus der Gleichung \Go{de-q-F34-1-8}{(8.)} \Go{de-F34-s1}{§ 1}, in welcher \(d_1 = d_2 = \cdots = d_c\) ist, ergiebt sich aber, dass \(dk_d\) durch \(gh\) theilbar ist\Fn{Für den Fall \(d = 1\) hat diese Bemerkung schon \emph{Cauchy} gemacht, Compt. rend. tom. 21, pag. 1039. Ich citire diese Abhandlung im Folgenden mit \emph{C.}}. Mithin ist
\[m = \sum\limits_{\lambda} \frac{\lambda k_\lambda}{gh}, \tag{1.}\]
und in dieser Summe ist jedes Glied eine ganze Zahl.

\NFolio{F34}{278}Ist ein bestimmtes Element \(H\) der Gruppe \(\mathfrak{H}\) in genau \(\lambda\) der Gruppen\FA{q-F34-2-2}
\[\mathfrak{G}_1, \quad \mathfrak{G}_2, \quad \ldots \quad \mathfrak{G}_s \tag{2.}\]
enthalten, so giebt es in \(\mathfrak{S}\) genau \(\lambda\) Elemente \(S\), die der Gleichung\FA{q-F34-2-3}
\[S^{-1}GS = H \tag{3.}\]
genügen. Ist also \(g_\lambda\) die Anzahl der Elemente von \(\mathfrak{H}\), die in genau \(\lambda\) der \(s\) Gruppen \Go{de-q-F34-2-2}{(2.)} vorkommen, so ist die Anzahl der Lösungen der Gleichung \Go{de-q-F34-2-3}{(3.)} gleich
\[ghm = \sum\limits_{\nu}{}_1^s\, d_\nu = \sum\limits_{\lambda}{}_1^s\, \lambda g_\lambda. \tag{4.}\]
Sind \(S_\alpha\), \(S_\beta\), \(\ldots\) \(S_\varkappa\) die \(g\) Elemente von \(\mathfrak{G}\), so sind die Gruppen \(\mathfrak{G}_\alpha\), \(\mathfrak{G}_\beta\), \(\ldots\) \(\mathfrak{G}_\varkappa\) alle gleich \(\mathfrak{G}\), und ebenso sind auch je \(g\) der \(s\) Gruppen \Go{de-q-F34-2-2}{(2.)} einander gleich. Sind \(S_1\), \(S_2\), \(\ldots\) \(S_{\frac{s}{g}}\) die \(\frac{s}{g}\) (modd. \(\mathfrak{G}\), \(\mathfrak{E}\)) verschiedenen Elemente von \(\mathfrak{S}\), so ist daher\FA{q-F34-2-5}
\[hm = \sum\limits_{\nu}{}_1^{\frac{s}{g}}\, d_\nu = \sum\limits_{\lambda}{}_1^{\frac{s}{g}}\, \lambda h_\lambda, \tag{5.}\]
wo \(h_\lambda\) die Anzahl der Elemente von \(\mathfrak{H}\) ist, welche in genau \(\lambda\) der Gruppen\FA{q-F34-2-6}
\[\mathfrak{G}_1, \quad \mathfrak{G}_2, \quad \ldots \quad \mathfrak{G}_{\frac{s}{g}} \tag{6.}\]
vorkommen.

Die Anzahl der Lösungen der Gleichung \Go{de-q-F34-2-3}{(3.)} kann man auch in folgender bemerkenswerthen Weise abzählen. Zwei Elemente \(A\) und \(B\) mögen \emph{ähnlich} heissen (in Bezug auf \(\mathfrak{S}\)), wenn es \emph{in der Gruppe} \(\mathfrak{S}\) ein Element \(S\) giebt, das der Gleichung \(S^{-1}AS = B\) genügt\Fn{Wenn ausser dem Hauptelemente \(E\) kein Element von \(\mathfrak{H}\) einem Elemente von \(\mathfrak{G}\) ähnlich ist, so haben \(\mathfrak{H}\) und \(\mathfrak{G}_\lambda\) nur \(d_\lambda = 1\) Element gemeinsam, und mithin ist \(d_1+d_2+\cdots+d_s = s = ghm\), also ist \(s\) durch \(gh\) theilbar. (\emph{C.} pag. 849.)}. Ich theile nun die Elemente von \(\mathfrak{S}\) in \emph{Klassen ähnlicher Elemente} ein, indem ich zu einer Klasse alle diejenigen Elemente vereinige, welche einem bestimmten, und folglich auch unter einander ähnlich sind. Ist \(l\) die Anzahl der Klassen, so nenne ich sie in einer beliebigen Reihenfolge die erste, zweite, \(\ldots\) \(l\)te Klasse. Sei \(s_\lambda\) die Anzahl der Elemente der \(\lambda\)ten Klasse und \(g_\lambda\) die Anzahl derjenigen unter ihnen, die in \(\mathfrak{G}\) enthalten sind. Ist \(g_\lambda > 0\) und sind\FA{q-F34-2-7}
\[G_1, \quad G_2, \quad \ldots \quad G_{g_\lambda} \tag{7.}\]
die in \(\mathfrak{G}\) enthaltenen Elemente der \(\lambda\)ten Klasse, so untersuche ich zunächst, wie viele Lösungen die Gleichung \Go{de-q-F34-2-3}{(3.)} zulässt, wenn \(S\) alle Elemente von \NFolio{F34}{279}\(\mathfrak{S}\) durchläuft, \(G\) aber nicht alle Elemente von \(\mathfrak{G}\), sondern nur die \(g_\lambda\) Elemente \Go{de-q-F34-2-7}{(7.)}. Ist \(G_\gamma\) ein bestimmtes dieser Elemente, und durchläuft \(S\) die \(s\) Elemente von \(\mathfrak{S}\), so stellt \(S^{-1}G_\gamma S\) sämmtliche \(s_\lambda\) Elemente der \(\lambda\)ten Klasse und jedes gleich oft dar, also jedes \(\frac{s}{s_\lambda}\) Mal. Da diese Zahl von \(\gamma\) unabhängig ist, so stellt \(S^{-1}GS\), wenn \(G\) die Elemente \Go{de-q-F34-2-7}{(7.)} durchläuft, jedes Element der \(\lambda\)ten Klasse \(\frac{s}{s_\lambda}g_\lambda\) Mal dar. Sind also unter den Elementen der \(\lambda\)ten Klasse \(h_\lambda\) in \(\mathfrak{H}\) enthalten, so kommt es \(\frac{s}{s_\lambda}g_\lambda h_\lambda\) Mal vor, dass \(S^{-1}GS\) ein Element von \(\mathfrak{H}\) wird, oder dass die Gleichung \Go{de-q-F34-2-3}{(3.)} erfüllt wird. Durchläuft also \(G\) nicht nur die Elemente \Go{de-q-F34-2-7}{(7.)}, sondern alle Elemente von \(\mathfrak{G}\), so ist die Anzahl der Lösungen der Gleichung \Go{de-q-F34-2-3}{(3.)} gleich \(\sum\limits_{\lambda}{}_1^l\, \frac{s}{s_\lambda}g_\lambda h_\lambda\), und da diese Anzahl gleich \(ghm\) ist, so ist\FA{q-F34-2-8}
\[\frac{gh}{s}m = \sum\limits_{\lambda} \frac{g_\lambda h_\lambda}{s_\lambda}. \tag{8.}\]
In dieser Formel sind \(g_\lambda\), \(h_\lambda\), \(s_\lambda\) die Anzahl der Elemente der \(\lambda\)ten Klasse, die in \(\mathfrak{G}\), \(\mathfrak{H}\), \(\mathfrak{S}\) enthalten sind.

Ist \(\mathfrak{S}\) die Gruppe aller \(s = n!\) Substitutionen von \(n\) Symbolen (die \emph{symmetrische} Gruppe vom \emph{Grade} \(n\)), so kann man die Zahlen \(s_\lambda\) nach der in \Go{de-F34-s6}{§ 6} angegebenen Formel \Go{de-q-F34-2-6}{(6.)} berechnen. In diesem Falle sind, falls \(G\) eine bestimmte Substitution und \(g\) ihre Ordnung ist, die Elemente \(G\) und \(G^\gamma\) ähnlich, wenn \(\gamma\) zu \(g\) theilerfremd ist. Ist daher \(\mathfrak{G}\) die Gruppe der Potenzen von \(G\), so befinden sich unter ihren \(g\) Elementen \(\varphi(g)\), die dem Elemente \(G\) ähnlich sind, und wenn \(d\) ein Divisor von \(g\) ist, \(\varphi(d)\), die dem Elemente \(G^{\frac{g}{d}}\) ähnlich sind. Sei \(G_\lambda\) irgend ein Element der \(\lambda\)ten Klasse von \(\mathfrak{S}\), sei \(\mathfrak{G}_\lambda\) die Gruppe der Potenzen von \(G_\lambda\) und \(m_\lambda = (\mathfrak{S}:\mathfrak{G}_\lambda, \mathfrak{H})\). Wählt man für \(G_\lambda\) irgend ein anderes Element der \(\lambda\)ten Klasse, \(P^{-1}G_\lambda P\), so geht \(\mathfrak{G}_\lambda\) in \(P^{-1}\mathfrak{G}_\lambda P\) über, und daher bleibt nach Formel \Go{de-q-F34-1-3}{(3.)} \Go{de-F34-s1}{§ 1} die Zahl \(m_\lambda\) ungeändert. Setzt man nun in der Formel \Go{de-q-F34-2-8}{(8.)} für \(\mathfrak{H}\) eine bestimmte Gruppe \(n\)ten Grades, für \(\mathfrak{G}\) aber der Reihe nach die \(l\) Gruppen \(\mathfrak{G}_1\), \(\mathfrak{G}_2\), \(\ldots\) \(\mathfrak{G}_l\), so erhält man \(l\) Gleichungen, denen zufolge die \(l\) Zahlen \(m_\lambda\) lineare Functionen der \(l\) Zahlen \(h_\lambda\) sind. Ich stelle mir jetzt die Aufgabe, diese Gleichungen aufzulösen, also umgekehrt die Zahlen \(h_\lambda\) durch die Zahlen \(m_\lambda\) linear auszudrücken.

Zu dem Zwecke führe ich folgende Bezeichnung ein: Ist \(G\) irgend \NFolio{F34}{280}ein Element der \(\lambda\)ten Klasse von \(\mathfrak{S}\), so bezeichne ich die Zahl \(s_\lambda\) mit \(\sigma(G)\), die Zahl \(h_\lambda\) mit \(\chi(G)\) (wobei \(G\) nicht der Gruppe \(\mathfrak{H}\) anzugehören braucht), und wenn \(\mathfrak{G}\) die Gruppe der Potenzen von \(G\) ist, die Zahl \((\mathfrak{S}:\mathfrak{G}, \mathfrak{H})\) mit \(\mu(G)\). Jede dieser drei von \(G\) abhängigen Zahlen bleibt ungeändert, wenn \(G\) durch irgend eine ähnliche Substitution ersetzt wird. Nach Formel \Go{de-q-F34-2-8}{(8.)} ist dann
\[\frac{gh}{s}\mu(G) = \sum\limits_{d} \frac{\chi(G^{\frac{g}{d}})\varphi(d)}{\sigma(G^{\frac{g}{d}})}, \tag{9.}\]
wo \(d\) alle Divisoren von \(g\) durchläuft. Ersetzt man in dieser Formel \(G\) durch \(G^\delta\), wo \(\delta\) ein Divisor von \(g\) ist, so hat man \(g\) durch \(\frac{g}{\delta}\) zu ersetzen, und erhält demnach
\[\frac{gh}{s}\frac{\mu(G^\delta)}{\delta} = \sum\limits_{d} \frac{\chi(G^{\frac{g}{d}})\varphi(d)}{\sigma(G^{\frac{g}{d}})},\]
wo \(d\) alle Divisoren von \(\frac{g}{\delta}\) durchläuft. Sei \(\varepsilon_k\) eine Function der positiven ganzen Zahl \(k\), die folgende Werthe hat: Ist \(k\) durch das Quadrat einer Primzahl theilbar, so ist \(\varepsilon_k = 0\). Sonst ist \(\varepsilon_k = +1\) oder \(-1\), je nachdem \(k\) das Product einer geraden oder ungeraden Anzahl verschiedener Primzahlen ist, und endlich ist \(\varepsilon_1 = 1\). (\emph{Möbius}, dieses Journal Bd. 9, S. 111; \emph{Kronecker}, Berl. Sitzungsber. 1886, S. 707.) Dann ist \(\sum\varepsilon_\delta = 0\), falls \(\delta\) alle Divisoren einer gegebenen Zahl \(k\) durchläuft, die \(> 1\) ist. Multiplicirt man nun die obige Gleichung mit \(\varepsilon_\delta\) und summirt nach \(\delta\) über alle Divisoren von \(g\), so erhält man
\[\frac{gh}{s}\sum\limits_{\delta} \frac{\varepsilon_\delta\mu(G^\delta)}{\delta} = \sum\limits_{d,\,\delta} \frac{\varepsilon_\delta\chi(G^{\frac{g}{d}})\varphi(d)}{\sigma(G^{\frac{g}{d}})}.\]
Auf der rechten Seite durchlaufen \(d\) und \(\delta\) alle Paare (gleicher oder verschiedener) Zahlen, für welche das Product \(d\delta\) in \(g\) aufgeht. Für einen bestimmten Werth von \(d\) durchläuft daher \(\delta\) alle Divisoren von \(\frac{g}{d}\), und mithin ist \(\sum\limits_{\delta}\varepsilon_\delta = 0\), ausser wenn \(d = g\) ist. Demnach ist jene Summe gleich \(\frac{\chi(G)\varphi(g)}{\sigma(G)}\), und folglich ist
\[\frac{s}{h}\frac{\varphi(g)}{g}\frac{\chi(G)}{\sigma(G)} = \sum\limits_{\delta} \frac{\varepsilon_\delta\mu(G^\delta)}{\delta}, \tag{10.}\] \NFolio{F34}{281}oder wenn \(p\), \(q\), \(r\), \(\ldots\) die verschiedenen in \(g\) enthaltenen Primzahlen sind,
\[\frac{\chi(G)}{\sigma(G)}\,\frac{s}{h}\,\prod\limits_{p}\left(1-\frac{1}{p}\right) = \mu(G)-\sum\limits_{p}\frac{\mu(G^{p})}{p}+\sum\limits_{p,q}\frac{\mu(G^{pq})}{pq}-\sum\limits_{p,q,r}\frac{\mu(G^{pqr})}{pqr}+\cdots. \tag{11.}\]
Setzt man in dieser Gleichung für \(\sigma(G)\) seinen Werth aus Formel \Go{de-q-F34-6-6}{(6.)}, \Go{de-F34-s6}{§ 6} ein, so liefert sie den Werth von \(\chi(G)\), also, falls \(G\) die \(\lambda\)te Klasse repräsentirt, die Zahl \(h_{\lambda}\) ausgedrückt durch die \(l\) Zahlen
\[m_1 = \mu(G_1), \quad \ldots \quad m_l = \mu(G_l).\]

\Head{\SecMark{F34-s3}{§ 3}§ 3.}
In der Gruppe \(\mathfrak{S}\) von der Ordnung \(s\) seien enthalten die beiden Gruppen \(\mathfrak{G}\) und \(\mathfrak{H}\) von den Ordnungen \(g\) und \(h\). Ist \(S\) irgend ein bestimmtes Element von \(\mathfrak{S}\), durchläuft \(G\) die Elemente von \(\mathfrak{G}\) und \(H\) die von \(\mathfrak{H}\), so stellt \(GSH\) jedes Element von \(\mathfrak{S}\) dar, das \(\sim S\) (modd. \(\mathfrak{G}\), \(\mathfrak{H}\)) ist, und, wie in \Go{de-F34-s1}{§ 1} gezeigt ist, jedes \(d\) Mal, wo \(d\) die Anzahl der Lösungen der Gleichung \(GSH = S\) oder \(S^{-1}GS = H^{-1}\) ist, wo also \(d\) die Ordnung des grössten gemeinsamen Divisors der beiden Gruppen \(\mathfrak{H}\) und \(S^{-1}\mathfrak{G}S\) ist. Die Anzahl der verschiedenen Elemente von \(\mathfrak{S}\), die \(\sim S\) (modd. \(\mathfrak{G}\), \(\mathfrak{H}\)) sind, ist folglich \(c = \frac{gh}{d}\). Die Zahl \(d\) ist ein gemeinsamer Divisor, und mithin die Zahl \(c\) ein gemeinsames Vielfaches der beiden Zahlen \(g\) und \(h\). Setzt man also \(h = df\), so ist \(c = fg\), die Zahl \(h\) ist durch \(f\) theilbar und \(g\) durch \(\frac{h}{f}\), und die Ordnung des grössten gemeinsamen Divisors der beiden Gruppen \(\mathfrak{H}\) und \(S^{-1}\mathfrak{G}S\) ist gleich \(\frac{h}{f}\).

Zerfallen die \(s\) Elemente von \(\mathfrak{S}\) nach dem Doppelmodul \(\mathfrak{G}\), \(\mathfrak{H}\) in \(m\) Klassen, von denen die erste \(f_1 g\), die zweite \(f_2 g\), \(\ldots\) die \(m\)te \(f_m g\) Elemente enthält, so ist \(f_1 g+f_2 g+\cdots+f_m g = s\) oder\FA{q-F34-3-1}
\[f_1+f_2+\cdots+f_m = \frac{s}{g}. \tag{1.}\]
Ist \(S_{\mu}\) ein Element der \(\mu\)ten Klasse und \(d_{\mu}\) die Ordnung des grössten gemeinsamen Divisors von \(\mathfrak{H}\) und \(S_{\mu}^{-1}\mathfrak{G}S_{\mu}\), so ist
\[d_{\mu}f_{\mu} = h \tag{2.}\]
und mithin
\[\frac{1}{d_1}+\frac{1}{d_2}+\cdots+\frac{1}{d_m} = \frac{s}{gh}. \tag{3.}\] \NFolio{F34}{282}Aus diesen Bemerkungen ergeben sich einige sehr wichtige von Herrn \emph{Sylow} (Math. Ann. Bd. 5) gefundene Sätze:

I. \emph{Ist \(p^{\sigma}\) die höchste Potenz der Primzahl \(p\), welche in der Ordnung der Gruppe \(\mathfrak{S}\) aufgeht, und ist \(\mathfrak{G}\) eine Untergruppe von \(\mathfrak{S}\), deren Ordnung \(p^{\sigma}\) ist, so ist jede Untergruppe \(\mathfrak{H}\) von \(\mathfrak{S}\), deren Ordnung \(p^{\nu}\) ist, einer Untergruppe von \(\mathfrak{G}\) ähnlich, und es giebt in \(\mathfrak{S}\) ein solches Element \(S\), dass \(S\mathfrak{H}S^{-1}\) eine Untergruppe von \(\mathfrak{G}\) ist.}

\emph{Ist \(p^{\sigma}\) die höchste Potenz der Primzahl \(p\), welche in der Ordnung der Gruppe \(\mathfrak{S}\) aufgeht, so sind je zwei Untergruppen \(\mathfrak{G}\) und \(\mathfrak{H}\) von \(\mathfrak{S}\), deren Ordnungen gleich \(p^{\sigma}\) sind, einander ähnlich, und es giebt in \(\mathfrak{S}\) ein solches Element \(S\), dass \(S^{-1}\mathfrak{G}S = \mathfrak{H}\) ist.}

Da \(\frac{s}{g} = \frac{s}{p^{\sigma}}\) nicht durch \(p\) theilbar ist, so können der Formel \Go{de-q-F34-3-1}{(1.)} zufolge die Zahlen \(f_{\mu}\) nicht sämmtlich durch \(p\) theilbar sein. Da aber \(f_{\mu}\) ein Divisor von \(h = p^{\nu}\) ist, so muss, falls \(f_{\mu}\) nicht durch \(p\) theilbar ist, \(f_{\mu} = 1\) sein. Ist dann \(S\) ein Element der \(\mu\)ten Klasse, so hat der grösste gemeinsame Divisor der beiden Gruppen \(\mathfrak{H}\) und \(S^{-1}\mathfrak{G}S\) die Ordnung \(\frac{h}{f_{\mu}} = h\), und folglich ist \(\mathfrak{H}\) eine Untergruppe von \(S^{-1}\mathfrak{G}S\), und \(S\mathfrak{H}S^{-1}\) ist ein Divisor von \(\mathfrak{G}\). Ist \(\nu = \sigma\), so ist daher \(S^{-1}\mathfrak{G}S = \mathfrak{H}\).

II. \emph{Eine Gruppe, deren Ordnung durch die \(\lambda\)te Potenz einer Primzahl \(p\) theilbar ist, enthält eine Untergruppe der Ordnung \(p^{\lambda}\).}

Der Beweis dieses Satzes stützt sich auf folgendes Lemma:

Enthält eine Gruppe \(\mathfrak{S}\) der Ordnung \(s\) einen Divisor der Ordnung \(p^{\sigma}\), wo \(p^{\sigma}\) die höchste in \(s\) aufgehende Potenz der Primzahl \(p\) ist, so enthält auch jede in \(\mathfrak{S}\) enthaltene Gruppe \(\mathfrak{H}\) der Ordnung \(h\) einen Divisor der Ordnung \(p^{\nu}\), wo \(p^{\nu}\) die höchste in \(h\) aufgehende Potenz von \(p\) ist.

Ist \(\mathfrak{G}\) eine in \(\mathfrak{S}\) enthaltene Gruppe der Ordnung \(g = p^{\sigma}\), so ist \(\frac{s}{g}\) nicht durch \(p\) theilbar, und mithin können der Formel \Go{de-q-F34-3-1}{(1.)} zufolge die Zahlen \(f_{\mu}\) nicht sämmtlich durch \(p\) theilbar sein. Ist aber \(f_{\mu}\) nicht durch \(p\) theilbar, so muss die ganze Zahl \(d_{\mu} = \frac{h}{f_{\mu}}\), weil sie in \(g = p^{\sigma}\) aufgeht, gleich \(p^{\nu}\) sein. Ist dann \(S\) ein Element der \(\mu\)ten Klasse, so ist der grösste gemeinsame Divisor der beiden Gruppen \(\mathfrak{H}\) und \(S^{-1}\mathfrak{G}S\) eine Untergruppe von \(\mathfrak{H}\), deren Ordnung gleich \(d_{\mu} = p^{\nu}\) ist.

Die Elemente jeder Gruppe \(\mathfrak{H}\) können als Substitutionen einer gewissen Anzahl von Symbolen aufgefasst werden. Ist diese Anzahl \(n\), so ist \NFolio{F34}{283}\(\mathfrak{H}\) in der Gruppe \(\mathfrak{S}\) enthalten, die aus sämmtlichen \(n! = s\) Substitutionen der \(n\) Symbole gebildet wird. Da diese Gruppe \(\mathfrak{S}\), wie \emph{Cauchy} gezeigt hat, eine Untergruppe \(\mathfrak{G}\) der Ordnung \(p^{\sigma}\) enthält, so ist damit bewiesen, dass auch jede Gruppe \(\mathfrak{H}\) eine Untergruppe der Ordnung \(p^{\nu}\) enthält, falls \(p^{\nu}\) die höchste in \(h\) aufgehende Potenz von \(p\) ist. Zugleich ergiebt sich aus dem obigen Beweise (oder auch aus Satz I.), dass diese Untergruppe einer Untergruppe von \(\mathfrak{G}\) ähnlich ist\Fn{Der obige Beweis ist, abgesehen von der Vereinfachung, die durch die abstracte Form der Einkleidung gewonnen ist, mit dem identisch, welchen Herr \emph{Netto}, Math. Ann. Bd. 13 entwickelt hat, ebenso wie die Beweise der Sätze I. und III. mit denen, welche Herr \emph{Sylow} l. c. für dieselben gegeben hat.}.

Zum vollständigen Beweise des Satzes II. ist daher nur noch erforderlich zu zeigen, dass jede Gruppe der Ordnung \(p^{\nu}\) eine Untergruppe der Ordnung \(p^{\lambda}\) enthält, wo \(\lambda < \nu\) ist. Dazu genügt der Nachweis, dass jede Gruppe \(\mathfrak{H}\) der Ordnung \(h = p^{\nu}\) eine Untergruppe der Ordnung \(p^{\nu-1}\) enthält. \emph{Cauchy} hat gezeigt, dass die symmetrische Gruppe \(\mathfrak{S}\) eine Reihe von Untergruppen \(\mathfrak{G}_{\sigma}\), \(\mathfrak{G}_{\sigma-1}\), \(\ldots\) \(\mathfrak{G}_1\) enthält, deren Ordnungen \(p^{\sigma}\), \(p^{\sigma-1}\), \(\ldots\) \(p\) sind, und von denen jede ein Divisor der vorhergehenden ist. Wie oben bewiesen, ist jede Gruppe \(\mathfrak{H}\) der Ordnung \(h = p^{\nu}\) einer Untergruppe der Ordnung \(p^{\nu}\) von \(\mathfrak{G}_{\sigma}\) ähnlich. Ist \(\mathfrak{H}\) der Gruppe \(\mathfrak{G}_{\nu}\) ähnlich, giebt es also eine solche Substitution \(S\), dass \(S^{-1}\mathfrak{G}_{\nu}S = \mathfrak{H}\) ist, so enthält \(\mathfrak{H}\) die Untergruppe \(S^{-1}\mathfrak{G}_{\nu-1}S\) der Ordnung \(p^{\nu-1}\). Ist \(\mathfrak{H}\) aber nicht der Gruppe \(\mathfrak{G}_{\nu}\) ähnlich, so sei \(\varrho\) die kleinste Zahl, für welche \(\mathfrak{H}\) einer Untergruppe von \(\mathfrak{G}_{\varrho}\) ähnlich ist. Dann ist \(\nu < \varrho \leq \sigma\), und es giebt eine solche Substitution \(S\), dass \(\mathfrak{H}\) in \(S^{-1}\mathfrak{G}_{\varrho}S\) enthalten ist. Ich will nun die Bezeichnung ändern und mit \(\mathfrak{S}\) und \(\mathfrak{G}\) die Gruppen bezeichnen, die ich eben \(S^{-1}\mathfrak{G}_{\varrho}S\) und \(S^{-1}\mathfrak{G}_{\varrho-1}S\) nannte.

Dann enthält die Gruppe \(\mathfrak{S}\) der Ordnung \(s = p^{\varrho}\) die beiden Gruppen \(\mathfrak{G}\) und \(\mathfrak{H}\) der Ordnungen \(g = p^{\varrho-1}\) und \(h = p^{\nu}\), wo \(\nu \leq \varrho-1\) ist, und \(\mathfrak{H}\) ist keiner Untergruppe von \(\mathfrak{G}\) ähnlich. In der Formel \Go{de-q-F34-3-1}{(1.)}, die ich jetzt auf diese drei Gruppen anwende, kann dann keine der Zahlen \(f_{\mu} = 1\) sein. Denn wäre \(f_{\mu} = 1\) und \(S\) ein Element der \(\mu\)ten Klasse, so hätte der grösste gemeinsame Divisor der beiden Gruppen \(\mathfrak{H}\) und \(S^{-1}\mathfrak{G}S\) die Ordnung \(\frac{h}{f_{\mu}} = h\), und folglich wäre \(\mathfrak{H}\) ein Divisor von \(S^{-1}\mathfrak{G}S\), wider die Voraussetzung. Ferner sind die Zahlen \(f_{\mu}\) sämmtlich Divisoren von \(h = p^{\nu}\), und \NFolio{F34}{284}endlich ist \(f_1+f_2+\cdots+f_m = \frac{h}{g} = p\)\Sic{f289}. Daher muss \(m = 1\) und \(f_1 = p\) sein. Der grösste gemeinsame Divisor von \(\mathfrak{H}\) und \(\mathfrak{G}\) (\(= E^{-1}\mathfrak{G}E\), wo \(E\) die identische Substitution ist), ist folglich eine Untergruppe von \(\mathfrak{H}\), deren Ordnung gleich \(\frac{h}{f_1} = p^{\nu-1}\) ist. Aus den Sätzen I. und II. ergiebt sich die Folgerung:

\emph{Ist \(p^{\nu}\) die höchste Potenz der Primzahl \(p\), welche in der Ordnung einer Gruppe \(\mathfrak{H}\) aufgeht, und ist \(\lambda < \nu\), so ist jede Untergruppe der Ordnung \(p^{\lambda}\) von \(\mathfrak{H}\) in einer Untergruppe der Ordnung \(p^{\nu}\) von \(\mathfrak{H}\) enthalten.}

III. \emph{Ist \(p^{\sigma}\) die höchste Potenz der Primzahl \(p\), welche in der Ordnung einer Gruppe aufgeht, so ist die Anzahl der verschiedenen in ihr enthaltenen Untergruppen der Ordnung \(p^{\sigma}\) congruent \(1 \pmod{p}\).}

Ist \(\mathfrak{S}\) eine beliebige Gruppe, \(s\) ihre Ordnung, und \(p^{\sigma}\) die höchste in \(s\) aufgehende Potenz von \(p\), so enthält \(\mathfrak{S}\) eine Untergruppe \(\mathfrak{H}\) der Ordnung \(h = p^{\sigma}\). Alle Elemente \(G\) von \(\mathfrak{S}\), welche der Bedingung \(G^{-1}\mathfrak{H}G = \mathfrak{H}\) genügen, bilden eine Gruppe \(\mathfrak{G}\), die \(\mathfrak{H}\) enthält. Ist \(g\) ihre Ordnung, so ist \(\frac{s}{g}\) die Anzahl der verschiedenen Gruppen, welche \(S^{-1}\mathfrak{H}S\) darstellt, falls \(S\) alle Elemente von \(\mathfrak{S}\) durchläuft, und folglich nach Satz I. auch die Anzahl aller verschiedenen in \(\mathfrak{S}\) enthaltenen Gruppen der Ordnung \(p^{\sigma}\).

Gehört das Element \(E\) der ersten Klasse an, so wird dieselbe, weil \(\mathfrak{H}\) ein Divisor von \(\mathfrak{G}\) ist, von den \(g\) Elementen der Gruppe \(\mathfrak{G}\) gebildet. Da diese Klasse \(f_1 g\) Elemente enthält, so ist folglich \(f_1 = 1\). Ist aber \(\mu > 1\), so ist \(f_{\mu}\) ein Divisor von \(h = p^{\sigma}\) und nicht gleich 1. Denn ist \(f_{\mu} = 1\), und \(S\) ein Element der \(\mu\)ten Klasse, so hat der grösste gemeinsame Divisor der beiden Gruppen \(\mathfrak{H}\) und \(S^{-1}\mathfrak{G}S\) die Ordnung \(\frac{h}{f_{\mu}} = h\). Folglich ist \(\mathfrak{H}\) ein Divisor von \(S^{-1}\mathfrak{G}S\) und \(\mathfrak{H}' = S\mathfrak{H}S^{-1}\) ein Divisor von \(\mathfrak{G}\), dessen Ordnung gleich \(p^{\sigma}\) ist. Da \(p^{\sigma}\) die höchste in \(g\) aufgehende Potenz von \(p\) ist, so giebt es nach Satz I. in \(\mathfrak{G}\) ein Element \(G\), welches der Bedingung \(G^{-1}\mathfrak{H}G = \mathfrak{H}'\) genügt. Da andererseits jedes Element \(G\) von \(\mathfrak{G}\) die Gleichung \(G^{-1}\mathfrak{H}G = \mathfrak{H}\) befriedigt, so ist \(\mathfrak{H}' = \mathfrak{H}\), also \(S\mathfrak{H}S^{-1} = \mathfrak{H}\), und folglich ist \(S\) ein Element von \(\mathfrak{G}\), gehört also der ersten, und nicht der \(\mu\)ten Klasse an. Von den Zahlen \(f_1\), \(f_2\), \(\ldots\) \(f_m\) ist also eine und nur eine gleich 1, die übrigen sind durch \(p\) theilbar und mithin ist
\[\frac{s}{g} = f_1+f_2+\cdots+f_m \equiv 1 \pmod{p}.\]

\NFolio{F34}{285}IV. \emph{Ist die Ordnung \(s\) einer Gruppe eine Potenz einer Primzahl \(p\), so ist jeder ihrer Divisoren, dessen Ordnung gleich \(\frac{s}{p}\) ist, eine monotypische Untergruppe.}

Eine Untergruppe \(\mathfrak{G}\) von \(\mathfrak{S}\) nenne ich eine \emph{monotypische}, wenn \(\mathfrak{G}\) mit jedem Elemente von \(\mathfrak{S}\) vertauschbar ist. Sei \(\mathfrak{G}\) eine in \(\mathfrak{S}\) enthaltene Gruppe der Ordnung \(g=\frac{s}{p}\), sei \(S\) irgend ein Element von \(\mathfrak{S}\) und \(S^{-1}\mathfrak{G}S=\mathfrak{H}\). Der grösste gemeinsame Divisor der beiden Gruppen \(\mathfrak{H}\) und \(S^{-1}\mathfrak{G}S\) hat also die Ordnung \(h=g\). Gehört \(S\) der ersten Klasse an, so ist folglich \(\frac{h}{f_1}=h\) und mithin \(f_1=1\). Jede der \(m\) Zahlen \(f_\mu\) ist ein Divisor von \(h\), also eine Potenz von \(p\). Da aber \(1+f_2+\cdots+f_m=\frac{s}{g}=p\) ist, so sind die Zahlen \(f_\mu\) alle gleich 1. Gehört also das Hauptelement \(E\) der \(\mu\)ten Klasse an, so hat der grösste gemeinsame Divisor von \(\mathfrak{H}\) und \(\mathfrak{G}\) \((=E^{-1}\mathfrak{G}E)\) die Ordnung \(\frac{h}{f_\mu}=h\), und daher ist \(\mathfrak{G}=\mathfrak{H}\), also \(S^{-1}\mathfrak{G}S=\mathfrak{G}\). Folglich ist \(\mathfrak{G}\) eine monotypische Untergruppe von \(\mathfrak{S}\).

\Head{\SecMark{F34-s4}{§ 4}§ 4.}
Sei \(\mathfrak{S}\) die Gruppe aller \(s=n!\) Substitutionen von \(n\) Symbolen (Unbestimmten) \(x_1,\penalty300  x_2,\penalty300  \ldots x_n\), seien \(\mathfrak{G}\) und \(\mathfrak{H}\) zwei Untergruppen von \(\mathfrak{S}\), \(g\) und \(h\) ihre Ordnungen und sei \(\varphi(x_1,\penalty300  x_2,\penalty300  \ldots x_n)\) eine rationale Function der \(n\) Unbestimmten, die bei den Substitutionen von \(\mathfrak{G}\) ungeändert bleibt, sich aber bei jeder andern Substitution ändert. Seien
\[\varphi_1, \quad \varphi_2, \quad \varphi_3, \quad \ldots \quad \varphi_{\frac{s}{g}}\]
die \(\frac{s}{g}\) verschiedenen Functionen, in welche \(\varphi\) durch die Substitutionen von \(\mathfrak{S}\) übergeht. Geht \(\varphi_\alpha\) durch die Substitutionen der Gruppe \(\mathfrak{H}\) in \(\varphi_\alpha,\penalty300  \varphi_\beta,\penalty300  \ldots \varphi_\varkappa\), also auch jede dieser Functionen in jede andere über, so nenne ich dieselben ein \emph{System conjugirter Functionen} (in Bezug auf \(\mathfrak{H}\)). Damit zwei Substitutionen \(A\) und \(B\) von \(\mathfrak{S}\) congruent seien (modd. \(\mathfrak{G}\), \(\mathfrak{H}\)), muss es in \(\mathfrak{G}\) und \(\mathfrak{H}\) zwei Substitutionen \(G\) und \(H\) geben, die der Gleichung \(G^{-1}AH=B\) genügen. Wird \(\varphi\) durch die Substitutionen \(A\) und \(B\) in \(\varphi_\alpha\) und \(\varphi_\beta\) transformirt, so führt \(H=A^{-1}GB\) die Function \(\varphi_\alpha\) in \(\varphi_\beta\) über, und mithin sind \(\varphi_\alpha\) und \(\varphi_\beta\) conjugirte Functionen. Sind umgekehrt \(\varphi_\alpha\) und \(\varphi_\beta\) \NFolio{F34}{286}zwei solche Functionen, und ist \(H\) eine Substitution von \(\mathfrak{H}\), die \(\varphi_\alpha\) in \(\varphi_\beta\) überführt, so lässt \(AHB^{-1}\) die Function \(\varphi\) ungeändert und ist daher einer Substitution \(G\) der Gruppe \(\mathfrak{G}\) gleich. Die Zahl \(m=(\mathfrak{S}:\mathfrak{G}, \mathfrak{H})\) ist folglich die Anzahl der Systeme von Functionen, die in Bezug auf \(\mathfrak{H}\) conjugirt sind. Um das erhaltene Resultat algebraisch auszudrücken, erinnere ich an folgenden Satz (\emph{Jordan}, Traité des substitutions, § 366):

Ist \(\mathfrak{H}\) die Gruppe der Gleichung \(n\)ten Grades \(f(x)=0\), deren Wurzeln \(x_1,\penalty300  x_2,\penalty300  \ldots x_n\) unter einander verschieden sind, so genügt eine rationale Function dieser Wurzeln \(\varphi(x_1,\penalty300  x_2,\penalty300  \ldots x_n)\), deren Gruppe \(\mathfrak{G}\) ist, einer irreductibeln Gleichung vom Grade \((\mathfrak{H}:\mathfrak{G})\) mit rationalen Coefficienten. Sind \(A,\penalty300  B,\penalty300  \ldots\) die \((\mathfrak{H}:\mathfrak{G})\) (modd. \(\mathfrak{G}\), \(\mathfrak{E}\)) verschiedenen Substitutionen von \(\mathfrak{H}\), so sind \(\varphi_A,\penalty300  \varphi_B,\penalty300  \ldots\) die Wurzeln dieser Gleichung.

Sind also \(x_1,\penalty300  x_2,\penalty300  \ldots x_n\) verschiedene irrationale Grössen, sind aber die Coefficienten der Function \(f(x)=(x-x_1)\ldots(x-x_n)\) rational, und ist \(\mathfrak{H}\) die Gruppe der Gleichung \(f(x)=0\), so zerfällt die Function \((y-\varphi_1)\ldots(y-\varphi_{\frac{s}{g}})\), deren Coefficienten rational sind, in \(m\) irreductible Factoren, deren Grade die in \Go{de-F34-s3}{§ 3} definirten Zahlen \(f_1,\penalty300  f_2,\penalty300  \ldots f_m\) sind.

Nach Formel \Go{de-q-F34-2-5}{(5.)} \Go{de-F34-s2}{§ 2} ist nun die Zahl \(m\), deren Bedeutung soeben klargelegt ist, durch die Gleichung\FA{q-F34-4-1}
\[hm=\sum\limits_{\nu}{}_{1}^{\frac{s}{g}}d_\nu=\sum\limits_{\lambda}{}_{1}^{\frac{s}{g}}\lambda h_\lambda \tag{1.}\]
bestimmt. Hier ist \(d_\nu\) die Anzahl der Lösungen der Gleichung \(H=S_\nu^{-1}GS_\nu\). Wenn aber \(G\) die Function \(\varphi\) ungeändert lässt, und \(\varphi\) durch die Substitution \(S_\nu\) in \(\varphi_\nu\) übergeht, so lässt \(S_\nu^{-1}GS_\nu\) die Function \(\varphi_\nu\) ungeändert. Es ergiebt sich also der Satz:

I. \emph{Ist \(\mathfrak{H}\) die Gruppe einer Gleichung ohne quadratischen Factor, \(\mathfrak{G}\) die Gruppe einer rationalen Function ihrer Wurzeln \(\varphi\), \(\mathfrak{S}\) die symmetrische Gruppe, und sind \(h\), \(g\), \(s\) die Ordnungen dieser Gruppen, so ist die Anzahl der irreductibeln Factoren der Gleichung, welcher die \(\frac{s}{g}\) verschiedenen Werthe \(\varphi_1,\penalty300  \varphi_2,\penalty300  \ldots \varphi_{\frac{s}{g}}\) von \(\varphi\) genügen, \(m=(\mathfrak{S}:\mathfrak{G}, \mathfrak{H})\). Ist \(h_\lambda\) die Anzahl der Substitutionen von \(\mathfrak{H}\), welche genau \(\lambda\) dieser \(\frac{s}{g}\) Functionen ungeändert lassen, und \(d_\nu\) die Anzahl der Substitutionen von \(\mathfrak{H}\), welche die Function \(\varphi_\nu\) nicht ändern, so ist}
\[hm=\sum\limits_{\nu}{}_{1}^{\frac{s}{g}}d_\nu=\sum\limits_{\lambda}{}_{1}^{\frac{s}{g}}\lambda h_\lambda.\]

\NFolio{F34}{287}Diesen Satz wende ich \emph{erstens} auf den Fall an, wo \(\varphi=x_1\) ist. Dann ist \(\mathfrak{G}\) die Gruppe der \(g=(n-1)!\) Substitutionen, die \(x_1\) ungeändert lassen, \(m\) die Anzahl der irreductibeln Factoren der Gleichung \(f(x)=0\), deren Gruppe \(\mathfrak{H}\) ist, und \(d_\nu\) die Anzahl der Substitutionen von \(\mathfrak{H}\), welche \(x_\nu\) nicht ändern. Die Formel \Go{de-q-F34-4-1}{(1.)} besagt also für diesen Fall:

II. \emph{Ist eine Substitutionsgruppe der Ordnung \(h\) in \(m\) transitive Gruppen zerlegbar, so ist die Summe der Anzahl der Symbole, die in den einzelnen Substitutionen der Gruppe ungeändert bleiben, gleich \(hm\).}

\emph{Damit eine Gruppe transitiv sei, ist nothwendig und hinreichend, dass die Summe der Anzahl der Symbole, die in den einzelnen Substitutionen der Gruppe ungeändert bleiben, der Ordnung der Gruppe gleich ist.}

Ist \(h_\lambda\) die Anzahl der Substitutionen von \(\mathfrak{H}\), die genau \(\lambda\) Symbole ungeändert lassen, und ist \(m_0=1\), so ist\FA{q-F34-4-2}
\[hm_0=\sum\limits_{\lambda}{}_{0}^{n}h_\lambda. \tag{2.}\]
Bezeichnet man ferner die Zahl \(m\) für den betrachteten Fall mit \(m_1\), so ist\FA{q-F34-4-3}
\[hm_1=\sum\limits_{\lambda}{}_{1}^{n}\lambda h_\lambda=\sum\limits_{\varrho}{}_{1}^{n}d_\varrho. \tag{3.}\]

\emph{Zweitens} nehme ich an, dass \(\mathfrak{G}\) die Gruppe der \(g=(n-2)!\) Substitutionen ist, welche die Function \(\varphi=ax_1+bx_2\) nicht ändern, wo \(a\) und \(b\) willkürliche Constanten sind. Betrachtet man alle \(n(n-1)\) Paare von je zwei verschiedenen Symbolen (wobei \(x_\alpha, x_\beta\) und \(x_\beta, x_\alpha\) als verschiedene Paare gerechnet sind), und nennt man \((x_\alpha,\penalty300  x_\beta),\penalty300  (x_\gamma,\penalty300  x_\delta),\penalty300  \ldots (x_\iota,\penalty300  x_\varkappa)\) ein \emph{System conjugirter Paare}, wenn durch die Substitutionen von \(\mathfrak{H}\) jedes dieser Paare in jedes andere übergeführt wird, so ist \(m_2=(\mathfrak{S}:\mathfrak{G}, \mathfrak{H})\) die Anzahl der Systeme conjugirter Paare von Symbolen. Ist nun \(d_{\varrho\sigma}\) \((\varrho\gtrless\sigma)\) die Anzahl der Substitutionen von \(\mathfrak{H}\), welche \(ax_\varrho+bx_\sigma\) ungeändert lassen, so ist \(hm_2=\sum d_{\varrho\sigma}\). (In dieser Summe ist \(d_{\varrho\sigma}=d_{\sigma\varrho}\), weil \(d_{\varrho\sigma}\) die Anzahl der Substitutionen von \(\mathfrak{H}\) ist, die \(x_\varrho\) und \(x_\sigma\) ungeändert lassen.) Ist \(d^{(\lambda)}_{\varrho\sigma}\) die Anzahl der Substitutionen von \(\mathfrak{H}\), welche ausser den beiden (verschiedenen) Symbolen \(x_\varrho\) und \(x_\sigma\) noch genau \(\lambda-2\) andere Symbole ungeändert lassen, so ist offenbar
\[\sum\limits_{\varrho,\sigma}d^{(\lambda)}_{\varrho\sigma}=\lambda(\lambda-1)h_\lambda\]
und daher
\[\sum\limits_{\lambda}{}_{2}^{n}\lambda(\lambda-1)h_\lambda=\sum\limits_{\lambda}(\sum\limits_{\varrho,\sigma}d^{(\lambda)}_{\varrho\sigma})=\sum\limits_{\varrho,\sigma}(\sum\limits_{\lambda}d^{(\lambda)}_{\varrho\sigma})=\sum\limits_{\varrho,\sigma}d_{\varrho\sigma}=hm_2,\]
also
\[hm_2=\sum\limits_{\lambda}{}_{2}^{n}\lambda(\lambda-1)h_\lambda=\sum d_{\varrho\sigma}. \tag{4.}\] \NFolio{F34}{288}In derselben Weise findet man die Gleichung
\[hm_3=\sum\limits_{\lambda}{}_{3}^{n}\lambda(\lambda-1)(\lambda-2)h_\lambda=\sum d_{\varrho\sigma\tau}, \tag{5.}\]
wo \(m_3\) die Anzahl der Systeme conjugirter Tripel von Symbolen ist, und allgemein\FA{q-F34-4-6}
\[hm_\mu=\sum\limits_{\lambda}{}_{0}^{n}\lambda(\lambda-1)(\lambda-2)\ldots(\lambda-\mu+1)h_\lambda=\sum d_{\varrho_1\varrho_2\ldots\varrho_\mu} \qquad (\mu=0, 1, \ldots n) \tag{6.}\]
oder\FA{q-F34-4-7}
\[\frac{hm_\mu}{\mu!}=\sum\limits_{\lambda}\binom{\lambda}{\mu}h_\lambda=h_\mu+\binom{\mu+1}{\mu}h_{\mu+1}+\binom{\mu+2}{\mu}h_{\mu+2}+\cdots+\binom{n}{\mu}h_n. \tag{7.}\]
Daher ist
\[\sum\limits_{\mu}{}_{0}^{n}\frac{hm_\mu}{\mu!}x^\mu=\sum\limits_{\lambda}h_\lambda\left(\sum\limits_{\mu}\binom{\lambda}{\mu}x^\mu\right),\]
also
\[\sum\limits_{\mu}{}_{0}^{n}\frac{hm_\mu}{\mu!}x^\mu=\sum\limits_{\lambda}{}_{0}^{n}h_\lambda(x+1)^\lambda, \tag{8.}\]
mithin auch
\[\sum\frac{hm_\mu}{\mu!}(x-1)^\mu=\sum\limits_{\lambda}h_\lambda x^\lambda.\]
Durch Coefficientenvergleichung ergiebt sich daraus die Formel\FA{q-F34-4-9}
\[\frac{\lambda!h_\lambda}{h}=m_\lambda-m_{\lambda+1}+\frac{m_{\lambda+2}}{1\ldotp 2}-\frac{m_{\lambda+3}}{1\ldotp 2\ldotp 3}+\cdots+\frac{(-1)^{n-\lambda}m_n}{(n-\lambda)!}. \tag{9.}\]

Wegen der Wichtigkeit der Formeln \Go{de-q-F34-4-6}{(6.)} will ich kurz zeigen, wie sie direct zu beweisen sind, d. h. wie sich die Ueberlegungen aus der Gruppentheorie, die ich in \Go{de-F34-s1}{§ 1} angestellt habe, in der Substitutionentheorie darstellen. Der Einfachheit halber beschränke ich mich auf die Formel \Go{de-q-F34-4-3}{(3.)}. Dabei benutze ich folgenden Hülfssatz (Traité des substitutions, § 44):

Ist \(d\) die Anzahl derjenigen Substitutionen einer Gruppe \(\mathfrak{H}\) der Ordnung \(h\), welche die \(\mu\) Symbole \(x_1,\penalty300  x_2,\penalty300  \ldots x_\mu\) ungeändert lassen, und \(c\) die Anzahl der verschiedenen Systeme von Plätzen, auf welche diese Symbole durch die Substitutionen von \(\mathfrak{H}\) geführt werden, so ist \(cd=h\).

Ist also \(c_\nu\) die Anzahl der Plätze, auf welche die Substitutionen von \(\mathfrak{H}\) das Symbol \(x_\nu\) führen, und \(d_\nu\) die Anzahl der Substitutionen von \(\mathfrak{H}\), welche \(x_\nu\) ungeändert lassen, so ist \(c_\nu d_\nu=h\). Ist \(x_\alpha,\penalty300  x_\beta,\penalty300  \ldots x_\varkappa\) ein System conjugirter Symbole, so kann jedes derselben durch die Substitutionen von \(\mathfrak{H}\) in jedes andere, aber in kein weiteres übergeführt werden, und mithin ist die Anzahl dieser Symbole gleich \(c_\alpha=c_\beta=\cdots=c_\varkappa\). Folglich ist auch \(d_\alpha=d_\beta=\cdots=d_\varkappa\) und daher \(d_\alpha+d_\beta+\cdots+d_\varkappa=c_\alpha d_\alpha=h\). Für jedes System \NFolio{F34}{289}conjugirter Symbole hat also die analoge Summe denselben Werth \(h\). Mithin ist
\[\sum\limits_{\nu}{}_1^n d_\nu = hm,\]
wo \(m\) die Anzahl jener Systeme ist\Fn{Ist \(m = 1\), so lässt sich die obige Deduction noch weiter vereinfachen. Für diesen speciellen Fall \(m_\mu = 1\) hat schon \emph{Cauchy} die Formel \Go{de-q-F34-4-6}{(6.)} gefunden. (\emph{C.} pag. 986.)}.

\Head{\SecMark{F34-s5}{§ 5}§ 5.}
Für jede Gruppe \(\mathfrak{H}\) ist
\[h_n = 1, \quad h_{n-1} = 0. \tag{1.}\]
Nach Formel \Go{de-q-F34-4-9}{(9.)}, \Go{de-F34-s4}{§ 4} ist aber für \(\lambda = n\) und \(n-1\)
\[\frac{n!}{h}h_n = m_n \text{ und } \frac{(n-1)!}{h}h_{n-1} = m_{n-1}-m_n.\]
Daher ist für jede Gruppe\FA{q-F34-5-2}
\[m_{n-1} = m_n = \frac{n!}{h}. \tag{2.}\]
Demnach ist \(m_n\) gleich der Anzahl der verschiedenen Werthe einer Function von \(n\) Unbestimmten, deren Gruppe \(\mathfrak{H}\) ist. Enthält \(\mathfrak{H}\) nur \emph{eigentliche} Substitutionen, so ist auch \(h_{n-2} = 0\), also, weil \(\frac{(n-2)!}{h}h_{n-2} = m_{n-2}-m_{n-1}+\frac{m_n}{2}\) ist,\FA{q-F34-5-3}
\[h_{n-2} = 0, \quad m_{n-2} = \frac{n!}{2h}. \tag{3.}\]
Nach Formel \Go{de-q-F34-4-7}{(7.)} \Go{de-F34-s4}{§ 4} ist \(hm_\mu\) durch \(\mu!\) theilbar und ferner
\[\frac{hm_\mu}{\mu!} \geq \binom{n}{\mu}h_n\]
oder
\[hm_\mu \geq n(n-1)\ldots(n-\mu+1). \tag{4.}\]
Ist \(\mathfrak{G}_\mu\) die Gruppe der \((n-\mu)!\) Substitutionen, welche die Symbole \(x_1,\penalty300  x_2,\penalty300  \ldots x_\mu\) ungeändert lassen, so ist \(\mathfrak{G}_{\mu+1}\) ein Divisor von \(\mathfrak{G}_\mu\). Da nun \(m_\mu = (\mathfrak{S}:\mathfrak{G}_\mu, \mathfrak{H})\) und \(m_{\mu+1} = (\mathfrak{S}:\mathfrak{G}_{\mu+1}, \mathfrak{H})\) ist, so ist nach Formel \Go{de-q-F34-1-5}{(5.)} und \Go{de-q-F34-1-13}{(13.)}, \Go{de-F34-s1}{§ 1}
\[m_\mu \leq m_{\mu+1}, \quad (n-\mu)m_\mu \geq m_{\mu+1}. \tag{5.}\]
Ist \(\mathfrak{H}'\) eine Untergruppe von \(\mathfrak{H}\), deren Ordnung \(h'\) ist, und für welche die Zeichen \(h'_\lambda\) und \(m'_\mu\) dieselbe Bedeutung haben, wie die Zeichen \(h_\lambda\) und \(m_\mu\) für \(\mathfrak{H}\), so ist offenbar \(h'_\lambda \leq h_\lambda\), und weil \(m'_\mu = (\mathfrak{S}:\mathfrak{G}_\mu, \mathfrak{H}')\) ist, nach Formel \Go{de-q-F34-1-13}{(13.)} \Go{de-F34-s1}{§ 1}
\[m'_\mu \geq m_\mu, \quad h'm'_\mu \leq hm_\mu, \quad h'_\lambda \leq h_\lambda. \tag{6.}\] \NFolio{F34}{290}Ist \(m_1 = 1\), so heisst die Gruppe \(\mathfrak{H}\) \emph{transitiv}; ist \(m_\varkappa = 1\), also auch \(m_{\varkappa-1} = \cdots = m_1 = 1\), so heisst sie \emph{\(\varkappa\)-fach transitiv}. In diesem Falle bilden die Substitutionen von \(\mathfrak{H}\), die \(x_1,\penalty300  x_2,\penalty300  \ldots x_\varkappa\) ungeändert lassen, eine Gruppe \(\mathfrak{H}'\), deren Ordnung \(h'\) durch die Gleichung
\[h = n(n-1)\ldots(n-\varkappa+1)h' \tag{7.}\]
bestimmt ist. Betrachtet man \(\mathfrak{H}'\) als eine Gruppe von Vertauschungen der \(n-\varkappa\) Symbole \(x_{\varkappa+1}, \ldots x_n\) allein, so sei \(h'_\lambda\) die Anzahl der Substitutionen von \(\mathfrak{H}'\), welche (ausser \(x_1 \ldots x_\varkappa\)) genau \(\lambda\) Symbole ungeändert lassen, und sei \(m'_1\) die Anzahl der Systeme conjugirter Symbole, in welche \(x_{\varkappa+1}, \ldots x_n\) in Bezug auf \(\mathfrak{H}'\) zerfallen, \(m'_2\) die Anzahl der Systeme conjugirter Paare u. s. w. Die Gruppe derjenigen Substitutionen von \(\mathfrak{H}\), welche irgend \(\varkappa\) bestimmte Symbole ungeändert lassen, ist der Gruppe \(\mathfrak{H}'\) ähnlich (d. h. von der Form \(H^{-1}\mathfrak{H}'H\)), und enthält daher ebenfalls \(h'_\lambda\) Substitutionen, die genau \(\lambda\) Symbole ungeändert lassen. Solcher Untergruppen von \(\mathfrak{H}\) giebt es \(\binom{n}{\varkappa}\), und daher enthalten sie insgesammt \(\binom{n}{\varkappa}h'_\lambda\) Substitutionen, die genau \(\lambda\) Symbole ungeändert lassen. Dies sind alle Substitutionen von \(\mathfrak{H}\), die genau \(\varkappa+\lambda\) Symbole ungeändert lassen, jede \(\binom{\varkappa+\lambda}{\varkappa}\) Mal gezählt. Folglich ist (Vgl. \emph{Mathieu}, \emph{Liouville} Journal 1861, pag. 304)\FA{q-F34-5-8}
\[\binom{n}{\varkappa}h'_\lambda = \binom{\varkappa+\lambda}{\varkappa}h_{\varkappa+\lambda}, \quad \frac{\lambda!h'_\lambda}{h'} = \frac{(\varkappa+\lambda)!h_{\varkappa+\lambda}}{h}. \tag{8.}\]
Nach Formel \Go{de-q-F34-4-7}{(7.)} \Go{de-F34-s4}{§ 4} ist aber
\[m'_\mu = \sum\limits_{\lambda}{}_\mu^{n-\varkappa} \frac{\lambda!}{(\lambda-\mu)!} \frac{h'_\lambda}{h'} = \sum\limits_{\lambda}{}_\mu^{n-\varkappa} \frac{(\varkappa+\lambda)!}{(\lambda-\mu)!} \frac{h_{\varkappa+\lambda}}{h} = m_{\varkappa+\mu},\]
also
\[m'_\mu = m_{\varkappa+\mu}. \tag{9.}\]
Ist also \(m'_\lambda = 1\), so ist auch \(m_{\varkappa+\lambda} = 1\):

I. \emph{Wenn die Gruppe \((n-\varkappa)\)ten Grades, die von allen denjenigen Substitutionen einer \(\varkappa\)-fach transitiven Gruppe \(n\)ten Grades gebildet wird, welche \(\varkappa\) bestimmte Symbole ungeändert lassen, noch \(\lambda\)-fach transitiv ist, so ist die Gruppe \(n\)ten Grades \((\varkappa+\lambda)\)-fach transitiv.}

Wir haben oben erwähnt, dass für eine beliebige Gruppe \(\mathfrak{H}\) \(m_{\mu-1} \leq m_\mu\) ist, weil zwei Substitutionen, welche (modd. \(\mathfrak{G}_\mu\), \(\mathfrak{H}\)) congruent sind, es auch (modd. \(\mathfrak{G}_{\mu-1}\), \(\mathfrak{H}\)) sind. Daher kann nur dann \(m_{\mu-1} = m_\mu\) sein, wenn je zwei Substitutionen, welche (modd. \(\mathfrak{G}_{\mu-1}\), \(\mathfrak{H}\)) congruent sind, es auch (modd. \(\mathfrak{G}_\mu\), \(\mathfrak{H}\)) sind. Ist dann \(G_{\mu-1}\) eine Substitution, welche \(x_1, \ldots x_{\mu-1}\) \NFolio{F34}{291}ungeändert lässt und \(x_\mu\) in \(x_\lambda\) \((\lambda \geq \mu)\) überführt, so ist \(G_{\mu-1} \sim E\) (modd. \(\mathfrak{G}_{\mu-1}\), \(\mathfrak{H}\)) und folglich auch \(G_{\mu-1} \sim E\) (modd. \(\mathfrak{G}_\mu\), \(\mathfrak{H}\)). Es giebt also in \(\mathfrak{G}_\mu\) und \(\mathfrak{H}\) zwei Substitutionen \(G_\mu\) und \(H\), welche der Bedingung \(G_{\mu-1} = G_\mu H\) oder \(H = G_\mu^{-1}G_{\mu-1}\) genügen. Daher enthält \(\mathfrak{H}\) eine Substitution \(H\), welche \(x_1, \ldots x_{\mu-1}\) ungeändert lässt und \(x_\mu\) in \(x_\lambda\) überführt.

Sind \(x'_1, \ldots x'_n\) die Symbole \(x_1, \ldots x_n\) in einer willkürlichen Anordnung, ist \(\mathfrak{G}'_\mu\) die Gruppe aller Substitutionen, welche \(x'_1, \ldots x'_\mu\) ungeändert lassen, und \(P\) eine Substitution, welche \(x_1, \ldots x_\mu\) in \(x'_1, \ldots x'_\mu\) überführt, so ist \(\mathfrak{G}'_\mu = P^{-1}\mathfrak{G}_\mu P\) und folglich nach Formel \Go{de-q-F34-1-3}{(3.)} \Go{de-F34-s1}{§ 1} \(m_\mu = (\mathfrak{S}:\mathfrak{G}'_\mu, \mathfrak{H})\). Der obigen Deduction zufolge enthält daher \(\mathfrak{H}\) eine Substitution \(\mathfrak{H}\)\Sic{f290}, welche \(\mu-1\) willkürliche Symbole ungeändert lässt und irgend eins der übrigen in ein vorgeschriebenes anderes überführt. Ist \(\mu < n\), so folgt daraus, dass \(\mathfrak{H}\) \(\mu\)-fach transitiv ist. Denn \(\mathfrak{H}\) enthält dann eine Substitution, welche irgend ein Symbol in ein vorgeschriebenes anderes überführt, und ist daher einfach transitiv. Alle Substitutionen von \(\mathfrak{H}\), welche \(x_1\) ungeändert lassen, bilden eine Untergruppe \((n-1)\)ten Grades \(\mathfrak{H}_1\). Diese enthält eine Substitution, welche (ausser \(x_1\) noch) \(\mu-2\) willkürliche Symbole ungeändert lässt und irgend eins der übrigen in ein vorgeschriebenes anderes überführt. Setzen wir also voraus, dass die obige Behauptung richtig ist, falls darin \(\mu\) durch \(\mu-1\) und \(n\) durch \(n-1\) ersetzt wird, so ist \(\mathfrak{H}_1\) \((\mu-1)\)-fach transitiv. Nach Satz I. ist folglich \(\mathfrak{H}\) \(\mu\)-fach transitiv.

II. \emph{Ist \(m_\mu = 1\), so ist auch \(m_{\mu-1} = 1\). Ist \(m_\mu > 1\) und \(\mu < n\), so ist \(m_\mu > m_{\mu-1}\).}

Allgemeiner kann man zeigen, dass die zweiten Differenzen der Zahlen \(m_0,\penalty300  m_1,\penalty300  \ldots m_{n-1}\) positiv sind, \(m_{\mu+2}-2m_{\mu+1}+m_\mu \geq 0\), und auch dieser Satz lässt sich noch nach verschiedenen Richtungen hin verallgemeinern.

\Head{\SecMark{F34-s6}{§ 6}§ 6.}
Ist \(\mathfrak{H}\) die symmetrische Gruppe, so sind, da dieselbe \(n\)-fach transitiv ist, die Zahlen \(m_\mu\) sämmtlich gleich 1. Aus der Formel \Go{de-q-F34-4-9}{(9.)}, \Go{de-F34-s4}{§ 4} ergiebt sich daher für die Anzahl \(\psi(n)\) derjenigen Substitutionen von \(n\) Symbolen, die kein Symbol ungeändert lassen, der Ausdruck\FA{q-F34-6-1}
\[\psi(n) = n!\left(1-1+\frac{1}{1\ldotp 2}-\frac{1}{1\ldotp 2\ldotp 3}+\cdots+\frac{(-1)^n}{n!}\right). \tag{1.}\]
Da
\[\frac{1}{e} = 1-1+\frac{1}{1\ldotp 2}-\frac{1}{1\ldotp 2\ldotp 3}+\cdots+\frac{(-1)^n}{n!}+\frac{(-1)^{n+1}\varepsilon}{n!}\] \NFolio{F34}{292}ist, wo \(\varepsilon\) zwischen \(\frac{1}{n+1}\) und \(\frac{1}{n+2}\) liegt, so ist
\[\psi(n) = \frac{n!}{e}+(-1)^n\varepsilon. \tag{2.}\]

I. \emph{Die Anzahl der Substitutionen \(n\)ten Grades, die kein Symbol ungeändert lassen, ist gleich derjenigen ganzen Zahl, die am wenigsten von \(\frac{n!}{e}\) abweicht.}

II. \emph{Das Verhältniss zwischen der Anzahl aller Substitutionen \(n\)ten Grades und der Anzahl derjenigen, welche kein Symbol ungeändert lassen, nähert sich bei wachsendem \(n\) der Grenze \(e\).}

Ist \(\mathfrak{H}\) die \emph{alternirende Gruppe}, die aus den \(h = \frac{1}{2}n!\) eigentlichen Substitutionen besteht, so ist den Formeln \Go{de-q-F34-5-2}{(2.)} und \Go{de-q-F34-5-3}{(3.)}, \Go{de-F34-s5}{§ 5} zufolge \(m_n = m_{n-1} = 2\) und \(m_{n-2} = 1\), also auch, falls \(\lambda < n-1\) ist, \(m_\lambda = 1\). Diese Gruppe ist folglich \((n-2)\)-fach transitiv. Die Anzahl \(\chi(n)\) der eigentlichen Substitutionen, die kein Symbol ungeändert lassen, ist demnach (\emph{C.} pag. 1033.)
\[\chi(n) = \frac{1}{2}n!\left(1-1+\frac{1}{1\ldotp 2}-\frac{1}{1\ldotp 2\ldotp 3}+\cdots+\frac{(-1)^{n-2}}{(n-2)!}+\frac{(-1)^{n-1}2}{(n-1)!}+\frac{(-1)^n 2}{n!}\right). \tag{3.}\]
Die Differenz \(\vartheta(n) = \chi(n)-(\psi(n)-\chi(n)) = 2\chi(n)-\psi(n)\) zwischen der Anzahl der eigentlichen und der der uneigentlichen Substitutionen, die kein Symbol ungeändert lassen, ist daher
\[\vartheta(n) = (-1)^{n-1}(n-1). \tag{4.}\]

Die oben entwickelten Formeln lassen sich auf mannigfache Art beweisen. Ueber die Formel \Go{de-q-F34-6-1}{(1.)} findet man ausführliche Literaturnachweise in einer Arbeit des Herrn \emph{Schröder}, \emph{Grunert}s Archiv, Theil 68, S. 353. Um zu den bisher gegebenen Beweisen noch einen weiteren hinzuzufügen, gehe ich von folgendem Satze aus (\emph{C.} pag. 604): Sind \(a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  \ldots\) nicht negative ganze Zahlen, zwischen denen die Beziehung\FA{q-F34-6-5}
\[a+2b+3c+4d+\cdots = n \tag{5.}\]
besteht, so ist die Anzahl der Substitutionen \(n\)ten Grades, welche aus \(a\) Cyklen von einem, \(b\) Cyklen von 2, \(c\) Cyklen von 3, u. s. w. Symbolen bestehen, gleich\FA{q-F34-6-6}
\[s_{a,b,c,d,\ldots} = \frac{n!}{1^a\ldotp a!2^b\ldotp b!3^c\ldotp c!4^d\ldotp d!\ldots}. \tag{6.}\]
Wie \emph{Cauchy} bemerkt hat, folgt daraus die merkwürdige Relation
\[\sum\frac{1}{1^a\ldotp a!2^b\ldotp b!3^c\ldotp c!\ldots} = 1, \tag{7.}\] \NFolio{F34}{293}wo \(a\), \(b\), \(c\), \(\ldots\) alle nicht negativen ganzen Zahlen durchlaufen, welche der Bedingung \Go{de-q-F34-6-5}{(5.)} genügen. Beiläufig will ich hier einen anderen Beweis für diese Gleichung angeben: Ist \(x\) eine reelle positive Zahl, die \(< 1\) ist, so ist
\[\begin{aligned} \sum x^n &= \frac{1}{1-x} = e^{-l(1-x)} = e^{x+\frac{x^2}{2}+\frac{x^3}{3}+\cdots} = e^x e^{\frac{x^2}{2}} e^{\frac{x^3}{3}} \cdots \\ &= \left(\sum \frac{x^a}{a!}\right)\left(\sum \frac{x^{2b}}{2^b \ldotp b!}\right)\left(\sum \frac{x^{3c}}{3^c \ldotp c!}\right) \cdots = \sum \frac{x^{a+2b+3c+\cdots}}{1^a \ldotp a!\, 2^b \ldotp b!\, 3^c \ldotp c! \ldots}, \end{aligned}\]
und daraus ergiebt sich die \emph{Cauchy}sche Relation durch Coefficientenvergleichung.

Die Anzahl der Substitutionen \(n\)ten Grades, welche keinen Cyklus von einem Symbole enthalten, ist gleich
\[\psi(n) = \sum \frac{n!}{2^b \ldotp b!\, 3^c \ldotp c!\, 4^d \ldotp d! \ldots},\]
wo die Summe über alle Lösungen der Gleichung
\[2b+3c+4d+\cdots = n\]
zu erstrecken ist. Da \(\psi(n) < n!\) ist, so ist folglich, falls \(x < 1\) ist und \(\psi(0) = 1\) gesetzt wird,
\[\begin{aligned} \sum\limits_{n}{}_0^\infty \frac{\psi(n)}{n!} x^n &= \sum \frac{x^{2b+3c+4d+\cdots}}{2^b \ldotp b!\, 3^c \ldotp c!\, 4^d \ldotp d! \ldots} = \left(\sum \frac{x^{2b}}{2^b \ldotp b!}\right)\left(\sum \frac{x^{3c}}{3^c \ldotp c!}\right)\left(\sum \frac{x^{4d}}{4^d \ldotp d!}\right) \cdots \\ &= e^{\frac{x^2}{2}} e^{\frac{x^3}{3}} e^{\frac{x^4}{4}} \cdots = e^{-x-l(1-x)} \\ &= \frac{e^{-x}}{1-x} = \sum \left(1-1+\frac{1}{1 \ldotp 2}-\frac{1}{1 \ldotp 2 \ldotp 3}+\cdots+\frac{(-1)^n}{n!}\right) x^n, \end{aligned}\]
und daraus ergiebt sich die Formel \Go{de-q-F34-6-1}{(1.)} durch Coefficientenvergleichung.

Eine Substitution, die aus \(a\) Cyklen von 1, \(b\) von 2, \(c\) von 3, u. s. w. Symbolen besteht, ist eine eigentliche oder uneigentliche, je nachdem \(b+2c+3d+\cdots\) gerade oder ungerade ist. Daher ist
\[\begin{aligned} \sum \frac{\vartheta(n)}{n!} x^n &= \sum \frac{(-1)^{b+d+\cdots} x^{2b+3c+4d+\cdots}}{2^b \ldotp b!\, 3^c \ldotp c!\, 4^d \ldotp d! \ldots} = e^{-\frac{x^2}{2}+\frac{x^3}{3}-\frac{x^4}{4}+\cdots} \\ &= e^{-x+l(1+x)} = (1+x)e^{-x} = \sum \frac{(-1)^{n-1}(n-1)}{n!} x^n \end{aligned}\]
und folglich \(\vartheta(n) = (-1)^{n-1}(n-1)\).

Mit Hülfe der Formel \Go{de-q-F34-6-6}{(6.)} kann man auch leicht erkennen, dass die Gleichung \Go{de-q-F34-4-7}{(7.)} \Go{de-F34-s4}{§ 4} nur ein specieller Fall der Gleichung \Go{de-q-F34-2-8}{(8.)} \Go{de-F34-s2}{§ 2} ist. Damit zwei Substitutionen ähnlich seien, ist nothwendig und hinreichend, dass die Zahlen \(a\), \(b\), \(c\), \(\ldots\) für beide die nämlichen Werthe haben; man kann daher \NFolio{F34}{294}diese Zahlen die Invarianten einer Klasse ähnlicher Substitutionen nennen. Sind von den \(s_{a,b,c,\ldots}\) Substitutionen der durch die Invarianten \(a\), \(b\), \(c\), \(\ldots\) charakterisirten Klasse \(h_{a,b,c,\ldots}\) in \(\mathfrak{H}\) und \(g_{a,b,c,\ldots}\) in \(\mathfrak{G}_\mu\) enthalten, so ist nach Formel \Go{de-q-F34-2-8}{(8.)} \Go{de-F34-s2}{§ 2}
\[\frac{gh}{s} m_\mu = \sum \frac{g_{a,b,c,\ldots} h_{a,b,c,\ldots}}{s_{a,b,c,\ldots}}.\]
Ist \(\mu > a\), so ist \(g_{a,b,c,\ldots} = 0\); ist aber \(\mu \leq a\), so ist nach Formel \Go{de-q-F34-6-6}{(6.)}
\[g_{a,b,c,\ldots} = \frac{(n-\mu)!}{(a-\mu)!\, 2^b \ldotp b!\, 3^c \ldotp c! \ldots}\]
und folglich
\[\frac{s g_{a,b,c,\ldots}}{\mu!\, g s_{a,b,c,\ldots}} = \frac{a!}{\mu!(a-\mu)!} = \binom{a}{\mu}\]
oder Null, je nachdem \(a \geq \mu\) oder \(a < \mu\) ist. Mithin ist
\[\frac{h m_\mu}{\mu!} = \sum\limits_{a,b,c,\ldots} \binom{a}{\mu} h_{a,b,c,\ldots} = \sum\limits_{a} \binom{a}{\mu} \left(\sum\limits_{b,c,\ldots} h_{a,b,c,\ldots}\right).\]
Da aber \(\sum\limits_{b,c,\ldots} h_{a,b,c,\ldots} = h_a\) die Anzahl der Substitutionen ist, die genau \(a\) Elemente ungeändert lassen, so ist
\[\frac{h m_\mu}{\mu!} = \sum\limits_{\lambda} \binom{\lambda}{\mu} h_\lambda.\]

\Head{\SecMark{F34-s7}{§ 7}§ 7.}
Mit Hülfe der in \Go{de-F34-s4}{§ 4} entwickelten Formeln lassen sich einige interessante Ergebnisse des Herrn \emph{Netto} (dieses Journal, Bd. 83; vgl. auch \emph{Mathieu}, \emph{Liouville} Journal 1861, pag. 314) einfach beweisen:

Durch Subtraction der Formeln \Go{de-q-F34-4-2}{(2.)} und \Go{de-q-F34-4-3}{(3.)} \Go{de-F34-s4}{§ 4} erhält man\FA{q-F34-7-1}
\[h(m_1-1)+h_0 = \sum\limits_{\lambda}{}_2^n (\lambda-1) h_\lambda. \tag{1.}\]
Ist die Gruppe \(\mathfrak{H}\) transitiv, also \(m_1 = 1\), so ist daher
\[h_0 = \sum\limits_{\lambda}{}_2^n (\lambda-1) h_\lambda. \tag{2.}\]
Da \(h_n = 1\) ist, so ist folglich \(h_0 \geq n-1\).

I. \emph{Jede transitive Gruppe enthält mindestens \(n-1\) Substitutionen, die kein Symbol ungeändert lassen. Enthält eine solche Gruppe mehr als \(n-1\) derartige Substitutionen, so enthält sie auch Substitutionen, die einige der Symbole, aber nicht alle, ungeändert lassen.}

\NFolio{F34}{295}In ähnlicher Weise zeigt man, dass \(h_{\mu-1}\) von Null verschieden ist, wenn \(m_\mu = 1\) ist\Fn{Diese Folgerungen sind auf demselben Wege schon von \emph{Cauchy} (\emph{C.} pag. 1030) entwickelt. Dies scheint Herrn \emph{Jordan} entgangen zu sein, der den obigen Satz (\emph{Liouville} Journal tom. XVII pag. 353) etwas anders hergeleitet hat. (Vgl. Formel \Go{de-q-F34-5-8}{(8.)}, \Go{de-F34-s5}{§ 5})}.

Bildet man aus den \(h_0\) Substitutionen von \(\mathfrak{H}\), die kein Symbol ungeändert lassen, sämmtliche Combinationen, so erhält man eine Gruppe \(\mathfrak{H}'\), die ein Divisor von \(\mathfrak{H}\) ist, und deren Ordnung \(h'\) sei. Enthält dieselbe \(h'_\lambda\) Substitutionen, die genau \(\lambda\) Symbole ungeändert lassen, so ist \(h'_0 = h_0\) und \(h'_\lambda \leq h_\lambda\). Subtrahirt man nun von der Formel \Go{de-q-F34-7-1}{(1.)} die analoge Formel
\[h'(m'_1-1)+h'_0 = \sum (\lambda-1) h'_\lambda,\]
so erhält man
\[h'(m'_1-1)-h(m_1-1)+\sum\limits_{\lambda}{}_2^n (\lambda-1)(h_\lambda-h'_\lambda) = 0.\]
Ist \(m_1 = 1\), so sind alle Glieder dieser verschwindenden Summe positiv, und folglich ist \(m'_1 = 1\) und \(h_\lambda = h'_\lambda (\lambda > 1)\). Daraus folgt:

II. \emph{Stimmen zwei Gruppen in den Substitutionen überein, die alle Symbole versetzen, und ist die eine transitiv, so ist es auch die andere, und beide können sich nur in den Substitutionen unterscheiden, welche genau ein Symbol ungeändert lassen.}

Da \(h_h = h'_\lambda\)\Sic{f291} ist, so ist nach Gleichung \Go{de-q-F34-4-6}{(6.)} \Go{de-F34-s4}{§ 4} auch \(hm_\mu = h'm'_\mu (\mu > 1)\). Ist nun \(m_3 = 1\), also \(m_3 = m_2\), so ist auch \(m'_3 = m'_2\). Nach Satz II \Go{de-F34-s5}{§ 5} ist folglich, falls \(n > 3\) ist, \(m'_3 = 1\) und mithin \(h = h'\). Ist aber \(\mathfrak{H}\) die symmetrische und \(\mathfrak{H}'\) die alternirende Gruppe vom Grade 3, so ist \(h = 2h'\). Es ergiebt sich also der Satz:

II. \emph{Stimmt eine mehr als zweifach transitive Gruppe, deren Grad grösser als \(3\) ist, mit einer andern Gruppe in den Substitutionen überein, welche alle Symbole versetzen, so sind beide identisch.}

Sei allgemeiner \(m_2 = 1\) und die Gruppe \(\mathfrak{H}_1\), welche von allen das Symbol \(x_1\) nicht versetzenden Substitutionen von \(\mathfrak{H}\) gebildet wird, primitiv. Die Gruppe \(\mathfrak{H}'\) ist, wie leicht zu sehen, mit jeder Substitution von \(\mathfrak{H}\) vertauschbar. Folglich ist auch die Gruppe \(\mathfrak{H}'_1\), welche von allen das Symbol \(x_1\) nicht versetzenden Substitutionen von \(\mathfrak{H}'\) gebildet wird, mit jeder Substitution von \(\mathfrak{H}_1\) vertauschbar. Da \(\mathfrak{H}_1\) primitiv ist, so ist nach einem Satze des Herrn \emph{Jordan} (Traité des subst. 53) die Gruppe \(\mathfrak{H}'_1\), falls sie nicht die Hauptgruppe ist, transitiv. Nach Satz I \Go{de-F34-s5}{§ 5} ist demnach \(m'_2 = 1\) und mithin, \NFolio{F34}{296}da \(hm_2 = h'm'_2\) ist, \(h = h'\). Wenn aber \(\mathfrak{H}'_1\) die Hauptgruppe ist, so ist nach Formel \Go{de-q-F34-5-8}{(8.)} \Go{de-F34-s5}{§ 5} \(h'_1 = h'_2 = \cdots = h'_{n-1} = 0\) und folglich auch \(h_2 = h_3 = \cdots = h_{n-1} = 0\). Der Gleichung \(\sum \lambda(\lambda-1) h_\lambda = hm_2\) zufolge ist daher \(h = n(n-1)\). Die Ordnung der transitiven Gruppe \(\mathfrak{H}_1\) ist also ihrem Grade \(n-1\) gleich. Eine solche Gruppe kann aber nur dann primitiv sein, wenn sie keine von sich selbst und der Hauptgruppe verschiedene Untergruppe hat, und dies kann nach dem \emph{Sylow}schen Satze nur dann eintreten, wenn \(n-1\) eine Primzahl ist (vgl. \emph{Dyck}, Math. Ann. Bd. 22, S. 89). Umgekehrt ist eine transitive Gruppe \(\mathfrak{H}_1\), deren Ordnung \(n-1\) eine Primzahl ist, stets primitiv. Die zweifach transitiven Gruppen vom Grade \(n\) und der Ordnung \(h = n(n-1)\) hat Herr \emph{Jordan} (\emph{Liouville} Journal 1872) untersucht. Ist \(n-1\) eine ungerade Primzahl, so ist, wie er gezeigt hat, \(n = 2^\nu\) und \(\mathfrak{H}\) der linearen Gruppe \(|z, az+\alpha| \pmod{2}\) isomorph, wo \(a\) und \(\alpha\) ganze Functionen einer Wurzel einer \(\pmod{2}\) irreductibeln Congruenz \(\nu\)ten Grades sind. Es ergiebt sich also der Satz:

III. \emph{Wenn diejenigen Substitutionen einer zweifach transitiven Gruppe \(\mathfrak{H}\), welche ein bestimmtes Symbol ungeändert lassen, eine primitive Gruppe bilden, und wenn diese Untergruppe nicht von den Potenzen einer cyklischen Substitution gebildet wird, deren Ordnung gleich \(2\) oder eine Primzahl von der Form \(2^\nu-1\) ist, so kann keine von \(\mathfrak{H}\) verschiedene Gruppe mit \(\mathfrak{H}\) in allen Substitutionen übereinstimmen, die jedes Symbol versetzen.}

\Head{\SecMark{F34-s8}{§ 8}§ 8.}
Zum Schluss will ich kurz einige der Resultate reproduciren, welche \emph{Cauchy}, \emph{Bertrand}, \emph{Serret}, \emph{Mathieu}, \emph{Jordan}, \emph{Netto} über die oben mit \(h_\lambda\) und \(m_\mu\) bezeichneten Zahlen gefunden haben.

\Sic{f292}\emph{Ist \(m_n > 2\) und \(m_2 = 1\), so ist \(h_{n-2} = h_{n-3} = 0\).}

Mit dem Zeichen \((1,\penalty300  2,\penalty300  3,\penalty300  \ldots \varkappa)\) bezeichne ich diejenige cyklische Substitution, welche \(x_1\) in \(x_2\), \(x_2\) in \(x_3\), \(\ldots\) \(x_\varkappa\) in \(x_1\) überführt, und die übrigen Symbole ungeändert lässt. Wäre nun \(h_{n-3} > 0\), so würde \(\mathfrak{H}\) eine Substitution von der Form \(A = (1,\penalty300  2,\penalty300  3)\) enthalten. Da ferner \(m_2 = 1\) ist, so giebt es in \(\mathfrak{H}\) eine Substitution \(H\), welche \(x_3\) ungeändert lässt und \(x_1\) durch \(x_4\) ersetzt. Führt diese \(x_2\) in \(x_\alpha\) über, so ist \(B = H^{-1}AH = (4,\penalty300  \alpha,\penalty300  3)\). Ist \(\alpha\) von 1 und 2 verschieden, so ist \(B^{-1}AB = (1,\penalty300  2,\penalty300  4)\). Ist \(\alpha = 1\), so ist \(AB = (1,\penalty300  2,\penalty300  3)(4,\penalty300  1,\penalty300  3) = (1,\penalty300  2,\penalty300  4)\). Ist \(\alpha = 2\), so ist \(B^2A = (4,\penalty300  3,\penalty300  2)(1,\penalty300  2,\penalty300  3) = (1,\penalty300  2,\penalty300  4)\). Die Gruppe \(\mathfrak{H}\) enthält also eine Substitution, welche sich von \NFolio{F34}{297}\(A\) dadurch unterscheidet, dass an Stelle eines beliebigen der drei Indices 1, 2, 3 ein beliebiger neuer Index getreten ist. Durch wiederholte Anwendung der obigen Schlüsse erkennt man, dass \(\mathfrak{H}\) alle Substitutionen von der Form \((\alpha,\penalty300  \beta,\penalty300  \gamma)\) und folglich auch alle eigentlichen Substitutionen enthält. Mithin ist \(m_n = 2\) oder \(1\). (Vgl. \emph{Netto}, Substitutionentheorie, § 35 und 68.) In derselben Weise zeigt man, dass, wenn \(h_{n-2} > 0\) ist, \(m_n = 1\) sein muss.

II. \emph{Ist \(m_n > 2\) und \(m_\varkappa = 1\) und \(\varkappa > 2\), so ist \(h_{n-2} = h_{n-3} = \cdots = h_{n-2\varkappa+3} = 0\).}

Sei \(A\) eine von \(E\) verschiedene Substitution, welche möglichst wenige Symbole umsetzt, nämlich \(x_1,\penalty300  x_2,\penalty300  \ldots x_\lambda\). Da \(m_\varkappa = 1\) ist, so ist \(h_{\varkappa-1}\) von Null verschieden, es giebt also Substitutionen, welche \(n-\varkappa+1\) Symbole umsetzen. Mithin ist \(\lambda \leq n-\varkappa+1 < n\), und folglich giebt es ein Symbol \(x_{\lambda+1}\), das durch \(A\) nicht umgesetzt wird.

Wäre \(\lambda \leq \varkappa\), so gäbe es in \(\mathfrak{H}\) eine Substitution \(H\), welche \(x_1, \ldots x_{\lambda-1}\) ungeändert lässt und \(x_\lambda\) durch \(x_{\lambda+1}\) ersetzt. Ist
\[A = (1, 2, \ldots \alpha)(\alpha+1, \ldots \beta)\ldots(\vartheta, \ldots \lambda-1, \lambda),\]
so wäre
\[B = H^{-1}AH = (1, 2, \ldots \alpha)(\alpha+1, \ldots \beta)\ldots(\vartheta, \ldots \lambda-1, \lambda+1)\]
und mithin \(BA^{-1} = (\lambda-1,\penalty300  \lambda+1,\penalty300  \lambda)\). Nach Satz I kann es aber eine solche Substitution in \(\mathfrak{H}\) nicht geben. (\emph{Mathieu}, \emph{Liouville} Journal Sér. II, tom. 5, pag. 17).

Folglich ist \(\lambda > \varkappa\). Nun unterscheide ich zwei Fälle. Ist \emph{erstens} \(\varkappa\) das erste Symbol\Fn{Alle Cyklen von \(A\) bestehen aus gleich vielen Symbolen, weil sonst eine Potenz von \(A\) weniger als \(\lambda\) Symbole versetzen würde. (\emph{C.} pag. 1237.) Ist \(p\) die Anzahl der Symbole in einem Cyklus von \(A\), so ist die obige Annahme identisch mit der Voraussetzung \(\varkappa \equiv 1 \pmod{p}\).} eines Cyklus von \(A\), so ist
\[A = (1, \ldots \alpha)(\alpha+1, \ldots \beta)\ldots(\gamma, \ldots \varkappa-1)(\varkappa, \varkappa+1, \ldots \delta)\ldots(\vartheta, \ldots \lambda).\]
Da \(m_\varkappa = 1\) ist, so giebt es in \(\mathfrak{H}\) eine Substitution \(H\), welche \(x_1, \ldots x_{\varkappa-1}\) ungeändert lässt und \(x_\varkappa\) durch \(x_{\lambda+1}\) ersetzt. Dann ist
\[B = H^{-1}AH = (1, \ldots \alpha)(\alpha+1, \ldots \beta)\ldots(\gamma, \ldots \varkappa-1)(\lambda+1, \varrho, \ldots \sigma)\ldots(\xi, \ldots \eta).\]
Da \(B\) das Symbol \(x_{\lambda+1}\) versetzt, welches \(A\) ungeändert lässt, so ist \(B\) von \(A\) verschieden, also ist \(C = BA^{-1}\) nicht gleich \(E\). In dieser Substitution heben sich die Cyklen \((1,\penalty300  \ldots \alpha)(\alpha+1,\penalty300  \ldots \beta)\ldots(\gamma,\penalty300  \ldots \varkappa-1)\), und daher \NFolio{F34}{298}versetzt sie höchstens \(2(\lambda-\varkappa+1)\) Symbole. Nach der Bedeutung von \(\lambda\) ist folglich \(2(\lambda-\varkappa+1) \geq \lambda\) oder \(\lambda \geq 2\varkappa-2\). (\emph{Jordan}, Traité des subst. § 83.)

Ist \emph{zweitens} \(\varkappa\) nicht das erste Element eines Cyklus, so wähle man in \(\mathfrak{H}\) eine Substitution \(H\), welche \(x_1, \ldots x_{\varkappa-1}\) ungeändert lässt und \(x_\varkappa\) durch \(x_{\varkappa+1}\) ersetzt. Ist dann
\[A = (1, \ldots \alpha)(\alpha+1, \ldots \beta)\ldots(\gamma, \ldots \varkappa-1, \varkappa, \ldots \delta)\ldots(\vartheta, \ldots \lambda),\]
so ist
\[B = H^{-1}AH = (1, \ldots \alpha)(\alpha+1, \ldots \beta)\ldots(\gamma, \ldots \varkappa-1, \varkappa+1, \ldots \varrho)\ldots(\xi, \ldots \eta).\]
Da \(x_{\varkappa-1}\) in \(A\) durch \(x_\varkappa\) und in \(B\) durch \(x_{\varkappa+1}\) ersetzt wird, so ist \(A\) von \(B\) verschieden, also ist \(C = BA^{-1}\) nicht gleich \(E\). In \(C\) kommen ferner die Symbole \(x_1, \ldots x_{\varkappa-2}\) nicht mehr vor. Ausser diesen Symbolen enthalten die Substitutionen \(A\) und \(B\) noch die Symbole \(x_{\varkappa-1}, x_{\varkappa+1}\) und ferner noch jede \(\lambda-\varkappa\) weitere Symbole. Daher versetzt \(C\) höchstens \(2(\lambda-\varkappa)+2\) Symbole und folglich ist \(2\lambda-2\varkappa+2 \geq \lambda\) oder \(\lambda \geq 2\varkappa-2\). (\emph{Netto}, Substitutionentheorie, § 67.) Mithin giebt es in \(\mathfrak{H}\) ausser \(E\) keine Substitution, welche weniger als \(2\varkappa-2\) Symbole versetzt, oder es ist \(h_{n-2} = h_{n-3} = \cdots = h_{n-2\varkappa+3} = 0\). Den Formeln \Go{de-q-F34-4-6}{(6.)} \Go{de-F34-s4}{§ 4} zufolge kann man die obigen Sätze\Fn{Während des Drucks dieser Arbeit erschien im 29. Bande der Math. Ann. eine Abhandlung des Herrn \emph{Bochert}, in der jene Sätze in der nämlichen Art bewiesen sind.} auch so aussprechen:

III. \emph{Ist \(m_n > 2\) und \(m_2 = 1\), so ist \(m_n = 1 \ldotp m_{n-1} = 1 \ldotp 2 \ldotp m_{n-2} = 1 \ldotp 2 \ldotp 3 \ldotp m_{n-3}\).}

IV. \emph{Ist \(m_n > 2\) und \(m_\varkappa = 1\) und \(\varkappa > 2\), so ist}
\[m_n = 1!\,m_{n-1} = 2!\,m_{n-2} = 3!\,m_{n-3} = \cdots = (2\varkappa-3)!\,m_{n-2\varkappa+3}.\]

Durch ähnliche Betrachtungen lässt sich zeigen, dass, wenn unter den in Satz II gemachten Voraussetzungen \(h_{n-2\varkappa+2}\) von Null verschieden ist, immer \(h_\varkappa = 0\) sein muss.

Ausser den in \Go{de-F34-s5}{§ 5} entwickelten und den in den obigen Sätzen enthaltenen Beschränkungen unterliegen die Zahlen \(m_\mu\) (oder was auf dasselbe hinauskommt, die Zahlen \(h_\lambda\)) noch mancherlei anderen. \(m_n\) kann nicht zwischen \(2\) und \(n\) liegen, ausser für \(n = 4\), wo \(m_n = 3\) sein kann. Ist \(m_n = n\), so ist \(m_\mu = \mu+1\) \((\mu < n)\), und in allen Substitutionen der Gruppe bleibt ein bestimmtes Symbol ungeändert. In Bezug auf die übrigen ist die Gruppe die symmetrische vom Grade \(n-1\); ausgenommen ist der Fall \(n = 6\). Zwischen \(n\) und \(2n\) kann \(m_n\) nicht liegen, wenn \(n > 6\) ist; zwischen \(2n\) und \(\frac{n(n-1)}{2}\) kann \(m_n\) nie liegen, zwischen \(\frac{n(n-1)}{2}\) und \(n(n-1)\) nicht, wenn \NFolio{F34}{299}\(n > 8\) ist. Ist \(m_n = 2n\), so ist \(m_\mu = \mu+1\) \((\mu < n-2)\), \(m_{n-2} = n\), \(m_{n-1} = 2n\), und in allen Substitutionen bleibt ein bestimmtes Symbol ungeändert. In Bezug auf die übrigen ist die Gruppe die alternirende vom Grade \(n-1\). Ausgenommen ist der Fall \(n = 6\)\Rem{7}. Wenn ferner \(m_2 = 1\), und allgemeiner wenn \(\mathfrak{H}\) primitiv ist, so ist \(m_n\) durch jede Primzahl theilbar, die kleiner als \(n-2\) ist.

Ist \(m_2 = 1\), so ist \(h_0\) durch \(n-1\) theilbar, und der Quotient gleich der Anzahl derjenigen Substitutionen von \(\mathfrak{H}\), welche kein Element ungeändert lassen und \(x_1\) durch \(x_2\) ersetzen. (\emph{Netto}, dieses Journal Bd. 83, S. 52.)

Ist \(m_n > 2\), und \(\lambda\) der kleinste von Null verschiedene Werth, für den \(h_{n-\lambda}\) von Null verschieden ist, so kann \(\lambda\) keine Primzahl sein\Rem{8}, ausser wenn \(\lambda \geq n-2\) ist.

Alle diese Sätze, namentlich also die Untersuchungen über die Beziehungen zwischen dem Transitivitätsgrade und der kleinsten Anzahl von Symbolen, welche durch eine Substitution der Gruppe versetzt werden, die über die obere Grenze des Transitivitätsgrades, die über die Anzahl der Werthe einer Function mehrerer Unbestimmten, beschäftigen sich sämmtlich mit der Lösung specieller Fälle der Aufgabe, die allgemeiner gefasst lautet: Die Beschränkungen zu finden, denen die Zahlen \(m_\mu\) unterworfen sind.

Zürich, December 1886.

\selectlanguage{german}\frenchspacing
\UnitStart{F35}{1}{1888a. Die Jacobischen Covarianten}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 103 (1888), pp.~139–183}
\NFolio{F35}{139}\ChapTitle{Ueber die \emph{Jacobi}schen Covarianten der Systeme von Berührungskegelschnitten einer Curve vierter Ordnung.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
In seiner Arbeit \emph{Eigenschaften der Curven vierten Grades rücksichtlich ihrer Doppeltangenten} (dieses Journal, Bd. 49, S. 265) definirt \emph{Steiner} einige der wichtigsten irrationalen Covarianten der Curve vierter Ordnung, namentlich auch die 63 \emph{Jacobi}schen Covarianten \(G^3\), welche zu den 63 Systemen von Berührungskegelschnitten gehören. Am Schluss seiner Arbeit wirft er die Frage auf, welche Beziehungen diese 63 Systeme und ihre Covarianten zu einander haben. Da mir auf dem durch diese Frage bezeichneten Gebiete noch kein Ergebniss bekannt ist, so habe ich einige darauf bezügliche Resultate, die ich in einer Untersuchung über die Thetafunctionen von drei Variabeln erhalten hatte, zusammengestellt und auf rein algebraischem Wege entwickelt. Von diesen Ergebnissen, die den ersten Anfang einer Theorie der (irrationalen) Invarianten und Covarianten der ternären Form vierten Grades bilden, dürfte in geometrischer Beziehung der in \Go{de-F35-s10}{§ 10} entwickelte Satz das grösste Interesse haben.

In meiner Arbeit \emph{\Go{de-F32}{Ueber die Beziehungen zwischen den 28 Doppeltangenten einer ebenen Curve vierter Ordnung}} (dieses Journal, Bd. 99, S. 275), die ich im Folgenden mit D. citiren werde, habe ich die rationale Darstellung der 28 Doppeltangenten durch gewisse sieben unter ihnen, deren Möglichkeit \emph{Aronhold} (Berliner Monatsberichte 1864) gezeigt hatte, vollständig durchgeführt und habe daher auf die rationale Form der aufgestellten Relationen besonderes Gewicht gelegt. Für die folgenden Untersuchungen ist dieser Gesichtspunkt weniger massgebend, und ich habe daher, indem ich auf die rationale Form der Formeln verzichte, den dort entwickelten Relationen eine einfachere und mehr symmetrische Gestalt gegeben (\Go{de-F35-s1}{§§ 1}--5). \NFolio{F35}{140}In den \Go{de-F35-s6}{§§ 6} und \Go{de-F35-s7}{7} vervollständige ich die \emph{Hesse}sche Theorie von den 36 Arten, die 28 Doppeltangenten zu den Verbindungslinien von acht Raumpunkten in Beziehung zu setzen, und von dem Uebergang von einer dieser Darstellungen zu den 35 andern. Nach diesen Vorbereitungen wende ich mich dann in \Go{de-F35-s8}{§ 8} zu der Untersuchung der Relationen, die zwischen den in \Go{de-F35-s4}{§ 4} definirten Covarianten \(G^3\) bestehen. Als Anwendung der erhaltenen Resultate behandle ich in den \Go{de-F35-s9}{§§ 9} und \Go{de-F35-s10}{10} ausführlich die Theorie der Curven dritter Ordnung, die durch die Berührungspunkte von sechs Doppeltangenten gehen. Aus derselben ergeben sich bemerkenswerthe Beziehungen, in welchen die Functionen \(G^3\) zu den Wurzelfunctionen (\Go{de-F35-s11}{§ 11}) und ihren Differentialen (\Go{de-F35-s12}{§ 12}) stehen. Daran knüpfe ich noch in den \Go{de-F35-s13}{§§ 13} und \Go{de-F35-s14}{14} die Betrachtung einiger Covarianten dritten und vierten Grades, die mit den Functionen \(G^3\) in engem Zusammenhange stehen.

\Head{\SecMark{F35-s1}{§ 1. Definition der 28 Doppeltangenten einer Curve vierter Ordnung mit Hülfe der Raumfigur von Hesse}§ 1. Definition der 28 Doppeltangenten einer Curve vierter Ordnung mit Hülfe der Raumfigur von \emph{Hesse}.}
Seien \(z^0\), \(z'\), \(z''\), \(z'''\) die Coordinaten eines Punktes \(z\) in Bezug auf ein Coordinatentetraeder, und seien\FA{q-F35-1-1}
\[z_\lambda = a_\lambda^0z^0 + a_\lambda'z' + a_\lambda''z'' + a_\lambda'''z''' \qquad (\lambda = 0, 1, \ldots 7) \tag{1.}\]
acht lineare Functionen von \(z\). Damit die acht Ebenen \(z_\lambda = 0\) die gemeinsamen Berührungsebenen von drei Flächen zweiter Klasse seien, ist nothwendig und hinreichend, dass man acht Constanten \(g_\lambda\) bestimmen kann, die der Gleichung \(\sum g_\lambda z_\lambda^2 = 0\) identisch genügen. Ich setze voraus, dass nicht vier der acht Ebenen durch einen Punkt gehen, und dass nicht die Schnittlinien einer derselben mit sechs der andern einen Kegelschnitt berühren. Die aus den Coordinaten von irgend vier der acht Ebenen gebildete Determinante (D. S. 297)\FA{q-F35-1-2}
\[f_{\alpha\beta\gamma\delta} = (a_\alpha, a_\beta, a_\gamma, a_\delta) \tag{2.}\]
ist dann von Null verschieden, und keine der acht Constanten \(g_\lambda\) verschwindet. Ich will nun \(\sqrt{g_\lambda}z_\lambda\) durch \(z_\lambda\) ersetzen, also annehmen, die acht linearen Functionen \(z_\lambda\) seien mit solchen constanten Factoren gewählt, dass die zwischen ihnen bestehende Beziehung die Form
\[\sum z_\lambda^2 = 0 \tag{3.}\]
hat. Dann ist auch, falls \(u^0\), \(u'\), \(u''\), \(u'''\) die Coordinaten irgend einer Ebene \NFolio{F35}{141}\(u\) bezeichnen, und \(g(u)\) eine beliebige quadratische Function von \(u\) ist,\FA{q-F35-1-4}
\[\sum g(a_\lambda) = 0. \tag{4.}\]
Z. B. ist
\[\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}f_{\alpha'\beta'\gamma'\lambda} = 0. \tag{5.}\]
Ist also \(\alpha\beta\gamma\delta\alpha'\beta'\gamma'\delta'\) eine eigentliche Vertauschung der acht Indices \(0,\penalty300  1,\penalty300  \ldots 7\), so ist \(f_{\alpha\beta\gamma\delta}f_{\alpha'\beta'\gamma'\delta} + f_{\alpha\beta\gamma\delta'}f_{\alpha'\beta'\gamma'\delta'} = 0\) oder \(f_{\alpha\beta\gamma\delta} : f_{\alpha'\beta'\gamma'\delta'} = -f_{\alpha\beta\gamma\delta'} : f_{\alpha'\beta'\gamma'\delta}\). Durch wiederholte Anwendung dieser Proportion ergiebt sich, dass das Verhältniss \(f_{\alpha\beta\gamma\delta} : f_{\alpha'\beta'\gamma'\delta'}\) für alle eigentlichen Permutationen denselben (und für alle uneigentlichen den entgegengesetzten) Werth hat. Durchläuft \(\varrho\) die vier Indices \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) und \(\varrho'\) die vier übrigen Indices \(\alpha'\), \(\beta'\), \(\gamma'\), \(\delta'\), so folgt aus den Gleichungen
\[\sum\limits_\varrho a_\varrho^{(\mu)}a_\varrho^{(\nu)} = -\sum\limits_{\varrho'} a_{\varrho'}^{(\mu)}a_{\varrho'}^{(\nu)}\]
nach dem Multiplicationstheorem der Determinanten \(f_{\alpha\beta\gamma\delta}^2 = f_{\alpha'\beta'\gamma'\delta'}^2\). Da jede der acht linearen Formen \(z_\lambda\) mit einem willkürlichen Vorzeichen behaftet ist, so kann man voraussetzen, dass
\[f_{0123} = +f_{4567} \tag{6.}\]
ist. Dann ist allgemein
\[f_{\varkappa\lambda\mu\nu} = \varepsilon f_{\alpha\beta\gamma\delta}, \tag{7.}\]
wo \(\varepsilon = +1\) oder \(-1\) ist, je nachdem \(\alpha\beta\gamma\delta\varkappa\lambda\mu\nu\) eine eigentliche oder uneigentliche Permutation der acht Indices \(0,\penalty300  1,\penalty300  \ldots 7\) ist.

Seien nun \(G'(u) = 0\), \(G''(u) = 0\) und \(G'''(u) = 0\) drei von einander unabhängige Flächen zweiter Klasse, welche die acht Ebenen \(a_\lambda\) berühren, und seien \(x'\), \(x''\), \(x'''\) drei Parameter, die ich als die Coordinaten eines Punktes in einer willkürlich gelegenen Ebene deuten werde. Setzt man dann
\[G(x, u) = x'G'(u) + x''G''(u) + x'''G'''(u), \tag{8.}\]
so ist identisch\FA{q-F35-1-9}
\[G(x, a_\lambda) = 0. \tag{9.}\]
Sei \(G(x; u, v)\) die Polare von \(G(x, u)\), und sei\FA{q-F35-1-10}
\[x_{\alpha\beta} = x_{\beta\alpha} = G(x; a_\alpha, a_\beta) \qquad (\alpha, \beta = 0, 1, \ldots 7), \tag{10.}\]
also nach Gleichung \Go{de-q-F35-1-9}{(9.)}\FA{q-F35-1-11}
\[x_{\alpha\alpha} = 0. \tag{11.}\]
Sind \(y'\), \(y''\), \(y'''\) die Coordinaten eines beliebigen Punktes \(y\), so ist nach \NFolio{F35}{142}Gleichung \Go{de-q-F35-1-4}{(4.)}
\[\sum\limits_\lambda G(x; a_\alpha, a_\lambda)G(y; a_\beta, a_\lambda) = 0.\]
Setzt man also
\[y_{\alpha\beta} = G(y; a_\alpha, a_\beta),\]
so bestehen zwischen den Coefficienten der linearen Functionen \Go{de-q-F35-1-10}{(10.)} quadratische Relationen, die sich in die identischen Gleichungen\FA{q-F35-1-12}
\[\sum\limits_\lambda x_{\alpha\lambda}y_{\beta\lambda} = 0 \tag{12.}\]
zusammenfassen lassen. In denselben sind \(\alpha\) und \(\beta\) irgend zwei gleiche oder verschiedene der Indices von 0 bis 7.

Bekanntlich hat \emph{Hesse} nicht nur die Gleichung \Go{de-q-F35-1-10}{(10.)} gefunden (dieses Journal Bd. 49, S. 298, Formel (46.)), sondern sich auch mit der Bedingung \Go{de-q-F35-1-4}{(4.)} mehrfach beschäftigt (vgl. dieses Journal Bd. 99, S. 111). Es ist mir aber nicht bekannt, ob er aus diesen beiden Relationen die Gleichungen \Go{de-q-F35-1-12}{(12.)} abgeleitet hat, mit deren Hülfe es möglich wird, die Raumfigur von \emph{Hesse} vollständig zu eliminiren und die Theorie der Doppeltangenten auf ein System identischer Gleichungen zwischen ihren Coordinaten zu gründen, die nicht complicirter sind wie die zwischen den Coefficienten einer quaternären orthogonalen Substitution.

\Head{\SecMark{F35-s2}{§ 2. Die Invarianten der Curve vierter Ordnung}§ 2. Die Invarianten der Curve vierter Ordnung.}
Nachdem ich die Möglichkeit der Bildung von 28 linearen Functionen
\[x_{\alpha\beta} = x_{\beta\alpha} = a_{\alpha\beta}'x' + a_{\alpha\beta}''x'' + a_{\alpha\beta}'''x''' \tag{1.}\]
dargethan habe, welche den Bedingungen\FA{q-F35-2-2}
\[\sum\limits_\lambda x_{\alpha\lambda}y_{\beta\lambda} = 0 \tag{2.}\]
genügen, will ich jetzt die bisher gemachten Voraussetzungen fallen lassen und diese Gleichungen zum Ausgangspunkte nehmen. Denselben füge ich ausser einer auf der Reductibilität dieses Gleichungssystems beruhenden Bedingung, deren Aufstellung erst unten in \Go{de-q-F35-2-8}{(8.)} möglich ist, nur noch die Annahmen hinzu, dass nicht von jenen 28 linearen Functionen eine identisch Null ist oder zwei sich nur um einen constanten Factor unterscheiden, und dass unter ihnen wenigstens drei linear unabhängig sind \Fn{Lässt man die Constanten \(a_{\alpha\beta}'\) und \(a_{\alpha\beta}''\) ungeändert, ersetzt aber die Constanten \(a_{\alpha\beta}'''\) durch Null, so erhält man 28 neue Functionen \(x_{\alpha\beta}\), welche auch den Bedingungen \Go{de-q-F35-2-2}{(2.)} genügen, sich aber sämmtlich durch zwei unter ihnen linear ausdrücken lassen.} (dass die 28 \NFolio{F35}{143}Geraden \(a_{\alpha\beta}\) nicht sämmtlich durch einen Punkt gehen). Der Bequemlichkeit halber behalte ich die Bezeichnung \Go{de-q-F35-1-11}{(11.)} \Go{de-F35-s1}{§ 1} bei. Ist \(r\) der \emph{Rang} (dieses Journal Bd. 86, S. 148) des symmetrischen Systems\FA{q-F35-2-3}
\[x_{\alpha\beta} \qquad (\alpha, \beta = 0, 1, \ldots 7), \tag{3.}\]
falls \(x\) ein unbestimmter Punkt ist, so ist \(r\) auch der Rang des Systems \(y_{\alpha\beta}\). Unter den acht homogenen linearen Gleichungen
\[\sum\limits_\lambda x_{\alpha\lambda}v_\lambda = 0 \qquad (\alpha = 0, 1, \ldots 7)\]
sind daher \(r\) unabhängig, und folglich haben sie nicht mehr als \(8 - r\) unabhängige Lösungen. Den Identitäten \Go{de-q-F35-2-2}{(2.)} zufolge sind aber \(v_\lambda = y_{\beta\lambda}\) acht Lösungen derselben, von denen \(r\) unabhängig sind. Folglich ist \(r \leq 8 - r\), also \(r \leq 4\). Bedient man sich für die Determinanten vierten Grades des Systems \Go{de-q-F35-2-3}{(3.)} der Bezeichnung
\[x\binom{\alpha'\beta'\gamma'\delta'}{\alpha\beta\gamma\delta} = |x_{\lambda\lambda'}| \qquad \binom{\lambda' = \alpha', \beta', \gamma', \delta'}{\lambda = \alpha, \beta, \gamma, \delta},\]
so ist\FA{q-F35-2-4}
\[x\binom{\alpha\beta\gamma\delta}{\alpha\beta\gamma\delta} = (x_{\alpha\gamma}x_{\delta\beta} + x_{\alpha\delta}x_{\beta\gamma} - x_{\alpha\beta}x_{\gamma\delta})^2 - 4x_{\alpha\gamma}x_{\alpha\delta}x_{\beta\gamma}x_{\beta\delta}, \tag{4.}\]
kann also nur dann identisch Null sein, wenn zwei der linearen Functionen \(x_{\varkappa\lambda}\), von einem constanten Factor abgesehen, übereinstimmen, oder wenn eine von ihnen identisch verschwindet. Da dies unseren Voraussetzungen widerspricht, so ist der Rang des Systems \Go{de-q-F35-2-3}{(3.)} gleich vier. In demselben verschwinden also alle Determinanten fünften Grades, und folglich (vgl. dieses Journal Bd. 82, S. 240, Satz I.) ist, da das System symmetrisch ist,\FA{q-F35-2-5}
\[x\binom{\alpha\beta\gamma\delta}{\alpha\beta\gamma\delta}x\binom{\alpha'\beta'\gamma'\delta'}{\alpha'\beta'\gamma'\delta'} = \left[x\binom{\alpha'\beta'\gamma'\delta'}{\alpha\beta\gamma\delta}\right]^2. \tag{5.}\]
Mithin sind nicht nur, wie oben gezeigt, die Hauptdeterminanten, sondern auch die Nebendeterminanten vierten Grades in dem System \Go{de-q-F35-2-3}{(3.)} sämmtlich von Null verschieden.

Sind \(\xi\), \(\eta\), \(\zeta\), \(\tau\) vier beliebige Indices und ebenso \(\xi'\), \(\eta'\), \(\zeta'\), \(\tau'\), sind ferner \(\alpha\beta\gamma\delta\varkappa\lambda\mu\nu\) und \(\alpha'\beta'\gamma'\delta'\varkappa'\lambda'\mu'\nu'\) zwei eigentliche Permutationen der acht Indices \(0,\penalty300  1,\penalty300  \ldots 7\), so folgt (vgl. dieses Journal Bd. 82, S. 237) aus den Gleichungen
\[\sum\limits_\sigma x_{\varrho\sigma}y_{\varrho'\sigma} = 0 \qquad \binom{\varrho = \xi, \eta, \zeta, \tau}{\varrho' = \xi', \eta', \zeta', \tau'}\]
die Relation\FA{q-F35-2-6}
\[x\binom{\alpha\beta\gamma\delta}{\xi\eta\zeta\tau}y\binom{\alpha'\beta'\gamma'\delta'}{\xi'\eta'\zeta'\tau'} = x\binom{\varkappa'\lambda'\mu'\nu'}{\xi\eta\zeta\tau}y\binom{\varkappa\lambda\mu\nu}{\xi'\eta'\zeta'\tau'}. \tag{6.}\] \NFolio{F35}{144}Speciell ist
\[\left[x\binom{\alpha\beta\gamma\delta}{\xi\eta\zeta\tau}\right]^2 = \left[x\binom{\varkappa\lambda\mu\nu}{\xi\eta\zeta\tau}\right]^2\]
und folglich\FA{q-F35-2-7}
\[x\binom{\alpha\beta\gamma\delta}{\xi\eta\zeta\tau} = \varepsilon x\binom{\varkappa\lambda\mu\nu}{\xi\eta\zeta\tau}, \tag{7.}\]
wo \(\varepsilon^2 = 1\) ist. Das so definirte Vorzeichen \(\varepsilon\) ist der Gleichung \Go{de-q-F35-2-6}{(6.)} zufolge unabhängig von \(\xi\), \(\eta\), \(\zeta\), \(\tau\) und unabhängig davon, welche gerade Permutation von \(0,\penalty300  1,\penalty300  \ldots 7\) für \(\alpha\beta\gamma\delta\varkappa\lambda\mu\nu\) gewählt wird. Zu den Relationen \Go{de-q-F35-2-2}{(2.)} füge ich nun noch die weitere Einschränkung hinzu, dass\FA{q-F35-2-8}
\[\varepsilon = +1 \tag{8.}\]
sein soll.

Nach Formel \Go{de-q-F35-2-6}{(6.)} sind die Verhältnisse der Determinanten vierten Grades des Systems \Go{de-q-F35-2-3}{(3.)} von \(x\) unabhängig. Nach Gleichung \Go{de-q-F35-2-5}{(5.)} ist daher\FA{q-F35-2-9}
\[x\binom{\alpha'\beta'\gamma'\delta'}{\alpha\beta\gamma\delta} = f_{\alpha\beta\gamma\delta}f_{\alpha'\beta'\gamma'\delta'}F(x), \tag{9.}\]
wo \(F(x)\) eine Function vierten Grades von \(x\) ist. Die durch diese Gleichung definirte Constante \(f_{\alpha\beta\gamma\delta}\) ist von Null verschieden, wenn die Indices \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) verschieden sind, wechselt das Zeichen, wenn man zwei der Indices unter einander vertauscht, und verschwindet, wenn zwei der Indices einander gleich sind. Diese Constanten sind nur bis auf einen gemeinsamen Factor genau definirt, den ich unbestimmt lasse. Ist derselbe fixirt, so ist \(F(x)\) durch die Gleichungen \Go{de-q-F35-2-9}{(9.)} vollständig definirt. Speciell ist\FA{q-F35-2-10}
\[f_{\alpha\beta\gamma\delta}^2F(x) = N(\sqrt{x_{\alpha\beta}x_{\gamma\delta}} + \sqrt{x_{\alpha\gamma}x_{\delta\beta}} + \sqrt{x_{\alpha\delta}x_{\beta\gamma}}), \tag{10.}\]
und folglich sind die Geraden \(a_{\alpha\beta}\) die 28 Doppeltangenten der Curve vierter Ordnung \(F = 0\). Nach Gleichung \Go{de-q-F35-2-7}{(7.)} ist ferner\FA{q-F35-2-11}
\[f_{\varkappa\lambda\mu\nu} = \varepsilon f_{\alpha\beta\gamma\delta}, \tag{11.}\]
wo \(\varepsilon = +1\) oder \(-1\) ist, je nachdem \(\alpha\beta\gamma\delta\varkappa\lambda\mu\nu\) eine eigentliche oder uneigentliche Vertauschung der Indices \(0,\penalty300  1,\penalty300  \ldots 7\) ist.

Ist \(\lambda\) ein veränderlicher Index und sind \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) feste Indices, so ist die Determinante
\[x\binom{\alpha'\beta'\gamma'\lambda}{\alpha\beta\gamma\lambda} = f_{\alpha\beta\gamma\lambda}f_{\alpha'\beta'\gamma'\lambda}F(x)\]
eine lineare Verbindung der Producte \(x_{\alpha\lambda}x_{\alpha'\lambda}\), \(x_{\alpha\lambda}x_{\beta'\lambda}\) u. s. w. Aus der Gleichung\FA{q-F35-2-12}
\[\sum\limits_\lambda x_{\alpha\lambda}x_{\beta\lambda} = 0 \tag{12.}\] \NFolio{F35}{145}folgt daher\FA{q-F35-2-13}
\[\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}f_{\alpha'\beta'\gamma'\lambda} = 0. \tag{13.}\]
Sind \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\), \(\varrho\) die fünf von \(\alpha'\), \(\beta'\), \(\gamma'\) verschiedenen Indices, so kann man diese Gleichung mit Hülfe der Formel \Go{de-q-F35-2-11}{(11.)} auf die Gestalt bringen\FA{q-F35-2-14}
\[f_{\alpha\beta\gamma\varkappa}f_{\lambda\mu\nu\varrho} + f_{\alpha\beta\gamma\lambda}f_{\mu\nu\varrho\varkappa} + f_{\alpha\beta\gamma\mu}f_{\nu\varrho\varkappa\lambda} + f_{\alpha\beta\gamma\nu}f_{\varrho\varkappa\lambda\mu} + f_{\alpha\beta\gamma\varrho}f_{\varkappa\lambda\mu\nu} = 0. \tag{14.}\]
Diese Gleichungen zeigen aber, dass man acht lineare Functionen \Go{de-q-F35-1-1}{(1.)} \Go{de-F35-s1}{§ 1} so bestimmen kann, dass \(f_{\alpha\beta\gamma\delta}\) gleich der Determinante \Go{de-q-F35-1-2}{(2.)} \Go{de-F35-s1}{§ 1} wird. Nach einem bekannten Determinantensatze kann man z. B.
\[f_{0123}^{\frac{3}{4}}a_\lambda^{(\alpha)} = f_{\lambda\beta\gamma\delta} \qquad (\lambda = 0, 1, \ldots 7)\]
setzen, wo \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) irgend eine eigentliche Vertauschung von 0, 1, 2, 3 ist, also speciell
\[a_\alpha^{(\alpha)} = f_{0123}^{\frac{1}{4}}, \quad a_\beta^{(\alpha)} = 0.\]
Diese Darstellung zeigt, dass man die 35 Verhältnisse \(f_{\varkappa\lambda\mu\nu} : f_{0123}\) durch die 16 Verhältnisse \(f_{\lambda\beta\gamma\delta} : f_{0123}\) \((\lambda = 4,\penalty300  5,\penalty300  6,\penalty300  7)\) rational ausdrücken kann. Nach Gleichung \Go{de-q-F35-2-13}{(13.)} bilden aber diese (mit \(i\) multiplicirt) die Coefficienten einer orthogonalen Substitution und lassen sich daher mit Hülfe der \emph{Cayley}schen Formeln durch sechs Parameter rational ausdrücken. Anstatt aber (vgl. \emph{Riemann}, Zur Theorie der \emph{Abel}schen Functionen für den Fall \(p = 3\); Ges. Werke S. 472) solche sechs unabhängigen Constanten einzuführen, ist es vortheilhafter, die Verhältnisse der sämmtlichen 36 (oder vielmehr 72) Grössen \(f_{\alpha\beta\gamma\delta}\) als (irrationale) Invarianten der Form \(F(x)\) beizubehalten \Fn{Ist \(\alpha\beta\gamma\varkappa\lambda\mu\nu\) eine eigentliche Vertauschung der sieben Indices \(1,\penalty300  2,\penalty300  \ldots 7\), und bezeichnet man \(f_{\varkappa\lambda\mu\nu} = f_{0\alpha\beta\gamma}\) mit \(f_{\alpha\beta\gamma}\), so erhält man die Grössen, deren Verhältnisse Herr \emph{Schottky} (Abriss einer Theorie der \emph{Abel}schen Functionen von drei Variabeln \Go{de-F35-s8}{§ 8}, S. 30) als Invarianten von \(F(x)\) benutzt hat.}.

Nach Formel \Go{de-q-F35-2-13}{(13.)} ist
\[\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}z_\lambda = 0, \tag{15.}\]
wenn \(z_{\alpha'} = z_{\beta'} = z_{\gamma'} = 0\) ist, und \(\alpha'\), \(\beta'\), \(\gamma'\) irgend drei der acht Indices sind, und folglich gilt diese Gleichung identisch (vgl. D. \Go{de-F32-s3}{§ 3}, \Go{de-q-F32-3-17}{(17.)}). Sind daher \(t^0\), \(t'\), \(t''\), \(t'''\) die Coordinaten eines beliebigen Punktes \(t\), und geht \(z_\lambda\) in \(t_\lambda\) über, falls man \(z\) durch \(t\) ersetzt, so ergiebt sich aus dieser Relation in derselben Weise die Gleichung \(\sum z_\lambda t_\lambda = 0\), und folglich ist auch, wenn \(g(u)\) eine beliebige quadratische Function ist,\FA{q-F35-2-16}
\[\sum g(a_\lambda) = 0. \tag{16.}\] \NFolio{F35}{146}Mit Hülfe dieser Beziehung kann man nun folgenden Satz beweisen: Setzt man\FA{q-F35-2-17}
\[f = f_{0246}f_{0257}f_{0347}f_{0356} - f_{0357}f_{0346}f_{0256}f_{0247}, \tag{17.}\]
so ist auch allgemein\FA{q-F35-2-18}
\[\varepsilon f = f_{\varkappa\alpha\beta\gamma}f_{\varkappa\alpha\beta'\gamma'}f_{\varkappa\alpha'\beta\gamma'}f_{\varkappa\alpha'\beta'\gamma} - f_{\varkappa\alpha'\beta'\gamma'}f_{\varkappa\alpha'\beta\gamma}f_{\varkappa\alpha\beta'\gamma}f_{\varkappa\alpha\beta\gamma'}, \tag{18.}\]
wo \(\varepsilon = +1\) oder \(-1\) ist, je nachdem \(\varkappa\varkappa'\alpha\alpha'\beta\beta'\gamma\gamma'\) eine eigentliche oder uneigentliche Permutation von \(0,\penalty300  1,\penalty300  \ldots 7\) ist. Um dies einzusehen, genügt es nachzuweisen, dass der Ausdruck \Go{de-q-F35-2-18}{(18.)} das Zeichen wechselt, falls man den Index \(\varkappa'\) mit irgend einem der sieben übrigen Indices vertauscht. Wendet man auf jede in dem Ausdrucke \Go{de-q-F35-2-17}{(17.)} vorkommende Grösse \(f_{\varkappa\lambda\mu\nu}\) die Formel \Go{de-q-F35-2-11}{(11.)} an, so ergiebt sich
\[f = f_{1357}f_{1346}f_{1256}f_{1247} - f_{1246}f_{1257}f_{1347}f_{1356}.\]
Demnach wechselt der Ausdruck \Go{de-q-F35-2-17}{(17.)} das Zeichen, wenn man 0 mit 1 vertauscht, und ebenso der Ausdruck \Go{de-q-F35-2-18}{(18.)}, wenn man \(\varkappa\) mit \(\varkappa'\) vertauscht. Ersetzt man ferner in diesem Ausdrucke \(a_\alpha\) durch \(u\), so erhält man die quadratische Function
\[\begin{aligned} g(u) = {} & (a_\varkappa, u, a_\beta, a_\gamma)(a_\varkappa, u, a_{\beta'}, a_{\gamma'})f_{\varkappa\alpha'\beta\gamma'}f_{\varkappa\alpha'\beta'\gamma} \\ & - f_{\varkappa\alpha'\beta'\gamma'}f_{\varkappa\alpha'\beta\gamma}(a_\varkappa, u, a_{\beta'}, a_\gamma)(a_\varkappa, u, a_\beta, a_{\gamma'}), \end{aligned}\]
welche für \(u = a_\varkappa\), \(a_\beta\), \(a_\gamma\), \(a_{\beta'}\), \(a_{\gamma'}\) und \(a_{\alpha'}\) verschwindet. Wendet man auf diese die Formel \Go{de-q-F35-2-16}{(16.)} an, so ergiebt sich die Gleichung \(g(a_\alpha) + g(a_{\varkappa'}) = 0\), welche zeigt, dass der Ausdruck \Go{de-q-F35-2-18}{(18.)} das Zeichen wechselt, wenn man \(\varkappa'\) mit \(\alpha\) vertauscht, u. s. w.

\Head{\SecMark{F35-s3}{§ 3. Die linearen Gleichungen zwischen den Functionen xαβ}§ 3. Die linearen Gleichungen zwischen den Functionen \(x_{\alpha\beta}\).}
Ist \(\lambda\) ein veränderlicher Index, so ist die Determinante
\[x\binom{\alpha'\beta'\gamma'\delta'}{\beta\gamma\delta\lambda} = f_{\beta\gamma\delta\lambda}f_{\alpha'\beta'\gamma'\delta'}F\]
eine lineare Verbindung von \(x_{\alpha'\lambda}\), \(x_{\beta'\lambda}\), \(x_{\gamma'\lambda}\), \(x_{\delta'\lambda}\), und mithin ist den Formeln \Go{de-q-F35-2-12}{(12.)} \Go{de-F35-s2}{§ 2} zufolge\FA{q-F35-3-1}
\[\sum\limits_\lambda f_{\beta\gamma\delta\lambda}x_{\alpha\lambda} = 0. \tag{1.}\]
Wie oben folgt daraus, dass auch identisch
\[\sum\limits_\lambda x_{\alpha\lambda}z_\lambda = 0 \tag{2.}\] \NFolio{F35}{147}ist. Aus diesen Gleichungen habe ich D. \Go{de-F32-s7}{§ 7} bewiesen, dass man eine quadratische Function von \(u\)\FA{q-F35-3-3}
\[G(x, u) = \sum\limits_{\mu,\nu} x^{\mu,\nu}u^{(\mu)}u^{(\nu)}, \tag{3.}\]
deren Coefficienten \(x^{\mu,\nu}\) lineare Functionen von \(x\) sind, so bestimmen kann, dass die Gleichungen \Go{de-q-F35-1-9}{(9.)} und \Go{de-q-F35-1-10}{(10.)} \Go{de-F35-s1}{§ 1} bestehen.

Multiplicirt man die Gleichung
\[-x_{\varkappa 6}z_6 - x_{\varkappa 7}z_7 = \sum\limits_\lambda{}_0^5\, x_{\varkappa\lambda}z_\lambda\]
mit \(z_\varkappa\) und summirt nach \(\varkappa\) von 0 bis 5, so erhält man
\[2x_{67}z_6z_7 = \sum\limits_{\varkappa,\lambda}{}_0^5\, x_{\varkappa\lambda}z_\varkappa z_\lambda, \tag{4.}\]
und daraus, indem man \(z_3 = z_4 = z_5 = 0\) setzt,
\[f_{3456}f_{3457}x_{67} = f_{3451}f_{3452}x_{12} + f_{3452}f_{3450}x_{20} + f_{3450}f_{3451}x_{01} \tag{5.}\]
oder\FA{q-F35-3-6}
\[f_{0126}f_{0127}x_{67} = f_{6701}f_{6702}x_{12} + f_{6712}f_{6710}x_{20} + f_{6720}f_{6721}x_{01}. \tag{6.}\]
Hierin vertausche man 6 mit 5 und eliminire dann \(x_{12}\). Mit Hülfe der in Gleichung \Go{de-q-F35-2-14}{(14.)} \Go{de-F35-s2}{§ 2} enthaltenen Formel\FA{q-F35-3-7}
\[f_{\varkappa\lambda\alpha\beta}f_{\varkappa\lambda\gamma\delta} + f_{\varkappa\lambda\alpha\gamma}f_{\varkappa\lambda\delta\beta} + f_{\varkappa\lambda\alpha\delta}f_{\varkappa\lambda\beta\gamma} = 0 \tag{7.}\]
findet man so
\[f_{0671}f_{0672}f_{0125}x_{57} - f_{0571}f_{0572}f_{0126}x_{67} = -f_{0257}f_{0267}f_{1567}x_{01} + f_{0157}f_{0167}f_{2567}x_{02}.\]
Vertauscht man 2 mit 3 und eliminirt dann \(x_{57}\), so erhält man mit Berücksichtigung der Formeln \Go{de-q-F35-2-18}{(18.)} \Go{de-F35-s2}{§ 2} und \Go{de-q-F35-3-7}{(7.)}\FA{q-F35-3-8}
\[-fx_{67} = f_{0234}f_{0235}f_{0267}f_{0367}x_{01} + f_{0314}f_{0315}f_{0367}f_{0167}x_{02} + f_{0124}f_{0125}f_{0167}f_{0267}x_{03}. \tag{8.}\]
Aus dieser Gleichung (und den analogen) folgt, dass \(f\) von Null verschieden ist. Denn sonst würden die sieben Geraden \(a_{0\lambda}\) alle durch einen Punkt \(P_0\) gehen, die sieben Geraden \(a_{1\lambda}\) alle durch einen Punkt \(P_1\) u. s. w., die Gerade \(a_{\alpha\beta}\) würde also durch die Punkte \(P_\alpha\) und \(P_\beta\) gehen. Nach der Voraussetzung können die acht Punkte \(P_0,\penalty300  P_1,\penalty300  \ldots P_7\) nicht alle in einen zusammenfallen. Fielen sie nur zum Theil zusammen, so wären die 28 Geraden \(a_{\alpha\beta}\) nicht alle von einander verschieden. Wären sie acht verschiedene Punkte, so würde nach Gleichung \Go{de-q-F35-2-10}{(10.)} \Go{de-F35-s2}{§ 2} die Curve \(F = 0\) durch jeden von ihnen gehen und in jedem sieben verschiedene Doppeltangenten haben.

Bedient man sich der D. \Go{de-F32-s5}{§ 5} eingeführten Bezeichnung, so folgt aus dieser Gleichung
\[-f[67, 01, 02] = f_{0124}f_{0125}f_{0167}f_{0267}[01, 02, 03],\] \NFolio{F35}{148}und aus der Gleichung \Go{de-q-F35-3-6}{(6.)}
\[-f_{0126}f_{0127}[67, 01, 02] = f_{0167}f_{0267}[12, 20, 01].\]
Mithin ist
\[[12, 20, 01]ff_{0123} = [01, 02, 03](\prod\limits_\lambda{}_3^7 f_{012\lambda}).\]
Durch Vertauschung von 0 und 1 oder von 3 und 4 ergiebt sich daraus
\[[10, 12, 13] = -[01, 02, 03), \quad \frac{[01, 02, 03]}{f_{0123}} = \frac{[01, 02, 04]}{f_{0124}}.\text{\Sic{f293}}\]
Setzt man also
\[[01, 02, 03] = mf_{0123},\]
so bleibt \(m\) bei jeder Vertauschung der Indices ungeändert. Aus den obigen Formeln erhält man folglich die Relationen\FA{q-F35-3-9}
\[[\alpha\beta, \alpha\gamma, \alpha\delta] = mf_{\alpha\beta\gamma\delta}, \tag{9.}\]
\[\FA{q-F35-3-10}\mathopen{}f[\beta\gamma, \gamma\alpha, \alpha\beta] = m\prod\limits_\lambda(f_{\alpha\beta\gamma\lambda}), \tag{10.}\]
\[\FA{q-F35-3-11}\mathopen{}f[\alpha\beta, \varkappa\lambda, \varkappa\mu] = -mf_{\varkappa\lambda\alpha\beta}f_{\varkappa\mu\alpha\beta}f_{\varkappa\lambda\mu\varrho}f_{\varkappa\lambda\mu\sigma}f_{\varkappa\lambda\mu\tau}. \tag{11.}\]
In der Gleichung \Go{de-q-F35-3-10}{(10.)} durchläuft \(\lambda\) die fünf von \(\alpha\), \(\beta\), \(\gamma\) verschiedenen Indices, in der Gleichung \Go{de-q-F35-3-11}{(11.)} sind \(\varrho\), \(\sigma\), \(\tau\) die drei von \(\alpha\), \(\beta\), \(\varkappa\), \(\lambda\), \(\mu\) verschiedenen Indices. Da die 28 Geraden \(a_{\alpha\beta}\) nicht sämmtlich durch einen Punkt gehen, so ist \(m\) von Null verschieden. Mit Hülfe dieser Formeln kann man in allen zwischen den Functionen \(x_{\alpha\beta}\) bestehenden Identitäten die Coefficienten bestimmen.

\Head{\SecMark{F35-s4}{§ 4. Die quadratischen Gleichungen zwischen den Functionen xαβ. Die 63 Covarianten Gα}§ 4. Die quadratischen Gleichungen zwischen den Functionen \(x_{\alpha\beta}\). Die 63 Covarianten \(G_\alpha\).}
Nach Gleichung \Go{de-q-F35-3-8}{(8.)} \Go{de-F35-s3}{§ 3} ist
\[\frac{fx_{12}}{f_{0123}f_{0124}f_{0125}} = \sum\limits_\lambda\frac{f_{126\lambda}f_{127\lambda}x_{0\lambda}}{f_{012\lambda}},\]
wo \(\lambda\) alle Indices durchläuft, für welche der Nenner \(f_{012\lambda}\) nicht verschwindet. Folglich ist
\[\begin{gathered} f\left(\frac{x_{02}x_{12}}{f_{0123}f_{0124}f_{0125}} + \frac{x_{03}x_{13}}{f_{0132}f_{0134}f_{0135}} + \frac{x_{04}x_{14}}{f_{0142}f_{0143}f_{0145}} + \frac{x_{05}x_{15}}{f_{0152}f_{0153}f_{0154}}\right) \\ = \sum\limits_\lambda\frac{f_{126\lambda}f_{127\lambda}x_{02}x_{0\lambda}}{f_{012\lambda}} + \sum\limits_\lambda\frac{f_{136\lambda}f_{137\lambda}x_{03}x_{0\lambda}}{f_{013\lambda}} + \cdots. \end{gathered}\]
Auf der rechten Seite hat z. B. \(x_{02}x_{03}\) den Coefficienten
\[\frac{f_{1263}f_{1273}}{f_{0123}} + \frac{f_{1362}f_{1372}}{f_{0132}} = 0.\] \NFolio{F35}{149}Mithin verschwindet die betrachtete Summe, und ebenso ist allgemein\FA{q-F35-4-1}
\[\left\{\begin{gathered} f_{\mu\nu\alpha\beta}f_{\mu\nu\alpha\gamma}f_{\mu\nu\alpha\delta}x_{\varkappa\alpha}x_{\lambda\alpha} + f_{\mu\nu\beta\alpha}f_{\mu\nu\beta\gamma}f_{\mu\nu\beta\delta}x_{\varkappa\beta}x_{\lambda\beta} \\ + f_{\mu\nu\gamma\alpha}f_{\mu\nu\gamma\beta}f_{\mu\nu\gamma\delta}x_{\varkappa\gamma}x_{\lambda\gamma} + f_{\mu\nu\delta\alpha}f_{\mu\nu\delta\beta}f_{\mu\nu\delta\gamma}x_{\varkappa\delta}x_{\lambda\delta} = 0. \end{gathered}\right. \tag{1.}\]
Setzt man zur Abkürzung\FA{q-F35-4-2}
\[f_{\alpha\beta\gamma} = \prod\limits_\lambda f_{\alpha\beta\gamma\lambda}, \tag{2.}\]
so ist, wie ich beiläufig bemerke, allgemeiner\FA{q-F35-4-3}
\[\sum\limits_\mu\frac{x_{\varkappa\mu}x_{\lambda\mu}y_{\varkappa\mu}y_{\lambda\mu}}{f_{\varkappa\lambda\mu}} = 0, \tag{3.}\]
wo \(x\) und \(y\) zwei willkürliche Punkte sind.

Demnach lassen sich die sechs quadratischen Functionen\FA{q-F35-4-4}
\[x_{02}x_{12}, \quad x_{03}x_{13}, \quad \ldots \quad x_{07}x_{17} \tag{4.}\]
alle durch 3 unter ihnen linear ausdrücken, oder die sechs Linienpaare \(x_{0\lambda}x_{1\lambda} = 0\) gehören alle demselben Kegelschnittnetze an. Die \emph{Jacobi}sche Covariante eines solchen Netzes definire ich durch die Gleichung\FA{q-F35-4-5}
\[2mf_{\varkappa\lambda\beta\gamma}f_{\varkappa\lambda\gamma\alpha}f_{\varkappa\lambda\alpha\beta}G_{\varkappa\lambda}(x) = \frac{\partial(x_{\varkappa\alpha}x_{\lambda\alpha}, x_{\varkappa\beta}x_{\lambda\beta}, x_{\varkappa\gamma}x_{\lambda\gamma})}{\partial(x', x'', x''')}. \tag{5.}\]
Der Relation \Go{de-q-F35-4-1}{(1.)} zufolge bleibt diese Function \(G_{\varkappa\lambda}\) ungeändert, wenn man \(\alpha\), \(\beta\), \(\gamma\) durch irgend drei andere von \(\varkappa\), \(\lambda\) verschiedene Indices ersetzt. Ferner ergiebt sich aus dieser Definition, dass
\[G_{\lambda\varkappa} = -G_{\varkappa\lambda} \tag{6.}\]
ist. Daher setze ich \(G_{\lambda\lambda} = 0\). Durch Ausrechnung der Functionaldeterminante erhält man
\[2mf_{\varkappa\lambda\beta\gamma}f_{\varkappa\lambda\gamma\alpha}f_{\varkappa\lambda\alpha\beta}G_{\varkappa\lambda} = |a_{\varkappa\mu}^{(\nu)}x_{\lambda\mu} + a_{\lambda\mu}^{(\nu)}x_{\varkappa\mu}| \qquad \binom{\mu = \alpha, \beta, \gamma}{\nu = 1, 2, 3}.\]
Nun ist aber
\[\sum\limits_\nu{}_1^3(a_{\varkappa\mu}^{(\nu)}x_{\lambda\mu} - a_{\lambda\mu}^{(\nu)}x_{\varkappa\mu})x^{(\nu)} = x_{\varkappa\mu}x_{\lambda\mu} - x_{\lambda\mu}x_{\varkappa\mu} = 0 \qquad (\mu = \alpha, \beta, \gamma).\]
Eliminirt man \(x'\), \(x''\), \(x'''\) aus diesen drei Gleichungen, so erhält man
\[|a_{\varkappa\mu}^{(\nu)}x_{\lambda\mu} - a_{\lambda\mu}^{(\nu)}x_{\varkappa\mu}| = 0.\]
Addirt man diese Gleichung zu der vorhergehenden, so findet man
\[\begin{gathered} mf_{\varkappa\lambda\beta\gamma}f_{\varkappa\lambda\gamma\alpha}f_{\varkappa\lambda\alpha\beta}G_{\varkappa\lambda} = [\lambda\alpha, \lambda\beta, \lambda\gamma]x_{\varkappa\alpha}x_{\varkappa\beta}x_{\varkappa\gamma} + [\lambda\alpha, \varkappa\beta, \varkappa\gamma]x_{\varkappa\alpha}x_{\lambda\beta}x_{\lambda\gamma} \\ + [\varkappa\alpha, \lambda\beta, \varkappa\gamma]x_{\lambda\alpha}x_{\varkappa\beta}x_{\lambda\gamma} + [\varkappa\alpha, \varkappa\beta, \lambda\gamma]x_{\lambda\alpha}x_{\lambda\beta}x_{\varkappa\gamma} \end{gathered}\] \NFolio{F35}{150}und folglich\FA{q-F35-4-7}
\[\left\{\begin{aligned} & ff_{\varkappa\lambda\beta\gamma}f_{\varkappa\lambda\gamma\alpha}f_{\varkappa\lambda\alpha\beta}G_{\varkappa\lambda}(x) = ff_{\lambda\alpha\beta\gamma}x_{\varkappa\alpha}x_{\varkappa\beta}x_{\varkappa\gamma} \\ & + f_{\varkappa\lambda\gamma\alpha}f_{\varkappa\lambda\alpha\beta}f_{\varkappa\beta\gamma\mu}f_{\varkappa\beta\gamma\nu}f_{\varkappa\beta\gamma\varrho}x_{\varkappa\alpha}x_{\lambda\beta}x_{\lambda\gamma} \\ & + f_{\varkappa\lambda\alpha\beta}f_{\varkappa\lambda\beta\gamma}f_{\varkappa\gamma\alpha\mu}f_{\varkappa\gamma\alpha\nu}f_{\varkappa\gamma\alpha\varrho}x_{\lambda\alpha}x_{\varkappa\beta}x_{\lambda\gamma} \\ & + f_{\varkappa\lambda\beta\gamma}f_{\varkappa\lambda\gamma\alpha}f_{\varkappa\alpha\beta\mu}f_{\varkappa\alpha\beta\nu}f_{\varkappa\alpha\beta\varrho}x_{\lambda\alpha}x_{\lambda\beta}x_{\varkappa\gamma}. \end{aligned}\right. \tag{7.}\]

Sind \(\alpha\), \(\beta\), \(\gamma\) die Zahlen 1, 2, 3, so ist nach Formel \Go{de-q-F35-3-6}{(6.)} \Go{de-F35-s3}{§ 3}
\[\frac{f_{0\alpha\beta 4}f_{0\alpha\beta 5}x_{45}}{f_{450\alpha}f_{450\beta}f_{45\alpha\beta}} = \frac{x_{0\alpha}}{f_{0\alpha 45}} - \frac{x_{0\beta}}{f_{0\beta 45}} + \frac{x_{\alpha\beta}}{f_{\alpha\beta 45}}.\]
Multiplicirt man mit \(\frac{x_{0\gamma}}{f_{0\gamma 45}}\) und addirt die drei so erhaltenen Gleichungen, so findet man
\[\begin{gathered} \frac{x_{01}x_{23}}{f_{0145}f_{2345}} + \frac{x_{02}x_{31}}{f_{0245}f_{3145}} + \frac{x_{03}x_{12}}{f_{0345}f_{1245}} \\ = \frac{x_{45}}{f_{4501}f_{4502}f_{4503}}\left[\frac{f_{0234}f_{0235}x_{01}}{f_{2345}} + \frac{f_{0314}f_{0315}x_{02}}{f_{3145}} + \frac{f_{0124}f_{0125}x_{03}}{f_{1245}}\right]. \end{gathered}\]
Nach Formel \Go{de-q-F35-3-8}{(8.)} \Go{de-F35-s3}{§ 3} ist die letztere Summe gleich \(\frac{-fx_{67}}{f_{4523}f_{4531}f_{4512}}\), und folglich ist\FA{q-F35-4-8}
\[-fx_{45}x_{67} = f_{0245}f_{0267}f_{0345}f_{0367}x_{01}x_{23} + f_{0345}f_{0367}f_{0145}f_{0167}x_{02}x_{31} + f_{0145}f_{0167}f_{0245}f_{0267}x_{03}x_{12}. \tag{8.}\]

Allgemeiner gilt die Gleichung\FA{q-F35-4-9}
\[\left\{\begin{aligned} & \frac{x_{01}x_{23}y_{01}y_{23}}{\Pi f_{014\lambda}f_{234\lambda}} + \frac{x_{02}x_{31}y_{02}y_{31}}{\Pi f_{024\lambda}f_{314\lambda}} + \frac{x_{03}x_{12}y_{03}y_{12}}{\Pi f_{034\lambda}f_{124\lambda}} \\ = {} & \frac{x_{45}x_{67}y_{45}y_{67}}{\Pi f_{450\varkappa}f_{670\varkappa}} + \frac{x_{46}x_{75}y_{46}y_{75}}{\Pi f_{460\varkappa}f_{750\varkappa}} + \frac{x_{47}x_{56}y_{47}y_{56}}{\Pi f_{470\varkappa}f_{560\varkappa}}, \end{aligned}\right. \tag{9.}\]
wo sich \(\varkappa\) von 1 bis 3 und \(\lambda\) von 5 bis 7 bewegt. (In den Nennern sind die Indices 0 und 4 nur scheinbar bevorzugt.)

Demnach gehören die sechs Linienpaare, welche man erhält, indem man je eine der sechs quadratischen Functionen\FA{q-F35-4-10}
\[x_{01}x_{23}, \quad x_{02}x_{31}, \quad x_{03}x_{12}, \quad x_{45}x_{67}, \quad x_{46}x_{75} \quad x_{47}x_{56} \tag{10.}\]
gleich Null setzt, alle demselben Kegelschnittnetze an. Wie leicht zu zeigen, berührt ein Kegelschnitt dieses Netzes
\[px_{01}x_{23} + qx_{02}x_{31} + rx_{03}x_{12} = 0\]
die Curve \(F = 0\) in vier Punkten, falls
\[\frac{1}{p} + \frac{1}{q} + \frac{1}{r} = 0\] \NFolio{F35}{151}ist, und jeder andere Kegelschnitt desselben geht durch die acht Berührungspunkte von zwei Berührungskegelschnitten hindurch.

Die \emph{Jacobi}sche Covariante eines solchen Netzes definire ich durch die Gleichung
\[2mf_{\alpha\beta\gamma\delta}^2G_{\alpha\beta\gamma\delta}(x) = \frac{\partial(x_{\alpha\beta}x_{\gamma\delta}, x_{\alpha\gamma}x_{\delta\beta}, x_{\alpha\delta}x_{\beta\gamma})}{\partial(x', x'', x''')}, \tag{11.}\]
so dass \(G_{\alpha\beta\gamma\delta}\) das Zeichen wechselt, wenn man zwei Indices mit einander vertauscht, und dass sich \(G_{0123}\) von \(G_{4567}\) nur durch einen constanten Factor unterscheiden kann (\Go{de-F35-s8}{§ 8}, \Go{de-q-F35-8-2}{(2.)}). Sind die Indices nicht alle unter einander verschieden, so bedeutet das Zeichen \(G_{\alpha\beta\gamma\delta}\) die Null. Durch Ausrechnung der Functionaldeterminante findet man in derselben Weise wie oben
\[\begin{aligned} mf_{\alpha\beta\gamma\delta}^2G_{\alpha\beta\gamma\delta} = {} & [\alpha\beta, \alpha\gamma, \alpha\delta]x_{\gamma\delta}x_{\delta\beta}x_{\beta\gamma} + [\alpha\beta, \delta\beta, \beta\gamma]x_{\gamma\delta}x_{\alpha\gamma}x_{\alpha\delta} \\ & + [\gamma\delta, \alpha\gamma, \beta\gamma]x_{\alpha\beta}x_{\delta\beta}x_{\alpha\delta} + [\gamma\delta, \delta\beta, \alpha\delta]x_{\alpha\beta}x_{\alpha\gamma}x_{\beta\gamma} \\ = {} & [\gamma\delta, \delta\beta, \beta\gamma]x_{\alpha\beta}x_{\alpha\gamma}x_{\alpha\delta} + [\gamma\delta, \alpha\gamma, \alpha\delta]x_{\alpha\beta}x_{\delta\beta}x_{\beta\gamma} \\ & + [\alpha\beta, \delta\beta, \alpha\delta]x_{\gamma\delta}x_{\alpha\gamma}x_{\beta\gamma} + [\alpha\beta, \alpha\gamma, \beta\gamma]x_{\gamma\delta}x_{\delta\beta}x_{\alpha\delta}, \end{aligned}\]
und folglich (vgl. \emph{Aronhold}, l. c. S. 517)\FA{q-F35-4-12}
\[f_{\alpha\beta\gamma\delta}G_{\alpha\beta\gamma\delta} = x_{\beta\gamma}x_{\gamma\delta}x_{\delta\beta} + x_{\gamma\delta}x_{\delta\alpha}x_{\alpha\gamma} + x_{\delta\alpha}x_{\alpha\beta}x_{\beta\delta} + x_{\alpha\beta}x_{\beta\gamma}x_{\gamma\alpha} \tag{12.}\]
und, wenn \(\lambda\) die vier von \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) verschiedenen Indices durchläuft,\FA{q-F35-4-13}
\[\left\{\begin{aligned} -ff_{\alpha\beta\gamma\delta}G_{\alpha\beta\gamma\delta} = {} & (\Pi f_{\beta\gamma\delta\lambda})x_{\alpha\beta}x_{\alpha\gamma}x_{\alpha\delta} + (\Pi f_{\alpha\gamma\delta\lambda})x_{\beta\alpha}x_{\beta\gamma}x_{\beta\delta} \\ & + (\Pi f_{\alpha\beta\delta\lambda})x_{\gamma\alpha}x_{\gamma\beta}x_{\gamma\delta} + (\Pi f_{\alpha\beta\gamma\lambda})x_{\delta\alpha}x_{\delta\beta}x_{\delta\gamma}. \end{aligned}\right. \tag{13.}\]

Die sechs Paare von Doppeltangenten \Go{de-q-F35-4-4}{(4.)} bilden eine \emph{Steiner}sche Gruppe, von der ich sagen will, sie gehöre zur \emph{Charakteristik} \([01]\). Ebenso bilden die sechs Paare von Doppeltangenten \Go{de-q-F35-4-10}{(10.)} eine \emph{Steiner}sche Gruppe, die zur Charakteristik \([0123]\) gehört, so dass die beiden Charakteristiken \([0123]\) und \([4567]\) als gleichbedeutend zu betrachten sind. Ich habe D. \Go{de-F32-s6}{§ 6} die drei Doppeltangenten \(a_{\alpha\beta}\), \(a_{\beta\gamma}\), \(a_{\gamma\delta}\), deren Berührungspunkte auf einem Kegelschnitt liegen, \emph{syzygetisch} genannt, und ebenso die drei Doppeltangenten \(a_{\varkappa\lambda}\), \(a_{\mu\nu}\), \(a_{\varrho\sigma}\). Dagegen habe ich die drei Doppeltangenten \(a_{\alpha\beta}\), \(a_{\alpha\gamma}\), \(a_{\alpha\delta}\), deren Berührungspunkte nicht auf einem Kegelschnitt liegen, \emph{azygetisch} genannt, ebenso \(a_{\beta\gamma}\), \(a_{\gamma\alpha}\), \(a_{\alpha\beta}\) und \(a_{\alpha\beta}\), \(a_{\varkappa\lambda}\), \(a_{\varkappa\mu}\). Jetzt will ich zwei verschiedene \emph{Steiner}sche Gruppen \emph{syzygetisch} oder \emph{azygetisch} nennen, je nachdem ihre Charakteristiken eine gerade oder ungerade Anzahl von Indices gemeinsam haben. Azygetisch sind also \([\alpha\beta]\) und \([\alpha\gamma]\), \([\alpha\beta]\) und \([\alpha\varkappa\lambda\mu] = [\beta\gamma\delta\nu]\), \([\alpha\beta\gamma\varkappa]\) und \([\alpha\beta\gamma\lambda]\). Syzygetisch sind aber \([\alpha\beta]\) und \NFolio{F35}{152}\([\gamma\delta]\), \([\alpha\beta]\) und \([\alpha\beta\gamma\delta]\), \([\alpha\beta\gamma\delta]\) und \([\alpha\beta\varkappa\lambda]\). Unter den 63.31 Paaren, die sich aus den 63 \emph{Steiner}schen Gruppen bilden lassen, giebt es 63.15 Paare syzygetischer Gruppen und 63.16 Paare azygetischer Gruppen (\emph{Steiner} l. c. V.) Eine \emph{Steiner}sche Gruppe enthält zwölf Doppeltangenten, welche in sechs Paare conjugirter Geraden zerfallen. Zwei syzygetische Gruppen haben vier Gerade gemeinsam, z. B. die durch \([0123]\) und \([0145]\) charakterisirten Gruppen die vier Doppeltangenten
\[a_{01}, \quad a_{23}, \quad a_{45}, \quad a_{67}, \tag{14.}\]
von denen je drei syzygetisch sind, und von denen je zwei in einer der beiden Gruppen oder in der Gruppe \([2345]\) conjugirt sind. Zwei azygetische Gruppen aber haben sechs Gerade gemeinsam, z. B. die durch \([0126]\) und \([0127]\) charakterisirten Gruppen die Doppeltangenten
\[a_{12}, \quad a_{20}, \quad a_{01}, \quad a_{45}, \quad a_{53}, \quad a_{34}, \tag{15.}\]
von denen je drei azygetisch sind, und von denen nicht zwei in einer der beiden Gruppen conjugirt sind, und deren keine der Gruppe \([67]\) angehört.

\Head{\SecMark{F35-s5}{§ 5. Die Wurzelfunctionen}§ 5. Die Wurzelfunctionen.}
Liegt der Punkt \(x\) auf der Curve \(F(x) = 0\), so kann man, wie ich D. \Go{de-F32-s8}{§ 8} gezeigt habe, die Vorzeichen der Wurzeln
\[\sqrt{x_{\alpha\beta}} \qquad (\alpha, \beta = 0, 1, \ldots 7) \tag{1.}\]
so wählen, dass ihr System alternirend und vom Range 2 wird. Im Folgenden ist unter \(\sqrt{abc\ldots}\) immer das Product \(\sqrt{a}\sqrt{b}\sqrt{c}\ldots\) zu verstehen. Dann bestehen die Gleichungen\FA{q-F35-5-2}
\[\sqrt{x_{\beta\alpha}} = -\sqrt{x_{\alpha\beta}}, \quad \sqrt{x_{\alpha\beta}x_{\gamma\delta}} + \sqrt{x_{\alpha\gamma}x_{\delta\beta}} + \sqrt{x_{\alpha\delta}x_{\beta\gamma}} = 0, \tag{2.}\]
aus denen ich l. c. die weiteren Relationen\FA{q-F35-5-3}
\[f_{\varkappa\lambda\beta\gamma}\sqrt{x_{\varkappa\alpha}x_{\lambda\alpha}} + f_{\varkappa\lambda\gamma\alpha}\sqrt{x_{\varkappa\beta}x_{\lambda\beta}} + f_{\varkappa\lambda\alpha\beta}\sqrt{x_{\varkappa\gamma}x_{\lambda\gamma}} = 0 \tag{3.}\]
abgeleitet habe.

Aus den Formeln \Go{de-q-F35-4-8}{(8.)} \Go{de-F35-s4}{§ 4} und \Go{de-q-F35-2-13}{(13.)} \Go{de-F35-s2}{§ 2} folgt die Gleichung
\[\begin{aligned} fx_{45}x_{67} = {} & f_{0245}f_{0267}(f_{0245}f_{0267} + f_{0145}f_{0167})x_{01}x_{23} \\ & + f_{0145}f_{0167}(f_{0145}f_{0167} + f_{0245}f_{0267})x_{02}x_{31} \\ & - f_{0145}f_{0167}f_{0245}f_{0267}x_{03}x_{12}. \end{aligned}\]

\NFolio{F35}{153}Nach Formel \Go{de-q-F35-5-2}{(2.)} ist aber
\[x_{01}x_{23} + x_{02}x_{31} - x_{03}x_{12} = +2\sqrt{x_{01}x_{23}x_{02}x_{13}}\]
und mithin\FA{q-F35-5-4}
\[fx_{45}x_{67} = (f_{0145}f_{0167}\sqrt{x_{02}x_{13}} + f_{0245}f_{0267}\sqrt{x_{01}x_{23}})^2. \tag{4.}\]
Demnach lässt sich \(\sqrt{f}\) durch die oben definirten Wurzeln rational ausdrücken. Setzt man\FA{q-F35-5-5}
\[\sqrt{f}\sqrt{x_{45}x_{67}} = f_{0145}f_{0167}\sqrt{x_{02}x_{13}} + f_{0245}f_{0267}\sqrt{x_{01}x_{23}}, \tag{5.}\]
so behaupte ich, ist auch allgemein\FA{q-F35-5-6}
\[\sqrt{f}\sqrt{x_{\varkappa\lambda}x_{\mu\nu}} = f_{\alpha\beta\varkappa\lambda}f_{\alpha\beta\mu\nu}\sqrt{x_{\alpha\gamma}x_{\beta\delta}} + f_{\alpha\gamma\varkappa\lambda}f_{\alpha\gamma\mu\nu}\sqrt{x_{\alpha\beta}x_{\gamma\delta}}. \tag{6.}\]
Dass z. B. die rechte Seite der Gleichung \Go{de-q-F35-5-5}{(5.)} ungeändert bleibt, wenn man 2 mit 3 vertauscht, folgt aus den Gleichungen \Go{de-q-F35-2-13}{(13.)} \Go{de-F35-s2}{§ 2} und \Go{de-q-F35-5-2}{(2.)}. Vertauscht man ferner in der Gleichung \Go{de-q-F35-5-5}{(5.)} 5 mit 6 oder 5 mit 7, und geht dabei die linke Seite in \(\varepsilon'\sqrt{f}\sqrt{x_{46}x_{57}}\) oder \(\varepsilon''\sqrt{f}\sqrt{x_{47}x_{65}}\) über, so können \(\varepsilon'\) und \(\varepsilon''\) nach Formel \Go{de-q-F35-5-4}{(4.)} nur gleich \(\pm 1\) sein. Addirt man aber die drei so erhaltenen Gleichungen, so findet man nach Formel \Go{de-q-F35-3-7}{(7.)} \Go{de-F35-s3}{§ 3}
\[\sqrt{x_{45}x_{67}} + \varepsilon'\sqrt{x_{46}x_{75}} + \varepsilon''\sqrt{x_{47}x_{56}} = 0.\]
Nach Gleichung (3.)\Sic{f294} muss daher
\[\varepsilon' = \varepsilon'' = 1\]
sein. Endlich ist nach Gleichung \Go{de-q-F35-5-3}{(3.)}
\[\begin{gathered} f_{2540}\sqrt{x_{23}x_{53}} + f_{2503}\sqrt{x_{24}x_{54}} + f_{2534}\sqrt{x_{20}x_{50}} = 0, \\ f_{1540}\sqrt{x_{13}x_{53}} + f_{1503}\sqrt{x_{14}x_{54}} + f_{1534}\sqrt{x_{10}x_{50}} = 0. \end{gathered}\]
Eliminirt man daraus \(\sqrt{x_{50}}\), so erhält man
\[\begin{gathered} \sqrt{x_{53}}(f_{2540}f_{1534}\sqrt{x_{23}x_{10}} - f_{1540}f_{2534}\sqrt{x_{13}x_{20}}) \\ + \sqrt{x_{54}}(f_{2503}f_{1534}\sqrt{x_{24}x_{10}} - f_{1503}f_{2534}\sqrt{x_{14}x_{20}}) = 0. \end{gathered}\]
Mit Hülfe dieser Beziehung zeigt man leicht, dass das Vorzeichen von \(\sqrt{f}\) in der Gleichung \Go{de-q-F35-5-5}{(5.)} auch ungeändert bleibt, wenn man 3 mit 4 vertauscht.

In Folge der Relationen \Go{de-q-F35-5-3}{(3.)} kann man, wie ich D. \Go{de-F32-s8}{§ 8} \Go{de-q-F32-8-13}{(13.)} gezeigt habe, eine Ebene \(u\) so bestimmen, dass\FA{q-F35-5-7}
\[\sqrt{x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}} = (u, a_\alpha, a_\beta, a_\gamma) = u_{\alpha\beta\gamma} \tag{7.}\]
wird. Wegen der Gleichungen \Go{de-q-F35-5-2}{(2.)} kann man 16 Grössen \(p_\lambda\), \(q_\lambda\) \((\lambda = 0,\penalty300  1,\penalty300  \ldots 7)\) \NFolio{F35}{154}finden, welche den Bedingungen\FA{q-F35-5-8}
\[\sqrt{x_{\alpha\beta}} = p_\alpha q_\beta - p_\beta q_\alpha \tag{8.}\]
genügen. Dann ist
\[x_{\alpha\beta} = p_\alpha^2q_\beta^2 - 2p_\alpha q_\alpha q_\beta p_\beta + q_\alpha^2p_\beta^2\]
und mithin
\[\begin{vmatrix} x_{\alpha\alpha'} & x_{\alpha\beta'} & x_{\alpha\gamma'} \\ x_{\beta\alpha'} & x_{\beta\beta'} & x_{\beta\gamma'} \\ x_{\gamma\alpha'} & x_{\gamma\beta'} & x_{\gamma\gamma'} \end{vmatrix} = \begin{vmatrix} p_\alpha^2 & p_\alpha q_\alpha & q_\alpha^2 \\ p_\beta^2 & p_\beta q_\beta & q_\beta^2 \\ p_\gamma^2 & p_\gamma q_\gamma & q_\gamma^2 \end{vmatrix} \begin{vmatrix} q_{\alpha'}^2 & -2q_{\alpha'}p_{\alpha'} & p_{\alpha'}^2 \\ q_{\beta'}^2 & -2q_{\beta'}p_{\beta'} & p_{\beta'}^2 \\ q_{\gamma'}^2 & -2q_{\gamma'}p_{\gamma'} & p_{\gamma'}^2 \end{vmatrix}.\]
Der erste Factor ist gleich
\[-(p_\beta q_\gamma - p_\gamma q_\beta)(p_\gamma q_\alpha - p_\alpha q_\gamma)(p_\alpha q_\beta - p_\beta q_\alpha).\]
Also ist\FA{q-F35-5-9}
\[\begin{vmatrix} p_\alpha^2 & p_\alpha q_\alpha & q_\alpha^2 \\ p_\beta^2 & p_\beta q_\beta & q_\beta^2 \\ p_\gamma^2 & p_\gamma q_\gamma & q_\gamma^2 \end{vmatrix} = -\sqrt{x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}} = -u_{\alpha\beta\gamma}, \tag{9.}\]
und folglich ist\FA{q-F35-5-10}
\[x\binom{\alpha'\beta'\gamma'}{\alpha\beta\gamma} = 2\sqrt{x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}x_{\beta'\gamma'}x_{\gamma'\alpha'}x_{\alpha'\beta'}} = 2u_{\alpha\beta\gamma}u_{\alpha'\beta'\gamma'}. \tag{10.}\]

\Head{\SecMark{F35-s6}{§ 6. Die 36 Hesseschen Anordnungen der 28 Doppeltangenten}§ 6. Die 36 \emph{Hesse}schen Anordnungen der 28 Doppeltangenten.}
Schreibt man die Gleichung \Go{de-q-F35-3-8}{(8.)} \Go{de-F35-s3}{§ 3} in der Form
\[\frac{fx_{67}}{f_{0671}f_{0672}f_{0673}} = \sum\limits_\lambda{}_1^3\,\frac{f_{\lambda 674}f_{\lambda 675}}{f_{067\lambda}}x_{0\lambda} \tag{1.}\]
und bedient man sich der Abkürzung \Go{de-q-F35-4-2}{(2.)} \Go{de-F35-s4}{§ 4}, so zeigt sie, dass
\[\frac{fx_{67}}{f_{067}}(a_0, a_6, a_7, u)(a_0, a_6, a_7, v) = \sum\limits_\lambda{}_1^5\,\frac{x_{0\lambda}(a_\lambda, a_6, a_7, u)(a_\lambda, a_6, a_7, v)}{f_{067\lambda}} \tag{2.}\]
ist für \(u = a_4\), \(v = a_5\) und ebenso für \(u = a_\varkappa\), \(v = a_\lambda\), wo \(\varkappa\) und \(\lambda\) irgend zwei verschiedene der Indices von 1 bis 7 bedeuten. Folglich ist diese Gleichung identisch erfüllt. Setzt man \(u = v = a_5\), so erhält man
\[\frac{fx_{67}f_{0567}}{\prod\limits_\lambda{}_1^4 f_{067\lambda}} = \sum\limits_\lambda{}_1^4\,\frac{f_{567\lambda}^2x_{0\lambda}}{f_{067\lambda}}\]
und allgemein\FA{q-F35-6-3}
\[\frac{ff_{\alpha\beta\gamma\delta}x_{\gamma\delta}}{\prod\limits_\lambda f_{\alpha\gamma\delta\lambda}} = \sum\limits_\lambda\frac{f_{\beta\gamma\delta\lambda}^2x_{\alpha\lambda}}{f_{\alpha\gamma\delta\lambda}}, \tag{3.}\]
wo \(\lambda\) die vier von \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) verschiedenen Indices durchläuft.

\NFolio{F35}{155}Ich theile nun die acht Indices in zwei Gruppen von je vier, nämlich 0123 und 4567, und setze zur Abkürzung
\[\left\{\begin{aligned} & f_0 = \prod\limits_\lambda{}_4^7 f_{123\lambda}, \quad f_1 = \prod\limits_\lambda{}_4^7 f_{023\lambda}, \quad f_2 = \prod\limits_\lambda{}_4^7 f_{013\lambda}, \quad f_3 = \prod\limits_\lambda{}_4^7 f_{012\lambda}, \\ & f_4 = \prod\limits_\lambda{}_0^3 f_{567\lambda}, \quad f_5 = \prod\limits_\lambda{}_0^3 f_{467\lambda}, \quad f_6 = \prod\limits_\lambda{}_0^3 f_{457\lambda}, \quad f_7 = \prod\limits_\lambda{}_0^3 f_{456\lambda}, \end{aligned}\right. \tag{4.}\]
so dass
\[f_0f_1f_2f_3 = f_4f_5f_6f_7 \tag{5.}\]
ist. Die Gleichung \Go{de-q-F35-3-6}{(6.)} \Go{de-F35-s3}{§ 3} oder\FA{q-F35-6-6}
\[-\frac{f_{0123}f_{123\lambda}^2x_{0\lambda}}{f_\lambda} = \frac{x_{23}}{f_{023\lambda}} + \frac{x_{31}}{f_{031\lambda}} + \frac{x_{12}}{f_{012\lambda}} \qquad (\lambda = 4, 5, 6, 7) \tag{6.}\]
multiplicire man mit \(f_{123\lambda}^2y_{0\lambda}\) und summire nach \(\lambda\) von 4 bis 7. Dann erhält man
\[-f_{0123}\sum\frac{f_{123\lambda}^4x_{0\lambda}y_{0\lambda}}{f_\lambda} = x_{23}\left(\sum\frac{f_{123\lambda}^2y_{0\lambda}}{f_{023\lambda}}\right) + x_{31}\left(\sum\frac{f_{123\lambda}^2y_{0\lambda}}{f_{031\lambda}}\right) + x_{12}\left(\sum\frac{f_{123\lambda}^2y_{0\lambda}}{f_{023\lambda}}\right).\text{\Sic{f295}}\]

Nach Formel \Go{de-q-F35-6-3}{(3.)} ist aber
\[\sum\frac{f_{123\lambda}^2y_{0\lambda}}{f_{023\lambda}} = f_{0123}\frac{fy_{23}}{f_1},\]
und folglich ist
\[\frac{fx_{23}y_{23}}{f_1} + \frac{fx_{31}y_{31}}{f_2} + \frac{fx_{12}y_{12}}{f_3} + \sum\limits_\lambda{}_4^7\,\frac{f_{123\lambda}^4x_{0\lambda}y_{0\lambda}}{f_\lambda} = 0. \tag{7.}\]
In derselben Weise findet man die Gleichung
\[\sum\limits_\lambda{}_0^3\,\frac{f_{567\lambda}^4x_{4\lambda}y_{4\lambda}}{f_\lambda} + \frac{fx_{67}y_{67}}{f_5} + \frac{fx_{75}y_{75}}{f_6} + \frac{fx_{56}y_{56}}{f_7} = 0. \tag{8.}\]
Multiplicirt man aber die Gleichung \Go{de-q-F35-6-6}{(6.)} mit \(f_{023\lambda}^2y_{1\lambda}\) und summirt nach \(\lambda\) von 4 bis 7, so erhält man
\[-f_{0123}\sum\frac{f_{123\lambda}^2f_{023\lambda}^2x_{0\lambda}y_{1\lambda}}{f_\lambda} = x_{23}(\sum f_{023\lambda}y_{1\lambda}) + x_{31}\left(\sum\frac{f_{023\lambda}^2y_{1\lambda}}{f_{031\lambda}}\right) + x_{12}\left(\sum\frac{f_{023\lambda}^2y_{1\lambda}}{f_{012\lambda}}\right)\]
und folglich nach \Go{de-q-F35-3-1}{(1.)} \Go{de-F35-s3}{§ 3} und \Go{de-q-F35-6-3}{(3.)}
\[\frac{fx_{31}y_{03}}{f_2} + \frac{fx_{12}y_{20}}{f_3} + \sum\limits_\lambda{}_4^7\,\frac{f_{123\lambda}^2f_{023\lambda}^2x_{0\lambda}y_{1\lambda}}{f_\lambda} = 0. \tag{9.}\]
Ebenso findet man
\[\sum\limits_\lambda{}_0^3\,\frac{f_{567\lambda}^2f_{467\lambda}^2x_{4\lambda}y_{5\lambda}}{f_\lambda} + \frac{fx_{75}y_{47}}{f_6} + \frac{fx_{56}y_{64}}{f_7} = 0. \tag{10.}\]

Aus zwei Gleichungssystemen von der Form
\[x_\alpha = \sum\limits_\beta c_{\alpha\beta}X_\beta, \quad U_\beta = \sum\limits_\alpha c_{\alpha\beta}u_\alpha\] \NFolio{F35}{156}folgt bekanntlich
\[\sum x_\alpha u_\alpha = \sum X_\beta U_\beta.\]
Solche zwei transponirte Systeme sind die folgenden:
\[\begin{aligned} -f_{0123}\frac{f_{123\lambda}^2x_{0\lambda}}{f_\lambda} & = \frac{x_{23}}{f_{023\lambda}} + \frac{x_{31}}{f_{031\lambda}} + \frac{x_{12}}{f_{012\lambda}} \qquad (\lambda = 5, 6, 7), \\ -f_{4567}\frac{f_{567\varkappa}^2y_{4\varkappa}}{f_\varkappa} & = \frac{y_{67}}{f_{467\varkappa}} + \frac{y_{75}}{f_{475\varkappa}} + \frac{y_{56}}{f_{456\varkappa}} \qquad (\varkappa = 1, 2, 3). \end{aligned}\]
Denn es ist
\[f_{0235} = -f_{4671}, \quad f_{0315} = -f_{4672} \quad \text{u. s. w.}\]
Mithin folgt aus ihnen
\[\left\{\begin{aligned} & \frac{f_{5671}^2x_{23}y_{41}}{f_1} + \frac{f_{5672}^2x_{31}y_{42}}{f_2} + \frac{f_{5673}^2x_{12}y_{43}}{f_3} \\ + {} & \frac{f_{1235}^2x_{05}y_{67}}{f_5} + \frac{f_{1236}^2x_{06}y_{75}}{f_6} + \frac{f_{1237}^2x_{07}y_{56}}{f_7} = 0. \end{aligned}\right. \tag{11.}\]
Setzt man also, falls \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) die Zahlen 0, 1, 2, 3 und \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\) die Zahlen 4, 5, 6, 7 in irgend einer Reihenfolge sind,\FA{q-F35-6-12}
\[\left\{\begin{aligned} & x_{\alpha\beta}' = \frac{fx_{\gamma\delta}}{\sqrt{f_\alpha f_\beta}}, \quad x_{\varkappa\lambda}' = \frac{fx_{\mu\nu}}{\sqrt{f_\varkappa f_\lambda}}, \\ & x_{\alpha\varkappa}' = \frac{\sqrt{f}f_{\beta\gamma\delta\varkappa}^2x_{\alpha\varkappa}}{\sqrt{f_\alpha f_\varkappa}} = \frac{\sqrt{f}f_{\alpha\lambda\mu\nu}^2x_{\alpha\varkappa}}{\sqrt{f_\alpha f_\varkappa}}, \end{aligned}\right. \tag{12.}\]
so bestehen die identischen Gleichungen\FA{q-F35-6-13}
\[\sum\limits_\lambda{}_0^7\, x_{\alpha\lambda}'y_{\beta\lambda}' = 0. \tag{13.}\]
Da ich nun oben alle Beziehungen zwischen den Doppeltangenten einzig und allein aus den Gleichungen \Go{de-q-F35-2-2}{(2.)} \Go{de-F35-s2}{§ 2} abgeleitet habe, so folgt aus diesen Identitäten, dass zwischen den Functionen \(x_{\alpha\beta}'\) dieselben Relationen bestehen wie zwischen den Functionen \(x_{\alpha\beta}\). Zu dem Gleichungssystem \Go{de-q-F35-2-2}{(2.)} \Go{de-F35-s2}{§ 2} habe ich oben noch die Bedingung \Go{de-q-F35-2-8}{(8.)} \Go{de-F35-s2}{§ 2} hinzugefügt. Damit für das Gleichungssystem \Go{de-q-F35-6-13}{(13.)} die analoge Bedingung erfüllt sei, müssen die neun in den Formeln \Go{de-q-F35-6-12}{(12.)} auftretenden Quadratwurzeln so gewählt werden, dass z. B.
\[x'\binom{0123}{0145} = x'\binom{4567}{0145}\]
wird. Setzt man \(x_{01} = x_{45} = 0\), so reducirt sich diese Gleichung auf
\[\sqrt{f_4f_5f_6f_7}(x_{02}x_{13} - x_{03}x_{12}) = \sqrt{f_0f_1f_2f_3}(x_{46}x_{57} - x_{47}x_{56}).\] \NFolio{F35}{157}Aus der Gleichung
\[x\binom{0123}{0145} = x\binom{4567}{0145}\]
erhält man aber, falls \(x_{01} = x_{45} = 0\) ist,
\[x_{02}x_{13} - x_{03}x_{12} = x_{46}x_{57} - x_{47}x_{56}.\]
Mithin ist
\[\sqrt{f_0f_1f_2f_3} = \sqrt{f_4f_5f_6f_7}. \tag{14.}\]
Die Anordnung \Go{de-q-F35-2-3}{(3.)} \Go{de-F35-s2}{§ 2} der 28 Doppeltangenten in acht Zeilen und acht Colonnen will ich durch das (willkürlich gewählte) Symbol \([k]\) charakterisiren. Um daraus die neue Anordnung
\[x_{\alpha\beta}' \qquad (\alpha, \beta = 0, 1, \ldots 7) \tag{15.}\]
herzuleiten, habe ich die acht Indices in zwei Gruppen von je vier getheilt, 0123 und 4567. Daher will ich diese Anordnung durch das Symbol \([k0123]\) charakterisiren, welches ich mit \([k4567]\) als gleichbedeutend betrachte. In ähnlicher Weise entspricht jedem Symbol \([k\alpha\beta\gamma\delta] = [k\varkappa\lambda\mu\nu]\) eine bestimmte Anordnung der 28 Doppeltangenten in acht Zeilen und acht Colonnen. Zusammen mit der ursprünglichen sind dies 36 Anordnungen, die auch schon von \emph{Hesse} (dieses Journal, Bd. 49, S. 306) angegeben sind. Was ich hier zu seinen Entwicklungen hinzugefügt habe, sind die constanten Factoren, mit welchen die Functionen \(x_{\alpha\beta}\) multiplicirt werden müssen, damit sie in der neuen Anordnung genau denselben Gleichungen genügen, wie in der ursprünglichen. Sieht man von diesen Factoren ab, so lässt sich die Regel, nach der aus einer \emph{Hesse}schen Anordnung die übrigen abgeleitet werden, auf folgende einfache Form bringen: Man nehme irgend eine \emph{Steiner}sche Gruppe und vertausche je zwei Doppeltangenten mit einander, welche conjugirte Gerade in dieser Gruppe sind, lasse aber die übrigen 16 Doppeltangenten unverändert stehen. Nimmt man die Gruppe \([0123]\), so erhält man aus der Anordnung \([k]\) die Anordnung \([k0123]\). Nimmt man aber die Gruppe \([01]\), so werden in der Anordnung \([k]\) nur die beiden ersten Zeilen mit einander vertauscht und die beiden ersten Colonnen. Diese Anordnung bleibt also im Wesentlichen ungeändert.

Von den sieben Doppeltangenten, welche in irgend einer Reihe einer \emph{Hesse}schen Anordnung stehen, sind je drei azygetisch. Solche sieben Doppeltangenten will ich ein \emph{Aronhold}sches System nennen. Um ein solches zu construiren, nehme man zwei beliebige Doppeltangenten \(t_1\) und \(t_2\) und wähle \NFolio{F35}{158}dann für \(t_3\) irgend eine der 16, welche mit \(t_1\) und \(t_2\) azygetisch sind, für \(t_4\) irgend eine der zehn, welche mit je zwei der Geraden \(t_1\), \(t_2\), \(t_3\) azygetisch sind, für \(t_5\) irgend eine der sechs, welche mit je zwei der Geraden \(t_1\), \(t_2\), \(t_3\), \(t_4\) azygetisch sind. Dann giebt es (vgl. \Go{de-F35-s10}{§ 10}) eine ganz bestimmte Doppeltangente \(t\), welche mit \(t_1, \ldots t_5\) zusammen einen Kegelschnitt berührt. Diese ist mit je zwei dieser fünf Geraden azygetisch, darf aber nicht für \(t_6\) genommen werden, weil es sonst nicht möglich wäre, \(t_7\) den geforderten Bedingungen gemäss zu wählen. Ausser dieser Geraden \(t\) giebt es noch zwei andere \(t_6\) und \(t_7\), welche mit je zwei der Geraden \(t_1, \ldots t_5\) azygetisch sind. Diese bilden mit ihnen zusammen ein \emph{Aronhold}sches System \Fn{Alle Eigenschaften eines beliebigen Systems von Doppeltangenten sind bestimmt, sobald man von je drei derselben angeben kann, ob sie syzygetisch oder azygetisch sind, und ausserdem von je sechs (resp. acht) derselben, ob ihre Berührungspunkte auf einer Curve dritter (resp. vierter) Ordnung liegen oder nicht (vgl. dieses Journal, Bd. 89, S. 187). Es ist wohl bemerkenswerth, dass \emph{Steiner} gerade diese \emph{wesentlichen} Eigenschaften der Doppeltangenten in seiner grundlegenden Arbeit behandelt hat. Zu dieser Arbeit möchte ich bei dieser Gelegenheit noch die Bemerkung hinzufügen, dass immer, wenn durch die Berührungspunkte von zehn verschiedenen Doppeltangenten eine Curve fünfter Ordnung geht, die Berührungspunkte von sechs unter ihnen auf einer Curve dritter und die der beiden\Sic{f296} anderen auf einem Kegelschnitt liegen müssen, und dass allgemeiner, wenn durch die Berührungspunkte von \(2n\) Doppeltangenten eine Curve \(n\)ter Ordnung geht, auch eine solche Curve \(n\)ter Ordnung durch sie gelegt werden kann, die in lauter Curven zweiter, dritter und vierter Ordnung zerfällt.}.

Die Anzahl dieser Systeme ist mithin
\[\frac{28 \ldotp 27 \ldotp 16 \ldotp 10 \ldotp 6 \ldotp 2 \ldotp 1}{1 \ldotp 2 \ldotp 3 \ldotp 4 \ldotp 5 \ldotp 6 \ldotp 7} = 288.\]
Jedes derselben bestimmt sieben andere, welche mit ihm zusammen eine \emph{Hesse}sche Anordnung bilden, vollständig, und mithin ist die Anzahl der möglichen \emph{Hesse}schen Anordnungen \(288 : 8 = 36\). Ausser den oben entwickelten Anordnungen giebt es also keine weiteren.

\Head{\SecMark{F35-s7}{§ 7. Das Verhalten der Invarianten, Covarianten und Wurzelfunctionen beim Uebergang von einer Hesseschen Anordnung zu einer anderen}§ 7. Das Verhalten der Invarianten, Covarianten und Wurzelfunctionen beim Uebergang von einer \emph{Hesse}schen Anordnung zu einer anderen.}
Seien \(f_{\alpha\beta\gamma\delta}'\), \(f'\), \(m'\), \(G_{\alpha\beta}'\), \(G_{\alpha\beta\gamma\delta}'\) die Grössen, welche aus den linearen Functionen \(x_{\alpha\beta}'\) in derselben Weise abgeleitet sind, wie die Grössen \(f_{\alpha\beta\gamma\delta}\), \(f\), \(m\), \(G_{\alpha\beta}\), \(G_{\alpha\beta\gamma\delta}\) aus den Functionen \(x_{\alpha\beta}\). Dann ist
\[x'\binom{0123}{0123} = f_{0123}'^2F(x),\] \NFolio{F35}{159}und mithin
\[f_{0123}'^2 = f_{0123}^2\frac{f^4}{f_0f_1f_2f_3}.\]
Die Grössen \(f_{\alpha\beta\gamma\delta}\) waren nur bis auf einen allen gemeinsamen Factor genau definirt. Bedeutet aber \(F\) dieselbe Function wie bisher, so sind die Grössen \(f_{\alpha\beta\gamma\delta}'\) bis auf ein allen gemeinsames Vorzeichen genau definirt, das willkürlich gewählt werden kann. Ich setze nun
\[f_{0123}' = \frac{f^2}{\sqrt{f_0f_1f_2f_3}}f_{0123}. \tag{1.}\]
Die Functionaldeterminante \([x_{\varkappa\lambda}',\penalty300  x_{\mu\nu}',\penalty300  x_{\varrho\sigma}']\) bezeichne ich mit \([\varkappa\lambda,\penalty300  \mu\nu,\penalty300  \varrho\sigma]'\). Dann ist nach Formel \Go{de-q-F35-3-9}{(9.)} \Go{de-F35-s3}{§ 3}
\[m'f_{0123}' = [01, 02, 03]' = \frac{f^3}{f_0\sqrt{f_0f_1f_2f_3}}[23, 31, 12] = -\frac{mf^3f_{0123}}{\sqrt{f_0f_1f_2f_3}}\text{\Sic{f297}}\]
und folglich
\[m' = -m. \tag{2.}\]
Ferner ist
\[m'f_{0124}' = [01, 02, 04]' = \frac{f^2\sqrt{f}f_{1234}^2}{f_0\sqrt{f_0f_1f_2f_4}}[32, 31, 04] = \frac{mf\sqrt{f}\sqrt{f_4}}{\sqrt{f_0f_1f_2}f_{0124}}\]
und daher
\[f_{0124}' = -\frac{f\sqrt{f}\sqrt{f_4}}{\sqrt{f_0f_1f_2}f_{0124}}. \tag{3.}\]
Sodann ist
\[m'f_{0145}' = [01, 04, 05]' = \frac{f^2f_{1234}^2f_{1235}^2}{f_0\sqrt{f_0f_1f_4f_5}}[23, 04, 05]\]
und mithin
\[f_{0145}' = -\frac{f}{\sqrt{f_0f_1f_4f_5}}f_{0145}f_{0234}f_{0235}f_{1234}f_{1235}. \tag{4.}\]
Endlich ist
\[\frac{m'}{f'}\Pi f_{012\lambda}' = [12, 20, 01]' = \frac{f^3}{f_0f_1f_2}[30, 31, 32],\]
und folglich
\[f' = \frac{f^4}{f_0f_1f_2f_3}f. \tag{5.}\]
Die Function \(G_{0123}'\) ist die Functionaldeterminante der drei Functionen \(x_{01}'x_{23}'\), \(x_{02}'x_{31}'\), \(x_{03}'x_{12}'\) und kann sich daher von \(G_{0123}\) nur um einen constanten Factor unterscheiden. Ebenso ist, von einem constanten Factor abgesehen,
\[G_{0124}' = G_{34}, \quad G_{0145}' = G_{0145}, \quad G_{01}' = G_{01}, \quad G_{45}' = G_{45}, \quad G_{34}' = G_{0124}.\] \NFolio{F35}{160}Ich will nun die constanten Factoren berechnen, um welche sich die Functionen \(G_\alpha'\) von den Functionen \(G_\alpha\) unterscheiden. Nach Formel \Go{de-q-F35-4-12}{(12.)} \Go{de-F35-s4}{§ 4} ist
\[\begin{aligned} f_{0123}'G_{0123}' & = x_{23}'x_{31}'x_{12}' + x_{02}'x_{03}'x_{23}' + x_{03}'x_{01}'x_{31}' + x_{01}'x_{02}'x_{12}' \\ & = \frac{f^3}{f_0f_1f_2f_3}(f_0x_{01}x_{02}x_{03} + f_1x_{10}x_{12}x_{13} + f_2x_{20}x_{21}x_{23} + f_3x_{30}x_{31}x_{32}), \end{aligned}\]
also nach Formel \Go{de-q-F35-4-13}{(13.)} \Go{de-F35-s4}{§ 4}
\[\frac{G_{0123}'}{f_{0123}'} = -\frac{G_{0123}}{f_{0123}}. \tag{6.}\]
Ebenso ist
\[f_{0124}'G_{0124}' = x_{01}'x_{02}'x_{12}' + x_{12}'x_{24}'x_{41}' + x_{02}'x_{04}'x_{24}' + x_{04}'x_{01}'x_{41}'\]
und
\[\begin{gathered} ff_{3412}f_{3420}f_{3401}G_{34} = ff_{4012}x_{30}x_{31}x_{32} + f_{3420}f_{3401}f_{3125}f_{3126}f_{3127}x_{30}x_{41}x_{42} \\ + f_{3401}f_{3412}f_{3205}f_{3206}f_{3207}x_{40}x_{31}x_{42} + f_{3412}f_{3420}f_{3015}f_{3016}f_{3017}x_{40}x_{41}x_{32}, \end{gathered}\]
und folglich (vgl. \Go{de-F35-s8}{§ 8}, \Go{de-q-F35-8-6}{(6.)}),
\[\frac{G_{0124}'}{f_{0124}'} = G_{34}, \quad \frac{G_{5673}'}{f_{5673}'} = G_{43}. \tag{7.}\]
Vertauscht man in dieser Herleitung die beiden Systeme \(x_{\alpha\beta}\) und \(x_{\alpha\beta}'\), so ergiebt sich
\[G_{34}' = \frac{G_{0124}}{f_{0124}}, \quad G_{43}' = \frac{G_{5673}}{f_{5673}}. \tag{8.}\]
Stellt man nach Formel \Go{de-q-F35-4-12}{(12.)} \Go{de-F35-s4}{§ 4} die Ausdrücke für \(G_{0145}\) und \(G_{0145}'\) auf und setzt in denselben \(x_{04} = x_{05} = 0\), so erhält man
\[\frac{G_{0145}'}{f_{0145}'} = \frac{G_{0145}}{f_{0145}}. \tag{9.}\]
Aus der Gleichung \Go{de-q-F35-4-5}{(5.)} \Go{de-F35-s4}{§ 4} findet man die beiden Formeln
\[G_{01}' = G_{01}, \quad G_{45}' = G_{45}, \tag{10.}\]
die erste, indem man \(\varkappa,\penalty300  \lambda = 0,\penalty300  1\) und \(\alpha,\penalty300  \beta,\penalty300  \gamma = 5,\penalty300  6,\penalty300  7\) setzt, die zweite, indem man \(\varkappa,\penalty300  \lambda = 4,\penalty300  5\) und \(\alpha,\penalty300  \beta,\penalty300  \gamma = 0,\penalty300  1,\penalty300  2\) setzt.

Endlich will ich auch noch die Wurzelfunctionen \(\sqrt{x_{\alpha\beta}'}\) durch die Functionen \(\sqrt{x_{\alpha\beta}}\) ausdrücken. Dabei will ich, falls \(\sqrt{a}\) definirt ist, unter \(\sqrt[4]{a}\) immer eine der beiden Quadratwurzeln aus \(\sqrt{a}\) verstehen und unter \(\sqrt[4]{ab}\) das Product \(\sqrt[4]{a}\sqrt[4]{b}\). Die Grösse \(\sqrt{f}\) nehme ich in den Formeln \Go{de-q-F35-6-12}{(12.)} \Go{de-F35-s6}{§ 6} \NFolio{F35}{161}mit demselben Vorzeichen, wie in der Gleichung \Go{de-q-F35-5-6}{(6.)} \Go{de-F35-s5}{§ 5}. Setzt man dann
\[\left\{\begin{aligned} & \sqrt{x_{\alpha\beta}'} = \frac{\sqrt{f}\sqrt{x_{\gamma\delta}}}{\sqrt[4]{f_\alpha f_\beta}}, \quad \sqrt{x_{\varkappa\lambda}'} = \frac{\sqrt{f}\sqrt{x_{\mu\nu}}}{\sqrt[4]{f_\varkappa f_\lambda}}, \\ & \sqrt{x_{\alpha\varkappa}'} = \frac{\sqrt[4]{f}f_{\beta\gamma\delta\varkappa}\sqrt{x_{\alpha\varkappa}}}{\sqrt[4]{f_\alpha f_\varkappa}} = \frac{\sqrt[4]{f}f_{\alpha\lambda\mu\nu}\sqrt{x_{\alpha\varkappa}}}{\sqrt[4]{f_\alpha f_\varkappa}}, \\ & \sqrt{x_{\varkappa\alpha}'} = -\sqrt{x_{\alpha\varkappa}'} = -\frac{\sqrt[4]{f}f_{\lambda\mu\nu\alpha}\sqrt{x_{\varkappa\alpha}}}{\sqrt[4]{f_\varkappa f_\alpha}} = -\frac{\sqrt[4]{f}f_{\varkappa\beta\gamma\delta}\sqrt{x_{\varkappa\alpha}}}{\sqrt[4]{f_\varkappa f_\alpha}}, \end{aligned}\right. \tag{11.}\]
wo \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) eine eigentliche Permutation der Zahlen 0, 1, 2, 3 und \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\) eine solche der Zahlen 4, 5, 6, 7 ist, so überzeugt man sich leicht, dass die Relationen
\[\sqrt{x_{\alpha\beta}'x_{\gamma\delta}'} + \sqrt{x_{\alpha\gamma}'x_{\delta\beta}'} + \sqrt{x_{\alpha\delta}'x_{\beta\gamma}'} = 0\]
sämmtlich erfüllt sind. Unterwirft man ferner die in die obigen Formeln eingehenden vierten Wurzeln der Bedingung
\[\sqrt[4]{f_0f_1f_2f_3} = \sqrt[4]{f_4f_5f_6f_7}, \tag{12.}\]
so ergiebt sich durch Uebertragung der Gleichung \Go{de-q-F35-5-5}{(5.)} \Go{de-F35-s5}{§ 5} auf die neue Anordnung die Relation
\[\sqrt{f'} = \frac{f^2}{\sqrt{f_0f_1f_2f_3}}\sqrt{f}. \tag{13.}\]

\Head{\SecMark{F35-s8}{§ 8. Relationen zwischen den 63 Covarianten Gα}§ 8. Relationen zwischen den 63 Covarianten \(G_\alpha\).}
Ist \(e_{\alpha\alpha} = 1\) und \(e_{\alpha\beta} = 0\), falls \(\beta\) von \(\alpha\) verschieden ist, und ist \(r\) eine unbestimmte Grösse, so ist der Gleichung \Go{de-q-F35-4-12}{(12.)} \Go{de-F35-s4}{§ 4} zufolge \(2f_{\alpha\beta\gamma\delta}G_{\alpha\beta\gamma\delta}\) der Coefficient von \(r\) in der Determinante vierten Grades
\[|x_{\varkappa\lambda} + re_{\varkappa\lambda}| \qquad (\varkappa, \lambda = \alpha, \beta, \gamma, \delta).\]

Setzt man
\[x_{\varkappa\lambda} + re_{\varkappa\lambda} = r_{\varkappa\lambda}, \quad x_{\varkappa\lambda} - re_{\varkappa\lambda} = r_{\varkappa\lambda}',\]
so folgt aus der Formel \Go{de-q-F35-2-12}{(12.)} \Go{de-F35-s2}{§ 2} die Relation
\[\sum\limits_\lambda r_{\alpha\lambda}r_{\lambda\beta}' = -r^2e_{\alpha\beta}.\]
Daher ist das System der Elemente \(-r_{\alpha\beta}'r^{-2}\) das reciproke des Systems \(r_{\alpha\beta}\), und mithin ist jede Determinante fünften Grades aus dem System \(r_{\alpha\beta}\) gleich \NFolio{F35}{162}der complementären Determinante dritten Grades aus dem System \(r_{\alpha\beta}'\), multiplicirt mit \(-r^2\).

Seien \(\varkappa\), \(\lambda\) veränderliche Indices, welche die vier festen Werthe \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) durchlaufen, und \(\varkappa'\), \(\lambda'\) veränderliche Indices, welche die vier festen Werthe \(\alpha'\), \(\beta'\), \(\gamma'\), \(\delta'\) durchlaufen. In der Determinante vierten Grades
\[R = r\binom{\alpha\beta\gamma\delta}{\alpha\beta\gamma\delta}\]
bezeichne ich die dem Elemente \(r_{\varkappa\lambda}\) entsprechende Unterdeterminante mit \(R_{\varkappa\lambda}\). Setzt man dann
\[r\binom{\alpha\beta\gamma\delta\lambda'}{\alpha\beta\gamma\delta\varkappa'} = -r^2S_{\varkappa'\lambda'},\]
so ist
\[-r^2S_{\varkappa'\lambda'} = Rr_{\varkappa'\lambda'} - \sum\limits_{\varkappa,\lambda} R_{\varkappa\lambda}r_{\varkappa\lambda'}r_{\varkappa'\lambda} \qquad (\varkappa', \lambda' = \alpha', \beta', \gamma', \delta')\]
und folglich nach dem Multiplicationstheorem der Determinanten \Fn{Die obige im Folgenden noch mehrfach benutzte Methode für die Untersuchung der Relationen zwischen den Unterdeterminanten eines Systems von Elementen verdankt man Herrn \emph{Kronecker} (dieses Journal Bd. 72, S. 152 und Bd. 99, S. 340). Der Determinantensatz, auf den sich die Untersuchungen von \emph{Hesse} gründen (dieses Journal Bd. 49, S. 251) ist ein ganz specieller Fall der Entwicklungen des Herrn \emph{Kronecker}.}
\[|Rr_{\varkappa'\lambda'} + r^2S_{\varkappa'\lambda'}| = |R_{\varkappa\lambda}| \cdot |r_{\varkappa\lambda'}|^2.\]
Nach Gleichung \Go{de-q-F35-2-9}{(9.)} \Go{de-F35-s2}{§ 2} ist \(|R_{\varkappa\lambda}| = R^3\) (für unbestimmte Werthe von \(x\)) nicht durch \(r\) theilbar. Lässt man also in der erhaltenen Gleichung die durch \(r^2\) theilbaren Glieder weg, und dividirt sie dann durch \(R^3\), so erkennt man, dass
\[|r_{\varkappa\lambda}||r_{\varkappa'\lambda'}| - |r_{\varkappa\lambda'}|^2\]
durch \(r^2\) theilbar ist. Nun fängt aber die Entwicklung von \(|r_{\varkappa\lambda}|\) nach Potenzen von \(r\) mit \(f_{\alpha\beta\gamma\delta}^2F + 2f_{\alpha\beta\gamma\delta}G_{\alpha\beta\gamma\delta}r\) an und die von \(|r_{\varkappa\lambda'}|\) mit \(f_{\alpha\beta\gamma\delta}f_{\alpha'\beta'\gamma'\delta'}F\). Mithin ist der Coefficient von \(r^1\) in dieser Determinante\FA{q-F35-8-1}
\[\left[r\binom{\alpha'\beta'\gamma'\delta'}{\alpha\beta\gamma\delta}\right]_{r^1} = f_{\alpha\beta\gamma\delta}G_{\alpha'\beta'\gamma'\delta'}(x) + f_{\alpha'\beta'\gamma'\delta'}G_{\alpha\beta\gamma\delta}(x). \tag{1.}\]
Sind z. B. \(\alpha'\), \(\beta'\), \(\gamma'\), \(\delta'\) die vier von \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) verschiedenen Indices, die ich mit \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\) bezeichnen will, so sind die Grössen \(e_{\varkappa\lambda'}\) sämmtlich Null, und mithin ist die Determinante \Go{de-q-F35-8-1}{(1.)} von \(r\) unabhängig. Folglich ist
\[f_{\alpha\beta\gamma\delta}G_{\varkappa\lambda\mu\nu} + f_{\varkappa\lambda\mu\nu}G_{\alpha\beta\gamma\delta} = 0\] \NFolio{F35}{163}oder\FA{q-F35-8-2}
\[\frac{G_{\varkappa\lambda\mu\nu}}{f_{\varkappa\lambda\mu\nu}} = -\frac{G_{\alpha\beta\gamma\delta}}{f_{\alpha\beta\gamma\delta}}, \quad G_{\varkappa\lambda\mu\nu} = -\varepsilon G_{\alpha\beta\gamma\delta}, \tag{2.}\]
wo \(\varepsilon\) dieselbe Bedeutung hat, wie in Gleichung \Go{de-q-F35-2-11}{(11.)} \Go{de-F35-s2}{§ 2}.

Zwischen den Subdeterminanten eines symmetrischen Systems \(r_{\alpha\beta}\) besteht nach Herrn \emph{Kronecker} (Sitzungsberichte der Berl. Akad. 1882, S. 821) die identische Gleichung
\[r\binom{\alpha\beta\gamma\varkappa}{\lambda\mu\nu\varrho} + r\binom{\alpha\beta\gamma\lambda}{\mu\nu\varrho\varkappa} + r\binom{\alpha\beta\gamma\mu}{\nu\varrho\varkappa\lambda} + r\binom{\alpha\beta\gamma\nu}{\varrho\varkappa\lambda\mu} + r\binom{\alpha\beta\gamma\varrho}{\varkappa\lambda\mu\nu} = 0.\]

Ist \(\alpha'\beta'\gamma'\varkappa\lambda\mu\nu\varrho\) eine eigentliche Permutation der Indices \(0,\penalty300  1,\penalty300  \ldots 7\), so ist der Coefficient von \(r^1\) in der Determinante \(r\binom{\alpha\beta\gamma\varkappa}{\lambda\mu\nu\varrho}\) gleich
\[f_{\lambda\mu\nu\varrho}G_{\alpha\beta\gamma\varkappa} + f_{\alpha\beta\gamma\varkappa}G_{\lambda\mu\nu\varrho} = f_{\alpha'\beta'\gamma'\varkappa}G_{\alpha\beta\gamma\varkappa} - f_{\alpha\beta\gamma\varkappa}G_{\alpha'\beta'\gamma'\varkappa}.\]
Aus jener Identität ergiebt sich folglich die Relation\FA{q-F35-8-3}
\[\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}G_{\alpha'\beta'\gamma'\lambda}(x) = \sum\limits_\lambda f_{\alpha'\beta'\gamma'\lambda}G_{\alpha\beta\gamma\lambda}(x). \tag{3.}\]
Sind \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) sechs verschiedene Indices, so ist diese Gleichung eine Folge der Gleichung \Go{de-q-F35-8-2}{(2.)}; sind nur fünf dieser Indices verschieden, so ist sie eine lineare Relation zwischen gewissen sechs der Functionen \(G_{\alpha\beta\gamma\delta}\).

Durchläuft \(\nu\) die Indices \(\alpha\), \(\beta\), \(\gamma\) und \(\nu'\) die Indices \(\alpha'\), \(\beta'\), \(\gamma'\), und ist in der Determinante dritten Grades
\[R = r\binom{\alpha'\beta'\gamma'}{\alpha\beta\gamma}\]
die dem Elemente \(r_{\nu\nu'}\) entsprechende Unterdeterminante gleich \(R_{\nu\nu'}\), so ist
\[r\binom{\alpha'\beta'\gamma'\lambda}{\alpha\beta\gamma\lambda} = Rr_{\lambda\lambda} - \sum\limits_{\nu,\nu'} R_{\nu\nu'}r_{\nu\lambda}r_{\lambda\nu'}\]
und mithin nach Formel \Go{de-q-F35-8-1}{(1.)}
\[f_{\alpha\beta\gamma\lambda}G_{\alpha'\beta'\gamma'\lambda} + f_{\alpha'\beta'\gamma'\lambda}G_{\alpha\beta\gamma\lambda} = [Rr - \sum\limits_{\nu,\nu'} R_{\nu\nu'}r_{\nu\lambda}r_{\lambda\nu'}]_{r^1}.\]
Nun folgt aber aus der Gleichung \Go{de-q-F35-2-12}{(12.)} \Go{de-F35-s2}{§ 2}
\[\sum\limits_\lambda{}_0^7\, r_{\nu\lambda}r_{\lambda\nu'} = 2rr_{\nu\nu'} - r^2e_{\nu\nu'}.\]
Mit Berücksichtigung der Relation \Go{de-q-F35-8-3}{(3.)} ergiebt sich daher
\[2\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}G_{\alpha'\beta'\gamma'\lambda} = [8Rr - 2r\sum\limits_{\nu,\nu'} R_{\nu\nu'}r_{\nu\nu'}]_{r^1},\]
also weil
\[\sum\limits_\nu R_{\nu\nu'}r_{\nu\nu'} = R\]
ist,\NFolio{F35}{164}
\[\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}G_{\alpha'\beta'\gamma'\lambda} = [R]_{r^0}\]
oder\FA{q-F35-8-4}
\[x\binom{\alpha'\beta'\gamma'}{\alpha\beta\gamma} = \sum\limits_\lambda f_{\alpha\beta\gamma\lambda}G_{\alpha'\beta'\gamma'\lambda}(x). \tag{4.}\]

Entwickelt man mittelst dieser Formel die Determinante \(x\binom{\alpha'\beta'\gamma'\delta'}{\alpha\beta\gamma\delta}\) nach den Elementen der ersten Zeile, so erhält man
\[\begin{aligned} f_{\alpha\beta\gamma\delta}f_{\alpha'\beta'\gamma'\delta'}F = {} & x_{\alpha\alpha'}(\sum\limits_\lambda G_{\lambda\beta\gamma\delta}f_{\lambda\beta'\gamma'\delta'}) - x_{\alpha\beta'}(\sum\limits_\lambda G_{\lambda\beta\gamma\delta}f_{\lambda\alpha'\gamma'\delta'}) \\ & + x_{\alpha\gamma'}(\sum\limits_\lambda G_{\lambda\beta\gamma\delta}f_{\lambda\alpha'\beta'\delta'}) - x_{\alpha\delta'}(\sum\limits_\lambda G_{\lambda\beta\gamma\delta}f_{\lambda\alpha'\beta'\gamma'}), \end{aligned}\]
also, weil nach Formel \Go{de-q-F35-3-1}{(1.)} \Go{de-F35-s3}{§ 3}
\[f_{\lambda\beta'\gamma'\delta'}x_{\alpha\alpha'} - f_{\lambda\alpha'\gamma'\delta'}x_{\alpha\beta'} + f_{\lambda\alpha'\beta'\delta'}x_{\alpha\gamma'} - f_{\lambda\alpha'\beta'\gamma'}x_{\alpha\delta'} = f_{\alpha'\beta'\gamma'\delta'}x_{\alpha\lambda}\]
ist,\FA{q-F35-8-5}
\[\sum\limits_\lambda x_{\alpha\lambda}G_{\lambda\beta\gamma\delta}(x) = f_{\alpha\beta\gamma\delta}F(x), \tag{5.}\]
wo \(\alpha\) nicht von \(\beta\), \(\gamma\), \(\delta\) verschieden zu sein braucht.

Endlich will ich noch zeigen, dass\FA{q-F35-8-6}
\[\sum\limits_\lambda G_{\alpha\beta\gamma\lambda}(x)G_{\alpha'\beta'\gamma'\lambda}(x) = F(x)\left[r\binom{\alpha'\beta'\gamma'}{\alpha\beta\gamma}\right]_{r^1} \tag{6.}\]
ist. Zu dem Zwecke setze ich, indem ich \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) als feste, \(\varkappa\), \(\lambda\) als veränderliche Indices betrachte,
\[\sum\limits_\lambda G_{\varkappa\beta\gamma\lambda}G_{\alpha'\beta'\gamma'\lambda} - F\left[r\binom{\alpha'\beta'\gamma'}{\varkappa\beta\gamma}\right]_{r^1} = V_\varkappa.\]
Nun ist
\[\sum\limits_\varkappa x_{\alpha\varkappa}r_{\varkappa\alpha'} = rx_{\alpha\alpha'}\]
und
\[\sum\limits_\varkappa x_{\alpha\varkappa}G_{\varkappa\beta\gamma\lambda} = f_{\alpha\beta\gamma\lambda}F,\]
und folglich ist
\[\sum\limits_\varkappa x_{\alpha\varkappa}V_\varkappa = F\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}G_{\alpha'\beta'\gamma'\lambda} - Fx\binom{\alpha'\beta'\gamma'}{\alpha\beta\gamma} = 0.\]
Für \(\varkappa = \beta\) oder \(\gamma\) verschwindet \(V_\varkappa\) identisch. Angenommen nun, es sei bereits bewiesen, dass \(V_\varkappa = 0\) ist, falls \(\varkappa\) keinem der Indices \(\alpha'\), \(\beta'\), \(\gamma'\) gleich ist, so reducirt sich die obige Gleichung auf
\[x_{\alpha\alpha'}V_{\alpha'} + x_{\alpha\beta'}V_{\beta'} + x_{\alpha\gamma'}V_{\gamma'} = 0,\]
und da diese Gleichung für jeden Werth von \(\alpha\) besteht, so ist auch
\[V_{\alpha'} = V_{\beta'} = V_{\gamma'} = 0.\] \NFolio{F35}{165}Gilt also die Gleichung \Go{de-q-F35-8-6}{(6.)} immer, falls unter den sechs Indices \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) genau \(\varrho\) verschieden sind, so gilt sie auch, falls unter ihnen nur \(\varrho - 1\) verschieden sind. Nun ist aber, wenn jene sechs Indices alle verschieden und \(\mu\), \(\nu\) die beiden noch übrigen Indices sind,
\[G_{\alpha\beta\gamma\mu} = \pm G_{\alpha'\beta'\gamma'\nu} \quad \text{und} \quad G_{\alpha\beta\gamma\nu} = \mp G_{\alpha'\beta'\gamma'\mu}\]
und folglich
\[\sum\limits_\lambda G_{\alpha\beta\gamma\lambda}G_{\alpha'\beta'\gamma'\lambda} = 0.\]
Damit ist die Gleichung \Go{de-q-F35-8-6}{(6.)} allgemein dargethan, z. B. ist
\[\left\{\begin{aligned} \sum\limits_\lambda{}_5^7\, G_{012\lambda}(x)G_{034\lambda}(x) & = F(x)(x_{13}x_{24} - x_{14}x_{23}), \\ \sum\limits_\lambda{}_4^7\, G_{012\lambda}(x)G_{013\lambda}(x) & = -F(x)(x_{02}x_{03} + x_{12}x_{13}), \\ \sum\limits_\lambda{}_3^7\, G_{012\lambda}^2(x) & = -F(x)(x_{01}^2 + x_{02}^2 + x_{12}^2). \end{aligned}\right. \tag{7.}\]

Jede der aufgestellten Formeln lässt sich mit Hülfe der in \Go{de-F35-s6}{§ 6} und § \Go{de-F35-s7}{7} entwickelten Uebertragungsmethode auf viele verschiedene Gestalten bringen. Aus der grossen Zahl von Formeln, die sich so ergeben, hebe ich nur die folgenden hervor:

Nach Formel \Go{de-q-F35-8-3}{(3.)} ist
\[\sum\limits_\lambda(f_{123\lambda}'G_{034\lambda}' - f_{034\lambda}'G_{123\lambda}') = 0,\]
also
\[\sum\limits_\lambda f_{012\lambda}(G_{034\lambda} - f_{034\lambda}G_{0\lambda}) = 0\]
und ebenso allgemein\FA{q-F35-8-8}
\[\sum\limits_\lambda(f_{\alpha\beta\gamma\lambda}G_{\alpha\lambda} - G_{\alpha\beta\gamma\lambda})f_{\alpha\beta'\gamma'\lambda} = 0. \tag{8.}\]
Daher verschwindet der Ausdruck
\[\sum\limits_\lambda(f_{\alpha\beta\gamma\lambda}G_{\alpha\lambda} - G_{\alpha\beta\gamma\lambda})(u, v, a_\alpha, a_\lambda)\]
für \(u = a_\beta'\)\Sic{f298}, \(v = a_\gamma'\)\Sic{f299}, falls \(\beta'\), \(\gamma'\) irgend zwei der sechs von \(\beta\), \(\gamma\) verschiedenen Indices sind, und folglich verschwindet er identisch. Somit gilt die Gleichung \Go{de-q-F35-8-8}{(8.)} ohne jede Einschränkung, und mithin ist nach Formel \Go{de-q-F35-8-4}{(4.)}\FA{q-F35-8-9}
\[x\binom{\alpha\beta'\gamma'}{\alpha\beta\gamma} = \sum\limits_\lambda f_{\alpha\beta\gamma\lambda}f_{\alpha\beta'\gamma'\lambda}G_{\alpha\lambda} = \sum\limits_\lambda f_{\alpha\beta\gamma\lambda}G_{\alpha\beta'\gamma'\lambda} = \sum\limits_\lambda f_{\alpha\beta'\gamma'\lambda}G_{\alpha\beta\gamma\lambda}. \tag{9.}\]

Setzt man also\FA{q-F35-8-10}
\[\sum\limits_\lambda G_{0\lambda}(x)y_{0\lambda}^2 = 2L_0(x, y), \tag{10.}\] \NFolio{F35}{166}so hat die quadratische Function \(L_0\) der Variabeln \(y\) nach Formel \Go{de-q-F35-3-9}{(9.)} \Go{de-F35-s3}{§ 3} für \(y_{0\alpha} = y_{0\beta} = 0\) den Werth
\[\frac{1}{2}m^2\sum\limits_\lambda f_{0\alpha\beta\lambda}^2G_{0\lambda} = m^2x_{0\alpha}x_{0\beta}x_{\alpha\beta},\]
und daher ist \(L_0\) bis auf einen constanten Factor mit der Function identisch, welche ich D. \Go{de-F32-s2}{§ 2} \Go{de-q-F32-2-9}{(9.)} mit \(L\) bezeichnet habe. Ist also \(x\) ein gegebener Punkt, so ist \(L_\alpha(x, y) = 0\) die Gleichung der beiden Geraden, welche sich in \(x\) schneiden und zusammen mit den sieben Geraden \(a_{\alpha 0}, \ldots a_{\alpha 7}\) die neun gemeinsamen Tangenten zweier Curven dritter Klasse bilden. Ist aber \(y\) ein gegebener Punkt, so sind \(L_\alpha(x, y) = 0\) \((\alpha = 0,\penalty300  1,\penalty300  \ldots 7)\) die Gleichungen der acht Berührungscurven dritter Ordnung der Curve \(F = 0\) von der Charakteristik \([k]\), welche in \(y\) einen gewöhnlichen Doppelpunkt haben. (Vgl. D. S. 281, Anm. II.)

Nach Formel \Go{de-q-F35-8-5}{(5.)} ist
\[f_{0123}'F = \sum\limits_\lambda x_{0\lambda}'G_{\lambda 123}',\]
also
\[-f_{0123}F = \sum\limits_\lambda x_{0\lambda}G_{0\lambda}f_{\lambda 123}\]
und allgemein\FA{q-F35-8-11}
\[-f_{\alpha\beta\gamma\delta}F(x) = \sum\limits_\lambda x_{\alpha\lambda}G_{\alpha\lambda}(x)f_{\lambda\beta\gamma\delta}. \tag{11.}\]
Folglich ist auch\FA{q-F35-8-12}
\[-z_\alpha F(x) = \sum\limits_\lambda x_{\alpha\lambda}G_{\alpha\lambda}(x)z_\lambda, \tag{12.}\]
und daher, wenn man \(z_\alpha = z_\beta = z_\gamma = 0\) setzt:
\[\sum\limits_\lambda f_{\alpha\beta\;\lambda}x_{\alpha\lambda}G_{\alpha\lambda}(x) = 0.\text{\Sic{f300}} \tag{13.}\]
Die Gleichung \Go{de-q-F35-8-11}{(11.)} gilt also auch, wenn \(\alpha\) einem der Indices \(\beta\), \(\gamma\), \(\delta\) gleich ist.

\Head{\SecMark{F35-s9}{§ 9. Die 5040 Systeme von sechs Doppeltangenten, deren Berührungspunkte auf einer Curve dritter Ordnung liegen, und die ein Pascalsches Sechseck bilden}§ 9. Die 5040 Systeme von sechs Doppeltangenten, deren Berührungspunkte auf einer Curve dritter Ordnung liegen, und die ein \emph{Pascal}sches Sechseck bilden.}
Ist in der Determinante \(X = x\binom{\alpha\beta\gamma}{\alpha\beta\gamma}\) die dem Elemente \(x_{\varkappa\lambda}\) entsprechende Unterdeterminante gleich \(X_{\varkappa\lambda}\), und setzt man \(F_{\varkappa'\lambda'} = x\binom{\alpha\beta\gamma\lambda'}{\alpha\beta\gamma\varkappa'}\), so ist
\[F_{\varkappa'\lambda'} = Xx_{\varkappa'\lambda'} - \sum\limits_{\varkappa,\lambda} X_{\varkappa\lambda}x_{\varkappa\lambda'}x_{\varkappa'\lambda}.\] \NFolio{F35}{167}Giebt man jedem der beiden Indices \(\varkappa'\), \(\lambda'\) die Werthe \(\alpha'\), \(\beta'\), \(\gamma'\), so folgt daraus
\[|Xx_{\varkappa'\lambda'} - F_{\varkappa'\lambda'}| = |X_{\varkappa\lambda}| \ldotp |x_{\varkappa\lambda'}|^2.\]
Nun ist aber \(F_{\varkappa'\lambda'} = f_{\alpha\beta\gamma\varkappa'}f_{\alpha\beta\gamma\lambda'}F\), und mithin ist
\[|Xx_{\varkappa'\lambda'} - F_{\varkappa'\lambda'}| = \begin{vmatrix} 1 & f_{\alpha\beta\gamma\alpha'}F & f_{\alpha\beta\gamma\beta'}F & f_{\alpha\beta\gamma\gamma'}F \\ f_{\alpha\beta\gamma\alpha'} & Xx_{\alpha'\alpha'} & Xx_{\alpha'\beta'} & Xx_{\alpha'\gamma'} \\ f_{\alpha\beta\gamma\beta'} & Xx_{\beta'\alpha'} & Xx_{\beta'\beta'} & Xx_{\beta'\gamma'} \\ f_{\alpha\beta\gamma\gamma'} & Xx_{\gamma'\alpha'} & Xx_{\gamma'\beta'} & Xx_{\gamma'\gamma'} \end{vmatrix} = X^3|x_{\varkappa'\lambda'}| + X^2FS,\]
wo
\[S = \begin{vmatrix} 0 & f_{\alpha\beta\gamma\alpha'} & f_{\alpha\beta\gamma\beta'} & f_{\alpha\beta\gamma\gamma'} \\ f_{\alpha\beta\gamma\alpha'} & 0 & x_{\alpha'\beta'} & x_{\alpha'\gamma'} \\ f_{\alpha\beta\gamma\beta'} & x_{\beta'\alpha'} & 0 & x_{\beta'\gamma'} \\ f_{\alpha\beta\gamma\gamma'} & x_{\gamma'\alpha'} & x_{\gamma'\beta'} & 0 \end{vmatrix}\]
oder\FA{q-F35-9-1}
\[S(x) = N(\sqrt{f_{\alpha\beta\gamma\alpha'}x_{\beta'\gamma'}} + \sqrt{f_{\alpha\beta\gamma\beta'}x_{\gamma'\alpha'}} + \sqrt{f_{\alpha\beta\gamma\gamma'}x_{\alpha'\beta'}}) \tag{1.}\]
ist. Da nun \(|x_{\varkappa\lambda}| = 2x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}\) und \(|X_{\varkappa\lambda}| = X^2\) ist, so ergiebt sich die Relation\FA{q-F35-9-2}
\[\left[x\binom{\alpha'\beta'\gamma'}{\alpha\beta\gamma}\right]^2 - 4x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}x_{\beta'\gamma'}x_{\gamma'\alpha'}x_{\alpha'\beta'} = F(x)S(x). \tag{2.}\]
Wegen der Symmetrie dieser Gleichung ist auch\FA{q-F35-9-3}
\[S(x) = N(\sqrt{f_{\alpha'\beta'\gamma'\alpha}x_{\beta\gamma}} + \sqrt{f_{\alpha'\beta'\gamma'\beta}x_{\gamma\alpha}} + \sqrt{f_{\alpha'\beta'\gamma'\gamma}x_{\alpha\beta}}). \tag{3.}\]
Ist \(\alpha' = \alpha\), \(\beta' = \beta\), \(\gamma' = \delta\), so ist \(S = f_{\alpha\beta\gamma\delta}^2x_{\alpha\beta}^2\), und es ist die Gleichung \Go{de-q-F35-9-2}{(2.)} mit der Formel \Go{de-q-F35-2-4}{(4.)} \Go{de-F35-s2}{§ 2} identisch.

Ist nur \(\gamma' = \gamma\), so erhält man\FA{q-F35-9-4}
\[\left[x\binom{\varkappa\gamma\delta}{\varkappa\alpha\beta}\right]^2 - 4x_{\varkappa\alpha}x_{\varkappa\beta}x_{\varkappa\gamma}x_{\varkappa\delta}x_{\alpha\beta}x_{\gamma\delta} = F(x)(f_{\varkappa\alpha\gamma\delta}x_{\varkappa\beta} - f_{\varkappa\beta\gamma\delta}x_{\varkappa\alpha})^2. \tag{4.}\]
Aus den Formeln \Go{de-q-F35-3-9}{(9.)} und \Go{de-q-F35-3-10}{(10.)} \Go{de-F35-s3}{§ 3} ergiebt sich
\[f_{\varkappa\alpha\gamma\delta}x_{\varkappa\beta} - f_{\varkappa\beta\gamma\delta}x_{\varkappa\alpha} = f_{\varkappa\delta\alpha\beta}x_{\varkappa\gamma} - f_{\varkappa\gamma\alpha\beta}x_{\varkappa\delta} = \frac{f_{\varkappa\gamma\delta\alpha}f_{\varkappa\gamma\delta\beta}x_{\alpha\beta} - f_{\varkappa\alpha\beta\gamma}f_{\varkappa\alpha\beta\delta}x_{\gamma\delta}}{f_{\alpha\beta\gamma\delta}}. \tag{5.}\]
Ueberträgt man diese Formeln auf andere \emph{Hesse}sche Anordnungen, so erkennt man, dass nicht nur die drei Punkte\FA{q-F35-9-6}
\[(a_{\varkappa\alpha}, a_{\varkappa\beta}), \quad (a_{\varkappa\gamma}, a_{\varkappa\delta}), \quad (a_{\alpha\beta}, a_{\gamma\delta}) \tag{6.}\]
auf einer Geraden \(\sqrt{S} = 0\) liegen, sondern auch die drei Punkte\FA{q-F35-9-7}
\[(a_{\beta\gamma'}, a_{\gamma\beta'}), \quad (a_{\gamma\alpha'}, a_{\alpha\gamma'}), \quad (a_{\alpha\beta'}, a_{\beta\alpha'}) \tag{7.}\] \NFolio{F35}{168}und die drei Punkte\FA{q-F35-9-8}
\[(a_{\varkappa\alpha}, a_{\varkappa\beta}), \quad (a_{\lambda\gamma}, a_{\lambda\delta}), \quad (a_{\varkappa\lambda}, a_{\varrho\sigma}). \tag{8.}\]
Die 12 Berührungspunkte von sechs solchen Doppeltangenten liegen nach \Go{de-q-F35-9-4}{(4.)} auf einer Curve dritten Grades. Solche drei Paare von Doppeltangenten sind dadurch charakterisirt, dass je drei Geraden aus drei verschiedenen Paaren syzygetisch, je drei Geraden aus zwei Paaren aber azygetisch sind \Fn{Umgekehrt sind in einer \emph{Steiner}schen Gruppe je drei Geraden aus drei verschiedenen Paaren azygetisch, je drei Geraden aus zwei Paaren aber syzygetisch.}. Um solche sechs Geraden zu bestimmen, wähle man beliebige vier Doppeltangenten, von denen je vier\Sic{f301} azygetisch sind, was auf
\[\frac{28 \ldotp 27 \ldotp 16 \ldotp 10}{1 \ldotp 2 \ldotp 3 \ldotp 4} = 5040\]
Arten möglich ist, und theile sie in zwei Paare, was auf drei Arten geht. Schneidet sich das erste Paar in \(A\) und das andere in \(B\), so geht die Gerade \(AB\) durch den Schnittpunkt \(C\) eines ganz bestimmten dritten Paares. So erhält man jede Gerade \(ABC\) drei Mal \((BC = CA = AB)\), und mithin ist die Anzahl dieser Geraden 5040. Die Anzahl der Geraden von den Formen \Go{de-q-F35-9-6}{(6.)}, \Go{de-q-F35-9-7}{(7.)} und \Go{de-q-F35-9-8}{(8.)} ist
\[840 + 1680 + 2520 = 5040.\]

\Head{\SecMark{F35-s10}{§ 10. Die 1008 Systeme von sechs Doppeltangenten, deren Berührungspunkte auf einer Curve dritter Ordnung liegen, und die ein Brianchonsches Sechsseit bilden}§ 10. Die 1008 Systeme von sechs Doppeltangenten, deren Berührungspunkte auf einer Curve dritter Ordnung liegen, und die ein \emph{Brianchon}sches Sechsseit bilden.}
Sind in der Formel \Go{de-q-F35-9-2}{(2.)} \Go{de-F35-s9}{§ 9} die sechs Indices verschieden, so ist \(S = 0\) den Gleichungen \Go{de-q-F35-9-1}{(1.)} und \Go{de-q-F35-9-3}{(3.)} \Go{de-F35-s9}{§ 9} zufolge die Gleichung eines Kegelschnitts, welcher die sechs Doppeltangenten\FA{q-F35-10-1}
\[a_{\beta\gamma}, \quad a_{\gamma\alpha}, \quad a_{\alpha\beta}, \quad a_{\beta'\gamma'}, \quad a_{\gamma'\alpha'}, \quad a_{\alpha'\beta'} \tag{1.}\]
berührt. Durch fünf derselben ist die sechste vollständig bestimmt. Für jene fünf aber können fünf beliebige Doppeltangenten genommen werden, von denen je drei azygetisch sind. Folglich ist die Anzahl dieser Systeme \Fn{Dass die Anzahl aller eigentlichen Curven dritter Ordnung, welche durch die Berührungspunkte von sechs Doppeltangenten gehen, gleich 6048 ist, hat \emph{Steiner} gefunden. \emph{Hesse} aber hat (dieses Journal, Bd. 55, S. 83) die wichtige Bemerkung gemacht, dass diese Curven in zwei wesentlich verschiedene Systeme von 5040 und 1008 Curven zerfallen.} gleich
\[\frac{28 \ldotp 27 \ldotp 16 \ldotp 10 \ldotp 6 \ldotp 1}{1 \ldotp 2 \ldotp 3 \ldotp 4 \ldotp 5 \ldotp 6} = 1008.\] \NFolio{F35}{169}Sei \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\), \(\varkappa\), \(\lambda\) eine eigentliche Permutation der acht Indices \(0,\penalty300  1,\penalty300  \ldots 7\). Da die sechs Geraden \Go{de-q-F35-10-1}{(1.)} diejenigen sechs Doppeltangenten sind, welche die beiden \emph{Steiner}schen Gruppen \([\alpha\beta\gamma\varkappa]\) und \([\alpha\beta\gamma\lambda]\) gemeinsam haben, so setze ich in diesem Falle \(S = S_{\alpha\beta\gamma\varkappa,\alpha\beta\gamma\lambda} = S_{\alpha\beta\gamma\lambda,\alpha\beta\gamma\varkappa}\) und
\[x\binom{\alpha'\beta'\gamma'}{\alpha\beta\gamma} = G_{\alpha\beta\gamma\varkappa,\alpha\beta\gamma\lambda} = -G_{\alpha\beta\gamma\lambda,\alpha\beta\gamma\varkappa}. \tag{2.}\]
Dann ist\FA{q-F35-10-3}
\[G_{\alpha\beta\gamma\varkappa,\alpha\beta\gamma\lambda}^2(x) - 4x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}x_{\beta'\gamma'}x_{\gamma'\alpha'}x_{\alpha'\beta'} = F(x)S_{\alpha\beta\gamma\varkappa,\alpha\beta\gamma\lambda}(x). \tag{3.}\]
Ebenso ist, wie ich unten noch näher ausführen werde, allgemein, wenn \([a]\) und \([b]\) zwei azygetische Gruppencharakteristiken sind,\FA{q-F35-10-4}
\[G_{a,b}^2 - 4\Pi(x_{\varkappa\lambda}) = FS_{a,b}, \tag{4.}\]
wo \(x_{\varkappa\lambda}\) die sechs Doppeltangenten durchläuft, welche den beiden durch \([a]\) und \([b]\) charakterisirten Gruppen gemeinsam sind.

Nun ist aber nach Formel \Go{de-q-F35-8-4}{(4.)} \Go{de-F35-s8}{§ 8}
\[x\binom{\alpha'\beta'\gamma'}{\alpha\beta\gamma} = f_{\alpha'\beta'\gamma'\varkappa}G_{\alpha\beta\gamma\varkappa} + f_{\alpha'\beta'\gamma'\lambda}G_{\alpha\beta\gamma\lambda},\]
also\FA{q-F35-10-5}
\[G_{\alpha\beta\gamma\varkappa,\alpha\beta\gamma\lambda} = f_{\alpha\beta\gamma\lambda}G_{\alpha\beta\gamma\varkappa} - f_{\alpha\beta\gamma\varkappa}G_{\alpha\beta\gamma\lambda}. \tag{5.}\]
Diese Formel enthält folgenden merkwürdigen Satz:

\emph{Die sechs Doppeltangenten einer Curve vierten Grades, welche zwei azygetische \Sperr{Steiner}sche Gruppen gemeinsam haben, berühren einen Kegelschnitt. Ihre 18 Berührungspunkte mit der Curve vierten Grades und dem Kegelschnitt liegen auf einer Curve dritten Grades. Dieselbe geht auch durch die neun Schnittpunkte der beiden \Sperr{Jacobi}schen Curven dritten Grades, welche zu den beiden \Sperr{Steiner}schen Gruppen gehören.}

Den \(63 \ldotp 16 = 1008\) Paaren von zwei azygetischen \emph{Steiner}schen Gruppen entsprechen ebenso viele Curven dritten Grades \(G_{a,b} = 0\). Jede der 1008 Covarianten \(G_{a,b}\) lässt sich aus zwei bestimmten der 63 Covarianten \(G_c\), nämlich aus \(G_a\) und \(G_b\) linear zusammensetzen.

Ich habe D. \Go{de-F32-s10}{§ 10} eine andere Eigenschaft der Curven \(G_{a,b}\) entwickelt: Die sechs Doppeltangenten \Go{de-q-F35-10-1}{(1.)} lassen sich nicht durch eine siebente zu einem \emph{Aronhold}schen System ergänzen. Lässt man aber irgend eine derselben weg, z. B. \(a_{\beta'\gamma'}\), so bilden die fünf übrigen zusammen mit \(a_{\alpha'\varkappa}\) und \(a_{\alpha'\lambda}\) (und nur mit diesen beiden) ein \emph{Aronhold}sches System. Bestimmt man nun alle Paare von Linien, welche gleichzeitig in Bezug auf den Kegelschnitt \NFolio{F35}{170}\(S_{\alpha\beta\gamma\varkappa,\alpha\beta\gamma\lambda} = 0\) harmonische Polaren sind, und zusammen mit den sieben Geraden\FA{q-F35-10-6}
\[a_{\beta\gamma}, \quad a_{\gamma\alpha}, \quad a_{\alpha\beta}, \quad a_{\alpha'\beta'}, \quad a_{\alpha'\gamma'}, \quad a_{\alpha'\varkappa}, \quad a_{\alpha'\lambda} \tag{6.}\]
die neun gemeinsamen Tangenten zweier Curven dritter Klasse bilden, so ist der Ort der Scheitel dieser Linienpaare die Curve \(G_{\alpha\beta\gamma\varkappa,\alpha\beta\gamma\lambda} = 0\). Dabei ist es gleichgültig, welche der sechs Doppeltangenten \Go{de-q-F35-10-1}{(1.)} weggelassen wird. Ist dies \(a_{\beta\gamma}\), so bilden\FA{q-F35-10-7}
\[a_{\alpha\beta}, \quad a_{\alpha\gamma}, \quad a_{\alpha\varkappa}, \quad a_{\alpha\lambda}, \quad a_{\beta'\gamma'}, \quad a_{\gamma'\alpha'}, \quad a_{\alpha'\beta'} \tag{7.}\]
ein \emph{Aronhold}sches System. Demnach ist \(G_{\alpha\beta\gamma\varkappa,\alpha\beta\gamma\lambda} = 0\) auch der Ort der Scheitel der Linienpaare, welche zusammen mit den sieben Geraden \Go{de-q-F35-10-7}{(7.)} die neun gemeinsamen Tangenten zweier Curven dritter Klasse bilden, und gleichzeitig zusammen mit den sieben Geraden \Go{de-q-F35-10-6}{(6.)} (wenigstens ein Theil dieses Ortes). Um zwei Systeme wie \Go{de-q-F35-10-6}{(6.)} und \Go{de-q-F35-10-7}{(7.)} zu construiren, kann man beliebig vier Doppeltangenten auswählen, von denen je drei azygetisch sind. Dieselben lassen sich dann stets auf zwei und nicht mehr Arten zu einem \emph{Aronhold}schen Systeme ergänzen.

Wendet man die Formeln \Go{de-q-F35-9-1}{(1.)}, \Go{de-q-F35-9-2}{(2.)}, \Go{de-q-F35-9-3}{(3.)}, \Go{de-F35-s9}{§ 9} und \Go{de-q-F35-10-5}{(5.)} auf die Determinante \(x'\binom{045}{123}\) an, so erhält man die Gleichung\FA{q-F35-10-8}
\[(G_{06} - G_{07})^2 - \frac{4}{f}x_{01}x_{02}x_{03}x_{04}x_{05}x_{67} = F \ldotp S_{06,07}. \tag{8.}\]
Hier ist
\[\begin{vmatrix} x_{23} & x_{31} & x_{12} \\ f_{0234}^2x_{41} & f_{0314}^2x_{42} & f_{0124}^2x_{43} \\ f_{0235}^2x_{51} & f_{0315}^2x_{52} & f_{0125}^2x_{53} \end{vmatrix} = ff_{1234}f_{0467}(G_{06} - G_{07}) \tag{9.}\]
und
\[S_{06,07} = N(\sqrt{f_{0145}f_{0234}f_{0235}x_{01}} + \sqrt{f_{0245}f_{0314}f_{0315}x_{02}} + \sqrt{f_{0345}f_{0124}f_{0125}x_{03}}) \tag{10.}\]
oder
\[f_{1234}^2f_{1235}^2S_{06,07} = N(\sqrt{-ff_{0123}x_{67}} + f_{1234}\sqrt{f_{0523}f_{0531}f_{0512}x_{04}} + f_{1235}\sqrt{f_{0423}f_{0431}f_{0412}x_{05}}). \tag{11.}\]
Ich habe D. \Go{de-F32-s10}{§ 10}, wo ich den Index 0 bevorzugt habe, \(S_{06,07}\) kurz mit \(S_{67}\) und \(G_{06,07}\) mit \(R_{67}\) bezeichnet. Dass diese Function mit \(G_{06} - G_{07}\) identisch ist, lässt sich auf dem dort eingeschlagenen Wege am einfachsten aus der Gleichung \Go{de-q-F35-8-10}{(10.)} \Go{de-F35-s8}{§ 8} erkennen. Wendet man jene Formeln aber auf die Determinante \(x'\binom{567}{123}\) an, so erhält man die Gleichung\FA{q-F35-10-12}
\[\frac{f(f_{0123}G_{04} + G_{0123})^2}{f_{1234}^2} - 4x_{01}x_{02}x_{03}x_{45}x_{46}x_{47} = F \ldotp S_{04,0123}. \tag{12.}\] \NFolio{F35}{171}Hier ist
\[\begin{vmatrix} f_{0235}^2x_{15} & f_{0236}^2x_{16} & f_{0237}^2x_{17} \\ f_{0315}^2x_{25} & f_{0316}^2x_{26} & f_{0317}^2x_{27} \\ f_{0125}^2x_{35} & f_{0126}^2x_{36} & f_{0127}^2x_{37} \end{vmatrix} = \frac{f^2}{f_{0567}}(f_{0123}G_{04} + G_{0123}) \tag{13.}\]
und
\[fS_{04,0123} = N(\sqrt{f_{0235}f_{0236}f_{0237}x_{01}} + \sqrt{f_{0315}f_{0316}f_{0317}x_{02}} + \sqrt{f_{0125}f_{0126}f_{0127}x_{03}}). \tag{14.}\]

Die Anzahl der Systeme von sechs Doppeltangenten, wie sie in den Gleichungen \Go{de-q-F35-10-8}{(8.)}, \Go{de-q-F35-10-3}{(3.)} und \Go{de-q-F35-10-12}{(12.)} auftreten, ist \(168 + 280 + 560 = 1008\).

\Head{\SecMark{F35-s11}{§ 11. Relationen zwischen den Covarianten Gα und den Wurzelfunctionen}§ 11. Relationen zwischen den Covarianten \(G_\alpha\) und den Wurzelfunctionen.}
Ist \(F = 0\), so folgt aus der Gleichung \Go{de-q-F35-10-4}{(4.)} \Go{de-F35-s10}{§ 10} die Relation
\[\pm 2\Pi\sqrt{x_{\varkappa\lambda}} = G_{a,b} = G_a - G_b.\]
Die hier auftretenden Vorzeichen findet man auf folgendem Wege.

Nach Formel \Go{de-q-F35-5-10}{(10.)} \Go{de-F35-s5}{§ 5} und \Go{de-q-F35-8-4}{(4.)} \Go{de-F35-s8}{§ 8} ist\FA{q-F35-11-1}
\[\sum\limits_\lambda f_{\alpha'\beta'\gamma'\lambda}G_{\alpha\beta\gamma\lambda} = 2\sqrt{x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}x_{\beta'\gamma'}x_{\gamma'\alpha'}x_{\alpha'\beta'}}, \tag{1.}\]
und folglich
\[f_{\alpha\beta\gamma\sigma}G_{\alpha\beta\gamma\varrho} - f_{\alpha\beta\gamma\varrho}G_{\alpha\beta\gamma\sigma} = 2\varepsilon\sqrt{x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}x_{\lambda\mu}x_{\mu\varkappa}x_{\varkappa\lambda}}, \tag{2.}\]
wo \(\varepsilon = +1\) oder \(-1\) ist, je nachdem \(\alpha\beta\gamma\varkappa\lambda\mu\varrho\sigma\) eine eigentliche oder uneigentliche Permutation der Indices \(0,\penalty300  1,\penalty300  \ldots 7\) ist.

Nach Formel \Go{de-q-F35-5-10}{(10.)} \Go{de-F35-s5}{§ 5} und \Go{de-q-F35-8-9}{(9.)} \Go{de-F35-s8}{§ 8} ist
\[\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}f_{\alpha\beta'\gamma'\lambda}G_{\alpha\lambda} = 2\sqrt{x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}x_{\beta'\gamma'}x_{\gamma'\alpha}x_{\alpha\beta'}}. \tag{3.}\]
Folglich ist nach Formel \Go{de-q-F35-2-13}{(13.)} \Go{de-F35-s2}{§ 2}
\[f_{0125}f_{0345}(G_{05} - G_{07}) + f_{0126}f_{0346}(G_{06} - G_{07}) = 2\sqrt{x_{01}x_{02}x_{03}x_{04}x_{12}x_{34}}.\]

Vertauscht man die Indices 2 und 3 und eliminirt dann \(G_{05} - G_{07}\), so erhält man mit Hülfe der Relationen \Go{de-q-F35-2-18}{(18.)} \Go{de-F35-s2}{§ 2}, \Go{de-q-F35-3-7}{(7.)} \Go{de-F35-s3}{§ 3} und \Go{de-q-F35-5-6}{(6.)} \Go{de-F35-s5}{§ 5}\FA{q-F35-11-4}
\[\sqrt{f}(G_{06} - G_{07}) = 2\sqrt{x_{01}x_{02}x_{03}x_{04}x_{05}x_{67}}. \tag{4.}\]

Aus der Gleichung \Go{de-q-F35-10-12}{(12.)} \Go{de-F35-s10}{§ 10} folgt
\[\sqrt{f}(f_{0123}G_{04} + G_{0123}) = 2\varepsilon'f_{1234}\sqrt{x_{01}x_{02}x_{03}x_{45}x_{46}x_{47}},\]
wo \(\varepsilon' = \pm 1\) ist. Vertauscht man 4 mit 5 und subtrahirt die neue Gleichung von der ursprünglichen, so erhält man nach Formel \Go{de-q-F35-11-4}{(4.)}
\[f_{1230}\sqrt{x_{06}x_{07}} + \varepsilon'f_{1234}\sqrt{x_{46}x_{47}} + \varepsilon''f_{1235}\sqrt{x_{56}x_{57}} = 0.\] \NFolio{F35}{172}Nach Gleichung \Go{de-q-F35-5-3}{(3.)} \Go{de-F35-s5}{§ 5} ist mithin \(\varepsilon' = \varepsilon'' = +1\), und folglich ist
\[\sqrt{f}(f_{\varrho\alpha\beta\gamma}G_{\varrho\sigma} + G_{\varrho\alpha\beta\gamma}) = -2f_{\sigma\alpha\beta\gamma}\sqrt{x_{\varrho\alpha}x_{\varrho\beta}x_{\varrho\gamma}x_{\sigma\varkappa}x_{\sigma\lambda}x_{\sigma\mu}}. \tag{5.}\]

Durchläuft aber \(x_{\varkappa\lambda}\) eins der 5040 Systeme von sechs Doppeltangenten, die ich in \Go{de-F35-s9}{§ 9} untersucht habe, so lässt sich \(2\Pi\sqrt{x_{\varkappa\lambda}}\) nicht aus zwei, sondern nur aus drei der Functionen \(G_a\) zusammensetzen, und zwar auf drei verschiedene Arten, z. B. ist nach Formel \Go{de-q-F35-5-10}{(10.)} \Go{de-F35-s5}{§ 5} und \Go{de-q-F35-8-9}{(9.)} \Go{de-F35-s8}{§ 8}
\[2\sqrt{x_{\varkappa\alpha}x_{\varkappa\beta}x_{\varkappa\gamma}x_{\varkappa\delta}x_{\alpha\beta}x_{\gamma\delta}} = \sum\limits_\lambda f_{\varkappa\alpha\beta\lambda}G_{\varkappa\gamma\delta\lambda} = \sum\limits_\lambda f_{\varkappa\gamma\delta\lambda}G_{\varkappa\alpha\beta\lambda} = \sum\limits_\lambda f_{\varkappa\alpha\beta\lambda}f_{\varkappa\gamma\delta\lambda}G_{\varkappa\lambda}. \tag{6.}\]

Bedient man sich der Bezeichnung \Go{de-q-F35-5-7}{(7.)} \Go{de-F35-s5}{§ 5}, so ist nach Formel \Go{de-q-F35-2-16}{(16.)} \Go{de-F35-s2}{§ 2}
\[\sum\limits_\lambda u_{45\lambda}u_{67\lambda} = 0\]
und mithin (D. \Go{de-F32-s8}{§ 8}, \Go{de-q-F32-8-7}{(7.)})
\[\sum\limits_\lambda\sqrt{x_{\lambda 4}x_{\lambda 5}x_{\lambda 6}x_{\lambda 7}} = 0.\]
Setzt man
\[\sqrt{f}X_\alpha = 2\prod\limits_\lambda\sqrt{x_{\alpha\lambda}}, \tag{7.}\]
wo \(\lambda\) die sieben von \(\alpha\) verschiedenen Indices durchläuft, so kann man diese Gleichung auf die Form bringen
\[X_0\sqrt{x_{23}x_{31}x_{12}} + X_1\sqrt{x_{02}x_{03}x_{23}} + X_2\sqrt{x_{03}x_{01}x_{31}} + X_3\sqrt{x_{01}x_{02}x_{12}} = 0 \tag{8.}\]
oder
\[-X_0u_{123} + X_1u_{023} + X_2u_{031} + X_3u_{012} = 0.\]

In dem System
\[\begin{array}{ccccc} 0 & u^0 & u' & u'' & u''' \\ X_0 & a_0^0 & a_0' & a_0'' & a_0''' \\ \dots & \dots & \dots & \dots & \dots \\ X_7 & a_7^0 & a_7' & a_7'' & a_7''' \end{array}\]
verschwinden folglich alle Determinanten fünften Grades, welche die erste Zeile enthalten, und mithin überhaupt alle Determinanten fünften Grades. Folglich lassen sich vier Grössen \(X^{(\nu)}\) so bestimmen, dass\FA{q-F35-11-9}
\[X_\lambda = \sum\limits_\nu{}_0^3\, a_\lambda^{(\nu)}X^{(\nu)}, \quad \sum\limits_\nu{}_0^3\, u^{(\nu)}X^{(\nu)} = 0 \tag{9.}\]
wird.

Nun folgt aus Gleichung \Go{de-q-F35-11-4}{(4.)}
\[\sqrt{x_{\beta\gamma}}X_\alpha + \sqrt{x_{\gamma\alpha}}(\sqrt{x_{\alpha\beta}}G_{\alpha\beta}) + \sqrt{x_{\alpha\beta}}(\sqrt{x_{\alpha\gamma}}G_{\alpha\gamma}) = 0,\] \NFolio{F35}{173}oder nach Formel \Go{de-q-F35-5-8}{(8.)} \Go{de-F35-s5}{§ 5}
\[\begin{vmatrix} X_\alpha & \sqrt{x_{\alpha\beta}}G_{\alpha\beta} & \sqrt{x_{\alpha\gamma}}G_{\alpha\gamma} \\ p_\alpha & p_\beta & p_\gamma \\ q_\alpha & q_\beta & q_\gamma \end{vmatrix} = 0.\]
Daher lassen sich zwei Grössen \(P_\alpha\) und \(Q_\alpha\) so bestimmen, dass die Gleichungen
\[X_\alpha = P_\alpha p_\alpha + Q_\alpha q_\alpha, \quad \sqrt{x_{\alpha\beta}}G_{\alpha\beta} = P_\alpha p_\beta + Q_\alpha q_\beta\]
bestehen, die zweite für jeden von \(\alpha\) verschiedenen Index \(\beta\). Da aber \(\sqrt{x_{\alpha\beta}}G_{\alpha\beta}\) ungeändert bleibt, wenn man \(\alpha\) mit \(\beta\) vertauscht, so ergiebt sich leicht, dass sich drei von den Indices \(0,\penalty300  1,\penalty300  \ldots 7\) unabhängige Grössen \(A\), \(B\), \(C\) so bestimmen lassen, dass \(P_\alpha = Ap_\alpha + Bq_\alpha\), \(Q_\alpha = Bp_\alpha + Cq_\alpha\) wird. Mithin ist
\[X_\alpha = Ap_\alpha^2 + 2Bp_\alpha q_\alpha + Cq_\alpha^2 \quad \text{und} \quad \sqrt{x_{\alpha\beta}}G_{\alpha\beta} = Ap_\alpha p_\beta + B(p_\alpha q_\beta + q_\alpha p_\beta) + Cq_\alpha q_\beta.\]
Nun bleiben aber die Formeln \Go{de-q-F35-5-8}{(8.)} \Go{de-F35-s5}{§ 5}, durch welche die Grössen \(p_\alpha\), \(q_\alpha\) definirt sind, ungeändert, wenn man diese Grössen durch \(ap_\alpha + bq_\alpha\), \(cp_\alpha + dq_\alpha\) ersetzt, wo \(ad - bc = 1\) ist. Daher kann man diese Grössen so wählen, dass die eben entwickelten Gleichungen die Form\FA{q-F35-11-10}
\[X_\alpha = 2\sqrt{G}p_\alpha q_\alpha, \quad \sqrt{x_{\alpha\beta}}G_{\alpha\beta} = \sqrt{G}(p_\alpha q_\beta + q_\alpha p_\beta). \tag{10.}\]
annehmen. Mithin ist
\[\frac{G_{\alpha\beta}}{\sqrt{G}} = \frac{p_\alpha q_\beta + q_\alpha p_\beta}{p_\alpha q_\beta - p_\alpha q_\beta}.\text{\Sic{f302}} \tag{11.}\]
Aus der Identität
\[(p_\alpha q_\beta + q_\alpha p_\beta)^2 = (p_\alpha q_\beta - q_\alpha p_\beta)^2 + 4p_\alpha q_\alpha p_\beta q_\beta\]
folgt
\[G = G_{\alpha\beta}^2 - \frac{X_\alpha X_\beta}{x_{\alpha\beta}}. \tag{12.}\]
Ferner besteht die identische Gleichung
\[\prod\limits_0\left(\frac{p_0q_\lambda + q_0p_\lambda}{p_0q_\lambda - q_0p_\lambda}\right) + \prod\limits_1\left(\frac{p_1q_\lambda + q_1p_\lambda}{p_1q_\lambda - q_1p_\lambda}\right) + \cdots + \prod\limits_{n-1}\left(\frac{p_{n-1}q_\lambda + q_{n-1}p_\lambda}{p_{n-1}q_\lambda - q_{n-1}p_\lambda}\right) = 0 \text{ oder } 1,\]
je nachdem \(n\) gerade oder ungerade ist. In dem mit \(\prod\limits_\alpha\) bezeichneten Producte sind für \(\lambda\) alle Werthe von 0 bis \(n - 1\) zu setzen mit Ausschluss von \(\alpha\). Demnach ist
\[G_{\alpha\beta} + G_{\beta\alpha} = 0, \quad G_{\alpha\beta}G_{\alpha\gamma}G_{\alpha\delta} + G_{\beta\alpha}G_{\beta\gamma}G_{\beta\delta} + G_{\gamma\alpha}G_{\gamma\beta}G_{\gamma\delta} + G_{\delta\alpha}G_{\delta\beta}G_{\delta\gamma} = 0, \quad \text{u. s. w.,} \tag{13.}\] \NFolio{F35}{174}dagegen\FA{q-F35-11-14}
\[\left\{\begin{gathered} G_{\alpha\beta}G_{\alpha\gamma} + G_{\beta\alpha}G_{\beta\gamma} + G_{\gamma\alpha}G_{\gamma\beta} = G, \\ G_{\alpha\beta}G_{\alpha\gamma}G_{\alpha\delta}G_{\alpha\varepsilon} + \cdots + G_{\varepsilon\alpha}G_{\varepsilon\beta}G_{\varepsilon\gamma}G_{\varepsilon\delta} = G^2, \quad \text{u. s. w.} \end{gathered}\right. \tag{14.}\]
Ersetzt man in der Gleichung \(G_{01}G_{02} + G_{10}G_{12} + G_{20}G_{21} = G\) nach \Go{de-F35-s6}{§ 6} \(x_{\alpha\beta}\) durch \(x_{\alpha\beta}'\), so erkennt man, dass \(G' = G\) ist. Macht man dieselbe Uebertragung in dem Ausdrucke \(G_{01}G_{04} + G_{10}G_{14} + G_{40}G_{41} = G\), so erhält man\FA{q-F35-11-15}
\[G_{\varkappa\alpha\beta\gamma}G_{\lambda\alpha\beta\gamma} + G_{\varkappa\lambda}(f_{\varkappa\alpha\beta\gamma}G_{\lambda\alpha\beta\gamma} - f_{\lambda\alpha\beta\gamma}G_{\varkappa\alpha\beta\gamma}) = f_{\varkappa\alpha\beta\gamma}f_{\lambda\alpha\beta\gamma}G. \tag{15.}\]
Dass die durch die Formeln \Go{de-q-F35-11-14}{(14.)} und \Go{de-q-F35-11-15}{(15.)} bestimmte ganze Function sechsten Grades \(G\) von den Indices unabhängig ist, gilt natürlich nur unter der Bedingung \(F = 0\).

\Head{\SecMark{F35-s12}{§ 12. Relationen zwischen den Covarianten Gα und den Differentialen der Wurzelfunctionen}§ 12. Relationen zwischen den Covarianten \(G_\alpha\) und den Differentialen der Wurzelfunctionen.}
Setzt man, falls \(x\) ein beliebiger Punkt ist und die Quadratwurzeln willkürlich gewählt werden,
\[\begin{aligned} & \sqrt{x_{\varkappa\lambda}x_{\mu\nu}} + \sqrt{x_{\varkappa\mu}x_{\nu\lambda}} + \sqrt{x_{\varkappa\nu}x_{\lambda\mu}} = P, \\ & \sqrt{x_{\varkappa\lambda}x_{\mu\nu}} - \sqrt{x_{\varkappa\mu}x_{\nu\lambda}} - \sqrt{x_{\varkappa\nu}x_{\lambda\mu}} = P', \quad \text{u. s. w.,} \end{aligned}\]
so ist
\[f_{\varkappa\lambda\mu\nu}^2F = PP'P''P'''\]
und folglich
\[f_{\varkappa\lambda\mu\nu}^2\delta F = P'P''P'''\delta P + PP''P'''\delta P' + \cdots.\]
Liegt nun der Punkt \(x\) auf der Curve \(F = 0\), der Punkt \(x + \delta x\) aber nicht, so ist \(P = 0\), \(P' = 2\sqrt{x_{\varkappa\lambda}x_{\mu\nu}}\), u. s. w. und folglich\FA{q-F35-12-1}
\[f_{\varkappa\lambda\mu\nu}^2\delta F = 8\sqrt{x_{\varkappa\lambda}x_{\mu\nu}x_{\varkappa\mu}x_{\nu\lambda}x_{\varkappa\nu}x_{\lambda\mu}}\delta(\sqrt{x_{\varkappa\lambda}x_{\mu\nu}} + \sqrt{x_{\varkappa\mu}x_{\nu\lambda}} + \sqrt{x_{\varkappa\nu}x_{\lambda\mu}}). \tag{1.}\]
Nun ist, wenn \(x\) ein beliebiger Punkt ist,
\[\frac{1}{4}mf_{\varkappa\lambda\mu\nu}^2G_{\varkappa\lambda\mu\nu} = \sqrt{x_{\varkappa\lambda}x_{\mu\nu}x_{\varkappa\mu}x_{\nu\lambda}x_{\varkappa\nu}x_{\lambda\mu}}\frac{\partial(\sqrt{x_{\varkappa\lambda}x_{\mu\nu}}, \sqrt{x_{\varkappa\mu}x_{\nu\lambda}}, \sqrt{x_{\varkappa\nu}x_{\lambda\mu}})}{\partial(x', x'', x''')}.\]
Multiplicirt man die Functionaldeterminante mit der Determinante \((x,\penalty300  dx,\penalty300  \delta x)\), wo \(d\) und \(\delta\) Differentiale nach verschiedenen Richtungen sind, so erhält man
\[\frac{mf_{\varkappa\lambda\mu\nu}^2G_{\varkappa\lambda\mu\nu}(x, dx, \delta x)}{4\sqrt{x_{\varkappa\lambda}x_{\mu\nu}x_{\varkappa\mu}x_{\nu\lambda}x_{\varkappa\nu}x_{\lambda\mu}}} = \begin{vmatrix} \sqrt{x_{\varkappa\lambda}x_{\mu\nu}} & \sqrt{x_{\varkappa\mu}x_{\nu\lambda}} & \sqrt{x_{\varkappa\nu}x_{\lambda\mu}} \\ d\sqrt{x_{\varkappa\lambda}x_{\mu\nu}} & d\sqrt{x_{\varkappa\mu}x_{\nu\lambda}} & d\sqrt{x_{\varkappa\nu}x_{\lambda\mu}} \\ \delta\sqrt{x_{\varkappa\lambda}x_{\mu\nu}} & \delta\sqrt{x_{\varkappa\mu}x_{\nu\lambda}} & \delta\sqrt{x_{\varkappa\nu}x_{\lambda\mu}} \end{vmatrix}.\]

\NFolio{F35}{175}Ist jetzt \(x\) ein Punkt auf der Curve \(F = 0\) und \(x+dx\) der unendlich nahe Punkt auf derselben, so ist das Differential
\[\frac{2m(x, dx, \delta x)}{\delta F} = \Delta \tag{2.}\]
von den (willkürlichen) Grössen \(\delta x'\), \(\delta x''\), \(\delta x'''\) unabhängig. Addirt man dann in der obigen Determinante zu den Elementen der letzten Colonne die der beiden ersten, so erhält man nach Formel \Go{de-q-F35-12-1}{(1.)}\FA{q-F35-12-3}
\[G_{\varkappa\lambda\mu\nu}(x)\Delta = \sqrt{x_{\varkappa\lambda}x_{\mu\nu}}d\sqrt{x_{\varkappa\mu}x_{\nu\lambda}} - \sqrt{x_{\varkappa\mu}x_{\nu\lambda}}d\sqrt{x_{\varkappa\lambda}x_{\mu\nu}}, \tag{3.}\]
z. B. ist
\[G'_{1234}(x)\Delta = \sqrt{x'_{12}x'_{34}}d\sqrt{x'_{13}x'_{42}} - \sqrt{x'_{13}x'_{42}}d\sqrt{x'_{12}x'_{34}},\]
und folglich
\[f_{0423}G_{04}\Delta = \sqrt{x_{02}x_{42}}d\sqrt{x_{03}x_{43}} - \sqrt{x_{03}x_{43}}d\sqrt{x_{02}x_{42}}.\]

Ebenso ist allgemein\FA{q-F35-12-4}
\[f_{\alpha\beta\varkappa\lambda}G_{\alpha\beta}\Delta = \sqrt{x_{\alpha\varkappa}x_{\beta\varkappa}}d\sqrt{x_{\alpha\lambda}x_{\beta\lambda}} - \sqrt{x_{\alpha\lambda}x_{\beta\lambda}}d\sqrt{x_{\alpha\varkappa}x_{\beta\varkappa}}. \tag{4.}\]
Diesen Formeln zufolge wird die Curve vierter Ordnung in jedem ihrer Schnittpunkte mit der Curve \(G_\alpha = 0\) von einem Kegelschnitt vierpunktig berührt, der sie ausserdem noch in zwei Punkten einfach berührt (\emph{Steiner}, l. c. IV; \emph{Hesse}, dieses Journal Bd. 49, S. 263).

Aus der Gleichung \Go{de-q-F35-12-4}{(4.)} folgt
\[f_{\alpha\beta\varkappa\lambda}x_{\alpha\beta}G_{\alpha\beta}\Delta = u_{\alpha\beta\varkappa}du_{\alpha\beta\lambda} - u_{\alpha\beta\lambda}du_{\alpha\beta\varkappa}.\]
Dieser Ausdruck ist aber identisch gleich \(f_{\alpha\beta\varkappa\lambda}(u,\penalty300  du,\penalty300  a_\alpha,\penalty300  a_\beta)\), und mithin ist\FA{q-F35-12-5}
\[x_{\alpha\beta}G_{\alpha\beta}\Delta = (u, du, a_\alpha, a_\beta). \tag{5.}\]

Nach Formel \Go{de-q-F35-11-10}{(10.)} \Go{de-F35-s11}{§ 11} ist\FA{q-F35-12-6}
\[x_{\alpha\beta}G_{\alpha\beta} = \sqrt{G}(p_\alpha^2q_\beta^2 - q_\alpha^2p_\beta^2). \tag{6.}\]
Entwickelt man daher die Determinante \Go{de-q-F35-5-9}{(9.)} \Go{de-F35-s5}{§ 5} nach den Elementen der zweiten Colonne, so erhält man
\[X_\alpha x_{\beta\gamma}G_{\beta\gamma} + X_\beta x_{\gamma\alpha}G_{\gamma\alpha} + X_\gamma x_{\alpha\beta}G_{\alpha\beta} = 2G\sqrt{x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}}\]
und folglich
\[\begin{aligned} &(\sum\limits_\nu a_\alpha^{(\nu)}X^{(\nu)})(u, du, a_\beta, a_\gamma) + (\sum\limits_\nu a_\beta^{(\nu)}X^{(\nu)})(u, du, a_\gamma, a_\alpha) \\ &+ (\sum\limits_\nu a_\gamma^{(\nu)}X^{(\nu)})(u, du, a_\alpha, a_\beta) = 2\Delta\ldotp G(u, a_\alpha, a_\beta, a_\gamma). \end{aligned}\] \NFolio{F35}{176}Der Ausdruck auf der linken Seite ist aber identisch gleich
\[-(\sum\limits_\nu X^{(\nu)}u^{(\nu)})(du, a_\alpha, a_\beta, a_\gamma) + (\sum\limits_\nu X^{(\nu)}du^{(\nu)})(u, a_\alpha, a_\beta, a_\gamma),\]
und mithin ist nach Formel \Go{de-q-F35-11-9}{(9.)} \Go{de-F35-s11}{§ 11}\FA{q-F35-12-7}
\[2G\Delta = \sum\limits_\nu X^{(\nu)}du^{(\nu)} = -\sum\limits_\nu u^{(\nu)}dX^{(\nu)}. \tag{7.}\]

Nach Gleichung \Go{de-q-F35-12-3}{(3.)} ist
\[G_{540\lambda}\Delta = -\sqrt{x_{45}x_{0\lambda}}d\sqrt{x_{05}x_{4\lambda}} + \sqrt{x_{05}x_{4\lambda}}d\sqrt{x_{45}x_{0\lambda}}.\]
Multiplicirt man diese Gleichung mit \(f_{123\lambda}\) und summirt nach \(\lambda\) von 0 bis 7, so erhält man nach Formel \Go{de-q-F35-11-1}{(1.)} \Go{de-F35-s11}{§ 11} und \Go{de-q-F35-5-3}{(3.)} \Go{de-F35-s5}{§ 5}
\[2\sqrt{x_{54}x_{40}x_{05}x_{23}x_{31}x_{12}}\Delta = -\sqrt{x_{45}x_{05}}\sum\limits_\lambda f_{123\lambda}(\sqrt{x_{0\lambda}}d\sqrt{x_{4\lambda}} - \sqrt{x_{4\lambda}}d\sqrt{x_{0\lambda}})\]
oder
\[\sqrt{x_{23}x_{31}x_{12}x_{04}}\Delta = \sum\limits_\lambda f_{123\lambda}\sqrt{x_{4\lambda}}d\sqrt{x_{0\lambda}}\]
und allgemein\FA{q-F35-12-8}
\[\sqrt{x_{\sigma\tau}x_{\tau\varrho}x_{\varrho\sigma}x_{\alpha\beta}}\Delta = \sum\limits_\lambda f_{\lambda\varrho\sigma\tau}\sqrt{x_{\alpha\lambda}}d\sqrt{x_{\beta\lambda}}. \tag{8.}\]
Ersetzt man \(x_{\alpha\beta}\) durch \(x'_{\alpha\beta}\), so erhält man
\[f_{0567}\sqrt{x_{01}x_{02}x_{03}x_{04}}\Delta = \sqrt{f}(\sqrt{x_{67}}d\sqrt{x_{05}} + \sqrt{x_{75}}d\sqrt{x_{06}} + \sqrt{x_{56}}d\sqrt{x_{07}})\]
und allgemein
\[f_{\varkappa\lambda\mu\nu}\sqrt{x_{\varkappa\alpha}x_{\varkappa\beta}x_{\varkappa\gamma}x_{\varkappa\delta}}\Delta = \sqrt{f}(\sqrt{x_{\mu\nu}}d\sqrt{x_{\varkappa\lambda}} + \sqrt{x_{\nu\lambda}}d\sqrt{x_{\varkappa\mu}} + \sqrt{x_{\lambda\mu}}d\sqrt{x_{\varkappa\nu}}). \tag{9.}\]
Multiplicirt man mit \(2\sqrt{x_{\varkappa\lambda}x_{\varkappa\mu}x_{\varkappa\nu}}\), so erhält man
\[-f_{\varkappa\lambda\mu\nu}X_\varkappa\Delta = u_{\varkappa\mu\nu}dx_{\varkappa\lambda} + u_{\varkappa\nu\lambda}dx_{\varkappa\mu} + u_{\varkappa\lambda\mu}dx_{\varkappa\nu},\]
also nach \Go{de-q-F35-11-9}{(9.)} \Go{de-F35-s11}{§ 11}, \Go{de-q-F35-1-10}{(10.)} \Go{de-F35-s1}{§ 1} und \Go{de-q-F35-3-3}{(3.)} \Go{de-F35-s3}{§ 3}
\[(\sum\limits_\nu a_\varkappa^{(\nu)}X^{(\nu)})\Delta = \sum\limits_{\mu,\nu}u^{(\mu)}a_\varkappa^{(\nu)}dx^{\mu,\nu},\]
und da diese Gleichung für alle Werthe von \(\varkappa\) gilt,\FA{q-F35-12-10}
\[\Delta = \frac{\sum\limits_\mu u^{(\mu)}dx^{\mu,\nu}}{X^{(\nu)}} = \frac{-\sum\limits_\mu x^{\mu,\nu}du^{(\mu)}}{X^{(\nu)}} = \frac{G(dx; u, v)}{\sum X^{(\nu)}v^{(\nu)}} = \frac{-G(x; du, v)}{\sum X^{(\nu)}v^{(\nu)}}. \tag{10.}\]
Daraus \Fn{Nach Formel \Go{de-q-F35-12-10}{(10.)} ist \(\Delta\) mit dem Differential identisch, welches Herr \emph{Schottky} (l. c. § 17, S. 102) mit \(R^{-\frac{2}{3}}\Delta\) bezeichnet. Die Grössen \(x'\), \(x''\), \(x'''\) sind gleich den Producten aus \(R^{-\frac{1}{3}}\) in die Ausdrücke, die er \(H\), \(\bar{H}\), \(\bar{\bar{H}}\) nennt, und es ist \(X_0 = R^{\frac{1}{3}}\).} folgt
\[(\sum\limits_\nu X^{(\nu)}du^{(\nu)})\Delta = \sum\limits_{\mu,\nu}u^{(\mu)}du^{(\nu)}dx^{(\mu,\nu)} = -\sum\limits_\mu x^{\mu,\nu}du^{(\mu)}du^{(\nu)},\text{\Sic{f303}\Sic{f304}}\] \NFolio{F35}{177}und mithin ist nach \Go{de-q-F35-12-7}{(7.)}
\[2G\Delta^2 = \sum\limits_{\mu,\nu}u^{(\mu)}du^{(\nu)}dx^{\mu,\nu}.\]
Nun ist aber nach \Go{de-q-F35-5-10}{(10.)} \Go{de-F35-s5}{§ 5} in der Determinante vierten Grades \(|x^{\mu,\nu}| = F = 0\) die dem Elemente \(x^{\mu,\nu}\) entsprechende Unterdeterminante gleich \(2u^{(\mu)}u^{(\nu)}\). Mithin ist
\[dF = 2\sum\limits_{\mu,\nu}u^{(\mu)}u^{(\nu)}dx^{\mu,\nu},\]
falls \(F = 0\) ist, und
\[d^2F = 4\sum\limits_{\mu,\nu}u^{(\mu)}du^{(\nu)}dx^{(\mu,\nu)},\text{\Sic{f305}}\]
falls auch \(dF = 0\) ist. Daher ist \(8G\Delta^2 = d^2F\) oder, weil \(F = dF = 0\) ist,
\[-288G\ldotp m^2(x, dx, \delta x)^2 = \begin{vmatrix} 12F & 3dF & 3\delta F \\ 3dF & d^2F & d\delta F \\ 3\delta F & \delta dF & \delta^2F \end{vmatrix}\]
und folglich
\[-288m^2G(x) = \left|\frac{\partial^2F}{\partial x^{(\mu)}\partial x^{(\nu)}}\right| \qquad (\mu, \nu = 1, 2, 3). \tag{11.}\]

Nach Formel \Go{de-q-F35-12-8}{(8.)} ist
\[(u, a_\varrho, a_\sigma, a_\tau)\sqrt{x_{\alpha\beta}}\Delta = \sum\limits_\lambda(a_\lambda, a_\varrho, a_\sigma, a_\tau)\sqrt{x_{\alpha\lambda}}d\sqrt{x_{\beta\lambda}}\]
und mithin auch, wenn \(z\) ein willkürlicher Punkt ist,
\[(\sum\limits_\lambda u^{(\nu)}z^{(\nu)})\sqrt{x_{\alpha\beta}}\Delta = \sum\limits_\lambda z_\lambda\sqrt{x_{\alpha\lambda}}d\sqrt{x_{\beta\lambda}}\text{\Sic{f306}}\]
oder
\[(\sum\limits_\nu u^{(\nu)}z^{(\nu)})(p_\alpha q_\beta - q_\alpha p_\beta)\Delta = \sum\limits_\lambda z_\lambda(p_\alpha q_\lambda - q_\alpha p_\lambda)(p_\beta dq_\lambda - q_\beta dp_\lambda),\]
weil
\[\sum\limits_\lambda z_\lambda g(p_\lambda, q_\lambda) = 0\]
ist, falls \(g\) eine beliebige quadratische Function ist (D. \Go{de-F32-s8}{§ 8}). Vertauscht man \(\alpha\) und \(\beta\) und zieht die neue Gleichung von der ursprünglichen ab, so erhält man
\[(\sum\limits_\nu u^{(\nu)}z^{(\nu)})\Delta = \sum\limits_\lambda z_\lambda q_\lambda dp_\lambda = -\sum\limits_\lambda z_\lambda p_\lambda dq_\lambda. \tag{12.}\]

Aus der Gleichung \Go{de-q-F35-12-7}{(7.)} folgt
\[-2f_{\alpha\beta\gamma\delta}G\Delta = u_{\beta\gamma\delta}dX_\alpha + u_{\alpha\delta\gamma}dX_\beta + u_{\alpha\beta\delta}dX_\gamma + u_{\alpha\gamma\beta}dX_\delta,\]
und mithin ist nach \Go{de-q-F35-5-9}{(9.)} \Go{de-F35-s5}{§ 5} und \Go{de-q-F35-11-10}{(10.)} \Go{de-F35-s11}{§ 11}
\[f_{\alpha\beta\gamma\delta}\sqrt{G}\Delta = |d(p_\lambda q_\lambda), p_\lambda^2, p_\lambda q_\lambda, q_\lambda^2| \qquad (\lambda = \alpha, \beta, \gamma, \delta). \tag{13.}\] \NFolio{F35}{178}Ferner ist identisch
\[\begin{gathered} (u, du, a_\alpha, a_\beta)(du, a_\alpha, a_\gamma, a_\delta) + (u, du, a_\alpha, a_\gamma)(du, a_\alpha, a_\delta, a_\beta) \\ + (u, du, a_\alpha, a_\delta)(du, a_\alpha, a_\beta, a_\gamma) = 0 \end{gathered}\]
und daher
\[x_{\alpha\beta}G_{\alpha\beta}d\sqrt{x_{\alpha\gamma}x_{\alpha\delta}x_{\gamma\delta}} + x_{\alpha\gamma}G_{\alpha\gamma}d\sqrt{x_{\alpha\delta}x_{\alpha\beta}x_{\delta\beta}} + x_{\alpha\delta}G_{\alpha\delta}d\sqrt{x_{\alpha\beta}x_{\alpha\gamma}x_{\beta\gamma}} = 0.\]
Ebenso zeigt man, dass auch
\[x_{\alpha\beta}G_{\alpha\beta}\sqrt{x_{\alpha\gamma}x_{\alpha\delta}x_{\gamma\delta}} + x_{\alpha\gamma}G_{\alpha\gamma}\sqrt{x_{\alpha\delta}x_{\alpha\beta}x_{\delta\beta}} + x_{\alpha\delta}G_{\alpha\delta}\sqrt{x_{\alpha\beta}x_{\alpha\gamma}x_{\beta\gamma}} = 0\]
oder einfacher
\[G_{\alpha\beta}\sqrt{x_{\alpha\beta}x_{\gamma\delta}} + G_{\alpha\gamma}\sqrt{x_{\alpha\gamma}x_{\delta\beta}} + G_{\alpha\delta}\sqrt{x_{\alpha\delta}x_{\beta\gamma}} = 0 \tag{14.}\]
ist. Mithin ist auch
\[\sqrt{x_{\alpha\gamma}x_{\alpha\delta}x_{\gamma\delta}}d\left(\frac{x_{\alpha\beta}G_{\alpha\beta}}{\sqrt{G}}\right) + \sqrt{x_{\alpha\delta}x_{\alpha\beta}x_{\delta\beta}}d\left(\frac{x_{\alpha\gamma}G_{\alpha\gamma}}{\sqrt{G}}\right) + \sqrt{x_{\alpha\beta}x_{\alpha\gamma}x_{\beta\gamma}}d\left(\frac{x_{\alpha\delta}G_{\alpha\delta}}{\sqrt{G}}\right) = 0,\]
also nach \Go{de-q-F35-5-9}{(9.)} \Go{de-F35-s5}{§ 5} und \Go{de-q-F35-12-6}{(6.)}
\[|p_\alpha^2d(q_\lambda^2) - q_\alpha^2d(p_\lambda^2), p_\lambda^2, p_\lambda q_\lambda, q_\lambda^2| = 0 \qquad (\lambda = \alpha, \beta, \gamma, \delta).\]
Da hier für \(\alpha\) auch \(\beta\), \(\gamma\), \(\delta\) gesetzt werden darf, so zerfällt diese Gleichung in die zwei Gleichungen
\[\left\{\begin{aligned} |d(p_\lambda^2), p_\lambda^2, p_\lambda q_\lambda, q_\lambda^2| &= 0, \\ |d(q_\lambda^2), p_\lambda^2, p_\lambda q_\lambda, q_\lambda^2| &= 0. \end{aligned}\right. \qquad (\lambda = \alpha, \beta, \gamma, \delta). \tag{15.}\]

\Head{\SecMark{F35-s13}{§ 13. Ueber eine Klasse von Covarianten vierten Grades}§ 13.}
\Head{Ueber eine Klasse von Covarianten vierten Grades.}
Nach Formel \Go{de-q-F35-12-5}{(5.)} oder \Go{de-q-F35-12-6}{(6.)} \Go{de-F35-s12}{§ 12} ist der Ausdruck
\[x_{01}x_{23}G_{01}G_{23} + x_{02}x_{31}G_{02}G_{31} + x_{03}x_{12}G_{03}G_{12}\]
durch \(F\) theilbar. Der Quotient \(\Phi(x)\) ist eine ganze Function vierten Grades von \(x\). Da \(G_{\alpha\beta}\) verschwindet, wenn \(x_{\alpha\gamma} = x_{\beta\gamma} = 0\) ist, so ist \(\Phi = 0\), wenn irgend zwei der sechs Functionen \(x_{\alpha\beta}\) \((\alpha,\penalty300  \beta = 0,\penalty300  1,\penalty300  2,\penalty300  3)\) verschwinden, mit Ausnahme von \(x_{01}\) und \(x_{23}\), \(x_{02}\) und \(x_{31}\), \(x_{03}\) und \(x_{12}\). Daher lässt sich diese Function auf die Form
\[\Phi = px_{02}x_{31}x_{03}x_{12} + qx_{03}x_{12}x_{01}x_{23} + rx_{01}x_{23}x_{02}x_{31}\]
bringen. Sei zur Abkürzung
\[f^2p_{01,23} = \prod\limits_\lambda{}_5^7 f_{014\lambda}f_{234\lambda}, \quad f^2p_{02,31} = \prod\limits_\lambda{}_5^7 f_{024\lambda}f_{314\lambda}, \quad f^2p_{03,12} = \prod\limits_\lambda{}_5^7 f_{034\lambda}f_{124\lambda}, \tag{1.}\] \NFolio{F35}{179}wo der Index 4 nur scheinbar bevorzugt ist. Setzt man dann \(x_{01} = x_{23} = 0\), so ist nach Formel \Go{de-q-F35-4-7}{(7.)} \Go{de-F35-s4}{§ 4}
\[\begin{aligned} G_{02} &= G_{13} = mf_{0123}p_{01,23}x_{03}x_{12}, \\ G_{03} &= G_{12} = mf_{0123}p_{01,23}x_{02}x_{13} \end{aligned}\]
und folglich
\[pF = m^2f_{0123}^2p_{01,23}^2(x_{02}x_{13} - x_{03}x_{12}),\]
also da
\[f_{0123}^2F = (x_{01}x_{23} + x_{02}x_{31} - x_{03}x_{12})^2 - 4x_{01}x_{23}x_{02}x_{31}\]
und \(x_{01} = 0\) ist,
\[p(x_{02}x_{13} - x_{03}x_{12}) = m^2f_{0123}^4p_{01,23}^2.\]
Aus der Gleichung
\[f_{0145}x\left(\begin{array}{cccc} 0 & 1 & 2 & 3 \\ 0 & 1 & 2 & 3 \end{array}\right) = f_{0123}x\left(\begin{array}{cccc} 0 & 1 & 4 & 5 \\ 0 & 1 & 2 & 3 \end{array}\right)\]
folgt, wenn \(x_{01} = x_{23} = 0\) ist,
\[f_{0145}(x_{02}x_{13} - x_{03}x_{12}) = f_{0123}(x_{04}x_{15} - x_{05}x_{14}).\]
Nun ist aber
\[\begin{aligned} x_{04}x_{15} - x_{05}x_{14} &= [04, 01, 23][15, 10, 23] - [05, 01, 23][14, 10, 23] \\ &= m^2f_{0123}^3f_{0145}p_{01,23} \end{aligned}\]
und folglich
\[x_{02}x_{13} - x_{03}x_{12} = m^2f_{0123}^4p_{01,23}.\]
Mithin ist \(p = p_{01,23}\) und daher
\[\left\{\begin{aligned} &(x_{01}x_{23}G_{01}G_{23} + x_{02}x_{31}G_{02}G_{31} + x_{03}x_{12}G_{03}G_{12}) \\ &= F(x)(p_{01,23}x_{02}x_{31}x_{03}x_{12} + p_{02,31}x_{03}x_{12}x_{01}x_{23} + p_{03,12}x_{01}x_{23}x_{02}x_{31}). \end{aligned}\right. \tag{2.}\]
Setzt man
\[T_{\alpha\alpha} = F, \quad T_{\alpha\beta} = -T_{\beta\alpha} = x_{\alpha\beta}G_{\alpha\beta},\]
so ist nach Gleichung \Go{de-q-F35-8-12}{(12.)} \Go{de-F35-s8}{§ 8} \(\sum\limits_\lambda T_{\alpha\lambda}z_\lambda = 0\), und folglich lassen sich (vgl. D. \Go{de-F32-s7}{§ 7}) die Grössen \(T_\alpha^{(\nu)}\) so bestimmen, dass \(T_{\alpha\beta} = \sum\limits_\nu{}_0^3 T_\alpha^{(\nu)}a_\beta^{(\nu)}\) wird. Aus der Gleichung \Go{de-q-F35-2-16}{(16.)} \Go{de-F35-s2}{§ 2} ergiebt sich daher \(\sum\limits_\lambda T_{\alpha\lambda}T_{\beta\lambda} = 0\) oder
\[\sum\limits_\lambda x_{\alpha\lambda}G_{\alpha\lambda}x_{\lambda\beta}G_{\lambda\beta} = e_{\alpha\beta}F^2. \tag{3.}\]
Die Grössen \(x_{\alpha\beta}G_{\alpha\beta}\) bilden also ein alternirendes orthogonales System, für welches die Summe der Quadrate der Elemente jeder Reihe gleich \(-F^2\) \NFolio{F35}{180}ist. Folglich ist
\[|x_{\alpha\beta}G_{\alpha\beta}| = |x_{\varkappa\lambda}G_{\varkappa\lambda}| \qquad (\alpha, \beta = 0, 1, 2, 3; \varkappa, \lambda = 4, 5, 6, 7),\]
also wenn man die Quadratwurzel auszieht:
\[\left\{\begin{aligned} &x_{01}x_{23}G_{01}G_{23} + x_{02}x_{31}G_{02}G_{31} + x_{03}x_{12}G_{03}G_{12} \\ = {}&x_{45}x_{67}G_{45}G_{67} + x_{46}x_{75}G_{46}G_{75} + x_{47}x_{56}G_{47}G_{56}. \end{aligned}\right. \tag{4.}\]
Den Beweis dafür, dass das Vorzeichen richtig bestimmt ist, will ich hier übergehen. Mithin ist auch
\[\Phi = p_{45,67}x_{46}x_{75}x_{47}x_{56} + p_{46,75}x_{47}x_{56}x_{45}x_{67} + p_{47,56}x_{45}x_{67}x_{46}x_{75},\]
wo
\[f^2p_{45,67} = \prod\limits_\lambda{}_1^3 f_{450\lambda}f_{670\lambda}\]
u. s. w. ist.

Die Curve vierter Ordnung \(\Phi = 0\) geht also nicht nur durch zwölf Schnittpunkte der sechs Geraden \(a_{\alpha\beta}\) \((\alpha,\penalty300  \beta = 0,\penalty300  1,\penalty300  2,\penalty300  3)\), sondern auch durch zwölf Schnittpunkte der sechs Geraden \(a_{\varkappa\lambda}\) \((\varkappa,\penalty300  \lambda = 4,\penalty300  5,\penalty300  6,\penalty300  7)\). Auszuschliessen sind von den bezeichneten Schnittpunkten die sechs Punkte\FA{q-F35-13-5}
\[(a_{01}, a_{23}), \quad (a_{02}, a_{31}), \quad (a_{03}, a_{12}), \quad (a_{45}, a_{67}), \quad (a_{46}, a_{75}), \quad (a_{47}, a_{56}). \tag{5.}\]
Dieselben liegen bekanntlich (\emph{Steiner} l. c. II.) auf einem Kegelschnitt.

Wie ich beiläufig bemerke, ergiebt sich dieser Satz unmittelbar aus der Gleichung \Go{de-q-F35-4-9}{(9.)} \Go{de-F35-s4}{§ 4}, sowie der analoge Satz, dass die sechs Punkte
\[(a_{0\lambda}, a_{1\lambda}) \qquad (\lambda = 2, 3, \ldots 7) \tag{6.}\]
auf einem Kegelschnitt liegen, aus der Gleichung \Go{de-q-F35-4-3}{(3.)} \Go{de-F35-s4}{§ 4}. Denn aus dieser Formel
\[\sum\limits_\lambda{}_2^7 \frac{x_{0\lambda}x_{1\lambda}y_{0\lambda}y_{1\lambda}}{f_{01\lambda}} = 0\]
folgt durch Polarenbildung
\[\sum\frac{(x_{0\lambda}\xi_{1\lambda} + x_{1\lambda}\xi_{0\lambda})(y_{0\lambda}\eta_{1\lambda} + y_{1\lambda}\eta_{0\lambda})}{f_{01\lambda}} = 0,\]
also, wenn man \(\xi = y\) und \(\eta = x\) setzt,
\[\sum\frac{(x_{0\lambda}y_{1\lambda} + x_{1\lambda}y_{0\lambda})^2}{f_{01\lambda}} = 0.\]
Aus dieser Gleichung und der ursprünglichen erhält man die Relation
\[\sum\limits_\lambda\frac{(x_{0\lambda}y_{1\lambda} - x_{1\lambda}y_{0\lambda})^2}{f_{01\lambda}} = 0,\]
welche den Beweis für die aufgestellte Behauptung enthält.

\NFolio{F35}{181}Aus der Identität
\[N(\sqrt{y+z} + \sqrt{z+x} + \sqrt{x+y}) = -4(yz + zx + xy)\]
ergiebt sich, dass die Curve \(\Phi = 0\) in den vier Schnittpunkten der beiden Linienpaare \(x_{01}x_{23} = 0\) und \(x_{02}x_{31} = 0\) von dem Kegelschnitt
\[\frac{x_{01}x_{23}}{p_{01,23}} + \frac{x_{02}x_{31}}{p_{02,31}} = 0\]
berührt wird. Ein gewisses System von Berührungskegelschnitten dieser Curve gehört also dem Kegelschnittnetze
\[px_{01}x_{23} + qx_{02}x_{31} + rx_{03}x_{12} = 0\]
an, und zwar berührt ein Kegelschnitt dieses Netzes die Curve, wenn
\[N(\sqrt{pp_{01,23}} + \sqrt{qp_{02,31}} + \sqrt{rp_{03,12}} = 0\text{\Sic{f307}}\]
ist. Die beiden Curven \(F = 0\) und \(\Phi = 0\) haben also die Covariante \(G_{0123}\) gemeinsam. Um eine solche Curve \(\Phi = 0\) zu erhalten, muss man die sechs Linienpaare \Go{de-q-F35-13-5}{(5.)} einer \emph{Steiner}schen Gruppe beliebig in zwei Systeme von drei Linienpaaren zerlegen. Demnach entsprechen jeder der 63 \emph{Steiner}schen Gruppen zehn Curven \(\Phi = 0\).

\Head{\SecMark{F35-s14}{§ 14. Die kubischen Polaren der Schnittpunkte der Doppeltangenten}§ 14.}
\Head{Die kubischen Polaren der Schnittpunkte der Doppeltangenten.}
Unter den Covarianten dritten Grades, die sich in einfacher Weise durch die Functionen \(G_\alpha\) ausdrücken lassen, befinden sich auch die kubischen Polaren der Schnittpunkte der Doppeltangenten. Aus der Gleichung \Go{de-q-F35-2-9}{(9.)} \Go{de-F35-s2}{§ 2} folgt
\[\begin{aligned} \frac{1}{2}f_{0123}^2\sum\limits_\nu\frac{\partial F}{\partial x^{(\nu)}}y^{(\nu)} = &-y_{01}x\left(\begin{array}{ccc} 1 & 2 & 3 \\ 0 & 2 & 3 \end{array}\right) + y_{02}x\left(\begin{array}{ccc} 1 & 2 & 3 \\ 0 & 1 & 3 \end{array}\right) - y_{03}x\left(\begin{array}{ccc} 1 & 2 & 3 \\ 0 & 1 & 2 \end{array}\right) \\ &-y_{23}x\left(\begin{array}{ccc} 0 & 1 & 3 \\ 0 & 1 & 2 \end{array}\right) + y_{13}x\left(\begin{array}{ccc} 0 & 2 & 3 \\ 0 & 1 & 2 \end{array}\right) - y_{12}x\left(\begin{array}{ccc} 0 & 2 & 3 \\ 0 & 1 & 3 \end{array}\right). \end{aligned}\]
Bezeichnet man die Functionaldeterminante \(\frac{\partial(P, Q, R)}{\partial(x', x'', x''')}\) kurz mit \([P,\penalty300  Q,\penalty300  R]\), so ergiebt sich daraus, indem man \(y_{02} = y_{13} = 0\) setzt, nach Gleichung \Go{de-q-F35-8-9}{(9.)} \Go{de-F35-s8}{§ 8}
\[-\frac{1}{2}f_{0123}^2[F, x_{02}, x_{13}] = \sum\limits_\lambda(f_{013\lambda}(f_{023\lambda}y_{21} + f_{012\lambda}y_{23})G_{0\lambda} + f_{123\lambda}(f_{023\lambda}y_{01} + f_{012\lambda}y_{03})G_{2\lambda}),\]
wo
\[y_{\alpha\beta} = [\alpha\beta, 02, 13]\] \NFolio{F35}{182}ist. Nun ist aber nach \Go{de-q-F35-3-1}{(1.)} \Go{de-F35-s3}{§ 3}
\[\begin{aligned} f_{023\lambda}y_{21} + f_{012\lambda}y_{23} &= f_{0123}y_{2\lambda} + f_{123\lambda}y_{20}, \\ f_{023\lambda}y_{01} + f_{012\lambda}y_{03} &= f_{0123}y_{0\lambda} + f_{013\lambda}y_{02}, \end{aligned}\]
also weil \(y_{02} = 0\) ist,
\[-\frac{1}{2}f_{0123}[F, x_{02}, x_{13}] = \sum\limits_\lambda{}_4^7(f_{013\lambda}y_{2\lambda}G_{0\lambda} - f_{213\lambda}y_{0\lambda}G_{2\lambda}).\]
Hier ist z. B.
\[\begin{aligned} y_{04} &= [04, 02, 13] = -\frac{m}{f}f_{1302}f_{1304}f_{0425}f_{0426}f_{0427}, \\ y_{24} &= [24, 20, 13] = -\frac{m}{f}f_{1320}f_{1324}f_{2405}f_{2406}f_{2407}. \end{aligned}\]
In der Summe für \(\frac{f}{2m}[F,\penalty300  x_{02},\penalty300  x_{13}]\) ist daher das dem Index \(\lambda = 4\) entsprechende Glied gleich
\[f_{0134}f_{2134}f_{0245}f_{0246}f_{0247}(G_{04} - G_{24}).\]
Nun ist aber nach Formel \Go{de-q-F35-8-9}{(9.)} \Go{de-F35-s8}{§ 8}
\[\sum\limits_\lambda f_{02\lambda\alpha}f_{02\lambda\beta}(G_{0\lambda} - G_{2\lambda}) = 0\]
und folglich auch
\[\begin{aligned} \sum\limits_\lambda(&f_{0135}f_{2135}f_{0254}f_{02\lambda6}f_{02\lambda7} + f_{0136}f_{2136}f_{0264}f_{02\lambda7}f_{02\lambda5} \\ &+ f_{0137}f_{2137}f_{0274}f_{02\lambda5}f_{02\lambda6})(G_{0\lambda} - G_{2\lambda}) = 0. \end{aligned}\]
In dieser Summe haben die den Indices \(\lambda = 5,\penalty300  6,\penalty300  7\) entsprechenden Glieder dieselben Coefficienten, wie in der obigen Summe. Dasselbe gilt von dem Coefficienten von \(G_{04} - G_{24}\), der gleich
\[-f_{0245}f_{0246}f_{0247}(f_{0135}f_{2135} + f_{0136}f_{2136} + f_{0137}f_{2137}) = f_{0134}f_{2134}f_{0245}f_{0246}f_{0247}\]
ist. Dagegen hat \(G_{01} - G_{21}\) den Coefficienten
\[f_{0135}f_{2135}f_{0254}f_{0216}f_{0217} + f_{0136}f_{2136}f_{0264}f_{0217}f_{0215} + f_{0137}f_{2137}f_{0274}f_{0215}f_{0216} = -ff_{0123},\]
wie man erkennt, indem man in der Formel
\[f_{3012}f_{4012}x_{43} = f_{6012}f_{7012}x_{67} + f_{7012}f_{5012}x_{75} + f_{5012}f_{6012}x_{56}\]
\(x_{40} = x_{42} = 0\) setzt. Durch Vertauschung von 0 und 3 ergiebt sich ebenso, dass der Coefficient von \(G_{03} - G_{23}\) gleich \(+ff_{0123}\) ist. Mithin ist
\[[F, x_{\alpha\gamma}, x_{\beta\delta}] = 2mf_{\alpha\beta\gamma\delta}(G_{\alpha\beta} + G_{\beta\gamma} + G_{\gamma\delta} + G_{\delta\alpha}). \tag{1.}\]
Ersetzt man \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) durch 0 4 1 5 oder 0 1 4 5 oder 0 1 2 4, so ergeben sich daraus durch die oben entwickelte Uebertragungsmethode Formeln \NFolio{F35}{183}von der Gestalt
\[[F, x_{02}, x_{13}] = -\frac{2m}{f}f_{4567}f_{0245}f_{0256}f_{0267}f_{0274}\left(\frac{G_{0245}}{f_{0245}} + \frac{G_{0256}}{f_{0256}} + \frac{G_{0267}}{f_{0267}} + \frac{G_{0274}}{f_{0274}}\right), \tag{2.}\]
\[[F, x_{02}, x_{13}] = \frac{2mf_{0123}f_{02\alpha\beta}f_{13\alpha\beta}}{f_{03\alpha\beta}f_{12\alpha\beta}}\left(G_{01} + G_{23} + \frac{G_{02\alpha\beta}}{f_{02\alpha\beta}} - \frac{G_{13\alpha\beta}}{f_{13\alpha\beta}}\right), \tag{3.}\]
\[[F, x_{01}, x_{02}] = -\frac{2mf_{012\alpha}f_{012\beta}}{f_{12\alpha\beta}}\left(\frac{G_{012\alpha}}{f_{012\alpha}} - \frac{G_{012\beta}}{f_{012\beta}} - G_{0\alpha} + G_{0\beta}\right). \tag{4.}\]
Sind zwei beliebige Doppeltangenten gegeben, so giebt es eine ganz bestimmte \emph{Steiner}sche Gruppe, in welcher sie als conjugirte Geraden auftreten. Ausserdem aber giebt es zehn \emph{Steiner}sche Gruppen, in welchen sie als nicht conjugirte Geraden vorkommen. Irgend eine dieser zehn Gruppen ist mit nur einer andern syzygetisch, mit den acht übrigen aber azygetisch. Sind \([a]\) und \([a']\) syzygetisch und ebenso \([b]\) und \([b']\), so geht die kubische Polare des Schnittpunktes der beiden Doppeltangenten durch die Schnittpunkte von \(G_{a,b} = 0\) und \(G_{a',b'} = 0\) (und von \(G_{a,b'} = 0\) und \(G_{a',b} = 0\)), im Ganzen also durch die Schnittpunkte von 20 Mal zwei Curven. Unter diesen Schnittpunkten befinden sich jedes Mal die vier Berührungspunkte der beiden gegebenen Doppeltangenten.

Zürich, Juni 1887.

\selectlanguage{german}\frenchspacing
\UnitStart{F102}{1}{1888b. Das Verschwinden der geraden Thetafunctionen}{1}
\Source{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften und der Georg-Augusts-Universität zu Göttingen}, 1888, pp.~67–74}
\NFolio{F102}{67}\ChapTitle{\Sperr{Ueber das Verschwinden der geraden Thetafunctionen.}}
\Center{Von}
\Center{\textbf{G. Frobenius.}}
\Center{(Vorgelegt von F. \Sperr{Klein}.)}
Sind \(x\) und \(y\) zwei willkürliche Punkte einer \Sperr{Riemann}'schen Fläche, so verschwindet der Ausdruck\NFolio{F102}{68}
\[\vartheta_k \left( \int_x^y dw \right)\]
als Function des Punktes \(y\), falls er nicht identisch Null ist, an \(p\) Stellen. Zur Abkürzung ist hier \(\vartheta(u)\) für \(\vartheta(u_1,\penalty300  u_2,\penalty300  \ldots u_p)\) geschrieben, also mit \(u\) das System der \(p\) Variabeln \(u_1,\penalty300  u_2,\penalty300  \ldots u_p\) bezeichnet, und analog mit \(dw\) das System der \(p\) Differentiale erster Gattung \(dw_1, dw_2 \ldots dw_p\). Ist \(k\) eine ungerade Charakteristik, so ist \(y = x\) einer der Nullpunkte, und die \(p - 1\) übrigen sind von \(x\) unabhängig. An diesen \(p - 1\) Stellen verschwindet eine bestimmte Wurzelfunction erster Ordnung \(\sqrt{\varphi_k}\), welche der Function \(\vartheta_k(u)\) entspricht. Ist \(k\) aber eine gerade Charakteristik, so hängen jene \(p\) Punkte \(y_1,\penalty300  y_2,\penalty300  \ldots y_p\) sämmtlich von \(x\) ab. Zu ihrer Ermittlung haben \Sperr{Clebsch} und \Sperr{Gordan} (Theorie der Abel'schen Functionen S. 197; vgl. auch Weber, Crelle's Journ. Bd. 70, S. 328; Fuchs, ebenda Bd. 73, S. 311) die folgende Regel angegeben: Man bilde eine rationale (d. h. auf der betrachteten Riemann'schen Fläche eindeutige algebraische) Function \(K\) vom Grade \(2p\), welche an der Stelle \(x\) von der zweiten Ordnung unendlich wird und außerdem von der ersten Ordnung an \(2p - 2\) Stellen, die ein Punktsystem (Polygon) erster Gattung bilden (durch eine Gleichung \(\varphi = 0\) verknüpft sind), und deren \(2p\) Nullpunkte paarweise zusammenfallen. Jeder geraden Charakteristik \(k\), für welche \(\vartheta_k(0)\) von Null verschieden ist, entspricht eine solche Function \(K\). Ihre \(p\) Nullpunkte sind die gesuchten Punkte \(y_1, y_2 \ldots y_p\).

Um die Function \(K\) in invarianter Form zu erhalten und die Beziehung zwischen \(k\) und \(K\) näher zu bestimmen, hat Herr \Sperr{Nöther} (Math. Ann. Bd. 17, S. 280) diese Regel auf folgende Form gebracht: Sei \(\varphi_0\) irgend eine Function \(\varphi\), die im Punkte \(x\) von der zweiten Ordnung verschwindet, und seien \(x_1,\penalty300  x_2,\penalty300  \ldots x_{2p-4}\) ihre übrigen Nullpunkte. Ist dann \(\sqrt{\Phi}\) eine Wurzelfunction dritter Ordnung mit der Charakteristik \(k\), die in \(x,\penalty300  x_1,\penalty300  \ldots x_{2p-4}\) verschwindet, so ist \(\Phi = \varphi\Psi\)\Sic{f747}, wo \(\Psi\) eine Function zweiten Grades von \(\varphi_1,\penalty300  \varphi_2,\penalty300  \ldots \varphi_p\) ist, welche in \(x_1, \ldots x_{2p-4}\) von der ersten Ordnung verschwindet und in den gesuchten Punkten \(y_1, y_2 \ldots y_p\) von der zweiten.

Diese Regeln zeigen, wie \(y_1, y_2 \ldots y_p\) durch \(x\) bestimmt sind, charakterisiren aber nicht die gegenseitige Abhängigkeit dieser \(p\) Punkte von einander. Diese Abhängigkeit, auf die ich durch Untersuchungen über die Thetafunctionen dreier Variabeln aufmerksam wurde, will ich hier darlegen.

Die Wurzelfunctionen dritter Ordnung mit einer bestimmten Charakteristik \(k\) bilden eine (lineare) Schaar von der Dimension \NFolio{F102}{69}\(2p - 2\) (Nöther, l. c. S. 276). Mithin kann man eine derartige Function \(\sqrt{\Phi}\) bilden, die an \(2p - 3\) vorgeschriebenen Stellen verschwindet. Bilden diese \(2p - 3\) Punkte ein (unvollständiges) Polygon erster Gattung, so bestimmen sie \(\sqrt{\Phi}\) eindeutig, vorausgesetzt daß \(\vartheta_k(0)\) von Null verschieden ist. Denn wären \(\sqrt{\Phi'}\) und \(\sqrt{\Phi''}\) zwei derartige Functionen, so wäre auch \(\sqrt{\Phi} = a' \sqrt{\Phi'} + a'' \sqrt{\Phi''}\) eine solche, und man könnte die Constanten \(a'\) und \(a''\) so wählen, daß \(\sqrt{\Phi}\) auch in dem Punkte verschwände, welcher die gegebenen \(2p - 3\) Punkte zu einem vollständigen Polygon erster Gattung ergänzt. Unter der gemachten Annahme kann aber eine Function \(\sqrt{\Phi}\) nicht in allen \(2p - 2\) Nullpunkten einer Function \(\varphi\) verschwinden. Denn sonst wäre \(\sqrt{\Phi} : \varphi = \sqrt{\varphi_k}\) eine Wurzelfunction erster Ordnung mit der Charakteristik \(k\). Eine solche giebt es aber nur, wenn \(\vartheta_k(0) = 0\) ist (Weber, Math. Ann. Bd. 13, S. 35).

Alle Wurzelfunctionen dritter Ordnung mit der Charakteristik \(k\), die in \(q\) gegebenen Punkten \(y_1,\penalty300  y_2,\penalty300  \ldots y_q\) verschwinden, bilden eine Schaar, deren Dimension \(r \geq 2p - 2 - q\) ist. Sei \(\sqrt{\Phi'}\) eine bestimmte dieser Functionen und \(\sqrt{\Phi}\) die allgemeinste. Da eine Wurzelfunction dritter Ordnung an \(3p - 3\) Stellen verschwindet, so ist \(\sqrt{\frac{\Phi}{\Phi'}}\) eine rationale Function, deren Grad \(n \leq 3p - 3 - q\) ist. Ist dieselbe eine Function zweiter Gattung, so kann sie nach dem \Sperr{Riemann-Roch}'schen Satze höchstens \(n - p + 1 \leq 2p - 2 - q\) willkürliche Constanten enthalten. Ist also die Dimension der betrachteten Schaar \(r > 2p - 2 - q\), so muß \(\sqrt{\frac{\Phi}{\Phi'}}\) eine Function erster Gattung \(\frac{\varphi}{\varphi'}\) sein. Da eine Function \(\varphi\) überhaupt nicht mehr als \(p\) willkürliche Constanten enthalten kann, so muß daher, wenn \(q < p - 1\) ist, immer \(r = 2p - 2 - q\) sein. Aber auch wenn \(q = p - 1\) ist, kann \(\sqrt{\Phi}\) nicht \(p\) willkürliche Constanten enthalten. Denn sonst könnte man den \(p\) Constanten in \(\varphi\) solche Werthe ertheilen, daß \(\varphi\) und \(\varphi'\) keinen Nullpunkt gemeinsam hätten. Dann würde aber \(\sqrt{\Phi} = \frac{\varphi}{\varphi'} \sqrt{\Phi'}\) in allen \(2p - 2\) Nullpunkten von \(\varphi\) verschwinden, was nicht möglich ist. Wenn aber \(q = p\) ist, so kann, wie ich jetzt zeigen will, \(r > p - 2\), nämlich \(r = p - 1\) sein. Solche \(p\) Punkte kann man auf folgendem Wege erhalten:

Ein gegebener Punkt \(x\) kann auf unzählig viele Arten durch \(2p - 3\) Punkte zu einem vollständigen Polygon erster Gattung ergänzt werden. Ist \(x_1,\penalty300  x_2,\penalty300  \ldots x_{2p-3}\) ein System solcher Punkte, so giebt es eine völlig bestimmte Wurzelfunction dritter Ordnung mit der Charakteristik \(k\), die an diesen Stellen verschwindet. Ist \NFolio{F102}{70}\(x'_1,\penalty300  x'_2,\penalty300  \ldots x'_{2p-3}\) ein zweites derartiges Punktsystem, so giebt es eine Function erster Gattung \(\frac{\varphi'}{\varphi}\), die in den Punkten \(x'_1, \ldots x'_{2p-3}\) verschwindet und in \(x_1, \ldots x_{2p-3}\) unendlich wird. Dann ist \(\frac{\varphi'}{\varphi} \sqrt{\Phi} = \sqrt{\Phi'}\) eine Wurzelfunction dritter Ordnung mit der Charakteristik \(k\), welche in den Punkten \(x'_1, \ldots x'_{2p-3}\) verschwindet und durch diese Bedingungen vollständig bestimmt ist. Da eine Wurzelfunction dritter Ordnung an \(3p - 3\) Stellen verschwindet, so hat jede der beiden Functionen \(\sqrt{\Phi}\) und \(\sqrt{\Phi'}\) außer den \(2p - 3\) bekannten Nullpunkten noch \(p\) andere. Der Gleichung \(\sqrt{\frac{\Phi}{\Phi'}} = \frac{\varphi}{\varphi'}\) zufolge sind aber diese beiden Systeme von \(p\) Punkten identisch. Diese \(p\) Punkte \(y_1,\penalty300  y_2,\penalty300  \ldots y_p\) sind also nur von \(x\) (und \(k\)) abhängig, aber nicht von der Wahl der in \(x\) verschwindenden Function \(\varphi\). Da es \(p\) linear unabhängige Functionen \(\varphi\) giebt, und diese keinen Nullpunkt gemeinsam haben, so enthält die allgemeinste Function \(\varphi\), die an irgend einer gegebenen Stelle \(x\) verschwindet, \(p - 1\) willkürliche Constanten. Folglich bilden die Functionen \(\sqrt{\Phi} = \frac{\varphi}{\varphi'} \sqrt{\Phi'}\), die alle in den \(p\) Punkten \(y_1, \ldots y_p\) verschwinden, eine Schaar von der Dimension \(p - 1\).

Sind umgekehrt \(y_1,\penalty300  y_2,\penalty300  \ldots y_p\) irgend \(p\) Punkte, für welche \(r = p - 1\) ist, ist \(\sqrt{\Phi'}\) eine bestimmte Wurzelfunction dritter Ordnung, welche in diesen Punkten verschwindet, und \(\sqrt{\Phi}\) die allgemeinste derartige Function mit \(p - 1\) willkürlichen Constanten, so ist, wie oben gezeigt, \(\sqrt{\frac{\Phi}{\Phi'}} = \frac{\varphi}{\varphi'}\) eine Function erster Gattung. Der Grad derselben ist nicht größer als \(2p - 3\), und falls man den hyperelliptischen Fall ausnimmt, auch nicht kleiner, so lange die \(p - 1\) in \(\sqrt{\Phi}\) eingehenden Constanten willkürlich sind. Denn sonst würde \(\varphi\) weniger als \(p - 1\) willkürliche Constanten enthalten. Daher haben \(\varphi\) und \(\varphi'\) einen und nur einen Nullpunkt \(x\) gemeinsam, und mithin werden durch die obige Construction alle Systeme von \(p\) Punkten \(y_1, \ldots y_p\) gefunden, für welche \(r = p - 1\) ist. Außerdem zeigt sich, daß alle jene Functionen \(\sqrt{\Phi}\) außer \(y_1, \ldots y_p\) einen weiteren Nullpunkt nicht gemeinsam haben.

Für den hyperelliptischen Fall wird die zur Bestimmung des Punktes \(x\) gegebene Regel illusorisch, kann aber leicht durch eine andere ersetzt werden. Durch jeden Nullpunkt einer Function \(\varphi\) ist in diesem Falle ein zweiter Nullpunkt mitbestimmt. Zwei solche Stellen, deren jede durch die andere eindeutig bestimmt ist, will ich conjugirte Stellen nennen. Daher haben \(\varphi\) und \(\varphi'\) außer dem \NFolio{F102}{71}Nullpunkte \(x\) auch noch den conjugirten Nullpunkt \(y_0\), und nur diesen gemeinsam. Da \(\sqrt{\Phi}\) für alle Nullpunkte von \(\varphi\) mit Ausnahme von \(x\) verschwindet, so haben folglich alle Functionen \(\sqrt{\Phi}\) außer \(y_1, \ldots y_p\) noch einen weitern Nullpunkt \(y_0\), und nur diesen, gemeinsam. Zu diesem Punkte ist der gesuchte Punkt \(x\) der conjugirte.

Da es nicht möglich ist, \(q < p\) Punkte \(y_1, \ldots y_q\) so zu bestimmen, daß \(r > 2p - 2 - q\) wird, so kann man die \(p\) Punkte \(y_1, \ldots y_p\) auch dadurch charakterisiren, daß jede Wurzelfunction dritter Ordnung, die in \(p - 1\) derselben verschwindet, auch in dem \(p\)ten verschwinden muß. Nachdem ich gezeigt habe, wie man zu \(p\) in solcher Art von einander abhängigen Punkten einen bestimmten Punkt \(x\), und umgekehrt zu einem beliebig gegebenen Punkte \(x\) solche \(p\) Punkte \(y_1, \ldots y_p\) bestimmen kann, will ich jetzt darthun, daß diese \(p\) Punkte die Nullpunkte der Function \(\vartheta_k(\int_x^y dw)\) des veränderlichen Punktes \(y\) sind.

Will man den Eingangs erwähnten Satz von \Sperr{Clebsch} und \Sperr{Gordan} benutzen, so genügt zum Beweise die Bemerkung, daß, wenn \(\varphi\) und \(\sqrt{\Phi}\) die oben definirten Functionen sind, \(K = \frac{\Phi}{\varphi^3}\) und allgemeiner \(K = \frac{\Phi}{\varphi^2 \varphi'}\) eine rationale Function \((2p)\)ten Grades ist, die in den Punkten \(y_1, \ldots y_p\) von der zweiten Ordnung verschwindet, in \(x\) von der zweiten Ordnung unendlich wird, und außerdem an \(2p - 2\) Stellen, die durch die Gleichung \(\varphi = 0\) (oder \(\varphi' = 0\)) verknüpft sind. Um also \(K\) zu finden, muß man zunächst die allgemeinste Wurzelfunction dritter Ordnung \(\sqrt{\Phi}\) mit der Charakteristik \(k\) bestimmen, die man als ganze Function dritten Grades von Wurzelfunctionen erster Ordnung darstellen kann. Dann muß man eine beliebige Function \(\varphi\) nehmen, die an der Stelle \(x\) verschwindet, und die \(2p - 2\) willkürlichen Constanten in \(\sqrt{\Phi}\) so bestimmen, daß diese Function in den \(2p - 3\) übrigen Nullpunkten von \(\varphi\) verschwindet. Da die Verhältnisse der Coefficienten der so erhaltenen Function \(\sqrt{\Phi}\) symmetrische Functionen jener \(2p - 3\) Wurzeln von \(\varphi = 0\) sind, so erfordert die Bestimmung von \(K\), falls die Wurzelfunctionen erster Ordnung bekannt sind, nur noch rationale Operationen (vgl. \Sperr{Clebsch} und \Sperr{Gordan}, l. c. S. 266).

Man kann aber die Nullpunkte der gegebenen Thetafunction auch leicht direct bestimmen, indem man sich der merkwürdigen Formel bedient, welche für den Fall \(p = 3\) Herr \Sperr{Weber} (Theorie der Abelschen Functionen vom Geschlecht 3; § 24) und allgemein Herr \Sperr{Nöther} (Math. Ann. Bd. 28) entwickelt hat. Sei \(x_0,\penalty300  x_1,\penalty300  \ldots x_{2p-3}\) irgend ein vollständiges Punktsystem erster Gattung \NFolio{F102}{72}und seien \(y_0,\penalty300  y_1,\penalty300  \ldots y_{2p-3}\) \(2p - 2\) ganz beliebige Punkte. Seien \(\sqrt{\Phi_0},\penalty300  \sqrt{\Phi_1},\penalty300  \ldots \sqrt{\Phi_{2p-3}}\) \(2p - 2\) linear unabhängige Wurzelfunctionen dritter Ordnung mit der Charakteristik \(k\), und sei \(\sqrt{\Phi_{\alpha\beta}}\) der Werth von \(\sqrt{\Phi_\alpha}\) im Punkte \(y_\beta\). Ist dann die Determinante \((2p - 2)\)ten Grades \(|\sqrt{\Phi_{\alpha\beta}}| = \chi_k\), und
\[u = \sum\limits_{\alpha}{}_{0}^{2p-3} \int_{x_\alpha}^{y_\alpha} dw,\]
so ist
\[\frac{\vartheta_k(u)}{\vartheta_{k'}(u)} = A \frac{\chi_k}{\chi_{k'}},\]
wo \(A\) eine Constante ist. Wird das Polygon \(x,\penalty300  x_1,\penalty300  \ldots x_{2p-3}\) durch irgend ein aequivalentes ersetzt, so ändert sich das Argument \(u\) nur um eine Periode. Bilden also die Punkte \(y_1,\penalty300  y_2,\penalty300  \ldots y_{2p-3}\) ein (unvollständiges) Polygon erster Gattung, so kann man \(x_1,\penalty300  x_2,\penalty300  \ldots x_{2p-3}\) mit ihnen zusammenfallen lassen. Dann wird \(u = \int_x^y dw\), und die obige Formel zeigt, daß die \(p\) Nullpunkte von \(\vartheta_k(u)\) die \(p\) von \(x_1, \ldots x_{2p-3}\) verschiedenen Nullpunkte von \(\chi_k\) sind. Hier ist \(x_1, \ldots x_{2p-3}\) irgend ein Polygon erster Gattung, das durch den gegebenen Punkt \(x\) zu einem vollständigen ergänzt wird, und \(\chi_k\) diejenige Wurzelfunction dritter Ordnung mit der Charakteristik \(k\), welche in diesen \(2p - 3\) Punkten verschwindet.

In besonders eleganter Weise läßt sich das erhaltene Resultat für den Fall \(p = 3\) geometrisch deuten. Betrachtet man drei linear unabhängige Functionen \(\varphi\) als die homogenen Coordinaten eines Punktes in einer Ebene, so liegt derselbe auf einer bestimmten Curve vierter Ordnung \(F\). Die vier Schnittpunkte von \(F\) mit einer Geraden bilden ein Punktsystem erster Gattung. Die sechs Nullpunkte einer Wurzelfunction dritter Ordnung sind die Berührungspunkte von \(F\) mit einer Berührungscurve dritter Ordnung. Eine solche ist durch ihre Charakteristik \(k\) und durch drei Punkte von \(F\) im allgemeinen völlig bestimmt. Es giebt aber gewisse Lagen dieser drei Punkte, durch welche unendlich viele Berührungscurven dritter Ordnung mit der Charakteristik \(k\) gehen. Wenn dies der Fall ist, so liegen die drei andern Berührungspunkte auf einer geraden Linie, die durch einen festen Punkt \(x\) der Curve \(F\) geht. Zieht man umgekehrt durch einen beliebig gegebenen Punkt \(x\) von \(F\) eine Gerade, so bestimmen die drei Punkte, in denen sie \(F\) weiter trifft, eine Berührungscurve dritter Ordnung, welche \(F\) außerdem in drei Punkten berührt. Diese sind von der Wahl der Geraden unabhängig und nur durch \(x\) (und \(k\)) bestimmt. Diese Sätze hat schon Herr \Sperr{Weber} entwickelt (l. c. S. 123), aber ihre \NFolio{F102}{73}Bedeutung für die Untersuchung der Nullpunkte der Function \(\vartheta_k\) nicht erwähnt.

Betrachtet man nun die Werthe von vier linear unabhängigen Wurzelfunctionen dritter Ordnung mit der geraden Charakteristik \(k\) als die homogenen Coordinaten eines Punktes im Raume, so liegt derselbe auf einer Raumcurve sechster Ordnung \(G\), deren Punkte den Punkten von \(F\) eindeutig entsprechen (\Sperr{Hesse}, Crelle's Journ. Bd. 49). Jeder der 36 geraden Charakteristiken \(k\) entspricht eine solche Curve \(G\), die von den Spitzen aller Kegel zweiter Ordnung gebildet wird, welche durch gewisse acht Punkte gehen. Alle quadratischen Flächen durch diese acht Punkte bilden ein Netz, je zwei derselben bestimmen einen in dem Netz enthaltenen Büschel. In einem solchen giebt es vier Kegel, deren Spitzen das gemeinsame Quadrupel aller Flächen des Büschels bilden. Solchen vier Kegelspitzen entsprechen auf \(F\) vier Punkte, die in einer Geraden liegen. Den sechs Punkten, in denen die Quadrupelcurve \(G\) von einer beliebigen Ebene geschnitten wird, entsprechen auf \(F\) die Berührungspunkte einer bestimmten Berührungscurve dritter Ordnung mit der Charakteristik \(k\). Diese Ebene ist, ebenso wie die Berührungscurve durch drei ihrer Schnittpunkte bestimmt. Eine Ausnahme davon kann nur eintreten, wenn die drei Punkte von \(G\) in einer Geraden liegen. Den Schnittpunkten von \(G\) mit einer dreifachen Secante \(Y\) entsprechen also auf \(F\) drei Punkte \(y_1,\penalty300  y_2,\penalty300  y_3\), durch die unendlich viele Berührungscurven dritter Ordnung gehen. Da die drei andern Berührungspunkte einer solchen auf einer Geraden liegen, die durch einen festen Punkt \(x\) geht, so schneidet jede durch \(Y\) gehende Ebene die Curve \(G\) noch in drei Punkten eines Quadrupels \(P_1,\penalty300  P_2,\penalty300  P_3\), dessen vierter Punkt \(P\) fest ist. In Bezug auf jede quadratische Fläche, für welche diese vier Punkte ein Quadrupel bilden, ist aber die Ebene \(P_1 P_2 P_3\) die Polarebene von \(P\). In der Geraden \(Y\) schneiden sich also die Polarebenen von \(P\) in Bezug auf alle Flächen des Netzes. Ist \(P\) ein beliebiger Punkt des Raumes, so schneiden sich seine Polarebenen in Bezug auf alle Flächen des Netzes in einem Punkte. Es giebt aber auch Punkte, deren Polarebenen sich in einer Geraden schneiden, und der Ort derselben ist die Quadrupelcurve. Jede solche Gerade ist, wie oben gezeigt, eine dreifache Secante von \(G\) (\Sperr{Geiser}, Crelle's Journ. Bd. 69, S. 205; \Sperr{Sturm} ebenda Bd. 70, S. 232). Wir erhalten also das einfache Ergebniß: Den drei Stellen, an denen eine gerade Thetafunction dreier Variabeln \(\vartheta_k(\int_x^y dw)\) verschwindet, correspondiren auf der Quadrupelcurve \(G\), die ihrer Charakteristik \(k\) entspricht, drei Punkte, die in einer \NFolio{F102}{74}Geraden liegen. In derselben schneiden sich die Polarebenen eines bestimmten Punktes \(P\) von \(G\) in Bezug auf alle quadratischen Flächen des zugehörigen Netzes, und diesem Punkte \(P\) entspricht die untere Grenze \(x\) der in die Thetafunction eingesetzten Integrale.

\selectlanguage{german}\frenchspacing
\UnitStart{F36}{1}{1889. Die Jacobischen Functionen dreier Variabeln}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 105 (1889), pp.~35–100}
\NFolio{F36}{35}\ChapTitle{Ueber die \emph{Jacobi}schen Functionen dreier Variabeln.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
In der Abhandlung \emph{Ueber das Verschwinden der Theta-Functionen} entwickelt \emph{Riemann} (\Go{de-F36-s4}{§ 4}, \Go{de-q-F36-4-5}{(5.)}) die Relation
\[\frac{\vartheta(u_\nu - \alpha_\nu + r_\nu)\vartheta(\alpha_\nu - u_\nu + r_\nu)}{\vartheta(u_\nu - \alpha_\nu + t_\nu)\vartheta(\alpha_\nu - u_\nu + t_\nu)} = \frac{\sum D_\mu\vartheta(r_\nu)\varphi_\mu(s, z)}{\sum D_\mu\vartheta(t_\nu)\varphi_\mu(s, z)} \cdot \frac{\sum D_\mu\vartheta(r_\nu)\varphi_\mu(\sigma, \zeta)}{\sum D_\mu\vartheta(t_\nu)\varphi_\mu(\sigma, \zeta)}.\]
wo sich \(\mu\) von 1 bis \(p\) bewegt, und \(D_\mu\vartheta(v_\nu)\) die (von \emph{Riemann} mit \(\vartheta'_\mu(v_\nu)\) bezeichnete) Ableitung von \(\vartheta(v_\nu)\) nach \(v_\mu\) ist. Die Grössen \(v_\nu = r_\nu\) und \(v_\nu = t_\nu\) sind irgend zwei Werthsysteme, für welche \(\vartheta(v_\nu) = 0\) ist. Man kann dafür folglich zwei halbe Perioden mit ungerader Charakteristik wählen. Statt \(\vartheta(v_\nu)\) schreibe ich noch einfacher \(\vartheta(v)\), indem ich symbolisch mit \(v\) das System der \(p\) Variabeln \(v_1\), \(v_2\), \(\ldots\) \(v_p\) bezeichne. Die ungeraden Thetafunctionen, welche durch Vermehrung von \(v\) um die halben Perioden \(r\) und \(t\) und Hinzufügung eines passenden Exponentialfactors aus \(\vartheta(v)\) hervorgehen, seien \(\vartheta_\alpha(v)\) und \(\vartheta_\beta(v)\), die beiden willkürlichen Punkte der \emph{Riemann}schen Fläche, welche oben mit \(\sigma\), \(\zeta\) und \(s\), \(z\) bezeichnet sind, will ich kurz \(x\) und \(y\) nennen, die Differentiale erster Gattung seien \(dw^{(1)}\), \(\ldots\) \(dw^{(p)}\), so dass \(u_\nu - \alpha_\nu = \int\limits_x^y dw^{(\nu)}\) ist. In der Entwicklung von \(\vartheta_\alpha(v)\) nach Potenzen von \(v_1\), \(\ldots\) \(v_p\) seien die Glieder der ersten Dimension \(\sum\limits_\nu a_\alpha^{(\nu)}v_\nu\). Für den Punkt \(x\) sei
\[dw^{(1)} : \ldots : dw^{(p)} = x^{(1)} : \ldots : x^{(p)},\]
für den Punkt \(y\) sei
\[dw^{(1)} : \ldots : dw^{(p)} = y^{(1)} : \ldots : y^{(p)}.\]
Unter Anwendung dieser abgeänderten Bezeichnung lautet dann die angegebene Formel für den betrachteten Fall (vgl. \emph{Riemann}s Vorlesung \emph{Zur Theorie der Abelschen Functionen für den Fall \(p = 3\)}, Werke S. 457; \emph{Weber}, \NFolio{F36}{36}Theorie der \emph{Abel}schen Functionen vom Geschlecht 3., \Go{de-F36-s13}{§ 13})\FA{q-F36-0-1}
\[\left(\frac{\vartheta_\alpha\left(\int\limits_x^y dw\right)}{\vartheta_\beta\left(\int\limits_x^y dw\right)}\right)^2 = \frac{(\sum\limits_\mu a_\alpha^{(\mu)}x^{(\mu)})(\sum\limits_\mu a_\alpha^{(\mu)}y^{(\mu)})}{(\sum\limits_\mu a_\beta^{(\mu)}x^{(\mu)})(\sum\limits_\mu a_\beta^{(\mu)}y^{(\mu)})}. \tag{1.}\]
Folglich ist der durch die Gleichung
\[Z\left(\vartheta_\alpha\left(\int\limits_x^y dw\right)\right)^2 = \sum\limits_{\lambda,\mu}a_\alpha^{(\lambda)}a_\alpha^{(\mu)}x^{(\lambda)}y^{(\mu)} \tag{2.}\]
definirte Factor \(Z\) von \(\alpha\) unabhängig, hat also für jede ungerade Thetafunction \(\vartheta_\alpha(v)\) denselben Werth. In dem Falle \(p = 3\) seien \(\vartheta_1\), \(\vartheta_2\), \(\ldots\) \(\vartheta_7\) irgend 7 der 28 ungeraden Functionen. Setzt man für \(\alpha\) der Reihe nach die Indices 1, 2, \(\ldots\) 7, so erhält man sieben Gleichungen, aus denen man die sechs Ausdrücke \(x^{(\lambda)}y^{(\mu)} + x^{(\mu)}y^{(\lambda)}\) und die Grösse \(Z\) eliminiren kann. Man findet so\FA{q-F36-0-3}
\[\left|\left(\vartheta_\alpha\left(\int\limits_x^y dw\right)\right)^2, a_\alpha'^2, a_\alpha''^2, a_\alpha'''^2, a''_\alpha a'''_\alpha, a'''_\alpha a'_\alpha, a'_\alpha a''_\alpha\right| = 0. \tag{3.}\]
Die linke Seite ist die Determinante siebenten Grades, deren sieben Zeilen man aus der aufgeschriebenen erhält, indem man \(\alpha = 1,\penalty300  2,\penalty300  \ldots 7\) setzt. Die sieben ungeraden Charakteristiken kann man auf mannigfache Art so wählen, dass die sieben Thetafunctionen zweiten Grades \((\vartheta_\alpha(v))^2\) linear unabhängig sind. (\emph{Weber}, l. c. \Go{de-F36-s5}{§ 5}). Nimmt man dazu das Quadrat irgend einer geraden Thetafunction \(\vartheta_0(v)\), so hat man acht gleichändrige Functionen, die linear unabhängig sind. Da es nicht mehr als acht solche Functionen giebt, so lässt sich jede andere mit ihnen gleichändrige Function auf die Form
\[\varphi(v) = \sum\limits_\alpha{}_0^7 g_\alpha(\vartheta_\alpha(v))^2\]
bringen, wo \(g_0\), \(g_1\), \(\ldots\) \(g_7\) Constanten sind. Ueber diese kann man so verfügen, dass die Entwicklung von \(\varphi(v)\) nach Potenzen von \(v'\), \(v''\), \(v'''\) mit den Gliedern der vierten Dimension anfängt. Damit dies nämlich der Fall sei, muss \(g_0 = 0\) sein und \(\sum\limits_\alpha{}_1^7 g_\alpha(a'_\alpha v' + a''_\alpha v'' + a'''_\alpha v''')^2\) identisch verschwinden. Ich werde nachweisen, dass die in dieser Forderung enthaltenen sechs homogenen linearen Gleichungen zwischen den Grössen \(g_1\), \(\ldots\) \(g_7\) unter einander unabhängig sind. Die Function \(\varphi(v)\) ist folglich durch die angegebene Bedingung bis auf einen constanten Factor vollständig bestimmt, und zwar ist
\[\varphi(v) = |(\vartheta_\alpha(v))^2, a_\alpha'^2, a_\alpha''^2, a_\alpha'''^2, a''_\alpha a'''_\alpha, a'''_\alpha a'_\alpha, a'_\alpha a''_\alpha|.\] \NFolio{F36}{37}Nach Gleichung \Go{de-q-F36-0-3}{(3.)} ist daher\FA{q-F36-0-4}
\[\varphi\left(\int\limits_x^y dw\right) = 0, \tag{4.}\]
oder die Function \(\varphi(v)\) verschwindet identisch, wenn man\FA{q-F36-0-5}
\[v^{(\nu)} = \int\limits_x^y dw^{(\nu)} \qquad (\nu = 1, 2, 3) \tag{5.}\]
setzt, wo \(x\) und \(y\) zwei willkürliche Punkte der \emph{Riemann}schen Fläche sind.

Die Glieder der vierten Dimension, mit denen die Entwicklung von \(\varphi(v)\) anfängt, und deren Coefficienten, wie ich zeigen werde, nicht sämmtlich verschwinden, bilden eine ganze Function vierten Grades \(F(v',\penalty300  v'',\penalty300  v''')\) oder kurz \(F(v)\). Lässt man nun in der identischen Gleichung \Go{de-q-F36-0-4}{(4.)} den Punkt \(y\) unendlich nahe an \(x\) heranrücken, so erhält man \(F(dw) = 0\), oder weil \(dw' : dw'' : dw''' = x' : x'' : x'''\) ist,
\[F(x', x'', x''') = 0. \tag{6.}\]
\emph{Riemann} hat (l. c. S. 459) bewiesen, dass zwischen \(x'\), \(x''\), \(x'''\) eine homogene Gleichung des vierten Grades besteht. Die oben ausgeführte directe Herstellung derselben zeigt, wie man die Coefficienten dieser Gleichung aus den Coefficienten der Thetareihen zusammensetzen kann. Da durch die Coefficienten von \(F(v)\) die Perioden der Thetafunctionen bestimmt sind, so kann man eine Function \(\varphi(v',\penalty300  v'',\penalty300  v''')\) bilden, in deren Entwicklung die Glieder der vierten Dimension einer willkürlich gegebenen Function vierten Grades \(F(v)\) gleich sind, und wenn \(k\) eine Constante und \(q(v)\) eine homogene quadratische Function ist, so ist
\[k^{-4}e^{q(v)}\varphi(kv', kv'', kv''')\]
die allgemeinste Function, die den nämlichen Bedingungen wie \(\varphi(v)\) genügt. Ist
\[nG(v) = \left|\frac{\partial^2F}{\partial v^{(\mu)}\partial v^{(\nu)}}\right|\]
die mit einem beliebig gewählten Factor \(n\) versehene \emph{Hesse}sche Covariante von \(F(v)\), so kann man zeigen, dass die Glieder der sechsten Dimension in der Entwicklung von \(\varphi(v)\) die Form \(KG(v) + Q(v)F(v)\) haben müssen, wo die Constante \(K\) und die quadratische Function \(Q(v)\) unbestimmt sind (\Go{de-F36-s11}{§ 11}). Wählt man \(k\) und \(q(v)\) so, dass diese Glieder gleich \(G(v)\) werden, so ist nunmehr die Function \(\varphi(v)\) vollständig bestimmt, und folglich muss das Aggregat der Glieder irgend einer Dimension in der Entwicklung von \(\varphi(v)\) eine rationale Covariante der Function vierten Grades \(F(v)\) sein.

\NFolio{F36}{38}Ist \(p > 3\), so ist eine \emph{Riemann}sche Thetafunction zweiten Grades nicht dadurch bestimmt, dass sie mit \((\vartheta(v))^2\) gleichändrig ist, und dass in ihrer Entwicklung die Glieder nullter und zweiter Dimension fehlen, sondern es giebt dann \(2^p - 1 - \frac{p(p+1)}{2}\) linear unabhängige Functionen dieser Art. Dieselben müssen aber sämmtlich identisch verschwinden, wenn man für die Variabeln die Integrale \Go{de-q-F36-0-5}{(5.)} substituirt. Es giebt aber, falls \(p > 3\) ist, auch Thetafunctionen zweiten Grades mit nicht verschwindender Gruppencharakteristik, die unter jener Annahme verschwinden. Z. B. entspricht, falls \(p = 4\) ist, jeder der 255 nicht verschwindenden Gruppencharakteristiken eine bis auf einen constanten Factor völlig bestimmte gerade Thetafunction zweiten Grades, die für die Werthe \Go{de-q-F36-0-5}{(5.)} Null ist. In der Entwicklung einer solchen Function ist das constante Glied Null, und sind die Glieder der zweiten Dimension von der Charakteristik unabhängig.

Herr \emph{Weierstrass} hat (Berl. Monatsber. 1869; S. 855) darauf aufmerksam gemacht, dass man das Additionstheorem benutzen kann, um aus particulären Lösungen der zwischen den Thetafunctionen bestehenden Relationen die allgemeine Lösung abzuleiten. Unter einer particulären Lösung wird eine solche verstanden, welche man erhält, indem man die Veränderlichkeit der Variabeln \(v'\), \(\ldots\) \(v^{(p)}\) dadurch beschränkt, dass man zu den identischen Relationen zwischen den Thetafunctionen noch einige willkürlich angenommene Gleichungen hinzunimmt, unter denen natürlich höchstens \(p - 1\) unabhängige sein dürfen. Um aber zu einer brauchbaren particulären Lösung zu gelangen, ist es von der grössten Wichtigkeit, jene willkürlich anzunehmenden Gleichungen in geschickter Weise zu wählen. Nun weist die \emph{Riemann}sche Formel \Go{de-q-F36-0-1}{(1.)} darauf hin, dass es sich empfiehlt, die \(p\) Variabeln \(v'\), \(\ldots\) \(v^{(p)}\) mittelst der Gleichungen \Go{de-q-F36-0-5}{(5.)} durch zwei unabhängige Variabeln auszudrücken, also für \(p = 3\) die Veränderlichkeit von \(v'\), \(v''\), \(v'''\) durch die Gleichung \(\varphi(v) = 0\) einzuschränken.

Herr \emph{Schottky} hat in seiner Arbeit \emph{Abriss einer Theorie der Abelschen Functionen von drei Variabeln}, um zu der Darstellung \Go{de-q-F36-0-5}{(5.)} zu gelangen, eine Relation \(G = 0\) aufgestellt (S. 46, Formel (9.)), deren linke Seite eine ungerade Thetafunction neunten Grades ist. Denn sie ist eine Determinante dritten Grades, deren Elemente \(L_{\varkappa\lambda}\) ungerade Thetafunctionen dritten Grades sind. Daher ist zu vermuthen, dass \(G\) durch die oben definirte Function \(\varphi\) theilbar ist, und in der That werde ich (\Go{de-F36-s11}{§ 11}, \Go{de-q-F36-11-8}{(8.)}) nachweisen, dass unter \NFolio{F36}{39}Anwendung der Bezeichnungen des Herrn \emph{Schottky}
\[G = \varphi\sigma_1\sigma_2 \ldots \sigma_7\]
ist. Die Function \(\varphi\), deren Untersuchung den obigen Andeutungen nach den Mittelpunkt der Theorie der Thetafunctionen von drei Variabeln bildet, tritt zwar in der Darstellung des Herrn \emph{Schottky} nirgends explicite auf. Aber sie kommt nicht nur selbst als Factor verborgen in der Determinante \(G\) vor, sondern ihre Eigenschaften werden auch an mehreren andern Stellen seiner Arbeit in versteckter Form entwickelt und benutzt. Für das tiefere Verständniss dieser so überaus schwierigen und wichtigen Arbeit ist daher die genauere Untersuchung dieser Function, die den Hauptinhalt der folgenden Entwicklungen bildet, von besonderer Bedeutung. Um nur ein Beispiel anzuführen, so scheint das Gesetz, nach welchem Herr \emph{Schottky} die constanten Factoren der ungeraden Sigmafunctionen wählt (S. 34, Formel (79.)), ziemlich verwickelt. Im Wesentlichen kommt es aber darauf hinaus, dass der constante Factor \(h_\alpha\) in der Gleichung \(\sigma_\alpha(v) = \sqrt{h_\alpha}\vartheta_\alpha(v)\) der reducirte Werth von \(\varphi(v)\) für die der Charakteristik \(\alpha\) entsprechende halbe Periode ist. Aus diesem Gesetze ergiebt sich, dass jener Uebergang von den Thetafunctionen zu den Sigmafunctionen auf 36 verschiedene Arten ausgeführt werden kann. Den Zusammenhang zwischen irgend zwei derselben habe ich in \Go{de-F36-s10}{§ 10} entwickelt.

Der Untersuchung der Thetafunctionen von drei Variabeln schicke ich als Einleitung (\Go{de-F36-s1}{§ 1}) einen kurzen Abriss der allgemeinen Theorie der \emph{Jacobi}schen Functionen erster Ordnung voraus.

In den \Go{de-F36-s3}{§§ 3}, \Go{de-F36-s4}{4}, \Go{de-F36-s5}{5} und \Go{de-F36-s14}{14} entwickle ich die wichtigsten Darstellungen und Eigenschaften der Function \(\varphi(v)\). Die \Go{de-F36-s6}{§§ 6}, \Go{de-F36-s7}{7} und \Go{de-F36-s8}{8} enthalten die analytischen Grundlagen für die Theorie der Wurzelfunctionen zweiter Ordnung, die \Go{de-F36-s11}{§§ 11}, \Go{de-F36-s12}{12} und \Go{de-F36-s13}{13} die für die Theorie der Wurzelfunctionen dritter Ordnung.

\Head{\SecMark{F36-s1}{§ 1. Die geraden und ungeraden Jacobischen Functionen erster Ordnung}§ 1.}
\Head{Die geraden und ungeraden \emph{Jacobi}schen Functionen erster Ordnung.}
Die allgemeinen \emph{Jacobi}schen Functionen von \(\varrho\) Variabeln habe ich in meiner Abhandlung \emph{\Go{de-F29}{Ueber die Grundlagen der Theorie der Jacobischen Functionen}} (dieses Journal Bd. 97) dadurch definirt, dass sie im Endlichen überall holomorph sind und \(2\varrho\) Gleichungen von der Form:\NFolio{F36}{40}\FA{q-F36-1-1}
\[\vartheta(u_1 + a_{1\alpha}, \ldots u_\varrho + a_{\varrho\alpha}) = \vartheta(u_1, \ldots u_\varrho)E[c_\alpha + \sum\limits_\lambda a'_{\lambda\alpha}(u_\alpha + \frac{1}{2}a_{\lambda\alpha})]\text{\Sic{f308}} \tag{1.}\]
befriedigen, wo \(E[z]\) die Function \(e^{2\pi iz}\) bezeichnet. Die Grössen
\[a_{1\alpha}, \ldots a_{\varrho\alpha} \qquad (\alpha = 1, 2, \ldots 2\varrho)\]
sind \(2\varrho\) arithmetisch unabhängige Perioden, aus denen sich nicht unendlich kleine Perioden zusammensetzen lassen. Diese Bedingungen sind nur und stets dann mit einander verträglich, wenn die Ausdrücke
\[\sum\limits_\lambda{}_1^\varrho(a_{\lambda\alpha}a'_{\lambda\beta} - a_{\lambda\beta}a'_{\lambda\alpha}) = k_{\alpha\beta}\]
ganze Zahlen sind, und wenn für alle Werthe der \(2\varrho\) Variabeln \(x_\alpha\), die den \(\varrho\) linearen Gleichungen
\[\sum\limits_\alpha{}_1^{2\varrho}a_{\lambda\alpha}x_\alpha = 0\]
genügen, die Form
\[i\sum\limits_{\alpha,\beta}{}_1^{2\varrho}k_{\alpha\beta}x_\alpha^{(0)}x_\beta\]
positiv ist, und nur verschwindet, falls jene Variabeln sämmtlich Null sind. Das Zeichen \(x^{(0)}\) bedeutet hier die zu \(x\) conjugirt complexe Grösse. Sind \(r_1\), \(\ldots\) \(r_{2\varrho}\) ganze Zahlen, und setzt man
\[a_\lambda = \sum\limits_\alpha a_{\lambda\alpha}r_\alpha, \quad a'_\lambda = \sum\limits_\alpha a'_{\lambda\alpha}r_\alpha,\]
so ist (vgl. die Anmerkung zu Formel \Go{de-q-F36-1-13}{(13.)})\FA{q-F36-1-2}
\[\vartheta(u_1 + a_1, \ldots u_\varrho + a_\varrho) = \vartheta(u_1, \ldots u_\varrho)E[c + \sum\limits_\lambda a'_\lambda(u_\lambda + \frac{1}{2}a_\lambda)], \tag{2.}\]
wo
\[c = \sum\limits_\alpha c_\alpha r_\alpha + \frac{1}{2}\mathop{\mathfrak{S}}\limits_{\alpha,\beta}k_{\alpha\beta}r_\alpha r_\beta \tag{3.}\]
ist. Das Zeichen \(\mathfrak{S}\) benutze ich hier und im Folgenden immer für Summen, bei denen nicht jeder der Summationsbuchstaben unabhängig von dem andern alle in Betracht kommenden Werthe durchläuft, sondern bei denen für \(\alpha\), \(\beta\) nur alle verschiedenen Paare ungleicher Zahlen gesetzt werden sollen, also von zwei conjugirten Paaren, wie \(\alpha\), \(\beta\) und \(\beta\), \(\alpha\) nur das eine (gleichgültig welches) genommen werden soll.

Die Anzahl der linear unabhängigen Functionen, welche unter diesen Voraussetzungen den obigen Bedingungen genügen, ist gleich der Quadratwurzel aus der Determinante \((2\varrho)\)ten Grades \(|k_{\alpha\beta}|\), die stets von Null verschieden ist. Nehmen wir nun an, dass \(|k_{\alpha\beta}| = 1\) ist, so ist die Function \(\vartheta(u_1, \ldots u_\varrho)\) bis auf einen constanten Factor durch die obigen Bedingungen vollständig bestimmt. Setzen wir weiter voraus, dass die Parameter \(c_\alpha = \frac{1}{2}k_\alpha\) Hälften ganzer Zahlen sind, so ist diese Function gerade oder ungerade.

\NFolio{F36}{41}Das System der \(\varrho\) Variabeln \(u_1\), \(\ldots\) \(u_\varrho\) bezeichne ich symbolisch mit einem Buchstaben \(u\), das System der \(\varrho\) Grössen \(\frac{1}{2}a_1\), \(\ldots\) \(\frac{1}{2}a_\varrho\) mit \(a\). Ferner setze ich\FA{q-F36-1-4}
\[E[c + \sum\limits_\lambda a'_\lambda(u_\lambda + \frac{1}{2}a_\lambda)] = \eta[2a](u) \tag{4.}\]
und schreibe die Gleichung \Go{de-q-F36-1-2}{(2.)} in der symbolischen Form\FA{q-F36-1-5}
\[\vartheta(u + 2a) = \vartheta(u)\eta[2a](u). \tag{5.}\]
Sind \(s_1\), \(\ldots\) \(s_{2\varrho}\) ganze Zahlen, und bezeichnet \(2b\) das System der \(\varrho\) Grössen \(b_\lambda = \sum\limits_\alpha a_{\lambda\alpha}s_\alpha\), so setze ich\FA{q-F36-1-6}
\[E[\frac{1}{2}\mathop{\mathfrak{S}}\limits_{\alpha,\beta}k_{\alpha\beta}r_\alpha s_\beta + \frac{1}{2}\sum\limits_\alpha k_\alpha r_\alpha s_\alpha] = (a, b) \tag{6.}\]
und\FA{q-F36-1-7}
\[E[\frac{1}{2}\mathop{\mathfrak{S}}\limits_{\alpha,\beta}k_{\alpha\beta}r_\alpha r_\beta + \frac{1}{2}\sum k_\alpha r_\alpha^2] = (a, a) = (a). \tag{7.}\]
Bewegt sich jede der \(2\varrho\) Zahlen \(r_1\), \(\ldots\) \(r_{2\varrho}\) von 0 bis 1, so ist dann (l. c. S. 46, \Go{de-q-F36-1-5}{(5.)})\FA{q-F36-1-8}
\[\sum(a) = 2^\varrho\mu, \tag{8.}\]
wo \(\mu = +1\) oder \(-1\) ist, je nachdem \(\vartheta(u)\) gerade oder ungerade ist. Demnach ist
\[\vartheta(-u) = \mu\vartheta(u). \tag{9.}\]
Man kann die Zahl \(\mu\) auf folgendem Wege berechnen: Sei \(k'_{\alpha\beta} = k_{\alpha\beta}\), wenn das Paar \(\alpha\), \(\beta\) in der Summe \(\mathfrak{S}k_{\alpha\beta}r_\alpha r_\beta\) vorkommt, und \(k'_{\beta\alpha} = k'_{\alpha\beta}\) \((= -k_{\beta\alpha})\) und \(k'_{\alpha\alpha} = 2k_\alpha\). Dann ist die symmetrische Determinante \(|k'_{\alpha\beta}| = k \equiv (-1)^\varrho \pmod{4}\) und
\[\mu = (-1)^{\frac{k^2-1}{8}} = (-1)^{\frac{k-(-1)^\varrho}{4}}.\]
Indessen mache ich von diesen Formeln im Folgenden keinen Gebrauch.

Aus der Function \(\vartheta(u)\) kann man durch Vermehrung des Arguments um halbe Perioden und Multiplication mit einem Exponentialfactor andere \emph{Jacobi}sche Functionen erster Ordnung mit denselben Perioden, aber andern Parametern ableiten. Zu dem Ende setze ich
\[E[\sum\limits_\lambda\frac{1}{2}a'_\lambda(u_\lambda + \frac{1}{4}a_\lambda) + \frac{1}{8}\mathop{\mathfrak{S}}\limits_{\alpha,\beta}k_{\alpha\beta}r_\alpha r_\beta + \frac{1}{8}\sum k_\alpha r_\alpha^2] = \eta[a](u) \tag{10.}\]
oder auch \(= \eta_a(u)\), und
\[E[\frac{1}{4}\mathop{\mathfrak{S}}\limits_{\alpha,\beta}k_{\alpha\beta}r_\alpha s_\beta + \frac{1}{4}\sum\limits_\alpha k_\alpha r_\alpha s_\alpha] = \sqrt{(a, b)}. \tag{11.}\]
Für den Fall, dass die Zahlen \(r_\alpha\) oder \(s_\alpha\) alle gerade sind, gehen diese Definitionen in die Gleichungen \Go{de-q-F36-1-4}{(4.)} und \Go{de-q-F36-1-6}{(6.)} über. Da
\[b_\lambda = \sum\limits_\alpha a_{\lambda\alpha}s_\alpha, \quad b'_\lambda = \sum\limits_\alpha a'_{\lambda\alpha}s_\alpha\] \NFolio{F36}{42}ist, so ist
\[\sum\limits_\lambda(a_\lambda b'_\lambda - b_\lambda a'_\lambda) = \sum\limits_{\alpha,\beta}k_{\alpha\beta}r_\alpha s_\beta = \mathop{\mathfrak{S}}\limits_{\alpha,\beta}k_{\alpha\beta}(r_\alpha s_\beta - s_\alpha r_\beta). \tag{12.}\]
Mit Hülfe dieser Relation ergiebt sich leicht die Formel \Fn{Daher ist \(\eta[2ab](u) = \eta[2a](u + 2b)\eta[2b](u)\). Gilt also die Formel \Go{de-q-F36-1-2}{(2.)} oder \Go{de-q-F36-1-5}{(5.)} für die beiden Perioden \(2a\) und \(2b\), so ist \[\vartheta(u + 2a + 2b) = \eta[2a](u + 2b)\vartheta(u + 2b) = \eta[2a](u + 2b)\eta[2b](u)\vartheta(u) = \eta[2ab](u)\vartheta(u),\] und mithin ist jene Formel auch für die Periode \(2ab\) richtig. Da sie nach \Go{de-q-F36-1-1}{(1.)} gilt, wenn eine der Zahlen \(r_\alpha\) gleich \(\pm 1\) und die übrigen Null sind, so ist sie damit allgemein bewiesen.}\FA{q-F36-1-13}
\[\eta_{ab}(u) = \sqrt{(a, b)}\eta_a(u + b)\eta_b(u). \tag{13.}\]
Mit \(ab\) oder \(a + b\) bezeichne ich das System der \(\varrho\) Grössen \(\frac{1}{2}(a_\lambda + b_\lambda)\) oder auch das System der \(2\varrho\) ganzen Zahlen \(r_\alpha + s\)\Sic{f309}. Nunmehr setze ich\FA{q-F36-1-14}
\[\vartheta[a](u) = \vartheta_a(u) = \frac{\vartheta(u + a)}{\eta_a(u)}. \tag{14.}\]
Das Zeichen \(a\), unter welchem ich das System der \(\varrho\) Grössen \(\frac{1}{2}a_\lambda\) oder das System der \(2\varrho\) Indices \(r_\alpha\) verstehe, nenne ich die Charakteristik der Function \(\vartheta_a(u)\). Aus dieser Definition ergiebt sich
\[\vartheta_a(u + b) = \frac{\vartheta(u + a + b)}{\eta_a(u + b)}, \quad \vartheta_{ab}(u) = \frac{\vartheta(u + a + b)}{\eta_{ab}(u)}\]
und folglich nach Formel \Go{de-q-F36-1-13}{(13.)} die Gleichung\FA{q-F36-1-15}
\[\vartheta_a(u + b) = \sqrt{(a, b)}\vartheta_{ab}(u)\eta_b(u), \tag{15.}\]
welche eine Verallgemeinerung der Gleichung \Go{de-q-F36-1-14}{(14.)} ist. Besonders häufig gebraucht man die folgende aus dieser Gleichung fliessende Formel: Ist \(u + v = w + s\), und bedeuten \(a\), \(b\), \(c\), \(d\), \(p\) halbe Perioden oder Charakteristiken, so ist
\[\frac{\vartheta_a(u + p)\vartheta_b(v + p)}{\vartheta_c(w + p)\vartheta_d(s + p)} = \frac{\sqrt{(ab, p)}}{\sqrt{(cd, p)}} \frac{\vartheta_{ap}(u)\vartheta_{bp}(v)}{\vartheta_{cp}(w)\vartheta_{dp}(s)}. \tag{16.}\]
Nach Gleichung \Go{de-q-F36-1-5}{(5.)} ist
\[\vartheta_{abb}(u) = \vartheta[a + 2b](u) = \frac{\vartheta(u + a + 2b)}{\eta[a + 2b](u)} = \frac{\vartheta(u + a)\eta[2b](u + a)}{\eta[a + 2b](u)},\]
und folglich
\[\frac{\vartheta_a(u)}{\vartheta_{abb}(u)} = \frac{\eta[2b + a](u)}{\eta[2b](u + a)\eta_a(u)} = \sqrt{(2b, a)} = (b, a),\]
also\FA{q-F36-1-17}
\[\vartheta_{abb}(u) = (b, a)\vartheta_a(u). \tag{17.}\]
Dieser Formel zufolge stellt der Ausdruck \(\vartheta_a(u)\), falls man den Zahlen \NFolio{F36}{43}\(r_1\), \(\ldots\) \(r_{2\varrho}\) alle möglichen Werthe ertheilt, nur \(2^{2\varrho}\) wesentlich verschiedene Functionen dar, die man erhält, indem man jeder der Zahlen \(r_1\), \(\ldots\) \(r_{2\varrho}\) die Werthe 0 und 1 beilegt. Ersetzt man in der Formel \Go{de-q-F36-1-15}{(15.)} \(b\) durch \(2b\), so erhält man
\[\vartheta_a(u + 2b) = \sqrt{(a, 2b)}\vartheta_{abb}(u)\eta[2b](u).\]
Setzt man also\FA{q-F36-1-18}
\[((a, b)) = ((b, a)) = (a, b)(b, a) = E[\frac{1}{2}\sum\limits_{\alpha,\beta}k_{\alpha\beta}r_\alpha s_\beta], \tag{18.}\]
so erhält man die Formel
\[\vartheta_a(u + 2b) = ((a, b))\vartheta_a(u)\eta[2b](u), \tag{19.}\]
welche eine Verallgemeinerung der Formel \Go{de-q-F36-1-5}{(5.)} ist \Fn{Die Ausdrücke \((a, b)\) und \(((a, b))\) habe ich in meinen bisherigen Arbeiten (vgl. dieses Journ. Bd. 89, S. 190) mit \(\binom{b}{a}\) und \((a, b)\) bezeichnet.}.

Setzt man in der Gleichung \Go{de-q-F36-1-17}{(17.)} \(b = -a\), so findet man
\[\vartheta[-a](u) = (a)\vartheta[a](u). \tag{20.}\]
Ferner ist
\[\vartheta[-a](-u) = \frac{\vartheta(-u - a)}{\eta[-a](-u)} = \frac{\mu\vartheta(u + a)}{\eta[a](u)},\]
also
\[\vartheta[-a](-u) = \mu\vartheta[a](u), \tag{21.}\]
und folglich
\[\vartheta_a(-u) = (a)\mu\vartheta_a(u). \tag{22.}\]
Die Function \(\vartheta_a(u)\) ist also gerade oder ungerade, je nachdem \((a) = +\mu\) oder \(-\mu\) ist, und je nachdem heisst auch die Charakteristik \(a\) gerade oder ungerade. Befinden sich also \(g\) gerade und \(h\) ungerade unter den \(2^{2\varrho}\) Functionen \(\vartheta_a(u)\), so ist \(g + h = 2^{2\varrho}\) und nach Formel \Go{de-q-F36-1-8}{(8.)} \(g - h = 2^\varrho\), und folglich
\[g = 2^{\varrho-1}(2^\varrho + 1), \quad h = 2^{\varrho-1}(2^\varrho - 1).\]

Es ist nun leicht, alle die Sätze, die ich in meiner Arbeit \emph{\Go{de-F21}{Ueber das Additionstheorem der Thetafunctionen mehrerer Variabeln}} (dieses Journ. Bd. 89) über die Charakteristiken der Thetafunctionen entwickelt habe, auf die hier gegebenen Definitionen zu übertragen. Zwischen den Symbolen \Go{de-q-F36-1-7}{(7.)} und \Go{de-q-F36-1-18}{(18.)} besteht die Beziehung
\[((a, b)) = (a)(b)(ab). \tag{23.}\]
Je nachdem dieser Ausdruck gleich \(+1\) oder \(-1\) ist, heissen die beiden Charakteristiken \(a\) und \(b\) \emph{syzygetisch} oder \emph{azygetisch}. (Diese Definition \NFolio{F36}{44}kommt nur zur Anwendung, wenn \(a\) und \(b\) Gruppencharakteristiken sind, d. h. als Summen einer geraden Anzahl der ursprünglichen Charakteristiken zu betrachten sind.) Je nachdem ferner der Ausdruck
\[((a, b, c)) = (a)(b)(c)(abc) = (bc)(ca)(ab) = ((b, c))((c, a))((a, b)) = ((ab, ac))\]
gleich \(+1\) oder \(-1\) ist, heissen die drei Charakteristiken \(a\), \(b\), \(c\) syzygetisch oder azygetisch. (Diese Definition kommt nur in Betracht, wenn \(a\), \(b\), \(c\) einfache Charakteristiken oder Summen einer ungeraden Anzahl derselben sind.) Dieser Ausdruck bleibt ungeändert, wenn jede der drei Charakteristiken um dieselbe Charakteristik \(r\) vermehrt wird,
\[((ar, br, cr)) = ((a, b, c)).\]
Ein System von \(2\varrho + 2\) Charakteristiken, von denen je drei azygetisch sind, heisst ein Fundamentalsystem. Ist \(r\) eine beliebige Charakteristik, und bilden \(a_0\), \(a_1\), \(\ldots\) \(a_{2\varrho+1}\) ein Fundamentalsystem, so bilden auch \(a_0r\), \(a_1r\), \(\ldots\) \(a_{2\varrho+1}r\) ein solches. Die \(2^{2\varrho}\) verschiedenen Fundamentalsysteme, die auf diese Weise aus einem erhalten werden, nenne ich eine \emph{Schaar} von Fundamentalsystemen. (Ich habe sie l. c. einen Complex genannt.) Sind \(a\), \(b\), \(c\), \(d\) vier Charakteristiken eines Fundamentalsystems, ist \(s\) ihre Summe, und ersetzt man diese vier durch \(as\), \(bs\), \(cs\), \(ds\), während man die übrigen unverändert lässt, so erhält man wieder ein Fundamentalsystem. Ist die Summe der ungeraden Charakteristiken in dem ursprünglichen Fundamentalsystem gleich \(k\), so ist sie in dem abgeleiteten gleich \(ks\).

\Head{\SecMark{F36-s2}{§ 2. Die Jacobischen Functionen dreier Variabeln}§ 2.}
\Head{Die \emph{Jacobi}schen Functionen dreier Variabeln.}
In dem Falle \(\varrho = 3\) bezeichne ich die 8 Charakteristiken eines beliebigen Fundamentalsystems mit \(a_0\), \(a_1\), \(\ldots\) \(a_7\) oder noch einfacher mit \([0]\), \([1]\), \(\ldots\) \([7]\). Unter denselben befinden sich entweder 3 oder 7 ungerade. Ihre Summe, die eine gerade Charakteristik ist, bezeichne ich mit \(k\), die Summe aller 8, die \(\equiv 0 \pmod{2}\) ist, mit
\[[012 \ldots 7] = 2j. \tag{1.}\]
Sind \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) verschiedene Zahlen von 0 bis 7, so stellt \([k\alpha\beta]\) die 28 ungeraden und \([k\alpha\beta\gamma\delta]\) die 35 von \([k]\) verschiedenen geraden Charakteristiken dar. Bedient man sich also des Zeichens \Go{de-q-F36-1-7}{(7.)} \Go{de-F36-s1}{§ 1}, so ist
\[(k\alpha\beta) = -(k), \quad (k\alpha\beta\gamma\delta) = +(k). \tag{2.}\]
Durchläuft \(r\) alle 64 Charakteristiken, so durchläuft \([0r]\), \([1r]\), \(\ldots\) \([7r]\) eine \NFolio{F36}{45}Schaar von Fundamentalsystemen. Unter denselben befinden sich acht, die aus einer geraden und sieben ungeraden Charakteristiken bestehen, und 56, die aus fünf geraden und drei ungeraden bestehen. In jedem dieser 64 Systeme ist die Summe der ungeraden Charakteristiken congruent \(k\). Um alle \(36\ldotp 64\) Fundamentalsysteme aufzustellen, genügt es, aus jeder der 36 Schaaren von je 64 Systemen einen Repräsentanten anzugeben. Sind \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\) die acht Zahlen von 0 bis 7 und ist \(a = [\alpha\beta\gamma\delta] \equiv [\varkappa\lambda\mu\nu]\), so bilden
\[[\alpha a], \quad [\beta a], \quad [\gamma a], \quad [\delta a], \quad [\varkappa], \quad [\lambda], \quad [\mu], \quad [\nu]\]
ein Fundamentalsystem, in welchem die Summe der ungeraden Charakteristiken congruent \(ka\) ist. Da man die acht Charakteristiken des ursprünglichen Fundamentalsystems auf 35 Arten in zwei Halbsysteme von je vier Charakteristiken zerlegen kann, so erhält man auf diese Weise (zusammen mit dem ursprünglichen Fundamentalsystem) 36 Repräsentanten für die 36 Schaaren von Fundamentalsystemen. Jeder geraden Charakteristik \(k\) entspricht eine bestimmte Schaar, die aus allen denjenigen Fundamentalsystemen besteht, für welche die Summe der ungeraden Charakteristiken congruent \(k\) ist.

Ist \(ab = 2j\), so ist nach Formel \Go{de-q-F36-1-17}{(17.)} \Go{de-F36-s1}{§ 1}
\[(ja, ka)\vartheta[ka](u) = \vartheta[ka + 2j + 2a](u) = \vartheta[kb + 4a](u) = \vartheta[kb](u),\]
also
\[\vartheta[kb](u) = (ja, ka)\vartheta[ka](u) = (j, k)(jk, a)(k)(ka)\vartheta[ka](u) \tag{3.}\]
und speciell\FA{q-F36-2-4}
\[\vartheta_{k0123}(u) = (j, k)(jk, 0123)\vartheta_{k4567}(u), \quad \vartheta_{k012345}(u) = -(j, k)(jk, 67)\vartheta_{k67}(u). \tag{4.}\]

Ist \(u\) eine Variable (d. h. ein System von 3 Variabeln \(u'\), \(u''\), \(u'''\)) und \(s\) eine Constante, und bewegt sich \(\lambda\) von 0 bis 7, so sind die acht Producte \(\vartheta_{k\lambda}(u)\vartheta_{k\lambda}(u + s)\) linear unabhängig. Denn aus der Gleichung
\[\sum C_\lambda\vartheta_{k\lambda}(u)\vartheta_{k\lambda}(u + s) = 0\]
folgt, wenn man \(u = [\alpha]\) setzt, \(C_\alpha = 0\). Da es nicht mehr als acht gleichändrige \emph{Jacobi}sche Functionen zweiten Grades giebt, so besteht mithin, falls \(v\) und \(w\) Constanten sind, eine Relation von der Form
\[C\vartheta_k(u + v)\vartheta_k(u + w) = \sum\limits_\lambda C_\lambda\vartheta_{k\lambda}(u)\vartheta_{k\lambda}(u + v + w).\]
Setzt man \(u = [\alpha]\), so erhält man \(C_\alpha\vartheta_k(0)\vartheta_k(v + w) = (\alpha)C\vartheta_{k\alpha}(v)\vartheta_{k\alpha}(w)\). Das hier auftretende Argument 0 (d. h. \(u' = u'' = u''' = 0\)) ist nicht mit der Charakteristik \([0]\) zu verwechseln. Man findet demnach das folgende zuerst \NFolio{F36}{46}von Herrn \emph{Weber} aufgestellte Additionstheorem\FA{q-F36-2-5}
\[\vartheta_k(0)\vartheta_k(v + w)\vartheta_k(w + u)\vartheta_k(u + v) = \sum\limits_\lambda(\lambda)\vartheta_{k\lambda}(u)\vartheta_{k\lambda}(v)\vartheta_{k\lambda}(w)\vartheta_{k\lambda}(u + v + w). \tag{5.}\]

Ist \(a\) eine beliebige Charakteristik, und ersetzt man das Fundamentalsystem der Charakteristiken \([\lambda]\) durch das der Charakteristiken \([a\lambda]\), so bleibt \(k\) ungeändert, und folglich erhält man\FA{q-F36-2-6}
\[\vartheta_k(0)\vartheta_k(v + w)\vartheta_k(w + u)\vartheta_k(u + v) = \sum\limits_\lambda(a\lambda)\vartheta_{ka\lambda}(u)\vartheta_{ka\lambda}(v)\vartheta_{ka\lambda}(w)\vartheta_{ka\lambda}(u + v + w). \tag{6.}\]

\Head{\SecMark{F36-s3}{§ 3. Die Werthe der Function φ(u) für die 63 halben Perioden}§ 3.}
\Head{Die Werthe der Function \(\varphi(u)\) für die 63 halben Perioden.}
Jede \emph{Jacobi}sche Function zweiten Grades, die mit \((\vartheta(u))^2\) gleichändrig ist, lässt sich auf die Form\FA{q-F36-3-1}
\[\varphi(u) = \sum\limits_\lambda{}_0^7 g_\lambda(\vartheta_{k0\lambda}(u))^2 \tag{1.}\]
bringen. Verschwindet sie für \(u = 0\), so ist \(g_0 = 0\). Sollen ausserdem die Glieder zweiter Dimension in ihrer Entwicklung verschwinden, so muss identisch
\[\sum\limits_\lambda{}_1^7 g_\lambda(a'_\lambda u' + a''_\lambda u'' + a'''_\lambda u''')^2 = 0\]
sein. Dabei ist mit
\[u_\lambda = a'_\lambda u' + a''_\lambda u'' + a'''_\lambda u''' \qquad (\lambda = 1, 2, \ldots 7)\]
das Aggregat der Glieder der ersten Dimension in der Entwicklung von \(\vartheta_{k0\lambda}(u)\) nach Potenzen von \(u\) bezeichnet. Durch jene Gleichung sind die Verhältnisse der Grössen \(g_\lambda\) bestimmt. Bedient man sich der Abkürzung
\[f_{\alpha\beta\gamma} = (a_\alpha, a_\beta, a_\gamma) = |a_\lambda^{(\mu)}| \qquad \left(\begin{array}{l} \lambda = \alpha, \beta, \gamma \\ \mu = 1, 2, 3 \end{array}\right)\]
und setzt man
\[g_1 = f_{246}f_{257}f_{347}f_{356} - f_{357}f_{346}f_{256}f_{247},\]
so ist
\[\pm g_\lambda = f_{\alpha\beta\gamma}f_{\alpha\beta'\gamma'}f_{\alpha'\beta\gamma'}f_{\alpha'\beta'\gamma} - f_{\alpha'\beta'\gamma'}f_{\alpha'\beta\gamma}f_{\alpha\beta'\gamma}f_{\alpha\beta\gamma'},\]
wo das obere oder untere Zeichen zu nehmen ist, je nachdem \(\lambda\alpha\alpha'\beta\beta'\gamma\gamma'\) eine eigentliche oder uneigentliche Permutation der Zahlen 1, 2, \(\ldots\) 7 ist.

Um die Determinanten \(f_{\alpha\beta\gamma}\) zu berechnen, führe ich die Abkürzungen ein
\[\vartheta_k(0) = c, \quad \vartheta_{k\alpha\beta\gamma\delta}(0) = c_{\alpha\beta\gamma\delta}, \tag{2.}\]
so dass nach Formel \Go{de-q-F36-2-4}{(4.)}, \Go{de-F36-s2}{§ 2}
\[c_{k\lambda\mu\nu} = (j, k)(jk, \alpha\beta\gamma\delta)c_{\alpha\beta\gamma\delta}\text{\Sic{f310}} \tag{3.}\]
ist. Setzt man nun in der Formel \Go{de-q-F36-2-6}{(6.)} \Go{de-F36-s2}{§ 2} \(a = [0]\), \(v = [57]\), \(w = [67]\), so \NFolio{F36}{47}erhält man
\[0 = \sum\limits_\lambda{}_1^4(\lambda, 567\lambda)c_{067\lambda}c_{075\lambda}\vartheta_{k056\lambda}(u)\vartheta_{k0\lambda}(u).\]
Bei der Berechnung des Vorzeichens ist zu berücksichtigen, dass
\[((\beta, \gamma))((\gamma, \alpha))((\alpha, \beta)) = -1 \tag{4.}\]
und folglich
\[((\alpha\beta, \gamma\delta)) = +1, \quad (\alpha\beta, \gamma\delta) = (\gamma\delta, \alpha\beta) \tag{5.}\]
ist. Aus jener Formel folgt
\[0 = \sum\limits_\lambda{}_1^4(\lambda, 567\lambda)c_{067\lambda}c_{075\lambda}c_{056\lambda}u_\lambda,\]
und wenn man \(u_1 = u_2 = 0\) setzt:
\[(3, 3567)c_{0367}c_{0375}c_{0356}f_{123} + (4, 4567)c_{0467}c_{0475}c_{0456}f_{124} = 0.\]
Setzt man also
\[f_{123} = l_{123}(1, 2)(2, 3)(3, 1)(123, 0)c_{0456}c_{0457}c_{0467}c_{0567},\]
so ist \(l_{123} = l_{124}\). Da ausserdem \(l_{123}\) ungeändert bleibt, falls man die Indices unter einander vertauscht, so ist \(l_{\alpha\beta\gamma} = l\) von den Indices 1, 2, \(\ldots\) 7 unabhängig. Demnach ist
\[\begin{gathered} g_1 = -l^4(23, 4567)(45, 67)\prod\limits_\nu{}_4^7(c_{012\nu}c_{013\nu})\ldotp\prod\limits_\nu{}_6^7(c_{014\nu}c_{015\nu}) \\ (c_{0246}c_{0257}c_{0347}c_{0356} - c_{0357}c_{0346}c_{0256}c_{0247}). \end{gathered}\]
Setzt man aber in der Formel \Go{de-q-F36-2-5}{(5.)} \Go{de-F36-s2}{§ 2} \(u = [056]\), \(v = [047]\), \(w = [146]\), so findet man\FA{q-F36-3-6}
\[\left\{\begin{aligned} (j, k)(0, 1)(2, 3)(4, 5)(6, 7)((0, 246))cc_{0123}&c_{0145}c_{0167} \\ &= c_{0246}c_{0257}c_{0347}c_{0356} - c_{0357}c_{0346}c_{0256}c_{0247}. \end{aligned}\right. \tag{6.}\]

Bedient man sich also der Abkürzungen
\[\varepsilon_{\alpha\beta} = (k\alpha)(\alpha, \beta) = -\varepsilon_{\beta\alpha} \tag{7.}\]
und\FA{q-F36-3-8}
\[\varepsilon = \prod\limits_{\alpha<\beta}{}_0^7\varepsilon_{\alpha\beta}, \tag{8.}\]
so erhält man (vgl. \emph{Schottky}, l. c. S. 29)
\[g_1 = l^4\varepsilon(j, k)(01)c\prod\limits_{\mu,\nu}{}_2^7c_{01\mu\nu},\]
wo \(\mu\), \(\nu\) alle verschiedenen Paare von je zwei der Indices 2, 3, \(\ldots\) 7 durchlaufen.

Ist \(a\) irgend eine halbe Periode, so nenne ich den Ausdruck
\[h_a = \frac{\varphi(a)}{(\eta_a(0))^2} \tag{9.}\] \NFolio{F36}{48}den reducirten Werth der Function \(\varphi(u)\) für \(u = a\). Derselbe bleibt ungeändert, wenn \(a\) durch eine congruente halbe Periode ersetzt wird. Setzt man in der Gleichung \Go{de-q-F36-3-1}{(1.)} \(u = [0\alpha]\), so erhält man \(c^2g_\alpha = (k0\alpha, 0\alpha)h_{0\alpha}\) und folglich
\[c^2\varphi(u) = \sum\limits_\lambda{}_0^7(k, 0\lambda)(0\lambda)h_{0\lambda}(\vartheta_{k0\lambda}(u))^2.\]
Indem man nun über den constanten Factor der Function \(\varphi(u)\) eine bestimmte Verfügung trifft, kann man den obigen Entwicklungen zufolge setzen
\[h_{0\lambda} = -(j, k)(k, 0\lambda)c(\prod\limits_{\mu,\nu}c_{0\lambda\mu\nu}) \qquad (\lambda = 1, 2, \ldots 7),\]
wo \(\mu\), \(\nu\) alle Paare der 6 von 0 und \(\lambda\) verschiedenen Indices durchlaufen. In dieser ganzen Rechnung ist der Index 0 bevorzugt. Bevorzugt man einen andern Index \(\alpha\), so findet man, dass für jeden von \(\alpha\) verschiedenen Index \(\beta\)\FA{q-F36-3-10}
\[h_{\alpha\beta} = -(j, k)(k, \alpha\beta)c(\prod\limits_{\mu,\nu}c_{\alpha\beta\mu\nu}). \tag{10.}\]
Da \(h_{\alpha0} = h_{0\alpha}\) ist, so ist hier der constante Factor von \(\varphi(u)\) in derselben Weise gewählt, wie vorher, und demnach ist\FA{q-F36-3-11}
\[c^2\varphi(u) = \sum\limits_\lambda(k, \alpha\lambda)(\alpha\lambda)h_{\alpha\lambda}(\vartheta_{k\alpha\lambda}(u))^2. \tag{11.}\]
Der Ausdruck \(h_{\alpha\beta}\) bleibt ungeändert, nicht nur wenn \(\alpha\) oder \(\beta\), sondern auch wenn \(k\) durch eine mod. 2 congruente Charakteristik ersetzt wird.

Um nun auch die reducirten Werthe von \(\varphi(u)\) für die übrigen halben Perioden zu berechnen, betrachte ich ein anderes Fundamentalsystem. Sei \(b = [0127]\) und
\[7' = 7b, \quad 0' = 0b, \quad 1' = 1b, \quad 2' = 2b, \quad 3' = 3, \quad 4' = 4, \quad 5' = 5, \quad 6' = 6,\]
also \(k' = kb\) und \(j' \equiv j \pmod{2}\). Dann ist nach Formel \Go{de-q-F36-3-10}{(10.)}
\[h_{3'4'} = -(j', k')(k', 3'4')\vartheta[k'](0)\prod\limits_{\mu',\nu'}\vartheta[k'3'4'\mu'\nu'](0).\]
Nun ist aber
\[\vartheta[k'] = \vartheta[kb] = (j, k)(jk, b)\vartheta[k3456], \quad \vartheta[k'3'4'5'6'] = \vartheta[kjj] = [j, k]\vartheta[k].\text{\Sic{f311}}\]
Durchläuft \(\mu\) die Zahlen 0, 1, 2, 7 und \(\nu\) die Zahlen 5, 6, so ist
\[\vartheta[k'3'4'\mu'\nu'] = \vartheta[k34\mu\nu bb] = (b, k34\mu\nu)\vartheta[k34\mu\nu]\]
und \(\prod(b, k34\mu\nu) = 1\). Sind \(\mu\) und \(\nu\) zwei der Zahlen 0, 1, 2, 7, und sind \(\varrho\) und \(\sigma\) die beiden andern, so ist
\[\vartheta[k'3'4'\mu'\nu'] = \vartheta[k34\mu\nu bbb] = (b\mu\nu, k34\varrho\sigma)\vartheta[k34\varrho\sigma]\]
und \(\prod(b\mu\nu,\penalty300  k56\mu\nu) = (b,\penalty300  kb34)\). Daher ist
\[h_{3'4'} = -(j, k)(k, 34)c(\prod c_{34\mu\nu}) = h_{34}.\]

\NFolio{F36}{49}Setzt man ferner \(a = [0123]\), so ist
\[h_a = h_{3'7'} = -(j', k')(k', 3'7')\vartheta[k'](0)\prod\limits_{\mu',\nu'}\vartheta[k'3'7'\mu'\nu'](0).\]
Nun ist aber
\[\vartheta[k'] = \vartheta[kb] = (3, kb)\vartheta[ka37].\]
Durchläuft \(\mu\) die Zahlen 0, 1, 2 und \(\nu\) die Zahlen 4, 5, 6, so ist
\[\vartheta[k'3'7'\mu'\nu'] = \vartheta[k37\mu\nu bbb] = (7b, ka\mu\nu)\vartheta[ka\mu\nu]\]
und \(\prod(7b,\penalty300  ka\mu\nu) = (7b,\penalty300  kb)\). Sind \(\mu\) und \(\nu\) zwei der Zahlen 0, 1, 2, und ist \(\varrho\) die dritte, so ist
\[\vartheta[k'3'7'\mu'\nu'] = \vartheta[k37\mu\nu] = (\varrho, k37\mu\nu)\vartheta[ka7\varrho]\]
und \(\prod(\varrho,\penalty300  k37\mu\nu) = -(3a,\penalty300  37k)\). Sind \(\mu\) und \(\nu\) zwei der Zahlen 4, 5, 6, und ist \(\varrho\) die dritte, so ist
\[\begin{aligned} \vartheta[k'3'7'\mu'\nu'] &= \vartheta[k37\mu\nu bb] = (b, k37\mu\nu)\vartheta[k37\mu\nu] \\ &= (k)(jkb, ka3\varrho)\vartheta[k012\varrho] = (k)(jkb3, ka3\varrho)\vartheta[ka3\varrho] \end{aligned}\]
und \(\prod(k)(jkb3,\penalty300  ka3\varrho) = (k)(jkb3,\penalty300  k37)\). Daher ist
\[h_a = (ja, a)(\prod\limits_{\mu,\nu}\vartheta[ka\mu\nu](0)), \tag{12.}\]
wo \(\mu\) die Zahlen 0, 1, 2, 3 und \(\nu\) die Zahlen 4, 5, 6, 7 durchläuft. Oder es ist\FA{q-F36-3-13}
\[h_{\alpha\beta\gamma\delta} = (j, \alpha\beta\gamma\delta)\prod\limits_\nu(c_{\beta\gamma\delta\nu}c_{\alpha\gamma\delta\nu}c_{\alpha\beta\delta\nu}c_{\alpha\beta\gamma\nu}), \tag{13.}\]
wo \(\nu\) die vier von \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) verschiedenen Indices durchläuft. Die Charakteristiken der 16 geraden Thetafunctionen, deren Nullwerthe in dem Producte \(h_a\) vorkommen, sind die sämmtlichen geraden Charakteristiken, welche zu \(a\) addirt eine ungerade Charakteristik ergeben. Da
\[\vartheta[k4567\mu\nu] = (ja, ka\mu\nu)\vartheta[k0123\mu\nu]\]
ist, so ist
\[h_{0123} = h_{4567}. \tag{14.}\]
Die so definirten 63 Constanten \(h_a\), wo \(a\) irgend eine der 63 verschiedenen nicht verschwindenden Gruppencharakteristiken bedeutet, bleiben ungeändert, wenn die Charakteristiken \(j\), \(k\), \([0]\), \(\ldots\) \([7]\) (mod. 2) abgeändert werden, oder wenn bei ihrer Berechnung irgend ein anderes Fundamentalsystem statt des ursprünglichen zu Grunde gelegt wird. Ist \(a\) die verschwindende Gruppencharakteristik, die ich mit 0 bezeichne, so setze ich \(h_0 = 0\).

In derselben Weise, wie oben die Formel \Go{de-q-F36-2-5}{(5.)} \Go{de-F36-s2}{§ 2} erhalten wurde, findet man die Gleichung\FA{q-F36-3-15}
\[(\vartheta_k(0))^2\varphi(u) = \sum\limits_\lambda{}_0^7(kb\lambda, b\lambda)h_{b\lambda}(\vartheta_{kb\lambda}(u))^2, \tag{15.}\] \NFolio{F36}{50}wo \(b\) irgend eine Charakteristik ist. Ist z. B. \(b = [012]\), so ist damit \(\varphi(u)\) durch drei ungerade und fünf gerade Thetafunctionen ausgedrückt. Wählt man ferner statt des ursprünglichen Fundamentalsystems ein anderes, indem man \(a = [0123]\) und \(0' = 0a\), \(\ldots\) \(3' = 3a\), \(4' = 4\), \(\ldots\) \(7' = 7\) setzt, so erhält man\FA{q-F36-3-16}
\[(\vartheta_{ka}(0))^2\varphi(u) = \sum\limits_\lambda{}_0^3(kb\lambda, ab\lambda)h_{ab\lambda}(\vartheta_{kb\lambda}(u))^2 + \sum\limits_\lambda{}_4^7(kab\lambda, b\lambda)h_{b\lambda}(\vartheta_{kab\lambda}(u))^2. \tag{16.}\]
Die Vergleichung der Formeln \Go{de-q-F36-3-15}{(15.)} und \Go{de-q-F36-3-16}{(16.)} zeigt, dass \(\varphi(u)\) nicht etwa die Grösse \(c = \vartheta_k(0)\) als Nenner enthält. Letztere Formel erlaubt sogar, den Ausdruck zu bestimmen, in welchen \(\varphi(u)\) übergeht, falls \(c = 0\) ist. (Vgl. Formel \Go{de-q-F36-14-17}{(17.)} \Go{de-F36-s14}{§ 14}). Wählt man in derselben \(b = [0]\), so erhält man, weil die Grössen \(h_{\alpha\beta}\) sämmtlich für \(c = 0\) verschwinden,
\[c_a^2\varphi(u) = (k, a)h_a(\vartheta_k(u))^2.\]
Ebenso ist, wenn \(ka\) irgend eine von \(k\) verschiedene gerade Charakteristik ist, und \(c_a = 0\) ist,
\[c^2\varphi(u) = (ka, a)h_a(\vartheta_{ka}(u))^2.\]
In dem hyperelliptischen Falle geht also \(\varphi(u)\), von einem constanten Factor abgesehen, in das Quadrat derjenigen geraden Thetafunction über, welche für \(u = 0\) verschwindet. Da nun die Einfachheit, mit welcher sich dieser Fall erledigen lässt, wesentlich auf der Existenz dieser von der zweiten Ordnung verschwindenden Thetafunction ersten Grades beruht, so erklärt sich daraus die Bedeutung, welche für die allgemeine Theorie die Adjunction der irrationalen Function \(\sqrt{\varphi(u)}\) besitzt. Verschwindet kein Nullwerth einer geraden Thetafunction, so kann diese Function nicht eindeutig sein. Denn sonst wäre sie eine \emph{Jacobi}sche Function ersten Grades, deren Entwicklung mit den Gliedern der zweiten (oder höheren) Dimension anfängt. Die Entwicklung jeder solchen Function ersten Grades beginnt aber unter der gemachten Annahme mit den Gliedern der nullten oder ersten Dimension, je nachdem sie gerade oder ungerade ist.

Ich ertheile jetzt dem Producte der Nullwerthe aller 36 geraden Thetafunctionen ein bestimmtes Vorzeichen, indem ich
\[h = (j, k)c(\prod\limits_{\lambda,\mu,\nu}c_{0\lambda\mu\nu}) \tag{17.}\]
setze, wo \(\lambda\), \(\mu\), \(\nu\) alle verschiedenen Tripel der Zahlen 1, 2, \(\ldots\) 7 durchlaufen. Dieser Ausdruck bleibt nämlich ungeändert, wenn irgend eine der bei seiner Bildung benutzten Charakteristiken mod. 2 abgeändert wird, ferner auch, wenn statt der Charakteristik \([0]\) eine andere bevorzugt wird, endlich \NFolio{F36}{51}wenn statt des ursprünglichen Fundamentalsystems irgend ein anderes gewählt wird.

Durch eine leichte Rechnung findet man nun die Relationen\FA{q-F36-3-18}
\[\prod\limits_\nu h_{\alpha\nu} = -c^4h^3, \tag{18.}\]
wo \(\nu\) die sieben von \(\alpha\) verschiedenen Indices durchläuft, und\FA{q-F36-3-19}
\[h_{\alpha\beta}h_{\alpha\gamma}h_{\alpha\delta}h_{\beta\gamma}h_{\beta\delta}h_{\gamma\delta} = h^2c^4c_{\alpha\beta\gamma\delta}^4h_{\alpha\beta\gamma\delta}. \tag{19.}\]
Ferner ergiebt sich die Gleichung\FA{q-F36-3-20}
\[h_{\beta\gamma}h_{\gamma\alpha}h_{\alpha\beta} = -hg_{\alpha,\beta,\gamma}^2, \tag{20.}\]
wo\FA{q-F36-3-21}
\[\pm g_{\alpha,\beta,\gamma} = c(\prod\limits_\nu c_{\alpha\beta\gamma\nu}) \tag{21.}\]
ist. Hier durchläuft \(\nu\) die fünf von \(\alpha\), \(\beta\), \(\gamma\) verschiedenen der Indices 0, 1, \(\ldots\) 7. Endlich ist
\[h_{\alpha\beta\gamma\varkappa}h_{\alpha\beta\gamma\lambda}h_{\varkappa\lambda} = -hg_{\varkappa,\lambda,\alpha\beta\gamma}^2, \tag{22.}\]
wo\FA{q-F36-3-23}
\[\pm g_{\varkappa,\lambda,\alpha\beta\gamma} = c_{\varkappa\lambda\beta\gamma}c_{\varkappa\lambda\gamma\alpha}c_{\varkappa\lambda\alpha\beta}c_{\varkappa\lambda\beta'\gamma'}c_{\varkappa\lambda\gamma'\alpha'}c_{\varkappa\lambda\alpha'\beta'} \tag{23.}\]
ist, und \(\varkappa\), \(\lambda\), \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) die acht Indices 0, 1, \(\ldots\) 7 sind. Diese beiden Formeln lassen sich folgendermassen zusammenfassen: Sind \(a\) und \(b\) zwei azygetische Charakteristiken, so ist
\[h_ah_bh_{ab} = -h(\prod\limits_r\vartheta_r(0))^2, \tag{24.}\]
wo \(r\) die sechs geraden Charakteristiken durchläuft, für welche \(ar\) und \(br\) (und folglich auch \(abr\)) ungerade sind. In ähnlicher Weise lässt sich zeigen: Sind \(a\) und \(b\) zwei verschiedene nicht verschwindende syzygetische Charakteristiken, so ist\FA{q-F36-3-25}
\[\frac{h_ah_b}{h_{ab}} = (\prod\limits_r\vartheta_r(0))^2, \tag{25.}\]
wo \(r\) die acht geraden Charakteristiken durchläuft, für welche \(ar\) und \(br\) ungerade sind, und folglich \(abr\) gerade ist.

\Head{\SecMark{F36-s4}{§ 4. Die Quadratwurzeln aus den Werthen von φ(u) für die halben Perioden}§ 4.}
\Head{Die Quadratwurzeln aus den Werthen von \(\varphi(u)\) für die halben Perioden.}
Die soeben entwickelten Formeln werde ich dazu benutzen, die Quadratwurzeln aus den 63 Grössen \(h_a\) durch 7 unter ihnen auszudrücken. Während in der bisherigen Untersuchung jede Bevorzugung, welche irgend eine Charakteristik erfahren hat, nur scheinbar gewesen ist, werde ich von jetzt an die gerade Charakteristik \(k\) und die ihr entsprechende Schaar von \NFolio{F36}{52}Fundamentalsystemen bevorzugen. Indem ich über das oben unbestimmt gelassene Vorzeichen des Ausdrucks \Go{de-q-F36-3-21}{(21.)} \Go{de-F36-s3}{§ 3} eine bestimmte Verfügung treffe, setze ich\FA{q-F36-4-1}
\[g_{\alpha,\beta,\gamma} = (j, k)(j, \alpha\beta\gamma)(\alpha\beta\gamma, k)c(\prod\limits_\nu c_{\alpha\beta\gamma\nu}). \tag{1.}\]
Dann ist nach Formel \Go{de-q-F36-3-13}{(13.)} \Go{de-F36-s3}{§ 3}\FA{q-F36-4-2}
\[g_{\beta,\gamma,\delta}g_{\alpha,\gamma,\delta}g_{\alpha,\beta,\delta}g_{\alpha,\beta,\gamma} = (\alpha\beta\gamma\delta, k)c^4c_{\alpha\beta\gamma\delta}^4h_{\alpha\beta\gamma\delta}. \tag{2.}\]
Ferner findet man leicht\FA{q-F36-4-3}
\[\prod\limits_\lambda g_{\alpha,\beta,\lambda} = (j, \alpha\beta)(\alpha\beta, k)c^4h_{\alpha\beta}^2, \tag{3.}\]
wo \(\lambda\) die sechs von \(\alpha\), \(\beta\) verschiedenen Indices durchläuft, und endlich\FA{q-F36-4-4}
\[g_{0,1,2}g_{0,1,3}g_{0,1,4}g_{2,3,4} = -(j, 567)(234, k)c^2h_{01}g_{5,6,7}. \tag{4.}\]
Indem ich nun \(h_a\) mit dem Vorzeichen verbinde, mit dem es in der Formel \Go{de-q-F36-3-15}{(15.)} \Go{de-F36-s3}{§ 3} auftritt, setze ich\FA{q-F36-4-5}
\[(ka, a)h_a = g_a^2, \tag{5.}\]
also\FA{q-F36-4-6}
\[g_{\alpha\beta}^2 = -(\alpha\beta, k)h_{\alpha\beta} = -(j, k)(\alpha\beta)c(\prod\limits_{\mu,\nu}c_{\alpha\beta\mu\nu}) \tag{6.}\]
und\FA{q-F36-4-7}
\[g_{\alpha\beta\gamma\delta}^2 = (\alpha\beta\gamma\delta, k)h_{\alpha\beta\gamma\delta} = (j, \alpha\beta\gamma\delta)(\alpha\beta\gamma\delta, k)\prod\limits_\nu(c_{\beta\gamma\delta\nu}c_{\alpha\gamma\delta\nu}c_{\alpha\beta\delta\nu}c_{\alpha\beta\gamma\nu}). \tag{7.}\]
Ist ferner
\[h = g^2, \tag{8.}\]
so ist nach Formel \Go{de-q-F36-3-20}{(20.)} \Go{de-F36-s3}{§ 3}
\[(g_{\beta\gamma}g_{\gamma\alpha}g_{\alpha\beta})^2 = (gg_{\alpha,\beta,\gamma})^2\]
und nach Formel \Go{de-q-F36-3-18}{(18.)} \Go{de-F36-s3}{§ 3}
\[(\prod\limits_\nu g_{\alpha\nu})^2 = (c^2g^3)^2.\]
Ich wähle nun die Vorzeichen der sieben Wurzeln \(g_{01}\), \(\ldots\) \(g_{07}\) willkürlich, dann das Vorzeichen von \(g\) so, dass
\[\prod\limits_\nu g_{0\nu} = (j, k)(j, 0)(0, k)\varepsilon c^2g^3\]
ist, wo \(\varepsilon\) das durch die Gleichung \Go{de-q-F36-3-8}{(8.)} \Go{de-F36-s3}{§ 3} eingeführte Vorzeichen ist. Nunmehr definire ich das Vorzeichen von \(g_{\alpha\beta}\) \((\alpha,\penalty300  \beta = 1,\penalty300  2,\penalty300  \ldots 7)\) durch die Gleichung
\[g_{0\alpha}g_{0\beta}g_{\alpha\beta} = gg_{0,\alpha,\beta},\]
so dass
\[g_{\alpha\beta} = g_{\beta\alpha} \tag{9.}\] \NFolio{F36}{53}ist. Aus den Gleichungen \Go{de-q-F36-3-19}{(19.)} \Go{de-F36-s3}{§ 3} und \Go{de-q-F36-4-2}{(2.)} folgt
\[(g_{0\alpha}g_{0\beta}g_{0\gamma}g_{\beta\gamma}g_{\gamma\alpha}g_{\alpha\beta})^2 = g^4g_{0,\beta,\gamma}g_{0,\gamma,\alpha}g_{0,\alpha,\beta}g_{\alpha,\beta,\gamma}.\]
Dividirt man diese Gleichung durch die Gleichungen
\[g_{0\beta}g_{0\gamma}g_{\beta\gamma} = gg_{0,\beta,\gamma}, \quad g_{0\gamma}g_{0\alpha}g_{\gamma\alpha} = gg_{0,\gamma,\alpha}, \quad g_{0\alpha}g_{0\beta}g_{\alpha\beta} = gg_{0,\alpha,\beta},\]
so erhält man\FA{q-F36-4-10}
\[g_{\beta\gamma}g_{\gamma\alpha}g_{\alpha\beta} = gg_{\alpha,\beta,\gamma}. \tag{10.}\]
Ferner ist nach Formel \Go{de-q-F36-4-3}{(3.)}
\[(\prod\limits_\nu g_{0\nu})(\prod\limits_\nu g_{1\nu}) = (\prod\limits_\lambda{}_2^7g_{01}g_{0\lambda}g_{1\lambda}) : g_{01}^4 = g^6(\prod\limits_\lambda g_{0,1,\lambda}) : g_{01}^4 = (j, 01)(01, k)c^4g^6\]
und folglich
\[(\prod\limits_\nu g_{1\nu}) = (j, k)(j, 1)(1, k)\varepsilon c^2g^3\]
und allgemein\FA{q-F36-4-11}
\[\prod\limits_\nu g_{\alpha\nu} = (j, k)(j, \alpha)(\alpha, k)\varepsilon c^2g^3. \tag{11.}\]
Diese Formeln zeigen, dass bei der obigen Definition der 28 Wurzeln \(g_{\alpha\beta}\) keiner der acht Indices 0, 1, \(\ldots\) 7 vor dem andern bevorzugt ist.

Der Ausdruck
\[\varepsilon_{\alpha\beta\gamma\delta} = \varepsilon_{\alpha\beta}\varepsilon_{\alpha\gamma}\varepsilon_{\alpha\delta}\varepsilon_{\beta\gamma}\varepsilon_{\beta\delta}\varepsilon_{\gamma\delta} \tag{12.}\]
wechselt das Vorzeichen, wenn man irgend zwei der vier Indices \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) unter einander vertauscht. Er lässt sich auf die Form
\[\varepsilon_{\alpha\beta\gamma\delta} = (\beta\gamma\delta, \alpha)(\gamma, \delta)(\delta, \beta)(\beta, \gamma) \tag{13.}\]
bringen und steht zu dem Vorzeichen \(\varepsilon\) in der Beziehung\FA{q-F36-4-14}
\[\varepsilon_{\alpha\beta\gamma\delta}\varepsilon_{\varkappa\lambda\mu\nu} = \pm(\alpha\beta\gamma\delta)\varepsilon. \tag{14.}\]
Hier ist, wie auch in allen folgenden Formeln, das obere oder untere Zeichen zu nehmen, je nachdem \(\alpha\beta\gamma\delta\varkappa\lambda\mu\nu\) eine eigentliche oder uneigentliche Permutation der Zahlen 0, 1, \(\ldots\) 7 ist. Aus den Formeln \Go{de-q-F36-3-19}{(19.)} \Go{de-F36-s3}{§ 3} und \Go{de-q-F36-4-5}{(5.)} folgt
\[(c^2c_{\alpha\beta\gamma\delta}^2g^2g_{\alpha\beta\gamma\delta})^2 = (g_{\alpha\beta}g_{\alpha\gamma}g_{\alpha\delta}g_{\beta\gamma}g_{\beta\delta}g_{\gamma\delta})^2.\]
Ich definire daher die Wurzel \(g_{\alpha\beta\gamma\delta}\) durch die Gleichung \Fn{Die Grössen \(g_{\alpha\beta}\) und \(g_{\alpha\beta\gamma\delta}\) sind so gewählt, dass in den Relationen zwischen den Sigmafunctionen kein Vorzeichen mehr vorkommt, welches, wie \((a, b)\), nur berechnet werden kann, wenn die Charakteristiken in bestimmter Weise gewählt sind. Dieser Forderung lässt sich nur durch die Einführung alternirender Ausdrücke genügen.}\FA{q-F36-4-15}
\[c^2c_{\alpha\beta\gamma\delta}^2g^2g_{\alpha\beta\gamma\delta} = \pm\varepsilon_{\varkappa\lambda\mu\nu}g_{\alpha\beta}g_{\alpha\gamma}g_{\alpha\delta}g_{\beta\gamma}g_{\beta\delta}g_{\gamma\delta}. \tag{15.}\] \NFolio{F36}{54}Mithin wechselt \(g_{\alpha\beta\gamma\delta}\) das Vorzeichen, wenn man irgend zwei der Indices \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) unter einander vertauscht. Ich setze fest, dass sowohl \(g_{\alpha\beta}\) als auch \(g_{\alpha\beta\gamma\delta}\) gleich Null sind, falls zwei der Indices einander gleich sind. Nach der obigen Definition ist
\[\begin{aligned} \frac{g_{1234}}{g_{0567}} &= \frac{\varepsilon_{0567}g_{12}g_{13}g_{14}g_{23}g_{24}g_{34}}{\varepsilon_{1234}g_{05}g_{06}g_{07}g_{56}g_{57}g_{67}} = \frac{\varepsilon_{0567}(g_{01}g_{02}g_{12})(g_{01}g_{03}g_{13})(g_{01}g_{04}g_{14})(g_{23}g_{24}g_{34})}{\varepsilon_{1234}g_{01}^2(g_{01}g_{02} \cdots g_{07})(g_{56}g_{57}g_{67})} \\ &= \frac{(j, k)(j, 0)(0, k)\varepsilon\varepsilon_{1234}\varepsilon_{0567}g_{0,1,2}g_{0,1,3}g_{0,1,4}g_{2,3,4}}{c^2g_{01}^2g_{5,6,7}}, \end{aligned}\]
also weil nach Formel \Go{de-q-F36-4-4}{(4.)}
\[g_{0,1,2}g_{0,1,3}g_{0,1,4}g_{2,3,4} = (j, 567)(567, k)c^2g_{01}^2g_{5,6,7}\]
und nach Formel \Go{de-q-F36-4-14}{(14.)}
\[\varepsilon\varepsilon_{1234}\varepsilon_{0567} = (0567) = ((k, 0567))\]
ist,
\[g_{1234} = (j, k)(jk, 0567)g_{0567}\]
und allgemein\FA{q-F36-4-16}
\[g_{\alpha\beta\gamma\delta} = \pm(j, k)(jk, \alpha\beta\gamma\delta)g_{\varkappa\lambda\mu\nu}. \tag{16.}\]
Aus den Gleichungen \Go{de-q-F36-4-10}{(10.)} und \Go{de-q-F36-4-15}{(15.)} folgt\FA{q-F36-4-17}
\[\left\{\begin{aligned} c^2c_{0123}^2g_{01}g_{0123} &= \varepsilon_{4567}g_{0,1,2}g_{0,1,3}g_{23}, \\ c^2c_{0124}^2g_{01}g_{0124} &= -\varepsilon_{3567}g_{0,1,2}g_{0,1,4}g_{24} \end{aligned}\right. \tag{17.}\]
und mithin
\[c^4c_{0123}^2c_{0124}^2g_{01}^2(g_{0123}g_{0124}g_{34}) = -\varepsilon_{4567}\varepsilon_{3567}gg_{0,1,2}(g_{0,1,2}g_{0,1,3}g_{0,1,4}g_{2,3,4}),\]
also nach \Go{de-q-F36-4-4}{(4.)}
\[c^2c_{0123}^2c_{0124}^2(g_{0123}g_{0124}g_{34}) = -(567, 34)(j, 567)(567, k)gg_{0,1,2}g_{5,6,7}.\]
Setzt man also\FA{q-F36-4-18}
\[g_{\alpha\beta\gamma\varkappa}g_{\alpha\beta\gamma\lambda}g_{\varkappa\lambda} = gg_{\varkappa,\lambda,\alpha\beta\gamma}, \tag{18.}\]
so ist
\[c^2c_{0123}^2c_{0124}^2g_{3,4,012} = -(567, 34)(j, 567)(567, k)g_{0,1,2}g_{5,6,7} \tag{19.}\]
oder nach Formel \Go{de-q-F36-4-1}{(1.)}\FA{q-F36-4-20}
\[\left\{\begin{aligned} (j, 567)(567, k)(012, 34)&g_{3,4,012} \\ &= c_{3401}c_{3402}c_{3412}c_{3456}c_{3457}c_{3467} = c_{0125}c_{0126}c_{0127}c_{5670}c_{5671}c_{5672}. \end{aligned}\right. \tag{20.}\]
Dadurch ist auch für den Ausdruck \Go{de-q-F36-3-23}{(23.)} \Go{de-F36-s3}{§ 3} ein bestimmtes Vorzeichen festgestellt.

Um die Rechnung mit den oben definirten 63 Wurzeln zu erleichtern, \NFolio{F36}{55}erwähne ich noch die folgenden Formeln: Aus \Go{de-q-F36-4-1}{(1.)} und \Go{de-q-F36-4-17}{(17.)} folgt\FA{q-F36-4-21}
\[\frac{g_{01}g_{0123}}{g_{23}} = (j, 23)(23, k)\varepsilon_{4567}\prod\limits_\lambda{}_4^7(c_{012\lambda}c_{013\lambda}). \tag{21.}\]
Dividirt man durch diese Gleichung die Gleichung \Go{de-q-F36-4-6}{(6.)} für \(g_{01}^2\), so erhält man\FA{q-F36-4-22}
\[\frac{g_{01}g_{23}}{g_{0123}} = (j, k)(jk, 23)\varepsilon\varepsilon_{0123}cc_{0123}(\prod\limits_{\mu,\nu}{}_4^7c_{01\mu\nu}). \tag{22.}\]
Endlich ist
\[g_{0123}g_{0145} : g_{2345} = \frac{g_{23}g_{0123}}{g_{01}} \frac{g_{01}g_{0145}}{g_{45}} : \frac{g_{23}g_{2345}}{g_{45}}\]
und folglich nach \Go{de-q-F36-4-21}{(21.)}\FA{q-F36-4-23}
\[\frac{g_{0123}g_{0145}}{g_{2345}} = -(jk, 01)(01, 67)(23, 45)\varepsilon c_{0124}c_{0125}c_{0134}c_{0135}c_{0236}c_{0237}c_{1236}c_{1237}. \tag{23.}\]
Damit sind auch die in den Wurzeln aus den Gleichungen \Go{de-q-F36-3-25}{(25.)} \Go{de-F36-s3}{§ 3} auftretenden Vorzeichen sämmtlich bestimmt.

\Head{\SecMark{F36-s5}{§ 5. Darstellung von φ(u) und φa(u) durch die Sigmafunctionen}§ 5.}
\Head{Darstellung von \(\varphi(u)\) und \(\varphi_a(u)\) durch die Sigmafunctionen.}
Ich setze jetzt\FA{q-F36-5-1}
\[c\sigma_{\alpha\beta}(u) = g_{\alpha\beta}\vartheta_{k\alpha\beta}(u), \quad c\sigma_{\alpha\beta\gamma\delta}(u) = g_{\alpha\beta\gamma\delta}\vartheta_{k\alpha\beta\gamma\delta}(u), \quad c\sigma(u) = \vartheta_k(u). \tag{1.}\]
In diesen Formeln sind \(\alpha\beta\) und \(\alpha\beta\gamma\delta\) nicht mehr als Summen von Charakteristiken, sondern nur als Indices anzusehen. Dann ist \(\sigma_{\alpha\beta}(u) = \sigma_{\beta\alpha}(u)\), während \(\sigma_{\alpha\beta\gamma\delta}(u)\) das Vorzeichen wechselt, falls zwei der Indices vertauscht werden. Die Ausdrücke \(\sigma_{\alpha\beta}(u)\) und \(\sigma_{\alpha\beta\gamma\delta}(u)\) verschwinden identisch, falls zwei der Indices einander gleich sind. Nach Formel \Go{de-q-F36-2-4}{(4.)} \Go{de-F36-s2}{§ 2} und \Go{de-q-F36-4-16}{(16.)} \Go{de-F36-s4}{§ 4} ist\FA{q-F36-5-2}
\[\sigma_{\alpha\beta\gamma\delta}(u) = \pm\sigma_{\varkappa\lambda\mu\nu}(u). \tag{2.}\]
Setzt man\FA{q-F36-5-3}
\[\sigma_{\alpha\beta\gamma\delta}(0) = f_{\alpha\beta\gamma\delta} = \frac{c_{\alpha\beta\gamma\delta}g_{\alpha\beta\gamma\delta}}{c}, \tag{3.}\]
so ist daher auch\FA{q-F36-5-4}
\[f_{\alpha\beta\gamma\delta} = \pm f_{\varkappa\lambda\mu\nu}. \tag{4.}\]
Nunmehr nehmen die Formeln \Go{de-q-F36-3-11}{(11.)} und \Go{de-q-F36-3-15}{(15.)} \Go{de-F36-s3}{§ 3} die Gestalt\FA{q-F36-5-5}
\[\varphi(u) = \sum\limits_\lambda(\sigma_{\alpha\lambda}(u))^2 \tag{5.}\]
und\FA{q-F36-5-6}
\[\varphi(u) = (\sigma_{\beta\gamma}(u))^2 + (\sigma_{\gamma\alpha}(u))^2 + (\sigma_{\alpha\beta}(u))^2 + \sum\limits_\lambda(\sigma_{\alpha\beta\gamma\lambda}(u))^2. \tag{6.}\]
an, wo \(\lambda\) alle acht Indices durchläuft. Daher ist
\[\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}^2 = 0. \tag{7.}\] \NFolio{F36}{56}Aus der Function \(\varphi(u)\) leitet man durch Vermehrung von \(u\) um eine halbe Periode \(a\) und Unterdrückung des Factors \((\eta_a(u))^2\) eine Function \(\varphi_a(u)\) her, die mit \((\vartheta(u))^2\) gleichändrig ist. Bis auf einen constanten Factor ist dieselbe vollständig durch die Bedingung bestimmt, dass ihre Entwicklung nach Potenzen von \(u - a\) mit den Gliedern der vierten Dimension anfängt. Die constanten Factoren von \(\varphi_{\alpha\beta}(u)\) und \(\varphi_{\alpha\beta\gamma\delta}(u)\) wähle ich so, dass\FA{q-F36-5-8}
\[\varphi_{\alpha\beta}(0) = 1, \quad \varphi_{\alpha\beta\gamma\delta}(0) = f_{\alpha\beta\gamma\delta}^2 \tag{8.}\]
wird. Dann ist
\[\varphi_{\alpha\beta\gamma\delta}(u) = \varphi_{\varkappa\lambda\mu\nu}(u). \tag{9.}\]
Nach Formel \Go{de-q-F36-3-16}{(16.)} \Go{de-F36-s3}{§ 3} ist für \(a = [0123]\)
\[((0b, a))\varphi_a(u) = \sum\limits_\lambda{}_0^3(kab\lambda, ab\lambda)h_{ab\lambda}(\vartheta_{kab\lambda}(u))^2 - \sum\limits_\lambda{}_4^7(kb\lambda, b\lambda)h_{b\lambda}(\vartheta_{kb\lambda}(u))^2. \tag{10.}\]
Daher ist für \(b = [0]\)\FA{q-F36-5-11}
\[\varphi_{0123} = \sigma_{0123}^2 + \sigma_{23}^2 + \sigma_{31}^2 + \sigma_{12}^2 - \sigma_{04}^2 - \sigma_{05}^2 - \sigma_{06}^2 - \sigma_{07}^2 \tag{11.}\]
und für \(b = [123]\)
\[\varphi_{0123} = \sigma_{01}^2 + \sigma_{02}^2 + \sigma_{03}^2 - \sigma_{1234}^2 - \sigma_{1235}^2 - \sigma_{1236}^2 - \sigma_{1237}^2 \tag{12.}\]
und endlich für \(b = [045]\)
\[\varphi_{0123} = \sigma_{67}^2 + \sigma_{0167}^2 + \sigma_{0267}^2 + \sigma_{0367}^2 - \sigma_{05}^2 - \sigma_{04}^2 - \sigma_{0456}^2 - \sigma_{0457}^2. \tag{13.}\]
Aus den Gleichungen \Go{de-q-F36-5-5}{(5.)} und \Go{de-q-F36-5-11}{(11.)} folgt\FA{q-F36-5-14}
\[\varphi + \varphi_{\alpha\beta\gamma\delta} = \sigma_{\alpha\beta}^2 + \sigma_{\alpha\gamma}^2 + \sigma_{\alpha\delta}^2 + \sigma_{\beta\gamma}^2 + \sigma_{\beta\delta}^2 + \sigma_{\gamma\delta}^2 + \sigma_{\alpha\beta\gamma\delta}^2. \tag{14.}\]

Zu einer andern Darstellung der Function \(\varphi(u)\) gelangt man, indem man von der Relation ausgeht, welche Herr \emph{Prym} die \emph{Riemann}sche Thetaformel genannt hat:\FA{q-F36-5-15}
\[\left\{\begin{aligned} 2^\varrho\vartheta_a(u + v')\vartheta_a(u - v')&\vartheta_a(u' + v)\vartheta_a(u' - v) \\ &= \sum\limits_r(ar)\vartheta_r(u + v)\vartheta_r(u - v)\vartheta_r(u' + v')\vartheta_r(u' - v'), \end{aligned}\right. \tag{15.}\]
wo \(r\) alle Charakteristiken durchläuft. (Vgl. dieses Journ. Bd. 89, S. 201, \Go{de-q-F36-5-5}{(5.)}). Setzt man \(\varrho = 3\), \(a = k\), \(u' = 0\), \(v' = v_\lambda\) und ersetzt man \(r\) durch \(kr\), so erhält man
\[8\vartheta_k(u + v_\lambda)\vartheta_k(u - v_\lambda)(\vartheta_k(v))^2 = \sum\limits_r(r)\vartheta_{kr}(u + v)\vartheta_{kr}(u - v)\vartheta_{kr}(v_\lambda)\vartheta_{kr}(-v_\lambda).\]
Sind \(v_0\), \(v_1\), \(\ldots\) \(v_7\) acht willkürliche Constanten, so kann man jede mit \((\vartheta(u))^2\) gleichändrige Function \(\varphi(u)\) auf die Form
\[\varphi(u) = \sum\limits_\lambda C_\lambda\vartheta_k(u + v_\lambda)\vartheta_k(u - v_\lambda)\]
bringen, wo die acht Grössen \(C_\lambda\) von \(u\) unabhängig sind. Für \(u = r\) ergiebt \NFolio{F36}{57}sich daraus \((k, r)h_r = \sum\limits_\lambda C_\lambda\vartheta_{kr}(v_\lambda)\vartheta_{kr}(-v_\lambda)\). Multiplicirt man daher die oben entwickelte Gleichung mit \(C_\lambda\) und summirt nach \(\lambda\), so findet man
\[8(\vartheta_k(v))^2\varphi(u) = \sum\limits_r(kr, r)h_r\vartheta_{kr}(u + v)\vartheta_{kr}(u - v).\]
Vertauscht man \(u\) mit \(v\), und verbindet man die neue Gleichung mit der ursprünglichen durch Subtraction und Addition, so erhält man\FA{q-F36-5-16}
\[4((\sigma(v))^2\varphi(u) - (\sigma(u))^2\varphi(v)) = \mathop{\mathfrak{S}}\limits_{\alpha,\beta}\sigma_{\alpha\beta}(u + v)\sigma_{\alpha\beta}(u - v) \tag{16.}\]
und\FA{q-F36-5-17}
\[4((\sigma(v))^2\varphi(u) + (\sigma(u))^2\varphi(v)) = \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma}\sigma_{0\alpha\beta\gamma}(u + v)\sigma_{0\alpha\beta\gamma}(u - v) \tag{17.}\]
und speciell für \(v = u\)\FA{q-F36-5-18}
\[8(\sigma(u))^2\varphi(u) = \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma}f_{0\alpha\beta\gamma}\sigma_{0\alpha\beta\gamma}(2u). \tag{18.}\]
In diesen Summen ist der Index 0 nur scheinbar bevorzugt. Setzt man in der Gleichung \Go{de-q-F36-5-16}{(16.)} \(v = u + du\), so erhält man
\[8\sigma(u)(\varphi(u)d\sigma(u) - \frac{1}{2}\sigma(u)d\varphi(u)) = \mathop{\mathfrak{S}}\limits_{\alpha,\beta}\sigma_{\alpha\beta}(2u)du_{\alpha\beta}, \tag{19.}\]
wo
\[u_{\alpha\beta} = a'_{\alpha\beta}u' + a''_{\alpha\beta}u'' + a'''_{\alpha\beta}u''' \tag{20.}\]
das Aggregat der Glieder der ersten Dimension in der Entwicklung von \(\sigma_{\alpha\beta}(u)\) ist.

Endlich kann man \(\varphi(u)\) auch durch eine einzige ungerade Thetafunction und ihre logarithmischen Ableitungen zweiter Ordnung darstellen. (Vgl. dieses Journ. Bd. 96, S. 103.) Sei nämlich
\[\vartheta(u_1, u_2, u_3) = \sum\limits_\alpha{}_1^3a_\alpha u_\alpha + \frac{1}{6}\sum a_{\alpha\beta\gamma}u_\alpha u_\beta u_\gamma + \cdots\]
irgend eine der 28 ungeraden Functionen. Dann behaupte ich, dass sich \(\varphi(u)\) aus den sieben Functionen
\[\begin{gathered} 2t_{01} = (\vartheta(u))^2, \quad t_{02} = \vartheta\frac{\partial^2\vartheta}{\partial u_1^2} - \frac{\partial\vartheta}{\partial u_1}\frac{\partial\vartheta}{\partial u_1}, \\ t_{03} = \vartheta\frac{\partial^2\vartheta}{\partial u_1\partial u_2} - \frac{\partial\vartheta}{\partial u_1}\frac{\partial\vartheta}{\partial u_2}, \quad \ldots \quad t_{07} = \vartheta\frac{\partial^2\vartheta}{\partial u_3^2} - \frac{\partial\vartheta}{\partial u_3}\frac{\partial\vartheta}{\partial u_3} \end{gathered}\]
linear zusammensetzen, also auf die Form
\[\varphi(u) = \sum\limits_\lambda{}_1^7C_\lambda t_{0\lambda}\]
bringen lässt. Setzt man nämlich
\[t_{11} = 0, \quad t_{12} = a_1^2, \quad t_{13} = a_1a_2, \quad \ldots \quad t_{17} = a_3^2,\]
so muss zunächst \(\sum\limits_\lambda C_\lambda t_{1\lambda} = 0\) sein. Setzt man ferner \(t_{\lambda1} = -t_{1\lambda}\), und wenn
\[t_{0\alpha} = \vartheta\frac{\partial^2\vartheta}{\partial u_\varkappa\partial u_\lambda} - \frac{\partial\vartheta}{\partial u_\varkappa}\frac{\partial\vartheta}{\partial u_\lambda}, \quad t_{0\beta} = \vartheta\frac{\partial^2\vartheta}{\partial u_\mu\partial u_\nu} - \frac{\partial\vartheta}{\partial u_\mu}\frac{\partial\vartheta}{\partial u_\nu}\] \NFolio{F36}{58}ist,
\[t_{\alpha\beta} = a_\varkappa a_{\lambda\mu\nu} + a_\lambda a_{\varkappa\mu\nu} - a_\mu a_{\nu\varkappa\lambda} - a_\nu a_{\mu\varkappa\lambda},\]
so muss auch \(\sum\limits_\lambda C_\lambda t_{\alpha\lambda} = 0\) sein. Man erhält also für die sieben Constanten \(C_\lambda\) sieben homogene lineare Gleichungen. Da aber \(t_{\alpha\beta} = -t_{\beta\alpha}\) und \(t_{\alpha\alpha} = 0\) ist, so verschwindet die Determinante dieser Gleichungen, und damit ist die oben aufgestellte Behauptung bewiesen. Setzt man noch \(t_{00} = 0\) und \(t_{\lambda0} = -t_{0\lambda}\), so ist
\[C\varphi(u) = |t_{\alpha\beta}|^{\frac{1}{2}} \qquad (\alpha, \beta = 0, 1, \ldots 7) \tag{21.}\]
die aus den Elementen \(t_{\alpha\beta}\) gebildete \emph{Pfaff}sche Function.

\Head{\SecMark{F36-s6}{§ 6. Die Function ψαβ(u)}§ 6.}
\Head{\Sperr{Die Function} \(\psi_{\alpha\beta}(u)\).}
Von ähnlicher Bedeutung, wie die gerade Function \(\varphi(u)\), deren Entwicklung mit den Gliedern der vierten Dimension anfängt, sind diejenigen ungeraden Thetafunctionen zweiten Grades, deren Entwicklung mit den Gliedern der dritten Dimension beginnt. Für jede nicht verschwindende Charakteristik \(a\) giebt es (von einem constanten Factor abgesehen) nur eine solche Function, die ich mit \(\psi_a(u)\) bezeichnen werde. Zerlegt man \(a\) auf irgend eine der sechs möglichen Arten in zwei ungerade Charakteristiken \(k\alpha\beta\) und \(k\gamma\delta\), so ist offenbar
\[C\psi_a(u) = \begin{vmatrix} \sigma_{\alpha\beta}\frac{\partial\sigma_{\gamma\delta}}{\partial u'} - \sigma_{\gamma\delta}\frac{\partial\sigma_{\alpha\beta}}{\partial u'} & a'_{\alpha\beta} & a'_{\gamma\delta} \\ \sigma_{\alpha\beta}\frac{\partial\sigma_{\gamma\delta}}{\partial u''} - \sigma_{\gamma\delta}\frac{\partial\sigma_{\alpha\beta}}{\partial u''} & a''_{\alpha\beta} & a''_{\gamma\delta} \\ \sigma_{\alpha\beta}\frac{\partial\sigma_{\gamma\delta}}{\partial u'''} - \sigma_{\gamma\delta}\frac{\partial\sigma_{\alpha\beta}}{\partial u'''} & a'''_{\alpha\beta} & a'''_{\gamma\delta} \end{vmatrix}. \tag{1.}\]
Die Function \(\psi_a(u)\) ebenso wie jede mit ihr gleichändrige ungerade Function zweiten Grades verschwindet für die halbe Periode \(u = b\), wenn \(a\) und \(b\) syzygetisch sind. Wenn aber \(a\) und \(b\) azygetisch sind, so ist \(\psi_a(b)\), wie sich zeigen wird, stets von Null verschieden. Indem man für \(u\) eine halbe Periode setzt, die mit \(a\) azygetisch ist, kann man die Constante \(C\) mit Hülfe der in \Go{de-F36-s9}{§ 9} und § \Go{de-F36-s12}{12} entwickelten Formeln bestimmen und findet so
\[\left|\sigma_{\alpha\gamma}\frac{\partial\sigma_{\beta\gamma}}{\partial u^{(\nu)}} - \sigma_{\beta\gamma}\frac{\partial\sigma_{\alpha\gamma}}{\partial u^{(\nu)}}, \quad a_{\alpha\gamma}^{(\nu)}, \quad a_{\beta\gamma}^{(\nu)}\right| = \frac{m}{f}(\prod\limits_\lambda f_{\alpha\beta\gamma\lambda})\psi_{\alpha\beta}(u), \tag{2.}\]
und falls \(\alpha\beta\gamma\delta\) vier verschiedene Indices sind,
\[\left|\sigma_{\alpha\beta}\frac{\partial\sigma_{\gamma\delta}}{\partial u^{(\nu)}} - \sigma_{\gamma\delta}\frac{\partial\sigma_{\alpha\beta}}{\partial u^{(\nu)}}, \quad a_{\alpha\beta}^{(\nu)}, \quad a_{\gamma\delta}^{(\nu)}\right| = -mf_{\alpha\beta\gamma\delta}^2p_{\alpha\beta,\gamma\delta}\psi_{\alpha\beta\gamma\delta}(u). \tag{3.}\]

\NFolio{F36}{59}Setzt man in der Gleichung \Go{de-q-F36-2-6}{(6.)} \Go{de-F36-s2}{§ 2} \(a = [01]\), \(v = [6]\), \(w = [7]\) und vermehrt \(u\) um \([5]\), so erhält man
\[\sum\limits_\lambda{}_2^5(\lambda, 567\lambda)c_{016\lambda}c_{017\lambda}\vartheta_{k015\lambda}(u)\vartheta_{k01567\lambda}(u) = 0\]
oder
\[\sum\limits_\lambda{}_2^4(\lambda, 567\lambda)c_{015\lambda}c_{016\lambda}c_{017\lambda}\vartheta_{k01567\lambda}(u)\frac{\vartheta_{k015\lambda}(u)}{c_{015\lambda}} + c_{0156}c_{0157}c_{0167}\vartheta_{k01}(u)\frac{\vartheta_{k0167}(u)}{c_{0167}} = 0.\]
Mithin müssen in dem Ausdruck
\[\sum\limits_\lambda{}_2^4(\lambda, 567\lambda)c_{015\lambda}c_{016\lambda}c_{017\lambda}\vartheta_{k01567\lambda}(u)\frac{\vartheta_{k567\lambda}(u)}{c_{567\lambda}} + c_{0156}c_{0157}c_{0167}\vartheta_{k01}(u)\frac{\vartheta_k(u)}{c}\]
die Glieder der ersten Dimension verschwinden, oder wenn man die Nenner wegschafft, in dem Ausdruck\FA{q-F36-6-4}
\[\left\{\begin{aligned} &(567, 2)g_{0,1,2}\vartheta_{k0134}(u)\vartheta_{k34}(u) + (567, 3)g_{0,1,3}\vartheta_{k0142}(u)\vartheta_{k42}(u) \\ &+ (567, 4)g_{0,1,4}\vartheta_{k0123}(u)\vartheta_{k23}(u) + (567, 234)g_{0,1,234}\vartheta_k(u)\vartheta_{k01}(u) \\ &\qquad = \varepsilon_{01}(k567)c_{0234}c_{1234}\frac{g_{01}^2}{g}\psi_{01}(u). \end{aligned}\right. \tag{4.}\]
Unter den ungeraden Thetafunctionen zweiten Grades von der Charakteristik \([01]\) giebt es genau vier linear unabhängige. Solche vier Functionen sind diejenigen, aus denen der Ausdruck \(\psi_{01}(u)\) zusammengesetzt ist (so dass er nicht identisch verschwinden kann). Denn setzt man in einer zwischen ihnen angenommenen linearen Relation
\[C\vartheta_k(u)\vartheta_{k01}(u) + C_2\vartheta_{k0134}(u)\vartheta_{k34}(u) + C_3\vartheta_{k0142}(u)\vartheta_{k42}(u) + C_4\vartheta_{k0123}(u)\vartheta_{k23}(u) = 0\]
der Reihe nach \(u = [0234]\), \([02]\), \([03]\), \([04]\), so erkennt man, dass die Coefficienten sämmtlich Null sein müssen. Es ist zu bemerken, dass die halbe Periode \([01]\) für diese vier Functionen und für jede aus ihnen linear zusammengesetzte Function eine Periode ist, d. h. dass sie sich bei Vermehrung von \(u\) um \([01]\) nur um einen Exponentialfactor ändern, und zwar jede um denselben. Daher besitzt \(\psi_{01}(u)\) die Periode \([01]\), und ihre Entwicklung fängt folglich nicht nur an der Nullstelle, sondern auch an der Stelle \([01]\) mit den Gliedern der dritten Dimension an \Fn{Ist \(c = 0\), so ist \(\psi_{\alpha\beta}(u) = C_{\alpha\beta}\vartheta_k(u)\vartheta_{k\alpha\beta}(u)\).}. Nach Formel \Go{de-q-F36-6-4}{(4.)} ist \(\psi_{10} = -\psi_{01}\) und ebenso \(\psi_{\beta\alpha}(u) = -\psi_{\alpha\beta}(u)\). Vermehrt man in der Function \Go{de-q-F36-6-4}{(4.)} \(u\) um \([0234]\), so erhält man nach Unterdrückung eines Exponentialfactors eine Function mit der Charakteristik \([01]\), die bis auf einen constanten Factor durch die Bedingung bestimmt ist, dass ihre Entwicklung an der Stelle \([0234]\) (und folglich auch an der Stelle \([1234]\)) mit den Gliedern \NFolio{F36}{60}der dritten Dimension anfängt. Dieselbe ist
\[\sum\limits_\lambda{}_2^4g_{0,1,\lambda}\vartheta_{k0\lambda}(u)\vartheta_{k1\lambda}(u) + g_{0,1,234}\vartheta_{k0234}(u)\vartheta_{k1234}(u)\]
oder nach \Go{de-q-F36-4-10}{(10.)} und \Go{de-q-F36-4-18}{(18.)} \Go{de-F36-s4}{§ 4} bis auf einen constanten Factor\FA{q-F36-6-5}
\[\psi_{0234,1234} = \sum\limits_\lambda{}_2^4\sigma_{0\lambda}\sigma_{1\lambda} + \sigma_{0234}\sigma_{1234}. \tag{5.}\]
Dieselbe Eigenschaft hat aber auch die Function \(\sum\limits_\lambda{}_5^7\sigma_{0\lambda}\sigma_{1\lambda} + \sigma_{0567}\sigma_{1567}\), und sie kann sich daher von dem Ausdruck \Go{de-q-F36-6-5}{(5.)} nur um einen constanten Factor unterscheiden. Setzt man \(u = 0\), so findet man diesen gleich \(-1\). Folglich ist \(\sum\limits_\lambda{}_2^7\sigma_{0\lambda}\sigma_{1\lambda} = 0\) und allgemein\FA{q-F36-6-6}
\[\sum\limits_\lambda\sigma_{\alpha\lambda}(u)\sigma_{\beta\lambda}(u) = 0. \tag{6.}\]
Setzt man in der Gleichung \Go{de-q-F36-2-6}{(6.)} \Go{de-F36-s2}{§ 2} \(a = [01]\), \(v = [2]\), \(w = [3]\) und vermehrt man \(u\) um \([567]\), so erhält man
\[\sum\limits_\lambda{}_4^7(\lambda, 567\lambda)c_{012\lambda}c_{013\lambda}\vartheta_{k4\lambda}(u)\vartheta_{k234\lambda}(u) = 0\]
oder
\[(4, 01)cc_{0124}c_{0134}\vartheta_{k23}(u)\frac{\vartheta_k(u)}{c} + \sum\limits_\lambda{}_5^7(\lambda, 567\lambda)c_{012\lambda}c_{013\lambda}c_{234\lambda}\vartheta_{k4\lambda}(u)\frac{\vartheta_{k234\lambda}(u)}{c_{234\lambda}} = 0.\]
Folglich fängt die Entwicklung der Function
\[(4, 01)cc_{0124}c_{0134}\vartheta_{k23}(u)\frac{\vartheta_{k0123}(u)}{c_{0123}} + \sum\limits_\lambda{}_5^7(\lambda, 567\lambda)c_{012\lambda}c_{013\lambda}c_{234\lambda}\vartheta_{k4\lambda}(u)\frac{\vartheta_{k014\lambda}(u)}{c_{014\lambda}}\]
mit den Gliedern der dritten Dimension an. Schafft man die Nenner weg, so erhält man\FA{q-F36-6-7}
\[\left\{\begin{aligned} \varepsilon_{01}(k4)(23, 567)c_{0234}c_{1234}\frac{g_{01}^2}{g}\psi_{01}(u) = {}&(234, 567)g_{0,1,4}\vartheta_{k23}(u)\vartheta_{k0123}(u) \\ &+ \sum\limits_\lambda{}_5^7(234, \lambda)g_{0,1,23\lambda}\vartheta_{k4\lambda}(u)\vartheta_{k014\lambda}(u). \end{aligned}\right. \tag{7.}\]
Dass der constante Factor hier in derselben Weise gewählt ist, wie in Gleichung \Go{de-q-F36-6-4}{(4.)}, erkennt man, indem man \(u = [04]\) setzt. Vermehrt man \(u\) um \([0234]\), so findet man
\[\psi_{0234,1234} = \sigma_{04}\sigma_{14} - \sum\limits_\lambda{}_5^7\sigma_{023\lambda}\sigma_{123\lambda}. \tag{8.}\]
Dass der constante Factor hier ebenso gewählt ist, wie in Gleichung \Go{de-q-F36-6-5}{(5.)}, erkennt man, indem man \(u = [23]\) setzt. Durch Vergleichung beider Formeln findet man\FA{q-F36-6-9}
\[\sigma_{02}(u)\sigma_{12}(u) + \sigma_{03}(u)\sigma_{13}(u) + \sum\limits_\lambda\sigma_{023\lambda}(u)\sigma_{123\lambda}(u) = 0. \tag{9.}\]

Um zu einer andern Darstellung für die Function \(\psi_{\alpha\beta}(u)\) zu gelangen, \NFolio{F36}{61}gehe ich von der Formel \Go{de-q-F36-5-15}{(15.)} \Go{de-F36-s5}{§ 5} aus, in welcher ich jede der vier Variabeln um \(\frac{w}{2}\) vermehre. Dann lautet sie\FA{q-F36-6-10}
\[\left\{\begin{aligned} &8\vartheta_k(u + v' + w)\vartheta_k(u - v')\vartheta_k(u' + v + w)\vartheta_k(u' - v) \\ = {}&\sum\limits_r(r)\vartheta_{kr}(u + v + w)\vartheta_{kr}(u - v)\vartheta_{kr}(u' + v' + w)\vartheta_{kr}(u' - v'). \end{aligned}\right. \tag{10.}\]
Setzt man \(v' = 0\), \(w = [01]\), \(u' = [23]\), so findet man\FA{q-F36-6-11}
\[\left\{\begin{aligned} &-8\vartheta_k(u)\vartheta_{k01}(u)\vartheta_{k23}(v)\vartheta_{k0123}(v) \\ = {}&\sum(r, 0123r)\vartheta_{kr23}(0)\vartheta_{kr0123}(0)\vartheta_{kr01}(u + v)\vartheta_{kr}(u - v). \end{aligned}\right. \tag{11.}\]
Vertauscht man \(u\) mit \(v\) und subtrahirt man die neue Gleichung von der ursprünglichen, so erhält man
\[\begin{aligned} 8(\vartheta_k(v)\vartheta_{k01}(v)\vartheta_{k23}(u)&\vartheta_{k0123}(u) - \vartheta_k(u)\vartheta_{k01}(u)\vartheta_{k23}(v)\vartheta_{k0123}(v)) \\ &= \sum(r, 0123r)(1 - (k)(kr))\vartheta_{kr23}(0)\vartheta_{kr0123}(0)\vartheta_{kr01}(u + v)\vartheta_{kr}(u - v). \end{aligned}\]
In dieser Summe braucht \(r\) nur solche Charakteristiken zu durchlaufen, für welche \([kr23]\) und \([kr0123]\) gerade und \([kr]\) ungerade ist. Eine einfache Discussion zeigt, dass dies nur eintritt, wenn \(r = [0\lambda]\) oder \(r = [1\lambda]\) ist, und \(\lambda = 4,\penalty300  5,\penalty300  6,\penalty300  7\) ist. Folglich ist
\[\Shrink{0.955}{\begin{aligned} 4(\vartheta_k(v)\vartheta_{k01}(v)\vartheta_{k23}(u)&\vartheta_{k0123}(u) - \vartheta_k(u)\vartheta_{k01}(u)\vartheta_{k23}(v)\vartheta_{k0123}(v)) \\ &= \sum\limits_\lambda{}_4^7(1, 0\lambda)(\lambda, 023\lambda)c_{023\lambda}c_{123\lambda}(\vartheta_{k0\lambda}(u + v)\vartheta_{k1\lambda}(u - v) - \vartheta_{k1\lambda}(u + v)\vartheta_{k0\lambda}(u - v)). \end{aligned}}\]
Man multiplicire diese Gleichung mit \((567, 4)g_{04}g_{14}\), und bilde dann aus derselben zwei andere durch cyklische Vertauschung der Indices 2, 3, 4. Addirt man die drei so erhaltenen Gleichungen und dividirt dann durch \(\varepsilon_{01}(k567)c_{0234}c_{1234}\), so erhält man nach \Go{de-q-F36-6-4}{(4.)}
\[\begin{aligned} 4g_{01}(\vartheta_k(v)\vartheta_{k01}(v)\psi_{01}(u) &- \vartheta_k(u)\vartheta_{k01}(u)\psi_{01}(v)) \\ &= \sum\limits_\lambda{}_2^7C_\lambda(\vartheta_{k0\lambda}(u + v)\vartheta_{k1\lambda}(u - v) - \vartheta_{k1\lambda}(u + v)\vartheta_{k0\lambda}(u - v)). \end{aligned}\]
Für \(\lambda = 2,\penalty300  3,\penalty300  4\) ist \(C_\lambda = g_{0\lambda}g_{1\lambda}\). Ferner ist
\[-(5, 67)c_{0567}c_{1567}C_5 = \sum\limits_\lambda{}_2^4(\lambda, 67)g_{0\lambda}g_{1\lambda}c_{0\lambda67}c_{1\lambda67}.\]
Nach Formel \Go{de-q-F36-6-6}{(6.)} ist aber
\[\sum g_{0\lambda}g_{1\lambda}\vartheta_{k0\lambda}(u)\vartheta_{k1\lambda}(u) = 0,\]
und mithin für \(u = [67]\)
\[\sum\limits_\lambda{}_2^5(\lambda, 67)g_{0\lambda}g_{1\lambda}c_{0\lambda67}c_{1\lambda67} = 0,\]
also \(C_5 = g_{05}g_{15}\). Folglich ist\FA{q-F36-6-12}
\[\left\{\begin{aligned} &4(\sigma(v)\sigma_{\alpha\beta}(v)\psi_{\alpha\beta}(u) - \sigma(u)\sigma_{\alpha\beta}(u)\psi_{\alpha\beta}(v)) \\ = {}&\sum\limits_\lambda(\sigma_{\alpha\lambda}(u + v)\sigma_{\beta\lambda}(u - v) - \sigma_{\beta\lambda}(u + v)\sigma_{\alpha\lambda}(u - v)). \end{aligned}\right. \tag{12.}\] \NFolio{F36}{62}Daraus ergiebt sich für \(v = du\)
\[2\psi_{\alpha\beta}(u)du_{\alpha\beta} = \sum\limits_\lambda(\sigma_{\beta\lambda}(u)d\sigma_{\alpha\lambda}(u) - \sigma_{\alpha\lambda}(u)d\sigma_{\beta\lambda}(u)),\]
also nach Formel \Go{de-q-F36-6-6}{(6.)}\FA{q-F36-6-13}
\[\psi_{\alpha\beta}(u)du_{\alpha\beta} = \sum\limits_\lambda\sigma_{\beta\lambda}(u)d\sigma_{\alpha\lambda}(u) = -\sum\limits_\lambda\sigma_{\alpha\lambda}(u)d\sigma_{\beta\lambda}(u). \tag{13.}\]

Wenn man zu der Gleichung \Go{de-q-F36-6-11}{(11.)} diejenige addirt, welche durch Vertauschung von \(u\) mit \(v\) aus ihr hervorgeht, so erhält man, falls man \(r\) durch \([1r]\) ersetzt,\FA{q-F36-6-14}
\[\left\{\begin{aligned} &-8(\vartheta_k(v)\vartheta_{k01}(v)\vartheta_{k23}(u)\vartheta_{k0123}(u) + \vartheta_k(u)\vartheta_{k01}(u)\vartheta_{k23}(v)\vartheta_{k0123}(v)) \\ = {}&\sum(1, 0r)(r, 023r)(1 + (k)(kr1))\vartheta_{kr023}(0)\vartheta_{kr123}(0)\vartheta_{kr0}(u + v)\vartheta_{kr1}(u - v). \end{aligned}\right. \tag{14.}\]
Hier durchläuft \(r\) nur solche Charakteristiken, für welche \([kr023]\), \([kr123]\) und \([kr1]\), und folglich auch \([kr0]\) gerade ist. Mithin ist \(r = [\alpha\beta\gamma]\), wo keiner der drei Indices gleich 0 oder 1 ist.

Ersetzt man ferner in der Formel \Go{de-q-F36-6-10}{(10.)} \([r]\) durch \([1r]\), und setzt man \(u' = 0\), \(v' = 0\), \(w = [01]\), so erhält man
\[8\vartheta_k(v)\vartheta_{k01}(v)\vartheta_k(u)\vartheta_{k01}(u) = \sum\limits_r(1r, 0r)\vartheta_{kr0}(0)\vartheta_{kr1}(0)\vartheta_{kr0}(u + v)\vartheta_{kr1}(u - v),\]
und wenn man \(u\) mit \(v\) vertauscht und die neue Gleichung zur ursprünglichen addirt,\FA{q-F36-6-15}
\[\left\{\begin{aligned} &16\vartheta_k(v)\vartheta_{k01}(v)\vartheta_k(u)\vartheta_{k01}(u) \\ = {}&\sum\limits_r(1r, 0r)(1 + (k)(kr1))\vartheta_{kr0}(0)\vartheta_{kr1}(0)\vartheta_{kr0}(u + v)\vartheta_{kr1}(u - v). \end{aligned}\right. \tag{15.}\]
Auch hier kann nur \([r] = [\alpha\beta\gamma]\) sein, wo keiner der drei Indices gleich 0 oder 1 ist.

Man multiplicire nun die Gleichung \Go{de-q-F36-6-14}{(14.)} mit \(-(567, 4)g_{04}g_{14}\) und bilde daraus zwei andere Gleichungen durch cyklische Permutation der Indices 2, 3, 4. Man multiplicire die Gleichung \Go{de-q-F36-6-15}{(15.)} mit \((567, 234)g_{0234}g_{1234}\), addire die vier so erhaltenen Gleichungen und dividire die Summe durch \(2\varepsilon_{01}(k567)c_{0234}c_{1234}\). Nach Formel \Go{de-q-F36-6-4}{(4.)} erhält man dann
\[4g_{01}(\vartheta_k(v)\vartheta_{k01}(v)\psi_{01}(u) + \vartheta_k(u)\vartheta_{k01}(u)\psi_{01}(v)) = \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma}C_{\alpha\beta\gamma}\vartheta_{k0\alpha\beta\gamma}(u + v)\vartheta_{k1\alpha\beta\gamma}(u - v),\]
wo
\[\begin{aligned} -\varepsilon_{01}(k567)(1\alpha\beta\gamma, 0a\beta\gamma)c_{0234}c_{1234}C_{\alpha\beta\gamma} = {}&(567, 2)(\alpha\beta\gamma, 34)g_{02}g_{12}\vartheta_{k034\alpha\beta\gamma}(0)\vartheta_{k134\alpha\beta\gamma}(0) \\ &+ (567, 3)(\alpha\beta\gamma, 24)g_{03}g_{13}\vartheta_{k024\alpha\beta\gamma}(0)\vartheta_{k124\alpha\beta\gamma}(0) \\ &+ (567, 4)(\alpha\beta\gamma, 23)g_{04}g_{14}\vartheta_{k023\alpha\beta\gamma}(0)\vartheta_{k123\alpha\beta\gamma}(0) \\ &- (567, 234)g_{0234}g_{1234}\vartheta_{k0\alpha\beta\gamma}(0)\vartheta_{k1\alpha\beta\gamma}(0). \end{aligned}\text{\Sic{f312}}\]
Daher ist \(C_{234} = g_{0234}g_{1234}\) und
\[\begin{aligned} -(5, 01)(235, 45)c_{0234}c_{1234}C_{235} = {}&(2, 45)g_{02}g_{12}c_{0245}c_{1245} \\ &+ (3, 45)g_{03}g_{13}c_{0345}c_{1345} + (4, 01)(234, 45)g_{0234}g_{1234}c_{0235}c_{1235}. \end{aligned}\] \NFolio{F36}{63}Setzt man aber in der Formel \Go{de-q-F36-6-9}{(9.)} \(u = [45]\), so erhält man
\[\begin{aligned} (2, 45)g_{02}g_{12}c_{0245}c_{1245} &+ (3, 45)g_{03}g_{13}c_{0345}c_{1345} \\ &+ (4, 01)(234, 45)g_{0234}g_{1234}c_{0235}c_{1235} + (5, 01)(235, 45)g_{0235}g_{1235}c_{0234}c_{1234} = 0, \end{aligned}\]
und folglich ist \(C_{235} = g_{0235}g_{1235}\). In derselben Weise findet man \(C_{\alpha\beta\gamma} = g_{0\alpha\beta\gamma}g_{1\alpha\beta\gamma}\), falls zwei der Indices \(\alpha\), \(\beta\), \(\gamma\) gleich 2, 3, 4 sind. Dass diese Gleichung aber auch richtig ist, falls keiner oder nur einer jener Indices gleich 2, 3, 4 ist, erkennt man am einfachsten, indem man in der entwickelten Gleichung \(u\) um \([01]\) vermehrt, und dann die Relation \Go{de-q-F36-2-4}{(4.)} \Go{de-F36-s2}{§ 2} benutzt. So findet man, dass z. B. \(C_{467} = -(jk, 01)C_{235}\) und \(C_{567} = -(jk, 01)C_{234}\) ist. Folglich ergiebt sich die Gleichung\FA{q-F36-6-16}
\[4(\sigma(v)\sigma_{\varkappa\lambda}(v)\psi_{\varkappa\lambda}(u) + \sigma(u)\sigma_{\varkappa\lambda}(u)\psi_{\varkappa\lambda}(v)) = \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma}\sigma_{\varkappa\alpha\beta\gamma}(u + v)\sigma_{\lambda\alpha\beta\gamma}(u - v). \tag{16.}\]
Man kann dieselbe nach \Go{de-q-F36-2-4}{(4.)} \Go{de-F36-s2}{§ 2} auch so schreiben:
\[\begin{aligned} 4(\sigma(v)\sigma_{\varkappa\lambda}(v)\psi_{\varkappa\lambda}(u) &+ \sigma(u)\sigma_{\varkappa\lambda}(u)\psi_{\varkappa\lambda}(v)) \\ &= \mathop{\mathfrak{S}'}\limits_{\alpha,\beta,\gamma}(\sigma_{\varkappa\alpha\beta\gamma}(u + v)\sigma_{\lambda\alpha\beta\gamma}(u - v) - \sigma_{\lambda\alpha\beta\gamma}(u + v)\sigma_{\varkappa\alpha\beta\gamma}(u - v)). \end{aligned}\]
Durch den Strich beim Summenzeichen wird hier angedeutet, dass für \(\alpha\), \(\beta\), \(\gamma\) von je zwei Systemen von drei Indices, die mit \(\varkappa\), \(\lambda\) zusammen alle acht Indices bilden, nur das eine zu setzen ist. Speciell ist für \(u = v\)\FA{q-F36-6-17}
\[8\sigma(u)\sigma_{\varkappa\lambda}(u)\psi_{\varkappa\lambda}(u) = \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma}f_{\lambda\alpha\beta\gamma}\sigma_{\varkappa\alpha\beta\gamma}(2u) = -\mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma}f_{\varkappa\alpha\beta\gamma}\sigma_{\lambda\alpha\beta\gamma}(2u). \tag{17.}\]
Die Formeln \Go{de-q-F36-6-12}{(12.)}, \Go{de-q-F36-6-13}{(13.)}, \Go{de-q-F36-6-16}{(16.)} und \Go{de-q-F36-6-17}{(17.)} zeigen, dass \(\psi_{\varkappa\lambda}\) zu jedem der sechs von \(\varkappa\), \(\lambda\) verschiedenen Indices in derselben Beziehung steht, was aus den unsymmetrischen Gleichungen \Go{de-q-F36-6-4}{(4.)} und \Go{de-q-F36-6-7}{(7.)} nicht hervorgeht. Aus den Formeln \Go{de-q-F36-6-6}{(6.)} und \Go{de-q-F36-6-13}{(13.)} ergiebt sich noch die Relation
\[\varphi(u)d\sigma_{\alpha\beta}(u) - \frac{1}{2}\sigma_{\alpha\beta}(u)d\varphi(u) = \sum\limits_\lambda\sigma_{\alpha\lambda}(u)\psi_{\beta\lambda}(u)du_{\beta\lambda} = \sum\limits_\lambda\sigma_{\beta\lambda}(u)\psi_{\alpha\lambda}(u)du_{\alpha\lambda}. \tag{18.}\]

\Head{\SecMark{F36-s7}{§ 7. Die Function ψαβγδ(u)}§ 7.}
\Head{\Sperr{Die Function} \(\psi_{\alpha\beta\gamma\delta}(u)\).}
Setzt man in der Formel \Go{de-q-F36-2-6}{(6.)} \Go{de-F36-s2}{§ 2} \(a = [0]\), \(v = [13]\), \(w = [23]\), so erhält man
\[\sum\limits_\lambda{}_4^7(\lambda, \lambda123)c_{013\lambda}c_{023\lambda}\vartheta_{k0\lambda}(u)\vartheta_{k012\lambda}(u) = 0.\]
In der Function
\[\sum\limits_\lambda{}_4^7(\lambda, \lambda123)c_{012\lambda}c_{013\lambda}c_{023\lambda}\vartheta_{k0\lambda}(u)\frac{\vartheta_{k123\lambda}}{c_{123\lambda}}\text{\Sic{f313}}\]
verschwinden daher die Glieder der ersten Dimension. Schafft man die Nenner weg, so erhält man \(\sum g_{0,\lambda,123}\vartheta_{k0\lambda}(u)\vartheta_{k123\lambda}(u)\) oder bis auf einen constanten Factor \(\psi_{0123}(u) = \sum\limits_\lambda\sigma_{0\lambda}(u)\sigma_{\lambda123}(u)\). Die Thetafunction zweiten Grades \NFolio{F36}{64}mit der Charakteristik \([\alpha\beta\gamma\delta]\)\FA{q-F36-7-1}
\[\psi_{\alpha\beta\gamma\delta}(u) = \sum\limits_\lambda\sigma_{\alpha\lambda}(u)\sigma_{\lambda\beta\gamma\delta}(u) \tag{1.}\]
ist also bis auf einen constanten Factor durch die Bedingung bestimmt, dass ihre Entwicklung nach Potenzen von \(u\) mit den Gliedern der dritten Dimension anfängt. Daher kann sich \(\psi_{4567} = \sum\sigma_{4\lambda}\sigma_{\lambda567}\) von \(\psi_{0123}\) nur durch einen constanten Factor unterscheiden. Setzt man \(u = [04]\), so findet man denselben gleich \(-1\). Ebenso ist allgemein (vgl. Formel \Go{de-q-F36-4-14}{(14.)} \Go{de-F36-s4}{§ 4})\FA{q-F36-7-2}
\[\psi_{\alpha\beta\gamma\delta}(u) = \mp\psi_{\varkappa\lambda\mu\nu}(u). \tag{2.}\]
Aus dieser Gleichung geht hervor, dass \(\psi_{\alpha\beta\gamma\delta}\) das Zeichen wechselt, falls man zwei der Indices unter einander vertauscht. Ich setze fest, dass \(\psi_{\alpha\beta\gamma\delta}\) ebenso wie \(\psi_{\alpha\beta}\) verschwindet, falls die Indices nicht alle von einander verschieden sind. Aus den Gleichungen \(\psi_{0123} = -\psi_{1023}\) und \(\psi_{0123} = -\psi_{4567}\) folgt
\[\sum\limits_\lambda{}_4^7(\sigma_{0\lambda}\sigma_{\lambda123} + \sigma_{1\lambda}\sigma_{\lambda023}) = 0 \tag{3.}\]
und
\[\sum\limits_\lambda{}_5^7\sigma_{0\lambda}\sigma_{\lambda123} + \sum\limits_\lambda{}_1^3\sigma_{4\lambda}\sigma_{\lambda567} = 0. \tag{4.}\]
Ich knüpfe hieran noch die Herleitung zweier fünfgliedrigen Relationen zweiten Grades. Nach Formel \Go{de-q-F36-6-9}{(9.)} \Go{de-F36-s6}{§ 6} ist
\[\sum\limits_\varkappa\sigma_{\varkappa\lambda12}\sigma_{012\varkappa} = \sigma_{01}\sigma_{1\lambda} + \sigma_{02}\sigma_{2\lambda}\]
und mithin
\[\sum\limits_{\varkappa,\lambda}\sigma_{\varkappa\lambda12}\sigma_{012\varkappa}\sigma_{012\lambda} = \sigma_{01}(\sum\limits_\lambda\sigma_{1\lambda}\sigma_{012\lambda}) + \sigma_{02}(\sum\limits_\lambda\sigma_{2\lambda}\sigma_{012\lambda}).\]
Da aber \(\sigma_{\varkappa\lambda12} = -\sigma_{\lambda\varkappa12}\) ist, so heben sich in der Summe linker Hand die Glieder paarweise auf, und folglich ist
\[\sigma_{10}\sigma_{12}(\sum\sigma_{1\lambda}\sigma_{012\lambda}) + \sigma_{20}\sigma_{21}(\sum\sigma_{2\lambda}\sigma_{012\lambda}) = 0.\]
Vertauscht man 0 mit 1 und 0 mit 2 und addirt die beiden so erhaltenen Gleichungen zu der ursprünglichen, so erhält man \(\sum\sigma_{0\lambda}\sigma_{012\lambda} = 0\) und allgemein\FA{q-F36-7-5}
\[\sum\limits_\lambda\sigma_{\alpha\lambda}(u)\sigma_{\lambda\alpha\beta\gamma}(u) = 0. \tag{5.}\]
Dieser Formel zufolge gilt die Gleichung \Go{de-q-F36-7-1}{(1.)} auch dann, wenn die Indices \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) nicht alle unter einander verschieden sind. Nach Formel \Go{de-q-F36-5-2}{(2.)} \Go{de-F36-s5}{§ 5} ist \(\sigma_{0126} = -\sigma_{3457}\) und \(\sigma_{0127} = \sigma_{3456}\) und folglich\FA{q-F36-7-6}
\[\sum\limits_\lambda\sigma_{012\lambda}(u)\sigma_{345\lambda}(u) = 0. \tag{6.}\]
Aus der Gleichung \(\psi_{2345} = \psi_{1067}\) ergiebt sich
\[\sigma_{20}\sigma_{0345} + \sum\limits_\varkappa{}_5^7\sigma_{2\varkappa}\sigma_{34\varkappa5} = -\sigma_{13}\sigma_{1245} + \sigma_{14}\sigma_{1235} - \sigma_{15}\sigma_{1234}\]
und allgemein für \(\lambda = 5,\penalty300  6,\penalty300  7\)
\[\sigma_{02}\sigma_{034\lambda} + \sum\limits_\varkappa{}_5^7\sigma_{2\varkappa}\sigma_{34\varkappa\lambda} = -\sigma_{13}\sigma_{124\lambda} + \sigma_{14}\sigma_{123\lambda} - \sigma_{1234}\sigma_{1\lambda}.\] \NFolio{F36}{65}Diese Formel gilt auch für \(\lambda = 3, 4\), und wenn man sie mit \(\sigma_{012\lambda}\) multiplicirt, für jeden Werth von \(\lambda\). Summirt man nach \(\lambda\), so erhält man nach \Go{de-q-F36-7-5}{(5.)}
\[\sigma_{02}(\sum\sigma_{012\lambda}\sigma_{034\lambda}) + \sum\limits_\varkappa{}_5^7\sigma_{2\varkappa}(\sum\limits_\lambda\sigma_{012\lambda}\sigma_{34\varkappa\lambda}) = -\sigma_{13}(\sum\sigma_{012\lambda}\sigma_{124\lambda}) + \sigma_{14}(\sum\sigma_{012\lambda}\sigma_{123\lambda}).\]
Nach Formel \Go{de-q-F36-7-6}{(6.)} ist \(\sum\limits_\lambda\sigma_{012\lambda}\sigma_{34\varkappa\lambda} = 0\) für \(\varkappa = 5,\penalty300  6,\penalty300  7\). Nach Gleichung \Go{de-q-F36-6-9}{(9.)} \Go{de-F36-s6}{§ 6} ergiebt sich daher
\[\sigma_{02}(\sum\sigma_{012\lambda}\sigma_{034\lambda}) = \sigma_{13}(\sigma_{01}\sigma_{41} + \sigma_{02}\sigma_{42}) - \sigma_{14}(\sigma_{01}\sigma_{31} + \sigma_{02}\sigma_{32}),\]
und folglich ist\FA{q-F36-7-7}
\[\sum\limits_\lambda\sigma_{012\lambda}(u)\sigma_{034\lambda}(u) = \sigma_{13}(u)\sigma_{24}(u) - \sigma_{14}(u)\sigma_{23}(u), \tag{7.}\]
wo links der Index 0 nur scheinbar bevorzugt ist und ohne Aenderung der Summe durch 5, 6 oder 7 ersetzt werden kann. Endlich will ich noch erwähnen, dass die Function
\[\psi_{\alpha\beta\varkappa\lambda,\gamma\delta\varkappa\lambda}(u) = \sigma_{\alpha\varkappa}(u)\sigma_{\varkappa\beta\gamma\delta}(u) + \sigma_{\beta\varkappa}(u)\sigma_{\varkappa\alpha\delta\gamma}(u) - \sigma_{\gamma\lambda}(u)\sigma_{\lambda\delta\alpha\beta}(u) - \sigma_{\delta\lambda}(u)\sigma_{\lambda\gamma\beta\alpha}(u) \tag{8.}\]
mit der Charakteristik \([\alpha\beta\gamma\delta]\) bis auf einen constanten Factor durch die Bedingung bestimmt ist, dass ihre Entwicklung an der Stelle \([\alpha\beta\varkappa\lambda]\) (und folglich auch an der Stelle \([\gamma\delta\varkappa\lambda]\)) mit den Gliedern der dritten Dimension anfängt. Dieselbe wechselt das Zeichen, wenn man \(\alpha\) mit \(\beta\) (oder \(\gamma\) mit \(\delta\)) vertauscht, und hat die Eigenschaften
\[\psi_{\alpha\beta\varkappa\lambda,\gamma\delta\varkappa\lambda} = \psi_{\alpha\beta\lambda\varkappa,\gamma\delta\lambda\varkappa} = -\psi_{\gamma\delta\varkappa\lambda,\alpha\beta\varkappa\lambda} = \mp\psi_{\varkappa\lambda\alpha\beta,\mu\nu\alpha\beta}, \tag{9.}\]
aus denen sich acht verschiedene Darstellungen für jene Function ergeben.

\Head{\SecMark{F36-s8}{§ 8. Determinanten, deren Elemente ungerade Sigmafunctionen sind}§ 8.}
\Head{Determinanten, deren Elemente ungerade Sigmafunctionen sind.}
Ich gehe nun dazu über, die Bedeutung des entwickelten Formelsystems darzulegen. Dabei gehe ich aus von den vier Formeln\FA{q-F36-8-1}
\[\left\{\begin{aligned} \sum\sigma_{012\lambda}^2 &= \varphi - \sigma_{12}^2 - \sigma_{20}^2 - \sigma_{01}^2, \\ \sum\sigma_{012\lambda}\sigma_{013\lambda} &= -\sigma_{02}\sigma_{03} - \sigma_{12}\sigma_{13}, \\ \sum\sigma_{012\lambda}\sigma_{034\lambda} &= \sigma_{13}\sigma_{24} - \sigma_{14}\sigma_{23}, \\ \sum\sigma_{012\lambda}\sigma_{345\lambda} &= 0. \end{aligned}\right. \tag{1.}\]
Jede der vier Determinanten
\[\begin{vmatrix} \sqrt{\varphi} & \sigma_{01} & \sigma_{02} \\ \sigma_{10} & \sqrt{\varphi} & \sigma_{12} \\ \sigma_{20} & \sigma_{21} & \sqrt{\varphi} \end{vmatrix}, \quad \begin{vmatrix} \sqrt{\varphi} & \sigma_{01} & \sigma_{03} \\ \sigma_{10} & \sqrt{\varphi} & \sigma_{13} \\ \sigma_{20} & \sigma_{21} & \sigma_{23} \end{vmatrix}, \quad \begin{vmatrix} \sqrt{\varphi} & \sigma_{03} & \sigma_{04} \\ \sigma_{10} & \sigma_{13} & \sigma_{14} \\ \sigma_{20} & \sigma_{23} & \sigma_{24} \end{vmatrix}, \quad \begin{vmatrix} \sigma_{03} & \sigma_{04} & \sigma_{05} \\ \sigma_{13} & \sigma_{14} & \sigma_{15} \\ \sigma_{23} & \sigma_{24} & \sigma_{25} \end{vmatrix}\] \NFolio{F36}{66}lässt sich auf die Form \(A + B\sqrt{\varphi}\) bringen, wo \(A\) und \(B\) eindeutige Functionen sind. Die Coefficienten \(B\) von \(\sqrt{\varphi}\) sind der Reihe nach gleich
\[\varphi - \sigma_{12}^2 - \sigma_{20}^2 - \sigma_{01}^2, \quad -\sigma_{02}\sigma_{03} - \sigma_{12}\sigma_{13}, \quad \sigma_{13}\sigma_{24} - \sigma_{14}\sigma_{23}, \quad 0,\]
also gleich den rechten Seiten jener vier Formeln. Ich setze
\[s_{\alpha\alpha} = s = \sqrt{\varphi(u)}, \quad s_{\alpha\beta} = \sigma_{\alpha\beta}(u), \tag{2.}\]
und bezeichne z. B. die Determinante dritten Grades
\[|s_{\nu\nu'}| \qquad \left(
\begin{array}{l} \nu = \alpha, \beta, \gamma \\ \nu' = \alpha', \beta', \gamma' \end{array}\right)\]
kurz mit \(s\left(\begin{array}{ccc} \alpha' & \beta' & \gamma' \\ \alpha & \beta & \gamma \end{array}\right)\). Ist \(C = A + Bs\), wo \(A\) und \(B\) eindeutige Functionen sind, so werde ich den Theil \(A\) mit dem Symbol \(\mathfrak{A}(C)\), den Theil \(B\) mit \(\mathfrak{B}(C)\) bezeichnen. Dann lassen sich jene Formeln dahin zusammenfassen, dass\FA{q-F36-8-3}
\[\sum\limits_\lambda\sigma_{\alpha\beta\gamma\lambda}(u)\sigma_{\alpha'\beta'\gamma'\lambda}(u) = \mathfrak{B}s\left(\begin{array}{ccc} \alpha' & \beta' & \gamma' \\ \alpha & \beta & \gamma \end{array}\right) \tag{3.}\]
ist. Der Relation \Go{de-q-F36-7-1}{(1.)} \Go{de-F36-s7}{§ 7} zufolge ist
\[\begin{gathered} \sum\limits_\lambda\sigma_{\alpha'\beta'\gamma'\lambda}\psi_{\alpha\beta\gamma\lambda} = \sum\limits_\varkappa\sigma_{\alpha\varkappa}(\sum\limits_\lambda\sigma_{\varkappa\beta\gamma\lambda}\sigma_{\alpha'\beta'\gamma'\lambda}) \\ = \sum\limits_\varkappa\sigma_{\varkappa\alpha}\mathfrak{B}%
. \end{gathered}\]
Nach Formel \Go{de-q-F36-6-6}{(6.)} \Go{de-F36-s6}{§ 6} ist aber \(\sum\limits_\varkappa\sigma_{\varkappa\alpha}s_{\varkappa\beta} = ss_{\alpha\beta}\) (auch wenn \(\alpha = \beta\) ist), und folglich ist\FA{q-F36-8-4}
\[\sum\limits_\lambda\sigma_{\alpha'\beta'\gamma'\lambda}(u)\psi_{\alpha\beta\gamma\lambda}(u) = \mathfrak{A}s\left(\begin{array}{ccc} \alpha' & \beta' & \gamma' \\ \alpha & \beta & \gamma \end{array}\right). \tag{4.}\]
Beiläufig ergiebt sich daraus die Gleichung\FA{q-F36-8-5}
\[\sum\limits_\lambda\sigma_{\alpha'\beta'\gamma'\lambda}(u)\psi_{\alpha\beta\gamma\lambda}(u) = \sum\limits_\lambda\sigma_{\alpha\beta\gamma\lambda}(u)\psi_{\alpha'\beta'\gamma'\lambda}(u). \tag{5.}\]
Z. B. ist
\[%
 = \psi_{0126}\sigma_{0127} - \psi_{0127}\sigma_{0126}. \tag{6.}\]
Ich setze jetzt
\[F_{\alpha\beta\gamma\delta}(u) = \psi_{\alpha\beta\gamma\delta}(u) + \sqrt{\varphi(u)}\sigma_{\alpha\beta\gamma\delta}(u), \tag{7.}\]
also nach Formel \Go{de-q-F36-5-2}{(2.)} \Go{de-F36-s5}{§ 5} und \Go{de-q-F36-7-2}{(2.)} \Go{de-F36-s7}{§ 7}\FA{q-F36-8-8}
\[\pm F_{\varkappa\lambda\mu\nu}(u) = -\psi_{\alpha\beta\gamma\delta}(u) + \sqrt{\varphi(u)}\sigma_{\alpha\beta\gamma\delta}(u). \tag{8.}\] \NFolio{F36}{67}Addirt man dann die Formel \Go{de-q-F36-8-3}{(3.)}, mit \(s\) multiplicirt, zu der Formel \Go{de-q-F36-8-4}{(4.)}, so erhält man\FA{q-F36-8-9}
\[\sum\limits_\lambda\sigma_{\alpha'\beta'\gamma'\lambda}(u)F_{\alpha\beta\gamma\lambda}(u) = s\left(\begin{array}{ccc} \alpha' & \beta' & \gamma' \\ \alpha & \beta & \gamma \end{array}\right), \tag{9.}\]
und weil \(\sqrt{\varphi}\) irrational ist, so folgen aus dieser Gleichung wieder umgekehrt jene beiden Formeln. Ferner ist
\[\sum\limits_\lambda\psi_{\lambda\alpha\beta\gamma}\psi_{\lambda\alpha'\beta'\gamma'} = \sum\limits_{\lambda,\mu,\nu}\sigma_{\lambda\mu}\sigma_{\mu\alpha\beta\gamma}\sigma_{\lambda\nu}\sigma_{\nu\alpha'\beta'\gamma'}.\]
Nun ist aber \(\sum\limits_\lambda\sigma_{\lambda\mu}\sigma_{\lambda\nu} = 0\) oder \(\varphi\), je nachdem \(\mu\) von \(\nu\) verschieden ist oder nicht, und mithin ist\FA{q-F36-8-10}
\[\sum\limits_\lambda\psi_{\alpha\beta\gamma\lambda}(u)\psi_{\alpha'\beta'\gamma'\lambda}(u) = \varphi(u)\sum\limits_\lambda\sigma_{\alpha\beta\gamma\lambda}(u)\sigma_{\alpha'\beta'\gamma'\lambda}(u). \tag{10.}\]
Aus den Gleichungen \Go{de-q-F36-8-9}{(9.)} und \Go{de-q-F36-8-10}{(10.)} folgt\FA{q-F36-8-11}
\[\sum\limits_\lambda\psi_{\alpha'\beta'\gamma'\lambda}(u)F_{\alpha\beta\gamma\lambda}(u) = s\ldotp s\left(\begin{array}{ccc} \alpha' & \beta' & \gamma' \\ \alpha & \beta & \gamma \end{array}\right). \tag{11.}\]
Die beiden Relationen \Go{de-q-F36-8-9}{(9.)} und \Go{de-q-F36-8-11}{(11.)} werden vollständig ersetzt durch die beiden Gleichungen\FA{q-F36-8-12}
\[\sum\limits_\lambda F_{\alpha\beta\gamma\lambda}(u)F_{\alpha'\beta'\gamma'\lambda}(u) = 2s\ldotp s\left(\begin{array}{ccc} \alpha' & \beta' & \gamma' \\ \alpha & \beta & \gamma \end{array}\right) \tag{12.}\]
und
\[\sum\limits_\lambda F_{\alpha'\beta'\gamma'\lambda}(\psi_{\alpha\beta\gamma\lambda} - s\sigma_{\alpha\beta\gamma\lambda}) = 0.\]
Letztere kann man mit Hülfe der Beziehung \Go{de-q-F36-8-8}{(8.)} auf die Gestalt bringen\FA{q-F36-8-13}
\[F_{\alpha\beta\gamma\varkappa}F_{\lambda\mu\nu\varrho} + F_{\alpha\beta\gamma\lambda}F_{\mu\nu\varrho\varkappa} + F_{\alpha\beta\gamma\mu}F_{\nu\varrho\varkappa\lambda} + F_{\alpha\beta\gamma\nu}F_{\varrho\varkappa\lambda\mu} + F_{\alpha\beta\gamma\varrho}F_{\varkappa\lambda\mu\nu} = 0. \tag{13.}\]
und sie gilt, gleichgültig ob die Indices verschieden sind oder nicht. Aus den beiden Gleichungen \Go{de-q-F36-8-12}{(12.)} und \Go{de-q-F36-8-13}{(13.)} ergeben sich wieder die vier ursprünglichen Gleichungen \Go{de-q-F36-8-3}{(3.)}, \Go{de-q-F36-8-4}{(4.)}, \Go{de-q-F36-8-5}{(5.)} und \Go{de-q-F36-8-10}{(10.)}.

Nach Formel \Go{de-q-F36-7-1}{(1.)} \Go{de-F36-s7}{§ 7} ist
\[\sum\limits_\varkappa\sigma_{\alpha\varkappa}\psi_{\varkappa\beta\gamma\delta} = \sum\limits_{\varkappa,\lambda}\sigma_{\alpha\varkappa}\sigma_{\varkappa\lambda}\sigma_{\lambda\beta\gamma\delta},\]
also nach Formel \Go{de-q-F36-5-5}{(5.)} \Go{de-F36-s5}{§ 5} und \Go{de-q-F36-6-6}{(6.)} \Go{de-F36-s6}{§ 6}\FA{q-F36-8-14}
\[\sum\limits_\lambda\sigma_{\alpha\lambda}(u)\psi_{\lambda\beta\gamma\delta}(u) = \varphi(u)\sigma_{\alpha\beta\gamma\delta}(u), \tag{14.}\]
und folglich nach Gleichung \Go{de-q-F36-7-1}{(1.)} \Go{de-F36-s7}{§ 7}\FA{q-F36-8-15}
\[\sum\limits_\lambda s_{\alpha\lambda}F_{\lambda\beta\gamma\delta} = 2sF_{\alpha\beta\gamma\delta}. \tag{15.}\]
Diese Gleichungen gelten ganz allgemein, ob die Indices verschieden sind oder nicht. Subtrahirt man von der Formel \Go{de-q-F36-8-14}{(14.)} die mit \(s\) multiplicirte \NFolio{F36}{68}Formel \Go{de-q-F36-7-1}{(1.)} \Go{de-F36-s7}{§ 7}, so findet man die Gleichung
\[\sum\limits_\lambda s_{\alpha\lambda}(\psi_{\lambda\beta\gamma\delta} - s\sigma_{\lambda\beta\gamma\delta}) = 0,\]
die man mit Hülfe der Beziehung \Go{de-q-F36-8-8}{(8.)} auf die Form bringen kann\FA{q-F36-8-16}
\[s_{\alpha\varkappa}F_{\lambda\mu\nu\varrho} + s_{\alpha\lambda}F_{\mu\nu\varrho\varkappa} + s_{\alpha\mu}F_{\nu\varrho\varkappa\lambda} + s_{\alpha\nu}F_{\varrho\varkappa\lambda\mu} + s_{\alpha\varrho}F_{\varkappa\lambda\mu\nu} = 0. \tag{16.}\]
Entwickelt man die Determinante vierten Grades \(s\left(\begin{array}{cccc} \alpha' & \beta' & \gamma' & \delta' \\ \alpha & \beta & \gamma & \delta \end{array}\right)\) nach den in der ersten Colonne stehenden Elementen, so erhält man nach Formel \Go{de-q-F36-8-12}{(12.)}
\[\frac{1}{2s}\sum\limits_\lambda F_{\beta'\gamma'\delta'\lambda}(s_{\alpha'\alpha}F_{\beta\gamma\delta\lambda} - s_{\alpha'\beta}F_{\alpha\gamma\delta\lambda} + s_{\alpha'\gamma}F_{\alpha\beta\delta\lambda} - s_{\alpha'\delta}F_{\alpha\beta\gamma\lambda}).\]
Nach \Go{de-q-F36-8-16}{(16.)} und \Go{de-q-F36-8-15}{(15.)} ist dieser Ausdruck gleich
\[-\frac{1}{2s}\sum\limits_\lambda F_{\beta'\gamma'\delta'\lambda}s_{\alpha'\lambda}F_{\alpha\beta\gamma\delta} = F_{\alpha\beta\gamma\delta}F_{\alpha'\beta'\gamma'\delta'}.\]
Demnach ergiebt sich die Gleichung\FA{q-F36-8-17}
\[s\left(\begin{array}{cccc} \alpha' & \beta' & \gamma' & \delta' \\ \alpha & \beta & \gamma & \delta \end{array}\right) = F_{\alpha\beta\gamma\delta}F_{\alpha'\beta'\gamma'\delta'}. \tag{17.}\]
Z. B. ist\FA{q-F36-8-18}
\[\sigma\left(\begin{array}{cccc} 0 & 1 & 2 & 3 \\ 4 & 5 & 6 & 7 \end{array}\right) = \sigma_{0123}^2\varphi - \psi_{0123}^2 \tag{18.}\]
und\FA{q-F36-8-19}
\[\begin{vmatrix} \sqrt{\varphi} & \sigma_{\alpha\beta} & \sigma_{\alpha\gamma} & \sigma_{\alpha\delta} \\ \sigma_{\beta\alpha} & \sqrt{\varphi} & \sigma_{\beta\gamma} & \sigma_{\beta\delta} \\ \sigma_{\gamma\alpha} & \sigma_{\gamma\beta} & \sqrt{\varphi} & \sigma_{\gamma\delta} \\ \sigma_{\delta\alpha} & \sigma_{\delta\beta} & \sigma_{\delta\gamma} & \sqrt{\varphi} \end{vmatrix} = (\psi_{\alpha\beta\gamma\delta} + \sqrt{\varphi}\sigma_{\alpha\beta\gamma\delta})^2. \tag{19.}\]
Vergleicht man hier auf beiden Seiten die Coefficienten von \(\sqrt{\varphi}\), so erhält man\FA{q-F36-8-20}
\[\sigma_{\alpha\beta\gamma\delta}\psi_{\alpha\beta\gamma\delta} = \sigma_{\gamma\delta}\sigma_{\delta\beta}\sigma_{\beta\gamma} + \sigma_{\gamma\delta}\sigma_{\delta\alpha}\sigma_{\alpha\gamma} + \sigma_{\beta\delta}\sigma_{\delta\alpha}\sigma_{\alpha\beta} + \sigma_{\beta\gamma}\sigma_{\gamma\alpha}\sigma_{\alpha\beta}. \tag{20.}\]
Endlich ist die Determinante fünften Grades
\[s\left(\begin{array}{ccccc} \alpha' & \beta' & \gamma' & \delta' & \varepsilon' \\ \alpha & \beta & \gamma & \delta & \varepsilon \end{array}\right) = 0. \tag{21.}\]
Denn entwickelt man sie nach den Elementen der ersten Colonne, so erhält man nach \Go{de-q-F36-8-17}{(17.)} und \Go{de-q-F36-8-16}{(16.)}
\[F_{\beta'\gamma'\delta'\varepsilon'}(s_{\alpha'\alpha}F_{\beta\gamma\delta\varepsilon} + s_{\alpha'\beta}F_{\gamma\delta\varepsilon\beta} + \cdots + s_{\alpha'\varepsilon}F_{\alpha\beta\gamma\delta}) = 0.\text{\Sic{f314}}\]
In dem symmetrischen System
\[s_{\alpha\beta} \qquad (\alpha, \beta = 0, 1, \ldots 7) \tag{22.}\]
verschwinden also alle Determinanten fünften und höheren Grades, aber keine Determinante vierten Grades, oder der \emph{Rang} dieses Systems ist gleich 4.

\NFolio{F36}{69}In Folge der Formeln
\[\sum\limits_\lambda\sigma_{\alpha\lambda}^2 = \varphi, \quad \sum\limits_\lambda\sigma_{\alpha\lambda}\sigma_{\beta\lambda} = 0\]
bilden die Elemente\FA{q-F36-8-23}
\[\sigma_{\alpha\beta}(u) \qquad (\alpha, \beta = 0, 1, \ldots 7) \tag{23.}\]
ein symmetrisches orthogonales System. Gewöhnlich nennt man ein System von Elementen \(a_{\alpha\beta}(\alpha,\penalty300  \beta = 1,\penalty300  2,\penalty300  \ldots m)\) nur dann ein orthogonales, wenn es den Bedingungen \(\sum\limits_\lambda a_{\alpha\lambda}^2 = 1\), \(\sum\limits_\lambda a_{\alpha\lambda}a_{\beta\lambda} = 0\) genügt. Ich will aber im Folgenden diese Benennung auch dann anwenden, wenn die Gleichungen der ersten Art die Gestalt \(\sum\limits_\lambda a_{\alpha\lambda}^2 = a\) haben. Ist \(m = 2n\) eine gerade Zahl, so ist die Determinante des Systems \(|a_{\alpha\beta}| = \pm a^n\). Je nachdem das obere oder untere Zeichen gilt, nenne ich das orthogonale System ein eigentliches oder ein uneigentliches. Das Vorzeichen der Determinante findet man am einfachsten aus der bekannten Gleichung
\[\begin{vmatrix} a_{1,n+1} & \dots & a_{1,2n} \\ \dots & \dots & \dots \\ a_{n,n+1} & \dots & a_{n,2n} \end{vmatrix} = \pm(-1)^n\begin{vmatrix} a_{n+1,1} & \dots & a_{n+1,n} \\ \dots & \dots & \dots \\ a_{2n,1} & \dots & a_{2n,n} \end{vmatrix},\]
vorausgesetzt, dass diese Determinanten \(n\)ten Grades nicht verschwinden. Da das System \Go{de-q-F36-8-23}{(23.)} symmetrisch ist, und die Determinante \Go{de-q-F36-8-18}{(18.)} nicht Null ist, so ist es ein eigentliches orthogonales System. Ist \(e_{\alpha\beta} = 0\) oder 1, je nachdem \(\alpha\) und \(\beta\) verschieden oder gleich sind, und ist \(r\) eine unbestimmte Grösse, so habe ich gezeigt (dieses Journ. Bd. 84, S. 26), dass die charakteristische Determinante\FA{q-F36-8-24}
\[|\sigma_{\alpha\beta} + re_{\alpha\beta}| \qquad (\alpha, \beta = 0, 1, \ldots 7) \tag{24.}\]
eines symmetrischen orthogonalen Systems nur für \(r = \pm\sqrt{\varphi}\) verschwindet, und dass ihre Elementartheiler sämmtlich linear sind. Da \(\sqrt{\varphi}\) irrational ist, so muss diese Determinante ebenso oft für \(+\sqrt{\varphi}\), wie für \(-\sqrt{\varphi}\) verschwinden, und ist daher gleich \((r^2 - \varphi)^4\). Da ferner die für \(r = \pm s\) verschwindenden Elementartheiler sämmtlich linear sind, so hat das System \Go{de-q-F36-8-24}{(24.)} für \(r = \pm s\) den Rang 4, wie ich auf einem andern Wege oben gezeigt habe.

Es ist jetzt leicht, die Determinanten vierten Grades des Systems \Go{de-q-F36-8-23}{(23.)} und \Go{de-q-F36-8-24}{(24.)} zu berechnen. Z. B. ist
\[\begin{vmatrix} r & \sigma_{\alpha\beta} & \sigma_{\alpha\gamma} & \sigma_{\alpha\delta} \\ \sigma_{\beta\alpha} & r & \sigma_{\beta\gamma} & \sigma_{\beta\delta} \\ \sigma_{\gamma\alpha} & \sigma_{\gamma\beta} & r & \sigma_{\gamma\delta} \\ \sigma_{\delta\alpha} & \sigma_{\delta\beta} & \sigma_{\delta\gamma} & r \end{vmatrix} = (\psi_{\alpha\beta\gamma\delta} + r\sigma_{\alpha\beta\gamma\delta})^2 + (r^2 - \varphi)(r^2 - \varphi_{\alpha\beta\gamma\delta}). \tag{25.}\] \NFolio{F36}{70}Denn die Differenz zwischen der rechten und linken Seite ist eine ganze Function vierten Grades von \(r\), in welcher die Coefficienten von \(r^4\) und \(r^3\) verschwinden, und auch der von \(r^2\) zufolge der Gleichung \Go{de-q-F36-5-14}{(14.)} \Go{de-F36-s5}{§ 5}. Jene Differenz ist also eine lineare Function von \(r\). Da dieselbe aber nach \Go{de-q-F36-8-19}{(19.)} für \(r = \pm\sqrt{\varphi}\) verschwindet, so ist sie identisch Null. Setzt man in dieser Formel \(r = 0\), so erhält man\FA{q-F36-8-26}
\[\psi_{\alpha\beta\gamma\delta}^2 + \varphi\varphi_{\alpha\beta\gamma\delta} = \operatorname{Norm}(\sqrt{\sigma_{\alpha\beta}\sigma_{\gamma\delta}} + \sqrt{\sigma_{\alpha\gamma}\sigma_{\delta\beta}} + \sqrt{\sigma_{\alpha\delta}\sigma_{\beta\gamma}}). \tag{26.}\]
In ähnlicher Weise findet man (vgl. Formel \Go{de-q-F36-6-5}{(5.)} \Go{de-F36-s6}{§ 6})
\[\begin{vmatrix} \sigma_{01} & \sigma_{02} & \sigma_{03} & \sigma_{04} \\ \sigma_{21} & r & \sigma_{23} & \sigma_{24} \\ \sigma_{31} & \sigma_{32} & r & \sigma_{34} \\ \sigma_{41} & \sigma_{42} & \sigma_{43} & r \end{vmatrix} = (\psi_{0234} + r\sigma_{0234})(\psi_{1234} + r\sigma_{1234}) + (r^2 - \varphi)(\sigma_{01}r - \psi_{0234,1234}) \tag{27.}\]
und folglich für \(r = 0\)\FA{q-F36-8-28}
\[\sigma\left(\begin{array}{cccc} 0 & 2 & 3 & 4 \\ 1 & 2 & 3 & 4 \end{array}\right) = \psi_{0234}\psi_{1234} + \varphi\psi_{0234,1234}. \tag{28.}\]
Nun ist nach einem bekannten Determinantensatze
\[\sigma\left(\begin{array}{ccccc} 0 & 1 & 2 & 3 & 4 \\ 0 & 1 & 2 & 3 & 4 \end{array}\right)\sigma\left(\begin{array}{ccc} 2 & 3 & 4 \\ 2 & 3 & 4 \end{array}\right) = \sigma\left(\begin{array}{cccc} 0 & 2 & 3 & 4 \\ 0 & 2 & 3 & 4 \end{array}\right)\sigma\left(\begin{array}{cccc} 1 & 2 & 3 & 4 \\ 1 & 2 & 3 & 4 \end{array}\right) - \left(\sigma\left(\begin{array}{cccc} 0 & 2 & 3 & 4 \\ 1 & 2 & 3 & 4 \end{array}\right)\right)^2.\]
Nach einer bekannten Eigenschaft der orthogonalen Systeme ist aber
\[\sigma\left(\begin{array}{ccccc} 0 & 1 & 2 & 3 & 4 \\ 0 & 1 & 2 & 3 & 4 \end{array}\right) = +\varphi\sigma\left(\begin{array}{ccc} 5 & 6 & 7 \\ 5 & 6 & 7 \end{array}\right),\]
und folglich ist
\[4\varphi\sigma_{67}\sigma_{75}\sigma_{56}\sigma_{34}\sigma_{42}\sigma_{23} = (\psi_{0234}^2 + \varphi\varphi_{0234})(\psi_{1234}^2 + \varphi\varphi_{1234}) - (\psi_{0234}\psi_{1234} + \varphi\psi_{0234,1234})^2\]
oder\FA{q-F36-8-29}
\[\left\{\begin{aligned} 4\sigma_{34}\sigma_{42}\sigma_{23}\sigma_{67}\sigma_{75}\sigma_{56} = {}&\psi_{0234}^2\varphi_{1234} + \psi_{1234}^2\varphi_{0234} \\ &- 2\psi_{0234}\psi_{1234}\psi_{0234,1234} + \varphi(\varphi_{0234}\varphi_{1234} - \psi_{0234,1234}^2). \end{aligned}\right. \tag{29.}\]
Endlich ist
\[\sigma\left(\begin{array}{cccc} 0 & 1 & 2 & 3 \\ 0 & 4 & 5 & 6 \end{array}\right) = \psi_{0123}\psi_{0456} + \varphi\sigma_{0123}\sigma_{0456} \tag{30.}\]
und nach \Go{de-q-F36-7-7}{(7.)} \Go{de-F36-s7}{§ 7}
\[\sigma\left(\begin{array}{cccc} 0 & 1 & 2 & 3 \\ 0 & 1 & 4 & 5 \end{array}\right) = \psi_{0123}\psi_{0145} - \varphi(\sigma_{0236}\sigma_{0456} + \sigma_{0237}\sigma_{0457}). \tag{31.}\]
Sind \(z_0\), \(z_1\), \(\ldots\) \(z_7\) unbestimmte Grössen, so lässt sich die quadratische Form \(\sum s_{\varkappa\lambda}z_\varkappa z_\lambda\), weil ihr Rang gleich 4 ist, in eine Summe von vier Quadraten transformiren
\[\sum s_{\varkappa\lambda}z_\varkappa z_\lambda = \sum\limits_\mu{}_0^3(\sum\limits_\lambda{}_0^7A_\lambda^{(\mu)}z_\lambda)^2. \tag{32.}\] \NFolio{F36}{71}Die Grössen \(A_{\lambda}^{(\mu)}\) sind durch diese Bedingung nicht bestimmt, sondern können durch
\[B_{\lambda}^{(\mu)} = \sum\limits_{\nu}{}_{0}^{3} R_{\mu\nu} A_{\lambda}^{(\nu)}\]
ersetzt werden, wo die 16 Grössen \(R_{\mu\nu}\) die Coefficienten einer orthogonalen Substitution von der Determinante \(+1\) oder \(-1\) sind. Demnach ist\FA{q-F36-8-33}
\[\sum\limits_{\mu}{}_{0}^{3} A_{\lambda}^{(\mu)2} = s = \sqrt{\varphi(u)} \tag{33.}\]
und\FA{q-F36-8-34}
\[\sum\limits_{\mu}{}_{0}^{3} A_{\varkappa}^{(\mu)} A_{\lambda}^{(\mu)} = \sigma_{\varkappa\lambda}(u). \tag{34.}\]
Ersetzt man \(s\) durch \(-s\), so geht jene quadratische Form in \(\sum s_{\varkappa\lambda} z_{\varkappa} z_{\lambda} - 2s \sum z_{\lambda}^{2}\) über, und da deren Rang ebenfalls gleich 4 ist, so lässt sie sich auch in eine Summe von vier Quadraten verwandeln
\[2s \sum z_{\lambda}^{2} - \sum s_{\varkappa\lambda} z_{\varkappa} z_{\lambda} = \sum\limits_{\mu}{}_{4}^{7} (\sum\limits_{\lambda}{}_{0}^{7} A_{\lambda}^{(\mu)} z_{\lambda})^{2}.\]
Mithin ist
\[\sum\limits_{\mu}{}_{0}^{7} (\sum\limits_{\lambda}{}_{0}^{7} A_{\lambda}^{(\mu)} z_{\lambda})^{2} = 2s \sum z_{\lambda}^{2},\]
also bilden die Grössen \(A_{\lambda}^{(\mu)}\) ein orthogonales System. Folglich ist\FA{q-F36-8-35}
\[\sum\limits_{\lambda} A_{\lambda}^{(\mu)2} = 2s = 2\sqrt{\varphi(u)}, \quad \sum\limits_{\lambda} A_{\lambda}^{(\mu)} A_{\lambda}^{(\nu)} = 0. \tag{35.}\]
Von den Grössen \(A_{\lambda}^{(\mu)}\) \((\mu = 4,\penalty300  5,\penalty300  6,\penalty300  7)\) mache ich im Folgenden weiter keinen Gebrauch. Setzt man nun
\[(A_{\alpha}, A_{\beta}, A\ , A_{\delta}) = |A_{\lambda}^{(\mu)}| \qquad \left(\begin{array}{l} \lambda = \alpha, \beta, \gamma, \delta \\ \mu = 0, 1, 2, 3 \end{array}\right),\text{\Sic{f315}}\]
so ist nach \Go{de-q-F36-8-33}{(33.)} und \Go{de-q-F36-8-34}{(34.)}
\[(A_{\alpha}, A_{\beta}, A_{\gamma}, A_{\delta})(A_{\alpha'}, A_{\beta'}, A_{\gamma'}, A_{\delta'}) = s \left(\begin{array}{cccc} \alpha' & \beta' & \gamma' & \delta' \\ \alpha & \beta & \gamma & \delta \end{array}\right) = F_{\alpha\beta\gamma\delta} F_{\alpha'\beta'\gamma'\delta'}.\]
Man kann daher die Grössen \(A_{\lambda}^{(\mu)}\) so wählen, dass
\[(A_{\alpha}, A_{\beta}, A_{\gamma}, A_{\delta}) = F_{\alpha\beta\gamma\delta} \tag{36.}\]
wird. Auch dann können sie immer noch durch die allgemeineren Ausdrücke \(B_{\lambda}^{(\mu)}\) ersetzt werden, es müssen aber die Grössen \(R_{\mu\nu}\) die Coefficienten einer eigentlichen orthogonalen Substitution sein. Ist \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta,\penalty300  \varkappa,\penalty300  \lambda,\penalty300  \mu,\penalty300  \nu\) eine eigentliche Permutation der Indices \(0,\penalty300  1,\penalty300  \ldots 7\), so ist
\[(A_{\alpha}, A_{\beta}, A_{\gamma}, A_{\delta}) = \psi_{\alpha\beta\gamma\delta} + \sqrt{\varphi} \sigma_{\alpha\beta\gamma\delta}, \quad (A_{\varkappa}, A_{\lambda}, A_{\mu}, A_{\nu}) = -\psi_{\alpha\beta\gamma\delta} + \sqrt{\varphi} \sigma_{\alpha\beta\gamma\delta}\]
und mithin\FA{q-F36-8-37}
\[2\sqrt{\varphi(u)} \sigma_{\alpha\beta\gamma\delta}(u) = (A_{\alpha}, A_{\beta}, A_{\gamma}, A_{\delta}) + (A_{\varkappa}, A_{\lambda}, A_{\mu}, A_{\nu}) \tag{37.}\]
und
\[2\psi_{\alpha\beta\gamma\delta}(u) = (A_{\alpha}, A_{\beta}, A_{\gamma}, A_{\delta}) - (A_{\varkappa}, A_{\lambda}, A_{\mu}, A_{\nu}). \tag{38.}\] \NFolio{F36}{72}Damit sind die Functionen \(\sigma_{\alpha\beta}\), \(\sigma_{\alpha\beta\gamma\delta}\), \(\psi_{\alpha\beta\gamma\delta}\) und \(\sqrt{\varphi}\) durch 32 Grössen \(A_{\lambda}^{(\mu)}\) dargestellt, welche den Gleichungen \Go{de-q-F36-8-33}{(33.)} und \Go{de-q-F36-8-35}{(35.)} genügen, und man überzeugt sich leicht, dass durch diese Formeln den in \Go{de-F36-s6}{§ 6} und § \Go{de-F36-s7}{7} entwickelten Gleichungen sämmtlich genügt wird.

\Head{\SecMark{F36-s9}{§ 9. Irrationale Invarianten und Covarianten von F(x)}§ 9. Irrationale Invarianten und Covarianten von \(F(x)\).}
Setzt man in den vier Formeln \Go{de-q-F36-8-1}{(1.)} \Go{de-F36-s8}{§ 8} \(u = 0\), so erhält man\FA{q-F36-9-1}
\[\sum\limits_{\lambda} f_{\alpha\beta\gamma\lambda} f_{\alpha'\beta'\gamma'\lambda} = 0, \tag{1.}\]
gleichgültig, ob die Indices verschieden oder gleich sind. Diese Gleichung kann man mit Hülfe der Beziehung \Go{de-q-F36-5-4}{(4.)} \Go{de-F36-s5}{§ 5} auf die Gestalt bringen\FA{q-F36-9-2}
\[f_{\alpha\beta\gamma\varkappa} f_{\lambda\mu\nu\varrho} + f_{\alpha\beta\gamma\lambda} f_{\mu\nu\varrho\varkappa} + f_{\alpha\beta\gamma\mu} f_{\nu\varrho\varkappa\lambda} + f_{\alpha\beta\gamma\nu} f_{\varrho\varkappa\lambda\mu} + f_{\alpha\beta\gamma\varrho} f_{\varkappa\lambda\mu\nu} = 0. \tag{2.}\]
Demzufolge kann man acht lineare Functionen von vier Variabeln \(z^{0},\penalty300  z',\penalty300  z'',\penalty300  z'''\),\FA{q-F36-9-3}
\[z_{\lambda} = a_{\lambda}^{(0)} z^{(0)} + a'_{\lambda} z' + a''_{\lambda} z'' + a'''_{\lambda} z''' \qquad (\lambda = 0, 1, \ldots 7) \tag{3.}\]
so bestimmen, dass
\[f_{\alpha\beta\gamma\delta} = (a_{\alpha}, a_{\beta}, a_{\gamma}, a_{\delta}) = |a_{\lambda}^{(\mu)}| \qquad \left(\begin{array}{l} \lambda = \alpha, \beta, \gamma, \delta \\ \mu = 0, 1, 2, 3 \end{array}\right) \tag{4.}\]
wird. Z. B. kann man, wenn \(\varkappa,\penalty300  \lambda,\penalty300  \mu,\penalty300  \nu\) eine eigentliche Permutation der Indices \(0,\penalty300  1,\penalty300  2,\penalty300  3\) ist,
\[f_{0123}^{\frac{3}{4}} a_{\varrho}^{(\nu)} = f_{\varkappa\lambda\mu\varrho} \qquad (\varrho = 0, 1, \ldots 7)\]
setzen. Aus den Formeln \Go{de-q-F36-9-1}{(1.)} folgt in Verbindung damit, dass die Grössen \(f_{\alpha\beta\gamma\delta}\) sämmtlich von Null verschieden sind, die identische Gleichung\FA{q-F36-9-5}
\[\sum\limits_{\lambda} z_{\lambda}^{2} = 0 \tag{5.}\]
und allgemein, wenn \(f_{2}(w^{(0)},\penalty300  w',\penalty300  w'',\penalty300  w''') = f_{2}(w)\) eine beliebige quadratische Function der Variabeln \(w^{(0)},\penalty300  w',\penalty300  w'',\penalty300  w'''\) ist,\FA{q-F36-9-6}
\[\sum\limits_{\lambda} f_{2}(a_{\lambda}) = 0. \tag{6.}\]
Betrachtet man die Grössen \(a_{\lambda}^{(0)},\penalty300  a'_{\lambda},\penalty300  a''_{\lambda},\penalty300  a'''_{\lambda}\) als die Coordinaten einer Ebene \(a_{\lambda}\) in Bezug auf irgend ein Coordinatentetraeder, so besagt diese Gleichung, dass die acht Ebenen \(a_{0},\penalty300  a_{1},\penalty300  \ldots a_{7}\) die gemeinsamen Berührungsebenen dreier Flächen zweiter Klasse sind.

Aus den Formeln \Go{de-q-F36-4-15}{(15.)} \Go{de-F36-s4}{§ 4} und \Go{de-q-F36-5-3}{(3.)} \Go{de-F36-s5}{§ 5} folgt
\[c^{3} g c_{\alpha\beta\gamma\delta} f_{\alpha\beta\gamma\delta} = \pm \varepsilon_{\varkappa\lambda\mu\nu} g_{\alpha\beta} g_{\alpha\gamma} g_{\alpha\delta} g_{\beta,\gamma,\delta},\]
und mithin ist
\[c^{12} g^{4} c_{0246} c_{0257} c_{0347} c_{0356} f_{0246} f_{0257} f_{0347} f_{0356} = (01, 23)(45, 67)(23) g_{2,4,6} g_{2,5,7} g_{3,4,7} g_{3,5,6} (\Pi g_{0\lambda}^{2}) : g_{01}^{2}.\] \NFolio{F36}{73}Nach \Go{de-q-F36-4-1}{(1.)} und \Go{de-q-F36-4-11}{(11.)} \Go{de-F36-s4}{§ 4} erhält man demnach
\[c^{4} f_{0246} f_{0257} f_{0347} f_{0356} = -(j, k)(01, 23)(45, 67)(0123) h \frac{c_{0357} c_{0346} c_{0256} c_{0247}}{c c_{0123} c_{0145} c_{0167}}.\]
Ebenso ist
\[c^{4} f_{0357} f_{0346} f_{0256} f_{0247} = -(j, k)(01, 23)(45, 67)(0123) h \frac{c_{0246} c_{0257} c_{0347} c_{0356}}{c c_{0123} c_{0145} c_{0167}}.\]
Setzt man also
\[c^{4} f = -\varepsilon h = -\varepsilon g^{2}, \tag{7.}\]
so ist nach \Go{de-q-F36-3-6}{(6.)} \Go{de-F36-s3}{§ 3}
\[f = f_{0246} f_{0257} f_{0347} f_{0356} - f_{0357} f_{0346} f_{0256} f_{0247}.\]
Dieser Ausdruck wechselt daher nur das Vorzeichen, wenn man irgend zwei der Indices unter einander vertauscht, und folglich ist allgemein
\[\pm f = f_{\varkappa\alpha\beta\gamma} f_{\varkappa\alpha\beta'\gamma'} f_{\varkappa\alpha'\beta\gamma'} f_{\varkappa\alpha'\beta'\gamma} - f_{\varkappa\alpha'\beta'\gamma'} f_{\varkappa\alpha'\beta\gamma} f_{\varkappa\alpha\beta'\gamma} f_{\varkappa\alpha\beta\gamma'}, \tag{8.}\]
wo das obere oder untere Zeichen gilt, je nachdem \(\varkappa\varkappa'\alpha\alpha'\beta\beta'\gamma\gamma'\) eine eigentliche oder uneigentliche Vertauschung der Indices \(0,\penalty300  1,\penalty300  \ldots 7\) ist.

Nach \Go{de-q-F36-4-15}{(15.)} \Go{de-F36-s4}{§ 4} ist\FA{q-F36-9-9}
\[c^{3} g^{2} c_{\alpha\beta\gamma\delta} f_{\alpha\beta\gamma\delta} = \pm \varepsilon_{\varkappa\lambda\mu\nu} g_{\alpha\beta} g_{\alpha\gamma} g_{\alpha\delta} g_{\beta\gamma} g_{\beta\delta} g_{\gamma\delta} \tag{9.}\]
und mithin
\[c^{15} g^{10} \prod\limits_{\lambda}{}_{3}^{7} (c_{012\lambda} f_{012\lambda}) = -(012)(1, 2)(2, 0)(0, 1) \varepsilon (g_{12} g_{20} g_{01})^{3} (\Pi g_{0\lambda})(\Pi g_{1\lambda})(\Pi g_{2\lambda}),\]
wo \(\lambda\) z. B. in dem Producte \(\Pi g_{0\lambda}\) alle von 0 verschiedenen Indices durchläuft. Nach \Go{de-q-F36-4-11}{(11.)} \Go{de-F36-s4}{§ 4} ist also\FA{q-F36-9-10}
\[c^{4} \prod\limits_{\lambda}{}_{3}^{7} f_{012\lambda} = (012)(1, 2)(2, 0)(0, 1) \varepsilon f g_{0,1,2}^{2}. \tag{10.}\]
Ferner ist
\[\begin{aligned} & c^{18} g^{12} c_{0134} c_{0142} c_{0123} c_{0167} c_{0175} c_{0156} f_{0134} f_{0142} f_{0123} f_{0167} f_{0175} f_{0156} \\ & \quad = -\varepsilon (01)(0234, 1234) g_{01}^{2} (g_{34} g_{42} g_{23})(g_{67} g_{75} g_{56})(\Pi g_{0\lambda})^{2} (\Pi g_{1\lambda})^{2} \end{aligned}\]
und mithin nach \Go{de-q-F36-4-1}{(1.)} und \Go{de-q-F36-4-11}{(11.)} \Go{de-F36-s4}{§ 4}\FA{q-F36-9-11}
\[c^{4} f_{0134} f_{0142} f_{0123} f_{0167} f_{0175} f_{0156} = -(0234, 1234) f g_{01}^{2} c_{0234}^{2} c_{1234}^{2}. \tag{11.}\]
Nach Formel \Go{de-q-F36-6-4}{(4.)} \Go{de-F36-s6}{§ 6} ist
\[\begin{aligned} & \varepsilon_{01} (k567) c_{0234} c_{1234} \frac{g_{01}^{2}}{cg} \psi_{01} = (567, 2) \frac{g_{0,1,2}}{g_{34}} \frac{c_{0134} \sigma_{0134}}{f_{0134}} \sigma_{34} + \cdots \\ & \quad \cdots + (567, 234) \frac{g_{0,1,234}}{g_{01}} c \sigma \sigma_{01}. \end{aligned}\]
Nun ist aber nach \Go{de-q-F36-4-18}{(18.)} \Go{de-F36-s4}{§ 4} und \Go{de-q-F36-9-11}{(11.)}
\[(567, 234) c^{2} g g_{0,1,234} f_{0134} f_{0142} f_{0123} f_{0167} f_{0175} f_{0156} = \varepsilon_{01} (k567) c_{0234} c_{1234} g_{01}^{3} f f_{0234} f_{1234}.\]
Ferner ist
\[(567, 2) c c_{0134} g g_{0,1,2} f_{0134} f_{2345} f_{2346} f_{2347} = \varepsilon_{01} (k567) c_{0234} c_{1234} f g_{34} g_{01}^{2}.\] \NFolio{F36}{74}Denn multiplicirt man diese Gleichung mit \(f_{2340} f_{2341}\), so geht sie nach \Go{de-q-F36-4-10}{(10.)} \Go{de-F36-s4}{§ 4} und \Go{de-q-F36-9-10}{(10.)} über in
\[g_{02} g_{12} g_{34} g_{23}^{2} g_{24}^{2} (\varepsilon_{2567} c_{0134} f_{0134}) = -c^{3} g^{2} g_{01} (\varepsilon_{1567} c_{0234} f_{0234})(\varepsilon_{0567} c_{1234} f_{1234}),\]
welche mit Hülfe der Gleichung \Go{de-q-F36-9-9}{(9.)} leicht zu verificiren ist. Demnach ist\FA{q-F36-9-12}
\[\frac{f_{2345} f_{2346} f_{2347}}{f} \psi_{01} = \frac{\sigma_{0134} \sigma_{34}}{f_{0134}^{2}} + \frac{\sigma_{0142} \sigma_{42}}{f_{0142}^{2}} + \frac{\sigma_{0123} \sigma_{23}}{f_{0123}^{2}} + \frac{f_{0234} f_{1234} \sigma \sigma_{01}}{f_{0134} f_{0142} f_{0123}}. \tag{12.}\]

Nach Formel \Go{de-q-F36-6-7}{(7.)} \Go{de-F36-s6}{§ 6} ist
\[\begin{aligned} & \varepsilon_{01} (k4)(23, 567) c_{0234} c_{1234} \frac{g_{01}^{2}}{cg} \psi_{01} = (234, 567) c_{0123} \frac{g_{0,1,4}}{g_{23}} \frac{\sigma_{0123}}{f_{0123}} \sigma_{23} \\ & \quad + \sum\limits_{\lambda}{}_{5}^{7} (234, \lambda) c_{014\lambda} \frac{g_{0,1,23\lambda}}{g_{4\lambda}} \frac{\sigma_{014\lambda}}{f_{014\lambda}} \sigma_{4\lambda}. \end{aligned}\]

Nun ist aber, wie aus der zweiten oben benutzten Formel durch Vertauschung der Indices 2 und 4 hervorgeht,
\[(4, 567) c c_{0123} g g_{0,1,4} f_{0123} f_{2345} f_{2346} f_{2347} = \varepsilon_{01} (k4) c_{0234} c_{1234} f g_{23} g_{01}^{2}\]
und nach \Go{de-q-F36-4-22}{(22.)} und \Go{de-q-F36-4-23}{(23.)} \Go{de-F36-s4}{§ 4}
\[(234, 5) c c_{0145} g g_{0,1,235} f_{0123} f_{2345} = -\varepsilon_{01} (k4)(23, 567) c_{0234} c_{1234} g_{01}^{2} g_{45} f_{0235} f_{1235}\]
und folglich
\[f_{0123} \psi_{01} = \frac{f}{f_{2345} f_{2346} f_{2347}} \frac{\sigma_{0123} \sigma_{23}}{f_{0123}} - \sum\limits_{\lambda}{}_{5}^{7} f_{023\lambda} f_{123\lambda} \frac{\sigma_{014\lambda} \sigma_{4\lambda}}{f_{014\lambda} f_{234\lambda}}. \tag{13.}\]

Die Glieder der ersten Dimension in der Entwicklung von \(\sigma_{\alpha\beta}(u)\) seien, wenn man \(u\) durch \(x\) ersetzt,
\[x_{\alpha\beta} = a'_{\alpha\beta} x' + a''_{\alpha\beta} x'' + a'''_{\alpha\beta} x'''. \tag{14.}\]
Da die Entwicklungen der Functionen \(\psi_{\alpha\beta}(u)\) und \(\psi_{\alpha\beta\gamma\delta}(u)\) mit den Gliedern der dritten Dimension anfangen, so folgt aus den Gleichungen \Go{de-q-F36-7-1}{(1.)} \Go{de-F36-s7}{§ 7}, (12.) und (13.)\FA{q-F36-9-15}
\[\sum\limits_{\lambda} f_{\lambda\beta\gamma\delta} x_{\alpha\lambda} = 0, \tag{15.}\]
\[\FA{q-F36-9-16}\mathopen{}\frac{x_{34}}{f_{0134}} + \frac{x_{42}}{f_{0142}} + \frac{x_{23}}{f_{0123}} + \frac{f_{0234} f_{1234} x_{01}}{f_{0134} f_{0142} f_{0123}} = 0, \tag{16.}\]
\[\FA{q-F36-9-17}\mathopen{}\sum\limits_{\lambda}{}_{5}^{7} \frac{f_{023\lambda} f_{123\lambda}}{f_{234\lambda}} x_{4\lambda} = \frac{f x_{23}}{f_{2345} f_{2346} f_{2347}}. \tag{17.}\]
Die Determinante der drei linearen Functionen \(x_{\varkappa\lambda},\penalty300  x_{\mu\nu},\penalty300  x_{\varrho\sigma}\) bezeichne ich mit \([\varkappa\lambda,\penalty300  \mu\nu,\penalty300  \varrho\sigma]\). Aus der Gleichung \Go{de-q-F36-9-15}{(15.)}, die man auch schreiben kann
\[f_{\alpha\lambda\mu\nu} x_{\alpha\varkappa} - f_{\alpha\varkappa\mu\nu} x_{\alpha\lambda} + f_{\alpha\varkappa\lambda\nu} x_{\alpha\mu} - f_{\alpha\varkappa\lambda\mu} x_{\alpha\nu} = 0,\]
folgt, dass
\[[\alpha\beta, \alpha\gamma, \alpha\delta] = m_{\alpha} f_{\alpha\beta\gamma\delta},\] \NFolio{F36}{75}wo \(m_{\alpha}\) von \(\beta,\penalty300  \gamma,\penalty300  \delta\) unabhängig ist. Setzt man in \Go{de-q-F36-9-17}{(17.)} \(x_{46} = x_{47} = 0\), so erhält man
\[f[23, 46, 47] = -m_{4} f_{2346} f_{2347} f_{4670} f_{4671} f_{4675}.\]
Setzt man in \Go{de-q-F36-9-16}{(16.)} \(x_{34} = x_{42} = 0\), so erhält man
\[f_{0142} f_{0143} [23, 34, 42] = -f_{2340} f_{2341} [01, 42, 43],\]
also mit Hülfe der vorhergehenden Relation
\[f[23, 34, 42] = m_{4} f_{2340} f_{2341} f_{2345} f_{2346} f_{2347}.\]
Daraus ergiebt sich durch Vertauschung der Indices, dass \(m_{4} = m_{3}\) ist. Bezeichnet man den gemeinsamen Werth der acht Grössen \(m_{\alpha}\) mit \(m\), so erhält man folglich die Gleichungen:\FA{q-F36-9-18}
\[[\alpha\beta, \alpha\gamma, \alpha\delta] = m f_{\alpha\beta\gamma\delta}, \tag{18.}\]
\[\FA{q-F36-9-19}\mathopen{}f[\beta\gamma, \gamma\alpha, \alpha\beta] = m \prod\limits_{\lambda} f_{\alpha\beta\gamma\lambda}, \tag{19.}\]
\[\FA{q-F36-9-20}\mathopen{}f[\alpha\beta, \varkappa\lambda, \varkappa\mu] = -m f_{\varkappa\lambda\alpha\beta} f_{\varkappa\mu\alpha\beta} f_{\varkappa\lambda\mu\varrho} f_{\varkappa\lambda\mu\sigma} f_{\varkappa\lambda\mu\tau}. \tag{20.}\]
In dem Producte \Go{de-q-F36-9-19}{(19.)} durchläuft \(\lambda\) die fünf von \(\alpha,\penalty300  \beta,\penalty300  \gamma\) verschiedenen Indices. In der Formel \Go{de-q-F36-9-20}{(20.)} sind \(\alpha\beta\varkappa\lambda\mu\varrho\sigma\tau\) die sämmtlichen acht Indices. Bei unserer Definition der \emph{Jacobi}schen Functionen ist ein allen gemeinsamer Factor willkürlich geblieben, und daher bleibt \(m\) völlig unbestimmt. Wie man bei bestimmter Verfügung über jenen Factor die Grösse \(m\) berechnen kann, habe ich in meiner Arbeit \emph{\Go{de-F31}{Ueber die constanten Factoren der Thetareihen}} (dieses Journal Bd. 98) gezeigt.

Dass die Coefficienten der Anfangsglieder der 28 ungeraden Thetafunctionen die Coordinaten der 28 Doppeltangenten einer Curve vierter Ordnung sind, ist gewiss eine der merkwürdigsten Eigenschaften dieser Functionen. In den bisherigen Darstellungen ihrer Theorie findet sich aber keine Identität, aus der sich jener Satz so direct ablesen liesse, wie aus der in \Go{de-F36-s8}{§ 8} entwickelten Formel \Go{de-q-F36-9-19}{(19.)} oder (26.). Bezeichnet man nämlich die Glieder der vierten Dimension in der Entwicklung von \(\varphi(u)\), falls man darin \(u\) durch \(x\) ersetzt, mit \(F(x',\penalty300  x'',\penalty300  x''')\) oder kurz mit \(F(x)\), so folgt aus derselben die Relation\FA{q-F36-9-21}
\[f_{\alpha\beta\gamma\delta}^{2} F(x) = \text{Norm} \, [\sqrt{x_{\alpha\beta} x_{\gamma\delta}} + \sqrt{x_{\alpha\gamma} x_{\delta\beta}} + \sqrt{x_{\alpha\delta} x_{\beta\gamma}}], \tag{21.}\]
aus der jener Satz unmittelbar hervorgeht. (Noch einfacher ergiebt er sich aus der Formel \Go{de-q-F36-14-14}{(14.)} \Go{de-F36-s14}{§ 14}). Sind ferner \(G_{\alpha\beta}(x)\) und \(G_{\alpha\beta\gamma\delta}(x)\) die Glieder der dritten Dimension in den Entwicklungen von \(\psi_{\alpha\beta}(u)\) und \(\psi_{\alpha\beta\gamma\delta}(u)\), so folgt aus der Gleichung \Go{de-q-F36-8-20}{(20.)} \Go{de-F36-s8}{§ 8}
\[f_{\alpha\beta\gamma\delta} G_{\alpha\beta\gamma\delta}(x) = x_{\gamma\delta} x_{\delta\beta} x_{\beta\gamma} + x_{\delta\alpha} x_{\alpha\gamma} x_{\gamma\delta} + x_{\alpha\beta} x_{\beta\delta} x_{\delta\alpha} + x_{\beta\gamma} x_{\gamma\alpha} x_{\alpha\beta}. \tag{22.}\] \NFolio{F36}{76}In meiner Abhandlung \emph{\Go{de-F35}{Ueber die \Sperr{Jacobi}schen Covarianten der Systeme von Berührungskegelschnitten einer Curve vierter Ordnung}} (dieses Journal Bd. 103), die ich im Folgenden mit J. C. citiren werde, habe ich die in diesem Paragraphen entwickelten Relationen auf einem anderen Wege hergeleitet, so wie auch viele andere, die sich aus den Formeln des \Go{de-F36-s8}{§ 8} durch Coefficientenvergleichung ergeben. Mit Hülfe der Gleichungen \Go{de-q-F36-9-18}{(18.)}, \Go{de-q-F36-9-19}{(19.)} und \Go{de-q-F36-9-20}{(20.)} habe ich dort gezeigt, dass \(G_{0123}\) die Functionaldeterminante von irgend drei der quadratischen Functionen
\[x_{01} x_{23}, \quad x_{02} x_{31}, \quad x_{03} x_{12}, \quad x_{45} x_{67}, \quad x_{46} x_{75}, \quad x_{47} x_{56}\]
ist. Aus den Formeln, die ich in \Go{de-F36-s10}{§ 10} entwickeln werde, folgt dann, dass \(G_{01}\) die Functionaldeterminante von irgend drei der Functionen
\[x_{02} x_{12}, \quad x_{03} x_{13}, \quad x_{04} x_{14}, \quad x_{05} x_{15}, \quad x_{06} x_{16}, \quad x_{07} x_{17}\]
ist.

\Head{\SecMark{F36-s10}{§ 10. Uebergang von einem Fundamentalsystem zu den andern}§ 10. Uebergang von einem Fundamentalsystem zu den andern.}
Aus den entwickelten Relationen kann man neue ableiten, indem man die Formen untersucht, welche sie annehmen, wenn man statt des ursprünglichen Fundamentalsystems ein anderes zu Grunde legt. Setzt man
\[a = [0123], \tag{1.}\]
so bilden die acht Charakteristiken
\[[0'] = [0a], \quad \ldots \quad [3'] = [3a], \quad [4'] = [4], \quad \ldots \quad [7'] = [7] \tag{2.}\]
ein Fundamentalsystem, für welches die Summe der ungeraden und die halbe Summe der sämmtlichen Charakteristiken
\[k' \equiv ka, \quad j' \equiv j \pmod{2} \tag{3.}\]
ist. Der Kürze halber schreibe ich z. B. \(\vartheta'_{k\alpha\beta}\) für \(\vartheta_{k'\alpha'\beta'}\) und bezeichne allgemein durch den einem Ausdruck beigefügten Strich den Ausdruck, welcher auf die analoge Weise mit Zugrundelegung des neuen Fundamentalsystems gebildet ist. Die Function \(\varphi'(u)\) kann sich ihrer Definition nach von \(\varphi(u)\) nur um einen constanten Factor unterscheiden. Da aber nach \Go{de-F36-s3}{§ 3} \(h'_{\alpha\beta} = h_{\alpha\beta}\) ist, so ist auch \(\varphi'(u) = \varphi(u)\) und folglich \(F'(x) = F(x)\).

Setzt man
\[\begin{aligned} & f_{0} = \prod\limits_{\lambda}{}_{4}^{7} f_{123\lambda}, \quad f_{1} = \prod\limits_{\lambda}{}_{4}^{7} f_{023\lambda}, \quad f_{2} = \prod\limits_{\lambda}{}_{4}^{7} f_{013\lambda}, \quad f_{3} = \prod\limits_{\lambda}{}_{4}^{7} f_{012\lambda}, \\ & f_{4} = \prod\limits_{\lambda}{}_{0}^{3} f_{567\lambda}, \quad f_{5} = \prod\limits_{\lambda}{}_{0}^{3} f_{467\lambda}, \quad f_{6} = \prod\limits_{\lambda}{}_{0}^{3} f_{457\lambda}, \quad f_{7} = \prod\limits_{\lambda}{}_{0}^{3} f_{456\lambda}, \end{aligned}\] \NFolio{F36}{77}so ist nach \Go{de-q-F36-9-10}{(10.)} \Go{de-F36-s9}{§ 9}\FA{q-F36-10-4}
\[\left\{ \begin{aligned} & c^{4} \varepsilon_{4567} f_{4567} f_{0} = -(0, a) f g_{1,2,3}^{2}, \quad c^{4} \varepsilon_{4567} f_{4567} f_{1} = -(1, a) f g_{0,2,3}^{2}, \quad \ldots, \\ & c^{4} \varepsilon_{0123} f_{0123} f_{4} = -(4, a) f g_{5,6,7}^{2}, \quad c^{4} \varepsilon_{0123} f_{0123} f_{5} = -(5, a) f g_{4,6,7}^{2}, \quad \ldots. \end{aligned} \right. \tag{4.}\]
Die Formel \Go{de-q-F36-3-16}{(16.)} \Go{de-F36-s3}{§ 3} lautet für \(b = [0a]\)
\[c_{0123}^{2} \varphi(u) = \sum\limits_{\lambda}{}_{0}^{3} (k0a\lambda, 0\lambda) h_{0\lambda} (\vartheta_{k0a\lambda}(u))^{2} + \sum\limits_{\lambda}{}_{4}^{7} (k0\lambda, 0a\lambda) h_{0a\lambda} (\vartheta_{k0\lambda}(u))^{2}\]
oder
\[\frac{c_{0123}^{2}}{c^{2}} \varphi = (a, 01) \frac{g_{01}^{2}}{g_{23}^{2}} \sigma_{23}^{2} + (a, 02) \frac{g_{02}^{2}}{g_{31}^{2}} \sigma_{31}^{2} + (a, 03) \frac{g_{03}^{2}}{g_{12}^{2}} \sigma_{12}^{2} + \sum\limits_{\lambda}{}_{4}^{7} (a, 0a\lambda) \frac{g_{123\lambda}^{2}}{g_{0\lambda}^{2}} \sigma_{0\lambda}^{2}.\]
Den Formeln \Go{de-q-F36-10-4}{(4.)} zufolge ist aber
\[\frac{c^{6} f_{0} f_{1}}{f^{2}} = (01, a) \frac{g_{1,2,3}^{2} g_{0,2,3}^{2}}{c_{0123}^{2} g_{0123}^{2}}\]
und mithin nach \Go{de-q-F36-4-10}{(10.)} und \Go{de-q-F36-4-15}{(15.)} \Go{de-F36-s4}{§ 4}
\[(a, 01) \frac{g_{01}^{2} c^{2}}{g_{23}^{2} c_{0123}^{2}} = \frac{f^{2}}{f_{0} f_{1}}.\]
Ferner ist
\[\varepsilon(a) c^{6} c_{0123}^{2} g_{0123}^{2} f_{0} f_{4} = (04, a) f^{2} g_{1,2,3}^{2} g_{5,6,7}^{2}\]
und folglich
\[(a, 0a4) c^{6} f_{0} f_{4} (g_{01} g_{02} g_{03})^{2} = f h c_{0123}^{2} (g_{67} g_{75} g_{56})^{2}.\]
Multiplicirt man mit \((g_{04} g_{05} g_{06} g_{07})^{2}\), so erhält man nach \Go{de-q-F36-4-11}{(11.)} \Go{de-F36-s4}{§ 4}
\[(a, 0a4) c^{4} f_{0} f_{4} = f c_{0123}^{2} c_{0567}^{2} g_{04}^{2} f_{0567}^{2}\]
und mithin
\[(a, 0a4) \frac{g_{1234}^{2} c^{2}}{g_{04}^{2} c_{0123}^{2}} = \frac{f f_{0567}^{4}}{f_{0} f_{4}}.\]
Setzt man diese Ausdrücke in die oben für \(\varphi\) aufgestellte Formel ein, so findet man\FA{q-F36-10-5}
\[\varphi(u) = \frac{f^{2}}{f_{0} f_{1}} \sigma_{23}^{2} + \frac{f^{2}}{f_{0} f_{2}} \sigma_{31}^{2} + \frac{f^{2}}{f_{0} f_{3}} \sigma_{12}^{2} + \sum\limits_{\lambda}{}_{4}^{7} \frac{f f_{123\lambda}^{4}}{f_{0} f_{\lambda}} \sigma_{0\lambda}^{2}. \tag{5.}\]
Setzt man dagegen in der Gleichung \Go{de-q-F36-3-16}{(16.)} \Go{de-F36-s3}{§ 3} \(b = [4]\), so erhält man durch analoge Umformungen
\[\varphi(u) = \sum\limits_{\lambda}{}_{0}^{3} \frac{f f_{567\lambda}^{4}}{f_{4} f_{\lambda}} \sigma_{4\lambda}^{2} + \frac{f^{2}}{f_{4} f_{5}} \sigma_{67}^{2} + \frac{f^{2}}{f_{4} f_{6}} \sigma_{75}^{2} + \frac{f^{2}}{f_{4} f_{7}} \sigma_{56}^{2}. \tag{6.}\]

Durchläuft \(\lambda\) die sechs von \(\alpha\) und \(\beta\) verschiedenen Indices, so bestehen zwischen den sechs Functionen \(\sigma_{\alpha\lambda} \sigma_{\beta\lambda}\) drei Relationen von der Form \(\sum\limits_{\lambda} C_{\lambda} \sigma_{\alpha\lambda} \sigma_{\beta\lambda} = 0\). Für die Coefficienten \(C_{\lambda}\) kann man jedes System von Werthen nehmen, welche die Gleichung \(\sum\limits_{\lambda} C_{\lambda} x_{\alpha\lambda} x_{\beta\lambda} = 0\) identisch befriedigen. Um nun zu erkennen, wodurch sich die zwischen jenen Functionen aufgestellte \NFolio{F36}{78}Relation \Go{de-q-F36-6-6}{(6.)} \Go{de-F36-s6}{§ 6} auszeichnet, betrachte ich das Anfangsglied in der Entwicklung der Gleichung \Go{de-q-F36-6-13}{(13.)} \Go{de-F36-s6}{§ 6}. Ersetzt man in demselben \(u\) und \(du\) durch \(x\) und \(y\), so erhält man\FA{q-F36-10-7}
\[\sum\limits_{\lambda} x_{\alpha\lambda} y_{\beta\lambda} = 0, \tag{7.}\]
wo
\[y_{\alpha\beta} = a'_{\alpha\beta} y' + a''_{\alpha\beta} y'' + a'''_{\alpha\beta} y''' \tag{8.}\]
ist. Durch die Betrachtung der Glieder der zweiten Dimension in der Formel \Go{de-q-F36-5-5}{(5.)} \Go{de-F36-s5}{§ 5} zeigt man, dass die Gleichung \Go{de-q-F36-10-7}{(7.)} auch gilt, wenn \(\alpha = \beta\) ist. Aus der Formel \(\sum \sigma'_{0\lambda} \sigma'_{1\lambda} = 0\) folgt daher, dass eine Relation von der Form
\[C_{2} \sigma_{13} \sigma_{03} + C_{3} \sigma_{12} \sigma_{02} + \sum\limits_{\lambda}{}_{4}^{7} C_{\lambda} \sigma_{0\lambda} \sigma_{1\lambda} = 0\]
besteht, deren Coefficienten die Gleichung
\[C_{2} x_{13} y_{03} + C_{3} x_{12} y_{02} + \sum\limits_{\lambda}{}_{4}^{7} C_{\lambda} x_{0\lambda} y_{1\lambda} = 0\]
identisch befriedigen. Setzt man
\[x_{04} = x_{05} = y_{16} = y_{17} = 0,\]
so erhält man
\[C_{2} [13, 04, 05][03, 16, 17] + C_{3} [12, 04, 05][02, 16, 17] = 0\]
und folglich der Formel \Go{de-q-F36-9-20}{(20.)} \Go{de-F36-s9}{§ 9} zufolge \(C_{2} f_{2} = C_{3} f_{3}\). Setzt man
\[x_{12} = x_{05} = y_{16} = y_{17} = 0,\]
so erhält man
\[C_{2} [13, 12, 05][03, 16, 17] + C_{4} [04, 12, 05][14, 16, 17] = 0\]
oder \(C_{2} f_{2} f_{0234}^{2} f_{1234}^{2} = C_{4} f f_{4}\). Mithin ist\FA{q-F36-10-9}
\[\frac{f \sigma_{13} \sigma_{03}}{f_{2}} + \frac{f \sigma_{12} \sigma_{02}}{f_{3}} + \sum\limits_{\lambda}{}_{4}^{7} \frac{f_{123\lambda}^{2} f_{023\lambda}^{2} \sigma_{0\lambda} \sigma_{1\lambda}}{f_{\lambda}} = 0. \tag{9.}\]
In ähnlicher Weise führt die Formel \(\sum \sigma'_{0\lambda} \sigma'_{4\lambda} = 0\) zu der Gleichung
\[\left\{ \begin{aligned} & \frac{f_{5671}^{2} \sigma_{23} \sigma_{41}}{f_{1}} + \frac{f_{5672}^{2} \sigma_{31} \sigma_{42}}{f_{2}} + \frac{f_{5673}^{2} \sigma_{12} \sigma_{43}}{f_{3}} \\ & + \frac{f_{1235}^{2} \sigma_{05} \sigma_{67}}{f_{5}} + \frac{f_{1236}^{2} \sigma_{06} \sigma_{75}}{f_{6}} + \frac{f_{1237}^{2} \sigma_{07} \sigma_{56}}{f_{7}} = 0, \end{aligned} \right. \tag{10.}\]
und die Formel \(\sum \sigma'_{4\lambda} \sigma'_{5\lambda}\)\Sic{f316} zu der Gleichung
\[\sum\limits_{\lambda}{}_{0}^{3} \frac{f_{567\lambda}^{2} f_{467\lambda}^{2} \sigma_{4\lambda} \sigma_{5\lambda}}{f_{\lambda}} + \frac{f \sigma_{57} \sigma_{47}}{f_{6}} + \frac{f \sigma_{56} \sigma_{46}}{f_{7}} = 0. \tag{11.}\]
Nun mögen \(\alpha\beta\gamma\delta\) die Indices 0123 und \(\varkappa\lambda\mu\nu\) die Indices 4567 in irgend einer Reihenfolge bezeichnen. Dann ist \(\sigma'_{\alpha\beta} = C_{\alpha\beta} \sigma_{\gamma\delta}\), \(\sigma'_{\varkappa\lambda} = C_{\varkappa\lambda} \sigma_{\mu\nu}\) und \NFolio{F36}{79}\(\sigma'_{\alpha\varkappa} = C_{\alpha\varkappa} \sigma_{\alpha\varkappa}\). Aus der Vergleichung der Formel \Go{de-q-F36-10-5}{(5.)} mit der Relation \(\varphi(u) = \sum (\sigma'_{0\lambda})^{2}\) ergiebt sich
\[C_{01}^{2} = \frac{f^{2}}{f_{0} f_{1}}, \quad C_{02}^{2} = \frac{f^{2}}{f_{0} f_{2}}, \quad \ldots \quad C_{07}^{2} = \frac{f f_{1237}^{4}}{f_{0} f_{7}}.\]
Ebenso findet man
\[C_{12}^{2} = \frac{f^{2}}{f_{1} f_{2}}, \quad C_{13}^{2} = \frac{f^{2}}{f_{1} f_{3}}, \quad \ldots \quad C_{17}^{2} = \frac{f f_{0237}^{4}}{f_{1} f_{7}}.\]
Ferner erhält man aus der Relation \Go{de-q-F36-10-9}{(9.)}
\[C_{02} C_{12} : C_{03} C_{13} : \cdots : C_{07} C_{17} = \frac{f}{f_{2}} : \frac{f}{f_{3}} : \cdots : \frac{f_{1237}^{2} f_{0237}^{2}}{f_{7}}.\]
Aus diesen Gleichungen kann man die Constanten \(C_{\alpha\beta}\) berechnen. Setzt man \(\sqrt{abc\ldots} = \sqrt{a} \sqrt{b} \sqrt{c} \ldots\), so findet man, dass entweder\FA{q-F36-10-12}
\[\left\{ \begin{aligned} & \sigma'_{\alpha\beta}(u) = \frac{f \sigma_{\gamma\delta}(u)}{\sqrt{f_{\alpha} f_{\beta}}}, \quad \sigma'_{\varkappa\lambda}(u) = \frac{f \sigma_{\mu\nu}(u)}{\sqrt{f_{\varkappa} f_{\lambda}}}, \\ & \sigma'_{\alpha\varkappa}(u) = \frac{\sqrt{f} f_{\beta\gamma\delta\varkappa}^{2} \sigma_{\alpha\varkappa}(u)}{\sqrt{f_{\alpha} f_{\varkappa}}} = \frac{\sqrt{f} f_{\alpha\lambda\mu\nu}^{2} \sigma_{\alpha\varkappa}(u)}{\sqrt{f_{\alpha} f_{\varkappa}}} \end{aligned} \right. \tag{12.}\]
ist, oder dass diesen Ausdrücken sämmtlich das entgegengesetzte Zeichen ertheilt werden darf. Man könnte also noch in jeder dieser Formeln den Factor \(\sqrt{1}\) hinzufügen. Dann enthalten sie zehn Quadratwurzeln \(\sqrt{f_{0}},\penalty300  \ldots \sqrt{f_{7}},\penalty300  \sqrt{f}\) und \(\sqrt{1}\), für welche sich auf dem obigen Wege keine Bestimmung ergiebt. Durch Uebertragung der Gleichung \Go{de-q-F36-5-4}{(4.)} \Go{de-F36-s5}{§ 5} findet man, wie ich zeigen werde, zwischen denselben die Beziehung\FA{q-F36-10-13}
\[\sqrt{f_{0} f_{1} f_{2} f_{3}} = \sqrt{f_{4} f_{5} f_{6} f_{7}}. \tag{13.}\]
Ausserdem kommen jene Wurzeln in den obigen Formeln nur in gewissen Verbindungen vor, welche sich sämmtlich durch
\[\sqrt{1}, \quad \sqrt{f_{0} f_{1}}, \quad \ldots \quad \sqrt{f_{0} f_{3}}, \quad \sqrt{f_{0} f_{4} f}, \quad \ldots \quad \sqrt{f_{0} f_{7} f}\]
ausdrücken lassen. Mithin bleiben darin nur sieben Vorzeichen unbestimmt. Da aber auch bei der Definition der Functionen \(\sigma_{\alpha\beta}\) sieben Vorzeichen, nämlich die von \(g_{01}, \ldots g_{07}\), willkürlich gelassen waren, so folgt daraus, dass die Vorzeichen der in den Formeln \Go{de-q-F36-10-12}{(12.)} auftretenden Wurzeln keiner andern Beschränkung unterliegen als der Gleichung \Go{de-q-F36-10-13}{(13.)}. Der Einfachheit halber will ich ausserdem \(\sqrt{1} = +1\) setzen.

Die Betrachtung der Glieder der ersten Dimension in jenen Gleichungen führt zu den Formeln
\[x'_{\alpha\beta} = \frac{f x_{\gamma\delta}}{\sqrt{f_{\alpha} f_{\beta}}}, \quad x'_{\varkappa\lambda} = \frac{f x_{\mu\nu}}{\sqrt{f_{\varkappa} f_{\lambda}}}, \quad x'_{\alpha\varkappa} = \frac{\sqrt{f} f_{\beta\gamma\delta\varkappa}^{2} x_{\alpha\varkappa}}{\sqrt{f_{\alpha} f_{\varkappa}}} = \frac{\sqrt{f} f_{\alpha\lambda\mu\nu}^{2} x_{\alpha\varkappa}}{\sqrt{f_{\alpha} f_{\varkappa}}}. \tag{14.}\] \NFolio{F36}{80}Die nämlichen Formeln habe ich auf einem anderen Wege J. C. \Go{de-F35-s6}{§ 6} entwickelt, und aus ihnen die Beziehung \Go{de-q-F36-10-13}{(13.)} abgeleitet. Man kann diese aber auch auf folgendem Wege finden:

Nach Formel \Go{de-q-F36-5-1}{(1.)} \Go{de-F36-s5}{§ 5} und \Go{de-q-F36-10-12}{(12.)} ist
\[\frac{g'_{\alpha\beta} \vartheta'_{k\alpha\beta}}{c'} = \frac{f}{\sqrt{f_{\alpha} f_{\beta}}} \frac{g_{\gamma\delta} \vartheta_{k\gamma\delta}}{c},\]
und folglich, weil \(\vartheta'_{k\alpha\beta} = \vartheta_{k\alpha\beta aaa} = -(k, \gamma\delta) \vartheta_{k\gamma\delta}\) ist,
\[g'_{\alpha\beta} = -(k, \gamma\delta) \frac{c_{0123}}{c} \frac{f}{\sqrt{f_{0} f_{1}}} g_{\gamma\delta}.\text{\Sic{f317}}\]
Nach Formel \Go{de-q-F36-9-9}{(9.)} \Go{de-F36-s9}{§ 9} ist
\[c'^{3} h' c'_{0123} f'_{0123} = \varepsilon'_{4567} g'_{01} g'_{02} g'_{03} g'_{12} g'_{13} g'_{23}.\]
Nun ist aber \(h' = h\), \(\varepsilon'_{4567} = \varepsilon_{4567}\), \(c'_{0123} = (a, k) c\) und\FA{q-F36-10-15}
\[c^{4} f_{0} f_{1} f_{2} f_{3} = (a) f^{4} c_{0123}^{4}, \tag{15.}\]
und mithin
\[f'_{0123} = \frac{f^{2}}{\sqrt{f_{0} f_{1} f_{2} f_{3}}} f_{0123}. \tag{16.}\]
Ebenso findet man \(f'_{4567} = \frac{f^{2}}{\sqrt{f_{4} f_{5} f_{6} f_{7}}} f_{4567}\), und daraus ergiebt sich die Relation \Go{de-q-F36-10-13}{(13.)}. Mit Hülfe der Formeln \Go{de-q-F36-9-18}{(18.)}, \Go{de-q-F36-9-19}{(19.)}, \Go{de-q-F36-9-20}{(20.)} \Go{de-F36-s9}{§ 9} habe ich J. C. \Go{de-F35-s7}{§ 7} weiter nachgewiesen, dass
\[f'_{0124} = -\frac{f \sqrt{f f_{4}}}{\sqrt{f_{0} f_{1} f_{2}} f_{0124}}, \tag{17.}\]
\[f'_{0145} = -\frac{f}{\sqrt{f_{0} f_{1} f_{4} f_{5}}} f_{0145} f_{0234} f_{0235} f_{1234} f_{1235} \tag{18.}\]
und
\[m' = -m, \quad f' = \frac{f^{4}}{f_{0} f_{1} f_{2} f_{3}} f \tag{19.}\]
ist. Ferner kann sich z. B. \(\sigma'_{0145}\) von \(\sigma_{2345}\) nur um einen constanten Factor unterscheiden. Setzt man \(u = 0\), so erhält man \(\frac{\sigma'_{0145}}{f'_{0145}} = \frac{\sigma_{2345}}{f_{2345}}\). Es ergeben sich also die Relationen
\[\sigma'(u) = \frac{\sigma_{0123}(u)}{f_{0123}}, \quad \sigma'_{0123}(u) = \frac{f^{2} f_{0123}}{\sqrt{f_{0} f_{1} f_{2} f_{3}}} \sigma(u), \tag{20.}\]
\[\sigma'_{0124}(u) = -\frac{f \sqrt{f f_{4}}}{\sqrt{f_{0} f_{1} f_{2}}} \frac{\sigma_{0124}(u)}{f_{0124}^{2}}, \tag{21.}\]
\[\sigma'_{0145}(u) = -\frac{f}{\sqrt{f_{0} f_{1} f_{4} f_{5}}} f_{0145} f_{0234} f_{0235} f_{1234} f_{1235} \frac{\sigma_{2345}(u)}{f_{2345}}. \tag{22.}\] \NFolio{F36}{81}Berechnet man mittelst der Formel \Go{de-q-F36-9-12}{(12.)} \Go{de-F36-s9}{§ 9} die Function \(\psi'_{01}\), so vertauschen sich in der Summe nur die beiden letzten Glieder, und man erhält
\[\psi'_{01} = \psi_{01}, \quad \psi'_{45} = \psi_{45}. \tag{23.}\]
Vertauscht man in jener Formel die Indices 1 und 4, so findet man
\[f_{5670} \psi'_{04} = \sum \sigma_{0\lambda} \sigma_{\lambda567} = \psi_{0567}\]
und daher
\[\psi'_{04} = \frac{\psi_{1234}}{f_{1234}}, \quad \psi'_{40} = \frac{\psi_{5670}}{f_{5670}}. \tag{24.}\]
Umgekehrt ergiebt sich aus der Formel \(\psi'_{0567} = \sum \sigma'_{0\lambda} \sigma'_{\lambda567}\) die Relation
\[\frac{\psi'_{1234}}{f'_{1234}} = \psi_{04}, \quad \frac{\psi'_{5670}}{f'_{5670}} = \psi_{40}. \tag{25.}\]
Ferner ist \(\psi'_{0123} = \sum \sigma'_{0\lambda} \sigma'_{\lambda123} = -\frac{f^{2}}{\sqrt{f_{0} f_{1} f_{2} f_{3}}} \sum \sigma_{0\lambda} \sigma_{\lambda123}\) und folglich
\[\frac{\psi'_{0123}}{f'_{0123}} = -\frac{\psi_{0123}}{f_{0123}}. \tag{26.}\]
Den constanten Factor \(C\), durch welchen sich \(\psi'_{0145}\) von \(\psi_{0145}\) unterscheidet, könnte man bestimmen, indem man in der Gleichung \(\sum \sigma'_{0\lambda} \sigma'_{\lambda145} = C \sum \sigma_{0\lambda} \sigma_{\lambda145}\) \(u = [02]\) setzt. Indessen ist es bequemer, die Methode anzuwenden, die ich J. C. \Go{de-F35-s7}{§ 7} benutzt habe. Man findet so
\[\frac{\psi'_{0145}}{f'_{0145}} = \frac{\psi_{0145}}{f_{0145}}. \tag{27.}\]

Mit Hülfe dieser Formeln kann man jede Relation auf alle Formen bringen, die sie anzunehmen vermag. So ist z. B. nach \Go{de-q-F36-8-26}{(26.)} \Go{de-F36-s8}{§ 8}
\[\sigma' \left(\begin{array}{cccc} 0 & 1 & 2 & 4 \\ 0 & 1 & 2 & 4 \end{array}\right) = \psi'^{2}_{0124} + \varphi' \varphi'_{0124}\]
und nach \Go{de-q-F36-5-8}{(8.)} \Go{de-F36-s5}{§ 5} \(\varphi'_{0124} = f'^{2}_{0124} \varphi_{34}\) und folglich\FA{q-F36-10-28}
\[\begin{vmatrix} 0 & \sigma_{23} & \sigma_{13} & f_{0567}^{2} \sigma_{04} \\ \sigma_{23} & 0 & \sigma_{03} & f_{1567}^{2} \sigma_{14} \\ \sigma_{13} & \sigma_{03} & 0 & f_{2567}^{2} \sigma_{24} \\ f_{0567}^{2} \sigma_{04} & f_{1567}^{2} \sigma_{14} & f_{2567}^{2} \sigma_{24} & 0 \end{vmatrix} = (\prod\limits_{\lambda}{}_{0}^{2} f_{\lambda567})^{2} (\psi_{34}^{2} + \varphi \varphi_{34}). \tag{28.}\]

Die Function \(\psi_{0234,1234}\) ist in \Go{de-F36-s6}{§ 6} durch folgende Bedingungen definirt: Ihre Charakteristik ist \([01]\), ihre Entwicklung fängt an der Stelle \([0234]\) mit den Gliedern der dritten Dimension an, und sie hat für \(u = 0\) den Werth \(f_{0234} f_{1234}\). In ähnlicher Weise definire ich allgemein, wenn \(a\) und \(b\) zwei azygetische Charakteristiken sind, eine Function \(\psi_{a,b} = \psi_{b,a}\). Ihre Charakteristik \NFolio{F36}{82}ist \(ab\), ihre Entwicklung beginnt an der Stelle \(a\) (und mithin auch an der Stelle \(b\)) mit den Gliedern der dritten Dimension, und für \(u = 0\) ist
\[\psi_{\varkappa\lambda,\varkappa\mu} = 1, \quad \psi_{\varkappa\lambda,\varkappa\alpha\beta\gamma} = f_{\varkappa\alpha\beta\gamma} \quad \text{und} \quad \psi_{\varkappa\lambda\mu\nu,\varkappa\lambda\mu\varrho} = f_{\varkappa\lambda\mu\nu} f_{\varkappa\lambda\mu\varrho}.\]
Dann ist \(\psi'_{0134,0124} = f'_{0134} f'_{0124} \varphi_{24,34}\)\Sic{f318}, und aus der Gleichung \Go{de-q-F36-8-28}{(28.)} \Go{de-F36-s8}{§ 8}
\[\sigma' \left(\begin{array}{cccc} 0 & 1 & 3 & 4 \\ 0 & 1 & 2 & 4 \end{array}\right) = \psi'_{0134} \psi'_{0124} + \varphi' \psi'_{0134,0124}\]
ergiebt sich folglich die Relation\FA{q-F36-10-29}
\[\begin{vmatrix} 0 & \sigma_{23} & \sigma_{13} & f_{0567}^{2} \sigma_{04} \\ \sigma_{23} & 0 & \sigma_{03} & f_{1567}^{2} \sigma_{14} \\ \sigma_{12} & \sigma_{02} & \sigma_{01} & f_{3557}^{2} \sigma_{34} \\ f_{0567}^{2} \sigma_{04} & f_{1567}^{2} \sigma_{14} & f_{2567}^{2} \sigma_{24} & 0 \end{vmatrix} = -f_{0567}^{2} f_{1567}^{2} f_{2567} f_{3567} (\psi_{24} \psi_{34} + \varphi \psi_{24,34}).\text{\Sic{f319}} \tag{29.}\]
Aus der Formel \Go{de-q-F36-8-29}{(29.)} \Go{de-F36-s8}{§ 8}
\[4\varphi' \sigma'_{23} \sigma'_{31} \sigma'_{12} \sigma'_{04} \sigma'_{05} \sigma'_{45} = \psi'^{2}_{1236} \varphi'_{1237} + \psi'^{2}_{1237} \varphi'_{1236} - 2\psi'_{1236} \psi'_{1237} \psi'_{1236,1237} + \varphi' (\varphi'_{1236} \varphi'_{1237} - \psi'^{2}_{1236,1237})\text{\Sic{f320}}\]
folgt die Relation\FA{q-F36-10-30}
\[\frac{4}{f} \sigma_{01} \sigma_{02} \sigma_{03} \sigma_{04} \sigma_{05} \sigma_{67} = \psi_{06}^{2} \varphi_{07} + \psi_{07}^{2} \varphi_{06} - 2\psi_{06} \psi_{07} \psi_{06,07} + \varphi (\varphi_{06} \varphi_{07} - \psi_{06,07}^{2}). \tag{30.}\]

Aus der Gleichung \Go{de-q-F36-8-20}{(20.)} \Go{de-F36-s8}{§ 8}
\[\sigma'_{0123} \psi'_{0123} = \sigma'_{23} \sigma'_{31} \sigma'_{12} + \sigma'_{02} \sigma'_{03} \sigma'_{23} + \sigma'_{03} \sigma'_{01} \sigma'_{31} + \sigma'_{01} \sigma'_{02} \sigma'_{12}\]
ergiebt sich
\[-f \sigma \psi_{0123} = f_{0} \sigma_{01} \sigma_{02} \sigma_{03} + f_{1} \sigma_{10} \sigma_{12} \sigma_{13} + f_{2} \sigma_{20} \sigma_{21} \sigma_{23} + f_{3} \sigma_{30} \sigma_{31} \sigma_{32}, \tag{31.}\]
und mithin lässt sich der Quotient zweier geraden Sigmafunctionen in der Form
\[\frac{\sigma_{0123}}{f \sigma} = -\frac{\sigma_{23} \sigma_{31} \sigma_{12} + \sigma_{02} \sigma_{03} \sigma_{23} + \sigma_{03} \sigma_{01} \sigma_{31} + \sigma_{01} \sigma_{02} \sigma_{12}}{f_{0} \sigma_{01} \sigma_{02} \sigma_{03} + f_{1} \sigma_{10} \sigma_{12} \sigma_{13} + f_{2} \sigma_{20} \sigma_{21} \sigma_{23} + f_{3} \sigma_{30} \sigma_{31} \sigma_{32}} \tag{32.}\]
durch die ungeraden Sigmafunctionen darstellen, oder es ist nach \Go{de-q-F36-9-18}{(18.)} und \Go{de-q-F36-9-19}{(19.)} \Go{de-F36-s9}{§ 9}\FA{q-F36-10-33}
\[\left\{ \begin{aligned} & \sigma ([01, 02, 03] \sigma_{23} \sigma_{31} \sigma_{12} - [10, 12, 13] \sigma_{02} \sigma_{03} \sigma_{23} + \cdots) \\ & = \frac{\sigma_{0123}}{f_{0123}} ([23, 31, 12] \sigma_{01} \sigma_{02} \sigma_{03} + [23, 02, 03] \sigma_{10} \sigma_{12} \sigma_{13} + \cdots). \end{aligned} \right. \tag{33.}\]
Auf diese Formel, die man auch leicht direct herstellen kann, und die auch gilt, wenn man die constanten Factoren der Functionen \(\sigma_{\alpha\beta}\) ganz willkürlich wählt, kann man, wie ich beiläufig zeigen will, einen neuen Beweis des Satzes gründen, den ich in meiner Arbeit \emph{\Go{de-F31}{Ueber die constanten Factoren der Thetareihen}} (siehe dieses Journal Bd. 98; § 5) entwickelt habe. Nach Formel \Go{de-q-F36-2-6}{(6.)} \Go{de-F36-s2}{§ 2} ist
\[c \vartheta_{k}(v+w) \vartheta_{k}(w+u) \vartheta_{k}(u+v) = \sum\limits_{\lambda} (\alpha\lambda) \vartheta_{k\alpha\lambda}(u) \vartheta_{k\alpha\lambda}(v) \vartheta_{k\alpha\lambda}(w) \vartheta_{k\alpha\lambda}(u+v+w).\] \NFolio{F36}{83}Ist \(\alpha\) einer der Indices 0, 1, 2, 3, und setzt man \(w = [a] = [0123]\), und ersetzt man \(v\) durch \(-v-u\), so findet man
\[\begin{aligned} & c \vartheta_{k}(u) \vartheta_{k'}(u+v) \vartheta_{k}(v) - c' \vartheta_{k}(u) \vartheta_{k}(u+v) \vartheta_{k'}(v) \\ & \quad = \sum\limits_{\lambda} ((k, \alpha\lambda))(\alpha\lambda, a) \vartheta_{k'\alpha\lambda}(0) \vartheta_{k\alpha\lambda}(u) \vartheta_{k'\alpha\lambda}(v) \vartheta_{k\alpha\lambda}(u+v), \end{aligned}\text{\Sic{f321}}\]
wo sich \(\lambda\) von 4 bis 7 bewegt. Vermehrt man \(v\) um \(\alpha\beta\), wo \(\beta = 0,\penalty300  1,\penalty300  2,\penalty300  3\) von \(\alpha\) verschieden ist, so erhält man
\[\begin{aligned} & c \vartheta_{k'}(u) \vartheta_{k'\alpha\beta}(u+v) \vartheta_{k\alpha\beta}(v) - c' \vartheta_{k}(u) \vartheta_{k\alpha\beta}(u+v) \vartheta_{k'\alpha\beta}(v) \\ & \quad = \sum\limits_{\lambda} ((k, \alpha\lambda))(\lambda, a)(\alpha\lambda, \alpha\beta) \vartheta_{k'\alpha\lambda}(0) \vartheta_{k\alpha\lambda}(u) \vartheta_{k'\beta\lambda}(v) \vartheta_{k\beta\lambda}(u+v). \end{aligned}\]
Differentiirt man diese Gleichung nach \(v\) und setzt dann \(v = 0\), so ergiebt sich
\[\begin{aligned} & c \vartheta_{k'}(u) \vartheta_{k'\alpha\beta}(u) d\vartheta_{k\alpha\beta}(0) - c' \vartheta_{k}(u) \vartheta_{k\alpha\beta}(u) d\vartheta_{k'\alpha\beta}(0) \\ & \quad = \sum\limits_{\lambda} ((k, \alpha\lambda))(\lambda, a)(\alpha\lambda, \alpha\beta) \vartheta_{k'\alpha\lambda}(0) \vartheta_{k\alpha\lambda}(u) \vartheta_{k'\beta\lambda}(0) d\vartheta_{k\beta\lambda}(u). \end{aligned}\]
Setzt man also
\[(\lambda, \alpha) \sqrt{((k, \lambda))} \sqrt{(\lambda, a)} \vartheta_{k'\alpha\lambda}(0) \vartheta_{k\alpha\lambda}(u) = R_{\alpha\lambda} \qquad \left(\begin{array}{l} \alpha = 0, 1, 2, 3 \\ \lambda = 4, 5, 6, 7 \end{array}\right),\]
so ist
\[\sum\limits_{\lambda} R_{\alpha\lambda} dR_{\beta\lambda} = ((k, \alpha))(\alpha, \alpha\beta)(c \vartheta_{k'}(u) \vartheta_{k'\alpha\beta}(u) d\vartheta_{k\alpha\beta}(0) - c' \vartheta_{k}(u) \vartheta_{k\alpha\beta}(u) d\vartheta_{k'\alpha\beta}(0)).\]
Setzt man aber in den obigen Gleichungen \(v = 0\), so erhält man
\[\sum\limits_{\lambda} R_{\alpha\lambda}^{2} = (c \vartheta_{k'}(u))^{2} - (c' \vartheta_{k}(u))^{2}, \quad \sum\limits_{\lambda} R_{\alpha\lambda} R_{\beta\lambda} = 0.\]
Daher bilden die Grössen \(R_{\alpha\lambda}\) ein orthogonales System, und mithin ist die Determinante vierten Grades
\[|R_{\alpha\lambda}| = \pm [(c \vartheta_{k'}(u))^{2} - (c' \vartheta_{k}(u))^{2}]^{2}.\]
Sind \(\varphi_{0},\penalty300  \varphi_{1},\penalty300  \varphi_{2},\penalty300  \varphi_{3}\) irgend vier Functionen von \(u',\penalty300  u'',\penalty300  u'''\), so bezeichne ich die Determinante
\[\left| \varphi_{\alpha}, \quad \frac{\partial \varphi_{\alpha}}{\partial u'}, \quad \frac{\partial \varphi_{\alpha}}{\partial u''}, \quad \frac{\partial \varphi_{\alpha}}{\partial u'''} \right| \qquad (\alpha = 0, 1, 2, 3)\]
mit \([\varphi_{0},\penalty300  \varphi_{1},\penalty300  \varphi_{2},\penalty300  \varphi_{3}]\). Multiplicirt man dann die Determinante \([R_{04},\penalty300  R_{05},\penalty300  R_{06},\penalty300  R_{07}]\) mit der Determinante \(|R_{\alpha\lambda}|\), so erhält man mit Hülfe der entwickelten Formeln
\[\begin{gathered} C(\sigma'^{2} - \sigma^{2})[\sigma_{04}, \sigma_{05}, \sigma_{06}, \sigma_{07}] \\ = |\sigma' \sigma_{23} a_{01}^{(\nu)} - \sigma \sigma_{01} a_{23}^{(\nu)}, \quad \sigma' \sigma_{31} a_{02}^{(\nu)} - \sigma \sigma_{02} a_{31}^{(\nu)}, \quad \sigma' \sigma_{12} a_{03}^{(\nu)} - \sigma \sigma_{03} a_{12}^{(\nu)}| \\ = \sigma'^{3} \sigma_{23} \sigma_{31} \sigma_{12} [01, 02, 03] \\ - \sigma'^{2} \sigma (\sigma_{10} \sigma_{12} \sigma_{13} [23, 02, 03] + \sigma_{20} \sigma_{21} \sigma_{23} [31, 03, 01] + \sigma_{30} \sigma_{31} \sigma_{32} [12, 01, 02]) \\ + \sigma' \sigma^{2} (-\sigma_{02} \sigma_{03} \sigma_{23} [10, 12, 13] + \sigma_{03} \sigma_{01} \sigma_{31} [20, 21, 23] - \sigma_{01} \sigma_{02} \sigma_{12} [30, 31, 32]) \\ - \sigma^{3} \sigma_{01} \sigma_{02} \sigma_{03} [23, 31, 12], \end{gathered}\] \NFolio{F36}{84}wo \(C\) eine Constante und \(\sigma'(u) = \frac{\sigma_{0123}(u)}{f_{0123}}\) ist. Aus dieser Gleichung folgt in Verbindung mit \Go{de-q-F36-10-33}{(33.)}
\[C[\sigma_{04}, \sigma_{05}, \sigma_{06}, \sigma_{07}] = [23, 31, 12] \sigma \sigma_{01} \sigma_{02} \sigma_{03} + [01, 02, 03] \sigma' \sigma_{23} \sigma_{31} \sigma_{12}.\]
Vermehrt man hier \(u\) um eine beliebige halbe Periode, so erhält man eine Gleichung von der Form
\[[\vartheta_{a}, \vartheta_{b}, \vartheta_{c}, \vartheta_{d}] = A \vartheta_{p} \vartheta_{q} \vartheta_{r} \vartheta_{s} + B \vartheta_{pt} \vartheta_{qt} \vartheta_{rt} \vartheta_{st}, \tag{34.}\]
wo \(A\) und \(B\) zwei Constanten sind, die acht Charakteristiken \(a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  p,\penalty300  q,\penalty300  r,\penalty300  s\) irgend ein Fundamentalsystem bilden und \(t = pqrs \equiv abcd\) ist.

\Head{\SecMark{F36-s11}{§ 11. Die quadratische Form h(z) und ihre adjungirte Form g(w)}§ 11. Die quadratische Form \(h(z)\) und ihre adjungirte Form \(g(w)\).}
Setzt man in der Gleichung \Go{de-q-F36-6-10}{(10.)} \Go{de-F36-s6}{§ 6} \(v = -u\), \(v' = 0\), \(u' = [01]\), \(w = [02]\), so erhält man
\[-8 \vartheta_{k}(u) \vartheta_{k12}(u) \vartheta_{k20}(u) \vartheta_{k01}(u) = \sum\limits_{r} (0r, r)(r, 12) \vartheta_{kr12}(0) \vartheta_{kr20}(0) \vartheta_{kr01}(0) \vartheta_{kr}(2u).\]
Da die linke Seite eine ungerade Function ist, so durchläuft \(kr\) nur die ungeraden Charakteristiken \([k\varkappa\lambda]\), und folglich ist
\[-8 \vartheta_{k}(u) \vartheta_{k12}(u) \vartheta_{k20}(u) \vartheta_{k01}(u) = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda}{}_{3}^{7} (012\varkappa\lambda, \varkappa\lambda) c_{12\varkappa\lambda} c_{20\varkappa\lambda} c_{01\varkappa\lambda} \vartheta_{k\varkappa\lambda}(2u).\]
Nach Formel \Go{de-q-F36-4-1}{(1.)} und \Go{de-q-F36-4-20}{(20.)} \Go{de-F36-s4}{§ 4} ist
\[c c_{012\varkappa} c_{012\lambda} g_{\varkappa,\lambda,012} = -(012\varkappa\lambda, \varkappa\lambda) c_{12\varkappa\lambda} c_{20\varkappa\lambda} c_{01\varkappa\lambda} g_{0,1,2}\]
und mithin nach \Go{de-q-F36-4-10}{(10.)} und \Go{de-q-F36-4-18}{(18.)} \Go{de-F36-s4}{§ 4}
\[c^{3} f_{012\varkappa} f_{012\lambda} g_{\varkappa\lambda} = -(012\varkappa\lambda, \varkappa\lambda) c_{12\varkappa\lambda} c_{20\varkappa\lambda} c_{01\varkappa\lambda} g_{12} g_{20} g_{01}.\]
Demnach ergiebt sich
\[8 \sigma(u) \sigma_{12}(u) \sigma_{20}(u) \sigma_{01}(u) = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda} f_{012\varkappa} f_{012\lambda} \sigma_{\varkappa\lambda}(2u)\]
und ebenso allgemein\FA{q-F36-11-1}
\[8 \sigma(u) \sigma_{\beta\gamma}(u) \sigma_{\gamma\alpha}(u) \sigma_{\alpha\beta}(u) = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda} f_{\alpha\beta\gamma\varkappa} f_{\alpha\beta\gamma\lambda} \sigma_{\varkappa\lambda}(2u), \tag{1.}\]
wo \(\varkappa, \lambda\) alle verschiedenen Paare der Indices von 0 bis 7 durchlaufen. Setzt man also unter Anwendung der Bezeichnung \Go{de-q-F36-9-3}{(3.)} \Go{de-F36-s9}{§ 9}\FA{q-F36-11-2}
\[8 \sigma(u) h(z) = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda} \sigma_{\varkappa\lambda}(2u) z_{\varkappa} z_{\lambda}, \tag{2.}\]
so ist \(h(z)\) eine quadratische Function der vier Variabeln \(z^{(0)},\penalty300  z',\penalty300  z'',\penalty300  z'''\), welche an der Stelle\NFolio{F36}{85}
\[z^{(0)} = \begin{vmatrix} a'_{\alpha} & a''_{\alpha} & a'''_{\alpha} \\ a'_{\beta} & a''_{\beta} & a'''_{\beta} \\ a'_{\gamma} & a''_{\gamma} & a'''_{\gamma} \end{vmatrix}, \quad z' = -\begin{vmatrix} a_{\alpha}^{(0)} & a''_{\alpha} & a'''_{\alpha} \\ a_{\beta}^{(0)} & a''_{\beta} & a'''_{\beta} \\ a_{\gamma}^{(0)} & a''_{\gamma} & a'''_{\gamma} \end{vmatrix}, \quad z'' = \begin{vmatrix} a_{\alpha}^{(0)} & a'_{\alpha} & a'''_{\alpha} \\ a_{\beta}^{(0)} & a'_{\beta} & a'''_{\beta} \\ a_{\gamma}^{(0)} & a'_{\gamma} & a'''_{\gamma} \end{vmatrix}, \quad z''' = -\begin{vmatrix} a_{\alpha}^{(0)} & a'_{\alpha} & a''_{\alpha} \\ a_{\beta}^{(0)} & a'_{\beta} & a''_{\beta} \\ a_{\gamma}^{(0)} & a'_{\gamma} & a''_{\gamma} \end{vmatrix},\]
oder, wie ich mich kurz ausdrücken will, im Schnittpunkte der drei Ebenen \(a_{\alpha},\penalty300  a_{\beta},\penalty300  a_{\gamma}\) den Werth \(\sigma_{\beta\gamma}(u) \sigma_{\gamma\alpha}(u) \sigma_{\alpha\beta}(u)\) hat. Setzt man \(s_{\lambda\lambda} = \sqrt{\varphi(2u)}\), \(s_{\varkappa\lambda} = \sigma_{\varkappa\lambda}(2u)\), so ist nach Gleichung \Go{de-q-F36-9-5}{(5.)} \Go{de-F36-s9}{§ 9} auch
\[16 \sigma(u) h(z) = \sum\limits_{\varkappa,\lambda} s_{\varkappa\lambda} z_{\varkappa} z_{\lambda}.\]
Sind nun \(A_{\lambda}^{(\mu)}\) die in \Go{de-F36-s8}{§ 8} eingeführten Functionen, in denen aber \(u\) durch \(2u\) ersetzt ist, und ist
\[\sum\limits_{\lambda} A_{\lambda}^{(\mu)} a_{\lambda}^{(\nu)} = h_{\mu}^{(\nu)} \qquad (\mu, \nu = 0, 1, 2, 3),\]
so ist nach \Go{de-q-F36-8-33}{(33.)} und \Go{de-q-F36-8-34}{(34.)} \Go{de-F36-s8}{§ 8}
\[16 \sigma(u) h(z) = \sum\limits_{\mu} (\sum\limits_{\nu} h_{\mu}^{(\nu)} z^{(\nu)})^{2}.\]
Bezeichnet man also die Determinante von \(h(z)\) mit \(D\), so ist nach dem allgemeinen Multiplicationstheorem der Determinanten
\[(16 \sigma(u))^{2} \sqrt{D} = |h_{\mu}^{(\nu)}| = \mathfrak{S} f_{\alpha\beta\gamma\delta} F_{\alpha\beta\gamma\delta}.\]
Ist aber \(\alpha\beta\gamma\delta\varkappa\lambda\mu\nu\) eine eigentliche Vertauschung der Indices \(0,\penalty300  1,\penalty300  \ldots 7\), so ist
\[f_{\alpha\beta\gamma\delta} F_{\alpha\beta\gamma\delta} + f_{\varkappa\lambda\mu\nu} F_{\varkappa\lambda\mu\nu} = f_{\alpha\beta\gamma\delta} (F_{\alpha\beta\gamma\delta} + F_{\varkappa\lambda\mu\nu}) = 2 f_{\alpha\beta\gamma\delta} \sqrt{\varphi(2u)} \sigma_{\alpha\beta\gamma\delta}(2u),\]
mithin
\[2^{7} (\sigma(u))^{2} \sqrt{D} = \sqrt{\varphi(2u)} \mathfrak{S} f_{0\alpha\beta\gamma} \sigma_{0\alpha\beta\gamma}(2u)\]
und folglich nach Formel \Go{de-q-F36-5-18}{(18.)} \Go{de-F36-s5}{§ 5}
\[2^{8} D = \varphi(u)^{2} \varphi(2u). \tag{3.}\]
Die adjungirte Form von \(h(z) = \sum a_{\mu\nu} z^{(\mu)} z^{(\nu)}\) bezeichne ich mit \(\frac{1}{16} \varphi(u) g(w)\) und ihre Polare mit
\[\frac{1}{16} \varphi(u) g(v, w) = -\begin{vmatrix} 0 & w^{(0)} & w' & w'' & w''' \\ v^{(0)} & a_{00} & a_{01} & a_{02} & a_{03} \\ \dots & \dots & \dots & \dots & \dots \\ v''' & a_{30} & a_{31} & a_{32} & a_{33} \end{vmatrix}.\]
Ich werde zeigen, dass die Coefficienten von \(g(w)\) ungerade Thetafunctionen siebenten Grades (mit der Charakteristik \(k\)) sind, dass also die ersten Unterdeterminanten von \(D\) sämmtlich durch \(\varphi(u)\) theilbar sind. Ist \(\Phi(z)\) eine beliebige kubische Function der vier Variabeln \(z^{(\nu)}\), und ist \(\Phi_{\alpha\beta\gamma}\) ihr Werth \NFolio{F36}{86}im Schnittpunkte der drei Ebenen \(a_{\alpha},\penalty300  a_{\beta},\penalty300  a_{\gamma}\), so ist
\[\frac{\Phi(z) h(z)}{\Pi z_{\lambda}} = \mathfrak{S} \frac{\Phi_{\alpha\beta\gamma} \sigma_{\beta\gamma}(u) \sigma_{\gamma\alpha}(u) \sigma_{\alpha\beta}(u)}{z_{\alpha} z_{\beta} z_{\gamma} \Pi' f_{\lambda\alpha\beta\gamma}}, \tag{4.}\]
wo \(\lambda\) in dem Producte \(\Pi' f_{\lambda\alpha\beta\gamma}\) nur die 5 von \(\alpha,\penalty300  \beta,\penalty300  \gamma\) verschiedenen Indices durchläuft. Denn die Differenz jener beiden Ausdrücke ist, mit \(\Pi z_{\lambda}\) multiplicirt, eine ganze Function fünften Grades, welche im Schnittpunkte von je drei der acht Ebenen \(a_{0},\penalty300  a_{1},\penalty300  \ldots a_{7}\) Null ist und mithin identisch verschwindet (siehe dieses Journal Bd. 99, S. 288). Setzt man \(\Phi(z) = z_{5} z_{6} z_{7}\), so ist demnach
\[-h(z) = \mathfrak{S} \frac{\sigma_{\beta\gamma} \sigma_{\gamma\alpha} \sigma_{\alpha\beta} z_{\varkappa} z_{\lambda}}{f_{567\varkappa} f_{567\lambda}}, \tag{5.}\]
wo \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \varkappa,\penalty300  \lambda\) die Indices 0, 1, 2, 3, 4 sind. Eliminirt man \(z_{0}\) mittelst der Gleichung \(\sum f_{567\lambda} z_{\lambda} = 0\), so möge sich ergeben \(h(z) = \sum\limits_{\varkappa,\lambda}{}_{1}^{4} p_{\varkappa\lambda} z_{\varkappa} z_{\lambda}\). Setzt man zur Abkürzung \(\sigma_{01} \sigma_{02} \sigma_{12} = v_{34} = v_{43}\), \(\sigma_{01} \sigma_{03} \sigma_{13} = v_{24} = v_{42}\) u. s. w., ferner \(v_{\lambda\lambda} = 0\) und \(f_{567\lambda} = c_{\lambda}\), so ist
\[-2 c_{0}^{2} c_{\varkappa} c_{\lambda} p_{\varkappa\lambda} = c_{0}^{2} v_{\varkappa\lambda} - c_{\varkappa}^{2} v_{0\lambda} - c_{\lambda}^{2} v_{\varkappa0}.\]
Ist
\[\begin{aligned} & w_{1} = (w, a_{2}, a_{3}, a_{4}), \quad w_{2} = -(w, a_{1}, a_{3}, a_{4}), \\ & w_{3} = (w, a_{1}, a_{2}, a_{4}), \quad w_{4} = -(w, a_{1}, a_{2}, a_{3}), \end{aligned}\]
also
\[\sum\limits_{\lambda}{}_{1}^{4} w_{\lambda} z_{\lambda} = f_{1234} \sum\limits_{\nu}{}_{0}^{3} w^{(\nu)} z^{(\nu)}\]
und \(16 c_{0}^{2} q_{\varkappa\lambda} = \varphi(u) g(a_{\varkappa}, a_{\lambda})\), so ist die Form \(\frac{1}{16} \varphi(u) g(w) = \sum\limits_{\varkappa,\lambda}{}_{1}^{4} q_{\varkappa\lambda} w_{\varkappa} w_{\lambda}\) die adjungirte der Form \(\sum p_{\varkappa\lambda} z_{\varkappa} z_{\lambda}\) auch dann, wenn man \(z_{1}, \ldots z_{4}\) und \(w_{1}, \ldots w_{4}\) als die unabhängigen Variabeln betrachtet. Daher ist
\[q_{33} q_{44} - q_{34}^{2} = (p_{11} p_{22} - p_{12}^{2}) |p_{\varkappa\lambda}| \qquad (\varkappa, \lambda = 1, 2, 3, 4)\]
und folglich, weil \(c_{0}^{2} |p_{\varkappa\lambda}| = D\) ist,
\[g(a_{3}) g(a_{4}) - (g(a_{3}, a_{4}))^{2} = c_{0}^{2} \varphi(2u) (p_{11} p_{22} - p_{12}^{2}).\]
Nun ist aber
\[4 c_{0}^{4} c_{1} c_{2} (p_{11} p_{22} - p_{12}^{2}) = |c_{0}^{2} v_{\alpha\beta} - c_{\alpha}^{2} v_{0\beta} - v_{\alpha0} c_{\beta}^{2}| \qquad (\alpha, \beta = 1, 2),\text{\Sic{f322}}\]
eine Determinante zweiten Grades, die sich in die Determinante vierten Grades
\[-\begin{vmatrix} v_{00} & v_{01} & v_{02} & c_{0}^{2} \\ v_{10} & v_{11} & v_{12} & c_{1}^{2} \\ v_{20} & v_{21} & v_{22} & c_{2}^{2} \\ c_{0}^{2} & c_{1}^{2} & c_{2}^{2} & 0 \end{vmatrix}\] \NFolio{F36}{87}umwandeln lässt. Setzt man für \(v_{\varkappa\lambda}\) seinen Werth ein, multiplicirt dann die Elemente der ersten Zeile und Colonne mit \(\sigma_{04}\), die der zweiten mit \(\sigma_{14}\) und die der dritten mit \(\sigma_{24}\), so enthält jedes der Elemente \(v_{\varkappa\lambda} \sigma_{\varkappa4} \sigma_{\lambda4}\) den Factor \(\sigma_{04} \sigma_{14} \sigma_{24} \sigma_{34}\), und man findet daher, dass jene Determinante gleich ist \(\sigma_{34}^{2}\), multiplicirt mit der Determinante \Go{de-q-F36-10-28}{(28.)} \Go{de-F36-s10}{§ 10}. Folglich ist
\[g(a_{3}) g(a_{4}) - (g(a_{3}, a_{4}))^{2} = -\frac{1}{4} \varphi(2u) \sigma_{34}^{2} (\psi_{34}^{2} + \varphi \varphi_{34})\]
und allgemein\FA{q-F36-11-6}
\[g(a_{\alpha}) g(a_{\beta}) - (g(a_{\alpha}, a_{\beta}))^{2} = -\frac{1}{4} \varphi(2u) (\sigma_{\alpha\beta}(u))^{2} ((\psi_{\alpha\beta}(u))^{2} + \varphi(u) \varphi_{\alpha\beta}(u)). \tag{6.}\]
Ebenso ist
\[g(a_{2}, a_{3}) g(a_{4}) - g(a_{2}, a_{4}) g(a_{3}, a_{4}) = -c_{0}^{2} \varphi(2u) (p_{11} p_{23} - p_{12} p_{13})\]
und
\[4 c_{0}^{4} c_{1}^{2} c_{2} c_{3} (p_{11} p_{23} - p_{12} p_{13}) = -\begin{vmatrix} v_{00} & v_{01} & v_{02} & c_{0}^{2} \\ v_{10} & v_{11} & v_{12} & c_{1}^{2} \\ v_{30} & v_{31} & v_{32} & c_{3}^{2} \\ c_{0}^{2} & c_{1}^{2} & c_{2}^{2} & 0 \end{vmatrix}.\]
Diese Determinante ist gleich \(\sigma_{24} \sigma_{34}\), multiplicirt mit der Determinante \Go{de-q-F36-10-29}{(29.)} \Go{de-F36-s10}{§ 10}. Daher ist
\[g(a_{2}, a_{3}) g(a_{4}) - g(a_{2}, a_{4}) g(a_{3}, a_{4}) = -\frac{1}{4} \varphi(2u) \sigma_{24} \sigma_{34} (\psi_{24} \psi_{34} + \varphi \psi_{24,34})\]
und allgemein\FA{q-F36-11-7}
\[\left\{ \begin{aligned} & g(a_{\alpha}, a_{\beta}) g(a_{\gamma}) - g(a_{\alpha}, a_{\gamma}) g(a_{\beta}, a_{\gamma}) \\ & = -\frac{1}{4} \varphi(2u) \sigma_{\alpha\gamma}(u) \sigma_{\beta\gamma}(u) (\psi_{\alpha\gamma}(u) \psi_{\beta\gamma}(u) + \varphi(u) \psi_{\alpha\gamma,\beta\gamma}(u)). \end{aligned} \right. \tag{7.}\]

In ähnlicher Weise kann man auch die Determinante dritten Grades \(q_{44} = \sum \pm p_{11} p_{22} p_{33}\) berechnen. Der Abwechslung halber schlage ich aber einen anderen Weg ein. Aus der Relation \(\sum \pm q_{11} q_{22} q_{33} = p_{44} |p_{\varkappa\lambda}|^{2}\) folgt die Gleichung
\[\sum \pm g(a_{1}, a_{1}) g(a_{2}, a_{2}) g(a_{3}, a_{3}) = \frac{1}{16} \varphi(u) (\varphi(2u))^{2} \sigma_{23} \sigma_{31} \sigma_{12}.\]
Daher ist
\[\begin{gathered} (g(a_{0}, a_{0}) g(a_{6}, a_{6}) - (g(a_{0}, a_{6}))^{2})(g(a_{0}, a_{0}) g(a_{7}, a_{7}) - (g(a_{0}, a_{7}))^{2}) \\ - (g(a_{0}, a_{0}) g(a_{6}, a_{7}) - g(a_{0}, a_{6}) g(a_{0}, a_{7}))^{2} = g(a_{0}, a_{0}) \sum \pm g(a_{0}, a_{0}) g(a_{6}, a_{6}) g(a_{7}, a_{7}) \\ = \frac{1}{16} g(a_{0}) \varphi(u) (\varphi(2u))^{2} \sigma_{06} \sigma_{07} \sigma_{67}. \end{gathered}\]
Nach \Go{de-q-F36-11-6}{(6.)} und \Go{de-q-F36-11-7}{(7.)} ist aber die linke Seite gleich
\[\frac{1}{16} (\varphi(2u))^{2} \sigma_{06}^{2} \sigma_{07}^{2} ((\psi_{06}^{2} + \varphi \varphi_{06})(\psi_{07}^{2} + \varphi \varphi_{07}) - (\psi_{06} \psi_{07} + \varphi \psi_{06,07})^{2}).\]
Nach Formel \Go{de-q-F36-10-30}{(30.)} \Go{de-F36-s10}{§ 10} ist folglich \(g(a_{0}) = \frac{4}{f} \Pi \sigma_{0\lambda}\) und allgemein\FA{q-F36-11-8}
\[g(a_{\alpha}) = \frac{4}{f} \prod\limits_{\lambda} \sigma_{\alpha\lambda}(u), \tag{8.}\] \NFolio{F36}{88}wo \(\lambda\) die sieben von \(\alpha\) verschiedenen Indices durchläuft. Beiläufig ergiebt sich aus dieser Formel in Verbindung mit der Gleichung \Go{de-q-F36-9-6}{(6.)} \Go{de-F36-s9}{§ 9} die merkwürdige Relation
\[(\Pi \sigma_{0\lambda}) + (\Pi \sigma_{1\lambda}) + \cdots + (\Pi \sigma_{7\lambda}) = 0 \tag{9.}\]
und mithin nach \Go{de-q-F36-4-11}{(11.)} \Go{de-F36-s4}{§ 4}
\[(j, 0)(0, k)(\Pi \vartheta_{k0\lambda}) + (j, 1)(1, k)(\Pi \vartheta_{k1\lambda}) + \cdots + (j, 7)(7, k)(\Pi \vartheta_{k7\lambda}) = 0. \tag{10.}\]
Ferner ist
\[\begin{gathered} (g(a_{0}, a_{0}) g(a_{1}, a_{1}) - (g(a_{0}, a_{1}))^{2})(g(a_{0}, a_{1}) g(a_{2}, a_{2}) - g(a_{0}, a_{2}) g(a_{1}, a_{2})) \\ + (g(a_{0}, a_{0}) g(a_{1}, a_{2}) - g(a_{0}, a_{1}) g(a_{0}, a_{2}))(g(a_{1}, a_{1}) g(a_{0}, a_{2}) - g(a_{1}, a_{0}) g(a_{1}, a_{2})) \\ = g(a_{0}, a_{1}) \sum \pm g(a_{0}, a_{0}) g(a_{1}, a_{1}) g(a_{2}, a_{2}) \end{gathered}\]
und daher
\[\frac{\varphi g(a_{0}, a_{1})}{\sigma_{01}} = (\psi_{01}^{2} + \varphi \varphi_{01})(\psi_{02} \psi_{12} + \varphi \psi_{02,12}) + (\psi_{01} \psi_{02} + \varphi \psi_{01,02})(\psi_{10} \psi_{12} + \varphi \psi_{10,12}),\]
wo sich die durch \(\varphi\) nicht theilbaren Glieder aufheben. Allgemein ist folglich\FA{q-F36-11-11}
\[\left\{ \begin{gathered} \frac{g(a_{\alpha}, a_{\beta})}{\sigma_{\alpha\beta}(u)} = (\psi_{\alpha\beta}(u))^{2} \psi_{\gamma\alpha,\gamma\beta}(u) + \psi_{\alpha\beta}(u) \psi_{\alpha\gamma}(u) \psi_{\beta\alpha,\beta\gamma}(u) \\ + \psi_{\beta\alpha}(u) \psi_{\beta\gamma}(u) \psi_{\alpha\beta,\alpha\gamma}(u) + \varphi_{\alpha\beta}(u) \psi_{\gamma\alpha}(u) \psi_{\gamma\beta}(u) + \varphi(u) \psi_{\alpha\beta,\alpha\gamma}(u) \psi_{\beta\alpha,\beta\gamma}(u) \\ + \varphi(u) \varphi_{\alpha\beta}(u) \psi_{\gamma\alpha,\gamma\beta}(u). \end{gathered} \right. \tag{11.}\]
Dieser Ausdruck hat demnach für jeden von \(\alpha\) und \(\beta\) verschiedenen Index \(\gamma\) denselben Werth.

Bezeichnet man die Glieder der fünften Dimension in der Entwicklung von \(g(w)\) nach Potenzen von \(u\) (falls man \(u\) durch \(x\) ersetzt) mit \(2F(x) G(x; w)\) und die Polare von \(G(x; w)\) mit \(G(x; v, w)\), so ist nach Formel \Go{de-q-F36-11-8}{(8.)} und \Go{de-q-F36-11-11}{(11.)}
\[G(x; a_{\alpha}) = 0, \quad G(x; a_{\alpha}, a_{\beta}) = x_{\alpha\beta}. \tag{12.}\]
Demnach ist \(G(x; w) = x' G'(w) + x'' G''(w) + x''' G'''(w)\) eine ganze lineare Function von \(x\), und \(G'(w) = 0\), \(G''(w) = 0\), \(G'''(w) = 0\) sind die Gleichungen dreier Flächen zweiter Klasse, welche die acht Ebenen \(a_{0},\penalty300  a_{1},\penalty300  \ldots a_{7}\) berühren. Dieselben werden nicht von einer und derselben Developpabeln vierter Klasse umhüllt. Denn sonst würde, wie sich aus den oben aufgestellten Formeln leicht ergiebt, die Determinante von je drei der linearen Functionen \(x_{\alpha\beta}\) verschwinden.

Bezeichnet man die \emph{Hesse}sche Covariante von \(F(x)\) mit
\[\left| \frac{\partial^{2} F}{\partial x^{(\mu)} \partial x^{(\nu)}} \right| = -288 m^{2} G(x),\] \NFolio{F36}{89}so ist, wie ich J. C. \Go{de-F35-s11}{§ 11}. gezeigt habe,
\[G \equiv G_{\alpha\beta} G_{\alpha\gamma} + G_{\beta\gamma} G_{\beta\alpha} + G_{\gamma\alpha} G_{\gamma\beta} \pmod{F}.\]
Sind also die Glieder der sechsten Dimension in \(\varphi(u)\) gleich \(G'(x)\), so sind sie in \(\frac{g(a_{\alpha}, a_{\beta})}{\sigma_{\alpha\beta}}\) nach \Go{de-q-F36-11-11}{(11.)} congruent \(G_{\alpha\beta}^{2} + G + 2G'\). Vergleicht man daher in der Formel \Go{de-q-F36-11-6}{(6.)}, nachdem man sie durch \(\sigma_{\alpha\beta}^{2}\) dividirt hat, die Glieder der zehnten Dimension, so erhält man
\[3G' \equiv G \pmod{F}.\]
Die Glieder der sechsten Dimension in \(\varphi(u)\) sind also \(\frac{1}{3} G(x) + F(x) Q(x)\), wo \(Q(x)\) eine quadratische Function ist.

\Head{\SecMark{F36-s12}{§ 12. Die Function χαβγδ(u)}§ 12. Die Function \(\chi_{\alpha\beta\gamma\delta}(u)\).}
Die Berechnung derjenigen Determinanten zweiten Grades des Systems \(g(a_{\alpha}, a_{\beta})\), die im vorigen Paragraphen noch nicht bestimmt sind, führt auf eine bisher noch nicht betrachtete Thetafunction vierten Grades. Durch die Gleichung
\[f^{2} p_{01,23} = \prod\limits_{\lambda}{}_{5}^{7} f_{014\lambda} f_{234\lambda}, \tag{1.}\]
wo der Index 4 nur scheinbar bevorzugt ist, wird eine Constante \(p_{\alpha\beta,\gamma\delta} = p_{\gamma\delta,\alpha\beta}\) definirt, die das Zeichen wechselt, wenn man \(\alpha\) mit \(\beta\) oder \(\gamma\) mit \(\delta\) vertauscht. Nach Formel \Go{de-q-F36-9-9}{(9.)} und \Go{de-q-F36-9-10}{(10.)} \Go{de-F36-s9}{§ 9} ist
\[f_{0123} p_{01,23} = -\frac{f_{0123}^{2}}{f^{2}} \frac{(\Pi f_{014\lambda})(\Pi f_{234\lambda})}{(\Pi f_{567\lambda})} = (0123)(01, 23) \varepsilon \left( \frac{g_{0,1,2} g_{0,1,3} g_{0,1,4} g_{2,3,4} g_{23}}{g_{5,6,7} g g_{01} c^{3} c_{0123}} \right)^{2},\]
also nach \Go{de-q-F36-4-4}{(4.)} \Go{de-F36-s4}{§ 4}\FA{q-F36-12-2}
\[f_{0123} p_{01,23} = (0123)(01, 23) \varepsilon \left( \frac{g_{01} g_{23}}{g c c_{0123}} \right)^{2}. \tag{2.}\]
Aehnlich wie die Formeln \Go{de-q-F36-9-10}{(10.)} und \Go{de-q-F36-9-11}{(11.)} \Go{de-F36-s9}{§ 9} und \Go{de-q-F36-10-15}{(15.)} \Go{de-F36-s10}{§ 10} den Formeln \Go{de-q-F36-4-1}{(1.)}, \Go{de-q-F36-4-20}{(20.)} und \Go{de-q-F36-4-7}{(7.)} \Go{de-F36-s4}{§ 4} entsprechen, entspricht diese Formel der Formel \Go{de-q-F36-4-22}{(22.)} \Go{de-F36-s4}{§ 4}, und man kann auch Formeln aufstellen, die den Formeln \Go{de-q-F36-4-21}{(21.)}, \Go{de-q-F36-4-23}{(23.)} und \Go{de-q-F36-4-6}{(6.)} \Go{de-F36-s4}{§ 4} in derselben Weise analog sind.

Setzt man in der Gleichung \Go{de-q-F36-6-11}{(11.)} \Go{de-F36-s6}{§ 6} \(v = -u\), so erhält man
\[8 \vartheta_{k}(u) \vartheta_{k01}(u) \vartheta_{k23}(u) \vartheta_{k0123}(u) = \sum (r, 0123r) \vartheta_{kr01}(0) \vartheta_{kr23}(0) \vartheta_{kr0123}(0) \vartheta_{kr}(2u).\]
Hier kann \(r\) nur gleich \([02\varkappa\lambda]\) oder \([03\varkappa\lambda]\) sein, wo \(\varkappa,\penalty300  \lambda = 4,\penalty300  5,\penalty300  6,\penalty300  7\) ist, und folglich ist
\[\begin{gathered} 8 \vartheta_{k}(u) \vartheta_{k01}(u) \vartheta_{k23}(u) \vartheta_{k0123}(u) \\ = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda}{}_{4}^{7} (0, 12)(2, 03)(0123\varkappa\lambda, \varkappa\lambda) c_{02\varkappa\lambda} c_{31\varkappa\lambda} c_{03\varkappa\lambda} c_{12\varkappa\lambda} \left( \frac{\vartheta_{k02\varkappa\lambda}(2u)}{c_{02\varkappa\lambda}} - \frac{\vartheta_{k03\varkappa\lambda}(2u)}{c_{03\varkappa\lambda}} \right). \end{gathered}\] \NFolio{F36}{90}Aus den Gleichungen \Go{de-q-F36-4-22}{(22.)} und \Go{de-q-F36-4-23}{(23.)} \Go{de-F36-s4}{§ 4} ergiebt sich aber
\[\frac{g_{4501} g_{4523}}{g_{0123}} c c_{0123} c_{0145} c_{2345} = \frac{g_{01} g_{23}}{g_{0123}} (0, 12)(2, 03)(45, 67) c_{0245} c_{3145} c_{0345} c_{1245}\]
und mithin
\[(0, 12)(2, 03)(45, 67) g_{01} g_{23} c_{0245} c_{3145} c_{0345} c_{1245} = c^{3} c_{0123} f_{0145} f_{2345}.\]
Daher ist\FA{q-F36-12-3}
\[8 \sigma(u) \sigma_{01}(u) \sigma_{23}(u) \frac{\sigma_{0123}(u)}{f_{0123}} = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda}{}_{4}^{7} f_{01\varkappa\lambda} f_{23\varkappa\lambda} \left( \frac{\sigma_{02\varkappa\lambda}}{f_{02\varkappa\lambda}} - \frac{\sigma_{03\varkappa\lambda}}{f_{03\varkappa\lambda}} \right).\text{\Sic{f323}\Sic{f324}} \tag{3.}\]
Nun ist nach Gleichung \Go{de-q-F36-9-9}{(9.)} \Go{de-F36-s9}{§ 9} und \Go{de-q-F36-12-2}{(2.)}
\[p_{01,23} = \frac{(0, 13)(3, 02) c g_{01} g_{23}}{c_{0123} g_{02} g_{31} g_{03} g_{12}}.\]
Durch Vermehrung von \(u\) um \([02]\) findet man folglich\FA{q-F36-12-4}
\[8 p_{01,23} \sigma_{02}(u) \sigma_{31}(u) \sigma_{03}(u) \sigma_{12}(u) = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda}{}_{4}^{7} f_{01\varkappa\lambda} f_{23\varkappa\lambda} \left( \frac{\sigma_{02\varkappa\lambda}(2u)}{f_{02\varkappa\lambda}} + \frac{\sigma_{03\varkappa\lambda}(2u)}{f_{03\varkappa\lambda}} \right). \tag{4.}\]
Setzt man also
\[\chi_{0123}(u) = p_{01,23} \sigma_{02} \sigma_{31} \sigma_{03} \sigma_{12} + p_{02,31} \sigma_{03} \sigma_{12} \sigma_{01} \sigma_{23} + p_{03,12} \sigma_{01} \sigma_{23} \sigma_{02} \sigma_{31}, \tag{5.}\]
so ist nach \Go{de-q-F36-9-2}{(2.)} \Go{de-F36-s9}{§ 9}\FA{q-F36-12-6}
\[-8 \chi_{0123}(u) = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda} (f_{01\varkappa\lambda} \sigma_{23\varkappa\lambda}(2u) + f_{02\varkappa\lambda} \sigma_{31\varkappa\lambda}(2u) + f_{03\varkappa\lambda} \sigma_{12\varkappa\lambda}(2u)). \tag{6.}\]
Dieser Gleichung zufolge ist
\[\chi_{\alpha\beta\gamma\delta}(u) = \pm \chi_{\varkappa\lambda\mu\nu}(u). \tag{7.}\]
Die Function \(\chi_{\alpha\beta\gamma\delta}\) wechselt das Zeichen, wenn man irgend zwei ihrer Indices vertauscht. Eigentlich müsste diese Function mit \(\chi_{k,k\alpha\beta\gamma\delta}\) bezeichnet werden. In ähnlicher Weise entspricht jedem Paar gerader Charakteristiken eine Function \(\chi_{a,b}\), und folglich ist die Anzahl solcher Functionen gleich \(\frac{36 \ldotp 35}{2} = 630\), wie ich J. C. \Go{de-F35-s13}{§ 13} auf einem anderen Wege berechnet habe.

Setzt man ferner
\[\chi_{01,23}(u) = p_{01,23} \sigma_{02} \sigma_{31} \sigma_{03} \sigma_{12} + \frac{\sigma \sigma_{0123}}{f_{0123}} (\sigma_{02} \sigma_{31} - \sigma_{03} \sigma_{12}), \tag{8.}\]
so ist\FA{q-F36-12-9}
\[\chi_{\alpha\beta\gamma\delta} = \chi_{\alpha\beta,\gamma\delta} + \chi_{\alpha\gamma,\delta\beta} + \chi_{\alpha\delta,\beta\gamma} \tag{9.}\]
und nach \Go{de-q-F36-12-3}{(3.)} und \Go{de-q-F36-12-4}{(4.)}\FA{q-F36-12-10}
\[8 \chi_{01,23}(u) = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda} (f_{01\varkappa\lambda} \sigma_{23\varkappa\lambda}(2u) - f_{02\varkappa\lambda} \sigma_{31\varkappa\lambda}(2u) - f_{03\varkappa\lambda} \sigma_{12\varkappa\lambda}(2u)). \tag{10.}\]
Die Function \(\chi_{0123}(u)\) hat die Periode \([0123]\), und aus den Gleichungen \Go{de-q-F36-12-6}{(6.)} \NFolio{F36}{91}und \Go{de-q-F36-12-10}{(10.)} ergiebt sich, dass
\[\chi_{01,23}(u) = \frac{(01) \chi_{0123}(u + [01])}{(\eta_{01}(u))^{4}} = \frac{(23) \chi_{0123}(u + [23])}{(\eta_{23}(u))^{4}} \tag{11.}\]
ist. Zu den Functionen \(\psi_{\alpha\beta}\) steht die Function \(\chi_{\alpha\beta\gamma\delta}\) in einer einfachen Beziehung, die man auf folgendem Wege finden kann: Die Summe
\[\begin{aligned} & \sum (F_{0\alpha\beta\gamma} f_{1\alpha\beta\gamma} - F_{1\alpha\beta\gamma} f_{0\alpha\beta\gamma})(F_{2\varkappa\lambda\mu} f_{3\varkappa\lambda\mu} - F_{3\varkappa\lambda\mu} f_{2\varkappa\lambda\mu}) \\ & + (F_{0\alpha\beta\gamma} f_{2\alpha\beta\gamma} - F_{2\alpha\beta\gamma} f_{0\alpha\beta\gamma})(F_{3\varkappa\lambda\mu} f_{1\varkappa\lambda\mu} - F_{1\varkappa\lambda\mu} f_{3\varkappa\lambda\mu}) \\ & + (F_{0\alpha\beta\gamma} f_{3\alpha\beta\gamma} - F_{3\alpha\beta\gamma} f_{0\alpha\beta\gamma})(F_{1\varkappa\lambda\mu} f_{2\varkappa\lambda\mu} - F_{2\varkappa\lambda\mu} f_{1\varkappa\lambda\mu}), \end{aligned}\]
in der sich jeder der sechs Indices von 0 bis 7 bewegt, zerfällt, wenn man die Multiplicationen ausführt, in zwölf Summen, von denen ich je zwei vereinige. Dann ist z. B. nach \Go{de-q-F36-8-13}{(13.)} \Go{de-F36-s8}{§ 8}
\[\begin{aligned} & -\mathfrak{S}_{01} = \sum f_{0\alpha\beta\gamma} f_{1\varkappa\lambda\mu} (F_{2\alpha\beta\gamma} F_{3\varkappa\lambda\mu} - F_{3\alpha\beta\gamma} F_{2\varkappa\lambda\mu}) \\ & \quad = \sum f_{0\alpha\beta\gamma} f_{1\varkappa\lambda\mu} (F_{\alpha\beta\gamma\varkappa} F_{23\lambda\mu} + F_{\alpha\beta\gamma\lambda} F_{23\mu\varkappa} + F_{\alpha\beta\gamma\mu} F_{23\varkappa\lambda}). \end{aligned}\]
Da sich die drei Summen, die hier auftreten, nur durch die Bezeichnung der Summationsbuchstaben unterscheiden, so ist mithin
\[-\mathfrak{S}_{01} = 3 \sum f_{0\alpha\beta\gamma} f_{1\varkappa\lambda\delta} F_{\alpha\beta\gamma\delta} F_{23\varkappa\lambda}.\]
Vertauscht man \(\delta\) mit \(\alpha\), \(\beta\) und \(\gamma\) und addirt die drei so erhaltenen Summen zu der ursprünglichen, so erhält man
\[-4\mathfrak{S}_{01} = 3 \sum (f_{1\varkappa\lambda\delta} f_{0\alpha\beta\gamma} - f_{1\varkappa\lambda\alpha} f_{0\delta\beta\gamma} - f_{1\varkappa\lambda\beta} f_{0\alpha\delta\gamma} - f_{1\varkappa\lambda\gamma} f_{0\alpha\beta\delta}) F_{\alpha\beta\gamma\delta} F_{23\varkappa\lambda},\]
und folglich nach \Go{de-q-F36-9-2}{(2.)} \Go{de-F36-s9}{§ 9}
\[-4\mathfrak{S}_{01} = 3 \sum f_{\alpha\beta\gamma\delta} f_{01\varkappa\lambda} F_{\alpha\beta\gamma\delta} F_{23\varkappa\lambda}.\]
Ebenso findet man
\[-4\mathfrak{S}_{23} = 4 \sum F_{0\alpha\beta\gamma} F_{1\varkappa\lambda\mu} (f_{2\alpha\beta\gamma} f_{3\varkappa\lambda\mu} - f_{3\alpha\beta\gamma} f_{2\varkappa\lambda\mu}) = 3 \sum f_{\alpha\beta\gamma\delta} f_{23\varkappa\lambda} F_{\alpha\beta\gamma\delta} F_{01\varkappa\lambda}.\]
Da nun z. B. \(\sum f_{\alpha\beta\gamma\delta} F_{\alpha\beta\gamma\delta} = 24 \mathfrak{S} f_{\alpha\beta\gamma\delta} F_{\alpha\beta\gamma\delta}\) ist, so erhält man die identische Determinantenrelation
\[\Shrink{0.978}{\begin{gathered} \mathfrak{S} (F_{0\alpha\beta\gamma} f_{1\alpha\beta\gamma} - F_{1\alpha\beta\gamma} f_{0\alpha\beta\gamma}) \ldotp \mathfrak{S} (F_{2\alpha\beta\gamma} f_{3\alpha\beta\gamma} - F_{3\alpha\beta\gamma} f_{2\alpha\beta\gamma}) \\ + \mathfrak{S} (F_{0\alpha\beta\gamma} f_{2\alpha\beta\gamma} - F_{2\alpha\beta\gamma} f_{0\alpha\beta\gamma}) \ldotp \mathfrak{S} (F_{3\alpha\beta\gamma} f_{1\alpha\beta\gamma} - F_{1\alpha\beta\gamma} f_{3\alpha\beta\gamma}) \\ + \mathfrak{S} (F_{0\alpha\beta\gamma} f_{3\alpha\beta\gamma} - F_{3\alpha\beta\gamma} f_{0\alpha\beta\gamma}) \ldotp \mathfrak{S} (F_{1\alpha\beta\gamma} f_{2\alpha\beta\gamma} - F_{2\alpha\beta\gamma} f_{1\alpha\beta\gamma}) \\ = -\mathfrak{S} (f_{\alpha\beta\gamma\delta} F_{\alpha\beta\gamma\delta}) \ldotp \mathfrak{S} (f_{01\varkappa\lambda} F_{23\varkappa\lambda} + f_{23\varkappa\lambda} F_{01\varkappa\lambda} + f_{02\varkappa\lambda} F_{31\varkappa\lambda} + f_{31\varkappa\lambda} F_{02\varkappa\lambda} + f_{03\varkappa\lambda} F_{12\varkappa\lambda} + f_{12\varkappa\lambda} F_{03\varkappa\lambda}). \end{gathered}}\]
Mit Hülfe der Formeln \Go{de-q-F36-8-37}{(37.)} \Go{de-F36-s8}{§ 8}, \Go{de-q-F36-5-18}{(18.)} \Go{de-F36-s5}{§ 5}, \Go{de-q-F36-6-17}{(17.)} \Go{de-F36-s6}{§ 6} und \Go{de-q-F36-12-6}{(6.)} ergiebt sich daraus die Gleichung\FA{q-F36-12-12}
\[\sigma_{\alpha\beta} \psi_{\alpha\beta} \sigma_{\gamma\delta} \psi_{\gamma\delta} + \sigma_{\alpha\gamma} \psi_{\alpha\gamma} \sigma_{\delta\beta} \psi_{\delta\beta} + \sigma_{\alpha\delta} \psi_{\alpha\delta} \sigma_{\beta\gamma} \psi_{\beta\gamma} = \varphi \ldotp \chi_{\alpha\beta\gamma\delta}. \tag{12.}\]

\NFolio{F36}{92}Vermehrt man in der Gleichung \Go{de-q-F36-5-18}{(18.)} \Go{de-F36-s5}{§ 5} \(u\) um \([01]\), so erhält man bis auf einen constanten Factor\FA{q-F36-12-13}
\[8 (\sigma_{01}(u))^{2} \varphi_{01}(u) = -\mathfrak{S} f_{01\varkappa\lambda} \sigma_{01\varkappa\lambda}(2u) + \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma}{}_{2}^{7} f_{0\alpha\beta\gamma} \sigma_{0\alpha\beta\gamma}(2u). \tag{13.}\]

Aus den Gleichungen \Go{de-q-F36-5-5}{(5.)}, \Go{de-q-F36-5-6}{(6.)} und \Go{de-q-F36-5-17}{(17.)} \Go{de-F36-s5}{§ 5} (für \(v = 0\)) ergiebt sich die Relation
\[4 (\sigma_{01}(u))^{2} = -\mathop{\mathfrak{S}}\limits_{\varkappa,\lambda} (\sigma_{01\varkappa\lambda}(u))^{2} + \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma}{}_{2}^{7} (\sigma_{0\alpha\beta\gamma}(u))^{2}.\]
Betrachtet man in diesen beiden Formeln die Glieder der zweiten Dimension, so erkennt man, dass der constante Factor in der Gleichung \Go{de-q-F36-12-13}{(13.)} richtig bestimmt ist. Vermehrt man in dem Ausdruck \Go{de-q-F36-6-17}{(17.)} \Go{de-F36-s6}{§ 6} für \(\sigma \sigma_{12} \psi_{12}\) die Variable um \([01]\), so erhält man bis auf einen constanten Factor
\[-8 \sigma_{01}(u) \sigma_{02}(u) \psi_{01,02}(u) = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda} (f_{01\varkappa\lambda} \sigma_{02\varkappa\lambda}(2u) + f_{02\varkappa\lambda} \sigma_{01\varkappa\lambda}(2u)). \tag{14.}\]
Dass der constante Factor richtig bestimmt ist, erkennt man mit Hülfe der Gleichung
\[-2 \sigma_{01}(u) \sigma_{02}(u) = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda} \sigma_{01\varkappa\lambda}(u) \sigma_{02\varkappa\lambda}(u),\]
die sich aus \Go{de-q-F36-8-1}{(1.)} \Go{de-F36-s8}{§ 8} ergiebt.

Nach diesen Vorbereitungen wende ich mich zur Bestimmung der Determinante \(g(a_{\alpha},\penalty300  a_{\gamma}) g(a_{\beta},\penalty300  a_{\delta}) - g(a_{\alpha},\penalty300  a_{\delta}) g(a_{\beta},\penalty300  a_{\gamma})\), welche ich gleich
\[-\frac{1}{4} \varphi(2u) (\sigma_{\alpha\beta}(u) \sigma_{\gamma\delta}(u) \psi_{\alpha\beta}(u) \psi_{\gamma\delta}(u) - \varphi(u) \chi_{\alpha\beta,\gamma\delta}(u) - f_{\alpha\beta\gamma\delta} t_{\alpha\beta\gamma\delta})\]
setze. Um die so definirte Grösse \(t_{\alpha\beta\gamma\delta}\) zu berechnen, betrachte ich die lineare Function
\[\begin{gathered} f(w) = \frac{4}{\varphi(2u)} (g(a_{0}, a_{2}) g(a_{1}, w) - g(a_{1}, a_{2}) g(a_{0}, w)) \\ + \frac{\sigma_{01}(u) \psi_{01}(u)}{8 \sigma(u)} \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma} \sigma_{2\alpha\beta\gamma}(2u) (w, a_{\alpha}, a_{\beta}, a_{\gamma}) \\ - \frac{\varphi(u)}{8} \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda} (\sigma_{01\varkappa\lambda}(2u) (a_{2}, w, a_{\varkappa}, a_{\lambda}) - \sigma_{02\varkappa\lambda}(2u) (w, a_{1}, a_{\varkappa}, a_{\lambda}) - \sigma_{12\varkappa\lambda}(2u) (a_{0}, w, a_{\varkappa}, a_{\lambda})). \end{gathered}\]
Ist \(\lambda > 2\), so ist \(f(a_{\lambda}) = f_{012\lambda} t_{012\lambda}\). Nach \Go{de-q-F36-11-7}{(7.)} \Go{de-F36-s11}{§ 11} ist \(f(a_{0}) = f(a_{1}) = f(a_{2}) = 0\). Endlich ist nach \Go{de-q-F36-9-6}{(6.)} \Go{de-F36-s9}{§ 9} \(\sum\limits_{\lambda} f_{567\lambda} f(a_{\lambda}) = 0\) und folglich \(t_{0123} = t_{0124}\). Daher ist \(t_{\alpha\beta\gamma\delta}\) von \(\delta\) unabhängig. Da ferner \(t_{\alpha\beta\gamma\delta} = t_{\beta\alpha\delta\gamma} = t_{\gamma\delta\alpha\beta} = t_{\delta\gamma\beta\alpha}\) ist, so ist \(t_{\alpha\beta\gamma\delta} = t\) von den Indices unabhängig. Aus der Identität
\[\begin{gathered} (g(a_{\alpha}, a_{\gamma}) g(a_{\beta}, a_{\delta}) - g(a_{\alpha}, a_{\delta}) g(a_{\beta}, a_{\gamma})) + (g(a_{\alpha}, a_{\delta}) g(a_{\beta}, a_{\gamma}) - g(a_{\alpha}, a_{\beta}) g(a_{\gamma}, a_{\delta})) \\ + (g(a_{\alpha}, a_{\beta}) g(a_{\gamma}, a_{\delta}) - g(a_{\alpha}, a_{\gamma}) g(a_{\beta}, a_{\delta})) = 0 \end{gathered}\]
erkennt man mit Hülfe der Gleichungen \Go{de-q-F36-12-9}{(9.)} und \Go{de-q-F36-12-12}{(12.)}, dass \(t = 0\) ist. Demnach erhält man die Relation\FA{q-F36-12-15}
\[\left\{ \begin{aligned} & g(a_{\alpha}, a_{\gamma}) g(a_{\beta}, a_{\delta}) - g(a_{\alpha}, a_{\delta}) g(a_{\beta}, a_{\gamma}) \\ & = -\frac{1}{4} \varphi(2u) (\sigma_{\alpha\beta}(u) \sigma_{\gamma\delta}(u) \psi_{\alpha\beta}(u) \psi_{\gamma\delta}(u) - \varphi(u) \chi_{\alpha\beta,\gamma\delta}(u)). \end{aligned} \right. \tag{15.}\]

\NFolio{F36}{93}\Head{\SecMark{F36-s13}{§ 13. Die Function h(y, z)}§ 13. Die Function \(h(y, z)\).}
Ist \(h(y, z)\) die Polare von \(h(z)\) und \(h_{\alpha\beta\gamma,\alpha'\beta'\gamma'}\) ihr Werth, falls man für \(y\) die Coordinaten des Schnittpunktes der drei Ebenen \(a_{\alpha},\penalty300  a_{\beta},\penalty300  a_{\gamma}\) und für \(z\) die des Schnittpunktes der drei Ebenen \(a_{\alpha'},\penalty300  a_{\beta'},\penalty300  a_{\gamma'}\) setzt, so ist\FA{q-F36-13-1}
\[\sum \pm g(a_{\alpha}, a_{\alpha'}) g(a_{\beta}, a_{\beta'}) g(a_{\gamma}, a_{\gamma'}) = \frac{1}{16} \varphi(u) (\varphi(2u))^{2} h_{\alpha\beta\gamma,\alpha'\beta'\gamma'}, \tag{1.}\]
und wie leicht zu zeigen
\[\left\{ \begin{aligned} & -\begin{vmatrix} 0 & f_{\alpha'\beta'\gamma'\varkappa'} & f_{\alpha'\beta'\gamma'\lambda'} & f_{\alpha'\beta'\gamma'\mu'} \\ f_{\alpha\beta\gamma\varkappa} & g(a_{\varkappa}, a_{\varkappa'}) & g(a_{\varkappa}, a_{\lambda'}) & g(a_{\varkappa}, a_{\mu'}) \\ f_{\alpha\beta\gamma\lambda} & g(a_{\lambda}, a_{\varkappa'}) & g(a_{\lambda}, a_{\lambda'}) & g(a_{\lambda}, a_{\mu'}) \\ f_{\alpha\beta\gamma\mu} & g(a_{\mu}, a_{\varkappa'}) & g(a_{\mu}, a_{\lambda'}) & g(a_{\mu}, a_{\mu'}) \end{vmatrix} \\ & = \varphi(2u) (h_{\alpha\beta\gamma,\alpha'\beta'\gamma'} h_{\varkappa\lambda\mu,\varkappa'\lambda'\mu'} - h_{\alpha\beta\gamma,\varkappa'\lambda'\mu'} h_{\varkappa\lambda\mu,\alpha'\beta'\gamma'}). \end{aligned} \right. \tag{2.}\]
Einen speciellen Fall dieser Formel, nämlich die Gleichung\FA{q-F36-13-3}
\[\left\{ \begin{aligned} & f_{\alpha\beta\gamma\delta} f_{\alpha'\beta'\gamma'\delta'} (g(a_{\alpha}, a_{\alpha'}) g(a_{\beta}, a_{\beta'}) - g(a_{\alpha}, a_{\beta'}) g(a_{\beta}, a_{\alpha'})) \\ & \quad = \varphi(2u) (h_{\alpha\beta\gamma,\alpha'\beta'\gamma'} h_{\alpha\beta\delta,\alpha'\beta'\delta'} - h_{\alpha\beta\gamma,\alpha'\beta'\delta'} h_{\alpha\beta\delta,\alpha'\beta'\gamma'}) \end{aligned} \right. \tag{3.}\]
habe ich in \Go{de-F36-s11}{§ 11} mehrfach benutzt.

Um jene Werthe von \(h(y, z)\) zu berechnen, führe ich die Bezeichnungen
\[\sigma_{\varkappa\lambda}(u) \psi_{\varkappa\lambda}(u) = \Psi_{\varkappa\lambda}(u), \quad \sigma_{\alpha\beta\gamma\delta}(u) \psi_{\alpha\beta\gamma\delta}(u) = f_{\alpha\beta\gamma\delta} \Psi_{\alpha\beta\gamma\delta}(u) \tag{4.}\]
ein. Diese Functionen wechseln das Zeichen, wenn man zwei ihrer Indices vertauscht, und es ist\FA{q-F36-13-5}
\[\Psi_{\varkappa\lambda\mu\nu}(u) = \mp \Psi_{\alpha\beta\gamma\delta}(u). \tag{5.}\]
Sind zwei der Indices gleich, so sollen diese Ausdrücke identisch verschwinden. Sowohl zwischen den geraden Functionen \(\Psi_{\varkappa\lambda}\), wie zwischen den ungeraden Functionen \(\Psi_{\alpha\beta\gamma\delta}\) giebt es eine grosse Anzahl linearer Gleichungen. Nach Formel \Go{de-q-F36-6-17}{(17.)} \Go{de-F36-s6}{§ 6} und \Go{de-q-F36-5-18}{(18.)} \Go{de-F36-s5}{§ 5} ist\FA{q-F36-13-6}
\[8 \sigma(u) \Psi_{\varkappa\lambda}(u) = \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma} f_{\lambda\alpha\beta\gamma} \sigma_{\varkappa\alpha\beta\gamma}(2u) = -\mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma} f_{\varkappa\alpha\beta\gamma} \sigma_{\lambda\alpha\beta\gamma}(2u) \tag{6.}\]
und
\[8 (\sigma(u))^{2} \varphi(u) = \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma} f_{\varkappa\alpha\beta\gamma} \sigma_{\varkappa\alpha\beta\gamma}(2u).\]
Nach Gleichung \Go{de-q-F36-9-1}{(1.)} \Go{de-F36-s9}{§ 9} ist daher
\[\sum\limits_{\lambda} f_{\alpha\beta\gamma\lambda} \Psi_{\lambda\delta}(u) = f_{\alpha\beta\gamma\delta} \sigma(u) \varphi(u), \tag{7.}\]
gleichgültig ob die Indices \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta\) verschieden sind oder nicht, und \NFolio{F36}{94}allgemeiner
\[\sum\limits_{\lambda} \Psi_{\varkappa\lambda} z_{\lambda} = -\sigma(u) \varphi(u) z_{\varkappa}. \tag{8.}\]
Von den mannigfachen Gleichungen, die sich hieraus ableiten lassen, erwähne ich nur die folgende: Durchlaufen \(\varkappa, \lambda\) die Indices 0, 1, 2 und \(\mu, \nu\) die Indices 3, 4, 5, so ist
\[\sum\limits_{\lambda} \Psi_{\varkappa\lambda} f_{\beta\lambda67} + \sum\limits_{\nu} \Psi_{\varkappa\nu} f_{\beta\nu67} = -\sigma \varphi f_{\beta\varkappa67}\]
und folglich
\[\sum\limits_{\varkappa,\lambda} \Psi_{\varkappa\lambda} f_{\alpha\varkappa67} f_{\beta\lambda67} + \sum\limits_{\varkappa,\nu} \Psi_{\varkappa\nu} f_{\alpha\varkappa67} f_{\beta\nu67} = -\sigma \varphi \sum\limits_{\varkappa} f_{\alpha\varkappa67} f_{\beta\varkappa67}.\]
Ebenso ist
\[\sum\limits_{\varkappa,\nu} \Psi_{\varkappa\nu} f_{\alpha\varkappa67} f_{\beta\nu67} + \sum\limits_{\mu,\nu} \Psi_{\mu\nu} f_{\alpha\mu67} f_{\beta\nu67} = +\sigma \varphi \sum\limits_{\nu} f_{\alpha\nu67} f_{\beta\nu67}\]
und mithin
\[\sum\limits_{\varkappa,\lambda} \Psi_{\varkappa\lambda} f_{\alpha\varkappa67} f_{\beta\lambda67} = \sum\limits_{\mu,\nu} \Psi_{\mu\nu} f_{\alpha\mu67} f_{\beta\nu67},\]
oder weil
\[f_{\alpha\varkappa67} f_{\beta\lambda67} - f_{\alpha\lambda67} f_{\beta\varkappa67} = f_{\alpha\beta67} f_{\varkappa\lambda67}\]
ist,
\[\sum\limits_{\varkappa,\lambda} \Psi_{\varkappa\lambda} f_{\varkappa\lambda67} = \sum\limits_{\mu,\nu} \Psi_{\mu\nu} f_{\mu\nu67}.\]
Allgemein ist, wenn \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \varkappa,\penalty300  \lambda,\penalty300  \mu\) sechs verschiedene Indices sind,
\[(f_{\alpha\beta\gamma\varkappa} \Psi_{\lambda\mu} + f_{\alpha\beta\gamma\lambda} \Psi_{\mu\varkappa} + f_{\alpha\beta\gamma\mu} \Psi_{\varkappa\lambda}) + (f_{\varkappa\lambda\mu\alpha} \Psi_{\beta\gamma} + f_{\varkappa\lambda\mu\beta} \Psi_{\gamma\alpha} + f_{\varkappa\lambda\mu\gamma} \Psi_{\alpha\beta}) = 0. \tag{9.}\]
Setzt man die Ausdrücke \Go{de-q-F36-11-1}{(1.)} \Go{de-F36-s11}{§ 11} in die Gleichung \Go{de-q-F36-8-20}{(20.)} \Go{de-F36-s8}{§ 8} ein, so erhält man
\[8 \sigma(u) \Psi_{\alpha\beta\gamma\delta}(u) = \sum\limits_{\lambda} (f_{\lambda\beta\gamma\delta} \sigma_{\alpha\lambda}(2u) + f_{\alpha\lambda\gamma\delta} \sigma_{\beta\lambda}(2u) + f_{\alpha\beta\lambda\delta} \sigma_{\gamma\lambda}(2u) + f_{\alpha\beta\gamma\lambda} \sigma_{\delta\lambda}(2u)), \tag{10.}\]
und diese Gleichung gilt auch, wenn die Indices nicht verschieden sind. Allgemeiner ist, wie ich beiläufig erwähnen will,
\[\left\{ \begin{aligned} & 4 (\sigma(u) \sigma_{\alpha\beta\gamma\delta}(u) \psi_{\alpha\beta\gamma\delta}(v) + \sigma(v) \sigma_{\alpha\beta\gamma\delta}(v) \psi_{\alpha\beta\gamma\delta}(u)) \\ & = f_{\alpha\beta\gamma\delta} \sum\limits_{\lambda} (\sigma_{\lambda\beta\gamma\delta}(u-v) \sigma_{\alpha\lambda}(u+v) + \sigma_{\alpha\lambda\gamma\delta}(u-v) \sigma_{\beta\lambda}(u+v) \\ & + \sigma_{\alpha\beta\lambda\delta}(u-v) \sigma_{\gamma\lambda}(u+v) + \sigma_{\alpha\beta\gamma\lambda}(u-v) \sigma_{\delta\lambda}(u+v)). \end{aligned} \right. \tag{11.}\]
Aus jener Gleichung folgt
\[8 \sigma \sum\limits_{\lambda} f_{\alpha'\beta'\gamma'\lambda} \Psi_{\alpha\beta\gamma\lambda} = \sum\limits_{\varkappa,\lambda} f_{\alpha'\beta'\gamma'\lambda} (f_{\varkappa\beta\gamma\lambda} \sigma_{\alpha\varkappa} + f_{\alpha\varkappa\gamma\lambda} \sigma_{\beta\varkappa} + f_{\alpha\beta\varkappa\lambda} \sigma_{\gamma\varkappa} + f_{\alpha\beta\gamma\varkappa} \sigma_{\varkappa\lambda})\]
und mithin nach \Go{de-q-F36-9-1}{(1.)} \Go{de-F36-s9}{§ 9}
\[8 \sigma(u) \sum\limits_{\lambda} f_{\alpha'\beta'\gamma'\lambda} \Psi_{\alpha\beta\gamma\lambda}(u) = \sum\limits_{\varkappa,\lambda} f_{\alpha\beta\gamma\varkappa} f_{\alpha'\beta'\gamma'\lambda} \sigma_{\varkappa\lambda}(2u). \tag{12.}\]
Nach Gleichung \Go{de-q-F36-11-2}{(2.)} \Go{de-F36-s11}{§ 11} ist daher\FA{q-F36-13-13}
\[2 h_{\alpha\beta\gamma,\alpha'\beta'\gamma'} = \sum\limits_{\lambda} f_{\alpha'\beta'\gamma'\lambda} \Psi_{\alpha\beta\gamma\lambda}(u) = \sum\limits_{\lambda} f_{\alpha\beta\gamma\lambda} \Psi_{\alpha'\beta'\gamma'\lambda}(u). \tag{13.}\] \NFolio{F36}{95}Z. B. erhält man für \(\alpha'\beta'\gamma' = \alpha\beta\gamma\) die Gleichung
\[2 \sigma_{\beta\gamma}(u) \sigma_{\gamma\alpha}(u) \sigma_{\alpha\beta}(u) = \sum\limits_{\lambda} f_{\alpha\beta\gamma\lambda} \Psi_{\alpha\beta\gamma\lambda}(u) = \sum\limits_{\lambda} \sigma_{\alpha\beta\gamma\lambda}(u) \psi_{\alpha\beta\gamma\lambda}(u), \tag{14.}\]
welche ein specieller Fall der Formel \Go{de-q-F36-8-4}{(4.)} \Go{de-F36-s8}{§ 8} ist.

Zu der Formel \Go{de-q-F36-13-13}{(13.)} kann man auch auf folgendem Wege gelangen: Nach \Go{de-q-F36-8-20}{(20.)} \Go{de-F36-s8}{§ 8}, \Go{de-q-F36-11-1}{(1.)} \Go{de-F36-s11}{§ 11} und \Go{de-q-F36-13-1}{(1.)} ist der Coefficient von \(r\) in der Determinante vierten Grades
\[|g(a_{\varkappa}, a_{\lambda}) + r e_{\varkappa\lambda}| \qquad (\varkappa, \lambda = \alpha, \beta, \gamma, \delta)\]
gleich \(\frac{1}{16} \varphi(u) (\varphi(2u))^{2} f_{\alpha\beta\gamma\delta} \Psi_{\alpha\beta\gamma\delta}\). Mit Hülfe der Methode, die ich J. C. \Go{de-F35-s8}{§ 8} benutzt habe, schliesst man daraus, dass allgemeiner
\[\left\{ \begin{gathered} \frac{1}{32} \varphi(u) (\varphi(2u))^{2} (f_{\alpha\beta\gamma\delta} \Psi_{\alpha'\beta'\gamma'\delta'}(u) + f_{\alpha'\beta'\gamma'\delta'} \Psi_{\alpha\beta\gamma\delta}(u) = |g(a_{\lambda}, a_{\lambda'}) + r e_{\lambda\lambda'}|_{r^{1}} \\ \left(\begin{array}{l} \lambda = \alpha \; \beta \; \gamma \; \delta \\ \lambda' = \alpha' \beta' \gamma' \delta' \end{array}\right) \end{gathered} \right.\text{\Sic{f325}} \tag{15.}\]
ist. Wie nun dort die Formel \Go{de-q-F36-13-3}{(3.)} erhalten wurde, findet man hier mit Hülfe der Gleichung \Go{de-q-F36-13-1}{(1.)} die Formel \Go{de-q-F36-13-13}{(13.)}. Man kann aber auch die weiteren Entwicklungen jenes Paragraphen auf die vorliegende Untersuchung übertragen, und findet, wie dort die Formeln \Go{de-q-F36-13-5}{(5.)}, hier die Gleichung
\[\sum\limits_{\lambda} g(a_{\alpha}, a_{\lambda}) \Psi_{\lambda\beta\gamma\delta} = \frac{1}{8} f_{\alpha\beta\gamma\delta} \varphi(u) \varphi(2u), \tag{16.}\]
in welcher \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta\) nicht verschieden zu sein brauchen, und, wie dort die Formel \Go{de-q-F36-13-6}{(6.)}, hier die Gleichung
\[\frac{1}{4} \varphi(2u) \sum\limits_{\lambda} \Psi_{\alpha\beta\gamma\lambda} \Psi_{\alpha'\beta'\gamma'\lambda} = |g(a_{\lambda}, a_{\lambda'}) + r e_{\lambda\lambda'}|_{r^{1}} \qquad \left(\begin{array}{l} \lambda = \alpha \; \beta \; \gamma \\ \lambda' = \alpha' \beta' \gamma' \end{array}\right). \tag{17.}\]
Mit Hülfe der Formeln \Go{de-q-F36-11-6}{(6.)} und \Go{de-q-F36-11-7}{(7.)} \Go{de-F36-s11}{§ 11} und \Go{de-q-F36-12-15}{(15.)} \Go{de-F36-s12}{§ 12} ergeben sich daraus die Relationen
\[\left\{ \begin{aligned} & \sum\limits_{\lambda} \Psi_{\alpha\beta\gamma\lambda}^{2} + \Psi_{\beta\gamma}^{2} + \Psi_{\gamma\alpha}^{2} + \Psi_{\alpha\beta}^{2} = -\varphi (\sigma_{\beta\gamma}^{2} \varphi_{\beta\gamma} + \sigma_{\gamma\alpha}^{2} \varphi_{\gamma\alpha} + \sigma_{\alpha\beta}^{2} \varphi_{\alpha\beta}), \\ & \sum\limits_{\lambda} \Psi_{\alpha\beta\gamma\lambda} \Psi_{\alpha\beta\delta\lambda} + \Psi_{\beta\gamma} \Psi_{\beta\delta} + \Psi_{\alpha\gamma} \Psi_{\alpha\delta} = -\varphi (\sigma_{\beta\gamma} \sigma_{\beta\delta} \psi_{\beta\gamma,\beta\delta} + \sigma_{\alpha\gamma} \sigma_{\alpha\delta} \psi_{\alpha\gamma,\alpha\delta}), \\ & \sum\limits_{\lambda} \Psi_{\alpha\beta\varkappa\lambda} \Psi_{\gamma\delta\varkappa\lambda} + \Psi_{\alpha\beta} \Psi_{\gamma\delta} = \varphi \chi_{\alpha\beta,\gamma\delta}, \\ & \sum\limits_{\lambda} \Psi_{\alpha\beta\gamma\lambda} \Psi_{\alpha'\beta'\gamma'\lambda} = 0. \end{aligned} \right. \tag{18.}\]

\Head{\SecMark{F36-s14}{§ 14. Neue Darstellungen für die Function φ(u)}§ 14. Neue Darstellungen für die Function \(\varphi(u)\).}
Zum Schluss will ich noch eine Darstellung der Function \(\varphi(u)\) entwickeln, welche von den bisher betrachteten gänzlich verschieden ist, und auf welche ich durch die Bemerkungen des Herrn \emph{Schottky} am Ende seiner Arbeit \emph{Zur Theorie der \Sperr{Abel}schen Functionen von vier Variabeln} (dieses Journal Bd. 102) geführt worden bin. Seien \(p_{1}\) und \(p_{2}\) zwei von der verschwindenden \NFolio{F36}{96}Charakteristik \(p_{0}\) verschiedene syzygetische Charakteristiken, und sei \(p_{3} = -p_{1} p_{2}\). Dann kann man eine ungerade Charakteristik \(a_{0}\) so bestimmen, dass die vier Charakteristiken \(a_{0} p_{\lambda} = a_{0\lambda}\) sämmtlich ungerade sind, und drei gerade Charakteristiken \(a_{1},\penalty300  a_{2},\penalty300  a_{3}\) so, dass die zwölf Charakteristiken \(a_{\alpha} p_{\lambda} = a_{\alpha\lambda}\) \((\alpha = 1,\penalty300  2,\penalty300  3)\) sämmtlich gerade sind. (Vgl. meine im Folgenden mit Gr. citirte Arbeit \emph{\Go{de-F27}{Ueber Gruppen von Thetacharakteristiken}}, dieses Journal Bd. 96, \Go{de-F27-s3}{§ 3}). Von den vier Charakteristiken \(a_{0},\penalty300  a_{1},\penalty300  a_{2},\penalty300  a_{3}\) sind je drei azygetisch, und ihre Summe ist einer der Charakteristiken \(p_{\lambda}\) congruent.

Schreibt man für \(\vartheta_{a_{\varkappa} p_{\lambda}}\) kurz \(\vartheta_{\varkappa\lambda}\), so haben die beiden Producte \(\vartheta_{\varkappa0} \vartheta_{\varkappa1}\) und \(\vartheta_{\varkappa2} \vartheta_{\varkappa3}\) die halbe Periode \(p_{1}\) zur Periode und die Ausdrücke
\[\vartheta_{\varkappa0} \vartheta_{\varkappa1} + \varepsilon (a_{\varkappa}, p_{1}) \sqrt{(p_{2}, p_{3})} \vartheta_{\varkappa2} \vartheta_{\varkappa3},\]
wo \(\varepsilon = \pm 1\) ist, ausserdem noch die halbe Periode \(p_{2}\), und zwar ändern sie sich bei Vermehrung von \(u\) um \(p_{1}\) oder \(p_{2}\) für alle Werthe von \(\varkappa\) in der gleichen Weise. Daher sind unter diesen vier Functionen höchstens zwei linear unabhängig (Gr. \Go{de-F27-s4}{§ 4}). Es besteht also eine Gleichung von der Form
\[\sum\limits_{\alpha}{}_{1}^{3} C_{\alpha} (\vartheta_{\alpha0}(u) \vartheta_{\alpha1}(u) + \varepsilon (a_{\alpha}, p_{1}) \sqrt{(p_{2}, p_{3})} \vartheta_{\alpha2}(u) \vartheta_{\alpha3}(u)) = 0.\]
Die Verhältnisse der Constanten \(C_{\alpha}\) bestimmt man, indem man \(u = a_{1} a_{2}\) oder \(a_{1} a_{3}\) setzt. So findet man die (auch aus Gr. \Go{de-F27-s6}{§ 6} \Go{de-q-F27-6-2}{(2.)} leicht abzuleitende) Gleichung
\[\begin{aligned} & \sum\limits_{\alpha}{}_{1}^{3} (a_{\alpha}, p_{1})((a_{0}, a_{\alpha}))(\vartheta_{\alpha0}(0) \vartheta_{\alpha1}(0) + \varepsilon (a_{\alpha}, p_{1}) \sqrt{(p_{2}, p_{3})} \vartheta_{\alpha2}(0) \vartheta_{\alpha3}(0)) \\ & \quad \times (\vartheta_{\alpha0}(u) \vartheta_{\alpha1}(u) + \varepsilon (a_{\alpha}, p_{1}) \sqrt{(p_{2}, p_{3})} \vartheta_{\alpha2}(u) \vartheta_{\alpha3}(u)) = 0. \end{aligned}\]
Da dieselbe für \(\varepsilon = \pm 1\) gilt, so folgt daraus
\[\sum\limits_{\alpha}{}_{1}^{3} ((a_{0}, a_{\alpha}))(\vartheta_{\alpha2}(0) \vartheta_{\alpha3}(0) \vartheta_{\alpha0}(u) \vartheta_{\alpha1}(u) + \vartheta_{\alpha0}(0) \vartheta_{\alpha1}(0) \vartheta_{\alpha2}(u) \vartheta_{\alpha3}(u) = 0.\text{\Sic{f326}}\]
Setzt man also
\[r_{\alpha} = ((a_{0}, a_{\alpha})) \prod\limits_{\lambda}{}_{0}^{3} \vartheta_{\alpha\lambda}(0) \qquad (\alpha = 1, 2, 3), \tag{1.}\]
so ist\FA{q-F36-14-2}
\[\sum\limits_{\alpha}{}_{1}^{3} r_{\alpha} \left( \frac{\vartheta_{\alpha0}(u) \vartheta_{\alpha1}(u)}{\vartheta_{\alpha0}(0) \vartheta_{\alpha1}(0)} + \frac{\vartheta_{\alpha2}(u) \vartheta_{\alpha3}(u)}{\vartheta_{\alpha2}(0) \vartheta_{\alpha3}(0)} \right) = 0 \tag{2.}\]
und für \(u = 0\)\FA{q-F36-14-3}
\[r_{1} + r_{2} + r_{3} = 0. \tag{3.}\]
Mithin verschwindet der Ausdruck
\[\sum\limits_{\alpha}{}_{1}^{3} r_{\alpha} \left( \sum\limits_{\lambda}{}_{0}^{3} \left( \frac{\vartheta_{\alpha\lambda}(u)}{\vartheta_{\alpha\lambda}(0)} \right)^{2} \right)\] \NFolio{F36}{97}für \(u = 0\), und da die Glieder der zweiten Dimension in seiner Entwicklung dieselben sind, wie in dem verschwindenden Ausdrucke \Go{de-q-F36-14-2}{(2.)}, so fängt dieselbe mit den Gliedern der vierten Dimension an. Dieser Ausdruck kann sich folglich von der Function \(\varphi(u)\) nur durch einen constanten Factor unterscheiden, der, wie ich unten zeigen werde, gleich \(-r_{1} r_{2} r_{3}\) ist. Demnach ist\FA{q-F36-14-4}
\[-\frac{\varphi(u)}{r_{1} r_{2} r_{3}} = \sum\limits_{\alpha,\lambda} r_{\alpha} \left( \frac{\vartheta_{\alpha\lambda}(u)}{\vartheta_{\alpha\lambda}(0)} \right)^{2}. \tag{4.}\]
Addirt man dazu die mit 2 multiplicirte Formel \Go{de-q-F36-14-2}{(2.)} und die beiden analogen Formeln, so erhält man
\[-\frac{\varphi(u)}{r_{1} r_{2} r_{3}} = \sum\limits_{\alpha,\varkappa,\lambda} r_{\alpha} \frac{\vartheta_{\alpha\varkappa}(u) \vartheta_{\alpha\lambda}(u)}{\vartheta_{\alpha\varkappa}(0) \vartheta_{\alpha\lambda}(0)},\]
oder wenn man
\[\mathrm{S}_{\alpha} = \sum\limits_{\lambda}{}_{0}^{3} \frac{\vartheta_{\alpha\lambda}(u)}{\vartheta_{\alpha\lambda}(0)} \qquad (\alpha = 1, 2, 3) \tag{5.}\]
setzt,\FA{q-F36-14-6}
\[-\frac{\varphi(u)}{r_{1} r_{2} r_{3}} = \sum\limits_{\alpha}{}_{1}^{3} r_{\alpha} \mathrm{S}_{\alpha}^{2}. \tag{6.}\]
Diese Gleichung lässt sich auf mannigfache andere Formen bringen mit Hülfe eines Systems von Formeln, das ich jetzt ableiten will. Sind \(a,\penalty300  a_{1},\penalty300  \ldots a_{2^{\mu}-1}\) und \(b,\penalty300  b_{1},\penalty300  \ldots b_{2^{2\varrho-\mu}-1}\) zwei adjungirte vollständige Systeme (Gr. \Go{de-F27-s5}{§ 5}), so ist
\[\begin{aligned} & 2^{\varrho-\mu} \sum (b a_{\lambda}) \vartheta_{a_{\lambda}}(u+v) \vartheta_{a_{\lambda}}(u-v) \vartheta_{a_{\lambda}}(u'+v') \vartheta_{a_{\lambda}}(u'-v') \\ & = (ab) \sum (a b_{\lambda}) \vartheta_{b_{\lambda}}(u+v') \vartheta_{b_{\lambda}}(u-v') \vartheta_{b_{\lambda}}(u'+v) \vartheta_{b_{\lambda}}(u'-v). \end{aligned}\]
Solche zwei Systeme bilden z. B. für \(\varrho = 3\), \(\mu = 2\) die vier Charakteristiken \(a_{\alpha0},\penalty300  a_{\alpha1},\penalty300  a_{\alpha2},\penalty300  a_{\alpha3}\), wo \(\alpha\) ein bestimmter der vier Indices 0, 1, 2, 3 ist, und die 16 Charakteristiken \(a_{\varkappa\lambda}\) \((\varkappa,\penalty300  \lambda = 0,\penalty300  1,\penalty300  2,\penalty300  3)\), und mithin ist
\[\begin{aligned} & 2 \sum\limits_{\lambda} (p_{\lambda}) \vartheta_{\alpha\lambda}(u+v) \vartheta_{\alpha\lambda}(u-v) \vartheta_{\alpha\lambda}(u'+v') \vartheta_{\alpha\lambda}(u'-v') \\ & = \sum\limits_{\varkappa,\lambda} (a_{\alpha} a_{\varkappa\lambda}) \vartheta_{\varkappa\lambda}(u+v') \vartheta_{\varkappa\lambda}(u-v') \vartheta_{\varkappa\lambda}(u'+v) \vartheta_{\varkappa\lambda}(u'-v). \end{aligned}\]
Ersetzt man \(u,\penalty300  v,\penalty300  u',\penalty300  v'\) durch \(u + \frac{w}{2},\penalty300  v + \frac{w}{2},\penalty300  \frac{w}{2},\penalty300  \frac{w}{2}\), so erhält man
\[\begin{aligned} & 2 \sum\limits_{\lambda} (p_{\lambda}) \vartheta_{\alpha\lambda}(0) \vartheta_{\alpha\lambda}(w) \vartheta_{\alpha\lambda}(v-u) \vartheta_{\alpha\lambda}(u+v+w) \\ & = \sum\limits_{\varkappa,\lambda} (p_{\lambda})((a_{\alpha}, a_{\varkappa})) \vartheta_{\varkappa\lambda}(u) \vartheta_{\varkappa\lambda}(u+w) \vartheta_{\varkappa\lambda}(v) \vartheta_{\varkappa\lambda}(v+w). \end{aligned}\]
Setzt man \(v = u + p_{1}\) und \(w = p_{2}\), so findet man
\[\begin{aligned} & 2 \sum (p_{\lambda}) \vartheta_{a_{\alpha\lambda}}(0) \vartheta_{a_{\alpha\lambda} p_{1}}(0) \vartheta_{a_{\alpha\lambda} p_{2}}(0) \vartheta_{a_{\alpha\lambda} p_{3}}(2u) \\ & = \sum\limits_{\varkappa,\lambda} (p_{\lambda})((a_{\alpha}, a_{\varkappa})) \vartheta_{a_{\varkappa\lambda}}(u) \vartheta_{a_{\varkappa\lambda} p_{1}}(u) \vartheta_{a_{\varkappa\lambda} p_{2}}(u) \vartheta_{a_{\varkappa\lambda} p_{3}}(u). \end{aligned}\] \NFolio{F36}{98}Auf der rechten Seite sind hier je vier Summanden einander gleich. Setzt man also
\[R_{\varkappa} = ((a_{0}, a_{\varkappa})) \prod\limits_{\lambda} \vartheta_{\varkappa\lambda} \left( \frac{u}{2} \right) \qquad (\varkappa = 0, 1, 2, 3), \tag{7.}\]
so erhält man, falls \(\alpha = 0\) ist, \(\sum R_{\varkappa} = 0\), und falls \(\alpha = 1,\penalty300  2,\penalty300  3\) ist,
\[\frac{1}{2} r_{\alpha} S_{\alpha} = \sum\limits_{\varkappa}{}_{0}^{3} ((a_{0}, a_{\alpha}, a_{\varkappa})) R_{\varkappa}.\]
Sind \(\alpha,\penalty300  \beta,\penalty300  \gamma\) verschieden, so ist \(((a_{\alpha},\penalty300  a_{\beta},\penalty300  a_{\gamma})) = -1\), weil die drei Charakteristiken \(a_{\alpha},\penalty300  a_{\beta},\penalty300  a_{\gamma}\) azygetisch sind. Sind aber \(\alpha,\penalty300  \beta,\penalty300  \gamma\) nicht alle verschieden, so ist \(((a_{\alpha},\penalty300  a_{\beta},\penalty300  a_{\gamma})) = +1\). Demnach ergeben sich die Gleichungen\FA{q-F36-14-8}
\[\left\{ \begin{aligned} 0 & = R_{0} + R_{1} \quad + R_{2} + R_{3}, \\ \frac{1}{4} r_{1} S_{1} & = R_{0} + R_{1} = -R_{2} - R_{3}, \\ \frac{1}{4} r_{2} S_{2} & = R_{0} + R_{2} = -R_{3} - R_{1}, \\ \frac{1}{4} r_{3} S_{3} & = R_{0} + R_{3} = -R_{1} - R_{2}. \end{aligned} \right. \tag{8.}\]
In Verbindung mit den Formeln \Go{de-q-F36-14-3}{(3.)} und \Go{de-q-F36-14-6}{(6.)} folgt aus diesen Relationen
\[\begin{aligned} & \frac{1}{16} \varphi(u) = -r_{2} r_{3} (R_{2} + R_{3})^{2} - r_{3} r_{1} (R_{3} + R_{1})^{2} - r_{1} r_{2} (R_{1} + R_{2})^{2} \\ & = r_{1}^{2} R_{1}^{2} + r_{2}^{2} R_{2}^{2} + r_{3}^{2} R_{3}^{2} - 2 r_{2} r_{3} R_{2} R_{3} - 2 r_{3} r_{1} R_{3} R_{1} - 2 r_{1} r_{2} R_{1} R_{2} \end{aligned}\]
oder\FA{q-F36-14-9}
\[\frac{1}{16} \varphi(u) = N (\sqrt{r_{1} R_{1}} + \sqrt{r_{2} R_{2}} + \sqrt{r_{3} R_{3}}). \tag{9.}\]
Dabei habe ich diejenigen Darstellungen von \(S_{1},\penalty300  S_{2},\penalty300  S_{3}\) benutzt, in denen \(R_{0}\) nicht vorkommt. Ist \(\alpha,\penalty300  \beta,\penalty300  \gamma = 1,\penalty300  2,\penalty300  3\) und benutzt man die, in denen \(R_{\gamma}\) nicht vorkommt, so erhält man
\[\frac{1}{16} \varphi(u) = N (\sqrt{r_{\gamma} R_{0}} - \sqrt{r_{\alpha} R_{\beta}} + \sqrt{r_{\beta} R_{\alpha}}). \tag{10.}\]
Ferner folgt aus den Gleichungen \Go{de-q-F36-14-8}{(8.)}
\[\begin{aligned} & \frac{1}{4} r_{\alpha} r_{\beta} (S_{\alpha} + S_{\beta}) = -r_{\beta} (R_{\beta} + R_{\gamma}) - r_{\alpha} (R_{\gamma} + R_{\alpha}) = r_{\beta} (R_{0} + R_{\alpha}) + r_{\alpha} (R_{0} + R_{\beta}), \\ & \frac{1}{4} r_{\alpha} r_{\beta} (S_{\alpha} - S_{\beta}) = -r_{\beta} (R_{\beta} + R_{\gamma}) - r_{\alpha} (R_{0} + R_{\beta}) = r_{\beta} (R_{0} + R_{\alpha}) + r_{\alpha} (R_{\gamma} + R_{\alpha}), \end{aligned}\]
also
\[\frac{1}{4} r_{\alpha} r_{\beta} (S_{\alpha} + S_{\beta}) = r_{\gamma} R_{\gamma} - r_{\alpha} R_{\alpha} - r_{\beta} R_{\beta} = -r_{\gamma} R_{0} + r_{\alpha} R_{\beta} + r_{\beta} R_{\alpha} \tag{11.}\]
und
\[\frac{1}{4} r_{\alpha} r_{\beta} (S_{\alpha} - S_{\beta}) = -r_{\alpha} R_{0} - r_{\beta} R_{\gamma} + r_{\gamma} R_{\beta} = r_{\beta} R_{0} + r_{\alpha} R_{\gamma} - r_{\gamma} R_{\alpha}. \tag{12.}\]
Nach \Go{de-q-F36-14-9}{(9.)} ist aber
\[\frac{1}{16} \varphi(u) = (r_{\gamma} R_{\gamma} - r_{\alpha} R_{\alpha} - r_{\beta} R_{\beta})^{2} - 4 r_{\alpha} r_{\beta} R_{\alpha} R_{\beta}\]
und mithin\FA{q-F36-14-13}
\[\varphi(u) = r_{\alpha}^{2} r_{\beta}^{2} \left( (S_{\alpha} + S_{\beta})^{2} - 64 \frac{R_{\alpha} R_{\beta}}{r_{\alpha} r_{\beta}} \right) \tag{13.}\] \NFolio{F36}{99}und ebenso\FA{q-F36-14-14}
\[\varphi(u) = r_{\alpha}^{2} r_{\beta}^{2} (S_{\alpha} - S_{\beta})^{2} - 64 r_{\alpha} r_{\beta} R_{0} R_{\gamma}. \tag{14.}\]
Ersetzt man endlich in der identischen Gleichung
\[(x - y - z)(y - z - x)(z - x - y) - 8xyz = (x + y + z) N (\sqrt{x} + \sqrt{y} + \sqrt{z})\]
\(x,\penalty300  y,\penalty300  z\) durch \(r_{1} R_{1},\penalty300  r_{2} R_{2},\penalty300  r_{3} R_{3}\) oder durch \(r_{\gamma} R_{0},\penalty300  r_{\alpha} R_{\beta},\penalty300  r_{\beta} R_{\alpha}\), so erhält man
\[\left\{ \begin{aligned} & r_{1}^{2} r_{2}^{2} r_{3}^{2} (S_{2} + S_{3})(S_{3} + S_{1})(S_{1} + S_{2}) - 8^{3} r_{1} r_{2} r_{3} R_{1} R_{2} R_{3} \\ & = 4 \varphi(u) (r_{1} R_{1} + r_{2} R_{2} + r_{3} R_{3}) = -\varphi(u) (r_{1}^{2} S_{1} + r_{2}^{2} S_{2} + r_{3}^{2} S_{3}) \end{aligned} \right.\text{\Sic{f327}} \tag{15.}\]
und
\[\left\{ \begin{aligned} & r_{1}^{2} r_{2}^{2} r_{3}^{2} (S_{\alpha} + S_{\beta})(S_{\beta} - S_{\gamma})(S_{\gamma} - S_{\alpha}) - 8^{3} r_{1} r_{2} r_{3} R_{0} R_{\alpha} R_{\beta} \\ & = 4 \varphi(u) (r_{\gamma} R_{0} + r_{\alpha} R_{\beta} + r_{\beta} R_{\alpha}) = \varphi(u) (r_{\gamma}^{2} S_{\gamma} - r_{\alpha}^{2} S_{\alpha} - r_{\beta}^{2} S_{\beta}). \end{aligned} \right. \tag{16.}\]
Vergleicht man in der Formel
\[\varphi(u) = r_{\alpha}^{2} r_{\beta}^{2} \sum\limits_{\lambda} \left( \frac{\vartheta_{\alpha\lambda}(u)}{\vartheta_{\alpha\lambda}(0)} - \frac{\vartheta_{\beta\lambda}(u)}{\vartheta_{\beta\lambda}(0)} \right)^{2} - 64 r_{\alpha} r_{\beta} \prod\limits_{\lambda} \left( \vartheta_{0\lambda} \left( \frac{u}{2} \right) \vartheta_{\gamma\lambda} \left( \frac{u}{2} \right) \right)\text{\Sic{f328}} \tag{14.}\]
die Glieder der vierten Dimension, so erhält man, falls man \(u\) durch \(x\) ersetzt,
\[C F(x) = Q^{2} - 4 r_{\alpha} r_{\beta} r_{\gamma} \Pi (X_{0\lambda}),\]
wo \(X_{0\lambda}\) das Aggregat der Glieder der ersten Dimension in der Entwicklung von \(\vartheta_{0\lambda}(u)\) ist, \(Q\) eine Function zweiten Grades von \(x\) bedeutet, und \(C\) eine Constante ist, von der ich jetzt beweisen werde, dass sie gleich 1 ist. Diese Gleichung zeigt wieder, dass die Coefficienten der Anfangsglieder der 28 ungeraden Thetafunctionen die Coordinaten der Doppeltangenten einer Curve vierter Ordnung sind, und dass die Berührungspunkte von vier Doppeltangenten, von denen je drei syzygetisch sind, auf einem Kegelschnitt liegen. Wählt man das in \Go{de-F36-s2}{§ 2} zu Grunde gelegte Fundamentalsystem so, dass \(p_{1} = [45]\), \(p_{2} = [67]\), \(-p_{3} = [4567]\) wird, so kann man \(a_{0} = [k47]\), \(a_{1} = [k4701]\), \(a_{2} = [k4702]\) und \(a_{3} = [k4703]\) setzen. Nun ist nach Formel \Go{de-q-F36-9-21}{(21.)} \Go{de-F36-s9}{§ 9}
\[f_{4567}^{2} F(x) = (x_{46} x_{75} + x_{47} x_{56} - x_{45} x_{67})^{2} - 4 x_{46} x_{75} x_{47} x_{56}\]
oder
\[F(x) = R^{2} - 4 \frac{g_{46} g_{75} g_{47} g_{56}}{c^{4} f_{4567}^{2}} X_{k46} X_{k75} X_{k47} X_{k56},\]
wo \(X_{k46}\) das Anfangsglied von \(\vartheta_{k46}(u)\) ist. Ferner ist
\[\frac{g_{46} g_{75} g_{47} g_{56}}{c^{4} f_{4567}^{2}} = \prod\limits_{\alpha}{}_{1}^{3} (c_{046\alpha} c_{075\alpha} c_{047\alpha} c_{056\alpha})\]
und
\[r_{\alpha} r_{\beta} r_{\gamma} (\Pi X_{0\lambda}) = (\prod\limits_{\alpha} c_{046\alpha} c_{075\alpha} c_{047\alpha} c_{056\alpha}) X_{k46} X_{k75} X_{k47} X_{k56}.\] \NFolio{F36}{100}Bezeichnet man dies Product mit \(\frac{1}{4} P\), so ist demnach \(CF = Q^{2} - P\) und \(F = R^{2} - P\) und mithin \((C - 1) F = (Q + R)(Q - R)\). Da aber die Curve \(F = 0\) 28 verschiedene Doppeltangenten hat, so kann sie nicht in zwei Kegelschnitte zerfallen, und folglich muss \(C = 1\) sein.

In der Formel \Go{de-q-F36-14-13}{(13.)} sind \(a_{\alpha0},\penalty300  \ldots a_{\alpha3},\penalty300  a_{\beta0},\penalty300  \ldots a_{\beta3}\) irgend acht gerade Charakteristiken, die ein syzygetisches (\emph{Göpel}sches) System bilden. Demnach ist\FA{q-F36-14-17}
\[\varphi(u) = (\prod\limits_{\lambda}{}_{0}^{7} \vartheta_{\lambda}(0))^{2} \left[ \left( \sum\limits_{\lambda}{}_{0}^{7} \frac{\vartheta_{\lambda}(u)}{\vartheta_{\lambda}(0)} \right)^{2} - 64 \left( \prod\limits_{\lambda}{}_{0}^{7} \frac{\vartheta_{\lambda} \left( \frac{u}{2} \right)}{\vartheta_{\lambda}(0)} \right) \right], \tag{17.}\]
wo die Charakteristiken der acht geraden Thetafunctionen \(\vartheta_{\lambda}(u)\) irgend eins der 135 syzygetischen Systeme bilden. Aus dieser Formel ergiebt sich der von Herrn \emph{Schottky} l. c. bewiesene Satz, dass dieser Ausdruck von der Wahl des syzygetischen Systems unabhängig ist.

In der Gleichung \Go{de-q-F36-14-9}{(9.)} oder
\[\frac{1}{16} \varphi(2u) = N (\sqrt{\Pi_{0}^{3} \vartheta_{1\lambda}(0) \vartheta_{1\lambda}(u)} + \sqrt{\Pi_{0}^{3} \vartheta_{2\lambda}(0) \vartheta_{2\lambda}(u)} + \sqrt{\Pi_{0}^{3} \vartheta_{3\lambda}(0) \vartheta_{3\lambda}(u)}) \tag{18.}\]
ist die Function \(\varphi(2u)\) durch dieselben zwölf geraden Thetafunctionen ausgedrückt, aus deren Quadraten die Function \(\varphi(u)\) in der Formel \Go{de-q-F36-14-4}{(4.)} zusammengesetzt worden ist\Fn{Im 104. Bande dieses Journals Seite 4 bemerkt Herr \emph{Thomé} über einen Satz, den ich in einer Untersuchung über lineare Differentialgleichungen aufgestellt habe, er bedürfe einer Modification, eventuell sein Beweis einer Ergänzung. Diesen Ausstellungen gegenüber halte ich Satz und Beweis vollständig aufrecht. Die Voraussetzungen des Satzes bedürfen keiner Erweiterung, sondern brauchen nur richtig benutzt und combinirt zu werden, und auch meine Darstellung des Beweises scheint mir, nachdem ich mich schon vorher auf die grundlegenden, zuerst im Programm der städtischen Gewerbeschule zu Berlin Ostern 1865 und später in diesem Journal erschienenen Arbeiten des Herrn \emph{Fuchs} bezogen habe, hinreichend vollständig zu sein. Näher auf die Sache einzugehen habe ich um so weniger Veranlassung, als jener Satz bekanntlich in einer aus \emph{Riemann}s Nachlass in den gesammelten Werken 1876 veröffentlichten Arbeit über lineare Differentialgleichungen ausführlich behandelt worden ist.}.

\selectlanguage{german}\frenchspacing
\UnitStart{F37}{1}{1890. Theorie der biquadratischen Formen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 106 (1890), pp.~125–188}
\NFolio{F37}{125}\ChapTitle{Theorie der biquadratischen Formen.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
Zwischen zwei elliptischen Functionen zweiten Grades \(\varphi(u)\) und \(\psi(u)\) mit denselben Perioden besteht eine Relation, welche in Bezug auf jede vom zweiten Grade, und in dem Falle, wo \(\psi(u)=\varphi(u+w)\) ist, symmetrisch ist. Solche Gleichungen und nur solche werde ich im Folgenden \emph{biquadratische} nennen. Auf die Form einer symmetrischen biquadratischen Relation ist das Additionstheorem der elliptischen Functionen schon von \emph{Euler} gebracht worden, und die allgemeine biquadratische Relation hat bereits \emph{Lagrange} zur Umformung der elliptischen Integrale benutzt (Vgl. \emph{Jacobi}, Werke Bd. II, S. 367). Eine eingehendere algebraische Untersuchung haben über die symmetrische biquadratische Form \emph{Richelot} (dieses Journ. Bd. 44, S. 277) und die Herren \emph{Rosanes} und \emph{Pasch} (dieses Journ. Bd. 70, S. 169) angestellt und über die allgemeine Form Herr \emph{Cayley} (On the porism of the in-and-circumscribed polygon; Quart. Journ. vol. XI, p. 83). Derselbe hat die charakteristische Gleichung der Form angegeben, deren Coefficienten die fundamentalen Invarianten der Form sind, und gezeigt, wie man mit Hülfe jeder ihrer Wurzeln die Form in eine symmetrische transformiren kann. Hat die biquadratische Function \(F(x, y)\) in Bezug auf \(x\) und \(y\) die Determinanten \(R_1(y)\) und \(R(x)\), so folgt daraus, dass \(R\) und \(R_1\) gleiche Invarianten haben.

Auf die charakteristische Function von \(F(x, y)\) ist auch \emph{Clebsch} geführt worden in einer Untersuchung über den conjugirten Connex zu einem Connex zweiter Ordnung und zweiter Klasse (\emph{Lindemann}, Vorlesungen über Geometrie, S. 952). Dass \(R\) und \(R_1\) gleiche Invarianten besitzen, haben die Herren \emph{Zeuthen} (Déduction de différents Théorèmes géométriques d'un seul Principe Algébrique; Proceed. of the London Math. Soc. vol. X, p. 196) und \emph{Capelli} (Sopra la corrispondenza (2, 2); Giorn. d. Battaglini, vol. XVII) durch symbolische Rechnung bewiesen, und sie haben von diesem Satze \NFolio{F37}{126}zahlreiche Anwendungen auf die Geometrie gemacht. Auch Herr \emph{Halphen} hat sich nach einer Notiz des Herrn \emph{Zeuthen} (Proc. vol. XI, p. 156) mit demselben beschäftigt. Die obigen Literaturnachweise machen, wie es bei einem so elementaren Gegenstande selbstverständlich ist, auf Vollständigkeit keinerlei Anspruch.

Ausser dem Beweise des Herrn \emph{Cayley}, den ich in \Go{de-F37-s1}{§ 1} reproducire, und dem Beweise, der sich aus der Theorie der elliptischen Functionen ergiebt (\Go{de-F37-s15}{§ 15}), gebe ich von diesem Satze noch zwei andere Beweise (\Go{de-F37-s2}{§ 2} und 3). Die Bedingungen, die erforderlich und ausreichend sind, damit \(R(x)\) und \(R_1(y)\) äquivalent sind, und \(F(x, y)\) in eine symmetrische Form transformirt werden kann, erörtere ich in \Go{de-F37-s3}{§ 3} und \Go{de-F37-s4}{4}. Jener Satz enthält die nothwendige Bedingung für die Lösbarkeit der Aufgabe, die den Mittelpunkt der folgenden Untersuchungen bildet (\Go{de-F37-s8}{§ 8} und 9), alle biquadratischen Functionen \(F(x, y)\) zu bestimmen, für welche \(R(x)\) und \(R_1(y)\) gegebene Functionen sind. Die speciellen Fälle, welche sich bei ihrer Lösung darbieten können, behandle ich in den \Go{de-F37-s11}{§§ 11}, \Go{de-F37-s12}{12} und \Go{de-F37-s13}{13}, den Fall, wo \(F(x, y)\) symmetrisch ist, in \Go{de-F37-s14}{§ 14}.

\Head{\SecMark{F37-s1}{§ 1. Die Invarianten und Covarianten einer biquadratischen Form}§ 1. Die Invarianten und Covarianten einer biquadratischen Form.}
Die biquadratische Form
\[\left\{\begin{aligned}&F=\\&(Ax^2+2Bxx_1+Cx_1^2)y^2+2(A'x^2+2B'xx_1+C'x_1^2)yy_1+(A''x^2+2B''xx_1+C''x_1^2)y_1^2\\&\quad=\\&(Ay^2+2A'yy_1+A''y_1^2)x^2+2(By^2+2B'yy_1+B''y_1^2)xx_1+(Cy^2+2C'yy_1+C''y_1^2)x_1^2\end{aligned}\right.\tag{1.}\]
gehe durch die linearen Substitutionen\FA{q-F37-1-2}
\[\left\{\begin{aligned}x&=\alpha x'+\beta x_1',&\quad y&=\alpha'y'+\beta'y_1',\\x_1&=\gamma x'+\delta x_1',&\quad y_1&=\gamma'y'+\delta'y_1'\end{aligned}\right.\tag{2.}\]
in
\[F_0=(A_0x'^2+2B_0x'x_1'+C_0x_1'^2)y'^2+\cdots\]
über. Dann geht auch, falls man
\[xy=p,\quad x_1y=q,\quad xy_1=r,\quad x_1y_1=s\]
setzt, die quadratische Form
\[\begin{aligned}G=\;&(Ap+Bq+A'r+B's)p+(Bp+Cq+B'r+C's)q\\&+(A'p+B'q+A''r+B''s)r+(B'p+C'q+B''r+C''s)s\end{aligned}\] \NFolio{F37}{127}der Variabeln \(p\), \(q\), \(r\), \(s\) durch die lineare Substitution\FA{q-F37-1-3}
\[\left\{\begin{aligned}p&=\alpha\alpha'p'+\beta\alpha'q'+\alpha\beta'r'+\beta\beta's',&\quad q&=\gamma\alpha'p'+\delta\alpha'q'+\gamma\beta'r'+\delta\beta's',\\r&=\alpha\gamma'p'+\beta\gamma'q'+\alpha\delta'r'+\beta\delta's',&\quad s&=\gamma\gamma'p'+\delta\gamma'q'+\gamma\delta'r'+\delta\delta's'\end{aligned}\right.\tag{3.}\]
in
\[G_0=(A_0p'+B_0q'+A_0'r'+B_0's')p'+\cdots\]
über. Diese Gleichungen drücken aber aus, dass die bilineare Form
\[p'\xi'\eta'+q'\xi_1'\eta'+r'\xi'\eta_1'+s'\eta'\eta_1'\text{\Sic{f329}}\]
durch die Substitutionen
\[\begin{aligned}\xi'&=\alpha\xi+\gamma\xi_1,&\quad\eta'&=\alpha'\eta+\gamma'\eta_1,\\\xi_1'&=\beta\xi+\delta\xi_1,&\quad\eta_1'&=\beta'\eta+\delta'\eta_1\end{aligned}\]
in
\[p\xi\eta+q\xi_1\eta+r\xi\eta_1+s\eta\eta_1\text{\Sic{f330}}\]
transformirt wird. Sind also \(\alpha\delta-\beta\gamma=\varepsilon\) und \(\alpha'\delta'-\beta'\gamma'=\varepsilon'\) die Determinanten dieser Substitutionen, so ist
\[ps-qr=\varepsilon\varepsilon'(p's'-q'r').\]
Da demnach die Substitution \Go{de-q-F37-1-3}{(3.)} die quadratische Form \(ps-qr\) der Variabeln \(p\), \(q\), \(r\), \(s\) in \(\varepsilon\varepsilon'(p's'-q'r')\) überführt, so ist das Quadrat ihrer Determinante \(\vartheta^2=(\varepsilon\varepsilon')^4\), und folglich ist \(\vartheta=(\varepsilon\varepsilon')^2\), wie man erkennt, indem man
\[\alpha=\delta=\alpha'=\delta'=1,\quad\beta=\gamma=\beta'=\gamma'=0\]
setzt. Die Determinante der Schaar quadratischer Formen \(G+2z(ps-qr)\)\FA{q-F37-1-4}
\[R_2(z)=\begin{vmatrix}A&B&A'&B'+z\\B&C&B'-z&C'\\A'&B'-z&A''&B''\\B'+z&C'&B''&C''\end{vmatrix}=\begin{vmatrix}A&A'&B&B'+z\\A'&A''&B'-z&B''\\B&B'-z&C&C'\\B'+z&B''&C'&C''\end{vmatrix}\tag{4.}\]
nenne ich die \emph{charakteristische Determinante} oder \emph{Function} von \(F\). Da jene Formenschaar durch die Substitution \Go{de-q-F37-1-3}{(3.)} in die Schaar \(G_0+2z\varepsilon\varepsilon'(p's'-q'r')\) übergeht, so ist deren Determinante gleich \(\vartheta^2R_2(z)\). Daher sind die Coefficienten von\FA{q-F37-1-5}
\[R_2(z)=z^4-6sz^2+4tz+u\tag{5.}\]
Invarianten von \(F\) und stehen zu den analogen Invarianten von \(F_0\) in der Beziehung
\[s_0=s(\varepsilon\varepsilon')^2,\quad t_0=t(\varepsilon\varepsilon')^3,\quad u_0=u(\varepsilon\varepsilon')^4.\]

\NFolio{F37}{128}In der Regel werde ich \(x_1=y_1=1\) setzen und diese Variabeln nur bei partiellen Differentiationen und ganzen linearen Substitutionen benutzen. Zur Abkürzung setze ich
\[2F_1=\frac{\partial F}{\partial x},\quad 2F_2=\frac{\partial F}{\partial y},\quad 2F_{11}=\frac{\partial^2F}{\partial x^2},\quad 2F_{22}=\frac{\partial^2F}{\partial y^2},\quad 4F_{12}=\frac{\partial^2F}{\partial x\partial y}.\]
Unter der Determinante einer quadratischen Function \(Ax^2+2Bx+C\) verstehe ich den Ausdruck \(B^2-AC\), unter der simultanen Invariante von zwei quadratischen Functionen den Ausdruck \(\frac{1}{2}(2BB'-AC'-CA')\). Die Determinante von \(F(x, y)\) in Bezug auf \(y\) ist also\FA{q-F37-1-6}
\[R(x)=F_2^2-FF_{22}=(A'x^2+2B'x+C')^2-(Ax^2+2Bx+C)(A''x^2+2B''x+C'')\tag{6.}\]
die in Bezug auf \(x\)
\[R_1(y)=F_1^2-FF_{11}=(By^2+2B'y+B'')^2-(Ay^2+2A'y+A'')(Cy^2+2C'y+C'').\tag{7.}\]
Geht \(F\) durch die lineare Substitution\FA{q-F37-1-8}
\[x=\gamma x'-\alpha x_1',\quad x_1=\delta x'-\beta x_1'\tag{8.}\]
mit der Determinante \(\alpha\delta-\beta\gamma=\varepsilon\) in \(F_0\) über, so ist
\[A_0=A\gamma^2+2B\gamma\delta+C\delta^2,\quad -B_0=A\alpha\gamma+B(\alpha\delta+\beta\gamma)+C\beta\delta,\quad C_0=A\alpha^2+2B\alpha\beta+C\beta^2\]
und ebenso \(A_0'=A'\gamma^2+2B'\gamma\delta+C'\delta^2\) u. s. w. Ist nun \(z=c\) eine Wurzel der Gleichung \(R_2(z)=0\), so kann man vier Grössen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) so bestimmen, dass sie den linearen Gleichungen genügen:\FA{q-F37-1-9}
\[\left\{\begin{array}{llcr}(\Alpha)&A\alpha+B\beta+A'\gamma+B'\delta&=&-c\delta,\\(\Beta)&B\alpha+C\beta+B'\gamma+C'\delta&=&c\gamma,\\(\Gamma)&A'\alpha+B'\beta+A''\gamma+B''\delta&=&c\beta,\\(\Delta)&B'\alpha+C'\beta+B''\gamma+C''\delta&=&-c\alpha.\end{array}\right.\tag{9.}\]
Von diesen bilde ich die Combinationen\FA{q-F37-1-9s}
\[\left\{\begin{array}{lrcl}(\Alpha\alpha+\Beta\beta)&C_0-B_0'&=&-c\varepsilon,\\(\Alpha\gamma+\Beta\delta)&-B_0+A_0'&=&0,\\(\Gamma\alpha+\Delta\beta)&C_0'-B_0''&=&0,\\(\Gamma\gamma+\Delta\delta)&-B_0+A_0''&=&-c\varepsilon.\end{array}\right.\text{\Sic{f331}}\tag{9*.}\]
Die zweite und dritte und die aus der ersten und vierten folgende Gleichung \(C_0=A_0''\) drücken aus, dass die transformirte Form \(F_0(x',\penalty300  y)=F_0(y,\penalty300  x')\) eine \emph{symmetrische} ist.

In der Determinante \Go{de-q-F37-1-4}{(4.)} bezeichne ich die dem Elemente \(A\) entsprechende \NFolio{F37}{129}Unterdeterminante mit \([A]\), die dem Elemente \(B+z\)\Sic{f332} entsprechende mit \([B+z]\)\Sic{f333}, u. s. w. Sind diese Unterdeterminanten für \(z=c\) nicht sämmtlich Null, so kann man\FA{q-F37-1-10}
\[2\alpha^2=-[A],\quad 2\alpha\beta=-[B],\quad 2\alpha\gamma=-[A'],\quad 2\alpha\delta=-[B'+c],\tag{10.}\]
u. s. w. setzen. Da dann
\[2(\alpha\delta-\beta\gamma)=[B'-c]-[B'+c]\]
ist, und da
\[\frac{1}{2}R'_2(z)=[B'+z]-[B'-z]\]
ist, so ist\FA{q-F37-1-11}
\[\alpha\delta-\beta\gamma=-\frac{1}{4}R'_2(c).\tag{11.}\]
Ist also \(c\) eine einfache Wurzel der Gleichung \(R_2(z)=0\), so ist \(\varepsilon\) von Null verschieden. Geht \(R(x)\) durch die Substitution \Go{de-q-F37-1-8}{(8.)} in \(R_0(x')\) über, so stimmen, da die Function \(F_0(x',y)\) symmetrisch ist, ihre beiden Determinanten \(R_0(x')\) und \(\varepsilon^2R_1(y)\) in den Coefficienten überein. Daher geht \(R(x)\) durch die unimodulare Substitution\FA{q-F37-1-12}
\[\sqrt{\varepsilon}x=\gamma y-\alpha y_1,\quad \sqrt{\varepsilon}x_1=\delta y-\beta y_1\tag{12.}\]
in \(R_1(y)\) über, und mithin haben beide Functionen dieselben Invarianten. Die Invarianten von \(R(x)\) sind ganze Functionen der Coefficienten von \(F(x,y)\). Da diese den Invarianten von \(R_1(y)\) gleich sind, falls die Gleichung \(R_2(z)=0\) eine einfache Wurzel hat, so müssen sie ihnen identisch gleich sein. Im allgemeinen hat nämlich jene Gleichung keine mehrfachen Wurzeln. Denn man kann die Coefficienten von \(F(x,y)\) so wählen, dass die Invarianten \(s\), \(t\) und \(u\) vorgeschriebene Werthe haben. Z. B. hat die biquadratische Form\FA{q-F37-1-13}
\[2(s-x)y^2-2ty+2x^2+2sx+\frac{1}{2}(s^2-u)\tag{13.}\]
die charakteristische Function \Go{de-q-F37-1-5}{(5.)}.

Ich werde mich nun folgender kurzen Redewendung bedienen: Aus den Gleichungen \Go{de-q-F37-1-12}{(12.)} folgt \(\frac{x}{x_1}=\frac{\gamma y-\alpha y_1}{\delta y-\beta y_1}\), oder wenn man \(x_1=y_1=1\) setzt,\FA{q-F37-1-14}
\[\alpha-\beta x-\gamma y+\delta xy=0.\tag{14.}\]
Ich werde daher sagen, dass \(R(x)\) durch die \emph{unimodulare} Substitution \Go{de-q-F37-1-14}{(14.)} in \(R_1(y)\) übergeht. Dabei muss die Determinante \(\alpha\delta-\beta\gamma=\varepsilon\) von Null verschieden sein, braucht aber nicht 1 zu sein. Ich verstehe also unter dieser Wendung, dass die (homogen gemachte) Function \(R\) durch die (wirklich unimodulare) Substitution \Go{de-q-F37-1-12}{(12.)} in \(R_1\) transformirt wird. Dass in dieser Substitution \NFolio{F37}{130}ein Vorzeichen unbestimmt bleibt, kommt hier, wo es sich um Functionen paaren Grades handelt, nicht in Betracht. Setzt man nun\FA{q-F37-1-15}
\[\begin{vmatrix} 0 & 1 & -x & -y & xy \\ 1 & A & B & A' & B'+z \\ -x & B & C & B'-z & C' \\ -y & A' & B'-z & A'' & B'' \\ xy & B'+z & C' & B'' & C'' \end{vmatrix}=f(x,y,z),\tag{15.}\]
so ist die Gleichung \Go{de-q-F37-1-14}{(14.)} den Formeln \Go{de-q-F37-1-10}{(10.)} zufolge identisch mit \(\sqrt{f(x,y,c)}=0\). Fügt man in dieser Determinante zu den Elementen der letzten Colonne die der zweiten, mit \(xy\) multiplicirt, die der dritten, mit \(y\), und die der vierten, mit \(x\) multiplicirt, ferner zu den Elementen der vierten Colonne die der zweiten, mit \(y\) multiplicirt, und zu denen der dritten die der zweiten, mit \(x\) multiplicirt, und formt man die Zeilen in der nämlichen Weise um, so erhält man\FA{q-F37-1-16}
\[-\begin{vmatrix} F & F_1 & F_2 \\ F_1 & F_{11} & F_{12}-z \\ F_2 & F_{21}-z & F_{22} \end{vmatrix}=f(x,y,z)=F(x,y)z^2+2G(x,y)z+H(x,y).\tag{16.}\]
Dieser Ausdruck wird also das Quadrat einer bilinearen Function von \(x\) und \(y\), wenn man für \(z\) eine der vier Wurzeln \(c\), \(c_1\), \(c_2\), \(c_3\) der Gleichung \(R_2(z)=0\) setzt, welche ich jetzt als verschieden voraussetze. Betrachtet man ihn als Function von \(y\), so ist seine Determinante eine Function vierten Grades von \(z\), in welcher der Coefficient von \(z^4\) gleich \(R(x)\) ist, weil der Coefficient von \(z^2\) in \(f(x,\penalty300 y,\penalty300 z)\) gleich \(F(x,y)\) ist. Da dieselbe für die vier Wurzeln der Gleichung \(R_2(z)=0\) verschwindet, so muss sie durch \(R_2(z)\) theilbar, und folglich gleich \(R(x)R_2(z)\) sein. Ebenso ist die Determinante von \(f\) in Bezug auf \(x\) gleich \(R_1(y)R_2(z)\). Endlich erhält man, wenn man die oben eingeführte Bezeichnung für Unterdeterminanten benutzt, durch Anwendung eines bekannten Satzes auf die Determinante \Go{de-q-F37-1-16}{(16.)}
\[-fF=[F_{11}][F_{22}]-[F_{12}-z]^2.\]
Nun ist aber
\[[F_{22}]=FF_{11}-F_1^2=-R(x),\quad [F_{12}-z]=\frac{1}{2}\frac{\partial f}{\partial z}\text{\Sic{f334}}\]
und mithin
\[RR_1=\left(\frac{1}{2}\frac{\partial f}{\partial z}\right)^2-f\frac{1}{2}\frac{\partial^2 f}{\partial z^2}\] \NFolio{F37}{131}oder\FA{q-F37-1-17}
\[G^2-FH=R(x)R_1(y).\tag{17.}\]
Da nun \(f\), falls man \(y\) als constant betrachtet, eine biquadratische Function von \(x\) und \(z\) ist, so müssen ihre Determinanten in Bezug auf \(x\) und \(z\), also \(R_1(y)R_2(z)\) und \(R_1(y)R(x)\) dieselben Invarianten haben. Demnach ergiebt sich der folgende Satz, eine Verallgemeinerung des in der Einleitung erörterten Theorems:

I. \emph{Die beiden Determinanten einer biquadratischen Form und ihre charakteristische Function sind drei Functionen vierten Grades, welche alle dieselben Invarianten haben.}

Berechnet man die Invarianten von \(R_2\), so findet man (\Go{de-F37-s5}{§ 5}, \Go{de-q-F37-5-2}{(2.)})
\[g_2=3s^2+u,\quad g_3=s^3-t^2-su\tag{18.}\]
und folglich\FA{q-F37-1-19}
\[t^2=4s^3-g_2s-g_3,\quad u=g_2-3s^2.\tag{19.}\]
Da nun die Discriminante
\[g_6=g_2^3-27g_3^2\tag{20.}\]
von \(R_2\) nicht verschwindet, so hat auch jede der beiden Gleichungen \(R(x)=0\) und \(R_1(y)=0\) vier verschiedene Wurzeln, die ich mit \(a\), \(a_1\), \(a_2\), \(a_3\) und \(b\), \(b_1\), \(b_2\), \(b_3\) bezeichne. Da \(R(x)\) durch die Substitution \(\sqrt{f(x,y,c)}=0\) in \(R_1(y)\) übergeht, so entspricht vermöge dieser Gleichung jeder Wurzel \(a_\varkappa\) der Gleichung \(R(x)=0\) eine Wurzel der Gleichung \(R_1(y)=0\), die ich mit \(b_\varkappa\) bezeichnen will. Ebenso wird aber auch durch jede der vier Substitutionen \(\sqrt{f(x,y,c_\varkappa)}=0\) die Function \(R\) in \(R_1\) transformirt, und da eine Function vierten Grades ohne mehrfachen Theiler nicht auf mehr als vier Arten in eine äquivalente transformirt werden kann, so sind dies alle Transformationen von \(R\) in \(R_1\). Ist \(\alpha,\penalty300 \beta,\penalty300 \gamma=1,\penalty300 2,\penalty300 3\), so haben die vier Grössen \(b_\alpha\), \(b\), \(b_\gamma\), \(b_\beta\) dasselbe Doppelverhältniss wie \(b\), \(b_\alpha\), \(b_\beta\), \(b_\gamma\). Mithin giebt es eine Transformation von \(R\) in \(R_1\), welche die Wurzeln \(a\), \(a_\alpha\), \(a_\beta\), \(a_\gamma\) in \(b_\alpha\), \(b\), \(b_\gamma\), \(b_\beta\) überführt. Ist diese \(\sqrt{f(x,y,c_\alpha)}=0\), so bestehen die 16 Relationen\FA{q-F37-1-21}
\[f(a,b,c)=f(a,b_\alpha,c_\alpha)=f(a_\alpha,b,c_\alpha)=f(a_\alpha,b_\alpha,c)=f(a_\alpha,b_\beta,c_\gamma)=0.\tag{21.}\]
Betrachtet man \(f(x,\penalty300 y,\penalty300 z)\) als Function von \(x\) oder \(z\), so verschwindet ihre Determinante für \(y=b_\varkappa\). Mithin ist \(f(x,\penalty300 b_\varkappa,\penalty300 z)\) das Quadrat einer bilinearen Function von \(x\) und \(z\), und, wie die Gleichungen \Go{de-q-F37-1-21}{(21.)} zeigen, wird \(R(x)\) durch jede der vier Substitutionen \(\sqrt{f(x,b_\varkappa,z)}=0\) in \(R_2(z)\) transformirt. Endlich \NFolio{F37}{132}sind \(\sqrt{f(a_\varkappa,y,z)}=0\) die vier Substitutionen, welche \(R_1(y)\) in \(R_2(z)\) überführen.

Sei \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\delta_1\) die Lösung der linearen Gleichungen \Go{de-q-F37-1-9}{(9.)}, falls man in denselben \(c\) durch \(c_1\) ersetzt. Multiplicirt man dann jene Gleichungen der Reihe nach mit \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\delta_1\) und addirt sie, so erhält man
\[(A\alpha+B\beta+A'\gamma+B'\delta)\alpha_1+\cdots=c(\beta\gamma_1+\beta_1\gamma-\alpha\delta_1-\alpha_1\delta).\]
Da die linke Seite ungeändert bleibt, wenn man \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) mit \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\delta_1\) vertauscht, und da \(c\) von \(c_1\) verschieden ist, so folgt daraus
\[\beta\gamma_1+\gamma\beta_1-\alpha\delta_1-\delta\alpha_1=0.\tag{22.}\]
Ist also\FA{q-F37-1-23}
\[f(x,y,c_\varkappa)=2(f_\varkappa(x,y))^2,\quad f_\varkappa(x,y)=\alpha_\varkappa-\beta_\varkappa x-\gamma_\varkappa y+\delta_\varkappa xy,\tag{23.}\]
so verschwindet die simultane Invariante von je zwei der bilinearen Formen \(f_\varkappa(x,y)\), und nach \Go{de-q-F37-1-11}{(11.)} ist die Determinante von \(f_\varkappa(x,y)\)\FA{q-F37-1-24}
\[\alpha_\varkappa\delta_\varkappa-\beta_\varkappa\gamma_\varkappa=-\frac{1}{4}R'_2(c_\varkappa)\tag{24.}\]
von Null verschieden. Daraus folgt, dass die vier Formen \(f_\varkappa\) linear unabhängig sind, während zwischen ihren Quadraten die Relation
\[\sideset{}{_0^3}\sum\limits_{\varkappa}\frac{f_\varkappa(x,y)^2}{R'_2(c_\varkappa)}=0\tag{25.}\]
besteht.

\Head{\SecMark{F37-s2}{§ 2. Die Gleichheit der Invarianten von R und R1}§ 2. Die Gleichheit der Invarianten von \(R\) und \(R_1\).}
Der zweite Beweis, den ich jetzt für die Uebereinstimmung der Invarianten von \(R\) und \(R_1\) entwickeln will, erfordert nur rationale Operationen. Unterwirft man in der biquadratischen Function \(F(x,y)\) nur die Variable \(x\) einer unimodularen Substitution, so bleiben die simultanen Invarianten der drei quadratischen Formen\FA{q-F37-2-1}
\[X_0=Ax^2+2Bx+C,\quad X_1=A'x^2+2B'x+C',\quad X_2=A''x^2+2B''x+C''\tag{1.}\]
ungeändert. Ich bezeichne sie mit
\[q_{00}=B^2-AC,\quad 2q_{01}=2q_{10}=2BB'-AC'-CA',\quad \text{u. s. w.}\tag{2.}\]
und\FA{q-F37-2-3}
\[2t=\begin{vmatrix} A & B & C \\ A' & B' & C' \\ A'' & B'' & C'' \end{vmatrix}.\tag{3.}\] \NFolio{F37}{133}Transformirt man dagegen nur \(y\), so bleiben die simultanen Invarianten der drei Formen\FA{q-F37-2-4}
\[Y_0 = Ay^2+2A'y+A'', \quad Y_1 = By^2+2B'y+B'', \quad Y_2 = Cy^2+2C'y+C'' \tag{4.}\]
ungeändert, nämlich
\[p_{00} = A'^2-AA'', \quad 2p_{01} = 2p_{10} = 2A'B'-AB''-BA'', \quad \text{u. s. w.} \tag{5.}\]
und \(t\). Alle simultanen Invarianten der Formen \Go{de-q-F37-2-1}{(1.)}, welche, wie z. B. \(t\), zugleich simultane Invarianten der Formen \Go{de-q-F37-2-4}{(4.)} sind, sind daher Invarianten von \(F(x, y)\) und bleiben bei jeder Transformation \Go{de-q-F37-1-2}{(2.)} \Go{de-F37-s1}{§ 1} ungeändert. Um solche Ausdrücke zu erhalten, betrachte ich das Product der beiden Determinanten
\[\begin{vmatrix} -\frac{1}{2}tC''-\lambda[A] & tB''-\lambda[B] & -\frac{1}{2}tA''-\lambda[C] \\ tC'-\lambda[A'] & -2tB'-\lambda[B'] & tA'-\lambda[C'] \\ -\frac{1}{2}tC-\lambda[A''] & tB-\lambda[B''] & -\frac{1}{2}tA-\lambda[C''] \end{vmatrix} \begin{vmatrix} A & B & C \\ A' & B' & C' \\ A'' & B'' & C'' \end{vmatrix},\]
wo die Unterdeterminanten der Determinante \Go{de-q-F37-2-3}{(3.)} in derselben Weise wie in \Go{de-F37-s1}{§ 1} bezeichnet sind. Indem man einmal Zeilen mit Zeilen, das andere Mal Colonnen mit Colonnen zusammensetzt, erhält man nach Aufhebung des Factors \(2t^3\)\FA{q-F37-2-6}
\[\begin{vmatrix} p_{00} & p_{01} & p_{02}-2\lambda \\ p_{10} & p_{11}+\lambda & p_{12} \\ p_{20}-2\lambda & p_{21} & p_{22} \end{vmatrix} = \begin{vmatrix} q_{00} & q_{01} & q_{02}-2\lambda \\ q_{10} & q_{11}+\lambda & q_{12} \\ q_{20}-2\lambda & q_{21} & q_{22} \end{vmatrix}. \tag{6.}\]
Die Coefficienten der verschiedenen Potenzen von \(\lambda\) in dieser Function sind folglich Invarianten von \(F(x, y)\). Für die constanten Glieder ist dies evident. Denn setzt man in der obigen Entwicklung \(\lambda = 0\), so zeigt sie, dass\FA{q-F37-2-7}
\[-t^2 = |p_{\alpha\beta}| = |q_{\alpha\beta}| \qquad (\alpha, \beta = 0, 1, 2) \tag{7.}\]
ist. Bezeichnet man ferner den Coefficienten von \(\lambda^2\) mit \(-12s\), so ist\FA{q-F37-2-8}
\[3s = p_{11}-p_{02} = q_{11}-q_{02} \tag{8.}\]
oder\FA{q-F37-2-9}
\[6s = AC''+CA''-2BB''-2A'C'+2B'^2. \tag{9.}\]

Sind \(u_0\), \(u_1\), \(u_2\) Variabeln, so ist
\[(A'u_0+B'u_1+C'u_2)^2-(Au_0+Bu_1+Cu_2)(A''u_0+B''u_1+C''u_2) = \sum p_{\alpha\beta}u_\alpha u_\beta\]
und mithin
\[\begin{aligned} R(x) &= (A'x^2+2B'x+C')^2-(Ax^2+2Bx+C)(A''x^2+2B''x+C'') \\ &= p_{00}x^4+4p_{01}x^3+2(2p_{11}+p_{02})x^2+4p_{12}x+p_{22}. \end{aligned}\] \NFolio{F37}{134}Nun ist aber
\[2p_{11}+p_{02} = 3(p_{02}+2s) = 3(p_{11}-s).\]
Sind also \(g_2\) und \(g_3\) die Invarianten von \(R(x)\), so ist nach \Go{de-q-F37-5-2}{(2.)}, \Go{de-F37-s5}{§ 5}\FA{q-F37-2-10}
\[-4\lambda^3+g_2\lambda+g_3 = \begin{vmatrix} p_{00} & p_{01} & p_{02}-2(\lambda-s) \\ p_{10} & p_{11}+(\lambda-s) & p_{12} \\ p_{20}-2(\lambda-s) & p_{21} & p_{22} \end{vmatrix}. \tag{10.}\]
Aus den Gleichungen \Go{de-q-F37-2-6}{(6.)} und \Go{de-q-F37-2-8}{(8.)} folgt daher, dass \(g_2\) und \(g_3\) auch die Invarianten von \(R_1(y)\) sind. Zugleich erhält man für diese Grössen die Darstellungen
\[g_3 = \begin{vmatrix} p_{00} & p_{01} & p_{02}+2s \\ p_{10} & p_{11}-s & p_{12} \\ p_{20}+2s & p_{21} & p_{22} \end{vmatrix} \tag{11.}\]
und
\[g_2 = 12s^2+(p_{00}p_{22}-p_{02}^2)+4(p_{11}p_{02}-p_{01}p_{12}), \tag{12.}\]
und mithin ist
\[u = g_2-3s^2 = p_{00}p_{22}+p_{11}^2+2p_{11}p_{02}-4p_{01}p_{12}. \tag{13.}\]
Indem man endlich in der Gleichung \Go{de-q-F37-2-10}{(10.)} \(\lambda = s\) setzt, findet man nach \Go{de-q-F37-2-7}{(7.)} die Relation
\[t^2 = 4s^3-g_2s-g_3. \tag{14.}\]
Dass die hier mit \(s\) und \(t\) bezeichneten Invarianten dieselben Werthe haben wie in \Go{de-F37-s1}{§ 1}, kann man auf folgende Weise einsehen. Nach Gleichung \Go{de-q-F37-1-16}{(16.)} \Go{de-F37-s1}{§ 1} ist\FA{q-F37-2-15}
\[G(x, y) = F_1F_2-FF_{12} = \frac{1}{16}\left(\frac{\partial^2 F}{\partial x\partial y_1}\frac{\partial^2 F}{\partial x_1\partial y}-\frac{\partial^2 F}{\partial x\partial y}\frac{\partial^2 F}{\partial x_1\partial y_1}\right), \tag{15.}\]
und mithin
\[\left\{\begin{aligned} -4G &= y^2\frac{\partial(X_0, X_1)}{\partial(x, x_1)}+y\frac{\partial(X_0, X_2)}{\partial(x, x_1)}+\frac{\partial(X_1, X_2)}{\partial(x, x_1)} \\ &= x^2\frac{\partial(Y_0, Y_1)}{\partial(y, y_1)}+x\frac{\partial(Y_0, Y_2)}{\partial(y, y_1)}+\frac{\partial(Y_1, Y_2)}{\partial(y, y_1)} \end{aligned}\right. \tag{16.}\]
oder\FA{q-F37-2-17}
\[G(x, y) = \begin{vmatrix} 0 & 1 & -x & x^2 \\ 1 & A & B & C \\ -y & A' & B' & C' \\ y^2 & A'' & B'' & C'' \end{vmatrix}. \tag{17.}\]

\NFolio{F37}{135}Setzt man \(R_2(z) = \varrho(z)\), so folgt aus den Gleichungen \Go{de-q-F37-1-4}{(4.)} und \Go{de-q-F37-1-15}{(15.)} \Go{de-F37-s1}{§ 1}
\[\begin{aligned} -f(x, y, z) = \left(\frac{\partial\varrho}{\partial A}-\frac{\partial\varrho}{\partial B}x+\frac{\partial\varrho}{\partial C}x^2\right)&-\left(\frac{\partial\varrho}{\partial A'}-\frac{\partial\varrho}{\partial B'}x+\frac{\partial\varrho}{\partial C'}x^2\right)y \\ &+\left(\frac{\partial\varrho}{\partial A''}-\frac{\partial\varrho}{\partial B''}x+\frac{\partial\varrho}{\partial C''}x^2\right)y^2. \end{aligned} \tag{18.}\]
Bezeichnet man den Ausdruck rechter Hand mit \(\delta\varrho\), so erhält man nach \Go{de-q-F37-1-5}{(5.)} und \Go{de-q-F37-1-16}{(16.)} \Go{de-F37-s1}{§ 1} durch Entwicklung nach Potenzen von \(z\)
\[F(x, y) = 6\delta s, \quad G(x, y) = -2\delta t, \quad H(x, y) = -\delta u. \tag{19.}\]
Da nun auch aus der Formel \Go{de-q-F37-2-3}{(3.)} durch den Process \(\delta\) die Gleichung \Go{de-q-F37-2-17}{(17.)} hervorgeht, so ist damit die Uebereinstimmung der beiden Definitionen von \(t\) bewiesen. Weil ferner \(2s = A\frac{\partial s}{\partial A}+B\frac{\partial s}{\partial B}+\cdots\) ist, so entstehen \(12s\), \(-6t\) und \(-4u\) aus \(F\), \(G\) und \(H\), indem man
\[1, \quad x, \quad x^2, \quad y, \quad xy, \quad x^2y, \quad y^2, \quad xy^2, \quad x^2y^2\]
durch
\[A, \quad -B, \quad C, \quad -A', \quad B', \quad -C', \quad A'', \quad -B'', \quad C''\]
ersetzt, und so erhält man die Formel \Go{de-q-F37-2-9}{(9.)}.

Auch die Covariante \(H\) lässt sich durch die quadratischen Functionen \Go{de-q-F37-2-1}{(1.)} und \Go{de-q-F37-2-4}{(4.)} ausdrücken. Es ist nämlich
\[\left\{\begin{aligned} &\qquad H(x, y)-3sF(x, y) = -\frac{1}{2}[(AY_2-2BY_1+CY_0)X_2 \\ &\qquad -2(A'Y_2-2B'Y_1+C'Y_0)X_1+(A''Y_2-2B''Y_1+C''Y_0)X_0] \\ &= (p_{00}x^2+2p_{01}x+p_{02})Y_2-2(p_{10}x^2+2p_{11}x+p_{12})Y_1+(p_{20}x^2+2p_{21}x+p_{22})Y_0 \\ &= (q_{00}y^2+2q_{01}y+q_{02})X_2-2(q_{10}y^2+2q_{11}y+q_{12})X_1+(q_{20}y^2+2q_{21}y+q_{22})X_0. \end{aligned}\right. \tag{20.}\]

\Head{\SecMark{F37-s3}{§ 3. Beziehungen zwischen R, R1 und R2}§ 3. Beziehungen zwischen \(R\), \(R_1\) und \(R_2\).}
Die Uebereinstimmung der Invarianten \(g_2\) und \(g_3\) ist nicht die einzige Beziehung, die zwischen den beiden Determinanten \(R(x)\) und \(R_1(y)\) einer biquadratischen Function \(F(x, y)\) besteht. Verschwindet nämlich \(R_1\) identisch, so ist \(g_2 = g_3 = 0\), und daraus allein folgt nur, dass \(R\) einen dreifachen Linearfactor hat. Es besteht aber der Satz:

I. \emph{Ist \(R_1(y) = 0\), so ist \(R(x)\) die vierte Potenz einer linearen Function.}

Denn ist \(R_1 = 0\), so ist \(F(x, y)\) als Function von \(x\) ein Quadrat. Nach einem bekannten Satze ist daher \(F(x, y)\) entweder das Quadrat einer bilinearen Function und folglich \(R = 0\), oder es ist \(F = f(x)^2g(y)\), wo \(f(x)\) eine lineare und \(g(y)\) eine quadratische Function ist, und folglich \(R = kf(x)^4\).

\NFolio{F37}{136}Es wird sich zeigen, dass weitere Beziehungen zwischen \(R\) und \(R_1\) nicht existiren. Die Aufgabe, eine biquadratische Function zu bestimmen, deren Determinanten zwei beliebig gegebene Functionen vierten Grades mit gleichen Invarianten sind, ist nur in dem einen Falle nicht lösbar, wo die eine der beiden Functionen Null ist, die andere nur einen dreifachen Linearfactor hat. Dagegen besteht zwischen den drei Functionen \(R(x)\), \(R_1(y)\), \(R_2(z)\) noch eine weitere Abhängigkeit, nämlich:

II. \emph{Sind die Determinanten einer triquadratischen Function \(f(x,\penalty300  y,\penalty300  z)\) in Bezug auf \(x\), \(y\), \(z\) gleich \(R_1(y)R_2(z)\), \(R_2(z)R(x)\) und \(R(x)R_1(y)\), und ist eine der drei Functionen vierten Grades \(R\), \(R_1\), \(R_2\) ein Quadrat, so ist immer noch eine andere unter ihnen ein Quadrat.}

Ist \(R_1 = 0\), so ergiebt sich leicht wie oben, dass \(RR_2\) entweder Null oder eine vierte Potenz ist. Sei also \(R_1\) nicht Null, aber ein Quadrat, und sei \(R\) kein Quadrat. Dann muss \(R_2\) ein Quadrat sein: Betrachtet man \(x\) als constant (oder adjungirt man die irrationale Function \(\sqrt{R}\)), so ist die Determinante von \(f\) in Bezug auf \(z\) ein Quadrat, und folglich lässt sich \(f\) in zwei Factoren zerlegen, die ganze lineare Functionen von \(z\) und rationale Functionen von \(y\) sind. Nach einem bekannten Satze lässt sich diese Zerlegung immer so ausführen, dass die Factoren ganze Functionen von \(y\) sind. Sind beide Factoren lineare Functionen von \(y\), so ist auch die Determinante von \(f\) in Bezug auf \(y\), also auch \(R_2\) ein Quadrat. Im anderen Falle enthält der eine Factor die Variable \(y\) nicht, hat also die Form \(P+Q\sqrt{R}\), wo \(P\) und \(Q\) lineare Functionen von \(z\) und rationale Functionen von \(x\) sind. Als Functionen von \(z\) können \(P\) und \(Q\) keinen linearen Factor gemeinsam haben, d. h. es kann nicht \(P\) gleich \(Q\) oder \(P = 0\) oder \(Q = 0\) sein. Denn sonst liesse sich \(f\) als Product zweier linearen Functionen von \(z\) darstellen, die von \(\sqrt{R}\) frei wären. Man könnte es also wieder so einrichten, dass beide auch in Bezug auf \(x\) ganze Functionen wären, und dann wäre die Determinante von \(f\) in Bezug auf \(z\), die Function \(RR_1\), das Quadrat einer ganzen Function von \(x\) und \(y\), demnach wäre \(R\) ein Quadrat. Daher ist \(f\) als Function von \(z\) durch die quadratische Function \(P^2-Q^2R\) von \(z\) theilbar, lässt sich also in zwei Factoren \(f = \psi(x,\penalty300  z)\chi(x,\penalty300  y)\) zerlegen, die ganze Functionen von \(x\), \(y\), \(z\) sind. Sind beide in Bezug auf \(x\) vom ersten Grade, so ist die Determinante von \(f\) in Bezug auf \(x\), die Function \(R_1R_2\) ein Quadrat, und mithin ist \(R_2\) ein Quadrat. Enthält der eine Factor, z. B. \(\chi(x, y)\), die \NFolio{F37}{137}Variable \(x\) nicht, so ist die Determinante von \(f\) in Bezug auf \(y\), \(RR_2 = k\psi(x, z)^2\). In allen Fällen ist also \(R_2\) ein Quadrat.

Unter der Voraussetzung, dass \(R_1\), und folglich noch eine andere der drei Functionen, etwa \(R_2\), ein Quadrat ist, gilt nun der Satz:

III. \emph{Sind \(R_1(y)\) und \(R_2(z)\) Quadrate, so ist \(f(x,\penalty300  y,\penalty300  z)\) durch eine lineare Function von \(x\) allein theilbar.}

Beim Beweise beschränke ich mich auf die in \Go{de-F37-s1}{§ 1} definirte Function \(f\). Sind zunächst die Coefficienten von \(F(x, y)\) unbeschränkt veränderlich, so ist die Resultante der beiden Functionen \(f(x,\penalty300  y,\penalty300  z)\) und \(R(x)\) der Variabeln \(x\) gleich \(p^2 \underset{\varkappa}{\Pi}{}_0^3 f(a_\varkappa,\penalty300  y,\penalty300  z)\), wo \(p\) der Coefficient von \(x^4\) in \(R\) ist. Sind \(S_1(y)\) und \(S_2(z)\) die \emph{Hesse}schen Covarianten von \(R_1(y)\) und \(R_2(z)\) (\Go{de-F37-s5}{§ 5}), so geht durch die gebrochene lineare Substitution \(\sqrt{f(a_\varkappa, y, z)} = 0\) die Covariante \(S_1 : R_1\) in \(S_2 : R_2\) über, und mithin ist
\[R_1(y)S_2(z) - S_1(y)R_2(z) = kp\Pi\sqrt{f(a_\varkappa, y, z)},\]
wo \(k\) eine Constante, und als Quotient zweier Covarianten eine Invariante von \(f\) ist. Um dieselbe zu bestimmen, transformire man \(f\) durch die unimodulare Substitution \Go{de-q-F37-1-12}{(12.)} \Go{de-F37-s1}{§ 1} in eine andere Function \(f(x,\penalty300  y,\penalty300  z)\), für welche \(R_1(x) = R(x)\) ist. Dann wird die Substitution \(\sqrt{f(x, y, c)} = 0\) die identische, also nach \Go{de-q-F37-1-11}{(11.)} \Go{de-F37-s1}{§ 1} \(\sqrt{f(x, y, c)} = \sqrt{-\frac{1}{2}R'_2(c)}(x - y)\) und folglich, weil \(a_\varkappa = b_\varkappa\) ist, \(f(a_\varkappa,\penalty300  y,\penalty300  c) = -\frac{1}{2}R'_2(c)(y - b_\varkappa)^2\). Nach Gleichung \Go{de-q-F37-5-9}{(9.)} \Go{de-F37-s5}{§ 5} ist aber \(S_2(c) = (\frac{1}{4}R'_2(c))^2\). Setzt man also in der transformirten Gleichung \(z = c\), so erhält man \(k = \pm\frac{1}{4}\). Demnach ist\FA{q-F37-3-1}
\[R_1(y)S_2(z) - S_1(y)R_2(z) = \frac{1}{4}p\Pi\sqrt{f(a_\varkappa, y, z)}. \tag{1.}\]
Durch Vergleichung der Coefficienten von \(z^4\) ergiebt sich daraus\FA{q-F37-3-2}
\[sR_1(y) - S_1(y) = \frac{1}{4}p\Pi\sqrt{F(a_\varkappa, y)}. \tag{2.}\]
Sind nun \(R_1\) und \(R_2\) Quadrate, so ist \(S_1(y) = eR_1(y)\), wo \(e\) die Doppelwurzel der Gleichung \(4\lambda^3 - g_2\lambda - g_3 = 0\) ist, und ebenso \(S_2(z) = eR_2(z)\), wo \(e\) dieselbe Grösse ist. Nach Gleichung \Go{de-q-F37-3-1}{(1.)} verschwindet daher die Resultante der beiden Functionen \(f(x,\penalty300  y,\penalty300  z)\) und \(R(x)\). Folglich muss einer der Factoren, etwa \(f(a,\penalty300  y,\penalty300  z) = 0\), und mithin \(f(x,\penalty300  y,\penalty300  z)\) durch \(x - a\) theilbar sein. Dieser Satz lässt sich so umkehren:

IV. \emph{Ist \(F(x, y)\) durch eine lineare Function von \(x\) allein theilbar, so ist auch \(f(x,\penalty300  y,\penalty300  z)\) durch dieselbe theilbar, und es sind \(R_1(y)\) und \(R_2(z)\) Quadrate.}

Ist \(F\) durch \(x - n\) theilbar, so sind auch \(F_2\) und \(F_{22}\) durch \(x - n\) theilbar, \NFolio{F37}{138}und daher nach \Go{de-q-F37-1-16}{(16.)} \Go{de-F37-s1}{§ 1} auch \(f(x,\penalty300  y,\penalty300  z)\). Mithin zerfällt \(f\) in das Product zweier linearen Functionen von \(x\), und folglich ist die Determinante von \(f\) in Bezug auf \(x\), die Function \(R_1(y)R_2(z)\), ein Quadrat.

Damit die Functionen \(R\), \(R_1\) und \(R_2\) alle drei Quadrate seien, ist demnach erforderlich und ausreichend, dass \(F\) das Product aus einer linearen Function von \(x\), einer von \(y\) und einer bilinearen Function von \(x\) und \(y\) ist.

Ich knüpfe an diese Entwicklungen noch einige Bemerkungen über die Formel \Go{de-q-F37-3-1}{(1.)}. Nach derselben ist\FA{q-F37-3-3}
\[S(x)R_1(y) - R(x)S_1(y) = \frac{1}{4}\underset{\varkappa}{\Pi}\sqrt{f(x, y, c_\varkappa)}. \tag{3.}\]
Diese Covariante, die Quadratwurzel aus der Resultante von \(f(x,\penalty300  y,\penalty300  z)\) und \(R_2(z)\), lässt sich durch \(F\), \(G\), \(H\) nicht rational ausdrücken. Aber ihr Quadrat kann man entweder mittelst der Formel \Go{de-q-F37-3-3}{(3.)} selbst, oder bequemer mittelst der Formeln \Go{de-q-F37-9-13}{(13.)} \Go{de-F37-s9}{§ 9} als ganze Function vierten Grades von \(F\), \(G\), \(H\) darstellen. Mit Hülfe der Gleichungen \Go{de-q-F37-1-23}{(23.)} \Go{de-F37-s1}{§ 1} kann man weiter leicht zeigen, dass
\[\begin{vmatrix} F & F_1 & F_2 \\ G & G_1 & G_2 \\ H & H_1 & H_2 \end{vmatrix} = 2(SR_1 - RS_1) \tag{4.}\]
ist, oder in mehr symmetrischer Form
\[\begin{vmatrix} x_1y_1 & -x_1y & -xy_1 & xy \\ \frac{\partial^2 F}{\partial x \partial y} & \frac{\partial^2 F}{\partial x \partial y_1} & \frac{\partial^2 F}{\partial x_1 \partial y} & \frac{\partial^2 F}{\partial x_1 \partial y_1} \\ \frac{\partial^2 G}{\partial x \partial y} & \frac{\partial^2 G}{\partial x \partial y_1} & \frac{\partial^2 G}{\partial x_1 \partial y} & \frac{\partial^2 G}{\partial x_1 \partial y_1} \\ \frac{\partial^2 H}{\partial x \partial y} & \frac{\partial^2 H}{\partial x \partial y_1} & \frac{\partial^2 H}{\partial x_1 \partial y} & \frac{\partial^2 H}{\partial x_1 \partial y_1} \end{vmatrix} = 128(SR_1 - RS_1). \tag{5.}\]
Aus diesen Gleichungen ergiebt sich der Satz:

V. \emph{Sind die biquadratischen Formen \(F\), \(G\), \(H\) nicht von einander unabhängig, so besteht zwischen ihnen eine Gleichung von der Form}
\[Fn^2 + 2Gn + H = 0,\]
\emph{in der \(n\) eine Constante ist, und die Functionen \(R\) und \(R_1\) sind Quadrate.}

\Head{\SecMark{F37-s4}{§ 4. Ueber die Aequivalenz von R und R1}§ 4.}
\Head{Ueber die Aequivalenz von \(R\) und \(R_1\).}
Haben zwei Functionen vierten Grades gleiche Invarianten, so sind sie äquivalent, d. h. sie können durch unimodulare Substitutionen in einander \NFolio{F37}{139}transformirt werden, ausser wenn die eine ein Quadrat ist, die andere aber nicht, oder wenn die eine Null ist, die andere aber nicht. Aus dem Beweise des Satzes II \Go{de-F37-s3}{§ 3} ergiebt sich daher die Folgerung:

I. \emph{Von den drei Functionen vierten Grades \(R\), \(R_1\), \(R_2\) sind immer mindestens zwei äquivalent.}

Ist \(R_1\) von Null verschieden und ein Quadrat, \(R\) aber kein Quadrat, so ist
\[F(x, y) = f(x)g(x, y),\]
wo \(f(x)\) eine lineare Function ist und \(g(x, y)\) eine unzerlegbare ganze Function. Ist \(R_1 = 0\), \(R\) aber nicht, so ist
\[F(x, y) = f(x)^2g(y),\]
wo \(g(y)\) eine quadratische Function mit nicht verschwindender Determinante ist.

Aus den Entwicklungen des \Go{de-F37-s1}{§ 1} ergiebt sich nicht nur, dass die Coefficienten von \(R_2(z)\) Invarianten von \(F(x, y)\) sind, sondern auch, dass die Elementartheiler dieser charakteristischen Determinante invariant sind. Die beiden Fälle, in denen \(R\) und \(R_1\) nicht äquivalent sind, lassen sich nun in sehr einfacher Weise durch diese Elementartheiler charakterisiren. Ich werde nämlich den Satz herleiten:

II. \emph{Damit die beiden Determinanten einer biquadratischen Function \(F\) äquivalente Functionen vierten Grades seien, ist nothwendig und hinreichend, dass die charakteristische Determinante von \(F\) einen linearen Elementartheiler hat.}

Dem Beweise schicke ich drei Hülfssätze voraus.

1) Haben die Unterdeterminanten dritten Grades der Determinante \Go{de-q-F37-1-4}{(4.)} \Go{de-F37-s1}{§ 1} einen Linearfactor \(z - n\) gemeinsam, so ist nach Gleichung \Go{de-q-F37-1-15}{(15.)} \Go{de-F37-s1}{§ 1} \(f(x,\penalty300  y,\penalty300  n) = 0\). Ist umgekehrt \(f(x,\penalty300  y,\penalty300  z)\) durch \(z - n\) theilbar, ist also\FA{q-F37-4-1}
\[f(x, y, n) = Fn^2 + 2Gn + H = 0, \tag{1.}\]
so sind nach Satz IV \Go{de-F37-s3}{§ 3} \(R\) und \(R_1\) Quadrate, und mithin ist \(F\) das Product zweier bilinearen Functionen, und es muss auch immer, wenn dies der Fall ist, nach Satz III \Go{de-F37-s3}{§ 3} eine Gleichung von der Form \Go{de-q-F37-4-1}{(1.)} bestehen. Da \(f(x,\penalty300  y,\penalty300  z)\) durch \(z - n\) theilbar ist, so ist die Determinante von \(f\) in Bezug auf \(x\) und mithin auch \(R_2(z)\) durch \((z - n)^2\) theilbar, und folglich ist
\[\frac{1}{2}R'(z) = [B' + z] - [B' - z]\text{\Sic{f335}}\]
durch \(z - n\) theilbar. Betrachtet man \(f\) als biquadratische Function von \(x\) und \(y\), so sind alle ihre Coefficienten durch \(z - n\) theilbar. Der Coefficient \NFolio{F37}{140}von \(2xy\) ist \([B' + z] + [B' - z]\), die übrigen Coefficienten sind Unterdeterminanten dritten Grades von \(R_2(z)\). Demnach sind die Unterdeterminanten von \(R_2(z)\) sämmtlich durch \(z - n\) theilbar.

2) Haben die Unterdeterminanten dritten Grades von \(R_2(z)\) zwei verschiedene Linearfactoren gemeinsam, so ist \(R_2(z) = (z^2 - n^2)^2\), wo \(n\) von Null verschieden ist, und nach \Go{de-q-F37-4-1}{(1.)} ist \(Fn^2 \pm 2Gn + H = 0\), also \(G = 0\). Haben die Unterdeterminanten dritten Grades den Factor \((z - n)^2\) gemeinsam, die zweiten Grades aber den Factor \(z - n\) nicht gemeinsam, so muss nach einer bekannten Eigenschaft der Elementartheiler, wenn \(R_2(z)\) durch \((z - n)^\nu\) theilbar ist, \(\nu - 2 \geq 2\), also \(\nu = 4\) und folglich \(n = 0\) sein. Dann verschwindet \(f(x,\penalty300  y,\penalty300  z)\) für \(z = 0\) von der zweiten Ordnung, und mithin ist auch \(G = 0\). Da aber
\[G = F_1F_2 - FF_{12} = -\frac{1}{4}F^2\frac{\partial^2 \log F}{\partial x \partial y}\]
ist, so ist \(G = 0\) die nothwendige und hinreichende Bedingung dafür, dass \(F(x, y) = f(x)g(y)\) das Product zweier quadratischen Functionen von je einer Variabeln ist. Hat also umgekehrt \(F\) diese Form, so ist zunächst \(G = 0\), und da \(R\) und \(R_1\) Quadrate sind, so giebt es eine Constante \(n\), für welche\FA{q-F37-4-2}
\[f(x, y, n) = Fn^2 + H = 0, \quad G = 0 \tag{2.}\]
ist. Daher ist \(f(x,\penalty300  y,\penalty300  z) = F(x,\penalty300  y)(z^2 - n^2)\), gleichgültig ob \(n = 0\) ist oder nicht. Da die Determinante von \(f\) in Bezug auf \(y\) gleich \(R(x)R_2(z)\) ist, so ist folglich \(R_2(z) = (z^2 - n^2)^2\). Mithin ist \(f(x,\penalty300  y,\penalty300  z)\) und \(R'_2(z)\) durch \(z^2 - n^2\) theilbar, und daraus ergiebt sich wie oben, dass die Unterdeterminanten dritten Grades von \(R_2(z)\) alle durch \(z^2 - n^2\) theilbar sind.

3) Haben die Unterdeterminanten zweiten Grades von \(R_2(z)\) einen Divisor \(z - n\) gemeinsam, so haben die dritten Grades den Divisor \((z - n)^2\) gemeinsam, und es ist \(R_2(z) = (z - n)^3(z + 3n)\) und folglich\FA{q-F37-4-3}
\[s = n^2, \quad t = 2n^3. \tag{3.}\]
Für \(z = n\) verschwindet \(f(x,\penalty300  y,\penalty300  z)\) von der zweiten Ordnung, und mithin ist \(f(x,\penalty300  y,\penalty300  z) = F(x,\penalty300  y)(z - n)^2\) und\FA{q-F37-4-4}
\[Fn + G = 0, \quad Gn + H = 0. \tag{4.}\]
Da in der symmetrischen Determinante \(R_2(n)\) alle Unterdeterminanten zweiten Grades verschwinden, so lassen sich vier Grössen \(p\), \(p'\), \(p''\), \(p'''\) so bestimmen, dass\FA{q-F37-4-5}
\[R_2(n) = |p^{(\mu)}p^{(\nu)}| \qquad (\mu, \nu = 0, 1, 2, 3) \tag{5.}\] \NFolio{F37}{141}wird. Vergleicht man diese Determinante mit \Go{de-q-F37-1-4}{(4.)} \Go{de-F37-s1}{§ 1} für \(z=n\), so erhält man \(B'+n=pp'''\), \(B'-n=p'p''\) und mithin
\[2n = pp'''-p'p'' \tag{6.}\]
und \(2B'=pp'''+p'p''\), ferner \(A=pp\), \(B=pp'\), u. s. w. und demnach
\[F(x, y) = (pxy+p'x+p''y+p''')^2. \tag{7.}\]
Ist umgekehrt \(F\) ein Quadrat und \(2n\) die Determinante der bilinearen Form \(\sqrt{F}\), so wird \(R_2(n)\) die Determinante \Go{de-q-F37-4-5}{(5.)}, in welcher alle Unterdeterminanten zweiten Grades verschwinden. Ist \(n\) von Null verschieden, so ist \(\sqrt{F}\) unzerlegbar; ist \(n=0\) (also \(G=0\)), so zerfällt diese Form in das Product zweier linearen Formen von je einer Variabeln.

Nach diesen Vorbereitungen wende ich mich nun zum Beweise des Satzes II. Seien \(R\) und \(R_1\) nicht äquivalent, und sei \emph{zuerst} \(R_1\) von Null verschieden und ein Quadrat, \(R\) aber kein Quadrat. Nach Satz II \Go{de-F37-s3}{§ 3} muss dann \(R_2\) ein Quadrat sein, \(R_2=(z^2-3s)^2\), und nach 1) haben die Unterdeterminanten dritten Grades von \(R_2\) keinen Divisor gemeinsam. Daher besteht \(R_2\) aus zwei Elementartheilern zweiten Grades oder einem vierten Grades, je nachdem \(s\) von Null verschieden ist oder nicht. Ist \emph{zweitens} \(R_1=0\), \(R\) aber nicht, so haben nach 3) die Unterdeterminanten zweiten Grades von \(R_2\) keinen Divisor gemeinsam, und da \(F=f(x)^2g(y)\) ist, so tritt der Fall 2) ein. Weil ferner \(0=RR_1=G^2-FH\) ist, so ist nach \Go{de-q-F37-4-2}{(2.)} \(n=0\). Mithin ist \(R_2=z^4\), und die Unterdeterminanten dritten Grades von \(R_2\) haben den Factor \(z^2\) gemeinsam, und folglich besteht \(R_2\) aus zwei Elementartheilern zweiten Grades. Sind also \(R\) und \(R_1\) nicht äquivalent, so hat \(R_2\) keinen linearen Elementartheiler.

Hat umgekehrt \(R_2\) keinen linearen Elementartheiler, so ist \(R_2\) ein Quadrat, und entweder haben die Unterdeterminanten dritten Grades von \(R_2\) keinen Divisor gemeinsam, oder sie haben den gemeinsamen Divisor \(z^2\), und die Unterdeterminanten zweiten Grades sind theilerfremd. Im ersten Falle können nach 1) die Functionen \(R\) und \(R_1\) nicht beide Quadrate sein, muss aber nach Satz II \Go{de-F37-s3}{§ 3} eine von ihnen ein solches sein, weil \(R_2\) ein Quadrat ist. Im zweiten Falle können nach 3) die Functionen \(R\) und \(R_1\) nicht beide Null sein, muss aber eine von ihnen verschwinden, weil nach 2) \(G=0\) \(H=0\) und mithin auch \(RR_1=G^2-FH=0\) ist.

Dass die in Satz II. angegebene Bedingung hinreichend ist, kann man auch leicht direct erkennen mit Hülfe eines Satzes, den Herr \emph{Stickelberger} \NFolio{F37}{142}\emph{} in seiner Arbeit \emph{Ueber reelle orthogonale Substitutionen} (Programm der polyt. Schule, Zürich 1877) \Go{de-F37-s7}{§ 7} abgeleitet hat:

\emph{Sind \(f\) und \(g\) zwei quadratische Formen der \(n\) Variabeln \(x_1, \ldots x_n\), und ist \(s=c\) ein Werth, für welchen die Determinante der Formenschaar \(f-sg\) verschwindet, so hat, falls für keine\Sic{f336} Lösung der \(n\) linearen Gleichungen}
\[\frac{\partial(f-cg)}{\partial x_\lambda} = 0 \qquad (\lambda=1, 2, \ldots n)\]
\emph{die Formen \(f\) und \(g\) beide verschwinden, die Determinante von \(f-sg\) keinen für \(s=c\) verschwindenden linearen Elementartheiler. Wenn aber auch nur für eine Lösung jener Gleichungen \(f\) und \(g\) nicht beide verschwinden, so hat jene Determinante mindestens einen linearen Elementartheiler \(s-c\).}

Da aus jenen linearen Gleichungen folgt, dass \(f-cg=0\) ist, so genügt es, dass nur noch eine von \(f-cg\) verschiedene Form der Schaar \(f-sg\) für die angegebenen Werthe verschwindet, damit \(f\) und \(g\) beide Null sind. Diesem Satze zufolge kann \(\alpha\delta-\beta\gamma\) nur dann für alle Lösungen der Gleichungen \Go{de-q-F37-1-9}{(9.)} \Go{de-F37-s1}{§ 1} verschwinden, wenn \(R_2(z)\) keinen linearen Elementartheiler \(z-c\) hat. Hat sie aber einen solchen, so kann man immer eine Lösung dieser Gleichungen finden, für welche \(\alpha\delta-\beta\gamma\) von Null verschieden ist, und dann wird durch die unimodulare Substitution \Go{de-q-F37-1-12}{(12.)} \Go{de-F37-s1}{§ 1} die Function \(R\) in \(R_1\) und die Form \(F(x, y)\) in eine symmetrische transformirt.

\Head{\SecMark{F37-s5}{§ 5. Ueber die Formen vierten Grades}§ 5.}
\Head{Ueber die Formen vierten Grades.}
Da sich die folgende Untersuchung wesentlich auf die Theorie der ganzen Functionen vierten Grades stützt, so will ich hier die wichtigsten Eigenschaften derselben kurz zusammenstellen. Die Bezeichnungen, die ich gebrauche, sind die, welche Herr \emph{Weierstrass} in seiner Darstellung der Theorie der elliptischen Functionen eingeführt hat, die Methoden, deren ich mich bediene, einerseits die, welche Herr \emph{Darboux} in seiner Arbeit \emph{Sur la résolution de l'équation du quatrième degré} (Journ. de \emph{Liouville} sér. II, tom. 18, an. 1873) angewendet hat, und welche auch ich in \Go{de-F37-s1}{§ 1} benutzt habe, andererseits die, welche Herr \emph{Klein} in seiner Arbeit \emph{Ueber binäre Formen mit linearen Transformationen in sich selbst} (Math. Ann. Bd. 9) entwickelt hat.

\RunIn{1) Invarianten und Covarianten.} Damit eine Function vierten Grades
\[R(x) = Ax^4+4Bx^3+6Cx^2+4Dx+E = A(x-a)(x-a_1)(x-a_2)(x-a_3) \tag{1.}\] \NFolio{F37}{143}einer andern äquivalent sei, ist nothwendig und hinreichend, dass ihre \emph{charakteristische Determinante}\FA{q-F37-5-2}
\[\varphi(\lambda) = -\begin{vmatrix} A & B & C-2\lambda \\ B & C+\lambda & D \\ C-2\lambda & D & E \end{vmatrix} = 4\lambda^3-g_2\lambda-g_3 = 4(\lambda-e_1)(\lambda-e_2)(\lambda-e_3) \tag{2.}\]
mit der entsprechenden Determinante der andern in den Elementartheilern übereinstimmt. Zwischen den Wurzeln der charakteristischen Gleichung \(\varphi(\lambda)=0\) besteht die Relation
\[e_1+e_2+e_3 = 0. \tag{3.}\]
Ist
\[k = (e_2-e_3)(e_3-e_1)(e_1-e_2), \tag{4.}\]
so ist die Discriminante von \(R(x)\) und von \(\varphi(\lambda)\)
\[g_6 = g_2^3-27g_3^2 = 16k^2 = A^2\Pi Q(a_\varkappa), \tag{5.}\]
wo \(4Q(x)=R'(x)\) ist. Zwischen den Covarianten
\[S(x) = \frac{1}{16}R'(x)^2-\frac{1}{12}R(x)R''(x) = \frac{1}{144}\left(\left(\frac{\partial^2 R}{\partial x\partial x_1}\right)^2-\frac{\partial^2 R}{\partial x^2}\frac{\partial^2 R}{\partial x_1^2}\right) \tag{6.}\]
und\FA{q-F37-5-7}
\[T(x) = \frac{1}{2}(R(x)S'(x)-S(x)R'(x)) = -\frac{1}{8}\frac{\partial(R, S)}{\partial(x, x_1)} \tag{7.}\]
besteht die Relation\FA{q-F37-5-8}
\[T^2 = 4S^3-g_2SR^2-g_3R^3. \tag{8.}\]
Für jede Wurzel der Gleichung \(R=0\) ist\FA{q-F37-5-9}
\[S(a_\varkappa) = Q(a_\varkappa)^2, \quad T(a_\varkappa) = -2Q(a_\varkappa)^3 \qquad (\varkappa=0, 1, 2, 3). \tag{9.}\]
Die drei (irrationalen) quadratischen Covarianten von \(R\) definire ich durch die Gleichung\FA{q-F37-5-10}
\[S(x)-e_\alpha R(x) = Q_\alpha(x)^2 \qquad (\alpha=1, 2, 3) \tag{10.}\]
und, indem ich eine Wurzel \(a\) der Gleichung \(R=0\) bevorzuge, durch die Bedingung \(Q_\alpha(a)=Q(a)\). Dann ist
\[\frac{4Q_\alpha(x)}{R(x)} = \frac{1}{x-a}+\frac{1}{x-a_\alpha}-\frac{1}{x-a_\beta}-\frac{1}{x-a_\gamma} \tag{11.}\]
und folglich\FA{q-F37-5-12}
\[Q_\alpha(a) = Q(a), \quad Q_\alpha(a_\alpha) = Q(a_\alpha), \quad Q_\alpha(a_\beta) = -Q(a_\beta) \tag{12.}\]
und
\[\frac{1}{12}R''(x)+e_\alpha = A\left(x-\frac{a+a_\alpha}{2}\right)\left(x-\frac{a_\beta+a_\gamma}{2}\right), \tag{13.}\] \NFolio{F37}{144}also\FA{q-F37-5-14}
\[e_\alpha-e_\beta = \frac{1}{4}A(a_\alpha-a_\beta)(a_\gamma-a), \quad e_\alpha = \frac{1}{12}A((a+a_\alpha)(a_\beta+a_\gamma)-2aa_\alpha-2a_\beta a_\gamma). \tag{14.}\]
Die Determinante von \(Q_\alpha(x)\) ist\FA{q-F37-5-15}
\[\frac{1}{m_\alpha} = (e_\alpha-e_\beta)(e_\alpha-e_\gamma) = 3e_\alpha^2-\frac{1}{4}g_2 = \frac{1}{4}\varphi'(e_\alpha) = -\frac{Q(a)Q(a_\alpha)}{(a-a_\alpha)^2} = -\frac{Q(a_\beta)Q(a_\gamma)}{(a_\beta-a_\gamma)^2}, \tag{15.}\]
die simultane Invariante von \(Q_\alpha(x)\) und \(Q_\beta(x)\) ist Null. Sind also \(q_\alpha\) und \(q'_\alpha\) Constanten, so ist die Determinante von \(\sum m_\alpha q_\alpha Q_\alpha(x)\) und die simultane Invariante von \(\sum m_\alpha q_\alpha Q_\alpha(x)\) und \(\sum m_\alpha q'_\alpha Q_\alpha(x)\) gleich\FA{q-F37-5-16}
\[\sum m_\alpha q_\alpha^2 \quad \text{und} \quad \sum m_\alpha q_\alpha q'_\alpha. \tag{16.}\]
Ist \(Q_\alpha(x, y)\) die Polare von \(Q_\alpha(x)\), so ist
\[m_\alpha(Q_\alpha(x, y)^2-Q_\alpha(x)Q_\alpha(y)) = (x-y)^2, \tag{17.}\]
und die quadratische Polare der Function vierten Grades \(Q_\alpha(x)Q_\beta(x)\) ist\FA{q-F37-5-18}
\[Q_\alpha(x, y)Q_\beta(x, y) = \frac{1}{2}(Q_\alpha(x)Q_\beta(y)+Q_\alpha(y)Q_\beta(x)). \tag{18.}\]
Daher folgt aus \Go{de-q-F37-5-10}{(10.)} durch Polarenbildung\FA{q-F37-5-19}
\[\left\{\begin{aligned} S(x, y)-e_\alpha R(x, y)+\phantom{2}(e_\alpha^2-\frac{1}{12}g_2)(x-y)^2 &= Q_\alpha(x, y)^2, \\ S(x, y)-e_\alpha R(x, y)-2(e_\alpha^2-\frac{1}{12}g_2)(x-y)^2 &= Q_\alpha(x)Q_\alpha(y), \end{aligned}\right. \tag{19.}\]
wo \(R(x, y)\) und \(S(x, y)\) die quadratischen Polaren von \(R(x)\) und \(S(x)\) sind, und mithin\FA{q-F37-5-20}
\[\sum m_\alpha Q_\alpha(x)Q_\alpha(y) = -2(x-y)^2, \tag{20.}\]
\[\FA{q-F37-5-21}\mathopen{}\sum m_\alpha e_\alpha Q_\alpha(x)Q_\alpha(y) = -R(x, y), \tag{21.}\]
\[\FA{q-F37-5-22}\mathopen{}\sum Q_\alpha(x)Q_\alpha(y) = 3S(x, y)-\frac{1}{2}g_2(x-y)^2 \tag{22.}\]
und\FA{q-F37-5-23}
\[m_\alpha Q_\alpha(x)Q_\alpha(y)-m_\beta Q_\beta(x)Q_\beta(y)-m_\gamma Q_\gamma(x)Q_\gamma(y) = 2m_\alpha Q_\alpha(x, y)^2. \tag{23.}\]
Ist \(Q_\alpha(x)=A_\alpha x^2+2B_\alpha x+C_\alpha\), so ist die simultane Invariante von \(Q_1\), \(Q_2\) und \(Q_3\) gleich\FA{q-F37-5-24}
\[|A_\alpha, \quad B_\alpha, \quad C_\alpha| = -2k \qquad (\alpha=1, 2, 3). \tag{24.}\]
Die Functionaldeterminante von \(Q_\alpha\) und \(Q_\beta\) ist\FA{q-F37-5-25}
\[\frac{\partial(Q_\alpha, Q_\beta)}{\partial(x, x_1)} = -4(e_\alpha-e_\beta)Q_\gamma. \tag{25.}\]
Da nun
\[Q_\alpha+Q_\beta = \frac{1}{2}A(a-a_\gamma)(x-a_\alpha)(x-a_\beta), \quad Q_\alpha-Q_\beta = \frac{1}{2}A(a_\alpha-a_\beta)(x-a)(x-a_\gamma) \tag{26.}\]
ist, so ist auch
\[Q_\gamma(x) = \frac{1}{8}A\frac{\partial((x-ax_1)(x-a_\gamma x_1), (x-a_\alpha x_1)(x-a_\beta x_1))}{\partial(x, x_1)}. \tag{27.}\] \NFolio{F37}{145}Weitere Darstellungen dieser Functionen enthalten die Formeln
\[\left\{\begin{aligned} Q+Q_\alpha &= A(x-a_\beta)(x-a_\gamma)\left(x-\frac{a+a_\alpha}{2}\right),\\ Q-Q_\alpha &= A(x-a)(x-a_\alpha)\left(x-\frac{a_\beta+a_\gamma}{2}\right) \end{aligned}\right.\tag{28.}\]
und
\[m_\alpha Q_\alpha(x)=\frac{(x-a_\beta)^2}{Q(a_\beta)}+\frac{(x-a_\gamma)^2}{Q(a_\gamma)}=-\frac{(x-a)^2}{Q(a)}-\frac{(x-a_\alpha)^2}{Q(a_\alpha)}.\tag{29.}\]

\RunIn{2) Transformation von \(R\) in sich selbst.} Da
\[Q_\alpha(x, y)=\frac{1}{4}A\begin{vmatrix} xy & x+y & 1\\ aa_\alpha & a+a_\alpha & 1\\ a_\beta a_\gamma & a_\beta+a_\gamma & 1 \end{vmatrix},\tag{30.}\]
also
\[Q_\alpha(a, a_\alpha)=0,\quad Q_\alpha(a_\beta, a_\gamma)=0\tag{31.}\]
ist, so wird \(R\) durch die unimodulare Substitution \(Q_\alpha(x, y)=0\) in sich selbst transformirt, und zwar gehen die Wurzeln \(a\), \(a_\alpha\), \(a_\beta\), \(a_\gamma\) in \(a_\alpha\), \(a\), \(a_\gamma\), \(a_\beta\) und die Covarianten \(Q_\alpha(x)\), \(Q_\beta(x)\), \(Q_\gamma(x)\) in \(Q_\alpha(y)\), \(-Q_\beta(y)\), \(-Q_\gamma(y)\) über. Da \(Q_\alpha(x, y)\) symmetrisch ist, so hat die Substitution \(Q_\alpha(x, y)=0\) die Form
\[\begin{aligned} y&=\lambda x+\mu x_1, & x&=-\lambda y-\mu y_1,\\ y_1&=\nu x-\lambda x_1, & x_1&=-\nu y+\lambda y_1, \end{aligned}\]
wo \(\lambda^2+\mu\nu=-1\) ist. Ist also \(T(x,\penalty300  y)=T(x,\penalty300  x_1; y,\penalty300  y_1)\) die kubische Polare von \(T(x)\), so ist, weil diese eine Covariante ist, identisch
\[T(\lambda x+\mu x_1, \nu x-\lambda x_1; \lambda y+\mu y_1, \nu y-\lambda y_1)=T(x, x_1; y, y_1),\]
und mithin ist vermöge der obigen Substitution
\[T(y, y_1; -x, -x_1)=T(x, x_1; y, y_1).\]
Andererseits ist aber, weil \(T(x, y)\) symmetrisch und vom dritten Grade ist,
\[T(y, y_1; -x, -x_1)=-T(x, x_1; y, y_1),\]
und mithin ist \(T(x, y)=0\), wenn \(Q_\alpha(x, y)=0\) ist. Ebenso ist, weil die Covariante \(\frac{S(x)}{R(x)}\) durch die gebrochene Substitution \(Q_\alpha(x, y)=0\) in \(\frac{S(y)}{R(y)}\) übergeht, \(R(x)S(y)-R(y)S(x)=0\), wenn \(Q_\alpha(x, y)=0\) ist. Daraus folgt\FA{q-F37-5-32}
\[\frac{1}{2}\frac{R(x)S(y)-R(y)S(x)}{y-x}=T(x, y)=-2Q_1(x, y)Q_2(x, y)Q_3(x, y)\tag{32.}\] \NFolio{F37}{146}und\FA{q-F37-5-33}
\[T(x)=-2Q_1(x)Q_2(x)Q_3(x).\tag{33.}\]

\RunIn{3) Transformation von \(R\) in die Normalform.} Sei \(R_{\alpha\beta}(x, y)\) die Polare von \(R(x)\), welche in Bezug auf \(x\) vom \(\alpha\)ten und in Bezug auf \(y\) vom \(\beta\)ten Grade ist \((\alpha+\beta=4)\), und \(R_{22}(x,\penalty300  y)=R(x,\penalty300  y)\). Dann ist\FA{q-F37-5-34}
\[\left\{\begin{aligned} R_{31}(x, y)^2-R(x)R(x, y)&=(x-y)^2S(x),\\ R_{31}(x, y)R(x, y)-R(x)R_{13}(x, y)&=2(x-y)^2S_{31}(x, y), \end{aligned}\right.\tag{34.}\]
\[\FA{q-F37-5-35}\mathopen{}\left\{\begin{aligned} R(x, y)^2-R(x)R(y)&=(x-y)^2(4S(x, y)-\frac{1}{3}g_2(x-y)^2),\\ R(x, y)^2-R_{13}(x, y)R_{31}(x, y)&=(x-y)^2(S(x, y)+\frac{1}{6}g_2(x-y)^2). \end{aligned}\right.\tag{35.}\]
Aus der Gleichung \Go{de-q-F37-5-10}{(10.)} folgt
\[S_{13}(x, y)-e_\alpha R_{13}(x, y)=Q_\alpha(y)Q_\alpha(x, y)\tag{36.}\]
und durch Multiplication dieser drei Gleichungen\FA{q-F37-5-37}
\[4S_{13}(x, y)^3-g_2S_{13}(x, y)R_{13}(x, y)^2-g_3R_{13}(x, y)^3=T(y)T(x, y).\tag{37.}\]
Setzt man \(y=a\), so ergiebt sich daraus nach \Go{de-q-F37-5-9}{(9.)} und \Go{de-q-F37-5-32}{(32.)}
\[4S_{13}(x, a)^3R_{13}(x, a)-g_2S_{13}(x, a)R_{13}(x, a)^3-g_3R_{13}(x, a)^4=Q(a)^6R(x).\tag{38.}\]
Durch die unimodulare Substitution\FA{q-F37-5-39}
\[s=\frac{S_{13}(x, a)}{Q(a)^{\frac{3}{2}}},\quad s_1=\frac{R_{13}(x, a)}{Q(a)^{\frac{3}{2}}}\tag{39.}\]
geht also \(R(x)\) in die Normalform, nämlich in die Function vierten Grades
\[f(s)=4s^3-g_2s-g_3=4s^3s_1-g_2ss_1^3-g_3s_1^4\tag{40.}\]
über (die nicht mit der kubischen Function \(\varphi(s)\) zu verwechseln ist). Nach \Go{de-q-F37-5-34}{(34.)} kann man die Substitution \Go{de-q-F37-5-39}{(39.)} auf die Form\FA{q-F37-5-41}
\[s=\frac{S_{13}(x, a)}{R_{13}(x, a)}=\frac{R(x, a)}{2(x-a)^2}=\frac{1}{4}\frac{R'(a)}{x-a}+\frac{1}{24}R''(a)\tag{41.}\]
bringen. Bezeichnet man mit\FA{q-F37-5-42}
\[P_\alpha(s)=(e_\alpha-e_\beta)(e_\alpha-e_\gamma)-(s-e_\alpha)^2=-s^2+2e_\alpha s+2e_\alpha^2-\frac{1}{4}g_2\tag{42.}\]
die quadratischen Covarianten von \(f(s)\), so ist\FA{q-F37-5-43}
\[\left\{\begin{aligned} \frac{1}{2}\sum m_\alpha Q_\alpha(x)Q_\alpha(y)P_\alpha(s)&=S(x, y)-sR(x, y)+(s^2-\frac{1}{12}g_2)(x-y)^2\\ &=\begin{vmatrix} 0 & 1 & -\frac{1}{2}(x+y) & xy\\ 1 & A & B & C-2s\\ -\frac{1}{2}(x+y) & B & C+s & D\\ xy & C-2s & D & E \end{vmatrix}, \end{aligned}\right.\tag{43.}\] \NFolio{F37}{147}weil diese Gleichung nach \Go{de-q-F37-5-12}{(12.)} und \Go{de-q-F37-5-23}{(23.)} für \(s=e_1\), \(e_2\), \(e_3\) gilt. Die simultane Invariante der beiden quadratischen Formen der Variabeln \(s\)
\[2(S(x, y)-sR(x, y)+(s^2-\frac{1}{12}g_2)(x-y)^2),\quad 2(S(z, t)-sR(z, t)+(s^2-\frac{1}{12}g_2)(z-t)^2)\]
ist eine symmetrische Function von \(x\), \(y\), \(z\), \(t\), nämlich
\[\left\{\begin{gathered} \sum m_\alpha Q_\alpha(x)Q_\alpha(y)Q_\alpha(z)Q_\alpha(t)\\ =R(x, y)R(z, t)+R(x, z)R(t, y)+R(x, t)R(y, z)-2R(x, y, z, t)^2, \end{gathered}\right.\tag{44.}\]
wo \(R(x,\penalty300  y,\penalty300  z,\penalty300  t)\) die Polare von \(R(x)\) ist, die in Bezug auf jede der Variabeln linear ist. Ist \(R(x)=4x^3-g_2x-g_3\) die Normalform, so ist
\[\left\{\begin{gathered} S(x, y)-zR(x, y)+(z^2-\frac{1}{12}g_2)(x-y)^2=\frac{1}{2}\sum m_\alpha P_\alpha(x)P_\alpha(y)P_\alpha(z)\\ =(yz+zx+xy+\frac{1}{4}g_2)^2-4(x+y+z)(xyz-\frac{1}{4}g_3) \end{gathered}\right.\tag{45.}\]
in Bezug auf \(x\), \(y\), \(z\) symmetrisch.

\RunIn{4) Typische Form.} Die Wurzeln der Gleichung \(R=0\) findet man durch Coefficientenvergleichung aus der in \(x\) identischen Gleichung
\[\frac{R(x)}{x-a}=Q+Q_1+Q_2+Q_3,\quad \frac{R(x)}{x-a_\alpha}=Q+Q_\alpha-Q_\beta-Q_\gamma,\tag{46.}\]
wo \(4Q=R'(x)\) und \(Q_\alpha=\sqrt{S(x)-e_\alpha R(x)}\) ist, und die Wurzeln der Bedingung
\[T=-2\Pi\sqrt{S-e_\alpha R}\tag{47.}\]
gemäss gewählt sind. Bringt man jene Gleichungen auf die Form\FA{q-F37-5-48}
\[\frac{R_{31}(x, a)}{x-a}=Q_1(x)+Q_2(x)+Q_3(x),\quad \frac{R_{31}(x, a_\alpha)}{x-a_\alpha}=Q_\alpha(x)-Q_\beta(x)-Q_\gamma(x),\tag{48.}\]
so zeigen sie, dass
\[z=\frac{R_{31}(x, a)}{x-a}\tag{49.}\]
der Gleichung vierten Grades \(\varrho(z)=0\) genügt, falls
\[\varrho(z)=(z-Q_1-Q_2-Q_3)(z-Q_1+Q_2+Q_3)\ldots\]
ist. Mit Hülfe der Formeln \Go{de-q-F37-5-10}{(10.)} und \Go{de-q-F37-5-33}{(33.)} findet man\FA{q-F37-5-50}
\[\varrho(z)=z^4-6Sz^2+4Tz+g_2R^2-3S^2.\tag{50.}\]
Die Function vierten Grades \((x-y)^4\varrho\left(\frac{R_{31}(x, y)}{x-y}\right)\) der Variabeln \(y\) verschwindet also für die vier Wurzeln der Gleichung \(R(y)=0\), und ist daher gleich \(XR(y)\). Setzt man, nachdem man für \(\varrho(z)\) den Ausdruck \Go{de-q-F37-5-50}{(50.)} eingesetzt hat, \(y=x\), so findet man \(X=R(x)^3\). Daher ist\FA{q-F37-5-51}
\[(x-y)^4\varrho\left(\frac{R_{31}(x, y)}{x-y}\right)=R(x)^3R(y)\tag{51.}\] \NFolio{F37}{148}und umgekehrt\FA{q-F37-5-52}
\[\left(z+\frac{1}{4}\frac{\partial R(x)}{\partial x}\right)^4R\left(\frac{xz-\frac{1}{4}\frac{\partial R(x)}{\partial x_1}}{z+\frac{1}{4}\frac{\partial R(x)}{\partial x}}\right)=R(x)\varrho(z).\tag{52.}\]
Setzt man
\[N=\frac{R_{31}(x, a)}{x-a},\]
so sind die drei Covarianten \(Q_\alpha(x)\) die Wurzeln der Gleichung
\[\frac{1}{8}\frac{\varrho(2Q-N)}{Q-N}=2Q^3-2NQ^2+(N^2-3S)Q+T=0.\tag{53.}\]

\Head{\SecMark{F37-s6}{§ 6. Die Form λR–S}§ 6. Die Form \(\lambda R-S\).}
Ist \(\lambda\) ein Parameter, so seien \(\bar{g}_2\), \(\bar{g}_3\), \(\bar{S}\), \(\bar{T}\) u. s. w. die Invarianten und Covarianten der Function\FA{q-F37-6-1}
\[\bar{R}(x)=\lambda R(x)-S(x).\tag{1.}\]
Die verschiedenen Formeln, welche man für jene Ausdrücke abgeleitet hat, lassen sich in folgenden einfachen Satz zusammenfassen:

I. \emph{Die Function vierten Grades \(\lambda R(x)-S(x)\) der Variabeln \(x\) ist, wenn sie kein Quadrat ist, der Function vierten Grades}\FA{q-F37-6-2}
\[(\lambda-s)(4s^3-g_2s-g_3)\tag{2.}\]
\emph{der Variabeln \(s\) äquivalent.}

Betrachtet man \(y\) als constant, so ist zufolge der Gleichung\FA{q-F37-6-3}
\[R_{13}(x, y)=R(y)+\frac{1}{4}(x-y)R'(y)\tag{3.}\]
und der Formel \Go{de-q-F37-5-7}{(7.)} \Go{de-F37-s5}{§ 5} die Substitution\FA{q-F37-6-4}
\[\sqrt{\frac{1}{2}T(y)}s=S_{13}(x, y),\quad \sqrt{\frac{1}{2}T(y)}s_1=R_{13}(x, y)\tag{4.}\]
eine unimodulare, und vermöge derselben wird nach Gleichung \Go{de-q-F37-5-37}{(37.)} \Go{de-F37-s5}{§ 5}
\[\sqrt{\frac{1}{2}T(y)}(4s^3-g_2ss_1^2-g_3s_1^3)=2T(x, y)=\frac{S(y)R(x)-R(y)S(x)}{y-x}.\tag{5.}\]
Da ferner nach \Go{de-q-F37-6-3}{(3.)}
\[S(y)R_{13}(x, y)-R(y)S_{13}(x, y)=\frac{1}{2}T(y)(y-x)\tag{6.}\]
ist, so ist
\[(S(y)s_1-R(y)s)(4s^3-g_2ss_1^2-g_3s_1^3)=S(y)R(x)-R(y)S(x),\]
oder wenn man \(\lambda:\lambda_1=S(y):R(y)\) setzt,
\[(\lambda s_1-\lambda_1s)(4s^3-g_2ss_1^2-g_3s_1^3)=\lambda R(x)-\lambda_1S(x).\] \NFolio{F37}{149}Die Coefficienten der Substitution, welche die Form \Go{de-q-F37-6-1}{(1.)} in \Go{de-q-F37-6-2}{(2.)} überführt, hängen demnach von dem Parameter \(\lambda\) ab.

Ist \(\varphi(x, x_1)\) eine homogene Function von \(x\) und \(x_1\), so sind die Invarianten der Function \((yx_1-y_1x)\varphi(x, x_1)\) Covarianten von \(\varphi(y, y_1)\). Dieser Bemerkung nach sind \(\bar{g}_2\), \(\bar{g}_3\) und \(\bar{g}_6\) Covarianten der kubischen Functionen
\[\varphi(\lambda, \lambda_1) = 4\lambda^3-g_2\lambda\lambda_1^2-g_3\lambda_1^3, \tag{7.}\]
also, wenn man jene Buchstaben zugleich als Functionszeichen benutzt,
\[48\bar{g}_2(\lambda, \lambda_1) = \left(\frac{\partial^2\varphi}{\partial\lambda\partial\lambda_1}\right)^2-\frac{\partial^2\varphi}{\partial\lambda^2}\frac{\partial^2\varphi}{\partial\lambda_1^2}, \quad 36\bar{g}_3(\lambda, \lambda_1) = \frac{\partial(\varphi, \bar{g}_2)}{\partial(\lambda, \lambda_1)}, \quad 16\bar{g}_6 = \varphi^2g_6. \tag{8.}\]
Ist \(\varphi_{21}(\lambda, \mu)\) die in Bezug auf \(\mu\) lineare Polare von \(\varphi(\lambda)\), so sind die Wurzeln der Gleichung \(\bar{\varphi}(\mu) = 0\)
\[\bar{e}_\alpha = e_\alpha\lambda+e_\alpha^2-\frac{1}{6}g_2 = \frac{1}{4}\frac{\varphi_{21}(\lambda, e_\alpha)}{\lambda-e_\alpha}, \tag{9.}\]
also rationale Functionen von \(\lambda\). Daher ist
\[\bar{e}_\alpha-\bar{e}_\beta = (e_\alpha-e_\beta)(\lambda-e_\gamma). \tag{10.}\]
Die charakteristische Function \(\bar{\varphi}(\mu)\) hat die Eigenschaften
\[4\bar{\varphi}(\mu^2+\lambda\mu-\frac{1}{6}g_2) = -\varphi(\mu)\varphi(-\lambda-\mu) \tag{11.}\]
und
\[16(\lambda-\mu)^3\bar{\varphi}\left(\frac{1}{4}\frac{\varphi_{21}(\lambda, \mu)}{\lambda-\mu}\right) = \varphi(\mu)\varphi(\lambda)^2. \tag{12.}\]
Auch mit Hülfe der letzteren Gleichung lässt sich der Satz I. leicht beweisen. Die Covarianten von \(\bar{R}\) sind
\[12\bar{S} = \frac{\partial\varphi}{\partial\lambda}S+\frac{\partial\varphi}{\partial\lambda_1}R, \quad 4\bar{T} = \varphi T, \quad \bar{Q}_\alpha = \sqrt{(\lambda-e_\beta)(\lambda-e_\gamma)}Q_\alpha. \tag{13.}\]
Betrachtet man \(y\) als constant, so geht die kubische Function \(T(x, y)\) von \(x\) durch die Substitution \Go{de-q-F37-6-4}{(4.)} in \(\sqrt{\frac{1}{8}T(y)}\varphi(s, s_1)\) über. Daraus ergeben sich, wenn man
\[300G_2(x) = \left(\frac{\partial^2T(x)}{\partial x\partial x_1}\right)^2-\frac{\partial^2T(x)}{\partial x^2}\frac{\partial^2T(x)}{\partial x_1^2}, \quad 144G_3(x) = \frac{\partial(T(x), G_2(x))}{\partial(x, x_1)} \tag{14.}\]
setzt, die Gleichungen\FA{q-F37-6-15}
\[T^2 = \varphi(S, R), \quad G_2 = \bar{g}_2(S, R), \quad G_3 = \bar{g}_3(S, R), \quad G_2^3-27G_3^2 = \frac{1}{16}g_6T^4. \tag{15.}\]
Ferner ist
\[\left\{\begin{aligned} &\frac{24}{g_6}G_2 = m_1^2Q_1^4+m_2^2Q_2^4+m_3^2Q_3^4, \\ &\frac{27G_3}{4k^3} = (m_2Q_2^2-m_3Q_3^2)(m_3Q_3^2-m_1Q_1^2)(m_1Q_1^2-m_2Q_2^2). \end{aligned}\right. \tag{16.}\] \NFolio{F37}{150}In der Schaar \(\lambda R-\lambda_1S\) giebt es sechs Formen, deren Invarianten gegebene Werthe \(g'_2\) und \(g'_3\) haben. Bezeichnet man ihr Product mit \(\frac{4\ldotp3^6}{g_6^3}P\), so ist
\[P = g_3'^2G_2^3-g_2'^3G_3^2 = \frac{1}{16}g_6g_3'^2T^4-g'_6G_3^2 = \frac{1}{16\ldotp27}g_6g_2'^3T^4-\frac{1}{27}g'_6G_2^3. \tag{17.}\]
Die Function \(T(x)\) geht nicht nur durch die Substitutionen \(Q_\alpha(x, y) = 0\) in sich selbst über, sondern auch durch die Substitutionen, welche die drei Functionen \(Q_\alpha(x)\) unter einander vertauschen. Wählt man die drei Wurzeln \(\sqrt{-m_\alpha}\) so, dass
\[\Pi\sqrt{-m} = \frac{1}{k} \tag{18.}\]
ist, und setzt man
\[\sqrt{-m_\alpha}Q_\alpha(x) = J_\alpha(x), \quad \sqrt{-m_\alpha}Q_\alpha(x, y) = J_\alpha(x, y), \quad x-y = J_0(x, y), \tag{19.}\]
so sind\FA{q-F37-6-20}
\[J_0(x, y) = 0, \quad J_\alpha(x, y) = 0 \tag{20.}\]
und\FA{q-F37-6-21}
\[J_0(x, y)\pm J_1(x, y)\pm J_2(x, y)\pm J_3(x, y) = 0, \qquad (n = 8, \; h = 3) \tag{21.}\]
die 12 unimodularen Substitutionen, welche \(T(x)\) in \(T(y)\) verwandeln, und\FA{q-F37-6-22}
\[J_\alpha(x, y)\pm J_\beta(x, y) = 0, \qquad (n = 6, \; h = 2) \tag{22.}\]
und\FA{q-F37-6-23}
\[J_0(x, y)\pm J_\alpha(x, y) = 0, \qquad (n = 6, \; h = 4) \tag{23.}\]
die 12, welche \(T(x)\) in \(-T(y)\), also \(G_2(x)\) in \(G_2(y)\) transformiren. Hier bedeutet \(n\) die Anzahl, \(h\) die Ordnung der betreffenden Substitutionen. In derselben Weise, wie die Formel \Go{de-q-F37-5-32}{(32.)} \Go{de-F37-s5}{§ 5} erhalten wurde, zeigt man, dass das Product der sechs symmetrischen Substitutionen \Go{de-q-F37-6-22}{(22.)} gleich
\[\left\{\begin{gathered} -\frac{27}{4k^3}G_3(x, y) \\ = (J_2(x, y)^2-J_3(x, y)^2)(J_3(x, y)^2-J_1(x, y)^2)(J_1(x, y)^2-J_2(x, y)^2) \end{gathered}\right. \tag{24.}\]
ist, wo \(G_3(x, y)\) die Polare von \(G_3(x)\) ist, die in Bezug auf \(x\) und \(y\) vom sechsten Grade ist. Das Product von vier der Substitutionen \Go{de-q-F37-6-21}{(21.)} ist
\[\left\{\begin{aligned} &k^2\Pi(J_0(x, y)+\varepsilon_1J_1(x, y)+\varepsilon_2J_2(x, y)+\varepsilon_3J_3(x, y)) \\ = \; &3G_2(x, y)+\frac{16}{5}k^2(x-y)^4-4\varepsilon k(x-y)T(x, y) \\ = \; &\frac{(T(x, y)-2\varepsilon k(x-y)^3)^2-T(x)T(y)}{(x-y)^2}, \end{aligned}\right. \tag{25.}\]
wo \(\varepsilon\), \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3 = \pm1\) und \(\varepsilon_1\varepsilon_2\varepsilon_3 = \varepsilon\) ist.

\NFolio{F37}{151}Unter den Covarianten von \(T\) befindet sich eine, welche 60 Substitutionen in sich selbst zulässt, nämlich, falls man
\[\lambda = \frac{-1+\sqrt{5}}{2}, \quad \lambda' = \frac{-1-\sqrt{5}}{2}, \quad \lambda\lambda' = -1\]
setzt, ausser den 12 Substitutionen \Go{de-q-F37-6-20}{(20.)} und \Go{de-q-F37-6-21}{(21.)} noch die folgenden:\FA{q-F37-6-26}
\[J_\alpha(x, y)\pm\lambda J_\beta(x, y)\pm\lambda'J_\gamma(x, y) = 0, \qquad (n = 12, \; h = 2), \tag{26.}\]
wo \(\alpha\), \(\beta\), \(\gamma\) eine eigentliche Permutation von 1, 2, 3 ist, und\FA{q-F37-6-27}
\[J_0(x, y)\pm\lambda J_\alpha(x, y)\pm\lambda'J_\beta(x, y) = 0, \qquad (n = 12, \; h = 3) \tag{27.}\]
und\FA{q-F37-6-28}
\[\begin{gathered} J_\alpha(x, y)\pm\lambda J_0(x, y)\pm\lambda'J_\beta(x, y) = 0, \quad J_\alpha(x, y)\pm\lambda'J_0(x, y)\pm\lambda J_\beta(x, y) = 0 \\ (n = 24, \; h = 5). \end{gathered} \tag{28.}\]
Dies ist die Form zwölften Grades
\[F = 11kT^2+27\sqrt{5}G_3 = -8k^3(\lambda J_2^2+\lambda'J_3^2)(\lambda J_3^2+\lambda'J_1^2)(\lambda J_1^2+\lambda'J_2^2). \tag{29.}\]
Setzt man
\[\left\{\begin{aligned} V &= 19\sqrt{5}kT^2-81G_3 = 8k^3(\lambda'^2J_2^2-\lambda^2J_3^2)(\lambda'^2J_3^2-\lambda^2J_1^2)(\lambda'^2J_1^2-\lambda^2J_2^2), \\ W &= 45F^2-5\ldotp2^8kT^2F+2^{14}k^2T^4 = -16k^6\Pi(J_\alpha\pm\lambda J_\beta\pm\lambda'J_\gamma), \\ G &= \sqrt{5}G_2V, \quad H = TW, \end{aligned}\right. \tag{30.}\]
so ergiebt sich aus \Go{de-q-F37-6-15}{(15.)} die identische Gleichung
\[\frac{2}{27}kH^2 = 5G^3+F^5. \tag{31.}\]

Ist \(W(x, y)\) die Polare von \(W\), welche in Bezug auf jede der Variabeln vom zwölften Grade ist, so ist das Product der Substitutionen \Go{de-q-F37-6-26}{(26.)} gleich
\[W(x, y) = -16k^6\Pi(J_\alpha(x, y)\pm\lambda J_\beta(x, y)\pm\lambda'J_\gamma(x, y)), \tag{32.}\]
und \(H(x,\penalty300  y) = T(x,\penalty300  y)W(x,\penalty300  y)\) ist eine Polare von \(H(x)\).

Die linken Seiten der Gleichungen \Go{de-q-F37-6-20}{(20.)} bis \Go{de-q-F37-6-23}{(23.)} bilden auch dann die Oktaedergruppe, und die linken Seiten der Gleichungen \Go{de-q-F37-6-20}{(20.)}, \Go{de-q-F37-6-21}{(21.)}, \Go{de-q-F37-6-26}{(26.)}, \Go{de-q-F37-6-27}{(27.)}, \Go{de-q-F37-6-28}{(28.)} auch dann die Ikosaedergruppe, wenn man \(J_0\), \(J_1\), \(J_2\), \(J_3\) als die Einheiten der Quaternionen betrachtet und zwei Quaternionen nicht als verschieden ansieht, falls sie sich nur um (positive oder negative) Zahlenfactoren unterscheiden.

\Head{\SecMark{F37-s7}{§ 7. Die Function F(x, y)λ2+2G(x, y)λ+H(x, y)}§ 7.}
\Head{Die Function \(F(x,\penalty300  y)\lambda^2+2G(x,\penalty300  y)\lambda+H(x,\penalty300  y)\).}
Die Invarianten und Covarianten der biquadratischen Function
\[\bar{F}(x, y) = f(x, y, \lambda) = F(x, y)\lambda^2+2G(x, y)\lambda+H(x, y) \tag{1.}\] \NFolio{F37}{152}bezeichne ich mit \(\bar{s}\), \(\bar{t}\), \(\bar{G}\), \(\bar{H}\), u. s. w. Aus den Ergebnissen des \Go{de-F37-s1}{§ 1} folgt dann, falls man \(\varrho = \varrho(\lambda) = R_2(\lambda)\) setzt,
\[\bar{R}(x) = \varrho R(x), \quad \bar{R}_1(y) = \varrho R_1(y), \quad \bar{Q}_\alpha(x) = \varrho Q_\alpha(x), \tag{2.}\]
wo \(Q_1\), \(Q_2\), \(Q_3\) die quadratischen Covarianten von \(R\) sind, und\FA{q-F37-7-3}
\[\bar{g}_2 = \varrho^2g_2, \quad \bar{g}_3 = \varrho^3g_3, \quad \bar{e}_\alpha = \varrho e_\alpha. \tag{3.}\]
Da der Coefficient von \(\lambda^2\) in \(\bar{F}\) gleich \(F\) ist, so ist die Invariante \(\bar{s}\) eine Function vierten Grades von \(\lambda\), in welcher der Coefficient von \(\lambda^4\) gleich \(s\) ist. Ist \(\lambda = c_\alpha\), so ist \(\bar{F}(x, y)\) das Quadrat einer bilinearen Function \(pxy+p'x+p''y+p'''\). Ist deren Determinante gleich \(2n = pp'''-p'p''\), so ist nach \Go{de-q-F37-1-11}{(11.)} \Go{de-F37-s1}{§ 1} \(n = -\frac{1}{4}\varrho'(c_\alpha)\) und mithin nach \Go{de-q-F37-4-3}{(3.)} \Go{de-F37-s4}{§ 4} \(\bar{s} = (\frac{1}{4}\varrho'(c_\alpha))^2\). Durch die fünf Werthe für \(\lambda = c_\alpha\) und \(\infty\) ist aber die Function vierten Grades \(\bar{s}\) vollständig bestimmt. Nun hat die \emph{Hesse}sche Covariante von \(\varrho(\lambda)\)
\[\sigma(\lambda) = s\lambda^4-2t\lambda^3+(3s^2-u)\lambda^2-2st\lambda+su+t^2 \tag{4.}\]
nach \Go{de-q-F37-5-9}{(9.)} \Go{de-F37-s5}{§ 5} die nämlichen Eigenschaften, und daher ist\FA{q-F37-7-5}
\[\bar{s} = \sigma(\lambda). \tag{5.}\]
Ist ferner \(\tau(\lambda) = T_2(\lambda)\), so ist
\[\tau^2 = 4\sigma^3-g_2\sigma\varrho^2-g_3\varrho^3, \quad \bar{t}^2 = 4\bar{s}^3-\bar{g}_2\bar{s}-\bar{g}_3\]
und mithin\FA{q-F37-7-6}
\[\bar{t} = \tau(\lambda). \tag{6.}\]
Das Vorzeichen ergiebt sich daraus, dass der Coefficient von \(\lambda^6\) in \(\tau(\lambda)\) gleich \(t\) sein muss. Da \(u = g_2-3s^2\) ist, so ist \(\bar{u} = g_2\varrho^2-3\sigma^2\), und mithin ist \(\bar{\varrho}(z)\) die typische Form von \(\varrho(z)\). Zu demselben Resultate gelangt man durch die Betrachtung der Wurzeln der Gleichung \(\varrho(z) = 0\)\FA{q-F37-7-7}
\[c = \sum\sqrt{s-e_\alpha}, \tag{7.}\]
wo die Quadratwurzeln so zu nehmen sind, dass
\[\Pi\sqrt{s-e_\alpha} = -2t\text{\Sic{f337}} \tag{8.}\]
ist. Nach \Go{de-q-F37-7-3}{(3.)} und \Go{de-q-F37-7-5}{(5.)} sind daher die Wurzeln der Gleichung \(\bar{\varrho}(z) = 0\)
\[\bar{c} = \sum\limits_{\alpha}\sqrt{\sigma(\lambda)-e_\alpha\varrho(\lambda)}.\]
Nach \Go{de-q-F37-5-48}{(48.)} \Go{de-F37-s5}{§ 5} ist folglich\FA{q-F37-7-9}
\[\bar{c}_\alpha = \frac{\varrho(\lambda)}{\lambda-c_\alpha}-\frac{1}{4}\varrho'(\lambda) = \frac{\varrho_{31}(\lambda, c_\alpha)}{\lambda-c_\alpha} = c_\alpha\lambda^2+(c_\alpha^2-3s)\lambda+c_\alpha^3-6c_\alpha s+3t \tag{9.}\] \NFolio{F37}{153}und
\[\bar{c}_\alpha-\bar{c}_\beta = (c_\alpha-c_\beta)(\lambda-c_\gamma)(\lambda-c_\delta) \tag{10.}\]
eine rationale Function von \(\lambda\), und nach \Go{de-q-F37-5-51}{(51.)} und \Go{de-q-F37-5-52}{(52.)} \Go{de-F37-s5}{§ 5} ist\FA{q-F37-7-11}
\[(\lambda-z)^4\bar{\varrho}\left(\frac{\varrho_{31}(\lambda, z)}{\lambda-z}\right) = \varrho(\lambda)^3\varrho(z) \tag{11.}\]
und umgekehrt
\[\left(z+\frac{1}{4}\frac{\partial\varrho(\lambda)}{\partial\lambda}\right)^4\varrho\left(\frac{\lambda z-\frac{1}{4}\frac{\partial\varrho(\lambda)}{\partial\lambda_1}}{z+\frac{1}{4}\frac{\partial\varrho(\lambda)}{\partial\lambda}}\right) = \varrho(\lambda)\bar{\varrho}(z). \tag{12.}\]
Setzt man \(\bar{z} = \frac{\varrho(\lambda)}{\lambda-z}-\frac{1}{4}\varrho'(\lambda)\), so entspricht dem Werthe \(z = c_\alpha\) der Werth \(\bar{z} = \bar{c}_\alpha\). Indem man daher die Gleichung \((\lambda-z)^4\bar{\varrho}(\bar{z}) = \varrho(\lambda)^3\varrho(z)\) nach \(z\) differentiirt und dann \(z = c_\alpha\) setzt, erhält man
\[(\lambda-c_\alpha)^2\bar{\varrho}'(\bar{c}_\alpha) = \varrho(\lambda)^2\varrho'(c_\alpha).\]
Ebenso wie durch die unimodulare Substitution \(f_\alpha(x, y) = 0\) die Function \(R\) in \(R_1\) transformirt wird, geht durch die Substitution \(\bar{f}_\alpha(x, y) = 0\) die Function \(\bar{R} = \varrho R\) in \(\bar{R}_1 = \varrho R_1\) über. Da eine (allgemeine) Function vierten Grades nur auf vier Arten in eine äquivalente transformirt werden kann, so ist folglich \(\bar{f}_\alpha(x,\penalty300  y) = kf_\beta(x,\penalty300  y)\). Indem man \(\lambda = \infty\) (oder \(\lambda_1 = 0\)) setzt, erhält man \(\beta = \alpha\). Vergleicht man die Determinanten beider Functionen, so erhält man nach \Go{de-q-F37-1-24}{(24.)} \Go{de-F37-s1}{§ 1} \(\bar{\varrho}'(\bar{c}_\alpha) = k^2\varrho'(c_\alpha)\) und mithin
\[\bar{f}_\alpha(x, y) = \frac{\varrho(\lambda)}{\lambda-c_\alpha}f_\alpha(x, y). \tag{13.}\]
Die ganze Function zweiten Grades der Variabeln \(z\)
\[(\lambda-z)^2\bar{f}\left(x, y, \frac{\varrho_{31}(\lambda, z)}{\lambda-z}\right)\]
wird für \(z = c_\alpha\) gleich
\[(\lambda-c_\alpha)^2\bar{f}(x, y, \bar{c}_\alpha) = 2(\lambda-c_\alpha)^2\bar{f}_\alpha(x, y)^2 = 2\varrho^2f_\alpha(x, y)^2.\]
Da aber die Function \(\varrho^2f(x,\penalty300  y,\penalty300  z)\) dieselbe Eigenschaft hat und dadurch (mehr als) bestimmt ist, so ist
\[(\lambda-z)^2\bar{f}\left(x, y, \frac{\varrho_{31}(\lambda, z)}{\lambda-z}\right) = \varrho(\lambda)^2f(x, y, z), \tag{14.}\]
oder wenn man die Gleichung \(\bar{z} = \frac{\varrho_{31}(\lambda, z)}{\lambda-z}\) nach \(z\) auflöst,
\[\bar{f}(x, y, z) = F\left(\lambda z-\frac{1}{4}\frac{\partial\varrho}{\partial\lambda_1}\right)^2-2G\left(\lambda z-\frac{1}{4}\frac{\partial\varrho}{\partial\lambda_1}\right)\left(z+\frac{1}{4}\frac{\partial\varrho}{\partial\lambda}\right)+H\left(z+\frac{1}{4}\frac{\partial\varrho}{\partial\lambda}\right)^2\text{\Sic{f338}} \tag{15.}\] \NFolio{F37}{154}und mithin\FA{q-F37-7-16}
\[\bar{G} = \frac{1}{8}\left(\frac{\partial\varrho}{\partial\lambda}\frac{\partial\bar{F}}{\partial\lambda_1}-\frac{\partial\varrho}{\partial\lambda_1}\frac{\partial\bar{F}}{\partial\lambda}\right) = (3s\lambda^3-3t\lambda^2-u\lambda)F+(\lambda^4-2t\lambda-u)G+(\lambda^3-3s\lambda+t)H \tag{16.}\]
und
\[\bar{H} = \frac{1}{16}\left(F\left(\frac{\partial\varrho}{\partial\lambda_1}\right)^2-2G\frac{\partial\varrho}{\partial\lambda_1}\frac{\partial\varrho}{\partial\lambda}+H\left(\frac{\partial\varrho}{\partial\lambda}\right)^2\right), \tag{17.}\]
also
\[\bar{H}-\sigma\bar{F} = \frac{1}{12}\varrho\left(F\frac{\partial^2\varrho}{\partial\lambda_1^2}-2G\frac{\partial^2\varrho}{\partial\lambda_1\partial\lambda}+H\frac{\partial^2\varrho}{\partial\lambda^2}\right) \tag{18.}\]
und
\[\bar{F}(\sigma^2-\frac{1}{6}g_2\varrho^2)+\bar{G}\tau+\bar{H}\sigma = \frac{1}{12}\varrho^2\left(F\frac{\partial^2\sigma}{\partial\lambda_1^2}-2G\frac{\partial^2\sigma}{\partial\lambda_1\partial\lambda}+H\frac{\partial^2\sigma}{\partial\lambda^2}\right). \tag{19.}\]
Setzt man die obigen Ausdrücke in die aus der Formel \Go{de-q-F37-1-17}{(17.)} \Go{de-F37-s1}{§ 1} fliessende Gleichung
\[\bar{G}^2-\bar{F}\bar{H} = \varrho^2(G^2-FH)\]
ein, so erhält man eine bekannte Identität.

Von den mannigfachen Folgerungen, die man aus den entwickelten Formeln ziehen kann, erwähne ich hier nur eine: Sind \(F(x, y)\) und \(G(x, y)\) irgend zwei biquadratische Functionen, so ist\FA{q-F37-7-20}
\[\left\{\begin{gathered}(F, G) = (G, F)\\ = \frac{1}{16}\left(\frac{\partial^2F}{\partial x\partial y_1}\frac{\partial^2G}{\partial x_1\partial y}+\frac{\partial^2F}{\partial x_1\partial y}\frac{\partial^2G}{\partial x\partial y_1}-\frac{\partial^2F}{\partial x\partial y}\frac{\partial^2G}{\partial x_1\partial y_1}-\frac{\partial^2F}{\partial x_1\partial y_1}\frac{\partial^2G}{\partial x\partial y}\right)\end{gathered}\right. \tag{20.}\]
eine simultane Covariante derselben. Da nun nach \Go{de-q-F37-2-15}{(15.)} \Go{de-F37-s2}{§ 2}\FA{q-F37-7-21}
\[(F, F) = 2G \tag{21.}\]
ist, so ist auch \((\bar{F}, \bar{F}) = 2\bar{G}\), und daraus ergiebt sich durch Vergleichung der Coefficienten von \(\lambda^3\)\FA{q-F37-7-22}
\[2(F, G) = H+3sF. \tag{22.}\]

\Head{\SecMark{F37-s8}{§ 8. Bestimmung von F(x, y) aus R und R1}§ 8. Bestimmung von \(F(x, y)\) aus \(R\) und \(R_1\).}
Wir stellen uns jetzt die Aufgabe, eine biquadratische Function \(F(x, y)\) zu bestimmen, deren Determinanten in Bezug auf \(x\) und \(y\) zwei gegebene Functionen \(R_1(y)\) und \(R(x)\) sind, die ich zunächst ohne quadratische Theiler voraussetze.

Wir haben in \Go{de-F37-s1}{§ 1} gesehen, dass die durch die Gleichung
\[f(x, y, c) = 2f(x, y)^2\] \NFolio{F37}{155}definirte bilineare Function den Gleichungen \(f(a_\alpha, b_\alpha) = 0\) genügt. Setzt man
\[\varkappa f(x, y) = \lambda(x-a)(y-b)+\mu(y-b)+\nu(x-a),\]
und eliminirt man aus den Gleichungen \(f(a_1, b_1) = 0\) und \(f(a_2, b_2) = 0\) die Grösse \(\lambda\), so erhält man
\[\mu R'_1(b)p(a_1-a_2)(a_3-a)+\nu R'(a)q(b_1-b_2)(b_3-b) = 0,\]
wo \(p\) und \(q\) die Coefficienten von \(x^4\) und \(y^4\) in \(R\) und \(R_1\) sind. Aus der Gleichheit der Invarianten und Doppelverhältnisse folgt aber nach \Go{de-q-F37-5-14}{(14.)} \Go{de-F37-s5}{§ 5}, dass \(p(a_1-a_2)(a_3-a) = q(b_1-b_2)(b_3-b)\) ist. Mithin ist
\[\varkappa f(x, y) = \lambda(x-a)(y-b)+R'(a)(y-b)-R'_1(b)(x-a).\]
Nach Gleichung \Go{de-q-F37-1-11}{(11.)} \Go{de-F37-s1}{§ 1} ist
\[\varkappa^2 = -\frac{4R'(a)R'_1(b)}{R'_2(c)}\]
und folglich
\[f(x, b, c) = -\frac{R'_1(b)R'_2(c)}{2R'(a)}(x-a)^2.\]
So findet man die Werthe \(f(a_\alpha,\penalty300  b,\penalty300  c)\) und ähnlich alle Werthe \(f(a_\alpha,\penalty300  b_\beta,\penalty300  c_\gamma)\). Ist \(a\), \(b\), \(c\) irgend eins der 16 Tripel \Go{de-q-F37-1-21}{(21.)} \Go{de-F37-s1}{§ 1}, für welche \(f(a,\penalty300  b,\penalty300  c) = 0\) ist, so schliesst man daraus, dass\FA{q-F37-8-1}
\[\left\{\begin{gathered}f(x, b, c) = -\frac{R'_1(b)R'_2(c)}{2R'(a)}(x-a)^2, \quad f(a, y, c) = -\frac{R'_2(c)R'(a)}{2R'_1(b)}(y-b)^2,\\ f(a, b, z) = -\frac{R'(a)R'_1(b)}{2R'_2(c)}(z-c)^2\end{gathered}\right. \tag{1.}\]
ist. Obwohl diese Gleichungen für die folgende Untersuchung vollständig ausreichen, will ich doch noch den Coefficienten \(\lambda\) in \(f(x, y)\) bestimmen. Aus der Gleichung \(f(a_\alpha, b_\alpha) = 0\) folgt \(\lambda = \frac{R'(a)}{a-a_\alpha}-\frac{R'_1(b)}{b-b_\alpha}\) \((\alpha = 1,\penalty300  2,\penalty300  3)\). Addirt man diese drei Gleichungen, und bedenkt man, dass \(\sum\frac{1}{a-a_\alpha} = \frac{R''(a)}{2R'(a)}\) ist, so erhält man \(6\lambda = R''(a)-R''_1(b)\) und mithin
\[\left\{\begin{gathered}f(x, y, c) =\\ -\frac{R'_2(c)}{2R'(a)R'_1(b)}[\frac{1}{6}(R''(a)-R''_1(b))(x-a)(y-b)+R'(a)(y-b)-R'_1(b)(x-a)]^2,\end{gathered}\right. \tag{2.}\]
in Uebereinstimmung mit der Formel \Go{de-q-F37-5-41}{(41.)} \Go{de-F37-s5}{§ 5}. Hier ist \(a\), \(b\), \(c\) irgend eins der 16 Tripel, für welche \(f(a,\penalty300  b,\penalty300  c) = 0\) ist, und analoge Formeln erhält man für \(f(a,\penalty300  y,\penalty300  z)\) und \(f(x,\penalty300  b,\penalty300  z)\).

Aus diesen Gleichungen kann man auf viele Arten Ausdrücke für \NFolio{F37}{156}\(F(x, y)\) und \(f(x,\penalty300  y,\penalty300  z)\) herstellen. Nach den \emph{Euler}schen Formeln ist
\[F(x, y) = \sum\frac{(c_\varkappa-r)f(x, y, c_\varkappa)}{\varrho'(c_\varkappa)},\]
wo \(r\) eine willkürliche Constante ist, und daher, weil \(f(a_\varkappa,\penalty300  b,\penalty300  c_\varkappa) = 0\) ist,\FA{q-F37-8-3}
\[\left\{\begin{gathered}-2R'_1(b)F(x, y) =\\ \sum\limits_{\varkappa}{}_0^3\frac{c_\varkappa-r}{R'(a_\varkappa)}[\frac{1}{6}(R''(a_\varkappa)-R''_1(b))(x-a_\varkappa)(y-b)+R'(a_\varkappa)(y-b)-R'_1(b)(x-a_\varkappa)]^2.\end{gathered}\right. \tag{3.}\]
Setzt man \(r = c\), so ist damit \(F\) als Summe von drei Quadraten bilinearer Formen dargestellt. Nach der dritten Formel \Go{de-q-F37-8-1}{(1.)} ist für je zwei Wurzeln \(a\) und \(b\) der Gleichungen \(R = 0\) und \(R_1 = 0\)
\[F(a, b) = -\frac{R'(a)R'_1(b)}{2\varrho'(c)}, \tag{4.}\]
und mithin ergiebt sich durch Partialbruchzerlegung\FA{q-F37-8-5}
\[\frac{-2F(x, y)}{R(x)R_1(y)} = \sum\limits_{\varkappa}{}_0^3\frac{W_\varkappa}{\varrho'(c_\varkappa)}, \tag{5.}\]
wo
\[\begin{gathered}W = \sum\frac{1}{(x-a_\varkappa)(y-b_\varkappa)},\\ W_\gamma = \frac{1}{(x-a)(y-b_\gamma)}+\frac{1}{(x-a_\gamma)(y-b)}+\frac{1}{(x-a_\alpha)(y-b_\beta)}+\frac{1}{(x-a_\beta)(y-b_\alpha)}\end{gathered}\]
ist. Ebenso ist allgemeiner
\[\frac{-2f(x, y, z)}{R(x)R_1(y)} = \sum\frac{W_\varkappa(z-c_\varkappa)^2}{\varrho'(c_\varkappa)}. \tag{6.}\]
Soll nun eine biquadratische Function \(F(x, y)\) bestimmt werden, welche in Bezug auf \(x\) und \(y\) die Determinanten \(R_1(y)\) und \(R(x)\) hat, so sind durch jede der beiden Functionen \(R\) und \(R_1\) zunächst die Invarianten \(g_2\) und \(g_3\) bestimmt. Wählt man nun \(s\) beliebig, so ergeben sich \(t^2\) und \(u\) aus den Gleichungen \Go{de-q-F37-1-19}{(19.)} \Go{de-F37-s1}{§ 1}. Nimmt man auch noch das Vorzeichen von \(t\) willkürlich an, so ist die Function \(\varrho(z)\) bestimmt. Die Wurzeln der Gleichung \(\varrho = 0\) bezeichne man nun in einer solchen Reihenfolge mit \(c\), \(c_1\), \(c_2\), \(c_3\), dass ihr Doppelverhältniss dem der Wurzeln \(a\), \(a_1\), \(a_2\), \(a_3\) gleich wird, was auf vier Arten möglich ist. Dann stellt die Formel \Go{de-q-F37-8-3}{(3.)} oder \Go{de-q-F37-8-5}{(5.)} die gesuchte Function \(F(x, y)\) dar. Die behandelte Aufgabe lässt also unzählig viele Lösungen zu, wenn aber \(s\) und \(t\) gegeben sind, nur noch vier.

Man kann aber auch die allgemeine Lösung \(\bar{F}(x, y)\) aus einer particulären Lösung \(F(x, y)\) ableiten, etwa aus einer solchen, für welche \(t = 0\) \NFolio{F37}{157}ist. Bildet man nämlich die zu \(F(x, y)\) gehörige Function \(f(x,\penalty300  y,\penalty300  z)\), so genügt offenbar\FA{q-F37-8-7}
\[\bar{F}(x, y) = \frac{f(x, y, \lambda)}{\sqrt{\varrho(\lambda)}} \tag{7.}\]
ebenfalls den Bedingungen der Aufgabe und hat nach \Go{de-q-F37-7-5}{(5.)} \Go{de-F37-s7}{§ 7} die quadratische Invariante \(\bar{s} = \frac{\sigma(\lambda)}{\varrho(\lambda)}\). Man kann daher \(\lambda\), und zwar auf vier Arten, so bestimmen, dass \(\bar{s}\) einen vorgeschriebenen Werth hat, und dann das Vorzeichen von \(\sqrt{\varrho(\lambda)}\) so wählen, dass \(\bar{t}\) ein vorgeschriebenes Vorzeichen erhält. Die Formel \Go{de-q-F37-8-7}{(7.)} stellt daher ebenfalls \emph{alle} Lösungen der Aufgabe dar.

Ist \(\nu\) einer der Indices 0, 1, 2, 3 und sind \(\alpha_\nu\), \(\beta_\nu\), \(\gamma_\nu\) drei dieser Zahlen, die entweder alle von \(\nu\) und unter einander verschieden sind, oder von denen einer gleich \(\nu\), die beiden andern einander gleich sind, so entsprechen jedem der vier Indices \(\nu\) 16 Tripel \(\alpha_\nu\), \(\beta_\nu\), \(\gamma_\nu\). Dann ist nach \Go{de-q-F37-1-21}{(21.)} \Go{de-F37-s1}{§ 1} \(f(a_{\alpha_0},\penalty300  b_{\beta_0},\penalty300  c_{\gamma_0}) = 0\), und wenn \(\nu\) von Null verschieden ist, nach \Go{de-q-F37-5-15}{(15.)} \Go{de-F37-s5}{§ 5} und \Go{de-q-F37-8-1}{(1.)}
\[f(a_{\alpha_\nu}, b_{\beta_\nu}, c_{\gamma_\nu}) = \frac{m_\nu}{32} R'(a_{\alpha_\nu}) R'_1(b_{\beta_\nu}) R'_2(c_{\gamma_\nu}). \tag{8.}\]
Durch Partialbruchzerlegung ergiebt sich daher
\[\frac{32 f(x, y, z)}{R(x) R_1(y) R_2(z)} = \sum\limits_{\nu}{}_1^3 m_\nu \left( \sum \frac{1}{(x - a_{\alpha_\nu})(y - b_{\beta_\nu})(z - c_{\gamma_\nu})} \right). \tag{9.}\]

\Head{\SecMark{F37-s9}{§ 9. Zweite Methode}§ 9.}
\Head{Zweite Methode.}
Die eben behandelte Aufgabe will ich jetzt auf einem andern Wege lösen, auf dem sich zugleich ein neuer Beweis für die Uebereinstimmung der Invarianten von \(R\) und \(R_1\) ergiebt. Wenn die Discriminante der Function \(R(x)\) nicht verschwindet, so sind nach \Go{de-q-F37-5-24}{(24.)} \Go{de-F37-s5}{§ 5} ihre drei quadratischen Covarianten \(X_1\), \(X_2\), \(X_3\) linear unabhängig, und mithin kann man jede quadratische Function von \(x\) auf die Form \(\sum C_\alpha X_\alpha\) bringen. Sind also \(Y_1\), \(Y_2\), \(Y_3\) die quadratischen Covarianten von \(R_1(y)\), so kann man
\[F(x, y) = \sum c_{\alpha\beta} \sqrt{m_\alpha} \sqrt{m'_\beta} X_\alpha Y_\beta\]
setzen, wo \(m'_\alpha\) für \(R_1\) dieselbe Bedeutung hat, wie \(m_\alpha\) für \(R\). Nach Gleichung \Go{de-q-F37-5-16}{(16.)} \Go{de-F37-s5}{§ 5} ist dann
\[R = \sum\limits_{\beta} (\sum\limits_{\alpha} c_{\alpha\beta} \sqrt{m_\alpha} X_\alpha)^2.\] \NFolio{F37}{158}Nach \Go{de-q-F37-5-10}{(10.)} \Go{de-F37-s5}{§ 5} ist aber
\[R = -\sum m_\alpha e_\alpha X_\alpha^2,\]
und es besteht zwischen den drei Functionen \(X_\alpha\) die quadratische Gleichung \(\sum m_\alpha X_\alpha^2 = 0\) und nicht noch eine zweite, weil diese Functionen sonst nur um constante Factoren von einander verschieden wären. Daher ergiebt sich eine identische Gleichung von der Form
\[\sum\limits_{\lambda} (\sum\limits_{\alpha} c_{\alpha\lambda} x_\alpha)^2 = -\sum e_\alpha x_\alpha^2 + s \sum x_\alpha^2,\]
wo \(s\) eine Constante ist und \(x_1\), \(x_2\), \(x_3\) unabhängige Variabeln sind, oder es ist
\[\sum\limits_{\lambda} c_{\alpha\lambda}^2 = s - e_\alpha, \quad \sum\limits_{\lambda} c_{\alpha\lambda} c_{\beta\lambda} = 0.\]
Analog ergiebt sich aus der Bedingung, dass die Determinante von \(F\) in Bezug auf \(x\) gleich \(R_1\) sein soll,
\[\sum\limits_{\varkappa} c_{\varkappa\alpha}^2 = s' - e'_\alpha, \quad \sum\limits_{\varkappa} c_{\varkappa\alpha} c_{\varkappa\beta} = 0.\]
Daraus folgt zunächst \(\sum\limits_{\varkappa, \lambda} c_{\varkappa\lambda}^2 = 3s = 3s'\), und ferner
\[\sum\limits_{\varkappa, \lambda} c_{\varkappa\beta} c_{\alpha\lambda} c_{\varkappa\lambda} = \sum\limits_{\varkappa} c_{\varkappa\beta} (\sum\limits_{\lambda} c_{\alpha\lambda} c_{\varkappa\lambda}) = c_{\alpha\beta}(s - e_\alpha) = \sum\limits_{\lambda} c_{\alpha\lambda} (\sum\limits_{\varkappa} c_{\varkappa\beta} c_{\varkappa\lambda}) = c_{\alpha\beta}(s - e'_\beta)\]
und mithin \((e_\alpha - e'_\beta) c_{\alpha\beta} = 0\), also entweder \(e_\alpha = e'_\beta\) oder \(c_{\alpha\beta} = 0\). Ist \(e_1 = e'_1\), so sind \(e_2 - e'_1\), \(e_3 - e'_1\), \(e_1 - e'_2\), \(e_1 - e'_3\) von Null verschieden. Daher kann in jeder Zeile und Colonne der Determinante \(|c_{\alpha\beta}|\) höchstens ein Element von Null verschieden sein. Indem man die Wurzeln der charakteristischen Gleichung von \(R(x)\) in passender Reihenfolge mit \(e_1\), \(e_2\), \(e_3\) bezeichnet, kann man erreichen, dass \(c_{\alpha\beta} = 0\) ist, wenn \(\alpha\) von \(\beta\) verschieden ist. Dann reduciren sich die entwickelten Gleichungen auf \(c_{\alpha\alpha}^2 = s - e_\alpha = s - e'_\alpha\). Daher ist \(e_\alpha = e'_\alpha\) und \(R\) und \(R_1\) haben gleiche Invarianten. Ferner ist\FA{q-F37-9-1}
\[F(x, y) = \sum\limits_{\alpha}{}_1^3 m_\alpha \sqrt{s - e_\alpha} X_\alpha Y_\alpha, \tag{1.}\]
und diese Function hat in der That in Bezug auf \(x\) und \(y\) die Determinanten \(R_1\) und \(R\), welches auch der Werth von \(s\) und die Vorzeichen der Wurzeln \(\sqrt{s - e_\alpha}\) seien.

Sind\FA{q-F37-9-2}
\[F(x, y) = \sum m_\alpha q_\alpha X_\alpha Y_\alpha \tag{2.}\]
und\FA{q-F37-9-3}
\[F'(x, y) = \sum m_\alpha q'_\alpha X_\alpha Y_\alpha \tag{3.}\]
zwei biquadratische Formen, so ist die in \Go{de-F37-s7}{§ 7} \Go{de-q-F37-7-20}{(20.)} definirte biquadratische \NFolio{F37}{159}Covariante
\[16(F, F') = -m_2 m_3 (q_2 q'_3 + q_3 q'_2) \frac{\partial(X_2, X_3)}{\partial(x, x_1)} \frac{\partial(Y_2, Y_3)}{\partial(y, y_1)} + \cdots,\]
also nach \Go{de-q-F37-5-25}{(25.)} \Go{de-F37-s5}{§ 5}\FA{q-F37-9-4}
\[(F, F') = m_1(q_2 q'_3 + q_3 q'_2) X_1 Y_1 + m_2(q_3 q'_1 + q_1 q'_3) X_2 Y_2 + m_3(q_1 q'_2 + q_2 q'_1) X_3 Y_3. \tag{4.}\]
Wendet man daher auf die Function \Go{de-q-F37-9-2}{(2.)} die Formeln \Go{de-q-F37-7-21}{(21.)} und \Go{de-q-F37-7-22}{(22.)} \Go{de-F37-s7}{§ 7} an, so erhält man\FA{q-F37-9-5}
\[G(x, y) = m_1 q_2 q_3 X_1 Y_1 + m_2 q_3 q_1 X_2 Y_2 + m_3 q_1 q_2 X_3 Y_3 \tag{5.}\]
und
\[H(x, y) = m_1 q_1 (2q_2^2 + 2q_3^2 - 3s) X_1 Y_1 + \cdots.\]
Wenn für gewisse Werthe von \(q_1\), \(q_2\), \(q_3\) die Function \(F\) das Quadrat einer bilinearen Function ist, so giebt es eine Constante \(n\), für welche die Gleichungen \Go{de-q-F37-4-4}{(4.)} \Go{de-F37-s4}{§ 4} bestehen, also
\[q_2 q_3 = -n q_1, \quad q_3 q_1 = -n q_2, \quad q_1 q_2 = -n q_3\]
ist. Nun kann \(n\) nicht Null sein. Denn sonst verschwänden zwei der Grössen \(q_\alpha\), es wäre \(F = m_\gamma q_\gamma X_\gamma Y_\gamma\), und mithin wären \(X_\gamma\) und \(Y_\gamma\) Quadrate. Daher muss \(q_1 = \pm q_2 = \pm q_3\) sein. Sind wieder \(q_1\), \(q_2\), \(q_3\) willkürliche Grössen, und ist \(f(x,\penalty300  y,\penalty300  z) = F z^2 + 2 G z + H\) ein Quadrat, so muss \(z\) zwei Gleichungen befriedigen, deren eine
\[z^2 q_1 + 2 z q_2 q_3 + q_1 (2q_2^2 + 2q_3^2 - 3s) = \pm (z^2 q_2 + 2 z q_3 q_1 + q_2 (2q_3^2 + 2q_1^2 - 3s))\]
ist oder
\[(z^2 - 3s + 2q_3^2)^2 - 4(q_3 z + q_1 q_2)^2 = 0\]
oder
\[z^4 - 6 s z^2 - 8 q_1 q_2 q_3 z + 9 s^2 + 4 q_3^4 - 4 q_1^2 q_2^2 - 12 q_3^2 s = 0.\]
Da es aber wirklich vier Werthe von \(z\) giebt, für die \(f\) ein Quadrat wird, so ist die andere Gleichung mit dieser identisch, und mithin ist
\[4 q_3^4 - 4 q_1^2 q_2^2 - 12 q_3^2 s = 4 q_2^4 - 4 q_1^2 q_3^2 - 12 q_2^2 s.\]
Aus dieser Relation und aus der Vergleichung der abgeleiteten Gleichung mit \(\varrho(z)\) ergiebt sich\FA{q-F37-9-6}
\[3s = q_1^2 + q_2^2 + q_3^2, \quad t = -2 q_1 q_2 q_3, \quad u = q_1^4 + q_2^4 + q_3^4 - 2 q_2^2 q_3^2 - 2 q_3^2 q_1^2 - 2 q_1^2 q_2^2 \tag{6.}\]
und folglich\FA{q-F37-9-7}
\[H(x, y) = m_1 q_1 (q_2^2 + q_3^2 - q_1^2) X_1 Y_1 + \cdots \tag{7.}\] \NFolio{F37}{160}und
\[\left\{ \begin{aligned} \varrho(z) &= \begin{vmatrix} -z & q_1 & q_2 & q_3 \\ q_1 & -z & q_3 & q_2 \\ q_2 & q_3 & -z & q_1 \\ q_3 & q_2 & q_1 & -z \end{vmatrix} \\ &= (z - q_1 - q_2 - q_3)(z - q_1 + q_2 + q_3)(z + q_1 - q_2 + q_3)(z + q_1 + q_2 - q_3). \end{aligned} \right. \tag{8.}\]
Betrachtet man \(q_1\), \(q_2\), \(q_3\) als Variable, so kann man die Gleichungen \Go{de-q-F37-9-2}{(2.)}, \Go{de-q-F37-9-5}{(5.)} und \Go{de-q-F37-9-7}{(7.)} dahin zusammenfassen, dass
\[-4 f(x, y, z) = \sum m_\alpha \frac{\partial \varrho(z)}{\partial q_\alpha} X_\alpha Y_\alpha \tag{9.}\]
ist.

Kehren wir nun zu der biquadratischen Function \Go{de-q-F37-9-1}{(1.)} zurück, so ist die in sie eingehende willkürliche Constante \(s\) nach \Go{de-q-F37-9-6}{(6.)} ihre quadratische Invariante und
\[t = -2 \Pi \sqrt{s - e_\alpha} \tag{10.}\]
ihre kubische Invariante, und wenn man den Quadratwurzeln \(\sqrt{s - e_\alpha}\) alle mit dieser Relation verträglichen Vorzeichen ertheilt, so stellt die Formel \Go{de-q-F37-9-1}{(1.)} die vier Functionen \(F\) dar, welche die vorgeschriebenen Covarianten \(R\) und \(R_1\) und Invarianten \(s\) und \(t\) haben. Da durch eine der linearen Substitutionen, welche \(R\) in sich selbst transformiren, die Covarianten \(X_\alpha\), \(X_\beta\), \(X_\gamma\) in \(X_\alpha\), \(-X_\beta\), \(-X_\gamma\) übergehen, so sind jene vier Functionen \(F\) einander äquivalent. Ist der Ausdruck \Go{de-q-F37-9-1}{(1.)} eine derselben, so ist eine der drei andern
\[m_\alpha \sqrt{s - e_\alpha} X_\alpha Y_\alpha - m_\beta \sqrt{s - e_\beta} X_\beta Y_\beta - m_\gamma \sqrt{s - e_\gamma} X_\gamma Y_\gamma = 2 m_\alpha \sqrt{s - e_\alpha} X_\alpha Y_\alpha - F.\]
Durch Auflösung der Gleichungen \Go{de-q-F37-9-2}{(2.)}, \Go{de-q-F37-9-5}{(5.)} und \Go{de-q-F37-9-7}{(7.)} erhält man aber, falls \(q_\alpha = \sqrt{s - e_\alpha}\) ist,\FA{q-F37-9-11}
\[-2 X_\alpha Y_\alpha = \sqrt{s - e_\alpha} (s + 2 e_\alpha) F + \frac{t}{\sqrt{s - e_\alpha}} G + \sqrt{s - e_\alpha} H. \tag{11.}\]
Daher ist der erhaltene Ausdruck gleich
\[-\frac{m_\alpha}{4(s - e_\alpha)} (F t^2 + 4 G t (s - e) + 4 H (s - e_\alpha)^2).\text{\Sic{f339}} \tag{12.}\]
Auch diese drei Formen gehören also der Schaar \(F \lambda^2 + 2 G \lambda \lambda_1 + H \lambda_1^2\) an und, wie im vorigen Paragraphen bemerkt ist, überhaupt alle biquadratischen Formen mit den Covarianten \(R\) und \(R_1\).

Setzt man in der Formel \Go{de-q-F37-9-11}{(11.)} \(X_\alpha = \sqrt{S - e_\alpha R}\), \(Y_\alpha = \sqrt{S_1 - e_\alpha R_1}\), erhebt sie dann ins Quadrat, und reducirt sie mit Hülfe der Gleichung\NFolio{F37}{161}
\[4e^3-g_2e-g_3=0,\]
so ergiebt sich daraus durch Coefficientenvergleichung\FA{q-F37-9-13}
\[\left\{\begin{aligned}4sSS_1&=(s^2F+tG+sH)^2+g_3(G^2-sF^2),\\4s(RS_1+SR_1)&=s(H-sF)^2-(tF+2sG)^2-g_3F^2.\end{aligned}\right.\tag{13.}\]
Mittelst derselben Gleichung kann man auch \(TT_1\) als kubische Function von \(F\), \(G\) und \(H\) darstellen. Endlich ergiebt sich aus der Gleichung \Go{de-q-F37-9-1}{(1.)}, dass \(F(x,y)\) durch die unimodularen Substitutionen \(X_\alpha(x,x')=0\), \(Y_\alpha(y,y')=0\) in sich selbst transformirt wird.

\Head{\SecMark{F37-s10}{§ 10. Anwendungen}§ 10.}
\Head{\Sperr{Anwendungen}.}
Die eben behandelte Aufgabe ist in der allgemeineren enthalten, eine triquadratische Function \(f(x,\penalty300 y,\penalty300 z)\) zu bestimmen, deren Determinanten in Bezug auf \(x\), \(y\), \(z\) gleich \(R_1R_2\), \(R_2R\), \(RR_1\) sind, wo \(R(x)\), \(R_1(y)\), \(R_2(z)\) gegebene Functionen vierten Grades mit gleichen Invarianten sind. Ist ihre gemeinsame Discriminante von Null verschieden, so muss, wie eben gezeigt, \(\frac{f}{\sqrt{R_2(z)}}=\sum m_\alpha\sqrt{Z-e_\alpha}X_\alpha Y_\alpha\) sein, wo \(Z\) eine Function von \(z\) ist, und ebenso \(\frac{f}{\sqrt{R_1(y)}}=\sum m_\alpha\sqrt{Y-e_\alpha}X_\alpha Z_\alpha\), wo \(Z_1\), \(Z_2\), \(Z_3\) die quadratischen Covarianten von \(R_2\) sind. Da zwischen den Functionen \(X_\alpha\) keine lineare Relation besteht, so folgt daraus \(\sqrt{R_2(z)(Z-e_\alpha)}Y_\alpha=\sqrt{R_1(y)(Y-e_\alpha)}Z_\alpha\). Daher ist \(\sqrt{R_2(z)(Z-e_\alpha)}=\varepsilon_\alpha Z_\alpha\), wo \(\varepsilon_\alpha\) eine Constante ist, und mithin\FA{q-F37-10-1}
\[f(x,y,z)=\sum\varepsilon_\alpha m_\alpha X_\alpha Y_\alpha Z_\alpha.\tag{1.}\]
Die Determinante dieser Function in Bezug auf \(z\) ist
\[R(x)R_1(y)=\sum\varepsilon_\alpha^2m_\alpha X_\alpha^2Y_\alpha^2=\sum\varepsilon_\alpha^2m_\alpha(S(x)-e_\alpha R(x))(S_1(y)-e_\alpha R_1(y)).\]
Da sich aber weder \(S\) von \(R\) noch \(S_1\) von \(R_1\) nur um einen constanten Factor unterscheidet, so ist
\[\sum m_\alpha\varepsilon_\alpha^2=0,\quad\sum m_\alpha e_\alpha\varepsilon_\alpha^2=0,\quad\sum m_\alpha e_\alpha^2\varepsilon_\alpha^2=1\]
und daher \(\varepsilon_\alpha^2=1\). Folglich stellt der Ausdruck \Go{de-q-F37-10-1}{(1.)} acht Functionen dar, die auch wirklich sämmtlich der Aufgabe genügen. Betrachtet man \(z\) als constant, so ist nach \Go{de-q-F37-10-6}{(6.)} § 7\Sic{f340} die Invariante \(\bar{t}\) der biquadratischen Function \(f(x,\penalty300 y,\penalty300 z)\) gleich \(-2\Pi(\varepsilon_\alpha Z_\alpha)=T_2(z)\Pi\varepsilon_\alpha\). Soll also \(\bar{t}=T_2(z)\) sein, so muss\FA{q-F37-10-2}
\[\varepsilon_1\varepsilon_2\varepsilon_3=1,\quad\varepsilon_\alpha^2=1\tag{2.}\] \NFolio{F37}{162}sein, und es giebt nur vier der Aufgabe genügende Functionen. Bei der Definition der Vorzeichen der quadratischen Covarianten \Go{de-q-F37-5-10}{(10.)} \Go{de-F37-s5}{§ 5} habe ich eine bestimmte Wurzel der Gleichung \(R=0\) bevorzugt. Sind \(a\), \(b\), \(c\) diese bevorzugten Wurzeln für die Functionen \(R\), \(R_1\), \(R_2\), so ist
\[64f(a,b,c)=R'(a)R_1'(b)R_2'(c)\sum\varepsilon_\alpha m_\alpha.\]
Ist \(f(x,\penalty300 y,\penalty300 z)\) die Function \Go{de-q-F37-1-15}{(15.)} \Go{de-F37-s1}{§ 1}, so ist \(f(a,\penalty300 b,\penalty300 c)=0\) und daher
\[\varepsilon_1=\varepsilon_2=\varepsilon_3=1\]
und\FA{q-F37-10-3}
\[f(x,y,z)=\sum m_\alpha X_\alpha Y_\alpha Z_\alpha.\tag{3.}\]
Von dieser Formel will ich jetzt eine Reihe von Anwendungen machen.

Nach Gleichung \Go{de-q-F37-9-4}{(4.)} \Go{de-F37-s9}{§ 9} ist, wenn \(\lambda\) und \(\mu\) zwei Parameter sind:
\[(f(x,y,\lambda),f(x,y,\mu))=m_1X_1Y_1(Z_2(\lambda)Z_3(\mu)+Z_3(\lambda)Z_2(\mu))+\cdots.\]
Nach \Go{de-q-F37-5-18}{(18.)} \Go{de-F37-s5}{§ 5} ist aber \(Z_2(\lambda)Z_3(\mu)+Z_3(\lambda)Z_2(\mu)\) die zweite Polare von \(2Z_2(\lambda)Z_3(\lambda)\). Folglich ist \((f(x,\penalty300 y,\penalty300 \lambda),\penalty300 f(x,\penalty300 y,\penalty300 \mu))\) die zweite Polare von
\[(f(x,y,\lambda),f(x,y,\lambda))=(\bar{F},\bar{F})=2\bar{G}(x,y).\]
Nach \Go{de-q-F37-7-16}{(16.)} \Go{de-F37-s7}{§ 7} ist mithin\FA{q-F37-10-4}
\[\left\{\begin{aligned}2\bar{\bar{G}}(x,y)=(f(x,y,\lambda),f(x,y,\mu))&=F(3s\lambda\mu(\lambda+\mu)-t(\lambda^2+\mu^2+4\lambda\mu)-u(\lambda+\mu))\\&+G(2\lambda^2\mu^2-2t(\lambda+\mu)-2u)+H(\lambda\mu(\lambda+\mu)-3s(\lambda+\mu)+2t).\end{aligned}\right.\tag{4.}\]
Durch Coefficientenvergleichung folgt daraus
\[\left\{\begin{aligned}(F,F)&=2G,&(G,G)&=-tF,&(H,H)&=2tH-2uG,\\-2(G,H)&=uF+2tG+3sH,&(H,F)&=-tF,&2(F,G)&=3sF+H.\end{aligned}\right.\tag{5.}\]
Bezeichnet man die simultane Invariante zweier quadratischen Functionen \(f\) und \(g\) von \(y\) mit \(\Delta_y(f,g)\), so ist nach \Go{de-q-F37-5-16}{(16.)} \Go{de-F37-s5}{§ 5}
\[\Delta_y(f(x,y,\lambda),f(x,y,\mu))=\sum m_\alpha X_\alpha^2Z_\alpha(\lambda)Z_\alpha(\mu)=\sum m_\alpha(S-e_\alpha R)Z_\alpha(\lambda)Z_\alpha(\mu)\]
und folglich nach \Go{de-q-F37-5-20}{(20.)} und \Go{de-q-F37-5-21}{(21.)} \Go{de-F37-s5}{§ 5}\FA{q-F37-10-6}
\[\Delta_y(f(x,y,\lambda),f(x,y,\mu))=R(x)\varrho(\lambda,\mu)-2S(x)(\lambda-\mu)^2,\tag{6.}\]
wo \(\varrho(\lambda,\mu)\) die zweite Polare von \(\varrho(\lambda)\) ist. Daraus ergiebt sich durch Coefficientenvergleichung\FA{q-F37-10-7}
\[\left\{\begin{aligned}\Delta_y(F,F)&=R,&\Delta_y(G,G)&=S-sR,&\Delta_y(H,H)&=uR,\\\Delta_y(G,H)&=tR,&\Delta_y(H,F)&=-2S-sR,&\Delta_y(F,G)&=0.\end{aligned}\right.\tag{7.}\]

Die simultane Invariante der drei quadratischen Formen \Go{de-q-F37-9-1}{(1.)}, \Go{de-q-F37-9-5}{(5.)} \NFolio{F37}{163}und \Go{de-q-F37-9-7}{(7.)} \Go{de-F37-s9}{§ 9} von \(y\) ist nach \Go{de-q-F37-5-24}{(24.)} \Go{de-F37-s5}{§ 5}\FA{q-F37-10-8}
\[\begin{vmatrix}\frac{\partial^2F}{\partial y^2}&\frac{\partial^2F}{\partial y\partial y_1}&\frac{\partial^2F}{\partial y_1^2}\\\frac{\partial^2G}{\partial y^2}&\frac{\partial^2G}{\partial y\partial y_1}&\frac{\partial^2G}{\partial y_1^2}\\\frac{\partial^2H}{\partial y^2}&\frac{\partial^2H}{\partial y\partial y_1}&\frac{\partial^2H}{\partial y_1^2}\end{vmatrix}=-8\begin{vmatrix}F&F_2&F_{22}\\G&G_2&G_{22}\\H&H_2&H_{22}\end{vmatrix}=16T(x).\tag{8.}\]
Daraus ergiebt sich eine für die Anwendungen wichtige Formel. Die Function \(F(x,b)\) ist ein Quadrat, und verschwindet daher nur für einen Werth \(x=a'\), aber von der zweiten Ordnung, so dass \(F(a',\penalty300 b)=F_1(a',\penalty300 b)=0\) ist. Da nun \(G=F_1F_2-FF_{12}\), \(2G_2=F_1F_{22}-F\frac{\partial F_{12}}{\partial y}\) ist, so ist auch
\[G(a',b)=G_2(a',b)=0\]
und folglich nach \Go{de-q-F37-10-8}{(8.)} \(2T(a')=-H(a',\penalty300 b)F_2(a',\penalty300 b)G_{22}(a',\penalty300 b)\). Da aber nach \Go{de-q-F37-10-7}{(7.)} \(2tR=2G_2H_2-GH_{22}-HG_{22}\), also \(2tR(a')=-H(a',\penalty300 b)G_{22}(a',\penalty300 b)\) und nach \Go{de-q-F37-1-6}{(6.)} \Go{de-F37-s1}{§ 1} \(R(a')=F_2(a',b)^2\) ist, so ergiebt sich\FA{q-F37-10-9}
\[T(a')=tF_2(a',b)^3.\tag{9.}\]
Bis auf das Vorzeichen erhält man diese Relation ohne weiteres aus den beiden Gleichungen \Go{de-q-F37-1-19}{(19.)} \Go{de-F37-s1}{§ 1} und \Go{de-q-F37-5-8}{(8.)} \Go{de-F37-s5}{§ 5} und der Gleichung \Go{de-q-F37-3-2}{(2.)} \Go{de-F37-s3}{§ 3}, nach welcher\FA{q-F37-10-10}
\[S(a')=sR(a')=sF_2(a',b)^2\tag{10.}\]
ist. Zu diesen Formeln kann man auch auf folgendem Wege gelangen: Da \(f(a,\penalty300 b,\penalty300 z)\) für \(z=c\) von der zweiten Ordnung verschwindet, so ist
\[F(a,b)c+G(a,b)=0.\]
Nun ist aber
\[\begin{aligned}F(a,b)&=F(a',b)+2F_1(a',b)(a-a')+F_{11}(a',b)(a-a')^2,\\G(a,b)&=G(a',b)+2G_1(a',b)(a-a')+G_{11}(a',b)(a-a')^2\end{aligned}\]
und daher, weil
\[2G_1=F_2F_{11}-F\frac{\partial F_{12}}{\partial x},\quad G_{11}=F_{11}F_{12}-F_1\frac{\partial F_{12}}{\partial x}\]
ist,
\[F(a,b)=F_{11}(a',b)(a-a')^2,\quad G(a,b)=F_{11}(a',b)(a-a')(F_2(a',b)+F_{12}(a',b)(a-a')).\]
Folglich ist
\[c=\frac{F_2(a',b)}{a'-a}-F_{12}(a',b).\] \NFolio{F37}{164}Da aber nach \Go{de-q-F37-1-6}{(6.)} \Go{de-F37-s1}{§ 1}
\[R(a')=F_2(a',b)^2,\quad R'(a')=4F_2(a',b)F_{12}(a',b)\]
ist, so ist
\[F_2(a',b)c=\frac{R(a')}{a'-a}-\frac{1}{4}R'(a')=\frac{R_{31}(a',a)}{a'-a}.\]
Nach \Go{de-q-F37-5-50}{(50.)} \Go{de-F37-s5}{§ 5} genügt dieser Ausdruck der Gleichung
\[Z^4-6S(a')Z^2+4T(a')Z+g_2R(a')^2-3S(a')^2=0.\]
Vergleicht man diese mit der Gleichung \(\varrho(z)=0\), der \(c\) genügt, so erhält man die Formeln \Go{de-q-F37-10-9}{(9.)} und \Go{de-q-F37-10-10}{(10.)}.

Bezeichnet man die quadratische Invariante \(s\) einer biquadratischen Form \(F(x,y)\) mit \([F,F]\), so ist, wenn \(F\) und \(G\) zwei biquadratische Formen sind, \([F+\lambda G,F+\lambda G]\) eine quadratische Function von \(\lambda\), in der ich den Coefficienten von \(2\lambda\) mit \([F,\penalty300 G]=[G,\penalty300 F]\) bezeichne. Nach \Go{de-q-F37-9-6}{(6.)} \Go{de-F37-s9}{§ 9} ist diese simultane Invariante für die beiden Formen \Go{de-q-F37-9-2}{(2.)} und \Go{de-q-F37-9-3}{(3.)} \Go{de-F37-s9}{§ 9} gleich \(\frac{1}{3}\sum q_\alpha q'_\alpha\). Daher ist
\[3[f(x,y,\lambda),f(x,y,\mu)]=\sum Z_\alpha(\lambda)Z_\alpha(\mu)\]
und folglich nach \Go{de-q-F37-5-22}{(22.)} \Go{de-F37-s5}{§ 5}
\[[f(x,y,\lambda),f(x,y,\mu)]=\sigma(\lambda,\mu)-\frac{1}{6}g_2(\lambda-\mu)^2.\tag{11.}\]
Durch Coefficientenvergleichung ergeben sich daraus die Formeln
\[\left\{\begin{aligned}[][F,F]&=s,&[G,G]&=s^2-\frac{1}{12}g_2,&[H,H]&=s^3-g_3,\\ [G,H]&=-\frac{1}{2}st,&[H,F]&=-\frac{1}{3}u,&[F,G]&=-\frac{1}{2}t,\end{aligned}\right.\tag{12.}\]
durch welche auch die Invarianten \(t\), \(u\), \(g_2\), \(g_3\) erklärt werden können.

Betrachtet man \(f(x,\penalty300 y,\penalty300 z)\) und \(f(\xi,\penalty300 \eta,\penalty300 z)\) als quadratische Functionen von \(z\), so ist nach \Go{de-q-F37-5-16}{(16.)} \Go{de-F37-s5}{§ 5} ihre simultane Invariante
\[Q=\sum m_\alpha X_\alpha(x)X_\alpha(\xi)Y_\alpha(y)Y_\alpha(\eta).\]
Derselbe Ausdruck ist auch die simultane Invariante der beiden quadratischen Formen (\Go{de-F37-s5}{§ 5} \Go{de-q-F37-5-43}{(43.)})\FA{q-F37-10-13}
\[\left\{\begin{aligned}\sum m_\alpha X_\alpha(x)X_\alpha(\xi)P_\alpha(z)&=2S(x,\xi)-2zR(x,\xi)+2(z^2-\frac{1}{12}g_2)(x-\xi)^2,\\\sum m_\alpha Y_\alpha(y)Y_\alpha(\eta)P_\alpha(z)&=2S_1(y,\eta)-2zR_1(y,\eta)+2(z^2-\frac{1}{12}g_2)(y-\eta)^2.\end{aligned}\right.\tag{13.}\]
Demnach ist
\[\left\{\begin{aligned}&G(x,y)G(\xi,\eta)-\frac{1}{2}F(x,y)H(\xi,\eta)-\frac{1}{2}H(x,y)F(\xi,\eta)\\=\;&R(x,\xi)R_1(y,\eta)-2S(x,\xi)(y-\eta)^2-2S_1(y,\eta)(x-\xi)^2+\frac{1}{3}g_2(x-\xi)^2(y-\eta)^2.\end{aligned}\right.\tag{14.}\]
Da ferner die Determinanten von \(f(x,\penalty300 y,\penalty300 z)\) und \(f(\xi,\penalty300 \eta,\penalty300 z)\) in Bezug auf \(z\) \NFolio{F37}{165}gleich \(R(x)R_1(y)\) und \(R(\xi)R_1(\eta)\) sind, so ist die Resultante dieser beiden quadratischen Functionen von \(z\) gleich \(Q^2-R(x)R_1(y)R(\xi)R_1(\eta)\), und da die Determinanten der beiden Functionen \Go{de-q-F37-10-13}{(13.)} gleich \(R(x)R(\xi)\) und \(R_1(y)R_1(\eta)\) sind, so ist ihre Resultante ebenfalls gleich \(Q^2-R(x)R(\xi)R_1(y)R_1(\eta)\). Es ergiebt sich also der merkwürdige Satz:

\emph{Die simultane Invariante und die Resultante der beiden quadratischen Functionen \(\frac{1}{2}f(x,\penalty300  y,\penalty300  z)\) und \(\frac{1}{2}f(\xi,\penalty300  \eta,\penalty300  z)\) der Variabeln \(z\) sind dieselben, wie die der Functionen}
\[S(x, \xi)-zR(x, \xi)+(z^2-\frac{1}{12}g_2)(x-\xi)^2 \quad \text{\emph{und}} \quad S_1(y, \eta)-zR_1(y, \eta)+(z^2-\frac{1}{12}g_2)(y-\eta)^2\]
\emph{und bleiben daher ungeändert, wenn man \(x\) mit \(\xi\), oder \(y\) mit \(\eta\) vertauscht.}

Indem man die im vorigen Paragraphen abgeleiteten Relationen auf die Function \Go{de-q-F37-10-3}{(3.)} anwendet, kann man die Invarianten und Covarianten jeder linearen Verbindung von \(F\), \(G\) und \(H\) berechnen. Setzt man
\[\bar{\bar{F}} = F(x, y)\lambda\mu+G(x, y)(\lambda+\mu)+H(x, y) = \sum m_\alpha X_\alpha Y_\alpha Z_\alpha(\lambda, \mu), \tag{15.}\]
wo \(Z_\alpha(\lambda, \mu)\) die Polare von \(Z_\alpha(\lambda)\) ist, so ist
\[\bar{\bar{R}}(x) = \varrho(\lambda, \mu)R(x)+(\lambda-\mu)^2S(x). \tag{16.}\]
Ebenso wie \(\bar{\bar{F}}\) die Polare der in \Go{de-F37-s7}{§ 7} untersuchten Function \(\bar{F}\) von \(\lambda\) ist, sind auch die Ausdrücke \(\bar{\bar{c}}_\alpha\), \(\bar{\bar{s}}-\bar{\bar{e}}_\alpha\), \(\bar{\bar{t}}\) und \(\bar{\bar{G}}\) die Polaren von \(\bar{c}_\alpha\), \(\bar{s}-\bar{e}_\alpha\), \(\bar{t}\) und \(\bar{G}\), welche in Bezug auf \(\lambda\) und \(\mu\) von gleichem Grade sind. Daher ist \(\bar{\bar{G}}\) durch die Formel \Go{de-q-F37-10-4}{(4.)} gegeben. Ferner ist
\[\left\{\begin{aligned} \bar{\bar{s}} &= \sigma(\lambda, \mu)+\frac{1}{12}g_2(\lambda-\mu)^2, \quad \bar{\bar{t}} = \tau(\lambda, \mu), \\ \bar{\bar{g}}_2 &= g_2\varrho(\lambda, \mu)^2-3g_3\varrho(\lambda, \mu)(\lambda-\mu)^2+\frac{1}{12}g_2^2(\lambda-\mu)^4, \end{aligned}\right. \tag{17.}\]
\[\left\{\begin{aligned} \bar{\bar{c}}_\alpha &= c_\alpha\lambda\mu+\frac{1}{2}(c_\alpha^2-3s)(\lambda+\mu)+c_\alpha^3-6c_\alpha s+3t, \\ \bar{\bar{c}}_\alpha-\bar{\bar{c}}_\beta &= \frac{1}{2}(c_\alpha-c_\beta)((\lambda-c_\gamma)(\mu-c_\delta)+(\lambda-c_\delta)(\mu-c_\gamma)), \end{aligned}\right. \tag{18.}\]
und wenn man
\[\left\{\begin{aligned} \Rho(\lambda) &= \frac{1}{12}\left(F\frac{\partial^2\varrho}{\partial\lambda_1^2}-2G\frac{\partial^2\varrho}{\partial\lambda_1\partial\lambda}+H\frac{\partial^2\varrho}{\partial\lambda^2}\right) = \quad 2\sum m_\alpha e_\alpha X_\alpha Y_\alpha Z_\alpha(\lambda), \\ \Sigma(\lambda) &= \frac{1}{12}\left(F\frac{\partial^2\sigma}{\partial\lambda_1^2}-2G\frac{\partial^2\sigma}{\partial\lambda_1\partial\lambda}+H\frac{\partial^2\sigma}{\partial\lambda^2}\right) = -2\sum m_\alpha(e_\alpha^2-\frac{1}{6}g_2)X_\alpha Y_\alpha Z_\alpha(\lambda) \end{aligned}\right. \tag{19.}\]
setzt,
\[\bar{\bar{H}}-\bar{\bar{s}}\,\bar{\bar{F}} = \varrho(\lambda, \mu)\Rho(\lambda, \mu)+(\lambda-\mu)^2\Sigma(\lambda, \mu), \tag{20.}\]
wo \(\Rho(\lambda, \mu)\) und \(\Sigma(\lambda, \mu)\) die Polaren der quadratischen Functionen \(\Rho(\lambda)\) und \(\Sigma(\lambda)\) sind. Die merkwürdigste Eigenschaft der betrachteten linearen Verbindungen \NFolio{F37}{166}besteht darin, dass, wenn
\[c_\alpha, \quad c'_\alpha = \frac{1}{2}(c_\alpha^2-3s), \quad c''_\alpha = c_\alpha^3-6c_\alpha s+3t\]
die correspondirenden Wurzeln der charakteristischen Gleichungen von \(F\), \(G\) und \(H\) sind, die lineare Function \(c_\alpha r+c'_\alpha r'+c''_\alpha r''\) die der charakteristischen Gleichung von \(rF+r'G+r''H\) ist.

\Head{\SecMark{F37-s11}{§ 11. R und R1 sind keine Quadrate}§ 11. \(R\) und \(R_1\) sind keine Quadrate.}
Die vier Functionen, welche der Ausdruck \Go{de-q-F37-10-1}{(1.)} \Go{de-F37-s10}{§ 10} unter der Bedingung \Go{de-q-F37-10-2}{(2.)} \Go{de-F37-s10}{§ 10} darstellt, sind die Wurzeln einer Gleichung vierten Grades
\[\frac{1}{16}g_6f^4-\frac{1}{4}lf^2-mf+n = 0.\]
Um dieselbe zu bilden, setze ich zur Abkürzung\FA{q-F37-11-1}
\[(S-\lambda R)(S_1-\lambda R_1)(S_2-\lambda R_2)+\frac{1}{4}RR_1R_2(4\lambda^3-g_2\lambda-g_3) = L\lambda^2-M\lambda+N, \tag{1.}\]
also
\[\begin{aligned} L &= R_1R_2S+R_2RS_1+RR_1S_2, \\ M &= S_1S_2R+S_2SR_1+SS_1R_2+\frac{1}{4}g_2RR_1R_2, \\ N &= SS_1S_2-\frac{1}{4}g_3RR_1R_2. \end{aligned}\]
Dann ist \(m = -8\Pi(X_\alpha Y_\alpha Z_\alpha)\), also
\[m = TT_1T_2. \tag{2.}\]
Ferner ist
\[\frac{1}{8}l = (e_2-e_3)^2(X_1Y_1Z_1)^2+\cdots,\]
also nach \Go{de-q-F37-11-1}{(1.)}
\[\frac{1}{8}l = (e_2-e_3)^2(Le_1^2-Me_1+N)+\cdots.\]
Dieser Ausdruck entsteht aus \((e_2-e_3)^2(\lambda-e_1\lambda_1)^2+\cdots\), indem man \(\lambda_1^2\), \(2\lambda_1\lambda\), \(\lambda^2\) durch \(L\), \(M\), \(N\) ersetzt. Diese Summe ist aber die \emph{Hesse}sche Covariante der kubischen Function \(\varphi(\lambda)\)
\[\frac{1}{32}\left(\left(\frac{\partial^2\varphi}{\partial\lambda\partial\lambda_1}\right)^2-\frac{\partial^2\varphi}{\partial\lambda^2}\frac{\partial^2\varphi}{\partial\lambda_1^2}\right) = \frac{1}{8}(12g_2\lambda^2+36g_3\lambda\lambda_1+g_2^2\lambda_1^2),\]
und mithin ist
\[l = g_2^2L+18g_3M+12g_2N. \tag{3.}\]
Endlich ist
\[\frac{1}{16}g_6n = \Pi((e_2-e_3)\sqrt{Le_1^2-Me_1+N}\pm(e_3-e_1)\sqrt{Le_2^2-Me_2+N}\pm(e_1-e_2)\sqrt{Le_3^2-Me_3+N}).\]
Betrachtet man \(L\), \(M\), \(N\) als unabhängige Variabeln, so ist dies Product eine ganze homogene Function zweiten Grades derselben, welche verschwindet, \NFolio{F37}{167}wenn \(M^2-4LN = 0\) ist. Denn dann ist \(L\lambda^2-M\lambda+N = (P\lambda+Q)^2\) und \((e_2-e_3)(Pe_1+Q)+(e_3-e_1)(Pe_2+Q)+(e_1-e_2)(Pe_3+Q) = 0\). Daher ist jener Ausdruck gleich \(k(M^2-4LN)\). Um \(k\) zu bestimmen, setze ich für \(L\), \(M\), \(N\) die Werthe \(12g_2\), \(-36g_3\), \(g_2^2\), so dass \(L\lambda^2-M\lambda+N = 8((e_2-e_3)^2(\lambda-e_1)^2+\cdots)\) wird und mithin \(Le_1^2-Me_1+N = 16(e_1-e_2)^2(e_1-e_3)^2\). Dann ergiebt sich \(k = \frac{1}{16}g_6\) und folglich
\[n = M^2-4LN. \tag{4.}\]
Demnach findet man zwischen der Function \(f\) und gewissen ihrer Covarianten die identische Gleichung\FA{q-F37-11-5}
\[\frac{1}{16}g_6f^4-\frac{1}{4}(g_2^2L+18g_3M+12g_2N)f^2-TT_1T_2f+M^2-4LN = 0, \tag{5.}\]
mit deren Hülfe sich leicht ein neuer Beweis für den Satz II, \Go{de-F37-s3}{§ 3} ergiebt. Dieselbe muss auch bestehen bleiben, wenn \(g_6 = 0\) wird. Dann reducirt sie sich auf die quadratische Gleichung\FA{q-F37-11-6}
\[\frac{1}{4}lf^2+mf-n = 0. \tag{6.}\]
Ist \(e_2 = e_3(= e)\), so wird
\[\frac{1}{16}l = (e-e_1)^2(Le^2-Me+N) = (e-e_1)^2(S-eR)(S_1-eR_1)(S_2-eR_2),\]
kann also nur verschwinden, wenn entweder die Wurzeln der Gleichung \(\varphi(\lambda) = 0\) alle drei einander gleich sind, oder wenn eine der drei Functionen \(R_\varkappa\) ein Quadrat ist. Tritt keiner dieser beiden Fälle ein, so hat die Aufgabe zwei und nur zwei Lösungen \(f\). Ist dagegen \(e_1 = e_2 = e_3 = 0\), also \(g_2 = g_3 = 0\), so reducirt sich die Gleichung \Go{de-q-F37-11-5}{(5.)} auf eine vom ersten Grade \(mf-n = 0\), und wenn \(a\), \(b\), \(c\) die einfachen und \(a'\), \(b'\), \(c'\) die dreifachen Wurzeln der Gleichungen \(R = 0\), \(R_1 = 0\), \(R_2 = 0\) sind, so ist
\[\left\{\begin{gathered} -32\ldotp 81R'(a)R'_1(b)R'_2(c)f(x, y, z) \\ = \Pi(\sqrt{R''_1(b)R''_2(c)(x-a)(y-b')(z-c')}\pm\sqrt{R''_2(c)R''(a)(y-b)(z-c')(x-a')} \\ \pm\sqrt{R''(a)R''_1(b)(z-c)(x-a')(y-b')}). \end{gathered}\right. \tag{7.}\]
Ist keine der drei Functionen \(R_\varkappa\) ein Quadrat, ist also \(f\) unzerlegbar, so ist \(m\) von Null verschieden, und die Aufgabe hat eine und nur eine Lösung. Ist \(f\) aber zerlegbar, so verschwinden alle Coefficienten der Gleichung \Go{de-q-F37-11-5}{(5.)}.

Bei der Herleitung dieser Gleichung ist von der Bedeutung der Ausdrücke \(R_\varkappa\) und \(S_\varkappa\) kein Gebrauch gemacht worden. Daher erhält man die beiden Wurzeln der Gleichung \Go{de-q-F37-11-6}{(6.)}, indem man in der Formel \Go{de-q-F37-10-1}{(1.)} \Go{de-F37-s10}{§ 10}
\[f = \sum\frac{\sqrt{S-e_\alpha R}\sqrt{S_1-e_\alpha R_1}\sqrt{S_2-e_\alpha R_2}}{(e_\alpha-e_\beta)(e_\alpha-e_\gamma)}\] \NFolio{F37}{168}\(e_2 = e_3 = e\) werden lässt. Von den vier durch diese Formel dargestellten Ausdrücken werden dann zwei unendlich gross, die beiden andern aber gleich
\[f = m_1X_1Y_1Z_1\pm\left[D_\lambda\frac{\sqrt{S-\lambda R}\sqrt{S_1-\lambda R_1}\sqrt{S_2-\lambda R_2}}{\lambda-e_1}\right]_{\lambda = e}. \tag{8.}\]
Lässt man endlich \(e_1\), \(e_2\), \(e_3\) alle drei gleich Null werden, so bleibt von den vier Ausdrücken nur einer endlich
\[f = \frac{1}{2}[D_\lambda^2\sqrt{(S-\lambda R)}\sqrt{S_1-\lambda R_1}\sqrt{S_2-\lambda R_2}]_{\lambda = 0}. \tag{9.}\]
Man kann die drei Fälle zusammenfassen, indem man
\[f = \sum\limits_{e}\left[\frac{4\sqrt{S-\lambda R}\sqrt{S_1-\lambda R_1}\sqrt{S_2-\lambda R_2}}{\varphi(\lambda)}\right]_{(\lambda-e)^{-1}} \tag{10.}\]
setzt, wo \(e\) die Wurzeln der Gleichung \(\varphi(\lambda) = 0\) durchläuft.

Will man den eben ausgeführten Grenzübergang vermeiden, so muss man die Formel \Go{de-q-F37-10-1}{(1.)} \Go{de-F37-s10}{§ 10} so umgestalten, dass in ihr keine verschwindenden Nenner mehr auftreten, falls die Grössen \(e_\alpha\) alle oder zum Theil einander gleich werden. In dem betrachteten Falle hat jede der drei Gleichungen \(R_\varkappa = 0\) wenigstens eine einfache Wurzel. Ist \(c\) eine einfache Wurzel der Gleichung \(R_2(z) = 0\), so geht \(R\) durch die Substitution \(\sqrt{f(x, y, c)} = 0\) in \(R_1\) über. Wie leicht zu sehen, entspricht dabei einer einfachen Wurzel \(a\) der Gleichung \(R = 0\) eine einfache Wurzel \(b\) der Gleichung \(R_1 = 0\). Nach \Go{de-q-F37-5-12}{(12.)} \Go{de-F37-s5}{§ 5} ist dann
\[\frac{1}{64}R'(a)R'_1(b)R'_2(c)f(x, y, z) = \sum m_\alpha X_\alpha(x)X_\alpha(a)Y_\alpha(y)Y_\alpha(b)Z_\alpha(z)Z_\alpha(c).\]
Nach \Go{de-q-F37-5-19}{(19.)} \Go{de-F37-s5}{§ 5} ist aber
\[X_\alpha(x)X_\alpha(a) = S(x, a)-e_\alpha R(x, a)-2(e_\alpha^2-\frac{1}{12}g_2)(x-a)^2\]
und mithin
\[\left\{\begin{gathered} \frac{1}{64}R'(a)R'_1(b)R'_2(c)f(x, y, z) \\ = -2(x-a)^2(S_1(y, b)S_2(z, c)+\frac{1}{6}g_2R_1(y, b)R_2(z, c))-\cdots \\ +S(x, a)(R_1(y, b)R_2(z, c)+\frac{1}{3}g_2(y-b)^2(z-c)^2)+\cdots \\ -g_3(R(x, a)(y-b)^2(z-c)^2+\cdots)-\frac{1}{6}g_2^2(x-a)^2(y-b)^2(z-c)^2. \end{gathered}\right. \tag{11.}\]

Ersetzt man in den obigen Rechnungen \(R_2\), \(S_2\), \(T_2\) und \(f\) durch \(1\), \(s\), \(t\) und \(F\), so erhält man diejenigen biquadratischen Functionen \(F(x, y)\), welche in Bezug auf \(x\) und \(y\) die Determinanten \(R_1\) und \(R\) haben und die Invarianten \(s\) und \(t\) besitzen. Ist weder \(R\) noch \(R_1\) ein Quadrat, so giebt es solcher Functionen 4, 2 oder 1, je nachdem die Gleichung \(\varphi(\lambda) = 0\) drei, zwei oder eine Wurzel hat.

\NFolio{F37}{169}\Head{\SecMark{F37-s12}{§ 12. R und R1 sind Quadrate}§ 12.}
\Head{\(R\) und \(R_1\) sind Quadrate.}
Sind \(R\) und \(R_1\) Quadrate, so lässt sich \(F\) in zwei Factoren zerlegen
\[F(x, y) = 2XY, \tag{1.}\]
die bilineare Functionen von \(x\) und \(y\) sind,\FA{q-F37-12-2}
\[X = pxy+p'x+p''y+p''', \quad Y = qxy+q'x+q''y+q'''. \tag{2.}\]
Da die Determinante der quadratischen Form \(2(\alpha x+\beta x_1)(\gamma x+\delta x_1)\) gleich \((\alpha\delta-\beta\gamma)^2\) ist, so sind \(R\) und \(R_1\) die Quadrate der Functionaldeterminanten\FA{q-F37-12-3}
\[\frac{\partial(X, Y)}{\partial(y, y_1)} = f(x), \quad \frac{\partial(X, Y)}{\partial(x, x_1)} = f_1(y). \tag{3.}\]
Die Aufgabe, alle biquadratischen Functionen \(F\) zu bestimmen, deren Determinanten in Bezug auf \(y\) und \(x\) die gegebenen Functionen\FA{q-F37-12-4}
\[R(x) = f(x)^2, \quad R_1(y) = f_1(y)^2 \tag{4.}\]
sind, reducirt sich also auf folgende: Sind zwei quadratische Functionen
\[f(x) = ax^2+2bx+c, \quad f_1(y) = a'y^2+2b'y+c' \tag{5.}\]
gegeben, zwei bilineare Functionen \Go{de-q-F37-12-2}{(2.)} zu bestimmen, deren Functionaldeterminanten \Go{de-q-F37-12-3}{(3.)} gleich \(f\) und \(f_1\) (oder gleich \(f\) und \(-f_1\)) sind. Wegen des Zusammenhanges dieser Aufgabe mit dem Problem, das \emph{Gauss} in der fünften Section der Disqu. Arithm. behandelt hat, will ich darauf etwas näher eingehen.

Zur Berechnung der Unbekannten \(p\), \(p'\), \(\ldots\) \(q'''\) hat man die Gleichungen\FA{q-F37-12-6}
\[\left\{\begin{aligned} pq'-p'q &= a, & pq''-p''q &= a', & pq'''-p'''q &= b'+b, \\ p''q'''-p'''q'' &= c, & p'q'''-p'''q' &= c', & p'q''-p''q' &= b'-b. \end{aligned}\right. \tag{6.}\]
Zwischen diesen sechs Determinanten besteht aber die Relation
\[ac-a'c'+(b'+b)(b'-b) = 0.\]
Die Aufgabe ist also nur lösbar, wenn \(f\) und \(f_1\) gleiche Determinanten\FA{q-F37-12-7}
\[D = b^2-ac = b'^2-a'c' \tag{7.}\]
haben. Da die Invarianten der Function vierten Grades \(f(x)^2\) gleich\FA{q-F37-12-8}
\[g_2 = \frac{4}{3}D^2, \quad g_3 = -\frac{8}{27}D^3 \tag{8.}\]
sind, so enthält für den betrachteten Fall die Gleichung \Go{de-q-F37-12-7}{(7.)} den Satz von der Uebereinstimmung der Invarianten der Functionen \(R\) und \(R_1\).

\NFolio{F37}{170}Setzt man
\[A = q'q''-qq''', \quad C = p'p''-pp''', \quad 2B = pq'''+p'''q-p'q''-p''q', \tag{9.}\]
so ist
\[AX^2+2BXY+CY^2 = -\begin{vmatrix} qX-pY & q'X-p'Y \\ q''X-p''Y & q'''X-p'''Y \end{vmatrix}.\]
Zählt man in dieser Determinante die Elemente der ersten Zeile, mit \(x\) multiplicirt, zu denen der zweiten, und die Elemente der ersten Colonne, mit \(y\) multiplicirt, zu denen der zweiten, so wird das letzte Element
\[(qxy+q'x+q''y+q''')X-(pxy+p'x+p''y+p''')Y = 0.\]
Daher zerfällt die Determinante in zwei Factoren, von denen der eine
\[\begin{aligned} (qx+q'')X-(px+p'')Y &= \frac{\partial Y}{\partial y}\left(y\frac{\partial X}{\partial y}+\frac{\partial X}{\partial y_1}\right)-\frac{\partial X}{\partial y}\left(y\frac{\partial Y}{\partial y}+\frac{\partial Y}{\partial y_1}\right) \\ &= -\frac{\partial(X, Y)}{\partial(y, y_1)} = -f(x) \end{aligned}\]
und der andere \(-f_1(y)\) ist. So ergiebt sich die bekannte Identität
\[AX^2+2BXY+CY^2 = f(x)f_1(y). \tag{10.}\]
Betrachtet man \(y\) als constant, so geht demnach die quadratische Form \(AX^2+2BXY+CY^2\) durch die Substitution
\[X = \frac{\partial X}{\partial x}x+\frac{\partial X}{\partial x_1}x_1, \quad Y = \frac{\partial Y}{\partial x}x+\frac{\partial Y}{\partial x_1}x_1\]
in \(f_1(y)f(x)\) über. Daher ist die Determinante der letzteren \(Df_1^2\) gleich der der ersteren \(D\), mal dem Quadrate der Substitutionsdeterminante, die nach \Go{de-q-F37-12-3}{(3.)} gleich \(f_1\) ist. Also ist
\[B^2-AC = D. \tag{11.}\]
Für den Werth \(z = B\) verschwinden, weil
\[\varrho(B) = |p^{(\mu)}q^{(\nu)}+q^{(\mu)}p^{(\nu)}| \qquad (\mu, \nu = 0, 1, 2, 3)\]
ist, alle Unterdeterminanten dritten Grades der Determinante \Go{de-q-F37-1-4}{(4.)} \Go{de-F37-s1}{§ 1}, und daher ist\FA{q-F37-12-12}
\[FB^2+2GB+H = 0. \tag{12.}\]
Folglich ist \((BF+G)^2 = G^2-FH = RR_1\), also\FA{q-F37-12-13}
\[BF+G = ff_1 = AX^2+2BXY+CY^2. \tag{13.}\]
Dass das Vorzeichen richtig bestimmt ist, erkennt man aus dem speciellen Falle, wo \(G = 0\) ist. Dann zerfällt \(F\) und folglich auch \(X\) und \(Y\) in lineare Factoren von je einer Variabeln, und mithin ist \(A = C = 0\). Ist also für \NFolio{F37}{171}diesen Fall \(X = P\) und \(Y = Q\), so ist\FA{q-F37-12-14}
\[F(x, y) = 2PQ = \frac{f(x)f_1(y)}{\sqrt{D}}. \tag{14.}\]
Aus den Gleichungen \Go{de-q-F37-12-12}{(12.)} und \Go{de-q-F37-12-13}{(13.)} ergiebt sich
\[G = AX^2+CY^2, \quad H = -B(AX^2+BXY+CY^2).\text{\Sic{f341}} \tag{15.}\]
Die Wurzeln der Gleichung \(\varphi(\lambda) = 0\) sind nach \Go{de-q-F37-12-8}{(8.)}
\[e_1 = -\frac{2}{3}D, \quad e_2 = e_3 = \frac{1}{3}D. \tag{16.}\]
Nach Formel \Go{de-q-F37-7-7}{(7.)} \Go{de-F37-s7}{§ 7} ist aber \(B\) als Doppelwurzel der Gleichung \(\varrho(z) = 0\) gleich \(\sqrt{s-e_1}\), also ist \(s = e_1+B^2\). Durch den Coefficienten \(s\) und die Doppelwurzel \(B\) ist die Function \(\varrho(z)\) vollständig bestimmt,
\[\varrho(z) = (z-B)^2((z+B)^2-4AC), \tag{17.}\]
also ist
\[3s = B^2+2AC, \quad t = 2ABC, \quad s-e_1 = B^2, \quad s-e_2 = s-e_3 = AC. \tag{18.}\]
Ich gehe jetzt zur Lösung der oben gestellten Aufgabe über. Benutzt man \(X\) und \(Y\) als Functionszeichen, so sind die beiden Gleichungen \Go{de-q-F37-12-3}{(3.)} identisch mit\FA{q-F37-12-19}
\[\left\{\begin{aligned} X(x, y)Y(x, \eta)-X(x, \eta)Y(x, y) &= (y-\eta)f(x), \\ X(x, y)Y(\xi, y)-X(\xi, y)Y(x, y) &= (x-\xi)f_1(y). \end{aligned}\right. \tag{19.}\]
Sind \(f(x, \xi)\) und \(f_1(y, \eta)\) die Polaren von \(f(x)\) und \(f_1(y)\), so folgt daraus durch Polarenbildung
\[\begin{aligned} X(x, y)Y(\xi, \eta)+X(\xi, y)Y(x, \eta)-X(x, \eta)Y(\xi, y)-X(\xi, \eta)Y(x, y) &= 2f(x, \xi)(y-\eta), \\ X(x, y)Y(\xi, \eta)+X(x, \eta)Y(\xi, y)-X(\xi, y)Y(x, \eta)-X(\xi, \eta)Y(x, y) &= 2f_1(y, \eta)(x-\xi) \end{aligned}\]
und daraus durch Addition\FA{q-F37-12-20}
\[X(x, y)Y(\xi, \eta)-X(\xi, \eta)Y(x, y) = f(x, \xi)(y-\eta)+f_1(y, \eta)(x-\xi). \tag{20.}\]
Setzt man in dieser Gleichung \(x = \xi\) oder \(y = \eta\), so erhält man wieder die beiden Gleichungen \Go{de-q-F37-12-19}{(19.)}, und folglich ersetzt dieselbe die sämmtlichen Gleichungen \Go{de-q-F37-12-6}{(6.)}.

Ich mache jetzt die Voraussetzung, dass keine der beiden gegebenen Functionen \(f\) und \(f_1\) identisch verschwindet. Dann können sich \(X\) und \(Y\) nicht nur um einen constanten Factor von einander unterscheiden. Wären also diese bilinearen Functionen bekannt, so könnte man zwei Werthepaare \(x'\), \(y'\) und \(x''\), \(y''\) so bestimmen, dass (nachdem man homogen gemacht hat)\FA{q-F37-12-21}
\[X(x', y') = 0, \quad Y(x', y') = N, \quad X(x'', y'') = -N, \quad Y(x'', y'') = 0 \tag{21.}\] \NFolio{F37}{172}wird, wo \(N\) eine von Null verschiedene Constante ist. Setzt man diese Werthepaare für \(\xi\), \(\eta\) in \Go{de-q-F37-12-20}{(20.)} ein, so erhält man
\[\begin{aligned} NX(x, y) &= f(x, x')(y-y')+f_1(y, y')(x-x'), \\ NY(x, y) &= f(x, x'')(y-y'')+f_1(y, y'')(x-x''). \end{aligned}\]
Diese Ausdrücke erfüllen zwei der Gleichungen \Go{de-q-F37-12-21}{(21.)} identisch. Damit auch die beiden andern erfüllt seien, muss
\[N^2 = f(x', x'')(y'-y'')+f_1(y', y'')(x'-x'')\]
sein. Diese Entwicklung lässt sich nun umkehren und führt dann zur Lösung der gestellten Aufgabe: Setzt man nämlich
\[f(x, y; \xi, \eta) = f(x, \xi)(y-\eta)+f_1(y, \eta)(x-\xi), \tag{22.}\]
und sind \(x'\), \(y'\), \(x''\), \(y''\) willkürliche Constanten, die nur der Beschränkung unterliegen, dass \(f(x',\penalty300  y'; x'',\penalty300  y'')\) von Null verschieden ist, so befriedigen die Functionen\FA{q-F37-12-23}
\[X = \frac{f(x, y; x', y')}{\sqrt{f(x', y'; x'', y'')}}, \quad Y = \frac{f(x, y; x'', y'')}{\sqrt{f(x', y'; x'', y'')}} \tag{23.}\]
die Gleichung \Go{de-q-F37-12-20}{(20.)} identisch. Denn zunächst ist
\[f(x, y; \xi, \eta) = -f(\xi, \eta; x, y), \tag{24.}\]
also \(f(x,\penalty300  y; x,\penalty300  y) = 0\). Daraus ergiebt sich die identische Gleichung\FA{q-F37-12-25}
\[\left\{\begin{gathered} f(x, y; \xi, \eta)f(x', y'; x'', y'')+f(x, y; x', y')f(x'', y''; \xi, \eta) \\ +f(x, y; x'', y'')f(\xi, \eta; x', y') \\ = ((b'^2-a'c')-(b^2-ac))\begin{vmatrix} xy & x & y & 1 \\ \xi\eta & \xi & \eta & 1 \\ x'y' & x' & y' & 1 \\ x''y'' & x'' & y'' & 1 \end{vmatrix}. \end{gathered}\right. \tag{25.}\]
Denn als Function von \(x\) und \(y\) ist die linke Seite eine bilineare Form, welche für die Werthepaare \(\xi\), \(\eta\) und \(x'\), \(y'\) und \(x''\), \(y''\) verschwindet. Sie kann sich daher von der Determinante nur um einen Factor unterscheiden, der von \(x\), \(y\) unabhängig ist. Ebenso erkennt man, dass dieser Factor von den übrigen Variabelnpaaren unabhängig ist. Macht man nun die Ausdrücke homogen und setzt dann \(x = y = 1\), \(x_1 = y_1 = 0\); \(\xi = \eta_1 = 1\), \(\xi_1 = \eta = 0\) u. s. w., so werden in der Determinante die Elemente der Diagonale \(1\), die übrigen \(0\). Ferner wird
\[\begin{aligned} f(x, y; \xi, \eta) &= a, & f(x, y; x', y') &= a', & f(x, y; x'', y'') &= b'+b, \\ f(x', y'; x'', y'') &= c, & f(\xi, \eta; x'', y'') &= c', & f(\xi, \eta; x', y') &= b'-b. \end{aligned}\] \NFolio{F37}{173}Haben also \(f\) und \(f_1\) gleiche Determinanten, so verschwindet der Ausdruck \Go{de-q-F37-12-25}{(25.)} identisch, die Functionen \Go{de-q-F37-12-23}{(23.)} genügen den Gleichungen \Go{de-q-F37-12-3}{(3.)}, und folglich ist\FA{q-F37-12-26}
\[F(x, y) = \frac{2f(x,y;\, x',y')f(x,y;\, x'',y'')}{f(x',y';\, x'',y'')}. \tag{26.}\]
Seien \(\alpha\) und \(\beta\) die Wurzeln der Gleichung \(f = 0\), \(\alpha'\) und \(\beta'\) die der Gleichung \(f_1 = 0\), und zwar sei
\[a\alpha+b = a'\alpha'+b' = \sqrt{D}, \quad a\beta+b = a'\beta'+b' = -\sqrt{D}.\]
Mit Hülfe der Gleichung \(f(\alpha, \xi) = \sqrt{D}(\xi-\alpha)\) und der analogen Gleichungen findet man, dass identisch \(f(\alpha,\penalty300  \beta';\, \xi,\penalty300  \eta) = 0\) und \(f(\beta,\penalty300  \alpha';\, \xi,\penalty300  \eta) = 0\) ist. Daher sind \(X(x, y) = 0\) und \(Y(x, y) = 0\) zwei Transformationen von \(f(x)\) in \(f_1(y)\), welche die Wurzeln \(\alpha\), \(\beta\) in \(\beta'\), \(\alpha'\) überführen. Wenn es sich nicht um die Bestimmung der bilinearen Functionen \(X\) und \(Y\) handelt, die den Gleichungen \Go{de-q-F37-12-3}{(3.)} genügen, sondern um die der biquadratischen Function \(F\), deren Determinanten die Functionen \Go{de-q-F37-12-4}{(4.)} sind, so kann man in der obigen Entwicklung auch \(f_1\) durch \(-f_1\) ersetzen. Dann werden \(X = 0\) und \(Y = 0\) zwei Transformationen von \(f\) in \(f_1\), welche die Wurzeln \(\alpha\), \(\beta\) in \(\alpha'\), \(\beta'\) überführen.

Bilden die bilinearen Formen \(P\) und \(Q\) irgend eine particuläre Lösung der Gleichungen \Go{de-q-F37-12-3}{(3.)}, so ergiebt sich aus der Formel \Go{de-q-F37-12-20}{(20.)} die Relation
\[X(x, y)Y(\xi, \eta)-X(\xi, \eta)Y(x, y) = P(x, y)Q(\xi, \eta)-P(\xi, \eta)Q(x, y).\]
Setzt man wieder für \(\xi\), \(\eta\) die beiden durch die Gleichungen \Go{de-q-F37-12-21}{(21.)} definirten Werthepaare ein, so erhält man zwei Gleichungen von der Form
\[X = \alpha P+\beta Q, \quad Y = \gamma P+\delta Q,\]
wo \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) Constanten sind. Umgekehrt genügen diese Ausdrücke den Gleichungen \Go{de-q-F37-12-3}{(3.)}, wenn \(\alpha\delta-\beta\gamma = 1\) ist. Daher enthält die Functionenschaar
\[F(x, y) = 2(\alpha P+\beta Q)(\gamma P+\delta Q) \tag{27.}\]
zwei willkürliche Constanten, und, wenn die Invariante \(s\) gegeben ist, nur noch eine. Je nach der Wahl des Vorzeichens von \(\sqrt{R_1}:\sqrt{R}\) erhält man zwei solche Schaaren von Functionen \(F(x, y)\). Der Formel \Go{de-q-F37-12-14}{(14.)} zufolge bildet man die bilinearen Formen \(P\) und \(Q\) am einfachsten, indem man je einen Linearfactor von \(f\) mit einem von \(f_1\) vereinigt. Dies kann man auf zwei Arten ausführen, und so erhält man jene beiden Schaaren. Die Lösung \Go{de-q-F37-12-14}{(14.)}, die einzige, für welche \(G = 0\) ist, ist auch zugleich die einzige, welche diesen beiden Schaaren von biquadratischen Functionen gemeinsam ist.

\NFolio{F37}{174}\Head{\SecMark{F37-s13}{§ 13. R1 ist ein Quadrat, R nicht}§ 13.}
\Head{\(R_1\) ist ein Quadrat, \(R\) nicht.}
Die übrigen Fälle, die sich bei der Bestimmung einer biquadratischen Function \(F\) mit gegebenen Determinanten \(R\) und \(R_1\) darbieten können, sind leicht zu erledigen. Sind \(R\) und \(R_1\) beide Null, so ist \(F\) das Quadrat einer beliebigen bilinearen Form und enthält vier willkürliche Constanten, wenn aber die Invariante \(s\) gegeben ist, nach Formel \Go{de-q-F37-4-3}{(3.)} \Go{de-F37-s4}{§ 4} nur noch drei. Ist \(R_1 = 0\), \(R\) aber nicht, so ist nach Satz I, \Go{de-F37-s3}{§ 3} die Aufgabe nur lösbar, wenn \(R = f(x)^4\) die vierte Potenz einer linearen Function ist. Dann ist
\[F(x, y) = f(x)^2g(y),\]
wo \(g(y)\) eine beliebige quadratische Function mit der Determinante 1 ist, also zwei willkürliche Constanten enthält. In diesem Falle sowohl, wie in dem, wo \(R_1\) ein Quadrat ist, \(R\) aber nicht, muss \(\varrho(z)\) nach \Go{de-F37-s3}{§ 3} ein Quadrat und daher \(s\) die Doppelwurzel \(s = e_2 = e_3\) der Gleichung \(\varphi(\lambda) = 0\) sein, also
\[g_2 = 12s^2, \quad g_3 = -8s^3, \quad t = 0. \tag{1.}\]
Demnach ist \(s\) durch \(g_2\) und \(g_3\) mitbestimmt. Daraus folgt:

I. \emph{Sind die Functionen vierten Grades \(R(x)\) und \(R_1(y)\) äquivalent, so kann man eine biquadratische Function \(F(x, y)\) bestimmen, deren Determinanten in Bezug auf \(x\) und \(y\) gleich \(R_1\) und \(R\) sind, und deren quadratische Invariante \(s\) einen beliebig vorgeschriebenen Werth hat. Sind aber die Determinanten \(R\) und \(R_1\) einer biquadratischen Form \(F\) nicht äquivalent, so ist \(s\) durch \(R\) bestimmt, nämlich gleich der Doppelwurzel der charakteristischen Gleichung von \(R\).}

Ist \(R_1\) ein Quadrat, \(R\) aber nicht, so ist nach Satz III, \Go{de-F37-s3}{§ 3}
\[F(x, y) = 2(x-n)(f_1(y)+(x-n)g(y)), \tag{2.}\]
wo
\[g(y) = py^2+2qy+r, \quad f_1(y) = a'y^2+2b'y+c'\]
quadratische Functionen von \(y\) sind. Daher ist\FA{q-F37-13-3}
\[R_1(y) = f_1(y)^2, \quad R(x) = 4(x-n)^2f(x), \tag{3.}\]
wo
\[f(x) = a(x-n)^2+2b(x-n)+c = (b'+(x-n)q)^2-(a'+(x-n)p)(c'+(x-n)r) \tag{4.}\]
ist. Seien umgekehrt zwei Functionen vierten Grades von der Form \Go{de-q-F37-13-3}{(3.)} mit gleichen Invarianten gegeben, für welche \(b^2-ac\) nicht verschwindet, und \(a'\), \(b'\), \(c'\) nicht sämmtlich Null sind. Berechnet man die Doppelwurzel \(s\) der charakteristischen Gleichung von \(R\) und der von \(R_1\), so erhält man die \NFolio{F37}{175}Relation
\[3s = c = b'^2-a'c', \tag{5.}\]
welche die Gleichheit der Invarianten von \(R\) und \(R_1\) ausdrückt. Um \(F\) zu bestimmen, hat man daher nur noch die Unbekannten \(p\), \(q\), \(r\) aus den Gleichungen
\[q^2-pr = a, \quad 2b'q-c'p-a'r = 2b\]
zu berechnen, die stets lösbar sind, weil \(a'\), \(b'\), \(c'\) nicht sämmtlich verschwinden.

Sind also \(R\) und \(R_1\) gegeben, so enthält \(F\) eine willkürliche Constante, falls nicht beide Determinanten Quadrate sind, aber zwei, falls beide Quadrate und nicht beide Null sind, und vier, falls beide verschwinden. Im ersten Falle gilt (vgl. \Go{de-F37-s8}{§ 8}) der Satz:

II. \emph{Ist \(F(x, y)\) eine biquadratische Form, deren Determinanten \(R\) und \(R_1\) nicht beide Quadrate sind, so ist \(\frac{f(x, y, \lambda)}{\sqrt{\varrho(\lambda)}}\) die allgemeinste Form, deren Determinanten gleich \(R\) und \(R_1\) sind.}

Aus den Entwicklungen der Paragraphen 9, 11, 12 kann man schliessen, dass alle biquadratischen Formen, welche dieselben Determinanten \(R(x)\) und \(R_1(y)\) und dieselben Invarianten \(s\) und \(t\) haben, einander äquivalent sind. Daraus folgt:

III. \emph{Damit zwei biquadratische Formen äquivalent seien, ist nothwendig und hinreichend, dass sie dieselben Invarianten \(s\) und \(t\) haben, und dass die Covarianten \(R(x)\) und \(R_1(y)\) der einen den beiden entsprechenden der andern einzeln äquivalent sind.}

Nimmt man noch die in \Go{de-F37-s4}{§ 4} abgeleiteten Resultate hinzu, so gelangt man zu der Folgerung:

IV. \emph{Damit zwei biquadratische Formen äquivalent seien, ist nothwendig und hinreichend, dass ihre charakteristischen Determinanten in den Elementartheilern übereinstimmen.}

\Head{\SecMark{F37-s14}{§ 14. Ueber symmetrische biquadratische Formen}§ 14.}
\Head{Ueber symmetrische biquadratische Formen.}
Ich gehe jetzt näher auf den Fall ein, wo \(F(x,\penalty300  y) = F(y,\penalty300  x)\) eine symmetrische Function von \(x\) und \(y\) ist, wo also
\[A' = B, \quad A'' = C, \quad B'' = C' \tag{1.}\] \NFolio{F37}{176}ist. Nach Formel \Go{de-q-F37-1-9s}{(9*.)} \Go{de-F37-s1}{§ 1} ist dann der Ausdruck
\[n = B'-C \tag{2.}\]
einer Wurzel \(c\) der charakteristischen Gleichung \(\varrho(z) = 0\) gleich. Offenbar werden ja auch die Gleichungen \Go{de-q-F37-1-9}{(9.)} \Go{de-F37-s1}{§ 1} erfüllt, wenn man
\[\alpha = 0, \quad \beta = 1, \quad \gamma = -1, \quad \delta = 0, \quad c = n\]
setzt. Die Substitution \(\sqrt{f(x, y, c)} = 0\) ist daher die identische, und diese muss sich, weil \(R_1(y) = R(y)\) ist, in der That unter den vier Transformationen von \(R\) in \(R_1\) befinden. Nach Formel \Go{de-q-F37-1-11}{(11.)} \Go{de-F37-s1}{§ 1} ist daher, wenn \(\varrho'(n) = -4q\) gesetzt wird:\FA{q-F37-14-3}
\[F(x, y)n^2+2G(x, y)n+H(x, y) = 2q(x-y)^2. \tag{3.}\]
Da \(\alpha\delta-\beta\gamma = 1\), also von Null verschieden ist, so hat nach dem zweiten Theile des in \Go{de-F37-s4}{§ 4} erwähnten Satzes des Herrn \emph{Stickelberger} die Determinante \(\varrho(z)\) einen linearen Elementartheiler \(z-n\). Es gilt also der Satz:

I. \emph{Ist eine biquadratische Form mit der charakteristischen Determinante \(\varrho(z)\) einer symmetrischen Form mit der Invariante \(n\) äquivalent, so ist \(z-n\) ein \Sperr{linearer} Elementartheiler von \(\varrho(z)\).}

Direct kann man denselben beweisen, indem man die Determinante
\[W = \begin{vmatrix} 1 & 0 & 0 & 0 \\ 0 & 1 & 1 & 0 \\ 0 & -1 & 1 & 0 \\ 0 & 0 & 0 & 1 \end{vmatrix} = 2\]
mit der Determinante \(\varrho(z)\) einer symmetrischen Form \(F(x, y)\) und das Product wieder mit \(W\) zusammensetzt. Dann erhält man
\[4\varrho(z) = \begin{vmatrix} A & 0 & 2B & B'+z \\ 2B & 0 & 2(B'+C-z) & 2C' \\ 0 & 2(n-z) & 0 & 0 \\ B'+z & 0 & 2C' & C'' \end{vmatrix}.\]
Bei dieser Operation bleiben die Elementartheiler von \(\varrho(z)\) ungeändert. Da nun in der transformirten Determinante die Zeile und die Colonne, in der \(2(n-z)\) steht, ausser diesem Elemente nur noch verschwindende enthält, so ist \(z-n\) ein linearer Elementartheiler von \(\varrho(z)\). Aus dem ersten Theile des Satzes des Herrn \emph{Stickelberger} und den Entwicklungen des \Go{de-F37-s1}{§ 1}, namentlich aus den Formeln \Go{de-q-F37-1-9s}{(9*.)} \Go{de-F37-s1}{§ 1} ergiebt sich umgekehrt:

\NFolio{F37}{177}II. \emph{Hat die charakteristische Determinante einer biquadratischen Form einen linearen Elementartheiler \(z-n\), so ist die Form einer symmetrischen mit der Invariante \(n\) äquivalent.}

Nach Satz II, \Go{de-F37-s4}{§ 4} folgt daraus:

III. \emph{Sind die beiden Determinanten einer biquadratischen Form äquivalente Functionen vierten Grades, so ist die Form einer symmetrischen äquivalent.}

Haben die Unterdeterminanten dritten Grades von \(\varrho(z)\) keinen Divisor gemeinsam, so sind die Substitutionen \Go{de-q-F37-1-23}{(23.)} \Go{de-F37-s1}{§ 1} (deren Anzahl 4 oder 2 oder 1 ist) die einzigen, welche \(R\) in \(R_1\) transformiren. Da sie den Formeln \Go{de-q-F37-1-9s}{(9*.)} \Go{de-F37-s1}{§ 1} zufolge die Form \(F\) zugleich in eine symmetrische verwandeln, so ergiebt sich der Satz:

IV. \emph{Ist \(R\) kein Quadrat, so ist jede biquadratische Form, deren Determinanten in Bezug auf \(x\) und \(y\) gleich \(R(y)\) und \(R(x)\) sind, eine symmetrische.}

Jede nicht symmetrische biquadratische Form, deren Determinanten dieselben Functionen sind, lässt sich auf die Gestalt
\[F(x, y) = (axy+(b+k)x+(b-k)y+c)(axy+(b+l)x+(b-l)y+c) \tag{4.}\]
bringen.

Der obigen Rechnung zufolge ist\FA{q-F37-14-5}
\[\frac{\varrho(z)}{z-n} = \begin{vmatrix} A & B & B'+z \\ 2B & B'+C-z & 2C' \\ B'+z & C' & C'' \end{vmatrix} = (z-n)^3+4n(z-n)^2+12p(z-n)-4q \tag{5.}\]
oder\FA{q-F37-14-6}
\[\left\{\begin{aligned} &\tfrac{1}{8}\frac{\varrho(2\mu-n)}{\mu-n} = \tfrac{1}{2}\begin{vmatrix} A & B & C+2\mu \\ A' & B'-\mu & C' \\ A''+2\mu & B'' & C'' \end{vmatrix} \\ &= 2\mu^3-2n\mu^2+(n^2-3s)\mu+t = 2(\mu-n)^3+4n(\mu-n)^2+6p(\mu-n)-q. \end{aligned}\right. \tag{6.}\]
Dieser Ausdruck ist die Determinante der Function \(\frac{1}{2}F(x, y)+\mu(x-y)^2\) falls man sie als bilineare Form von \(x^2\), \(2x\), \(1\) und \(y^2\), \(2y\), \(1\) betrachtet. Daraus folgt, dass \(n\), \(p\) und \(q\) ungeändert bleiben, falls \(F\) durch \emph{cogrediente} unimodulare Substitutionen transformirt wird. Für die in \Go{de-F37-s9}{§ 9} untersuchte Function
\[F(x, y) = \sum m_\alpha q_\alpha Q_\alpha(x) Q_\alpha(y) \tag{7.}\]
muss jener Bemerkung nach, weil nach \Go{de-q-F37-5-20}{(20.)} \Go{de-F37-s5}{§ 5}
\[F(x, y)+2\mu(x-y)^2 = \sum m_\alpha(q_\alpha-\mu) Q_\alpha(x) Q_\alpha(y)\]
ist,
\[\varrho(2\mu-n) = 16(\mu-n)\Pi(\mu-q_\alpha) \tag{8.}\] \NFolio{F37}{178}sein, mithin identisch
\[2\varkappa^3+4n\varkappa^2+6p\varkappa-q = 2\Pi(\varkappa+n-q_\alpha), \tag{9.}\]
also
\[n = q_1+q_2+q_3, \quad 3p-n^2 = q_2q_3+q_3q_1+q_1q_2, \quad q = -2(q_2+q_3)(q_3+q_1)(q_1+q_2). \tag{10.}\]
Aus der Formel \Go{de-q-F37-14-5}{(5.)} ergiebt sich
\[p = \tfrac{1}{24}\varrho''(n) = \tfrac{1}{2}(n^2-s), \quad q = -\tfrac{1}{4}\varrho'(n) = 3ns-n^3-t. \tag{11.}\]
Umgekehrt ist mithin
\[s = n^2-2p, \quad t = 2n^3-6np-q. \tag{12.}\]
Setzt man \(z-n = w\), so ist \(\varrho(z) = w^4+4nw^3+12pw-4q\)\Sic{f342}. Berechnet man die Invarianten dieser Function vierten Grades, so findet man\FA{q-F37-14-13}
\[g_2 = 4nq+12p^2, \quad -g_3 = q^2+4npq+8p^3. \tag{13.}\]
Durch Elimination von \(n\) erhält man aus diesen beiden Gleichungen die Relation\FA{q-F37-14-14}
\[q^2 = 4p^3-g_2p-g_3 = \varphi(p). \tag{14.}\]
Die Wurzeln der Gleichung \(\varrho(z) = 0\) sind
\[c = n, \quad c_\alpha = n+\frac{q}{p-e_\alpha}. \tag{15.}\]
Durch die Substitution\FA{q-F37-14-16}
\[z = n+\frac{q}{p-v} \tag{16.}\]
geht \(\varrho(z)\) in die Normalform \(4v^3-g_2v-g_3\) und mithin die quadratische Covariante \(Z_\alpha(z)\) in \(P_\alpha(v)\) über. Nun ist aber nach \Go{de-q-F37-10-3}{(3.)} \Go{de-F37-s10}{§ 10}
\[f(x, y, z) = \sum Q_\alpha(x) Q_\alpha(y) Z_\alpha(z),\text{\Sic{f343}}\]
wo \(Q_1\), \(Q_2\), \(Q_3\) die quadratischen Covarianten von \(R\) sind, und folglich ist
\[(p-v)^2 f\left(x, y, n+\frac{q}{p-v}\right) = q\sum m_\alpha Q_\alpha(x) Q_\alpha(y) P_\alpha(v)\]
oder nach \Go{de-q-F37-5-43}{(43.)} \Go{de-F37-s5}{§ 5}
\[\left\{\begin{aligned} &F(x, y)(n(p-v)+q)^2+2G(x, y)(n(p-v)+q)(p-v)+H(x, y)(p-v)^2 \\ &\qquad = 2q(S(x, y)-vR(x, y)+(v^2-\tfrac{1}{12}g_2)(x-y)^2). \end{aligned}\right. \tag{17.}\]
Zwischen je 4 der 6 biquadratischen Covarianten
\[(x-y)^2, \quad F(x, y), \quad G(x, y), \quad H(x, y) \quad R(x, y), \quad S(x, y)\]
besteht demnach eine lineare Relation. Entwickelt man nach Potenzen von \(v-p\), so erhält man durch Coefficientenvergleichung die Formel \Go{de-q-F37-14-3}{(3.)} \NFolio{F37}{179}und die Relationen
\[F(x, y)n+G(x, y) = R(x, y)-2p(x-y)^2 \tag{18.}\]
und\FA{q-F37-14-19}
\[\tfrac{1}{2}qF(x, y) = S(x, y)-pR(x, y)+(p^2-\tfrac{1}{12}g_2)(x-y)^2. \tag{19.}\]
Für die in \Go{de-F37-s7}{§ 7} untersuchte Function \(\bar{F}\) ist nach Formel \Go{de-q-F37-7-9}{(9.)} \Go{de-F37-s7}{§ 7}\FA{q-F37-14-20}
\[\bar{n} = \frac{\varrho_{31}(\lambda, n)}{\lambda-n} = n\lambda^2+2n_2\lambda+n_3, \tag{20.}\]
wo
\[n_2 = 3p-n^2 = \tfrac{1}{2}(n^2-3s) = p-s, \quad n_3 = n^3-6np-3q = n^3-6ns+3t \tag{21.}\]
die der linearen Invariante \(n\) analogen Invarianten von \(G(x, y)\) und \(H(x, y)\) sind \Fn{Die Herren \emph{Rosanes} und \emph{Pasch} haben (dieses Journ. Bd. 70, S. 170) die Grössen \(\delta = 2n\), \(\sigma = -4n_2\) und \(\lambda = -8q\) als Invarianten gewählt.}. Ebenso wie \(\varrho(z)\) durch die Substitution \Go{de-q-F37-14-16}{(16.)} in \(4v^3-g_2v-g_3\) übergeht, geht \(\bar{\varrho}(\bar{z})\) durch die Substitution \(\bar{z} = \bar{n}+\frac{\bar{q}}{\bar{p}-\bar{v}}\) nach \Go{de-q-F37-7-3}{(3.)} \Go{de-F37-s7}{§ 7} in \(4\bar{v}^3-g_2\varrho^2\bar{v}-g_3\varrho^3\) über, wo \(\varrho = \varrho(\lambda)\) ist. Da nun nach \Go{de-q-F37-7-11}{(11.)} \Go{de-F37-s7}{§ 7} die Substitution\FA{q-F37-14-22}
\[\bar{z} = \frac{\varrho_{31}(\lambda, z)}{\lambda-z} \tag{22.}\]
\(\bar{\varrho}(\bar{z})\) in \(\varrho(z)\) verwandelt, so ist \(\bar{v}\) eine lineare Function von \(v\), welche für \(v = e_1\), \(e_2\), \(e_3\) die Werthe \(\bar{v} = e_1\varrho\), \(e_2\varrho\), \(e_3\varrho\) hat (wie man durch stetige Aenderung des Parameters von \(\lambda = \infty\) an erkennt), und mithin ist \(\bar{v} = v\varrho\). Aus den Gleichungen \Go{de-q-F37-14-20}{(20.)} und \Go{de-q-F37-14-22}{(22.)} ergiebt sich aber
\[(\lambda-z)(\bar{z}-\bar{n}) = \frac{\varrho}{\lambda-n}(z-n),\]
und folglich ist identisch
\[\left(\lambda-n-\frac{q}{p-v}\right)\frac{\bar{q}}{\bar{p}-v\varrho} = \frac{\varrho}{\lambda-n}\frac{q}{p-v},\]
also
\[\bar{p} = \left(p-\frac{q}{\lambda-n}\right)\varrho(\lambda), \quad \bar{q} = q\left(\frac{\varrho(\lambda)}{\lambda-n}\right)^2. \tag{23.}\]

Die Formel \Go{de-q-F37-14-19}{(19.)} enthält die Lösung der Aufgabe, eine symmetrische biquadratische Function \(F(x, y)\) zu bestimmen, deren Determinante in Bezug auf \(y\) eine gegebene Function vierten Grades
\[R(x) = Ax^4+4Bx^3+6Cx^2+4Dx+E \tag{24.}\] \NFolio{F37}{180}ist. Durch \(R(x)\) sind \(R(x, y)\), \(S(x, y)\), \(g_2\) und \(g_3\) bestimmt. In dem Ausdrucke \Go{de-q-F37-14-19}{(19.)} ist demnach \(p\) eine willkürliche Constante und \(q\) bis auf das Vorzeichen durch die Gleichung \Go{de-q-F37-14-14}{(14.)} bestimmt. Es giebt also eine und nur eine symmetrische biquadratische Form \(F(x, y)\), welche die Covariante \(R(x)\) und die Invarianten \(p\) und \(q\) hat.

Für jene Aufgabe hat \emph{Richelot} folgende elegante directe Lösung angegeben: Setzt man
\[u_0 = 1, \quad -2u_1 = x+y, \quad u_2 = xy,\]
so kann man \(F\) auf die Form
\[\begin{aligned} F(x, y) = -2\sum a_{\alpha\beta}u_\alpha u_\beta = {}&(-2a_{22}x^2+2a_{12}x-\tfrac{1}{2}a_{11})y^2 \\ &+2(a_{12}x^2-2(a_{02}+\tfrac{1}{4}a_{11})x+a_{01})y+(-\tfrac{1}{2}a_{11}x^2+2a_{01}x-2a_{00}) \end{aligned}\]
bringen, wo \(a_{\alpha\beta} = a_{\beta\alpha}\) ist. Dann ist
\[R(x) = (a_{12}x^2-2(a_{02}+\tfrac{1}{4}a_{11})x+a_{01})^2-(2a_{22}x^2-2a_{12}x+\tfrac{1}{2}a_{11})(\tfrac{1}{2}a_{11}x^2-2a_{01}x+2a_{00}).\]
Ist also \(-A_{\alpha\beta}\) der Coefficient von \(a_{\alpha\beta}\) in der Determinante \(|a_{\alpha\beta}| = q\), so ist
\[A = A_{00}, \quad B = A_{01}, \quad D = A_{12}, \quad E = A_{22}\]
und \(3C = 2A_{11}+A_{02}\). Setzt man also \(3p = A_{11}-A_{02}\), so ist
\[C-2p = A_{02}, \quad C+p = A_{11}.\]
Daher ist (vgl. Formel \Go{de-q-F37-5-43}{(43.)} \Go{de-F37-s5}{§ 5})
\[\tfrac{1}{2}qF(x, y) = \begin{vmatrix} 0 & 1 & -\tfrac{1}{2}(x+y) & xy \\ 1 & A & B & C-2p \\ -\tfrac{1}{2}(x+y) & B & C+p & D \\ xy & C-2p & D & E \end{vmatrix}, \tag{25.}\]
und weil die Determinante aus den Unterdeterminanten gleich dem Quadrate der ursprünglichen Determinante ist,
\[-q^2 = \begin{vmatrix} A & B & C-2p \\ B & C+p & D \\ C-2p & D & E \end{vmatrix} = -4p^3+g_2p+g_3.\]
Ist \(q = 0\), so wird diese Lösung illusorisch. In diesem Falle lässt sich die quadratische Form \(\sum a_{\alpha\beta}u_\alpha u_\beta\), deren Determinante \(q\) ist, in zwei lineare Factoren zerlegen, also zerfällt \(F\) in zwei bilineare Factoren und
\[R(x) = (ax^2+2bx+c)^2\] \NFolio{F37}{181}ist ein Quadrat. Nach Formel \Go{de-q-F37-12-26}{(26.)} \Go{de-F37-s12}{§ 12} ist daher
\[F(x, y) = \frac{2f(x, y; x', y')f(x, y; x'', y'')}{f(x', y'; x'', y'')}, \tag{26.}\]
wo
\[f(x, y; \xi, \eta) = \begin{vmatrix} 1 & x+y & xy \\ 1 & \xi+\eta & \xi\eta \\ a & -2b & c \end{vmatrix}\]
ist. Aus den obigen Entwicklungen ergiebt sich noch die Folgerung:

V. \emph{Haben zwei äquivalente symmetrische biquadratische Formen dieselbe lineare Invariante \(n\), so können sie durch cogrediente lineare Substitutionen in einander transformirt werden.}

Ist\FA{q-F37-14-27}
\[-\frac{1}{2}F(x, y) = (x+y)(xy+n(x+y)+3p)-q, \tag{27.}\]
also
\[R(x) = (x^2-3p)^2+4q(x+n), \tag{28.}\]
so hat \(F\) die Invarianten \(n\), \(p\), \(q\) und mithin \(R\) die Invarianten \(g_2\) und \(g_3\). Nach Satz III \Go{de-F37-s13}{§ 13} ist daher jede (allgemeine) symmetrische biquadratische Form mit den Invarianten \(n\), \(p\), \(q\) der Form \Go{de-q-F37-14-27}{(27.)} äquivalent. Da die Coefficienten derselben nur von \(n\), \(p\), \(q\) abhängen, so ergiebt sich daraus:

VI. \emph{Jede Invariante einer symmetrischen biquadratischen Form ist eine ganze Function von \(n\), \(p\) und \(q\).}

Ebenso kann, da die Determinanten der Form \Go{de-q-F37-1-13}{(13.)} \Go{de-F37-s1}{§ 1} gleich
\[R(x) = 4x^3-g_2x-g_3, \quad R_1(y) = y^4-6sy^2+4ty+u\]
sind, jede beliebige biquadratische Form in diese Normalform transformirt werden, und daraus folgt:

VII. \emph{Jede Invariante einer biquadratischen Form ist eine ganze Function von \(s\), \(t\) und \(u\).}

\Head{\SecMark{F37-s15}{§ 15. Ueber die elliptischen Functionen zweiten Grades}§ 15. Ueber die elliptischen Functionen zweiten Grades.}
Zum Schluss will ich den Zusammenhang der durchgeführten Untersuchung mit der Theorie der elliptischen Functionen kurz darlegen. Ist \(x = \varphi(u)\) eine elliptische Function zweiten Grades, so giebt es eine Constante \(2\alpha\), für welche\FA{q-F37-15-1}
\[\varphi(2\alpha-u) = \varphi(u), \quad \varphi'(2\alpha-u) = -\varphi'(u) \tag{1.}\] \NFolio{F37}{182}ist. Damit diese Constante für zwei solche Functionen (mit denselben Perioden) den nämlichen Werth hat, ist nothwendig und hinreichend, dass zwischen ihnen eine bilineare Gleichung besteht. Falls \(x = \varphi(u)\) nicht an einer Stelle von der zweiten Ordnung unendlich wird, verschwindet \(\varphi'(u)\) für \(u = \alpha\), \(\alpha+\omega_1\), \(\alpha+\omega_2\), \(\alpha+\omega_3\), wo \(\omega_1\), \(\omega_2\), \(\omega_3\) drei incongruente halbe Perioden sind, und wenn \(\left(\frac{dx}{du}\right)^2 = R(x)\) ist, wo \(R(x)\) eine ganze Function vierten Grades ist, so sind \(a = \varphi(\alpha)\), \(a_\lambda = \varphi(\alpha+\omega_\lambda)\) die Wurzeln der Gleichung \(R = 0\). Ist z. B.\FA{q-F37-15-2}
\[z = \frac{\sigma'}{\sigma}(v+2w)-\frac{\sigma'}{\sigma}(v)-\frac{\sigma'}{\sigma}(2w) = \frac{1}{2}\frac{\wp'(v)-\wp'(2w)}{\wp(v)-\wp(2w)}, \tag{2.}\]
also
\[\left\{\begin{aligned} \left(\frac{dz}{dv}\right)^2 &= z^4-6\wp(2w)z^2+4\wp'(2w)z-3\wp(2w)^2+g_2 = \varrho(z), \\ \frac{dz}{dv} &= \wp(v)-\wp(v+2w) = \sqrt{\varrho(z)}, \end{aligned}\right. \tag{3.}\]
so ist \(\alpha = -w\), und daher sind\FA{q-F37-15-4}
\[\left\{\begin{aligned} c &= 2\frac{\sigma'}{\sigma}(w)-\frac{\sigma'}{\sigma}(2w) = -\frac{1}{2}\frac{\wp''(w)}{\wp'(w)} = \frac{\sigma_1}{\sigma}(2w)+\frac{\sigma_2}{\sigma}(2w)+\frac{\sigma_3}{\sigma}(2w), \\ c_\lambda &= c+\frac{\wp'(w)}{\wp(w)-e_\lambda} = c-\frac{2\sigma_\mu(w)\sigma_\nu(w)}{\sigma(w)\sigma_\lambda(w)} = \frac{\sigma_\lambda}{\sigma}(2w)-\frac{\sigma_\mu}{\sigma}(2w)-\frac{\sigma_\nu}{\sigma}(2w) \end{aligned}\right. \tag{4.}\]
die Wurzeln der Gleichung \(\varrho(z) = 0\).

Ist \(\varphi(u)\) eine beliebige elliptische Function zweiten Grades, und sind \(u\), \(v\), \(w\) drei Variabeln, so besteht die Formel
\[\left\{\begin{aligned} &\frac{1}{2}\frac{\varphi'(v)+\varphi'(w)}{\varphi(v)-\varphi(w)}+\frac{1}{2}\frac{\varphi'(w)+\varphi'(u)}{\varphi(w)-\varphi(u)}+\frac{1}{2}\frac{\varphi'(u)+\varphi'(v)}{\varphi(u)-\varphi(v)} \\ &\quad = \frac{\sigma'}{\sigma}(v-w)+\frac{\sigma'}{\sigma}(w-u)+\frac{\sigma'}{\sigma}(u-v), \end{aligned}\right. \tag{5.}\]
die ich den Vorlesungen des Herrn \emph{Weierstrass} entnehme. Entwickelt man diese Functionen von \(w\) nach Potenzen von \(w-u\), so ergiebt sich durch Vergleichung der Coefficienten von \(w-u\)
\[\wp(u-v) = \frac{\varphi'(u)^2+\varphi''(u)(\varphi(v)-\varphi(u))+\frac{1}{6}\frac{\varphi'''(u)}{\varphi'(u)}(\varphi(v)-\varphi(u))^2+\varphi'(u)\varphi'(v)}{2(\varphi(u)-\varphi(v))^2}. \tag{6.}\]
Ist \(\varphi(u) = x\), \(\varphi'(u) = \sqrt{R(x)}\), so ist\FA{q-F37-15-7}
\[\varphi''(u) = \frac{1}{2}R'(x), \quad \frac{\varphi'''(u)}{\varphi'(u)} = \frac{1}{2}R''(x) \tag{7.}\] \NFolio{F37}{183}und mithin\FA{q-F37-15-8}
\[\wp(u-v) = \frac{R(x, y)+\sqrt{R(x)}\sqrt{R(y)}}{2(x-y)^2}, \tag{8.}\]
wo die Zeichen der Wurzeln durch die Gleichungen
\[\varphi'(u) = \sqrt{R(x)}, \quad \varphi'(v) = \sqrt{R(y)} \tag{9.}\]
bestimmt sind. Durch Differentiation ergiebt sich daraus\FA{q-F37-15-10}
\[\wp'(u-v) = \frac{R_{13}(x, y)\sqrt{R(x)}+R_{31}(x, y)\sqrt{R(y)}}{(y-x)^3}. \tag{10.}\]
Macht man die Gleichung \Go{de-q-F37-15-8}{(8.)} rational, so erhält man nach Formel \Go{de-q-F37-5-35}{(35.)} \Go{de-F37-s5}{§ 5} den Satz:

I. \emph{Zwischen \(x = \varphi(u)\), \(y = \varphi(v)\) und \(p = \wp(u-v)\) besteht die Gleichung}\FA{q-F37-15-11}
\[S(x, y)-pR(x, y)+(p^2-\frac{1}{12}g_2)(x-y)^2 = 0 \tag{11.}\]
\emph{oder}
\[\begin{vmatrix} 0 & 1 & -\frac{1}{2}(x+y) & xy \\ 1 & A & B & C-2p \\ -\frac{1}{2}(x+y) & B & C+p & D \\ xy & C-2p & D & E \end{vmatrix} = 0. \tag{12.}\]

Diese Gleichung ist demnach die allgemeine Integralgleichung der Differentialgleichung\FA{q-F37-15-13}
\[\frac{dx}{\sqrt{R(x)}} = \frac{dy}{\sqrt{R(y)}} \tag{13.}\]
mit der willkürlichen Constante \(p\).

Ist \(2\alpha\) die Summe der beiden Werthe, für welche \(\varphi(u)\) unendlich wird, so erhält man aus den Gleichungen \Go{de-q-F37-15-8}{(8.)} und \Go{de-q-F37-15-10}{(10.)}, indem man \(v\) durch \(2\alpha-v\) ersetzt, nach \Go{de-q-F37-15-1}{(1.)}
\[\left\{\begin{aligned} \wp(u+v-2\alpha) &= \frac{R(x, y)-\sqrt{R(x)}\sqrt{R(y)}}{2(x-y)^2}, \\ \wp'(u+v-2\alpha) &= \frac{R_{13}(x, y)\sqrt{R(x)}-R_{31}(x, y)\sqrt{R(y)}}{(y-x)^3} \end{aligned}\right. \tag{14.}\]
und daher\FA{q-F37-15-15}
\[\left\{\begin{aligned} R(x, y) &= (x-y)^2(\wp(u-v)+\wp(u+v-2\alpha)), \\ \sqrt{R(x)}\sqrt{R(y)} &= (x-y)^2(\wp(u-v)-\wp(u+v-2\alpha)), \\ 2R_{13}(x, y)\sqrt{R(x)} &= (y-x)^3(\wp'(u-v)+\wp'(u+v-2\alpha)) \end{aligned}\right. \tag{15.}\] \NFolio{F37}{184}und\FA{q-F37-15-16}
\[\left\{\begin{aligned} S(x, y) &= (x-y)^2(\wp(u-v)\wp(u+v-2\alpha)+\frac{1}{12}g_2), \\ T(x, y) &= \frac{1}{2}(y-x)^3\wp'(u-v)\wp'(u+v-2\alpha), \\ Q_\lambda(x, y) &= (x-y)\frac{\sigma_\lambda}{\sigma}(u-v)\frac{\sigma_\lambda}{\sigma}(u+v-2\alpha). \end{aligned}\right. \tag{16.}\]
Die vorletzte Formel ergiebt sich mit Hülfe der aus \Go{de-q-F37-5-34}{(34.)} \Go{de-F37-s5}{§ 5} folgenden Gleichung \(R_{13}^2R(x)-R_{31}^2R(y) = (x-y)^2(R(x)S(y)-R(y)S(x))\). Die letzte Formel findet man bis auf das Zeichen aus der Gleichung \Go{de-q-F37-5-19}{(19.)} \Go{de-F37-s5}{§ 5}
\[\begin{aligned} \frac{Q_\lambda(x, y)^2}{(x-y)^2} &= \wp(u-v)\wp(u+v-2\alpha)-e_\lambda(\wp(u-v)+\wp(u+v-2\alpha))+e_\lambda^2 \\ &= (\wp(u-v)-e_\lambda)(\wp(u+v-2\alpha)-e_\lambda). \end{aligned}\]
Um das Zeichen zu bestimmen, setze ich in den obigen Formeln \(x = y\). Dann ergiebt sich\FA{q-F37-15-17}
\[\left\{\begin{gathered} S(x) = R(x)\wp(2u-2\alpha), \quad T(x) = \sqrt{R(x)^3}\wp'(2u-2\alpha), \\ Q_\lambda(x) = \sqrt{R(x)}\frac{\sigma_\lambda}{\sigma}(2u-2\alpha). \end{gathered}\right. \tag{17.}\]
Da \(\sqrt{R(x)} = \varphi'(u) = \varphi''(\alpha)(u-\alpha)+\cdots\) ist, so geht die letzte Formel, wenn man \(u = \alpha\), \(x = \varphi(\alpha) = a\) setzt, in \(R'(a) = 2\varphi''(\alpha)\) über. Nach Gleichung \Go{de-q-F37-15-7}{(7.)} ist daher das Zeichen richtig bestimmt. Ist z. B. \(\varphi(u) = \wp(u)\), so ist nach \Go{de-q-F37-5-42}{(42.)} \Go{de-F37-s5}{§ 5}\FA{q-F37-15-18}
\[\left\{\begin{aligned} \frac{\sigma_\lambda(2u)}{\sigma(u)^4} &= (\wp(u)-e_\lambda)^2-(e_\lambda-e_\mu)(e_\lambda-e_\nu) = -P_\lambda(\wp(u)), \\ \frac{\sigma_\lambda(u+v)\sigma_\lambda(u-v)}{\sigma(u)^2\sigma(v)^2} &= (\wp(u)-e_\lambda)(\wp(v)-e_\lambda)-(e_\lambda-e_\mu)(e_\lambda-e_\nu) \\ &= -P_\lambda(\wp(u), \wp(v)). \end{aligned}\right. \tag{18.}\]

Die Formeln, in welche die entwickelten Relationen für den Fall \(\varphi(u) = \wp(u)\) übergehen, erhält man am einfachsten auf folgendem Wege: Bestimmt man \(\varkappa\) und \(\lambda\) so, dass die Function \(\wp'(\xi)-\varkappa\wp(\xi)-\lambda\) der Variabeln \(\xi\) für die beiden Werthe \(\xi = u\) und \(v\) verschwindet, so verschwindet sie auch für \(\xi = w\), falls
\[u+v+w = 0 \tag{19.}\]
ist. Daher verschwindet \(4\eta^3-g_2\eta-g_3-(\varkappa\eta+\lambda)^2\) für \(\eta = \wp(u)\), \(\wp(v)\) und \(\wp(w)\), und mithin ist
\[4\eta^3-g_2\eta-g_3-4(\eta-\wp(u))(\eta-\wp(v))(\eta-\wp(w)) = (\varkappa\eta+\lambda)^2.\]
Folglich verschwindet die Determinante dieser quadratischen Function von \(\eta\)\FA{q-F37-15-20}
\[\left\{\begin{aligned} &(\wp(v)\wp(w)+\wp(w)\wp(u)+\wp(u)\wp(v)+\frac{1}{4}g_2)^2 \\ &\qquad -4(\wp(u)+\wp(v)+\wp(w))(\wp(u)\wp(v)\wp(w)-\frac{1}{4}g_3) = 0. \end{aligned}\right. \tag{20.}\] \NFolio{F37}{185}Ordnet man nach Potenzen von \(z = \wp(w)\), so erhält man
\[\begin{aligned} (\wp(u)-\wp(v))^2z^2-((\wp(u)+\wp(v))(2\wp(u)\wp(v)-\tfrac{1}{2}g_2)-g_3)z & \\ +(\wp(u)\wp(v)+\tfrac{1}{4}g_2)^2+g_3(\wp(u)+\wp(v)) &= 0. \end{aligned}\]
Da die Wurzeln dieser quadratischen Gleichung \(\wp(u+v)\) und \(\wp(u-v)\) sind, so erhält man daraus die Formeln \Go{de-q-F37-15-15}{(15.)} und \Go{de-q-F37-15-16}{(16.)} für die Summe und das Product dieser beiden Ausdrücke.

Zwischen je zwei elliptischen Functionen zweiten Grades mit denselben Perioden, \(x = \varphi(u)\) und \(y = \psi(u)\), besteht eine biquadratische Gleichung \(F(x, y) = 0\). Ich setze voraus, dass zwischen \(x\) und \(y\) keine bilineare Gleichung besteht. Ist also den Gleichungen \Go{de-q-F37-15-1}{(1.)} analog\FA{q-F37-15-21}
\[\psi(2\beta-u) = \psi(u), \quad \psi'(2\beta-u) = -\psi'(u), \tag{21.}\]
so ist\FA{q-F37-15-22}
\[2\alpha-2\beta = 2w \tag{22.}\]
keine Periode. Da die Functionen \(\psi(2\alpha-u)-\psi(u)\) und \(\varphi'(u)\) beide für die vier Werthe verschwinden, für welche \(2u \equiv 2\alpha\) ist, so wird der Quotient \(\varphi'(u):(\psi(2\alpha-u)-\psi(u))\) nur an den beiden Stellen \(u_0\) und \(u_1 = 2\alpha-u_0\) unendlich, an denen es \(\varphi(u)\) wird, aber von der zweiten Ordnung, und in seinen Entwicklungen nach Potenzen von \(u-u_0\) und \(u-u_1\) haben \((u-u_0)^{-2}\) und \((u-u_1)^{-2}\) gleiche Coefficienten. Solcher Functionen giebt es aber nur drei linear unabhängige. Auf diesem Wege erhält man drei Gleichungen von der Form
\[\left\{\begin{aligned} \frac{2\varphi'(u)}{\psi(2\alpha-u)-\psi(u)} &= Ax^2+2Bx+C, \\ \frac{-\varphi'(u)(\psi(2\alpha-u)+\psi(u))}{\psi(2\alpha-u)-\psi(u)} &= A'x^2+2B'x+C', \\ \frac{2\varphi'(u)\psi(2\alpha-u)\psi(u)}{\psi(2\alpha-u)-\psi(u)} &= A''x^2+2B''x+C'', \end{aligned}\right. \tag{23.}\]
und dasselbe gilt auch für den Fall, wo \(u_0\) und \(u_1\) zusammenfallen. Daraus ergiebt sich \(F(x, y) = 0\) und \(F_2(x, y) = -\varphi'(u)\), also, weil
\[F_1(x, y)\varphi'(u)+F_2(x, y)\psi'(u) = 0\]
ist,\FA{q-F37-15-24}
\[F_1(x, y) = \frac{dy}{du} = \psi'(u), \quad F_2(x, y) = -\frac{dx}{du} = -\varphi'(u) \tag{24.}\]
und mithin
\[\frac{dx}{du} = \sqrt{R(x)}, \quad \frac{dy}{du} = \sqrt{R_1(y)}. \tag{25.}\]
Da die Summe der beiden Werthe, für welche \(x' = \varphi(u+w)\) unendlich wird, gleich \(2\beta\) ist, so besteht zwischen \(x'\) und \(y\) eine bilineare Gleichung, und \NFolio{F37}{186}da auch \(\frac{dx'}{du} = \sqrt{R(x')}\) ist, so ist damit (direct aus der Theorie der elliptischen Functionen) dargethan, dass \(R(x)\) und \(R_1(y)\) gleiche Invarianten haben. Die Invarianten \(g_2\) und \(g_3\) der Function vierten Grades \(R(x)\), welche gleich dem Quadrate der Ableitung einer elliptischen Function zweiten Grades \(x = \varphi(u)\) ist, hängen also nur von den Perioden von \(\varphi(u)\) ab, sind aber von der Wahl dieser Function selbst unabhängig.

Sind \(x = \varphi(u)\) und \(y = \psi(u)\) gegeben, so ist die Function \(F(x, y)\) nur bis auf einen constanten Factor genau bestimmt. Ich setze im Folgenden immer voraus, dieser Factor sei so gewählt, dass die Gleichungen \Go{de-q-F37-15-24}{(24.)} bestehen. Nach Gleichung \Go{de-q-F37-15-1}{(1.)} und \Go{de-q-F37-15-21}{(21.)} sind \(y = \psi(u)\) und \(y = \psi(2\alpha-u)\) die beiden Wurzeln der Gleichung \(F(\varphi(u), y) = 0\) und \(x = \varphi(u)\) und \(x = \varphi(2\beta-u)\) die der Gleichung \(F(x, \psi(u)) = 0\). Daher ist \(b = \psi(\beta)\) eine Wurzel der Gleichung \(R_1(y) = 0\) und \(a' = \varphi(\beta)\) die Doppelwurzel der Gleichung \(F(x, b) = 0\). Nach Formel \Go{de-q-F37-10-9}{(9.)} und \Go{de-q-F37-10-10}{(10.)} \Go{de-F37-s10}{§ 10} sind aber
\[s = \frac{S(a')}{F_2(a', b)^2}, \quad t = \frac{T(a')}{F_2(a', b)^3}\]
die Invarianten von \(F(x, y)\). Setzt man daher in den Gleichungen \Go{de-q-F37-15-17}{(17.)} \(u = \beta\), \(x = a'\), so erhält man\FA{q-F37-15-26}
\[s = \wp(2w), \quad t = \wp'(2w). \tag{26.}\]
Nach \Go{de-F37-s9}{§ 9} giebt es vier Functionen \(F(x, y)\), welche die Covarianten \(R(x)\) und \(R_1(y)\) und die Invarianten \(s\) und \(t\) haben. Ist \(x = \varphi(u)\), so verschwinden die drei von \(F(x, y)\) verschiedenen Functionen für je eine der drei Functionen \(y = \psi(u+\omega_\lambda)\), für welche \(2\beta\) denselben Werth hat wie für \(\psi(u)\).

Ist \(z\) die Function \Go{de-q-F37-15-2}{(2.)}, also \(\frac{dz}{dv} = \sqrt{\varrho(z)}\), und setzt man
\[\left(\frac{dz}{dv}\right)^2\bar{s} = \sigma(z), \quad \left(\frac{dz}{dv}\right)^3\bar{t} = \tau(z),\]
so sind \(\bar{s}\) und \(\bar{t}\) nach \Go{de-q-F37-7-5}{(5.)} und \Go{de-q-F37-7-6}{(6.)} \Go{de-F37-s7}{§ 7} die Invarianten der durch die Gleichung
\[\frac{dz}{dv}\bar{F}(x, y) = f(x, y, z) \tag{27.}\]
definirten Function \(\bar{F}\), und nach \Go{de-q-F37-15-17}{(17.)} ist
\[\bar{s} = \wp(2v+2w), \quad \bar{t} = \wp'(2v+2w). \tag{28.}\]
Da ausserdem \(\bar{F}\) die Covarianten \(R(x)\) und \(R_1(y)\) hat, und da die Grösse \Go{de-q-F37-15-22}{(22.)} in \(2v+2w\) übergeht, wenn man \(\psi(u)\) durch \(\psi(u+v)\) ersetzt, so wird die Gleichung \(\bar{F}(x, \psi(u+v)) = 0\) durch \(\varphi(u)\) oder eine der drei Functionen \(\varphi(u+\omega_\lambda)\) erfüllt. Da sie aber für \(v = 0\) durch \(x = \varphi(u)\) befriedigt wird, \NFolio{F37}{187}so muss ihr, wie Stetigkeitsbetrachtungen zeigen, immer die Function \(\varphi(u)\) genügen. Differentiirt man die Gleichung \(f(x,\penalty300  y,\penalty300  z) = 0\) nach \(v\), so erhält man \(\frac{\partial f}{\partial y}\frac{\partial y}{\partial v}+\frac{\partial f}{\partial z}\frac{\partial z}{\partial v} = 0\). Demnach ergiebt sich der Satz:

II. \emph{Besteht zwischen \(x = \varphi(u)\) und \(y = \psi(u)\) die Gleichung \(F(x, y) = 0\), und wird der constante Factor von \(F\) so gewählt, dass \(\frac{\partial F}{\partial x} = 2\frac{dy}{du}\), \(\frac{\partial F}{\partial y} = -2\frac{dx}{du}\) ist, so besteht zwischen}
\[x = \varphi(u), \quad y = \psi(u+v), \quad z = \frac{\sigma'}{\sigma}(v+2w)-\frac{\sigma'}{\sigma}(v)-\frac{\sigma'}{\sigma}(2w)\]
\emph{die Gleichung \(f(x,\penalty300  y,\penalty300  z) = 0\), und es ist}
\[\frac{\partial f}{\partial x} = 2\frac{\partial y}{\partial u}\frac{\partial z}{\partial v}, \quad \frac{\partial f}{\partial y} = -2\frac{\partial x}{\partial u}\frac{\partial z}{\partial v}, \quad \frac{\partial f}{\partial z} = 2\frac{\partial x}{\partial u}\frac{\partial y}{\partial u}. \tag{29.}\]

In weniger bestimmter Fassung lautet dieser Satz:

III. \emph{Ist die unzerlegbare biquadratische Gleichung}
\[(Ax^2+2Bx+C)y^2+2(A'x^2+2B'x+C')y+(A''x^2+2B''x+C'') = 0\]
\emph{ein particuläres Integral der Differentialgleichung}
\[\frac{dx}{\sqrt{R(x)}} = \frac{dy}{\sqrt{R_1(y)}},\]
\emph{so ist}
\[\begin{vmatrix} 0 & 1 & -x & -y & xy \\ 1 & A & B & A' & B'+\lambda \\ -x & B & C & B'-\lambda & C' \\ -y & A' & B'-\lambda & A'' & B'' \\ xy & B'+\lambda & C' & B'' & C'' \end{vmatrix} = 0\]
\emph{ihr allgemeines Integral.}

Um diese Theorie an einem Beispiel zu erläutern, sei
\[x = \wp(u), \quad y = \tfrac{1}{2}\frac{\wp'(u)-\wp'(2w)}{\wp(u)-\wp(2w)}.\]
Dann ist \(\alpha = 0\), \(\beta = -w\), ferner
\[\frac{\varphi'(u)}{\psi(-u)-\psi(u)} = s-x, \quad \psi(u)+\psi(-u) = \frac{-t}{s-x}, \quad \psi(u)\psi(-u) = \frac{x^2+xs+s^2-\frac{1}{4}g_2}{s-x}\text{\Sic{f344}}\]
und mithin (vgl. \Go{de-q-F37-1-13}{(13.)} \Go{de-F37-s1}{§ 1})
\[F(x, y) = 2(s-x)y^2-2ty+2x^2+2sx+2s^2-\tfrac{1}{2}g_2. \tag{30.}\]

Ist \(\psi(u) = \varphi(u+w)\), also \(\psi(2\alpha-u) = \varphi(u-w)\), so ist \(F(x, y)\) symmetrisch, und umgekehrt, wenn \(F(x, y)\) symmetrisch ist, so ergiebt sich aus der Differentialgleichung \Go{de-q-F37-15-13}{(13.)}, dass \(\psi(u) = \varphi(u+w)\) ist. Die durch diese Gleichung bestimmte Grösse \(w\) ist eine von den vier, um halbe Perioden verschiedenen Grössen, die der Bedingung \(2w \equiv 2\alpha-2\beta\) genügen. Setzt man \(u+w = -v\)\Sic{f345} und vergleicht die Formel \Go{de-q-F37-15-11}{(11.)} mit der Formel \Go{de-q-F37-14-19}{(19.)} \Go{de-F37-s14}{§ 14}, \NFolio{F37}{188}so erkennt man, dass \(p = \wp(w)\) ist. Differentiirt man die Gleichung \Go{de-q-F37-14-14}{(14.)} \Go{de-F37-s14}{§ 14}, so erhält man nach \Go{de-q-F37-14-13}{(13.)} \Go{de-F37-s14}{§ 14} \(\frac{dq}{dp} = -2n\). Daher ist\FA{q-F37-15-31}
\[p = \wp(w), \quad q = \wp'(w), \quad n = -\tfrac{1}{2}\frac{\wp''(w)}{\wp'(w)}. \tag{31.}\]
Denn hätte \(q\), also auch \(n\) das entgegengesetzte Zeichen, so wäre \(n\) nach Formel \Go{de-q-F37-15-4}{(4.)} keine Wurzel der Gleichung \(\varrho(z) = 0\).

Ist z. B. \(x = \wp(u)\), \(y = \wp(u+w) = \wp(v)\), so ist nach Gleichung \Go{de-q-F37-15-20}{(20.)}\FA{q-F37-15-32}
\[\left\{\begin{aligned} \tfrac{1}{2}qF(x, y) &= (xy+p(x+y)+\tfrac{1}{4}g_2)^2-4(x+y+p)(pxy-\tfrac{1}{4}g_3) \\ &= ((x-p)(y-p)-3p^2+\tfrac{1}{4}g_2)^2-q^2(x+y+p). \end{aligned}\right. \tag{32.}\]
Die Gleichungen \Go{de-q-F37-15-24}{(24.)} sind mittelst \Go{de-q-F37-15-8}{(8.)} leicht zu bestätigen.

Sind \(u\), \(v\), \(w\) unabhängige Variabeln, so verschwindet die linke Seite der Gleichung \Go{de-q-F37-15-20}{(20.)}, wenn \(u \pm v \pm w = 0\) ist. Daher ist sie gleich
\[\frac{\sigma(u+v+w)\sigma(u-v-w)\sigma(-u+v-w)\sigma(-u-v+w)}{\sigma(u)^4\sigma(v)^4\sigma(w)^4}. \tag{33.}\]
Nun ist aber
\[\left\{\begin{aligned} &-2\sigma(u+v+w+r)\sigma(u-v-w+r)\sigma(-u+v-w+r)\sigma(-u-v+w+r) \\ &\quad = \sigma(2u)\sigma(2v)\sigma(2w)\sigma(2r)+\sum m_\lambda\sigma_\lambda(2u)\sigma_\lambda(2v)\sigma_\lambda(2w)\sigma_\lambda(2r) \end{aligned}\right. \tag{34.}\]
und mithin für \(r = 0\)
\[\left\{\begin{aligned} -2\sigma(u+v+w)\sigma(u-v-w)\sigma(-u+v-w)\sigma(-u-v+w) & \\ = \sum m_\lambda\sigma_\lambda(2u)\sigma_\lambda(2v)\sigma_\lambda(2w). & \end{aligned}\right. \tag{35.}\]
Folglich ist
\[F(x, y) = \sum m_\lambda\frac{\sigma_\lambda(2u)\sigma_\lambda(2v)\sigma_\lambda(2w)}{\sigma(u)^4\sigma(v)^4\sigma(2w)}.\]
Entwickelt man diese Gleichung nach Potenzen von \(w\), so erhält man durch Vergleichung der Coefficienten von \(w^{-1}\)
\[-2(x-y)^2 = \sum m_\lambda\frac{\sigma_\lambda(2u)\sigma_\lambda(2v)}{\sigma(u)^4\sigma(v)^4}.\]
Nach Formel \Go{de-q-F37-15-18}{(18.)} ist daher
\[F(x, y)+2\mu(x-y)^2 = \sum m_\lambda P_\lambda(x)P_\lambda(y)\left(\frac{\sigma_\lambda}{\sigma}(2w)-\mu\right).\]
Demnach verschwindet die Determinante \Go{de-q-F37-14-6}{(6.)} \Go{de-F37-s14}{§ 14} für die drei Werthe \(\frac{\sigma_\lambda}{\sigma}(2w)\), und mithin ist
\[2\mu^3-2n\mu^2+(n^2-3s)\mu+t = 2\prod\limits_{\lambda}\left(\mu-\frac{\sigma_\lambda}{\sigma}(2w)\right). \tag{36.}\]
Da man nun jede unzerlegbare biquadratische Form in die Form \Go{de-q-F37-15-32}{(32.)} transformiren kann (indem man \(R(x)\) und \(R_1(y)\) auf die Normalform bringt), so sind damit die Formeln \Go{de-q-F37-15-26}{(26.)} und \Go{de-q-F37-15-31}{(31.)} aufs neue bewiesen.

\selectlanguage{german}\frenchspacing
\UnitStart{F103}{1}{1891. Potentialfunctionen und Hessesche Determinante}{1}
\Source{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften und der Georg-Augusts-Universität zu Göttingen}, 1891, pp.~323–338}
\NFolio{F103}{323}\ChapTitle{\Sperr{Ueber Potentialfunctionen, deren Hesse'sche Determinante verschwindet.}}
\Center{Von}
\Center{\textbf{G. Frobenius} in Zürich.}
\Center{(Vorgelegt von Herrn F. \Sperr{Klein}).}
Sind die drei partiellen Ableitungen erster Ordnung einer Potentialfunction nicht von einander unabhängig, so stellt die zwischen ihnen bestehende Gleichung, falls man jene Ableitungen selbst als Coordinaten betrachtet, eine Minimalfläche dar. Für diesen interessanten Satz, welchen Herr \Sperr{Weingarten} vor kurzem (1890) in diesen Nachrichten hergeleitet hat, will ich hier einen anderen Beweis entwickeln uud\Sic{f748} zugleich einige weitere mit dieser Untersuchung zusammenhängende Ergebnisse mittheilen.

\Head{\SecMark{F103-s1}{§ 1}§ 1.}
Seien \(x_1,\penalty300  x_2,\penalty300  x_3\) drei von einander unabhängige Veränderliche, \(s\) eine Function derselben, \(s_\alpha = \frac{\partial s}{\partial x_\alpha}\) und \(s_{\alpha\beta} = s_{\beta\alpha} = \frac{\partial^2 s}{\partial x_\alpha \partial x_\beta}\). Wenn die \Sperr{Hesse}'sche Determinante von \(s\) verschwindet
\[|s_{\alpha\beta}| = 0, \qquad (\alpha, \beta = 1, 2, 3) \tag{1}\]
so besteht zwischen \(s_1,\penalty300  s_2,\penalty300  s_3\) eine Gleichung
\[\Phi(s_1, s_2, s_3) = 0. \tag{2}\]
Betrachtet man dieselbe als die Gleichung einer Fläche, so bezeichne ich die Richtungscosinus ihrer Normale im Punkte \(s_1,\penalty300  s_2,\penalty300  s_3\) mit \(r_1,\penalty300  r_2,\penalty300  r_3\) und setze \(r_{\alpha\beta} = \frac{\partial r_\alpha}{\partial x_\beta}\). Da die Coordinaten \(s_\alpha\) der Punkte dieser Fläche als Funktionen von \Sperr{drei} unabhängigen Variabeln \(x_\beta\) dargestellt sind, so wird die Veränderlichkeit der Größen \(s_\alpha\) im allgemeinen nicht beschränkt, wenn man zwischen den Größen \(x_\beta\) eine willkürliche Gleichung annimmt, z. B. eine derselben als constant betrachtet. Ist nun \(s_\alpha + ds_\alpha\) der unendlich nahe Punkt von \(s_\alpha\) auf einer Krümmungslinie der Fläche (2), und ist \(\varrho\) der zugehörige Hauptkrümmungsradius, so bestehen die Gleichungen
\[\varrho\, dr - ds_\alpha = 0, \quad \sum\limits_{\beta} (\varrho r_{\alpha\beta} - s_{\alpha\beta}) dx_\beta = 0 \qquad (\alpha = 1, 2, 3).\text{\Sic{f749}} \tag{3}\]
Da man diesen drei homogenen linearen Gleichungen zwischen \NFolio{F103}{324}den Differentialen \(dx_\beta\) auch dann genügen kann, wenn das Differential einer willkürlichen Function der Größen \(x_\beta\) verschwindet, so müssen in dem System ihrer Coefficienten alle Determinanten zweiten Grades Null sein. Es muß also auch die Summe der drei Hauptunterdeterminanten verschwinden
\[\begin{aligned} & (\varrho r_{22} - s_{22})(\varrho r_{33} - s_{33}) - (\varrho r_{23} - s_{23})(\varrho r_{32} - s_{32}) \\ + & (\varrho r_{33} - s_{33})(\varrho r_{11} - s_{11}) - (\varrho r_{31} - s_{31})(\varrho r_{13} - s_{13}) \\ + & (\varrho r_{11} - s_{11})(\varrho r_{22} - s_{22}) - (\varrho r_{12} - s_{12})(\varrho r_{21} - s_{21}) = 0. \end{aligned}\]
Bezeichnet man die linke Seite dieser Gleichung mit\FA{q-F103-1-4}
\[a' \varrho^2 - c' \varrho + b' = 0, \tag{4}\]
so ist
\[\begin{aligned} c' &= r_{11} (s_{22} + s_{33} + s_{11}) - r_{11} s_{11} - r_{12} s_{21} - r_{21} s_{12} + \cdots \\ &= (r_{11} + r_{22} + r_{33}) (s_{11} + s_{22} + s_{33}) - \sum\limits_{\alpha, \beta} r_{\alpha\beta} s_{\beta\alpha}. \end{aligned}\]
Setzt man also zur Abkürzung\FA{q-F103-1-5}
\[a = r_{11} + r_{22} + r_{33}, \quad b = s_{11} + s_{22} + s_{33}, \tag{5}\]
so ist\FA{q-F103-1-6}
\[\sum\limits_{\alpha, \beta} r_{\alpha\beta} s_{\beta\alpha} = ab - c'. \tag{6}\]

Differentiirt man aber die Gleichung\FA{q-F103-1-7}
\[\sum\limits_{\beta, \alpha} r_\alpha s_{\alpha\beta} = 0\text{\Sic{f750}} \tag{7}\]
nach \(x_\beta\), so erhält man
\[\sum\limits_{\alpha} r_{\alpha\beta} s_{\alpha\beta} + \sum\limits_{\alpha} r_\alpha s_{\alpha\beta\beta} = 0,\]
also weil \(s_{\alpha\beta} = s_{\beta\alpha}\) ist,
\[\sum\limits_{\alpha, \beta} r_{\alpha\beta} s_{\beta\alpha} = - \sum\limits_{\alpha} r_\alpha \frac{\partial b}{\partial x_\alpha}\]
und mithin
\[c' = \sum r_\alpha \frac{\partial b}{\partial x_\alpha} + b \sum \frac{\partial r_\alpha}{\partial x_\alpha}\]
oder\FA{q-F103-1-8}
\[c' = \sum \frac{\partial (b r_\alpha)}{\partial x_\alpha}. \tag{8}\]
Ist nun \(s\) eine Potentialfunction, also \(b = 0\), so ist auch \(c' = 0\), und folglich stellt nach Formel \Go{de-q-F103-1-4}{(4)} die Gleichung \(\Phi = 0\) eine \NFolio{F103}{325}Minimalfläche dar. Es können nämlich in diesem Falle nicht etwa alle Coefficienten der Gleichung \Go{de-q-F103-1-4}{(4)} verschwinden. Denn da
\[\begin{aligned} a' &= r_{22} r_{33} - r_{23} r_{32} + r_{33} r_{11} - r_{31} r_{13} + r_{11} r_{22} - r_{12} r_{21}, \\ b' &= s_{22} s_{33} - s_{23}^2 + s_{33} s_{11} - s_{31}^2 + s_{11} s_{22} - s_{12}^2 \end{aligned} \tag{9}\]
ist, so ist\FA{q-F103-1-10}
\[b^2 - 2b' = \sum\limits_{\alpha, \beta} s_{\alpha\beta}^2. \tag{10}\]
Ist also \(s\) reell, so kann \(b'\) nicht zugleich mit \(b\) verschwinden.

Damit aber die Fläche (2) eine Minimalfläche sei, ist nicht nothwendig, daß \(b = 0\) ist, sondern wenn man
\[D\varphi = \sum r_\alpha \frac{\partial \varphi}{\partial x_\alpha} \tag{11}\]
setzt, nur daß \(b\) der partiellen Differentialgleichung \(D\varphi = -a\varphi\) genügt. Diese kann man so integriren: Nach Gleichung \Go{de-q-F103-1-7}{(7)} sind, weil \(s_{\alpha\beta} = s_{\beta\alpha}\) ist, die Functionen \(s_\beta\) drei particuläre Integrale der Differentialgleichung \(D\varphi = 0\), von denen zwei unabhängig sind, und mithin ist ihr allgemeines Integral eine willkürliche Funktion der Größen \(s_\beta\). Z. B. ist, da \(r_\beta\) eine Function der Coordinaten \(s_\alpha\) ist, \(Dr_\beta = 0\) oder\FA{q-F103-1-12}
\[\sum\limits_{\alpha} r_\alpha r_{\beta\alpha} = 0. \tag{12}\]
Bezeichnet man die Unterdeterminanten der Determinante (1) mit \(S_{\alpha\beta}\), so ist den Gleichungen \Go{de-q-F103-1-7}{(7)} zufolge \(S_{\alpha\beta} = k r_\alpha r_\beta\), und weil\FA{q-F103-1-13}
\[\sum\limits_{\alpha} r_\alpha^2 = 1 \tag{13}\]
ist, \(b' = \sum S_{\alpha\alpha} = k\), also
\[S_{\alpha\beta} = b' r_\alpha r_\beta. \tag{14}\]
Nun sind aber \(S_{11},\penalty300  S_{21},\penalty300  S_{31}\) die drei Determinanten, welche sich aus den partiellen Ableitungen erster Ordnung der beiden Functionen \(s_2\) und \(s_3\) bilden lassen, und mithin besteht zwischen ihnen die Gleichung \(\sum \frac{\partial S_{\alpha 1}}{\partial x_\alpha} = 0\) oder \(\sum \frac{\partial (b' r_\alpha r_1)}{\partial x_\alpha} = 0\); also weil nach Gleichung \Go{de-q-F103-1-12}{(12)} \(\sum r_\alpha \frac{\partial r_1}{\partial x_\alpha} = 0\) ist, ergiebt sich
\[\sum \frac{\partial (b' r_\alpha)}{\partial x_\alpha} = 0, \quad Db' = -ab'.\]
Daher ist\NFolio{F103}{326}
\[\sum r_\alpha \frac{\partial \left( \frac{b}{b'} \right)}{\partial x_\alpha} = \frac{c'}{b'} = \frac{1}{\varrho'} + \frac{1}{\varrho''}\]
die Summe der beiden Hauptkrümmungen. Soll nun \(b\) der Bedingung \(c' = 0\) oder \(Db = -ab\) genügen, so ist \(D\left(\frac{b}{b'}\right) = 0\), und mithin ist \(\frac{b}{b'}\) eine Function der Coordinaten \(s_\alpha\). Setzt man also \(e_{\alpha\beta} = 0\) oder 1\Sic{f751}, je nachdem \(\alpha = \beta\) ist, oder nicht, so erhält man den Satz:

Verschwindet die Hesse'sche Determinante \(|s_{\alpha\beta}|\) einer Function \(s\) von drei Parametern, so besteht zwischen ihren partiellen Ableitungen erster Ordnung \(s_\alpha\) eine Gleichung. Damit dieselbe eine Minimalfläche darstelle, ist nothwendig und hinreichend, daß die Summe der reciproken Werthe der beiden Wurzeln der Gleichung \(\frac{1}{\lambda} |s_{\alpha\beta} - \lambda e_{\alpha\beta}| = 0\) eine Function der Coordinaten \(s_\alpha\) ist.

Der Coefficient \(a'\) in der Gleichung \Go{de-q-F103-1-4}{(4)} läßt sich in ähnlicher Weise darstellen, wie nach Formel \Go{de-q-F103-1-8}{(8)} der Coefficient \(c'\). Mit Hülfe der Gleichung \Go{de-q-F103-1-12}{(12)} erhält man nämlich
\[Da = \sum\limits_{\alpha, \beta} r_\alpha \frac{\partial r_{\beta\beta}}{\partial x_\alpha} = \sum r_\alpha \frac{\partial r_{\beta\alpha}}{\partial x_\beta} = - \sum r_{\alpha\beta} r_{\beta\alpha} = -a^2 + 2a'\]
und demnach
\[\sum\limits_{\alpha} \frac{\partial (a r_\alpha)}{\partial x_\alpha} = 2a', \quad Da = 2a' - a^2.\]
Da endlich der Gleichung \Go{de-q-F103-1-4}{(4)} zufolge \(\frac{a'}{b'}\) und \(\frac{c'}{b'}\) Functionen der Coordinaten \(s_\alpha\) sind, so ist \(D\left(\frac{a'}{b'}\right) = 0\) und \(D\left(\frac{c'}{b'}\right) = 0\), und mithin ergeben sich die Formeln\FA{q-F103-1-15}
\[\begin{aligned} Da' &= -aa', & Db' &= -ab', & Dc' &= -ac', \\ Da &= 2a' - a^2, & Db &= c' - ab, & Dc &= -ac. \end{aligned} \tag{15}\]
Die letzte, welche ich der Vollständigkeit wegen mit aufgeführt habe, bezieht sich auf eine Größe \(c\), die ich erst später benutzen werde, und die so definirt ist: Aus der Gleichung \Go{de-q-F103-1-13}{(13)} folgt
\[\sum\limits_{\alpha} r_\alpha r_{\alpha\beta} = 0 \tag{16}\]
und daraus in Verbindung mit (12) \(\sum r_\alpha (r_{\alpha\beta} - r_{\beta\alpha}) = 0\), also\Fn{Sind die Größen \(r_\alpha\) drei beliebige Functionen der Variabeln \(x_\beta\), so hat der \Sperr{Pfaff}'sche Differentialausdruck \(\sum r_\alpha dx_\alpha\) die Klasse 1, wenn die drei Größen \(r_{\alpha\beta} - r_{\beta\alpha}\) verschwinden, die Klasse 2, wenn dies nicht der Fall ist, aber die Größe \(c = r_1 (r_{23} - r_{32}) + r_2 (r_{31} - r_{13}) + r_3 (r_{12} - r_{21}) = 0\) ist, und die Klasse 3, wenn \(c\) von Null verschieden ist. Der Gleichung \Go{de-q-F103-1-17}{(17)} zufolge hat der oben untersuchte Ausdruck niemals die Klasse 2.}\NFolio{F103}{327}\FA{q-F103-1-17}
\[\frac{r_{23} - r_{32}}{r_1} = \frac{r_{31} - r_{13}}{r_2} = \frac{r_{12} - r_{21}}{r_3} = c, \tag{17}\]
so daß
\[\begin{aligned} c &= r_1 (r_{23} - r_{32}) + r_2 (r_{31} - r_{13}) + r_3 (r_{12} - r_{21}), \\ c^2 &= (r_{23} - r_{32})^2 + (r_{31} - r_{13})^2 + (r_{12} - r_{21})^2 \end{aligned} \tag{18}\]
ist. Aus der identischen Gleichung
\[\frac{\partial (r_{23} - r_{32})}{\partial x_1} + \frac{\partial (r_{31} - r_{13})}{\partial x_2} + \frac{\partial (r_{12} - r_{21})}{\partial x_3} = 0\]
ergiebt sich daher die Relation \(Dc = -ac\). Aus den Gleichungen \Go{de-q-F103-1-15}{(15)} leitet man die wichtigen Beziehungen ab
\[D\left(\frac{a}{2a'}\right) = 1, \quad D\left(\frac{b}{c'}\right) = 1. \tag{19}\]
Der nämlichen Differentialgleichung \(D\varphi = 1\) genügt auch jede der beiden Wurzeln der Gleichung \(a'\lambda^2 - a\lambda + 1 = 0\), sowie auch der Ausdruck \(\sum r_\alpha x_\alpha\).

\Head{\SecMark{F103-s2}{§ 2}§ 2.}
Da man aus der Gleichung \(c' = 0\) nicht schließen kann, daß \(b = 0\) ist, so genügt der entwickelte Satz noch nicht zur Lösung der Aufgabe, alle Potentialfunctionen zu finden, deren Hesse'sche Determinante verschwindet. Um dies Ziel zu erreichen, stellt Herr \Sperr{Weingarten} folgenden weiteren Satz auf:

Ist \(\Delta\varphi\) der zweite Differentialparameter der Function \(\varphi(s_1,\penalty300  s_2,\penalty300  s_3)\) für die Fläche \(\Phi = 0\), so ist
\[t = \sum s_\alpha x_\alpha - s \tag{1}\]
eine Function der Coordinaten \(s_\alpha\), welche der Gleichung \(\Delta t = 0\) genügt.

Für den zweiten Differentialparameter hat Herr \Sperr{Beltrami} (Math. Ann. Bd. 1, S. 581) den Ausdruck
\[\Delta \varphi = \sum \frac{\partial^2 \varphi}{\partial s_\alpha^2} - \sum r_\alpha r_\beta \frac{\partial^2 \varphi}{\partial s_\alpha \partial s_\beta} - \left( \frac{1}{\varrho'} + \frac{1}{\varrho''} \right) \sum r_\alpha \frac{\partial \varphi}{\partial s_\alpha}\] \NFolio{F103}{328}angegeben. Benutzt man die drei linearen Differentialparameter
\[\Delta_\alpha \varphi = \frac{\partial \varphi}{\partial s_\alpha} - r_\alpha \sum\limits_{\beta} r_\beta \frac{\partial \varphi}{\partial s_\beta}, \tag{2}\]
so kann man diese Gleichung auf die elegante Form
\[\Delta \varphi = \sum \Delta_\alpha^2 \varphi \tag{3}\]
bringen, wie ich nächstens in einer ausführlicheren Arbeit darlegen werde. Das Zeichen \(\Delta_\alpha^2 \varphi\) bedeutet hier \(\Delta_\alpha (\Delta_\alpha \varphi)\), d. h. die Operation \(\Delta_\alpha\) soll auf den Ausdruck \(\Delta_\alpha \varphi\) angewendet werden. Der Beweis des oben ausgesprochenen Satzes beruht auf der folgenden identischen Gleichung (vgl. \Sperr{Borchardt}, Crelle's Journ. Bd. 30, Seite 44, (9)):

Ist \(|\lambda e_{\alpha\beta} - a_{\alpha\beta}| = \lambda^3 - a\lambda^2 + a'\lambda - a''\) die charakteristische Determinante der bilinearen Form \(f = \sum a_{\alpha\beta} u_\alpha v_\beta\), und ist \(f^0 = \sum u_\lambda v_\lambda\), \(f' = \sum \frac{\partial f}{\partial v_\lambda} \frac{\partial f}{\partial u_\lambda}\), so ist die adjungirte Form von \(f\)\FA{q-F103-2-4}
\[- \begin{vmatrix} 0 & u_1 & u_3 & u_3 \\ v_1 & a_{11} & a_{12} & a_{13} \\ v_2 & a_{21} & a_{22} & a_{23} \\ v_3 & a_{31} & a_{32} & a_{33} \end{vmatrix} = f' - af + a'f^0.\text{\Sic{f752}} \tag{4}\]
Wendet man diesen Satz auf die quadratische Form \(\sum s_{\alpha\beta} u_\alpha u_\beta\) an, deren adjungirte Form \(\sum S_{\alpha\beta} u_\alpha u_\beta = b' (\sum r_\alpha u_\alpha)^2\) ist, und setzt man
\[s'_{\alpha\beta} = \sum\limits_{\lambda} s_{\alpha\lambda} s_{\beta\lambda}, \tag{5}\]
so erhält man\FA{q-F103-2-6}
\[\sum s'_{\alpha\beta} u_\alpha u_\beta = \sum\limits_{\alpha} (\sum\limits_{\beta} s_{\alpha\beta} u_\beta)^2 = b \sum s_{\alpha\beta} u_\alpha u_\beta - b' \sum u_\alpha^2 + b' (\sum r_\alpha u_\alpha)^2, \tag{6}\]
oder wenn man \(u_\alpha\) durch \(dx_\alpha\) ersetzt,
\[\sum ds_\alpha^2 = b \sum ds_\alpha dx_\alpha - b' \sum dx_\alpha^2 + b' (\sum r_\alpha dx_\alpha)^2. \tag{7}\]
Setzt man nun \(\frac{\partial t}{\partial s_\alpha} = t_\alpha\), so folgt aus \(dt = \sum x_\alpha ds_\alpha = \sum t_\alpha ds_\alpha\) und \(\sum r_\alpha ds_\alpha = 0\), daß \(x_\alpha - t_\alpha = p r_\alpha\) ist, wo \(p\) ein Proportionalitätsfactor ist. Daher ist
\[\Delta_\alpha t = t_\alpha - r_\alpha \sum r_\beta t_\beta = x_\alpha - p r_\alpha - r_\alpha \sum r_\beta (x_\beta - p r_\beta),\]
also
\[\Delta_\alpha t = x_\alpha - r_\alpha \sum\limits_{\beta} r_\beta x_\beta. \tag{8}\]
Zu demselben Resultat gelangt man mittelst der Formel\NFolio{F103}{329}\FA{q-F103-2-9}
\[b' \Delta_\alpha \varphi = b \frac{\partial \varphi}{\partial x_\alpha} - \sum\limits_{\beta} s_{\alpha\beta} \frac{\partial \varphi}{\partial x_\beta}, \tag{9}\]
die sich aus der Gleichung \Go{de-q-F103-2-6}{(6)} und den Relationen
\[\frac{\partial \varphi}{\partial x_\alpha} = \sum\limits_{\beta} s_{\alpha\beta} \frac{\partial \varphi}{\partial s_\beta}, \quad \sum\limits_{\beta} s_{\alpha\beta} \frac{\partial \varphi}{\partial x_\beta} = \sum\limits_{\beta} s'_{\alpha\beta} \frac{\partial \varphi}{\partial s_\beta}\]
ergiebt.

Setzt man \(\sum r_\beta x_\beta = r\), so ist, wie oben bemerkt \(Dr = \sum r_\alpha \frac{\partial r}{\partial x_\alpha} = 1\). Da ferner \(\sum\limits_{\alpha} r_\alpha s_{\alpha\beta} = 0\) ist, so ist
\[\begin{gathered} b' \Delta t = \sum b' \Delta_\alpha (\Delta_\alpha t) = b \sum\limits_{\alpha} \frac{\partial (x_\alpha - r r_\alpha)}{\partial x_\alpha} - \sum\limits_{\alpha, \beta} s_{\alpha\beta} \frac{\partial (x_\alpha - r r_\alpha)}{\partial x_\beta} = \\ 3b - b - br \sum r_{\alpha\alpha} - \sum s_{\alpha\alpha} + r \sum s_{\alpha\beta} r_{\alpha\beta}, \end{gathered}\]
also nach \Go{de-q-F103-1-5}{(5)} und (6) \Go{de-F103-s1}{§ 1}\FA{q-F103-2-10}
\[b' \Delta t = b - c' (\sum r_\alpha x_\alpha), \quad - \frac{b' \Delta t}{r^2} = \sum \frac{\partial \left( \frac{b r_\alpha}{r} \right)}{\partial x_\alpha}. \tag{10}\]
Ist also \(b = 0\) und demnach auch \(c' = 0\), so ist auch \(\Delta t = 0\).

Nunmehr lassen sich die Sätze des Herrn \Sperr{Weingarten} umkehren. Seien \(s_1,\penalty300  s_2,\penalty300  s_3\) rechtwinklige Coordinaten, sei \(\Phi(s_1,\penalty300  s_2,\penalty300  s_3) = 0\) die Gleichung einer Fläche und \(t\) eine beliebige Function der Coordinaten \(s_\alpha\). Berechnet man dann aus den vier Gleichungen \(t_\alpha + p r_\alpha = x_\alpha\) und \(\Phi = 0\) die vier Größen \(s_\alpha\) und \(p\), und setzt man die erhaltenen Werthe in den Ausdruck \(s = \sum s_\alpha x_\alpha - t\) ein, so wird \(s\) eine Function der Variabeln \(x_\alpha\), deren partielle Ableitungen \(\frac{\partial s}{\partial x_\alpha} = s_\alpha\) sind, und der Gleichung \(\Phi = 0\) zufolge verschwindet die Determinante \(|s_{\alpha\beta}|\). Stellt nun die Gleichung \(\Phi = 0\) eine Minimalfläche dar, so ist \(c' = 0\), und genügt ferner \(t\) der Differentialgleichung \(\Delta\varphi = 0\), so ist nach Formel \Go{de-q-F103-2-10}{(10)} auch \(b = 0\), also ist \(s\) eine Potentialfunction.

Will man allgemein die Transformation des zweiten Differentialparameters durchführen, so ergiebt sich aus der Formel \Go{de-q-F103-2-9}{(9)}
\[\begin{aligned} b' \Delta(\varphi) &= \sum\limits_{\alpha} b \frac{\partial \Delta_\alpha(\varphi)}{\partial x_\alpha} - \sum\limits_{\alpha, \beta} s_{\alpha\beta} \frac{\partial \Delta_\beta(\varphi)}{\partial x_\beta} \\ &= \sum\limits_{\alpha} \frac{\partial}{\partial x_\alpha} (b \Delta_\alpha \varphi - \sum\limits_{\beta} s_{\alpha\beta} \Delta_\beta(\varphi)), \end{aligned}\]
weil
\[\sum\limits_{\alpha} \frac{\partial s_{\alpha\beta}}{\partial x_\alpha} = \frac{\partial \sum s_{\alpha\alpha}}{\partial x_\beta} = \frac{\partial b}{\partial x_\beta}\] \NFolio{F103}{330}ist. Nun ist aber
\[bb' \Delta_\alpha \varphi - b' \sum\limits_{\beta} s_{\alpha\beta} \Delta_\beta(\varphi) = b^2 \frac{\partial \varphi}{\partial x_\alpha} - 2b \sum\limits_{\beta} s_{\alpha\beta} \frac{\partial \varphi}{\partial x_\beta} + \sum\limits_{\beta} s'_{\alpha\beta} \frac{\partial \varphi}{\partial x_\beta},\]
also nach Formel \Go{de-q-F103-2-6}{(6)} gleich
\[(b^2 - b') \frac{\partial \varphi}{\partial x_\alpha} - b \sum\limits_{\beta} s_{\alpha\beta} \frac{\partial \varphi}{\partial x_\beta}.\]
Denn weil \(\varphi\) eine Function der Coordinaten \(s_\alpha\) ist, so ist
\[\sum r_\alpha \frac{\partial \varphi}{\partial x_\alpha} = 0.\]
Demnach ergiebt sich
\[\Delta(\varphi) = \frac{1}{b'} \sum \frac{\partial}{\partial x_\alpha} \frac{1}{b'} \left( (b^2 - b') \frac{\partial \varphi}{\partial x_\alpha} - b \sum s_{\alpha\beta} \frac{\partial \varphi}{\partial x_\beta} \right). \tag{11}\]

\Head{\SecMark{F103-s3}{§ 3}§ 3.}
Die Transformation des zweiten Differentialparameters läßt sich auch durch einen besonderen Kunstgriff auf den bekannten Satz von \Sperr{Jacobi} (Gesammelte Werke, Bd. 2, Seite 196) zurückführen:

Ist \(\sum a_{\alpha\beta} dx_\alpha dx_\beta\) ein quadratischer Differentialausdruck, dessen Determinante \(A = |a_{\alpha\beta}|\) von Null verschieden ist, und ist \(A_{\alpha\beta}\) der Coefficient von \(a_{\alpha\beta}\) in dieser Determinante, so ist
\[\frac{1}{\sqrt{A}} \sum\limits_{\alpha} \frac{\partial}{\partial x_\alpha} \left[ \frac{1}{\sqrt{A}} \sum\limits_{\beta} A_{\alpha\beta} \frac{\partial \varphi}{\partial x_\beta} \right]\]
eine dem Ausdruck \Sperr{zugeordnete} Form, welche bei jeder Transformation desselben invariant bleibt.

Da die Coordinaten \(s_\alpha\) der Gleichung \(\Phi = 0\) genügen, so lassen sie sich durch zwei unabhängige Variabeln \(p_1\) und \(p_2\) ausdrücken, welche Functionen der Größen \(x_\beta\) sind. Sei \(p_3\) eine dritte von jenen unabhängige Function dieser Größen und
\[\sum r_\alpha dx_\alpha = \sum q_\alpha dp_\alpha. \tag{1}\]
Dann ist, weil \(p_1\) und \(p_2\) Functionen der Coordinaten \(s_\alpha\) sind,
\[\begin{aligned} \sum \frac{\partial p_1}{\partial x_\alpha} r_\alpha &= 0, & \sum \frac{\partial p_2}{\partial x_\alpha} r_\alpha &= 0, & \sum r_\alpha r_\alpha &= 1, \\ \sum \frac{\partial p_1}{\partial x_\alpha} \frac{\partial x_\alpha}{\partial p_3} &= 0, & \sum \frac{\partial p_2}{\partial x_\alpha} \frac{\partial x_\alpha}{\partial p_3} &= 0, & \sum r_\alpha \frac{\partial x_\alpha}{\partial p_3} &= q_3 \end{aligned}\]
und mithin\NFolio{F103}{331}
\[\frac{\partial x_\alpha}{\partial p_3} = q_3 r_\alpha. \tag{2}\]
Daher ist, weil \(r_\alpha\) von \(p_3\) unabhängig ist,
\[\begin{gathered} \frac{\partial q_3}{\partial p_1} - \frac{\partial q_1}{\partial p_3} = \frac{\partial}{\partial p_1} \left( \sum r_\alpha \frac{\partial x_\alpha}{\partial p_3} \right) - \frac{\partial}{\partial p_3} \left( \sum r_\alpha \frac{\partial x_\alpha}{\partial p_1} \right) = \\ \sum \frac{\partial r_\alpha}{\partial p_1} \frac{\partial x_\alpha}{\partial p_3} = q_3 \sum r_\alpha \frac{\partial r_\alpha}{\partial p_1} = 0, \end{gathered}\]
also\FA{q-F103-3-3}
\[\frac{\partial q_1}{\partial p_3} = \frac{\partial q_3}{\partial p_1}, \quad \frac{\partial q_2}{\partial p_3} = \frac{\partial q_3}{\partial p_2}, \tag{3}\]
(aber nicht nothwendig \(\frac{\partial q_1}{\partial p_2} = \frac{\partial q_2}{\partial p_1}\)). Um aber die Darstellung noch mehr zu vereinfachen, wähle ich \(p_3\) so, daß \(Dp_3 = 1\) ist\Fn{Die Größe \(p_3\) ist von Herrn \Sperr{Weingarten} mit \(r\), von mir im vorigen § mit \(p\) bezeichnet worden. Durch die Annahme \(p_3 = \frac{a}{2a'}\) wird die von Herrn \Sperr{Weingarten}, S. 322, aufgestellte Bedingung (16) erfüllt.}, setze also z. B. \(p_3 = \frac{a}{2a'}\) (vgl. (19) \Go{de-F103-s1}{§ 1}). Dann wird
\[q_3 = q_3 \sum r_\alpha \frac{\partial p_3}{\partial x_\alpha} = \sum \frac{\partial p_3}{\partial x_\alpha} \frac{\partial x_\alpha}{\partial p_3} = \frac{\partial p_3}{\partial p_3} = 1,\]
und mithin sind den Gleichungen \Go{de-q-F103-3-3}{(3)} zufolge \(q_1\) und \(q_2\) von \(p_3\) unabhängig\Fn{Die Klasse des Differentialausdrucks \(\sum r_\alpha dx_\alpha\) ist also gleich 1 oder 3, je nachdem \(q_1 dp_1 + q_2 dp_2\) ein vollständiges Differential ist, oder nicht, und kann folglich nie gleich 2 sein.}.

Ist nun \(\sum ds_\alpha^2 = a_{11} dp_1^2 + 2a_{12} dp_1 dp_2 + a_{22} dp_2^2\), so geht der ternäre quadratische Differentialausdruck
\[a_{11} dp_1^2 + 2a_{12} dp_1 dp_2 + a_{22} dp_2^2 + (\sum q_\alpha dp_\alpha)^2 \tag{4}\]
durch Einführung der Variabeln \(x_\beta\) in
\[\sum s'_{\alpha\beta} dx_\alpha dx_\beta + (\sum r_\alpha dx_\alpha)^2 \tag{5}\]
über. Die Determinante des Ausdrucks (4) ist
\[A = \begin{vmatrix} a_{11} + q_1^2 & a_{12} + q_1 q_2 & q_1 \\ a_{21} + q_2 q_1 & a_{22} + q_2^2 & q_2 \\ q_1 & q_2 & 1 \end{vmatrix} = a_{11} a_{22} - a_{12}^2,\]
ihre Unterdeterminanten sind\NFolio{F103}{332}
\[\begin{gathered} A_{11} = a_{22}, \quad A_{12} = -a_{12}, \quad A_{22} = a_{11} \\ A_{13} = a_{12} q_2 - a_{22} q_1, \quad A_{23} = a_{12} q_1 - a_{11} q_2. \end{gathered}\]
Demnach sind \(A\), \(A_{13}\) und \(A_{23}\) von \(p_3\) unabhängig Setzt man nun
\[\sqrt{A}\, \Delta \varphi = \frac{\partial}{\partial p_1} \frac{1}{\sqrt{A}} \left[ a_{22} \frac{\partial \varphi}{\partial p_1} - a_{12} \frac{\partial \varphi}{\partial p_2} \right] + \frac{\partial}{\partial p_2} \frac{1}{\sqrt{A}} \left[ -a_{21} \frac{\partial \varphi}{\partial p_1} + a_{11} \frac{\partial \varphi}{\partial p_2} \right], \tag{6}\]
so ist die dem Ausdruck (4) zugeordnete Form gleich
\[\begin{aligned} \Delta \varphi + \frac{1}{\sqrt{A}} \left[ \frac{\partial}{\partial p_1} \left( \frac{A_{13}}{\sqrt{A}} \frac{\partial \varphi}{\partial p_3} \right) + \frac{\partial}{\partial p_2} \left( \frac{A_{23}}{\sqrt{A}} \frac{\partial \varphi}{\partial p_3} \right) + \frac{\partial}{\partial p_3} \left( \frac{A_{33}}{\sqrt{A}} \frac{\partial \varphi}{\partial p_3} \right) \right] + & \\ + \frac{1}{A} \left[ A_{31} \frac{\partial^2 \varphi}{\partial p_1 \partial p_3} + A_{32} \frac{\partial^2 \varphi}{\partial p_2 \partial p_3} \right], & \end{aligned}\]
also wenn \(\varphi\) von \(p_3\) unabhängig ist, gleich \(\Delta \varphi\).

Um die Determinante und die adjungirte Form des Ausdrucks (5) zu berechnen, bemerke ich, daß
\[\begin{gathered} |\lambda u_\alpha, r_\alpha, s_{\alpha 1}, s_{\alpha 2}, s_{\alpha 3}|^2 = |s'_{\alpha\beta} + r_\alpha r_\beta + \lambda^2 u_\alpha u_\beta| \\ = - \begin{vmatrix} -1 & \lambda u_1 & \lambda u_2 & \lambda u_3 \\ \lambda u_1 & s'_{11} + r_1^2 & s'_{12} + r_1 r_2 & s'_{13} + r_1 r_3 \\ \lambda u_2 & s'_{21} + r_2 \tau_1 & s'_{22} + r_2^2 & s'_{23} + r_2 r_3 \\ \lambda u_3 & s'_{31} + r_3 r_1 & s'_{32} + r_3 r_2 & s'_{33} + r_3^2 \end{vmatrix}. \end{gathered}\text{\Sic{f753}}\]
Daher ist die gesuchte Determinante das constante Glied und die adjungirte Form der Coefficient von \(\lambda^2\) in diesem Ausdruck. Die Determinante ist folglich die Summe der Quadrate von 4 Determinanten, von denen eine \(|s_{\alpha\beta}| = 0\) ist. Eine der drei andern ist
\[|r_\alpha, s_{\alpha 1}, s_{\alpha 2}| = \sum S_{\alpha 3} r_\alpha = b' r_3 \sum r_\alpha^2\]
und die Summe ihrer Quadrate ist \(b'^2\).

Die adjungirte Form aber ist die Summe der Quadrate von 6 Determinanten. Drei derselben haben die Form
\[|u_\alpha, s_{\alpha 1}, s_{\alpha 2}| = \sum S_{\alpha 3} u_\alpha = b' r_3 \sum r_\alpha u_\alpha,\]
die Summe ihrer Quadrate ist \(b'^2 (\sum r_\alpha u_\alpha)^2\). Das Quadrat einer der drei übrigen Determinanten ist
\[\begin{vmatrix} u_1 & r_1 & s_{11} \\ u_2 & r_2 & s_{21} \\ u_3 & r_3 & s_{31} \end{vmatrix}^2 = \begin{vmatrix} \sum u_\alpha^2 & \sum u_\alpha r_\alpha & \sum u_\alpha s_{\alpha 1} \\ \sum u_\alpha r_\alpha & 1 & 0 \\ \sum u_\alpha s_{\alpha 1} & 0 & \sum s_{\alpha 1}^2 \end{vmatrix}\]
und ihre Summe ist nach \Go{de-q-F103-1-10}{(10)} \Go{de-F103-s1}{§ 1}
\[(b^2 - 2b') [\sum u_\alpha^2 - (\sum \tau_\alpha u_\alpha)^2] - \sum\limits_{\beta} (\sum\limits_{\alpha} s_{\alpha\beta} u_\alpha)^2,\text{\Sic{f754}}\] \NFolio{F103}{333}also nach Formel \Go{de-q-F103-2-6}{(6)} \Go{de-F103-s2}{§ 2} gleich
\[(b^2 - b') [\sum u_\alpha^2 - (\sum r_\alpha u_\alpha)^2] - b \sum s_{\alpha\beta} u_\alpha u_\beta.\]
Mithin ist die Determinante des Ausdrucks (5) gleich \(b'^2\) und ihre Unterdeterminanten sind die Coefficienten der Form
\[(b^2 - b') \sum u_\alpha^2 - b \sum s_{\alpha\beta} u_\alpha u_\beta + (b'^2 + b' - b^2) (\sum r_\alpha u_\alpha)^2. \tag{7}\]
Ist nun \(\varphi\) von \(p_3\) unabhängig, so ist \(\sum r_\alpha \frac{\partial \varphi}{\partial x_\alpha} = 0\), und mithin ist die Form (11) \Go{de-F103-s2}{§ 2} die dem Ausdruck (5) zugehörige Form.

\Head{\SecMark{F103-s4}{§ 4}§ 4.}
Die vorangehenden Entwicklungen hängen, wie schon die Gleichung \Go{de-q-F103-2-4}{(4)} \Go{de-F103-s2}{§ 2} zeigt, auf's engste mit der Theorie der \Sperr{Matricen} zusammen oder der \Sperr{Formen}, wie ich sie in meiner Arbeit \Sperr{\Go{de-F12}{Ueber lineare Substitutionen und bilineare Formen}} (Crelle's Journal Bd. 84) genannt habe. Ist
\[|\lambda E - A| = \lambda^3 - a\lambda^2 + a'\lambda - a'' = \varphi(\lambda)\]
die charakteristische Function einer ternären Form \(A = \sum a_{\alpha\beta} u_\alpha v_\beta\), so genügt \(A\) der Gleichung\FA{q-F103-4-1}
\[\varphi(A) = 0, \quad A^3 - aA^2 + a'A - a''E = 0. \tag{1}\]
Den Coefficienten \(a\), den ich im Folgenden oft gebrauche, will ich nach dem Vorgange des Herrn \Sperr{Dedekind} die \Sperr{Spur} der Form \(A\) nennen. Da \(a''\) die Determinante der Form \(A\) ist, so ist \(a''A^{-1}\) ihre \Sperr{adjungirte} Form, die ich mit \(\bar{A}\) bezeichnen will. Aus der Gleichung \Go{de-q-F103-4-1}{(1)} ergiebt sich dann, wenn \(a''\) von Null verschieden ist,\FA{q-F103-4-2}
\[\bar{A} = A^2 - aA + a'E. \tag{2}\]
Da aber beide Seiten dieser Gleichung, welche mit der Formel \Go{de-q-F103-2-4}{(4)} \Go{de-F103-s2}{§ 2} übereinstimmt, \Sperr{ganze} Functionen der Coefficienten \(a_{\alpha\beta}\) sind, so gilt sie auch, wenn \(a'' = 0\) ist.

Im Folgenden handelt es sich nun um die Beziehungen zwischen den drei Formen
\[R = \begin{pmatrix} r_{11} & r_{12} & r_{13} \\ r_{21} & r_{22} & r_{23} \\ r_{31} & r_{32} & r_{33} \end{pmatrix}, \quad S = \begin{pmatrix} s_{11} & s_{12} & s_{13} \\ s_{21} & s_{22} & s_{23} \\ s_{31} & s_{32} & s_{33} \end{pmatrix}, \quad T = \begin{pmatrix} 0 & r_3 & -r_2 \\ -r_3 & 0 & r_1 \\ r_2 & -r_1 & 0 \end{pmatrix}\]
und denen, welche durch Zusammensetzung aus ihnen entstehen. Von diesen Formen ist \(S\) \Sperr{symmetrisch} und \(T\) \Sperr{alternirend}. Bezeichnet man die \Sperr{conjugirte} Form von \(R\) mit \(R'\), so ist nach \Go{de-q-F103-1-17}{(17)} \Go{de-F103-s1}{§ 1}\NFolio{F103}{334}\FA{q-F103-4-3}
\[R - R' = cT. \tag{3}\]
Nach Satz (1) genügen diese Formen den Gleichungen\FA{q-F103-4-4}
\[R^3 - aR^2 + a'R = 0, \quad S^3 - bS^2 + b'S = 0, \quad T^3 + T = 0. \tag{4}\]
Die adjungirte Form von \(T\) ist\FA{q-F103-4-5}
\[E + T^2 = \begin{pmatrix} r_1^2 & r_1 \tau_2 & r_1 r_3 \\ r_2 r_1 & r_2^2 & r_2 r_3 \\ r_3 r_1 & r_3 r_2 & r_3^2 \end{pmatrix}.\text{\Sic{f755}} \tag{5}\]
Nach den Formeln \Go{de-q-F103-1-7}{(7)}, (12) und (16) \Go{de-F103-s1}{§ 1} verschwinden die Producte \(R(E + T^2)\), \((E + T^2)R\), \(S(E + T^2)\) und \((E + T^2)S\). Demnach ist\FA{q-F103-4-6}
\[RT^2 = T^2R = -R, \quad ST^2 = T^2S = -S. \tag{6}\]

Denselben Gleichungen zufolge können sich die Unterdeterminanten der Form \(R\) von den Elementen (5) nur um einen gemeinsamen Factor \(k\) unterscheiden, und mithin ist die adjungirte Form von \(R\)
\[\bar{R} = R^2 - aR + a'E = k(E + T^2).\]
Multiplicirt man diese Gleichung mit \(E + T^2\), so erhält man nach \Go{de-q-F103-4-4}{(4)} und (6) \(a' = k\). Auf diesem Wege findet man die Gleichungen\FA{q-F103-4-7}
\[R^2 = aR + a'T^2, \quad S^2 = bS + b'T^2. \tag{7}\]
Die nämliche Methode kann man auch auf die Form
\[X = \varrho R + \sigma S + \tau T + \vartheta T^2 \tag{8}\]
anwenden, wo \(\varrho,\penalty300  \sigma,\penalty300  \tau,\penalty300  \vartheta\) willkürliche Constanten sind. Ihre Spur ist
\[f = \varrho a + \sigma b - 2\vartheta. \tag{9}\]
Mithin ist\FA{q-F103-4-10}
\[X^2 = fX + gT^2, \tag{10}\]
und ich werde zeigen, daß
\[g(\varrho, \sigma, \tau, \vartheta) = a'\varrho^2 + b'\sigma^2 + \tau^2 + \vartheta^2 + c'\varrho\sigma + c\varrho\tau - a\varrho\vartheta - b\sigma\vartheta \tag{11}\]
ist. Daß in dieser quadratischen Form die Coefficienten von \(\varrho^2,\penalty300  \sigma^2,\penalty300  \tau^2,\penalty300  \vartheta^2,\penalty300  \varrho\vartheta,\penalty300  \sigma\vartheta,\penalty300  \tau\vartheta\) richtig bestimmt sind, ergiebt sich aus den Gleichungen \Go{de-q-F103-4-6}{(6)} und (7). Es ist also nur noch nachzuweisen, daß in den Gleichungen\FA{q-F103-4-12}
\[\begin{aligned} RS + SR &= aS + bR + c'T^2 \\ RT + TR &= aT + cT^2 \\ ST + ST &= bT \end{aligned}\text{\Sic{f756}} \tag{12}\] \NFolio{F103}{335}die Coefficienten von \(T^2\) die angegebenen Werthe haben. Dies folgt für die letzte daraus, daß \(ST + TS\) eine alternirende Form ist, weil die conjugirte Form von \(AB\) gleich \(B'A'\) ist, und für die vorletzte daraus, daß nach \Go{de-q-F103-4-3}{(3)} \(RT + TR' = RT + TR - cT^2\) eine alternirende Form ist. Um endlich die erste Gleichung darzuthun, genügt die Bemerkung, daß die Spur\Fn{Die Formen \(AB\) und \(BA\) haben immer dieselbe Spur. Sind nämlich zunächst die Coefficienten von \(B\) willkürliche Größen, so sind die Formen \(BA\) und \(AB = B^{-1}(BA)B\) ähnlich, haben also beide dieselbe charakteristische Function. Da aber deren Coefficienten ganze Functionen der Coefficienten von \(B\) sind, so haben \(AB\) und \(BA\) auch dann dieselbe charakteristische Function, wenn die Determinante von \(B\) verschwindet.} von \(RS\) und von \(SR\) nach \Go{de-q-F103-1-6}{(6)} \Go{de-F103-s1}{§ 1} gleich \(\sum r_{\alpha\beta} s_{\beta\alpha} = ab - c'\) und die von \(T^2\) nach \Go{de-q-F103-4-5}{(5)} gleich \(-2\) ist. Ein specieller Fall der Formel \Go{de-q-F103-4-10}{(10)} ist die Gleichung
\[(\varrho R - S)^2 = (a\varrho - b)(\varrho R - S) + (a'\varrho^2 - c'\varrho + b')T^2,\]
welche die Grundlage des in \Go{de-F103-s1}{§ 1} geführten Beweises bildet.

Nach Gleichung \Go{de-q-F103-4-10}{(10)} haben sämmtliche Formen der Schaar \(\varrho R + \sigma S + \tau T + \vartheta T^2\) (von einem scalaren Factor abgesehen) dieselbe adjungirte Form \(E + T^2\), und eine leichte Abzählung zeigt, daß umgekehrt alle Formen, die den Bedingungen \(X(E + T^2) = (E + T^2)X = 0\) genügen, in dieser Schaar enthalten sind. Die Unterdeterminanten der Derminante\Sic{f757} dieser Formenschaar sind alle durch die quadratische Form \(g(\varrho,\penalty300  \sigma,\penalty300  \tau,\penalty300  \vartheta)\) theilbar, und unterscheiden sich von einander nur durch Factoren, die von \(\varrho,\penalty300  \sigma,\penalty300  \tau,\penalty300  \vartheta\) unabhängig sind. Da aber ein Product von beliebig vielen der Formen \(R,\penalty300  S,\penalty300  T\) den nämlichen Bedingungen genügt, so lassen sich alle diese Producte aus vier unter ihnen linear zusammensetzen. Die dazu nöthigen Formeln kann man so erhalten.

Differentiirt man die Gleichung \(\sum\limits_{\lambda} s_{\alpha\lambda} r_\lambda = 0\) nach \(x_\beta\), so erhält man \(\sum\limits_{\lambda} s_{\alpha\lambda} r_{\lambda\beta} = - \sum\limits_{\lambda} s_{\alpha\beta\lambda} r_\lambda\). Mithin ist die Form \(SR\) symmetrisch
\[SR = R'S \tag{13}\]
Ebenso ist \(ST - TS\) symmetrisch und auch \(RT - TR\), weil nach \Go{de-q-F103-4-3}{(3)} \(RT - TR = -TR' + R'T\) ist. Nach (12) ist
\[(ST - TS)^2 = (2ST - bT)(-2TS + bT) = 4(S^2 - bS) - b^2 T^2,\]
und auf diesem Wege findet man die Gleichungen
\[(ST - TS)^2 = -(b^2 - 4b')T^2, \quad (RT - TR)^2 = -(a^2 + c^2 - 4a')T^2. \tag{14}\] \NFolio{F103}{336}Da die Wurzeln der Gleichungen
\[|s_{\alpha\beta} - \lambda e_{\alpha\beta}| = 0 \quad \text{und} \quad |r_{\alpha\beta} + r_{\beta\alpha} - \lambda e_{\alpha\beta}| = 0\]
reell sind, so sind \(b^2 - 4b'\) und \(a^2 + c^2 - 4a'\) positiv. Ferner ergiebt sich mittelst der Formeln \Go{de-q-F103-4-12}{(12)} und (13)
\[\begin{gathered} (RT - TR)(ST - TS) = (2RT - aT - cT^2)(-2TS + bT) = \\ 2(2R - cT)S - 2(aS + bR) + bcT - abT^2 \\ = 2(R + R')S - 2(RS + SR - c'T^2) + bcT - abT^2 = bcT - (ab - 2c')T^2 \end{gathered}\]
und mithin, indem man auch zu den conjugirten Formen übergeht,\FA{q-F103-4-15}
\[\begin{aligned} (RT - TR)(ST - TS) &= bcT - (ab - 2c')T^2 \\ (ST - TS)(RT - TR) &= -bcT - (ab - 2c')T^2. \end{aligned} \tag{15}\]
Endlich ist
\[T(ST - TS) = T(-2TS + bT) = 2S + bT^2,\]
und indem man auch zu den conjugirten Formen übergeht, erhält man die Relationen
\[\begin{aligned} T(ST - TS) &= -(ST - TS)T = 2S + bT^2 \\ T(RT - TR) &= -(RT - TR)T = 2R - cT + aT^2. \end{aligned} \tag{16}\]
Multiplicirt man also die erste der Gleichungen \Go{de-q-F103-4-15}{(15)} links mit \(T\) und rechts mit \(ST - TS\), so findet man
\[bc(ST - TS) = -(b^2 - 4b')(2R - cT + aT^2) + (ab - 2c')(2S + bT^2). \tag{17}\]
Multiplicirt man die zweite jener Gleichungen links mit \(T\) und rechts mit \(RT - TR\), so findet man
\[bc(RT - TR) = -(ab - 2c')(2R - cT + aT^2) + (a^2 + c^2 - 4a')(2S + bT^2). \tag{18}\]
Ferner ist
\[2SR = SR + R'S = (SR + RS) - cTS\]
und mithin nach \Go{de-q-F103-4-12}{(12)} und (17)
\[bSR = b'(2R - cT + aT^2) + (ab - c')S. \tag{19}\]
Endlich ist \(R'R = R^2 - cTR\) und folglich nach \Go{de-q-F103-4-7}{(7)}, (12) und (18)
\[bR'R = c'(2R - cT + aT^2) + (a^2 + c^2 - 4a')S - ba'T^2. \tag{20}\]
Aus der identischen Gleichung
\[(S^2 - bS)R'R + S^2(R^2 - aR) = S(SR' + SR - aS - bR')R\]
ergiebt sich mittelst der Formeln \Go{de-q-F103-4-3}{(3)}, (7), (12) und (13) die Relation
\[b'R'R - c'SR + a'S^2 = 0. \tag{21}\] \NFolio{F103}{337}Da die Spur von \(TR\) nach \Go{de-q-F103-4-12}{(12)} gleich \(-c\) ist, so ist die von
\[R'R = R^2 - cTR = aR + a'T^2 - cTR \text{ gleich } a^2 + c^2 - 2a'.\]
Die Spur von \(S^2 = bS + b'T^2\) ist \(b^2 - 2b'\), und die von \(SR\), wie schon oben erwähnt, gleich \(ab - c'\). Daher ergiebt sich aus der letzten Formel die merkwürdige Relation
\[\begin{gathered} c'^2 - 4a'b' + b^2a' - bac' + (a^2 + c^2)b' = 0, \\ (b^2 - 4b')(a^2 + c^2 - 4a') - (ab - 2c')^2 = b^2c^2. \end{gathered} \tag{22}\]
Betrachtet man die symmetrischen Formen als quadratische Formen mit den Variabeln \(dx_\alpha\), so erkennt man in der symbolischen Beziehung (21) die für die Theorie der Flächen wichtige Gleichung (vgl. \Sperr{Weingarten}, Sitzungsberichte der Berl. Akad. 1886, S. 83)
\[b' \sum dr_\alpha^2 - c' \sum dr_\alpha ds_\alpha + a' \sum ds_\alpha^2,\text{\Sic{f758}} \tag{23}\]
in welcher die Coefficienten dieselben sind, wie in der Gleichung \Go{de-q-F103-1-4}{(4)} \Go{de-F103-s1}{§ 1}.

Mit Hülfe der entwickelten Formeln lassen sich nun die Formen \(R,\penalty300  S,\penalty300  T\) und die Producte von beliebig vielen derselben alle durch vier unter ihnen linear ausdrücken. Setzt man
\[U = 2S + bT^2, \quad V = ST - TS, \quad k = b^2 - 4b', \tag{24}\]
so erhält man für jene Beziehungen die besonders einfachen Formeln\FA{q-F103-4-25}
\[\begin{aligned} U^2 = V^2 &= -kT^2, & UV = -VU &= kT, \\ TV = -VT &= U, & UT = -TU &= V, \end{aligned} \tag{25}\]
oder es bestehen zwischen den vier Formen
\[J_0 = -T^2, \quad J_1 = T, \quad J_2 = \frac{1}{\sqrt{-k}} U, \quad J_3 = \frac{1}{\sqrt{-k}} V\]
dieselben Relationen, wie zwischen den Einheiten der Quaternionen. Da
\[2S = U - bT^2, \quad 2kR = k(cT - aT^2) + (ab - 2c')U - bcV \tag{26}\]
ist, so läßt sich die quadratische Form (11) durch eine \Sperr{reelle} Substitution in eine Summe von 2 positiven und 2 negativen Quadraten transformiren
\[4g(\varrho, \sigma, \tau, \vartheta) = [a\varrho + b\sigma - 2\vartheta]^2 + [c\varrho + 2\tau]^2 - \frac{1}{k} [(ab - 2c')\varrho + k\sigma]^2 - \frac{1}{k} b^2c^2\varrho^2, \tag{27}\]
oder sie hat den Trägheitsindex 2 (während die analoge quadratische Form in der Theorie der Quaternionen eine Summe von 4 \NFolio{F103}{338}Quadraten ist). Die nämlichen Formeln \Go{de-q-F103-4-25}{(25)} erhält man, wenn man
\[U = 2R - cT + aT^2, \quad V = RT - TR, \quad k = a^2 + c^2 - 4a' \tag{28}\]
setzt. Daß die 4 Formen \(T,\penalty300  T^2,\penalty300  U,\penalty300  V\) linear unabhängig sind, ist leicht zu sehen. Denn ist \(\alpha T + \beta T^2 + \gamma U + \delta V = 0\), so muß, weil \(T\) alternirend, \(T^2, U\) und \(V\) symmetrisch sind, \(\alpha = 0\) sein. Multiplicirt man nun die Gleichung mit \(T, V\) oder \(U\), so erkennt man durch denselben Schluß, daß auch \(\beta, \gamma\) und \(\delta\) verschwinden.

Der Relation \Go{de-q-F103-4-10}{(10)} zufolge genügt die Form \(X\) der Gleichung
\[X^3 - fX^2 + gX = 0 \tag{29}\]
und hat demnach die charakteristische Function
\[|\varrho R + \sigma S + \tau T + \vartheta T^2 + \lambda E| = \lambda^3 + f\lambda^2 + g\lambda = \lambda g(\varrho, \sigma, \tau, \vartheta - \lambda). \tag{30}\]
Bildet man daraus die Gleichung, der die Form \(X + \lambda E\) genügt, so findet man nach \Go{de-q-F103-4-2}{(2)} für ihre adjungirte Form den Ausdruck
\[\overline{X + \lambda E} = g(E + T^2) - \lambda(X - fE) + \lambda^2 E. \tag{31}\]
Z. B. hat die Form
\[S^2 + E + T^2 = bS + (b' + 1)T^2 + E\]
die Determinante \(b'^2\) und die adjungirte Form
\[(b'^2 + b' - b^2)T^2 - bS + b'^2E,\]
wie in \Go{de-F103-s3}{§ 3} direct durch Rechnung gezeigt worden ist.

\selectlanguage{german}\frenchspacing
\UnitStart{F38}{1}{1892. Differentialparameter in der Theorie der Flächen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 110 (1892), pp.~1–36}
\NFolio{F38}{1}\ChapTitle{Ueber die in der Theorie der Flächen auftretenden Differentialparameter.}
\Center{(Von Herrn \emph{G. Frobenius} in Zürich.)}
\ShortRule
Die zugehörigen Formen der quadratischen Form zweier Differentiale, welche das Quadrat des Linienelementes einer Fläche darstellt, sind von Herrn \emph{Beltrami} als Differentialparameter bezeichnet und in einer Reihe von Arbeiten untersucht worden. Ist \(\varphi(p, q) = \text{const.}\) die Gleichung eines Systems von Curven auf der Fläche und \(\delta n\) das von dem Punkte \(p, q\) ausgehende Linienelement der Fläche, welches zu der durch \(p, q\) gehenden Curve des Systems normal ist, so ist, wie er zeigt, der quadratische Differentialparameter erster Ordnung gleich \(\left( \frac{\delta \varphi}{\delta n} \right)^{2}\). (Math. Annalen, Bd. 1, Seite 576). Construirt man nun eine gerade Strecke, deren Länge \(\frac{\delta \varphi}{\delta n}\) und deren Richtung die von \(\delta n\) ist, so sind ihre Projectionen auf die Axen eines orthogonalen Coordinatensystems drei lineare Differentialparameter, die ich mit \(\Delta_{x} \varphi,\penalty300  \Delta_{y} \varphi,\penalty300  \Delta_{z} \varphi\) bezeichne, und deren Untersuchung den Hauptgegenstand der vorliegenden Arbeit bildet. Wenn man die gegebene Fläche mittelst paralleler Normalen auf die Einheitskugel abbildet, und auf dieser dem Punkte \(x,\penalty300  y,\penalty300  z\) der Punkt \(\xi,\penalty300  \eta,\penalty300  \zeta\) entspricht, so kann man für die Kugelfläche drei analoge Differentialparameter berechnen, welche ich mit \(\Delta_{\xi} \varphi,\penalty300  \Delta_{\eta} \varphi,\penalty300  \Delta_{\zeta} \varphi\) bezeichne. Die drei bilinearen Differentialparameter, welche den drei quadratischen Formen
\[\sum dx^{2}, \quad \sum dx d\xi, \quad \sum d\xi^{2}\]
von \(dp\) und \(dq\) entsprechen, können dann auf die Gestalt
\[\sum \Delta_{x} \varphi \ldotp \Delta_{x} \psi, \quad \sum \Delta_{x} \varphi \ldotp \Delta_{\xi} \psi = \sum \Delta_{\xi} \varphi \ldotp \Delta_{x} \psi, \quad \sum \Delta_{\xi} \varphi \ldotp \Delta_{\xi} \psi,\]
die drei ihnen zugehörigen Differentialparameter zweiter Ordnung aber auf \NFolio{F38}{2}die Gestalt
\[\sum \Delta_{x}^{2} \varphi, \quad \frac{1}{\sqrt{k}} \sum \Delta_{x} (\sqrt{k} \Delta_{\xi} \varphi) = \sqrt{k} \sum \Delta_{\xi} \left( \frac{1}{\sqrt{k}} \Delta_{x} \varphi \right), \quad \sum \Delta_{\xi}^{2} \varphi\]
gebracht werden, wo \(k\) das Krümmungsmass ist. Der bilinearen Form \(\sum \pm \xi dy \delta\zeta\), welche in der Theorie der Krümmungslinien auftritt, entspricht endlich der bilineare Differentialparameter \(\sum \pm \xi \Delta_{y} \varphi \ldotp \Delta_{\zeta} \psi\) und zwei verschiedene Differentialparameter zweiter Ordnung,
\[\sum \pm \xi \Delta_{\eta} (\Delta_{z} \varphi), \quad \sum \pm \xi \Delta_{y} (\Delta_{\zeta} \varphi),\]
von denen der erste für \(\varphi = x,\penalty300  y,\penalty300  z\) und \(\sum x^{2}\) verschwindet, der zweite für \(\varphi = \xi,\penalty300  \eta,\penalty300  \zeta\) und \(\sum x \xi\). Nachdem ich diese verschiedenen Differentialparameter in den \Go{de-F38-s1}{§§ 1}--\Go{de-F38-s5}{5} definirt und ihre gegenseitigen Beziehungen untersucht habe, benutze ich die erhaltenen Resultate in \Go{de-F38-s6}{§ 6} zur Ermittelung der Differentialgleichung dritter Ordnung, welcher der Parameter einer Flächenschaar genügen muss, damit dieselbe einem orthogonalen Flächensystem angehöre, und in \Go{de-F38-s8}{§ 8} zur Entwickelung der Bedingung für die Isometrie der Krümmungslinien. Endlich untersuche ich in \Go{de-F38-s7}{§ 7} die Beziehungen der eingeführten Differentialparameter zu dem Krümmungsmass und der geodätischen Krümmung.

\Head{\SecMark{F38-s1}{§ 1. Ueber die Form A = dx2 + dy2 + dz2}§ 1. Ueber die Form \(A = dx^{2} + dy^{2} + dz^{2}\).}
Sind \(\xi,\penalty300  \eta,\penalty300  \zeta\) die Richtungscosinus der Normale der Fläche \(\Phi(x,\penalty300  y,\penalty300  z) = 0\) im Punkte \(x,\penalty300  y,\penalty300  z\), so ist beim Uebergange zu einem unendlich nahen Punkte einer Krümmungslinie\FA{q-F38-1-1}
\[d\xi = r dx, \quad d\eta = r dy, \quad d\zeta = r dz, \tag{1.}\]
wo \(r\) die entsprechende Hauptkrümmung der Fläche ist. Mithin sind die beiden Hauptkrümmungen \(r'\) und \(r''\) zwei Wurzeln der kubischen Gleichung (vgl. z. B. \emph{Lipschitz}, dieses Journal Bd. 78, Seite 25)\FA{q-F38-1-2}
\[\begin{vmatrix} \frac{\partial \xi}{\partial x} - r & \frac{\partial \xi}{\partial y} & \frac{\partial \xi}{\partial z} \\ \frac{\partial \eta}{\partial x} & \frac{\partial \eta}{\partial y} - r & \frac{\partial \eta}{\partial z} \\ \frac{\partial \zeta}{\partial x} & \frac{\partial \zeta}{\partial y} & \frac{\partial \zeta}{\partial z} - r \end{vmatrix} = 0. \tag{2.}\]
Quadratische Gleichungen für \(r\) erhält man, wenn man zu den Gleichungen \NFolio{F38}{3}\Go{de-q-F38-1-1}{(1.)} noch die Relation\FA{q-F38-1-3}
\[\xi dx + \eta dy + \zeta dz = 0 \tag{3.}\]
hinzufügt. Die dritte Wurzel der Gleichung \Go{de-q-F38-1-2}{(2.)} ergiebt sich aus der Betrachtung einer dieser quadratischen Gleichungen oder auch durch folgende Ueberlegung: Die Grössen \(\xi,\penalty300  \eta,\penalty300  \zeta\) können mittelst der Gleichung \(\Phi = 0\) auf unendlich viele Arten als Functionen der Coordinaten \(x,\penalty300  y,\penalty300  z\) dargestellt werden. Benutzt man irgend eine dieser Darstellungen, so wird die Gleichung
\[\xi^{2} + \eta^{2} + \zeta^{2} = 1 \tag{4.}\]
nicht identisch erfüllt sein, sondern nur vermöge der Gleichung \(\Phi = 0\). Die Ableitung ihrer linken Seite nach \(x\) ist also im allgemeinen nicht Null sondern proportional \(\frac{\partial \Phi}{\partial x}\) oder \(\xi\), und demnach ergiebt sich die Gleichung
\[\xi \frac{\partial \xi}{\partial x} + \eta \frac{\partial \eta}{\partial x} + \zeta \frac{\partial \zeta}{\partial x} = r_{0} \xi\]
und die beiden analogen. Der so definirte Proportionalitätsfactor \(r_{0}\), dessen Werth wesentlich von der Darstellung von \(\xi,\penalty300  \eta,\penalty300  \zeta\) durch \(x,\penalty300  y,\penalty300  z\) abhängt, genügt folglich der Gleichung \Go{de-q-F38-1-2}{(2.)} und ist, weil \(r'\) und \(r''\) von jener Darstellung unabhängig sind, die gesuchte dritte Wurzel.

Diese Bemerkung veranlasste mich, statt der Ableitungen nach \(x\), \(y\) und \(z\) Ausdrücke in die Rechnung einzuführen, welche nicht von der Form der Darstellung abhängen. Zu diesem Zwecke benutze ich die drei linearen Differentialparameter\FA{q-F38-1-5}
\[\left\{ \begin{aligned} & \Delta_{x} \varphi = \frac{\partial \varphi}{\partial x} - \xi \left( \xi \frac{\partial \varphi}{\partial x} + \eta \frac{\partial \varphi}{\partial y} + \zeta \frac{\partial \varphi}{\partial z} \right), \\ & \Delta_{y} \varphi = \frac{\partial \varphi}{\partial y} - \eta \left( \xi \frac{\partial \varphi}{\partial x} + \eta \frac{\partial \varphi}{\partial y} + \zeta \frac{\partial \varphi}{\partial z} \right), \\ & \Delta_{z} \varphi = \frac{\partial \varphi}{\partial z} - \zeta \left( \xi \frac{\partial \varphi}{\partial x} + \eta \frac{\partial \varphi}{\partial y} + \zeta \frac{\partial \varphi}{\partial z} \right), \end{aligned} \right. \tag{5.}\]
zwischen denen die Gleichung\FA{q-F38-1-6}
\[\xi \Delta_{x} \varphi + \eta \Delta_{y} \varphi + \zeta \Delta_{z} \varphi = 0 \tag{6.}\]
besteht. Projicirt man die Strecke, deren Axenprojectionen \(\frac{\partial \varphi}{\partial x},\penalty300  \frac{\partial \varphi}{\partial y},\penalty300  \frac{\partial \varphi}{\partial z}\) sind, oder irgend eine der Strecken, deren Axenprojectionen \(\frac{\partial \varphi}{\partial x} + \lambda \frac{\partial \Phi}{\partial x},\penalty300  \frac{\partial \varphi}{\partial y} + \lambda \frac{\partial \Phi}{\partial y},\penalty300  \frac{\partial \varphi}{\partial z} + \lambda \frac{\partial \Phi}{\partial z}\) sind, auf die Tangentialebene der Fläche \(\Phi = 0\) im Punkte \(x,\penalty300  y,\penalty300  z\), so erhält man die Strecke, deren Axenprojectionen \NFolio{F38}{4}\(\Delta_{x} \varphi,\penalty300  \Delta_{y} \varphi,\penalty300  \Delta_{z} \varphi\) sind, und daher könnte man diese Ausdrücke die \emph{tangentialen Derivirten} von \(\varphi\) nennen. Aus der Proportion
\[\frac{\frac{\partial \Phi}{\partial x}}{\xi} = \frac{\frac{\partial \Phi}{\partial y}}{\eta} = \frac{\frac{\partial \Phi}{\partial z}}{\zeta} = \frac{\xi \frac{\partial \Phi}{\partial x} + \eta \frac{\partial \Phi}{\partial y} + \zeta \frac{\partial \Phi}{\partial z}}{\xi^{2} + \eta^{2} + \zeta^{2}}\]
folgt, dass \(\Delta_{x} \Phi = \Delta_{y} \Phi = \Delta_{z} \Phi = 0\) ist. Ist also die Gleichung \(\varphi = \psi\) eine Folge der Gleichung \(\Phi = 0\), so ist auch die Gleichung \(\Delta_{x} \varphi = \Delta_{x} \psi\) eine Folge derselben Gleichung. Nach \Go{de-q-F38-1-3}{(3.)} ist\FA{q-F38-1-7}
\[d\varphi = \Delta_{x} \varphi \ldotp dx + \Delta_{y} \varphi \ldotp dy + \Delta_{z} \varphi \ldotp dz, \tag{7.}\]
und mithin verschwindet nach \Go{de-q-F38-1-1}{(1.)} die Function\FA{q-F38-1-8}
\[\begin{vmatrix} \Delta_{x} \xi - r & \Delta_{y} \xi & \Delta_{z} \xi \\ \Delta_{x} \eta & \Delta_{y} \eta - r & \Delta_{z} \eta \\ \Delta_{x} \zeta & \Delta_{y} \zeta & \Delta_{z} \zeta - r \end{vmatrix} = -r(r - r')(r - r'') = -r(r^{2} - hr + k) \tag{8.}\]
für die beiden Hauptkrümmungen \(r'\) und \(r''\) und ausserdem für \(r = 0\), wie man aus \Go{de-q-F38-1-6}{(6.)} erkennt, indem man \(\varphi = \xi, \eta\) und \(\zeta\) setzt. Daher ist\FA{q-F38-1-9}
\[h = r' + r'' = \Delta_{x} \xi + \Delta_{y} \eta + \Delta_{z} \zeta = \sum \Delta_{x} \xi. \tag{9.}\]
Ich werde unten zeigen, dass die Determinante \Go{de-q-F38-1-8}{(8.)} symmetrisch ist, d. h. dass \(\Delta_{x} \eta = \Delta_{y} \xi\) u. s. w. ist.

Nun seien \(p\) und \(q\) zwei von einander und von \(\Phi\) unabhängige Functionen von \(x,\penalty300  y,\penalty300  z\), und seien umgekehrt \(x,\penalty300  y,\penalty300  z\) als Functionen von \(p\) und \(q\) dargestellt. Dann ist nach \Go{de-q-F38-1-7}{(7.)}\FA{q-F38-1-10}
\[\frac{\partial \varphi}{\partial p} = \sum \Delta_{x} (\varphi) \frac{\partial x}{\partial p}, \quad \frac{\partial \varphi}{\partial q} = \sum \Delta_{x} (\varphi) \frac{\partial x}{\partial q}, \tag{10.}\]
und daraus erhält man, wenn man \(\varphi = p\) oder \(q\) setzt, die Relationen\FA{q-F38-1-11}
\[\left\{ \begin{aligned} & \sum \frac{\partial x}{\partial p} \Delta_{x} p = 1, \quad \sum \frac{\partial x}{\partial p} \Delta_{x} q = 0, \\ & \sum \frac{\partial x}{\partial q} \Delta_{x} p = 0, \quad \sum \frac{\partial x}{\partial q} \Delta_{x} q = 1, \end{aligned} \right. \tag{11.}\]
auf denen die folgende Entwickelung wesentlich beruht. Demnach sind die beiden Determinanten\Fn{Es ist praktisch, die beiden unabhängigen Variabeln in einer solchen Reihenfolge mit \(p\) und \(q\) zu bezeichnen, dass \(\sqrt{a}\) positiv wird.}\FA{q-F38-1-12}
\[\begin{vmatrix} \xi & \eta & \zeta \\ \frac{\partial x}{\partial p} & \frac{\partial y}{\partial p} & \frac{\partial z}{\partial p} \\ \frac{\partial x}{\partial q} & \frac{\partial y}{\partial q} & \frac{\partial z}{\partial q} \end{vmatrix} = \sqrt{a}, \quad \begin{vmatrix} \xi & \eta & \zeta \\ \Delta_{x} p & \Delta_{y} p & \Delta_{z} p \\ \Delta_{x} q & \Delta_{y} q & \Delta_{z} q \end{vmatrix} = \frac{1}{\sqrt{a}} \tag{12.}\] \NFolio{F38}{5}reciprok, d. h. jedes Element der einen ist gleich der entsprechenden Unterdeterminante der anderen, dividirt durch diese Determinante. Ist aber in einer Determinante \(A = |a_{\alpha\beta}|\) der Coefficient von \(a_{\alpha\beta}\) gleich \(A_{\alpha\beta}\), so ist \(\frac{\partial \log A}{\partial p} = \sum \frac{A_{\alpha\beta}}{A} \frac{\partial a_{\alpha\beta}}{\partial p}\). Wendet man diese Formel auf die erste Determinante \Go{de-q-F38-1-12}{(12.)} an, so erhält man
\[\frac{1}{2} \frac{\partial \log a}{\partial p} = \sum \xi \frac{\partial \xi}{\partial p} + \sum \left( \Delta_{x} p \cdot \frac{\partial}{\partial p} \left( \frac{\partial x}{\partial p} \right) + \Delta_{x} q \cdot \frac{\partial}{\partial q} \left( \frac{\partial x}{\partial p} \right) \right).\]
Da nun\FA{q-F38-1-13}
\[\Delta_{x} \varphi = \frac{\partial \varphi}{\partial p} \Delta_{x} p + \frac{\partial \varphi}{\partial q} \Delta_{x} q \tag{13.}\]
ist, so folgt daraus
\[\frac{1}{2a} \frac{\partial a}{\partial p} = \sum \Delta_{x} \left( \frac{\partial x}{\partial p} \right), \quad \frac{1}{2a} \frac{\partial a}{\partial q} = \sum \Delta_{x} \left( \frac{\partial x}{\partial q} \right). \tag{14.}\]
Ist also \(R\) irgend eine Function von \(p\) und \(q\), so ist
\[\begin{aligned} & \sqrt{a} \sum \Delta_{x} \left( R \frac{\partial x}{\partial p} \right) = \sqrt{a} \sum \frac{\partial x}{\partial p} \Delta_{x} (R) + R \sqrt{a} \sum \Delta_{x} \left( \frac{\partial x}{\partial p} \right) \\ & \quad = \sqrt{a} \frac{\partial R}{\partial p} + R \frac{\partial \sqrt{a}}{\partial p} = \frac{\partial (R \sqrt{a})}{\partial p}, \end{aligned}\]
also wenn man \(R \sqrt{a}\) durch \(R\) ersetzt,\FA{q-F38-1-15}
\[\sum \Delta_{x} \left( \frac{1}{\sqrt{a}} R \frac{\partial x}{\partial p} \right) = \frac{1}{\sqrt{a}} \frac{\partial R}{\partial p}, \quad \sum \Delta_{x} \left( \frac{1}{\sqrt{a}} R \frac{\partial x}{\partial q} \right) = \frac{1}{\sqrt{a}} \frac{\partial R}{\partial q}. \tag{15.}\]
Sind \(X,\penalty300  Y,\penalty300  Z\) irgend drei Functionen von \(p\) und \(q\), welche der Gleichung\FA{q-F38-1-16}
\[\sum \xi X = 0 \tag{16.}\]
genügen, und ist
\[\sqrt{a} \sum X \Delta_{x} p = P, \quad \sqrt{a} \sum X \Delta_{x} q = Q, \tag{17.}\]
so folgt daraus nach \Go{de-q-F38-1-12}{(12.)}
\[\sqrt{a} X = P \frac{\partial x}{\partial p} + Q \frac{\partial x}{\partial q}, \quad \sqrt{a} Y = P \frac{\partial y}{\partial p} + Q \frac{\partial y}{\partial q}, \quad \sqrt{a} Z = P \frac{\partial z}{\partial p} + Q \frac{\partial z}{\partial q} \tag{18.}\]
und mithin nach \Go{de-q-F38-1-15}{(15.)}\FA{q-F38-1-19}
\[\sum \Delta_{x} (X) = \frac{1}{\sqrt{a}} \left( \frac{\partial P}{\partial p} + \frac{\partial Q}{\partial q} \right). \tag{19.}\]
Ist \(\sum \xi X\) nicht Null, sondern gleich \(R\), so ist \(\sum \xi (X - \xi R) = 0\) und nach \Go{de-q-F38-1-6}{(6.)} und \Go{de-q-F38-1-9}{(9.)}
\[\sum \Delta_{x} (\xi R) = \sum \xi \Delta_{x} (R) + R \sum \Delta_{x} (\xi) = hR\] \NFolio{F38}{6}und folglich, wenn man in \Go{de-q-F38-1-19}{(19.)} \(X\) durch \(X - \xi R\) ersetzt,\FA{q-F38-1-20}
\[\sum \Delta_{x} X = \frac{1}{\sqrt{a}} \left( \frac{\partial}{\partial p} (\sqrt{a} \sum X \Delta_{x} p) + \frac{\partial}{\partial q} (\sqrt{a} \sum X \Delta_{x} q) \right) + h \sum \xi X. \tag{20.}\]

Die beiden letzten Zeilen jeder der Determinanten \Go{de-q-F38-1-12}{(12.)} enthalten je zwei von einander unabhängige Lösungen der linearen Gleichung \Go{de-q-F38-1-16}{(16.)} zwischen den Unbekannten \(X,\penalty300  Y,\penalty300  Z\). Da dieselbe aber nicht mehr als zwei unabhängige Lösungen hat, so lassen sich zwei Paare von Coefficienten \(a_{11}, a_{12}\) und \(a_{21}, a_{22}\) so bestimmen, dass\FA{q-F38-1-21}
\[\left\{ \begin{aligned} & \frac{\partial x}{\partial p} = a_{11} \Delta_{x} p + a_{12} \Delta_{x} q, \quad \frac{\partial x}{\partial q} = a_{21} \Delta_{x} p + a_{22} \Delta_{x} q, \\ & \frac{\partial y}{\partial p} = a_{11} \Delta_{y} p + a_{12} \Delta_{y} q, \quad \frac{\partial y}{\partial q} = a_{21} \Delta_{y} p + a_{22} \Delta_{y} q, \\ & \frac{\partial z}{\partial p} = a_{11} \Delta_{z} p + a_{12} \Delta_{z} q, \quad \frac{\partial z}{\partial q} = a_{21} \Delta_{z} p + a_{22} \Delta_{z} q \end{aligned} \right. \tag{21.}\]
wird. Multiplicirt man diese Gleichungen mit \(\frac{\partial x}{\partial p},\penalty300  \frac{\partial y}{\partial p},\penalty300  \frac{\partial z}{\partial p}\) oder mit \(\frac{\partial x}{\partial q},\penalty300  \frac{\partial y}{\partial q},\penalty300  \frac{\partial z}{\partial q}\) und addirt sie, so findet man nach \Go{de-q-F38-1-11}{(11.)}, dass \(a_{12} = a_{21}\) und
\[\sum dx^{2} = a_{11} dp^{2} + 2 a_{12} dp dq + a_{22} dq^{2} = A \tag{22.}\]
ist. Erhebt man die erste Determinante \Go{de-q-F38-1-12}{(12.)} ins Quadrat, so ergiebt sich
\[a = a_{11} a_{22} - a_{12}^{2}. \tag{23.}\]
Durch Auflösung der Gleichungen \Go{de-q-F38-1-21}{(21.)} erhält man demnach
\[a \Delta_{x} p = a_{22} \frac{\partial x}{\partial p} - a_{12} \frac{\partial x}{\partial q}, \quad a \Delta_{x} q = -a_{21} \frac{\partial x}{\partial p} + a_{11} \frac{\partial x}{\partial q} \tag{24.}\]
und folglich nach \Go{de-q-F38-1-10}{(10.)}
\[\begin{aligned} & P = \frac{1}{\sqrt{a}} \left( a_{22} \frac{\partial \varphi}{\partial p} - a_{12} \frac{\partial \varphi}{\partial q} \right) = \sqrt{a} \sum \Delta_{x} (p) \Delta_{x} (\varphi), \\ & Q = \frac{1}{\sqrt{a}} \left( -a_{21} \frac{\partial \varphi}{\partial p} + a_{11} \frac{\partial \varphi}{\partial q} \right) = \sqrt{a} \sum \Delta_{x} (q) \Delta_{x} (\varphi). \end{aligned}\]
Sind also \(\varphi\) und \(\psi\) zwei unbestimmte Functionen, so ist
\[\frac{1}{\sqrt{a}} \left( P \frac{\partial \psi}{\partial p} + Q \frac{\partial \psi}{\partial q} \right) = \sum \Delta_{x} (\varphi) \left( \frac{\partial \psi}{\partial p} \Delta_{x} p + \frac{\partial \psi}{\partial q} \Delta_{x} q \right) = \sum \Delta_{x} (\varphi) \Delta_{x} (\psi).\]
Setzt man nun\FA{q-F38-1-25}
\[a \mathsf{A} (\varphi, \psi) = a_{22} \frac{\partial \varphi}{\partial p} \frac{\partial \psi}{\partial p} - a_{12} \left( \frac{\partial \varphi}{\partial p} \frac{\partial \psi}{\partial q} + \frac{\partial \varphi}{\partial q} \frac{\partial \psi}{\partial p} \right) + a_{11} \frac{\partial \varphi}{\partial q} \frac{\partial \psi}{\partial q}, \tag{25.}\] \NFolio{F38}{7}so ist (vgl. \emph{Beltrami}, Math. Ann. Bd. 1, Seite 581)\FA{q-F38-1-26}
\[\mathsf{A} (\varphi, \psi) = \sum \Delta_{x} (\varphi) \Delta_{x} (\psi). \tag{26.}\]
Ferner ist nach \Go{de-q-F38-1-19}{(19.)}
\[\frac{1}{\sqrt{a}} \left( \frac{\partial P}{\partial p} + \frac{\partial Q}{\partial q} \right) = \sum \Delta_{x} (\Delta_{x} \varphi) = \sum \Delta_{x}^{2} (\varphi).\]
Setzt man also\FA{q-F38-1-27}
\[\sqrt{a} \mathsf{A} (\varphi) = \frac{\partial}{\partial p} \frac{1}{\sqrt{a}} \left( a_{22} \frac{\partial \varphi}{\partial p} - a_{12} \frac{\partial \varphi}{\partial q} \right) + \frac{\partial}{\partial q} \frac{1}{\sqrt{a}} \left( -a_{21} \frac{\partial \varphi}{\partial p} + a_{11} \frac{\partial \varphi}{\partial q} \right), \tag{27.}\]
so ist\FA{q-F38-1-28}
\[\mathsf{A} (\varphi) = \sum \Delta_{x}^{2} (\varphi). \tag{28.}\]
Diese elegante Darstellung des zweiten Differentialparameters der Form \(A = \sum dx^{2}\) ist eine Umformung der von Herrn \emph{Beltrami} angegebenen Formel\Fn{In dieser Formel, in der ich die Schreibweise des Herrn \emph{Beltrami} beibehalten habe, ist das zweite Glied symbolisch aufzufassen, also gleich \(-\xi^{2} \frac{\partial^{2} \varphi}{\partial x^{2}} - 2 \xi \eta \frac{\partial^{2} \varphi}{\partial x \partial y} - \cdots\). Dagegen bedeutet \(\Delta_{x}^{2} (\varphi)\) in der Formel \Go{de-q-F38-1-28}{(28.)}, dass die durch das Zeichen \(\Delta_{x}\) ausgedrückte Operation auf den Ausdruck \(\Delta_{x} (\varphi)\) angewendet werden soll.}
\[\mathsf{A} (\varphi) = \frac{\partial^{2} \varphi}{\partial x^{2}} + \frac{\partial^{2} \varphi}{\partial y^{2}} + \frac{\partial^{2} \varphi}{\partial z^{2}} - \left( \xi \frac{\partial}{\partial x} + \eta \frac{\partial}{\partial y} + \zeta \frac{\partial}{\partial z} \right)^{2} \varphi - (r' + r'') \left( \xi \frac{\partial \varphi}{\partial x} + \eta \frac{\partial \varphi}{\partial y} + \zeta \frac{\partial \varphi}{\partial z} \right). \tag{29.}\]

Da die Ausdrücke \Go{de-q-F38-1-26}{(26.)} und \Go{de-q-F38-1-28}{(28.)} offenbar von der Wahl des orthogonalen Coordinatensystems unabhängig sind, so zeigen diese Formeln, dass \(\mathsf{A} (\varphi, \psi)\) und \(\mathsf{A} (\varphi)\) \emph{zugehörige Formen} des Differentialausdrucks \(A\) sind, d. h. sich bei jeder Transformation desselben invariant verhalten.

\Sperr{Anmerkung}: Um die analytische Bedeutung der Formel \Go{de-q-F38-1-19}{(19.)} ins Licht zu setzen, bemerke ich Folgendes: Seien \(y_{1},\penalty300  y_{2},\penalty300  \ldots,\penalty300  y_{n}\) \(n\) von einander unabhängige Functionen der \(n\) unabhängigen Variabeln \(x_{1},\penalty300  x_{2},\penalty300  \ldots,\penalty300  x_{n}\), seien \(A_{1},\penalty300  A_{2},\penalty300  \ldots,\penalty300  A_{n}\) irgend \(n\) Functionen von \(x_{1},\penalty300  x_{2},\penalty300  \ldots,\penalty300  x_{n}\), und, wenn \(\varphi\) eine unbestimmte Function dieser Variabeln ist,\FA{q-F38-1-30}
\[\sum A_{\alpha} \frac{\partial \varphi}{\partial x_{\alpha}} = \sum B_{\alpha} \frac{\partial \varphi}{\partial y_{\alpha}}. \tag{30.}\]
Setzt man dann \(\frac{\partial y_{\alpha}}{\partial x_{\beta}} = y_{\alpha\beta}\) und \(\frac{\partial x_{\alpha}}{\partial y_{\beta}} = x_{\alpha\beta}\), so sind die beiden Determinanten \(n\)ten Grades
\[|y_{\alpha\beta}| = D, \quad |x_{\beta\alpha}| = \frac{1}{D} \tag{31.}\] \NFolio{F38}{8}in dem obigen Sinne reciprok, und folglich ist
\[\frac{\partial \log D}{\partial x_{\gamma}} = \sum\limits_{\alpha,\beta} x_{\beta\alpha} \frac{\partial y_{\alpha\beta}}{\partial x_{\gamma}} = \sum \frac{\partial x_{\beta}}{\partial y_{\alpha}} \frac{\partial^{2} y_{\alpha}}{\partial x_{\beta} \partial x_{\gamma}} = \sum \frac{\partial y_{\alpha\gamma}}{\partial x_{\beta}} \frac{\partial x_{\beta}}{\partial y_{\alpha}}\]
also (vgl. \emph{Jacobi}, de determin. funct. § 9, (1.); Ges. Werke Bd. 3, S. 412)
\[\frac{\partial \log D}{\partial x_{\gamma}} = \sum\limits_{\alpha} \frac{\partial y_{\alpha\gamma}}{\partial y_{\alpha}}. \tag{32.}\]
Mithin ist
\[A_{\gamma} \frac{\partial \log (A_{\gamma} D)}{\partial x_{\gamma}} = A_{\gamma} \sum\limits_{\alpha} \frac{\partial y_{\alpha\gamma}}{\partial y_{\alpha}} + \sum\limits_{\alpha} \frac{\partial A_{\gamma}}{\partial y_{\alpha}} y_{\alpha\gamma} = \sum\limits_{\alpha} \frac{\partial (A_{\gamma} y_{\alpha\gamma})}{\partial y_{\alpha}}.\]
Da nun nach \Go{de-q-F38-1-30}{(30.)} \(\sum\limits_{\gamma} A_{\gamma} y_{\alpha\gamma} = B_{\alpha}\) ist, so folgt daraus
\[\sum \frac{\partial (A_{\alpha} D)}{\partial x_{\alpha}} = D \sum \frac{\partial B_{\alpha}}{\partial y_{\alpha}}. \tag{33.}\]
Dies ist die bekannte Formel \emph{Jacobi}s, welche seinem Princip des letzten Multiplicators zu Grunde liegt (Ges. Werke, Bd. 4, Seite 367, \Go{de-q-F38-1-12}{(12.)}).

\Head{\SecMark{F38-s2}{§ 2. Ueber die Form C = dξ2 + dη2 + dζ2}§ 2. Ueber die Form \(C = d\xi^{2} + d\eta^{2} + d\zeta^{2}\).}
Ist das Krümmungsmass \(k = r' r''\) von Null verschieden, also die betrachtete Fläche keine abwickelbare, so kann man eine Function der Grössen \(p\) und \(q\) auch durch die Grössen \(\xi,\penalty300  \eta,\penalty300  \zeta\) ausdrücken. Dann besteht zwischen dem Differentialparameter\FA{q-F38-2-1}
\[\Delta_{\xi} \varphi = \frac{\partial \varphi}{\partial \xi} - \xi \sum \xi \frac{\partial \varphi}{\partial \xi} \tag{1.}\]
und den beiden analogen die Beziehung\FA{q-F38-2-2}
\[\sum \xi \Delta_{\xi} \varphi = 0, \tag{2.}\]
und man erkennt aus den Gleichungen \Go{de-q-F38-1-1}{(1.)} \Go{de-F38-s1}{§ 1}, dass die Determinante
\[\begin{vmatrix} \Delta_{\xi} x - \varrho & \Delta_{\eta} x & \Delta_{\zeta} x \\ \Delta_{\xi} y & \Delta_{\eta} y - \varrho & \Delta_{\zeta} y \\ \Delta_{\xi} z & \Delta_{\eta} z & \Delta_{\zeta} z - \varrho \end{vmatrix} = -\varrho (\varrho - \varrho')(\varrho - \varrho'') = -\frac{\varrho}{k} (k \varrho^{2} - h \varrho + 1) \tag{3.}\]
für die beiden Hauptkrümmungsradien \(\varrho' = \frac{1}{r'}\) und \(\varrho'' = \frac{1}{r''}\) verschwindet. Da ferner\FA{q-F38-2-4}
\[\left\{ \begin{aligned} & \sum \frac{\partial \xi}{\partial p} \Delta_{\xi} p = 1, \quad \sum \frac{\partial \xi}{\partial p} \Delta_{\xi} q = 0, \\ & \sum \frac{\partial \xi}{\partial q} \Delta_{\xi} p = 0, \quad \sum \frac{\partial \xi}{\partial q} \Delta_{\xi} q = 1 \end{aligned} \right. \tag{4.}\] \NFolio{F38}{9}ist, so sind die beiden Determinanten\FA{q-F38-2-5}
\[\begin{vmatrix} \xi & \eta & \zeta \\ \frac{\partial \xi}{\partial p} & \frac{\partial \eta}{\partial p} & \frac{\partial \zeta}{\partial p} \\ \frac{\partial \xi}{\partial q} & \frac{\partial \eta}{\partial q} & \frac{\partial \zeta}{\partial q} \end{vmatrix} = \sqrt{c}, \quad \begin{vmatrix} \xi & \eta & \zeta \\ \Delta_{\xi} p & \Delta_{\eta} p & \Delta_{\zeta} p \\ \Delta_{\xi} q & \Delta_{\eta} q & \Delta_{\zeta} q \end{vmatrix} = \frac{1}{\sqrt{c}} \tag{5.}\]
reciprok, und daraus ergiebt sich
\[\frac{1}{2c} \frac{\partial c}{\partial p} = \sum \Delta_{\xi} \left( \frac{\partial \xi}{\partial p} \right), \quad \frac{1}{2c} \frac{\partial c}{\partial q} = \sum \Delta_{\xi} \left( \frac{\partial \xi}{\partial q} \right) \tag{6.}\]
und allgemein\FA{q-F38-2-7}
\[\sum \Delta_{\xi} X = \frac{1}{\sqrt{c}} \left( \frac{\partial}{\partial p} (\sqrt{c} \sum X \Delta_{\xi} p) + \frac{\partial}{\partial q} (\sqrt{c} \sum X \Delta_{\xi} q) \right) + 2 \sum \xi X. \tag{7.}\]

In derselben Weise wie in \Go{de-F38-s1}{§ 1} findet man sechs Gleichungen von der Form\FA{q-F38-2-8}
\[\left\{ \begin{aligned} & \frac{\partial \xi}{\partial p} = c_{11} \Delta_{\xi} p + c_{12} \Delta_{\xi} q, \quad \frac{\partial \xi}{\partial q} = c_{21} \Delta_{\xi} p + c_{22} \Delta_{\xi} q, \\ & \frac{\partial \eta}{\partial p} = c_{11} \Delta_{\eta} p + c_{12} \Delta_{\eta} q, \quad \frac{\partial \eta}{\partial q} = c_{21} \Delta_{\eta} p + c_{22} \Delta_{\eta} q, \\ & \frac{\partial \zeta}{\partial p} = c_{11} \Delta_{\zeta} p + c_{12} \Delta_{\zeta} q, \quad \frac{\partial \zeta}{\partial q} = c_{21} \Delta_{\zeta} p + c_{22} \Delta_{\zeta} q \end{aligned} \right. \tag{8.}\]
und erkennt mittelst der Formeln \Go{de-q-F38-2-4}{(4.)}, dass \(c_{12} = c_{21}\) und
\[\sum d\xi^{2} = c_{11} dp^{2} + 2 c_{12} dp dq + c_{22} dq^{2} = C \tag{9.}\]
und
\[c = c_{11} c_{22} - c_{12}^{2} \tag{10.}\]
ist. Setzt man nun\FA{q-F38-2-11}
\[c \mathsf{\Gamma} (\varphi, \psi) = c_{22} \frac{\partial \varphi}{\partial p} \frac{\partial \psi}{\partial p} - c_{12} \left( \frac{\partial \varphi}{\partial p} \frac{\partial \psi}{\partial q} + \frac{\partial \varphi}{\partial q} \frac{\partial \psi}{\partial p} \right) + c_{11} \frac{\partial \varphi}{\partial q} \frac{\partial \psi}{\partial q} \tag{11.}\]
und
\[\sqrt{c} \mathsf{\Gamma} (\varphi) = \frac{\partial}{\partial p} \frac{1}{\sqrt{c}} \left( c_{22} \frac{\partial \varphi}{\partial p} - c_{12} \frac{\partial \varphi}{\partial q} \right) + \frac{\partial}{\partial q} \frac{1}{\sqrt{c}} \left( -c_{21} \frac{\partial \varphi}{\partial p} + c_{11} \frac{\partial \varphi}{\partial q} \right), \tag{12.}\]
so findet man wie oben\FA{q-F38-2-13}
\[\mathsf{\Gamma} (\varphi, \psi) = \sum \Delta_{\xi} (\varphi) \Delta_{\xi} (\psi) \tag{13.}\]
und
\[\mathsf{\Gamma} (\varphi) = \sum \Delta_{\xi}^{2} (\varphi). \tag{14.}\]
Diese Formeln sind übrigens sämmtlich specielle Fälle der Formeln des \Go{de-F38-s1}{§ 1}, nämlich Anwendungen derselben auf den Fall, wo die Fläche \(\Phi = 0\) eine Kugel vom Radius 1 ist.

\NFolio{F38}{10}\Head{\SecMark{F38-s3}{§ 3. Ueber die Form B = dx dξ+ dy dη+ dz dζ}§ 3. Ueber die Form \(B = dx d\xi + dy d\eta + dz d\zeta\).}
Da die beiden letzten Zeilen jeder der Determinanten \Go{de-q-F38-1-12}{(12.)} \Go{de-F38-s1}{§ 1} und \Go{de-q-F38-2-5}{(5.)} \Go{de-F38-s2}{§ 2} zwei von einander unabhängige Lösungen der linearen Gleichung \Go{de-q-F38-1-16}{(16.)} \Go{de-F38-s1}{§ 1} enthalten, so bestehen sechs Gleichungen von der Form\FA{q-F38-3-1}
\[\left\{ \begin{aligned} & \frac{\partial \xi}{\partial p} = b_{11} \Delta_{x} p + b_{12} \Delta_{x} q, \quad \frac{\partial \xi}{\partial q} = b_{21} \Delta_{x} p + b_{22} \Delta_{x} q, \\ & \frac{\partial \eta}{\partial p} = b_{11} \Delta_{y} p + b_{12} \Delta_{y} q, \quad \frac{\partial \eta}{\partial q} = b_{21} \Delta_{y} p + b_{22} \Delta_{y} q, \\ & \frac{\partial \zeta}{\partial p} = b_{11} \Delta_{z} p + b_{12} \Delta_{z} q, \quad \frac{\partial \zeta}{\partial q} = b_{21} \Delta_{z} p + b_{22} \Delta_{z} q. \end{aligned} \right. \tag{1.}\]
Multiplicirt man dieselben mit \(\frac{\partial x}{\partial p},\penalty300  \frac{\partial y}{\partial p},\penalty300  \frac{\partial z}{\partial p}\), oder mit \(\frac{\partial x}{\partial q},\penalty300  \frac{\partial y}{\partial q},\penalty300  \frac{\partial z}{\partial q}\) und addirt sie, so findet man nach \Go{de-q-F38-1-11}{(11.)} \Go{de-F38-s1}{§ 1}
\[b_{12} = b_{21} = \sum \frac{\partial \xi}{\partial p} \frac{\partial x}{\partial q} = \sum \frac{\partial x}{\partial p} \frac{\partial \xi}{\partial q} = -\sum \xi \frac{\partial^{2} x}{\partial p \partial q}\]
und
\[\sum d\xi \ldotp dx = b_{11} dp^{2} + 2 b_{12} dp dq + b_{22} dq^{2} = B. \tag{2.}\]

In derselben Weise erhält man die Gleichungen\FA{q-F38-3-3}
\[\left\{ \begin{aligned} & \frac{\partial x}{\partial p} = b_{11} \Delta_{\xi} p + b_{12} \Delta_{\xi} q, \quad \frac{\partial x}{\partial q} = b_{21} \Delta_{\xi} p + b_{22} \Delta_{\xi} q, \\ & \frac{\partial y}{\partial p} = b_{11} \Delta_{\eta} p + b_{12} \Delta_{\eta} q, \quad \frac{\partial y}{\partial q} = b_{21} \Delta_{\eta} p + b_{22} \Delta_{\eta} q, \\ & \frac{\partial z}{\partial p} = b_{11} \Delta_{\zeta} p + b_{12} \Delta_{\zeta} q, \quad \frac{\partial z}{\partial q} = b_{21} \Delta_{\zeta} p + b_{22} \Delta_{\zeta} q \end{aligned} \right. \tag{3.}\]
und überzeugt sich mittelst \Go{de-q-F38-2-4}{(4.)} \Go{de-F38-s2}{§ 2}, dass in ihnen die nämlichen Coefficienten \(b_{\varkappa\lambda}\) auftreten, wie in \Go{de-q-F38-3-1}{(1.)}. Setzt man\FA{q-F38-3-4}
\[\sqrt{a} [\varphi, \psi] = \frac{\partial \varphi}{\partial p} \frac{\partial \psi}{\partial q} - \frac{\partial \varphi}{\partial q} \frac{\partial \psi}{\partial p}, \tag{4.}\]
so ist nach \Go{de-q-F38-1-12}{(12.)} \Go{de-F38-s1}{§ 1} \([y, z] = \xi\) und mithin nach \Go{de-q-F38-1-1}{(1.)} \Go{de-F38-s1}{§ 1}
\[[ry - \eta, rz - \zeta] = \xi (r - r')(r - r'') = \xi (r^{2} - hr + k), \tag{5.}\]
wo \(r\) eine Constante ist, und speciell\FA{q-F38-3-6}
\[[y, z] = \xi, \quad [y, \zeta] + [\eta, z] = h \xi, \quad [\eta, \zeta] = k \xi. \tag{6.}\]

Sind \(r\) und \(s\) zwei Constanten, so ergiebt sich durch Berechnung der Summe \(\sum [ry - \eta,\penalty300  rz - \zeta][sy - \eta,\penalty300  sz - \zeta]\) nach abgeänderter Bezeichnung \NFolio{F38}{11}die Gleichung\FA{q-F38-3-7}
\[\left\{ \begin{aligned} |\alpha a_{\varkappa\lambda} + \beta b_{\varkappa\lambda} + \gamma c_{\varkappa\lambda}| & = a(\alpha + r' \beta + r'^{2} \gamma)(\alpha + r'' \beta + r''^{2} \gamma) \\ & = a(\alpha^{2} + h \alpha \beta + k \beta^{2} + (h^{2} - 2k) \alpha \gamma + hk \beta \gamma + k^{2} \gamma^{2}), \end{aligned} \right. \tag{7.}\]
wo \(\alpha,\penalty300  \beta,\penalty300  \gamma\) drei Unbestimmte sind. Speciell ist, wenn man \(b_{11} b_{22} - b_{12}^{2} = b\) setzt,
\[b = ak, \quad c = ak^{2}, \quad \sqrt{c} = k \sqrt{a}, \tag{8.}\]
wo \(\sqrt{a}\) und \(\sqrt{c}\) durch die Gleichungen \Go{de-q-F38-1-12}{(12.)} \Go{de-F38-s1}{§ 1} und \Go{de-q-F38-2-5}{(5.)} \Go{de-F38-s2}{§ 2} definirt sind.

Durch Auflösung der Gleichungen \Go{de-q-F38-3-3}{(3.)} findet man
\[b \Delta_{\xi} p = b_{22} \frac{\partial x}{\partial p} - b_{12} \frac{\partial x}{\partial q}, \quad b \Delta_{\xi} q = -b_{21} \frac{\partial x}{\partial p} + b_{11} \frac{\partial x}{\partial q}\]
und allgemeiner
\[\begin{aligned} \frac{1}{\sqrt{b}} \left( b_{22} \frac{\partial \varphi}{\partial p} - b_{12} \frac{\partial \varphi}{\partial q} \right) & = \sqrt{a} \sum \Delta_{x} p (\sqrt{k} \Delta_{\xi} \varphi) = \sqrt{c} \sum \Delta_{\xi} p \left( \frac{1}{\sqrt{k}} \Delta_{x} \varphi \right), \\ \frac{1}{\sqrt{b}} \left( -b_{21} \frac{\partial \varphi}{\partial p} + b_{11} \frac{\partial \varphi}{\partial q} \right) & = \sqrt{a} \sum \Delta_{x} q (\sqrt{k} \Delta_{\xi} \varphi) = \sqrt{c} \sum \Delta_{\xi} q \left( \frac{1}{\sqrt{k}} \Delta_{x} \varphi \right). \end{aligned}\]
Setzt man also\FA{q-F38-3-9}
\[b \mathsf{B} (\varphi, \psi) = b_{22} \frac{\partial \varphi}{\partial p} \frac{\partial \psi}{\partial p} - b_{12} \left( \frac{\partial \varphi}{\partial p} \frac{\partial \psi}{\partial q} + \frac{\partial \varphi}{\partial q} \frac{\partial \psi}{\partial p} \right) + b_{11} \frac{\partial \varphi}{\partial q} \frac{\partial \psi}{\partial q} \tag{9.}\]
und
\[\sqrt{b} \mathsf{B} (\varphi) = \frac{\partial}{\partial p} \frac{1}{\sqrt{b}} \left( b_{22} \frac{\partial \varphi}{\partial p} - b_{12} \frac{\partial \varphi}{\partial q} \right) + \frac{\partial}{\partial q} \frac{1}{\sqrt{b}} \left( -b_{21} \frac{\partial \varphi}{\partial p} + b_{11} \frac{\partial \varphi}{\partial q} \right), \tag{10.}\]
so erhält man\FA{q-F38-3-11}
\[\mathsf{B} (\varphi, \psi) = \sum \Delta_{x} (\varphi) \Delta_{\xi} (\psi) = \sum \Delta_{\xi} (\varphi) \Delta_{x} (\psi) \tag{11.}\]
und nach \Go{de-q-F38-1-19}{(19.)} \Go{de-F38-s1}{§ 1} und \Go{de-q-F38-2-7}{(7.)} \Go{de-F38-s2}{§ 2}
\[\mathsf{B} (\varphi) = \frac{1}{\sqrt{k}} \sum \Delta_{x} (\sqrt{k} \Delta_{\xi} \varphi) = \sqrt{k} \sum \Delta_{\xi} \left( \frac{1}{\sqrt{k}} \Delta_{x} \varphi \right). \tag{12.}\]
Daher ist\FA{q-F38-3-13}
\[\left\{ \begin{aligned} & \mathsf{B} (\varphi) + \frac{1}{2k} \mathsf{B} (k, \varphi) = \sum \Delta_{\xi} \Delta_{x} \varphi \\ & = \frac{1}{\sqrt{a} k} \left( \frac{\partial}{\partial p} \frac{1}{\sqrt{a}} \left( b_{22} \frac{\partial \varphi}{\partial p} - b_{12} \frac{\partial \varphi}{\partial q} \right) + \frac{\partial}{\partial q} \frac{1}{\sqrt{a}} \left( -b_{21} \frac{\partial \varphi}{\partial p} + b_{11} \frac{\partial \varphi}{\partial q} \right) \right) \end{aligned} \right. \tag{13.}\]
und\FA{q-F38-3-14}
\[\left\{ \begin{aligned} & \mathsf{B} (\varphi) - \frac{1}{2k} \mathsf{B} (k, \varphi) = \sum \Delta_{x} \Delta_{\xi} \varphi \\ & = \frac{1}{\sqrt{a}} \left( \frac{\partial}{\partial p} \frac{1}{\sqrt{a} k} \left( b_{22} \frac{\partial \varphi}{\partial p} - b_{12} \frac{\partial \varphi}{\partial q} \right) + \frac{\partial}{\partial q} \frac{1}{\sqrt{a} k} \left( -b_{21} \frac{\partial \varphi}{\partial p} + b_{11} \frac{\partial \varphi}{\partial q} \right) \right). \end{aligned} \right. \tag{14.}\]

\NFolio{F38}{12}\Head{\SecMark{F38-s4}{§ 4. Ueber den Zusammenhang zwischen den Formen A, B und C}§ 4. Ueber den Zusammenhang zwischen den Formen \(A\), \(B\) und \(C\).}
Um die entwickelten Formeln anwenden zu können, muss man die Relationen kennen, welche zwischen den Differentialparametern \Go{de-q-F38-1-5}{(5.)} \Go{de-F38-s1}{§ 1} und \Go{de-q-F38-2-1}{(1.)} \Go{de-F38-s2}{§ 2} stattfinden. Bezeichnet man die (symmetrischen) Matricen
\[\begin{bmatrix} a_{11} & a_{12} \\ a_{21} & a_{22} \end{bmatrix}, \quad \begin{bmatrix} b_{11} & b_{12} \\ b_{21} & b_{22} \end{bmatrix}, \quad \begin{bmatrix} c_{11} & c_{12} \\ c_{21} & c_{22} \end{bmatrix}\]
mit \(A\), \(B\) und \(C\), so ergiebt sich aus den Gleichungen \Go{de-q-F38-1-21}{(21.)} \Go{de-F38-s1}{§ 1} und \Go{de-q-F38-3-1}{(1.)} \Go{de-F38-s3}{§ 3} (vgl. \emph{Weingarten}, dieses Journal Bd. 59, S. 382)
\[\begin{bmatrix} \frac{\partial \xi}{\partial p} & \frac{\partial \eta}{\partial p} & \frac{\partial \zeta}{\partial p} \\ \frac{\partial \xi}{\partial q} & \frac{\partial \eta}{\partial q} & \frac{\partial \zeta}{\partial q} \end{bmatrix} = B A^{-1} \begin{bmatrix} \frac{\partial x}{\partial p} & \frac{\partial y}{\partial p} & \frac{\partial z}{\partial p} \\ \frac{\partial x}{\partial q} & \frac{\partial y}{\partial q} & \frac{\partial z}{\partial q} \end{bmatrix}. \tag{1.}\]
Aus den Gleichungen \Go{de-q-F38-2-8}{(8.)} \Go{de-F38-s2}{§ 2} und \Go{de-q-F38-3-3}{(3.)} \Go{de-F38-s3}{§ 3} erkennt man, dass in dieser Formel an Stelle von \(B A^{-1}\) auch \(C B^{-1}\) treten kann. Mithin ist \(C B^{-1} = B A^{-1}\) oder\FA{q-F38-4-2}
\[C = B A^{-1} B, \quad A = B C^{-1} B. \tag{2.}\]

Da die charakteristische Function von \(B A^{-1}\) nach \Go{de-q-F38-3-7}{(7.)} \Go{de-F38-s3}{§ 3} gleich \(r^{2} - hr + k\) ist, so genügt diese Matrix der Gleichung \((B A^{-1})^{2} - h B A^{-1} + k = 0\), und folglich ist nach \Go{de-q-F38-4-2}{(2.)}
\[C - hB + kA = 0. \tag{3.}\]
Schreibt man diese Beziehung in der Form \(\frac{A}{a} - h \frac{B}{b} + k \frac{C}{c} = 0\), so erhält man zwischen den Differentialparametern \Go{de-q-F38-1-25}{(25.)} \Go{de-F38-s1}{§ 1}, \Go{de-q-F38-2-11}{(11.)} \Go{de-F38-s2}{§ 2} und \Go{de-q-F38-3-9}{(9.)} \Go{de-F38-s3}{§ 3} die identische Gleichung\FA{q-F38-4-4}
\[\mathsf{A} (\varphi, \psi) - h \mathsf{B} (\varphi, \psi) + k \mathsf{\Gamma} (\varphi, \psi) = 0. \tag{4.}\]
Aus den Definitionen \Go{de-q-F38-1-5}{(5.)} \Go{de-F38-s1}{§ 1} und \Go{de-q-F38-2-1}{(1.)} \Go{de-F38-s2}{§ 2} ergiebt sich\FA{q-F38-4-5}
\[\left\{ \begin{aligned} & \begin{bmatrix} \Delta_{x} x & \Delta_{y} x & \Delta_{z} x \\ \Delta_{x} y & \Delta_{y} y & \Delta_{z} y \\ \Delta_{x} z & \Delta_{y} z & \Delta_{z} z \end{bmatrix} = \begin{bmatrix} \Delta_{\xi} \xi & \Delta_{\eta} \xi & \Delta_{\zeta} \xi \\ \Delta_{\xi} \eta & \Delta_{\eta} \eta & \Delta_{\zeta} \eta \\ \Delta_{\xi} \zeta & \Delta_{\eta} \zeta & \Delta_{\zeta} \zeta \end{bmatrix} \\ & = \begin{bmatrix} 1 - \xi^{2} & -\xi \eta & -\xi \zeta \\ -\eta \xi & 1 - \eta^{2} & -\eta \zeta \\ -\zeta \xi & -\zeta \eta & 1 - \zeta^{2} \end{bmatrix} = -\begin{bmatrix} 0 & \zeta & -\eta \\ -\zeta & 0 & \xi \\ \eta & -\xi & 0 \end{bmatrix}^{2}. \end{aligned} \right. \tag{5.}\] \NFolio{F38}{13}Aus den Gleichungen \Go{de-q-F38-1-26}{(26.)} \Go{de-F38-s1}{§ 1}, \Go{de-q-F38-2-13}{(13.)} \Go{de-F38-s2}{§ 2} und \Go{de-q-F38-3-11}{(11.)} \Go{de-F38-s3}{§ 3} folgt daher\Fn{Die Formel \(\Delta_x\varphi = \mathsf{A}(x, \varphi)\) ist ein specieller Fall der Formel \(\Delta_1\varphi\psi = \sqrt{\Delta_1\varphi}\cdot\frac{\delta\psi}{\delta n}\) des Herrn \emph{Beltrami}. (Math. Ann. Bd. 1, S. 576.)}\FA{q-F38-4-6}
\[\Delta_x\varphi = \mathsf{A}(x, \varphi) = \mathsf{B}(\xi, \varphi), \quad \Delta_\xi\varphi = \mathsf{\Gamma}(\xi, \varphi) = \mathsf{B}(x, \varphi), \tag{6.}\]
und demnach erhält man aus \Go{de-q-F38-4-4}{(4.)} die Relationen\FA{q-F38-4-7}
\[\mathsf{A}(\xi, \varphi) = h\Delta_x\varphi - k\Delta_\xi\varphi, \quad k\mathsf{\Gamma}(x, \varphi) = h\Delta_\xi\varphi - \Delta_x\varphi, \tag{7.}\]
mittelst deren man die Operationen \Go{de-q-F38-1-5}{(5.)} \Go{de-F38-s1}{§ 1} und \Go{de-q-F38-2-1}{(1.)} \Go{de-F38-s2}{§ 2} auf einander zurückführen kann. Nach der ersten und der Gleichung \Go{de-q-F38-1-26}{(26.)} \Go{de-F38-s1}{§ 1} ist\FA{q-F38-4-8}
\[k\Delta_\xi\varphi = h\Delta_x\varphi - \Delta_x\xi\ldotp\Delta_x\varphi - \Delta_y\xi\ldotp\Delta_y\varphi - \Delta_z\xi\ldotp\Delta_z\varphi. \tag{8.}\]
Diese Gleichung und die beiden analogen sind die Auflösungen der Gleichung \(\Delta_x\varphi = \mathsf{B}(\xi, \varphi)\) oder nach \Go{de-q-F38-3-11}{(11.)} \Go{de-F38-s3}{§ 3}\FA{q-F38-4-9}
\[\Delta_x\varphi = \Delta_x\xi\ldotp\Delta_\xi\varphi + \Delta_y\xi\ldotp\Delta_\eta\varphi + \Delta_z\xi\ldotp\Delta_\zeta\varphi \tag{9.}\]
und der analogen. Dass die Auflösung dieser drei Gleichungen möglich ist, trotzdem ihre Determinante verschwindet, liegt daran, dass ausserdem noch die Gleichung \Go{de-q-F38-2-2}{(2.)} \Go{de-F38-s2}{§ 2} besteht.

Ebenso wie nach \Go{de-q-F38-4-5}{(5.)} \(\Delta_x y = \Delta_y x\) und \(\Delta_\xi\eta = \Delta_\eta\xi\) ist, ist auch nach \Go{de-q-F38-4-6}{(6.)} \(\Delta_x\eta = \mathsf{B}(\xi, \eta) = \Delta_y\xi\) und \(\Delta_\xi y = \mathsf{B}(x, y) = \Delta_\eta x\). Setzt man ferner in \Go{de-q-F38-4-8}{(8.)} \(\varphi = x\) oder \(y\), so erhält man
\[\Delta_x\xi + k\Delta_\xi x = h(1 - \xi^2), \quad \Delta_y\xi + k\Delta_\xi y = -h\xi\eta,\]
oder zusammengefasst
\[\begin{bmatrix} \Delta_x\xi & \Delta_y\xi & \Delta_z\xi \\ \Delta_x\eta & \Delta_y\eta & \Delta_z\eta \\ \Delta_x\zeta & \Delta_y\zeta & \Delta_z\zeta \end{bmatrix} + k \begin{bmatrix} \Delta_\xi x & \Delta_\eta x & \Delta_\zeta x \\ \Delta_\xi y & \Delta_\eta y & \Delta_\zeta y \\ \Delta_\xi z & \Delta_\eta z & \Delta_\zeta z \end{bmatrix} = h \begin{bmatrix} 1-\xi^2 & -\xi\eta & -\xi\zeta \\ -\eta\xi & 1-\eta^2 & -\eta\zeta \\ -\zeta\xi & -\zeta\eta & 1-\zeta^2 \end{bmatrix}. \tag{10.}\]
Endlich besteht zwischen diesen drei symmetrischen Matricen die Beziehung
\[\begin{bmatrix} \Delta_x\xi & \Delta_y\xi & \Delta_z\xi \\ \Delta_x\eta & \Delta_y\eta & \Delta_z\eta \\ \Delta_x\zeta & \Delta_y\zeta & \Delta_z\zeta \end{bmatrix} \begin{bmatrix} \Delta_\xi x & \Delta_\eta x & \Delta_\zeta x \\ \Delta_\xi y & \Delta_\eta y & \Delta_\zeta y \\ \Delta_\xi z & \Delta_\eta z & \Delta_\zeta z \end{bmatrix} = \begin{bmatrix} 1-\xi^2 & -\xi\eta & -\xi\zeta \\ -\eta\xi & 1-\eta^2 & -\eta\zeta \\ -\zeta\xi & -\zeta\eta & 1-\zeta^2 \end{bmatrix}. \tag{11.}\]
Die Relationen \Go{de-q-F38-4-8}{(8.)} und \Go{de-q-F38-4-9}{(9.)} lassen sich auf eine besonders einfache Form bringen, indem man die Richtungscosinus der Tangenten der Krümmungslinien \(\xi'\), \(\eta'\), \(\zeta'\) und \(\xi''\), \(\eta''\), \(\zeta''\) benutzt, welche wir uns so gewählt denken, dass die Determinante\NFolio{F38}{14}\FA{q-F38-4-12}
\[\begin{vmatrix} \xi & \eta & \zeta \\ \xi' & \eta' & \zeta' \\ \xi'' & \eta'' & \zeta'' \end{vmatrix} = +1 \tag{12.}\]
wird. Setzt man zur Abkürzung
\[\Delta'\varphi = \sum\xi'\Delta_x\varphi = \sum\xi'\frac{\partial\varphi}{\partial x}, \quad \Delta''\varphi = \sum\xi''\Delta_x\varphi = \sum\xi''\frac{\partial\varphi}{\partial x}, \tag{13.}\]
so ist nach \Go{de-q-F38-1-1}{(1.)} und \Go{de-q-F38-1-7}{(7.)} \Go{de-F38-s1}{§ 1}\FA{q-F38-4-14}
\[\left\{\begin{aligned} &\xi'\Delta_x\xi + \eta'\Delta_y\xi + \zeta'\Delta_z\xi = r'\xi', & \Delta'\xi &= r'\xi', \\ &\xi''\Delta_x\xi + \eta''\Delta_y\xi + \zeta''\Delta_z\xi = r''\xi'', & \Delta''\xi &= r''\xi'', \end{aligned}\right. \tag{14.}\]
und daher folgt aus \Go{de-q-F38-4-9}{(9.)}\FA{q-F38-4-15}
\[\Delta'\varphi = \sum\xi'\Delta_x\varphi = r'\sum\xi'\Delta_\xi\varphi, \quad \Delta''\varphi = \sum\xi''\Delta_x\varphi = r''\sum\xi''\Delta_\xi\varphi. \tag{15.}\]
Nimmt man dazu die Gleichung \(0 = \sum\xi\Delta_x\varphi = \sum\xi\Delta_\xi\varphi\), so kann man daraus umgekehrt die Relationen \Go{de-q-F38-4-8}{(8.)} und \Go{de-q-F38-4-9}{(9.)} herleiten. Setzt man in diesen Gleichungen \(\varphi = x\), so findet man
\[\xi'\Delta_\xi x + \eta'\Delta_\eta x + \zeta'\Delta_\zeta x = \frac{1}{r'}\xi', \quad \xi''\Delta_\xi x + \eta''\Delta_\eta x + \zeta''\Delta_\zeta x = \frac{1}{r''}\xi''. \tag{16.}\]

Mit Hülfe der entwickelten Relationen kann man die Ausdrücke berechnen, in welche die Differentialparameter \(\mathsf{A}(\varphi, \psi)\), \(\mathsf{B}(\varphi, \psi)\) und \(\mathsf{\Gamma}(\varphi, \psi)\) übergehen, wenn für \(\varphi\) und \(\psi\) irgend zwei der sechs Grössen \(x\), \(y\), \(z\), \(\xi\), \(\eta\), \(\zeta\) gesetzt werden.

Ich will nun auch die Werthe der Differentialparameter zweiter Ordnung für diese Grössen bestimmen. Nach der Definition \Go{de-q-F38-1-27}{(27.)} \Go{de-F38-s1}{§ 1} ist
\[\begin{aligned} \sqrt{a}\mathsf{A}(\varphi) &= \frac{\partial}{\partial p}(\sqrt{a}\mathsf{A}(p, \varphi)) + \frac{\partial}{\partial q}(\sqrt{a}\mathsf{A}(q, \varphi)) \\ &= \frac{\partial}{\partial p}\left(\frac{\sqrt{c}}{k}\sum\mathsf{A}(\xi, \varphi)\Delta_\xi p\right) + \frac{\partial}{\partial q}\left(\frac{\sqrt{c}}{k}\sum\mathsf{A}(\xi, \varphi)\Delta_\xi q\right) \end{aligned}\]
und mithin nach \Go{de-q-F38-2-7}{(7.)} \Go{de-F38-s2}{§ 2}
\[\mathsf{A}(\varphi) = k\sum\Delta_\xi\left(\frac{1}{k}\mathsf{A}(\xi, \varphi)\right), \quad \mathsf{\Gamma}(\varphi) = \frac{1}{k}\sum\Delta_x(k\mathsf{\Gamma}(x, \varphi)).\]

Nach \Go{de-q-F38-4-7}{(7.)} ist daher
\[k\mathsf{\Gamma}(\varphi) = \sum\Delta_x(h\Delta_\xi\varphi - \Delta_x\varphi),\]
also
\[k\mathsf{\Gamma}(\varphi) + \mathsf{A}(\varphi) = \sum\Delta_x\left(\frac{h}{\sqrt{k}}(\sqrt{k}\Delta_\xi\varphi)\right) = \frac{h}{\sqrt{k}}\sum\Delta_x(\sqrt{k}\Delta_\xi\varphi) + \sqrt{k}\sum\Delta_\xi\varphi\ldotp\Delta_x\frac{h}{\sqrt{k}}\] \NFolio{F38}{15}und folglich\FA{q-F38-4-17}
\[\mathsf{A}(\varphi) - h\mathsf{B}(\varphi) + k\mathsf{\Gamma}(\varphi) = \sqrt{k}\,\mathsf{B}\left(\frac{h}{\sqrt{k}}, \varphi\right). \tag{17.}\]

Ist \(l\) eine der drei Grössen \(x\), \(y\), \(z\) und \(\lambda\) die entsprechende der Grössen \(\xi\), \(\eta\), \(\zeta\), so ist nach \Go{de-q-F38-4-5}{(5.)} \(\Delta_x l = -\xi\lambda\) oder \(1 - \xi\lambda\) und folglich
\[\mathsf{A}(l) = \sum\Delta_x(\Delta_x l) = -\sum\Delta_x(\xi\lambda) = -\sum\xi\Delta_x\lambda - \lambda\sum\Delta_x\xi = -h\lambda\]
nach \Go{de-q-F38-1-6}{(6.)} und \Go{de-q-F38-1-9}{(9.)} \Go{de-F38-s1}{§ 1}. Ebenso erhält man \(\mathsf{B}(l)\) mittelst der Relation \Go{de-q-F38-3-13}{(13.)} \Go{de-F38-s3}{§ 3} und findet dann \(\mathsf{\Gamma}(l)\) aus der Formel \Go{de-q-F38-4-17}{(17.)}. In derselben Weise berechnet man \(\mathsf{\Gamma}(\lambda)\) und mittelst der Relation \Go{de-q-F38-3-14}{(14.)} \Go{de-F38-s3}{§ 3} \(\mathsf{B}(\lambda)\) und dann \(\mathsf{A}(\lambda)\) aus der Formel \Go{de-q-F38-4-17}{(17.)}. So gelangt man zu den Gleichungen
\[\left\{\begin{aligned} &\mathsf{A}(x) = -h\xi, & &\mathsf{B}(x) = -2\xi - \frac{1}{2k}\Delta_\xi k, & &\mathsf{\Gamma}(x) = -\frac{h}{k}\xi + \Delta_\xi\left(\frac{h}{k}\right), \\ &\mathsf{A}(\xi) = -(h^2 - 2k)\xi + \Delta_x h, & &\mathsf{B}(\xi) = -h\xi + \frac{1}{2k}\Delta_x k, & &\mathsf{\Gamma}(\xi) = -2\xi, \end{aligned}\right. \tag{18.}\]
deren erste von Herrn \emph{Beltrami} angegeben ist.

Setzt man
\[2t = \sum x^2, \quad \tau = \sum x\xi, \tag{19.}\]
so ist\FA{q-F38-4-20}
\[\Delta_x t = \Delta_\xi\tau = x - \xi t\text{\Sic{f346}} \tag{20.}\]
und mithin (Vgl. \emph{Weingarten}, Ueber die Theorie der auf einander abwickelbaren Oberflächen; Festschrift der techn. Hochschule zu Berlin, 1884; S. 42)
\[\mathsf{A}(t) = 2 - h\tau, \quad \mathsf{\Gamma}(\tau) = \frac{h}{k} - 2\tau. \tag{21.}\]

Aus den obigen Formeln ergeben sich neue Darstellungen für die Differentialparameter \(\mathsf{A}(\varphi)\), \(\mathsf{B}(\varphi)\) und \(\mathsf{\Gamma}(\varphi)\). Ist \(\mathsf{H}(\varphi)\) irgend einer derselben, so ist, weil \(\mathsf{H}(\varphi)\) eine lineare Verbindung von \(\frac{\partial^2\varphi}{\partial p^2}\), \(\frac{\partial^2\varphi}{\partial p\partial q}\), \(\frac{\partial^2\varphi}{\partial q^2}\), \(\frac{\partial\varphi}{\partial p}\), \(\frac{\partial\varphi}{\partial q}\) ist,
\[\mathsf{H}(\varphi\ldotp\psi) = \varphi\mathsf{H}(\psi) + \psi\mathsf{H}(\varphi) + 2\mathsf{H}(\varphi, \psi).\]
Drückt man nun \(\mathsf{H}(\varphi)\) durch \(\frac{\partial^2\varphi}{\partial x^2}\), \(\frac{\partial^2\varphi}{\partial x\partial y},\penalty300  \cdots \frac{\partial\varphi}{\partial x},\penalty300  \cdots\) aus, so kann man die Coefficienten bestimmen, indem man \(\varphi = x\), \(y\), \(z\), \(x^2\), \(xy\), \(\ldots\) setzt. So findet man die Formeln
\[\left\{\begin{aligned} \mathsf{H}(\varphi) &= \mathsf{H}(x, x)\frac{\partial^2\varphi}{\partial x^2} + 2\mathsf{H}(x, y)\frac{\partial^2\varphi}{\partial x\partial y} + \cdots + \sum\mathsf{H}(x)\frac{\partial\varphi}{\partial x} \\ &= \mathsf{H}(\xi, \xi)\frac{\partial^2\varphi}{\partial\xi^2} + 2\mathsf{H}(\xi, \eta)\frac{\partial^2\varphi}{\partial\xi\partial\eta} + \cdots + \sum\mathsf{H}(\xi)\frac{\partial\varphi}{\partial\xi} \end{aligned}\right. \tag{22.}\] \NFolio{F38}{16}und
\[\left\{\begin{aligned} \mathsf{H}(\varphi, \psi) &= \mathsf{H}(x, x)\frac{\partial\varphi}{\partial x}\frac{\partial\psi}{\partial x} + \mathsf{H}(x, y)\left(\frac{\partial\varphi}{\partial x}\frac{\partial\psi}{\partial y} + \frac{\partial\varphi}{\partial y}\frac{\partial\psi}{\partial x}\right) + \cdots \\ &= \mathsf{H}(\xi, \xi)\frac{\partial\varphi}{\partial\xi}\frac{\partial\psi}{\partial\xi} + \mathsf{H}(\xi, \eta)\left(\frac{\partial\varphi}{\partial\xi}\frac{\partial\psi}{\partial\eta} + \frac{\partial\varphi}{\partial\eta}\frac{\partial\psi}{\partial\xi}\right) + \cdots. \end{aligned}\right. \tag{23.}\]

In dem Ausdruck \(\Delta_y(\Delta_z\varphi) - \Delta_z(\Delta_y\varphi)\) heben sich bekanntlich die Ableitungen zweiter Ordnung auf. Haben nun \(l\) und \(\lambda\) dieselbe Bedeutung wie oben, so ist dieser Differentialausdruck erster Ordnung für \(\varphi = l\) gleich \(-\Delta_y(\zeta\lambda) + \Delta_z(\eta\lambda)\), oder weil \(\Delta_y\zeta = \Delta_z\eta\) ist, gleich
\[\eta\Delta_z\lambda - \zeta\Delta_y\lambda = \eta\Delta_l\zeta - \zeta\Delta_l\eta = \eta\mathsf{A}(\zeta, l) - \zeta\mathsf{A}(\eta, l),\]
und mithin ist\FA{q-F38-4-24}
\[\Delta_y(\Delta_z\varphi) - \Delta_z(\Delta_y\varphi) = \eta\mathsf{A}(\zeta, \varphi) - \zeta\mathsf{A}(\eta, \varphi) \tag{24.}\]
und ebenso\FA{q-F38-4-25}
\[\Delta_\eta(\Delta_\zeta\varphi) - \Delta_\zeta(\Delta_\eta\varphi) = \eta\Delta_\zeta\varphi - \zeta\Delta_\eta\varphi. \tag{25.}\]
Diese Formeln lassen sich noch auf eine andere Gestalt bringen. Aus den Gleichungen \Go{de-q-F38-1-12}{(12.)} und \Go{de-q-F38-1-13}{(13.)} \Go{de-F38-s1}{§ 1} und \Go{de-q-F38-3-4}{(4.)} \Go{de-F38-s3}{§ 3} folgt
\[[\varphi, \psi] = \begin{vmatrix} \xi & \eta & \zeta \\ \Delta_x\varphi & \Delta_y\varphi & \Delta_z\varphi \\ \Delta_x\psi & \Delta_y\psi & \Delta_z\psi \end{vmatrix} = \frac{1}{\xi}(\Delta_y\varphi\ldotp\Delta_z\psi - \Delta_z\varphi\ldotp\Delta_y\psi). \tag{26.}\]
Die letzte Formel und die beiden analogen ergeben sich aus den Gleichungen \(\sum\xi\Delta_x\varphi = 0\) und \(\sum\xi\Delta_x\psi = 0\). Mithin ist für \(\psi = x\)
\[[\varphi, x] = \eta\Delta_z\varphi - \zeta\Delta_y\varphi \tag{27.}\]
und folglich
\[-\Delta_x\varphi = \eta[\varphi, z] - \zeta[\varphi, y]. \tag{28.}\]
In der nämlichen Weise findet man die Gleichungen
\[\frac{1}{k}[\varphi, \psi] = \begin{vmatrix} \xi & \eta & \zeta \\ \Delta_\xi\varphi & \Delta_\eta\varphi & \Delta_\zeta\varphi \\ \Delta_\xi\psi & \Delta_\eta\psi & \Delta_\zeta\psi \end{vmatrix} = \frac{1}{\xi}(\Delta_\eta\varphi\ldotp\Delta_\zeta\psi - \Delta_\zeta\varphi\ldotp\Delta_\eta\psi) \tag{29.}\]
und
\[\frac{1}{k}[\varphi, \xi] = \eta\Delta_\zeta\varphi - \zeta\Delta_\eta\varphi \tag{30.}\]
und folglich
\[-k\Delta_\xi\varphi = \eta[\varphi, \zeta] - \zeta[\varphi, \eta]. \tag{31.}\] \NFolio{F38}{17}Aus den Gleichungen \Go{de-q-F38-4-7}{(7.)}, \Go{de-q-F38-4-24}{(24.)} und \Go{de-q-F38-4-25}{(25.)} ergeben sich daher die Relationen\FA{q-F38-4-32}
\[\Delta_y(\Delta_z\varphi) - \Delta_z(\Delta_y\varphi) = h[\varphi, x] - [\varphi, \xi], \quad \Delta_\eta(\Delta_\zeta\varphi) - \Delta_\zeta(\Delta_\eta\varphi) = \frac{1}{k}[\varphi, \xi], \tag{32.}\]
die man auch aus den Gleichungen \Go{de-q-F38-1-20}{(20.)} \Go{de-F38-s1}{§ 1} und \Go{de-q-F38-2-7}{(7.)} \Go{de-F38-s2}{§ 2} direct herleiten kann. Ich erwähne beiläufig, dass
\[\mathsf{A}(\varphi, \psi) = \sum[\varphi, x][\psi, x], \quad \mathsf{A}(\varphi) = \sum[[\varphi, x], x] \tag{33.}\]
ist, und dass sich \(\mathsf{B}(\varphi)\) und \(\mathsf{\Gamma}(\varphi)\) in ähnlicher Weise darstellen lassen. Die in diesen Formeln benutzten Operationen stehen zu den in der Gleichung \Go{de-q-F38-1-28}{(28.)} \Go{de-F38-s1}{§ 1} auftretenden in der Beziehung\FA{q-F38-4-34}
\[\sum\Delta_x[\varphi, x] = 0, \quad \sum[\Delta_x\varphi, x] = 0. \tag{34.}\]

\Head{\SecMark{F38-s5}{§ 5. Ueber die schiefe Covariante L}§ 5. Ueber die schiefe Covariante \(L\).}
Das System der simultanen Covarianten der Formen \(A\) und \(B\) wird zu einem vollständigen durch Hinzufügung der bilinearen Form
\[\left\{\begin{aligned} L &= \frac{1}{\sqrt{a}}((a_{11}dp + a_{12}dq)(b_{21}\delta p + b_{22}\delta q) - (a_{21}dp + a_{22}dq)(b_{11}\delta p + b_{12}\delta q)) \\ &= l_{11}dp\delta p + l_{12}dp\delta q + l_{21}dq\delta p + l_{22}dq\delta q, \end{aligned}\right. \tag{1.}\]
wo
\[l_{11}l_{22} - l_{12}l_{21} = ak, \quad l_{12} - l_{21} = \sqrt{a}h \tag{2.}\]
ist. Die zugehörigen Differentialparameter seien
\[ak\mathsf{\Lambda}(\varphi, \psi) = l_{22}\frac{\partial\varphi}{\partial p}\frac{\partial\psi}{\partial p} - l_{21}\frac{\partial\varphi}{\partial p}\frac{\partial\psi}{\partial q} - l_{12}\frac{\partial\varphi}{\partial q}\frac{\partial\psi}{\partial p} + l_{11}\frac{\partial\varphi}{\partial q}\frac{\partial\psi}{\partial q} \tag{3.}\]
und etwas abweichend von den früheren Festsetzungen\FA{q-F38-5-4}
\[\left\{\begin{aligned} \sqrt{a}k\mathsf{\Lambda}(\varphi) &= \frac{\partial}{\partial p}\frac{1}{\sqrt{a}}\left(l_{22}\frac{\partial\varphi}{\partial p} - l_{12}\frac{\partial\varphi}{\partial q}\right) + \frac{\partial}{\partial q}\frac{1}{\sqrt{a}}\left(-l_{21}\frac{\partial\varphi}{\partial p} + l_{11}\frac{\partial\varphi}{\partial q}\right), \\ \sqrt{a}\mathsf{M}(\varphi) &= \frac{\partial}{\partial p}\frac{1}{\sqrt{a}k}\left(l_{22}\frac{\partial\varphi}{\partial p} - l_{21}\frac{\partial\varphi}{\partial q}\right) + \frac{\partial}{\partial q}\frac{1}{\sqrt{a}k}\left(-l_{12}\frac{\partial\varphi}{\partial p} + l_{11}\frac{\partial\varphi}{\partial q}\right). \end{aligned}\right. \tag{4.}\]
Zwischen ihnen bestehen die Beziehungen\FA{q-F38-5-5}
\[\mathsf{\Lambda}(\varphi, \psi) - \mathsf{\Lambda}(\psi, \varphi) = \frac{h}{k}[\varphi, \psi], \quad \mathsf{\Lambda}(\varphi) - \mathsf{M}(\varphi) = \frac{1}{h}\mathsf{\Lambda}(\varphi, h) - \frac{k}{h}\mathsf{\Lambda}\left(\frac{h}{k}, \varphi\right). \tag{5.}\]
Nun ist
\[\begin{aligned} a_{11}dp + a_{12}dq &= \sum\frac{\partial x}{\partial p}dx, & a_{21}dp + a_{22}dq &= \sum\frac{\partial x}{\partial q}dx, \\ b_{11}\delta p + b_{12}\delta q &= \sum\frac{\partial x}{\partial p}\delta\xi, & b_{21}\delta p + b_{22}\delta q &= \sum\frac{\partial x}{\partial q}\delta\xi \end{aligned}\] \NFolio{F38}{18}und mithin nach \Go{de-q-F38-3-6}{(6.)} \Go{de-F38-s3}{§ 3}
\[\sqrt{a}L = \sum\begin{vmatrix} \frac{\partial y}{\partial p} & \frac{\partial z}{\partial p} \\ \frac{\partial y}{\partial q} & \frac{\partial z}{\partial q} \end{vmatrix} \begin{vmatrix} dy & dz \\ \delta\eta & \delta\zeta \end{vmatrix} = \sqrt{a}\sum\xi\begin{vmatrix} dy & dz \\ \delta\eta & \delta\zeta \end{vmatrix},\]
also
\[L = \begin{vmatrix} \xi & \eta & \zeta \\ dx & dy & dz \\ \delta\xi & \delta\eta & \delta\zeta \end{vmatrix} = \frac{1}{\xi}(dy\delta\zeta - dz\delta\eta). \tag{6.}\]
Die letzte Formel und die beiden analogen ergeben sich daraus, dass \(\sum\xi dx = \sum\xi\delta\xi = 0\) ist. Ferner ist
\[\begin{aligned} \sqrt{a}ak\mathsf{\Lambda}(\varphi, \psi) = {}&\left(a_{22}\frac{\partial\varphi}{\partial p} - a_{12}\frac{\partial\varphi}{\partial q}\right)\left(-b_{21}\frac{\partial\psi}{\partial p} + b_{11}\frac{\partial\psi}{\partial q}\right) \\ &-\left(-a_{21}\frac{\partial\varphi}{\partial p} + a_{11}\frac{\partial\varphi}{\partial q}\right)\left(b_{22}\frac{\partial\psi}{\partial p} - b_{12}\frac{\partial\psi}{\partial q}\right), \end{aligned}\]
also nach \Go{de-q-F38-1-26}{(26.)} \Go{de-F38-s1}{§ 1} und \Go{de-q-F38-3-11}{(11.)} \Go{de-F38-s3}{§ 3}
\[\frac{1}{\sqrt{a}}\mathsf{\Lambda}(\varphi, \psi) = (\sum\Delta_x p\ldotp\Delta_x\varphi)(\sum\Delta_x q\ldotp\Delta_\xi\psi) - (\sum\Delta_x q\ldotp\Delta_x\varphi)(\sum\Delta_x p\ldotp\Delta_\xi\psi)\]
und mithin nach \Go{de-q-F38-1-12}{(12.)} \Go{de-F38-s1}{§ 1}\FA{q-F38-5-7}
\[\mathsf{\Lambda}(\varphi, \psi) = \begin{vmatrix} \xi & \eta & \zeta \\ \Delta_x\varphi & \Delta_y\varphi & \Delta_z\varphi \\ \Delta_\xi\psi & \Delta_\eta\psi & \Delta_\zeta\psi \end{vmatrix} = \frac{1}{\xi}(\Delta_y\varphi\ldotp\Delta_\zeta\psi - \Delta_z\varphi\ldotp\Delta_\eta\psi). \tag{7.}\]
Daher ist\FA{q-F38-5-8}
\[\left\{\begin{aligned} &\mathsf{\Lambda}(\varphi, \xi) = [\varphi, x] = \eta\Delta_z\varphi - \zeta\Delta_y\varphi, \\ &\mathsf{\Lambda}(x, \varphi) = \frac{1}{k}[\xi, \varphi] = -(\eta\Delta_\zeta\varphi - \zeta\Delta_\eta\varphi), \end{aligned}\right. \tag{8.}\]
also nach \Go{de-q-F38-4-32}{(32.)} \Go{de-F38-s4}{§ 4} und \Go{de-q-F38-5-5}{(5.)}\FA{q-F38-5-9}
\[k\mathsf{\Lambda}(\varphi, x) = \Delta_y(\Delta_z\varphi) - \Delta_z(\Delta_y\varphi), \quad -\mathsf{\Lambda}(x, \varphi) = \Delta_\eta(\Delta_\zeta\varphi) - \Delta_\zeta(\Delta_\eta\varphi). \tag{9.}\]
Nach \Go{de-q-F38-5-4}{(4.)} ist
\[\sqrt{a}k\mathsf{\Lambda}(\varphi) = \frac{\partial}{\partial p}(\sqrt{a}k\mathsf{\Lambda}(\varphi, p)) + \frac{\partial}{\partial q}(\sqrt{a}k\Delta(\varphi, q)),\text{\Sic{f347}}\]
und daraus ergiebt sich mittelst der Formeln \Go{de-q-F38-1-19}{(19.)} \Go{de-F38-s1}{§ 1} und \Go{de-q-F38-2-7}{(7.)} \Go{de-F38-s2}{§ 2}
\[\mathsf{\Lambda}(\varphi) = \sum\Delta_\xi\mathsf{\Lambda}(\varphi, \xi), \quad k\mathsf{\Lambda}(\varphi) = \sum\Delta_x(k\mathsf{\Lambda}(\varphi, x))\]
und mithin nach \Go{de-q-F38-5-9}{(9.)}\FA{q-F38-5-10}
\[k\mathsf{\Lambda}(\varphi) = \sum\pm\Delta_x\Delta_y\Delta_z\varphi, \tag{10.}\] \NFolio{F38}{19}wo das Zeichen \(\sum\pm\) ein nach Art der Determinanten gebildetes Aggregat von sechs Gliedern bezeichnet. Ebenso ist
\[\mathsf{\Lambda}(\varphi) = \sum\pm\Delta_\xi(\eta\Delta_z\varphi) = \sum\pm\eta\Delta_\xi\Delta_z\varphi,\]
weil \(\Delta_\eta\zeta = \Delta_\zeta\eta\) ist, also\FA{q-F38-5-11}
\[-\mathsf{\Lambda}(\varphi) = \sum\pm\xi\Delta_\eta\Delta_z\varphi = \sum\pm\Delta_\xi\Delta_\eta\Delta_z\varphi. \tag{11.}\]
Nun ist
\[\begin{aligned} \zeta[\varphi, y] - \eta[\varphi, z] = \Delta_x\varphi = \mathsf{B}(\xi, \varphi) &= \Delta_\xi\xi\ldotp\Delta_x\varphi + \Delta_\xi\eta\ldotp\Delta_y\varphi + \Delta_\xi\zeta\ldotp\Delta_z\varphi \\ &= -\xi\Delta_\xi\Delta_x\varphi - \eta\Delta_\xi\Delta_y\varphi - \zeta\Delta_\xi\Delta_z\varphi. \end{aligned}\]
Eliminirt man das erste Glied der letzteren Summe mit Hülfe der Formel \(\sum\xi\Delta_\xi\psi = 0\), so erhält man \(\eta Z - \zeta Y = 0\), falls man zur Abkürzung
\[X = \Delta_\eta\Delta_z\varphi - \Delta_\zeta\Delta_y\varphi - [\varphi, x]\]
setzt. Mithin ist
\[\frac{X}{\xi} = \frac{Y}{\eta} = \frac{Z}{\zeta} = \frac{\sum\xi X}{\sum\xi^2},\]
und weil nach \Go{de-q-F38-5-11}{(11.)} \(\sum\xi X = -\mathsf{\Lambda}(\varphi)\) ist, so ergiebt sich\FA{q-F38-5-12}
\[\Delta_\eta\Delta_z\varphi - \Delta_\zeta\Delta_y\varphi = \mathsf{\Lambda}(\varphi, \xi) - \xi\mathsf{\Lambda}(\varphi). \tag{12.}\]
Es ist aber nach \Go{de-q-F38-4-34}{(34.)} \Go{de-F38-s4}{§ 4} \(\sum\Delta_x\mathsf{\Lambda}(\varphi, \xi) = 0\) und \(\sum\Delta_x(\xi\psi) = h\psi\) und mithin folgt aus \Go{de-q-F38-5-12}{(12.)}
\[-h\mathsf{\Lambda}(\varphi) = \sum\pm\Delta_x\Delta_\eta\Delta_z\varphi. \tag{13.}\]

In der nämlichen Weise findet man die Formeln
\[\Delta_y\Delta_\zeta\varphi - \Delta_z\Delta_\eta\varphi = \mathsf{\Lambda}(\varphi, \xi) + \xi\mathsf{M}(\varphi), \tag{14.}\]
\[\FA{q-F38-5-15}\mathopen{}\mathsf{M}(\varphi) = \sum\pm\xi\Delta_y\Delta_\zeta\varphi \tag{15.}\]
und
\[\mathsf{M}(\varphi) = -\sum\pm\Delta_x\Delta_\eta\Delta_\zeta\varphi = \frac{1}{h}\sum\pm\Delta_x\Delta_y\Delta_\zeta\varphi, \tag{16.}\]
während \(\sum\pm\Delta_\xi\Delta_\eta\Delta_\zeta\varphi\) identisch verschwindet.

Multiplicirt man die Determinante \Go{de-q-F38-5-7}{(7.)} mit der Determinante \Go{de-q-F38-4-12}{(12.)} \Go{de-F38-s4}{§ 4}, so erhält man nach \Go{de-q-F38-4-15}{(15.)} \Go{de-F38-s4}{§ 4}
\[k\mathsf{\Lambda}(\varphi, \psi) = r'\Delta'\varphi\ldotp\Delta''\psi - r''\Delta''\varphi\ldotp\Delta'\psi, \tag{17.}\]
also\FA{q-F38-5-18}
\[\left\{\begin{aligned} &[\varphi, \psi] = \Delta'\varphi\ldotp\Delta''\psi - \Delta''\varphi\ldotp\Delta'\psi, \\ &k(\mathsf{\Lambda}(\varphi, \psi) + \mathsf{\Lambda}(\psi, \varphi)) = (r' - r'')(\Delta'\varphi\ldotp\Delta''\psi + \Delta''\varphi\ldotp\Delta'\psi) \end{aligned}\right. \tag{18.}\] \NFolio{F38}{20}und mithin
\[\left\{\begin{aligned} &k\mathsf{\Lambda}(x, x) = \mathsf{\Lambda}(\xi, \xi) = [\xi, x] = (r' - r'')\xi'\xi'', \\ &\begin{aligned} k(\mathsf{\Lambda}(x, y) + \mathsf{\Lambda}(y, x)) = \mathsf{\Lambda}(\xi, \eta) + \mathsf{\Lambda}(\eta, \xi) &= [\xi, y] + [\eta, x] \\ &= (r' - r'')(\xi'\eta'' + \xi''\eta'). \end{aligned} \end{aligned}\right. \tag{19.}\]
Nach \Go{de-q-F38-5-8}{(8.)} und \Go{de-q-F38-5-11}{(11.)} ist
\[k\mathsf{\Lambda}(\varphi) = \sum[\xi, \Delta_x\varphi] = \sum\left[\xi, \frac{\partial\varphi}{\partial x}\right] = [\xi, x]\frac{\partial^2\varphi}{\partial x^2} + ([\xi, y] + [\eta, x])\frac{\partial^2\varphi}{\partial x\partial y} + \cdots\]
und demnach\FA{q-F38-5-20}
\[\frac{k}{r' - r''}\mathsf{\Lambda}(\varphi) = \xi'\xi''\frac{\partial^2\varphi}{\partial x^2} + (\xi'\eta'' + \xi''\eta')\frac{\partial^2\varphi}{\partial x\partial y} + \cdots \tag{20.}\]
und ebenso
\[\frac{1}{r' - r''}\mathsf{M}(\varphi) = \xi'\xi''\frac{\partial^2\varphi}{\partial\xi^2} + (\xi'\eta'' + \xi''\eta')\frac{\partial^2\varphi}{\partial\xi\partial\eta} + \cdots. \tag{21.}\]
Da nach \Go{de-q-F38-5-11}{(11.)} \(-\mathsf{\Lambda}(\varphi) = \sum\pm\xi\frac{\partial}{\partial\eta}(\Delta_z\varphi)\) ist, so besagt die Differentialgleichung \(\mathsf{\Lambda}(\varphi) = 0\), dass der Ausdruck \(\sum\Delta_x\varphi\ldotp d\xi\) oder\FA{q-F38-5-22}
\[\sum\frac{\partial\varphi}{\partial x}d\xi = \sum\mathsf{A}(\xi, \varphi)dx \tag{22.}\]
unter der Bedingung \(\sum\xi dx = 0\) ein vollständiges Differential ist. Ebenso besagt nach \Go{de-q-F38-5-15}{(15.)} die Differentialgleichung \(\mathsf{M}(\varphi) = 0\), dass der Ausdruck
\[\sum\frac{\partial\varphi}{\partial\xi}dx = \sum\mathsf{\Gamma}(x, \varphi)d\xi \tag{23.}\]
auf der Fläche \(\Phi = 0\) ein vollständiges Differential ist. Man kann diese Sätze auch so aussprechen: Sind \(\varphi\) und \(\psi\) zwei Functionen von \(p\) und \(q\), zwischen denen die Beziehungen\FA{q-F38-5-24}
\[\Delta_x\varphi = \Delta_\xi\psi, \quad \Delta_y\varphi = \Delta_\eta\psi, \quad \Delta_z\varphi = \Delta_\zeta\psi \tag{24.}\]
bestehen, so ist
\[\mathsf{\Lambda}(\varphi) = 0, \quad \mathsf{M}(\psi) = 0, \quad \mathsf{\Lambda}(\varphi, \psi) = 0, \tag{25.}\]
und umgekehrt, wenn \(\mathsf{\Lambda}(\varphi) = 0\) ist, so giebt es eine Function \(\psi\), welche den Bedingungen \Go{de-q-F38-5-24}{(24.)} genügt, und wenn \(\mathsf{M}(\psi) = 0\) ist, eine ihnen genügende Function \(\varphi\). Nach \Go{de-q-F38-4-5}{(5.)} und \Go{de-q-F38-4-20}{(20.)} \Go{de-F38-s4}{§ 4} verschwindet daher \(\mathsf{\Lambda}(\varphi)\) für \(\varphi = x\), \(y\), \(z\) und \(t\) und \(\mathsf{M}(\psi)\) für \(\psi = \xi\), \(\eta\), \(\zeta\) und \(\tau\) (vgl. \emph{Lamé}, Leçons sur les coordonnées curvilignes, p. 89). Nach \Go{de-q-F38-4-15}{(15.)} \Go{de-F38-s4}{§ 4} können die drei Gleichungen \Go{de-q-F38-5-24}{(24.)}, von denen die eine aus den beiden anderen folgt, durch die zwei Gleichungen
\[r'\Delta'\varphi = \Delta'\psi, \quad r''\Delta''\varphi = \Delta''\psi \tag{26.}\]
ersetzt werden.

\NFolio{F38}{21}\Head{\SecMark{F38-s6}{§ 6. Ueber orthogonale Flächensysteme}§ 6. Ueber orthogonale Flächensysteme.}
Von den im letzten Paragraphen entwickelten Formeln mache ich eine Anwendung auf die viel behandelte Aufgabe, die Bedingung zu finden, unter der eine Flächenschaar \(\Phi(x,\penalty300  y,\penalty300  z) = \lambda\) einem orthogonalen Flächensystem angehört. (Vgl. \emph{Weingarten}, dieses Journal Bd. 83, im Folgenden mit \emph{W.} citirt.) Ich behalte die bisherigen Bezeichnungen bei, setze aber voraus, dass die Grössen \(\xi\), \(\xi'\), \(r'\), \(\ldots\) entweder als Functionen von \(x\), \(y\), \(z\) oder von \(p\), \(q\), \(\lambda\) dargestellt sind (aber nicht von \(x\), \(y\), \(z\) und \(\lambda\)). Die zwischen ihnen entwickelten Relationen sind dann Identitäten. Für die partielle Ableitung \(\frac{\partial\varphi}{\partial x}\) brauche ich auch die Zeichen \(D_x\varphi\) und \(\varphi_x\), und zur Abkürzung setze ich
\[\Delta\varphi = \sum\xi D_x\varphi. \tag{1.}\]
Schreibt man nun die Gleichung \Go{de-q-F38-4-14}{(14.)} \Go{de-F38-s4}{§ 4} in der Form
\[\xi'\Delta_x\xi + \eta'\Delta_x\eta + \zeta'\Delta_x\zeta = r'\xi',\]
so folgt daraus
\[\xi\Delta_x\xi' + \eta\Delta_x\eta' + \zeta\Delta_x\zeta' = -r'\xi'\]
und mithin nach \Go{de-q-F38-1-6}{(6.)} \Go{de-F38-s1}{§ 1}
\[\eta(\Delta_x\eta' - \Delta_y\xi') + \zeta(\Delta_x\zeta' - \Delta_z\xi') = -r'\xi'.\]
Multiplicirt man mit \(\xi''\) und summirt, so erhält man
\[\sum\pm\xi'\Delta_y\zeta' = 0. \tag{2.}\]
Setzt man hier\FA{q-F38-6-3}
\[\Delta_x\varphi = D_x\varphi - \xi\Delta\varphi, \tag{3.}\]
so findet man \(\sum\pm\xi'D_y\zeta' = -\sum\xi''\Delta\xi'\). Daher ist (vgl. \emph{Cayley}, Comptes Rendus tom. 75, p. 181)\FA{q-F38-6-4}
\[J = \sum\pm\xi'D_y\zeta' = \sum\pm\xi''D_y\zeta'' = \sum\xi'\Delta\xi'' = -\sum\xi''\Delta\xi'. \tag{4.}\]
Setzt man nun
\[m^{-2} = \Phi_x^2 + \Phi_y^2 + \Phi_z^2, \tag{5.}\]
so ist
\[-m^{-3}D_x m = \Phi_x\Phi_{xx} + \Phi_y\Phi_{xy} + \Phi_z\Phi_{xz} = \frac{1}{m}\Delta\Phi_x = \frac{1}{m}\Delta\frac{\xi}{m},\] \NFolio{F38}{22}also \(D_x m = \xi\Delta m - m\Delta\xi\) und mithin (\emph{W.} Seite 5, unten)\FA{q-F38-6-6}
\[\Delta_x m = -m\Delta\xi. \tag{6.}\]
Daher ist \(\Delta'm = \sum\xi'\Delta_x m = -m\sum\xi'\Delta\xi\). Durch Auflösung der drei Gleichungen
\[\sum\xi\Delta\xi' = \frac{1}{m}\Delta'm, \quad \sum\xi'\Delta\xi' = 0, \quad \sum\xi''\Delta\xi' = -J\]
erhält man
\[\Delta\xi' = \frac{1}{m}\Delta'(m)\xi - J\xi''. \tag{7.}\]
Da \(\Delta\varphi = \sum\xi D_x\varphi\) und \(\Delta'\varphi = \sum\xi'D_x\varphi\) ist, so ist nach \Go{de-q-F38-4-14}{(14.)} \Go{de-F38-s4}{§ 4}
\[\Delta'\Delta\varphi - \Delta\Delta'\varphi = \sum(\Delta'\xi - \Delta\xi')D_x\varphi = r'\Delta'\varphi - \frac{1}{m}\Delta'm\ldotp\Delta\varphi + J\Delta''\varphi\]
(vgl. \Go{de-q-F38-8-6}{(6.)} \Go{de-F38-s8}{§ 8}) oder
\[\frac{1}{m}\Delta'(m\Delta\varphi) - \Delta\Delta'\varphi = r'\Delta'\varphi + J\Delta''\varphi. \tag{8.}\]
Setzt man in dieser Gleichung\Fn{Nimmt man an, dass \(\Phi = \lambda\) einem orthogonalen Flächensystem angehört, so ist \(J = 0\) und \(\sum dx^2 = m^2d\lambda^2 + m_1^2d\lambda_1^2 + m_2^2d\lambda_2^2\), also \(m\Delta\varphi = \frac{\partial\varphi}{\partial\lambda}\), \(m_1\Delta'\varphi = \frac{\partial\varphi}{\partial\lambda_1}\), und folglich reducirt sich die obige Formel auf die Gleichung \(mm_1r' = \frac{\partial m_1}{\partial\lambda}\), auf welcher der erste (unvollständige) Beweis des Herrn \emph{Weingarten} beruht. Zugleich ergiebt sich aus der obigen Deduction die enge Beziehung, in welcher seine beiden Beweise zu einander stehen.} \(\varphi = \xi\), so findet man
\[\frac{1}{m}\Delta'\Delta_x m + r'\Delta\xi' + \xi'\Delta r' = -r'^2\xi' - Jr''\xi''.\]
Multiplicirt man mit \(\xi''\) und summirt, so ergiebt sich nach \Go{de-q-F38-6-4}{(4.)}
\[m(r' - r'')J = \sum\xi''\Delta'(\Delta_x m) = \sum\xi''\Delta'(D_x m),\]
weil
\[\sum\xi''\Delta'(\xi\Delta m) = \Delta m\sum\xi''r'\xi' + \Delta'\Delta m\sum\xi''\xi = 0\]
ist. Der erhaltene Ausdruck ist nach \Go{de-q-F38-5-20}{(20.)} \Go{de-F38-s5}{§ 5} gleich
\[\xi'\xi''D_xD_x m + (\xi'\eta'' + \xi''\eta')D_xD_y m + \cdots = \frac{k}{r' - r''}\mathsf{\Lambda}(m),\]
und folglich findet man die Relation\FA{q-F38-6-9}
\[m(r' - r'')^2J = k\mathsf{\Lambda}(m). \tag{9.}\]

Mit Hülfe der im vorigen Paragraphen abgeleiteten Formeln lässt sich \NFolio{F38}{23}\(\mathsf{\Lambda}(m)\) in den verschiedensten Formen darstellen. Bezeichnet man die Elemente des Quadrates der Matrix\FA{q-F38-6-10}
\[\begin{bmatrix} \xi_x & \xi_y & \xi_z \\ \eta_x & \eta_y & \eta_z \\ \zeta_x & \zeta_y & \zeta_z \end{bmatrix} \tag{10.}\]
mit \(N_{\varkappa\lambda}\), so ist z. B.\FA{q-F38-6-11}
\[N_{23} = D_x\eta D_z\xi + D_y\eta D_z\eta + D_z\eta D_z\zeta = D_z\Delta\eta - \Delta D_z\eta. \tag{11.}\]
Nach \Go{de-q-F38-6-3}{(3.)} ist aber
\[\Delta_z\Delta\varphi - \Delta\Delta_z\varphi = D_z\Delta\varphi - \zeta\Delta^2\varphi - \Delta(D_z\varphi - \zeta\Delta\varphi) = D_z\Delta\varphi - \Delta D_z\varphi + \Delta\zeta\ldotp\Delta\varphi,\]
also nach \Go{de-q-F38-6-6}{(6.)}
\[\frac{1}{m}\Delta_z(m\Delta\varphi) - \Delta\Delta_z\varphi = D_z\Delta\varphi - \Delta D_z\varphi.\]
Daher ist
\[mN_{23} = \Delta_z(m\Delta\eta) - m\Delta\Delta_z\eta = -\Delta_z\Delta_y m - m\Delta\Delta_z\eta.\]
Setzt man also\FA{q-F38-6-12}
\[X = N_{23} - N_{32} = \eta_x\xi_z + \eta_y\eta_z + \eta_z\zeta_z - \zeta_x\xi_y - \zeta_y\eta_y - \zeta_z\zeta_y, \tag{12.}\]
so ist nach \Go{de-q-F38-4-24}{(24.)} \Go{de-F38-s4}{§ 4}\FA{q-F38-6-13}
\[mX = \Delta_y\Delta_z m - \Delta_z\Delta_y m = \eta\mathsf{A}(\zeta, m) - \zeta\mathsf{A}(\eta, m) \tag{13.}\]
also
\[\sum\xi X = 0. \tag{14.}\]
Nach \Go{de-q-F38-5-10}{(10.)} \Go{de-F38-s5}{§ 5} ist mithin
\[k\mathsf{\Lambda}(m) = \sum\Delta_x(mX). \tag{15.}\]
Dieser Ausdruck ist gleich \(m\sum\Delta_x X + \sum X\Delta_x m = m\sum D_x X - m\sum(\xi\Delta X + X\Delta\xi)\), und mithin ergiebt sich die Gleichung\FA{q-F38-6-16}
\[k\mathsf{\Lambda}(m) = m\sum\frac{\partial X}{\partial x}, \tag{16.}\]
welche wohl die einfachste Darstellung der betrachteten Grösse enthält. Aus \Go{de-q-F38-6-11}{(11.)} folgt
\[\sum D_x X = \sum\pm D_xD_z\Delta\eta - \sum\pm D_x\Delta D_z\eta.\]
Das erste Aggregat verschwindet, weil \(D_xD_z\varphi = D_zD_x\varphi\) ist, und mithin ist
\[k\mathsf{\Lambda}(m) = m\sum\pm D_x\Delta D_y\zeta \tag{17.}\]
oder \(k\mathsf{\Lambda}(m) = m\sum\pm(D_x\Delta - \Delta D_x)D_y\zeta\). Setzt man also
\[\mathsf{\Xi} = \frac{\partial\eta}{\partial z} - \frac{\partial\zeta}{\partial y}, \tag{18.}\] \NFolio{F38}{24}so ist (\emph{W.} Seite 9, unten)
\[\left\{\begin{gathered} -\frac{k}{m}\mathsf{\Lambda}(m) = \sum(D_x\Delta - \Delta D_x)\mathsf{\Xi} \\ = \xi_x\mathsf{\Xi}_x + \eta_x\mathsf{\Xi}_y + \zeta_x\mathsf{\Xi}_z + \xi_y\mathsf{H}_x + \eta_y\mathsf{H}_y + \zeta_y\mathsf{H}_z + \xi_z\mathsf{Z}_x + \eta_z\mathsf{Z}_y + \zeta_z\mathsf{Z}_z. \end{gathered}\right. \tag{19.}\]

Aus der Gleichung \(\Delta_y\zeta = \Delta_z\eta\) folgt
\[\mathsf{\Xi} = D_z\eta - D_y\zeta = \zeta\Delta\eta - \eta\Delta\zeta = \frac{1}{m}(\eta\Delta_z m - \zeta\Delta_y m) = \frac{1}{m}[m, x] \tag{20.}\]
und daher nach \Go{de-q-F38-5-11}{(11.)} \Go{de-F38-s5}{§ 5}
\[\mathsf{\Lambda}(m) = \sum\Delta_\xi(m\mathsf{\Xi}). \tag{21.}\]
Setzt man zur Abkürzung\FA{q-F38-6-22}
\[\Delta'm = r_1m, \quad \Delta''m = r_2m, \quad R^2 = r_1^2 + r_2^2, \tag{22.}\]
so ist \(R\) die Krümmung der durch den Punkt \(x\), \(y\), \(z\) gehenden orthogonalen Trajectorie der betrachteten Flächenschaar in diesem Punkte, und für diese Curve sind daselbst die Richtungscosinus der
\[\begin{array}{llll} \text{Tangente:} & \xi, & \eta, & \zeta, \\ \text{Hauptnormale:} & \frac{\Delta\xi}{R}, & \frac{\Delta\eta}{R}, & \frac{\Delta\zeta}{R}, \\ \text{Binormale:} & \frac{\mathsf{\Xi}}{R}, & \frac{\mathsf{H}}{R}, & \frac{\mathsf{Z}}{R}, \end{array}\]
und wenn durch die Gleichung
\[|\xi, \quad \Delta\xi, \quad \Delta^2\xi| = R^2T \tag{23.}\]
die Torsion \(T\) jener Trajectorie im Punkte \(x\), \(y\), \(z\) definirt wird, so ist
\[J = \Delta\operatorname{arctg}\left(\frac{r_2}{r_1}\right) - T. \tag{24.}\]
Nach der Definition \Go{de-q-F38-6-12}{(12.)} ist \(X = \mathsf{\Xi}(\eta_y + \zeta_z) - \mathsf{H}\eta_x - \mathsf{Z}\zeta_x\), also weil \(\sum\xi_x = h\) ist,
\[\left\{\begin{aligned} \frac{1}{m}[m, \xi] &= h\mathsf{\Xi} - X = \mathsf{\Xi}D_x\xi + \mathsf{H}D_x\eta + \mathsf{Z}D_x\zeta \\ &= \mathsf{\Xi}D_x\xi + \mathsf{H}D_y\xi + \mathsf{Z}D_z\xi = \mathsf{\Xi}\Delta_x\xi + \mathsf{H}\Delta_y\xi + \mathsf{Z}\Delta_z\xi \\ &= [\zeta_y] - [\eta_z], \end{aligned}\right. \tag{25.}\]
wo \([\zeta_y]\) die dem Elemente \(\zeta_y\) in der Matrix \Go{de-q-F38-6-10}{(10.)} entsprechende Unterdeterminante ist. Aus den identischen Gleichungen
\[r'[\varphi, x] - [\varphi, \xi] = (r' - r'')\xi''\Delta'\varphi, \quad r''[\varphi, x] - [\varphi, \xi] = (r' - r'')\xi'\Delta''\varphi\] \NFolio{F38}{25}ergeben sich daher die bemerkenswerthen Relationen\Fn{Herr \emph{Cayley} sagt l. c. pag. 183: A moins de se servir de quantités arbitraires il n'y a pas d'expression symétrique pour les valeurs de \(\xi' : \eta' : \zeta'\) et \(\xi'' : \eta'' : \zeta''\). Diese Bemerkung ist zwar zutreffend, wenn es sich um die Auflösung eines beliebigen Systems dreier Gleichungen von der Form \(\xi_x\xi' + \xi_y\eta' + \xi_z\zeta' = r'\xi'\), \(\ldots\) handelt. In symmetrischer Weise lassen sich dann nur die Producte \(\xi'^2\), \(\xi'\eta'\), \(\ldots\) darstellen, von denen deshalb auch Herr \emph{Weingarten} (\emph{W.} Seite 6) Gebrauch macht. Die Coefficienten des vorliegenden Gleichungssystems bieten aber die besondere Eigenthümlichkeit dar, dass die durch die drei Gleichungen \(\xi_x\xi + \eta_x\eta + \zeta_x\zeta = 0\), \(\ldots\) definirten Grössen \(\xi\), \(\eta\), \(\zeta\) auch die Gleichung \(\xi(\eta_z - \zeta_y) + \eta(\zeta_x - \xi_z) + \zeta(\xi_y - \eta_x) = 0\) befriedigen, und durch diesen Umstand wird die obige vollkommen symmetrische Darstellung der Werthe von \(\xi' : \eta' : \zeta'\) ermöglicht.}
\[X - r'\mathsf{\Xi} = r_2(r' - r'')\xi', \quad X - r''\mathsf{\Xi} = r_1(r' - r'')\xi''. \tag{26.}\]

Mit Hülfe der Formeln, die ich in \Go{de-F38-s8}{§ 8} entwickeln werde, lässt sich der Ausdruck \(\mathsf{\Lambda}(m)\) noch weiter umformen. Bezeichnet man die geodätischen Krümmungen der Krümmungslinien mit
\[l' = r'_2, \quad l'' = r''_1,\]
so ist nach \Go{de-q-F38-8-5}{(5.)} \Go{de-F38-s8}{§ 8}
\[\frac{k}{r' - r''}\mathsf{\Lambda}(m) = \Delta'\Delta''m - r'_2\Delta'm = \Delta''\Delta'm - r''_1\Delta''m\]
und mithin (vgl. \emph{Lamé}, a. a. O. p. 80) nach \Go{de-q-F38-6-22}{(22.)}
\[\frac{k}{m(r' - r'')}\mathsf{\Lambda}(m) = \Delta'r_2 - r_1(r'_2 - r_2) = \Delta''r_1 - r_2(r''_1 - r_1). \tag{27.}\]

Damit die Flächenschaar \(\Phi = \lambda\) einem orthogonalen Flächensystem angehöre, ist nach den Relationen \Go{de-q-F38-6-4}{(4.)} und \Go{de-q-F38-6-9}{(9.)} die Bedingung \(\mathsf{\Lambda}(m) = 0\), welche wir oben in den verschiedensten Formen dargestellt haben, nothwendig und hinreichend (\emph{W.} S. 11, IV). Diese aber ist nach \Go{de-q-F38-5-22}{(22.)} \Go{de-F38-s5}{§ 5} damit identisch, dass der Ausdruck (\emph{W.} S. 4)
\[\sum\frac{\partial m}{\partial x}d\xi = \sum\mathsf{A}(\xi, m)dx = d\Psi(x, y, z) \tag{28.}\]
ein vollständiges Differential auf der Fläche \(\Phi = \lambda\) ist. Demnach ist \(\Delta_x\Psi = \mathsf{A}(\xi, m)\), also nach \Go{de-q-F38-6-13}{(13.)} \(mX = \eta\Delta_z\Psi - \zeta\Delta_y\Psi\) oder
\[X = \frac{\partial\Phi}{\partial y}\frac{\partial\Psi}{\partial z} - \frac{\partial\Phi}{\partial z}\frac{\partial\Psi}{\partial y} \tag{29.}\]
in Uebereinstimmung mit der Gleichung \Go{de-q-F38-6-16}{(16.)}.

\Head{\SecMark{F38-s7}{§ 7. Ueber das Krümmungsmass und die geodätische Krümmung}§ 7. Ueber das Krümmungsmass und die geodätische Krümmung.}
Der Differentialparameter zweiter Ordnung \(\mathsf{A}(\varphi)\) steht zu dem Krümmungsmasse \(k\) in einer eigenthümlichen Beziehung, die von Herrn \NFolio{F38}{26}\emph{Beltrami} entdeckt ist, und die ich hier in einer etwas verallgemeinerten Form darlegen will. Um zunächst die \emph{Gauss}sche Darstellung der Grösse \(k\) in einer möglichst übersichtlichen und brauchbaren Gestalt zu erhalten, benutze ich die Methode \emph{Joachimsthal}s mit einer geringen Modification. Seien \(\xi_1\), \(\eta_1\), \(\zeta_1\) und \(\xi_2\), \(\eta_2\), \(\zeta_2\) irgend sechs Functionen von \(p\) und \(q\), welche den drei Gleichungen\FA{q-F38-7-1}
\[\eta_1\zeta_2 - \eta_2\zeta_1 = \xi, \quad \zeta_1\xi_2 - \zeta_2\xi_1 = \eta, \quad \xi_1\eta_2 - \xi_2\eta_1 = \zeta \tag{1.}\]
genügen. Setzt man dann
\[\sum\xi_1^2 = \alpha, \quad \sum\xi_1\xi_2 = \beta, \quad \sum\xi_2^2 = \gamma, \tag{2.}\]
so ist\FA{q-F38-7-3}
\[\sum\xi\xi_1 = 0, \quad \sum\xi\xi_2 = 0, \quad \alpha\gamma - \beta^2 = 1. \tag{3.}\]
Umgekehrt folgen aus den Gleichungen \Go{de-q-F38-7-3}{(3.)} die Gleichungen \Go{de-q-F38-7-1}{(1.)}, aber nur bis auf ein gemeinsames Vorzeichen genau, und man kann aus irgend zwei von einander unabhängigen Lösungen der Gleichung \(\sum\xi X = 0\) durch Hinzufügung passender Factoren sechs Functionen herstellen, welche die Gleichungen \Go{de-q-F38-7-1}{(1.)} befriedigen. Nun ist nach \Go{de-q-F38-3-6}{(6.)} \Go{de-F38-s3}{§ 3}
\[k = \sum\xi[\eta, \zeta] = \sum(\eta_1\zeta_2 - \eta_2\zeta_1)[\eta, \zeta],\]
also nach dem Multiplicationstheorem für Determinanten
\[\begin{aligned} \sqrt{a}k &= \left(\sum\xi_1\frac{\partial\xi}{\partial p}\right)\left(\sum\xi_2\frac{\partial\xi}{\partial q}\right) - \left(\sum\xi_2\frac{\partial\xi}{\partial p}\right)\left(\sum\xi_1\frac{\partial\xi}{\partial q}\right) \\ &= \left(\sum\xi\frac{\partial\xi_1}{\partial p}\right)\left(\sum\xi\frac{\partial\xi_2}{\partial q}\right) - \left(\sum\xi\frac{\partial\xi_2}{\partial p}\right)\left(\sum\xi\frac{\partial\xi_1}{\partial q}\right) \end{aligned}\]
und folglich nach \Go{de-q-F38-7-1}{(1.)}
\[\begin{aligned} 4\sqrt{a}k = {}&
. \end{aligned}\]
Setzt man
\[\sum\xi_1d\xi_2 - \xi_2d\xi_1 = Qdp - Pdq,\]
so ist
\[2\sum\xi_1d\xi_2 = d\beta + Qdp - Pdq, \quad 2\sum\xi_2d\xi_1 = d\beta - Qdp + Pdq.\] \NFolio{F38}{27}Führt man nun in der für \(k\) abgeleiteten Formel die Multiplication der Determinanten aus und sondert in jeder der beiden so erhaltenen Determinanten das erste Element ab, so findet man
\[\begin{aligned} 4\sqrt{a}k = {}&4\sum\left(\frac{\partial\xi_1}{\partial p}\frac{\partial\xi_2}{\partial q} - \frac{\partial\xi_1}{\partial q}\frac{\partial\xi_2}{\partial p}\right) \\ &+ %
. \end{aligned}\]
In der Differenz der beiden Determinanten heben sich die mit \(PQ\) multiplicirten Glieder. Ferner hat \(P\) den Factor
\[\alpha\frac{\partial\gamma}{\partial p} + \gamma\frac{\partial\alpha}{\partial p} - 2\beta\frac{\partial\beta}{\partial p} = \frac{\partial(\alpha\gamma - \beta^2)}{\partial p} = 0\]
und ebenso \(Q\). Die Summe der übrigen Glieder kann man mit Hülfe der Identität
\[%
\]
umformen und erhält so die Relation
\[k = \sum[\xi_1, \xi_2] - \frac{1}{4\sqrt{a}}%
. \tag{4.}\]
In den \Go{de-F38-s1}{§§ 1} und \Go{de-F38-s2}{2} haben wir viele verschiedene Lösungen der Gleichung \(\sum\xi X = 0\) betrachtet. Z. B. kann man den Bedingungen \Go{de-q-F38-7-1}{(1.)} genügen, indem man
\[\xi_1 = \frac{\partial x}{\partial p}, \quad \xi_2 = \frac{\sqrt{a}}{a_{11}}\Delta_x q\]
setzt oder
\[\xi_1 = \frac{\sqrt{a}}{a_{22}}\Delta_x p, \quad \xi_2 = \frac{\partial x}{\partial q}\]
und erhält so besonders einfache Darstellungen von \(k\) (Vgl. \emph{Brioschi}, Annali di Mat. Ser. II, Tom. I, pag. 5, \Go{de-q-F38-7-8}{(8.)}).

\NFolio{F38}{28}Setzt man
\[\xi_1 = \frac{1}{\sqrt[4]{a}}\frac{\partial x}{\partial p}, \quad \xi_2 = \frac{1}{\sqrt[4]{a}}\frac{\partial x}{\partial q},\]
so ist
\[\begin{aligned} -2\sqrt{a}[\xi_1, \xi_2] &= \frac{\partial}{\partial p}\left(\xi_2\frac{\partial\xi_1}{\partial q} - \xi_1\frac{\partial\xi_2}{\partial q}\right) - \frac{\partial}{\partial q}\left(\xi_2\frac{\partial\xi_1}{\partial p} - \xi_1\frac{\partial\xi_2}{\partial p}\right) \\ &= \frac{\partial}{\partial p}\frac{1}{\sqrt{a}}\left(\frac{\partial x}{\partial q}\frac{\partial^2x}{\partial p\partial q} - \frac{\partial x}{\partial p}\frac{\partial^2x}{\partial q^2}\right) + \frac{\partial}{\partial q}\frac{1}{\sqrt{a}}\left(\frac{\partial x}{\partial p}\frac{\partial^2x}{\partial p\partial q} - \frac{\partial x}{\partial q}\frac{\partial^2x}{\partial p^2}\right). \end{aligned}\]

Bezeichnet man das Krümmungsmass \(k\) der quadratischen Form \(A\) mit \(K(A)\), so erhält man demnach (vgl. \emph{Weingarten}, Festschrift, Seite 9)\FA{q-F38-7-5}
\[\left\{\begin{aligned} -2K(A) = {}&\frac{1}{\sqrt{a}}\left(\frac{\partial}{\partial p}\frac{1}{\sqrt{a}}\left(\frac{\partial a_{22}}{\partial p} - \frac{\partial a_{21}}{\partial q}\right) + \frac{\partial}{\partial q}\frac{1}{\sqrt{a}}\left(-\frac{\partial a_{12}}{\partial p} + \frac{\partial a_{11}}{\partial q}\right)\right) \\ &+ \frac{1}{2a^2}\begin{vmatrix} a_{11} & a_{12} & a_{22} \\ \frac{\partial a_{11}}{\partial p} & \frac{\partial a_{12}}{\partial p} & \frac{\partial a_{22}}{\partial p} \\ \frac{\partial a_{11}}{\partial q} & \frac{\partial a_{12}}{\partial q} & \frac{\partial a_{22}}{\partial q} \end{vmatrix}. \end{aligned}\right. \tag{5.}\]
Multiplicirt man jetzt die quadratische Form \(A\) mit einer beliebigen Function \(\varphi\) von \(p\) und \(q\), so kann man aus dieser Darstellung leicht die Invariante \(K(\varphi A)\) der Form
\[\varphi A = a_{11}\varphi dp^2 + 2a_{12}\varphi dpdq + a_{22}\varphi dq^2\]
ableiten. Nennt man den ersten Theil des Ausdrucks \Go{de-q-F38-7-5}{(5.)} \(G\) und die im zweiten auftretende Determinante\Fn{Mit der Formel von \emph{Gauss} (Disqu. § 11, pag. 236) hängt der Ausdruck \[-2k = G + \frac{1}{2a^2}H\] in folgender Art zusammen. Setzt man \[p_{11} = \sum\frac{\partial^2x}{\partial p^2}\frac{\partial x}{\partial p}, \quad q_{11} = \sum\frac{\partial^2x}{\partial p^2}\frac{\partial x}{\partial q}, \quad p_{12} = \sum\frac{\partial^2x}{\partial p\partial q}\frac{\partial x}{\partial p}, \ldots,\] so lautet dieselbe \[-2k = G' + \frac{2}{a^2}H',\] wo \[aG' = \frac{\partial^2a_{22}}{\partial p^2} - 2\frac{\partial^2a_{21}}{\partial p\partial q} + \frac{\partial^2a_{11}}{\partial q^2},\] \[H' = a_{11}(q_{11}q_{22} - {q_{12}}^2) - a_{12}(q_{11}p_{22} + q_{22}p_{11} - 2q_{12}p_{12}) + a_{22}(p_{11}p_{22} - {p_{12}}^2).\] Es ist nun \[\begin{vmatrix} a_{11} & a_{12} & a_{22} \\ p_{11} & p_{12} & p_{22} \\ q_{11} & q_{12} & q_{22} \end{vmatrix} = \frac{1}{2}H - H' = \frac{1}{2}a^2(G' - G) + \frac{1}{4}H.\]} \(H\), so geht, falls man \(A\) durch \(\varphi A\) ersetzt, \(H\) in \(\varphi^3H\) und \(\sqrt{a}G\) in \(\sqrt{a}G + \sqrt{a}\mathsf{A}(\log\varphi)\) über. Daher ergiebt sich die merkwürdige Relation\FA{q-F38-7-6}
\[K(A) - \varphi K(\varphi A) = \frac{1}{2}\mathsf{A}(\log\varphi). \tag{6.}\] \NFolio{F38}{29}Durch analoge Processe pflegt man in der gewöhnlichen Invariantentheorie Contravarianten aus Invarianten abzuleiten. Setzt man z. B. \(\varphi = \frac{1}{\sqrt{a}}\), so erhält man die Formel
\[\left\{\begin{aligned} -\sqrt{a}(4K(A) + \mathsf{A}(\log a)) = {}&2\left(\frac{\partial^2\frac{a_{22}}{\sqrt{a}}}{\partial p^2} - 2\frac{\partial^2\frac{a_{12}}{\sqrt{a}}}{\partial p\partial q} + \frac{\partial^2\frac{a_{11}}{\sqrt{a}}}{\partial q^2}\right) \\ &+ \begin{vmatrix} \frac{a_{11}}{\sqrt{a}} & \frac{a_{12}}{\sqrt{a}} & \frac{a_{22}}{\sqrt{a}} \\ \frac{\partial}{\partial p}\frac{a_{11}}{\sqrt{a}} & \frac{\partial}{\partial p}\frac{a_{12}}{\sqrt{a}} & \frac{\partial}{\partial p}\frac{a_{22}}{\sqrt{a}} \\ \frac{\partial}{\partial q}\frac{a_{11}}{\sqrt{a}} & \frac{\partial}{\partial q}\frac{a_{12}}{\sqrt{a}} & \frac{\partial}{\partial q}\frac{a_{22}}{\sqrt{a}} \end{vmatrix}, \end{aligned}\right. \tag{7.}\]
und demnach besagt die Gleichung \Go{de-q-F38-7-6}{(6.)}, dass \(\sqrt{a}(4K(A) + \mathsf{A}\log(a))\)\Sic{f348} ungeändert bleibt, wenn \(A\) durch \(\varphi A\) ersetzt wird.

Die Formel \Go{de-q-F38-7-6}{(6.)} ist für die Theorie der conformen Abbildung einer Fläche auf einer anderen von Wichtigkeit. Bildet man z. B. die gegebene Fläche auf einer Ebene (oder einer Fläche vom Krümmungsmass Null) conform ab, und besteht zwischen dem Linienelemente \(ds\) der ursprünglichen Fläche und dem entsprechenden der Abbildung \(d\sigma\) die Beziehung \(d\sigma = \mu ds\), so ist das Krümmungsmass \(K(\mu^2A) = 0\) und mithin nach \Go{de-q-F38-7-6}{(6.)}\FA{q-F38-7-8}
\[K(A) = \mathsf{A}(\log\mu). \tag{8.}\]
Dies ist die von Herrn \emph{Beltrami} angegebene Beziehung. Aus derselben kann auch umgekehrt die allgemeine Relation \Go{de-q-F38-7-6}{(6.)} erhalten werden. Denn da \(\left(\frac{\mu}{\sqrt{\varphi}}\right)^2\varphi ds^2\) das Quadrat des Linienelementes einer Fläche verschwindenden Krümmungsmasses ist, so ist nach \Go{de-q-F38-7-8}{(8.)}
\[K(\varphi A) = \mathsf{A}\left(\log\frac{\mu}{\sqrt{\varphi}}\right) = \mathsf{A}(\log\mu) - \frac{1}{2}\mathsf{A}(\log\varphi) = K(A) - \frac{1}{2}\mathsf{A}(\log\varphi).\text{\Sic{f349}}\]

\NFolio{F38}{30}In ähnlicher Weise erhält man durch Abbildung der gegebenen Fläche auf einer anderen von constantem Krümmungsmasse \(\varkappa\), deren Linienelement \(d\sigma = \lambda ds\) ist, die Relation
\[K(A) = \varkappa\lambda^2 + \mathsf{A}(\log\lambda). \tag{9.}\]

Genügt endlich, um noch einen dritten speciellen Fall zu erwähnen, bei einer conformen Abbildung das Vergrösserungsverhältniss \(\lambda = \frac{d\sigma}{ds}\) der partiellen Differentialgleichung \(\mathsf{A}(\log\lambda) = 0\), was bei der conformen Abbildung einer ebenen Fläche auf einer anderen stets der Fall ist, so ist \(K(A) = \lambda^2K(\lambda^2A)\), und mithin haben entsprechende Theile beider Flächen dieselbe totale Krümmung.

Aus der Gleichung \Go{de-q-F38-7-8}{(8.)} kann man, wie Herr \emph{Beltrami} gezeigt hat, einen besonders einfachen Ausdruck für \(k\) herleiten. Ist nämlich
\[A = a_{11}dp^2 + 2a_{12}dpdq + a_{22}dq^2 = (Qdp - Pdq)(Q'dp - P'dq),\]
und ist \(M\) ein integrirender Factor des Ausdrucks \(Qdp - Pdq\) und \(M'\) ein solcher für \(Q'dp - P'dq\), so ist \(MM'A = dudv\), und mithin kann man in \Go{de-q-F38-7-8}{(8.)} \(\mu^2 = MM'\) wählen. Setzt man nun
\[\sqrt{a}R = \frac{\partial P}{\partial p} + \frac{\partial Q}{\partial q}, \quad \sqrt{a}R' = \frac{\partial P'}{\partial p} + \frac{\partial Q'}{\partial q}, \tag{10.}\]
so ist, weil \(M(Qdp - Pdq)\) ein vollständiges Differential ist,
\[P\frac{\partial\log M}{\partial p} + Q\frac{\partial\log M}{\partial q} = -\sqrt{a}R, \quad P'\frac{\partial\log M'}{\partial p} + Q'\frac{\partial\log M'}{\partial q} = -\sqrt{a}R'.\]
Nun ist aber nach \Go{de-q-F38-1-27}{(27.)} \Go{de-F38-s1}{§ 1}
\[\begin{aligned} (PQ' - P'Q)\mathsf{A}(\varphi) = {}&\frac{\partial}{\partial p}\left(\frac{PP'\frac{\partial\varphi}{\partial p} + \frac{1}{2}(PQ' + P'Q)\frac{\partial\varphi}{\partial q}}{PQ' - P'Q} - \frac{1}{2}\frac{\partial\varphi}{\partial q}\right) \\ &+ \frac{\partial}{\partial q}\left(\frac{\frac{1}{2}(PQ' + P'Q)\frac{\partial\varphi}{\partial p} + QQ'\frac{\partial\varphi}{\partial q}}{PQ' - P'Q} + \frac{1}{2}\frac{\partial\varphi}{\partial p}\right), \end{aligned}\]
und mithin ergiebt sich die Gleichung
\[\sqrt{a}\mathsf{A}(\varphi) = \frac{\partial}{\partial p}\frac{P'}{\sqrt{a}}\left(P\frac{\partial\varphi}{\partial p} + Q\frac{\partial\varphi}{\partial q}\right) + \frac{\partial}{\partial q}\frac{Q'}{\sqrt{a}}\left(P\frac{\partial\varphi}{\partial p} + Q\frac{\partial\varphi}{\partial q}\right), \tag{11.}\]
in welcher man auch \(P\), \(Q\) mit \(P'\), \(Q'\) vertauschen kann. Daher ist
\[-\sqrt{a}\mathsf{A}(\log M) = \frac{\partial(P'R)}{\partial p} + \frac{\partial(Q'R)}{\partial q}, \quad -\sqrt{a}\mathsf{A}(\log M') = \frac{\partial(PR')}{\partial p} + \frac{\partial(QR')}{\partial q}\] \NFolio{F38}{31}und folglich nach \Go{de-q-F38-7-8}{(8.)}
\[-2\sqrt{a}k = \frac{\partial(PR' + P'R)}{\partial p} + \frac{\partial(QR' + Q'R)}{\partial q} \tag{12.}\]
oder
\[-2k = 2RR' + \frac{1}{\sqrt{a}}\left(P\frac{\partial R'}{\partial p} + Q\frac{\partial R'}{\partial q}\right) + \frac{1}{\sqrt{a}}\left(P'\frac{\partial R}{\partial p} + Q'\frac{\partial R}{\partial q}\right). \tag{13.}\]
Die einzelnen Theile dieses Ausdrucks sind, falls man \(\sqrt{a} = PQ' - P'Q\) setzt, simultane absolute Invarianten der beiden linearen Differentialausdrücke \(Qdp - Pdq\) und \(Q'dp - P'dq\), und erscheinen in einer Verbindung, welche ungeändert bleibt, wenn man den einen der beiden Ausdrücke mit \(\lambda\) multiplicirt, den andern durch \(\lambda\) dividirt.

Die Gleichung \Go{de-q-F38-7-6}{(6.)} ist ein specieller Fall der folgenden allgemeinen Formel. Seien \(\alpha\), \(\beta\), \(\gamma\) drei Functionen von \(p\) und \(q\) und sei zur Abkürzung gesetzt
\[\omega = \alpha^2 + h\alpha\beta + k\beta^2 + (h^2 - 2k)\alpha\gamma + hk\beta\gamma + k^2\gamma^2, \quad \omega' = 2\alpha + h\beta + 2k\gamma \tag{14.}\]
und
\[(h^2 - 4k)\Theta(\varphi) = k\mathsf{B}(h, \varphi) - \mathsf{A}(k, \varphi). \tag{15.}\]
Dann ist
\[\left\{\begin{aligned} &-2\omega K(\alpha A + \beta B + \gamma C) = -k\omega' - \sqrt{\omega}\Theta\left(\frac{\omega'}{\sqrt{\omega}}\right) \\ &+ \mathsf{A}(\alpha) + k\mathsf{B}(\beta) + k^2\mathsf{\Gamma}(\gamma) - \frac{1}{2\omega}\mathsf{A}(\alpha, \omega) - \frac{k^2}{2\omega}\mathsf{B}\left(\beta, \frac{\omega}{k}\right) - \frac{k^4}{2\omega}\mathsf{\Gamma}\left(\gamma, \frac{\omega}{k^2}\right), \end{aligned}\right. \tag{16.}\]
also z. B.
\[-2K(B) = h + \frac{1}{\sqrt{k}}\Theta\left(\frac{h}{\sqrt{k}}\right).\text{\Sic{f350}} \tag{17.}\]
Ersetzt man \(\alpha\), \(\beta\), \(\gamma\) durch \(\alpha + \lambda k\), \(\beta - \lambda h\), \(\gamma + \lambda\), so bleibt die Form \(\alpha A + \beta B + \gamma C\) und ihre Determinante \(a\omega\) ungeändert, und es ergiebt sich die merkwürdige Relation
\[\mathsf{A}(k) - k\mathsf{B}(h) + \Theta(h^2 - 4k) - \frac{1}{2}\mathsf{B}(h, k) + k(h^2 - 4k) = 0. \tag{18.}\]
Die hier auftretende Form \(\Theta(\varphi)\) lässt sich auf viele verschiedene Arten darstellen. Sind \(A\) und \(B\) zwei beliebige quadratische Differentialausdrücke, \(a\) und \(b\) ihre Determinanten und \(g = a_{11}b_{22} + a_{22}b_{11} - 2a_{12}b_{12}\) ihre simultane Invariante, so wird, wie Herr \emph{Weingarten} (Festschrift, Seite 19) gezeigt hat, durch die Gleichung\NFolio{F38}{32}\FA{q-F38-7-19}
\[\left\{\begin{aligned} 2a^2\mathsf{B}_{\mathsf{A}}(\varphi) = {}&2a\left[\left(\frac{\partial b_{22}}{\partial p} - \frac{\partial b_{21}}{\partial q}\right)\frac{\partial\varphi}{\partial p} + \left(-\frac{\partial b_{12}}{\partial p} + \frac{\partial b_{11}}{\partial q}\right)\frac{\partial\varphi}{\partial q}\right] \\ &- g\left[\left(\frac{\partial a_{22}}{\partial p} - \frac{\partial a_{21}}{\partial q}\right)\frac{\partial\varphi}{\partial p} + \left(-\frac{\partial a_{12}}{\partial p} + \frac{\partial a_{11}}{\partial q}\right)\frac{\partial\varphi}{\partial q}\right] \\ &- \begin{vmatrix} \frac{\partial(a_{11}, \varphi)}{\partial(p, q)} & \frac{\partial(a_{12}, \varphi)}{\partial(p, q)} & \frac{\partial(a_{22}, \varphi)}{\partial(p, q)} \\ a_{11} & a_{12} & a_{22} \\ b_{11} & b_{12} & b_{22} \end{vmatrix} \end{aligned}\right. \tag{19.}\]
eine lineare simultane zugehörige Form von \(A\) und \(B\) definirt.

Für die hier betrachteten Differentialausdrücke ist nun
\[\left\{\begin{gathered} \mathsf{B}_{\mathsf{A}}(\varphi) = 0, \quad \mathsf{B}_{\mathsf{\Gamma}}(\varphi) = 0, \\ (h^2 - 4k)\Theta(\varphi) = \mathsf{\Gamma}_{\mathsf{A}}(\varphi) = 2k\mathsf{\Gamma}_{\mathsf{B}}(\varphi) = 2k^2\mathsf{A}_{\mathsf{B}}(\varphi) = k^3\mathsf{A}_{\mathsf{\Gamma}}(\varphi). \end{gathered}\right. \tag{20.}\]

Ersetzt man in der zugehörigen Form \Go{de-q-F38-7-19}{(19.)} \(b_{11}\), \(b_{12}\), \(b_{22}\) durch \(\left(\frac{\partial\psi}{\partial p}\right)^2\), \(\frac{\partial\psi}{\partial p}\frac{\partial\psi}{\partial q}\), \(\left(\frac{\partial\psi}{\partial q}\right)^2\), so wird \(\mathsf{B}_{\mathsf{A}}(\psi) : \mathsf{A}(\psi, \psi)^{\frac{3}{2}}\) gleich der geodätischen Krümmung \(l\) der Curve \(\psi(p, q) = 0\) auf der Fläche \(\Phi = 0\). Ich definire \(l\) durch die Gleichung\FA{q-F38-7-21}
\[lds^3 = |\xi, \quad dx, \quad d^2x| \tag{21.}\]
oder
\[l = \left|\xi, \quad \frac{dx}{ds}, \quad \frac{d\frac{dx}{ds}}{ds}\right|,\]
also wenn man \(\frac{dx}{ds} = X'\) setzt,
\[l = |\xi, \quad X', \quad X'\Delta_xX' + Y'\Delta_yX' + Z'\Delta_zX'|.\]
Ich nehme an, dass ein \emph{System} von Curven \(\psi(p, q) = \lambda\) gegeben ist, und bezeichne mit \(X\), \(Y\), \(Z\) die Richtungscosinus der Tangente der Fläche, welche zu der durch den Punkt \(p\), \(q\) gehenden Curve des Systems normal ist, setze also \(X = Y'\zeta - Z'\eta\), \(\ldots\). Dann ist
\[l = -X'(X\Delta_xX' + Y\Delta_xY' + Z\Delta_xZ') - \cdots = X'(X'\Delta_xX + Y'\Delta_xY + Z'\Delta_xZ) + \cdots,\]
also weil \(X'^2 + X^2 + \xi^2 = 1\), \(X'Y' + XY + \xi\eta = 0\), \(\ldots\) ist,
\[l = \sum\Delta_xX - X(X\Delta_xX + Y\Delta_xY + Z\Delta_xZ) - \cdots - \xi(\xi\Delta_xX + \eta\Delta_yX + \zeta\Delta_zX) - \cdots,\]
und mithin, weil \(X^2 + Y^2 + Z^2 = 1\) ist,
\[l = \sum\Delta_xX. \tag{22.}\] \NFolio{F38}{33}Indem man die Determinante
\[\begin{vmatrix} \Delta_xX - r & \Delta_yX & \Delta_zX \\ \Delta_xY & \Delta_yY - r & \Delta_zY \\ \Delta_xZ & \Delta_yZ & \Delta_zZ - r \end{vmatrix} = -r^2(r - l) \tag{23.}\]
zwei Mal mit \(|\xi,\penalty300  X,\penalty300  X'|\) multiplicirt, erkennt man, dass sie ausser für \(r = l\) nur noch für \(r = 0\) verschwindet.

Um nun die oben aufgestellte Behauptung über den Zusammenhang von \(l\) mit der zugehörigen Form \(\mathsf{B}_{\mathsf{A}}(\varphi)\) zu beweisen, zerlege ich die Determinante \Go{de-q-F38-7-21}{(21.)} in die Summe der beiden Determinanten
\[\left|\xi, \frac{\partial x}{\partial p}dp + \frac{\partial x}{\partial q}dq, d\left(\frac{\partial x}{\partial p}\right)dp + d\left(\frac{\partial x}{\partial q}\right)dq\right| + \left|\xi, \frac{\partial x}{\partial p}dp + \frac{\partial x}{\partial q}dq, \frac{\partial x}{\partial p}d^2p + \frac{\partial x}{\partial q}d^2q\right|,\]
deren zweite gleich \(\sqrt{a}(dpd^2q - dqd^2p)\) ist. Die erste multiplicire ich mit der Determinante \Go{de-q-F38-1-12}{(12.)} \Go{de-F38-s1}{§ 1}. Setzt man zur Abkürzung
\[\sum\left(\frac{\partial x}{\partial p}d\frac{\partial x}{\partial q} - \frac{\partial x}{\partial q}d\frac{\partial x}{\partial p}\right) = \left(\frac{\partial a_{11}}{\partial q} - \frac{\partial a_{12}}{\partial p}\right)dp - \left(\frac{\partial a_{22}}{\partial p} - \frac{\partial a_{21}}{\partial q}\right)dq = R,\]
so erhält man
\[\frac{1}{2}\begin{vmatrix} a_{11}dp + a_{12}dq & da_{11}\ldotp dp + da_{12}\ldotp dq + Rdq \\ a_{21}dp + a_{22}dq & da_{21}\ldotp dp + da_{22}\ldotp dq - Rdp \end{vmatrix}.\]
Der Factor von \(-\frac{1}{2}R\) ist \(a_{11}dp^2 + 2a_{12}dpdq + a_{22}dq^2 = ds^2\), und mithin ergiebt sich\FA{q-F38-7-24}
\[\left\{\begin{aligned} 2\sqrt{a}ds^3l = {}&2a(dpd^2q - dqd^2p) - ds^2\left(\left(\frac{\partial a_{11}}{\partial q} - \frac{\partial a_{12}}{\partial p}\right)dp - \left(\frac{\partial a_{22}}{\partial p} - \frac{\partial a_{21}}{\partial q}\right)dq\right) \\ &+ \begin{vmatrix} a_{11} & a_{12} & a_{22} \\ da_{11} & da_{12} & da_{22} \\ dq^2 & -dqdp & dp^2 \end{vmatrix}. \end{aligned}\right. \tag{24.}\]
Ersetzt man \(dp\) durch \(\frac{\partial\psi}{\partial q}\) und \(dq\) durch \(-\frac{\partial\psi}{\partial p}\), also \(ds^2\) durch \(a\mathsf{A}(\psi, \psi)\), so geht \(l\) in eine zugehörige Form von \(A\) über, die ich mit \(L(A)\) bezeichne. Ist dann \(\varphi\) eine beliebige Function von \(p\) und \(q\), so zeigt die Gleichung \Go{de-q-F38-7-24}{(24.)}, dass
\[L(A) - \sqrt{\varphi}L(\varphi A) = \frac{1}{2}\frac{\mathsf{A}(\psi, \log\varphi)}{\sqrt{\mathsf{A}(\psi, \psi)}} = \frac{1}{2}\frac{\delta\log\varphi}{\delta n}\text{\Sic{f351}} \tag{25.}\]
ist, wo \(n\) die Richtung \(X\), \(Y\), \(Z\) bezeichnet. Wählt man wieder \(\varphi\) so, dass die Krümmungsinvariante von \(\varphi A\) verschwindet, so erhält man eine von \NFolio{F38}{34}Herrn \emph{Beltrami} angegebene Formel (Delle variabili complesse sopra una superficie qualunque, Annali di Mat. ser. II, tom. I (1867) pag. 361).

Durch den eleganten Satz, dass die zugehörige Form \(\mathsf{B}_{\mathsf{A}}(\varphi)\) identisch verschwindet, hat Herr \emph{Weingarten} die beiden partiellen Differentialgleichungen erster Ordnung, denen die Grössen \(b_{\varkappa\lambda}\) genügen, ersetzt. Dieselben lassen sich auf die Form bringen
\[\left\{\begin{aligned} \frac{1}{2\sqrt{a}}\left(b_{11}\frac{\partial a_{22}}{\partial p} - 2b_{12}\frac{\partial a_{12}}{\partial p} + b_{22}\frac{\partial a_{11}}{\partial p}\right) &= \frac{\partial l_{12}}{\partial p} - \frac{\partial l_{11}}{\partial q}, \\ \frac{1}{2\sqrt{a}}\left(b_{11}\frac{\partial a_{22}}{\partial q} - 2b_{12}\frac{\partial a_{12}}{\partial q} + b_{22}\frac{\partial a_{11}}{\partial q}\right) &= \frac{\partial l_{22}}{\partial p} - \frac{\partial l_{21}}{\partial q} \end{aligned}\right. \tag{26.}\]
oder
\[\left\{\begin{aligned} a_{11}\frac{\partial}{\partial p}\frac{b_{22}}{\sqrt{a}} - 2a_{12}\frac{\partial}{\partial p}\frac{b_{12}}{\sqrt{a}} + a_{22}\frac{\partial}{\partial p}\frac{b_{11}}{\sqrt{a}} &= 2\frac{\partial l_{11}}{\partial q} - \frac{\partial(l_{12} + l_{21})}{\partial p}, \\ a_{11}\frac{\partial}{\partial q}\frac{b_{22}}{\sqrt{a}} - 2a_{12}\frac{\partial}{\partial q}\frac{b_{12}}{\sqrt{a}} + a_{22}\frac{\partial}{\partial q}\frac{b_{11}}{\sqrt{a}} &= \frac{\partial(l_{12} + l_{21})}{\partial q} - 2\frac{\partial l_{22}}{\partial p}. \end{aligned}\right. \tag{27.}\]

Bekannt sind die analogen Formeln für die geodätische Krümmung
\[\left\{\begin{aligned} dsd\frac{a_{11}dp + a_{12}dq}{ds} - \frac{1}{2}\left(\frac{\partial a_{11}}{\partial p}dp^2 + 2\frac{\partial a_{12}}{\partial p}dpdq + \frac{\partial a_{22}}{\partial p}dq^2\right) &= -\sqrt{a}ldsdq, \\ dsd\frac{a_{21}dp + a_{22}dq}{ds} - \frac{1}{2}\left(\frac{\partial a_{11}}{\partial q}dp^2 + 2\frac{\partial a_{12}}{\partial q}dpdq + \frac{\partial a_{22}}{\partial q}dq^2\right) &= \sqrt{a}ldsdp. \end{aligned}\right. \tag{28.}\]

\Head{\SecMark{F38-s8}{§ 8. Ueber die Bedingungen für die Isometrie der Krümmungslinien}§ 8. Ueber die Bedingungen für die Isometrie der Krümmungslinien.}
Aus den in \Go{de-F38-s4}{§ 4} entwickelten Relationen \Go{de-q-F38-8-14}{(14.)}
\[\Delta'\xi = r'\xi', \quad \Delta''\xi = r''\xi'' \tag{1.}\]
folgt \(\sum\xi\Delta'\xi'' = -\sum\xi''\Delta'\xi = 0\), und da auch \(\sum\xi''\Delta'\xi'' = 0\) ist, so ist
\[\Delta'\xi'' = l'\xi', \quad \Delta''\xi' = l''\xi'', \tag{2.}\]
wo \(l'\) ein Proportionalitätsfactor ist, und weil \(\xi^2 + \xi'^2 + \xi''^2 = 1\) ist, so ist
\[\Delta'\xi' = -r'\xi - l'\xi'', \quad \Delta''\xi'' = -r''\xi - l''\xi'. \tag{3.}\]
Multiplicirt man die Gleichung \(\xi'\Delta_x\xi'' + \eta'\Delta_y\xi'' + \zeta'\Delta_z\xi'' = l'\xi'\) mit \(\xi'\) und summirt, so erhält man mittelst einer im vorigen Paragraphen benutzten Umformung (Formel \Go{de-q-F38-8-22}{(22.)}):
\[l' = \sum\Delta_x\xi'', \quad l'' = \sum\Delta_x\xi'. \tag{4.}\]
Demnach ist \(l'\) die geodätische Krümmung der ersten Krümmungslinie, deren Tangente die Richtungscosinus \(\xi'\), \(\eta'\), \(\zeta'\) hat, und \(l''\) die der zweiten.

\NFolio{F38}{35}Nach \Go{de-q-F38-5-20}{(20.)} \Go{de-F38-s5}{§ 5} ist
\[\frac{k}{r' - r''}\mathsf{\Lambda}(\varphi) = \sum\xi''\Delta'D_x\varphi = \Delta'(\sum\xi''D_x\varphi) - \sum\Delta'\xi''\ldotp D_x\varphi\]
und folglich\FA{q-F38-8-5}
\[\frac{k}{r' - r''}\mathsf{\Lambda}(\varphi) = \Delta'\Delta''\varphi - l'\Delta'\varphi = \Delta''\Delta'\varphi - l''\Delta''\varphi. \tag{5.}\]

Aus der Relation\FA{q-F38-8-6}
\[\Delta'\Delta''\varphi - \Delta''\Delta'\varphi = l'\Delta'\varphi - l''\Delta''\varphi \tag{6.}\]
erhält man, indem man \(\varphi = \xi\) setzt,\FA{q-F38-8-7}
\[\Delta'r'' = (r' - r'')l'', \quad \Delta''r' = -(r' - r'')l', \tag{7.}\]
und indem man \(\varphi = \xi'\) setzt (vgl. \emph{Bertrand}, Calcul différentiel I, pag. 762),\FA{q-F38-8-8}
\[\Delta'l'' + \Delta''l' = -k - l'^2 - l''^2. \tag{8.}\]

In ähnlicher Weise wie oben \(\mathsf{\Lambda}(\varphi)\) gefunden ist, kann man auch \(\mathsf{M}(\varphi)\) berechnen und erhält so die Formel
\[\frac{k}{(r' - r'')^2}(\mathsf{M}(\varphi) - \mathsf{\Lambda}(\varphi)) = \frac{l'}{r'}\Delta'\varphi - \frac{l''}{r''}\Delta''\varphi, \tag{9.}\]
aus der man die Werthe von \(\mathsf{\Lambda}(\xi)\) und \(\mathsf{M}(x)\) bestimmen kann.

Von diesen Formeln mache ich eine Anwendung auf das Problem, die Bedingungen für die Isometrie der Krümmungslinien zu ermitteln. Sind \(p\) und \(q\) die Parameter der Krümmungslinien, so ist \(a_{12} = 0\) und
\[\Delta'\varphi = \frac{1}{\sqrt{a_{11}}}\frac{\partial\varphi}{\partial p}, \quad \Delta''\varphi = \frac{1}{\sqrt{a_{22}}}\frac{\partial\varphi}{\partial q}, \quad l' = \frac{1}{\sqrt{a}}\frac{\partial\sqrt{a_{11}}}{\partial q}, \quad l'' = \frac{1}{\sqrt{a}}\frac{\partial\sqrt{a_{22}}}{\partial p}.\]
Damit nun durch eine passende Wahl der Variabeln \(p\) und \(q\) \(a_{11} = a_{22}\) gemacht werden könne, ist nothwendig und hinreichend, dass
\[\frac{\partial^2\log\frac{a_{11}}{a_{22}}}{\partial p\partial q} = 0\]
ist. Diese Bedingung ist aber identisch mit der Gleichung\FA{q-F38-8-10}
\[\Delta'l' - \Delta''l'' = 0. \tag{10.}\]
Sie kann auch dadurch ausgedrückt werden, dass eine Function \(\lambda\) von \(p\) und \(q\) existirt, welche den beiden Bedingungen\FA{q-F38-8-11}
\[\Delta'\lambda = l'', \quad \Delta''\lambda = l' \tag{11.}\]
genügt. Dieselben lassen sich nach \Go{de-q-F38-5-18}{(18.)} \Go{de-F38-s5}{§ 5} dahin zusammenfassen, dass für eine beliebige Function \(\varphi\)
\[l'\Delta'\varphi - l''\Delta''\varphi = [\varphi, \lambda] \tag{12.}\]
ist. Indem wir aber die Bedingung in einer dieser Formen aussprechen, haben wir uns von der speciellen Wahl der Variabeln \(p\) und \(q\) unabhängig \NFolio{F38}{36}gemacht. Da
\[\mathsf{A}(\varphi) = \Delta'^2\varphi + l'\Delta''\varphi + \Delta''^2\varphi + l''\Delta'\varphi \tag{13.}\]
ist, so ergiebt sich aus \Go{de-q-F38-8-8}{(8.)}\FA{q-F38-8-14}
\[\mathsf{A}(\lambda) = -k. \tag{14.}\]
Nach \Go{de-q-F38-7-8}{(8.)} \Go{de-F38-s7}{§ 7} ist daher \(e^{-2\lambda}ds^2\) eine Form verschwindenden Krümmungsmasses. Mit Hülfe der Relationen \Go{de-q-F38-8-5}{(5.)} und \Go{de-q-F38-8-7}{(7.)} lässt sich die Bedingung \Go{de-q-F38-8-10}{(10.)} auf die Form
\[\mathsf{\Lambda}\left(\frac{h}{\sqrt{h^2 - 4k}}\right) - h\mathsf{\Lambda}\left(\frac{1}{\sqrt{h^2 - 4k}}\right) = 0 \tag{15.}\]
bringen. Setzt man
\[2\lambda + \log(r' - r'') = \mu,\]
so ist nach \Go{de-q-F38-8-7}{(7.)} und \Go{de-q-F38-8-11}{(11.)}\FA{q-F38-8-16}
\[(r' - r'')\Delta'\mu = \Delta'h, \quad (r' - r'')\Delta''\mu = -\Delta''h, \tag{16.}\]
also weil nach \Go{de-q-F38-4-15}{(15.)} \Go{de-F38-s4}{§ 4}
\[\Delta_x\varphi = \xi'\Delta'\varphi + \xi''\Delta''\varphi, \quad \Delta_\xi\varphi = \frac{1}{r'}\xi'\Delta'\varphi + \frac{1}{r''}\xi''\Delta''\varphi \tag{17.}\]
ist,
\[(h^2 - 4k)\Delta_x\mu = h\Delta_xh - 2k\Delta_\xi h, \quad (h^2 - 4k)\Delta_\xi\mu = 2\Delta_xh - h\Delta_\xi h \tag{18.}\]
und folglich (\emph{Weingarten}, Monatsber. d. Berl. Akad. 1883, S. 1163)
\[(h^2 - 4k)d\mu = hdh - 2k\sum\frac{\partial h}{\partial\xi}dx = 2\sum\frac{\partial h}{\partial x}d\xi - hdh. \tag{19.}\]

Wird durch die Gleichung
\[(k_{11}k_{22} - k_{12}^2)\mathsf{K}(\varphi, \psi) = k_{22}\frac{\partial\varphi}{\partial p}\frac{\partial\psi}{\partial p} - k_{12}\left(\frac{\partial\varphi}{\partial p}\frac{\partial\psi}{\partial q} + \frac{\partial\varphi}{\partial q}\frac{\partial\psi}{\partial q}\right) + k_{11}\frac{\partial\varphi}{\partial q}\frac{\partial\psi}{\partial q}\text{\Sic{f352}} \tag{20.}\]
der bilineare Differentialparameter der Form
\[K = \frac{2}{\sqrt{a}}((a_{11}dp + a_{12}dq)(b_{21}dp + b_{22}dq) - (a_{21}dp + a_{22}dq)(b_{11}dp + b_{12}dq)) \tag{21.}\]
definirt, deren Determinante \(k_{11}k_{22} - k_{12}^2 = -a(h^2 - 4k)\) ist, so ist\FA{q-F38-8-22}
\[-(h^2 - 4k)\mathsf{K}(\varphi, \psi) = k(\mathsf{\Lambda}(\varphi, \psi) + \mathsf{\Lambda}(\psi, \varphi)) \tag{22.}\]
und mithin nach \Go{de-q-F38-5-18}{(18.)} \Go{de-F38-s5}{§ 5}
\[-(r' - r'')\mathsf{K}(\varphi, \psi) = \Delta'\varphi\ldotp\Delta''\psi + \Delta''\varphi\ldotp\Delta'\psi. \tag{23.}\]
Aus \Go{de-q-F38-8-16}{(16.)} folgt daher
\[\mathsf{K}(\varphi, h) = [\varphi, \mu]. \tag{24.}\]
Auf diese Form hat Herr \emph{Knoblauch} (dieses Journal Bd. 103, S. 42) die Bedingung für die Isometrie der Krümmungslinien gebracht.

\selectlanguage{german}\frenchspacing
\UnitStart{F39}{1}{1893a. Auflösbare Gruppen}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1893, pp.~337–345}
\NFolio{F39}{337}\ChapTitle{Über auflösbare Gruppen.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Wenn man nur die \Sperr{Ordnung} einer endlichen Gruppe kennt, so kann man, wie zuerst Hr. \textsc{Sylow} entwickelt hat, aus der Art, wie diese Zahl aus Primfactoren zusammengesetzt ist, weitgehende Schlüsse über die Constitution der Gruppe ziehen (Math. Ann. Bd. 5). Jede Gruppe, deren Ordnung eine Potenz einer Primzahl ist, ist nach einem Satze von \textsc{Sylow} die Gruppe einer durch Wurzelausdrücke auflösbaren Gleichung oder, wie ich mich kurz ausdrücken will, eine auflösbare Gruppe. Ich will hier ein Gegenstück zu diesem Satze entwickeln: \Sperr{Jede Gruppe, deren Ordnung ein Product von lauter verschiedenen Primzahlen ist, ist auflösbar.} Die Compositionsfactoren ihrer Ordnung sind die einzelnen Primzahlen der Reihe nach von der kleinsten bis zur grössten. Ist also \(h = p_1 p_2 \ldots p_n\) die Ordnung einer Gruppe \(\mathfrak{H}\) und sind \(p_1 < p_2 < \ldots < p_n\) ihre Primfactoren, so besitzt \(\mathfrak{H}\) eine Reihe invarianter Untergruppen \(\mathfrak{H}_1, \mathfrak{H}_2 \ldots \mathfrak{H}_n\), von denen \(\mathfrak{H}_\lambda\) die Ordnung \(p_{\lambda+1} p_{\lambda+2} \cdots p_n\) hat und in \(\mathfrak{H}_{\lambda-1}\) enthalten ist.

\Head{\SecMark{F39-h3381}{1}1.}
Schon \textsc{Galois} hat die Bemerkung gemacht, dass jede Gruppe, deren Ordnung kleiner als 60 ist, auflösbar ist. Hr. \textsc{Hölder} hat (Math. Ann. Bd. 40) alle Gruppen untersucht, deren Ordnung kleiner als 200 ist und aus der Ordnung allein ihre Constitution bestimmt. Hr. \textsc{Cole} hat (American Journ. of Math. vol. 14) diese Untersuchung auf die Gruppen ausgedehnt, deren Ordnung kleiner als 500 ist (vergl. §. 6).

Solche inductive Untersuchungen sind namentlich darum nützlich, weil sie eine Fülle bemerkenswerther allgemeiner Eigenschaften der Gruppen liefern. Es scheint mir aber vortheilhafter, dabei statt der Grösse der Ordnung die Art ihrer Zusammensetzung aus Primfactoren in Betracht zu ziehen. Sieht man von dem trivialen Falle ab, wo die Ordnung der Gruppe eine Primzahl ist, so ist jede Gruppe, deren Ordnung ein Product von zwei Primzahlen ist, eine auflösbare, und nur dann nicht nothwendig eine \textsc{Abel}'sche, wenn die eine Primzahl \NFolio{F39}{338}in Bezug auf die andere congruent 1 ist. Eine Gruppe der Ordnung \(p^2\) ist demnach immer eine \textsc{Abel}'sche, d. h. ihre Elemente sind vertauschbar. Hr. \textsc{Hölder} hat in der oben erwähnten Arbeit gezeigt, dass auch jede Gruppe, deren Ordnung ein Product von drei Primzahlen ist, auflösbar ist. Ich habe diese Induction weiter fortgesetzt und den nämlichen Satz für ein Product von vier Primzahlen bewiesen. Eine Ausnahme bildet allein die Ikosaedergruppe, deren Ordnung gleich \(60 = 2^2 \cdot 3 \cdot 5\) ist. Damit nämlich eine solche Gruppe nicht auflösbar sei, müssen die beiden kleinsten Primzahlen gleich sein, und wenn die Ordnung \(p^2 q r\) ist, wo \(p < q < r\) ist, so muss \(p^2 \equiv 1 \;\mathrm{mod.}\; q\) sein, was nur möglich ist, wenn \(p = 2\), \(q = 3\) ist. Endlich muss \(pq \equiv 1 \pmod{r}\) und folglich \(r = 5\) sein. Die Unmöglichkeit, die allgemeine Gleichung fünften Grades durch Wurzelausdrücke aufzulösen, erscheint von dem hier gewählten Standpunkte aus in einem neuen Lichte. Sie tritt nur darum ein, weil die Zahl 60 einer gewissen Anzahl von Bedingungen genügt, die keine andere aus nur vier Primzahlen zusammengesetzte Zahl erfüllt.

Die analoge Untersuchung über Gruppen, deren Ordnung aus fünf Primfactoren besteht, ist, wenn auch nicht schwer, doch schon recht mühsam. Ich glaube aber, dass unter diesen Gruppen nur die folgenden nicht auflösbar sind\Rem{9}: Erstens. 2 Gruppen der Ordnung \(120 = 2^3 \cdot 3 \cdot 5\). Die Compositionsfactoren der Ordnung sind bei der einen 2 und 60, bei der andern 60 und 2. Zweitens. 3 einfache Gruppen, gebildet von den eigentlichen gebrochenen linearen Substitutionen in Bezug auf einen Primzahlmodul \(p\) von der Ordnung \(\frac{1}{2} p (p^2 - 1)\) für \(p = 7\), 11 und 13. Die Ordnungen sind
\[168 = 2^3 \cdot 3 \cdot 7, \quad 660 = 2^2 \cdot 3 \cdot 5 \cdot 11, \quad 1092 = 2^2 \cdot 3 \cdot 7 \cdot 13.\]

\Head{\SecMark{F39-h3385}{2}2.}
Der Satz von \textsc{Sylow}, dass jede Gruppe der Ordnung \(p^\alpha\) auflösbar ist, lässt sich auf zwei Arten beweisen. Entweder theilt man die Elemente in Classen ähnlicher Elemente und zeigt so, dass die Gruppe ein von dem Hauptelement \(E\) verschiedenes Element enthält, das mit allen Elementen vertauschbar ist. Oder man beweist, dass jede ihrer Untergruppen der Ordnung \(p^{\alpha-1}\) invariant ist, ein Satz, der sich dahin verallgemeinern lässt: Ist \(p\) die kleinste in \(g\) aufgehende Primzahl, und ist \(f \leq p\), so ist eine Untergruppe der Ordnung \(g\) von einer Gruppe der Ordnung \(fg\) stets eine invariante. Um dies einzusehen, braucht man nur, wenn \(\mathfrak{G}\) die Untergruppe der Ordnung \(g\) ist, die Elemente der ganzen Gruppe \(\mathfrak{H}\) in Classen von Elementen zu theilen, die nach dem Doppelmodul \(\mathfrak{G}, \mathfrak{G}\) aequivalent sind.

\NFolio{F39}{339}Es scheint bisher nicht bemerkt worden zu sein, dass man die Bedingungen für die Auflösbarkeit einer Gruppe mit Hülfe jenes Satzes von \textsc{Sylow} auf eine besonders einfache Form bringen kann. \textsc{Galois} drückt die Bedingungen, welche für die Auflösbarkeit nothwendig und hinreichend sind, so aus: Die Gruppe \(\mathfrak{H}\) enthält eine Reihe von Untergruppen \(\mathfrak{H}_1, \mathfrak{H}_2 \ldots \mathfrak{H}_n\), deren letzte nur aus dem Hauptelemente besteht, von denen jede eine invariante Untergruppe der \Sperr{vorhergehenden} ist, und für welche der Quotient der Ordnungen von je zwei auf einander folgenden eine Primzahl ist. Oder kürzer: \(\mathfrak{H}\) enthält eine invariante Untergruppe \(\mathfrak{G}\), die selbst auflösbar ist, und deren Ordnung sich von der Ordnung von \(\mathfrak{H}\) nur durch einen Primfactor unterscheidet. Oder endlich: Entweder ist die Ordnung von \(\mathfrak{H}\) eine Primzahl, oder \(\mathfrak{H}\) besitzt eine von \(\mathfrak{H}\) und der Hauptgruppe verschiedene invariante Untergruppe \(\mathfrak{G}\), und die Gruppen \(\frac{\mathfrak{H}}{\mathfrak{G}}\) und \(\mathfrak{G}\) sind beide auflösbar.

Mittelst des Satzes von \textsc{Sylow} lässt sich das Criterium von \textsc{Galois} nun so umformen: Die Gruppe \(\mathfrak{H}\) enthält eine Reihe von invarianten Untergruppen \(\mathfrak{H}_1, \mathfrak{H}_2 \ldots \mathfrak{H}_m\), deren letzte nur aus dem Hauptelemente besteht, von denen jede durch die folgende theilbar ist, und für welche der Quotient der Ordnungen von je zwei auf einander folgenden eine Potenz einer Primzahl ist. Diese hinreichende Bedingung ist auch eine nothwendige, wenn die Reihe der invarianten Untergruppen eine lückenlose ist, d. h. wenn es keine von \(\mathfrak{H}_\lambda\) und \(\mathfrak{H}_{\lambda+1}\) verschiedene Gruppe giebt, die in \(\mathfrak{H}_\lambda\) enthalten ist und \(\mathfrak{H}_{\lambda+1}\) enthält und eine invariante Untergruppe von \(\mathfrak{H}\) ist. Oder kürzer: Entweder ist die Ordnung von \(\mathfrak{H}\) eine Potenz einer Primzahl, oder \(\mathfrak{H}\) enthält eine invariante Untergruppe \(\mathfrak{G}\), deren Ordnung eine Potenz einer Primzahl ist, und für welche die Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\) auflösbar ist. Der Unterschied der beiden Criterien besteht hauptsächlich darin, dass die betrachtete invariante Untergruppe \(\mathfrak{G}\) von \(\mathfrak{H}\) bei dem ersten einen möglichst hohen, bei dem zweiten einen möglichst niedrigen Grad besitzt. Aus seiner letzten Form ergeben sich ganz besonders einfach die Sätze, welche \textsc{Abel} über die Primitivität der Gruppe gegeben hat, wenn man den Satz von \textsc{Camille Jordan} benutzt, dass jede invariante Untergruppe einer primitiven Gruppe transitiv ist.

Hr. \textsc{Sylow} hat allgemeiner angegeben, dass eine Gruppe der Ordnung \(p^\alpha q^\beta r^\gamma s^\delta \ldots\) stets auflösbar ist, wenn \(p > q^\beta r^\gamma s^\delta \ldots\), \(q > r^\gamma s^\delta \ldots\), \(r > s^\delta \ldots\) ist. Nach den Gruppen der Ordnung \(p^\alpha\) hätte man zunächst die zu untersuchen, deren Ordnung \(p^\alpha q^\beta\) nur durch zwei verschiedene Primzahlen theilbar ist. Für verschiedene kleinere Werthe von \(\alpha\) und \NFolio{F39}{340}\(\beta\) ist es leicht die Constitution der Gruppe zu ermitteln. Z. B. ist, wie ich bei einer anderen Gelegenheit ausführen will, eine Gruppe der Ordnung \(p^{\alpha}q\) immer auflösbar.

\Head{\SecMark{F39-h3390}{3}3.}
Ich wende mich nun zu dem Satze, welcher den eigentlichen Gegenstand dieser Arbeit bildet. Sein Beweis beruht auf folgendem Lemma:

Sind die Primfactoren der Zahl \(a\) alle unter einander verschieden, und ist jeder Primfactor von \(b\) grösser als der grösste Primfactor von \(a\), so giebt es in einer Gruppe der Ordnung \(ab\) genau \(b\) Elemente, deren Ordnung in \(b\) aufgeht.

Ist \(p\) eine in \(a\) aufgehende Primzahl, so enthält eine Gruppe \(\mathfrak{H}\) der Ordnung \(h = ab\) nach dem \textsc{Cauchy}'schen Satze eine Untergruppe \(\mathfrak{P}\) der Ordnung \(p\), welche aus den Potenzen eines Elementes \(P\) besteht. Die mit der Gruppe \(\mathfrak{P}\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{Q}\). Ihre Ordnung sei \(a'pb'\), wo \(a'p\) ein Divisor von \(a\) und \(b'\) ein Divisor von \(b\) sei. Endlich sei \(a = a'a''p\) und \(b = b'b''\). Da \(h\) die Primzahl \(p\) nur in der ersten Potenz enthält, so giebt es nach dem \textsc{Sylow}'schen Satze in \(\mathfrak{H}\) \(a''b''\) verschiedene und zwar conjugirte Gruppen \(\mathfrak{P}\), und jeder derselben entspricht in der angegebenen Weise eine Gruppe \(\mathfrak{Q}\) der Ordnung \(a'pb'\). Jede solche Gruppe \(\mathfrak{Q}\) enthält nur eine Untergruppe \(\mathfrak{P}\) der Ordnung \(p\). Jedes Element \(Q\) von \(\mathfrak{H}\), dessen Ordnung \(q = rp\) durch \(p\) theilbar ist, gehört einer der Gruppen \(\mathfrak{Q}\) an. Denn \(Q^r = P\) hat die Ordnung \(p\). Ist also \(\mathfrak{P}\) die Gruppe der Potenzen von \(P\), so ist \(Q\) mit \(P\), also auch mit \(\mathfrak{P}\) vertauschbar. Zwei verschiedene Gruppen \(\mathfrak{Q}\) haben aber kein solches Element \(Q\) gemeinsam. Denn sonst hätten sie auch \(Q^r = P\) gemeinsam, also auch die Gruppe \(\mathfrak{P}\) der Potenzen von \(P\).

Nun will ich den Beweis auf einen Inductionsschluss gründen: Ist \(a = 1\), also die Anzahl \(n\) der Primfactoren von \(a\) gleich \(0\), so ist der Satz selbstverständlich. Angenommen, er sei für den Fall, wo die Anzahl der in \(a\) aufgehenden Primfactoren \(< n\) ist, bereits dargethan. Ist dann \(p\) die grösste in \(a\) aufgehende Primzahl, so enthält die Gruppe \(\mathfrak{H}\) der Ordnung \(\frac{a}{p} \cdot pb\) genau \(pb\) Elemente, deren Ordnung in \(pb\) aufgeht. Ebenso enthält eine Gruppe \(\mathfrak{Q}\) der Ordnung \(a'pb''\)\Sic{f353} genau \(pb'\) Elemente, deren Ordnung in \(pb\), also auch in \(pb'\) aufgeht. Denn die Ordnung jedes Elementes von \(\mathfrak{Q}\) geht in die Ordnung \(a'pb'\) dieser Gruppe auf. Soll sie also auch in \(pb\) aufgehen, so muss sie auch in dem grössten gemeinsamen Divisor \(pb'\) dieser beiden Zahlen \NFolio{F39}{341}enthalten sein. Ich will nun zeigen, dass \(\mathfrak{H}\) genau \((p-1)b\) Elemente enthält, deren Ordnung zugleich ein Vielfaches von \(p\) und ein Theiler von \(pb\) ist. Daraus folgt dann, dass \(\mathfrak{H}\) genau \(pb-(p-1)b = b\) Elemente enthält, deren Ordnung ein Theiler von \(pb\), aber kein Vielfaches von \(p\) ist, also in \(b\) aufgeht.

Zu dem Zwecke werde ich beweisen: Ist \(Q\) ein Element von \(\mathfrak{Q}\), dessen Ordnung \(q\) in \(pb\), mithin auch in \(pb'\) aufgeht, so haben auch
\[Q, \quad QP, \quad QP^2, \ldots \quad QP^{p-1},\]
also die \(p\) Elemente des Complexes \(Q\mathfrak{P}\) dieselbe Eigenschaft, und unter ihnen befinden sich \(p-1\), deren Ordnung durch \(p\) theilbar ist, und eins, dessen Ordnung nicht durch \(p\) theilbar ist. Denn jedes Element \(Q\) von \(\mathfrak{Q}\) ist mit der Gruppe \(\mathfrak{P}\) vertauschbar, genügt also der Bedingung \(Q^{-1}PQ = P^s\). Nun muss aber \(s \equiv 1 \pmod{p}\), also \(Q\) mit \(P\) vertauschbar sein: Denn da \(Q^q = E\) ist, so ist \(P = Q^{-q}PQ^q = P^{(s^q)}\) und mithin \(s^q \equiv 1 \pmod{p}\). Weil aber \(q\) ein Divisor von \(pb\) ist, und die Primfactoren von \(b\) alle \(\geq p\) sind, so sind \(q\) und \(p-1\) theilerfremd. Aus den Congruenzen \(s^q \equiv 1\) und \(s^{p-1} \equiv 1\) folgt daher \(s \equiv 1\).

Ist nun zunächst \(q\) nicht durch \(p\) theilbar, also ein Divisor von \(b'\), so ist die Ordnung von \(QP^{\lambda}\) gleich \(qp\), falls \(\lambda\) von \(0\) verschieden ist, und damit ist die obige Behauptung über die \(p\) Elemente des Complexes \(Q\mathfrak{P}\) dargethan. Ist aber \(q = rp\) durch \(p\) theilbar, so hat \(Q^r\) die Ordnung \(p\), also ist \(Q^r = P^s\), und \(Q\mathfrak{P}\) besteht aus den \(p\) Elementen \(QP^{s\lambda} = Q^{1+r\lambda}\) \((\lambda = 0,\penalty300  1,\penalty300  \ldots p-1)\). Die Ordnung eines solchen Elementes ist \(pr\) und nur dann \(r\), wenn \(1+r\lambda = 0 \;\mathrm{mod.}\; p\)\Sic{f354} ist. Dies tritt, da \(r\) nicht durch \(p\) theilbar ist, für einen und nur einen Werth von \(\lambda\) ein.

Eine Gruppe \(\mathfrak{Q}\) enthält genau \(pb'\) Elemente, deren Ordnung in \(pb\) aufgeht. Diese zerfallen in \(b'\) Complexe von der Form \(Q\mathfrak{P}\). Folglich befinden sich unter ihnen \((p-1)b'\), deren Ordnung durch \(p\) theilbar ist, und \(b'\), deren Ordnung nicht durch \(p\) theilbar ist. Die Gruppe \(\mathfrak{H}\) enthält \(a''b''\) verschiedene Gruppen \(\mathfrak{Q}\). Jedes Element von \(\mathfrak{H}\) dessen Ordnung durch \(p\) theilbar ist, kommt in einer und nur einer dieser \(a''b''\) Gruppen vor. Folglich enthält \(\mathfrak{H}\) genau \((p-1)b' \cdot a''b'' = a''(p-1)b\) Elemente, deren Ordnung ein Vielfaches von \(p\) und ein Theiler von \(pb\) ist. Nun enthält aber \(\mathfrak{H}\) genau \(pb\) Elemente, deren Ordnung in \(pb\) aufgeht, und dazu gehört das Hauptelement \(E\), dessen Ordnung \(1\) nicht durch \(p\) theilbar ist. Daher ist \(a''(p-1)b < pb\) oder \((a''-1)(p-1) < 1\) und mithin \(a'' = 1\). Demnach enthält \(\mathfrak{H}\) genau \((p-1)b\) Elemente, deren Ordnung ein Vielfaches von \(p\) und ein Theiler von \(pb\) ist, und folglich genau \(b\) Elemente, deren Ordnung in \(b\) aufgeht. Aus der Gleichung \(a'' = 1\) ergiebt sich ferner die Folgerung:

\NFolio{F39}{342}Die Ordnung einer Gruppe \(\mathfrak{H}\) sei \(apb\), wo \(p\) eine Primzahl ist, \(a\) durch kein Quadrat theilbar ist und nur durch Primzahlen, die \(< p\) sind, \(b\) aber nur durch Primenzahlen\Sic{f355}, die die\Sic{f356} \(> p\) sind. Sei \(\mathfrak{P}\) eine Untergruppe von \(\mathfrak{H}\), deren Ordnung gleich \(p\) ist. Dann bilden die mit \(\mathfrak{P}\) vertauschbaren Elemente von \(\mathfrak{H}\) eine Gruppe, deren Ordnung durch \(ap\) theilbar ist.

Dass sich in einer Gruppe der Ordnung \(h = ab\) genau \(b\) Elemente befinden, deren Ordnung in \(b\) aufgeht, kann man mittelst der obigen Deduction schon daraus schliessen, dass \(a\) und \(b\) relativ prim sind, die Primfactoren \(p,\penalty300  q,\penalty300  r,\penalty300  \ldots v\) von \(a\) alle unter einander verschieden sind und sich so ordnen lassen, dass \(p-1\) und \(\frac{h}{p}\), \(q-1\) und \(\frac{h}{pq}\), \(r-1\) und \(\frac{h}{pqr}, \ldots\) \(v-1\) und \(\frac{h}{pqr \ldots v}\) theilerfremd sind.

\Head{\SecMark{F39-h3400}{4}4.}
Aus dem entwickelten Lemma ergiebt sich nun leicht der Satz:

Sind \(p_1 < p_2 < \ldots < p_n\) \(n\) verschiedene Primzahlen, so enthält eine Gruppe \(\mathfrak{H}\) der Ordnung \(p_1 p_2 \ldots p_n\) eine und nur eine Untergruppe \(\mathfrak{H}_{\lambda}\) der Ordnung \(p_{\lambda+1} p_{\lambda+2} \ldots p_n\). Diese ist daher eine invariante Untergruppe von \(\mathfrak{H}\) und ist in \(\mathfrak{H}_{\lambda-1}\) enthalten. Die Gruppe \(\mathfrak{H}\) ist aus den Gruppen
\[\frac{\mathfrak{H}}{\mathfrak{H}_1}, \quad \frac{\mathfrak{H}_1}{\mathfrak{H}_2}, \ldots \quad \frac{\mathfrak{H}_{n-2}}{\mathfrak{H}_{n-1}}, \quad \mathfrak{H}_{n-1}\]
der Ordnungen
\[p_1, \quad p_2, \ldots \quad p_{n-1}, \quad p_n\]
zusammengesetzt.

Denn \(\mathfrak{H}\) enthält eine Untergruppe \(\mathfrak{H}_{n-1}\) der Ordnung \(p_n\) und nur eine, weil es in \(\mathfrak{H}\) nicht mehr als \(p_n\) Elemente giebt, deren Ordnung in \(p_n\) aufgeht. Folglich ist \(\mathfrak{H}_{n-1}\) eine invariante Untergruppe von \(\mathfrak{H}\). Mithin ist \(\frac{\mathfrak{H}}{\mathfrak{H}_{n-1}}\) eine Gruppe der Ordnung \(p_1 p_2 \ldots p_{n-1}\), enthält also eine und nur eine Untergruppe \(\frac{\mathfrak{H}_{n-2}}{\mathfrak{H}_{n-1}}\) der Ordnung \(p_{n-1}\). Daher ist \(\mathfrak{H}_{n-2}\) eine invariante Untergruppe der Ordnung \(p_{n-1} p_n\) von \(\mathfrak{H}\) und besteht aus allen Elementen von \(\mathfrak{H}\), deren Ordnung in \(p_{n-1} p_n\) aufgeht, und die Gruppe \(\frac{\mathfrak{H}}{\mathfrak{H}_{n-2}}\) hat die Ordnung \(p_1 p_2 \ldots p_{n-2}\), u. s. w.

\NFolio{F39}{343}Eine besonders bemerkenswerthe Folgerung aus dem bewiesenen Satze ist diese: Seien \(A\) und \(B\) zwei Elemente von \(\mathfrak{H}\), \(a\) und \(b\) ihre Ordnungen. Ist \(p_{\lambda+1}\) die kleinste in \(ab\) enthaltene Primzahl, so gehen nach den über \(h\) gemachten Voraussetzungen \(a\) und \(b\) beide in \(p_{\lambda+1}p_{\lambda+2}\ldots p_n\) auf. Daher gehören beide der Gruppe \(\mathfrak{H}_\lambda\) an und mithin auch ihr Product. Folglich ist auch die Ordnung von \(AB\) ein Divisor von \(p_{\lambda+1}p_{\lambda+2}\ldots p_n\). Die Ordnung des Productes mehrerer Elemente ist also durch keine Primzahl theilbar, welche kleiner ist, als die kleinste Primzahl, die in die Ordnung eines der Factoren aufgeht.

Zum Theil hängen die erhaltenen Resultate mit folgendem Satze zusammen, auf den ich bei einer anderen Gelegenheit zurückzukommen gedenke:

Ist \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{H}\), sind \(g\) und \(h\) die Ordnungen von \(\mathfrak{G}\) und \(\mathfrak{H}\), und sind die Zahlen \(g\) und \(\frac{h}{g}\) theilerfremd, so ist jede Untergruppe von \(\mathfrak{H}\), deren Ordnung in \(g\) aufgeht, in \(\mathfrak{G}\) enthalten. Daher besteht \(\mathfrak{G}\) aus allen Elementen von \(\mathfrak{H}\), deren Ordnung in \(g\) aufgeht.

\Head{\SecMark{F39-h3407}{5}5.}
Mittelst derselben Principien lässt sich auch der folgende Satz beweisen:

Sind \(p_1 < p_2 \ldots < p_n < p\) \(n+1\) verschiedene Primzahlen, so enthält eine Gruppe der Ordnung \(p_1p_2\ldots p_np^\alpha\) eine und nur eine Untergruppe \(\mathfrak{H}_\lambda\) der Ordnung \(p_{\lambda+1}p_{\lambda+2}\ldots p_np^\alpha\). Diese ist daher eine invariante Untergruppe von \(\mathfrak{H}\) und ist in \(\mathfrak{H}_{\lambda-1}\) enthalten. Die Gruppe \(\mathfrak{H}\) ist aus den Gruppen
\[\frac{\mathfrak{H}}{\mathfrak{H}_1}, \quad \frac{\mathfrak{H}_1}{\mathfrak{H}_2}, \ldots \quad \frac{\mathfrak{H}_{n-1}}{\mathfrak{H}_n}, \quad \mathfrak{H}_n\]
der Ordnungen
\[p_1, \quad p_2, \ldots \quad p_n, \quad p^\alpha\]
zusammengesetzt, die letzte \(\mathfrak{H}_n\) wieder aus \(\alpha\) Gruppen der Ordnung \(p\). Jede Gruppe der Ordnung \(p_1p_2\ldots p_np^\alpha\) ist folglich auflösbar.

Denn nach dem \textsc{Sylow}'schen Satze enthält \(\mathfrak{H}\) eine Untergruppe \(\mathfrak{H}_n\) der Ordnung \(p^\alpha\) und nur eine, weil es in \(\mathfrak{H}\) nicht mehr als \(p^\alpha\) Elemente giebt, deren Ordnung in \(p^\alpha\) aufgeht. Folglich ist \(\mathfrak{H}_n\) eine \NFolio{F39}{344}invariante Untergruppe von \(\mathfrak{H}\). Mithin ist \(\frac{\mathfrak{H}}{\mathfrak{H}_n}\) eine Gruppe der Ordnung \(p_1p_2\ldots p_n\) u. s. w.

Bei einer anderen Gelegenheit will ich aus dem obigen Lemma noch den Satz herleiten:

Sind \(p_1 < p_2 < \ldots < p_n < q < r\) verschiedene Primzahlen, so enthält eine Gruppe \(\mathfrak{H}\) der Ordnung \(p_1p_2\ldots p_nq^2r^\gamma\) eine und nur eine Untergruppe \(\mathfrak{H}_\lambda\) der Ordnung \(p_{\lambda+1}p_{\lambda+2}\ldots p_nq^2r^\gamma\), \(\mathfrak{H}_n\) der Ordnung \(q^2r^\gamma\), \(\mathfrak{H}_{n+2}\) der Ordnung \(r^\gamma\) und eine Untergruppe \(\mathfrak{H}_{n+1}\) der Ordnung \(qr^\gamma\). Diese sind daher invariante Untergruppen von \(\mathfrak{H}\), jede ist in der vorhergehenden enthalten und \(\mathfrak{H}\) ist aus den Gruppen
\[\frac{\mathfrak{H}}{\mathfrak{H}_1}, \quad \frac{\mathfrak{H}_1}{\mathfrak{H}_2}, \ldots \quad \frac{\mathfrak{H}_{n-1}}{\mathfrak{H}_n}, \quad \frac{\mathfrak{H}_n}{\mathfrak{H}_{n+1}}, \quad \frac{\mathfrak{H}_{n+1}}{\mathfrak{H}_{n+2}}, \quad \mathfrak{H}_{n+2}\]
der Ordnungen
\[p_1, \quad p_2, \ldots \quad p_n, \quad q, \quad q, \quad r\text{\Sic{f357}}\]
zusammengesetzt, also auflösbar. Eine Ausnahme tritt nur ein für \(q = 2\), \(r = 3\), also \(n = 0\). Eine Gruppe der Ordnung \(2^2 \cdot 3^\gamma\), die keine invariante Untergruppe der Ordnung \(2 \cdot 3^\gamma\) hat, hat eine solche der Ordnung \(2^2 \cdot 3^{\gamma-1}\) und \(3^{\gamma-1}\) und ist in Bezug auf die letztere als Modul die Tetraedergruppe der Ordnung \(12\).

\Head{\SecMark{F39-h3413}{6}6.}
In der Eingangs erwähnten Arbeit des Hrn. \textsc{Cole} ist es unentschieden gelassen, ob es einfache Gruppen der Ordnung \(432 = 2^4 \cdot 3^3\) giebt. Ich will daher zeigen, dass keine Gruppe \(\mathfrak{H}\) der Ordnung \(h = p^4q^\beta\) einfach sein kann, wenn \(p\) und \(q\) Primzahlen sind und \(p < q\) ist. Ist \(\beta = 1\), so folgt die Behauptung aus dem am Ende des §. 2 angegebenen Satze. Sei also \(\beta > 1\) und \(\mathfrak{H}\) einfach. Eine Untergruppe \(\mathfrak{Q}\) der Ordnung \(q^\beta\) ist dann keine invariante Untergruppe. Es giebt also eine von \(\mathfrak{Q}\) verschiedene mit \(\mathfrak{Q}\) conjugirte Untergruppe \(\mathfrak{Q}_1\). Sei \(\mathfrak{C}\) das kleinste gemeinschaftliche Vielfache, \(\mathfrak{D}\) der grösste gemeinsame Divisor von \(\mathfrak{Q}\) und \(\mathfrak{Q}_1\).

Die Ordnung \(c\) von \(\mathfrak{C}\) kann nicht \(p^3q^\beta = \frac{h}{p}\) sein. Sonst wäre, da \(p\) die kleinste in \(h\) aufgehende Primzahl ist, \(\mathfrak{C}\) nach §. 2 eine invariante Untergruppe von \(\mathfrak{H}\). Auch kann nicht \(c = pq^\beta\) sein, weil eine Gruppe \(\mathfrak{C}\) der Ordnung \(pq^\beta\) nicht zwei verschiedene Untergruppen \(\mathfrak{Q}\) und \(\mathfrak{Q}_1\) der Ordnung \(q^\beta\) enthält. Sei \(c = p^2q^\beta\). Die mit \(\mathfrak{Q}\) vertauschbaren Elemente von \(\mathfrak{C}\) bilden eine Gruppe \(\mathfrak{Q}'\). Ihre Ordnung kann nicht \(p^2q^\beta\) sein, sonst \NFolio{F39}{345}würde \(\mathfrak{C}\) nicht zwei verschiedene Untergruppen der Ordnung \(q^\beta\) enthalten. Sie kann auch nicht \(pq^\beta\) sein, weil \(p < q\), also nicht \(p \equiv 1 \;\mathrm{mod.}\; q\) ist. Ist sie gleich \(q^\beta\), so ist \(p^2 \equiv 1 \;\mathrm{mod.}\; q\), also \(p = 2\), \(q = 3\). Da \(\mathfrak{H}\) einfach ist und eine Untergruppe \(\mathfrak{C}\) der Ordnung \(p^2q^\beta = \frac{h}{4}\) besitzt, so lässt sich \(\mathfrak{H}\) als Gruppe von Substitutionen von 4 Symbolen darstellen. Das ist aber nicht möglich, weil \(4!\) nicht durch \(2^4\) theilbar ist.

Daher ist \(c = p^4q^\beta\) und \(\mathfrak{C} = \mathfrak{H}\). Die Ordnung des grössten gemeinsamen Divisors \(\mathfrak{D}\) von zwei verschiedenen conjugirten Gruppen \(\mathfrak{Q}\) und \(\mathfrak{Q}_1\) kann nicht \(q^{\beta-1}\) sein. Sonst wäre \(\mathfrak{D}\) eine invariante Untergruppe von \(\mathfrak{Q}\) und \(\mathfrak{Q}_1\), also auch von ihrem kleinsten gemeinschaftlichen Vielfachen \(\mathfrak{H}\), und es wäre \(\mathfrak{D}\) von der Hauptgruppe verschieden, weil \(\beta > 1\) ist. Nun sei \(\mathfrak{Q}'\) die Gruppe der mit \(\mathfrak{Q}\) vertauschbaren Elemente von \(\mathfrak{H}\). Theilt man dann die Elemente von \(\mathfrak{H}\) in Classen von Elementen, die nach dem Doppelmodul \(\mathfrak{Q}\), \(\mathfrak{Q}'\) aequivalent sind, so erkennt man, dass der Quotient der Ordnungen von \(\mathfrak{H}\) und \(\mathfrak{Q}'\) congruent \(1 \pmod{q^2}\) ist. Daher kann er nicht gleich \(p\) oder \(p^2\) sein, auch nicht \(p^3\), da nicht \(p^2 + p + 1 \equiv 0 \;\mathrm{mod.}\; q^2\) sein kann, auch nicht \(p^4\), sonst wäre \((p^2 - 1)(p^2 + 1) \equiv 0 \;\mathrm{mod.}\; q^2\). Ist er aber gleich \(1\), so ist \(\mathfrak{Q}\) eine invariante Untergruppe von \(\mathfrak{H}\).

\selectlanguage{german}\frenchspacing
\UnitStart{F40}{1}{1893b. Antrittsrede}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1893, pp.~626–628}
\ChapTitle{Antrittsrede}
\NFolio{F40}{626}Hr. \textsc{Frobenius} hielt folgende Antrittsrede:

Unmittelbar nach meiner Rückkehr in meine Heimathstadt hat mich die Königliche Akademie der Wissenschaften der Ehre gewürdigt, mich in ihre Gemeinschaft aufzunehmen. Die Auszeichnung, die mir dadurch zu Theil geworden ist, muss ich um so höher schätzen, als während der letzten Jahrzehnte die Berliner Akademie unter ihren Mitgliedern drei Vertreter der Mathematik zählte, die ihr auf diesem Gebiete unbestritten den ersten Rang unter allen wissenschaftlichen Körperschaften sicherten. Ich hatte das Glück, von jenen Männern, \textsc{Kummer}, \textsc{Weierstrass} und \textsc{Kronecker} in das Studium der Mathematik eingeführt zu werden, und in den Disciplinen, welche diese Forscher vorzugsweise pflegten, der Algebra und Arithmetik, der Analysis und Functionentheorie, haben sich auch meine eigenen wissenschaftlichen Bestrebungen vorzugsweise bewegt.

\NFolio{F40}{627}Die Behandlung algebraischer Fragen übte von Anfang an einen besondern Reiz auf mich aus, und zu ihnen bin ich mit Vorliebe immer wieder zurückgekehrt, wenn ich nach anstrengenden analytischen Arbeiten einer Ruhepause bedurfte. In gleicher Weise fesselten mich die beiden Richtungen der modernen Algebra, die Theorie der Gleichungen und die der Formen. In dieser zog mich die Lehre von den Determinanten, in jener die von den Gruppen vorzugsweise an. Der Gruppenbegriff, durch \textsc{Gauss} und \textsc{Galois} in die Mathematik eingeführt, hat in neuerer Zeit in allen Zweigen unserer Wissenschaft eine fundamentale Bedeutung erlangt, besonders auch in dem Theile der Arithmetik, zu dem \textsc{Kummer}'s Entdeckung der idealen Zahlen den Grund gelegt hat. Ist doch ein grosser Theil der Ergebnisse, die wir unter dem Namen Zahlentheorie zusammenfassen, nichts anderes, als eine Theorie der Gruppen vertauschbarer Elemente, der endlichen sowohl als der unendlichen, wofern sie von endlichem Range sind.

Meine ersten analytischen Arbeiten bewegten sich auf dem Gebiete der linearen Differentialgleichungen, das damals eben durch die grundlegenden Untersuchungen von \textsc{Fuchs} erschlossen wurde. Hier konnte ich die Früchte meiner algebraischen Studien verwerthen, indem ich auf diesem Felde eine Ausbeute für die Determinantentheorie suchte, oder indem ich es unternahm, den Begriff der Irreductibilität aus der Theorie der algebraischen Gleichungen in die der Differentialgleichungen einzuführen. Nach einigen kleineren Untersuchungen über die elliptischen Functionen wendete ich mich einem Arbeitsgebiete zu, das mich eine lange Zeit festhielt, der Theorie der \textsc{Jacobi}'schen Functionen von mehreren Variabeln. Die Eigenschaften dieser Transcendenten lassen sich durch Rechnung leicht erhalten, weil sie durch unendliche Reihen mit einem Bildungsgesetz von elementarer Einfachheit dargestellt werden können. Da man aber in der modernen Mathematik gewohnt ist, den Beweisen durch Rechnung möglichst aus dem Wege zu gehen, so nahm ich bei der Entwicklung der Grundlagen ihrer Theorie ihr periodisches Verhalten zum Ausgangspunkte. Besondere Aufmerksamkeit schenkte ich der Gruppirung der Indices, welche diese Functionen charakterisiren. Auch gelang es mir, eine von \textsc{Kronecker} angeregte Frage zum Abschluss zu bringen über die Thetafunctionen mit singulären Moduln, deren Wichtigkeit für die Zahlentheorie die berühmten Arbeiten jenes Forschers über die elliptischen Transcendenten vermuthen lassen.

In die besonders merkwürdigen Eigenschaften der \textsc{Jacobi}'schen Functionen dreier Variabeln und ihre Beziehungen zu den Curven \NFolio{F40}{628}vierter Ordnung, bemühte ich mich tiefer einzudringen. Den Zusammenhang zwischen der Theorie der \textsc{Jacobi}'schen Transcendenten und der Lehre von den algebraischen Functionen zu erforschen, war das grosse Problem, das \textsc{Riemann} und \textsc{Weierstrass} gelöst hatten, indem sie von den Eigenschaften der Integrale algebraischer Functionen ausgingen. Es blieb noch übrig, umgekehrt aus den Relationen zwischen den Thetafunctionen die Theorie der algebraischen Grössen und ihrer Integrale zu entwickeln. Auf diesem Wege, den für die elliptischen Functionen schon \textsc{Jacobi} in seinen Vorlesungen einzuschlagen pflegte, hatten \textsc{Rosenhain} und \textsc{Göpel} die einfachste Classe der ultraelliptischen Functionen behandelt. Die überreiche Fülle specieller Ergebnisse, die gerade durch dieses Verfahren erhalten werden, hatte vor den Arbeiten von \textsc{Riemann} und \textsc{Weierstrass} die Analytiker von einer weiteren Verfolgung jenes Weges abgeschreckt, während nach der Orientirung, die durch ihre bahnbrechenden Untersuchungen gewonnen war, gerade diese Fülle der Forschung einen besondern Anreiz bot. In der Theorie der Thetafunctionen ist es leicht, eine beliebig grosse Menge von Relationen aufzustellen, aber die Schwierigkeit beginnt da, wo es sich darum handelt, aus diesem Labyrinth von Formeln einen Ausweg zu finden.

Die Beschäftigung mit jenen Formelmassen scheint auf die mathematische Phantasie eine verdorrende Wirkung auszuüben. Mancher der bedeutenden Forscher, deren zäher Beharrlichkeit es gelang, die Theorie der Thetafunctionen von zwei, drei oder vier Variabeln zu fördern, ist nach den hervorragendsten Proben glänzendster analytischer Begabung auf lange Zeit oder für immer verstummt. Ich habe jener Lähmung der mathematischen Schaffenskraft dadurch Herr zu werden versucht, dass ich immer wieder an dem Jungbrunnen der Arithmetik Erholung gesucht habe. Es wird mir, wie ich hoffe, vergönnt sein, aus diesem unversiegbaren Quell auch ferner solche Ergebnisse zu schöpfen, dass ich mich der Ehre, die mir die Akademie durch ihre Wahl erwiesen hat, würdig erzeigen kann.

\selectlanguage{german}\frenchspacing
\UnitStart{F104}{1}{1893c. Gedächtnissrede auf Kronecker}{1}
\Source{\emph{Abhandlungen der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1893, pp.~3–22}
\NFolio{F104}{3}\ChapTitle{Gedächtnissrede auf \textsc{Leopold Kronecker}.}
\Center{Von}
\Center{\textsc{Georg Frobenius}.}
\Center{(Gehalten in der öffentlichen Sitzung am 29. Juni 1893.)}
Für den Verlust, den die mathematische Section der Akademie in den funfziger Jahren durch \Sperr{Jacobi's} Tod, durch \Sperr{Dirichlet's} Weggang erfuhr, fand sie bald glänzenden Ersatz in drei Männern, deren Namen die Geschichte der Mathematik stets unter den ersten nennen wird. Jeder Mathematiker rühmt \Sperr{Kummer's} bahnbrechende Schöpfungen in der Zahlentheorie und ist mit seinen schönen Untersuchungen in der Liniengeometrie vertraut. Jeder kennt die grundlegenden Arbeiten von \Sperr{Weierstrass} in der Theorie der Functionen und würdigt seine fruchtbare kritische Durchmusterung des gesammten Feldes der Analysis. Ungleich schwerer ist es, \Sperr{Kronecker's} Stellung in der Wissenschaft kurz und zutreffend zu kennzeichnen, weil die weittragenden Entdeckungen, die ihm dauernden Ruhm sichern, nicht in dem Rahmen einer einzelnen mathematischen Disciplin Platz finden. An Vielseitigkeit des Talents, an Schärfe des Urtheils und an der Fähigkeit sich rasch in einen neuen Gedankenkreis einzuarbeiten hat ihn keiner übertroffen. Aber so hervorragend auch seine Leistungen auf den verschiedensten Gebieten der Grössenforschung sind, so reicht er doch in der Analysis an \Sperr{Cauchy} und \Sperr{Jacobi}, in der Functionentheorie an \Sperr{Riemann} und \Sperr{Weierstrass}, in der Arithmetik an \Sperr{Dirichlet} und \Sperr{Kummer}, in der Algebra an \Sperr{Abel} und \Sperr{Galois} nicht ganz heran. Aus diesem Grunde ist seine Bedeutung nicht selten von solchen Gelehrten unterschätzt worden, deren Studien sich nur auf einzelne dieser Disciplinen erstreckten. Die staunende Bewunderung der ersten Mathematiker seiner Zeit erregte er dadurch, dass es ihm zuerst nach \Sperr{Gauss} in weiterem Umfange gelang, mit den Ergebnissen der modernen Arithmetik zu einer Zeit, wo erst sehr wenige ein volles Verständniss dafür gewonnen hatten, die Algebra und \NFolio{F104}{4}die Functionentheorie zu befruchten. »Die Verknüpfung dieser drei Zweige der Mathematik, sagt er in seiner akademischen \Go{de-F40}{Antrittsrede}, erhöht den Reiz und die Fruchtbarkeit der Untersuchung. Denn ähnlich wie bei den Beziehungen verschiedener Wissenschaften zu einander wird da, wo verschiedene Disciplinen einer Wissenschaft in einander greifen, die eine durch die andere gefördert und die Forschung in naturgemässe Bahnen geleitet.« Die Arithmetik, die bei \Sperr{Diophant} und \Sperr{Fermat} den Charakter einer unterhaltenden Denkübung, eines geistreichen Spieles trug, war nach den Vorarbeiten von \Sperr{Euler}, \Sperr{Lagrange} und \Sperr{Legendre} durch \Sperr{Gauss} zu dem Range einer Wissenschaft erhoben worden. Die Königin der Mathematik nannte sie der Fürst der Mathematiker, und sie verdiente diesen Titel nicht nur durch ihren hohen Rang, sondern auch durch die stolze Abgeschiedenheit, in der sie, fern von allen anderen Wissensgebieten, fern auch von den übrigen mathematischen Disciplinen thronte. Ihr machte das Genie von \Sperr{Gauss} in seiner Lehre von der Kreistheilung die Algebra tributpflichtig, ihr legte \Sperr{Jacobi's} siegreiche Kraft den unermesslichen Formelschatz der Theorie der elliptischen Functionen zu Füssen, in ihren Dienst zwang \Sperr{Dirichlet's} Scharfsinn die feinsten Grenzmethoden der Analysis. Diese sich selbst genügende Wissenschaft zur ersten Dienerin der Algebra und Functionentheorie erhoben zu haben, ist \Sperr{Kronecker's} unsterbliches Verdienst, dessen hohe Bedeutung erst jetzt allmählich anfängt, weiteren Kreisen zum Bewusstsein zu kommen, und dessen volle Würdigung nur von künftigen Geschlechtern zu erwarten ist. Einer erschöpfenden Darstellung seiner wissenschaftlichen Leistungen ist mein Können nicht gewachsen. Ich will aber versuchen, aus den schönsten Blüthen seines reichen Lebens einen Kranz zu winden, um ihn an dem unvergänglichen Denkmal, das er sich in den Schriften unserer Akademie gesetzt hat, niederzulegen, in dankbarer Erinnerung an die treue sorgliche Freundschaft, die er mir fünfundzwanzig Jahre lang geschenkt hat.

\Sperr{Leopold Kronecker} wurde am 7. December 1823 zu Liegnitz geboren. Sein Vater, ein kenntnissreicher und philosophisch gebildeter Kaufmann, legte auf eine sorgfältige Erziehung und einen gründlichen Unterricht seiner Kinder den höchsten Werth. Er liess seinen Sohn anfangs durch einen Hauslehrer unterrichten und brachte ihn dann auf eine Vorschule, die unter der Leitung des späteren Conrectors \Sperr{Werner} stand. Dieser vortreffliche Mann, an dem der junge \Sperr{Kronecker} mit der innigsten \NFolio{F104}{5}Verehrung hing, war auch später am Gymnasium sein Lehrer in der griechischen Sprache, der philosophischen Propädeutik und der christlichen Religion, worin er, obwohl nicht Christ, an dem Unterrichte Theil nehmen durfte. Einen noch nachhaltigeren Einfluss aber übte ein anderer seiner Lehrer auf seine Entwicklung aus, \Sperr{Kummer}, der damals noch in bescheidener Stellung am Gymnasium in Liegnitz wirkte. Schon früh erkannte er die hervorragende mathematische Begabung seines Schülers, und unter seiner Leitung begann dieser sehr bald in die höheren Theile der Analysis einzudringen.

In jeder Wissenschaft, der sich \Sperr{Kronecker} gewidmet hätte, würde er Bedeutendes geleistet haben. Seiner Vorliebe für das klassische, besonders das griechische Alterthum blieb er bis an sein Ende getreu. In der Jurisprudenz erwarb er sich ausgebreitete Kenntnisse, die er später, als zwei seiner Söhne sich diesem Studium zuwandten, noch erweiterte und vertiefte. Ich bin sicher, schrieb ihm bei einer Gelegenheit sein Freund \Sperr{Hermite}, dass Sie in der Politik oder Diplomatie den vollkommensten Erfolg gehabt hätten. Eine Frucht seiner finanzwissenschaftlichen Studien war die Broschüre, worin er gegen den Gesetzentwurf des Ministers \Sperr{Camphausen} über die Consolidation der preussischen Staatsanleihen ankämpfte.

Auf der Universität, die er im Jahr 1841 bezog, beschränkte er sich auch keineswegs auf sein Fachstudium. In Berlin hörte er \Sperr{Jacobi}, \Sperr{Steiner} und namentlich \Sperr{Dirichlet}, mit dem ihn bald nahe persönliche Beziehungen verbanden. In Bonn, wo er 1843 ein Semester zubrachte, spielte er bei der Gründung der Burschenschaft Fridericia eine hervorragende Rolle und zeigte durch seine thätige Mitwirkung bei der Abfassung ihrer Statuten seine früh entwickelte praktische Befähigung. Dann besuchte er ein Jahr lang die Universität Breslau, an die inzwischen \Sperr{Kummer} als Professor berufen war. Da dieser es nicht liebte, in seinen Vorlesungen von den neuesten Ergebnissen seiner Forschungen zu sprechen, so muss er seinen Schüler in privatem Umgange in die Tiefen der arithmetischen Speculationen eingeführt haben, die ihn gerade damals bewegten. Im Herbst 1844 kehrte \Sperr{Kronecker} wieder nach Berlin zurück, wo er nach einem Jahre promovirte.

Seine Dissertation de unitatibus complexis erregte durch ihre Resultate und Methoden bei \Sperr{Dirichlet} und \Sperr{Kummer} das höchste Interesse. Als \Sperr{Cauchy}, \Sperr{Jacobi} und \Sperr{Kummer} angefangen hatten, die Untersuchungen \NFolio{F104}{6}von \Sperr{Gauss} über complexe Zahlen auf allgemeinere aus Einheitswurzeln gebildete algebraische Zahlen auszudehnen, ergab sich das unerwünschte Resultat, dass in diesem Gebiete zwei Zahlen nicht immer einen grössten gemeinsamen Divisor besitzen, und dass Producte unzerlegbarer Factoren einander gleich sein können, ohne dass die Factoren einzeln übereinstimmen. Die Gleichheit solcher Producte konnte man daher immer nur durch besondere Kunstgriffe beweisen, zu denen namentlich der gehörte, durch Substitution gewisser rationalen Zahlen für die algebraischen die untersuchten Gleichungen in Congruenzen zu verwandeln. Mit den Methoden, solcher Schwierigkeiten Herr zu werden, beschäftigt sich auch ein grosser Theil von \Sperr{Kronecker's} Dissertation. Heute, wo uns durch \Sperr{Kummer's} scharfsinnige Schöpfung der idealen Zahlen alle jene Räthsel gelöst sind, muthet uns das Studium dieser Arbeit seltsam an, etwa wie eine Chemie ohne die atomistische Hypothese. Besonders bemerkenswerth ist der Beweis des Satzes, dass die Anzahl der Idealclassen in jedem Artbereiche eine endliche ist, ein Beweis, den \Sperr{Kronecker} schon früher \Sperr{Dirichlet} mitgetheilt hatte. Im zweiten Theile behandelt er das Problem, für Zahlen, die aus Einheitswurzeln gebildet sind, ein Fundamentalsystem conjugirter Einheiten aufzustellen. Durch Anwendung einer interessanten symbolischen Methode führt er die Aufgabe darauf zurück, ein System von unendlich vielen gebrochenen algebraischen Zahlen einer gewissen Gattung zu bestimmen, zu dem sämmtliche ganze Zahlen der Gattung gehören, und das sich durch Addition und Subtraction reproducirt, sowie dadurch, dass man die Zahlen des Systems mit allen ganzen Zahlen der Gattung multiplicirt. Nach \Sperr{Dedekind's} Terminologie nennen wir ein solches System von Zahlen heute ein Ideal und zwar speciell das Reciproke eines ganzen Ideals. \Sperr{Kronecker} zeigt, dass man immer zwei Einheiten finden kann, die mit ihren conjugirten zusammen ein Fundamentalsystem bilden, dass man sie aber in besonderen Fällen auf eine zurückführen kann. Das zugehörige Ideal nennen wir dann heute ein Hauptideal, und diese Zurückführung ist immer möglich, wenn alle idealen Zahlen jener Gattung wirklich sind. Ein Beispiel dafür, das \Sperr{Kronecker} schon früher \Sperr{Kummer} mitgetheilt hatte, liefert die Gattung der aus den siebenten Wurzeln der Einheit gebildeten Zahlen. Eine besondere Erwähnung verdient es aus dem Grunde, weil \Sperr{Kronecker's} Name zum ersten Male in der mathematischen Litteratur an der Stelle einer \NFolio{F104}{7}Arbeit von \Sperr{Kummer} erscheint, wo dieser die subtile Methode rühmt, wodurch der junge Student zu jenem schönen Ergebnisse gelangt war. So innig nun auch Methoden und Resultate der Dissertation mit der Theorie der idealen Zahlen zusammenhängen, so sagt doch \Sperr{Kronecker} selbst später, die Idee, die idealen Zahlen selbstständig zu betrachten und eine Begriffsbestimmung der Aequivalenz daran zu knüpfen, habe von seiner damaligen Auffassung der Divisoren weit abgelegen, und er habe bei seinen Arbeiten über complexe Zahlen in den Jahren 1843 bis 1846 zu einer solchen Erkenntniss nicht durchzudringen vermocht.

In seiner Dissertation kündigt \Sperr{Kronecker} einige kleinere Arbeiten an, die mit dem dort behandelten Gegenstande im engsten Zusammenhange stehen und von der Irreductibilität der Gleichung für die primitiven \(n\)ten Wurzeln der Einheit handeln. Es gelingt ihm diesen von \Sperr{Gauss} gefundenen Satz, an dessen Beweis so viele tüchtige Arithmetiker ihre Kräfte versucht haben, in einer höchst bedeutenden Weise zu verallgemeinern, indem er zeigt, jene Gleichung bleibe auch irreductibel, wenn dem Rationalitätsbereiche eine Wurzel einer algebraischen Gleichung adjungirt wird, deren Discriminante mit ihrer Discriminante keinen Theiler gemeinsam hat. Bei dieser Gelegenheit findet sich die erste Spur der wichtigen Rolle, welche die Discriminante einer Gleichung bei der Untersuchung ihrer Beziehungen zu anderen Gleichungen spielt, und jenes Resultat eröffnet einen Ausblick auf den noch wenig angebauten Theil der Arithmetik und Algebra, der von der Verwandtschaft der verschiedenen Gattungen algebraischer Grössen handelt.

Während der nächsten Jahre wurde \Sperr{Kronecker} durch mannigfache Beschäftigungen von seinen mathematischen Studien abgelenkt. Auf den Wunsch seines Vaters erlernte er die Landwirthschaft und verwaltete eine Zeit lang das der Familie gehörende Gut Neuguth in Schlesien. Als 1846 sein Onkel \Sperr{Lippmann Prausnitzer} starb, übernahm er die Liquidation des von diesem betriebenen Bankgeschäftes. Es lag nicht in seiner Natur, irgend eine Thätigkeit, die ihn interessirte, nur dilettantisch zu betreiben. Als Landwirth kümmerte er sich um jede Einzelheit des Betriebes und ritt in Wind und Wetter auf den Feldern umher. Als Kaufmann lernte er von Grund aus die doppelte Buchführung und wusste seine Aufgabe geschickt und gewandt zu erledigen. Aber obwohl er gerade in jenen Jahren körperlich leidend war, fand er doch im Drange der Geschäfte \NFolio{F104}{8}noch Musse, seine mathematischen Studien fortzusetzen und namentlich mit \Sperr{Kummer} durch eine eifrige wissenschaftliche Correspondenz in steter Beziehung zu bleiben. Ihm selbst kam es ausserordentlich zu statten, dass er durch die Gunst dieser Umstände langsam ausreifen konnte. Für die Mitstrebenden aber war es ein grosser Verlust, an seinem Entwicklungsgange nicht theilnehmen zu dürfen. Als er nach einem Schweigen von acht Jahren anfing die Früchte seiner Musse zu veröffentlichen, gab es unter seinen Fachgenossen kaum drei, die dem Fluge seiner Gedanken zu folgen vermochten.

Im Jahre 1848 heirathete er mitten in den Stürmen der Revolution \Sperr{Fanny Prausnitzer}, die Tochter seines Onkels, mit der er bis zu ihrem Tode in glücklichster Ehe lebte. Nach der Abwicklung der übernommenen Geschäfte siedelte er 1855 nach Berlin über, wohin in demselben Jahre sein Freund und Lehrer \Sperr{Kummer} als Professor berufen wurde. Er wünschte jetzt ausschliesslicher als bisher seiner Neigung für die Mathematik zu leben und fühlte das Bedürfniss mit seinen Fachgenossen in engeren Zusammenhang zu treten. \Sperr{Dirichlet} zwar folgte noch im gleichen Jahre einem Rufe nach Göttingen. Doch nahm \Sperr{Kronecker} so oft als möglich Gelegenheit mit ihm zusammenzutreffen und suchte durch einen regen Briefwechsel den persönlichen Umgang zu ersetzen. Trotz dieser innigen Beziehungen und trotzdem sich \Sperr{Kronecker} gern als Schüler von \Sperr{Dirichlet} bezeichnete, will es mir doch scheinen, als ob dieser grosse Forscher auf die Richtung seiner wissenschaftlichen Thätigkeit nicht in solchem Masse bestimmend gewirkt hat, wie man gewöhnlich annimmt. \Sperr{Dirichlet} selbst hat dies wohl empfunden, da er sich nur rühmt, \Sperr{Kronecker} in die \Sperr{unteren} Regionen \Sperr{einer} der Wissenschaften eingeführt zu haben, auf deren Höhe dieser als Meister einherschreite, und sich an seiner algebraischen Grösse völlig unschuldig erklärt. So weit \Sperr{Kronecker} Schüler war, war er der Schüler von \Sperr{Kummer}, und es ist keine Überschwänglichkeit, wenn er in der Widmung der Festschrift zu dessen fünfzigjährigem Doctorjubilaeum sagt, er verdanke \Sperr{Kummer} sein mathematisches Dasein, er verdanke ihm in der Wissenschaft, der er ihn früh zugewandt, wie in der Freundschaft, die er ihm früh entgegengebracht habe, einen wesentlichen Theil des Glückes seines Lebens. Auch hat \Sperr{Kummer} häufig in Ernst und Scherz seinem Stolz über diesen Schüler Ausdruck verliehen.

\NFolio{F104}{9}Nächst \Sperr{Kummer} aber gewann \Sperr{Weierstrass}, der im Jahre 1856 an das Berliner Gewerbeinstitut berufen wurde, den grössten Einfluss auf seine Entwicklung. Die Beziehungen dieser drei grossen Gelehrten, zu denen als vierter noch \Sperr{Borchardt} hinzutrat, wurden noch engere, nachdem \Sperr{Kronecker} im Jahre 1861 zum Mitgliede der Akademie gewählt worden war. Keinen grösseren Genuss gab es für ihn, als mit Fachgenossen seine Ansichten über mathematische Arbeiten oder Aufgaben auszutauschen. Unersättlich in seiner Lust an wissenschaftlichem Gespräch konnte er den, der ihm mit Verständniss zuhörte und auf seine Ideen einging, bis in die tiefe Nacht hinein festhalten, und wen er nicht zu überzeugen vermocht hatte, der durfte sicher sein, schon am nächsten Morgen ein Schreiben über den besprochenen Gegenstand vorzufinden. In der letzten Zeit hatte sich das enge Band, das diese Männer so viele Jahre umschlang, wohl etwas gelockert. Aber in dem Gedächtniss von \Sperr{Weierstrass} lebt noch in unverminderter Frische die Erinnerung an die Jahre, da er von \Sperr{Kronecker} gebend empfing und ihm empfangend gab, und wäre er nicht an sein Zimmer gefesselt, so würde er an dieser Stelle das Andenken des vor ihm dahingegangenen jüngeren Freundes so warm und so würdig feiern, wie es mir meine Kräfte leider nicht gestatten.

In einer Abhandlung, die \Sperr{Kummer} im Jahre 1846 der Akademie überreichte, legte er seine Entdeckung der idealen Zahlen, eine der tiefsten mathematischen Conceptionen aller Zeiten, in grossen Zügen dar, beseitigte durch einen genialen Gedanken von höchster Einfachheit die unüberwindlich scheinenden Hindernisse, die den Fortschritt der Theorie der algebraischen Zahlen zu hemmen schienen, schrieb der Arithmetik die Bahnen vor, in denen sich ihre Weiterentwicklung zu bewegen hatte, und eröffnete ihr die Möglichkeit, auf die übrigen mathematischen Disciplinen den nachhaltigsten Einfluss zu gewinnen. Unter den wenigen, die damals die Bedeutung dieses Gedankens voll zu würdigen wussten, stand in erster Reihe der junge Doctor \Sperr{Kronecker}, dessen Sinnen und Trachten zur Zeit auf den Feldbau und die Börse viel mehr gerichtet schien als auf arithmetische Speculationen. \Sperr{Kummer} hat seine Untersuchungen nicht über den Kreis der Zahlen ausgedehnt, die aus Wurzeln der Einheit gebildet sind. Obgleich er die Tragweite seiner Entdeckung recht gut erkannte, hatte es ihm, wie er mir einmal sagte, immer genügt, die allgemeine Idee im Speciellen zu schauen. \Sperr{Kronecker} dagegen fühlte bald das Bedürfniss, \NFolio{F104}{10}für beliebige Gattungen algebraischer Zahlen die idealen Primfactoren zu definiren, und dies gelang ihm mit Hülfe der von \Sperr{Schönemann} ausgeführten Theorie der höheren Congruenzen auf einem Wege, der trotz mancher Unvollkommenheit auch heute noch seiner Bequemlichkeit halber geschätzt wird. Seine Ergebnisse theilte er \Sperr{Kummer} und \Sperr{Dirichlet} 1858 in einer Arbeit über die allgemeinen complexen Zahlen mit, die er aber nie veröffentlicht hat. Damit hatte er sich jedoch ein Werkzeug geschaffen, das ausser seinen nächsten wissenschaftlichen Freunden nur er allein kannte und zu handhaben wusste. Mit dieser mächtigen Waffe ausgerüstet wandte er sich dem Studium der Algebra zu, angeregt wahrscheinlich durch die Veröffentlichung der Werke von \Sperr{Galois}, die im Jahre 1846 in \Sperr{Liouville's} Journal erfolgt war.

Der junge \Sperr{Gauss} hatte in der kritischen Einleitung seiner Dissertation, einer unerschöpflichen Fundgrube mathematischer Ideen, die Meinung ausgesprochen, nach den vergeblichen Bemühungen so vieler hervorragender Mathematiker sei doch wenig Hoffnung, die Gleichungen höherer Grade allgemein aufzulösen, und es werde mehr und mehr wahrscheinlich, dass es eine solche Auflösung überhaupt nicht gäbe. Nachdem \Sperr{Ruffini} und \Sperr{Abel} die Richtigkeit dieser Vermuthung bewiesen hatten, ergab sich für die Algebra das Problem, die speciellen Gleichungen zu ermitteln und zu charakterisiren, die sich auflösen, d. h. auf reine Gleichungen zurückführen lassen. Diese Eigenschaft besitzen nach \Sperr{Gauss} die Gleichungen, auf denen die Kreistheilung beruht. Den tieferen Grund dieser Erscheinung fand \Sperr{Abel} in den rationalen Beziehungen zwischen ihren Wurzeln, und er behandelte ausführlich die einfachste und wichtigste Classe der auflösbaren Gleichungen, die später von \Sperr{Kronecker} und \Sperr{Jordan} »\Sperr{Abel}'sche Gleichungen« genannt wurden. Die Betrachtung der rationalen Beziehungen zwischen den verschiedenen Wurzeln einer Gleichung ersetzte \Sperr{Galois}, den Spuren von \Sperr{Lagrange} und \Sperr{Cauchy} folgend, durch die Untersuchung der Vertauschungen unter den Wurzeln, die jene Beziehungen unverändert lassen, und ergründete so die Bedingungen für die Auflösbarkeit einer Gleichung, mit deren Erforschung sich auch \Sperr{Abel} erfolgreich beschäftigt hatte.

Das Fundament der Arbeiten von \Sperr{Abel} und \Sperr{Galois} bildet der von \Sperr{Gauss} in die Wissenschaft eingeführte Begriff der Irreductibilität, der in so fern relativ ist, als er die Festsetzung eines bestimmten Rationalitätsbereiches voraussetzt. Die Untersuchungen jener Algebraiker bezogen sich \NFolio{F104}{11}aber nur auf solche Eigenschaften der Gleichungen, die von der Wahl des Rationalitätsbereiches unabhängig sind. Aus der rein algebraischen Sphaere, in der sich diese Forscher bewegten, trat \Sperr{Kronecker} heraus, indem er sich das mehr arithmetische Problem stellte, für einen vorgeschriebenen Rationalitätsbereich alle auflösbaren Gleichungen zu ermitteln. Da aber jede solche auf eine Kette von \Sperr{Abel}'schen Gleichungen zurückgeführt werden kann, so bestand die erste und wichtigste Aufgabe in der Ergründung der durch diese definirten Irrationalitäten. In dem einfachsten Falle des absoluten Rationalitätsbereiches, der von den rationalen Zahlen allein gebildet wird, gelangte \Sperr{Kronecker}, indem er die \Sperr{Lagrange}'sche Resolvente einer \Sperr{Abel}'schen Gleichung in ihre idealen Primfactoren zerfällte und damit \Sperr{Kummer's} Zerlegung der Resolvente einer Kreistheilungsgleichung verglich, zu einem Resultate von erstaunlicher Einfachheit und vollendeter Schönheit, nämlich, dass sich in jenem Bereiche die Wurzeln aller \Sperr{Abel}'schen Gleichungen als rationale Functionen von Einheitswurzeln darstellen lassen. Nachdem er ferner den von \Sperr{Gauss} eingeführten Begriff der Perioden von Einheitswurzeln in der weitgehendsten Art verallgemeinert hatte, gelang es ihm die Wurzeln aller \Sperr{Abel}'schen Gleichungen vollständig darzustellen. Später hat er seine Untersuchungen durch die Einführung des Begriffs der Composition der \Sperr{Abel}'schen Gleichungen vereinfacht. Zur Aufstellung aller dieser Gleichungen genügt es dann die einfachsten anzugeben, aus denen sich alle andern componiren lassen, in ähnlicher Weise, wie sich jede ganze Zahl aus Einheiten und Primfactoren zusammensetzen lässt.

\Sperr{Kronecker} hat seine Untersuchungen auch auf allgemeinere Rationalitätsbereiche ausgedehnt, namentlich auf solche, die eine Quadratwurzel aus einer rationalen Zahl enthalten, vielleicht auch auf solche, die beliebig viele Quadratwurzeln umfassen. An verschiedenen Stellen seiner Schriften und in mündlichen Unterredungen hat er angedeutet, dass hier die singulären Moduln der elliptischen Functionen dieselbe Rolle spielen, wie in dem absoluten Rationalitätsbereiche die Einheitswurzeln. Dies Resultat schien ihm besonders darum von Bedeutung, weil es einen rein algebraischen Zugang zu jenen merkwürdigen Irrationalitäten eröffnet, die ursprünglich aus der Theorie der elliptischen Transcendenten in ähnlicher Weise erhalten waren, wie die Einheitswurzeln aus der Theorie der Kreisfunctionen.

\NFolio{F104}{12}Auf die singulären Moduln der elliptischen Functionen wurde \Sperr{Kronecker's} Aufmerksamkeit durch die Bemerkung von \Sperr{Abel} gelenkt, diese Grössen schienen sich alle durch Wurzelausziehung berechnen zu lassen. Nach einem Beweise dafür suchend entdeckte er eine der wunderbarsten Wechselbeziehungen zwischen der Analysis und der Arithmetik. \Sperr{Gauss} hatte in der fünften Section seines arithmetischen Meisterwerkes die Lehre von den binären quadratischen Formen im Zusammenhange behandelt und namentlich durch die Theorie der Composition bereichert. Mehr als zwanzig Jahre nach dem Erscheinen jenes Buches galt \Sperr{Dirichlet} als der einzige, der besonders diesen Theil des Werkes vollständig bewältigt hatte. Nun fand \Sperr{Kronecker}, dass zu jedem Satze, den \Sperr{Gauss} über die Formen negativer Determinante aufgestellt hatte, ein Satz in der Theorie der elliptischen Functionen mit singulärem Modul gehört. Ohne Zweifel wurde ihm diese interessante Entdeckung wesentlich erleichtert durch die fasslichere, für die Anwendungen geschmeidigere Form, in die \Sperr{Kummer} mittelst seiner Idealtheorie die starre Compositionslehre von \Sperr{Gauss} umgegossen hatte.

Jeder Classe primitiver positiver quadratischer Formen entsprechen sechs singuläre Moduln, oder einfacher eine bestimmte Invariante und jeder singulären Invariante eine bestimmte Formenclasse. Ist eine Classe unter einer anderen enthalten, so ist die Invariante der letzteren durch die der ersteren rational ausdrückbar. Die Invarianten, die den sämmtlichen verschiedenen primitiven Classen einer bestimmten Determinante zugehören, sind die Wurzeln einer algebraischen Gleichung mit rationalen Coefficienten, und diese Gleichung, deren Grad der Classenanzahl gleich ist, ist nach Adjunction der Quadratwurzel aus der Determinante eine \Sperr{Abel}'sche. Jeder Formenclasse entspricht nicht nur eine bestimmte Wurzel der Classengleichung, sondern auch eine rationale Function, deren Werth für irgend eine Wurzel der Classengleichung einer andern ihrer Wurzeln gleich ist. Und zwar ist die Classe der letzteren Wurzel aus der Classe der ersteren und der Classe der rationalen Function componirt. Die von den Formenclassen einer Determinante gebildete Gruppe ist daher der Gruppe der Classengleichung isomorph. Adjungirt man dem Rationalitätsbereiche die Quadratwurzeln aus den verschiedenen Primfactoren der Determinante, so zerfällt die Classengleichung in Factoren gleichen Grades, deren jeder für die Invarianten der Classen eines Formengeschlechtes verschwindet. Wendet \NFolio{F104}{13}man auf eine elliptische Function mit singulärem Modul eine Transformation an, deren Grad durch eine Form der zugehörigen Determinante darstellbar ist, so ist der dabei auftretende Multiplicator eine algebraische Zahl. Dieselbe vertritt dem quadratischen Gattungsbereiche, der durch die Quadratwurzel aus der Determinante bestimmt ist, associirt die Stelle eines idealen Factors des Transformationsgrades. Die grösste Schwierigkeit bot der Beweis für die Irreductibilität der Classengleichung. Nach manchen verfehlten Versuchen überwand sie \Sperr{Kronecker} endlich durch die Bestimmung der idealen Primzahlen in dem durch die Wurzeln der Classengleichung definirten Rationalitätsbereiche und mittelst der interessanten Entdeckung, dass die Dichtigkeit der idealen Primzahlen ersten Grades in jedem Rationalitätsbereiche dieselbe ist.

Diese Correspondenz zwischen zwei Theorien, die sich aus so verschiedenen Wurzeln unabhängig von einander entwickelt haben, möchte man fast aus einer praestabilirten Harmonie erklären, gleichwie der Stifter unserer Akademie, dessen Andenken wir heute feiern, die Übereinstimmung der inneren Vorgänge in seinen Monaden. Unser berühmtes auswärtiges Mitglied, der französische Mathematiker \Sperr{Hermite}, dem die Theorie der elliptischen Functionen so viele Bereicherungen und Vereinfachungen verdankt, giebt seiner Überraschung über diese ungeahnten Beziehungen zwischen zwei so entfernten mathematischen Disciplinen Ausdruck, indem er sagt: »In der Wissenschaft und besonders in der unsrigen sind wir ebenso Diener wie Herren. Wir wirken an einem Werke, das uns erst später in seinem gesammten Zusammenhange offenbart werden wird, und von dem uns nur die Theile bekannt sind, welche uns augenblicklich beschäftigen und sich in unseren Händen befinden. Wir müssen uns führen lassen und eine Richtung unserer Bemühungen annehmen, deren Princip ausser uns und über uns ist. Die Theorie der elliptischen Functionen hat in keiner Weise die Arithmetik zum Gegenstande gehabt. Es ist das unsterbliche Verdienst \Sperr{Jacobi's} und nach ihm \Sperr{Kronecker's}, beobachtet und erkannt zu haben, dass sie das gab, was man nicht erwartete, indem sie auf einem neuen Wege zu den tiefsten Eigenschaften der Zahlen führte.«

Bei \Sperr{Kronecker's} Untersuchungen über die singulären Moduln ergab sich ein Nebenresultat, das, obschon theoretisch von geringerer Bedeutung als die obigen Ergebnisse, doch die grösste Bewunderung der Arithmetiker \NFolio{F104}{14}erregte und eine umfangreiche Litteratur hervorrief. Setzt man in der Modulargleichung den transformirten Modul dem ursprünglichen gleich, so erhält man eine Gleichung mit einer Unbekannten, die das Product mehrerer Classengleichungen ist, jede zu einer Potenz erhoben, deren Exponent gleich der Anzahl der Darstellungen des Transformationsgrades durch die Hauptform der betreffenden Determinante ist. Durch Berechnung des Grades jener Gleichung und ähnlich erhaltener Gleichungen gelangte \Sperr{Kronecker} daher zu linearen Relationen zwischen den Anzahlen der Classen verschiedener Determinanten, deren Werthe eine arithmetische Progression zweiter Ordnung bilden, Relationen, die auch merkwürdig sind durch die in ihnen auftretenden neuen zahlentheoretischen Functionen, wie z. B. die Summe der Divisoren einer Zahl, die grösser sind als ihre Quadratwurzel. Die Theorie der elliptischen Functionen führt so zu Formeln für die Berechnung der Classenanzahl, so verschieden von den berühmten Resultaten von \Sperr{Dirichlet}, dass es noch nicht gelungen ist, die beiden Ergebnisse auf einander zurückzuführen. Mit ihrer Hülfe konnte \Sperr{Kronecker} Summen von Potenzreihen, deren Coefficienten von Classenanzahlen abhängen, durch elliptische Functionen ausdrücken. Für diese interessanten Relationen fand \Sperr{Hermite} einen neuen Beweis, indem er den Begriff der Classe durch den der reducirten Form ersetzte. Andererseits suchte \Sperr{Kronecker} die Classenzahlrelationen auf rein arithmetischem Wege zu beweisen. Denn gerade das Wunderbare, das den mit Hülfe der Analysis erlangten Resultaten anhaftet, betrachtete er als einen Fingerzeig dafür, dass die natürliche Quelle der Erkenntniss noch nicht gefunden war. Die Formeln, in denen die oben erwähnten zahlentheoretischen Functionen nicht vorkommen, erhielt er sehr einfach durch Vergleichung der bekannten Anzahlen der Darstellungen einer Zahl durch eine Summe von drei und von vier Quadraten. Zu den anderen Relationen aber führte ihn schliesslich die Einsicht, dass die in ihnen auftretenden Summen von Classenzahlen auch die Bedeutung von Classenzahlen haben für bilineare Formen von zwei Reihen von je zwei Variabeln, falls man die Substitutionscoefficienten passend gewählten Congruenzbedingungen nach dem Modul 2 unterwirft. Die Verallgemeinerung der Unterscheidung von \Sperr{Gauss} zwischen eigentlicher und uneigentlicher Aequivalenz war immer eine seiner Lieblingsideen, und er hat es \Sperr{Eisenstein} stets zum Vorwurfe gemacht, in der Theorie der quadratischen Formen mehrerer Variabeln \NFolio{F104}{15}den Begriff der Classe zu oberflächlich gefasst zu haben, so dass sich in den verschiedenen Classen eine verschiedene Formendichtigkeit ergeben hätte. In welcher Weise man aber diesem Mangel abhelfen könnte, darüber hat er sich nie deutlich ausgesprochen.

\Sperr{Kronecker's} Entdeckungen in der Theorie der elliptischen Functionen blieben anfangs den meisten Mathematikern ebenso unzugänglich wie seine algebraischen Arbeiten. Noch im Jahre 1870 musste einer der vielseitigsten Kenner der Algebra, \Sperr{Camille Jordan}, darauf verzichten, in sein grosses Werk über die Substitutionentheorie diese Ergebnisse aufzunehmen, »ces beaux théorèmes qui font maintenant l'envie et le désespoir des géomètres«. Erst \Sperr{Dedekind} wusste sich einen Weg zu jenen tief verborgenen Sätzen zu bahnen, nachdem es seinen beharrlichen Anstrengungen gelungen war, eine wegen ihrer lückenlosen Folgerichtigkeit und ausnahmslosen Gültigkeit nicht minder als wegen ihrer classischen Einfachheit bewunderungswürdige Theorie der idealen Zahlen zu schaffen, sowie auch zu der Lehre von den Modulfunctionen einen von der Theorie der elliptischen Transcendenten unabhängigen Zugang zu eröffnen. Ein besonders anerkennenswerthes Verdienst aber hat sich \Sperr{Heinrich Weber} dadurch erworben, dass er, ähnlich wie einst \Sperr{Camille Jordan} die \Sperr{Galois}'schen Arbeiten, \Sperr{Kronecker's} Untersuchungen commentirt und vervollständigt hat.

\Sperr{Kronecker} selbst zögerte lange, dem dringenden Wunsche der Fachgenossen nach einer ausführlichen Darstellung seiner Methoden zu entsprechen. Als er sich endlich bei Gelegenheit von \Sperr{Kummer's} fünfzigjährigem Doctorjubilaeum dazu entschloss, seine »Grundzüge einer arithmetischen Theorie der algebraischen Grössen« zu veröffentlichen, hatte er die Erwartungen so hoch gespannt, dass man sich fast ein wenig enttäuscht fühlte. Man wusste, dass sich jeder Gattung algebraischer Zahlen eine höhere associiren lässt, worin sich die Grössen als wirkliche darstellen lassen, die in dem niederen Gebiete als ideale erscheinen; man wusste auch, dass \Sperr{Kronecker} für die quadratischen Gattungsbereiche jene höheren Gattungen in dem Bereiche der singulären Moduln gefunden hatte. Kenner der Zahlentheorie vermutheten daher, es möchte ihm gelungen sein, die Frage der zu associirenden Gattungen allgemein zu ergründen. Er gesteht selbst ein, er habe geglaubt, seine Arbeiten über die complexen Zahlen nicht eher veröffentlichen zu sollen, als bis er ihnen durch die Erledigung \NFolio{F104}{16}jener Frage den eigentlichen Abschluss zu geben vermocht hätte. Vielleicht ist in der That die Association höherer Gattungen für die Behandlung der algebraischen Zahlen nicht das einfachste Mittel, sondern nur das erstrebenswerthe höchste Ziel. Das Hülfsmittel, dessen sich \Sperr{Kronecker} zur Definition der idealen Grössen bedient, besteht in der methodischen Anwendung der unbestimmten Coefficienten. Die Unvollkommenheiten, die sich beim Gebrauche der Functionen \Sperr{einer} Variabeln zeigen, überwindet er durch Benutzung mehrerer Veränderlichen. Statt höhere Gattungen algebraischer Irrationalitäten zu associiren, erweitert er die Dimension des ursprünglichen Grössenbereiches durch die Association von Formen mehrerer Unbestimmten. Indem er bei der Division die primitiven Formen wie Einheiten behandelt, wird er in den Stand gesetzt, die idealen Zahlen fast ohne jede Symbolik darzustellen. Wesentlich neue Gesichtspunkte aber giebt er für die Rationalitätsbereiche, die nicht nur aus Zahlen oder Functionen einer Variabeln bestehen, sondern mehrere unabhängige Veränderliche enthalten. Auch hier kann er die ganzen Grössen des Bereiches durch eine endliche Anzahl darstellen, nur ist die Anzahl der Elemente eines Fundamentalsystems gewöhnlich grösser als die Ordnung der Gattung. An die Stelle der Fundamentaldiscriminante tritt daher die Discriminantenform. Der grösste gemeinsame Divisor mehrerer ganzen Grössen eines solchen Bereiches ist nicht das einzige ihnen gemeinsame, er ist nur ihr gemeinsamer Divisor erster Stufe. Sie können aber ausserdem Divisoren höherer Stufen gemeinsam haben, und die Aufgabe ihrer Ermittlung hängt mit dem Probleme der allgemeinen Eliminationstheorie zusammen.

\Sperr{Kronecker} hat seine Methoden zur Untersuchung und Darstellung der ganzen Grössen einer Gattung schon früh auf die ganzen algebraischen Functionen einer Variabeln angewendet. Auf diesem Wege kann man, wie später auch \Sperr{Dedekind} und \Sperr{Weber} gefunden und mit so grossem Erfolge ausgeführt haben, die algebraischen Grundlagen von \Sperr{Riemann's} Theorie der \Sperr{Abel}'schen Functionen rein algebraisch in einer Allgemeinheit entwickeln, die alle besonderen Fälle umfasst. \Sperr{Riemann} hatte sich in seiner von ganz anderen Principien ausgehenden Darstellung auf einen gewissen regulären Fall beschränkt, von dem er die übrigen als Grenzfälle betrachtete. Es gewährte daher \Sperr{Kronecker} eine besondere Genugthuung, dass es ihm gelang durch eine algebraische Transformation jedes Gebilde auf ein reguläres zurückführen\Sic{f759}.

\NFolio{F104}{17}Nach der ausführlichen Schilderung der bedeutendsten Entdeckungen von \Sperr{Kronecker}, die den Zusammenhang der Arithmetik mit der Algebra und der Theorie der elliptischen Functionen betreffen, muss ich mich nun bei der Darstellung seiner übrigen Leistungen kürzer fassen. In seinen algebraischen Untersuchungen über die Abhängigkeit der Irrationalitäten vom Affecte der Gleichungen fand er, die allgemeine Gleichung fünften Grades lasse sich nach Adjunction der Quadratwurzel aus ihrer Discriminante auf eine Gleichung sechsten Grades zurückführen, bei der zwischen den Quadratwurzeln aus ihren Wurzeln drei lineare Relationen bestehen. Da die Gleichung, die \Sperr{Jacobi} bei der Transformation fünfter Ordnung der elliptischen Functionen für den Multiplicator erhalten hatte, jene Eigenschaft besitzt, gelang es ihm, die allgemeine Gleichung fünften Grades mit Hülfe der elliptischen Functionen aufzulösen. Zu demselben Resultate kam auf einem anderen Wege \Sperr{Hermite}, indem er an den Satz von \Sperr{Galois} anknüpfte, dass die Modulargleichungen sechsten, achten und zwölften Grades Resolventen von einem um eins kleineren Grade besitzen. Da die Modulargleichung nur von einem Parameter abhängt, so musste \Sperr{Hermite} die allgemeine Gleichung fünften Grades in eine solche transformiren, die nur einen Parameter enthält. Das lässt sich aber nur mit Hülfe irrationaler Resolventen erreichen. Will man, wie \Sperr{Abel} bei der Auflösung der Gleichungen durch Wurzelausdrücke, nur rationale Resolventen anwenden, so kann man, wie \Sperr{Kronecker} gezeigt hat, die Gleichung fünften Grades nur auf eine solche mit zwei Parametern zurückführen.

Da die Untersuchung der elliptischen Functionen mit singulären Moduln \Sperr{Kronecker} zu so ausserordentlich interessanten Resultaten geführt hatte, so ermunterte ihn \Sperr{Weierstrass}, seine Forschungen auf die complexe Multiplication der Thetafunctionen mehrerer Variabeln auszudehnen. Auf diesem Gebiete, wo man ihm auch den Beweis dafür verdankt, dass sich alle canonischen Periodensysteme aus einem durch Zusammensetzung einer bestimmten Anzahl elementarer Transformationen erhalten lassen, vermochte er zwar nicht weit vorzudringen, aber es gelang ihm doch zu zeigen, wie man die Parameter einer Thetafunction findet, die eine complexe Multiplication zulässt. Bei dieser Frage wie bei vielen anderen Untersuchungen spielen die Bedingungen eine wichtige Rolle, unter denen sich zwei Schaaren von quadratischen oder bilinearen Formen in einander transformiren lassen. \Sperr{Weierstrass} hatte diese Aufgabe im Jahre 1858 \NFolio{F104}{18}dadurch gelöst, dass er die Formenschaar in ein Aggregat elementarer Schaaren transformirte, die eine weitere Zerlegung nicht mehr zulassen. Da ihm aber das Manuscript seiner Arbeit auf einer Reise abhanden kam, wurde ihm die Beschäftigung mit dem Gegenstande so verleidet, dass er erst nach zehn Jahren wieder zu ihr zurückkehrte, dann aber die Untersuchung auf einem völlig verschiedenen, ganz directen Wege in Angriff nahm. Die Mittheilung, die er darüber der Akademie machte, erregte \Sperr{Kronecker's} Interesse im höchsten Grade. Er versuchte sogleich, die Resultate auf den von \Sperr{Weierstrass} bei Seite gelassenen Fall auszudehnen, wo die Determinante der Formenschaar identisch verschwindet. Indem er die analytischen Methoden durch mehr arithmetische ersetzte, kam er wieder auf das ursprüngliche \Sperr{Weierstrass}'sche Verfahren der Transformation einer Schaar in eine Summe elementarer Schaaren zurück. Auch dehnte er seine Untersuchungen auf bilineare Formen aus, bei denen beide Reihen von Variabeln cogredienten Transformationen unterworfen werden. Noch in seinen letzten Jahren hat er sich mit diesem Gegenstande beschäftigt, und in seinem Nachlasse befindet sich eine grössere Arbeit, worin er über die algebraische Reduction der Schaaren hinausgehend eine rein arithmetische Behandlung des Problems unternommen hat.

Eine andere Reihe von Arbeiten, zu denen ihn \Sperr{Weierstrass} anregte, betraf die Ausdehnung der Integralformel, die \Sperr{Cauchy} für die Anzahl der Wurzeln einer Gleichung in einem beliebig begrenzten Bereiche gegeben hatte, auf Systeme von Gleichungen mit mehreren Unbekannten. Er wurde dabei auf den wichtigen Begriff der Charakteristik eines Functionensystems geführt, der einerseits mit dem \Sperr{Sturm}'schen Satze, andererseits mit Betrachtungen von \Sperr{Gauss} aus der Analysis situs im engsten Zusammenhange steht. Weiter gelang es ihm, die berühmte allgemeine Integralformel von \Sperr{Cauchy} auf Potentialfunctionen von beliebig vielen Variabeln zu übertragen.

Durch seine Wahl zum Mitgliede der Akademie hatte er das Recht erlangt, an der Universität Vorlesungen zu halten, wovon er den ausgiebigsten Gebrauch machte. Es hatte aber keinen Reiz für ihn, die Theile der Wissenschaft vorzutragen, die bereits zu einem gewissen Abschluss gelangt sind. Gewöhnlich pflegte er sehr bald die gebahnten Pfade zu verlassen und seinen Zuhörern seine neuesten Ergebnisse zu übermitteln, auch auf die Gefahr hin, dass sie noch nicht völlig ausgereift waren. Nicht selten trug er am Morgen Resultate vor, die er erst in der Nacht \NFolio{F104}{19}vorher gefunden hatte. Wurden seine Vorlesungen dadurch auch ungemein anregend, so war es doch dem Treppenverstand oft nicht möglich, ihm in seinem raschen kühnen Aufsteigen zu folgen. Den Gegenstand seiner Vorlesungen bildeten die Zahlentheorie, die algebraischen Gleichungen, die Determinantentheorie und die bestimmten Integrale. Ein grosser Theil seiner Arbeiten entstand im unmittelbaren Anschluss an die Vorlesungen, namentlich durch sein unablässiges Bemühen, die bekannten Theorien zu vereinfachen und von einer neuen Seite zu beleuchten.

So wird er nicht müde, immer andere Modificationen der Beweise für das Reciprocitätsgesetz der quadratischen Formen aufzuspüren und die verschiedenen Beweise mit einander zu vergleichen und zu verknüpfen; so sinnt er auf eine möglichste Ausnutzung der analytischen Methoden, deren Einführung in die Lehre von den quadratischen Formen \Sperr{Dirichlet's} unsterbliches Verdienst ist. So sucht er immer tiefer in die grossartige Einfachheit der Principien einzudringen, aus denen \Sperr{Dirichlet} die Theorie der Einheiten für einen beliebigen Artbereich geschöpft hatte, und dieselben für die näherungsweise ganzzahlige Auflösung linearer Gleichungen fruchtbar zu machen. Dabei schafft er die fundamentalen Begriffe des absoluten Ranges und des Rationalitätsranges eines Systems linearer Gleichungen, mittelst deren er die Sätze von \Sperr{Riemann} und \Sperr{Weierstrass} über die Perioden der Functionen schärfer formuliren kann. Auf die Bestimmung der Anzahl der Classen, in welche die idealen Zahlen einer Gattung zerfallen und auf die Erforschung der Eigenschaften dieser Zahl kommt er wiederholt zurück, nicht nur für den von \Sperr{Kummer} behandelten Fall der Kreistheilung, sondern auch für beliebige Gattungen. Diese Aufgabe bildet eins der höchsten Probleme der modernen Zahlentheorie. Für ihre Lösung, von der wir noch sehr weit entfernt sind, scheint, wie \Sperr{Dedekind} sagt, eine viel genauere Ausbildung der Theorie der transcendenten Functionen erforderlich zu sein. Nach mündlichen Äusserungen \Sperr{Kronecker's} soll die Theorie der \Sperr{Jacobi}'schen Functionen mehrerer Variabeln die zur Erledigung jenes Problems nothwendigen Hülfsmittel darbieten.

In der Algebra ist es der \Sperr{Sturm}'sche Satz und seine Beziehung zum Trägheitsgesetz der quadratischen Formen, die er genauer zu ergründen sucht. Beständig feilt er an der Theorie der symmetrischen Functionen, und indem er \Sperr{Cauchy's} Reduction einer ganzen Function der Wurzeln einer Gleichung verallgemeinert, beweist er für jede Gattung ganzer \NFolio{F104}{20}Functionen der Wurzeln die Existenz eines Fundamentalsystems, bei dem die Anzahl der Elemente der Ordnung der Gattung gleich ist. Für ganze Functionen mehrerer Variabeln stellt er eine ebenso einfache wie fruchtbare Interpolationsformel auf und gelangt mit ihrer Hülfe zu einem strengen Beweise für \Sperr{Jacobi's} Relationen zwischen den Werthen, die einem System algebraischer Gleichungen genügen.

An dem Ausbau der Determinantentheorie bleibt er unausgesetzt thätig. Die Verbesserungen, die das Lehrbuch seines Freundes \Sperr{Baltzer} in jeder folgenden Auflage bringt, sind der Mehrzahl nach auf seine Anregung zurückzuführen. Für eine Schwierigkeit, die man in der Lehre von den quadratischen Formen mehr umgangen als überwunden hatte, findet er den letzten Grund in der vorher nicht bemerkten Existenz von linearen Relationen zwischen den Subdeterminanten eines symmetrischen Systems.

In der Lehre von den bestimmten Integralen sind es neben der Potentialtheorie namentlich die von \Sperr{Paul du Boys-Reymond\Sic{f760}} unternommenen subtilen Untersuchungen, an denen er rathend und mitschaffend den regsten Antheil nimmt.

Seine Thätigkeit an der Universität wurde mit der Zeit immer umfangreicher, besonders seitdem er 1883 wegen der zunehmenden Kränklichkeit \Sperr{Kummer's} eingewilligt hatte eine ordentliche Professur zu übernehmen. Schon im Jahre 1868 hatte ihm die Universität Göttingen die Stelle angetragen, an der \Sperr{Gauss}, \Sperr{Dirichlet} und \Sperr{Riemann} gewirkt hatten, aber trotz der Bemühungen \Sperr{Wilhelm Weber's} konnte er sich nicht entschliessen, den Freundesbund und Wirkungskreis an der Berliner Universität und Akademie zu verlassen. In einem Alter, wo andere anfangen sich nach Ruhe zu sehnen, schien seine Arbeitskraft noch zu wachsen, und der Gedanke, dass auch seinem ungebrochenen Schaffensdrange nur eine endliche Spanne zur Bethätigung gegeben wäre, spornte ihn nur dazu an, immer höhere Anforderungen an seine Leistungsfähigkeit zu stellen. Den gesammten Inhalt der mathematischen Erkenntniss gedachte er in Arithmetik aufzulösen, an den Grundfesten der Analysis glaubte er rütteln zu müssen, den Grenzprocess wollte er aus der Grössenforschung verbannen, und trotzdem diese Ideen bei seinen Fachgenossen mehr Widerspruch als Beifall fanden, liess er nicht ab sie durch Wort und Schrift zu vertreten. Im Jahre 1880 übernahm er nach \Sperr{Borchardt's} \NFolio{F104}{21}Tode, zunächst mit \Sperr{Weierstrass} zusammen, später allein die Redaction des von \Sperr{Crelle} gegründeten Journals für Mathematik. Bald darauf begann er im Auftrage der Akademie die Herausgabe der gesammelten Werke \Sperr{Dirichlet's}, und sein strenger Ordnungssinn konnte sich nicht genugthun in der Beobachtung der peinlichsten Sorgfalt, die er dem Andenken des gefeierten Meisters schuldig zu sein glaubte. In den letzten Jahren fasste er den Plan, selbst eine Gesammtausgabe seiner Abhandlungen und Vorlesungen zu veranstalten. Dabei hörte er nicht auf, von den neuesten Ergebnissen seiner Forschungen sowohl wie aus dem reichen Schatze seiner früheren Entdeckungen Mittheilung über Mittheilung zu machen. Da traf ihn mitten im frischen Schaffen und kühnen Entwerfen der schwere Schlag seine Gattin zu verlieren, und selbst das Princip seines Lebens, die rastlose Arbeit, vermochte seine Verzweiflung über den unersetzlichen Verlust nicht zu lindern. Wenige Monate später erlag er am 29. December 1891 einem Anfalle von Bronchitis.

Meine Darstellung seiner Verdienste um die Mathematik wäre unvollständig, wollte ich nicht auch des massgebenden Einflusses gedenken, den er im Leben der deutschen und zum Theil auch der fremden Hochschulen ausübte. Seine völlig unabhängige Lage als reicher Privatmann machte ihn für eine solche Vertrauensstellung besonders geeignet, seine enge Verbindung mit \Sperr{Kummer} und \Sperr{Weierstrass} und sein eigenes wissenschaftliches Ansehen gaben seinem Urtheile den nöthigen Nachdruck, seine Geschäftsgewandtheit und Personenkenntniss erhöhten den Werth seiner Rathschläge. Junge Talente zu entdecken und mit allen Kräften zu fördern bereitete ihm die grösste, reinste Freude. Mit allen hervorragenden Fachgenossen des Inlandes und Auslandes war er persönlich bekannt; die jüngeren waren zum grössten Theile seine Schüler gewesen, mit den älteren knüpfte er auf seinen zahlreichen Reisen in Frankreich, Italien, England, Schweden Beziehungen an, die er durch einen fleissigen Briefwechsel lebendig zu erhalten wusste. Die meisten aber hatten auch seine Gastfreundschaft genossen in dem schönen Hause, durch dessen Erwerb er nicht nur seinen Angehörigen und Freunden, sondern auch der gesammten mathematischen Welt einen sichtbaren Vereinigungspunkt geschaffen hatte. »Bellevuestrasse 13« hatte in der grossen mathematischen Familie denselben heimeligen Klang, wie einst im \Sperr{Mendelssohn}'schen Kreise »Leipzigerstrasse 3«. Wenn sich \Sperr{Kronecker} mit einer auserwählten Schaar seiner Zuhörer in dem \NFolio{F104}{22}hinter dem Hause liegenden Garten erging, glaubte er sich in die Zeiten der Akademie von Athen zurückversetzt. Wer einmal zu diesem Hause Eingang gefunden hatte, der lenkte seine Schritte immer wieder vertrauensvoll dahin, wenn er in Fragen der Wissenschaft oder in des Lebens Nöthen Rath oder Hülfe gebrauchte, nicht allein, weil dort ein scharfsinniger, erfindungsreicher Gelehrter, ein kluger, welterfahrener Mann wohnte, sondern vornehmlich, weil des Mannes Ohr jedem Anliegen jeder Zeit offen stand. Mochte er mit Arbeiten überhäuft sein, mochte er selbst kränkelnd der Schonung bedürfen, nichts hielt ihn ab, auch den geringsten, der an seine Thür klopfte, anzuhören und ihm, so weit er konnte, beizustehen. In dieser wohlwollenden Theilnahme, in dieser unermüdlichen Hülfsbereitschaft, in dieser praktischen Opferwilligkeit offenbarte sich die tiefe schlichte Herzensgüte des grossen Gelehrten. Selbst in unserem raschlebenden Geschlecht wird die Lücke, die sein Scheiden riss, noch lange empfunden werden, in der Familie, wo er einem Patriarchen gleich waltete, an der Universität, wo er mit vollster Hingebung wirkte, vor allem aber an der Akademie, deren Pflichten zu erfüllen seinen Neigungen die innigste Befriedigung gewährte.

\selectlanguage{german}\frenchspacing
\UnitStart{F41}{1}{1894a. Elementartheiler der Determinanten}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1894, pp.~31–44}
\NFolio{F41}{31}\ChapTitle{Über die Elementartheiler der Determinanten.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Bei Gelegenheit der Herausgabe seiner gesammelten Werke lenkte \textsc{Weierstrass} meine Aufmerksamkeit von neuem auf die Stelle seiner Arbeit »Zur Theorie der bilinearen und quadratischen Formen« (Monatsberichte 1868), wo er durch eine vorläufige Umgestaltung der gegebenen Form ihre \textsc{Jacobi}'sche Transformation vorbereitet. Er erreicht dadurch, dass für jeden Werth von \(r\) die aus den letzten \(r\) Zeilen und Spalten ihrer Determinante gebildete Unterdeterminante einen bestimmten Linearfactor \(p\) in keiner höheren Potenz enthält wie irgend eine andere Unterdeterminante \(r\)\textsuperscript{ten} Grades. Der Beweis dafür, dass eine solche Umformung einer quadratischen Form stets möglich ist, bot erhebliche Schwierigkeiten dar. Dieser Umstand bewog schliesslich \textsc{Stickelberger} (\textsc{Crelle}'s Journal Bd. 86), das Verfahren von \textsc{Weierstrass}, und zwar ohne Benutzung neuer Hülfsmittel, lediglich durch eine geschickte Umstellung der Beweisstücke, so zu modificiren, dass jene Schwierigkeit vermieden wurde. Dabei ging aber ein wesentlicher Vorzug der ursprünglichen Darstellung verloren. Hier werden nämlich die invarianten Elementartheiler der Determinante gleich von vorn herein in die Rechnung eingeführt; dort aber wird die Form zunächst in eine Normalform übergeführt, die in lauter elementare, unzerlegbare Schaaren zerfällt, und erst dann wird aus der Invarianz der Elementartheiler die Übereinstimmung ihrer Exponenten mit den Rangzahlen jener Schaaren erschlossen.

Später habe ich (\textsc{Crelle}'s Journal Bd. 88 S. 116) darauf aufmerksam gemacht, dass man die Möglichkeit jener vorläufigen Umgestaltung mittelst eines Satzes darthun kann, den H. \textsc{Stephen Smith} (Phil. Trans. vol. 151 p. 318; Proc. of the London math. soc. vol. IV p. 237) gefunden hat, und für den ich dort einen neuen Beweis entwickelt habe. Aber sowohl dieser Beweis, wie der von \textsc{Smith} beruht auf der Betrachtung einer durch \Sperr{arithmetische} Methoden erhaltenen Normalform. Nur ist sie bedeutend einfacher, als die von \textsc{Weierstrass}, weil bei ihrer Bildung nicht nur Substitutionen zugelassen sind, deren \NFolio{F41}{32}Coefficienten von dem Parameter der Schaar unabhängig sind, sondern auch solche, deren Coefficienten ganze Functionen desselben sind, deren Determinante aber eine von Null verschiedene Constante ist.

Auf die Lücke, die hier noch auszufüllen war, weist \textsc{Stickelberger} in der Einleitung seiner Arbeit mit den Worten hin: »Bei Gelegenheit einer Anwendung der Analyse des Hrn. \textsc{Weierstrass} haben wir uns durch ein indirectes Verfahren davon überzeugt, dass sich die oben erwähnte Schwierigkeit wirklich in allen Fällen durch die von ihm angegebene Substitution heben lasse, und es ist uns trotz wiederholter Bemühungen nicht gelungen, dieses Verfahren durch ein directes zu ersetzen, etwa durch Aufstellung einer identischen Determinantenrelation«. Eine solche Identität giebt es nun in der That, und sie ist von \textsc{Kronecker} (\textsc{Crelle}'s Journal Bd. 72 S. 153) schon im Jahre 1870 entdeckt worden. Es ist ihm aber entgangen, dass sie alle Hülfsmittel enthält, die oben berührte Schwierigkeit zu heben. \textsc{Kronecker} meinte immer sie dadurch überwinden zu können, dass er die Form einer ganz allgemeinen Transformation mit lauter unbestimmten Coefficienten unterwürfe. (Vergl. z. B. Monatsberichte 1874 S. 38.) Es gelang ihm aber nicht nachzuweisen, dass durch eine solche das vorgesteckte Ziel auch bei Schaaren quadratischer Formen stets mit Sicherheit erreicht wird. Er hat über diesen Punkt wiederholt mündlich und schriftlich mit \textsc{Stickelberger} und mir verhandelt, und seine Bemühungen unsere Einwände zu entkräften führten ihn schliesslich zu der schönen Entdeckung der linearen Relationen, die zwischen den Subdeterminanten eines symmetrischen Systems bestehen (Sitzungsberichte 1882).

\Head{\SecMark{F41-s1}{§ 1}§. 1.}
Gegeben sei ein System von beliebig vielen Zeilen und Spalten, dessen Elemente \(a_{\alpha\beta}\) ganze Zahlen oder ganze Functionen einer oder mehrerer Variabeln mit beliebigen constanten Coefficienten oder ganze Grössen irgend eines Körpers seien. Entsprechend sei \(p\) eine Primzahl oder eine lineare oder eine irreductible Function oder ein wirklicher oder idealer Primtheiler in dem betrachteten Körper. Der grösste gemeinsame Divisor aller Determinanten \(\varrho\)\textsuperscript{ten} Grades \(D_\varrho\) des Systems \(a_{\alpha\beta}\) enthalte \(p\) in der Potenz \(\delta_\varrho\). Da \(p\) ein Primtheiler ist, so giebt es dann auch mindestens eine \(D_\varrho\), die genau durch die \(\delta_\varrho\)\textsuperscript{te} Potenz von \(p\) theilbar ist. Eine solche nenne ich der Kürze halber eine \Sperr{reguläre} \(D_\varrho\) (in Bezug auf \(p\)). Schreibt man eine oder mehrere Zeilen des Systems \(a_{\alpha\beta}\) mehrfach auf, so bleibt die Gesammtheit aller \(D_\varrho\) ungeändert, da die neu hinzutretenden \(D_\varrho\) alle identisch verschwinden, und dasselbe findet statt, wenn man in dem erweiterten \NFolio{F41}{33}System noch einige Spalten wiederholt aufschreibt. Da \(\delta_\varrho \geq \delta_{\varrho-1}\) ist, so setze ich
\[\delta_\varrho - \delta_{\varrho-1} = \varepsilon_\varrho \tag{1.}\]
und nenne die Grössen \(p^{\varepsilon_\varrho}\) nach \textsc{Weierstrass} die \Sperr{Elementartheiler} oder die \Sperr{elementaren Invarianten} des Systems \(a_{\alpha\beta}\). Über diese will ich nun die folgenden drei Sätze beweisen, worin \(r\) nicht grösser als der Rang des Systems \(a_{\alpha\beta}\) vorausgesetzt wird.

I. Jede reguläre Determinante \(r\)\textsuperscript{ten} Grades enthält eine reguläre Determinante \((r-1)\)\textsuperscript{ten} Grades als Subdeterminante.

II. Jede reguläre Determinante \((r-1)\)\textsuperscript{ten} Grades ist in einer regulären Determinante \(r\)\textsuperscript{ten} Grades als Subdeterminante enthalten.

III. Es ist stets
\[\varepsilon_{r-1} \leq \varepsilon_r, \quad \delta_r - 2\delta_{r-1} + \delta_{r-2} \geq 0. \tag{2.}\]

Da alle Elemente \(a_{\alpha\beta}\) den Factor \(p\) in der Potenz \(\delta_1 = \varepsilon_1\) enthalten, so enthalten ihn alle Determinanten zweiten Grades mindestens in der Potenz \(2\delta_1\), und mithin ist \(\delta_2 \geq 2\delta_1\) oder \(\varepsilon_1 \leq \varepsilon_2\). Ich nehme nun an, für einen bestimmten Werth \(r\) sei bereits bewiesen, dass in \Sperr{jedem} System \(a_{\alpha\beta}\)\FA{q-F41-1-3}
\[\varepsilon_1 \leq \varepsilon_2 \leq \ldots \leq \varepsilon_{r-1} \tag{3.}\]
ist, und will dann zeigen, dass für diesen Werth \(r\) die drei obigen Theoreme richtig sind. Nach dem dritten Satze sind sie damit allgemein bewiesen. Sei
\[M = |a_{\mu\nu}| \qquad (\mu = \mu_1, \ldots \mu_r; \; \nu = \nu_1, \ldots \nu_r)\]
irgend eine von Null verschiedene Determinante \(r\)\textsuperscript{ten} Grades des Systems. Den Factor \(p\) möge der grösste gemeinsame Divisor aller Unterdeterminanten \(\varrho\)\textsuperscript{ten} Grades von \(M\) in der Potenz \(\delta'_\varrho\), also \(M\) selbst in der Potenz \(\delta'_r\) enthalten. Sei \(T\) eine Unterdeterminante \((r-2)\)\textsuperscript{ten} Grades von \(M\), die den Factor \(p\) genau in der Potenz \(\delta'_{r-2}\) enthält. Dann ist \(MT = PS - QR\), wo \(P\), \(Q\), \(R\), \(S\) Unterdeterminanten \((r-1)\)\textsuperscript{ten} Grades von \(M\) sind und folglich den Factor \(p\) mindestens in der Potenz \(\delta'_{r-1}\) enthalten. Daher ist \(\delta'_r + \delta'_{r-2} \geq 2\delta'_{r-1}\), und da nach der Voraussetzung die Bedingungen \Go{de-q-F41-1-3}{(3.)} für jedes System gelten,\FA{q-F41-1-4}
\[\delta'_1 - \delta'_0 \leq \delta'_2 - \delta'_1 \leq \ldots \leq \delta'_{r-1} - \delta'_{r-2} \leq \delta'_r - \delta'_{r-1}. \tag{4.}\]

Sei ferner
\[L = |a_{\varkappa\lambda}| \qquad (\varkappa = \varkappa_1, \ldots \varkappa_{r-1}; \; \lambda = \lambda_1, \ldots \lambda_{r-1})\]
irgend eine Determinante \((r-1)\)\textsuperscript{ten} Grades des Systems und
\[L_{\mu\nu} = |a_{\xi\eta}| \qquad (\xi = \varkappa_1, \ldots \varkappa_{r-1}, \mu; \; \eta = \lambda_1, \ldots \lambda_{r-1}, \nu)\] \NFolio{F41}{34}die Determinante \(r\)\textsuperscript{ten} Grades, die aus \(L\) hervorgeht, wenn man die Zeile und Spalte hinzufügt, worin das Element \(a_{\mu\nu}\) steht. Dann hat \textsc{Kronecker} gezeigt, dass identisch
\[|L_{\mu\nu} - La_{\mu\nu}| = 0 \qquad (\mu = \mu_1, \ldots \mu_r; \; \nu = \nu_1 \ldots \nu_r\text{\Sic{f358}} \tag{5.}\]
ist. Da diese Identität die Grundlage des folgenden Beweises bildet, so will ich noch eine andere Herleitung dafür angeben.

In dem Phil. Mag. 1851 theilt \textsc{Sylvester} einen Satz über Determinanten mit, für den ich in \textsc{Crelle}'s Journ. Bd. 86 (S. 54) einen Beweis entwickelt habe. Nach diesem ist in jedem System \(a_{\alpha\beta}\)
\[|L_{\mu\nu}| = L^{r-1} \begin{vmatrix} a_{\varkappa\lambda} & a_{\varkappa\nu} \\ a_{\mu\lambda} & a_{\mu\nu} \end{vmatrix},\]
wo der zweite Factor rechts in leicht verständlicher Weise eine Determinante \((2r-1)\)\textsuperscript{ten} Grades bezeichnet. Ersetzt man in diesen Determinanten die Grössen \(a_{\mu\nu}\) durch \(0\), so geht \(L_{\mu\nu}\) in \(L_{\mu\nu} - La_{\mu\nu}\) über, und mithin ist
\[|L_{\mu\nu} - La_{\mu\nu}| = L^{r-1} \begin{vmatrix} a_{\varkappa\lambda} & a_{\varkappa\nu} \\ a_{\mu\lambda} & 0 \end{vmatrix} = 0,\]
weil in dieser Determinante \((2r-1)\)\textsuperscript{ten} Grades alle Elemente verschwinden, welche die letzten \(r\) Zeilen mit den letzten \(r\) Spalten gemeinsam haben.

Entwickelt man diese Gleichung nach Potenzen von \(L\), so erhält man\FA{q-F41-1-6}
\[L^r M = L^{r-1} M_1 + L^{r-2} M_2 + \ldots + M_r. \tag{6.}\]

Hier ist \(M_\varrho\) eine ganze Function \(\varrho\)\textsuperscript{ten} Grades der Grössen \(L_{\mu\nu}\), und die Coefficienten dieser Function sind Unterdeterminanten \((r-\varrho)\)\textsuperscript{ten} Grades von \(M\). Enthält also \(L\) den Factor \(p\) in der Potenz \(\delta\), und enthält ihn der grösste gemeinsame Divisor der Determinanten \(L_{\mu\nu}\) in der Potenz \(\delta'\), so enthält ihn \(L^{r-\varrho} M_\varrho\) mindestens in der Potenz
\[(r-\varrho)\delta + \varrho\delta' + \delta'_{r-\varrho} = \tau_\varrho \qquad (\varrho = 0, 1, \ldots r).\]
Da nun nach \Go{de-q-F41-1-4}{(4.)}
\[\tau_{\varrho+1} - \tau_\varrho = (\delta' - \delta) - (\delta'_{r-\varrho} - \delta'_{r-\varrho-1}) \geq (\delta' - \delta) - (\delta'_r - \delta'_{r-1})\]
ist, so muss\FA{q-F41-1-7}
\[\delta' - \delta \leq \delta'_r - \delta'_{r-1} \tag{7.}\]
sein. Denn wäre \(\delta' - \delta > \delta'_r - \delta'_{r-1}\), so wäre \(\tau_{\varrho+1} > \tau_\varrho\) und speciell \(\tau_1 > \tau\). Da aber die linke Seite der Gleichung \Go{de-q-F41-1-6}{(6.)} den Factor \(p\) genau in der Potenz \(\tau\) enthält, so kann ihn nicht jedes Glied der rechten Seite in einer höheren Potenz enthalten. Es ergiebt sich also der folgende Satz, der die Grundlage der ganzen weiteren Entwicklung bildet:

\NFolio{F41}{35}IV. Das Product \(D_r D_{r-1}\) zweier Determinanten \(r\)\textsuperscript{ten} und \((r-1)\)\textsuperscript{ten} Grades eines Systems ist theilbar durch das Product aus dem grössten gemeinsamen Divisor aller Subdeterminanten \((r-1)\)\textsuperscript{ten} Grades von \(D_r\) und dem grössten gemeinsamen Divisor aller Superdeterminanten \(r\)\textsuperscript{ten} Grades von \(D_{r-1}\).

Allgemeiner ist, wenn \(r < s\) und \(t \leq s - r\) ist, das Product \(D_r D_s\) zweier Determinanten \(r\)\textsuperscript{ten} und \(s\)\textsuperscript{ten} Grades eines Systems theilbar durch das Product aus dem grössten gemeinsamen Divisor aller Subdeterminanten \((s-t)\)\textsuperscript{ten} Grades von \(D_s\) und dem grössten gemeinsamen Divisor aller Superdeterminanten \((r+t)\)\textsuperscript{ten} Grades von \(D_r\).

Der zweite Theil dieses Satzes lässt sich leicht aus dem ersten ableiten.

Jetzt wähle ich für \(L\) und \(M\) reguläre Determinanten \((r-1)\)\textsuperscript{ten} und \(r\)\textsuperscript{ten} Grades des Systems. Dann ist \(\delta = \delta_{r-1}\) und \(\delta'_r = \delta_r\) und folglich nach \Go{de-q-F41-1-7}{(7.)}
\[\delta' + \delta'_{r-1} \leq \delta_r + \delta_{r-1}.\]
Da aber \(p\) in dem grössten gemeinsamen Divisor aller \(D_r\) in der Potenz \(\delta_r\) vorkommt und in dem einiger \(D_r\) in der Potenz \(\delta'\), so ist
\[\delta' \geq \delta_r, \delta'_{r-1} \geq \delta_{r-1}.\]
Aus diesen drei Ungleichheiten folgt, dass
\[\delta' = \delta_r, \delta'_{r-1} = \delta_{r-1} \tag{8.}\]
ist, und damit sind die beiden ersten Sätze für den betrachteten Werth von \(r\) und für jeden kleineren bewiesen. Nach I. ist daher \(\delta'_{r-2} = \delta_{r-2}\) und mithin nach der letzten Ungleichheit \Go{de-q-F41-1-4}{(4.)}
\[\delta_{r-1} - \delta_{r-2} \leq \delta_r - \delta_{r-1}.\]
Durch diese Betrachtung erhält man also die drei obigen Sätze sämmtlich mit einem Schlage. Aus I. und II. ergiebt sich noch die Folgerung:

V. Sind \(R\) und \(T\) zwei reguläre Determinanten \(\varrho\)\textsuperscript{ten} und \(\tau\)\textsuperscript{ten} Grades eines Systems, ist \(R\) eine Subdeterminante von \(T\), und ist \(\sigma\) eine Zahl zwischen \(\varrho\) und \(\tau\), so giebt es eine reguläre Determinante \(\sigma\)\textsuperscript{ten} Grades \(S\), die eine Subdeterminante von \(T\) und eine Superdeterminante von \(R\) ist.

Da \(R\) den Factor \(p\) in keiner höheren Potenz enthält als irgend eine Subdeterminante \(\varrho\)\textsuperscript{ten} Grades des ganzen Systems, so ist \(R\) auch, wenn man statt des Systems aller Elemente nur das der Elemente von \(T\) betrachtet, eine reguläre Subdeterminante. Nach II. giebt es daher eine Subdeterminante \(\sigma\)\textsuperscript{ten} Grades \(S\) von \(T\), die \(R\) enthält und in Bezug auf \(T\) regulär ist, d. h. den Factor \(p\) in derselben Potenz \(\delta'_\sigma\) enthält, wie der grösste gemeinsame Divisor aller Subdeterminanten \NFolio{F41}{36}\(\sigma\)\textsuperscript{ten} Grades von \(T\). Nach I. ist aber, da \(T\) regulär ist, \(\delta'_\sigma = \delta_\sigma\), also ist \(S\) eine reguläre Determinante des ganzen Systems, die \(R\) enthält und in \(T\) enthalten ist.

\Head{\SecMark{F41-s2}{§ 2}§. 2.}
In einem System ganzer Grössen \(a_{\alpha\beta}\) sei \(A_1 = a_{11}\) eine reguläre Determinante ersten Grades. Dann kann man nach II. eine reguläre Determinante zweiten Grades finden, die \(a_{11}\) enthält. Eine solche sei \(A_2 = a_{11} a_{22} - a_{12} a_{21}\). Dann giebt es eine reguläre Determinante dritten Grades, die \(A_2\) enthält, etwa \(A_3 = \sum \pm a_{11} a_{22} a_{33}\). Ist \(r\) der Rang des Systems, so erhält man auf diesem Wege durch passende Anordnung der Zeilen und Spalten eine Reihe von regulären Determinanten\FA{q-F41-2-1}
\[A_1, A_2, \ldots A_r, \tag{1.}\]
von denen \(A_\varrho = \sum \pm a_{11} \ldots \alpha_{\varrho\varrho}\)\Sic{f359} in \(A_{\varrho+1}\) enthalten ist. Man könnte auch von einer beliebigen regulären Determinante \(A_r\) ausgehen und nach I. die regulären Determinanten \(A_{r-1}, \ldots A_1\) bestimmen, oder endlich irgend eine noch unvollständige Reihe \Go{de-q-F41-2-1}{(1.)} nach V. vervollständigen.

Ist das gegebene System \Sperr{symmetrisch}, also \(a_{\alpha\beta} = a_{\beta\alpha}\), so nenne ich eine Unterdeterminante, deren Diagonalelemente alle der Diagonale des gegebenen Systems angehören, die also auch symmetrisch ist, eine \Sperr{Hauptunterdeterminante}. Wenn keines der Hauptelemente \(a_{\alpha\alpha}\) regulär ist, so sei \(a_{\alpha\beta}\) ein reguläres Element. Dann enthält die Hauptunterdeterminante zweiten Grades \(A_2 = a_{\alpha\alpha} a_{\beta\beta} - a_{\alpha\beta}^2\) den Factor \(p\) genau in der Potenz \(2\delta_1\), und mithin ist \(\delta_2 \leq 2\delta_1\). Da andererseits \(\delta_2 \geq 2\delta_1\) ist, so ist \(\delta_2 = 2\delta_1\) und die Determinante \(A_2\) eine reguläre.

Sei allgemeiner die Hauptunterdeterminante \((\varrho-1)\)\textsuperscript{ten} Grades
\[A_{\varrho-1} = \sum \pm a_{11} \ldots a_{\varrho-1,\varrho-1}\]
regulär, aber keine der Hauptunterdeterminanten \(\varrho\)\textsuperscript{ten} Grades
\[A_{\alpha\alpha} = \sum \pm a_{11} \ldots a_{\varrho-1,\varrho-1} a_{\alpha\alpha},\]
die \(A_{\varrho-1}\) enthalten. Dann giebt es nach II. eine reguläre Determinante \(A_{\alpha\beta} = \sum \pm a_{11} \ldots a_{\varrho-1,\varrho-1} a_{\alpha\beta}\). Ist dann
\[A_{\varrho+1} = \sum \pm a_{11} \ldots a_{\varrho-1,\varrho-1} a_{\alpha\alpha} a_{\beta\beta},\]
so ist
\[A_{\varrho-1} A_{\varrho+1} = A_{\alpha\alpha} A_{\beta\beta} - A_{\alpha\beta}^2.\]
Da \(A_{\alpha\beta}\) den Factor \(p\) genau in der Potenz \(\delta_\varrho\) enthält, \(A_{\alpha\alpha}\) und \(A_{\beta\beta}\) aber in höheren, so ist, falls ihn \(A_{\varrho+1}\) in der Potenz \(\delta'_{\varrho+1}\) enthält,
\[\delta_{\varrho-1} + \delta'_{\varrho+1} = 2\delta_\varrho\] \NFolio{F41}{37}und nach III. folglich \(\delta_{\varrho+1} \geq \delta'_{\varrho+1}\). Da aber \(p\) in dem grössten gemeinsamen Theiler aller \(D_{\varrho+1}\) in der Potenz \(\delta_{\varrho+1}\) vorkommt und \(A_{\varrho+1}\) eine specielle \(D_{\varrho+1}\) ist, so ist \(\delta_{\varrho+1} \leq \delta'_{\varrho+1}\) und mithin \(\delta_{\varrho+1} = \delta'_{\varrho+1}\) und \(\varepsilon_{\varrho+1} = \varepsilon_\varrho\). Demnach ist \(A_{\varrho+1}\) eine reguläre Determinante. Indem man also die Zeilen passend und die Spalten entsprechend anordnet, so dass das System symmetrisch bleibt, kann man eine Reihe \Go{de-q-F41-2-1}{(1.)} von Hauptunterdeterminanten herstellen, die folgende Eigenschaft hat:

Ist \(A_\varrho = \sum \pm a_{11} \ldots a_{\varrho-1,\varrho-1} a_{\varrho\varrho}\) nicht regulär, so sind nicht nur \(A_{\varrho-1}\) und \(A_{\varrho+1}\) regulär, sondern auch
\[B_\varrho = \sum \pm a_{11} \ldots a_{\varrho-1,\varrho-1} a_{\varrho,\varrho+1},\]
aber nicht \(C_\varrho = \sum \pm a_{11} \ldots a_{\varrho-1,\varrho-1} a_{\varrho+1,\varrho+1}\), und es ist \(\varepsilon_\varrho = \varepsilon_{\varrho+1}\). Ferner ist stets \(A_r\) regulär.

Die letzte Behauptung ist oben bewiesen, falls \(A_{r-1}\) nicht regulär ist. Ist aber \(A_{r-1}\) regulär und \(A_{\alpha\beta} = \sum \pm a_{11} \ldots a_{r-1,r-1} a_{\alpha\beta}\), so ist \(A_{\alpha\alpha} A_{\beta\beta} = A_{\alpha\beta}^2\). Wären nun die Hauptunterdeterminanten \(A_{\alpha\alpha}\) alle nicht regulär, so gäbe es nach II. eine reguläre Determinante \(A_{\alpha\beta}\) und die rechte Seite jener Gleichung würde \(p\) in der Potenz \(2\delta_r\) enthalten, die linke in einer höheren Potenz. Aus diesen Betrachtungen ergiebt sich der Satz:

VI. Eine symmetrische Determinante enthält, wenn \(\varepsilon_{\varrho+1} > \varepsilon_\varrho\) ist, eine reguläre Hauptunterdeterminante \(r\)\Sic{f360}ten Grades, und speciell wenn \(r\) ihr Rang ist, eine reguläre Hauptunterdeterminante \(\varrho\)\Sic{f361}ten Grades.

Führt man in der quadratischen Form \(\sum a_{\alpha\beta} x_\alpha x_\beta\) an Stelle von \(x_{\varrho+1}\) die Variable \(x'_{\varrho+1} = x_{\varrho+1} - x_\varrho\) ein, während man die andern Variabeln ungeändert lässt, so bleiben \(A_1,\penalty300  \ldots A_{\varrho-1},\penalty300  A_{\varrho+1},\penalty300  \ldots A_r\) ungeändert, während
\[A'_\varrho = A_\varrho + 2B_\varrho + C_\varrho\]
wird, also regulär wird. Durch Anwendung einiger so einfachen Transformationen erhält man eine aequivalente Form, für welche die Determinanten \Go{de-q-F41-2-1}{(1.)} sämmtlich regulär sind.

Zur Erläuterung füge ich noch folgende Bemerkungen hinzu: Seien unter Beibehaltung der obigen Bezeichnungen \(A_{\varrho-1}\) und \(A_{\varrho+1}\) reguläre Determinanten. Nun giebt es nur drei Determinanten \(\varrho\)ten Grades, die \(A_{\varrho-1}\) enthalten und in \(A_{\varrho+1}\) enthalten sind, nämlich \(A_\varrho\), \(B_\varrho\) und \(C_\varrho\), und zwischen ihnen besteht die Relation
\[A_{\varrho-1} A_{\varrho+1} = A_\varrho C_\varrho - B_\varrho^2.\]
Nach V. muss eine derselben regulär sein. Ist \(A_\varrho\) nicht regulär, so ist \(\varepsilon_{\varrho+1} = \varepsilon_\varrho\) oder \(\varepsilon_{\varrho+1} > \varepsilon_\varrho\), je nachdem \(B_\varrho\) regulär ist, oder nicht. Ist \(C_\varrho\) regulär, so erreicht man durch die Substitution \(x'_\varrho = x_{\varrho+1}\), \(x'_{\varrho+1} = -x_\varrho\), \NFolio{F41}{38}dass \(A'_\varrho = C_\varrho\) regulär wird und \(A_1,\penalty300  \ldots A_{\varrho-1},\penalty300  A_{\varrho+1},\penalty300  \ldots A_r\) ungeändert bleiben. Sind aber \(A_\varrho\) und \(C_\varrho\) beide nicht regulär, so ist \(B_\varrho\) sicher regulär, also \(\varepsilon_\varrho = \varepsilon_{\varrho+1}\), und wenn man \(x'_{\varrho+1} = x_{\varrho+1} - x_\varrho\) setzt, so wird \(A'_\varrho = A_\varrho + 2B_\varrho + C_\varrho\) regulär.

Eine Ausnahme macht aber hier der Fall, wo die Grössen \(a_{\alpha\beta}\) ganze Grössen eines Körpers sind und \(p = 2\) oder ein Primtheiler von 2 ist. Die Zahl 2 enthalte diesen Theiler in der Potenz \(\zeta\), und der grösste gemeinsame Divisor aller Hauptunterdeterminanten und der doppelten Nebenunterdeterminanten \(\varrho\)\textsuperscript{ten} Grades in der Potenz \(\delta_\varrho + \zeta_\varrho\). Die so definirten Zahlen \(\zeta_\varrho\) bleiben ungeändert, wenn man die quadratische Form durch eine Substitution transformirt, deren Coefficienten ganze Grössen sind, und deren Determinante eine Einheit (oder wenigstens relativ prim zu 2) ist. Es ist stets \(\zeta_\varrho \leq \zeta\). Ist \(\zeta_\varrho > 0\), so ist nach der obigen Deduction \(\zeta_{\varrho-1} = \zeta_{\varrho+1} = 0\) und \(\varepsilon_{\varrho+1} = \varepsilon_\varrho\). Für den Fall des absoluten Rationalitätsbereiches haben H. \textsc{Stephen Smith} (On the Orders and Genera of Quadratic Forms containing more than three Indeterminates, Proceedings of the royal society of London tom. XVI p. 198) und \textsc{Minkowski} (Mémoire sur la théorie des formes quadratiques à coefficients entiers, Mém. prés. tom. XXIX p. 31) diese Sätze mit Hülfe einer Normalform bewiesen.

Ähnliche Betrachtungen kann man über alternirende Systeme anstellen, bei denen \(a_{\alpha\beta} = -a_{\beta\alpha}\) und \(a_{\alpha\alpha} = 0\) ist. Da die Hauptunterdeterminanten unpaaren Grades alle identisch verschwinden, so ist \(\varepsilon_{2\varrho-1} = \varepsilon_{2\varrho}\), und man kann eine Reihe von regulären Hauptunterdeterminanten paaren Grades \(A_2,\penalty300  A_4,\penalty300  \ldots A_{2r}\) aufstellen, von denen \(A_{2\varrho} = \sum \pm a_{11} \ldots a_{2\varrho,2\varrho}\) in \(A_{2\varrho-2}\)\Sic{f362} enthalten ist.

\Head{\SecMark{F41-s3}{§ 3}§. 3.}
Aus der fundamentalen Formel \Go{de-q-F41-1-7}{(7.)} \Go{de-F41-s1}{§. 1} haben wir die bisherigen Resultate erhalten, indem wir für \(L\) und \(M\) reguläre Determinanten nahmen. Zu weiteren Ergebnissen gelangt man, wenn man nur eine dieser Determinanten regulär wählt.

Sei erstens \(L\) regulär, also \(\delta = \delta_{r-1}\). Da \(\delta' \geq \delta_r\) ist, so ist \(\varepsilon_r = \delta_r - \delta_{r-1} \leq \delta' - \delta \leq \delta'_r - \delta'_{r-1}\). Ist \(\delta'_r = \delta_r\), so ist nach I. \(\varepsilon_r = \delta'_r - \delta'_{r-1}\).

Sei zweitens \(M\) regulär, also \(\delta'_r = \delta_r\). Nun ist \(\delta'_{r-1} \geq \delta_{r-1}\) (nach Satz I., den wir hier nicht benutzen wollen, sogar stets \(\delta'_{r-1} = \delta_{r-1}\)), und folglich \(\varepsilon_r = \delta_r - \delta_{r-1} \geq \delta'_r - \delta'_{r-1} \geq \delta' - \delta\). Kommt \(p\) in allen Determinanten \(r\)\textsuperscript{ten} Grades des Systems \(a_{\alpha\beta}\), die \(L\) enthalten, in der Potenz \(\delta^{(r)}\) vor, so ist \(\delta^{(r)} \leq \delta'\), also um so mehr \(\delta^{(r)} - \delta \leq \varepsilon_r\). Ist \(\delta = \delta_{r-1}\), so ist nach II. \(\delta^{(r)} - \delta = \varepsilon_r\). So ergeben sich die beiden folgenden Sätze von \textsc{Smith}:

\NFolio{F41}{39}VII. Dividirt man eine von Null verschiedene Determinante \(r\)\textsuperscript{ten} Grades \(M\) eines Systems durch den grössten gemeinsamen Divisor ihrer Unterdeterminanten \((r-1)\)\textsuperscript{ten} Grades, so enthält der Quotient den Factor \(p\) mindestens in der Potenz \(\varepsilon_r\), und wenn \(M\) regulär ist, genau in dieser Potenz.

VIII. Dividirt man den grössten gemeinsamen Divisor aller Determinanten \(r\)\textsuperscript{ten} Grades, die eine bestimmte von Null verschiedene Determinante \((r-1)\)\textsuperscript{ten} Grades \(L\) enthalten, durch \(L\), so enthält der Zähler des reducirten Quotienten den Factor \(p\) höchstens in der Potenz \(\varepsilon_r\), und wenn \(L\) regulär ist, genau in dieser Potenz.

Um eine weitere Anwendung der Formel \Go{de-q-F41-1-7}{(7.)} \Go{de-F41-s1}{§. 1} zu machen, betrachten wir zwei Systeme ganzer Grössen
\[a_{\alpha\beta},\quad b_{\alpha\beta} \qquad (\alpha, \beta = 1, 2, \ldots n)\]
und das aus ihnen zusammengesetzte System
\[c_{\alpha\beta} = a_{\alpha 1} b_{1\beta} + a_{\alpha 2} b_{2\beta} + \ldots + a_{\alpha n} b_{n\beta}.\]
Der grösste gemeinsame Divisor aller Determinanten \(\varrho\)\textsuperscript{ten} Grades des Systems \(b_{\alpha\beta}(c_{\alpha\beta})\) enthalte den Primtheiler \(p\) in der Potenz \(\beta_\varrho(\gamma_\varrho)\). Sei
\[|b_{\varkappa\lambda}| \qquad (\varkappa = \varkappa_1, \ldots \varkappa_{r-1};\ \lambda = \lambda_1, \ldots \lambda_{r-1})\]
eine reguläre Determinante \((r-1)\)\textsuperscript{ten} Grades des Systems \(b_{\alpha\beta}\) und
\[|c_{\mu\nu}| \qquad (\mu = \mu_1, \ldots \mu_r;\ \nu = \nu_1, \ldots \nu_r)\]
eine reguläre Determinante \(r\)\textsuperscript{ten} Grades des Systems \(c_{\alpha\beta}\). Nach I. enthält dann der grösste gemeinsame Divisor ihrer Unterdeterminanten \((r-1)\)\textsuperscript{ten} Grades den Factor \(p\) genau in der Potenz \(\gamma_{r-1}\). Wendet man daher auf das System
\[\begin{array}{cc} b_{\varkappa\lambda} & b_{\varkappa\nu} \\ c_{\mu\lambda} & c_{\mu\nu} \end{array}\]
von \(2r-1\) Zeilen und Spalten die Formel \Go{de-q-F41-1-7}{(7.)} \Go{de-F41-s1}{§. 1} an, so erhält man
\[\delta' - \beta_{r-1} \leq \gamma_r - \gamma_{r-1}.\]

In der Potenz \(\delta'\) kommt \(p\) vor in dem grössten gemeinsamen Divisor der Determinanten
\[\begin{vmatrix} b_{\varkappa_1,\lambda_1} & \ldots & b_{\varkappa_1,\lambda_{r-1}} & b_{\varkappa_1,\nu} \\ \dots & \dots & \dots & \dots \\ b_{\varkappa_{r-1},\lambda_1} & \ldots & b_{\varkappa_{r-1},\lambda_{r-1}} & b_{\varkappa_{r-1},\nu} \\ c_{\mu,\lambda_1} & \ldots & c_{\mu,\lambda_{r-1}} & c_{\mu\nu} \end{vmatrix}.\]

Diese Determinante ist aber eine lineare Verbindung aller Determinanten \(r\)\textsuperscript{ten} Grades des Systems\NFolio{F41}{40}
\[\begin{array}{cccc} b_{1,\lambda_1} & \ldots & b_{1,\lambda_{r-1}} & b_{1,\nu} \\ \dots & \dots & \dots & \dots \\ b_{n,\lambda_1} & \ldots & b_{n,\lambda_{r-1}} & b_{n\nu} \end{array}\]
und enthält daher \(p\) mindestens in der Potenz \(\beta_r\). Mithin ist \(\beta_r \leq \delta'\) und folglich
\[\beta_r - \beta_{r-1} \leq \gamma_r - \gamma_{r-1}. \tag{1.}\]

So ergiebt sich der für diese ganze Theorie fundamentale Satz:

IX. Der \(r\)\textsuperscript{te} Elementartheiler eines Systems, das aus zwei oder mehreren zusammengesetzt ist, ist durch den \(r\)\textsuperscript{ten} Elementartheiler jedes dieser Systeme theilbar.

\Head{\SecMark{F41-s4}{§ 4}§. 4.}
Für ein System ganzer Elemente \(a_{\alpha\beta}\) mögen \(p\), \(\delta_\varrho\), \(\varepsilon_\varrho\) dieselbe Bedeutung haben, wie in \Go{de-F41-s1}{§. 1}. Seien
\[\begin{gathered} \begin{aligned} P &= |a_{\varkappa\lambda}|, & Q &= |a_{\varkappa\nu}|, \\ R &= |a_{\mu\lambda}|, & S &= |a_{\mu\nu}| \end{aligned} \\ (\varkappa = \varkappa_1, \ldots \varkappa_r;\ \lambda = \lambda_1, \ldots \lambda_r;\ \mu = \mu_1, \ldots \mu_r;\ \nu = \nu_1 \ldots \nu_r) \end{gathered}\]
vier Determinanten \(r\)\textsuperscript{ten} Grades des Systems. (Die Indices \(\nu_1, \ldots \nu_r\) können zum Theil mit den Indices \(\lambda_1, \ldots \lambda_r\) übereinstimmen.) Dann ist nach dem Satze von \textsc{Sylvester}
\[|P_{\mu\nu}| = P^{r-1} \begin{vmatrix} a_{\varkappa\lambda} & a_{\varkappa\nu} \\ a_{\mu\lambda} & a_{\mu\nu} \end{vmatrix},\]
wo
\[P_{\mu\nu} = |a_{\xi\eta}| \qquad (\xi = \varkappa_1, \ldots \varkappa_r, \mu;\ \eta = \lambda_1 \ldots \lambda_r, \nu)\]
ist. Folglich ist, wie in \Go{de-F41-s1}{§. 1}
\[|P_{\mu\nu} - P a_{\mu\nu}| = P^{r-1} \begin{vmatrix} a_{\varkappa\lambda} & a_{\varkappa\nu} \\ a_{\mu\lambda} & 0 \end{vmatrix},\]
also
\[|P a_{\mu\nu} - P_{\mu\nu}| = P^{r-1} QR. \tag{1.}\]

Entwickelt man die Determinante nach Potenzen von \(P\), so erhält man eine Gleichung von der Form\FA{q-F41-4-2}
\[(PS - QR)\, P^{r-1} = S_1 P^{r-1} + S_2 P^{r-2} + \ldots + S_r. \tag{2.}\]

Hier ist \(S_\varrho\) eine Summe von Producten aus Determinanten \((r-\varrho)\)\textsuperscript{ten} Grades des Systems \(S\) und Determinanten \(\varrho\)\textsuperscript{ten} Grades gebildet aus den Grössen \(P_{\mu\nu}\). Jede der letzteren aber ist nach dem Satze von \textsc{Sylvester} gleich einer Determinante \((r+\varrho)\)\textsuperscript{ten} Grades des ganzen Systems multiplicirt \NFolio{F41}{41}mit \(P^{\varrho-1}\). Daher enthält \(S_\varrho P^{r-\varrho}\) den Factor \(p\) mindestens in der Potenz
\[\delta_{r-\varrho} + \delta_{r+\varrho} + (r-1)\,\delta = \tau_\varrho,\]
falls ihn \(P\) in der Potenz \(\delta\) enthält. Da nach III.
\[\tau_{\varrho+1} - \tau_\varrho = (\delta_{r+\varrho+1} - \delta_{r+\varrho}) - (\delta_{r-\varrho} - \delta_{r-\varrho-1}) \geq 0\]
ist, so kommt \(p\) in allen Gliedern der rechten Seite der Gleichung \Go{de-q-F41-4-2}{(2.)} mindestens in der Potenz
\[\tau_1 = \delta_{r-1} + \delta_{r+1} + (r-1)\,\delta,\]
vor, und mithin \Sperr{enthält} \(PS - QR\) \Sperr{den Factor} \(p\) \Sperr{mindestens in der Potenz} \(\delta_{r-1} + \delta_{r+1}\). Dies Ergebniss hat natürlich nur dann eine Bedeutung, wenn \(\delta_{r-1} + \delta_{r+1} > 2\delta_r\) ist. Ist \(r\) der Rang des Systems, so verschwindet, wie ich schon früher (\textsc{Crelle}'s Journal Bd. 82, S. 240) gezeigt habe, \(PS - QR\) identisch.

In der oben beschriebenen Formel kann man den Factor \(P^{r-1}\) wegheben und erhält dann einen Determinantensatz, der etwas verallgemeinert so lautet:

X. Ist \(\varrho \leq r \leq s \leq n\), durchläuft \(D_\varrho\) alle Determinanten \(\varrho\)\textsuperscript{ten} Grades des Systems
\[a_{\varkappa\lambda} \qquad (\varkappa = 1, \ldots r;\ \lambda = 1, \ldots r),\text{\Sic{f363}}\]
und ist \(D'_\varrho\) die zu \(D_\varrho\) complementäre Unterdeterminante \((n-\varrho)\)\textsuperscript{ten} Grades der Determinante \(n\)\textsuperscript{ten} Grades
\[\begin{vmatrix} a_{\varkappa\lambda} & a_{\varkappa\nu} \\ a_{\mu\lambda} & a_{\mu\nu} \end{vmatrix} \qquad \left(\begin{array}{ll} \varkappa = 1, \ldots r; & \mu = r+1, \ldots n \\ \lambda = 1, \ldots s; & \nu = s+1, \ldots n \end{array}\right),\]
so ist
\[\sideset{}{_0^r}\sum\limits_{\varrho} \sum\limits_{D_\varrho} (-1)^\varrho D_\varrho D'_\varrho = \begin{vmatrix} 0 & a_{\varkappa\nu} \\ a_{\mu\lambda} & a_{\mu\nu} \end{vmatrix}.\]

\Sperr{Complementär} heissen zwei Determinanten
\[D_\varrho = |a_{\alpha\beta}| \qquad (\alpha = \alpha_1, \ldots \alpha_\varrho;\ \beta = \beta_1, \ldots \beta_\varrho)\]
und
\[D'_\varrho = |a_{\gamma\delta}| \qquad (\gamma = \alpha_{\varrho+1}, \ldots \alpha_n;\ \delta = \beta_{\varrho+1}, \ldots \beta_n),\]
wenn \(\alpha_1,\penalty300  \ldots \alpha_\varrho,\penalty300  \alpha_{\varrho+1},\penalty300  \ldots \alpha_n\) und \(\beta_1,\penalty300  \ldots \beta_\varrho,\penalty300  \beta_{\varrho+1},\penalty300  \ldots \beta_n\) zwei Permutationen der Indices \(1,\penalty300  2,\penalty300  \ldots n\) sind, die entweder beide gerade oder beide ungerade sind. Für die oben auftretenden \(D_\varrho\) sind \(\alpha_1, \ldots \alpha_\varrho\) irgend \(\varrho\) der Zahlen \(1, \ldots r\) und \(\beta_1, \ldots \beta_\varrho\) irgend \(\varrho\) der Zahlen \(1, \ldots s\). Speciell ist \(D_0 = 1\) und \(D'_0\) die ganze Determinante \(n\)\textsuperscript{ten} Grades.

Sei, um diese Formel zu beweisen, \(S\) das System \(a_{\varkappa\lambda}\) von \(r\) Zeilen und \(s\) Spalten und \(A\) das ganze System von \(n\) Zeilen und \NFolio{F41}{42}\(n\) Spalten. Lässt man die erste Zeile und die erste Spalte weg, so mögen die Systeme \(A\) und \(S\) in \(B\) und \(T\) übergehen. Durchlaufe \(E_\varrho\) die Determinanten \(\varrho\)\textsuperscript{ten} Grades des Systems \(T\), und sei \(E'_\varrho\) die zu \(E_\varrho\) complementäre Unterdeterminante von \(|B|\). Dann ist
\[\begin{aligned} \frac{\partial}{\partial a_{11}} \sum (-1)^\varrho D_\varrho D'_\varrho &= \sum (-1)^\varrho \frac{\partial D_\varrho}{\partial a_{11}} D'_\varrho + \sum (-1)^\varrho D_\varrho \frac{\partial D'_\varrho}{\partial a_{11}} \\ &= \sum (-1)^\varrho E_{\varrho-1} E'_{\varrho-1} + \sum (-1)^\varrho E_\varrho E'_\varrho. \end{aligned}\]
Ersetzt man in der ersten Summe den Summationsbuchstaben \(\varrho\) durch \(\varrho+1\), so wird sie der zweiten entgegengesetzt gleich. So erkennt man, dass \(\sum (-1)^\varrho D_\varrho D'_\varrho\) von allen Elementen des Systems \(S\) unabhängig ist. Setzt man diese alle gleich Null, so verschwinden alle \(D_\varrho\) ausser \(D_0\) und das Glied \(D_0 D'_0\) wird gleich der rechten Seite der zu beweisenden Gleichung.

\Head{\SecMark{F41-s5}{§ 5}§. 5.}
Auch die \Sperr{arithmetischen} Beweise, die \textsc{Smith} und ich selbst früher für die entwickelten Sätze gegeben haben, lassen sich erheblich vereinfachen. Ich will mich dabei auf den Fall beschränken, wo die Elemente der betrachteten Systeme ganze rationale Zahlen sind.

Sei \(A\) das System der \(n^2\) Elemente \(a_{\alpha\beta}\), \(B\) das der Elemente \(b_{\alpha\beta}\) und \(C = AB\) das aus ihnen zusammengesetzte System der Elemente
\[c_{\alpha\beta} = a_{\alpha 1} b_{1\beta} + a_{\alpha 2} b_{2\beta} + \ldots + a_{\alpha n} b_{n\beta},\]
und sei \(d_\varrho [d'_\varrho]\) der grösste gemeinsame Divisor aller Determinanten \(\varrho\)\textsuperscript{ten} Grades von \(A[C]\). Sind \(P\) und \(Q\) zwei Systeme von je \(n^2\) ganzen Zahlen, deren Determinanten gleich \(\pm 1\) sind, so sind die Elementartheiler \(e'_\varrho = d'_\varrho : d'_{\varrho-1}\) von \(C\) gleich denen von
\[D = PC = (PAQ)(Q^{-1}B) = GH.\]
Nun kann man \(P\) und \(Q\) so wählen, dass in dem System \(G = PAQ\)
\[g_{\alpha\beta} = 0 (\alpha \gtrless \beta) \text{ und } g_{\alpha\alpha} = e_\alpha = d_\alpha : d_{\alpha-1}\]
der \(\alpha\)\textsuperscript{te} Elementartheiler von \(A\) ist. Demnach ist \(e_\varrho\) durch \(e_{\varrho-1}\) theilbar, und wenn der Rang von \(A\) \(r < n\) ist, \(e_{r+1} = \ldots = e_n = 0\). Sei \(D'_\varrho\) eine Determinante \(\varrho\)\textsuperscript{ten} Grades des Systems \(D\), gebildet aus den Elementen der Zeilen \(\alpha,\penalty300  \beta,\penalty300  \ldots \vartheta\). Ist \(\alpha < \beta < \ldots < \vartheta\), so ist \(\alpha \geq 1, \beta \geq 2 \ldots \vartheta \geq \varrho\). Daher ist \(e_\alpha\) durch \(e_1\), \(e_\beta\) durch \(e_2, \ldots\) und \(e_\vartheta\) durch \(e_\varrho\) theilbar. Da in dem System \(D\) die Elemente der \(\alpha\)\textsuperscript{ten} Zeile \(d_{\alpha\beta} = e_\alpha h_{\alpha\beta}\) alle durch \(e_\alpha\) theilbar sind, so sind in der Determinante \(D'_\varrho\) die Elemente der ersten Zeile durch \(e_1\), die der zweiten durch \(e_2,\penalty300  \ldots,\penalty300 \) die der \(\varrho\)\textsuperscript{ten} durch \NFolio{F41}{43}\(e_\varrho\) theilbar. Dividirt man durch diese Factoren, so wird \(D'_\varrho\) durch \(e_1 e_2 \ldots e_\varrho = d_\varrho\) getheilt und reducirt sich auf eine Determinante \(\varrho\)\textsuperscript{ten} Grades \(D_\varrho\) mit ganzzahligen Elementen. Da der grösste gemeinsame Divisor aller \(D'_\varrho\) gleich \(d'_\varrho\) ist, so ist der aller \(D_\varrho\) gleich \(d'_\varrho : d_\varrho\). Nun sind aber die Unterdeterminanten \((\varrho-1)\)\textsuperscript{ten} Grades, die den Elementen der \Sperr{letzten} Zeile einer Determinante \(D_\varrho\) entsprechen, reducirte Determinanten \(D_{\varrho-1}\) und folglich sämmtlich durch \(d'_{\varrho-1} : d_{\varrho-1}\) theilbar. Daher ist jede der Determinanten \(D_\varrho\), also auch ihr grösster gemeinsamer Divisor \(d'_\varrho : d_\varrho\) durch \(d'_{\varrho-1} : d_{\varrho-1}\) theilbar, und mithin ist \(d'_\varrho : d'_{\varrho-1} = e'_\varrho\) durch \(d_\varrho : d_{\varrho-1} = e_\varrho\) theilbar.

Andere \Sperr{arithmetische} Herleitungen für den eben entwickelten Satz IX, sowie auch für alle andern oben aufgestellten Theoreme hat Hr. \textsc{Hensel}, dem ich meine \Sperr{algebraischen} Beweise mitgetheilt hatte, gefunden. Seine Herleitung des Satzes IV, der die Grundlage aller meiner Deductionen bildet, will ich ihrer besonderen Einfachheit halber hier kurz darlegen. Sei unter Anwendung der in \Go{de-F41-s1}{§. 1} benutzten Bezeichnungen \(L\) das System der \((r-1)^2\) Elemente \(a_{\varkappa\lambda}\), \(M\) das der \(r^2\) Elemente \(a_{\mu\nu}\), \(P\) das der \((r-1)r\) Elemente \(a_{\varkappa\nu}\) und \(Q\) das der \(r(r-1)\) Elemente \(a_{\mu\lambda}\). In dem System von \((2r-1)^2\) Elementen
\[\begin{array}{cc} L & P \\ Q & M \end{array} = \begin{array}{cc} a_{\varkappa\lambda} & a_{\varkappa\nu} \\ a_{\mu\lambda} & a_{\mu\nu} \end{array}\]
bezeichne ich, wie in \Go{de-F41-s1}{§. 1}, mit \(L_{\mu\nu}\) die Superdeterminanten \(r\)\textsuperscript{ten} Grades der Determinante \((r-1)\)\textsuperscript{ten} Grades \(|L| = \pm l_{r-1}\) und mit \(l_r\) ihren grössten gemeinen Divisor. Vertauscht man irgend zwei der \(r\) letzten Zeilen dieses Systems und addirt man zu den Elementen einer dieser Zeilen die entsprechenden einer andern oder subtrahirt sie von ihnen, so erhält man durch wiederholte Anwendung solcher elementaren Transformation ein neues System
\[\begin{array}{cc} L & P \\ Q' & M'. \end{array}\]

Die Superdeterminanten \(L'_{\mu\nu}\) von \(L\) in diesem System sind ganzzahlige lineare Verbindungen der \(L_{\mu\nu}\) und umgekehrt, so dass \(l_r\) für beide Systeme denselben Werth hat. Ebenso bleibt der absolute Werth \(m_r\) der Determinante \(r\)\textsuperscript{ten} Graden\Sic{f364} \(|M|\) und der grösste gemeinsame Divisor \(m_{r-1}\) ihrer Unterdeterminanten \((r-1)\)\textsuperscript{ten} Grades bei dem Übergange von \(M\) zu \(M'\) ungeändert. Da aber \(Q\) aus \(r\) Zeilen und nur \(r-1\) Spalten besteht, so kann man durch die obige Umformung bewirken, dass die Elemente einer Zeile von \(Q'\), z. B. die der letzten Zeile sämmtlich verschwinden. Man kann etwa, um diesen Zweck zu erreichen, das System \(Q\) auf ein dreieckiges reduciren (vergl. \textsc{Dirichlet}, \NFolio{F41}{44}Zahlentheorie 2. Aufl. S. 444; 3. Aufl. S. 486). Jede Determinante \(L'_{\mu\nu}\), für die \(\mu = \mu_r\) ist, zerfällt dann in das Product aus \(l_{r-1}\) und einem Elemente der letzten Zeile vor\Sic{f365} \(M'\). Haben also diese \(r\) Elemente den grössten gemeinsamen Theiler \(k\), so haben jene \(r\) Determinanten \(L'_{\mu\nu}\) den grössten gemeinsamen Theiler \(k l_{r-1}\), und mithin ist \(k l_{r-1}\) durch \(l_r\) theilbar. Ordnet man aber die Determinante \(|M'|\) nach den Elementen der letzten Zeile, so erkennt man, dass \(m_r\) durch \(k m_{r-1}\) theilbar ist. Folglich muss, da \(k l_{r-1}\) durch \(l_r\) und \(m_r\) durch \(k m_{r-1}\) theilbar ist, auch \(l_{r-1} m_r\) durch \(l_r m_{r-1}\) theilbar sein.

\selectlanguage{german}\frenchspacing
\UnitStart{F42}{1}{1894b. Das Trägheitsgesetz der quadratischen Formen}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1894, pp.~241–256}
\NFolio{F42}{241}\ChapTitle{Über das Trägheitsgesetz der quadratischen Formen.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Betrachtet man zwei quadratische Formen mit reellen Coefficienten als aequivalent, wenn jede durch eine reelle lineare Substitution in die andere transformirt werden kann, so umfasst jede Classe Formen, die nur die Quadrate der Variabeln enthalten, und in allen diesen Formen findet sich die gleiche Anzahl von positiven und von negativen Coefficienten. Die Differenz dieser Anzahlen nenne ich die \Sperr{Signatur}, ihre Summe den \Sperr{Rang} der Classe und auch jeder individuellen Form der Classe. Der Rang \(r\) einer quadratischen Form ist gleich dem Range ihrer Determinante, also dadurch bestimmt, dass die aus dem Systeme ihrer Coefficienten gebildeten Determinanten \((r+1)\)\textsuperscript{ten} Grades alle verschwinden, die \(r\)\textsuperscript{ten} Grades aber nicht sämmtlich. Die Signatur \(s\) der Form
\[\sideset{}{_1^n}\sum\limits_{\alpha,\beta} a_{\alpha\beta} x_\alpha x_\beta \tag{1.}\]
ist gleich der Differenz zwischen der Anzahl der Zeichenfolgen und der der Zeichenwechsel in der Reihe der \(r+1\) Grössen\FA{q-F42-0-2}
\[A_0 = 1, A_1 = a_{11}, A_2 = a_{11} a_{22} - a_{12}^2, \ldots A_r = \sum \pm a_{11} \ldots a_{rr}. \tag{2.}\]
Dabei ist aber vorausgesetzt, dass keine dieser Determinanten verschwindet. Ist diese Bedingung nicht erfüllt, so versucht man in der Regel zunächst, ob ihr nicht vielleicht bei einer anderen Anordnung der Variabeln genügt wird. Es giebt aber Fälle, wo bei jeder Anordnung einzelne jener Ausdrücke Null sind, z. B. wenn die Hauptelemente \(a_{11},\penalty300  a_{22},\penalty300  \ldots a_{nn}\) sämmtlich verschwinden. Dann kann man die Signatur berechnen, indem man durch eine Transformation zu einer aequivalenten Form übergeht, und es ist leicht zu zeigen, dass es in jeder Classe Formen giebt, die der obigen Bedingung genügen.

Bequemer ist es aber in diesem Falle, die Signatur mittelst einer von Hrn. \textsc{Gundelfinger} gefundenen Regel zu berechnen. (\textsc{Hesse}, Analytische Geometrie des Raumes, 3. Aufl. S. 460; \textsc{Crelle}'s Journal Bd. 91, S. 235).

\NFolio{F42}{242}Man kann die Variabeln stets so anordnen, dass unter den Grössen \Go{de-q-F42-0-2}{(2.)} nie zwei auf einander folgende verschwinden, und dass \(A_r\) von Null verschieden ist. Ist dann \(A_\varrho = 0\), so haben \(A_{\varrho-1}\) und \(A_{\varrho+1}\) entgegengesetzte Vorzeichen, und die Signatur \(s\) ist gleich der Differenz zwischen der Anzahl der Zeichenfolgen und der der Zeichenwechsel in der Reihe \Go{de-q-F42-0-2}{(2.)}, wobei es gleichgültig ist, ob man die verschwindenden Determinanten als positiv oder negativ betrachtet. (Für ternäre Formen findet sich diese Regel schon bei \textsc{Gauss}, Disqu. arithm. §. 271). Versteht man nach \textsc{Kronecker} unter \(\operatorname{sign}(a)\) den Werth \(+1\) oder \(-1\) oder \(0\), je nachdem \(a\) positiv oder negativ oder Null ist, so ist demnach\FA{q-F42-0-3}
\[s = \sideset{}{_1^r}\sum\limits_{\varrho} \operatorname{sign}(A_{\varrho-1} A_\varrho). \tag{3.}\]
Zu diesem Resultate führt in besonders einfacher Weise der Weg, auf dem ich in meiner Arbeit \Sperr{\Go{de-F10}{Über das \textsc{Pfaff}'sche Problem}} (\textsc{Crelle}'s Journal, Bd. 82; \Go{de-F10-s5}{§. 5}) analoge Eigenschaften der alternirenden Systeme erhalten habe.

Aus den Vorzeichen der Grössen \Go{de-q-F42-0-2}{(2.)} kann man, aber nicht nach der Formel \Go{de-q-F42-0-3}{(3.)}, die Signatur auch dann noch berechnen, wenn an einer oder mehreren Stellen \Sperr{zwei} auf einander folgende derselben verschwinden, doch im allgemeinen nicht mehr, wenn \Sperr{drei} auf einander folgende Null sind. Es giebt aber specielle Arten quadratischer Formen, bei denen, auch wenn beliebig viele der Grössen \Go{de-q-F42-0-2}{(2.)} Null sind, die Signatur auf diesem Wege gefunden werden kann. Dies tritt namentlich bei solchen Formen ein, deren Coefficienten \(a_{\alpha\beta}\) nur von der Summe der Indices \(\alpha+\beta\) abhängen, und bei solchen, deren Coefficienten bei der Elimination einer Variabeln aus zwei algebraischen Gleichungen nach der Methode von \textsc{Bézout} auftreten. Durch die Betrachtung derselben kann man die Sätze, die \textsc{Kronecker} über die \textsc{Sturm}'schen Functionen gefunden hat, indem er das ursprüngliche \textsc{Sturm}'sche Verfahren mit den Ergebnissen der Theorie der quadratischen Formen verglich, ohne Benutzung desselben allein aus identischen Determinantenrelationen ableiten.

\Head{\SecMark{F42-s1}{§ 1}§. 1.}
In dem Philophical\Sic{f366} Magazine vom Jahre 1851 (S. 297) theilt \textsc{Sylvester} ohne Beweis ein bemerkenswerthes Theorem über Determinanten mit, das er bezeichnet als one of the most prolific in results of any with which I am acquainted. Da es die Grundlage der ganzen folgenden Untersuchung bildet, so will ich den Beweis, den ich dafür im 86. Bande von \textsc{Crelle}'s Journal (S. 54) gegeben habe, auf eine \NFolio{F42}{243}Form bringen, die mit der hier entwickelten Theorie im engsten Zusammenhange steht. Ist
\[\varphi = \sideset{}{_1^n}\sum\limits_{\alpha,\beta} a_{\alpha\beta} x_\alpha y_\beta \tag{1.}\]
eine bilineare Form von zwei Reihen von je \(n\) Variabeln \(x_1, \ldots x_n\), \(y_1 \ldots y_n\), und setzt man
\[\xi_\beta = \frac{\partial \varphi}{\partial y_\beta} = \sum\limits_{\alpha} a_{\alpha\beta} x_\alpha, \eta_\alpha = \frac{\partial \varphi}{\partial x_\alpha} = \sum\limits_{\beta} a_{\alpha\beta} y_\beta \tag{2.}\]
und
\[\psi = \begin{vmatrix} a_{11} & \ldots & a_{1r} & \eta_1 \\ \dots & \dots & \dots & \dots \\ a_{r1} & \ldots & a_{rr} & \eta_r \\ \xi_1 & \ldots & \xi_r & \varphi \end{vmatrix} = \sum B_{\alpha\beta} x_\alpha y_\beta, \tag{3.}\]
so ist\FA{q-F42-1-4}
\[B_{\alpha\beta} = \begin{vmatrix} a_{11} & \ldots & a_{1r} & a_{1\beta} \\ \dots & \dots & \dots & \dots \\ a_{r1} & \ldots & a_{rr} & a_{r\beta} \\ a_{\alpha 1} & \ldots & a_{\alpha r} & a_{\alpha\beta} \end{vmatrix}. \tag{4.}\]
Ist also einer der beiden Indices \(\alpha\) oder \(\beta \leq r\), so ist \(B_{\alpha\beta} = 0\). Demnach hängt \(\psi\) nur von den Variabeln \(x_{r+1}, \ldots x_n\) und \(y_{r+1}, \ldots y_n\) ab, und verschwindet identisch, wenn alle aus den Coefficienten von \(\varphi\) gebildeten Determinanten \((r+1)\)\textsuperscript{ten} Grades Null sind. Ist
\[A_r = \sum \pm a_{11} \ldots a_{rr} \tag{5.}\]
von Null verschieden, so sind \(\xi_1 \ldots \xi_r,\penalty300  x_{r+1},\penalty300  \ldots x_n\) \(n\) von einander unabhängige lineare Functionen von \(x_1, \ldots x_n\). Setzt man
\[\chi = - \begin{vmatrix} a_{11} & \ldots & a_{1r} & \eta_1 \\ \dots & \dots & \dots & \dots \\ a_{r1} & \ldots & a_{rr} & \eta_r \\ \xi_1 & \ldots & \xi_r & 0 \end{vmatrix}, \tag{6.}\]
so ist\FA{q-F42-1-7}
\[A_r \varphi = \chi + \psi \tag{7.}\]
und demnach ist \(\varphi\), als Function von \(\xi_1,\penalty300  \ldots \xi_r,\penalty300  x_{r+1},\penalty300  \ldots x_n\) und \(\eta_1,\penalty300  \ldots \eta_r,\penalty300  y_{r+1},\penalty300  \ldots y_n\) betrachtet, in eine Summe von zwei bilinearen Formen \Sperr{zerlegbar}, von denen die eine \(\chi\) nur von \(\xi_1, \ldots \xi_r\) und \(\eta_1, \ldots \eta_r\) abhängt, die andere \(\psi\) nur von \(x_{r+1}, \ldots x_n\) und \(y_{r+1}, \ldots y_n\). Folglich ist die Determinante dieser Form gleich dem Producte der Determinanten von \(\chi\) und von \(\psi\).

\NFolio{F42}{244}Da aber \(\chi\) die adjungirte Form von \(\sideset{}{_1^r}\sum\limits_{\alpha,\beta} a_{\alpha\beta} x_\alpha y_\beta\) ist, so ist ihre Determinante gleich \(A_r^{r-1}\). Die Determinante von \(\psi\) ist
\[\sum \pm B_{r+1,r+1} \ldots B_{nn}\]
Betrachtet man aber \(\chi + \psi\) als Function von \(x_1, \ldots x_n\), so tritt zu der eben berechneten Determinante noch das Product der Substitutionsdeterminanten \(A_r A_r\) als Factor hinzu. So ergiebt sich \textsc{Sylvester}'s Determinantensatz
\[\sum \pm B_{r+1,r+1} \ldots B_{nn} = A_r^{n-r-1} \sum \pm a_{11} \ldots a_{nn}. \tag{8.}\]
Diese Formel ist ganz allgemein gültig, weil sie für alle Werthe der Coefficienten \(a_{\alpha\beta}\) dargethan ist, für die \(A_r\) von Null verschieden ist.

Wenn die Determinanten \((r+1)\)\textsuperscript{ten} Grades \(B_{\alpha\beta}\) sämmtlich verschwinden, aber \(A_r\) von Null verschieden ist, so ist \(\varphi = A_r^{-1} \psi\)\Sic{f367} eine bilineare Form von \(r+r\) unabhängigen Variabeln \(\xi_1, \ldots \xi_r\) und \(\eta_1 \ldots \eta_r\), und folglich verschwinden alle Unterdeterminanten \((r+1)\)\textsuperscript{ten} Grades aus den Coefficienten \(a_{\alpha\beta}\). Dieser Satz von \textsc{Kronecker} (\textsc{Crelle}'s Journal, Bd. 72, S. 152) ist daher in \textsc{Sylvester}'s Determinantensatz enthalten, und kann auch auf folgendem Wege daraus hergeleitet werden. Ersetzt man in der Determinante \Go{de-q-F42-1-4}{(4.)} das letzte Element durch \(0\), so geht sie in \(B_{\alpha\beta} - A_r a_{\alpha\beta}\) über. Sind demnach \(\alpha\beta \ldots \vartheta\) irgend \(s\) der Indices \(1,\penalty300  2,\penalty300  \ldots n\) und ebenso \(\varkappa\lambda \ldots \tau\), so ist
\[\sum + (B_{\alpha\varkappa} - A_r a_{\alpha\varkappa}) \ldots (B_{\vartheta\tau} - A_r a_{\vartheta\tau}) = A_r^{s-1} \begin{vmatrix} a_{11} & \ldots & a_{1r} & a_{1\varkappa} & \ldots & a_{1\tau} \\ \dots & \dots & \dots & & & \\ a_{r1} & \ldots & a_{rr} & a_{r\varkappa} & \ldots & a_{r\tau} \\ a_{\alpha 1} & \ldots & a_{\alpha r} & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\vartheta 1} & \ldots & a_{\vartheta r} & 0 & \ldots & 0 \end{vmatrix},\text{\Sic{f368}}\]
verschwindet mithin identisch, falls \(s > r\) ist. Ist also \(A_r\) von Null verschieden, und sind alle Determinanten \(B_{\alpha\beta} = 0\), so verschwinden alle Determinanten \(s\)\textsuperscript{ten} Grades des Systems \(a_{\alpha\beta}\). Ist \(s = r\), so ist identisch
\[\sum \pm (A_r a_{\alpha\varkappa} - B_{\alpha\varkappa}) \ldots (A_r a_{\vartheta\tau} - B_{\vartheta\tau}) = A_r^{r-1} \left(\sum \pm a_{\alpha 1} \ldots a_{\vartheta r}\right) \left(\sum \pm a_{1\varkappa} \ldots a_{r\tau}\right) \tag{9.}\]
und folglich unter derselben Voraussetzung\FA{q-F42-1-10}
\[\left(\sum \pm a_{11} \ldots a_{rr}\right) \left(\sum \pm a_{\alpha\varkappa} \ldots a_{\vartheta\tau}\right) = \left(\sum \pm a_{\alpha 1} \ldots a_{\vartheta r}\right) \left(\sum \pm a_{1\varkappa} \ldots a_{r\tau}\right), \tag{10.}\]
wie ich auf einem anderen Wege im 82. Bande von \textsc{Crelle}'s Journal (S. 240, 1) bewiesen habe.

Für den Fall, wo \(a_{\alpha\beta} = a_{\beta\alpha}\) und
\[\varphi = \sum a_{\alpha\beta} x_\alpha x_\beta\] \NFolio{F42}{245}eine quadratische Form von \(x_1, \ldots x_n\) ist, ergiebt sich aus der Formel \Go{de-q-F42-1-7}{(7.)} eine wichtige Folgerung. Ist \(A_r\) von Null verschieden, so sind
\[\xi_1, \ldots \xi_r, x_{r+1}, \ldots x_n\]
unabhängige Variabeln, und da \(\chi\) nur von \(\xi_1, \ldots \xi_r\) und \(\psi\) nur von \(x_{r+1}, \ldots x_n\) abhängt, so kann man \(\varphi\) in eine Summe von Quadraten transformiren, indem man jede der beiden Functionen \(\chi\) und \(\psi\) für sich transformirt. Daher ist Signatur und Rang von \(\varphi\) gleich der Summe der Signaturen bez. Rangzahlen von \(\chi\) und von \(\psi\). Ist aber die Determinante einer quadratischen Form von \(r\) Variabeln \(A_r^{-1}\chi\) von Null verschieden, so hat sie dieselbe Signatur wie ihre reciproke Form. Denn wird sie durch eine Substitution von nicht verschwindender Determinante in eine Summe von \(r\) Quadraten \(\sum c_\varrho y_\varrho^2\) transformirt, so geht \(\sum \frac{1}{c_\varrho} y_\varrho^2\) durch die transponirte Substitution in die reciproke Form über. Demnach ergiebt sich der Satz:

Die Signatur (der Rang) der quadratischen Form
\[\varphi = \sum\limits_{\alpha, \beta}{}_{1}^{n} a_{\alpha\beta} x_\alpha x_\beta\]
ist, wenn man
\[A_r = \sum \pm a_{11} \ldots a_{rr}, B_{\alpha\beta} = \sum \pm a_{11} \ldots a_{rr} a_{\alpha\beta}\]
setzt, falls \(A_r\) von Null verschieden ist, gleich der Summe der Signaturen (Rangzahlen) der beiden quadratischen Formen
\[\sum\limits_{\alpha, \beta}{}_{1}^{r} a_{\alpha\beta} x_\alpha x_\beta \text{ und } \frac{1}{A_r} \sum\limits_{\alpha, \beta}{}_{r+1}^{n} B_{\alpha\beta} x_\alpha x_\beta,\]
von denen die erste aus der Form \(\varphi\) hervorgeht, indem man darin \(x_{r+1}, \ldots x_n\) Null setzt, die andere, indem man darin \(\frac{\partial \varphi}{\partial x_1}, \ldots \frac{\partial \varphi}{\partial x_r}\) Null setzt.

\Head{\SecMark{F42-s2}{§ 2}§. 2.}
Zu dem in der Einleitung erwähnten Satze des Hrn. \textsc{Gundelfinger} kann man durch folgende Überlegungen gelangen.

1. Wenn in einem symmetrischen Systeme die Hauptunterdeterminante \(r\)\textsuperscript{ten} Grades
\[A_r = \sum \pm a_{11} \ldots a_{rr}\]
von Null verschieden ist, aber alle Hauptunterdeterminanten \((r + 1)\)\textsuperscript{ten} Grades
\[\sum \pm a_{11} \ldots a_{rr} a_{\alpha\alpha} \qquad (\alpha = r + 1, \ldots n)\] \NFolio{F42}{246}und \((r + 2)\)\textsuperscript{ten} Grades
\[\sum \pm a_{11} \ldots a_{rr} a_{\alpha\alpha} a_{\beta\beta} \qquad (\alpha, \beta = r + 1, \ldots n)\]
verschwinden, so verschwinden alle Unterdeterminanten \((r + 1)\)\textsuperscript{ten} Grades.

\Sperr{Hauptunterdeterminante} nenne ich eine Unterdeterminante, deren Diagonalelemente (Hauptelemente) alle der Diagonale des gegebenen Systems angehören. Ist \(B_{\alpha\beta}\) die Determinante \Go{de-q-F42-1-4}{(4.)} \Go{de-F42-s1}{§. 1}, so ist \(B_{\alpha\beta} = B_{\beta\alpha}\) und nach einem bekannten Satze über die adjungirten Systeme oder auch nach dem Satze von \textsc{Sylvester}\FA{q-F42-2-1}
\[B_{\alpha\alpha} B_{\beta\beta} - B_{\alpha\beta}^2 = A_r \sum \pm a_{11} \ldots a_{rr} a_{\alpha\alpha} a_{\beta\beta}, \tag{1.}\]
also gleich Null, und weil \(B_{\alpha\alpha} = 0\) ist, so ist auch \(B_{\alpha\beta} = 0\). Nach dem Satze von \textsc{Kronecker} verschwinden daher in dem System \(a_{\alpha\beta}\) alle Unterdeterminanten \((r + 1)\)\textsuperscript{ten} Grades.

2. Wenn in einem symmetrischen Systeme alle Hauptunterdeterminanten \(r\)\textsuperscript{ten} und \((r + 1)\)\textsuperscript{ten} Grades verschwinden, so verschwinden alle Unterdeterminanten \(r\)\textsuperscript{ten} und höheren Grades.

Ist \(r = 1\), so ist nach der Voraussetzung \(a_{\alpha\alpha} = 0\) und \(a_{\alpha\alpha} a_{\beta\beta} - a_{\alpha\beta}^2 = 0\), also auch \(a_{\alpha\beta} = 0\). Ich nehme daher an, der Satz sei für einen bestimmten Werth von \(r\) bereits bewiesen und zeige, dass er dann auch für den Werth \(r + 1\) richtig ist. In dem betrachteten symmetrischen Systeme verschwinden demnach alle Hauptunterdeterminanten \((r + 1)\)\textsuperscript{ten} und \((r + 2)\)\textsuperscript{ten} Grades. Wenn dann erstens ausserdem noch alle Hauptunterdeterminanten \(r\)\textsuperscript{ten} Grades verschwinden, so sind nach den Voraussetzungen des Inductionsschlusses alle Unterdeterminanten \(r\)\textsuperscript{ten} und höheren Grades Null. Ist aber zweitens eine Hauptunterdeterminante \(r\)\textsuperscript{ten} Grades, z. B. \(A_r\) von Null verschieden, so verschwinden nach Satz 1. alle Unterdeterminanten \((r + 1)\)\textsuperscript{ten} Grades und folglich auch alle von höherem Grade.

3. Ist \(r\) der Rang eines symmetrischen Systems, so giebt es in demselben eine nicht verschwindende \Sperr{Haupt}unterdeterminante vom Grade \(r\).

Nach der Voraussetzung verschwinden alle Hauptunterdeterminanten \((r + 1)\)\textsuperscript{ten} Grades. Sollten also auch alle Hauptunterdeterminanten \(r\)\textsuperscript{ten} Grades verschwinden, so würden nach 2. alle Unterdeterminanten \(r\)\textsuperscript{ten} Grades Null sein. Dann wäre aber der Rang des Systems kleiner als \(r\).

Im 82. Bande von \textsc{Crelle}'s Journal (S. 242) habe ich diesen Satz auf einem anderen Wege hergeleitet [vergl. oben Formel \Go{de-q-F42-1-10}{(10.)} \Go{de-F42-s1}{§. 1}]. Einen dritten Beweis giebt Hr. \textsc{Gundelfinger}, \textsc{Crelle}'s Journal Bd. 91, S. 229.

\NFolio{F42}{247}4. Man kann die Variabeln einer beliebigen quadratischen Form \(\sum a_{\alpha\beta} x_\alpha x_\beta\) vom Range \(r\) stets in einer solchen Reihenfolge mit \(x_1,\penalty300  x_2,\penalty300  \ldots x_n\) bezeichnen, dass unter den Grössen\FA{q-F42-2-2}
\[A_0 = 1, A_1 = a_{11}, A_2 = a_{11} a_{22} - a_{12}^2, \ldots A_r = \sum \pm a_{11} \ldots a_{rr} \tag{2.}\]
nie zwei auf einander folgende verschwinden, und dass \(A_r\) von Null verschieden ist.

Wenn die \(n\) Elemente \(a_{\alpha\alpha}\) nicht sämmtlich verschwinden, so wähle man die erste Variable so, dass \(a_{11}\) von Null verschieden ist. Wenn die Unterdeterminanten \(a_{11} a_{\alpha\alpha} - a_{1\alpha}^2\) nicht sämmtlich verschwinden, so wähle man die zweite Variable so, dass \(A_2\) von Null verschieden ist, u. s. w. Gelangt man so bis zu der von Null verschiedenen Determinante \(A_\varrho = \sum \pm a_{11} \ldots a_{\varrho\varrho}\), sind aber alle Unterdeterminanten
\[\sum \pm a_{11} \ldots a_{\varrho\varrho} a_{\alpha\alpha} \qquad (\alpha = \varrho + 1, \ldots n)\]
Null, so können, falls \(\varrho < r\) ist, nach 1. nicht alle Unterdeterminanten
\[\sum \pm a_{11} \ldots a_{\varrho\varrho} a_{\alpha\alpha} a_{\beta\beta} \qquad (\alpha, \beta = \varrho + 1, \ldots n)\]
verschwinden. Daher kann man \(x_{\varrho+1}\) und \(x_{\varrho+2}\) so wählen, dass zwar \(A_{\varrho+1} = 0\), aber \(A_{\varrho+2}\) von Null verschieden ist. Ergiebt sich also bei Anwendung dieser Regel \(A_{r-1} = 0\), so wird \(A_r\) von Null verschieden. Aber auch wenn \(A_{r-1}\) von Null verschieden ist, können nicht alle Unterdeterminanten \(\sum \pm a_{11} \ldots a_{r-1, r-1} a_{\alpha\alpha} = 0\) sein. Denn weil \(r\) der Rang der Form ist, sind alle Unterdeterminanten \((r + 1)\)\textsuperscript{ten} Grades
\[\sum \pm a_{11} \ldots a_{r-1, r-1} a_{\alpha\alpha} a_{\beta\beta} = 0,\]
und folglich müssten nach 1. alle Unterdeterminanten \(r\)\textsuperscript{ten} Grades verschwinden, also der Rang des Systems kleiner als \(r\) sein. Man kann aber auch von irgend einer nicht verschwindenden Hauptunterdeterminante \(A_r\) ausgehen, die nach 3. stets existirt, zu dieser eine nicht verschwindende Hauptunterdeterminante \(A_{r-1}\) suchen u. s. w. Kommt man dann zu einer Hauptunterdeterminante \(A_{\varrho+1}\), deren Hauptunterdeterminanten \(\varrho\)\textsuperscript{ten} Grades alle Null sind, so können doch, da \(A_{\varrho+1}\) von Null verschieden ist, nicht alle Unterdeterminanten \(\varrho\)\textsuperscript{ten} Grades von \(A_{\varrho+1}\) verschwinden. Ist z. B. der Coefficient \(B_\varrho\) von \(a_{\varrho, \varrho+1}\) von Null verschieden, und bezeichnet man den Coefficienten von \(a_{\varrho\varrho}\) mit \(C_\varrho\), so ist nach der Formel \(A_{\varrho+1} A_{\varrho-1} = A_\varrho C_\varrho - B_\varrho^2 = - B_\varrho^2\) die Determinante \(A_{\varrho-1}\) von Null verschieden.

Endlich kann man auch mit irgend einer nicht verschwindenden Hauptunterdeterminante \(A_s\) \((0 < s < r)\) anfangen und zu dieser
\[A_{s+1}, A_{s+2}, \ldots A_r \text{ und } A_{s-1}, A_{s-2} \ldots A_1\]
den geforderten Bedingungen gemäss bestimmen.

\NFolio{F42}{248}\Head{\SecMark{F42-s3}{§ 3}§. 3.}
Die \(n\) Variabeln einer quadratischen Form vom Range \(r\)
\[\xi = \sum\limits_{\alpha, \beta}{}_{1}^{n} a_{\alpha\beta} x_\alpha x_\beta\]
seien in einer solchen Reihenfolge mit \(x_1,\penalty300  x_2,\penalty300  \ldots x_n\) bezeichnet, dass von den \(r + 1\) Grössen (2) \Go{de-F42-s2}{§. 2} nie zwei auf einander folgende verschwinden, und dass \(A_r\) von Null verschieden ist. Die Reihenfolge braucht nicht nothwendig auf dem im vorigen Paragraphen angegebenen Wege ermittelt zu sein. (Dabei ist nämlich nur dann \(A_{\varrho+1} = 0\), wenn alle Determinanten
\[\sum \pm a_{11} \ldots a_{\varrho\varrho} a_{\alpha\alpha} \qquad (\alpha = \varrho + 1, \ldots n)\]
verschwinden. Diese Bedingung braucht aber hier nicht erfüllt zu sein.) Setzt man
\[B_\varrho = \begin{vmatrix} a_{11} & \ldots & a_{1, \varrho-1} & a_{1, \varrho+1} \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1, 1} & \ldots & a_{\varrho-1, \varrho-1} & a_{\varrho-1, \varrho+1} \\ a_{\varrho 1} & \ldots & a_{\varrho, \varrho-1} & a_{\varrho, \varrho+1} \end{vmatrix}, \quad C_\varrho = \begin{vmatrix} a_{11} & \ldots & a_{1, \varrho-1} & a_{1, \varrho+1} \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1, 1} & \ldots & a_{\varrho-1, \varrho-1} & a_{\varrho-1, \varrho+1} \\ a_{\varrho+1, 1} & \ldots & a_{\varrho+1, \varrho-1} & a_{\varrho+1, \varrho+1} \end{vmatrix},\]
\((B_1 = a_{12}, C_1 = a_{22})\), so ist nach Formel \Go{de-q-F42-2-1}{(1.)} \Go{de-F42-s2}{§. 2}\FA{q-F42-3-1}
\[A_{\varrho-1} A_{\varrho+1} = A_\varrho C_\varrho - B_\varrho^2. \tag{1.}\]

Ist nun \(A_\varrho = 0\), so sind nach Voraussetzung \(A_{\varrho-1}\) und \(A_{\varrho+1}\), also auch \(B_\varrho\) von Null verschieden, und folglich haben \(A_{\varrho-1}\) und \(A_{\varrho+1}\) entgegengesetzte Vorzeichen. Setzt man
\[\xi_\alpha = \frac{1}{2} \frac{\partial \xi}{\partial x_\alpha} = \sum\limits_{\beta} a_{\alpha\beta} x_\beta\]
und
\[\eta^{(\varrho)} = \begin{vmatrix} a_{11} & \ldots & a_{1\varrho} & \xi_1 \\ \dots & \dots & \dots & \dots \\ a_{\varrho 1} & \ldots & a_{\varrho\varrho} & \xi_\varrho \\ \xi_1 & \ldots & \xi_\varrho & \xi \end{vmatrix}, \quad \zeta^{(\varrho)} = - \begin{vmatrix} a_{11} & \ldots & a_{1\varrho} & \xi_1 \\ \dots & \dots & \dots & \dots \\ a_{\varrho 1} & \ldots & a_{\varrho\varrho} & \xi_\varrho \\ \xi_1 & \ldots & \xi_\varrho & 0 \end{vmatrix},\]
so ist, wie in \Go{de-F42-s1}{§. 1} gezeigt, \(\eta^{(\varrho)} = \sum B_{\alpha\beta} x_\alpha x_\beta\) eine quadratische Form, die nur von den Variabeln \(x_{\varrho+1}, \ldots x_n\) abhängt, und wenn \(r\) der Rang von \(\xi\) ist, so verschwindet die Form \(\eta^{(r)}\) identisch, weil ihre Coefficienten Unterdeterminanten \((r + 1)\)\textsuperscript{ten} Grades des Systems \(a_{\alpha\beta}\) sind. Ferner ist\FA{q-F42-3-2}
\[A_\varrho \xi = \zeta^{(\varrho)} + \eta^{(\varrho)} \tag{2.}\]
und folglich\FA{q-F42-3-3}
\[\xi = \eta^{(0)} = \frac{\zeta^{(r)}}{A_r}. \tag{3.}\]

\NFolio{F42}{249}Setzt man endlich \(y_1 = \xi_1, y_{r+1} = 0\),
\[y_\varrho = \begin{vmatrix} a_{11} & \ldots & a_{1,\varrho-1} & \xi_1 \\ \dots & \dots & \dots & \dots \\ a_{\varrho 1} & \ldots & a_{\varrho,\varrho-1} & \xi_\varrho \end{vmatrix},\]
so ist nach dem Determinantensatze \Go{de-q-F42-2-1}{(1.)} \Go{de-F42-s2}{§. 2}
\[A_{\varrho-1}\eta^{(\varrho)} = A_\varrho \eta^{(\varrho-1)} - y_\varrho^2\]
oder
\[\frac{\eta^{(\varrho-1)}}{A_{\varrho-1}} - \frac{\eta^{(\varrho)}}{A_\varrho} = \frac{\zeta^{(\varrho)}}{A_\varrho} - \frac{\zeta^{(\varrho-1)}}{A_{\varrho-1}} = \frac{y_\varrho^2}{A_{\varrho-1}A_\varrho}. \tag{4.}\]

Sind also \(A_0,\penalty300  A_1,\penalty300  \ldots A_r\) von Null verschieden, so ist nach \Go{de-q-F42-3-3}{(3.)}\FA{q-F42-3-5}
\[\xi = \sideset{}{_1^r}\sum\limits_{\varrho} \frac{y_\varrho^2}{A_{\varrho-1}A_\varrho}. \tag{5.}\]

Aus dieser bekannten Transformation von \textsc{Gauss} und \textsc{Jacobi} ergiebt sich die Formel\FA{q-F42-3-6}
\[s = \sideset{}{_1^r}\sum\limits_{\varrho} \operatorname{sign}(A_{\varrho-1}A_\varrho) \tag{6.}\]
für die Signatur der Form \(\xi\).

Damit die entwickelten Formeln auch brauchbar bleiben, wenn \(A_\varrho = 0\) ist, forme ich sie in folgender Weise um. Setzt man
\[z_\varrho = \begin{vmatrix} a_{11} & \ldots & a_{1,\varrho-1} & \xi_1 \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1,1} & \ldots & a_{\varrho-1,\varrho-1} & \xi_{\varrho-1} \\ a_{\varrho+1,1} & \ldots & a_{\varrho+1,\varrho-1} & \xi_{\varrho+1} \end{vmatrix}\]
(\(z_1 = \xi_2\)), so ist
\[A_{\varrho-1}y_{\varrho+1} = A_\varrho z_\varrho - B_\varrho y_\varrho\]
und folglich
\[A_{\varrho-1}^2 y_{\varrho+1}^2 = A_\varrho^2 z_\varrho^2 - 2A_\varrho B_\varrho z_\varrho y_\varrho + (A_\varrho C_\varrho - A_{\varrho-1}A_{\varrho+1})y_\varrho^2\]
oder\FA{q-F42-3-7}
\[\frac{\eta^{(\varrho-1)}}{A_{\varrho-1}} - \frac{\eta^{(\varrho+1)}}{A_{\varrho+1}} = \frac{y_\varrho^2}{A_{\varrho-1}A_\varrho} + \frac{y_{\varrho+1}^2}{A_\varrho A_{\varrho+1}} = \frac{A_\varrho z_\varrho^2 - 2B_\varrho z_\varrho y_\varrho + C_\varrho y_\varrho^2}{A_{\varrho-1}^2 A_{\varrho+1}}. \tag{7.}\]

Mittelst dieser Relation kann man in der Formel \Go{de-q-F42-3-5}{(5.)} für \(y_{\varrho+1}\) die Variable \(z_\varrho\) einführen. Ist dann \(A_\varrho = 0\), so sind nach der Voraussetzung \(A_{\varrho-1}\) und \(A_{\varrho+1}\) von Null verschieden. Jene quadratische Form von \(y_\varrho\) und \(z_\varrho\)
\[\frac{y_\varrho}{A_{\varrho-1}^2 A_{\varrho+1}}(-2B_\varrho z_\varrho + C_\varrho y_\varrho)\] \NFolio{F42}{250}wird also ein Product von zwei reellen linearen Formen und hat folglich die Signatur \(0\). Ebenso ist aber in der Formel \Go{de-q-F42-3-6}{(6.)} die Summe der beiden Glieder
\[\operatorname{sign}(A_{\varrho-1}A_\varrho) + \operatorname{sign}(A_\varrho A_{\varrho+1}) = 0,\]
gleichgültig ob man \(A_\varrho\) als positiv, negativ oder als verschwindend betrachtet.

Die obige Umformung kann man auch mit Hülfe des \textsc{Sylvester}'schen Determinantensatzes ausführen. Nach diesem erhält man direct
\[A_{\varrho-1}^2 \eta^{(\varrho+1)} = \begin{vmatrix} A_\varrho & B_\varrho & y_\varrho \\ B_\varrho & C_\varrho & z_\varrho \\ y_\varrho & z_\varrho & \eta^{(\varrho-1)} \end{vmatrix},\]
also nach Gleichung \Go{de-q-F42-3-1}{(1.)} die Formel \Go{de-q-F42-3-7}{(7.)}.

Der Vollständigkeit wegen füge ich noch folgende Bemerkung hinzu. Weil \(A_\varrho\)\Sic{f369} von Null verschieden ist, sind \(\xi_1, \ldots \xi_r\) \(r\) von einander unabhängige lineare Functionen von \(x_1, \ldots x_n\). Nun hängt \(y_\varrho\) nur von \(\xi_1, \ldots \xi_\varrho\) ab, und der Coefficient von \(\xi_\varrho\) ist \(A_{\varrho-1}\), und \(z_\varrho\) hängt nur von \(\xi_1, \ldots \xi_{\varrho+1}\) ab, und der Coefficient von \(\xi_{\varrho+1}\) ist \(A_{\varrho-1}\). Daher sind die an Stelle von \(\xi_1, \ldots \xi_r\) eingeführten \(r\) neuen Variabeln unabhängige lineare Verbindungen dieser \(r\) Veränderlichen.

Das oben erhaltene Ergebniss ist übrigens ganz der Regel analog, zu der man durch Anwendung einer reellen orthogonalen Substitution geführt wird. Durch eine solche kann man die quadratische Form \(\xi\) stets in \(c_1 y_1^2 + \ldots + c_r y_r^2\) transformiren. Die \(r\) (verschiedenen oder gleichen) Coefficienten \(c_1, \ldots c_r\) sind die \(r\) nicht verschwindenden Wurzeln der charakteristischen Gleichung
\[|xe_{\alpha\beta} - a_{\alpha\beta}| = 0 \qquad (\alpha, \beta = 1, 2, \ldots n),\]
wo \(e_{\alpha\beta} = 0\) oder \(1\) ist, je nachdem \(\alpha\) und \(\beta\) verschieden oder gleich sind. Da die Wurzeln dieser Gleichung
\[a_0 x^n - a_1 x^{n-1} + a_2 x^{n-2} \ldots + (-1)^r a_r x^{n-r} = 0\]
alle reell sind, so können nach der \textsc{Harriot}'schen Regel nie zwei auf einander folgende der Coefficienten
\[a_0, a_1, a_2, \ldots a_r\]
verschwinden, und wenn \(a_\varrho = 0\) ist, so haben \(a_{\varrho-1}\) und \(a_{\varrho+1}\) entgegengesetzte Vorzeichen. Daher ist
\[s = \sideset{}{_1^r}\sum\limits_{\varrho} \operatorname{sign}(a_{\varrho-1}a_\varrho) \tag{8.}\]
die Differenz zwischen der Anzahl der positiven und der negativen Wurzeln der charakteristischen Gleichung, also gleich der Signatur der Form \(\xi\).

\NFolio{F42}{251}Als Anwendung der oben entwickelten Regel berechne ich die Signatur einer quadratischen Form, bei welcher \(a_{\alpha\beta} = 0\) ist, falls \(\alpha + \beta \leq n\) ist. Dagegen sei ihre Determinante
\[A = A_n = (-1)^{\frac{n(n-1)}{2}} a_{1,n}a_{2,n-1} \ldots a_{n,1}\]
von Null verschieden.

Ist \(n = 2m\) gerade, so ist
\[A = (-1)^m a_{1,n}^2 a_{2,n-1}^2 \ldots a_{m,m+1}^2.\]

Dann betrachte ich die Reihe der Determinanten
\[\begin{aligned} &A_0 = 1, A_1 = a_{m,m} = 0, A_2 = \sum \pm a_{m,m}a_{m+1,m+1} = -a_{m,m+1}^2, \\ &A_3 = \sum \pm a_{m-1,m-1}a_{m,m}a_{m+1,m+1} = 0, A_4 = \sum \pm a_{m-1,m-1} \ldots a_{m+2,m+2} \\ &\qquad\qquad = a_{m,m+1}^2 a_{m-1,m+2}^2, \text{ u. s. w.} \end{aligned}\]

Diese Grössen haben die Vorzeichen
\[+1, 0, -1, 0, +1, 0, \ldots 0, (-1)^m,\]
und mithin ist die Signatur der Form \(s = 0\).

Ist aber \(n = 2m - 1\) ungerade, so ist
\[A = (-1)^{m-1} a_{m,m}a_{m-1,m+1}^2 \ldots a_{1,n}^2.\]

Dann betrachte ich die Reihe der Determinanten
\[\begin{aligned} &A_0 = 1, A_1 = a_{m,m}, A_2 = \sum \pm a_{m-1,m-1}a_{m,m} = 0, \\ &A_3 = \sum \pm a_{m-1,m-1}a_{m,m}a_{m+1,m+1} = -a_{m,m}a_{m-1,m+1}^2, \\ &A_4 = \sum \pm a_{m-2,m-2} \ldots a_{m+1,m+1} = 0, \\ &A_5 = \sum \pm a_{m-2,m-2} \ldots a_{m+2,m+2} = +a_{m,m}a_{m-1,m+1}^2 a_{m-2,m+2}^2, \text{ u. s. w.} \end{aligned}\]

Bezeichnet man das Vorzeichen von \(a_{m,m}\) mit \(\varepsilon\), so haben diese Grössen die Vorzeichen
\[1, \varepsilon, 0, -\varepsilon, \ldots 0, (-1)^{m-1}\varepsilon,\]
und mithin ist die Signatur der Form \(s = \varepsilon\) oder\FA{q-F42-3-9}
\[s = (-1)^{\frac{n-1}{2}} \operatorname{sign}(A). \tag{9.}\]

\Head{\SecMark{F42-s4}{§ 4}§. 4.}
Die entwickelte Methode bleibt auch noch anwendbar, wenn in der Reihe der Grössen \Go{de-q-F42-2-2}{(2.)} \Go{de-F42-s2}{§. 2} nie mehr als \Sperr{zwei} auf einander folgende verschwinden. Sei \(A_{\varrho+1} = A_{\varrho+2} = 0\), aber \(A_\varrho\) und \(A_{\varrho+3}\) von Null verschieden. Setzt man dann, indem man \(\varrho\) als einen festen Index betrachtet,\NFolio{F42}{252}
\[B_{\alpha\beta} = \begin{vmatrix} a_{11} & \ldots & a_{1\varrho} & a_{1,\varrho+\beta} \\ \dots & \dots & \dots & \\ a_{\varrho 1} & \ldots & a_{\varrho\varrho} & a_{\varrho,\varrho+\beta} \\ a_{\varrho+\alpha,1} & \ldots & a_{\varrho+\alpha,\varrho} & a_{\varrho+\alpha,\varrho+\beta} \end{vmatrix}, z_\alpha = \begin{vmatrix} a_{11} & \ldots & a_{1\varrho} & \xi_1 \\ \dots & \dots & \dots & \\ a_{\varrho 1} & \ldots & a_{\varrho\varrho} & \xi_\varrho \\ a_{\varrho+\alpha,1} & \ldots & a_{\varrho+\alpha,\varrho} & \xi_{\varrho+\alpha} \end{vmatrix},\]
so ist nach dem Satze von \textsc{Sylvester}
\[A_\varrho^3 \eta^{(\varrho+3)} = \begin{vmatrix} B_{11} & B_{12} & B_{13} & z_1 \\ B_{21} & B_{22} & B_{23} & z_2 \\ B_{31} & B_{32} & B_{33} & z_3 \\ z_1 & z_2 & z_3 & \eta^{(\varrho)} \end{vmatrix}\]
und
\[A_\varrho^2 A_{\varrho+3} = \sum \pm B_{11}B_{22}B_{33},\]
also\FA{q-F42-4-1}
\[\frac{\eta^{(\varrho)}}{A_\varrho} - \frac{\eta^{(\varrho+3)}}{A_{\varrho+3}} = -\frac{1}{A_\varrho} \begin{vmatrix} B_{11} & B_{12} & B_{13} & z_1 \\ B_{21} & B_{22} & B_{23} & z_2 \\ B_{31} & B_{32} & B_{33} & z_3 \\ z_1 & z_2 & z_3 & 0 \end{vmatrix} : \begin{vmatrix} B_{11} & B_{12} & B_{13} \\ B_{21} & B_{22} & B_{23} \\ B_{31} & B_{32} & B_{33} \end{vmatrix}. \tag{1.}\]

Diese quadratische Form tritt also in der Formel \Go{de-q-F42-3-5}{(5.)} \Go{de-F42-s3}{§. 3} an die Stelle der drei Quadrate
\[\frac{y_{\varrho+1}^2}{A_\varrho A_{\varrho+1}} + \frac{y_{\varrho+2}^2}{A_{\varrho+1}A_{\varrho+2}} + \frac{y_{\varrho+3}^2}{A_{\varrho+2}A_{\varrho+3}},\]
und die Signatur dieser Form ist in der Formel \Go{de-q-F42-3-6}{(6.)} \Go{de-F42-s3}{§. 3} für die Summe der Vorzeichen der Nenner dieser drei Quadrate zu setzen. Jene Form ist aber die reciproke der Form \(A_\varrho \sideset{}{_1^3}\sum\limits_{\alpha,\beta} B_{\alpha\beta}Z_\alpha Z_\beta\), und demnach haben wir die Signatur der ternären Form \(\sum B_{\alpha\beta}Z_\alpha Z_\beta\) zu berechnen. Nun ist \(B_{11} = A_{\varrho+1} = 0\) und \(B_{11}B_{22} - B_{12}^2 = A_\varrho A_{\varrho+2} = 0\), also \(B_{12} = 0\), und \(\sum \pm B_{11}B_{22}B_{33} = A_\varrho^2 A_{\varrho+3}\), also
\[A_\varrho^2 A_{\varrho+3} = -B_{13}^2 B_{22},\]
also sind \(B_{13}\) und \(B_{22}\) von Null verschieden. Nach der am Ende des \Go{de-F42-s3}{§. 3} gegebenen Regel ist daher die Signatur der Form gleich \(\operatorname{sign}(B_{22}) = -\operatorname{sign}(A_{\varrho+3})\) und die der Form \(A_\varrho \sum B_{\alpha\beta}Z_\alpha Z_\beta\) oder ihrer reciproken Form \Go{de-q-F42-4-1}{(1.)} gleich \(-\operatorname{sign}(A_\varrho A_{\varrho+3})\). Bei der Berechnung der Signatur der Form \(\xi\) ist also in der Formel \Go{de-q-F42-3-6}{(6.)} \Go{de-F42-s3}{§. 3}, wenn \(A_{\varrho+1} = A_{\varrho+2} = 0\), aber \(A_\varrho\) und \(A_{\varrho+3}\) von Null verschieden sind, die Summe der drei Glieder
\[\operatorname{sign}(A_\varrho A_{\varrho+1}) + \operatorname{sign}(A_{\varrho+1}A_{\varrho+2}) + \operatorname{sign}(A_{\varrho+2}A_{\varrho+3}), \tag{2.}\]
die verschwinden, durch
\[-\operatorname{sign}(A_\varrho A_{\varrho+3}) \tag{2.*}\] \NFolio{F42}{253}zu ersetzen. Die Signatur hängt demnach auch dann noch von den Grössen \Go{de-q-F42-2-2}{(2.)} \Go{de-F42-s2}{§. 2} allein ab, wenn in der Reihe derselben nie mehr als zwei auf einander folgende Null sind und \(A_r\) von Null verschieden ist.

Wenn aber drei auf einander folgende dieser Grössen verschwinden, so ist, wie ich jetzt an einem Beispiel zeigen will, durch jene Grössen allein die Signatur noch nicht bestimmt. Sei \(n = 4\) und
\[\xi = a_{22}x_2^2 + a_{33}x_3^2 + 2a_{23}x_2x_3 + 2a_{14}x_1x_4,\]
also \(a_{11} = a_{12} = a_{13} = a_{24} = a_{34} = a_{44} = 0\), dagegen sei \(a_{14}\) von Null verschieden und \(a_{22}a_{33} - a_{23}^2 > 0\). Daher ist \(a_{22}\) von Null verschieden, kann aber positiv oder negativ sein. Betrachtet man die Variabeln in der Reihenfolge \(x_2,\penalty300  x_3,\penalty300  x_1,\penalty300  x_4\), so hat man die vier Grössen
\[1, \quad a_{22}, \quad a_{22}a_{33} - a_{23}^2, \quad 0, \quad -a_{14}^2(a_{22}a_{33} - a_{23}^2)\]
zu berechnen, und mithin ist nach \Go{de-F42-s3}{§. 3} die Signatur \(s = 2\operatorname{sign}(a_{22})\). Durch die Grössen \(A_0 = 1\), \(A_1 = A_2 = A_3 = 0\) und die negative Grösse \(A_4\) allein ist also \(s\) nicht bestimmt.

\Head{\SecMark{F42-s5}{§ 5}§. 5.}
Es giebt specielle symmetrische Systeme, für die sich die Signatur von \(\xi\) aus den Grössen \Go{de-q-F42-2-2}{(2.)} \Go{de-F42-s2}{§. 2} allein auch dann berechnen lässt, wenn beliebig viele derselben verschwinden. Dazu gehören besonders die Systeme, bei denen
\[a_{\alpha\beta} = a_{\alpha+\beta} \qquad (\alpha, \beta = 0, 1, \ldots n-1)\]
nur von der Summe der Indices abhängt, und die ich \Sperr{recurrirende} Systeme nennen will. Die Untersuchungen, die \textsc{Kronecker} darüber angestellt hat, lassen sich wesentlich vereinfachen durch Benutzung einer der von ihm selbst (Sitzungsberichte 1882, S. 821) entdeckten linearen Relationen zwischen den Subdeterminanten eines symmetrischen Systems, für die ich in \Go{de-F43-s11}{§. 11} \Go{de-q-F43-11-12}{(12.)} einen einfachen Beweis angeben werde. Ist
\[a_{\alpha\beta} \qquad (\alpha, \beta = 0, 1, \ldots n-1)\]
ein beliebiges System, sind \(\alpha\beta\ldots\vartheta\) irgend \(r\) der Indices \(0,\penalty300  1,\penalty300  \ldots n-1\) und ebenso \(\varkappa\lambda\ldots\tau\), so setze ich die Determinante \(r\)\textsuperscript{ten} Grades
\[\sum \pm a_{\alpha\varkappa}a_{\beta\lambda}\ldots a_{\vartheta\tau} = \left(
\begin{array}{cccc} \alpha & \beta & \ldots & \vartheta \\ \varkappa & \lambda & \ldots & \tau \end{array}\right).\]

Ist nun \(a_{\alpha\beta} = a_{\beta\alpha}\), so bestehen zwischen den Subdeterminanten \((\varrho+2)\)\Sic{f370}\textsuperscript{ten} Grades gewisse lineare Relationen, von denen ich die folgende dreigliedrige gebrauche:\NFolio{F42}{254}
\[\left(\begin{array}{ccc} 1\ldots\varrho-1 & 0 & \varrho \\ 1\ldots\varrho-1 & \varrho+1 & \varrho+2 \end{array}\right) + \left(\begin{array}{ccc} 1\ldots\varrho-1 & \varrho & \varrho+1 \\ 1\ldots\varrho-1 & 0 & \varrho+2 \end{array}\right) + \left(\begin{array}{ccc} 1\ldots\varrho-1 & \varrho+1 & 0 \\ 1\ldots\varrho-1 & \varrho & \varrho+2 \end{array}\right) = 0,\]
die man auch schreiben kann
\[\Shrink{0.958}{\left(\begin{array}{cccc} 0 & 1\ldots\varrho-2 & \varrho-1 & \varrho+1 \\ 1 & 2\ldots\varrho-1 & \varrho & \varrho+2 \end{array}\right) - \left(\begin{array}{cccc} 1 & 2\ldots\varrho-1 & \varrho & \varrho+1 \\ 0 & 1\ldots\varrho-2 & \varrho-1 & \varrho-2 \end{array}\right) = \left(\begin{array}{cccc} 0 & 1\ldots\varrho-2 & \varrho-1 & \varrho \\ 1 & 2\ldots\varrho-1 & \varrho+1 & \varrho+2 \end{array}\right).\text{\Sic{f371}}}\]
Wendet man sie auf das System
\[\begin{array}{cccccccc} 0 & a_0 & a_1 & \ldots & a_{\varrho-2} & a_{\varrho-1} & x_0 & y_0 \\ a_0 & a_1 & a_2 & \ldots & a_{\varrho-1} & a_{\varrho} & x_1 & y_1 \\ a_1 & a_2 & a_3 & \ldots & a_{\varrho} & a_{\varrho+1} & x_2 & y_2 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho-2} & a_{\varrho-1} & a_{\varrho} & \ldots & a_{2\varrho-3} & a_{2\varrho-2} & x_{\varrho-1} & y_{\varrho-1} \\ a_{\varrho-1} & a_{\varrho} & a_{\varrho+1} & \ldots & a_{2\varrho-2} & a_{2\varrho-1} & x_{\varrho} & y_{\varrho} \\ x_0 & x_1 & x_2 & \ldots & x_{\varrho-1} & x_{\varrho} & 0 & z \\ y_0 & y_1 & y_2 & \ldots & y_{\varrho-1} & y_{\varrho} & z & 0 \end{array}\]
an, so erhält man die identische Gleichung\FA{q-F42-5-1}
\[%
. \tag{1.}\]

Wegen der wichtigen Rolle, die sie in der folgenden Untersuchung spielt, will ich sie noch in folgender einfachen Weise verificiren: Die Differenz zwischen der linken und der rechten Seite ist eine homogene lineare Function der \(\varrho+2\) Variabeln \(x_0,\penalty300  x_1,\penalty300  \ldots x_{\varrho-1},\penalty300  x_{\varrho},\penalty300  z\), in der aber, wie leicht zu sehen, die Coefficienten von \(x_0\), \(x_{\varrho}\) und \(z\) verschwinden. Sie hängt also höchstens von den \(\varrho-1\) Variabeln
\[x_1, x_2, \ldots x_{\varrho-1}\]
ab. Giebt man aber diesen die Werthe
\[a_{\alpha+1}, a_{\alpha+2}, \ldots a_{\alpha+\varrho-1} \qquad (\alpha = 0, 1, \ldots \varrho-2)\]
und zugleich den Grössen \(x_0,\penalty300  x_{\varrho},\penalty300  z\) die Werthe \(a_{\alpha},\penalty300  a_{\alpha+\varrho},\penalty300  y_{\alpha+1}\), so verschwindet jede der drei Determinanten. Folglich ist jene lineare Function Null, falls die Determinante
\[
\]
von Null verschieden ist. Daher muss die Gleichung \Go{de-q-F42-5-1}{(1)} identisch bestehen, auch wenn diese Bedingung nicht erfüllt ist.

\NFolio{F42}{255}\Head{\SecMark{F42-s6}{§ 6}§. 6.}
Aus den Coefficienten des recurrirenden Systems
\[a_{\alpha+\beta} \qquad (\alpha, \beta = 0, 1, \ldots n-1) \tag{1.}\]
bilde ich die Determinanten\FA{q-F42-6-2}
\[A_{\varrho} = %
 \tag{2.}\]
und, indem ich zunächst \(\varrho\) als einen festen Index betrachte,
\[B_{\alpha\beta} = %
. \tag{3.}\]

Ist \(A_{\varrho}\) von Null verschieden und verschwinden
\[B_{00}, B_{01}, \ldots B_{0,\sigma-1},\text{\Sic{f372}} \tag{4.}\]
so bilden die Grössen\FA{q-F42-6-5}
\[B_{\alpha\beta} \qquad (\alpha, \beta = 0, 1, \ldots \sigma-1) \tag{5.}\]
ein recurrirendes System; es ist also \(B_{\alpha\beta} = 0\), wenn
\[\alpha + \beta < \sigma - 1\]
ist, und es kann \(B_{\alpha\beta} = B_{\alpha+\beta}\) gesetzt werden.

Nach dem Satze von \textsc{Kronecker} \Go{de-F42-s1}{§. 1} folgt aus der gemachten Voraussetzung, dass in dem System
\[\begin{array}{cccccc} a_0 & \ldots & a_{\varrho-1} & a_{\varrho} & \ldots & a_{\varrho+\sigma-2} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & a_{2\varrho-1} & \ldots & a_{2\varrho+\sigma-3} \\ a_{\varrho} & \ldots & a_{2\varrho-1} & a_{2\varrho} & \ldots & a_{2\varrho+\sigma-2} \end{array}\]
alle Determinanten \((\varrho+1)\)\textsuperscript{ten} Grades verschwinden. Nun ist aber nach \Go{de-q-F42-5-1}{(1.)} \Go{de-F42-s5}{§. 5}\FA{q-F42-6-6}
\[\Shrink{0.914}{%
} \tag{6.}\]
Sind also \(\alpha\) und \(\beta\) irgend zwei der Werthe \(0,\penalty300  1,\penalty300  \ldots \sigma-2\), so verschwindet die Determinante rechts und folglich ist \(B_{\alpha+1,\beta} = B_{\alpha,\beta+1}\). Mithin ist das System \Go{de-q-F42-6-5}{(5.)} ein recurrirendes, also \(B_{\alpha\beta} = B_{\alpha+\beta}\). Speciell verschwinden die Grössen \(B_0 = B_{00},\penalty300  B_1 = B_{01},\penalty300  \ldots B_{\sigma-2} = B_{0,\sigma-2}\). Für den Fall \(\varrho = 0\), auf den die Formel \Go{de-q-F42-6-6}{(6.)} nicht anwendbar ist, bedarf der Satz keines Beweises.

\NFolio{F42}{256}Die im Folgenden besonders wichtige Grösse \(B_{\sigma-1}\) bezeichne ich auch mit
\[A_{\varrho,\varrho+\sigma} = \begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & a_{\varrho+\beta} \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & a_{2\varrho-1+\beta} \\ a_{\varrho+\alpha} & \ldots & a_{2\varrho-1+\alpha} & a_{2\varrho+\alpha+\beta} \end{vmatrix} \qquad (\alpha+\beta = \sigma-1). \tag{7.}\]

\Head{\SecMark{F42-s7}{§ 7}§. 7.}
Aus dem erhaltenen Resultate ergiebt sich sofort der Satz von \textsc{Kronecker} (Monatsber. 1881, S. 584):

Ist \(A_{\varrho}\) von Null verschieden und verschwinden\FA{q-F42-7-1}
\[B_{00}, B_{01}, \ldots B_{0,\sigma-2}, \tag{1.}\]
so verschwinden auch\FA{q-F42-7-2}
\[A_{\varrho+1}, A_{\varrho+2}, \ldots A_{\varrho+\sigma-1}. \tag{2.}\]
Verschwinden umgekehrt die Grössen \Go{de-q-F42-7-2}{(2.)}, während \(A_{\varrho}\) von Null verschieden ist, so verschwinden auch die Grössen \Go{de-q-F42-7-1}{(1.)}. Ferner ist
\[A_{\varrho}^{\sigma-1}A_{\varrho+\sigma} = (-1)^{\frac{\sigma(\sigma-1)}{2}}A_{\varrho,\varrho+\sigma}^{\sigma}. \tag{3.}\]

Nach dem Satze von \textsc{Sylvester} ist\FA{q-F42-7-4}
\[A_{\varrho}^{\lambda-1}A_{\varrho+\lambda} = \sum \pm B_{00}B_{11}\ldots B_{\lambda-1,\lambda-1}. \tag{4.}\]
Ist also \(B_{00} = B_{01} = \ldots = B_{0,\lambda-1} = 0\), so ist auch \(A_{\varrho+\lambda} = 0\). Wenn die Grössen \Go{de-q-F42-7-1}{(1.)} verschwinden, so bilden die Grössen\FA{q-F42-7-5}
\[B_{\alpha\beta} = B_{\alpha+\beta} \qquad (\alpha, \beta = 0, 1 \ldots \sigma-1) \tag{5.}\]
ein recurrirendes System, und da \(B_{\alpha\beta} = 0\) ist, wenn \(\alpha+\beta < \sigma-1\) ist, so ist
\[\sum \pm B_{00}\ldots B_{\sigma-1,\sigma-1} = (-1)^{\frac{\sigma(\sigma-1)}{2}}B_{\sigma-1}^{\sigma}.\]

Umgekehrt ist \(A_{\varrho+1} = B_{00}\), also wenn \(A_{\varrho+1} = 0\) ist, auch \(B_{00} = 0\). Nach \Go{de-q-F42-7-4}{(4.)} ist daher \(A_{\varrho}A_{\varrho+2} = -B_{01}^2\), also wenn \(A_{\varrho+2} = 0\) ist, auch \(B_{01} = 0\). Folglich ist nach \Go{de-F42-s6}{§. 6} \(B_{02} = B_{11} = B_{20} = B_2\), demnach \(A_{\varrho}^2A_{\varrho+3} = -B_2^3\), also wenn \(A_{\varrho+3} = 0\) ist, auch \(B_{02} = 0\). Folglich ist \(B_{03} = B_{12} = B_3\), demnach \(A_{\varrho}^3A_{\varrho+4} = B_3^4\), also wenn \(A_{\varrho+3} = 0\)\Sic{f373} ist, auch \(B_{03} = 0\) u. s. w.

Wenn daher \(A_{\varrho}\) von Null verschieden ist, aber die Determinanten \Go{de-q-F42-7-2}{(2.)} verschwinden, so bilden die Grössen \Go{de-q-F42-7-5}{(5.)} ein recurrirendes System, in welchem \(B_0 = B_1 = \ldots = B_{\sigma-2} = 0\) ist.

\Center{(Fortsetzung folgt.)}
\selectlanguage{german}\frenchspacing
\UnitStart{F43}{1}{1894c. Das Trägheitsgesetz (Fortsetzung)}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1894, pp.~407–431}
\NFolio{F43}{407}\ChapTitle{Über das Trägheitsgesetz der quadratischen Formen.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
\Center{(Fortsetzung und Schluss der Mittheilung vom 8. März, XII.)}
\ShortRule
\Head{\SecMark{F43-s8}{§ 8}§. 8.}
Eine besonders merkwürdige Folgerung lässt sich aus diesem Satze ziehen für den Fall, dass das System\FA{q-F43-8-1}
\[a_{\alpha+\beta} \qquad (\alpha, \beta = 0, 1, 2, \ldots) \tag{1.}\]
unbegrenzt, aber nur von endlichem Range \(r\) ist. Ist \(r > 0\), so können die Grössen \(a_0,\penalty300  a_1,\penalty300  a_2,\penalty300  \ldots\) nicht alle verschwinden. Ist
\[a_0 = a_1 = \ldots = a_{\lambda-2} = 0,\]
aber \(a_{\lambda-1}\) von Null verschieden, so ist \(A_\lambda = \pm a_{\lambda-1}^{\lambda}\). Daher sind die Determinanten \(A_1,\penalty300  A_2,\penalty300  \ldots\) nicht sämmtlich Null. Da aber stets \(A_\sigma = 0\) ist, wenn \(\sigma > r\) ist, so giebt es einen grössten Werth \(\varrho (\leq r)\), für den \(A_\varrho\) von Null verschieden ist. Dann sind \(A_{\varrho+1},\penalty300  A_{\varrho+2},\penalty300  \ldots\) alle Null, und mithin nach dem obigen Satze auch alle Determinanten \(B_{\alpha\beta}\). Nach dem Satze von \textsc{Kronecker} verschwinden daher in dem System \Go{de-q-F43-8-1}{(1.)} alle Determinanten \((\varrho + 1)\)\textsuperscript{ten} Grades, und da \(A_\varrho\) von Null verschieden ist, so ist \(\varrho\) gleich dem Range \(r\) des Systems.

Ist \(r\) der Rang eines \Sperr{unbegrenzten} recurrirenden Systems, so ist \(A_r\) von Null verschieden.

Dieser interessante Satz von \textsc{Kronecker} (Monatsber. 1881, S. 560) gilt aber nur für unbegrenzte Systeme. Ist das System
\[a_{\alpha+\beta} \qquad (\alpha, \beta = 0, 1, \ldots n-1) \tag{2.}\]
\Sperr{begrenzt} (vom Grade \(n\)), so kann, wie das einfachste Beispiel
\[n = 2, a_0 = a_1 = 0, r = 1\]
zeigt, \(A_r = 0\) sein, oder wenn wieder \(\varrho\) der grösste Werth ist, für den \(A_\varrho\) von Null verschieden ist, so kann \(r - \varrho = \sigma > 0\) sein. In diesem Falle ist nun, wie ich jetzt zeigen will, stets die Determinante \(r\)\textsuperscript{ten} Grades\NFolio{F43}{408}
\[A'_r = \begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & a_{n-\sigma} & \ldots & a_{n-1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & a_{n-\sigma+\varrho-1} & \ldots & a_{n+\varrho-2} \\ a_{n-\sigma} & \ldots & a_{n-\sigma+\varrho-1} & a_{2n-2\sigma} & \ldots & a_{2n-\sigma-1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n-1} & \ldots & a_{n+\varrho-2} & a_{2n-\sigma-1} & \ldots & a_{2n-2} \end{vmatrix}, \tag{3.}\]
welche aus den ersten \(\varrho\) und den letzten \(\sigma\) Zeilen und Spalten des recurrirenden Systems, gebildet ist, von Null verschieden.

Ich betrachte zuerst den speciellen Fall \(\varrho = 0\). Dann ist \(A_1 = a_0 = 0\), also \(A_2 = -a_1^2 = 0\), also \(A_3 = -a_2^3 = 0\) u. s. w., demnach
\[a_0 = a_1 = \ldots = a_{n-1} = 0.\]
Folglich ist die aus den letzten \(n-1\) Zeilen und Spalten gebildete Determinante gleich \(\pm a_n^{n-1}\). Da \(A_n = 0\) ist, so ist der Rang \(r < n\). Ist also \(a_n\) von Null verschieden, so ist \(r = n-1\), und umgekehrt; ist aber \(r < n-1\), so ist \(a_n = 0\). Folglich ist die aus den letzten \(n-2\) Zeilen und Spalten gebildete Determinante gleich \(\pm a_{n+1}^{n-2}\). Ist also \(a_{n+1}\) von Null verschieden, so ist \(r = n-2\), und umgekehrt; ist aber \(r < n-2\), so ist \(a_{n+1} = 0\), u. s. w. Daher ist die aus den letzten \(r\) Zeilen und Spalten gebildete Determinante von Null verschieden und gleich \(\pm a_{2n-r-1}^{r}\), während \(a_0,\penalty300  a_1,\penalty300  \ldots a_{2n-r-2}\) verschwinden.

Im allgemeinen Falle betrachte ich die quadratische Form\FA{q-F43-8-4}
\[\xi = \sideset{}{_0^{n-1}}\sum\limits_{\alpha,\beta} a_{\alpha+\beta} x_\alpha x_\beta \tag{4.}\]
der Variabeln \(x_0,\penalty300  x_1,\penalty300  \ldots x_{n-1}\) und setze
\[\xi_\alpha = \frac{1}{2} \frac{\partial \xi}{\partial x_\alpha} = \sum\limits_{\beta} a_{\alpha+\beta} x_\beta. \tag{5.}\]

Dann ist nach \Go{de-q-F42-3-2}{(2.)} \Go{de-F42-s3}{§. 3}\FA{q-F43-8-6}
\[A_\varrho \xi = \eta^{(\varrho)} + \zeta^{(\varrho)} = \begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & \xi_0 \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & \xi_{\varrho-1} \\ \xi_0 & \ldots & \xi_{\varrho-1} & \xi \end{vmatrix} - \begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & \xi_0 \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & \xi_{\varrho-1} \\ \xi_0 & \ldots & \xi_{\varrho-1} & 0 \end{vmatrix}, \tag{6.}\]
und nach dem in \Go{de-F42-s1}{§. 1} entwickelten Satze ist der Rang der Form\FA{q-F43-8-7}
\[\eta^{(\varrho)} = \sideset{}{_0^{n-\varrho-1}}\sum\limits_{\alpha,\beta} B_{\alpha\beta} x_{\varrho+\alpha} x_{\varrho+\beta} \tag{7.}\]
gleich \(r - \varrho = \sigma\). Da ferner \(A_\varrho\) von Null verschieden ist, und \(A_{\varrho+1}, \ldots A_n\) verschwinden, so ist \(B_{\alpha\beta} = B_{\alpha+\beta}\) und \(B_0 = B_1 = \ldots = B_{n-\varrho-1} = 0\). Aus dem oben behandelten Falle ergiebt sich daher, dass auch \(B_{n-\varrho} = \ldots = B_{2n-r-\varrho-2} = 0\), aber \(B_{2n-r-\varrho-1} = A'_{\varrho r}\) von Null verschieden ist. Nun ist aber nach dem Satze von \textsc{Sylvester}\NFolio{F43}{409}\FA{q-F43-8-8}
\[A_\varrho^{\sigma-1} A'_r = \begin{vmatrix} B_{2n-2r} & \ldots & B_{2n-r-\varrho-1} \\ \dots & \dots & \dots \\ B_{2n-r-\varrho-1} & \ldots & B_{2n-2\varrho-2} \end{vmatrix} = (-1)^{\frac{1}{2}\sigma(\sigma-1)} A'^{\sigma}_{\varrho r}, \tag{8.}\]
und mithin ist \(A'_r\) von Null verschieden.

Ebenso ist auch die Signatur der Form \(A_\varrho \xi\) gleich der Summe der Signaturen der beiden quadratischen Formen von \(\xi_0 \ldots \xi_{\varrho-1}\), und von \(x_\varrho, \ldots x_{n-1}\), in welche sie nach \Go{de-q-F43-8-6}{(6.)} zerlegt werden kann. Da \(B_{\alpha\beta} = 0\) ist, wenn \(\alpha + \beta < 2n - r - \varrho - 1\) ist, so hängt die Form \Go{de-q-F43-8-7}{(7.)} nur von den Variabeln \(x_{n-\sigma}, \ldots x_{n-1}\) ab und ist als solche von der speciellen Art, die ich am Ende des \Go{de-F42-s3}{§. 3} betrachtet habe. Ihre Signatur ist also, wenn \(\sigma\) gerade ist, Null, wenn \(\sigma\) ungerade ist, \((-1)^{\frac{1}{2}(\sigma-1)} \operatorname{sign}(A'_r)\). Die Signatur von \(\xi\) wird demnach erhalten, indem man die Signatur der Form \(\frac{\xi^{(\varrho)}}{A_\varrho}\)\Sic{f374} um \(0\) oder
\[(-1)^{\frac{1}{2}(r-\varrho-1)} \operatorname{sign}(A_\varrho A'_r) \tag{9.}\]
vermehrt, je nachdem \(r - \varrho\) gerade oder ungerade ist. Jene Form der Variabeln \(\xi_0, \ldots \xi_{\varrho-1}\) ist aber die reciproke der Form \(\sideset{}{_0^{\varrho-1}}\sum\limits_{\alpha,\beta} a_{\alpha+\beta} x_\alpha x_\beta\), und ich werde nun zeigen, wie man die Signatur einer solchen Form, deren Determinante nicht verschwindet, berechnen kann.

Um die ursprünglichen Bezeichnungen anwenden zu können, betrachte ich allgemeiner eine Form \Go{de-q-F43-8-4}{(4.)} vom Range \(r\), für welche \(A_r\) von Null verschieden ist. Sei wieder \(\varrho\) ein fester Index und
\[z_\alpha = \begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & \xi_0 \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & \xi_{\varrho-1} \\ a_{\varrho+\alpha} & \ldots & a_{2\varrho+\alpha-1} & \xi_{\varrho+\alpha} \end{vmatrix}.\]
Dann ist nach dem Satze von \textsc{Sylvester}
\[A_\varrho^{\sigma} \eta^{(\varrho+\sigma)} = \begin{vmatrix} B_{00} & \ldots & B_{0,\sigma-1} & z_0 \\ \dots & \dots & \dots & \\ B_{\sigma-1,0} & \ldots & B_{\sigma-1,\sigma-1} & z_{\sigma-1} \\ z_0 & \ldots & z_{\sigma-1} & \eta^{(\varrho)} \end{vmatrix} \tag{10.}\]
und\FA{q-F43-8-11}
\[A_\varrho^{\sigma-1} A_{\varrho+\sigma} = \sum \pm B_{00} \ldots B_{\sigma-1,\sigma-1} \tag{11.}\]
und folglich
\[\frac{\eta^{(\varrho)}}{A_\varrho} - \frac{\eta^{(\varrho+\sigma)}}{A_{\varrho+\sigma}} = -\frac{1}{A_\varrho} \begin{vmatrix} B_{00} & \ldots & B_{0,\sigma-1} & z_0 \\ \dots & \dots & \dots & \dots \\ B_{\sigma-1,0} & \ldots & B_{\sigma-1,\sigma-1} & z_{\sigma-1} \\ z_0 & \ldots & z_{\sigma-1} & 0 \end{vmatrix} : \begin{vmatrix} B_{00} & \ldots & B_{0,\sigma-1} \\ \dots & \dots & \dots \\ B_{\sigma-1,0} & \ldots & B_{\sigma-1,\sigma-1} \end{vmatrix}. \tag{12.}\]

\NFolio{F43}{410}Die Signatur dieser Form der Variabeln \(z_0, \ldots z_{\sigma-1}\) ist gleich der Signatur der reciproken Form \(A_\varrho \sideset{}{_0^{\sigma-1}}\sum\limits_{\alpha,\beta} B_{\alpha\beta} z_\alpha z_\beta\). Nun setze ich voraus, dass \(A_{\varrho+1}, \ldots A_{\varrho+\sigma-1}\) verschwinden, während \(A_\varrho\) und \(A_{\varrho+\sigma}\) von Null verschieden sind. Dann ist \(B_{\alpha\beta} = 0\), wenn \(\alpha + \beta < \sigma - 1\) ist. Daher ist nach \Go{de-q-F42-3-9}{(9.)} \Go{de-F42-s3}{§. 3} die Signatur der Form, wenn \(\sigma\) gerade ist, Null, wenn aber \(\sigma\) ungerade ist,
\[(-1)^{\frac{1}{2}(\sigma-1)} \operatorname{sign}(A_\varrho A_{\varrho+\sigma}) = \operatorname{sign}(A_\varrho A_{\varrho,\varrho+\sigma}). \tag{13.}\]

Denn die Determinante der Form ist nach \Go{de-q-F43-8-11}{(11.)} gleich \(A_\varrho^{2\sigma-1} A_{\varrho+\sigma}\), und es ist\FA{q-F43-8-14}
\[A_\varrho^{\sigma-1} A_{\varrho+\sigma} = (-1)^{\frac{1}{2}\sigma(\sigma-1)} A_{\varrho,\varrho+\sigma}^{\sigma}, \tag{14.}\]
wo
\[A_{\varrho,\varrho+\sigma} = B_{\sigma-1} = B_{0,\sigma-1} = B_{1,\sigma-2} = \ldots = B_{\sigma-1,0} \tag{15.}\]
auf verschiedene Arten in Determinantenform dargestellt werden kann, unter andern auch, wenn \(\sigma\) ungerade ist, als Hauptunterdeterminante \(B_{\frac{\sigma-1}{2},\frac{\sigma-1}{2}}\).

Zur Berechnung der Signatur einer beliebigen recurrirenden Form \Go{de-q-F43-8-4}{(4.)} ergiebt sich aus diesen Entwicklungen, in Verbindung mit denen des \Go{de-F42-s3}{§. 3} die folgende Regel: Unter den Determinanten \Go{de-q-F42-2-2}{(2.)} \Go{de-F42-s2}{§. 2} seien
\[A_0 \quad A_\alpha \quad A_\beta \quad A_\gamma \quad \ldots A_\varkappa \quad A_\lambda \quad \ldots A_\nu \quad A_\varrho \qquad (0 < \alpha < \beta \ldots < \varrho) \tag{16.}\]
von Null verschieden. Ist \(\varrho < r\), so füge man dazu noch die Determinante \(A'_r\). Unter den Differenzen der Indices \(\alpha,\penalty300  \beta - \alpha,\penalty300  \gamma - \beta,\penalty300  \ldots r - \varrho\) behalte man nur die bei, welche ungerade sind. Ist \(\lambda - \varkappa\) ungerade, so berechne man das Vorzeichen \((-1)^{\frac{1}{2}(\lambda-\varkappa-1)} \operatorname{sign}(A_\varkappa A_\lambda)\), ist \(r - \varrho\) ungerade, das Vorzeichen \((-1)^{\frac{1}{2}(r-\varrho-1)} \operatorname{sign}(A_\varrho A'_r)\). Dann ist die Signatur der Form \(\xi\) gleich der Summe dieser Vorzeichen\FA{q-F43-8-17}
\[s = \sum (-1)^{\frac{1}{2}(\lambda-\varkappa-1)} \operatorname{sign}(A_\varkappa A_\lambda) = \sum \operatorname{sign}(A_\varkappa A_{\varkappa\lambda}) \qquad (\lambda - \varkappa \text{ ungerade}). \tag{17.}\]

Nach der Formel
\[A_\varkappa^{\lambda-\varkappa-1} A_\lambda = (-1)^{\frac{1}{2}(\lambda-\varkappa)(\lambda-\varkappa-1)} A_{\varkappa\lambda}^{\lambda-\varkappa}, \tag{18.}\]
an deren Stelle für \(\lambda = r\) die Formel \Go{de-q-F43-8-8}{(8.)} tritt, ist aber\FA{q-F43-8-19}
\[\operatorname{sign}(A_\lambda) = (-1)^{\frac{1}{2}(\lambda-\varkappa-1)} \operatorname{sign}(A_{\varkappa\lambda}) \text{ oder } \operatorname{sign}(A_\lambda) = (-1)^{\frac{1}{2}(\lambda-\varkappa)} \operatorname{sign}(A_\varkappa), \tag{19.}\]
je nachdem \(\lambda - \varkappa\) ungerade oder gerade ist. Durch wiederholte Anwendung dieser Formeln ergiebt sich\FA{q-F43-8-20}
\[s = \sum (-1)^{\frac{1}{2}(\xi-\varkappa-1)} \operatorname{sign}(A_{\varkappa\lambda} A_{\xi\eta}) = \sum (-1)^{\frac{1}{2}(\eta-\lambda-1)} \operatorname{sign}(A_\lambda A_\eta), \tag{20.}\] \NFolio{F43}{411}wenn in der Reihe der Indices
\[0\,\alpha\,\beta\ldots\varkappa\,\lambda\ldots\xi\,\eta\ldots\varrho\,r\tag{21.}\]
die Differenzen \(\lambda-\varkappa\) und \(\eta-\xi\) ungerade, die Differenzen der zwischen \(\lambda\) und \(\xi\) liegenden Indices aber gerade sind. Da in den Formeln \Go{de-q-F43-8-17}{(17.)} und \Go{de-q-F43-8-20}{(20.)} \(\lambda-\varkappa\) ungerade ist, so kann für \(A_{\varkappa\lambda}\) die Hauptunterdeterminante
\[A_{\varkappa\lambda}=\begin{vmatrix} a_0 & \ldots & a_{\varkappa-1} & a_{\frac{1}{2}(\varkappa+\lambda-1)} \\ \dots & \dots & \dots & \dots \\ a_{\varkappa-1} & \ldots & a_{2\varkappa-2} & a_{\frac{1}{2}(3\varkappa+\lambda-3)} \\ a_{\frac{1}{2}(\varkappa+\lambda-1)} & \ldots & a_{\frac{1}{2}(3\varkappa+\lambda-3)} & a_{\varkappa+\lambda-1} \end{vmatrix}\tag{22}\]
gesetzt werden.

\Head{\SecMark{F43-s9}{§ 9}§. 9.}
Um zu dem \textsc{Sturm}'schen Satze zu gelangen, ist eine recurrirende Form
\[\sideset{}{_0^{n-1}}\sum\limits_{\alpha,\beta}f_{\alpha+\beta}x_\alpha x_\beta\tag{1.}\]
zu betrachten, deren Coefficienten
\[f_\lambda=a_\lambda x-a_{\lambda+1}\qquad(\lambda=0,1,\ldots 2n-2)\tag{2.}\]
lineare Functionen einer Variabeln \(x\) mit constanten Coefficienten sind. Ist die Signatur der Form für einen bestimmten Werth von \(x\) gleich \(s\) und für einen andern Werth \(x'\) gleich \(s'\), so handelt es sich um die Berechnung der Differenz\FA{q-F43-9-3}
\[s'-s=\Delta s.\tag{3.}\]
Da in den Anwendungen das System\FA{q-F43-9-4}
\[\begin{array}{ccc} a_0 & \ldots & a_{n-1} \\ \dots & \dots & \dots \\ a_n & \ldots & a_{2n-1} \end{array}\tag{4.}\]
ein Theil eines unbegrenzten recurrirenden Systems ist, dessen Rang \(r\leq n\) ist, so nehme ich an, dass \(A_r\) von Null verschieden ist, wenn \(r\) der Rang des Systems \Go{de-q-F43-9-4}{(4.)} ist. Die der Determinante \Go{de-q-F42-6-2}{(2.)} \Go{de-F42-s6}{§. 6} analoge Determinante
\[F_\varrho=\begin{vmatrix} f_0 & \ldots & f_{\varrho-1} \\ \dots & \dots & \dots \\ f_{\varrho-1} & \ldots & f_{2\varrho-2} \end{vmatrix}\tag{5.}\]
kann auf die Form\FA{q-F43-9-6}
\[F_\varrho(x)=\begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & 1 \\ \dots & \dots & \dots & \dots \\ a_\varrho & \ldots & a_{2\varrho-1} & x^\varrho \end{vmatrix}\tag{6.}\] \NFolio{F43}{412}gebracht werden, ist also eine ganze Function \(\varrho\)\textsuperscript{ten} Grades von \(x\), worin der Coefficient von \(x^\varrho\) gleich \(A_\varrho\) ist. Ist \(F_\varrho\) identisch Null, so verschwindet daher \(A_\varrho\), aber auch \(A_{\varrho+1}\), weil die Coefficienten von \(F_\varrho\) die zu den Elementen der letzten Spalte von \(A_{\varrho+1}\) gehörigen Unterdeterminanten sind. Ist also \(A_\varrho\) von Null verschieden, so verschwindet weder \(F_\varrho\) noch \(F_{\varrho-1}\) identisch. Wendet man den Satz von \textsc{Sylvester} auf die Determinante
\[F_{\varrho+\lambda}=\begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & a_\varrho & \ldots & a_{\varrho+\lambda-1} & 1 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & a_{2\varrho-1} & \ldots & a_{2\varrho+\lambda-2} & x^{\varrho-1} \\ a_\varrho & \ldots & a_{2\varrho-1} & a_{2\varrho} & \ldots & a_{2\varrho+\lambda-1} & x^\varrho \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho+\lambda} & \ldots & a_{2\varrho+\lambda-1} & a_{2\varrho+\lambda} & \ldots & a_{2\varrho+2\lambda-1} & x^{\varrho+\lambda} \end{vmatrix}\]
an, so erhält man\FA{q-F43-9-7}
\[A_\varrho^\lambda F_{\varrho+\lambda}=\begin{vmatrix} B_{00} & \ldots & B_{0,\lambda-1} & G_0 \\ \dots & \dots & \dots & \dots \\ B_{\lambda-1,0} & \ldots & B_{\lambda-1,\lambda-1} & G_{\lambda-1} \\ B_{\lambda,0} & \ldots & B_{\lambda,\lambda-1} & G_\lambda \end{vmatrix},\tag{7.}\]
wo
\[G_\lambda=\begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & 1 \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & x^{\varrho-1} \\ a_{\varrho+\lambda} & \ldots & a_{2\varrho+\lambda-1} & x^{\varrho+\lambda} \end{vmatrix}\tag{8.}\]
ist. Nun sei \(A_{\varrho+1}=\ldots=A_{\varrho+\sigma-1}=0\), \(A_\varrho\) und \(A_{\varrho+\sigma}\) von Null verschieden. Dann ist
\[B_{\alpha\beta}=B_{\alpha+\beta}\qquad(\alpha,\beta=0,1,\ldots\sigma-1)\]
und \(B_{\alpha\beta}=0\), wenn \(\alpha+\beta<\sigma-1\) ist. Daher ist identisch
\[F_{\varrho+1}=\ldots=F_{\varrho+\sigma-2}=0,\tag{9.}\]
aber, weil \(B_{\sigma-1}=A_{\varrho,\varrho+\sigma}\) und \(G_0=F_\varrho\) ist,
\[A_\varrho^{\sigma-1}F_{\varrho+\sigma-1}=(-1)^{\frac{1}{2}\sigma(\sigma-1)}A_{\varrho,\varrho+\sigma}^{\sigma-1}F_\varrho\]
oder nach \Go{de-q-F43-9-14}{(14.)} §. 7\Sic{f375} [vergl. \textsc{Kronecker}, Monatsber. 1878, S. 99 (D.)]
\[A_{\varrho,\varrho+\sigma}F_{\varrho+\sigma-1}=A_{\varrho+\sigma}F_\varrho.\tag{10.}\]

Ich schliesse zunächst solche Werthe der Variabeln \(x\) aus, für welche eine der Functionen \(F_\varrho\), \(F_{\varrho+\sigma}\), die nicht identisch verschwinden, den Werth Null hat. Ist dann \(\sigma-1\) gerade (oder Null), so liefert der Übergang von \(F_\varrho\) zu \(F_{\varrho+\sigma-1}\) keinen Beitrag zur Signatur, ist aber \(\sigma-1\) ungerade, nach \Go{de-q-F43-9-13}{(13.)} §. 7\Sic{f376} den Beitrag
\[-(-1)^{\frac{1}{2}\sigma}\operatorname{sign}(F_\varrho F_{\varrho+\sigma-1})=-(-1)^{\frac{1}{2}\sigma}\operatorname{sign}(A_{\varrho+\sigma}A_{\varrho,\varrho+\sigma})=-\operatorname{sign}(A_\varrho A_{\varrho,\varrho+\sigma}).\tag{11.}\]

\NFolio{F43}{413}Da aber dies Vorzeichen von \(x\) unabhängig ist, so hebt sich dies Glied in der Differenz \Go{de-q-F43-9-3}{(3.)}.

Dagegen liefert der Übergang von \(F_{\varrho+\sigma-1}\) zu \(F_{\varrho+\sigma}\) den Beitrag
\[\operatorname{sign}(F_{\varrho+\sigma-1}F_{\varrho+\sigma})=\operatorname{sign}(A_{\varrho+\sigma}A_{\varrho,\varrho+\sigma}F_\varrho F_{\varrho+\sigma}).\tag{12.}\]

Daher ist \(\Delta s\) gleich der Änderung, die der Ausdruck\FA{q-F43-9-13}
\[\sum\operatorname{sign}(F_{\lambda-1}F_\lambda)=\sum\operatorname{sign}(A_\lambda A_{\varkappa\lambda}F_\varkappa F_\lambda)\tag{13.}\]
beim Übergange von \(x\) zu \(x'\) erfährt. Dem Summationsbuchstaben \(\lambda\) sind links nur die Werthe zu ertheilen, für die \(A_\lambda\) \((\lambda>0)\) von Null verschieden ist. Da aber für die anderen Werthe \(F_{\lambda-1}F_\lambda\) verschwindet oder falls \(A_\lambda=0\), \(A_{\lambda-1}\) und \(A_{\lambda+1}\) von Null verschieden ist, ein Quadrat ist [\textsc{Kronecker}, a. a. O. S. 100 \((F')\)], so kann \(\lambda\) auch alle Werthe von \(1\) bis \(n-1\)\Sic{f377} durchlaufen. Für die Signatur \(s\) selbst ergiebt sich aus der obigen Entwicklung die Formel\FA{q-F43-9-14}
\[s+h=\sum\operatorname{sign}(F_{\lambda-1}F_\lambda),\tag{14.}\]
wo die Summe nur über die oben definirten Werthe von \(\lambda\) zu erstrecken ist, und die Constante \(h\) den Werth
\[h=\sum\operatorname{sign}(A_\varkappa A_{\varkappa\lambda})\qquad(\lambda-\varkappa\text{ gerade})\tag{15.}\]
hat.

Ist speciell \(x'=+\infty\) und \(x=-\infty\), so hat \(\operatorname{sign}(F_{\lambda-1}F_\lambda)\) für diese beiden Grenzwerthe gleiche Werthe, wenn der Grad von \(F_{\lambda-1}F_\lambda\) gerade ist, aber entgegengesetzte, wenn er ungerade ist. Sind nun \(A_\varkappa\) und \(A_\lambda\) \((\lambda>\varkappa)\) von Null verschieden, während \(A_{\varkappa+1}\ldots A_{\lambda-1}\) verschwinden, so ist\FA{q-F43-9-10s}
\[A_{\varkappa\lambda}F_{\lambda-1}=A_\lambda F_\varkappa.\tag{10*.}\]

Daher ist der Grad von \(F_{\lambda-1}F_\lambda\) gleich \(\varkappa+\lambda\), und wenn \(\varkappa+\lambda\) ungerade ist, so hat der Coefficient von \(x^{\varkappa+\lambda}\) dasselbe Vorzeichen, wie \(A_\varkappa A_{\varkappa\lambda}\).

Folglich ist für diesen Fall\FA{q-F43-9-16}
\[\frac{1}{2}\Delta s=\sum\operatorname{sign}(A_\varkappa A_{\varkappa\lambda})\qquad(\lambda-\varkappa\text{ ungerade})\tag{16.}\]
ausgedehnt über die Glieder der Reihe
\[A_0\quad A_\alpha\quad A_\beta\ldots A_\varkappa\quad A_\lambda\ldots A_r,\]
für welche \(\lambda-\varkappa\) ungerade ist. Dieselbe Regel ergiebt sich direct aus dem in §. 7\Sic{f378} erhaltenen Resultate, nach welchem die rechte Seite der Gleichung \Go{de-q-F43-9-16}{(16.)} gleich \(s'=-s\) ist.

\NFolio{F43}{414}\Head{\SecMark{F43-s10}{§ 10}§. 10.}
Die Formel \Go{de-q-F43-9-13}{(13.)} \Go{de-F43-s9}{§. 9} bleibt auch gültig, wenn \(x\) oder \(x'\) Werthe annehmen, für die eine der Functionen \(F_\lambda\) den Werth Null hat. Um dies zu beweisen, brauche ich die zwischen den Functionen \(F_\lambda\) bestehenden linearen Relationen. Nach Formel \Go{de-q-F42-5-1}{(1.)} \Go{de-F42-s5}{§. 5} ist
\[\begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & 1 \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & x^{\varrho-1} \\ a_{\varrho+1} & \ldots & a_{2\varrho} & x^{\varrho+1} \end{vmatrix}-\begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & x \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & x^\varrho \\ a_\varrho & \ldots & a_{2\varrho-1} & x^{\varrho+1} \end{vmatrix}=\begin{vmatrix} a_0 & \ldots & a_{\varrho-2} & a_\varrho & 1 \\ \dots & \dots & \dots & \dots & \dots \\ \dots & \dots & \dots & \dots & \dots \\ a_\varrho & \ldots & a_{2\varrho-2} & a_{2\varrho} & x^\varrho \end{vmatrix},\]
also wenn man die erste dieser Determinanten mit \(F'_\varrho\) bezeichnet \((F'_0=x)\), und die letzte mit \(H_\varrho(H_0=0, H_1=a_1x-a_2)\)
\[F'_\varrho-xF_\varrho=H_\varrho.\tag{1.}\]

In dem System
\[\begin{array}{ccccccc} a_0 & \ldots & a_{\varrho-2} & a_{\varrho-1} & a_\varrho & 1 & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-3} & a_{2\varrho-2} & a_{2\varrho-1} & x^{\varrho-1} & 0 \\ a_\varrho & \ldots & a_{2\varrho-2} & a_{2\varrho-1} & a_{2\varrho} & x^\varrho & 1 \end{array}\]
von \(\varrho+1\) Zeilen und von \(\varrho+3\) Spalten bezeichne ich die aus den \(\varrho+1\) Spalten \(0,\penalty300 \ldots\varrho-2,\penalty300 \alpha,\penalty300 \beta\) gebildete Determinante \((\varrho+1)\)\textsuperscript{ten} Grades mit \((\alpha,\beta)\). Dann ist nach einem bekannten Satze\FA{q-F43-10-2}
\[(\varrho-1,\varrho)(\varrho+1,\varrho+2)+(\varrho-1,\varrho+1)(\varrho+2,\varrho)+(\varrho-1,\varrho+2)(\varrho,\varrho+1)=0,\tag{2.}\]
also
\[A_{\varrho+1}F_{\varrho-1}-A'_\varrho F_\varrho+A_\varrho H_\varrho=0,\tag{3.}\]
falls man
\[A'_\varrho=\begin{vmatrix} a_0 & \ldots & a_{\varrho-2} & a_\varrho \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-3} & a_{2\varrho-1} \end{vmatrix}\]
\((A'_1=a_1)\) setzt.

Endlich ist nach dem Determinantensatze \Go{de-q-F42-2-1}{(1.)} \Go{de-F42-s2}{§. 2}
\[A_\varrho F_{\varrho+1}=A_{\varrho+1}F'_\varrho-A'_{\varrho+1}F_\varrho.\tag{4.}\]

Eliminirt man aus diesen drei Gleichungen \(F'_\varrho\) und \(H_\varrho\), so erhält man die Recursionsformel\FA{q-F43-10-5}
\[A_\varrho^2F_{\varrho+1}+(A_\varrho A'_{\varrho+1}-A_{\varrho+1}A'_\varrho-xA_\varrho A_{\varrho+1})F_\varrho+A_{\varrho+1}^2F_{\varrho-1}=0.\tag{5.}\]

Dieselbe ist von \textsc{Jacobi} (De eliminatione variabilis e duabus aequationibus algebraicis, Ges. Werke Bd. 3, S. 319) gefunden und von \textsc{Joachimsthal} (\textsc{Crelle}'s Journ. Bd. 48, S. 397) und \textsc{Hattendorf} (Die \textsc{Sturm}'schen \NFolio{F43}{415}Functionen \Go{de-F43-s11}{§. 11}) auf anderem Wege bewiesen, hier aber zum ersten Male nur aus Identitäten zwischen Determinanten hergeleitet worden.

Die Formel lässt sich auf folgende Art verallgemeinern: Sei wieder \(A_{\varrho+1} = \ldots = A_{\varrho+\sigma-1} = 0\), \(A_\varrho\) und \(A_{\varrho+\sigma}\) von Null verschieden. Nach Formel \Go{de-q-F42-5-1}{(1.)} \Go{de-F42-s5}{§. 5} ist
\[\Shrink{0.911}{G_\lambda - xG_{\lambda-1} =
.}\]

Wendet man ferner die Relation \Go{de-q-F43-10-2}{(2.)} auf das System
\[\begin{array}{ccccccc} a_0 & \ldots & a_{\varrho-2} & a_{\varrho-1} & a_{\varrho+\lambda-1} & 1 & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-3} & a_{2\varrho-2} & a_{2\varrho+\lambda-2} & x^{\varrho-1} & 0 \\ a_\varrho & \ldots & a_{2\varrho-2} & a_{2\varrho-1} & a_{2\varrho+\lambda-1} & x^{\varrho} & 1 \end{array}\]
an, so ergiebt sich
\[B_{0,\lambda-1}F_{\varrho-1} - C_\lambda F_\varrho + A_\varrho(G_\lambda - xG_{\lambda-1}) = 0, \tag{6.}\]
wo
\[C_\lambda = %
, \tag{7.}\]
also \(C_0 = A_\varrho\) ist.

Endlich ist nach \Go{de-q-F43-9-7}{(7.)} \Go{de-F43-s9}{§. 9}
\[A_\varrho^\sigma F_{\varrho+\sigma} = %
.\]

Multiplicirt man die letzte Spalte mit \(A_\varrho = C_0\) und zieht dann von jeder Zeile, von der letzten angefangen, die vorhergehende, mit \(x\) multiplicirt, ab, so erhält man
\[\Shrink{0.799}{\begin{aligned} A_\varrho^{\sigma+1}F_{\varrho+\sigma} &= %
. \end{aligned}}\] \NFolio{F43}{416}Da aber \(B_0 = B_1 = \ldots = B_{\sigma-2} = 0\) ist, so ist der Coefficient von \(-F_{\varrho-1}\) gleich
\[(-1)^{\frac{1}{2}\sigma(\sigma-1)}B_{\sigma-1}^{\sigma+1} = A_\varrho^{\sigma-1}A_{\varrho+\sigma}B_{\sigma-1},\]
also von der Variabeln \(x\) unabhängig. Bezeichnet man den Factor von \(F_\varrho\) mit \(A_\varrho^{\sigma-1}Q_{\varrho+\sigma,\varrho}\), so ist demnach\FA{q-F43-10-8}
\[A_\varrho^2F_{\varrho+\sigma} = Q_{\varrho+\sigma,\varrho}F_\varrho - A_{\varrho+\sigma}A_{\varrho,\varrho+\sigma}F_{\varrho-1}. \tag{8.}\]
Abgesehen von einem constanten Factor ist also \(F_{\varrho-1}\) der Rest der Division von \(F_{\varrho+\sigma}\) durch \(F_\varrho\). Für den mit \(Q\) bezeichneten Quotienten erhält man durch einfache Umformungen den Ausdruck\FA{q-F43-10-9}
\[A_\varrho^{\sigma-1}Q_{\varrho+\sigma,\varrho} = \begin{vmatrix} B_0 & \ldots & B_{\sigma-1} & C_0 \\ B_1 & \ldots & B_\sigma & C_1 + C_0x \\ \dots & \dots & \dots & \dots \\ B_{\sigma-1} & \ldots & B_{2\sigma-2} & C_{\sigma-1} + C_{\sigma-2}x + \ldots + C_0x^{\sigma-1} \\ B_{\sigma,0} & \ldots & B_{\sigma,\sigma-1} & C_\sigma + C_{\sigma-1}x + \ldots + C_1x^{\sigma-1} + C_0x^\sigma \end{vmatrix}. \tag{9.}\]

Nach dem Satze von \textsc{Sylvester} ist daher, weil \(C_0 = A_\varrho\) ist,\FA{q-F43-10-10}
\[Q_{\varrho+\sigma,\varrho} = \begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & a_\varrho & \ldots & a_{\varrho+\sigma-1} & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & a_{2\varrho-1} & \ldots & a_{2\varrho+\sigma-2} & 0 \\ a_\varrho & \ldots & a_{2\varrho-1} & a_{2\varrho} & \ldots & a_{2\varrho+\sigma-1} & C_0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho+\sigma} & \ldots & a_{2\varrho+\sigma-1} & a_{2\varrho+\sigma} & \ldots & a_{2\varrho+2\sigma-1} & C_\sigma + C_{\sigma-1}x + \ldots C_0x^\sigma \end{vmatrix}.\text{\Sic{f379}} \tag{10.}\]

Ersetzt man in der Formel \Go{de-q-F43-10-8}{(8.)} \(\varrho\) und \(\varrho+\sigma\) durch \(\lambda\) und \(\mu\), so lautet sie\FA{q-F43-10-8s}
\[A_\lambda^2F_\mu - Q_{\mu,\lambda}F_\lambda + A_\mu A_{\lambda\mu}F_{\lambda-1} = 0, \tag{8*.}\]
wo \(Q_{\mu,\lambda}\) eine ganze Function vom Grade \(\mu-\lambda\) ist. In der Reihe der Grössen \Go{de-q-F42-6-2}{(2.)} \Go{de-F42-s6}{§. 6} seien \(A_\varkappa\), \(A_\lambda\), \(A_\mu\) \((\varkappa < \lambda < \mu)\) von Null verschieden, während die zwischen ihnen liegenden Determinanten \(A_\varrho\) verschwinden. Dann geht diese Recursionsformel nach \Go{de-q-F43-9-10s}{(10*.)} \Go{de-F43-s9}{§. 9} über in\FA{q-F43-10-11}
\[A_\lambda^2F_\mu - Q_{\mu,\lambda}F_\lambda + \frac{A_\lambda A_\mu A_{\lambda\mu}}{A_{\varkappa\lambda}}F_\varkappa = 0, \tag{11.}\]
und es ist nach (18.) §. 7\Sic{f380}
\[A_\lambda^{\mu-\lambda-1}A_\mu = (-1)^{\frac{1}{2}(\mu-\lambda)(\mu-\lambda-1)}A_{\lambda\mu}^{\mu-\lambda}. \tag{12.}\]
Sind in der Reihe der Grössen \(A_0 \quad A_1 \quad A_2 \ldots\) nur die Determinanten\FA{q-F43-10-13}
\[A_0 \quad A_\alpha \quad A_\beta \ldots A_\varkappa \quad A_\lambda \quad A_\mu \ldots A_r \tag{13.}\]
von Null verschieden, so können von den Functionen
\[F_0 \quad F_\alpha \quad F_\beta, \ldots F_\varkappa \quad F_\lambda \quad F_\mu \ldots F_r \tag{14.}\] \NFolio{F43}{417}nicht zwei auf einander folgende für denselben Werth von \(x\) verschwinden, weil sonst nach \Go{de-q-F43-10-11}{(11.)} auch \(F_0 (= 1)\) für diesen Werth verschwände. (Derselbe Satz wird in \Go{de-F43-s11}{§. 11} durch directe Berechnung der Resultante von \(F_\lambda\) und \(F_\mu\) bewiesen).

Bezeichnet man jetzt wieder mit \(A_\varrho\) und \(A_{\varrho+\sigma}\) zwei auf einander folgende Glieder der Reihe \Go{de-q-F43-10-13}{(13.)}, so liefern die Determinanten \(F_{\varrho-1}\), \(F_\varrho\), \(F_{\varrho+\sigma-1}\), \(F_{\varrho+\sigma}\) für die Signatur \(s\) den Beitrag
\[\operatorname{sign}(F_{\varrho-1}F_\varrho) + \operatorname{sign}(F_{\varrho+\sigma-1}F_{\varrho+\sigma}), \tag{15.}\]
und dazu kommt noch, falls \(\sigma-1\) ungerade ist, das Glied\FA{q-F43-10-16}
\[-(-1)^{\frac{1}{2}\sigma}\operatorname{sign}(A_{\varrho+\sigma}A_{\varrho,\varrho+\sigma}), \tag{16.}\]
das sich in der Differenz \(s'-s\) aufhebt. Dabei ist aber vorausgesetzt, dass für den betrachteten Werth von \(x\) keine jener Functionen den Werth Null hat. Ist aber \(F_\varrho = 0\), also auch \(F_{\varrho+\sigma-1} = 0\), so sind \(F_{\varrho-1}\) und \(F_{\varrho+\sigma}\) von Null verschieden und diese beiden auf einander folgenden Determinanten liefern dann nach \Go{de-q-F43-10-13}{(13.)} §. 7\Sic{f381}. zur Signatur den Beitrag Null oder \((-1)^{\frac{1}{2}\sigma}\operatorname{sign}(F_{\varrho-1}F_{\varrho+\sigma})\), je nachdem \(\sigma\) ungerade oder gerade ist. Nach Formel \Go{de-q-F43-10-8}{(8.)} ist aber, weil \(F_\varrho = 0\) ist, \(A_\varrho^2F_{\varrho+\sigma} = -A_{\varrho+\sigma}A_{\varrho,\varrho+\sigma}F_{\varrho-1}\), und mithin ist jenes Vorzeichen gleich \Go{de-q-F43-10-16}{(16.)}. Demnach bleibt die Formel \Go{de-q-F43-9-13}{(13.)} \Go{de-F43-s9}{§. 9} auch für solche Werthe von \(x\) unverändert gültig, für die eine der Functionen \(F_\varrho\) verschwindet, deren Index \(\varrho < r\) ist. In dem hier betrachteten Falle bleibt dies Ergebniss auch für \(\varrho = r\) gültig. Denn weil das System \(f_{\alpha+\beta}\) nach der Voraussetzung einen Theil eines unbegrenzten Systems bildet, wird sein Rang für einen Werth von \(x\), für den \(F_r = 0\) ist, gleich der in der Reihe \Go{de-q-F43-10-16}{(16.)} §. 7\Sic{f382}. mit \(\varrho\) bezeichneten Zahl.

Das in der Formel \Go{de-q-F43-9-13}{(13.)} \Go{de-F43-s9}{§. 9}. ausgesprochene Resultat lässt sich nun mit Hülfe der Recursionsformel \Go{de-q-F43-10-11}{(11.)} und der Stetigkeitsbetrachtungen, die der \textsc{Sturm}'schen Deduction zu Grunde liegen, auf eine andere Form bringen. Um die Aenderung zu ermitteln, welche der Ausdruck \Go{de-q-F43-9-13}{(13.)} \Go{de-F43-s9}{§. 9}. in einem gegebenen Intervalle erfährt, lasse ich die Variable \(x\) dasselbe stetig wachsend durchlaufen. Dann kann sich jener Ausdruck nur an einer solchen Stelle ändern, wo eine der Functionen \(F_\lambda\) verschwindet. Ist \(\lambda < r\), so sind an dieser Stelle \(F_\varkappa\) und \(F_\mu\) von Null verschieden. Aus \Go{de-q-F43-9-10s}{(10*.)} \Go{de-F43-s9}{§. 9}. und \Go{de-q-F43-10-8s}{(8*.)} folgt aber
\[A_\lambda^2F_{\mu-1}F_\mu - A_{\mu,\lambda}F_\lambda F_{\mu-1} + A_\mu^2F_{\lambda-1}F_\lambda = 0,\text{\Sic{f383}} \tag{17.}\]
wo \(F_{\mu-1}\) dem \(F_\lambda\) und \(F_{\lambda-1}\) dem \(F_\varkappa\) proportional ist. Wenn nun \(F_\lambda\), also auch \(F_{\mu-1}\) für einen bestimmten Werth von \(x\) von der \(m\)\textsuperscript{ten} Ordnung verschwindet, so verschwindet in jener Formel das erste und dritte Glied genau von der Ordnung \(m\), das mittlere aber mindestens \NFolio{F43}{418}von der Ordnung \(2m\). In der nächsten Umgebung einer Stelle, wo \(F_\lambda\) verschwindet, haben daher \(F_{\lambda-1}F_\lambda\) und \(F_{\mu-1}F_\mu\) entgegengesetzte Vorzeichen, und folglich ist
\[\operatorname{sign}(F_{\lambda-1}F_\lambda) + \operatorname{sign}(F_{\mu-1}F_\mu) = 0,\]
gleichgültig, auf welcher Seite der betrachteten Stelle \(x\) liegt. Durchläuft also \(x\) stetig wachsend ein gegebenes Intervall, so kann sich der Ausdruck (13,) \Go{de-F43-s9}{§. 9}. nur dann, und zwar um \(2\), \(-2\) oder \(0\) ändern, wenn \(x\) durch eine Wurzel der Gleichung \(F_r = 0\) hindurchgeht. Legt man einer solchen die Charakteristik \(+1\), \(-1\) oder \(0\) bei, je nachdem, wenn \(x\) wachsend durch sie hindurchgeht, \(F_{r-1}F_r\) vom negativen zum positiven, vom positiven zum negativen übergeht oder das Vorzeichen nicht wechselt, so ist demnach, falls \(x' > x\) ist, \(\frac{1}{2}\Delta s\) gleich der Summe der Charakteristiken der zwischen \(x\) und \(x'\) liegenden Wurzeln der Gleichung \(F_r = 0\), ist also durch die beiden Functionen \(F_r\) und \(F_{r-1}\) \Sperr{allein} bestimmt.

\Head{\SecMark{F43-s11}{§ 11}§. 11.}
Um mittelst des gefundenen Satzes die reellen Wurzeln einer \Sperr{beliebigen} algebraischen Gleichung in einem gegebenen Intervall charakterisiren zu können, ist zu untersuchen, ob man die Constanten \(a_\lambda\) so bestimmen kann, dass \(F_r\) und \(F_{r-1}\) zwei vorgeschriebene Functionen werden (vergl. \textsc{Kronecker}, Göttinger Nachr. 1881, S. 274). Zu diesem Ziele führt die folgende von \textsc{Kronecker} (Monatsber. 1881, S. 600) gefundene Identität: Setzt man
\[G_\varrho(x,y) = -\begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & 1 \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & y^{\varrho-1} \\ 1 & \ldots & x^{\varrho-1} & 0 \end{vmatrix}, \tag{1.}\]
so ist\FA{q-F43-11-2}
\[F_\varrho(x)F_{\varrho-1}(y) - F_\varrho(y)F_{\varrho-1}(x) = A_\varrho(x-y)G_\varrho(x,y). \tag{2.}\]
Setzt man nämlich in der Formel \Go{de-q-F42-5-1}{(1.)} \Go{de-F42-s5}{§. 5} \(x_\lambda = x^\lambda\), \(y_\lambda = y^\lambda\), \(z = 0\) so erhält man
\[-(x-y)G_\varrho(x,y) = \begin{vmatrix} a_0 & \ldots & a_{\varrho-2} & 1 & 1 \\ \dots & \dots & \dots & \dots & \dots \\ a_\varrho & \ldots & a_{2\varrho-2} & x^\varrho & y^\varrho \end{vmatrix}.\]
Wendet man dann auf das System
\[\begin{array}{ccccccc} a_0 & \ldots & a_{\varrho-2} & a_{\varrho-1} & 1 & 1 & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-3} & a_{2\varrho-2} & x^{\varrho-1} & y^{\varrho-1} & 0 \\ a_\varrho & \ldots & a_{2\varrho-2} & a_{2\varrho-1} & x^\varrho & y^\varrho & 1 \end{array}\] \NFolio{F43}{419}von \(\varrho+1\) Zeilen und \(\varrho+3\) Spalten die Relation \Go{de-q-F43-10-2}{(2.)} \Go{de-F43-s10}{§. 10} an, so erhält man die Formel \Go{de-q-F43-11-2}{(2.)}.

Seien \(F(x)\) und \(G(x)\) zwei ganze Functionen von den Graden \(r\) und \(r'\), \(A\) der Coefficient von \(x^r\) in \(F\), und sei
\[R=A^{r'}\prod G(x_\lambda) \tag{3.}\]
ihre Resultante, wo das Product über die \(r\) Wurzeln \(x_\lambda\) der Gleichung \(F(x)=0\) zu erstrecken ist. Setzt man dann
\[\frac{F(x)G(y)-F(y)G(x)}{x-y}=\sideset{}{_0^{r-1}}\sum\limits_{\alpha,\beta}b_{\alpha\beta}x^\alpha y^\beta,\]
so ist, falls \(r'\leq r\) ist,\FA{q-F43-11-4}
\[\sum\pm b_{00}\ldots b_{r-1,r-1}=(-1)^{\frac{1}{2}r(r-1)}A^{r-r'}R. \tag{4.}\]

Ist nun \(A_\varrho\) von Null verschieden, und betrachtet man \(\frac{1}{A_\varrho}G_\varrho(x,y)\) als bilineare Form von \(1,\penalty300 x,\penalty300 \ldots x^{\varrho-1}\) und \(1,\penalty300 y,\penalty300 \ldots y^{\varrho-1}\), so ist sie die reciproke Form von \(\sideset{}{_0^{\varrho-1}}\sum\limits_{\alpha,\beta}a_{\alpha+\beta}x_\alpha y_\beta\), und folglich ist ihre Determinante gleich \(A_\varrho^{-1}\). Ist also der Grad von \(F_{\varrho-1}\) gleich \(\varrho'\), so ist die Resultante von \(F_\varrho\) und \(F_{\varrho-1}\) gleich
\[(-1)^{\frac{1}{2}\varrho(\varrho-1)}A_\varrho^{\varrho+\varrho'-1}. \tag{5.}\]
Damit ist von neuem bewiesen, dass \(F_\varrho\) und \(F_{\varrho-1}\) theilerfremd sind, wenn \(A_\varrho\) von Null verschieden ist.

Die Grössen \(a_0,\penalty300 a_1,\penalty300 \ldots a_{2n-1}\) genügen nur der einen Bedingung, dass \(A_r\) von Null verschieden ist, wenn \(r\) der Rang des Systems \(a_{\alpha+\beta}\) ist. Die Coefficienten der Functionen \(F_r\) und \(F_{r-1}\) sind ganze Functionen von \(a_0,\penalty300 a_1,\penalty300 \ldots a_{2r-2}\)\Sic{f384} von den Graden \(r\) und \(r'<r\). Sind umgekehrt diese beiden Functionen bekannt, so ist \(A_r\) der Coefficient von \(x^r\) in \(F_r\). Aus der Formel \Go{de-q-F43-11-2}{(2.)} ergeben sich dann die Coefficienten \(b_{\alpha\beta}\) der bilinearen Form\FA{q-F43-11-6}
\[\frac{1}{A_r}G_r(x,y)=\sideset{}{_0^{r-1}}\sum\limits_{\alpha,\beta}b_{\alpha\beta}x^\alpha y^\beta. \tag{6.}\]

Ist \(\sum a_{\alpha\beta}x_\alpha y_\beta\) ihre reciproke Form, so ist, wie \textsc{Jacobi} (a. a. O. §. 5) gezeigt hat, und ich in \Go{de-F43-s12}{§. 12} auf einem directeren Wege beweisen werde, \(a_{\alpha\beta}=a_{\alpha+\beta}\) nur von der Summe der Indices abhängig. Hat man so \(a_0,\penalty300 a_1,\penalty300 \ldots a_{2r-2}\) bestimmt, so wird der Ausdruck (6) \Go{de-F43-s9}{§. 9} für \(F_r\) eine lineare Function von \(a_{2r-1}\)
\[F_r=-a_{2r-1}F_{r-1}(x)+H, \tag{7.}\] \NFolio{F43}{420}wo \(H\) die Determinante \Go{de-q-F43-9-6}{(6.)} \Go{de-F43-s9}{§. 9} ist, falls man darin \(\varrho=r\) macht und \(a_{2r-1}\) durch \(0\) ersetzt. So findet man \(a_{2r-1}\) und daraus, dass in dem System \Go{de-q-F43-8-1}{(1.)} \Go{de-F43-s8}{§. 8} alle Determinanten \((r+1)\)\textsuperscript{ten} Grades verschwinden, ergeben sich der Reihe nach \(a_{2r},\penalty300 a_{2r+1},\penalty300 \ldots a_{2n-1}\) durch Auflösung je einer linearen Gleichung mit einer Unbekannten, die mit \(A_r\) multiplicirt ist.

Seien jetzt umgekehrt \(F\) und \(G\) zwei beliebig gegebene ganze Functionen der Variabeln \(x\), die folgenden Bedingungen genügen:

Der Grad \(r'\) von \(G\) ist kleiner als der Grad \(r\) von \(F\). Ist \(A\) der Coefficient von \(x^r\) in \(F\), so ist die Resultante von \(F\) und \(G\) gleich \((-1)^{\frac{1}{2}r(r-1)}A^{r+r'-1}\), also von Null verschieden.

Ist die letztere Bedingung nicht erfüllt, und ist \(R\) die Resultante der theilerfremden Functionen \(F\) und \(G\), so kann man eine reelle Constante \(k\) so bestimmen, dass ihr \(kF\) und \(kG\) genügen. Denn dazu muss
\[k^{r+r'}R=(-1)^{\frac{1}{2}r(r-1)}(kA)^{r+r'-1}\text{ oder }k=(-1)^{\frac{1}{2}r(r-1)}A^{r+r'-1}R^{-1}\]
sein. Man setze nun in der eben geschilderten Rechnung \(F\), \(G\) und \(A\) an die Stelle von \(F_r\), \(F_{r-1}\) und \(A_r\) und berechne dann aus den eindeutig bestimmten Werthen \(a_0,\penalty300 a_1,\penalty300 \ldots a_{2n-1}\) umgekehrt nach Formel \Go{de-q-F43-9-6}{(6.)} \Go{de-F43-s9}{§. 9} und \Go{de-q-F42-6-2}{(2.)} \Go{de-F42-s6}{§. 6} die Grössen \(F_r\), \(F_{r-1}\) und \(A_r\). Nach jener Rechnung ist \(\sideset{}{_0^{r-1}}\sum\limits_{\alpha,\beta}a_{\alpha+\beta}x_\alpha y_\beta\) die reciproke Form von
\[\frac{F(x)G(y)-F(y)G(x)}{A^2(x-y)}=\sideset{}{_0^{r-1}}\sum\limits_{\alpha,\beta}b_{\alpha\beta}x^\alpha y^\beta. \tag{8.}\]

Nach Formel \Go{de-q-F43-11-4}{(4.)} ist daher die Resultante von \(F\) und \(G\) gleich
\[(-1)^{\frac{1}{2}r(r-1)}A^{r+r'}\sum\pm b_{00}\ldots b_{r-1,r-1}\]
und nach der Voraussetzung gleich \((-1)^{\frac{1}{2}r(r-1)}A^{r+r'-1}\). Folglich ist \(\sum\pm b_{00}\ldots b_{r-1,r-1}=A^{-1}\), und mithin ist die Determinante \(A_r\) der reciproken Form \(\sum a_{\alpha+\beta}x_\alpha y_\beta\) gleich \(A\), also ist \(A_r=A\) von Null verschieden. Da die reciproke Form von der reciproken Form wieder die urspüngliche\Sic{f385} ist, so ist
\[F(x)G(y)-F(y)G(x)=F_r(x)F_{r-1}(y)-F_r(y)F_{r-1}(x). \tag{9.}\]

Vergleicht man auf beiden Seiten die Coefficienten von \(y^r\), so erhält man, weil \(A=A_r\) ist, \(G(x)=F_{r-1}(x)\). Mithin ist
\[\frac{F(x)-F_r(x)}{F_{r-1}(x)}=\frac{F(y)-F_r(y)}{F_{r-1}(y)}=k\] \NFolio{F43}{421}von \(x\) unabhängig, also
\[F(x)=F_r+kF_{r-1}=-(a_{2r-1}-k)F_{r-1}+H.\]
Da aber \(a_{2r-1}\) so zu bestimmen ist, dass \(F=-a_{2r-1}G+H\) ist, so ist \(k=0\) und \(F=F_r\).

Für die praktische Anwendung der Formel \Go{de-q-F43-9-13}{(13.)} \Go{de-F43-s9}{§. 9} ist es vortheilhaft die in ihr auftretenden Grössen alle durch die in Formel \Go{de-q-F43-11-6}{(6.)} definirten Constanten \(b_{\alpha\beta}\) auszudrücken.

Nach den Eigenschaften reciproker Systeme ist\FA{q-F43-11-10}
\[A_r^{-1}A_\varrho=\sum\pm b_{\varrho\varrho}\ldots b_{r-1,r-1}, \tag{10.}\]
und \(A_r^{-1}B_{\alpha\beta}\) ist gleich der Unterdeterminante, mit der in dieser Determinante das Element \(b_{\varrho+\alpha,\varrho+\beta}\) multiplicirt ist. Ferner ist
\[A_r^{-1}F_\varrho=\begin{vmatrix}\left(\sum b_{\varrho\lambda}x^\lambda\right) & b_{\varrho,\varrho+1} & \ldots & b_{\varrho,r-1} \\ \dots & \dots & \dots & \dots \\ \left(\sum b_{r-1,\lambda}x^\lambda\right) & b_{r-1,\varrho+1} & \ldots & b_{r-1,r-1}\end{vmatrix}, \tag{11.}\]
wo sich \(\lambda\) von \(0\) bis \(\varrho\) bewegt. Denn diese Determinante bleibt ungeändert, wenn man \(\lambda\) die Werthe von \(0\) bis \(r-1\) durchlaufen lässt. Ersetzt man dann
\[x^0,\ x^1,\ \ldots\ x^{r-1}\]
durch
\[a_\varkappa,\ a_{\varkappa+1},\ldots a_{\varkappa+r-1}\qquad(\varkappa=0,1,\ldots\varrho-1),\]
so verschwinden die Elemente der ersten Colonne. Daher kann sie sich von der Determinante \Go{de-q-F43-9-6}{(6.)} \Go{de-F43-s9}{§. 9} nur durch einen constanten Factor unterscheiden. Dass aber dieser richtig bestimmt ist, folgt aus der Formel \Go{de-q-F43-11-10}{(10.)}.

\textsc{Kronecker} hat in seinen Untersuchungen ausser den Functionen \(F_\varrho(x)\) auch die Functionen\FA{q-F43-11-12}
\[G_\varrho(x)=\begin{vmatrix}a_0 & \ldots & a_{\varrho-1} & 0 \\ a_1 & \ldots & a_\varrho & a_0 \\ a_2 & \ldots & a_{\varrho+1} & a_0x+a_1 \\ \dots & \dots & \dots & \\ a_\varrho & \ldots & a_{2\varrho-1} & a_0x^{\varrho-1}+a_1x^{\varrho-2}+\ldots+a_{\varrho-1}\end{vmatrix} \tag{12.}\]
(\(G_0=0\), \(G_1=a_0\)\Sic{f386}) benutzt. Sie genügen denselben linearen Recursionsformeln \Go{de-q-F43-10-5}{(5.)} und \Go{de-q-F43-10-11}{(11.)} \Go{de-F43-s10}{§. 10}, wie die Functionen \(F_\varrho\) und stehen zu diesen (vergl. \textsc{Kronecker}, Monatsber. 1881, S. 564) in der Beziehung
\[F_{\varrho-1}G_\varrho-G_{\varrho-1}F_\varrho=A_\varrho^2, \tag{13.}\]
so dass
\[\frac{G_\varrho}{F_\varrho}=a_0x^{-1}+a_1x^{-2}+\ldots+a_{2\varrho-1}x^{-2\varrho}+k_{2\varrho}x^{-2\varrho-1}+\ldots \tag{14.}\] \NFolio{F43}{422}ein Näherungswerth des Kettenbruchs ist, in den sich
\[\frac{G_r}{F_r}=a_0x^{-1}+a_1x^{-2}+\ldots+a_{2n-1}x^{-2n}+\ldots \tag{15.}\]
entwickeln lässt. Da aber seine Darstellung gerade dadurch, dass er so viele Reihen von Functionen gleichzeitig betrachtet hat, etwas an Übersichtlichkeit eingebüsst hat, so habe ich Werth darauf gelegt, die ganze Untersuchung mit Hülfe der Functionen \(F_\varrho\) allein durchzuführen.

\Head{\SecMark{F43-s12}{§ 12}§. 12.}
Die Bestimmung der Signatur lässt sich in ähnlicher Weise, wie bei den recurrirenden Formen, bei quadratischen Formen\FA{q-F43-12-1}
\[\sideset{}{_0^{n-1}}\sum\limits_{\alpha,\beta}a_{\alpha\beta}u_\alpha u_\beta \tag{1.}\]
durchführen, die ich \textsc{Bézout}'sche Formen nennen will, deren Coefficienten \(a_{\alpha\beta}\) in folgender Art aus \(2n+2\) unabhängigen Grössen
\[p_0,\ldots p_n,q_0,\ldots q_n\]
zusammengesetzt sind. Sind
\[F(u)=\sideset{}{_0^n}\sum\limits_{\lambda}p_\lambda u^{n-\lambda},\ G(u)=\sideset{}{_0^n}\sum\limits_{\lambda}q_\lambda u^{n-\lambda} \tag{2.}\]
zwei ganze Functionen \(n\)\textsuperscript{ten} Grades der Variabeln \(u\), so ist\FA{q-F43-12-3}
\[\frac{F(u)G(v)-F(v)G(u)}{u-v}=\sideset{}{_0^{n-1}}\sum\limits_{\alpha,\beta}a_{\alpha\beta}u^{n-1-\alpha}v^{n-1-\beta}. \tag{3.}\]
Ist die Determinante der Form \Go{de-q-F43-12-1}{(1.)} von Null verschieden, so sind \(F(u)\) und \(G(u)\) nach \Go{de-q-F43-11-4}{(4.)} \Go{de-F43-s11}{§. 11} theilerfremd und umgekehrt. Für diesen Fall ist die Theorie solcher Formen schon in \Go{de-F43-s11}{§. 11} behandelt. Für den \textsc{Sturm}'schen Satz aber ist es von Wichtigkeit, die erhaltenen Formeln auch auf den Fall auszudehnen, wo \(F(u)\) und \(G(u)\) einen Divisor gemeinsam haben.

Multiplicirt man die Gleichung \Go{de-q-F43-12-3}{(3.)} mit \(u-v\), so erhält man durch Coefficientenvergleichung\FA{q-F43-12-4}
\[a_{\alpha,\beta-1}-a_{\alpha-1,\beta}=p_\alpha q_\beta-p_\beta q_\alpha=d_{\alpha\beta}\qquad(\alpha,\beta=0,1,\ldots n), \tag{4.}\]
und diese Formel ist auch für die Grenzwerthe \(0\) und \(n\) richtig, wenn man festsetzt, dass \(a_{\alpha\beta}=0\) ist, falls einer der Indices negativ oder grösser als \(n-1\) ist. Speciell ist\FA{q-F43-12-5}
\[a_{0,\beta-1}=a_{\beta-1,0}=d_{0\beta},\ a_{\alpha,n-1}=a_{n-1,\alpha}=d_{\alpha n} \tag{5.}\]
und allgemein
\[a_{\alpha,\beta-1}=d_{\alpha,\beta}+d_{\alpha-1,\beta+1}+d_{\alpha-2,\beta+2}+\ldots, \tag{6.}\] \NFolio{F43}{423}wo die Summation so lange fortzusetzen ist, bis der erste Index \(0\) oder der zweite \(n\) wird. Aus der Identität
\[d_{0n}d_{\alpha\beta}+d_{0\alpha}d_{\beta n}+d_{0\beta}d_{n\alpha}=0 \tag{7.}\]
folgt
\[a_{0,n-1}a_{\alpha,\beta-1}-a_{0,\beta-1}a_{\alpha,n-1}=a_{n-1,0}a_{\alpha-1,\beta}-a_{n-1,\beta}a_{\alpha-1,0}. \tag{8.}\]
Sind allgemeiner \(\alpha\ \beta\ldots\vartheta\) irgend \(r\) der Indices \(1,\penalty300  2,\penalty300 \ldots n-1\) und ebenso \(\varkappa\ \lambda\ldots\tau\), so ist\FA{q-F43-12-9}
\[\left(\begin{array}{ccccc} 0 & \alpha & \beta & \ldots & \vartheta \\ n-1 & \varkappa-1 & \lambda-1 & \ldots & \tau-1 \end{array}\right)=\left(\begin{array}{ccccc} n-1 & \alpha-1 & \beta-1 & \ldots & \vartheta-1 \\ 0 & \varkappa & \lambda & \ldots & \tau \end{array}\right). \tag{9.}\]
Die Gleichheit dieser beiden Unterdeterminanten \((r+1)\)\textsuperscript{ten} Grades ist von \textsc{Jacobi} [a. a. O. §. 12, (40)] gefunden, seine Angabe über das Vorzeichen \(\pm\) ist aber unrichtig. Nach dem Satze von \textsc{Sylvester} ist nämlich
\[\begin{aligned} &a_{0,n-1}^{r-1}\sum\pm a_{0,n-1}a_{\alpha,\varkappa-1}\ldots a_{\vartheta,\tau-1} \\ &=\sum\pm(a_{0,n-1}a_{\alpha,\varkappa-1}-a_{0,\varkappa-1}a_{\alpha,n-1})\ldots(a_{0,n-1}a_{\vartheta,\tau-1}-a_{0,\tau-1}a_{\vartheta,n-1}) \\ &=\sum\pm(a_{n-1,0}a_{\alpha-1,\varkappa}-a_{n-1,\varkappa}a_{\alpha-1,0})\ldots(a_{n-1,0}a_{\vartheta-1,\tau}-a_{n-1,\tau}a_{\vartheta-1,0}) \\ &=a_{n-1,0}^{r-1}\sum\pm a_{n-1,0}a_{\alpha-1,\varkappa}\ldots a_{\vartheta-1,\tau}. \end{aligned}\]
Daher gilt die Formel \Go{de-q-F43-12-9}{(9.)}, wenn \(a_{0,n-1}\) von Null verschieden ist, und folglich gilt sie auch für alle Werthe der Variabeln \(p_\lambda\), \(q_\lambda\). Z. B. ist
\[\left(\begin{array}{ccccc} 0 & 1 & 2 & \ldots & n-2 \\ n-1 & 1 & 2 & \ldots & n-2 \end{array}\right)=\left(\begin{array}{ccccc} n-1 & 0 & 1 & \ldots & n-3 \\ 0 & 2 & 3 & \ldots & n-1 \end{array}\right),\]
oder falls \(A_{\alpha\beta}\) in der Determinante \(A_n=\sum\pm a_{00}\ldots a_{n-1,n-1}\) der Coefficient von \(a_{\alpha\beta}\) ist, \(A_{n-1,0}=A_{n-2,1}\) und ebenso allgemein \(A_{\alpha,\beta-1}=A_{\alpha-1,\beta}\). Mithin bilden die Grössen \(A_{\alpha\beta}\) ein recurrirendes System.

Aus der identischen Gleichung
\[d_{\alpha\lambda}d_{\varkappa\mu}+d_{\alpha\varkappa}d_{\mu\lambda}+d_{\alpha\mu}d_{\lambda\varkappa}=0\]
folgt nach \Go{de-q-F43-12-4}{(4.)}
\[\begin{aligned} &\left(\begin{array}{cc} \alpha & \varkappa \\ \lambda-1 & \mu-1 \end{array}\right)+\left(\begin{array}{cc} \alpha-1 & \varkappa-1 \\ \lambda & \mu \end{array}\right)+\left(\begin{array}{cc} \alpha & \mu \\ \varkappa-1 & \lambda-1 \end{array}\right)+\left(\begin{array}{cc} \alpha-1 & \mu-1 \\ \varkappa & \lambda \end{array}\right) \\ &\qquad+\left(\begin{array}{cc} \alpha & \lambda \\ \mu-1 & \varkappa-1 \end{array}\right)+\left(\begin{array}{cc} \alpha-1 & \lambda-1 \\ \mu & \varkappa \end{array}\right)=0. \end{aligned} \tag{10.}\]
Denn jene Gleichung kann man schreiben
\[\sum[\varkappa\lambda\mu]\,d_{\alpha\lambda}d_{\varkappa\mu}=0;\]
die Summe erstreckt sich über alle Permutationen der Indices \(\varkappa\), \(\lambda\), \(\mu\), \NFolio{F43}{424}das Zeichen \([\varkappa\lambda\mu]\) ist für eine bestimmte Permutation gleich \(1\), und für jede andere gleich \(+1\) oder \(-1\), je nachdem sie aus jener durch eine gerade oder ungerade Substitution hervorgeht. Daher ist
\[\sum[\varkappa\lambda\mu]\,(a_{\alpha,\lambda-1}-a_{\alpha-1,\lambda})\,(a_{\varkappa,\mu-1}-a_{\varkappa-1,\mu})=0.\]
Nun ist aber \(\sum[\varkappa\lambda\mu]\,a_{\alpha,\lambda-1}a_{\varkappa,\mu-1}=\sum-[\varkappa\lambda\mu]\,a_{\alpha,\lambda-1}a_{\varkappa-1,\mu}\), weil die erste Summe ihrer Bedeutung nach bei Vertauschung von \(\varkappa\) und \(\mu\) ungeändert bleibt. Mithin ergiebt sich die Gleichung
\[\sum[\varkappa\lambda\mu]\,(a_{\alpha,\lambda-1}a_{\varkappa,\mu-1}+a_{\alpha-1,\lambda}a_{\varkappa-1,\mu})=0,\]
die mit der Formel (11.\Sic{f387}) übereinstimmt. Seien allgemeiner \(\alpha\ \beta\ldots\vartheta\ \varkappa\) irgend \(r\ (>1)\) der Indices \(0,\penalty300  1,\penalty300 \ldots n-1\) und ebenso \(\lambda\ \mu\ldots\sigma\ \tau\). Setzt man dann zur Abkürzung
\[\Shrink{0.937}{\left(\left(\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \varkappa \\ \lambda & \mu & \ldots & \sigma & \tau \end{array}\right)\right)=\left(\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \varkappa \\ \lambda-1 & \mu-1 & \ldots & \sigma-1 & \tau-1 \end{array}\right)+\left(\begin{array}{ccccc} \alpha-1 & \beta-1 & \ldots & \vartheta-1 & \varkappa-1 \\ \lambda & \mu & \ldots & \sigma & \tau \end{array}\right),}\]
so besteht die Relation\FA{q-F43-12-11}
\[\Shrink{0.856}{\left(\left(\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \varkappa \\ \lambda & \mu & \ldots & \sigma & \tau \end{array}\right)\right)=\left(\left(\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \lambda \\ \varkappa & \mu & \ldots & \sigma & \tau \end{array}\right)\right)+\left(\left(\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \mu \\ \lambda & \varkappa & \ldots & \sigma & \tau \end{array}\right)\right)+\ldots+\left(\left(\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \tau \\ \lambda & \mu & \ldots & \sigma & \varkappa \end{array}\right)\right).} \tag{11.}\]
Man kann dieselbe so schreiben
\[\sum[\varkappa\lambda\mu\ldots\sigma\tau]\,(a_{\alpha,\lambda-1}a_{\beta,\mu-1}\ldots a_{\vartheta,\sigma-1}a_{\varkappa,\tau-1}+a_{\alpha-1,\lambda}a_{\beta-1,\mu}\ldots a_{\vartheta-1,\sigma}a_{\varkappa-1,\tau})=0.\]
Da diese Formel für \(r=2\) schon bewiesen ist, will ich voraussetzen, sie sei für Determinanten \((r-1)\)\textsuperscript{ten} Grades richtig. Dann ist
\[\sum[\varkappa\lambda\mu\ldots\sigma\tau]\,(a_{\beta,\mu-1}\ldots a_{\vartheta,\sigma-1}a_{\varkappa,\tau-1}+a_{\beta-1,\mu}\ldots a_{\vartheta-1,\sigma}a_{\varkappa-1,\tau})=0,\]
falls man nur \(\varkappa,\penalty300  \mu,\penalty300 \ldots\sigma,\penalty300  \tau\) permutirt (nicht \(\lambda\)). Multiplicirt man mit \(a_{\alpha,\lambda-1}\), vertauscht dann auch \(\lambda\) mit den übrigen Indices und addirt die so erhaltenen Gleichungen, so ergiebt sich, falls man in der zweiten Summe \(\varkappa\) und \(\tau\) vertauscht,
\[\sum[\varkappa\lambda\mu\ldots\sigma\tau]\,(a_{\alpha,\lambda-1}a_{\beta,\mu-1}\ldots a_{\vartheta,\sigma-1}a_{\varkappa,\tau-1}-a_{\alpha,\lambda-1}a_{\beta-1,\mu}\ldots a_{\vartheta-1,\sigma}a_{\varkappa,\tau-1})=0.\]

Nun ist aber nach \Go{de-q-F43-12-11}{(11.)}
\[\sum[\varkappa\lambda\mu\ldots\sigma\tau]\,(a_{\alpha,\lambda-1}a_{\varkappa,\tau-1}+a_{\alpha-1,\lambda}a_{\varkappa-1,\tau})=0,\]
falls man nur \(\varkappa\), \(\lambda\), \(\tau\) vertauscht. Multiplicirt man mit \(a_{\beta-1,\mu}\ldots a_{\vartheta-1,\sigma}\) und vertauscht dann die Indices \(\mu,\ldots\sigma\) mit einander und mit \(\varkappa,\penalty300  \lambda,\penalty300  \tau\) und summirt, so ergiebt sich
\[\sum[\varkappa\lambda\mu\ldots\sigma\tau]\,(a_{\alpha,\lambda-1}a_{\beta-1,\mu}\ldots a_{\vartheta-1,\sigma}a_{\varkappa,\tau-1}+a_{\alpha-1,\lambda}a_{\beta-1,\mu}\ldots a_{\vartheta-1,\sigma}a_{\varkappa-1,\tau})=0,\]
und durch Addition der beiden entwickelten Gleichungen die zu beweisende Relation.

\NFolio{F43}{425}Dieselbe ist ganz ähnlich gebaut, wie die von \textsc{Kronecker} entdeckte lineare Relation
\[\left(
\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \varkappa \\ \lambda & \mu & \ldots & \sigma & \tau \end{array}\right)=\left(\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \lambda \\ \varkappa & \mu & \ldots & \sigma & \tau \end{array}\right)+\left(\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \mu \\ \lambda & \varkappa & \ldots & \sigma & \tau \end{array}\right)+\ldots+\left(\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \tau \\ \lambda & \mu & \ldots & \sigma & \varkappa \end{array}\right) \tag{12.}\]
zwischen den Subdeterminanten eines beliebigen symmetrischen Systems \(a_{\alpha\beta}\). Schreibt man diese in der Form
\[\sum[\varkappa\lambda\mu\ldots\sigma\tau]\,a_{\alpha\lambda}a_{\beta\mu}\ldots a_{\vartheta\sigma}a_{\varkappa\tau}=0,\]
so erkennt man unmittelbar, dass sich je zwei Glieder aufheben, die durch Vertauschung von \(\varkappa\) und \(\tau\) aus einander hervorgehen.

Speciell ist
\[\Shrink{0.900}{\left(\left(%
. \end{aligned} \tag{13.}\]

Setzt man
\[A_\varrho=\sum\pm a_{00}\ldots a_{\varrho-1,\varrho-1} \tag{14.}\]
und
\[B_{\alpha\beta}=\sum\pm a_{00}\ldots a_{\varrho-1,\varrho-1}a_{\varrho+\alpha,\varrho+\beta} \tag{15.}\]
so ergiebt sich aus dieser Gleichung, wie in \Go{de-F42-s6}{§. 6} und §. \Go{de-F42-s7}{7} der Satz:

Ist \(A_\varrho\) von Null verschieden, und verschwinden
\[B_{00},\ B_{01},\ldots B_{0,\sigma-2},\]
so verschwinden auch \(A_{\varrho+1}\), \(A_{\varrho+2},\ldots A_{\varrho+\sigma-1}\) und umgekehrt; die Grössen
\[B_{\alpha\beta}=B_{\alpha+\beta} \qquad (\alpha, \beta=0, 1,\ldots\sigma-1) \tag{16.}\]
bilden dann ein recurrirendes System, und wenn man
\[A_{\varrho,\varrho+\sigma}=B_{\sigma-1}=B_{0,\sigma-1}=B_{1,\sigma-2}=\ldots=B_{\sigma-1,0} \tag{17.}\] \NFolio{F43}{426}setzt, so ist
\[A_\varrho^{\sigma-1}A_{\varrho+\sigma}=(-1)^{\frac{1}{2}\sigma(\sigma-1)}A_{\varrho,\varrho+\sigma}^{\sigma}. \tag{18.}\]

Der Beweis passt aber nicht auf den Fall \(\varrho=0\), wo \(A_0=1\) und \(B_{\alpha\beta}=a_{\alpha\beta}\) ist. Wenn die Grössen \(a_{00},\penalty300  a_{01},\penalty300  \ldots a_{0,\sigma-2}\) verschwinden, so kann man nur dann mit Sicherheit behaupten, dass auch \(A_1,\penalty300  A_2,\penalty300  \ldots A_{\sigma-1}\) verschwinden, und dass die Grössen
\[a_{\alpha\beta} \qquad (\alpha, \beta=0, 1, \ldots \sigma-1)\]
ein recurrirendes System bilden, wenn \(p_0\) und \(q_0\) nicht beide Null sind. Denn unter dieser Voraussetzung folgt aus
\[\begin{gathered} a_{0,\alpha-1}=p_0q_\alpha-q_0p_\alpha=0, \; a_{0,\beta-1}=p_0q_\beta-q_0p_\beta=0 \\ (\alpha, \beta=0, 1, \ldots \sigma-1), \end{gathered}\]
dass auch \(p_\alpha q_\beta-p_\beta q_\alpha=0\) ist, also \(a_{\alpha,\beta-1}=a_{\alpha-1,\beta}\).

Angenommen \(A_n,\penalty300  A_{n-1},\penalty300  \ldots A_{\varrho+1}\) verschwinden, und \(\varrho\) ist der grösste Werth, für den \(A_\varrho\) von Null verschieden ist. Dann bilden die Grössen
\[B_{\alpha\beta}=B_{\alpha+\beta} \qquad (\alpha, \beta=0, 1, \ldots n-\varrho-1),\]
ein recurrirendes System, in dem \(B_0,\penalty300  B_1,\penalty300  \ldots B_{n-\varrho-1}\) verschwinden. Dies folgt daraus, dass alle Determinanten \((\varrho+1)\)\textsuperscript{ten} Grades auf der rechten Seite der Gleichung \Go{de-q-F43-12-13}{(13.)} Null sind. Nun gilt aber diese Gleichung auch für \(\beta=n-1\) [und ist dann identisch mit der Gleichung \Go{de-q-F43-12-9}{(9.)}]. Da für diesen Fall die zweite Determinante links identisch verschwindet, weil \(a_{\varkappa n}=0\) ist, so zeigt sie, dass auch \(B_{\alpha,n-\varrho-1}=B_{n-\varrho-1,\alpha}=0\) ist, also die Determinanten \(B_{\alpha\beta}\) sämmtlich verschwinden. Da \(A_\varrho\) von Null verschieden ist, so verschwinden folglich nach dem Satze von \textsc{Kronecker} alle Determinanten \((\varrho+1)\)\textsuperscript{ten} Grades des Systems \(a_{\alpha\beta}\), und mithin ist sein Rang \(r=\varrho\).

Der Rang \(r\) der Form \Go{de-q-F43-12-1}{(1.)} ist der grösste Werth \(\varrho\), für den \(A_\varrho\) von Null verschieden ist, ausgenommen wenn \(p_0=q_0=0\) ist.

In diesem Falle ist nämlich \(a_{00}=a_{01}=\ldots a_{0,n-1}=0\), und mithin \(A_1=A_2=\ldots=A_n=0\), während der Rang \(r=0,\penalty300  1,\penalty300  \ldots\) oder \(n-1\) sein kann.

Aus den entwickelten Sätzen ergeben sich nun für die Signatur \(s\) der Form \Go{de-q-F43-12-1}{(1.)} genau dieselben Formeln, die wir in §. 7\Sic{f388} für die Signatur einer recurrirenden Form gefunden haben.

\Head{\SecMark{F43-s13}{§ 13}§. 13.}
Die erhaltenen Resultate wende ich auf eine quadratische Form\FA{q-F43-13-1}
\[\sum f_{\alpha\beta}u_\alpha u_\beta \tag{1.}\]
an, deren Coefficienten \(f_{\alpha\beta}\) Functionen einer Variabeln \(x\) sind, aber denselben \NFolio{F43}{427}Bedingungen genügen, wie die Coefficienten der Form \Go{de-q-F43-12-1}{(1.)} \Go{de-F43-s12}{§. 12}. Indem ich die Bezeichnungen jenes Paragraphen beibehalte, setze ich\FA{q-F43-13-2}
\[\underset{\beta}{\sum\nolimits_0^{n-1}} a_{\alpha\beta}x^{n-1-\beta}=x_\alpha, \tag{2.}\]
also \(x_n=0\) und\FA{q-F43-13-3}
\[\frac{F(x)G(u)-F(u)G(x)}{x-u}=G(x,u)=\underset{\alpha}{\sum\nolimits_0^{n-1}} x_\alpha u^{n-1-\alpha}, \tag{3.}\]
und, indem ich in der Gleichung \Go{de-q-F43-12-3}{(3.)} \Go{de-F43-s12}{§. 12} die Functionen \(F(u)\) und \(G(u)\) durch \(\frac{F(u)}{F(x)}\) und \(G(x,u)\) ersetze,
\[\begin{aligned} &\frac{F(u)G(x,v)-F(v)G(x,u)}{F(x)(u-v)}=\underset{\alpha,\beta}{\sum\nolimits_0^{n-1}} f_{\alpha\beta}u^{n-1-\alpha}v^{n-1-\beta} \\ &=\frac{F(u)F(v)}{(u-v)(x-u)(x-v)}\left((u-v)\frac{G(x)}{F(x)}+(v-x)\frac{G(u)}{F(u)}+(x-u)\frac{G(v)}{F(v)}\right). \end{aligned} \tag{4.}\]

Aus der identischen Gleichung
\[F(x)\bigl(F(u)G(v)-F(v)G(u)\bigr)+F(u)\bigl(F(v)G(x)-F(x)G(v)\bigr)+F(v)\bigl(F(x)G(u)-F(u)G(x)\bigr)=0\]
ergiebt sich
\[F(x)(u-v)G(u,v)+F(u)(v-x)G(v,x)+F(v)(x-u)G(x,u)=0\]
oder
\[\bigl(F(u)G(x,v)-F(v)G(x,u)\bigr)(v-x)=\bigl(-F(x)G(u,v)+F(v)G(x,u)\bigr)(u-v),\]
also
\[(v-x)\frac{F(u)G(x,v)-F(v)G(x,u)}{F(x)(u-v)}=-G(u,v)+G(x,u)\frac{F(v)}{F(x)}\]
und folglich
\[(v-x)\sum f_{\alpha\beta}u^{n-1-\alpha}v^{n-1-\beta}=-\sum a_{\alpha\beta}u^{n-1-\alpha}v^{n-1-\beta}+F^{-1}\bigl(\sum x_\alpha u^{n-1-\alpha}\bigr)\bigl(\sum p_\beta v^{n-\beta}\bigr).\]
Durch Coefficientenvergleichung erhält man daraus
\[f_{\alpha\beta}-xf_{\alpha,\beta-1}=-a_{\alpha,\beta-1}+p_\beta x_\alpha F^{-1}, \; f_{\alpha0}=p_0x_\alpha F^{-1}. \tag{5.}\]

Ich nehme nun an, dass \(p_0\) von Null verschieden ist, und setze\FA{q-F43-13-6}
\[p_0F_\varrho=F\sum\pm f_{00}\ldots f_{\varrho\varrho}, \; p_0F_{-1}=F, \; F_0=p_0G-q_0F. \tag{6.}\]
Die Determinante ist gleich
\[F\begin{vmatrix} f_{00} & f_{01}-xf_{00} & \ldots & f_{0\varrho}-xf_{0,\varrho-1} \\ \dots & \dots & \dots & \dots \\ f_{\varrho0} & f_{\varrho1}-xf_{\varrho0} & \ldots & f_{\varrho\varrho}-xf_{\varrho,\varrho-1} \end{vmatrix}=p_0\begin{vmatrix} x_0 & -a_{00}+p_1x_0F^{-1} & \ldots & -a_{0,\varrho-1}+p_\varrho x_0F^{-1} \\ \dots & \dots & \dots & \\ x_\varrho & -a_{\varrho0}+p_1x_\varrho F^{-1} & \ldots & -a_{\varrho,\varrho-1}+p_\varrho x_\varrho F^{-1} \end{vmatrix}\] \NFolio{F43}{428}und mithin ist
\[F_\varrho=\begin{vmatrix} a_{00} & \ldots & a_{0,\varrho-1} & x_0 \\ \dots & \dots & \dots & \dots \\ a_{\varrho0} & \ldots & a_{\varrho,\varrho-1} & x_\varrho \end{vmatrix}. \tag{7.}\]
Setzt man hier für \(x_\alpha\) seinen Ausdruck \Go{de-q-F43-13-2}{(2.)} ein, so verschwinden die Coefficienten von \(x^{n-1}, \ldots x^{n-\varrho}\), und demnach ist \(F_{\varrho-1}\) eine ganze Function \((n-\varrho)\)\textsuperscript{ten} Grades, in welcher der Coefficient von \(x^{n-\varrho}\) gleich \(A_\varrho\) ist.

Ist ferner
\[G_\lambda=\begin{vmatrix} a_{00} & \ldots & a_{0,\varrho-1} & x_0 \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1,0} & \ldots & a_{\varrho-1,\varrho-1} & x_{\varrho-1} \\ a_{\varrho+\lambda,0} & \ldots & a_{\varrho+\lambda,\varrho-1} & x_{\varrho+\lambda} \end{vmatrix}, \tag{8.}\]
also \(G_0=F_\varrho\), so ergiebt sich aus dem Satze von \textsc{Sylvester}
\[A_\varrho^\lambda F_{\varrho+\lambda}=\begin{vmatrix} B_{00} & \ldots & B_{0,\lambda-1} & G_0 \\ \dots & \dots & \dots & \dots \\ B_{\lambda0} & \ldots & B_{\lambda,\lambda-1} & G_\lambda \end{vmatrix}. \tag{9.}\]

Ist nun \(A_{\varrho+1}=\ldots=A_{\varrho+\sigma-1}=0\), also \(B_{00}=\ldots=B_{0,\sigma-2}=0\), so ist auch \(F_{\varrho+1}=\ldots=F_{\varrho+\sigma-2}=0\), aber
\[A_\varrho^{\sigma-1}F_{\varrho+\sigma-1}=(-1)^{\frac{1}{2}\sigma(\sigma-1)}A_{\varrho,\varrho+\sigma}F_\varrho\text{\Sic{f389}}\]
oder nach \Go{de-q-F43-8-14}{(14.)} \Go{de-F43-s8}{§. 8}
\[A_{\varrho,\varrho+\sigma}F_{\varrho+\sigma-1}=A_{\varrho+\sigma}F_\varrho. \tag{10.}\]
Sind \(A_\varrho\) und \(A_{\varrho+\sigma}\) von Null verschieden, so ist demnach \(F_\varrho\) eine ganze Function vom Grade \(n-\varrho-\sigma\), in welcher der Coefficient von \(x^{n-\varrho-\sigma}\) gleich \(A_{\varrho,\varrho+\sigma}\) ist. Ist \(A_\varrho\) von Null verschieden, so verschwindet weder \(F_{\varrho-1}\) noch \(F_\varrho\) identisch, ausser wenn \(\varrho\) gleich dem Range \(r\) der Form \Go{de-q-F43-12-1}{(1.)} \Go{de-F43-s12}{§. 12} ist. Die Function \(F_r\) verschwindet identisch, weil ihre Coefficienten Determinanten \((r+1)\)\textsuperscript{ten} Grades des Systems \(a_{\alpha\beta}\) sind.

Ersetzt man in der Gleichung \Go{de-q-F43-12-13}{(13.)} \Go{de-F43-s12}{§. 12} \(\alpha\) durch \(\varrho+\lambda-1\), multiplicirt sie mit \(x^{n-\beta-1}\) und summirt dann nach \(\beta\) von \(-1\) bis \(n-1\), so erhält man
\[G_\lambda-xG_{\lambda-1}=\begin{vmatrix} a_{00} & \ldots & a_{0,\varrho-2} & a_{0,\varrho+\lambda-1} & x_0 \\ \dots & \dots & \dots & \dots & \dots \\ a_{\varrho0} & \ldots & a_{\varrho,\varrho-2} & a_{\varrho,\varrho+\lambda-1} & x_\varrho \end{vmatrix}. \tag{11.}\]

Wendet man ferner auf das System
\[\begin{array}{ccccccc} a_{00} & \ldots & a_{0,\varrho-2} & a_{0,\varrho-1} & a_{0,\varrho+\lambda-1} & x_0 & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho-1,0} & & a_{\varrho-1,\varrho-2} & a_{\varrho-1,\varrho-1} & a_{\varrho-1,\varrho+\lambda-1} & x_{\varrho-1} & 0 \\ a_{\varrho0} & & a_{\varrho,\varrho-2} & a_{\varrho,\varrho-1} & a_{\varrho,\varrho+\lambda-1} & x_\varrho & 1 \end{array}\] \NFolio{F43}{429}von \(\varrho+1\) Zeilen und \(\varrho+3\) Spalten die Relation \Go{de-q-F43-10-2}{(2.)} \Go{de-F43-s10}{§. 10} an, so ergiebt sich
\[A_\varrho (G_\lambda - x G_{\lambda-1}) = C_\lambda F_\varrho - B_{0,\lambda-1} F_{\varrho-1}, \tag{12.}\]
wo
\[C_\lambda = \begin{vmatrix} a_{00} & \ldots & a_{0,\varrho-2} & a_{0,\varrho+\lambda-1} \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1,0} & \ldots & a_{\varrho-1,\varrho-2} & a_{\varrho-1,\varrho+\lambda-1} \end{vmatrix} \tag{13.}\]
ist. Aus diesen Relationen folgt, wie in \Go{de-F43-s10}{§. 10}.
\[A_\varrho^2 F_{\varrho+\sigma} = Q_{\varrho+\sigma,\varrho} F_\varrho - A_{\varrho,\varrho+\sigma} A_{\varrho+\sigma} F_{\varrho-1}. \tag{14.}\]
Wenn man also die Function \(F_{\varrho-1}\) vom Grade \(n-\varrho\) durch die Function \(F_\varrho\) vom Grade \(n-\varrho-\sigma\) dividirt, so ist der Rest gleich \(F_{\varrho+\sigma}\) und der Quotient die Function \(Q_{\varrho+\sigma,\varrho}\) vom Grade \(\sigma\), die sich, wie in \Go{de-F43-s10}{§. 10} \Go{de-q-F43-10-9}{(9.)} und \Go{de-q-F43-10-10}{(10.)} als Determinante darstellen lässt.

Die obige Deduction lässt sich mit geringer Modification auch auf den Fall \(\varrho = 0\) anwenden. Ist \(\alpha\) der kleinste Werth \(> 0\), für den \(A_\alpha\) von Null verschieden ist, so verschwinden \(a_{00},\penalty300  \ldots a_{0,\alpha-2}\), während
\[a_{0,\alpha-1} = a_{1,\alpha-2} = \ldots = a_{\alpha-1,0} = A_{0\alpha}\]
von Null verschieden ist, und die Grössen
\[a_{\varkappa\lambda} \qquad (\varkappa, \lambda = 0, 1, \ldots \alpha-1)\]
bilden ein recurrirendes System, dessen Determinante
\[A_\alpha = (-1)^{\frac{1}{2}\alpha(\alpha-1)} A_{0\alpha}^\alpha \tag{15.}\]
ist. Daher verschwinden \(F_1, \ldots F_{\alpha-2}\), während
\[A_{0\alpha} F_{\alpha-1} = A_\alpha F_0 \tag{16.}\]
ist. Endlich ist
\[F_\alpha = \begin{vmatrix} a_{00} & \ldots & a_{0,\alpha-1} & x_0 \\ a_{10} - x a_{00} & \ldots & a_{1,\alpha-1} - x a_{0,\alpha-1} & x_1 - x x_0 \\ \dots & \dots & \dots & \dots \\ a_{\alpha 0} - x a_{\alpha-1,0} & \ldots & a_{\alpha,\alpha-1} - x a_{\alpha-1,\alpha-1} & x_\alpha - x x_{\alpha-1} \end{vmatrix}.\]

Multiplicirt man die Gleichung \Go{de-q-F43-13-3}{(3.)} mit \(x - u\), so erhält man durch Vergleichung der Coefficienten von \(u^{n-\alpha}\)
\[x_\alpha - x x_{\alpha-1} = p_\alpha G - q_\alpha F \tag{17.}\]
und folglich nach \Go{de-q-F43-12-5}{(5.)} \Go{de-F43-s12}{§. 12} und \Go{de-q-F43-13-6}{(6.)}
\[p_0 (x_\alpha - x x_{\alpha-1}) = p_\alpha F_0 - a_{\alpha-1,0} F.\]
Demnach ergiebt sich\FA{q-F43-13-18}
\[F_\alpha = Q_{\alpha 0} F_0 - A_\alpha A_{0\alpha} F_{-1}, \tag{18.}\] \NFolio{F43}{430}wo
\[p_0 Q_{\alpha 0} = \begin{vmatrix} a_{00} & \ldots & a_{0,\alpha-1} & p_0 \\ a_{10} & \ldots & a_{1,\alpha-1} & p_1 + p_0 x \\ \dots & \dots & \dots & \dots \\ a_{\alpha 0} & \ldots & a_{\alpha,\alpha-1} & p_\alpha + p_{\alpha-1} x + \ldots + p_0 x^\alpha \end{vmatrix} \tag{19.}\]
ist.

Sind in der Reihe der Determinanten \(A_\varrho\)\FA{q-F43-13-20}
\[A_0 \quad A_\alpha \quad A_\beta \quad \ldots A_\varkappa \quad A_\lambda \quad A_\mu \quad \ldots A_\sigma \quad A_\tau \quad A_r \qquad (0 < \alpha < \beta \ldots < \tau < r) \tag{20.}\]
von Null verschieden, so ist\FA{q-F43-13-21}
\[A_\lambda^2 F_\mu - Q_{\mu\lambda} F_\lambda + \frac{A_\lambda A_\mu A_{\lambda\mu}}{A_{\varkappa\lambda}} F_\varkappa = 0, \tag{21.}\]
und wenn man \(\varkappa,\penalty300  \lambda,\penalty300  \mu\) durch \(\sigma,\penalty300  \tau,\penalty300  r\) ersetzt,\FA{q-F43-13-22}
\[Q_{r,\tau} F_\tau = \frac{A_\tau A_r A_{\tau r}}{A_{\sigma\tau}} F_\sigma. \tag{22.}\]

Aus den Gleichungen \Go{de-q-F43-13-18}{(18.)}, \Go{de-q-F43-13-21}{(21.)} und \Go{de-q-F43-13-22}{(22.)} folgt, dass die Function \(F_\tau\) oder \(F_{r-1}\) vom Grade \(n - r\) der grösste gemeinsame Divisor von \(F_{-1}\) und \(F_0\) oder nach \Go{de-q-F43-13-6}{(6.)} von \(F\) und \(G\) ist. Dividirt man jede der Functionen\FA{q-F43-13-23}
\[F_{-1} \quad F_0 \quad F_\alpha \quad F_\beta \quad \ldots F_\varkappa \quad F_\lambda \quad F_\mu \quad \ldots F_\sigma \quad F_\tau \tag{23.}\]
durch \(F_\tau\), so werden je zwei auf einander folgende theilerfremd und die letzte eine Constante.

Nun seien \(x\) und \(x'\) zwei bestimmte Werthe, für die \(F\), also auch \(F_\tau\), von Null verschieden ist. Ist dann \(s\) die Signatur der Form \Go{de-q-F43-13-1}{(1.)} für den Werth \(x\) und \(s'\) für \(x'\), so ergiebt sich, wie in \Go{de-F43-s9}{§. 9} und §. \Go{de-F43-s10}{10}, die Relation
\[\Delta s = \Delta \sum_0^{n-1} \operatorname{sign}(F_{\lambda-1} F_\lambda) = \Delta \sum \operatorname{sign}(A_\lambda A_{\varkappa\lambda} F_\varkappa F_\lambda). \tag{24.}\]

Die erste Summe kann über alle Werthe von \(\lambda\) von \(0\) bis \(n - 1\) erstreckt werden oder auch nur über die Werthe \(0,\penalty300  \alpha,\penalty300  \ldots \sigma,\penalty300  \tau\).

Mit Hülfe der Gleichung
\[A_\lambda^2 F_{\mu-1} F_\mu - Q_{\mu\lambda} F_\lambda F_{\mu-1} + A_\mu^2 F_{\lambda-1} F_\lambda\text{\Sic{f390}} \tag{25.}\]
kann man nun, wie in \Go{de-F43-s10}{§. 10}, den Werth des Ausdrucks
\[\Delta s = \Delta \sum \operatorname{sign}\left(\frac{F_{\lambda-1}}{F_\tau} \frac{F_\varkappa}{F_\tau}\right)\text{\Sic{f391}}\]
berechnen. Man lege einer reellen Wurzel der Gleichung \(\frac{F_{-1}}{F_\tau} = 0\) die Charakteristik \(\chi = +1, -1\) oder \(0\) bei, je nachdem, wenn die Variable \NFolio{F43}{431}\(x\) wachsend durch sie hindurch geht, \(\frac{F_{-1}}{F_\tau} : \frac{F_0}{F_\tau}\) vom negativen zum positiven übergeht, oder vom positiven zum negativen, oder das Vorzeichen nicht wechselt, und bezeichne die Summe der Charakteristiken der zwischen \(x\) und \(x'\) \((> x)\) liegenden Wurzeln mit
\[\sum_x^{x'} \chi\left(\frac{F_{-1}}{F_\tau}, \frac{F_{-1}}{F_0}\right) = \frac{1}{2} \Delta s.\]
Jene drei Fälle treten für die Wurzel \(a\) ein, je nachdem die Entwicklung von
\[\frac{F_{-1}}{F_0} = \frac{F}{p_0 (p_0 G - q_0 F)}\]
nach Potenzen von \(x - a\) mit einer ungeraden Potenz von \(x - a\) anfängt, die einen positiven Coefficienten hat, oder mit einer solchen, die einen negativen Coefficienten hat, oder mit einer geraden Potenz. Da \(\frac{F_{-1}}{F_\tau}\) und \(\frac{F_0}{F_\tau}\) theilerfremd sind, so sind die Wurzeln der Gleichung \(\frac{F_{-1}}{F_\tau} = 0\) identisch mit denen von \(\frac{F_{-1}}{F_0} = 0\) oder von \(\frac{F}{G} = 0\). Aus diesen Bemerkungen ergiebt sich die Gleichung
\[\frac{1}{2} \Delta s = \sum_x^{x'} \chi\left(\frac{F}{G}, \frac{F}{G}\right). \tag{26.}\]
Die Berechnung der Summe
\[\sum \operatorname{sign}(A_\lambda A_{\varkappa\lambda} F_\varkappa F_\lambda)\]
lässt sich noch mittelst der Formeln \Go{de-q-F43-8-19}{(19.)} \Go{de-F43-s8}{§. 8} etwas vereinfachen.

Sind unter den Differenzen der Indices \(\varkappa \, \lambda \, \mu \ldots \xi \, \eta\) der Reihe \Go{de-q-F43-13-20}{(20.)} \(\eta - \xi, \ldots \mu - \lambda\) gerade und \(\lambda - \varkappa\) ungerade, so folgt aus jenen Formeln
\[\operatorname{sign}(A_\eta) = (-1)^{\frac{1}{2}(\eta-\varkappa-1)} \operatorname{sign}(A_{\varkappa\lambda}). \tag{27.}\]

Um also \(\Delta s\) zu berechnen, hat man nur die Vorzeichen der Werthe zu bestimmen, welche die Functionen \Go{de-q-F43-13-23}{(23.)} für die beiden Werthe \(x\) und \(x'\) annehmen, und ausserdem noch, wenn \(\lambda - \varkappa\) gerade oder wenn gleichzeitig \(\lambda - \varkappa\) ungerade und \(\mu - \lambda\) gerade ist, das Vorzeichen des Coefficienten \(A_{\varkappa\lambda}\) der höchsten Potenz \(x^{n-\lambda}\) in der Function \(F_\varkappa\).

\selectlanguage{german}\frenchspacing
\UnitStart{F45}{1}{1895a. Endliche Gruppen}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1895, pp.~163–194}
\NFolio{F45}{163}\ChapTitle{Über endliche Gruppen.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
In der Theorie der endlichen Gruppen betrachtet man ein System von Elementen, von denen je zwei, \(A\) und \(B\), ein drittes \(AB\) erzeugen. Über die Operation, durch welche \(AB\) aus \(A\) und \(B\) hervorgeht, wird nur vorausgesetzt, dass sie folgenden Bedingungen genügt (vergl. meine Arbeit \emph{\Go{de-F33}{Neuer Beweis des \textsc{Sylow}'schen Satzes}}, \textsc{Crelle}'s Journal Bd. 100.) Sie soll sein

1. \Sperr{eindeutig}. Ist \(A = A'\) und \(B = B'\), so ist \(AB = A'B'\).

2. \Sperr{eindeutig umkehrbar}. Ist \(AB = A'B'\), so ist jede der beiden Gleichungen \(A = A'\), \(B = B'\) eine Folge der anderen.

3. \Sperr{associativ}, aber nicht nothwendig \Sperr{commutativ}. Es ist also \((AB)C = A(BC)\), aber im Allgemeinen nicht \(AB = BA\).

4. \Sperr{begrenzt} in ihrer Wirkung, so dass aus einer endlichen Anzahl der gegebenen Elemente durch beliebig oft wiederholte Anwendung der Operation nur eine endliche Anzahl von Elementen erzeugt wird.

Aus diesen Voraussetzungen folgt, dass es unter den betrachteten Elementen eins und nur eins giebt, das \Sperr{Hauptelement}, das der Bedingung \(E^2 = E\) genügt, und dass zu jedem Elemente \(A\) ein und nur ein \Sperr{reciprokes} \(A^{-1}\) existirt, das die Gleichungen \(AA^{-1} = A^{-1}A = E\) befriedigt.

Ich werde nach dem Vorgange von \textsc{Dedekind} durch die Gleichung
\[\mathfrak{A} = A + B + C + \cdots\]
ausdrücken, dass die Elemente \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) zu einem \Sperr{Complexe} \(\mathfrak{A}\) zusammengefasst werden, und durch die Gleichung
\[\mathfrak{H} = \mathfrak{A} + \mathfrak{B} + \mathfrak{C} + \cdots,\]
dass die Complexe \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots\) zu einem weiteren Complexe \(\mathfrak{H}\) vereinigt werden. Damit ein Complex völlig bestimmt sei, muss von jedem seiner Elemente bekannt sein, wie oft es darin vorkommt. In der Regel aber sieht man bei der Betrachtung der Complexe von der Vielfachheit der Elemente ab. Unter der \Sperr{Ordnung} eines Complexes versteht man daher die Anzahl der \Sperr{verschiedenen} Elemente, die in \NFolio{F45}{164}dem Complex enthalten sind. Ich betrachte hier nur \Sperr{endliche Complexe}, d. h. solche von endlicher Ordnung. Ein Complex \(\mathfrak{B}\) heisst durch einen anderen \(\mathfrak{A}\) theilbar oder \(\mathfrak{A}\) in \(\mathfrak{B}\) enthalten, wenn jedes Element von \(\mathfrak{A}\) auch in \(\mathfrak{B}\) vorkommt, während nicht ausgeschlossen ist, dass ein bestimmtes Element in \(\mathfrak{A}\) öfter als in \(\mathfrak{B}\) enthalten ist. Die Ordnung von \(\mathfrak{A}\) ist nicht grösser als die von \(\mathfrak{B}\). Zwei Complexe heissen gleich, wenn jeder durch den anderen theilbar ist.

Durchläuft \(A\) alle Elemente des Complexes \(\mathfrak{A}\) und \(B\) die von \(\mathfrak{B}\), so durchläuft \(AB\) einen Complex, den ich mit \(\mathfrak{A}\mathfrak{B}\) bezeichne. Besteht \(\mathfrak{B}\) nur aus einem Elemente \(B\), so bezeichne ich \(\mathfrak{A}\mathfrak{B}\) auch durch \(\mathfrak{A}B\). Ist
\[\mathfrak{A} = A_1 + A_2 + \cdots + A_r, \qquad \mathfrak{B} = B_1 + B_2 + \cdots + B_s,\]
so ist
\[\mathfrak{A}\mathfrak{B} = A_1\mathfrak{B} + A_2\mathfrak{B} + \cdots + A_r\mathfrak{B} = \mathfrak{A}B_1 + \mathfrak{A}B_2 + \cdots + \mathfrak{A}B_s.\]
Aus dem associativen Gesetze für die Elemente ergiebt sich das entsprechende für die Complexe
\[(\mathfrak{A}\mathfrak{B})\mathfrak{C} = \mathfrak{A}(\mathfrak{B}\mathfrak{C})\]
und damit die Möglichkeit Potenzen zu bilden. Die Operation, durch die \(\mathfrak{A}\mathfrak{B}\) aus \(\mathfrak{A}\) und \(\mathfrak{B}\) hervorgeht, ist eindeutig, aber nicht eindeutig umkehrbar, genügt also den Bedingungen 1., 3. und 4., aber nicht der Bedingung 2. Nur wenn \(\mathfrak{C}\) aus einem Elemente \(C\) besteht, folgt aus \(\mathfrak{A}C = \mathfrak{B}C\) durch Multiplication mit \(C^{-1}\), dass \(\mathfrak{A} = \mathfrak{B}\) ist. Aus einer endlichen Anzahl von Elementen kann man, wenn man von der Vielfachheit absieht, auch nur eine endliche Anzahl von Complexen bilden.

\Head{\SecMark{F45-s1}{§ 1}§. 1.}
Ein Complex \(\mathfrak{G}\) heisst eine \Sperr{Gruppe}, wenn \(\mathfrak{G}\) durch \(\mathfrak{G}^2\) theilbar ist. Gehört das Element \(G\) der Gruppe \(\mathfrak{G}\) an, so ist\FA{q-F45-1-1}
\[\mathfrak{G}G = \mathfrak{G}, \qquad G\mathfrak{G} = \mathfrak{G}, \tag{1.}\]
und folglich ist \(\mathfrak{G}^2 = \mathfrak{G}\). Das Hauptelement \(E\) bildet für sich allein eine Gruppe \(\mathfrak{E}\), die \Sperr{Hauptgruppe}. Jede Gruppe enthält das Hauptelement und ferner zu jedem Elemente \(A\) auch das reciproke \(A^{-1}\). Besteht daher umgekehrt eine der beiden Gleichungen \Go{de-q-F45-1-1}{(1.)}, so gehört das Element \(G\) der Gruppe \(\mathfrak{G}\) an.

Nach der Bedingung 4. bilden die Potenzen eines beliebigen endlichen Complexes \(\mathfrak{A}\) eine Reihe \(\mathfrak{A},\penalty300  \mathfrak{A}^2,\penalty300  \mathfrak{A}^3,\penalty300  \cdots\), deren Glieder sich periodisch wiederholen, von einem bestimmten Gliede an, das aber nicht das erste zu sein braucht. Ist \(\mathfrak{A}^{r+s}\) der erste dieser Complexe, der einem früheren \(\mathfrak{A}^r\) gleich ist, so sind unter allen Potenzen von \(\mathfrak{A}\) nur \NFolio{F45}{165}die ersten \(r+s-1\) verschieden, und es ist \(\mathfrak{A}^{\varrho} = \mathfrak{A}^{\sigma}\), wenn \(\sigma - \varrho\) durch \(s\) theilbar ist und \(\varrho\) und \(\sigma \geq r\) sind. Ist \(t\) durch \(s\) theilbar und \(r \leq t < r+s\), so ist \((\mathfrak{A}^t)^2 = \mathfrak{A}^t\), also ist \(\mathfrak{A}^t = \mathfrak{A}^{s+t} = \mathfrak{A}^{2s+t} = \cdots\) eine Gruppe, und dies ist die einzige Gruppe, die eine Potenz von \(\mathfrak{A}\) ist. Die Potenz von \(E + \mathfrak{A}\), die eine Gruppe ist, ist die Gruppe kleinster Ordnung, die durch den Complex \(\mathfrak{A}\) theilbar ist, und wird die von den Elementen des Complexes \(\mathfrak{A}\) oder von dem Complexe \(\mathfrak{A}\) selbst erzeugte Gruppe genannt.

Ist \(\mathfrak{G}\) eine Gruppe, und sind \(R\) und \(S\) irgend zwei Elemente, so haben die beiden Complexe \(\mathfrak{G}R\) und \(\mathfrak{G}S\) entweder kein Element gemeinsam oder alle, da der Complex \(\mathfrak{G}R\) nach \Go{de-q-F45-1-1}{(1.)} ungeändert bleibt, wenn man \(R\) durch irgend ein anderes seiner Elemente \(GR\) ersetzt. Im letzteren Falle ist \(RS^{-1}\) in \(\mathfrak{G}\) enthalten, und \(R\) und \(S\) heissen \Sperr{aequivalent} \(\pmod{\mathfrak{G}}\). Ist die Gruppe \(\mathfrak{G}\) in der Gruppe \(\mathfrak{H}\) enthalten, so besteht \(\mathfrak{H}\) aus einer Anzahl verschiedener Complexe
\[\mathfrak{H} = \mathfrak{G}H_1 + \mathfrak{G}H_2 + \cdots + \mathfrak{G}H_n,\]
von denen nicht zwei ein Element gemeinsam haben. Sind \(g\) und \(h\) die Ordnungen von \(\mathfrak{G}\) und \(\mathfrak{H}\), so ist \(h = gn\) (Satz von \textsc{Lagrange}). Bezeichnet man den Complex \(H_1 + H_2 + \cdots H_n\)\Sic{f392} mit \(\mathfrak{H}_0\), so ist \(\mathfrak{H} = \mathfrak{G}\mathfrak{H}_0\). Die Elemente \(H_1,\penalty300  H_2,\penalty300  \cdots H_n\) des Complexes \(\mathfrak{H}_0\) bilden \Sperr{nach dem Modul} \(\mathfrak{G}\) ein vollständiges System nicht aequivalenter Elemente oder kürzer ein \Sperr{vollständiges Restsystem} von \(\mathfrak{H}\). Jedes einzelne, wie \(H_1\), kann durch jedes andere Element des Complexes \(\mathfrak{G}H_1\) ersetzt werden.

Ist \(\mathfrak{G} = G_1 + G_2 + \cdots + G_r\) eine Gruppe der Ordnung \(r\), so ist \(\mathfrak{G}\mathfrak{G} = \mathfrak{G}G_1 + \mathfrak{G}G_2 + \cdots + \mathfrak{G}G_r\). Da jeder dieser \(r\) Complexe gleich \(\mathfrak{G}\) ist, so sind von den \(r^2\) Elementen des Complexes \(\mathfrak{G}^2\) je \(r\) einander gleich. Sind \(\mathfrak{A}\) und \(\mathfrak{B}\) zwei Gruppen, so bilden alle Elemente, die \(\mathfrak{A}\) und \(\mathfrak{B}\) gemeinsam haben, eine Gruppe \(\mathfrak{D}\), die der grösste gemeinsame Divisor von \(\mathfrak{A}\) und \(\mathfrak{B}\) genannt wird. Seien \(d\), \(a = rd\), \(b = sd\) die Ordnungen von \(\mathfrak{D}\), \(\mathfrak{A}\) und \(\mathfrak{B}\), sei
\[\begin{aligned} \mathfrak{A} &= A_1\mathfrak{D} + \cdots + A_r\mathfrak{D} = \mathfrak{A}_0\mathfrak{D}, & \qquad \mathfrak{B} &= \mathfrak{D}B_1 + \cdots + \mathfrak{D}B_s = \mathfrak{D}\mathfrak{B}_0, \\ \mathfrak{A}_0 &= A_1 + \cdots + A_r, & \qquad \mathfrak{B}_0 &= B_1 + \cdots + B_s. \end{aligned}\]
Dann ist \(\mathfrak{A}\mathfrak{B} = \mathfrak{A}_0\mathfrak{D}\mathfrak{D}\mathfrak{B}_0\). Da der Complex \(\mathfrak{D}\mathfrak{D}\) jedes Element von \(\mathfrak{D}\) genau \(d\)mal enthält, so enthält \(\mathfrak{A}\mathfrak{B}\) jedes Element von
\[\mathfrak{A}_0\mathfrak{D}\mathfrak{B}_0 = \mathfrak{A}\mathfrak{B}_0 = \mathfrak{A}_0\mathfrak{B}\]
\(d\)mal. Die \(\frac{ab}{d}\) Elemente von \(\mathfrak{A}\mathfrak{B}_0\) sind unter einander verschieden. Denn sind \(A\) und \(A'\) zwei (gleiche oder verschiedene) Elemente von \(\mathfrak{A}\) und \(B\) und \(B'\) zwei Elemente von \(\mathfrak{B}_0\), und ist \(AB = A'B'\), so gehört \(B'B^{-1} = A'^{-1}A\) sowohl der Gruppe \(\mathfrak{A}\) als auch der Gruppe \(\mathfrak{B}\) an, \NFolio{F45}{166}ist also ein Element \(D\) von \(\mathfrak{D}\). Ist aber \(B' = DB\), so ist \(\mathfrak{D}B' = \mathfrak{D}B\), also \(B' = B\). Denn zwei verschiedene Elemente von \(\mathfrak{B}_0\) sind \(\pmod{\mathfrak{D}}\) verschieden. Mithin ist auch \(A' = A\).

Die von dem Complexe \(\mathfrak{A} + \mathfrak{B}\) (oder auch \(\mathfrak{A}\mathfrak{B}\)) erzeugte Gruppe \(\mathfrak{C}\) heisst das kleinste gemeinschaftliche Vielfache der beiden Gruppen \(\mathfrak{A}\) und \(\mathfrak{B}\). Die Gruppe \(\mathfrak{C}\) muss die \(\frac{ab}{d}\) verschiedenen Elemente des Complexes \(\mathfrak{A}\mathfrak{B}\) sämmtlich enthalten. Daher ist ihre Ordnung \(c \geq \frac{ab}{d}\), oder es ist
\[cd \geq ab. \tag{2.}\]
Damit \(cd = ab\) sei, ist nothwendig und hinreichend, dass \(\mathfrak{C} = \mathfrak{A}\mathfrak{B}\) ist, dass also der Complex \(\mathfrak{A}\mathfrak{B}\) eine Gruppe ist. Diese Gruppe enthält auch alle Elemente des Complexes \(\mathfrak{B}\mathfrak{A}\), und da dessen Ordnung \(\frac{ba}{d}\) ist, so ist \(\mathfrak{B}\mathfrak{A} = \mathfrak{A}\mathfrak{B}\), oder die beiden Complexe sind mit einander \Sperr{vertauschbar}. Ist umgekehrt \(\mathfrak{A}\mathfrak{B} = \mathfrak{B}\mathfrak{A}\), so ist
\[(\mathfrak{A}\mathfrak{B})^2 = \mathfrak{A}(\mathfrak{B}\mathfrak{A})\mathfrak{B} = \mathfrak{A}(\mathfrak{A}\mathfrak{B})\mathfrak{B} = \mathfrak{A}^2\mathfrak{B}^2 = \mathfrak{A}\mathfrak{B},\]
also ist \(\mathfrak{A}\mathfrak{B}\) eine Gruppe, und folglich ist \(\mathfrak{A}\mathfrak{B} = \mathfrak{C}\). Es ergiebt sich so der Satz:

I. \emph{Sind \(a\) und \(b\) die Ordnungen der beiden Gruppen \(\mathfrak{A}\) und \(\mathfrak{B}\), und ist \(d\) die Ordnung ihres grössten gemeinsamen Divisors \(\mathfrak{D}\), so enthält der Complex \(\mathfrak{A}\mathfrak{B}\) genau \(\frac{ab}{d}\) verschiedene Elemente und jedes Element \(d\) mal. Der Complex \(\mathfrak{A}\mathfrak{B}\) ist stets und nur dann eine Gruppe, wenn \(\mathfrak{A}\) und \(\mathfrak{B}\) vertauschbar sind. Ist \(c\) die Ordnung des kleinsten gemeinschaftlichen Vielfachen \(\mathfrak{C}\) der Gruppen \(\mathfrak{A}\) und \(\mathfrak{B}\), so ist \(cd \geq ab\), und es ist stets und nur dann \(cd = ab\), also \(\mathfrak{C} = \mathfrak{A}\mathfrak{B}\), wenn \(\mathfrak{A}\) und \(\mathfrak{B}\) vertauschbar sind.}

Im letzteren Falle ist \(\mathfrak{C} = \mathfrak{A}\mathfrak{B}_0 = \mathfrak{A}_0\mathfrak{B}\). Die Elemente \(B_1,\penalty300  B_2,\penalty300  \cdots B_s\), die ein vollständiges Restsystem von \(\mathfrak{B}\) nach dem Modul \(\mathfrak{D}\) bilden, bilden zugleich ein vollständiges Restsystem von \(\mathfrak{C}\) nach dem Modul \(\mathfrak{A}\). Zunächst sind sie \(\pmod{\mathfrak{A}}\) verschieden. Denn wäre \(B_1B_2^{-1}\) in \(\mathfrak{A}\) enthalten, so wäre dies Element, da es zugleich der Gruppe \(\mathfrak{B}\) angehört, in \(\mathfrak{D}\) enthalten. Wenn man ferner die Gleichung\FA{q-F45-1-3}
\[\mathfrak{B} = \mathfrak{D}B_1 + \mathfrak{D}B_2 + \cdots + \mathfrak{D}B_s \tag{3.}\]
links mit \(\mathfrak{A}\) multiplicirt, so erhält man
\[\mathfrak{C} = \mathfrak{A}B_1 + \mathfrak{A}B_2 + \cdots + \mathfrak{A}B_s. \tag{4.}\]

Ist \(\mathfrak{G}\) eine Gruppe und \(R\) irgend ein Element, so ist auch \(R^{-1}\mathfrak{G}R\) eine Gruppe. Sie heisst der Gruppe \(\mathfrak{G}\) \Sperr{ähnlich} oder mit \(\mathfrak{G}\) \Sperr{conjugirt}. Sind \(\mathfrak{A}\) und \(\mathfrak{B}\) zwei Gruppen von den Ordnungen \(a\) und \(b\), so bleibt der Complex \(\mathfrak{A}R\mathfrak{B}\) ungeändert, wenn \(R\) durch irgend ein \NFolio{F45}{167}anderes seiner Elemente \(ARB\) ersetzt wird. Zwei Complexe \(\mathfrak{A}R\mathfrak{B}\) und \(\mathfrak{A}S\mathfrak{B}\) haben daher entweder kein Element gemeinsam oder alle. Im letzteren Falle heissen \(R\) und \(S\) nach dem Doppelmodul \((\mathfrak{A}, \mathfrak{B})\) aequivalent (vergl. meine Arbeit \emph{\Go{de-F34}{Über die Congruenz nach einem aus zwei endlichen Gruppen gebildeten Doppelmodul},} \textsc{Crelle}'s Journal Bd. 101, und \textsc{Dedekind}, \emph{Zur Theorie der Ideale,} Göttinger Nachrichten 1894). Um die Ordnung des Complexes \(\mathfrak{A}R\mathfrak{B}\) zu bestimmen, ordne ich jedem seiner Elemente \(X\) ein Element \(R^{-1}X\) des Complexes \((R^{-1}\mathfrak{A}R)\mathfrak{B}\) zu. Da \(R^{-1}\mathfrak{A}R\) eine Gruppe ist, so ist die Ordnung dieses Complexes \(\frac{ab}{d}\), wo \(d\) die Ordnung des grössten gemeinsamen Divisors der Gruppen \(R^{-1}\mathfrak{A}R\) und \(\mathfrak{B}\) ist. Da nun bei jener Zuordnung zwei gleichen Elementen \(X\) und \(Y\) zwei gleiche Elemente \(R^{-1}X\) und \(R^{-1}Y\) entsprechen, und zwei verschiedenen Elemente\Sic{f393} zwei verschiedene, so ergiebt sich der Satz:

II. \emph{Sind \(a\) und \(b\) die Ordnungen der beiden Gruppen \(\mathfrak{A}\) und \(\mathfrak{B}\), so enthält der Complex \(\mathfrak{A}R\mathfrak{B}\) genau \(\frac{ab}{d}\) verschiedene Elemente und jedes \(d\)mal, falls \(d\) die Ordnung des grössten gemeinsamen Divisors der beiden Gruppen \(R^{-1}\mathfrak{A}R\) und \(\mathfrak{B}\) (oder \(\mathfrak{A}\) und \(R\mathfrak{B}R^{-1}\)) ist.}

Sind \(\mathfrak{A}\) und \(\mathfrak{B}\) zwei Untergruppen einer Gruppe \(\mathfrak{H}\) der Ordnung \(h\), so zerfallen die Elemente von \(\mathfrak{H}\) nach dem Doppelmodul \((\mathfrak{A}, \mathfrak{B})\) in Complexe
\[\mathfrak{H} = \mathfrak{A}H_1\mathfrak{B} + \mathfrak{A}H_2\mathfrak{B} + \cdots + \mathfrak{A}H_m\mathfrak{B},\]
von denen nicht zwei ein Element gemeinsam haben. Dann bilden \(H_1,\penalty300  H_2,\penalty300  \cdots H_m\) ein vollständiges System nicht aequivalenter Elemente oder ein \Sperr{vollständiges Restsystem der Gruppe \(\mathfrak{H}\) nach dem Doppelmodul} \((\mathfrak{A}, \mathfrak{B})\). Ist \(d_\mu\) die Ordnung des grössten gemeinsamen Divisors der beiden Gruppen \(H_\mu^{-1}\mathfrak{A}H_\mu\) und \(\mathfrak{B}\), so besteht der Complex \(\mathfrak{A}H_\mu\mathfrak{B}\) aus \(\frac{ab}{d_\mu}\) verschiedenen Elementen, und folglich ist
\[\frac{h}{ab} = \frac{1}{d_1} + \frac{1}{d_2} + \cdots + \frac{1}{d_m}. \tag{5.}\]
Wir brauchen diese Formel namentlich für den Fall, wo \(\mathfrak{B}\) aus allen Elementen von \(\mathfrak{H}\) besteht, die mit \(\mathfrak{A}\) vertauschbar sind. Da \(\mathfrak{B}\) eine durch \(\mathfrak{A}\) theilbare Gruppe ist, so ist, wenn \(H_1\) dem Hauptelemente aequivalent ist, der Complex \(\mathfrak{A}H_1\mathfrak{B} = \mathfrak{A}\mathfrak{B} = \mathfrak{B}\), besteht also aus allen Elementen von \(\mathfrak{H}\), die mit \(\mathfrak{A}\) vertauschbar sind. Folglich enthält keiner der anderen Complexe ein solches Element. Wenn also \(\mu > 1\) ist, so ist \(H_\mu^{-1}\mathfrak{A}H_\mu\) von \(\mathfrak{A}\) verschieden.

Ist die Gruppe \(\mathfrak{H}\) durch die Gruppe \(\mathfrak{G}\) theilbar, und ist \(\mathfrak{G}\) mit jedem Elemente \(H\) von \(\mathfrak{H}\) vertauschbar,
\[\mathfrak{G}H = H\mathfrak{G}, \qquad H^{-1}\mathfrak{G}H = \mathfrak{G},\] \NFolio{F45}{168}so heisst \(\mathfrak{G}\) eine \Sperr{invariante} Untergruppe von \(\mathfrak{H}\). Seien \(g\) und \(h = gn\) die Ordnungen von \(\mathfrak{G}\) und \(\mathfrak{H}\), und sei
\[\mathfrak{H} = \mathfrak{G}H_1 + \mathfrak{G}H_2 + \cdots + \mathfrak{G}H_n.\]
Ist dann \(A\) irgend ein Element von \(\mathfrak{H}\), so ist der Complex \(\mathfrak{G}A\) einem und nur einem dieser \(n\) verschiedenen Complexe \(\mathfrak{G}H_\nu = \mathfrak{G}_\nu\) gleich. Sind \(\mathfrak{G}A\) und \(\mathfrak{G}B\) zwei (verschiedene oder gleiche) dieser \(n\) Complexe, so ist \((\mathfrak{G}A)(\mathfrak{G}B) = \mathfrak{G}(A\mathfrak{G})B = \mathfrak{G}(\mathfrak{G}A)B = \mathfrak{G}AB\), also wieder einer jener \(n\) Complexe. Der Complex, welcher das Hauptelement enthält, ist gleich \(\mathfrak{G}\). Zu jedem Complexe \(\mathfrak{G}A\) gehört ein anderer \(\mathfrak{G}A^{-1}\), der die Bedingung \((\mathfrak{G}A)(\mathfrak{G}A^{-1}) = \mathfrak{G}\) erfüllt, und der erhalten werden kann, indem man jedes Element \(GA\) von \(\mathfrak{G}A\) durch das reciproke \(A^{-1}G^{-1} = G'A^{-1}\) ersetzt. Aus der Gleichung \((\mathfrak{G}A)(\mathfrak{G}C) = (\mathfrak{G}B)(\mathfrak{G}C)\) ergiebt sich durch Multiplication mit \(\mathfrak{G}C^{-1}\), dass \(\mathfrak{G}A = \mathfrak{G}B\) ist. Die Complexe \(\mathfrak{G}_1,\penalty300  \mathfrak{G}_2,\penalty300  \cdots \mathfrak{G}_n\), als neue complexe Elemente betrachtet, genügen daher nicht nur den Bedingungen 1., 3. und 4., sondern auch der Bedingung 2., und bilden folglich eine Gruppe der Ordnung \(n\). Diese bezeichnet man mit \(\frac{\mathfrak{H}}{\mathfrak{G}}\), nennt sie einen \Sperr{Factor} von \(\mathfrak{H}\), und man sagt, \(\mathfrak{H}\) sei aus den beiden Gruppen \(\frac{\mathfrak{H}}{\mathfrak{G}}\) und \(\mathfrak{G}\) zusammengesetzt, \(\mathfrak{H} = \frac{\mathfrak{H}}{\mathfrak{G}} \cdot \mathfrak{G}\) (C. \textsc{Jordan}, \emph{Sur la limite de transitivité des groupes non alternés.} Bull. de la Soc. Math. de France, tome I; \textsc{Hölder}, Math. Ann. Bd. 34, S. 35). Diese Art der Composition zweier Complexe ist nicht mit der oben definirten zu verwechseln, bei der Complexe mit gleichartigen Elementen multiplicirt wurden. Die beiden Gruppen \(\mathfrak{H}\) und \(\frac{\mathfrak{H}}{\mathfrak{G}}\) sind schon an sich gleich (meroedrisch isomorph), nur betrachtet man in der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\) als Elemente nicht die ursprünglichen \(n\)\Sic{f394} Elemente, sondern die \(n\) Complexe \(\mathfrak{G}_1,\penalty300  \mathfrak{G}_2,\penalty300  \cdots \mathfrak{G}_n\). Durch das Zeichen \(\frac{\mathfrak{H}}{\mathfrak{G}} \cdot \mathfrak{G}\) wird also nur ausgedrückt, dass jedes der \(n\) complexen Elemente von \(\frac{\mathfrak{H}}{\mathfrak{G}}\) wieder in die \(g\) ursprünglichen Elemente, aus denen es besteht, aufgelöst werden soll.

Der Begriff der Factorgruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\) macht den des meroedrischen oder eines noch allgemeineren (\textsc{Capelli}, \emph{Sopra l'isomorfismo dei gruppi di sostituzioni,} \textsc{Battaglini} G. XVI.) Isomorphismus überflüssig. Statt diese Begriffe einzuführen, hat man die Sätze aufzustellen:

III. \emph{Entspricht jedem Elemente \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) einer Gruppe \(\mathfrak{H}\) ein Element \(A',\penalty300  B',\penalty300  C',\penalty300  \cdots\) einer Gruppe \(\mathfrak{H}'\) so, dass stets \(A'B' = C'\) ist, wenn \(AB = C\) ist, so bilden die Elemente von \(\mathfrak{H}\), denen das Hauptelement von \(\mathfrak{H}'\) entspricht, eine Gruppe \(\mathfrak{G}\), die eine invariante Untergruppe von \(\mathfrak{H}\) ist, und die Gruppen \(\frac{\mathfrak{H}}{\mathfrak{G}}\) und \(\mathfrak{H}'\) sind isomorph.}

\NFolio{F45}{169}IV. \emph{Lassen sich die Elemente \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) einer Gruppe \(\mathfrak{H}\) in Complexe eintheilen, und die Elemente \(A',\penalty300  B',\penalty300  C',\penalty300  \cdots\) einer Gruppe \(\mathfrak{H}'\) in entsprechende Complexe, so dass stets \(AB\) und \(A'B'\) entsprechenden Complexen angehören, wenn dies mit \(A\) und \(A'\) und mit \(B\) und \(B'\) der Fall ist, so ist der Complex \(\mathfrak{G}\) von \(\mathfrak{H}\), der das Hauptelement enthält, eine invariante Untergruppe von \(\mathfrak{H}\), und dasselbe gilt von dem entsprechenden Complexe \(\mathfrak{G}'\) von \(\mathfrak{H}'\), die Gruppen \(\frac{\mathfrak{H}}{\mathfrak{G}}\) und \(\frac{\mathfrak{H}'}{\mathfrak{G}'}\) sind isomorph, und in ihnen reducirt sich jeder Complex auf ein Element.}

Seien \(\mathfrak{A}\) und \(\mathfrak{B}\) zwei Gruppen, \(\mathfrak{C}\) ihr kleinstes gemeinschaftliches Vielfache und \(\mathfrak{D}\) ihr grösster gemeinsamer Divisor. Ist \(\mathfrak{A}\) mit jedem Elemente \(B\) von \(\mathfrak{B}\) vertauschbar, so ist \(\mathfrak{C} = \mathfrak{A}\mathfrak{B}\), und weil \(\mathfrak{A}\) auch mit jedem Elemente von \(\mathfrak{A}\) vertauschbar ist, so ist \(\mathfrak{A}\) eine invariante Untergruppe von \(\mathfrak{C}\). Nun ist \(B^{-1}\mathfrak{D}\mathfrak{B}\)\Sic{f395} der grösste gemeinsame Divisor von \(B^{-1}\mathfrak{A}B = \mathfrak{A}\) und \(B^{-1}\mathfrak{B}B = \mathfrak{B}\), also gleich \(\mathfrak{D}\), und mithin ist \(\mathfrak{D}\) eine invariante Untergruppe von \(\mathfrak{B}\). Ist in der Gleichung \Go{de-q-F45-1-3}{(3.)} \(\mathfrak{D}B_1 \cdot \mathfrak{D}B_2 = \mathfrak{D}B_3\), so ist auch \(\mathfrak{A}B_1 \cdot \mathfrak{A}B_2 = \mathfrak{A}B_3\). Folglich sind die beiden Gruppen \(\frac{\mathfrak{C}}{\mathfrak{A}}\) und \(\frac{\mathfrak{B}}{\mathfrak{D}}\) holoedrisch isomorph (vergl. \textsc{Weber}, \emph{Elliptische Functionen,} §. 53, 4).

V. \emph{Ist die Gruppe \(\mathfrak{A}\) mit jedem Elemente der Gruppe \(\mathfrak{B}\) vertauschbar, und ist \(\mathfrak{C} = \mathfrak{A}\mathfrak{B}\) das kleinste gemeinschaftliche Vielfache von \(\mathfrak{A}\) und \(\mathfrak{B}\), so ist der grösste gemeinsame Divisor \(\mathfrak{D}\) von \(\mathfrak{A}\) und \(\mathfrak{B}\) eine invariante Untergruppe von \(\mathfrak{B}\), und die beiden Gruppen \(\frac{\mathfrak{C}}{\mathfrak{A}}\) und \(\frac{\mathfrak{B}}{\mathfrak{D}}\) sind holoedrisch isomorph.}

Auf diesen Satz gestützt, definire ich durch die Gleichung
\[\frac{\mathfrak{B}}{\mathfrak{A}} = \frac{\mathfrak{C}}{\mathfrak{A}} = \frac{\mathfrak{B}}{\mathfrak{D}} \tag{6.}\]
das Zeichen \(\frac{\mathfrak{B}}{\mathfrak{A}}\) auch für den Fall, wo die Gruppe \(\mathfrak{A}\), ohne nothwendig ein Theiler von \(\mathfrak{B}\) zu sein, mit jedem Elemente von \(\mathfrak{B}\) vertauschbar ist.

Der specielle Fall dieses Satzes, wo \(\mathfrak{A}\) und \(\mathfrak{B}\) beide invariante Untergruppen von \(\mathfrak{C}\) sind, bildet die Grundlage für den Beweis des Satzes: Wenn eine Gruppe zwei verschiedene Reihen der Zusammensetzung hat, so sind die aus der einen Reihe entspringenden Factorengruppen, abgesehen von der Aufeinanderfolge, den aus der anderen Reihe entspringenden holoedrisch isomorph (\textsc{Hölder}, a. a. O. S. 37). Beim Beweise benutzt \textsc{Hölder}, im Anschluss an C. \textsc{Jordan} und \textsc{Netto} an Stelle des obigen Satzes das Theorem:

VI. \emph{Ist jede der beiden theilerfremden Gruppen \(\mathfrak{A}\) und \(\mathfrak{B}\) mit jedem Elemente der andern vertauschbar, so ist jedes Element von \(\mathfrak{A}\) mit jedem von \(\mathfrak{B}\) vertauschbar.}

\NFolio{F45}{170}\Head{\SecMark{F45-s2}{§ 2}§. 2.}
Aus den in \Go{de-F45-s1}{§. 1} entwickelten allgemeinen Sätzen ergeben sich zahlreiche Folgerungen, von denen ich hier einige zusammenstelle.

I. \emph{Ist \(\mathfrak{A}\) eine invariante Untergruppe der Gruppe \(\mathfrak{H}\), sind \(a\) und \(h\) die Ordnungen von \(\mathfrak{A}\) und \(\mathfrak{H}\), und sind \(a\) und \(\frac{h}{a}\) theilerfremd, so ist jede Untergruppe von \(\mathfrak{H}\), deren Ordnung ein Theiler von \(a\) ist, ein Divisor von \(\mathfrak{A}\). Daher enthält \(\mathfrak{H}\) nur eine einzige Untergruppe der Ordnung \(a\), und diese besteht aus allen Elementen von \(\mathfrak{H}\), deren Ordnung in \(a\) aufgeht.}

Denn sei \(\mathfrak{B}\) eine Untergruppe von \(\mathfrak{H}\), deren Ordnung \(b\) in \(a\) aufgeht. Da \(\mathfrak{A}\) mit jedem Elemente von \(\mathfrak{H}\) vertauschbar ist, so sind die beiden Gruppen \(\mathfrak{A}\) und \(\mathfrak{B}\) vertauschbar. Sind also \(c\) und \(d\) die Ordnungen ihres kleinsten gemeinschaftlichen Vielfachen \(\mathfrak{C}\) und ihres grössten gemeinsamen Divisors \(\mathfrak{D}\), so ist \(cd = ab\). Da \(\mathfrak{H}\) durch \(\mathfrak{C}\) theilbar ist, so ist \(\frac{h}{a}\) durch \(\frac{c}{a}\) theilbar. Ferner ist \(a\) durch \(b\), also auch durch \(\frac{b}{d}\) theilbar. Daher ist \(\frac{c}{a} = \frac{b}{d}\) ein gemeinsamer Divisor von \(\frac{h}{a}\) und \(a\), also gleich \(1\). Mithin ist \(b = d\), und die Gruppe \(\mathfrak{B} = \mathfrak{D}\) ist ein Divisor von \(\mathfrak{A}\).

Ist z. B. \(p^\alpha\) die höchste Potenz der Primzahl \(p\), die in der Ordnung \(h\) einer Gruppe \(\mathfrak{H}\) aufgeht, so enthält \(\mathfrak{H}\) eine Gruppe \(\mathfrak{A}\) der Ordnung \(p^\alpha\). Die mit \(\mathfrak{A}\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{A}'\), deren Ordnung \(p^\alpha q\) ein Divisor von \(h\) ist. Da \(\mathfrak{A}\) eine invariante Untergruppe von \(\mathfrak{A}'\) ist, und \(q\) nicht durch \(p\) theilbar ist, so ist nach dem obigen Satze jede in \(\mathfrak{A}'\) enthaltene Gruppe der Ordnung \(p^\beta\) ein Divisor von \(\mathfrak{A}\), und die Gruppe \(\mathfrak{A}\) besteht aus allen Elementen von \(\mathfrak{A}'\), deren Ordnung eine Potenz von \(p\) ist (\textsc{Sylow}, \emph{Théorèmes sur les groupes de substitutions,} Math. Ann. Bd. 5, S. 585.) Ist also \(H\) ein mit \(\mathfrak{A}'\) vertauschbares Element von \(\mathfrak{H}\), so muss die in \(H^{-1}\mathfrak{A}'H = \mathfrak{A}'\) enthaltene Gruppe \(H^{-1}\mathfrak{A}H = \mathfrak{A}\) sein, weil \(\mathfrak{A}'\) nur eine Gruppe der Ordnung \(p^\alpha\) enthält. Die Gruppe \(\mathfrak{A}'\) kann folglich, wenn sie von \(\mathfrak{H}\) verschieden ist, nie eine invariante Untergruppe von \(\mathfrak{H}\) sein.

II. \emph{Ist \(\mathfrak{A}\) eine invariante Untergruppe von \(\mathfrak{B}\) und \(\mathfrak{B}\) eine invariante Untergruppe von \(\mathfrak{C}\), sind \(a\) und \(b\) die Ordnungen von \(\mathfrak{A}\) und \(\mathfrak{B}\), und sind \(a\) und \(\frac{b}{a}\) theilerfremd, so ist \(\mathfrak{A}\) auch eine invariante Untergruppe von \(\mathfrak{C}\).}

Denn sei \(C\) irgend ein Element von \(\mathfrak{C}\). Da \(\mathfrak{A}\) eine Untergruppe von \(\mathfrak{B}\) ist, so ist auch \(C^{-1}\mathfrak{A}C\) eine Untergruppe von \(C^{-1}\mathfrak{B}C = \mathfrak{B}\). Nach I. enthält aber \(\mathfrak{B}\) nur eine Untergruppe der Ordnung \(a\). Mithin ist \(C^{-1}\mathfrak{A}C = \mathfrak{A}\).

Sei allgemeiner in der Reihe der Gruppen \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots \mathfrak{G},\penalty300  \mathfrak{H}\) jede eine invariante Untergruppe der folgenden. Sind dann \(a\) und \(\frac{g}{a}\) \NFolio{F45}{171}theilerfremd, so ist \(\mathfrak{A}\) auch eine invariante Untergruppe von \(\mathfrak{H}\). Sind auch \(a\) und \(\frac{h}{a}\) theilerfremd, so enthält \(\mathfrak{H}\) nur eine einzige Untergruppe der Ordnung \(a\). Diese ist durch jede Untergruppe von \(\mathfrak{H}\) theilbar, deren Ordnung ein Theiler von \(a\) ist, und besteht aus allen Elementen von \(\mathfrak{H}\), deren Ordnung in \(a\) aufgeht.

III. \emph{Ist \(p\) die kleinste in \(g\) aufgehende Primzahl, und ist \(f \leq p\), so ist eine Untergruppe der Ordnung \(g\) von einer Gruppe der Ordnung \(fg\) stets eine invariante.}

Die Gruppe \(\mathfrak{H}\) der Ordnung \(h = fg\) enthalte eine Untergruppe \(\mathfrak{G}\) der Ordnung \(g\). Bilden \(H_1,\penalty300  H_2,\penalty300  \cdots H_m\) ein vollständiges Restsystem von \(\mathfrak{H}\) (modd. \(\mathfrak{G}, \mathfrak{G}\)), so ist
\[f = \frac{h}{g} = \frac{g}{d_1} + \frac{g}{d_2} + \cdots + \frac{g}{d_m},\]
wo \(d_\mu\) die Ordnung des grössten gemeinsamen Divisors der Gruppen \(\mathfrak{G}\) und \(H_\mu^{-1}\mathfrak{G}H_\mu\) ist. Ist \(H_1\) dem Hauptelemente aequivalent, so ist \(d_1 = g\). Jede der Zahlen \(\frac{g}{d_2}, \cdots \frac{g}{d_m}\) ist ein Divisor von \(g\), also entweder gleich \(1\) oder \(\geq p\). Da aber \(f \leq p\) ist, so kann keine dieser Zahlen \(\geq p\) sein. Mithin ist stets \(d_\mu = g\), also \(H_\mu^{-1}\mathfrak{G}H_\mu = \mathfrak{G}\), und da \(H_\mu\) durch jedes (modd. \(\mathfrak{G}, \mathfrak{G}\)) aequivalente Element ersetzt werden kann, so ist \(H^{-1}\mathfrak{G}H = \mathfrak{G}\) für jedes Element \(H\) der Gruppe \(\mathfrak{H}\).

Z. B. ist jede Gruppe der Ordnung \(p^{\alpha-1}\), die in einer Gruppe \(\mathfrak{H}\) der Ordnung \(p^\alpha\) enthalten ist, eine invariante Untergruppe von \(\mathfrak{H}\).

Ist \(f < p\), so enthält \(\mathfrak{H}\) nur eine Untergruppe der Ordnung \(g\), weil \(f\) und \(g\) theilerfremd sind. Dies kann man direct so einsehen: Seien \(\mathfrak{G}\) und \(\mathfrak{G}_1\) zwei Untergruppen der Ordnung \(g\), und seien \(c\) und \(d\) die Ordnungen ihres kleinsten gemeinschaftlichen Vielfachen \(\mathfrak{C}\) und ihres grössten gemeinsamen Divisors \(\mathfrak{D}\). Dann ist \(cd \geq gg\), und weil \(\mathfrak{C}\) in \(\mathfrak{H}\) enthalten ist, \(fg \geq c\), also \(fgd \geq gg\) und \(p > f \geq \frac{g}{d}\). Da aber \(p\) der kleinste von \(1\) verschiedene Theiler von \(g\) ist, so ist \(d = g\), mithin \(\mathfrak{G}_1 = \mathfrak{G}\).

Aber auch der Fall \(f = p\) lässt sich auf diesem Wege erledigen. Enthält \(\mathfrak{H}\) nur eine Untergruppe der Ordnung \(g\), so ist diese eine invariante. Enthält aber \(\mathfrak{H}\) zwei verschiedene, \(\mathfrak{G}\) und \(\mathfrak{G}_1\), so ist \(c > g\) und \(c\) durch \(g\) theilbar und ein Divisor von \(h = gp\), also \(c = h\) und \(\mathfrak{C} = \mathfrak{H}\). Ferner ist \(cd \geq gg\), also \(d \geq \frac{g}{p}\) und \(d < g\) und \(d\) ein Divisor von \(g\), also da \(\frac{g}{p}\) der grösste echte Theiler von \(g\) ist, \(d = \frac{g}{p}\). Setzt man nun voraus, der obige Satz sei für Gruppen, deren Ordnung \(< h\) ist, schon bewiesen, so ist \(\mathfrak{D}\) eine invariante Untergruppe von \(\mathfrak{G}\) und \(\mathfrak{G}_1\), mithin auch von ihrem kleinsten gemeinschaftlichen Vielfachen \(\mathfrak{H}\). \NFolio{F45}{172}Die Gruppe \(\frac{\mathfrak{H}}{\mathfrak{D}}\) hat die Ordnung \(p^2\), es sind also je zwei ihrer Elemente vertauschbar. Daher ist \(\frac{\mathfrak{G}}{\mathfrak{D}}\) eine invariante Untergruppe von \(\frac{\mathfrak{H}}{\mathfrak{D}}\), folglich auch \(\mathfrak{G}\) eine solche von \(\mathfrak{H}\). Der damit bewiesene Satz lässt sich so verallgemeinern:

IV. \emph{Ist die Ordnung einer Gruppe \(\mathfrak{H}\), die eine Untergruppe \(\mathfrak{G}\) der Ordnung \(ab\) hat, gleich \(anb\), wo jede in \(a\) aufgehende Primzahl \(< n\), jede in \(b\) aufgehende \(\geq n\) ist, so enthält \(\mathfrak{G}\) eine Gruppe, die eine invariante Untergruppe von \(\mathfrak{H}\) ist, und deren Ordnung durch \(b\) theilbar ist.}

Seien \(p,\penalty300  p_1,\penalty300  p_2,\penalty300  \cdots\) die verschiedenen in \(b\) aufgehenden Primzahlen, \(p^\alpha\) die höchste Potenz von \(p\), durch welche \(b\) theilbar ist, und \(\mathfrak{P}\) eine in \(\mathfrak{G}\) enthaltene Gruppe der Ordnung \(p^\alpha\). Bilden dann \(H_1,\penalty300  H_2,\penalty300  \cdots H_m\) ein vollständiges Restsystem von \(\mathfrak{H}\) (modd. \(\mathfrak{P}, \mathfrak{G}\)), so ist
\[n = \frac{h}{ab} = \frac{p^\alpha}{p^{\delta_1}} + \frac{p^\alpha}{p^{\delta_2}} + \cdots + \frac{p^\alpha}{p^{\delta_m}},\]
wo \(p^{\delta_\mu}\) die Ordnung des grössten gemeinsamen Divisors der Gruppen \(H_\mu^{-1}\mathfrak{P}H_\mu\) und \(\mathfrak{G}\) ist. Ist \(H_1\) dem Hauptelement aequivalent, so ist \(\delta_1 = \alpha\). Ist \(\delta_\mu < \alpha\), so ist nach Voraussetzung \(p^{\alpha-\delta_\mu} \geq p \geq n\), während nach der obigen Gleichung \(n \geq 1 + p^{\alpha-\delta_\mu}\) ist. Daher ist stets \(\delta_\mu = \alpha\), also ist \(\mathfrak{G}\) durch \(H_\mu^{-1}\mathfrak{P}H_\mu\) theilbar. Nun kann aber \(H_\mu\) durch jedes (modd. \(\mathfrak{P}, \mathfrak{G}\)) aequivalente Element ersetzt werden. Durchläuft also \(H\) alle Elemente von \(\mathfrak{H}\), so ist \(\mathfrak{G}\) durch jede der Gruppen \(H^{-1}\mathfrak{P}H\) theilbar, mithin auch durch ihr kleinstes gemeinschaftliches Vielfache \(\mathfrak{M}\), eine invariante Untergruppe von \(\mathfrak{H}\), deren Ordnung durch \(p^\alpha\) theilbar ist. Entsprechen so den Primzahlen \(p,\penalty300  p_1,\penalty300  p_2,\penalty300  \cdots\) die Gruppen \(\mathfrak{M},\penalty300  \mathfrak{M}_1,\penalty300  \mathfrak{M}_2,\penalty300  \cdots\), so ist \(\mathfrak{G}\) durch jede dieser Gruppen theilbar, folglich auch durch ihr kleinstes gemeinschaftliches Vielfache, eine invariante Untergruppe von \(\mathfrak{H}\), deren Ordnung durch \(b\) theilbar ist.

Ist z. B. \(p\) eine in \(h\) aufgehende Primzahl, und ist \(\frac{h}{p}\) durch eine Primzahl theilbar, die \(\geq p\) ist, so kann eine einfache Gruppe der Ordnung \(h\) keine Untergruppe der Ordnung \(\frac{h}{p}\) besitzen.

V. \emph{Ist \(p^\alpha\) die höchste Potenz der Primzahl \(p\), die in der Ordnung einer Gruppe \(\mathfrak{H}\) aufgeht, ist \(\gamma < \alpha\), und ist \(\mathfrak{C}\) eine Untergruppe von \(\mathfrak{H}\), deren Ordnung \(p^\gamma\) ist, so bilden die mit \(\mathfrak{C}\) vertauschbaren Elemente von \(\mathfrak{H}\) eine Gruppe \(\mathfrak{C}'\), deren Ordnung \(c'\) die Primzahl \(p\) in einer höheren als der \(\gamma\)ten Potenz enthält. Ist \(c'\) nicht durch \(p^\alpha\) theilbar, so enthält \(\mathfrak{C}'\) mindestens eine von \(\mathfrak{C}\) verschiedene Gruppe, die mit \(\mathfrak{C}\) in Bezug auf \(\mathfrak{H}\) conjugirt ist.}

Bilden \(H_1,\penalty300  H_2,\penalty300  \cdots H_m\) ein vollständiges Restsystem von \(\mathfrak{H}\) (modd. \(\mathfrak{C}, \mathfrak{C}'\)), so ist\NFolio{F45}{173}
\[\frac{h}{c'} = \frac{p^\gamma}{p^{\delta_1}} + \frac{p^\gamma}{p^{\delta_2}} + \cdots + \frac{p^\gamma}{p^{\delta_m}},\]
wo \(p^{\delta_\mu}\) die Ordnung des grössten gemeinsamen Divisors von \(H_\mu^{-1}\mathfrak{C}H_\mu\) und \(\mathfrak{C}'\) ist. Ist \(H_1\) dem Hauptelement aequivalent, so ist \(\delta_1 = \gamma\). Ist aber \(\mu > 1\), so ist nach \Go{de-F45-s1}{§. 1} \(H_\mu^{-1}\mathfrak{C}H_\mu\) von \(\mathfrak{C}\) verschieden. Wenn \(c'\) durch \(p^\alpha\) theilbar ist, so ist nach Voraussetzung \(\alpha > \gamma\). Wenn aber \(c'\) nicht durch \(p^\alpha\) theilbar ist, so ist \(\frac{h}{c'}\) durch \(p\) theilbar, und daher können der obigen Formel zufolge \(p^{\gamma-\delta_2}, \cdots p^{\gamma-\delta_m}\) nicht alle durch \(p\) theilbar sein. Für mindestens einen Index \(\mu\) muss folglich \(\delta_\mu = \gamma\), also \(\mathfrak{C}'\) durch \(H_\mu^{-1}\mathfrak{C}H_\mu\) theilbar sein. Nun ist aber \(\mathfrak{C}\) eine invariante Untergruppe von \(\mathfrak{C}'\). Enthielte daher \(c'\) den Primfactor \(p\) nicht in einer höheren als der \(\gamma\)ten Potenz, so gäbe es nach Satz I. in \(\mathfrak{C}'\) nicht mehr als eine Gruppe \(\mathfrak{C}\) der Ordnung \(p^\gamma\).

VI. \emph{Ist die Gruppe \(\mathfrak{A}\) der Ordnung \(p^\alpha\) theilbar durch die Gruppe \(\mathfrak{C}\) der Ordnung \(p^\gamma\), und ist \(\alpha > \beta > \gamma\), so giebt es eine Gruppe \(\mathfrak{B}\) der Ordnung \(p^\beta\), die in \(\mathfrak{A}\) enthalten ist und \(\mathfrak{C}\) enthält. Ist \(\mathfrak{C}\) eine invariante Untergruppe von \(\mathfrak{A}\), so giebt es eine Gruppe \(\mathfrak{B}\), die auch eine invariante Untergruppe von \(\mathfrak{A}\) ist.}

Ist die Ordnung einer Gruppe eine Potenz der Primzahl \(p\), so ist auch die Ordnung jedes ihrer Elemente \(Q\) eine Potenz von \(p\), etwa \(p^\lambda\). Dann hat \(Q^{p^{\lambda-1}} = P\) die Ordnung \(p\), und die Potenzen von \(P\) bilden eine Untergruppe der Ordnung \(p\).

Bilden die mit \(\mathfrak{C}\) vertauschbaren Elemente von \(\mathfrak{A}\) eine Gruppe \(\mathfrak{C}'\) der Ordnung \(p^{\gamma'}\), so ist nach V. \(\gamma' > \gamma\) (vergl. auch \textsc{Netto}, \emph{Untersuchungen aus der Theorie der Substitutionengruppen}, \textsc{Crelle}'s Journ. Bd. 103, S. 335, Anm.). Die Gruppe \(\frac{\mathfrak{C}'}{\mathfrak{C}}\) der Ordnung \(p^{\gamma'-\gamma}\) enthält eine Gruppe \(\frac{\mathfrak{C}_1}{\mathfrak{C}}\) der Ordnung \(p\). Es giebt also in \(\mathfrak{A}\) eine durch \(\mathfrak{C}\) theilbare Gruppe \(\mathfrak{C}_1\) der Ordnung \(p^{\gamma+1}\), ebenso eine durch \(\mathfrak{C}_1\) theilbare Gruppe \(\mathfrak{C}_2\) der Ordnung \(p^{\gamma+2}, \cdots\) endlich eine durch \(\mathfrak{C}\) theilbare Gruppe \(\mathfrak{B}\).

Eine Gruppe \(\mathfrak{A}\) der Ordnung \(p^\alpha\) enthält ein Element \(P\) der Ordnung \(p\), das mit jedem Elemente von \(\mathfrak{A}\) vertauschbar ist: Sind zwei Elemente von \(\mathfrak{A}\) einem dritten conjugirt (in Bezug auf \(\mathfrak{A}\)), so sind sie es auch unter einander. Daher kann man die Elemente von \(\mathfrak{A}\) in Classen conjugirter Elemente theilen. Sei \(m\) ihre Anzahl, und sei \(A_\mu\) ein Element der \(\mu\)\textsuperscript{ten} Classe. Bilden die mit \(A_\mu\) vertauschbaren Elemente von \(\mathfrak{H}\)\Sic{f396} eine Gruppe der Ordnung \(p^{\alpha_\mu}\), so besteht die \(\mu\)\textsuperscript{te} Classe aus \(p^{\alpha-\alpha_\mu}\) verschiedenen Elementen (vergl. meine Arbeit: \emph{\Go{de-F33}{Neuer Beweis des \textsc{Sylow}'schen Satzes}}, \textsc{Crelle}'s Journ. Bd. 100, S. 181, [2]). Folglich ist
\[p^\alpha = p^{\alpha-\alpha_1} + p^{\alpha-\alpha_2} + \cdots + p^{\alpha-\alpha_m}.\] \NFolio{F45}{174}Gehört das Hauptelement der ersten Classe an, so ist \(\alpha_1 = \alpha\). Daher muss es noch mindestens einen Index \(\mu > 1\) geben, für den \(\alpha_\mu = \alpha\) ist. Dann ist \(A_\mu\) mit jedem Elemente von \(\mathfrak{A}\) vertauschbar, also auch jede Potenz von \(A_\mu\) (\textsc{Sylow}, a. a. O. §. 3).

Die Potenzen von \(P\) bilden eine Gruppe \(\mathfrak{P}_1\) der Ordnung \(p\), die eine invariante Untergruppe von \(\mathfrak{A}\) ist. Ebenso hat \(\frac{\mathfrak{A}}{\mathfrak{P}_1}\) eine invariante Untergruppe \(\frac{\mathfrak{P}_2}{\mathfrak{P}_1}\) der Ordnung \(p\), also \(\mathfrak{A}\) eine invariante Untergruppe \(\mathfrak{P}_2\) der Ordnung \(p^2\) u. s. w. Ist \(\gamma < \beta < \alpha\), und ist \(\mathfrak{C}\) eine invariante Untergruppe von \(\mathfrak{A}\), deren Ordnung \(p^\gamma\) ist, so hat \(\frac{\mathfrak{A}}{\mathfrak{C}}\) eine invariante Untergruppe \(\frac{\mathfrak{B}}{\mathfrak{C}}\) der Ordnung \(p^{\beta-\gamma}\), also hat \(\mathfrak{A}\) eine durch \(\mathfrak{C}\) theilbare invariante Untergruppe der Ordnung \(p^\beta\).

VII. \emph{Ist \(p^\alpha\) die höchste Potenz der Primzahl \(p\), die in der Ordnung einer Gruppe \(\mathfrak{H}\) aufgeht, so sind je zwei in \(\mathfrak{H}\) enthaltene Gruppen der Ordnung \(p^\alpha\) conjugirt in Bezug auf \(\mathfrak{H}\); und jede Untergruppe von \(\mathfrak{H}\), deren Ordnung eine Potenz von \(p\) ist, ist in einer Untergruppe von \(\mathfrak{H}\) enthalten, deren Ordnung \(p^\alpha\) ist.}

Sei \(\beta \leq \alpha\), und seien \(\mathfrak{A}\) und \(\mathfrak{B}\) irgend zwei in \(\mathfrak{H}\) enthaltene Gruppen der Ordnungen \(p^\alpha\) und \(p^\beta\). Bilden \(H_1,\penalty300  H_2,\penalty300  \cdots H_m\) ein vollständiges Restsystem von \(\mathfrak{H}\) (modd. \(\mathfrak{A}, \mathfrak{B}\)), so ist
\[\frac{h}{p^\alpha} = \frac{p^\beta}{p^{\delta_1}} + \frac{p^\beta}{p^{\delta_2}} + \cdots + \frac{p^\beta}{p^{\delta_m}},\]
wo \(p^{\delta_\mu}\) die Ordnung des grössten gemeinsamen Divisors der beiden Gruppen \(\mathfrak{A}_\mu = H_\mu^{-1}\mathfrak{A}H_\mu\) und \(\mathfrak{B}\) ist. Auf der linken Seite dieser Gleichung steht eine Zahl, die nicht durch \(p\) theilbar ist. Daher können die \(m\) Glieder der rechten Seite nicht alle durch \(p\) theilbar sein. Für mindestens einen Werth von \(\mu\) ist folglich \(\delta_\mu = \beta\), und dann ist \(\mathfrak{A}_\mu\) durch \(\mathfrak{B}\) theilbar. Ist \(\beta = \alpha\), so ist \(\mathfrak{A}_\mu = \mathfrak{B}\), die Gruppen \(\mathfrak{A}\) und \(\mathfrak{B}\) sind in Bezug auf \(\mathfrak{H}\) conjugirt, d. h. es giebt in \(\mathfrak{H}\) ein solches Element \(H\), dass \(H^{-1}\mathfrak{A}H = \mathfrak{B}\) ist (\textsc{Sylow}, a. a. O. §. 2).

VIII. \emph{Ist \(p^\alpha\) die höchste Potenz der Primzahl \(p\), die in der Ordnung \(h\) einer Gruppe \(\mathfrak{H}\) aufgeht, so ist die Anzahl der verschiedenen in \(\mathfrak{H}\) enthaltenen Untergruppen der Ordnung \(p^\alpha\)}
\[\frac{h}{p'} \equiv 1 \pmod{p^{\alpha-\delta}},\]
\emph{falls die Ordnung des grössten gemeinsamen Divisors von irgend zwei verschiedenen dieser Gruppen stets \(\leq p^\delta\) ist.}

Sei \(\mathfrak{P}\) eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(p^\alpha\). Die mit \(\mathfrak{P}\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{P}'\), deren Ordnung \(p'\) durch \(p^\alpha\) theilbar ist. Ist \(h = p'r\) und
\[\mathfrak{H} = \mathfrak{P}'H_1 + \mathfrak{P}'H_2 + \cdots + \mathfrak{P}'H_r,\] \NFolio{F45}{175}so enthält \(\mathfrak{H}\) genau \(r\) verschiedene Untergruppen der Ordnung \(p^\alpha\), die alle mit \(\mathfrak{P}\) conjugirt sind, nämlich
\[H_1^{-1}\mathfrak{P}H_1,\; H_2^{-1}\mathfrak{P}H_2, \cdots H_r^{-1}\mathfrak{P}H_r, \tag{1.}\]
und die ihnen entsprechenden Gruppen \(\mathfrak{P}'\) sind
\[H_1^{-1}\mathfrak{P}'H_1,\; H_2^{-1}\mathfrak{P}'H_2, \cdots H_r^{-1}\mathfrak{P}'H_r. \tag{2.}\]

Beiläufig ergiebt sich daraus die Folgerung, dass die Zahl \(p'\) von der Wahl der Gruppe \(\mathfrak{P}\) unabhängig ist. Bilden nun \(H_1,\penalty300  H_2,\penalty300  \cdots H_m\) ein vollständiges Restsystem von \(\mathfrak{H}\) (modd. \(\mathfrak{P}', \mathfrak{P}\)), so ist
\[\frac{h}{p'} = \frac{p^\alpha}{p^{\delta_1}} + \frac{p^\alpha}{p^{\delta_2}} + \cdots + \frac{p^\alpha}{p^{\delta_m}},\]
wo \(p^{\delta_\mu}\) die Ordnung des grössten gemeinsamen Divisors von \(\mathfrak{P}\) und \(H_\mu^{-1}\mathfrak{P}'H_\mu\) ist. Die Elemente von \(H_\mu^{-1}\mathfrak{P}'H_\mu\), deren Ordnung in \(p^\alpha\) aufgeht, bilden aber nach I. die Gruppe \(H_\mu^{-1}\mathfrak{P}H_\mu\). Daher ist \(p^{\delta_\mu}\) auch die Ordnung des grössten gemeinsamen Divisors \(\mathfrak{D}_\mu\) von \(\mathfrak{P}\) und \(H_\mu^{-1}\mathfrak{P}H_\mu\). Ist \(H_1\) dem Hauptelemente aequivalent, so ist \(\mathfrak{D}_\mu = \mathfrak{P}\)\Sic{f397}, also \(\delta_1 = \alpha\). Ist aber \(\mu > 1\), so ist \(H_\mu^{-1}\mathfrak{P}H_\mu\) von \(\mathfrak{P}\) verschieden. Daher st\Sic{f398} \(\delta_\mu \leq \delta\) und folglich nach der obigen Formel
\[\frac{h}{p'} \equiv 1 \pmod{p^{\alpha-\delta}}. \tag{3.}\]
Da stets \(\delta < \alpha\) ist, so ist in jedem Falle (\textsc{Sylow}, a. a. O. S. 586)
\[\frac{h}{p'} \equiv 1 \pmod{p}. \tag{4.}\]
Die in dem obigen Satze ausgesprochene Verallgemeinerung dieser Formel findet sich, wenn auch nicht vollständig formulirt, in der Arbeit von \textsc{Sylow}, \emph{Sur les groupes transitifs, dont le degré est le carre\Sic{f399} d'un nombre premier,} Acta Math. Bd. 11 (z. B. S. 215).

IX. \emph{Ist \(p^\alpha\) die höchste Potenz der Primzahl \(p\), die in der Ordnung einer Gruppe \(\mathfrak{H}\) aufgeht, bilden die Elemente von \(\mathfrak{H}\), die mit einer Untergruppe der Ordnung \(p^\alpha\) vertauschbar sind, die Gruppe \(\mathfrak{P}'\), und erzeugen die Elemente von \(\mathfrak{H}\), deren Ordnung eine Potenz von \(p\) ist, die Gruppe \(\mathfrak{M}\), so ist \(\mathfrak{H} = \mathfrak{M}\mathfrak{P}'\) das kleinste gemeinschaftliche Vielfache von \(\mathfrak{M}\) und \(\mathfrak{P}'\).}

Sei \(H\) irgend ein Element von \(\mathfrak{H}\), sei \(\mathfrak{P}\) eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(p^\alpha\) und \(H^{-1}\mathfrak{P}H = \mathfrak{P}_1\).

Die Gruppen \(\mathfrak{P}\) und \(\mathfrak{P}_1\) sind beide in \(\mathfrak{M}\) enthalten, und ihre Ordnung \(p^\alpha\) ist die höchste Potenz von \(p\), die in der Ordnung von \(\mathfrak{M}\) aufgeht. Nach VI.\Sic{f400} giebt es daher in \(\mathfrak{M}\) ein solches Element \(M\), dass \(M^{-1}\mathfrak{P}M = \mathfrak{P}_1\) ist. Folglich ist
\[\mathfrak{P}(HM^{-1}) = (\mathfrak{P}H)M^{-1} = (H\mathfrak{P}_1)M^{-1} = H(\mathfrak{P}_1M^{-1}) = H(M^{-1}\mathfrak{P}) = (HM^{-1})\mathfrak{P},\]
also ist \(HM^{-1} = P'\) mit der Gruppe \(\mathfrak{P}\) vertauschbar und gehört der \NFolio{F45}{176}Gruppe \(\mathfrak{P}'\) an. Da die Gleichung \(H = P'M\) für jedes Element \(H\) von \(\mathfrak{H}\) erfüllt ist, so ist \(\mathfrak{H} = \mathfrak{P}'\mathfrak{M}\), und da \(\mathfrak{H}\) eine Gruppe ist, auch \(\mathfrak{H} = \mathfrak{M}\mathfrak{P}'\). Die Gruppe \(\mathfrak{M}\) ist eine invariante Untergruppe von \(\mathfrak{H}\), also mit jedem Elemente von \(\mathfrak{H}\) (und von \(\mathfrak{P}'\)) vertauschbar. Sie ist das kleinste gemeinschaftliche Vielfache aller mit \(\mathfrak{P}\) conjugirten Gruppen oder auch die kleinste invariante Untergruppe von \(\mathfrak{H}\), die durch \(\mathfrak{P}\) theilbar ist, oder deren Ordnung durch \(p^\alpha\) theilbar ist.

\Head{\SecMark{F45-s3}{§ 3}§. 3.}
\emph{Sei \(p^\alpha\) die höchste Potenz der Primzahl \(p\), die in der Ordnung einer Gruppe \(\mathfrak{H}\) aufgeht, \(\mathfrak{A}\) irgend eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(p^\alpha\), und \(p^\delta\) die Ordnung des grössten gemeinsamen Divisors \(\mathfrak{D}\) von zwei verschiedenen Gruppen \(\mathfrak{A}\), die so gewählt sind, dass \(\delta\) ein Maximum ist. Bilden die mit \(\mathfrak{D}\) vertauschbaren Elemente von \(\mathfrak{H}\) die Gruppe \(\mathfrak{D}'\) der Ordnung \(d'\), so sei \(p^\beta\) die höchste Potenz von \(p\), die in \(d'\) aufgeht, und \(\mathfrak{B}\) irgend eine in \(\mathfrak{D}'\) enthaltene Gruppe der Ordnung \(p^\beta\).}

\emph{Dann ist \(\mathfrak{D}\) ein Divisor jeder in \(\mathfrak{D}'\) enthaltenen Gruppe \(\mathfrak{B}\), und der grösste gemeinsame Divisor von je zwei verschiedenen derselben. Jede invariante Untergruppe von \(\mathfrak{D}'\), deren Ordnung eine Potenz von \(p\) ist, ist ein Divisor von \(\mathfrak{D}\). Es ist \(\beta > \delta\), \(\mathfrak{B}\) ist nicht eine invariante Untergruppe von \(\mathfrak{D}'\), \(d'\) ist mindestens durch eine von \(p\) verschiedene Primzahl theilbar.}

\emph{Jede Gruppe \(\mathfrak{B}\) ist in einer und nur einer Gruppe \(\mathfrak{A}\) enthalten, und jede durch \(\mathfrak{D}\) theilbare Gruppe \(\mathfrak{A}\) enthält eine und nur eine Gruppe \(\mathfrak{B}\), welche der grösste gemeinsame Divisor von \(\mathfrak{A}\) und \(\mathfrak{D}'\) ist. Die Anzahl der durch \(\mathfrak{D}\) theilbaren Gruppen \(\mathfrak{A}\) ist gleich der Anzahl der Gruppen \(\mathfrak{B}\). Sie ist \(\equiv 1 \pmod{p^{\beta-\delta}}\) und \(> p^{\beta-\delta}\).}

\emph{Ausser den Elementen von \(\mathfrak{D}'\) selbst giebt es in \(\mathfrak{H}\) kein Element, das mit \(\mathfrak{D}'\) vertauschbar ist. Jedes Element von \(\mathfrak{H}\), das mit \(\mathfrak{B}\) vertauschbar ist, ist auch mit der Gruppe \(\mathfrak{A}\) vertauschbar, durch welche\Sic{f401} \(\mathfrak{B}\) theilbar ist. Jedes Element von \(\mathfrak{D}'\), das mit \(\mathfrak{A}\) vertauschbar ist, ist auch mit \(\mathfrak{B}\) vertauschbar. Bilden die mit \(\mathfrak{A}\) vertauschbaren Elemente von \(\mathfrak{H}\) die Gruppe \(\mathfrak{A}'\), die mit \(\mathfrak{B}\) vertauschbaren Elemente von \(\mathfrak{D}'\) die Gruppe \(\mathfrak{B}'\), so ist \(\mathfrak{B}'\) der grösste gemeinsame Divisor von \(\mathfrak{A}'\) und \(\mathfrak{D}'\).}

Es wird vorausgesetzt, dass es in \(\mathfrak{H}\) zwei verschiedene Untergruppen \(\mathfrak{A}\) der Ordnung \(p^\alpha\) giebt, dass also \(\mathfrak{A}\) nicht eine invariante Untergruppe von \(\mathfrak{H}\) ist. (Auch in diesem Falle gilt der obige Satz, falls man \(\mathfrak{D} = \mathfrak{A}\) setzt.) Ist \(\mathfrak{C}\) eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(p^\gamma\), so giebt es in \(\mathfrak{H}\) eine Gruppe \(\mathfrak{A}\) der Ordnung \(p^\alpha\), die durch \(\mathfrak{C}\) theilbar ist. Ist \(\mathfrak{C} = \mathfrak{D}\), so enthält \(\mathfrak{H}\) noch eine zweite von \(\mathfrak{A}\) verschiedene Gruppe \(\mathfrak{A}_1\) der Ordnung \(p^\alpha\), die durch \(\mathfrak{C}\) theilbar ist. Ist aber \(\gamma > \delta\), so ist dies nicht der Fall, weil sonst \(\mathfrak{A}\) und \(\mathfrak{A}_1\) einen \NFolio{F45}{177}Divisor \(\mathfrak{C}\) der Ordnung \(p^\gamma > p^\delta\) gemeinsam hätten. Die Gruppe \(\mathfrak{A}\) ist also durch die in ihr enthaltene Gruppe \(\mathfrak{C}\) vollständig bestimmt.

Sei \(\mathfrak{A}\) irgend eine in \(\mathfrak{H}\) enthaltene durch \(\mathfrak{D}\) theilbare Gruppe der Ordnung \(p^\alpha\). Bilden die mit \(\mathfrak{D}\) vertauschbaren Elemente von \(\mathfrak{A}\) die Gruppe \(\mathfrak{C}\) der Ordnung \(p^\gamma\), so ist \(\gamma > \delta\) nach Satz V. §. 2. Da \(\mathfrak{D}'\) alle Elemente von \(\mathfrak{H}\) enthält, die mit \(\mathfrak{D}\) vertauschbar sind, so ist \(\mathfrak{C}\) ein Divisor von \(\mathfrak{D}'\), nämlich der grösste gemeinsame Divisor von \(\mathfrak{A}\) und \(\mathfrak{D}'\). Folglich giebt es in \(\mathfrak{D}'\) eine Gruppe \(\mathfrak{B}\) der Ordnung \(p^\beta\), die durch \(\mathfrak{C}\) theilbar ist, und es ist \(\beta \geq \gamma > \delta\). Daher enthält \(\mathfrak{H}\) eine und nur eine Gruppe der Ordnung \(p^\alpha\), die durch \(\mathfrak{B}\) theilbar ist. Diese ist auch durch \(\mathfrak{C}\) theilbar, und muss daher die Gruppe \(\mathfrak{A}\) sein, weil es in \(\mathfrak{H}\) keine andere durch \(\mathfrak{C}\) theilbare Gruppe der Ordnung \(p^\alpha\) giebt. Sind aber \(\mathfrak{A}\) und \(\mathfrak{D}'\) durch \(\mathfrak{B}\) theilbar, so ist auch ihr grösster gemeinsamer Divisor \(\mathfrak{C}\) durch \(\mathfrak{B}\) theilbar, und weil andererseits \(\mathfrak{B}\) durch \(\mathfrak{C}\) theilbar ist, so ist \(\mathfrak{B} = \mathfrak{C}\) und \(\beta = \gamma\). Jeder Gruppe \(\mathfrak{A}\) entspricht also eine und nur eine Gruppe \(\mathfrak{B}\), welche der grösste gemeinsame Divisor von \(\mathfrak{A}\) und \(\mathfrak{D}'\) ist.

Ist \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{D}'\), deren Ordnung eine Potenz von \(p\) ist, so giebt es in \(\mathfrak{D}'\) eine durch \(\mathfrak{G}\) theilbare Gruppe \(\mathfrak{B}_1\) der Ordnung \(p^\beta\). Da aber \(p^\beta\) die höchste Potenz von \(p\) ist, die in \(d'\) aufgeht, so sind \(\mathfrak{B}\) und \(\mathfrak{B}_1\) conjugirt, es ist \(\mathfrak{B} = D^{-1}\mathfrak{B}_1D\), wo \(D\) ein Element von \(\mathfrak{D}'\) ist. Mithin ist \(\mathfrak{B}\), also jede in \(\mathfrak{D}'\) enthaltene Gruppe der Ordnung \(p^\beta\), durch \(D^{-1}\mathfrak{G}D = \mathfrak{G}\) theilbar. Da \(\mathfrak{D}\) eine invariante Untergruppe der Ordnung \(p^\delta\) von \(\mathfrak{D}'\) ist, so ist folglich \(\mathfrak{D}\) ein gemeinsamer Divisor aller Gruppen \(\mathfrak{B}\). Weil \(\beta > \delta\) ist, so giebt es in \(\mathfrak{H}\) eine und nur eine Gruppe \(\mathfrak{A}\) der Ordnung \(p^\alpha\), die durch \(\mathfrak{B}\) theilbar ist, und diese ist, ebenso wie \(\mathfrak{B}\), durch \(\mathfrak{D}\) theilbar.

Da sich also die Gruppen \(\mathfrak{A}\) und \(\mathfrak{B}\) einander gegenseitig eindeutig zuordnen lassen, so ist die Anzahl der in \(\mathfrak{H}\) enthaltenen durch \(\mathfrak{D}\) theilbaren Gruppen \(\mathfrak{A}\) der Ordnung \(p^\alpha\) gleich der Anzahl der in \(\mathfrak{D}'\) enthaltenen Gruppen der Ordnung \(p^\beta\). Je zwei verschiedene Gruppen \(\mathfrak{B}\) und \(\mathfrak{B}_1\) haben den gemeinsamen Divisor \(\mathfrak{D}\), aber keinen grösseren, weil sonst auch die ihnen entsprechenden Gruppen \(\mathfrak{A}\) und \(\mathfrak{A}_1\), die verschieden sind, einen Divisor gemeinsam hätten, dessen Ordnung \(> p^\delta\) wäre. Die Zahl \(\delta\) hat also für die Gruppe \(\mathfrak{D}'\) dieselbe Bedeutung wie für die Gruppe \(\mathfrak{H}\). Nach Satz VIII., \Go{de-F45-s2}{§. 2} ist daher die Anzahl der Gruppen \(\mathfrak{B}\) (oder \(\mathfrak{A}\)) \(\equiv 1 \pmod{p^{\beta-\delta}}\).

Zugleich ist \(\mathfrak{D}\) der grösste gemeinsame Divisor aller in \(\mathfrak{D}'\) enthaltenen Gruppen \(\mathfrak{B},\penalty300  \mathfrak{B}_1,\penalty300  \mathfrak{B}_2,\penalty300  \cdots\) der Ordnung \(p^\beta\). Ist also \(\mathfrak{G}\) irgend eine invariante Untergruppe von \(\mathfrak{D}'\), deren Ordnung eine Potenz von \(p\) ist, so ist \(\mathfrak{G}\) als gemeinsamer Divisor aller dieser Gruppen in \(\mathfrak{D}\) enthalten. Da nun \(\beta > \delta\) ist, so ist \(\mathfrak{B}\) nicht ein Divisor von \(\mathfrak{D}\), kann \NFolio{F45}{178}also nicht eine invariante Untergruppe von \(\mathfrak{D}'\) sein. Dass \(\mathfrak{D}'\) mehr als eine Gruppe \(\mathfrak{B}\) der Ordnung \(p^\beta\) enthält, folgt auch aus den über die Anzahl der Gruppen \(\mathfrak{B}\) gefundenen Ergebnissen. Speciell kann nicht \(\mathfrak{B} = \mathfrak{D}'\) sein. Daher ist \(d' > p^\beta\), und weil \(p^\beta\) die höchste in \(d'\) aufgehende Potenz von \(p\) ist, so muss \(d'\) noch mindestens durch eine von \(p\) verschiedene Primzahl theilbar sein.

Ist \(H\) ein mit \(\mathfrak{D}'\) vertauschbares Element von \(\mathfrak{H}\), so ist \(H^{-1}\mathfrak{D}H\) eine invariante Untergruppe von \(H^{-1}\mathfrak{D}'H = \mathfrak{D}'\), deren Ordnung \(p^\delta\) ist, also ein Divisor von \(\mathfrak{D}\), und mithin ist \(H^{-1}\mathfrak{D}H = \mathfrak{D}\). Folglich ist \(H\) in \(\mathfrak{D}'\) enthalten. Die Anzahl der mit \(\mathfrak{D}'\) vertauschbaren Elemente von \(\mathfrak{H}\) ist demnach gleich \(d'\). Daher ist die Anzahl der verschiedenen mit \(\mathfrak{D}'\) conjugirten Untergruppen von \(\mathfrak{H}\) gleich \(\frac{h}{d'}\). Die Gruppe \(\mathfrak{D}'\) kann, wenn sie von \(\mathfrak{H}\) verschieden ist, nie eine invariante Untergruppe von \(\mathfrak{H}\) sein.

Sei \(H\) ein mit \(\mathfrak{B}\) vertauschbares Element von \(\mathfrak{H}\). Ist \(\mathfrak{A}\) durch \(\mathfrak{B}\) theilbar, so ist auch \(H^{-1}\mathfrak{A}H\) durch \(H^{-1}\mathfrak{B}H = \mathfrak{B}\) theilbar. Da es aber in \(\mathfrak{H}\) nur eine durch \(\mathfrak{B}\) theilbare Gruppe der Ordnung \(p^\alpha\) giebt, so ist \(H^{-1}\mathfrak{A}H = \mathfrak{A}\), also \(H\) in \(\mathfrak{A}'\) enthalten.

Gehört umgekehrt \(H\) der Gruppe \(\mathfrak{A}'\) an, so ist \(H^{-1}\mathfrak{A}H = \mathfrak{A}\) durch \(H^{-1}\mathfrak{B}H\) theilbar. Ist \(H\) zugleich ein Element von \(\mathfrak{D}'\), so ist auch \(\mathfrak{D}'\) durch \(H^{-1}\mathfrak{B}H\) theilbar. Es giebt aber in \(\mathfrak{D}'\) nur eine Gruppe der Ordnung \(p^\beta\), die in \(\mathfrak{A}\) enthalten ist. Folglich ist \(H^{-1}\mathfrak{B}H = \mathfrak{B}\), also \(H\) in \(\mathfrak{B}'\) enthalten.

\Head{\SecMark{F45-s4}{§ 4}§. 4.}
Die Gruppe \(\mathfrak{G}\) der Ordnung \(g\) sei in der Gruppe \(\mathfrak{H}\) der Ordnung \(h = gn\) enthalten, und es sei\FA{q-F45-4-1}
\[\mathfrak{H} = \mathfrak{G}H_1 + \mathfrak{G}H_2 + \cdots + \mathfrak{G}H_n. \tag{1.}\]
Ist \(A\) ein Element von \(\mathfrak{H}\), so ist \(\mathfrak{H}A = \mathfrak{H}\) und folglich auch\FA{q-F45-4-2}
\[\mathfrak{H} = \mathfrak{G}H_1A + \mathfrak{G}H_2A + \cdots + \mathfrak{G}H_nA. \tag{2.}\]
Die \(n\) in dieser Gleichung auftretenden Complexe sind alle unter einander verschieden und stimmen daher mit den in der Gleichung \Go{de-q-F45-4-1}{(1.)} auftretenden Complexen, abgesehen von der Reihenfolge, überein. Auf diese Weise ist jedem Elemente \(A\) eine Permutation der \(n\) Complexe \Go{de-q-F45-4-1}{(1.)} zugeordnet, die ich mit \(a\) bezeichnen will. Entspricht dem Elemente \(B\) die Permutation \(b\), so entspricht dem Elemente \(AB\) die Permutation \(ab\), und so entspricht der Gruppe \(\mathfrak{H}\) eine Gruppe von Permutationen. Der identischen Permutation entsprechen alle Elemente \(A\), für welche \(\mathfrak{G}H_\nu A = \mathfrak{G}H_\nu\) ist für jeden Werth von \(\nu\), also da \(H_\nu\) durch jedes (mod. \(\mathfrak{G}\)) aequivalente Element \(H\) ersetzt werden \NFolio{F45}{179}kann, für welche \((H^{-1}\mathfrak{G}H)A = H^{-1}\mathfrak{G}H\) ist für jedes Element \(H\) von \(\mathfrak{H}\). Nach \Go{de-q-F45-1-1}{(1.)} \Go{de-F45-s1}{§. 1} ist folglich \(A\) in der Gruppe \(H^{-1}\mathfrak{G}H\) enthalten. Durchläuft \(H\) alle Elemente von \(\mathfrak{H}\), so durchläuft \(H^{-1}\mathfrak{G}H\) alle mit \(\mathfrak{G}\) (in Bezug auf \(\mathfrak{H}\)) conjugirten Gruppen. Der grösste gemeinsame Divisor \(\mathfrak{D}\) aller dieser conjugirten Gruppen ist eine invariante Untergruppe von \(\mathfrak{H}\) und ist zugleich die grösste in \(\mathfrak{G}\) enthaltene Gruppe, die eine invariante Untergruppe von \(\mathfrak{H}\) ist (vergl. \textsc{Camille Jordan}, Traité des substitutions, 368). Die beiden Gruppen \(\mathfrak{h}\) und \(\frac{\mathfrak{H}}{\mathfrak{D}}\) sind daher (holoedrisch) isomorph. Es ergiebt sich also der Satz:

I. \emph{Ist die Gruppe \(\mathfrak{G}\) der Ordnung \(g\) in der Gruppe \(\mathfrak{H}\) der Ordnung \(h\) enthalten, und ist \(\mathfrak{D}\) die grösste in \(\mathfrak{G}\) enthaltene invariante Untergruppe von \(\mathfrak{H}\), so lässt sich die Gruppe \(\frac{\mathfrak{H}}{\mathfrak{D}}\) als eine transitive Gruppe von Permutationen von \(\frac{h}{g}\) Symbolen darstellen.}

Ist \(\mathfrak{D}\) die Hauptgruppe \(\mathfrak{E}\), enthält also \(\mathfrak{G}\) keine von der Hauptgruppe verschiedene Gruppe, die eine invariante Untergruppe von \(\mathfrak{H}\) ist, so lässt sich \(\mathfrak{H}\) als transitive Gruppe \(\mathfrak{h}\) von Permutationen von \(\frac{h}{g} = n\) Symbolen darstellen. Ist umgekehrt \(\mathfrak{h}\) eine transitive Gruppe von Permutationen von \(n\) Symbolen, also vom Grade \(n\) und der Ordnung \(h\), und bilden die Permutationen, die ein bestimmtes Symbol ungeändert lassen, die Gruppe \(\mathfrak{g}\) der Ordnung \(g = \frac{h}{n}\), so enthält \(\mathfrak{g}\) keine von der Hauptgruppe verschiedene Gruppe, die eine invariante Untergruppe von \(\mathfrak{h}\) ist.

Giebt es, falls \(\mathfrak{D} = \mathfrak{E}\) ist, eine von \(\mathfrak{G}\) und \(\mathfrak{H}\) verschiedene Gruppe \(\mathfrak{A}\), die in \(\mathfrak{H}\) enthalten ist und \(\mathfrak{G}\) enthält, so ist die Gruppe \(\mathfrak{h}\) \Sperr{imprimitiv}. Giebt es aber keine solche Gruppe \(\mathfrak{A}\), so ist \(\mathfrak{h}\) \Sperr{primitiv} (\textsc{Dyck}, Math. Ann. Bd. 22). Der Bedingung \((\mathfrak{D} = \mathfrak{E})\), welche \(\mathfrak{G}\) befriedigen muss, braucht \(\mathfrak{A}\) nicht zu genügen, sondern der grösste gemeinsame Divisor aller mit \(\mathfrak{A}\) conjugirten Gruppen kann eine von \(\mathfrak{E}\) verschiedene invariante Untergruppe von \(\mathfrak{H}\) sein. Ist er gleich \(\mathfrak{E}\), so lässt sich \(\mathfrak{H}\) als transitive Gruppe von Permutationen von \(\frac{h}{a} < \frac{h}{g}\) Symbolen darstellen. Eine imprimitive Gruppe des Grades \(n\) ist also entweder zusammengesetzt oder einer transitiven Gruppe isomorph, deren Grad ein echter Theiler von \(n\) ist. Die Gruppe \(\mathfrak{A}\) besteht aus mehreren der Complexe \(\mathfrak{G}H_1,\penalty300  \mathfrak{G}H_2,\penalty300  \cdots \mathfrak{G}H_n\), enthält sie aber nicht alle. Einer dieser Complexe, der das Hauptelement enthält, ist gleich \(\mathfrak{G}\), etwa \(\mathfrak{G}H_1\). Ausser diesem enthält \(\mathfrak{H}\)\Sic{f402} noch mindestens einen anderen, etwa \(\mathfrak{G}H_2\), also auch das Element \(H_2\) und die Gruppe \(H_2^{-1}\mathfrak{G}H_2\). Aus diesen Bemerkungen ergeben sich die beiden folgenden Kriterien:

\NFolio{F45}{180}Damit \(\mathfrak{h}\) primitiv sei, ist nothwendig und hinreichend, dass jeder der \(n-1\) Complexe \(\mathfrak{G}H_2, \cdots \mathfrak{G}H_n\) die Gruppe \(\mathfrak{H}\) erzeugt. Ist \(\mathfrak{h}\) imprimitiv, so erzeugt mindestens einer dieser Complexe eine von \(\mathfrak{G}\) und \(\mathfrak{H}\) verschiedene Gruppe \(\mathfrak{A}\), die ein Theiler von \(\mathfrak{H}\) und ein Vielfaches von \(\mathfrak{G}\) ist (\textsc{Rudio}, \emph{Über primitive Gruppen,} \textsc{Crelle's} Journ. Bd. 102, I).

Ist die Ordnung von \(\mathfrak{H}\) eine Primzahl, so ist \(\mathfrak{h}\) stets primitiv. Damit eine Gruppe \(\mathfrak{h}\), deren Ordnung nicht eine Primzahl ist, primitiv sei, ist nothwendig und hinreichend, dass das kleinste gemeinschaftliche Vielfache von \(\mathfrak{G}\) und \(H^{-1}\mathfrak{G}H\) stets gleich \(\mathfrak{H}\) ist, wenn \(H\) irgend ein in \(\mathfrak{G}\) nicht enthaltenes Element von \(\mathfrak{H}\) ist. Denn für ein bestimmtes \(H\) sei \(\mathfrak{C} < \mathfrak{H}\) das kleinste gemeinschaftliche Vielfache von \(\mathfrak{G}\) und \(H^{-1}\mathfrak{G}H\). Ist \(H^{-1}\mathfrak{G}H\) von \(\mathfrak{G}\) verschieden, so ist \(\mathfrak{C} > \mathfrak{G}\). Ist aber \(H^{-1}\mathfrak{G}H = \mathfrak{G}\), so gehört \(H\) der Gruppe \(\mathfrak{G}'\) an, die von allen mit \(\mathfrak{G}\) vertauschbaren Elementen von \(\mathfrak{H}\) gebildet wird. \(\mathfrak{G}'\) enthält die Gruppe \(\mathfrak{G}\) und das Element \(H\), das der Gruppe \(\mathfrak{G}\) nicht angehört, also ist \(\mathfrak{G}' > \mathfrak{G}\). Wäre nicht \(\mathfrak{G}' < \mathfrak{H}\), sondern \(\mathfrak{G}' = \mathfrak{H}\), so wäre \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{H}\), also da \(\mathfrak{D} = \mathfrak{E}\) ist, \(\mathfrak{G} = \mathfrak{E}\). Ist die Ordnung von \(\mathfrak{H}\) nicht eine Primzahl, so enthält \(\mathfrak{H}\) eine von \(\mathfrak{E} = \mathfrak{G}\) und \(\mathfrak{H}\) verschiedene Untergruppe \(\mathfrak{A}\) (vergl. \textsc{Rudio}, a. a. O. S. 3; \textsc{Netto} a. a. O. §. 6).

Eine besonders wichtige Darstellung einer Gruppe \(\mathfrak{H}\) erhält man, indem man \(\mathfrak{G} = \mathfrak{E}\) wählt. Wie eben gezeigt, ist dann \(\mathfrak{h}\) imprimitiv, ausser wenn \(h\) eine Primzahl ist. Jede Permutation von \(\mathfrak{h}\) ausser der identischen versetzt alle \(h\) Symbole. Ist z. B. \(h = 2n \equiv 2 \pmod{4}\), so enthält \(\mathfrak{H}\)\Sic{f403} eine Permutation der Ordnung 2, die aus \(n\) Cyclen der Ordnung 2 besteht, also ungerade ist. Jede Gruppe, deren Ordnung \(h\) das Doppelte einer ungeraden Zahl ist, hat folglich eine invariante Untergruppe der Ordnung \(\frac{1}{2}h\).

Eine \emph{einfache} Gruppe der Ordnung \(h\), die eine Untergruppe der Ordnung \(\frac{h}{n}\) hat, wo \(n > 1\) ist, lässt sich stets als transitive Gruppe des Grades \(n\) darstellen.

Mit Hülfe des obigen Satzes lässt sich der Satz IV., \Go{de-F45-s2}{§. 2} von Neuem beweisen und noch etwas verallgemeinern:

II. \emph{Ist eine Gruppe \(\mathfrak{H}\) der Ordnung \(gn\) durch eine Gruppe \(\mathfrak{G}\) der Ordnung \(g\) theilbar, und ist \(a\) der grösste gemeinsame Divisor von \(g\) und \((n-1)!\), so enthält \(\mathfrak{G}\) eine Gruppe, die eine invariante Untergruppe von \(\mathfrak{H}\) ist, und deren Ordnung durch \(\frac{g}{a}\) theilbar ist.}

Denn ist \(\mathfrak{D}\) die grösste in \(\mathfrak{G}\) enthaltene Gruppe, die eine invariante Untergruppe von \(\mathfrak{H}\) ist, \(d\) ihre Ordnung, so lässt sich \(\frac{\mathfrak{H}}{\mathfrak{D}}\) als \NFolio{F45}{181}eine transitive Gruppe der Permutationen von \(n\) Symbolen darstellen. Daher ist \(n!\) durch \(\frac{h}{d}\), also \(\frac{(n-1)!}{a} d\) durch \(\frac{g}{a}\) theilbar. Da aber \(\frac{(n-1)!}{a}\) und \(\frac{g}{a}\) theilerfremd sind, so ist \(d\) durch \(\frac{g}{a}\) theilbar.

Zu einer nur scheinbar allgemeineren Darstellung von \(\mathfrak{H}\) gelangt man, indem man für \(\mathfrak{G}\) eine beliebige Gruppe wählt. Dann zerfällt nach I., \Go{de-F45-s1}{§. 1} der Complex \(\mathfrak{G}\mathfrak{H}\) in eine Anzahl verschiedener Complexe\FA{q-F45-4-3}
\[\mathfrak{G}\mathfrak{H} = \mathfrak{G}H_1 + \mathfrak{G}H_2 + \cdots + \mathfrak{G}H_n, \tag{3.}\]
von denen nicht zwei ein Element gemeinsam haben. Die Elemente \(H_1,\penalty300  H_2,\penalty300  \cdots H_n\) gehören der Gruppe \(\mathfrak{H}\) an und bilden ein vollständiges Restsystem von \(\mathfrak{H} \pmod{\mathfrak{G}}\). Ihre Anzahl \(n\), die ich mit \((\mathfrak{H}, \mathfrak{G})\) bezeichne, ist gleich \(\frac{h}{g_0}\), wo \(g_0\) die Ordnung des grössten gemeinsamen Divisors \(\mathfrak{G}_0\) von \(\mathfrak{G}\) und \(\mathfrak{H}\) ist. Ist dann \(A\) irgend ein Element von \(\mathfrak{H}\), so ist auch
\[\mathfrak{G}\mathfrak{H} = \mathfrak{G}H_1A + \mathfrak{G}H_2A + \cdots + \mathfrak{G}H_nA, \tag{4.}\]
und so ist dem Elemente \(A\) eine Permutation \(a\) zugeordnet. Durchläuft \(H\) alle Elemente von \(\mathfrak{H}\), so sei \(\mathfrak{D}\) der grösste gemeinsame Divisor aller Gruppen \(H^{-1}\mathfrak{G}H\), die mit \(\mathfrak{G}\) in Bezug auf \(\mathfrak{H}\) conjugirt sind. Dann ist \(\mathfrak{D}\) mit jedem Elemente von \(\mathfrak{H}\) vertauschbar. Die von den Permutationen \(a\) gebildete Gruppe \(\mathfrak{h}\) ist der Gruppe
\[\frac{\mathfrak{H}}{\mathfrak{D}} = \frac{\mathfrak{D}\mathfrak{H}}{\mathfrak{D}} = \frac{\mathfrak{H}}{\mathfrak{D}_0}\]
isomorph, wo \(\mathfrak{D}_0\) der grösste gemeinsame Divisor von \(\mathfrak{D}\) und \(\mathfrak{H}\) ist. Bestimmt man von jedem in der Gleichung \Go{de-q-F45-4-3}{(3.)} auftretenden Complexe die Elemente, die er mit \(\mathfrak{H}\) gemeinsam hat, so erhält man
\[\mathfrak{H} = \mathfrak{G}_0H_1 + \mathfrak{G}_0H_2 + \cdots + \mathfrak{G}_0H_n.\]
Da \(\mathfrak{D}_0\) auch der grösste gemeinsame Divisor aller mit \(\mathfrak{G}_0\) in Bezug auf \(\mathfrak{H}\) conjugirten Gruppen ist, so ist damit diese Darstellung auf die obige zurückgeführt.

Man kann noch in einer \Sperr{zweiten} Art eine Gruppe \(\mathfrak{H}\) mit Hülfe einer Untergruppe \(\mathfrak{G}\) als transitive Gruppe von Permutationen darstellen. Ist nämlich\FA{q-F45-4-5}
\[\mathfrak{H} = K_1\mathfrak{G} + K_2\mathfrak{G} + \cdots + K_n\mathfrak{G}, \tag{5.}\]
so ist auch, falls \(A\) ein Element von \(\mathfrak{H}\) ist,
\[\mathfrak{H} = A^{-1}K_1\mathfrak{G} + A^{-1}K_2\mathfrak{G} + \cdots + A^{-1}K_n\mathfrak{G}, \tag{6.}\]
und die letzteren \(n\) Complexe gehen durch eine Permutation \(a'\) aus den ersteren hervor. Entspricht dem Elemente \(B\) von \(\mathfrak{H}\) die Permutation \(b'\), so entspricht dem Elemente \(AB\) die Permutation \(a'b'\) \NFolio{F45}{182}(vergl. \textsc{Frattini}, \emph{I gruppi transitivi di sostituzioni dell' istesso ordine e grado,} Memorie della Academia Reale dei Lincei, tom. XIV). Die gegenseitige Beziehung dieser beiden Darstellungen ist leicht zu erkennen. Ersetzt man nämlich in \Go{de-q-F45-4-1}{(1.)} jedes Element durch das reciproke, so erhält man\FA{q-F45-4-7}
\[\mathfrak{H} = H_1^{-1}\mathfrak{G} + H_2^{-1}\mathfrak{G} + \cdots + H_n^{-1}\mathfrak{G}. \tag{7.}\]
Daher gehen die \(n\) Complexe \Go{de-q-F45-4-7}{(7.)} durch eine gewisse Permutation \(r\) der Reihe nach in die \(n\) Complexe \Go{de-q-F45-4-5}{(5.)} über. Die Permutation aber, welche die \(n\) Complexe \Go{de-q-F45-4-7}{(7.)} in die \(n\) Complexe
\[\mathfrak{H} = A^{-1}H_1^{-1}\mathfrak{G} + A^{-1}H_2^{-1}\mathfrak{G} + \cdots + A^{-1}H_n^{-1}\mathfrak{G} \tag{8.}\]
überführt, ist mit der Permutation \(a\) identisch, die \Go{de-q-F45-4-1}{(1.)} in \Go{de-q-F45-4-2}{(2.)} verwandelt. Denn ist \(\mathfrak{G}H_\alpha A = \mathfrak{G}H_\beta\), so ergiebt sich daraus, indem man jedes Element durch das reciproke ersetzt, \(A^{-1}H_\alpha^{-1}\mathfrak{G} = H_\beta^{-1}\mathfrak{G}\). Folglich ist \(a' = r^{-1}ar\).

Endlich kann man \Sperr{drittens} folgendes Verfahren benutzen (\textsc{Hölder}, Math. Ann. Bd. 40 S. 57): Sei \(\mathfrak{G}\) eine Untergruppe von \(\mathfrak{H}\) und seien\FA{q-F45-4-9}
\[H_1^{-1}\mathfrak{G}H_1, \cdots H_n^{-1}\mathfrak{G}H_n \tag{9.}\]
die \(n\) verschiedenen Gruppen, die mit \(\mathfrak{G}\) (in Bezug auf \(\mathfrak{H}\)) conjugirt sind. Dann sind auch, wenn \(A\) irgend ein Element von \(\mathfrak{H}\) ist,\FA{q-F45-4-10}
\[A^{-1}H_1^{-1}\mathfrak{G}H_1A, \cdots A^{-1}H_n^{-1}\mathfrak{G}H_nA \tag{10.}\]
dieselben \(n\) Gruppen, nur in einer anderen Reihenfolge, und so entspricht dem Elemente \(A\) die Permutation \(a\), die \Go{de-q-F45-4-9}{(9.)} in \Go{de-q-F45-4-10}{(10.)} überführt. Ist \(H_\alpha^{-1}\mathfrak{G}H_\alpha = H_\beta^{-1}\mathfrak{G}H_\beta\), so ist \(\mathfrak{G}(H_\alpha H_\beta^{-1}) = (H_\alpha H_\beta^{-1})\mathfrak{G}\). Bilden also die mit \(\mathfrak{G}\) vertauschbaren Elemente von \(\mathfrak{H}\) die Gruppe \(\mathfrak{G}'\) der Ordnung \(g'\), so gehört \(H_\alpha H_\beta^{-1}\) der Gruppe \(\mathfrak{G}'\) an; und umgekehrt, wenn \(H_\alpha\) und \(H_\beta \pmod{\mathfrak{G}'}\) aequivalent sind, so ist \(H_\alpha^{-1}\mathfrak{G}H = H_\beta^{-1}\mathfrak{G}H_\beta\)\Sic{f404}. Daher sind \(H_1 \cdots H_n\) die sämmtlichen \(n = \frac{h}{g'} \pmod{\mathfrak{G}'}\) verschiedenen Elemente von \(\mathfrak{H}\), und es ist\FA{q-F45-4-11}
\[\mathfrak{H} = \mathfrak{G}'H_1 + \cdots + \mathfrak{G}'H_n. \tag{11.}\]
Ist \(\alpha\) eine der Zahlen \(1, \cdots n\), so wird durch die Permutation \(a\) die Gruppe \(H_\alpha^{-1}\mathfrak{G}H_\alpha\) übergeführt in \(A^{-1}H_\alpha^{-1}\mathfrak{G}H_\alpha A = H_\beta^{-1}\mathfrak{G}H_\beta\), wo auch \(\beta\) eine der Zahlen \(1, \cdots n\) ist, die auch gleich \(\alpha\) sein kann. Dann ist \(\mathfrak{G}(H_\alpha AH_\beta^{-1}) = (H_\alpha AH_\beta^{-1})\mathfrak{G}\), mithin gehört \(H_\alpha AH_\beta^{-1}\) der Gruppe \(\mathfrak{G}'\) an, und folglich ist \(\mathfrak{G}'H_\alpha A = \mathfrak{G}'H_\beta\). Die Permutation \(a\) ist also mit der identisch, welche die \(n\) Complexe \Go{de-q-F45-4-11}{(11.)} in die \(n\) Complexe
\[\mathfrak{H} = \mathfrak{G}'H_1A + \cdots + \mathfrak{G}'H_nA \tag{12.}\]
verwandelt, und damit ist diese Darstellung auf die erste zurückgeführt.

\NFolio{F45}{183}Die sämmtlichen Darstellungen von \(\mathfrak{H}\) als \Sperr{intransitive} Gruppe von Permutationen erhält man auf folgende Art: Seien \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots\) mehrere Untergruppen von \(\mathfrak{H}\), die nicht alle verschieden zu sein brauchen. Dann ist
\[\mathfrak{H} = \mathfrak{A}H_1 + \cdots + \mathfrak{A}H_\alpha = \mathfrak{B}H_{\alpha+1} + \cdots + \mathfrak{B}H_{\alpha+\beta} = \mathfrak{C}H_{\alpha+\beta+1} + \cdots + \mathfrak{C}H_{\alpha+\beta+\gamma} = \cdots,\]
also auch
\[\mathfrak{H} = \mathfrak{A}H_1 + \cdots + \mathfrak{A}H_\alpha + \mathfrak{B}H_{\alpha+1} + \cdots + \mathfrak{B}H_{\alpha+\beta} + \mathfrak{C}H_{\alpha+\beta+1} + \cdots + \mathfrak{C}H_{\alpha+\beta+\gamma} + \cdots,\]
und wenn \(R\) irgend ein Element von \(\mathfrak{H}\) ist,
\[\mathfrak{H} = \mathfrak{A}H_1R + \cdots + \mathfrak{A}H_\alpha R + \mathfrak{B}H_{\alpha+1}R + \cdots + \mathfrak{B}H_{\alpha+\beta}R + \mathfrak{C}H_{\alpha+\beta+1}R + \cdots + \mathfrak{C}H_{\alpha+\beta+\gamma}R + \cdots\]
Die ersteren Complexe gehen durch eine Permutation \(r\) in die letzteren über, und zwar werden durch \(r\) nur die ersten \(\alpha\) Complexe unter einander vertauscht, ebenso die folgenden \(\beta\), die folgenden \(\gamma\) u. s. w. Sei \(\mathfrak{N}\) der grösste gemeinsame Divisor der Gruppen \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots\) und aller mit ihnen (in Bezug auf \(\mathfrak{H}\)) conjugirten Gruppen, oder die grösste in dem grössten gemeinsamen Divisor von \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots\) enthaltene Gruppe, die eine \emph{invariante} Untergruppe von \(\mathfrak{H}\) ist. Dann ist die Gruppe der Permutation\Sic{f405} \(r\) der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{N}}\) (holoedrisch) isomorph.

\Head{\SecMark{F45-s5}{§ 5}§. 5.}
Unter den invarianten Untergruppen einer Gruppe \(\mathfrak{H}\) sind gewisse noch besonders hervorzuheben. Angenommen, es sei auf irgend eine Art eine allgemeinere Gruppe \(\mathfrak{H}'\) gefunden, in der \(\mathfrak{H}\) als invariante Untergruppe enthalten ist. Ist \(R\) ein Element von \(\mathfrak{H}'\), und ist \(\mathfrak{A}\) eine invariante Untergruppe von \(\mathfrak{H}\), so ist \(R^{-1}\mathfrak{A}R = \mathfrak{B}\) eine invariante Untergruppe von \(R^{-1}\mathfrak{H}R = \mathfrak{H}\). Es ist möglich, dass \(\mathfrak{B}\) von \(\mathfrak{A}\) verschieden ist. Wenn aber für jedes Element \(R\) jeder möglichen erweiterten Gruppe \(R^{-1}\mathfrak{A}R = \mathfrak{A}\) ist, so möge \(\mathfrak{A}\) eine \Sperr{charakteristische} Untergruppe von \(\mathfrak{H}\) genannt werden. Ist \(\mathfrak{B}\) eine invariante Untergruppe von \(\mathfrak{C}\), und \(\mathfrak{A}\) eine charakteristische Untergruppe von \(\mathfrak{B}\), so ist \(\mathfrak{A}\) auch eine invariante Untergruppe von \(\mathfrak{C}\) (vergl. Satz II., \Go{de-F45-s2}{§. 2}).

Hat \(\mathfrak{H}\) nur eine invariante Untergruppe der Ordnung \(g\), so muss diese eine charakteristische sein. Der grösste gemeinsame Divisor oder das kleinste gemeinschaftliche Vielfache aller in \(\mathfrak{H}\) enthaltenen Gruppen der Ordnung \(g\) ist eine charakteristische Untergruppe von \(\mathfrak{H}\). Z. B. ist in \Go{de-F45-s3}{§. 3} die Gruppe \(\mathfrak{D}\) eine charakteristische Untergruppe von \(\mathfrak{D}'\). Diejenigen Elemente von \(\mathfrak{H}\), die mit jedem Elemente von \(\mathfrak{H}\) vertauschbar sind, bilden eine charakteristische Untergruppe von \(\mathfrak{H}\), ebenso die unter ihnen, deren Ordnung in \(g\) aufgeht.

\NFolio{F45}{184}Man kann diese Untergruppen noch anders definiren: Sei \(n\) die Ordnung von \(\mathfrak{H}\), seien \(H_1,\penalty300  H_2,\penalty300  H_3,\penalty300  \cdots H_n\) die Elemente von \(\mathfrak{H}\) in einer gewissen Anordnung, und \(H_\alpha,\penalty300  H_\beta,\penalty300  H_\gamma,\penalty300  \cdots H_\nu\) dieselben \(n\) Elemente in einer anderen Anordnung, und sei
\[r = \begin{pmatrix} H_1 & H_2 & H_3 & \cdots & H_n \\ H_\alpha & H_\beta & H_\gamma & \cdots & H_\nu \end{pmatrix}\]
die Permutation, welche die erste Anordnung in die zweite überführt. Ist diese Permutation so beschaffen, dass stets, wenn \(H_1H_2 = H_3\) ist, auch \(H_\alpha H_\beta = H_\gamma\) ist, so wird durch sie ein \Sperr{Isomorphismus der Gruppe in sich} bewirkt (\textsc{Hölder}, Math. Ann. Bd. 43, S. 313). Ist z. B. \(R\) ein Element von \(\mathfrak{H}'\) und
\[R^{-1}H_1R = H_\alpha,\ R^{-1}H_2R = H_\beta,\ R^{-1}H_3R = H_\gamma, \cdots,\]
so genügt diese Permutation der gestellten Bedingung. Man kann nun eine Untergruppe \(\mathfrak{A}\) von \(\mathfrak{H}\) auch dann eine charakteristische nennen, wenn bei jedem Isomorphismus von \(\mathfrak{H}\) in sich die Elemente von \(\mathfrak{A}\) wieder in die Elemente von \(\mathfrak{A}\) übergehen. Ich werde aber beweisen, dass sich diese Definition vollständig mit der obigen deckt, indem ich zeige, wie man alle Isomorphismen von \(\mathfrak{H}\) in sich und alle charakteristischen Untergruppen von \(\mathfrak{H}\) findet.

Ist \(A\) irgend ein Element von \(\mathfrak{H}\), so ist
\[a = \begin{pmatrix} H_1, & H_2, & \cdots & H_n \\ H_1A, & H_2A, & \cdots & H_nA \end{pmatrix}\]
eine Permutation der \(n\) Symbole \(H_1,\penalty300  H_2,\penalty300  \cdots H_n\). Entsprechen so den Elementen \(H_1,\penalty300  H_2,\penalty300  \cdots H_n\) die Permutationen \(h_1,\penalty300  h_2,\penalty300  \cdots h_n\), so bilden diese eine mit \(\mathfrak{H}\) (holoedrisch) isomorphe Gruppe \(\mathfrak{h}\). Die oben mit \(r\) bezeichnete Permutation, die einen Isomorphismus von \(\mathfrak{H}\) in sich bewirken soll, kann in dieser Gruppe \(\mathfrak{h}\) enthalten sein oder nicht. Sie möge das Element \(A\) von \(\mathfrak{H}\) in \(B\) überführen, und es sei
\[b = \begin{pmatrix} H_1, & H_2, & \cdots & H_n \\ H_1B, & H_2B, & \cdots & H_nB \end{pmatrix}\]
die dem Elemente \(B\) von \(\mathfrak{H}\) entsprechende Permutation von \(\mathfrak{h}\). Nach der Definition des Isomorphismus führt dann \(r\) das Element \(H_1A\) in \(H_\alpha B\), \(H_2A\) in \(H_\beta B, \cdots\) über, oder es ist
\[r = \begin{pmatrix} H_1A, & H_2A, & \cdots & H_nA \\ H_\alpha B, & H_\beta B, & \cdots & H_\nu B \end{pmatrix}.\]
Daher ist
\[\begin{aligned} r^{-1}ar &= \begin{pmatrix} H_\alpha, & H_\beta, & \cdots & H_\nu \\ H_1, & H_2, & \cdots & H_n \end{pmatrix} \begin{pmatrix} H_1, & H_2, & \cdots & H_n \\ H_1A, & H_2A, & \cdots & H_nA \end{pmatrix} \begin{pmatrix} H_1A, & H_2A, & \cdots & H_nA \\ H_\alpha B, & H_\beta B, & \cdots & H_\nu B \end{pmatrix} \\ &= \begin{pmatrix} H_\alpha, & H_\beta, & \cdots & H_\nu \\ H_\alpha B, & H_\beta B, & \cdots & H_\nu B \end{pmatrix} = \begin{pmatrix} H_1, & H_2, & \cdots & H_n \\ H_1B, & H_2B, & & H_nB \end{pmatrix}, \end{aligned}\] \NFolio{F45}{185}also \(r^{-1}ar = b\), folglich, wenn man der Reihe nach \(A = H_1,\penalty300  H_2,\penalty300  \cdots H_n\) setzt,
\[r^{-1}h_1r = h_\alpha, \qquad r^{-1}h_2r = h_\beta, \cdots \qquad r^{-1}h_nr = h_\nu.\]

Unter allen \(n!\) Permutationen der Symbole \(H_1,\penalty300  H_2,\penalty300  \cdots H_n\) bilden die, welche mit der Gruppe \(\mathfrak{h}\) vertauschbar sind, eine Gruppe \(\mathfrak{h}'\). Damit die Permutation \(r\) einen Isomorphismus von \(\mathfrak{H}\) in sich bewirke, ist also nothwendig, aber offenbar auch hinreichend, dass \(r\) der Gruppe \(\mathfrak{h}'\) angehöre.

Den Elementen einer in \(\mathfrak{H}\) enthaltenen Gruppe \(\mathfrak{A}\) entsprechen die Permutationen einer in \(\mathfrak{h}\) enthaltenen Gruppe \(\mathfrak{a}\). Damit \(\mathfrak{A}\) eine charakteristische Untergruppe von \(\mathfrak{H}\) sei, ist nach den obigen Ausführungen nothwendig und hinreichend, dass \(\mathfrak{a}\) eine invariante Untergruppe von \(\mathfrak{h}'\) sei. Ist \(\mathfrak{h}' = \mathfrak{h}\), so wird jeder Isomorphismus von \(\mathfrak{H}\) in sich durch eine Permutation
\[r = \begin{pmatrix} H_1, & H_2, & \cdots & H_n \\ R^{-1}H_1R, & R^{-1}H_2R, & \cdots & R^{-1}H_nR \end{pmatrix}\]
bewirkt, wo \(R\) ein Element von \(\mathfrak{H}\) ist. Damit aber \(\mathfrak{H}\) diese Eigenschaft besitze, ist nicht erforderlich, dass \(\mathfrak{h}' = \mathfrak{h}\) sei, sondern dafür ist folgende Bedingung nothwendig und hinreichend: Bilden die Permutationen von \(\mathfrak{h}'\), die mit jeder Permutation von \(\mathfrak{h}\) vertauschbar sind, die Gruppe \(\mathfrak{g}\), so muss \(\mathfrak{h}' = \mathfrak{g}\mathfrak{h}\) das \Sperr{kleinste} gemeinschaftliche Vielfache von \(\mathfrak{g}\) und \(\mathfrak{h}\) sein. Von einer solchen Gruppe \(\mathfrak{H}\) ist jede invariante Untergruppe eine charakteristische.

\Head{\SecMark{F45-s6}{§ 6}§. 6.}
Mit Hülfe der oben entwickelten Sätze kann man in vielen speciellen Fällen die Constitution einer Gruppe beschreiben, deren Ordnung in bestimmter Art aus Primfactoren zusammengesetzt ist.

I. \emph{Sind \(p\) und \(q\) zwei verschiedene Primzahlen, so ist jede Gruppe \(\mathfrak{H}\) der Ordnung \(p^\alpha q\) auflösbar. Sie ist zusammengesetzt aus einer Gruppe \(\frac{\mathfrak{H}}{\mathfrak{C}}\), die aus den Potenzen eines Elementes der Ordnung \(p^{\alpha-\delta}\) besteht, einer Gruppe \(\frac{\mathfrak{C}}{\mathfrak{D}}\) der Ordnung \(q\) und einer Gruppe \(\mathfrak{D}\) der Ordnung \(p^\delta\). Die Gruppe \(\frac{\mathfrak{H}}{\mathfrak{D}}\) der Ordnung \(p^{\alpha-\delta}q\), die eine invariante Untergruppe \(\frac{\mathfrak{C}}{\mathfrak{D}}\) der Ordnung \(q\) hat, lässt sich als transitive Gruppe von Permutationen von \(q\) Symbolen darstellen.}

\emph{\(\mathfrak{C}\) und \(\mathfrak{D}\) sind zwei charakteristische Untergruppen von \(\mathfrak{H}\). Die Gruppe \(\mathfrak{C}\) der Ordnung \(p^\delta q\) wird erzeugt von allen \(p^\delta(q-1)\) Elementen von \(\mathfrak{H}\), deren Ordnung durch \(q\) theilbar ist. Die Gruppe \(\mathfrak{D}\) ist der grösste gemeinsame Divisor von allen in \(\mathfrak{H}\) enthaltenen Gruppen der Ordnung \(p^\alpha\)} \NFolio{F45}{186}\emph{und zugleich, falls es mehrere giebt, der grösste gemeinsame Divisor von irgend zwei derselben.}

\emph{Bilden die Elemente von \(\mathfrak{H}\), welche mit einer Untergruppe \(\mathfrak{Q}\) der Ordnung \(q\) vertauschbar sind, die Gruppe \(\mathfrak{H}_0\) der Ordnung \(p^{\alpha-\lambda}q\), so bilden die, welche mit jedem Elemente von \(\mathfrak{Q}\) vertauschbar sind, eine Gruppe \(\mathfrak{C}_0\) der Ordnung \(p^{\delta-\lambda}q\), die der grösste gemeinsame Divisor von \(\mathfrak{C}\) und \(\mathfrak{H}_0\) ist. Die Gruppe \(\mathfrak{C}_0\) wird gebildet von den mit \(\mathfrak{Q}\) vertauschbaren Elementen von \(\mathfrak{C}\). Sie wird erzeugt von den \(p^{\delta-\lambda}(q-1)\) Elementen von \(\mathfrak{H}_0\), deren Ordnung durch \(q\) theilbar ist. Ihre invariante Untergruppe \(\mathfrak{D}_0\) der Ordnung \(p^{\delta-\lambda}\) ist der grösste gemeinsame Divisor von \(\mathfrak{D}\) und \(\mathfrak{H}_0\). Umgekehrt ist \(\mathfrak{D}\) (und ebenso \(\mathfrak{C}\)) das kleinste gemeinschaftliche Vielfache aller mit \(\mathfrak{D}_0\) (oder \(\mathfrak{C}_0\)) conjugirten Gruppen. Ist \(\lambda > 0\), so ist}
\[p^\lambda + q - 1 \equiv 0 \pmod{p^{\alpha-\delta}q}, \qquad \lambda \geq 2(\alpha-\delta), \qquad 3\delta \geq 2\alpha,\]
\emph{und zwar kann die Gleichheit nur dann eintreten, wenn}
\[p = 2, \qquad q = 2^{\alpha-\delta} + 1\]
\emph{ist.}

\emph{Die \(p^\lambda(q-1)\) Elemente von \(\mathfrak{H}\), deren Ordnung gleich \(q\) ist, zerfallen in \((q-1) : p^{\alpha-\delta}\) Classen von je \(p^{\alpha+\lambda-\delta}\) conjugirten Elementen und erzeugen eine in \(\mathfrak{C}\) enthaltene Gruppe \(\mathfrak{L}\) der Ordnung \(p^\mu q\). Sie enthält eine invariante Untergruppe \(\mathfrak{M}\) der Ordnung \(p^\mu\), die der grösste gemeinsame Divisor von \(\mathfrak{D}\) und \(\mathfrak{L}\) ist. \(\mathfrak{L}\) und \(\mathfrak{M}\) sind charakteristische Untergruppen von \(\mathfrak{H}\). Jede invariante Untergruppe von \(\mathfrak{H}\), deren Ordnung gleich \(p^\gamma q\) ist, ist durch \(\mathfrak{M}\) theilbar, und jede, deren Ordnung gleich \(p^\gamma\) ist, ist in \(\mathfrak{D}\) enthalten. Ist \(\gamma\) irgend eine Zahl zwischen \(\alpha\) und \(\mu\), so hat \(\mathfrak{H}\) eine invariante Untergruppe der Ordnung \(p^\gamma q\). Das kleinste gemeinschaftliche Vielfache von \(\mathfrak{M}\) und \(\mathfrak{H}_0\) ist \(\mathfrak{M}\mathfrak{H}_0 = \mathfrak{H}\).}

Sei \(\mathfrak{A}\) eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(p^\alpha\). Ist \(\mathfrak{A}\) nicht eine invariante Untergruppe von \(\mathfrak{H}\), so enthält \(\mathfrak{H}\) \(q\) verschiedene Gruppen der Ordnung \(p^\alpha\). Unter diesen wähle man zwei so aus, dass die Ordnung \(p^\delta\) ihres grössten gemeinsamen Divisors möglichst gross ist.

Ist \(\delta = 0\), sind also je zwei jener \(q\) Gruppen theilerfremd, so enthält \(\mathfrak{H}\) genau \((p^\alpha-1)q\) Elemente, deren Ordnung eine Potenz von \(p\) ist, und mithin nur \(q\) andere Elemente. Daher hat \(\mathfrak{H}\) eine invariante Untergruppe \(\mathfrak{C}\) der Ordnung \(q\).

In jedem Falle bilden die mit \(\mathfrak{D}\) vertauschbaren Elemente von \(\mathfrak{H}\) eine Gruppe \(\mathfrak{D}'\), deren Ordnung \(p^\beta q\) durch \(q\) theilbar ist, da sie nach \Go{de-F45-s3}{§. 3} nicht eine Potenz von \(p\) sein kann. Diese enthält mehr als eine Gruppe \(\mathfrak{B}\) der Ordnung \(p^\beta\), also genau \(q\). Folglich giebt es in \(\mathfrak{H}\) genau \(q\) Gruppen \(\mathfrak{A}\), die durch \(\mathfrak{D}\) theilbar sind. Da aber \(\mathfrak{H}\) nicht mehr als \(q\) Gruppen \(\mathfrak{A}\) der Ordnung \(p^\alpha\) enthält, so ist \(\mathfrak{D}\) der grösste gemeinsame Divisor aller dieser Gruppen und zugleich, weil \(\delta\) ein Maximum ist, der grösste gemeinsame Divisor von je zwei derselben \NFolio{F45}{187}\Fn{Daher zerfallen die Elemente von \(\mathfrak{H}\) (modd. \(\mathfrak{A}\), \(\mathfrak{A}\)) in \(1+\frac{q-1}{p^{\alpha-\delta}}\) Classen. Sie können repraesentirt werden durch das Hauptelement \(E\) und die Elemente
\[Q^{g^{\varrho}} \qquad \left(\varrho = 0, 1, \cdots \quad \frac{q-1}{p^{\alpha-\delta}}-1\right),\]
wo \(Q\) irgend ein Element der Ordnung \(q\) und \(g\) eine primitive Wurzel der Primzahl \(q\) ist. Die letzteren Elemente repraesentiren auch die \((q-1):p^{\alpha-\delta}\) Classen conjugirter Elemente, in welche die in \(\mathfrak{H}\) enthaltenen Elemente der Ordnung \(q\) zerfallen.}. Der grösste gemeinsame Divisor \(\mathfrak{D}\) von allen mit \(\mathfrak{A}\) conjugirten Gruppen ist aber eine invariante Untergruppe von \(\mathfrak{H}\). Demnach ist \(\mathfrak{D}' = \mathfrak{H}\) und \(\beta = \alpha\).

Die Gruppe \(\frac{\mathfrak{H}}{\mathfrak{D}}\) enthält die \(q\) Gruppen \(\frac{\mathfrak{A}}{\mathfrak{D}}\) der Ordnung \(p^{\alpha-\delta}\), von denen je zwei theilerfremd sind, hat also eine invariante Untergruppe \(\frac{\mathfrak{C}}{\mathfrak{D}}\) der Ordnung \(q\). Folglich hat \(\mathfrak{H}\) eine invariante Untergruppe \(\mathfrak{C}\) der Ordnung \(p^{\delta}q\) und ist aus den Gruppen \(\frac{\mathfrak{H}}{\mathfrak{C}}\), \(\frac{\mathfrak{C}}{\mathfrak{D}}\) und \(\mathfrak{D}\) zusammengesetzt. Da die Ordnungen \(p^{\alpha-\delta}\), \(q\) und \(p^{\delta}\) dieser drei Gruppen Potenzen von Primzahlen sind, so ist die Gruppe \(\mathfrak{H}\) auflösbar.

Jede invariante Untergruppe von \(\mathfrak{H} = \mathfrak{D}'\), deren Ordnung eine Potenz von \(p\) ist, muss nach \Go{de-F45-s3}{§. 3} ein Divisor von \(\mathfrak{D}\) sein; \(\mathfrak{D}\) ist die grösste invariante Untergruppe von \(\mathfrak{H}\), deren Ordnung eine Potenz von \(p\) ist, oder die in einer Gruppe \(\mathfrak{A}\) der Ordnung \(p^{\alpha}\) enthalten ist.. Daher hat die Gruppe \(\frac{\mathfrak{H}}{\mathfrak{D}}\) der Ordnung \(p^{\alpha-\delta}q\) keine invariante Untergruppe, deren Ordnung eine Potenz von \(p\) ist. Ihre Untergruppe \(\frac{\mathfrak{A}}{\mathfrak{D}}\) der Ordnung \(p^{\alpha-\delta}\) ist also durch keine invariante Untergruppe von \(\frac{\mathfrak{H}}{\mathfrak{D}}\) theilbar. Nach \Go{de-F45-s4}{§. 4} lässt sich folglich \(\frac{\mathfrak{H}}{\mathfrak{D}}\) als transitive Gruppe von Permutationen von \(q\) Symbolen darstellen. Sie ist zusammengesetzt aus der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{C}}\), deren Ordnung \(p^{\alpha-\delta}\) ein Divisor von \(q-1\) ist, und aus der invarianten Untergruppe \(\frac{\mathfrak{C}}{\mathfrak{D}}\) der Ordnung \(q\). Nach den bekannten Eigenschaften der auflösbaren Gruppen von Permutationen, deren Grad eine Primzahl \(q\) ist, besteht daher \(\frac{\mathfrak{H}}{\mathfrak{C}}\) aus den Potenzen eines Elementes der Ordnung \(p^{\alpha-\delta}\). Demnach giebt es in \(\mathfrak{H}\) ein Element, dessen Ordnung durch \(p^{\alpha-\delta}\) theilbar ist, und von dem erst die \((p^{\alpha-\delta})\)\textsuperscript{te} Potenz in \(\mathfrak{D}\) enthalten ist.

Die Gruppe \(\mathfrak{C}\) der Ordnung \(p^{\delta}q\) hat eine invariante Untergruppe \(\mathfrak{D}\) der Ordnung \(p^{\delta}\), enthält also nach I., \Go{de-F45-s2}{§. 2} genau \(p^{\delta}\) Elemente, deren Ordnung in \(p^{\delta}\) aufgeht, und mithin \(p^{\delta}(q-1)\) Elemente, deren Ordnung durch \(q\) theilbar ist. Da \(\mathfrak{D}\) der grösste gemeinsame Divisor von je zwei der \(q\) mit \(\mathfrak{A}\) conjugirten Gruppen ist, so enthält jede derselben \NFolio{F45}{188}\(p^{\alpha}-p^{\delta}\) Elemente, die in keiner der anderen und auch nicht in \(\mathfrak{D}\) vorkommen. Daher giebt es in \(\mathfrak{H}\) \((p^{\alpha}-p^{\delta})q\) Elemente, deren Ordnung in \(p^{\alpha}\) aufgeht, und die nicht in \(\mathfrak{D}\) enthalten sind, also nur noch \(p^{\delta}q\) andere Elemente, und diese bilden die Gruppe \(\mathfrak{C}\). Denn jedes Element von \(\mathfrak{C}\) ist entweder in \(\mathfrak{D}\) enthalten, oder seine Ordnung ist durch \(q\) theilbar. Folglich enthält \(\mathfrak{C}\) alle Elemente von \(\mathfrak{H}\), deren Ordnung durch \(q\) theilbar ist, und die Anzahl derselben ist \(p^{\delta}(q-1)\). Endlich ist \(\mathfrak{C}\) die von diesen Elementen erzeugte Gruppe. Denn diese ist ein Divisor von \(\mathfrak{C}\). Ist also ihre Ordnung, die durch \(q\) theilbar sein muss, \(p^{\gamma}q\), so ist \(\gamma \leq \delta\). Sie enthält eine Untergruppe der Ordnung \(p^{\gamma}\), also höchstens \(p^{\gamma}(q-1)\) Elemente, deren Ordnung durch \(q\) theilbar ist. Daher ist \(p^{\gamma}(q-1) \geq p^{\delta}(q-1)\), \(\gamma \geq \delta\) und folglich \(\gamma = \delta\).

Sei \(\mathfrak{Q}\) eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(q\). Die mit \(\mathfrak{Q}\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{H}_0\) der Ordnung \(qp^{\alpha-\lambda}\). Hat \(\mathfrak{D}_0\) und \(\delta_0\) für \(\mathfrak{H}_0\) dieselbe Bedeutung, wie \(\mathfrak{D}\) und \(\delta\) für \(\mathfrak{H}\), so enthält \(\mathfrak{H}_0\) genau \(p^{\delta_0}(q-1)\) Elemente, deren Ordnung durch \(q\) theilbar ist. Die Anzahl der verschiedenen Gruppen \(\mathfrak{Q}\) oder der ihnen entsprechenden Gruppen \(\mathfrak{H}_0\) ist \(p^{\lambda}\). Zwei verschiedene Gruppen \(\mathfrak{H}_0\) haben kein Element \(R\) gemeinsam, dessen Ordnung \(qr\) durch \(q\) theilbar ist. Denn sonst hätten sie auch das Element \(R^r = Q\) der Ordnung \(q\) gemeinsam, also auch die von den Potenzen von \(Q\) gebildete Gruppe \(\mathfrak{Q}\). Jedes Element \(R\) der Ordnung \(qr\) gehört einer der Gruppen \(\mathfrak{H}_0\) an. Denn \(R\) ist mit \(R^r = Q\) vertauschbar, also auch mit \(\mathfrak{Q}\). Folglich giebt es in \(\mathfrak{H}\) genau \(p^{\lambda}p^{\delta_0}(q-1)\) Elemente, deren Ordnung durch \(q\) theilbar ist, und da deren Anzahl gleich \(p^{\delta}(q-1)\) ist, so ist \(\delta_0 = \delta-\lambda\). Weil \(\mathfrak{C}\) alle Elemente von \(\mathfrak{H}\) enthält, deren Ordnung durch \(q\) theilbar ist, so ist die Anzahl der mit \(\mathfrak{Q}\) conjugirten Gruppen in \(\mathfrak{C}\) gleich \(p^{\lambda}\). Folglich bilden die mit \(\mathfrak{Q}\) vertauschbaren Elemente von \(\mathfrak{C}\) eine Gruppe \(\mathfrak{C}_0\) der Ordnung \(p^{\delta_0}q\), die der grösste gemeinsame Divisor von \(\mathfrak{C}\) und \(\mathfrak{H}_0\) ist. Sie enthält alle Elemente von \(\mathfrak{H}_0\), deren Ordnung durch \(q\) theilbar ist, steht also zu \(\mathfrak{H}_0\) in derselben Beziehung wie \(\mathfrak{C}\) zu \(\mathfrak{H}\).

Die Gruppe \(\mathfrak{C}_0\) der Ordnung \(p^{\delta_0}q\) hat eine invariante Untergruppe \(\mathfrak{D}_0\) der Ordnung \(p^{\delta_0}\) und eine invariante Untergruppe \(\mathfrak{Q}\) der Ordnung \(q\). Nach Satz VI., \Go{de-F45-s1}{§. 1} ist daher jedes Element von \(\mathfrak{D}_0\), also auch jedes von \(\mathfrak{C}_0\) mit jedem Elemente \(Q\) von \(\mathfrak{Q}\) vertauschbar. Umgekehrt gehört der Gruppe \(\mathfrak{C}_0\) jedes Element \(R\) von \(\mathfrak{H}\) an, das mit einem in \(\mathfrak{Q}\) enthaltenen Elemente \(Q\) der Ordnung \(q\) vertauschbar ist. Denn zunächst ist \(R\) ein Element von \(\mathfrak{H}_0\), weil \(R\) mit \(\mathfrak{Q}\) vertauschbar ist. Ist die Ordnung von \(R\) durch \(q\) theilbar, so gehört \(R\) auch der Gruppe \(\mathfrak{C}\) an, also auch dem grössten gemeinsamen Divisor \(\mathfrak{C}_0\) von \(\mathfrak{C}\) und \(\mathfrak{H}_0\). Ist die Ordnung von \(R\) nicht durch \(q\) \NFolio{F45}{189}theilbar, so ist es die von \(QR\), da \(R\) mit \(Q\) vertauschbar ist. Mithin gehört \(QR\), also auch \(R\), der Gruppe \(\mathfrak{C}_0\) an. Demnach besteht \(\mathfrak{C}_0\) aus allen Elementen von \(\mathfrak{H}\), die mit \(Q\) vertauschbar sind. Ist aber in einer Gruppe \(\mathfrak{H}\) der Ordnung \(p^{\alpha}q\) die Anzahl der mit \(Q\) vertauschbaren Elemente gleich \(p^{\delta-\lambda}q\), so ist die Anzahl der mit \(Q\) (in Bezug auf \(\mathfrak{H}\)) conjugirten Elemente gleich \(p^{\alpha}q:p^{\delta-\lambda}q = p^{\alpha-\delta+\lambda}\). Die \(p^{\lambda}(q-1)\) Elemente von \(\mathfrak{H}\), deren Ordnung gleich \(q\) ist, zerfallen also in \((q-1):p^{\alpha-\delta}\) Classen von conjugirten Elementen.

Nach Satz VIII., \Go{de-F45-s2}{§. 2} ist
\[p^{\lambda} \equiv 1 \pmod{q}, \qquad q \equiv 1 \pmod{p^{\alpha-\delta}}.\]
Ist \(\lambda > 0\), so ist folglich \(p^{\lambda} > q \geq p^{\alpha-\delta}+1\), also \(\lambda > \alpha-\delta\). Nun ist \(p^{\lambda} = 1+qu\), und \(u \equiv -1 \pmod{p^{\alpha-\delta}}\), also \(u = -1+p^{\alpha-\delta}v\), wo \(v \geq 1\) ist, mithin
\[p^{\lambda}-1 = q(p^{\alpha-\delta}v-1) \geq (p^{\alpha-\delta}+1)(p^{\alpha-\delta}-1),\]
folglich \(\lambda \geq 2(\alpha-\delta)\) und \(\delta \geq \lambda \geq 2\alpha-2\delta\). Die Gleichheit kann in diesen Relationen nur dann eintreten, wenn \(q = p^{\alpha-\delta}+1\) ist, also da \(q\) ungerade ist, wenn \(p = 2\) ist. Ist \(3\delta < 2\alpha\), so ist \(\lambda = 0\), also \(\mathfrak{Q}\) eine invariante Untergruppe von \(\mathfrak{H}\).

Erzeugen die \(p^{\lambda}(q-1)\) Elemente von \(\mathfrak{H}\), deren Ordnung gleich \(q\) ist, die Gruppe \(\mathfrak{L}\) der Ordnung \(p^{\mu}q\), so ist \(\mathfrak{L}\) eine charakteristische Untergruppe von \(\mathfrak{H}\) und ein Divisor von \(\mathfrak{C}\), also ist \(\lambda \leq \mu \leq \delta\). Ist \(\mathfrak{M}\) eine in \(\mathfrak{L}\) enthaltene Gruppe der Ordnung \(p^{\mu}\), so ist \(\mathfrak{M}\) auch in \(\mathfrak{C}\) enthalten, also nach I., \Go{de-F45-s2}{§. 2} auch in \(\mathfrak{D}\), weil \(\mathfrak{C}\) nur diese eine Untergruppe der Ordnung \(p^{\delta}\) hat. Daher ist \(\mathfrak{M}\) der grösste gemeinsame Divisor der beiden Gruppen \(\mathfrak{L}\) und \(\mathfrak{D}\), folglich ebenso wie diese, eine charakteristische Untergruppe von \(\mathfrak{H}\) und von \(\mathfrak{L}\), also die einzige in \(\mathfrak{L}\) enthaltene Gruppe der Ordnung \(p^{\mu}\). Ist \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{H}\), deren Ordnung \(p^{\gamma}q\) ist, so enthält \(\mathfrak{G}\) eine Gruppe \(\mathfrak{Q}\) der Ordnung \(q\), daher auch alle mit \(\mathfrak{Q}\) (in Bezug auf \(\mathfrak{H}\)) conjugirten Gruppen und folglich deren kleinstes gemeinschaftliches Vielfache \(\mathfrak{L}\). Die Ordnung der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{L}}\) ist \(p^{\alpha-\mu}\). Liegt also \(\gamma\) zwischen \(\alpha\) und \(\mu\), so enthält sie nach Satz VI, \Go{de-F45-s2}{§. 2} (mindestens) eine invariante Untergruppe \(\frac{\mathfrak{G}}{\mathfrak{L}}\) der Ordnung \(p^{\gamma-\mu}\). Daher hat \(\mathfrak{H}\) eine invariante Untergruppe der Ordnung \(p^{\gamma}q\). Ist aber \(\gamma < \mu\), so ist dies nicht der Fall, weil \(\mathfrak{G}\) durch \(\mathfrak{L}\) theilbar ist.

Nach Satz IX., \Go{de-F45-s2}{§. 2} ist das kleinste gemeinschaftliche Vielfache von \(\mathfrak{L}\) und \(\mathfrak{H}_0\) gleich \(\mathfrak{H} = \mathfrak{L}\mathfrak{H}_0\), und weil \(\mathfrak{L} = \mathfrak{M}\mathfrak{Q}\) und \(\mathfrak{Q}\mathfrak{H}_0 = \mathfrak{H}_0\) ist, so ist \(\mathfrak{H} = \mathfrak{M}\mathfrak{H}_0\) auch das kleinste gemeinschaftliche Vielfache von \(\mathfrak{M}\) und \(\mathfrak{H}_0\).

Die Gruppe \(\mathfrak{H}\) kann nur dann \(q\) verschiedene Gruppen \(\mathfrak{A}\) enthalten, wenn \(q \equiv 1 \pmod{p}\) ist. Wenn \(q-1\) nicht durch \(p\) theilbar ist, also immer, wenn \(q < p\) ist, muss \(\mathfrak{D} = \mathfrak{A}\), \(\delta = \alpha\) sein. Die obigen \NFolio{F45}{190}Entwicklungen lassen sich fast ohne Änderung auf den Fall ausdehnen, wo \(h = p^{\alpha}q^{\beta}\) ist und \(q \pmod{p}\) zum Exponenten \(\beta\) gehört, und führen zu dem Satze:

II. \emph{Sind \(p\) und \(q\) zwei verschiedene Primzahlen, und gehört \(q \pmod{p}\) zum Exponenten \(\beta\), so ist jede Gruppe \(\mathfrak{H}\) der Ordnung \(p^{\alpha}q^{\beta}\) auflösbar. Hat sie nicht eine invariante Untergruppe der Ordnung \(p^{\alpha}\), so ist sie zusammengesetzt aus einer Gruppe \(\frac{\mathfrak{H}}{\mathfrak{C}}\) der Ordnung \(p^{\alpha-\delta}\), einer Gruppe \(\frac{\mathfrak{C}}{\mathfrak{D}}\) der Ordnung \(q^{\beta}\) und einer Gruppe \(\mathfrak{D}\) der Ordnung \(p^{\delta}\). Jedes Element der Gruppe \(\frac{\mathfrak{C}}{\mathfrak{D}}\) hat die Ordnung \(q\), und je zwei ihrer Elemente sind vertauschbar. Die Gruppe \(\frac{\mathfrak{H}}{\mathfrak{D}}\) der Ordnung \(p^{\alpha-\delta}q^{\beta}\), die eine invariante Untergruppe \(\frac{\mathfrak{C}}{\mathfrak{D}}\) der Ordnung \(q^{\beta}\) hat, lässt sich als eine \Sperr{primitive} Gruppe von Permutationen von \(q^{\beta}\) Symbolen darstellen, die Gruppe \(\frac{\mathfrak{H}}{\mathfrak{C}}\) ist einer homogenen linearen Gruppe der Dimension \(\beta\) mit dem Modul \(q\) isomorph.}

\emph{\(\mathfrak{C}\) und \(\mathfrak{D}\) sind zwei charakteristische Untergruppen von \(\mathfrak{H}\): Die Gruppe \(\mathfrak{C}\) der Ordnung \(p^{\delta}q^{\beta}\) wird erzeugt von allen \(p^{\delta}(q^{\beta}-1)\) Elementen von \(\mathfrak{H}\), deren Ordnung durch \(q\) theilbar ist. Die Gruppe \(\mathfrak{D}\) ist der grösste gemeinsame Divisor von irgend zwei in \(\mathfrak{H}\) enthaltenen Gruppen der Ordnung \(p^{\alpha}\).}

\emph{Bilden die Elemente von \(\mathfrak{H}\), welche mit einer Untergruppe \(\mathfrak{Q}\) der Ordnung \(q^{\beta}\) vertauschbar sind, die Gruppe \(\mathfrak{H}_0\), und die, welche mit jedem Elemente von \(\mathfrak{Q}\) vertauschbar sind, die Gruppe \(\mathfrak{C}_0\), so ist \(\mathfrak{C}_0\) der grösste gemeinsame Divisor von \(\mathfrak{C}\) und \(\mathfrak{H}_0\).}

Denn die Anzahl der in \(\mathfrak{H}\) enthaltenen Gruppen \(\mathfrak{A}\) der Ordnung \(p^{\alpha}\) ist gleich \(1\) oder \(q^{\beta}\), weil es keinen anderen Divisor von \(q^{\beta}\) giebt, der \(\equiv 1 \pmod{p}\) ist. Enthält \(\mathfrak{D}'\) im letzteren Falle \(q^{\varrho}\) Gruppen \(\mathfrak{B}\), so ist \(\varrho > 0\) und \(q^{\varrho} \equiv 1 \pmod{p}\), also \(\varrho = \beta\), und daraus folgt wie oben, dass \(\mathfrak{D}' = \mathfrak{H}\) ist. Ebenso erkennt man, dass \(\mathfrak{H}\) keine Untergruppe der Ordnung \(p^{\alpha}q^{\varrho}\) hat, wo \(0 < \varrho < \beta\) ist, da auch in dieser \(\mathfrak{A}' = \mathfrak{A}\) und \(q^{\varrho} \equiv 1 \pmod{p}\) wäre. Daher hat \(\mathfrak{H}\) auch keine invariante Untergruppe \(\mathfrak{R}\) der Ordnung \(q^{\varrho}\) \((0 < \varrho < \beta)\), da sonst \(\mathfrak{A}\mathfrak{R}\) eine Untergruppe der Ordnung \(p^{\alpha}q^{\varrho}\) wäre.

Ist \(\delta = 0\), sind also je zwei der \(q^{\beta}\) Untergruppen \(\mathfrak{A}\) theilerfremd, so enthält \(\mathfrak{H}\) eine invariante Untergruppe \(\mathfrak{C}\) der Ordnung \(q^{\beta}\). Dagegen hat \(\mathfrak{H}\) keine invariante Untergruppe, deren Ordnung eine Potenz von \(p\) ist, da jede solche ein Divisor von \(\mathfrak{D}\) ist. Weil aber die Ordnung von \(\mathfrak{C}\) eine Potenz einer Primzahl ist, so bilden die Elemente von \(\mathfrak{C}\), deren Ordnung gleich \(q\) ist, und die mit jedem Elemente von \(\mathfrak{C}\) vertauschbar sind, eine Gruppe \(\mathfrak{R}\) der Ordnung \(q^{\varrho}\), wo \(\varrho > 0\) ist. Da \(\mathfrak{R}\) eine charakteristische Untergruppe von \(\mathfrak{C}\) ist, und \(\mathfrak{C}\) eine invariante Untergruppe von \(\mathfrak{H}\) ist, so ist \(\mathfrak{R}\) auch eine invariante Untergruppe von \(\mathfrak{H}\). Folglich ist \(\varrho = \beta\) und \(\mathfrak{R} = \mathfrak{C}\). Es ist also \(\mathfrak{C}\) eine Gruppe vertauschbarer Elemente der Ordnung \(q\).

\NFolio{F45}{191}Eine in \(\mathfrak{H}\) enthaltene Gruppe \(\mathfrak{A}\) der Ordnung \(p^{\alpha}\) enthält keine invariante Untergruppe von \(\mathfrak{H}\). Mit Hülfe von \(\mathfrak{A}\) lässt sich daher \(\mathfrak{H}\) als transitive Gruppe von Permutationen von \(q^{\beta}\) Symbolen darstellen, und diese Gruppe ist primitiv, weil \(\mathfrak{H}\) keine Untergruppe der Ordnung \(p^{\alpha}q^{\varrho}\) hat. Aus den bekannten Eigenschaften einer primitiven auflösbaren Gruppe vom Grade \(q^{\beta}\) ergiebt sich nicht nur das eben erhaltene Ergebniss über die Constitution der Gruppe \(\mathfrak{C}\), sondern auch die Darstellung von \(\mathfrak{H}\) durch nicht homogene und die von \(\frac{\mathfrak{H}}{\mathfrak{C}}\) durch homogene lineare Substitutionen von \(\beta\) Unbestimmten, deren Coefficienten nach dem Modul \(q\) genommene ganze Zahlen sind.

Ist \(\delta\) beliebig, aber \(<\alpha\), so sind in der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{D}}\) je zwei Untergruppen der Ordnung \(p^{\alpha-\delta}\) theilerfremd. Alle Sätze, die im Falle \(\delta=0\) über die Gruppen \(\mathfrak{H}\) und \(\mathfrak{C}\) bewiesen sind, gelten daher im allgemeinen Falle von den Gruppen \(\frac{\mathfrak{H}}{\mathfrak{D}}\) und \(\frac{\mathfrak{C}}{\mathfrak{D}}\). Auf demselben Wege gelangt man endlich noch zu dem Satze:

III. \emph{Ist \(n\) nicht durch die Primzahl \(p\) theilbar, und ist kein Divisor von \(n\) congruent \(1 \pmod{p}\), ausser \(1\) und \(n\) selbst, so hat eine Gruppe \(\mathfrak{H}\) der Ordnung \(p^{\alpha}n\) eine invariante Untergruppe \(\mathfrak{D}\) der Ordnung \(p^{\delta}\), die der grösste gemeinsame Divisor von irgend zwei in \(\mathfrak{H}\) enthaltenen Gruppen der Ordnung \(p^{\alpha}\) ist.}

\emph{Hat \(\mathfrak{H}\) nicht eine invariante Untergruppe der Ordnung \(p^{\alpha}\), so lässt sich die Gruppe \(\frac{\mathfrak{H}}{\mathfrak{D}}\) als \Sperr{primitive} Gruppe von Permutationen von \(n\) Symbolen darstellen. Ist \(n\) durch mehr als eine Primzahl theilbar, so ist \(\mathfrak{H}\) nicht auflösbar.}

Denn die Anzahl der in \(\mathfrak{H}\) enthaltenen Gruppen \(\mathfrak{A}\) der Ordnung \(p^{\alpha}\) ist gleich \(n\), und \(\mathfrak{H}\) hat keine Untergruppe der Ordnung \(p^{\alpha}m\), wo \(1<m<n\) ist (und auch keine Untergruppe der Ordnung \(p^{\beta}m\), wo \(\delta<\beta\leq\alpha\) und \(1<m<n\), und \(m\) ein Divisor von \(n\) ist). Daher hat \(\mathfrak{H}\) auch keine invariante Untergruppe der Ordnung \(m\), wo \(m\) ein echter Theiler von \(n\) ist. Ist \(\delta=0\), also \(n\equiv 1 \pmod{p^{\alpha}}\), so hat \(\mathfrak{H}\) auch keine invariante Untergruppe, deren Ordnung eine Potenz von \(p\) ist. Nun hat aber jede auflösbare Gruppe eine \Sic{f406}Untergruppe, deren Ordnung eine Potenz einer Primzahl ist (vergl. Satz IV.). Ist also \(n\) nicht eine Potenz einer Primzahl, so kann \(\mathfrak{H}\) nicht auflösbar sein. Zu demselben Ergebniss gelangt man mit Hülfe des von \textsc{Abel} (Oeuvres compl. II. p. 222, prop. 3) gefundenen Satzes, dass eine auflösbare Gruppe von Permutationen nur dann primitiv sein kann, wenn ihr Grad eine Potenz einer Primzahl ist. Ist \(\delta\) beliebig, aber \(<\alpha\), so ist demnach \(\frac{\mathfrak{H}}{\mathfrak{D}}\) nicht auflösbar, also auch \(\mathfrak{H}\) selbst.

\NFolio{F45}{192}Um eine schärfere Einsicht in den Gang der obigen Entwicklungen zu gewähren, füge ich noch folgende Bemerkung hinzu:

IV. \emph{Ist \(p^{\alpha}\) die höchste Potenz der Primzahl \(p\), die in der Ordnung einer Gruppe \(\mathfrak{H}\) aufgeht, und ist für jede Primzahl \(p\) der grösste gemeinsame Divisor aller in \(\mathfrak{H}\) enthaltenen Gruppen der Ordnung \(p^{\alpha}\) die Hauptgruppe, so ist \(\mathfrak{H}\) nicht auflösbar.}

Sei \(\mathfrak{R}\) eine von der Hauptgruppe verschiedene invariante Untergruppe von \(\mathfrak{H}\), die keine invariante Untergruppe von \(\mathfrak{H}\) enthält, ausser der Hauptgruppe und der Gruppe \(\mathfrak{R}\) selbst. Ist dann \(\mathfrak{H}\) auflösbar, so ist die Ordnung von \(\mathfrak{R}\) eine Potenz einer Primzahl, etwa \(p^{\varrho}\), wo \(\varrho>0\) ist. Sei \(p^{\alpha}\) die höchste Potenz von \(p\), die in \(h\) aufgeht, und \(\mathfrak{A}\) eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(p^{\alpha}\). Dann ist jede mit \(\mathfrak{A}\) conjugirte Gruppe, also jede in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(p^{\alpha}\) durch \(\mathfrak{R}\) theilbar, mithin auch der grösste gemeinsame Divisor \(\mathfrak{D}\) jener Gruppen. Folglich ist \(\mathfrak{D}\) von der Hauptgruppe verschieden.

\Head{\SecMark{F45-s7}{§ 7}§. 7.}
Den oben bewiesenen Satz kann man so verallgemeinern:

\emph{Sind \(p\) und \(q\) zwei verschiedene Primzahlen, ist \(m\) durch kein Quadrat und \(m\varphi(m)\) weder durch \(p\) noch durch \(q\) theilbar, so ist jede Gruppe \(\mathfrak{S}\) der Ordnung \(s=mp^{\alpha}q\) auflösbar und enthält eine invariante Untergruppe \(\mathfrak{H}\) der Ordnung \(p^{\alpha}q\), und entweder nur eine oder \(q\) Untergruppen der Ordnung \(p^{\alpha}\).}

\emph{Ist \(r\) irgend ein Divisor von \(s\), der zu \(\frac{s}{r}\) theilerfremd ist, so hat \(\mathfrak{S}\) eine Untergruppe der Ordnung \(r\).}

\emph{Die zu \(\mathfrak{H}\) gehörigen Gruppen \(\mathfrak{C}\) und \(\mathfrak{D}\) sind auch charakteristische Untergruppen von \(\mathfrak{S}\).}

\emph{Die Elemente von \(\mathfrak{S}\), die mit einer Untergruppe der Ordnung \(p^{\alpha}\) vertauschbar sind, bilden eine Gruppe der Ordnung \(mp^{\alpha}\) oder \(mp^{\alpha}q\); die Elemente von \(\mathfrak{S}\), die mit einer Untergruppe der Ordnung \(q\) vertauschbar sind, bilden eine Gruppe der Ordnung \(mp^{\alpha-\lambda}q\).}

Ist \(m=p_1p_2\cdots p_n\), so sind die Primzahlen \(p_1,\penalty300 p_2,\penalty300 \cdots p_n\), \(p\) und \(q\) alle unter einander verschieden, und keine der Zahlen \(p_1-1,\penalty300 p_2-1,\penalty300 \cdots p_n-1\) ist durch \(p\) oder \(q\) theilbar. In meiner Arbeit \emph{\Go{de-F39}{Über auflösbare Gruppen}}, Sitzungsber. 1893, deren Resultate ich im Folgenden mehrfach gebrauche, habe ich gezeigt, dass eine Gruppe \(\mathfrak{S}\) von solcher Ordnung genau \(p^{\alpha}q\) Elemente enthält, deren Ordnung in \(p^{\alpha}q\) aufgeht. Es ist zu beweisen, dass diese eine \Sperr{Gruppe} \(\mathfrak{H}\) bilden. Dann ist \(\mathfrak{H}\) eine invariante Untergruppe von \(\mathfrak{S}\). Ich setze voraus, dass dieser Satz schon bewiesen sei für Gruppen, deren Ordnung ein echter Theiler von \(s\) ist. Jeder Divisor von \(s\) ist nämlich eine Zahl derselben Form wie \(s\). Um dies einzusehen, braucht man nur die Primfactoren von \NFolio{F45}{193}\(m\) so zu ordnen, dass \(p_1<p_2<\cdots<p_n\) ist, oder allgemeiner so, dass \(p_1-1\) und \(\frac{m}{p_1}\), \(p_2-1\) und \(\frac{m}{p_1p_2}\) u. s. w. theilerfremd sind.

Sei \(\mathfrak{A}\) eine in \(\mathfrak{S}\) enthaltene Gruppe der Ordnung \(p^{\alpha}\). Die mit \(\mathfrak{A}\) vertauschbaren Elemente von \(\mathfrak{S}\) bilden eine Gruppe \(\mathfrak{A}'\) der Ordnung \(a'=ap^{\alpha}\) oder \(ap^{\alpha}q\), wo \(a\) ein Divisor von \(m\) ist. Im letzteren Falle hat \(\frac{\mathfrak{A}'}{\mathfrak{A}}\) eine Untergruppe der Ordnung \(q\), also hat \(\mathfrak{A}'\) eine Untergruppe \(\mathfrak{H}\) der Ordnung \(p^{\alpha}q\). Diese ist eine invariante Untergruppe von \(\mathfrak{H}\)\Sic{f407} und enthält als Untergruppe von \(\mathfrak{A}'\) eine invariante Untergruppe \(\mathfrak{A}\) der Ordnung \(p^{\alpha}\). Folglich ist \(\mathfrak{A}\) nach II., \Go{de-F45-s2}{§. 2} auch eine invariante Untergruppe von \(\mathfrak{S}\), und es giebt in \(\mathfrak{S}\) nur eine Untergruppe \(\mathfrak{A}\). Daher ist \(a'=s\) und \(a=m\).

Ist \(a'=ap^{\alpha}\), so enthält \(\mathfrak{S}\) genau \(\frac{s}{a'}\), also mindestens \(q\) Gruppen \(\mathfrak{A}\) der Ordnung \(p^{\alpha}\). Unter diesen wähle man zwei so aus, dass die Ordnung \(p^{\delta}\) ihres grössten gemeinsamen Divisors \(\mathfrak{D}\) möglichst gross ist.

Ist \(\delta=0\), sind also je zwei jener Gruppen \(\mathfrak{A}\) theilerfremd, so enthalten sie, da ihre Anzahl \(\geq q\) ist, zusammen mindestens \((p^{\alpha}-1)q\) Elemente, deren Ordnung in \(p^{\alpha}\) aufgeht. Daher enthält \(\mathfrak{S}\) höchstens \(q\) Elemente der Ordnung \(q\), hat also eine invariante Untergruppe \(\mathfrak{Q}\) der Ordnung \(q\), und enthält auch nicht mehr als \(q\) Gruppen \(\mathfrak{A}\), so dass \(a=m\) ist. Die Gruppe \(\frac{\mathfrak{S}}{\mathfrak{Q}}\) der Ordnung \(mp^{\alpha}\) hat eine invariante Untergruppe \(\frac{\mathfrak{H}}{\mathfrak{Q}}\) der Ordnung \(p^{\alpha}\), und mithin hat \(\mathfrak{S}\) selbst eine invariante Untergruppe \(\mathfrak{H}\) der Ordnung \(p^{\alpha}q\).

Sei nun \(\delta>0\). Die mit \(\mathfrak{D}\) vertauschbaren Elemente von \(\mathfrak{S}\) bilden eine Gruppe \(\mathfrak{D}'\) der Ordnung \(d'=bp^{\beta}\) oder \(bp^{\beta}q\), wo \(b\) ein Divisor von \(m\) ist. Diese enthält nicht eine invariante Untergruppe \(\mathfrak{B}\) der Ordnung \(p^{\beta}\), und daher kann nicht \(d'=bp^{\beta}\) sein.

Die Ordnung \(bp^{\beta-\delta}q\) der Gruppe \(\frac{\mathfrak{D}'}{\mathfrak{D}}\) ist ein echter Theiler von \(s\). Sie hat daher eine invariante Untergruppe der Ordnung \(p^{\beta-\delta}q\), und folglich hat \(\mathfrak{D}'\) eine invariante Untergruppe \(\mathfrak{H}\) der Ordnung \(p^{\beta}q\). Diese hat nicht eine invariante Untergruppe \(\mathfrak{B}\) der Ordnung \(p^{\beta}\), weil sonst \(\mathfrak{B}\) nach II., \Go{de-F45-s2}{§. 2} eine invariante Untergruppe von \(\mathfrak{D}'\) wäre. Mithin enthält \(\mathfrak{H}\) \(q\) verschiedene Gruppen \(\mathfrak{B}\), und \(\mathfrak{D}'\) ebenso viele, weil alle Elemente von \(\mathfrak{D}'\), deren Ordnung in \(p^{\beta}q\) aufgeht, in \(\mathfrak{H}\) enthalten sind. Folglich giebt es in \(\mathfrak{S}\) genau \(q\) Gruppen \(\mathfrak{A}\) der Ordnung \(p^{\alpha}\), die durch \(\mathfrak{D}\) theilbar sind, und \(\mathfrak{D}\) ist auch der grösste gemeinsame Divisor von je zwei jener \(q\) Gruppen. Daher enthalten sie zusammen \((p^{\alpha}-p^{\delta})q\) Elemente, die nicht der Gruppe \(\mathfrak{D}\) angehören. Da \(\mathfrak{D}\) auch der grösste gemeinsame Divisor von je zwei der \(q\) Gruppen \(\mathfrak{B}\) ist, \NFolio{F45}{194}so hat \(\mathfrak{H}\) eine invariante Untergruppe \(\mathfrak{C}\) der Ordnung \(p^{\delta}q\), welche die invariante Untergruppe \(\mathfrak{D}\) enthält und ausserdem noch \(p^{\delta}(q-1)\) Elemente, deren Ordnung durch \(q\) theilbar ist. Mithin sind die \(p^{\delta}q\) Elemente der Gruppe \(\mathfrak{C}\) verschieden von den oben definirten \((p^{\alpha}-p^{\delta})q\) Elementen, deren Ordnung in \(p^{\alpha}\) aufgeht, und bilden mit ihnen zusammen die sämmtlichen \(p^{\alpha}q\) Elemente von \(\mathfrak{S}\), deren Ordnung in \(p^{\alpha}q\) aufgeht. Folglich giebt es in \(\mathfrak{S}\) nicht mehr als jene \(p^{\delta}(q-1)\) Elemente, deren Ordnung durch \(q\) theilbar ist und in \(p^{\alpha}q\) aufgeht. Die von diesen erzeugte Gruppe \(\mathfrak{C}\) ist demnach eine invariante Untergruppe von \(\mathfrak{S}\) und ebenso nach II., \Go{de-F45-s2}{§. 2} die Gruppe \(\mathfrak{D}\). Mithin ist \(\mathfrak{D}'=\mathfrak{S}\), \(d'=s\), \(\beta=\alpha\), \(b=m\).

Die Gruppe \(\mathfrak{H}\) der Ordnung \(p^{\alpha}q\) enthält alle Elemente von \(\mathfrak{S}\), deren Ordnung in \(p^{\alpha}q\) aufgeht, also alle Untergruppen \(\mathfrak{A}\) der Ordnung \(p^{\alpha}\). Daher giebt es in \(\mathfrak{S}\) genau \(q\) Gruppen \(\mathfrak{A}\), und es ist
\[a'=\frac{s}{q}=mp^{\alpha}.\]
Ebenso enthält \(\mathfrak{H}\) alle Elemente von \(\mathfrak{S}\), deren Ordnung gleich \(q\) ist, mithin alle Untergruppen \(\mathfrak{Q}\) der Ordnung \(q\). Ihre Anzahl ist also ein Divisor von \(p^{\alpha}\), etwa \(p^{\lambda}\). Bilden folglich die mit \(\mathfrak{Q}\) vertauschbaren Elemente von \(\mathfrak{S}\) eine Gruppe \(\mathfrak{S}_0\), so ist deren Ordnung \(s_0=mp^{\alpha-\lambda}q\).

Ist \(r\) ein Divisor von \(s\), der zu \(\frac{s}{r}\) theilerfremd ist, so enthält \(\mathfrak{S}\) mindestens eine Untergruppe der Ordnung \(r\): Ich setze voraus, dass auch dieser Satz schon für alle Gruppen bewiesen ist, deren Ordnung ein echter Theiler von \(s\) ist. Sei \(p_1<p_2<\cdots<p_n\).

Ist \(r\) nicht durch \(q\) theilbar, so sei \(p_{\lambda}\) die letzte der Zahlen \(p_1,\penalty300 p_2,\penalty300 \cdots p_n\) und \(p_{n+1}=p^{\alpha}\), die in \(r\) aufgeht, und \(\mathfrak{P}\) eine in \(\mathfrak{S}\) enthaltene Gruppe der Ordnung \(p_{\lambda}\). Die mit \(\mathfrak{P}\) vertauschbaren Elemente von \(\mathfrak{S}\) bilden eine Gruppe \(\mathfrak{P}'\), deren Ordnung nach der oben citirten Arbeit durch \(p_1p_2\cdots p_{\lambda}\) theilbar, also gleich \(p_1p_2\cdots p_{\lambda}c\) ist. Nach der gemachten Voraussetzung enthält \(\frac{\mathfrak{P}'}{\mathfrak{P}}\) eine Gruppe der Ordnung \(\frac{r}{p_{\lambda}}\), also \(\mathfrak{P}'\) eine Gruppe der Ordnung \(r\).

Ist \(r\) durch \(p^{\alpha}q\) theilbar, so enthält \(\frac{\mathfrak{S}}{\mathfrak{H}}\) eine Gruppe der Ordnung \(\frac{r}{p^{\alpha}q}\), also \(\mathfrak{S}\) eine Gruppe der Ordnung \(r\).

Ist endlich \(r\) durch \(q\), aber nicht durch \(p\) theilbar, so enthält die Gruppe \(\frac{\mathfrak{S}_0}{\mathfrak{Q}}\) eine Gruppe der Ordnung \(\frac{r}{q}\), also \(\mathfrak{S}_0\) eine Gruppe der Ordnung \(r\).

\selectlanguage{german}\frenchspacing
\UnitStart{F46}{1}{1895b. Verallgemeinerung des Sylowschen Satzes}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1895, pp.~981–993}
\NFolio{F46}{981}\ChapTitle{Verallgemeinerung des \textsc{Sylow}'schen Satzes.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Jede endliche Gruppe, deren Ordnung durch die Primzahl \(p\) theilbar ist, enthält Elemente der Ordnung \(p\). (\textsc{Cauchy}, \emph{Mémoire sur les arrangements que l'on peut former avec des lettres données.} Exercices d'analyse et de physique Mathématique, tome III, §. XII pag. 250.) Die Anzahl derselben ist, wie ich hier zeigen werde, stets eine Zahl der Form \((p-1)(np+1)\). Aus jenem Satze hat \textsc{Sylow} den allgemeineren hergeleitet, dass eine Gruppe, deren Ordnung \(h\) durch \(p^{\varkappa}\) theilbar ist, Untergruppen der Ordnung \(p^{\varkappa}\) besitzen muss. (\emph{Théorèmes sur les groupes de substitutions}, Math. Ann. Bd. V.) Einen einfachen Beweis dafür habe ich in meiner Arbeit \emph{\Go{de-F33}{Neuer Beweis des \textsc{Sylow}'schen Satzes}}, \textsc{Crelle}'s Journal Bd. 100, gegeben. Die Anzahl dieser Untergruppen muss, wie ich hier zeigen werde, immer \(\equiv 1 \pmod{p}\) sein. Ist \(p^{\lambda}\) die höchste in \(h\) enthaltene Potenz von \(p\), so hat \textsc{Sylow} diesen Satz nur für den Fall bewiesen, dass \(\varkappa = \lambda\) ist. Dann sind je zwei in \(\mathfrak{H}\) enthaltene Gruppen der Ordnung \(p^{\lambda}\) conjugirt, und ihre Anzahl \(np+1\) ist ein Divisor von \(h\), während dies für \(\varkappa < \lambda\) im Allgemeinen nicht eintrifft. Die angeführten Ergebnisse erhalte ich auf einem neuen Wege aus einem Satze der Gruppentheorie, der bisher noch nicht bemerkt zu sein scheint:

\emph{In einer Gruppe der Ordnung \(h\) ist die Anzahl der Elemente, deren Ordnung in \(g\) aufgeht, durch den grössten gemeinsamen Divisor von \(g\) und \(h\) theilbar.}

\Head{\SecMark{F46-s1}{§ 1}§. 1.}
Ist \(p\) eine Primzahl, so hat eine Gruppe \(\mathfrak{P}\) der Ordnung \(p^{\lambda}\) eine Reihe von invarianten Untergruppen (Hauptreihe) \(\mathfrak{P}_1,\penalty300  \mathfrak{P}_2,\penalty300  \ldots \mathfrak{P}_{\lambda-1}\) der Ordnungen \(p, p^2 \ldots p^{\lambda-1}\), von denen jede in der folgenden enthalten ist. Dies Resultat leitet \textsc{Sylow} (a. a. O. S. 588) aus dem Satze ab:

I. \emph{Jede Gruppe der Ordnung \(p^{\lambda}\) enthält ein invariantes Element der Ordnung \(p\).}

Ein \emph{invariantes Element einer Gruppe} \(\mathfrak{H}\) ist ein Element von \(\mathfrak{H}\), das mit jedem Element von \(\mathfrak{H}\) vertauschbar ist. Enthält \(\mathfrak{P}\) das invariante \NFolio{F46}{982}Element \(P\) der Ordnung \(p\), so bilden die Potenzen von \(P\) eine invariante Untergruppe \(\mathfrak{P}_1\) von \(\mathfrak{P}\), deren Ordnung \(p\) ist. Ebenso hat \(\frac{\mathfrak{P}}{\mathfrak{P}_1}\) eine invariante Untergruppe \(\frac{\mathfrak{P}_2}{\mathfrak{P}_1}\) der Ordnung \(p\), also hat \(\mathfrak{P}\) eine invariante Untergruppe \(\mathfrak{P}_2\) der Ordnung \(p^2\), welche \(\mathfrak{P}_1\) enthält, u. s. w. Ich habe in meiner Arbeit \emph{\Go{de-F34}{Über die Congruenz nach einem aus zwei endlichen Gruppen gebildeten Doppelmodul}}, \textsc{Crelle}'s Journal Bd. 101 (\Go{de-F34-s3}{§. 3}, IV) zu jenem Theorem die folgende Bemerkung gefügt:

II. \emph{Jede in einer Gruppe der Ordnung \(p^{\lambda}\) enthaltene Gruppe der Ordnung \(p^{\lambda-1}\) ist eine invariante Untergruppe.}

Andere Beweise dafür habe ich in meiner Arbeit \emph{\Go{de-F45}{Über endliche Gruppen}}, Sitzungsberichte 1895 (\Go{de-F45-s2}{§. 2}, III, IV, V; \Go{de-F45-s4}{§. 4}, II) entwickelt. Aus dem Satze I kann man dies auf folgende Weise erhalten: Sei \(\mathfrak{H}\) eine Gruppe der Ordnung \(p^{\lambda}\), \(\mathfrak{G}\) eine Untergruppe der Ordnung \(p^{\lambda-1}\), \(P\) ein invariantes Element von \(\mathfrak{H}\), dessen Ordnung \(p\) ist, und \(\mathfrak{P}\) die Gruppe der Potenzen von \(\mathfrak{P}\)\Sic{f408}. Ist \(\mathfrak{G}\) durch \(\mathfrak{P}\) theilbar, so ist \(\frac{\mathfrak{G}}{\mathfrak{P}}\) eine invariante Untergruppe von \(\frac{\mathfrak{H}}{\mathfrak{P}}\), weil man den Satz II für Gruppen, deren Ordnung kleiner als \(p^{\lambda}\) ist, schon als bewiesen annehmen kann. Mithin ist auch \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{H}\). Ist \(\mathfrak{G}\) nicht durch \(\mathfrak{P}\) theilbar, so ist \(\mathfrak{H} = \mathfrak{G}\mathfrak{P}\), oder es kann jedes Element von \(\mathfrak{H}\) auf die Form \(H = GP^{\nu}\) gebracht werden, wo \(G\) ein Element von \(\mathfrak{G}\) ist. Nun ist \(G\) mit \(\mathfrak{G}\) vertauschbar, und \(P\) sogar mit jedem Elemente von \(\mathfrak{G}\). Mithin ist auch \(H\) mit \(\mathfrak{G}\) vertauschbar.

Das Eingangs erwähnte Theorem lässt sich noch nach einer anderen Richtung hin vervollständigen:

III. \emph{Jede invariante Untergruppe der Ordnung \(p\) von einer Gruppe der Ordnung \(p^{\lambda}\) besteht aus den Potenzen eines invarianten Elementes.}

Sei \(\mathfrak{H}\) eine Gruppe der Ordnung \(p^{\lambda}\), \(\mathfrak{P}\) eine invariante Untergruppe der Ordnung \(p\). Ist \(Q\) irgend ein Element von \(\mathfrak{H}\) und \(q = p^{\varkappa}\) seine Ordnung, so bilden die Potenzen von \(Q\) eine in \(\mathfrak{H}\) enthaltene Gruppe \(\mathfrak{Q}\) der Ordnung \(q\). Ist \(\mathfrak{P}\) ein Divisor von \(\mathfrak{Q}\), so ist jedes Element \(P\) von \(\mathfrak{P}\) eine Potenz von \(Q\), also mit \(Q\) vertauschbar. Ist \(\mathfrak{P}\) nicht ein Divisor von \(\mathfrak{Q}\), so sind \(\mathfrak{P}\) und \(\mathfrak{Q}\) theilerfremd. \(\mathfrak{P}\) ist mit jedem Elemente von \(\mathfrak{H}\), also auch mit jedem von \(\mathfrak{Q}\) vertauschbar. Daher ist \(\mathfrak{P}\mathfrak{Q}\) eine Gruppe der Ordnung \(p^{\varkappa+1}\), und \(\mathfrak{P}\) ist eine invariante Untergruppe derselben. Nach dem Satze II ist aber auch \(\mathfrak{Q}\) eine solche. Mithin ist \(P\) mit \(Q\) vertauschbar nach dem Satze:

IV. \emph{Ist jede der beiden theilerfremden Gruppen \(\mathfrak{A}\) und \(\mathfrak{B}\) mit jedem Elemente der andern vertauschbar, so ist auch jedes Element von \(\mathfrak{A}\) mit jedem Elemente von \(\mathfrak{B}\) vertauschbar.}

\NFolio{F46}{983}Denn ist \(A\) ein Element von \(\mathfrak{A}\) und \(B\) ein Element von \(\mathfrak{B}\), so ist das Element
\[A(BA^{-1}B^{-1}) = (ABA^{-1})B^{-1}\]
sowohl in \(\mathfrak{A}\) als auch in \(\mathfrak{B}\) enthalten, und ist daher das Hauptelement \(E\).

Ich will den Satz III noch auf eine zweite Art beweisen: Ist \(Q^{-1}PQ = P^a\), so ist \(Q^{-q}PQ^q = P^{a^q}\). Ist also \(Q^q = E\), so ist \(a^q \equiv 1 \pmod{p}\). Nun ist \(a^{p-1} \equiv 1 \pmod{p}\), also da \(q\) und \(p-1\) theilerfremd sind, auch \(a \equiv 1 \pmod{p}\), und mithin \(PQ = QP\).

Endlich ergiebt sich der Satz drittens aus dem allgemeineren Satze:

V. \emph{Jede invariante Untergruppe einer Gruppe \(\mathfrak{H}\) der Ordnung \(p^{\lambda}\) enthält ein invariantes Element von \(\mathfrak{H}\), dessen Ordnung \(p\) ist.}

Man theile die Elemente von \(\mathfrak{H}\) in Classen conjugirter Elemente (conjugirt in Bezug auf \(\mathfrak{H}\)). Besteht eine Classe aus nur einem Element, so ist dies ein invariantes, und umgekehrt bildet jedes invariante Element von \(\mathfrak{H}\) für sich eine Classe. Sei \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{H}\) und \(p^{\varkappa}\) ihre Ordnung. Enthält dann die Gruppe \(\mathfrak{G}\) ein Element einer Classe, so enthält sie alle Elemente derselben. Man wähle aus jeder der \(n\) in \(G\)\Sic{f409} enthaltenen Classen ein Element aus, \(G_1,\penalty300  G_2,\penalty300  \ldots G_n\). Bilden die mit \(G_{\nu}\) vertauschbaren Elemente von \(\mathfrak{H}\) eine Gruppe der Ordnung \(p^{\lambda_{\nu}}\), so ist die Anzahl der mit \(G_{\nu}\) conjugirten Elemente von \(\mathfrak{H}\), also die Anzahl der Elemente der durch \(G_{\nu}\) repraesentirten Classe, gleich \(p^{\lambda-\lambda_{\nu}}\) (\textsc{Crelle}'s Journal Bd. 100 S. 181). Daher ist
\[p^{\varkappa} = p^{\lambda-\lambda_1} + p^{\lambda-\lambda_2} + \cdots + p^{\lambda-\lambda_n}.\]

Ist \(G_1\) das Hauptelement \(E\), so ist \(\lambda = \lambda_1\). Daher können die letzten \(n-1\) Glieder auf der rechten Seite dieser Gleichung nicht alle durch \(p\) theilbar sein. Es muss daher noch einen Index \(\nu > 1\) geben, für den \(\lambda_{\nu} = \lambda\) ist. Dann ist \(G_{\nu}\) ein invariantes Element von \(\mathfrak{H}\), dessen Ordnung \(p^{\mu} > 1\) ist, und die \(p^{\mu-1}\)te Potenz von \(G_{\nu}\) ist ein in \(\mathfrak{G}\) enthaltenes invariantes Element von \(\mathfrak{H}\) der Ordnung \(p\).

\Head{\SecMark{F46-s2}{§ 2}§. 2.}
I. \emph{Sind \(a\) und \(b\) relative Primzahlen, so kann ein Element der Ordnung \(ab\) stets und nur in einer Weise als Product von zwei Elementen dargestellt werden, deren Ordnungen \(a\) und \(b\) sind, und die mit einander vertauschbar sind.}

Sind \(A\) und \(B\) zwei mit einander vertauschbare Elemente, deren Ordnungen \(a\) und \(b\) relative Primzahlen sind, so hat \(AB = C\) die Ordnung \(ab\). Sei umgekehrt \(C\) irgend ein Element der Ordnung \(ab\). Bestimmt man dann die ganzen Zahlen \(x\) und \(y\) so, dass \(ax + by = 1\) \NFolio{F46}{984}wird, und setzt man \(ax = \beta\), \(by = \alpha\), so ist \(C = C^{\alpha}C^{\beta}\), und \(C^{\alpha}\) hat, da \(y\) zu \(a\) theilerfremd ist, die Ordnung \(a\), und \(C^{\beta}\) die Ordnung \(b\). (\textsc{Cauchy}, a. a. O. §. V, pag. 179.) Sei nun auch \(C = AB\), wo \(A\) und \(B\) die Ordnungen \(a\) und \(b\) haben und mit einander vertauschbar sind. Dann ist \(C^{\alpha} = A^{\alpha}B^{\alpha}\), \(B^{\alpha} = B^{by} = E\), \(A^{\alpha} = A^{1-\beta} = A\), also \(A = C^{\alpha}\) und \(B = C^{\beta}\). Als Potenzen von \(C\) gehören \(A\) und \(B\) jeder Gruppe an, der \(C\) angehört.

II. \emph{Ist die Ordnung einer Gruppe durch \(n\) theilbar, so ist die Anzahl derjenigen Elemente der Gruppe, deren Ordnung in \(n\) aufgeht, ein Vielfaches von \(n\).}

Sei \(\mathfrak{H}\) eine Gruppe der Ordnung \(h\) und \(n\) ein Divisor von \(h\). Für jede Gruppe, deren Ordnung \(h' < h\) ist, und für jeden Divisor \(n'\) von \(h'\) setze ich den Satz als bewiesen voraus. Die Anzahl der Elemente von \(\mathfrak{H}\), deren Ordnung in \(n\) aufgeht, ist, falls \(n = h\) ist, gleich \(n\). Ist also \(n < h\), so kann ich annehmen, der Satz sei bereits bewiesen für jeden Divisor von \(h\), der \(> n\) ist. Ist dann \(p\) eine in \(\frac{h}{n}\) aufgehende Primzahl, so ist die Anzahl der Elemente von \(h\)\Sic{f410}, deren Ordnung in \(np\) aufgeht, durch \(np\) theilbar, also auch durch \(n\). Sei \(np = p^{\lambda}r\), wo \(r\) nicht durch \(p\) theilbar ist und \(\lambda \geq 1\) ist. Sei \(\mathfrak{K}\) der Complex derjenigen Elemente von \(\mathfrak{H}\), deren Ordnung in \(np\), aber nicht in \(n\) aufgeht, also durch \(p^{\lambda}\) theilbar ist, und sei \(k\) die Ordnung dieses Complexes. Dann ist nur noch zu zeigen, dass die Zahl \(k\), falls sie von Null verschieden ist, durch \(n\) theilbar ist. Zu dem Zweck beweise ich, dass \(k\) durch \(p^{\lambda-1}\) und durch \(r\) theilbar ist.

Ich theile die Elemente von \(\mathfrak{K}\) in Systeme, indem ich zwei Elemente zu demselben System rechne, wenn jedes eine Potenz des anderen ist. Alle Elemente eines Systems haben dieselbe Ordnung \(m\). Ihre Anzahl ist \(\varphi(m)\). Durch jedes seiner Elemente \(A\) ist das System vollständig bestimmt, es wird gebildet von den Elementen \(A^{\mu}\), wo \(\mu\) die \(\varphi(m)\) Zahlen durchläuft, die \(< m\) und relativ prim zu \(m\) sind. Ist \(A\) ein Element des Complexes \(\mathfrak{K}\), so gehören auch alle Elemente des durch \(A\) repraesentirten Systems dem Complexe \(\mathfrak{K}\) an. Dann ist die Ordnung \(m\) von \(A\) durch \(p^{\lambda}\), also \(\varphi(m)\) durch \(p^{\lambda-1}\) theilbar. Da die Anzahl der Elemente jedes der Systeme, in die \(\mathfrak{K}\) zerlegt ist, durch \(p^{\lambda-1}\) theilbar ist, so muss auch \(k\) durch \(p^{\lambda-1}\) theilbar sein.

Um zweitens zu zeigen, dass \(k\) auch durch \(r\) theilbar ist, theile ich wieder die Elemente von \(\mathfrak{K}\) in Systeme, aber von anderer Art, doch ebenfalls so, dass die Anzahl der Elemente jedes Systems durch \(r\) theilbar ist. Jedes Element von \(\mathfrak{K}\) kann, und zwar nur in einer Art, dargestellt werden als Product von einem Elemente \(P\) der Ordnung \(p^{\lambda}\) und einem damit vertauschbaren Elemente \(Q\), dessen Ordnung in \(r\) \NFolio{F46}{985}aufgeht. Umgekehrt gehört jedes so erhaltene Product \(PQ\) dem Complexe \(\mathfrak{K}\) an.

Sei \(P\) irgend ein bestimmtes Element der Ordnung \(p^{\lambda}\). Alle Elemente von \(\mathfrak{H}\), die mit \(P\) vertauschbar sind, bilden eine Gruppe \(\mathfrak{Q}\), deren Ordnung \(q\) durch \(p^{\lambda}\) theilbar ist. Die Potenzen von \(P\) bilden eine Gruppe \(\mathfrak{P}\) der Ordnung \(p^{\lambda}\), die eine invariante Untergruppe von \(\mathfrak{Q}\) ist. Die Elemente \(Q\) von \(\mathfrak{Q}\), die der Gleichung \(Y^r = E\) genügen, sind mit denen identisch, die der Gleichung \(Y^t = E\) genügen, wo \(t\) der grösste gemeinsame Divisor von \(q\) und \(r\) ist. Es handelt sich zunächst darum, die Anzahl dieser Elemente zu bestimmen.

Jedes Element von \(\mathfrak{Q}\) lässt sich, und zwar nur in einer Weise als Product darstellen von einem Element \(A\), dessen Ordnung eine Potenz\Sic{f411} \(p\) ist, und einem damit vertauschbaren Elemente \(B\), dessen Ordnung nicht durch \(p\) theilbar ist.

Wenn die \(t\)te Potenz von \(AB\) der Gruppe \(\mathfrak{P}\) angehört, so ist
\[(AB)^t = A^t B^t = P^s, \quad \text{also} \quad A^t = P^s, \quad B^t = E,\]
weil sich auch dies Element nur in einer Weise auf die angegebene Art zerlegen lässt. Demnach gehört \(A^t\) der Gruppe \(\mathfrak{P}\) an, mithin auch \(A\) selbst, weil \(t\) nicht durch \(p\) theilbar ist. Die Ordnung der Gruppe \(\frac{\mathfrak{Q}}{\mathfrak{P}}\) ist \(\frac{q}{p^{\lambda}} < h\). Die Anzahl der (complexen) Elemente dieser Gruppe, die der Gleichung \(Y^t = E\) genügen, ist daher ein Vielfaches von \(t\), etwa \(tu\). Ist \(\mathfrak{P}AB\) ein solches Element, so ist, weil \(A\) der Gruppe \(\mathfrak{P}\) angehört, \(\mathfrak{P}A = \mathfrak{P}\), also \(\mathfrak{P}AB = \mathfrak{P}B\). Da \(B\) als Element von \(\mathfrak{Q}\) mit \(P\) vertauschbar ist, so enthält der Complex \(\mathfrak{P}B\) nur ein Element, dessen Ordnung in \(t\) aufgeht, nämlich \(B\) selbst, während die Ordnung jedes anderen Elementes von \(\mathfrak{P}B\) durch \(p\) theilbar ist. Seien
\[\mathfrak{P}B + \mathfrak{P}B_1 + \mathfrak{P}B_2 + \cdots\]
die \(tu\) verschiedenen (complexen) Elemente der Gruppe \(\frac{\mathfrak{Q}}{\mathfrak{P}}\), deren \(t\)te Potenz in \(\mathfrak{P}\) enthalten ist, dann sind in diesem Complexe auch alle Elemente von \(\mathfrak{Q}\) enthalten, deren \(t\)te Potenz (absolut) gleich \(E\) ist. Diese Eigenschaft haben aber nur die Elemente \(B,\penalty300  B_1,\penalty300  B_2,\penalty300  \cdots\). Mithin enthält \(\mathfrak{Q}\) genau \(tu\) Elemente, die der Gleichung \(Y^t = E\) genügen, oder es giebt, wenn \(P\) ein bestimmtes Element der Ordnung \(p^{\lambda}\) ist, genau \(tu\) Elemente, die mit \(P\) vertauschbar sind, und deren Ordnung in \(r\) aufgeht.

Die Anzahl der mit \(P\) vertauschbaren Elemente von \(\mathfrak{H}\) ist \(q\). Die Anzahl der Elemente \(P,\penalty300  P_1,\penalty300  P_2,\penalty300  \cdots\) von \(\mathfrak{H}\), die mit \(P\) conjugirt sind in Bezug auf \(\mathfrak{H}\), ist daher \(\frac{h}{q}\). Es giebt dann auch genau \(tu\) \NFolio{F46}{986}Elemente \(Q_1\) in \(\mathfrak{H}\), die mit \(P_1\) vertauschbar sind, und deren Ordnung in \(r\) aufgeht. Setzt man für \(X\) der Reihe nach jedes der \(\frac{h}{q}\) Elemente \(P,\penalty300  P_1,\penalty300  P_2,\penalty300  \cdots\) und für \(Y\) jedes Mal die \(tu\) mit \(X\) vertauschbaren Elemente, die der Gleichung \(Y^r = E\) genügen, so erhält man ein System \(\mathfrak{K}'\) vor\Sic{f412}
\[k' = \frac{h}{q} tu\]
verschiedenen Elementen \(XY\) des Complexes \(\mathfrak{K}\). Nun ist \(h\) durch jede der beiden Zahlen \(q\) und \(r\) theilbar, also auch durch ihr kleinstes gemeinschaftliches Vielfache \(\frac{qr}{t}\). Mithin ist \(k'\) durch \(r\) theilbar. Das System \(\mathfrak{K}'\) ist durch jedes seiner Elemente vollständig bestimmt. Zwei verschiedene der Systeme \(\mathfrak{K}',\penalty300  \mathfrak{K}'',\penalty300  \cdots\) haben kein Element gemeinsam. Ihre Ordnungen \(k',\penalty300  k'',\penalty300  \cdots\) sind alle durch \(r\) theilbar. Mithin ist auch \(k = k' + k'' + \cdots\) durch \(r\) theilbar.

Die Anzahl der Elemente einer Gruppe, die der Gleichung \(X^n = E\) genügen, ist \(mn\), die ganze Zahl \(m\) ist \(> 0\), weil stets \(X = E\) jene Gleichung befriedigt.

III. \emph{Ist die Ordnung einer Gruppe \(\mathfrak{H}\) durch \(n\) theilbar, so erzeugen die Elemente von \(\mathfrak{H}\), deren Ordnung in \(n\) aufgeht, eine charakteristische Untergruppe von \(\mathfrak{H}\), deren Ordnung durch \(n\) theilbar ist.}

Sei \(\mathfrak{N}\) der Complex der Elemente von \(\mathfrak{H}\), die der Gleichung \(X^n = E\) genügen. Ist \(X\) ein Element von \(\mathfrak{N}\), und \(R\) irgend ein mit \(\mathfrak{H}\) vertauschbares Element, so ist auch \(R^{-1}XR\) ein Element von \(\mathfrak{N}\). Mithin ist \(R^{-1}\mathfrak{N}R = \mathfrak{N}\). Der Complex \(\mathfrak{N}\) erzeuge eine Gruppe \(\mathfrak{G}\) der Ordnung \(g\). Dann ist auch \(R^{-1}\mathfrak{G}R = \mathfrak{G}\), also ist \(\mathfrak{G}\) eine charakteristische Untergruppe von \(\mathfrak{H}\).

Ist \(q^{\mu}\) die höchste in \(n\) aufgehende Potenz der Primzahl \(q\), so geht \(q^{\mu}\) auch in \(h\) auf. Mithin enthält \(\mathfrak{H}\) eine Gruppe \(\mathfrak{Q}\) der Ordnung \(q^{\mu}\). Nun ist \(\mathfrak{N}\) durch \(\mathfrak{Q}\) theilbar, also auch \(\mathfrak{G}\), und folglich ist \(g\) durch \(q^{\mu}\) theilbar. Da dies für jede in \(n\) aufgehende Primzahl \(q\) gilt, so ist \(g\) durch \(n\) theilbar.

Über die Beziehung des Complexes \(\mathfrak{N}\) zu der Gruppe \(\mathfrak{G}\) bemerke ich noch Folgendes: Ich habe \emph{\Go{de-F45}{Über endliche Gruppen},} \Go{de-F45-s1}{§ 1} die Potenzen \(\mathfrak{N},\penalty300  \mathfrak{N}^2,\penalty300  \mathfrak{N}^3,\penalty300  \cdots\) eines Complexes \(\mathfrak{N}\) betrachtet. Ist in ihrer Reihe \(\mathfrak{N}^{r+s}\) die erste, die einer früheren \(\mathfrak{N}^r\) gleich ist, so ist stets und nur dann \(\mathfrak{N}^{\varrho} = \mathfrak{N}^{\sigma}\), wenn \(\varrho \equiv \sigma \pmod{s}\) und \(\varrho\) und \(\sigma\) beide \(\geq r\) sind. Sei \(t\) die durch die Bedingungen \(t \equiv 0 \pmod{s}\) und \(r \leq t < r + s\) eindeutig bestimmte Zahl. Dann ist \(\mathfrak{N}^t\) die einzige in der Reihe jener Potenzen enthaltene Gruppe. Enthält \(\mathfrak{N}\) das Hauptelement \(E\), so ist \(\mathfrak{N}^{\varrho+1}\) durch \(\mathfrak{N}^{\varrho}\) theilbar. Mithin ist \(\mathfrak{G} = \mathfrak{N}^t\) durch \(\mathfrak{N}\) theilbar. Ist \(N\) ein Element der Gruppe \(\mathfrak{G}\), so ist \(\mathfrak{G}N = \mathfrak{G}\). Ist also allgemeiner \(\mathfrak{N}\) ein in der \NFolio{F46}{987}Gruppe \(\mathfrak{G}\) enthaltener Complex von Elementen, so ist \(\mathfrak{G}\mathfrak{N} = \mathfrak{G}\). Daher ist \(\mathfrak{N}^{t+1} = \mathfrak{N}^t\), also \(s = 1\) und \(t = r\). In der Reihe der Potenzen von \(\mathfrak{N}\) ist folglich \(\mathfrak{N}^r = \mathfrak{N}^{r+1}\) die erste, die einer folgenden gleich ist, und diese ist die von dem Complex \(\mathfrak{N}\) erzeugte Gruppe.

IV. \emph{Ist die Ordnung einer Gruppe \(\mathfrak{H}\) durch die beiden theilerfremden Zahlen \(r\) und \(s\) theilbar, giebt es in \(\mathfrak{H}\) genau \(r\) Elemente \(A\), deren Ordnung in \(r\) aufgeht, und genau \(s\) Elemente \(B\), deren Ordnung in \(s\) aufgeht, so ist jedes der \(r\) Elemente \(A\) mit jedem der \(s\) Elemente \(B\) vertauschbar, und es giebt in \(\mathfrak{H}\) genau \(rs\) Elemente, deren Ordnung in \(rs\) aufgeht, nämlich die \(rs\) verschiedenen Elemente \(AB = BA\).}

Denn jedes Element \(C\) von \(\mathfrak{H}\), dessen Ordnung in \(rs\) aufgeht, kann als Product von zwei mit einander vertauschbaren Elementen \(A\) und \(B\) dargestellt werden, deren Ordnungen in \(r\) und \(s\) aufgehen. Nun enthält \(\mathfrak{H}\) nicht mehr als \(r\) Elemente \(A\) und nicht mehr als \(s\) Elemente \(B\). Wäre also nicht jedes der \(r\) Elemente \(A\) mit jedem der \(s\) Elemente \(B\) vertauschbar, und wären nicht ausserdem die \(rs\) Elemente \(AB\) alle verschieden, so enthielte \(\mathfrak{H}\) weniger als \(rs\) Elemente \(C\). Dies widerspricht aber dem Satze II.

\Head{\SecMark{F46-s3}{§ 3}§. 3.}
Ist die Ordnung \(h\) der Gruppe \(\mathfrak{H}\) durch die Primzahl \(p\) theilbar, so enthält \(\mathfrak{H}\) Elemente der Ordnung \(p\), und zwar \(mp - 1\), weil es in \(\mathfrak{H}\) \(mp\) Elemente giebt, deren Ordnung in \(p\) aufgeht. Aus diesem Satze von \textsc{Cauchy} hat \textsc{Sylow} den allgemeineren abgeleitet, dass jede Gruppe, deren Ordnung durch \(p^{\varkappa}\) theilbar ist, eine Untergruppe der Ordnung \(p^{\varkappa}\) besitzt. Er bedient sich bei seinem Beweise der Sprache der Substitutionentheorie. Will man diese vermeiden, so hat man das Verfahren anzuwenden, das ich in meiner Arbeit \emph{\Go{de-F45}{Über endliche Gruppen}} beim Beweise der Sätze V und VIII, \Go{de-F46-s2}{§. 2} benutzt habe.

Einen anderen Beweis erhält man, indem man die \(mp - 1\) in \(\mathfrak{H}\) enthaltenen Elemente \(P\) der Ordnung \(p\) in Classen conjugirter Elemente theilt. Bilden die mit \(P\) vertauschbaren Elemente von \(\mathfrak{H}\) die Gruppe \(\mathfrak{G}\) der Ordnung \(g\), so ist die Anzahl der mit \(P\) conjugirten Elemente \(\frac{h}{g}\). Mithin ist
\[mp - 1 = \sum \frac{h}{g},\]
wo die Summe über die verschiedenen Classen zu erstrecken ist, in welche die Elemente \(P\) zerfallen. Aus dieser Gleichung folgt, dass die Summanden \(\frac{h}{g}\) nicht alle durch \(p\) theilbar sind. Sei \(p^{\lambda}\) die höchste in \(h\) enthaltene Potenz von \(p\), und sei \(\varkappa \leq \lambda\). Ist \(\frac{h}{g}\) nicht durch \(p\) \NFolio{F46}{988}theilbar, so ist \(g\) durch \(p^{\lambda}\) theilbar. Die Potenzen von \(P\) bilden eine Gruppe \(\mathfrak{P}\) der Ordnung \(p\), die eine invariante Untergruppe von \(\mathfrak{G}\) ist. Die Ordnung der Gruppe \(\frac{\mathfrak{G}}{\mathfrak{P}}\) ist \(\frac{g}{p} < h\). Für diese Gruppe dürfen wir mithin die Sätze, die wir für die Gruppe \(\mathfrak{H}\) beweisen wollen, schon als bekannt voraussetzen. Sie enthält also eine Gruppe \(\frac{\mathfrak{P}_{\varkappa}}{\mathfrak{P}}\) der Ordnung \(p^{\varkappa-1}\), und falls \(\varkappa < \lambda\) ist, eine durch \(\frac{\mathfrak{P}_{\varkappa}}{\mathfrak{P}}\) theilbare Gruppe \(\frac{\mathfrak{P}_{\varkappa+1}}{\mathfrak{P}}\) der Ordnung \(p^{\varkappa}\). Folglich enthält \(\mathfrak{H}\) die Gruppe \(\mathfrak{P}_{\varkappa}\) der Ordnung \(p^{\varkappa}\) und die durch \(\mathfrak{P}_{\varkappa}\) theilbare Gruppe \(\mathfrak{P}_{\varkappa+1}\) der Ordnung \(p^{\varkappa+1}\).

\Head{\SecMark{F46-s4}{§ 4}§. 4.}
I. \emph{Ist die Ordnung einer Gruppe durch die \(\varkappa\)te Potenz der Primzahl \(p\) theilbar, so ist die Anzahl der darin enthaltenen Gruppen der Ordnung \(p^{\varkappa}\) eine Zahl der Form \(np+1\).}

Sei \(r_{\varkappa}\) die Anzahl der in \(\mathfrak{H}\) enthaltenen Gruppen der Ordnung \(p^{\varkappa}\). Dann ist die Anzahl der Elemente von \(\mathfrak{H}\), deren Ordnung \(p\) ist, gleich \(r_1(p-1)\). Diese Zahl hat, wie oben gezeigt, die Form \(mp-1\). Mithin ist\FA{q-F46-4-1}
\[r_1 \equiv 1 \pmod{p}. \tag{1.}\]

Sei \(r_{\varkappa-1} = r\), \(r_{\varkappa} = s\), und seien\FA{q-F46-4-2}
\[\mathfrak{A}_1, \mathfrak{A}_2, \cdots \mathfrak{A}_r \tag{2.}\]
die \(r\) in \(\mathfrak{H}\) enthaltenen Gruppen der Ordnung \(p^{\varkappa-1}\) und\FA{q-F46-4-3}
\[\mathfrak{B}_1, \mathfrak{B}_2, \cdots \mathfrak{B}_s \tag{3.}\]
die \(s\) Gruppen der Ordnung \(p^{\varkappa}\). Die Gruppe \(\mathfrak{A}_{\varrho}\) sei in \(a_{\varrho}\) der Gruppen \Go{de-q-F46-4-3}{(3.)} enthalten. Die Gruppe \(\mathfrak{B}_{\sigma}\) sei durch \(b_{\sigma}\) der Gruppen \Go{de-q-F46-4-2}{(2.)} theilbar. Dann ist
\[a_1 + a_2 + \cdots + a_r = b_1 + b_2 + \cdots + b_s \tag{4.}\]
die Anzahl der verschiedenen Paare von Gruppen \(\mathfrak{A}_{\varrho}\), \(\mathfrak{B}_{\sigma}\), für die \(\mathfrak{A}_{\varrho}\) in \(\mathfrak{B}_{\sigma}\) enthalten ist.

Sei \(\mathfrak{A}\) eine der Gruppen \Go{de-q-F46-4-2}{(2.)}. Von den Gruppen \Go{de-q-F46-4-3}{(3.)} seien \(\mathfrak{B}_1,\penalty300  \mathfrak{B}_2,\penalty300  \cdots \mathfrak{B}_a\) die, welche durch \(\mathfrak{A}\) theilbar sind. Nach \Go{de-F46-s3}{§. 3} ist \(a > 0\), und nach Satz II, \Go{de-F46-s1}{§. 1} ist \(\mathfrak{A}\) eine invariante Untergruppe von jeder dieser \(a\) Gruppen, also auch von ihrem kleinsten gemeinschaftlichen Vielfachen \(\mathfrak{G}\). Mithin enthält die Gruppe \(\frac{\mathfrak{G}}{\mathfrak{A}}\) die \(a\) Gruppen \(\frac{\mathfrak{B}_1}{\mathfrak{A}},\penalty300  \frac{\mathfrak{B}_2}{\mathfrak{A}},\penalty300  \cdots \frac{\mathfrak{B}_a}{\mathfrak{A}}\) der Ordnung \(p\) und keine weitere. Denn ist \(\frac{\mathfrak{B}}{\mathfrak{A}}\) eine in \(\frac{\mathfrak{G}}{\mathfrak{A}}\) enthaltene \NFolio{F46}{989}Gruppe der Ordnung \(p\), so ist \(\mathfrak{B}\) eine durch \(\mathfrak{A}\) theilbare Gruppe der Ordnung \(p^{\varkappa}\). Nach Formel \Go{de-q-F46-4-1}{(1.)} ist daher \(a \equiv 1 \pmod{p}\). Mithin ist
\[a_{\varrho} \equiv 1, a_1 + a_2 + \cdots + a_r \equiv r \pmod{p}. \tag{5.}\]

Nunmehr brauche ich den Hülfssatz:

\emph{Die Anzahl der Gruppen der Ordnung \(p^{\lambda-1}\), die in einer Gruppe der Ordnung \(p^{\lambda}\) enthalten sind, ist \(\equiv 1 \pmod{p}\).}

Ich nehme an, dies Lemma sei schon bewiesen für Gruppen der Ordnung \(p^{\varkappa}\), falls \(\varkappa < \lambda\) ist. Ist dann in der obigen Entwicklung \(\varkappa < \lambda\), so ist
\[b_{\sigma} \equiv 1, b_1 + b_2 + \cdots + b_s \equiv s \pmod{p}. \tag{6.}\]

Daher ist \(r \equiv s\) oder \(r_{\varkappa-1} \equiv r_{\varkappa} \pmod{p}\), und da diese Congruenz für jeden Werth \(\varkappa < \lambda\) gilt, so ist
\[1 \equiv r_1 \equiv r_2 \equiv \cdots \equiv r_{\lambda-1} \pmod{p}.\]

Wendet man dies Ergebniss auf eine Gruppe \(\mathfrak{H}\) an, deren Ordnung \(p^{\lambda}\) ist, so ist demnach für eine solche \(r_{\lambda-1} \equiv 1 \pmod{p}\), und damit ist das obige Lemma auch für Gruppen der Ordnung \(p^{\lambda}\) bewiesen, falls es für Gruppen der Ordnung \(p^{\varkappa} < p^{\lambda}\) gilt, es ist also allgemein gültig. Für jeden Werth \(\varkappa\) ist folglich \(r_{\varkappa} \equiv r_{\varkappa-1}\), und daher \(r_{\varkappa} \equiv 1 \pmod{p}\).

Genau auf dieselbe Weise beweist man den allgemeineren Satz:

II. \emph{Ist die Ordnung einer Gruppe \(\mathfrak{H}\) durch die \(\varkappa\)te Potenz der Primzahl \(p\) theilbar, ist \(\vartheta \leq \varkappa\) und \(\mathfrak{P}\) eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(p^{\vartheta}\), so ist die Anzahl der in \(\mathfrak{H}\) enthaltenen Gruppen der Ordnung \(p^{\varkappa}\), die durch \(\mathfrak{P}\) theilbar sind, eine Zahl der Form \(np+1\).}

\Head{\SecMark{F46-s5}{§ 5}§. 5.}
Das in \Go{de-F46-s4}{§. 4} benutzte Lemma kann man auch in folgender Art beweisen, indem man sich auf den Satz stützt: Jede Gruppe \(\mathfrak{H}\) der Ordnung \(p^{\lambda}\) hat eine Untergruppe \(\mathfrak{A}\) der Ordnung \(p^{\lambda-1}\), und eine solche Untergruppe ist stets eine invariante. Seien \(\mathfrak{A}\) und \(\mathfrak{B}\) zwei verschiedene in \(\mathfrak{H}\) enthaltene Gruppen der Ordnung \(p^{\lambda-1}\), und sei \(\mathfrak{D}\) ihr grösster gemeinsamer Divisor. Da \(\mathfrak{A}\) und \(\mathfrak{B}\) invariante Untergruppen von \(\mathfrak{H}\) sind, so ist auch \(\mathfrak{D}\) eine solche, und da \(\mathfrak{H}\) das kleinste gemeinschaftliche Vielfache von \(\mathfrak{A}\) und \(\mathfrak{B}\) ist, so hat \(\mathfrak{D}\) die Ordnung \(p^{\lambda-2}\). Mithin ist \(\frac{\mathfrak{H}}{\mathfrak{D}}\) eine Gruppe der Ordnung \(p^2\). Eine solche hat, je nachdem sie eine cyklische Gruppe ist oder nicht, 1 oder \(p+1\) Untergruppen der Ordnung \(p\), in unserem Falle also \(p+1\), da \(\frac{\mathfrak{A}}{\mathfrak{D}}\) und \(\frac{\mathfrak{B}}{\mathfrak{D}}\) zwei verschiedene Gruppen dieser Art sind. Demnach enthält \(\mathfrak{H}\) genau \(p+1\) verschiedene Gruppen der Ordnung \(p^{\lambda-1}\), die durch \(\mathfrak{D}\) theilbar sind.

\NFolio{F46}{990}Die Gruppe \(\mathfrak{H}\) enthält immer eine Gruppe \(\mathfrak{A}\) der Ordnung \(p^{\lambda-1}\). Enthält sie noch eine andere, so hat \(\mathfrak{H}\) eine invariante Untergruppe \(\mathfrak{D}\) der Ordnung \(p^{\lambda-2}\), die in \(\mathfrak{A}\) enthalten ist, und für welche die Gruppe \(\frac{\mathfrak{H}}{\mathfrak{D}}\) nicht eine cyklische ist. Seien \(\mathfrak{D}_1,\penalty300  \mathfrak{D}_2,\penalty300  \cdots \mathfrak{D}_n\) die sämmtlichen Gruppen dieser Art. Dann giebt es in \(\mathfrak{H}\) ausser \(\mathfrak{A}\) noch \(p\) durch \(\mathfrak{D}_1\) theilbare Gruppen der Ordnung \(p^{\lambda-1}\)
\[\mathfrak{A}_1, \mathfrak{A}_2, \cdots \mathfrak{A}_p, \tag{1.}\]
ebenso \(p\) durch \(\mathfrak{D}_2\) theilbare Gruppen
\[\mathfrak{A}_{p+1}, \mathfrak{A}_{p+2}, \cdots \mathfrak{A}_{2p}, \tag{2.}\]
u. s. w., endlich \(p\) durch \(\mathfrak{D}_n\) theilbare Gruppen
\[\mathfrak{A}_{(n-1)p+1}, \mathfrak{A}_{(n-1)p+2}, \cdots \mathfrak{A}_{np}. \tag{3.}\]

Die \(np+1\) Gruppen \(\mathfrak{A},\penalty300  \mathfrak{A}_1,\penalty300  \cdots \mathfrak{A}_{np}\) sind die sämmtlichen in \(\mathfrak{H}\) enthaltenen Gruppen der Ordnung \(p^{\lambda-1}\), da jede solche Gruppe \(\mathfrak{B}\) mit \(\mathfrak{A}\) einen gewissen Divisor \(\mathfrak{D}\) gemeinsam haben muss, der eine der \(n\) Gruppen \(\mathfrak{D}_1, \mathfrak{D}_2 \cdots \mathfrak{D}_n\) ist. Sie sind ferner alle verschieden. Denn wäre \(\mathfrak{A}_1 = \mathfrak{A}_{p+1}\), so wäre \(\mathfrak{A}_1\) durch die beiden Gruppen \(\mathfrak{D}_1\) und \(\mathfrak{D}_2\) theilbar, also auch durch ihr kleinstes gemeinschaftliches Vielfaches \(\mathfrak{A}\). Ist \(\mathfrak{P}\) eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(p^{\vartheta}\), so kann man auch die oben betrachteten Untergruppen von \(\mathfrak{H}\) alle der Bedingung unterwerfen, durch \(\mathfrak{P}\) theilbar zu sein. Ist umgekehrt \(\mathfrak{H}\) eine invariante Untergruppe einer Gruppe \(\mathfrak{P}\) der Ordnung \(p^{\vartheta}\), so kann man fordern, dass sie alle invariante Untergruppen von \(\mathfrak{P}\) seien.

Mit Hülfe des Satzes V, \Go{de-F46-s1}{§ 1} ist leicht zu beweisen, dass die Anzahl der Gruppen der Ordnung \(p^{\lambda-1}\), die in einer Gruppe \(\mathfrak{H}\) der Ordnung \(p^{\lambda}\) enthalten sind, nur dann gleich 1 ist, wenn \(\mathfrak{H}\) eine cyclische Gruppe ist.

I. \emph{Die Anzahl der in einer Gruppe der Ordnung \(p^{\lambda}\) enthaltenen invarianten Untergruppen der Ordnung \(p^{\varkappa}\) ist eine Zahl der Form \(np+1\).}

Sei \(\mathfrak{H}\) eine Gruppe der Ordnung \(h\), sei \(p^{\lambda}\) die höchste in \(h\) enthaltene Potenz von \(p\), sei \(\varkappa \leq \lambda\) und \(\mathfrak{P}_{\varkappa}\) irgend eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(p^{\varkappa}\). Jede Gruppe \(\mathfrak{P}_{\varkappa}\) ist in \(np+1\), also in mindestens einer Gruppe \(\mathfrak{P}_{\lambda}\) enthalten. Ich theile die Gruppen \(\mathfrak{P}_{\varkappa}\) in zwei Arten. Für eine Gruppe der ersten Art giebt es eine Gruppe \(\mathfrak{P}_{\lambda}\), von der \(\mathfrak{P}_{\varkappa}\) eine invariante Untergruppe ist, für eine der zweiten Art giebt es eine solche nicht. Die Anzahl der mit \(\mathfrak{P}_{\varkappa}\) vertauschbaren Elemente von \(\mathfrak{H}\) ist im ersten Falle durch \(p^{\lambda}\) theilbar, im zweiten nicht. Die Anzahl der mit \(\mathfrak{P}_{\varkappa}\) conjugirten Gruppen ist daher im zweiten Falle durch \(p\) theilbar, im ersten nicht. Theilt man also die Gruppen \(\mathfrak{P}_{\varkappa}\) in Classen conjugirter Gruppen, so erkennt man, dass \NFolio{F46}{991}die Anzahl der Gruppen \(\mathfrak{P}_\varkappa\) der zweiten Art durch \(p\) theilbar ist. Folglich ist die Anzahl der Gruppen \(\mathfrak{P}_\varkappa\) der ersten Art \(\equiv 1 \pmod{p}\).

II. \emph{Ist \(\mathfrak{H}\) eine Gruppe der Ordnung \(p^\lambda\) und \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{H}\), deren Ordnung durch \(p^\varkappa\) theilbar ist, so ist die Anzahl der in \(\mathfrak{G}\) enthaltenen Gruppen der Ordnung \(p^\varkappa\), die invariante Untergruppen von \(\mathfrak{H}\) sind, eine Zahl der Form \(np + 1\).}

Sei auch hier allgemeiner \(p^\lambda\) die höchste Potenz der Primzahl \(p\), die in der Ordnung \(h\) von \(\mathfrak{H}\) aufgeht. Sei \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{H}\), deren Ordnung \(g\) durch \(p^\varkappa\) theilbar ist. Die Anzahl aller in \(\mathfrak{G}\) enthaltenen Gruppen \(\mathfrak{P}_\varkappa\) der Ordnung \(p^\varkappa\) ist \(\equiv 1 \pmod{p}\). Ich theile sie in Gruppen erster und zweiter Art (in Bezug auf \(\mathfrak{H}\)) und weiter in Classen conjugirter Gruppen. Ist \(\mathfrak{G}\) durch \(\mathfrak{P}_\varkappa\) theilbar, so ist \(\mathfrak{G}\) auch durch jede mit \(\mathfrak{P}_\varkappa\) conjugirte Gruppe theilbar. Daraus ergiebt sich die Behauptung in derselben Weise wie oben. Man kann sie aber auch mit Hülfe der in \Go{de-F46-s4}{§. 4} benutzten Methode leicht direct beweisen:

Die Ordnung von \(\mathfrak{H}\) sei \(h = p^\lambda\). Nach Satz V, \Go{de-F46-s1}{§. 1} enthält \(\mathfrak{G}\) Elemente der Ordnung \(p\), die invariante Elemente von \(\mathfrak{H}\) sind. Sie bilden, zusammen mit dem Hauptelemente, eine Gruppe. Ist \(p^\alpha\) ihre Ordnung, so ist \(p^\alpha - 1\) die Anzahl jener Elemente. Nach Satz III, \Go{de-F46-s1}{§. 1} besteht jede invariante Untergruppe von \(\mathfrak{H}\), deren Ordnung \(p\) ist, aus den Potenzen eines solchen Elementes. Daher giebt es in \(\mathfrak{G}\) \(r = \frac{p^\alpha - 1}{p - 1}\) Gruppen der Ordnung \(p\), die invariante Untergruppen von \(\mathfrak{H}\) sind. Diese Zahl ist\FA{q-F46-5-4}
\[r \equiv 1 \pmod{p}. \tag{4.}\]
Seien\FA{q-F46-5-5}
\[\mathfrak{A}_1, \mathfrak{A}_2, \cdots \mathfrak{A}_r \tag{5.}\]
diese \(r\) Gruppen, und seien\FA{q-F46-5-6}
\[\mathfrak{B}_1, \mathfrak{B}_2, \cdots \mathfrak{B}_s \tag{6.}\]
die \(s\) in \(\mathfrak{G}\) enthaltenen Gruppen der Ordnung \(p^\varkappa\), die invariante Untergruppen von \(\mathfrak{H}\) sind. Sei \(\mathfrak{B}\) eine der Gruppen \Go{de-q-F46-5-6}{(6.)}. Unter den Gruppen \Go{de-q-F46-5-5}{(5.)} seien \(\mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \cdots \mathfrak{A}_b\) in \(\mathfrak{B}\) enthalten. Nach \Go{de-q-F46-5-4}{(4.)} ist dann \(b \equiv 1 \pmod{p}\). Sei \(\mathfrak{A}\) eine der Gruppen \Go{de-q-F46-5-5}{(5.)}. Unter den Gruppen \Go{de-q-F46-5-6}{(6.)} seien \(\mathfrak{B}_1,\penalty300  \mathfrak{B}_2,\penalty300  \cdots \mathfrak{B}_a\) durch \(\mathfrak{A}\) theilbar. Dann sind \(\frac{\mathfrak{B}_1}{\mathfrak{A}},\penalty300  \frac{\mathfrak{B}_2}{\mathfrak{A}},\penalty300  \cdots \frac{\mathfrak{B}_a}{\mathfrak{A}}\) die in \(\frac{\mathfrak{G}}{\mathfrak{A}}\) enthaltenen Gruppen der Ordnung \(p^{\varkappa-1}\), die invariante Untergruppen von \(\frac{\mathfrak{H}}{\mathfrak{A}}\) sind. Nach der Methode der Induction ist demnach \(a \equiv 1 \pmod{p}\). Bedient man sich also derselben Bezeichnungen, wie in \Go{de-F46-s4}{§. 4}, so ist
\[1 \equiv r \equiv a_1 + a_2 + \cdots + a_r \equiv b_1 + b_2 + \cdots + b_s \equiv s \pmod{p}.\]

\NFolio{F46}{992}Ich füge noch einige Bemerkungen hinzu über die Anzahl der Gruppen \(\mathfrak{P}_\varkappa\) der ersten Art, die mit einer bestimmten conjugirt sind, und über die Anzahl der Classen conjugirter Gruppen, in welche die Gruppen \(\mathfrak{P}_\varkappa\) zerfallen.

Sei \(\mathfrak{P}\) eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(p^\lambda\), und \(\mathfrak{Q}\) eine invariante Untergruppe von \(\mathfrak{P}\) der Ordnung \(p^\varkappa\). Die mit \(\mathfrak{P}(\mathfrak{Q})\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe von \(\mathfrak{P}'(\mathfrak{Q}')\)\Sic{f413} der Ordnung \(p'(q')\). Der grösste gemeinsame Divisor von \(\mathfrak{P}'\) und \(\mathfrak{Q}'\) sei die Gruppe \(\mathfrak{R}\) der Ordnung \(r\). Die Gruppen \(\mathfrak{P}'\), \(\mathfrak{Q}'\) und \(\mathfrak{R}\) sind durch \(\mathfrak{P}\) theilbar. Sei \(p^\delta\) die Ordnung des grössten gemeinsamen Divisors von \(\mathfrak{P}\) und einer in Bezug auf \(\mathfrak{H}\) conjugirten Gruppe, die so gewählt ist, dass \(\delta\) ein Maximum ist. Dann ist (\emph{\Go{de-F45}{Über endliche Gruppen},} \Go{de-F45-s2}{§. 2}, VIII)
\[\frac{h}{p'} \equiv 1 \pmod{p^{\lambda-\delta}}.\]
Die Gruppe \(\mathfrak{R}\) besteht aus allen Elementen von \(\mathfrak{Q}'\), die mit \(\mathfrak{P}\) vertauschbar sind. Mithin ist auch
\[\frac{q'}{r} \equiv 1 \pmod{p^{\lambda-\delta}}.\]
Folglich ist
\[\frac{h}{q'} \equiv \frac{p'}{r} \pmod{p^{\lambda-\delta}}. \tag{7.}\]

Hier ist \(\frac{h}{q'}\) die Anzahl der Gruppen, die mit \(\mathfrak{Q}\) in Bezug auf \(\mathfrak{H}\) conjugirt sind, und \(\frac{p'}{r}\) die Anzahl der Gruppen, die mit \(\mathfrak{Q}\) in Bezug auf \(\mathfrak{P}'\) conjugirt sind. Denn die Gruppe \(\mathfrak{R}\) besteht aus allen Elementen von \(\mathfrak{P}'\), die mit \(\mathfrak{Q}\) vertauschbar sind. Die Anzahl der Gruppen einer bestimmten Classe in \(\mathfrak{H}\) ist also der Anzahl der Gruppen der entsprechenden Classe in \(\mathfrak{P}'\) congruent \(\pmod{p^{\lambda-\delta}}\).

Ferner ist die Anzahl der verschiedenen Classen (in welche die Gruppen \(\mathfrak{P}_\varkappa\) der ersten Art zerfallen) in \(\mathfrak{H}\) der Anzahl dieser Classen in \(\mathfrak{P}'\) gleich. Dies ergiebt sich aus dem Satze:

III. \emph{Sind zwei invariante Untergruppen von \(\mathfrak{P}\) conjugirt in Bezug auf \(\mathfrak{H}\), so sind sie es auch in Bezug auf \(\mathfrak{P}'\).}

Seien \(\mathfrak{Q}\) und \(\mathfrak{Q}_0\) zwei invariante Untergruppen von \(\mathfrak{P}\). Sind sie conjugirt in Bezug auf \(\mathfrak{H}\), so giebt es in \(\mathfrak{H}\) ein solches Element \(H\), dass\FA{q-F46-5-4b}
\[H^{-1}\mathfrak{Q}_0 H = \mathfrak{Q} \tag{4.}\]
ist. Da \(\mathfrak{Q}_0\) eine invariante Untergruppe von \(\mathfrak{P}\) ist, so ist \(H^{-1}\mathfrak{Q}_0 H = \mathfrak{Q}\) eine invariante Untergruppe von
\[H^{-1}\mathfrak{P}H = \mathfrak{P}_0.\] \NFolio{F46}{993}Mithin ist \(\mathfrak{Q}'\) durch \(\mathfrak{P}\) und durch \(\mathfrak{P}_0\) theilbar. Folglich (\emph{\Go{de-F45}{Über endliche Gruppen},} \Go{de-F45-s2}{§. 2}, VII) giebt es in \(\mathfrak{Q}'\) ein solches Element \(Q\), dass
\[Q^{-1}\mathfrak{P}_0 Q = \mathfrak{P},\]
also
\[\mathfrak{P}HQ = HQ\mathfrak{P}\]
ist. Daher ist \(HQ = P\) ein Element von \(\mathfrak{P}'\). Setzt man den Ausdruck \(H = PQ^{-1}\) in die Gleichung \Go{de-q-F46-5-4b}{(4.)} ein, so erhält man, da \(Q\) mit \(\mathfrak{Q}\) vertauschbar ist,
\[P^{-1}\mathfrak{Q}_0 P = Q^{-1}\mathfrak{Q}Q = \mathfrak{Q}.\]
Es giebt also in \(\mathfrak{P}'\) ein Element \(P\), das \(\mathfrak{Q}_0\) in \(\mathfrak{Q}\) transformirt.

Man theile nun die in \(\mathfrak{H}\) enthaltenen Gruppen \(\mathfrak{P}_\varkappa\) (der ersten Art) in Classen conjugirter Gruppen (in Bezug auf \(\mathfrak{H}\)), und wähle aus jeder Classe einen Repraesentanten. Ist \(\mathfrak{Q}_0\) ein solcher, so ist \(\mathfrak{Q}_0\) eine Gruppe der Ordnung \(p^\varkappa\), die in einer gewissen Gruppe \(\mathfrak{P}_0\) als invariante Untergruppe enthalten ist. Ist \(H^{-1}\mathfrak{P}_0 H = \mathfrak{P}\), so ist \(H^{-1}\mathfrak{Q}_0 H = \mathfrak{Q}\) eine invariante Untergruppe von \(\mathfrak{P}\). Man kann also die Repraesentanten der verschiedenen Classen so wählen, dass sie alle invariante Untergruppen einer bestimmten Gruppe \(\mathfrak{P}\) der Ordnung \(p^\lambda\) sind. Jede invariante Untergruppe der Ordnung \(p^\varkappa\) von \(\mathfrak{P}\) ist dann einer dieser Gruppen in Bezug auf \(\mathfrak{H}\), also auch in Bezug auf \(\mathfrak{P}'\), conjugirt. Die invarianten Untergruppen \(\mathfrak{P}_\varkappa\) von \(\mathfrak{P}\) mögen zerfallen in \(s\) Classen von Gruppen, die in Bezug auf \(\mathfrak{P}'\) conjugirt sind. Dann zerfallen auch die Gruppen \(\mathfrak{P}_\varkappa\) der ersten Art von \(\mathfrak{H}\) in \(s\) Classen von Gruppen, die in Bezug auf \(\mathfrak{H}\) conjugirt sind.

\selectlanguage{german}\frenchspacing
\UnitStart{F47}{1}{1895c. Auflösbare Gruppen. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1895, pp.~1027–1044}
\NFolio{F47}{1027}\ChapTitle{Über auflösbare Gruppen. II.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
In meiner Arbeit \emph{\Go{de-F39}{Über auflösbare Gruppen}} (Sitzungsberichte 1893) habe ich folgenden Satz bewiesen:

\emph{Ist \(ab\) die Ordnung einer Gruppe \(\mathfrak{H}\), sind die Primfactoren von \(a\) alle unter einander verschieden, und ist \(b\) zu \(a\varphi(a)\) theilerfremd, so giebt es in \(\mathfrak{H}\) genau \(b\) Elemente, deren Ordnung in \(b\) aufgeht; und wenn \(d\) irgend ein Divisor von \(a\) ist, so enthält \(\mathfrak{H}\) eine Gruppe der Ordnung \(d\).}

Wegen der zahlreichen Folgerungen, die sich aus diesem Satze ergeben, habe ich versucht, ihn unter Hinzufügung passender Einschränkungen auf den Fall auszudehnen, wo die Primfactoren von \(a\) nicht alle verschieden sind.

\Head{\SecMark{F47-s1}{§ 1}§ 1.}
Seien \(\mathfrak{H}_1,\penalty300  \mathfrak{H}_2,\penalty300  \mathfrak{H}_3 \cdots\) \emph{charakteristische Untergruppen} einer Gruppe \(\mathfrak{H}\) (\emph{\Go{de-F45}{Über endliche Gruppen}}, \Go{de-F45-s5}{§ 5}; Sitzungsberichte 1895). Ist jede derselben \(\mathfrak{H}_\mu\) in der folgenden \(\mathfrak{H}_{\mu+1}\) enthalten, so nenne ich \(\mathfrak{H}_1,\penalty300  \mathfrak{H}_2,\penalty300  \mathfrak{H}_3 \cdots\) eine \emph{Reihe} charakteristischer Untergruppen. \emph{Lückenlos} wird die Reihe genannt, wenn es für keinen Index \(\mu\) eine charakteristische Untergruppe \(\mathfrak{G}\) von \(\mathfrak{H}\) giebt, die \(\mathfrak{H}_\mu\) enthält, in \(\mathfrak{H}_{\mu+1}\) enthalten ist und von beiden verschieden ist, und wenn ausserdem die erste Gruppe der Reihe die Hauptgruppe \(\mathfrak{E}\), die letzte die Gruppe \(\mathfrak{H}\) selbst ist. Ist \(\mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \mathfrak{A}_3,\penalty300  \cdots \mathfrak{A}_\alpha\) eine \emph{lückenlose Reihe charakteristischer Untergruppen} von \(\mathfrak{H}\), und \(\mathfrak{B}_1,\penalty300  \mathfrak{B}_2,\penalty300  \mathfrak{B}_3,\penalty300  \cdots \mathfrak{B}_\beta\) eine andere, so ist \(\alpha = \beta\), und die Gruppen
\[\mathfrak{A}_1, \ \frac{\mathfrak{A}_2}{\mathfrak{A}_1}, \ \frac{\mathfrak{A}_3}{\mathfrak{A}_2}, \cdots \ \frac{\mathfrak{A}_\alpha}{\mathfrak{A}_{\alpha-1}}\]
sind den Gruppen
\[\mathfrak{B}_1, \ \frac{\mathfrak{B}_2}{\mathfrak{B}_1}, \ \frac{\mathfrak{B}_3}{\mathfrak{B}_2}, \cdots \ \frac{\mathfrak{B}_\alpha}{\mathfrak{B}_{\alpha-1}}\]
abgesehen von der Reihenfolge (holoedrisch) isomorph. Man kann diesen Satz auf demselben Wege beweisen, wie den analogen über die \emph{Hauptreihe} einer Gruppe. Man kann ihn aber auch aus diesem herleiten mittelst des (a. a. O. S. 22) bewiesenen Satzes: Durch passende \NFolio{F47}{1028}Erweiterung des gegebenen Elementensystems kann man eine solche Gruppe \(\mathfrak{H}'\) construiren, dass \(\mathfrak{H}\) und folglich auch jede charakteristische Untergruppe von \(\mathfrak{H}\) eine invariante Untergruppe von \(\mathfrak{H}'\) ist, und dass auch umgekehrt jede in \(\mathfrak{H}\) enthaltene invariante Untergruppe von \(\mathfrak{H}'\) eine charakteristische Untergruppe von \(\mathfrak{H}\) ist. Ebenso wie bei der Hauptreihe hat daher jede der Gruppen \(\frac{\mathfrak{A}_{\mu+1}}{\mathfrak{A}_\mu}\) die Eigenschaft: Eine minimale invariante Untergruppe derselben ist eine einfache Gruppe, jede Hauptreihe ist zugleich eine Reihe, und die einfachen Gruppen, aus denen sie zusammengesetzt ist, sind alle unter einander isomorph.

Sei \(p\) eine Primzahl, und \(\mathfrak{P}\) eine Gruppe der Ordnung \(p^\lambda\), und sei
\[\mathfrak{E}, \ \mathfrak{P}_1, \ \mathfrak{P}_2, \ \mathfrak{P}_3, \cdots \ \mathfrak{P}\]
eine lückenlose Reihe charakteristischer Untergruppen von \(\mathfrak{P}\). Seien
\[1, \ p^{\lambda_1}, \ p^{\lambda_1+\lambda_2}, \ p^{\lambda_1+\lambda_2+\lambda_3}, \cdots \ p^\lambda\]
die Ordnungen dieser Gruppen. Ist \(\varkappa\) die grösste der Zahlen \(\lambda_1,\penalty300  \lambda_2,\penalty300  \lambda_3,\penalty300  \cdots\), so setze ich
\[\vartheta(\mathfrak{P}) = (p-1)(p^2-1) \cdots (p^\varkappa-1). \tag{1.}\]
Ist die Ordnung \(h\) einer Gruppe \(\mathfrak{H}\) durch mehrere verschiedene Primzahlen \(p,\penalty300  q,\penalty300  r,\penalty300  \cdots\) theilbar, \(h = p^\lambda q^\mu r^\nu \cdots\), so enthält \(\mathfrak{H}\) Gruppen \(\mathfrak{P},\penalty300  \mathfrak{Q},\penalty300  \mathfrak{R},\penalty300  \cdots\) der Ordnungen \(p^\lambda,\penalty300  q^\mu,\penalty300  r^\nu,\penalty300  \cdots\). Da je zwei in \(\mathfrak{H}\) enthaltene Gruppen \(\mathfrak{P}\) der Ordnung \(p^\lambda\) conjugirt sind, so hat \(\vartheta(\mathfrak{P})\) für alle diese Gruppen denselben Werth. Ich setze daher
\[\vartheta(\mathfrak{H}) = \vartheta(\mathfrak{P})\,\vartheta(\mathfrak{Q})\,\vartheta(\mathfrak{R}) \cdots. \tag{2.}\]

Für den Fall, dass je zwei Elemente der Gruppe \(\mathfrak{P}\) mit einander vertauschbar sind, lässt sich eine lückenlose Reihe charakteristischer Untergruppen von \(\mathfrak{P}\) auf folgendem Wege bestimmen: Sei \(P_1,\penalty300  P_2,\penalty300  \cdots P_\varrho\) eine Basis unabhängiger Elemente von \(\mathfrak{P}\), und seien \(p^{\varepsilon_1},\penalty300  p^{\varepsilon_2},\penalty300  \cdots p^{\varepsilon_\varrho}\) die Ordnungen jener Elemente. (\emph{\Go{de-F17}{Über Gruppen von vertauschbaren Elementen}}, \textsc{Crelle}'s Journal, Band 86). Ist \(\varepsilon_\xi = \varepsilon_\eta\), so erhält man einen Isomorphismus der Gruppe in sich, indem man dem Elemente
\[P_1^a \cdots P_\xi^x \cdots P_\eta^y \cdots P_\varrho^r\]
das Element
\[P_1^a \cdots P_\eta^x \cdots P_\xi^y \cdots P_\varrho^r\]
zuordnet, das durch Vertauschung der beiden Basiselemente \(P_\xi\) und \(P_\eta\) aus jenem hervorgeht. Die Elemente von \(\mathfrak{P}\), die der Gleichung
\[X^{p^\alpha} = E\]
genügen, bilden eine charakteristische Untergruppe \(\mathfrak{P}_\alpha\). Erhebt man alle Elemente von \(\mathfrak{P}\) auf die \(p^\beta\)\textsuperscript{te} Potenz, so erhält man eine charakteristische \NFolio{F47}{1029}Untergruppe \(\mathfrak{Q}_\beta\). Der grösste gemeinsame Divisor von \(\mathfrak{P}_\alpha\) und \(\mathfrak{Q}_\beta\) ist eine charakteristische Untergruppe \(\mathfrak{P}_{\alpha\beta}\). Dann bilden zunächst
\[\mathfrak{E}, \ \mathfrak{P}_1, \ \mathfrak{P}_2, \ \mathfrak{P}_3 \cdots \ \mathfrak{P}_\lambda\]
eine Reihe charakteristischer Untergruppen, die aber im allgemeinen nicht lückenlos ist. Sei \(\varepsilon_1 \geq \varepsilon_2 \geq \varepsilon_3, \cdots\) und sei
\[\begin{array}{llll} \varepsilon_1 & = \varepsilon_2 & = \cdots = \varepsilon_\xi & = \alpha, \\ \varepsilon_{\xi+1} & = \varepsilon_{\xi+2} & = \cdots = \varepsilon_{\xi+\eta} & = \beta, \\ \varepsilon_{\xi+\eta+1} & = \varepsilon_{\xi+\eta+2} & = \cdots = \varepsilon_{\xi+\eta+\zeta} & = \gamma, \cdots, \end{array}\]
dann kann man zwischen \(\mathfrak{E}\) und \(\mathfrak{P}_1\) die Gruppen
\[\mathfrak{P}_{1,\alpha-1}, \ \mathfrak{P}_{1,\beta-1}, \ \mathfrak{P}_{1,\gamma-1}, \cdots\]
einschieben, zwischen \(\mathfrak{P}_1\) und \(\mathfrak{P}_2\) die Gruppen
\[\mathfrak{P}_1\mathfrak{P}_{2,\alpha-2}, \ \mathfrak{P}_1\mathfrak{P}_{2,\beta-2}, \ \mathfrak{P}_1\mathfrak{P}_{2,\gamma-2}, \cdots\]
u. s. w. Mit Hülfe der obigen Bemerkung über einen Isomorphismus von \(\mathfrak{P}\) in sich selbst ist leicht zu zeigen, dass diese Reihe lückenlos ist. Daher ist \(\varkappa\) die grösste der Zahlen \(\xi,\penalty300  \eta,\penalty300  \zeta,\penalty300  \cdots\).

Ist \(\mathfrak{P}\) eine beliebige Gruppe der Ordnung \(p^\lambda\), so bilden die Elemente von \(\mathfrak{P}\), die mit jedem Elemente von \(\mathfrak{P}\) vertauschbar sind, eine Gruppe \(\mathfrak{P}'\). Ebenso bilden die Elemente von \(\frac{\mathfrak{P}}{\mathfrak{P}'}\), die mit jedem Elemente von \(\frac{\mathfrak{P}}{\mathfrak{P}'}\) vertauschbar sind, eine Gruppe \(\frac{\mathfrak{P}''}{\mathfrak{P}'}\), u. s. w. Die so erhaltenen Gruppen \(\mathfrak{P}',\penalty300  \mathfrak{P}'',\penalty300  \mathfrak{P}''',\penalty300  \cdots \mathfrak{P}\) bilden eine Reihe charakteristischer Untergruppen von \(\mathfrak{P}\). (Vergl. \textsc{Young}, \emph{On the Determination of Groups whose Order is a Power of a Prime}, American Journal of Math. vol. XV (p. 130).)

Nun ist eine charakteristische Untergruppe von einer charakteristischen Untergruppe von \(\mathfrak{H}\) auch eine charakteristische Untergruppe von \(\mathfrak{H}\) selbst. Für die Gruppe vertauschbarer Elemente \(\mathfrak{P}_1\)\Sic{f414} kann man auf dem oben angegebenen Wege eine (in Bezug auf \(\mathfrak{P}_1\)\Sic{f415}) lückenlose Reihe charakteristischer Untergruppen \(\mathfrak{P}'_1,\penalty300  \mathfrak{P}'_2,\penalty300  \mathfrak{P}'_3,\penalty300  \cdots\) construiren, ebenso für die Gruppe \(\frac{\mathfrak{P}''}{\mathfrak{P}'}\) die Untergruppen \(\frac{\mathfrak{P}''_1}{\mathfrak{P}'},\penalty300  \frac{\mathfrak{P}''_2}{\mathfrak{P}'},\penalty300  \frac{\mathfrak{P}''_3}{\mathfrak{P}'},\penalty300  \cdots\). Auf diese Weise erhält man eine vollständigere Reihe charakteristischer Untergruppen von \(\mathfrak{P}\)
\[\mathfrak{P}'_1, \mathfrak{P}'_2, \mathfrak{P}'_3, \cdots \ \mathfrak{P}', \mathfrak{P}''_1, \mathfrak{P}''_2, \mathfrak{P}''_3, \cdots \ \mathfrak{P}'', \cdots.\]

Sind \(\mathfrak{A}\) und \(\mathfrak{B}\) zwei auf einander folgende Gruppen dieser Reihe, so ist \(\frac{\mathfrak{B}}{\mathfrak{A}}\) eine Gruppe von vertauschbaren Elementen, die alle die Ordnung \(p\) (oder 1) haben.

Für den Fall, wo in der Gruppe \(\mathfrak{P}\) der Ordnung \(p^\lambda\) je zwei Elemente vertauschbar sind, brauche ich im Folgenden ausser den oben definirten Zeichen \(\vartheta(\mathfrak{P})\) noch das Zeichen\NFolio{F47}{1030}
\[\Theta(\mathfrak{P}) = (p-1)(p^2-1) \cdots (p^\varrho-1), \tag{3.}\]
wo \(\varrho\) den \emph{Rang} von \(\mathfrak{P}\) bezeichnet. Ist dann \(\mathfrak{Q}\) eine Untergruppe von \(\mathfrak{P}\), so ist ihr Rang \(\sigma \leq \varrho\) (a. a. O. S. 232). Mithin ist \(\Theta(\mathfrak{P})\) durch \(\Theta(\mathfrak{Q})\) theilbar. Eine Gruppe des Ranges \(\varrho\) kann durch \(\varrho\), aber nicht durch weniger als \(\varrho\) Elemente erzeugt werden. Sei \(\mathfrak{R}\) eine Gruppe, die nicht in \(\mathfrak{P}\) enthalten zu sein braucht, die aber mit jedem Elemente von \(\mathfrak{P}\) vertauschbar ist. Sei \(\mathfrak{Q}\) die Gruppe, in die \(\mathfrak{P}\) übergeht, wenn man zwei Elemente von \(\mathfrak{P}\), die \(\pmod{\mathfrak{R}}\) aequivalent sind, nicht als verschieden betrachtet. Erzeugen dann \(P,\penalty300  Q,\penalty300  R,\penalty300  \cdots\) die Gruppe \(\mathfrak{P}\), so erzeugen sie auch die Gruppe \(\mathfrak{Q}\). Mithin ist auch in diesem Falle der Rang von \(\mathfrak{Q}\) \(\sigma \leq \varrho\), und es ist \(\Theta(\mathfrak{P})\) durch \(\Theta(\mathfrak{Q})\) theilbar.

Hat \(\mathfrak{P}_\alpha\) dieselbe Bedeutung wie oben, so ist die Ordnung von \(\mathfrak{P}_1\) gleich \(p^\varrho\) und die Ordnungen von \(\mathfrak{P}_1,\penalty300  \frac{\mathfrak{P}_2}{\mathfrak{P}_1},\penalty300  \frac{\mathfrak{P}_3}{\mathfrak{P}_2},\penalty300  \cdots\) bilden eine abnehmende Reihe (a. a. O. S. 237). Folglich ist \(\varrho \geq \varkappa\), und \(\Theta(\mathfrak{P})\) ist durch \(\vartheta(\mathfrak{P})\) theilbar.

\Head{\SecMark{F47-s2}{§ 2}§ 2.}
\emph{I. Ist eine Gruppe \(\mathfrak{A}\) der Ordnung \(a\) mit einem Elemente \(B\) der Ordnung \(b\) vertauschbar, und sind \(b\) und \(a\vartheta(\mathfrak{A})\) relative Primzahlen, so ist jedes Element von \(\mathfrak{A}\) mit \(B\) vertauschbar.}

Ist \(b = rst \cdots\), und sind je zwei der Zahlen \(r,\penalty300  s,\penalty300  t,\penalty300  \cdots\) relative Primzahlen, so kann man die ganzen Zahlen \(\varrho,\penalty300  \sigma,\penalty300  \tau,\penalty300  \cdots\) so bestimmen, dass
\[\frac{1}{b} = \frac{\varrho}{r} + \frac{\sigma}{s} + \frac{\tau}{t} + \cdots\]
wird. Setzt man dann
\[B^{\frac{b\varrho}{r}} = R, \ B^{\frac{b\sigma}{s}} = S, \ B^{\frac{b\tau}{t}} = T, \cdots,\]
so ist \(B = RST \cdots\). Die Elemente \(R,\penalty300  S,\penalty300  T \cdots\) haben die Ordnungen \(r,\penalty300  s,\penalty300  t \cdots\). Speciell kann man für \(r,\penalty300  s,\penalty300  t \cdots\) die Potenzen der verschiedenen Primzahlen setzen, deren Product \(b\) ist. Ist \(B\) mit \(\mathfrak{A}\) vertauschbar, so ist auch jede Potenz von \(B\) mit \(\mathfrak{A}\) vertauschbar. Kann man nun zeigen, dass \(R,\penalty300  S,\penalty300  T,\penalty300  \cdots\) mit jedem Elemente von \(\mathfrak{A}\) vertauschbar sind, so hat auch \(B\) diese Eigenschaft. Man braucht daher den obigen Satz nur für den Fall zu beweisen, wo \(b = q^\mu\) eine Potenz einer Primzahl \(q\) ist, die nicht in \(a\vartheta(\mathfrak{A})\) aufgeht. Sei \(\mathfrak{B}\) die von den Potenzen von \(B\) gebildete Gruppe der Ordnung \(b\).

Ich betrachte nun zunächst den Fall, wo auch \(a = p^\lambda\) eine Potenz einer Primzahl \(p\) ist. Sei \(\mathfrak{E},\penalty300  \mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \mathfrak{A}_3,\penalty300  \cdots \mathfrak{A}\) eine lückenlose Reihe charakteristischer Untergruppen von \(\mathfrak{A}\), und seien \(1,\penalty300  p^{\lambda_1},\penalty300  p^{\lambda_1+\lambda_2},\penalty300  p^{\lambda_1+\lambda_2+\lambda_3},\penalty300  \cdots p^\lambda\) die Ordnungen dieser Gruppen. Ist dann \(\varkappa\) die grösste der Zahlen \(\lambda_1,\penalty300  \lambda_2,\penalty300  \lambda_3,\penalty300  \cdots\), so ist
\[\vartheta(\mathfrak{A}) = (p-1)(p^2-1) \cdots (p^\varkappa-1).\] \NFolio{F47}{1031}Da \(B\) mit \(\mathfrak{A}\) vertauschbar ist, so ist \(B\) auch mit jeder der Gruppen \(\mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \mathfrak{A}_3,\penalty300  \cdots\) vertauschbar (\emph{\Go{de-F45}{Über endliche Gruppen}} S. 21). Die mit \(\mathfrak{B}\) vertauschbaren Elemente der Gruppe \(\mathfrak{A}_1\mathfrak{B}\) der Ordnung \(p^{\lambda_1}q^{\mu}\) bilden eine Gruppe der Ordnung \(p^{\alpha}q^{\mu}\). Dann ist nach dem \textsc{Sylow}'schen Satze \(p^{\lambda_1-\alpha} \equiv 1 \pmod{q}\). Nun ist aber \(\lambda_1-\alpha \leq \varkappa\) und \(\vartheta(\mathfrak{A})\) ist nicht durch \(q\) theilbar. Folglich ist \(\alpha = \lambda_1\), also ist \(\mathfrak{B}\), ebenso wie \(\mathfrak{A}_1\), eine invariante Untergruppe von \(\mathfrak{A}_1\mathfrak{B}\). Die beiden Gruppen \(\mathfrak{A}_1\) und \(\mathfrak{B}\) sind theilerfremd, weil ihre Ordnungen relative Primzahlen sind. Daher ist jedes Element von \(\mathfrak{A}_1\) mit \(B\) vertauschbar.

Die mit \(\mathfrak{B}\) vertauschbaren Elemente der Gruppe \(\mathfrak{A}_2\mathfrak{B}\) der Ordnung \(p^{\lambda_1+\lambda_2}q^{\mu}\) bilden demnach eine Gruppe, die durch \(\mathfrak{A}_1\) theilbar ist. Mithin ist ihre Ordnung \(p^{\lambda_1+\beta}q^{\mu}\), und weil \(p^{\lambda_2-\beta} \equiv 1 \pmod{q}\) ist, muss \(\beta = \lambda_2\) sein. Folglich sind \(\mathfrak{A}_2\) und \(\mathfrak{B}\) zwei invariante Untergruppen von \(\mathfrak{A}_2\mathfrak{B}\), und da sie theilerfremd sind, so ist jedes Element von \(\mathfrak{A}_2\) mit \(B\) vertauschbar, u. s. w.

Nunmehr nehme ich an, dass \(a\) durch mehrere verschiedene Primzahlen \(p,\penalty300  p_1,\penalty300  p_2,\penalty300  \cdots\) theilbar ist. Da \(B\) mit \(\mathfrak{A}\) vertauschbar ist, so ist \(\mathfrak{A}\mathfrak{B} = \mathfrak{H}\) eine Gruppe der Ordnung \(ab\). Sei \(p^{\lambda}\) die höchste Potenz von \(p\), die in \(ab\), also auch in \(a\) aufgeht, und \(\mathfrak{P}\) eine in \(\mathfrak{A}\) enthaltene Gruppe der Ordnung \(p^{\lambda}\). Da \(\mathfrak{A}\) eine invariante Untergruppe von \(\mathfrak{H}\) ist, so enthält \(\mathfrak{A}\) auch alle Gruppen, die mit \(\mathfrak{P}\) in Bezug auf \(\mathfrak{H}\) conjugirt sind, also alle Untergruppen von \(\mathfrak{H}\), deren Ordnung \(p^{\lambda}\) ist. Bilden die mit \(\mathfrak{P}\) vertauschbaren Elemente von \(\mathfrak{H}\) die Gruppe \(\mathfrak{P}'\) der Ordnung \(p'\), so ist \(\frac{ab}{p'} = r\) die Anzahl der verschiedenen in \(\mathfrak{H}\) enthaltenen Gruppen der Ordnung \(p^{\lambda}\). Zugleich ist \(r\) die Anzahl der in \(\mathfrak{A}\) enthaltenen Gruppen der Ordnung \(p^{\lambda}\), und mithin ist \(a\) durch \(r\), also \(p'\) durch \(b\) theilbar. Folglich enthält \(\mathfrak{P}'\) eine Gruppe \(\mathfrak{B}_0\) der Ordnung \(b = q^{\mu}\). Da aber \(q^{\mu}\) die höchste Potenz von \(q\) ist, die in \(ab\) aufgeht, so giebt es in \(\mathfrak{H}\) ein Element \(H\), das der Gleichung \(H^{-1}\mathfrak{B}_0H = \mathfrak{B}\) genügt. Dann ist \(H^{-1}\mathfrak{P}'H\) durch \(\mathfrak{B}\) theilbar. Ersetzt man \(\mathfrak{P}\) durch \(H^{-1}\mathfrak{P}H\), so wird \(\mathfrak{P}'\) durch \(\mathfrak{B}\) theilbar, also ist \(\mathfrak{P}\) mit \(B\) vertauschbar, und folglich ist, weil \(p\vartheta(\mathfrak{P})\) nicht durch \(q\) theilbar ist, auch jedes Element von \(\mathfrak{P}\) mit \(B\) vertauschbar.

Ebenso wie diese Gruppe \(\mathfrak{P}\) der Primzahl \(p\) entspricht, gehören zu den andern in \(a\) aufgehenden Primzahlen \(p_1,\penalty300  p_2,\penalty300  \cdots\) gewisse Gruppen \(\mathfrak{P}_1,\penalty300  \mathfrak{P}_2,\penalty300  \cdots\). Das kleinste gemeinschaftliche Vielfache dieser Gruppen ist \(\mathfrak{A}\), weil seine Ordnung durch die Ordnung jeder der Gruppen \(\mathfrak{P},\penalty300  \mathfrak{P}_1,\penalty300  \mathfrak{P}_2,\penalty300  \cdots\) theilbar sein muss. Da \(B\) mit jedem Elemente von \(\mathfrak{P},\penalty300  \mathfrak{P}_1,\penalty300  \mathfrak{P}_2,\penalty300  \cdots\) vertauschbar ist, so ist \(B\) auch mit jedem Elemente von \(\mathfrak{A}\) vertauschbar.

\NFolio{F47}{1032}In derselben Weise kann man folgenden Satz beweisen:

\emph{II. Sind die Ordnungen der Gruppe \(\mathfrak{A}\) und des Elementes \(C\) relative Primzahlen, ist \(\mathfrak{B}\) eine invariante Untergruppe von \(\mathfrak{A}\), ist \(C\) mit jedem Elemente von \(\mathfrak{B}\) vertauschbar, und mit jedem Elemente von \(\mathfrak{A} \pmod{\mathfrak{B}}\) vertauschbar, so ist \(C\) auch mit jedem Elemente von \(\mathfrak{A}\) vertauschbar.}

Sei \(\mathfrak{C}\) die Gruppe der Potenzen von \(C\), und seien \(a,\penalty300  b,\penalty300  c\) die Ordnungen der Gruppen \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C}\). Dann sind die Complexe \(\mathfrak{A}\mathfrak{C}\) und \(\mathfrak{B}\mathfrak{C}\) Gruppen, \(\mathfrak{A}\) und \(\mathfrak{B}\mathfrak{C}\) sind invariante Untergruppen von \(\mathfrak{A}\mathfrak{C}\), und \(\mathfrak{C}\) ist eine invariante Untergruppe von \(\mathfrak{B}\mathfrak{C}\). Da aber \(b\) und \(c\) theilerfremd sind, so ist \(\mathfrak{C}\) auch eine invariante Untergruppe von \(\mathfrak{A}\mathfrak{C}\) (\emph{\Go{de-F45}{Über endliche Gruppen},} \Go{de-F45-s2}{§ 2}, I). Die Ordnungen \(a\) und \(c\) der beiden invarianten Untergruppen \(\mathfrak{A}\) und \(\mathfrak{C}\) von \(\mathfrak{A}\mathfrak{C}\) sind theilerfremd. Folglich ist \(C\) mit jedem Elemente von \(\mathfrak{A}\) vertauschbar.

\Head{\SecMark{F47-s3}{§ 3}§ 3.}
\emph{Sind \(a\) und \(b\) theilerfremd, und enthält eine Gruppe \(\mathfrak{H}\) der Ordnung \(ab\) eine invariante Untergruppe \(\mathfrak{A}\) der Ordnung \(a\), so giebt es in \(\mathfrak{H}\) genau \(a\) Elemente, deren Ordnung in \(a\) aufgeht, nämlich die von \(\mathfrak{A}\).}

\emph{Sind auch \(\vartheta(\mathfrak{A})\) und \(b\) theilerfremd, so giebt es in \(\mathfrak{H}\) genau \(b\) Elemente, deren Ordnung in \(b\) aufgeht, und jedes derselben ist mit jedem Elemente von \(\mathfrak{A}\) vertauschbar.}

\emph{Jene \(b\) Elemente erzeugen eine Gruppe \(\mathfrak{H}_1\) der Ordnung \(a_1b\), die eine invariante Untergruppe \(\mathfrak{A}_1\) der Ordnung \(a_1\) enthält. Jedes Element der Gruppe \(\mathfrak{A}_1\) ist mit jedem Elemente von \(\mathfrak{H}\) vertauschbar. Sie ist der grösste gemeinsame Divisor von \(\mathfrak{A}\) und \(\mathfrak{H}_1\) und, ebenso wie diese, eine invariante Untergruppe von \(\mathfrak{H}\).}

Den ersten Theil dieses Satzes habe ich in der Arbeit \emph{\Go{de-F45}{Über endliche Gruppen},} \Go{de-F45-s2}{§ 2}, I bewiesen. Nun sei\FA{q-F47-3-1}
\[\mathfrak{H} = \mathfrak{A}B_1 + \mathfrak{A}B_2 + \cdots + \mathfrak{A}B_b. \tag{1.}\]
Ist \(B\) eins der \(b \pmod{\mathfrak{A}}\) verschiedenen Elemente \(B_1,\penalty300  B_2,\penalty300  \cdots B_b\), so ist die Ordnung von \(B\) ein Divisor von \(h = ab\), also gleich \(rs\), wo \(r\) in \(a\) aufgeht und \(s\) in \(b\). Da \(r\) und \(s\) relative Primzahlen sind, so ist \(B = B^{\varrho}B^{\sigma}\), wo \(B^{\varrho}\) die Ordnung \(r\) und \(B^{\sigma}\) die Ordnung \(s\) hat. Da \(r\) ein Divisor von \(a\) ist, so ist \(B^{\varrho}\) ein Element von \(\mathfrak{A}\), mithin ist \(\mathfrak{A}B^{\varrho} = \mathfrak{A}\) und \(\mathfrak{A}B = \mathfrak{A}B^{\sigma}\). Man kann daher in der Gleichung \Go{de-q-F47-3-1}{(1.)} \(B\) durch \(B^{\sigma}\) ersetzen, also bewirken, dass die Ordnung \(s\) von \(B\) ein Divisor von \(b\) wird. Dann ist \(s\) zu \(a\vartheta(\mathfrak{A})\) theilerfremd, und folglich ist \(B\) nach I, \Go{de-F47-s2}{§ 2} mit jedem Elemente von \(\mathfrak{A}\) vertauschbar. Ist also \(A\) irgend ein Element von \(\mathfrak{A}\), und ist \(r\) seine Ordnung, so ist \(rs\) die Ordnung von \(AB\). Demnach enthält der Complex \(\mathfrak{A}B\) ein und nur ein Element \(B\), dessen Ordnung in \(b\) aufgeht, und die Gruppe \(\mathfrak{H}\) \NFolio{F47}{1033}enthält genau \(b\) solche Elemente, deren Complex
\[\mathfrak{B} = B_1 + B_2 + \cdots + B_b\]
sei. Jedes derselben ist mit jedem Elemente von \(\mathfrak{A}\) vertauschbar.

Alle Elemente von \(\mathfrak{H}\), die mit jedem Elemente von \(\mathfrak{A}\) vertauschbar sind, bilden eine Gruppe \(\mathfrak{H}_0\) der Ordnung \(h_0\). Diese ist durch den Complex \(\mathfrak{B}\) theilbar. Ist \(H\) ein Element von \(\mathfrak{H}\), so bilden alle Elemente von \(\mathfrak{H}\), die mit jedem Elemente von \(H^{-1}\mathfrak{A}H\) vertauschbar sind, die Gruppe \(H^{-1}\mathfrak{H}_0H\). Da \(H^{-1}\mathfrak{A}H = \mathfrak{A}\) ist, so ist folglich auch \(H^{-1}\mathfrak{H}_0H = \mathfrak{H}_0\). Mithin ist \(\mathfrak{H}_0\) eine invariante Untergruppe von \(\mathfrak{H}\). Das kleinste gemeinschaftliche Vielfache von \(\mathfrak{A}\) und \(\mathfrak{H}_0\) ist die in \(\mathfrak{H}\) enthaltene Gruppe \(\mathfrak{A}\mathfrak{H}_0\). Da \(\mathfrak{H}_0\) durch \(\mathfrak{B}\) theilbar ist, so ist \(\mathfrak{A}\mathfrak{H}_0\) durch \(\mathfrak{A}\mathfrak{B} = \mathfrak{H}\) theilbar. Folglich ist \(\mathfrak{A}\mathfrak{H}_0 = \mathfrak{H}\). Ist also \(a_0\) die Ordnung des grössten gemeinsamen Divisors \(\mathfrak{A}_0\) von \(\mathfrak{A}\) und \(\mathfrak{H}_0\), so ist \(a_0h = ah_0\), also \(h_0 = a_0b\). Da \(\mathfrak{A}\) und \(\mathfrak{H}_0\) invariante Untergruppen von \(\mathfrak{H}\) sind, so ist auch \(\mathfrak{A}_0\) eine solche. \(\mathfrak{A}_0\) besteht aus allen Elementen von \(\mathfrak{A}\), die mit jedem Elemente von \(\mathfrak{A}\) vertauschbar sind, und ist demnach durch \(\mathfrak{A}\) allein vollständig bestimmt. Jedes Element von \(\mathfrak{A}_0\) ist mit jedem von \(\mathfrak{A}\) und mit jedem von \(\mathfrak{B}\), also auch mit jedem von \(\mathfrak{A}\mathfrak{B} = \mathfrak{H}\) vertauschbar.

Ist \(H\) ein Element von \(\mathfrak{H}\), so besteht der Complex
\[H^{-1}\mathfrak{B}H = H^{-1}B_1H + H^{-1}B_2H + \cdots + H^{-1}B_bH\]
aus \(b\) verschiedenen Elementen, deren Ordnungen in \(b\) aufgehen. Da \(\mathfrak{H}\) nicht mehr als \(b\) solche Elemente enthält, so ist \(H^{-1}\mathfrak{B}H = \mathfrak{B}\). Erzeugt also der Complex \(\mathfrak{B}\) die Gruppe \(\mathfrak{H}_1\) der Ordnung \(h_1\), so ist \(\mathfrak{H}_1\) eine invariante Untergruppe von \(\mathfrak{H}\), und ebenso der grösste gemeinsame Divisor \(\mathfrak{A}_1\) von \(\mathfrak{A}\) und \(\mathfrak{H}_1\), dessen Ordnung \(a_1\) sei. Da \(\mathfrak{H}_0\) durch \(\mathfrak{H}_1\) theilbar ist, so ist auch \(\mathfrak{A}_0\) durch \(\mathfrak{A}_1\) theilbar, und mithin ist jedes Element von \(\mathfrak{A}_1\) mit jedem Elemente von \(\mathfrak{H}\) vertauschbar. Wie oben ergiebt sich, dass \(a_1h = ah_1\), also \(h_1 = a_1b\) ist.

\Head{\SecMark{F47-s4}{§ 4}§ 4.}
\emph{Sei \(p^{\lambda}\) die höchste Potenz der Primzahl \(p\), die in der Ordnung \(p^{\lambda}ab\) einer Gruppe \(\mathfrak{H}\) aufgeht, und seien je zwei in \(\mathfrak{H}\) enthaltene Gruppen \(\mathfrak{P}\) der Ordnung \(p^{\lambda}\) theilerfremd. Sind \(\vartheta(\mathfrak{P})\) und \(b\) relative Primzahlen, und enthält \(\mathfrak{H}\) genau \(p^{\lambda}b\) Elemente, deren Ordnung in \(p^{\lambda}b\) aufgeht, so enthält \(\mathfrak{H}\) auch genau \(b\) Elemente, deren Ordnung in \(b\) aufgeht, und die mit \(\mathfrak{P}\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe, deren Ordnung \(p^{\lambda}ab'\) ist, wo \(\frac{b}{b'}\) und \(a\) theilerfremd sind, und \(\frac{b}{b'} \equiv 1 \pmod{p^{\lambda}}\) ist.}

Je zwei in \(\mathfrak{H}\) enthaltene Gruppen \(\mathfrak{P}\) und \(\mathfrak{Q}\) der Ordnung \(p^{\lambda}\) sind conjugirt (in Bezug auf \(\mathfrak{H}\)). Daher ist \(\vartheta(\mathfrak{P}) = \vartheta(\mathfrak{Q})\). Die gemachte \NFolio{F47}{1034}Voraussetzung ist also von der Wahl von \(\mathfrak{P}\) unabhängig. Die mit \(\mathfrak{P}(\mathfrak{Q})\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{P}'(\mathfrak{Q}')\) der Ordnung \(h' = p^{\lambda}a'b'\), wo \(b'\) der grösste gemeinsame Divisor von \(h'\) und \(b\) sei. Die Gruppen \(\mathfrak{P}'\) und \(\mathfrak{Q}'\) haben kein Element \(R\) gemeinsam, dessen Ordnung \(pq\) durch \(p\) theilbar ist. Denn sonst hätten sie auch das Element \(R^q = P\) gemeinsam, und dies würde, da seine Ordnung \(p\) ist, jeder der beiden Gruppen \(\mathfrak{P}\) und \(\mathfrak{Q}\) angehören, während diese nach Voraussetzung theilerfremd sind.

Die Gruppe \(\mathfrak{P}'\) enthält \(p^{\lambda}b'c\) Elemente, deren Ordnung in \(p^{\lambda}b'\) (oder \(p^{\lambda}b\)) aufgeht. (\emph{\Go{de-F46}{Verallgemeinerung des \textsc{Sylow}'schen Satzes},} \Go{de-F46-s2}{§ 2}, II.) Ein solches Element \(R\) kann als Product von zwei mit einander vertauschbaren Elementen \(P\) und \(Q\) dargestellt werden, deren Ordnungen in \(p^{\lambda}\) und in \(b\) aufgehen. Mithin gehört \(P\) der Gruppe \(\mathfrak{P}\) an, und folglich ist \(\mathfrak{P}P = \mathfrak{P}\), \(\mathfrak{P}R = \mathfrak{P}PQ = \mathfrak{P}Q\). Das Element \(Q\) gehört als Potenz von \(R\) der Gruppe \(\mathfrak{P}'\) an, seine Ordnung geht in \(b\) auf, ist also zu \(\vartheta(\mathfrak{P})\) theilerfremd. Nach \Go{de-F47-s2}{§ 2} ist daher \(Q\) mit jedem Elemente von \(\mathfrak{P}\) vertauschbar. Folglich enthält der Complex \(\mathfrak{P}Q\) nur ein Element, nämlich \(Q\), dessen Ordnung in \(b\) aufgeht, während die Ordnung jedes der anderen \(p^{\lambda}-1\) Elemente durch \(p\) theilbar ist, aber in \(p^{\lambda}b\) aufgeht. Die \(p^{\lambda}b'c\) Elemente von \(\mathfrak{P}'\), deren Ordnung in \(p^{\lambda}b\) aufgeht, zerfallen also in \(b'c\) Complexe \(\mathfrak{P}R\), und es giebt unter ihnen genau \((p^{\lambda}-1)b'c\) Elemente, deren Ordnung durch \(p\) theilbar ist.

Da \(\mathfrak{P}'\) und \(\mathfrak{Q}'\) conjugirt sind, so enthält auch \(\mathfrak{Q}'\) genau \((p^{\lambda}-1)b'c\) Elemente, deren Ordnung in \(p^{\lambda}b\) aufgeht und durch \(p\) theilbar ist. Zwei Gruppen \(\mathfrak{P}'\) und \(\mathfrak{Q}'\) haben kein solches Element gemeinsam, die Anzahl der verschiedenen in \(\mathfrak{H}\) enthaltenen Gruppen \(\mathfrak{P}'\) ist \(\frac{h}{h'} = \frac{ab}{a'b'}\). Mithin enthält \(\mathfrak{H}\) mindestens \(\frac{ab}{a'b'}(p^{\lambda}-1)b'c\) Elemente, deren Ordnung in \(p^{\lambda}b\) aufgeht und durch \(p\) theilbar ist. Nach der Voraussetzung giebt es aber in \(\mathfrak{H}\) nicht mehr als \(p^{\lambda}b\) Elemente, deren Ordnung in \(p^{\lambda}b\) aufgeht, und zu ihnen gehört das Hauptelement, dessen Ordnung nicht durch \(p\) theilbar ist. Daher ist
\[\frac{a}{a'}c(p^{\lambda}-1)b < p^{\lambda}b, \quad \left(\frac{a}{a'}c-1\right)(p^{\lambda}-1) < 1,\]
also weil \(\frac{a}{a'}\) und \(c\) ganze Zahlen sind,
\[c = 1, \quad a' = a, \quad h' = p^{\lambda}ab'.\]

Da \(b'\) der grösste gemeinsame Divisor von \(h'\) und \(b\) ist, so sind \(a\) und \(\frac{b}{b'}\) theilerfremd.

Die Bedingung, dass \(\vartheta(\mathfrak{P})\) und \(b\), oder, was auch schon genügt, \(\vartheta(\mathfrak{P})\) und \(b'\) relative Primzahlen seien, kann auch durch folgende ersetzt \NFolio{F47}{1035}werden: Jedes Element von \(\mathfrak{H}\), dessen Ordnung in \(b\) aufgeht, und das mit der Gruppe \(\mathfrak{P}\) vertauschbar ist, muss mit jedem Elemente von \(\mathfrak{P}\) vertauschbar sein.

\Head{\SecMark{F47-s5}{§ 5}§ 5.}
\emph{Die Ordnung einer Gruppe \(\mathfrak{H}\) sei \(h = ab\), wo \(a\) und \(b\) relative Primzahlen sind. Sei}
\[a = k^{\alpha} l^{\beta} m^{\gamma} \cdots p^{\lambda},\]
\emph{wo \(k,\penalty300  l,\penalty300  m,\penalty300  \cdots p\) verschiedene Primzahlen sind. Seien \(\mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \mathfrak{M},\penalty300  \cdots \mathfrak{P}\) Gruppen der Ordnungen \(k^{\alpha},\penalty300  l^{\beta},\penalty300  m^{\gamma},\penalty300  \cdots p^{\lambda}\), die in \(\mathfrak{H}\) enthalten sind.}

\emph{Wenn je zwei Elemente von \(\mathfrak{K}\), je zwei von \(\mathfrak{L}, \cdots\) mit einander vertauschbar sind, und wenn \(\Theta(\mathfrak{K})\) und \(\frac{h}{k^{\alpha}}\), \(\Theta(\mathfrak{L})\) und \(\frac{h}{k^{\alpha} l^{\beta}}, \cdots\) relative Primzahlen sind, so enthält \(\mathfrak{H}\) genau \(b\) Elemente, deren Ordnung in \(b\) aufgeht. Ist \(d\) ein Divisor von \(a\), der zu \(\frac{a}{d}\) theilerfremd ist, so enthält \(\mathfrak{H}\) Untergruppen der Ordnung \(d\), und je zwei solche Untergruppen sind conjugirt.}

Da \(m^{\gamma}\) die höchste Potenz von \(m\) ist, die in \(h\) aufgeht, so sind je zwei in \(\mathfrak{H}\) enthaltene Gruppen \(\mathfrak{M}\) und \(\mathfrak{M}_1\) der Ordnung \(m^{\gamma}\) conjugirt. Daher sind auch je zwei Elemente von \(\mathfrak{M}_1\) vertauschbar, und es ist \(\Theta(\mathfrak{M}) = \Theta(\mathfrak{M}_1)\). Die gemachten Voraussetzungen sind also von der Wahl der Gruppen \(\mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \mathfrak{M},\penalty300  \cdots\) unabhängig. Ich nehme an, der obige Satz, der für \(a = 1\) selbstverständlich ist, sei in allen seinen Theilen bewiesen für jede Gruppe \(\mathfrak{H}'\) der Ordnung \(a'b'\), falls \(a' < a\) ist. Dann enthält \(\mathfrak{H}\) genau \(p^{\lambda} b\) Elemente, deren Ordnung in \(p^{\lambda} b\) aufgeht, und es ist also nur noch zu zeigen, dass \(\mathfrak{H}\) genau \((p^{\lambda} - 1)\, b\) Elemente enthält, deren Ordnung in \(p^{\lambda} b\) aufgeht und durch \(p\) theilbar ist.

Jedes solche Element \(R\) kann, und zwar nur in einer Weise, als Product von zwei mit einander vertauschbaren Elementen \(P\) und \(Q\) dargestellt werden, deren Ordnungen in \(p^{\lambda}\) und in \(b\) aufgehen. Man setze also für \(P\) der Reihe nach alle Elemente von \(\mathfrak{H}\), deren Ordnung eine Potenz von \(p\) ist, das Hauptelement \(E\) ausgeschlossen. Jedem \(P\) ordne man die Elemente \(Q\) zu, die mit \(P\) vertauschbar sind, und deren Ordnung in \(b\) aufgeht. Dann stellt \(R = PQ\) jedes Element von \(\mathfrak{H}\) einmal dar, dessen Ordnung in \(p^{\lambda} b\) aufgeht und durch \(p\) theilbar ist.

Die mit \(P\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{Q}\) der Ordnung \(rs\), wo \(r\) in \(a\) aufgeht und \(s\) in \(b\), und wo \(r\) durch \(p^{\lambda}\) theilbar ist. Die Potenzen von \(P\) bilden eine Gruppe \(\mathfrak{N}\) der Ordnung \(p^{\nu} (\nu > 0)\). Diese ist eine invariante Untergruppe von \(\mathfrak{Q}\). Nach den Bemerkungen am Ende des \Go{de-F47-s1}{§ 1} genügt die Gruppe \(\frac{\mathfrak{Q}}{\mathfrak{N}}\) denselben Bedingungen wie \(\mathfrak{H}\). Sie enthält daher, weil \(\frac{r}{p^{\nu}} < a\) ist, genau \(s\) Elemente, deren Ordnung \NFolio{F47}{1036}in \(s\) (oder in \(b\)) aufgeht. Ist \(\mathfrak{N}C\) ein solches, so ist \(C^s\) in \(\mathfrak{N}\) enthalten, also ist \(C^{p^{\nu} s} = E\). Daher kann \(C\) als Product von zwei mit einander vertauschbaren Elementen \(A\) und \(B\) dargestellt werden, deren Ordnungen in \(p^{\nu}\) und \(s\) aufgehen. Dann ist \(C^s = A^s B^s = A^s\) in \(\mathfrak{N}\) enthalten, also da \(s\) nicht durch \(p\) theilbar ist, auch \(A\). Mithin ist \(\mathfrak{N}A = \mathfrak{N}\) und \(\mathfrak{N}C = \mathfrak{N}B\). Als Potenz von \(C\) ist \(B\) mit jedem Elemente von \(\mathfrak{N}\) vertauschbar. Daher enthält der Complex \(\mathfrak{N}B\) nur ein Element, nämlich \(B\), dessen Ordnung in \(s\) aufgeht. In \(\mathfrak{Q}\) giebt es aber \(s\) solche Complexe. Sie enthalten zusammen alle Elemente von \(\mathfrak{Q}\), deren \(s\)\textsuperscript{te} Potenz in \(\mathfrak{N}\) enthalten ist, also auch alle, deren Ordnung in \(s\) aufgeht. Jeder der \(s\) Complexe enthält aber nur ein solches Element. Mithin giebt es in \(\mathfrak{Q}\) genau \(s\) Elemente, deren Ordnung ein Theiler von \(b\) ist.

Die Anzahl der mit \(P\) vertauschbaren Elemente von \(\mathfrak{H}\) ist \(rs\). Die Anzahl der Elemente, die mit \(P\) conjugirt sind in Bezug auf \(\mathfrak{H}\), ist daher \(\frac{ab}{rs}\). Jedem Elemente dieser Classe, wie \(P\), entsprechen \(s\) Elemente \(Q\), die mit \(P\) vertauschbar sind, und deren Ordnung in \(b\) aufgeht. Aus dieser Classe entspringen daher \(\frac{a}{r} b\) Elemente \(R = PQ\). Mithin giebt es in \(\mathfrak{H}\)\FA{q-F47-5-1}
\[ab \sum\limits_{(\mathfrak{H})} \frac{1}{r} = bc \tag{1.}\]
Elemente, deren Ordnung in \(p^{\lambda} b\) aufgeht, und durch \(p\) theilbar ist. Um diese Summe zu bilden, hat man alle Elemente von \(\mathfrak{H}\) zu bestimmen, deren Ordnung eine Potenz von \(p\) ist, davon das Hauptelement auszuschliessen, die übrigen in Classen conjugirter Elemente (in Bezug auf \(\mathfrak{H}\)) zu theilen, aus jeder Classe einen Repraesentanten \(P\) zu wählen, und die Anzahl \(rs\) der mit \(P\) vertauschbaren Elemente von \(\mathfrak{H}\) (die Ordnung von \(\mathfrak{Q}\)) zu bestimmen. Die Anzahl aller Elemente von \(\mathfrak{H}\), deren Ordnung in \(p^{\lambda} b\) aufgeht, ist \(p^{\lambda} b\). Zu ihnen gehört das Hauptelement, dessen Ordnung nicht durch \(p\) theilbar ist. Daher ist \(bc < p^{\lambda} b\), also ist die ganze Zahl
\[c \leq p^{\lambda} - 1.\]

Sei \(\mathfrak{P}\) eine bestimmte in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(p^{\lambda}\). Ist \(P_0\) ein Element der Ordnung \(p^{\nu}\) in \(\mathfrak{H}\), so giebt es ein mit \(P_0\) conjugirtes Element \(P\), das der Gruppe \(\mathfrak{P}\) angehört. Wir können daher die Repraesentanten \(P\) der verschiedenen Classen, auf die sich die Summe \Go{de-q-F47-5-1}{(1.)} bezieht, alle in \(\mathfrak{P}\) wählen. Die mit \(\mathfrak{P}\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{P}'\) der Ordnung \(a'b'\), wo \(a'\) in \(a\) aufgeht und \(b'\) in \(b\).

Um die Summe \Go{de-q-F47-5-1}{(1.)} zu berechnen, führe ich für diese Gruppe \(\mathfrak{P}'\) die nämliche Untersuchung durch, wie oben für \(\mathfrak{H}\). Dieselbe enthält \NFolio{F47}{1037}genau \(p^{\lambda} b'\) Elemente \(R\), deren Ordnung in \(p^{\lambda} b'\) (oder \(p^{\lambda} b\)) aufgeht. Ist wie oben \(R = PQ\), so gehört das Element \(P\), weil seine Ordnung eine Potenz von \(p\) ist, der Gruppe \(\mathfrak{P}\) an. Daher ist \(\mathfrak{P}P = \mathfrak{P}\) und \(\mathfrak{P}R = \mathfrak{P}Q\). Die Ordnung von \(Q\) geht in \(b\) auf, ist also zu \(\Theta(\mathfrak{P})\) theilerfremd. Als Potenz von \(R\) ist \(Q\) mit \(\mathfrak{P}\), und folglich mit jedem Elemente von \(\mathfrak{P}\) vertauschbar. Daher enthält der Complex \(\mathfrak{P}Q\) ein und nur ein Element, nämlich \(Q\), dessen Ordnung in \(b\) aufgeht, während die Ordnung jedes der \(p^{\lambda} - 1\) andern Elemente durch \(p\) theilbar ist. Ist also \(R\) ein Element von \(\mathfrak{P}'\), dessen Ordnung in \(p^{\lambda} b\) aufgeht, so hat jedes Element des Complexes \(\mathfrak{P}R\) dieselbe Eigenschaft. Die Anzahl der Elemente \(R\) ist \(p^{\lambda} b'\). Sie zerfallen folglich in \(b'\) Complexe \(\mathfrak{P}R\), deren jeder ein Element \(Q\) enthält. Demnach enthält \(\mathfrak{P}'\) genau \(b'\) Elemente \(Q\), deren Ordnung in \(b\) aufgeht, und genau \((p^{\lambda} - 1) b'\), deren Ordnung in \(p^{\lambda} b\) aufgeht und durch \(p\) theilbar ist. Man nehme nun in \(\mathfrak{P}'\) die Elemente von \(\mathfrak{P}\), schliesse davon das Hauptelement aus, theile die übrigen in Classen conjugirter Elemente (in Bezug auf \(\mathfrak{P}'\)) und wähle aus jeder Classe einen Repraesentanten \(P\) aus. Die mit \(P\) vertauschbaren Elemente von \(\mathfrak{P}'\) bilden eine Gruppe \(\mathfrak{R}\) der Ordnung \(r's'\), wo \(r'\) in \(a'(a)\) aufgeht und \(s'\) in \(b'(b)\). Dann ist\FA{q-F47-5-2}
\[a'b' \sum\limits_{(\mathfrak{P}')} \frac{1}{r'} = b'(p^{\lambda} - 1). \tag{2.}\]

Die beiden in den Formeln \Go{de-q-F47-5-1}{(1.)} und \Go{de-q-F47-5-2}{(2.)} auftretenden Summen stimmen, wie ich jetzt beweisen werde, Glied für Glied überein. Nach dem letzten Theile des zu beweisenden Satzes enthält die Gruppe \(\frac{\mathfrak{Q}}{\mathfrak{N}}\) eine Untergruppe \(\frac{\mathfrak{B}}{\mathfrak{N}}\) der Ordnung \(\frac{r}{p^{\nu}}\), also \(\mathfrak{Q}\) selbst eine Gruppe \(\mathfrak{B}\) der Ordnung \(r\). Da \(\frac{r}{p^{\lambda}} < a\) ist, so giebt es in \(\mathfrak{B}\) genau \(p^{\lambda}\) Elemente, deren Ordnung in \(p^{\lambda}\) aufgeht. Demnach hat \(\mathfrak{B}\) eine invariante Untergruppe \(\mathfrak{P}_0\) der Ordnung \(p^{\lambda}\). Die beiden Gruppen \(\mathfrak{P}\) und \(\mathfrak{P}_0\) sind in Bezug auf \(\mathfrak{Q}\) conjugirt. Indem man also \(\mathfrak{B}\) durch eine in Bezug auf \(\mathfrak{Q}\) conjugirte Gruppe ersetzt, kann man erreichen, dass \(\mathfrak{P}_0 = \mathfrak{P}\) wird. Dann ist \(\mathfrak{P}\) mit jedem Elemente von \(\mathfrak{B}\) vertauschbar, mithin ist \(\mathfrak{B}\) in \(\mathfrak{P}'\) enthalten und in \(\mathfrak{Q}\), also auch in dem grössten gemeinsamen Divisor von \(\mathfrak{P}'\) und \(\mathfrak{Q}\). Dieser ist die oben benutzte Gruppe \(\mathfrak{R}\) der Ordnung \(r's'\). Folglich ist \(r's'\), also auch \(r'\) durch \(r\) theilbar. Da aber \(\mathfrak{R}\) ein Divisor von \(\mathfrak{Q}\) ist, so ist \(r\) durch \(r'\) theilbar. Mithin ist \(r' = r\). Auch wäre leicht zu beweisen, dass \(s' = b'\) ist.

Die Repraesentanten der verschiedenen Classen, auf die sich die Summe \Go{de-q-F47-5-1}{(1.)} bezieht, gehören alle der Gruppe \(\mathfrak{P}'\) an, und repraesentiren auch für diese verschiedene Classen. Ich will nun aber zeigen, \NFolio{F47}{1038}dass dies die sämmtlichen Classen sind, auf die sich die Summe \Go{de-q-F47-5-2}{(2.)} bezieht. Es ist also zu beweisen:

Sind \(P\) und \(P_0\) zwei (invariante) Elemente von \(\mathfrak{P}\), die conjugirt sind in Bezug auf \(\mathfrak{H}\), so sind sie auch conjugirt in Bezug auf \(\mathfrak{P}'\). Denn sei\FA{q-F47-5-3}
\[H^{-1} P_0 H = P. \tag{3.}\]
Da \(P_0\) der Gruppe \(\mathfrak{P}\) angehört, so ist \(P\) ein Element von
\[H^{-1} \mathfrak{P} H = \mathfrak{P}_0.\]
Mithin ist \(P\) mit jedem Elemente von \(\mathfrak{P}\) und jedem von \(\mathfrak{P}_0\) vertauschbar. Die Gruppe \(\mathfrak{Q}\) ist folglich sowohl durch \(\mathfrak{P}\), wie durch \(\mathfrak{P}_0\) theilbar. Nun ist aber \(p^{\lambda}\) die höchste Potenz von \(p\), die in der Ordnung von \(\mathfrak{Q}\) aufgeht. Daher giebt es in \(\mathfrak{Q}\) ein solches Element \(Q\), dass
\[Q^{-1} \mathfrak{P}_0 Q = \mathfrak{P}\]
ist. Aus diesen Gleichungen folgt
\[\mathfrak{P} H Q = H Q \mathfrak{P},\]
und mithin ist \(HQ = P'\) ein Element von \(\mathfrak{P}'\). Setzt man den Ausdruck \(H = P'Q^{-1}\) in die Gleichung \Go{de-q-F47-5-3}{(3)} ein, so erhält man, da \(Q\) mit \(P\) vertauschbar ist,
\[P'^{-1} P_0 P' = Q^{-1} P Q = P.\]

Demnach können die beiden Summen \Go{de-q-F47-5-1}{(1.)} und \Go{de-q-F47-5-2}{(2.)} auf genau dieselben Repraesentanten bezogen werden. Daher ist
\[a'c = a(p^{\lambda} - 1).\]
Da aber
\[a' \leq a, \quad c \leq p^{\lambda} - 1\]
ist, so muss
\[a' = a, \quad c = p^{\lambda} - 1\]
sein. (Die oben benutzte Gleichung \(r' = r\) drückt für die Gruppe \(\mathfrak{Q}\) dieselbe Eigenschaft aus, wie die Gleichung \(a' = a\) für die Gruppe \(\mathfrak{H}\).) Folglich enthält \(\mathfrak{H}\) genau \((p^{\lambda} - 1) b\) Elemente, deren Ordnung in \(p^{\lambda} b\), aber nicht in \(b\) aufgeht, und genau \(b\) Elemente, deren Ordnung in \(b\) aufgeht.

Die Gruppe \(\frac{\mathfrak{P}'}{\mathfrak{P}}\) der Ordnung \(\frac{a}{p^{\lambda}} b'\) enthält eine Gruppe \(\frac{\mathfrak{A}}{\mathfrak{P}}\) der Ordnung \(\frac{a}{p^{\lambda}}\), also enthält \(\mathfrak{P}'\) eine Gruppe \(\mathfrak{A}\) der Ordnung \(a\).

Auch bei dem Beweise des letzten Theiles des obigen Satzes wende ich den Inductionsschluss an. Er braucht dann nicht mehr bewiesen zu werden, falls man \(h\) in die Factoren \(\frac{a}{p^{\lambda}}\) und \(p^{\lambda} b\) zerlegt, d. h. wenn \(d\) in \(\frac{a}{p^{\lambda}}\) aufgeht, also nur noch, wenn \(d\) durch \(p^{\lambda}\) theilbar ist. Nun enthält aber die Gruppe \(\frac{\mathfrak{A}}{\mathfrak{P}}\) der Ordnung \(\frac{a}{p^{\lambda}}\) eine \NFolio{F47}{1039}Gruppe \(\frac{\mathfrak{D}}{\mathfrak{P}}\) der Ordnung \(\frac{d}{p^\lambda}\), also enthält \(\mathfrak{A}\) eine Gruppe \(\mathfrak{D}\) der Ordnung \(d\). Seien \(\mathfrak{D}\) und \(\mathfrak{D}_0\) irgend zwei in \(\mathfrak{H}\) enthaltene Gruppen der Ordnung \(d\) (die durch \(p^\lambda\) theilbar ist). Will man beweisen, dass sie conjugirt sind in Bezug auf \(\mathfrak{H}\), so kann man jede durch eine beliebige conjugirte Gruppe ersetzen. Dadurch kann man erreichen, dass beide dieselbe Gruppe \(\mathfrak{P}\) der Ordnung \(p^\lambda\) enthalten. Da \(\mathfrak{D}(\mathfrak{D}_0)\) genau \(p^\lambda\) Elemente enthält, deren Ordnung in \(p^\lambda\) aufgeht, so ist \(\mathfrak{P}\) eine invariante Untergruppe von \(\mathfrak{D}\) und \(\mathfrak{D}_0\). Daher sind \(\mathfrak{D}\) und \(\mathfrak{D}_0\) beide in \(\mathfrak{P}'\) enthalten und \(\frac{\mathfrak{D}}{\mathfrak{P}}\) und \(\frac{\mathfrak{D}_0}{\mathfrak{P}}\) beide in \(\frac{\mathfrak{P}'}{\mathfrak{P}}\). Folglich giebt es in \(\frac{\mathfrak{P}'}{\mathfrak{P}}\) ein solches Element \(H\), dass \(\frac{H^{-1}\mathfrak{D}H}{\mathfrak{P}} = \frac{\mathfrak{D}_0}{\mathfrak{P}}\), also \(H^{-1}\mathfrak{D}H = \mathfrak{D}_0\) ist.

\Head{\SecMark{F47-s6}{§ 6}§ 6.}
Ich wende mich nun zur Betrachtung einiger besonders interessanter specieller Fälle des eben entwickelten allgemeinen Satzes. Der einfachste ist der, wo jede der Gruppen \(\mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \cdots \mathfrak{P}\) den Rang \(\varrho = 1\) hat, also eine cyklische Gruppe ist (aus den Potenzen eines Elementes besteht). Dann ist \(\Theta(\mathfrak{K}) = k-1\). Ist also \(k < l < m < \cdots < p\), und ist jede in \(b\) aufgehende Primzahl \(> p\), oder sind allgemeiner \(b\) und \(a\varphi(a)\) relative Primzahlen, so sind die Voraussetzungen sämmtlich erfüllt. Diesen Fall hat \textsc{Burnside} in einer Arbeit \emph{Notes on the Theory of Groups of Finite Order,} Proceedings of the London Math. Soc. vol. XXVI, p. 199 behandelt. Als Beispiel führe ich folgenden Satz an:

\emph{I. Ist \(m\) eine ungerade Zahl, so hat eine Gruppe \(\mathfrak{H}\) der Ordnung \(2^\lambda m\), die ein Element der Ordnung \(2^\lambda\) enthält, eine und nur eine Untergruppe \(\mathfrak{H}_\varkappa\) der Ordnung \(2^{\lambda-\varkappa} m\). Sie besteht aus allen Elementen von \(\mathfrak{H}\), deren Ordnung in \(2^{\lambda-\varkappa} m\) aufgeht. Von den \(\lambda\) charakteristischen Untergruppen \(\mathfrak{H}_1,\penalty300  \mathfrak{H}_2,\penalty300  \cdots \mathfrak{H}_\lambda\) der Gruppe \(\mathfrak{H}\) ist jede durch die folgende theilbar.}

Denn sind \(G_1,\penalty300  G_2,\penalty300  \cdots G_h\) die \(h = 2^\lambda m\) Elemente von \(\mathfrak{H}\), und ist \(A\) eines unter ihnen, so ist
\[\bar{A} = \left(\begin{array}{lll} G_1 & , G_2 & , \cdots G_h \\ G_1 A & , G_2 A & , \cdots G_h A \end{array}\right)\]
eine Permutation derselben. Die so erhaltenen \(h\) verschiedenen Permutationen bilden eine der Gruppe \(\mathfrak{H}\) isomorphe Gruppe \(\bar{\mathfrak{H}}\). Ist \(a\) die Ordnung von \(A\), so besteht \(\bar{A}\) aus \(\frac{h}{a}\) Cyklen von je \(a\) Symbolen. Ist \(L\) ein Element der Ordnung \(2^\lambda\), so ist daher \(\bar{L}\) eine ungerade Permutation. Daher bilden die geraden Permutationen von \(\bar{\mathfrak{H}}\) eine invariante Untergruppe \(\bar{\mathfrak{H}}_1\) der Ordnung \(\frac{h}{2}\). Die ungeraden Permutationen sind die, deren Ordnung durch \(2^\lambda\) theilbar ist, die geraden die, deren \NFolio{F47}{1040}Ordnung in \(2^{\lambda-1} m\) aufgeht. Der Gruppe \(\bar{\mathfrak{H}}_1\) entspricht eine invariante Untergruppe \(\mathfrak{H}_1\) von \(\mathfrak{H}\), die aus allen Elementen von \(\mathfrak{H}\) besteht, deren Ordnung in \(2^{\lambda-1} m\) aufgeht. Sie enthält das Element \(L^2\) der Ordnung \(2^{\lambda-1}\). Mithin hat sie eine invariante Untergruppe \(\mathfrak{H}_2\) der Ordnung \(2^{\lambda-2} m\). Sie besteht aus allen Elementen \(B\) von \(\mathfrak{H}\), deren Ordnung in \(2^{\lambda-2} m\) aufgeht, und die in \(\mathfrak{H}_1\) enthalten sind. Die zweite Bedingung ist aber eine Folge der ersten. Denn wenn die Ordnung von \(B\) in \(2^{\lambda-2} m\) aufgeht, so geht sie auch in \(2^{\lambda-1} m\) auf, und mithin ist \(B\) in \(\mathfrak{H}_1\) enthalten. Folglich ist \(\mathfrak{H}_2\) die einzige in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(2^{\lambda-2} m\), und demnach ist \(\mathfrak{H}_2\) eine charakteristische Untergruppe von \(\mathfrak{H}\).

Der nächste Fall ist der, wo jede der Gruppen \(\mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \cdots \mathfrak{P}\) den Rang 1 oder 2 hat. Hat \(\mathfrak{K}\) den Rang 2, so ist \(\Theta(\mathfrak{K}) = (k-1)(k^2-1)\). Auch dann sind die Voraussetzungen erfüllt, wenn \(k < l < m < \cdots < p\) ist, und jede in \(b\) aufgehende Primzahl \(> p\) ist, oder allgemeiner \(b\) zu \((k^2-1)(l^2-1) \cdots (p^2-1)\) theilerfremd ist. Eine Ausnahme tritt aber hier ein, wenn \(k = 2\) und \(l = 3\) ist, und \(\mathfrak{K}\) den Rang 2 hat.

Die Bedingung, dass \(\Theta(\mathfrak{K})\) und \(\frac{h}{k^\alpha}\) theilerfremd sein sollen, kann durch folgende andere ersetzt werden: Sei \(\mathfrak{C}\) irgend eine Untergruppe von \(\mathfrak{K}\), sei \(\mathfrak{N}\) eine Untergruppe von \(\mathfrak{C}\), und sei \(Q\) ein Element von \(\mathfrak{H}\), dessen Ordnung in \(\frac{h}{k^\alpha}\) aufgeht. Ist dann \(Q\) mit \(\mathfrak{C} \pmod{\mathfrak{N}}\) vertauschbar, so muss \(Q\) mit jedem Elemente von \(\mathfrak{C} \pmod{\mathfrak{N}}\) vertauschbar sein. Es genügt auch zu wissen, dass dieser Bedingung jedes solche Element \(Q\) genügt, dessen Ordnung eine Potenz einer Primzahl ist. Der oben erwähnte Ausnahmefall tritt daher unter folgender Bedingung nicht ein: Ist ein Element \(Q\), dessen Ordnung eine Potenz von 3 ist, mit \(\mathfrak{C} \pmod{\mathfrak{N}}\) vertauschbar, so muss \(Q\) mit jedem Elemente von \(\mathfrak{C} \pmod{\mathfrak{N}}\) vertauschbar sein.

Sei \(\frac{\mathfrak{C}}{\mathfrak{N}} = \mathfrak{P}\) und sei \(\mathfrak{P}_1,\penalty300  \mathfrak{P}_2,\penalty300  \mathfrak{P}_3 \cdots \mathfrak{P}\) eine lückenlose Reihe charakteristischer Untergruppen von \(\mathfrak{P}\). Dann hat jede der Gruppen \(\frac{\mathfrak{P}_{\mu+1}}{\mathfrak{P}_\mu}\) entweder den Rang 1 und die Ordnung 2 oder den Rang 2 und die Ordnung 4. Ist \(Q\) mit jedem Elemente von \(\mathfrak{P}_1\) vertauschbar, mit jedem von \(\frac{\mathfrak{P}_2}{\mathfrak{P}_1}\), von \(\frac{\mathfrak{P}_3}{\mathfrak{P}_2}\) u. s. w., so ist \(Q\) nach Satz II, \Go{de-F47-s2}{§ 2} auch mit jedem Elemente von \(\mathfrak{P}\) vertauschbar. Wenn also \(Q\) zwar mit \(\mathfrak{P}\), aber nicht mit jedem Elemente von \(\mathfrak{P}\) vertauschbar ist, so muss es auch einen solchen Index \(\mu\) geben, dass \(Q\) zwar mit \(\frac{\mathfrak{P}_{\mu+1}}{\mathfrak{P}_\mu}\), aber nicht mit jedem Elemente dieser Gruppe vertauschbar ist. Dann muss \(\frac{\mathfrak{P}_{\mu+1}}{\mathfrak{P}_\mu}\) aber nothwendig \NFolio{F47}{1041}den Rang 2 und die Ordnung 4 haben. Wir können nun die Gruppe \(\frac{\mathfrak{C}}{\mathfrak{N}}\) vollständig durch diese Gruppe \(\frac{\mathfrak{P}_{\mu+1}}{\mathfrak{P}_\mu}\) ersetzen, d. h. wir können voraussetzen, dass \(\frac{\mathfrak{C}}{\mathfrak{N}} = \mathfrak{P}\) den Rang 2 und die Ordnung 4 hat. Dann besteht \(\mathfrak{P}\) aus dem Hauptelemente \(E\) und 3 unter einander vertauschbaren Elementen \(A,\penalty300  B,\penalty300  C\) der Ordnung 2, die den Bedingungen
\[A^2 = E, \; B^2 = E, \; C^2 = E, \; ABC = E\]
genügen. Da \(Q\) mit \(\mathfrak{P}\), aber nicht mit \(A,\penalty300  B,\penalty300  C\) vertauschbar ist, so müssen Relationen der Form
\[QA = BQ, \; QB = CQ, \; QC = AQ\]
bestehen. Daher ist \(Q^3\) mit jedem Elemente von \(\mathfrak{P}\) vertauschbar. Bilden also die Potenzen von \(Q\) die Gruppe \(\mathfrak{Q}\), die von \(Q^3\) die Gruppe \(\mathfrak{R}\), so ist \(\mathfrak{R}\) eine invariante Untergruppe von \(\mathfrak{P}\mathfrak{Q}\), die obigen Relationen gelten auch \(\pmod{\mathfrak{R}}\) und ausserdem ist
\[Q^3 = E \pmod{\mathfrak{R}}.\]
Daher ist \(\frac{\mathfrak{P}\mathfrak{Q}}{\mathfrak{R}}\) die Tetraedergruppe.

\emph{II. Hat jede der Gruppen vertauschbarer Elemente \(\mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \mathfrak{M},\penalty300  \cdots \mathfrak{P}\) der Ordnung \(k^\alpha,\penalty300  l^\beta,\penalty300  m^\gamma,\penalty300  \cdots p^\lambda\) den Rang 1 oder 2, und ist jeder Primfactor von \(b\) grösser als der grösste Primfactor von \(a\), oder ist allgemeiner \(b\) zu \(\Theta(\mathfrak{K})\,\Theta(\mathfrak{L}) \cdots \Theta(\mathfrak{P})\) theilerfremd, so enthält \(\mathfrak{H}\) genau \(b\) Elemente, deren Ordnung in \(b\) aufgeht.}

\emph{Eine Ausnahme tritt nur ein, wenn \(k = 2\), \(l = 3\) ist, \(\mathfrak{K}\) den Rang 2 hat, und \(\mathfrak{H}\) eine Untergruppe hat, deren Ordnung in \(2^\alpha 3^\beta\) aufgeht, und die mit der Tetraedergruppe zusammengesetzt ist.}

Die Gruppen \(\mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \cdots \mathfrak{P}\) haben sicher den Rang 1 oder 2, wenn die Exponenten \(\alpha,\penalty300  \beta,\penalty300  \cdots \lambda\) alle gleich 1 oder 2 sind. Den speciellen Fall, wo \(\alpha = 2, \beta = \gamma = \cdots = \lambda = 1\) ist, hat ebenfalls schon \textsc{Burnside} (a. a. O. S. 202) behandelt. Einen anderen habe ich \emph{\Go{de-F39}{Über auflösbare Gruppen}} § 5 erwähnt. Wie ich bei dieser Gelegenheit bemerke, geht dort aus der Fassung des Satzes nicht deutlich genug hervor, dass \(\mathfrak{H}_{n+1}\) keine invariante Untergruppe von \(\mathfrak{H}\) selbst zu sein braucht.

Mit Hülfe der entwickelten Sätze macht es nun keine besondere Mühe mehr, die Vermuthung zu bestätigen, die ich in der Einleitung jener Arbeit ausgesprochen habe:

\emph{III. Unter allen Gruppen, deren Ordnung ein Product von 5 Primzahlen ist, giebt es nur 3 einfache Gruppen, gebildet von den eigentlichen gebrochenen linearen Substitutionen in Bezug auf einen Primzahlmodul \(p\), von der Ordnung \(\frac{1}{2} p(p^2-1)\) für \(p = 7\), 11 und 13, also von der Ordnung}
\[168 = 2^3 \cdot 3 \cdot 7, \; 660 = 2^2 \cdot 3 \cdot 5 \cdot 11, \; 1092 = 2^2 \cdot 3 \cdot 7 \cdot 13.\]

\NFolio{F47}{1042}Unter allen Gruppen, deren Ordnung ein Product von weniger als 5 Primzahlen ist, giebt es nur eine einfache, die Ikosaedergruppe der Ordnung 60. Wenn also eine Gruppe, deren Ordnung ein Product von 5 Primzahlen ist, zwar zusammengesetzt, aber nicht auflösbar ist, so muss sie aus der Ikosaedergruppe und einer Gruppe von Primzahlordnung zusammengesetzt sein.

Seien \(\mathfrak{F}\) und \(\mathfrak{G}\) irgend zwei Gruppen der Ordnungen \(f\) und \(g\). Indem man die Elemente von \(\mathfrak{G}\) (ausser \(E\)) mit andern Buchstaben bezeichnet, wie die von \(\mathfrak{F}\), erhält man zwei isomorphe Gruppen, die theilerfremd sind. Setzt man dann fest, dass jedes Element von \(\mathfrak{F}\) mit jedem von \(\mathfrak{G}\) vertauschbar sein soll, so ist \(\mathfrak{F}\mathfrak{G} = \mathfrak{H}\) eine Gruppe der Ordnung \(fg\), die zwei theilerfremde invariante Untergruppen \(\mathfrak{F}\) und \(\mathfrak{G}\) hat. Diese triviale Art, aus zwei Gruppen eine dritte zu bilden, hat schon \textsc{Cauchy} gelehrt. Solche Gruppen \(\mathfrak{H}\) sind passend als \emph{zerfallende} bezeichnet worden (\textsc{Dyk\Sic{f416}}, \emph{Math. Ann.} Bd. 17 S. 482).

Ist \(f\) eine Primzahl \(p\), und ist \(\mathfrak{G}\) eine Ikosaedergruppe, so ist \(\mathfrak{H}\) eine Gruppe der Ordnung \(60p\).

Diese zerfallenden Gruppen hatte ich bei meiner Untersuchung von vorn herein von der Betrachtung ausgeschlossen, habe sie aber dann bei der Zusammenstellung der Resultate aufzuführen vergessen. Ausser ihnen giebt es aber, wie a. a. O. behauptet wurde, nur noch zwei zusammengesetzte, aber nicht auflösbare Gruppen, deren Ordnung ein Product von 5 Primzahlen ist. Beide haben die Ordnung 120, jede hat nur eine invariante Untergruppe, die eine die Ikosaedergruppe, die andere eine Gruppe der Ordnung 2. Jene ist die symmetrische Gruppe des Grades 5, diese die Gruppe der linearen Substitutionen
\[x \equiv \alpha x' + \beta y' \quad y \equiv \gamma x' + \delta y' \pmod{5} \qquad (\alpha\delta - \beta\gamma \equiv 1)\]
Diese Resultate, die mir schon bei der Abfassung jener Arbeit bekannt waren, hat \textsc{Hölder} in der kürzlich erschienenen Arbeit \emph{Bildung zusammengesetzter Gruppen} (Math. Ann. Bd. 46) ausführlich bewiesen (vergl. besonders § 60).

Von den zahlreichen Verallgemeinerungen der obigen Resultate erwähne ich hier nur noch die beiden folgenden:

\emph{IV. Sind \(p < q < r\) drei verschiedene Primzahlen, so giebt es ausser der Ikosaedergruppe keine einfache Gruppe der Ordnung \(p^{\alpha}qr\), worin je zwei Untergruppen der Ordnung \(p^{\alpha}\) theilerfremd sind.}

\emph{V. Sind \(p < q < r\) drei verschiedene Primzahlen, so hat eine Gruppe \(\mathfrak{H}\) der Ordnung \(p^2qr^{\gamma}\) eine invariante Untergruppe der Ordnung \(r^{\gamma}\) und ist folglich auflösbar. Nur wenn \(p = 2\), \(q = 3\), \(r = 5\) ist, braucht dies nicht der Fall zu sein. Dann aber hat \(\mathfrak{H}\) eine invariante Untergruppe \(\mathfrak{F}\) der Ordnung \(r^{\gamma-1}\), und \(\frac{\mathfrak{H}}{\mathfrak{F}}\) ist die Ikosaedergruppe.}

\NFolio{F47}{1043}\Head{\SecMark{F47-s7}{§ 7}§ 7.}
Die in \Go{de-F47-s5}{§ 5} betrachtete Gruppe \(\mathfrak{H}\) hat eine Untergruppe der Ordnung \(d\), falls \(d\) und \(\frac{a}{d}\) theilerfremd sind. Dieser Satz lässt sich so verallgemeinern: Die Gruppe \(\mathfrak{K}(\mathfrak{L}, \cdots \mathfrak{P})\) habe eine (für \(\mathfrak{K}\)) charakteristische Untergruppe \(\mathfrak{K}_0(\mathfrak{L}_0, \cdots \mathfrak{P}_0)\) der Ordnung \(k^{\alpha_0}(l^{\beta_0}, \cdots p^{\lambda_0})\). Z. B. kann \(\mathfrak{K}_0 = \mathfrak{E}\) oder \(\mathfrak{K}_0 = \mathfrak{K}\) sein. Dann hat \(\mathfrak{H}\) eine Untergruppe der Ordnung \(d = k^{\alpha_0}l^{\beta_0} \cdots p^{\lambda_0}\). Denn die Gruppe \(\mathfrak{A}\) der Ordnung \(a\) hat die invariante Untergruppe \(\mathfrak{P}\) der Ordnung \(p^{\lambda}\), und diese hat die charakteristische Untergruppe \(\mathfrak{P}_0\). Folglich ist auch \(\mathfrak{P}_0\) eine invariante Untergruppe von \(\mathfrak{A}\). Ferner hat \(\mathfrak{A}\) eine Untergruppe \(\mathfrak{A}_0\) der Ordnung \(\frac{a}{p^{\lambda}}\). Nimmt man nun an, für diese sei die Behauptung schon bewiesen, so hat \(\mathfrak{A}_0\) eine Untergruppe \(\mathfrak{D}_0\) der Ordnung \(\frac{d}{p^{\lambda_0}}\). Die Gruppe \(\mathfrak{P}_0\) ist mit jedem Elemente von \(\mathfrak{A}\), also auch mit jedem von \(\mathfrak{D}_0\) vertauschbar. Mithin hat \(\mathfrak{A}\) die Untergruppe \(\mathfrak{D} = \mathfrak{D}_0\mathfrak{P}_0\) der Ordnung \(d\).

Ich betrachte nun den speciellen Fall, wo jede der Gruppen \(\mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \cdots \mathfrak{P}\) eine cyklische ist. Dann hat \(\mathfrak{P}\) nur eine einzige Untergruppe von gegebener Ordnung \(p^{\lambda_0}\), und diese ist folglich eine charakteristische. Ist also \(d\) irgend ein Divisor von \(a\), so hat \(\mathfrak{H}\) eine Untergruppe \(\mathfrak{D}\) der Ordnung \(d\). Ferner sind je zwei solche Gruppen \(\mathfrak{D}\) und \(\mathfrak{D}'\) conjugirt. Denn seien \(\mathfrak{P}_0\) und \(\mathfrak{P}'_0\) die in ihnen enthaltenen Gruppen der Ordnung \(p^{\lambda_0}\), und seien \(\mathfrak{P}\) und \(\mathfrak{P}'\) Gruppen der Ordnung \(p^{\lambda}\), in denen \(\mathfrak{P}_0\) und \(\mathfrak{P}'_0\) enthalten sind. Dann ist \(\mathfrak{P}' = H^{-1}\mathfrak{P}H\), also auch \(\mathfrak{P}'_0 = H^{-1}\mathfrak{P}_0H\), weil \(\mathfrak{P}\) nur eine Untergruppe der Ordnung \(p^{\lambda_0}\) enthält. Indem man daher \(\mathfrak{D}\) durch eine conjugirte Gruppe ersetzt, kann man erreichen, dass \(\mathfrak{D}\) und \(\mathfrak{D}'\) beide dieselbe (invariante) Untergruppe \(\mathfrak{P}_0\) enthalten. Daraus erhält man das Resultat in derselben Weise wie in \Go{de-F47-s5}{§ 5}.

Sind die Exponenten \(\alpha,\penalty300  \beta,\penalty300  \cdots \lambda\) alle gleich 1, so ergiebt sich aus der Existenz der Gruppe \(\mathfrak{D}\) in besonders einfacher Weise der interessante Satz, den \textsc{Hölder} in der unlängst erschienenen Arbeit \emph{Die Gruppen mit quadratfreier Ordnungszahl} (Göttinger Nachrichten, 1895) entwickelt hat.

Die Ordnung \(h = p_1p_2p_3 \cdots\) der Gruppe \(\mathfrak{H}\) enthalte keinen Primfactor \(p_1,\penalty300  p_2,\penalty300  p_3 \cdots\) in einer höheren als der ersten Potenz. Sei \(\mathfrak{P}_{\alpha}\) eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(p_{\alpha}\), gebildet von den Potenzen des Elementes \(P_{\alpha}\). Um \(\mathfrak{H}\) als transitive Gruppe von Permutationen darzustellen, muss man eine Untergruppe \(\mathfrak{G}\) suchen, welche keine invariante Untergruppe von \(\mathfrak{H}\) (ausser \(\mathfrak{E}\)) enthält. (\emph{\Go{de-F45}{Über endliche Gruppen}} \Go{de-F45-s4}{§ 4}.) Sei \(\mathfrak{F}\) eine von \(\mathfrak{E}\) verschiedene invariante Untergruppe von \(\mathfrak{H}\), \(q\) die grösste in ihrer Ordnung \(f\) enthaltene Primzahl, \(\mathfrak{Q}\) eine in \(\mathfrak{F}\) \NFolio{F47}{1044}enthaltene Gruppe der Ordnung \(q\). Dann ist \(\mathfrak{Q}\) eine invariante Untergruppe von \(\mathfrak{F}\), also auch von \(\mathfrak{H}\), weil \(q\) und \(\frac{f}{q}\) theilerfremd sind (a. a. O. S.\Sic{f417} 2, II). Damit also \(\mathfrak{G}\) keine invariante Untergruppe von \(\mathfrak{H}\) enthält, ist nothwendig und hinreichend, dass sie keine solche Gruppe von Primzahlordnung enthält.

Seien \(\mathfrak{P}_{\alpha},\penalty300  \mathfrak{P}_{\beta},\penalty300  \mathfrak{P}_{\gamma} \cdots\) die invarianten Untergruppen von \(\mathfrak{H}\), deren Ordnungen \(p_{\alpha},\penalty300  p_{\beta},\penalty300  p_{\gamma},\penalty300  \cdots\) Primzahlen sind. Dann ist auch ihr kleinstes gemeinschaftliches Vielfaches \(\mathfrak{P}_{\alpha}\mathfrak{P}_{\beta}\mathfrak{P}_{\gamma} \cdots = \mathfrak{M}\) eine invariante Untergruppe von \(\mathfrak{H}\) der Ordnung \(m = p_{\alpha}p_{\beta}p_{\gamma} \cdots\). Da \(\mathfrak{P}_{\alpha}\) und \(\mathfrak{P}_{\beta}\) theilerfremd sind, so ist \(P_{\alpha}\) mit \(P_{\beta}\) vertauschbar. Folglich ist \(P_{\alpha}P_{\beta}P_{\gamma} \cdots = M\) ein Element der Ordnung \(m\), und \(\mathfrak{M}\) besteht aus den Potenzen von \(M\). Zu den Primzahlen \(p_{\alpha},\penalty300  p_{\beta},\penalty300  p_{\gamma} \cdots\) gehört nothwendig jede in \(h\) enthaltene Primzahl \(p\), die nicht in \(\varphi\left(\frac{h}{p}\right)\) aufgeht, z. B. der grösste Primfactor von \(h\).

Ist \(h = gm\), so hat \(\mathfrak{H}\) eine Untergruppe \(\mathfrak{G}\) der Ordnung \(g\). Durch die Benutzung einer solchen Gruppe \(\mathfrak{G}\) gelingt es nun, das Verfahren von \textsc{Hölder} zu vereinfachen. \(\mathfrak{G}\) enthält keine invariante Untergruppe von \(\mathfrak{H}\). Denn sonst enthielte sie auch eine solche von Primzahlordnung, also eine der Gruppen \(\mathfrak{P}_{\alpha},\penalty300  \mathfrak{P}_{\beta},\penalty300  \mathfrak{P}_{\gamma} \cdots\), während \(g\) durch keine der Primzahlen \(p_{\alpha},\penalty300  p_{\beta},\penalty300  p_{\gamma} \cdots\) theilbar ist. Mithin lässt sich \(\mathfrak{H}\) als transitive Gruppe von Permutationen von \(m = \frac{h}{g}\) Symbolen darstellen. In dieser Darstellung wird das Element \(M\) der Ordnung \(m\) eine Substitution, die aus einem einzigen Cyklus von \(m\) Symbolen besteht, also z. B. durch die lineare Substitution \(y \equiv x + 1 \pmod{m}\) dargestellt werden kann. Die \(b\)\textsuperscript{te} Potenz von \(M\) ist dann die Substitution
\[y \equiv x + b \pmod{m}.\]
Mit der Gruppe \(\mathfrak{M}\), die von diesen Potenzen gebildet wird, ist jede Substitution von \(\mathfrak{H}\) vertauschbar. Sie ist daher von der Form \(y \equiv ax + b \pmod{m}\), wo \(a\) eine Gruppe von \(g\) Werthen durchläuft. Die Substitutionen \(y \equiv ax \pmod{m}\) bilden eine in \(\mathfrak{H}\) enthaltene Gruppe vertauschbarer Elemente der Ordnung \(g\). Dieser ist nach \Go{de-F47-s5}{§ 5} die Gruppe \(\mathfrak{G}\) conjugirt. Also sind auch je zwei Elemente von \(\mathfrak{G}\) vertauschbar. Da \(g\) durch kein Quadrat theilbar ist, so hat \(\mathfrak{G}\) den Rang 1, ist also eine cyklische Gruppe. Mithin lassen sich die \(g\) Werthe von \(a\) alle als Potenzen von einem derselben \(c\) darstellen, der zum Exponenten \(g \pmod{m}\) gehört.

\selectlanguage{german}\frenchspacing
\UnitStart{F48}{1}{1896a. Cogrediente Transformationen bilinearer Formen}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1896, pp.~7–16}
\NFolio{F48}{7}\ChapTitle{Über die cogredienten Transformationen der bilinearen Formen.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Eine Schaar von bilinearen Formen \(B = uB_1 + vB_2\) heisst unter einer andern Schaar \(A = uA_1 + vA_2\) enthalten, wenn zwei von \(u\) und \(v\) unabhängige lineare Substitutionen \(P\) und \(Q\) gefunden werden können, die \(A\) in \(B\) transformiren; zwei Schaaren werden aequivalent genannt, wenn jede unter der andern enthalten ist. Da man zu jeder Form Glieder mit verschwindenden Coefficienten hinzufügen kann, so darf man annehmen, dass die Anzahl \(m\) der Variabeln der ersten Reihe und die Anzahl \(n\) der Variabeln der zweiten Reihe für die Form \(A\) dieselbe ist, wie für \(B\). Dann kann man die Form \(A\) in eine aequivalente Form \(B\) durch zwei Substitutionen \(P\) und \(Q\) überführen, deren Determinanten (von den Graden \(m\) und \(n\)) nicht verschwinden, so dass \(B\) in \(A\) durch die inversen Substitutionen \(P^{-1}\) und \(Q^{-1}\) übergeht.

Eine Invariante von \(A\) erhält man, indem man die Coefficienten von \(A\) nach \(m\) Zeilen und \(n\) Spalten ordnet und den grössten gemeinsamen Divisor aller Determinanten \(k\)ten Grades dieses Systems berechnet. Stimmen die so (für \(k = 1,\penalty300  2,\penalty300  3,\penalty300  \cdots\)) ermittelten Invarianten zweier Formen \(A\) und \(B\) überein, so sind sie aequivalent, falls \(m = n\) ist, und die Determinante von \(A\) nicht identisch verschwindet. (\textsc{Weierstrass}, \emph{Zur Theorie der bilinearen und quadratischen Formen,} Monatsber. 1868). Ist aber \(m\) von \(n\) verschieden, oder ist \(m = n\) und die Determinante von \(A\) für alle Werthe von \(u\) und \(v\) Null, so bestehen zwischen den partiellen Ableitungen erster Ordnung von \(A\) nach den \(m + n\) Variabeln lineare Relationen. Ermittelt man ein vollständiges System solcher Relationen, die von möglichst niedrigen Graden sind, so bilden diese Gradzahlen zusammen mit jenen grössten gemeinsamen Divisoren ein vollständiges Invariantensystem von \(A\) (\textsc{Kronecker}, \emph{Algebraische Reduction der Schaaren bilinearer Formen,} Sitzungsber. 1890).

Ist \(m = n\), und sind die gegebenen Formenschaaren \(A = uA_1 + vA_2\) und \(B = uB_1 + vB_2\) \Sperr{symmetrisch}, oder sind \(A_1\) und \(B_1\) \Sperr{symmetrische}, \(A_2\) und \(B_2\) \Sperr{alternirende} Formen, so haben \textsc{Weierstrass} und \textsc{Kronecker} \NFolio{F48}{8}eine beschränktere Art von Aequivalenz untersucht, indem sie die Bedingung stellten, dass die Substitutionen \(P\) und \(Q\) für die beiden Reihen von Variabeln übereinstimmend (\emph{congruent, cogredient}) sein sollten, und in gleicher Weise lässt sich, wie ich gezeigt habe, der Fall behandeln, wo \(A\) und \(B\) beide \emph{alternirende} Formen sind. Die für die Aequivalenz im weiteren Sinne nothwendigen Bedingungen sind selbstverständlich auch für die engere Art der Aequivalenz erforderlich. Dass sie aber auch hinreichend sind, war von vornherein nicht zu erwarten, und darf wohl als eins der interessantesten Ergebnisse jener Entwicklungen angesehen werden. Den eigentlichen Grund dieser merkwürdigen Erscheinung, der aus den bisherigen Untersuchungen schwer zu erkennen ist, vollständig aufzudecken, ist der Zweck der folgenden Zeilen.

Sind irgend zwei Substitutionen \(P\) und \(Q\) von nicht verschwindender Determinante bekannt, die eine symmetrische (oder alternirende) Form \(A\) in eine Form \(B\) transformiren, die wieder symmetrisch (alternirend) ist, so leite ich aus \(P\) und \(Q\) eine Substitution \(R\) ab, die auf beide Reihen von Variabeln angewendet \(A\) in \(B\) überführt. Die Darstellung der Substitution \(R\) ist von den Formen \(A\) und \(B\) unabhängig und kann ausgeführt werden, ohne dass die Formen \(A\) und \(B\) selbst bekannt zu sein brauchen. Sie erfolgt auch für alternirende Formen nach derselben Regel wie für symmetrische. Daher wird jede symmetrische und jede alternirende Form, die durch die Substitutionen \(P\) und \(Q\) wieder in eine symmetrische resp. alternirende Form transformirt wird, auch durch die auf beide Reihen von Variabeln angewendete Substitution \(R\) in dieselbe übergeführt.

Um den Gedankengang, der mich zu jener Regel geführt hat, kurz darzulegen, bemerke ich, dass \Sperr{alle} Paare von Substitutionen \(X\), \(Y\), welche die symmetrische (oder alternirende) Form \(A\) in die symmetrische (oder alternirende) Form \(B\) überführen, aus \Sperr{einem} solchen Paare \(P\), \(Q\) hervorgehen, indem man mit dieser\Sic{f418} alle Paare von Substitutionen \(U\), \(V\) zusammensetzt, die \(A\) in sich selbst transformiren. Wenn es also cogrediente Substitutionen giebt, die \(A\) in \(B\) transformiren, so müssen sie sich unter den Substitutionen \(X = PU\), \(Y = VQ\) befinden. Sind nun \(P\) und \(Q\) nicht selbst cogredient, so erhält man durch Vertauschung der entsprechenden Variabeln der beiden Reihen in \(A\) und \(B\) aus \(P\) und \(Q\) ein zweites Paar von Substitutionen \(X_0\), \(Y_0\), die \(A\) in \(B\) transformiren, und daraus zunächst ein Paar von Substitutionen \(U_0 = P^{-1}X_0\), \(V_0 = Y_0Q^{-1}\), die \(A\) in sich selbst transformiren. Aus \Sperr{einem} solchen Paar kann man aber, indem man die Substitutionen wiederholt anwendet, neue herleiten, und indem man diese in geeigneter Weise linear combinirt, sogar eine ganze Schaar von Substitutionenpaaren \(U\), \(V\) gewinnen. Diese Schaar enthält zwar im Allgemeinen \NFolio{F48}{9}nicht alle Paare von Substitutionen, die \(A\) in sich selbst verwandeln. Man findet darin aber stets eine endliche Anzahl von Substitutionen \(U\), \(V\), für welche \(X = PU\), \(Y = VQ\) cogredient werden.

Die Coefficienten der Substitutionen \(P\), \(Q\) können durch Anwendung von rationalen Operationen allein aus den Coefficienten der aequivalenten Formen oder Formenschaaren \(A\) und \(B\) gefunden werden (vergl. meine Arbeit \emph{\Go{de-F16}{Theorie der linearen Formen mit ganzen Coefficienten},} \textsc{Crelle}'s Journ. Bd. 86, Einleitung und \Go{de-F16-s13}{§ 13}). Dagegen müssen, wie es in der Natur der Sache liegt, zur Bestimmung der Substitution \(R\) aus \(P\) und \(Q\) eine Anzahl von algebraischen Gleichungen gelöst werden. Ein besonderer Vorzug der hier entwickelten Methode zur Ermittlung von cogredienten Transformationen einer Form in eine aequivalente besteht darin, dass diese unumgänglichen irrationalen Operationen erst am Schlusse der ganzen Rechnung auszuführen sind.

Für die ausführlichen Untersuchungen, die \textsc{Kronecker}, \emph{Über die congruenten Transformationen der bilinearen Formen}, Sitzungsber. 1874, und über die \emph{Algebraische Reduction der Schaaren quadratischer Formen}, Sitzungsber. 1890 und 1891, angestellt hat, giebt die hier dargelegte überaus einfache Überlegung einen vollständigen Ersatz, und mit ihrer Hülfe können auch in der Arbeit von \textsc{Weierstrass} die subtilen Erwägungen umgangen werden, welche die genaue Behandlung des Falles der symmetrischen bilinearen (oder was auf dasselbe hinauskommt, der quadratischen) Formen erfordert (vergl. meine Arbeit \emph{\Go{de-F41}{Über die Elementartheiler der Determinanten}}, Sitzungsber. 1894).

\Head{\SecMark{F48-s1}{§ 1}§ 1.}
Seien \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) die verschiedenen Werthe, für welche die Function
\[\psi(x) = K(x-a)^\alpha (x-b)^\beta (x-c)^\gamma \cdots\]
vom Grade \(m = \alpha + \beta + \gamma + \cdots\) verschwindet, und seien \(F(x),\penalty300  G(x),\penalty300  H(x) \cdots\) beliebig gegebene ganze Functionen. Entwickelt man dann \(F(x) : \psi(x)\) nach steigenden Potenzen von \(x-a\), so sei
\[\frac{A_0}{(x-a)^\alpha} + \frac{A_1}{(x-a)^{\alpha-1}} + \cdots + \frac{A_{\alpha-1}}{x-a} = \frac{A_0 + A_1(x-a) + \cdots + A_{\alpha-1}(x-a)^{\alpha-1}}{(x-a)^\alpha} = \frac{A(x)}{(x-a)^\alpha}\]
das Aggregat der Glieder mit negativen Exponenten. Dieselbe Bedeutung habe \(\frac{B(x)}{(x-b)^\beta}\) für die Entwicklung von \(\frac{G(x)}{\psi(x)}\) nach Potenzen von \(x-b\) u. s. w. Dann ist
\[\chi(x) = A(x)\frac{\psi(x)}{(x-a)^\alpha} + B(x)\frac{\psi(x)}{(x-b)^\beta} + C(x)\frac{\psi(x)}{(x-c)^\gamma} + \cdots\]
eine ganze Function \((m-1)\)\textsuperscript{ten} Grades von \(x\), die folgende Eigenschaften \NFolio{F48}{10}hat: Entwickelt man sie nach Potenzen von \(x-a\), so haben \((x-a)^0,\penalty300  (x-a)^1,\penalty300  \cdots (x-a)^{\alpha-1}\) dieselben Coefficienten, wie in der Entwicklung von \(F(x)\) u. s. w., oder es ist
\[\begin{aligned} &\chi(a) = F(a), \quad \chi'(a) = F'(a), \cdots \quad \chi^{(\alpha-1)}(a) = F^{(\alpha-1)}(a), \\ &\chi(b) = G(b), \quad \chi'(b) = G'(b), \cdots \quad \chi^{(\beta-1)}(b) = G^{(\beta-1)}(b), \cdots. \end{aligned}\]
Genügt die ganze Function \((m-1)\)\textsuperscript{ten} Grades \(\vartheta(x)\) denselben Bedingungen, so ist \(\vartheta(x) - \chi(x)\) durch \(\psi(x)\) theilbar und nur vom \((m-1)\)\textsuperscript{ten} Grade, also identisch Null.

Ist z. B. keiner der Werthe \(a,\penalty300  b,\penalty300  c \cdots\) Null, so kann man eine ganze Function \((m-1)\)\textsuperscript{ten} Grades \(\chi(x)\) so bestimmen, dass \(\left(\chi(x)\right)^2 - x\) durch \(\psi(x)\) theilbar wird. Nachdem man nämlich das Vorzeichen von \(\sqrt{a}\) \((\sqrt{b},\penalty300  \sqrt{c},\penalty300  \cdots)\) beliebig gewählt hat, entwickle man \(\sqrt{x}\) nach steigenden Potenzen von \(x-a\) \((x-b,\penalty300  x-c,\penalty300  \cdots)\) in eine Reihe, die mit \(\sqrt{a}\) \((\sqrt{b},\penalty300  \sqrt{c},\penalty300  \cdots)\) anfängt und bezeichne mit \(F(x)\) \(\left(G(x),\penalty300  H(x),\penalty300  \cdots\right)\) das Aggregat der ersten \(\alpha\) \((\beta,\penalty300  \gamma,\penalty300  \cdots)\) Glieder der Reihe. Ist dann \(\chi(x)\) die oben bestimmte Function, so fängt die Entwicklung von \(\chi(x) - \sqrt{x}\) nach Potenzen von \(x-a\) \((x-b,\penalty300  x-c,\penalty300  \cdots)\) mit \((x-a)^\alpha\) \(\left((x-b)^\beta, (x-c)^\gamma \cdots\right)\) an, und folglich ist \(\chi(x)^2 - x\) durch \(\psi(x)\) theilbar. Dasselbe Verfahren ist auch anwendbar, wenn \(a = 0\) und zugleich \(\alpha = 1\) ist, aber nicht, wenn dann \(\alpha > 1\) ist, weil \(\left(\chi(x)\right)^2 - x\) für \(x = 0\) höchstens von der ersten Ordnung verschwinden kann.

Ich bediene mich nun der Bezeichnungen und Sätze, die ich in meiner Arbeit \emph{\Go{de-F12}{Über lineare Substitutionen und bilineare Formen},} \textsc{Crelle}'s Journ. Bd. 84, entwickelt habe. Sei \(U\) eine Form von nicht verschwindender Determinante, und sei \(\psi(U) = 0\) die Gleichung niedrigsten Grades, der \(U\) genügt, also \(\psi(0)\) von Null verschieden. Ist dann \(\chi(x)^2 - x\) durch \(\psi(x)\) theilbar, so ist
\[\left(\chi(U)\right)^2 = U.\]
Eine beliebige der auf diese Weise (durch bestimmte Wahl der Wurzeln \(\sqrt{a},\penalty300  \sqrt{b},\penalty300  \sqrt{c},\penalty300  \cdots\)) erhaltenen ganzen Functionen von \(U\) bezeiche\Sic{f419} ich mit
\[\chi(U) = U^{\frac{1}{2}} = \sqrt{U}.\]

Da die Determinante von \(V^2\) gleich \(|V^2| = |V|^2\) ist, so ist auch die Determinante
\[|U^{\frac{1}{2}}| = \pm |U|^{\frac{1}{2}},\]
also von Null verschieden. Die conjugirte Form von \(\chi(U)^2 = U\) ist \(\chi(U')^2 = U'\). Unter den verschiedenen Ausdrücken von \(\sqrt{U'}\) giebt es also einen, welcher der Bedingung
\[\sqrt{(U')} = (\sqrt{U})'\]
genügt, und unter den verschiedenen Ausdrücken von \((\sqrt{U})'\) einen, der gleich \(\sqrt{(U')}\) ist. In demselben Sinne gilt die Gleichung\NFolio{F48}{11}
\[\sqrt{(U^{-1})} = (\sqrt{U})^{-1} = U^{-\frac{1}{2}}.\]
Denn ist \(V^2 = U\), so ist \((V^{-1})^2 = U^{-1}\). Da die Determinante von \(U\) nicht verschwindet, so kann man sowohl \(U^{-1}\) als auch \(U^{-\frac{1}{2}}\) als ganze Function von \(U\) darstellen.

In ähnlicher Weise lässt sich jede algebraische oder transcendente Function von \(U\) definiren, die sich in der Umgebung der Stellen \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) regulär verhält. Auch kann \(f(U)\) kürzer als das Residuum von \((xE - U)^{-1} f(x)\) in Bezug auf alle Wurzeln der charakteristischen Gleichung von \(U\) erklärt werden. In dieser Weise hat \textsc{Stickelberger} in seiner akademischen Antrittsschrift »\emph{Zur Theorie der linearen Differentialgleichungen}« (Leipzig 1881) die allgemeine Potenz \(U^x\) definirt und bei der Lösung von linearen Differenzengleichungen und Differentialgleichungen benutzt. Eine weniger genaue Definition giebt \textsc{Sylvester}, \emph{Sur les puissances et les racines de substitutions linéaires}, Compt. Rend. 1882, vol. 94, p. 55. Wie bei der Herleitung der \textsc{Taylor}'schen Reihe aus dem \textsc{Cauchy}'schen Integral gelangt man von der obigen Definition aus am einfachsten zur Entwicklung von \(f(U)\) in eine convergente nach Potenzen von \(U\) oder \(U - aE\) fortschreitende Reihe. In dieser Gestalt wird die Function \(e^U\) definirt und benutzt von \textsc{Schur}, \emph{Zur Theorie der unendlichen\Sic{f420} Transformationsgruppen}, Math. Ann. Bd. 38.

Sind \(A\) und \(B\) zwei Formen von nicht verschwindender Determinante, und setzt man
\[P = B(AB)^{-\frac{1}{2}},\]
so ist
\[PAP = B(AB)^{-\frac{1}{2}}(AB)(AB)^{-\frac{1}{2}} = B,\]
also
\[PAP = B, \quad P^{-1}BP^{-1} = A.\]
Es gilt folglich der Satz:

\emph{Sind \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) und \(B = \sum b_{\alpha\beta} x'_\alpha y'_\beta\) zwei beliebige bilineare Formen, deren Determinanten von Null verschieden sind, so giebt es zwei Substitutionen von der Form}\FA{q-F48-1-1}
\[x_\alpha = \sum\limits_{\beta} p_{\beta\alpha} x'_\beta, \quad y_\alpha = \sum\limits_{\beta} p_{\alpha\beta} y'_\beta, \tag{1.}\]
\emph{die \(A\) in \(B\) transformiren.}

In Bezug auf solche Substitutionen möchte ich noch die folgende Bemerkung hinzufügen: Die Bedingungen dafür, dass zwei Schaaren von bilinearen Formen durch zwei Substitutionen der Form \Go{de-q-F48-1-1}{(1.)} in einander transformirt werden können, haben nicht alle die separirte Form, dass gewisse Invarianten der einen den entsprechenden der andern gleich sind. Auch ist es bei dieser Beschränkung der Aequivalenzbedingungen \NFolio{F48}{12}nicht möglich, die Formenschaaren in Classen aequivalenter Schaaren einzutheilen, weil durch Zusammensetzung von zwei Substitutionen der Form \Go{de-q-F48-1-1}{(1.)} nicht wieder zwei Substitutionen derselben Form erhalten werden.

Ist \(\chi(U)\) irgend eine Function der Form \(U\), so ist
\[B^{-1}\chi(U)B = \chi(B^{-1}UB),\]
und mithin ist, falls \(\chi(U) = U^{-\frac{1}{2}}\) und \(U = BA\) gesetzt wird,
\[B^{-1}(BA)^{-\frac{1}{2}}B = (AB)^{-\frac{1}{2}},\]
also
\[P = B(AB)^{-\frac{1}{2}} = (BA)^{-\frac{1}{2}}B.\]

Sind die Formen \(A\) und \(B\) beide symmetrisch oder beide alternirend, so ist daher
\[P' = \left(B(AB)^{-\frac{1}{2}}\right)' = (B'A')^{-\frac{1}{2}}B' = \pm(BA)^{-\frac{1}{2}}B = \pm P.\]

Sind demnach \(A = \sum a_{\alpha\beta} x_\alpha x_\beta\) und \(B = \sum b_{\alpha\beta} x'_\alpha x'_\beta\) zwei quadratische Formen, deren Determinanten nicht verschwinden, ist also
\[a_{\beta\alpha} = a_{\alpha\beta}, \quad b_{\beta\alpha} = b_{\alpha\beta},\]
so kann \(A\) in \(B\) durch eine Substitution
\[x_\alpha = \sum\limits_{\beta} p_{\alpha\beta} x'_\beta\]
transformirt werden, deren Coefficienten
\[p_{\beta\alpha} = p_{\alpha\beta}\]
ein symmetrisches System bilden.\Fn{Sind \(A\) und \(B\) zwei symmetrische Formen, so genügt man der Gleichung \(P'AP = B\) auch durch die Substitution
\[P = A^{-\frac{1}{2}}B^{\frac{1}{2}}, \quad P' = B^{\frac{1}{2}}A^{-\frac{1}{2}},\]
die aber im allgemeinen nicht die Bedingung \(P' = P\) erfüllt. Vergl. \textsc{Henry Taber}, \emph{On the Linear Transformations between Two Quadrics, Proceedings of the London Math. Soc.}, vol. XXIV, pag. 305. Meine oben erwähnte Arbeit über lineare Substitutionen scheint Hrn. \textsc{Taber} unbekannt geblieben zu sein nach seinen Bemerkungen auf S. 296, die durch die Untersuchungen in jener Arbeit ihre vollständige Erledigung gefunden haben, sowie nach seiner Arbeit \emph{On Orthogonal Substitutions that can be expressed as a Function of a Single Alternate Linear Substitution}, American Journ. vol. 16.} Und sind \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) und \(B = \sum b_{\alpha\beta} x'_\alpha y'_\beta\) zwei alternirende bilineare Formen, deren Determinanten nicht verschwinden, ist also
\[a_{\beta\alpha} = -a_{\alpha\beta}, \quad b_{\beta\alpha} = -b_{\alpha\beta},\]
so kann \(A\) in \(B\) durch cogrediente Substitutionen
\[x_\alpha = \sum\limits_{\beta} q_{\alpha\beta} x'_\beta, \quad y_\alpha = \sum\limits_{\beta} q_{\alpha\beta} y'_\beta\] \NFolio{F48}{13}transformirt werden, deren Coefficienten
\[q_{\beta\alpha} = -q_{\alpha\beta}\]
ein alternirendes System bilden, nämlich \(q_{\alpha\beta} = ip_{\alpha\beta}\). Sind allgemeiner \(a_{\beta\alpha}\) und \(a_{\alpha\beta}\), \(b_{\beta\alpha}\) und \(b_{\alpha\beta}\), \(y_\alpha\) und \(x_\alpha\), \(y'_\alpha\) und \(x'_\alpha\) conjugirt complexe Grössen, so kann man die bilineare Form \(A\) durch zwei Substitutionen \Go{de-q-F48-1-1}{(1.)} in \(B\) transformiren\Rem{10}, in denen \(p_{\beta\alpha}\) und \(p_{\alpha\beta}\) conjugirt complexe Grössen sind.

\Head{\SecMark{F48-s2}{§ 2}§ 2.}
Sei \(A\) eine bilineare Form von \(n\) Variabelnpaaren, seien \(P\) und \(Q\) zwei Substitutionen von nicht verschwindender Determinante, und sei
\[PAQ = B\]
eine mit \(A\) aequivalente Form. Sind \(A\) und \(B\) beide symmetrisch oder beide alternirend, so erhält man durch Übergang zu den conjugirten Formen
\[Q'AP' = B\]
und mithin
\[PAQ = Q'AP', \quad (Q'^{-1}P)A = A(P'Q^{-1}),\]
oder wenn man \(Q'^{-1}P = U\), also \(P'Q^{-1} = U'\) setzt,
\[UA = AU'.\]
Daher ist \(U^2A = UAU' = AU'^2\), allgemein \(U^kA = AU'^k\), also auch wenn \(\chi(U)\) eine beliebige ganze Function von \(U\) ist,
\[\chi(U)A = A\chi(U'),\]
und wenn die Determinante von \(\chi(U)\) nicht verschwindet,
\[\chi(U)^{-1}A\chi(U') = A, \quad P\chi(U)^{-1}A\chi(U')Q = B,\]
also wenn man
\[P\chi(U)^{-1} = S, \quad \chi(U')Q = R\]
setzt, \(SAR = B\). Sollen nun diese Substitutionen cogredient sein, so muss \(S = R'\), also
\[P\chi(U)^{-1} = Q'\chi(U), \quad U = Q'^{-1}P = \chi(U)^2, \quad \chi(U) = U^{\frac{1}{2}}\]
sein, und umgekehrt, wenn
\[R = (P'Q^{-1})^{\frac{1}{2}}Q,\]
ist, so ist auch
\[R'AR = B.\]

Sind \(A_1,\penalty300  A_2,\penalty300  A_3,\penalty300  \cdots\) mehrere symmetrische oder alternirende Formen der Art, dass die Formen \(PA_1Q,\penalty300  PA_2Q,\penalty300  PA_3Q \cdots\) ebenfalls symmetrisch bez. alternirend sind, so ist, da \(R\) nur von \(P\) und \(Q\) abhängt, aber nicht von \(A\) und \(B\),
\[PA_1Q = R'A_1R, \quad PA_2Q = R'A_2R, \cdots\] \NFolio{F48}{14}also auch
\[P(u_1 A_1 + u_2 A_2 + u_3 A_3 + \cdots) Q = R'(u_1 A_1 + u_2 A_2 + u_3 A_3, \cdots) R.\text{\Sic{f421}}\]

Seien z. B. \(A\) und \(B\) zwei bilineare Formen, \(A'\) und \(B'\) die conjugirten Formen, und seien die Formenschaaren \(uA + vA'\) und \(uB + vB'\) aequivalent, also
\[P(uA + vA') Q = uB + vB'.\]

Setzt man
\[u + v = u_1, \quad u - v = u_2, \quad A + A' = A_1, \quad A - A' = A_2, \quad B + B' = B_1, \quad B - B' = B_2,\]
so ist auch
\[P(u_1 A_1 + u_2 A_2) Q = u_1 B_1 + u_2 B_2.\]

Da nun die Formen \(A_1\) und \(B_1\) symmetrisch, \(A_2\) und \(B_2\) alternirend sind, so kann man eine Substitution \(R\) so bestimmen, dass
\[R'(u_1 A_1 + u_2 A_2) R = u_1 B_1 + u_2 B_2, \quad R'(uA + vA') R = uB + vB'\]
wird, also die Gleichung
\[R'AR = B\]
besteht, von der die Gleichung \(R'A'R = B'\) eine Folge ist. Man gelangt so zu dem Hauptresultate der oben citirten Arbeit von \textsc{Kronecker} (vergl. auch \textsc{Christoffel}, \emph{Theorie der bilinearen Formen}, \textsc{Crelle}'s Journ. Bd. 68):

\emph{Damit zwei bilineare Formen \(A\) und \(B\) durch \Sperr{cogrediente} Substitutionen in einander transformirt werden können, ist nothwendig und hinreichend, dass die Formenschaaren \(uA + vA'\) und \(uB + vB'\) aequivalent sind.}

\Head{\SecMark{F48-s3}{§ 3}§ 3.}
Die eben benutzte Methode lässt sich auch auf \Sperr{orthogonale} Formen anwenden. Seien \(A\) und \(B\) zwei orthogonale Formen, also
\[A' = A^{-1}, \quad B' = B^{-1},\]
und seien \(P\) und \(Q\) irgend zwei Substitutionen, die \(A\) in \(B\) transformiren,
\[PAQ = B.\]
Geht man zu den conjugirten Formen über, so erhält man
\[Q'A^{-1}P' = B^{-1}, \quad P'^{-1}AQ'^{-1} = B = PAQ,\]
also
\[(P'P)A = A(QQ')^{-1}, \quad A^{-1}(P'P)A = (QQ')^{-1}.\]
Daher sind die Substitutionen
\[U = P'P, \quad V = (QQ')^{-1} = A^{-1}UA\]
ähnlich, genügen also derselben Gleichung \(\psi(U) = 0\) und \(\psi(V) = 0\). Ferner ist
\[A^{-1}U^k A = V^k, \quad A^{-1}\chi(U)A = \chi(V),\] \NFolio{F48}{15}mithin, wenn die Determinante von \(\chi(U)\) nicht verschwindet,
\[\chi(U)^{-1}A\chi(V) = A, \quad P\chi(U)^{-1}A\chi(V)Q = B.\]
Setzt man also
\[P\chi(U)^{-1} = R, \quad \chi(V)Q = S,\]
so ist
\[RAS = B.\]
Ist \(R\) eine orthogonale Form, so ist auch \(S = A^{-1}R^{-1}B\) eine solche. Dazu ist erforderlich, dass \(R' = R^{-1}\), also, weil \(U' = U = P'P\) ist, dass
\[\chi(U)^{-1}P' = \chi(U)P^{-1}, \quad U = P'P = \chi(U)^2, \quad \chi(U) = U^{\frac{1}{2}}\]
ist. Sind \(A_1,\penalty300  A_2,\penalty300  A_3,\penalty300  \cdots\) mehrere orthogonale Formen, die durch die Substitutionen \(P, Q\) wieder in orthogonale Formen \(B_1,\penalty300  B_2,\penalty300  B_3,\penalty300  \cdots\) übergehen, so kann man, da \(R\) und \(S\) von \(A\) und \(B\) unabhängig sind, zwei orthogonale Substitutionen \(R, S\) so bestimmen, dass
\[R(u_1 A_1 + u_2 A_2 + u_3 A_3 + \cdots) S = u_1 B_1 + u_2 B_2 + u_3 B_3 + \cdots\]
wird, und dass \(R\) und \(S\) von den Parametern \(u_1,\penalty300  u_2,\penalty300  u_3,\penalty300  \cdots\) nicht abhängen.

Seien \(A\) und \(B\) zwei \Sperr{ähnliche} Formen, die beide symmetrisch, oder beide alternirend, oder beide orthogonal sind. Es giebt also eine Substitution \(P\), die der Bedingung
\[P^{-1}AP = B\]
genügt. Daher ist auch
\[P^{-1}(A - rE)P = B - rE,\]
also sind die Formenschaaren \(A - rE\) und \(B - rE\) aequivalent. Nun ist die Form \(E\) sowohl symmetrisch als orthogonal. Man kann daher die Regeln dieses oder des vorigen Paragraphen anwenden und erhält das Resultat: Ist \(P\) eine \Sperr{beliebige} Substitution, so ist stets
\[R = (PP')^{-\frac{1}{2}}P = (PP')^{\frac{1}{2}}P'^{-1}\]
eine orthogonale Substitution (\textsc{Kelland} \emph{and} \textsc{Tait}, \emph{Quaternions, Chap. X.}). Diese genügt der Bedingung
\[R'AR = R^{-1}AR = B.\]
So ergiebt sich der Satz, den ich in \textsc{Crelle}'s \emph{Journal} Bd. 84, S. 21 und 58, abgeleitet habe:

\emph{Sind zwei symmetrische oder zwei alternirende oder zwei orthogonale Formen ähnlich, so sind sie auch congruent und können durch eine orthogonale Substitution in einander transformirt werden.}

Die Form \(U = PP' = PEP'\) ist der Form \(E\) congruent. Setzt man also die entsprechenden Variabeln der beiden Reihen einander gleich, so geht die symmetrische bilineare Form \(U\) in eine quadratische Form über, die durch die Substitution \(P'^{-1}\) in eine Summe von Quadraten transformirt wird. Dieselbe ist daher, wenn die Coefficienten von \(P\) reell sind, eine definite positive Form, und folglich sind die Wurzeln \NFolio{F48}{16}\(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) der charakteristischen Gleichung von \(U\) alle reelle positive Grössen. Aus der Regel zur Bildung von \(\chi(U) = U^{\frac{1}{2}}\) folgt daher, dass auch die Coefficienten jeder dieser Formen reell sind, und mithin ist \(R\) eine reelle orthogonale Substitution.

Ist \(U\) irgend eine Form von nicht verschwindender Determinante, und ist
\[\varphi(x) = (x-a)^{\varkappa}(x-b)^{\lambda}(x-c)^{\mu} \cdots = |xE - U|\]
ihre charakteristische Determinante, so ist die charakteristische Function von \(\chi(U) = U^{\frac{1}{2}}\) gleich
\[\bigl(x - \chi(a)\bigr)^{\varkappa}\bigl(x - \chi(b)\bigr)^{\lambda}\bigl(x - \chi(c)\bigr)^{\mu} \cdots = (x - \sqrt{a})^{\varkappa}(x - \sqrt{b})^{\lambda}(x - \sqrt{c})^{\mu} \cdots,\]
und folglich ist die Determinante dieser Form
\[\left|\sqrt{U}\right| = \sqrt{a}^{\varkappa} \sqrt{b}^{\lambda} \sqrt{c}^{\mu} \cdots.\]
Durch passende Wahl von \(\sqrt{a},\penalty300  \sqrt{b},\penalty300  \sqrt{c},\penalty300  \cdots\), also durch passende Bestimmung von \(\sqrt{U}\) kann man daher erreichen, dass die Determinante von \(\sqrt{U}\) gleich dem einen oder dem andern der beiden Werthe von \(\sqrt{|U|}\) wird, ausgenommen, wenn die Exponenten \(\varkappa,\penalty300  \lambda,\penalty300  \mu,\penalty300  \cdots\) alle gerade sind, also wenn \(\varphi(x)\) ein Quadrat ist. In diesem Falle ist
\[\left|\sqrt{U}\right| = a^{\frac{\varkappa}{2}} b^{\frac{\lambda}{2}} c^{\frac{\mu}{2}} \cdots\]
eindeutig bestimmt. Ist
\[\sqrt{\varphi(x)} = (x-a)^{\frac{\varkappa}{2}}(x-b)^{\frac{\lambda}{2}}(x-c)^{\frac{\mu}{2}} \cdots = \vartheta(x),\]
so ist
\[\left|\sqrt{U}\right| = (-1)^{\frac{n}{2}} \vartheta(0).\]
Ist \(\varphi(x)\) nicht in lineare Factoren zerlegt, so kann man die Coefficienten der ganzen Function \(\vartheta(x)\) aus den Coefficienten von \(\varphi(x)\) durch rationale Operationen erhalten, und diese Function ist eindeutig bestimmt durch die Bedingung, dass darin der Coefficient der höchsten Potenz von \(x\) gleich \(+1\) sein soll.

Durch geeignete Wahl von \((PP')^{\frac{1}{2}}\) kann man also erreichen, dass \(R\) eine eigentliche oder eine uneigentliche orthogonale Substitution wird, ausser wenn die charakteristische Function von \(PP'\) ein Quadrat ist. In diesem Falle ist das Vorzeichen der Determinante der Substitution \(R\) von der Wahl jener Quadratwurzel unabhängig.

\selectlanguage{german}\frenchspacing
\UnitStart{F49}{1}{1896b. Vertauschbare Matrizen}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1896, pp.~601–614}
\NFolio{F49}{601}\ChapTitle{Über vertauschbare Matrizen.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Im Jahre 1884 veröffentlichte \textsc{Weierstrass} in den Göttinger Nachrichten eine Arbeit \emph{Zur Theorie der aus \(n\) Haupteinheiten gebildeten complexen Grössen}, deren Ergebnisse er schon 1861 in seinen Vorlesungen vorgetragen hatte, und im Jahre 1885 legte \textsc{Dedekind} ebenda unter demselben Titel seine eigenen diesen Gegenstand betreffenden Untersuchungen vor, die er zum Theil schon 1871 in der zweiten Auflage der \textsc{Dirichlet}'schen Vorlesungen über Zahlentheorie mitgetheilt hatte. Sieht man von der philosophischen Einkleidung jener Entwicklungen ab, so bildet ihren Angelpunkt ein algebraischer Satz, der, wie auch \textsc{Dedekind} (S. 157, (90)) besonders hervorhebt, alle übrigen Resultate in sich begreift. Dieser gilt aber in einem weiteren Umfange, d. h. unter geringeren Voraussetzungen, als er in jenen Arbeiten bewiesen ist, und lässt sich in rein algebraischer Form so aussprechen:

I. \emph{Sind \(a_{\alpha\beta\gamma}\) \((\alpha,\penalty300  \beta = 1,\penalty300  2,\penalty300  \cdots n; \gamma = 1,\penalty300  2,\penalty300  \cdots m)\) irgend \(mn^2\) Grössen, die den Bedingungen}
\[\sum\limits_{\lambda} a_{\alpha\lambda\gamma}\, a_{\lambda\beta\delta} = \sum\limits_{\lambda} a_{\alpha\lambda\delta}\, a_{\lambda\beta\gamma}\]
\emph{genügen, und setzt man}
\[a_{\alpha\beta} = \sum\limits_{\gamma} a_{\alpha\beta\gamma}\, x_{\gamma},\]
\emph{so ist die Determinante \(n\)\textsuperscript{ten} Grades \(|a_{\alpha\beta}|\) ein Product von \(n\) linearen Functionen der \(m\) unabhängigen Variabeln \(x_1,\penalty300  x_2,\penalty300  \cdots x_m\).}

Dieser Satz lässt sich noch etwas verallgemeinern. Schon \textsc{Study} hat in seiner Arbeit \emph{Über Systeme von complexen Zahlen} (Göttinger Nachrichten, 1889) darauf hingewiesen, dass viele der in diesem Zusammenhange abgeleiteten Resultate sich von bekannten Sätzen der Theorie der linearen Transformationen nur in der Ausdrucksweise unterscheiden. Ich werde mich daher hier der symbolischen Bezeichnung für die Zusammensetzung der Matrizen (Formen) bedienen, die ich in meiner (im Folgenden mit L. citirten) Arbeit \emph{\Go{de-F12}{Über lineare Substitutionen und bilineare Formen}} (\textsc{Crelle}'s Journal, Bd. 84) auseinandergesetzt habe. Mit ihrer Hülfe kann dann der Satz so formulirt werden:

\NFolio{F49}{602}II. \emph{Ist \(f(x,\penalty300  y,\penalty300  z,\penalty300  \cdots)\) eine beliebige Function der \(m\) Variabeln \(x,\penalty300  y,\penalty300  z,\penalty300  \cdots\), sind \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) \(m\) Formen, von denen je zwei vertauschbar sind, und sind \(a_1,\penalty300  a_2,\penalty300  a_3,\penalty300  \cdots\) (resp. \(b_1,\penalty300  b_2,\penalty300  b_3 \cdots; c_1,\penalty300  c_2,\penalty300  c_3,\penalty300  \cdots\)) die Wurzeln der charakteristischen Gleichung von \(A\) (resp. \(B,\penalty300  C,\penalty300  \cdots\)), so lassen diese Wurzeln sich einander, und zwar unabhängig von der Wahl von \(f\), so zuordnen, dass die Determinante der Form \(f(A,\penalty300  B,\penalty300  C,\penalty300  \cdots)\) gleich dem Producte}
\[f(a_1, b_1, c_1, \cdots)\, f(a_2, b_2, c_2, \cdots)\, f(a_3, b_3, c_3, \cdots) \cdots\]
\emph{wird.}

Wendet man diesen Satz auf die Function \(r - f(x,\penalty300  y,\penalty300  z,\penalty300  \cdots)\) an, wo \(r\) ein unbestimmter Coefficient ist, so erkennt man, dass er identisch ist mit dem (scheinbar) allgemeineren Satze:

III. \emph{Die Grössen \(f(a_1,\penalty300  b_1,\penalty300  c_1,\penalty300  \cdots),\penalty300  f(a_2,\penalty300  b_2,\penalty300  c_2,\penalty300  \cdots),\penalty300  f(a_3,\penalty300  b_3,\penalty300  c_3,\penalty300  \cdots),\penalty300  \cdots\) sind die Wurzeln der charakteristischen Gleichung der Form \(f(A,\penalty300  B,\penalty300  C,\penalty300  \cdots)\).}

Der Satz enthält, da die Zuordnung der Wurzeln für jede Function \(f\) dieselbe ist, in sich selbst das Mittel, dieselbe zu definiren. Sind nämlich \(x,\penalty300  y,\penalty300  z,\penalty300  \cdots\) unabhängige Variable (unbestimmte Coefficienten), und wendet man ihn auf die Form \(Ax + By + Cz + \cdots\) an, so erkennt man, dass
\[a_1 x + b_1 y + c_1 z + \cdots, \; a_2 x + b_2 y + c_2 z + \cdots, \; a_3 x + b_3 y + c_3 z + \cdots, \cdots\]
die Wurzeln ihrer charakteristischen Gleichung sind, wodurch die gesuchte Zuordnung bestimmt ist. Dies Theorem ist eine Verallgemeinerung des L. \Go{de-F12-s3}{§ 3}, III entwickelten Satzes:

IV. \emph{Sind \(r_1,\penalty300  r_2,\penalty300  \cdots r_n\) die Wurzeln der charakteristischen Gleichung der Form \(A\), so sind \(f(r_1),\penalty300  f(r_2),\penalty300  \cdots f(r_n)\) die Wurzeln der charakteristischen Gleichung der Form \(f(A)\).}

Setzt man diesen leicht zu beweisenden Satz als bekannt voraus, so braucht man, um zu dem allgemeinen Satze III zu gelangen, nur noch folgenden speciellen Fall davon zu beweisen:

V. \emph{Sind \(A\) und \(B\) zwei mit einander vertauschbare Formen, und sind \(x\) und \(y\) zwei Variable, so sind die Wurzeln der charakteristischen Gleichung der Form \(Ax + By\) ganze lineare Functionen von \(x\) und \(y\).}

Denn nehmen wir diesen Satz als bewiesen an, so ist die Determinante der Form \(Er + Ax + By\) gleich \((r + a_1 x + b_1 y)\,(r + a_2 x + b_2 y) \cdots\). Setzt man \(x = 1\) und \(y = 0\), so erkennt man, dass \(a_1,\penalty300  a_2,\penalty300  \cdots\) die Wurzeln der charakteristischen Gleichung von \(A\), oder wie ich der Kürze halber sagen will, die Wurzeln von \(A\) sind, und ebenso, dass \(b_1,\penalty300  b_2,\penalty300  \cdots\) dieselbe Bedeutung für \(B\) haben. Ist nun die Form \(C\) mit \(A\) und \(B\) vertauschbar, so ist \(C\) auch mit \(Ax + By\) vertauschbar. Daher lassen sich die Wurzeln \(a_1 x + b_1 y,\penalty300  a_2 x + b_2 y,\penalty300  \cdots\) von \(Ax + By\) den Wurzeln \(c_1,\penalty300  c_2,\penalty300  \cdots\) von \(C\) so zuordnen, dass die Wurzeln von \((Ax + By) + Cz\) gleich \((a_1 x + b_1 y) + c_1 z,\penalty300  (a_2 x + b_2 y) + c_2 z,\penalty300  \cdots\) werden. Ebenso erkennt man, dass \NFolio{F49}{603}der analoge Satz für ein System von beliebig vielen Formen gilt, von denen je zwei mit einander vertauschbar sind. Nach dem Satze L. \Go{de-F12-s1}{§ 1}, II behält aber das System diese Eigenschaft, wenn man zu seinen Formen beliebige Functionen von \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) hinzufügt. Fügt man zunächst \(A^2\) hinzu, und sind \(h_1, h_2 \cdots\) die Wurzeln von \(A^2\) in passender Anordnung, so sind \(a_\nu x + b_\nu y + c_\nu z + \cdots + h_\nu u\) \((\nu = 1, 2 \cdots n)\) die Wurzeln von \(Ax + By + Cz \cdots + A^2 u\). Setzt man \(y = z = \cdots = 0\), so sind also \(a_\nu x + h_\nu u\) die Wurzeln von \(Ax + A^2 u\), und da diese nach Satz IV gleich \(a_\nu x + a_\nu^2 u\) sind, so muss \(h_\nu = a_\nu^2\) sein. Ebenso sind die Wurzeln der Form \(Ax + By + Cz + \cdots + A^2 u + B^2 v + ABw\) gleich \(a_\nu x + b_\nu y + c_\nu z + \cdots + a_\nu^2 u + b_\nu^2 v + h_\nu w\), wo \(h_1,\penalty300  h_2,\penalty300  \cdots h_n\) die Wurzeln der Form \(AB = BA\) in passender Anordnung sind. Andererseits sind die Wurzeln der Form \(pA + qB\) gleich \(pa_\nu + qb_\nu\) und daher die Wurzeln der Form \(Ax + By + Cz + \cdots + (pA + qB)^2\) gleich \(a_\nu x + b_\nu y + c_\nu z + \cdots + (pa_\nu + qb_\nu)^2\). Die Vergleichung dieser beiden Ergebnisse zeigt, dass \(h_\nu = a_\nu b_\nu\) ist. Wenn man also durch Zerlegung der Determinante von \(Ax + By\) in ihre linearen Factoren findet, dass den Wurzeln \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) von \(A\) die Wurzeln \(b_1,\penalty300  b_2,\penalty300  \cdots b_n\) von \(B\) in dieser Reihenfolge entsprechen, so sind \(a_1 b_1, a_2 b_2 \cdots a_n b_n\) die Wurzeln von \(AB\) in der entsprechenden Reihenfolge (vergl. L. \Go{de-F12-s7}{§ 7}, XII). Daher sind die Wurzeln von \((AB)\,C\) entsprechend geordnet gleich \((a_1 b_1)\,c_1,\penalty300  (a_2 b_2)\,c_2,\penalty300  \cdots (a_n b_n)\,c_n\). So erhält man den Satz III für ein Product von beliebig vielen Formen und weiter für eine beliebige lineare Verbindung solcher Producte, also für eine beliebige Function von \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\).

Auf Grund dieser einfachen Bemerkungen haben wir uns also nur noch mit dem Beweise des Satzes V zu beschäftigen. Dabei werde ich von dem Inhalt der Arbeit L. möglichst wenig voraussetzen und zugleich die Gelegenheit benutzen, einige der Sätze, die ich dort mit Hülfe einer unendlichen Reihe erhalten habe, auf einem einfacheren Wege abzuleiten.

Die oben angegebenen Sätze über vertauschbare Formen kannte ich schon zur Zeit der Abfassung der Arbeit L., wie man aus einigen darin gegebenen Andeutungen leicht erkennt. Einen Theil meiner Resultate über die vertauschbaren Formen habe ich L. \Go{de-F12-s7}{§ 7}, Satz XII bis XV zusammengestellt. Dieselben sind von Voss (\emph{Über die mit einer bilinearen Form vertauschbaren bilinearen Formen}, Sitzungsber. d. math.-phys. Classe der Akad. zu München, Bd. XIX, S. 283) mit Hülfe der Normalform von \textsc{Weierstrass} bewiesen. Wenn ich bisher nicht auf diese Ergebnisse zurückgekommen bin, so hat dies folgenden Grund: Sind die Formen \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) alle Functionen einer und derselben Form \(R\), so sind je zwei von ihnen vertauschbar. Für diesen Fall ergeben sich die aufgestellten Sätze alle aus dem Satze IV. Sie würden \NFolio{F49}{604}also von trivialem Inhalte sein, würde der Satz gelten: Sind je zwei der Formen \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) vertauschbar, so lassen sie sich alle als Functionen einer und derselben Form \(R\) darstellen. Dieser Satz wäre ein Analogon eines bekannten \textsc{Abel}'schen Satzes aus der Theorie der algebraischen Gleichungen. Während man aber bei dem algebraischen Satze für \(R\) eine Function von \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) wählen kann, ist dies, wie das einfachste Beispiel zeigt, hier nicht der Fall. Denn ist
\[A = \left\{\begin{array}{ccc} 0 & 1 & 0 \\ 0 & 0 & 0 \\ 0 & 0 & 0 \end{array}\right\}, \qquad B = \left\{\begin{array}{ccc} 0 & 0 & 1 \\ 0 & 0 & 0 \\ 0 & 0 & 0 \end{array}\right\},\]
so ist \(A^2 = B^2 = AB = BA = 0\). Also ist jede Function von \(A\) und \(B\) von der Form \(F = aA + bB + cE\), und jede Function von \(F\) von der Form \(pE + qF\).

Ob aber ohne diesen Zusatz jener Satz der Formentheorie richtig ist oder nicht, habe ich bisher noch nicht entscheiden können. Im Zusammenhang damit steht eine andere Frage in der Theorie der vertauschbaren Matrizen, die bisher noch nicht gelöst ist, nämlich die nach der Beschaffenheit eines Systems von \(m\) linear unabhängigen Matrizen (des Grades \(n\)), von denen je zwei vertauschbar sind, und nach dem grössten Werthe, den \(m\) haben kann.

\Head{\SecMark{F49-s1}{§ 1}§ 1.}
Ist die Determinante \(a = |A|\) der Form \(A\) von Null verschieden, so giebt es eine \emph{inverse} Form \(A^{-1}\), welche durch jede der beiden Bedingungen
\[A A^{-1} = A^{-1} A = E \tag{1.}\]
eindeutig bestimmt ist. Multiplicirt man sie mit der Determinante \(a\), so heisst \(aA^{-1}\) die \emph{adjungirte} Form und soll mit \(\bar{A}\) bezeichnet werden. Sie besteht aus den Elementen \(b_{\alpha\beta}\), wo \(b_{\alpha\beta}\) in der Determinante \(|A|\) die dem Elemente \(a_{\beta\alpha}\) entsprechende Unterdeterminante, also eine \emph{ganze} Function der Elemente von \(A\) ist, und kann daher auch gebildet werden, wenn \(a = 0\) ist. Sie genügt den Gleichungen
\[A \bar{A} = \bar{A} A = aE. \tag{2.}\]

Die Determinante\FA{q-F49-1-3}
\[|rE - A| = \varphi(r) \tag{3.}\]
heisst die charakteristische Function, die Gleichung \(\varphi(r) = 0\) die charakteristische Gleichung von \(A\). Die adjungirte Form von \(rE - A\) ist \NFolio{F49}{605}eine Form \(F\), deren Elemente ganze Functionen \((n-1)\)\textsuperscript{ten} Grades von \(r\) sind, und die deshalb auch mit \(F(r)\) bezeichnet werden mag. Dann ist\FA{q-F49-1-4}
\[(rE-A)F(r)=F(r)(rE-A) \tag{4.}\]
und\FA{q-F49-1-5}
\[(rE-A)F(r)=\varphi(r)\,E. \tag{5.}\]

Entwickelt man
\[F(r)=F_0+F_1r+F_2r^2+\cdots\]
nach Potenzen von \(r\), so ergiebt sich aus \Go{de-q-F49-1-4}{(4.)}, dass jede der Formen \(F_0,\penalty300  F_1,\penalty300  F_2,\penalty300  \cdots\) mit \(A\) vertauschbar ist. Ist
\[\varphi(r)=a_0+a_1r+a_2r^2+\cdots+a_nr^n,\]
so ergeben sich aus \Go{de-q-F49-1-5}{(5.)} die Gleichungen
\[\begin{array}{rrcr} -AF_0 & & = & a_0E, \\ -AF_1 & +F_0 & = & a_1E, \\ -AF_2 & +F_1 & = & a_2E, \\ \dots & \dots & \dots & \dots \\ -AF_{n-1} & +F_{n-2} & = & a_{n-1}E, \\ & F_{n-1} & = & a_nE. \end{array}\]

Ist nun \(B\) eine andere Form, so multiplicire man diese Gleichungen rechts mit \(B^0,\penalty300  B^1,\penalty300  \cdots B^n\) und addire sie. Setzt man
\[F(B)=F_0+F_1B+\cdots+F_{n-1}B^{n-1},\]
so erhält man
\[-AF(B)+F(B)B=\varphi(B). \tag{6.}\]

Bei der besonderen Vorsicht, womit man bei der Bildung von \(F(B)\) auf die Stellung von \(B\) zu achten hat, wird man von diesem Resultate nur dann vortheilhaft Gebrauch machen können, wenn \(B\) mit jeder der Formen \(F_0,\penalty300  F_1,\penalty300  F_2,\penalty300  \cdots\) vertauschbar ist. Dann ist
\[(B-A)F(B)=\varphi(B), \tag{7.}\]
d. h. aus der Gleichung \Go{de-q-F49-1-5}{(5.)} geht wieder eine richtige Gleichung hervor, wenn man darin die Unbestimmte \(r\) durch irgend eine mit \(A\) und \(F(r)\) vertauschbare Form \(B\) ersetzt, ein Princip, von dem ich in der Arbeit L. ausgiebig Gebrauch gemacht habe. Setzt man \(B=A\), so erhält man die Gleichung\FA{q-F49-1-8}
\[\varphi(A)=0. \tag{8.}\]

Dieser Fundamentalsatz der Formentheorie ist von \textsc{Cayley} gefunden und, wie ich glaube, zuerst in \emph{A Memoir on the Theory of Matrices}, Phil. Trans. vol. 148 veröffentlicht worden, aber ohne allgemeinen Beweis. In der oben angegebenen Gestalt wurde er von \NFolio{F49}{606}\textsc{Pasch}, \emph{Über bilineare Formen und deren geometrische Anwendung}, Math. Ann. Bd. 38, S. 48 bewiesen. Auf demselben Wege kann man nun auch zu dem zweiten Fundamentaltheorem der Theorie gelangen:

VI. \emph{Ist \(\vartheta(r)\) der grösste gemeinsame Divisor aller Unterdeterminanten \((n-1)\)\textsuperscript{ten} Grades der Form \(rE-A\), und ist \(\frac{\varphi(r)}{\vartheta(r)}=\psi(r)\), so ist}\FA{q-F49-1-9}
\[\psi(A)=0 \tag{9.}\]
\emph{die Gleichung niedrigsten Grades, der die Form \(A\) genügt, und wenn \(\chi(A)=0\) irgend eine andere Gleichung ist, der \(A\) genügt, so ist \(\chi(r)\) durch \(\psi(r)\) theilbar.}

Durch die Gleichung
\[\frac{\varphi(r)-\varphi(s)}{r-s}=F(r,s)=F(s,r)\]
wird eine \emph{ganze} Function \(F\) der beiden Variabeln \(r\) und \(s\) definirt. Aus der Gleichung
\[\varphi(r)-\varphi(s)=(r-s)\,F(s,r),\]
folgt
\[\varphi(r)E-\varphi(A)=(rE-A)F(A,r)\]
und mithin ist nach \Go{de-q-F49-1-8}{(8.)}\FA{q-F49-1-10}
\[(rE-A)F(A,r)=\varphi(r)E \tag{10.}\]
und
\[(rE-A)^{-1}=\frac{F(A,r)}{\varphi(r)}. \tag{11.}\]

Die adjungirte Form von \(rE-A\) ist demnach gleich \(F(A,r)\), ist also eine ganze Function von \(A\), deren Elemente ganze Functionen von \(r\) sind. Folglich sind auch \(F_0,\penalty300  F_1,\penalty300  F_2,\penalty300  \cdots\) ganze Functionen von \(A\), und damit \(B\) mit jeder dieser Formen vertauschbar sei, genügt es, dass \(B\) mit \(A\) vertauschbar ist. Unter dieser Bedingung gilt also die Gleichung
\[(B-A)F(A,B)=\varphi(B). \tag{7*.}\]

Die Elemente der Form \(F(A,r)\) sind die Unterdeterminanten \((n-1)\)\textsuperscript{ten} Grades von \(rE-A\), sind also sämmtlich durch \(\vartheta(r)\) theilbar. Entwickelt man die Determinante \Go{de-q-F49-1-3}{(3.)} nach den Elementen einer Zeile, so erkennt man, dass auch \(\varphi(r)\) durch \(\vartheta(r)\) theilbar ist. Demnach sind die Elemente der Form
\[\frac{F(A,r)}{\vartheta(r)}=G(A,r),\]
die eine ganze Function von \(A\) ist, \emph{ganze} Functionen von \(r\), und nach \Go{de-q-F49-1-10}{(10.)} ist
\[(rE-A)\,G(A,r)=\psi(r)E.\] \NFolio{F49}{607}Nach dem oben ausführlich entwickelten Princip erhält man daraus eine richtige Gleichung, wenn man für \(r\) irgend eine mit \(A\) vertauschbare Form \(B\) setzt. Ist \(B=A\), so ergiebt sich die Gleichung \Go{de-q-F49-1-9}{(9.)}.

Sei andererseits \(\chi(r)\) irgend eine solche ganze Function von \(r\), dass \(\chi(A)=0\) ist. Setzt man dann
\[\frac{\chi(r)-\chi(s)}{r-s}=H(r,s)=H(s,r),\]
so ist
\[\chi(r)E-\chi(A)=(rE-A)H(A,r),\]
also
\[(rE-A)H(A,r)=\chi(r)E\]
und mithin
\[\chi(r)G(A,r)=\psi(r)H(A,r).\]
Die Form \(G(A,r)\) besteht aus \(n^2\) Elementen \(g_{\alpha\beta}(r)\), die ganze Functionen von \(r\) sind und nach der Voraussetzung keinen Theiler gemeinsam haben. Auch die \(n^2\) Elemente \(h_{\alpha\beta}(r)\) der Form \(H(A,r)\) sind ganze Functionen von \(r\). Aus den \(n^2\) Gleichungen
\[\chi(r)g_{\alpha\beta}(r)=\psi(r)h_{\alpha\beta}(r),\]
deren symbolische Zusammenfassung die letzte Gleichung ist, folgt daher, dass \(\chi(r)\) durch \(\psi(r)\) theilbar ist. Mithin ist \(\psi(A)=0\) die Gleichung niedrigsten Grades, der \(A\) genügt, und jede andere solche Gleichung hat die Gestalt \(\psi(A)g(A)=0\), wo \(g(r)\) eine ganze Function von \(r\) ist. Speciell ist \(\varphi(r)\) durch \(\psi(r)\) theilbar. Indem man aber die Determinante \Go{de-q-F49-1-3}{(3.)} nach \(r\) differentiirt, erkennt man, dass jede Wurzel der Gleichung \(\psi(r)=0\)\Sic{f422} auch die Gleichung \(\varphi(r)=0\)\Sic{f423} befriedigt, dass also eine Potenz von \(\psi(r)\) durch \(\varphi(r)\) theilbar ist.

Den Satz VI habe ich L. \Go{de-F12-s3}{§ 3} zum ersten Male ausgesprochen und mit Hülfe der unendlichen Reihe bewiesen, in die sich \((rE-A)^{-1}\) entwickeln lässt. Aber auch auf den vorstehenden Beweis habe ich L. \Go{de-F12-s3}{§ 3} und besonders \Go{de-F12-s13}{§ 13} hingewiesen. Dieser folgenreiche Satz hat aber bisher nur wenig Beachtung gefunden. Den speciellen Fall, wo \(\psi(r)\) ein Theiler von \(r^m-1\) ist, den ich L. \Go{de-F12-s3}{§ 3}, VIII auch besonders hervorgehoben habe, hat \textsc{Lipschitz} in der Arbeit \emph{Beweis eines Satzes aus der Theorie der Substitutionen}, Acta Math. Bd. X, durch Betrachtungen bewiesen, die im Wesentlichen mit den obigen übereinstimmen, bei denen also von der Zerlegung der rationalen ganzen Functionen in lineare Factoren kein Gebrauch gemacht wird. Auch \textsc{Kronecker} hat diesen Satz in der Arbeit \emph{Uber die Composition der Systeme von \(n^2\) Grössen mit sich selbst}, Sitzungsber. 1890, ausführlich behandelt. Diesen Autoren ist es aber entgangen, dass ich jenen Satz schon 1877 als Specialfall des allgemeinen Satzes VI bewiesen habe. Auch den englischen \NFolio{F49}{608}und americanischen Algebraikern, die sich so viel mit der Theorie der Matrizen beschäftigt haben, ist mit wenigen Ausnahmen (\textsc{Young}, \textsc{Taber}) meine Arbeit ebenso unbekannt geblieben, wie die grosse Arbeit von \textsc{Laguerre}, \emph{Sur le calcul des systèmes linéaires}, Journ. de l'école polyt. tom. 25 cah. 42 p. 215. Einen anderen, aber weniger einfachen Beweis des Satzes VI giebt E. \textsc{Weyr}, \emph{Zur Theorie der bilinearen Formen}, Monatshefte für Math. und Physik, Bd. 1 S. 187.

\Head{\SecMark{F49-s2}{§ 2}§ 2.}
Genügt eine Form \(A\) der Gleichung \(A^k=0\), so ist \(\psi(r)\) ein Divisor von \(r^k\), also ist \(\psi(r)=r^m\) eine Potenz von \(r\), und mithin ist \(\varphi(r)=r^n\). Umgekehrt muss, wenn alle Wurzeln der charakteristischen Gleichung von \(A\) verschwinden, \(A^n=0\) sein. Über solche Formen gilt der folgende Satz, ein specieller Fall des Satzes V, dessen Beweis ich hier nach L. \Go{de-F12-s3}{§ 3}, VII wiederhole:

VII. \emph{Ist die Form \(B\) mit der Form \(A\) vertauschbar, von der eine Potenz verschwindet, so ist die Determinante von \(A+B\) der von \(B\) gleich.}

Aus der Gleichung \(r^n=\varphi(r)=|rE-A|\) folgt, wenn man \(r=-1\) setzt, \(|A+E|=1\). Ist \(s\) eine unbestimmte Grösse, so ist auch \((B+sE)^{-1}\) mit \(A\) vertauschbar. Setzt man \((B+sE)^{-1}A=C\), so ist dieser Vertauschbarkeit wegen \(C^n=(B+sE)^{-n}A^n=0\), und folglich ist auch \(|C+E|=1\). Nun ist aber \((B+sE)(C+E)=A+B+sE\), also auch \(|B+sE|\cdot|C+E|=|A+B+sE|\), und mithin, wenn man \(s=0\) setzt, \(|B|=|A+B|\).

Der wesentlichste Fortschritt, den \textsc{Weierstrass} in der Theorie der Formen über \textsc{Cauchy} und \textsc{Jacobi} hinaus gemacht hat, besteht darin, dass er gelehrt hat, auch Formen, von denen eine Potenz verschwindet, oder allgemeiner, deren charakteristische Gleichung nur eine Wurzel hat, noch weiter zu zerlegen, ausser wenn die niedrigste Potenz, die verschwindet, die \(n\)\textsuperscript{te} ist. Der Satz VII macht es möglich, die folgende Entwicklung ohne Anwendung dieser Zerlegung durchzuführen, also ohne die Theorie der Elementartheiler zu benutzen.

\Head{\SecMark{F49-s3}{§ 3}§ 3.}
Seien \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) die verschiedenen Werthe, für welche die charakteristische Function
\[\varphi(r)=(r-a)^{\alpha}(r-b)^{\beta}(r-c)^{\gamma}\cdots\]
der Form \(A\) verschwindet. Dann giebt es nach einer Verallgemeinerung der \textsc{Lagrange}'schen Interpolationsformel eine ganz bestimmte ganze Function \((n-1)\)\textsuperscript{ten} Grades \(f(r)\), die durch \((r-b)^{\beta}(r-c)^{\gamma}\cdots\) theilbar ist, und für die \(f(r)-1\) durch \((r-a)^{\alpha}\) theilbar ist. Entsprechen \NFolio{F49}{609}in derselben Weise den Wurzeln \(b,\penalty300  c,\penalty300  \cdots\) die Functionen \(g(r),\penalty300  h(r),\penalty300  \cdots\), so ist\FA{q-F49-3-1}
\[f(r) + g(r) + h(r) + \cdots = 1, \tag{1.}\]
weil die Differenz zwischen der linken und rechten Seite eine ganze Function \((n-1)\)\textsuperscript{ten} Grades ist, die durch \((r-a)^{\alpha},\penalty300  (r-b)^{\beta},\penalty300  (r-c)^{\gamma},\penalty300  \cdots\) also durch die ganze Function \(n\)\textsuperscript{ten} Grades \(\varphi(r)\) theilbar ist.

Die Function \(f(r)\) kann auch als der Coefficient von \((s-a)^{-1}\) in der Entwicklung von\FA{q-F49-3-2}
\[\frac{\varphi(r) - \varphi(s)}{r-s} \, \frac{1}{\varphi(s)} \tag{2.}\]
nach aufsteigenden Potenzen von \(s-a\) definirt werden. Zunächst ist nämlich in der Entwicklung dieser Function nach fallenden Potenzen von \(s\) der Coefficient von \(s^{-1}\) gleich 1. Da ferner diese Function nur für die Werthe \(s = a,\penalty300  b,\penalty300  c,\penalty300  \cdots\), aber nicht für \(s = r\) unendlich wird, so ergiebt sich aus dem Residuensatze die Gleichung \Go{de-q-F49-3-1}{(1.)}. Weil der Ausdruck \Go{de-q-F49-3-2}{(2.)} eine ganze Function von \(r\) ist, so sind auch seine Residuen \(f(r),\penalty300  g(r),\penalty300  h(r),\penalty300  \cdots\) ganze Functionen höchstens \((n-1)\)\textsuperscript{ten} Grades von \(r\). Die Entwicklung des zweiten Gliedes der Differenz
\[\frac{\varphi(r)}{(r-s)\varphi(s)} - \frac{1}{r-s}\]
nach steigenden Potenzen von \(s-a\) enthält keine negativen Potenzen von \(s-a\), die des ersten ist
\[\varphi(r) \left( \frac{1}{r-a} + \frac{s-a}{(r-a)^2} + \frac{(s-a)^2}{(r-a)^3} + \cdots \right) \left( \frac{a_0}{(s-a)^{\alpha}} + \frac{a_1}{(s-a)^{\alpha-1}} + \cdots \right),\]
falls die letzte Reihe die Entwicklung von \(\frac{1}{\varphi(s)}\) ist. Folglich ist \(f(r) = \frac{\varphi(r)\vartheta(r)}{(r-a)^{\alpha}}\), wo \(\vartheta(r)\) eine ganze Function \((\alpha-1)\)\textsuperscript{ten} Grades von \(r\) ist. Mithin ist \(f(r)\) durch \(\varphi(r)(r-a)^{-\alpha}\) theilbar, ebenso \(g(r)\) durch \(\varphi(r)(r-b)^{-\beta}, \cdots\), und weil jede der Functionen \(g(r),\penalty300  h(r),\penalty300  \cdots\) durch \((r-a)^{\alpha}\) theilbar ist, so ist nach \Go{de-q-F49-3-1}{(1.)} auch \(f(r)-1\) durch \((r-a)^{\alpha}\) theilbar.

Ich will jetzt die Bezeichnung ändern und die \(n\) Wurzeln von \(\varphi(r)\) mit \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\), die verschiedenen unter ihnen mit \(a_1,\penalty300  a_2,\penalty300  \cdots a_m\) und die ihnen entsprechenden ganzen Functionen \((n-1)\)\textsuperscript{ten} Grades mit \(\varphi_1(r),\penalty300  \varphi_2(r),\penalty300  \cdots \varphi_m(r)\) bezeichnen. Nach Gleichung \Go{de-q-F49-3-1}{(1.)} ist dann
\[\sum \varphi_{\lambda}(r) = 1 \tag{3.}\]
und mithin\FA{q-F49-3-4}
\[\sum \varphi_{\lambda}(A) = E. \tag{4.}\]
Ferner ist \(\varphi_{\lambda}(r)(\varphi_{\lambda}(r)-1)\) durch \(\varphi(r)\) theilbar, und wenn \(\varkappa\) und \(\lambda\) verschieden sind, auch \(\varphi_{\varkappa}(r)\varphi_{\lambda}(r)\). Folglich ist\NFolio{F49}{610}\FA{q-F49-3-5}
\[(\varphi_{\lambda}(A))^2 = \varphi_{\lambda}(A), \qquad \varphi_{\varkappa}(A)\varphi_{\lambda}(A) = 0. \tag{5.}\]
Ist endlich\FA{q-F49-3-6}
\[\sum a_{\lambda}\varphi_{\lambda}(A) - A = A_0, \tag{6.}\]
so sind nach dem Satze IV die Wurzeln der charakteristischen Gleichung von \(A_0\) alle Null, und daher ist \(A_0^n = 0\). Die durch die Gleichungen \Go{de-q-F49-3-4}{(4.)} und \Go{de-q-F49-3-5}{(5.)} ausgedrückten Eigenschaften der Formen \(\varphi_{\lambda}(A)\) hat auch \textsc{Study}, \emph{Recurrirende Reihen und bilineare Formen}, Monatshefte für Math. und Physik, Bd. II, behandelt. Auf einem anderen Wege habe ich sie in meiner Arbeit \emph{\Go{de-F15}{Über die schiefe Invariante einer bilinearen oder quadratischen Form}}, \textsc{Crelle's} Journ. Bd. 86, \Go{de-F15-s6}{§ 6}, hergeleitet.

Ist \(B\) eine mit \(A\) vertauschbare Form und sind \(x_1,\penalty300  x_2,\penalty300  \cdots x_m\) und \(y\) Variable, so ist
\[\begin{aligned} &(x_1 E + y\varphi_1(A) B)(x_2 E + y\varphi_2(A) B) \cdots (x_m E + y\varphi_m(A) B) \\ &\qquad = x_1 x_2 \cdots x_m \left( E + \frac{y\varphi_1(A)B}{x_1} + \frac{y\varphi_2(A)B}{x_2} + \cdots + \frac{y\varphi_m(A)B}{x_m} \right). \end{aligned}\]

Alle übrigen Glieder der Entwicklung des Productes verschwinden, z. B. ist \(\varphi_1(A)B\varphi_2(A)B = \varphi_1(A)\varphi_2(A)B^2 = 0\). Multiplicirt man die Form auf der rechten Seite noch mit \(\sum x_{\lambda}\varphi_{\lambda}(A)\), so ergiebt sich nach \Go{de-q-F49-3-5}{(5.)}
\[\sum x_{\lambda}\varphi_{\lambda}(A) + y(\varphi_1(A)B + \varphi_2(A)B + \cdots + \varphi_m(A)B).\]
Nach \Go{de-q-F49-3-4}{(4.)} ist folglich
\[(\sum x_{\lambda}\varphi_{\lambda}(A)) \prod (x_{\lambda}E + y\varphi_{\lambda}(A)B) = (yB + \sum x_{\lambda}\varphi_{\lambda}(A)) \prod (x_{\lambda}), \tag{7.}\]
und daher sind auch die Determinanten dieser beiden Formen einander gleich. Die Determinante von \(x_{\lambda}E + y\varphi_{\lambda}(A)B\) ist die (homogen gemachte) charakteristische Function von \(-\varphi_{\lambda}(A)B\), also eine ganze homogene Function \(n\)\textsuperscript{ten} Grades von \(x_{\lambda}\) und \(y\), worin der Coefficient von \(x_{\lambda}^n\) gleich 1 ist. Die Determinante von \(\sum x_{\lambda}\varphi_{\lambda}(A)\) ist nach Satz IV ein Product von \(n\) Factoren \(\sum\limits_{\lambda} x_{\lambda}\varphi_{\lambda}(a_{\varkappa})\). Sie verschwindet nicht identisch, weil sie nach \Go{de-q-F49-3-4}{(4.)} für \(x_1 = x_2 = \cdots = x_m = 1\) den Werth 1 hat. Folglich ist auch die Determinante der Form \(yB + \sum x_{\lambda}\varphi_{\lambda}(A)\) von Null verschieden und ein Product von \(n\) linearen Functionen der Variabeln \(x_1,\penalty300  x_2,\penalty300  \cdots x_m\) und \(y\). Setzt man \(x_{\lambda} = xa_{\lambda} - r\), so wird nach \Go{de-q-F49-3-4}{(4.)} und \Go{de-q-F49-3-6}{(6.)}
\[\sum x_{\lambda}\varphi_{\lambda}(A) = x \sum a_{\lambda}\varphi_{\lambda}(A) - rE = xA - rE + xA_0.\]
Da aber \(A_0\) mit \(xA + yB - rE\) vertauschbar ist und \(A_0^n = 0\) ist, so ist nach \Go{de-F49-s2}{§ 2} die Determinante von \(xA + yB - rE + xA_0\) gleich der von \(xA + yB - rE\). Diese ist also ein Product von \(n\) linearen Functionen von \(x, y\) und \(r\). Damit ist der Satz V bewiesen, aus dem dann der allgemeinere Satz III folgt.

\NFolio{F49}{611}\Head{\SecMark{F49-s4}{§ 4}§ 4.}
Seien \(A_1,\penalty300  A_2,\penalty300  \cdots A_m\) \(m\) Formen, von denen je zwei vertauschbar sind. Sind für \(\gamma = 1,\penalty300  2,\penalty300  \cdots m\)
\[a_{\alpha\beta\gamma} \qquad (\alpha, \beta = 1, 2, \cdots n)\]
die Elemente von \(A_{\gamma}\), so folgt aus \(A_{\gamma}A_{\delta} = A_{\delta}A_{\gamma}\)\FA{q-F49-4-1}
\[\sum\limits_{\lambda} a_{\alpha\lambda\gamma} a_{\lambda\beta\delta} = \sum\limits_{\lambda} a_{\alpha\lambda\delta} a_{\lambda\beta\gamma}. \tag{1.}\]
Dann ist, wenn \(x_1,\penalty300  x_2,\penalty300  \cdots x_m\) und \(r\) Variable sind,\FA{q-F49-4-2}
\[|\sum\limits_{\gamma} A_{\gamma}x_{\gamma} - rE| = \prod\limits_{\varkappa} (r_1^{(\varkappa)}x_1 + \cdots + r_m^{(\varkappa)}x_m - r), \tag{2.}\]
wo \(r_{\gamma}^{(1)},\penalty300  r_{\gamma}^{(2)},\penalty300  \cdots r_{\gamma}^{(n)}\) die Wurzeln der charakteristischen Gleichung von \(A_{\gamma}\) sind. Ist
\[A = \sum\limits_{\gamma} A_{\gamma}x_{\gamma}, \qquad a_{\alpha\beta} = \sum\limits_{\gamma} a_{\alpha\beta\gamma}x_{\gamma},\]
so sind\FA{q-F49-4-3}
\[r^{(\varkappa)} = \sum\limits_{\gamma} r_{\gamma}^{(\varkappa)}x_{\gamma} \tag{3.}\]
die Wurzeln von \(A\). Durch die Formel \Go{de-q-F49-4-2}{(2.)} sind die Wurzeln der Formen \(A_1,\penalty300  A_2,\penalty300  \cdots A_m\) und \(A\) einander in bestimmter Weise zugeordnet, und um für dies Entsprechen eine bequeme Ausdrucksform zu haben, will ich \(r_{\gamma}^{(\varkappa)}\) (resp. \(r^{(\varkappa)}\)) die \(\varkappa\)\textsuperscript{te} Wurzel von \(A_{\gamma}\) (resp. von \(A\)) nennen. Ist dann \(f(u_1,\penalty300  u_2,\penalty300  \cdots u_m)\) eine Function von \(u_1,\penalty300  u_2,\penalty300  \cdots u_m\), so ist \(f(r_1^{(\varkappa)},\penalty300  r_2^{(\varkappa)},\penalty300  \cdots r_m^{(\varkappa)})\) die \(\varkappa\)\textsuperscript{te} Wurzel der Form \(f(A_1,\penalty300  A_2,\penalty300  \cdots A_m)\).

Durch Coefficientenvergleichung ergiebt sich aus \Go{de-q-F49-4-2}{(2.)}
\[\sum\limits_{\varkappa} r^{(\varkappa)} = \sum\limits_{\alpha} a_{\alpha\alpha} = \sum\limits_{\alpha, \lambda} a_{\alpha\alpha\lambda}x_{\lambda}\]
und
\[\sideset{}{'}\sum\limits_{\varkappa, \lambda} r^{(\varkappa)}r^{(\lambda)} = \sideset{}{'}\sum\limits_{\alpha, \beta} (a_{\alpha\alpha}a_{\beta\beta} - a_{\alpha\beta}a_{\beta\alpha}) = \sideset{}{'}\sum\limits_{\alpha, \beta} (\sum\limits_{\varkappa} a_{\alpha\alpha\varkappa}x_{\varkappa})(\sum\limits_{\lambda} a_{\beta\beta\lambda}x_{\lambda}) - (\sum\limits_{\varkappa} a_{\alpha\beta\varkappa}x_{\varkappa})(\sum\limits_{\lambda} a_{\beta\alpha\lambda}x_{\lambda}),\]
und mithin ist
\[\sum\limits_{\varkappa} (r^{(\varkappa)})^2 = \sum\limits_{\alpha, \beta, \varkappa, \lambda} a_{\alpha\beta\varkappa} a_{\beta\alpha\lambda} x_{\varkappa} x_{\lambda}. \tag{4.}\]

Setzt man also
\[\sum\limits_{\alpha, \beta} a_{\alpha\beta\varkappa} a_{\beta\alpha\lambda} = c_{\varkappa\lambda} = c_{\lambda\varkappa}. \tag{5.}\]
so ist
\[\sum\limits_{\varkappa} (r^{(\varkappa)})^2 = \sum\limits_{\alpha, \beta} c_{\alpha\beta} x_{\alpha} x_{\beta}, \tag{6.}\]
also\FA{q-F49-4-7}
\[c_{\alpha\beta} = \sum\limits_{\varkappa} r_{\alpha}^{(\varkappa)} r_{\beta}^{(\varkappa)}. \tag{7.}\]

\NFolio{F49}{612}Nun füge ich zu den bisher allein gemachten Voraussetzungen \Go{de-q-F49-4-1}{(1.)} noch die weitere Annahme hinzu, dass \(m = n\) ist, und dass die Grössen
\[a_{\alpha\beta\gamma} = a_{\alpha\gamma\beta} \tag{8.}\]
bei Vertauschung der beiden letzten Indices ungeändert bleiben. Dann sind die Elemente \(g_{\varrho\sigma}\) der Form \(A_\beta A_\gamma = A_\gamma A_\beta\) gleich
\[g_{\varrho\sigma} = \sum\limits_{\alpha} a_{\varrho\alpha\beta}\, a_{\alpha\sigma\gamma} = \sum\limits_{\alpha} a_{\varrho\alpha\gamma}\, a_{\alpha\sigma\beta}.\]
Da der erste Ausdruck bei Vertauschung von \(\sigma\) und \(\gamma\) ungeändert bleibt, so gilt dasselbe von dem zweiten. Mithin ist auch
\[g_{\varrho\sigma} = \sum\limits_{\alpha} a_{\varrho\alpha\sigma}\, a_{\alpha\gamma\beta} = \sum\limits_{\alpha} a_{\alpha\beta\gamma}\, a_{\varrho\sigma\alpha},\]
also\FA{q-F49-4-9}
\[A_\beta A_\gamma = A_\gamma A_\beta = \sum\limits_{\alpha} a_{\alpha\beta\gamma}\, A_\alpha. \tag{9.}\]

Nach Satz III ist die \(\varkappa\)\textsuperscript{te} Wurzel von \(\sum\limits_{\alpha} a_{\alpha\beta\gamma}\, A_\alpha\) gleich \(\sum\limits_{\alpha} a_{\alpha\beta\gamma}\, r_\alpha^{(\varkappa)}\) und die von \(A_\beta A_\gamma\) gleich \(r_\beta^{(\varkappa)} r_\gamma^{(\varkappa)}\), und mithin folgt aus \Go{de-q-F49-4-9}{(9.)}\FA{q-F49-4-10}
\[r_\beta^{(\varkappa)} r_\gamma^{(\varkappa)} = \sum\limits_{\alpha} a_{\alpha\beta\gamma}\, r_\alpha^{(\varkappa)}. \tag{10.}\]

Die Gleichungen
\[r_\beta r_\gamma = \sum\limits_{\alpha} a_{\alpha\beta\gamma}\, r_\alpha \tag{11.}\]
zwischen den Unbekannten \(r_1,\penalty300  r_2,\penalty300  \cdots r_n\) haben also \(n\) Systeme von Lösungen\FA{q-F49-4-12}
\[r_1 = r_1^{(\varkappa)}, r_2 = r_2^{(\varkappa)}, \cdots r_n = r_n^{(\varkappa)} \qquad (\varkappa = 1, 2, \cdots n) \tag{12.}\]
und weiter keine, wenn man von der Lösung \(r_1 = r_2 = \cdots = r_n = 0\) absieht, falls sie nicht unter \Go{de-q-F49-4-12}{(12.)} enthalten ist. Denn setzt man \(\sum r_\gamma x_\gamma = r\), so ist\FA{q-F49-4-13}
\[r_\beta r = \sum\limits_{\alpha} a_{\alpha\beta} r_\alpha. \tag{13.}\]

Folglich verschwindet die Determinante
\[|A - rE| = \prod\limits_{\varkappa} (r_1^{(\varkappa)} x_1 + \cdots + r_n^{(\varkappa)} x_n - r),\]
also ist \(r = \sum r_\gamma x_\gamma\) einer der \(n\) Functionen \(\sum\limits_{\gamma} r_\gamma^{(\varkappa)} x_\gamma\) gleich, oder es besteht eine der \(n\) Gleichungen \Go{de-q-F49-4-12}{(12.)}. So ergiebt sich zunächst der folgende Satz, der sich von allen bisher auf diesem Gebiete erhaltenen Resultaten dadurch unterscheidet, dass in seinen Voraussetzungen keine Ungleichheit vorkommt:

VIII. \emph{Befriedigen die \(n^3\) Grössen \(a_{\alpha\beta\gamma}\) die Gleichungen}
\[a_{\alpha\beta\gamma} = a_{\alpha\gamma\beta}, \qquad \sum\limits_{\lambda} a_{\alpha\lambda\gamma}\, a_{\lambda\beta\delta} = \sum\limits_{\lambda} a_{\alpha\lambda\delta}\, a_{\lambda\beta\gamma},\] \NFolio{F49}{613}\emph{so genügen die Coefficienten der linearen Factoren, in die sich die Determinante}
\[|\sum\limits_{\gamma} a_{\alpha\beta\gamma}\, x_\gamma - r e_{\alpha\beta}| = \prod\limits_{\varkappa} (r_1^{(\varkappa)} x_1 + \cdots + r_n^{(\varkappa)} x_n - r)\]
\emph{zerlegen lässt, sämmtlich den Gleichungen}
\[r_\beta r_\gamma = \sum\limits_{\alpha} a_{\alpha\beta\gamma}\, r_\alpha\]
\emph{und sind die einzigen Lösungen derselben.}

Nach Formel \Go{de-q-F49-4-7}{(7.)} ist nun weiter
\[|c_{\alpha\beta}| = |r_\alpha^{(\varkappa)}|^2, \tag{14.}\]
und daraus folgt der durch seine Praecision ausgezeichnete Satz von \textsc{Dedekind}:

IX. \emph{Genügen die \(n^3\) Grössen \(a_{\alpha\beta\gamma}\) den Gleichungen}
\[a_{\alpha\beta\gamma} = a_{\alpha\gamma\beta}, \qquad \sum\limits_{\lambda} a_{\alpha\lambda\gamma}\, a_{\lambda\beta\delta} = \sum\limits_{\lambda} a_{\alpha\lambda\delta}\, a_{\lambda\beta\gamma},\]
\emph{und ist die aus den Grössen}
\[c_{\varkappa\lambda} = \sum\limits_{\alpha, \beta} a_{\alpha\beta\varkappa}\, a_{\beta\alpha\lambda} = \sum\limits_{\alpha, \beta} a_{\alpha\alpha\beta}\, a_{\beta\varkappa\lambda}\]
\emph{gebildete Determinante \(n\)\textsuperscript{ten} Grades von Null verschieden, so haben die Gleichungen}
\[r_\beta r_\gamma = \sum\limits_{\alpha} a_{\alpha\beta\gamma}\, r_\alpha\]
\emph{genau \(n\) verschiedene Lösungen \(r_\alpha = r_\alpha^{(\varkappa)}\), und die aus diesen Lösungen gebildete Determinante \(n\)\textsuperscript{ten} Grades ist von Null verschieden.}

Ist \(|r_\alpha^{(\varkappa)}| = 0\), so kann man \(n\) Grössen \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\), die nicht alle Null sind, so bestimmen, dass die \(n\) Grössen \Go{de-q-F49-4-3}{(3.)}, die Wurzeln der charakteristischen Gleichung von \(A\), sämmtlich verschwinden, und mithin verschwindet eine Potenz dieser Form \(A\). Die nothwendige und hinreichende Bedingung für das Verschwinden jener Determinante besteht also darin, dass es in der Formenschaar \(\sum A_\gamma x_\gamma\) eine Form giebt, von der eine Potenz Null ist, ohne dass sie selbst Null ist\Rem{11} (vergl. \textsc{Weierstrass}, a. a. O. S. 402).

Ist \(|r_\alpha^{(\varkappa)}|\) von Null verschieden, so sei \((s_\alpha^{(\varkappa)})\) das \Sperr{complementäre} System zu \((r_\alpha^{(\varkappa)})\), d. h. das conjugirte System des inversen, also wenn \(e_{\alpha\beta}\) die Elemente von \(E\) sind,\FA{q-F49-4-15}
\[\sum\limits_{\varkappa} r_\alpha^{(\varkappa)} s_\beta^{(\varkappa)} = e_{\alpha\beta}, \qquad \sum\limits_{\alpha} r_\alpha^{(\varkappa)} s_\alpha^{(\lambda)} = e_{\varkappa\lambda}. \tag{15.}\]
Dann folgt aus \Go{de-q-F49-4-10}{(10.)} die Gleichung\FA{q-F49-4-16}
\[a_{\alpha\beta\gamma} = \sum\limits_{\varkappa} s_\alpha^{(\varkappa)} r_\beta^{(\varkappa)} r_\gamma^{(\varkappa)} \tag{16.}\]
und
\[s_\alpha^{(\varkappa)} r_\gamma^{(\varkappa)} = \sum\limits_{\beta} a_{\alpha\beta\gamma}\, s_\beta^{(\varkappa)}, \tag{17.}\] \NFolio{F49}{614}also auch
\[s_\alpha^{(\varkappa)} r^{(\varkappa)} = \sum\limits_{\beta} a_{\alpha\beta}\, s_\beta^{(\varkappa)}. \tag{18.}\]

Durch diese Gleichungen sind daher die Verhältnisse der \(n\) Grössen
\[s_1^{(\varkappa)}, s_2^{(\varkappa)}, \cdots s_n^{(\varkappa)}\]
vollständig bestimmt. Jeder Wurzel \(r\) der Gleichung \(|A - rE| = 0\) entsprechen so \(n\) Grössen \(s_1, s_2 \cdots s_n\), deren Verhältnisse durch die Gleichungen\FA{q-F49-4-19}
\[s_\alpha r = \sum\limits_{\beta} a_{\alpha\beta}\, s_\beta \tag{19.}\]
bestimmt sind. Sei\FA{q-F49-4-20}
\[|r\, e_{\alpha\beta} - a_{\alpha\beta}| = \varphi(r), \tag{20.}\]
und sei in dieser Determinante die dem Elemente \(r e_{\alpha\beta} - a_{\alpha\beta}\) entsprechende Unterdeterminante gleich \(\varphi_{\alpha\beta}(r)\). Ist dann \(r\) eine Wurzel der Gleichung \(\varphi(r) = 0\), so folgt aus den Gleichungen \Go{de-q-F49-4-13}{(13.)} und \Go{de-q-F49-4-19}{(19.)}, dass \(\varphi_{\alpha\beta} = \varrho r_\alpha s_\beta\) ist, wo \(\varrho\) von \(\alpha\) und \(\beta\) unabhängig ist. Nun ist aber \(\varphi'(r) = \sum \varphi_{\alpha\alpha}\) und nach \Go{de-q-F49-4-15}{(15.)} ist \(\sum r_\alpha s_\alpha = 1\). Mithin ist \(\varrho = \varphi'(r)\), also
\[\varphi_{\alpha\beta}(r) = \varphi'(r)\, r_\alpha s_\beta. \tag{21.}\]

Bedeutet nun wieder \(r\) eine Unbestimmte, so ergiebt sich durch Partialbruchzerlegung
\[\frac{\varphi_{\alpha\beta}(r)}{\varphi(r)} = \sum\limits_{\varkappa} \frac{\varphi_{\alpha\beta}(r^{(\varkappa)})}{\varphi'(r^{(\varkappa)})}\, \frac{1}{r - r^{(\varkappa)}}.\]
Mithin ist in der Determinante \Go{de-q-F49-4-20}{(20.)}
\[\varphi_{\alpha\beta}(r) = \varphi(r) \sum\limits_{\varkappa} \frac{r_\alpha^{(\varkappa)} s_\beta^{(\varkappa)}}{r - r^{(\varkappa)}} \tag{22.}\]
die dem Elemente \(r e_{\alpha\beta} - a_{\alpha\beta}\) entsprechende Unterdeterminante.

Ist \(r_\alpha^{(\varkappa)}\) irgend ein System von \(n^2\) Grössen, dessen Determinante nicht verschwindet, so stellen, wie \textsc{Dedekind} a. a. O. S. 146 bemerkt, die durch die Gleichungen \Go{de-q-F49-4-16}{(16.)} definirten Ausdrücke \(a_{\alpha\beta\gamma}\) das allgemeinste System von Grössen dar, die den Bedingungen des Satzes IX genügen.

\selectlanguage{german}\frenchspacing
\UnitStart{F50}{1}{1896c. Primideale eines Körpers und seine Gruppe}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1896, pp.~689–703}
\NFolio{F50}{689}\ChapTitle{Über Beziehungen zwischen den Primidealen eines algebraischen Körpers und den Substitutionen seiner Gruppe.}
\Center{Von \textsc{G. Frobenius}.}
\ShortRule
In seiner Arbeit \emph{Über die Irreductibilität von Gleichungen} (Sitzungsber. 1880, S. 155) hat \textsc{Kronecker} folgenden Satz entwickelt:

\emph{Ist \(\Phi(x)\) eine ganze ganzzahlige Function von \(x\), durchläuft \(p\) alle positiven rationalen Primzahlen, und ist \(\nu_p\) die Anzahl der reellen Wurzeln der Congruenz \(\Phi(x) \equiv 0 \pmod{p}\), so ist}\FA{q-F50-0-1}
\[\sum \nu_p\, p^{-1-w} = m \log \left(\frac{1}{w}\right) + \mathfrak{P}(w), \tag{1.}\]
\emph{wo \(m\) die Anzahl der irreductibeln Factoren von \(\Phi(x)\) und \(\mathfrak{P}(w)\) eine nach ganzen positiven Potenzen von \(w\) fortschreitende, für hinreichend kleine Werthe von \(w\) convergente Reihe bezeichnet.}

Er beweist mittelst dieses Satzes nicht nur die Irreductibilität einiger Zahlengleichungen, sondern er macht auch noch auf mehrere andere arithmetische und algebraische Fragen aufmerksam, die sich mit seiner Hülfe erledigen lassen, namentlich auf die Frage nach der Dichtigkeit der Primzahlen, für welche eine gegebene Congruenz eine bestimmte Anzahl von reellen Wurzeln hat. Diese Untersuchung soll hier nach den von ihm gegebenen Andeutungen weiter ausgeführt werden.

Ich habe die folgende Arbeit im November 1880 verfasst und die darin entwickelten Resultate meinen Freunden \textsc{Stickelberger} und \textsc{Dedekind} mitgetheilt. Ihre Grundlagen stehen in engster Beziehung zu den Gesetzen, nach denen die rationalen Primzahlen in einem algebraischen und speciell in einem normalen Körper in ideale Primfactoren zerlegt werden. Nach einigen Bemerkungen in \textsc{Dedekind}'s Schriften musste ich annehmen, dass dieser sich mit der Erforschung jener Gesetze seit langer Zeit beschäftigt hatte, und in der That sandte er mir auf meine Anfrage am 8. Juni 1882 das Skelett dieser Theorie, das er unter dem Titel \emph{Zur Theorie der Ideale} am 10. September 1894 \NFolio{F50}{690}in den Göttinger Nachrichten publicirt hat. Ich hatte immer gewünscht, dass dieser Abriss vor meiner eigenen Arbeit veröffentlicht würde, und dies war mit der Grund, weshalb ich mich erst jetzt zu ihrer Herausgabe entschlossen habe. Indessen habe ich den gruppentheoretischen Theil der Untersuchung schon 1887 in der Arbeit \emph{\Go{de-F34}{Über die Congruenz nach einem aus zwei endlichen Gruppen gebildeten Doppelmodul}}, \textsc{Crelle}'s Journal Bd. 101 publicirt.

Wenn man die in \textsc{Dedekind}'s Arbeit dargelegten Beziehungen als bekannt voraussetzt, lässt sich die vorliegende Untersuchung wesentlich abkürzen. Auf diesem Wege hat \textsc{Hurwitz} den in \Go{de-F50-s5}{§ 5} dieser Arbeit entwickelten Satz gefunden, wie er mir in einem Briefe vom 2. Januar 1896 mitgetheilt hat. Dies Schreiben hat mich bewogen, meine ursprüngliche Absicht, die vorliegende Untersuchung ganz umzuarbeiten, aufzugeben, und sie, von einigen Kürzungen abgesehen, genau in der Form zu veröffentlichen, wie ich sie 1880 abgefasst habe.

\Head{\SecMark{F50-s1}{§ 1}§ 1.}
Sei \(\mathfrak{S}\) die Gruppe aller \(n! = s\) Substitutionen von \(n\) Symbolen. Sind \(A,\penalty300  B,\penalty300  S\) Substitutionen von \(\mathfrak{S}\), und ist \(S^{-1}AS = B\), so heissen \(A\) und \(B\) \emph{ähnliche} Substitutionen, und \(S\) heisst die Transformation, die \(A\) in \(B\) überführt. Die Gesammtheit der Substitutionen von \(\mathfrak{S}\), die einer bestimmten und folglich auch unter einander ähnlich sind, nenne ich eine \emph{Classe} von Substitutionen. Besteht eine Substitution einer Classe aus \(e\) Cyklen von \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) Elementen, so nenne ich die Zahlen \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\), welche der Bedingung
\[f_1 + f_2 + \cdots + f_e = n \tag{2.}\]
genügen, die \emph{Invarianten} der Classe, weil ihre Übereinstimmung die nothwendige und hinreichende Bedingung für die Ähnlichkeit zweier Substitutionen ist (\textsc{Cauchy}, \emph{Exercices d'analyse et de physique math.} tom. 3, p. 165). Diese Classen, deren Anzahl \(l\) sei, mögen so angeordnet werden, dass eine spätere Classe nicht eine grössere Anzahl von Invarianten besitzt als eine frühere. Die erste Classe besteht also aus der identischen Substitution \(E\) und hat \(n\) Invarianten, deren jede gleich \(1\) ist; die zweite Classe hat \(n-1\) Invarianten, von denen eine gleich \(2\), die anderen gleich \(1\) sind, u. s. w., die \(l\)\textsuperscript{te} Classe hat nur eine Invariante \(n\). Dabei ist die Anordnung der Classen, welche gleich viele Invarianten haben, ganz willkürlich gelassen. Ist \(\lambda\) eine der Zahlen von \(1\) bis \(l\), \(F\) irgend eine Substitution der \(\lambda\)\textsuperscript{ten} Classe, und sind \(S_1,\penalty300  S_2,\penalty300  \cdots S_s\) die \(s\) Substitutionen der Gruppe \(\mathfrak{S}\) in irgend einer Reihenfolge, so sind
\[S_1^{-1}FS_1,\ S_2^{-1}FS_2,\ \cdots\ S_s^{-1}FS_s\] \NFolio{F50}{691}alle Substitutionen der \(\lambda\)\textsuperscript{ten} Classe. Sind \(v_\lambda\) derselben gleich \(F\), giebt es also \(v_\lambda\) mit \(F\) vertauschbare Substitutionen, so sind je \(v_\lambda\) jener \(s\) Substitutionen einander gleich. Ist daher \(s_\lambda\) die Anzahl der verschiedenen Substitutionen der \(\lambda\)\textsuperscript{ten} Classe, so ist \(s = s_\lambda v_\lambda\).

Sei \(\varphi(x)\) eine ganze ganzzahlige Function \(n\)\textsuperscript{ten} Grades von \(x\) ohne quadratischen Theiler, in welcher ich der Einfachheit halber den Coefficienten von \(x^n\) gleich \(1\) voraussetze. Sei \(p\) eine positive rationale Primzahl, die nicht in der Discriminante \(d\) von \(\varphi(x)\) aufgeht, und sei
\[\varphi(t) \equiv P_1(t)\ P_2(t)\ \cdots\ P_e(t) \pmod{p},\]
wo \(P_1,\penalty300  P_2,\penalty300  \cdots P_e\) Primfunctionen \(\pmod{p}\), bez. von den Graden \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) seien. Ist \(f\) ein gemeinschaftliches Vielfaches von \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) und \(P(t)\) eine Primfunction \(f\)\textsuperscript{ten} Grades, so giebt es \(f_1\) verschiedene ganze Functionen \(x\) von \(t\), die der Congruenz \(P_1(x) \equiv 0\ (\mathrm{modd.}\ p, P)\) genügen. Ist \(x_1\) eine derselben, so sind \(x_1^p \equiv x_2,\penalty300 \ x_2^p \equiv x_3,\penalty300 \ \cdots\ x_{f_1-1}^p \equiv x_{f_1}\) die übrigen, und es ist \(x_{f_1}^p \equiv x_1\). Sind daher \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) die \(n\) verschiedenen Functionen von \(t\), die der Congruenz \(\bar{\varphi}(x) \equiv 0\ (\mathrm{modd.}\ p, P)\)\Sic{f424} genügen, und ist \(x_1^p \equiv x_\alpha,\penalty300 \ x_2^p \equiv x_\beta,\penalty300 \ \cdots\ x_n^p \equiv x_\gamma\), so stimmen \(x_\alpha,\penalty300  x_\beta,\penalty300  \cdots x_\gamma\), abgesehen von der Reihenfolge, mit \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) überein, und die Substitution
\[F = \left(\begin{array}{cccc} x_1 & x_2 & \cdots & x_n \\ x_\alpha & x_\beta & \cdots & x_\gamma \end{array}\right)\]
besteht aus \(e\) Cyklen von je \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) Elementen. Ist \(\varphi(x)\) gegeben, so hängen die Zahlen \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) allein von der Primzahl \(p\) ab, die Substitution \(F\) aber ausser von \(p\) auch noch von der Wahl der Primfunction \(P\). Wie man dieselbe aber auch wählen mag, so ist doch die Classe von Substitutionen, der \(F\) angehört, immer dieselbe, und mithin ist diese durch \(p\) allein vollständig bestimmt. Wir wollen daher sagen, diese Classe von Substitutionen und die Primzahl \(p\) entsprechen einander.

Ist \(\psi(x_1,\penalty300  x_2,\penalty300  \cdots x_n)\) eine Function von \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\), so bezeichne ich die Function \(\psi(x_\alpha,\penalty300  x_\beta,\penalty300  \cdots x_\gamma)\) auch mit \(\psi(x_1,\penalty300  x_2,\penalty300  \cdots x_n)_F\).

Sind \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n\) die \(n\) Wurzeln der Gleichung \(\varphi(x) = 0\), so ist jede ganze ganzzahlige symmetrische Function von \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n\) eine ganze ganzzahlige Function der Coefficienten von \(\varphi(x)\) und daher der analogen Function von \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) \((\mathrm{modd.}\ p, P)\) congruent.

\Head{\SecMark{F50-s2}{§ 2}§ 2.}
Sei \(\mathfrak{G}\) eine beliebige Gruppe von Substitutionen, \(g\) ihre Ordnung, und sei \(\psi(t_1,\penalty300  t_2,\penalty300  \cdots t_n)\) eine ganze ganzzahlige Function der \(n\) unabhängigen Variabeln \(t_1,\penalty300  t_2,\penalty300  \cdots t_n\), welche durch die Substitutionen von \NFolio{F50}{692}\(\mathfrak{G}\) und nur durch diese ungeändert bleibt. Ausserdem sei sie so gewählt, dass die \(\frac{s}{g}\) verschiedenen Functionen, in welche \(\psi\) durch die Substitutionen von \(\mathfrak{S}\) übergeht, auch verschiedene Werthe haben, wenn man \(t_1 = \xi_1, \cdots t_n = \xi_n\) setzt. Nach \textsc{Abel} genügt man diesen Forderungen, indem man
\[\psi(t_1, t_2, \cdots t_n) = \prod (u + t_\alpha u_1 + t_\beta u_2 + \cdots + t_\gamma u_n)\]
setzt, wo
\[\left(\begin{array}{cccc} t_1 & t_2 & \cdots & t_n \\ t_\alpha & t_\beta & \cdots & t_\gamma \end{array}\right)\]
die Substitutionen von \(\mathfrak{G}\) durchläuft, und \(u,\penalty300  u_1,\penalty300  \cdots u_n\) ganze Zahlen sind, für die nur gewisse Werthe auszuschliessen sind. Von einer solchen Function \(\psi\) will ich sagen, sie \Sperr{gehöre} zu der Gruppe \(\mathfrak{G}\).

Durchläuft dann \(S\) alle \(s\) Substitutionen von \(\mathfrak{S}\), so ist
\[\prod\limits_{S} \left(x - \psi(\xi_1, \xi_2, \cdots \xi_n)_S\right) = \Phi(x)\]
eine ganze ganzzahlige Function \(s\)\textsuperscript{ten} Grades von \(x\), auf die ich nun die Formel \Go{de-q-F50-0-1}{(1.)} anwenden will.

Da sich in dieser \(p^{-1-w}\) nach Potenzen von \(w\) in eine beständig convergirende Reihe entwickeln lässt, so kann man auf der linken Seite der Gleichung \Go{de-q-F50-0-1}{(1.)} eine endliche Anzahl von Primzahlen weglassen oder allgemeiner in einer endlichen Anzahl von Gliedern die Zahlen \(\nu_p\) durch beliebige andere constante Coefficienten ersetzen, ohne dass diese Gleichung ihre Form, also die ganze Zahl \(m\) ihre Bedeutung ändert.

Macht man in \(\psi(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n)\) nur die \(\frac{s}{g}\) in Bezug auf \(\mathfrak{G}\) verschiedenen Substitutionen der Gruppe \(\mathfrak{S}\), so ist das Quadrat des Differenzenproductes der erhaltenen Werthe
\[d' = \prod \left(\psi(\xi_\alpha, \xi_\beta, \cdots \xi_\gamma) - \psi(\xi_\varkappa, \xi_\lambda, \cdots \xi_\mu)\right)^2\]
eine von Null verschiedene ganze Zahl. Ich schliesse von der folgenden Betrachtung nicht nur die in der Discriminante \(d\) von \(\varphi(x)\), sondern auch die in \(d'\) aufgehenden Primzahlen aus. Sind dann \(A\) und \(B\) zwei Substitutionen von \(\mathfrak{S}\), so kann die Congruenz \(\psi(x_1,\penalty300  x_2,\penalty300  \cdots x_n)_A \equiv \psi(x_1,\penalty300  x_2,\penalty300  \cdots x_n)_B\ (\mathrm{modd.}\ p,\penalty300  P)\) nicht anders bestehen, als wenn \(A \sim B\) in Bezug auf \(\mathfrak{G}\) ist, d. h. wenn \(AB^{-1}\) in \(\mathfrak{G}\) enthalten ist. Denn da \(d'\) eine symmetrische Function von \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n\) ist, so ist
\[d' \equiv \prod \left(\psi(x_\alpha, x_\beta, \cdots x_\gamma) - \psi(x_\varkappa, x_\lambda, \cdots x_\mu)\right)^2\ (\mathrm{modd.}\ p, P).\]

Wären also \(A\) und \(B\) nicht in Bezug auf \(\mathfrak{G}\) aequivalent, so wäre einer der Factoren dieses Productes congruent \(0\) \((\mathrm{modd.}\ p, P)\), und daher wäre \(d'\) durch \(p\) theilbar.

\NFolio{F50}{693}Zunächst ist die Anzahl \(\nu_p\) der reellen Wurzeln der Congruenz \(\Phi(x) \equiv 0 \pmod{p}\) zu bestimmen. Nennt man zwei Functionen einer Variabeln \(x\) congruent, falls ihre entsprechenden Coefficienten der Reihe nach congruent sind, so ist
\[\Phi(x) \equiv \prod\limits_{S} \left(x - \psi(x_1, x_2, \cdots x_n)_S\right) \ (\mathrm{modd.}\ p, P),\]
weil die Coefficienten von \(\Phi(x)\) symmetrische Functionen von \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n\) sind. Mithin sind die \(s\) Ausdrücke \(\psi(x_1,\penalty300  x_2,\penalty300  \cdots x_n)_S\) die Wurzeln der Congruenz \(\Phi(x) \equiv 0 \ (\mathrm{modd.}\ p, P)\). Damit eine dieser Wurzeln \(\psi(x_\varrho,\penalty300  x_\sigma,\penalty300  \cdots x_\tau)\) einer rationalen Zahl congruent sei, ist nach dem \textsc{Fermat}'schen Satze nothwendig und hinreichend, dass
\[\psi(x_\varrho, x_\sigma, \cdots x_\tau) \equiv \left(\psi(x_\varrho, x_\sigma, \cdots x_\tau)\right)^p \equiv \psi(x_\varrho^p, x_\sigma^p, \cdots x_\tau^p) \qquad (\mathrm{modd.}\ p, P)\]
ist. Sei
\[S = \begin{pmatrix} x_1 & x_2 & \cdots & x_n \\ x_\varrho & x_\sigma & \cdots & x_\tau \end{pmatrix} \text{ und } F = \begin{pmatrix} x_1 & x_2 & \cdots & x_n \\ x_\alpha & x_\beta & \cdots & x_\gamma \end{pmatrix},\]
falls \(x_1^p \equiv x_\alpha,\penalty300  x_2^p \equiv x_\beta,\penalty300  \cdots x_n^p \equiv x_\gamma\) ist. Dann lautet die obige Bedingung
\[\psi(x_1, x_2, \cdots x_n)_S \equiv \psi(x_1, x_2, \cdots x_n)_{SF}.\]
Mithin müssen die Substitutionen \(S\) und \(SF\) in Bezug auf die Gruppe \(\mathfrak{G}\) einander gleich sein, oder es muss \(SFS^{-1}\) in \(\mathfrak{G}\) enthalten sein. Daher giebt die Zahl \(\nu_p\) an, wie viele der \(s\) Substitutionen
\[S_1 F S_1^{-1}, S_2 F S_2^{-1}, \cdots S_s F S_s^{-1}\]
der Gruppe \(\mathfrak{G}\) angehören. Sei \(F\) eine Substitution der \(\lambda\)\textsuperscript{ten} Classe und \(g_\lambda\) die Anzahl der in \(\mathfrak{G}\) enthaltenen Substitutionen dieser Classe. Unter jenen \(s\) Substitutionen befindet sich jede Substitution der \(\lambda\)\textsuperscript{ten} Classe und jede \(v_\lambda = \frac{s}{s_\lambda}\) mal. Folglich sind \(g_\lambda \frac{s}{s_\lambda}\) dieser Substitutionen in \(\mathfrak{G}\) enthalten, und mithin ist\FA{q-F50-2-3}
\[\nu_p = \frac{g_\lambda s}{s_\lambda}. \tag{3.}\]

Nunmehr ist die Anzahl \(m\) der irreductibeln Factoren von \(\Phi(x)\) zu ermitteln. Zu dem Zwecke benutze ich den folgenden Satz (\textsc{Camille Jordan}, \emph{Traité des substitutions}, § 366):

Ist \(\mathfrak{G}\) eine Gruppe von Substitutionen, zu der die Function \(\psi(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n)\) gehört, ist \(\mathfrak{H}\) die Gruppe der Gleichung \(\varphi(x) = 0\), \(\mathfrak{D}\) der grösste gemeinsame Divisor von \(\mathfrak{G}\) und \(\mathfrak{H}\), und sind \(d\) und \(h\) die Ordnungen der Gruppen \(\mathfrak{D}\) und \(\mathfrak{H}\), so genügt \(\psi\) einer irreductibeln Gleichung vom Grade \(\frac{h}{d}\) mit rationalen Coefficienten. Sind \(A,\penalty300  B,\penalty300  \cdots\) die \(\frac{h}{d}\) in Bezug auf \(\mathfrak{G}\) verschiedenen Substitutionen von \(\mathfrak{H}\), so sind \(\psi_A,\penalty300  \psi_B,\penalty300  \cdots\) die Wurzeln dieser Gleichung.

\NFolio{F50}{694}Ist \(S_\sigma\) eine der \(s\) Substitutionen von \(\mathfrak{S}\), und durchläuft \(G\) alle Substitutionen von \(\mathfrak{G}\), so bilden die Substitutionen \(S_\sigma^{-1} G S_\sigma\) eine Gruppe \(g\)\textsuperscript{ter} Ordnung, die ich mit \(S_\sigma^{-1} \mathfrak{G} S_\sigma = \mathfrak{G}_\sigma\) bezeichnen werde. Die Function \(\psi(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n)_{S_\sigma}\) gehört dann zu der Gruppe \(\mathfrak{G}_\sigma\). Seien nun
\[\psi_{S_\alpha}, \psi_{S_\beta}, \cdots \psi_{S_\gamma}\]
die \(c\) verschiedenen Wurzeln eines irreductibeln Divisors \(c\)\textsuperscript{ten} Grades der Gleichung \(\Phi(x) = 0\). Der Grad der irreductibeln Gleichung, der \(\psi_{S_\alpha}\) genügt, ist nach dem obigen Satze \(c = \frac{h}{d^{(\alpha)}}\), wenn \(d^{(\alpha)}\) die Ordnung des grössten gemeinsamen Divisors \(\mathfrak{D}_\alpha\) der Gruppen \(\mathfrak{H}\) und \(\mathfrak{G}_\alpha\) ist. Ebenso ist aber auch \(c = \frac{h}{d^{(\beta)}}, \cdots c = \frac{h}{d^{(\gamma)}}\), und mithin ist
\[d^{(\alpha)} + d^{(\beta)} + \cdots + d^{(\gamma)} = c d^{(\alpha)} = h.\]
Diese Summe hat also für alle irreductibeln Factoren von \(\Phi(x)\) einen und denselben Werth \(h\). Daraus folgt, dass
\[d^{(1)} + d^{(2)} + \cdots + d^{(s)} = mh \tag{4.}\]
ist, wo \(m\) die Anzahl der irreductibeln Factoren von \(\Phi(x)\) bezeichnet.

Ist \(d_\lambda^{(\sigma)}\) die Anzahl der Substitutionen der \(\lambda\)\textsuperscript{ten} Classe in \(\mathfrak{D}_\sigma\), so ist \(d^{(\sigma)} = \sum\limits_{\lambda}{}_1^l d_\lambda^{(\sigma)}\) und mithin
\[mh = \sum\limits_{\sigma}{}_1^s d^{(\sigma)} = \sum\limits_{\sigma} (\sum\limits_{\lambda} d_\lambda^{(\sigma)}) = \sum\limits_{\lambda} (\sum\limits_{\sigma} d_\lambda^{(\sigma)}).\]
Sind \(G_1,\penalty300  G_2,\penalty300  \cdots G_{g_\lambda}\) die Substitutionen der \(\lambda\)\textsuperscript{ten} Classe in \(\mathfrak{G}\), so sind \(S_\sigma^{-1} G_1 S_\sigma,\penalty300  S_\sigma^{-1} G_2 S_\sigma,\penalty300  \cdots S_\sigma^{-1} G_{g_\lambda} S_\sigma\) die Substitutionen der \(\lambda\)\textsuperscript{ten} Classe in \(\mathfrak{G}_\sigma\). Mithin ist \(\sum\limits_{\sigma} d_\lambda^{(\sigma)}\) die Anzahl der Substitutionen
\[\begin{array}{cccc} S_1^{-1} G_1 S_1, & S_2^{-1} G_1 S_2, & \cdots & S_s^{-1} G_1 S_s, \\ S_1^{-1} G_2 S_1, & S_2^{-1} G_2 S_2, & \cdots & S_s^{-1} G_2 S_s, \\ \cdot & \cdot & \cdots & \cdot \\ S_1^{-1} G_{g_\lambda} S_1, & S_2^{-1} G_{g_\lambda} S_2, & \cdots & S_s^{-1} G_{g_\lambda} S_s, \end{array}\]
welche in \(\mathfrak{H}\) enthalten sind. In der ersten Zeile stehen sämmtliche Substitutionen der \(\lambda\)\textsuperscript{ten} Classe, und jede \(\frac{s}{s_\lambda}\) Mal. Ist daher \(h_\lambda\) die Anzahl der Substitutionen der \(\lambda\)\textsuperscript{ten} Classe in der Gruppe \(\mathfrak{H}\), so sind von den Substitutionen dieser Zeile \(h_\lambda \frac{s}{s_\lambda}\) in \(\mathfrak{H}\) enthalten, und folglich, da diese Zahl von \(G_1\) unabhängig ist, unter den sämmtlichen aufgeführten Substitutionen \(g_\lambda h_\lambda \frac{s}{s_\lambda}\). Mithin ist \(\sum\limits_{\sigma} d_\lambda^{(\sigma)} = g_\lambda h_\lambda \frac{s}{s_\lambda}\) und daher\FA{q-F50-2-5}
\[m = \frac{s}{h} \sum\limits_{\lambda}{}_1^l \frac{g_\lambda h_\lambda}{s_\lambda}. \tag{5.}\]

\NFolio{F50}{695}Durchläuft \(p_\lambda\) alle Primzahlen, die der \(\lambda\)\textsuperscript{ten} Classe von Substitutionen entsprechen, so ergiebt sich jetzt aus den Formeln \Go{de-q-F50-0-1}{(1.)}, \Go{de-q-F50-2-3}{(3.)} und \Go{de-q-F50-2-5}{(5.)}
\[\sum\limits_{\lambda}{}_1^l \frac{g_\lambda s}{s_\lambda} (\sum p_\lambda^{-1-w}) = \frac{s}{h} \left(\sum\limits_{\lambda}{}_1^l \frac{g_\lambda h_\lambda}{s_\lambda}\right) \log\left(\frac{1}{w}\right) + \mathfrak{P}(w).\]

Nach einer früheren Bemerkung ist es dabei gleichgültig, ob die in den Discriminanten \(d\) und \(d'\) aufgehenden Primzahlen ausgeschlossen werden oder nicht. Setzt man
\[\sum p_\lambda^{-1-w} = \frac{h_\lambda}{h} \log\left(\frac{1}{w}\right) + \mathfrak{P}_\lambda(w), \tag{6.}\]
wo sich die Summe auf alle der \(\lambda\)\textsuperscript{ten} Classe von Substitutionen entsprechenden Primzahlen bezieht, so ist also\FA{q-F50-2-7}
\[\sum\limits_{\lambda}{}_1^l \frac{g_\lambda}{s_\lambda} \mathfrak{P}_\lambda = \mathfrak{P}(w). \tag{7.}\]

Indem man in dieser Gleichung für \(\mathfrak{G}\) andere und andere Gruppen wählt, erhält man so viele Gleichungen, als es Gruppen giebt. Ich behaupte, dass dieselben zur Bestimmung der (von \(\mathfrak{G}\) unabhängigen) \(l\) Unbekannten \(\mathfrak{P}_\lambda\) vollständig ausreichen (vergl. \textsc{Crelle}'s Journal Bd. 101, S. 280). Man wähle aus jeder Classe von Substitutionen eine aus, und nehme für \(\mathfrak{G}\) die Gruppe der Potenzen derselben. So erhält man \(l\) Gleichungen, aus denen man die \(l\) Unbekannten \(\mathfrak{P}_\lambda\) successive ermitteln kann, falls man die Classen von Substitutionen in der Weise anordnet, wie es in \Go{de-F50-s1}{§ 1} festgesetzt worden ist. Denn in der ersten dieser Gleichungen besteht \(\mathfrak{G}\) allein aus der identischen Substitution \(E\). Es kommt darin also nur die Unbekannte \(\mathfrak{P}_1\) mit einem von Null verschiedenen Coefficienten vor. In der \(\lambda\)\textsuperscript{ten} Gleichung besteht \(\mathfrak{G}\) aus den Potenzen einer Substitution \(F\) der \(\lambda\)\textsuperscript{ten} Classe. Sind \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) die Invarianten dieser Classe, so hat eine Potenz von \(F\) entweder die nämlichen \(e\) Invarianten, oder sie hat mehr als \(e\) Invarianten. In der betreffenden Gleichung hat daher \(\mathfrak{P}_\lambda\) einen von Null verschiedenen Coefficienten, und es kommen ausser \(\mathfrak{P}_\lambda\) nur solche Unbekannte \(\mathfrak{P}_\mu, \mathfrak{P}_\nu \cdots\) vor, deren Indices kleiner als \(\lambda\) sind. Damit ist die Behauptung dargethan, und es folgt aus dem System der Gleichungen \Go{de-q-F50-2-7}{(7.)}, dass \(\mathfrak{P}_\lambda(w)\) eine lineare Verbindung mehrerer Potenzreihen \(\mathfrak{P}(w)\) ist, also ebenfalls in eine nach ganzen positiven Potenzen von \(w\) fortschreitende convergente Reihe entwickelt werden kann. Nennt man also den durch die Gleichung
\[\sum p_\lambda^{-1-w} = D_\lambda \log\left(\frac{1}{w}\right) + \mathfrak{P}(w) \tag{8.}\]
bestimmten Coefficienten \(D_\lambda\) die Dichtigkeit der Primzahlen \(p_\lambda\), so ist\NFolio{F50}{696}
\[D_\lambda = \frac{h_\lambda}{h}. \tag{9.}\]

I. \emph{Ist \(\varphi(x)\) eine ganze ganzzahlige Function \(n\)\textsuperscript{ten} Grades, und sind \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) beliebige positive ganze Zahlen, deren Summe gleich \(n\) ist, so ist die Dichtigkeit der Primzahlmoduln, für welche \(\varphi(x)\) in ein Product von \(e\) Primfunctionen von den Graden \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) zerfällt, gleich der Anzahl derjenigen Substitutionen der Gruppe von \(\varphi(x)\), welche aus \(e\) Cyklen von \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) Elementen bestehen, dividirt durch die Ordnung dieser Gruppe.}

Wenn also in der Gruppe von \(\varphi(x)\) solche Substitutionen existiren, so giebt es unzählig viele Primzahlen, die dieser Classe von Substitutionen entsprechen. Wenn es aber in der Gruppe von \(\varphi(x)\) keine Substitution giebt, die aus \(e\) Cyklen von \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) Elementen besteht, so lässt sich zeigen, dass es nur eine endliche Anzahl von Primzahlmoduln geben kann, in Bezug auf welche \(\varphi(x)\) einem Producte von \(e\) Primfunctionen von den Graden \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) congruent ist. Indessen ist es im Hinblick auf diese Ergänzung des obigen Satzes vortheilhafter, ihn so auszusprechen (vergl. \textsc{Dedekind}, Über den Zusammenhang zwischen der Theorie der Ideale und der Theorie der höheren Congruenzen; Göttinger Abh. Bd. 23):

II. \emph{Ist ein Körper \(n\)\textsuperscript{ten} Grades gegeben und \(e\) positive ganze Zahlen \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\), deren Summe gleich \(n\) ist, so ist die Dichtigkeit der rationalen Primzahlen, welche in \(e\) ideale Primfactoren von den Graden \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) zerfallen, gemessen an der Dichtigkeit aller Primzahlen, gleich der Anzahl derjenigen Substitutionen der Gruppe des Körpers, die aus \(e\) Cyklen von \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) Symbolen bestehen, dividirt durch die Ordnung der ganzen Gruppe.}

Die Dichtigkeit der Primzahlen, welche der \(\lambda\)\textsuperscript{ten} oder \(\mu\)\textsuperscript{ten} Classe von Substitutionen entsprechen, ist offenbar \(D_\lambda + D_\mu = \frac{h_\lambda + h_\mu}{h}\). Sei \(\nu\) eine der Zahlen von \(0\) bis \(n\). Betrachtet man dann alle diejenigen Classen, von deren Invarianten \(\nu\) und nicht mehr als \(\nu\) gleich \(1\) sind, so erhält man den Satz:

III. \emph{Die Dichtigkeit der Primzahlmoduln, für welche eine Congruenz \(\varphi(x) \equiv 0\) genau \(\nu\) reelle Wurzeln hat, ist gleich der Anzahl der Substitutionen der Gruppe von \(\varphi(x)\), welche genau \(\nu\) Symbole ungeändert lassen, dividirt durch die Ordnung dieser Gruppe.}

\Head{\SecMark{F50-s3}{§ 3}§ 3.}
Ich hatte \textsc{Dedekind} gegenüber die Vermuthung geäussert, dass umgekehrt, wenn in einem Körper eine rationale Primzahl in \(e\) ideale Primfactoren von den Graden \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) zerfällt, auch seine Gruppe eine \NFolio{F50}{697}Substitution enthalten müsse, die aus \(e\) Cyklen von \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) Symbolen besteht. Enthält die Gruppe des Körpers keine solche Substitution, so folgt aus dem Satze II nur, dass die \Sperr{Dichtigkeit} der entsprechenden Primzahlen 0 ist. Damit wäre aber nicht ausgeschlossen, dass solche Primzahlen in endlicher und sogar in unendlicher Anzahl existirten. Für die Primzahlen, die nicht in der Discriminante des Körpers aufgehen, ergiebt sich, wie mir \textsc{Dedekind} antwortete, der von mir vermuthete Satz in der That aus seiner Theorie. Die bezügliche Stelle seines Briefes vom 8. Juni 1882, worin dieselben Bezeichnungen benutzt sind, wie in dem Abriss von 1894, lautet so:

\emph{Ist eine rationale Primzahl \(\mathfrak{o}'p = \mathfrak{p}'_1 \mathfrak{p}'_2 \cdots \mathfrak{p}'_{e'}\), wo \(\mathfrak{p}'_1, \mathfrak{p}'_2 \cdots \mathfrak{p}'_{e'}\) verschiedene Primideale in \(\mathfrak{o}'\) von den Graden \(f'_1,\penalty300  f'_2,\penalty300  \cdots f'_{e'}\) sind, so giebt es in der Gruppe \(\Phi\) des Körpers \(\Omega'\) eine Substitution \(\psi_0\), die aus \(e'\) Cyklen von \(f'_1,\penalty300  f'_2,\penalty300  \cdots f'_{e'}\) Elementen besteht.}

Denn, wenn alle \(a_r = 1\), mithin alle \(g_r = g\) sind, so ist \(X\) gemeinschaftlicher Theiler aller \(\varphi_r \Phi' \varphi_r^{-1}\) und überhaupt aller mit \(\Phi'\) conjugirten Gruppen \(\varphi \Phi' \varphi^{-1}\); da diese aber, wenn wirklich \(\Phi\) die Gruppe von \(\Omega'\), d. h. \(\Omega\) die Norm von \(\Omega'\) ist, keinen gemeinsamen Theiler haben\Fn{Vergl. C. \textsc{Jordan}, \emph{Traité des substitutions}, Nr. 382, und meine Arbeit \emph{\Go{de-F45}{Über endliche Gruppen}, Sitzungsber.} 1895, S. 179.}, so muss \(X = 1\), \(g = 1\) sein, d. h. \(p\) ist durch kein Primidealquadrat in \(\Omega\) theilbar. Dann ist
\[\Psi'_r = 1 + \psi_r^{f'_r} + \psi_r^{2f'_r} + \cdots + \psi_r^{(f_r-1)f'_r},\]
wo \(\psi_r = \varphi_r^{-1} \psi_0 \varphi_r\), und
\[\Phi' \varphi_r^{-1} \Psi = \Phi' \varphi_r^{-1} + \Phi' \varphi_r^{-1} \psi_0 + \Phi' \varphi_r^{-1} \psi_0^2 + \cdots + \Phi' \varphi_r^{-1} \psi_0^{f'_r-1};\]
ersetzt man in der Zerlegung
\[\Phi = \Phi' \varphi_1^{-1} \Psi + \cdots + \Phi' \varphi_{e'}^{-1} \Psi\]
jeden einzelnen Complex \(\Phi' \varphi_r^{-1} \Psi\) durch das vorstehende System der \(f'_r\) Complexe, so wird \(\Phi\) überhaupt in
\[n' = f'_1 + f'_2 + \cdots + f'_{e'}\]
Complexe \(\Phi' \varphi\) zerlegt, deren jedem bekanntlich\Fn{\Go{de-F45}{Über endliche Gruppen} \Go{de-F45-s4}{§ 4}.} eine Permutation von \(\Omega'\) (eine Wurzel der irreductibeln Gleichung vom Grade \(n'\)) entspricht; die Permutation \(\psi_0\) verwandelt dieselben in die Complexe \(\Phi' \varphi \psi_0\), bringt also eine Permutation dieser \(n'\) Complexe (Elemente) \(\Phi' \varphi\) hervor, bei welcher die in \(\Phi' \varphi_r^{-1} \Psi\) enthaltenen \(f'_r\) Complexe (Elemente, Wurzeln) cyklisch in einander übergehen.

\NFolio{F50}{698}\Head{\SecMark{F50-s4}{§ 4}§ 4.}
Ich will jetzt den Begriff einer \emph{Classe} von Substitutionen enger fassen, als in \Go{de-F50-s1}{§ 1}, dadurch dass ich durchgängig an Stelle der alle Substitutionen umfassenden Gruppe \(\mathfrak{S}\) eine bestimmte Gruppe \(\mathfrak{H}\) nehme. Zwei Substitutionen \(A\) und \(B\) der Gruppe \(\mathfrak{H}\) sollen conjugirt heissen, wenn es in \(\mathfrak{H}\) eine Substitution \(H\) giebt, die der Gleichung \(H^{-1}AH = B\) genügt. Die Gesammtheit der Substitutionen von \(\mathfrak{H}\), die einer gegebenen conjugirt sind, nenne ich eine \emph{Classe} von Substitutionen der Gruppe \(\mathfrak{H}\). Je zwei conjugirte Substitutionen sind auch ähnlich, aber nicht je zwei ähnliche Substitutionen von \(\mathfrak{H}\) sind conjugirt. Besteht eine Substitution einer Classe aus \(e\) Cyklen von \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) Elementen, so sind diese Zahlen zwar Invarianten der Classe, aber es sind nicht ihre sämmtlichen Invarianten.

Ist \(l\) die Anzahl der Classen und \(F\) eine Substitution der \(\lambda\)\textsuperscript{ten} Classe, und sind \(H_1,\penalty300  H_2,\penalty300  \cdots H_h\) die \(h\) Substitutionen von \(\mathfrak{H}\), so sind\FA{q-F50-4-10}
\[H_1^{-1}FH_1, \quad H_2^{-1}FH_2, \cdots \quad H_h^{-1}FH_h \tag{10.}\]
die sämmtlichen Substitutionen der \(\lambda\)\textsuperscript{ten} Classe. Sind \(v_\lambda\) derselben gleich \(F\), giebt es also in \(\mathfrak{H}\) \(v_\lambda\) mit \(F\) vertauschbare Substitutionen, so sind je \(v_\lambda\) dieser \(h\) Substitutionen einander gleich. Ist \(h_\lambda\) die Anzahl der verschiedenen Substitutionen der \(\lambda\)\textsuperscript{ten} Classe, so ist daher \(h = v_\lambda h_\lambda\). Da \(v_\lambda\) die Anzahl der Transformationen irgend einer Substitution der \(\lambda\)\textsuperscript{ten} Classe in sich selbst bezeichnet, so ist \(\frac{1}{v_\lambda}\) von \textsc{Eisenstein} (\textsc{Crelle's} Journal Bd. 35, S. 120) die \emph{Dichtigkeit} der \(\lambda\)\textsuperscript{ten} Classe genannt worden.

Sei nun \(\Omega\) ein normaler Körper \(h\)\textsuperscript{ten} Grades, d. h. ein solcher, dessen conjugirte Körper mit ihm identisch sind, und sei \(\mathfrak{o}\) die \Sperr{Art} aller ganzen Zahlen in \(\Omega\). Ist \(\mathfrak{p}\) ein Primideal in \(\mathfrak{o}\), so nenne ich eine ganze Function mehrerer unabhängigen Variabeln \(u_1,\penalty300  u_2,\penalty300  u_3,\penalty300  \cdots\), deren Coefficienten ganze Zahlen in \(\mathfrak{o}\) sind, durch \(\mathfrak{p}\) theilbar, wenn alle ihre Coefficienten durch \(\mathfrak{p}\) theilbar sind. Man ordne die Glieder einer solchen ganzen Function so, dass \(\omega u_1^a u_2^b u_3^c \cdots\) vor \(\omega' u_1^{a'} u_2^{b'} u_3^{c'} \cdots\) steht, falls von den Differenzen \(a - a'\), \(b - b'\), \(c - c'\), \(\cdots\) die erste, die nicht verschwindet, positiv ist (vergl. \textsc{Gauss'} Werke, Bd. 3, S. 36). Dann ist das Anfangsglied des Productes mehrerer ganzen Functionen gleich dem Producte der Anfangsglieder der einzelnen Factoren. Lässt man in jedem Factor die durch \(\mathfrak{p}\) theilbaren Glieder weg, so ist also das Anfangsglied des Productes nicht durch \(\mathfrak{p}\) theilbar, falls in keinem der Factoren alle Coefficienten durch \(\mathfrak{p}\) theilbar sind. Daher kann ein Product mehrerer ganzen Functionen nicht durch \(\mathfrak{p}\) theilbar sein, ohne dass einer der Factoren durch \(\mathfrak{p}\) theilbar ist.

\NFolio{F50}{699}Sei \(\mathfrak{H}\) die Gruppe der \(h\) Substitutionen, die den Körper \(\Omega\) in die \(h\) conjugirten Körper überführen. Wenn eine Zahl \(\omega\) durch die Substitution \(H\) der Gruppe \(\mathfrak{H}\) in \(\omega'\) übergeht, so will ich \(\omega' = \omega_H\) setzen. Sind \(H_1,\penalty300  H_2,\penalty300  \cdots H_h\) die Substitutionen von \(\mathfrak{H}\), bilden \(\omega_1,\penalty300  \omega_2,\penalty300  \cdots \omega_h\) eine Basis der Art \(\mathfrak{o}\), und ist \(\omega_\beta^{(\alpha)} = (\omega_\beta)_{H_\alpha}\), so sind die Coefficienten der ganzen Function
\[\prod\limits_{\alpha}{}_1^h (u - u_1 \omega_1^{(\alpha)} - u_2 \omega_2^{(\alpha)} - \cdots - u_h \omega_h^{(\alpha)}) = \varphi(u, u_1, u_2, \cdots u_h)\]
rationale ganze Zahlen. In der Entwicklung von
\[\varphi(u_1 \omega_1 + u_2 \omega_2 + \cdots + u_h \omega_h, u_1, u_2, \cdots u_h)\]
nach Potenzen von \(u_1,\penalty300  u_2,\penalty300  \cdots u_h\) sind ferner alle Coefficienten gleich Null. Man kann daher jeden einzelnen Coefficienten durch seine \(p\)\textsuperscript{te} Potenz ersetzen, und findet so, falls \(p\) die durch \(\mathfrak{p}\) theilbare rationale Primzahl ist,
\[\varphi(u_1 \omega_1^p + \cdots + u_h \omega_h^p, u_1, u_2, \cdots u_h) \equiv 0 \pmod{p},\]
also
\[\prod \left( u_1 (\omega_1^p - \omega_1^{(\alpha)}) + \cdots + u_h (\omega_h^p - \omega_h^{(\alpha)}) \right) \equiv 0 \pmod{\mathfrak{p}}.\]

Folglich muss einer der Factoren dieses Productes durch \(\mathfrak{p}\) theilbar sein, es muss also in der Gruppe \(\mathfrak{H}\) eine Substitution \(F\) geben, für welche
\[\omega_1^p \equiv (\omega_1)_F, \quad \omega_2^p \equiv (\omega_2)_F, \cdots \quad \omega_h^p \equiv (\omega_h)_F,\]
mithin auch, wenn \(x_1,\penalty300  x_2,\penalty300  \cdots x_h\) rationale ganze Zahlen sind,
\[(x_1 \omega_1 + \cdots + x_h \omega_h)^p \equiv (x_1 \omega_1 + \cdots + x_h \omega_h)_F\]
ist. Auch sieht man leicht, dass es nicht mehr als eine derartige Substitution geben kann, wenn \(p\) nicht in der Grundzahl des Körpers aufgeht. Da nun jede ganze Zahl \(\omega\) der Art \(\mathfrak{o}\) auf die Form
\[x_1 \omega_1 + \cdots + x_h \omega_h\]
gebracht werden kann, so giebt es in der Gruppe \(\mathfrak{H}\) eine Substitution \(F\) der Art, dass jede Zahl \(\omega\) in \(\mathfrak{o}\) die Congruenz
\[\omega^p \equiv \omega_F \pmod{\mathfrak{p}} \tag{11.}\]
befriedigt. Die Substitution \(F\) und das Primideal \(\mathfrak{p}\) will ich einander \Sperr{entsprechend} nennen.

Dieser Satz bildet die Grundlage der Eingangs erwähnten Arbeit von \textsc{Dedekind}, \emph{Zur Theorie der Ideale.} Er selbst hat ihn, wie er mir am 14. Juni 1882 schrieb, aus der leicht zu beweisenden Existenz einer ganzen Zahl \(\theta\) abgeleitet, welche, falls \(f\) der Grad von \(\mathfrak{p}\) ist, \(\pmod{\mathfrak{p}}\) einer irreductibeln Congruenz \(f\)\textsuperscript{ten} Grades mit rationalen Coefficienten genügt, und welche man zugleich so wählen kann, dass sie \NFolio{F50}{700}nicht durch \(\mathfrak{p}\), wohl aber durch jedes andere in \(p\) aufgehende Primideal theilbar ist.

Den obigen Beweis habe ich im November 1880 \textsc{Stickelberger} mitgetheilt. Das Princip, auf dem er beruht, die Benutzung von ganzen Functionen mehrerer Variabeln, hat \textsc{Kronecker} in der im Jahre 1882 erschienenen Festschrift \emph{Grundzüge einer arithmetischen Theorie der algebraischen Grössen} zum Fundament der Idealtheorie gewählt.

Ist \(\mathfrak{p}_{H_\alpha} = \mathfrak{p}_\alpha\), so ist das Product der \(h\) mit \(\mathfrak{p}\) conjugirten Primideale
\[\mathfrak{p}_1 \mathfrak{p}_2 \cdots \mathfrak{p}_h = N(\mathfrak{p}_\alpha) = p^f.\]

Ist \(h = ef\), und geht \(p\) nicht in der Discriminante \(d\) des Körpers \(\Omega\) auf, so sind von diesen \(h\) Idealen je \(f\) einander gleich, und wenn etwa \(\mathfrak{p}_1,\penalty300  \mathfrak{p}_2,\penalty300  \cdots \mathfrak{p}_e\) verschieden sind, so ist
\[\mathfrak{o}p = \mathfrak{p}_1 \mathfrak{p}_2 \cdots \mathfrak{p}_e. \tag{12.}\]

Entspricht dem Primideal \(\mathfrak{p}\) die Substitution \(F\), so entspricht dem Primideal \(\mathfrak{p}_\alpha\) die Substitution \(H_\alpha^{-1}FH_\alpha\). Den in \(p\) aufgehenden Primidealen entsprechen daher die Substitutionen \Go{de-q-F50-4-10}{(10.)}, d. h. die sämmtlichen Substitutionen der Classe, welcher \(F\) angehört. Ich sage daher, diese Classe von Substitutionen der Gruppe \(\mathfrak{H}\) entspreche der rationalen Primzahl \(p\). Es handelt sich jetzt umgekehrt darum, wenn eine Classe von Substitutionen gegeben ist, die Dichtigkeit der entsprechenden Primzahlen zu bestimmen.

\Head{\SecMark{F50-s5}{§ 5}§ 5.}
Sei \(\mathfrak{G}\) eine Gruppe \(g\)\textsuperscript{ter} Ordnung, ein Divisor von \(\mathfrak{H}\), und \(\xi\) eine Zahl in \(\mathfrak{o}\), welche durch die Substitutionen von \(\mathfrak{G}\) und nur durch diese ungeändert bleibt. Geht \(\xi\) durch die \(\frac{h}{g} = n\) in Bezug auf \(\mathfrak{G}\) verschiedenen Substitutionen von \(\mathfrak{H}\) in \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n\) über, so ist
\[\prod (x - \xi_\nu) = \Psi(x)\]
die irreductible Function mit rationalen Coefficienten, die für \(x = \xi\) verschwindet.

Sei \(p\) eine Primzahl, die weder in der Discriminante \(d'\) dieser Function noch in \(d\) aufgeht, und \(\mathfrak{p}\) ein in \(p\) enthaltenes Primideal. Ist \(\Psi(a) \equiv 0 \pmod{p}\) für eine rationale ganze Zahl \(a\), so ist \(\prod (a - \xi_\nu) \equiv 0 \pmod{\mathfrak{p}}\), und folglich muss einer der Factoren dieses Productes durch \(\mathfrak{p}\) theilbar sein, und nur einer, weil \(d'\), also auch \(\xi_\mu - \xi_\nu\) durch \(\mathfrak{p}\) nicht theilbar ist. Ist \(\xi_\nu \equiv a \pmod{\mathfrak{p}}\), so ist \(\xi_\nu^p \equiv \xi_\nu \pmod{\mathfrak{p}}\). Umgekehrt folgt aus dieser Congruenz oder \(\xi_\nu (\xi_\nu - 1)(\xi_\nu - 2) \cdots (\xi_\nu - p + 1) \equiv 0\), dass \(\xi_\nu\) einer rationalen Zahl \(a \pmod{\mathfrak{p}}\) congruent ist, und dass diese die Congruenz \NFolio{F50}{701}\(\Psi(a) \equiv 0 \pmod{p}\) befriedigt. Die Anzahl der reellen Wurzeln dieser Congruenz ist also gleich der Anzahl der Zahlen \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n\), die der Congruenz \(\xi_\nu^p \equiv \xi_\nu \pmod{\mathfrak{p}}\) genügen. Ist \(\xi_{H_\alpha} = \xi_\alpha\) und
\[\Pi_1^h (x - \xi_\alpha) = \Phi(x),\]
so ist\FA{q-F50-5-13}
\[\Phi(x) = \left(\Psi(x)\right)^g, \tag{13.}\]
und daher ist die Anzahl \(\nu_p\) der reellen Wurzeln der Congruenz \(\Phi(x) \equiv 0 \pmod{p}\) gleich der Anzahl der Zahlen \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_h\), welche die Congruenz \(\xi_\alpha^p \equiv \xi_\alpha \pmod{\mathfrak{p}}\) befriedigen. Ist \(F\) die dem Primideal \(\mathfrak{p}\) entsprechende Substitution von \(\mathfrak{H}\), so ist \(\xi_{H_\alpha}^p \equiv \xi_{H_\alpha F} \pmod{\mathfrak{p}}\). Damit also \(\xi_{H_\alpha}^p \equiv \xi_{H_\alpha}\) sei, muss \(\xi_{H_\alpha F} = \xi_{H_\alpha}\) sein, und folglich müssen \(H_\alpha F\) und \(H_\alpha\) in Bezug auf \(\mathfrak{G}\) einander gleich sein. Die Zahl \(\nu_p\) giebt daher an, wie viele der \(h\) Substitutionen
\[H_1 F H_1^{-1}, H_2 F H_2^{-1}, \cdots H_h F H_h^{-1}\]
der Gruppe \(\mathfrak{G}\) angehören. Ist \(F\) eine Substitution der \(\lambda\)\textsuperscript{ten} Classe, so stellt diese Reihe die sämmtlichen Substitutionen der \(\lambda\)\textsuperscript{ten} Classe und jede \(\frac{h}{h_\lambda}\) Mal dar. Giebt es also \(g_\lambda\) Substitutionen der \(\lambda\)\textsuperscript{ten} Classe in \(\mathfrak{G}\), so sind \(g_\lambda \frac{h}{h_\lambda}\) jener \(h\) Substitutionen in \(\mathfrak{G}\) enthalten, und folglich ist\FA{q-F50-5-14}
\[\nu_p = g_\lambda \frac{h}{h_\lambda}. \tag{14.}\]

Die Anzahl der irreductibeln Factoren von \(\Phi(x)\) ist ferner nach Formel \Go{de-q-F50-5-13}{(13.)} gleich\FA{q-F50-5-15}
\[m = g = \sum\limits_{\lambda}{}_1^l g_\lambda. \tag{15.}\]

Durchläuft \(p_\lambda\) alle rationalen Primzahlen, die der \(\lambda\)\textsuperscript{ten} Classe von Substitutionen entsprechen, so ergiebt sich daher aus den Formeln \Go{de-q-F50-0-1}{(1.)}, \Go{de-q-F50-5-14}{(14.)} und \Go{de-q-F50-5-15}{(15.)}
\[\sum\limits_{\lambda}{}_1^l \frac{h}{h_\lambda} g_\lambda (\sum p_\lambda^{-1-w}) = (\sum\limits_{\lambda}{}_1^l g_\lambda) \log \left(\frac{1}{w}\right) + \mathfrak{P}(w).\]

Indem man hier für \(\mathfrak{G}\) der Reihe nach alle cyklischen Untergruppen von \(\mathfrak{H}\) setzt, erhält man eine Reihe von Gleichungen, die aber nicht ausreichen, um schliessen zu können, dass\FA{q-F50-5-16}
\[\sum p_\lambda^{-1-w} = \frac{h_\lambda}{h} \log \left(\frac{1}{w}\right) + \mathfrak{P}_\lambda(w) \tag{16.}\]
ist. Zu den Theilgleichungen, in welche jene Relation zerfällt, führt folgende Überlegung: Ist \(r\) relativ prim zu \(f\), so sind die Substitutionen \(F\) und \(F^r\) ähnlich im Sinne des \Go{de-F50-s1}{§ 1}, aber nicht nothwendig conjugirt in Bezug auf \(\mathfrak{H}\). Sind sie nicht conjugirt, so gehören sie zwei verschiedenen \NFolio{F50}{702}Classen an, etwa der \(\lambda\)\textsuperscript{ten} und der \(\mu\)\textsuperscript{ten} Classe. Da auch \(F\) eine Potenz von \(F^r\) ist, so ist jede Substitution von \(\mathfrak{H}\), die mit der einen dieser beiden Substitutionen vertauschbar ist, auch mit der andern vertauschbar. Folglich ist \(v_\lambda = v_\mu\), also auch \(h_\lambda = h_\mu\). Ferner enthält die Gruppe \(\mathfrak{G}\) entweder keine der beiden Substitutionen \(H_\alpha F H_\alpha^{-1}\) und \(H_\alpha F^r H_\alpha^{-1} = (H_\alpha F H_\alpha^{-1})^r\) oder beide, und mithin ist auch \(g_\lambda = g_\mu\). Durchläuft \(r\) die \(\varphi(f)\) Zahlen, die zu \(f\) theilerfremd sind, so vereinige ich die Classen, denen die Potenzen \(F^r\) angehören, zu einer Abtheilung. Eine solche Abtheilung kann man auch so erhalten: Man nehme eine cyklische Untergruppe von \(\mathfrak{H}\) und die mit ihr conjugirten Gruppen. Ist \(f\) ihre Ordnung, so nehme man in dem System dieser Gruppen die Elemente, deren Ordnung gleich \(f\) ist.

Wenn nun die \(l\) Classen in \(m\) Abtheilungen zerfallen, so denke ich die Bezeichnung so gewählt, dass die Classen \(1,\penalty300  2,\penalty300  \cdots m\) alle verschiedenen Abtheilungen angehören, diese \(m\) Classen aber seien in derselben Weise wie in \Go{de-F50-s1}{§ 1} angeordnet. Enthält die \(\mu\)\textsuperscript{te} Abtheilung ausser der Classe \(\mu\) noch die Classen \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\), so ist \(g_\mu = g_\alpha = g_\beta = g_\gamma \cdots\).

Ist also \(k_\mu\) die Anzahl der in der \(\mu\)\textsuperscript{ten} Abtheilung vereinigten Classen, so ist \(g_\mu + g_\alpha + g_\beta + g_\gamma \cdots = k_\mu g_\mu\). Durchläuft nun \(p_\mu\) die Primzahlen, die den sämmtlichen in der \(\mu\)\textsuperscript{ten} Abtheilung vereinigten Classen entsprechen, so ist
\[\sum\limits_{\mu}{}_1^m \frac{h}{h_\mu} g_\mu (\sum p_\mu^{-1-w}) = (\sum\limits_{\mu}{}_1^m g_\mu k_\mu) \log \left(\frac{1}{w}\right) + \mathfrak{P}(w),\]
und daraus folgt, wie in \Go{de-F50-s2}{§ 2}
\[\sum p_\mu^{-1-w} = \frac{h_\mu}{h} k_\mu \log \left(\frac{1}{w}\right) + \mathfrak{P}_\mu(w). \tag{17.}\]

Es ergiebt sich also das Resultat:

IV. \emph{Hat in der Gruppe \(\mathfrak{H}\) die Substitution \(F\) die Ordnung \(f\), und durchläuft \(r\) die \(\varphi(f)\) zu \(f\) theilerfremden Zahlen, so ist die Anzahl der verschiedenen Substitutionen von \(\mathfrak{H}\), die den \(\varphi(f)\) Potenzen \(F^r\) conjugirt sind, der Dichtigkeit der rationalen Primzahlen proportional, die diesen Classen von Substitutionen entsprechen.}

Wenn es gelänge die Formel \Go{de-q-F50-5-16}{(16.)} zu beweisen, so würde sich für die Dichtigkeit der Primzahlen \(p_\lambda\), die der \(\lambda\)\textsuperscript{ten} Classe von Substitutionen entsprechen, der einfache Ausdruck
\[D_\lambda = \frac{h_\lambda}{h} = \frac{1}{v_\lambda} \tag{18.}\]
ergeben, es würde also der Satz gelten:

V. \emph{Jeder Classe von Substitutionen der Gruppe \(\mathfrak{H}\) entsprechen unzählig viele rationale Primzahlen. Ihre Dichtigkeit ist der Anzahl der verschiedenen Substitutionen der Classe proportional.}

\NFolio{F50}{703}Oder:

\emph{Die Dichtigkeit der Primzahlen, die einer Classe von Substitutionen der Gruppe \(\mathfrak{H}\) entsprechen, ist der Dichtigkeit der Classe gleich.}

Den Primidealen \(\mathfrak{p}_1,\penalty300  \mathfrak{p}_2,\penalty300  \cdots \mathfrak{p}_h\) entsprechen der Reihe nach die Substitutionen \Go{de-q-F50-4-10}{(10.)}, von denen \(v_\lambda\) gleich \(F\) sind. Unter den verschiedenen Primfactoren \(\mathfrak{p}_1,\penalty300  \mathfrak{p}_2,\penalty300  \cdots \mathfrak{p}_e\) von \(p\) befinden sich folglich \(\frac{v_\lambda}{f}\), die der Substitution \(F\) entsprechen. Nimmt man daher in die Reihe \(\sum p_\lambda^{-1-w}\) jede Primzahl \(p\) nicht ein Mal, sondern so viele Male auf, als es der Substitution \(F\) entsprechende in \(p\) aufgehende Primideale giebt, so ist
\[\sum \frac{v_\lambda}{f} p_\lambda^{-1-w} = \frac{1}{f} \log \left(\frac{1}{w}\right) + \mathfrak{P}(w).\]

VI. \emph{Jeder Substitution der Gruppe \(\mathfrak{H}\) entsprechen unzählig viele Primideale. Ihre Dichtigkeit ist dem reciproken Werthe der Ordnung der Substitution gleich.}

\selectlanguage{german}\frenchspacing
\UnitStart{F91}{1}{1896d. Gruppencharaktere}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1896, pp.~985–1021}
\NFolio{F91}{985}\ChapTitle{Über Gruppencharaktere.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
\Center{(Vorgetragen am 16. Juli [s. oben S. 837].)}
\ShortRule
Bei dem Beweise des Satzes, dass jede lineare Function einer Variabeln unendlich viele Primzahlen darstellt, wenn ihre Coefficienten theilerfremde ganze Zahlen sind, benutzte \textsc{Dirichlet} zum ersten Male gewisse Systeme von Einheitswurzeln, die auch in der nahe verwandten Frage nach der Anzahl der Idealclassen in einem Kreiskörper auftreten (vergl. die Bemerkung von \textsc{Dedekind} in \textsc{Dirichlet's} Vorlesungen über Zahlentheorie, 4. Aufl. S. 625), sowie bei der Verallgemeinerung jenes Satzes auf quadratische Formen und in den Untersuchungen über deren Eintheilung in Geschlechter. Die charakteristische Eigenschaft dieser Ausdrücke besteht nach \textsc{Dedekind} darin, dass sie von einer variabeln positiven ganzen Zahl \(n\) abhängige Grössen \(\chi(n)\) sind, die nur eine endliche Anzahl von Werthen haben und der Bedingung
\[\chi(m)\chi(n) = \chi(mn)\]
genügen. Wie er in rein abstracter Form ausführt, lassen sich den Elementen \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) jeder endlichen Gruppe \(\mathfrak{H}\) vertauschbarer Elemente (\textsc{Abel}'schen Gruppe) solche Einheitswurzeln \(\chi(A),\penalty300  \chi(B),\penalty300  \chi(C),\penalty300  \cdots\) zuordnen, welche die Gleichungen
\[\chi(A)\chi(B) = \chi(AB)\]
befriedigen, und die er nach dem Vorgange von \textsc{Gauss} die \emph{Charaktere der Gruppe} nannte.

Unter einem \emph{Charakter} einer quadratischen Form versteht \textsc{Gauss}, \emph{Disqu. arithm.} Art. 230 eine Relation der durch die Form darstellbaren Zahlen zu den in ihrer Determinante aufgehenden ungeraden Primzahlen \(p\) (oder 4 oder 8). Er drückt jene Beziehung durch die Zeichen \(Rp\) und \(Np\) aus. Diese Symbole ersetzt \textsc{Dirichlet}, \emph{Recherches sur diverses applications de l'analyse infinitésimale à la théorie des nombres,} \Go{de-F91-s3}{§ 3} (\textsc{Crelle's} Journal Bd. 19) durch das \textsc{Legendre}'sche (und \textsc{Jacobi}'sche) Zeichen \(\left(\frac{m}{p}\right)\), welches (nächst der Resolvente von \textsc{Lagrange}) wohl das älteste Beispiel der Anwendung von Charakteren commutativer Gruppen \NFolio{F91}{986}darbietet. Der Vorzug dieser Umwandlung besteht darin, dass die Geschlechtscharaktere von \textsc{Gauss} nur Beziehungen, die von \textsc{Dirichlet} aber Zahlen sind, mit denen man rechnen kann. So wird durch die Multiplication dieser charakteristischen Zahlen die der Composition der Geschlechter entsprechende Composition der Charaktere (Art. 246 bis 248) ersetzt\Fn{Die in diesem Absatze enthaltenen Bemerkungen entnehme ich einem Briefe \textsc{Dedekind's} vom 8. Juli 1896.}.

Die Anzahl \(h\) der Charaktere einer \textsc{Abel}'schen Gruppe \(\mathfrak{H}\) ist der Ordnung der Gruppe gleich. Man kann die \(h\) Charaktere erhalten, indem man die Elemente von \(\mathfrak{H}\) durch eine Basis unabhängiger Elemente darstellt, und den Basiselementen beliebige Einheitswurzeln zuordnet, deren Grad ihrer Ordnung gleich ist. Sie lassen sich (in mehrfacher Art) den Elementen der Gruppe zuordnen und können demnach mit \(\chi_B(A)\) bezeichnet werden. Da das Product zweier Charaktere wieder ein Charakter ist, so bilden sie eine Gruppe, und diese ist mit \(\mathfrak{H}\) isomorph. Ihre Beziehungen zu den Untergruppen von \(\mathfrak{H}\) sind am ausführlichsten von \textsc{Weber} erörtert (\emph{Theorie der \textsc{Abel}'schen Zahlkörper}, I. \Go{de-F91-s3}{§ 3}, IV. \Go{de-F91-s2}{§ 2} und \Go{de-F91-s3}{3}, Acta Math. Bd. 8 und 9).

Im April dieses Jahres theilte mir \textsc{Dedekind} eine Aufgabe mit, auf die er im Jahre 1880 gekommen war, und die, weil sie sowohl der Gruppentheorie wie der Determinantentheorie angehöre, mich seiner Meinung nach wohl interessiren dürfte, während ihn selbst ein näheres Eingehen darauf zu weit von seinen arithmetischen Untersuchungen abziehen würde. Ihre Lösung, die ich nächstens mittheilen zu können hoffe, brachte mich auf eine Verallgemeinerung des Begriffs der Charaktere auf beliebige endliche Gruppen. Diesen Begriff will ich hier entwickeln in der Meinung, dass durch seine Einführung die Gruppentheorie eine wesentliche Förderung und Bereicherung erfahren dürfte. Ein besonderes Interesse gewinnt die Theorie der Charaktere noch durch ihre merkwürdigen Beziehungen zu der Theorie der aus mehreren Haupteinheiten gebildeten complexen Grössen.

\Head{\SecMark{F91-s1}{§ 1}§ 1.}
Zwei Elemente \(A\) und \(B\) einer endlichen Gruppe \(\mathfrak{H}\) heissen \emph{conjugirt} (in Bezug auf \(\mathfrak{H}\)), wenn es in \(\mathfrak{H}\) ein Element \(T\) giebt, das der Bedingung \(T^{-1}AT = B\) genügt. Sind zwei Elemente einem dritten conjugirt, so sind sie es auch unter einander. Daher kann man die \(h\) Elemente von \(\mathfrak{H}\) in \emph{Classen conjugirter Elemente} eintheilen, eine Eintheilung, von der ich mehrfach, besonders in meinem neuen Beweise \NFolio{F91}{987}des \textsc{Sylow}'schen Satzes, \textsc{Crelle's} Journal Bd. 100 vortheilhaft Gebrauch gemacht habe. Das Hauptelement \(E\) bildet für sich eine Classe, die \emph{Hauptclasse.} Sie werde mit \((0)\), die übrigen mit \((1),\penalty300  (2),\penalty300  \cdots (k-1)\) bezeichnet, wenn \(k\) die Anzahl der Classen ist. Ist \(A\) irgend ein Element der \(\alpha\)\textsuperscript{ten} Classe, so bilden die mit \(A\) vertauschbaren Elemente von \(\mathfrak{H}\) eine in \(\mathfrak{H}\) enthaltene Gruppe. Ist \(\frac{h}{h_\alpha}\) ihre Ordnung, so ist \(h_\alpha\) die Anzahl der verschiedenen Elemente der \(\alpha\)\textsuperscript{ten} Classe, also \(h_0 = 1\). Da jedes Element von \(\mathfrak{H}\) einer und nur einer dieser \(k\) Classen angehört, so ist\FA{q-F91-1-1}
\[\sum h_\alpha = h. \tag{1.}\]

Die Classenanzahl \(k\) kann man auch so erhalten: Durchläuft jedes der beiden veränderlichen Elemente \(R\) und \(S\) unabhängig von dem anderen die \(h\) Elemente von \(\mathfrak{H}\), so zähle man ab, wie oft \(SR = RS\) ist. Setzt man für \(R\) ein bestimmtes Element der \(\alpha\)\textsuperscript{ten} Classe, so giebt es \(\frac{h}{h_\alpha}\) mit \(R\) vertauschbare Elemente \(S\). Setzt man also für \(R\) der Reihe nach jedes der \(h_\alpha\) Elemente der \(\alpha\)\textsuperscript{ten} Classe, so erhält man \(\frac{h}{h_\alpha} h_\alpha\) Lösungen für jene Gleichung. Da diese Zahl für jede der \(k\) Classen dieselbe ist, so ist \(hk\) die Anzahl der Lösungen der Gleichung \(SR = RS\).

Durchläuft \(A\) die \(h_\alpha\) Elemente der \(\alpha\)\textsuperscript{ten} Classe, so durchläuft auch \(A^{-1}\) die sämmtlichen Elemente einer Classe. Sie möge die \emph{inverse Classe} von \((\alpha)\) heissen und mit \((\alpha')\) bezeichnet werden. Inverse Classen enthalten gleich viele Elemente,
\[h_{\alpha'} = h_\alpha. \tag{2.}\]
Ist, wie z. B. bei der Hauptclasse, \((\alpha') = (\alpha)\), so wird die \(\alpha\)\textsuperscript{te} Classe eine \emph{zweiseitige} genannt.

Seien \((\alpha),\penalty300  (\beta),\penalty300  (\gamma)\) irgend drei verschiedene oder gleiche Classen. Durchläuft \(A\) die \(h_\alpha\) verschiedenen Elemente der \(\alpha\)\textsuperscript{ten} Classe, \(B\) die \(h_\beta\) Elemente der \(\beta\)\textsuperscript{ten} und \(C\) die \(h_\gamma\) Elemente der \(\gamma\)\textsuperscript{ten}, so soll die Zahl \(h_{\alpha\beta\gamma}\) (die auch Null sein kann) angeben, wie viele der \(h_\alpha h_\beta h_\gamma\) Elemente \(ABC\) gleich dem Hauptelemente sind, also der Gleichung\FA{q-F91-1-3}
\[ABC = E \tag{3.}\]
genügen. Da dann \(AB = C^{-1}\) ist, so giebt \(h_{\alpha\beta\gamma}\) auch an, wie viele der \(h_\alpha h_\beta\) Elemente \(AB\) der Classe \((\gamma')\) angehören. Die Gleichung \Go{de-q-F91-1-3}{(3.)} ist identisch mit \(BCA = E\) und \(CAB = E\). Daher sind auch \(h_{\alpha\beta\gamma}\) der \(h_\beta h_\gamma\) Producte \(BC\) in \((\alpha')\) und \(h_{\alpha\beta\gamma}\) der \(h_\gamma h_\alpha\) Producte \(CA\) in \((\beta')\) enthalten. Mithin ist \(h_{\alpha\beta\gamma}\) nicht grösser als die kleinste der drei Zahlen \(h_\beta h_\gamma\), \(h_\gamma h_\alpha\) und \(h_\alpha h_\beta\).

\NFolio{F91}{988}Nun sind aber die beiden Elemente \(AB\) und
\[BA = A^{-1}(AB)A = B(AB)B^{-1} \tag{4.}\]
conjugirt. Sie gehören daher der Gruppe\Sic{f425} \((\gamma')\) entweder beide an, oder beide nicht. Mithin ist \(h_{\beta\alpha\gamma} = h_{\alpha\beta\gamma}\). In Verbindung mit den obigen Bemerkungen folgt daraus, dass die Zahl \(h_{\alpha\beta\gamma}\) bei jeder Vertauschung der drei Indices ungeändert bleibt. Da aus der Gleichung \Go{de-q-F91-1-3}{(3.)} auch \(C^{-1}B^{-1}A^{-1} = E\) folgt, so ist\FA{q-F91-1-5}
\[h_{\alpha'\beta'\gamma'} = h_{\alpha\beta\gamma}. \tag{5.}\]

Setzt man in der Gleichung \Go{de-q-F91-1-3}{(3.)} für \(A\) ein bestimmtes Element der \(\alpha\)\textsuperscript{ten} Classe, während \(B\) und \(C\) ebenso veränderlich bleiben wie oben, so möge sie \(m\) Lösungen haben. Ist \(A' = T^{-1}AT\) irgend ein anderes bebestimmtes\Sic{f426} Element der \(\alpha\)\textsuperscript{ten} Classe, und setzt man \(B' = T^{-1}BT\) und \(C' = T^{-1}CT\), so ist auch \(A'B'C' = E\). Nun durchläuft \(B'\) gleichzeitig mit \(B\) die \(h_\beta\) Elemente der \(\beta\)\textsuperscript{ten} Classe, und \(C'\) gleichzeitig mit \(C\) die \(h_\gamma\) Elemente der \(\gamma\)\textsuperscript{ten} Classe. Daher hat auch diese Gleichung \(m\) Lösungen. Setzt man also in \Go{de-q-F91-1-3}{(3.)} für \(A\) der Reihe nach die \(h_\alpha\) Elemente der \(\alpha\)\textsuperscript{ten} Classe, so hat sie im Ganzen \(h_\alpha m = h_{\alpha\beta\gamma}\) Lösungen. Ebenso hat jene Gleichung \(\frac{h_{\alpha\beta\gamma}}{h_\beta}\) Lösungen, wenn \(B\) ein bestimmtes Element der \(\beta\)\textsuperscript{ten} Classe ist, während \(A\) und \(C\) veränderliche Elemente der \(\alpha\)\textsuperscript{ten} und der \(\gamma\)\textsuperscript{ten} Classe sind. Mithin ist \(h_{\alpha\beta\gamma}\) durch jede der drei Zahlen \(h_\alpha,\penalty300  h_\beta,\penalty300  h_\gamma\) theilbar, also auch durch ihr kleinstes gemeinschaftliches Vielfaches.

Setzt man für \(A\) der Reihe nach die \(h_\alpha\) Elemente der \(\alpha\)\textsuperscript{ten} Classe und für \(B\) die \(h_\beta\) Elemente der \(\beta\)\textsuperscript{ten} Classe, so erhält man \(h_\alpha h_\beta\) Elemente \(AB\), die nicht verschieden zu sein brauchen. Jedes derselben gehört entweder der Classe \((0)\) oder der Classe \((1)\) \(\ldots\) oder der Classe \((k-1)\) an. Daher ist\FA{q-F91-1-6}
\[\sum\limits_{\gamma} h_{\alpha\beta\gamma} = h_\alpha h_\beta. \tag{6.}\]

Die für drei Classen angestellte Betrachtung lässt sich in derselben Art für beliebig viele Classen durchführen. Seien etwa \((\alpha),\penalty300  (\beta),\penalty300  (\gamma),\penalty300  (\delta)\) vier verschiedene oder gleiche Classen, und sei \(h_{\alpha\beta\gamma\delta}\) die Anzahl der Lösungen der Gleichung\FA{q-F91-1-7}
\[ABCD = E, \tag{7.}\]
falls \(A\) (bez. \(B,\penalty300  C,\penalty300  D\)) die \(h_\alpha\) (bez. \(h_\beta,\penalty300  h_\gamma,\penalty300  h_\delta\)) Elemente der Classe \((\alpha)\) (bez. \((\beta),\penalty300  (\gamma),\penalty300  (\delta)\)) durchläuft. Dann ist auch \(BCDA = CDAB = DABC = E\), so dass \(h_{\alpha\beta\gamma\delta}\) bei cyklischer Vertauschung der Indices ungeändert bleibt. Ferner ist \(BCD = A^{-1}\), \(CDA = B^{-1}\), u. s. w. Mithin giebt \(h_{\alpha\beta\gamma\delta}\) an, wie viele der \(h_\beta h_\gamma h_\delta\) Elemente \(BCD\) der Classe \((\alpha')\) angehören, oder wie viele der \(h_\gamma h_\delta h_\alpha\) Elemente \(CDA\) der Classe \((\beta')\) angehören. Folglich ist \(h_{\alpha\beta\gamma\delta}\) nicht grösser als die kleinste der vier Zahlen \(h_\beta h_\gamma h_\delta\), \(h_\gamma h_\delta h_\alpha\), \NFolio{F91}{989}\(h_\delta h_\alpha h_\beta\), \(h_\alpha h_\beta h_\gamma\). Ist \(B\) ein festes Element der \(\beta\)\textsuperscript{ten} Classe, während \(A,\penalty300  C,\penalty300  D\) die \(\alpha\)\textsuperscript{te}, \(\gamma\)\textsuperscript{te}, \(\delta\)\textsuperscript{te} Classe durchlaufen, so hat die Gleichung \Go{de-q-F91-1-7}{(7.)} nur \(\frac{h_{\alpha\beta\gamma\delta}}{h_\beta}\) Lösungen. Demnach ist \(h_{\alpha\beta\gamma\delta}\) durch jede der vier Zahlen \(h_\alpha,\penalty300  h_\beta,\penalty300  h_\gamma,\penalty300  h_\delta\) theilbar. Endlich ist
\[\sum\limits_{\delta} h_{\alpha\beta\gamma\delta} = h_\alpha h_\beta h_\gamma. \tag{8.}\]

Ist \(A,\penalty300  B,\penalty300  C,\penalty300  D\) eine Lösung der Gleichung \Go{de-q-F91-1-7}{(7.)}, und setzt man
\[B^{-1}AB = A', \qquad BA'B^{-1} = A,\]
so ist \(BA'CD = E\). Da \(A'\) ebenso wie \(A\) der \(\alpha\)\textsuperscript{ten} Classe angehört, so kann man auf diese Weise die Lösungen dieser Gleichung und der Gleichung \Go{de-q-F91-1-7}{(7.)} einander paarweise eindeutig zuordnen. Mithin ist \(h_{\beta\alpha\gamma\delta} = h_{\alpha\beta\gamma\delta}\). Auf diese Weise erkennt man, dass \(h_{\alpha\beta\gamma\delta}\) bei jeder Vertauschung der vier Indices ungeändert bleibt. Daher ist auch
\[h_{\alpha'\beta'\gamma'\delta'} = h_{\alpha\beta\gamma\delta}. \tag{9.}\]

Dieselbe Bedeutung und die analogen Eigenschaften hat für \(n\) Classen \((\alpha),\penalty300  (\beta),\penalty300  (\gamma),\penalty300  \cdots (\nu)\) die Zahl \(h_{\alpha\beta\gamma\cdots\nu}\). Für den Fall \(n = 1\) soll dies Zeichen nicht benutzt werden, wohl aber noch für \(n = 2\). Es ist also \(h_{\alpha\beta}\) die Anzahl der Lösungen der Gleichung \(AB = E\) oder \(B = A^{-1}\). Sind demnach \((\alpha)\) und \((\beta)\) nicht inverse Classen, so ist \(h_{\alpha\beta} = 0\). Ist aber \((\beta) = (\alpha')\), so ist\FA{q-F91-1-10}
\[h_{\alpha\alpha'} = h_\alpha = h_{\alpha'}. \tag{10.}\]
Ist \(\nu = 0\), so ist \(h_{\alpha\beta\gamma\cdots\mu 0}\) die Anzahl der Lösungen der Gleichung \(ABC \cdots ME = E\). Daher ist
\[h_{\alpha\beta\gamma\cdots\mu 0} = h_{\alpha\beta\gamma\cdots\mu}. \tag{11.}\]
Speciell ist\FA{q-F91-1-12}
\[h_{\alpha\beta 0} = h_{\alpha\beta}, \tag{12.}\]
also Null, ausser wenn \((\beta) = (\alpha')\) ist, dann aber gleich \(h_\alpha\).

\Head{\SecMark{F91-s2}{§ 2}§ 2.}
Die wichtigste Eigenschaft der Zahlen \(h_{\alpha\beta\gamma}\) erhält man, indem man die Gleichung \(ABCD = E\) in die beiden Gleichungen
\[AB = L^{-1}, \qquad CD = L\]
zerlegt. Setzt man für \(L\) ein bestimmtes Element der \(\lambda\)\textsuperscript{ten} Classe, so hat die erste Gleichung \(\frac{h_{\alpha\beta\lambda}}{h_\lambda}\), die zweite \(\frac{h_{\lambda'\gamma\delta}}{h_\lambda}\) Lösungen. So ergeben sich \(\frac{h_{\alpha\beta\lambda} h_{\lambda'\gamma\delta}}{h_\lambda^2} = m_\lambda\) Lösungen der Gleichung \Go{de-q-F91-1-7}{(7.)} \Go{de-F91-s1}{§ 1}. Setzt man für \(L\) der Reihe nach jedes der \(h_\lambda\) Elemente der \(\lambda\)\textsuperscript{ten} Classe, so erhält man \NFolio{F91}{990}\(h_\lambda m_\lambda\) Lösungen, und setzt man endlich für \((\lambda)\) jede der \(k\) Classen, so erkennt man, dass sie im Ganzen\FA{q-F91-2-1}
\[h_{\alpha\beta\gamma\delta} = \sum\limits_{\lambda} \frac{1}{h_\lambda} h_{\alpha\beta\lambda} h_{\lambda'\gamma\delta} \tag{1.}\]
Lösungen hat. In derselben Weise ergiebt sich
\[h_{\alpha\beta\cdots\xi\eta\cdots\sigma\tau} = \sum\limits_{\lambda} \frac{1}{h_\lambda} h_{\alpha\beta\cdots\xi\lambda} h_{\lambda'\eta\cdots\sigma\tau}. \tag{2.}\]
Berücksichtigt man noch die Gleichungen \Go{de-q-F91-1-10}{(10.)} und \Go{de-q-F91-1-12}{(12.)}, \Go{de-F91-s1}{§ 1}, so kann man daher die Zahlen \(h_{\alpha\beta\gamma\cdots\nu}\) alle aus den Zahlen \(h_{\alpha\beta\gamma}\) zusammensetzen.

Die Summe auf der rechten Seite der Gleichung \Go{de-q-F91-2-1}{(1.)} bleibt folglich ungeändert, nicht nur wenn man \(\alpha\) mit \(\beta\) vertauscht oder \(\gamma\) mit \(\delta\), sondern auch wenn man \(\beta\) mit \(\delta\) vertauscht oder irgend eine Permutation unter den vier Zahlen \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta\) ausführt. Dieselben Schlüsse benutzt \textsc{Gauss}, \emph{Theoria residuorum biquadraticorum,} Comm. prima, § 17 (Ges. Werke Bd. II, S. 81). Setzt man also für einen Augenblick
\[\frac{1}{h_\alpha} h_{\alpha'\beta\gamma} = a_{\alpha\beta\gamma},\]
so ist
\[a_{\alpha\beta\gamma} = a_{\alpha\gamma\beta}, \qquad \sum\limits_{\lambda} a_{\alpha\lambda\gamma} a_{\lambda\beta\delta} = \sum\limits_{\lambda} a_{\alpha\lambda\delta} a_{\lambda\beta\gamma}. \tag{3.}\]
Daher kann man auf diese Grössen die Sätze anwenden, die \textsc{Weierstrass} und \textsc{Dedekind} in ihren Arbeiten \emph{Zur Theorie der aus \(n\) Haupteinheiten gebildeten complexen Grössen,} Göttinger Nachrichten 1884 und 1885 entwickelt haben, und die ich, da sie die Grundlage dieser Untersuchung bilden, in meiner Arbeit \emph{\Go{de-F49}{Über vertauschbare Matrizen}} (S. 601 dieses Bandes) von Neuem hergeleitet und verallgemeinert habe: Ist die aus den \(k^2\) Grössen
\[p_{\alpha\beta} = \sum\limits_{\varkappa, \lambda} a_{\varkappa\lambda\alpha} a_{\lambda\varkappa\beta} = \sum\limits_{\varkappa, \lambda} a_{\varkappa\varkappa\lambda} a_{\lambda\alpha\beta}\]
gebildete Determinante \(k\)\textsuperscript{ten} Grades von Null verschieden, so haben die Gleichungen
\[r_\beta r_\gamma = \sum\limits_{\alpha} a_{\alpha\beta\gamma} r_\alpha\]
genau \(k\) verschiedene Lösungen \(r_\alpha = r_\alpha^{(\varkappa)}\), und die aus diesen Lösungen gebildete Determinante \(k\)\textsuperscript{ten} Grades ist von Null verschieden. Sind \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\) Variable, und setzt man \(a_{\alpha\beta} = \sum\limits_{\gamma} a_{\alpha\beta\gamma} x_\gamma\), so ist die Determinante \(k\)\textsuperscript{ten} Grades
\[|a_{\alpha\beta} - r e_{\alpha\beta}| = \prod\limits_{\varkappa} (r_0^{(\varkappa)} x_0 + \cdots + r_{k-1}^{(\varkappa)} x_{k-1} - r).\]
Ist \((s_\alpha^{(\varkappa)})\) das complementäre System zu \((r_\alpha^{(\varkappa)})\), so sind die Verhältnisse der \(k\) Grössen
\[s_0 = s_0^{(\varkappa)}, \qquad s_1 = s_1^{(\varkappa)}, \cdots \qquad s_{k-1} = s_{k-1}^{(\varkappa)}\] \NFolio{F91}{991}vollständig bestimmt durch die linearen Gleichungen
\[s_\alpha r = \sum\limits_{\beta} a_{\alpha\beta} s_\beta,\]
falls man darin \(r = r_0^{(\varkappa)} x_0 + \cdots + r_{k-1}^{(\varkappa)} x_{k-1}\) setzt (S. 613 und 614).

Im vorliegenden Falle ist
\[p_{\alpha\beta} = \sum\limits_{\varkappa, \lambda} \frac{h_{\varkappa'\lambda\alpha} h_{\lambda'\varkappa\beta}}{h_\varkappa h_\lambda}.\]
Da \((\varkappa')\) zugleich mit \((\varkappa)\) alle \(k\) Classen durchläuft, so kann man in dieser Summe auch \((\varkappa)\) durch \((\varkappa')\) ersetzen, und erhält dann nach \Go{de-q-F91-1-5}{(5.)}, \Go{de-F91-s1}{§ 1}\FA{q-F91-2-4}
\[p_{\alpha\beta'} = \sum\limits_{\varkappa, \lambda} \frac{h_{\varkappa\lambda\alpha} h_{\varkappa\lambda\beta}}{h_\varkappa h_\lambda}, \tag{4.}\]
also
\[p_{\alpha\beta'} = p_{\beta\alpha'} = p_{\alpha'\beta} = p_{\beta'\alpha}. \tag{5.}\]
Die Determinante \(k\)\textsuperscript{ten} Grades \(|p_{\alpha\beta'}|\) wird aus \(|p_{\alpha\beta}|\) durch eine Vertauschung unter den Spalten erhalten, unterscheidet sich also von ihr nur etwa im Vorzeichen. Betrachtet man nun die \(k\) Grössen
\[\frac{h_{\varkappa\lambda 0}}{\sqrt{h_\varkappa h_\lambda}}, \qquad \frac{h_{\varkappa\lambda 1}}{\sqrt{h_\varkappa h_\lambda}}, \cdots \qquad \frac{h_{\varkappa\lambda, k-1}}{\sqrt{h_\varkappa h_\lambda}}.\]
Setzt man für \(\varkappa\) und für \(\lambda\) die Werthe \(0,\penalty300  1,\penalty300  \cdots k-1\), so erhält man ein System von \(k^3\) Grössen, die in \(k^2\) Zeilen und \(k\) Spalten geordnet sind. Aus diesem System kann man, indem man irgend \(k\) Zeilen auswählt, eine Determinante \(k\)\textsuperscript{ten} Grades bilden, also auf \(\binom{k^2}{k}\) Arten. Die Summe der Quadrate aller dieser Determinanten ist auf Grund des allgemeinen Multiplicationstheorems der Determinantentheorie nach Gleichung \Go{de-q-F91-2-4}{(4.)} gleich \(|p_{\alpha\beta'}|\). Setzt man \(\varkappa = 0\) und \(\lambda' = 0,\penalty300  1,\penalty300  \cdots k-1\), so erhält man ein bestimmtes System von \(k\) Zeilen. In der aus ihren Elementen gebildeten Determinante sind die Elemente der Diagonale \(\frac{h_{0\lambda'\lambda}}{\sqrt{h_\lambda}} = \sqrt{h_\lambda}\) von Null verschieden, die übrigen Elemente Null. Folglich ist die Determinante \(k\)\textsuperscript{ten} Grades \(|p_{\alpha\beta}|\) von Null verschieden.

Sei \(f\) ein vorläufig unbestimmt gelassener Proportionalitätsfactor und
\[r_\alpha = \frac{h_\alpha \chi_\alpha}{f}.\]
Dann haben die Gleichungen\FA{q-F91-2-6}
\[h_\beta h_\gamma \chi_\beta \chi_\gamma = f \sum\limits_{\alpha} h_{\alpha'\beta\gamma} \chi_\alpha \tag{6.}\]
\(k\) verschiedene Systeme von Lösungen
\[\chi_\alpha = \chi_\alpha^{(\varkappa)}, \qquad f = f^{(\varkappa)} \qquad (\varkappa = 0, 1, \cdots k-1), \tag{7.}\] \NFolio{F91}{992}und die Determinante \(k\)\textsuperscript{ten} Grades\FA{q-F91-2-8}
\[|\chi_\alpha^{(\varkappa)}| \tag{8.}\]
ist von Null verschieden. Ich werde später über die Wahl des Factors \(f\), d. h. der \(k\) Factoren \(f^{(\varkappa)}\), eine bestimmte Verfügung treffen und dann die Grössen \(\chi_\alpha^{(\varkappa)}\) die \(k\) \emph{Charaktere der Gruppe} \(\mathfrak{H}\) nennen. \emph{Ein Charakter} \(\chi\) ist ein System von \(k\) Zahlen \(\chi_0,\penalty300  \chi_1,\penalty300  \cdots \chi_{k-1}\), die den \(k\) Classen \((0),\penalty300  (1),\penalty300  \cdots (k-1)\) entsprechen. Der \(\varkappa\)\textsuperscript{te} Charakter \(\chi^{(\varkappa)}\) ist das System der \(k\) Zahlen
\[\chi_0 = \chi_0^{(\varkappa)}, \quad \chi_1 = \chi_1^{(\varkappa)}, \cdots \quad \chi_{k-1} = \chi_{k-1}^{(\varkappa)} \qquad (\varkappa = 0, 1, \cdots k-1).\]
Die Bedeutung der Gleichungen \Go{de-q-F91-2-6}{(6.)} ergiebt sich aus folgender Betrachtung: Sind \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\) und \(y_0,\penalty300  y_1,\penalty300  \cdots y_{k-1}\) \(2k\) unabhängige Variabele, und sind
\[h_\gamma z_{\gamma'} = \sum\limits_{\alpha, \beta} h_{\alpha\beta\gamma} x_\alpha y_\beta \tag{9.}\]
\(k\) bilineare Functionen derselben, so ist
\[f \sum\limits_{\gamma} h_\gamma \chi_\gamma z_\gamma = f \sum\limits_{\alpha, \beta, \gamma} h_{\alpha\beta\gamma'} \chi_\gamma x_\alpha y_\beta = \sum\limits_{\alpha, \beta} h_\alpha \chi_\alpha x_\alpha h_\beta \chi_\beta y_\beta,\]
also
\[f \left(\sum\limits_{\gamma} h_\gamma \chi_\gamma z_\gamma\right) = \left(\sum\limits_{\alpha} h_\alpha \chi_\alpha x_\alpha\right) \left(\sum\limits_{\beta} h_\beta \chi_\beta y_\beta\right). \tag{10.}\]
Ich definire nun eine dem Charakter \(\chi^{(\varkappa)}\) entsprechende lineare Function \(\xi^{(\varkappa)}\) von \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\) durch die Gleichung\FA{q-F91-2-11}
\[\sum\limits_{\alpha} h_\alpha \chi_\alpha^{(\varkappa)} x_\alpha = f^{(\varkappa)} \xi^{(\varkappa)} \qquad (\varkappa = 0, 1, \cdots k-1). \tag{11.}\]
Dann ist die Determinante \(k\)\textsuperscript{ten} Grades\FA{q-F91-2-12}
\[|\sum\limits_{\gamma} h_{\alpha\beta'\gamma} x_\gamma - h_{\alpha\beta'} r| = \prod\limits_{\varkappa} h_\varkappa (\xi^{(\varkappa)} - r). \tag{12.}\]
Setzt man \(x_1 = \cdots = x_{k-1} = 0\) und \(x_0 = 1\), so ist daher
\[(1 - r)^k = \prod\limits_{\varkappa} \left(\frac{\chi_0^{(\varkappa)}}{f^{(\varkappa)}} - r\right)\]
und mithin\FA{q-F91-2-13}
\[\chi_0^{(\varkappa)} = f^{(\varkappa)}, \qquad \chi_0 = f, \tag{13.}\]
da ich bei Gleichungen, die für jeden Werth des oberen Index \(\varkappa\) gelten, diesen auch weglassen werde. (Vergl. die Erörterungen von \textsc{Dedekind} über mehrwerthige Systeme von Grössen, a. a. O. S. 144.) Demnach ist die Gleichung \Go{de-q-F91-2-12}{(12.)} um nichts allgemeiner als die Gleichung\FA{q-F91-2-14}
\[|\sum\limits_{\gamma} h_{\alpha\beta'\gamma} x_\gamma| = \prod\limits_{\varkappa} h_\varkappa \xi^{(\varkappa)}, \tag{14.}\]
weil sie aus dieser hervorgeht, indem man \(x_0\) durch \(x_0 - r\) ersetzt. Schreibt man jene in der Form
\[\left|\sum\limits_{\gamma} \frac{h_{\alpha\beta'\gamma}}{h_\alpha} x_\gamma - \frac{h_{\alpha\beta'}}{h_\alpha} r\right| = \prod\limits_{\varkappa} (\xi^{(\varkappa)} - r),\] \NFolio{F91}{993}so ist \(\frac{h_{\alpha\beta'}}{h_\alpha}\) in den Elementen der Diagonale \(1\), in den übrigen \(0\). Ferner sind die Grössen \(\frac{h_{\alpha\beta'\gamma}}{h_\alpha}\) ganze Zahlen. Setzt man also alle Variabeln \(x_\gamma = 0\) ausser einer, so zeigt sie, dass die Grössen
\[\frac{h_\alpha \chi_\alpha}{f} \tag{15.}\]
ganze algebraische Zahlen sind.

\Head{\SecMark{F91-s3}{§ 3}§ 3.}
Die Elemente jeder Zeile des zu \((r_\alpha^{(\varkappa)})\) complementären Systems \((s_\alpha^{(\varkappa)})\) sind bis auf einen gemeinsamen Factor durch die Gleichungen
\[\sum\limits_{\beta} \frac{h_{\alpha'\beta\gamma}}{h_\alpha} s_\beta = \frac{h_\gamma \chi_\gamma}{f} s_\alpha\]
bestimmt. Infolge der Symmetrieeigenschaften der Grössen \(h_{\alpha\beta\gamma}\) werden dieselben nach \Go{de-q-F91-2-6}{(6.)}, \Go{de-F91-s2}{§ 2} durch die Werthe \(s_\beta = \chi_{\beta'}\) befriedigt. Daher ist \(s_\beta = \frac{e}{h} \chi_{\beta'}\), wo \(e\) ein neuer Proportionalitätsfactor ist. Demnach sind die beiden Systeme
\[\left(\frac{h_\alpha \chi_\alpha^{(\varkappa)}}{f^{(\varkappa)}}\right), \qquad \left(\frac{e^{(\varkappa)} \chi_{\alpha'}^{(\varkappa)}}{h}\right) \tag{1.}\]
complementäre. Es bestehen also die Gleichungen\FA{q-F91-3-2}
\[\sum\limits_{\alpha} h_\alpha \chi_\alpha^{(\varkappa)} \chi_{\alpha'}^{(\lambda)} = 0, \tag{2.}\]
falls \(\varkappa\) und \(\lambda\) verschieden sind, aber\FA{q-F91-3-3}
\[\sum\limits_{\alpha} h_\alpha \chi_\alpha^{(\varkappa)} \chi_{\alpha'}^{(\varkappa)} = \frac{h f^{(\varkappa)}}{e^{(\varkappa)}}. \tag{3.}\]

Ferner ist\FA{q-F91-3-4}
\[\sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{f^{(\varkappa)}} \chi_\alpha^{(\varkappa)} \chi_\beta^{(\varkappa)} = \frac{h h_{\alpha\beta}}{h_\alpha h_\beta}, \tag{4.}\]
also nach \Go{de-q-F91-2-13}{(13.)}, \Go{de-F91-s2}{§ 2} für \(\beta = 0\)\FA{q-F91-3-5}
\[\sum\limits_{\varkappa} e^{(\varkappa)} \chi_\alpha^{(\varkappa)} = 0, \tag{5.}\]
falls \(\alpha\) von \(0\) verschieden ist, dagegen für \(\alpha = 0\)\FA{q-F91-3-6}
\[\sum\limits_{\varkappa} e^{(\varkappa)} f^{(\varkappa)} = h. \tag{6.}\]
Die Gleichung \Go{de-q-F91-3-3}{(3.)} schreibe ich auch in der einfacheren Form\FA{q-F91-3-7}
\[\sum\limits_{\alpha} h_\alpha \chi_\alpha \chi_{\alpha'} = \frac{hf}{e} \tag{7.}\]
und die Gleichung \Go{de-q-F91-3-2}{(2.)} in der Form\FA{q-F91-3-8}
\[\sum\limits_{\alpha} h_\alpha \chi_\alpha \psi_{\alpha'} = 0, \tag{8.}\]
wo \(\psi_\alpha\) einen von \(\chi_\alpha\) verschiedenen Charakter bedeutet.

\NFolio{F91}{994}Nach Gleichung \Go{de-q-F91-1-5}{(5.)}, \Go{de-F91-s1}{§ 1} und \Go{de-q-F91-2-6}{(6.)}, \Go{de-F91-s2}{§ 2} ist
\[h_\alpha h_\gamma \chi_\alpha \chi_{\gamma'} = f \sum\limits_{\beta} h_{\alpha\beta'\gamma'} \chi_\beta = f \sum\limits_{\beta} h_{\alpha'\beta\gamma} \chi_\beta.\]
Multiplicirt man mit \(\chi_\gamma\) und summirt nach \(\gamma\), so ergiebt sich nach \Go{de-q-F91-3-7}{(7.)} die Formel\FA{q-F91-3-9}
\[\frac{h}{e} h_\alpha \chi_\alpha = \sum\limits_{\beta, \gamma} h_{\alpha'\beta\gamma} \chi_\beta \chi_\gamma, \tag{9.}\]
die für \(\alpha = 0\) mit \Go{de-q-F91-3-7}{(7.)} übereinstimmt. In derselben Weise findet man die Formel\FA{q-F91-3-10}
\[\sum\limits_{\beta, \gamma} h_{\alpha\beta\gamma} \chi_\beta \psi_\gamma = 0, \tag{10.}\]
die für \(\alpha = 0\) in \Go{de-q-F91-3-8}{(8.)} übergeht.

Eliminirt man aus den Gleichungen \Go{de-q-F91-2-6}{(6.)}, \Go{de-F91-s2}{§ 2} und \Go{de-q-F91-3-9}{(9.)} die Producte \(\chi_\beta \chi_\gamma\), so erhält man die linearen Gleichungen\FA{q-F91-3-11}
\[\frac{h}{ef} h_\alpha \chi_\alpha = \sum\limits_{\beta} p_{\alpha\beta'} \chi_\beta. \tag{11.}\]
Daher sind die \(k\) Grössen \(g^{(\varkappa)} = e^{(\varkappa)} f^{(\varkappa)}\) die Wurzeln der Gleichung \(k\)\textsuperscript{ten} Grades\FA{q-F91-3-12}
\[|g p_{\alpha\beta'} - h h_{\alpha\beta'}| = 0. \tag{12.}\]
Nach Gleichung \Go{de-q-F91-2-4}{(4.)}, \Go{de-F91-s2}{§ 2} ist
\[\sum p_{\alpha\beta'} x_\alpha x_\beta = \sum\limits_{\varkappa, \lambda} \frac{1}{h_\varkappa h_\lambda} \left(\sum\limits_{\alpha} h_{\alpha\varkappa\lambda} x_\alpha\right)^2. \tag{13.}\]
Diese quadratische Form, deren Determinante von Null verschieden ist, ist also eine positive bestimmte Form. Daher sind die \(k\) Wurzeln \(g\) der Gleichung \Go{de-q-F91-3-12}{(12.)} alle reelle positive Grössen, und die Elementartheiler jener Determinante sind alle linear. Für eine \(m\)fache Wurzel \(g = ef\) verschwinden also auch ihre Unterdeterminanten \((k - m + 1)\)\textsuperscript{ten} und höheren Grades. Mithin ist der Rang des Systems linearer Gleichungen \Go{de-q-F91-3-11}{(11.)} gleich \(k - m\), und sie besitzen \(m\) unabhängige Lösungen. Die einer \(m\)fachen Wurzel \(g = ef\) entsprechenden \(m\) Charaktere \(\chi_\alpha\) können dann zunächst als lineare Verbindungen von solchen \(m\) unabhängigen Lösungen dargestellt werden, und wenn man diese in die Gleichungen \Go{de-q-F91-2-6}{(6.)}, \Go{de-F91-s2}{§ 2} einsetzt, findet man die Coefficienten dieser Verbindungen durch Auflösung einer Gleichung \(m\)\textsuperscript{ten} Grades. Die ursprünglich zur Bestimmung der \(k\) Charaktere gefundene Gleichung \(k\)\textsuperscript{ten} Grades \Go{de-q-F91-2-12}{(12.)}, \Go{de-F91-s2}{§ 2} zerfällt also nach Auflösung der Gleichung \Go{de-q-F91-3-12}{(12.)} in so viele Factoren, als diese Gleichung verschiedene Wurzeln hat, und zwar entspricht einer \(m\)fachen Wurzel der Gleichung \Go{de-q-F91-3-12}{(12.)} ein Factor \(m\)\textsuperscript{ten} Grades.

Was nun aber die Gleichung \Go{de-q-F91-3-12}{(12.)} anbetrifft, so lässt sich weiter zeigen, dass ihre Wurzeln nicht nur reell und positiv sind, sondern \NFolio{F91}{995}dass sie ganze Zahlen (\Go{de-F91-s6}{§ 6}) und sogar die Quadrate von ganzen Zahlen sind, die in \(h\) aufgehen. Es ist mir aber bis jetzt nicht gelungen, diese Sätze durch so einfache Betrachtungen zu beweisen, wie die obigen Ergebnisse.

Die Factoren \(f^{(\varkappa)}\) sind bisher beliebig, aber von Null verschieden angenommen. Mittelst der Formeln \Go{de-q-F91-3-3}{(3.)} ergeben sich aus ihnen die Factoren \(e^{(\varkappa)}\). Da \(g^{(\varkappa)} = e^{(\varkappa)} f^{(\varkappa)}\) eine reelle positive Grösse ist, so soll auch \(f^{(\varkappa)}\) reell und positiv gewählt werden. Dann gilt dasselbe von \(e^{(\varkappa)}\). Zu den einfachsten Formeln gelangt man, wenn man \(f = \sqrt{g}\) setzt. Dann ist \(e = f = \chi_0\). Wie schon erwähnt, ist dann \(e\) eine positive in \(h\) aufgehende ganze Zahl, und es lässt sich zeigen, dass \(\chi_\alpha\) eine Summe von \(f\) Einheitswurzeln des Grades \(n\) ist, falls \(n\) die Ordnung der Elemente der \(\alpha\)\textsuperscript{ten} Classe bedeutet.

Nach Gleichung \Go{de-q-F91-1-1}{(1.)} und \Go{de-q-F91-1-6}{(6.)}, \Go{de-F91-s1}{§ 1} und \Go{de-q-F91-2-4}{(4.)}, \Go{de-F91-s2}{§ 2} ist
\[\sum\limits_{\beta} p_{\alpha\beta'} = h h_\alpha. \tag{14.}\]
Nun genügt man nach \Go{de-q-F91-1-6}{(6.)}, \Go{de-F91-s1}{§ 1} den Gleichungen \Go{de-q-F91-2-6}{(6.)}, \Go{de-F91-s2}{§ 2}, indem man alle Grössen \(\chi_\alpha = f\) setzt. Der entsprechende Werth von \(ef\) ist \(1\). Daher kann man \(e = f = 1\), also \(\chi_\alpha = 1\) setzen. Dieser Charakter möge der Hauptcharakter genannt werden. Wählt man in der Gleichung \Go{de-q-F91-3-8}{(8.)} diesen für \(\psi\), so erkennt man, dass jeder andere Charakter der Gleichung
\[\sum\limits_{\alpha} h_\alpha \chi_\alpha = 0 \tag{15.}\]
genügt.

Da die Determinante \Go{de-q-F91-2-8}{(8.)}, \Go{de-F91-s2}{§ 2} von Null verschieden ist, so hat die Gleichung \Go{de-q-F91-2-12}{(12.)}, \Go{de-F91-s2}{§ 2} keine mehrfachen Wurzeln. Auch können, wenn \(\chi\) und \(\psi\) zwei verschiedene Charaktere sind, die Grössen \(\chi_0,\penalty300  \chi_1,\penalty300  \cdots \chi_{k-1}\) nicht den Grössen \(\psi_0,\penalty300  \psi_1,\penalty300  \cdots \psi_{k-1}\) proportional sein. Ebenso ist jede Classe \((\alpha)\) durch die \(k\) entsprechenden Werthe \(\chi_\alpha^{(\varkappa)}\) vollständig bestimmt, es kann nicht, wenn \(\alpha\) und \(\beta\) verschieden sind, \(\chi_\alpha^{(\varkappa)} = \chi_\beta^{(\varkappa)}\) für alle Werthe von \(\varkappa\) sein. Da die Coefficienten der Gleichung \Go{de-q-F91-2-12}{(12.)}, \Go{de-F91-s2}{§ 2} reell sind, so entspricht, falls \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\) reelle Variabele sind, jeder complexen Wurzel eine conjugirte complexe Wurzel. Sind also \(\chi_\alpha\) und \(\chi'_\alpha\) conjugirte complexe Grössen, so entspricht jedem Charakter \(\chi_\alpha\) ein conjugirter complexer Charakter \(\chi'_\alpha\). Es muss aber \(\chi'_\alpha = \chi_{\alpha'}\) sein. Denn zunächst ist nach \Go{de-q-F91-2-6}{(6.)}, \Go{de-F91-s2}{§ 2}
\[h_\beta h_\gamma \chi_{\beta'} \chi_{\gamma'} = f \sum\limits_{\alpha} h_{\alpha\beta'\gamma'} \chi_{\alpha'} = f \sum\limits_{\alpha} h_{\alpha'\beta\gamma} \chi_{\alpha'},\]
und folglich ist \(\psi_\alpha = \chi_{\alpha'}\) ein Charakter. Wäre dieser von \(\chi'_\alpha\) verschieden, so wäre nach \Go{de-q-F91-3-8}{(8.)} \(\sum h_\alpha \chi'_\alpha \psi_{\alpha'} = 0\), demnach \(\sum h_\alpha \chi_\alpha \chi'_\alpha = 0\), während jedes Glied als Product von zwei conjugirten complexen Grössen \NFolio{F91}{996}positiv ist. In jedem Charakter entsprechen also (falls \(f\) reell angenommen wird) inversen Classen conjugirte complexe Werthe \(\chi_\alpha\) und \(\chi_{\alpha'}\), und mithin einer zweiseitigen Classe ein reeller Werth. Aus jedem complexen Charakter \(\chi_0,\penalty300  \chi_1,\penalty300  \cdots \chi_{k-1}\) ergiebt sich ein conjugirter complexer Charakter, und dieser ist \(\chi_{0'},\penalty300  \chi_{1'},\penalty300  \cdots \chi_{(k-1)'}\). Ein reeller Charakter wird auch ein \emph{zweiseitiger}, zwei conjugirte complexe Charaktere werden auch \emph{inverse} genannt (vergl. \textsc{Weber}, \emph{Beweis des Satzes, dass jede eigentlich primitive quadratische Form unendlich viele Primzahlen darzustellen fähig ist.} Math. Ann. Bd. 20, S. 308).

\Head{\SecMark{F91-s4}{§ 4}§ 4.}
Wenn man die Gleichung \Go{de-q-F91-2-6}{(6.)}, \Go{de-F91-s2}{§ 2}
\[h_\beta h_\gamma \chi_\beta^{(\varkappa)} \chi_\gamma^{(\varkappa)} = f^{(\varkappa)} \sum\limits_{\lambda} h_{\lambda\beta\gamma} \chi_{\lambda'}^{(\varkappa)}\]
mit \(\frac{e^{(\varkappa)} \chi_\alpha^{(\varkappa)}}{f^{(\varkappa)2}}\) multiplicirt und dann nach \(\varkappa\) summirt, so erhält man
\[\frac{h h_{\alpha\beta\gamma}}{h_\alpha h_\beta h_\gamma} = \sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{f^{(\varkappa)2}} \chi_\alpha^{(\varkappa)} \chi_\beta^{(\varkappa)} \chi_\gamma^{(\varkappa)}, \tag{1.}\]
und ebenso gilt allgemein für \(n\) Indices \(\alpha,\penalty300  \beta,\penalty300  \gamma \cdots \nu\) die Formel\FA{q-F91-4-2}
\[\frac{h h_{\alpha\beta\gamma\cdots\nu}}{h_\alpha h_\beta h_\gamma \cdots h_\nu} = \sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{f^{(\varkappa)n-1}} \chi_\alpha^{(\varkappa)} \chi_\beta^{(\varkappa)} \chi_\gamma^{(\varkappa)} \cdots \chi_\nu^{(\varkappa)}, \tag{2.}\]
die für \(n = 2\) in \Go{de-q-F91-3-4}{(4.)}, \Go{de-F91-s3}{§ 3} übergeht. Daher ist nach \Go{de-q-F91-2-11}{(11.)}, \Go{de-F91-s2}{§ 2}\FA{q-F91-4-3}
\[h \sum\limits_{\alpha, \beta, \gamma \cdots \nu} h_{\alpha\beta\gamma\cdots\nu} x_\alpha x_\beta x_\gamma \cdots x_\nu = \sum e^{(\varkappa)} f^{(\varkappa)} \xi^{(\varkappa)n}. \tag{3.}\]
Nach \Go{de-q-F91-2-4}{(4.)}, \Go{de-F91-s2}{§ 2} und \Go{de-q-F91-1-5}{(5.)}, \Go{de-F91-s1}{§ 1} ist
\[p_{\alpha\beta} = \sum\limits_{\varkappa, \lambda} \frac{h_{\varkappa\lambda\alpha} h_{\varkappa'\lambda'\beta}}{h_\varkappa h_\lambda},\]
also wenn man die Summation nach \(\varkappa\) mittelst der Formel \Go{de-q-F91-2-1}{(1.)}, \Go{de-F91-s2}{§ 2} ausführt,\FA{q-F91-4-4}
\[p_{\alpha\beta} = \sum\limits_{\lambda} \frac{1}{h_\lambda} h_{\alpha\beta\lambda\lambda'}, \tag{4.}\]
und folglich nach \Go{de-q-F91-3-3}{(3.)}, \Go{de-F91-s3}{§ 3} und \Go{de-q-F91-4-2}{(2.)}
\[\frac{p_{\alpha\beta}}{h_\alpha h_\beta} = \sum\limits_{\varkappa} \frac{\chi_\alpha^{(\varkappa)} \chi_\beta^{(\varkappa)}}{f^{(\varkappa)2}}. \tag{5.}\]
Mithin ist
\[\sum\limits_{\alpha, \beta} p_{\alpha\beta} x_\alpha x_\beta = \sum\limits_{\varkappa} (\xi^{(\varkappa)})^2 \tag{6.}\]
und
\[\sum\limits_{\alpha, \beta} p_{\alpha\beta'} x_\alpha x_\beta = \sum\limits_{\varkappa} \xi^{(\varkappa)} \xi^{(\varkappa)\prime}. \tag{7.}\] \NFolio{F91}{997}Da \(\xi^{(\varkappa)}\) und \(\xi^{(\varkappa)\prime}\) conjugirte complexe Grössen sind, so zeigt diese Formel wieder, dass diese Form eine positive ist.

Die Coefficienten der Gleichung \Go{de-q-F91-3-12}{(12.)}, \Go{de-F91-s3}{§ 3}, die zur Bestimmung der Grössen \(g = ef\) dient, kann man auch berechnen, indem man die Potenzsummen ihrer Wurzeln bestimmt. Betrachtet man \(\frac{h}{g}\) als die Unbekannte, so ist die Summe ihrer Wurzeln
\[\sum\limits_{\varkappa} \frac{h}{e^{(\varkappa)} f^{(\varkappa)}} = \sum\limits_{\alpha} \frac{p_{\alpha\alpha'}}{h_\alpha} = \sum\limits_{\alpha, \beta} \frac{h_{\alpha\alpha'\beta\beta'}}{h_\alpha h_\beta} = \sum\limits_{\alpha, \beta, \gamma} \frac{h_{\alpha\beta\gamma} h_{\alpha'\beta'\gamma'}}{h_\alpha h_\beta h_\gamma} = \sum\limits_{\alpha, \beta, \gamma} \frac{h_{\alpha\beta\gamma}^2}{h_\alpha h_\beta h_\gamma}.\]
Setzt man das System \(\frac{p_{\alpha\beta'}}{h_\alpha}\) mit sich selbst zusammen, so erhält man
\[\sum\limits_{\varkappa} \frac{p_{\alpha\varkappa'} p_{\varkappa\beta'}}{h_\alpha h_\varkappa} = \sum\limits_{\varkappa, \lambda, \mu} \frac{h_{\alpha\varkappa'\lambda\lambda'} h_{\varkappa\beta'\mu\mu'}}{h_\alpha h_\varkappa h_\lambda h_\mu} = \sum\limits_{\lambda, \mu} \frac{h_{\alpha\beta'\lambda\lambda'\mu\mu'}}{h_\alpha h_\lambda h_\mu} = \frac{1}{h_\alpha} \sum\limits_{\varkappa, \lambda, \mu} \frac{h_{\alpha\varkappa\lambda\mu} h_{\beta\varkappa\lambda\mu}}{h_\varkappa h_\lambda h_\mu}.\]
Daher ist die Summe der Quadrate der Wurzeln
\[\sum\limits_{\varkappa} \left(\frac{h}{e^{(\varkappa)} f^{(\varkappa)}}\right)^2 = \sum\limits_{\alpha, \beta, \gamma} \frac{h_{\alpha\alpha'\beta\beta'\gamma\gamma'}}{h_\alpha h_\beta h_\gamma} = \sum\limits_{\alpha, \beta, \gamma, \delta} \frac{h_{\alpha\beta\gamma\delta}^2}{h_\alpha h_\beta h_\gamma h_\delta}.\]
Indem man das System \(n - 2\) Mal mit sich selbst componirt, findet man in derselben Weise für die Summe der \((n - 2)\)\textsuperscript{ten} Potenzen ihrer Wurzeln
\[\sum\limits_{\varkappa} \left(\frac{h}{e^{(\varkappa)} f^{(\varkappa)}}\right)^{n-2} = \sum\limits_{\alpha, \beta, \gamma \cdots \mu} \frac{h_{\alpha\alpha'\beta\beta'\cdots\mu\mu'}}{h_\alpha h_\beta \cdots h_\mu} = \sum\limits_{\alpha, \beta, \gamma \cdots \mu, \nu} \frac{h_{\alpha\beta\cdots\mu\nu}^2}{h_\alpha h_\beta \cdots h_\mu h_\nu}, \tag{8.}\]
wo \(n\) die Anzahl der Indices \(\alpha,\penalty300  \beta,\penalty300  \cdots \mu,\penalty300  \nu\) ist. (Vergl. \textsc{Borchardt}, \textsc{Crelle's} Journal Bd. 30, S. 38.) Man kann auch die \(k^2\) Grössen \(p_{\alpha\beta}\) auf die \(k\) Grössen
\[p_{\alpha 0} = p_\alpha = p_{\alpha'} = \sum\limits_{\lambda} \frac{h_{\alpha\lambda\lambda'}}{h_\lambda} = h_\alpha \sum\limits_{\varkappa} \frac{\chi_\alpha^{(\varkappa)}}{f^{(\varkappa)}} \tag{9.}\]
zurückführen (von \textsc{Dedekind} a. a. O. S. 147 \Go{de-q-F91-5-25}{(25.)} mit \(\sigma_r\) bezeichnet). Denn nach \Go{de-q-F91-2-1}{(1.)}, \Go{de-F91-s2}{§ 2} und \Go{de-q-F91-4-4}{(4.)} ist
\[p_{\alpha\beta} = \sum\limits_{\lambda} \frac{1}{h_\lambda} \left(\sum\limits_{\gamma} \frac{1}{h_\gamma} h_{\alpha\beta\gamma} h_{\gamma'\lambda\lambda'}\right),\]
und mithin
\[p_{\alpha\beta} = \sum\limits_{\gamma} \frac{1}{h_\gamma} h_{\alpha\beta\gamma} p_\gamma. \tag{10.}\]
Die Gleichung \Go{de-q-F91-3-12}{(12.)}, \Go{de-F91-s3}{§ 3} geht also in die Gleichung \Go{de-q-F91-2-12}{(12.)}, \Go{de-F91-s2}{§ 2} über, wenn man \(x_\gamma = \frac{p_\gamma}{h_\gamma}\) und \(\xi = \frac{h}{g}\) setzt. In der That ist nach \Go{de-q-F91-3-11}{(11.)}, \Go{de-F91-s3}{§ 3} und \Go{de-q-F91-2-13}{(13.)}, \Go{de-F91-s2}{§ 2}\FA{q-F91-4-11}
\[\sum\limits_{\alpha} p_\alpha \chi_\alpha = \frac{h}{e}. \tag{11.}\]
Wählt man also \(f\) so, dass \(\chi_0,\penalty300  \chi_1,\penalty300  \cdots \chi_{k-1}\) ganze algebraische Zahlen \NFolio{F91}{998}werden, so ist \(e\) ein Divisor von \(h\). Die Formel \Go{de-q-F91-4-3}{(3.)} ergiebt für diese Werthe der Variabeln\FA{q-F91-4-12}
\[\sum\limits_{\varkappa} \left(\frac{h}{e^{(\varkappa)} f^{(\varkappa)}}\right)^{n-1} = \sum\limits_{\alpha, \beta, \gamma \cdots \nu} h_{\alpha\beta\gamma\cdots\nu} \frac{p_\alpha p_\beta p_\gamma \cdots p_\nu}{h_\alpha h_\beta h_\gamma \cdots h_\nu}. \tag{12.}\]
Die Zahl \(p_\alpha\) hat folgende Bedeutung: Ist \(A\) ein bestimmtes Element der \(\alpha\)\textsuperscript{ten} Classe, und durchläuft jedes der beiden veränderlichen Elemente \(R\) und \(S\) unabhängig von dem anderen die \(h\) Elemente von \(\mathfrak{H}\), so ist \(\frac{h p_\alpha}{h_\alpha}\) die Anzahl der Lösungen der Gleichung\FA{q-F91-4-13}
\[SR = RSA. \tag{13.}\]
Denn ist \(A\) ein bestimmtes Element der \(\alpha\)\textsuperscript{ten} Classe, durchläuft \(R^{-1}\) zunächst die \(h_\lambda\) Elemente der Classe \((\lambda)\), und \(R'\) die \(h_\lambda\) Elemente der inversen Classe \((\lambda')\), so hat die Gleichung \(R^{-1}R'A = E\) genau \(\frac{h_{\alpha\lambda\lambda'}}{h_\alpha}\) Lösungen. Setzt man aber für \(R'\) jedes Element der Classe \((\lambda')\) \(\frac{h}{h_\lambda}\) Mal, so hat sie \(\frac{h h_{\alpha\lambda\lambda'}}{h_\alpha h_\lambda}\) Lösungen. Dies erreicht man, indem man für jedes \(R\) setzt \(R' = S^{-1}RS\) und dann \(S\) alle \(h\) Elemente von \(\mathfrak{H}\) durchlaufen lässt. Bewegt sich endlich noch \(\lambda\) von \(0\) bis \(k - 1\), so ist
\[\sum\limits_{\lambda} \frac{h h_{\alpha\lambda\lambda'}}{h_\alpha h_\lambda} = \frac{h p_\alpha}{h_\alpha}\]
die Anzahl der Lösungen der Gleichung \(R^{-1}(S^{-1}RS)A = E\), d. h. der Gleichung \Go{de-q-F91-4-13}{(13.)}. Speciell ist \(p_0 = k\), also \(hk\) die Anzahl der Lösungen der Gleichung \(SR = RS\).

Ebenso ist allgemeiner \(h p_{\alpha\beta}\) die Anzahl der Lösungen der Gleichung
\[SR = RSAB, \tag{14.}\]
falls \(A\) die \(h_\alpha\) Elemente der \(\alpha\)\textsuperscript{ten} Classe, \(B\) die \(h_\beta\) der \(\beta\)\textsuperscript{ten} Classe, \(R\) und \(S\) alle \(h\) Elemente von \(\mathfrak{H}\) durchlaufen. Setzt man aber für \(A\) ein bestimmtes Element der \(\alpha\)\textsuperscript{ten} Classe, so hat jene Gleichung \(\frac{h p_{\alpha\beta}}{h_\alpha}\) Lösungen. Mit Hülfe der Formeln \Go{de-q-F91-3-5}{(5.)} und \Go{de-q-F91-3-6}{(6.)}, \Go{de-F91-s3}{§ 3} kann man diesen und ähnliche Sätze auch durch Rechnung beweisen.

\Head{\SecMark{F91-s5}{§ 5}§ 5.}
Für die weitere Entwicklung dieser Theorie ist es vortheilhaft, das Zeichen \(\chi_\alpha\), falls \(A\) ein Element der \(\alpha\)\textsuperscript{ten} Classe ist, durch \(\chi_A\) zu ersetzen, oder auch, indem man \(\chi\) als Functionszeichen benutzt, durch \(\chi(A)\). Dann ist, da diese Grösse für alle Elemente der \(\alpha\)\textsuperscript{ten} Classe denselben Werth hat,
\[\chi(B^{-1}AB) = \chi(A), \tag{1.}\] \NFolio{F91}{999}oder wenn man \(A\) durch \(BA\) ersetzt,\FA{q-F91-5-2}
\[\chi(AB) = \chi(BA). \tag{2.}\]
Speciell ist \(\chi(E) = f\). Ebenso bezeichne ich die Variabeln \(x_\alpha\) und \(y_\alpha\) mit \(x_A\) und \(y_A\) und die Constanten \(h_\alpha\) und \(p_\alpha\) mit \(h_A\) und \(p_A\). Für alle diese Grössen gilt die zu \Go{de-q-F91-5-2}{(2.)} analoge Gleichung. Ferner ist \(h_{A^{-1}} = h_A\), während \(\chi(A^{-1})\) und \(\chi(A)\) conjugirte complexe Grössen sind.

Die Gleichung \Go{de-q-F91-2-6}{(6.)}, \Go{de-F91-s2}{§ 2}, aus der sich die Verhältnisse der \(\chi_\alpha\) ergeben, kann dann in der Form\FA{q-F91-5-3}
\[h_B \chi(A)\chi(B) = f \sideset{}{'}\sum\limits_{S} \chi(AS) \tag{3.}\]
geschrieben werden, wo \(S\) die \(h_B\) mit \(B\) conjugirten Elemente durchläuft. Denn sind \((\alpha)\) und \((\beta)\) die Classen von \(A\) und \(B\), so sind für \(S\) die \(h_\beta\) Elemente der \(\beta\)\textsuperscript{ten} Classe zu setzen. Da \(A\) ein bestimmtes Element der \(\alpha\)\textsuperscript{ten} Classe ist, so kommt es \(\frac{h_{\alpha\beta\gamma'}}{h_\alpha}\) Mal vor, dass \(AS\) der \(\gamma\)\textsuperscript{ten} Classe angehört, also \(\chi(AS) = \chi_\gamma\) wird. Mithin ist \(\sideset{}{'}\sum \chi(AS) = \frac{1}{h_\alpha} \sum\limits_{\gamma} h_{\alpha\beta\gamma'} \chi_\gamma\). Da \(\chi(E) = f\) und \(\chi(S) = \chi(B)\) ist, kann man die Gleichung \Go{de-q-F91-5-3}{(3.)} auch auf die Form
\[\sideset{}{'}\sum\limits_{S} (\chi(E)\chi(AS) - \chi(A)\chi(S)) = 0 \tag{4.}\]
bringen, wo \(S\) die Elemente einer Classe durchläuft. Setzt man \(S = R^{-1}BR\) und für \(R\) alle \(h\) Elemente von \(\mathfrak{H}\), so wird \(S\) jedem Elemente der \(\beta\)\textsuperscript{ten} Classe gleich und zwar jedem \(\frac{h}{h_\beta}\) Mal. Daher ist\FA{q-F91-5-5}
\[h\chi(A)\chi(B) = f \sum\limits_{R} \chi(AR^{-1}BR). \tag{5.}\]
Durch wiederholte Anwendung dieser Relation erhält man
\[\left(\frac{h}{f}\right)^{n-1} \chi(A_1)\chi(A_2) \cdots \chi(A_n) = \sum \chi(A_1R_1A_2R_2 \cdots A_nR_n), \tag{6.}\]
wo \(R_1,\penalty300  R_2,\penalty300  \cdots R_n\) alle Systeme von \(n\) Elementen der Gruppe \(\mathfrak{H}\) durchlaufen, welche die Gleichung
\[R_1R_2 \cdots R_n = E\]
befriedigen. In derselben Weise erhält man die Formel
\[p_{\alpha\beta} = \sideset{}{'}\sum\limits_{R, S} \frac{p_{RS}}{h_{RS}}, \tag{7.}\]
wo \(R\) die \(h_\alpha\) Elemente der \(\alpha\)\textsuperscript{ten} Classe durchläuft und \(S\) die \(h_\beta\) der \(\beta\)\textsuperscript{ten}.

Durchlaufen \(R\) und \(S\) alle Elemente, die der Bedingung \(RS = A\) genügen, so ist nach \Go{de-q-F91-3-9}{(9.)} und \Go{de-q-F91-3-10}{(10.)}, \Go{de-F91-s3}{§ 3}
\[\frac{h}{e} \chi(A) = \sum \chi(R)\chi(S), \qquad 0 = \sum \chi(R)\psi(S) \qquad (RS = A). \tag{8.}\]
Denn ist \(A\) ein festes Element der \(\alpha\)\textsuperscript{ten} Classe, so kommt es, während \(R\) \NFolio{F91}{1000}die \(\beta\)\textsuperscript{te} und \(S\) die \(\gamma\)\textsuperscript{te} Classe durchläuft, \(\frac{h_{\alpha'\beta\gamma}}{h_\alpha}\) Mal vor, dass \(RS = A\) wird. Dafür kann man auch schreiben\FA{q-F91-5-9}
\[\frac{h}{e} \chi(AB^{-1}) = \sum\limits_{R} \chi(AR^{-1})\chi(RB^{-1}), \qquad 0 = \sum\limits_{R} \chi(AR^{-1})\psi(RB^{-1}), \tag{9.}\]
wo \(R\) alle Elemente von \(\mathfrak{H}\) durchläuft. Speciell ist\FA{q-F91-5-10}
\[\frac{hf}{e} = \sum\limits_{R} \chi(R^{-1})\chi(R), \qquad 0 = \sum\limits_{R} \chi(R^{-1})\psi(R). \tag{10.}\]

Die \(h\) Variabeln \(x_R\) (bez. \(y_R\)) reduciren sich in Folge der Bedingungen
\[x_{AB} = x_{BA}, \qquad y_{AB} = y_{BA} \tag{11.}\]
auf nur je \(k\) unabhängige Variabeln, sie haben für alle Elemente \(R\), die derselben Classe angehören, denselben Werth. Ich bilde aus ihnen die beiden Systeme von je \(h^2\) Elementen\FA{q-F91-5-12}
\[(x_{PQ^{-1}}), \qquad (y_{PQ^{-1}}). \tag{12.}\]
Die \(h\) Zeilen des ersten Systems erhält man, indem man für \(P\) die \(h\) Elemente von \(\mathfrak{H}\) in irgend einer Reihenfolge setzt, die \(h\) Spalten, indem man für \(Q\) dieselben Elemente in derselben Reihenfolge setzt. Das System hat gewisse durch \(\mathfrak{H}\) bestimmte Symmetrieeigenschaften, auf Grund deren unter seinen \(h^2\) Elementen nur \(k\) verschiedene sind. Das aus den beiden Systemen \Go{de-q-F91-5-12}{(12.)} zusammengesetzte System hat dieselben Symmetrieeigenschaften und ist ausserdem unabhängig davon, in welcher Reihenfolge die Zusammensetzung erfolgt. Es ist\FA{q-F91-5-13}
\[z_{PQ^{-1}} = \sum\limits_{R} x_{PR^{-1}} y_{RQ^{-1}} = \sum\limits_{S} y_{PS^{-1}} x_{SQ^{-1}}. \tag{13.}\]
Denn setzt man \(PR^{-1} = SQ^{-1}\), so wird \(S = PR^{-1}Q\), \(S\) durchläuft also gleichzeitig mit \(R\) alle \(h\) Elemente von \(\mathfrak{H}\), und es ist \(S^{-1}P = Q^{-1}R\), also \(y_{PS^{-1}} = y_{S^{-1}P} = y_{Q^{-1}R} = y_{RQ^{-1}}\). Ersetzt man ferner \(R\) durch \(RP\), so erkennt man, dass die erste Summe nur von dem Producte \(PQ^{-1}\) abhängt. Man hätte sie zunächst nur mit \(z_{P,Q}\) bezeichnen dürfen, darf sie aber nun einer von nur einem Elemente \(R = PQ^{-1}\) abhängigen Grösse \(z_R = z_{PQ^{-1}}\) gleichsetzen. Endlich ist
\[z_{AB} = \sum x_{AR^{-1}} y_{RB} = \sum y_{AS^{-1}} x_{SB} = \sum x_{BS} y_{S^{-1}A} = \sum x_{BR^{-1}} y_{RA} = z_{BA}.\]
Denn \(R = S^{-1}\) durchläuft gleichzeitig mit \(S\) alle \(h\) Elemente von \(\mathfrak{H}\).

Je zwei Systeme \Go{de-q-F91-5-12}{(12.)}, welche die hier vorausgesetzten Symmetrieeigenschaften besitzen, sind mit einander vertauschbar. Setzt man \(x_\varkappa = 1\) und die anderen \(k - 1\) der Variabeln \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\) Null, so erhält man \(k\) specielle Systeme dieser Art für \(\varkappa = 0,\penalty300  1,\penalty300  \cdots k - 1\). Von diesen \(k\) Systemen sind also je zwei vertauschbar. Aus ihnen geht wieder das allgemeinste System hervor, indem man sie mit den \(k\) Variabeln \NFolio{F91}{1001}\(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\) multiplicirt und addirt. Folglich ist die Determinante \(h\)\textsuperscript{ten} Grades\FA{q-F91-5-14}
\[|x_{PQ^{-1}}| = \Theta(x_0, x_1, \cdots x_{k-1}) = \Theta((x)) \tag{14.}\]
ein Product von \(h\) linearen Functionen der \(k\) Variabeln (\emph{\Go{de-F49}{Über vertauschbare Matrizen}}, S. 601 dieses Bandes). In dieser Determinante sind die \(h\) Elemente der Diagonale und nur diese gleich \(x_0\), also hat \(x_0^h\) den Coefficienten \(1\). Daher kann man festsetzen, dass auch in jedem linearen Factor von \(\Theta\)\FA{q-F91-5-15}
\[\xi = \frac{1}{f} \sum h_\alpha \chi_\alpha x_\alpha \tag{15.}\]
der Coefficient von \(x_0\) gleich \(1\) ist. Hier soll \(h_\alpha\) dieselbe Bedeutung haben wie bisher, \(f\) von Null verschieden sein, und \(\chi_0,\penalty300  \chi_1,\penalty300  \cdots \chi_{k-1}\) sollen die noch unbekannten Coefficienten bezeichnen. Demnach ist \(\chi_0 = f\). Nun ist aber nach \Go{de-q-F91-5-13}{(13.)}
\[|z_{PQ^{-1}}| = |x_{PQ^{-1}}| \, |y_{PQ^{-1}}|.\]
Folglich muss auch jeder lineare Factor von \(\Theta((z))\) in das Product aus einer linearen Function von \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\) und einer von \(y_0,\penalty300  y_1,\penalty300  \cdots y_{k-1}\) zerfallen,
\[\frac{1}{f} \sum h_\gamma \chi_\gamma z_\gamma = (\sum a_\alpha x_\alpha)(\sum b_\beta y_\beta),\]
wo \(a_0 = b_0 = 1\) ist. Setzt man \(y_0 = y_E = 1\) und \(y_1 = \cdots = y_{k-1} = 0\), so wird \(z_R = x_R\), also \(\frac{1}{f} \sum h_\gamma \chi_\gamma x_\gamma = \sum a_\alpha x_\alpha\). Mithin ist\FA{q-F91-5-16}
\[f \sum h_\gamma \chi_\gamma z_\gamma = (\sum h_\alpha \chi_\alpha x_\alpha)(\sum h_\beta \chi_\beta y_\beta). \tag{16.}\]

Nun ist aber die Gleichung \Go{de-q-F91-5-13}{(13.)} oder\FA{q-F91-5-17}
\[z_C = \sum x_R y_S \qquad (RS = C) \tag{17.}\]
identisch mit\FA{q-F91-5-18}
\[h_\gamma z_\gamma = \sum\limits_{\alpha, \beta} h_{\alpha\beta\gamma'} x_\alpha y_\beta. \tag{18.}\]

Denn ist \(C\) ein Element der \(\gamma\)\textsuperscript{ten} Classe, so kommt es, während \(R\) die Elemente der \(\alpha\)\textsuperscript{ten} Classe durchläuft und \(S\) die der \(\beta\)\textsuperscript{ten}, \(\frac{h_{\alpha\beta\gamma'}}{h_\gamma}\) Mal vor, dass \(RS = C\) wird. Durch Vergleichung der Coefficienten von \(x_\alpha y_\beta\) ergiebt sich daher aus \Go{de-q-F91-5-16}{(16.)}
\[h_\alpha h_\beta \chi_\alpha \chi_\beta = f \sum\limits_{\gamma} h_{\alpha\beta\gamma'} \chi_\gamma, \tag{19.}\]
und folglich ist das Werthsystem \(\chi_0,\penalty300  \chi_1,\penalty300  \cdots \chi_{k-1}\) einem der \(k\) verschiedenen Charaktere gleich. Die Gleichung \Go{de-q-F91-5-15}{(15.)} lässt sich auf die Form
\[f\xi = \sum \chi(R) x_R \tag{20.}\]
bringen.

\NFolio{F91}{1002}Ist umgekehrt \(\chi\) irgend einer der \(k\) Charaktere, so ist \(\xi\) ein linearer Factor der Determinante \(\Theta\). Setzt man nämlich in den Gleichungen \Go{de-q-F91-5-17}{(17.)} und \Go{de-q-F91-5-18}{(18.)} \(y_\beta = \chi_{\beta'}\), so wird
\[z_C = \sum\limits_{S} x_{CS^{-1}} y_S = \sum\limits_{R} x_{CR} \chi(R), \qquad h_\gamma z_\gamma = \sum\limits_{\alpha, \beta} h_{\alpha\beta\gamma'} x_\alpha \chi_{\beta'} = \frac{1}{f} \sum\limits_{\alpha} h_\alpha h_\gamma \chi_\alpha \chi_{\gamma'} x_\alpha,\]
also\FA{q-F91-5-21}
\[\sum\limits_{R} \chi(R) x_{CR} = \chi(C^{-1})\xi, \qquad \sum\limits_{R} \chi(CR) x_R = \chi(C)\xi. \tag{21.}\]
In der Determinante \Go{de-q-F91-5-14}{(14.)} multiplicire man die Elemente der ersten Zeile \((P = E)\) mit der von Null verschiedenen Zahl \(\chi(E) = f\), die Elemente der Zeile, die durch den Index \(P\) charakterisirt ist, mit \(\chi(P)\), und addire dann alle Zeilen zur ersten. Dann wird irgend ein Element der ersten Zeile
\[\sum\limits_{P} \chi(P) x_{PQ^{-1}} = \chi(Q)\xi,\]
und folglich ist \(\Theta\) durch \(\xi\) theilbar. Daher ist\FA{q-F91-5-22}
\[\Theta = |x_{PQ^{-1}}| = \prod\limits_{\varkappa} (\xi^{(\varkappa)})^{g^{(\varkappa)}} = \prod\limits_{\varkappa} \left(\frac{1}{f^{(\varkappa)}} \sum\limits_{\varkappa} h_\alpha \chi_\alpha^{(\varkappa)} x_\alpha\right)^{g^{(\varkappa)}},\text{\Sic{f427}} \tag{22.}\]
wo \(g^{(\varkappa)}\) eine von Null verschiedene ganze Zahl ist.

Mit Hülfe der Sätze über die Matrizen (linearen Systeme), die ich in meiner Arbeit \emph{\Go{de-F12}{Über lineare Substitutionen und bilineare Formen}}, \textsc{Crelle's} Journal Bd. 84 entwickelt habe, ergiebt sich für diesen Satz ein zweiter Beweis, aus dem zugleich die Bedeutung der Zahlen \(g^{(\varkappa)}\) erhellt. Das bisher mit \((x_{PQ^{-1}})\) bezeichnete System von \(h\) Zeilen und Spalten will ich noch kürzer mit \((x)\) bezeichnen. Ist \(\varepsilon_R = 0\), wenn \(R\) von \(E\) verschieden ist, aber \(\varepsilon_E = 1\), so ist \((\varepsilon_{PQ^{-1}}) = (\varepsilon)\) das Einheitssystem, das aus \((x)\) hervorgeht, indem man \(x_0 = 1\), \(x_1 = x_2 = \cdots = x_{k-1} = 0\) setzt. Dann wird der Inhalt der Gleichungen \Go{de-q-F91-3-5}{(5.)} und \Go{de-q-F91-3-6}{(6.)}, \Go{de-F91-s3}{§ 3} ausgedrückt durch die Formel
\[\sum\limits_{\varkappa} \left(\frac{1}{h} e^{(\varkappa)} \chi^{(\varkappa)}\right) = (\varepsilon) \tag{23.}\]
und der der Gleichungen \Go{de-q-F91-5-9}{(9.)} durch die Formeln\FA{q-F91-5-24}
\[\left(\frac{1}{h} e^{(\varkappa)} \chi^{(\varkappa)}\right)^2 = \left(\frac{1}{h} e^{(\varkappa)} \chi^{(\varkappa)}\right), \qquad \left(\frac{1}{h} e^{(\varkappa)} \chi^{(\varkappa)}\right) \left(\frac{1}{h} e^{(\lambda)} \chi^{(\lambda)}\right) = 0. \tag{24.}\]
Lässt man in der ersten den Index \(\varkappa\) weg, so zeigt sie: Die Gleichung niedrigsten Grades, der das System \(\left(\frac{e\chi}{h}\right)\) genügt, ist \(\psi\left(\left(\frac{e\chi}{h}\right)\right) = 0\), wenn \(\psi(r) = r(r - 1)\) ist. Daher kann auch die charakteristische Determinante \(\varphi(r)\) dieses Systems nur für \(r = 0\) und \(r = 1\) verschwinden, und weil \(\psi(r)\) keinen mehrfachen Linearfactor hat, so sind ihre Elementartheiler alle vom ersten Grade. Ist also\FA{q-F91-5-25}
\[\varphi(r) = \left|r(\varepsilon) - \left(\frac{e\chi}{h}\right)\right| = r^{h-g}(r - 1)^g, \tag{25.}\] \NFolio{F91}{1003}so verschwinden für \(r = 0\) alle Unterdeterminanten von \(\varphi(0)\) von dem Grade \(h,\penalty300  h - 1,\penalty300  \cdots g + 1\), die vom Grade \(g\) aber nicht alle. Folglich ist \(g\) der Rang des Systems \((\chi)\).

Durch Auflösung der linearen Gleichungen \Go{de-q-F91-2-11}{(11.)}, \Go{de-F91-s2}{§ 2} erhält man\Rem{22}
\[h x_\alpha = \sum\limits_{\varkappa} \chi_\alpha^{(\varkappa)} e^{(\varkappa)} \xi^{(\varkappa)}. \tag{26.}\]
Mithin ist
\[(x) = \sum\limits_{\varkappa} \xi^{(\varkappa)} \left(\frac{1}{h} e^{(\varkappa)} \chi^{(\varkappa)}\right) \tag{27.}\]
und folglich
\[\prod\limits_{\varkappa} \left(r(\varepsilon) - \xi^{(\varkappa)} \left(\frac{1}{h} e^{(\varkappa)} \chi^{(\varkappa)}\right)\right) = r^h(\varepsilon) - r^{h-1}(x),\text{\Sic{f428}}\]
weil in der Entwicklung dieses symbolischen Productes alle anderen Glieder nach \Go{de-q-F91-5-24}{(24.)} verschwinden. Mithin sind auch die Determinanten dieser beiden Systeme gleich
\[\prod\limits_{\varkappa} (r^{h - g^{(\varkappa)}} (r - \xi^{(\varkappa)})^{g^{(\varkappa)}}) = r^{h(h-1)} |r(\varepsilon) - (x)|.\text{\Sic{f429}}\]
Daher müssen zunächst die Potenzen von \(r\) auf beiden Seiten dieser Gleichung gleiche Exponenten haben. Hebt man sie auf, und setzt man dann \(r = 0\), so ergiebt sich die Gleichung \Go{de-q-F91-5-22}{(22.)}. Folglich ist darin \(g^{(\varkappa)}\) der Rang des Systems
\[(\chi^{(\varkappa)}(PQ^{-1})). \tag{28.}\]

\Head{\SecMark{F91-s6}{§ 6}§ 6.}
In der Determinante \(h\)\textsuperscript{ten} Grades \(|x_{P,Q}|\) seien zunächst die \(h^2\) Elemente \(x_{P,Q}\) unabhängige Variabele. Ist \(T\) ein bestimmtes Element von \(\mathfrak{H}\), und setzt man
\[T^{-1}PT = P', \qquad T^{-1}QT = Q',\]
so durchläuft \(P'\) zugleich mit \(P\) die \(h\) Elemente von \(\mathfrak{H}\), und \(Q'\) dieselben Elemente in derselben Reihenfolge. Daher ist\FA{q-F91-6-1}
\[\Theta = |x_{P,Q}| = |x_{P',Q'}|, \tag{1.}\]
und auch die Unterdeterminante \(\Theta_{A,B}\), die dem Elemente \(x_{A,B}\) in der ersten Determinante complementär ist, ist gleich der Unterdeterminante, welche demselben Elemente \(x_{A,B}\), das dort aber an einer anderen Stelle steht, in der zweiten Determinante complementär ist.

Ich beschränke nun die Veränderlichkeit der \(h^2\) Elemente der Determinante \(\Theta\) zunächst dadurch, dass ich \(x_{P,Q} = x_{PQ^{-1}}\) setze. Dann hängt sie nur noch von \(h\) unabhängigen Variabeln ab, je \(h\) der \(h^2\) Elemente sind einander gleich, in jeder Zeile stehen die \(h\) verschiedenen Variabeln sämmtlich, ebenso in jeder Spalte. Die verschiedenen \NFolio{F91}{1004}Zeilen unterscheiden sich von einander nur durch die Reihenfolge der Variabeln, die durch die Constitution der Gruppe \(\mathfrak{H}\) bedingt ist. Ich behaupte nun, dass auch die Unterdeterminante \(\Theta_{A,B}\) nicht von \(A\) und \(B\) einzeln, sondern nur von \(AB^{-1} = C\) abhängt. Oder: Die Variable \(x_C\) findet sich in \(\Theta\) an \(h\) Stellen. An jeder ist ihr dieselbe Unterdeterminante complementär. Zunächst ist für eine Variable der Diagonale \(\Theta_{A,A} = |x_{R,S}|\), wo \(R\) die Elemente von \(\mathfrak{H}\) mit Ausschluss von \(A\) durchläuft, und \(S\) dieselben \(h - 1\) Elemente in derselben Reihenfolge. Setzt man \(R = UA\), \(S = VA\), so ist
\[x_{R,S} = x_{UA,VA} = x_{UAA^{-1}V^{-1}} = x_{UV^{-1}} = x_{U,V},\]
also \(\Theta_{A,A} = |x_{U,V}|\), wo \(U\) und \(V\) die Elemente von \(\mathfrak{H}\) mit Ausschluss von \(E\) durchlaufen. Mithin ist \(|x_{U,V}| = \Theta_{E,E}\).

Sind \(A\) und \(B\) zwei bestimmte Elemente von \(\mathfrak{H}\), und ist \(C = AB^{-1}\), so durchläuft \(CP\) die \(h\) Elemente von \(\mathfrak{H}\) gleichzeitig mit \(P\), nur in einer anderen Reihenfolge. Daher ist
\[\pm |x_{P,Q}| = |x_{CP,Q}| = |y_{P,Q}|,\]
falls man \(x_{CPQ^{-1}} = y_{PQ^{-1}} = y_{P,Q}\) setzt. Nun ist \(\Theta_{B,B}(y) = \Theta_{E,E}(y)\) und mithin\FA{q-F91-6-2}
\[\Theta_{A,B} = \Theta_{C,E} \qquad (C = AB^{-1}). \tag{2.}\]

Aus diesem Satze ergiebt sich die Relation
\[\Theta_{A,B} = \frac{1}{h} \frac{\partial\Theta}{\partial x_{AB^{-1}}}. \tag{3.}\]

Die Theorie dieser und noch allgemeinerer Determinanten, deren Grundlage die vorliegende Untersuchung bildet, behandle ich in der Eingangs angekündigten Arbeit. Jetzt aber beschränke ich die Veränderlichkeit der \(h\) Grössen \(x_R\) weiter durch die Bedingungen (11), \Go{de-F91-s5}{§ 5}, ich setze also \(x_R = x_S\), wenn \(R\) und \(S\) conjugirt sind. Gehört \(C\) der \(\gamma\)\textsuperscript{ten} Classe an, so findet sich jetzt die Variabele \(x_C = x_\gamma\) in jeder Zeile \(h_\gamma\) Mal, in der ganzen Determinante \(h h_\gamma\) Mal. Aber auch hier hat die Unterdeterminante \(\Theta_{A,B}\) für jeden dieser \(h h_\gamma\) Plätze denselben Werth.

Unter der gemachten Voraussetzung haben die beiden Determinanten \Go{de-q-F91-6-1}{(1.)} nicht nur denselben Werth, sondern es sind auch die an entsprechenden Stellen stehenden Variabeln gleich, \(x_{P,Q} = x_{P',Q'}\). Daher ist auch die Unterdeterminante, die der Variabeln \(x_{P,Q}\) in der ersten complementär ist, gleich der Unterdeterminante, die der Variabeln \(x_{P',Q'}\) in der zweiten complementär ist; diese aber ist, wie schon oben bemerkt, gleich der Unterdeterminante, die der Variabeln \(x_{P',Q'}\) in der ersten complementär ist. In Verbindung mit \Go{de-q-F91-6-2}{(2.)} folgt daraus die Richtigkeit der Behauptung
\[\Theta_{P,Q} = \Theta_{R,S}, \text{ wenn } RS^{-1} = T^{-1}PQ^{-1}T. \tag{4.}\] \NFolio{F91}{1005}Denn es ist \(RS^{-1} = P'Q'^{-1}\), also
\[\Theta_{P,Q} = \Theta_{P',Q'} = \Theta_{R,S}.\]
Mithin ist jetzt\FA{q-F91-6-5}
\[\Theta_{A,B} = \frac{1}{h h_{AB^{-1}}} \frac{\partial\Theta}{\partial x_{AB^{-1}}}. \tag{5.}\]
Aus den identischen Gleichungen zwischen den Elementen einer Determinante und den ihnen complementären Unterdeterminanten ergiebt sich daher
\[\sum\limits_{R} \frac{1}{h_R} \frac{\partial\log\Theta}{\partial x_R} x_{RA^{-1}} = h\varepsilon_A,\]
also wenn man für \(\Theta\) seinen Ausdruck \Go{de-q-F91-5-22}{(22.)}, \Go{de-F91-s5}{§ 5} einsetzt,
\[\sum\limits_{R} \sum\limits_{\varkappa} \frac{g^{(\varkappa)}}{f^{(\varkappa)} \xi^{(\varkappa)}} \chi_R^{(\varkappa)} x_{RA^{-1}} = h\varepsilon_A,\]
und weil nach \Go{de-q-F91-5-21}{(21.)}, \Go{de-F91-s5}{§ 5}
\[\sum\limits_{R} \chi_R^{(\varkappa)} x_{RA^{-1}} = \chi^{(\varkappa)}(A) \xi^{(\varkappa)}\]
ist,
\[\sum\limits_{\varkappa} \frac{g^{(\varkappa)}}{f^{(\varkappa)}} \chi^{(\varkappa)}(A) = h\varepsilon_A,\]
und weil nach \Go{de-q-F91-3-5}{(5.)} und \Go{de-q-F91-3-6}{(6.)}, \Go{de-F91-s3}{§ 3} auch
\[\sum\limits_{\varkappa} e^{(\varkappa)} \chi^{(\varkappa)}(A) = h\varepsilon_A \tag{6.}\]
ist,
\[\sum\limits_{\varkappa} \left(\frac{g^{(\varkappa)}}{f^{(\varkappa)}} - e^{(\varkappa)}\right) \chi_\alpha^{(\varkappa)} = 0.\]
Da die Determinante \Go{de-q-F91-2-8}{(8.)}, \Go{de-F91-s2}{§ 2} von Null verschieden ist, so folgt daraus
\[g^{(\varkappa)} = e^{(\varkappa)} f^{(\varkappa)}, \tag{7.}\]
und damit ist bewiesen, dass die Wurzeln \(g = ef\) der Gleichung \Go{de-q-F91-3-12}{(12.)}, \Go{de-F91-s3}{§ 3} ganze Zahlen sind.

Die charakteristische Function von \(\Theta\) erhält man, indem man \(x_0\) durch \(x_0 - r\), also auch \(\xi^{(\varkappa)}\) durch \(\xi^{(\varkappa)} - r\) ersetzt. Daher ist
\[\Theta(x_0 - r, x_1, \cdots x_{k-1}) = \prod\limits_{\varkappa} (\xi^{(\varkappa)} - r)^{g^{(\varkappa)}}\]
und folglich nach \Go{de-q-F91-4-3}{(3.)}, \Go{de-F91-s4}{§ 4}
\[\begin{aligned} & \frac{1}{h} \frac{\partial\log\Theta(x_0 - r, x_1, \cdots x_{k-1})}{\partial r} = \frac{1}{h} \sum\limits_{\varkappa} \frac{e^{(\varkappa)} f^{(\varkappa)}}{r - \xi^{(\varkappa)}} \\ & = r^{-1} + x_0 r^{-2} + (\sum\limits_{\alpha, \beta} h_{\alpha\beta} x_\alpha x_\beta) r^{-3} + (\sum\limits_{\alpha, \beta, \gamma} h_{\alpha\beta\gamma} x_\alpha x_\beta x_\gamma) r^{-4} + (\sum\limits_{\alpha, \beta, \gamma, \delta} h_{\alpha\beta\gamma\delta} x_\alpha x_\beta x_\gamma x_\delta) r^{-5} + \cdots. \end{aligned} \tag{8.}\]
Demnach ist dieser Ausdruck die erzeugende Function der sämmtlichen in \Go{de-F91-s1}{§ 1} definirten Zahlen \(h_{\alpha\beta\gamma\cdots\nu}\). Nachdem aus dieser Entwicklung die Zahlen \(h_{\alpha\beta\gamma}\) erhalten sind, liefert die Determinante \Go{de-q-F91-2-14}{(14.)}, \Go{de-F91-s2}{§ 2} das Product \NFolio{F91}{1006}der \(k\) verschiedenen Linearfactoren von \(\Theta\). Die Beziehung zwischen diesen beiden Determinanten \(h\)\textsuperscript{ten} und \(k\)\textsuperscript{ten} Grades ist wohl eins der merkwürdigsten Ergebnisse der entwickelten Theorie.

Aus der Gleichung \Go{de-q-F91-6-5}{(5.)} folgt noch, dass, wenn \(\xi^g\) ein Factor von \(\Theta\) ist, die Unterdeterminanten \((h - 1)\)\textsuperscript{ten} Grades von \(\Theta\) alle durch \(\xi^{g-1}\) theilbar sind. Daher sind die Unterdeterminanten \((h - 2)\)\textsuperscript{ten} Grades alle durch \(\xi^{g-2}\), \(\cdots\) die \((h - g + 1)\)\textsuperscript{ten} Grades alle durch \(\xi\) theilbar, die \((h - g)\)\textsuperscript{ten} Grades aber nicht mehr alle durch \(\xi\) theilbar. Sind also \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\) unabhängige Variabele, so hat \(\Theta\) nur lineare Elementartheiler.

Sind je zwei Elemente von \(\mathfrak{H}\) vertauschbar, so ist \(k = h\), die Charaktere, die durch die Bedingungen\FA{q-F91-6-9}
\[\chi(AB) = \chi(A)\chi(B) \tag{9.}\]
bestimmt sind, sind alle vom Grade \(f = 1\), die Determinante \(h\)\textsuperscript{ten} Grades \(\Theta\), die mit der Determinante \(k\)\textsuperscript{ten} Grades \Go{de-q-F91-2-14}{(14.)}, \Go{de-F91-s2}{§ 2} identisch wird, enthält jeden Linearfactor in der Potenz \(e = 1\), und ihre Zerlegung ist mit Hülfe der Relationen \Go{de-q-F91-6-9}{(9.)} leicht direct auszuführen. Für cyklische Gruppen, bei denen \(\xi\) in die Resolvente von \textsc{Lagrange} übergeht, ist sie schon 1853 von \textsc{Spottiswoode}, \emph{Elementary Theorems relating to Determinants}, \textsc{Crelle's} Journal Bd. 51, S. 375 angegeben. Andere Fälle haben \textsc{Nöther}, \emph{Notiz über eine Classe symmetrischer Determinanten}, Math. Ann. Bd. 16, \textsc{Gegenbauer}, \emph{Über eine specielle symmetrische Determinante}, Wiener Ber. 1880, \textsc{Puchta}, \emph{Ein neuer Satz aus der Theorie der Determinanten}, Wiener Denkschriften Bd. 43 behandelt. Die allgemeine Formel für die Determinante einer commutativen Gruppe hat \textsc{Dedekind} im Jahre 1880 bei Gelegenheit der Eingangs erwähnten Untersuchung über Gruppendeterminanten durch Multiplication der Determinanten \(|x_{PQ^{-1}}|\) und \(|\chi^{(\varkappa)}(R)|\) erhalten. Wie ich aus dem 25. Bande der \emph{Fortschritte der Mathematik}, S. 220 ersehe, hat \textsc{Burnside} in der (mir nicht zugänglichen) Zeitschrift \emph{Messenger of Math.} (2) XXIII, p. 112 in einer Arbeit \emph{On a property of certain determinants} ebenfalls diese Formel hergeleitet.

\Head{\SecMark{F91-s7}{§ 7}§ 7.}
Die bisher entwickelten Sätze und Formeln behalten alle ihre Gültigkeit, wenn man den Begriff der Classe, auf dem sie fussen, weiter fasst. Ist die Gruppe \(\mathfrak{H}\) eine invariante Untergruppe einer anderen Gruppe \(\mathfrak{H}'\), so mögen zwei Elemente \(R\) und \(R'\) von \(\mathfrak{H}\) \emph{conjugirt} heissen (in Bezug auf \(\mathfrak{H}'\)), wenn es in \(\mathfrak{H}'\) ein Element \(T\) giebt, das der Bedingung\FA{q-F91-7-1}
\[R' = T^{-1}RT \tag{1.}\] \NFolio{F91}{1007}genügt. Sei \(T\) ein bestimmtes Element von \(\mathfrak{H}'\). Dann entspricht auf Grund der Gleichung \Go{de-q-F91-7-1}{(1.)} jedem Elemente \(R\) von \(\mathfrak{H}\) ein Element \(R'\) von \(\mathfrak{H}\). Durchläuft \(R\) alle Elemente von \(\mathfrak{H}\), so durchläuft auch \(R'\) dieselben, nur in einer anderen Reihenfolge. So erhält man einen Isomorphismus von \(\mathfrak{H}\) in sich, und zwar jeden möglichen, indem man die Gruppe \(\mathfrak{H}'\) und darin das Element \(T\) passend wählt (\emph{\Go{de-F45}{Über endliche Gruppen}} \Go{de-F45-s5}{§ 5}, Sitzungsber. 1895, S. 22).

Seien \(A\), \(B\) und \(P\) Elemente von \(\mathfrak{H}\), und sei \(B = P^{-1}AP\) conjugirt mit \(A\) in Bezug auf \(\mathfrak{H}\). Dann sind auch \(A'\) und \(B' = P'^{-1}A'P'\) conjugirt in Bezug auf \(\mathfrak{H}\), und umgekehrt. Durch jenen Isomorphismus gehen also die Elemente einer Classe \((\alpha)\) in die Elemente derselben oder einer anderen Classe \((\beta)\) über. Für zwei solche Classen, die ich \emph{conjugirte} nennen will, ist daher \(h_\alpha = h_\beta\). Vereinigt man also jetzt alle Elemente von \(\mathfrak{H}\), die einander in Bezug auf \(\mathfrak{H}'\) conjugirt sind, zu einer Classe, so ist die Anzahl der neuen Classen \(k' \leq k\), und jede neue Classe \((\varrho)'\) entsteht durch Vereinigung einer gewissen Anzahl \(r\) von conjugirten alten Classen \((\alpha),\penalty300  (\beta),\penalty300  (\gamma),\penalty300  \cdots\). Sie enthält, da \(h_\alpha = h_\beta = h_\gamma = \cdots\) ist\FA{q-F91-7-2}
\[h'_\varrho = h_\alpha + h_\beta + h_\gamma + \cdots = r h_\alpha \tag{2.}\]
Elemente von \(\mathfrak{H}\).

Die \(k\) Grössen \(\chi_0,\penalty300  \chi_1,\penalty300  \cdots \chi_{k-1}\), die einen Charakter \(\chi\) bilden, sind bis auf einen gemeinsamen Factor \(f\) dadurch bestimmt, dass
\[f\xi = \sum h_\alpha \chi_\alpha x_\alpha \tag{3.}\]
ein Linearfactor der Determinante \(\Theta\) ist. Ebenso ist jeder neue Charakter \(\chi'\) dadurch bestimmt, dass
\[f'\xi' = \sum h'_\varrho \chi'_\varrho x'_\varrho\]
ein Linearfactor einer analogen Determinante \(\Theta'\) ist. Diese geht aus \(\Theta\) hervor, indem man für je \(r\) conjugirte Classen \((\alpha),\penalty300  (\beta),\penalty300  (\gamma),\penalty300  \cdots\), die sich zu einer Classe \((\varrho)'\) vereinigen, \(x_\alpha = x_\beta = x_\gamma = \cdots = x'_\varrho\) setzt. Mithin ist
\[\frac{1}{f'} h'_\varrho \chi'_\varrho = \frac{1}{f} (h_\alpha \chi_\alpha + h_\beta \chi_\beta + h_\gamma \chi_\gamma + \cdots)\]
oder nach \Go{de-q-F91-7-2}{(2.)}\FA{q-F91-7-4}
\[\frac{f}{f'} \chi'_\varrho = \frac{1}{r} (\chi_\alpha + \chi_\beta + \chi_\gamma + \cdots). \tag{4.}\]
Ist \(R\) ein Element einer jener \(r\) Classen, so kann man diese Gleichung auch durch\FA{q-F91-7-5}
\[\frac{f}{f'} \chi'(R) = \frac{1}{h'} \sideset{}{'}\sum\limits_{U} \chi(U^{-1}RU) \tag{5.}\]
ersetzen, wo \(U\) die sämmtlichen \(h'\) Elemente von \(\mathfrak{H}'\) durchläuft. Denn \NFolio{F91}{1008}in dieser Summe von \(h'\) Gliedern kommt jedes der \(r\) Glieder der Summe \Go{de-q-F91-7-4}{(4.)} vor und jedes gleich oft.

Indem man aber gewisse Complexe der Variabeln von \(\Theta\) einander gleich setzt, können auch zwei verschiedene Linearfactoren \(\xi\) und \(\eta\) von \(\Theta\) einander gleich werden. Es können also zwei verschiedene Charaktere \(\chi\) und \(\psi\) denselben Charakter \(\chi'\) erzeugen. Dies tritt in folgendem Falle ein:

Ist \(T\) ein bestimmtes Element von \(\mathfrak{H}'\), so entspricht nach \Go{de-q-F91-7-1}{(1.)} jedem Elemente \(R\) von \(\mathfrak{H}\) ein Element \(R'\) von \(\mathfrak{H}\). Durchläuft \(S\) die Elemente einer Classe \((\alpha)\), so durchläuft auch \(S'\) die Elemente einer Classe \((\beta)\). Daher ist nach Gleichung (5)\Sic{f430}, \Go{de-F91-s5}{§ 5}
\[\sum\limits_{S'} (\chi(E)\chi(A'S') - \chi(A')\chi(S')) = 0.\]
Setzt man also
\[\chi(R') = \chi(T^{-1}RT) = \psi(R),\]
so ist, weil \(A'S' = (AS)'\) ist,
\[\sum\limits_{S} (\psi(E)\psi(AS) - \psi(A)\psi(S)) = 0.\]
Aus dieser Relation, die mit der Gleichung \Go{de-q-F91-2-6}{(6.)}, \Go{de-F91-s2}{§ 2} identisch ist, folgt aber, dass \(\psi(R)\) ein Charakter ist. Zwei solche Charaktere sollen \emph{conjugirt} (in Bezug auf \(\mathfrak{H}'\)) genannt werden. Führt die Substitution \(T\) nicht jede der alten Classen in sich selbst über, so kann man den Charakter \(\chi\) so wählen, dass \(\psi\) davon verschieden ist. Denn wenn etwa \(A\) und \(A'\) verschiedene Classen repraesentiren, so kann nicht für jeden Werth von \(\varkappa\) \(\chi^{(\varkappa)}(A) = \chi^{(\varkappa)}(A')\) sein. Wählt man \(\varkappa\) so, dass diese Gleichung nicht besteht, und setzt dann \(\chi^{(\varkappa)} = \chi\), so ist \(\psi(A) = \chi(A')\) von \(\chi(A)\) verschieden, also ist \(\psi\) ein anderer Charakter als \(\chi\).

Zwei conjugirte Charaktere unterscheiden sich nur durch die Anordnung der \(k\) Grössen \(\chi_0,\penalty300  \chi_1,\penalty300  \cdots \chi_{k-1}\). Nun ist aber nach Formel \Go{de-q-F91-5-10}{(10.)}, \Go{de-F91-s5}{§ 5}\FA{q-F91-7-6}
\[\sum\limits_{R} \chi(R^{-1})\chi(R) = \frac{hf}{e}, \tag{6.}\]
also ist auch
\[\sum\limits_{R} \psi(R^{-1})\psi(R) = \sum\limits_{R'} \chi(R'^{-1})\chi(R') = \frac{hf}{e},\]
weil \(R'\) zugleich mit \(R\) alle Elemente von \(\mathfrak{H}\) durchläuft. Für zwei conjugirte Charaktere hat daher, weil \(f = \chi(E) = \psi(E)\) ist, auch die Zahl \(g = ef\), der Exponent des Linearfactors \(\xi\) in \(\Theta\), denselben Werth.

Zwei conjugirte Charaktere \(\chi\) und \(\psi\) erzeugen denselben neuen Charakter \(\chi'\). Denn es ist\FA{q-F91-7-7}
\[\frac{h'f}{f'} \chi'(R) = \sideset{}{'}\sum\limits_{U} \chi(U^{-1}RU) = \sideset{}{'}\sum\limits_{U} \psi(U^{-1}RU). \tag{7.}\] \NFolio{F91}{1009}Die letzte Summe ist nämlich gleich \(\sideset{}{'}\sum \chi((UT)^{-1}R(UT))\), unterscheidet sich also von der ersten nur durch die Reihenfolge der Summanden, da \(UT\) zugleich mit \(U\) alle Elemente von \(\mathfrak{H}'\) durchläuft.

Umgekehrt müssen zwei Charaktere \(\chi\) und \(\psi\), die denselben Charakter \(\chi'\) erzeugen, stets conjugirt sein. Es muss also, wenn die Gleichung \Go{de-q-F91-7-7}{(7.)} besteht, ein solches Element \(T\) in \(\mathfrak{H}'\) geben, dass \(\psi(R) = \chi(T^{-1}RT)\) ist für jedes Element \(R\) von \(\mathfrak{H}\). Denn aus jener Gleichung folgt
\[\sideset{}{'}\sum\limits_{U} \sum\limits_{R} \chi(U^{-1}RU)\psi(R^{-1}) = \sideset{}{'}\sum\limits_{U} \sum\limits_{R} \psi(U^{-1}RU)\psi(R^{-1}).\]
Sei \(U\) ein bestimmtes Element von \(\mathfrak{H}'\). Ist dann \(\psi(U^{-1}RU) = \psi(R)\) für jedes Element \(R\) von \(\mathfrak{H}\), so ist nach \Go{de-q-F91-7-6}{(6.)} \(\sum\limits_{R} \psi(U^{-1}RU)\psi(R^{-1})\) eine positive von Null verschiedene Grösse. Dieser Bedingung genügt jedes Element \(U\) von \(\mathfrak{H}'\), das in \(\mathfrak{H}\) enthalten ist. Ist sie aber nicht erfüllt, so ist \(\psi(U^{-1}RU) = \vartheta(R)\) ein von \(\psi(R)\) verschiedener Charakter, und mithin verschwindet diese Summe nach Gleichung \Go{de-q-F91-5-10}{(10.)}, \Go{de-F91-s5}{§ 5}. Die rechte Seite der letzten Gleichung hat also einen von Null verschiedenen Werth, und mithin auch die Summe auf der linken Seite. Nun ist aber, falls wieder \(U\) ein bestimmtes Element von \(\mathfrak{H}'\) und \(R\) ein veränderliches Element von \(\mathfrak{H}\) ist, \(\chi(U^{-1}RU) = \vartheta(R)\) ein Charakter. Ist dieser von \(\psi(R)\) verschieden, so ist \(\sum\limits_{R} \chi(U^{-1}RU)\psi(R^{-1}) = 0\). Mithin kann \(\vartheta\) nicht für jedes \(U\) von \(\psi\) verschieden sein, es muss also ein Element \(U = T\) geben, für das \(\chi(T^{-1}RT) = \psi(R)\) ist, und folglich sind \(\chi\) und \(\psi\) conjugirte Charaktere.

In der Summe \Go{de-q-F91-7-5}{(5.)} finden sich alle mit \(\chi\) conjugirten Charaktere und jeder gleich oft. Denn diejenigen Elemente \(U\) von \(\mathfrak{H}'\), die der Gleichung \(\chi(U^{-1}RU) = \chi(R)\) für jedes Element \(R\) von \(\mathfrak{H}\) genügen, bilden eine in \(\mathfrak{H}'\) enthaltene Gruppe, die \(\mathfrak{H}\) enthält. Daher ist die Anzahl \(s\) der Charaktere \(\chi^{(\varkappa)},\penalty300  \chi^{(\lambda)},\penalty300  \chi^{(\mu)},\penalty300  \cdots\) die mit \(\chi\) conjugirt sind, ein Divisor von \(\frac{h'}{h}\), und man kann jene Gleichung auch auf die Form\FA{q-F91-7-8}
\[\frac{f}{f'} \chi' = \frac{1}{s} (\chi^{(\varkappa)} + \chi^{(\lambda)} + \chi^{(\mu)} + \cdots) \tag{8.}\]
bringen. Die Formeln \Go{de-q-F91-7-4}{(4.)} und \Go{de-q-F91-7-8}{(8.)} stellen die beiden verschiedenen Arten vor Augen, wie man sich die Entstehung der neuen Charaktere, die ich die \emph{relativen Charaktere} von \(\mathfrak{H}\) in Bezug auf \(\mathfrak{H}'\) nennen will, aus den alten denken kann.

Wenn beim Übergange von \(\Theta\) zu \(\Theta'\) mehrere verschiedene lineare Factoren \(\xi,\penalty300  \eta,\penalty300  \cdots\) von \(\Theta\) einander gleich werden, so entsprechen sie conjugirten Charakteren \(\chi,\penalty300  \psi,\penalty300  \cdots\) und umgekehrt. Daher haben die Potenzen von \(\xi,\penalty300  \eta,\penalty300  \cdots\), die in \(\Theta\) aufgehen, alle denselben Exponenten \(g\). \NFolio{F91}{1010}Der Exponent \(g'\) der Potenz, in welcher der entsprechende Linearfactor \(\xi'\) in \(\Theta'\) enthalten ist, ist folglich
\[g' = sg. \tag{9.}\]
Daher kann man etwa \(f' = sf\), \(e' = e\) setzen. Während nun, wie oben erwähnt, \(g\) ein Quadrat ist, braucht \(g'\) nicht ein Quadrat zu sein. Daraus erklärt es sich, dass der Beweis für jenen Satz mit den bisher benutzten Mitteln allein nicht geführt werden kann.

Die relativen Charaktere von \(\mathfrak{H}\) haben für die Gruppe \(\mathfrak{H}'\) selbst eine einfache Bedeutung. Die neuen Classen, in die ich die Elemente von \(\mathfrak{H}\) getheilt habe, sind auch Classen von \(\mathfrak{H}'\), weil \(\mathfrak{H}\) eine invariante Untergruppe von \(\mathfrak{H}'\) ist. Da ich jetzt von den alten Classen und der Function \(\Theta\) keinen Gebrauch mehr mache, will ich die Bezeichnung durchgehend ändern, und das, was ich bisher \(k'\) und \(\Theta'\) genannt habe, mit \(k\) und \(\Theta\) bezeichnen, die neuen Classen selbst mit \((0), (1) \cdots (k-1)\), die ihnen entsprechenden Variabeln mit \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\). Dagegen sei jetzt \(k'\) die Anzahl der Classen von \(\mathfrak{H}'\). Dann enthalten die Classen \((k),\penalty300  (k+1),\penalty300  \cdots (k'-1)\) kein Element von \(\mathfrak{H}\). Die der Gruppe \(\mathfrak{H}'\) entsprechende Determinante \Go{de-q-F91-5-14}{(14.)}, \Go{de-F91-s5}{§ 5} des Grades \(h'\) sei
\[\Theta' = |x_{P,Q}| = |x_{PQ^{-1}}|,\]
wo \(P\) und \(Q\) die \(h' = nh\) Elemente von \(\mathfrak{H}'\) in derselben Reihenfolge durchlaufen. Zerfällt \(\mathfrak{H}' \pmod{\mathfrak{H}}\) in die \(n\) Complexe
\[\mathfrak{H}' = \mathfrak{H} + \mathfrak{H}T + \mathfrak{H}U + \cdots,\]
so ordne ich die Zeilen und Spalten jener Determinante so, dass \(P\) zuerst die \(h\) Elemente von \(\mathfrak{H}\) durchläuft, dann die \(h\) Elemente von \(\mathfrak{H}T\), dann die von \(\mathfrak{H}U\), u. s. w. Setzt man nun in \(\Theta'\) \(x_k = \cdots = x_{k'-1} = 0\), so bleiben nur die \(k\) Variabeln \(x_R\) übrig, deren Index \(R\) ein Element von \(\mathfrak{H}\) ist.

In den ersten \(h\) Zeilen bleiben nur die Elemente der ersten \(h\) Spalten, und diese bilden die Determinante \(h\)\textsuperscript{ten} Grades
\[\Theta = |x_{R,S}| = |x_{RS^{-1}}|,\]
wo \(R\) und \(S\) die Elemente von \(\mathfrak{H}\) durchlaufen. In den folgenden \(h\) Zeilen bleiben nur die Elemente \(x_{RT,ST} = x_{RT(ST)^{-1}} = x_{RS^{-1}}\), die in den Spalten \(h + 1\) bis \(2h\) stehen, und diese bilden wieder die Determinante \(\Theta\), u. s. w. Daher wird, wenn man \(x_k = \cdots x_{k'-1} = 0\)\Sic{f431} setzt,\FA{q-F91-7-10}
\[\Theta' = \Theta^n. \tag{10.}\]
Nun sind aber die Coefficienten der linearen Factoren von \(\Theta\) die relativen Charaktere \(\chi_0,\penalty300  \chi_1,\penalty300  \cdots \chi_{k-1}\) von \(\mathfrak{H}\), und die der linearen Factoren von \(\Theta'\) die Charaktere von \(\mathfrak{H}'\). In jedem Charakter \(\chi_0,\penalty300  \cdots \chi_{k-1},\penalty300  \chi_k,\penalty300  \cdots \chi_{k'-1}\) von \(\mathfrak{H}'\) bilden also die ersten \(k\) Werthe \(\chi_0, \cdots \chi_{k-1}\) (von einem gemeinsamen \NFolio{F91}{1011}Factor \(f\) abgesehen) einen relativen Charakter von \(\mathfrak{H}\), und umgekehrt lässt sich jeder relative Charakter von \(\mathfrak{H}\), \(\chi_0, \cdots \chi_{k-1}\), auf eine oder mehrere Arten durch Hinzufügung passender Werthe \(\chi_k, \cdots \chi_{k'-1}\) zu einem Charakter von \(\mathfrak{H}'\) ergänzen.

\Head{\SecMark{F91-s8}{§ 8}§ 8.}
Ich will nun die Theorie der Gruppencharaktere an einigen Beispielen erläutern. Die geraden Permutationen von 4 Symbolen bilden eine Gruppe \(\mathfrak{H}\) der Ordnung \(h = 12\). Ihre Elemente zerfallen in 4 Classen, die Elemente der Ordnung 2 bilden eine zweiseitige Classe \((1)\), die der Ordnung 3 zwei inverse Classen \((2)\) und \((3) = (2')\). Sei \(\varrho\) eine primitive cubische Wurzel der Einheit.

\Center{Tetraeder. \(h = 12\).}
\FitTab{\begin{tabular}{c|cccc|c} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(2)}\) & \(\chi^{(3)}\) & \(h_\alpha\) \\ \hline \(\chi_0\) & \(1\) & \(3\) & \(1\) & \(1\) & \(1\) \\ \(\chi_1\) & \(1\) & \(-1\) & \(1\) & \(1\) & \(3\) \\ \(\chi_2\) & \(1\) & \(0\) & \(\varrho\) & \(\varrho^2\) & \(4\) \\ \(\chi_3\) & \(1\) & \(0\) & \(\varrho^2\) & \(\varrho\) & \(4\) \end{tabular}}

Die Werthe von \(\chi_0\) sind zugleich die von \(f = e\).

Alle Permutationen von 4 Symbolen bilden eine Gruppe \(\mathfrak{H}'\) der Ordnung \(h' = 24\), von der \(\mathfrak{H}\) eine invariante Untergruppe ist. Die Classen \((2)\) und \((3)\) sind conjugirt und vereinigen sich zu einer Classe \((2)'\). Ebenso sind die Charaktere \(\chi^{(2)}\) und \(\chi^{(3)}\) conjugirt. Die relativen Charaktere sind

\FitTab{\begin{tabular}{c|ccc|c} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(2)}\) & \(h_\alpha\) \\ \hline \(\chi_0\) & \(1\) & \(3\) & \(2\) & \(1\) \\ \(\chi_1\) & \(1\) & \(-1\) & \(2\) & \(3\) \\ \(\chi_2\) & \(1\) & \(0\) & \(-1\) & \(8\) \end{tabular}}

\noindent Um diese Tabelle zu erhalten, addire man nach Formel \Go{de-q-F91-7-8}{(8)}, \Go{de-F91-s7}{§ 7} in der vorigen die beiden letzten Spalten, und behalte von den beiden letzten Zeilen, die dann einander gleich werden, nur die eine bei. Oder man nehme nach Formel \Go{de-q-F91-7-4}{(4)}, \Go{de-F91-s7}{§ 7} aus den Elementen der beiden letzten Zeilen das arithmetische Mittel, und behalte von den beiden letzten Spalten nur die eine bei. Um ganze Zahlen zu erhalten, multiplicire man noch die Elemente der letzten Spalte mit \(f' = 2\). Für die beiden ersten Charaktere ist \(e = f = \chi_0\), für den letzten aber \(e = 1\), \(f = 2\), also ist \(g = 2\) kein Quadrat.

In der Gruppe \(\mathfrak{H}'\) bilden die geraden Permutationen der Ordnung 2 eine Classe \((1)\), die ungeraden eine Classe \((2)\), die Permutationen \NFolio{F91}{1012}der Ordnungen 3 und 4 je eine Classe \((3)\) und \((4)\). Jede der 5 Classen ist eine zweiseitige. Die Classen \((2)\) und \((4)\) enthalten die ungeraden Permutationen, die Classen \((0)\), \((1)\) und \((3)\) enthalten die geraden und bilden zusammen die Gruppe \(\mathfrak{H}\).

\Center{Octaeder. \(h = 24\).}
\FitTab{\begin{tabular}{c|ccccc|c} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(2)}\) & \(\chi^{(3)}\) & \(\chi^{(4)}\) & \(h_\alpha\) \\ \hline \(\chi_0\) & \(1\) & \(3\) & \(3\) & \(2\) & \(1\) & \(1\) \\ \(\chi_1\) & \(1\) & \(-1\) & \(-1\) & \(2\) & \(1\) & \(3\) \\ \(\chi_2\) & \(1\) & \(1\) & \(-1\) & \(0\) & \(-1\) & \(6\) \\ \(\chi_3\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(1\) & \(8\) \\ \(\chi_4\) & \(1\) & \(-1\) & \(1\) & \(0\) & \(-1\) & \(6\) \end{tabular}}

Für jeden Charakter ist \(e = f = \chi_0\).

2. Die Permutationen von 5 Symbolen bilden eine Gruppe \(\mathfrak{H}'\) der Ordnung \(h' = 120\), die geraden allein eine Gruppe \(\mathfrak{H}\) der Ordnung \(h = 60\). Die Elemente von \(\mathfrak{H}'\) zerfallen in 7 Classen. Die Elemente der Ordnung 3, 4, 5, 6 bilden je eine Classe \((3)\), \((4)\), \((5)\), \((6)\). Von den Permutationen der Ordnung 2 bilden die geraden die Classe \((1)\), die ungeraden die Classe \((2)\). Die Classen \((2)\), \((4)\) und \((6)\) enthalten die ungeraden Permutationen, die übrigen enthalten die geraden und bilden zusammen die Untergruppe \(\mathfrak{H}\). Jede der 7 Classen ist eine zweiseitige. Betrachtet man \(\mathfrak{H}\) für sich, so zerfällt die Classe \((5)\) von \(\mathfrak{H}'\) in 2 Classen. Daher sollen die 5 Classen von \(\mathfrak{H}\) mit \((0)\), \((1)\), \((3)\), \((4)\), \((5)\) bezeichnet werden, wo \((4)\) und \((5)\) die Elemente der Ordnung 5 enthalten. Sowohl in \(\mathfrak{H}\), wie in \(\mathfrak{H}'\) ist jede Classe eine zweiseitige.

\Center{Icosaeder. \(h = 60\).}
\FitTab{\begin{tabular}{c|ccccc|c} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(3)}\) & \(\chi^{(4)}\) & \(\chi^{(5)}\) & \(h_\alpha\) \\ \hline \(\chi_0\) & \(1\) & \(5\) & \(4\) & \(3\) & \(3\) & \(1\) \\ \(\chi_1\) & \(1\) & \(1\) & \(0\) & \(-1\) & \(-1\) & \(15\) \\ \(\chi_3\) & \(1\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(20\) \\ \(\chi_4\) & \(1\) & \(0\) & \(-1\) & \(\frac{1}{2}(1+\sqrt{5})\) & \(\frac{1}{2}(1-\sqrt{5})\) & \(12\) \\ \(\chi_5\) & \(1\) & \(0\) & \(-1\) & \(\frac{1}{2}(1-\sqrt{5})\) & \(\frac{1}{2}(1+\sqrt{5})\) & \(12\) \end{tabular}}

Hier ist stets \(e = f = \chi_0\). Die relativen Charaktere in Bezug auf \(\mathfrak{H}'\) aber sind

\FitTab{\begin{tabular}{c|cccc|c} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(3)}\) & \(\chi^{(5)}\) & \(h_\alpha\) \\ \hline \(\chi_0\) & \(1\) & \(5\) & \(4\) & \(6\) & \(1\) \\ \(\chi_1\) & \(1\) & \(1\) & \(0\) & \(-2\) & \(15\) \\ \(\chi_3\) & \(1\) & \(-1\) & \(1\) & \(0\) & \(20\) \\ \(\chi_5\) & \(1\) & \(0\) & \(-1\) & \(1\) & \(24\) \end{tabular}}

\noindent Hier ist \(e^{(5)} = 3\), \(f^{(5)} = 6\), also \(g^{(5)} = 18\) kein Quadrat. Endlich ergiebt sich für die Gruppe \(\mathfrak{H}'\):

\NFolio{F91}{1013}\Center{\(h = 120\)}
\FitTab{\begin{tabular}{c|ccccccc|c} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(2)}\) & \(\chi^{(3)}\) & \(\chi^{(4)}\) & \(\chi^{(5)}\) & \(\chi^{(6)}\) & \(h_\alpha\) \\ \hline \(\chi_0\) & \(1\) & \(5\) & \(5\) & \(4\) & \(4\) & \(6\) & \(1\) & \(1\) \\ \(\chi_1\) & \(1\) & \(1\) & \(1\) & \(0\) & \(0\) & \(-2\) & \(1\) & \(15\) \\ \(\chi_2\) & \(1\) & \(1\) & \(-1\) & \(2\) & \(-2\) & \(0\) & \(-1\) & \(10\) \\ \(\chi_3\) & \(1\) & \(-1\) & \(-1\) & \(1\) & \(1\) & \(0\) & \(1\) & \(20\) \\ \(\chi_4\) & \(1\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(0\) & \(-1\) & \(30\) \\ \(\chi_5\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(-1\) & \(1\) & \(1\) & \(24\) \\ \(\chi_6\) & \(1\) & \(1\) & \(-1\) & \(-1\) & \(1\) & \(0\) & \(-1\) & \(20\) \end{tabular}}

Auch für die symmetrische Gruppe \(n\)\textsuperscript{ten} Grades \(\mathfrak{H}\) sind alle Charaktere ganze rationale Zahlen. Der Grund davon liegt darin, dass \(R\) und \(R^a\) stets in \(\mathfrak{H}\) conjugirt sind, wenn \(a\) zur Ordnung von \(R\) theilerfremd ist.

\Head{\SecMark{F91-s9}{§ 9}§ 9.}
Um noch ein allgemeineres Beispiel durchzuführen, wähle ich die Gruppe \(\mathfrak{H}\) der Ordnung
\[h = \frac{1}{2} p(p^2 - 1), \tag{1.}\]
die von den linearen Substitutionen\FA{q-F91-9-2}
\[y \equiv \frac{\gamma + \delta x}{\alpha + \beta x} \pmod{p} \tag{2.}\]
der Determinante
\[\alpha\delta - \beta\gamma \equiv 1 \pmod{p} \tag{3.}\]
gebildet wird, falls \(p\) eine ungerade Primzahl bedeutet. Ihre Eigenschaften, die hier in Betracht kommen, sind am ausführlichsten von \textsc{Gierster}, \emph{Die Untergruppen der \textsc{Galois}'schen Gruppe der Modulargleichungen für den Fall eines primzahligen Transformationsgrades,} Math. Ann. Bd. 18, S. 319 abgeleitet. Dieser interessanten und wichtigen Arbeit entnehme ich die folgenden Resultate:

Die \(h\) Elemente der Gruppe \(\mathfrak{H}\) zerfallen in
\[k = \frac{1}{2}(p - 1) + 3 \tag{4.}\]
Classen conjugirter Elemente. Die von dem Elemente \(E\) gebildete Hauptclasse möge nicht, wie in der allgemeinen Theorie, mit \((0)\), sondern mit \((\lambda)\) bezeichnet werden. Die Elemente der Ordnung \(p\) bilden zwei Classen, die ich auch nicht mit Ziffern, sondern mit den Buchstaben \((\mu)\) und \((\nu)\) bezeichnen werde. Seien \(P\) und \(Q\) zwei nicht conjugirte Elemente der Ordnung \(p\). Ist \(a\) ein quadratischer Rest von \(p\) und \(b\) ein Nichtrest, so ist \(P^a\) mit \(P\) conjugirt, \(P^b\) nicht. Ist daher \(p \equiv 3 \pmod{4}\), so sind \((\mu)\) und \((\nu)\) inverse Classen, und man kann \(Q = P^{-1}\) wählen. Ist aber \(p \equiv 1 \pmod{4}\), so sind \(P\) und \(P^{-1}\) conjugirt, \NFolio{F91}{1014}ebenso \(Q\) und \(Q^{-1}\), also ist jede dieser beiden Classen eine zweiseitige.

Die Ordnung jedes anderen Elementes der Gruppe ist ein Divisor von \(\frac{1}{2}(p - 1)\) oder von \(\frac{1}{2}(p + 1)\). Es giebt ein Element \(R\) der Ordnung \(\frac{1}{2}(p - 1)\) und ein Element \(S\) der Ordnung \(\frac{1}{2}(p + 1)\). Unter den Potenzen von \(R\) sind je zwei mit entgegengesetzten Exponenten \(R^a\) und \(R^{-a}\) conjugirt, ebenso unter den Potenzen von \(S\). Dagegen repraesentiren, je nachdem \(p \equiv 1\) oder \(3 \pmod{4}\) ist,\FA{q-F91-9-5}
\[\begin{gathered} R, \; R^2, \cdots R^{\frac{p-1}{4}} \left(\text{bez. } R^{\frac{p-3}{4}}\right), \\ S, \; S^2, \cdots S^{\frac{p-1}{4}} \left(\text{bez. } S^{\frac{p+1}{4}}\right) \end{gathered} \tag{5.}\]
\(\frac{1}{2}(p - 1)\) verschiedene Classen. Fügt man dazu noch die drei Elemente \(E\), \(P\) und \(Q\), so hat man für jede der \(k\) Classen einen und nur einen Repraesentanten. Jede Classe ist eine zweiseitige. Nur wenn \(p \equiv 3 \pmod{4}\) ist, sind \((\mu)\) und \((\nu)\) inverse Classen. Nachdem \(R\) und \(S\) in irgend einer bestimmten Weise gewählt sind, möge die Zahl \(\pm a \pmod{\frac{1}{2}(p - 1)}\) der Index der durch \(R^a\) oder \(R^{-a}\) repraesentirten Classe genannt werden, und ebenso die Zahl \(\pm b \pmod{\frac{1}{2}(p + 1)}\) der Index der durch \(S^b\) oder \(S^{-b}\) repraesentirten Classe.

Für je zwei conjugirte Substitutionen \Go{de-q-F91-9-2}{(2.)} hat die Zahl
\[\varkappa \equiv \frac{1}{2}(\alpha + \delta) \pmod{p} \tag{6.}\]
abgesehen vom Vorzeichen denselben Werth, also auch die beiden Wurzeln jeder der beiden Congruenzen\FA{q-F91-9-7}
\[x^2 \pm 2\varkappa x + 1 \equiv 0 \pmod{p}. \tag{7.}\]
Daher nenne ich \(\pm\varkappa\) die \emph{Invariante} der Classe, der die Substitution \Go{de-q-F91-9-2}{(2.)} angehört. Haben umgekehrt zwei Substitutionen dieselbe Invariante \(\pm\varkappa\), so sind sie conjugirt, ausser wenn \(\varkappa \equiv \pm 1\) ist. Die Substitutionen der Invariante \(\varkappa \equiv \pm 1\) zerfallen in drei Classen nach dem quadratischen Charakter \(\pmod{p}\) der Zahlen, die durch die Form
\[\frac{1}{2}(\alpha + \delta)(\beta x^2 + (\alpha - \delta)xy - \gamma y^2) \tag{8.}\]
dargestellt werden. Sind diese alle durch \(p\) theilbar, so ist \(\beta \equiv \gamma \equiv 0\), \(\alpha \equiv \delta \equiv \pm 1\), und wir erhalten die Hauptclasse \((\lambda)\). Sind sie nicht alle durch \(p\) theilbar, so sind die Zahlen, die durch die Form darstellbar und zu \(p\) theilerfremd sind, entweder alle Reste oder alle Nichtreste von \(p\). Im ersten Falle ist \(\varkappa\beta\) Rest, und falls \(\beta \equiv 0\) ist, \(-\varkappa\gamma\) Rest. Diese Classe möge \((\mu)\) heissen. Im zweiten Falle ist \(\varkappa\beta\) Nichtrest, und falls \(\beta = 0\) ist, \(-\varkappa\gamma\) Nichtrest. Diese Classe möge \((\nu)\) heissen. Ist aber \(\varkappa\) von \(\pm 1\) verschieden, so giebt es nur eine Classe der Invariante \NFolio{F91}{1015}\(\pm\varkappa\), sie möge mit \((\varkappa)\) oder auch mit \((\pm\varkappa)\) bezeichnet werden \(\left(\varkappa = 0,\penalty300  2,\penalty300  3,\penalty300  \cdots \frac{p-1}{2}\right)\). Setzt man
\[\varepsilon_\varkappa = \left(\frac{\varkappa^2 - 1}{p}\right), \qquad \varepsilon_0 = \varepsilon = \left(\frac{-1}{p}\right), \qquad \varepsilon_1 = 0, \tag{9.}\]
so ergeben sich für die Anzahl der Elemente jeder dieser \(k\) Classen die Formeln\FA{q-F91-9-10}
\[h_\lambda = 1, \quad h_\mu = h_\nu = \frac{1}{2}(p^2 - 1), \quad h_0 = \frac{1}{2} p(p + \varepsilon), \quad h_\varkappa = p(p + \varepsilon_\varkappa). \tag{10.}\]

Die Elemente der Classen \((\mu)\) und \((\nu)\) haben alle die Ordnung \(p\). Die Classe \((0)\) besteht aus allen Elementen von \(\mathfrak{H}\), deren Ordnung gleich \(2\) ist. Ihr etwas abweichendes Verhalten gegen die anderen Classen \((\varkappa)\) erklärt sich daraus: Ist \(A\) ein Element der Classe \((\varkappa)\), so sind \(A\) und \(A^{-1}\) zwar conjugirt aber verschieden. Ist aber \(\varkappa = 0\), so sind diese beiden Elemente gleich. Hat \(R^a\) nicht die Ordnung \(2\) (oder \(1\)), so sind die \(\frac{1}{2}(p - 1)\) Potenzen von \(R\) die einzigen Elemente von \(\mathfrak{H}\), die mit \(R^a\) vertauschbar sind. Mit der Gruppe dieser Potenzen ist aber noch ein Element \(T\) der Ordnung \(2\) vertauschbar, das der Bedingung \(T^{-1}RT = R^{-1}\) genügt. Das Analoge gilt von \(S^b\). Hat aber \(R^a\) (bez. \(S^b\)) die Ordnung \(2\), so ist ausser den Potenzen von \(R\) auch noch \(T\) mit \(R^a\) vertauschbar.

Ist \(\varkappa^2 - 1\) quadratischer Rest von \(p\), also \(\varepsilon_\varkappa = +1\), so ist die Ordnung eines Elementes der Classe \((\varkappa)\) der Exponent, zu dem \((\varkappa + \sqrt{\varkappa^2 - 1})^2 \pmod{p}\) gehört, also ein Divisor von \(\frac{1}{2}(p - 1)\). Ist aber \(\varkappa^2 - 1\) Nichtrest, also \(\varepsilon_\varkappa = -1\), so ist diese Ordnung der Exponent, zu dem \(x^2\) (modd. \(p, x^2 - 2\varkappa x + 1\)) gehört, also ein Divisor von \(\frac{1}{2}(p + 1)\), demnach in beiden Fällen ein Divisor von \(\frac{1}{2}(p - \varepsilon_\varkappa)\). Umgekehrt ist daher für die Classe, der \(R^a\) angehört, \(\varepsilon_\varkappa = +1\), und für die Classe, der \(S^b\) angehört, \(\varepsilon_\varkappa = -1\). Nach \Go{de-q-F91-9-5}{(5.)} zerfallen die Elemente, deren Ordnung aufgeht in
\[\frac{1}{2}(p - 1), \quad \text{in} \quad \frac{1}{4}(p - \varepsilon) - \frac{1}{2}(1 - \varepsilon) \tag{11.}\]
Classen, und die, deren Ordnung aufgeht in
\[\frac{1}{2}(p + 1), \quad \text{in} \quad \frac{1}{4}(p - \varepsilon) \tag{12.}\]
Classen. Dabei ist das Hauptelement ausgeschlossen. Oder anders zusammengefasst: Es zerfallen die Elemente, deren Ordnung aufgeht in
\[\frac{1}{2}(p - \varepsilon), \quad \text{in} \quad \frac{1}{4}(p - \varepsilon) \tag{13.}\]
Classen, und die, deren Ordnung aufgeht in
\[\frac{1}{2}(p + \varepsilon), \quad \text{in} \quad \frac{1}{4}(p - \varepsilon) - \frac{1}{2}(1 - \varepsilon) \tag{14.}\]
Classen. Ist \(\pm\varkappa\) die Invariante einer Classe, so will ich ihren Index \NFolio{F91}{1016}jetzt so definiren: Sind \(r\) und \(s\) primitive Wurzeln der Congruenzen
\[r^{p-1} \equiv 1, \qquad s^{p+1} \equiv 1 \pmod{p}, \tag{15.}\]
so ist \(r\) reell, und es ist zwar \(s\) imaginär, aber \(s^b + s^{-b}\) reell. Ist nun \(\varepsilon_\alpha = +1\), so hat jede der beiden Congruenzen \Go{de-q-F91-9-7}{(7.)} zwei reelle Wurzeln, \(r^{\pm a}\), \(r^{\frac{1}{2}(p-1) \pm a}\). Dann nenne ich die nach dem Modul \(\frac{1}{2}(p - 1)\) genommene Zahl \(\pm a\) den Index der Classe \((\pm\alpha)\). Ist aber \(\varepsilon_\beta = -1\), so hat jede zwei imaginäre Wurzeln \(s^{\pm b}\), \(s^{\frac{1}{2}(p+1) \pm b}\). Dann nenne ich die nach dem Modul \(\frac{1}{2}(p + 1)\) genommene Zahl \(\pm b\) den Index der Classe \((\pm\beta)\). Diese Definition geht in die obige über, wenn man für \(R\) die Substitution \(y \equiv \frac{rx}{r^{-1}}\), und für \(S\) eine Substitution wählt, die in imaginärer Form \(y \equiv \frac{sx}{s^{-1}}\) lautet. (\textsc{Gierster}, a. a. O. § 3.) Denn sind \(r\) und \(r^{-1}\) die Wurzeln der charakteristischen Gleichung \Go{de-q-F91-9-7}{(7.)} für die Substitution \(R\), so sind \(r^a\) und \(r^{-a}\) die für die Substitution \(R^a\).

\Head{\SecMark{F91-s10}{§ 10}§ 10.}
Drei (verschiedene oder gleiche) Classen mögen \emph{concordant} heissen, wenn zwischen ihren Invarianten \(\alpha,\penalty300  \beta,\penalty300  \gamma\) die Beziehung\FA{q-F91-10-1}
\[\alpha^2 + \beta^2 + \gamma^2 \pm 2\alpha\beta\gamma \equiv 1 \pmod{p} \tag{1.}\]
besteht, sonst \emph{discordant.} Ist z. B. \(\gamma \equiv \pm 1\), so reducirt sich diese Relation auf \(\beta \equiv \pm\alpha\). Ist \(\gamma \equiv 0\), so lautet sie \(\alpha^2 + \beta^2 \equiv 1\). Ich schliesse nun den Fall aus, wo eine der Invarianten gleich \(\pm 1\) ist. Schreibt man die Gleichung \Go{de-q-F91-10-1}{(1.)} in der Form
\[(\alpha^2 - 1)(\beta^2 - 1) \equiv (\alpha\beta \pm \gamma)^2,\]
so folgt daraus\FA{q-F91-10-2}
\[\varepsilon_\alpha = \varepsilon_\beta = \varepsilon_\gamma. \tag{2.}\]
Sind \(\alpha\) und \(\beta\) gegeben, so sind damit concordant\FA{q-F91-10-3}
\[\pm\gamma \equiv \alpha\beta + \sqrt{(\alpha^2 - 1)(\beta^2 - 1)}, \qquad \pm\delta \equiv \alpha\beta - \sqrt{(\alpha^2 - 1)(\beta^2 - 1)}, \tag{3.}\]
und es ist \(\varepsilon_\alpha = \varepsilon_\beta = \varepsilon_\gamma = \varepsilon_\delta\). Ist z. B. \(\beta \equiv \pm\alpha\), so ist \(\pm\gamma \equiv 2\alpha^2 - 1\) und \(\pm\delta \equiv 1\), und mithin ist stets \(\varepsilon_\alpha = \varepsilon_{(2\alpha^2 - 1)}\). Die Ordnungen der Elemente von drei concordanten Classen gehen alle in \(\frac{1}{2}(p - 1)\) auf oder alle in \(\frac{1}{2}(p + 1)\). Sind also \(a,\penalty300  b,\penalty300  c\) ihre Indices, so beziehen sich diese alle auf dieselbe primitive Wurzel \(r\) (oder \(s\)). Ist
\[2\alpha \equiv r^a + r^{-a}, \qquad 2\beta \equiv r^b + r^{-b}, \qquad 2\gamma \equiv r^c + r^{-c},\]
so geht die Congruenz \Go{de-q-F91-10-1}{(1.)} (für das obere Vorzeichen) über in
\[(r^{a+b+c} + 1)(r^{a-b-c} + 1)(r^{-a+b-c} + 1)(r^{-a-b+c} + 1) \equiv 0,\] \NFolio{F91}{1017}ist also identisch mit der Bedingung
\[a \pm b \pm c \equiv 0 \qquad (\text{mod. } \frac{1}{2}(p - 1), \text{ bez. } \frac{1}{2}(p + 1)). \tag{4.}\]
Die Indices der beiden Classen \Go{de-q-F91-10-3}{(3.)} sind folglich
\[c \equiv a + b, \qquad d \equiv a - b. \tag{5.}\]
Ich setze ferner zur Abkürzung
\[2\eta_\varkappa = \left(\frac{-2}{p}\right) \left(\left(\frac{1 + \varkappa}{p}\right) + \left(\frac{1 - \varkappa}{p}\right)\right), \qquad \eta_0 = \left(\frac{-2}{p}\right), \qquad 2\eta_1 = \varepsilon. \tag{6.}\]
Ist \(\varepsilon_\beta = -\varepsilon\), so ist \(\eta_\beta = 0\). Ist aber \(\varepsilon_\alpha = +\varepsilon\), so ist\FA{q-F91-10-7}
\[\eta_\alpha = \left(\frac{-2}{p}\right) \left(\frac{1 + \alpha}{p}\right) = \left(\frac{-2}{p}\right) \left(\frac{1 - \alpha}{p}\right) = (-1)^a \varepsilon. \tag{7.}\]
Denn ist \(\varepsilon = +1\) und \(2\alpha \equiv r^a + r^{-a}\), so ist \(2(\alpha + 1) \equiv (r^{-a} + 1)^2 r^a\), also \(\left(\frac{2}{p}\right) \left(\frac{1 + \alpha}{p}\right) = \left(\frac{r^a}{p}\right) = (-1)^a\). Ist aber \(\varepsilon = -1\) und \(2\alpha \equiv s^a + s^{-a}\), so ist \(2\alpha + 2 \equiv s^a + s^{-a} + 2\). Ist also \(a = 2b\) gerade, so ist \(2\alpha + 2 \equiv (s^b + s^{-b})^2\), also quadratischer Rest, da \(s^b + s^{-b}\) reell ist. Ist umgekehrt \(2\alpha + 2 \equiv 4\beta^2\) quadratischer Rest, so ist \(2\alpha - 2 = 4(\beta^2 - 1)\) Nichtrest, da \(\varepsilon_\alpha = -1\), also \(\alpha^2 - 1 = (\alpha - 1)(\alpha + 1)\) Nichtrest ist. Sind dann \(s^b\) und \(s^{-b}\) die Wurzeln der Congruenz \(x^2 - 2\beta x + 1 \equiv 0\), so ist \(2\beta \equiv s^b + s^{-b}\), also \(s^a + s^{-a} + 2 \equiv (s^b + s^{-b})^2\) oder \(s^a + s^{-a} \equiv s^{2b} + s^{-2b}\). Mithin ist \(a \equiv \pm 2b \pmod{p + 1}\), also \(a\) gerade.

Nun seien \(\alpha,\penalty300  \beta,\penalty300  \gamma\) Zahlen von \(2\) bis \(\frac{1}{2}(p - 1)\). Dann ist
\[h_{000} = \frac{1}{2} h, \qquad h_{00\alpha} = h, \qquad h_{0\alpha\beta} = 2h, \qquad h_{\alpha\beta\gamma} = 4h,\]
falls die drei Classen discordant sind. Sind sie aber concordant, so ist
\[h_{0\alpha\beta} = 2h + \varepsilon p^2(p + \varepsilon), \qquad h_{\alpha\beta\gamma} = 4h + \varepsilon_\alpha p^2(p + \varepsilon_\alpha).\]
Ferner ist
\[\begin{gathered} h_{\lambda\lambda\lambda} = 1, \qquad h_{\lambda\mu\mu} = h_{\lambda\nu\nu} = h_\mu \frac{1}{2}(1 + \varepsilon), \qquad h_{\lambda\mu\nu} = h_\mu \frac{1}{2}(1 - \varepsilon), \\ h_{00\lambda} = \frac{1}{2} p(p + \varepsilon), \qquad h_{\alpha\alpha\lambda} = p(p + \varepsilon_\alpha), \qquad h_{\alpha\beta\lambda} = 0. \\ h_{\mu\mu\mu} = h_{\nu\nu\nu} = h_\mu (\frac{3}{4}(p - \varepsilon) + \frac{1}{2}(p - 1)), \qquad h_{\mu\mu\nu} = h_{\mu\nu\nu} = h_\mu (\frac{1}{4}(p - \varepsilon) - \frac{1}{2}(1 - \varepsilon)). \\ h_{00\mu} = h_{00\nu} = h \frac{1}{2}(1 + \varepsilon), \qquad h_{0\alpha\mu} = h_{0\alpha\nu} = h, \\ h_{\alpha\beta\mu} = h_{\alpha\beta\nu} = 2h, \qquad h_{\alpha\alpha\mu} = h_{\alpha\alpha\nu} = 2h + \varepsilon_\alpha h. \\ h_{0\mu\mu} = h_{0\nu\nu} = h \frac{1}{2}(1 + \varepsilon\eta), \qquad h_{0\mu\nu} = h \frac{1}{2}(1 - \varepsilon\eta), \\ h_{\alpha\mu\mu} = h_{\alpha\nu\nu} = h(1 + \varepsilon\eta_\alpha), \qquad h_{\alpha\mu\nu} = h(1 - \varepsilon\eta_\alpha). \end{gathered}\text{\Sic{f432}\Sic{f433}}\]

Den Weg, auf dem ich diese Zahlen berechnet habe, will ich nur kurz andeuten: Um \(\frac{h_{0\alpha\beta}}{h_0}\) zu erhalten, nehme man eine bestimmte Substitution der Classe \((0)\) und setze sie mit allen Substitutionen der Classe \((\alpha)\) zusammen,
\[\begin{pmatrix} 0 & 1 \\ -1 & 0 \end{pmatrix} \begin{pmatrix} \xi & \eta \\ \zeta & 2\alpha - \xi \end{pmatrix} = \begin{pmatrix} \zeta & 2\alpha - \xi \\ -\xi & -\eta \end{pmatrix}.\] \NFolio{F91}{1018}Damit die zusammengesetzte Substitution der Classe \((\beta)' = (\beta)\) angehöre, muss sein
\[\zeta - \eta \equiv \pm 2\beta, \qquad \xi(2\alpha - \xi) - \eta\zeta \equiv 1,\]
also
\[(\xi - \alpha)^2 + (\eta \pm \beta)^2 \equiv \alpha^2 + \beta^2 - 1.\]
Ist \(\beta\) von Null verschieden, so ist die Anzahl der Lösungen dieser beiden Congruenzen doppelt so gross, wie die der Congruenz \(\xi^2 + \eta^2 \equiv \omega\), wo \(\omega \equiv \alpha^2 + \beta^2 - 1\) ist. Ist \(\omega\) von Null verschieden, so ist diese Anzahl \(p - \varepsilon\). Ist aber \(\omega \equiv 0\), sind also \((0),\penalty300  (\alpha),\penalty300  (\beta)\) concordante Classen, so ist sie \(p - \varepsilon + \varepsilon p\). Da nun \(h_0 = \frac{1}{2} p(p + \varepsilon)\) ist, so ist \(h_{0\alpha\beta} = 2h\), ausser wenn \(\alpha^2 + \beta^2 \equiv 1\) ist, dann aber \(h_{0\alpha\beta} = 2h + \varepsilon p^2(p + \varepsilon)\).

Die Gruppe \(\mathfrak{H}\) kann zu einer Gruppe der Ordnung \(2h\) erweitert werden, worin \(P\) und \(Q\) conjugirte Elemente sind. Sie hat also einen Isomorphismus in sich, durch den die Classen \((\mu)\) und \((\nu)\) in einander übergeführt werden. Daher ergeben sich für die Classe \((\mu)\) dieselben Beziehungen, wie für \((\nu)\). Z. B. ist \(h_{\mu\nu\nu} = h_{\nu\mu\mu}\). Nach den Formeln \Go{de-q-F91-9-10}{(10.)}, \Go{de-F91-s9}{§ 9} ist \(h_{\lambda\mu\nu} = h_\mu \frac{1}{2}(1 - \varepsilon)\). Um nun \(\frac{1}{h_\mu}(h_{\mu\nu\mu} + h_{\mu\nu\nu} + h_{\mu\nu\lambda})\) zu finden, nehme man eine bestimmte Substitution der Classe \((\mu)\), setze sie mit allen Substitutionen von \((\nu)\) zusammen
\[\begin{pmatrix} 0 & 1 \\ -1 & 2 \end{pmatrix} \begin{pmatrix} \xi & \eta \\ \zeta & 2 - \xi \end{pmatrix}\]
und setze die Invariante der zusammengesetzten Substitution gleich \(\pm 1\), so ergeben sich die Gleichungen
\[\zeta - \eta + 4 - 2\xi \equiv \pm 2, \qquad 2\xi - \xi^2 - \eta\zeta \equiv 1.\]
Nimmt man das untere Zeichen, so erhält man durch Elimination von \(\xi\)
\[(\eta + \zeta + 4)^2 \equiv 16\eta.\]
Diese Congruenz hat keine zulässige Lösung. Denn \(\eta\) soll Nichtrest sein, und falls \(\eta = 0\) ist, soll \(-\zeta\) Nichtrest sein. Nimmt man das obere Zeichen, so ergiebt sich \((\eta + \zeta)^2 \equiv 0\), also \(\eta \equiv -\zeta\). Daher kann für \(\eta\) jeder Nichtrest gesetzt werden, und man erhält \(\frac{1}{2}(p - 1)\) Lösungen. Mithin ist \(2h_{\mu\mu\nu} + h_\mu \frac{1}{2}(1 - \varepsilon) = h_\mu \frac{1}{2}(p - 1)\), also
\[h_{\mu\mu\nu} = h_\mu (\frac{1}{4}(p - \varepsilon) - \frac{1}{2}(1 - \varepsilon)).\]

Zur Bestimmung der Charaktere der Gruppe \(\mathfrak{H}\) hat man demnach die folgenden Gleichungen zu lösen. Ich setze zur Abkürzung
\[\begin{aligned} x & = \chi_0 + 2\sum \chi_\varkappa + \chi_\mu + \chi_\nu, \\ y & = \eta_0 \chi_0 + 2\sum \eta_\varkappa \chi_\varkappa + \eta_1(\chi_\mu + \chi_\nu), \end{aligned}\]
wo \(\varkappa = 2,\penalty300  3,\penalty300  \cdots \frac{1}{2}(p - 1)\) ist. Seien \(\alpha\) und \(\beta\) Zahlen der Reihe \(0,\penalty300  2,\penalty300  3,\penalty300  \cdots \frac{1}{2}(p - 1)\).

\NFolio{F91}{1019}1) Ist \(\alpha\) von \(\beta\) verschieden und \(\varepsilon_\beta = -\varepsilon_\alpha\),
\[p\chi_\alpha \chi_\beta = fx.\]

2) Ist aber \(\varepsilon_\beta = +\varepsilon_\alpha\)
\[\frac{p(p + \varepsilon_\alpha)}{f} \chi_\alpha \chi_\beta = x(p - \varepsilon_\alpha) + \varepsilon_\alpha p(\chi_\gamma + \chi_\delta),\]
wo \(\gamma\) und \(\delta\) durch \Go{de-q-F91-10-3}{(3.)} bestimmt sind.
\[\begin{aligned} \frac{(p + \varepsilon_\alpha)}{f} \chi_\alpha \chi_\mu & = x + \varepsilon_\alpha \chi_\alpha + \eta_\alpha(\chi_\mu - \chi_\nu), \\ \frac{(p + \varepsilon_\alpha)}{f} \chi_\alpha \chi_\nu & = x + \varepsilon_\alpha \chi_\alpha + \eta_\alpha(\chi_\nu - \chi_\mu). \end{aligned} \tag{3)}\]
\[\begin{aligned} \frac{p(p + \varepsilon)}{f} \chi_0^2 & = x(p - \varepsilon) + \varepsilon(p - \varepsilon)(\chi_\mu + \chi_\nu) + 2f, \\ \frac{p(p + \varepsilon_\alpha)}{f} \chi_\alpha^2 & = x(p - \varepsilon_\alpha) + \frac{1}{2} \varepsilon_\alpha(p - \varepsilon_\alpha)(\chi_\mu + \chi_\nu) + f + \varepsilon_\alpha p \chi_{(2\alpha^2 - 1)}. \end{aligned} \tag{4)}\]
\[\FA{q-F91-10-5b}\mathopen{}\begin{aligned} \frac{p^2 - 1}{pf} \chi_\mu^2 & = x + \varepsilon y + \frac{f}{p}(1 + \varepsilon) - \frac{1}{p} \left(1 + \frac{\varepsilon}{2}\right)(\chi_\mu + \chi_\nu) + \frac{\varepsilon(p - \varepsilon)}{p}(\chi_\mu - \chi_\nu), \\ \frac{p^2 - 1}{pf} \chi_\nu^2 & = x + \varepsilon y + \frac{f}{p}(1 + \varepsilon) - \frac{1}{p} \left(1 + \frac{\varepsilon}{2}\right)(\chi_\mu + \chi_\nu) + \frac{\varepsilon(p - \varepsilon)}{p}(\chi_\nu - \chi_\mu), \\ \frac{p^2 - 1}{pf} \chi_\mu \chi_\nu & = x - \varepsilon y + \frac{f}{p}(1 - \varepsilon) - \frac{1}{p} \left(1 - \frac{\varepsilon}{2}\right)(\chi_\mu + \chi_\nu). \end{aligned} \tag{5)}\]

I. Ich untersuche zuerst, ob es Lösungen giebt, bei denen \(\chi_\mu\) und \(\chi_\nu\) verschieden sind. Aus 3) folgt \((p + \varepsilon_\alpha)\chi_\alpha = 2f\eta_\alpha\). Ist \(\varepsilon_\alpha = -\varepsilon\), so ist \(\eta_\alpha = 0\), also auch \(\chi_\alpha = 0\). Setzt man also den vorläufig willkürlichen Proportionalitätsfactor \(f = \frac{1}{2}(p + \varepsilon)\), so ist
\[\chi_\alpha = \eta_\alpha \qquad (\alpha = 0, 2, 3, \cdots \frac{1}{2}(p - 1)).\]
Nach 1) ist \(x = 0\). Nach Gleichung \Go{de-q-F91-10-2}{(2.)} ist \(\varepsilon_\alpha = \varepsilon_{(2\alpha^2 - 1)}\). Ist also in 4) \(\varepsilon_\alpha = -\varepsilon\), so ergiebt sich \(\chi_\mu + \chi_\nu = \varepsilon\). Nach 5) ist dann \(y = \frac{1}{2}(p - \varepsilon - 1)\) und \(4\chi_\mu \chi_\nu = 1 - \varepsilon p\), mithin
\[\chi_\mu = \frac{1}{2}(\varepsilon \pm \sqrt{\varepsilon p}), \qquad \chi_\nu = \frac{1}{2}(\varepsilon \mp \sqrt{\varepsilon p}).\]
Dass die beiden erhaltenen Lösungen wirklich allen Gleichungen genügen, z. B. den Gleichungen 2)
\[2\eta_\alpha \eta_\beta = \varepsilon_\alpha(\eta_\gamma + \eta_\delta) \tag{8.}\]
bestätigt man am einfachsten mittelst der Formel \Go{de-q-F91-10-7}{(7.)}, § 9\Sic{f434} und \Go{de-q-F91-10-5b}{(5.)}.

II. Für jede andere Lösung ist \(\chi_\mu = \chi_\nu\). Dadurch vereinfachen sich die Gleichungen beträchtlich, z. B. ist 5) zu ersetzen durch
\[\begin{gathered} \frac{p^2 - 1}{f} \chi_\mu^2 = px + f - 2\chi_\mu, \\ py = \chi_\mu - f. \end{gathered} \tag{5*)}\]

\NFolio{F91}{1020}Ich untersuche nun, ob es Lösungen giebt, bei denen \(x\) von Null verschieden ist. Dann sind nach 1) \(\chi_0,\penalty300  \chi_2,\penalty300  \chi_3,\penalty300  \cdots \chi_{\frac{1}{2}(p-1)}\) von Null verschieden, und zwar sind alle \(\chi_\alpha\) einander gleich, für welche \(\varepsilon_\alpha\) denselben Werth hat. Sei \(\varepsilon_\alpha = +\varepsilon\) und \(\varepsilon_\beta = -\varepsilon\). Dann ist
\[y = \eta_0 \chi_0 + 2\chi_0 \sum \eta_\alpha + \varepsilon\chi_\mu,\]
also weil \(\eta_0 + 2\sum \eta_\alpha = -\varepsilon\) ist,
\[y = \varepsilon(\chi_\mu - \chi_0) = \frac{\chi_\mu - f}{p}.\]
Ferner ist in der Summe \(x = \chi_0 + 2\chi_\mu + 2\sum(\chi_\alpha + \chi_\beta)\) die Anzahl der Charaktere \(\chi_\alpha\) gleich \(\frac{1}{4}(p - \varepsilon) - 1\), die der Charaktere \(\chi_\beta\) aber gleich \(\frac{1}{4}(p - \varepsilon) - \frac{1}{2}(1 - \varepsilon)\). Daher ist
\[x = 2\chi_\mu + (\frac{1}{2}(p - \varepsilon) - 1)\chi_0 + (\frac{1}{2}(p + \varepsilon) - 1)\chi_\beta.\]
Nach 1) und 4)\Sic{f435} ist
\[fx = p\chi_0 \chi_\beta, \qquad \frac{p(p - \varepsilon)}{f} \chi_\beta^2 = x(p + \varepsilon) - 2\varepsilon p\chi_\beta,\]
also
\[(p - \varepsilon)\chi_\beta = (p + \varepsilon)\chi_0 - 2\varepsilon f, \qquad px = (p^2 + 1)\chi_\mu - f.\]
Setzt man diese Werthe in 5\textsuperscript{*}) ein, so erhält man
\[\chi_\mu(\chi_\mu - f) = 0,\]
also entweder \(\chi_\mu = f\) oder \(\chi_\mu = 0\). Im ersten Falle sei \(f = 1\). Dann ist \(\chi_\mu = \chi_\nu = 1\), \(\chi_0 = 1\), \(\chi_\beta = 1\), \(\chi_\alpha = 1\) \((x = p, y = 0)\). Im zweiten Falle sei \(f = p\). Dann ist \(x = -1\), \(y = -1\), und \(\chi_0 = \varepsilon\), \(\chi_\beta = -\varepsilon\), \(\chi_\alpha = \varepsilon\) oder allgemein \(\chi_\varkappa = \varepsilon_\varkappa\), auch \(\chi_\mu = \chi_\nu = \varepsilon_1 = 0\).

III. Für alle anderen Lösungen ist \(x = 0\). Nach 1) sind daher entweder alle \(\chi_\alpha = 0\), für die \(\varepsilon_\alpha = -1\) ist oder alle, für die \(\varepsilon_\alpha = +1\) ist. Sei zuerst \(\chi_\alpha = 0\), falls \(\varepsilon_\alpha = -1\) ist, und \(f = p + 1\). Nach 3) ist, falls \(\varepsilon_\alpha = +1\) ist, \(\chi_\alpha \chi_\mu = \chi_\alpha\), und da nicht alle \(\chi_\varkappa\) verschwinden können, \(\chi_\mu = +1\). Ist \(\varepsilon_\alpha = \varepsilon_\beta = +1\), also auch \(\varepsilon_\gamma = \varepsilon_\delta = +1\), so ist nach 2) und 4)
\[\chi_\alpha \chi_\beta = \chi_\gamma + \chi_\delta, \qquad \chi_\alpha^2 = \chi_{(2\alpha^2 - 1)} + 2.\]
Setzt man also, falls \(a\) und \(b\) die Indices der Classen \((\alpha)\) und \((\beta)\) sind, \(\chi_\alpha = \xi_a\), \(\chi_\beta = \xi_b\), und \(\xi_0 = 2\), so ist nach \Go{de-q-F91-10-5b}{(5.)}
\[\xi_a \xi_b = \xi_{a+b} + \xi_{a-b},\]
auch wenn \(b = a\) ist. Ist \(\varrho\) eine neue Unbekannte, und \(\xi_1 = \varrho + \varrho^{-1}\), so ergiebt sich aus \(\xi_1 \xi_1 = \xi_2 + \xi_0\), dass \(\xi_2 = \varrho^2 + \varrho^{-2}\), dann aus \(\xi_1 \xi_2 = \xi_3 + \xi_1\), dass \(\xi_3 = \varrho^3 + \varrho^{-3}\) ist, allgemein, dass \(\xi_a = \varrho^a + \varrho^{-a}\) ist. Aus \(\xi_{\frac{1}{2}(p-1)} = \xi_0\) folgt dann, dass
\[\varrho^{\frac{1}{2}(p-1)} = 1 \tag{9.}\]
ist. Man gelangt so zu den Lösungen
\[\begin{array}{llll} \chi_\lambda = p + 1, & \chi_\mu = \chi_\nu = 1, & \chi_\alpha = \varrho^a + \varrho^{-a}, & \text{falls } \varepsilon_\alpha = +1 \text{ und } 2\alpha \equiv r^a + r^{-a}, \\ & & \chi_\beta = 0, & \text{falls } \varepsilon_\beta = -1 \text{ ist.} \end{array}\]

\NFolio{F91}{1021}Die erhaltenen Werthe genügen auch allen Gleichungen, nur wenn \(\varrho = 1\) ist, nicht der Gleichung \(x = 0\), und wenn \(\frac{1}{2}(p - 1)\) gerade und \(\varrho = -1\) ist, nicht der Gleichung \(y = -1\). (5\textsuperscript{*}). Ihre Anzahl ist daher
\[n = \frac{1}{4}(p - \varepsilon) - 1. \tag{10.}\]

IV. Sei endlich \(\chi_\alpha = 0\), falls \(\varepsilon_\alpha = +1\) ist, und \(f = p - 1\). Dann ist \(\chi_\beta \chi_\mu = -\chi_\beta\) und mithin \(\chi_\mu = -1\). Ist \(\varepsilon_\alpha = \varepsilon_\beta = -1\), so ist
\[\chi_\alpha \chi_\beta = -\chi_\gamma - \chi_\delta, \qquad \chi_\alpha^2 = -\chi_{(2\alpha^2 - 1)} + 2.\]
Setzt man dann, falls \(a\) und \(b\) die Indices der Classen \((\alpha)\) und \((\beta)\) sind, \(\chi_\alpha = -\xi_a\), \(\chi_\beta = -\xi_b\) und \(\xi_0 = 2\), so ist
\[\xi_a \xi_b = \xi_{a+b} + \xi_{a-b}.\]
Ist also \(\xi_1 = \sigma + \sigma^{-1}\), so ist \(\xi_b = \sigma^b + \sigma^{-b}\), und weil \(\xi_{\frac{1}{2}(p+1)} = \xi_0\) ist, so ist
\[\sigma^{\frac{1}{2}(p+1)} = 1. \tag{11.}\]
So gelangt man zu den Lösungen
\[\begin{array}{llll} \chi_\lambda = p - 1, & \chi_\mu = \chi_\nu = -1, & \chi_\beta = -\sigma^b - \sigma^{-b}, & \text{falls } \varepsilon_\beta = -1 \text{ und } 2\beta \equiv s^b + s^{-b}, \\ & & \chi_\alpha = 0, & \text{falls } \varepsilon_\alpha = +1 \text{ ist.} \end{array}\]

Für \(\sigma\) ist der Werth \(+1\), und wenn \(\frac{1}{2}(p + 1)\) gerade ist, auch der Werth \(-1\) unzulässig. Die Anzahl dieser Lösungen ist mithin
\[n = \frac{1}{4}(p - \varepsilon) - \frac{1}{2}(1 - \varepsilon). \tag{12.}\]
Damit sind die \(k = \frac{1}{2}(p - 1) + 3\) Charaktere sämmtlich ermittelt. Zu jedem ist noch eine Zahl \(e\) mit Hülfe der Formel
\[\frac{hf}{e} = \sum h_\alpha \chi_\alpha \chi_{\alpha'}\]
zu bestimmen. Man findet, dass in allen \(k\) Fällen \(e = f\) ist. Die Proportionalitätsfactoren sind also der in \Go{de-F91-s3}{§ 3} angegebenen Regel entsprechend gewählt.

Ich will die \(k\) Charaktere noch einmal zusammenstellen, indem ich mich der in \Go{de-F91-s5}{§ 5} eingeführten Bezeichnung bediene:

\FitTab{\begin{tabular}{c|ccccc} \(n\) & \(1\) & \(1\) & \(2\) & \(\frac{1}{4}(p - \varepsilon) - 1\) & \(\frac{1}{4}(p - \varepsilon) - \frac{1}{2}(1 - \varepsilon)\) \\ \hline \(\chi(E)\) & \(1\) & \(p\) & \(\frac{1}{2}(p + \varepsilon)\) & \(p + 1\) & \(p - 1\) \\ \(\chi(P)\) & \(1\) & \(0\) & \(\frac{1}{2}(\varepsilon \pm \sqrt{\varepsilon p})\) & \(1\) & \(-1\) \\ \(\chi(Q)\) & \(1\) & \(0\) & \(\frac{1}{2}(\varepsilon \mp \sqrt{\varepsilon p})\) & \(1\) & \(-1\) \\ \(\chi(R^a)\) & \(1\) & \(1\) & \(\frac{1}{2}(1 + \varepsilon)(-1)^a\) & \(\varrho^a + \varrho^{-a}\) & \(0\) \\ \(\chi(S^b)\) & \(1\) & \(-1\) & \(-\frac{1}{2}(1 - \varepsilon)(-1)^b\) & \(0\) & \(-\sigma^b - \sigma^{-b}\) \end{tabular}}

\noindent Für \(p = 3\) und \(p = 5\) ergeben sich daraus die in \Go{de-F91-s8}{§ 8} angegebenen Charaktere der Gruppe des Tetraeders und des Icosaeders.

\selectlanguage{german}\frenchspacing

% part 2 of original.tex
\UnitStart{F92}{1}{1896e. Die Primfactoren der Gruppendeterminante}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1896, pp.~1343–1382}
\NFolio{F92}{1343}\ChapTitle{Über die Primfactoren der Gruppendeterminante.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Die Theorie der Charaktere einer Gruppe, deren Grundlagen ich in meiner letzten Arbeit entwickelt habe, erfordert zu ihrer weiteren Ausgestaltung die Untersuchung einer Determinante, deren Grad der Ordnung der Gruppe gleich ist. Nach dem Vorgange von \textsc{Dedekind}, der zuerst ihre Bedeutung für die Theorie der Gruppen erkannt und meine Aufmerksamkeit auf sie gelenkt hat, nenne ich sie die der Gruppe entsprechende \emph{Gruppendeterminante}. Die \(h\) Elemente \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) der Gruppe \(\mathfrak{H}\) benutze ich als Indices für \(h\) unabhängige Variabele \(x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \cdots\). Indem ich diese Bezeichnung wähle, treffe ich die Festsetzung, dass, wenn \(L = MN\) ist, auch \(x_L = x_{MN}\) sein soll. Aus diesen \(h\) Grössen, die durch \Sperr{einen} Index von einander unterschieden sind, bilde ich \(h^2\) Grössen, die mit \Sperr{zwei} Indices versehen sind, indem ich \(x_{P,Q} = x_{PQ^{-1}}\) setze. Sind \(G_1,\penalty300  G_2,\penalty300  \cdots G_h\) die \(h\) Elemente von \(\mathfrak{H}\) in irgend einer bestimmten Reihenfolge, so betrachte ich die Matrix \((x_{P,Q}) = (x_{PQ^{-1}})\), deren \(h\) Zeilen man erhält, indem man für \(P\) der Reihe nach die \(h\) Elemente \(G_1,\penalty300  G_2,\penalty300  \cdots G_h\) setzt, und deren \(h\) Spalten man erhält, indem man für \(Q\) dieselben \(h\) Elemente in derselben Reihenfolge setzt. Diese Matrix besitzt gewisse, durch die Constitution der Gruppe \(\mathfrak{H}\) bedingte Symmetrieeigenschaften. In jeder Zeile finden sich die \(h\) Variabelen sämmtlich und ebenso in jeder Spalte. Die verschiedenen Zeilen (Spalten) unterscheiden sich von einander nur durch die Anordnung der Variabelen. Die Gruppendeterminante, die der Gruppe \(\mathfrak{H}\) entspricht, ist die Determinante dieser Matrix
\[\Theta = |x_{P,Q}| = |x_{PQ^{-1}}|.\]

Addirt man zu den Elementen der ersten Zeile die aller anderen Zeilen, so werden jene Elemente alle gleich \(\sum x_R = \xi\). Daher ist die ganze Function \(h\)\textsuperscript{ten} Grades \(\Theta\) der \(h\) Variabelen \(x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \cdots\) durch die lineare Function \(\xi\) theilbar. Mithin zerfällt \(\Theta\), von dem trivialen Falle \(h = 1\) abgesehen, stets in Factoren niedrigeren Grades. Die Anzahl \(k\) der verschiedenen irreducibelen Factoren oder Primfactoren von \NFolio{F92}{1344}\(\Theta\) ist gleich der Anzahl der Classen conjugirter Elemente, worin die Elemente von \(\mathfrak{H}\) zerfallen. Ist \(f\) der Grad eines solchen Primfactors \(\Phi\), so ist \(\Theta\) durch die \(f\)\textsuperscript{te} und durch keine höhere Potenz von \(\Phi\) theilbar. Der Grad \(f\) ist ein Divisor der Ordnung \(h\). Durch eine lineare Substitution lässt sich \(\Phi\) in eine Function von \(f^2\), aber nicht von weniger Variabelen transformiren, und wenn man jeden Primfactor von
\[\Theta = \prod \Phi^f\]
in dieser Weise umformt, so sind die \(\sum f^2 = h\) neuen Variabelen alle unter einander unabhängig. Setzt man immer diejenigen Variabelen \(x_R\) einander gleich, deren Indices Elemente derselben Classe sind, so wird
\[\Phi = \xi^f\]
die \(f\)\textsuperscript{te} Potenz einer linearen Function \(\xi\) von \(k\) unabhängigen Variabelen, und die \(k\) linearen Functionen, die so aus den \(k\) Primfactoren von \(\Theta\) entspringen, sind linear unabhängig. Aus den Coefficienten der linearen Function \(\xi\) ergiebt sich ein Charakter \(\chi\) der Gruppe \(\mathfrak{H}\), und aus seinen \(k\) Werthen \(\chi(R)\) lassen sich die Coefficienten der Primfunction \(\Phi\) sämmtlich berechnen. Die Theorie der allgemeinen Gruppendeterminante, worin die \(h\) Grössen \(x_R\) unbeschränkt veränderlich sind, wird so auf die Theorie der speciellen Gruppendeterminante zurückgeführt, worin die Veränderlichkeit dieser Grössen durch die Bedingungen \(x_{BA} = x_{AB}\) beschränkt ist. Die Berechnung dieser Determinante \(h\)\textsuperscript{ten} Grades aber
\[\Theta = \prod \xi^{f^2}\]
lässt sich auf die einer Determinante \(k\)\textsuperscript{ten} Grades
\[\left| \sum\limits_{\gamma} \frac{1}{h_\alpha} h_{\alpha\beta'\gamma} x_\gamma \right| = \prod \xi\]
reduciren, worin der lineare Factor \(\xi\), der in \(\Theta\) zur Potenz \(f^2\) erhoben vorkommt, nur einfach enthalten ist. Die Definition der positiven ganzen Zahlen \(h_{\alpha\beta\gamma}\) und die Entwicklung ihrer Beziehungen zu den Charakteren bildet den Hauptinhalt meiner Arbeit \emph{\Go{de-F91}{Über Gruppencharaktere}}, Sitzungsberichte 1896, die ich im Folgenden mit \emph{Ch.} citiren werde.

Ganz analoge Eigenschaften, wie ein solcher Primfactor \(\Phi\) einer Gruppendeterminante, hat die ganze Function \(2^{\varrho}\)\textsuperscript{ten} Grades von \(2^{2\varrho}\) Variabelen, die ich in meiner Arbeit \emph{Über Thetafunctionen mehrerer Variabelen} (\textsc{Crelle's} Journal Bd. 96) untersucht habe, auf die ich dort aber nicht durch die Betrachtung der Gruppe der zwischen den Thetafunctionen bestehenden Relationen, sondern durch das für diese Functionen geltende Additionstheorem geführt worden bin. Sonst ist die Gruppendeterminante \NFolio{F92}{1345}bisher nur für den Fall commutativer Gruppen untersucht worden, wo ihre Primfactoren sämmtlich linear sind. Für einige besonders einfache, nicht commutative Gruppen hat \textsc{Dedekind} im Jahre 1886 die Determinante \(\Theta\) durch Rechnung in Primfactoren zerfällt, und seine interessanten Ergebnisse, die er mir vor kurzem mitgetheilt hat, haben mich veranlasst, die Zerlegung der Gruppendeterminante in Primfactoren allgemein für eine beliebig gegebene Gruppe zu untersuchen.

\Head{\SecMark{F92-s1}{§ 1}§ 1.}
Die Determinante der Matrix \(h\)\textsuperscript{ten} Grades\FA{q-F92-1-1}
\[(x_{P,Q}) = (x_{PQ^{-1}}) = (x) \tag{1.}\]
bezeichne ich mit\FA{q-F92-1-2}
\[|x_{P,Q}| = |x_{PQ^{-1}}| = \Theta(x_E, x_A, x_B, x_C, \cdots) = \Theta(x_R) = \Theta(x) = \Theta. \tag{2.}\]
Unter \(E\) verstehe ich immer das Hauptelement. In dem Zeichen \(\Theta(x_R)\) bedeutet \(R\) ein veränderliches Element, für das die \(h\) Elemente \(E,\penalty300  A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) der Gruppe \(\mathfrak{H}\) zu setzen sind. Bei Anwendung der Bezeichnung \((x)\) oder \(\Theta(x)\) ist \(x\) ein leeres Zeichen, das erst dadurch eine Bedeutung erhält, dass daran die Indices \(E,\penalty300  A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) angehängt werden.

Nun sei \(y_E,\penalty300  y_A,\penalty300  y_B,\penalty300  y_C \cdots\) ein zweites System von \(h\) unabhängigen Variabelen. Aus ihnen bilde ich die Matrix\FA{q-F92-1-3}
\[(y_{P,Q}) = (y_{PQ^{-1}}) = (y). \tag{3.}\]
Ihre Zeilen (Spalten) erhält man, indem man für \(P\,(Q)\) die \(h\) Elemente \(G_1,\penalty300  G_2,\penalty300  \cdots G_h\) von \(\mathfrak{H}\) in derselben Reihenfolge setzt, in der sie bei der Bildung der Matrix \Go{de-q-F92-1-1}{(1.)} benutzt sind.

Aus jenen beiden Systemen von je \(h\) Variabelen \(x_R\) und \(y_R\) bilde ich ein drittes System \(z_R\), indem ich\FA{q-F92-1-4}
\[z_A = \sum x_R y_S \qquad (RS = A) \tag{4.}\]
setze. In dieser Summe sind für \(R\) die \(h\) Elemente von \(\mathfrak{H}\) zu setzen, und jedes Element \(R\) ist mit dem Elemente \(S\ (= R^{-1}A)\) zu verbinden, das der Bedingung \(RS = A\) (nicht \(SR = A\)) genügt, so dass auch \(S\) die \(h\) Elemente von \(\mathfrak{H}\) durchläuft, jedes Mal verbunden mit \(R = AS^{-1}\). Dann ergiebt sich durch Zusammensetzung der beiden Matrizen \Go{de-q-F92-1-1}{(1.)} und \Go{de-q-F92-1-3}{(3.)}, welche die hier vorausgesetzten, durch die Constitution der Gruppe \(\mathfrak{H}\) bedingten Symmetrieeigenschaften besitzen, die Matrix\FA{q-F92-1-5}
\[(z_{P,Q}) = (z_{PQ^{-1}}) = (z) = (x)(y) \tag{5.}\] \NFolio{F92}{1346}mit denselben Symmetrieeigenschaften. Denn es ist
\[z_{P,Q} = \sum\limits_{R} x_{P,R}\, y_{R,Q} = \sum\limits_{R} x_{PR^{-1}}\, y_{RQ^{-1}}.\]
Setzt man in dieser Summe \(R = SQ\), so durchläuft \(S\) gleichzeitig mit \(R\) die \(h\) Elemente von \(\mathfrak{H}\), nur in einer anderen Reihenfolge, und es wird nach \Go{de-q-F92-1-4}{(4.)}
\[z_{P,Q} = \sum\limits_{S} x_{PQ^{-1}S^{-1}}\, y_S = z_{PQ^{-1}}.\]

Derselbe Satz gilt, wenn man beliebig viele derartige Matrizen zusammensetzt. Sind z. B. \(z_E,\penalty300  z_A,\penalty300  z_B,\penalty300  z_C,\penalty300  \cdots\) \(h\) beliebige Grössen, und setzt man
\[v_A = \sum x_R\, y_S\, z_T, \qquad (RST = A)\]
so ist die Matrix \((v_{PQ^{-1}}) = (v) = (x)(y)(z)\) aus den drei Matrizen \((x)\), \((y)\) und \((z)\) in dieser Reihenfolge zusammengesetzt. Setzt man die Matrix \((x)\) \(n\) Mal mit sich selbst zusammen, so möge sich die Matrix
\[(x_{P,Q})^n = (x)^n = (x^{(n)}_{PQ^{-1}}) = (x^{(n)})\]
ergeben. Dann ist\FA{q-F92-1-6}
\[x^{(n)}_R = \sum x_{R_1} x_{R_2} \cdots x_{R_n}. \qquad (R_1 R_2 \cdots R_n = R) \tag{6.}\]

Demnach besitzt auch jede Function der Matrix \((x)\) die hier vorausgesetzten Symmetrieeigenschaften, z. B. die zu \((x)\) \emph{adjungirte Matrix}. (\emph{\Go{de-F12}{Über lineare Substitutionen und bilineare Formen}}, \textsc{Crelle's} Journal Bd. 84 S. 7), ebenso die \emph{Hauptmatrix} (Einheitsmatrix)
\[(x)^0 = (\varepsilon_{P,Q}) = (\varepsilon_{PQ^{-1}}) = (\varepsilon),\]
wo \(\varepsilon_R = 0\) ist, ausser wenn \(R = E\) ist, und \(\varepsilon_E = 1\) ist.

Nun seien \(\Phi,\penalty300  \Phi',\penalty300  \Phi'',\penalty300  \cdots\) die verschiedenen in\FA{q-F92-1-7}
\[\Theta = \Phi^e \Phi'^{e'} \Phi''^{e''} \cdots = \prod \Phi^e \tag{7.}\]
aufgehenden unzerlegbaren Functionen (Primfunctionen), und seien \(f,\penalty300  f',\penalty300  f'' \cdots\) die Grade dieser ganzen homogenen Functionen der \(h\) Variabelen \(x_E,\penalty300  x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \cdots\). In der Gruppendeterminante \(\Theta\) sind die Elemente der Diagonale und nur diese gleich \(x_E\). Daher reducirt sich \(\Theta\) auf \(x_E^h\), wenn man alle Variabelen ausser \(x_E\) gleich Null setzt, und folglich reducirt sich dann auch \(\Phi\) auf die \(f\)\textsuperscript{te} Potenz von \(x_E\). Daher kann man den noch unbestimmten constanten Factor von \(\Phi\) so wählen, dass in dieser Function \(x_E^f\) den Coefficienten 1 hat.

Nach dem Multiplicationstheorem der Determinanten folgt aus den Gleichungen \Go{de-q-F92-1-2}{(2.)} und \Go{de-q-F92-1-5}{(5.)} die Relation\FA{q-F92-1-8}
\[\Theta(z) = \Theta(x)\ \Theta(y). \tag{8.}\]
Daraus ergiebt sich für jeden Primfactor von \(\Theta\)
\[\Phi = \Phi(x_E, x_A, x_B, x_C, \cdots) = \Phi(x_R) = \Phi(x)\] \NFolio{F92}{1347}die analoge Relation\FA{q-F92-1-9}
\[\Phi(z) = \Phi(x)\Phi(y), \text{ wenn } (z) = (x)(y) \tag{9.}\]
ist, durch welche die Function \(\Phi\) unabhängig von ihrer Beziehung zur Gruppendeterminante \(\Theta\) charakterisirt werden kann. Denn zerlegt man die rechte Seite der Gleichung \Go{de-q-F92-1-8}{(8.)} in Primfactoren, so folgt daraus, dass \(\Phi(z)\) in das Product einer Function \(\Lambda(x)\) der \(h\) Variabelen \(x_R\) allein und einer Function \(\Mu(y)\) der \(h\) Variabelen \(y_R\) allein zerfällt. Setzt man dann in der Gleichung \(\Phi(z) = \Lambda(x)\ \Mu(y)\) \(y_R = \varepsilon_R\), so wird \(z_R = x_R\), also \(\Phi(x) = \Lambda(x)\ \Mu(\varepsilon)\). Ebenso ist \(\Mu(y) = \Lambda(\varepsilon)\ \Phi(y)\) und \(\Lambda(\varepsilon)\ \Mu(\varepsilon) = \Phi(\varepsilon) = 1\).

Umgekehrt muss jede unzerlegbare ganze homogene Function \(\Phi\) von \(x_E,\penalty300  x_A,\penalty300  x_B,\penalty300  \cdots\), die der Bedingung \Go{de-q-F92-1-9}{(9.)} genügt, ein Factor der Gruppendeterminante \(\Theta(x)\) sein. Denn setzt man in dieser Gleichung für \((y)\) die zu \((x)\) adjungirte Matrix, so wird \(z_R = \varepsilon_R \Theta(x)\), also
\[\Phi(z) = \Theta(x)^f = \Phi(x)\Phi(y),\]
wo \(y_A\) eine ganze Function der \(h\) Variabelen \(x_R\) ist. Daher muss die Function \(\Phi(x)\), weil sie unzerlegbar ist, ein Factor von \(\Theta(x)\) sein.

Mit Hülfe der Relation \Go{de-q-F92-1-9}{(9.)} lassen sich alle Eigenschaften der Determinanten, die aus dem Multiplicationstheorem fliessen, auf die Primfactoren der Gruppendeterminante übertragen, namentlich die Eigenschaften, welche ich in meiner im Folgenden mit \emph{V.} citirten Arbeit \emph{\Go{de-F49}{Über vertauschbare Matrizen}} (S. 601 dieses Bandes) entwickelt habe.

\Head{\SecMark{F92-s2}{§ 2}§ 2.}
Jeder Primfactor \(\Phi(x)\) der Gruppendeterminante genügt der Bedingung
\[\Phi(z) = \Phi(x)\Phi(y), \tag{1.}\]
falls
\[z_C = \sum x_A y_B \qquad (AB = C) \tag{2.}\]
gesetzt wird. Mit Hülfe dieser Beziehung lassen sich die linearen Factoren\FA{q-F92-2-3}
\[\Phi(x) = \sum \chi(A) x_A \tag{3.}\]
vollständig bestimmen. Denn aus der Gleichung
\[(\sum \chi(A) x_A)(\sum \chi(B) y_B) = (\sum \chi(C) z_C) = \sum \chi(AB) x_A y_B\]
ergiebt sich für die Coefficienten \(\chi(A)\) dieser Functionen die Relation\FA{q-F92-2-4}
\[\chi(AB) = \chi(A)\chi(B). \tag{4.}\] \NFolio{F92}{1348}Mithin ist \(\chi(E) = 1\), \(\chi(A)\chi(A^{-1}) = 1\) und allgemeiner \(\chi(ABCD \cdots) = \chi(A)\chi(B)\chi(C)\chi(D) \cdots\), und folglich
\[\chi(B^{-1}A^{-1}BA) = \chi(B^{-1})\chi(A^{-1})\chi(B)\chi(A) = 1.\]

Das Element \(F\), das sich mittelst der Gleichung
\[BA = ABF \tag{5.}\]
aus \(A\) und \(B\) ergiebt, nenne ich nach \textsc{Dedekind} den \emph{Commutator} von \(A\) und \(B\). Demnach ist \(\chi(F) = 1\) für jeden Commutator \(F\) von irgend zwei Elementen der Gruppe \(\mathfrak{H}\). Ist \(T\) ein beliebiges Element von \(\mathfrak{H}\), und ist
\[T^{-1}AT = A', \quad T^{-1}BT = B', \quad T^{-1}FT = F',\]
so ist auch \(B'A' = A'B'F'\). Ist also \(F\) ein Commutator, so ist auch jedes mit \(F\) conjugirte Element \(F'\) ein solcher. Theilt man die Elemente von \(\mathfrak{H}\) in Classen conjugirter Elemente, so werden die Commutatoren von den sämmtlichen Elementen einiger dieser Classen gebildet. Die von ihnen \Sperr{erzeugte} Gruppe \(\mathfrak{G}\) ist daher eine invariante Untergruppe von \(\mathfrak{H}\). (Sie kann auch gleich \(\mathfrak{H}\) sein oder auch gleich der Hauptgruppe \(\mathfrak{E}\), das letztere stets und nur dann, wenn \(\mathfrak{H}\) eine commutative Gruppe ist.) Ist \(G\) ein Element von \(\mathfrak{G}\), so giebt es solche Commutatoren \(F,\penalty300  F',\penalty300  F'',\penalty300  \cdots\) (die nicht verschieden zu sein brauchen), dass \(G = FF'F'' \cdots\) ist. Daher ist \(\chi(G) = \chi(F)\chi(F')\chi(F'') \cdots = 1\). Nun sei
\[\mathfrak{H} = \mathfrak{G}A + \mathfrak{G}B + \mathfrak{G}C + \cdots,\]
seien also \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) die (mod. \(\mathfrak{G}\)) verschiedenen Elemente von \(\mathfrak{H}\). Ihre Anzahl ist \(\frac{h}{g}\), wenn \(g\) die Ordnung von \(\mathfrak{G}\) ist. Die \(\frac{h}{g}\) Complexe \(\mathfrak{G}A = A\mathfrak{G},\penalty300  \mathfrak{G}B = B\mathfrak{G},\penalty300  \cdots\) bilden eine Gruppe, die mit \(\frac{\mathfrak{H}}{\mathfrak{G}}\) bezeichnet wird. Ist \(\mathfrak{G}\) die Commutatorgruppe, so ist \(\frac{\mathfrak{H}}{\mathfrak{G}}\) eine commutative (\textsc{Abel}sche) Gruppe, und damit \(\frac{\mathfrak{H}}{\mathfrak{G}}\) eine commutative Gruppe sei, ist nothwendig und hinreichend, dass \(\mathfrak{G}\) durch die Commutatorgruppe theilbar ist. Denn sind \(\mathfrak{G}A\) und \(\mathfrak{G}B\) zwei Elemente von \(\frac{\mathfrak{H}}{\mathfrak{G}}\), so giebt es in \(\mathfrak{G}\) ein solches Element \(F\), dass \(BA = ABF\) ist, also auch \(\mathfrak{G}BA = \mathfrak{G}ABF\). Nun ist \(\mathfrak{G}ABF = (\mathfrak{G}A)(\mathfrak{G}B)(\mathfrak{G}F)\) und \(\mathfrak{G}F = \mathfrak{G}\), also
\[(\mathfrak{G}B)(\mathfrak{G}A) = (\mathfrak{G}A)(\mathfrak{G}B).\]
Diese Eigenschaften der Commutatorgruppe hat \textsc{Dedekind} im Jahre 1880 gefunden. Veröffentlicht aber sind sie zuerst von \textsc{Miller}, \emph{The regular substitution groups whose order is less than 48.} Quarterly Journal of Math. 1896, vol. 28, p. 266.

Ist \(G\) irgend ein Element von \(\mathfrak{G}\), so ist \(\chi(GA) = \chi(G)\chi(A) = \chi(A)\). Daher hat \(\chi(R)\) für alle Elemente \(R\) des Complexes \(\mathfrak{G}A\) denselben \NFolio{F92}{1349}Werth. Mithin kann man auch die Zahl \(\chi(A)\) dem Complexe \(\mathfrak{G}A\) zuordnen. Da diese Complexe eine commutative Gruppe bilden, und die ihnen zugeordneten Zahlen \(\chi(A)\) die Eigenschaft \Go{de-q-F92-2-4}{(4.)} haben, so bilden die Zahlen \(\chi(A),\penalty300  \chi(B),\penalty300  \chi(C),\penalty300  \cdots\) einen Charakter der commutativen Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\). Für eine solche giebt es bekanntlich immer \(\frac{h}{g}\) verschiedene Charaktere, deren Werthe sämmtlich Einheitswurzeln sind. Ist \(\psi\) einer derselben, und setzt man für jedes in dem Complexe \(\mathfrak{G}A\) enthaltene Element \(R\) \(\chi(R) = \psi(\mathfrak{G}A)\), so ist für jedes Element \(G\) der Gruppe \(\mathfrak{G}\) \(\chi(G) = 1\), und es gilt für je zwei Elemente von \(\mathfrak{H}\) die Gleichung \Go{de-q-F92-2-4}{(4.)}. Ferner ist dann die Function \Go{de-q-F92-2-3}{(3.)}, deren Coefficienten diese Werthe \(\chi(A)\) sind, ein linearer Factor der Gruppendeterminante \(\Theta\). Denn setzt man \(y_R = \chi(R) x_R\), so ist
\[y_{PQ^{-1}} = \chi(PQ^{-1}) x_{PQ^{-1}} = \chi(P)\chi(Q^{-1}) x_{PQ^{-1}},\]
und mithin ist \(|y_{PQ^{-1}}| = |x_{PQ^{-1}}|\). Diese Determinante enthält aber den Factor \(\sum y_R = \sum \chi(R) x_R = \Phi\), und zwar nur in der ersten Potenz. Denn addirt man die Elemente aller Zeilen zu denen der ersten Zeile, so werden dieselben alle gleich \(\sum y_R = \Phi\), und wenn man dann den Factor \(\Phi\) aufhebt, alle gleich 1. Zieht man nun die Elemente der ersten Spalte von denen der folgenden ab, so erkennt man, dass \(\Theta : \Phi\) nur von den Differenzen \(y_B - y_A\) abhängt. Mithin kann dieser Quotient nicht noch einmal durch die Summe \(\sum y_R\) theilbar sein.

Folglich ist die Anzahl der linearen Factoren der Gruppendeterminante gleich dem Quotienten aus der Ordnung der Gruppe und der Ordnung ihrer Commutatorgruppe, und jeder lineare Factor ist nur in der ersten Potenz in \(\Theta\) enthalten.

Diesen Satz hat \textsc{Dedekind} durch Induction gefunden. Einen Linearfactor, nämlich \(\sum x_R\), giebt es immer. Der entsprechende Charakter, \(\chi(R) = 1\) für jedes Element \(R\), heisst der \emph{Hauptcharakter}. Ist \(\mathfrak{G} = \mathfrak{H}\), so giebt es keinen anderen Linearfactor. Dies muss stets eintreten, wenn \(\mathfrak{H}\) eine einfache Gruppe ist, deren Ordnung eine zusammengesetzte Zahl ist.

\Head{\SecMark{F92-s3}{§ 3}§ 3.}
Man wähle jetzt eine beliebige ganze Zahl \(f \leq h\) und versuche eine ganze Function \(f\)\textsuperscript{ten} Grades \(\Phi\) der \(h\) Variabelen \(x_E,\penalty300  x_A,\penalty300  x_B,\penalty300  \cdots\) zu bilden, die der Bedingung \Go{de-q-F92-1-9}{(9.)} \Go{de-F92-s1}{§ 1} genügt. In dieser muss der Coefficient von \(x_E^f\) gleich 1 sein. Denn setzt man \(y_R = \varepsilon_R\), so wird \(z_R = x_R\), also \(\Phi(x) = \Phi(x)\Phi(\varepsilon)\), und mithin ist \(\Phi(\varepsilon) = 1\). \(\Phi(\varepsilon)\) ist aber der Coefficient von \(x_E^f\) in \(\Phi(x)\). Ich bezeichne nun, wenn \(R\) von \(E\) verschieden ist, den Coefficienten von \(x_E^{f-1} x_R\) in \(\Phi(x)\) mit \(\chi(R)\), setze aber\NFolio{F92}{1350}
\[\chi(E) = f. \tag{1.}\]

Für jedes Element \(R\) ist dann \(\chi(R)\) der Coefficient von \(x_E^{f-1}\) in \(\frac{\partial \Phi}{\partial x_R}\). Ist \(u\) eine Variabele, so setze ich zur Abkürzung
\[\Phi(x + u\varepsilon) = \Phi(x_E + u, x_A, x_B, x_C, \cdots).\]
Das Zeichen \(u\), das eine veränderliche Grösse bezeichnet, ist hier scharf zu unterscheiden von den leeren Zeichen \(x\) und \(\varepsilon\), die erst durch Anhängen der Indices \(E,\penalty300  A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) eine Bedeutung erhalten. Ist nun\FA{q-F92-3-2}
\[\Phi(x + u\varepsilon) = u^f + \Phi_1 u^{f-1} + \Phi_2 u^{f-2} + \cdots + \Phi_f, \tag{2.}\]
so ist \(\Phi_n\) eine ganze homogene Function \(n\)\textsuperscript{ten} Grades der \(h\) Variabelen \(x_E,\penalty300  x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \cdots\), und zwar ist \(\Phi_f = \Phi\) und
\[\Phi_n = \frac{1}{(f-n)!}\ \frac{\partial^{f-n}\Phi}{\partial x_E^{f-n}}, \quad \frac{\partial \Phi_{n+1}}{\partial x_E} = (f-n)\Phi_n. \tag{3.}\]
Endlich ist\FA{q-F92-3-4}
\[\Phi_1 = \sum \chi(R) x_R. \tag{4.}\]
Die \(h\) Constanten \(\chi(R)\) betrachte ich als die Werthe einer Function \(\chi\). Ist \(\Phi\) unzerlegbar, so nenne ich \(\chi\) den \emph{Charakter \(f\)\textsuperscript{ten} Grades} der Gruppe \(\mathfrak{H}\), welcher der Primfunction \(f\)\textsuperscript{ten} Grades \(\Phi\) entspricht.

Ist speciell \(\sum \psi(R) x_R\) ein linearer Factor von \(\Theta\), so heisst \(\psi(R)\) ein Charakter ersten Grades von \(\mathfrak{H}\). Dafür ist, wie oben gezeigt, die Relation
\[\psi(A)\psi(B) = \psi(AB)\]
die nothwendige und hinreichende Bedingung. Setzt man \(\psi(R) x_R = y_R\), so ist \(\Theta(y) = \Theta(x)\). Ist also \(\Phi(x)\) ein Primfactor \(f\)\textsuperscript{ten} Grades von \(\Theta(x)\), so ist auch \(\Phi(y)\) ein solcher. In diesem ist der Coefficient von \(x_E^{f-1} x_R\) gleich \(\chi(R)\psi(R)\). Es gilt also der Satz:

\emph{Ist \(\chi(R)\) ein Charakter \(f\)\textsuperscript{ten} Grades und \(\psi(R)\) ein Charakter ersten Grades von \(\mathfrak{H}\), so ist auch \(\chi(R)\psi(R)\) ein Charakter \(f\)\textsuperscript{ten} Grades von \(\mathfrak{H}\).}

Dieser neue Charakter ist gleich \(\chi(R)\), wenn \(\psi(R)\) der \emph{Hauptcharakter} ist. Er braucht aber auch in anderen Fällen nicht von \(\chi(R)\) verschieden zu sein, nämlich, wenn \(\chi(R) = 0\) ist für jedes solche Element \(R\), wofür \(\psi(R)\) von 1 verschieden ist.

Seien \(u_1,\penalty300  u_2,\penalty300  \cdots u_f\) die \(f\) Werthe von \(-u\), wofür
\[\Phi(x + u\varepsilon) = (u + u_1)(u + u_2) \cdots (u + u_f) \tag{5.}\]
verschwindet. Seien \(a,\penalty300  v_1,\penalty300  v_2,\penalty300  \cdots v_n\) Constanten und
\[g(u) = a(u + v_1)(u + v_2) \cdots (u + v_n)\] \NFolio{F92}{1351}eine ganze Function von \(u\). Dann ist auch, falls man die Variabele \(u\) durch die Matrix \((x)\) ersetzt,
\[(y) = g\big((x)\big) = a\big((x) + v_1(\varepsilon)\big)\big((x) + v_2(\varepsilon)\big) \cdots \big((x) + v_n(\varepsilon)\big).\]
Mithin findet man durch wiederholte Anwendung der Relation \Go{de-q-F92-1-9}{(9.)} \Go{de-F92-s1}{§ 1}
\[\Phi(y) = a^f \Phi(x + v_1\varepsilon)\Phi(x + v_2\varepsilon) \cdots \Phi(x + v_n\varepsilon).\]
Setzt man hier
\[\Phi(x + v\varepsilon) = (u_1 + v)(u_2 + v) \cdots (u_f + v),\]
so ergiebt sich der Satz: Ist die Matrix \((y) = g\big((x)\big)\) eine ganze Function der Matrix \((x)\), so ist
\[\Phi(y) = g(u_1) g(u_2) \cdots g(u_f).\]
Ersetzt man hier \(g(u)\) durch \(g(u) + v\), wo \(v\) ein Parameter ist, behält aber die Abkürzung \((y)\) für \(g\big((x)\big)\) bei, so ergiebt sich die Gleichung
\[\Phi(y + v\varepsilon) = \big(v + g(u_1)\big)\big(v + g(u_2)\big) \cdots \big(v + g(u_f)\big).\]
Ist z. B. \(g(u) = u^n\), so ist
\[\Phi(x^{(n)} + v\varepsilon) = (v + u_1^n)(v + u_2^n) \cdots (v + u_f^n).\]
Durch Vergleichung der Coefficienten von \(v^{f-1}\) erhält man daraus nach \Go{de-q-F92-3-4}{(4.)}\FA{q-F92-3-6}
\[S_n = \sum\limits_{R} \chi(R) x_R^{(n)}, \tag{6.}\]
wo \(S_n\) die Summe der \(n\)\textsuperscript{ten} Potenzen der \(f\) Grössen \(u_1,\penalty300  u_2,\penalty300  \cdots u_f\) ist. Nach Formel \Go{de-q-F92-1-6}{(6.)} \Go{de-F92-s1}{§ 1} kann man dafür auch schreiben\FA{q-F92-3-7}
\[S_n = \sum\limits_{R_1, R_2, \cdots R_n} \chi(R_1 R_2 \cdots R_n) x_{R_1} x_{R_2} \cdots x_{R_n}, \tag{7.}\]
wo jeder der \(n\) Summationsbuchstaben \(R_1,\penalty300  R_2,\penalty300  \cdots R_n\) unabhängig von den anderen die \(h\) Elemente von \(\mathfrak{H}\) durchläuft.

Aus den Potenzsummen \(S_n\) kann man aber die Coefficienten \(\Phi_n\) der Function \Go{de-q-F92-3-2}{(2.)} berechnen nach der Formel\FA{q-F92-3-8}
\[(-1)^n \Phi_n = \sum \frac{(-1)^{a+b+c+\cdots} S_1^a S_2^b S_3^c \cdots}{1^a 2^b 3^c \cdots a!\, b!\, c! \cdots}, \qquad (a + 2b + 3c + \cdots = n) \tag{8.}\]
wo \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) alle ganzen Zahlen (\(\geq 0\)) durchlaufen, die der Bedingung \(a + 2b + 3c + \cdots = n\) genügen. Diese Formel gilt auch, wenn \(n > f\) ist, falls dann \(\Phi_n = 0\) gesetzt wird. Mit ihrer Hülfe werden wir die Functionen \(\Phi_2,\penalty300  \Phi_3,\penalty300  \cdots\) und besonders \(\Phi_f = \Phi\) darstellen. Die Coefficienten von \(\Phi\) sind ganze Functionen der \(h\) Constanten \(\chi(R)\), deren Coefficienten rationale Zahlen sind. Wählt man \(n > f\), so ergeben sich aus jener Formel Relationen, denen die \(h\) Grössen \(\chi(R)\) genügen müssen. Ehe ich aber zu diesen Rechnungen übergehe, muss ich eine wichtige Eigenschaft der Function \(\chi(R)\) vorausschicken.

\NFolio{F92}{1352}Setzt man in der Gleichung \Go{de-q-F92-1-9}{(9.)} \Go{de-F92-s1}{§ 1} die Variabelen \(y_R = 0\) ausser einer, \(y_A\), so erhält man
\[\Phi(x_{RA^{-1}}) = \vartheta(A)\Phi(x_R), \tag{9.}\]
wo \(\vartheta(A)\) den Coefficienten von \(x_A^f\) in \(\Phi(x_R)\) bezeichnet. Setzt man aber die Variabelen \(x_R = 0\) ausser einer, \(x_A\) (und ersetzt dann den Buchstaben \(y\) durch \(x\)), so erhält man\FA{q-F92-3-10}
\[\Phi(x_{A^{-1}R}) = \vartheta(A)\Phi(x_R). \tag{10.}\]
Ersetzt man hier, falls \(B\) ein festes Element ist, für jeden Index \(R\) die Variabele \(x_R\) durch \(x_{B^{-1}R}\), so findet man
\[\Phi(x_{B^{-1}A^{-1}R}) = \vartheta(A)\Phi(x_{B^{-1}R}) = \vartheta(A)\vartheta(B)\Phi(x_R).\]
Ersetzt man dagegen in der Gleichung \Go{de-q-F92-3-10}{(10.)} \(A\) durch \(AB\), so wird
\[\Phi(x_{B^{-1}A^{-1}R}) = \vartheta(AB)\Phi(x_R).\]

Mithin ist \(\vartheta(AB) = \vartheta(A)\vartheta(B)\), und demnach ist \(\vartheta(R)\) ein Charakter ersten Grades der Gruppe \(\mathfrak{H}\), eine Einheitswurzel. Ist \(A\) ein festes Element, und setzt man für jedes \(R\) \(y_R = x_{RA^{-1}}\), so ist
\[y_{P,Q} = y_{PQ^{-1}} = x_{PQ^{-1}A^{-1}} = x_{P,AQ}.\]
Wenn man aber in der Determinante \(|x_{P,Q}|\) \(Q\) durch \(AQ\) ersetzt, so wird dadurch nur die Reihenfolge der \(h\) Spalten geändert. Ist \(m\) die Ordnung des Elementes \(A\), so besteht jene Permutation der \(h\) Spalten aus lauter Cyklen der Ordnung \(m\). Die Anzahl dieser Cyklen ist mithin \(\frac{h}{m}\), und folglich ist die Permutation eine gerade oder ungerade, je nachdem \(h - \frac{h}{m}\) gerade oder ungerade ist. Daher ist
\[\Theta(x_{RA^{-1}}) = (-1)^{h - \frac{h}{m}} \Theta(x_R),\]
also
\[\prod (\vartheta A)^e = (-1)^{h - \frac{h}{m}}.\text{\Sic{f436}} \tag{11.}\]

Ersetzt man in der Gleichung \Go{de-q-F92-3-10}{(10.)} \(x_R\) durch \(x_{RA}\), so erhält man
\[\Phi(x_{A^{-1}RA}) = \vartheta(A)\ \Phi(x_{RA}) = \vartheta(A)\vartheta(A^{-1})\Phi(x_R),\]
also\FA{q-F92-3-12}
\[\Phi(x_{A^{-1}RA}) = \Phi(x_R). \tag{12.}\]
Die Function \(\Phi(x_R)\) bleibt also ungeändert, wenn man für jeden Index \(R\) die Variabele \(x_R\) durch \(x_{A^{-1}RA}\) ersetzt, wo \(A\) ein festes Element von \(\mathfrak{H}\) ist. Dabei bleibt die Variabele \(x_E\) ungeändert. Durch Vergleichung der Coefficienten von \(x_E^{f-1} x_R\) ergiebt sich aber aus \Go{de-q-F92-3-12}{(12.)} \(\chi(ARA^{-1}) = \chi(R)\) oder, wenn man \(R = BA\) setzt,\NFolio{F92}{1353}\FA{q-F92-3-13}
\[\chi(AB) = \chi(BA). \tag{13.}\]
Theilt man also die \(h\) Elemente von \(\mathfrak{H}\) in Classen conjugirter Elemente, so hat \(\chi(R)\) für alle Elemente \(R\) einer Classe denselben Werth.

Nunmehr wende ich mich zur Berechnung der Functionen \(\Phi_n\) mit Hülfe der Formel \Go{de-q-F92-3-8}{(8.)}. Zunächst ist nach \Go{de-q-F92-3-6}{(6.)}
\[\begin{gathered} \Phi_1 = S_1 = \sum \chi(A) x_A, \\ 2\Phi_2 = S_1^2 - S_2 = \sum \big(\chi(A)\chi(B) - \chi(AB)\big) x_A x_B, \\ \begin{aligned} 6\Phi_3 = S_1^3 - 3S_1 S_2 + 2S_3 = \sum \big(&\chi(A)\chi(B)\chi(C) - \chi(A)\chi(BC) - \chi(B)\chi(AC) \\ &- \chi(C)\chi(AB) + \chi(ABC) + \chi(ACB)\big) x_A x_B x_C. \end{aligned} \end{gathered}\]

Ich setze daher
\[\begin{aligned} \chi(A, B) &= \chi(A)\chi(B) - \chi(AB) \\ \chi(A, B, C) &= \chi(A)\chi(B)\chi(C) - \chi(A)\chi(BC) - \chi(B)\chi(AC) \\ &\quad - \chi(C)\chi(AB) + \chi(ABC) + \chi(ACB). \end{aligned} \tag{14.}\]
Dieser Ausdruck ist symmetrisch in \(A,\penalty300  B,\penalty300  C\), weil \(\chi(ABC)\) bei cyklischer Vertauschung der Elemente \(A,\penalty300  B,\penalty300  C\) nach \Go{de-q-F92-3-13}{(13.)} ungeändert bleibt. Das allgemeine Bildungsgesetz der Coefficienten der Function\FA{q-F92-3-15}
\[n!\, \Phi_n(x) = \sum\limits_{R_1, R_2, \cdots R_n} \chi(R_1, R_2, \cdots R_n) x_{R_1} x_{R_2} \cdots x_{R_n} \tag{15.}\]
ist etwas complicirt: Seien \(A,\penalty300  B,\penalty300  C,\penalty300  D,\penalty300  F,\penalty300  G,\penalty300  H,\penalty300  \cdots L,\penalty300  M\) irgend \(n\) verschiedene oder gleiche unter den \(h\) Elementen von \(\mathfrak{H}\). Man bilde die \(n!\) Permutationen von \(n\) Symbolen und zerlege jede derselben in cyklische Factoren. Setzt man dann für die \(n\) Symbole die \(n\) Elemente \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots L,\penalty300  M\), so sei etwa\FA{q-F92-3-16}
\[(ABCD)(FGH) \cdots (LM) \tag{16.}\]
eine dieser \(n!\) Permutationen. Man ordne ihr das Product\FA{q-F92-3-17}
\[\pm \chi(ABCD)\chi(FGH) \cdots \chi(LM) \tag{17.}\]
zu, wo das Vorzeichen \(+\) oder \(-\) zu wählen ist, je nachdem die Permutation \Go{de-q-F92-3-16}{(16.)} gerade oder ungerade ist. In der Permutation \Go{de-q-F92-3-16}{(16.)} bedeutet das Zeichen \((FGH)\), dass die drei Symbole \(F,\penalty300  G,\penalty300  H\) cyklisch vertauscht werden sollen, in dem Ausdruck \Go{de-q-F92-3-17}{(17.)} aber bedeutet \(FGH\) das Product der drei Elemente \(F,\penalty300  G,\penalty300  H\).

Eine gegebene Permutation kann nur in einer Weise als Product von cyklischen Factoren dargestellt werden. Doch kann man die einzelnen Cyklen beliebig anordnen und innerhalb eines jeden Cyklus, ohne dass er seine Bedeutung ändert, die Symbole cyklisch vertauschen. Andere Umstellungen aber sind nicht zulässig. So ist die Permutation \Go{de-q-F92-3-16}{(16.)} gleich\NFolio{F92}{1354}
\[(GHF)\ (ML) \cdots (CDAB).\]
In dem entsprechenden Producte \Go{de-q-F92-3-17}{(17.)} sind aber dieselben Änderungen gestattet, denn \(\chi(ABCD)\) bleibt ungeändert, wenn man die Elemente \(A,\penalty300  B,\penalty300  C,\penalty300  D\) cyklisch vertauscht. Die Summe der den \(n!\) Permutationen entsprechenden \(n!\) Producte sei
\[\chi(A, B, C, \cdots L, M) = \sum{}^{(n)} (\pm \prod \chi). \tag{18.}\]
Diese Function bleibt ungeändert, wenn man die \(n\) Elemente
\[A, B, C, \cdots L, M\]
beliebig unter einander vertauscht. Besteht die Permutation \Go{de-q-F92-3-16}{(16.)} aus \(l\) Cyklen, so ist sie gerade oder ungerade, je nachdem \(n - l\) gerade oder ungerade ist. Daher kann man auch schreiben\FA{q-F92-3-19}
\[(-1)^n \chi(A, B, C, \cdots L, M) = \sum{}^{(n)} (\prod - \chi). \tag{19.}\]
Z. B. ist, gleichgültig ob die durch \(A,\penalty300  B,\penalty300  C,\penalty300  D\) bezeichneten Elemente verschieden sind oder nicht,\FA{q-F92-3-20}
\[\begin{aligned} \chi(A, B, C, D) = \\ \chi(A)\chi(B)\chi(C)\chi(D) - \chi(B)\chi(C)\chi(AD) - \chi(A)\chi(C)\chi(BD) - \chi(A)\chi(B)\chi(CD) \\ - \chi(A)\chi(D)\chi(BC) - \chi(B)\chi(D)\chi(AC) - \chi(C)\chi(D)\chi(AB) \\ + \chi(BC)\chi(AD) + \chi(AC)\chi(BD) + \chi(AB)\chi(CD) \\ + \chi(A)\chi(BCD) + \chi(B)\chi(ACD) + \chi(C)\chi(ABD) + \chi(D)\chi(ABC) \\ + \chi(A)\chi(BDC) + \chi(B)\chi(ADC) + \chi(C)\chi(ADB) + \chi(D)\chi(ACB) \\ - \chi(ABCD) - \chi(ACBD) - \chi(BACD) - \chi(BCAD) - \chi(CABD) - \chi(CBAD). \end{aligned} \tag{20.}\]

Ich bilde nun die Summe
\[(-1)^n \sum \chi(A, B, C, \cdots L, M)\ x_A x_B x_C \cdots x_L x_M,\]
worin jeder der \(n\) Summationsbuchstaben \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots L,\penalty300  M\) unabhängig von den anderen die \(h\) Elemente von \(\mathfrak{H}\) durchläuft. Der Ausdruck \((-1)^n \chi(A,\penalty300  B,\penalty300  C,\penalty300  \cdots L,\penalty300  M)\) ist eine Summe von \(n!\) Producten \(\prod (-\chi)\). Die Permutation der \(n\) Symbole, aus welcher eins dieser Producte gebildet ist, möge aus \(a\) Cyclen von 1 Symbole, \(b\) von 2 Symbolen, \(c\) von 3 Symbolen u. s. w. bestehen, so dass \(a + 2b + 3c + \cdots = n\) ist. Multiplicirt man dann dies Product \(\prod (-\chi)\) mit \(x_A x_B x_C \cdots x_L x_M\) und summirt, so erhält man nach \Go{de-q-F92-3-7}{(7.)}
\[(-1)^{a+b+c+\cdots} S_1^a S_2^b S_3^c \cdots.\]
Dies Glied ergiebt sich so oft, als es Permutationen giebt, die sich in der angegebenen Art als Product von cyklischen Factoren darstellen lassen, also (\textsc{Cauchy}, \emph{Comptes rendus} tom. 21, p. 604)
\[\frac{n!}{1^a 2^b 3^c \cdots a!\, b!\, c! \cdots}\]
Mal. Mithin ist die betrachtete Summe gleich\NFolio{F92}{1355}
\[n! \sum \frac{(-1)^{a+b+c+\cdots} S_1^a S_2^b S_3^c \cdots}{1^a 2^b 3^c \cdots a!\, b!\, c! \cdots} = n!\, (-1)^n \Phi_n.\]
Damit ist die Formel \Go{de-q-F92-3-15}{(15.)} bewiesen. Ist also \(n > f\), so ist
\[\chi(R_1, R_2, \cdots R_n) = 0 \qquad (n > f). \tag{21.}\]

In jedem der \((n+1)!\) Producte der Summe \(\chi(R,\penalty300  R_1,\penalty300  R_2,\penalty300  \cdots R_n)\) stelle man den Factor, der das mit \(R\) bezeichnete Element enthält, an die erste Stelle, und in diesem Factor selbst stelle man mit Hülfe einer cyklischen Vertauschung \(R\) an die erste Stelle. Dann nehme man zuerst die Producte, die den Factor \(\chi(R)\) enthalten, dann die, worin auf \(R\) das Element \(R_1\) folgt, dann die, worin auf \(R\) das Element \(R_2\) folgt u. s. w. Auf diese Weise erhält man die Recursionsformel\FA{q-F92-3-22}
\[\begin{gathered} \chi(R, R_1, R_2, R_3, \cdots R_n) = \chi(R)\chi(R_1, R_2, R_3, \cdots R_n) \\ - \chi(RR_1, R_2, R_3, \cdots R_n) - \chi(R_1, RR_2, R_3, \cdots R_n) - \chi(R_1, R_2, RR_3, \cdots R_n) \\ - \cdots - \chi(R_1, R_2, R_3, \cdots RR_n). \end{gathered} \tag{22.}\]

Daraus geht hervor, dass, wenn für einen Werth von \(n\) die Grössen \(\chi(R_1,\penalty300  R_2,\penalty300  \cdots R_n)\) sämmtlich verschwinden, dasselbe auch für jeden grösseren Werth von \(n\) eintreten muss. Speciell ist
\[\chi(E, R_1, R_2, \cdots R_n) = (f-n)\chi(R_1, R_2, \cdots R_n). \tag{23.}\]

\Head{\SecMark{F92-s4}{§ 4}§ 4.}
Differentiirt man die Gleichung \(\Phi(z) = \Phi(x)\Phi(y)\) nach \(y_A\), so erhält man
\[\sum\limits_{R} \frac{\partial \Phi(z)}{\partial z_R} x_{RA^{-1}} = \Phi(x) \frac{\partial \Phi(y)}{\partial y_A},\]
und wenn man \(y_R = \varepsilon_R\) setzt,\FA{q-F92-4-1}
\[\sum\limits_{R} \frac{\partial \Phi(x)}{\partial x_R} x_{RA^{-1}} = \chi(A)\Phi(x). \tag{1.}\]
Differentiirt man aber jene Gleichung nach \(x_A\), so findet man auf demselben Wege
\[\sum\limits_{R} \frac{\partial \Phi(x)}{\partial x_R} x_{A^{-1}R} = \chi(A)\Phi(x). \tag{2.}\]
In diesen Gleichungen ersetze ich \(x_E\) durch \(x_E - u\). Dann ergiebt sich daraus, da
\[\frac{\partial l\Phi(x - u\varepsilon)}{\partial u} = \frac{1}{u - u_1} + \cdots + \frac{1}{u - u_f} = \sum\limits_{n}{}_0^\infty \frac{S_n}{u^{n+1}}\]
ist, die Recursionsformel
\[\frac{1}{n+1} \frac{\partial S_{n+1}}{\partial x_A} = \frac{1}{n} \sum\limits_{R} \frac{\partial S_n}{\partial x_R} x_{RA^{-1}} = \frac{1}{n} \sum\limits_{R} \frac{\partial S_n}{\partial x_R} x_{A^{-1}R}, \qquad (n > 0) \tag{3.}\] \NFolio{F92}{1356}aus der sich ein neuer Beweis für die Formel \Go{de-q-F92-3-7}{(7.)} \Go{de-F92-s3}{§ 3} ableiten lässt. Differentiirt man die Gleichung \Go{de-q-F92-4-1}{(1.)} nach \(x_S\), multiplicirt sie dann mit \(x_{SB^{-1}}\) und summirt nach \(S\), so erhält man die Gleichung
\[\sum\limits_{R,S} \frac{\partial^2 \Phi}{\partial x_R \partial x_S} x_{RA^{-1}} x_{SB^{-1}} = \big(\chi(A)\chi(B) - \chi(BA)\big)\Phi,\]
aus der sich direct die Formel \Go{de-q-F92-3-13}{(13.)} \Go{de-F92-s3}{§ 3} ergiebt. Ebenso ist allgemein, wenn \(A,\penalty300  B,\penalty300  \cdots M\) irgend \(n\) Elemente von \(\mathfrak{H}\) sind,
\[\sum\limits_{R,S,\cdots V} \frac{\partial^n \Phi}{\partial x_R \partial x_S \cdots \partial x_V} x_{RA^{-1}} x_{SB^{-1}} \cdots x_{VM^{-1}} = \chi(A, B, \cdots M)\Phi\]

Hier mache ich von jenen Relationen eine andere Anwendung. Setzt man
\[y_{R^{-1}} = \frac{\partial \Phi(x - u\varepsilon)}{\partial x_R},\]
so lauten sie
\[\sum\limits_{R} y_{PR^{-1}} (x_{RQ^{-1}} - u\varepsilon_{RQ^{-1}}) = \sum\limits_{R} (x_{PR^{-1}} - u\varepsilon_{PR^{-1}}) y_{RQ^{-1}} = \chi(QP^{-1})\Phi(x - u\varepsilon).\]

Ich setze noch \(\chi(R^{-1}) = \chi'(R)\) und bezeichne die Matrix \(\big(\chi'(PQ^{-1})\big)\) kurz mit \((\chi')\). Dann drückt diese Formel die folgende Beziehung zwischen Matrizen aus\FA{q-F92-4-4}
\[(y)\big((x) - u(\varepsilon)\big) = \big((x) - u(\varepsilon)\big)(y) = (\chi')\Phi(x - u\varepsilon). \tag{4.}\]
Mithin ist \((y)(x) = (x)(y)\). Ist also, nach Potenzen von \(u\) entwickelt, \((y) = (p) + (q)u + (r)u^2 + \cdots\), so ist \((x)\) mit jeder der Matrizen \((p),\penalty300  (q),\penalty300  (r),\penalty300  \cdots\) vertauschbar. Entwickelt man nun in der Relation \Go{de-q-F92-4-4}{(4.)} auch \(\Phi(x - u\varepsilon)\) nach Potenzen von \(u\), so müssen die Coefficienten der einzelnen Potenzen von \(u\) auf beiden Seiten übereinstimmen. Die so erhaltenen Gleichungen füge man wieder zusammen, nachdem man sie, statt mit den Potenzen der Variabelen \(u\), mit den entsprechenden Potenzen der Matrix \((x)\) multiplicirt hat. Dies Verfahren führt zu demselben Resultate, wie wenn man direct in der Gleichung \Go{de-q-F92-4-4}{(4.)} die Variabele \(u\) durch die Matrix \((x)\) ersetzt. (Ausführlicher ist diese Schlussweise entwickelt \emph{V.}, S. 605.) Dann ergiebt sich \((\chi')\Phi(x - (x)\varepsilon) = 0\) oder deutlicher \((\chi')\Phi(x_E - (x),\penalty300  x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \cdots) = 0\) und noch ausführlicher nach \Go{de-q-F92-3-2}{(2.)} \Go{de-F92-s3}{§ 3}\FA{q-F92-4-5}
\[(\chi')\big((x)^f - (x)^{f-1}\Phi_1 + (x)^{f-2}\Phi_2 - \cdots + (-1)^f (x)^0 \Phi_f\big) = 0. \tag{5.}\]
Multiplicirt man noch mit \((x)^{n-f}\), so erhält man
\[\sum\limits_{R} \chi(AR)\big(x_R^{(n)} - x_R^{(n-1)}\Phi_1 + x_R^{(n-2)}\Phi_2 - \cdots + (-1)^f x_R^{(n-f)}\Phi_f\big) = 0. \tag{6.}\]
Setzt man \(n = f\), und bestimmt man den Coefficienten von \(x_S^f\), so findet man
\[\chi\big(AS^f\big) - \vartheta_1(S)\chi\big(AS^{f-1}\big) + \vartheta_2(S)\chi\big(AS^{f-2}\big) - \cdots + (-1)^f \vartheta_f(S)\chi(A) = 0, \tag{7.}\] \NFolio{F92}{1357}wo\FA{q-F92-4-8}
\[\vartheta_n(S) = \frac{1}{n!} \chi(S, S, \cdots S) \tag{8.}\]
der Coefficient von \(x_S^n\) in \(\Phi_n\) ist, also von \(A\) unabhängig ist. Speciell ist \(\vartheta_1(S) = \chi(S)\) und \(\vartheta_f(S) = \vartheta(S)\). Setzt man in der Function \(\Phi(x_E + u,\penalty300  x_A,\penalty300  x_B,\penalty300  \cdots x_S,\penalty300  \cdots)\) alle Variabelen gleich Null ausser \(u\) und \(x_S\), so wird\FA{q-F92-4-9}
\[\Phi(u, 0, 0, \cdots x_S, 0, \cdots) = u^f + \vartheta_1(S)u^{f-1}x_S + \vartheta_2(S)u^{f-2}x_S^2 + \cdots + \vartheta_f(S)x_S^f. \tag{9.}\]
Daher ist \(\vartheta_n(E) = \binom{f}{n}\).

\Head{\SecMark{F92-s5}{§ 5}§ 5.}
Die bisherigen Ergebnisse habe ich allein aus der Relation \Go{de-q-F92-1-9}{(9.)} \Go{de-F92-s1}{§ 1} abgeleitet, ohne dabei die Unzerlegbarkeit von \(\Phi\) und den Exponenten \(e\) der Potenz von \(\Phi\) zu benutzen, durch welche die Gruppendeterminante \(\Theta\) theilbar ist. Jede der \(h\) Variabelen \(x_R\) kommt in jeder Zeile und in jeder Spalte von \(\Theta\) einmal vor, im Ganzen also an \(h\) Stellen. An jeder dieser \(h\) Stellen ist ihr aber dieselbe Unterdeterminante complementär, wie ich \emph{Ch.} \Go{de-F91-s6}{§ 6} gezeigt habe. Ist also \(\Theta_{P,Q}\) die Unterdeterminante, die dem Elemente \(x_{P,Q}\) in der Determinante \(\Theta = |x_{P,Q}|\) complementär ist, so ist\FA{q-F92-5-1}
\[\Theta_{P,Q} = \frac{1}{h} \frac{\partial \Theta}{\partial x_{PQ^{-1}}} = \Theta_{PQ^{-1}}, \tag{1.}\]
falls man \(h\Theta_R = \frac{\partial \Theta}{\partial x_R}\) setzt. Die Unterdeterminanten von \(\Theta\) bilden demnach eine Matrix, welche dieselben Symmetrieeigenschaften hat, wie die Matrix \((x)\). Nach den bekannten Relationen zwischen den Elementen einer Determinante und den ihnen complementären Unterdeterminanten ist
\[\sum\limits_{R} x_{P,R} \Theta_{Q,R} = \sum\limits_{R} x_{R,P} \Theta_{R,Q} = \varepsilon_{P,Q} \Theta\]
oder
\[\sum\limits_{R} x_{AR} \frac{\partial \Theta}{\partial x_R} = \sum\limits_{R} x_{RA} \frac{\partial \Theta}{\partial x_R} = \varepsilon_A h\Theta. \tag{2.}\]
Nach \Go{de-q-F92-1-7}{(7.)} \Go{de-F92-s1}{§ 1} ist \(\Theta = \Phi^e \Psi\), wo \(\Psi\) zu \(\Phi\) theilerfremd ist. Mithin ist
\[\sum\limits_{R} x_{AR} \left( e \frac{\partial l\Phi}{\partial x_R} + \frac{\partial l\Psi}{\partial x_R} \right) = \varepsilon_A h\]
oder
\[\sum\limits_{R} x_{AR} \left( e\Psi \frac{\partial \Phi}{\partial x_R} + \Phi \frac{\partial \Psi}{\partial x_R} \right) = \varepsilon_A h\Phi\Psi.\]
Da \(\Psi\) zu \(\Phi\) theilerfremd ist, so ist folglich \(\sum x_{AR} \frac{\partial \Phi}{\partial x_R}\) durch \(\Phi\) theilbar, \NFolio{F92}{1358}und weil beide Functionen von demselben Grade sind, so können sie sich nur um einen constanten Factor unterscheiden. Dieser ergiebt sich durch die Vergleichung der Coefficienten von \(x_E^f\), und mithin besteht die Formel\FA{q-F92-5-3}
\[\sum\limits_{R} x_{AR} \frac{\partial \Phi}{\partial x_R} = \sum\limits_{R} x_{RA} \frac{\partial \Phi}{\partial x_R} = \chi(A^{-1})\Phi, \tag{3.}\]
die auf einem anderen Wege schon in \Go{de-F92-s4}{§ 4} abgeleitet ist. Multiplicirt man die Gleichung
\[\sum\limits_{S} x_{RS} \frac{\partial \Phi}{\partial x_S} = \chi(R^{-1})\Phi\]
mit \(\Theta_{RA}\) und summirt nach \(R\), so erhält man
\[h\Theta \frac{\partial \Phi}{\partial x_A} = \Phi \sum \chi(R^{-1}) \frac{\partial \Theta}{\partial x_{RA}} = \Phi \sum \chi(AR^{-1}) \frac{\partial \Theta}{\partial x_R}.\]
Setzt man hier \(\Theta = \Phi^e \Psi\), so erhält man
\[h\Psi \frac{\partial \Phi}{\partial x_A} = \sum \chi(AR^{-1}) \left( e\Psi \frac{\partial \Phi}{\partial x_R} + \Phi \frac{\partial \Psi}{\partial x_R} \right),\]
und folglich ist
\[\frac{h}{e} \frac{\partial \Phi}{\partial x_A} = \sum\limits_{R} \chi(AR^{-1}) \frac{\partial \Phi}{\partial x_R}, \tag{4.}\]
weil die Differenz dieser beiden Functionen durch \(\Phi\) theilbar und nur vom Grade \(f - 1\) ist. Setzt man aber \(\Theta = \Phi'^{e'} \Psi'\), wo \(\Phi'\) ein von \(\Phi\) verschiedener Primfactor von \(\Theta\) ist, so erhält man
\[h\Phi'\Psi' \frac{\partial \Phi}{\partial x_A} = \Phi \sum \chi(AR^{-1}) \left( e'\Psi' \frac{\partial \Phi'}{\partial x_R} + \Phi' \frac{\partial \Psi'}{\partial x_R} \right),\]
und folglich ist
\[\sum \chi(AR^{-1}) \frac{\partial \Phi'}{\partial x_R} = 0, \tag{5.}\]
weil diese Function durch \(\Phi'\) theilbar ist. Vergleicht man in diesen Relationen die Coefficienten von \(x_E^{f-1}\) (bez. \(x_E^{f'-1}\)), so ergiebt sich
\[\sum \chi(AR^{-1})\chi(R) = \frac{h}{e} \chi(A), \quad \sum \chi(AR^{-1})\psi(R) = 0,\]
wo \(\psi(R)\) der der Primfunction \(\Phi'\) entsprechende Charakter ist. Man kann diese Gleichungen auch schreiben\FA{q-F92-5-6}
\[\sum \chi(R)\chi(S) = \frac{h}{e} \chi(A), \quad \sum \chi(R)\psi(S) = 0 \qquad (RS = A) \tag{6.}\]
oder\FA{q-F92-5-7}
\[\sum\limits_{R} \chi(PR^{-1})\chi(RQ^{-1}) = \frac{h}{e} \chi(PQ^{-1}), \quad \sum\limits_{R} \chi(PR^{-1})\psi(RQ^{-1}) = 0. \tag{7.}\] \NFolio{F92}{1359}Für \(A = E\) ist\FA{q-F92-5-8}
\[\sum\limits_{R} \chi(R)\chi(R^{-1}) = \frac{hf}{e}, \quad \sum\limits_{R} \chi(R)\psi(R^{-1}) = 0. \tag{8.}\]
Daraus fliesst die Folgerung, dass die Werthe \(\chi(E),\penalty300  \chi(A),\penalty300  \chi(B),\penalty300  \cdots\) des Charakters \(\chi\) den entsprechenden Werthen \(\psi(E),\penalty300  \psi(A),\penalty300  \psi(B) \cdots\) des Charakters \(\psi\) nicht proportional sein können. Bezeichnet man die Matrix \(\big(\chi(PQ^{-1})\big)\) kurz mit \((\chi)\), so kann man die Relationen \Go{de-q-F92-5-7}{(7.)} auch auf die Form\FA{q-F92-5-9}
\[(\frac{e}{h} \chi)^2 = (\frac{e}{h} \chi), \quad (\chi)(\psi) = 0 \tag{9.}\]
bringen.

\Head{\SecMark{F92-s6}{§ 6}§ 6.}
Gleichzeitig mit \(P\) durchläuft auch \(P^{-1}\) die \(h\) Elemente von \(\mathfrak{H}\), nur in einer anderen Reihenfolge. Daher ist
\[|x_{P,Q}| = |x_{P^{-1},Q^{-1}}| = |x_{Q^{-1},P^{-1}}|,\]
also
\[|x_{PQ^{-1}}| = |x_{Q^{-1}P}|. \tag{1.}\]
In jeder dieser beiden Determinanten erhält man die Zeilen, indem man für \(P\), die Spalten, indem man für \(Q\) die Elemente \(G_1,\penalty300  G_2,\penalty300  \cdots G_h\) von \(\mathfrak{H}\) setzt. Sind also \(x_R\) und \(y_R\) zwei Systeme von je \(h\) Variabelen, so ist
\[|x_{PQ^{-1}}| = \prod (\Phi(x)^e), \quad |y_{Q^{-1}P}| = \prod (\Phi(y)^e).\]
Die beiden Matrizen \((x_{PQ^{-1}})\) und \((y_{Q^{-1}P})\) sind aber mit einander vertauschbar, es ist
\[\sum\limits_{R} x_{PR^{-1}}\, y_{Q^{-1}R} = \sum\limits_{S} y_{S^{-1}P}\, x_{SQ^{-1}}.\]
Denn setzt man \(SQ^{-1} = PR^{-1}\), also \(S = PR^{-1}Q\), so durchläuft \(S\) gleichzeitig mit \(R\) die \(h\) Elemente von \(\mathfrak{H}\), und es ist auch \(S^{-1}P = Q^{-1}R\). Seien \(a_1,\penalty300  a_2,\penalty300  a_3,\penalty300  \cdots\) die \(h\) Wurzeln der (charakteristischen Gleichung der) Matrix \((x_{PQ^{-1}})\), also die Wurzeln der Gleichung \(|x_{PQ^{-1}} - u\varepsilon_{PQ^{-1}}| = 0\), und \(b_1,\penalty300  b_2,\penalty300  b_3,\penalty300  \cdots\) die \(h\) Wurzeln der Gleichung \(|y_{Q^{-1}P} - u\varepsilon_{PQ^{-1}}| = 0\), also auch der Gleichung \(|y_{PQ^{-1}} - u\varepsilon_{PQ^{-1}}| = 0\). Dann lassen sich (\emph{V.}, S. 602, III) diese beiden Reihen von je \(h\) Wurzeln einander so zuordnen, dass \(a_1 + b_1,\penalty300  a_2 + b_2,\penalty300  a_3 + b_3,\penalty300  \cdots\) die Wurzeln der Matrix \((x_{PQ^{-1}} + y_{Q^{-1}P})\) werden.

Auf diesen allgemeinen Satz komme ich später (\Go{de-F92-s10}{§ 10}) zurück. Hier mache ich jetzt die Voraussetzung, dass für je zwei Elemente von \(\mathfrak{H}\)\FA{q-F92-6-2}
\[y_{BA} = y_{AB} \tag{2.}\]
ist. Theilt man also die \(h\) Elemente von \(\mathfrak{H}\) in Classen conjugirter \NFolio{F92}{1360}Elemente, so hat \(y_R\) für alle Elemente einer Classe denselben Werth, etwa für die Elemente \(R\) der \(\varrho\)\textsuperscript{ten} Classe den Werth \(y_R = y_\varrho\). Ist \(k\) die Anzahl der Classen, so seien die \(k\) Variabelen \(y_0,\penalty300  y_1,\penalty300  \cdots y_{k-1}\), die den \(k\) Classen \((0),\penalty300  (1),\penalty300  \cdots (k-1)\) entsprechen, von einander unabhängig. Da nun \(y_{Q^{-1}P} = y_{PQ^{-1}}\) ist, so ist die Matrix \((y_{PQ^{-1}})\) mit der Matrix \((x_{PQ^{-1}})\) vertauschbar. Jede Matrix \((x)\), welche die in \Go{de-F92-s1}{§ 1} definirten Symmetrieeigenschaften besitzt, ist mit jeder anderen Matrix \((y)\) vertauschbar, deren Elemente ausserdem noch den Bedingungen \Go{de-q-F92-6-2}{(2.)} genügen. Sind daher \(u,\penalty300  v,\penalty300  w\) Variabele, so ist die Determinante
\[|ux_{PQ^{-1}} + vy_{PQ^{-1}} + w\varepsilon_{PQ^{-1}}| = \prod \big(\Phi(ux + vy + w\varepsilon)^e\big)\]
ein Product von linearen Functionen von \(u,\penalty300  v,\penalty300  w\), und mithin ist auch
\[\Phi(ux + vy + w\varepsilon) = (u_1 u + v_1 v + w)(u_2 u + v_2 v + w) \cdots (u_f u + v_f v + w), \tag{3.}\]
wo \(u_1,\penalty300  v_1,\penalty300  \cdots u_f,\penalty300  v_f\) von \(u,\penalty300  v,\penalty300  w\) unabhängig sind. Den Coefficienten von \(w\) kann man in jeder dieser \(f\) linearen Functionen gleich 1 voraussetzen, weil die linke Seite für \(u = v = 0\) gleich \(w^f\) wird. Setzt man \(v = 0\) und \(u = 1\), so erhält man
\[\Phi(x + w\varepsilon) = (u_1 + w)(u_2 + w) \cdots (u_f + w), \tag{4.}\]
setzt man \(u = 0\) und \(v = 1\),
\[\Phi(y + w\varepsilon) = (v_1 + w)(v_2 + w) \cdots (v_f + w). \tag{5.}\]
Daher hängen \(u_1,\penalty300  u_2,\penalty300  \cdots u_f\) nur von den \(h\) Variabelen \(x_R\) ab und haben dieselbe Bedeutung wie in \Go{de-F92-s3}{§ 3}, während \(v_1,\penalty300  v_2,\penalty300  \cdots v_f\) nur von den \(k\) Variabelen \(y_\varrho\) abhängen.

Da \(\Phi(x)\) unzerlegbar ist, so ist auch \(\Phi(x + w\varepsilon)\) als Function von \(w\) irreducibel, d. h. dieser Ausdruck kann nicht als Product zweier ganzen Functionen von \(w\) dargestellt werden, deren Coefficienten rationale Functionen der \(k\)\Sic{f437} unabhängigen Variabelen \(x_R\) sind. Betrachtet man die \(k\) Grössen \(y_\varrho\) als constant, so ist auch \(v_1\) eine Constante, und mithin ist auch
\[\Phi(x_E + v_1 + w, x_A, x_B, \cdots) = (u_1 + v_1 + w)(u_2 + v_1 + w) \cdots (u_f + v_1 + w)\]
als Function von \(w\) irreducibel. Diese Function hat aber mit der Function
\[\Phi(x + y + w) = (u_1 + v_1 + w)(u_2 + v_2 + w) \cdots (u_f + v_f + w)\text{\Sic{f438}}\]
den linearen Factor \(u_1 + v_1 + w\) gemeinsam. Folglich müssen beide Functionen identisch sein. Setzt man \(w = 0\) und \(v_1 = \eta\), so ist also\FA{q-F92-6-6}
\[\Phi(x_E + y_E, x_A + y_A, x_B + y_B, \cdots) = \Phi(x_E + \eta, x_A, x_B, \cdots), \tag{6.}\]
wo \(\eta\) nur von den Variabelen \(y_R\) abhängt. Setzt man die Variabelen \(x_R\) alle gleich Null ausser \(x_E = u\), so erhält man\NFolio{F92}{1361}\FA{q-F92-6-7}
\[\Phi(y_E + u, y_A, y_B, \cdots) = (u + \eta)^f, \qquad (y_{BA} = y_{AB}) \tag{7.}\]
und daraus durch Vergleichung der Coefficienten von \(u^{f-1}\)
\[f\eta = \sum \chi(R) y_R. \tag{8.}\]
So ergiebt sich der Satz:

\emph{Ist für je zwei Elemente \(A\) und \(B\) der Gruppe \(\mathfrak{H}\) \(x_{BA} = x_{AB}\), so wird die Primfunction \(f\)\textsuperscript{ten} Grades \(\Phi(x)\) gleich der \(f\)\textsuperscript{ten} Potenz einer linearen Function \(\xi = \frac{1}{f} \sum \chi(R) x_R\).}

Für alle Elemente \(R\) der \(\varrho\)\textsuperscript{ten} Classe, deren Anzahl \(h_R = h_\varrho\) sei, hat \(\chi(R)\) denselben Werth \(\chi_\varrho\). Ist \(x_{BA} = x_{AB}\), so hat auch \(x_R\) für diese \(h_\varrho\) Elemente denselben Werth \(x_\varrho\). Daher ist \(\sum \chi(R) x_R = \sum h_\varrho \chi_\varrho x_\varrho\). Ist \(\Phi'\) ein von \(\Phi\) verschiedener Primfactor von \(\Theta\), und \(\psi(R)\) der ihm entsprechende Charakter, so können nach \Go{de-F92-s5}{§ 5} die \(k\) Grössen \(\psi_\varrho\) den \(k\) Grössen \(\chi_\varrho\) nicht proportional sein, und mithin können die beiden linearen Functionen \(\sum h_\varrho \psi_\varrho x_\varrho\) und \(\sum h_\varrho \chi_\varrho x_\varrho\) sich nicht etwa nur um einen constanten Factor unterscheiden. Wendet man nun den obigen Satz auf jeden Primfactor von \(\Theta\) an, so erhält man\FA{q-F92-6-9}
\[|x_{PQ^{-1}}| = \prod \left( \frac{1}{f} \sum\limits_{R} \chi(R) x_R \right)^{ef} = \prod (\xi^{ef}). \qquad (x_{BA} = x_{AB}) \tag{9.}\]
Jedem Primfactor \(\Phi\) der Determinante \Go{de-q-F92-1-7}{(7.)} \Go{de-F92-s1}{§ 1}, worin die \(h\) Variabelen \(x_R\) von einander unabhängig sind, entspricht ein Linearfactor \(\xi\) der Determinante \Go{de-q-F92-6-9}{(9.)}, worin \(x_{BA} = x_{AB}\) gesetzt ist. Sind die \(k\) Variabelen \(x_\varrho\) unabhängig, so entsprechen zwei verschiedenen Primfactoren jener Determinante zwei wesentlich verschiedene Linearfactoren der Determinante \Go{de-q-F92-6-9}{(9.)}. Ist \(f\) der Grad der Primfunction \(\Phi\), und \(e\) der Exponent der in \(\Theta\) aufgehenden Potenz von \(\Phi\), so ist \(g = ef\) der Exponent der Potenz des entsprechenden Linearfactors \(\xi\), wodurch die Determinante \Go{de-q-F92-6-9}{(9.)} theilbar ist.

Vergleicht man das erhaltene Resultat mit der Formel \Go{de-q-F92-3-22}{(22.)}, \emph{Ch.} \Go{de-F91-s5}{§ 5}, so erkennt man, dass die Grössen \(\chi_\varrho\), welche dort auf einem ganz anderen Wege als die Charaktere der Gruppe \(\mathfrak{H}\) eingeführt sind, mit den hier definirten Grössen \(\chi(R)\) völlig übereinstimmen, und ebenso die Zahlen \(g = ef\). Nur waren dort die beiden Factoren \(e\) und \(f\) von \(g\) willkürlich gelassen, während sie hier einzeln eine bestimmte Bedeutung haben. Man könnte daher jetzt von allen dort entwickelten Eigenschaften der Charaktere Gebrauch machen. Indessen ziehe ich es vor, die Ergebnisse jener Arbeit von dem hier gewählten Ausgangspunkt aus noch einmal abzuleiten.

\NFolio{F92}{1362}\Head{\SecMark{F92-s7}{§ 7}§ 7.}
Wenn man die Gleichung \Go{de-q-F92-6-6}{(6.)} \Go{de-F92-s6}{§ 6} nach \(y_\varrho\) differentiirt und dann die \(k\) Variabelen \(y_\varkappa\) alle gleich Null setzt, so findet man
\[\sideset{}{'}\sum\limits_{(\varrho)} \frac{\partial \Phi(x)}{\partial x_R} = \frac{h_\varrho \chi_\varrho}{f} \frac{\partial \Phi(x)}{\partial x_E},\]
wo der Summationsbuchstabe \(R\) die \(h_\varrho\) Elemente der \(\varrho\)\textsuperscript{ten} Classe durchläuft. Ist \(A\) ein festes Element, und ersetzt man für jedes \(R\) die Variabele \(x_R\) durch \(x_{AR}\), so ändert sich \(\Phi\) nach \Go{de-q-F92-3-10}{(10.)} \Go{de-F92-s3}{§ 3} nur um einen constanten, von Null verschiedenen Factor. Mithin ist auch
\[\sideset{}{'}\sum\limits_{(\varrho)} \frac{\partial \Phi(x)}{\partial x_{AR}} = \frac{h_\varrho \chi_\varrho}{f} \frac{\partial \Phi(x)}{\partial x_A}, \tag{1.}\]
wo wieder \(R\) die \(h_\varrho\) Elemente der Classe \((\varrho)\) durchläuft. Vergleicht man die Coefficienten von \(x_E^{f-1}\), so erhält man\FA{q-F92-7-2}
\[\sideset{}{'}\sum \chi(AS) = \frac{h_B}{f}\, \chi(A)\, \chi(B), \tag{2.}\]
wo \(S\) die \(h_B\) mit \(B\) conjugirten Elemente durchläuft. Direct erhält man diese Relation, indem man für die Function \Go{de-q-F92-6-7}{(7.)} \Go{de-F92-s6}{§ 6} den Ausdruck \(S_2(y) = \sum \chi(PQ) y_P y_Q = f\eta^2\) berechnet. Setzt man \(S = R^{-1}BR\) und für \(R\) alle \(h\) Elemente von \(\mathfrak{H}\), so wird \(S\) jedem Elemente der Classe von \(B\) gleich und zwar jedem \(\frac{h}{h_B}\) Mal. Daher ist (\emph{Ch.} \Go{de-F91-s5}{§ 5}, \Go{de-q-F91-5-5}{(5.)})\FA{q-F92-7-3}
\[h\chi(A)\chi(B) = f \sum\limits_{R} \chi(AR^{-1}BR). \tag{3.}\]
Zu demselben Resultate gelangt man direct von der Formel \Go{de-q-F92-6-9}{(9.)} \Go{de-F92-s6}{§ 6} aus auf dem \emph{Ch.} S. 1001 angegebenen Wege, also mittelst derselben Schlüsse, die in \Go{de-F92-s1}{§ 1} zu der Formel \Go{de-q-F92-7-9}{(9.)} geführt haben.

Die Anzahl der verschiedenen Primfactoren der Gruppendeterminante \(\Theta\) sei \(l\). Diese \(l\) Functionen \(\Phi\) und die ihnen entsprechenden Charaktere \(\chi\) mögen durch obere Indices \(\lambda = 0,\penalty300  1,\penalty300  \cdots l-1\) von einander unterschieden werden. Nun ist in der Entwicklung der Determinante \(\Theta(x + u\varepsilon)\) nach Potenzen von \(u\) der Coefficient von \(u^{h-1}\) gleich \(hx_E\). Ersetzt man daher in dem Producte
\[\Theta = \prod\limits_{\lambda} \big(\Phi^{(\lambda)e^{(\lambda)}}\big) \tag{4.}\]
\(x_E\) durch \(x_E + u\) und vergleicht dann die Coefficienten von \(x_E^{h-1}\)\Sic{f439}, so erhält man\FA{q-F92-7-5}
\[\sum\limits_{\lambda} e^{(\lambda)}\chi^{(\lambda)}(R) = h\varepsilon_R. \tag{5.}\]
Nun ist nach \Go{de-q-F92-5-8}{(8.)} \Go{de-F92-s5}{§ 5} und \Go{de-q-F92-7-3}{(3.)}
\[\sum\limits_{R} \chi(S^{-1}R^{-1}SR) = \frac{h}{f} \chi(S)\chi(S^{-1}), \quad \sum\limits_{S} \chi(S)\chi(S^{-1}) = \frac{hf}{e},\] \NFolio{F92}{1363}und mithin für jeden Werth von \(\lambda\)
\[\sum\limits_{R,S} \frac{e^{(\lambda)}}{h} \chi^{(\lambda)}(S^{-1}R^{-1}SR) = h,\]
und folglich, da dieser Werth von \(\lambda\) unabhängig ist,
\[\sum\limits_{\lambda} \sum\limits_{R,S} \frac{e^{(\lambda)}}{h} \chi^{(\lambda)}(S^{-1}R^{-1}SR) = hl.\]
Jetzt kehre ich die Reihenfolge der beiden Summationen um. Dann ist nach \Go{de-q-F92-7-5}{(5.)}
\[\sum\limits_{\lambda} \frac{e^{(\lambda)}}{h} \chi^{(\lambda)}(S^{-1}R^{-1}SR) = 0,\]
ausser wenn \(S^{-1}R^{-1}SR = E\), also \(SR = RS\) ist; dann ist die Summe gleich 1. Daher ist \(hl\) gleich der Anzahl der Lösungen der Gleichung \(SR = RS\). Diese aber ist, wie ich \emph{Ch.} S. 987 durch die einfachsten Betrachtungen gezeigt habe, gleich \(hk\), und folglich ist \(l = k\).

\emph{Die Anzahl der verschiedenen Primfactoren der Gruppendeterminante ist gleich der Anzahl der Classen conjugirter Elemente, worin die Elemente der Gruppe zerfallen.}

Durchläuft \(R\) die Classe \((\alpha)\), so durchläuft \(R^{-1}\) die inverse Classe, die ich mit \((\alpha')\) bezeichne. Daher sind die Gleichungen \Go{de-q-F92-5-8}{(8.)} \Go{de-F92-s5}{§ 5} identisch mit\FA{q-F92-7-6}
\[\sum\limits_{\alpha} h_\alpha \chi_\alpha^{(\varkappa)} \chi_{\alpha'}^{(\varkappa)} = \frac{hf^{(\varkappa)}}{e^{(\varkappa)}}, \quad \sum\limits_{\alpha} h_\alpha \chi_\alpha^{(\varkappa)} \chi_{\alpha'}^{(\lambda)} = 0. \tag{6.}\]
Demnach sind die beiden Matrizen des \(k\)\textsuperscript{ten} Grades\FA{q-F92-7-7}
\[\left( \frac{h_\alpha}{h} \chi_\alpha^{(\varkappa)} \right), \quad \left( \frac{e^{(\varkappa)}}{f^{(\varkappa)}} \chi_{\alpha'}^{(\varkappa)} \right) \tag{7.}\]
complementär und folglich bestehen auch die Gleichungen
\[\sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{f^{(\varkappa)}} \chi_\alpha^{(\varkappa)} \chi_{\alpha'}^{(\varkappa)} = \frac{h}{h_\alpha}, \quad \sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{f^{(\varkappa)}} \chi_\alpha^{(\varkappa)} \chi_{\beta'}^{(\varkappa)} = 0.\]
Setzt man also \(h_{\alpha\beta} = h_\alpha\) oder \(0\), je nachdem \((\beta) = (\alpha')\) ist oder nicht, so ist\FA{q-F92-7-8}
\[\sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{f^{(\varkappa)}} \chi_\alpha^{(\varkappa)} \chi_\beta^{(\varkappa)} = \frac{h\ h_{\alpha\beta}}{h_\alpha h_\beta}. \tag{8.}\]
Diese Gleichung erhält man unmittelbar aus der Relation \Go{de-q-F92-7-2}{(2.)}. Ist nämlich \(\chi(A) = \chi_\alpha\) und \(\chi(B) = \chi_\beta\), so lautet diese
\[\sideset{}{'}\sum\limits_{S} \chi^{(\varkappa)}(AS) = \frac{h_\beta}{f^{(\varkappa)}} \chi_\alpha^{(\varkappa)} \chi_\beta^{(\varkappa)},\]
wo \(S\) die \(h_\beta\) Elemente der \(\beta\)\textsuperscript{ten} Classe durchläuft. Daher ist
\[\sum\limits_{\varkappa} \sideset{}{'}\sum\limits_{S} \frac{e^{(\varkappa)}}{h} \chi^{(\varkappa)}(AS) = \frac{h_\beta}{h} \sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{f^{(\varkappa)}} \chi_\alpha^{(\varkappa)} \chi_\beta^{(\varkappa)}.\] \NFolio{F92}{1364}Nun ist aber \(\sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{h} \chi^{(\varkappa)}(AS) = 0\), ausser wenn \(AS = E\), also \(S = A^{-1}\) ist. Dann ist die Summe gleich 1. Das letztere tritt aber stets und nur dann ein, wenn \((\beta) = (\alpha')\) ist, und so ergiebt sich die Gleichung \Go{de-q-F92-7-8}{(8)}. Sowohl aus dieser wie aus \Go{de-q-F92-7-6}{(6.)} folgt, dass die Determinante \(k\)\textsuperscript{ten} Grades\FA{q-F92-7-9}
\[|\chi_\alpha^{(\varkappa)}| \tag{9.}\]
von Null verschieden ist.

Sei allgemeiner \(A\) ein bestimmtes Element der \(\alpha\)\textsuperscript{ten} Classe und \(R\) ein veränderliches Element, das die \(h_\alpha\) mit \(A\) conjugirten Elemente durchläuft. Dieselbe Bedeutung mögen für die \(\beta\)\textsuperscript{te} Classe die Zeichen \(B\) und \(S\), für die \(\gamma\)\textsuperscript{te} die Zeichen \(C\) und \(T\) haben. Dann ist nach \Go{de-q-F92-7-2}{(2.)}
\[\sideset{}{'}\sum\limits_{R} \chi(RSC) = \frac{h_\alpha}{f} \chi(A)\chi(SC), \quad \sideset{}{'}\sum\limits_{S} \chi(SC) = \frac{h_\beta}{f} \chi(B)\chi(C),\]
also
\[\sideset{}{'}\sum\limits_{R,S} \chi(RSC) = \frac{h_\alpha h_\beta}{f^2} \chi_\alpha \chi_\beta \chi_\gamma\]
und mithin
\[\sum\limits_{\varkappa} \sideset{}{'}\sum\limits_{R,S} \frac{e^{(\varkappa)}}{h} \chi^{(\varkappa)}(RSC) = \frac{h_\alpha h_\beta}{h} \sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{f^{(\varkappa)^2}} \chi_\alpha^{(\varkappa)} \chi_\beta^{(\varkappa)} \chi_\gamma^{(\varkappa)}.\]

Die linke Seite ist gleich der Anzahl der Lösungen der Gleichung \(RSC = E\). Die rechte Seite zeigt, dass diese Anzahl nicht von dem Elemente \(C\), sondern nur von der Classe \((\gamma)\) abhängt, der \(C\) angehört. Bezeichnet man sie mit \(\frac{h_{\alpha\beta\gamma}}{h_\gamma}\), so ist demnach\FA{q-F92-7-10}
\[\frac{h\, h_{\alpha\beta\gamma}}{h_\alpha h_\beta h_\gamma} = \sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{f^{(\varkappa)^2}} \chi_\alpha^{(\varkappa)} \chi_\beta^{(\varkappa)} \chi_\gamma^{(\varkappa)}. \tag{10.}\]
Setzt man für \(C\) der Reihe nach die \(h_\gamma\) Elemente \(T\) der Classe \((\gamma)\), so ist folglich \(h_{\alpha\beta\gamma}\) die Anzahl der Lösungen der Gleichung \(RST = E\), falls \(R\) die \(h_R\) Elemente der Classe \((\alpha)\) durchläuft, \(S\) die \(h_\beta\) der Classe \((\beta)\) und \(T\) die \(h_\gamma\) der Classe \((\gamma)\). Wie die rechte Seite dieser Gleichung zeigt, bleibt die Zahl \(h_{\alpha\beta\gamma}\) bei jeder Vertauschung ihrer drei Indices unter einander ungeändert. Daher ist auch \(\frac{h_{\alpha\beta\gamma}}{h_\beta}\) die Anzahl der Lösungen der Gleichung \(RBT = E\), worin an Stelle von \(S\) ein festes Element \(B\) der \(\beta\)\textsuperscript{ten} Classe getreten ist.

Aus \Go{de-q-F92-7-6}{(6.)} und \Go{de-q-F92-7-10}{(10.)} ergeben sich die Relationen
\[h_\beta h_\gamma \chi_\beta^{(\varkappa)} \chi_\gamma^{(\varkappa)} = f^{(\varkappa)} \sum\limits_{\alpha} h_{\alpha\beta\gamma} \chi_{\alpha'}^{(\varkappa)}.\]
Diese zeigen, dass die Grössen \(\chi_\alpha\) den Gleichungen\FA{q-F92-7-11}
\[h_\beta h_\gamma \chi_\beta \chi_\gamma = f \sum\limits_{\alpha} h_{\alpha'\beta\gamma} \chi_\alpha \tag{11.}\] \NFolio{F92}{1365}genügen. Dieselben haben daher \(k\) Systeme von Lösungen
\[\chi_\alpha = \chi_\alpha^{(\varkappa)}, \qquad (\varkappa = 0, 1, \cdots k-1)\]
aber nicht mehr. Denn sind \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\) Variabele und setzt man
\[\sum\limits_{\alpha} h_\alpha \chi_\alpha^{(\varkappa)} x_\alpha = f^{(\varkappa)} \xi^{(\varkappa)}, \tag{12.}\]
so folgt aus \Go{de-q-F92-7-11}{(11.)}
\[h_\alpha \chi_\alpha^{(\varkappa)} \xi^{(\varkappa)} = \sum\limits_{\beta} \big(\sum\limits_{\gamma} h_{\alpha\beta'\gamma} \chi_\gamma\big)\ \chi_\beta^{(\varkappa)}\text{\Sic{f440}}\]
oder
\[\sum\limits_{\beta} \big(\big(\sum\limits_{\gamma} h_{\alpha\beta'\gamma} x_\gamma\big) - h_{\alpha\beta'} \xi^{(\varkappa)}\big) \chi_\beta^{(\varkappa)} = 0.\]
Folglich verschwindet die Determinante
\[\big|\big(\sum\limits_{\gamma} h_{\alpha\beta'\gamma} x_\gamma\big) - h_{\alpha\beta'} r\big|, \qquad (\alpha, \beta = 0, 1, \cdots k-1) \tag{13.}\]
die eine ganze Function \(k\)\textsuperscript{ten} Grades von \(r\) ist, für die \(k\) Werthe \(r = \xi^{(\varkappa)}\), die unter einander verschieden sind (vergl. \textsc{Dedekind}, \emph{Zur Theorie der aus \(n\) Haupteinheiten gebildeten complexen Grössen.} Göttinger Nachrichten 1885, S. 146).

Die Gleichungen \Go{de-q-F92-7-11}{(11.)} bestimmen die Grössen \(\frac{\chi_\alpha}{f}\). Alsdann liefert die Gleichung \Go{de-q-F92-7-6}{(6.)}
\[\frac{h}{ef} = \sum h_\alpha \frac{\chi_\alpha}{f} \frac{\chi_{\alpha'}}{f}\]
zu jedem der \(k\) Werthsysteme \(\frac{\chi_\alpha}{f}\) den entsprechenden Werth von \(ef = g\). Nach \Go{de-F92-s3}{§ 3} ist demnach zur vollständigen Berechnung der \(k\) Primfunctionen \(\Phi\) weiter nichts mehr erforderlich, als die positiven ganzen Zahlen \(e\) und \(f\), deren Product \(g\) bereits bekannt ist, einzeln zu bestimmen. Diese Aufgabe, von allen die Gruppendeterminante betreffenden Fragen die schwierigste, wird in \Go{de-F92-s9}{§ 9} durch den Satz gelöst, dass stets \(e = f = \sqrt{g}\) ist. Nimmt man dazu aus \Go{de-F92-s12}{§ 12} das Resultat, dass \(\chi_\alpha\) und \(\chi_{\alpha'}\) conjugirte complexe Grössen sind, so folgt aus \Go{de-q-F92-7-7}{(7.)}, dass die Matrix
\[\left( \sqrt{\frac{h_\alpha}{h}} \chi_\alpha^{(\varkappa)} \right) \tag{14.}\]
der conjugirten complexen Matrix complementär ist.

\Head{\SecMark{F92-s8}{§ 8}§ 8.}
In der Gleichung \Go{de-q-F92-6-7}{(7.)} \Go{de-F92-s6}{§ 6} gebe ich den Variabelen \(y_R\) die Werthe \(\chi(R^{-1}) = \chi'(R)\), die der Bedingung \(y_{BA} = y_{AB}\) nach \Go{de-q-F92-3-13}{(13.)} \Go{de-F92-s3}{§ 3} genügen. Dann ist nach \Go{de-q-F92-5-8}{(8.)} \Go{de-F92-s5}{§ 5} \(\eta = \frac{h}{e}\), und mithin ist
\[\Phi(\frac{e}{h} \chi') = 1. \tag{1.}\] \NFolio{F92}{1366}In Folge der Eigenschaft \Go{de-q-F92-3-13}{(13.)} \Go{de-F92-s3}{§ 3} ist die Matrix \((\chi')\) mit jeder Matrix \((x)\) vertauschbar. Ich setze
\[\frac{h}{e}\, \xi_A = \sum \chi(R^{-1}) x_S = \sum \chi(S^{-1}) x_R, \qquad (RS = A) \tag{2.}\]
und bilde aus den Grössen \(\xi_{PQ^{-1}}\) die Matrix \((\xi)\). Dann ist
\[\big((x) + u(\varepsilon)\big)(\frac{e}{h} \chi') = (\xi) + u(\frac{e}{h} \chi')\]
und mithin nach \Go{de-q-F92-1-9}{(9.)} \Go{de-F92-s1}{§ 1}
\[\Phi(x + u\varepsilon) = \Phi(\xi + u\frac{e}{h} \chi').\]
Nach Gleichung \Go{de-q-F92-6-6}{(6.)} \Go{de-F92-s6}{§ 6} ist aber
\[\Phi(\xi + u\frac{e}{h} \chi') = \Phi(\xi + u\varepsilon),\]
weil der den Grössen \(y_R = \frac{e}{h} \chi'(R)\) entsprechende Werth von \(\eta\) nach \Go{de-q-F92-5-8}{(8.)} \Go{de-F92-s5}{§ 5} gleich 1 ist. Folglich ist\FA{q-F92-8-3}
\[\Phi(x + u\varepsilon) = \Phi(\xi + u\varepsilon). \tag{3.}\]
Ist dagegen \(\Phi'\) ein von \(\Phi\) verschiedener Primfactor der Gruppendeterminante, \(f'\) sein Grad und \(\psi\) der entsprechende Charakter, so ist nach \Go{de-q-F92-6-7}{(7.)} \Go{de-F92-s6}{§ 6}
\[\Phi'(y_R + u\varepsilon_R) = (u + \eta')^{f'}, \qquad (y_{BA} = y_{AB})\]
wo \(f'\eta' = \sum \psi(R) y_R\) ist. Setzt man also \(y_R = \frac{e}{h} \chi'(R)\), so ist nach \Go{de-q-F92-5-8}{(8.)} \Go{de-F92-s5}{§ 5} \(\eta' = 0\). Demnach ist nach \Go{de-q-F92-6-6}{(6.)} \Go{de-F92-s6}{§ 6} für \(h\) unabhängige Variabele \(z_R\)
\[\Phi'(uz + \frac{e}{h} \chi') = \Phi'(uz) = u^{f'} \Phi'(z).\]
Sei \((z) = (x)^{-1}\), also \((z)(x) = (\varepsilon)\) und \(\Phi(z)\Phi(x) = 1\). Dann ist
\[\Phi'(x)\ \Phi'\left( uz + \frac{e}{h} \chi' \right) = u^{f'},\]
und daher, weil \((x)\big(u(z) + (\frac{e}{h} \chi')\big) = u(\varepsilon) + (\xi)\) ist,
\[\Phi'(\xi + u\varepsilon) = u^{f'}. \tag{4.}\]

Aus diesen beiden Gleichungen, die nur specielle Fälle einer allgemeineren Formel sind, ergiebt sich nach \Go{de-q-F92-1-7}{(7.)} \Go{de-F92-s1}{§ 1}\FA{q-F92-8-5}
\[|\xi_{PQ^{-1}} + u\varepsilon_{PQ^{-1}}| = \Phi(x + u\varepsilon)^e\ u^{h-ef} \tag{5.}\]
und für \(x_R = \varepsilon_R\)\FA{q-F92-8-6}
\[\left| \frac{e}{h} \chi(PQ^{-1}) + u\varepsilon_{PQ^{-1}} \right| = (u + 1)^{ef}\ u^{h-ef}. \tag{6.}\] \NFolio{F92}{1367}Daher verschwindet die charakteristische Determinante der Matrix \((\xi)\) für die \(f + 1\) Werthe \(u = 0,\penalty300  u_1,\penalty300  u_2,\penalty300  \cdots u_f\). Weil nämlich die Gruppendeterminante \(\Theta(x)\) stets den linearen Factor \(\sum x_R\), und zwar nur in der ersten Potenz, enthält, so ist nothwendig \(h - ef > 0\), falls man den trivialen Fall \(h = 1\) ausschliesst.

Nun sei \(G((\xi)) = 0\) die Gleichung niedrigsten Grades, der die Matrix \((\xi)\) genügt (\emph{V.} \Go{de-F49-s1}{§ 1}, VI). Dann muss die ganze Function \(G(u)\), die ein Theiler der charakteristischen Determinante \(|\xi_{PQ^{-1}} - u\varepsilon_{PQ^{-1}}|\) ist, für jede Wurzel der Matrix \((\xi)\), also für jeden der \(f + 1\) Werthe \(u = 0,\penalty300  u_1,\penalty300  u_2,\penalty300  \cdots u_f\) verschwinden und mithin durch \(u\Phi(x - u\varepsilon)\) theilbar sein. Da ferner die Matrix \((\chi')\) mit jeder Matrix \((x)\) vertauschbar ist, so ist nach \Go{de-q-F92-5-9}{(9.)} \Go{de-F92-s5}{§ 5}\FA{q-F92-8-7}
\[(\xi)^n = \left( (\frac{e}{h} \chi')(x) \right)^n = (\frac{e}{h} \chi')^n (x)^n = (\frac{e}{h} \chi')(x)^n. \tag{7.}\]
Multiplicirt man daher die Relation \Go{de-q-F92-4-5}{(5.)} \Go{de-F92-s4}{§ 4} mit \((x)\), so erhält man\FA{q-F92-8-8}
\[(\xi)^{f+1} - (\xi)^f\, \Phi_1 + (\xi)^{f-1}\, \Phi_2 - \cdots + (-1)^f (\xi)\, \Phi_f = 0, \tag{8.}\]
wo nach \Go{de-q-F92-8-3}{(3.)}\FA{q-F92-8-9}
\[\Phi_n = \Phi_n(x) = \Phi_n(\xi) \tag{9.}\]
ist, oder kürzer
\[(\xi)\Phi\big(x - (\xi)\varepsilon\big) = 0.\]
Mithin ist \(u\Phi(x - u\varepsilon)\) durch \(G(u)\) theilbar, also gleich \(G(u)\), und folglich ist \Go{de-q-F92-8-8}{(8.)} die Gleichung niedrigsten Grades, der die Matrix \((\xi)\) genügt.

Ohne die Relation \Go{de-q-F92-4-5}{(5.)} \Go{de-F92-s4}{§ 4} zu benutzen, kann man diesen Satz auch so einsehen: Die Function \(G(u)\) wird erhalten, indem man die Determinante \(h\)\textsuperscript{ten} Grades \((\xi_{PQ^{-1}} - u\varepsilon_{PQ^{-1}})\) durch den grössten gemeinsamen Divisor ihrer Unterdeterminanten \((h-1)\)\textsuperscript{ten} Grades dividirt. Sind die \(h\) Variabelen \(x_R\) unabhängig, so folgt aus der Gleichung \Go{de-q-F92-5-1}{(1.)} \Go{de-F92-s5}{§ 5}, dass die Unterdeterminanten \((h-1)\)\textsuperscript{ten} Grades von \(\Theta(x)\) alle durch \(\Phi(x)^{e-1}\) theilbar sind. Daher sind die Unterdeterminanten von \(\Theta(\xi - u\varepsilon)\) alle durch \(\Phi(\xi - u\varepsilon)^{e-1} = \Phi(x - u\varepsilon)^{e-1}\), also auch durch \((u - u_1)^{e-1}\), theilbar und nicht durch eine höhere Potenz von \(u - u_1\), weil sonst \(\Theta(\xi - u\varepsilon)\) durch eine höhere als die \(e\)\textsuperscript{te} Potenz von \(u - u_1\) theilbar sein müsste. Mittelst derselben Sätze ergiebt sich aus den Gleichungen \Go{de-q-F92-5-9}{(9.)}, \Go{de-F92-s5}{§ 5} und \Go{de-q-F92-8-6}{(6.)}, dass der Rang der Matrix \((\chi)\) gleich \(ef\) ist, wie ich \emph{Ch.} \Go{de-F91-s5}{§ 5} ausführlicher gezeigt habe. Daher ist auch der Rang der Matrix
\[(\xi) = (\frac{e}{h} \chi')(x) = (x)(\frac{e}{h} \chi') \tag{10.}\]
gleich \(ef\). Folglich verschwinden \(h - ef\) Elementartheiler der charakteristischen Determinante von \((\xi)\) für \(u = 0\), und weil das Product \NFolio{F92}{1368}derselben nach \Go{de-q-F92-8-6}{(6.)} gleich \(u^{h-ef}\) ist, so muss jeder von ihnen linear sein. Mithin enthält der grösste gemeinsame Divisor der Unterdeterminanten \((h-1)\)\textsuperscript{ten} Grades jener Determinante den Factor \(u\) genau in der \((h-ef-1)\)\textsuperscript{ten} Potenz, und demnach muss
\[(-1)^f G(u) = u\Phi(x - u\varepsilon)\]
sein.

\Head{\SecMark{F92-s9}{§ 9}§ 9.}
Nach diesen Vorbereitungen wende ich mich nun zum Beweise des Fundamentalsatzes der Theorie der Gruppendeterminanten:

\emph{Der Exponent der Potenz, worin die Gruppendeterminante einen Primfactor enthält, ist dem Grade des Factors gleich.}

Den Fall \(f = 1\) habe ich bereits in \Go{de-F92-s2}{§ 2} erledigt. Wegen der Schwierigkeit des allgemeinen Beweises schicke ich noch die besonderen Fälle \(f = 2\) und 3 voraus.

Ist \(f = 2\), so ist\FA{q-F92-9-1}
\[2\Phi(x) = S_1^2 - S_2, \tag{1.}\]
und der entsprechende Charakter \(\chi\) genügt den Relationen \(\chi(A,\penalty300  B,\penalty300  C) = 0\) oder\FA{q-F92-9-2}
\[\chi(A)\chi(B)\chi(C) - \chi(A)\chi(BC) - \chi(B)\chi(AC) - \chi(C)\chi(AB) + \chi(ABC) + \chi(ACB) = 0. \tag{2.}\]
In dieser Gleichung ersetze ich \(B\) durch \(BC^{-1}\) und summire dann nach \(C\) über die \(h\) Elemente von \(\mathfrak{H}\) (oder man summire in \Go{de-q-F92-9-2}{(2.)} über alle Elemente \(B, C\), die der Bedingung \(BC = B'\) genügen, wo \(B'\) ein festes Element ist). Mit Hülfe der Formeln \Go{de-q-F92-5-7}{(7.)} \Go{de-F92-s5}{§ 5} und \Go{de-q-F92-7-3}{(3.)} \Go{de-F92-s7}{§ 7} findet man
\[\frac{h}{e} \chi(A)\chi(B) - h\chi(A)\chi(B) - \frac{h}{e} \chi(AB) - \frac{h}{e} \chi(AB) + h\chi(AB) + \frac{h}{f} \chi(A)\chi(B) = 0,\]
also weil \(f = 2\) ist,
\[\left( \frac{h}{e} - \frac{h}{f} \right) \big(\chi(A)\chi(B) - 2\chi(AB)\big) = 0.\]
Daher ist \(e = f\), weil nicht für je zwei Elemente
\[\chi(A)\chi(B) - 2\chi(AB) = 0\]
sein kann. Denn sonst erhielte man, indem man diese Gleichung mit \(x_A x_B\) multiplicirt und nach \(A\) und \(B\) summirt, \(S_1^2 - 2S_2 = 0\). Nach \Go{de-q-F92-9-1}{(1.)} wäre also \(4\Phi = S_1^2\), während \(\Phi\) unzerlegbar ist.

Ist \(f = 3\), so ist\FA{q-F92-9-3}
\[6\Phi = S_1^3 - 3S_1 S_2 + 2S_3, \tag{3.}\]
und der entsprechende Charakter genügt den Relationen \(\chi(A,\penalty300  B,\penalty300  C,\penalty300  D) = 0\) (\Go{de-q-F92-3-20}{(20.)} \Go{de-F92-s3}{§ 3}). Ersetzt man darin \(C\) durch \(CD^{-1}\) und summirt dann nach \(D\), so erhält man\NFolio{F92}{1369}
\[\begin{gathered} \frac{h}{e} \big(\chi(A)\chi(B)\chi(C) - \chi(B)\chi(AC) - \chi(A)\chi(BC) - \chi(A)\chi(BC) - \chi(B)\chi(AC) \\ - \chi(C)\chi(AB) + \chi(ABC) + \chi(ACB) + \chi(ABC) + \chi(ABC) + \chi(ACB) + \chi(ACB)\big) \\ + h\big(-\chi(A)\chi(B)\chi(C) + \chi(C)\chi(AB) + \chi(A)\chi(BC) + \chi(B)\chi(AC) - \chi(ABC) - \chi(ACB)\big) \\ + \frac{h}{f} \big(\chi(A)\chi(B)\chi(C) + \chi(A)\chi(B)\chi(C) - \chi(B)\chi(AC) - \chi(A)\chi(BC) - \chi(C)\chi(AB) \\ - \chi(C)\chi(AB)\big) = 0, \end{gathered}\]
also wenn man den Factor \(h\) durch \(3\frac{h}{f}\) ersetzt,\FA{q-F92-9-4}
\[\begin{gathered} \left( \frac{h}{e} - \frac{h}{f} \right) \big(\chi(A)\chi(B)\chi(C) - 2\chi(A)\chi(BC) - 2\chi(B)\chi(AC) - \chi(C)\chi(AB) \\ + 3\chi(ABC) + 3\chi(ACB)\big) = 0. \end{gathered} \tag{4.}\]

Wäre nun der zweite Factor immer Null, so erhielte man, indem man mit \(x_A x_B x_C\) multiplicirt und summirt, \(S_1^3 - 5S_1 S_2 + 6S_3 = 0\), und indem man mittelst dieser Gleichung \(S_3\) aus \Go{de-q-F92-9-3}{(3.)} eliminirt, \(9\Phi = S_1(S_1^2 - 2S_2)\), während \(\Phi\) unzerlegbar ist. Daher ist \(e = f = 3\).

Im allgemeinen Falle genügt der Charakter \(\chi\) den Relationen
\[\chi(A, B, C, \cdots Q, R, S) = 0,\]
wo \(A,\penalty300  B,\penalty300  \cdots R,\penalty300  S\) irgend \(f + 1\) Elemente sind, oder kurz
\[\sum{}^{(f+1)} (\prod - \chi) = 0.\]
In jedem der \((f+1)!\) Glieder dieser Summe ersetze ich \(R\) durch \(RS^{-1}\) und summire dann noch\Sic{f441} \(S\). Jedes Glied entspricht einer gewissen Permutation von \(f + 1\) Symbolen, die in cyklische Factoren zerlegt ist. In Bezug auf diese Permutation unterscheide ich drei Fälle:

1. \(R\) und \(S\) kommen in zwei verschiedenen Cyklen der Permutation vor, z. B.
\[\big(-\chi(ABCD \cdots FR)\big)\big(-\chi(S)\big)\big(-\chi(G \cdots K)\big) \cdots.\]
Ersetzt man \(R\) durch \(RS^{-1}\) und summirt dann nach \(S\), so erhält man nach \Go{de-q-F92-5-7}{(7.)} \Go{de-F92-s5}{§ 5}
\[-\frac{h}{e} \big(-\chi(ABCD \cdots FR)\big)\big(-\chi(G \cdots K)\big) \cdots.\]
Dasselbe Resultat ergiebt sich in derselben Weise aus dem Gliede
\[\big(-\chi(BCD \cdots FR)\big)\big(-\chi(SA)\big)\big(-\chi(G \cdots K)\big) \cdots\]
und aus
\[\big(-\chi(CD \cdots FR)\big)\big(-\chi(SAB)\big)\big(-\chi(G \cdots K)\big) \cdots\]
u. s. w. und schliesslich aus
\[\big(-\chi(R)\big)\big(-\chi(SABCD \cdots F)\big)\big(-\chi(G \cdots K)\big) \cdots,\]
aber aus keinem anderen Gliede. Ist also \(r\) die Anzahl der Elemente \(ABCD \cdots FR\), so erhält man auf diesem Wege\NFolio{F92}{1370}\FA{q-F92-9-5}
\[-\frac{h}{e} \sum{}^{(f)} r(\prod - \chi). \tag{5.}\]
Die \(f!\) Glieder dieser Summe sind in analoger Weise wie die der Summe \Go{de-q-F92-3-19}{(19.)} \Go{de-F92-s3}{§ 3} aus den \(f!\) Permutationen der \(f\) Elemente \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots Q,\penalty300  R\) gebildet. Nur erhält in dieser Summe, worin das Element \(R\) bevorzugt ist, jedes Glied \((\prod - \chi)\) noch einen Zahlenfactor \(r\). Dieser ist gleich der Anzahl der Elemente des Cyklus, worin \(R\) vorkommt (vergl. \Go{de-q-F92-9-4}{(4.)}).

2. \(R\) und \(S\) kommen beide in demselben Cyklus der Permutation vor, und zwar folgt \(S\) in dem Cyklus unmittelbar auf \(R\) (es kann also auch \(S\) das erste und \(R\) das letzte Element des Cyklus sein), z. B.
\[\big(-\chi(AB \cdots FRS)\big)\big(-\chi(G \cdots K)\big) \cdots.\]
Ersetzt man \(R\) durch \(RS^{-1}\) und summirt dann nach \(S\), so erhält man
\[h\big(-\chi(AB \cdots FR)\big)\big(-\chi(G \cdots K)\big) \cdots,\]
und zwar jedes Glied nur einmal, also im Ganzen\FA{q-F92-9-6}
\[h \sum{}^{(f)} (\prod - \chi). \tag{6.}\]

3. \(R\) und \(S\) kommen beide in demselben Cyklus vor, ohne dass \(S\) unmittelbar auf \(R\) folgt, z. B.
\[\big(-\chi(A \cdots RBCD \cdots FS)\big)\big(-\chi(G \cdots K)\big)\big((-\chi(L \cdots N)\big) \cdots.\text{\Sic{f442}}\]
Ersetzt man \(R\) durch \(RS^{-1}\) und summirt dann nach \(S\), so erhält man nach \Go{de-q-F92-7-3}{(3.)} \Go{de-F92-s7}{§ 7}
\[-\frac{h}{f} \big(-\chi(A \cdots R)\big)\big(-\chi(BCD \cdots F)\big)\big(-\chi(G \cdots K)\big)\big(-\chi(L \cdots N)\big) \cdots.\]
Dasselbe Resultat ergiebt sich in derselben Weise aus dem Gliede
\[\big(-\chi(A \cdots RCD \cdots FBS)\big)\big(-\chi(G \cdots K)\big)\big(-\chi(L \cdots N)\big) \cdots,\]
das durch cyklische Vertauschung der zwischen \(R\) und \(S\) stehenden Elemente \(BCD \cdots F\) aus dem obigen hervorgeht. Die Anzahl der cyklischen Vertauschungen, die man so ausführen kann, ist gleich der Anzahl der Elemente \(BCD \cdots F\). Ferner ergiebt sich dasselbe Resultat aus dem Gliede
\[\big(-\chi(A \cdots RG \cdots KS)\big)\big(-\chi(BCD \cdots F)\big)\big(-\chi(L \cdots N)\big) \cdots.\]
Auch hier kann man noch die zwischen \(R\) und \(S\) stehenden Elemente \(G \cdots K\) cyklisch vertauschen, was auf so viele Arten möglich ist, wie die Anzahl der Elemente \(G \cdots K\) beträgt.

Dasselbe Resultat ergiebt sich aus dem Gliede
\[\big(-\chi(A \cdots RL \cdots NS)\big)\big(-\chi(BCD \cdots F)\big)\big(-\chi(G \cdots K)\big) \cdots\]
u. s. w., im Ganzen also auf so viele Arten, wie die Anzahl der Elemente \NFolio{F92}{1371}\(BCD \cdots FG \cdots KL \cdots N \cdots\) beträgt und nicht auf mehr Arten, also auf \(f - r\) Arten, wenn, wie oben, die Anzahl der Elemente \(A \cdots R\) mit \(r\) bezeichnet wird. Demnach erhält man\FA{q-F92-9-7}
\[-\frac{h}{f} \sum{}^{(f)} (f - r)(\prod - \chi). \tag{7.}\]

Vereinigt man die drei Ausdrücke \Go{de-q-F92-9-5}{(5.)}, \Go{de-q-F92-9-6}{(6.)} und \Go{de-q-F92-9-7}{(7.)}, so ergiebt sich die Gleichung\FA{q-F92-9-8}
\[\left( \frac{h}{f} - \frac{h}{e} \right) \big(\sum{}^{(f)} r(\prod - \chi)\big) = 0. \tag{8.}\]

Mithin ist \(e = f\), wenn man zeigen kann, dass nicht für je \(f\) Elemente \(AB \cdots QR\)
\[\sum{}^{(f)} r(\prod - \chi) = 0\]
ist. Multiplicirt man diese Gleichung mit \(x_A x_B \cdots x_Q x_R\) und summirt nach jedem der \(f\) Elemente \(A,\penalty300  B,\penalty300  \cdots Q,\penalty300  R\), so erhält man eine Relation zwischen \(S_1,\penalty300  S_2,\penalty300  \cdots S_f\). Diese ist nicht identisch (ohne Rücksicht auf die Bedeutung von \(S_1,\penalty300  S_2,\penalty300  \cdots S_f\)) erfüllt, da sie in Bezug auf \(S_f\) linear ist und der Coefficient von \(S_f\) eine nicht verschwindende ganze Zahl ist. Ich werde aber zeigen, dass \(S_1,\penalty300  S_2,\penalty300  \cdots S_f\) \(f\) unabhängige Functionen der \(h\) Variabelen \(x_R\) sind, dass also zwischen ihnen keine Relation besteht, deren Coefficienten von den Variabelen \(x_R\) unabhängig sind. Daraus folgt dann, dass auch \(\Phi_1,\penalty300  \Phi_2,\penalty300  \cdots \Phi_f\) unabhängig sind, und ebenso \(u_1,\penalty300  u_2,\penalty300  \cdots u_f\).

Bestände zwischen den \(f\) Functionen \(S_1,\penalty300  S_2,\penalty300  \cdots S_f\) der \(h\) unabhängigen Variabelen \(x_R\) eine Gleichung, so würde sich, indem man sie nach \(x_R\) differentiirt, eine Relation der Form
\[\Psi_1 \frac{\partial S_1}{\partial x_R} + \Psi_2 \frac{\partial S_2}{\partial x_R} + \cdots + \Psi_f \frac{\partial S_f}{\partial x_R} = 0\]
ergeben, wo \(\Psi_1,\penalty300  \Psi_2,\penalty300  \cdots \Psi_f\) ganze Functionen der \(h\) Variabelen sind, die von \(R\) unabhängig sind. Nun ist aber
\[S_n = \sum\limits_{R_1, R_2, R_3, \ldots R_n} \chi(R_1 R_2 R_3 \cdots R_n) x_{R_1} x_{R_2} x_{R_3} \cdots x_{R_n}\]
und folglich
\[\begin{aligned} \frac{\partial S_n}{\partial x_R} = &\sum\limits_{R_2, R_3, \cdots R_n} \chi(R R_2 R_3 \cdots R_n) x_{R_2} x_{R_3} \cdots x_{R_n} \\ + &\sum\limits_{R_1, R_3, \cdots R_n} \chi(R_1 R R_3 \cdots R_n) x_{R_1} x_{R_3} \cdots x_{R_n} + \cdots \\ + &\sum\limits_{R_1, R_2, \cdots R_{n-1}} \chi(R_1 R_2 \cdots R_{n-1} R) x_{R_1} x_{R_2} \cdots x_{R_{n-1}}, \end{aligned}\]
also da \(\chi(ABC \cdots F)\) bei cyklischer Vertauschung der Elemente ungeändert bleibt,\NFolio{F92}{1372}
\[\frac{\partial S_n}{\partial x_R} = n \sum\limits_{R_1, R_2, \cdots R_{n-1}} \chi(RR_1 R_2 \cdots R_{n-1}) x_{R_1} x_{R_2} \cdots x_{R_{n-1}} \tag{9.}\]
oder nach \Go{de-q-F92-1-6}{(6.)} \Go{de-F92-s1}{§ 1} und \Go{de-q-F92-8-7}{(7.)} \Go{de-F92-s8}{§ 8}\FA{q-F92-9-10}
\[\frac{\partial S_n}{\partial x_R} = n \sum\limits_{S} \chi(RS) x_S^{(n-1)} = \frac{nh}{e} \xi_{R^{-1}}^{(n-1)}, \tag{10.}\]
wo \(\xi_R^{(n)}\) aus den Grössen \(\xi_R\) in derselben Weise gebildet ist wie \(x_R^{(n)}\) aus den Grössen \(x_R\). Speciell ist
\[\frac{\partial S_n}{\partial x_E} = n S_{n-1}. \tag{11.}\]
Setzt man diese Ausdrücke in die obige Relation ein, so erhält man, falls man noch \(R\) durch \(R^{-1}\) ersetzt,
\[\Psi_1 \frac{e}{h} \chi(R^{-1}) + 2\Psi_2 \xi_R + 3\Psi_3 \xi_R^{(2)} + \cdots + f\Psi_f \xi_R^{(f-1)} = 0.\]
Setzt man \(R = PQ^{-1}\), so wird dies eine Gleichung zwischen Matrizen, die, mit \((x)\) multiplicirt, lautet
\[(\xi)\, \Psi_1 + 2(\xi)^2\, \Psi_2 + 3(\xi)^3\, \Psi_3 + \cdots + f(\xi)^f\, \Psi_f = 0.\]
Ich habe aber in \Go{de-F92-s8}{§ 8} gezeigt, dass die Gleichung niedrigsten Grades, der die Matrix \((\xi)\) genügt, vom Grade \(f + 1\) ist. Der zweite Factor des Ausdrucks \Go{de-q-F92-9-8}{(8.)} kann also nicht für jedes System von \(f\) Elementen verschwinden, und mithin muss
\[e = f \tag{12.}\]
sein.

\Head{\SecMark{F92-s10}{§ 10}§ 10.}
Sind \(x_R\) und \(y_R\) zwei Systeme von je \(h\) Variabelen, so ist nach \Go{de-F92-s6}{§ 6} die Matrix \((x_{PQ^{-1}})\) mit der Matrix \((y_{Q^{-1}P})\) vertauschbar, und folglich ist die Determinante\FA{q-F92-10-1}
\[|ux_{PQ^{-1}} + vy_{Q^{-1}P} + w\varepsilon_{PQ^{-1}}| \tag{1.}\]
ein Product von \(h\) linearen Functionen der drei Variabelen \(u,\penalty300  v,\penalty300  w\) von der Form \(ua_\alpha + vb_\alpha + w\). Hier sind \(a_1,\penalty300  a_2,\penalty300  a_3 \cdots\) die \(h\) Wurzeln der Matrix \((x_{PQ^{-1}})\) und \(b_1,\penalty300  b_2,\penalty300  b_3,\penalty300  \cdots\) die der Matrix \((y_{Q^{-1}P})\) oder, was nach \Go{de-F92-s6}{§ 6} dasselbe ist, der Matrix \((y_{PQ^{-1}})\). Es fragt sich nun, in welcher Weise die Wurzeln dieser beiden Matrizen einander zugeordnet werden müssen, damit \(ua_\alpha + vb_\alpha + w\) ein Linearfactor der Determinante \Go{de-q-F92-10-1}{(1.)} sei. Ich setze
\[\sum\limits_{R} x_R \chi(RS^{-1}) = \frac{h}{e} \xi_S, \quad \sum\limits_{R} y_R \chi(RS^{-1}) = \frac{h}{e} \eta_S,\]
ferner
\[(x_{PQ^{-1}}) = (x), \quad (\xi_{PQ^{-1}}) = (\xi), \quad (y_{Q^{-1}P}) = (\bar{y}), \quad (\eta_{Q^{-1}P}) = (\bar{\eta}),\]
wobei immer \(P\) die Zeilen und \(Q\) die Spalten der Matrix bezeichnet. \NFolio{F92}{1373}Dann ist
\[(\frac{e}{h} \chi')(x) = (x)(\frac{e}{h} \chi') = (\xi), \quad (\frac{e}{h} \chi')(\bar{y}) = (\bar{y})(\frac{e}{h} \chi') = (\bar{\eta}).\]
Die \(k\) verschiedenen Charaktere \(\chi\) unterscheide ich durch obere Indices \(\chi^{(\varkappa)}\) \((\varkappa = 0,\penalty300  1,\penalty300  \cdots k-1)\). Die dem Charakter \(\chi^{(\varkappa)}\) entsprechenden Matrizen \((\xi)\) und \((\bar{\eta})\) bezeichne ich mit \((\xi^{(\varkappa)})\) und \((\bar{\eta}^{(\varkappa)})\). Sind dann \(\varkappa\) und \(\lambda\) verschieden, so folgt aus \Go{de-q-F92-5-9}{(9.)} \Go{de-F92-s5}{§ 5}\FA{q-F92-10-2}
\[(\xi^{(\varkappa)})(\xi^{(\lambda)}) = 0, \quad (\bar{\eta}^{(\varkappa)})(\bar{\eta}^{(\lambda)}) = 0, \quad (\xi^{(\varkappa)})(\bar{\eta}^{(\lambda)}) = 0, \quad (\bar{\eta}^{(\varkappa)})(\xi^{(\lambda)}) = 0. \tag{2.}\]
Nach Gleichung \Go{de-q-F92-7-5}{(5.)} \Go{de-F92-s7}{§ 7} ist
\[\sum\limits_{\varkappa} (\frac{e^{(\varkappa)}}{h} \chi') = (\varepsilon)\text{\Sic{f443}}\]
und mithin
\[\sum (\xi^{(\varkappa)}) = (x), \quad \sum\limits_{\varkappa} (\bar{\eta}^{(\varkappa)}) = (y).\text{\Sic{f444}}\]
Entwickelt man also das Product der \(k\) Matrizen
\[\prod\limits_{\varkappa} \left( u\big(\xi^{(\varkappa)}\big) + v\big(\bar{\eta}^{(\varkappa)}\big) + w(\varepsilon) \right)\]
nach Potenzen von \(w\), so erhält man
\[w^k(\varepsilon) + w^{k-1}\big(u(x) + v(y)\big),\text{\Sic{f445}}\]
während die übrigen Glieder nach \Go{de-q-F92-10-2}{(2.)} verschwinden. Zwischen den Determinanten dieser Matrizen ergiebt sich daher die Beziehung\FA{q-F92-10-3}
\[\prod\limits_{\varkappa} |u\xi_{PQ^{-1}}^{(\varkappa)} + v\eta_{Q^{-1}P}^{(\varkappa)} + w\varepsilon_{PQ^{-1}}| = w^{h(k-1)} |ux_{PQ^{-1}} + vy_{Q^{-1}P} + w\varepsilon_{PQ^{-1}}| \tag{3.}\]
(vergl. die analoge Entwicklung \emph{V.} S. 610). Irgend einer der \(k\) Factoren der linken Seite sei\FA{q-F92-10-4}
\[|u\xi_{PQ^{-1}} + v\eta_{Q^{-1}P} + w\varepsilon_{PQ^{-1}}|. \tag{4.}\]
Wie die rechte Seite zeigt, ist diese Determinante gleich einer Potenz von \(w\), multiplicirt mit einer Anzahl der linearen Factoren \(ua_\alpha + vb_\alpha + w\) der Determinante (1). Andererseits kann man die Determinante \Go{de-q-F92-10-4}{(4.)} als einen speciellen Fall der Determinante \Go{de-q-F92-10-1}{(1.)} betrachten: Die Wurzeln der Matrix \((\xi)\) sind nach \Go{de-q-F92-8-5}{(5.)} \Go{de-F92-s8}{§ 8} die \(f\) Wurzeln \(u_1,\penalty300  u_2,\penalty300  \cdots u_f\) der Gleichung \(\Phi(x - u\varepsilon) = 0\), jede \(e\) Mal gezählt, und ausserdem \((h - ef)\) Mal gezählt die Zahl 0. Ebenso sind die Wurzeln der Matrix \((\bar{\eta})\), die Zahl 0 und die Wurzeln \(v_1,\penalty300  v_2,\penalty300  \cdots v_f\) der Gleichung \(\Phi(y - v\varepsilon) = 0\). Daher ist die Determinante \Go{de-q-F92-10-4}{(4.)} ein Product von linearen Factoren \(au + bv + w\), wo \(a\) eine der \(f + 1\) Grössen \(0,\penalty300  u_1,\penalty300  u_2,\penalty300  \cdots u_f\) und \(b\) eine der \(f + 1\) Grössen \(0,\penalty300  v_1,\penalty300  v_2,\penalty300  \cdots v_f\) ist. Eine Combination, wie \(a = u_1, b = 0\), kann aber, wie die rechte Seite der Gleichung \Go{de-q-F92-10-3}{(3.)} zeigt, nicht vorkommen. Abgesehen von einer Potenz von \(w\) enthält daher die Determinante \Go{de-q-F92-10-4}{(4.)} \NFolio{F92}{1374}nur noch lineare Factoren der Form \(uu_\alpha + vv_\beta + w\), worin \(u_\alpha\) eine der \(f\) Grössen \(u_1, u_2 \cdots u_f\) und \(v_\beta\) eine der \(f\) Grössen \(v_1,\penalty300  v_2,\penalty300  \cdots v_f\) ist. Nun ist
\[u(\xi) + v(\bar{\eta}) = (\frac{e}{h} \chi')\big(u(x) + v(\bar{y})\big),\]
und daher hat diese Matrix den Rang \(ef\). Mithin enthält die Determinante den Factor \(w\) mindestens in der Potenz \(h - ef\), aber auch in keiner höheren, weil dies nach \Go{de-q-F92-8-5}{(5.)} \Go{de-F92-s8}{§ 8} nicht einmal für \(v = 0\) der Fall ist. Die übrigen \(ef\) Linearfactoren sind demnach alle von der Form \(uu_\alpha + vv_\beta + w\). Sei \(uu_1 + vv_1 + w\) einer derselben. Betrachtet man die \(h\) Grössen \(y_R\), also die \(f\) Grössen \(v_\beta\) als constant, so hat die Determinante \Go{de-q-F92-10-4}{(4.)}, als Function von \(w\) betrachtet, mit der irreducibelen Function \(\Phi(ux_E + vv_1 + w,\penalty300  ux_A,\penalty300  ux_B,\penalty300  \cdots)\) den Linearfactor \(uu_1 + vv_1 + w\) gemeinsam. Folglich hat sie alle Factoren \(uu_\alpha + vv_1 + w\) \((\alpha = 1,\penalty300  2,\penalty300  \cdots f)\) mit ihr gemeinsam. Ebenso erkennt man, dass die Determinante die \(f^2\) linearen Functionen
\[uu_\alpha + vv_\beta + w \qquad (\alpha, \beta = 1, 2, \cdots f)\]
sämmtlich enthält, und jeden gleich oft. Kommt jeder Factor \(m\) Mal vor, so ist \(ef = mf^2\), also \(e = fm\). Auf diese Weise kann man daher, ohne das Resultat des \Go{de-F92-s9}{§ 9} zu benutzen, nachweisen, dass \(e\) durch \(f\) theilbar ist. Nach diesem ist aber \(e = f\), und mithin ist \(m = 1\), also
\[|u\xi_{PQ^{-1}} + v\eta_{Q^{-1}P} + w\varepsilon_{PQ^{-1}}| = w^{h-ef} \prod\limits_{\alpha,\beta}{}_1^f (uu_\alpha + vv_\beta + w). \tag{5.}\]

Durch diese Betrachtung ist nun die Art bestimmt, wie man die Wurzeln der beiden Matrizen \((x)\) und \((y)\) einander zuordnen muss, um die linearen Factoren der Determinante \Go{de-q-F92-10-1}{(1.)} zu erhalten. Sind \(\Phi\) und \(\Phi'\) zwei verschiedene Primfactoren von \(\Theta\), so ist jede Wurzel der Gleichung \(\Phi(x - w\varepsilon) = 0\) mit jeder Wurzel der Gleichung \(\Phi(y - w\varepsilon) = 0\) zu combiniren, aber mit keiner Wurzel der Gleichung \(\Phi'(y - w\varepsilon) = 0\). Die Allgemeinheit der erhaltenen Formel wird nicht vermindert, wenn man \(u = v = 1\) und \(w = 0\) setzt. Ist\FA{q-F92-10-6}
\[\Psi(x, y) = \prod\limits_{\alpha,\beta}{}_1^f (u_\alpha + v_\beta) \tag{6.}\]
die Resultante der beiden Functionen \(\Phi(x - \varepsilon w)\) und \(\Phi(y + \varepsilon w)\) der Variabelen \(w\), so ist
\[|x_{PQ^{-1}} + y_{Q^{-1}P}| = \prod \Psi(x, y). \tag{7.}\]
Könnte man direct beweisen, dass diese Determinante, als Function der \(2h\) unabhängigen Variabelen \(x_R, y_R\) betrachtet, keinen mehrfachen Factor besitzt, so wäre damit für die Gleichung \(e = f\) ein neuer Beweis geliefert. Setzt man die \(h\) Grössen \(y_R = 0\), so wird \(\Psi(x, y) = \Phi(x)^f\). \NFolio{F92}{1375}Auf diesem Wege erlangt man eine tiefere Einsicht in den Grund der merkwürdigen Erscheinung, dass die Gruppendeterminante jeden Primfactor in einer Potenz enthält, deren Exponent dem Grade des Factors gleich ist.

Von besonderem Interesse ist der specielle Fall, wo \(y_R = -x_R\) ist. Dann ist die Determinante\FA{q-F92-10-8}
\[|x_{PQ^{-1}} - x_{Q^{-1}P} + w\varepsilon_{PQ^{-1}}| = w^s \prod \Psi, \tag{8.}\]
wo
\[\Psi = \prod\limits_{\alpha > \beta} \big(w - (u_\beta - u_\alpha)^2\big) \tag{9.}\]
und
\[s = \sum f \tag{10.}\]
ist. Der Gleichung \(\Psi = 0\) genügen also die Quadrate der Differenzen der Wurzeln der Gleichung \(\Phi(x - w\varepsilon) = 0\). Ich will nun zeigen, dass die für \(w = 0\) verschwindenden Elementartheiler jener Determinante alle linear sind, oder, was dasselbe ist, dass der Rang \(r\) der Matrix
\[(x_{PQ^{-1}} - x_{Q^{-1}P}) \tag{11.}\]
gleich
\[r = h - s \tag{12.}\]
ist. Nach Formel \Go{de-q-F92-10-8}{(8.)} ist \(r \geq h - s\). Da die beiden Matrizen \((x)\) und \((x)^n\) mit einander vertauschbar sind, so ist
\[x_A^{(n+1)} = \sum x_R x_S^{(n)} = \sum x_R^{(n)} x_S \qquad (RS = A)\]
oder
\[x_A^{(n+1)} = \sum\limits_{R} x_{AR^{-1}} x_R^{(n)} = \sum\limits_{R} x_R^{(n)} x_{R^{-1}A},\]
also
\[\sum\limits_{R} (x_{AR^{-1}} - x_{R^{-1}A}) x_R^{(n)} = 0.\]
Setzt man für \(A\) der Reihe nach alle \(h\) Elemente von \(\mathfrak{H}\), so ist\FA{q-F92-10-13}
\[\sum\limits_{R} (x_{AR^{-1}} - x_{R^{-1}A}) y_R = 0 \tag{13.}\]
ein System von \(h\) linearen Gleichungen zwischen den \(h\) Unbekannten \(y_R\). Der Rang der von ihren Coefficienten gebildeten Matrix ist \(r\). Mithin bildet das vollständige System ihrer Lösungen eine Matrix vom Range \(h - r\), und der Rang irgend eines Systems ihrer Lösungen, z. B. des Systems
\[y_R = x_R^{(n)} \qquad (n = 0, 1, 2, \cdots)\]
ist \(\leq h - r\). Enthält die charakteristische Determinante \(|x_{PQ^{-1}} - u\varepsilon_{PQ^{-1}}|\) der Matrix \((x)\) irgend einen Linearfactor \(u - u_1\) in der \(e\)\textsuperscript{ten} Potenz, so enthält ihn nach \Go{de-F92-s8}{§ 8} der grösste gemeinsame Divisor ihrer Unterdeterminanten \((h-1)\)\textsuperscript{ten} Grades in der \((e-1)\)\textsuperscript{ten} Potenz. Folglich ist die \NFolio{F92}{1376}Gleichung niedrigsten Grades, der die Matrix \((x)\) genügt, vom Grade \(\sum f = s\), nämlich \(G((x)) = 0\), wo
\[(-1)^s G(u) = \prod \Phi(x - u\varepsilon)\]
ist. Daher sind die Matrizen \((x)^0,\penalty300  (x)^1,\penalty300  \cdots (x)^{s-1}\) linear unabhängig, also sind auch die \(s\) Lösungen\FA{q-F92-10-14}
\[y_R = x_R^{(n)} \qquad (n = 0, 1, 2, \cdots s-1) \tag{14.}\]
unabhängig, und mithin ist \(s \leq h - r\). Folglich ist \(r = h - s\), und die Grössen \Go{de-q-F92-10-14}{(14.)} bilden ein vollständiges System unabhängiger Lösungen der \(h\) linearen Gleichungen \Go{de-q-F92-10-13}{(13.)}, unter denen \(r\) unabhängig sind.

\Head{\SecMark{F92-s11}{§ 11}§ 11.}
Nach den Gleichungen \Go{de-q-F92-8-9}{(9.)} \Go{de-F92-s8}{§ 8} ist
\[\Phi(x) = \Phi(\xi), \quad \Phi_n(x) = \Phi_n(\xi), \quad S_n(x) = S_n(\xi), \tag{1.}\]
also
\[n!\ \Phi_n(x) = \sum\limits_{R_1, R_2, \cdots R_n} \chi(R_1, R_2, \cdots R_n) \xi_{R_1} \xi_{R_2} \cdots \xi_{R_n} \tag{2.}\]
und
\[S_n(x) = \sum\limits_{R_1, R_2, \cdots R_n} \chi(R_1 R_2 \cdots R_n) \xi_{R_1} \xi_{R_2} \cdots \xi_{R_n}. \tag{3.}\]
Eine andere Darstellung ergiebt sich aus den Formeln \Go{de-q-F92-9-10}{(10.)} \Go{de-F92-s9}{§ 9}, nämlich
\[\frac{e}{h} S_n(x) = \xi_E^{(n)} = \sum\limits_{R_1, R_2, \cdots R_n} \xi_{R_1} \xi_{R_2} \cdots \xi_{R_n}. \qquad (R_1 R_2 \cdots R_n = E) \tag{4.}\]
Demnach lassen sich die Functionen \(S_n\) und \(\Phi_n\) und speciell \(\Phi\) selbst durch die \(h\) Variabelen
\[\xi_S = \frac{e}{h} \sum\limits_{R} \chi(RS^{-1}) x_R \tag{5.}\]
ausdrücken, unter denen nur \(ef\) unabhängig sind, weil nach \Go{de-F92-s8}{§ 8} der Rang der Matrix, die von den Coefficienten dieser \(h\) linearen Functionen der \(h\) Variabelen \(x_R\) gebildet wird, gleich \(ef\) ist. Führt man diese Umformung für jeden Primfactor von \(\Theta\) aus, so wird die Gruppendeterminante durch
\[\sum ef = h \tag{6.}\]
neue Variabele ausgedrückt.

Man transformire jede der \(k\) Primfunctionen \(\Phi,\penalty300  \Phi',\penalty300  \cdots\) einzeln durch eine lineare Substitution in eine Function von möglichst wenig neuen Variabelen. Ist ihre Anzahl für \(\Phi,\penalty300  \Phi',\penalty300  \cdots\) gleich \(g,\penalty300  g',\penalty300  \cdots\), so ist \(g \leq ef,\penalty300  g' \leq e'f',\penalty300  \cdots\). Es könnte dann sein, dass sich die Functionen \(\Phi,\penalty300  \Phi',\penalty300  \cdots\) insgesammt durch noch weniger als \(g + g' + \cdots\) neue Variabele darstellen liessen, lineare Verbindungen der \(h\) unabhängigen Variabelen \(x_R\). Wäre dies der Fall, oder wäre \(g < ef\), oder \(g' < e'f', \cdots\), \NFolio{F92}{1377}so liesse sich \(\Theta\) durch eine lineare Substitution in eine Function von weniger als \(h\) Variabelen transformiren. Nun ist aber
\[\sum\limits_{R} \frac{\partial l\Theta}{\partial x_R} x_{RA^{-1}} = \varepsilon_A h.\]
Differentiirt man diese Gleichung nach \(x_{B^{-1}}\), so erhält man
\[\sum\limits_{R} \frac{\partial^2 l\Theta}{\partial x_R \partial x_{B^{-1}}} x_{RA^{-1}} = -\frac{\partial l\Theta}{\partial x_{B^{-1}A}} = -\frac{h}{\Theta} \Theta_{B^{-1},A^{-1}}\]
und mithin
\[\left| \frac{\partial^2 l\Theta}{\partial x_P \partial x_{Q^{-1}}} \right| \left| x_{PQ^{-1}} \right| = \left( -\frac{h}{\Theta} \right)^h \left| \Theta_{P,Q} \right|,\]
also
\[\left| \frac{\partial^2 l\Theta}{\partial x_P \partial x_{Q^{-1}}} \right| = \frac{(-h)^h}{\Theta^2} \tag{7.}\]
Könnte man aber \(\Theta\) durch eine lineare Substitution in eine Function von weniger als \(h\) Variabelen transformiren, so müsste diese Determinante verschwinden. Folglich lässt sich \(\Phi\) durch \(ef\), aber nicht durch weniger als \(ef\) Variabele ausdrücken, die lineare Verbindungen der \(h\) Variabelen \(x_R\) sind, und die \(ef\) Variabelen von \(\Phi\), die \(e'f'\) von \(\Phi', \cdots\) sind alle von einander unabhängig.

In einer besonders einfachen Weise lässt sich \(\Phi^e\) durch die Variabelen \(\xi_R\) darstellen. Dazu benutze ich den folgenden Determinantensatz (vergl. meine Arbeit \emph{\Go{de-F10}{Über das \textsc{Pfaff}'sche Problem}}, \textsc{Crelle's} Journal Bd. 82: \Go{de-F10-s4}{§ 4}, I):

\emph{Ist \(r\) der Rang der Matrix}
\[a_{\alpha\beta}, \qquad (\alpha, \beta, = 1, 2, \cdots n)\]
\emph{so verhalten sich die Determinanten \(r\)\textsuperscript{ten} Grades, die sich aus den Elementen von \(r\) Spalten dieser Matrix bilden lassen, wie die entsprechenden Determinanten \(r\)\textsuperscript{ten} Grades, die sich aus den Elementen von irgend \(r\) anderen Spalten dieser Matrix bilden lassen.}

Dabei heissen zwei Determinanten entsprechende, wenn zu ihrer Bildung dieselben Zeilen und zwar in derselben Reihenfolge benutzt sind. Derselbe Satz gilt, wenn man die Zeilen und die Spalten vertauscht. Er lässt sich so verallgemeinern:

\emph{Ist die Matrix \((c_{\alpha\beta})\) aus den beiden Matrizen \((a_{\alpha\beta})\) und \((b_{\alpha\beta})\) zusammengesetzt, und ist \(r\) der Rang der Matrix \((a_{\alpha\beta})\), so verhalten sich die Determinanten \(r\)\textsuperscript{ten} Grades, die sich aus den Elementen von \(r\) \Sperr{Spalten} der Matrix \((a_{\alpha\beta})\) bilden lassen, wie die entsprechenden Determinanten \(r\)\textsuperscript{ten} Grades, die sich aus den Elementen von irgend \(r\) Spalten der Matrix \((c_{\alpha\beta})\) bilden lassen.}

Der Rang der Matrix
\[c_{\alpha\beta} = a_{\alpha 1} b_{1\beta} + a_{\alpha 2} b_{2\beta} + \cdots + a_{\alpha n} b_{n\beta}\] \NFolio{F92}{1378}ist dann höchstens gleich \(r\). Eine Bedeutung hat aber dieser Satz nur, wenn der Rang von \((c_{\alpha\beta})\) gleich \(r\) ist. Dies muss der Fall sein, wenn die Determinante \(n\)\textsuperscript{ten} Grades \((b_{\alpha\beta})\) von Null verschieden ist.

Mit dem Zeichen
\[\left| a \begin{array}{cccc} \alpha_1 & \alpha_2 & \cdots & \alpha_r \\ \beta_1 & \beta_2 & \cdots & \beta_r \end{array} \right|\]
bezeichne ich die Determinante \(r\)\textsuperscript{ten} Grades, gebildet aus den Elementen der Zeilen \(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots \alpha_r\) und der Spalten \(\beta_1,\penalty300  \beta_2,\penalty300  \cdots \beta_r\) der Matrix \((a_{\alpha\beta})\), in der angegebenen Reihenfolge. Dann ist also das Verhältniss
\[\left| a \begin{array}{cccc} \varrho_1 & \varrho_2 & \cdots & \varrho_r \\ \alpha_1 & \alpha_2 & \cdots & \alpha_r \end{array} \right| : \left| c \begin{array}{cccc} \varrho_1 & \varrho_2 & \cdots & \varrho_r \\ \beta_1 & \beta_2 & \cdots & \beta_r \end{array} \right|\]
von der Wahl der Indices \(\varrho_1, \varrho_2 \cdots \varrho_r\) unabhängig.

Ist wieder \((c_{\alpha\beta}) = (a_{\alpha\beta})(b_{\alpha\beta})\), und ist \(r\) der Rang der Matrix \((b_{\alpha\beta})\), so verhalten sich die Determinanten \(r\)\textsuperscript{ten} Grades, die sich aus den Elementen von \(r\) \Sperr{Zeilen} der Matrix \(b_{\alpha\beta}\)\Sic{f446} bilden lassen, wie die entsprechenden Determinanten \(r\)\textsuperscript{ten} Grades, die sich aus den Elementen von irgend \(r\) Zeilen der Matrix \((c_{\alpha\beta})\) bilden lassen.

Diesen Satz wende ich auf die Matrix
\[(\xi) = (\frac{e}{h} \chi')(x) = (x)(\frac{e}{h} \chi') \tag{8.}\]
an. Der Rang der Matrix \((\chi')\) ist \(g = ef\), ebenso der der Matrix \((\xi)\). Daher gilt der obige Satz sowohl für die Zeilen, wie für die Spalten, und es ist
\[\left| \xi \begin{array}{cccc} A_1 & A_2 & \cdots & A_g \\ B_1 & B_2 & \cdots & B_g \end{array} \right| = \left( \frac{e}{h} \right)^g \left| \chi' \begin{array}{cccc} A_1 & A_2 & \cdots & A_g \\ B_1 & B_2 & \cdots & B_g \end{array} \right| \Psi,\]
wo \(\Psi\) von der Wahl der Elemente \(A_1,\penalty300  A_2,\penalty300  \cdots A_g,\penalty300  B_1,\penalty300  B_2,\penalty300  \cdots B_g\) unabhängig ist. Vergleicht man in den Relationen
\[|\xi_{PQ^{-1}} + u\varepsilon_{PQ^{-1}}| = \Phi(x + u\varepsilon)^e u^{h-g}, \quad \left| \frac{e}{h} \chi'(PQ^{-1}) + u\varepsilon_{PQ^{-1}} \right| = (u + 1)^g u^{h-g}\]
die Coefficienten von \(u^{h-g}\), so ergiebt sich: Die Summe aller Hauptunterdeterminanten \(r\)\Sic{f447}\textsuperscript{ten} Grades ist für die Matrix \((\xi)\) gleich \(\Phi(x)^e\) und für die Matrix \((\frac{e}{h} \chi')\) gleich 1. Folglich ist \(\Psi = \Phi^e\), also
\[\left| \xi \begin{array}{cccc} A_1 & A_2 & \cdots & A_g \\ B_1 & B_2 & \cdots & B_g \end{array} \right| = \left( \frac{e}{h} \right)^g \left| \chi \begin{array}{cccc} B_1 & B_2 & \cdots & B_g \\ A_1 & A_2 & \cdots & A_g \end{array} \right| \Phi(x)^e. \tag{9.}\]

Wählt man die \(2g\) Elemente \(A_1,\penalty300  B_1,\penalty300  \cdots A_g,\penalty300  B_g\) so, dass die hierin auftretende Determinante \(g\)\textsuperscript{ten} Grades der Matrix \((\chi)\) von Null verschieden ist, so ist die entsprechende Determinante der Matrix \((\varepsilon)\)\Sic{f448} bis auf einen constanten Factor gleich \(\Phi^e\). Unter den von Null verschiedenen Determinanten \(r\)\Sic{f449}\textsuperscript{ten} Grades dieser beiden Matrizen giebt es auch Hauptunterdeterminanten (worin \(B_1 = A_1, \cdots B_g = A_g\) ist), weil die Summe aller Hauptunterdeterminanten \(g\)\textsuperscript{ten} Grades nicht verschwindet.

\NFolio{F92}{1379}In derselben Weise ergiebt sich die allgemeinere Formel
\[\left| \xi_{PQ^{-1}} + \eta_{Q^{-1}P} \right| = \left( \frac{e}{h} \right)^g \left| \chi(QP^{-1}) \right| \Psi(x, y), \qquad \left( \begin{aligned} P &= A_1, A_2, \cdots A_g \\ Q &= B_1, B_2, \cdots B_g \end{aligned} \right) \tag{10.}\]
wo \(\Psi(x, y)\) dieselbe Bedeutung hat, wie in der Gleichung \Go{de-q-F92-10-6}{(6.)} \Go{de-F92-s10}{§ 10}.

\Head{\SecMark{F92-s12}{§ 12}§ 12.}
Die Ermittlung der \(k\) Primfactoren, worin die Gruppendeterminante zerfällt, ist auf die Bestimmung der Constanten \(\chi_\alpha^{(\varkappa)}\) zurückgeführt, die von der Auflösung einer Gleichung \(k\)\textsuperscript{ten} Grades abhängt. Ich will nun die algebraische und arithmetische Natur dieser Grössen näher untersuchen. Zunächst bestimme ich den algebraischen Körper, dem diese Zahlen angehören.

Sei \(\mathfrak{G}\) eine Untergruppe von \(\mathfrak{H}\), \(g\) ihre Ordnung, sei \(h = gn\) und \(\Eta\) die zu \(\mathfrak{G}\) gehörige Gruppendeterminante. Seien \(E,\penalty300  A,\penalty300  B,\penalty300  \cdots\) die \(g\) Elemente von \(\mathfrak{G}\), und \(L,\penalty300  M,\penalty300  \cdots\) die nicht in \(\mathfrak{G}\) enthaltenen Elemente von \(\mathfrak{H}\). Setzt man dann in \(\Theta\) die Variabelen \(x_L,\penalty300  x_M,\penalty300  \cdots\) alle gleich Null, so wird, wie ich \emph{Ch.} \Go{de-F91-s7}{§ 7}, \Go{de-q-F91-7-10}{(10.)} gezeigt habe,\FA{q-F92-12-1}
\[\Theta = \Eta^n. \tag{1.}\]
Daher sind die Coefficienten derjenigen Glieder von \(\Theta\), die nur von \(x_E,\penalty300  x_A,\penalty300  x_B,\penalty300  \cdots\) abhängen, den Coefficienten der entsprechenden Glieder von \(\Eta^n\) gleich.

Ist \(\mathfrak{G}\) eine commutative Gruppe, so ist \(\Eta\) ein Product von \(g\) linearen Factoren
\[\Eta = \big(\sum \psi_1(R) x_R\big)\big(\sum \psi_2(R) x_R\big) \cdots,\]
und die Charaktere \(\psi_1(R),\penalty300  \psi_2(R),\penalty300  \cdots\) sind alle vom ersten Grade, also Einheitswurzeln. Speciell ist \(\psi_1(E) = \psi_2(E) = \cdots = 1\). Ist demnach \(\Phi\) ein Primfactor \(f\)\textsuperscript{ten} Grades von \(\Theta\), so wird diese Function, wenn man darin \(x_L = x_M = \cdots = 0\) setzt, gleich dem Producte von \(f\) dieser linearen Factoren, etwa\FA{q-F92-12-2}
\[\Phi = \big(\sum \psi_1(R) x_R\big)\big(\sum \psi_2(R) x_R\big) \cdots \big(\sum \psi_f(R) x_R\big). \tag{2.}\]
Ersetzt man \(x_E\) durch \(x_E - u\), so erkennt man, dass die \(f\) Wurzeln der Gleichung \(\Phi(x - u\varepsilon) = 0\), falls man \(x_L = x_M = \cdots = 0\) setzt, ganze lineare Functionen der Variabelen \(x_E,\penalty300  x_A,\penalty300  x_B,\penalty300  \cdots\) werden, etwa
\[u_\lambda = \sum\limits_{\lambda} \psi_\lambda(R) x_R, \qquad (\lambda = 1, 2, \cdots f)\text{\Sic{f450}} \tag{3.}\]
deren Coefficienten Einheitswurzeln sind. Ist also \(A\) eins der Elemente von \(\mathfrak{G}\), so ist der Coefficient von \(x_E^{f-1} x_A\) in \(\Phi(x)\) gleich
\[\chi(A) = \psi_1(A) + \psi_2(A) + \cdots + \psi_f(A), \tag{4.}\]
und diese Gleichung gilt auch für \(A = E\). Sind ferner \(A\) und \(B\) \NFolio{F92}{1380}zwei Elemente von \(\mathfrak{G}\), so ist, weil \(\psi_\lambda\) ein Charakter ersten Grades ist, \(\psi_\lambda(AB) = \psi_\lambda(A)\psi_\lambda(B)\) und mithin\FA{q-F92-12-5}
\[\chi(AB) = \psi_1(A)\psi_1(B) + \psi_2(A)\psi_2(B) + \cdots + \psi_f(A)\psi_f(B). \tag{5.}\]
Daher hat die Matrix \(\big(\chi(PQ^{-1})\big)\), die für die Gruppe \(\mathfrak{H}\) den Rang \(ef\) hat, höchstens noch den Rang \(f\), falls \(P\) und \(Q\) nur die Elemente von \(\mathfrak{G}\) durchlaufen.

Ist \(A\) irgend ein Element von \(\mathfrak{H}\), und \(m\) seine Ordnung, so bilden die Potenzen von \(A\) eine commutative Gruppe der Ordnung \(m\). Wählt man diese für \(\mathfrak{G}\), so werden die \(m\) Charaktere \(\psi_1(A) = \varrho_1,\penalty300  \psi_2(A) = \varrho_2,\penalty300  \cdots\) alle \(m\)\textsuperscript{te} Wurzeln der Einheit. Mithin ist\FA{q-F92-12-6}
\[\chi(A) = \varrho_1 + \varrho_2 + \cdots + \varrho_f, \quad \chi(A^n) = \varrho_1^n + \varrho_2^n + \cdots + \varrho_f^n \tag{6.}\]
für jeden Werth von \(n\). Für \(n = m - 1\) folgt daraus, dass \(\chi(A)\) und \(\chi(A^{-1})\) conjugirt complexe Grössen sind (\emph{Ch.} \Go{de-F91-s3}{§ 3}).

\emph{Ist \(A\) ein Element der \(m\)\textsuperscript{ten} Ordnung und \(\chi\) ein Charakter \(f\)\textsuperscript{ten} Grades, so lässt sich \(\chi(A)\) als eine Summe von \(f\) \(m\)\textsuperscript{ten} Wurzeln der Einheit darstellen.}

Dieselben sind einzeln dadurch bestimmt, dass \(\chi(A^n)\) gleich der Summe ihrer \(n\)\textsuperscript{ten} Potenzen ist. Setzt man in \(\Phi\) alle Variabelen gleich Null ausser \(x_E,\penalty300  x_A,\penalty300  x_{A^2},\penalty300  \cdots x_{A^{m-1}}\), so wird nach \Go{de-q-F92-12-2}{(2.)}
\[\Phi = (x_E + \varrho_1 x_A + \varrho_1^2 x_{A^2} + \cdots + \varrho_1^{m-1} x_{A^{m-1}}) \cdots (x_E + \varrho_f x_A + \varrho_f^2 x_{A^2} + \cdots + \varrho_f^{m-1} x_{A^{m-1}}).\]

Setzt man daher in \(\Phi\) alle Variabelen gleich Null, ausser \(x_E\) und \(x_A\), so wird\FA{q-F92-12-7}
\[\Phi(x_E, x_A, 0, 0, \cdots) = (x_E + \varrho_1 x_A)(x_E + \varrho_2 x_A) \cdots (x_E + \varrho_f x_A) \tag{7.}\]
und mithin nach \Go{de-q-F92-4-9}{(9.)} \Go{de-F92-s4}{§ 4}
\[u^f + \vartheta_1(A) u^{f-1} + \vartheta_2(A) u^{f-2} + \cdots + \vartheta_f(A) = (u + \varrho_1)(u + \varrho_2) \cdots (u + \varrho_f). \tag{8.}\]
Speciell ist, da \(\vartheta_f(A) = \vartheta(A)\) ist,\FA{q-F92-12-9}
\[\vartheta(A) = \varrho_1 \varrho_2 \cdots \varrho_f. \tag{9.}\]
Wendet man die Formel \Go{de-q-F92-12-1}{(1.)} auf die Gruppe \(\mathfrak{G}\) an, die von den Potenzen von \(A\) gebildet wird, so erhält man
\[\Theta = \big(\prod\limits_{\varrho} (x_E + \varrho x_A + \varrho^2 x_{A^2} + \cdots + \varrho^{m-1} x_{A^{m-1}})\big)^{\frac{h}{m}},\]
wo \(\varrho\) alle \(m\)\textsuperscript{ten} Wurzeln der Einheit durchläuft. Setzt man also in \(\Theta\) alle Variabelen gleich Null, ausser \(x_E\) und \(x_A\), so wird
\[\Theta(x_E, x_A, 0, 0, \cdots) = \big(x_E^m + (-x_A)^m\big)^{\frac{h}{m}}.\text{\Sic{f451}} \tag{10.}\]

Folglich ist, wie ich in \Go{de-F92-s3}{§ 3} auf anderem Wege gezeigt habe, der Coefficient von \(x_A^h\) in \(\Theta\) gleich
\[\prod \vartheta(A)^e = (-1)^{h - \frac{h}{m}}. \tag{11.}\]

\NFolio{F92}{1381}Sei \(B\) ein zweites Element von \(\mathfrak{H}\), und seien \(\sigma_1,\penalty300  \sigma_2,\penalty300  \cdots \sigma_f\) die \(f\) dem Charakter \(\chi(B)\) entsprechenden Einheitswurzeln, also
\[\chi(B) = \sigma_1 + \sigma_2 + \cdots + \sigma_f, \quad \chi(B^n) = \sigma_1^n + \sigma_2^n + \cdots + \sigma_f^n. \tag{12.}\]
Sind nun \(A\) und \(B\) mit einander vertauschbar, so erzeugen sie eine Gruppe \(\mathfrak{G}\). Daher kann man die Formel \Go{de-q-F92-12-5}{(5.)} anwenden und erkennt: Die Einheitswurzeln der beiden Systeme lassen sich einander so zuordnen, dass
\[\chi(AB) = \varrho_1 \sigma_1 + \cdots + \varrho_f \sigma_f, \quad \chi(A^r B^s) = \varrho_1^r \sigma_1^s + \cdots + \varrho_f^r \sigma_f^s \tag{13.}\]
wird. Setzt man in der Primfunction \(\Phi\), die dem Charakter \(\chi\) entspricht, alle Variabelen gleich Null, ausser \(x_E, x_A\) und \(x_B\), so erhält man nach \Go{de-q-F92-12-2}{(2.)}
\[\Phi(x_E, x_A, x_B, 0, 0, \cdots) = (x_E + \varrho_1 x_A + \sigma_1 x_B) \cdots (x_E + \varrho_f x_A + \sigma_f x_B), \tag{14.}\]
wodurch zugleich die Zuordnung der Einheitswurzeln bestimmt ist.

Um für die entwickelten Sätze ein Beispiel zu geben, betrachte ich ein invariantes Element \(B\) der Gruppe \(\mathfrak{H}\), d. h. ein solches, das mit jedem Elemente \(R\) von \(\mathfrak{H}\) vertauschbar ist. In der Formel \Go{de-q-F92-7-3}{(3.)} \Go{de-F92-s7}{§ 7} ist dann \(R^{-1}BR = B\), und mithin, falls \(A\) irgend ein anderes Element von \(\mathfrak{H}\) ist,
\[\chi(A)\chi(B) = f\chi(AB).\]
Alle invarianten Elemente von \(\mathfrak{H}\) bilden eine commutative Gruppe \(\mathfrak{G}\). Setzt man für jedes Element \(G\) derselben \(\chi(G) = f\psi(G)\), so ist demnach für je zwei Elemente \(A\) und \(B\) von \(\mathfrak{G}\) \(\psi(A)\psi(B) = \psi(AB)\). Mithin ist \(\psi(G)\) ein Charakter von \(G\)\Sic{f452}, also eine Einheitswurzel \(\varrho\). Ferner ist \(\psi(G^n) = \psi(G)^n\), also \(\chi(G) = f\varrho\) und \(\chi(G^n) = f\varrho^n\). Für ein invariantes Element \(G\) von \(\mathfrak{H}\) sind folglich die \(f\) in der Formel \Go{de-q-F92-12-6}{(6.)} auftretenden Einheitswurzeln alle einander gleich.

Zu demselben Resultate führt die Bemerkung, dass ein invariantes Element \(A\) für sich allein eine Classe conjugirter Elemente bildet. Setzt man daher in \(\Phi\) alle Variabelen gleich Null ausser \(x_E\) und \(x_A\), so wird \(\Phi\) nach Formel \Go{de-q-F92-6-7}{(7.)} \Go{de-F92-s6}{§ 6} die \(f\)\textsuperscript{te} Potenz einer linearen Function von \(x_E\) und \(x_A\), und folglich ist nach Formel \Go{de-q-F92-12-7}{(7.)} \(\varrho_1 = \varrho_2 = \cdots = \varrho_f\).

Nun sei wieder \(A\) ein beliebiges Element von \(\mathfrak{H}\), und sei \(m\) seine Ordnung. Ist \(\varrho\) eine primitive \(m\)\textsuperscript{te} Wurzel der Einheit, so sind die Grössen \(\varrho_1,\penalty300  \varrho_2,\penalty300  \cdots \varrho_f\) in der Formel \Go{de-q-F92-12-6}{(6.)} alle Potenzen von \(\varrho\), und daher ist \(\chi(A)\) eine Zahl des Körpers \(K(\varrho)\), der von allen rationalen Functionen von \(\varrho\) gebildet wird. Unter den mit \(A\) conjugirten Elementen der Gruppe \(\mathfrak{H}\) können sich auch Potenzen von \(A\) befinden, \(A^r,\penalty300  A^s,\penalty300  A^t \cdots\). Ihre Exponenten sind zu \(m\) theilerfremd und bilden eine Gruppe, d. h. einer unter ihnen ist \(\equiv rs \pmod{m}\), wenn \(r\) und \(s\) irgend zwei von ihnen sind. Da \(A\) und \(A^r\) conjugirt sind, so ist \(\chi(A) = \chi(A^r)\), also \NFolio{F92}{1382}\(\varrho_1 + \cdots + \varrho_f = \varrho_1^r + \cdots + \varrho_f^r\). Drückt man \(\chi(A)\) durch \(\varrho\) aus, so bleibt demnach diese Zahl ungeändert, falls man \(\varrho\) durch \(\varrho^r\) ersetzt. Diejenigen Zahlen des Körpers \(K(\varrho)\), die ungeändert bleiben, falls man \(\varrho\) durch \(\varrho^r\) oder \(\varrho^s\), oder \(\varrho^t, \cdots\) ersetzt, bilden einen Körper \(\Lambda(\varrho)\), einen Divisor von \(\Kappa(\varrho)\). Die Zahl \(\chi(A)\) gehört folglich diesem Körper \(\Lambda(\varrho)\) an.

Ist z. B. \(\mathfrak{H}\) die symmetrische Gruppe des Grades \(n\), also \(h = n!\), so ist \(A\) mit jeder Potenz \(A^r\) conjugirt (ähnlich), deren Exponent \(r\) zu \(m\) theilerfremd ist. Daher sind die Charaktere der symmetrischen Gruppe sämmtlich ganze rationale Zahlen (vergl. die Beispiele \(n = 4\) und 5, \emph{Ch.} \Go{de-F91-s8}{§ 8}).

In dem Körper \(\Lambda(\varrho)\) ist \(\chi(A)\) als Summe von Einheitswurzeln eine \emph{ganze} algebraische Zahl. Eine solche ist aber auch jeder Coefficient von \(\Phi\), also auch von \(\Phi_n\). Denn wenn in einem Producte \(\Theta = \Phi\Psi\) von zwei ganzen Functionen von beliebig vielen Variabelen, deren Coefficienten algebraische Zahlen sind, alle Coefficienten ganze algebraische Zahlen sind, so ist auch das Product aus jedem Coefficienten von \(\Phi\) und jedem von \(\Psi\) eine ganze algebraische Zahl (vergl. \textsc{Dedekind}, \emph{Über einen arithmetischen Satz von \textsc{Gauss}.} Prager Math. Ges. 1892). Sind \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) verschiedene Elemente von \(\mathfrak{H}\) und ist \(r + s + t + \cdots = n\), so hat \(x_A^r x_B^s x_C^t \cdots\) in \(\Phi_n\) den Coefficienten
\[\frac{1}{r!\, s!\, t! \cdots} \chi(A, \cdots A, B, \cdots B, C, \cdots C, \cdots). \tag{15.}\]
Folglich ist dieser Ausdruck eine ganze algebraische Zahl. Wendet man denselben Satz auf die Factoren des Productes \Go{de-q-F92-6-9}{(9.)} \Go{de-F92-s6}{§ 6} an, so erkennt man, dass auch
\[\frac{h_\alpha \chi_\alpha}{f} \tag{16.}\]
eine ganze algebraische Zahl ist. Folglich ist auch nach \Go{de-q-F92-7-6}{(6.)} \Go{de-F92-s7}{§ 7}
\[\sum \frac{h_\alpha \chi_\alpha}{f} \chi_{\alpha'} = \frac{h}{e}\]
eine ganze Zahl. Daher ist die Zahl \(e = f\) ein Divisor der Ordnung \(h\).

\selectlanguage{german}\frenchspacing
\UnitStart{F105}{1}{1896f. Scharen bilinearer Formen}{1}
\Source{\emph{Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich} 41 (1896), Jubelband, part~2, pp.~20–23}
\NFolio{F105}{20}\ChapTitle{Zur Theorie der Scharen bilinearer Formen.}
\Center{Von}
\Center{\textbf{Georg Frobenius} in Berlin.}
\Center{(Auszug aus einem Briefe an K. Weierstrass.)}
\ShortRule
\Right{\Sperr{Zürich}, November 1881.}
Bei unserer letzten Unterredung in Berlin haben Sie mich auf ein merkwürdiges Resultat aufmerksam gemacht, welches Sie in der Theorie einer speciellen Art von bilinearen Formen erhalten hatten. Ihrer Aufforderung entsprechend habe ich dasselbe mittelst der Methode hergeleitet, die ich in meiner Arbeit \Sperr{\Go{de-F12}{Ueber lineare Substitutionen und bilineare Formen}} (Crelle's Journal Bd. 84) dargelegt habe, und die im wesentlichen mit der identisch ist, welche Sie in den Berliner Monatsberichten vom Jahre 1858 entwickelt haben. Erlauben Sie mir, mich bei der Darstellung der Kürze halber der symbolischen Bezeichnung für die Zusammensetzung von bilinearen Formen zu bedienen, die ich in jener Arbeit angewendet habe. Die folgende Deduktion ist dann ganz analog der daselbst Seite 51--53 über die orthogonalen Formen durchgeführten.

Seien:
\[P = \sum\limits_{\varkappa, \lambda} p_{\varkappa\lambda} x_\varkappa y_\lambda, \quad Q = \sum\limits_{\varkappa, \lambda} q_{\varkappa\lambda} x_\varkappa y_\lambda\]
zwei bilineare Formen von \(n\) Variabelnpaaren \(x_1,\penalty300  y_1,\penalty300  \ldots x_n,\penalty300  y_n\), seien \(p_{\varkappa\lambda}\) und \(p_{\lambda\varkappa}\) konjugiert komplexe Grössen und ebenso \(q_{\varkappa\lambda}\) und \(q_{\lambda\varkappa}\). Sei die Determinante \(n\)-ten Grades \(|p_{\varkappa\lambda}|\) von Null verschieden, dagegen \(|q_{\varkappa\lambda}|\) nebst einer gewissen Anzahl von Unterdeterminanten Null. Wenn \(x_\lambda\) und \(y_\lambda\) konjugiert komplexe Werte haben, sei die Form \(Q\) niemals negativ. Aus den bekannten Sätzen der Differentialrechnung über Maxima und Minima folgt daraus, worauf Sie mich noch aufmerksam machten, dass \(Q\) nur für solche Werte von \(x_1, \ldots x_n\) verschwinden kann, für welche die Ableitungen von \(Q\) \NFolio{F105}{21}nach \(y_1, \ldots y_n\) sämtlich Null sind. Sei nun:\FA{q-F105-0-1}
\[(Q - rP)^{-1} = Ar^{-\alpha} + Br^{-\alpha+1} + \ldots, \tag{1}\]
und zwar sei die bilineare Form:
\[A = \sum\limits_{\varkappa, \lambda} a_{\varkappa\lambda} x_\varkappa y_\lambda\]
nicht identisch Null. Dann sind auch \(a_{\varkappa\lambda}\) und \(a_{\lambda\varkappa}\) konjugiert komplexe Grössen, und ebenso \(b_{\varkappa\lambda}\) und \(b_{\lambda\varkappa}\), falls:
\[B = \sum\limits_{\varkappa, \lambda} b_{\varkappa\lambda} x_\varkappa y_\lambda\]
ist. Ihr Resultat\Fn{Vgl. auch Gundelfinger, Vorlesungen aus der analytischen Geometrie der Kegelschnitte, Leipzig 1895, Seite 74.} besteht nun darin, dass nicht \(\alpha > 2\) sein kann. Um dies zu beweisen, nehme ich an, dass \(\alpha > 1\) ist, und zeige, dass dann notwendig \(\alpha = 2\) sein muss.

Setzt man beide Seiten der Gleichung \Go{de-q-F105-0-1}{(1)} mit \(Q - rP\) zusammen, so erhält man:
\[E = (Ar^{-\alpha} + Br^{-\alpha+1} + \cdots) (Q - rP), \tag{2}\]
und daraus durch Vergleichung der Koefficienten von \(r^{-\alpha}\) und \(r^{-\alpha+1}\), weil \(\alpha > 1\) ist:
\[AQ = 0 \tag{3}\]
und:\FA{q-F105-0-4}
\[AP = BQ. \tag{4}\]

Daher kann \(BQ\) nicht identisch verschwinden. Denn sonst wäre \(AP = 0\), und weil die Determinante von \(P\) von Null verschieden ist, \(A = 0\). Mithin kann auch die Form \(BQB\) nicht Null sein. Denn der Koefficient von \(x_\nu y_\nu\) in \(BQB\) ist:
\[\sum\limits_{\varkappa, \lambda} q_{\varkappa\lambda} b_{\nu\varkappa} b_{\lambda\nu}\]

Dies ist der Wert der Form \(Q\) für:
\[x_\varkappa = b_{\nu\varkappa}, \; y_\varkappa = b_{\varkappa\nu} \qquad (\varkappa = 1, 2, \ldots n),\]
also für konjugiert komplexe Werte von \(x_\varkappa\) und \(y_\varkappa\). Wäre also dieser Ausdruck Null, so müssten auch die \(n\) Ausdrücke:
\[\sum\limits_{\varkappa} b_{\nu\varkappa} q_{\varkappa\lambda} \qquad (\lambda = 1, 2, \ldots n)\]
verschwinden. Wenn dies für \(\nu = 1,\penalty300  2,\penalty300  \ldots n\) der Fall wäre, so müssten alle Koefficienten der Form \(BQ\) verschwinden.

\NFolio{F105}{22}Nachdem so festgestellt ist, dass die Form \(BQB\) nicht verschwindet, kann nun Ihre Methode angewendet werden. Aus der Gleichung \Go{de-q-F105-0-1}{(1)} folgt durch Zusammensetzung mit \(P\):
\[(P^{-1}Q - rE)^{-1} = APr^{-\alpha} + BPr^{-\alpha+1} + \cdots\]

Mithin sind die Formen \(AP\), \(BP, \ldots\) mit einander vertauschbar (l. c. § 3, IX). Indem man diese Gleichung mit sich selbst zusammensetzt, findet man:
\[(P^{-1}Q - rE)^{-2} = APAPr^{-2\alpha} + 2APBPr^{-2\alpha+1} + \cdots \tag{5}\]

Indem man aber jene Gleichung nach \(r\) differentiirt, erhält man:
\[(P^{-1}Q - rE)^{-2} = -\alpha APr^{-\alpha-1} - (\alpha - 1) BPr^{-\alpha} - \cdots \tag{6}\]

Aus diesen beiden Entwicklungen folgt zunächst, dass \(APAP = 0\) ist. Denn sonst ergäbe die Vergleichung der Exponenten der Anfangsglieder \(-2\alpha = -\alpha - 1\), also \(\alpha =\)\Sic{f761} Dagegen ist \(APBP\) von Null verschieden, denn nach \Go{de-q-F105-0-4}{(4)} ist:
\[(AP)(BP) = (BQ)(BP) = (BQB)P,\]
also nicht Null, da die Determinante von \(P\) nicht verschwindet. Durch Vergleichung der Exponenten der Anfangsglieder folgt daher
\[-2\alpha + 1 = -\alpha - 1, \quad \alpha = 2.\]

Ich wende mich nun zu einem andern Gegenstand, den Sie mit mir besprochen haben. In der Einleitung meiner Arbeit \Sperr{Theorie der linearen Formen mit ganzen Koefficienten} (Crelle's Journal, Bd. 86.) zeige ich, dass für die Aequivalenz zweier Scharen von bilinearen Formen die folgenden Bedingungen notwendig und hinreichend sind: In einem gewissen Systeme von \(2n^2\) homogenen linearen Gleichungen zwischen \(2n^2\) Unbekannten \(p_{\gamma\alpha}\) und \(s_{\delta\gamma}\) muss die Determinante verschwinden; und man muss den willkürlichen Konstanten, die in ihre allgemeinste Lösung eingehen, solche Werte beilegen können, dass die beiden Determinanten \(n\)-ten Grades:
\[p = |p_{\gamma\alpha}|, \qquad s = |s_{\delta\gamma}|\]
von Null verschieden werden.

Gegen die Bündigkeit des Beweises ist, wie Sie ausführten, zwar nichts einzuwenden. Dennoch ist das Resultat höchst befremdend und bedarf einer weiteren Aufklärung. Damit zwei \NFolio{F105}{23}Scharen bilinearer Formen aequivalent sind, müssen ihre Determinanten übereinstimmen. Diese sind ganze Funktionen \(n\)-ten Grades des Parameters der Schar. Ihre Uebereinstimmung erfordert also \(n\) Bedingungen. Statt dessen ergiebt sich auf dem von mir eingeschlagenen Wege nur eine Bedingung.

Bei weiterem Nachdenken fand ich die Auflösung dieses Paradoxons, das auch mir schon aufgefallen war, in dem Umstande, dass eine Schar von bilinearen Formen immer eine Substitution in sich selbst zulässt, deren Koefficienten mindestens \(n\) willkürliche Konstanten enthalten. Sind daher zwei Scharen von bilinearen Formen aequivalent, so muss auch die allgemeinste Transformation der einen in die andere mindestens \(n\) willkürliche Konstanten enthalten. Ausser der oben erwähnten Determinante vom Grade \(2n^2\) müssen folglich auch alle ihre Unterdeterminanten von den Graden \(2n^2 - 1\), \(2n^2 - 2, \ldots 2n^2 - n + 1\) verschwinden. Sonst können sie keine Lösung haben, für welche die beiden Determinanten \(n\)-ten Grades \(p\) und \(s\) von Null verschieden sind. Eine genauere Diskussion jener \(2n^2\) linearen Gleichungen wird sich wohl kaum ausführen lassen, wenn man nicht die Schar bilinearer Formen, aus der sie entspringen, auf die reduzierte Form gebracht voraussetzt.

\selectlanguage{german}\frenchspacing
\UnitStart{F93}{1}{1897. Darstellung der endlichen Gruppen}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1897, pp.~994–1015}
\NFolio{F93}{994}\ChapTitle{Über die Darstellung der endlichen Gruppen durch lineare Substitutionen.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
In meiner Arbeit \emph{\Go{de-F92}{Über die Primfactoren der Gruppendeterminante}} (Sitzungsberichte 1896; im Folgenden mit \emph{Pr.} citirt) habe ich jeder endlichen Gruppe \(\mathfrak{H}\) der Ordnung \(h\) eine Matrix des Grades \(h\) zugeordnet, deren Elemente von \(h\) Variabelen abhängen. Ihre Wichtigkeit beruht auf dem Zusammenhange, worin sie selbst und die Primfactoren ihrer Determinante mit den linearen Substitutionen stehen, durch die sich die Gruppe \(\mathfrak{H}\) und die ihr isomorphen Gruppen darstellen lassen. Aus jeder solchen Darstellung kann man eine zur Gruppe \(\mathfrak{H}\) gehörige Matrix ableiten, deren Determinante in einer Potenz der Gruppendeterminante enthalten ist (\Go{de-F93-s2}{§ 2}). Ist die Determinante unzerlegbar, also einem Primfactor der Gruppendeterminante gleich, so nenne ich die Darstellung eine primitive. Umgekehrt entspricht jedem Primfactor \(f^{\text{ten}}\) Grades der Gruppendeterminante eine, und, abgesehen von der Wahl der Variabelen, nur eine primitive Darstellung der Gruppe durch Substitutionen von \(f\) Variabelen (\Go{de-F93-s4}{§ 4}).

Die Gruppenmatrix kann in eine ähnliche Matrix transformirt werden, die in Theilmatrizen zerfällt. Benutzt man dabei allein die \(k\) Gruppencharaktere, so kann man sie in \(k\) Matrizen zerlegen, deren jede die \(f^{\text{te}}\) Potenz einer Primfunction \(\Phi\) des \(f^{\text{ten}}\) Grades zur Determinante hat (\Go{de-F93-s3}{§ 3}). Benutzt man aber höhere Irrationalitäten, so kann man sie in \(\sum f\) Matrizen zerlegen, deren jede eine Primfunction \(\Phi\) selbst zur Determinante hat (\Go{de-F93-s5}{§ 5}). Mit Hülfe einiger merkwürdigen Sätze über Determinanten \(n^{\text{ten}}\) Grades, deren Elemente \(n^2\) unabhängige Variabele sind (\Go{de-F93-s7}{§ 7}), zeige ich dann: man kann die Transformation so einrichten, dass je \(f\) Theilmatrizen, deren Determinanten demselben Primfactor \(f^{\text{ten}}\) Grades \(\Phi\) gleich sind, einander identisch gleich sind. Dann sind die Elemente aller Theilmatrizen zusammen \(\sum f^2 = h\) von einander unabhängige Variabele. Aus einer solchen Theilmatrix, deren Determinante \(\Phi\) ist, ergeben sich \(h\) lineare Substitutionen, die eine mit \(\mathfrak{H}\) isomorphe Gruppe \NFolio{F93}{995}bilden. Der Isomorphismus kann auch ein meroedrischer sein. Dies hängt von einer besonderen Beziehung ab, worin der Charakter \(\chi\) der Gruppe \(\mathfrak{H}\), welcher der Primfunction \(\Phi\) entspricht, zu einer invarianten Untergruppe von \(\mathfrak{H}\) stehen kann (\Go{de-F93-s1}{§ 1}). Die primitiven Darstellungen einer Gruppe durch lineare Substitutionen werfen ein neues Licht auf die Bedeutung der Relationen, aus denen die Charaktere der Gruppe und damit die Coefficienten der Primfactoren der Gruppendeterminante berechnet werden (\Go{de-F93-s6}{§ 6}). Die wichtigsten Ergebnisse dieser Arbeit habe ich \textsc{Dedekind}, dem ich die Anregung zu diesen Untersuchungen verdanke, im April dieses Jahres mitgetheilt.

\Head{\SecMark{F93-s1}{§ 1}§ 1.}
Unter den Charakteren einer Gruppe \(\mathfrak{H}\) nimmt der Hauptcharakter, dessen Werthe alle gleich \(1\) sind, eine bevorzugte Stellung ein. Ist \(\mathfrak{H}\) zusammengesetzt, und ist \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{H}\), so giebt es ferner gewisse Charaktere von \(\mathfrak{H}\), die in Bezug auf \(\mathfrak{G}\) ein besonderes Verhalten zeigen. Ein solcher Charakter hat nämlich für je zwei Elemente von \(\mathfrak{H}\), die mod. \(\mathfrak{G}\) aequivalent sind, denselben Werth. Ich sage daher, er \emph{gehöre} zur Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\) auf Grund des Satzes:

\emph{Ist \(\mathfrak{G}\) eine invariante Untergruppe der Gruppe \(\mathfrak{H}\), so ist jeder Charakter von \(\frac{\mathfrak{H}}{\mathfrak{G}}\) auch ein Charakter von \(\mathfrak{H}\).}

Dies ist so zu verstehen: Bilden \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) ein vollständiges Restsystem von \(\mathfrak{H} \pmod{\mathfrak{G}}\), so ist
\[\mathfrak{H} = A\mathfrak{G} + B\mathfrak{G} + C\mathfrak{G} + \cdots.\]
Dann können die Complexe \(A\mathfrak{G} = \mathfrak{G}A,\penalty300  B\mathfrak{G} = \mathfrak{G}B,\penalty300  \cdots\) als die Elemente der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\) aufgefasst werden. Sei \(\psi\) ein Charakter dieser Gruppe, und \(\psi(A\mathfrak{G})\) sein Werth für das Element \(A\mathfrak{G}\). Jedes Element \(R\) der Gruppe \(\mathfrak{H}\) gehört einem und nur einem dieser Complexe an. Für alle Elemente \(R\) des Complexes \(A\mathfrak{G}\) sei \(\chi(R) = \psi(A\mathfrak{G})\). Die so definirten \(h\) Grössen \(\chi(R)\) bilden einen Charakter von \(\mathfrak{H}\). Sei umgekehrt \(\chi(R)\) ein Charakter von \(\mathfrak{H}\), der den gleichen Werth hat für je zwei Elemente von \(\mathfrak{H}\), die mod. \(\mathfrak{G}\) aequivalent sind. Setzt man dann für jedes Element \(R\) von \(\mathfrak{H}\), das aequivalent \(A \pmod{\mathfrak{G}}\) ist, also dem Complexe \(A\mathfrak{G}\) angehört, \(\psi(A\mathfrak{G}) = \chi(R)\), so ist \(\psi\) ein Charakter von \(\frac{\mathfrak{H}}{\mathfrak{G}}\). Die beiden entsprechenden Charaktere haben denselben Grad
\[f = \chi(E) = \psi(\mathfrak{G}).\]
Gehört der Charakter \(\chi\) zu der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\), so gehört er auch zu \(\frac{\mathfrak{H}}{\mathfrak{G}'}\), wo \(\mathfrak{G}'\) eine in \(\mathfrak{G}\) enthaltene invariante Untergruppe von \(\mathfrak{H}\) ist.

\NFolio{F93}{996}Damit nämlich \(h\) Grössen \(\chi(R)\) einen Charakter von \(\mathfrak{H}\) bilden, sind die folgenden Bedingungen nothwendig und hinreichend:\FA{q-F93-1-1}
\[\chi(E) = f \tag{1.}\]
ist eine positive (ganze) Zahl. Für je zwei Elemente \(A\) und \(B\) von \(\mathfrak{H}\) ist\FA{q-F93-1-2}
\[\chi(AB) = \chi(BA) \tag{2.}\]
und\FA{q-F93-1-3}
\[h\chi(A)\chi(B) = f\sum\limits_{R} \chi(AR^{-1}BR). \tag{3.}\]

Endlich ist\FA{q-F93-1-4}
\[h = \sum\limits_{R} \chi(R)\chi(R^{-1}). \tag{4.}\]
Nach der zweiten Bedingung hat nämlich \(\chi(R)\) für alle Elemente einer Classe conjugirter Elemente denselben Werth, etwa für die Elemente der \(\varrho^{\text{ten}}\) Classe den Werth \(\chi_\varrho\) \((\varrho = 0,\penalty300  1,\penalty300  \cdots k-1)\). Daher sind die Gleichungen \Go{de-q-F93-1-3}{(3.)} und \Go{de-q-F93-1-4}{(4.)} identisch mit (vergl. \emph{Pr.} \Go{de-F92-s7}{§ 7})\FA{q-F93-1-3b}
\[h_\alpha h_\beta \chi_\alpha \chi_\beta = f\sum\limits_{\gamma} h_{\alpha\beta\gamma'} \chi_\gamma, \tag{3.}\]
\[\FA{q-F93-1-4b}\mathopen{}h = \sum\limits_{\varrho} h_\varrho \chi_\varrho \chi_{\varrho'}. \tag{4.}\]

Jede Lösung der Gleichungen \Go{de-q-F93-1-3b}{(3.)} ergiebt die Verhältnisse der Werthe eines Charakters \(\chi\). Dann liefert die Gleichung \Go{de-q-F93-1-4b}{(4.)} das Quadrat des noch unbestimmt gebliebenen Proportionalitätsfactors und endlich die Gleichung \Go{de-q-F93-1-1}{(1.)} sein Vorzeichen.

Nun ist \(\chi(E) = \psi(\mathfrak{G}) = f\). Ferner ist \(A\mathfrak{G}B\mathfrak{G} = AB\mathfrak{G}\). Ist also \(R\) ein Element des Complexes \(A\mathfrak{G}\), und \(S\) ein Element von \(B\mathfrak{G}\), so ist \(RS\) ein Element von \(AB\mathfrak{G}\). Daher ist \(\chi(RS) = \psi(AB\mathfrak{G}) = \psi(A\mathfrak{G}B\mathfrak{G})\) und \(\chi(SR) = \psi(B\mathfrak{G}A\mathfrak{G})\) und mithin, weil \(\psi\) die Eigenschaft \Go{de-q-F93-1-2}{(2.)} besitzt, \(\chi(RS) = \chi(SR)\). Ferner ist
\[\frac{h}{g}\psi(A\mathfrak{G})\psi(B\mathfrak{G}) = f\sum\limits_{S} \psi(AS^{-1}BS\mathfrak{G}),\]
wo \(S\) ein vollständiges Restsystem von \(\mathfrak{H} \pmod{\mathfrak{G}}\) durchläuft. Nun ist \(AS^{-1}BS\mathfrak{G} = A\mathfrak{G}S^{-1}BS\mathfrak{G}\) und bleibt daher ungeändert, wenn man \(S\) durch \(SG\) ersetzt, wo \(G\) irgend ein Element von \(\mathfrak{G}\) ist. Daher ist auch
\[h\psi(A\mathfrak{G})\psi(B\mathfrak{G}) = f\sum\limits_{R} \psi(AR^{-1}BR\mathfrak{G}),\]
wo \(R\) alle Elemente von \(\mathfrak{H}\) durchläuft, also auch
\[h\chi(A)\chi(B) = f\sum\limits_{R} \chi(AR^{-1}BR).\]
Ebenso folgt aus der Relation
\[\frac{h}{g} = \sum\limits_{S} \psi(S\mathfrak{G})\psi(S^{-1}\mathfrak{G})\] \NFolio{F93}{997}die Gleichung
\[h = \sum\limits_{R} \chi(R)\chi(R^{-1}).\]
Daher ist \(\chi(R)\) ein Charakter von \(\mathfrak{H}\).

Umgekehrt sei \(\chi(R)\) ein Charakter von \(\mathfrak{H}\), und sei stets \(\chi(R) = \chi(S)\), wenn \(R \sim S \pmod{\mathfrak{G}}\) ist. Dann erkennt man auf demselben Wege, dass \(\psi(R\mathfrak{G}) = \chi(R)\) ein Charakter von \(\frac{\mathfrak{H}}{\mathfrak{G}}\) ist.

Der Hauptcharakter gehört zu der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{H}}\), die Charaktere ersten Grades zu der commutativen Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\), falls \(\mathfrak{G}\) die Commutatorgruppe von \(\mathfrak{H}\) ist.

Durchläuft \(G\) die Elemente der Gruppe \(\mathfrak{G}\), so sei\FA{q-F93-1-5}
\[\sum\limits_{G} x_{RG} = y_{R\mathfrak{G}}. \tag{5.}\]
Dann ist unter den obigen Voraussetzungen (vergl. \emph{Pr.} \Go{de-F92-s8}{§ 8})
\[\frac{h}{f}\xi_A = \sum\limits_{R} \chi(R) x_{RA} = \sum\limits_{S} \psi(S\mathfrak{G}) y_{SA\mathfrak{G}} = \frac{h : g}{f} \eta_{A\mathfrak{G}}.\]

Der Rang der Matrix \((\xi_{PQ^{-1}})\) ist gleich \(f^2\). Ist \(\Phi(x)\) der Primfactor der Gruppendeterminante \(\Theta(x)\) von \(\mathfrak{H}\), der dem Charakter \(\chi\) entspricht, so ist jede Unterdeterminante des Grades \(f^2\) von jener Matrix bis auf einen constanten Factor gleich \(\Phi(x)^f\). Ist \(\Psi(y)\) der Primfactor der Gruppendeterminante \(\Eta(y)\) von \(\frac{\mathfrak{H}}{\mathfrak{G}}\), der dem Charakter \(\psi\) entspricht, so ist jede Unterdeterminante des Grades \(f^2\) von der Matrix \(\eta_{PQ^{-1}\mathfrak{G}}\) gleich \(\Psi(y)^f\). Nun ist \(g\xi_A = \eta_{A\mathfrak{G}}\), und mithin ist unter der Voraussetzung \Go{de-q-F93-1-5}{(5.)} \(\Phi(x) = \Psi(y)\). Da \(\Theta(x)\) und \(\Eta(y)\) die Factoren \(\Phi(x)\) und \(\Psi(y)\) genau in der \(f^{\text{ten}}\) Potenz enthalten, so ist \(\Theta(x)\) durch \(\Eta(y)\) theilbar, und der Quotient ist zu \(\Eta(y)\) theilerfremd (vergl. \emph{Pr.} \Go{de-F92-s2}{§ 2}).

\Head{\SecMark{F93-s2}{§ 2}§ 2.}
Eine endliche Anzahl linearer Substitutionen
\[\begin{array}{lll} (A) & x_\alpha = a_{\alpha 1}y_1 + a_{\alpha 2}y_2 + \cdots + a_{\alpha n}y_n, & (\alpha = 1, 2, \cdots n) \\ (B) & x_\alpha = b_{\alpha 1}y_1 + b_{\alpha 2}y_2 + \cdots + b_{\alpha n}y_n, & \\ & \ldots, & \end{array}\]
deren Determinanten von Null verschieden sind, bilden eine Gruppe \(\mathfrak{H}'\), wenn die aus irgend zweien von ihnen, \((A)\) und \((B)\), zusammengesetzte Substitution \((C) = (A)(B)\) ebenfalls unter ihnen enthalten ist. Die Coefficienten von \((C)\) sind
\[c_{\alpha\beta} = a_{\alpha 1}b_{1\beta} + a_{\alpha 2}b_{2\beta} + \cdots + a_{\alpha n}b_{n\beta}.\] \NFolio{F93}{998}Man kann auch nach dem Vorgange von \textsc{Gauss} von der Bezeichnung der Variabelen ganz absehen und unter \((A),\penalty300  (B),\penalty300  (C),\penalty300  \cdots\) die Matrizen \(n^{\text{ten}}\) Grades verstehen, die von den Coefficientensystemen \(a_{\alpha\beta},\penalty300  b_{\alpha\beta},\penalty300  c_{\alpha\beta},\penalty300  \cdots\) gebildet werden.

Sei \(\mathfrak{H}\) eine abstracte Gruppe, \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) ihre Elemente. Ordnet man dem Elemente \(A\) die Matrix \((A)\), dem Elemente \(B\) die Matrix \((B)\), u. s. w. zu, so sei die Gruppe \(\mathfrak{H}'\) der Gruppe \(\mathfrak{H}\) isomorph, d. h. es sei \((A)(B) = (AB)\). Dann sage ich, dass die Substitutionen oder die Matrizen \((A),\penalty300  (B),\penalty300  (C),\penalty300  \cdots\) die Gruppe \(\mathfrak{H}\) \emph{darstellen}. Der Isomorphismus kann auch ein meroedrischer sein. Dann ist \(\mathfrak{H}'\) einer Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\) holoedrisch isomorph, wo \(\mathfrak{G}\) eine gewisse invariante Untergruppe von \(\mathfrak{H}\) ist, gebildet von den Elementen von \(\mathfrak{H}\), denen das Hauptelement \((E)\) von \(\mathfrak{H}'\) entspricht. Diese Substitution \((E)\) entspricht dem Hauptelemente \(E\) von \(\mathfrak{H}\). Da \(E^2 = E\) ist, so ist auch \((E)^2 = (E)\). Mithin ist \((E)\) die identische Substitution, da keine andere Substitution von nicht verschwindender Determinante dieser Bedingung genügt.

Ist \((P)\) irgend eine Matrix \(n^{\text{ten}}\) Grades von nicht verschwindender Determinante, so stellen auch die Matrizen \((P)^{-1}(A)(P),\penalty300  (P)^{-1}(B)(P),\penalty300  \cdots\) die Gruppe \(\mathfrak{H}\) dar. Die entsprechenden Substitutionen gehen aus den ursprünglichen hervor, indem jedes System von \(n\) Variabelen \(x_1,\penalty300  \cdots x_n; y_1,\penalty300  \cdots y_n; \cdots\) der Substitution \((P)\) unterworfen wird. Zwei solche \emph{Darstellungen} von \(\mathfrak{H}\) bezeichne ich als \emph{aequivalent}. Alle Darstellungen, die einer gegebenen aequivalent sind, bilden eine \emph{Classe} aequivalenter Darstellungen von \(\mathfrak{H}\).

Den \(h\) Elementen \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) von \(\mathfrak{H}\) ordne ich \(h\) unabhängige Variabele \(x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \cdots\) zu, und ich setze dann aus den Matrizen \((A),\penalty300  (B),\penalty300  (C),\penalty300  \cdots\) die Matrix
\[(A)x_A + (B)x_B + (C)x_C + \cdots = \sum (R)x_R\]
zusammen, deren Elemente lineare Functionen der unabhängigen Variabelen sind. Jede auf diese Art \emph{einer Darstellung von \(\mathfrak{H}\) entsprechende Matrix} nenne ich eine \emph{zur Gruppe \(\mathfrak{H}\) gehörige Matrix}.

Sei \(y_A,\penalty300  y_B,\penalty300  y_C,\penalty300  \cdots\) ein zweites System von \(h\) unabhängigen Variabelen, und sei (\emph{Pr.} \Go{de-F92-s1}{§ 1})\FA{q-F93-2-1}
\[z_T = \sum x_R y_S. \qquad (RS = T) \tag{1.}\]
Dann ist das Product der beiden Matrizen\FA{q-F93-2-2}
\[(\sum (R)x_R)(\sum (S)y_S) = \sum (RS)x_R y_S = \sum (T)z_T. \tag{2.}\]

Umgekehrt charakterisirt diese Eigenschaft die Matrix \(\sum (R)x_R\) als eine zur Gruppe \(\mathfrak{H}\) gehörige Matrix. Eine solche ist daher z. B. die Gruppenmatrix \((x_{PQ^{-1}})\). Ist nun die Determinante \(|\sum (R)x_R| = F(x)\), so \NFolio{F93}{999}ist \(F(x)F(y) = F(z)\). Nach \emph{Pr.} \Go{de-F92-s1}{§ 1} folgt daraus, dass \(F(x)\) in einer Potenz der Gruppendeterminante
\[\Theta(x) = |x_{PQ^{-1}}| = \Phi^f \Phi'^{f'} \Phi''^{f''} \cdots\]
aufgeht, also ein Product von Potenzen der Primfactoren \(\Phi,\penalty300  \Phi',\penalty300  \Phi'',\penalty300  \cdots\) von \(\Theta\) ist\FA{q-F93-2-3}
\[|\sum (R)x_R| = \Phi^s \Phi'^{s'} \Phi''^{s''} \cdots, \tag{3.}\]
deren Exponenten \(s,\penalty300  s',\penalty300  s'',\penalty300  \cdots\) auch zum Theil Null sein können.

Ist \(\Phi\) ein Primfactor \(f^{\text{ten}}\) Grades von \(\Theta\), so ist \(\Theta\) genau durch die \(f^{\text{te}}\) Potenz von \(\Phi\) theilbar. Nach \emph{Pr.} \Go{de-F92-s5}{§ 5} ist die Unterdeterminante \((h-1)^{\text{ten}}\) Grades von \(\Theta\), die dem Elemente \(x_{PQ^{-1}}\) complementär ist, gleich \(\frac{1}{h} \frac{\partial \Theta}{\partial x_{PQ^{-1}}}\). Mithin enthält der grösste gemeinsame Divisor aller Unterdeterminanten \((h-1)^{\text{ten}}\) Grades von \(\Theta\) den Primfactor \(\Phi\) genau in der \((f-1)^{\text{ten}}\) Potenz. Nach den bekannten Eigenschaften der Elementartheiler einer Determinante enthält daher der grösste gemeinsame Divisor aller Unterdeterminanten \((h-m)^{\text{ten}}\) Grades von \(\Theta\) den Factor \(\Phi\) genau in der \((f-m)^{\text{ten}}\) Potenz \((m < f)\), und die Unterdeterminanten \((h-f)^{\text{ten}}\) Grades von \(\Theta\) sind nicht alle durch \(\Phi\) theilbar. Die charakteristische Determinante \(\Theta(x-u\varepsilon)\) der Gruppenmatrix hat demnach, als Function von \(u\), lauter lineare Elementartheiler, und falls man für \(u\) eine Wurzel der Gleichung \(\Phi(x-u\varepsilon) = 0\) setzt, hat jene Determinante den Rang \(h-f\).

Setzt man in der Formel \Go{de-q-F93-2-1}{(1.)} \(y_R = \frac{1}{h\Phi^{f-1}} \frac{\partial \Theta}{\partial x_R}\)\Sic{f453}, so wird \(z_R = \frac{\Theta}{\Phi^{f-1}} \varepsilon_R\), also weil \(\sum (R)\varepsilon_R = (E)\) ist,\FA{q-F93-2-4}
\[(\sum (R)x_R)(\sum (S)y_S) = \frac{\Theta}{\Phi^{f-1}}(E). \tag{4.}\]
Nun sind die Elementartheiler der Determinante der letzteren Matrix, die gleich Potenzen von \(\Phi\) sind, alle gleich der ersten Potenz von \(\Phi\). Auf Grund von \Go{de-q-F93-2-4}{(4.)} sind aber diese Elementartheiler durch die entsprechenden von \(|\sum (R)x_R|\) theilbar (\emph{\Go{de-F41}{Über die Elementartheiler der Determinanten}}, Satz IX, Sitzungsberichte 1894). Mithin sind auch die Elementartheiler der Determinante \(|\sum x_R(R)|\), die Potenzen von \(\Phi\) sind, alle gleich der ersten Potenz von \(\Phi\), und ihre Anzahl ist gleich \(s\). Ersetzt man \(x_R\) durch \(x_R - u\varepsilon_R\), so erkennt man, dass die charakteristische Determinante jener Matrix \(|(\sum x_R(R)) - u(E)|\) lauter lineare Elementartheiler hat.

\Head{\SecMark{F93-s3}{§ 3}§ 3.}
Zerfällt eine zur Gruppe \(\mathfrak{H}\) gehörige Matrix in Theilmatrizen, so ist nach Formel \Go{de-q-F93-2-2}{(2.)} \Go{de-F93-s2}{§ 2} jede einzelne von ihnen auch eine zur Gruppe gehörige Matrix. Das Product der Determinanten der Theilmatrizen \NFolio{F93}{1000}ist gleich der Determinante der ganzen Matrix. Wie ich zeigen werde, kann man eine der Gruppenmatrix aequivalente Matrix finden, die in \(\sum f\) Theilmatrizen zerfällt. Ihre Determinanten sind den \(\sum f\) Primfactoren von \(\Theta\) gleich. Weiter lässt sich die Zerlegung der Gruppenmatrix unmöglich treiben. Ehe ich aber zur Darstellung dieser Transformation übergehe, will ich zunächst eine andere einfachere durchführen, bei der die Determinante jeder Theilmatrix gleich der \(f^{\text{ten}}\) Potenz eines Primfactors \(f^{\text{ten}}\) Grades \(\Phi\) ist. Mithin haben die einzelnen Theilmatrizen lauter verschiedene Determinanten, von denen je zwei theilerfremd sind. Um diese Zerlegung durchzuführen, reicht die Kenntniss der Charaktere aus.

Sei \(\Phi\) ein Primfactor \(f^{\text{ten}}\) Grades von \(\Theta\), und sei \(\chi\) der entsprechende Charakter. Dann hat die Matrix \(h^{\text{ten}}\) Grades \((\chi(PQ^{-1}))\) den Rang \(r = f^2\), und es giebt darin eine von Null verschiedene Hauptunterdeterminante \(r^{\text{ten}}\) Grades (\emph{Pr.} \Go{de-F92-s11}{§ 11}). Eine solche möge erhalten werden, indem man für \(P\) und \(Q\) die \(r\) Elemente \(A_1,\penalty300  A_2,\penalty300  \cdots A_r\) setzt. Sei \(\psi\) ein von \(\varphi\)\Sic{f454} verschiedener Charakter, \(s\) der Rang der Matrix \((\psi(PQ^{-1}))\), und es möge darin eine von Null verschiedene Hauptunterdeterminante \(s^{\text{ten}}\) Grades erhalten werden, indem man \(P\) und \(Q\) gleich \(B_1,\penalty300  B_2,\penalty300  \cdots B_s\) setzt. Diese \(s\) Elemente können auch ganz oder zum Theil mit \(A_1,\penalty300  A_2,\penalty300  \cdots A_r\) übereinstimmen. Trifft man eine solche Bestimmung für jeden der \(k\) Charaktere von \(\mathfrak{H}\), so ist die Summe der \(k\) Zahlen
\[r + s + \cdots = \sum r = \sum f^2 = h.\]
Nun sei \(M\) die Matrix \(h^{\text{ten}}\) Grades, deren \(h\) Zeilen aus der Zeile
\[\chi(PA_1^{-1}), \cdots \chi(PA_r^{-1}), \psi(PB_1^{-1}), \cdots \psi(PB_s^{-1}), \cdots\]
erhalten werden, indem man für \(P\) die \(h\) Elemente von \(\mathfrak{H}\) setzt. Ferner sei \(L'\) die Matrix, deren Zeilen in analoger Weise aus
\[\chi(A_1Q^{-1}), \cdots \chi(A_rQ^{-1}), \psi(B_1Q^{-1}), \cdots \psi(B_sQ^{-1}), \cdots\]
hervorgehen. Vertauscht man in \(L'\) Zeilen und Spalten, so erhält man die conjugirte Matrix \(L\). Ich bilde nun die componirte Matrix \(LM\). Sind \(\alpha\) und \(\beta\) zwei der Indices \(1,\penalty300  2,\penalty300  \cdots r\), so ist darin das \(\beta^{\text{te}}\) Element der \(\alpha^{\text{ten}}\) Zeile
\[\sum\limits_{R} \chi(A_\alpha R^{-1})\chi(RA_\beta^{-1}) = \frac{h}{f}\chi(A_\alpha A_\beta^{-1}).\]
Die aus diesen \(r^2\) Elementen gebildete Determinante \(r^{\text{ten}}\) Grades ist nach Voraussetzung von Null verschieden. Ist ferner \(\alpha\) einer der Indices \(1,\penalty300  2,\penalty300  \cdots r\) und \(\beta\) einer der Indices \(1,\penalty300  2,\penalty300  \cdots s\), so ist das \((r+\beta)^{\text{te}}\) Element der \(\alpha^{\text{ten}}\) Zeile
\[\sum\limits_{R} \chi(A_\alpha R^{-1})\psi(RB_\beta^{-1}) = 0.\]
Folglich zerfällt die Matrix \(LM\) in \(k\) Theilmatrizen, und ihre Determinante ist\NFolio{F93}{1001}
\[\Pi\left|\frac{h}{f}\chi(A_\alpha A_\beta^{-1})\right|,\]
also von Null verschieden. Mithin sind die Determinanten \(|L|\) und \(|M|\) beide von Null verschieden.

Nun sei \(X\) die Gruppenmatrix \((x_{PQ^{-1}})\) und \(Y = LXM\). Sind \(\alpha\) und \(\beta\) zwei der Zahlen \(1,\penalty300  2,\penalty300  \cdots r\), so ist darin das \(\beta^{\text{te}}\) Element der \(\alpha^{\text{ten}}\) Zeile
\[\sum\limits_{R, S} \chi(A_\alpha R^{-1}) x_{RS^{-1}} \chi(SA_\beta^{-1}).\]
Weil aber \(\chi(PQ) = \chi(QP)\) ist, so sind die beiden Matrizen \((x_{PQ^{-1}})\) und \((\chi(PQ^{-1}))\) mit einander vertauschbar (\emph{Pr.} \Go{de-F92-s6}{§ 6}), und jene Summe ist gleich
\[\sum\limits_{R, S} \chi(A_\alpha R^{-1})\chi(RS^{-1}) x_{SA_\beta^{-1}} = \frac{h}{f} \sum\limits_{S} \chi(A_\alpha S^{-1}) x_{SA_\beta^{-1}}.\]
Ist \(\alpha\) eine der Zahlen \(1,\penalty300  2,\penalty300  \cdots r\), und \(\beta\) eine der Zahlen \(1,\penalty300  2,\penalty300  \cdots s\), so ist das \((r+\beta)^{\text{te}}\) Element der \(\alpha^{\text{ten}}\) Zeile
\[\sum\limits_{R, S} \chi(A_\alpha R^{-1}) x_{RS^{-1}} \psi(SB_\beta^{-1}) = \sum\limits_{R, S} \chi(A_\alpha R^{-1})\psi(RS^{-1}) x_{SB_\beta^{-1}} = 0.\]
Folglich zerfällt \(Y\) in \(k\) Theilmatrizen, deren erste von den \(r^2\) Elementen
\[\frac{h}{f} \sum\limits_{R} \chi(A_\alpha R^{-1}) x_{RA_\beta^{-1}} = \sum\limits_{R} \frac{h}{f} \chi(A_\alpha A_\beta^{-1} R^{-1}) x_R\]
gebildet wird.

In dieser Summe ist \(x_E\) mit der Matrix
\[N_1 = \left(\frac{h}{f} \chi(A_\alpha A_\beta^{-1})\right) \qquad (\alpha, \beta = 1, 2, \cdots r)\]
multiplicirt, deren Determinante von Null verschieden ist. Ebenso sei
\[N_2 = \left(\frac{h}{f'} \psi(B_\alpha B_\beta^{-1})\right) \qquad (\alpha, \beta = 1, 2, \cdots s)\]
u. s. w. Aus diesen Matrizen der Grade \(r,\penalty300  s,\penalty300  \cdots\) bilde man die Matrix
\[\left(\begin{array}{cccc} N_1 & 0 & 0 & \cdots \\ 0 & N_2 & 0 & \cdots \\ 0 & 0 & N_3 & \cdots \\ \dots & \dots & \dots & \cdots \end{array}\right) = N\]
des Grades \(h\); dann zerfällt auch \(YN^{-1} = Z\) in \(k\) Theilmatrizen, deren erste ist\FA{q-F93-3-1}
\[\left(\sum\limits_{R} \frac{h}{f} \chi(A_\alpha A_\beta^{-1} R^{-1}) x_R\right) \left(\frac{h}{f} \chi(A_\alpha A_\beta^{-1})\right)^{-1}. \qquad (\alpha, \beta = 1, 2, \cdots f^2) \tag{1.}\]
Darin ist \(x_E\) mit der Hauptmatrix multiplicirt. Vergleicht man also in der Gleichung \(LXMN^{-1} = Z\) die mit \(x_E\) multiplicirten Matrizen, so erhält man \(LMN^{-1} = E\), und mithin ist
\[LXL^{-1} = Z \tag{2.}\] \NFolio{F93}{1002}eine mit \(X\) aequivalente Matrix. Daher gehört \(Z\) und jede Theilmatrix von \(Z\), wie \Go{de-q-F93-3-1}{(1.)}, zur Gruppe \(\mathfrak{H}\). Nach \emph{Pr.} \Go{de-F92-s11}{§ 11} ist die Determinante von \Go{de-q-F93-3-1}{(1.)} gleich \(\Psi^f\), wo \(\Psi\) der zu \(\Phi\) conjugirte Primfactor von \(\Theta\) ist.

Ist \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{H}\), gehört der Charakter \(\chi\) zur Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\), und ist die Matrix \Go{de-q-F93-3-1}{(1.)} gleich \(\sum (R)x_R\), so ist \((R) = (S)\), wenn \(R \sim S \pmod{\mathfrak{G}}\) ist. Daher stellen die Matrizen \((A),\penalty300  (B),\penalty300  (C),\penalty300  \cdots\) die Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\) dar.

Die obige Umformung lässt sich in derselben Weise ohne Anwendung neuer Hülfsmittel für eine beliebige zur Gruppe gehörige Matrix durchführen. Auch eine solche kann, wenn ihre Determinante \Go{de-q-F93-2-3}{(3.)} \Go{de-F93-s2}{§ 2} durch verschiedene Primfactoren der Gruppendeterminante theilbar ist, allein mit Benutzung der Charaktere in eine aequivalente zerfallende Matrix transformirt werden, deren einzelne Theile die Determinanten \(\Phi^s,\penalty300  \Phi'^{s'},\penalty300  \cdots\) haben.

\Head{\SecMark{F93-s4}{§ 4}§ 4.}
Ich wende mich nun zu der im Anfang des vorigen Paragraphen besprochenen vollständigen Zerlegung der Gruppenmatrix. Ihre charakteristische Determinante \(\Theta(x-u\varepsilon)\) hat nur einfache Elementartheiler und hat daher für eine Wurzel \(u\) der Gleichung \(\Phi(x-u\varepsilon) = 0\) den Rang \(h-f\). Ich setze nun für die Variabelen \(x_R\) solche Constanten \(k_R\), dass die Gleichung \(\Phi(k-u\varepsilon) = 0\) eine einfache Wurzel \(\varrho\) hat, für die keine der Functionen \(\Phi'(k-u\varepsilon),\penalty300  \Phi''(k-u\varepsilon),\penalty300  \cdots\) verschwindet. Dann hat auch die Matrix \((k_{PQ^{-1}} - \varrho\varepsilon_{PQ^{-1}})\) den Rang \(h-f\). Folglich haben die \(h\) linearen Gleichungen\FA{q-F93-4-1}
\[\sum\limits_{Q} k_{PQ^{-1}} a_Q = \varrho a_P \tag{1.}\]
\(f\) unabhängige Lösungen \(a'_Q,\penalty300  a''_Q,\penalty300  \cdots a^{(f)}_Q\). Aus ihnen lässt sich jede andere Lösung zusammensetzen, indem man sie mit gewissen Factoren multiplicirt und dann addirt. Ersetzt man \(P\) und \(Q\) durch \(PR^{-1}\) und \(QR^{-1}\), so wird
\[\sum\limits_{Q} k_{PQ^{-1}} a_{QR^{-1}} = \varrho a_{PR^{-1}},\]
und folglich ist, wenn \(x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \cdots\) unabhängige Variabele sind,
\[\sum\limits_{Q, R} k_{PQ^{-1}} a_{QR^{-1}} x_R = \varrho \sum\limits_{R} a_{PR^{-1}} x_R.\]
Mithin ist auch \(a_Q = \sum\limits_{R} a^{(\varkappa)}_{QR^{-1}} x_R\) eine Lösung der Gleichungen \Go{de-q-F93-4-1}{(1.)} Demnach giebt es solche Factoren \(x_{\varkappa 1}, \cdots x_{\varkappa f}\), dass
\[\sum\limits_{R} a^{(\varkappa)}_{QR^{-1}} x_R = \sum\limits_{\lambda} x_{\varkappa\lambda} a^{(\lambda)}_Q. \qquad (\varkappa, \lambda = 1, 2, \cdots f) \tag{2.}\]

Die Factoren \(x_{\varkappa\lambda}\) sind durch diese Bedingungen vollständig bestimmt und sind folglich lineare Functionen der Variabelen \(x_R\). Die \NFolio{F93}{1003}so erhaltenen \(f\) neuen Lösungen der Gleichungen \Go{de-q-F93-4-1}{(1.)} sind linear unabhängig oder nicht, je nachdem die Determinante \(f^{\text{ten}}\) Grades \(|x_{\varkappa\lambda}|\) von Null verschieden ist oder nicht. Da \(x_{\varkappa\lambda} = e_{\varkappa\lambda}\) ist für \(x_R = \varepsilon_R\), so kann jene Determinante nicht identisch verschwinden.

Geht \(x_{\varkappa\lambda}\) in \(y_{\varkappa\lambda}\) oder in \(z_{\varkappa\lambda}\) über, wenn man die Variabelen \(x_R\) durch andere Variabele \(y_R\) oder \(z_R\) ersetzt, so ist auch
\[\sum\limits_{R} a^{(\varkappa)}_{QR^{-1}} y_R = \sum\limits_{\lambda} y_{\varkappa\lambda} a^{(\lambda)}_Q, \qquad \sum\limits_{R} a^{(\varkappa)}_{QR^{-1}} z_R = \sum\limits_{\lambda} z_{\varkappa\lambda} a^{(\lambda)}_Q\]
und mithin
\[\sum\limits_{Q, R} a^{(\varkappa)}_{PQ^{-1}} x_{QR^{-1}} y_R = \sum\limits_{\lambda} x_{\varkappa\lambda} \sum\limits_{R} a^{(\lambda)}_{PR^{-1}} y_R = \sum\limits_{\lambda, \mu} x_{\varkappa\lambda} y_{\lambda\mu} a^{(\mu)}_Q,\text{\Sic{f455}}\]
also unter der Voraussetzung \Go{de-q-F93-2-1}{(1.)}, \Go{de-F93-s2}{§ 2}
\[\sum\limits_{\mu} z_{\varkappa\mu} a^{(\mu)}_Q = \sum\limits_{Q} a^{(\varkappa)}_{PQ^{-1}} z_Q = \sum\limits_{\lambda, \mu} x_{\varkappa\lambda} y_{\lambda\mu} a^{(\mu)}_Q\text{\Sic{f456}\Sic{f457}}\]
und mithin
\[z_{\varkappa\mu} = \sum\limits_{\lambda} x_{\varkappa\lambda} y_{\lambda\mu}.\]

Daher ist \((x_{\varkappa\lambda})\) eine zu \(\mathfrak{H}\) gehörige Matrix \(f^{\text{ten}}\) Grades, und mithin ist ihre Determinante
\[|x_{\varkappa\lambda}| = \Phi^s \Phi'^{s'} \cdots.\]

Ist \(\chi\) der Charakter, welcher der Primfunction \(\Phi\) entspricht, und setzt man \(\frac{h}{f}\chi(R^{-1}) = c_R\)\Sic{f458}, so ist nach \emph{Pr.} \Go{de-F92-s8}{§ 8}
\[\Phi(c) = 1, \; \Phi'(c) = 0, \cdots, \qquad \Phi(c-u\varepsilon) = (1-u)^f, \; \Phi'(c-u\varepsilon) = (-u)^{f'}, \cdots,\]
wo \(\Phi'\) irgend eine von \(\Phi\) verschiedene Primfunction des Grades \(f'\) ist. Sind \(\varrho,\penalty300  \varrho',\penalty300  \varrho'',\penalty300  \cdots\) die \(f\) Wurzeln der Gleichung \(\Phi(k-u\varepsilon) = 0\), so sind nach \emph{Pr.} \Go{de-F92-s6}{§ 6} \(\varrho-\lambda,\penalty300  \varrho'-\lambda,\penalty300  \varrho''-\lambda,\penalty300  \cdots\) die der Gleichung \(\Phi(k-\lambda c-u\varepsilon) = 0\). Ist also \(\lambda\) eine von \(0,\penalty300  \varrho'-\varrho,\penalty300  \varrho''-\varrho,\penalty300  \cdots\) verschiedene Constante, so ist \(\Phi(k-\lambda c-\varrho\varepsilon)\) von Null verschieden. Ferner ist \(\Phi'(k-\lambda c-\varrho\varepsilon) = \Phi'(k-\varrho\varepsilon)\) von Null verschieden, und daher kann die Determinante \(\Theta(k-\lambda c-\varrho\varepsilon)\) nicht verschwinden.

Für \(x_R = c_R\) verschwindet die Determinante \(|x_{\varkappa\lambda}|\) nicht. Denn sonst wären die \(f\) Lösungen
\[\sum\limits_{Q} a^{(\varkappa)}_{PQ^{-1}} c_Q \qquad (\varkappa = 1, 2, \cdots f)\]
nicht linear unabhängig. Man könnte also aus ihnen eine Lösung \(\sum\limits_{Q} a_{PQ^{-1}} c_Q = 0\) zusammensetzen, worin die Grössen \(a_R\) den Gleichungen \Go{de-q-F93-4-1}{(1.)} genügen und nicht alle Null sind. Da \(c_{PQ} = c_{QP}\) ist, so sind die Matrizen \(a_{PQ^{-1}}\) und \(c_{PQ^{-1}}\) vertauschbar, und mithin ist auch \(\sum\limits_{Q} c_{PQ^{-1}} a_Q = 0\). Daher wäre auch
\[\sum\limits_{Q} (k_{PQ^{-1}} - \lambda c_{PQ^{-1}} - \varrho\varepsilon_{PQ^{-1}}) a_Q = 0.\]
Da aber die Determinante dieser \(h\) Gleichungen von Null verschieden ist, so können ihnen nur die Werthe \(a_Q = 0\) genügen.

\NFolio{F93}{1004}Das Product \(\Phi(c)^s \Phi'(c)^{s'} \Phi''(c)^{s''} \cdots\) kann aber nur dann von Null verschieden sein, wenn \(s' = s'' = \cdots = 0\) ist. Da \(|x_{\varkappa\lambda}|\) vom Grade \(f\) ist, so ist folglich\FA{q-F93-4-3}
\[|x_{\varkappa\lambda}| = \Phi(x), \qquad |x_{\varkappa\lambda} - ue_{\varkappa\lambda}| = \Phi(x-u\varepsilon). \tag{3.}\]
Nun habe ich \emph{Pr.} \Go{de-F92-s11}{§ 11} gezeigt, dass sich \(\Phi(x)\) durch \(f^2\), aber nicht durch weniger lineare Verbindungen der Variabelen \(x_R\) darstellen lässt. Mithin sind die \(f^2\) linearen Functionen \(x_{\varkappa\lambda}\) der \(h\) Variabelen \(x_R\) von einander unabhängig.

Diesen merkwürdigen Satz, dass es eine zur Gruppe \(\mathfrak{H}\) gehörige Matrix giebt, deren \(f^2\) Elemente unabhängige Variabele sind, hat auch \textsc{Molien} gefunden in seiner ausgezeichneten Arbeit \emph{Über Systeme höherer complexer Zahlen} (Math. Ann. Bd. 41, S. 124), auf die mich \textsc{Study} vor kurzem aufmerksam gemacht hat. In einer weiteren Arbeit \emph{Eine Bemerkung zur Theorie der homogenen Substitutionsgruppen}, Sitzungsberichte der Naturforscher-Gesellschaft zu Dorpat 1897, Jahrg. 18, S. 259 hat \textsc{Molien} die dort gefundenen allgemeinen Resultate speciell auf die Gruppendeterminante angewendet.

Ist \(X = (x_{\varkappa\lambda}) = \sum (R)x_R\), so ergiebt sich durch Vergleichung der Coefficienten von \(u^{f-1}\) in \Go{de-q-F93-4-3}{(3.)}
\[\sum\limits_{R} \chi(R)x_R = \sum\limits_{\lambda} x_{\lambda\lambda}. \tag{4.}\]
Ist also \((R) = (r_{\varkappa\lambda})\), so ist\FA{q-F93-4-5}
\[\chi(R) = \sum\limits_{\lambda} r_{\lambda\lambda}. \tag{5.}\]
Ist nun die von den Matrizen \((A),\penalty300  (B),\penalty300  (C) \cdots\) gebildete Gruppe der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\) isomorph, so ist \((R) = (S)\), wenn \(R \sim S \pmod{\mathfrak{G}}\) ist. Daher ist auch \(\chi(R) = \chi(S)\). Der Charakter \(\chi\) gehört also ebenfalls zur Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\).

Sei \(L = (l_{\varkappa\lambda})\) irgend eine constante Matrix \(f^{\text{ten}}\) Grades von nicht verschwindender Determinante. Wählt man dann für die \(f\) Lösungen \(a'_Q,\penalty300  a''_Q,\penalty300  \cdots\) der Gleichungen \Go{de-q-F93-4-1}{(1.)} irgend \(f\) andere unabhängige Lösungen, so erhält man statt \(X\) immer eine mit \(X\) ähnliche Matrix \(L^{-1}XL\) und bei passender Wahl der \(f\) Lösungen jede solche Matrix.

Man kann aber auch für \(\varrho\) eine andere Wurzel der Gleichung \(\Phi(k-u\varepsilon) = 0\) wählen, und ferner ist für \(k_R\) jedes System von \(h\) Zahlen zulässig, das gewisse Ungleichheiten befriedigt. Dann treten an die Stelle der Grössen \(a'_Q,\penalty300  a''_Q,\penalty300  \cdots\) andere, und statt der Matrix \(X\) erhält man eine Matrix \(U = (u_{\varkappa\lambda})\), deren Elemente \(u_{\varkappa\lambda}\) lineare Functionen der Variabelen \(x_R\) sind. Bei jeder Wahl der willkürlichen Grössen ist aber \(U\) eine zu \(\mathfrak{H}\) gehörige Matrix \(f^{\text{ten}}\) Grades, deren charakteristische Determinante \NFolio{F93}{1005}\(\Phi(x-u\varepsilon)\) ist. Da \(\Phi(x)\) die \(h\) Grössen \(x_R\) nur in den \(f^2\) unabhängigen linearen Verbindungen \(x_{\varkappa\lambda}\) enthält, so müssen die \(f^2\) Grössen \(u_{\varkappa\lambda}\) lineare Verbindungen der Variabelen \(x_{\varkappa\lambda}\) sein. Nach einem Satze, den ich in \Go{de-F93-s7}{§ 7} entwickeln werde, kann man daher eine constante Matrix \(L\) so bestimmen, dass entweder \(U = L^{-1}XL\) oder \(U = L^{-1}X'L\) ist, wo \(X'\) die zu \(X\) conjugirte Matrix ist, und zwar ist, wenn \(f > 1\) ist, nur der eine dieser beiden Fälle möglich.

Für die hier betrachteten Matrizen kann nun aber, wenn \(f > 1\) ist, nicht \(U = L^{-1}X'L\) sein. Denn ersetzt man die Variabelen \(x_R\) durch \(y_R\) oder \(z_R\), so möge \(X\) in \(Y\) oder \(Z\), und \(U\) in \(V\) oder \(W\) übergehen. Dann ist \(XY = Z\) und \(UV = W\). Ist nun \(U = L^{-1}X'L\), \(V = L^{-1}Y'L\), \(W = L^{-1}Z'L\), so ist auch \(X'Y' = Z'\), und folglich, weil \(X'Y' = (YX)'\) ist, \(Z = YX = XZ\)\Sic{f459}. Ist also \(X = \sum (R)x_R\), so sind je zwei der Matrizen \((A),\penalty300  (B),\penalty300  (C) \cdots\) mit einander vertauschbar. Die von ihnen gebildete Gruppe und die ihr holoedrisch isomorphe Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\) ist folglich eine commutative, und der zu ihr gehörige Charakter \(\chi\) hat den Grad \(f = 1\) (\emph{Pr.} \Go{de-F92-s2}{§ 2}.) Demnach ist \(U = L^{-1}XL\), und man kann bei jeder Verfügung über die willkürlichen Grössen die \(f\) Lösungen \(a'_Q,\penalty300  a''_Q,\penalty300  \cdots\) so wählen, dass \(U = X\) wird.

Gehört der Charakter \(\chi\) zur Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\), so giebt es eine Primfunction \(f^{\text{ten}}\) Grades \(\Psi(y)\) der Determinante dieser Gruppe, die durch die Substitution \Go{de-q-F93-1-5}{(5.)} \Go{de-F93-s1}{§ 1} in \(\Phi(x)\) übergeht. Diese kann als die Determinante einer Matrix \(f^{\text{ten}}\) Grades \((y_{\varkappa\lambda})\) dargestellt werden, deren Elemente lineare Functionen der Variabelen \(y_{R\mathfrak{G}}\) sind, und die zur Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\) gehört. Macht man darin die Substitution \Go{de-q-F93-1-5}{(5.)} \Go{de-F93-s1}{§ 1}, so geht sie in eine Matrix \(X = (x_{\varkappa\lambda})\) über, die zur Gruppe \(\mathfrak{H}\) gehört, und deren Determinante gleich \(\Phi(x)\) ist. Da jede andere Matrix, welche dieselben Eigenschaften besitzt, gleich \(L^{-1}XL\) ist, so ist damit die Umkehrung des oben erhaltenen Satzes bewiesen, nämlich dass, wenn \(\chi\) zur Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\) gehört, auch immer \((R) = (S)\) ist, falls \(R \sim S \pmod{\mathfrak{G}}\) ist.

\Head{\SecMark{F93-s5}{§ 5}§ 5.}
Jetzt mögen die Grössen \(k_R\) so gewählt werden, dass die Gleichung
\[\Phi(k-u\varepsilon) \; \Phi'(k-u\varepsilon) \; \Phi''(k-u\varepsilon) \cdots = 0\]
keine mehrfachen Wurzeln hat. Dann hat die Determinante der Schaar bilinearer Formen\FA{q-F93-5-1}
\[\sum\limits_{P, Q} (k_{PQ^{-1}} - u\varepsilon_{PQ^{-1}}) u_P v_Q \tag{1.}\] \NFolio{F93}{1006}lauter lineare Elementartheiler. Die Form \(\sum k_{PQ^{-1}} u_P v_Q\) kann daher nach einem Satze von \textsc{Weierstrass} durch eine lineare Substitution von nicht verschwindender Determinante\FA{q-F93-5-2}
\[u'_\nu = \sum\limits_{R} a^{(\nu)}_R u_R, \qquad v_R = \sum a^{(\nu)}_R v'_\nu \qquad (\nu = 1, 2, \cdots h), \tag{2.}\]
die \(\sum u_R v_R\) in \(\sum u'_\nu v'_\nu\) überführt, in\FA{q-F93-5-3}
\[\varrho u'_1 v'_1 + \varrho u'_2 v'_2 + \cdots + \varrho u'_f v'_f + \varrho' u'_{f+1} v'_{f+1} + \cdots + \varrho' u_{f+f'} v_{f+f'} + \cdots\text{\Sic{f460}} \tag{3.}\]
transformirt werden, falls \(\varrho\) eine \(f\)-fache, \(\varrho'\) eine \(f'\)-fache, \(\cdots\) Wurzel der charakteristischen Gleichung \(\Theta(k-u\varepsilon) = 0\) ist. Dann ist
\[\sum\limits_{P, Q} k_{PQ^{-1}} u_P a^{(\nu)}_Q v'_\nu = \varrho(\sum\limits_{P} a^{(1)}_P u_P) v'_1 + \varrho(\sum\limits_{P} a^{(2)}_P u_P) v'_2 + \cdots,\]
und mithin
\[\sum\limits_{Q} k_{PQ^{-1}} a^{(\varkappa)}_Q = \varrho a^{(\varkappa)}_P \qquad (\varkappa = 1, 2, \cdots f).\]

Da die Determinante \(h^{\text{ten}}\) Grades \(|a^{(\nu)}_R|\) von Null verschieden ist, so verschwinden in dem System der \(fh\) Grössen \(a^{(\varkappa)}_Q\) nicht alle Determinanten \(f^{\text{ten}}\) Grades, und mithin bilden sie \(f\) unabhängige Lösungen der Gleichungen \Go{de-q-F93-4-1}{(1.)} \Go{de-F93-s4}{§ 4}. Ersetzt man sie durch irgend \(f\) andere unabhängige Lösungen, so behält die Substitution \Go{de-q-F93-5-2}{(2.)} die doppelte Eigenschaft, dass ihre Determinante von Null verschieden ist, und dass sie die Formenschaar \Go{de-q-F93-5-1}{(1.)} in die Normalform \Go{de-q-F93-5-3}{(3.)} transformirt. Daher kann man die \(h^2\) Grössen \(a^{(\nu)}_R\) durch die linearen Gleichungen \Go{de-q-F93-4-1}{(1.)} \Go{de-F93-s4}{§ 4} definiren und durch die analogen Gleichungen, die den Wurzeln \(\varrho',\penalty300  \varrho'',\penalty300  \ldots\) entsprechen, und der wesentliche Inhalt des oben benutzten Satzes von \textsc{Weierstrass} besteht darin, dass dann die Determinante \(h^{\text{ten}}\) Grades \(|a^{(\nu)}_R|\) von Null verschieden ist. Nun sei, wie oben
\[\sum\limits_{Q} a^{(\varkappa)}_{PQ^{-1}} x_Q = \sum\limits_{\lambda} x_{\varkappa\lambda} a^{(\lambda)}_P\]
oder
\[\sum\limits_{P} a^{(\varkappa)}_{P^{-1}} x_{PQ^{-1}} = \sum\limits_{\lambda} x_{\varkappa\lambda} a^{(\lambda)}_{Q^{-1}}. \qquad (\varkappa, \lambda = 1, 2, \ldots f)\]
In derselben Weise sei, entsprechend der \(f'\)fachen Wurzel \(\varrho'\),
\[\sum\limits_{P} a^{(\varkappa)}_{P^{-1}} x_{PQ^{-1}} = \sum\limits_{\lambda} x_{\varkappa\lambda} a^{(\lambda)}_{Q^{-1}}. \qquad (\varkappa, \lambda = f+1, f+2, \ldots f+f')\]
In dem speciellen Falle, wo \(\varrho'\) eine Wurzel derselben Gleichung \(\Phi(x-u\varepsilon) = 0\)\Sic{f461} wie \(\varrho\) (also \(f' = f\)) ist, kann man durch geeignete Wahl der Lösung der zu \Go{de-q-F93-4-1}{(1.)} \Go{de-F93-s4}{§ 4} analogen Gleichungen erreichen, dass \(x_{f+\varkappa, f+\lambda} = x_{\varkappa\lambda}\) ist.

Dann geht die bilineare Form
\[\sum\limits_{P, Q} x_{PQ^{-1}} u_P v_Q \tag{4.}\]
durch die Substitution
\[u_R = \sum\limits_{\nu} a^{(\nu)}_{R^{-1}} u'_\nu, \qquad v'_\nu = \sum\limits_{R} a^{(\nu)}_{R^{-1}} v_R \tag{5.}\] \NFolio{F93}{1007}in
\[\sum\limits_{\varkappa, \lambda}{}_{1}^{f} x_{\varkappa\lambda} u'_\varkappa v'_\lambda + \sum\limits_{\varkappa, \lambda}{}_{f+1}^{f+f'} x_{\varkappa\lambda} u'_\varkappa v'_\lambda + \cdots \tag{6.}\]
über, die in \(f\) Formen von \(f^2\) Variabelen, \(f'\) Formen von \(f'^2\) Variabelen, u. s. w. zerfällt. Durch dieselbe Substitution geht \(\sum u_R v_R\) in \(\sum u'_\nu v'_\nu\) über. Ist also \(X\) die Gruppenmatrix \((x_{PQ^{-1}})\), so giebt es eine constante Matrix \(h^{\text{ten}}\) Grades \(L\) von nicht verschwindender Determinante der Art, dass die aequivalente Matrix \(L^{-1}XL\) zerfällt in \(f\) einander gleiche Theilmatrizen des Grades \(f\), deren charakteristische Determinanten gleich \(\Phi(x-u\varepsilon)\) sind, in \(f'\) einander gleiche Theilmatrizen des Grades \(f'\), deren charakteristische Determinanten gleich \(\Phi'(x-u\varepsilon)\) sind, u. s. w., und die \(f^2 + f'^2 + \cdots = h\) Elemente dieser Theilmatrizen sind \(h\) von einander unabhängige Variabele, weil sich \(\Theta(x)\) nicht durch weniger als \(h\) lineare Verbindungen der \(h\) Variabelen \(x_R\) ausdrücken lässt.

Eine Darstellung einer Gruppe durch lineare Substitutionen, für welche die entsprechende Determinante \Go{de-q-F93-2-3}{(3.)} \Go{de-F93-s2}{§ 2} unzerlegbar ist, nenne ich eine \emph{primitive Darstellung}. Dann ist die Anzahl der Classen primitiver Darstellungen für die Gruppe \(\mathfrak{H}\) und für die mit ihr isomorphen Gruppen gleich der Anzahl \(k\) der Classen conjugirter Elemente, worin die Elemente von \(\mathfrak{H}\) zerfallen. Ist \(f\) die Anzahl der Variabelen, die eine der Substitutionen transformirt, so werden die \(k\) Zahlen \(g = f^2\) durch Auflösung einer Gleichung \(k^{\text{ten}}\) Grades gefunden, die ich in meiner Arbeit \emph{\Go{de-F91}{Über Gruppencharaktere}} (Sitzungsberichte 1896, \Go{de-F91-s4}{§ 4}, \Go{de-q-F91-4-12}{(12.)}) entwickelt habe.

Zur Erläuterung dieser Transformation der Gruppenmatrix wähle ich das Beispiel, das \textsc{Dedekind} im Jahre 1886 gefunden und mir im April 1896 mitgetheilt hat. Seien
\[1. \; abc \qquad 2. \; bca \qquad 3. \; cab \qquad 4. \; acb \qquad 5. \; cba \qquad 6. \; bac\]
die 6 Permutationen von 3 Symbolen. Die Substitutionen, die \(abc\) in diese 6 Permutationen überführen, mögen statt mit \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) mit den Ziffern \(1,\penalty300  2,\penalty300  \cdots 6\) bezeichnet werden. Sei \(\varrho\) eine dritte Wurzel der Einheit und
\[\begin{aligned} u &= x_1 + x_2 + x_3, & \qquad v &= x_4 + x_5 + x_6, \\ u_1 &= x_1 + \varrho x_2 + \varrho^2 x_3, & v_1 &= x_4 + \varrho x_5 + \varrho^2 x_6, \\ u_2 &= x_1 + \varrho^2 x_2 + \varrho x_3, & v_2 &= x_4 + \varrho^2 x_5 + \varrho x_6. \end{aligned}\]

Ferner seien \(X\), \(L\) und \(U\) die drei Matrizen
\[\begin{array}{cccccc} x_1 & x_3 & x_2 & x_4 & x_5 & x_6 \\ x_2 & x_1 & x_3 & x_5 & x_6 & x_4 \\ x_3 & x_2 & x_1 & x_6 & x_4 & x_5 \\ x_4 & x_5 & x_6 & x_1 & x_3 & x_2 \\ x_5 & x_6 & x_4 & x_2 & x_1 & x_3 \\ x_6 & x_4 & x_5 & x_3 & x_2 & x_1 \end{array} \qquad \begin{array}{cccccc} 1 & -1 & 1 & 0 & 0 & 1 \\ 1 & -1 & \varrho^2 & 0 & 0 & \varrho \\ 1 & -1 & \varrho & 0 & 0 & \varrho^2 \\ 1 & 1 & 0 & 1 & 1 & 0 \\ 1 & 1 & 0 & \varrho & \varrho^2 & 0 \\ 1 & 1 & 0 & \varrho^2 & \varrho & 0 \end{array}\]\NFolio{F93}{1008}
\[\begin{array}{cccccc} u+v & 0 & 0 & 0 & 0 & 0 \\ 0 & u-v & 0 & 0 & 0 & 0 \\ 0 & 0 & u_1 & v_1 & 0 & 0 \\ 0 & 0 & v_2 & u_2 & 0 & 0 \\ 0 & 0 & 0 & 0 & u_1 & v_1 \\ 0 & 0 & 0 & 0 & v_2 & u_2 \end{array}.\]
Dann ist \(X\) die Gruppenmatrix, und es ist
\[XL = LU, \qquad L^{-1}XL = U,\]
und indem man \(L'L\) bildet, erkennt man, dass die Determinante von \(L\) nicht verschwindet.

\Head{\SecMark{F93-s6}{§ 6}§ 6.}
Die Formel \Go{de-q-F93-4-5}{(5.)} \Go{de-F93-s4}{§ 4} führt zu einer tieferen Einsicht in die Bedeutung der Gleichungen, die ich zur Berechnung der Charaktere einer Gruppe \(\mathfrak{H}\) entwickelt habe. Ist die Determinante der zur Gruppe gehörigen Matrix
\[X = (x_{\varkappa\lambda}) = \sum\limits_{R} (R)x_R \qquad (\varkappa, \lambda = 1, 2, \cdots f)\]
ein Primfactor \(f^{\text{ten}}\) Grades \(\Phi\) der Gruppendeterminante, so sind die \(f^2\) Grössen \(x_{\varkappa\lambda}\) unabhängige Variabele. Daher kann man den \(h\) Variabelen \(x_R\) solche Werthe geben, dass \(X\) einer beliebigen Matrix \(f^{\text{ten}}\) Grades gleich wird.

Die beiden ähnlichen Matrizen \((A)\) und \((R)^{-1}(A)(R) = (B)\) haben dieselbe charakteristische Function \(|(A)-u(E)| = |(B)-u(E)|\). Vergleicht man auf beiden Seiten dieser Gleichung die Coefficienten von \(u^{f-1}\), so erhält man nach \Go{de-q-F93-4-5}{(5.)}, \Go{de-F93-s4}{§ 4} \(\chi(A) = \chi(B)\). Demnach ist \(\chi(R^{-1}AR) = \chi(A)\) oder, was dasselbe ist, \(\chi(QP) = \chi(PQ)\).

Theilt man die Elemente von \(\mathfrak{H}\) in die \(k\) Classen conjugirter Elemente, so möge die \(\alpha^{\text{te}}\) Classe aus \(h_\alpha\) Elementen bestehen \((\alpha = 0,\penalty300  1,\penalty300  \cdots k-1)\). Durchläuft \(R\) alle \(h\) Elemente von \(\mathfrak{H}\), und ist \(A\) ein bestimmtes Element der \(\alpha^{\text{ten}}\) Classe, so stellt \(R^{-1}AR\) jedes Element der Classe und jedes \(\frac{h}{h_\alpha}\) Mal dar. Daher ist
\[\sum\limits_{R} (R^{-1}AR) = \frac{h}{h_\alpha} \sideset{}{'}\sum\limits_{(\alpha)} (R),\]
wo die Summe rechts über die \(h_\alpha\) Elemente der \(\alpha^{\text{ten}}\) Classe zu erstrecken ist. Nun ist aber
\[(S)\sum\limits_{R} (R^{-1}AR) = \sum\limits_{R} (SR^{-1}AR) = \sum\limits_{R} (R^{-1}ARS) = (\sum\limits_{R} (R^{-1}AR))(S).\]
Die dritte Summe erhält man aus der zweiten, indem man \(R\) durch \(RS\) ersetzt. Mithin ist die Matrix \(\sideset{}{'}\sum\limits_{(\alpha)} (R)\) mit \((S)\) vertauschbar, also auch mit \(\sum (S)x_S\), demnach mit jeder Matrix \(f^{\text{ten}}\) Grades. Diese Eigenschaft \NFolio{F93}{1009}hat aber nur die Hauptmatrix, mit einem scalaren Factor multiplicirt. Folglich ist
\[f \sideset{}{'}\sum\limits_{(\alpha)} (R) = (E)h_\alpha \chi_\alpha, \qquad f \sum\limits_{R} (R^{-1}AR) = (E)h\chi_\alpha. \tag{1.}\]
Um den noch unbekannten Factor \(\chi_\alpha\) zu bestimmen, bilde man auf beiden Seiten die Summe der Diagonalelemente. Diese ist für jede der \(h_\alpha\) mit \((A)\) ähnlichen Matrizen \((R)\) gleich \(\chi(R) = \chi(A)\), und für \((E)\) gleich \(f\). Mithin ist
\[\chi_\alpha = \chi(A).\]
Componirt man die Matrix \((A)\) mit der Matrix
\[f \sideset{}{'}\sum\limits_{(\beta)} (S) = (E)h_\beta \chi_\beta,\]
so erhält man
\[f \sideset{}{'}\sum\limits_{(\beta)} (AS) = (A)h_\beta \chi_\beta,\]
und, wenn man wieder auf beiden Seiten die Summe der Diagonalelemente bildet,
\[f \sideset{}{'}\sum\limits_{(\beta)} \chi(AS) = h_\beta \chi(A)\chi(B), \qquad f \sum\limits_{R} \chi(AR^{-1}BR) = h\chi(A)\chi(B). \tag{2.}\]
Dies sind die Gleichungen, welche die Verhältnisse der \(k\) Werthe jedes der \(k\) Charaktere bestimmen.

Man kann aber diesen Formeln noch eine andere Deutung geben: Seien \(e_A,\penalty300  e_B,\penalty300  e_C,\penalty300  \cdots\) die \(h\) unabhängigen Einheiten eines Systems hypercomplexer Zahlen, wofür die gewöhnlichen Regeln der Addition und das distributive und associative Gesetz der Multiplication, aber nicht das commutative vorausgesetzt werden. Diesen Bedingungen genügt das Multiplicationsgesetz\FA{q-F93-6-3}
\[e_A e_B = e_{AB}. \tag{3.}\]
Demnach vertritt \(e_E\) die Zahl \(1\). Setzt man nun
\[\sideset{}{'}\sum\limits_{(\alpha)} e_R = \frac{h_\alpha}{f} e_\alpha, \tag{4.}\]
so sind die \(k\) complexen Zahlen \(e_0,\penalty300  e_1,\penalty300  \cdots e_{k-1}\) mit jeder Zahl des Systems, also auch unter einander vertauschbar. Das Product von zweien dieser commutativen Zahlen ist
\[\frac{h_\alpha h_\beta}{f^2} e_\alpha e_\beta = (\sideset{}{'}\sum\limits_{(\alpha)} e_R)(\sideset{}{'}\sum\limits_{(\beta)} e_S) = \sum\limits_{T} h_{\alpha, \beta, T} e_T,\]
wo \(h_{\alpha, \beta, T}\) angiebt, wie viele der \(h_\alpha h_\beta\) Producte \(RS\) dem bestimmten Elemente \(T\) gleich sind. Nach \emph{Pr.} \Go{de-F92-s7}{§ 7} ist diese Anzahl, falls \(T\) der \(\gamma^{\text{ten}}\) Classe angehört, gleich \(\frac{1}{h_\gamma} h_{\alpha\beta\gamma'}\), hat also für conjugirte Elemente \(T\) denselben Werth. Mithin ist\NFolio{F93}{1010}\FA{q-F93-6-5}
\[\frac{h_\alpha h_\beta}{f^2} e_\alpha e_\beta = \sum\limits_{\gamma}{}_{0}^{k-1} \frac{1}{h_\gamma} h_{\alpha\beta\gamma'} e_\gamma.\text{\Sic{f462}} \tag{5.}\]

Demnach bilden die \(k\) unabhängigen Zahlen \(e_0,\penalty300  e_1,\penalty300  \cdots e_{k-1}\) für sich die Basis eines Systems complexer Zahlen, für die aber auch das commutative Gesetz der Multiplication gilt. Wie ich \emph{\Go{de-F91}{Über Gruppencharaktere}} S. 991 gezeigt habe, gelten dafür überdies die Einschränkungen, unter denen \textsc{Weierstrass} und \textsc{Dedekind} solche Zahlensysteme untersucht haben. Demnach giebt es wirkliche Zahlen \(\chi_\alpha\), die, für \(e_\alpha\) gesetzt, den Gleichungen \Go{de-q-F93-6-5}{(5.)} genügen:
\[h_\alpha h_\beta \chi_\alpha \chi_\beta = f \sum\limits_{\gamma} h_{\alpha\beta\gamma'} \chi_\gamma. \tag{6.}\]
Man kann daher nicht auf Widersprüche kommen, wenn man die bisherige Unabhängigkeit der \(h\) complexen Einheiten \(e_R\) durch die linearen Gleichungen \(e_\alpha = \chi_\alpha e_0\)\Sic{f463} oder
\[f \sideset{}{'}\sum\limits_{(\alpha)} e_R = h_\alpha \chi_\alpha e_E \tag{7.}\]
einschränkt. Durch Multiplication mit \(e_B\) fliessen daraus nach \Go{de-q-F93-6-3}{(3.)} die weiteren linearen Gleichungen
\[f \sideset{}{'}\sum\limits_{(\alpha)} e_{BR} = h_\alpha \chi_\alpha e_B. \tag{8.}\]
In Folge dieser Relationen reducirt sich die Anzahl der linear unabhängigen unter den Einheiten \(e_R\) auf \(f^2\), und diese kann man so wählen, dass die Formeln für ihre Multiplication mit denen für die Composition aller Matrizen \(f^{\text{ten}}\) Grades übereinstimmen.

Die hier angedeutete Rechnung hat \textsc{Dedekind} für das in \Go{de-F93-s5}{§ 5} mitgetheilte Beispiel einer Gruppe der Ordnung \(h = 6\) durchgeführt und für einige andere Gruppen der kleinsten Ordnungszahlen, so namentlich für die Gruppe \(\mathfrak{Q}\) der Ordnung 8, die er die Quaternionengruppe genannt hat, weil das aus ihr abgeleitete System hypercomplexer Zahlen mit dem System der \textsc{Hamilton}'schen Quaternionen übereinstimmt. In seiner Arbeit \emph{Über Gruppen, deren sämmtliche Theiler Normaltheiler sind}, Math. Ann. Bd. 48, spielt er S. 551 auf diese Beziehungen an mit den Worten: »Es findet aber, wie ich schon im Februar 1886 erkannt habe, eine noch tiefer liegende Beziehung zwischen der Gruppe \(\mathfrak{Q}\) und \textsc{Hamilton}'s Quaternionen statt«. Die Rechnung mit Quaternionen ist ja auch, wenn man gewöhnliche complexe Zahlen als scalare Coefficienten zulässt, der Rechnung mit Matrizen zweiten Grades völlig aequivalent, weil die beiden quaternären quadratischen Formen \(x^2 + y^2 + z^2 + t^2\) und \(xt - yz\) in einander transformirt werden können. Nur wenn man sich auf reelle Coefficienten beschränkt, können die Quaternionen eine selbständige Bedeutung beanspruchen, deren Wesen darin besteht, dass es ausser ihnen und den gewöhnlichen complexen Zahlen kein Zahlensystem \NFolio{F93}{1011}giebt, worin ein Product nicht verschwinden kann, ohne dass einer der Factoren Null ist, wie ich in meiner Arbeit \emph{\Go{de-F12}{Über lineare Substitutionen und bilineare Formen}}, \textsc{Crelle}'s Journ. Bd. 84, \Go{de-F12-s14}{§ 14} zuerst dargelegt habe.

\Head{\SecMark{F93-s7}{§ 7}§ 7.}
Die Elemente \(x_{\alpha\beta}\) \((\alpha,\penalty300  \beta = 1,\penalty300  2,\penalty300  \cdots n)\) einer Matrix \(n^{\text{ten}}\) Grades \(X\) seien \(n^2\) von einander unabhängige Variabele. Vertauscht man in \(X\) die Zeilen mit den Spalten, so erhält man die zu \(X\) \emph{conjugirte} Matrix \(X'\). Die Elemente der beiden Matrizen \(A\) und \(B\) seien constante Grössen. Ihre Determinanten \(|A|\) und \(|B|\) seien von Null verschiedene Grössen, deren Product gleich \(k\) ist. Dann haben die beiden Matrizen \(AXB\) und \(AX'B\) die Determinante \(k|X|\), und in jeder von ihnen sind die Elemente lineare Functionen der \(n^2\) Variabelen \(x_{\alpha\beta}\). Umgekehrt gilt der Satz:

I. \emph{Sind die Elemente der Matrix \(X\) unabhängige Variabele und die der Matrix \(Y\) lineare Functionen dieser Variabelen, und unterscheidet sich die Determinante der Matrix \(Y\) von der der Matrix \(X\) nur um einen constanten von Null verschiedenen Factor, so ist entweder \(Y = AXB\) oder \(Y = AX'B\), wo \(A\) und \(B\) constante Matrizen sind; und zwar tritt, wenn der Grad von \(X\) grösser als 1 ist, nur einer dieser beiden Fälle ein, und die Matrizen \(A\) und \(B\) sind bis auf einen scalaren Factor vollständig bestimmt.}

Der zweite Theil dieses Satzes ist leicht zu beweisen. Denn sei \(Y = AXB = CXD\). Setzt man darin \(x_{\alpha\beta} = 0\) oder \(1\), je nachdem \(\alpha\) und \(\beta\) verschieden oder gleich sind, so folgt daraus \(AB = CD\), und wenn man \(BD^{-1} = A^{-1}C = F\) setzt, \(XF = FX\). Demnach ist \(F\) mit jeder Matrix vertauschbar, und mithin ist \(F = hE\), wo \(h\) ein scalarer Factor und \(E\) die Hauptmatrix ist. Folglich ist \(C = hA\) und \(D = \frac{1}{h}B\). Ist ferner \(n > 1\), so kann auch nicht \(AXB = CX'D\) sein. Denn daraus folgt in derselben Weise \(XF = FX'\), also z. B. für \(n = 2\)
\[\left(\begin{array}{cc} x & y \\ z & t \end{array}\right) \left(\begin{array}{cc} a & b \\ c & d \end{array}\right) = \left(\begin{array}{cc} a & b \\ c & d \end{array}\right) \left(\begin{array}{cc} x & z \\ y & t \end{array}\right).\]
Diesen vier linearen Gleichungen kann man, wenn die Unbekannten \(a,\penalty300  b,\penalty300  c,\penalty300  d\) von den Variabelen \(x,\penalty300  y,\penalty300  z,\penalty300  t\) unabhängig sein sollen, nur durch verschwindende Werthe der Constanten genügen.

Zwischen den Unterdeterminanten \(m^{\text{ten}}\) Grades \((0 < m < n)\) der Matrix \(X\) besteht keine lineare Relation mit constanten Coefficienten. Denn seien \(u,\penalty300  v,\penalty300  w,\penalty300  \cdots\) diese Unterdeterminanten, \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) Constante, und sei \(au + bv + cw + \cdots = 0\). Setzt man darin alle Variabelen \(x_{\alpha\beta} = 0\) ausser den \(m^2\) in \(u\) vorkommenden, so verschwinden \(v,\penalty300  w,\penalty300  \cdots\), und \NFolio{F93}{1012}mithin muss \(a = 0\) sein. Die Unterdeterminanten \((n-1)^{\text{ten}}\) Grades sind die ersten Ableitungen von \(|X|\) nach den Variabelen \(x_{\alpha\beta}\). Da zwischen ihnen keine lineare Relation mit constanten Coefficienten besteht, so kann man \(|X|\) nicht als Function von weniger als \(n^2\) Variabelen darstellen, die lineare Functionen der \(n^2\) Variabelen \(x_{\alpha\beta}\) sind. Ist also \(|Y| = k|X|\), so sind die \(n^2\) Variabelen \(y_{\alpha\beta}\) von einander unabhängig. Daher besteht auch zwischen den Unterdeterminanten \(m^{\text{ten}}\) Grades der Matrix \(Y\) keine lineare Relation mit constanten Coefficienten.

Der Coefficient von \(x_{\varkappa\varkappa}\) in \(y_{\alpha\beta}\) sei \(c^{(\varkappa)}_{\alpha\beta}\) oder, da zunächst \(\varkappa\) ein fest bleibender Index ist, kurz \(c_{\alpha\beta}\). Ist \(r\) eine neue Variabele, und ersetzt man \(x_{\varkappa\varkappa}\) durch \(x_{\varkappa\varkappa} + r\), so geht \(y_{\alpha\beta}\) in \(y_{\alpha\beta} + rc_{\alpha\beta}\) über. Daher ist \(|y_{\alpha\beta} + rc_{\alpha\beta}|\) gleich der Determinante, die aus \(k|x_{\alpha\beta}|\) hervorgeht, indem man \(x_{\varkappa\varkappa}\) durch \(x_{\varkappa\varkappa} + r\) ersetzt. Diese aber ist eine Function ersten Grades von \(r\), und folglich verschwindet auch in jener Determinante der Coefficient von \(r^2\). Derselbe ist gleich der Summe der Producte jeder Determinante zweiten Grades der Matrix \(c_{\alpha\beta}\) und der complementären Determinante \((n-2)^{\text{ten}}\) Grades der Matrix \(y_{\alpha\beta}\). Zwischen den letzteren aber besteht, wenn \(n > 2\) ist, keine lineare Relation mit constanten Coefficienten. Folglich müssen die Determinanten zweiten Grades der Matrix \(c_{\alpha\beta}\) sämmtlich verschwinden. Für \(n = 2\) ist dies ohne Weiteres ersichtlich. Daher kann man \(2n\) Grössen \(p_\alpha\), \(q_\alpha\) so bestimmen, dass \(c_{\alpha\beta} = p_\alpha q_\beta\) ist.

Sei \(c^{(\varkappa)}_{\alpha\beta} = p_{\alpha\varkappa} q_{\varkappa\beta}\). Setzt man die Variabelen \(x_{\alpha\beta}\), deren Indices \(\alpha\) und \(\beta\) verschieden sind, gleich Null, so mögen \(X\) und \(Y\) in \(X_0\) und \(Y_0\) übergehen. Die Elemente der Matrix \(Y_0\) sind dann
\[\sum\limits_{\varkappa} c^{(\varkappa)}_{\alpha\beta} x_{\varkappa\varkappa} = \sum\limits_{\varkappa} p_{\alpha\varkappa} x_{\varkappa\varkappa} q_{\varkappa\beta}.\]
Ist also \(P\) die von den Grössen \(p_{\alpha\beta}\), und \(Q\) die von den Grössen \(q_{\alpha\beta}\) gebildete Matrix, so ist
\[Y_0 = PX_0Q,\]
also weil \(|Y_0| = k|X_0| = kx_{11}x_{22} \cdots x_{nn}\) ist, \(|P||Q| = k\). Demnach sind \(|P|\) und \(|Q|\) von Null verschieden.

Die Elemente \(z_{\alpha\beta}\) der Matrix \(Z = P^{-1}YQ^{-1}\) werden also gleich denen von \(X_0\), falls man die Variabelen \(x_{\alpha\beta}\), deren Indices verschieden sind, gleich Null setzt, also gleich \(x_{\alpha\alpha}\) oder \(0\), je nachdem \(\beta = \alpha\) ist oder nicht. Oder die Grössen \(z_{\alpha\beta}\) \((\alpha \lessgtr \beta)\) und \(z_{\alpha\alpha} - x_{\alpha\alpha} = v_\alpha\) hängen allein von den Variabelen \(x_{\alpha\beta}\) mit verschiedenen Indices ab. Entwickelt man die identische Gleichung \(|X| = |Z|\) nach Potenzen von \(x_{11},\penalty300  x_{22},\penalty300  \cdots x_{nn}\), so ergiebt sich durch Vergleichung der Coefficienten des Productes \(x_{22}x_{33} \cdots x_{nn}\), dass \(v_1 = 0\) ist. Ebenso ist \(v_\alpha = 0\). Vergleicht man dann die mit \(x_{33}x_{44} \cdots x_{nn}\) multiplicirten Glieder, so findet man \(x_{12}x_{21} = z_{12}z_{21}\) und allgemein\NFolio{F93}{1013}\FA{q-F93-7-1}
\[x_{\alpha\beta} x_{\beta\alpha} = z_{\alpha\beta} z_{\beta\alpha}. \tag{1.}\]

Vergleicht man endlich die Coefficienten von \(x_{44} x_{55} \cdots x_{nn}\), so erhält man
\[\begin{vmatrix} 0 & x_{12} & x_{13} \\ x_{21} & 0 & x_{23} \\ x_{31} & x_{32} & 0 \end{vmatrix} = \begin{vmatrix} 0 & z_{12} & z_{13} \\ z_{21} & 0 & z_{23} \\ z_{31} & z_{32} & 0 \end{vmatrix}\]
und ebenso allgemein
\[x_{\beta\gamma} x_{\gamma\alpha} x_{\alpha\beta} + x_{\gamma\beta} x_{\alpha\gamma} x_{\beta\alpha} = z_{\beta\gamma} z_{\gamma\alpha} z_{\alpha\beta} + z_{\gamma\beta} z_{\alpha\gamma} z_{\beta\alpha}.\]
Nach \Go{de-q-F93-7-1}{(1.)} ist auch das Product der beiden Summanden links gleich dem der Summanden rechts. Daher ist entweder
\[x_{\beta\gamma} x_{\gamma\alpha} x_{\alpha\beta} = z_{\beta\gamma} z_{\gamma\alpha} z_{\alpha\beta}, \qquad x_{\gamma\beta} x_{\alpha\gamma} x_{\beta\alpha} = z_{\gamma\beta} z_{\alpha\gamma} z_{\beta\alpha}\]
oder
\[x_{\beta\gamma} x_{\gamma\alpha} x_{\alpha\beta} = z_{\gamma\beta} z_{\alpha\gamma} z_{\beta\alpha}, \qquad x_{\gamma\beta} x_{\alpha\gamma} x_{\beta\alpha} = z_{\beta\gamma} z_{\gamma\alpha} z_{\alpha\beta}.\]

Da die Grössen \(z_{\alpha\beta}\) lineare Functionen der \(n^2\) unabhängigen Variabelen \(x_{\alpha\beta}\) sind, so ist nach \Go{de-q-F93-7-1}{(1.)} bis auf einen constanten Factor, von dem wir zunächst absehen wollen, entweder \(z_{\alpha\beta} = x_{\alpha\beta}\), \(z_{\beta\alpha} = x_{\beta\alpha}\) oder \(z_{\alpha\beta} = x_{\beta\alpha}\), \(z_{\beta\alpha} = x_{\alpha\beta}\).

Sei \(z_{12} = x_{12}\), \(z_{21} = x_{21}\). Dann kann nicht \(x_{12} x_{2\alpha} x_{\alpha 1} = z_{21} z_{\alpha 2} z_{1\alpha}\) \((\alpha > 2)\) sein, weil die rechte Seite nicht durch \(x_{12}\) theilbar ist. Daher ist \(x_{12} x_{2\alpha} x_{\alpha 1} = z_{12} z_{2\alpha} z_{\alpha 1}\), also \(z_{\alpha 1} = x_{\alpha 1}\), \(z_{2\alpha} = x_{2\alpha}\), und mithin \(z_{1\alpha} = x_{1\alpha}\), \(z_{\alpha 2} = x_{\alpha 2}\). Ferner muss dann \(x_{1\alpha} x_{\alpha\beta} x_{\beta 1} = z_{1\alpha} z_{\alpha\beta} z_{\beta 1}\) und folglich \(z_{\alpha\beta} = x_{\alpha\beta}\) sein. Ist dagegen \(z_{12} = x_{21}\), so erkennt man in derselben Weise, dass allgemein \(z_{\alpha\beta} = x_{\beta\alpha}\) ist.

Diese Gleichungen sind aber nur bis auf constante Factoren genau. Ist \(z_{\alpha 1} = \frac{k_\alpha}{k_1} x_{\alpha 1}\), so ist nach \Go{de-q-F93-7-1}{(1.)} \(z_{1\alpha} = \frac{k_1}{k_\alpha} x_{1\alpha}\) und nach der Gleichung \(z_{1\alpha} z_{\alpha\beta} z_{\beta 1} = x_{1\alpha} x_{\alpha\beta} x_{\beta 1}\) allgemein \(z_{\alpha\beta} = \frac{k_\alpha}{k_\beta} x_{\alpha\beta}\). Setzt man also
\[R = \left(\begin{array}{cccc} k_1 & 0 & 0 & \cdots \\ 0 & k_2 & 0 & \cdots \\ 0 & 0 & k_3 & \cdots \\ \dots & \dots & \dots & \cdots \end{array}\right),\]
so ist \(Z = RXR^{-1}\) und \(Y = PRXR^{-1}Q = AXB\). Ebenso ist in dem anderen Falle \(z_{\alpha\beta} = \frac{k_\alpha}{k_\beta} x_{\beta\alpha}\), \(Y = PRX'R^{-1}Q = AX'B\).

II. \emph{Sind die Voraussetzungen des Satzes} I. \emph{erfüllt, und sind auch die charakteristischen Functionen der Matrizen \(X\) und \(Y\) einander gleich, so ist entweder \(Y = AXA^{-1}\) oder \(Y = AX'A^{-1}\).}

Sei \(e_{\alpha\beta} = 1\) oder \(0\), je nachdem \(\alpha = \beta\) ist oder nicht. Dann sind \(|X-rE| = |Y-rE|\) die charakteristischen Functionen von \(X\) und \(Y\). Setzt \NFolio{F93}{1014}man \(x_{\alpha\beta} = e_{\alpha\beta}\), so möge \(y_{\alpha\beta} = c_{\alpha\beta}\) werden. Ersetzt man dann in der Gleichung \(|Y| = |X|\) jedes \(x_{\alpha\beta}\) durch \(x_{\alpha\beta} - re_{\alpha\beta}\), so erhält man
\[|Y-rC| = |X-rE| = |Y-rE|.\]

Vergleicht man auf beiden Seiten die Coefficienten der ersten Potenzen von \(r\), so findet man
\[\sum c_{\alpha\beta} Y_{\alpha\beta} = \sum e_{\alpha\beta} Y_{\alpha\beta},\]
wo \(Y_{\alpha\beta}\) die Unterdeterminante \((n-1)^{\text{ten}}\) Grades von \(Y\) ist, die dem Elemente \(y_{\alpha\beta}\) complementär ist. Da zwischen diesen Unterdeterminanten keine lineare Relation besteht, so ist \(c_{\alpha\beta} = e_{\alpha\beta}\). Nun kann man nach Satz I die Matrizen \(A\) und \(B\) so bestimmen, dass \(Y = AXB\) oder \(Y = AX'B\) wird. Setzt man hier \(X = E\), so wird, wie eben gezeigt, auch \(Y = E\), und mithin ist \(AB = E\), also \(B = A^{-1}\).

Die entwickelten Sätze bleiben gültig, wenn die Veränderlichkeit der \(n^2\) Variabelen \(x_{\alpha\beta}\) durch die Relationen \(x_{\beta\alpha} = x_{\alpha\beta}\) beschränkt wird:

III. \emph{Sind in einer symmetrischen Matrix \(X\) die Elemente \(x_{\alpha\beta}\) \((\beta \geq \alpha)\) unabhängige Variabele, und sind die Elemente der symmetrischen Matrix \(Y\) lineare Functionen dieser Variabelen, und unterscheidet sich die Determinante \(|Y|\) von \(|X|\) nur um einen constanten von Null verschiedenen Factor, so ist \(Y = AXA'\), wo \(A\) eine bis auf das Vorzeichen völlig bestimmte constante Matrix ist. Sind ausserdem die charakteristischen Functionen von \(X\) und \(Y\) einander gleich, so ist \(A\) eine orthogonale Matrix.}

Ist zunächst \(AXA' = BXB'\), so ergiebt sich, indem man \(X = E\) setzt, \(AA' = BB'\). Setzt man \(A^{-1}B = A'B'^{-1} = F\), so ist \(XF = FX\) und \(FF' = E\). Setzt man die Variabelen \(x_{\alpha\beta}\), deren Indices verschieden sind, gleich Null, so wird \(x_{\alpha\alpha} f_{\alpha\beta} = f_{\alpha\beta} x_{\beta\beta}\), also \(f_{\alpha\beta} = 0\), wenn \(\alpha\) von \(\beta\) verschieden ist. Aus \(FF' = E\) folgt dann \(f_{\alpha\alpha} = \pm 1\). Die allgemeine Gleichung \(XF = FX\) ergiebt daher \(x_{\alpha\beta} f_{\beta\beta} = f_{\alpha\alpha} x_{\alpha\beta}\). Mithin ist \(F = \pm E\), und \(B = \pm A\), und folglich ist \(A\) bis auf das Vorzeichen völlig bestimmt.

Zwischen den ersten Ableitungen von \(|X|\) nach den Variabelen \(x_{\alpha\beta}\) \((\beta \geq \alpha)\) besteht keine Relation, weil sich umgekehrt die Elemente \(x_{\alpha\beta}\) als Functionen dieser Ableitungen darstellen lassen. Zwischen den Unterdeterminanten \(m^{\text{ten}}\) Grades \(u,\penalty300  v,\penalty300  w,\penalty300  \cdots\) bestehen zwar lineare Relationen (\textsc{Kronecker}, \emph{Über die Subdeterminante symmetrischer Systeme}, Sitzungsberichte 1882). Ist \(au + bv + cw + \cdots = 0\) eine solche, und ist \(u\) eine Hauptunterdeterminante, so muss \(a = 0\) sein. Denn setzt man alle Variabelen \(x_{\alpha\beta} = 0\) ausser denen, die in \(u\) vorkommen, so wird \(v = w = \cdots = 0\).

Ist nun \(c^{(\varkappa)}_{\alpha\beta}\) der Coefficient von \(x_{\varkappa\varkappa}\) in \(y_{\alpha\beta}\), so ergiebt sich hieraus in derselben Weise wie oben, dass in der symmetrischen Matrix \(c^{(\varkappa)}_{\alpha\beta}\) alle Hauptunterdeterminanten zweiten und dritten Grades verschwinden. \NFolio{F93}{1015}Wie ich in meiner Arbeit \emph{\Go{de-F42}{Über das Trägheitsgesetz der quadratischen Formen}}, \Go{de-F42-s2}{§ 2}, Satz 2 (Sitzungsberichte 1894) gezeigt habe, verschwinden folglich alle Unterdeterminanten zweiten Grades, und mithin ist \(c^{(\varkappa)}_{\alpha\beta} = p_{\alpha\varkappa} p_{\beta\varkappa}\). Nun folgen dieselben Schlüsse wie oben. Nur kann man, weil \(z^2_{\alpha\beta} = x^2_{\alpha\beta}\) ist, die Grössen \(k_\alpha = \pm 1\) setzen. Dann ist \(R^{-1} = R = R'\) und \(Y = PRXR'P' = AXA'\).

Sind die charakteristischen Functionen von \(X\) und \(Y\) einander gleich, so zeigt man, wie oben, dass für \(X = E\) auch \(Y = E\) wird, und folglich ist \(AA' = E\), also ist \(A\) eine orthogonale Matrix.

\selectlanguage{german}\frenchspacing
\UnitStart{F94}{1}{1898. Charaktere einer Gruppe und ihrer Untergruppen}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1898, pp.~501–515}
\NFolio{F94}{501}\ChapTitle{Über Relationen zwischen den Charakteren einer Gruppe und denen ihrer Untergruppen.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
In meiner Arbeit \emph{\Go{de-F91}{Über Gruppencharaktere}} (Sitzungsberichte 1896) habe ich zur Berechnung der Charaktere einer endlichen Gruppe von bekannter Constitution eine allgemeine Methode entwickelt und ihre praktische Verwendbarkeit an einer Reihe von einfachen Beispielen dargethan. Da aber ihre Anwendung auf complicirtere Gruppen mit erheblichen Schwierigkeiten verknüpft ist, so habe ich nach anderen Wegen gesucht, um die Charaktere einer Gruppe und damit ihre primitiven Darstellungen durch lineare Substitutionen zu erhalten, und ich habe zwei ganz verschiedene Methoden gefunden, die in speciellen Fällen leichter zu diesem Ziele führen können, als jene allgemeine Methode.

Die erste, die ich hier darlegen will, stützt sich auf die Betrachtung der in der gegebenen Gruppe \(\mathfrak{H}\) enthaltenen Gruppen \(\mathfrak{G}\) und auf die Beziehungen, die zwischen den Charakteren von \(\mathfrak{G}\) und \(\mathfrak{H}\) bestehen. Diese Relationen ergeben sich auf zwei verschiedenen Wegen. Der eine (\Go{de-F94-s1}{§ 1}) führt von den Primfactoren der Determinante der Gruppe \(\mathfrak{H}\) zu denen der Determinante der Gruppe \(\mathfrak{G}\), der andere (\Go{de-F94-s3}{§ 3}) umgekehrt von den letzteren zu den ersteren. Zu besonders einfachen Ergebnissen gelangt man durch diese Betrachtungen in dem Falle, wo \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{H}\) ist (\Go{de-F94-s2}{§§ 2}, 4). Die erhaltenen Formeln stehen in naher Beziehung zu der Zerlegung der Gruppe \(\mathfrak{H}\) in Complexe von Elementen, die nach einem Doppelmodul aequivalent sind, welcher aus zwei in \(\mathfrak{H}\) enthaltenen Gruppen \(\mathfrak{G}\) und \(\mathfrak{G}'\) gebildet wird. Die Untersuchung des speciellen Falles, wo \(\mathfrak{G}' = \mathfrak{G}\) ist, führt direct zur Ermittlung eines Charakters jeder zweifach transitiven Gruppe von Permutationen (\Go{de-F94-s5}{§ 5}).

Eine zweite Methode, um die Charaktere einer Gruppe zu berechnen, ergiebt sich aus der Theorie der Composition der Charaktere, die ich bei einer anderen Gelegenheit entwickeln werde.

\NFolio{F94}{502}\Head{\SecMark{F94-s1}{§ 1}§ 1.}
Sei \(\mathfrak{H}\) eine Gruppe der Ordnung \(h\), und sei
\[\Theta = \prod\limits_{\lambda} \Phi_\lambda^{f_\lambda} \qquad (\lambda = 0, 1, \cdots l-1)\]
ihre in Primfactoren zerlegte Gruppendeterminante. Sei \(\mathfrak{G}\) eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(g = \frac{h}{n}\), und sei
\[\Eta = \prod\limits_{\varkappa} \Psi_\varkappa^{e_\varkappa} \qquad (\varkappa = 0, 1, \cdots k-1)\]
ihre Gruppendeterminante. Setzt man in \(\Theta\) alle Variabelen \(x_R = 0\) ausser denen, deren Indices die Elemente von \(\mathfrak{G}\) sind, so wird (\emph{Gruppencharaktere} \Go{de-F91-s7}{§ 7})\FA{q-F94-1-1}
\[\Theta = \Eta^n, \tag{1.}\]
und folglich wird auch jeder Primfactor \(\Phi_\lambda\) von \(\Theta\) ein Product von Primfactoren von \(\Eta\),\FA{q-F94-1-2}
\[\Phi_\lambda = \prod\limits_{\varkappa} \Psi_\varkappa^{r_{\varkappa\lambda}}. \tag{2.}\]
Hier ist \(r_{\varkappa\lambda} = 0\) zu setzen, wenn \(\Psi_\varkappa\) nicht in \(\Phi_\lambda\) aufgeht. Ersetzt man in dieser Gleichung \(x_E\) durch \(x_E + u\), so ergiebt sich durch Vergleichung der Coefficienten von \(u^{f_\lambda - 1}\)\FA{q-F94-1-3}
\[\sum\limits_{\varkappa} r_{\varkappa\lambda} \psi^{(\varkappa)}(P) = \chi^{(\lambda)}(P), \tag{3.}\]
wo \(\psi^{(\varkappa)}\) der Charakter von \(\Psi_\varkappa\) und \(\chi^{(\lambda)}\) der von \(\Phi_\lambda\) ist, und wo \(P\) ein Element von \(\mathfrak{G}\) bedeutet. Mit Hülfe der Gleichungen
\[\sum\limits_{P} \psi^{(\varkappa)}(P^{-1})\psi^{(\varkappa)}(P) = g, \qquad \sum\limits_{P} \psi^{(\varkappa)}(P^{-1})\psi^{(\lambda)}(P) = 0\]
folgt daraus\FA{q-F94-1-4}
\[\sum\limits_{P} \psi^{(\varkappa)}(P^{-1})\chi^{(\lambda)}(P) = gr_{\varkappa\lambda}. \tag{4.}\]
Ist daher \(R\) ein Element von \(\mathfrak{H}\), so ist
\[g \sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = \sum\limits_{P} \psi^{(\varkappa)}(P) \left(\sum\limits_{\lambda} \chi^{(\lambda)}(P^{-1})\chi^{(\lambda)}(R)\right).\]

Nach \emph{Gruppencharaktere} \Go{de-F91-s3}{§ 3}, \Go{de-q-F91-3-4}{(4.)} ist aber
\[\sum\limits_{\lambda} \chi^{(\lambda)}(P^{-1})\chi^{(\lambda)}(R) = 0,\]
ausser wenn \(P\) mit \(R\) conjugirt ist (in Bezug auf \(\mathfrak{H}\)). Dann aber ist die Summe gleich \(\frac{h}{h_R} = \frac{h}{h_\varrho}\), falls \(R\) und \(P\) Elemente der \(\varrho^{\text{ten}}\) Classe von \(\mathfrak{H}\) sind. Folglich ist\FA{q-F94-1-5}
\[\sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = \frac{h}{gh_\varrho} \sum\limits_{(\varrho)} \psi^{(\varkappa)}(P), \tag{5.}\] \NFolio{F94}{503}wo \(P\) die Elemente der \(\varrho^{\text{ten}}\) Classe durchläuft, die in \(\mathfrak{G}\) enthalten sind. Setzt man \(\psi(R) = 0\), wenn \(R\) nicht in \(\mathfrak{G}\) enthalten ist, so kann man für \(P\) auch alle mit \(R\) conjugirten Elemente von \(\mathfrak{H}\) setzen. Bei dieser Festsetzung ist aber besonders darauf zu achten, dass die Gleichung \Go{de-q-F94-1-3}{(3.)} nur für die Elemente \(P\) gilt, die der Gruppe \(\mathfrak{G}\) angehören.

Wenn die \(k\) Charaktere \(\psi^{(\varkappa)}\) einer Untergruppe \(\mathfrak{G}\) bekannt sind, so besteht die neue Eigenschaft der \(l\) Charaktere \(\chi^{(\lambda)}\), welche die Gleichungen \Go{de-q-F94-1-3}{(3.)}, \Go{de-q-F94-1-4}{(4.)} und \Go{de-q-F94-1-5}{(5.)} in drei verschiedenen, aber aequivalenten Formen ausdrücken, darin, dass
\[\frac{1}{g} \sum\limits_{P} \psi(P^{-1})\chi(P) = r \tag{4\textsuperscript{a}.}\]
eine positive ganze Zahl ist.

Für einen bestimmten Werth von \(\lambda\) sind die \(k\) Zahlen \(r_{\varkappa\lambda}\), und für einen bestimmten Werth von \(\varkappa\) die \(l\) Zahlen \(r_{\varkappa\lambda}\) nicht sämmtlich Null. Dies ergiebt sich aus der Gleichung \Go{de-q-F94-1-2}{(2.)} in Verbindung mit der Relation \Go{de-q-F94-1-1}{(1.)}.

Ist \((0)\) die Hauptclasse, so erhält man, wenn man in \Go{de-q-F94-1-3}{(3.)} und \Go{de-q-F94-1-5}{(5.)} \(P = R = E\) setzt, die Gleichungen\FA{q-F94-1-6}
\[\sum\limits_{\varkappa} r_{\varkappa\lambda} e_\varkappa = f_\lambda, \qquad \sum\limits_{\lambda} r_{\varkappa\lambda} f_\lambda = \frac{h}{g} e_\varkappa, \tag{6.}\]
die sich auch unmittelbar aus \Go{de-q-F94-1-2}{(2.)} und \Go{de-q-F94-1-1}{(1.)} ergeben. Mithin ist\FA{q-F94-1-7}
\[e_\varkappa r_{\varkappa\lambda} \leq f_\lambda, \qquad r_{\varkappa\lambda} \leq f_\lambda. \tag{7.}\]

Wählt man für den Hauptcharakter den Index \(0\), so ist
\[r_{00} = 1, \qquad r_{\varkappa 0} = 0, \qquad (\varkappa > 0) \tag{8.}\]
und, wenn man \(r_{0\lambda} = r_\lambda\) setzt,\FA{q-F94-1-9}
\[\sum\limits_{\varrho} g_\varrho \chi^{(\lambda)}_\varrho = gr_\lambda, \qquad \sum\limits_{\lambda} r_\lambda \chi^{(\lambda)}_\varrho = \frac{hg_\varrho}{gh_\varrho}, \tag{9.}\]
wo \(g_\varrho\) die Anzahl der Elemente in der \(\varrho^{\text{ten}}\) Classe von \(\mathfrak{H}\) bezeichnet, die der Gruppe \(\mathfrak{G}\) angehören.

Da die Werthe der Charaktere ganze algebraische Zahlen sind, so ist der letzten Formel zufolge \(hg_\varrho\) durch \(gh_\varrho\) theilbar. Diesen Satz kann man leicht direct beweisen: Durchläuft \(H\) die \(h\) Elemente von \(\mathfrak{H}\), und ist \(R\) ein bestimmtes Element der \(\varrho^{\text{ten}}\) Classe, so sind die \(h\) Elemente \(H^{-1}RH\) die \(h_\varrho\) verschiedenen Elemente der \(\varrho^{\text{ten}}\) Classe, jedes \(\frac{h}{h_\varrho}\) Mal gezählt. In \(\mathfrak{H}\) giebt es daher \(g_\varrho \frac{h}{h_\varrho}\) verschiedene Elemente \(H\) der Art, dass \(H^{-1}RH\) in \(\mathfrak{G}\) enthalten ist. Sei \(\mathfrak{R}\) der Complex dieser Elemente \(H\). Ist \(A^{-1}RA\) in \(\mathfrak{G}\) enthalten, und ist \(G\) ein Element von \(\mathfrak{G}\), so ist auch
\[G^{-1}(A^{-1}RA)G = (AG)^{-1}R(AG)\] \NFolio{F94}{504}in \(\mathfrak{G}\) enthalten. Ist also \(A\) ein Element von \(\mathfrak{R}\), so gehören auch alle Elemente des Complexes \(A\mathfrak{G}\) dem Complexe \(\mathfrak{R}\) an. Folglich zerfällt \(\mathfrak{R}\) in eine Anzahl Complexe \(A\mathfrak{G} + B\mathfrak{G} + C\mathfrak{G} + \cdots\), von denen je zwei theilerfremd sind. Mithin ist die Ordnung \(\frac{hg_\varrho}{h_\varrho}\) von \(\mathfrak{R}\) durch \(g\) theilbar. Die Zahl \(\frac{hg_\varrho}{gh_\varrho}\) giebt an, wie viele unter den \(n\) Complexen\FA{q-F94-1-10}
\[A_0\mathfrak{G} + A_1\mathfrak{G} + \cdots + A_{n-1}\mathfrak{G} = \mathfrak{H} \tag{10.}\]
der Bedingung \(A_\nu\mathfrak{G} = RA_\nu\mathfrak{G}\) genügen.

Nach Formel \Go{de-q-F94-1-3}{(3.)} ist
\[\sum\limits_{P} \chi^{(\lambda)}(P^{-1})\chi^{(\mu)}(P) = \sum\limits_{\alpha, \beta} r_{\alpha\lambda} r_{\beta\mu} \left(\sum\limits_{P} \psi^{(\alpha)}(P^{-1})\psi^{(\beta)}(P)\right)\]
und mithin\FA{q-F94-1-11}
\[\sum\limits_{P} \chi^{(\lambda)}(P^{-1})\chi^{(\mu)}(P) = g \sum\limits_{\varkappa} r_{\varkappa\lambda} r_{\varkappa\mu}, \tag{11.}\]
wo \(P\) nur die Elemente von \(\mathfrak{G}\) durchläuft, oder
\[\sum\limits_{\varrho} g_\varrho \chi^{(\lambda)}_\varrho \chi^{(\mu)}_{\varrho'} = g \sum\limits_{\varkappa} r_{\varkappa\lambda} r_{\varkappa\mu}. \tag{12.}\]
Nun ist aber, wenn \(R\) alle Elemente von \(\mathfrak{H}\) durchläuft,
\[\sum\limits_{R} \chi^{(\lambda)}(R^{-1})\chi^{(\lambda)}(R) = h.\]
Da \(\chi(R)\) und \(\chi(R^{-1})\) conjugirte complexe Grössen sind, so ist ihr Product eine reelle positive Grösse. Mithin ist
\[\sum\limits_{\varkappa} r^2_{\varkappa\lambda} \leq \frac{h}{g}. \tag{13.}\]

Setzt man aber in \Go{de-q-F94-1-11}{(11.)} \(\mu = \lambda\) und summirt dann nach \(\lambda\), so erhält man
\[\sum\limits_{\varkappa, \lambda} r^2_{\varkappa\lambda} = \sum\limits_{\lambda} \frac{hg_\lambda}{gh_\lambda}, \tag{14.}\]
wo rechts über die \(l\) Classen von \(\mathfrak{H}\) zu summiren ist. Mit \(g\) multiplicirt ist diese Zahl gleich der Anzahl der Lösungen der Gleichung \(QR = RQ\), falls \(Q\) die \(g\) Elemente von \(\mathfrak{G}\), und \(R\) die \(h\) Elemente von \(\mathfrak{H}\) durchläuft.

Sind \(\mathfrak{G}\) und \(\mathfrak{G}'\) zwei Untergruppen von \(\mathfrak{H}\), so mögen die Zahlen, die für die Gruppe \(\mathfrak{G}\) mit \(g,\penalty300  g_\varrho,\penalty300  r_{\varkappa\lambda}\) bezeichnet worden sind, für die Gruppe \(\mathfrak{G}'\) mit \(g',\penalty300  g'_\varrho,\penalty300  r'_{\varkappa\lambda}\) bezeichnet werden. Dann ist nach (2.)\Sic{f464}
\[gg' \sum\limits_{\lambda} r_\lambda r'_\lambda = \sum\limits_{\varrho, \sigma} g_\varrho g'_\sigma \left(\sum\limits_{\lambda} \chi^{(\lambda)}_\varrho \chi^{(\lambda)}_\sigma\right).\]
Die letzte nach \(\lambda\) genommene Summe ist Null, ausser wenn \((\sigma) = (\varrho')\) ist, dann aber gleich \(\frac{h}{h_\varrho}\). Mithin ist\NFolio{F94}{505}
\[gg' \sum\limits_{\lambda} r_\lambda r'_\lambda = h \sum\limits_{\varrho} \frac{g_\varrho g'_\varrho}{h_\varrho}.\]

In meiner Arbeit \emph{\Go{de-F34}{Über die Congruenz nach einem aus zwei endlichen Gruppen gebildeten Doppelmodul}}, \textsc{Crelle}'s Journal Bd. 101, habe ich \Go{de-F34-s2}{§ 2}, \Go{de-q-F34-2-8}{(8.)} für die Anzahl \((\mathfrak{H} : \mathfrak{G}, \mathfrak{G}')\) der Classen, worin die Elemente von \(\mathfrak{H}\) nach dem Doppelmodul \((\mathfrak{G}, \mathfrak{G}')\) zerfallen, die Relation aufgestellt\FA{q-F94-1-15}
\[\frac{gg'}{h}(\mathfrak{H} : \mathfrak{G}, \mathfrak{G}') = \sum\limits_{\varrho} \frac{g_\varrho g'_\varrho}{h_\varrho}. \tag{15.}\]
Daraus ergiebt sich die Formel\FA{q-F94-1-16}
\[\sum\limits_{\lambda} r_\lambda r'_\lambda = (\mathfrak{H} : \mathfrak{G}, \mathfrak{G}'), \qquad \sum\limits_{\lambda} r^2_\lambda = (\mathfrak{H} : \mathfrak{G}, \mathfrak{G}). \tag{16.}\]

Setzt man alle Variabelen \(x_R = 0\), deren Index \(R\) nicht in \(\mathfrak{G}'\) enthalten ist, so enthält \(\Phi_\lambda\) den Factor \(\Psi_0'^{r'_\lambda}\). Ist \(\mathfrak{G}'\) eine Untergruppe von \(\mathfrak{G}\), so kann man jene Werthe in dem Ausdruck \Go{de-q-F94-1-2}{(2.)} von \(\Phi_\lambda\) einsetzen, dann geht \(\Psi_0^{r_\lambda}\) in \(\Psi_0'^{r_\lambda}\) über. Folglich ist
\[r'_\lambda \geq r_\lambda, \text{ wenn } \mathfrak{G}' < \mathfrak{G} \tag{17.}\]
ist, d. h. wenn \(\mathfrak{G}'\) in \(\mathfrak{G}\) enthalten ist.

Ist \(g < h\), so giebt es in \(\mathfrak{H}\) stets Classen, von denen kein Element in \(\mathfrak{G}\) enthalten ist. Denn unter der Voraussetzung \Go{de-q-F94-1-10}{(10.)} sind \(A_\nu\mathfrak{G}A_\nu^{-1} = \mathfrak{G}_\nu\) die \(n\) mit \(\mathfrak{G}\) conjugirten Gruppen, die nicht verschieden zu sein brauchen. Sei \(t_\mu\) die Anzahl der Elemente von \(\mathfrak{H}\), die in genau \(\mu\) dieser \(n\) Gruppen enthalten sind. Dann ist
\[t_0 + t_1 + t_2 + \cdots + t_n = h.\]
Andererseits enthält der Complex \(\mathfrak{G}_0 + \mathfrak{G}_1 + \cdots + \mathfrak{G}_{n-1}\) \(gn = h\) Elemente, falls man die mehrfach vorkommenden auch mehrfach zählt, also jedes der \(t_\mu\) Elemente, die in genau \(\mu\) jener \(n\) Gruppen vorkommen, \(\mu\)-fach. Demnach ist
\[t_1 + 2t_2 + \cdots + nt_n = h\]
und folglich
\[t_0 = t_2 + 2t_3 + \cdots + (n-1)t_n.\]
Da das Hauptelement \(E\) in allen \(n\) Gruppen vorkommt, so ist \(t_n > 0\). Ist also \(n > 1\), so ist \(t_0 > 0\). Ist \(R\) eins dieser \(t_0\) Elemente, und durchläuft \(H\) die \(h\) Elemente von \(\mathfrak{H}\), so kommt \(R\) in keiner der Gruppen \(H\mathfrak{G}H^{-1}\) vor, also ist keins der mit \(R\) conjugirten Elemente \(H^{-1}RH\) in \(\mathfrak{G}\) enthalten. Nach Gleichung \Go{de-q-F94-1-5}{(5.)} ist daher
\[\sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = 0.\]
Ist also \(k \geq l\), so verschwinden in der Matrix
\[r_{\varkappa\lambda} \qquad (\varkappa = 0, 1, \cdots k-1; \lambda = 0, 1, \cdots l-1) \tag{18.}\]
alle Determinanten \(l^{\text{ten}}\) Grades.

\NFolio{F94}{506}\Head{\SecMark{F94-s2}{§ 2}§ 2.}
Die \(kl\) Zahlen \(r_{\varkappa\lambda}\) lassen sich näher bestimmen, wenn \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{H}\) ist. Für diesen Fall habe ich, \emph{Gruppencharaktere} \Go{de-F91-s7}{§ 7}, folgende Sätze entwickelt: Sei \(S\) ein festes Element von \(\mathfrak{H}\), und \(P\) ein veränderliches Element von \(\mathfrak{G}\). Da \(S^{-1}\mathfrak{G}S = \mathfrak{G}\) ist, so durchläuft \(S^{-1}PS\) gleichzeitig mit \(P\) die \(g\) Elemente von \(\mathfrak{G}\). Setzt man \(\psi^{(\varkappa)}(S^{-1}PS) = \psi^{(\varkappa')}(P)\), so ist \(\psi^{(\varkappa')}(P)\) ein Charakter von \(\mathfrak{G}\). Ist er von \(\psi^{(\varkappa)}(P)\) verschieden, so nenne ich ihn zu \(\psi^{(\varkappa)}(P)\) \emph{conjugirt} (in Bezug auf \(\mathfrak{H}\)). Conjugirte Charaktere haben denselben Grad \(e_\varkappa = e_{\varkappa'}\) und unterscheiden sich nur durch die Anordnung ihrer Werthe. Sei \(s_\varkappa = s_{\varkappa'} = \cdots\) die Anzahl der verschiedenen Charaktere von \(\mathfrak{G}\), die mit \(\psi^{(\varkappa)}\) und folglich auch unter einander conjugirt sind. Jedem Charakter \(\psi^{(\varkappa)}\) von \(\mathfrak{G}\) entsprechen ein oder mehrere Charaktere \(\chi^{(\lambda)},\penalty300  \chi^{(\lambda')},\penalty300  \cdots\) von \(\mathfrak{H}\), so dass\FA{q-F94-2-1}
\[\psi^{(\varkappa)}(P) + \psi^{(\varkappa')}(P) + \cdots = \frac{s_\varkappa e_\varkappa}{f_\lambda} \chi^{(\lambda)}(P) = \frac{s_\varkappa e_\varkappa}{f_{\lambda'}} \chi^{(\lambda')}(P) = \cdots \tag{1.}\]
ist für alle \(g\) Elemente \(P\) von \(\mathfrak{G}\). Umgekehrt entspricht jedem Charakter \(\chi^{(\lambda)}\) von \(\mathfrak{H}\) mindestens ein Charakter \(\psi^{(\varkappa)}\) von \(\mathfrak{G}\), so dass die Gleichung \Go{de-q-F94-2-1}{(1.)} erfüllt wird, und wenn ihm mehrere entsprechen, so sind je zwei derselben conjugirt. Ist \(\chi^{(\lambda)}\) gegeben, so sind \(\chi^{(\lambda')},\penalty300  \chi^{(\lambda'')},\penalty300  \cdots\) dadurch bestimmt, dass die \(g\) Werthe \(\chi^{(\lambda')}(P)\) den \(g\) Werthen \(\chi^{(\lambda)}(P)\) proportional sind. Durchläuft \(R\) die \(h\) Elemente von \(\mathfrak{H}\), und sind \(\chi^{(\lambda)}\) und \(\chi^{(\mu)}\) verschiedene Charaktere, so können nach \emph{Gruppencharaktere} \Go{de-F91-s3}{§ 3} die \(h\) Werthe \(\chi^{(\lambda)}(R)\) den \(h\) Werthen \(\chi^{(\mu)}(R)\) nicht proportional sein.

Setzt man nun den Ausdruck \Go{de-q-F94-2-1}{(1.)} für \(\chi^{(\lambda)}(P)\) in die Formel \Go{de-q-F94-1-3}{(3.)}, \Go{de-F94-s1}{§ 1} ein, so erkennt man, dass stets \(r_{\varkappa\lambda} = 0\) ist, ausser wenn sich \(\psi^{(\varkappa)}\) und \(\chi^{(\lambda)}\) entsprechen. In diesem Falle aber ist
\[r_{\varkappa\lambda} = r_{\varkappa'\lambda} = \cdots = \frac{f_\lambda}{s_\varkappa e_\varkappa} \tag{2.}\]
von Null verschieden, wo \(\psi^{(\varkappa)},\penalty300  \psi^{(\varkappa')},\penalty300  \cdots\) die \(s_\varkappa\) unter einander conjugirten, dem \(\chi^{(\lambda)}\) entsprechenden Charaktere von \(\mathfrak{G}\) sind. Demnach reducirt sich die Gleichung \Go{de-q-F94-1-2}{(2.)}, \Go{de-F94-s1}{§ 1} auf
\[\Phi_\lambda = (\Psi_\varkappa \Psi_{\varkappa'} \cdots)^{\frac{f_\lambda}{s_\varkappa e_\varkappa}} \tag{3.}\]
und aus \Go{de-q-F94-1-6}{(6.)}, \Go{de-F94-s1}{§ 1} folgt\FA{q-F94-2-4}
\[f^2_\lambda + f^2_{\lambda'} + \cdots = ns_\varkappa e^2_\varkappa, \qquad r^2_{\varkappa\lambda} + r^2_{\varkappa\lambda'} + \cdots = \frac{n}{s_\varkappa}. \tag{4.}\]

Folglich ist \(f_\lambda\) durch \(s_\varkappa e_\varkappa\) theilbar, und der Quotient \(\frac{f_\lambda}{s_\varkappa e_\varkappa}\) ist ein gemeinsamer Divisor der \(g\) ganzen algebraischen Zahlen \(\chi^{(\lambda)}(P)\). Dass \(n\) durch \(s_\varkappa\) theilbar ist, habe ich schon \emph{Gruppencharaktere} \Go{de-F91-s7}{§ 7} gezeigt.

\NFolio{F94}{507}Ist \(R\) nicht in \(\mathfrak{G}\) enthalten, so gehört auch kein mit \(R\) conjugirtes Element \(P\) der Gruppe \(\mathfrak{G}\) an. Mithin folgt aus \Go{de-q-F94-1-5}{(5.)}, \Go{de-F94-s1}{§ 1}
\[f_\lambda \chi^{(\lambda)}(R) + f_{\lambda'} \chi^{(\lambda')}(R) + \cdots = 0, \tag{5.}\]
wenn \(R\) nicht in \(\mathfrak{G}\) enthalten ist.

\Head{\SecMark{F94-s3}{§ 3}§ 3.}
Wir sind von den \(l\) Primfactoren \(\Phi\) der Determinante \(\Theta\) der Gruppe \(\mathfrak{H}\) zu den \(k\) Primfactoren \(\Psi\) der Determinante \(\Eta\) der Untergruppe \(\mathfrak{G}\) gelangt, indem wir alle Variabelen \(x_R = 0\) setzten, deren Index \(R\) ein in \(\mathfrak{G}\) nicht enthaltenes Element von \(\mathfrak{H}\) ist. Ich will jetzt zeigen, wie man durch eine andere Construction von den \(k\) Functionen \(\Psi\) zu den \(l\) Functionen \(\Phi\) aufsteigen kann.

Sei \(X\) eine zur Gruppe \(\mathfrak{G}\) gehörige Matrix des Grades \(e\). Ihre Elemente sind lineare Functionen der \(g\) Variabelen \(x_P\), und ihre Determinante verschwindet nicht identisch. Sie ist durch folgende Eigenschaft charakterisirt: Ersetzt man \(x_P\) durch \(y_P\) oder \(z_P\), so möge \(X\) in \(Y\) oder \(Z\) übergehen. Ist dann
\[z_Q = \sum\limits_{P} x_{P^{-1}} y_{PQ},\]
so ist \(Z = XY\). Ersetzt man in \(X\) jede der \(g\) Variabelen \(x_P\) durch \(x_{APB^{-1}}\), wo \(A\) und \(B\) zwei Elemente von \(\mathfrak{H}\) sind, so erhält man eine Matrix, die ich mit \(X_{A, B}\) bezeichne. Die \(n\) Elemente \(A_0,\penalty300  A_1,\penalty300  \cdots A_{n-1}\) mögen ein vollständiges Restsystem von \(\mathfrak{H} \pmod{\mathfrak{G}}\) bilden, so dass\FA{q-F94-3-1}
\[\mathfrak{H} = A_0\mathfrak{G} + A_1\mathfrak{G} + \cdots + A_{n-1}\mathfrak{G} = \mathfrak{G}A_0^{-1} + \mathfrak{G}A_1^{-1} + \cdots + \mathfrak{G}A_{n-1}^{-1}. \tag{1.}\]
Dann betrachte ich die \(n^2\) Matrizen \(e^{\text{ten}}\) Grades, die man aus \(X_{A, B}\) erhält, indem man für \(A\) und \(B\) jedes der \(n\) Elemente \(A_0,\penalty300  A_1,\penalty300  \cdots A_{n-1}\) setzt, und bilde aus ihnen eine Matrix \(ne^{\text{ten}}\) Grades \((X_{A, B})\). Ersetzt man \(x_R\) durch \(y_R\) oder \(z_R\), so gehe \(X_{A, B}\) in \(Y_{A, B}\) oder \(Z_{A, B}\) über. Sind \(A\), \(B\) und \(N\) Elemente von \(\mathfrak{H}\), so geht die Matrix \(X_{A, N}Y_{N, B}\) aus \(X\) hervor, indem man \(x_Q\) durch
\[\sum\limits_{P} x_{AP^{-1}N^{-1}} y_{NPQB^{-1}}\]
ersetzt. Hier sind \(P\) und \(Q\) wie oben Elemente von \(\mathfrak{G}\). Nun sind die Elemente von \(X\) lineare Functionen der \(g\) Variabelen \(x_Q\). Daher gehen die Elemente der Matrix
\[\sum\limits_{N} X_{A, N}Y_{N, B} \qquad (N = A_0, A_1, \cdots A_{n-1})\]
aus \(X\) hervor, indem man \(x_Q\) durch
\[\sum\limits_{N, P} x_{AP^{-1}N^{-1}} y_{NPQB^{-1}} = \sum\limits_{R} x_{AR^{-1}} y_{RQB^{-1}}\] \NFolio{F94}{508}ersetzt. Durchläuft \(P\) die \(g\) Elemente von \(\mathfrak{G}\) und \(N\) die \(n\) Elemente \(A_0,\penalty300  A_1,\penalty300  \cdots A_{n-1}\), so durchläuft \(R = NP\) nach \Go{de-q-F94-3-1}{(1.)} die \(gn = h\) verschiedenen Elemente von \(\mathfrak{H}\). Setzt man also jetzt, wenn \(R\) und \(S\) Elemente von \(\mathfrak{H}\) sind,
\[z_S = \sum\limits_{R} x_{R^{-1}} y_{RS},\]
so ist die letzte Summe gleich \(z_{AQB^{-1}}\), und mithin ist
\[\sum\limits_{N} X_{A, N}Y_{N, B} = Z_{A, B}\]
oder
\[(X_{A, B})(Y_{A, B}) = (Z_{A, B}).\]
Folglich ist \((X_{A, B})\) eine zur Gruppe \(\mathfrak{H}\) gehörige Matrix des Grades \(ne\), und daher ist ihre Determinante ein Product von Primfactoren der Gruppendeterminante \(\Theta\)\FA{q-F94-3-2}
\[|(X_{A, B})| = \prod\limits_{\lambda} \Phi_\lambda^{r_\lambda}. \tag{2.}\]
In jeder zu einer Gruppe gehörigen Matrix ist \(x_E\) mit der Hauptmatrix multiplicirt. Ersetzt man also darin \(x_E\) durch \(x_E + u\), so tritt nur zu jedem Elemente der Diagonale das Glied \(u\) hinzu. Daher ist der Coefficient von \(u^{ne-1}\) in der Determinante \(ne^{\text{ten}}\) Grades \Go{de-q-F94-3-2}{(2.)} gleich der Summe der Diagonalelemente.

Ist \(\Psi(x)\) ein Primfactor \(e^{\text{ten}}\) Grades von \(\Eta\), so kann man eine zu \(\mathfrak{G}\) gehörige Matrix \(X\) finden, deren Determinante gleich \(\Psi(x)\) ist (\emph{\Go{de-F93}{Über die Darstellung der endlichen Gruppen durch lineare Substitutionen}}, Sitzungsberichte 1897). Der Coefficient von \(u^{e-1}\) in \(\Psi(x+u\varepsilon)\) ist \(\sum\limits_{P} \psi(P)x_P\). Für die Matrix \(X_{N, N}\) ist daher die Summe der Diagonalelemente gleich
\[\sum\limits_{P} \psi(P)x_{NPN^{-1}} = \sum\limits_{R} \psi(N^{-1}RN)x_R.\]
Hier können \(P\) und \(R = NPN^{-1}\) alle Elemente von \(\mathfrak{H}\) durchlaufen, wenn man wie oben festsetzt, dass \(\psi(R) = 0\) ist, wenn \(R\) der Gruppe \(\mathfrak{G}\) nicht angehört. Durch Vergleichung der Coefficienten von \(u^{ne-1}\) in der Gleichung \Go{de-q-F94-3-2}{(2.)} erhält man daher, wenn \(r_\lambda = r_{\varkappa\lambda}\) für \(\Psi = \Psi_\varkappa\) gesetzt wird,
\[\sum\limits_{N} \psi^{(\varkappa)}(N^{-1}RN) = \sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R). \tag{3.}\]

Ist \(P\) ein Element von \(\mathfrak{G}\), so ist \(\psi(P^{-1}SP) = \psi(S)\). Ist nämlich \(S\) ein Element von \(\mathfrak{G}\), so ist dies die Gleichung \emph{Gruppencharaktere} \Go{de-F91-s5}{§ 5}, \Go{de-q-F91-5-2}{(2.)}. Ist aber \(S\) nicht in \(\mathfrak{G}\) enthalten, so gehört auch \(P^{-1}SP\) nicht der Gruppe \(\mathfrak{G}\) an und beide Seiten der Gleichung sind Null. Daher ist
\[g \sum\limits_{N} \psi(N^{-1}RN) = \sum\limits_{N, P} \psi(P^{-1}N^{-1}RNP) = \sum\limits_{S} \psi(S^{-1}RS),\] \NFolio{F94}{509}wo \(S = NP\) die \(h\) Elemente von \(\mathfrak{H}\) durchläuft, also
\[g \sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = \sum\limits_{S} \psi^{(\varkappa)}(S^{-1}RS). \tag{4.}\]
Ist \(R\) ein Element der \(\varrho^{\text{ten}}\) Classe in \(\mathfrak{H}\), so stellt \(S^{-1}RS\) jedes der \(h_\varrho\) verschiedenen Elemente dieser Classe \(\frac{h}{h_\varrho}\) Mal dar. Mithin ist
\[\sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = \frac{h}{gh_\varrho} \sum\limits_{(\varrho)} \psi^{(\varkappa)}(P), \tag{5.}\]
wo \(P\) die \(h_\varrho\) Elemente der \(\varrho^{\text{ten}}\) Classe durchläuft, oder auch nur die unter ihnen, die in \(\mathfrak{G}\) enthalten sind. Da die \(kl\) Zahlen \(r_{\varkappa\lambda}\) durch diese Gleichungen vollständig bestimmt sind, so sind sie mit den in den Gleichungen
\[\Phi_\lambda = \prod\limits_{\varkappa} \Psi_\varkappa^{r_{\varkappa\lambda}} \tag{6.}\]
auftretenden Exponenten identisch. In Folge der Ungleichheiten \Go{de-q-F94-1-7}{(7.)} \Go{de-F94-s1}{§ 1} ist die \(e_\varkappa^{\text{te}}\) Potenz des Ausdrucks
\[|(X^{(\varkappa)}_{A, B})| = \prod\limits_{\lambda} \Phi_\lambda^{r_{\varkappa\lambda}} \tag{7.}\]
ein Divisor der Gruppendeterminante \(\Theta\).

Ist \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{H}\), so wird unter Anwendung der obigen Bezeichnungen
\[|(X^{(\varkappa)}_{A, B})|^{s_\varkappa e_\varkappa} = \Phi_\lambda^{f_\lambda} \Phi_\lambda^{f_{\lambda'}} \cdots,\text{\Sic{f465}} \tag{8.}\]
also ein Divisor von \(\Theta\), der zu dem complementären Divisor theilerfremd ist.

\Head{\SecMark{F94-s4}{§ 4}§ 4.}
In dem besonders bemerkenswerthen Falle \(\varkappa = 0\) setze ich zur Vereinfachung der Darstellung, wenn
\[\mathfrak{A} = P + Q + R + \cdots\]
ein Complex von Elementen ist,
\[x_{\mathfrak{A}} = x_P + x_Q + x_R + \cdots. \tag{1.}\]
Dann ist die Matrix des \(n^{\text{ten}}\) Grades\FA{q-F94-4-2}
\[(x_{A\mathfrak{G}B^{-1}}) \qquad (A, B = A_0, A_1, \cdots A_{n-1}) \tag{2.}\]
eine zu \(\mathfrak{H}\) gehörige Matrix, und ihre Determinante ist
\[|x_{A\mathfrak{G}B^{-1}}| = \prod\limits_{\lambda} \Phi_\lambda^{r_\lambda}. \tag{3.}\]
Jeder zu \(\mathfrak{H}\) gehörigen Matrix entspricht eine Darstellung der Gruppe \(\mathfrak{H}\) oder einer mit \(\mathfrak{H}\) meroedrisch isomorphen Gruppe durch lineare Substitutionen. Der Matrix \Go{de-q-F94-4-2}{(2.)} entspricht die Darstellung einer mit \(\mathfrak{H}\) \NFolio{F94}{510}isomorphen Gruppe durch Permutationen von \(n\) Symbolen, die ich in meiner Arbeit \emph{\Go{de-F45}{Über endliche Gruppen}} \Go{de-F45-s4}{§ 4} (Sitzungsberichte 1895) entwickelt habe.

Ist \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{H}\), so ist, da \(e_0 = s_0 = 1\) ist,
\[|x_{AB^{-1}\mathfrak{G}}| = \prod\limits_{\lambda} \Phi_\lambda^{r_\lambda} = \Phi_\nu^{f_\nu} \Phi_{\nu'}^{f_{\nu'}} \cdots, \tag{4.}\]
wo \(\chi^{(\nu)},\penalty300  \chi^{(\nu')},\penalty300  \cdots\) die Charaktere von \(\mathfrak{H}\) sind, die dem Charakter \(\psi^{(0)}\) von \(\mathfrak{G}\) entsprechen. Die linke Seite ist die Determinante der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\), die ich \emph{Darstellung} \Go{de-F94-s1}{§ 1} betrachtet habe. Auch dort habe ich gezeigt, dass die von Null verschiedenen Exponenten \(r_\lambda\) gleich \(f_\lambda\) sind. Aus jener Gleichung ergiebt sich noch eine bemerkenswerthe Folgerung: Die Indices \(\lambda = \nu,\penalty300  \nu',\penalty300  \cdots\) sind dadurch charakterisirt, dass \(\chi^{(\lambda)}(P)\) für alle \(g\) Elemente \(P\) der Gruppe \(\mathfrak{G}\) denselben Werth hat. Da aber die linke Seite die \(h\) Grössen \(x_R\) nur in den \(n\) linearen Verbindungen \(x_{N\mathfrak{G}}\) enthält, so gilt dasselbe von jeder der Primfunctionen \(\Phi_\nu,\penalty300  \Phi_{\nu'},\penalty300  \cdots\), und folglich hat auch, wenn \(N\) ein festes Element von \(\mathfrak{H}\) und \(P\) ein veränderliches Element von \(\mathfrak{G}\) ist, \(\chi^{(\lambda)}(NP)\) für alle \(g\) Elemente \(P\) von \(\mathfrak{G}\) denselben Werth. Demnach ergiebt sich der Satz:

I. \emph{Damit ein Charakter von \(\mathfrak{H}\) zu der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\) gehöre, ist nothwendig und hinreichend, dass er für alle Elemente von \(\mathfrak{G}\) denselben Werth hat. Dann hat er auch gleiche Werthe für je zwei Elemente von \(\mathfrak{H}\), die mod. \(\mathfrak{G}\) aequivalent sind.}

Man kann diesen Satz auch aus der Formel (\emph{Gruppencharaktere} \Go{de-F91-s5}{§ 5}) ableiten\FA{q-F94-4-5}
\[h_\beta \chi(A)\chi(B) = f \sum\limits_{(\beta)} \chi(AS), \tag{5.}\]
worin \(S\) die \(h_\beta\) mit \(B\) conjugirten Elemente durchläuft. Da mithin \(\chi(S) = \chi(B)\) ist, so kann man diese Gleichung auch in der Form
\[\chi(R) \sum\limits_{(\beta)} \chi(S) = f \sum\limits_{(\beta)} \chi(RS)\]
schreiben. Ist \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{H}\), so enthält sie entweder kein Element der \(\beta^{\text{ten}}\) Classe oder alle. Setzt man für \((\beta)\) der Reihe nach sämmtliche Classen, deren Elemente in \(\mathfrak{G}\) enthalten sind, so findet man durch Summation der entsprechenden Gleichungen
\[\chi(R) \sum \chi(P) = f \sum \chi(P'),\]
wo \(P\) die Elemente der Gruppe \(\mathfrak{G}\) durchläuft, und \(P'\) die des Complexes \(R\mathfrak{G}\). Ist daher \(\sum \chi(P) = 0\), so ist auch für jedes Element \(R\) von \(\mathfrak{H}\) \(\sum \chi(P') = 0\). Ist ferner \(S \sim R \pmod{\mathfrak{G}}\), so ist \(R\mathfrak{G} = S\mathfrak{G}\) und folglich auch
\[\chi(S) \sum \chi(P) = f \sum \chi(P'),\] \NFolio{F94}{511}wo \(P'\) dieselben Elemente durchläuft, wie oben. Wenn also \(\sum \chi(P)\) von Null verschieden ist, so muss sein\FA{q-F94-4-6}
\[\chi(R) = \chi(S), \quad \text{falls} \quad R \sim S \pmod{\mathfrak{G}}. \tag{6.}\]
Der letzte Fall tritt sicher ein, wenn die \(g\) Werthe \(\chi(P)\) alle einander gleich, also alle gleich \(\chi(E) = f\) sind. Dann gehört demnach der Charakter \(\chi = \chi^{(\nu)}\) zur Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\), die Function \(\Phi_\nu\) enthält die \(h\) Variabelen \(x_R\) nur in den \(n\) linearen Verbindungen \(x_{N\mathfrak{G}}\) und wird bis auf einen Zahlenfactor dem entsprechenden Primfactor der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\) gleich, wenn man darin setzt\FA{q-F94-4-7}
\[x_R = x_S, \quad \text{falls} \quad R \sim S \pmod{\mathfrak{G}}. \tag{7.}\]
Gehört aber der Charakter \(\chi = \chi^{(\lambda)}\) nicht zur Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\), so ist die Gleichung \Go{de-q-F94-4-6}{(6.)} nicht für je zwei aequivalente Elemente erfüllt, daher ist \(\sum \chi(P) = 0\) und folglich auch für jedes Element \(N\) von \(\mathfrak{H}\)
\[\sum\limits_{P} \chi(NP) = 0. \tag{8.}\]

Der Satz I lässt sich theilweise umkehren. Aus der Formel \Go{de-q-F94-4-5}{(5.)} ergiebt sich, wenn \(\chi(A) = \chi(B) = f\) ist, die Gleichung
\[h_\beta f = \sum \chi(AS).\]
Da \(\chi(R)\) eine Summe von \(f\) Einheitswurzeln ist, so ist die rechte Seite eine Summe von \(h_\beta f\) Einheitswurzeln. Eine solche Summe kann aber nur dann gleich \(h_\beta f\) sein, wenn jedes Glied gleich \(1\) ist. Mithin ist \(\chi(AS) = f\). Ist also \(\chi(A) = f\) und \(\chi(B) = f\), so ist auch \(\chi(AB) = f\). Folglich bilden alle Elemente \(R\) von \(\mathfrak{H}\), für die \(\chi(R) = f\) ist, eine Gruppe \(\mathfrak{G}\). Enthält diese das Element \(B\), so enthält sie auch alle mit \(B\) conjugirten Elemente \(S\), weil \(\chi(S) = \chi(B)\) ist. Daher ist \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{H}\).

II. \emph{Ist \(\chi(R)\) ein Charakter \(f^{\text{ten}}\) Grades der Gruppe \(\mathfrak{H}\), so bilden alle Elemente \(R\) von \(\mathfrak{H}\), für die \(\chi(R) = f\) ist, eine invariante Untergruppe \(\mathfrak{G}\) von \(\mathfrak{H}\), und der Charakter \(\chi\) gehört zu der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\).}

Mit Hülfe dieser beiden Sätze kann man, wenn die Charaktere einer Gruppe bekannt sind, ihre invarianten Untergruppen sämmtlich angeben. Dies Verfahren ist in dem speciellen Falle, wo \(\mathfrak{H}\) eine commutative Gruppe ist, schon von \textsc{Weber} angegeben.

Unter den \(h\) linearen Functionen
\[\frac{h}{f} \xi_R = \sum\limits_{S} \chi(S)x_{RS}\]
sind \(f^2\) unter einander unabhängige, und durch diese \(f^2\) Verbindungen der \(h\) Variabelen \(x_R\) lässt sich \(\Phi\) ausdrücken. Durchläuft \(P\) die \(g\) Elemente \NFolio{F94}{512}von \(\mathfrak{G}\) und \(N\) ein vollständiges Restsystem von \(\mathfrak{H} \pmod{\mathfrak{G}}\), so durchläuft \(S = NP\) die \(h\) Elemente von \(\mathfrak{H}\). Daher ist
\[\frac{h}{f} \xi_R = \sum\limits_{N, P} \chi(NP)x_{RNP},\]
und folglich ist \(\xi_R = 0\), wenn die Voraussetzung \Go{de-q-F94-4-7}{(7.)} gemacht wird. Wird \(\Phi\) auf irgend eine Art als Function von \(f^2\) unabhängigen Variabelen dargestellt, so sind diese lineare Verbindungen der Variabelen \(\xi_R\) und haben daher dieselbe Eigenschaft. Es gilt also der Satz:

III. \emph{Ist \(\Phi\) ein Primfactor \(f^{\text{ten}}\) Grades von der Determinante der Gruppe \(\mathfrak{H}\), ist \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{H}\), und setzt man in \(\Phi\) stets \(x_R = x_S\), falls \(R \sim S \pmod{\mathfrak{G}}\) ist, so wird die Function \(\Phi\), falls ihr Charakter \(\chi\) zu \(\frac{\mathfrak{H}}{\mathfrak{G}}\) gehört, einem Primfactor dieser Gruppe gleich; wenn aber \(\chi\) nicht zu \(\frac{\mathfrak{H}}{\mathfrak{G}}\) gehört, so verschwindet jede der \(f^2\) unabhängigen Variabelen, durch die sich \(\Phi\) darstellen lässt.}

Bringt man nun die Gruppenmatrix \(X\) auf die reducirte Form \(L^{-1}XL\) (\emph{Darstellung}, \Go{de-F94-s5}{§ 5}), so geht diese durch die Annahme \Go{de-q-F94-4-7}{(7.)} in die reducirte Form der Matrix der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\) über, der Rang von \(L^{-1}XL\) wird \(\frac{h}{g} = n\), und von ihren Unterdeterminanten des Grades \(n\) ist nur eine von Null verschieden. Folglich wird auch der Rang der Gruppenmatrix \(X\) gleich \(n\) und jede Unterdeterminante \(n^{\text{ten}}\) Grades von \(X\) wird bis auf einen constanten Factor gleich der Determinante der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\).

\Head{\SecMark{F94-s5}{§ 5}§ 5.}
Die Formel \Go{de-q-F94-1-5}{(5.)}, \Go{de-F94-s1}{§ 1} und die darin enthaltene Formel \Go{de-q-F94-1-9}{(9.)}, \Go{de-F94-s1}{§ 1}
\[\sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = \frac{h}{gh_\varrho} \sum\limits_{(\varrho)} \psi^{(\varkappa)}(P), \qquad \sum\limits_{\lambda} r_\lambda \chi^{(\lambda)}_\varrho = \frac{hg_\varrho}{gh_\varrho} \tag{1.}\]
sind besonders dazu geeignet, aus den Charakteren der Untergruppe \(\mathfrak{G}\), Charaktere der Gruppe \(\mathfrak{H}\) abzuleiten. Mit Hülfe der letzteren Formel ist es mir, wie ich bei einer anderen Gelegenheit darlegen will, gelungen, die Charaktere der symmetrischen Gruppe des Grades \(n\) allgemein zu bestimmen. Eine besonders einfache Anwendung dieser Gleichung bildet der folgende Satz:

\emph{Enthält die Gruppe \(\mathfrak{H}\) der Ordnung \(h\) die Gruppe \(\mathfrak{G}\) der Ordnung \(g\), besteht die \(\varrho^{\text{te}}\) Classe conjugirter Elemente in \(\mathfrak{H}\) aus \(h_\varrho\) Elementen, und gehören davon \(g_\varrho\) der Gruppe \(\mathfrak{G}\) an, so besteht die nothwendige und hinreichende Bedingung dafür, dass die Grössen}\FA{q-F94-5-1b}
\[\chi_\varrho = \frac{hg_\varrho}{gh_\varrho} - 1 \tag{1.}\] \NFolio{F94}{513}\emph{einen Charakter von \(\mathfrak{H}\) bilden, darin, dass die Anzahl der Classen, worin die Elemente von \(\mathfrak{H}\) nach dem Doppelmodul \((\mathfrak{G}, \mathfrak{G})\) zerfallen, gleich \Sperr{zwei} ist.}

Ist \(\chi_\varrho\) ein Charakter, so ist\FA{q-F94-5-2}
\[\sum\limits_{\varrho} h_\varrho \chi_\varrho \chi_{\varrho'} = h, \tag{2.}\]
also
\[\sum\limits_{\varrho} h_\varrho \left(\frac{hg_\varrho}{gh_\varrho} - 1\right)^2 = h, \qquad \sum\limits_{\varrho} \frac{g_\varrho^2}{h_\varrho} = 2\,\frac{g^2}{h}.\]
Nach der Formel \Go{de-q-F94-1-15}{(15.)}, \Go{de-F94-s1}{§ 1} ist folglich\FA{q-F94-5-3}
\[(\mathfrak{H} : \mathfrak{G}, \mathfrak{G}) = 2. \tag{3.}\]

Das Hauptelement \(E\) repraesentirt (modd. \(\mathfrak{G}, \mathfrak{G}\)) den Complex \(\mathfrak{G}E\mathfrak{G} = \mathfrak{G}\). Ist \(L\) ein Element von \(\mathfrak{H}\), das nicht in \(\mathfrak{G}\) enthalten ist, so bilden die mit \(L\) aequivalenten Elemente von \(\mathfrak{H}\) den Complex \(\mathfrak{G}L\mathfrak{G}\). Da \((\mathfrak{H} : \mathfrak{G}, \mathfrak{G}) = 2\) ist, so ist folglich\FA{q-F94-5-4}
\[\mathfrak{H} = \mathfrak{G} + \mathfrak{G}L\mathfrak{G}. \tag{4.}\]
Zerlegt man also \(\mathfrak{H} \pmod{\mathfrak{G}}\) in \(n\) verschiedene Complexe
\[\mathfrak{H} = \mathfrak{G} + P\mathfrak{G} + \mathfrak{Q}\mathfrak{G} + R\mathfrak{G} + \cdots,\text{\Sic{f466}}\]
so giebt es in \(\mathfrak{G}\) ein solches Element \(G\), dass \(G(P\mathfrak{G}) = \mathfrak{Q}\mathfrak{G}\)\Sic{f467} ist

Endlich kann man die gefundene Bedingung auch so ausdrücken: Ist \(\mathfrak{D}\) der grösste gemeinsame Divisor aller mit \(\mathfrak{G}\) conjugirten Untergruppen von \(\mathfrak{H}\), so lässt sich immer \(\frac{\mathfrak{H}}{\mathfrak{D}}\) als transitive Gruppe von Permutationen von \(n\) Symbolen in der Art darstellen, dass die Untergruppe \(\frac{\mathfrak{G}}{\mathfrak{D}}\) von allen Permutationen gebildet wird, die ein bestimmtes Symbol ungeändert lassen. Die obige Bedingung besteht nun darin, dass diese Gruppe von Permutationen zweifach transitiv ist. Wird die dem Elemente \(R\) entsprechende Permutation in ihre cyclischen Factoren zerlegt, so ist \(1 + \chi(R)\) nach \Go{de-q-F94-1-10}{(10.)}, \Go{de-F94-s1}{§ 1} gleich der Anzahl der Cyclen ersten Grades oder gleich der Anzahl der Symbole, die jene Permutation ungeändert lässt.

Dass die Bedingung \Go{de-q-F94-5-3}{(3.)} auch hinreichend ist, ergiebt sich aus der Formel \Go{de-q-F94-1-16}{(16)}, \Go{de-F94-s1}{§ 1}, wonach \(\sum r_\lambda^2 = 2\) ist. Da \(r_0 = 1\) ist, so ist folglich eine und nur eine Zahl \(r_\nu = 1\), jede der anderen \(l - 2\) Zahlen \(r_\lambda = 0\). Ist dann \(\chi^{(\nu)} = \chi\), so ist nach \Go{de-q-F94-1-9}{(9.)}, \Go{de-F94-s1}{§ 1}
\[\chi_\varrho^{(0)} + \chi_\varrho^{(\nu)} = \frac{hg_\varrho}{gh_\varrho}, \qquad \chi_\varrho = \frac{hg_\varrho}{gh_\varrho} - 1.\]

Man kann aber auch direct beweisen, dass unter der Bedingung \Go{de-q-F94-5-4}{(4.)} die Grössen \(\chi_\varrho\) den Gleichungen genügen, die zur Berechnung der Charaktere dienen. Von den Elementen der \(\varrho\)\textsuperscript{ten} Classe sind \(h_\varrho - g_\varrho\) nicht \NFolio{F94}{514}in \(\mathfrak{G}\) enthalten. Von diesen \(h_\varrho - g_\varrho\) Elementen finden sich in jedem der \(n - 1\) Complexe \(P\mathfrak{G},\penalty300  Q\mathfrak{G},\penalty300  R\mathfrak{G},\penalty300  \cdots\) gleich viele, also \(\frac{h_\varrho - g_\varrho}{n - 1}\). Denn seien
\[PA, \qquad PB, \qquad PC, \cdots\]
die Elemente der \(\varrho\)\textsuperscript{ten} Classe, die dem Complexe \(P\mathfrak{G}\) angehören, so dass \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) Elemente von \(\mathfrak{G}\) sind. Nun giebt es in \(\mathfrak{G}\) ein solches Element \(G\), dass \(GP\mathfrak{G} = Q\mathfrak{G}\) ist. Dann sind die Elemente
\[GPAG^{-1}, GPBG^{-1}, GPCG^{-1}, \cdots\]
unter einander verschieden und den obigen Elementen conjugirt, also auch in der \(\varrho\)\textsuperscript{ten} Classe enthalten. Endlich gehören sie dem Complexe \(Q\mathfrak{G}\) an. Dieser enthält demnach nicht weniger Elemente der \(\varrho\)\textsuperscript{ten} Classe wie \(P\mathfrak{G}\), und da dasselbe umgekehrt gilt, so enthält jeder der \(n - 1\) Complexe \(P\mathfrak{G},\penalty300  Q\mathfrak{G},\penalty300  R\mathfrak{G},\penalty300  \cdots\) gleich viele Elemente der \(\varrho\)\textsuperscript{ten} Classe.

Nun seien \((\alpha')\) und \((\beta)\) irgend zwei gleiche oder verschiedene Classen, und sei \(A\) ein Element von \((\alpha')\), also \(A^{-1}\) ein Element von \((\alpha)\), und \(B\) ein Element von \((\beta)\). Sind \(A\) und \(B\) beide in \(\mathfrak{G}\) enthalten, so ist auch \(A^{-1}B\) in \(\mathfrak{G}\) enthalten. Ist von diesen beiden Elementen das eine in \(\mathfrak{G}\) enthalten, das andere nicht, so ist \(A^{-1}B\) nicht in \(\mathfrak{G}\) enthalten. Sind beide nicht in \(\mathfrak{G}\) enthalten, so ist \(A^{-1}B\) in \(\mathfrak{G}\) enthalten oder nicht, je nachdem \(A\) und \(B\) beide demselben Complexe \(P\mathfrak{G}\) (oder \(Q\mathfrak{G}\), oder \(R\mathfrak{G}, \cdots\)) angehören oder nicht. Durchläuft daher \(A\) die \(h_\alpha\) Elemente von \((\alpha')\) und \(B\) die \(h_\beta\) Elemente von \((\beta)\), so sind von den \(h_\alpha h_\beta\) Elementen \(A^{-1}B\)
\[g_\alpha g_\beta + (n - 1)\, \frac{h_\alpha - g_\alpha}{n - 1}\, \frac{h_\beta - g_\beta}{n - 1}\]
in \(\mathfrak{G}\) enthalten.

Ist \(C\) ein Element der Classe \((\gamma)\), so sind \(\frac{h_{\alpha\beta\gamma'}}{h_\gamma}\) von den \(h_\alpha h_\beta\) Elementen \(A^{-1}B\) gleich \(C\). Daher sind von ihnen \(\frac{h_{\alpha\beta\gamma'}}{h_\gamma}\, g_\gamma\) in der Classe \((\gamma)\) und zugleich in der Gruppe \(\mathfrak{G}\) enthalten, und folglich gehören von jenen \(h_\alpha h_\beta\) Elementen
\[\sum\limits_{\gamma} \frac{h_{\alpha\beta\gamma'}}{h_\gamma}\, g_\gamma = g_\alpha g_\beta + \frac{1}{n - 1}\, (h_\alpha - g_\alpha)(h_\beta - g_\beta)\]
der Gruppe \(\mathfrak{G}\) an. Diese Gleichung lässt sich mit Hülfe der Beziehung
\[\sum\limits_{\gamma} h_{\alpha\beta\gamma'} = h_\alpha h_\beta\]
leicht in
\[h_\alpha h_\beta \chi_\alpha \chi_\beta = f \sum\limits_{\gamma} h_{\alpha\beta\gamma'}\, \chi_\gamma \tag{5.}\]
umformen, wo \(\chi_\varrho\) durch die Gleichung \Go{de-q-F94-5-1b}{(1.)} definirt ist. Aus diesen \NFolio{F94}{515}Relationen folgt aber in Verbindung mit \Go{de-q-F94-5-2}{(2.)}, dass die Grössen \(\chi_\varrho\) einen Charakter von \(\mathfrak{H}\) bilden.

Für die Gruppe des Grades\Sic{f468} \(\frac{1}{2}p(p^2 - 1)\), die ich \emph{Gruppencharaktere} \Go{de-F91-s9}{§§ 9}, \Go{de-F91-s10}{10} untersucht habe, ergiebt sich aus der Formel \Go{de-q-F94-5-1b}{(1.)} der Charakter \(p\)\textsuperscript{ten} Grades. Denn sie lässt sich als eine zweifach transitive Gruppe des Grades \(p + 1\) darstellen.

\selectlanguage{german}\frenchspacing
\UnitStart{F95}{1}{1899a. Composition der Charaktere}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1899, pp.~330–339}
\NFolio{F95}{330}\ChapTitle{Über die Composition der Charaktere einer Gruppe.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Um die Berechnung der Charaktere einer Gruppe zu erleichtern, habe ich in meiner letzten Arbeit (Sitzungsberichte 1898) Relationen abgeleitet, die zwischen den Charakteren einer Gruppe und denen ihrer Untergruppen bestehen. Eine andere Methode, die demselben Zwecke dient, ergiebt sich aus dem Satze, den ich in dieser Arbeit entwickeln will. Danach lässt sich das Product zweier Charaktere einer Gruppe als eine lineare Verbindung ihrer Charaktere darstellen, deren Coefficienten positive ganze Zahlen sind. Diese Coefficienten, die ich mit \(f_{\varkappa\lambda\mu}\) bezeichne, haben ähnliche Eigenschaften wie die Zahlen \(h_{\alpha\beta\gamma}\), die ich in meiner Arbeit \emph{\Go{de-F91}{Über Gruppencharaktere}} (Sitzungsberichte 1896) eingeführt habe. Es ist mir zwar nicht gelungen, die Bedeutung der Zahlen \(f_{\varkappa\lambda\mu}\) für eine gegebene Gruppe zu erforschen. Aber schon die Gewissheit, dass zwischen den Charakteren einer Gruppe Relationen der angegebenen Art existiren, gestattet in vielen Fällen, aus einem oder mehreren bekannten Charakteren neue abzuleiten.

\Head{\SecMark{F95-s1}{§ 1}§ 1.}
Aus zwei linearen Substitutionen
\[u_\alpha = \sum\limits_{\beta} a_{\alpha\beta}\, v_\beta \qquad (\alpha, \beta = 1, 2, \cdots f) \tag{a}\]
und
\[u'_\gamma = \sum\limits_{\delta} a'_{\gamma\delta}\, v'_\delta \qquad (\gamma, \delta = 1, 2, \cdots f') \tag{a\('\)}\]
kann man eine dritte ableiten
\[u_\alpha u'_\gamma = \sum\limits_{\beta, \delta} a_{\alpha\beta} a'_{\gamma\delta}\, v_\beta v'_\delta, \tag{A}\]
indem man die \(ff'\) Producte \(u_\alpha u'_\gamma\) in irgend einer Reihenfolge mit \(U_\lambda\, (\lambda = 1,\penalty300  2,\penalty300  \cdots ff')\), die Producte \(v_\alpha v'_\gamma\) in derselben Reihenfolge mit \(V_\lambda\) bezeichnet. Nennt man nach dem Vorgange von \textsc{Dedekind} die Summe der Diagonalelemente einer Substitution oder Matrix ihre \emph{Spur}, so ist die Spur von \((A)\) gleich dem Producte der Spuren von \((a)\) und \((a')\). In derselben Weise bilde man aus den Matrizen \((b)\) und \((b')\) der Grade \NFolio{F95}{331}\(f\) und \(f'\) die Matrix \((B)\) des Grades \(ff'\), und aus \((c)\) und \((c')\) die Matrix \((C)\). Ist dann \((c) = (a)(b)\) und \((c') = (a')(b')\), so ist auch \((C) = (A)(B)\), wie aus der oben angegebenen Entstehung von \((A)\) aus \((a)\) und \((a')\) unmittelbar ersichtlich ist.

Seien \(\Phi_\nu\, (\nu = 0,\penalty300  1 \cdots k - 1)\) die \(k\) Primfactoren der Determinante der Gruppe \(\mathfrak{H}\), und \(\chi^{(\nu)}\) ihre Charaktere. Den Elementen \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) von \(\mathfrak{H}\) mögen in der primitiven Darstellung von \(\mathfrak{H}\) durch lineare Substitutionen, die zu \(\Phi_\varkappa\) gehört, die Matrizen \((a),\penalty300  (b),\penalty300  (c),\penalty300  \cdots\) entsprechen, in der zu \(\Phi_\lambda\) gehörigen Darstellung die Matrizen \((a'),\penalty300  (b'),\penalty300  (c'),\penalty300  \cdots\). Ist dann \(AB = C\), so ist \((a)(b) = (c)\) und \((a')(b') = (c')\) und mithin auch \((A)(B) = (C)\). Folglich ist \((A)x_A + (B)x_B + (C)x_C + \cdots\) eine zur Gruppe \(\mathfrak{H}\) gehörige Matrix, und ihre Determinante ist\FA{q-F95-1-1}
\[\prod\limits_{\mu} \Phi_{\mu'}^{f_{\varkappa\lambda\mu}}, \tag{1.}\]
wo \(f_{\varkappa\lambda\mu}\) eine positive ganze Zahl oder Null ist, und mit \(\Phi_{\mu'}\) die zu \(\Phi_\mu\) conjugirte complexe Primfunction bezeichnet werden soll.

Da die Spur von \((a)\) gleich \(\chi^{(\varkappa)}(A)\), die von \((a')\) gleich \(\chi^{(\lambda)}(A)\) ist, so ist die von \((A)\) gleich \(\chi^{(\varkappa)}(A)\chi^{(\lambda)}(A)\). Aus der Formel \Go{de-q-F95-1-1}{(1.)} erhält man aber für diese Spur den Ausdruck
\[\chi^{(\varkappa)}(A)\chi^{(\lambda)}(A) = \sum\limits_{\mu} f_{\varkappa\lambda\mu}\, \chi^{(\mu')}(A) = \sum\limits_{\mu} f_{\varkappa\lambda\mu}\, \chi^{(\mu)}(A^{-1}),\]
oder auch, weil \(\mu'\) zugleich mit \(\mu\) die Werthe \(0,\penalty300  1,\penalty300  \cdots k - 1\) durchläuft,\FA{q-F95-1-2}
\[\chi^{(\varkappa)}(R)\chi^{(\lambda)}(R) = \sum\limits_{\mu} f_{\varkappa\lambda\mu'}\, \chi^{(\mu)}(R), \qquad \chi_\varrho^{(\varkappa)} \chi_\varrho^{(\lambda)} = \sum\limits_{\mu} f_{\varkappa\lambda\mu'}\, \chi_\varrho^{(\mu)}. \tag{2.}\]
Diese Formel enthält die Regeln, nach denen die \emph{Composition} der Charaktere erfolgt. Setzt man
\[hf_{\varkappa\varkappa'} = \sum\limits_{R} \chi^{(\varkappa)}(R)\chi^{(\varkappa')}(R) = h, \qquad hf_{\varkappa\lambda} = \sum\limits_{R} \chi^{(\varkappa)}(R)\chi^{(\lambda)}(R) = 0 \tag{3.}\]
(wo \(\lambda\) von \(\varkappa'\) verschieden ist), so ergiebt sich mit Hülfe dieser Relationen\FA{q-F95-1-4}
\[hf_{\varkappa\lambda\mu} = \sum\limits_{R} \chi^{(\varkappa)}(R)\chi^{(\lambda)}(R)\chi^{(\mu)}(R), \tag{4.}\]
oder, wenn \(\varrho\) die \(k\) Classen conjugirter Elemente durchläuft,\FA{q-F95-1-5}
\[hf_{\varkappa\lambda\mu} = \sum\limits_{\varrho} h_\varrho \chi_\varrho^{(\varkappa)} \chi_\varrho^{(\lambda)} \chi_\varrho^{(\mu)}. \tag{5.}\]

Mithin bleibt \(f_{\varkappa\lambda\mu}\) bei allen Vertauschungen der Indices ungeändert, und da \(R^{-1}\) zugleich mit \(R\) die \(h\) Elemente von \(\mathfrak{H}\) durchläuft, so ist\FA{q-F95-1-6}
\[f_{\varkappa'\lambda'\mu'} = f_{\varkappa\lambda\mu}. \tag{6.}\]

Dass die rechte Seite der Gleichung \Go{de-q-F95-1-4}{(4.)} eine ganze Zahl ist, kann man leicht direct erkennen. Denn diese Summe ist eine ganze ganzzahlige Function einer primitiven \(h\)\textsuperscript{ten} Einheitswurzel \(\vartheta\), und sie bleibt ungeändert, wenn man \(\vartheta\) durch irgend eine conjugirte Grösse \(\vartheta^n\) ersetzt, \NFolio{F95}{332}wo \(n\) zu \(h\) theilerfremd ist. Denn um die Substitution von \(\vartheta\) durch \(\vartheta^n\) auszuführen, braucht man nur in jedem Gliede der Summe \(R\) durch \(R^n\) zu ersetzen (\emph{Primfactoren}, \Go{de-F92-s12}{§ 12}). Dabei bleibt die Summe ungeändert, weil \(R^n\) zugleich mit \(R\) die \(h\) Elemente von \(\mathfrak{H}\) durchläuft. Auf diesem Wege erkennt man aber nicht, dass jene ganze Zahl positiv, und auch nicht, dass sie durch \(h\) theilbar ist.

Da \(\chi^{(\varkappa)}(E) = f_\varkappa = f'_\varkappa\)\Sic{f469} der Grad von \(\Phi_\varkappa\) ist, so folgt aus \Go{de-q-F95-1-2}{(2.)}\FA{q-F95-1-7}
\[f_\varkappa f_\lambda = \sum\limits_{\mu} f_{\varkappa\lambda\mu} f_\mu. \tag{7.}\]

Mithin ist\FA{q-F95-1-8}
\[f_{\varkappa\lambda\mu} \leq \frac{f_\varkappa f_\lambda}{f_\mu}, \tag{8.}\]
wo man für \(f_\mu\) die grösste der drei Zahlen \(f_\varkappa,\penalty300  f_\lambda,\penalty300  f_\mu\) nehmen kann, und \(f_{\varkappa\lambda\mu} \leq f_\varkappa\).

Setzt man\FA{q-F95-1-9}
\[\sum\limits_{\varrho} f_{\varkappa\lambda\varrho'} f_{\varrho\mu\nu} = f_{\varkappa\lambda\mu\nu}, \tag{9.}\]
so ist
\[h^2 f_{\varkappa\lambda\mu\nu} = \sum\limits_{R, S} \chi^{(\varkappa)}(R)\chi^{(\lambda)}(R)\chi^{(\mu)}(S)\chi^{(\nu)}(S)\left(\sum\limits_{\varrho} \chi^{(\varrho')}(R)\chi^{(\varrho)}(S)\right).\]

Nun ist aber
\[\sum\limits_{\varrho} \chi^{(\varrho')}(R)\chi^{(\varrho)}(S) = 0,\]
ausser wenn \(S\) mit \(R\) conjugirt ist, dann aber gleich \(\frac{h}{h_R}\). Ist \(R\) gegeben, so tritt der letzte Fall für \(h_R\) verschiedene Werthe von \(S\) ein, für die \(\chi(S) = \chi(R)\) ist. Folglich ist
\[hf_{\varkappa\lambda\mu\nu} = \sum\limits_{R} \chi^{(\varkappa)}(R)\chi^{(\lambda)}(R)\chi^{(\mu)}(R)\chi^{(\nu)}(R). \tag{10.}\]

Auch diese Zahl bleibt demnach bei jeder Vertauschung der Indices ungeändert, was aus der Formel \Go{de-q-F95-1-9}{(9.)} nicht ersichtlich ist. In ähnlicher Art ist das Zeichen \(f_{\varkappa\lambda\mu\ldots}\) für beliebig viele Indices zu erklären, aber nicht für nur einen Index, wo \(f_\varkappa\) den Grad von \(\Phi_\varkappa\) bedeutet. Wie schon oben bemerkt, ist \(f_{\varkappa\varkappa'} = 1\) und \(f_{\varkappa\lambda} = 0\), falls \(\chi_\varkappa\) und \(\chi_\lambda\) nicht inverse Charaktere sind. Ferner ist \(f_{\varkappa\lambda 0} = f_{\varkappa\lambda}, f_{\varkappa\lambda\mu 0} = f_{\varkappa\lambda\mu}\).

Ist \(\chi_\varkappa\) ein Charakter ersten Grades, also \(f_\varkappa = 1\), so ist \(f_{\varkappa\lambda\mu}\) nach \Go{de-q-F95-1-8}{(8.)} nicht grösser als \(\frac{f_\lambda}{f_\mu}\) oder \(\frac{f_\mu}{f_\lambda}\), also gleich Null. Nur wenn \(f_\lambda = f_\mu\) ist, kann \(f_{\varkappa\lambda\mu} = 1\) sein. Nach \Go{de-q-F95-1-7}{(7.)} ist \(f_\lambda = \sum\limits_{\mu} f_{\varkappa\lambda\mu} f_\mu\), und folglich muss der letzte Fall bei gegebenem \(\lambda\) für einen aber auch nur einen Werth von \(\mu\) eintreten. Ist also \(f_\varkappa = 1\), so ist für jeden Werth von \(\lambda\) von den \(k\) Zahlen \(f_{\varkappa\lambda\mu}\) die eine gleich 1, die anderen \(k - 1\) sind Null; und ist \(f_{\varkappa\lambda\mu} = 1\), so ist \(f_\lambda = f_\mu\). Das Product aus einem Charakter \(f\)\textsuperscript{ten} Grades \(\chi^{(\lambda)}(R)\) und einem Charakter ersten Grades \(\chi^{(\varkappa)}(R)\) ist also ein Charakter \(f\)\textsuperscript{ten} Grades \(\chi^{(\mu)}(R) = \chi^{(\varkappa)}(R)\chi^{(\lambda)}(R)\), wie ich auf einem anderen Wege \NFolio{F95}{333}schon, \emph{Primfactoren}, \Go{de-F92-s3}{§ 3}, gezeigt habe. Die Formel \Go{de-q-F95-1-2}{(2.)} ist als eine Verallgemeinerung dieses Satzes anzusehen.

Mit Hülfe der Formel
\[\sum\limits_{\varkappa} \chi^{(\varkappa')}(R)\chi^{(\varkappa)}(R) = \frac{h}{h_R} \tag{11.}\]
ergiebt sich leicht\FA{q-F95-1-12}
\[\sum\limits_{\lambda} f_{\varkappa\lambda\lambda'} = \sum\limits_{\varrho} \chi_\varrho^{(\varkappa)}, \qquad \sum\limits_{\mu} f_{\varkappa\lambda\mu\mu'} = \sum\limits_{\varrho} \chi_\varrho^{(\varkappa)} \chi_\varrho^{(\lambda)}, \qquad \sum\limits_{\nu} f_{\varkappa\lambda\mu\nu\nu'} = \sum\limits_{\varrho} \chi_\varrho^{(\varkappa)} \chi_\varrho^{(\lambda)} \chi_\varrho^{(\mu)}. \tag{12.}\]
Daher ist
\[\sum\limits_{\lambda, \mu} f_{\lambda\lambda'\mu\mu'} = \sum\limits_{\varrho} \left(\sum\limits_{\lambda} \chi_\varrho^{(\lambda')} \chi_\varrho^{(\lambda)}\right) = \sum\limits_{\varrho} \frac{h}{h_\varrho}\]
und mithin nach \Go{de-q-F95-1-9}{(9.)} und \Go{de-q-F95-1-6}{(6.)}
\[\sum\limits_{\varkappa, \lambda, \mu} f_{\varkappa\lambda\mu}^2 = \sum\limits_{\varrho} \frac{h}{h_\varrho}. \tag{13.}\]
Demnach haben die Zahlen \(f_{\varkappa\lambda\mu}\) verhältnissmässig kleine Werthe.

Dass die Summen \Go{de-q-F95-1-12}{(12.)} rationale ganze Zahlen sind, kann man in derselben Weise, wie es oben für die Summe \Go{de-q-F95-1-5}{(5.)} gezeigt ist, direct einsehen. Wie die Formeln \Go{de-q-F95-1-12}{(12.)} ergeben, sind diese Zahlen positiv, und sie lassen sich durch die Zahlen \(f_{\varkappa\lambda\mu}\) ausdrücken.

Die hier eingeführten Zahlen \(f_{\varkappa\lambda\mu}\) haben mit den früher benutzten Zahlen \(h_{\alpha\beta\gamma}\) manche Eigenschaften gemeinsam. Z. B. ist die Determinante \(k\)\textsuperscript{ten} Grades
\[\left|\left(\sum\limits_{\mu} f_{\varkappa\lambda'\mu} x_\mu\right) - f_{\varkappa\lambda'} u\right| = \prod\limits_{\lambda} \left(\left(\sum\limits_{\varkappa} \chi_\lambda^{(\varkappa)} x_\varkappa\right) - u\right) \qquad (\varkappa, \lambda = 0, 1, \cdots k - 1). \tag{14.}\]
Ihre Indices \(\varkappa\), \(\lambda\), \(\mu\) beziehen sich auf die \(k\) Primfactoren der Gruppendeterminante, während sich die Indices \(\alpha\), \(\beta\), \(\gamma\) auf die \(k\) Classen conjugirter Elemente beziehen, worin die \(h\) Elemente von \(\mathfrak{H}\) zerfallen. Auch die hier entwickelten Formeln lassen sich dadurch verallgemeinern, dass man, wie in meiner letzten Arbeit, zu den Charakteren von \(\mathfrak{H}\) die Charaktere einer Untergruppe hinzunimmt.

\Head{\SecMark{F95-s2}{§ 2}§ 2.}
Aus zwei linearen Substitutionen \((a)\) und \((a')\) von \(f\) und \(f'\) Variabelen haben wir eine lineare Substitution \((A)\) von \(ff'\) Variabelen gebildet. Die Wurzeln ihrer charakteristischen Gleichung sind die \(ff'\) Producte, die man erhält, indem man jede der \(f\) Wurzeln der charakteristischen Gleichung von \((a)\) mit jeder der \(f'\) Wurzeln der charakteristischen Gleichung von \((a')\) multiplicirt. Dies folgt leicht aus der Bemerkung, dass, wenn \((c)^{-1}(a)(c) = (b)\) und \((c')^{-1}(a')(c') = (b')\) ist, auch \((C)^{-1}(A)(C) = (B)\) sein muss.

\NFolio{F95}{334}Bilden die Matrizen \((a),\penalty300  (b),\penalty300  (c) \cdots\) die primitive Darstellung von \(\mathfrak{H}\) die der Primfunction \(\Phi(x)\) entspricht, so erhält man die charakteristische Function von \((a)\), indem man in \(\Phi(x + \varepsilon u)\) \(x_A = -1\), die anderen Variabelen \(x_R = 0\) setzt. Ist sie gleich
\[F_A(u) = (u - \alpha_1)(u - \alpha_2) \cdots (u - \alpha_f),\]
so sind \(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots \alpha_f\) \(m\)\textsuperscript{te} Wurzeln der Einheit, wenn \(m\) die Ordnung des Elementes \(A\) ist (\emph{Primfactoren}, \Go{de-F92-s12}{§ 12}). Ihre Summe ist\FA{q-F95-2-1}
\[\chi(A) = \alpha_1 + \alpha_2 + \cdots + \alpha_f. \tag{1.}\]
Ist \(\Phi = \Phi_\varkappa\), so möge \(F_A(u)\) mit \(F_A^{(\varkappa)}(u)\) bezeichnet werden oder mit \(F_\alpha^{(\varkappa)}(u)\), wenn \(A\) zur \(\alpha\)\textsuperscript{ten} Classe gehört. Aus der Formel \Go{de-q-F95-1-2}{(2.)} \Go{de-F95-s1}{§ 1} ergiebt sich dann in Verbindung mit der Gleichung \Go{de-q-F95-2-1}{(1.)} der Satz:

\emph{Die Wurzeln der Gleichung}\FA{q-F95-2-2}
\[\prod\limits_{\mu} \left(F_\alpha^{(\mu)}(u)\right)^{f_{\varkappa\lambda\mu'}}\text{\Sic{f470}} \tag{2.}\]
\emph{vom Grade \(f_\varkappa f_\lambda\) werden erhalten, indem man jede der \(f_\varkappa\) Wurzeln der Gleichung \(F_\alpha^{(\varkappa)}(u) = 0\) mit jeder der \(f_\lambda\) Wurzeln der Gleichung \(F_\alpha^{(\lambda)}(u) = 0\) multiplicirt.}

Entwickelt man die logarithmische Ableitung des Ausdrucks \Go{de-q-F95-2-2}{(2.)} nach absteigenden Potenzen von \(u\), so ist der Coefficient von \(u^{-n-1}\)
\[\sum\limits_{\mu} f_{\varkappa\lambda\mu'} \chi^{(\mu)}(A^n) = \chi^{(\varkappa)}(A^n)\, \chi^{(\lambda)}(A^n).\]

Daraus ist ersichtlich, dass die in jenem Satze ausgesprochene Beziehung um nichts allgemeiner ist als die Formel \Go{de-q-F95-1-2}{(2.)}, \Go{de-F95-s1}{§ 1}.

In der Function
\[(-1)^f F_\alpha^{(\varkappa)}(-u) = (u + \alpha_1)(u + \alpha_2) \cdots (u + \alpha_f) \tag{3.}\]
ist der Coefficient von \(u^{f-1}\) gleich \(\chi_\alpha^{(\varkappa)}\). Das constante Glied ist ein Charakter ersten Grades (\emph{Primfactoren}, \Go{de-F92-s12}{§ 12}). Allgemeiner ist der Coefficient von \(u^{f-n}\), für den ich die \emph{Primfactoren}, \Go{de-F92-s4}{§ 4} \Go{de-q-F92-4-8}{(8.)} eingeführte Bezeichnung wähle, gleich einem Ausdruck von der Form\FA{q-F95-2-4}
\[\vartheta_n(A) = \frac{1}{n!}\chi(A, A, \cdots A) = \sum\limits_{\lambda} s_{\varkappa\lambda} \chi^{(\lambda)}(A), \tag{4.}\]
wo die Grössen \(s_{\varkappa\lambda}\) \Sperr{positive ganze} Zahlen sind, die von \(\alpha\) unabhängig sind.

Um dies zu beweisen, bilde man aus der Substitution \((a)\) \(n\) verschiedene Substitutionen\FA{q-F95-2-5}
\[u_\alpha^{(\nu)} = \sum\limits_{\beta} a_{\alpha\beta}\, v_\beta^{(\nu)} \qquad (\alpha, \beta = 1, 2, \cdots f), \tag{5.}\]
wo
\[u_1^{(\nu)}, u_2^{(\nu)}, \cdots u_f^{(\nu)} \qquad (\nu = 1, 2, \cdots n)\] \NFolio{F95}{335}\(nf\) unabhängige Variabele sind. Die \(\binom{f}{n} = g\) Determinanten \(n\)\textsuperscript{ten} Grades, die sich aus ihnen bilden lassen, bezeichne man in irgend einer Reihenfolge mit \(U_1,\penalty300  U_2,\penalty300  \cdots U_g\), die aus den Variabelen
\[v_1^{(\nu)}, v_2^{(\nu)}, \cdots v_f^{(\nu)} \qquad (\nu = 1, 2, \cdots n)\]
analog gebildeten Determinanten mit \(V_1,\penalty300  V_2,\penalty300  \cdots V_g\). Nach den Gleichungen \Go{de-q-F95-2-5}{(5.)} sind dann \(U_1,\penalty300  U_2,\penalty300  \cdots U_g\) lineare Functionen von \(V_1,\penalty300  V_2,\penalty300  \cdots V_g\), deren Coefficienten die \(g^2\) Unterdeterminanten \(n\)\textsuperscript{ten} Grades der Matrix \(a_{\alpha\beta}\) sind. Die so erhaltene lineare Substitution möge jetzt mit \((A)\) bezeichnet werden. Die Wurzeln ihrer charakteristischen Gleichung sind die Producte von je \(n\) der Wurzeln \(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots \alpha_f\), ihre Spur ist die Summe der Hauptunterdeterminanten \(n\)\textsuperscript{ten} Grades der Matrix \((a)\), also gleich dem Ausdruck \(\vartheta_n(A)\). Entsprechen in derselben Weise den Matrizen \(f\)\textsuperscript{ten} Grades \((b),\penalty300  (c),\penalty300  \cdots\) die Matrizen \(g\)\textsuperscript{ten} Grades \((B),\penalty300  (C),\penalty300  \cdots\), so ist, falls \((c) = (a)(b)\) ist, auch \((C) = (A)(B)\). Folglich ist \((A)x_A + (B)x_B + (C)x_C + \cdots\) eine zu \(\mathfrak{H}\) gehörige Matrix. Diese ist auch von \textsc{Molien}, \emph{Ueber die Invarianten der linearen Substitutionsgruppen}, § 5 (Sitzungsberichte 1897) betrachtet worden. Ihre Determinante ist ein Ausdruck von der Form \(\prod\limits_{\lambda} \Phi_\lambda^{s_{\varkappa\lambda}}\), woraus sich die Relation \Go{de-q-F95-2-4}{(4.)} ergiebt. Ferner sind die Wurzeln der Gleichung
\[\prod\limits_{\lambda} \left(F_\alpha^{(\lambda)}(u)\right)^{s_{\varkappa\lambda}} = 0\]
vom Grade \(\binom{f_\varkappa}{n}\) die Producte von je \(n\) der \(f_\varkappa\) Wurzeln \(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots\) der Gleichung \(F_\alpha^{(\varkappa)}(u) = 0\).

Die Ausdrücke \Go{de-q-F95-2-4}{(4.)} haben die Form
\[2\vartheta_2(R) = \chi(R)^2 - \chi(R^2), \quad 6\vartheta_3(R) = \chi(R)^3 - 3\chi(R)\chi(R^2) + 2\chi(R^3), \tag{6.}\]
allgemein
\[\vartheta_n(R) = \sum (-1)^{\beta + \delta + \cdots}\, \frac{\chi(R)^\alpha}{1^\alpha \alpha!}\, \frac{\chi(R^2)^\beta}{2^\beta \beta!}\, \frac{\chi(R^3)^\gamma}{3^\gamma \gamma!}\, \frac{\chi(R^4)^\delta}{4^\delta \delta!} \cdots, \tag{7.}\]
wo die Summe über alle positiven Lösungen der Gleichung\FA{q-F95-2-8}
\[\alpha + 2\beta + 3\gamma + 4\delta + \cdots = n \tag{8.}\]
zu erstrecken ist.

Wie \textsc{Molien} a. a. O. § 2 gezeigt hat, gilt eine der Formel \Go{de-q-F95-2-4}{(4.)} analoge Formel für den Coefficienten \(\zeta_n(R)\) von \(u^{-f-n}\) in der Entwickelung der Function \(\frac{1}{F_\alpha^{(\varkappa)}(u)}\). Dieser ist gleich der Summe
\[\zeta_n(R) = \sum \frac{\chi(R)^\alpha}{1^\alpha \alpha!}\, \frac{\chi(R^2)^\beta}{2^\beta \beta!}\, \frac{\chi(R^3)^\gamma}{3^\gamma \gamma!}\, \frac{\chi(R^4)^\delta}{4^\delta \delta!} \cdots, \tag{9.}\]
erstreckt über die positiven Lösungen der Gleichung \Go{de-q-F95-2-8}{(8)}.

\NFolio{F95}{336}\Head{\SecMark{F95-s3}{§ 3}§ 3.}
Zum Schluss theile ich noch einige Beispiele von Gruppen mit, deren Charaktere ich mit Hülfe der Methoden berechnet habe, die ich hier und in meiner letzten Arbeit entwickelt habe.

Die Elemente der symmetrischen Gruppe des Grades \(n = 6\) sind die 720 Permutationen von 6 Symbolen \(a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  e,\penalty300  f\), die der alternirenden Gruppe die 360 geraden Permutationen. In der ersten Spalte der beifolgenden Tabelle ist jede Classe conjugirter Elemente durch eine in ihre Cyklen zerlegte Permutation repraesentirt. Durch Composition mit dem Charakter ersten Grades \(\chi^{(1)}\) entstehen aus den Charakteren \(\chi^{(2)}\), \(\chi^{(4)}\), \(\chi^{(6)}\), \(\chi^{(8)}\) die Charaktere \(\chi^{(3)}\), \(\chi^{(5)}\), \(\chi^{(7)}\), \(\chi^{(9)}\), während \(\chi^{(10)}\) ungeändert bleibt. Besonders bemerkenswerth ist der Charakter \(\chi = \chi^{(2)}\). Wenn \(\lambda\) Symbole von der Permutation \(R\) nicht versetzt werden (wenn \(R\) \(\lambda\) Cyklen ersten Grades enthält), so ist \(\chi(R) = \lambda - 1\).

Nach den Entwicklungen meiner letzten Arbeit (\Go{de-F94-s5}{§ 5}) kann man die Regel, nach der \(\chi_\varrho\) zu berechnen ist, auch so ausdrücken: Die Permutationen von \(\mathfrak{H}\), die ein bestimmtes Symbol ungeändert lassen, bilden eine Gruppe \(\mathfrak{G}\) des Grades\Sic{f471} \(g = \frac{h}{n}\). Enthält die \(\varrho\)\textsuperscript{te} Classe \(h_\varrho\) Elemente, und sind davon \(g_\varrho\) in \(\mathfrak{G}\) enthalten, so ist\FA{q-F95-3-1}
\[\chi_\varrho = \frac{hg_\varrho}{gh_\varrho} - 1. \tag{1.}\]

Aus derselben Formel findet man den Charakter \(\chi^{(6)}\), indem man für \(\mathfrak{G}\) die in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(g = 72\) nimmt. Diese imprimitive Gruppe erhält man, indem man die \(n = 6\) Symbole in \(s = 2\) Systeme von je \(r = 3\) Symbolen theilt, \(abc\), \(def\), und dann die \(s\) Systeme und die \(r\) Symbole jedes Systems auf alle möglichen Arten permutirt. Die Ordnung dieser Gruppe ist \(g = (r!)^s s! = (3!)^2 2! = 72\).

Endlich kann man mittelst der Formel \Go{de-q-F95-3-1}{(1.)} auch den Charakter \(\chi^{(4)}\) berechnen, indem man für \(\mathfrak{G}\) die dreifach transitive Gruppe der Ordnung 120 nimmt, die der symmetrischen Gruppe des Grades 5 isomorph ist. Statt dessen kann man \(\chi^{(4)}\) aus \(\chi^{(2)}\) durch den bekannten Isomorphismus von \(\mathfrak{H}\) in sich ableiten, wodurch sich die Classen 1 und 7, 4 und 10, 5 und 9 unter einander vertauschen, während die übrigen ungeändert bleiben. Durch diesen Isomorphismus geht auch \(\chi^{(8)}\) in \(\chi^{(9)} = \chi^{(8)}\chi^{(1)}\) über.

\Head{\SecMark{F95-s4}{§ 4}§ 4.}
Die \emph{binären} Gruppen des Tetraeders, Oktaeders und Ikosaeders haben die Ordnungen \(h = 24\), 48 und 120. Die Classen sind meist schon durch die Ordnungen ihrer Elemente bestimmt, die sich in der \NFolio{F95}{338}ersten Spalte jeder Tabelle finden. Nur wo die Ordnung zur Definition der Classe nicht ausreicht, findet sich in jener Spalte ein Element der Classe, und zwar bedeutet in der Gruppe des Tetraeders (Oktaeders, Ikosaeders) das Zeichen \(R\) (\(S\), \(T\)) ein beliebiges Element der Ordnung 6 (8, 10). Die Classe (4) der Oktaedergruppe enthält jedes Element der Ordnung 4, das sich nicht als Quadrat eines Elementes der Ordnung 8 darstellen lässt; die übrigen Elemente der Ordnung 4 bilden die durch das Zeichen \(S^2\) charakterisirte Classe (5).

\NFolio{F95}{337}\Center{\emph{Symmetrische Gruppe des Grades} 6.}
\Center{\(h = 720\).}
\FitTab{
\begin{tabular}{l|l|rrrrrrrrrrr|r} \multicolumn{2}{l|}{} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(2)}\) & \(\chi^{(3)}\) & \(\chi^{(4)}\) & \(\chi^{(5)}\) & \(\chi^{(6)}\) & \(\chi^{(7)}\) & \(\chi^{(8)}\) & \(\chi^{(9)}\) & \(\chi^{(10)}\) & \(h_\alpha\) \\ \hline  & \(\chi_0\) & \(1\) & \(1\) & \(5\) & \(5\) & \(5\) & \(5\) & \(9\) & \(9\) & \(10\) & \(10\) & \(16\) & \(1\) \\ \((ab)\) & \(\chi_1\) & \(1\) & \(-1\) & \(3\) & \(-3\) & \(-1\) & \(1\) & \(3\) & \(-3\) & \(2\) & \(-2\) & \(0\) & \(15\) \\ \((ab)(cd)\) & \(\chi_2\) & \(1\) & \(1\) & \(1\) & \(1\) & \(1\) & \(1\) & \(1\) & \(1\) & \(-2\) & \(-2\) & \(0\) & \(45\) \\ \((abcd)\) & \(\chi_3\) & \(1\) & \(-1\) & \(1\) & \(-1\) & \(1\) & \(-1\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(0\) & \(90\) \\ \((abc)\) & \(\chi_4\) & \(1\) & \(1\) & \(2\) & \(2\) & \(-1\) & \(-1\) & \(0\) & \(0\) & \(1\) & \(1\) & \(-2\) & \(40\) \\ \((abc)(de)\) & \(\chi_5\) & \(1\) & \(-1\) & \(0\) & \(0\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(1\) & \(0\) & \(120\) \\ \((abcde)\) & \(\chi_6\) & \(1\) & \(1\) & \(0\) & \(0\) & \(0\) & \(0\) & \(-1\) & \(-1\) & \(0\) & \(0\) & \(1\) & \(144\) \\ \((ab)(cd)(ef)\) & \(\chi_7\) & \(1\) & \(-1\) & \(-1\) & \(1\) & \(3\) & \(-3\) & \(3\) & \(-3\) & \(-2\) & \(2\) & \(0\) & \(15\) \\ \((abcd)(ef)\) & \(\chi_8\) & \(1\) & \(1\) & \(-1\) & \(-1\) & \(-1\) & \(-1\) & \(1\) & \(1\) & \(0\) & \(0\) & \(0\) & \(90\) \\ \((abcdef)\) & \(\chi_9\) & \(1\) & \(-1\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(0\) & \(0\) & \(1\) & \(-1\) & \(0\) & \(120\) \\ \((abc)(def)\) & \(\chi_{10}\) & \(1\) & \(1\) & \(-1\) & \(-1\) & \(2\) & \(2\) & \(0\) & \(0\) & \(1\) & \(1\) & \(-2\) & \(40\) \end{tabular}}

\Center{\emph{Alternirende Gruppe des Grades} 6.}
\Center{\(h = 360\).}
\FitTab{\begin{tabular}{l|l|rrrrrrr|r} \multicolumn{2}{l|}{} & \(\chi^{(0)}\) & \(\chi^{(2)}\) & \(\chi^{(4)}\) & \(\chi^{(6)}\) & \(\chi^{(8)}\) & \(\chi^{(10)}\) & \(\chi^{(\overline{10})}\) & \(h_\alpha\) \\ \hline  & \(\chi_0\) & \(1\) & \(5\) & \(5\) & \(9\) & \(10\) & \(8\) & \(8\) & \(1\) \\ \((ab)(cd)\) & \(\chi_2\) & \(1\) & \(1\) & \(1\) & \(1\) & \(-2\) & \(0\) & \(0\) & \(45\) \\ \((abc)\) & \(\chi_4\) & \(1\) & \(2\) & \(-1\) & \(0\) & \(1\) & \(-1\) & \(-1\) & \(40\) \\ \((abcde)\) & \(\chi_6\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(0\) & \(\frac{1}{2}(1 + \sqrt{5})\) & \(\frac{1}{2}(1 - \sqrt{5})\) & \(72\) \\ \((acebd)\) & \(\chi_{\bar{6}}\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(0\) & \(\frac{1}{2}(1 - \sqrt{5})\) & \(\frac{1}{2}(1 + \sqrt{5})\) & \(72\) \\ \((abcd)(ef)\) & \(\chi_8\) & \(1\) & \(-1\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(0\) & \(90\) \\ \((abc)(def)\) & \(\chi_{10}\) & \(1\) & \(-1\) & \(2\) & \(0\) & \(1\) & \(-1\) & \(-1\) & \(40\) \end{tabular}}

Jede der drei Gruppen enthält eine invariante Untergruppe \(\mathfrak{F} = E + F\) der Ordnung 2. Das Element \(F\) der Ordnung 2 ist mit jedem Elemente der Gruppe vertauschbar und bildet für sich allein die Classe (1). Die Gruppe \(\frac{\mathfrak{H}}{\mathfrak{F}}\) ist die Gruppe der Ordnung 12 (24, 60), deren Charaktere ich \emph{Gruppencharaktere}, \Go{de-F91-s8}{§ 8} berechnet habe. Aus diesen Tabellen kann man unmittelbar die Werthe der Charaktere entnehmen, wofür \(\chi_0 = \chi_1\) ist, und die zur Gruppe \(\frac{\mathfrak{H}}{\mathfrak{F}}\) gehören. Für diese Charaktere ist allgemein \(\chi(RF) = \chi(R)\), für alle anderen aber \(\chi(RF) = -\chi(R)\).

Die interessanteste Eigenschaft dieser Gruppen besteht darin, dass sie eigentliche Charaktere zweiten Grades besitzen. (In der Tabelle für die Oktaedergruppe, \emph{Gruppencharaktere}, \Go{de-F91-s8}{§ 8}, gehört der Charakter \(\chi^{(3)}\) des Grades \(f = 2\) zur Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\), wo \(\mathfrak{G}\) die invariante Untergruppe der Ordnung 4 von \(\mathfrak{H}\) ist). Ihre Werthe ergeben sich sofort aus den bekannten Darstellungen dieser Gruppen durch binäre lineare Substitutionen mit Hülfe der Formel \emph{Darstellung}, \Go{de-F95-s4}{§ 4} (5). Für die Oktaedergruppe giebt es genau zwei nicht aequivalente Darstellungen dieser Art, die sich aber nur durch das Vorzeichen von \(\sqrt{2}\) unterscheiden (denn der Charakter \(\chi^{(4)}\) gehört zur Gruppe \(\frac{\mathfrak{H}}{\mathfrak{F}}\)).

Dasselbe gilt von der Ikosaedergruppe. Für die Tetraedergruppe aber giebt es drei nicht aequivalente Darstellungen. Ihre Charaktere \(\chi^{(4)}\), \(\chi^{(5)}\) und \(\chi^{(6)}\) ergeben sich aus einem von ihnen durch Composition mit den drei Charakteren ersten Grades. Auf diese Weise findet man die Charaktere dieser drei Gruppen alle ohne Benutzung der Zahlen \(h_{\alpha\beta\gamma}\). Denn die noch fehlenden Charaktere \(\chi^{(7)}\) der Oktaedergruppe und \(\chi^{(7)}\) und \(\chi^{(8)}\) der Ikosaedergruppe ergeben sich aus den zwischen den Charakteren bestehenden quadratischen Relationen.

\NFolio{F95}{339}\Center{\emph{Tetraeder.}}
\Center{\(h = 24\).}
\FitTab{
\begin{tabular}{c|c|rrrrrrr|r} \multicolumn{2}{c|}{} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(2)}\) & \(\chi^{(3)}\) & \(\chi^{(4)}\) & \(\chi^{(5)}\) & \(\chi^{(6)}\) & \(h_\alpha\) \\ \hline \(1\) & \(\chi_0\) & \(1\) & \(1\) & \(1\) & \(3\) & \(2\) & \(2\) & \(2\) & \(1\) \\ \(2\) & \(\chi_1\) & \(1\) & \(1\) & \(1\) & \(3\) & \(-2\) & \(-2\) & \(-2\) & \(1\) \\ \(4\) & \(\chi_2\) & \(1\) & \(1\) & \(1\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(6\) \\ \(R^2\) & \(\chi_3\) & \(1\) & \(\varrho\) & \(\varrho^2\) & \(0\) & \(-1\) & \(-\varrho\) & \(-\varrho^2\) & \(4\) \\ \(R^4\) & \(\chi_4\) & \(1\) & \(\varrho^2\) & \(\varrho\) & \(0\) & \(-1\) & \(-\varrho^2\) & \(-\varrho\) & \(4\) \\ \(R^5\) & \(\chi_5\) & \(1\) & \(\varrho\) & \(\varrho^2\) & \(0\) & \(1\) & \(\varrho\) & \(\varrho^2\) & \(4\) \\ \(R\) & \(\chi_6\) & \(1\) & \(\varrho^2\) & \(\varrho\) & \(0\) & \(1\) & \(\varrho^2\) & \(\varrho\) & \(4\) \end{tabular}}

\Center{\emph{Oktaeder.}}
\Center{\(h = 48\).}
\FitTab{\begin{tabular}{c|c|rrrrrrrr|r} \multicolumn{2}{c|}{} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(2)}\) & \(\chi^{(3)}\) & \(\chi^{(4)}\) & \(\chi^{(5)}\) & \(\chi^{(6)}\) & \(\chi^{(7)}\) & \(h_\alpha\) \\ \hline \(1\) & \(\chi_0\) & \(1\) & \(1\) & \(3\) & \(3\) & \(2\) & \(2\) & \(2\) & \(4\) & \(1\) \\ \(2\) & \(\chi_1\) & \(1\) & \(1\) & \(3\) & \(3\) & \(2\) & \(-2\) & \(-2\) & \(-4\) & \(1\) \\ \(3\) & \(\chi_2\) & \(1\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(-1\) & \(-1\) & \(1\) & \(8\) \\ \(6\) & \(\chi_3\) & \(1\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(1\) & \(1\) & \(-1\) & \(8\) \\ \(4\) & \(\chi_4\) & \(1\) & \(-1\) & \(1\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(0\) & \(12\) \\ \(S^2\) & \(\chi_5\) & \(1\) & \(1\) & \(-1\) & \(-1\) & \(2\) & \(0\) & \(0\) & \(0\) & \(6\) \\ \(S^3\) & \(\chi_6\) & \(1\) & \(-1\) & \(-1\) & \(1\) & \(0\) & \(\sqrt{2}\) & \(-\sqrt{2}\) & \(0\) & \(6\) \\ \(S\) & \(\chi_7\) & \(1\) & \(-1\) & \(-1\) & \(1\) & \(0\) & \(-\sqrt{2}\) & \(\sqrt{2}\) & \(0\) & \(6\) \end{tabular}}

\Center{\emph{Ikosaeder.}}
\Center{\(h = 120\).}
\FitTab{\begin{tabular}{c|c|rrrrrrrrr|r} \multicolumn{2}{c|}{} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(2)}\) & \(\chi^{(3)}\) & \(\chi^{(4)}\) & \(\chi^{(5)}\) & \(\chi^{(6)}\) & \(\chi^{(7)}\) & \(\chi^{(8)}\) & \(h_\alpha\) \\ \hline \(1\) & \(\chi_0\) & \(1\) & \(5\) & \(4\) & \(3\) & \(3\) & \(2\) & \(2\) & \(4\) & \(6\) & \(1\) \\ \(2\) & \(\chi_1\) & \(1\) & \(5\) & \(4\) & \(3\) & \(3\) & \(-2\) & \(-2\) & \(-4\) & \(-6\) & \(1\) \\ \(4\) & \(\chi_2\) & \(1\) & \(1\) & \(0\) & \(-1\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(0\) & \(30\) \\ \(3\) & \(\chi_3\) & \(1\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(-1\) & \(1\) & \(0\) & \(20\) \\ \(6\) & \(\chi_4\) & \(1\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(1\) & \(1\) & \(-1\) & \(0\) & \(20\) \\ \(T^4\) & \(\chi_5\) & \(1\) & \(0\) & \(-1\) & \(\frac{1}{2}(1 + \sqrt{5})\) & \(\frac{1}{2}(1 - \sqrt{5})\) & \(\frac{1}{2}(-1 + \sqrt{5})\) & \(\frac{1}{2}(-1 - \sqrt{5})\) & \(-1\) & \(1\) & \(12\) \\ \(T^2\) & \(\chi_6\) & \(1\) & \(0\) & \(-1\) & \(\frac{1}{2}(1 - \sqrt{5})\) & \(\frac{1}{2}(1 + \sqrt{5})\) & \(\frac{1}{2}(-1 - \sqrt{5})\) & \(\frac{1}{2}(-1 + \sqrt{5})\) & \(-1\) & \(1\) & \(12\) \\ \(T^3\) & \(\chi_7\) & \(1\) & \(0\) & \(-1\) & \(\frac{1}{2}(1 - \sqrt{5})\) & \(\frac{1}{2}(1 + \sqrt{5})\) & \(\frac{1}{2}(1 + \sqrt{5})\) & \(\frac{1}{2}(1 - \sqrt{5})\) & \(1\) & \(-1\) & \(12\) \\ \(T\) & \(\chi_8\) & \(1\) & \(0\) & \(-1\) & \(\frac{1}{2}(1 + \sqrt{5})\) & \(\frac{1}{2}(1 - \sqrt{5})\) & \(\frac{1}{2}(1 - \sqrt{5})\) & \(\frac{1}{2}(1 + \sqrt{5})\) & \(1\) & \(-1\) & \(12\) \end{tabular}}

\selectlanguage{german}\frenchspacing
\UnitStart{F96}{1}{1899b. Darstellung der endlichen Gruppen. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1899, pp.~482–500}
\NFolio{F96}{482}\ChapTitle{Über die Darstellung der endlichen Gruppen durch lineare Substitutionen. II.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Den \(h\) verschiedenen Elementen \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) einer endlichen Gruppe \(\mathfrak{H}\) seien \(h\) homogene lineare Substitutionen \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) von \(n\) Variabelen so zugeordnet, dass immer, wenn \(AB = C\) ist, auch \(ab = c\) ist. Dann bilden diese Substitutionen eine Gruppe, die mit \(\mathfrak{H}\) holoedrisch oder meroedrisch isomorph ist, oder, anders ausgedrückt, die Substitutionen bilden eine \emph{Darstellung} der Gruppe \(\mathfrak{H}\). Unter den Zeichen \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) kann man auch die Matrizen der Substitutionen verstehen, unter \(ab\) die aus \(a\) und \(b\) zusammengesetzte Matrix.

Aus der gegebenen Darstellung kann man eine neue ableiten, indem man in den Substitutionen andere Variabele einführt. Dies Verfahren kommt darauf hinaus, dass man die Matrizen \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) durch \(p^{-1}ap,\penalty300  p^{-1}bp,\penalty300  p^{-1}cp,\penalty300  \cdots\) ersetzt, wo \(p\) eine beliebige Matrix von nicht verschwindender Determinante ist. Zwei solche Darstellungen habe ich in dem ersten Theile dieser Arbeit (Sitzungsberichte 1897, im Folgenden mit \emph{D.} citirt, \Go{de-F96-s2}{§ 2}) als \emph{aequivalent} bezeichnet.

Kennt man für dieselbe Gruppe \(\mathfrak{H}\) eine zweite Darstellung durch die Matrizen \(a',\penalty300  b',\penalty300  c' \cdots\) des Grades \(n'\), so bilden die Matrizen
\[\begin{pmatrix} a & 0 \\ 0 & a' \end{pmatrix}, \begin{pmatrix} b & 0 \\ 0 & b' \end{pmatrix}, \begin{pmatrix} c & 0 \\ 0 & c' \end{pmatrix}, \cdots\]
eine neue Darstellung des Grades \(n + n'\). Dabei ist auch der Fall nicht ausgeschlossen, dass die zweite Darstellung mit der ersten identisch oder aequivalent ist. In der nämlichen Weise kann man aus mehreren bekannten, gleichen oder verschiedenen Darstellungen eine neue ableiten. Diese Gruppe von Substitutionen kann unter Umständen der Gruppe \(\mathfrak{H}\) holoedrisch isomorph sein, trotzdem die gegebenen Darstellungen ihr nur meroedrisch isomorph waren; und dies ist der Grund, weshalb bei der Untersuchung aller Darstellungen einer gegebenen Gruppe \(\mathfrak{H}\) auch die nicht ausgeschlossen werden dürfen, die in Wirklichkeit eine mit \(\mathfrak{H}\) meroedrisch isomorphe Gruppe darstellen.

\NFolio{F96}{483}Jede Darstellung, die in der oben erörterten Art aus mehreren erhalten wird, nenne ich eine \emph{zerfallende} oder \emph{zerlegbare}, und jede Darstellung, die einer zerfallenden aequivalent ist, eine \emph{imprimitive} oder \emph{reducibele}. Ist eine Darstellung aber keiner zerlegbaren aequivalent, so nenne ich sie eine \emph{primitive} oder \emph{irreducibele} (vergl. die frühere vorläufige Definition \emph{D.} \Go{de-F93-s5}{§ 5}).

Betrachtet man aequivalente Darstellungen nicht als verschieden, so giebt es nur eine endliche Anzahl verschiedener primitiver Darstellungen einer Gruppe \(\mathfrak{H}\) durch lineare Substitutionen oder ihre Matrizen. Diese Zahl \(k\) ist gleich der Anzahl der Classen conjugirter Elemente, worin die Elemente von \(\mathfrak{H}\) zerfallen. Jede imprimitive Darstellung ist einer anderen aequivalent, die in lauter primitive Darstellungen zerfällt, wobei aber jede einzelne der \(k\) primitiven Darstellungen mehrfach auftreten kann. Und zwar ist eine solche Zerlegung nur in einer Art möglich.

Seien \(x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \cdots\) \(h\) unabhängige Variabele, und sei
\[\Theta = |x_{PQ^{-1}}| = \Phi^f \Phi'^{f'} \Phi''^{f''} \cdots\]
die Determinante der Gruppe \(\mathfrak{H}\), und \(\Phi,\penalty300  \Phi',\penalty300  \Phi'',\penalty300  \cdots\) ihre verschiedenen Primfactoren. Bilden die Matrizen \(n\)\textsuperscript{ten} Grades \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) eine Darstellung von \(\mathfrak{H}\), so nenne ich (\emph{D.} \Go{de-F93-s2}{§ 2}) die Matrix \(n\)\textsuperscript{ten} Grades \(ax_A + bx_B + cx_C + \cdots\) \Sperr{die der Darstellung von \(\mathfrak{H}\) entsprechende Matrix} oder \Sperr{eine zur Gruppe \(\mathfrak{H}\) gehörige Matrix}. Ihre \(n^2\) Elemente sind lineare Functionen der \(h\) Variabelen \(x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \cdots\), ihre Determinante
\[|ax_A + bx_B + cx_C + \cdots| = \Phi^s \Phi'^{s'} \Phi''^{s''} \cdots\]
ist ein Product von Primfactoren der Gruppendeterminante. Umgekehrt entspricht jedem solchen Producte eine und nur eine Darstellung von \(\mathfrak{H}\), d. h. zwei Darstellungen, deren entsprechende Matrizen gleiche Determinanten haben, sind aequivalent. Einem jeden der \(k\) Primfactoren \(\Phi\) der Gruppendeterminante \(\Theta\) entspricht eine der \(k\) primitiven Darstellungen, die ich mit \([\Phi]\) bezeichnen will. Einem Producte \(\Phi^s \Phi'^{s'} \cdots\) entspricht eine Darstellung, die in \(s\) Darstellungen \([\Phi]\), \(s'\) Darstellungen \([\Phi'], \cdots\) zerfällt. Durch die Untersuchung der Determinante der Matrix, die einer gegebenen Darstellung entspricht, kann man daher erkennen, ob die Darstellung eine primitive ist oder nicht, und im letzteren Falle, in welche primitive Darstellungen sie zerlegt werden kann.

Die hier entwickelten durch ihre Einfachheit ausgezeichneten Resultate bilden den Abschluss meiner allgemeinen Untersuchungen über die Gruppendeterminante. Auf einem anderen Wege hat sie \textsc{Molien} in der \emph{D.} \Go{de-F93-s4}{§ 4} citirten Arbeit erhalten.

\NFolio{F96}{484}Zum Schluss gehe ich auf die Herstellung der primitiven Darstellungen näher ein. Um eine solche zu erhalten, braucht man nur eine Lösung eines gewissen Systems von linearen und quadratischen Gleichungen zu berechnen. Jede solche Lösung nenne ich daher ein die Darstellung \Sperr{determinirendes Werthsystem}.

\Head{\SecMark{F96-s1}{§ 1}§ 1.}
In der Matrix \(f\)\textsuperscript{ten} Grades \(u\) seien die Elemente
\[u_{\alpha\beta} \qquad (\alpha, \beta = 1, 2, \cdots f)\]
\(f^2\) von einander unabhängige Variabele. Seien \(v_{\alpha\beta}\) \(f^2\) andere Variabele, und sei
\[w_{\alpha\beta} = u_{\alpha 1} v_{1\beta} + u_{\alpha 2} v_{2\beta} + \cdots + u_{\alpha f} v_{f\beta}.\]
Geht dann die Matrix \(u\) in \(v\) oder \(w\) über, falls man \(u_{\alpha\beta}\) durch \(v_{\alpha\beta}\) oder \(w_{\alpha\beta}\) ersetzt, so ist \(w = uv\).

Die \(n^2\) Elemente \(x_{\varkappa\lambda}\) der Matrix \(n\)\textsuperscript{ten} Grades \(X\) seien lineare Functionen der \(f^2\) Variabelen \(u_{\alpha\beta}\). Sie gehe in \(Y\) oder \(Z\) über, wenn man \(u_{\alpha\beta}\) durch \(v_{\alpha\beta}\) oder \(w_{\alpha\beta}\) ersetzt. Wir wollen untersuchen, wie jene linearen Functionen beschaffen sein müssen, damit \(Z = XY\) sei, wenn \(w = uv\) ist. Ich beschränke mich dabei auf den Fall, wo die Determinante \(|X|\) von Null verschieden ist.

Hat \(X\) jene Eigenschaft, so hat sie auch \(PXP^{-1}\), wo \(P\) eine Matrix von \(n^2\) constanten Elementen und \(|P|\) von Null verschieden ist. Ist ferner \(0\) die Matrix \(f\)\textsuperscript{ten} Grades, deren Elemente sämmtlich verschwinden, und ist \(n = fg\) ein Vielfaches von \(f\), so hat
\[U = \begin{array}{cccc} u & 0 & 0 & \cdots \\ 0 & u & 0 & \cdots \\ 0 & 0 & u & \cdots \\ \dots & \dots & \dots & \dots \end{array}\]
die verlangte Eigenschaft, und ebenso \(P^{-1}UP = X\). Ich will nun umgekehrt zeigen: Ist \(X\) eine beliebige Matrix der betrachteten Art, so muss \(n = fg\) ein Vielfaches von \(f\) sein, und man kann eine constante Matrix \(P\) so bestimmen, dass \(PXP^{-1} = U\) wird.

Ist \(B\) die Hauptmatrix des Grades \(g\), so kann man die Matrix \(U\) des Grades \(fg\) durch eine gewisse Umstellung der Zeilen und die gleiche Umstellung der Spalten auf die Form
\[V = \begin{pmatrix} u_{11} B & u_{12} B & \cdots & u_{1f} B \\ u_{21} B & u_{22} B & \cdots & u_{2f} B \\ \dots & \dots & \dots & \dots \\ u_{f1} B & u_{f2} B & \cdots & u_{ff} B \end{pmatrix}\]
bringen. Die Umstellung der Spalten erfolgt durch Composition von \(U\) mit einer Matrix \(Q\), bei der in jeder Zeile und in jeder Spalte \NFolio{F96}{485}ein Element gleich 1, die anderen gleich 0 sind. Führt man dann in \(UQ\) die nämliche Umstellung der Zeilen aus, so erhält man \(Q'UQ\), wo \(Q'\) die zu \(Q\) conjugirte Matrix ist. Da aber \(Q\) eine orthogonale Matrix ist, so ist \(Q' = Q^{-1}\), also \(V = Q^{-1}UQ\).

Da die Elemente der Matrix \(X\) lineare Functionen von \(u_{11},\penalty300  u_{12},\penalty300  \cdots,\penalty300  u_{ff}\) sind, so kann man \(X = \sum A_{\alpha\beta} u_{\alpha\beta}\) setzen, wo \(A_{\alpha\beta}\) eine constante Matrix \(n\)\textsuperscript{ten} Grades ist. Nun soll \(XY = Z\) sein, also
\[(\sum A_{\alpha\beta} u_{\alpha\beta})(\sum A_{\gamma\delta} v_{\gamma\delta}) = \sum A_{\alpha\gamma} w_{\alpha\gamma} = \sum A_{\alpha\gamma} u_{\alpha\beta} v_{\beta\gamma}.\]
Daher ist \(A_{\alpha\beta} A_{\gamma\delta} = 0\), wenn \(\beta\) von \(\gamma\) verschieden ist, dagegen \(A_{\alpha\beta} A_{\beta\gamma} = A_{\alpha\gamma}\). Da \(A_{11}^2 = A_{11}\) ist, so ist
\[|A_{11} + rE| = r^{n - g_1}(1 + r)^{g_1}.\]
Wäre \(g_1 = 0\), so wäre \(A_{11} = 0\), also auch \(A_{\alpha\beta} = A_{\alpha 1} A_{11} A_{1\beta} = 0\). Daher ist \(g_1 > 0\), und man kann \(P\) so bestimmen, dass \(P^{-1}A_{11}P\) eine Matrix wird, worin \(c_{11} = \cdots c_{g_1, g_1} = 1\)\Sic{f472}, alle anderen Elemente gleich Null sind. Wir denken uns \(X\) durch \(P^{-1}XP\) ersetzt, nehmen also an, dass \(A_{11}\) selbst jene Matrix ist. Nun ist \(A_{11} A_{22} = A_{22} A_{11} = 0\), und mithin sind in \(A_{22}\) die Elemente der ersten \(g_1\) Zeilen und Spalten sämmtlich Null, so dass man \(A_{22}\) auch als eine Matrix des Grades \(n - g_1\) betrachten und als solche transformiren kann. Folglich lässt sich eine Matrix \(n\)\textsuperscript{ten} Grades \(P\), worin die Elemente der ersten \(g_1\) Zeilen und Spalten mit den entsprechenden von \(A_{11}\) übereinstimmen, so bestimmen, dass in \(P^{-1}A_{22}P\) \(c_{g_1 + 1, g_1 + 1} = \cdots = c_{g_1 + g_2, g_1 + g_2} = 1\) wird, alle anderen Elemente aber verschwinden. Dann sind in \(A_{12} = A_{11} A_{12} A_{22}\) nur die Elemente nicht nothwendig Null, welche die Zeilen \(1,\penalty300  2,\penalty300  \cdots g_1\) mit den Spalten \(g_1 + 1,\penalty300  g_1 + 2,\penalty300  \cdots g_1 + g_2\) gemeinsam haben. Nach Ausführung dieser Transformationen ist
\[A_{11} = \begin{array}{cccc} B_{11} & N_{12} & N_{13} & \cdots \\ N_{21} & N_{22} & N_{23} & \cdots \\ N_{31} & N_{32} & N_{33} & \cdots \\ \dots & \dots & \dots & \dots \end{array}, \quad A_{12} = \begin{array}{cccc} N_{11} & B_{12} & N_{13} & \cdots \\ N_{21} & N_{22} & N_{23} & \cdots \\ N_{31} & N_{32} & N_{33} & \cdots \\ \dots & \dots & \dots & \dots \end{array}, \cdots,\]
wo \(B_{\alpha\beta}\) eine Matrix von \(g_\alpha\) Zeilen und \(g_\beta\) Spalten ist, und \(N_{\alpha\beta}\) eine Matrix derselben Art mit lauter verschwindenden Elementen. \(B_{\alpha\alpha}\) ist die Hauptmatrix des Grades \(g_\alpha\). Aus \(A_{\alpha\beta} A_{\beta\gamma} = A_{\alpha\gamma}\) folgt \(B_{\alpha\beta} B_{\beta\gamma} = B_{\alpha\gamma}\). So ist \(B_{12} B_{21} = B_{11}\). Wäre daher \(g_2 < g_1\), so müsste die Determinante von \(B_{11}\) verschwinden. Ebenso folgt aus \(B_{21} B_{12} = B_{22}\), dass \(g_2 \leq g_1\) ist. Mithin ist \(g_1 = g_2 = g_3 = \cdots = g\), und \(n = fg\). Denn wäre \(n > fg\), so beständen die letzten Zeilen und Spalten von \(X\) aus lauter Nullen. Ist \(B\) die Hauptmatrix des Grades \(g\), so ist \(B_{\alpha\alpha} = B\) und \(B_{\alpha\beta} B_{\beta\alpha} = B\). Folglich sind \(B_{\alpha\beta}\) und \(B_{\beta\alpha}\) reciproke Matrizen des Grades \(g\), und ihre \NFolio{F96}{486}Determinanten sind von Null verschieden. Sei \(N\) eine Matrix von \(g^2\) verschwindenden Elementen. Dann ist die Determinante der Matrix \(n\)\textsuperscript{ten} Grades
\[L = \begin{array}{cccc} B_{11} & N & N & \cdots \\ N & B_{12} & N & \cdots \\ N & N & B_{13} & \cdots \\ \dots & \dots & \dots & \dots \end{array}\]
von Null verschieden, und es ist
\[L^{-1} = \begin{array}{cccc} B_{11} & N & N & \cdots \\ N & B_{21} & N & \cdots \\ N & N & B_{31} & \cdots \\ \dots & \dots & \dots & \dots \end{array}.\]

Die Matrix \(LA_{\alpha\beta}L^{-1}\) unterscheidet sich von \(A_{\alpha\beta}\) nur dadurch, dass an Stelle von \(B_{\alpha\beta}\) tritt \(B_{1\alpha} B_{\alpha\beta} B_{\beta 1} = B_{11} = B\). Daher ist \(LXL^{-1} = V\), und damit ist die aufgestellte Behauptung bewiesen.

\Head{\SecMark{F96-s2}{§ 2}§ 2.}
Ist \((x_{PQ^{-1}})\) die Matrix der Gruppe \(h\)\textsuperscript{ter} Ordnung \(\mathfrak{H}\), und ist\FA{q-F96-2-1}
\[z_R = \sum x_P y_Q \qquad (PQ = R), \tag{1.}\]
so ist \((z_{PQ^{-1}}) = (x_{PQ^{-1}})(y_{PQ^{-1}})\). Sei
\[X = (x_{\varkappa\lambda}) \qquad (\varkappa, \lambda = 1, 2, \cdots n)\]
eine Matrix \(n\)\textsuperscript{ten} Grades, deren Determinante nicht verschwindet, und deren \(n^2\) Elemente \(x_{\varkappa\lambda}\) lineare Functionen der \(h\) Variabelen \(x_R\) sind. Sie gehe in \(Y\) oder \(Z\) über, falls man \(x_R\) durch \(y_R\) oder \(z_R\) ersetzt. Ist dann \(Z = XY\) unter der Bedingung \Go{de-q-F96-2-1}{(1.)}, so heisst \(X\) \Sperr{eine zur Gruppe \(\mathfrak{H}\) gehörige Matrix}.

Seien \(\Phi,\penalty300  \Phi',\penalty300  \cdots\) verschiedene Primfactoren der Determinante \(\Theta\) der Gruppe \(\mathfrak{H}\), seien \(f,\penalty300  f',\penalty300  \cdots\) ihre Grade, \(\chi(R),\penalty300  \psi(R),\penalty300  \cdots\) ihre Charaktere, \(\chi'(R) = \chi(R^{-1}),\penalty300  \psi'(R) = \psi(R^{-1}),\penalty300  \cdots\) die conjugirten Charaktere. Dann ist nach \emph{Primfactoren}, \Go{de-F92-s8}{§ 8}
\[\Phi(\varepsilon + u\,\frac{f}{h}\,\chi') = (1 + u)^f, \quad \Phi(\varepsilon + u\,\frac{f'}{h}\,\psi') = 1, \cdots. \tag{2.}\]
Setzt man \(x_R = \frac{f}{h}\,\chi'(R)\), so sei \(X = A\), setzt man \(x_R = \frac{f'}{h}\,\psi'(R)\), so sei \(X = B\), u. s. w. Dann ist
\[\sum \frac{f}{h}\,\chi'(P)\,\frac{f}{h}\,\chi'(Q) = \frac{f}{h}\,\chi'(R), \quad \sum \frac{f}{h}\,\chi'(P)\,\frac{f'}{h}\,\psi'(Q) = 0 \qquad (PQ = R),\]
und mithin \(A^2 = A\), \(B^2 = B\), \(AB = BA = 0\). Da
\[\sum \frac{f}{h}\,\chi'(P) x_Q = \sum x_P\,\frac{f}{h}\,\chi'(Q) \qquad (PQ = R)\] \NFolio{F96}{487}ist, so ist \(A(B,\penalty300  C,\penalty300  \cdots)\) mit jeder Matrix \(X\) vertauschbar. Weil endlich
\[\frac{f}{h}\,\chi'(R) + \frac{f'}{h}\,\psi'(R) + \cdots = \varepsilon_R\]
ist, wenn die Summe über alle \(k\) Charaktere von \(\mathfrak{H}\) erstreckt wird, so ist\FA{q-F96-2-3}
\[A + B + C + \cdots = E. \tag{3.}\]
Mithin ist
\[(E + uAX)(E + uBX)(E + uCX) \cdots = E + u(A + B + C + \cdots)X = E + uX.\]
Alle anderen Glieder in der Entwicklung des symbolischen Productes nach Potenzen von \(u\) verschwinden, weil \(AXBX = ABXX = 0\) ist. Folglich ist auch\FA{q-F96-2-4}
\[|E + uAX|\,|E + uBX| \cdots = |E + uX|. \tag{4.}\]
Diese Determinante aber ist, weil \(X\) eine zur Gruppe \(\mathfrak{H}\) gehörige Matrix ist, ein Product von Potenzen der Primfunctionen \(\Phi(\varepsilon + ux),\penalty300  \Phi'(\varepsilon + ux),\penalty300  \cdots\). Daher ist auch
\[|E + uAX| = \Phi(\varepsilon + ux)^s\, \Phi'(\varepsilon + ux)^t \cdots.\]
Es muss aber \(t = 0\) sein. Denn setzt man \(x_R = \frac{f'}{h}\,\psi'(R)\), also \(X = B\), so wird \(AX = AB = 0\), also die Determinante links gleich 1. Rechts aber ist \(\Phi'(\varepsilon + \frac{f'}{h}\,\psi') = (1 + u)^{f'}\)\Sic{f473}. Folglich ist\FA{q-F96-2-5}
\[|E + uAX| = \Phi(\varepsilon + ux)^s, \qquad |E + uBX| = \Phi'(\varepsilon + ux)^{s'}, \cdots \tag{5.}\]
und mithin nach \Go{de-q-F96-2-4}{(4.)}
\[|X| = \Phi(x)^s\, \Phi'(x)^{s'} \cdots, \tag{6.}\]
und
\[n = fs + f's' + \cdots.\]

Setzt man in der Gleichung \Go{de-q-F96-2-5}{(5.)} \(x_R = \frac{f}{h}\,\chi'(R)\), also \(X = A\), so erhält man\FA{q-F96-2-7}
\[|E + uA| = (1 + u)^{fs}, \qquad |uE - A| = (u - 1)^{fs} u^{n - fs}. \tag{7.}\]
Da \(A^2 = A\) ist, so sind die Elementartheiler dieser Determinante alle linear. Mithin ist der Rang von \(A\) gleich \(r = fs\), und die Hauptunterdeterminanten \(r\)\textsuperscript{ten} Grades von \(A\) sind nicht alle Null, da ihre Summe gleich 1 ist. Ist \(s = 0\), so ist \(r = 0\) und folglich \(A = 0\). In der Summe \Go{de-q-F96-2-3}{(3.)} kommen daher nur die Matrizen \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) wirklich vor, welche aus den Charakteren \(\chi\) solcher Primfunctionen \(\Phi\) gebildet sind, die in \(|X|\) aufgehen. Ist z. B. \(|X|\) eine Potenz von \(\Phi\), so ist \(A = E\). Sei
\[|a_{\varkappa\lambda}| \qquad (\varkappa, \lambda = \alpha_1, \alpha_2, \cdots \alpha_r) \tag{8.}\] \NFolio{F96}{488}eine von Null verschiedene Hauptunterdeterminante \(r\)\textsuperscript{ten} Grades von \(A\). Sei \(r' = f's'\) der Rang von \(B\) und sei
\[|b_{\varkappa\lambda}| \qquad (\varkappa, \lambda = \beta_1, \beta_2, \cdots \beta_{r'})\]
eine von Null verschiedene Hauptunterdeterminante \(r'\)\textsuperscript{ten} Grades von \(B\) u. s. w.

Sei \(M\) die Matrix des Grades \(n = r + r' + \cdots\), deren \(n\) Zeilen aus der Zeile
\[a_{\lambda, \alpha_1} \cdots a_{\lambda, \alpha_r}, b_{\lambda, \beta_1}, \cdots b_{\lambda, \beta_{r'}}, \cdots\]
erhalten werden, indem man \(\lambda = 1,\penalty300  2,\penalty300  \cdots n\) setzt. Ebenso sei \(L'\) die Matrix
\[a_{\alpha_1, \varkappa}, \cdots a_{\alpha_r, \varkappa}, b_{\beta_1, \varkappa}, \cdots b_{\beta_{r'}, \varkappa} \cdots,\]
und \(L\) die conjugirte Matrix. Dann bilde ich die Matrix \(LXM\). Sind \(\varrho\) und \(\sigma\) zwei der Indices \(1,\penalty300  2,\penalty300  \cdots r\), so ist das \(\sigma\)\textsuperscript{te} Element der \(\varrho\)\textsuperscript{ten} Zeile
\[\sum\limits_{\varkappa, \lambda} a_{\alpha\varkappa}\, x_{\varkappa\lambda}\, a_{\lambda\beta},\]
wo \(\alpha = \alpha_\varrho\) und \(\beta = \alpha_\sigma\) ist. Dies ist ein Element der Matrix \(AXA = XAA = XA = AX\), also gleich
\[\xi_{\alpha\beta} = \sum\limits_{\lambda} a_{\alpha\lambda} x_{\lambda\beta} = \sum\limits_{\lambda} x_{\alpha\lambda} a_{\lambda\beta} \tag{9.}\]
und geht aus \(x_{\alpha\beta}\) hervor, indem man darin \(x_R\) durch
\[\xi_R = \sum\limits_{S} \frac{f}{h}\,\chi'(RS^{-1}) x_S \tag{10.}\]
ersetzt. Ist \(\varrho\) eine der Zahlen \(1,\penalty300  2,\penalty300  \cdots r\), und \(\sigma\) eine der Zahlen \(1,\penalty300  2,\penalty300  \cdots r'\), so ist das \((r + \sigma)\)\textsuperscript{te} Element der \(\varrho\)\textsuperscript{ten} Zeile
\[\sum\limits_{\varkappa, \lambda} a_{\alpha\varkappa}\, x_{\varkappa\lambda}\, b_{\lambda\beta},\]
wo \(\alpha = \alpha_\varrho, \beta = \beta_\sigma\) ist. Dies ist ein Element der Matrix \(AXB = XAB = 0\). Folglich zerfällt \(X\)\Sic{f474} in Theilmatrizen der Grade \(r,\penalty300  r',\penalty300  \cdots\), deren erste von den \(r^2\) Elementen
\[(\xi_{\varkappa\lambda}) \qquad (\varkappa, \lambda = \alpha_1, \alpha_2, \cdots \alpha_r)\]
gebildet wird. Darin ist \(x_E\) mit der Matrix
\[N_1 = (a_{\varkappa\lambda}) \qquad (\varkappa, \lambda = \alpha_1, \alpha_2, \cdots \alpha_r)\]
multiplicirt, deren Determinante nicht verschwindet. Ebenso sei
\[N_2 = (b_{\varkappa\lambda}) \qquad (\varkappa, \lambda = \beta_1, \beta_2, \cdots \beta_{r'})\]
und
\[N = \begin{array}{cccc} N_1 & 0 & 0 & \cdots \\ 0 & N_2 & 0 & \cdots \\ 0 & 0 & N_3 & \cdots \\ \dots & \dots & \dots & \dots \end{array}\] \NFolio{F96}{489}Dann zerfällt auch \(LXMN^{-1} = Z\) in Theilmatrizen der Grade \(r,\penalty300  r',\penalty300  \cdots\), deren erste ist\FA{q-F96-2-11}
\[(\xi_{\varkappa\lambda})(a_{\varkappa\lambda})^{-1} \qquad (\varkappa, \lambda = \alpha_1, \alpha_2, \cdots \alpha_r). \tag{11.}\]
In der Matrix \(Z\) ist daher \(x_E\) mit der Hauptmatrix \(E\) multiplicirt. Setzt man nun \(x_R = \varepsilon_R\), also \(X = E\), so wird auch \(Z = E\), und mithin ist \(LMN^{-1} = E\). Daher sind \(|L|\) und \(|M|\) von Null verschieden, und es ist \(MN^{-1} = L^{-1}\). Folglich ist \(Z = LXL^{-1}\) eine zur Gruppe \(\mathfrak{H}\) gehörige Matrix, und ebenso jede der Theilmatrizen, wie \Go{de-q-F96-2-11}{(11.)}, worin sie zerfällt.

Die Matrix \(A\) hat den Rang \(r\). Nach \emph{Primfactoren}, \Go{de-F92-s11}{§ 11} verhalten sich daher die Determinanten \(r\)\textsuperscript{ten} Grades der Matrix \(AX = XA\), wie die entsprechenden der Matrix \(A\), unterscheiden sich also nur durch constante Factoren von einander. Nun ist nach \Go{de-q-F96-2-5}{(5.)} und \Go{de-q-F96-2-7}{(7.)} die Summe der Hauptunterdeterminanten \(r\)\textsuperscript{ten} Grades von \(AX\) gleich \(\Phi(x)^s\) und von \(A\) gleich 1. Folglich ist die Determinante der Matrix \Go{de-q-F96-2-11}{(11.)} gleich \(\Phi(x)^s\).

\Head{\SecMark{F96-s3}{§ 3}§ 3.}
Die Matrix \((x_{PQ^{-1}})\) der Gruppe \(\mathfrak{H}\) habe ich \emph{Darstellung}, \Go{de-F96-s5}{§ 5} in eine aequivalente transformirt, die zerfällt in \(f\) einander gleiche Theilmatrizen\FA{q-F96-3-1}
\[(u_{\alpha\beta}) \qquad (\alpha, \beta = 1, 2 \cdots f) \tag{1.}\]
des Grades \(f\), in \(f'\) einander gleiche Theilmatrizen\FA{q-F96-3-2}
\[(u'_{\alpha\beta}) \qquad (\alpha, \beta = 1, 2, \cdots f') \tag{2.}\]
des Grades \(f'\), u. s. w. Die \(f^2 + f'^2 + \cdots = h\) Elemente \(u_{\alpha\beta},\penalty300  u'_{\alpha\beta},\penalty300  \cdots\) dieser Matrizen sind \(h\) von einander unabhängige lineare Functionen der \(h\) Variabelen \(x_R\). Ihre Determinanten sind
\[|u_{\alpha\beta}| = \Phi(x), |u'_{\alpha\beta}| = \Phi'(x), \cdots.\]
In derselben Weise kann die im vorigen Paragraphen betrachtete zur Gruppe \(\mathfrak{H}\) gehörige Matrix \(X\) in eine aequivalente transformirt werden, die in \(s\) Theilmatrizen \Go{de-q-F96-3-1}{(1.)}, in \(s'\) Theilmatrizen \Go{de-q-F96-3-2}{(2.)} u. s. w. zerfällt.

Ist \(|X|\) durch mehrere verschiedene Primfunctionen \(\Phi,\penalty300  \Phi',\penalty300  \cdots\) theilbar, so kann \(X\) nach \Go{de-F96-s2}{§ 2} in eine zerfallende Matrix transformirt werden, worin jede Theilmatrix eine Potenz einer Primfunction zur Determinante hat. Es genügt daher, die Behauptung für den Fall zu beweisen, dass \(|X| = \Phi^s\) eine Potenz einer Primfunction \(\Phi\) ist.

Die \(h\) Variabelen \(x_R\) sind lineare Functionen der \(h\) Variabelen \(u_{\alpha\beta},\penalty300  u'_{\alpha\beta},\penalty300  \cdots\). Drückt man die Elemente \(x_{\varkappa\lambda}\) von \(X\) durch diese aus, so hängt \(\Phi\), also auch \(|X|\) nur von den \(f^2\) Variabelen \(u_{\alpha\beta}\) ab. Dass aber auch jedes der \(n^2\) Elemente \(x_{\varkappa\lambda}\) nur von diesen Grössen abhängt, ergiebt sich aus den Entwicklungen des \Go{de-F96-s2}{§ 2}. Nach diesen ist im \NFolio{F96}{490}vorliegenden Falle \(A = E\), also \(X = XA\), demnach \(x_{\varkappa\lambda} = \xi_{\varkappa\lambda}\), und mithin kann \(x_{\varkappa\lambda}\) als Function der \(h\) Variabelen \(\xi_R\) dargestellt werden. Unter diesen befinden sich genau \(f^2\) linear unabhängige. Andererseits lässt sich \(\Phi\) durch die \(f^2\) von einander unabhängigen Variabelen \(u_{\alpha\beta}\) darstellen, und nicht durch eine lineare Substitution in eine Function von weniger als \(f^2\) Variabelen transformiren. Folglich sind die \(h\) Grössen \(\xi_R\), und mithin auch die \(n^2\) Grössen \(x_{\varkappa\lambda}\) lineare Functionen der \(f^2\) Variabelen \(u_{\alpha\beta}\).

Ersetzt man \(x_R\) durch \(y_R\) oder \(z_R\), so gehe \(u = (u_{\alpha\beta})\) in \((v)\) oder \((w)\), und \(X\) in \(Y\) oder \(Z\) über. Dann ist \(w = uv\) und \(Z = XY\), falls \(z_R\) durch die Gleichung \Go{de-q-F96-2-1}{(1.)}, \Go{de-F96-s2}{§ 2} definirt ist. Die Elemente \(x_{\varkappa\lambda}\) von \(X\) sind also solche lineare Functionen der Elemente \(u_{\alpha\beta}\) von \(u\), dass \(Z = XY\) ist, wenn \(w = uv\) ist. Demnach ergiebt sich die Möglichkeit der behaupteten Transformation von \(X\) aus den Entwicklungen des \Go{de-F96-s1}{§ 1}.

Man hätte bei diesem Beweise auch die Sätze des \Go{de-F96-s2}{§ 2} entbehren können und nur den Sätzen des \Go{de-F96-s1}{§ 1} eine etwas allgemeinere Fassung zu geben brauchen. Statt von einer Matrix \(u\) kann man von mehreren Matrizen \(u,\penalty300  u',\penalty300  \cdots\) der Grade \(f,\penalty300  f',\penalty300  \cdots\) ausgehen, deren \(f^2 + f'^2 + \cdots\) Elemente lauter von einander unabhängige Variabele sind. Die Elemente der Matrix \(X\) sind dann lineare Functionen aller dieser Variabelen, und es ist \(Z = XY\), wenn gleichzeitig \(w = uv,\penalty300  w' = u'v',\penalty300  \cdots\) ist. Indessen ist die in \Go{de-F96-s2}{§ 2} ausgeführte Transformation auch an sich von Interesse, weil dazu nur die Kenntniss der Charaktere erforderlich ist.

\Head{\SecMark{F96-s4}{§ 4}§ 4.}
Jeder Primfactor \(f\)\textsuperscript{ten} Grades \(\Phi\) der Gruppendeterminante \(\Theta\) lässt sich als eine Determinante \(f\)\textsuperscript{ten} Grades darstellen, deren Elemente \(f^2\) von einander unabhängige lineare Functionen der \(h\) Variabelen \(x_R\) sind. Diese Darstellung kann so gewählt werden, dass die Elemente der Determinante eine zur Gruppe \(\mathfrak{H}\) gehörige Matrix bilden. Die \(f\)\textsuperscript{te} Potenz von \(\Phi\) habe ich (\emph{Darstellung}, \Go{de-F96-s3}{§ 3}) durch eine Determinante des Grades \(f^2\) ausgedrückt. Diese Darstellung ist dadurch ausgezeichnet, dass ihre Elemente alle aus der linearen Function \(\sum \chi(R) x_R\) erhalten werden, indem man die \(h\) Variabelen \(x_R\) in besonderer Weise permutirt. Jede Determinante des Grades \(f^2\) gebildet aus den Elementen der Matrix
\[\sum\limits_{R} \chi(R) x_{PRQ^{-1}} \tag{1.}\]
ist bis auf einen constanten Factor gleich \(\Phi^f\).

Ich will nun zeigen, dass auch die Determinante \(f\)\textsuperscript{ten} Grades, die gleich \(\Phi\) ist, auf eine ähnliche Form gebracht werden kann. Auch zur \NFolio{F96}{491}Bestimmung dieser Determinante genügt es, eine einzige lineare Function \(\sum a_{R^{-1}} x_R\) zu berechnen. Dann ist jede Determinante \(f\)\textsuperscript{ten} Grades der Matrix
\[x_{P, Q} = \sum\limits_{R} a_{R^{-1}}\, x_{PRQ^{-1}} \tag{2.}\]
bis auf einen constanten Factor gleich \(\Phi\). Während aber der Charakter \(\chi(R)\) durch die Primfunction \(\Phi\) vollständig bestimmt ist, können die \(h\) Grössen \(a_R\) auf unendlich viele Arten gewählt werden, abgesehen von dem Falle \(f = 1\), wo beide Darstellungen zusammenfallen. Dies liegt daran, dass \(\chi(PQ) = \chi(QP)\) ist, während die Grössen \(a_R\) dieser Bedingung nicht genügen.

Um zu dieser Darstellung von \(\Phi\) zu gelangen, brauche ich einige Hülfssätze über Matrizen, die zwar bekannt sind, aber hier kurz entwickelt werden sollen. Zur Bequemlichkeit der Darstellung bezeichne ich mit den Zeichen \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) nicht nur Matrizen \(h\)\textsuperscript{ten} Grades, sondern zugleich bilineare Formen, deren Coefficienten die Elemente jener Matrizen sind, wie in meiner Arbeit \emph{\Go{de-F12}{Über lineare Substitutionen und bilineare Formen}}, \textsc{Crelle's} Journal Bd. 84. Die folgenden Sätze gelten für eine beliebige Matrix \(K\) (a. a. O. § 13), sollen aber hier nur für eine solche abgeleitet werden, deren charakteristische Determinante \(|uE - K|\) lauter lineare Elementartheiler hat. Dann kann man eine Substitution \(P\) (d. h. eine Matrix \(P\) von nicht verschwindender Determinante) so bestimmen, dass die bilineare Form \(P^{-1}KP\) die Normalform
\[\varrho(u_1 v_1 + \cdots + u_f v_f) + \varrho'\, (u_{f+1} v_{f+1} + \cdots + u_{f+f'} v_{f+f'}) + \cdots\]
annimmt. Hier sind \(\varrho,\penalty300  \varrho',\penalty300  \cdots\) die verschiedenen Wurzeln jener charakteristischen Gleichung, und zwar \(\varrho\) eine \(f\)fache, \(\varrho'\) eine \(f'\)fache, u. s. w. Da die für \(u = \varrho\) verschwindenden Elementartheiler von \(|uE - K|\) alle linear sind, so fängt die Entwicklung\FA{q-F96-4-3}
\[(uE - K)^{-1} = \frac{A}{u - \varrho} + \cdots \tag{3.}\]
mit der \((-1)\)\textsuperscript{ten} Potenz von \(u - \varrho\) an. Aus der Normalform ist ersichtlich, dass \(P^{-1}AP = u_1 v_1 + \cdots + u_f v_f\) ist. Mithin hat \(A\) den Rang \(f\), genügt der Gleichung\FA{q-F96-4-4}
\[A^2 = A, \tag{4.}\]
und es ist
\[|E + uA| = (u + 1)^f. \tag{5.}\]
Folglich ist die Summe der Hauptunterdeterminanten \(f\)\textsuperscript{ten} Grades von \(A\) gleich 1. In der Matrix \(A\), worin die Unterdeterminanten \((f + 1)\)\textsuperscript{ten} Grades sämmtlich verschwinden, können daher die Hauptunterdeterminanten \(f\)\textsuperscript{ten} Grades nicht alle Null sein. Ist ferner\NFolio{F96}{492}
\[(uE - K)^{-1} = \frac{B}{u - \varrho'} + \cdots,\]
so ist \(P^{-1}BT = u_{f+1} v_{f+1} + \cdots + u_{f+f'} v_{f+f'}\)\Sic{f475}, und folglich ist
\[AB = BA = 0. \tag{6.}\]

Ohne die Normalform zu benutzen, kann man zu diesen Sätzen durch die folgenden Betrachtungen gelangen. Indem man die Gleichung \Go{de-q-F96-4-3}{(3.)} einmal quadrirt, das andere Mal nach \(u\) differentiirt, erhält man die beiden Relationen
\[(uE - K)^{-2} = \frac{A^2}{(u - \varrho)^2} + \cdots, \qquad -(uE - K)^{-2} = -\frac{A}{(u - \varrho)^2} + \cdots,\]
aus denen sich sofort die Eigenschaft \Go{de-q-F96-4-4}{(4.)} ergiebt. (Vergl. \textsc{Weierstrass}, Monatsber. 1858, S. 215).

Aus der identischen Gleichung
\[(uE - K)\left((uE - K)^{-1} - (vE - K)^{-1}\right)(vE - K) = (vE - K) - (uE - K) = (v - u)E\]
folgt die Relation
\[-\frac{(uE - K)^{-1} - (vE - K)^{-1}}{u - v} = (uE - K)^{-1}(vE - K)^{-1}.\]
Entwickelt man diese Ausdrücke nach aufsteigenden Potenzen von \(u - \varrho\) und \(v - \varrho'\), so erhält man
\[-\frac{1}{(u - \varrho) - (v - \varrho') + (\varrho - \varrho')}\left(\frac{A}{u - \varrho} + \cdots - \frac{B}{v - \varrho'} - \cdots\right) = \frac{AB}{(u - \varrho)(v - \varrho')} + \cdots.\]
Sind \(u - \varrho\) und \(v - \varrho'\) hinlänglich klein, so kommen in der Entwicklung des ersten Factors der linken Seite nur positive Potenzen von \(u - \varrho\) und \(v - \varrho'\) vor, und folglich findet sich links keine negative Potenz von \(u - \varrho\) mit einer negativen von \(v - \varrho'\) multiplicirt. Daher ist \(AB = 0\).

Da \((uE - K)^{-1}\) eine echt gebrochene rationale Function von \(u\) ist, so ist
\[(uE - K)^{-1} = \frac{A}{u - \varrho} + \frac{B}{u - \varrho'} + \cdots. \tag{7.}\]
Entwickelt man beide Seiten dieser Gleichung nach absteigenden Potenzen von \(u\), so ergiebt sich durch Vergleichung der Coefficienten
\[E = A + B + C + \cdots, \qquad K = \varrho A + \varrho' B + \varrho'' C + \cdots. \tag{8.}\]

Dass endlich der Rang von \(A\) gleich \(f\) ist, kann man so einsehen. Ist \(\psi(u) = (u - \varrho)(u - \varrho')(u - \varrho'') \cdots\), so ist \(\psi(K) = 0\) die Gleichung niedrigsten Grades, der \(K\) genügt. Ist dann
\[\frac{\psi(u) - \psi(v)}{u - v} = \psi(u, v),\] \NFolio{F96}{493}so ist auch
\[\frac{\psi(u)E - \psi(K)}{uE - K} = \psi(u, K),\]
also
\[(uE - K)^{-1} = \frac{\psi(u, K)}{\psi(u)}.\]
Daher ist
\[A = \frac{\psi(\varrho, K)}{\psi'(\varrho)} = g(K),\]
wo
\[\psi'(\varrho) g(v) = \psi(\varrho, v) = \frac{\psi(v)}{v - \varrho} = (v - \varrho')(v - \varrho'') \cdots\]
ist. Mithin ist \(g(\varrho) = 1\), \(g(\varrho') = 0\), \(g(\varrho'') = 0, \cdots\).

Nun folgt aus \Go{de-q-F96-4-3}{(3.)}
\[\left((\varrho E - K) + (u - \varrho)E\right)\left(\frac{A}{u - \varrho} + \cdots\right) = E,\]
und mithin ist\FA{q-F96-4-9}
\[(\varrho E - K)A = 0. \tag{9.}\]
Da die Determinante \(|uE - K|\) \(f\) lineare Elementartheiler \(u - \varrho\) hat, so ist der Rang der Matrix \(\varrho E - K\) gleich \(h - f\). Nach Gleichung \Go{de-q-F96-4-9}{(9.)} kann daher der Rang der Matrix \(A\) höchstens gleich \(f\) sein. Er muss gleich \(f\) sein, wenn sich unter den verschiedenen Spalten von \(A\) \(f\) unabhängige Lösungen der linearen Gleichungen
\[(\varrho e_{\alpha 1} - k_{\alpha 1}) v_1 + (\varrho e_{\alpha 2} - k_{\alpha 2}) v_2 + \cdots + \varrho(e_{\alpha h} - k_{\alpha h}) v_h = 0\text{\Sic{f476}}\]
finden, wenn sich also zeigen lässt: Ist \(X\) irgend eine Lösung der Gleichung \((\varrho E - K)X = 0\), so kann man \(Y\) so bestimmen, dass \(X = AY\) ist. Nun folgt aus \(KX = \varrho X\), dass \(K^2 X = \varrho KX = \varrho^2 X,\penalty300  \cdots,\penalty300  K^n X = \varrho^n X\), also auch \(g(K)X = g(\varrho)X\) ist, wenn \(g(v)\) eine ganze Function von \(v\) ist. Ist, wie oben, \((v - \varrho)\psi'(\varrho) g(v) = \psi(v)\), so ist \(g(K) = A\), \(g(\varrho) = 1\), also \(AX = X\), womit die Behauptung bewiesen ist.

\Head{\SecMark{F96-s5}{§ 5}§ 5.}
In der Gruppenmatrix \(X = (x_{PQ^{-1}})\) gebe ich den \(h\) unabhängigen Variabelen \(x_R\) solche constanten Werthe \(x_R = k_R\), dass die \(f + f' + \cdots\) Wurzeln \(\varrho\), \(\varrho'\), \(\cdots\) der Gleichung \(\Phi(k - u\varepsilon)\Phi'(k - u\varepsilon) \cdots = 0\) alle unter einander verschieden sind. Ist dann \(\varrho\) eine Wurzel der Gleichung \(f\)\textsuperscript{ten} Grades \(\Phi(k - u\varepsilon) = 0\), so hat die charakteristische Determinante der Matrix \(K = (k_{PQ^{-1}})\) \(f\) lineare Elementartheiler \(u - \varrho\). Ist nun, nach Potenzen von \(u - \varrho\) (oder \(u - \varrho', \cdots\)) entwickelt
\[(uE - K)^{-1} = \frac{A}{u - \varrho} + \cdots = \frac{B}{u - \varrho'} + \cdots, \tag{1.}\] \NFolio{F96}{494}so bieten die Matrizen \(A,\penalty300  B,\penalty300  \cdots\) dieselben Symmetrieverhältnisse dar wie \(X\), d. h. man kann \(A = (a_{PQ^{-1}}), B = (b_{PQ^{-1}}) \cdots\) setzen. Dann ist \(A^2 = A, AB = 0\), also\FA{q-F96-5-2}
\[\sum a_P a_Q = a_R \qquad (PQ = R) \tag{2.}\]
und\FA{q-F96-5-3}
\[\sum a_P b_Q = 0 \qquad (PQ = R). \tag{3.}\]
Die Matrix \(A\) hat den Rang \(f\) und ist eine ganze Function von \(K\), \(A = g(K)\), und zwar ist \(g(\varrho) = 1\), für jede andere Wurzel aber \(g(\varrho') = 0\). Sind also \(\varrho\), \(\varrho_1\), \(\cdots\) \(\varrho_{f-1}\) die Wurzeln der Gleichung \(\Phi(k - u\varepsilon) = 0\), so sind \(g(\varrho) = 1,\penalty300  g(\varrho_1) = 0,\penalty300  \cdots g(\varrho_{f-1}) = 0\) die der Gleichung \(\Phi(a - u\varepsilon) = 0\), wie ich \emph{Primfactoren}, \Go{de-F92-s3}{§ 3} gezeigt habe.

Demnach ist\FA{q-F96-5-4}
\[\Phi(a + u\varepsilon) = u^{f-1}(u + 1), \quad \Phi'(a + u\varepsilon) = u^{f'}, \quad \Phi''(a + u\varepsilon) = u^{f''}, \cdots. \tag{4.}\]
Ist \(x_{PQ} = x_{QP}\), so ist \(\Phi(x)\) gleich der \(f\)\textsuperscript{ten} Potenz einer linearen Function der Variabelen \(x_R\). Der ersten Gleichung nach können daher die Grössen \(a_R\) jene Eigenschaft nicht besitzen, falls \(f > 1\) ist.

Nun ist die Summe der Wurzeln der Gleichung \(\Phi(x - u\varepsilon) = 0\) gleich \(\sum \chi(R) x_R\). Daher ist, wenn \(\psi\) irgend einen der \(k - 1\) von \(\chi\) verschiedenen Charaktere bezeichnet,\FA{q-F96-5-5}
\[\sum\limits_{R} \chi(R) a_R = 1, \qquad \sum\limits_{R} \psi(R) a_R = 0. \tag{5.}\]
Ein System von \(h\) Grössen \(a_R\), das den Gleichungen \Go{de-q-F96-5-2}{(2.)} und \Go{de-q-F96-5-5}{(5.)} genügt, nenne ich ein die Primfunction \(\Phi\) oder die entsprechende primitive Darstellung der Gruppe \(\mathfrak{H}\) \Sperr{determinirendes Werthsystem}.

Durchläuft \(R\) die \(h_\varrho\) Elemente der \(\varrho\)\textsuperscript{ten} Classe, so sei
\[\sum\limits_{(\varrho)} a_R = h_\varrho a_\varrho.\]
Da \(\chi(R)\) für diese \(h_\varrho\) Elemente denselben Werth \(\chi_\varrho\) hat, so folgt aus \Go{de-q-F96-5-5}{(5.)}
\[\sum\limits_{\varrho} h_\varrho \chi_\varrho a_\varrho = 1, \qquad \sum h_\varrho \psi_\varrho a_\varrho = 0.\]
Durch diese \(k\) Gleichungen sind aber die \(k\) Grössen \(a_\varrho\) vollständig bestimmt. Nach \emph{Gruppencharaktere}, \Go{de-F91-s3}{§ 3} genügen ihnen die Werthe
\[a_\varrho = \frac{1}{h} \chi_{\varrho'}.\]
Mithin ist\FA{q-F96-5-6}
\[\sum\limits_{(\varrho)} a_R = \frac{h_\varrho}{h} \chi_{\varrho'}, \qquad \sum\limits_{S} a_{S^{-1}RS} = \chi(R^{-1}). \tag{6.}\]
Z. B. ist\FA{q-F96-5-7}
\[a_E = \frac{f}{h}. \tag{7.}\] \NFolio{F96}{495}Die \(k\) linearen Gleichungen \Go{de-q-F96-5-5}{(5.)} sind den \(k\) linearen Gleichungen \Go{de-q-F96-5-6}{(6.)} völlig aequivalent. Den Gleichungen \Go{de-q-F96-5-2}{(2.)} und \Go{de-q-F96-5-5}{(5.)}, durch die wir ein die Primfunction \(\Phi\) determinirendes Werthsystem \(a_R\) definirt haben, sind aber auch die Gleichungen \Go{de-q-F96-5-2}{(2.)} und \Go{de-q-F96-5-4}{(4.)} aequivalent. Denn oben haben wir \Go{de-q-F96-5-5}{(5.)} aus \Go{de-q-F96-5-4}{(4.)} erhalten. Benutzt man aber die Bezeichnungen \emph{Primfactoren}, \Go{de-F92-s1}{§ 1}, \Go{de-q-F92-1-6}{(6.)}, so ist nach \Go{de-q-F96-5-2}{(2.)} \(a_R^{(2)} = a_R\), also auch \(a_R^{(n)} = a_R\). Nun ist die Summe der \(n\)\textsuperscript{ten} Potenzen der Wurzeln der Gleichung \(\Phi(a - u\varepsilon) = 0\) gleich
\[\sum\limits_{R} \chi(R) a_R^{(n)} = \sum\limits_{R} \chi(R) a_R = 1,\]
und da durch die Potenzsummen die Wurzeln völlig bestimmt sind, so ist eine derselben 1, die andere \(f - 1\) Null. Ebenso erkennt man, dass die \(f'\) Wurzeln der Gleichung \(\Phi'(a - u\varepsilon) = 0\) alle verschwinden. Daher ist die Determinante \(h\)\textsuperscript{ten} Grades
\[|a_{PQ^{-1}} + u\varepsilon_{PQ^{-1}}| = (u + 1)^f u^{h-f}.\]
In Folge der Gleichung \(A^2 = A\) sind ihre Elementartheiler alle linear. Mithin hat die Matrix \(A\) den Rang \(f\) und die Matrix \(A - E\) den Rang \(h - f\).

Ist \(H\) ein festes, \(R\) ein veränderliches Element von \(\mathfrak{H}\), und setzt man (unabhängig von der in Gleichung \Go{de-q-F96-5-3}{(3.)} benutzten Bezeichnung) \(b_R = a_{H^{-1}RH}\), so genügen die \(h\) Grössen \(b_R\) den Gleichungen \Go{de-q-F96-5-2}{(2.)} und \Go{de-q-F96-5-5}{(5.)}, bilden also ein die Function \(\Phi\) determinirendes Werthsystem. Sind allgemeiner \(v_R\) \(h\) unabhängige Variabele, ist \(V = (v_{PQ^{-1}})\) und \(V^{-1}AV = B = (b_{PQ^{-1}})\), so bilden die \(h\) Grössen \(b_R\) ein solches Werthsystem (\emph{Primfactoren}, \Go{de-F92-s1}{§ 1}, \Go{de-q-F92-1-9}{(9.)}). Wie ich jetzt zeigen will, erhält man jedes solche Werthsystem auf diese Weise, d. h. indem man für \(V\) jede Gruppenmatrix von nicht verschwindender Determinante setzt.

Sind in der Gruppenmatrix \(X = (x_{PQ^{-1}})\) die \(h\) Grössen \(x_R\) unabhängige Variabele, so kann man (\emph{D.} \Go{de-F93-s5}{§ 5}) eine constante Matrix \(L\) (deren \(h^2\) Elemente von den Variabelen \(x_R\) unabhängig sind, und deren Determinante nicht verschwindet) so bestimmen, dass \(L^{-1}XL = Z\) zerfällt in \(f\) Matrizen \(Z_1,\penalty300  Z_2,\penalty300  \cdots Z_f\) des Grades \(f\), die in den Elementen übereinstimmen, in \(f'\) Matrizen \(Z_{f+1}, \cdots Z_{f+f'}\) des Grades \(f'\), u. s. w. Die \(f^2 + f'^2 + \cdots = h\) Elemente der Matrizen \(Z_1,\penalty300  Z_{f+1},\penalty300  \cdots\) sind \(h\) von einander unabhängige lineare Functionen der \(h\) Variabelen \(x_R\). Wenn daher \(C\) irgend eine Matrix ist, die in derselben Weise zerfällt, wie \(Z\), und wofür \(C_1 = C_2 = \cdots C_f,\penalty300  C_{f+1} = \cdots C_{f+f'},\penalty300  \cdots\) ist, so kann \(LCL^{-1}\) aus \(X\) erhalten werden, indem man den Variabelen \(x_R\) bestimmte Werthe ertheilt. Die charakteristische Determinante von \(Z_1\) ist \(\Phi(x - u\varepsilon)\), die von \(Z_{f+1}\) ist \(\Phi'(x - u\varepsilon)\) u. s. w. Die Zeichen \(L\), \(Z\), \(C\) bedeuten hier keine Gruppenmatrizen.

Setzt man \(x_R = a_R\), so mögen \(Z\) und \(Z_\lambda\) in \(C\) und \(C_\lambda\) übergehen. Da \(A^2 = A\) ist, so sind die Elementartheiler von \(|uE - A|\) alle linear, \NFolio{F96}{496}also auch die von \(|uE - C|\). Zerfällt aber eine Determinante in Theile, so sind ihre Elementartheiler die der einzelnen Theile zusammengenommen. Folglich sind auch die Elementartheiler von
\[|uE_1 - C_1| = (u - 1) u^{f-1}\]
linear. Nun sei \(B = (b_{PQ^{-1}})\) eine zweite Matrix, deren Elemente den Bedingungen \Go{de-q-F96-5-2}{(2.)} und \Go{de-q-F96-5-6}{(6.)} genügen. Dann zerfällt \(L^{-1}BL = D\) entsprechend in die Theile \(D_1,\penalty300  D_2,\penalty300  \cdots\), und \(uE_1 - C_1\) und \(uE_1 - D_1\) stimmen in den Elementartheilern überein. Daher kann man eine Matrix \(M_1\) von nicht verschwindender Determinante so bestimmen, dass \(M_1^{-1} C_1 M_1 = D_1\) ist. Stimmen \(M_2, \cdots M_f\) in den Elementen mit \(M_1\) überein, so ist auch \(M_2^{-1} C_2 M_2 = D_2\), u. s. w. Ebenso bestimme man \(M_{f+1},\penalty300  M_{f+2},\penalty300  \cdots\), und setze aus diesen Theilen die Matrix \(M\) zusammen. Dann ist \(LML^{-1} = K\) eine Gruppenmatrix, und aus \(M^{-1}CM = D\) folgt
\[(LML^{-1})^{-1}(LCL^{-1})(LML^{-1}) = LDL^{-1}\]
oder \(K^{-1}AK = B\).

Nunmehr ist es auch leicht, die allgemeinste Gruppenmatrix \(V\) anzugeben, die \(A\) in \(B\) transformirt. Sind nämlich \(u_R\) \(h\) unabhängige Variabele, und ist \(U = (u_{PQ^{-1}})\), so ist
\[V = AUB + (E - A)U(E - B). \tag{8.}\]
Denn aus den Gleichungen \(A^2 = A\) und \(B^2 = B\) folgt \(AV = AUB\) und \(VB = AUB\), also \(AV = VB\). Ist ferner \(K\) irgend eine gegebene Gruppenmatrix, die der Bedingung \(K^{-1}AK = B\) genügt, so kann man den Variabelen \(u_R\) solche Werthe geben, dass \(V = K\) wird. Denn dann ist \(AK = KB, (E - A)K = K(E - B)\). Setzt man also \(U = K\), so wird
\[\begin{aligned} V = A(KB) + (E - A)\left(K(E - B)\right) &= A(AK) + (E - A)\left((E - A)K\right) \\ &= AK + (E - A)K = K. \end{aligned}\]

Nun habe ich oben die Existenz einer Gruppenmatrix \(K\) bewiesen, deren Determinante nicht verschwindet, und die der Bedingung \(AK = KB\) genügte. Für \(U = K\) ist daher \(|V|\) von Null verschieden, und folglich kann \(|V|\) für unbestimmte \(u_R\) nicht verschwinden.

Mit Hülfe des eben entwickelten Satzes kann man aus den quadratischen und linearen Gleichungen \Go{de-q-F96-5-2}{(2.)} und \Go{de-q-F96-5-5}{(5.)} allgemeinere lineare Relationen zwischen den Grössen \(a_R\) herleiten. Die Gruppenmatrix \(C = \left(\frac{f}{h}\,\chi'(PQ^{-1})\right)\) ist mit jeder Gruppenmatrix vertauschbar und genügt der Gleichung \(C^2 = C\). Setzt man also \(AC = L = (l_{PQ^{-1}})\), so ist \(L^2 = L\). Auch den Gleichungen \Go{de-q-F96-5-5}{(5.)} genügen die Grössen \(l_R\), wie sich aus \emph{Primfactoren}, \Go{de-F92-s5}{§ 5}, \Go{de-q-F92-5-6}{(6.)} oder § 8 leicht ergiebt. Daher kann man eine Gruppenmatrix \(K\) so bestimmen, dass \(A = K^{-1}ACK = K^{-1}AKC\) wird, oder wenn man \(K^{-1}AK = M\) setzt, \(MC = A\).

\NFolio{F96}{497}Mithin ist \(AC = MC^2 = MC = A\). Ist \(\Psi\) ein von \(\Phi\) verschiedener Primfactor von \(\Theta\), \(\psi\) sein Charakter und \(D = \left(\frac{h}{f'}\,\psi'(PQ^{-1})\right)\)\Sic{f477}, so ist \(CD = 0\), und daher auch \(AD = (AC)D = A(CD) = 0\). Ist \(b_R\) irgend ein die Primfunction \(\Psi\) determinirendes Werthsystem und \(B = (b_{PQ^{-1}})\), so ist \(B = BD\), und mithin \(AB = (AC)(BD) = (AB)(CD) = 0\). Ist \(X\) eine beliebige Gruppenmatrix, so kann man \(B\) durch \(XBX^{-1}\) ersetzen. Daher ist auch \(A(XBX^{-1}) = 0\) und folglich
\[AXB = 0. \tag{9.}\]

Die \(h\) Grössen \(a_R\) genügen demnach den Gleichungen \(AC = A\) oder\FA{q-F96-5-10}
\[\sum\limits_{R} \chi(RS^{-1}) a_R = \frac{h}{f} a_S \tag{10.}\]
und \(AD = 0\), oder\FA{q-F96-5-11}
\[\sum\limits_{R} \psi(RS^{-1}) a_R = 0. \tag{11.}\]

Die letzteren sind, wie die obige Herleitung der Relation \(AD = 0\) aus \(AC = 0\)\Sic{f478} zeigt, eine Folge der ersteren. Diese Gleichungen \Go{de-q-F96-5-10}{(10.)} aber, oder \((E - C)A = 0\), enthalten, da der Rang der Matrix \(E - C\) gleich \(h - f^2\) ist, genau \(h - f^2\) unabhängige homogene lineare Relationen zwischen den \(h\) Grössen \(a_R\). Die \(k\) Gleichungen \Go{de-q-F96-5-5}{(5.)} sind aber unter den Gleichungen \Go{de-q-F96-5-10}{(10.)} und \Go{de-q-F96-5-11}{(11.)} enthalten, falls man zu diesen noch die nicht homogene Gleichung \Go{de-q-F96-5-7}{(7.)} hinzunimmt. In der That ist die Anzahl der aufgestellten unabhängigen linearen Gleichungen zwischen den \(h\) Grössen \(a_R\) \(h - f^2 + 1 \geq k\), weil \(h - k = (f^2 - 1) + (f'^2 - 1) + (f''^2 - 1) + \cdots\) ist.

Die Gleichungen \Go{de-q-F96-5-5}{(5.)} lassen sich auf die Form \Go{de-q-F96-5-6}{(6.)} bringen. In derselben Weise lassen sich die Gleichungen \Go{de-q-F96-5-10}{(10.)} und \Go{de-q-F96-5-11}{(11.)} in\FA{q-F96-5-12}
\[f \sum\limits_{(\varrho)} a_{PRQ} = h_\varrho \chi_{\varrho'} a_{PQ} \tag{12.}\]
transformiren, wo \(R\) die \(h_\varrho\) Elemente der \(\varrho\)\textsuperscript{ten} Classe durchläuft.

\Head{\SecMark{F96-s6}{§ 6}§ 6.}
Ist \(X = (x_{PQ^{-1}})\) irgend eine Gruppenmatrix, so setze ich \(\bar{X} = (x_{Q^{-1}P})\). Ist dann \(Z = XY\), so ist \(\bar{Z} = \bar{Y}\bar{X}\). Die beiden Matrizen \(X\) und \(\bar{Y}\) sind mit einander vertauschbar. Seien \(u_1, \cdots u_f\) die Wurzeln der Gleichung \(\Phi(x - u\varepsilon) = 0\), und \(v_1, \cdots v_f\) die der Gleichung \(\Phi(y - u\varepsilon) = 0\). Ist dann \(g(u, v)\) eine ganze Function von \(u\) und \(v\), so sind die Wurzeln der charakteristischen Gleichung der Matrix \(g(X, \bar{Y})\) die \(f^2\) Grössen
\[g(u_1, v_1), g(u_1, v_2), \cdots g(u_1, v_f), g(u_2, v_1), \cdots g(u_f, v_f)\]
und die \(f'^2 + f''^2 + \cdots\) Grössen, die aus den anderen Primfactoren \(\Phi',\penalty300  \Phi'',\penalty300  \cdots\) von \(\Theta\) in analoger Weise gebildet sind (\emph{Primfactoren}, \Go{de-F92-s10}{§ 10}).

\NFolio{F96}{498}Daher sind die Wurzeln der charakteristischen Gleichung der Matrix \(X\bar{A}\) gleich \(u_1,\penalty300  u_2,\penalty300  \cdots u_f,\penalty300  0,\penalty300  0,\penalty300  \cdots 0\), und folglich ist\FA{q-F96-6-1}
\[|E + uX\bar{A}| = (1 + u_1 u) \cdots (1 + u_f u) = \Phi(\varepsilon + ux). \tag{1.}\]

Die Elemente der Matrix \(X\bar{A} = \bar{A}X\) sind
\[\begin{aligned} x_{P, Q} &= \sum\limits_{R} x_{PR^{-1}}\, a_{Q^{-1}R} = \sum\limits_{R} a_{R^{-1}P}\, x_{RQ^{-1}} \\ &= \sum\limits_{R} a_{Q^{-1}R^{-1}P}\, x_R = \sum\limits_{R} a_{R^{-1}}\, x_{PRQ^{-1}}. \end{aligned} \tag{2.}\]

Ersetzt man in der Matrix \(X = (x_{PQ^{-1}})\) \(P\) durch \(P^{-1}\) und \(Q\) durch \(Q^{-1}\), so erhält man die Matrix \((x_{P^{-1}Q})\). Diese geht also aus jener hervor, indem man die Zeilen und die Spalten in gleicher Weise unter einander vertauscht. Daher sind beide Matrizen einander ähnlich. Dasselbe Resultat ergiebt sich aus der leicht zu beweisenden Identität
\[(y_{PQ})(x_{PQ^{-1}}) = (x_{P^{-1}Q})(y_{PQ}).\]
Vertauscht man dann in \((x_{P^{-1}Q})\) die Zeilen mit den Spalten, so erhält man die Matrix \(\bar{X} = (x_{Q^{-1}P})\). Für die Matrix \(\bar{X}\) ist daher die Gesammtheit aller Unterdeterminanten \(f\)\textsuperscript{ten} Grades dieselbe wie für \(X\). Mithin ist auch der Rang von \(\bar{A}\) gleich \(f\). Nach \emph{Primfactoren}, \Go{de-F92-s11}{§ 11} verhalten sich daher die Unterdeterminanten \(f\)\textsuperscript{ten} Grades der Matrix \(X\bar{A} = \bar{A}X\) wie die entsprechenden Unterdeterminanten \(f\)\textsuperscript{ten} Grades der Matrix \(\bar{A}\). Nun ist nach \Go{de-q-F96-6-1}{(1.)} die Summe aller Unterdeterminanten\Sic{f479} \(f\)\textsuperscript{ten} Grades von \(X\bar{A}\) gleich \(\Phi(x)\). Mithin ist jede Unterdeterminante \(f\)\textsuperscript{ten} Grades von \(X\bar{A}\) gleich der entsprechenden von \(\bar{A}\), multiplicirt mit \(\Phi(x)\),
\[|x_{P, Q}| = \Phi(x)|a_{Q^{-1}P}| \qquad (P = A_1, \cdots A_f; Q = B_1, \cdots B_f). \tag{3.}\]

In der Matrix \(f\)\textsuperscript{ten} Grades
\[(x_{P, Q})_f \qquad (P = A_1, \cdots A_f; Q = B_1, \cdots B_f)\]
ist \(x_E\) mit der Matrix \((a_{Q^{-1}P})_f\) multiplicirt. Ist deren Determinante von Null verschieden, so ist, wie ich jetzt zeigen will,\FA{q-F96-6-4}
\[(x_{P, Q})_f\, (a_{Q^{-1}P})_f^{-1} \qquad (P = A_1, \cdots A_f; Q = B_1, \cdots B_f) \tag{4.}\]
\Sperr{eine zur Gruppe \(\mathfrak{H}\) gehörige Matrix}.

Setzt man \(E - A = B\), so ist der Rang von \(B\) gleich \(h - f = g\), und es ist
\[\sum a_P a_Q = a_R, \qquad \sum b_P b_Q = b_R, \qquad \sum a_P b_Q = \sum b_P a_Q = 0 \qquad (PQ = R).\]
Die beiden Determinanten \(f\)\textsuperscript{ten} und \(g\)\textsuperscript{ten} Grades
\[|a_{Q^{-1}P}| \qquad (P = A_1, \cdots A_f; Q = B_1, \cdots B_f) \tag{5.}\]
und
\[|b_{Q^{-1}P}| \qquad (P = C_1, \cdots C_g; Q = D_1, \cdots D_g)\] \NFolio{F96}{499}seien von Null verschieden. Sei \(M\) die Matrix \(h\)\textsuperscript{ten} Grades, deren Zeilen man aus der Zeile
\[a_{B_1^{-1}R}, \cdots a_{B_f^{-1}R}, b_{D_1^{-1}R}, \cdots b_{D_g^{-1}R}\]
erhält, indem man für \(R\) die \(h\) Elemente von \(\mathfrak{H}\) setzt. Sei \(L'\) die Matrix, deren Zeilen man in derselben Weise aus
\[a_{R^{-1}A_1}, \cdots a_{R^{-1}A_f}, b_{R^{-1}C_1}, \cdots b_{R^{-1}C_g}\]
erhält, und sei \(L\) die zu \(L'\) conjugirte Matrix.

Ich bilde nun die Matrix \(LXM\). Seien \(\alpha\) und \(\beta\) zwei der Indices \(1,\penalty300  2,\penalty300  \cdots f\), und \(\gamma\) und \(\delta\) zwei der Indices \(1,\penalty300  2,\penalty300  \cdots g\). Dann ist in jener Matrix das \(\beta\)\textsuperscript{te} Element der \(\alpha\)\textsuperscript{ten} Zeile
\[\sum\limits_{R, S} a_{R^{-1}A_\alpha}\, x_{RS^{-1}}\, a_{B_\beta^{-1}S} = \sum\limits_{R, S} a_{R^{-1}P}\, x_{RS^{-1}}\, a_{Q^{-1}S},\]
falls man \(A_\alpha = P, B_\beta = Q\) setzt. Dies ist ein Element der Matrix \(\bar{A}X\bar{A} = X\bar{A}\bar{A} = X\bar{A}\), also gleich \(x_{P, Q}\). Das \((f + \delta)\)\textsuperscript{te} Element der \(\alpha\)\textsuperscript{ten} Zeile ist, falls man \(A_\alpha = P, D_\delta = Q\) setzt,
\[\sum\limits_{R, S} a_{R^{-1}P}\, x_{RS^{-1}}\, b_{Q^{-1}S}.\]
Dies ist ein Element der Matrix \(\bar{A}X\bar{B} = X\bar{A}\bar{B} = 0\), verschwindet also. Ebenso verschwindet das \(\beta\)\textsuperscript{te} Element der \((f + \gamma)\)\textsuperscript{ten} Zeile. Endlich ist das \((f + \delta)\)\textsuperscript{te} Element der \((f + \gamma)\)\textsuperscript{ten} Zeile, falls man \(C_\gamma = P, D_\delta = Q\) setzt,
\[\sum\limits_{R, S} b_{R^{-1}P}\, x_{RS^{-1}}\, b_{Q^{-1}S}.\]
Dies ist ein Element der Matrix \(\bar{B}X\bar{B} = X\bar{B}\bar{B} = X\bar{B} = X - X\bar{A}\), also gleich \(x_{PQ^{-1}} - x_{P, Q}\).

Die Elemente der Matrix \(LXM\) sind lineare Functionen der \(h\) Variabelen \(x_R\). Sie kann daher als eine lineare Verbindung von \(h\) constanten Matrizen aufgefasst werden, deren jede mit einer der \(h\) Variabelen \(x_R\) multiplicirt ist. Speciell ist \(x_E\) mit der Matrix
\[\begin{pmatrix} a_{B_\beta^{-1}A_\alpha} & 0 \\ 0 & b_{D_\delta^{-1}C_\gamma} \end{pmatrix} = N\]
multiplicirt, deren Determinante nicht verschwindet. Die Matrix \(LXMN^{-1}\) zerfällt in eine Matrix \(f\)\textsuperscript{ten} Grades
\[(x_{P, Q})(a_{Q^{-1}P})^{-1} \qquad (P = A_1, \cdots A_f; Q = B_1, \cdots B_f)\]
und eine Matrix \(g\)\textsuperscript{ten} Grades
\[(x_{PQ^{-1}} - x_{P, Q})(\varepsilon_{PQ^{-1}} - a_{Q^{-1}P})^{-1}. \qquad (P = C_1, \cdots C_g; Q = D_1, \cdots D_g)\]
Giebt man in dieser Darstellung den Variabelen \(x_R\) den Werth \(\varepsilon_R\), setzt man also \(X = E\), so erhält man \(LMN^{-1} = E\). Daher sind die Determinanten von \(L\) und \(M\) von Null verschieden, und es ist \(MN^{-1} = L^{-1}\). \NFolio{F96}{500}Nun ist aber \(LXL^{-1}\) eine zur Gruppe \(\mathfrak{H}\) gehörige Matrix. Da sie in zwei Matrizen \(f\)\textsuperscript{ten} und \(g\)\textsuperscript{ten} Grades zerfällt, so hat jeder der beiden Theile dieselbe Eigenschaft. Demnach ist \Go{de-q-F96-6-4}{(4.)} eine zur Gruppe \(\mathfrak{H}\) gehörige Matrix, deren Determinante gleich \(\Phi(x)\) ist.

Ist also \(\Phi\) einer der \(k\) Primfactoren der Determinante der Gruppe \(\mathfrak{H}\), so braucht man nur irgend ein jene Function determinirendes Werthsystem \(a_R\) zu kennen, um die der Primfunction \(\Phi\) entsprechende primitive Darstellung der Gruppe \(\mathfrak{H}\) durch lineare Substitutionen angeben zu können.

\selectlanguage{german}\frenchspacing
\UnitStart{F97}{1}{1900. Die Charaktere der symmetrischen Gruppe}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1900, pp.~516–534}
\NFolio{F97}{516}\ChapTitle{Über die Charaktere der symmetrischen Gruppe.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
\Center{(Vorgetragen am 26. April [s. oben S. 417].)}
\ShortRule
Die sämmtlichen Permutationen von \(n\) Symbolen \(1,\penalty300  2,\penalty300  \cdots n\) sind die Elemente einer Gruppe \(\mathfrak{H}\) der Ordnung \(h = n!\), die man die \emph{symmetrische} nennt. Eine Permutation kann stets und nur in einer Weise als Product von cyklischen Vertauschungen dargestellt werden, von denen nicht zwei ein Symbol gemeinsam haben. Damit zwei Permutationen in Bezug auf \(\mathfrak{H}\) conjugirt seien, ist nothwendig und hinreichend, dass sie aus gleich vielen Cyklen derselben Ordnung zusammengesetzt sind. Bestehen die Permutationen der \(\varrho\)\textsuperscript{ten} Classe \((\varrho = 0,\penalty300  1,\penalty300  \cdots k - 1)\) aus \(\alpha\) Cyklen der Ordnung 1, \(\beta\) Cyklen der Ordnung 2, \(\gamma\) Cyklen der Ordnung 3, \(\cdots\), so ist ihre Anzahl nach \textsc{Cauchy} gleich
\[h_\varrho = \frac{n!}{1^\alpha \alpha!\, 2^\beta \beta!\, 3^\gamma \gamma! \cdots}. \tag{1.}\]
Die Anzahl \(k\) der Classen conjugirter Elemente, worin die \(h\) Permutationen zerfallen, ist gleich der Anzahl der Lösungen der Gleichung\FA{q-F97-0-2}
\[n = \alpha + 2\beta + 3\gamma + \cdots \tag{2.}\]
durch positive ganze Zahlen \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\), die auch Null sein können, oder auch gleich der Anzahl der verschiedenen Zerlegungen der Zahl\FA{q-F97-0-3}
\[n = n_1 + n_2 + \cdots \tag{3.}\]
in eine unbestimmte Anzahl positiver Theile.

Um die \(k\) Charaktere der Gruppe \(\mathfrak{H}\)
\[\chi_\varrho^{(\varkappa)} \qquad (\varrho = 0, 1, \cdots k - 1; \varkappa = 0, 1, \cdots k - 1)\]
zu berechnen, benutze ich \(k\) bestimmte Untergruppen von \(\mathfrak{H}\). Nachdem die Zahl \(n\) in die Summanden \Go{de-q-F97-0-3}{(3.)} zerlegt ist, bilde man alle Permutationen, die nur die ersten \(n_1\) Symbole unter sich vertauschen, ebenso nur die folgenden \(n_2\) Symbole, u. s. w. Diese Permutationen bilden eine Gruppe \(\mathfrak{G}\) der Ordnung
\[g = n_1!\, n_2! \cdots. \tag{4.}\]
Jede Permutation \(R\) von \(\mathfrak{G}\) zerfällt in eine Permutation \(R_1\) unter den ersten \(n_1\) Symbolen, eine Permutation \(R_2\) unter den folgenden \(n_2\) Symbolen, \NFolio{F97}{517}u. s. w. Besteht \(R_\nu\) aus \(\alpha_\nu\) Cyklen der Ordnung 1, \(\beta_\nu\) Cyklen der Ordnung 2, \(\cdots\), so ist\FA{q-F97-0-5}
\[n_1 = \alpha_1 + 2\beta_1 + \cdots, \qquad n_2 = \alpha_2 + 2\beta_2 + \cdots, \cdots, \tag{5.}\]
und wenn \(R\) in \(\mathfrak{H}\) der \(\varrho\)\textsuperscript{ten} Classe angehört,\FA{q-F97-0-6}
\[\alpha = \alpha_1 + \alpha_2 + \cdots, \qquad \beta = \beta_1 + \beta_2 + \cdots. \tag{6.}\]
Die Anzahl der in \(\mathfrak{G}\) enthaltenen Permutationen dieser Classe ist daher
\[g_\varrho = \sum \frac{n_1!}{1^{\alpha_1} \alpha_1!\, 2^{\beta_1} \beta_1! \cdots}\, \frac{n_2!}{1^{\alpha_2} \alpha_2!\, 2^{\beta_2} \beta_2! \cdots} \cdots,\]
die Summe erstreckt über alle Lösungen der Gleichungen \Go{de-q-F97-0-5}{(5.)} und \Go{de-q-F97-0-6}{(6.)}. Haben diese Gleichungen keine Lösung, so ist \(g_\varrho = 0\). Sonst ist, da
\[\frac{h}{h_\varrho} = 1^\alpha \alpha!\, 2^\beta \beta!\, 3^\gamma \gamma! \cdots \tag{7.}\]
ist,
\[\frac{hg_\varrho}{gh_\varrho} = \sum \frac{\alpha!}{\alpha_1!\, \alpha_2! \cdots}\, \frac{\beta!}{\beta_1!\, \beta_2! \cdots} \cdots.\]
Seien \(x_1,\penalty300  x_2,\penalty300  \cdots x_m\) unabhängige Variabele, deren Anzahl \(m\) nicht kleiner ist als die Anzahl der Theile \(n_1,\penalty300  n_2,\penalty300  \cdots\) von \(n\). Dann ist diese Summe, ausgedehnt über alle Lösungen der Gleichungen \Go{de-q-F97-0-5}{(5.)} und \Go{de-q-F97-0-6}{(6.)}, gleich dem Coefficienten von \(x_1^{n_1} x_2^{n_2} \cdots\) in der Entwicklung des Productes\FA{q-F97-0-8}
\[(x_1 + x_2 + \cdots + x_m)^\alpha\, (x_1^2 + x_2^2 + \cdots + x_m^2)^\beta\, (x_1^3 + x_2^3 + \cdots + x_m^3)^\gamma \cdots \tag{8.}\]
nach Potenzen der Veränderlichen.

Dieses für die folgende Untersuchung grundlegende Ergebniss lässt sich auch ohne jede Rechnung so einsehen: Sei \(R = C_1 C_2 \cdots C_s\) eine Permutation der \(\varrho\)\textsuperscript{ten} Classe, die aus \(s\) Cyklen von je \(c_1,\penalty300  c_2,\penalty300  \cdots,\penalty300  c_s\) Symbolen besteht, so dass
\[n = c_1 + c_2 + \cdots + c_s \tag{9.}\]
ist. Nach den Entwicklungen in \Go{de-F94-s1}{§ 1} meiner Arbeit \emph{\Go{de-F94}{Über Relationen zwischen den Charakteren einer Gruppe und denen ihrer Untergruppen}}, Sitzungsberichte 1898, die ich im Folgenden mit \emph{U.} citiren werde, giebt die Zahl \(\frac{hg_\varrho}{gh_\varrho}\) an, wie viele der \(\frac{h}{g}\) Untergruppen von \(\mathfrak{H}\), die mit \(\mathfrak{G}\) conjugirt sind, die Permutation \(R\) enthalten. Man findet diese Gruppen, indem man die \(n\) Symbole auf alle möglichen Arten in Systeme von je \(n_1,\penalty300  n_2,\penalty300  \cdots\) Symbolen theilt, und die Symbole jedes dieser Systeme in jeder Weise unter sich vertauscht. Die Anzahl der so erhaltenen Gruppen ist
\[\frac{h}{g} = \frac{n!}{n_1!\, n_2! \cdots},\] \NFolio{F97}{518}sie brauchen aber nicht alle unter einander verschieden zu sein. Damit \(R\) in einer dieser Gruppen vorkomme, muss es möglich sein, aus einigen der Cyklen \(C_1,\penalty300  C_2,\penalty300  \cdots C_s\) eine Permutation von \(n_1\) Symbolen zu bilden, aus einigen anderen eine solche von \(n_2\) Symbolen, u. s. w. Dies ist auf so viele Weisen ausführbar, als man die Zahlen \(n_1,\penalty300  n_2,\penalty300  \cdots\) als Summen der Zahlen \(c_1,\penalty300  c_2,\penalty300  \cdots c_s\) darstellen kann. Diese Anzahl ist aber gleich dem Coefficienten von \(x_1^{n_1} x_2^{n_2} \cdots\) in der Entwicklung des Productes
\[(x_1^{c_1} + x_2^{c_1} + \cdots + x_m^{c_1})(x_1^{c_2} + x_2^{c_2} + \cdots + x_m^{c_2}) \cdots (x_1^{c_s} + x_2^{c_s} + \cdots + x_m^{c_s}), \tag{10.}\]
das, abgesehen von der gewählten Bezeichnung, mit dem Ausdrucke \Go{de-q-F97-0-8}{(8.)} übereinstimmt. Sind unter den Zahlen \(n_1,\penalty300  n_2,\penalty300  \cdots\) oder unter den Zahlen \(c_1,\penalty300  c_2,\penalty300  \cdots\) mehrere einander gleiche, so sind zwei Zerlegungen auch dann als verschieden anzusehen, wenn sie sich nur durch die Bezeichnung der darin vorkommenden Zahlen unterscheiden. Denn wenn auch \(c_1 = c_2\) ist, so ist doch \(C_1\) von \(C_2\) verschieden.

Nach der Formel \emph{U.} \Go{de-F94-s1}{§ 1}, \Go{de-q-F94-1-9}{(9.)} lässt sich \(\frac{hg_\varrho}{gh_\varrho}\) als eine lineare Verbindung der Charaktere von \(\mathfrak{H}\) mit ganzzahligen Coefficienten darstellen (oder anders ausgedrückt, ist das System der \(k\) Zahlen \(\frac{hg_\varrho}{gh_\varrho}\) durch den \Sperr{Modul} theilbar, der von den \(k^2\) Werthen der \(k\) Charaktere gebildet wird). Jede solche Verbindung will ich einen \emph{zusammengesetzten Charakter} von \(\mathfrak{H}\) nennen. In der Entwicklung der ganzen symmetrischen Function \(n\)\textsuperscript{ten} Grades \Go{de-q-F97-0-8}{(8.)} nach Potenzen von \(x_1,\penalty300  x_2,\penalty300  \cdots x_m\) ist daher jeder Coefficient ein zusammengesetzter Charakter von \(\mathfrak{H}\), d. h. der Werth eines solchen Charakters für die durch die Exponenten \(\alpha,\penalty300  \beta,\penalty300  \gamma \cdots\) bestimmte Classe \((\varrho)\).

\Head{\SecMark{F97-s2}{§ 2}§ 2.}
Das Product aller Differenzen der \(m\) Variabelen \(x_1,\penalty300  x_2,\penalty300  \cdots x_m\) sei
\[\Delta(x_1, x_2, \cdots x_m) = (x_2 - x_1)(x_3 - x_1)(x_3 - x_2) \cdots (x_m - x_{m-1}).\]
In der Entwicklung dieser Function vom Grade \(\frac{1}{2}m(m - 1)\) hat jedes Glied die Gestalt
\[\pm x_1^{k_1} x_2^{k_2} \cdots x_m^{k_m},\]
wo \(k_1,\penalty300  k_2,\penalty300  \cdots k_m\) die Zahlen \(0,\penalty300  1,\penalty300  \cdots m - 1\) in irgend einer Reihenfolge sind. Je nachdem diese Permutation eine positive oder eine negative ist, ist der Coefficient des Gliedes gleich \(+1\) oder \(-1\). Auch wenn \(k_1,\penalty300  k_2,\penalty300  \cdots k_m\) irgend \(m\) positive oder negative Zahlen sind, benutze ich im Folgenden das Zeichen
\[[k_1, k_2, \cdots k_m] = \text{sign.}\, \Delta(k_1, k_2, \cdots k_m). \tag{1.}\] \NFolio{F97}{519}Es hat den Werth 0, wenn zwei der \(m\) Zahlen einander gleich sind, sonst den Werth \(+1\) oder \(-1\), je nachdem unter den Differenzen \(k_2 - k_1,\penalty300  k_3 - k_1,\penalty300  k_3 - k_2,\penalty300  \cdots\) eine gerade oder ungerade Anzahl negativ sind, je nachdem in der Folge \(k_1,\penalty300  k_2,\penalty300  \cdots k_m\) eine gerade oder ungerade Anzahl von Inversionen vorkommt.

Dann ist in dem Producte\FA{q-F97-2-2}
\[(x_1 + x_2 + \cdots + x_m)^\alpha (x_1^2 + x_2^2 + \cdots + x_m^2)^\beta (x_1^3 + x_2^3 + \cdots + x_m^3)^\gamma \cdots \Delta(x_1, x_2, \cdots x_m) \tag{2.}\]
jeder Coefficient eine ganzzahlige lineare Verbindung gewisser Coefficienten des Ausdrucks \Go{de-q-F97-0-8}{(8.)}, \Go{de-F97}{§ 1} und mithin ebenfalls ein zusammengesetzter Character von \(\mathfrak{H}\). Wie ich darauf gekommen bin, die symmetrische Function \Go{de-q-F97-0-8}{(8.)}, \Go{de-F97}{§ 1} durch Multiplication mit dem Differenzenproducte in eine alternirende zu verwandeln, geht aus dem folgenden Beweise deutlich hervor. In dieser alternirenden Function bezeichne ich den Coefficienten von
\[x_1^{\lambda_1} x_2^{\lambda_2} \cdots x_m^{\lambda_m} \quad \text{mit} \quad [\lambda_1, \lambda_2, \cdots \lambda_m]\chi_\varrho^{(\lambda)}.\]
Das Symbol \((\lambda)\) bezeichnet das System der \(m\) Exponenten \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_m\), deren Summe\FA{q-F97-2-3}
\[\lambda_1 + \lambda_2 + \cdots + \lambda_m = n + \frac{1}{2}m(m - 1) \tag{3.}\]
ist, und das Symbol \((\varrho)\) die durch die Zahlen \(\alpha,\penalty300  \beta,\penalty300  \gamma \cdots\) der Zerlegung \Go{de-q-F97-0-2}{(2.)}, \Go{de-F97}{§ 1} bestimmte Classe conjugirter Elemente von \(\mathfrak{H}\). Ebenso wie die Classen denke ich mir die verschiedenen Lösungen der Gleichung \Go{de-q-F97-2-3}{(3.)}, wobei es auf die Reihenfolge der Summanden nicht ankommt, ganz willkürlich numerirt und mit \((0),\penalty300  (1),\penalty300  \cdots\) allgemein mit \((\lambda)\) bezeichnet.

Für ein bestimmtes \(\lambda\) bilden, wie ich jetzt zeigen werde, die \(k\) Zahlen
\[\chi_\varrho^{(\lambda)} \qquad (\varrho = 0, 1, \cdots k - 1)\]
einen (einfachen) Charakter von \(\mathfrak{H}\), für verschiedene \(\lambda\) verschiedene Charaktere. Ist \(m = n\), so giebt es gerade \(k\) Systeme von je \(r\)\Sic{f480} verschiedenen Zahlen, die der Bedingung
\[\varkappa_1 + \varkappa_2 + \cdots + \varkappa_n = \frac{1}{2}n(n + 1) \tag{4.}\]
genügen. Denn ordnet man in einer Lösung die Summanden so, dass\FA{q-F97-2-5}
\[\varkappa_1 < \varkappa_2 < \cdots < \varkappa_n \tag{5.}\]
ist, so entspricht ihr eine Zerlegung der Zahl \(n\) in die Theile
\[\varkappa_1 \leq \varkappa_2 - 1 \leq \varkappa_3 - 2 \leq \cdots \leq \varkappa_n - n + 1\]
und umgekehrt. Mithin liefert die alternirende Function\FA{q-F97-2-6}
\[\begin{aligned} &(x_1 + x_2 + \cdots + x_n)^\alpha (x_1^2 + x_2^2 + \cdots + x_n^2)^\beta (x_1^3 + x_2^3 + \cdots + x_n^3)^\gamma \cdots \Delta(x_1, x_2, \cdots x_n) \\ &\qquad = \sum\limits_{(\varkappa)} [\varkappa_1, \varkappa_2, \cdots \varkappa_n]\chi_\varrho^{(\varkappa)}\, x_1^{\varkappa_1} x_2^{\varkappa_2} \cdots x_n^{\varkappa_n} \end{aligned} \tag{6.}\] \NFolio{F97}{520}die Werthe der \(k\) Charaktere der symmetrischen Gruppe \(\mathfrak{H}\). Man erhält sie schon alle, indem man in dieser Summe von \(n!\,k\) Gliedern nur die \(k\) betrachtet, worin die Exponenten der Bedingung \Go{de-q-F97-2-5}{(5.)} genügen.

Zwischen den Charakteren \(\psi_\varrho^{(\varkappa)}\) einer Gruppe \(\mathfrak{H}\) bestehen die Relationen
\[\sum\limits_{\varrho} h_\varrho \psi_\varrho^{(\varkappa)} \psi_\varrho^{(\varkappa')} = h, \qquad \sum\limits_{\varrho} h_\varrho \psi_\varrho^{(\varkappa)} \psi_\varrho^{(\lambda)} = 0, \tag{7.}\]
falls \((\lambda)\) von dem zu \((\varkappa)\) inversen (conjugirten complexen) Charakter \((\varkappa')\) verschieden ist. Nun sei
\[\chi_\varrho = \sum\limits_{\varkappa} r_\varkappa \psi_\varrho^{(\varkappa)}\]
ein zusammengesetzter Charakter, seien also die Coefficienten \(r_\varkappa\) posisitive\Sic{f481} oder negative ganze Zahlen. Dann ist, weil \(\psi_\varrho^{(\varkappa')} = \psi_{\varrho'}^{(\varkappa)}\) ist,
\[\sum\limits_{\varrho} h_\varrho \chi_\varrho \chi_{\varrho'} = h \sum\limits_{\varkappa} r_\varkappa^2.\]
Kann man also zeigen, dass diese Summe gleich \(h\) ist, so muss eine der Zahlen \(r_\varkappa\) gleich \(\pm 1\), die \(k - 1\) anderen gleich 0 sein. Ist überdies \(\chi_0\) eine positive ganze Zahl, falls (0) die Hauptclasse ist, so folgt daraus, dass \(\chi_\varrho\) ein (einfacher) Charakter ist. Kennt man mehrere solche Charaktere \(\chi_\varrho^{(\varkappa)},\penalty300  \chi_\varrho^{(\lambda)},\penalty300  \cdots\) und ist
\[\sum\limits_{\varrho} h_\varrho \chi_\varrho^{(\varkappa)} \chi_{\varrho'}^{(\lambda)} = 0,\]
so sind sie von einander verschieden.

Für die symmetrische Gruppe vereinfachen sich diese Formeln noch dadurch, dass die in der Formel \Go{de-q-F97-2-6}{(6.)} auftretenden Charaktere \(\chi_\varrho^{(\varkappa)}\) nur reelle Werthe haben, also den inversen Charakteren gleich sind.

\Head{\SecMark{F97-s3}{§ 3}§ 3.}
Um die aufgestellte Behauptung zu beweisen, führe ich ein zweites System von \(m\) unabhängigen Variabelen \(y_1,\penalty300  y_2,\penalty300  \cdots y_m\) ein und bilde die Summe\FA{q-F97-3-1}
\[\begin{aligned} &\sum\limits_{\varrho} \frac{h_\varrho}{h} (x_1 + \cdots + x_m)^\alpha (x_1^2 + \cdots + x_m^2)^\beta \cdots (y_1 + \cdots + y_m)^\alpha (y_1^2 + \cdots + y_m^2)^\beta \cdots \\ &= \sum \frac{1}{1^\alpha \alpha!} (x_1 + \cdots + x_m)^\alpha (y_1 + \cdots + y_m)^\alpha \frac{1}{2^\beta \beta!} (x_1^2 + \cdots + x_m^2)^\alpha (y_1^2 + \cdots + y_m^2)^\beta \cdots. \end{aligned}\text{\Sic{f482}} \tag{1.}\]
Beschränkt man die Exponenten \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\) zunächst nicht durch die Bedingung\FA{q-F97-3-2}
\[\alpha + 2\beta + 3\gamma + \cdots = n, \tag{2.}\]
sondern ertheilt jedem die Werthe von 0 bis \(\infty\), so ist die Summe dieser Reihe
\[e^{(x_1 + \cdots + x_m)(y_1 + \cdots + y_m) + \frac{1}{2}(x_1^2 + \cdots + x_m^2)(y_1^2 + \cdots + y_m^2) + \cdots}.\]

\NFolio{F97}{521}Führt man in jedem Gliede die Multiplication aus, so wird der Exponent gleich
\[-l(1 - x_1 y_1) - l(1 - x_1 y_2) - l(1 - x_2 y_1) - \cdots - l(1 - x_m y_m).\]
Folglich ist die Summe gleich dem reciproken Werthe des Productes
\[(1 - x_1 y_1)(1 - x_1 y_2)(1 - x_2 y_1) \cdots (1 - x_m y_m).\]
Multiplicirt man daher den betrachteten Ausdruck noch mit
\[\Delta(x_1, x_2, \cdots x_m)\, \Delta(y_1, y_2, \cdots y_m),\]
so wird er nach einer bekannten Formel von \textsc{Cauchy} gleich der Determinante \(m\)\textsuperscript{ten} Grades
\[\left|\frac{1}{1 - x_\mu y_\nu}\right| \qquad (\mu, \nu = 1, 2, \cdots m)\]
oder ausgerechnet
\[\sum\limits_{\mu} [\mu_1, \mu_2, \cdots \mu_m] \frac{1}{(1 - x_{\mu_1} y_1)(1 - x_{\mu_2} y_2) \cdots (1 - x_{\mu_m} y_m)}.\]
Nun ist
\[\frac{1}{1 - xy} = \sum\limits_{\lambda}{}_0^\infty\, x^\lambda y^\lambda,\]
und folglich ist die Determinante gleich
\[\sum\limits_{\lambda} \sum\limits_{\mu} [\mu_1, \mu_2, \cdots \mu_m] x_{\mu_1}^{\lambda_1} y_1^{\lambda_1}\, x_{\mu_2}^{\lambda_2} y_2^{\lambda_2} \cdots x_{\mu_m}^{\lambda_m} y_m^{\lambda_m},\]
oder wenn man in jedem Gliede die Factoren in geeigneter Weise umstellt,\FA{q-F97-3-3}
\[\sum\limits_{\varkappa, \lambda} [\varkappa_1, \varkappa_2, \cdots \varkappa_m][\lambda_1, \lambda_2, \cdots \lambda_m] x_1^{\varkappa_1} x_2^{\varkappa_2} \cdots x_m^{\varkappa_m}\, y_1^{\lambda_1} y_2^{\lambda_2} \cdots y_m^{\lambda_m}. \tag{3.}\]
Jeder der \(m\) Exponenten \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_m\) durchläuft die Werthe von 0 bis \(\infty\). Sind zwei dieser Exponenten einander gleich, so hat das Glied den Coefficienten 0. Für jedes System von \(m\) verschiedenen Exponenten durchlaufen \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_m\) die \(m!\) Permutationen von \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_m\).

Nimmt man in der Summe \Go{de-q-F97-3-1}{(1.)} nur die Glieder, die der Bedingung \Go{de-q-F97-3-2}{(2.)} genügen, so hat man sich in der Reihe \Go{de-q-F97-3-3}{(3.)} auf die Glieder zu beschränken, worin\FA{q-F97-3-4}
\[\lambda_1 + \lambda_2 + \cdots + \lambda_m = n + \frac{1}{2}m(m - 1) \tag{4.}\]
ist. Daher ist diese endliche Reihe nach \Go{de-q-F97-2-6}{(6.)}, \Go{de-F97-s2}{§ 2} gleich
\[\sum\limits_{\varkappa, \lambda} \left(\sum\limits_{\varrho} \frac{h_\varrho}{h} \chi_\varrho^{(\varkappa)} \chi_\varrho^{(\lambda)}\right) [\varkappa_1, \cdots \varkappa_m][\lambda_1, \cdots \lambda_m] x_1^{\varkappa_1} \cdots x_m^{\varkappa_m}\, y_1^{\lambda_1} \cdots y_m^{\lambda_m},\]
wo über alle Werthsysteme \(\varkappa, \lambda\) zu summiren ist, die der Bedingung \Go{de-q-F97-3-4}{(4.)} und der analogen Bedingung
\[\varkappa_1 + \varkappa_2 + \cdots + \varkappa_m = n + \frac{1}{2}m(m - 1)\]
genügen. Wenn sich also \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_m\) von \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_m\) nicht durch die Reihenfolge allein unterscheiden, so ist\NFolio{F97}{522}
\[\sum\limits_{\varrho} h_\varrho \chi_\varrho^{(\varkappa)} \chi_\varrho^{(\lambda)} = 0,\]
im anderen Falle aber ist die Summe gleich \(h\). Damit ist der wesentliche Theil des Beweises erledigt, und es ist nur noch zu zeigen, dass die Zahlen \(\chi_0^{(\varkappa)} = f^{(\varkappa)}\) positiv sind.

Für die Hauptclasse (0) ist \(\alpha = n\), \(\beta = 0\), \(\gamma = 0, \cdots\), und daher ist
\[(x_1 + x_2 + \cdots + x_m)^n\, \Delta(x_1, x_2 \cdots x_m) = \sum [\lambda_1, \cdots \lambda_m] f^{(\lambda)} x_1^{\lambda_1} \cdots x_m^{\lambda_m}. \tag{5.}\]
Die linke Seite ist gleich
\[\left(\sum \frac{n!}{\mu_1! \cdots \mu_m!}\, x_1^{\mu_1} \cdots x_m^{\mu_m}\right)(\sum [\varkappa_1, \cdots \varkappa_m] x_1^{\varkappa_1} \cdots x_m^{\varkappa_m}),\]
wo \(n = \mu_1 + \cdots + \mu_m\) ist, und \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_m\) eine der \(m!\) Permutationen der Zahlen \(0,\penalty300  1,\penalty300  \cdots m - 1\) bedeutet. Die Function \(\frac{1}{\mu!} = \frac{1}{\Pi(\mu)}\) ist Null, wenn \(\mu\) negativ ist. Das Product der beiden Summen ist gleich \(n!\) mal
\[\sum [\varkappa_1, \cdots \varkappa_m] \frac{1}{(\lambda_1 - \varkappa_1)!} \cdots \frac{1}{(\lambda_m - \varkappa_m)!}\, x_1^{\lambda_1} \cdots x_m^{\lambda_m}.\]

In dieser Summe ist der Coefficient von \(x_1^{\lambda_1} \cdots x_m^{\lambda_m}\) gleich der Determinante \(m\)\textsuperscript{ten} Grades
\[\frac{f^{(\lambda)}}{h} = \left|\frac{1}{(\lambda_\mu - \nu + 1)!}\right| \qquad (\mu, \nu = 1, 2, \ldots m).\]
Multiplicirt man die Elemente der \(\mu\)\textsuperscript{ten} Zeile mit \(\lambda_\mu!\), und dividirt man die der \(\nu\)\textsuperscript{ten} Spalte durch \((\nu - 1)!\), so erhält man
\[\frac{\lambda_1! \cdots \lambda_m!}{0! \cdots (m - 1)!}\, \frac{f^{(\lambda)}}{h} = \left|\binom{\lambda_\mu}{\nu - 1}\right|.\]
Das Zeichen
\[\binom{x}{n} = \frac{x(x - 1) \cdots (x - n + 1)}{1 \cdot 2 \cdots n}\]
brauche ich auch in dem Falle, wo \(x\) eine Variabele ist. Die Zeilen der letzten Determinante sind die Werthe der Functionen
\[\binom{x}{0}, \binom{x}{1}, \cdots \binom{x}{m - 1} \text{ für } x = \lambda_1, \lambda_2, \cdots \lambda_m.\]
Die Grade dieser Functionen sind \(0, 1 \cdots m - 1\). Sind also \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_m\) unabhängige Variabele, so ist diese Determinante gleich \(\Delta(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_m)\) bis auf einen constanten Divisor \(\Delta(0,\penalty300  1,\penalty300  \cdots m - 1)\), den man erhält, indem man \(\lambda_1 = 0,\penalty300  \lambda_2 = 1,\penalty300  \cdots \lambda_m = m - 1\) setzt. Da
\[\Delta(0, 1, \cdots m - 1) = 0!\, 1! \cdots (m - 1)!\]
ist, so ist\FA{q-F97-3-6}
\[f^{(\lambda)} = \frac{n!\, \Delta(\lambda_1, \lambda_2, \cdots \lambda_m)}{\lambda_1!\, \lambda_2! \cdots \lambda_m!}, \tag{6.}\]
also positiv, wenn \(\lambda_1 < \lambda_2 < \cdots < \lambda_m\) ist.

\NFolio{F97}{523}\Head{\SecMark{F97-s4}{§ 4}§ 4.}
Um die \(k\) verschiedenen Charaktere zu erhalten, müssen wir \(m = n\) setzen. Dann ist \(\chi^{(\varkappa)}\) durch ein System von \(n\) Zahlen\FA{q-F97-4-1}
\[(\varkappa) = \varkappa_1, \varkappa_2, \cdots \varkappa_n \tag{1.}\]
charakterisirt, die den Bedingungen\FA{q-F97-4-2}
\[\varkappa_1 + \varkappa_2 + \cdots + \varkappa_n = \frac{1}{2}n(n + 1), \qquad 0 \leq \varkappa_1 < \varkappa_2 < \cdots < \varkappa_n \tag{2.}\]
genügen. Was die Beziehung zwischen den beiden Entwicklungen \Go{de-q-F97-2-2}{(2.)} und \Go{de-q-F97-2-6}{(6.)}, \Go{de-F97-s2}{§ 2} betrifft, so ist
\[[\lambda_1, \lambda_2, \cdots \lambda_m]\chi_\varrho^{(\lambda)} = [\varkappa_1, \varkappa_2, \cdots \varkappa_n]\chi_\varrho^{(\varkappa)},\]
wenn \((\varkappa)\) in dem Falle \(m < n\) das System der \(n\) Zahlen\FA{q-F97-4-3}
\[\varkappa_1, \varkappa_2 \cdots \varkappa_n = 0, 1, \cdots \mu - 1, \mu + \lambda_1, \cdots \mu + \lambda_m \qquad (m + \mu = n) \tag{3.}\]
ist. Umgekehrt ist in dem Falle \(m > n\)\FA{q-F97-4-4}
\[\lambda_1, \lambda_2, \cdots \lambda_m = 0, 1, \cdots \mu - 1, \mu + \varkappa_1, \cdots \mu + \varkappa_n \qquad (n + \mu = m). \tag{4.}\]
Um also von \(m\) unabhängig zu sein, könnte man die von Null verschiedenen unter den Zahlen
\[\lambda_1 \leq \lambda_2 - 1 \leq \lambda_3 - 2 \leq \cdots \leq \lambda_m - m + 1\]
zur Definition des Charakters \(\chi\) verwenden. Es erweist sich aber als praktischer, dazu die folgende \emph{Charakteristik} zu benutzen.

Die \(n\) Zahlen \Go{de-q-F97-4-1}{(1.)} sind alle \(\leq 2n - 1\), denn den Maximalwerth \(2n - 1\) erreicht \(\varkappa_n\), wenn die \(n - 1\) anderen Zahlen die Minimalwerthe \(\varkappa_1 = 0,\penalty300  \varkappa_2 = 1,\penalty300  \cdots \varkappa_{n-1} = n - 2\) haben. Seien \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) die Zahlen \(0,\penalty300  1,\penalty300  \cdots n - 1\) in irgend einer Reihenfolge. Dann sind
\[n - 1 - a_1, \qquad n - 1 - a_2, \cdots n - 1 - a_n\]
dieselben Zahlen. Von diesen mögen \(n - r\) unter den Zahlen \Go{de-q-F97-4-1}{(1.)} vorkommen, etwa \(n - 1 - a_{r+1}, \cdots n - 1 - a_n\). Die übrigen \(r\) der Zahlen \Go{de-q-F97-4-1}{(1.)} sind \(\geq n\), und mögen mit \(n + b_1, \cdots n + b_r\) bezeichnet werden. Dann nenne ich\FA{q-F97-4-5}
\[(\varkappa) = \begin{pmatrix} a_1 & a_2 & \cdots & a_r \\ b_1 & b_2 & \cdots & b_r \end{pmatrix} \tag{5.}\]
die \Sperr{Charakteristik} von \(\chi^{(\varkappa)}\). Damit sie völlig bestimmt sei, möge
\[a_1 < a_2 < \cdots < a_r, \qquad b_1 < b_2 < \cdots < b_r \tag{6.}\]
sein. Die Gleichung \Go{de-q-F97-4-2}{(2.)} lautet jetzt
\[(n - 1 - a_{r+1}) + \cdots + (n - 1 - a_n) + (n + b_1) + \cdots + (n + b_r) = \frac{1}{2}n(n + 1).\]
Ferner ist
\[a_1 + \cdots + a_r + a_{r+1} + \cdots + a_n = 0 + 1 + \cdots + (n - 1) = \frac{1}{2}n(n - 1)\] \NFolio{F97}{524}und mithin\FA{q-F97-4-7}
\[a_1 + a_2 + \cdots + a_r + b_1 + b_2 + \cdots + b_r = n - r. \tag{7.}\]
Die linke Seite ist \(\geq 2(0 + 1 + \cdots + (r-1)) = r(r-1)\), und folglich ist die Zahl \(r\), die ich als \emph{Rang der Charakteristik} \Go{de-q-F97-4-5}{(5.)} bezeichne
\[r \leq \sqrt{n} . \tag{8.}\]
Der Grad des Charakters \(\chi^{(\varkappa)}\) wird nun\FA{q-F97-4-9}
\[f^{(\varkappa)} = \frac{n!\, \Delta(\varkappa_1, \varkappa_2, \cdots \varkappa_n)}{\varkappa_1!\, \varkappa_2! \cdots \varkappa_n!} = \frac{n!\, \Delta(a_1, \cdots a_r)\, \Delta(b_1, \cdots b_r)}{a_1! \cdots a_r!\, b_1! \cdots b_r!\, \prod (a_\alpha + b_\beta + 1)}, \tag{9.}\]
wo in dem letzten Producte \(\alpha\) und \(\beta\) die Werthe \(1,\penalty300  2,\penalty300  \cdots r\) durchlaufen.

Bei der Durchführung dieser Umrechnung wollen wir, da \(f^{(\varkappa)}\) positiv ist, die Vorzeichen ausser Acht lassen. Dann ist zu zeigen, dass
\[\begin{aligned} &a_1! \cdots a_r!\, b_1! \cdots b_r!\, \prod (a_\alpha + b_\beta + 1)\, \Delta(-a_{r+1} - 1, \cdots -a_n - 1, b_1, \cdots b_r) \\ &\quad = \pm (n - a_{r+1} - 1)! \cdots (n - a_n - 1)!\, (n + b_1)! \cdots (n + b_r)!\, \Delta(a_1, \cdots a_r)\, \Delta(b_1, \cdots b_r) \end{aligned}\]
ist. Nun ist
\[\frac{(b_\beta + n)!}{b_\beta!} = \prod\limits_{\alpha} (a_\alpha + b_\beta + 1) \prod\limits_{\gamma} (a_\gamma + b_\beta + 1),\]
wo \(\gamma\) die Werthe \(r + 1, \cdots n\) durchläuft, und
\[\pm \Delta(-a_{r+1} - 1, \cdots -a_n - 1, b_1, \cdots b_r) = \Delta(a_{r+1}, \cdots a_n)\, \Delta(b_1, \cdots b_r) \prod\limits_{\gamma, \beta} (a_\gamma + b_\beta + 1).\]
Daher ist noch zu beweisen, dass
\[a_1! \cdots a_r!\, \Delta(a_{r+1}, \cdots a_n) = (n - 1 - a_{r+1})! \cdots (n - 1 - a_n)!\, \Delta(a_1, \cdots a_r)\]
ist. Nun ist (falls in den Producten der Factor \(a_\alpha - a_\alpha\) weggelassen wird)
\[(a_\alpha - a_1)(a_\alpha - a_2) \cdots (a_\alpha - a_n) = (a_\alpha - 0)(a_\alpha - 1) \cdots (a_\alpha - n + 1) = \pm a_\alpha!\, (n - 1 - a_\alpha)!.\]
Wenn man also die obige Gleichung mit \((n - 1 - a_1)! \cdots (n - 1 - a_r)!\) multiplicirt, so erhält man
\[\Delta(a_1, \cdots a_r)^2 \prod (a_\alpha - a_\gamma)\, \Delta(a_{r+1}, \cdots a_n) = \pm 0!\, 1! \cdots (n-1)!\, \Delta(a_1, \cdots a_r).\]
Diese Formel ergiebt sich aber aus der Gleichung
\[\begin{aligned} 0!\, 1! \cdots (n-1)! = \Delta(0, 1, \cdots n-1) &= \pm \Delta(a_1, \cdots a_r, a_{r+1}, \cdots a_n) \\ &= \pm \Delta(a_1, \cdots a_r)\, \Delta(a_{r+1}, \cdots a_n) \prod (a_\gamma - a_\alpha). \end{aligned}\]

Der Ausdruck \Go{de-q-F97-4-9}{(9.)} kann auf die Form einer Determinante \(r\)\textsuperscript{ten} Grades
\[f^{(\varkappa)} = \frac{n!}{a_1! \cdots a_r! \cdots b_1! \cdots b_r!} \left| \frac{1}{a_\alpha + b_\beta + 1} \right| \qquad (\alpha, \beta = 1, 2, \cdots r)\text{\Sic{f483}} \tag{9.}\]
gebracht werden.

Die Charakteristik \Go{de-q-F97-4-5}{(5.)} lässt sich auch aus den \(m\) Zahlen ableiten, die oben mit \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_m\) bezeichnet sind. \(r\) derselben sind \(\geq m\), und gleich \(m + b_1,\penalty300  m + b_2,\penalty300  \cdots m + b_r\), und von den Zahlen \(0,\penalty300  1,\penalty300  \cdots m - 1\) \NFolio{F97}{525}fehlen unter ihnen die \(r\) Zahlen \(m - 1 - a_1,\penalty300  m - 1 - a_2,\penalty300  m - 1 - a_r\)\Sic{f484}. Um \(\chi^{(\lambda)}_\varrho\) mit Hülfe der Entwicklung des Ausdrucks \Go{de-q-F97-2-2}{(2.)}, \Go{de-F97-s2}{§ 2} zu berechnen, braucht man darin nur \(m \geq a_r + 1\) zu wählen.

Den der Charakteristik \Go{de-q-F97-4-5}{(5.)} entsprechenden Charakter werde ich auch mit
\[\chi^{(\varkappa)}_\varrho = \chi \left( \begin{array}{c} a_1\, a_2 \cdots a_r \\ b_1\, b_2 \cdots b_r \end{array} \right)_\varrho\]
bezeichnen. Setzt man z. B. in der Formel \Go{de-q-F97-2-2}{(2.)}, \Go{de-F97-s2}{§ 2} \(m = 2\), so erhält man
\[\begin{aligned} (1 - x)&(1 + x)^\alpha (1 + x^2)^\beta (1 + x^3)^\gamma \cdots \\ &= 1 + x\, \chi \left( \begin{array}{c} 1 \\ n - 2 \end{array} \right) + x^2\, \chi \left( \begin{array}{cc} 0 & 1 \\ 0 & n - 3 \end{array} \right) + x^3\, \chi \left( \begin{array}{cc} 0 & 1 \\ 1 & n - 4 \end{array} \right) + \cdots \\ &\qquad + x^\lambda\, \chi \left( \begin{array}{cc} 0 & 1 \\ \lambda - 2 & n - \lambda - 1 \end{array} \right) + \cdots, \end{aligned} \tag{10.}\]
falls \(\lambda < \frac{1}{2}(n + 1)\) ist. Ist \(n + 1\) gerade und \(\lambda = \frac{1}{2}(n + 1)\), so ist der Coefficient von \(x^\lambda\) gleich \(0\). Dann kehren dieselben Coefficienten in umgekehrter Reihenfolge, aber mit entgegengesetztem Vorzeichen wieder. Daher ist z. B.
\[\begin{aligned} &\chi \left( \begin{array}{c} 1 \\ n - 2 \end{array} \right) = \alpha - 1, \qquad \chi \left( \begin{array}{cc} 0 & 1 \\ 0 & n - 3 \end{array} \right) = \frac{1}{2} \alpha (\alpha - 3) + \beta, \\ &\chi \left( \begin{array}{cc} 0 & 1 \\ 1 & n - 4 \end{array} \right) = \frac{1}{6} \alpha (\alpha - 1)(\alpha - 5) + (\alpha - 1) \beta + \gamma, \\ &\chi \left( \begin{array}{cc} 0 & 1 \\ 2 & n - 5 \end{array} \right) = \frac{1}{24} \alpha (\alpha - 1)(\alpha - 2)(\alpha - 7) + \frac{1}{2} (\alpha - 1)(\alpha - 2) \beta + \frac{1}{2} \beta (\beta - 3) + (\alpha - 1) \gamma + \delta. \end{aligned} \tag{11.}\]
Der letzte Ausdruck hat demnach für alle Lösungen der Gleichung \(\alpha + 2\beta + 3\gamma + 4\delta = 7\) den Werth \(0\).

\Head{\SecMark{F97-s5}{§ 5}§ 5.}
In besonders einfacher Weise lassen sich die Charaktere ersten Ranges berechnen. Dazu gehört der Charakter \(\chi(R) = \alpha - 1\), der (\emph{U.}, \Go{de-F94-s5}{§ 5}) jeder zweifach transitiven Gruppe von Substitutionen zukommt. Seine charakteristische Function ist
\[F(x) = (1 - x)^{\alpha - 1} (1 - x^2)^\beta (1 - x^3)^\gamma \cdots. \tag{1.}\]
Denn die Summe der Wurzeln der Gleichung \(F(x) = 0\) ist \(\chi(R) = \alpha - 1\), und die Summe ihrer \(\varkappa\)\textsuperscript{ten} Potenzen ist \(\chi(R^\varkappa)\), nämlich gleich der Anzahl der Symbole, die \(R^\varkappa\) ungeändert lässt, vermindert um \(1\). Nach den Resultaten des \Go{de-F95-s2}{§ 2} meiner Arbeit \emph{\Go{de-F95}{Über die Composition der Charaktere einer Gruppe}}, Sitzungsberichte 1899, ist der Coefficient von \((-x)^{n-1-\lambda}\) in der Entwicklung von \(F(x)\) nach Potenzen von \(x\) eine lineare Verbindung der Charaktere von \(\mathfrak{H}\) mit ganzen positiven Zahlencoefficienten. \NFolio{F97}{526}Um diese zu ermitteln, mache ich \(F(x)\) homogen und bilde die Summe
\[\sum\limits_{\varrho} \frac{h_\varrho}{h} (u - v)^\alpha (u^2 - v^2)^\beta (u^3 - v^3)^\gamma \cdots (x_1 + \cdots + x_n)^\alpha (x_1^2 + \cdots + x_n^2)^\beta (x_1^3 + \cdots + x_n^3)^\gamma \cdots,\]
worin
\[\frac{h_\varrho}{h} = \frac{1}{1^\alpha \alpha!\, 2^\beta \beta!\, 3^\gamma \gamma! \cdots}\]
ist. Sieht man von der Summationsbeschränkung
\[n = \alpha + 2\beta + 3\gamma + \cdots\]
zunächst ab, so erhält man, wie in \Go{de-F97-s3}{§ 3}, für die unendliche Reihe den Ausdruck
\[\left( \frac{(1 - x_1 v) \cdots (1 - x_n v)}{(1 - x_1 u) \cdots (1 - x_n u)} - 1 \right).\]
Dabei ist, um Weiterungen zu vermeiden, das Werthsystem \(\alpha = \beta = \gamma = \cdots = 0\) bei der Summation ausgeschlossen worden. Dieser Ausdruck ist mit
\[\frac{\Delta(x_1, x_2, \cdots x_n)}{u - v}\]
zu multipliciren, und dann ist in seiner Entwicklung nach steigenden Potenzen von \(u\) und \(v\) der Coefficient von \(u^\lambda (-v)^{n-1-\lambda}\) zu bestimmen. Ersetzt man \(u\) und \(v\) durch ihre reciproken Werthe, und setzt man
\[f(x) = (x - x_1)(x - x_2) \cdots (x - x_n),\]
so ist in der Entwicklung des Ausdrucks
\[\frac{\Delta(x_1, x_2, \cdots x_n)}{v - u} \left( \frac{f(v)}{f(u)} - \frac{v^n}{u^n} \right)\]
nach fallenden Potenzen von \(u\) und \(v\) der Coefficient von
\[(-1)^{n-1-\lambda} u^{-n-1-\lambda} v^\lambda \qquad (\lambda = 0, 1, \cdots n - 1)\]
zu ermitteln. Nun ist
\[\frac{1}{v - u} \left( \frac{f(v)}{f(u)} - \frac{v^n}{u^n} \right) = \frac{1}{u^n} \frac{u^n - v^n}{u - v} + \sum\limits_{\nu} \frac{f(v)}{f'(x_\nu)(v - x_\nu)(u - x_\nu)},\text{\Sic{f485}}\]
und darin ist der Coefficient von \(u^{-n-1-\lambda}\), mit \(\Delta(x_1,\penalty300  x_2,\penalty300  \cdots x_n)\) multiplicirt, gleich
\[\Delta(x_1, x_2, \cdots x_n) \sum \frac{f(v)\, x_\nu^{n+\lambda}}{f'(x_\nu)(v - x_\nu)} = \sum\limits_{\nu} \Delta(x_1, \cdots x_{\nu-1}, v, x_{\nu+1}, \cdots x_n)\, x_\nu^{n+\lambda}.\]
In dieser Summe ist der Coefficient\Sic{f486} \((-1)^{n-1-\lambda} v^\lambda x_1^{\varkappa_1} x_2^{\varkappa_2} \cdots x_n^{\varkappa_n}\) zu berechnen, wo \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_n\) den Bedingungen \Go{de-q-F97-4-2}{(2.)}, \Go{de-F97-s4}{§ 4} genügen. Dieser ist Null, ausser wenn \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_{n-1} \leq n - 1\) sind, und \(\varkappa_n = n + \lambda\). Daher hat diese Zerlegung den Rang \(r = 1\), und es ist
\[(\varkappa) = \left( \begin{array}{c} n - 1 - \lambda \\ \lambda \end{array} \right).\] \NFolio{F97}{527}Endlich ist der Coefficient von
\[(-1)^{n-1-\lambda} v^\lambda x_1^0 x_2^1 \cdots x_\lambda^{\lambda-1} x_{\lambda+1}^{\lambda+1} \cdots x_{n-1}^{n-1} x_n^{n+\lambda}\]
in \(\Delta(x_1,\penalty300  \cdots x_{n-1},\penalty300  v)\, x_n^{n+\lambda}\) gleich \(+1\).

Daher ist
\[\begin{aligned} F(x) = \chi \left( \begin{array}{c} 0 \\ n - 1 \end{array} \right) &- x \chi \left( \begin{array}{c} 1 \\ n - 2 \end{array} \right) + x^2 \chi \left( \begin{array}{c} 2 \\ n - 3 \end{array} \right) \cdots \\ + (-x)^\lambda \chi \left( \begin{array}{c} \lambda \\ n - 1 - \lambda \end{array} \right) &+ \cdots + (-x)^{n-2} \chi \left( \begin{array}{c} n - 2 \\ 1 \end{array} \right) + (-x)^{n-1} \chi \left( \begin{array}{c} n - 1 \\ 0 \end{array} \right). \end{aligned} \tag{2.}\]
Die Charaktere ersten Ranges sind also\FA{q-F97-5-3}
\[\begin{aligned} &\chi \left( \begin{array}{c} 0 \\ n - 1 \end{array} \right) = 1, \qquad \chi \left( \begin{array}{c} 1 \\ n - 2 \end{array} \right) = \alpha - 1, \qquad \chi \left( \begin{array}{c} 2 \\ n - 3 \end{array} \right) = \binom{\alpha - 1}{2} - \beta, \\ &\chi \left( \begin{array}{c} 3 \\ n - 4 \end{array} \right) = \binom{\alpha - 1}{3} - (\alpha - 1) \beta + \gamma, \\ &\chi \left( \begin{array}{c} 4 \\ n - 5 \end{array} \right) = \binom{\alpha - 1}{4} - \binom{\alpha - 1}{2} \beta + (\alpha - 1) \gamma + \binom{\beta}{2} - \delta, \cdots. \end{aligned} \tag{3.}\]
Ferner ist
\[\chi \left( \begin{array}{c} n - 1 \\ 0 \end{array} \right) = (-1)^{\beta + \delta + \cdots} = (-1)^{n-s}, \tag{4.}\]
wenn \(s = \alpha + \beta + \gamma + \delta + \cdots\) die Anzahl der Cyklen von \(R\) ist, und allgemein
\[\chi \left( \begin{array}{c} b \\ a \end{array} \right)_\varrho = (-1)^{\beta + \delta + \cdots} \chi \left( \begin{array}{c} a \\ b \end{array} \right)_\varrho.\]

\Head{\SecMark{F97-s6}{§ 6}§ 6.}
Ist \(\mathfrak{H}\) die symmetrische und \(\mathfrak{G}\) die alternirende Gruppe des Grades \(n\), und ist \(T\) irgend eine ungerade Permutation, so ist \(\mathfrak{H} = \mathfrak{G} + \mathfrak{G}T\), wo der Complex \(\mathfrak{G}\) die \(\frac{1}{2} n!\) geraden, und der Complex \(\mathfrak{G}T = T\mathfrak{G}\) die \(\frac{1}{2} n!\) ungeraden Permutationen enthält. Diese beiden Complexe sind die Elemente der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\) der Ordnung \(2\). Sie hat zwei Charaktere, \(1, 1\) und \(1, -1\). Folglich hat die Gruppe \(\mathfrak{H}\) einen Charakter
\[\chi^{(1)}_\varrho = \chi \left( \begin{array}{c} n - 1 \\ 0 \end{array} \right)_\varrho = (-1)^{\beta + \delta + \cdots} = (-1)^{n-s}, \tag{1.}\]
der für die Elemente von \(\mathfrak{G}\) den Werth \(+1\), für die von \(\mathfrak{G}T\) den Werth \(-1\) hat. Durch Multiplication mit diesem Charakter ersten Grades ergiebt sich aus jedem Charakter \(\chi^{(\varkappa)}\) ein anderer \(\chi^{(\lambda)}\). Zwei solche Charaktere, für die\FA{q-F97-6-2}
\[\chi^{(\lambda)} = \chi^{(\varkappa)} \chi^{(1)}, \qquad \chi^{(\varkappa)} = \chi^{(\lambda)} \chi^{(1)} \tag{2.}\]
ist, nenne ich \emph{associirte}. Hat \(\chi^{(\varkappa)}(R)\) für jede ungerade Permutation \(R\) den Werth \(0\), so ist dieser Charakter \Sperr{sich selbst associirt}. Sonst \NFolio{F97}{528}sind zwei associirte Charaktere von einander verschieden. Wir charakterisiren \(\chi^{(\lambda)}\) durch ein System von \(n\) Zahlen, die den Bedingungen\FA{q-F97-6-3}
\[\frac{1}{2} n (n + 1) = \lambda_1 + \lambda_2 + \cdots + \lambda_n, \qquad 0 \leq \lambda_1 < \lambda_2 < \cdots < \lambda_n \tag{3.}\]
genügen und \(\chi^{(\varkappa)}\) durch eine analoge Zerlegung \Go{de-q-F97-4-2}{(2.)}, \Go{de-F97-s4}{§ 4}, und wir nennen auch diese beiden Zerlegungen associirte. Ich will nun zeigen, dass dann die Zahlen\FA{q-F97-6-4}
\[\varkappa_1, \varkappa_2, \cdots \varkappa_n, 2n - 1 - \lambda_1, 2n - 1 - \lambda_2, \cdots 2n - 1 - \lambda_n \tag{4.}\]
abgesehen von der Reihenfolge mit den Zahlen \(0,\penalty300  1,\penalty300  \cdots 2n - 1\) übereinstimmen. Zunächst sind auf diese Art die Zerlegungen \Go{de-q-F97-6-3}{(3.)} paarweise einander zugeordnet. Denn \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_n\) sind \(n\) der \(2n\) Zahlen \(0,\penalty300  1,\penalty300  \cdots 2n - 1\). Bezeichnet man die \(n\) übrigen mit \(2n - 1 - \lambda_1,\penalty300  2n - 1 - \lambda_2,\penalty300  \cdots 2n - 1 - \lambda_n\), so ist
\[\sum (\varkappa) + \sum (2n - 1 - \lambda) = 0 + 1 + \cdots + 2n - 1 = n(2n - 1),\]
und daher \(\sum \varkappa = \sum \lambda\). Dass dann die Beziehungen \Go{de-q-F97-6-2}{(2.)} bestehen, geht aus der Gleichung\FA{q-F97-6-5}
\[\sum\limits_{\varrho} \frac{h_\varrho}{h} \chi^{(1)}_\varrho \chi^{(\varkappa)}_\varrho \chi^{(\lambda)}_\varrho = 1 \tag{5.}\]
hervor. Um sie zu beweisen, bilde ich die unendliche Reihe
\[\begin{aligned} \sum (-1)^{\beta + \delta + \cdots} &\frac{1}{\alpha!} (x_1 + \cdots + x_n)^\alpha (y_1 + \cdots + y_n)^\alpha \frac{1}{2^\beta \beta!} (x_1^2 + \cdots + x_n^2)^\beta (y_1^2 + \cdots + y_n^2)^\beta \\ &= e^{(x_1 + \cdots + x_n)(y_1 + \cdots + y_n) - \frac{1}{2}(x_1^2 + \cdots + x_n^2)(y_1^2 + \cdots + y_n^2) + \cdots} \\ &= \prod (1 + x_\mu y_\nu). \end{aligned}\text{\Sic{f487}}\]
Dann ist die Summe \Go{de-q-F97-6-5}{(5.)} gleich dem Coefficienten von \(x_1^{\varkappa_1} \cdots x_n^{\varkappa_n} y_1^{\lambda_1} \cdots y_n^{\lambda_n}\) in der Entwicklung des Productes
\[\Delta(x_1, \cdots x_n)\, \Delta(y_1, \cdots y_n) \prod (1 + x_\mu y_\nu).\]
Ersetzt man \(y_1, \cdots y_n\) durch \(-\frac{1}{y_1}, \cdots -\frac{1}{y_n}\), so ist dies der Coefficient von \(\pm x_1^{\varkappa_1} \cdots x_n^{\varkappa_n}\penalty200  y_1^{2n-1-\lambda_1} \cdots\penalty200  y_n^{2n-1-\lambda_n}\) in der Entwicklung des Ausdrucks
\[\Shrink{0.933}{\Delta(x_1, \cdots x_n)\, \Delta(y_1, \cdots y_n) \prod (y_\nu - x_\mu) = \Delta(x_1, \cdots x_n, y_1, \cdots y_n).}\]
Dieser ist aber gleich \(0\), wenn nicht die \(2n\) Zahlen \Go{de-q-F97-6-4}{(4.)} alle unter einander verschieden sind, also abgesehen von der Reihenfolge mit den Zahlen \(0,\penalty300  1,\penalty300  \cdots 2n - 1\) übereinstimmen. In diesem Falle ist der Coefficient \(\pm 1\). Auch ohne auf die genaue Bestimmung des Zeichens einzugehen, ergiebt sich daraus die Gleichung \Go{de-q-F97-6-5}{(5.)}, weil die Summe links nur einen der beiden Werthe \(0\) oder \(+1\) haben kann.

Die Beziehung zwischen zwei associirten Charakteren lässt sich bequemer darstellen, wenn man \(\chi^{(\varkappa)}\) durch die Charakteristik \Go{de-q-F97-4-5}{(5.)}, \Go{de-F97-s4}{§ 4} definirt. Seien \(b_1,\penalty300  \cdots b_r,\penalty300  b_{r+1},\penalty300  \cdots b_n\) die Zahlen \(0,\penalty300  1,\penalty300  \cdots n - 1\). Sind dann \(\varkappa_1, \cdots \varkappa_n\) die Zahlen \(n - 1 - a_{r+1},\penalty300  \cdots n - 1 - a_n,\penalty300  n + b_1,\penalty300  \cdots n + b_r\), so sind \NFolio{F97}{529}\(2n - 1 - \lambda_1, \cdots 2n - 1 - \lambda_n\) die Zahlen \(n - 1 - a_1,\penalty300  \cdots n - 1 - a_r,\penalty300  n + b_{r+1},\penalty300  \cdots n + b_n\), und \(\lambda_1, \cdots \lambda_n\) selbst die Zahlen \(n - 1 - b_{r+1},\penalty300  \cdots n - 1 - b_n,\penalty300  n + a_1,\penalty300  \cdots n + a_r\). Daher sind\FA{q-F97-6-6}
\[(\varkappa) = \left( \begin{array}{c} a_1 \cdots a_r \\ b_1 \cdots b_r \end{array} \right), \qquad (\lambda) = \left( \begin{array}{c} b_1 \cdots b_r \\ a_1 \cdots a_r \end{array} \right) \tag{6.}\]
associirte Charakteristiken, oder es ist
\[\chi \left( \begin{array}{c} b_1 \cdots b_r \\ a_1 \cdots a_r \end{array} \right)_\varrho = (-1)^{n-s} \chi \left( \begin{array}{c} a_1 \cdots a_r \\ b_1 \ldots b_r \end{array} \right)_\varrho. \tag{7.}\]

Eine Charakteristik ist folglich stets und nur dann sich selbst associirt, wenn \(a_1 = b_1, \cdots a_r = b_r\) ist. Dann ergiebt sich aber aus der Gleichung \Go{de-q-F97-4-7}{(7.)}, \Go{de-F97-s4}{§ 4}\FA{q-F97-6-8}
\[n = (2a_1 + 1) + \cdots + (2a_r + 1) \tag{8.}\]
eine Darstellung von \(n\) als Summe von lauter verschiedenen ungeraden Zahlen. Umgekehrt entspricht jeder solchen Darstellung eine sich selbst associirte Charakteristik
\[(\varkappa) = \left( \begin{array}{c} a_1 \cdots a_r \\ a_1 \cdots a_r \end{array} \right), \qquad a_1 + a_2 + \cdots + a_r = \frac{1}{2}(n - r). \tag{9.}\]

Die Anzahl \(v\) der sich selbst associirten Charaktere von \(\mathfrak{H}\) ist also gleich der Anzahl der Darstellungen von \(n\) als Summe von lauter verschiedenen ungeraden Zahlen. Zufolge der bekannten Formel
\[\prod (1 + x^{2\varkappa - 1}) = 1 : \prod (1 - (-1)^{\varkappa - 1} x^\varkappa)\]
ist diese Anzahl gleich der Differenz der Anzahl der Zerlegungen
\[n = c_1 + c_2 + c_3 + \cdots, \tag{10.}\]
wofür \(\sum (c - 1)\) gerade ist, und der Anzahl derer, wofür \(\sum (c - 1)\) ungerade ist, also gleich der Differenz zwischen der Anzahl der geraden und der ungeraden Classen. Die \(k\) Classen zerfallen demnach in
\[\frac{1}{2}(k + v) = u + v \text{ gerade und } \frac{1}{2}(k - v) = u \text{ ungerade Classen.} \tag{11.}\]
Jeder Darstellung \Go{de-q-F97-6-8}{(8.)} entspricht eine Zerlegung
\[n = 1 + (2a_1 + 1) + \cdots + (2a_{r-1} + 1) + 2a_r,\]
wofür \(\sum (c - 1)\) ungerade ist. Daher ist \(u > v\), nur für \(n = 3\) ist \(u = v\).

Die hier entwickelten Sätze sind von Wichtigkeit bei der Berechnung der Charaktere der alternirenden Gruppe, die sich, wie ich nächstens zeigen werde, aus ihren Beziehungen zu den Charakteren von Untergruppen ebenfalls vollständig bestimmen lassen.

\Head{\SecMark{F97-s7}{§ 7}§ 7.}
Ich hebe noch einige specielle Fälle hervor, worin sich gewisse Werthe von Charakteren in einfacher Weise bestimmen lassen. Die \NFolio{F97}{530}Substitutionen der \(\varrho\)\textsuperscript{ten} Classe mögen aus \(s\) Cyklen von je \(c_1,\penalty300  c_2,\penalty300  \cdots c_s\) Symbolen bestehen. Dann ist
\[n = c_1 + c_2 + \cdots + c_s, \tag{1.}\]
und es sei\FA{q-F97-7-2}
\[c_1 \leq c_2 \leq \cdots \leq c_s. \tag{2.}\]
Nun ist \([\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_n] \chi^{(\varkappa)}_\varrho\) der Coefficient von \(x_1^{\varkappa_1} x_2^{\varkappa_2} \cdots x_n^{\varkappa_n}\) in der Entwicklung des Productes\FA{q-F97-7-3}
\[(x_1^{c_1} + \cdots + x_n^{c_1}) \cdots (x_1^{c_s} + \cdots + x_n^{c_s}) \Delta(x_1, \cdots x_n). \tag{3.}\]
Ist die Charakteristik von \(\chi^{(\varkappa)}\)
\[(\varkappa) = \left( \begin{array}{c} a_1\, a_2 \cdots a_r \\ b_1\, b_2 \cdots b_r \end{array} \right), \tag{4.}\]
so ist
\[\varkappa_1, \varkappa_2, \cdots \varkappa_n = n - 1 - a_{r+1}, \cdots n - 1 - a_n, n + b_1, \cdots n + b_r.\]
Irgend ein Glied in der Entwicklung von \(\Delta(x_1, \cdots x_n)\) ist \(\pm x_1^{k_1} x_2^{k_2} \cdots x_n^{k_n}\), wo \(k_1,\penalty300  k_2,\penalty300  \cdots k_n\) die Zahlen \(0,\penalty300  1,\penalty300  \cdots n - 1\) sind. Irgend ein Glied in der Entwicklung des Productes\FA{q-F97-7-5}
\[(x_1^{c_1} + \cdots + x_n^{c_1}) \cdots (x_1^{c_s} \cdots + x_n^{c_s})\text{\Sic{f488}} \tag{5.}\]
ist \(x_\sigma^{l_1} x_\tau^{l_2} \cdots x_\omega^{l_{s'}}\), wo \(l_1 = c_{\sigma_1} + c_{\sigma_2} + \cdots, l_2 = c_{\tau_1} + c_{\tau_2} + \cdots\), ist und
\[\sigma_1, \sigma_2, \cdots \qquad \tau_1, \tau_2, \cdots\]
zusammen die Zahlen \(1,\penalty300  2,\penalty300  \cdots s\) sind. Folglich ist \(s' \leq s\) und nur dann \(s' = s\), wenn \(l_1,\penalty300  l_2,\penalty300  \cdots l_s\) abgesehen von der Reihenfolge mit \(c_1,\penalty300  c_2,\penalty300  \cdots c_s\) übereinstimmen. Multiplicirt man diese beiden Glieder, so werden \(s'\) der Exponenten \(k_1,\penalty300  k_2,\penalty300  \cdots k_n\) vermehrt. Erhält man so das Glied \(x_1^{\varkappa_1} x_2^{\varkappa_2} \cdots x_n^{\varkappa_n}\), so werden \(r\) von den \(n\) Exponenten \(k_1,\penalty300  k_2,\penalty300  \cdots k_n\), die \(\leq n - 1\) sind, durch diese Vermehrung grösser als \(n - 1\), nämlich gleich
\[n + b_1, \cdots n + b_r.\]
Daher muss \(s' \geq r\) sein. Dies ist nicht möglich, wenn \(s < r\) ist, und folglich ist in diesem Falle \(\chi^{(\varkappa)}_\varrho = 0\).

\emph{Ist die Anzahl \(s\) der Cyklen, aus denen die Substitutionen der \(\varrho\)\textsuperscript{ten} Classe bestehen, kleiner als der Rang \(r\) der Charakteristik \((\varkappa)\), so ist \(\chi^{(\varkappa)}_\varrho = 0\).}

Sei jetzt \(s = r\). Dann müssen genau \(s\) der Exponenten \(k_1,\penalty300  k_2,\penalty300  \cdots k_n\) vermehrt werden, damit sie gleich \(n + b_1, \cdots n + b_s\) werden, und die übrigen \(n - s\) Exponenten müssen mit \(n - 1 - a_{s+1}, \cdots n - 1 - a_n\) übereinstimmen. Ferner muss \(s' = s\) sein und \(l_1,\penalty300  l_2,\penalty300  \cdots l_s = c_1,\penalty300  c_2,\penalty300  \cdots c_s\). Die \(s\) Exponenten \(n - 1 - a_1, \cdots n - 1 - a_s\) werden jeder um eine der Zahlen \(c_1, \cdots c_s\) vermehrt, und so ergeben sich die Zahlen \(n + b_1, \cdots n + b_s\). Daher ist\FA{q-F97-7-6}
\[c_1 - 1 = a_\alpha + b_\lambda, c_2 - 1 = a_\beta + b_\mu, \cdots c_s - 1 = a_\vartheta + b_\tau, \tag{6.}\] \NFolio{F97}{531}wo \(\alpha,\penalty300  \beta,\penalty300  \cdots \vartheta\) und \(\lambda,\penalty300  \mu,\penalty300  \cdots \tau\) zwei Permutationen der Zahlen \(1,\penalty300  2,\penalty300  \cdots s\) sind. In einer anderen Reihenfolge mögen diese \(s\) Gleichungen lauten
\[c_\xi - 1 = a_\gamma + b_1, c_\eta - 1 = a_\delta + b_2, \cdots c_\zeta - 1 = a_\nu + b_s.\]
Zu dem Gliede
\[[n + b_1, \cdots n + b_s, n - 1 - a_{s+1}, \cdots n - 1 - a_n]\, \chi^{(\varkappa)}_\varrho\, x_1^{n+b_1} \cdots x_s^{n+b_s} x_{s+1}^{n-1-a_{s+1}} \cdots x_n^{n-1-a_n}\]
von \Go{de-q-F97-7-3}{(3.)} erhält man also einen Beitrag, indem man das Glied
\[x_1^{n-1-a_\gamma} \cdots x_s^{n-1-a_\nu} x_{s+1}^{n-1-a_{s+1}} \cdots x_n^{n-1-a_n}\]
von \(\Delta(x_1, \cdots x_n)\) mit dem Gliede \(x_1^{c_\xi} \cdots x_s^{c_\zeta}\) von \Go{de-q-F97-7-5}{(5.)} multiplicirt. Daher ist
\[\chi^{(\varkappa)}_\varrho = [-a_{s+1} - 1, \cdots -a_n - 1, b_1, \cdots b_s] \sum [-a_{s+1}, \cdots -a_n, -a_\gamma, \cdots -a_\nu]\]
oder, wenn man wieder die Reihenfolge \Go{de-q-F97-7-6}{(6.)} herstellt,
\[\chi^{(\varkappa)}_\varrho = \sum [-a_{s+1} - 1, \cdots -a_n - 1, b_\lambda, \cdots b_\tau]\, [-a_{s+1}, \cdots -a_n, -a_\alpha, \cdots -a_\vartheta],\]
die Summe erstreckt über alle Lösungen der Gleichungen \Go{de-q-F97-7-6}{(6.)}. Das Product der beiden Vorzeichen ist gleich
\[\begin{gathered} [b_\lambda, \cdots b_\tau][a_\alpha, \cdots a_\vartheta](-1)^{\frac{1}{2}s(s-1)} \\ \operatorname{sign.} (a_{s+1} - a_\alpha) \cdots (a_n - a_\alpha) \cdots (a_{s+1} - a_\vartheta) \cdots (a_n - a_\vartheta). \end{gathered}\]
Das letztere Vorzeichen ist, da sich \(\alpha,\penalty300  \beta,\penalty300  \cdots \vartheta\) von \(1,\penalty300  2,\penalty300  \cdots s\) nur durch die Reihenfolge unterscheiden, gleich
\[\operatorname{sign.} (a_{s+1} - a_1) \cdots (a_n - a_1) \cdots (a_{s+1} - a_s) \cdots (a_n - a_s).\]
Da \(a_1 < a_2 < \cdots < a_s\) ist, und \(a_1,\penalty300  \cdots a_s,\penalty300  a_{s+1} \cdots a_n = 0,\penalty300  1,\penalty300  \cdots n - 1\) sind, so kommen unter den Zahlen \(a_{s+1}, \cdots a_n\) die Zahlen \(0,\penalty300  1,\penalty300  \cdots a_1 - 1\) vor, und demnach sind unter den \(n - s\) Differenzen \(a_{s+1} - a_1, \cdots a_n - a_1\) genau \(a_1\) negative. Ebenso kommen unter den Zahlen \(a_{s+1}, \cdots a_n\) die Zahlen \(0,\penalty300  1,\penalty300  \cdots a_2 - 1\) vor mit Ausnahme von \(a_1\), und demnach sind unter den \(n - s\) Differenzen \(a_{s+1} - a_2, \cdots a_n - a_2\) genau \(a_2 - 1\) negative.

Daher ist das letzte Vorzeichen gleich
\[(-1)^{a_1 + (a_2 - 1) + (a_3 - 2) + \cdots + (a_s - s + 1)}.\]
Da endlich \(b_1 < b_2 < \cdots < b_s\) ist, so ist \([b_\lambda,\penalty300  b_\mu,\penalty300  \cdots b_\tau] = [\lambda,\penalty300  \mu,\penalty300  \cdots \tau]\), und folglich ist
\[\chi^{(\varkappa)}_\varrho = (-1)^{a_1 + a_2 + \cdots a_s} \sum [\alpha, \beta, \cdots \vartheta][\lambda, \mu, \cdots \tau],\text{\Sic{f489}} \tag{7.}\]
die Summe erstreckt über alle Lösungen der Gleichungen \Go{de-q-F97-7-6}{(6.)}. Ein Glied dieser Summe hat den Werth \(+1\) oder \(-1\), je nachdem \(\lambda,\penalty300  \mu,\penalty300  \cdots \tau\) eine positive oder negative Permutation von \(\alpha,\penalty300  \beta,\penalty300  \cdots \vartheta\) ist.

Ist z. B.\FA{q-F97-7-8}
\[c_1 - 1 = a_1 + b_1, \qquad c_2 - 1 = a_2 + b_2, \cdots \qquad c_s - 1 = a_s + b_s, \tag{8.}\]
so ist damit eine Lösung der Gleichungen \Go{de-q-F97-7-6}{(6.)} gegeben. Eine andere können sie nicht haben. Denn ist \(a_1 + b_1 = c_1 - 1 = a_\alpha + b_\lambda\) so muss, \NFolio{F97}{532}weil \(a_\alpha \geq a_1\) und \(b_\lambda \geq b_1\) ist, \(a_\alpha = a_1\) und \(b_\lambda = b_1\) sein und mithin \(\alpha = 1\) und \(\lambda = 1\), u. s. w. Daher ist unter der Bedingung \Go{de-q-F97-7-8}{(8.)}
\[\chi^{(\varkappa)}_\varrho = (-1)^{a_1 + a_2 + \cdots + a_s}. \tag{9.}\]
Jeder Charakter \(\chi^{(\varkappa)}\) hat also für mindestens eine Classe den Werth \(\pm 1\). Ist noch specieller \(a_1 = b_1, \cdots a_s = b_s\), also noch\Sic{f490} \Go{de-q-F97-7-8}{(8.)}\FA{q-F97-7-10}
\[c_1 = 2a_1 + 1, \qquad c_2 = 2a_2 + 1, \cdots \qquad c_s = 2a_s + 1, \tag{10.}\]
so ist\FA{q-F97-7-11}
\[\chi^{(\varkappa)}_\varrho = (-1)^{\frac{1}{2}(n-s)} = (-1)^{\frac{1}{2}(p-1)}, \tag{11.}\]
wo
\[p = c_1 c_2 \cdots c_s \tag{12.}\]
ist. Denn dieses Product ist
\[(1 + 2a_1) \cdots (1 + 2a_s) \equiv 1 + 2(a_1 + \cdots + a_s) \qquad \pmod{4}.\]

Ist aber \(r = s\) und \(a_1 = b_1 \cdots a_s = b_s\), ohne dass die Bedingung \Go{de-q-F97-7-10}{(10.)} erfüllt ist, so ist
\[\chi^{(\varkappa)}_\varrho = (-1)^{\frac{1}{2}(n-s)} \sum [\alpha, \beta, \cdots \vartheta][\lambda, \mu, \cdots \tau],\]
die Summe ausgedehnt über alle Lösungen der Gleichungen
\[c_1 - 1 = a_\alpha + a_\lambda, \qquad c_2 - 1 = a_\beta + a_\mu, \cdots \qquad c_s - 1 = a_\vartheta + a_\tau.\]
Diesen Gleichungen genügt man nicht, indem man
\[\alpha = \lambda, \qquad \beta = \mu, \cdots \qquad \vartheta = \tau\]
setzt, weil sonst nach \Go{de-q-F97-7-2}{(2.)} \(\alpha = \lambda = 1,\penalty300  \beta = \mu = 2,\penalty300  \cdots \vartheta = \tau = s\) wäre. Daher entspricht jeder Lösung eine andere
\[c_1 - 1 = a_\lambda + a_\alpha, \qquad c_2 - 1 = a_\mu + a_\beta, \cdots \qquad c_s - 1 = a_\tau + a_\vartheta,\]
die von ihr verschieden ist, und folglich ist \(\chi^{(\varkappa)}_\varrho\) eine gerade Zahl. Auch für alle anderen Classen ist, wie ich zeigen werde, \(\chi^{(\varkappa)}_\varrho\) gerade, mit Ausnahme der einen Classe \Go{de-q-F97-7-10}{(10.)}

Um noch ein anderes Beispiel zu behandeln, will ich \(\chi^{(\varkappa)}_\varrho\) für den Fall berechnen, wo die Permutationen der \(\varrho\)\textsuperscript{ten} Classe aus einem Cyklus von \(c\) Symbolen und aus \(n - c\) Cyklen von je einem Symbole bestehen, und zwar nach der in \Go{de-F97-s3}{§ 3} zur Bestimmung von \(f^{(\lambda)}\) benutzten Methode. Bedient man sich auch der dort gebrauchten Bezeichnungen, so ist
\[\begin{aligned} \sum [\lambda_1, \cdots \lambda_n]\, \chi^{(\lambda)}_\varrho x_1^{\lambda_1} \cdots x_n^{\lambda_n} &= (x_1^c + \cdots + x_n^c)(x_1 + \cdots + x_n)^{n-c} \Delta(x_1 \cdots x_n), \\ &= (x_1^c + \cdots + x_n^c) \left( \sum \frac{(n-c)!}{\mu_1! \cdots \mu_n!} x_1^{\mu_1} \cdots x_n^{\mu_n} \right) (\sum [\varkappa_1, \cdots \varkappa_n]\, x_1^{\varkappa_1} \cdots x_n^{\varkappa_n}), \end{aligned}\]
wo \(\mu_1 + \cdots + \mu_n = n - c\) ist, und \(\varkappa_1, \cdots \varkappa_n\) die Zahlen \(0,\penalty300  1,\penalty300  \cdots n - 1\) sind. Ist \(\lambda_1 < \lambda_2 < \cdots < \lambda_n\), so besteht \(\chi^{(\lambda)}_\varrho : (n - c)!\) aus \(n\) Theilen. Den ersten \NFolio{F97}{533}erhält man, indem man von der Summe \(x_1^c + \cdots + x_n^c\) nur das erste Glied nimmt. Er ist gleich
\[\sum [\varkappa_1, \varkappa_2, \cdots \varkappa_n] \frac{1}{(\lambda_1 - c - \varkappa_1)!} \frac{1}{(\lambda_2 - \varkappa_2)!} \cdots \frac{1}{(\lambda_n - \varkappa_n)!},\]
also nach \Go{de-F97-s3}{§ 3} gleich
\[\frac{\Delta(\lambda_1 - c, \lambda_2, \cdots \lambda_n)}{(\lambda_1 - c)!\, \lambda_2! \cdots \lambda_n!}.\]
Dividirt man durch
\[f^{(\lambda)} = \frac{n!\, \Delta(\lambda_1, \lambda_2, \cdots \lambda_n)}{\lambda_1!\, \lambda_2! \cdots \lambda_n!}\]
und multiplicirt man mit
\[h_\varrho = \frac{n!}{c(n - c)!},\]
so wird
\[\frac{-c^2 h_\varrho \chi^{(\lambda)}_\varrho}{f^{(\lambda)}}\]
eine Summe von \(n\) Gliedern, deren erstes
\[\frac{(\lambda_1 - c - \lambda_1)(\lambda_1 - c - \lambda_2) \cdots (\lambda_1 - c - \lambda_n)\, \lambda_1 (\lambda_1 - 1) \cdots (\lambda_1 - c + 1)}{(\lambda_1 - \lambda_2) \cdots (\lambda_1 - \lambda_n)}\]
ist. Setzt man
\[\varphi(x) = (x - \lambda_1) \cdots (x - \lambda_n), \quad \psi(x) = (x - c - \lambda_1) \cdots (x - c - \lambda_n)\, x(x - 1) \cdots (x - c + 1),\]
so ist also
\[\frac{-c^2 h_\varrho \chi^{(\lambda)}_\varrho}{f^{(\lambda)}} = \frac{\psi(\lambda_1)}{\varphi'(\lambda_1)} + \cdots + \frac{\psi(\lambda_n)}{\varphi'(\lambda_n)}\]
oder gleich dem Coefficienten von \(x^{-1}\) in der Entwicklung von \(\frac{\psi(x)}{\varphi(x)}\) nach absteigenden Potenzen von \(x\). Ist
\[(\lambda) = \left( \begin{array}{c} a_1\, a_2 \cdots a_r \\ b_1\, b_2 \cdots b_r \end{array} \right),\]
so erweitere man diesen Bruch mit
\[(x - (n - 1 - a_1)) \cdots (x - (n - 1 - a_r))\; (x - c - (n - 1 - a_1)) \cdots (x - c - (n - 1 - a_r)).\]
Nun sind die Zahlen
\[\lambda_1, \cdots \lambda_n, n - 1 - a_1, \cdots n - 1 - a_r\]
gleich
\[0, 1, \cdots n - 1, n + b_1, \cdots n + b_r.\]
Ersetzt man nun \(x\) durch \(x + n\), so wird der Bruch gleich
\[\frac{(x + a_1 + 1) \cdots (x + a_r + 1)(x - c - b_1) \cdots (x - c - b_r)\, x(x - 1) \cdots (x - c + 1)}{(x - b_1) \cdots (x - b_r)(x - c + a_1 + 1) \cdots (x - c + a_r + 1)}.\]
Ist also
\[f(x) = \frac{(x - b_1) \cdots (x - b_r)}{(x + a_1 + 1) \cdots (x + a_r + 1)}, \tag{13.}\] \NFolio{F97}{534}so ist
\[\begin{aligned} \frac{-c^2 h_\varrho \chi^{(\lambda)}_\varrho}{f^{(\lambda)}} &= \left[ \frac{f(x - c)\, x(x - 1) \cdots (x - c + 1)}{f(x)} \right]_{x^{-1}} \\ &= \left[ \frac{\varphi(x - c)\, x(x - 1) \cdots (x - c + 1)}{\varphi(x)} \right]_{x^{-1}} \end{aligned} \tag{14.}\]
d. h. gleich dem Coefficienten von \(x^{-1}\) in der Entwicklung dieser rationalen Function nach absteigenden Potenzen von \(x\), und diese Formel bleibt auch gültig, wenn man unter Anwendung der Bezeichnungen \Go{de-q-F97-4-3}{(3.)} oder \Go{de-q-F97-4-4}{(4.)}, \Go{de-F97-s4}{§ 4}
\[\varphi(x) = (x - \lambda_1)(x - \lambda_2) \cdots (x - \lambda_m) \tag{15.}\]
setzt. Für \(c = 2\) ist daher
\[\frac{h_\varrho \chi^{(\lambda)}_\varrho}{f^{(\lambda)}} = \frac{1}{2} (\sum b(b + 1) - \sum a(a + 1)). \tag{16.}\]
Dass dieser Ausdruck eine ganze Zahl ist, habe ich schon in \Go{de-F91-s2}{§ 2} meiner Arbeit \emph{\Go{de-F91}{Über Gruppencharaktere}}, Sitzungsberichte 1896, bewiesen.

\selectlanguage{german}\frenchspacing
\UnitStart{F98}{1}{1901a. Die Charaktere der alternirenden Gruppe}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1901, pp.~303–315}
\NFolio{F98}{303}\ChapTitle{Über die Charaktere der alternirenden Gruppe.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Die Charaktere der alternirenden Gruppe der Permutationen von \(n\) Symbolen lassen sich durch ein Verfahren bestimmen, ähnlich dem, das ich (Sitzungsberichte 1900) zur Berechnung der Charaktere der symmetrischen Gruppe benutzt habe.

Die alternirende Gruppe \(\mathfrak{H}\) des Grades \(n\) besteht aus den geraden oder positiven Permutationen der symmetrischen Gruppe \(\mathfrak{H}'\). Eine Permutation, die aus \(s\) Cyklen \(C_1,\penalty300  C_2,\penalty300  \cdots C_s\) von je \(c_1,\penalty300  c_2,\penalty300  \cdots c_s\) Symbolen besteht, ist gerade oder ungerade, je nachdem \(\sum (c - 1) = n - s\) gerade oder ungerade ist. Die Gruppen \(\mathfrak{H}\) und \(\mathfrak{H}'\) haben die Ordnungen \(h = \frac{1}{2} n!\) und \(h' = 2h\), ihre Elemente mögen in \(k\) und \(k'\) Classen zerfallen. Auch in \(\mathfrak{H}\) können zwei Permutationen nur dann conjugirt sein, wenn sie aus gleich vielen Cyklen derselben Ordnung bestehen. Es fragt sich aber, ob alle solche Permutationen auch in \(\mathfrak{H}\) nur eine Classe bilden. Denn zwei gerade Permutationen \(R\) und \(S\) sind in \(\mathfrak{H}\) stets und nur dann conjugirt, wenn es eine \Sperr{gerade} Permutation \(P\) giebt, die der Bedingung \(P^{-1}RP = S\) genügt.

Sind \(R\) und \(S\) in \(\mathfrak{H}'\) conjugirt, so ist diese Bedingung stets erfüllt, wenn \(R\) mit einer negativen Permutation \(T\) vertauschbar ist. Denn in \(\mathfrak{H}'\) giebt es eine solche Permutation \(Q\), dass \(Q^{-1}RQ = S\) ist. Ferner ist \((TQ)^{-1}R(TQ) = Q^{-1}(T^{-1}RT)Q = Q^{-1}RQ = S\), und von den beiden Permutationen \(Q\) und \(TQ\) ist immer die eine gerade. In diesem Falle ist also die Classe von \(\mathfrak{H}\) durch die Zahlen \(c_1,\penalty300  c_2,\penalty300  \cdots c_s\) vollständig bestimmt.

Ist aber \(R\) mit keiner negativen Permutation vertauschbar, so können \(R\) und \(T^{-1}RT = S\) in \(\mathfrak{H}\) nicht conjugirt sein, falls \(T\) ungerade ist. Denn sonst gäbe es eine solche positive Permutation \(P\), dass \(P^{-1}SP = R\) wäre, und daher wäre die negative Permutation \(TP\) mit \(R\) vertauschbar.

Sind \(P_1,\penalty300  P_2,\penalty300  \cdots \mathrm{P}_h\)\Sic{f491} die \(h\) positiven Permutationen, so sind \(TP_1,\penalty300  TP_2,\penalty300  \cdots TP_h\) die \(h\) negativen. Daher sind
\[P_\lambda^{-1}RP_\lambda, \qquad P_\lambda^{-1}T^{-1}RTP_\lambda \qquad (\lambda = 1, 2, \cdots h)\] \NFolio{F98}{304}alle Permutationen, die mit \(R\) in \(\mathfrak{H}'\) conjugirt sind. Sie bilden in \(\mathfrak{H}'\) eine, in \(\mathfrak{H}\) aber zwei Classen, die durch \(R\) und \(T^{-1}RT = S\) repraesentirt werden. Zwei solche \emph{conjugirte Classen} von \(\mathfrak{H}\) haben dieselbe Ordnung.

Damit aber \(R\) nur mit positiven Permutationen vertauschbar sei, ist nothwendig und hinreichend, dass die Ordnungen der Cyklen von \(R\) lauter verschiedene ungerade Zahlen sind. Denn jeder einzelne Cyklus \(C\) von \(R\) ist eine mit \(R\) vertauschbare Permutation, und zwar eine negative, wenn seine Ordnung \(c\) gerade ist. Ist aber \(c\) ungerade, und sind zwei dieser Cyklen, etwa \((1,\penalty300  2,\penalty300  \cdots c)\) und \((c + 1,\penalty300  c + 2,\penalty300  \cdots 2c)\) von gleicher Ordnung, so ist \(R\) mit der Permutation \((1,\penalty300  c + 1)(2,\penalty300  c + 2) \cdots (c,\penalty300  2c)\) vertauschbar, die aus einer ungeraden Anzahl \(c\) von Transpositionen besteht, also ungerade ist.

Wenn aber die Ordnungen \(c_1,\penalty300  c_2,\penalty300  \cdots c_s\) der Cyklen \(C_1,\penalty300  C_2,\penalty300  \cdots C_s\) von \(R\) lauter verschiedene ungerade Zahlen sind, so ist \(R\) nur mit positiven Permutationen vertauschbar. Diese bilden eine Gruppe vertauschbarer Elemente\FA{q-F98-0-1}
\[C_1^{\gamma_1} C_2^{\gamma_2} \cdots C_s^{\gamma_s} \qquad (\gamma_1 = 0, 1, \cdots c_1 - 1, \cdots \gamma_s = 0, 1, \cdots c_s - 1) \tag{1.}\]
der Ordnung
\[p = c_1 c_2 \cdots c_s \tag{2.}\]
und sind alle gerade, weil die Basiselemente \(C_1,\penalty300  C_2,\penalty300  \cdots C_s\) alle gerade sind.

In der symmetrischen Gruppe \(\mathfrak{H}'\) sei \(u\) die Anzahl der ungeraden, \(u + v\) die der geraden Classen. Dann ist \(v\) die Anzahl der Classen von \(\mathfrak{H}'\), deren Permutationen aus lauter Cyklen verschiedener ungerader Ordnungen bestehen. In der Gruppe \(\mathfrak{H}\) zerfällt jede dieser \(v\) Classen von \(\mathfrak{H}'\) in zwei conjugirte Classen, jede der \(u\) anderen geraden Classen von \(\mathfrak{H}'\) bleibt aber auch in \(\mathfrak{H}\) eine Classe. Daher ist
\[k = u + 2v, \qquad k' = 2u + v, \tag{3.}\]
und da \(u > v\) ist, so ist auch \(k' > k\).

\Head{\SecMark{F98-s2}{§ 2}§ 2.}
Mit Hülfe der Regeln, die ich in \Go{de-F94-s1}{§ 1} meiner Arbeit \emph{\Go{de-F94}{Über Relationen zwischen den Charakteren einer Gruppe und denen ihrer Untergruppen}}, Sitzungsberichte 1898 (im Folgenden mit U. citirt), entwickelt habe, lassen sich die \(k\) Charaktere von \(\mathfrak{H}\) zum grössten Theile aus denen von \(\mathfrak{H}'\) ableiten. Setzt man in einem Charakter \(\chi(S)\) von \(\mathfrak{H}'\) für \(S\) nur die \(h\) Elemente \(R\) von \(\mathfrak{H}\), so ist \(\chi(R)\) eine lineare Verbindung von den \(k\) Charakteren \(\varphi^{(\varkappa)}(R)\) der Gruppe \(\mathfrak{H}\),\NFolio{F98}{305}
\[\chi(R) = \sum\limits_{\varkappa} r_\varkappa \varphi^{(\varkappa)}(R)\]
mit positiven ganzzahligen Coefficienten \(r_\varkappa\), und mithin ist
\[\sum\limits_{R} \chi(R)\, \chi(R^{-1}) = h \sum\limits_{\varkappa} r_\varkappa^2.\]

Für die symmetrische Gruppe sind die beiden (im Allgemeinen conjugirten complexen) Werthe \(\chi(R)\) und \(\chi(R^{-1})\) gleich. Durchläuft \(S\) die \(2h\) Elemente von \(\mathfrak{H}'\), so ist
\[\sum\limits_{S} \chi(S)^2 = 2h.\]

Ist \(T\) eine bestimmte negative Permutation, so durchlaufen \(R\) und \(RT\) zusammen die \(2h\) Elemente \(S\) von \(\mathfrak{H}'\), und mithin ist
\[\sum\limits_{R} \chi(R)^2 + \sum\limits_{R} \chi(RT)^2 = 2h.\]
Der zu \(\chi(S)\) associirte Charakter von \(\mathfrak{H}'\) hat die Werthe \(\omega(R) = \chi(R)\), \(\omega(RT) = -\chi(RT)\). Ist nun \(\chi(S)\) nicht sich selbst associirt, so sind \(\chi(S)\) und \(\omega(S)\) verschiedene Charaktere von \(\mathfrak{H}'\), und folglich ist
\[\sum \chi(S)\, \omega(S) = 0, \qquad \sum \chi(R)^2 = \sum \chi(RT)^2,\]
also
\[\sum \chi(R)\, \chi(R^{-1}) = h, \qquad \sum r_\varkappa^2 = 1.\]
Daher ist von den \(k\) positiven Zahlen \(r_\varkappa\) eine gleich \(1\), die anderen gleich \(0\), und mithin ist \(\chi(R)\) ein Charakter von \(\mathfrak{H}\). So entspringt aus jedem der \(u\) Paare associirter Charaktere von \(\mathfrak{H}'\) ein Charakter von \(\mathfrak{H}\), der die Bedingung
\[\chi(T^{-1}RT) = \chi(R) \tag{1.}\]
erfüllt, d. h. der sich selbst conjugirt ist.

Ist aber \(\chi(S)\) sich selbst associirt, so ist \(\chi(RT) = 0\),
\[\sum \chi(R)^2 = 2h, \qquad \sum r_\varkappa^2 = 2.\]
Folglich sind zwei der Zahlen \(r_\varkappa\) gleich \(1\), die anderen gleich \(0\), und \(\chi(R)\) ist gleich der Summe von zwei verschiedenen Charakteren \(\varphi(R)\) und \(\psi(R)\) von \(\mathfrak{H}\). Nach U. \Go{de-F94-s2}{§ 2} sind dies, da \(\mathfrak{H}\) eine invariante Untergruppe von \(\mathfrak{H}'\) ist, zwei conjugirte Charaktere, also
\[\psi(R) = \varphi(T^{-1}RT), \quad \chi(R) = \varphi(R) + \psi(R) = \varphi(R) + \varphi(T^{-1}RT). \tag{2.}\]
Gehört \(R\) zu einer der \(u\) nicht zerfallenden Classen von \(\mathfrak{H}'\), so sind \(R\) und \(T^{-1}RT\) auch in \(\mathfrak{H}\) conjugirt und mithin ist für ein solches Element \(R\)
\[\varphi(R) = \psi(R) = \frac{1}{2} \chi(R). \tag{u.}\]
Insbesondere gilt dies für \(R = E\). Die Grade der beiden conjugirten \NFolio{F98}{306}Charaktere \(\varphi\) und \(\psi\) sind also einander gleich und gleich dem halben Grade von \(\chi\). Sind aber die Ordnungen der Cyklen von \(R\) lauter verschiedene ungerade Zahlen, gehört also \(R\) zu einer der \(v\) zerfallenden Classen von \(\mathfrak{H}'\), so können die Werthe von \(\varphi(R)\) und \(\psi(R)\) verschieden sein, und zwar ist, wenn man \(T^{-1}RT = S\) setzt,
\[\varphi(R) = \psi(S), \qquad \varphi(S) = \psi(R). \tag{v.}\]
Aus jedem der \(v\) sich selbst associirten Charaktere von \(\mathfrak{H}'\) entspringen also zwei verschiedene, und zwar conjugirte Charaktere von \(\mathfrak{H}\).

Die so erhaltenen \(u + 2v = k\) Charaktere von \(\mathfrak{H}\) sind alle unter einander verschieden. Denn seien \(\varphi(R) = \chi(R)\) und \(\bar{\varphi}(R) = \bar{\chi}(R)\) zwei der ersten \(u\) Charaktere von \(\mathfrak{H}\), und sei, wenn \(S\) die \(2h\) Elemente von \(\mathfrak{H}'\) durchläuft, \(\bar{\chi}(S)\) sowohl von \(\chi(S)\) wie von dem zu \(\chi(S)\) associirten Charakter verschieden. Dann ist
\[\sum\limits_{R} \chi(R)\, \bar{\chi}(R) + \sum\limits_{R} \chi(RT)\, \bar{\chi}(RT) = 0,\]
und wenn man \(\chi(R)\) durch den associirten Charakter ersetzt, auch
\[\sum \chi(R)\, \bar{\chi}(R) - \sum \chi(RT)\, \bar{\chi}(RT) = 0\]
und folglich
\[\sum\limits_{R} \varphi(R)\, \bar{\varphi}(R^{-1}) = 0,\]
also ist \(\bar{\varphi}(R)\) von \(\varphi(R)\) verschieden.

Ist aber \(\bar{\varphi}(R) = \bar{\chi}(R)\) einer der \(u\) ersten, und \(\varphi(R)\) einer der \(2v\) letzten Charaktere von \(\mathfrak{H}\), der aus \(\chi(R) = \varphi(R) + \psi(R)\) entspringt, so ist \(\chi(RT) = 0\), also
\[\sum \bar{\chi}(S^{-1})\, \chi(S) = 0, \qquad \sum \bar{\varphi}(R^{-1})(\varphi(R) + \psi(R)) = 0.\]
Nun sind \(\varphi\) und \(\psi\) verschieden. Wäre daher \(\bar{\varphi}\) einem dieser beiden Charaktere gleich, so wäre diese Summe gleich \(h\). Endlich erkennt man in derselben Weise, dass je zwei der letzten \(2v\) Charaktere von \(\mathfrak{H}\) verschieden sind.

Um also die \(u + 2v = k\) verschiedenen Charaktere von \(\mathfrak{H}\) zu bestimmen, ist nur noch jeder der \(v\) sich selbst associirten Charaktere \(\chi\) von \(\mathfrak{H}'\) in zwei conjugirte Charaktere \(\varphi\) und \(\psi\) zu spalten, und zwar nur noch für die \(v\) Permutationen \(R\), die aus lauter Cyklen von verschiedenen ungeraden Ordnungen bestehen.

Die \(k' = 2u + v\) Charaktere von \(\mathfrak{H}'\) bestehen aus \(u\) Paaren associirter Charaktere und \(v\) Charakteren, die sich selbst associirt sind. Die \(k = u + 2v\) Charaktere von \(\mathfrak{H}\) bestehen aus \(v\) Paaren conjugirter Charaktere und \(u\) Charakteren, die sich selbst conjugirt sind.

\NFolio{F98}{307}\Head{\SecMark{F98-s3}{§ 3}§ 3.}
Ich verweise zunächst auf die Beispiele \(n = 4\) und \(n = 5\) in \Go{de-F91-s3}{§ 3} meiner Arbeit \emph{\Go{de-F91}{Über Gruppencharaktere}} und \(n = 6\) in \Go{de-F95-s4}{§ 4} meiner Arbeit \emph{\Go{de-F95}{Über die Composition der Charaktere einer Gruppe}}, Sitzungsberichte 1896 und 1899. In diesen Fällen ist \(v = 1\), ebenso für \(n = 7\). Ich gebe daher hier noch das Beispiel \(n = 8\), wo \(v = 2\) ist.

In der ersten Spalte der beifolgenden Tabelle ist die Classe einer Permutation durch die Formel \(n = 1 \cdot \alpha + 2 \cdot \beta + \cdots\) gegeben, d. h. dadurch, dass sie aus \(\alpha\) Cyklen der Ordnung \(1\), \(\beta\) Cyklen der Ordnung \(2\), u. s. w. besteht. Kommt nur ein Cyklus einer bestimmten Ordnung vor, so ist der Multiplicator \(\alpha,\penalty300  \beta,\penalty300  \cdots\) weggelassen. Erst kommen die \(u = 10\) ungeraden Classen, dann die \(u + v = 12\) geraden.

Von jedem der \(u = 10\) Paare associirter Charaktere ist nur der eine angegeben. Der andere entsteht daraus durch Multiplication mit dem Charakter ersten Grades \(\chi \left(
\begin{array}{c} 7 \\ 0 \end{array} \right)\), der dem Hauptcharakter \(\chi \left( \begin{array}{c} 0 \\ 7 \end{array} \right) = 1\) associirt ist. In den beiden letzten Spalten stehen die \(v = 2\) sich selbst associirten Charaktere.

Die Charaktere sind gegeben durch die Formeln (11.), \Go{de-F98-s4}{§ 4} und \Go{de-q-F97-5-3}{(3.)}, \Go{de-F97-s5}{§ 5} meiner Arbeit \emph{\Go{de-F97}{Über die Charaktere der symmetrischen Gruppe}} und durch die folgenden:
\[\begin{aligned} \chi \left( \begin{array}{cc} 0 & 2 \\ 0 & n - 4 \end{array} \right) &= \frac{1}{3} \alpha (\alpha - 2)(\alpha - 4) - \gamma, \\ \chi \left( \begin{array}{cc} 0 & 2 \\ 1 & n - 5 \end{array} \right) &= \frac{1}{8} \alpha (\alpha - 1)(\alpha - 3)(\alpha - 6) + \frac{1}{2} (\alpha - 1)(\alpha - 2) \beta - \frac{1}{2} \beta (\beta - 1) - \delta, \\ \chi \left( \begin{array}{cc} 1 & 2 \\ 0 & n - 5 \end{array} \right) &= \frac{1}{12} \alpha (\alpha - 1)(\alpha - 4)(\alpha - 5) + \beta (\beta - 2) - (\alpha - 1) \gamma, \\ \chi \left( \begin{array}{cc} 0 & 3 \\ 0 & n - 5 \end{array} \right) &= \frac{1}{8} \alpha (\alpha - 2)(\alpha - 3)(\alpha - 5) - \frac{1}{2} \alpha (\alpha - 3) \beta - \frac{1}{2} \beta (\beta - 1) + \delta, \\ \chi \left( \begin{array}{cc} 1 & 2 \\ 1 & n - 6 \end{array} \right) &= \frac{1}{24} \alpha (\alpha - 1)(\alpha - 2)(\alpha - 5)(\alpha - 7) + \frac{1}{6} \alpha (\alpha - 1)(\alpha - 5) \beta \\ &\quad + \frac{1}{2} (\alpha - 1) \beta (\beta - 1) - \frac{1}{2} (\alpha - 1)(\alpha - 2) \gamma + \beta \gamma - (\alpha - 1) \delta. \end{aligned} \tag{1.}\]

In der alternirenden Gruppe zerfällt die Classe \((1 + 7)\) in zwei Classen, die ich durch ein angehängtes Zeichen \(+\) oder \(-\) unterscheide. Ebenso zerfällt der Charakter \(\chi \left( \begin{array}{c} 03 \\ 03 \end{array} \right)\) in zwei. Dasselbe gilt von der Classe \((3 + 5)\) und dem ihr entsprechenden Charakter \(\chi \left( \begin{array}{c} 12 \\ 12 \end{array} \right)\).

In derselben Art wie in diesen Beispielen findet man für jeden Werth von \(n\) die Charaktere der alternirenden Gruppe \(\mathfrak{H}\). Seien\FA{q-F98-3-2}
\[c_1 = 2a_1 + 1, \quad c_2 = 2a_2 + 1, \cdots \quad c_s = 2a_s + 1 \qquad (c_1 < c_2 < \cdots < c_s) \tag{2.}\]
\(s\) verschiedene ungerade Zahlen, deren Summe\NFolio{F98}{310}\FA{q-F98-3-3}
\[c_1 + c_2 + \cdots + c_s = n \tag{3.}\]
ist. Der Classe \Go{de-q-F98-3-2}{(2.)} der symmetrischen Gruppe \(\mathfrak{H}'\) entspricht der sich selbst associirte Charakter\FA{q-F98-3-4}
\[\chi \left( \begin{array}{c} a_1\, a_2 \cdots a_s \\ a_1\, a_2 \cdots a_s \end{array} \right), \tag{4.}\]
und umgekehrt diesem Charakter die Classe \Go{de-q-F98-3-2}{(2.)}. Auf diese Art sind die \(v\) sich selbst associirten Charaktere \Go{de-q-F98-3-4}{(4.)} der Gruppe \(\mathfrak{H}'\) und die \(v\) Classen \Go{de-q-F98-3-2}{(2.)} einander gegenseitig eindeutig zugeordnet. Gehört \(R\) der Classe \Go{de-q-F98-3-2}{(2.)} an, und ist \(T\) irgend eine negative Permutation, so repraesentiren \(R\) und \(T^{-1}RT = S\) die beiden conjugirten Classen, worin die Classe \Go{de-q-F98-3-2}{(2.)} in der alternirenden Gruppe \(\mathfrak{H}\) zerfällt. Ebenso zerfällt der Charakter \Go{de-q-F98-3-4}{(4.)} von \(\mathfrak{H}'\) in zwei conjugirte Charaktere von \(\mathfrak{H}\),
\[\chi(P) = \varphi(P) + \psi(P), \tag{5.}\]
wo
\[\psi(P) = \varphi(T^{-1}PT)\]
ist. Dann ist für jede durch \(Q\) repraesentirte Classe von \(\mathfrak{H}\)\FA{q-F98-3-6}
\[\varphi(Q) = \psi(Q) = \frac{1}{2} \chi(Q) \tag{6.}\]
mit Ausnahme der beiden Classen \((R)\) und \((S)\). Ich habe schon in \Go{de-F98-s2}{§ 2} gezeigt, dass diese Gleichung für die \(u\) Classen von \(\mathfrak{H}\) gilt, deren Cyklen nicht den Bedingungen \Go{de-q-F98-3-2}{(2.)} genügen. Sie gilt aber auch für \(2v - 2\) der übrigen Classen. Dagegen ist
\[\begin{aligned} \varphi(R) &= \frac{1}{2}(\varepsilon + \sqrt{\varepsilon p}), & \psi(R) &= \frac{1}{2}(\varepsilon - \sqrt{\varepsilon p}), \\ \varphi(S) &= \frac{1}{2}(\varepsilon - \sqrt{\varepsilon p}), & \psi(S) &= \frac{1}{2}(\varepsilon + \sqrt{\varepsilon p}), \end{aligned} \tag{7.}\]
wo
\[p = c_1 c_2 \cdots c_s = \frac{h}{h_R}, \qquad \varepsilon = (-1)^{\frac{1}{2}(p-1)} = (-1)^{\frac{1}{2}(n-s)} \tag{8.}\]
ist.

\NFolio{F98}{308}\Head{\SecMark{F98-h4639}{Symmetrische Gruppe}Symmetrische Gruppe.}
\Center{\(h = 8! = 40320\).}
\FitTab{
\begin{tabular}{c|c|cccccccccc|cc} \(1 \cdot \alpha + 2 \cdot \beta + \cdots\) & \(h_\varrho\) & \(\binom{7}{0}\) & \(\binom{1}{6}\) & \(\binom{2}{5}\) & \(\binom{3}{4}\) & \(\binom{01}{05}\) & \(\binom{01}{14}\) & \(\binom{01}{23}\) & \(\binom{02}{04}\) & \(\binom{02}{13}\) & \(\binom{12}{03}\) & \(\binom{03}{03}\) & \(\binom{12}{12}\) \\ \hline \(1 \cdot 6 + 2\) & \(28\) & \(-1\) & \(5\) & \(9\) & \(5\) & \(10\) & \(10\) & \(4\) & \(16\) & \(10\) & \(4\) & \(0\) & \(0\) \\ \(1 \cdot 4 + 4\) & \(420\) & \(-1\) & \(3\) & \(3\) & \(1\) & \(2\) & \(-2\) & \(-2\) & \(0\) & \(-4\) & \(0\) & \(0\) & \(0\) \\ \(1 \cdot 3 + 2 + 3\) & \(1120\) & \(-1\) & \(2\) & \(0\) & \(-1\) & \(1\) & \(1\) & \(1\) & \(-2\) & \(1\) & \(-2\) & \(0\) & \(0\) \\ \(1 \cdot 2 + 2 \cdot 3\) & \(420\) & \(-1\) & \(1\) & \(-3\) & \(-3\) & \(2\) & \(2\) & \(0\) & \(0\) & \(-2\) & \(4\) & \(0\) & \(0\) \\ \(1 \cdot 2 + 6\) & \(3360\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(-1\) & \(0\) & \(0\) & \(1\) & \(1\) & \(0\) & \(0\) \\ \(1 + 2 + 5\) & \(4032\) & \(-1\) & \(0\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(-1\) & \(1\) & \(0\) & \(-1\) & \(0\) & \(0\) \\ \(1 + 3 + 4\) & \(3360\) & \(-1\) & \(0\) & \(0\) & \(1\) & \(-1\) & \(1\) & \(1\) & \(0\) & \(-1\) & \(0\) & \(0\) & \(0\) \\
\end{tabular}}

\NFolio{F98}{309}\Head{\SecMark{F98-h4642}{Alternirende Gruppe}Alternirende Gruppe.}
\Center{\(h = \frac{1}{2} 8! = 20160\).}
\FitTab{\begin{tabular}{c|c|cccccccccc|cccc} \(1 \cdot \alpha + 2 \cdot \beta\) & \(h_\varrho\) & \(\binom{0}{7}\) & \(\binom{1}{6}\) & \(\binom{2}{5}\) & \(\binom{3}{4}\) & \(\binom{01}{05}\) & \(\binom{01}{14}\) & \(\binom{01}{23}\) & \(\binom{02}{04}\) & \(\binom{02}{13}\) & \(\binom{12}{03}\) & \(\binom{03}{03}_+\) & \(\binom{03}{03}_-\) & \(\binom{12}{12}_+\) & \(\binom{12}{12}_-\) \\ \hline \(1 \cdot 8\) & \(1\) & \(1\) & \(7\) & \(21\) & \(35\) & \(20\) & \(28\) & \(14\) & \(64\) & \(70\) & \(56\) & \(45\) & \(45\) & \(21\) & \(21\) \\ \(1 \cdot 5 + 3\) & \(112\) & \(1\) & \(4\) & \(6\) & \(5\) & \(5\) & \(1\) & \(-1\) & \(4\) & \(-5\) & \(-4\) & \(0\) & \(0\) & \(-3\) & \(-3\) \\ \(1 \cdot 4 + 2 \cdot 2\) & \(210\) & \(1\) & \(3\) & \(1\) & \(-5\) & \(4\) & \(4\) & \(2\) & \(0\) & \(2\) & \(0\) & \(-3\) & \(-3\) & \(1\) & \(1\) \\ \(1 \cdot 3 + 5\) & \(1344\) & \(1\) & \(2\) & \(1\) & \(0\) & \(0\) & \(-2\) & \(-1\) & \(-1\) & \(0\) & \(1\) & \(0\) & \(0\) & \(1\) & \(1\) \\ \(1 \cdot 2 + 2 + 4\) & \(2520\) & \(1\) & \(1\) & \(-1\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(0\) & \(0\) & \(0\) & \(1\) & \(1\) & \(-1\) & \(-1\) \\ \(1 \cdot 2 + 3 \cdot 2\) & \(1120\) & \(1\) & \(1\) & \(0\) & \(2\) & \(-1\) & \(1\) & \(2\) & \(-2\) & \(1\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(0\) \\ \(1 + 2 \cdot 2 + 3\) & \(1680\) & \(1\) & \(0\) & \(-2\) & \(1\) & \(1\) & \(1\) & \(-1\) & \(0\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(1\) & \(1\) \\
\end{tabular}}

Die cyklische Permutation \(C = (0,\penalty300  1,\penalty300  2,\penalty300  \cdots a,\penalty300  a + 1,\penalty300  \cdots 2a - 1,\penalty300  2a)\) der Ordnung \(c = 2a + 1\) wird durch die Permutation
\[G = (1, 2a)(2, 2a - 1) \cdots (a, a + 1)\]
in
\[G^{-1}CG = (0, 2a, 2a - 1, \cdots a + 1, a, \cdots 2, 1) = C^{-1}\]
transformirt. \(G\) besteht aus \(a = \frac{1}{2}(c - 1)\) Transpositionen. Daher wird \(R = C_1 C_2 \cdots C_s\) durch eine Permutation \(H\), die aus \(\frac{1}{2} \sum (c - 1) = \frac{1}{2}(n - s)\) Transpositionen besteht in \(H^{-1}RH = R^{-1}\) transformirt. Nun sind unter der Voraussetzung (2) die Permutationen, die \(R\) in \(R^{-1}\) transformiren, entweder alle gerade oder alle ungerade. Daher gehören \(R\) und \(R^{-1}\) in \(\mathfrak{H}\) zu derselben Classe oder zu zwei verschiedenen conjugirten Classen, je nachdem \(\varepsilon = +1\) oder \(-1\) ist. Im ersten Falle ist \(\varphi(R) = \varphi(R^{-1})\) reell, im anderen sind \(\varphi(R)\) und \(\varphi(R^{-1}) = \psi(R)\) conjugirte complexe Grössen.

\NFolio{F98}{311}\Head{\SecMark{F98-s4}{§ 4}§ 4.}
Dem Beweise des oben aufgestellten Satzes schicke ich zwei Bemerkungen voraus, die für beliebige Gruppen gelten.

1. Seien \(\mathfrak{H}_1\) und \(\mathfrak{H}_2\) zwei Gruppen der Ordnungen \(h_1\) und \(h_2\), die nur das Hauptelement gemeinsam haben. Ferner sei jedes Element von \(\mathfrak{H}_1\) mit jedem von \(\mathfrak{H}_2\) vertauschbar. Dann ist \(\mathfrak{H} = \mathfrak{H}_1 \mathfrak{H}_2 = \mathfrak{H}_2 \mathfrak{H}_1\) eine Gruppe der Ordnung \(h = h_1 h_2\). Zerfallen die Elemente von \(\mathfrak{H}_1\) und \(\mathfrak{H}_2\) in \(k_1\) und \(k_2\) Classen, so zerfallen die von \(\mathfrak{H}\) in \(k = k_1 k_2\) Classen. Sind \(A_1,\penalty300  B_1,\penalty300  \cdots R_1,\penalty300  \cdots\) \((A_2,\penalty300  B_2,\penalty300  \cdots R_2,\penalty300  \cdots)\) Repraesentanten der \(k_1\) \((k_2)\) Classen von \(\mathfrak{H}_1\) \((\mathfrak{H}_2)\), so repraesentiren \(A_1 A_2,\penalty300  A_1 B_2,\penalty300  A_2 B_1,\penalty300  A_2 B_1,\penalty300  \cdots R_1 R_2,\penalty300  \cdots\)\Sic{f492} die \(k_1 k_2 = k\) Classen von \(\mathfrak{H}\). Ist \(\chi_1(R_1)\) \((\chi_2(R_2))\) ein Charakter von \(\mathfrak{H}_1\) \((\mathfrak{H}_2)\), und ist \(R = R_1 R_2\), so ist \(\chi(R) = \chi_1(R_1) \chi_2(R_2)\) ein Charakter von \(\mathfrak{H}\). Setzt man für \(\chi_1\) \((\chi_2)\) der Reihe nach jeden der \(k_1\) \((k_2)\) verschiedenen Charaktere von \(\mathfrak{H}_1\) \((\mathfrak{H}_2)\), so erhält man die \(k_1 k_2 = k\) verschiedenen Charaktere von \(\mathfrak{H}\). Diese Sätze ergeben sich ohne Weiteres aus den Eigenschaften, durch die ich in \Go{de-F93-s1}{§ 1} meiner Arbeit \emph{\Go{de-F93}{Über die Darstellung der endlichen Gruppen durch lineare Substitutionen}}, Sitzungsberichte 1897, die Charaktere definirt habe.

2. Zwischen den Charakteren \(\chi\) einer Gruppe \(\mathfrak{H}\) und den Charakteren \(\psi\) einer ihrer Untergruppen \(\mathfrak{G}\) besteht nach U. \Go{de-F94-s1}{§ 1} \Go{de-q-F94-1-5}{(5.)} die Relation\FA{q-F98-4-1}
\[\sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = \frac{h}{g h_\varrho} \sum\limits_{(\varrho)} \psi^{(\varkappa)}(P). \tag{1.}\]

Die positiven ganzen Zahlen \(r_{\varkappa\lambda}\) sind von der Classe \((\varrho)\) des Elementes \(R\) unabhängig. Die \(g_\varrho\) in \(\mathfrak{G}\) enthaltenen Elemente \(P\) der \(\varrho\)\textsuperscript{ten} Classe von \(\mathfrak{H}\) vertheilen sich auf mehrere, etwa auf \(m\), verschiedene Classen von \(\mathfrak{G}\). Sie seien durch \(P_1,\penalty300  P_2,\penalty300  \cdots P_m\) repraesentirt. Besteht die Classe von \(P_\mu\) aus \(l_\mu\) Elementen, so ist
\[\sum\limits_{(\varrho)} \psi(P) = l_1 \psi(P_1) + l_2 \psi(P_2) + \cdots + l_m \psi(P_m).\]

Die Gruppe der Elemente von \(\mathfrak{G}\), die mit \(P\) vertauschbar sind, ist enthalten in der Gruppe der Elemente von \(\mathfrak{H}\), die mit \(P\) vertauschbar sind. In dem Falle, den ich im Folgenden zu betrachten habe, sind diese beiden Gruppen identisch für jedes der \(g_\varrho\) Elemente \(P\) von \(\mathfrak{G}\), die einer bestimmten Classe \((\varrho)\) von \(\mathfrak{H}\) angehören, oder jedes mit \(P\) vertauschbare Element von \(\mathfrak{H}\) ist in \(\mathfrak{G}\) enthalten. Die Anzahl der mit \(P\) vertauschbaren Elemente von \(\mathfrak{H}\) ist \(\frac{h}{h_\varrho}\), die Anzahl der mit \(P_\mu\) vertauschbaren Elemente von \(\mathfrak{G}\) ist \(\frac{g}{l_\mu}\). Daher ist
\[l_1 = l_2 = \cdots = l_m = \frac{g_\varrho}{m}, \qquad \frac{h}{h_\varrho} = \frac{g}{l_\mu} = \frac{gm}{g_\varrho}\] \NFolio{F98}{312}und nach \Go{de-q-F98-4-1}{(1.)}
\[\psi^{(\varkappa)}(P_1) + \psi^{(\varkappa)}(P_2) + \cdots + \psi^{(\varkappa)}(P_m) = \sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R). \tag{2.}\]

\Head{\SecMark{F98-s5}{§ 5}§ 5.}
Ich wende mich jetzt zu dem Beweise der Regel, die ich in \Go{de-F98-s3}{§ 3} zur Berechnung der Charaktere der alternirenden Gruppe \(\mathfrak{H}\) des Grades \(n\) aufgestellt habe. Ich nehme dabei an, diese Regel sei für jede alternirende Gruppe \(\mathfrak{H}_1\) des Grades \(n_1 < n\) bereits bewiesen.

Ich benutze die Bezeichnungen \Go{de-q-F98-3-2}{(2.)} und \Go{de-q-F98-3-3}{(3.)}, \Go{de-F98-s3}{§ 3}, setze aber, falls \(n\) ungerade ist, \(s > 1\) voraus. Ich theile die \(n\) Symbole in die \(c_1\) ersten und die \(n - c_1\) letzten und bilde die symmetrische und die alternirende Gruppe \(\mathfrak{H}'_1, \mathfrak{H}_1\) und \(\mathfrak{H}'_2, \mathfrak{H}_2\) für jene \(c_1\) und für diese \(n - c_1\) Symbole. Ist \(c_1 = 1\), so bedürfen die folgenden Entwickelungen einer Modification, die ich ihrer Einfachheit halber übergehe.

Dann ist \(\mathfrak{G} = \mathfrak{H}_1 \mathfrak{H}_2\) eine Untergruppe der alternirenden Gruppe \(\mathfrak{H}\) des Grades \(n\). \(R_1\) bestehe aus einem Cyklus der \(c_1\) ersten Symbole, \(R_2\) aus \(s - 1\) Cyklen von je \(c_2, \cdots c_s\) der letzten \(n - c_1\) Symbole. \(T_1\) \((T_2)\) sei eine bestimmte negative Permutation von \(\mathfrak{H}'_1\) \((\mathfrak{H}'_2)\). Ferner sei \(T_1^{-1} R_1 T_1 = S_1\) und \(T_2^{-1} R_2 T_2 = S_2\). Ist dann
\[p_1 = c_1, \; p_2 = c_2 \cdots c_s, \; \varepsilon_1 = (-1)^{\frac{1}{2}(p_1 - 1)}, \; \varepsilon_2 = (-1)^{\frac{1}{2}(p_2 - 1)},\]
so giebt es in \(\mathfrak{H}_1\) zwei conjugirte Charaktere \(\varphi_1(P_1)\) und \(\psi_1(P_1) = \varphi_1(T_1^{-1} P_1 T_1)\), wofür
\[\varphi_1(R_1) = \psi_1(S_1) = \frac{1}{2}(\varepsilon_1 + \sqrt{\varepsilon_1 p_1}), \quad \varphi_1(S_1) = \psi_1(R_1) = \frac{1}{2}(\varepsilon_1 - \sqrt{\varepsilon_1 p_1}),\]
und in \(\mathfrak{H}_2\) zwei conjugirte Charaktere \(\varphi_2(P_2)\) und \(\psi_2(P_2) = \varphi_2(T_2^{-1} P_2 T_2)\), wofür
\[\varphi_2(R_2) = \psi_2(S_2) = \frac{1}{2}(\varepsilon_2 + \sqrt{\varepsilon_2 p_2}), \quad \varphi_2(S_2) = \psi_2(R_2) = \frac{1}{2}(\varepsilon_2 - \sqrt{\varepsilon_2 p_2})\]
ist, während für jede andere Classe \(\varphi_1(Q_1) = \psi_1(Q_1)\) und \(\varphi_2(Q_2) = \psi_2(Q_2)\) eine rationale ganze Zahl ist. Daraus ergeben sich nach \Go{de-F98-s4}{§ 4} vier verschiedene Charaktere von \(\mathfrak{G}\), \(\varphi_1 \varphi_2,\penalty300  \varphi_1 \psi_2,\penalty300  \varphi_2 \psi_1,\penalty300  \varphi_2 \psi_2\)\Sic{f493}. Ist
\[R_1 R_2 = R, \qquad R_1 S_2 = S, \qquad T_1 T_2 = T,\]
so ist \(T\) eine positive Permutation, und es ist
\[T^{-1} R T = S_1 S_2, \qquad T^{-1} S T = S_1 R_2, \qquad T_2^{-1} R T_2 = S.\]

Daher vereinigen sich die beiden Classen \((R_1 R_2)\) und \((S_1 S_2)\) von \(\mathfrak{G}\) zu einer Classe \((R)\) von \(\mathfrak{H}\), und die beiden Classen \((R_1 S_2)\) und \((S_1 R_2)\) zu einer Classe \((S)\), die beiden Classen \((R)\) und \((S)\) aber von \(\mathfrak{H}\) sind verschieden, weil \(T_2\) ungerade ist.

\NFolio{F98}{313}Die Classe \((R)\) kann nur solche Elemente von \(\mathfrak{G}\) enthalten, die einer der beiden Classen \((R_1 R_2)\) oder \((S_1 S_2)\) angehören. Denn jede Permutation \(P\) der Classe \((R)\) besteht aus \(s\) Cyklen \(C_1,\penalty300  C_2,\penalty300  \cdots C_s\) von je \(c_1, c_2 \cdots c_s\) Symbolen. Soll sie der Gruppe \(\mathfrak{G}\) angehören, so muss \(P = P_1 P_2\) sein, wo \(P_1\) nur die ersten \(c_1\), \(P_2\) nur die letzten \(n - c_1\) Symbole versetzt. Dies ist aber nur möglich, wenn \(P_1 = C_1\) und \(P_2 = C_2 \cdots C_s\) ist, weil \(c_1\) die kleinste der Zahlen \(c_1,\penalty300  c_2,\penalty300  \cdots c_s\) ist, also nicht als Summe von einigen der Zahlen \(c_2, \cdots c_s\) dargestellt werden kann.

Das ist der Grund, aus dem ich die \(n\) Symbole gerade in dieser Weise in zwei Abtheilungen von \(n_1 = c_1\) und \(n_2 = n - c_1\) Symbolen getheilt habe. Denselben Zweck erreicht man aber auch, wenn man \(n_1 = c_2, n_2 = c_1 + c_3 + \cdots + c_s\) setzt, und man hat dann noch den Vortheil, dass nicht \(n_1 = 1\) sein kann.

Demnach gehört \(P_1\) der Classe \((R_1)\) oder \((S_1)\) an, und \(P_2\) der Classe \((R_2)\) oder \((S_2)\). Wie oben gezeigt, sind aber nur die Combinationen
\[(R) = (R_1 R_2) + (S_1 S_2), \qquad (S) = (R_1 S_2) + (S_1 R_2)\]
möglich.

Die mit \(R\) vertauschbaren Elemente von \(\mathfrak{H}\) sind nach \Go{de-q-F98-0-1}{(1.)}, \Go{de-F98}{§ 1} sämmtlich in \(\mathfrak{G}\) enthalten. Daher giebt es einen zusammengesetzten Charakter \(\varphi(P)\) von \(\mathfrak{H}\), für den
\[\varphi(R) = \frac{1}{4}(\varepsilon_1 + \sqrt{\varepsilon_1 p_1})(\varepsilon_2 + \sqrt{\varepsilon_2 p_2}) + \frac{1}{4}(\varepsilon_1 - \sqrt{\varepsilon_1 p_1})(\varepsilon_2 - \sqrt{\varepsilon_2 p_2})\]
ist. Setzt man
\[p = p_1 p_2 = c_1 c_2 \cdots c_s, \qquad \varepsilon = \varepsilon_1 \varepsilon_2 = (-1)^{\frac{1}{2}(p-1)} = (-1)^{\frac{1}{2}(n-s)},\]
und ist \(\psi(P) = \varphi(T_2^{-1} P T_2)\) der zu \(\varphi(P)\) conjugirte Charakter, so ist
\[\varphi(R) = \psi(S) = \frac{1}{2}(\varepsilon + \sqrt{\varepsilon p}), \; \varphi(S) = \psi(R) = \frac{1}{2}(\varepsilon - \sqrt{\varepsilon p}).\]

Für jedes Element \(Q_2\) von \(\mathfrak{H}_2\), das der Classe \((R_2)\) nicht angehört, ist \(\varphi_2(Q_2) = \varphi_2(T_2^{-1} Q_2 T_2)\). Wendet man nun die Formel \Go{de-q-F98-4-1}{(1.)}, \Go{de-F98-s4}{§ 4} auf das Element \(Q = R_1 Q_2\) von \(\mathfrak{H}\) an, so steht rechts neben jedem Gliede \(\varphi_1(R_1) \varphi_2(Q_2)\) auch das Glied \(\varphi_1(T_1^{-1} R_1 T_1) \varphi_2(T_2^{-1} Q_2 T_2)\) und die Summe dieser beiden Glieder ist eine rationale Zahl, die sich nicht ändert, wenn man \(Q\) durch \(T_2^{-1} Q T_2\) ersetzt. Daher ist \(\varphi(Q) = \psi(Q)\) eine ganze rationale Zahl, und dasselbe gilt für ein Element \(Q = Q_1 R_2\) oder \(Q = Q_1 Q_2\).

Folglich hat \(\mathfrak{H}\) einen zusammengesetzten Charakter \(\varphi - \psi = \vartheta\), der die Werthe\FA{q-F98-5-1}
\[\vartheta(R) = \sqrt{\varepsilon p}, \quad \vartheta(S) = -\sqrt{\varepsilon p}, \quad \vartheta(Q) = 0 \tag{1.}\] \NFolio{F98}{314}hat, falls \((Q)\) irgend eine Classe ist, die von den beiden bestimmten conjugirten Classen \((R)\) und \((S)\) verschieden ist. Für jede dieser beiden Classen ist \(h_\varrho = \frac{h}{p}\) und mithin
\[\sum\limits_{\varrho} h_\varrho \vartheta_\varrho \vartheta_{\varrho'} = 2h,\]
falls \(\vartheta_{\varrho'}\) die zu \(\vartheta_\varrho\) conjugirte complexe Grösse bezeichnet. Ist also, wie in \Go{de-F98-s2}{§ 2}, \(\vartheta(P) = \sum r_\varkappa \varphi^{(\varkappa)}(P)\), so ist \(\sum r_\varkappa^2 = 2\), daher sind zwei der Zahlen \(r_\varkappa\) gleich \(\pm 1\), die übrigen gleich \(0\). Nun ist \(\varphi^{(\varkappa)}(E)\) eine positive ganze Zahl und \(\vartheta(E) = 0\). Folglich ist \(\vartheta(P)\) die Differenz von zwei einfachen Charakteren von \(\mathfrak{H}\). Die beiden Charaktere \(\varphi\) und \(\psi\) von \(\mathfrak{H}\), als deren Differenz \(\vartheta\) oben erhalten ist, können zusammengesetzt sein. Von jetzt an bezeichne ich mit \(\varphi\) und \(\psi\) die beiden einfachen Charaktere von \(\mathfrak{H}\), deren Differenz \(\varphi - \psi = \vartheta\) ist.

Ist \(\chi(P)\) einer der \(u\) Charaktere von \(\mathfrak{H}\), die aus einem Paare associirter Charaktere von \(\mathfrak{H}'\) entspringen, so ist \(\chi(R) = \chi(S)\), und nach \Go{de-q-F98-5-1}{(1.)} ist mithin \(\sum h_\varrho \vartheta_\varrho \chi_{\varrho'} = 0\). Folglich ist keiner der beiden Charaktere \(\varphi\) oder \(\psi\) gleich \(\chi\), sondern \(\varphi\) und \(\psi\) gehören zu den \(2v\) Charakteren von \(\mathfrak{H}\), die aus den \(v\) sich selbst associirten Charakteren von \(\mathfrak{H}'\) entspringen, und die in \(v\) Paare conjugirter Charaktere zerfallen. Der zu \(\varphi\) conjugirte Charakter \(\omega\) ist also von \(\varphi\) verschieden. Ist \(\chi = \varphi + \omega\), so ist \(\chi(R) = \chi(S)\) und mithin \(\sum h_\varrho \vartheta_\varrho \chi_{\varrho'} = 0\) oder \(\sum h_\varrho (\varphi_\varrho - \psi_\varrho)(\varphi_{\varrho'} + \omega_{\varrho'}) = 0\), und weil \(\varphi\) von \(\psi\) und von \(\omega\) verschieden ist, \(\sum h_\varrho \psi_\varrho \omega_{\varrho'} = h\). Folglich ist \(\omega = \psi\), oder \(\varphi\) und \(\psi\) sind conjugirte Charaktere.

Das Paar conjugirter Classen \((R)\) und \((S)\) und das Paar conjugirter Charaktere \(\varphi\) und \(\psi\) ordne ich einander zu. Dann entsprechen nach \Go{de-q-F98-5-1}{(1.)} verschiedenen Paaren \((R), (S)\) verschiedene Paare \(\varphi, \psi\) und umgekehrt. Die Werthe eines Charakters sind ganze algebraische Zahlen. Daher ist \(\chi(R) = \chi(S) = 2\varphi(R) - \sqrt{\varepsilon p}\) eine ungerade (rationale) Zahl, dagegen \(\chi(Q) = 2\varphi(Q) = 2\varphi(Q)\)\Sic{f494} eine gerade Zahl.

Um den Inductionsschluss anwenden zu können, ist bisher \(s > 1\) vorausgesetzt. Ist also \(n\) ungerade, so bleibt ein Paar conjugirter Classen \((R), (S)\) übrig, deren Permutationen aus einem einzigen Cyklus von \(n\) Symbolen bestehen, und mithin auch ein Paar conjugirter Charaktere \(\varphi, \psi\), deren Summe und Differenz ich mit \(\chi\) und \(\vartheta\) bezeichne. Ist dann \((\bar{R}), (\bar{S})\) irgend ein anderes Paar conjugirter Classen, und \(\bar{\varphi}, \bar{\psi}\) das entsprechende Paar conjugirter Charaktere, und ist \(\bar{\vartheta} = \bar{\varphi} - \bar{\psi}\), so ist \(\sum h_\varrho \bar{\vartheta}_{\varrho'} \varphi_\varrho = 0\) und mithin \(\varphi(\bar{R}) = \varphi(\bar{S}) = \psi(\bar{R}) = \psi(\bar{S})\). Ist also \((Q)\) irgend eine von \((R)\) und \((S)\) verschiedene Classe, die von der conjugirten verschieden ist, so ist \(\vartheta(Q) = 0\), \(\varphi(Q) = \psi(Q) = \frac{1}{2}\chi(Q)\). Nach \Go{de-F98-s2}{§ 2} ist \(\varphi(R) = \psi(S)\) und \(\varphi(S) = \psi(R)\). Die Elemente \(R\) und \(R^{-1}\) gehören derselben Classe an, wenn \(n \equiv 1 \pmod{4}\) ist, zwei conjugirten \NFolio{F98}{315}Classen, wenn \(n \equiv -1 \pmod{4}\) ist. Im ersten Falle sind daher \(\varphi(R)\) und \(\varphi(S)\) reelle Grössen, im zweiten conjugirte complexe. Nun ist \(\sum h_\varrho \varphi_{\varrho'} \vartheta_\varrho = h\), also wenn \(\varepsilon = (-1)^{\frac{1}{2}(n-1)} = +1\) ist, \(h_R(\varphi(R)\vartheta(R) + \varphi(S)\vartheta(S)) = h\), also \(\vartheta(R)^2 = \frac{h}{h_R} = p = n\). Ist aber \(\varepsilon = -1\), so ist \(h_R(\varphi(R)\vartheta(S) + \varphi(S)\vartheta(R)) = h\), also \(\vartheta(R)^2 = -p\). Mithin ist \(\vartheta(R) = \sqrt{\varepsilon p}, \vartheta(S) = -\sqrt{\varepsilon p}\) und demnach gelten für diese Zuordnung dieselben Gesetze wie oben.

Durch die Bedingung, dass \(\chi(R) = \chi(S)\) ungerade, sonst aber \(\chi(Q)\) gerade ist, ist die Zuordnung zwischen einem Paar conjugirter Charaktere, deren Summe \(\chi\) ist, und dem entsprechenden Paar conjugirter Classen \((R), (S)\) vollständig bestimmt, und zwar muss, wie oben behauptet, \(\chi\) die Charakteristik
\[\left( \begin{array}{c} a_1\, a_2 \cdots a_s \\ a_1\, a_2 \cdots a_s \end{array} \right)\]
haben, wenn
\[c_1 = 2a_1 + 1, \quad c_2 = 2a_2 + 1, \cdots \quad c_s = 2a_s + 1\]
die Ordnungen der Cyklen von \(R\) sind. Denn nach der Formel \Go{de-q-F97-7-11}{(11.)} \Go{de-F97-s7}{§ 7} meiner Arbeit \emph{\Go{de-F97}{Über die Charaktere der symmetrischen Gruppe}} ist
\[\chi \left( \begin{array}{c} a_1 \cdots a_s \\ a_1 \cdots a_s \end{array} \right)(R) = \varepsilon = (-1)^{\frac{1}{2}(p-1)} = (-1)^{\frac{1}{2}(n-s)}\]
ungerade. Damit sind die \(k\) Charaktere von \(\mathfrak{H}\) vollständig bestimmt.

Entspricht die Classe \((\varkappa)\) und die conjugirte dem Charakter \(\chi^{(\varkappa)}\) und dem conjugirten, so ist nach der Formel (9.), \Go{de-F98-s4}{§ 4} der eben citirten Arbeit und der Formel \Go{de-q-F98-3-6}{(6.)}, \Go{de-F98-s3}{§ 3} dieser Arbeit
\[f^{(\varkappa)} = \frac{1}{2} \frac{n!\, \Delta(a_1, \cdots a_s)^2}{(a_1! \cdots a_s!)^2 \prod (a_\alpha + a_\beta + 1)}.\]
Nun ist
\[\frac{h}{h_\varkappa} = (2a_1 + 1) \cdots (2a_s + 1)\]
und folglich ist
\[\frac{h_\varkappa}{f^{(\varkappa)}} = \left( \frac{a_1! \cdots a_s! \prod' (a_\alpha + a_\beta + 1)}{\Delta(a_1, \cdots a_s)} \right)^2 \tag{2.}\]
das Quadrat einer ganzen Zahl. Das Product \(\prod'\) ist nur über die \(\frac{1}{2} s(s - 1)\) Paare verschiedener Indices zu erstrecken. Die in \(\chi^{(\varkappa)}_\varkappa\) auftretende Quadratwurzel kann daher aus
\[\frac{\varepsilon h}{h_\varkappa} \text{ oder } \frac{\varepsilon h}{f^{(\varkappa)}}\]
gezogen werden. Sie kann in Ausnahmefällen rational sein, z. B. wenn \(n = 9\) und \(R\) aus einem Cyklus von 9 Symbolen besteht.

\selectlanguage{german}\frenchspacing
\UnitStart{F51}{1}{1901b. Auflösbare Gruppen. III}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1901, pp.~849–857}
\NFolio{F51}{849}\ChapTitle{Über auflösbare Gruppen. III.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
In meiner Arbeit \emph{\Go{de-F39}{Über auflösbare Gruppen}}, Sitzungsberichte 1893 (im folgenden \emph{A. I} citirt) habe ich folgenden Satz bewiesen:

\emph{Sind die Primfactoren der Zahl \(a\) alle unter einander verschieden, und ist jeder Primfactor von \(b\) grösser als der grösste Primfactor von \(a\), so giebt es in einer Gruppe \(\mathfrak{H}\) der Ordnung \(ab\) genau \(b\) Elemente, deren Ordnung in \(b\) aufgeht.}

Mit Hülfe der Theorie der Gruppencharaktere will ich hier beweisen, dass diese \(b\) Elemente eine \Sperr{Gruppe} bilden, die als einzige ihrer Art eine charakteristische Untergruppe von \(\mathfrak{H}\) sein muss. In meiner Arbeit \emph{\Go{de-F45}{Über endliche Gruppen}}, Sitzungsberichte 1895, habe ich (\Go{de-F45-s2}{§ 2}, II) gezeigt:

\emph{Ist \(\mathfrak{A}\) eine invariante Untergruppe von \(\mathfrak{B}\), und \(\mathfrak{B}\) eine invariante Untergruppe von \(\mathfrak{C}\), sind \(a\) und \(ab\) die Ordnungen von \(\mathfrak{A}\) und \(\mathfrak{B}\), und sind \(a\) und \(b\) theilerfremd, so ist \(\mathfrak{A}\) auch eine invariante Untergruppe von \(\mathfrak{C}\).}

Demnach ist der allgemeine oben aufgestellte Satz eine unmittelbare Folge des specielleren Satzes:

I. \emph{Ist die Ordnung \(h\) der Gruppe \(\mathfrak{H}\) nur durch die erste Potenz der Primzahl \(p\) theilbar und ist \(p-1\) zu \(h\) theilerfremd, so enthält \(\mathfrak{H}\) eine und nur eine (demnach charakteristische) Untergruppe der Ordnung \(h:p\). Diese wird gebildet von allen Elementen der Gruppe \(\mathfrak{H}\), deren Ordnung nicht durch \(p\) theilbar ist.}

Die Bedingung, dass \(p-1\) und \(h\) theilerfremd sind, ist stets erfüllt, wenn \(p\) der kleinste Primfactor von \(h\) ist. Den obigen Satz beweist für die beiden Fälle \(p=3\) und \(5\) Hr. \textsc{Burnside} in der interessanten Arbeit \emph{On some properties of groups of odd order (Proceedings of the London Math. Soc., vol. XXXIII)}, worin er zum ersten Male die Theorie der Gruppencharaktere zur Erforschung der Eigenschaften einer Gruppe benutzt hat. Aber auch in dem lange bekannten Falle \(p=2\) beruht der Beweis auf den nämlichen Grundlagen. Stellt man nämlich \(\mathfrak{H}\) als transitive Gruppe von Permutationen von \(h\) Symbolen \NFolio{F51}{850}dar, so ist die Hälfte dieser Permutationen gerade, die Hälfte ungerade. Demnach hat \(\mathfrak{H}\) einen Charakter ersten Grades, der für die geraden Permutationen den Werth \(+1\), für die ungeraden den Werth \(-1\) hat.

Eine Gruppe \(\mathfrak{H}\), deren Ordnung \(h\) durch die Primzahl \(p\) theilbar ist, enthält ein Element \(P\) der Ordnung \(p\). Die Potenzen von \(P\) bilden eine Gruppe \(\mathfrak{P}\) und die mit \(\mathfrak{P}\) vertauschbaren Elemente von \(\mathfrak{H}\) eine Gruppe \(\mathfrak{Q}\) der Ordnung \(q\). Ist \(Q\) ein Element von \(\mathfrak{Q}\), so ist \(Q^{-1}PQ=P^s\). Ist nun \(p-1\) zu \(q\) theilerfremd, so muss \(s\equiv 1 \pmod{p}\), also \(Q\) mit \(P\) vertauschbar sein. Denn da \(Q^q=E\) ist, so ist \(P=Q^{-q}PQ^q=P^{(s^q)}\), und mithin ist \(s^q\equiv 1 \pmod{p}\). Da auch \(s^{p-1}\equiv 1\) ist, so ist, weil \(q\) und \(p-1\) theilerfremd sind, \(s\equiv 1\) (\emph{A. I}, § 3).

Die Elemente von \(\mathfrak{H}\) mögen in \(k\) Classen conjugirter Elemente zerfallen. Von den \(p-1\) Elementen \(P,\penalty300  P^2,\penalty300  \cdots P^{p-1}\) sind nicht zwei conjugirt. Denn ist \(H^{-1}P^{\alpha}H=P^{\beta}\), und ist \(\alpha\gamma\equiv 1 \pmod{p}\), so ist \(H^{-1}PH=P^{\beta\gamma}\), also \(H^{-1}\mathfrak{P}H=\mathfrak{P}\). Daher gehört \(H\) der Gruppe \(\mathfrak{Q}\) an, und folglich ist, wie eben gezeigt, \(\beta\gamma\equiv 1\) und mithin \(\alpha\equiv\beta\).

Die \(k\) verschiedenen Charaktere von \(\mathfrak{H}\) seien
\[\chi^{(\varkappa)}(R) \qquad (\varkappa=0,1,\cdots k-1).\]
Dann ist (\emph{\Go{de-F92}{Über die Primfactoren der Gruppendeterminante}}, Sitzungsberichte 1896; im folgenden \emph{Pr.} citirt; \Go{de-F92-s7}{§ 7}, \Go{de-q-F92-7-8}{(8.)}).
\[\sum\limits_{\varkappa}\chi^{(\varkappa)}(R^{-1})\chi^{(\varkappa)}(R)=\frac{h}{h_R}, \tag{1.}\]
wo \(h_R\) die Anzahl der mit \(R\) conjugirten Elemente bezeichnet; dagegen\FA{q-F51-0-2}
\[\sum\limits_{\varkappa}\chi^{(\varkappa)}(R^{-1})\chi^{(\varkappa)}(S)=0, \tag{2.}\]
wenn die Elemente \(R\) und \(S\) nicht \Sperr{conjugirt} sind.

Daher ist unter den obigen Voraussetzungen\FA{q-F51-0-3}
\[\sum\limits_{\varkappa}\chi^{(\varkappa)}(P^{-1})\chi^{(\varkappa)}(P^{\alpha})=0, \qquad (\alpha=2,3,\cdots p-1) \tag{3.}\]
aber\FA{q-F51-0-4}
\[\sum\limits_{\varkappa}\chi^{(\varkappa)}(P^{-1})\chi^{(\varkappa)}(P)=\frac{h}{h_P}. \tag{4.}\]
Ist \(\chi^{(\varkappa)}(E)=f^{(\varkappa)}\), so ist \(\chi^{(\varkappa)}(P)\) eine Summe von \(f^{(\varkappa)}\) Wurzeln der Gleichung \(x^p=1\) (\emph{Pr.} \Go{de-F92-s12}{§ 12}, \Go{de-q-F92-12-6}{(6.)}), die einzeln dadurch bestimmt sind, dass \(\chi^{(\varkappa)}(P^{\alpha})\) die Summe ihrer \(\alpha\)\textsuperscript{ten} Potenzen ist. Ist daher \(\varrho\) eine primitive \(p\)\textsuperscript{te} Wurzel der Einheit, so ist\FA{q-F51-0-5}
\[\begin{aligned} \chi^{(\varkappa)}(P)&=r_0^{(\varkappa)}+r_1^{(\varkappa)}\varrho+\cdots+r_{p-1}^{(\varkappa)}\varrho^{p-1},\\ \chi^{(\varkappa)}(P^{\alpha})&=r_0^{(\varkappa)}+r_1^{(\varkappa)}\varrho^{\alpha}+\cdots+r_{p-1}^{(\varkappa)}\varrho^{(p-1)\alpha},\\ \chi^{(\varkappa)}(E)&=r_0^{(\varkappa)}+r_1^{(\varkappa)}+\cdots+r_{p-1}^{(\varkappa)}, \end{aligned} \tag{5.}\] \NFolio{F51}{851}wo \(r_0^{(\varkappa)}, r_1^{(\varkappa)}\cdots r_{p-1}^{(\varkappa)}\) nicht negative ganze Zahlen sind. Mithin ist nach \Go{de-q-F51-0-3}{(3.)} und \Go{de-q-F51-0-4}{(4.)}
\[\sum\limits_{\varkappa}(r_0^{(\varkappa)}+r_1^{(\varkappa)}\varrho^{-1}+r_2^{(\varkappa)}\varrho^{-2}+\cdots+r_{p-1}^{(\varkappa)}\varrho^{-p+1})(r_0^{(\varkappa)}+r_1^{(\varkappa)}\varrho^{\alpha}+r_2^{(\varkappa)}\varrho^{2\alpha}+\cdots+r_{p-1}^{(\varkappa)}\varrho^{(p-1)\alpha})=0\]
für \(\alpha=2,\penalty300 3,\penalty300 \cdots p-1\), aber \(=\frac{h}{h_P}\) für \(\alpha=1\).

Ich benutze auch die Zeichen \(r_p^{(\varkappa)},\penalty300  r_{p+1}^{(\varkappa)},\penalty300  \cdots\), indem ich \(r_{\alpha}^{(\varkappa)}=r_{\beta}^{(\varkappa)}\) setze, wenn \(\alpha\equiv\beta \pmod{p}\) ist. Auf der linken Seite ist dann, wenn man sie mittelst der Gleichung \(\varrho^p=1\) reducirt, das von \(\varrho\) unabhängige Glied gleich
\[\sum\limits_{\varkappa}(r_0^{(\varkappa)}r_0^{(\varkappa)}+r_{\alpha}^{(\varkappa)}r_1^{(\varkappa)}+r_{2\alpha}^{(\varkappa)}r_2^{(\varkappa)}+\cdots+r_{(p-1)\alpha}^{(\varkappa)}r_{p-1}^{(\varkappa)})=\sum\limits_{\varkappa}r_0^{(\varkappa)}r_0^{(\varkappa)}+\sum\limits_{\varkappa}\sum\limits_{\beta}r_{\alpha\beta}^{(\varkappa)}r_{\beta}^{(\varkappa)},\]
wo \(\beta\) die Werthe \(1,\penalty300  2,\penalty300  \cdots p-1\) durchläuft.

Die erhaltenen Gleichungen bleiben bestehen, wenn man \(\varrho\) durch \(\varrho^2,\penalty300  \varrho^3,\penalty300  \cdots \varrho^{p-1}\) ersetzt. Für \(\varrho=1\) aber ist
\[\sum\limits_{\varkappa}(r_0^{(\varkappa)}+r_1^{(\varkappa)}+\cdots+r_{p-1}^{(\varkappa)})^2=\sum\limits_{\varkappa}f^{(\varkappa)2}=h.\]
Addirt man die \(p\) so gefundenen Gleichungen, so ergiebt sich
\[\sum\limits_{\varkappa}r_0^{(\varkappa)}r_0^{(\varkappa)}+\sum\limits_{\varkappa}\sum\limits_{\beta}r_{\alpha\beta}^{(\varkappa)}r_{\beta}^{(\varkappa)}=\frac{h}{p}\]
für \(\alpha=2,\penalty300  3,\penalty300  \cdots p-1\), dagegen gleich \(\frac{h}{p}+(p-1)\frac{h}{ph_P}\) für \(\alpha=1\). Multiplicirt man mit \(\alpha\) und summirt nach \(\alpha\) von \(1\) bis \(p-1\), so erhält man
\[\frac{1}{2}p(p-1)\sum\limits_{\varkappa}r_0^{(\varkappa)}r_0^{(\varkappa)}+\sum\limits_{\varkappa}\sum\limits_{\alpha,\beta}\alpha r_{\alpha\beta}^{(\varkappa)}r_{\beta}^{(\varkappa)}=\frac{1}{2}(p-1)h+(p-1)\frac{h}{ph_P}.\]
Daher besteht, wenn \(p\) ungerade ist, die Congruenz
\[\sum\limits_{\varkappa}\sum\limits_{\alpha,\beta}\alpha r_{\alpha\beta}^{(\varkappa)}r_{\beta}^{(\varkappa)}\equiv-\frac{h}{ph_P} \pmod{p},\]
wo sowohl \(\alpha\) als \(\beta\) \(p-1\) Zahlen durchläuft, die den Zahlen \(1,\penalty300  2,\penalty300  \cdots p-1 \pmod{p}\) congruent sind. Unter \(\beta^{-1} \pmod{p}\) verstehe ich die ganze Zahl \(\gamma\), die der Congruenz \(\beta\gamma\equiv 1\) genügt. Ersetzt man dann in der obigen Congruenz den Summationsbuchstaben \(\alpha\) durch \(\alpha\beta^{-1}\), so erhält man
\[\sum\limits_{\varkappa}(\sum\limits_{\alpha}\alpha r_{\alpha}^{(\varkappa)})(\sum\limits_{\beta}\beta^{-1}r_{\beta}^{(\varkappa)})\equiv-\frac{h}{ph_P} \pmod{p}.\]

Ich nehme jetzt an, dass \(h\) nur durch die erste Potenz von \(p\) theilbar ist. Dann ist \(\frac{h}{ph_P}\) nicht durch \(p\) theilbar. Daher giebt es einen Werth von \(\varkappa\), für welchen
\[\sum\limits_{\alpha}\alpha r_{\alpha}^{(\varkappa)}=r_1^{(\varkappa)}+2r_2^{(\varkappa)}+\cdots+(p-1)r_{p-1}^{(\varkappa)}\]
nicht durch \(p\) theilbar ist. Der letzte Ausdruck ist der Exponent der Potenz von \(\varrho\), die gleich dem Producte der \(f^{(\varkappa)}\) Einheitswurzeln in der \NFolio{F51}{852}Summe \Go{de-q-F51-0-5}{(5.)} ist. Dieses Product \(\vartheta(P)\) ist aber ein Charakter ersten Grades von \(\mathfrak{H}\) (\emph{Pr.} \Go{de-F92-s12}{§ 12}, \Go{de-q-F92-12-9}{(9.)}). Die Gruppe \(\mathfrak{H}\) besitzt also einen Charakter ersten Grades, der für \(R = P\) gleich einer primitiven \(p^{\text{ten}}\) Einheitswurzel ist.

Für ein Element \(S\) der Ordnung \(s\) ist \(\vartheta(S)\) eine \(s^{\text{te}}\) Wurzel der Einheit. Ist \(g = \frac{h}{p}\), so ist \(\vartheta(R)^g = \chi(R)\) auch ein Charakter ersten Grades von \(\mathfrak{H}\), dessen Werth für \(R = P\) eine primitive \(p^{\text{te}}\) Wurzel der Einheit ist, für jedes Element \(R\) aber, dessen Ordnung in \(g\) aufgeht, gleich \(1\) ist. Nun habe ich (\emph{\Go{de-F94}{Über Relationen zwischen den Charakteren einer Gruppe und denen ihrer Untergruppen}}, Sitzungsberichte 1898; \Go{de-F94-s4}{§ 4}, II; im folgenden mit \emph{Rel.} citirt) gezeigt:

\emph{Ist \(\chi(R)\) ein Charakter \(f^{\text{ten}}\) Grades der Gruppe \(\mathfrak{H}\), so bilden alle Elemente \(R\) von \(\mathfrak{H}\), für die \(\chi(R) = f\) ist, eine invariante Untergruppe \(\mathfrak{G}\) von \(\mathfrak{H}\), und der Charakter \(\chi\) gehört zu der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\).}

Daher hat \(\mathfrak{H}\) eine invariante Untergruppe \(\mathfrak{G}\), gebildet von allen Elementen von \(\mathfrak{H}\), für die \(\chi(R) = 1\) ist. Diese enthält das Element \(P\) nicht, ist also \(< \mathfrak{H}\). Sie enthält aber alle Elemente von \(\mathfrak{H}\), deren Ordnung in \(g\) aufgeht. Ist, in Primfactoren zerlegt, \(g = a^\alpha b^\beta c^\gamma \cdots\), so enthält \(\mathfrak{H}\) Untergruppen der Ordnung \(a^\alpha\), \(b^\beta\), \(c^\gamma\), \(\cdots\). Da diese alle in \(\mathfrak{G}\) enthalten sind, so ist die Ordnung von \(\mathfrak{G}\) durch \(a^\alpha\), \(b^\beta\), \(c^\gamma\), \(\cdots\), also durch \(g\) theilbar, und folglich, weil sie \(< h\) ist, gleich \(g\). Für die in der Arbeit \emph{A. I} entwickelten Sätze, die hier nicht vorausgesetzt sind, ist damit zugleich ein neuer Beweis gewonnen.

In dem Satze I. wird verlangt, dass \(p-1\) zu \(h\) theilerfremd ist. Wie der Beweis zeigt, genügt es aber schon, wenn \(p-1\) zu \(q\) theilerfremd ist. Z. B. ist nach \textsc{Sylow} die Ordnung einer transitiven Gruppe \(\mathfrak{H}\) von Permutationen von \(p\) Symbolen eine Zahl der Form
\[h = pq\ (np+1),\]
wo \(q\) ein Divisor von \(p-1\) ist, und \(np+1\) die Anzahl der in \(\mathfrak{H}\) enthaltenen Gruppen \(\mathfrak{P}\) der Ordnung \(p\) ist. Die mit einer solchen Gruppe \(\mathfrak{P}\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine metacyklische Gruppe \(\mathfrak{Q}\) der Ordnung \(pq\). Nun hat \textsc{Mathieu} bemerkt: »\emph{Ist \(q = 1\), so ist \(n = 0\).}« Denn dann hat \(\mathfrak{H}\) nach dem Satze I. eine und nur eine Untergruppe \(\mathfrak{G}\) der Ordnung \(np+1\). Nun bilden aber die Permutationen der transitiven Gruppe \(\mathfrak{H}\), die \(x_\alpha\) ungeändert lassen, eine solche Gruppe \(\mathfrak{G}\). Daher lässt jede Permutation von \(\mathfrak{G}\) das Symbol \(x_\alpha\), d. h. \(x_0,\penalty300  x_1,\penalty300  \cdots x_{p-1}\) ungeändert, und mithin ist \(\mathfrak{G}\) die Hauptgruppe und ihre Ordnung \(np+1 = 1\).

\Head{\SecMark{F51-s2}{§ 2}§ 2.}
In ähnlicher Weise lassen sich die allgemeineren Betrachtungen vervollständigen und vereinfachen, die ich in meiner Arbeit \emph{Über auflösbare} \NFolio{F51}{853}\emph{Gruppen} II, Sitzungsberichte 1895 (im folgenden \emph{A. II} citirt), angestellt habe. Sei \(\mathfrak{F}\) eine Untergruppe von \(\mathfrak{H}\), von deren Elementen nicht zwei in Bezug auf \(\mathfrak{H}\) conjugirt sind. Sind \(A\) und \(B\) zwei Elemente von \(\mathfrak{F}\), so ist daher das mit \(A\) conjugirte Element \(B^{-1}AB\) von \(\mathfrak{F}\) gleich \(A\), oder es sind je zwei Elemente von \(\mathfrak{F}\) vertauschbar, \(AB = BA\).

Sei \(m\) der Rang der commutativen Gruppe \(\mathfrak{F}\), sei \(L_1, L_2 \cdots L_m\) eine Basis von \(\mathfrak{F}\), und sei \(l_\mu\) die Ordnung von \(L_\mu\). Dann kann jedes Element \(P\) von \(\mathfrak{F}\), und zwar nur in einer Art auf die Form \(P = L_1^{\lambda_1} L_2^{\lambda_2} \cdots L_m^{\lambda_m}\) gebracht werden. Ist ferner \(\varrho_\mu\) eine primitive \(l_\mu^{\text{te}}\) Wurzel der Einheit, und sind \(\alpha_1, \alpha_2 \cdots \alpha_m\) irgend \(m\) Zahlen, so ist
\[\psi(P) = \varrho_1^{\alpha_1\lambda_1} \varrho_2^{\alpha_2\lambda_2} \cdots \varrho_m^{\alpha_m\lambda_m}\]
ein Charakter von \(\mathfrak{F}\). Ist \(A = L_1^{\alpha_1} L_2^{\alpha_2} \cdots L_m^{\alpha_m}\), so bezeichne ich diesen Charakter mit \(\psi_A(P)\). Ist \(f\) die Ordnung von \(\mathfrak{F}\), so sind dadurch die \(f\) Charaktere von \(\mathfrak{F}\) den Elementen \(A\) zugeordnet, doch ist diese Zuordnung von der Wahl der Basis und der Wahl der Wurzeln \(\varrho_1, \cdots \varrho_m\) abhängig (vergl. H. \textsc{Weber}, \emph{Theorie der \textsc{Abel}'schen Zahlkörper}, Act. Math. Bd. 9, Seite 112). Das Product zweier Charaktere (ersten Grades) ist wieder ein solcher, und zwar ist \(\psi_A(P)\psi_B(P) = \psi_{AB}(P)\). Der zu \(\psi_A(P)\) inverse Charakter ist \(\psi_A(P)^{-1} = \psi_A(P^{-1}) = \psi_{A^{-1}}(P)\).

Zwischen den Charakteren \(\chi^{(\varkappa)}(R)\) der Gruppe \(\mathfrak{H}\) und den Charakteren \(\psi_A(P)\) von \(\mathfrak{F}\) bestehen (\emph{Rel.} \Go{de-F94-s1}{§ 1}) Relationen der Form\FA{q-F51-2-6}
\[\chi^{(\varkappa)}(P) = \sum\limits_{A} r_A^{(\varkappa)} \psi_A(P), \tag{6.}\]
deren Coefficienten \(r_A^{(\varkappa)}\) positive ganze Zahlen sind. Die Summe erstreckt sich über alle Elemente \(A\) von \(\mathfrak{F}\). Nach der Voraussetzung gilt die Gleichung \Go{de-q-F51-0-2}{(2.)}, \Go{de-F51}{§ 1} für je zwei verschiedene Elemente von \(\mathfrak{F}\). Daher ist
\[\sum\limits_{\varkappa} \sum\limits_{A,B} r_A^{(\varkappa)} \psi_A(P^{-1}) r_B^{(\varkappa)} \psi_B(Q) = 0,\]
aber wenn \(P = Q\) ist, gleich \(\frac{h}{h_P}\). Setzt man
\[\sum\limits_{\varkappa} r_A^{(\varkappa)} r_B^{(\varkappa)} = s_{A,B} = s_{B,A},\]
so ist
\[\sum\limits_{A,B} s_{A,B} \psi_A(P^{-1}) \psi_B(Q) = 0\]
oder \(\frac{h}{h_P}\). Daher ist
\[\sum\limits_{Q} \psi_B(Q) \left( \sum\limits_{A,C} s_{A,C} \psi_A(P) \psi_C(Q^{-1}) \right) = \frac{h}{h_P} \psi_B(P).\]

Nun ist \(\sum\limits_{Q} \psi_B(Q) \psi_C(Q^{-1}) = 0\), aber wenn \(B = C\) ist, gleich \(f\). Daher ist
\[\sum\limits_{A} s_{A,B} \psi_A(P) = \frac{h}{f h_P} \psi_B(P),\] \NFolio{F51}{854}und in derselben Weise ergiebt sich aus dieser Gleichung
\[s_{A,B} = \frac{h}{f^2} \sum\limits_{P} \frac{1}{h_P} \psi_A(P^{-1}) \psi_B(P).\]

Nun ist \(\psi_A(P^{-1}) = \psi_{A^{-1}}(P)\) und \(\psi_{A^{-1}}(P)\psi_B(P) = \psi_{A^{-1}B}(P)\). Setzt man also
\[s_{A,E} = s_A = \frac{h}{f^2} \sum\limits_{P} \frac{1}{h_P} \psi_A(P),\]
so ist
\[s_{A,B} = s_{B,A} = s_{A^{-1}B} = s_{AB^{-1}}.\]

Ferner ist \(\sum\limits_{A} \psi_A(P) = 0\), aber wenn \(P = E\) ist, gleich \(f\). Daher ist
\[\sum\limits_{A} s_A = \frac{h}{f} = g.\]

Die Formel \Go{de-q-F51-2-6}{(6.)} gilt für jedes Element \(P\) von \(\mathfrak{G}\)\Sic{f495}, also auch für \(P^\alpha\) und für \(E\). Daher enthält sie die Darstellung von \(\chi^{(\varkappa)}(P)\) als Summe von \(f^{(\varkappa)}\) Einheitswurzeln. Das Product derselben
\[\vartheta^{(\varkappa)}(P) = \prod\limits_{A} \psi_A(P)^{r_A^{(\varkappa)}}\]
ist ein Charakter ersten Grades von \(\mathfrak{H}\), genauer, es giebt einen Charakter \(\vartheta^{(\varkappa)}(R)\), der für die Elemente \(P\) der Gruppe \(\mathfrak{F}\) die angegebenen Werthe hat. Daher ist auch
\[\vartheta_B(P) = \prod\limits_{\varkappa} \vartheta^{(\varkappa)}(P)^{r_B^{(\varkappa)}} = \prod\limits_{A} \psi_A(P)^{s_{AB^{-1}}}\]
ein Charakter ersten Grades von \(\mathfrak{H}\), oder wenn man \(A\) durch \(AB\) ersetzt,
\[\vartheta_B(P) = \prod\limits_{A} \psi_{AB}(P)^{s_A} = \psi_B(P)^g \prod\limits_{A} \psi_A(P)^{s_A}\]
und endlich auch
\[\frac{\vartheta_B(P)}{\vartheta_C(P)} = \psi_{BC^{-1}}(P)^g,\]
oder wenn man \(BC^{-1} = A\) setzt, \(\psi_A(P)^g\).

Nimmt man jetzt an, dass \(f\) und \(g\) theilerfremd sind, so folgt daraus, dass \(\psi_A(P)\) selbst ein Charakter von \(\mathfrak{H}\) ist, d. h. es giebt einen oder mehrere Charaktere ersten Grades \(\chi(R)\) von \(\mathfrak{H}\), die für die Elemente \(P\) der Gruppe \(\mathfrak{F}\) die Werthe \(\psi_A(P)\) haben. Sei \(\mathfrak{G}\) der Complex der Elemente von \(\mathfrak{H}\), deren Ordnung in \(g\) aufgeht. Ist dann \(gg' \equiv 1 \pmod{f}\), so ist \(\chi(R)^{gg'}\) ein Charakter ersten Grades von \(\mathfrak{H}\), der dieselbe Eigenschaft besitzt, und der für die Elemente des Complexes \(\mathfrak{G}\) gleich \(1\) ist. Einen solchen Charakter bezeichne ich mit \NFolio{F51}{855}\(\chi_A(R)\). Alle Elemente von \(\mathfrak{H}\), für die jeder der \(f\) verschiedenen Charaktere \(\chi_A(R) = 1\) ist, bilden eine invariante Untergruppe von \(\mathfrak{H}\), und diese ist gleich \(\mathfrak{G}\). Sei nämlich \(R\) ein Element von \(\mathfrak{H}\), das dem Complexe \(\mathfrak{G}\) nicht angehört. Dann ist die Ordnung von \(R\) durch einen Primfactor \(p\) von \(f\) theilbar. Sei \(p^\lambda\) die höchste in \(f\) aufgehende Potenz von \(p\), sei \(\mathfrak{P}\) eine Untergruppe der Ordnung \(p^\lambda\) von \(\mathfrak{F}\). Dann ist \(R^{h:p^\lambda} = Q\) ein von \(E\) verschiedenes Element von \(\mathfrak{H}\), dessen Ordnung eine Potenz von \(p\) ist. Nun sind aber je zwei in \(\mathfrak{H}\) enthaltene Gruppen der Ordnung \(p^\lambda\) conjugirt, und \(Q\) ist in einer dieser Gruppen enthalten. Daher ist ein mit \(Q\) conjugirtes Element \(P\) in \(\mathfrak{P}\) enthalten. Nun kann man den Charakter \(\psi_A\) so wählen, dass der Werth \(\psi_A(P)\) von 1 verschieden ist. Dieser Werth ist aber gleich \(\chi_A(P) = \chi_A(Q)\). Folglich ist auch \(\chi_A(R)\) von 1 verschieden.

Die Gruppe \(\mathfrak{G}\) ist durch \(\mathfrak{P}\) theilbar, also ihre Ordnung durch \(p^\lambda\), und mithin, weil für \(p\) jede in \(g\) aufgehende Primzahl gesetzt werden kann, durch \(g\). Sie enthält aber keine in \(f\) aufgehende Primzahl \(l\), weil es sonst in \(\mathfrak{G}\) ein Element der Ordnung \(l\) gäbe. Die Ordnung von \(\mathfrak{G}\) ist daher gleich \(g\). Damit ist der Satz bewiesen:

II. \emph{Sind \(f\) und \(g\) theilerfremde Zahlen, und enthält eine Gruppe \(\mathfrak{H}\) der Ordnung \(fg\) eine Gruppe \(\mathfrak{F}\) der Ordnung \(f\), von deren Elementen nicht zwei in Bezug auf \(\mathfrak{H}\) conjugirt sind, so enthält \(\mathfrak{H}\) eine und nur eine charakteristische Untergruppe der Ordnung \(g\). Diese wird gebildet von allen Elementen von \(\mathfrak{H}\), deren Ordnung in \(\mathfrak{G}\)\Sic{f496} aufgeht.}

Es ist dann \(\mathfrak{H} = \mathfrak{F}\mathfrak{G} = \mathfrak{G}\mathfrak{F}\), die Gruppe \(\mathfrak{F}\) ist der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\) isomorph, und die Charaktere von \(\mathfrak{F}\) oder \(\frac{\mathfrak{H}}{\mathfrak{G}}\) sind zugleich Charaktere von \(\mathfrak{H}\). Sie haben für jedes Element des Complexes \(\mathfrak{G}P\) denselben Werth \(\chi(P) = \psi(P)\).

Allgemeiner gilt der Satz (vergl. die Arbeit \emph{\Go{de-F17}{Über Gruppen von vertauschbaren Elementen}}, Journal für Math., Band 86, § 3, V):

III. \emph{Enthält eine Gruppe \(\mathfrak{H}\) der Ordnung \(fg\) eine Gruppe \(\mathfrak{F}\) der Ordnung \(f\), von deren Elementen nicht zwei in Bezug auf \(\mathfrak{H}\) conjugirt sind, bilden die \(g\)\textsuperscript{ten} Potenzen der Elemente von \(\mathfrak{F}\) eine Gruppe \(\mathfrak{A}\) der Ordnung \(a\), und ist \(\mathfrak{B}\) die Gruppe der Elemente von \(\mathfrak{F}\), deren \(g\)\textsuperscript{te} Potenz gleich \(E\) ist, so enthält \(\mathfrak{H}\) eine invariante Untergruppe, zu der alle Elemente von \(\mathfrak{H}\) gehören, deren Ordnung zu \(a\) theilerfremd ist, und die mit \(\mathfrak{F}\) den grössten gemeinsamen Theiler \(\mathfrak{B}\) hat.}

In dem Satze, den ich \emph{A. II}, \Go{de-F47-s3}{§ 3} bewiesen habe, kommt eine Gruppe \(\mathfrak{H}_1\) der Ordnung \(a_1 b\) vor, die eine Gruppe \(\mathfrak{A}_1\) der Ordnung \(a_1\) enthält. Die Zahlen \(a_1\) und \(b\) sind theilerfremd, und jedes Element von \(\mathfrak{A}_1\) ist mit jedem von \(\mathfrak{H}_1\) vertauschbar, bildet also für sich eine Classe conjugirter Elemente von \(\mathfrak{H}_1\). Daher enthält \(\mathfrak{H}_1\) eine Gruppe der Ordnung \(b\), \NFolio{F51}{856}und daraus folgt, dass die dort mit \(a_1\) bezeichnete Zahl gleich 1 ist. Demnach kann man jenem Satze die präcisere Form geben:

IV. \emph{Enthält eine Gruppe \(\mathfrak{H}\) der Ordnung \(fg\) eine invariante Untergruppe \(\mathfrak{F}\) der Ordnung \(f\), und sind \(g\) und \(f\vartheta(\mathfrak{F})\) theilerfremd, so ist \(\mathfrak{H}\) das Product aus \(\mathfrak{F}\) in eine Gruppe \(\mathfrak{G}\) der Ordnung \(g\), deren Elemente mit denen von \(\mathfrak{F}\) vertauschbar sind.}

\Head{\SecMark{F51-s3}{§ 3}§ 3.}
Wir haben vorausgesetzt: »Zwei Elemente von \(\mathfrak{F}\), die in Bezug auf \(\mathfrak{H}\) conjugirt sind, sind gleich.« Daraus folgt: »Jedes Element von \(\mathfrak{H}\), das mit \(\mathfrak{F}\) vertauschbar ist, ist mit jedem Elemente von \(\mathfrak{F}\) vertauschbar.« Denn ist \(R^{-1}\mathfrak{F}R = \mathfrak{F}\), so ist für jedes Element \(P\) von \(\mathfrak{F}\) auch \(R^{-1}PR = Q\) ein Element von \(\mathfrak{F}\). Da \(P\) und \(Q\) conjugirt sind, so ist \(P = Q\).

Die zweite Eigenschaft von \(\mathfrak{F}\) sagt also weniger aus als die erste. Ist aber die Ordnung \(f = p^\lambda\) von \(\mathfrak{F}\) die höchste Potenz einer in \(h\) enthaltenen Primzahl \(p\), so folgt aus der zweiten Eigenschaft auch die erste. Bezeichnen wir jetzt \(\mathfrak{F}\) mit \(\mathfrak{P}\). Die mit \(\mathfrak{P}\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{Q}\). Dann verlangt die Voraussetzung, dass jedes Element von \(\mathfrak{Q}\) mit jedem Elemente von \(\mathfrak{P}\) vertauschbar ist. Sei \(P\) ein Element von \(\mathfrak{P}\). Die mit \(P\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{R}\). Dann ist \(\mathfrak{P} < \mathfrak{Q} < \mathfrak{R} < \mathfrak{H}\), wo das Zeichen \(<\) das Enthaltensein ausdrückt. Es soll nun bewiesen werden: Sind \(P\) und \(P'\) zwei Elemente von \(\mathfrak{P}\), die in Bezug auf \(\mathfrak{H}\) conjugirt sind, so ist \(P = P'\). Sei nämlich \(H^{-1}P'H = P\). Da \(P'\) der Gruppe \(\mathfrak{P}\) angehört, so ist \(P\) ein Element der Gruppe \(H^{-1}\mathfrak{P}H = \mathfrak{P}'\). Auch in \(\mathfrak{P}'\) sind, wie in \(\mathfrak{P}\), je zwei Elemente mit einander vertauschbar. Mithin ist \(P\) mit jedem Elemente von \(\mathfrak{P}\) und jedem von \(\mathfrak{P}'\) vertauschbar, oder \(\mathfrak{R}\) ist durch \(\mathfrak{P}\) und \(\mathfrak{P}'\) theilbar. Nun ist aber \(p^\lambda\) die höchste Potenz von \(p\), die in der Ordnung von \(\mathfrak{R}\) aufgeht. Nach dem \textsc{Sylow}schen Satze giebt es daher in \(\mathfrak{R}\) ein solches Element \(R\), dass \(R^{-1}\mathfrak{P}'R = \mathfrak{P}\) ist. Mithin ist \(\mathfrak{P}HR = HR\mathfrak{P}\), also ist \(HR = Q\) ein Element der Gruppe \(\mathfrak{Q} < \mathfrak{R}\). Daher ist auch \(H = QR^{-1}\) in \(\mathfrak{R}\) enthalten, also mit \(P\) vertauschbar und folglich ist \(P' = HPH^{-1} = P\) (vergl. \emph{A. II}, \Go{de-F47-s5}{§ 5}).

Seien \(p^{\lambda_1}, p^{\lambda_2} \cdots p^{\lambda_m}\) die (oben mit \(l_1, l_2 \cdots l_m\) bezeichneten) Invarianten der commutativen Gruppe \(\mathfrak{P}\), sei \(\varkappa_\lambda\) die Anzahl der Zahlen \(\lambda_1, \lambda_2 \cdots \lambda_m\), die \(\geq \lambda\) sind\Fn{Dann sind \(\lambda = \lambda_1 + \lambda_2 + \cdots\) und \(\lambda = \varkappa_1 + \varkappa_2 + \cdots\) zwei Zerlegungen der Zahl \(\lambda\), die man als \emph{associirte} bezeichnen kann (\emph{\Go{de-F97}{Über die Charaktere der symmetrischen Gruppe}}, Sitzungsberichte 1900, \Go{de-F97-s6}{§ 6}).}, und sei \(\varkappa\) die grösste der Differenzen \(\varkappa_1 - \varkappa_2\), \(\varkappa_2 - \varkappa_3 \cdots\). Dann habe ich \emph{A. II}, \Go{de-F47-s1}{§ 1}
\[\vartheta(\mathfrak{P}) = (p-1)(p^2-1) \cdots (p^\varkappa-1)\] \NFolio{F51}{857}gesetzt. Ist nun \(p^\lambda q\) die Ordnung der Gruppe \(\mathfrak{Q}\), und ist \(q\) zu \(\vartheta(\mathfrak{P})\) theilerfremd, so ist jedes Element \(R\) von \(\mathfrak{Q}\) mit jedem Elemente von \(\mathfrak{P}\) vertauschbar. Denn ist \(p'q'\) die Ordnung von \(R\), wo \(p'\) eine Potenz von \(p\) und \(q'\) ein Theiler von \(q\) ist, so ist \(R = PQ\), wo \(P\) und \(Q\) die Ordnungen \(p'\) und \(q'\) haben und gleich Potenzen von \(R\) sind. Das Element \(P\) gehört der Gruppe \(\mathfrak{P}\) an, ist also mit jedem Elemente von \(\mathfrak{P}\) vertauschbar. Dieselbe Eigenschaft hat \(Q\), weil \(q'\) zu \(p\vartheta(\mathfrak{P})\) theilerfremd ist (\emph{A. II}, \Go{de-F47-s2}{§ 2}). Daher ist auch \(R\) mit jedem Elemente von \(\mathfrak{P}\) vertauschbar. Demnach gilt der Satz:

V. \emph{Ist \(p^\lambda\) die höchste Potenz der Primzahl \(p\), die in der Ordnung \(h = p^\lambda g\) der Gruppe \(\mathfrak{H}\) aufgeht, ist \(\mathfrak{P}\) eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(p^\lambda\), sind je zwei Elemente von \(\mathfrak{P}\) mit einander vertauschbar, und ist \(g\) zu \(\vartheta(\mathfrak{P})\) theilerfremd, so enthält \(\mathfrak{H}\) eine und nur eine (demnach charakteristische) Untergruppe der Ordnung \(g\). Diese wird gebildet von allen Elementen der Gruppe \(\mathfrak{H}\), deren Ordnung nicht durch \(p\) theilbar ist.}

Sind z. B. \(g\) und \(p(p^2-1)\) theilerfremd, so enthält eine Gruppe der Ordnung \(p^2 g\) eine und nur eine Untergruppe der Ordnung \(g\).

\selectlanguage{german}\frenchspacing
\UnitStart{F52}{1}{1901c. Auflösbare Gruppen. IV}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1901, pp.~1216–1230}
\NFolio{F52}{1216}\ChapTitle{Über auflösbare Gruppen. IV.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Bei der Abfassung meiner Arbeit \emph{\Go{de-F51}{Über auflösbare Gruppen III}.}, Sitzungsberichte 1901 (im Folgenden \emph{A. III} citirt), lag mir die Abhandlung des Hrn. \textsc{Burnside} \emph{On some properties of groups of odd order} (Proceedings of the London Math. Soc., vol. XXXIII, p. 163) vor, aber noch nicht ihre Fortsetzung, ebenda p. 257. In dieser hat er die in \Go{de-F52-s1}{§ 1} und § \Go{de-F52-s3}{3} meiner Arbeit entwickelten Sätze auf einem anderen Wege erhalten, auf dem man auch zu dem allgemeineren Ergebnis des \Go{de-F52-s2}{§ 2} gelangen kann. Nach der von mir benutzten Beweismethode werde ich im Folgenden einen noch umfassenderen Satz herleiten und daran in \Go{de-F52-s4}{§ 4} den vollständigen Beweis eines von den HH. \textsc{Maillet} und \textsc{Burnside} nur bedingungsweise erhaltenen Resultates knüpfen. Dabei bediene ich mich derselben Bezeichnungen wie in meiner Arbeit \emph{\Go{de-F94}{Über Relationen zwischen den Charakteren einer Gruppe und denen ihrer Untergruppen}}, Sitzungsberichte 1898, die ich im Folgenden mit \emph{Rel.} citiren werde.

\Head{\SecMark{F52-s1}{§ 1}§ 1.}
Ist die Gruppe \(\mathfrak{G}\) der Ordnung \(g\) in der Gruppe \(\mathfrak{H}\) der Ordnung \(h = gn\) enthalten, so ist\FA{q-F52-1-1}
\[\Phi_\lambda = \prod\limits_{\varkappa} \Psi_\varkappa^{r_{\varkappa\lambda}}. \qquad (\varkappa = 0, 1, \cdots k-1;\ \lambda = 0, 1, \cdots l-1) \tag{1.}\]
Hier ist \(\Phi_\lambda\) einer der \(l\) Primfactoren der Gruppendeterminante von \(\mathfrak{H}\), in dem alle Variabeln \(x_R = 0\) gesetzt sind, deren Indices \(R\) nicht Elemente von \(\mathfrak{G}\) sind, und \(\Psi_\varkappa\) durchläuft die \(k\) Primfactoren der Gruppendeterminante von \(\mathfrak{G}\). Daraus ergeben sich zwischen den Charakteren beider Gruppen die Relationen\FA{q-F52-1-2}
\[\sum\limits_{\varkappa} r_{\varkappa\lambda} \psi^{(\varkappa)}(P) = \chi^{(\lambda)}(P), \tag{2.}\]
wo \(P\) ein beliebiges Element von \(\mathfrak{G}\) ist. Durch Auflösung dieser Gleichungen findet man\FA{q-F52-1-3}
\[\sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = \frac{h}{g h_R} \sum\limits_{P} \psi^{(\varkappa)}(P). \tag{3.}\] \NFolio{F52}{1217}Hier ist \(R\) ein beliebiges Element von \(\mathfrak{H}\), und \(P\) durchläuft die \(g_R\) Elemente von \(\mathfrak{G}\), die mit \(R\) in Bezug auf \(\mathfrak{H}\) conjugirt sind. Giebt es ein solches Element \(P\) nicht, so ist die Summe auf der linken Seite Null.

Ich mache jetzt folgende Voraussetzung: Je zwei Elemente von \(\mathfrak{G}\), die in \(\mathfrak{H}\) conjugirt sind, seien auch schon in \(\mathfrak{G}\) conjugirt. Dann sind die \(g_R\) Glieder der letzten Summe alle einander gleich, und demnach nimmt die Gleichung \Go{de-q-F52-1-3}{(3.)} die einfachere Form\FA{q-F52-1-4}
\[\sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = \frac{h g_R}{g h_R} \psi^{(\varkappa)}(P) \tag{4.}\]
an, wo \(P\) ein mit \(R\) conjugirtes Element von \(\mathfrak{G}\) ist. Setzt man also
\[\sum\limits_{\lambda} r_{\alpha\lambda} r_{\beta\lambda} = s_{\alpha\beta} = s_{\beta\alpha}, \qquad (\alpha, \beta = 0, 1, \cdots k-1) \tag{5.}\]
so folgt aus \Go{de-q-F52-1-2}{(2.)} und \Go{de-q-F52-1-4}{(4.)}
\[\sum\limits_{\beta} s_{\alpha\beta} \psi^{(\beta)}(P) = \frac{h g_P}{g h_P} \psi^{(\alpha)}(P), \tag{6.}\]
und wenn \(\psi^{(\varkappa)}(E) = e_\varkappa\) ist,\FA{q-F52-1-7}
\[\sum\limits_{\beta} s_{\alpha\beta} e_\beta = n e_\alpha. \tag{7.}\]
Daraus ergiebt sich\FA{q-F52-1-8}
\[\sum\limits_{P} \frac{h g_P}{g h_P} \psi^{(\alpha)}(P) \psi^{(\beta)}(P^{-1}) = g s_{\alpha\beta}. \tag{8.}\]
Ist \(\psi^{(0)}(P)\) der Hauptcharakter, und setzt man
\[s_{\alpha 0} = s_{0\alpha} = s_\alpha,\]
so ist demnach für \(\beta = 0\)\FA{q-F52-1-9}
\[\sum\limits_{P} \frac{h g_P}{g h_P} \psi^{(\alpha)}(P) = g s_\alpha. \tag{9.}\]

Jetzt sei \(\psi^{(\beta)}(P)\) ein bestimmter Charakter ersten Grades von \(\mathfrak{G}\). Dann ist das Product\FA{q-F52-1-10}
\[\psi^{(\varkappa)}(P) \psi^{(\beta)}(P^{-1}) = \psi^{(\varkappa')}(P) \tag{10.}\]
ebenfalls ein (associirter) Charakter des Grades \(e_\varkappa = e_{\varkappa'}\) von \(\mathfrak{G}\), und wenn \(\varkappa\) alle Werthe von \(0\) bis \(k-1\) durchläuft, so nimmt \(\varkappa'\) dieselben Werthe, nur in anderer Reihenfolge, an. Aus den Gleichungen \Go{de-q-F52-1-8}{(8.)} und \Go{de-q-F52-1-9}{(9.)} folgt
\[s_{\alpha\beta} = s_{\alpha'}.\]

Der Charakter \(\chi^{(\lambda)}(R)\) von \(\mathfrak{H}\) ist, wenn \(r\) die Ordnung des Elementes \(R\) ist, eine Summe von \(f_\lambda = \chi^{(\lambda)}(E)\) \(r\)\textsuperscript{ten} Wurzeln der Einheit, die einzeln dadurch bestimmt sind, dass \(\chi^{(\lambda)}(R^m)\) die Summe ihrer \(m\)\textsuperscript{ten} Potenzen ist. Ihr Product \(\vartheta^{(\lambda)}(R)\) ist ein linearer Charakter von \(\mathfrak{H}\). Ebenso ist der Charakter \(\psi^{(\varkappa)}(P)\) von \(\mathfrak{G}\) eine Summe von \(e_\varkappa\) Einheitswurzeln, deren Product \(\eta^{(\varkappa)}(P)\) ein linearer Charakter von \(\mathfrak{G}\) ist. Die \NFolio{F52}{1218}Formel \Go{de-q-F52-1-2}{(2.)} gilt auch für alle Potenzen von \(P\), und daher sind die \(f_\lambda\) Einheitswurzeln, deren Summe \(\chi^{(\lambda)}(P)\) ist, einzeln gleich den
\[\sum\limits_{\varkappa} r_{\varkappa\lambda} e_\varkappa = f_\lambda\]
Einheitswurzeln, deren Summe auf der linken Seite steht. Dasselbe Resultat ergiebt sich direct aus der Formel \Go{de-q-F52-1-1}{(1.)}, falls man darin alle Variabeln ausser \(x_P\) und \(x_E\) Null setzt. Demnach ist das Product jener \(f_\lambda\) Einheitswurzeln
\[\prod\limits_{\varkappa} \eta^{(\varkappa)}(P)^{r_{\varkappa\lambda}} = \vartheta^{(\lambda)}(P),\]
und folglich ist
\[\prod\limits_{\lambda} \vartheta^{(\lambda)}(P)^{r_{\beta\lambda}} = \prod\limits_{\alpha} \eta^{(\alpha)}(P)^{s_{\alpha\beta}}.\]
Da auch die Formel \Go{de-q-F52-1-10}{(10.)} für jede Potenz von \(P\) gilt, so werden die \(e_\varkappa\) Einheitswurzeln, deren Summe \(\psi^{(\varkappa')}(P)\) ist, aus denen, deren Summe \(\psi^{(\varkappa)}(P)\) ist, gefunden, indem man jede mit der Einheitswurzel \(\psi^{(\beta)}(P^{-1})\) multiplicirt. Daher ist
\[\eta^{(\varkappa')}(P) = \eta^{(\varkappa)}(P) \psi^{(\beta)}(P^{-1})^{e_\varkappa}\]
und folglich
\[\prod\limits_{\alpha} \eta^{(\alpha)}(P)^{s_{\alpha\beta}} = \prod\limits_{\alpha} \eta^{(\alpha)}(P)^{s_{\alpha'}} = \prod\limits_{\alpha} \eta^{(\alpha')}(P)^{s_{\alpha'}} \psi^{(\beta)}(P)^{e_{\alpha'} s_{\alpha'}}.\]
Da \(\alpha'\) zugleich mit \(\alpha\) die Werthe von \(0\) bis \(k-1\) durchläuft, so ist nach \Go{de-q-F52-1-7}{(7.)}
\[\sum\limits_{\alpha'} e_{\alpha'} s_{\alpha'} = \sum\limits_{\alpha} e_\alpha s_\alpha = n\]
und mithin
\[\prod\limits_{\lambda} \vartheta^{(\lambda)}(P)^{r_{\beta\lambda}} = \psi^{(\beta)}(P)^n \prod\limits_{\alpha} \eta^{(\alpha)}(P)^{s_\alpha}.\]

Auf der linken Seite steht ein linearer Charakter von \(\mathfrak{H}\), genauer, es giebt einen solchen Charakter, der für die Elemente \(P\) der Gruppe \(\mathfrak{G}\) die auf der rechten Seite stehenden Werthe besitzt. Setzt man \(\beta = 0\), so erkennt man, dass auch
\[\prod\limits_{\alpha} \eta^{(\alpha)}(P)^{s_\alpha}\]
ein linearer Charakter von \(\mathfrak{H}\) ist\Fn{Ist \(\mathfrak{D}\) der grösste gemeinsame Divisor der mit \(\mathfrak{G}\) conjugirten Untergruppen von \(\mathfrak{H}\), so kann man \(\frac{\mathfrak{H}}{\mathfrak{D}}\) als transitive Gruppe von Permutationen von \(n\) Symbolen so darstellen, dass die Permutationen, die ein bestimmtes Symbol ungeändert lassen, die Gruppe \(\frac{\mathfrak{G}}{\mathfrak{D}}\) bilden. Je nachdem dem Elemente \(P\) eine positive oder negative Permutation entspricht, hat der obige Charakter den Werth \(+1\) oder \(-1\). Denn er ist die Determinante der linearen Substitution \(P\), also das Product der Determinanten \(\vartheta(P)\) der irreductibeln Substitutionen, worin sie zerfällt.}, mithin auch der Quotient beider Charaktere
\[\psi^{(\beta)}(P)^n.\]

Die \(n\)\textsuperscript{te} Potenz von jedem linearen Charakter von \(\mathfrak{G}\) ist also ein linearer Charakter von \(\mathfrak{H}\). Da ein solcher Charakter durch die Bedingung \NFolio{F52}{1219}\(\chi(R)\chi(S) = \chi(RS)\) bestimmt ist, so ist umgekehrt ein linearer Charakter von \(\mathfrak{H}\) auch ein linearer Charakter jeder Untergruppe \(\mathfrak{G}\).

Sei \(\mathfrak{R}\) die Commutatorgruppe von \(\mathfrak{G}\), \(r\) ihre Ordnung, \(g = mr\). Dann giebt es \(m\) verschiedene lineare Charaktere von \(\mathfrak{G}\), etwa
\[\psi^{(\beta)}(P). \qquad (\beta = 0, 1, \cdots m-1)\]

Sind nun \(m\) und \(n\) theilerfremd, so kann man \(a\) und \(b\) so bestimmen, dass \(ma + nb = 1\) ist. Da \(\psi^{(\beta)}(P)^m = 1\) ist, so ist
\[\psi^{(\beta)}(P) = \psi^{(\beta)}(P)^{ma+nb} = \psi^{(\beta)}(P)^{nb}.\]
Es giebt also einen linearen Charakter \(\chi(R)\) von \(\mathfrak{H}\), der für die Elemente von \(\mathfrak{G}\) die Werthe \(\chi(P) = \psi^{(\beta)}(P)\) hat. Dieselbe Eigenschaft hat der Charakter \(\chi(R)^{nb}\), den ich mit \(\chi^{(\beta)}(R)\) bezeichnen werde. Für alle Elemente von \(\mathfrak{H}\), die der Gleichung \(R^n = E\) genügen, ist \(\chi^{(\beta)}(R) = 1\). Der Complex dieser Elemente sei \(\mathfrak{N}\).

Die Elemente von \(\mathfrak{H}\), für welche die \(m\) linearen Charaktere \(\chi^{(\beta)}(R)\) von \(\mathfrak{H}\) den Werth \(1\) haben, bilden eine invariante Untergruppe \(\mathfrak{S}'\) von \(\mathfrak{H}\), die durch \(\mathfrak{N}\) und die Commutatorgruppe \(\mathfrak{R}'\) von \(\mathfrak{H}\), also auch durch \(\mathfrak{R}\) theilbar ist. Die von \(\mathfrak{R}'\) und \(\mathfrak{N}\) erzeugte Gruppe \(\mathfrak{S}\) ist in \(\mathfrak{S}'\) enthalten, und ihre Ordnung \(s\) ist durch \(r\) und \(n\) theilbar, wie man leicht durch Zerlegung von \(n\) in Primzahlpotenzen erkennt.

Die \(m\) Charaktere \(\psi^{(\beta)}(P)\) haben für jedes Element von \(\mathfrak{R}\), aber für kein anderes Element von \(\mathfrak{G}\), sämmtlich den Werth \(1\). Mithin ist \(\mathfrak{R}\) der grösste gemeinsame Divisor von \(\mathfrak{G}\) und \(\mathfrak{S}'\), also auch von \(\mathfrak{G}\) und \(\mathfrak{S}\). Das kleinste gemeinschaftliche Vielfache von \(\mathfrak{G}\) und \(\mathfrak{S}\) ist eine in \(\mathfrak{H}\) enthaltene Gruppe \(\mathfrak{H}' = \mathfrak{G}\mathfrak{S} = \mathfrak{S}\mathfrak{G}\) der Ordnung \(h'\). Nach einem bekannten Satze sind folglich die Gruppen
\[\frac{\mathfrak{H}'}{\mathfrak{S}} = \frac{\mathfrak{G}}{\mathfrak{R}} \tag{11.}\]
isomorph, und es ist \(\frac{h'}{s} = \frac{g}{r}\), also \(h' = ms\) und \(\frac{h}{s} = m\frac{h}{h'}\). Da \(h'\) durch die Zahlen \(g\) und \(n\) theilbar ist, so ist, wenn diese theilerfremd sind, \(h' = h\), \(\mathfrak{H}' = \mathfrak{H}\), \(s = rn\).

I. \emph{Ist die Gruppe \(\mathfrak{G}\) der Ordnung \(g\) in der Gruppe \(\mathfrak{H}\) der Ordnung \(h = gn\) enthalten, und sind je zwei Elemente von \(\mathfrak{G}\), die in \(\mathfrak{H}\) conjugirt sind, auch schon in \(\mathfrak{G}\) conjugirt, so ist die \(n\)\textsuperscript{te} Potenz jedes linearen Charakters von \(\mathfrak{G}\) ein linearer Charakter von \(\mathfrak{H}\).}

\emph{Ist \(r\) die Ordnung und \(m\) der Index der Commutatorgruppe \(\mathfrak{R}\) von \(\mathfrak{G}\), und sind \(m\) und \(n\) theilerfremd, so erzeugen die Elemente von \(\mathfrak{H}\), deren Ordnungen in \(n\) aufgehen, zusammen mit der Commutatorgruppe von \(\mathfrak{H}\) eine charakteristische Untergruppe \(\mathfrak{S}\) von \(\mathfrak{H}\), deren Ordnung \(s\) durch \(r\) und \(n\), und deren Index durch \(m\) theilbar ist. Sind \(g\) und \(n\) theilerfremd, so ist \(s = rn = \frac{h}{m}\), und die commutative Gruppe \(\frac{\mathfrak{H}}{\mathfrak{S}}\) ist der Gruppe \(\frac{\mathfrak{G}}{\mathfrak{R}}\) isomorph.}

\NFolio{F52}{1220}\Head{\SecMark{F52-s2}{§ 2}§ 2.}
Die Bedingungen dieses Satzes sind erfüllt, wenn zwei verschiedene Elemente von \(\mathfrak{G}\) nie in \(\mathfrak{H}\) conjugirt sind. Dann ist \(r = 1\), \(m = g\), und \(\mathfrak{S} = \mathfrak{N}\) ist eine charakteristische Untergruppe der Ordnung \(n\) von \(\mathfrak{H}\). Dies ist das Hauptergebnis meiner Arbeit \emph{A. III} (\Go{de-F51-s2}{§ 2}, II). Mit dem daraus abgeleiteten Satze IV, \Go{de-F52-s2}{§ 2} ist der folgende nahe verwandt:

II. \emph{Sind \(f\) und \(g\) theilerfremd, und enthält eine Gruppe der Ordnung \(fg\) nicht mehr als \(f\) Elemente, deren Ordnungen in \(f\) aufgehen, und nicht mehr als \(g\) Elemente, deren Ordnungen in \(g\) aufgehen, so bilden jene \(f\) Elemente und diese \(g\) Elemente je eine Gruppe, und jedes Element der einen Gruppe ist mit jedem der anderen vertauschbar.}

In der Gruppe \(\mathfrak{H}\) der Ordnung \(fg\) sei \(\mathfrak{F}\) (bez. \(\mathfrak{G}\)) der Complex der Elemente, deren Ordnungen in \(f\) (bez. \(g\)) aufgehen. Da \(f\) und \(g\) theilerfremd sind, so lässt sich jedes Element von \(\mathfrak{H}\), und zwar nur in einer Art, als Product von einem Elemente des Complexes \(\mathfrak{F}\) und einem des Complexes \(\mathfrak{G}\) darstellen, die mit einander vertauschbar sind. Wäre also nicht jedes Element \(R\) von \(\mathfrak{F}\) mit jedem Elemente \(S\) von \(\mathfrak{G}\) vertauschbar, so enthielte \(\mathfrak{H}\) weniger als \(h = fg\) Elemente (vergl. meine Arbeit \emph{\Go{de-F46}{Verallgemeinerung des \textsc{Sylow}'schen Satzes}}, Sitzungsberichte 1895; \Go{de-F46-s2}{§ 2}, IV). Alle Elemente von \(\mathfrak{H}\), die mit jedem Elemente \(R\) von \(\mathfrak{F}\) vertauschbar sind, bilden eine Gruppe \(\mathfrak{G}'\). Da sie durch \(\mathfrak{G}\) theilbar ist, so ist ihre Ordnung \(f_0 g\) durch \(g\) theilbar (ebendas. \Go{de-F52-s2}{§ 2}, III). Die Elemente von \(\mathfrak{G}'\), deren Ordnungen in \(f\), also in \(f_0\) aufgehen, gehören dem Complexe \(\mathfrak{F}\) an und sind daher mit jedem Elemente von \(\mathfrak{G}'\) vertauschbar. Je zwei derselben, \(A\) und \(B\), sind demnach auch mit einander vertauschbar. Aus \(A^f = E\) und \(B^f = E\) folgt daher \((AB)^f = E\). Mithin bilden diese Elemente eine Gruppe \(\mathfrak{F}_0\). Ihre Ordnung ist in \(f_0 g\) enthalten und ist durch \(f_0\) theilbar, aber durch keinen Primfactor \(q\) von \(g\). Denn sonst enthielte \(\mathfrak{F}_0\) ein Element, dessen Ordnung \(q\) nicht in \(f\) aufgeht. Daher ist die Ordnung der Gruppe \(\mathfrak{F}_0\) gleich \(f_0\), und da jedes ihrer Elemente ein invariantes Element von \(\mathfrak{G}'\) ist, so können zwei verschiedene Elemente von \(\mathfrak{F}_0\) nicht in \(\mathfrak{G}'\) conjugirt sein. Folglich bilden nach dem oben erwähnten Satze die Elemente von \(\mathfrak{G}'\), deren Ordnung in \(g\) aufgeht, d. h. die Elemente des Complexes \(\mathfrak{G}\), eine Gruppe. Ebenso erkennt man, dass \(\mathfrak{F}\) eine Gruppe ist. Hr. \textsc{Burnside} hat (\emph{Theory of groups of finite order}, p. 131, § 100) diesen Satz nur für den Fall bewiesen, dass \(f\) eine Potenz einer Primzahl und \(\mathfrak{H}\) eine auflösbare Gruppe ist.

\Head{\SecMark{F52-s3}{§ 3}§ 3.}
Um von dem Satze I eine Anwendung zu machen, benutze ich die Resultate, die Hr. \textsc{Burnside}, \emph{Theory of groups}, §. 257 erhalten hat, zum Beweise des folgenden Satzes:

\NFolio{F52}{1221}III. \emph{Ist \(p\) eine Primzahl, \(\mathfrak{H}\) eine Gruppe der Ordnung \(p^\alpha n\), \(\mathfrak{P}\) eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(p^\alpha\), \(\mathfrak{R}\) die Commutatorgruppe von \(\mathfrak{P}\), bilden die Elemente von \(\mathfrak{P}\), die mit einem von ihnen vertauschbar sind, entweder die ganze Gruppe \(\mathfrak{P}\), oder eine Gruppe \(\mathfrak{R}'\), \(\mathfrak{R}''\), \(\ldots\) der Ordnung \(p^{\alpha-1}\), ist \(n\) theilerfremd zu \(p\), \(\vartheta(\mathfrak{P})\), \(\vartheta(\mathfrak{R})\), \(\vartheta(\mathfrak{R}')\), \(\vartheta(\mathfrak{R}'')\), \(\ldots\), so enthält \(\mathfrak{H}\) eine und nur eine Untergruppe der Ordnung \(n\).}

A. a. O. wird aus diesen Annahmen abgeleitet: Je zwei Elemente von \(\mathfrak{P}\), die in \(\mathfrak{H}\) conjugirt sind, sind auch schon in \(\mathfrak{P}\) conjugirt. Die Commutatorgruppe \(\mathfrak{R}\) von \(\mathfrak{P}\) besteht aus lauter invarianten Elementen von \(\mathfrak{P}\) und ist daher selbst eine commutative Gruppe.

Ist also \(p^\varrho\) die Ordnung von \(\mathfrak{R}\), so enthält \(\mathfrak{H}\) nach Satz I eine invariante Untergruppe \(\mathfrak{S}\) der Ordnung \(p^\varrho n\). Sie ist durch die Commutatorgruppe von \(\mathfrak{H}\), also auch durch \(\mathfrak{R}\) theilbar und umfasst alle Elemente von \(\mathfrak{H}\), deren Ordnungen in \(n\) aufgehen.

Nun ist aber die in \(\mathfrak{S}\) enthaltene Gruppe \(\mathfrak{R}\) der Ordnung \(p^\varrho\) eine commutative Gruppe, und \(n\) ist zu \(\vartheta(\mathfrak{R})\) theilerfremd. Nach Satz V, \emph{A. III}, enthält daher \(\mathfrak{S}\), und folglich auch \(\mathfrak{H}\), nicht mehr als \(n\) Elemente, deren Ordnungen in \(n\) aufgehen, und diese bilden eine Gruppe \(\mathfrak{N}\). Z. B. ergiebt sich für \(\alpha = 3\):

IV. \emph{Eine Gruppe \(\mathfrak{H}\) der Ordnung \(p^3 n\) enthält stets eine invariante Untergruppe der Ordnung \(n\), falls \(n\) zu \(p\) und \(p^2-1\) theilerfremd ist. Nur wenn \(\mathfrak{H}\) eine lineare Gruppe der Ordnung \(p^3\) enthält, muss \(n\) ausserdem noch zu \(p^2+p+1\) theilerfremd sein.}

Der Vollständigkeit wegen füge ich einen etwas vereinfachten Beweis für den benutzten Hülfssatz hinzu.

Die mit \(\mathfrak{P}\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{Q}\) der Ordnung \(p^\alpha q\). Da \(q\) zu \(\vartheta(\mathfrak{P})\) theilerfremd ist, so ist jedes Element \(Q\) von \(\mathfrak{Q}\), dessen Ordnung in \(q\) aufgeht, mit jedem Elemente \(P\) von \(\mathfrak{P}\) vertauschbar (\emph{A. II}, \Go{de-F47-s2}{§ 2}), und jedes Element von \(\mathfrak{Q}\) kann als Product von zwei solchen Elementen \(PQ\) dargestellt werden. Sei \(\mathfrak{R}\) eine invariante Untergruppe von \(\mathfrak{P}\), z. B. irgend eine in \(\mathfrak{P}\) enthaltene Gruppe der Ordnung \(p^{\alpha-1}\). Dann ist \(P\) mit \(\mathfrak{R}\) vertauschbar, und \(Q\) mit jedem Elemente von \(\mathfrak{R}\), und daher ist auch \(PQ\) mit \(\mathfrak{R}\) vertauschbar. Bilden also die mit \(\mathfrak{R}\) vertauschbaren Elemente von \(\mathfrak{H}\) die Gruppe \(\mathfrak{R}'\) der Ordnung \(p^\alpha r\), so ist \(\mathfrak{R}'\) durch \(\mathfrak{Q}\) theilbar. Sind \(R\) und \(R_1\) zwei Elemente von \(\mathfrak{P}\), die in \(\mathfrak{P}'\)\Sic{f497} conjugirt sind, so ist \(R_1 = A^{-1}RA\), \(A = QP\), \(Q^{-1}RQ = R\) und mithin \(R_1 = P^{-1}RP\). Daher sind \(R\) und \(R_1\) auch in \(\mathfrak{P}\) conjugirt. Die mit \(R\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{S}\), deren Ordnung nach der gemachten Voraussetzung durch \(p^\alpha\) oder nur durch \(p^{\alpha-1}\) theilbar ist.

Ist \Sperr{erstens} die Ordnung von \(\mathfrak{S}\) gleich \(p^\alpha s\), so ist jede Gruppe \(\mathfrak{P}\) der Ordnung \(p^\alpha\), in der \(R\) vorkommt, in \(\mathfrak{S}\) enthalten. Denn angenommen, \NFolio{F52}{1222}die mit \(R\) vertauschbaren Elemente von \(\mathfrak{P}\) bilden nur eine Gruppe \(\mathfrak{R}\) der Ordnung \(p^{\alpha-1}\). Dann enthält \(\mathfrak{S}\) eine durch \(\mathfrak{R}\) theilbare Gruppe \(\mathfrak{P}_1\) der Ordnung \(p^\alpha\). Die mit \(\mathfrak{R}\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden die Gruppe \(\mathfrak{R}'\) der Ordnung \(p^\alpha r\). Da \(r\) zu \(\vartheta(\mathfrak{R})\) theilerfremd ist, so ist jedes Element von \(\mathfrak{R}'\), dessen Ordnung in \(r\) aufgeht, mit jedem Elemente von \(\mathfrak{R}\), also auch mit \(R\) vertauschbar. Diese Elemente von \(\mathfrak{R}'\) erzeugen eine in \(\mathfrak{R}'\) und \(\mathfrak{S}\) enthaltene Gruppe, deren Ordnung durch \(r\) theilbar ist. Ferner haben \(\mathfrak{R}'\) und \(\mathfrak{S}\) die Gruppe \(\mathfrak{P}_1\) der Ordnung \(p^\alpha\) gemeinsam. Folglich ist \(\mathfrak{S}\) durch \(\mathfrak{R}'\), also auch durch \(\mathfrak{P}\) theilbar, und \(R\) ist ein invariantes Element von \(\mathfrak{P}\).

Nun seien \(R\) und \(R_1\) zwei Elemente von \(\mathfrak{P}\), die in \(\mathfrak{H}\) conjugirt sind, also \(R_1 = A^{-1}RA\). Ist \(R_1\) ein invariantes Element von \(\mathfrak{P}\), so ist \(R\) ein invariantes Element von \(A\mathfrak{P}A^{-1}\). Daher enthält die Ordnung von \(\mathfrak{S}\) den Factor \(p^\alpha\). Mithin ist \(R\) auch ein invariantes Element von \(\mathfrak{P}\). Sind aber zwei invariante Elemente von \(\mathfrak{P}\) conjugirt in \(\mathfrak{H}\), so sind sie es auch in \(\mathfrak{P}'\)\Sic{f498} (\emph{A. II}, \Go{de-F47-s5}{§ 5}), also auch in \(\mathfrak{P}\).

Ist \Sperr{zweitens} die Ordnung von \(\mathfrak{S}\) gleich \(p^{\alpha-1}s\), so bilden die mit \(R\) vertauschbaren Elemente von \(\mathfrak{P}\) eine Gruppe \(\mathfrak{R}\) der Ordnung \(p^{\alpha-1}\), und, wie eben bewiesen, die mit \(R_1 = A^{-1}RA\) vertauschbaren Elemente von \(\mathfrak{P}\) eine Gruppe \(\mathfrak{R}_1\) derselben Ordnung. Die Gruppe \(\mathfrak{S}\) enthält daher \(\mathfrak{R}\) und \(A\mathfrak{R}_1A^{-1}\), und da ihre Ordnung nur durch \(p^{\alpha-1}\) theilbar ist, so giebt es in \(\mathfrak{S}\) ein solches Element \(S\), dass \(S^{-1}\mathfrak{R}S = A\mathfrak{R}_1A^{-1}\). Setzt man also \(SA = B\), so ist, da \(R\) mit \(S\) vertauschbar ist,
\[B^{-1}\mathfrak{R}B = \mathfrak{R}_1, \quad B^{-1}RB = R_1.\]

Die Gruppe \(\mathfrak{R}\) ist in \(\mathfrak{P}\) und in \(B\mathfrak{P}B^{-1} = \mathfrak{P}_1\) als invariante Untergruppe enthalten. Daher ist \(\mathfrak{R}'\) durch \(\mathfrak{P}\) und \(\mathfrak{P}_1\) theilbar, und folglich ist \(\mathfrak{P}_1 = C^{-1}\mathfrak{P}C\), wo \(C\) ein Element von \(\mathfrak{R}'\) ist. Daher ist \(CB\) mit \(\mathfrak{P}\) vertauschbar, also in \(\mathfrak{Q}\) und folglich auch in \(\mathfrak{R}'\) enthalten. Demnach ist auch \(B\) ein Element von \(\mathfrak{R}'\), also mit \(\mathfrak{R}\) vertauschbar, und mithin ist \(\mathfrak{R}_1 = B^{-1}\mathfrak{R}B = \mathfrak{R}\), und \(R_1 = B^{-1}RB\) ist in \(\mathfrak{R}\) enthalten und mit \(R\) in \(\mathfrak{R}'\) conjugirt.

\(R\) ist mit \(p^{\alpha-1}\) Elementen von \(\mathfrak{P}\) vertauschbar, also mit \(p\) verschiedenen Elementen von \(\mathfrak{P}\) conjugirt in Bezug auf \(\mathfrak{P}\). Da \(\mathfrak{R}'\) durch \(\mathfrak{P}\) theilbar ist, so sind die Elemente von \(\mathfrak{R}'\) nicht alle mit \(\mathfrak{R}\)\Sic{f499} vertauschbar. Dagegen ist jedes Element von \(\mathfrak{R}'\), dessen Ordnung in \(r\) aufgeht, und jedes Element von \(\mathfrak{R}\) mit \(R\) vertauschbar. Mithin bilden die mit \(R\) vertauschbaren Elemente von \(\mathfrak{R}'\) eine Gruppe \(\mathfrak{T}\) der Ordnung \(p^{\alpha-1}r\). Folglich enthält \(\mathfrak{R}'\) genau \(p\) Elemente, die mit \(R\) in \(\mathfrak{R}'\) conjugirt sind. Solche \(p\) Elemente giebt es aber schon in \(\mathfrak{P}\). Die \(p\) Elemente von \(\mathfrak{R}'\), die mit \(R\) in \(\mathfrak{R}'\) conjugirt sind, sind also sämmtlich in \(\mathfrak{P}\) enthalten und sind mit \(R\) schon in \(\mathfrak{P}\) conjugirt. Demnach giebt es in \(\mathfrak{P}\) ein solches Element \(P\), dass \(R_1 = P^{-1}RP\) ist.

\NFolio{F52}{1223}Die letzten Schlussfolgerungen kann man auch mittelst der Gleichung \(\mathfrak{R}' = \mathfrak{T}\mathfrak{P}\) ableiten, wo \(\mathfrak{T}\) der grösste gemeinsame Divisor von \(\mathfrak{R}'\) und \(\mathfrak{S}\) ist.

\Head{\SecMark{F52-s4}{§ 4}§ 4.}
Ich untersuche jetzt die Beschaffenheit der Gruppe \(\mathfrak{H}\) unter der genaueren Voraussetzung: Je zwei Elemente von \(\mathfrak{G}\), die in \(\mathfrak{H}\) conjugirt sind, können nur durch Elemente von \(\mathfrak{G}\) in einander transformirt werden. Oder, was in Verbindung mit der Annahme des Satzes I dasselbe ist: Die Elemente von \(\mathfrak{H}\), die mit einem von \(E\) verschiedenen Elemente \(P\) von \(\mathfrak{G}\) vertauschbar sind, gehören alle der Gruppe \(\mathfrak{G}\) an. Die Bedingung, dass \(g\) und \(n\) theilerfremd sind, kann dann weggelassen werden, da sich aus den übrigen Voraussetzungen ergeben wird, dass \(g\) ein Theiler von \(n-1\) ist.

Ist \(Q\) ein in \(\mathfrak{G}\) nicht enthaltenes Element von \(\mathfrak{H}\), so haben die Gruppen \(\mathfrak{G}\) und \(Q^{-1}\mathfrak{G}Q\) nur das Element \(E\) gemeinsam. Denn hätten sie das Element \(P' = Q^{-1}PQ\) gemeinsam, so wären \(P\) und \(P'\) zwei in \(\mathfrak{H}\) conjugirte Elemente von \(\mathfrak{G}\), und folglich müsste auch \(Q\) der Gruppe \(\mathfrak{G}\) angehören. Ist
\[\mathfrak{H} = \mathfrak{G} + \mathfrak{G}Q_1 + \mathfrak{G}Q_2 + \cdots + \mathfrak{G}Q_{n-1},\]
so sind je zwei der \(n\) mit \(\mathfrak{G}\) conjugirten Gruppen
\[\mathfrak{G}, \; Q_1^{-1}\mathfrak{G}Q_1, \; Q_2^{-1}\mathfrak{G}Q_2, \cdots Q_{n-1}^{-1}\mathfrak{G}Q_{n-1}\]
theilerfremd. Denn wenn die Complexe \(\mathfrak{G}Q_1\) und \(\mathfrak{G}Q_2\) verschieden sind, so ist \(Q_1Q_2^{-1} = Q\) nicht in \(\mathfrak{G}\) enthalten. Daher sind \(\mathfrak{G}\) und \(Q^{-1}\mathfrak{G}Q\) theilerfremd, also auch \(Q_2^{-1}\mathfrak{G}Q_2\) und \(Q_2^{-1}(Q^{-1}\mathfrak{G}Q)Q_2 = Q_1^{-1}\mathfrak{G}Q_1\). Jene \(n\) Gruppen enthalten folglich \(1+(g-1)n\) verschiedene Elemente, und demnach giebt es in \(\mathfrak{H}\) genau \(n-1\) Elemente, die in keiner der \(n\) mit \(\mathfrak{G}\) conjugirten Gruppen vorkommen.

Insbesondere enthält \(\mathfrak{G}\) ausser der Hauptgruppe keine Gruppe \(\mathfrak{D}\), die eine invariante Untergruppe von \(\mathfrak{H}\) ist. Denn sonst wären die mit \(\mathfrak{G}\) conjugirten Gruppen auch alle durch \(\mathfrak{D}\) theilbar. Daher lässt sich \(\mathfrak{H}\) als transitive Gruppe von Permutationen von \(n\) Symbolen darstellen in der Art, dass die Permutationen, die ein bestimmtes Symbol nicht versetzen, die Gruppe \(\mathfrak{G}\) oder eine der \(n\) mit \(\mathfrak{G}\) conjugirten Gruppen bilden. Die obige Bedingung ist daher mit der Forderung identisch, dass keine Permutation dieser transitiven Gruppe ausser \(E\) mehr als ein Symbol ungeändert lässt.

Ist \(P\) ein Element von \(\mathfrak{G}\), so ist die Anzahl der mit \(P\) vertauschbaren Elemente von \(\mathfrak{H}\) gleich \(\frac{h}{h_P}\). Diese sind, wenn \(P\) von \(E\) verschieden ist, alle in \(\mathfrak{G}\) enthalten. Da nun \(P\) mit \(g_P\) Elementen in \(\mathfrak{G}\) \NFolio{F52}{1224}conjugirt ist, so ist die Anzahl der mit \(P\) vertauschbaren Elemente von \(\mathfrak{G}\) gleich \(\frac{g}{g_P}\). Folglich hat
\[\frac{hg_R}{gh_R}\]
den Werth \(1\) für die von \(E\) verschiedenen Elemente \(R\) der Gruppe \(\mathfrak{G}\) und der \(n\) mit \(\mathfrak{G}\) conjugirten Gruppen, den Werth \(n\) für \(R = E\), und den Werth \(0\) für die \(n-1\) Elemente von \(\mathfrak{H}\), die keiner jener \(n\) Gruppen angehören. Dies ergiebt sich auch daraus, dass jene Zahl die Anzahl der Symbole ist, welche die Permutation \(R\) ungeändert lässt (\emph{Rel.} \Go{de-F94-s1}{§ 1} \Go{de-q-F94-1-10}{(10.)}).

Nach Gleichung \Go{de-q-F52-1-4}{(4.)}, \Go{de-F52-s1}{§ 1} ist daher entsprechend\FA{q-F52-4-1}
\[\sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = \psi^{(\varkappa)}(P),\ ne_{\varkappa},\ 0 \tag{1.}\]
und für die Elemente \(P\) von \(\mathfrak{G}\)
\[\sum\limits_{\alpha} s_{\alpha\beta} \psi^{(\alpha)}(P) = \psi^{(\beta)}(P) \text{ oder } ne_{\beta},\]
je nachdem \(P\) von \(E\) verschieden ist oder nicht. Nun ist aber (\emph{\Go{de-F91}{Über Gruppencharaktere}}, \Go{de-F91-s3}{§ 3} \Go{de-q-F91-3-5}{(5.)}) entsprechend
\[\sum e_{\alpha} \psi^{(\alpha)}(P) = 0 \text{ oder } g.\]
Daher ist für alle Elemente \(P\) von \(\mathfrak{G}\), auch für \(P = E\)
\[\sum\limits_{\alpha} s_{\alpha\beta} \psi^{(\alpha)}(P) = \psi^{(\beta)}(P) + \frac{n-1}{g} e_{\beta} \sum\limits_{\alpha} e_{\alpha} \psi^{(\alpha)}(P)\]
und mithin\FA{q-F52-4-2}
\[s_{\alpha\beta} = \frac{n-1}{g} e_{\alpha} e_{\beta} + e_{\alpha\beta}, \tag{2.}\]
wo \(e_{\alpha\beta} = 0\) oder \(1\) ist, je nachdem \(\alpha\) und \(\beta\) verschieden oder gleich sind. Aus \(s_{00} = 1 + \frac{n-1}{g}\) folgt, dass \(g\) ein Theiler von \(n-1\), also zu \(n\) theilerfremd ist. Dieser Beweis ist von dem üblichen elementaren Nachweis dieses Resultats nicht verschieden. Denn nach \emph{Rel.} \Go{de-F94-s1}{§ 1}, (16) ist
\[s_{00} = (\mathfrak{H} : \mathfrak{G}, \mathfrak{G}) = 1 + \frac{n-1}{g}.\]

Die \((g-1)n+1\) Elemente der Gruppe \(\mathfrak{G}\) und der conjugirten Gruppen genügen der Gleichung \(R^g = E\). Da die Gleichung \(R^n = E\) mindestens \(n\) Lösungen hat, so genügen ihr ausser \(E\) die \(n-1\) Elemente von \(\mathfrak{H}\), die mit keinem Elemente von \(\mathfrak{G}\) conjugirt sind. Weitere Elemente enthält \(\mathfrak{H}\) nicht, also kein Element, dessen Ordnung sowohl mit \(g\) als auch mit \(n\) einen Theiler gemeinsam hat. Daher ist eins jener \((g-1)n\) Elemente nie mit einem dieser \(n-1\) Elemente vertauschbar. Nun ist
\[\sum\limits_{\lambda} (r_{\varkappa\lambda} - e_{\varkappa} r_{\lambda})^2 = s_{\varkappa\varkappa} - 2 e_{\varkappa} s_{\varkappa 0} + e_{\varkappa}^2 s_{00}.\] \NFolio{F52}{1225}Ist also \(\varkappa > 0\), so ist diese Summe nach \Go{de-q-F52-4-2}{(2.)} gleich
\[1 + \frac{n-1}{g} e_{\varkappa}^2 - 2 e_{\varkappa} \frac{n-1}{g} e_{\varkappa} + e_{\varkappa}^2 \left(1 + \frac{n-1}{g}\right) = 1 + e_{\varkappa}^2.\]
Nun ist aber \(r_{\varkappa 0} = 0\) und \(r_0 = 1\), also
\[r_{\varkappa 0} - e_{\varkappa} r_0 = -e_{\varkappa}.\]
Daher ist
\[\sum\limits_{\lambda}{}_{1}^{l-1} (r_{\varkappa\lambda} - e_{\varkappa} r_{\lambda})^2 = 1,\]
und folglich ist von den \(l-1\) ganzen Zahlen
\[r_{\varkappa\lambda} - e_{\varkappa} r_{\lambda} \qquad (\lambda = 1, 2 \cdots l-1)\]
eine gleich \(\pm 1\), die anderen gleich \(0\). Sind \(\alpha\) und \(\beta\) von einander und von \(0\) verschieden, so findet man ebenso
\[\sum\limits_{\lambda}{}_{1}^{l-1} (r_{\alpha\lambda} - e_{\alpha} r_{\lambda})(r_{\beta\lambda} - e_{\beta} r_{\lambda}) = 0.\]
Ist also für \(\varkappa = \alpha\) \(r_{\alpha\mu} - e_{\alpha} r_{\mu}\) und für \(\varkappa = \beta\) \(r_{\beta\nu} - e_{\beta} r_{\nu} = \pm 1\), so ist \(\mu\) von \(\nu\) verschieden. Man kann daher die Bezeichnung so wählen, dass
\[r_{\varkappa\varkappa} - e_{\varkappa} r_{\varkappa} = \pm 1 \qquad (\varkappa = 1, 2, \cdots k-1)\]
ist. Dagegen ist
\[r_{\varkappa\lambda} = e_{\varkappa} r_{\lambda}, \qquad (\lambda = 1, 2, \cdots l-1)\]
falls \(\varkappa\) von \(\lambda\) verschieden ist, und zwar für alle Werthe von \(\varkappa\), auch für \(\varkappa = 0\). Für \(\lambda = 0\) ist dagegen \(r_{00} = 1\), \(r_{\varkappa 0} = 0\).

Nun ist nach \Go{de-q-F52-4-1}{(1.)}
\[\sum\limits_{\lambda} (r_{\varkappa\lambda} - e_{\varkappa} r_{\lambda}) \chi^{(\lambda)}(R) = \psi^{(\varkappa)}(P) - e_{\varkappa} \psi^{(0)}(P)\]
für jedes Element \(R\) von \(\mathfrak{H}\), das mit einem Element \(P\) von \(\mathfrak{G}\) conjugirt ist, auch für \(R = E\). Dagegen verschwindet die Summe für jedes der \(n-1\) anderen Elemente von \(\mathfrak{H}\). Setzt man für \(r_{\varkappa\lambda}\) den ermittelten Werth ein, so ist demnach, falls \(\varkappa > 0\) ist,
\[\pm \chi^{(\varkappa)}(R) - e_{\varkappa} \chi^{(0)}(R) = \psi^{(\varkappa)}(P) - e_{\varkappa} \psi^{(0)}(P) \text{ oder } 0.\]
Für \(R = E\) ist also \(\pm f_{\varkappa} = e_{\varkappa}\). Es gilt daher das positive Zeichen, und es ist \(\chi^{(\varkappa)}(R) = \psi^{(\varkappa)}(P)\), falls \(R\) mit \(P\) conjugirt ist, aber \(\chi^{(\varkappa)}(R) = e_{\varkappa} = f_{\varkappa}\), falls \(R^n = E\) ist.

Alle Elemente \(R\) einer Gruppe \(\mathfrak{H}\), für die ein Charakter \(f\)\textsuperscript{ten} Grades \(\chi(R) = f\) ist, bilden eine invariante Untergruppe von \(\mathfrak{H}\) (\emph{Rel.} \Go{de-F94-s4}{§ 4}, II). Daher bilden auch alle die Elemente von \(\mathfrak{H}\), wofür die \(k\) Gleichungen
\[\chi^{(\varkappa)}(R) = f_{\varkappa} \qquad (\varkappa = 0, 1, \cdots k-1)\]
gelten, eine invariante Untergruppe \(\mathfrak{N}\). Diese besteht aus den \(n\) Elementen, deren Ordnung in \(n\) aufgeht, und nur aus diesen.

Hr. \textsc{Burnside} beweist diesen Satz für ein \emph{gerades} \(g\) (\emph{Theory of groups}, p. 141--144) auf ganz elementarem Wege, und er zeigt zugleich, \NFolio{F52}{1226}dass in diesem Falle \(\mathfrak{N}\) eine commutative Gruppe ist. Für ein \emph{ungerades} \(g\) aber gelingt ihm der Beweis nur unter der Voraussetzung, dass \(\mathfrak{G}\) eine auflösbare Gruppe ist (\emph{On Transitive Groups of degree \(n\) and class \(n-1\);} Proc. of the London Math. Soc. vol. XXXII). Dann kann man nämlich das Resultat aus dem Satze I allein ableiten. Der obige Beweis gilt für gerade und ungerade \(g\) ohne jede Einschränkung.

V. \emph{Enthält eine transitive Gruppe des Grades \(n\) keine Substitution, die zwei Symbole ungeändert lässt, ausser der identischen, so bilden die \(n-1\) Substitutionen, die alle Symbole versetzen, zusammen mit der identischen eine charakteristische Untergruppe.}

\emph{Ist die Gruppe \(\mathfrak{G}\) der Ordnung \(g\) in der Gruppe \(\mathfrak{H}\) der Ordnung \(gn\) enthalten, und ist sie darin mit \(n\) verschiedenen Gruppen conjugirt, von denen je zwei theilerfremd sind, so enthält \(\mathfrak{H}\) eine und nur eine (charakteristische) Untergruppe der Ordnung \(n\). Diese wird gebildet von allen Elementen von \(\mathfrak{H}\), deren Ordnungen in \(n\) aufgehen.}

Auf Grund dieses Ergebnisses kann man dem Satze III, \Go{de-F45-s6}{§ 6} meiner Arbeit \emph{\Go{de-F45}{Über endliche Gruppen}}, Sitzungsberichte 1895, die genauere Fassung geben:

VI. \emph{Ist \(p\) eine Primzahl, und ist kein Divisor von \(n\), ausser \(1\) und \(n\) selbst, congruent \(1 \pmod{p}\), ist \(p^{\alpha}n\) die Ordnung der Gruppe \(\mathfrak{H}\) und \(p^{\delta}\) die des grössten gemeinsamen Theilers \(\mathfrak{D}\) aller in \(\mathfrak{H}\) enthaltenen Gruppen der Ordnung \(p^{\alpha}\), so enthält \(\mathfrak{H}\) \(p^{\delta}(n-1)\) Elemente, deren Ordnungen mit \(n\) einen Theiler gemeinsam haben. Sie erzeugen eine durch \(\mathfrak{D}\) theilbare charakteristische Untergruppe \(\mathfrak{C}\) der Ordnung \(p^{\delta}n\). Ist \(\delta < \alpha\), so ist \(\frac{\mathfrak{H}}{\mathfrak{C}}\) eine cyklische Gruppe, \(\frac{\mathfrak{C}}{\mathfrak{D}}\) entweder einfach oder das directe Product von mehreren isomorphen einfachen Gruppen, und \(\frac{\mathfrak{H}}{\mathfrak{D}}\) lässt sich als primitive Gruppe von Permutationen von \(n\) Symbolen darstellen.}

Die \(k\) berechneten Charaktere \(\chi^{(\lambda)}(R)\) \((\lambda = 0, 1 \ldots k-1)\) sind die Charaktere der mit \(\mathfrak{G}\) isomorphen Gruppe \(\frac{\mathfrak{H}}{\mathfrak{N}}\). Der Vollständigkeit halber bestimme ich noch die Werthe der übrigen \(l-k\) Charaktere von \(\mathfrak{H}\). Ist \(\lambda \geq k\) und \(R\) mit einem Elemente \(P\) von \(\mathfrak{G}\) conjugirt, so ist
\[\chi^{(\lambda)}(R) = \chi^{(\lambda)}(P) = \sum\limits_{\varkappa} r_{\varkappa\lambda} \psi^{(\varkappa)}(P) = r_{\lambda} \sum\limits_{\varkappa} e_{\varkappa} \psi^{(\varkappa)}(P).\]
Ist \(P\) von \(E\) verschieden, so ist daher \(\chi^{(\lambda)}(R) = 0\). Ist aber \(P = E\), so ist\FA{q-F52-4-3}
\[f_{\lambda} = gr_{\lambda}. \qquad (\lambda = k, k+1, \cdots l-1) \tag{3.}\]
Da \(f_{\lambda}\) ein Theiler von \(h = gn\) ist, so ist folglich \(r_{\lambda}\) ein Theiler von \(n\). Ist \(\lambda < k\), so ist\NFolio{F52}{1227}
\[f_{\lambda} = e_{\lambda}. \qquad (\lambda = 0, 1, \cdots k-1) \tag{4.}\]
Daher brauche ich von jetzt an die Bezeichnung \(e_{\varkappa}\) nicht mehr in dem bisherigen Sinne. Beiläufig bemerke ich, dass nach \emph{Rel.} \Go{de-F94-s1}{§ 1} \Go{de-q-F94-1-9}{(9.)}
\[gr_{\lambda} = \sum\limits_{P} \chi^{(\lambda)}(P)\]
ist. Ist nun \(\lambda < k\), so ist \(\chi^{(\lambda)}(P) = \psi^{(\lambda)}(P)\) und mithin
\[r_{\lambda} = 0. \qquad (\lambda = 1, 2, \cdots k-1) \tag{5.}\]

Die Charaktere der Gruppe \(\mathfrak{N}\) seien
\[\varphi^{(\varkappa)}(Q), \qquad (\varkappa = 0, 1, 2 \cdots)\]
und es sei jetzt \(\varphi^{(\varkappa)}(E) = e_{\varkappa}\). Da \(\mathfrak{N}\) eine invariante Untergruppe von \(\mathfrak{H}\) ist, so bestehen zwischen den Charakteren \(\varphi^{(\varkappa)}(Q)\) von \(\mathfrak{N}\) und den Charakteren \(\chi^{(\lambda)}(R)\) von \(\mathfrak{H}\) nach \emph{Rel.} \Go{de-F94-s2}{§ 2} folgende Beziehungen.

Zu jedem Charakter \(\varphi^{(\varkappa)}\) giebt es eine Anzahl von Charakteren \(\varphi^{(\varkappa')},\penalty300  \varphi^{(\varkappa'')},\penalty300  \ldots\), die mit \(\varphi^{(\varkappa)}\) in \(\mathfrak{H}\) conjugirt sind. Ihre Zahl sei \(s_{\varkappa} = s_{\varkappa'} = s_{\varkappa''} = \ldots\). Jedem Charakter \(\varphi^{(\varkappa)}\) von \(\mathfrak{N}\) entsprechen ein oder mehrere Charaktere \(\chi^{(\lambda)},\penalty300  \chi^{(\lambda')},\penalty300  \ldots\) von \(\mathfrak{H}\) in der Art, dass für jedes Element \(Q\) von \(\mathfrak{N}\)
\[\varphi^{(\varkappa)}(Q) + \varphi^{(\varkappa')}(Q) + \cdots = \frac{s_{\varkappa} e_{\varkappa}}{f_{\lambda}} \chi^{(\lambda)}(Q) = \frac{s_{\varkappa} e_{\varkappa}}{f_{\lambda'}} \chi^{(\lambda')}(Q) = \cdots\]
ist. Umgekehrt entspricht jedem Charakter \(\chi^{(\lambda)}\) von \(\mathfrak{H}\) ein Charakter \(\varphi^{(\varkappa)}\) von \(\mathfrak{N}\) und die mit ihm conjugirten Charaktere. Jedem der \(s_{\varkappa}\) Charaktere \(\varphi^{(\varkappa)},\penalty300  \varphi^{(\varkappa')},\penalty300  \ldots\) von \(\mathfrak{G}\)\Sic{f500} entspricht jeder der Charaktere \(\chi^{(\lambda)},\penalty300  \chi^{(\lambda')},\penalty300  \ldots\) und umgekehrt, und für zwei entsprechende Charaktere ist
\[\frac{f_{\lambda}}{s_{\varkappa} e_{\varkappa}} = r'_{\varkappa\lambda}\]
eine ganze Zahl. Ist \(\chi^{(\lambda)}\) gegeben, so sind \(\chi^{(\lambda')},\penalty300  \chi^{(\lambda'')},\penalty300  \ldots\) dadurch bestimmt, dass die \(n\) Werthe \(\chi^{(\lambda)}(Q)\) den \(n\) Werthen \(\chi^{(\lambda')}(Q)\) proportional sind. Daher entsprechen dem Hauptcharakter \(\varphi^{(0)}\) von \(\mathfrak{N}\) die \(k\) Charaktere
\[\chi^{(0)}, \chi^{(1)}, \cdots \chi^{(k-1)}\]
und kein anderer Charakter \(\chi^{(\lambda)}\). Denn sonst hätte dieser für alle \(n\) Elemente \(Q\) von \(\mathfrak{N}\) denselben Werth \(f_{\lambda}\) und wäre daher (\emph{Rel.} \Go{de-F94-s4}{§ 4}, I) ein Charakter von \(\frac{\mathfrak{H}}{\mathfrak{N}} = \mathfrak{G}\), während diese Gruppe nur jene \(k\) Charaktere besitzt.

Ist \(\varkappa > 0\), und sind \(\chi^{(\lambda)}(R)\) und \(\chi^{(\lambda')}(R)\) zwei verschiedene oder gleiche Charaktere, die dem Charakter \(\varphi^{(\varkappa)}(Q)\) entsprechen, so ist \(\lambda \geq k\), also \(\chi^{(\lambda)}(R) = 0\), falls \(R\) der Gruppe \(\mathfrak{N}\) nicht angehört. Daher ist
\[\sum\limits_{R} \chi^{(\lambda)}(R^{-1}) \chi^{(\lambda')}(R) = \sum\limits_{Q} \chi^{(\lambda)}(Q^{-1}) \chi^{(\lambda')}(Q) = \frac{f_{\lambda'}}{f_{\lambda}} \sum\limits_{Q} \chi^{(\lambda)}(Q^{-1}) \chi^{(\lambda)}(Q),\] \NFolio{F52}{1228}also da \(\chi(Q)\) und \(\chi(Q^{-1})\) conjugirte complexe Grössen sind, von Null verschieden (\(= \frac{f_{\lambda'}}{f_\lambda}\, g s_\varkappa\)\Sic{f501}). Folglich ist \(\chi^{(\lambda')}(R) = \chi^{(\lambda)}(R)\), weil sonst jene Summe Null wäre. Einem Charakter \(\varphi^{(\varkappa)}(Q)\) entspricht demnach nur ein Charakter \(\chi^{(\lambda)}(R)\), und folglich ist nach \emph{Rel.} \Go{de-F94-s2}{§ 2} \Go{de-q-F94-2-4}{(4.)}
\[f_\lambda^2 = g s_\varkappa e_\varkappa^2, \qquad r'^2_{\varkappa\lambda} = \frac{g}{s_\varkappa},\]
also nach \Go{de-q-F52-4-3}{(3.)}
\[g r_\lambda^2 = s_\varkappa e_\varkappa^2.\]
Nun ist \(s_\varkappa\) ein Theiler von \(g\), und es sind \(r_\lambda\) und \(e_\varkappa\) Theiler von \(n\), also relativ prim zu \(g\) und \(s_\varkappa\). Daher ist
\[s_\varkappa = g, \qquad e_\varkappa = r_\lambda = \frac{f_\lambda}{g}, \qquad r'_{\varkappa\lambda} = 1. \tag{6.}\]
In meiner Arbeit \emph{\Go{de-F91}{Über Gruppencharaktere}}, Sitzungsberichte 1896, \Go{de-F91-s7}{§ 7}, \Go{de-q-F91-7-7}{(7.)}, habe ich gezeigt, dass
\[n\chi^{(\lambda)}(Q) = \sum\limits_{R} \varphi^{(\varkappa)}(R^{-1}QR)\]
ist. Der Proportionalitätsfactor \(n\) ergiebt sich, indem man \(Q = E\) setzt, aus der Formel \(n f_\lambda = h e_\varkappa\). Da \(\mathfrak{H} = \mathfrak{G}\mathfrak{N}\) ist, so kann \(R\) auf die Form \(PN\) gebracht werden, wo \(P\) die Gruppe \(\mathfrak{G}\) und \(N\) die Gruppe \(\mathfrak{N}\) durchläuft. Mithin ist
\[\varphi(R^{-1}QR) = \varphi(N^{-1}P^{-1}QPN) = \varphi(P^{-1}QP),\]
und folglich ist
\[\chi^{(\lambda)}(Q) = \sum\limits_{P} \varphi^{(\varkappa)}(P^{-1}QP). \qquad (\varkappa > 0,\ \lambda \geq k) \tag{7.}\]
Die \(g\) Charaktere \(\varphi^{(\varkappa)}(P^{-1}QP)\) sind also die \(s_\varkappa\) verschiedenen mit \(\varphi^{(\varkappa)}\) conjugirten Charaktere \(\varphi^{(\varkappa)}(Q)\), \(\varphi^{(\varkappa')}(Q)\), \(\cdots\). Wie schon oben gezeigt, ist \(\chi^{(\lambda)}(R) = 0\), falls \(R\) der Gruppe \(\mathfrak{N}\) nicht angehört. Damit sind die \(l\) Charaktere von \(\mathfrak{H}\) vollständig bestimmt, falls die \(k\) Charaktere von \(\mathfrak{G}\) und die \(g(l-k)+1\) Charaktere von \(\mathfrak{N}\) bekannt sind.

\Head{\SecMark{F52-s5}{§ 5}§ 5.}
Ist \(p^\lambda\) die höchste in \(g\) aufgehende Potenz der Primzahl \(p\), so ist, wie Hr. \textsc{Burnside} gezeigt hat, jede in \(\mathfrak{G}\) enthaltene Gruppe \(\mathfrak{P}\) der Ordnung \(p^\lambda\) eine cyklische, ausser für \(p = 2\), wo \(\mathfrak{P}\) auch die nichtcyklische Gruppe sein kann, die nur ein Element der Ordnung 2 enthält. Ist ferner, in Primfactoren zerlegt,
\[n = a^\alpha b^\beta c^\gamma \cdots,\]
so hat er gezeigt, dass \(g\) höchstens gleich einer der Zahlen\FA{q-F52-5-1}
\[a^\alpha - 1,\ b^\beta - 1,\ c^\gamma - 1,\ \cdots \tag{1.}\] \NFolio{F52}{1229}sein kann. Das letzte Resultat lässt sich auf die genauere Form bringen, dass \(g\) ein gemeinsamer Divisor der Zahlen \Go{de-q-F52-5-1}{(1.)} sein muss, und es lässt sich noch schärfer fassen, wenn nicht nur \(n\), sondern auch die Constitution von \(\mathfrak{N}\) bekannt ist.

Sei \(\mathfrak{A}\) eine in \(\mathfrak{N}\) enthaltene Gruppe der Ordnung \(a^\alpha\). Jede in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(a^\alpha\) ist mit \(\mathfrak{A}\) conjugirt, also auch in der invarianten Untergruppe \(\mathfrak{N}\) enthalten. Bilden die mit \(\mathfrak{A}\) vertauschbaren Elemente von \(\mathfrak{N}\) eine Gruppe der Ordnung \(a^\alpha r\), so enthält \(\mathfrak{N}\), also auch \(\mathfrak{H}\)
\[\frac{n}{a^\alpha r} = \frac{h}{g a^\alpha r}\]
verschiedene Gruppen der Ordnung \(a^\alpha\). Daher bilden die mit \(\mathfrak{A}\) vertauschbaren Elemente von \(\mathfrak{H}\) eine Gruppe \(\mathfrak{A}'\) der Ordnung \(g a^\alpha r\). Ist \(p^\lambda\) die höchste in \(g\) aufgehende Potenz der Primzahl \(p\), und ist \(\mathfrak{P}\) eine Gruppe der Ordnung \(p^\lambda\) in \(\mathfrak{A}'\), so sind die Gruppen \(\mathfrak{P}\) und \(\mathfrak{A}\) vertauschbar, weil \(\mathfrak{A}\) eine invariante Untergruppe von \(\mathfrak{A}'\) ist, und folglich ist \(\mathfrak{P}\mathfrak{A}\) eine Gruppe der Ordnung \(p^\lambda a^\alpha\) in \(\mathfrak{A}'\). Da die Ordnung \(a^\alpha\) ihrer invarianten Untergruppe \(\mathfrak{A}\) zu \(p^\lambda\) theilerfremd ist, so enthält diese Gruppe genau \(a^\alpha\) Elemente, deren Ordnung eine Potenz von \(a\) ist, und als Untergruppe von \(\mathfrak{H}\) enthält sie kein Element, dessen Ordnung durch \(p\) und \(a\) theilbar ist. Daher enthält sie \((p^\lambda - 1)\, a^\alpha + 1\) Elemente, deren Ordnung eine Potenz von \(p\) ist, und dies ist nur möglich, wenn sie \(a^\alpha\) Gruppen der Ordnung \(p^\lambda\) enthält, von denen je zwei theilerfremd sind. Diese Gruppe \(\mathfrak{P}\mathfrak{A}\) genügt also denselben Bedingungen, wie die Gruppe \(\mathfrak{G}\mathfrak{N}\), und mithin ist \(p^\lambda\) ein Theiler von \(a^\alpha - 1\).

Man bestimme nun für \(\mathfrak{A}\) eine lückenlose Reihe charakteristischer Untergruppen
\[\mathfrak{E}, \qquad \mathfrak{A}_1, \qquad \mathfrak{A}_2, \qquad \mathfrak{A}_3, \qquad \ldots \qquad \mathfrak{A}\]
von den Ordnungen
\[1, \qquad a^{\alpha_1}, \qquad a^{\alpha_1+\alpha_2}, \qquad a^{\alpha_1+\alpha_2+\alpha_3}, \qquad \ldots \qquad a^\alpha.\]

\(\mathfrak{A}_1\) ist eine charakteristische Untergruppe von \(\mathfrak{A}\), und \(\mathfrak{A}\) eine invariante Untergruppe von \(\mathfrak{P}\mathfrak{A}\). Daher ist \(\mathfrak{A}_1\) auch eine invariante Untergruppe von \(\mathfrak{P}\mathfrak{A}\), also ist \(\mathfrak{A}_1\) mit \(\mathfrak{P}\) vertauschbar. Die Gruppe \(\mathfrak{P}\mathfrak{A}_1\) hat dieselben Eigenschaften, die oben für \(\mathfrak{P}\mathfrak{A}\) bewiesen sind, und mithin ist \(a^{\alpha_1} - 1\) durch \(p^\lambda\) theilbar. Dasselbe gilt von der Gruppe
\[\frac{\mathfrak{P}\mathfrak{A}_2}{\mathfrak{A}_1} = \frac{\mathfrak{P}\mathfrak{A}_1}{\mathfrak{A}_1} \cdot \frac{\mathfrak{A}_2}{\mathfrak{A}_1},\]
und mithin ist auch \(\alpha^{\alpha_2} - 1\)\Sic{f502} durch \(p^\lambda\) theilbar. Ist \(\alpha'\) der grösste gemeinsame Divisor von \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\ldots\), so ist \(a^{\alpha'} - 1\) der grösste gemeinsame Divisor von \(a^{\alpha_1} - 1\), \(a^{\alpha_2} - 1\), \(a^{\alpha_3} - 1\), \(\ldots\). Folglich ist \(a^{\alpha'} - 1\) durch \(p^\lambda\) theilbar, und da dies für jede in \(n\)\Sic{f503} aufgehende Primzahlpotenz gilt, so ist \(a^{\alpha'} - 1\) durch \(n\)\Sic{f504} theilbar.

\NFolio{F52}{1230}Sind \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) Gruppen der Ordnungen \(b^\beta\), \(c^\gamma\), \(\ldots\), die in \(\mathfrak{H}\), also in \(\mathfrak{N}\), enthalten sind, und haben die Zahlen \(\beta'\), \(\gamma'\), \(\ldots\) für diese Gruppen dieselbe Bedeutung wie \(\alpha'\) für \(\mathfrak{A}\), so geht \(n\)\Sic{f505} in jeder der Zahlen
\[a^{\alpha'} - 1, \qquad b^{\beta'} - 1, \qquad c^{\gamma'} - 1, \qquad \ldots \tag{2.}\]
auf. \textsc{Jordan} hat (\emph{Recherches sur les substitutions}, Liouv. Journ. sér. II, tome 17, 1872) den Fall betrachtet, wo \(g = n - 1\) ist. Dann muss \(n = a^\alpha\) eine Potenz einer Primzahl sein, und es muss \(\alpha' = \alpha\) sein, oder \(\mathfrak{A}\) darf keine charakteristische Untergruppe haben. Daher ist \(\mathfrak{A} = \mathfrak{N}\) eine commutative Gruppe, deren Elemente alle die Ordnung \(a\) haben. Diese Beschaffenheit muss die Gruppe \(\mathfrak{N}\) immer besitzen, wenn \(g > \sqrt{n}\) ist.

\selectlanguage{german}\frenchspacing
\UnitStart{F53}{1}{1901d. Auflösbare Gruppen. V}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1901, pp.~1324–1329}
\NFolio{F53}{1324}\ChapTitle{Über auflösbare Gruppen. V.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
In meiner Arbeit \emph{\Go{de-F52}{Über auflösbare Gruppen IV}.}, die ich hier mit \emph{A. IV} citiren werde, habe ich in \Go{de-F52-s3}{§ 3} einen speciellen Satz entwickelt, der sich in folgender Art verallgemeinern lässt:

I. \emph{Ist \(p^\lambda\) die höchste Potenz der Primzahl \(p\), die in der Ordnung einer Gruppe \(\mathfrak{H}\) aufgeht, und ist jedes mit irgend einer Untergruppe der Ordnung \(p^\mu\) vertauschbare Element von \(\mathfrak{H}\), dessen Ordnung nicht durch \(p\) theilbar ist, mit jedem Elemente der Untergruppe vertauschbar, so hat \(\mathfrak{H}\) eine charakteristische Untergruppe vom Index \(p^\lambda\), gebildet aus allen Elementen von \(\mathfrak{H}\), deren Ordnungen nicht durch \(p\) theilbar sind.}

Aus dem Satze \emph{A. II}, \Go{de-F47-s2}{§ 2} folgt daher:

II. \emph{Ist \(p^\lambda\) die höchste Potenz der Primzahl \(p\), die in der Ordnung einer Gruppe \(\mathfrak{H}\) aufgeht, und ist die Anzahl der mit irgend einer Untergruppe \(\mathfrak{Q}\) der Ordnung \(p^\mu\) vertauschbaren Elemente von \(\mathfrak{H}\) zu \(\vartheta(\mathfrak{Q})\) theilerfremd, so enthält \(\mathfrak{H}\) eine charakteristische Untergruppe des Index \(p^\lambda\).}

Ist
\[\mathfrak{Q} = Q_0 + Q_1 + \cdots + Q_{m-1}\]
eine Gruppe der Ordnung \(m\), die mit dem Elemente \(R\) vertauschbar ist, und ist \(R^{-1}Q_\mu R = Q'_\mu\), so ist auch
\[\mathfrak{Q} = Q'_0 + Q'_1 + \cdots + Q'_{m-1}.\]
Den so erhaltenen \emph{Isomorphismus von \(\mathfrak{Q}\) in sich} oder kurz \emph{Automorphismus von \(\mathfrak{Q}\)} bezeichne ich mit \((R)\), und ich sage, er werde durch das Element \(R\) bewirkt. Die Ordnung von \((R)\) ist ein Theiler der Ordnung von \(R\). Gehört das Element \(R\) der Gruppe \(\mathfrak{H}\) an, so sage ich auch, der Automorphismus \((R)\) sei in \(\mathfrak{H}\) enthalten. Die in \(\mathfrak{Q}\) enthaltenen Automorphismen von \(\mathfrak{Q}\) nenne ich \emph{innere}, die Automorphismen, die nicht innere sind, \emph{äussere}.

Die Voraussetzung des Satzes I. besagt dann, dass \(\mathfrak{H}\) nur solche Automorphismen irgend einer Untergruppe \(\mathfrak{Q}\) der Ordnung \(p^\mu\) enthält, deren Ordnungen in \(p^\lambda\) aufgehen. Und zu dem Satze II. führt die Bemerkung (vergl. \textsc{Burnside}, \emph{Theory of groups}, § 175), dass die Ordnung eines Automorphismus von \(\mathfrak{Q}\), wenn sie nicht durch \(p\) theilbar ist, ein Divisor von \(\vartheta(\mathfrak{Q})\) sein muss.

\NFolio{F53}{1325}Sei \(p^\lambda n\) die Ordnung von \(\mathfrak{H}\), also \(n\) nicht durch \(p\) theilbar, und sei \(\mathfrak{P}\) eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(p^\lambda\). Dann stützt sich der Beweis auf zwei Hülfssätze:

\emph{Lemma I: Ist ein Element oder eine Untergruppe von \(\mathfrak{P}\) mit \(p^\beta\) Elementen von \(\mathfrak{P}\) und mit \(p^\beta a\) Elementen von \(\mathfrak{H}\) vertauschbar, so ist \(a\) nicht durch \(p\) theilbar.}

Die Elemente von \(\mathfrak{P}\), die mit einem Elemente \(A\) von \(\mathfrak{P}\) vertauschbar sind, bilden eine Gruppe \(\mathfrak{K}\), die mit \(\mathfrak{K}\) vertauschbaren eine Gruppe \(\mathfrak{L}\), die mit \(\mathfrak{L}\) vertauschbaren eine Gruppe \(\mathfrak{M}\) u. s. w. Ist \(\mathfrak{L}\) kleiner als \(\mathfrak{P}\), so ist \(\mathfrak{M}\) grösser als \(\mathfrak{L}\). In der Reihe
\[A, \mathfrak{K}, \mathfrak{L}, \mathfrak{M}, \ldots \mathfrak{N}, \mathfrak{P} \tag{A}\]
ist daher die letzte Gruppe gleich \(\mathfrak{P}\).

Sei \(\mathfrak{A}\) ein Glied der Reihe (A), entweder das Element \(A\), oder eine der Gruppen \(\mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \mathfrak{M},\penalty300  \ldots\), und seien \(\mathfrak{B}\) und \(\mathfrak{C}\) die beiden auf \(\mathfrak{A}\) folgenden Glieder, \(p^\beta\) und \(p^\gamma\) die Ordnungen dieser Gruppen. Die mit \(\mathfrak{A}\) vertauschbaren Elemente von \(\mathfrak{P}\) bilden die Gruppe \(\mathfrak{B}\), die mit \(\mathfrak{B}\) vertauschbaren die Gruppe \(\mathfrak{C}\). Die mit \(\mathfrak{A}\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{A}'\) der Ordnung \(p^\beta a\), die mit \(\mathfrak{B}\) vertauschbaren eine Gruppe \(\mathfrak{B}'\) der Ordnung \(p^\gamma b\). Ist \(\mathfrak{B} = \mathfrak{N}\) die vorletzte, \(\mathfrak{C} = \mathfrak{P}\) die letzte Gruppe der Reihe (A), so ist \(\gamma = \lambda\), also \(b\) nicht durch \(p\) theilbar. Ist \(\mathfrak{B}\) irgend eine Gruppe der Reihe (A), für die \(b\) nicht durch \(p\) theilbar ist, so ist, wie ich zeigen werde, auch \(a\) nicht durch \(p\) theilbar. Indem man dann für \(\mathfrak{B}\) der Reihe nach die Gruppen \(\mathfrak{N},\penalty300  \ldots,\penalty300  \mathfrak{L},\penalty300  \mathfrak{K}\) setzt, erhält man den Beweis der Behauptung.

Bedeutet das Zeichen \(\mathfrak{B} > \mathfrak{A}\), dass \(\mathfrak{B}\) durch die Gruppe oder das Element \(\mathfrak{A}\) theilbar ist, so ist, weil \(\mathfrak{H} > \mathfrak{P}\) ist,
\[\mathfrak{A} < \mathfrak{B} < \mathfrak{A}', \qquad \mathfrak{A} < \mathfrak{B} < \mathfrak{C} < \mathfrak{B}'.\]
Der grösste gemeinsame Theiler \(\mathfrak{D}\) von \(\mathfrak{A}'\) und \(\mathfrak{B}'\) wird von allen Elementen der Gruppe \(\mathfrak{H}\) gebildet, die sowohl mit \(\mathfrak{A}\) als auch mit \(\mathfrak{B}\) vertauschbar sind. \(\mathfrak{D}\) besteht aus allen Elementen von \(\mathfrak{A}'\), die mit \(\mathfrak{B}\) vertauschbar sind; \(\mathfrak{D}\) besteht aus allen Elementen von \(\mathfrak{B}'\), die mit \(\mathfrak{A}\) vertauschbar sind.

Jedes Element von \(\mathfrak{B}'\) ist mit \(\mathfrak{B}\) vertauschbar. Jedes Element von \(\mathfrak{B}'\), dessen Ordnung in \(b\) aufgeht, also nicht durch \(p\) theilbar ist, ist nach Voraussetzung mit jedem Elemente von \(\mathfrak{B}\), demnach auch mit \(\mathfrak{A}\) vertauschbar, ist daher in \(\mathfrak{A}'\) und folglich in \(\mathfrak{D}\) enthalten. Mithin ist die Ordnung von \(\mathfrak{D}\) durch \(b\) theilbar, und weil sie in \(p^\gamma b\) aufgeht, gleich \(p^\delta b\). \(\mathfrak{D}\) besteht aus den Elementen von \(\mathfrak{B}'\), die mit \(\mathfrak{A}\) vertauschbar sind. Daher ist \(\mathfrak{A}\) mit \(p^\delta b\) Elementen von \(\mathfrak{B}'\) vertauschbar. Transformirt man also \(\mathfrak{A}\) mit den \(p^\gamma b\) Elementen von \(\mathfrak{B}'\), so erhält man
\[\frac{p^\gamma b}{p^\delta b} = p^{\gamma-\delta}\] \NFolio{F53}{1326}verschiedene Gruppen (Elemente), die sämmtlichen, die mit \(\mathfrak{A}\) in \(\mathfrak{B}\)\Sic{f506} conjugirt sind. Dass sich hier der Factor \(b\) hebt, ist der Kernpunkt des Beweises. Die mit \(\mathfrak{A}\) vertauschbaren Elemente von \(\mathfrak{C}\) bilden die Gruppe \(\mathfrak{B}\). Transformirt man daher \(\mathfrak{A}\) nur mit den Elementen von \(\mathfrak{C}\), so erhält man \(p^{\gamma-\beta}\) verschiedene Gruppen (Elemente). Da \(\mathfrak{B}' > \mathfrak{C}\) ist, so ist \(p^{\gamma-\delta} \geq p^{\gamma-\beta}\), \(\delta \leq \beta\), also weil \(\mathfrak{D} > \mathfrak{B}\) ist, \(\delta = \beta\).

Nun benutze ich den Satz (\emph{\Go{de-F45}{Über endliche Gruppen}}, \Go{de-F45-s2}{§ 2}, V; 1895):

\emph{Ist \(p^\lambda\) die höchste Potenz der Primzahl \(p\), die in der Ordnung einer Gruppe \(\mathfrak{H}\) aufgeht, ist \(\varkappa < \lambda\), und ist \(\mathfrak{K}\) eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(p^\varkappa\), so bilden die mit \(\mathfrak{K}\) vertauschbaren Elemente von \(\mathfrak{H}\) eine Gruppe \(\mathfrak{K}'\), deren Ordnung die Primzahl \(p\) in einer \Sperr{höheren} als der \(\varkappa\)\textsuperscript{ten} Potenz enthält.}

\(\mathfrak{D}\) besteht aus den Elementen von \(\mathfrak{A}'\), die mit der Gruppe \(\mathfrak{B}\) der Ordnung \(p^\beta\) vertauschbar sind. Wäre nun \(a\) durch \(p\) theilbar, so wäre die Ordnung \(p^\beta a\) von \(\mathfrak{A}'\) durch \(p^{\beta+1}\) theilbar, und folglich auch die Ordnung \(p^\beta b\) von \(\mathfrak{D}\), während \(b\) nicht durch \(p\) theilbar ist. Mithin ist \(a\) nicht durch \(p\) theilbar, und die Ordnungen der beiden Gruppen \(\mathfrak{B}\) und \(\mathfrak{A}'\) enthalten den Primfactor \(p\) genau in der gleichen Potenz.

Da \(\delta = \beta\) ist, so erhält man die \(p^{\gamma-\beta}\) verschiedenen Gruppen (Elemente), die mit \(\mathfrak{A}\) in \(\mathfrak{B}'\) conjugirt sind, schon sämmtlich, indem man \(\mathfrak{A}\) mit allen Elementen von \(\mathfrak{C}\) transformirt. Sie sind also alle (in \(\mathfrak{B}\) enthalten und) schon in \(\mathfrak{C}\) mit \(\mathfrak{A}\) conjugirt.

\emph{Lemma II: Zwei in \(\mathfrak{H}\) conjugirte Elemente oder Untergruppen von \(\mathfrak{P}\) sind auch schon in \(\mathfrak{P}\) conjugirt.}

Sei \(A_1\) ein Element von \(\mathfrak{P}\) und
\[A_1, \mathfrak{K}_1, \mathfrak{L}_1, \mathfrak{M}_1, \ldots, \mathfrak{N}_1, \mathfrak{P} \tag{A\(_1\)}\]
die zu \(A_1\) in \(\mathfrak{P}\) gehörige Reihe. Sind \(A\) und \(A_1\) in \(\mathfrak{H}\) conjugirt, so nenne ich \(A\) und \(A_1\), \(\mathfrak{K}\) und \(\mathfrak{K}_1\), \(\mathfrak{L}\) und \(\mathfrak{L}_1\), \(\ldots\) entsprechende Glieder beider Reihen. Seien \(\mathfrak{A}\) und \(\mathfrak{B}\) zwei auf einander folgende Glieder der Reihe (A), \(\mathfrak{A}_1\) und \(\mathfrak{B}_1\) die entsprechenden der Reihe (A\(_1\)). Ist dann \(\mathfrak{A}_1 = H^{-1}\mathfrak{A}H\) mit \(\mathfrak{A}\) in \(\mathfrak{H}\) conjugirt, so ist auch \(\mathfrak{B}_1\) mit \(\mathfrak{B}\) conjugirt: Denn unter Beibehaltung der oben eingeführten Bezeichnungen bilden die mit \(\mathfrak{A}\) vertauschbaren Elemente von \(\mathfrak{H}\) die Gruppe \(\mathfrak{A}'\) der Ordnung \(p^\beta a\), wo \(a\) nicht durch \(p\) theilbar ist, also die mit \(\mathfrak{A}_1 = H^{-1}\mathfrak{A}H\) vertauschbaren die Gruppe \(H^{-1}\mathfrak{A}'H\) derselben Ordnung. Die mit \(\mathfrak{A}_1\) vertauschbaren Elemente von \(\mathfrak{P}\) bilden die Gruppe \(\mathfrak{B}_1\). Daher ist nach dem \emph{Lemma I} die Ordnung von \(\mathfrak{B}_1\) gleich \(p^\beta\).

\(\mathfrak{A}_1\) ist mit jedem Elemente von \(\mathfrak{B}_1\) vertauschbar, also \(\mathfrak{A} = H\mathfrak{A}_1H^{-1}\) mit jedem von \(H\mathfrak{B}_1H^{-1}\). Mithin sind \(\mathfrak{B}\) und \(H\mathfrak{B}_1H^{-1}\) zwei Gruppen der Ordnung \(p^\beta\), die in der Gruppe \(\mathfrak{A}'\) der Ordnung \(p^\beta a\) enthalten sind. Folglich sind sie nach dem \textsc{Sylow}'schen Satze in \(\mathfrak{A}'\) conjugirt, \NFolio{F53}{1327}\(H\mathfrak{B}_1H^{-1} = A'^{-1}\mathfrak{B}A'\), wo \(A'\) ein Element von \(\mathfrak{A}'\) ist. Ist also \(A'H = G\), so ist, weil \(A'\) mit \(\mathfrak{A}\) vertauschbar ist,
\[G^{-1}\mathfrak{A}G = \mathfrak{A}_1, \qquad G^{-1}\mathfrak{B}G = \mathfrak{B}_1.\]

Setzt man für \(\mathfrak{A}\) nach einander die Glieder \(A,\penalty300  \mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \mathfrak{M},\penalty300  \ldots\) der Reihe \((\mathrm{A})\), so erkennt man, dass je zwei entsprechende Glieder der Reihen \((\mathrm{A})\) und \((\mathrm{A}_1)\) in \(\mathfrak{H}\) conjugirt sind, also dieselbe Ordnung haben, und dass beide Reihen aus gleich vielen Gliedern bestehen. Endlich kann man ein Element \(G\) finden, das gleichzeitig \(\mathfrak{A}\) in \(\mathfrak{A}_1\) und \(\mathfrak{B}\) in \(\mathfrak{B}_1\) transformirt.

Die letzten Glieder beider Reihen sind gleich \(\mathfrak{P}\), also in \(\mathfrak{P}\) conjugirt. Demnach ist nur noch allgemein zu zeigen: Sind die Gruppen \(\mathfrak{B}\) und \(\mathfrak{B}_1\) in \(\mathfrak{P}\) conjugirt, so sind es auch die ihnen vorangehenden \(\mathfrak{A}\) und \(\mathfrak{A}_1\). Sei also \(Q\) ein Element von \(\mathfrak{P}\) und \(G^{-1}\mathfrak{B}G = \mathfrak{B}_1 = Q^{-1}\mathfrak{B}Q\). Dann ist \(GQ^{-1} = B'\) mit \(\mathfrak{B}\) vertauschbar, also in \(\mathfrak{B}'\) enthalten. Jede Gruppe (Element) \(B'^{-1}\mathfrak{A}B'\) von \(\mathfrak{B}'\), die mit \(\mathfrak{A}\) in \(\mathfrak{B}'\) conjugirt ist, ist aber, wie oben gezeigt, mit \(\mathfrak{A}\) schon in \(\mathfrak{C}\) conjugirt. Demnach ist \(B'^{-1}\mathfrak{A}B' = P^{-1}\mathfrak{A}P\), wo \(P < \mathfrak{C} < \mathfrak{P}\) ist; also, da \(G = B'Q\) ist,
\[\mathfrak{A}_1 = G^{-1}\mathfrak{A}G = Q^{-1}(B'^{-1}\mathfrak{A}B')Q = Q^{-1}(P^{-1}\mathfrak{A}P)Q,\]
und folglich
\[\mathfrak{A}_1 = (PQ)^{-1}\mathfrak{A}(PQ),\]
wo \(PQ\) ein Element von \(\mathfrak{P}\) ist.

Setzt man nun für \(\mathfrak{B}\) nach einander \(\mathfrak{P},\penalty300  \mathfrak{N},\penalty300  \cdots \mathfrak{M},\penalty300  \mathfrak{L},\penalty300  \mathfrak{K}\), so erkennt man schliesslich, dass \(A\) und \(A_1\) in \(\mathfrak{P}\) conjugirt sind.

Jetzt sei \(\mathfrak{R}\) die Commutatorgruppe von \(\mathfrak{P}\), und \(p^{\varrho}\) ihre Ordnung. Nach \emph{A. IV}, Satz I. folgt dann aus dem zweiten Lemma, dass die Gruppe \(\mathfrak{H}\) der Ordnung \(p^{\lambda}n\) eine durch \(\mathfrak{R}\) theilbare charakteristische Untergruppe der Ordnung \(p^{\varrho}n\) hat. Da \(\varrho < \lambda\) (sogar \(\varrho \leq \lambda - 2\)) ist, kann man für diese Gruppe den Satz I. schon als bewiesen annehmen. Sie hat also eine charakteristische Untergruppe der Ordnung \(n\), und diese ist auch eine solche für die Gruppe \(\mathfrak{H}\). Da \(n\) und \(p^{\lambda}\) theilerfremd sind, besteht sie aus den \(n\) Elementen von \(\mathfrak{H}\), deren Ordnungen in \(n\) aufgehen.

Die Voraussetzung des Satzes I. braucht nicht für jede Untergruppe \(\mathfrak{Q}\) von \(\mathfrak{P}\) erfüllt zu sein, sondern nur für die Untergruppen \(\mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \mathfrak{M},\penalty300  \cdots \mathfrak{P}\), die man erhält, indem man zu jedem Elemente \(A\) von \(\mathfrak{P}\) die zugehörige Reihe \((\mathrm{A})\) bestimmt. Diese Gruppen sind alle durch die aus den invarianten Elementen von \(\mathfrak{P}\) gebildete Gruppe \(\mathfrak{S}\) theilbar, und wenn eine von ihnen eine commutative Gruppe ist, so kann dies nur die unmittelbar auf \(A\) folgende Gruppe \(\mathfrak{K}\) sein.

Die genaueste Fassung des Satzes I. ist die folgende:

III. \emph{Sei \(p\) eine Primzahl, \(n\) nicht durch \(p\) theilbar, \(\mathfrak{H}\) eine Gruppe der Ordnung \(p^{\lambda}n\), \(\mathfrak{P}\) eine Untergruppe der Ordnung \(p^{\lambda}\), \(\mathfrak{R}\) die Commutatorgruppe} \NFolio{F53}{1328}\emph{von \(\mathfrak{P}\), \(p^{\varrho}\) ihre Ordnung. Ist dann \(A\) irgend ein Element von \(\mathfrak{P}\), und \(A,\penalty300  \mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \cdots,\penalty300  \mathfrak{N},\penalty300  \mathfrak{P}\) die zugehörige Reihe, so sei jedes Element von \(\mathfrak{H}\), dessen Ordnung nicht durch \(p\) theilbar ist, und das mit einem Gliede dieser Reihe vertauschbar ist, auch mit dem vorhergehenden Gliede vertauschbar. Dann hat \(\mathfrak{H}\) eine durch \(\mathfrak{R}\) theilbare charakteristische Untergruppe der Ordnung \(p^{\varrho}n\), die alle Elemente von \(\mathfrak{H}\) umfasst, deren Ordnungen in \(n\) aufgehen.}

Nehmen wir umgekehrt an, eine Gruppe \(\mathfrak{H}\) der Ordnung \(p^{\lambda}n\), wo \(n\) nicht durch die Primzahl \(p\) theilbar ist, habe eine invariante Untergruppe \(\mathfrak{A}\) der Ordnung \(n\). Sei \(\mathfrak{C}\) eine Untergruppe der Ordnung \(p^{\gamma}\), die mit \(\mathfrak{C}\) vertauschbaren Elemente von \(\mathfrak{H}\) mögen die Gruppe \(\mathfrak{B}\) der Ordnung \(p^{\beta}d\) bilden, wo \(d\) ein Theiler von \(n\) ist. Ist \(\mathfrak{D}\) der grösste gemeinsame Divisor von \(\mathfrak{A}\) und \(\mathfrak{B}\), so ist seine Ordnung \(d'\) ein Theiler von \(d\). Da \(\mathfrak{A}\) mit jedem Elemente von \(\mathfrak{B}\) vertauschbar ist, so hat die Gruppe \(\mathfrak{A}\mathfrak{B}\) die Ordnung \(np^{\beta}\frac{d}{d'}\), und da diese Zahl ein Theiler von \(p^{\lambda}n\) ist, so ist \(d' = d\). Ferner ist \(\mathfrak{D}\) eine invariante Untergruppe von \(\mathfrak{B}\), und weil \(d\) und \(p^{\beta}\) theilerfremd sind, besteht \(\mathfrak{D}\) aus allen Elementen von \(\mathfrak{B}\), deren Ordnungen nicht durch \(p\) theilbar sind. Demnach sind \(\mathfrak{C}\) und \(\mathfrak{D}\) zwei invariante Untergruppen von \(\mathfrak{B}\), deren Ordnungen theilerfremd sind. Folglich ist jedes Element von \(\mathfrak{C}\) mit jedem von \(\mathfrak{D}\) vertauschbar. Jedes Element von \(\mathfrak{H}\), dessen Ordnung nicht durch \(p\) theilbar ist, und das mit \(\mathfrak{C}\) vertauschbar ist, muss also mit jedem Elemente von \(\mathfrak{C}\) vertauschbar sein.

Ist \(\mathfrak{P}\) eine commutative Gruppe (\emph{A. III}, \Go{de-F51-s3}{§ 3}), so ist ihre Commutatorgruppe \(\mathfrak{R}\) die Hauptgruppe. Ist dann jedes mit \(\mathfrak{P}\) vertauschbare Element von \(\mathfrak{H}\), dessen Ordnung nicht durch \(p\) theilbar ist, mit jedem Elemente von \(\mathfrak{P}\) vertauschbar, oder ist \(n\) zu \(\vartheta(\mathfrak{P})\) theilerfremd, so hat \(\mathfrak{H}\) eine charakteristische Untergruppe der Ordnung \(n\).

Ist jedes Element von \(\mathfrak{P}\) mit mindestens \(p^{\lambda-1}\) Elementen von \(\mathfrak{P}\) vertauschbar (\emph{A. IV}, \Go{de-F52-s3}{§ 3}), so besteht die Reihe jedes nicht invarianten Elements \(A\) nur aus drei Gliedern, \(A,\penalty300  \mathfrak{L},\penalty300  \mathfrak{P}\). Ferner besteht dann \(\mathfrak{R}\) aus lauter invarianten Elementen von \(\mathfrak{P}\) (\textsc{Burnside}, \emph{Theory of groups}, p. 379). Denn ist \(\mathfrak{Q}\) eine in \(\mathfrak{P}\) enthaltene Gruppe der Ordnung \(p^{\lambda-1}\), so ist \(\mathfrak{Q}\) eine invariante Untergruppe von \(\mathfrak{P}\), und \(\frac{\mathfrak{P}}{\mathfrak{Q}}\) eine commutative Gruppe. Daher ist \(\mathfrak{Q} > \mathfrak{R}\). Ist \(A\) ein invariantes Element von \(\mathfrak{P}\), so ist \(A\) auch mit jedem Elemente von \(\mathfrak{R}\) vertauschbar. Bilden aber die mit \(A\) vertauschbaren Elemente von \(\mathfrak{P}\) eine Gruppe \(\mathfrak{L}\) der Ordnung \(p^{\lambda-1}\), so ist \(\mathfrak{L} > \mathfrak{R}\). Demnach ist jedes Element von \(\mathfrak{R}\) mit jedem Elemente \(A\) von \(\mathfrak{P}\) vertauschbar. Die Voraussetzung des Satzes I. braucht also nur für \(\mathfrak{P}\) selbst, für die Gruppen \(\mathfrak{L}\) der Ordnung \(p^{\lambda-1}\), die den nicht invarianten Elementen \(A\) \NFolio{F53}{1329}zugehören, und für die commutative Gruppe \(\mathfrak{R}\) erfüllt zu sein. Dann hat \(\mathfrak{H}\) eine charakteristische Untergruppe der Ordnung \(n\).

Als eine Anwendung der entwickelten Principien beweise ich den Satz des Hrn. \textsc{Burnside}: Sind \(p\), \(q\), \(r\) drei verschiedene ungerade Primzahlen, so ist jede Gruppe \(\mathfrak{H}\) der Ordnung \(h = p^4qr\) auflösbar. Denn jede Untergruppe von \(\mathfrak{H}\) ist auflösbar, weil ihre Ordnung ein Product von höchstens 5 ungeraden Primzahlen ist. Ist also \(\mathfrak{H}\) nicht auflösbar, so ist \(\mathfrak{H}\) eine einfache Gruppe. \(p\) muss die kleinste der drei Primzahlen sein. Daher ist \(n = qr\) zu \(p^2-1\) theilerfremd. \(\mathfrak{H}\) hat keine Untergruppe der Ordnung \(p^4q\) (oder \(p^4r\)). Denn sonst lässt sich \(\mathfrak{H}\) als transitive Gruppe des Primzahlgrades \(r\) darstellen. Eine solche ist aber nach einem Satze des Hrn. \textsc{Burnside}, wenn sie nicht auflösbar ist, zweifach transitiv. Dann ist aber ihre Ordnung durch \(r(r-1)\) theilbar, also eine gerade Zahl. Mithin ist \(\mathfrak{P}' = \mathfrak{P}\) und, wenn \(\mathfrak{R}\) eine in \(\mathfrak{P}\) enthaltene Gruppe der Ordnung \(p^3\) ist, auch \(\mathfrak{R}' = \mathfrak{P}\). Demnach enthält \(\mathfrak{H}\) gar kein Element, dessen Ordnung in \(n\) aufgeht, und das mit \(\mathfrak{Q} = \mathfrak{P}\) oder \(\mathfrak{Q} = \mathfrak{R}\) vertauschbar ist. Ist aber die Ordnung von \(\mathfrak{Q}\) gleich \(p\) oder \(p^2\), so ist \(n\) zu \(\vartheta(\mathfrak{Q})\) theilerfremd. Folglich hat \(\mathfrak{H}\) eine invariante Untergruppe der Ordnung \(n\).

Ist \(\lambda = 4\), so genügt es in der Regel zur Anwendung des Satzes I, dass \(n\) zu \(p^2-1\) theilerfremd ist. Eine Ausnahme bilden nur die beiden Fälle, wo \(\mathfrak{P}\) eine lineare Gruppe der Ordnung \(p^4\) ist, und wo \(\mathfrak{P}\) nicht commutativ ist, aber eine lineare Gruppe der Ordnung \(p^3\) enthält. Der weitere denkbare Ausnahmefall ist ausgeschlossen nach dem Satze des Hrn. \textsc{Young}, dass es keine Gruppe \(\mathfrak{P}\) giebt, die aus der Gruppe \(\mathfrak{S}\) der Ordnung \(p\) und der linearen Gruppe \(\frac{\mathfrak{P}}{\mathfrak{S}}\) der Ordnung \(p^3\) zusammengesetzt ist.

\selectlanguage{german}\frenchspacing
\UnitStart{F54}{1}{1902a. Gruppen des Grades p oder p+1}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1902, pp.~351–369}
\NFolio{F54}{351}\ChapTitle{Über Gruppen des Grades \(p\) oder \(p+1\).}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Ist der Grad einer transitiven Gruppe \(\mathfrak{H}\) eine Primzahl \(p\), so ist ihre Ordnung \(h = pq(np+1)\), wo \(q\) ein Theiler von \(p-1\) ist und \(np+1\) die Anzahl der verschiedenen in \(\mathfrak{H}\) enthaltenen Gruppen \(\mathfrak{P}\) der Ordnung \(p\) ist. Alle diese Untergruppen sind einander conjugirt, und die mit \(\mathfrak{P}\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{P}'\) der Ordnung \(pq\). Ist \(n = 0\), so ist \(\mathfrak{H}\) eine metacyklische Gruppe. Eine solche giebt es für jeden Divisor \(q\) von \(p-1\). Dieser Fall \(n = 0\) tritt stets ein, wenn \(q = 1\) ist, und, falls \(p = 4k+3\) ist, auch stets, wenn \(q = 2\) ist. Alle diese Ergebnisse verdankt man \textsc{Mathieu} (Liouv. Journ. sér. II, tome VI, 1861; Chap. IV).

Für jeden Werth von \(p\) giebt es ausser den metacyklischen Gruppen die alternirende Gruppe, wofür \(q = \frac{1}{2}(p-1)\), und die symmetrische Gruppe, wofür \(q = p-1\) ist. Ausserdem kennt man noch die folgenden transitiven Gruppen:
\[\begin{array}{ccccccccc} p & 7 & 11 & 13 & 17 & 23 & 31 & 31 & 73 \\ q & 3 & 5 & 3 & 2, 4, 8 & 11 & 3 & 5 & 3, 9 \\ n & 1 & 1, 13 & 11 & 7 & 1753 & 129 & 2081 & 1031 \end{array}\]
und allgemein, wenn \(s\) und \(t\) Primzahlen sind, \(t-1\) nicht durch \(s\) theilbar ist, und \(r = t^{s^{\mu}}\) gesetzt wird, und wenn
\[p = \frac{r^s-1}{r-1} = \frac{t^{s^{\mu+1}}-1}{t^{s^{\mu}}-1}\]
eine Primzahl ist,
\[h = p(r^s-r)(r^s-r^2)\cdots(r^s-r^{s-1})s^{\lambda}, \qquad q = s^{\lambda+1}. \qquad (\lambda = 0, 1, \cdots \mu)\]
Dass \(q = s^{\lambda+1}\) ist, folgt aus der identischen Congruenz
\[(x-1)(x-r)(x-r^2)\cdots(x-r^{s-1}) \equiv x^s-1 \pmod{p}.\]

So giebt es für jede Primzahl der Form \(p = 2^m+1\), wo \(m = 2^{\mu}\) ist, \(\mu+1\) Gruppen der Ordnungen \((2^{2m}-1)2^{m+\lambda}\), worin \(q = 2^{\lambda+1}\) und \(n = 2^{m-1}-1 = \frac{1}{2}(p-3)\) ist.

Dass es für \(p = 19\), 47 und 59 solche Gruppen nicht giebt, behauptet C. \textsc{Jordan} (C. R. tome 79, 1874, p. 1149).

\NFolio{F54}{352}In einer interessanten Arbeit \emph{Sur les groupes du degré \(p\) et de l'ordre \(p(p+1)\pi\), \(p\) étant un nombre premier, et \(\pi\) un diviseur de \(p-1\)} (Videnskabsselskabets Skrifter I. Mathematisk-naturv. Klasse 1897, No. 9) beschäftigt sich \textsc{Sylow} mit den Gruppen des Grades \(p\), für die \(n = 1\) ist, und findet, dass dieser Bedingung nur vier Gruppen genügen, die schon von \textsc{Galois} entdeckt sind:

I. \emph{Es giebt nur vier transitive Gruppen, deren Grad eine Primzahl \(p\) ist, und die \(p+1\) Untergruppen der Ordnung \(p\) enthalten, die alternirende und die symmetrische Gruppe des Grades 5, deren Ordnungen gleich 60 und 120 sind, und die beiden einfachen Gruppen der Grade 7 und 11, deren Ordnungen gleich 168 und 660 sind.}

Der Beweis dieses Satzes gelingt ihm aber nur unter der Voraussetzung, dass \(q = \frac{1}{2}(p-1)\) oder \(p-1\) ist. Die Substitutionen einer Gruppe \(\mathfrak{H}\) der Ordnung \(h = pq(p+1)\), die eins der \(p\) Symbole ungeändert lassen, bilden eine Gruppe \(\mathfrak{G}\) der Ordnung \(q(p+1)\). Die Eigenschaften der Gruppe \(\mathfrak{H}\) lassen sich leichter erkennen, wenn man sie durch die Permutationen nicht von \(p\), sondern von \(p+1\) Symbolen darstellt. Dabei macht die Construction der Gruppe \(\mathfrak{G}\) eine gewisse Schwierigkeit, die \textsc{Sylow} in folgender Art überwindet: der Gruppe \(\mathfrak{G}\) ordnet er eine ganz bestimmte Substitution \(J\) der \(p+1\) Symbole zu, die aus \(\frac{1}{2}(p+1)\) binären Cyklen besteht. Da die transitive Gruppe \(\mathfrak{G}\) keine Substitution der Ordnung \(p\) enthält, müssen alle Substitutionen von \(\mathfrak{G}\), die ein Symbol \(\alpha\) nicht ändern, noch ein bestimmtes anderes Symbol \(\beta\) ungeändert lassen. Dann ist \((\alpha, \beta)\) ein Cyklus von \(J\). Diese Substitution gehört der Gruppe \(\mathfrak{H}\) nicht an, aber \(\mathfrak{G}\) besteht aus allen Substitutionen von \(\mathfrak{H}\), die mit \(J\) vertauschbar sind. Transformirt man \(J\) mit den \(h\) Substitutionen von \(\mathfrak{H}\), so erhält man nur \(p\) verschiedene, conjugirte Substitutionen \(J,\penalty300  J_1,\penalty300  \cdots J_{p-1}\), die den \(p\) mit \(\mathfrak{G}\) conjugirten Gruppen \(\mathfrak{G},\penalty300  \mathfrak{G}_1,\penalty300  \cdots \mathfrak{G}_{p-1}\) entsprechen.

Ist in der Ordnung \(h = pq(np+1)\) einer Gruppe \(\mathfrak{H}\) des Grades \(p\) die Zahl \(n > 0\), so ist \(\mathfrak{H}\) entweder eine einfache Gruppe, oder sie ist zusammengesetzt aus einer cyklischen Gruppe \(\frac{\mathfrak{H}}{\mathfrak{H}'}\) der Ordnung \(\frac{q}{q'}\), wo \(q'\) ein Theiler von \(q\) ist, und einer einfachen Gruppe \(\mathfrak{H}'\) der Ordnung \(pq'(np+1)\), die von den \(np+1\) in \(\mathfrak{H}\) enthaltenen Gruppen \(\mathfrak{P}\) der Ordnung \(p\) erzeugt wird (\textsc{Sylow}, Math. Ann. Bd. 5). Ist \(p-1 = q'r'\), so enthält \(\mathfrak{H}'\) eine Substitution \(Q'\), die aus \(r'\) Cyklen der Ordnung \(q'\) besteht. Da \(\mathfrak{H}'\) als einfache Gruppe keine ungerade Substitution enthält, so muss \(r'\) gerade sein.

Die Versuche, die \textsc{Sylow} in § 3 seiner Arbeit macht, um zu beweisen, dass in dem Falle \(2q < p-1\) nicht \(n = 1\) sein kann, führten nicht zum Ziele. Wie er aber besonders hervorhebt, ist dann die \NFolio{F54}{353}Gruppe \(\mathfrak{G}\) des Grades \(p-1\) intransitiv. Daher wird diese Lücke durch den wichtigen Satz ausgefüllt, den drei Jahre später \textsc{Burnside} (Proc. of the London Math. Soc. vol. 23\Sic{f507}, p. 174) mit Hülfe der Gruppencharaktere erhalten hat:

\emph{Jede transitive Gruppe von Primzahlgrade, die nicht metacyklisch ist, ist zweifach transitiv.}

Ist also \(n > 0\), so ist \(h = pq(np+1)\) durch \(p(p-1) = pqr\) theilbar, also \(np+1\) durch \(r\), und falls \(q' < q\) ist, auch durch \(r'\). Mithin ist \(n \equiv -1 \pmod{r}\) und sogar \(\pmod{r'}\). Beiläufig folgt daraus, dass \(n\) immer ungerade ist.

Für den von \textsc{Sylow} aufgestellten Satz will ich hier (\Go{de-F54-s5}{§ 5}) einen neuen Beweis entwickeln, bei dem die Verwendung von Substitutionen, die der Gruppe \(\mathfrak{H}\) nicht angehören, vermieden wird. Statt dessen werden neben den Substitutionen der Ordnung 2, die auch \textsc{Sylow} gebraucht hat, die der Ordnung 3 in der ausgiebigsten Weise benutzt. Zugleich gebe ich dem Beweise dadurch eine andere Wendung, dass ich den Satz I mit allgemeineren Sätzen verknüpfe, die auch für sich ein gewisses Interesse beanspruchen dürften.

Für jede Primzahl \(p\) giebt es eine transitive Gruppe \(\mathfrak{H}\) des Grades \(p+1\) und der Ordnung \(\frac{1}{2}p(p^2-1)\). Ist \(p > 3\), so ist sie einfach. In den speciellen Untersuchungen über die Gruppen der Grade 6, 12 und 14 hat sich gezeigt, dass es nicht mehr als eine solche Gruppe giebt. Für \(p = 7\) aber giebt es zwei, von denen jedoch nur die eine einfach, die andere aber auflösbar ist. Ich beweise hier allgemein:

II. \emph{Ist \(p\) eine Primzahl, so giebt es nicht mehr als eine transitive Gruppe des Grades \(p+1\) und der Ordnung \(\frac{1}{2}p(p^2-1)\). Nur für \(p = 7\) giebt es zwei solche Gruppen.}

Ich benutze die Gelegenheit, auf folgenden Satz aufmerksam zu machen, den \textsc{Cauchy} (Compt. Rend. tome 21, p. 1200) ausgesprochen, aber nicht bewiesen hat:

Ist \(gn\) die Ordnung einer primitiven, aber nur einfach transitiven Gruppe des Grades \(n\), so ist \(g\) die Ordnung einer Gruppe, deren Grad ein echter Theiler von \(n-1\) ist.

\textsc{Miller} hat, \emph{On the Primitive Substitution Groups of Degree Sixteen,} American Journ. of Math. vol. 20, p. 234, vier primitive Gruppen des Grades \(n = 16\) gefunden, wofür \(g = 18\), 36, 36 und 72 ist. Es giebt aber keine Gruppe des Grades 3 oder 5, deren Ordnung eine durch 9 theilbare Zahl \(g\) ist. Demnach ist jene Behauptung nicht allgemein richtig. \textsc{Cauchy} folgert daraus:

\emph{Ist \(p\) eine Primzahl, so ist jede primitive Gruppe des Grades \(p+1\) zweifach transitiv.}

Dies hat sich für die Primzahlen bis \(p = 13\) bestätigt.

\NFolio{F54}{354}\Head{\SecMark{F54-s1}{§ 1}§ 1.}
Die Gruppe \(\mathfrak{H}\) der Ordnung \(h = pq(p+1)\), wo \(2q = p-1\) ist, lasse sich als transitive Gruppe von Permutationen der \(p+1\) Symbole\FA{q-F54-1-1}
\[\infty, 0, 1, \cdots p-1 \pmod{p} \tag{1.}\]
darstellen. Die Primzahl \(p\) ist im Folgenden der Modul bei allen Congruenzen, bei denen nicht ausdrücklich ein anderer Modul angegeben ist. Die Permutationen von \(\mathfrak{H}\), die das Symbol \(\infty\) nicht ändern, bilden eine Gruppe \(\mathfrak{P}'\) der Ordnung \(pq\), die keine invariante Unterguppe\Sic{f508} von \(\mathfrak{H}\) enthält. Da \(q < p\) ist, so enthält \(\mathfrak{P}'\) nur eine Gruppe \(\mathfrak{P}\) der Ordnung \(p\). Diese möge aus den Potenzen der Substitution
\[P = (\infty)(0, 1, \cdots p-1) \qquad \text{oder} \qquad \eta \equiv \xi+1 \tag{2.}\]
bestehen. Demnach enthält \(\mathfrak{H}\) \(p+1\) Gruppen der Ordnung \(p\), und \(\mathfrak{P}'\) besteht aus allen mit \(\mathfrak{P}\) vertauschbaren Substitutionen von \(\mathfrak{H}\). Die Substitutionen von \(\mathfrak{P}'\), die das Symbol 0 nicht ändern, also die Substitutionen von \(\mathfrak{H}\), welche 0 und \(\infty\) ungeändert lassen, bilden eine cyklische Gruppe \(\mathfrak{Q}\) der Ordnung \(q\). Sie besteht aus den Potenzen der Substitution
\[Q = (\infty)(0)(1, \gamma^2, \gamma^4, \cdots \gamma^{p-3})(\gamma, \gamma^3, \gamma^5, \cdots \gamma^{p-2}) \qquad \text{oder} \qquad \eta \equiv \gamma^2\xi, \tag{3.}\]
wo \(\gamma\) eine primitive Wurzel der Primzahl \(p\) ist. Ausser der identischen Substitution \(E\) enthält \(\mathfrak{H}\) keine, die mehr als zwei Symbole ungeändert lässt.

Da die Gruppe \(\mathfrak{H}\) zweifach transitiv ist, so enthält sie eine Substitution \(R\) der Ordnung 2, worin der Cyklus \((0, \infty)\) vorkommt. Diese ist mit \(\mathfrak{Q}\) vertauschbar, es ist\FA{q-F54-1-4}
\[R^{-1}\mathfrak{Q}R = \mathfrak{Q}, \qquad R^{-1}QR = Q^n. \tag{4.}\]
Diese Relation bleibt ungeändert, wenn man \(R\) durch \(R' = RQ^{\varkappa}\) und \(Q\) durch \(Q' = Q^{\lambda}\) ersetzt, die Zahl \(n \pmod{q}\) ist daher nur von der Constitution der Gruppe \(\mathfrak{H}\) abhängig. Transformirt man jene Gleichung noch einmal mit \(R\), so erhält man, weil \(R^2 = E\) ist,
\[n^2 \equiv 1 \pmod{q}. \tag{5.}\]
Der Beweis des Satzes II gestaltet sich sehr verschieden, je nachdem \(p \equiv 1\) oder \(3 \pmod{4}\) ist.

\Head{\SecMark{F54-s2}{§ 2. p = 4k+1}§ 2. \(p = 4k+1\).}
Die Gruppe \(\mathfrak{H}\) enthält eine und nur eine Substitution der Ordnung 2, die 0 und \(\infty\) ungeändert lässt, nämlich \(Q^{\frac{1}{2}q}\), demnach, da sie zweifach transitiv ist, \(\frac{1}{2}p(p+1)\) Substitutionen der Ordnung 2, die \NFolio{F54}{355}zwei Symbole nicht ändern. Diese sind einander conjugirt und enthalten jede \(q\), also zusammen \(\frac{1}{2}p(p+1)q\) binäre Cyklen.

Sind \(R\) und \(R'\) zwei Substitutionen, worin der Cyklus \((0, \infty)\) vorkommt, so lässt \(R'R^{-1}\) die Symbole \(0\) und \(\infty\) ungeändert, ist also eine Substitution \(Q^{\varkappa}\) der Gruppe \(\mathfrak{Q}\). Der Cyklus \((0, \infty)\) kommt daher in genau \(q\) verschiedenen Substitutionen \(RQ^{\varkappa}\) vor, und ebenso jeder andere binäre Cyklus \((\alpha, \beta)\). Folglich enthalten alle Substitutionen von \(\mathfrak{H}\) zusammen nur \(\frac{1}{2}p(p+1)q\) binäre Cyklen. Mithin enthält \(\mathfrak{H}\) nicht mehr als \(\frac{1}{2}p(p+1)\) Substitutionen der Ordnung 2, jede von ihnen lässt zwei Symbole ungeändert, und jede Substitution von \(\mathfrak{H}\), die einen binären Cyklus enthält, hat die Ordnung 2, z. B. die Substitution \(RQ\). Daher ist\FA{q-F54-2-1}
\[R^{-1}QR = Q^{-1}, \tag{1.}\]
oder die in der Formel \Go{de-q-F54-1-4}{(4.)}, \Go{de-F54-s1}{§ 1} auftretende invariante Zahl \(n\) ist gleich \(-1\).

Da die Substitution \(R\) zwei Symbole \(\varkappa, \lambda\) nicht ändert, so transformirt sie jeden der beiden Cyklen von \(Q\) in sich. Sie vertauscht daher \(1\) mit einem quadratischen Reste, \(1,\penalty300  \gamma^2,\penalty300  \cdots \gamma^{p-3}\). Nun kann man aber \(R\) durch \(RQ^{\varkappa}\) ersetzen und dadurch bewirken, dass dieser andere Rest ein vorgeschriebener wird, etwa \(-1\). Erst dadurch ist \(R\) vollständig bestimmt. Sie ersetzt der Relation \Go{de-q-F54-2-1}{(1.)} zufolge jeden Rest \(\alpha\) durch \(-\frac{1}{\alpha}\), und wenn sie einen bestimmten Nichtrest \(\beta'\) durch \(-\frac{\varrho}{\beta'}\) ersetzt, so ersetzt sie jeden Nichtrest \(\beta\) durch \(-\frac{\varrho}{\beta}\), wo \(\varrho\) ein bestimmter Rest ist.

Die Substitution \(S = RP\) enthält den ternären Cyklus \((0,\penalty300  \infty,\penalty300  1)\). Daher lässt \(S^3\) drei und folglich, weil keine Substitution von \(\mathfrak{H}\) weniger als \(p-1\) Symbole versetzt, alle Symbole ungeändert. Jeder Cyklus von \(S\) hat mithin die Ordnung 3 oder 1. Da \(-1\) ein Rest ist, so giebt es unter den Zahlen \(2,\penalty300  3,\penalty300  \cdots p-2\) einen Nichtrest \(\alpha-1\), dem ein Rest \(\alpha\) folgt. Dann findet sich in \(S\) der Cyklus
\[\left(\alpha, \quad \frac{\alpha-1}{\alpha}, \quad -\frac{(\varrho-1)\alpha+1}{\alpha-1}\right).\]
Die Substitution \(S^{-1} = P^{-1}R\) führt \(\alpha\) in \(-\frac{\varrho}{\alpha-1}\) über. Mithin ist \((\varrho-1)\alpha+1 \equiv \varrho\) und folglich \(\varrho \equiv 1\). Daher ersetzt \(R\) jeden Index \(\xi\) durch \(\eta \equiv -\frac{1}{\xi}\).

\Head{\SecMark{F54-s3}{§ 3. p = 4k+3}§ 3.}
\Head{\(p = 4k+3\).}
Dasselbe gilt für \(p = 4k+3\), aber mit einer Ausnahme, und die Herleitung ist eben darum etwas umständlicher. Da \(q = 2k+1\) ungerade ist, so enthält \(\mathfrak{Q}\) keine Substitution der Ordnung 2. Jede solche \NFolio{F54}{356}Substitution \(R\) versetzt daher alle Symbole. Die Substitution \(R\), die der Bedingung\FA{q-F54-3-1}
\[R^{-1}QR = Q^n \tag{1.}\]
genügt, kann mithin nicht jeden Cyklus von \(Q\) in sich transformiren, da die Anzahl \(q\) der Symbole eines Cyklus ungerade ist und demnach mindestens eins dieser Symbole nicht von \(R\) versetzt würde. Daher vertauscht \(R\) die Symbole des einen Cyklus von \(Q\) mit denen des anderen. Ersetzt \(R\) den Rest \(1\) durch den Nichtrest \(-\varrho \equiv -\gamma^{2\lambda}\), so ersetzt \(R\) der Relation \Go{de-q-F54-3-1}{(1.)} zufolge jeden Rest \(\alpha\) durch den Nichtrest \(-\varrho\alpha^n \equiv \beta\).

Da \(n-1\), \(n+1\) und \(q\) theilerfremd sind, so kann man die Zahlen \(\mu\) und \(\nu\) so bestimmen, dass \(\mu(n-1)+\nu(n+1) \equiv \lambda \pmod{q}\) ist. Ist dann \(\varkappa \equiv -\mu(n-1)\), so ist \(\varkappa+\lambda \equiv \nu(n+1)\) und mithin, weil \(n^2 \equiv 1 \pmod{q}\) ist,
\[\varkappa(n+1) \equiv 0, \qquad (\varkappa+\lambda)(n-1) \equiv 0 \pmod{q}.\]
Ist also \(R' = RQ^{\varkappa}\), so ist \(R'^2 = (R^{-1}Q^{\varkappa}R)Q^{\varkappa} = Q^{(n+1)\varkappa} = E\). Folglich kann man \(R\) durch \(R'\) ersetzen. Dann geht \(\varrho\) in \(\varrho' = \gamma^{2(\varkappa+\lambda)}\) über, genügt also der Congruenz \(\varrho'^{n-1} \equiv 1\). Wir denken uns \(R\) von vorn herein so gewählt, dass \(\varrho^n \equiv \varrho\) ist. Aus \(-\beta \equiv \varrho\alpha^n\) folgt dann \((-\beta)^n \equiv \varrho^n\alpha^{n^2} \equiv \varrho\alpha\), weil \(\alpha^q \equiv 1\) und \(n^2 \equiv 1 \pmod{q}\) ist. Daher besteht \(R\) aus \(\frac{1}{2}(p+1)\) binären Cyklen der Form
\[R: \quad (0, \infty), \quad (\alpha, -\varrho\alpha^n), \quad (\beta, \varrho^{-1}(-\beta)^n),\]
wo \(\alpha\) die \(q\) Reste, \(\beta\) die \(q\) Nichtreste durchläuft. Ist nun \(Q'\) die Potenz von \(Q\), die jedes Symbol mit \(\varrho^{-1}\) multiplicirt, also die Substitution \(\eta \equiv \varrho^{-1}\xi\), so enthält die Substitution
\[S = RQ'P\]
den ternären Cyklus \((0,\penalty300  \infty,\penalty300  1)\) und folglich lauter Cyklen der Ordnung 3 oder 1. Ich unterscheide nun, ob \(\varrho-1\) Rest, Nichtrest oder Null ist.

Ist \(\varrho-1 = \sigma\) Rest, so enthält \(S\) den Cyklus
\[(\varrho, \quad -\sigma, \quad 1+\varrho^{-2}\sigma^n),\]
und da \(\varrho\) durch \(S^{-1}\) in \(-\varrho^2\sigma^n\) übergeführt wird, so ist
\[(\varrho^2+\varrho^{-2})\sigma^n \equiv -1.\]

Durch Betrachtung des Cyklus
\[(\varrho^{-1}, \quad \varrho^{-1}\sigma, \quad 1-\varrho^{-1}\sigma^n),\]
der auch in 3 Cyklen der Ordnung 1 zerfallen kann, erhält man in derselben Weise
\[2\sigma^n \equiv \varrho.\]
Eliminirt man \(\sigma^n\), so findet man nach Aufhebung des Factors \(\varrho+1\)
\[\varrho^3-\varrho^2+\varrho+1 \equiv 0, \qquad 1-\varrho \equiv -\varrho^2\sigma.\text{\Sic{f509}}\] \NFolio{F54}{357}Demnach enthält \(S\) den Cyklus
\[(-\varrho, \quad -\varrho\sigma, \quad 1+\varrho^{-1}\sigma^n),\]
und mithin ist
\[(\varrho^4+\varrho^{-1})\sigma^n \equiv -1, \qquad \varrho^5 \equiv -3.\]
Eliminirt man \(\varrho\), so erhält man \(p = 7\), \(\varrho \equiv 2\), demnach
\[R = (0, \infty)(1, -2)(2, -4)(4, -1), \tag{2.}\]
und weil \(\varrho^{n-1} \equiv 1\) ist, \(n \equiv 1 \pmod{q}\), also \(QR = RQ\).

Die aus den Potenzen der Substitution
\[P = (\infty)(0, 1, 2, \cdots p-1)\]
gebildete Gruppe \(\mathfrak{P}\) erzeugt mit den beiden Substitutionen
\[\begin{gathered} Q = (0)(\infty)(1, \gamma^2, \cdots \gamma^{p-3})(-1, -\gamma^2, \cdots -\gamma^{p-3}) \\ R: \quad (0, \infty), \quad (\alpha, -\varrho\alpha^n), \quad (\beta, \varrho^{-1}(-\beta)^n) \end{gathered}\]
eine Gruppe, deren Ordnung durch \(pq\) theilbar ist. Sie enthält zwei verschiedene Gruppen \(\mathfrak{P}\) und \(R^{-1}\mathfrak{P}R\) der Ordnung \(p\), also mindestens \(p+1\) solche Gruppen. Daher erzeugen \(\mathfrak{P},\penalty300  Q,\penalty300  R\) die Gruppe \(\mathfrak{H}\), falls eine solche existirt.

Ersetzt man in der erhaltenen Darstellung von \(\mathfrak{H}\) überall \(\lambda\) durch \(-\lambda\), so erhält man eine mit \(\mathfrak{H}\) isomorphe Gruppe \(\mathfrak{H}'\). Dadurch geht aber \(P\) in
\[(\infty)(0, -1, -2, \cdots -p+1) = P^{-1}\]
über, es bleibt also \(\mathfrak{P}\) und ebenso \(Q\) ungeändert, während \(R\), wenn man die Zeichen \(-\alpha\) und \(-\beta\) durch \(\beta\) und \(\alpha\) ersetzt, in
\[R': \quad (0, \infty), \quad (\beta, \varrho(-\beta)^n), \quad (\alpha, -\varrho^{-1}\alpha^n)\]
übergeht. Diese Gruppe \(\mathfrak{H}'\) unterscheidet sich also von \(\mathfrak{H}\) nur dadurch, dass \(\varrho\) durch \(\varrho^{-1}\) ersetzt ist. Ist aber \(\varrho-1\) Rest, so ist \(\varrho^{-1}-1 = -\varrho^{-1}(\varrho-1)\) Nichtrest.

Der Fall, wo \(\varrho-1\) Nichtrest ist, geht aus dem eben behandelten hervor, indem man \(\varrho\) durch \(\varrho^{-1}\) ersetzt, und führt zu einer mit \(\mathfrak{H}\) isomorphen Gruppe \(\mathfrak{H}'\).

Sei endlich \(\varrho = 1\). Unter \(n\) kann man eine zwischen \(0\) und \(q\) liegende Zahl verstehen. Ist \(n\) gerade, so ersetze man \(n\) durch \(n-q\). Dann ist \(n\) eine zwischen \(-q\) und \(+q\) liegende ungerade Zahl. Demnach ist \(n^2 \equiv 1 \pmod{p-1}\) und
\[R = (0, \infty), \quad (\xi, -\xi^n),\]
da man zwischen Resten und Nichtresten nicht mehr zu unterscheiden braucht. Die Substitution \(S = RP\) enthält den Cyklus \((0,\penalty300  \infty,\penalty300  1)\) und demnach, falls \(\xi\) von \(0\) und \(1\) verschieden ist, den Cyklus
\[(\xi, \quad 1-\xi^n, \quad 1-(1-\xi^n)^n),\] \NFolio{F54}{358}und da \(\xi\) durch \(S^{-1}\) in \((1-\xi)^n\) übergeführt wird, so ist
\[(1-\xi)^n+(1-\xi^n)^n \equiv 1\]
für alle Werthe von \(\xi\) ausser \(0\) und \(1\). Der Congruenz \(\xi^n \equiv \xi\) genügt also ausser \(0\) und \(1\) nur ein solcher Werth, für den \(2(1-\xi)^n \equiv 1\) ist, oder wenn man auf die \(n\)\textsuperscript{te} Potenz erhebt, \(2^n(1-\xi) \equiv 1\). Weil mithin die Congruenz \(\xi^{n-1} \equiv 1\) nur zwei Wurzeln hat, so ist der grösste gemeinsame Theiler von \(n-1\) und \(p-1\) gleich \(2\), folglich ist \(n-1\) zu \(q\) theilerfremd, und da \((n-1)(n+1)\) durch \(q\) theilbar ist, so ist \(n \equiv -1 \pmod{q}\), und demnach ist \(R\) die Substitution \(\eta \equiv -\frac{1}{\xi}\).

\Head{\SecMark{F54-s4}{§ 4}§ 4.}
Sieht man von dem nur für \(p = 7\) möglichen Ausnahmefalle ab, wo \(n = 1\) ist, so ist stets \(n = -1\), und \(\mathfrak{H}\) enthält eine Substitution \(R\), die \(\xi\) in \(\eta \equiv -\frac{1}{\xi}\) verwandelt, und eine Substitution \(P\), die \(\xi\) in \(\eta \equiv \xi+1\) überführt. Aus diesen beiden aber lassen sich alle Substitutionen\FA{q-F54-4-1}
\[\eta \equiv \frac{\gamma+\delta\xi}{\alpha+\beta\xi}, \qquad \alpha\delta-\beta\gamma \equiv 1 \tag{1.}\]
zusammensetzen. Da diese eine Gruppe des Grades \(p+1\) und der Ordnung \(\frac{1}{2}p(p^2-1)\) bilden, so muss sie mit \(\mathfrak{H}\) übereinstimmen.

Eine und zwar höchstens eine davon verschiedene Gruppe kann es nur für \(p = 7\) geben, und giebt es wirklich:

In einem \textsc{Galois}'schen Felde der Ordnung \(p^m\) bilden die Substitutionen \(\eta = \alpha\xi+\beta\) eine Gruppe der Ordnung \(p^m(p^m-1)\). Ist \(m = cd\), so bilden allgemeiner, wie a. a. O. \textsc{Mathieu} gefunden hat, die Substitutionen\FA{q-F54-4-2}
\[\eta = \alpha\xi^{p^{cn}}+\beta \qquad (n = 0, 1, \cdots d-1) \tag{2.}\]
eine Gruppe \(\mathfrak{H}\) des Grades \(p^m\) und der Ordnung \(p^m(p^m-1)d\). Sie hat eine invariante Untergruppe der Ordnung \(p^m(p^m-1)\) und eine darin enthaltene invariante Untergruppe der Ordnung \(p^m\). Letztere ist eine elementare Gruppe, d. h. eine commutative Gruppe, deren Elemente alle die Ordnung \(p\) haben. Allgemeiner nenne ich eine Gruppe \emph{elementar}, wenn sie keine \emph{charakteristische} Untergruppe hat, wenn sie also das directe Product von mehreren isomorphen einfachen Gruppen ist.

Sei \(p = 2\) und \(2^m-1\) eine Primzahl, die ich jetzt wieder mit \(p\) bezeichnen will. Dann ist \(m\) eine Primzahl, die nach dem \textsc{Fermat}'schen Satze in \(p-1\) aufgeht, und \(\mathfrak{H}\) eine Gruppe des Grades \(p+1\) und der Ordnung \(p(p+1)q\), wo \(q = 1\) oder \(m\) ist.

Ist \(q = m = 3\), so ist \(2q = p-1\). Die Gruppe \(\mathfrak{H}\) der Ordnung 168 enthält eine Substitution \(Q\) der Ordnung 3, \(\eta = \xi^2\), die zwei Symbole \NFolio{F54}{359}0 und 1 nicht ändert, und eine damit vertauschbare Substitution \(R\) der Ordnung 2, \(\eta = \xi + 1\).

Man erhält diese Gruppe \(\mathfrak{H}\) auch als Untergruppe der \Sperr{vollständigen linearen Gruppe} \(\mathfrak{L}\) des Grades \(2^3\) und der Ordnung \(2^3(2^3-1)(2^3-2)(2^3-2^2)\). Diese enthält eine invariante Untergruppe \(\mathfrak{M}\) der Ordnung 8. Die Substitutionen von \(\mathfrak{L}\), die ein Symbol ungeändert lassen, bilden die einfache Gruppe \(\mathfrak{G}\) der Ordnung 168, dargestellt als Gruppe des Grades 7. Ist \(\mathfrak{P}'\) eine darin enthaltene Gruppe der Ordnung \(pq = 7\ldotp 3\), so ist \(\mathfrak{H} = \mathfrak{M}\mathfrak{P}'\) die auflösbare Gruppe der Ordnung 168. Die transitiven Gruppen \(\mathfrak{G}\) und \(\mathfrak{H}\) des Grades 8 und der Ordnung 168 sind also beide in \(\mathfrak{L}\) enthalten.

Die beiden isomorphen Gruppen \(\mathfrak{H}\) und \(\mathfrak{H}'\) erzeugen, weil
\[\begin{aligned} R &= (0, \infty)(1, -2)(2, -4)(4, -1), &\qquad Q &= (1, 2, 4)(-1, -2, -4) \\ R' &= (0, \infty)(1, -4)(2, -1)(4, -2), &\qquad R'RQ &= (1, 4, 2) \end{aligned}\]
ist, die alternirende Gruppe des Grades 8, können aber nur durch deren äusseren, nicht durch einen inneren Automorphismus in einander übergeführt werden.

Ich erwähne noch einige Folgerungen aus dem Satze II:

III. \emph{Ist \(p\) eine Primzahl \(> 3\), so giebt es eine und nur eine einfache Gruppe der Ordnung \(\frac{1}{2}\, p(p^2-1)\).}

Denn eine solche Gruppe \(\mathfrak{H}\) enthält \(p+1\) conjugirte Gruppen der Ordnung \(p\), kann daher als transitive Gruppe des Grades \(p+1\) dargestellt werden, und ist folglich die Gruppe \Go{de-q-F54-4-1}{(1.)}, die einfach ist, wenn \(p > 3\) ist.

IV. \emph{Ist \(p\) eine Primzahl, so giebt es nicht mehr als eine transitive Gruppe des Grades \(p+1\) und der Ordnung \(p(p^2-1)\).}

Denn eine solche Gruppe \(\mathfrak{G}\) enthält eine mit \(\mathfrak{P}\) vertauschbare Substitution
\[Q = (\infty)(0)(1, \gamma, \gamma^2, \cdots \gamma^{p-2}), \qquad \text{oder} \qquad \eta \equiv \gamma\xi\]
der Ordnung \(p-1\), die ungerade ist. Die geraden Substitutionen von \(\mathfrak{G}\) bilden daher eine Gruppe \(\mathfrak{H}\) des Grades \(p+1\) und der Ordnung \(\frac{1}{2}\, p(p^2-1)\). Diese enthält die mit \(R\) und \(P\) bezeichneten Substitutionen \(\eta \equiv -\frac{1}{\xi}\) und \(\eta \equiv \xi + 1\). Die Substitutionen \(P\), \(Q\), \(R\) erzeugen die Gruppe der linearen Substitutionen\FA{q-F54-4-3}
\[\eta \equiv \frac{\gamma + \delta\xi}{\alpha + \beta\xi} \tag{3.}\]
der Ordnung \(p(p^2-1)\).

Ist \(p = 7\), so kann \(\mathfrak{H}\) nicht die auflösbare Gruppe der Ordnung 168 sein. Denn ist
\[Q = (1, -4, 2, -1, 4, -2), \qquad R = (0, \infty)(1, -2)(2, -4)(4, -1),\] \NFolio{F54}{360}so ist
\[RQ = (0, \infty)(1, 4, 2), \qquad (RQ)^3 = (0, \infty),\text{\Sic{f510}}\]
und folglich erzeugen \(\mathfrak{H}\) und \(Q\) die symmetrische Gruppe des Grades 8.

\Head{\SecMark{F54-s5}{§ 5}§ 5.}
Aus dem Satze II ergiebt sich leicht der von \textsc{Sylow} aufgestellte Satz I. Die Ordnung einer transitiven Gruppe \(\mathfrak{H}\) des Grades \(p\) ist \(h = pq(np+1)\), wo \(q\) ein Theiler von \(p-1 = qr\) ist und \(n \equiv -1 \pmod{r}\) ist. Ist also \(n = 1\), so ist \(r = 1\) oder 2 und \(q = p-1\) oder \(\frac{1}{2}(p-1)\). Im ersten Falle ist \(\mathfrak{H}\) zusammengesetzt, weil die Permutationen der Ordnung \(p-1\) ungerade sind. In beiden Fällen enthält \(\mathfrak{H}\) eine einfache Gruppe \(\mathfrak{H}'\) des Grades \(p\) und der Ordnung \(pq'(p+1)\), wo \(q'\) ein Theiler von \(q\), aber nicht gleich \(p-1\) ist. Wie eben gezeigt, sind für \(q'\) andere Werthe als \(p-1\) oder \(\frac{1}{2}(p-1)\) nicht zulässig. Daher ist \(q' = \frac{1}{2}(p-1)\), und folglich ist \(\mathfrak{H}'\) die Gruppe \Go{de-q-F54-4-1}{(1.)}, \Go{de-F54-s4}{§ 4}. Als Gruppe des Grades \(p\) lässt sich diese aber nach \textsc{Galois} nur darstellen, wenn \(p = 5, 7\) oder 11 ist.

Ist \(2q = p-1\), so enthält eine Gruppe \(\mathfrak{H}\) der Ordnung \(h = pq(p+1)\) und des Grades \(p+1\) eine Substitution \(P\) der Ordnung \(p\), deren Potenzen eine Gruppe \(\mathfrak{P}\) bilden, eine mit \(\mathfrak{P}\) vertauschbare Substitution \(Q\) der Ordnung \(q\) und eine Substitution \(R\), die den Bedingungen
\[R^{-1}QR = Q^{-1}, \qquad R^2 = E, \qquad (RP)^3 = E\]
genügt. Lässt sich nun \(\mathfrak{H}\) auch als transitive Gruppe von Permutationen der \(p\) Symbole
\[0, 1, \cdots \; p-1 \pmod{p} \tag{1.}\]
darstellen, so sei
\[P = (0, 1, \cdots p-1), \qquad Q = (0)(1, \gamma^2, \cdots \gamma^{p-3})(\gamma, \gamma^3, \cdots \gamma^{p-2}). \tag{2.}\]

Ist \(p = 4k+3\), also \(q\) ungerade, so kann \(R\) nicht die beiden Cyklen von \(Q\) in einander transformiren. Sonst würde \(R\) aus \(q\) binären Cyklen bestehen, also ungerade sein. Daher transformirt \(R\) jeden der beiden Cyklen von \(Q\) in sich, besteht also aus Cyklen der Form
\[R: \quad (0), \quad \left(\alpha, \frac{\varrho}{\alpha}\right), \quad \left(\beta, \frac{\sigma}{\beta}\right), \tag{3.}\]
wo \(\alpha\) die \(q\) Reste, \(\beta\) die \(q\) Nichtreste durchläuft, und wo \(\varrho\) und \(\sigma\) zwei bestimmte Reste sind. Die Substitution \(S = RP\) der Ordnung 3 enthält den Cyklus \((0,\penalty300  1,\penalty300  \varrho+1)\), während 0 von \(S^{-1}\) in \(-\sigma\) verwandelt wird. Daher ist
\[\varrho + \sigma + 1 \equiv 0. \tag{4.}\] \NFolio{F54}{361}Es kann aber nicht \(\varrho \equiv \sigma \equiv -\frac{1}{2}\) sein. Sonst würde \(R\)\Sic{f511} den Cyklus \((\frac{1}{4},\penalty300  -1,\penalty300  \frac{3}{2})\) enthalten und \(\frac{3}{2}\) in \(\frac{2}{3} \equiv \frac{1}{4}\) überführen, während \(p = 4k+3\) ist.

Ist \(q = p-1\), so enthält die Gruppe \(\mathfrak{H}\) der Ordnung \(h = pq(p+1)\) eine invariante Untergruppe \(\mathfrak{H}'\) der Ordnung \(\frac{1}{2}h\), aber keine andere. Die mit \(\mathfrak{P}\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{P}'\) der Ordnung \(pq\). Da diese keine invariante Untergruppe von \(\mathfrak{H}\) enthält, so lässt sich \(\mathfrak{H}\) als transitive Gruppe des Grades \(p+1\) darstellen, und mithin ist \(\mathfrak{H}\) die Gruppe \Go{de-q-F54-4-3}{(3.)} \Go{de-F54-s4}{§ 4}. Sind \(Q'\) und \(R\) die Substitutionen \(\eta \equiv \gamma\xi\) und \(\eta \equiv -\frac{1}{\xi}\) des Grades \(p+1\), so ist \(R^{-1}Q'R = Q'^{-1}\).

Nun ist leicht zu beweisen, dass sich \(\mathfrak{H}\) für \(p = 7\) oder 11 nicht als Gruppe des Grades \(p\) darstellen lässt. Denn sonst ist bei der Darstellung durch \(p\) Symbole
\[Q' = (0)(1, \gamma, \gamma^2, \cdots \gamma^{p-2})\]
und folglich
\[R = (0), \quad \left(\xi, \; \frac{\varrho}{\xi}\right),\]
während eben gezeigt ist, dass der Factor \(\varrho\) nicht für Reste und Nichtreste derselbe sein kann.

\Head{\SecMark{F54-s6}{§ 6}§ 6.}
Der Vollständigkeit halber will ich auch den eben benutzten Satz von \textsc{Galois} auf dem hier eingeschlagenen Wege herleiten. Ist \(p = 4k+3\), so mögen \(P\), \(Q\), \(R\) und \(S = RP\) dieselben Substitutionen von \(p\) Symbolen bedeuten, wie im vorigen Paragraphen. Die Gruppe \(\mathfrak{H}\) der Ordnung \(\frac{1}{2}p(p^2-1)\) und des Grades \(p\) wird von \(\mathfrak{P}\), \(Q\), \(R\) erzeugt. Ersetzt man überall \(\xi\) durch \(-\xi\), so erhält man eine isomorphe Gruppe, \(\mathfrak{P}\) und \(Q\) bleiben ungeändert, in \(R\) vertauschen sich \(\varrho\) und \(\sigma\). Da \(\sigma\) von \(\varrho\) verschieden ist, so kann man sich auf den Fall beschränken, wo \(\sigma - \varrho\) Rest ist. Da
\[\varrho + \sigma + 1 \equiv 0\]
ist, so enthält \(S = RP\) den ternären Cyklus
\[\left(\frac{\varrho}{\sigma}, \quad -\varrho, \quad \frac{\varrho - \sigma}{\varrho}\right)\]
und führt das letzte Symbol in
\[\frac{\varrho\sigma}{\varrho - \sigma} + 1 \equiv \frac{\varrho}{\sigma}\]
über. Daher ist
\[(\sigma - \varrho)^2 \equiv \varrho\sigma^2.\]

1. Ist 2 Rest, so enthält \(S\) den Cyklus
\[(-2\sigma, \quad \frac{1}{2}, \quad \varrho - \sigma)\] \NFolio{F54}{362}und führt \(\varrho - \sigma\) in
\[\frac{\sigma}{\varrho - \sigma} + 1 \equiv -2\sigma \equiv \varrho - \sigma + 1\]
über. Daher ist
\[\begin{aligned} (\sigma - \varrho)^2 &\equiv \sigma, &\qquad \varrho\sigma &\equiv 1, \\ 4\varrho^2 + 5\varrho + 2 &\equiv 0, &\qquad \varrho^2 + \varrho + 1 &\equiv 0, \end{aligned}\]
und mithin \(\varrho \equiv 2\), \(\sigma \equiv -3\), \(p = 7\).

2. Ist 2 Nichtrest, so enthält \(S\) den Cyklus
\[(-2\varrho, \quad \frac{1}{2}, \quad \sigma - \varrho)\]
und führt \(\sigma - \varrho\) in
\[\frac{\varrho}{\sigma - \varrho} + 1 \equiv -2\varrho \equiv \sigma - \varrho + 1\]
über. Daher ist
\[(\sigma - \varrho)^2 \equiv \varrho, \qquad \sigma^2 \equiv 1\]
und mithin \(\sigma \equiv 1\), \(\varrho \equiv -2\), \(p = 11\).

Ist \(p = 4k+1\), so kann nicht
\[R = (0), \quad \left(\alpha, \frac{\varrho}{\alpha}\right), \quad \left(\beta, \frac{\sigma}{\beta}\right)\]
sein: \(S\) enthält den Cyklus \((0,\penalty300  1,\penalty300  \varrho+1)\), während 0 von \(S^{-1}\) in \(-\varrho\) verwandelt wird, daher ist \(\varrho \equiv -\frac{1}{2}\), demnach ist 2 Rest, und folglich \(p \equiv 1 \pmod{8}\). Sei \(\beta\) ein Nichtrest.

Ist auch \(\beta - 1\) ein Nichtrest, so findet sich \(\beta\) in dem Cyklus
\[\left(\frac{\sigma}{\beta - 1}, \quad \beta, \quad \frac{\sigma + \beta}{\beta}\right).\]
Ist \(\sigma + \beta\) Rest, also nicht \(\sigma \equiv -1\), so ist
\[\frac{\sigma\beta}{\sigma + \beta} + 1 \equiv \frac{\sigma}{\beta - 1}\]
und folglich nach Aufhebung von \(\sigma + 1\)\FA{q-F54-6-1}
\[(\beta - 1)\beta \equiv \sigma. \tag{1.}\]
Ist aber \(\sigma + \beta\) Nichtrest, so ist
\[\frac{\varrho\beta}{\sigma + \beta} + 1 \equiv \frac{\sigma}{\beta - 1}\]
also\FA{q-F54-6-2}
\[(\beta - 1)\beta \equiv 2\sigma(\sigma + 1). \tag{2.}\]

Ist dagegen \(\beta - 1\) Rest, so ergeben sich zwei andere quadratische Congruenzen für \(\beta\). Da diese 4 Congruenzen nicht mehr als 8 Lösungen haben, so giebt es nicht mehr als 8 Nichtreste und da \(p \equiv 1 \pmod{8}\) ist, so ist \(p = 17\) und jede dieser Congruenzen hat 2 Lösungen. Kürzer \NFolio{F54}{363}gelangt man zu diesem Ergebnisse, wenn man den Satz benutzt, dass es in der Reihe \(1,\penalty300  2,\penalty300  \cdots p-1\) stets \(\frac{1}{4}(p-1)\) Paare auf einander folgender Nichtreste giebt.

Das Product von zwei auf einander folgenden Nichtresten \((\beta-1)\beta = (-\beta)(-\beta+1)\) kann für \(p = 17\) nur \(5 \cdot 6 \equiv -4\) oder \(6 \cdot 7 \equiv 8\) sein. Nach \Go{de-q-F54-6-1}{(1.)} und \Go{de-q-F54-6-2}{(2.)} ist daher \(\sigma \equiv -4\) oder \(8\) und entsprechend \(2\sigma(\sigma+1) \equiv 8\) oder \(-4\), was nicht zutrifft.

Ist also \(p = 4k+1\), so vertauscht \(R\) die beiden Cyklen von \(Q\) mit einander, und besteht daher aus Cyklen der Form
\[R = (0) \left(\xi, \frac{\nu}{\xi}\right),\]
wo \(\nu\) ein bestimmter Nichtrest ist. Da \(S = RP\) den Cyklus \((0,\penalty300  1,\penalty300  \nu+1)\) enthält und \(0\) durch \(S^{-1}\) in \(-\nu\) verwandelt wird, so ist \(\nu+1 \equiv \frac{1}{2}\). Ist \(\lambda\) von \(0,\penalty300  1,\penalty300  \nu+1\) verschieden, so enthält \(S\) den Cyklus
\[\left(\lambda, \quad \frac{\nu+\lambda}{\lambda}, \quad \frac{(\nu+1)\lambda+\nu}{\nu+\lambda}\right),\]
und da \(\lambda\) durch \(S^{-1}\) in \(\frac{\nu}{\lambda-1}\) verwandelt wird, so ist
\[\frac{(\nu+1)\lambda+\nu}{\nu+\lambda} \equiv \frac{\nu}{\lambda-1}, \qquad \lambda \equiv \frac{\nu+\lambda}{\lambda}.\]
Daher lässt \(S\) das Symbol \(\lambda\) ungeändert, besteht also aus einem einzigen Cyklus \((0,\penalty300  1,\penalty300  \nu+1)\). Folglich ist \(\mathfrak{H}\) die alternirende Gruppe des Grades \(p\), und mithin ist \(p = 5\).

\Head{\SecMark{F54-s7}{§ 7. p = 4k+1}§ 7. \(p = 4k+1\)}
Der Weg, auf dem in \Go{de-F54-s2}{§ 2} die Relation \Go{de-q-F54-7-1}{(1.)} erhalten wurde, lässt sich zur Herleitung eines allgemeineren Satzes benutzen:

V. \emph{Ist \(p\) eine Primzahl der Form \(4k+1\), und ist \(q\) nicht durch \(p\) theilbar, so kann eine Gruppe der Ordnung \(pq(p+1)\) nur dann \(p+1\) Untergruppen der Ordnung \(p\) enthalten, wenn \(q\) durch \(\frac{1}{2}(p-1)\) theilbar ist.}

Die Ordnung \(h = pq(p+1)\) der Gruppe \(\mathfrak{H}\) enthält \(p\) nur in der ersten Potenz. Daher sind je zwei der \(p+1\) in \(\mathfrak{H}\) enthaltenen Gruppen \(\mathfrak{P}\) der Ordnung \(p\) conjugirt, und die mit \(\mathfrak{P}\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{P}'\) der Ordnung \(pq\). Die Ordnung \(d\) des grössten gemeinsamen Theilers \(\mathfrak{D}\) der \(p+1\) Gruppen \(\mathfrak{P}'\) ist nicht durch \(p\) theilbar, weil jede von ihnen eine und nur eine Gruppe \(\mathfrak{P}\) enthält. Daher ist \(d\) ein Divisor von \(q = q'd\).

Ist \(d = 1\), so lässt sich \(\mathfrak{H}\) als (zweifach) transitive Gruppe von Permutationen der \(p+1\) Symbole \Go{de-q-F54-1-1}{(1.)}, \Go{de-F54-s1}{§ 1} so darstellen, dass \(\mathfrak{P}\) aus den Potenzen der Substitution \(\eta \equiv \xi+1\) besteht.

\NFolio{F54}{364}Alle mit \(\mathfrak{P}\) vertauschbaren Substitutionen bilden eine Gruppe der Ordnung \(p(p-1)\), die unter ihnen, die \(0\) nicht versetzen, sind die \(p-1\) Potenzen der Substitution \(\eta \equiv \gamma\xi\). Daher ist \(q\) ein Theiler von \(p-1 = qr\), und die Substitutionen von \(\mathfrak{P}'\), die \(0\) nicht versetzen, bilden eine cyklische Gruppe \(\mathfrak{Q}\) der Ordnung \(q\), bestehend aus den Potenzen der Substitution
\[Q = (\infty)(0)(1, \gamma, \gamma^2, \cdots \gamma^{p-2})^r,\]
die \(r\) Cyklen von je \(q\) Symbolen enthält. \(\mathfrak{Q}\) wird von allen Substitutionen von \(\mathfrak{H}\) gebildet, die \(0\) und \(\infty\) ungeändert lassen. Keine Substitution von \(\mathfrak{H}\) ausser \(E\) lässt mehr als zwei Symbole ungeändert.

Ist \(q\) gerade, so enthält \(\mathfrak{H}\) eine und nur eine Substitution der Ordnung 2, die \(0\) und \(\infty\) ungeändert lässt, nämlich \(S = Q^{\frac{1}{2}q}\) und ebenso eine und nur eine mit \(S\) conjugirte Substitution, die irgend zwei Symbole nicht ändert, im Ganzen also \(\frac{1}{2}p(p+1)\) verschiedene, mit \(S\) conjugirte Substitutionen der Ordnung 2. Jede enthält \(\frac{1}{2}(p-1)\), zusammen enthalten sie \(\frac{1}{4}p(p+1)(p-1)\) binäre Cyklen.

Sind \(R\) und \(R'\) zwei Substitutionen der zweifach transitiven Gruppe \(\mathfrak{H}\), die den Cyklus \((0, \infty)\) enthalten, so lässt \(R'R^{-1}\) die Symbole \(0\) und \(\infty\) ungeändert, ist also in \(\mathfrak{Q}\) enthalten. Umgekehrt kommt in \(R' = RQ^{\varkappa}\) der Cyklus \((0, \infty)\) vor. Jeder binäre Cyklus kommt also in \(q\) Substitutionen von \(\mathfrak{H}\) vor, und folglich enthalten alle Substitutionen von \(\mathfrak{H}\) zusammen \(\frac{1}{2}p(p+1)q\) binäre Cyklen. Diese Anzahl ist also \(\geq \frac{1}{4}p(p+1)(p-1)\), und daher ist \(q \geq \frac{1}{2}(p-1)\). Als Divisor von \(p-1\) ist demnach \(q = p-1\) oder \(\frac{1}{2}(p-1)\).

Wird jetzt angenommen, dass \(p = 4k+1\) ist, so muss immer \(q\) gerade sein. Denn irgend eine in \(\mathfrak{H}\) enthaltene Substitution \(R\) der Ordnung 2 lässt entweder kein Symbol ungeändert oder zwei. Im ersten Falle besteht \(R\) aus \(\frac{1}{2}(p+1) = 2k+1\) Cyklen, ist demnach ungerade, und folglich enthält \(\mathfrak{H}\) eine invariante Untergruppe \(\mathfrak{H}'\) der Ordnung \(\frac{1}{2}h\). Diese Ordnung ist durch \(p(p+1)\) theilbar, weil \(\mathfrak{H}'\) die \(p+1\) conjugirten Gruppen \(\mathfrak{P}\) sämmtlich enthält, und folglich ist \(q\) durch 2 theilbar. Im anderen Falle enthält die zweifach transitive Gruppe \(\mathfrak{H}\) auch eine Substitution der Ordnung 2, die \(0\) und \(\infty\) nicht ändert. Diese ist eine Potenz der Substitution \(Q\), und folglich ist deren Ordnung \(q\) gerade.

Ist die Ordnung des grössten gemeinsamen Theilers \(\mathfrak{D}\) der \(p+1\) mit \(\mathfrak{P}'\) conjugirten Gruppen \(d > 1\), so lässt sich die Gruppe \(\frac{\mathfrak{H}}{\mathfrak{D}}\) der Ordnung \(pq'(p+1)\) als transitive Gruppe von Permutationen von \(p+1\) Symbolen darstellen, und enthält mithin \(p+1\) Gruppen der Ordnung \(p\). Daher ist \(q' = p-1\) oder \(\frac{1}{2}(p-1)\), und folglich ist \(q = q'd\) ein Vielfaches von \(\frac{1}{2}(p-1)\). Ist \(q = \frac{1}{2}(p-1)\), so ist stets \(d = 1\):

\NFolio{F54}{365}VI. \emph{Ist \(p\) eine Primzahl der Form \(4k+1\), so giebt es eine und nur eine Gruppe der Ordnung \(\frac{1}{2}p(p^2-1)\), die mehr als eine Untergruppe der Ordnung \(p\) enthält.}

Ist \(q = p-1\) und \(d = 1\), so ist \(\mathfrak{H}\) die Gruppe \Go{de-q-F54-4-3}{(3.)}, \Go{de-F54-s4}{§ 4}. Ist aber \(d = 2\), so kann \(\mathfrak{H}\) in das directe Product der Gruppe \(\mathfrak{D}\) und der Gruppe \Go{de-q-F54-4-1}{(1.)}, \Go{de-F54-s4}{§ 4} zerfallen; oder \(\mathfrak{H}\) kann aus den Substitutionen\FA{q-F54-7-1}
\[\xi' \equiv \alpha\xi+\beta\eta, \qquad \eta' \equiv \gamma\xi+\delta\eta, \qquad \alpha\delta-\beta\gamma \equiv 1 \tag{1.}\]
bestehen. Wahrscheinlich sind damit alle Möglichkeiten erschöpft.

Als Folgerung ergiebt sich aus dem Satze V:

VII. \emph{Ist \(p\) eine Primzahl der Form \(4k+1\), ist \(q < p-1\) und nicht gleich \(\frac{1}{2}(p-1)\), so hat eine Gruppe der Ordnung \(pq(p+1)\) stets eine invariante Untergruppe der Ordnung \(p\).}

Dasselbe gilt, wenn \(q\) weder durch \(p\) noch \(\frac{1}{2}(p-1)\) theilbar ist, und \(1\) und \(p+1\) die einzigen Divisoren der Form \(np+1\) von \(q(p+1)\) sind.

\Head{\SecMark{F54-s8}{§ 8. p = 4k+3}§ 8. \(p = 4k+3\).}
Zum Schluss theile ich einige Ergebnisse mit, die ich für den Fall \(p = 4k+3\) über transitive Gruppen \(\mathfrak{H}\) des Grades \(p+1\) und der Ordnung \((p+1)pq\), die \(p+1\) Gruppen \(\mathfrak{P}\) der Ordnung \(p\) enthalten, gefunden habe. Ist \(q\) gerade, so ist nach dem letzten Paragraphen \(q = p-1\) und \(\mathfrak{H}\) die Gruppe \Go{de-q-F54-4-3}{(3.)}, \Go{de-F54-s4}{§ 4}. Sei also \(q\) ungerade.

Wie \textsc{Miller}, \emph{On Several Classes of Simple Groups}, Proc. of the London Math. Soc. vol. 31, gezeigt hat, erzeugen die \(p+1\) Gruppen \(\mathfrak{P}\) eine einfache Gruppe \(\mathfrak{H}'\) der Ordnung \((p+1)pq'\), wo \(q'\) ein Theiler von \(q\) ist, und \(\mathfrak{H}\) ist aus der cyklischen Gruppe \(\frac{\mathfrak{H}}{\mathfrak{H}'}\) der Ordnung \(\frac{q}{q'}\) und der Gruppe \(\mathfrak{H}'\) zusammengesetzt. Eine Ausnahme davon kann aber eintreten, wenn \(p\) von der Form \(2^m-1\) ist. Dann kann \(\mathfrak{H}\) eine charakteristische Untergruppe \(\mathfrak{R}\) der Ordnung \(p+1 = 2^m\) haben, die eine elementare Gruppe ist. Dies ergiebt sich aus dem Satze von C. \textsc{Jordan}:

\emph{Jede invariante Untergruppe einer primitiven Gruppe ist transitiv, mit Ausnahme der Hauptgruppe.}

Denn sei \(\mathfrak{R}\) eine von der Hauptgruppe verschiedene invariante Untergruppe von \(\mathfrak{H}'\). Ist ihre Ordnung \(r\) durch \(p\) theilbar, so enthält \(\mathfrak{R}\) die \(p+1\) conjugirten Gruppen \(\mathfrak{P}\) und die von ihnen erzeugte Gruppe \(\mathfrak{H}'\), und mithin ist \(\mathfrak{R} = \mathfrak{H}'\). Sei \(r\) nicht durch \(p\) theilbar. Da \(\mathfrak{H}'\) zweifach transitiv ist, so ist \(\mathfrak{R}\) transitiv, also \(r\) durch \(p+1\) theilbar. Die Substitutionen von \(\mathfrak{H}'\) bez. \(\mathfrak{R}\), die ein Symbol nicht \NFolio{F54}{366}ändern, mögen die Gruppen \(\mathfrak{K}\) bez. \(\mathfrak{S}\) bilden. Dann ist \(\mathfrak{S}\) eine invariante Untergruppe von \(\mathfrak{K}\). Die Gruppe \(\mathfrak{K}\) ist transitiv, und weil ihr Grad \(p\) eine Primzahl ist, primitiv. Daher ist \(\mathfrak{S}\) die Hauptgruppe, sonst wäre diese Gruppe transitiv und ihre Ordnung durch \(p\) theilbar. Demnach ist \(r = p+1\). Da \(p+1\) zu \(pq\) theilerfremd ist, so ist \(\mathfrak{R}\) eine charakteristische Untergruppe von \(\mathfrak{H}'\) und folglich auch eine solche von \(\mathfrak{H}\).

Eine Substitution \(P\) der Ordnung \(p\) in \(\mathfrak{H}\) besteht aus einem Cyklus von \(p\) Symbolen und ist daher nur mit ihren Potenzen vertauschbar. Ist also \(R\) eine Substitution der Ordnung 2 in \(\mathfrak{R}\), so sind die \(p\) Substitutionen
\[P^{-\lambda}RP^{\lambda} \qquad (\lambda = 0, 1 \cdots p-1)\]
alle verschieden, und weil \(P\) mit \(\mathfrak{R}\) vertauschbar ist, alle in \(\mathfrak{R}\) enthalten. Folglich haben alle Elemente von \(\mathfrak{R}\) ausser \(E\) die Ordnung 2. Sind \(R\) und \(S\) zwei davon, so hat auch \(RS\) die Ordnung 2, und mithin ist \(RS = SR\). Dieser Ausnahmefall tritt immer ein, wenn \(\mathfrak{H}\) eine invariante Untergruppe \(\mathfrak{R}\) der Ordnung \(p+1\) hat, z. B. bei den beiden Gruppen \Go{de-q-F54-4-2}{(2.)}, \Go{de-F54-s4}{§ 4} der Ordnungen \((p+1)p\) und \((p+1)pm\).

Bedeuten jetzt \(P,\penalty300  Q,\penalty300  R\) dieselben Substitutionen wie im vorigen Paragraphen, so ist
\[R^{-1}QR = Q^{\varkappa}, \qquad n^2 \equiv 1 \pmod{q}.\text{\Sic{f512}}\]
Ist also \(s\) der grösste gemeinsame Theiler von \(n+1\) und \(q\), und ist \(t\) der von \(n-1\) und \(q\), so ist \(q = st\), und \(s\) ist zu \(t\) theilerfremd. Setzt man dann
\[Q^t = S, \qquad Q^s = T,\]
so haben \(S\) und \(T\) die Ordnungen \(s\) und \(t\), und es ist
\[R^{-1}SR = S^{-1}, \qquad R^{-1}TR = T,\]
und stets und nur dann \(R^{-1}Q^{\lambda}R = Q^{-\lambda}\), wenn \(\lambda\) durch \(t\) theilbar ist, und \(R^{-1}Q^{\varkappa}R = Q^{\varkappa}\), wenn \(\varkappa\) durch \(s\) theilbar ist.

In \(\mathfrak{H}\) giebt es \(s\) Substitutionen der Ordnung 2, die den Cyklus \((0, \infty)\) enthalten, \(R' = RQ^{\lambda}\), falls \(\lambda = t\sigma\) durch \(t\) theilbar ist, oder \(R' = RS^{\sigma}\). In der zweifach transitiven Gruppe \(\mathfrak{H}\) enthalten daher alle Substitutionen der Ordnung 2 zusammen \(\frac{1}{2}(p+1)ps\) Cyklen, und jede \(\frac{1}{2}(p+1)\) Cyklen. Daher ist \(ps\) die Anzahl solcher Substitutionen in \(\mathfrak{H}\). Da \(S^{-\sigma}RS^{\sigma} = RS^{2\sigma} = RS^{2\sigma+s}\) ist, und da \(\mathfrak{H}\) zweifach transitiv ist, so sind je zwei dieser \(ps\) Substitutionen conjugirt. Folglich bilden die mit \(R\) vertauschbaren Substitutionen von \(\mathfrak{H}\) eine Gruppe \(\mathfrak{R}'\) der Ordnung
\[\frac{h}{ps} = (p+1)t.\]

\NFolio{F54}{367}Die oben mit \(\mathfrak{H}'\) bezeichnete einfache Gruppe muss jene \(ps\) Substitutionen sämmtlich enthalten, und daher hat für \(\mathfrak{H}'\) der Factor \(s\) von \(q' = st'\) denselben Werth wie für \(\mathfrak{H}\).

Eine Substitution der Ordnung \(p\) ist nur mit ihren Potenzen vertauschbar, ebenso eine Substitution \(Q^{\varkappa}\), ausser wenn \(\varkappa\) durch \(t\)\Sic{f513} theilbar ist. Dann ist sie ausserdem mit \(R\) vertauschbar. Den Cyklus \((0, \infty)\) enthalten \(q\) Substitutionen \(R' = RQ^{\varkappa}\). Von diesen haben \(s\) die Ordnung 2. Eine der übrigen \(q-s = s(t-1)\) hat, da \(R'^2 = Q^{(n+1)\varkappa}\) eine Potenz von \(T\) ist, die Ordnung \(2t'\), wo \(t'\) ein Theiler von \(t\) ist. Die zweifach transitive Gruppe \(\mathfrak{H}\) enthält \(\frac{1}{2}(p+1)p(q-s)\) verschiedene Substitutionen dieser Art. Sie lassen kein Symbol ungeändert und enthalten, da ihre \(t'\)\textsuperscript{te} Potenz alle Symbole versetzt, einen Cyklus der Ordnung 2, \(\frac{p-1}{2t'}\) Cyklen der Ordnung \(2t'\).

Ausserdem giebt es in \(\mathfrak{H}\) \((p^2-1)\) Substitutionen der Ordnung \(p\), die genau ein Symbol ungeändert lassen, \(\frac{1}{2}(p+1)p(q-1)\) Substitutionen, die genau zwei Symbole ungeändert lassen, und deren Ordnung in \(q\) aufgeht. Die übrigen
\[(p+1)pq - \frac{1}{2}(p+1)p(q-s) - \frac{1}{2}(p+1)p(q-1) - p^2 + 1 = (p+1)(p\frac{s-1}{2} + 1)\]
Substitutionen versetzen ausser \(E\) alle Symbole, müssen, da auch ihre Potenzen alle Symbole versetzen, regulär sein, und daher gehen ihre Ordnungen in \(p+1\) auf.

Ist daher \(s = 1\), also \(n \equiv 1 \pmod{q}\), so enthält \(\mathfrak{H}\) nicht mehr als \(p+1\) solche Substitutionen. Zu ihnen gehören die \(ps = p\) Substitutionen der Ordnung 2, also ausserdem nur noch die Substitution \(E\). Folglich kann auch \(\mathfrak{R}'\) nicht mehr als \(p+1\) Elemente enthalten, die der Gleichung \(X^{p+1} = E\) genügen, aber auch nicht weniger. Denn da die Ordnung \((p+1)t\) von \(\mathfrak{R}'\) durch \(p+1\) theilbar ist, muss die Anzahl solcher Elemente in \(\mathfrak{R}'\) ein Vielfaches von \(p+1\) sein. Ist also \(R\) ein Element der Ordnung 2 in \(\mathfrak{H}\), so sind alle solche Elemente in \(\mathfrak{R}'\) enthalten, demnach mit \(R\) vertauschbar. Daher sind je zwei Elemente der Ordnung 2 in \(\mathfrak{H}\) vertauschbar, und mithin bilden sie eine elementare Gruppe \(\mathfrak{R}\) der Ordnung \(p+1 = 2^m\), die eine charakteristische Untergruppe von \(\mathfrak{H}\) ist. So kommen wir wieder auf den schon besprochenen Ausnahmefall. Tritt dieser nicht ein, so ist also \(s > 1\).

Jede Substitution von \(\mathfrak{R}'\) ist mit der Substitution \(R\) vertauschbar, die den Cyklus \((0, \infty)\) enthält. Jedes Element von \(\mathfrak{R}'\), das \(\infty\) ungeändert lässt, kann daher auch 0 nicht ändern, ist also eine Potenz von \(Q\) und weil es mit \(R\) vertauschbar ist, eine Potenz von \(T\). Die Gruppe \(\mathfrak{R}'\) der Ordnung \((p+1)t\) und des Grades \(p+1\) enthält \(t\) Substitutionen, die \(\infty\) nicht ändern, folglich ist sie transitiv. Die \(t\) Substitutionen \NFolio{F54}{368}\(T^{\tau}\), die 0 und \(\infty\) ungeändert lassen, und die \(t\) Substitutionen \(RT^{\tau}\), die 0 und \(\infty\) vertauschen, bilden eine Gruppe \(\mathfrak{T}\) der Ordnung \(2t\). Sei \((\alpha, \beta)\) irgend einer der \(\frac{1}{2}(p+1)\) binären Cyklen von \(R\). Ist dann \(U\) eine Substitution von \(\mathfrak{R}'\), die \(\infty\) in \(\alpha\) verwandelt, so muss \(U\), weil es mit \(R\) vertauschbar ist, 0 in \(\beta\) verwandeln. Daher besteht, wenn \(U^{-1}TU = T'\) ist, die Gruppe \(U^{-1}\mathfrak{T}U\) aus allen Elementen \(T'^{\tau}\) und \(RT'^{\tau}\) von \(\mathfrak{R}'\), die \(\alpha\) und \(\beta\) in sich oder in einander überführen. Die beiden Gruppen \(\mathfrak{T}\) und \(U^{-1}\mathfrak{T}U\) haben nur die Gruppe \(E+R = \mathfrak{F}\) gemeinsam.

Die Gruppe \(\frac{\mathfrak{R}'}{\mathfrak{F}}\) hat die Ordnung \(\frac{1}{2}(p+1)t\) und enthält \(\frac{1}{2}(p+1)\) verschiedene conjugirte Gruppen \(\frac{\mathfrak{T}}{\mathfrak{F}}\) der Ordnung \(t\), von denen je zwei theilerfremd sind. Folglich enthält \(\frac{\mathfrak{R}'}{\mathfrak{F}}\) eine und nur eine Untergruppe \(\frac{\mathfrak{R}}{\mathfrak{F}}\) der Ordnung \(\frac{1}{2}(p+1)\), wie ich in meiner Arbeit \emph{\Go{de-F52}{Über auflösbare Gruppen IV}.}, \Go{de-F52-s4}{§ 4}, Sitzungsberichte 1901 gezeigt habe. Ist ferner, in Primfactoren zerlegt,
\[\frac{1}{2}(p+1) = a^{\alpha} b^{\beta} c^{\gamma} \cdots,\]
so ist \(t\) ein gemeinsamer Divisor von \(a^{\alpha}-1\), \(b^{\beta}-1\), \(c^{\gamma}-1\), \(\cdots\). Ist z. B. \(p \equiv 3 \pmod{8}\), so muss \(t = 1\), also \(n \equiv -1 \pmod{q}\) sein.

Demnach giebt es in \(\mathfrak{H}\) genau \(p+1\) mit \(R\) vertauschbare Elemente, die der Gleichung \(X^{p+1} = E\) genügen, und diese bilden eine Gruppe \(\mathfrak{R}\) der Ordnung \(p+1\). Da jede ihrer Substitutionen ausser \(E\) alle Symbole versetzt, so ist \(\mathfrak{R}\) transitiv, enthält also eine und nur eine Substitution, die das Symbol \(\alpha\) durch \(\beta\) ersetzt. Wir haben angenommen, dass \(\mathfrak{R}\) nicht eine invariante Untergruppe von \(\mathfrak{H}\) ist \((s > 1)\). Dann bilden die mit \(\mathfrak{R}\) vertauschbaren Elemente von \(\mathfrak{H}\) die Gruppe \(\mathfrak{G} = \mathfrak{R}'\) der Ordnung \(g = (p+1)t\).

Denn ist \(g\) durch \(p\) theilbar, so enthält \(\mathfrak{G}\) die \(p+1\) Gruppen \(\mathfrak{P}\), da die Ordnung von \(\mathfrak{P}'\) nicht durch \(p+1\) theilbar ist. Erzeugen diese die Gruppe \(\mathfrak{H}'\) der Ordnung \(h' = (p+1)pq'\), so ist \(\mathfrak{R}\) eine invariante Untergruppe von \(\mathfrak{H}'\), also da \(p+1\) zu \(pq'\) theilerfremd ist, und \(\mathfrak{H}'\) eine invariante Untergruppe von \(\mathfrak{H}\) ist, auch eine invariante Untergruppe von \(\mathfrak{H}\).

Ist aber \(g = (p+1)q'\), und ist \(q' > t\), so enthält \(\mathfrak{G}\) eine Substitution \(S'\), deren Ordnung \(s'\) in \(s\) aufgeht, und die zwei Symbole \(\alpha, \beta\) ungeändert lässt. \(\mathfrak{R}\) enthält eine und nur eine Substitution \(R'\), die \(\alpha\) in \(\beta\) überführt. Daher ist \(S'^{-1}R'S' = R'\), folglich vertauscht \(R'\) die Symbole \(\alpha\) und \(\beta\) unter einander, enthält also den binären Cyklus \((\alpha, \beta)\). Eine solche Substitution von \(\mathfrak{H}\) hat aber die Ordnung \(2t'\), \NFolio{F54}{369}wo \(t'\) ein Theiler von \(t\) ist. Da \(R'\) ein Element der Gruppe \(\mathfrak{R}\) ist, deren Ordnung \(p+1\) zu \(t\) theilerfremd ist, so kann daher die Ordnung von \(R'\) nur gleich 2 sein. Ein Element \(R'\) der Ordnung 2 ist aber nicht mit einem Elemente \(S'\) der Ordnung \(s'\) in \(\mathfrak{H}\) vertauschbar, da die mit \(R'\) vertauschbaren Elemente von \(\mathfrak{H}\) eine Gruppe der Ordnung \((p+1)t\) bilden.

In \(\mathfrak{H}\) giebt es also, wenn \(s > 1\) ist, \(ps\) verschiedene mit \(\mathfrak{R}\) conjugirte Gruppen der Ordnung \(p+1\), und da jede Gruppe \(\mathfrak{R}'\) nur eine Gruppe \(\mathfrak{R}\) enthält, auch \(ps\) verschiedene mit \(\mathfrak{R}'\) conjugirte Gruppen der Ordnung \((p+1)t\), bestehend aus den Elementen von \(\mathfrak{H}\), die mit je einem der \(ps\) Elemente \(R\) der Ordnung 2 vertauschbar sind.

\selectlanguage{german}\frenchspacing
\UnitStart{F55}{1}{1902b. Primitive Gruppen der Classe n–1}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1902, pp.~455–459}
\NFolio{F55}{455}\ChapTitle{Über primitive Gruppen des Grades \(n\) und der Classe \(n-1\).}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
In meiner Arbeit \emph{\Go{de-F52}{Über auflösbare Gruppen IV}}, Sitzungsberichte 1901, habe ich in \Go{de-F52-s4}{§ 4} folgenden Satz bewiesen:

I. \emph{Ist die Gruppe \(\mathfrak{G}\) der Ordnung \(g\) in der Gruppe \(\mathfrak{H}\) der Ordnung \(gn\) enthalten, und können zwei von dem Hauptelemente verschiedene Elemente von \(\mathfrak{G}\), die in \(\mathfrak{H}\) conjugirt sind, nur durch Elemente von \(\mathfrak{G}\) in einander transformirt werden, so enthält \(\mathfrak{G}\)\Sic{f514} eine und nur eine Untergruppe der Ordnung \(n\), gebildet aus allen Elementen von \(\mathfrak{H}\), deren Ordnungen in \(n\) aufgehen. Ist \(d\) ein Theiler von \(n\), der zu dem complementären Theiler relativ prim ist, so ist \(d \equiv 1 \pmod{g}\).}

Oder anders ausgedrückt:

II. \emph{Enthält eine \Sperr{transitive} Gruppe des Grades \(n\) keine Substitution, die zwei Symbole ungeändert lässt, ausser der identischen, so bilden die \(n-1\) Substitutionen, die alle Symbole versetzen, zusammen mit der identischen Substitution eine charakteristische Untergruppe.}

Die Ermittlung der \Sperr{intransitiven} Gruppen, die der nämlichen Bedingung genügen, lässt sich vollständig auf die der transitiven zurückführen:

III. \emph{Enthält eine Gruppe \(\mathfrak{H}\) keine Substitution, die zwei Symbole ungeändert lässt, ausser der identischen, so bilden die \(n-1\) Substitutionen, die alle Symbole versetzen, zusammen mit der identischen Substitution eine charakteristische Untergruppe der Ordnung \(n\). Ist \(gn\) die Ordnung der Gruppe \(\mathfrak{H}\), so enthält sie \(n\) conjugirte Gruppen \(\mathfrak{G}\) der Ordnung \(g\). Eine solche Gruppe \(\mathfrak{G}\) enthält alle Substitutionen von \(\mathfrak{H}\), die ein bestimmtes von \(n\) conjugirten Symbolen ungeändert lassen. Jedes der übrigen Symbole aber ist mit \(gn\) anderen Symbolen conjugirt und wird durch jede von der identischen verschiedene Substitution von \(\mathfrak{H}\) versetzt.}

\emph{Die transitiven Componenten von \(\mathfrak{H}\) sind, wenn \(n > 1\) ist, alle mit \(\mathfrak{H}\) isomorph, haben also die Ordnung \(gn\). Eine von ihnen ist vom Grade \(n\) und der Classe \(n-1\). Jede der anderen aber ist eine reguläre Gruppe des Grades \(gn\).}

\NFolio{F55}{456}Das Wort \emph{isomorph} brauche ich stets im strengen Sinne (einfach isomorph; vergl. auch Math. Ann. Bd. 41, S. 22, wo nach \textsc{Klein} für den weiteren Begriff das Wort \emph{homomorph} vorgeschlagen wird).

Sei \(h\) die Ordnung und \(m\) der Grad einer solchen intransitiven Gruppe \(\mathfrak{H}\). Symbole, die durch die Substitutionen von \(\mathfrak{H}\) in einander übergeführt werden können, nenne ich \emph{conjugirte} Symbole (conjugirt in \(\mathfrak{H}\)). Dann zerfallen die \(m\) Symbole in mehrere Systeme conjugirter Symbole, \(n\) conjugirte Symbole \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\), \(n'\) conjugirte Symbole \(\alpha',\penalty300  \beta',\penalty300  \gamma',\penalty300  \cdots\), so dass \(m = n + n' + n'' + \cdots\) ist. Bilden die Substitutionen von \(\mathfrak{H}\), die \(\alpha\) ungeändert lassen, die Gruppe \(\mathfrak{G}_\alpha\), so sind \(\mathfrak{G}_\alpha,\penalty300  \mathfrak{G}_\beta,\penalty300  \mathfrak{G}_\gamma \cdots\) \(n\) conjugirte Gruppen der Ordnung \(g\), \(\mathfrak{G}_{\alpha'},\penalty300  \mathfrak{G}_{\beta'},\penalty300  \mathfrak{G}_{\gamma'} \cdots\) \(n'\) conjugirte Gruppen der Ordnung \(g'\), u. s. w., und es ist \(h = gn = g'n' = g''n'' = \cdots\). Nach der Voraussetzung sind je zwei dieser \(m\) Gruppen theilerfremd.

Seien, falls \(g > 1\) ist, \(A\) und \(B = H^{-1}AH\) zwei von \(E\) verschiedene Substitutionen von \(\mathfrak{G}_\alpha\), die in \(\mathfrak{H}\) conjugirt sind. Dann lässt \(H\) das Symbol \(\alpha\) ungeändert, gehört also ebenfalls der Gruppe \(\mathfrak{G}_\alpha\) an. Denn würde \(H\) \(\alpha\) in \(\beta\) überführen, so würde \(B\) \(\alpha\) und \(\beta\) ungeändert lassen.

Nach Satz I enthält folglich \(\mathfrak{H}\) eine und nur eine Untergruppe \(\mathfrak{N}\) der Ordnung \(n\), und diese besteht aus \(E\) und allen Elementen von \(\mathfrak{H}\), die in keiner der \(n\) Gruppen \(\mathfrak{G}_\alpha,\penalty300  \mathfrak{G}_\beta,\penalty300  \mathfrak{G}_\gamma,\penalty300  \cdots\) vorkommen. Ferner ist \(n \equiv 1 \pmod{g}\), also \(n\) zu \(g\) theilerfremd, und wenn \(d\) ein Theiler von \(n\) ist, der zu dem complementären Theiler relativ prim ist, so ist auch \(d \equiv 1 \pmod{g}\).

Jedes Element von \(\mathfrak{G}_{\alpha'}\) ausser \(E\) kommt in keiner der Gruppen \(\mathfrak{G}_\alpha,\penalty300  \mathfrak{G}_\beta,\penalty300  \mathfrak{G}_\gamma,\penalty300  \cdots\) vor. Daher ist \(\mathfrak{N}\) durch \(\mathfrak{G}_{\alpha'}\) theilbar, also \(n\) durch \(g'\).

Ebenso wie \(g\) und \(n\) sind auch \(g'\) und \(n' = \frac{h}{g'}\) theilerfremd, und folglich sind es auch \(g'\) und \(\frac{n}{g'}\). Nach Satz I ist daher \(g' \equiv 1 \pmod{g}\). Ebenso ist aber auch \(g \equiv 1 \pmod{g'}\). Ist also \(g > 1\), so ist \(g' = 1\), ebenso \(g'' = 1\), u. s. w., und mithin \(n' = n'' = \cdots = h\).

Die Gruppen \(\mathfrak{G}_{\alpha'},\penalty300  \mathfrak{G}_{\beta'},\penalty300  \cdots\) reduciren sich alle auf \(E\), mithin enthalten die \(g\)\Sic{f515} Gruppen \(\mathfrak{G}_\alpha,\penalty300  \mathfrak{G}_\beta,\penalty300  \mathfrak{G}_\gamma,\penalty300  \cdots\) ausser \(E\) alle Substitutionen von \(\mathfrak{H}\), die genau ein Symbol ungeändert lassen, und \(\mathfrak{N}\) enthält ausser \(E\) alle Substitutionen von \(\mathfrak{H}\), die jedes der \(n\) Symbole versetzen.

Jede Substitution \(\bar{A}\) von \(\mathfrak{H}\) besteht aus Theilen \(A\,A'\,A'' \cdots\), von denen \(A\) nur die \(n\) Symbole \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\) versetzt, \(A'\) nur die \(n'\) Symbole \(\alpha',\penalty300  \beta',\penalty300  \gamma',\penalty300  \cdots\) u. s. w. Ebenso sei \(\bar{B} = BB'B'' \cdots\), \(\bar{C} = CC'C'' \cdots\). Dann bilden \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) eine transitive Gruppe des Grades \(n\) und der Classe \(n-1\), wie sie in Satz II beschrieben ist. Sie ist mit \(\mathfrak{H}\) isomorph, und nicht mit \(\frac{\mathfrak{H}}{\mathfrak{D}}\), weil sonst in jeder Substitution \(\bar{D}\) der \NFolio{F55}{457}invarianten Untergruppe \(\mathfrak{D}\) der Theil \(D\) die \(n\) Symbole \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\) ungeändert liesse. Ausgenommen ist der Fall \(n = 1\), wo \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) alle gleich \(E\) sind, also \(\mathfrak{D} = \mathfrak{H}\) ist. Die Substitutionen \(A',\penalty300  B',\penalty300  C',\penalty300  \cdots\) bilden eine mit \(\mathfrak{H}\) isomorphe transitive Gruppe des Grades und der Ordnung \(h\), also eine reguläre Gruppe. Jede von ihnen, ausser \(E'\), versetzt die \(h\) Symbole \(\alpha',\penalty300  \beta',\penalty300  \gamma',\penalty300  \cdots\) sämmtlich. Nach diesen Angaben ist es leicht, alle intransitiven Gruppen des Grades \(m\) und der Classe \(m-1\) zu construiren, wenn man alle transitiven Gruppen dieser Art kennt.

\Head{\SecMark{F55-s2}{§ 2}§ 2.}
IV. \emph{Eine Gruppe \(\mathfrak{H}\) der Ordnung \(gn\) enthalte \(n\) verschiedene conjugirte Gruppen \(\mathfrak{G}\) der Ordnung \(g\), von denen je zwei theilerfremd sind, und folglich eine charakteristische Untergruppe \(\mathfrak{N}\) der Ordnung \(n\). Sie besitze eine Untergruppe \(\mathfrak{H}'\) der Ordnung \(g'n'\), wo \(g' > 1\) in \(g\) und \(n'\) in \(n\) aufgeht.}

\emph{Dann enthält \(\mathfrak{H}'\) \(n'\) verschiedene conjugirte Gruppen \(\mathfrak{G}'\) der Ordnung \(g'\), von denen je zwei theilerfremd sind, und eine charakteristische \(\mathfrak{N}'\) der Ordnung \(n'\). Jede Gruppe \(\mathfrak{G}'\) ist der grösste gemeinsame Theiler von \(\mathfrak{H}'\) und einer bestimmten Gruppe \(\mathfrak{G}\), die Gruppe \(\mathfrak{N}'\) der von \(\mathfrak{H}'\) und \(\mathfrak{N}\).}

\emph{Jede Gruppe der Ordnung \(g'\), wodurch \(\mathfrak{H}\) theilbar ist, ist in einer und nur einer der \(n\) Gruppen \(\mathfrak{G}\) enthalten.}

Die Anzahl der Elemente von \(\mathfrak{H}'\), deren Ordnungen in \(n'\) aufgehen, ist ein Vielfaches von \(n'\), also mindestens gleich \(n'\). Sie sind alle in \(\mathfrak{N}\) enthalten, also auch in dem grössten gemeinsamen Theiler \(\mathfrak{N}'\) von \(\mathfrak{H}'\) und \(\mathfrak{N}\), der eine invariante Untergruppe von \(\mathfrak{H}'\) ist. Ihre Ordnung ist also nicht kleiner als \(n'\), aber auch nicht grösser, weil sie ein gemeinsamer Divisor von \(g'n'\) und \(n\) ist.

Nun lässt sich \(\mathfrak{H}\) als transitive Gruppe von Permutationen von \(n\) Symbolen so darstellen, dass die Substitutionen, die ein bestimmtes Symbol nicht ändern, die Gruppe \(\mathfrak{G}\) bilden. Dann enthält \(\mathfrak{H}\) ausser \(E\) nur solche Substitutionen, die alle Symbole versetzen oder alle bis auf eins. Jene bilden mit \(E\) die Gruppe \(\mathfrak{N}\). Folglich giebt es in \(\mathfrak{H}'\) \(n'-1\) Substitutionen, die jedes Symbol versetzen. Nach Satz III enthält daher \(\mathfrak{H}'\) \(n'\) conjugirte Gruppen \(\mathfrak{G}'\) der Ordnung \(g'\). Eine solche Gruppe \(\mathfrak{G}'\) besteht aus allen Substitutionen von \(\mathfrak{H}'\), die ein bestimmtes Symbol ungeändert lassen, und ist daher in einer der Gruppen \(\mathfrak{G}\) enthalten.

\Head{\SecMark{F55-s3}{§ 3}§ 3.}
Sei \(r^\varrho\) die höchste in \(n\) aufgehende Potenz der Primzahl \(r\), und sei \(\mathfrak{R}\) eine in \(\mathfrak{H}\) und folglich in \(\mathfrak{N}\) enthaltene Gruppe der Ordnung \(r^\varrho\). Bilden die mit \(\mathfrak{R}\) vertauschbaren Elemente von \(\mathfrak{N}\) eine Gruppe \(\mathfrak{N}'\) \NFolio{F55}{458}der Ordnung \(n' = r^{\varrho}s\), so enthält \(\mathfrak{N}\), also auch \(\mathfrak{H}\) \(\frac{n}{n'} = \frac{h}{gn'}\) verschiedene Gruppen der Ordnung \(r^{\varrho}\), und mithin bilden die mit \(\mathfrak{R}\) vertauschbaren Elemente von \(\mathfrak{H}\) eine Gruppe \(\mathfrak{H}'\) der Ordnung \(gn'\). Diese enthält demnach \(n'\) der \(n\) Gruppen \(\mathfrak{G}\) und eine charakteristische Untergruppe \(\mathfrak{N}'\) der Ordnung \(n'\).

Ich nehme jetzt an, die transitive Gruppe \(\mathfrak{H}\) sei \Sperr{primitiv}. Dann ist \(\mathfrak{G}\) eine maximale Untergruppe von \(\mathfrak{H}\). Da nun \(\mathfrak{H}' > \mathfrak{G}\) ist, so muss \(\mathfrak{H}' = \mathfrak{H}\) sein. Demnach ist \(\mathfrak{R}\) eine invariante Untergruppe von \(\mathfrak{H}\). Jedes Element von \(\mathfrak{G}\) ist mit \(\mathfrak{R}\) vertauschbar. Daher ist \(\mathfrak{G}\mathfrak{R}\) eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(gr^{\varrho}\). Da \(\mathfrak{G}\mathfrak{R} > \mathfrak{G}\) ist, so ist \(\mathfrak{G}\mathfrak{R} = \mathfrak{H}\) also \(n = r^{\varrho}\) und \(\mathfrak{N} = \mathfrak{R}\). Die invarianten Elemente von \(\mathfrak{N}\), deren Ordnung \(r\) ist, bilden eine charakteristische Untergruppe \(\mathfrak{N}'\) von \(\mathfrak{N}\). Diese ist folglich eine invariante Untergruppe von \(\mathfrak{H}\). Dann enthält \(\mathfrak{H}\) die Gruppe \(\mathfrak{G}\mathfrak{N}' > \mathfrak{G}\) und folglich ist \(\mathfrak{G}\mathfrak{N}' = \mathfrak{H}\), also \(\mathfrak{N}' = \mathfrak{N}\). Demnach ist \(\mathfrak{N}\) eine elementare Gruppe.

V. \emph{Eine transitive Gruppe \(\mathfrak{H}\) des Grades \(n\) und der Classe \(n-1\) kann nur dann primitiv sein, wenn \(n\) eine Potenz einer Primzahl und die in \(\mathfrak{H}\) enthaltene Untergruppe \(\mathfrak{N}\) der Ordnung \(n\) eine elementare ist.}

\emph{Unter dieser Bedingung ist \(\mathfrak{H}\) stets und nur dann primitiv, wenn \(\mathfrak{N}\) eine minimale invariante Untergruppe von \(\mathfrak{H}\) ist.}

Denn enthält \(\mathfrak{N}\) eine Untergruppe \(\mathfrak{N}'\), die eine invariante Untergruppe von \(\mathfrak{H}\) ist, so enthält \(\mathfrak{H}\) die Gruppe \(\mathfrak{H}' = \mathfrak{G}\mathfrak{N}' > \mathfrak{G}\). Und enthält \(\mathfrak{H}\) eine Gruppe \(\mathfrak{H}'\), die \(< \mathfrak{H}\), aber \(> \mathfrak{G}\) ist, so ist ihre Ordnung \(h'\) ein Theiler von \(h = gn\) und ein Vielfaches von \(g\), also \(h' = gn'\), wo \(n' = r^{\sigma}\) ein Theiler von \(n = r^{\varrho}\) ist. Der grösste gemeinsame Theiler von \(\mathfrak{H}'\) und \(\mathfrak{N}\) ist eine Gruppe \(\mathfrak{N}'\) der Ordnung \(n'\), die eine invariante Untergruppe von \(\mathfrak{H}'\) ist, aber auch von \(\mathfrak{H}\). Denn da \(\mathfrak{N}\) eine commutative Gruppe ist, so ist \(\mathfrak{N}'\) auch mit jedem Elemente von \(\mathfrak{N}\) vertauschbar.

Zu diesen Gruppen gehören die von C. \textsc{Jordan}, \emph{Recherches sur les substitutions}, Liouv. Journ. sér. II, tome 17, untersuchten zweifach transitiven Gruppen des Grades \(n\) und der Ordnung \(n(n-1)\).

Da ferner \(n \equiv n' \equiv 1 \pmod{g}\) ist, so ist unter der gemachten Voraussetzung \(\mathfrak{H}\) sicher primitiv, wenn \(\varrho\) der Exponent ist, zu dem \(r \pmod{g}\) gehört. (Vergl. \emph{\Go{de-F45}{Über endliche Gruppen}}, Sitzungsberichte 1895, \Go{de-F45-s6}{§ 6}, Satz III.)

Den obigen Satz beweist \textsc{Maillet}, \emph{Des groupes transitifs de substitutions de degré \(N\) et de classe \(N-1\)}, Bull. de la Soc. Math. de France, tome 26, falls der Grad \(n \leq 401\) ist, mit Benutzung von Hülfssätzen, die durch das hier erhaltene allgemeine Resultat meist gegenstandslos werden.

\NFolio{F55}{459}\Head{\SecMark{F55-s4}{§ 4}§ 4.}
Mit Hülfe des gewonnenen Ergebnisses lässt sich der Satz VI meiner Arbeit \emph{\Go{de-F52}{Uber auflösbare Gruppen IV}} so fassen:

II\Sic{f516}. \emph{Ist \(p\) eine Primzahl, \(n\) nicht durch \(p\), aber durch \Sperr{mehrere} verschiedene Primzahlen theilbar, und ist kein Divisor von \(n\) ausser \(1\) und \(n\) congruent \(1 \pmod{p}\), so enthält eine Gruppe der Ordnung \(p^{\lambda}n\) stets eine invariante Untergruppe der Ordnung \(p^{\lambda}\).}

Denn wenn dies nicht der Fall ist, so enthält eine solche Gruppe \(\mathfrak{H}\) genau \(n\) Untergruppen \(\mathfrak{G}\) der Ordnung \(p^{\lambda}\), und \(\mathfrak{G}\) ist mit keinem Elemente von \(\mathfrak{H}\) vertauschbar, ausser denen von \(\mathfrak{G}\).

Sind je zwei der \(n\) Gruppen \(\mathfrak{G}\) theilerfremd, so lässt sich \(\mathfrak{H}\) als transitive Gruppe von Permutationen von \(n\) Symbolen darstellen und genügt den Bedingungen des Satzes II. Ferner enthält \(\mathfrak{H}\) keine Gruppe \(\mathfrak{H}'\) der Ordnung \(p^{\lambda}n'\), wo \(1 < n' < n\) ist. Denn da ausser \(1\) kein Divisor von \(n'\) congruent \(1 \pmod{p}\) ist, so wäre \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{H}'\), wäre also \(\mathfrak{G}\) mit Elementen von \(\mathfrak{H}\) vertauschbar, die nicht in \(\mathfrak{G}\) enthalten sind. Daher ist \(\mathfrak{H}\) primitiv. Dies ist aber nur möglich, wenn \(n\) eine Potenz einer Primzahl ist.

Sind aber nicht je zwei der \(n\) Gruppen \(\mathfrak{G}\) theilerfremd, so ist nach den Entwicklungen \emph{\Go{de-F45}{Über endliche Gruppen}} \Go{de-F45-s3}{§ 3} der grösste gemeinsame Divisor \(\mathfrak{D}\) von zwei Gruppen \(\mathfrak{G}\) zugleich der von irgend zwei anderen. In der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{D}}\) sind daher je zwei der \(n\) Gruppen \(\frac{\mathfrak{G}}{\mathfrak{D}}\) theilerfremd. Dies ist aber, wie eben gezeigt, nur möglich, wenn \(n\) eine Potenz einer Primzahl ist.

Ist also \(n\) durch mehrere verschiedene Primzahlen theilbar, so ist \(\mathfrak{G}\) eine invariante Untergruppe von \(\mathfrak{H}\).

\selectlanguage{german}\frenchspacing
\UnitStart{F106}{1}{1902c. Gruppen der Ordnung pαqβ}{1}
\Source{\emph{Acta mathematica} 26 (1902), pp.~189–198}
\NFolio{F106}{189}\ChapTitle{ÜBER GRUPPEN DER ORDNUNG \(p^\alpha q^\beta\)}
\Center{VON}
\Center{G. FROBENIUS}
\Center{in BERLIN.}
Angeregt durch die bahnbrechenden Arbeiten von \textsc{Gauss} haben \textsc{Abel} und \textsc{Galois} das Fundament der modernen Algebra geschaffen und insbesondere die Bedingungen für die Auflösbarkeit einer algebraische\Sic{f762} Gleichung entwickelt. Mit Hülfe derselben gelingt es in einer Reihe von Fällen, wo die Ordnung der Gleichung bekannt ist, ihre Auflösbarkeit allein aus der Art zu erkennen, wie diese Zahl aus Primfactoren zusammengesetzt ist. Auch in diesem Bereiche von Untersuchungen hat \textsc{Abel} den ersten Schritt gethan, indem er bewies, dass jede Gleichung von Primzahlordnung auflösbar ist. Diesen Satz hat Herr \textsc{Sylow} in einer für die Gruppentheorie grundlegenden Arbeit auf Gleichungen ausgedehnt, deren Ordnung eine Potenz einer Primzahl ist. Im Folgenden beschäftige ich mich mit Gleichungen, deren Ordnung nur durch zwei verschiedene Primzahlen theilbar ist.

\ShortRule
In meiner Arbeit \emph{\Go{de-F45}{Über endliche Gruppen}}, \Sperr{Sitzungsberichte der Berliner Akademie} 1895, habe ich folgenden Satz bewiesen:

I. \emph{In einer Gruppe \(\mathfrak{H}\), deren Ordnung genau durch die \(\alpha\)\textsuperscript{te} Potenz der Primzahl \(p\) theilbar ist, und die mehr als eine Gruppe \(\mathfrak{A}\) der Ordnung \(p^\alpha\) enthält, wähle man zwei dieser Untergruppen so, dass die Ordnung \(p^\delta\) ihres grössten gemeinsamen Divisors \(\mathfrak{D}\) möglichst gross ist. Bilden die mit \(\mathfrak{D}\) vertauschbaren Elemente von \(\mathfrak{H}\) die Gruppe \(\mathfrak{D}'\) der Ordnung \(d'\), so sei \(p^\beta\) die höchste in \(d'\) aufgehende Potenz von \(p\).}

\NFolio{F106}{190}\emph{Dann ist \(\mathfrak{D}\) eine charakteristische Untergruppe von \(\mathfrak{D}'\), nämlich der grösste gemeinsame Divisor von je zwei in \(\mathfrak{D}'\) enthaltenen Gruppen \(\mathfrak{B}\) der Ordnung \(p^\beta\). Jede Gruppe \(\mathfrak{B}\) ist in einer und nur einer Gruppe \(\mathfrak{A}\) enthalten, und jede durch \(\mathfrak{D}\) theilbare Gruppe \(\mathfrak{A}\) enthält eine und nur eine Gruppe \(\mathfrak{B}\). Die Anzahl der durch \(\mathfrak{D}\) theilbaren Gruppen \(\mathfrak{A}\) ist gleich der Anzahl der Gruppen \(\mathfrak{B}\). Sie ist \(\equiv 1 \pmod{p^{\beta-\delta}}\) und \(> p^{\beta-\delta} > 1\). Demnach ist \(\beta > \delta\), und \(d'\) stets durch eine von \(p\) verschiedene Primzahl theilbar.}

\emph{Jedes Element von \(\mathfrak{H}\), das mit \(\mathfrak{D}'\) vertauschbar ist, ist in \(\mathfrak{D}'\) enthalten. Ist \(\mathfrak{B}\) in \(\mathfrak{A}\) enthalten, und bilden die mit \(\mathfrak{A}\) vertauschbaren Elemente von \(\mathfrak{H}\) die Gruppe \(\mathfrak{A}'\), und die mit \(\mathfrak{B}\) vertauschbaren Elemente von \(\mathfrak{D}'\) die Gruppe \(\mathfrak{B}'\), so ist \(\mathfrak{B}'\) der grösste gemeinsame Divisor von \(\mathfrak{A}'\) und \(\mathfrak{D}'\).}

Aus diesem Princip ergiebt sich die Auflösbarkeit jeder Gruppe der Ordnung \(p^\alpha q\), wo \(q\) eine von \(p\) verschiedene Primzahl ist, und allgemeiner der Ordnung \(p^\alpha q^\mu\), wo \(\mu\) der Exponent ist, zu dem \(q \pmod{p}\) gehört (A. a. O. § 6), ferner der Ordnung \(p^\alpha q^2\) (\textsc{Burnside}, \emph{Theory of groups}, § 244; C. \textsc{Jordan}, \Sperr{Liouv. Journ.} sér. 5, tome 4, 1898) und der Ordnung \(p^\alpha q^\beta\), wo \(\beta < 2\mu\) ist (\textsc{Burnside}, § 243). Diese Sätze will ich hier etwas einfacher herleiten und auf Gruppen der Ordnung \(p^\alpha q^{2\mu}\) ausdehnen, sowie auf solche Gruppen der Ordnung \(p^\alpha q^\beta\), die nicht mehr als \(q^\mu\) Gruppen der Ordnung \(p^\alpha\) enthalten.

Um die Entwicklung nicht unterbrechen zu müssen, schicke ich folgenden Hülfssatz voraus:

II. \emph{Ist eine Gruppe \(\mathfrak{H}\) der Ordnung \(h\) mit jedem Elemente einer Gruppe \(\mathfrak{P}\) vertauschbar, deren Ordnung eine Potenz einer Primzahl \(p\) ist, und bilden die Elemente von \(\mathfrak{H}\), die mit jedem Elemente von \(\mathfrak{P}\) vertauschbar sind, eine Gruppe \(\mathfrak{G}\) der Ordnung \(g\), so ist \(h \equiv g \pmod{p}\).}

Ist \(A\) ein Element von \(\mathfrak{H}\), und \(P\) ein Element von \(\mathfrak{P}\), so ist \(P^{-1}AP = B\) auch ein Element von \(\mathfrak{H}\). Zwei solche Elemente von \(\mathfrak{H}\) nenne ich \emph{conjugirt in Bezug auf} \(\mathfrak{P}\). Sind zwei Elemente einem dritten conjugirt, so sind sie es auch unter einander. Daher kann man die \(h\) Elemente von \(\mathfrak{H}\) in Classen conjugirter Elemente eintheilen. Jedes der \(g\) Elemente von \(\mathfrak{G}\) bildet für sich eine Classe. Ist \(p^\lambda\) die Ordnung von \(\mathfrak{P}\), ist \(A\) nicht in \(\mathfrak{G}\) enthalten, so ist \(A\) mit \(p^\alpha < p^\lambda\) Elementen von \(\mathfrak{P}\) vertauschbar, und folglich mit \(p^{\lambda-\alpha}\) Elementen von \(\mathfrak{H}\) conjugirt. Ist \(B\) nicht in \(\mathfrak{G}\) enthalten, und \NFolio{F106}{191}auch nicht mit \(A\) conjugirt, so ist \(B\) mit \(p^{\lambda-\beta} > 1\) Elementen von \(\mathfrak{H}\) conjugirt. Daher ist \(h = g + p^{\lambda-\alpha} + p^{\lambda-\beta} + \ldots \equiv g \pmod{p}\).

Nun sei \(\mathfrak{H}\) eine Gruppe der Ordnung \(h = p^\alpha q^\beta\). Sind dann \(\mathfrak{A}\) und \(\mathfrak{B}\) zwei Untergruppen der Ordnungen \(p^\alpha\) und \(q^\beta\), so ist \(\mathfrak{H} = \mathfrak{A}\mathfrak{B}\). Ist allgemeiner \(\mathfrak{G}\) eine Untergruppe der Ordnung \(p^\alpha q^\sigma\), so ist auch \(\mathfrak{H} = \mathfrak{G}\mathfrak{B}\). Demnach bilden die Elemente von \(\mathfrak{B}\) ein vollständiges Restsystem von \(\mathfrak{H} \pmod{\mathfrak{G}}\), und man erhält die Untergruppen, die mit \(\mathfrak{G}\) in \(\mathfrak{H}\) conjugirt sind, schon sämmtlich indem man \(\mathfrak{G}\) mit jedem Elemente von \(\mathfrak{B}\) transformirt. Sei \(B\) ein von \(E\) verschiedenes invariantes Element von \(\mathfrak{B}\). Ist dann \(B\) in \(\mathfrak{G}\) enthalten, so zeigt diese Betrachtung, dass auch die mit \(\mathfrak{G}\) conjugirten Gruppen alle das Element \(B\) enthalten. Der grösste gemeinsame Divisor \(\mathfrak{D}\) dieser Gruppen ist aber eine invariante Untergruppe von \(\mathfrak{H}\). Ist also \(\sigma < \beta\), so ist \(\mathfrak{H}\) zusammengesetzt. Ich schliesse daher in den Beweisen der beiden folgenden Sätze den Fall aus, wo ein invariantes Element \(B\) einer Gruppe \(\mathfrak{B}\) in einer Untergruppe der Ordnung \(p^\alpha q^\sigma\) (\(\sigma < \beta\)) enthalten ist, oder wo ein invariantes Element \(A\) einer Gruppe \(\mathfrak{A}\) in einer Untergruppe der Ordnung \(p^\varrho q^\beta\) (\(\varrho < \alpha\)) enthalten ist.

III. \emph{Sind \(p\) und \(q\) zwei verschiedene Primzahlen, und gehört \(q \pmod{p}\) zum Exponenten \(\mu\), so ist jede Gruppe der Ordnung \(p^\alpha q^\beta\) auflösbar, die nicht mehr als \(q^\mu\) Gruppen der Ordnung \(p^\alpha\) enthält.}

Es genügt zu zeigen, dass eine Gruppe \(\mathfrak{H}\) der Ordnung \(h = p^\alpha q^\beta\), die nicht mehr als \(q^\mu\) Gruppen \(\mathfrak{A},\penalty300  \mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \ldots\) der Ordnung \(p^\alpha\) enthält, stets eine invariante Untergruppe \(\mathfrak{G}\) besitzt. Dann hat nämlich die Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\) der Ordnung \(p^\gamma q^\delta < h\) die Untergruppe \(\frac{\mathfrak{A}\mathfrak{G}}{\mathfrak{G}}\) der Ordnung \(p^\gamma\) und die mit ihr conjugirten Untergruppen \(\frac{\mathfrak{A}_1\mathfrak{G}}{\mathfrak{G}},\penalty300  \frac{\mathfrak{A}_2\mathfrak{G}}{\mathfrak{G}},\penalty300  \ldots\), deren Anzahl \(\leq q^\mu\) ist.

Bilden die mit \(\mathfrak{A}\) vertauschbaren Elemente von \(\mathfrak{H}\) die Gruppe \(\mathfrak{A}'\) der Ordnung \(p^\alpha q^\lambda\), so enthält \(\mathfrak{H}\) \(q^{\beta-\lambda}\) Gruppen der Ordnung \(p^\alpha\), von denen je zwei conjugirt sind, und es ist \(q^{\beta-\lambda} \equiv 1 \pmod{p}\). Ist daher \(\beta - \lambda\) kleiner als der Exponent \(\mu\), zu dem \(q \pmod{p}\) gehört, so ist \(\beta - \lambda = 0\), also ist \(\mathfrak{A}\) eine invariante Untergruppe von \(\mathfrak{H}\). Sei also \(\beta = \lambda + \mu\). Sind nicht je zwei der \(q^\mu\) mit \(\mathfrak{A}\) conjugirten Gruppen theilerfremd, so sei \(\mathfrak{D}\) die in Satz I definirte Gruppe. Dann ist die Anzahl der durch \(\mathfrak{D}\) theilbaren Gruppen \(\mathfrak{A}\) höchstens gleich \(q^\mu\), grösser als 1, eine Potenz von \(q\) \NFolio{F106}{192}und \(\equiv 1 \pmod{p}\), also gleich \(q^\mu\). Daher ist \(\mathfrak{D}\) der grösste gemeinsame Divisor aller \(q^\mu\) mit \(\mathfrak{A}\) conjugirten Gruppen, also eine invariante Untergruppe von \(\mathfrak{H}\). Seien also je zwei der Gruppen \(\mathfrak{A}\) theilerfremd. Dann ist \(q^\mu \equiv 1 \pmod{p^\alpha}\). Ist nun \(\lambda = 0\), \(\beta = \mu\), so enthält \(\mathfrak{H}\) \((p^\alpha - 1)q^\beta + 1\) Elemente, deren Ordnung in \(p^\alpha\) aufgeht, also eine invariante Untergruppe \(\mathfrak{B}\) der Ordnung \(q^\beta\). Sei also \(\lambda > 0\).

1) Sei \(\mathrm{O}\) ein Element von \(\mathfrak{H}\), dessen Ordnung eine Potenz von \(q\) ist, \(\mathfrak{B}\) eine durch \(\mathrm{O}\) theilbare Untergruppe der Ordnung \(q^\beta\), \(B\) ein invariantes Element von \(\mathfrak{B}\). Dann ist \(B\) nicht in der Gruppe \(\mathfrak{A}'\) der Ordnung \(p^\alpha q^\lambda\) enthalten, also nicht mit \(\mathfrak{A}\) vertauschbar, die Gruppe \(B^{-1}\mathfrak{A}B\) ist demnach von \(\mathfrak{A}\) verschieden. Die mit \(\mathrm{O}\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{G}\) der Ordnung \(p^\varrho q^\sigma\). \(\mathfrak{G}\) enthält das Element \(B\) und eine Gruppe \(\mathfrak{R}\) der Ordnung \(p^\varrho\), also auch die Gruppe \(B^{-1}\mathfrak{R}B\). Sei \(\mathfrak{A}\) eine durch \(\mathfrak{R}\) theilbare Gruppe der Ordnung \(p^\alpha\).

Ist \(\varrho > 0\), so ist \(B^{-1}\mathfrak{R}B\) von \(\mathfrak{R}\) verschieden. Denn sonst wäre \(\mathfrak{R} = B^{-1}\mathfrak{R}B\) ein gemeinsamer Divisor der beiden verschiedenen Gruppen \(\mathfrak{A}\) und \(B^{-1}\mathfrak{A}B\). Demnach enthält \(\mathfrak{G}\) mehrere Gruppen \(\mathfrak{R},\penalty300  \mathfrak{R}_1,\penalty300  \ldots,\penalty300  \mathfrak{R}_\varkappa,\penalty300  \ldots\) der Ordnung \(p^\varrho\). Zwei dieser Gruppen, \(\mathfrak{R}\) und \(\mathfrak{R}_1\), können nicht in derselben Gruppe \(\mathfrak{A}\) der Ordnung \(p^\alpha\) enthalten sein. Denn sonst wären sie auch in dem grössten gemeinsamen Divisor von \(\mathfrak{A}\) und \(\mathfrak{G}\) enthalten dessen Ordnung höchstens \(p^\varrho\) sein kann. Ist also \(\mathfrak{R}_\varkappa\) in \(\mathfrak{A}_\varkappa\) enthalten, so sind die Gruppen \(\mathfrak{A},\penalty300  \mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \ldots\) alle unter einander verschieden. Daher ist die Anzahl der Gruppen \(\mathfrak{R}_\varkappa\) höchstens gleich \(q^\mu\), grösser als 1, eine Potenz von \(q\) und \(\equiv 1 \pmod{p}\), also gleich \(q^\mu\). Nun ist \(\mathrm{O}\) mit \(\mathfrak{R}_\varkappa\) vertauschbar, also auch mit \(\mathfrak{A}_\varkappa\), weil sonst die beiden verschiedenen Gruppen \(\mathfrak{A}_\varkappa\) und \(\mathrm{O}^{-1}\mathfrak{A}_\varkappa\mathrm{O}\) beide durch \(\mathfrak{R}_\varkappa\) theilbar wären. Folglich ist \(\mathrm{O}\) in \(\mathfrak{A}'_\varkappa\) enthalten, also haben die \(q^\mu\) mit \(\mathfrak{A}'\) conjugirten Gruppen \(\mathfrak{A}'_\varkappa\) alle einen Theiler gemeinsam, und demnach ist \(\mathfrak{H}\) zusammengesetzt.

Sei also \(\varrho = 0\) für jedes \(\mathrm{O}\); dann ist ein Element von \(\mathfrak{H}\), dessen Ordnung eine Potenz von \(p\) ist, nie mit einem Elemente vertauschbar, dessen Ordnung eine Potenz von \(q\) ist, und \(\mathfrak{H}\) enthält kein Element, dessen Ordnung durch \(p\) und \(q\) theilbar ist.

2) Die Untergruppe \(\mathfrak{A}'\) der Ordnung \(p^\alpha q^\lambda\) enthält \(p^\alpha\) Elemente, deren Ordnungen in \(p^\alpha\) aufgehen, und kein Element, dessen Ordnung durch \(pq\) theilbar ist, also \(p^\alpha(q^\lambda - 1) + 1\) Elemente, deren Ordnungen in \(q^\lambda\) aufgehen, Dies ist aber möglich\Sic{f763}, wenn \(\mathfrak{A}'\) \(p^\alpha\) verschiedene Untergruppen \(\mathfrak{B}\) \NFolio{F106}{193}der Ordnung \(q^\lambda\) enthält, und je zwei derselben theilerfremd sind. Daher ist \(p^\alpha \equiv 1 \pmod{q^\lambda}\), und weil \(q^\mu \equiv 1 \pmod{p^\alpha}\) ist, so ist \(\lambda < \mu\).

Seien \(\mathfrak{L},\penalty300  \mathfrak{L}_1,\penalty300  \ldots,\penalty300  \mathfrak{L}_\varkappa,\penalty300  \ldots\) die \(p^\alpha\) in \(\mathfrak{A}'\) enthaltenen Gruppen der Ordnung \(q^\lambda\) (\(> 1\)). Eine Gruppe \(\mathfrak{B}\) der Ordnung \(q^\beta\) kann nicht zwei dieser Gruppen enthalten, weil die Ordnung des grössten gemeinsamen Divisors von \(\mathfrak{B}\) und \(\mathfrak{A}'\) höchstens gleich \(q^\lambda\) sein kann. Ist also \(\mathfrak{L}_\varkappa\) in \(\mathfrak{B}_\varkappa\) enthalten, so sind die \(p^\alpha\) Gruppen \(\mathfrak{B},\penalty300  \mathfrak{B}_1,\penalty300  \mathfrak{B}_2,\penalty300  \ldots\) alle unter einander verschieden. Daher enthält \(\mathfrak{H}\) nicht weniger und auch nicht mehr als \(p^\alpha\) Gruppen \(\mathfrak{B}\) der Ordnung \(q^\beta\).

Von den \(p^\alpha\) Gruppen \(\mathfrak{B}\) können nicht je zwei theilerfremd sein. Sonst enthielten sie zusammen \((q^\beta - 1)p^\alpha + 1\) Elemente, und folglich enthielte \(\mathfrak{H}\) nur eine Gruppe \(\mathfrak{A}\). Wählt man zwei der Gruppen \(\mathfrak{B}\) so, dass die Ordnung \(q^\delta\) ihres grössten gemeinsamen Divisors \(\mathfrak{D}\) möglichst gross ist, so ist \(\delta > 0\). Die mit \(\mathfrak{D}\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{D}'\) der Ordnung \(p^\varrho q^\sigma\), wo \(\varrho > 0\) und \(\sigma > \delta\) ist. Ist \(\varrho = \alpha\), so ist \(\mathfrak{H}\) zusammengesetzt, nämlich falls \(\sigma < \beta\) ist, weil \(\mathfrak{D}'\) jedes invariante Element \(B\) jeder durch \(\mathfrak{D}\) theilbaren Gruppe \(\mathfrak{B}\) enthält, und falls \(\sigma = \beta\) ist, weil \(\mathfrak{D}\) eine invariante Untergruppe von \(\mathfrak{H}\) ist.

3) Die Annahme \(\varrho < \alpha\) aber ist unzulässig. Denn sei \(\mathfrak{R}\) eine in \(\mathfrak{D}'\) enthaltene Gruppe der Ordnung \(p^\varrho\). Dann ist \(\mathfrak{D}\) mit jedem Elemente von \(\mathfrak{R}\) vertauschbar, aber kein Element von \(\mathfrak{D}\) ausser \(E\). Nach Satz II ist folglich \(q^\delta \equiv 1 \pmod{p}\), also \(\delta = \mu\), mithin \(\sigma > \mu > \lambda\).

Da \(\varrho < \alpha\) ist, so ist \(\mathfrak{R}\) in einer Gruppe der Ordnung \(p^{\varrho+1}\) als invariante Untergruppe enthalten. Sei \(P\) ein Element dieser Gruppe, das nicht in der Gruppe \(\mathfrak{D}'\) der Ordnung \(p^\varrho q^\sigma\) enthalten ist. Dann ist \(P^{-1}\mathfrak{D}P = \mathfrak{D}_1\) von \(\mathfrak{D}\) verschieden und mit jedem Elemente von \(P^{-1}\mathfrak{R}P = \mathfrak{R}\) vertauschbar.

\(\mathfrak{D}\) und \(\mathfrak{D}_1\) haben keinen Theiler gemeinsam. Denn ihr grösster gemeinsamer Theiler wäre mit jedem Elemente von \(\mathfrak{R}\) vertauschbar, aber keines seiner Elemente ausser \(E\). Daher wäre nach Satz II seine Ordnung \(\equiv 1 \pmod{p}\), also gleich \(q^\mu\), der Ordnung von \(\mathfrak{D}\).

Aus demselben Grunde haben \(\mathfrak{D}_1\) und \(\mathfrak{D}'\), die beide mit jedem Elemente von \(\mathfrak{R}\) vertauschbar sind, kein Element gemeinsam. Denn sonst wäre die Ordnung ihres grössten gemeinsamen Theilers gleich \(q^\mu\), dieser Theiler wäre \(\mathfrak{D}_1\), wäre in \(\mathfrak{D}'\) enthalten, \(\mathfrak{D}\) wäre also mit jedem Elemente von \(\mathfrak{D}_1\) vertauschbar. Folglich wäre \(\mathfrak{D}\mathfrak{D}_1\) eine Gruppe der Ordnung \(q^{2\mu}\), während \(h\) nur durch \(q^\beta\) theilbar ist, und \(\beta = \lambda + \mu < 2\mu\) ist.

\NFolio{F106}{194}Kein Element von \(\mathfrak{D}_1\) ausser \(E\) ist in \(\mathfrak{D}'\) enthalten, also mit \(\mathfrak{D}\) vertauschbar. Transformirt man daher \(\mathfrak{D}\) mit jedem Elemente von \(\mathfrak{D}_1\), so erhält man \(q^\mu\) verschiedene mit \(\mathfrak{D}\) conjugirte Gruppen. Da \(\mathfrak{D}\) mit \(p^\varrho q^\sigma\) Elementen von \(\mathfrak{H}\) vertauschbar ist, so enthält \(\mathfrak{H}\) genau \(p^{\alpha-\varrho} q^{\beta-\sigma}\) mit \(\mathfrak{D}\) conjugirte Gruppen. Folglich ist \(q^\mu < p^{\alpha-\varrho} q^{\beta-\sigma}\). Nun ist \(q^\mu = 1 + rp^\alpha\) und \(p^\alpha \equiv 1 \pmod{q^\lambda}\), also da \(\lambda < \mu\) ist, \(r \equiv -1 \pmod{q^\lambda}\). Daher ist
\[q^\mu = 1 - p^\alpha + sp^\alpha q^\lambda > p^\alpha(q^\lambda - 1).\]
Mithin ist
\[p^\alpha(q^\lambda - 1) < p^{\alpha-\varrho} q^{\beta-\sigma}, \qquad p^\varrho(q^\lambda - 1) < q^{\lambda-(\sigma-\mu)}.\]
Da aber \(\varrho > 0\) und \(\sigma > \mu\) ist, so ist
\[p^\varrho > 1, \qquad q^\lambda - 1 > q^{\lambda-(\sigma-\mu)}.\]
Daher kann der betrachtete Fall (\(\varrho < \alpha\)) nicht eintreten.

IV. \emph{Sind \(p\) und \(q\) zwei verschiedene Primzahlen, gehört \(q \pmod{p}\) zum Exponenten \(\mu\), und ist \(\beta \leq 2\mu\), so ist jede Gruppe der Ordnung \(p^\alpha q^\beta\) auflösbar.}

Auch hier genügt es zu zeigen dass \(\mathfrak{H}\) keine einfache Gruppe ist. Dies ergiebt sich aus dem Satze III, wenn \(\mathfrak{A}'\) die Ordnung \(p^\alpha q^{\beta-\mu}\) hat, also stets, wenn \(\beta < 2\mu\) ist. Es ist also nur der Fall zu betrachten, wo \(\beta = 2\mu\) und \(\mathfrak{A}' = \mathfrak{A}\) ist. Dann enthält \(\mathfrak{H}\) \(q^{2\mu}\) Gruppen \(\mathfrak{A}\). Sind je zwei derselben theilerfremd, so ist \(\mathfrak{B}\) eine invariante Untergruppe von \(\mathfrak{H}\). Seien also \(\mathfrak{D}\) und \(\mathfrak{D}'\) die in Satz I definirten Gruppen, und seien ihre Ordnungen \(p^\delta > 1\) und \(d' = p^\varrho q^\sigma\). Dann werde ich zunächst zeigen, dass \(\mathfrak{H}\) zusammengesetzt ist, wenn nicht 1) \(\sigma = \mu\) und 2) \(\varrho = \alpha\) ist.

1) \(\sigma = \mu\): Die Gruppe \(\mathfrak{D}'\) enthält mehrere Gruppen \(\mathfrak{R}\) der Ordnung \(p^\varrho\), also \(q^\mu\) oder \(q^{2\mu}\). Im letzteren Falle ist \(\mathfrak{D}\) in allen \(q^{2\mu}\) mit \(\mathfrak{A}\) conjugirten Gruppen enthalten, und eine invariante Untergruppe von \(\mathfrak{H}\). Sei also \(q^\mu\) die Anzahl der Gruppen \(\mathfrak{R}\), demnach \(\sigma \geq \mu\).

Sei \(\mathfrak{S}\) eine in \(\mathfrak{D}'\) enthaltene Gruppe der Ordnung \(q^\sigma\), und \(\mathfrak{B}\) eine durch \(\mathfrak{S}\) theilbare Gruppe der Ordnung \(q^{2\mu}\). Ist \(\mathfrak{A}\) durch \(\mathfrak{D}\) theilbar, so ist \(\mathfrak{D}\) mit \(p^\varrho\) Elementen von \(\mathfrak{A}\) vertauschbar. Transformirt man also \(\mathfrak{D}\) mit den \(p^\alpha\) Elementen von \(\mathfrak{A}\), so erhält man \(p^{\alpha-\varrho}\) mit \(\mathfrak{D}\) conjugirte Gruppen, deren eine gleich \(\mathfrak{D}\) ist. Dasselbe gilt für jede der \(q^\mu\) Gruppen \(\mathfrak{A}\), die durch \(\mathfrak{D}\) theilbar sind. Je zwei derselben haben ausser \(\mathfrak{D}\) keinen Theiler gemeinsam. \NFolio{F106}{195}Sie enthalten daher zusammen \((p^{\alpha-\varrho} - 1)q^\mu + 1\) verschiedene Gruppen, die mit \(\mathfrak{D}\) in \(\mathfrak{H}\) conjugirt sind. Im ganzen enthält \(\mathfrak{H}\), da \(\mathfrak{D}\) mit \(p^\varrho q^\sigma\) Elementen vertauschbar ist, \(p^{\alpha-\varrho} q^{2\mu-\sigma}\) solche Gruppen. Daher ist
\[(p^{\alpha-\varrho} - 1)q^\mu < p^{\alpha-\varrho} q^{2\mu-\sigma}, \qquad (p^{\alpha-\varrho} - 1)q^{\sigma-\mu} < p^{\alpha-\varrho}.\]
Folglich ist nicht \(\sigma > \mu\), sondern \(\sigma = \mu\).

Zu demselben Ergebniss führt die Bemerkung, dass die Gruppe \(\mathfrak{D}'\) in dem Falle \(\sigma > \mu\) ein Element \(\mathrm{O}\) der Ordnung \(q\) enthielte, das mit \(\mathfrak{R}\), aber nicht mit \(\mathfrak{A}\) vertauschbar wäre. Zwei verschiedene Gruppe\Sic{f764} \(\mathfrak{A}\) und \(\mathrm{O}^{-1}\mathfrak{A}\mathrm{O}\) können aber nicht eine Gruppe \(\mathfrak{R} = \mathrm{O}^{-1}\mathfrak{R}\mathrm{O}\) der Ordnung \(p^\varrho > p^\delta\) gemeinsam haben.

2) \(\varrho = \alpha\): Es giebt in \(\mathfrak{H}\) \(p^{\alpha-\varrho} q^\mu\) mit \(\mathfrak{D}\) conjugirte Gruppen, von denen mindestens \(p^{\alpha-\varrho} q^\mu - q^\mu + 1\) in den \(q^\mu\) Gruppen \(\mathfrak{A},\penalty300  \mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \ldots\) enthalten sind, die durch \(\mathfrak{D}\) theilbar sind. Jede dieser \(q^\mu\) Gruppen \(\mathfrak{A},\penalty300  \mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \ldots\) enthält eine der \(q^\mu\) Gruppen \(\mathfrak{R},\penalty300  \mathfrak{R}_1,\penalty300  \mathfrak{R}_2,\penalty300  \ldots\) der Ordnung \(p^\varrho\), durch die \(\mathfrak{D}'\) theilbar ist. Da \(\mathfrak{D}' = \mathfrak{R}\mathfrak{S}\) ist, so giebt es in \(\mathfrak{S}\) ein solches Element \(S\), dass \(S^{-1}\mathfrak{R}S = \mathfrak{R}_\varkappa\) ist. Ist also \(\mathfrak{R}\) in \(\mathfrak{A}\) enthalten, so ist \(\mathfrak{R}_\varkappa\) in \(\mathfrak{A}_\varkappa = S^{-1}\mathfrak{A}S\) enthalten. Je zwei der Gruppen \(\mathfrak{A},\penalty300  \mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \ldots\) können also durch ein Element von \(\mathfrak{S}\) in einander transformirt werden.

Nun sei \(\mathfrak{S}\) \emph{irgend} eine in \(\mathfrak{D}'\) enthaltene Gruppe der Ordnung \(q^\mu\), und \(\mathfrak{B}\) \emph{irgend} eine durch \(\mathfrak{S}\) theilbare Gruppe der Ordnung \(q^{2\mu}\). Dann ist \(\mathfrak{S}\) der grösste gemeinsame Theiler von \(\mathfrak{D}'\) und \(\mathfrak{B}\), und \(\mathfrak{D}\) ist mit den \(q^\mu\) Elementen von \(\mathfrak{S}\), aber mit keinen anderen Elemente von \(\mathfrak{B}\) vertauschbar. Transformirt man daher \(\mathfrak{D}\) mit den \(q^{2\mu}\) Elementen von \(\mathfrak{B}\), so erhält man \(q^\mu\) verschiedene mit \(\mathfrak{D}\) conjugirte Gruppen \(\mathfrak{D},\penalty300  \mathfrak{D}_1,\penalty300  \ldots,\penalty300  \mathfrak{D}_\varkappa,\penalty300  \ldots\), deren eine gleich \(\mathfrak{D}\) ist. Von den \(q^\mu - 1\) übrigen ist keine in einer der \(q^\mu\) Gruppen \(\mathfrak{A},\penalty300  \mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \ldots\) enthalten, die durch \(\mathfrak{D}\) theibar\Sic{f765} sind. Denn sei \(\mathrm{O}\) ein Element von \(\mathfrak{B}\), und sei \(\mathrm{O}\mathfrak{D}\mathrm{O}^{-1}\) in \(\mathfrak{A}\) enthalten. Dann ist \(\mathfrak{D}\) in \(\mathrm{O}^{-1}\mathfrak{A}\mathrm{O} = \mathfrak{A}_\varkappa\) enthalten. Wie oben gezeigt, ist aber auch \(S^{-1}\mathfrak{A}S = \mathfrak{A}_\varkappa\), wo \(S\) ein Element von \(\mathfrak{S}\), also auch von \(\mathfrak{B}\) ist. Daher ist \(\mathrm{O}S^{-1}\) mit \(\mathfrak{A}\) vertauschbar, also in \(\mathfrak{A}' = \mathfrak{A}\) enthalten, aber auch in \(\mathfrak{B}\), und folglich ist \(\mathrm{O}S^{-1} = E\), also ist \(\mathrm{O} = S\) in \(\mathfrak{S}\) enthalten. Ist also \(\mathrm{O}\) in \(\mathfrak{B}\), aber nicht in \(\mathfrak{S}\) enthalten, so ist \(\mathrm{O}\mathfrak{D}\mathrm{O}^{-1}\) in keiner der \(q^\mu\) Gruppen \(\mathfrak{A}\) enthalten, die durch \(\mathfrak{D}\) theilbar sind. Ist
\[\mathfrak{B} = \mathfrak{S} + \mathfrak{S}\mathrm{O}_1 + \mathfrak{S}\mathrm{O}_2 + \ldots\]
so ist \(\mathrm{O}_1\mathrm{O}_2^{-1}\) nicht in \(\mathfrak{S}\) enthalten. Transformirt man also \(\mathfrak{D}\) mit allen Elementen \NFolio{F106}{196}von \(\mathfrak{B}\), so erhält man \(q^\mu\) Gruppen \(\mathfrak{D},\penalty300  \mathfrak{D}_1 = \mathrm{O}_1^{-1}\mathfrak{D}\mathrm{O}_1,\penalty300  \mathfrak{D}_2 = \mathrm{O}_2^{-1}\mathfrak{D}\mathrm{O}_2,\penalty300  \ldots\), von denen ausser \(\mathfrak{D}\) keine in einer der \(q^\mu\) Gruppen \(\mathfrak{A},\penalty300  \mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \ldots\) enthalten ist. Diese aber enthalten von den \(p^{\alpha-\varrho} q^\mu\) mit \(\mathfrak{D}\) conjugirten Gruppen mindestens \(p^{\alpha-\varrho} q^\mu - q^\mu + 1\). Daher enthalten sie auch nicht mehr, genau \(q^\mu - 1\) der mit \(\mathfrak{D}\) conjugirten Gruppen, etwa \(\mathfrak{D}_1,\penalty300  \mathfrak{D}_2,\penalty300  \ldots,\penalty300  \mathfrak{D}_\varkappa,\penalty300  \ldots\) sind in keiner durch \(\mathfrak{D}\) theilbaren Gruppe \(\mathfrak{A}\) enthalten, und die \(q^\mu\) Gruppen \(\mathfrak{D},\penalty300  \mathfrak{D}_1,\penalty300  \mathfrak{D}_2,\penalty300  \ldots\) und keine anderen findet man, indem man \(\mathfrak{D}\) mit den \(q^{2\mu}\) Elementen \emph{irgend} einer Gruppe \(\mathfrak{B}\) transformirt, die mit \(\mathfrak{D}'\) einen Theiler \(\mathfrak{S}\) der Ordnung \(q^\mu\) gemeinsam hat. Diese geistreiche Überlegung bildet den Kern des Beweises, den Herr C. \textsc{Jordan} für die Auflösbarkeit der Gruppen der Ordnung \(p^\alpha q^2\) gegeben hat.

Nun sei \(P\) irgend ein Element von \(\mathfrak{D}'\), und \(\mathrm{O}\) irgend ein Element von \(\mathfrak{B}\). Dann kann man zu den \(q^\mu\) Gruppen \(\mathfrak{D},\penalty300  \mathfrak{D}_1,\penalty300  \mathfrak{D}_2,\penalty300  \ldots,\penalty300  \mathfrak{D}_\varkappa,\penalty300  \ldots\) auch gelangen, indem man statt \(\mathfrak{B}\) die Gruppe \(P^{-1}\mathfrak{B}P\) benutzt, die mit \(\mathfrak{D}'\) die Gruppe \(P^{-1}\mathfrak{S}P\) gemeinsam hat. Transformirt man also \(\mathfrak{D}\) mit dem Elemente \(P^{-1}\mathrm{O}P\) der Gruppe \(P^{-1}\mathfrak{B}P\), so erhält man eine jener Gruppe\Sic{f766} \(\mathfrak{D}_\varkappa\). Es giebt aber auch in \(\mathfrak{B}\) ein Element \(\mathrm{O}'\), das \(\mathfrak{D}\) in \(\mathfrak{D}_\varkappa\) transformirt. Daher ist \(P^{-1}\mathrm{O}P\mathrm{O}'^{-1}\) mit \(\mathfrak{D}\) vertauschbar, also in \(\mathfrak{D}'\) enthalten. Mithin ist auch \(\mathrm{O}P\mathrm{O}'^{-1} = P'\) in \(\mathfrak{D}'\) enthalten. Sind also \(P\) und \(\mathrm{O}\) irgend zwei Elemente von \(\mathfrak{D}'\) und \(\mathfrak{B}\), so giebt es in diesen Gruppen zwei solche Elemente \(P'\) und \(\mathrm{O}'\), dass \(\mathrm{O}P = P'\mathrm{O}'\) ist. Daher sind \(\mathfrak{B}'\) und \(\mathfrak{D}\)\Sic{f767} mit einander vertauschbar, ihr Product \(\mathfrak{B}'\mathfrak{D} = \mathfrak{D}\mathfrak{B}'\)\Sic{f768} ist eine Gruppe, deren Ordnung gleich \(p^\varrho q^{2\mu}\) ist, weil der grösste gemeinsame Divisor \(\mathfrak{S}\) von \(\mathfrak{D}\) und \(\mathfrak{B}'\)\Sic{f769} die Ordnung \(q^\mu\) hat.

Ist aber \(A\) ein invariantes Element einer der durch \(\mathfrak{D}\) theilbaren Gruppen \(\mathfrak{A}\), so ist \(A\) in \(\mathfrak{D}'\), also auch in \(\mathfrak{B}\mathfrak{D}'\) enthalten. Ist also \(\varrho < \alpha\), so ist \(\mathfrak{H}\) zusammengesetzt.

3) Ist \(\varrho = \alpha\) und \(\sigma = \mu\), so enthält \(\mathfrak{H}\) genau \(q^\mu\) mit \(\mathfrak{D}\) conjugirte Gruppen \(\mathfrak{D}_\varkappa\). Die mit \(\mathfrak{D}_\varkappa\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{D}'_\varkappa\) der Ordnung \(p^\alpha q^\mu\). Sie enthält von den \(q^\mu\) mit \(\mathfrak{D}\) conjugirten Gruppen nur die eine \(\mathfrak{D}_\varkappa\), und von den \(q^{2\mu}\) mit \(\mathfrak{A}\) conjugirten Gruppen genau \(q^\mu\), nämlich die, welche durch \(\mathfrak{D}_\varkappa\) theilbar sind. Jede der \(q^{2\mu}\) Gruppen \(\mathfrak{A}\) enthält nur eine der \(q^\mu\) Gruppen \(\mathfrak{D}\). Jede der \(q^\mu\) Gruppen \(\mathfrak{D}\) ist in \(q^\mu\) der \(q^{2\mu}\) Gruppen \(\mathfrak{A}\) enthalten, und diese sind alle in \(\mathfrak{D}'\) enthalten. Zwei verschiedene Gruppen \(\mathfrak{D}'\) und \(\mathfrak{D}'_1\) haben keine Gruppe \(\mathfrak{A}\) gemeinsam.

Man wähle \(\mathfrak{D}'\) und \(\mathfrak{D}'_1\) so, dass sie beide durch eine Gruppe \(\mathfrak{T}\) theilbar \NFolio{F106}{197}sind, deren Ordnung \(p^\tau\) eine möglichst hohe Potenz von \(p\) ist. Dann ist \(\tau < \alpha\). Ist \(\tau > 0\), so hat \(\mathfrak{H}\) stets eine invariante Untergruppe: Die mit \(\mathfrak{T}\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppen\Sic{f770} \(\mathfrak{T}'\), deren Ordnung \(p^\varrho q^\sigma < h\) sei. Da \(\tau < \alpha\) ist, so ist \(\varrho > \tau\). Ist \(\sigma = 2\mu\), so ist \(\mathfrak{H}\) zusammengesetzt, weil \(\mathfrak{T}'\) ein Element \(A\) enthält, das in einer Gruppe \(\mathfrak{A}\) invariant ist. Sei also \(\sigma < 2\mu\).

Die in \(\mathfrak{T}'\) enthaltenen Gruppen \(\mathfrak{R},\penalty300  \mathfrak{R}_1,\penalty300  \mathfrak{R}_2,\penalty300  \ldots\) der Ordnung \(p^\varrho\) können nicht alle in \(\mathfrak{D}'\) enthalten sein. Denn \(\mathfrak{T}\) ist mit den Elementen einer in \(\mathfrak{D}'_1\) enthaltenen Gruppe der Ordnung \(p^{\tau+1}\) vertauschbar. Diese ist also in \(\mathfrak{T}'\), mithin in einer der Gruppen \(\mathfrak{R},\penalty300  \mathfrak{R}_1,\penalty300  \ldots\), also in \(\mathfrak{D}'\) enthalten, während die Ordnung des grössten gemeinsamen Theilers von \(\mathfrak{D}\)\Sic{f771} und \(\mathfrak{D}'_1\) nur durch \(p^\tau\) theilbar ist. Damit ist der Fall erledigt, wo \(\mathfrak{T}'\) nur eine Gruppe \(\mathfrak{R}\) enthält.

Im anderen Falle enthält \(\mathfrak{T}'\), da \(\sigma < 2\mu\) ist, \(q^\mu\) Gruppen \(\mathfrak{R},\penalty300  \mathfrak{R}_1,\penalty300  \ldots\). Von diesen sind nicht zwei in \(\mathfrak{D}'\) enthalten. Denn sonst wäre der grösste gemeinsame Theiler von \(\mathfrak{T}'\) und \(\mathfrak{D}'\) eine Gruppe der Ordnung \(p^\varrho q^\vartheta\) und enthielte zwei, also \(q^\mu\) der Gruppen \(\mathfrak{R}\), und folglich wären die \(q^\mu\) Gruppen \(\mathfrak{R}\) alle in \(\mathfrak{D}'\) enthalten. Ist also \(\mathfrak{R}_\varkappa\) in \(\mathfrak{D}'_\varkappa\) enthalten, so sind die \(q^\mu\) Gruppen \(\mathfrak{D}',\penalty300  \mathfrak{D}'_1,\penalty300  \mathfrak{D}'_2,\penalty300  \ldots\) alle unter einander verschieden. Die \(q^\mu\) mit \(\mathfrak{D}'\) conjugirten Gruppen sind folglich alle durch \(\mathfrak{T}\) theilbar, also ist \(\mathfrak{H}\) zusammengesetzt.

Sei demnach \(\tau = 0\). Dann haben zwei der \(q^\mu\) Gruppen \(\mathfrak{D}'\) kein Element gemeinsam, dessen Ordnnng\Sic{f772} eine Potenz von \(p\) ist. Nun enthält \(\mathfrak{D}'\) \(q^\mu\) Gruppen \(\mathfrak{A}\), die durch \(\mathfrak{D}\) theilbar sind, sonst aber kein Element gemeinsam haben. Daher enthält \(\mathfrak{D}'\) ausser dem Hauptelemente \((p^\alpha - p^\delta)q^\mu + p^\delta - 1\) Elemente, deren Ordnungen in \(p^\alpha\) aufgehen, und die \(q^\mu\) mit \(\mathfrak{D}'\) conjugirten Gruppen enthalten
\[p^\alpha q^{2\mu} - (q^\mu - 1)(p^\delta q^\mu + 1)\]
solche Elemente. Die Anzahl der Elemente von \(\mathfrak{H}\), deren Ordnungen in \(p^\alpha\) aufgehen, ist aber durch \(p^\alpha\) theilbar. Daher ist \(q^\mu \equiv 1 \pmod{p^\alpha}\).

4) Sei \(\mathrm{O}\) ein Element von \(\mathfrak{H}\), dessen Ordnung eine Potenz von \(q\) ist. Die mit \(\mathrm{O}\) vertauschbaren Elemente von \(\mathfrak{H}\) bilden eine Gruppe \(\mathfrak{G}\) der Ordnung \(p^\varrho q^\sigma\). Man kann \(\mathrm{O}\) so wählen, dass \(\varrho > 0\) ist. Denn sonst enthielte \(\mathfrak{H}\) kein Element, dessen Ordnung durch \(p\) und \(q\) theilbar ist, also
\[(q^\mu - 1)(p^\delta q^\mu + 1) + 1 = p^\delta q^{2\mu} - (p^\delta - 1)q^\mu\]
Elemente, deren Ordnungen in \(q^{2\mu}\) aufgehen. Diese Anzahl muss durch \(q^{2\mu}\) theilbar sein. Daher wäre \(p^\delta \equiv 1 \pmod{q^\mu}\), während \(q^\mu \equiv 1 \pmod{p^\alpha}\) ist.

\NFolio{F106}{198}Seien \(\mathfrak{R}\) und \(\mathfrak{S}\) zwei in \(\mathfrak{T}\)\Sic{f773} enthaltene Gruppen der Ordnungen \(p^\varrho\) und \(q^\sigma\), \(\mathfrak{B}\) eine durch \(\mathfrak{S}\) theilbare Gruppe der Ordnung \(q^{2\mu}\), \(B\) ein invariantes Element von \(\mathfrak{B}\). Dann ist \(B\) in \(\mathfrak{G}\) enthalten. Ist also \(\varrho = \alpha\), so ist \(\mathfrak{H}\) zusammengesetzt. Sei also \(0 < \varrho < \alpha\). \(B\) ist nicht in der Gruppe \(\mathfrak{D}'\) der Ordnung \(p^\alpha q^\mu\) enthalten, also nicht mit \(\mathfrak{D}\), und auch nicht mit \(\mathfrak{D}'\) vertauschbar. Daher ist \(\mathfrak{R}\) von \(B^{-1}\mathfrak{R}B\) verschieden. Denn sonst wäre \(\mathfrak{R} = B^{-1}\mathfrak{R}B\) in den beiden verschiedenen Gruppen \(\mathfrak{D}'\) und \(B^{-1}\mathfrak{D}'B\) enthalten, während diese nach der gemachten Annahme keinen Theiler gemeinsam haben, dessen Ordnung eine Potenz von \(p\) ist. Folglich enthält \(\mathfrak{G}\) mehrere Gruppen \(\mathfrak{R},\penalty300  \mathfrak{R}_1,\penalty300  \mathfrak{R}_2,\penalty300  \ldots\), also \(q^\mu\) oder \(q^{2\mu}\). Im letzteren Falle wäre \(\sigma = 2\mu\), und wäre \(\mathfrak{R}\) mit keinem Elemente von \(\mathfrak{G}\) vertauchbar\Sic{f774}, dessen Ordnung eine Potenz von \(q\) ist. Da aber \(\mathfrak{R}\) mit \(\mathrm{O}\) vertauschbar ist, so enthält \(\mathfrak{G}\) genau \(q^\mu\) Gruppen \(\mathfrak{R}\). Von diesen sind nicht zwei in \(\mathfrak{D}'\) enthalten. Denn sonst enthielte auch der grösste gemeinsame Theiler von \(\mathfrak{G}\) und \(\mathfrak{D}'\) zwei, also \(q^\mu\), also alle Gruppen \(\mathfrak{R}\). Mithin enthielte \(\mathfrak{D}'\) die Gruppe \(B\mathfrak{R}B^{-1}\), und \(\mathfrak{R}\) wäre in den beiden verschiedenen Gruppen \(\mathfrak{D}'\) und \(B^{-1}\mathfrak{D}'B\) enthalten.

Ist also \(\mathfrak{R}_\varkappa\) in \(\mathfrak{D}'_\varkappa\) enthalten, so sind die \(q^\mu\) Gruppen \(\mathfrak{D}'_\varkappa\) alle unter einander verschieden. Nun ist \(\mathrm{O}\) mit \(\mathfrak{R}_\varkappa\) vertauschbar, also auch mit \(\mathfrak{D}'_\varkappa\), weil sonst die beiden Gruppen \(\mathfrak{D}'_\varkappa\) und \(\mathrm{O}^{-1}\mathfrak{D}'_\varkappa\mathrm{O}\) verschieden und beide durch \(\mathfrak{R}_\varkappa\) theilbar wären. Folglich ist \(\mathrm{O}\) in \(\mathfrak{D}'_\varkappa\) enthalten, also in allen mit \(\mathfrak{D}'\) conjugirten Gruppen, und mithin ist \(\mathfrak{G}\)\Sic{f775} keine einfache Gruppe.

Zum Beweise der Auflösbarkeit jeder Gruppe \(\mathfrak{H}\) der Ordnung \(p^\alpha q^2\) reichen die unter 1) und 2) angestellten Überlegungen aus. Denn jede Gruppe \(\mathfrak{B}\) der Ordnung \(q^2\) ist eine commutative. Enthält daher \(\mathfrak{H}\) eine Gruppe der Ordnung \(p^\alpha q\), so ist ein darin enthaltenes Element \(B\) der Ordnung \(q\) ein invariantes Element jeder durch \(B\) theilbaren Gruppe \(\mathfrak{B}\) der Ordnung \(q^2\).

Damit ist der Beweis durch rein gruppentheoretische Betrachtungen geführt, ohne jede Hülfe der Substitutionstheorie, d. h. ohne Benutzung irgend einer Darstellung der Gruppe \(\mathfrak{G}\)\Sic{f776}.

\selectlanguage{german}\frenchspacing
\UnitStart{F56}{1}{1903a. Die Einheiten der symmetrischen Gruppe}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1903, pp.~328–358}
\NFolio{F56}{328}\ChapTitle{Über die charakteristischen Einheiten der symmetrischen Gruppe.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
In meiner Arbeit \emph{\Go{de-F97}{Über die Charaktere der symmetrischen Gruppe}}, Sitzungsberichte 1900, (im Folgenden \emph{Sym.} citirt), stelle ich eine ganze Function mehrerer Variabeln auf, deren Entwicklungscoefficienten die Werthe der \(k\) Charaktere der symmetrischen Gruppe \(\mathfrak{H}\) des Grades \(n\) sind für eine bestimmte der \(k\) Classen, worin die \(h = n!\) Substitutionen von \(\mathfrak{H}\) zerfallen. Die \(k\) verschiedenen Charaktere \(\chi^{(\varkappa)}\) können den \(k\) Zerlegungen der Zahl \(n\) in positive Summanden \(n = \varkappa_1 + \varkappa_2 + \cdots + \varkappa_\mu\) zugeordnet werden. Besteht die \(\varrho^{\mathrm{te}}\) Classe aus allen Substitutionen, die \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\) Cyklen der Grade \(1,\penalty300  2,\penalty300  3,\penalty300  \cdots\) enthalten, so erscheint jeder einzelne Charakter \(\chi_\varrho\) als ganze Function der Zahlen \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\). Der zu \((\varkappa)\) associirten Zerlegung \(n = \varkappa'_1 + \varkappa'_2 + \cdots + \varkappa'_\nu\) entspricht der zu \(\chi^{(\varkappa)}\) associirte Charakter \(\chi^{(\varkappa')}\). Diese Beziehung ist aber aus der für \(\chi_\varrho\) gegebenen Formel nur durch recht umständliche Betrachtungen abzuleiten.

Es giebt nun eine zweite, von der dort entwickelten durchaus verschiedene Darstellung der \(k^2\) Zahlen \(\chi_\varrho^{(\varkappa)}\). Darin erscheint \(\chi^{(\varkappa)}\) für eine bestimmte der \(k\) Classen als Function der Zahlen \(\varkappa_1,\penalty300  \cdots \varkappa_\mu,\penalty300  \varkappa'_1,\penalty300  \cdots \varkappa'_\nu\), die symmetrisch oder alternirend ist, je nachdem die Substitutionen der Classe gerade oder ungerade sind. Die Art der Abhängigkeit lässt sich in überraschend einfacher Weise beschreiben und ableiten und ist in den Sätzen I, II und III des \Go{de-F56-s8}{§ 8} ausgesprochen. Aber es dürfte nicht leicht sein, sie, wie bei der ersten Darstellung, in Gestalt fertiger Formeln auszudrücken (vergl. \Go{de-F56-s12}{§ 12}).

Jedem der \(k\) Charaktere \(\chi\) entspricht eine primitive Darstellung der Gruppe \(\mathfrak{H}\) durch lineare Substitutionen. Um diese zu erhalten, reicht aber die Kenntniss der \(k\) Werthe \(\chi_\varrho\) nicht aus, sondern dazu muss noch ein anderes System von \(h\) Zahlen berechnet werden, wofür ich hier den Namen einer für die Gruppe \(\mathfrak{H}\) \emph{charakteristischen Einheit} einführe. Aus den \(h\) Werthen, die eine solche Einheit für die \(h\) Elemente von \(\mathfrak{H}\) besitzt, lassen sich die \(k\) Werthe, die der entsprechende Charakter \(\chi\) für die \(k\) Classen von Elementen annimmt, ohne Weiteres \NFolio{F56}{329}erhalten. Ein gewisser Vorzug der hier gegebenen Methode vor der früheren besteht darin, dass sie in der einfachsten Art für jede primitive Darstellung der symmetrischen Gruppe eine charakteristische Einheit giebt. Wie sich dabei zeigt, kann man die \(h\) linearen Substitutionen jeder primitiven Darstellung der symmetrischen Gruppe so wählen, dass ihre Coefficienten sämmtlich rationale Zahlen sind.

In \Go{de-F56-s1}{§ 1} und § \Go{de-F56-s2}{2} setze ich die Eigenschaften der für eine Gruppe charakteristischen Einheiten ausführlicher auseinander, als in meinen Arbeiten \emph{\Go{de-F93}{Über die Darstellungen der endlichen Gruppen durch lineare Substitutionen}}, Sitzungsberichte 1897 und 1899, (im Folgenden \emph{D.} I. und \emph{D.} II. citirt). Die primitiven Einheiten, die ich dort allein betrachtet habe, untersuche ich genauer in \Go{de-F56-s2}{§ 2}. In \Go{de-F56-s3}{§ 3} betrachte ich die Einheiten, die aus Einheiten einer Untergruppe erhalten werden, und gelange dadurch zu neuen Beweisen für die Sätze, die ich in meiner Arbeit \emph{\Go{de-F94}{Über Relationen zwischen den Charakteren einer Gruppe und denen ihrer Untergruppen}}, Sitzungsberichte 1898, (im Folgenden \emph{Rel.} citirt) entwickelt habe. In \Go{de-F94-s4}{§ 4} und § \Go{de-F94-s5}{5} ziehe ich aus meiner früheren Darstellung der Charaktere der symmetrischen Gruppe einige Folgerungen, mit deren Hülfe ich in \Go{de-F56-s6}{§ 6} und § \Go{de-F56-s8}{8} auf zwei verschiedenen Wegen die neue Darstellung ableite.

In dem zweiten Theile der Arbeit nehme ich die ganze Untersuchung von Neuem auf, gebe eine von der früheren völlig unabhängige Herleitung der Charaktere, entwickle in \Go{de-F56-s7}{§ 7} den gedanklichen, in \Go{de-F56-s9}{§§ 9}--\Go{de-F56-s11}{11} den formalen Inhalt der neuen Theorie und berechne endlich in \Go{de-F56-s12}{§ 12} nach dieser Methode die Werthe der Charaktere für einige specielle Classen.

\Head{\SecMark{F56-s1}{§ 1}§ 1.}
Seien \(R,\penalty300  S,\penalty300  T,\penalty300  \cdots\) die Elemente einer Gruppe \(\mathfrak{H}\) der Ordnung \(h\), und \((R),\penalty300  (S),\penalty300  (T),\penalty300  \cdots\) Matrizen \(n^{\mathrm{ten}}\) Grades, die eine mit \(\mathfrak{H}\) homomorphe Gruppe bilden. Sind dann \(x_R,\penalty300  x_S,\penalty300  x_T,\penalty300  \cdots\) \(h\) unabhängige Variabele, so nenne ich die Matrix
\[(X) = (R)x_R + (S)x_S + (T)x_T + \cdots = \sum (R)x_R\]
die dieser \emph{Darstellung} von \(\mathfrak{H}\) \emph{entsprechende} oder eine zur Gruppe \(\mathfrak{H}\) \emph{gehörige Matrix.} Seien \(y_R,\penalty300  y_S,\penalty300  y_T,\penalty300  \cdots\) ein zweites System von \(h\) unabhängigen Variabeln, und sei\FA{q-F56-1-1}
\[z_T = \sum x_R y_S \qquad (RS = T), \tag{1.}\]
worin \(R\) und \(S\) alle Elemente von \(\mathfrak{H}\) durchlaufen, deren Product \(RS = T\) ist. Ist dann \((Y) = \sum (R)y_R\) und \((Z) = \sum (R)z_R\), so ist \((X)(Y) = (Z)\), \NFolio{F56}{330}und umgekehrt ist durch diese Gleichung \((X)\) als eine zu \(\mathfrak{H}\) gehörige Matrix charakterisirt. Ich habe mich in meinen Untersuchungen (\emph{D.} I. und \emph{D.} II.) auf den Fall beschränkt, wo die Determinanten der Matrizen \((R),\penalty300  (S),\penalty300  (T),\penalty300  \cdots\) von Null verschieden sind. Die benutzten Methoden lassen sich aber auch auf den Fall anwenden, wo diese Bedingung nicht erfüllt ist (am einfachsten, indem man \((E)\) auf die Normalform bringt).

Ist die Darstellung eine \emph{primitive}, so ist die Determinante der Matrix \((X)\) ein \emph{Primfactor} \(\Phi(x)\) der Gruppendeterminante \(|x_{RS^{-1}}|\). Ist \(n = f\) der Grad von \(\Phi\), so bezeichne ich den Coefficienten von \(u^{f-1}\) in \(\Phi(x + u\varepsilon)\), den ich die \emph{Spur} der Primfunction \(\Phi\) nenne, abweichend von meinen bisherigen Festsetzungen mit \(\sum \chi(R^{-1})x_R\), und nenne \(\chi(R)\) den der Primfunction \(\Phi\) oder der betrachteten Darstellung entsprechenden (einfachen) \emph{Charakter} von \(\mathfrak{H}\).

Ist die Darstellung aber keine primitive, so kann eine ihr äquivalente Darstellung in eine Anzahl völlig bestimmter primitiver Darstellungen zerlegt werden. Findet sich darunter die dem Charakter \(\chi^{(\lambda)}(R)\) entsprechende \(r_\lambda\) \((\geq 0)\) Mal, so ist die Spur der Matrix \((X)\) gleich \(\sum \varphi(R^{-1})x_R\), worin
\[\varphi(R) = \sum\limits_{\lambda} r_\lambda \chi^{(\lambda)}(R)\]
ein \emph{zusammengesetzter Charakter} von \(\mathfrak{H}\) ist. So nenne ich, zweckmässiger als früher, eine lineare Verbindung der Charaktere nur dann, wenn ihre Coefficienten \emph{positive} \((\geq 0)\) ganze Zahlen sind, weil nur einer solchen Verbindung eine Darstellung von \(\mathfrak{H}\) entspricht.

Ein System von \(h\) Grössen \(a_R\), die nicht alle verschwinden, und den Bedingungen\FA{q-F56-1-2}
\[\sum a_R a_S = a_T \qquad (RS = T) \tag{2.}\]
genügen, nenne ich eine für die Gruppe \(\mathfrak{H}\) \emph{charakteristische Einheit.} Die Matrix \(h^{\mathrm{ten}}\) Grades \(A = (a_{RS^{-1}})\) genügt, ebenso wie jede zu \(\mathfrak{H}\) gehörige Matrix für \(x_R = a_R\), der Gleichung \(A^2 = A\), ihre charakteristische Determinante
\[|u\varepsilon_{RS^{-1}} - a_{RS^{-1}}| = (u - 1)^n u^{h-n}\]
zerfällt daher in lauter lineare Elementartheiler, mithin ist \(n\) der \emph{Rang} von \(A\). Ihre Spur ist ebenfalls
\[ha_E = n, \tag{3.}\]
da in einer Matrix die Summe der Hauptelemente der Summe der charakteristischen Wurzeln gleich ist. Ist also \(a_E = 0\), so genügt \(A\) bereits der Gleichung \(A = 0\). Damit folglich die Zahlen \(a_R\) nicht alle \NFolio{F56}{331}verschwinden, ist nothwendig und hinreichend, dass \(a_E\), also auch die Spur \(ha_E\) von Null verschieden ist.

Die Matrix \(h^{\mathrm{ten}}\) Grades \(X = (x_{RS^{-1}})\) heisst die \emph{Gruppenmatrix}, die Matrix \(\bar{X} = (x_{S^{-1}R})\) die \emph{antistrophe Gruppenmatrix.} Die Matrizen \(X\) und \(\bar{Y} = (y_{S^{-1}R})\) sind mit einander vertauschbar. Ist \(Z = XY\), so ist \(\bar{Z} = \bar{Y}\bar{X}\). Ist also \(A^2 = A\), so ist auch \(\bar{A}^2 = \bar{A}\).

Aus der Gleichung \(XY = Z\) folgt daher \(X\bar{A} \ldotp Y\bar{A} = Z\bar{A}\), und mithin ist
\[X\bar{A} = \bar{A}X = \bar{A}X\bar{A}\]
eine zur Gruppe \(\mathfrak{H}\) gehörige Matrix (\emph{D.} II, \Go{de-F96-s6}{§ 6}). Ihre Spur ist \(\sum\limits_{R,S} a_{S^{-1}R^{-1}S}\, x_R\), und folglich ist\FA{q-F56-1-4}
\[\varphi(R) = \sum\limits_{S} a_{S^{-1}RS} = \sum\limits_{\lambda} r_\lambda \chi^{(\lambda)}(R) \tag{4.}\]
ein zusammengesetzter Charakter von \(\mathfrak{H}\). Ich nenne ihn den durch die \emph{Einheit \(a_R\) bestimmten Charakter.} Ist \(\varphi(R)\) ein einfacher Charakter, so nenne ich die Einheit \(a_R\) eine \emph{primitive.} Da \(\varphi(E) = ha_E\) ist, so ist
\[n = \sum r_\lambda f^{(\lambda)} \tag{5.}\]
die Spur und zugleich der Rang der Matrix \(A\).

Ich habe \emph{D.} II, \Go{de-F96-s5}{§ 5} gezeigt, wie man einen\Sic{f517} und allgemeiner alle Einheiten finden kann, die einen gegebenen einfachen Charakter \(\chi(R)\) bestimmen, und wie man mit Hülfe einer solchen Einheit eine dem Charakter \(\chi(R)\) entsprechende primitive Darstellung von \(\mathfrak{H}\) erhält. Aus diesen Entwicklungen ergiebt sich auch die allgemeinste Lösung der analogen Aufgaben für einen beliebigen zusammengesetzten Charakter \(\varphi(R)\). Auf die Thatsache, dass jede Einheit einen (einfachen oder zusammengesetzten) Charakter von \(\mathfrak{H}\) erzeugt, hat mich Hr. \textsc{Issai Schur} aufmerksam gemacht.

Ist \(\chi(R)\) ein (einfacher) Charakter des Grades \(f\), der in der Summe \Go{de-q-F56-1-4}{(4.)} den Coefficienten \(r\) hat, so ist
\[\sum \varphi(R)\chi(S) = \frac{hr}{f} \chi(T) \qquad (RS = T).\]
Setzt man ferner\FA{q-F56-1-6}
\[\left(\frac{f}{h} \chi(RS^{-1})\right) = J, \tag{6.}\]
so ist diese Matrix mit jeder Gruppenmatrix vertauschbar und genügt der Gleichung \(J^2 = J\). (Die Einheit \(\frac{f}{h}\chi(R)\) bestimmt den Charakter \(f\chi(R)\)). Daher ist auch \((AJ)^2 = AJ\). Setzt man also
\[\sum a_R \chi(S) = \sum \chi(R)a_S = \frac{h}{f} b_T \qquad (RS = T) \tag{7.}\] \NFolio{F56}{332}oder einfacher \(AJ = JA = B\), so ist auch \(b_R\) eine Einheit. Ferner ist
\[\frac{h}{f} \sum\limits_{U} b_{U^{-1}TU} = \sum a_{U^{-1}RU} \chi(U^{-1}SU) = \sum a_{U^{-1}RU} \chi(S) = \sum \varphi(R)\chi(S),\]
und demnach ist
\[\sum\limits_{S} b_{S^{-1}RS} = r\chi(R) \tag{8.}\]
der von dieser Einheit bestimmte Charakter. Speciell ist \(hb_E = rf\), also\FA{q-F56-1-9}
\[\sum\limits_{R} \chi(R^{-1})a_R = r \tag{9.}\]
eine \emph{positive} (\(\geq 0\)) ganze Zahl, der Coefficient von \(\chi(R)\) in dem von \(A\) bestimmten zusammengesetzten Charakter \(\varphi(R)\).

Ist \(\varepsilon_E = 1\), aber \(\varepsilon_R = 0\), wenn \(R\) von dem Hauptelement verschieden ist, so ist \(\varepsilon_R\) eine den Charakter\FA{q-F56-1-10}
\[h\varepsilon_R = \sum\limits_{\lambda} f^{(\lambda)}\chi^{(\lambda)}(R) \tag{10.}\]
bestimmende Einheit. (\emph{\Go{de-F91}{Über Gruppencharaktere}}, \Go{de-F91-s3}{§ 3}, \Go{de-q-F91-3-5}{(5.)}, \Go{de-q-F91-3-6}{(6.)}). Die Matrix \(E = (\varepsilon_{RS^{-1}})\) ist die Hauptmatrix. Ist aber \(A^2 = A\), so ist auch \((E-A)^2 = E-A\). Daher ist \(\varepsilon_R - a_R\) eine Einheit, die den Charakter
\[\sum (f^{(\lambda)} - r_\lambda)\chi^{(\lambda)}(R)\]
bestimmt, und folglich ist \(r_\lambda \leq f^{(\lambda)}\). Mittels derselben Methoden, die ich \emph{D.} II, \Go{de-F96-s5}{§ 5} für primitive Einheiten benutzt habe, ergeben sich demnach die Sätze:

I. \emph{Bestimmt die Einheit \(A\) den zusammengesetzten Charakter}
\[\sum\limits_{S} a_{S^{-1}RS} = \sum\limits_{\lambda} r_\lambda \chi^{(\lambda)}(R),\]
\emph{so hat in dieser Summe \(\chi(R)\) als Coefficienten}
\[r = \sum\limits_{S} \chi(S^{-1})a_S,\]
\emph{eine positive (\(\geq 0\)) ganze Zahl, die \(\leq f\) ist. Die Zahl \(ha_E = \sum r_\lambda f^{(\lambda)}\) ist die Spur und zugleich der Rang der Matrix \(A\).}

Zwei Gruppenmatrizen \(L\) und \(M\) heissen \emph{äquivalent}, wenn man eine Gruppenmatrix \(K\) von nicht verschwindender Determinante \(|K| = |k_{RS^{-1}}|\) so bestimmen kann, dass \(K^{-1}LK = M\), \(LK = KM\) wird.

II. \emph{Damit zwei charakteristische Einheiten äquivalent sind, ist nothwendig und hinreichend, dass sie denselben Charakter bestimmen.}

Sei \(A\) eine Einheit, \(\chi\) ein Charakter des Grades \(f\), \(\sum\limits_{S} \chi(S^{-1})a_S = r\), und \(J\) die Matrix \Go{de-q-F56-1-6}{(6.)}, dann gilt der Satz:

III. \emph{Ist \(r = 0\), so ist \(AJ = 0\). Ist aber \(r > 0\), so ist \(AJ = JA = B\) oder}
\[\frac{f}{h} \sum\limits_{S} \chi(RS^{-1})a_S = b_R\]
\emph{ebenfalls eine Einheit, die den Charakter \(r\chi(R)\) bestimmt.}

\NFolio{F56}{333}\emph{Sind \(A\) und \(AJ\) äquivalent, so ist \(AJ = A\). Ist umgekehrt \(AJ = A\), so ist der von \(A\) bestimmte Charakter \(r\chi(R)\) ein Vielfaches eines einfachen Charakters, und \(rf = ha_E\) ist die Spur (der Rang) von \(A\).}

\Head{\SecMark{F56-s2}{§ 2}§ 2.}
Bestimmt die Einheit \(a_R\) den Charakter \(\varphi(R)\), und eine andere Einheit \(b_R\) den Charakter
\[\sum\limits_{S} b_{S^{-1}RS} = \psi(R) = \sum s_\lambda \chi^{(\lambda)}(R),\]
so ist
\[\sum\limits_{R} \varphi(R^{-1})\psi(R) = h \sum\limits_{\lambda} r_\lambda s_\lambda = hm.\]
Nun ist
\[\varphi(R) = \sum\limits_{S} a_{SRS^{-1}}, \qquad \psi(R) = \sum\limits_{T} b_{T^{-1}RT},\]
also (wenn man \(R\) durch \(S^{-1}RS\) ersetzt)
\[hm = \sum\limits_{R,S,T} a_{R^{-1}} b_{T^{-1}S^{-1}RST}.\]
Nun durchläuft \(ST\) die \(h\) Elemente \(S\) von \(\mathfrak{H}\), jedes \(h\) Mal, daher ist
\[m = \sum\limits_{R,S} a_{R^{-1}} b_{S^{-1}RS} = \sum\limits_{R,S} a_{RS} b_{R^{-1}S^{-1}} = \sum\limits_{R} a_{R^{-1}} \psi(R) = \sum\limits_{R} b_{R^{-1}} \varphi(R)\]
die Spur der Matrix \(A\bar{B} = \bar{B}A\), und da \((A\bar{B})^2 = (A\bar{B})\) ist, zugleich der Rang dieser Matrix.

Ich betrachte nun den Fall, wo \(m = 1\) ist, also, da die Zahlen \(r_\lambda\) und \(s_\lambda\) alle \(\geq 0\) sind, wo sowohl \(\varphi\) wie \(\psi\) den Charakter \(\chi\) nur ein Mal enthalten, sonst aber keinen Charakter gemeinsam haben. Dann hat die Matrix
\[A\bar{B} = (\sum\limits_{T} a_{RT^{-1}} b_{S^{-1}T})\]
den Rang 1. Daher verschwinden auch in der Matrix
\[c_{R,S} = \sum\limits_{T} a_{RT^{-1}} b_{ST} = \sum\limits_{T} a_{RTS} b_{T^{-1}} = \sum\limits_{T} a_{T^{-1}} b_{STR}\]
die Determinanten zweiten Grades, mithin ist
\[c_{E,E}\, c_{R,S} = c_{R,E}\, c_{E,S},\]
also
\[hc_{E,E} \sum\limits_{S} c_{R,S^{-1}} x_S = c_{R,E} h \sum\limits_{S} c_{E,S^{-1}} x_S = c_{R,E}\, z,\]
und demnach
\[c \sum\limits_{R,S} a_{PR^{-1}} x_{RS^{-1}} b_{SQ^{-1}} = z \sum\limits_{R} a_{PR^{-1}} b_{RQ^{-1}}\]
oder\FA{q-F56-2-1}
\[c\, AXB = z\, AB, \tag{1.}\]
wo \(c\) und \(z\) die Spuren von \(AB\) und \(AXB\) (oder \(BAX\)) sind. Setzt man
\[\sum b_R a_S = d_T \qquad (RS = T),\] \NFolio{F56}{334}so ist
\[z = h \sum\limits_{R} d_{R^{-1}} x_R \qquad (D = BA). \tag{2.}\]

Durchläuft \(\chi'\) die \(k-1\) von \(\chi\) verschiedenen Charaktere von \(\mathfrak{H}\), und setzt man
\[J' = \left(\frac{f'}{h} \chi'(RS^{-1})\right),\]
so ist nach \Go{de-q-F56-1-10}{(10.)}, \Go{de-F56-s1}{§ 1} \(J + \sum J' = E\). Ist \(\chi'\) in \(\varphi\) (oder \(\psi\)) nicht enthalten, so ist \(AJ' = 0\) (oder \(BJ' = 0\)). Da \(J'\) mit jeder Gruppenmatrix vertauschbar ist, so ist demnach stets \(ABJ' = 0\), und mithin
\[AB = ABE = AB(J + \sum J') = ABJ = AJB.\]

Ehe ich daraus weitere Schlüsse ziehe, betrachte ich den Fall \(A = B\). Dann ist
\[m = \sum\limits_{R,S} a_{RS} a_{R^{-1}S^{-1}} = \sum r_\lambda^2\]
stets und nur dann gleich \(1\), wenn \(A\) eine primitive Einheit, \(\varphi = \chi\) ein einfacher Charakter ist:

I. \emph{Ist \(a_E\) von Null verschieden, und \(A^2 = A\), so besteht die nothwendige und hinreichende Bedingung dafür, dass \(A\) eine primitive Einheit ist, darin, dass die Spur von \(A\bar{A}\) gleich \(1\) ist,}\FA{q-F56-2-3}
\[\sum\limits_{R,S} a_{R^{-1}} a_{S^{-1}RS} = \sum\limits_{R,S} a_{RS} a_{R^{-1}S^{-1}} = 1. \tag{3.}\]

Die Spur von \(A^2 = A\) ist \(f\). Ist \(B = A\), so ist \(D = BA = A\). Mithin ist nach \Go{de-q-F56-2-1}{(1.)}\FA{q-F56-2-4}
\[fAXA = xA, \tag{4.}\]
wo
\[x = h \sum a_{R^{-1}} x_R \tag{5.}\]
die Spur von \(AX\) ist. Folglich ist \(f(AX)^2 = x(AX)\). Ist also \(x\) von Null verschieden, so ist \(\frac{f}{x} AX\) eine Einheit, deren Spur \(f\) ist. Da \(JA = A\) ist, so ist \(J(AX) = (AX)\), und folglich ist \(\chi\) der von dieser Einheit bestimmte Charakter.

II. \emph{Ist \(A\) eine primitive Einheit des Ranges \(f\), ist \(X\) eine beliebige Gruppenmatrix, und ist die Spur \(x\) der Matrix \(AX\) von Null verschieden, so ist \(\frac{f}{x} AX\) (und \(\frac{f}{x} XA\)) eine mit \(A\) äquivalente Einheit.}

Ich kehre nun zu den obigen Voraussetzungen zurück. Da \(\varphi\) den Charakter \(\chi\) nur einmal enthält, so ist \(AJ\) eine primitive Einheit, auf die ich den Satz II anwende. Ist also die Spur \(c\) von \((AJ)B = AB\) von Null verschieden, so ist \(\frac{f}{c} AJB\) eine mit \(AJ\) äquivalente Einheit.

\NFolio{F56}{335}III. \emph{Wenn die von den Einheiten \(A\) und \(B\) bestimmten zusammengesetzten Charaktere den Charakter \(\chi\) des Grades \(f\) jeder nur einmal enthalten, sonst aber keinen Charakter gemeinsam haben, (oder kürzer, wenn die Spur von \(A\bar{B}\)}
\[\sum\limits_{R,S} a_{R^{-1}} b_{S^{-1}RS} = \sum\limits_{R,S} a_{RS} b_{R^{-1}S^{-1}} = 1 \tag{6.}\]
\emph{ist), und wenn die Spur \(c\) von \(AB\) nicht verschwindet, so ist}
\[\frac{f}{c} AB \left(= \frac{f}{x} AXB\right)\text{\Sic{f518}}\]
\emph{eine den Charakter \(\chi\) bestimmende Einheit. Ist aber \(c = 0\), so ist entweder \(AB = 0\) oder \(BA = 0\).}

Ist \(Y\) eine beliebige Gruppenmatrix, so ist nach \Go{de-q-F56-2-4}{(4.)}
\[fA(YX)A = zA,\]
wo \(z\) die Spur von \(AYX\) oder \(XAY\) ist. Mithin ist
\[fX(AYXA)Y = zXAY, \qquad f(XAY)^2 = zXAY.\]
Ist also \(z\) von Null verschieden, so ist \(\frac{f}{z} XAY\) eine den Charakter \(\chi\) bestimmende Einheit. Mittels der oben benutzten Methoden folgt daraus:

Seien \(A,\penalty300  A',\penalty300  A'',\penalty300  \cdots\) mehrere Einheiten, \(\varphi,\penalty300  \varphi',\penalty300  \varphi'',\penalty300  \cdots\) die von ihnen bestimmten zusammengesetzten Charaktere, und sei \(AA'A'' \cdots = B\). Haben \(\varphi,\penalty300  \varphi',\penalty300  \varphi'',\penalty300  \cdots\) nicht alle einen Charakter \(\chi\) gemeinsam, so ist \(B = 0\). Haben sie nur einen Charakter \(\chi\) gemeinsam, und ist \(\chi\) in einem dieser Ausdrücke nur einmal enthalten, so ist \(\frac{f}{b} B\) eine den Charakter \(\chi\) bestimmende Einheit, vorausgesetzt, dass die Spur \(b\) von \(B\) nicht verschwindet.

Ein specieller Fall des Satzes, dass \(\frac{f}{z} XAY\) eine mit \(A\) äquivalente Einheit ist, ist der folgende Satz:

IV. \emph{Ist \(a_R\) eine primitive Einheit, sind \(P\) und \(Q\) zwei feste Elemente, und setzt man, falls \(a_{PQ}\) von Null verschieden ist,}
\[a_E\, a_{PRQ} = a_{PQ}\, b_R,\]
\emph{so ist \(b_R\) eine mit \(a_R\) äquivalente Einheit. Ist aber \(a_{PQ} = 0\) und \(a_{PRQ} = b_R\), so ist \(B^2 = 0\).}

Wenn \(A\) eine primitive Einheit ist, so ist nach \Go{de-q-F56-2-4}{(4.)}\FA{q-F56-2-7}
\[a_E \sum\limits_{T} a_{T^{-1}} a_{RTS} = a_R a_S. \tag{7.}\]

Diese Gleichung, die für \(R = E\) in \Go{de-q-F56-1-2}{(2.)}, \Go{de-F56-s1}{§ 1} übergeht, umfasst, falls \(a_E\) von Null verschieden ist, alle Eigenschaften der \emph{primitiven} Einheiten \NFolio{F56}{336}und der von ihnen bestimmten Charaktere. Aus ihr folgt die Gleichung \Go{de-q-F56-2-3}{(3.)}, nach der \Go{de-q-F56-1-4}{(4.)}, \Go{de-F56-s1}{§ 1} ein (einfacher) Charakter des Grades \(f = ha_E\) ist.

Demnach charakterisirt die Gleichung \Go{de-q-F56-2-4}{(4.)} \(A\) als eine primitive Einheit, falls darin \(x\) eine lineare Function der \(h\) Variabeln \(x_R\) ist, worin der Coefficient von \(x_E\) gleich \(f\) ist.

Dass die Einheit \(\frac{f}{x} AX\) den Charakter \(\chi\) bestimmt, kann man direct bestätigen mittels der Formel \emph{D.} II, \Go{de-F96-s5}{§ 5} \Go{de-q-F96-5-12}{(12.)}, die sich aus \Go{de-q-F56-2-7}{(7.)} leicht ableiten lässt: Denn nach \Go{de-q-F56-1-2}{(2.)}, \Go{de-F56-s1}{§ 1} ist
\[a_{PS^{-1}QS} = \sum\limits_{T} a_{T^{-1}} a_{TPS^{-1}QS}.\]
Summirt man nach \(S\) und ersetzt rechts \(S\) durch \(STP\), so erhält man nach \Go{de-q-F56-2-7}{(7.)}
\[\sum\limits_{S} a_{PS^{-1}QS} = \sum\limits_{S,T} a_{T^{-1}} a_{S^{-1}QSTP} = \frac{h}{f} \sum\limits_{S} a_{S^{-1}QS} a_P,\]
also
\[a_E \sum\limits_{S} a_{PS^{-1}QS} = a_P \sum\limits_{S} a_{S^{-1}QS}, \tag{8.}\]
oder wenn \(\chi\) der von \(a_R\) bestimmte Charakter ist,
\[\sum\limits_{S} a_{PS^{-1}QS} = \frac{h}{f} a_P \chi(Q). \tag{9.}\]
Diese Formel gilt auch dann (und nur dann), wenn \Go{de-q-F56-1-4}{(4.)}, \Go{de-F56-s1}{§ 1} ein Vielfaches des (einfachen) Charakters \(\chi\) ist.

Zu der Formel \Go{de-q-F56-2-4}{(4.)} kann man auch durch die Transformation der Gruppenmatrix gelangen, die ich \emph{D.} II, \Go{de-F96-s5}{§ 5} benutzt habe.

\Head{\SecMark{F56-s3}{§ 3}§ 3.}
Sei \(\mathfrak{G}\) eine in \(\mathfrak{H}\) enthaltene Gruppe der Ordnung \(g\), sei \(a_P\) eine für \(\mathfrak{G}\) charakteristische Einheit, \(\psi(P)\) der durch sie bestimmte Charakter. Dann ist
\[\sum a_P a_Q = a_T \qquad (PQ = T),\]
wo \(P\), \(Q\), \(T\) Elemente von \(\mathfrak{G}\) sind. Setzt man \(a_R = 0\), falls \(R\) ein in \(\mathfrak{G}\) nicht enthaltenes Element von \(\mathfrak{H}\) ist, so ist auch
\[\sum a_R a_S = a_T \qquad (RS = T),\]
wo \(R\), \(S\), \(T\) Elemente von \(\mathfrak{H}\) sind. Denn ist \(RS\) ein Element von \(\mathfrak{G}\), so sind \(R\) und \(S\) entweder beide oder beide nicht in \(\mathfrak{G}\) enthalten. Ist aber \(T\) nicht in \(\mathfrak{G}\) enthalten, so ist \(a_T = 0\), und da dann \(R\) und \(S\) nicht beide in \(\mathfrak{G}\) enthalten sind, auch jedes Glied der Summe \(a_R a_S = 0\).

Folglich ist
\[\sum\limits_{S} a_{S^{-1}RS} = \varphi(R)\] \NFolio{F56}{337}ein zusammengesetzter Charakter von \(\mathfrak{H}\). Gehört \(R\) der \(\varrho\)\textsuperscript{ten} Classe in \(\mathfrak{H}\) conjugirter Elemente an, so stellt \(S^{-1}RS\) jedes der \(h_\varrho\) Elemente dieser Classe \(\frac{h}{h_\varrho}\) Mal dar. Enthält \(\mathfrak{G}\) kein Element dieser Classe, so ist \(\varphi(R) = 0\). Im anderen Falle ist
\[\frac{h_\varrho}{h} \varphi(R) = \sum\limits_{(\varrho)} a_P,\]
wo \(P\) die verschiedenen in \(\mathfrak{G}\) enthaltenen Elemente der \(\varrho\)\textsuperscript{ten} Classe durchläuft. Dann aber durchläuft sie auch \(Q^{-1}PQ\), falls \(Q\) irgend ein bestimmtes Element von \(\mathfrak{G}\) ist. Daher ist
\[\sum\limits_{P} a_P = \sum\limits_{P} a_{Q^{-1}PQ}, \qquad g \sum\limits_{P} a_P = \sum\limits_{P,Q} a_{Q^{-1}PQ} = \sum\limits_{P} \psi(P),\]
und folglich
\[\varphi(R) = \frac{h}{gh_\varrho} \sum\limits_{(\varrho)} \psi(P), \qquad g\varphi(R) = \sideset{}{'}\sum\limits_{S} \psi(S^{-1}RS) \qquad (S^{-1}RS < \mathfrak{G}). \tag{1.}\]
Die letzte Summe erstreckt sich nur über die Elemente \(S\) von \(\mathfrak{H}\), für die \(S^{-1}RS < \mathfrak{G}\), d. h. in \(\mathfrak{G}\) enthalten ist, die erste über die verschiedenen in \(\mathfrak{G}\) enthaltenen Elemente der \(\varrho\)\textsuperscript{ten} Classe.

Ist \(\chi(R)\) ein (einfacher) Charakter des Grades \(f\) von \(\mathfrak{H}\), und durchläuft jetzt wieder \(P\) die \(g\) Elemente von \(\mathfrak{G}\), so ist nach \Go{de-q-F56-1-9}{(9.)}, \Go{de-F56-s1}{§ 1}
\[\sum\limits_{P} \chi(P^{-1}) a_P = r \tag{2.}\]
eine positive ganze Zahl. Demnach ist
\[gr = \sum\limits_{P,Q} \chi(Q^{-1}P^{-1}Q) a_{Q^{-1}PQ} = \sum\limits_{P,Q} \chi(P^{-1}) a_{Q^{-1}PQ}\]
und folglich\FA{q-F56-3-3}
\[\sum\limits_{P} \psi(P^{-1}) \chi(P) = gr, \tag{3.}\]
wo \(0 \leq r \leq f\) ist. Auf einem anderen Wege habe ich diese Resultate \emph{Rel.} \Go{de-F94-s1}{§ 1} und \Go{de-F94-s3}{3} erhalten.

Nach Satz III, \Go{de-F56-s1}{§ 1} ist dann, falls \(r > 0\) ist,\FA{q-F56-3-4}
\[b_R = \frac{f}{h} \sum\limits_{P} a_{P^{-1}} \chi(PR) \tag{4.}\]
eine für \(\mathfrak{H}\) charakteristische Einheit, die den Charakter \(r\chi(R)\) bestimmt.

I. \emph{Ist \(\chi(R)\) ein Charakter des Grades \(f\) für die Gruppe \(\mathfrak{H}\) der Ordnung \(h\), und ist \(a_P\) eine charakteristische Einheit für eine Untergruppe \(\mathfrak{G}\) von \(\mathfrak{H}\), so ist}
\[\sum\limits_{P} a_{P^{-1}} \chi(P) = r\]
\emph{eine positive ganze Zahl, die \(\leq f\) ist. Ist sie von Null verschieden, so ist}
\[\frac{f}{h} \sum\limits_{P} a_{P^{-1}} \chi(PR)\]
\emph{eine für \(\mathfrak{H}\) charakteristische Einheit, die den Charakter \(r\chi(R)\) bestimmt.}

\NFolio{F56}{338}Sei \(h = gn\) und
\[\mathfrak{H} = A_0\mathfrak{G} + A_1\mathfrak{G} + \cdots A_{n-1}\mathfrak{G} = \mathfrak{G}A_0^{-1} + \mathfrak{G}A_1^{-1} + \cdots + \mathfrak{G}A_{n-1}^{-1}.\text{\Sic{f519}}\]
Wählt man für \(gb_P = \psi(P)\)\Sic{f520} einen linearen Charakter von \(\mathfrak{G}\), so ist
\[\left(\sum\limits_{P} \psi(P^{-1}) x_{APB^{-1}}\right)\]
eine zu \(\mathfrak{H}\) gehörige Matrix, und folglich ist (\emph{Rel.} \Go{de-F94-s3}{§ 3}) die Determinante \(n\)\textsuperscript{ten} Grades\FA{q-F56-3-5}
\[\left|\sum\limits_{P} \psi(P^{-1}) x_{APB^{-1}}\right| = \Pi \Phi^r \qquad (A, B = A_0, A_1, \cdots A_{n-1}). \tag{5.}\]
Das Product erstreckt sich über die \(k\) Primfactoren \(\Phi\) der Gruppendeterminante von \(\mathfrak{H}\). Entspricht der Charakter \(\chi\) der Primfunction \(\Phi\), so giebt, wie die Vergleichung der Spuren zeigt, die Formel \Go{de-q-F56-3-3}{(3.)} den Exponenten \(r\) von \(\Phi\).

Gelingt es also, die Untergruppe \(\mathfrak{G}\) und ihren linearen Charakter \(\psi\) so zu wählen, dass einer der Exponenten \(r = 1\) wird, so bestimmt die Einheit \(b_R\) einen \emph{einfachen} Charakter \(\chi(R)\). Man kann daher eine ihm entsprechende primitive Darstellung von \(\mathfrak{H}\) finden, worin die Elemente der Matrizen \(f\)\textsuperscript{ten} Grades \((R)\), \((S)\), \((T)\), \(\cdots\) keine anderen Irrationalitäten enthalten, als die in den Werthen von \(\psi(P)\) und \(\chi(R)\) auftretenden Perioden von Einheitswurzeln. Dies ergiebt sich auch aus der Bemerkung, die ich \emph{D.} I am Ende des \Go{de-F56-s3}{§ 3} gemacht habe.

Seien \(\mathfrak{P}\) und \(\mathfrak{Q}\) zwei Untergruppen von \(\mathfrak{H}\), sei \(P\) \((Q)\) ein variables Element von \(\mathfrak{P}\) \((\mathfrak{Q})\), und \(a_P\) \((b_Q)\) eine für \(\mathfrak{P}\) \((\mathfrak{Q})\) charakteristische Einheit. Setzt man dann \(a_R = 0\) \((b_R = 0)\), falls \(R\) nicht in \(\mathfrak{P}\) \((\mathfrak{Q})\) enthalten ist, so sind \(A\) und \(B\) zwei für \(\mathfrak{H}\) charakteristische Einheiten. Die Elemente der Matrix \(AB = \frac{c}{f} C\) sind
\[\frac{c}{f} c_R = \sum a_P b_Q,\]
die Summe erstreckt sich über alle Elemente \(P\) und \(Q\) der Gruppen \(\mathfrak{P}\) und \(\mathfrak{Q}\), die der Bedingung \(PQ = R\) genügen. Gehört also \(R\) dem Complexe \(\mathfrak{P}\mathfrak{Q}\) nicht an, so ist \(c_R = 0\).

Ich nehme nun an, dass \(\mathfrak{P}\) und \(\mathfrak{Q}\) theilerfremd sind: Dann kann ein Element \(R\) des Complexes \(\mathfrak{P}\mathfrak{Q}\) nur in einer Art auf die Form \(PQ\) gebracht werden. Daher ist
\[c_{PQ} = \frac{f}{c} a_P b_Q. \tag{6.}\]
Die Spur von \(AB\)
\[c = h a_E b_E \tag{7.}\] \NFolio{F56}{339}ist daher von Null verschieden. Seien \(\varphi\) und \(\psi\) die von \(A\) und \(B\) bestimmten zusammengesetzten Charaktere von \(\mathfrak{H}\). Haben sie nur einen Charakter \(\chi\) gemeinsam, und enthält einer von ihnen \(\chi\) nur einmal, so ist \(C\) nach Satz III, \Go{de-F56-s2}{§ 2} eine primitive Einheit von \(\mathfrak{H}\), die den Charakter \(\chi\) bestimmt. Insbesondere tritt dies ein, wenn die Spur von \(A\bar{B}\) gleich 1 ist, also \(\varphi\) und \(\psi\) beide den Charakter \(\chi\) nur einmal enthalten. Diese Spur ist
\[\sum\limits_{R,S} a_S b_{R^{-1}S^{-1}R} = \sum\limits_{P,S} a_P b_{R^{-1}P^{-1}R} = \sum a_P b_Q,\text{\Sic{f521}}\]
die Summe erstreckt sich über die Elemente \(P\) und \(Q\) der Gruppen \(\mathfrak{P}\) und \(\mathfrak{Q}\), die der Bedingung \(R^{-1}PRQ = E\) genügen. Ist also\FA{q-F56-3-8}
\[\sum a_P b_Q = 1 \qquad (R^{-1}PRQ = E), \tag{8.}\]
so ist \(C\) stets eine primitive Einheit von \(\mathfrak{H}\).

\Head{\SecMark{F56-s4}{§ 4}§ 4.}
Die Charaktere der symmetrischen Gruppe \(\mathfrak{H}\) des Grades \(n\) und der Ordnung \(h = n!\) ergeben sich aus der Formel (\emph{Sym.} \Go{de-F97-s2}{§ 2}, \Go{de-q-F97-2-2}{(2.)})\FA{q-F56-4-1}
\[s_1^\alpha s_2^\beta s_3^\gamma \cdots \Delta(x_1, \cdots x_m) = \sum [\lambda_1, \cdots \lambda_m] \chi_\varrho^{(\lambda)} x_1^{\lambda_1} \cdots x_m^{\lambda_m}, \tag{1.}\]
in der
\[s_\varkappa = x_1^\varkappa + x_2^\varkappa + \cdots + x_m^\varkappa\]
ist. Die \(\varrho\)\textsuperscript{te} der \(k\) Classen, worin die Elemente von \(\mathfrak{H}\) zerfallen, besteht aus allen Substitutionen, die \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\) Cyklen der Ordnungen \(1,\penalty300  2,\penalty300  3,\penalty300  \cdots\) enthalten, so dass
\[\alpha + 2\beta + 3\gamma + \cdots = n \tag{2.}\]
ist. Der \(\lambda\)\textsuperscript{te} Charakter \(\chi^{(\lambda)}\) ist durch die \(m\) verschiedenen Zahlen \(\lambda_1, \cdots \lambda_m\) bestimmt, die der Bedingung\FA{q-F56-4-3}
\[\lambda_1 + \lambda_2 + \cdots + \lambda_m = n + \frac{1}{2} m (m-1) \tag{3.}\]
genügen. Die Zahl \(m\) kann beliebig gewählt werden. Soll aber die Formel \Go{de-q-F56-4-1}{(1.)} alle \(k\) Charaktere von \(\mathfrak{H}\) liefern, so muss \(m \geq n\) sein. Je nach der Wahl von \(m\) ändern sich die Zahlen \(\lambda_1, \cdots \lambda_m\) (\emph{Sym.} \Go{de-F97-s4}{§ 4}). Sind \(r\) dieser Zahlen \(\geq m\), nämlich \(m + a_1, \cdots m + a_r\), und bilden die \(m - r\) Zahlen, die \(< m\) sind, zusammen mit den \(r\) Zahlen
\[m - 1 - b_1, \cdots m - 1 - b_r\]
die \(m\) Zahlen \(0,\penalty300  1,\penalty300  \cdots m-1\), so sind die \(2r\) Zahlen der Charakteristik\FA{q-F56-4-4}
\[\left(\begin{array}{cccc} b_1 & b_2 & \cdots & b_r \\ a_1 & a_2 & \cdots & a_r \end{array}\right), \tag{4.}\]
die man so ordne, dass
\[a_1 > a_2 > \cdots > a_r, \qquad b_1 > b_2 > \cdots > b_r\]
ist, von der Wahl von \(m\) unabhängig. Oder ordnet man die Zahlen \(\lambda_1, \cdots \lambda_m\) so, dass \(\lambda_1 < \lambda_2 \cdots < \lambda_m\)\Sic{f522} ist, so seien\NFolio{F56}{340}\FA{q-F56-4-5}
\[\varkappa_1 \geq \varkappa_2 \geq \ldots \geq \varkappa_\mu > 0 \tag{5.}\]
die \(\mu\) der Zahlen
\[\lambda_m - m + 1 \geq \lambda_{m-1} - m + 2 \geq \cdots \geq \lambda_3 - 2 \geq \lambda_2 - 1 \geq \lambda_1,\]
die von Null verschieden sind. Dann sind diese \(\mu\) Zahlen, die der Bedingung\FA{q-F56-4-6}
\[\varkappa_1 + \varkappa_2 + \cdots + \varkappa_\mu = n \tag{6.}\]
genügen, von der Wahl von \(m\) unabhängig. Zugleich ist \(\mu\) der kleinste für \(m\) zulässige Werth, und \(\mu - 1 = b_1\). Ferner sind
\[a_1 = \varkappa_1 - 1, \; a_2 = \varkappa_2 - 2, \cdots \; a_r = \varkappa_r - r\]
die unter den \(\mu\) Zahlen \(\varkappa_\varrho - \varrho\), die \(\geq 0\) sind, und die absoluten Werthe der unter ihnen, die \(< 0\) sind, bilden zusammen mit \(b_1 + 1, \cdots b_r + 1\) die Zahlen \(1,\penalty300  2,\penalty300  \cdots \mu\).

Von zwei beliebigen Systemen ganzer Zahlen sage ich, es sei
\[(\alpha_1, \alpha_2, \alpha_3, \cdots) > (\beta_1, \beta_2, \beta_3, \cdots), \tag{7.}\]
wenn von den Differenzen \(\alpha_1 - \beta_1,\penalty300  \alpha_2 - \beta_2,\penalty300  \alpha_3 - \beta_3,\penalty300  \cdots\) die erste, die nicht verschwindet, positiv ist. Enthalten nicht beide Systeme gleich viele Zahlen, so ergänze man sie, um jene Differenzen bilden zu können, durch Nullen.

Die Zahl \(n\) lässt sich auf \(k\) Arten in Summanden zerlegen, die den Bedingungen \Go{de-q-F56-4-5}{(5.)} genügen. Man ertheile diesen Zerlegungen die Ordnungszahlen \(0,\penalty300  1,\penalty300  \cdots k-1\), so dass die Ordnungszahl \(\alpha\) der Zerlegung \(\alpha_1 + \alpha_2 + \cdots\) kleiner als die Ordnungszahl \(\beta\) von \(\beta_1 + \beta_2 + \cdots\) ist, wenn \((\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots) > (\beta_1,\penalty300  \beta_2,\penalty300  \cdots)\) ist, also z. B.:
\[(0): n, \quad (1): (n-1) + 1, \quad (2): (n-2) + 2, \quad (3): (n-2) + 1 + 1.\]
Hat die Zerlegung \Go{de-q-F56-4-6}{(6.)} die Ordnungszahl \(\varkappa\), so sei der ihr entsprechende Charakter \(\chi^{(\varkappa)}\). Die \(n\) Symbole, welche die Permutationen von \(\mathfrak{H}\) vertauschen, zerlege ich in irgend einer Art in \(\mu\) Abtheilungen von je \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_\mu\) Symbolen. Alle Permutationen von \(\mathfrak{H}\), die nur die Symbole jeder Abtheilung unter sich vertauschen, bilden eine Gruppe \(\mathfrak{P}_\varkappa\) der Ordnung \(p_\varkappa = \varkappa_1! \varkappa_2! \cdots \varkappa_\mu!\) Zu den \(\mu\) Zahlen \(\varkappa_1, \cdots \varkappa_\mu\) der Charakteristik \((\varkappa)\) werde ich, wenn es nöthig wird, noch \(m - \mu\) Zahlen \(\varkappa_{\mu+1} = \cdots = \varkappa_m = 0\) hinzufügen, ohne dass dadurch die Bedeutung dieser Charakteristik sich ändern soll. Die Anzahl \(\mu\) der von Null verschiedenen Zahlen \(\varkappa_1, \cdots \varkappa_m\) bezeichne ich mit \(\varkappa'_1\). Dann ist \(\varkappa'_1\) die Anzahl der \emph{transitiven} (symmetrischen) Gruppen, worin \(\mathfrak{P}_\varkappa\) zerfällt.

Bezeichnet man die Determinante \(m\)\textsuperscript{ten} Grades
\[\left| x_\mu^{\lambda_1}, x_\mu^{\lambda_2}, \cdots x_\mu^{\lambda_m} \right| \qquad (\mu = 1, 2, \cdots m)\] \NFolio{F56}{341}mit \(D_{\lambda_1, \lambda_2, \cdots \lambda_m}\), so ergiebt sich durch Auflösung der Gleichungen \Go{de-q-F56-4-1}{(1.)}, falls \(\lambda_1 < \lambda_2 < \cdots < \lambda_m\) ist,
\[\frac{D_{\lambda_1, \lambda_2, \cdots \lambda_m}}{D_{0, 1, \cdots m-1}} = \sum\limits_{\varrho} \frac{h_\varrho}{h} \chi_\varrho^{(\lambda)} s_1^\alpha s_2^\beta s_3^\gamma \cdots,\]
wo \((\lambda)\) die Charakteristik \Go{de-q-F56-4-3}{(3.)} bedeutet und
\[\frac{h}{h_\varrho} = 1^\alpha \alpha! \, 2^\beta \beta! \, 3^\gamma \gamma! \cdots \tag{8.}\]
ist. Ersetzt man \(\lambda_m,\penalty300  \lambda_{m-1},\penalty300  \cdots \lambda_1\) durch \(\lambda_1 + m - 1,\penalty300  \lambda_2 + m - 2,\penalty300  \cdots \lambda_m\), so wird\FA{q-F56-4-9}
\[\frac{D_{\lambda_1+m-1, \lambda_2+m-2, \cdots \lambda_m}}{D_{m-1, m-2, \cdots 0}} = \sum\limits_{\varrho} \frac{h_\varrho}{h} \chi_\varrho^{(\lambda)} s_1^\alpha s_2^\beta s_3^\gamma \cdots, \tag{9.}\]
wo jetzt \((\lambda)\) die Ordnungszahl der Zerlegung
\[n = \lambda_1 + \lambda_2 + \cdots \lambda_m \qquad (\lambda_1 \geq \lambda_2 \geq \quad \geq \lambda_m \geq 0)\text{\Sic{f523}\Sic{f524}} \tag{\(\lambda\)}\]
bedeutet.

Ist \(p_\varrho^{(\varkappa)}\) die Anzahl der in \(\mathfrak{P}_\varkappa\) enthaltenen Substitutionen der \(\varrho\)\textsuperscript{ten} Classe, so ist, falls \(m \geq \varkappa'_1\) ist, \(\frac{h p_\varrho^{(\varkappa)}}{p_\varkappa h_\varrho}\) der Coefficient von \(x_1^{\varkappa_1} x_2^{\varkappa_2} \cdots x_m^{\varkappa_m}\) in der Entwicklung von \(s_1^\alpha s_2^\beta s_3^\gamma \cdots\) (\emph{Sym.} \Go{de-F97}{§ 1}). Daher ist
\[s_1^\alpha s_2^\beta s_3^\gamma \cdots = \sum\limits_{(\varkappa)} \frac{h p_\varrho^{(\varkappa)}}{p_\varkappa h_\varrho} \, S(x_1^{\varkappa_1} x_2^{\varkappa_2} \cdots x_m^{\varkappa_m}).\]
Hier ist \(S\) eine symmetrische Function von \(x_1, \cdots x_m\) die Summe aller \emph{verschiedenen} Glieder, die aus \(x_1^{\varkappa_1} \cdots x_m^{\varkappa_m}\) durch alle Permutationen von \(x_1, \cdots x_m\) erhalten werden. Ich setze nun
\[\sum\limits_{\varrho} p_\varrho^{(\varkappa)} \chi_\varrho^{(\lambda)} = p_\varkappa r_{\varkappa\lambda}\]
oder einfacher, wenn \(P_\varkappa\) die \(p_\varkappa\) Elemente der Gruppe \(\mathfrak{P}_\varkappa\) durchläuft,\FA{q-F56-4-10}
\[\sum\limits_{\mathfrak{P}_\varkappa} \chi^{(\lambda)}(P_\varkappa) = p_\varkappa r_{\varkappa\lambda}. \tag{10.}\]
Nach \Go{de-q-F56-3-3}{(3.)}, \Go{de-F56-s3}{§ 3} ist dann \(r_{\varkappa\lambda}\) eine positive ganze Zahl, z. B. \(r_{k-1,\lambda} = f_\lambda\), und nach \Go{de-q-F56-4-9}{(9.)} ist\FA{q-F56-4-11}
\[\frac{D_{\lambda_1+m-1, \lambda_2+m-2, \cdots \lambda_m}}{D_{m-1, m-2, \cdots 0}} = \sum\limits_{\varkappa} r_{\varkappa\lambda} \, S(x_1^{\varkappa_1} x_2^{\varkappa_2} \cdots x_m^{\varkappa_m}). \tag{11.}\]
In dieser ganzen Function ordne ich die Glieder so, dass \(x_1^{\alpha_1} x_2^{\alpha_2} \cdots x_m^{\alpha_m}\) von\Sic{f525} \(x_1^{\beta_1} x_2^{\beta_2} \cdots x_m^{\beta_m}\) steht, wenn \((\alpha_1,\penalty300  \alpha_2 \cdots) > (\beta_1,\penalty300  \beta_2 \cdots)\) ist. Dann ist im Zähler des Bruches \Go{de-q-F56-4-11}{(11.)} das erste Glied \(x_1^{\lambda_1+m-1} x_2^{\lambda_2+m-2} \cdots x_m^{\lambda_m}\), und im Nenner \(x_1^{m-1} x_2^{m-2}, \cdots x_m^0\), also im Quotienten \(x_1^{\lambda_1} x_2^{\lambda_2} \cdots x_m^{\lambda_m}\). Daher ist (\textsc{Issai Schur}, \emph{Dissertation}, § 22)\FA{q-F56-4-12}
\[r_{\varkappa\lambda} = 0 \quad (\varkappa < \lambda) \quad , \quad r_{\lambda\lambda} = 1, \tag{12.}\]
wenn \((\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots) > (\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots)\) ist.

\NFolio{F56}{342}Ist nun in der Formel \Go{de-q-F56-3-5}{(5.)}, \Go{de-F56-s3}{§ 3} \(\mathfrak{G} = \mathfrak{P}_\varkappa\), \(h = p_\varkappa n\), so ist\FA{q-F56-4-13}
\[D_\varkappa = \left| \sum\limits_{\mathfrak{P}_\varkappa} x_{APB^{-1}} \right| = \prod\limits_{\lambda} \Phi_\lambda^{r_{\varkappa\lambda}} \qquad (A, B = A_0, A_1, \cdots A_{n-1}), \tag{13.}\]
wo \(\Phi_\lambda\) die dem Charakter \(\chi^{(\lambda)}\) entsprechende Primfunction ist. In der Zerlegung von \(D_\varkappa\) kommen also \(\Phi_{\varkappa+1}, \cdots \Phi_{k-1}\) nicht vor, sondern nur \(\Phi_0, \Phi_1 \cdots \Phi_\varkappa\), und zwar \(\Phi_\varkappa\) (und \(\Phi_0\)) genau in der ersten Potenz. Z. B. ist \(D_0 = \Phi_0\), \(D_1 = \Phi_0 \Phi_1\) und für \(n = 3\) \(D_2 = \Phi_0 \Phi_1^2 \Phi_2\), für \(n = 4\) aber \(D_2 = \Phi_0 \Phi_1 \Phi_2\), \(D_3 = \Phi_0 \Phi_1^2 \Phi_2 \Phi_3\), \(D_4 = \Phi_0 \Phi_1^3 \Phi_2^2 \Phi_3^3 \Phi_4\).

\Head{\SecMark{F56-s5}{§ 5}§ 5.}
Unter den \(\mu\) positiven Zahlen der Zerlegung
\[n = \alpha_1 + \alpha_2 + \cdots + \alpha_\mu \qquad (\alpha_1 \geq \alpha_2 \geq \cdots \geq \alpha_\mu > 0) \tag{\(\alpha\)}\]
seien \(\beta_1\), die \(\geq 1\) sind, \(\beta_2\), die \(\geq 2\) sind, allgemein \(\beta_\sigma\), die \(\geq \sigma\) sind. Oder es sei \(\beta_1 = \mu\), und es seien unter jenen \(\mu\) Zahlen \(\beta_1 - \beta_2\) gleich 1, \(\beta_2 - \beta_3\) gleich 2, allgemein \(\beta_\sigma - \beta_{\sigma+1}\) gleich \(\sigma\). Dann ist
\[n = (\beta_1 - \beta_2) + 2(\beta_2 - \beta_3) + 3(\beta_3 - \beta_4) + \cdots,\]
also
\[n = \beta_1 + \beta_2 + \cdots + \beta_\nu \qquad (\beta_1 \geq \beta_2 \geq \cdots \geq \beta_\nu > 0). \tag{\(\beta\)}\]

Ist \(\alpha_\varrho \geq \sigma\), so sind auch \(\alpha_1 \geq \alpha_2 \geq \cdots \geq \alpha_\varrho \geq \sigma\). Daher ist die Anzahl der Zahlen \(\alpha_1, \alpha_2 \cdots \alpha_\mu\) die \(\geq \sigma\) sind, nämlich \(\beta_\sigma \geq \varrho\). Ist \(\beta = \beta_\sigma\), so ist \(\alpha_\beta\) die letzte der Zahlen \(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots \alpha_\mu\), die \(\geq \sigma\) ist. Ist also \(\alpha_\varrho < \sigma\), so ist \(\alpha_\beta > \alpha_\varrho\), und folglich \(\beta < \varrho\). Von den beiden Ungleichheiten
\[\alpha_\varrho \geq \sigma \quad , \quad \beta_\sigma \geq \varrho \tag{1.}\]
ist also jede eine Folge der andern, und dasselbe gilt von
\[\alpha_\varrho < \sigma \quad , \quad \beta_\sigma < \varrho. \tag{2.}\]

Unter den \(\nu\) Zahlen \(\beta_1,\penalty300  \beta_2,\penalty300  \cdots \beta_\nu\) sind also \(\varrho\)\Sic{f526}, die \(\geq \varrho\) sind. Die beiden Zerlegungen \((\alpha)\) und \((\beta)\) heissen \emph{associirte Zerlegungen} der Zahl \(n\). Ferner ist immer\FA{q-F56-5-3}
\[\alpha_\varrho + \beta_\sigma \gtrless \varrho + \sigma - 1. \tag{3.}\]

Umgekehrt bestimmen die Ungleichheiten \Go{de-q-F56-5-3}{(3.)} zusammen mit den Gleichungen
\[\alpha_1 = \nu \quad , \quad \beta_1 = \mu \tag{4.}\]
die \(\nu\) Zahlen \(\beta_1,\penalty300  \beta_2,\penalty300  \cdots \beta_\nu\), wenn \(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots \alpha_\mu\) gegeben sind, und umgekehrt. Denn die \(\mu + \nu\) Zahlen
\[\alpha_1 - 1, \alpha_2 - 2, \cdots \; \alpha_\mu - \mu, \; -\beta_1, \; -\beta_2 + 1, \cdots \; -\beta_\nu + \nu - 1 \tag{5.}\]
sind alle unter einander verschieden, die grösste ist \(\alpha_1 - 1 = \nu - 1\), die kleinste \(-\beta_1 = -\mu\), und folglich stimmen sie, abgesehen von der Reihenfolge \NFolio{F56}{343}mit den \(\mu + \nu\) auf einander folgenden Zahlen \(\nu - 1,\penalty300  \nu - 2,\penalty300  \cdots 0,\penalty300  -1,\penalty300  \cdots -\mu\) überein (\emph{Sym.} \Go{de-F97-s6}{§ 6}, \Go{de-q-F97-6-4}{(4.)}).

Seien \((\varkappa)\) und \((\lambda)\) zwei andere associirte Zerlegungen. Damit dann in der Formel
\[\frac{D_{\varkappa_1+m-1, \varkappa_2+m-2, \cdots \varkappa_m}}{D_{m-1, m-2, \cdots 0}} = \sum r_{\alpha\varkappa} \, S(x_1^{\alpha_1} x_2^{\alpha_2} \cdots x_m^{\alpha_m})\]
\(r_{\alpha\varkappa}\) wirklich vorkommt, muss \(m \geq \lambda_1\) und \(m \geq \beta_1\) sein. Ist also \(m = \lambda_1\), so kommen in der Entwicklung alle Zahlen \(r_{\alpha\varkappa}\) vor, für welche \(\beta_1 \leq \lambda_1\) ist. Dann ist aber \(\varkappa_m > 0\), also die linke Seite durch \(x_1 x_2 \cdots x_m\) theilbar. Folglich ist \(r_{\alpha\varkappa} = 0\), wenn \(\alpha_m = 0\) ist, also wenn \(\beta_1 < m \; (= \lambda_1)\) ist.

Auf der rechten Seite kommen also nur solche Glieder vor, worin \(\beta_1 = \lambda_1 \; (= m)\), also \(\alpha_m > 0\) ist, und demnach kann man beide Seiten durch \(x_1 x_2 \cdots x_m\) theilen. Von den Zahlen \(\varkappa_m,\penalty300  \varkappa_{m-1},\penalty300  \cdots\) sind \(\lambda_1 - \lambda_2\) gleich 1. Ist \(\lambda_1 - \lambda_2 > 0\), so setze man \(x_m = 0\), hebe den Bruch durch \(x_1 x_2 \cdots x_{m-1}\), setze dann \(x_{m-1} = 0\), hebe durch \(x_1 x_2 \cdots x_{m-2}\) u. s. w., setze endlich \(x_{\lambda_2+1} = 0\), und hebe durch \(x_1 x_2 \cdots x_{\lambda_2}\). Keine der in der Summe auftretenden symmetrischen Functionen \(S\) wird dabei identisch Null, und man erhält, falls \(m\) jetzt \(\lambda_2\) bedeutet,
\[\frac{D_{\varkappa_1+m-2, \varkappa_2+m-3, \cdots \varkappa_m-1}}{D_{m-1, m-2, \cdots 0}} = \sum r_{\alpha\varkappa} \, S(x_1^{\alpha_1-1} x_2^{\alpha_2-1} \cdots x_m^{\alpha_m-1}).\]
Da \(\varkappa_m > 1\) ist, so ist die linke Seite durch \(x_1 x_2 \cdots x_m\) theilbar. Folglich ist \(r_{\alpha\varkappa} = 0\), wenn \(\alpha_m = 1\) ist, also wenn \(\beta_2 < m \; (= \lambda_2)\) ist. Indem man so weiter schliesst, erkennt man, dass stets \(r_{\alpha\varkappa} = 0\) ist, wenn \((\beta_1,\penalty300  \beta_2,\penalty300  \beta_3,\penalty300  \cdots) < (\lambda_1,\penalty300  \lambda_2,\penalty300  \lambda_3,\penalty300  \cdots)\) ist. Sind also jetzt \((\varkappa)\) und \((\lambda)\) zwei beliebige Zerlegungen, \((\varkappa')\) und \((\lambda')\) die ihnen associirten, so ist (vergl. \textsc{Schur}, \emph{Dissertation}, § 20)
\[r_{\varkappa\lambda} = 0 \qquad (\varkappa' > \lambda'), \tag{6.}\]
wenn \((\varkappa'_1,\penalty300  \varkappa'_2,\penalty300  \cdots) < (\lambda'_1,\penalty300  \lambda'_2,\penalty300  \cdots)\) ist.

Besteht die Substitution \(R\) aus \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta,\penalty300  \cdots\) Cyklen der Grade \(1,\penalty300  2,\penalty300  3,\penalty300  4,\penalty300  \cdots\), so ist
\[\vartheta(R) = (-1)^{\beta + \delta + \cdots} \tag{7.}\]
der dem Hauptcharakter associirte Charakter \(\chi^{(k-1)} = \chi^{(0')}\). Ist dann \((\varkappa')\) die zu \((\varkappa)\) associirte Zerlegung, so ist (\emph{Sym.} \Go{de-F97-s6}{§ 6})
\[\chi^{(\varkappa')}(R) = \chi^{(\varkappa)}(R) \, \vartheta(R) \tag{8.}\]
der zu \(\chi^{(\varkappa)}\) associirte Charakter, und
\[\Phi_{\varkappa'}(x_R) = \Phi_\varkappa(\vartheta(R) \, x_R) \tag{9.}\]
die ihm entsprechende Primfunction.

\NFolio{F56}{344}Durchläuft \(Q\) die Elemente der Gruppe \(\mathfrak{Q}_\varkappa = \mathfrak{P}_{\varkappa'}\), so ist analog der Formel \Go{de-q-F56-4-13}{(13.)}, \Go{de-F56-s4}{§ 4}
\[\left|\sum\limits_{\mathfrak{Q}_\varkappa} x_{AQB^{-1}}\right| = \prod\limits_{\lambda} \Phi_{\lambda'}^{r_{\varkappa'\lambda'}},\]
also, wenn man \(x_R\) durch \(\vartheta(R)x_R\) ersetzt,
\[D'_\varkappa = \left|\sum\limits_{\mathfrak{Q}_\varkappa} \vartheta(Q) x_{AQB^{-1}}\right| = \prod\limits_{\lambda} \Phi_{\lambda}^{r_{\varkappa'\lambda'}}. \tag{10.}\]

In diesem Producte kommen nur \(\Phi_\varkappa,\penalty300  \Phi_{\varkappa+1},\penalty300  \cdots \Phi_{k-1}\) vor, und zwar \(\Phi_\varkappa\) (und \(\Phi_{k-1}\)) in der ersten Potenz. Folglich ist \(\Phi_\varkappa\) der grösste gemeinsame Divisor von \(D_\varkappa\) und \(D'_\varkappa\).

\Head{\SecMark{F56-s6}{§ 6}§ 6.}
Ist \(P = P_\varkappa\) ein Element der Gruppe \(\mathfrak{P} = \mathfrak{P}_\varkappa\) der Ordnung \(p = p_\varkappa\), so erhält man eine für \(\mathfrak{P}\) charakteristische Einheit \(a_P\), indem man \(p a_P = 1\) setzt. Ist \(Q = P_{\varkappa'}\) ein Element der Gruppe \(\mathfrak{Q} = \mathfrak{Q}_\varkappa = \mathfrak{P}_{\varkappa'}\) der Ordnung \(q = p_{\varkappa'}\), so erhält man eine für \(\mathfrak{Q}\) charakteristische Einheit \(b_Q\), indem man \(q b_Q = \vartheta(Q)\) setzt. Ist ferner \(a_R = 0\) (\(b_R = 0\)), falls \(R\) nicht in \(\mathfrak{P}\) (\(\mathfrak{Q}\)) enthalten ist, so sind \(A\) und \(B\) zwei für \(\mathfrak{H}\) charakteristische Einheiten. Ist \((\varkappa')\) die zu \((\varkappa)\) associirte Zerlegung, so kann man die Gruppe \(\mathfrak{Q}\) so wählen, dass sie zu \(\mathfrak{P}\) theilerfremd ist (\Go{de-F56-s7}{§ 7}). Dann und nur dann nenne ich \(\mathfrak{P}\) und \(\mathfrak{Q}\) \emph{associirte Untergruppen} von \(\mathfrak{H}\).

Bestimmt die Einheit \(b_R\) den Charakter
\[\psi(R) = \sum r_\lambda \chi^{(\lambda)}(R),\]
so ist nach \Go{de-q-F56-1-9}{(9.)}, \Go{de-F56-s1}{§ 1}
\[q r_\lambda = q \sum\limits_{R} b_{R^{-1}} \chi^{(\lambda)}(R) = \sum\limits_{Q} \vartheta(Q) \chi^{(\lambda)}(Q) = \sum\limits_{Q} \chi^{(\lambda')}(Q),\]
also weil \(Q = P_{\varkappa'}\) die \(q = p_{\varkappa'}\) Elemente der Gruppe \(\mathfrak{P}_{\varkappa'}\) durchläuft, nach \Go{de-q-F56-4-10}{(10.)}, \Go{de-F56-s4}{§ 4} \(r_\lambda = r_{\varkappa'\lambda'}\). Demnach sind\FA{q-F56-6-1}
\[\varphi(R) = \sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) \quad , \quad \psi(R) = \sum\limits_{\lambda} r_{\varkappa'\lambda'} \chi^{(\lambda)}(R) \tag{1.}\]
die von \(A\) und \(B\) bestimmten Charaktere von \(\mathfrak{H}\). Da \(r_{\varkappa\varkappa} = r_{\varkappa'\varkappa'} = 1\) ist, so enthält jeder den Charakter \(\chi = \chi^{(\varkappa)}\) ein Mal. Da ferner \(r_{\varkappa\lambda} = 0\) ist, wenn \(\varkappa < \lambda\) ist, und \(r_{\varkappa'\lambda'} = 0\), wenn \(\varkappa > \lambda\) ist, so haben sie ausser \(\chi\) keinen Charakter gemeinsam.

Nach den am Ende des \Go{de-F56-s3}{§ 3} entwickelten Formeln erhält man daher eine den Charakter \(\chi\) bestimmende Einheit \(C\) von \(\mathfrak{H}\), indem man \(c_R = 0\) setzt, falls \(R\) dem Complexe \(\mathfrak{P}\mathfrak{Q}\) nicht angehört, sonst aber
\[c_{PQ} = \frac{f a_P b_Q}{h a_E b_E},\]
also\FA{q-F56-6-2}
\[c_{PQ} = \frac{f}{h} \vartheta(Q). \tag{2.}\]

\NFolio{F56}{345}In einer künstlicheren Weise kann man die Resultate der \Go{de-F56-s4}{§§ 4} und \Go{de-F56-s5}{5} verwerthen, indem man die Summen
\[\sum\limits_{\lambda} r_{\varkappa\lambda} r_{\varkappa'\lambda'} \frac{\chi^{(\lambda)}(R)}{f^{(\lambda)}}, \qquad \sum\limits_{\lambda} \frac{1}{f^{(\lambda)}} r_{\varkappa\lambda} r_{\varkappa'\lambda'}^2 \tag{3.}\]
bildet, was ich hier nicht weiter ausführen will.

Zu dem Ergebniss \Go{de-q-F56-6-2}{(2.)} kann man aber auch gelangen, ohne von den in \Go{de-F56-s4}{§ 4} und § \Go{de-F56-s5}{5} entwickelten Formeln mehr als die Gleichung \(r_{\varkappa\varkappa} = 1\) vorauszusetzen, indem man eine Eigenschaft der associirten Untergruppen benutzt, zu deren Ableitung ich mich jetzt wende.

\Head{\SecMark{F56-s7}{§ 7}§ 7.}
Seien \((\alpha)\) und \((\beta)\) zwei associirte Zerlegungen
\[n = \alpha_1 + \alpha_2 + \cdots + \alpha_\mu = \beta_1 + \beta_2 + \cdots + \beta_\nu,\]
und seien
\[\begin{array}{cccccccc} a_{11} & a_{12} & \cdots & \cdot & \cdot & \cdot & \cdot & a_{1,\alpha_1} \\ a_{21} & a_{22} & \cdots & \cdot & \cdot & a_{2,\alpha_2} & \cdot & \cdot \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\mu 1} & a_{\mu 2} & \cdots & a_{\mu,\alpha_\mu} & \cdot & \cdot & \cdot & \cdot \end{array}, \tag{\(\mathfrak{p}\)}\]
die \(\mu = \beta_1\) Systeme von Symbolen, die von den Substitutionen von \(\mathfrak{P}_\alpha = \mathfrak{P}\) unter einander vertauscht werden. In jeder Horizontalreihe oder Zeile dieses Schema (\emph{graph} nach \textsc{Sylvester}) stehen die Symbole einer Abtheilung. Da \(\alpha_1 \geq \alpha_2 \geq \cdots \geq \alpha_\mu > 0\) ist, so enthält jede Zeile mehr (\(\geq\)) Symbole als die folgende. Die \(n\) Symbole sind aber auch in vertikalen Reihen oder Spalten so geordnet, dass sich leere Plätze nur am Schluss einer Zeile finden. Die erste Spalte enthält \(\mu = \beta_1\) Symbole, die zweite so viel weniger, als es Abtheilungen giebt, die nur ein Symbol enthalten, also \(\beta_1 - (\beta_1 - \beta_2) = \beta_2\) u. s. w. Durch Vertauschung der Zeilen und Spalten erhält man daher aus \(\mathfrak{p}\) das Schema
\[\begin{array}{cccccccc} a_{11} & a_{21} & \cdots & \cdot & \cdot & \cdot & \cdot & a_{\beta_1,1} \\ a_{12} & a_{22} & \cdots & \cdot & \cdot & a_{\beta_2,2} & \cdot & \cdot \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{1\nu} & a_{2\nu} & \cdots & a_{\beta_\nu,\nu} & \cdot & \cdot & \cdot & \cdot \end{array}. \tag{\(\mathfrak{q}\)}\]

Benutzt man diese Eintheilung der \(n\) Symbole bei der Bildung der Gruppe \(\mathfrak{P}_\beta = \mathfrak{Q}_\alpha = \mathfrak{Q}\), so sind \(\mathfrak{P}\) und \(\mathfrak{Q}\) theilerfremd. Theilt man die \(n\) Symbole in anderer Art in \(\nu\) Systeme von je \(\beta_1,\penalty300  \beta_2,\penalty300  \cdots \beta_\nu\) Symbolen, etwa
\[\begin{array}{cccccccc} c_{11} & c_{21} & \cdots & \cdot & \cdot & \cdot & \cdot & c_{\beta_1,1} \\ c_{12} & c_{22} & \cdots & \cdot & \cdot & c_{\beta_2,2} & \cdot & \cdot \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ c_{1\nu} & c_{2\nu} & \cdots & c_{\beta_\nu,\nu} & \cdot & \cdot & \cdot & \cdot \end{array}, \tag{\(\mathfrak{q}'\)}\] \NFolio{F56}{346}wo sich die \(n\) Symbole \(c_{\varrho\sigma}\) von den \(a_{\varrho\sigma}\) nur durch die Anordnung unterscheiden, also durch eine Substitution
\[S = \begin{pmatrix} a_{\varrho\sigma} \\ c_{\varrho\sigma} \end{pmatrix}\]
daraus hervorgehen, so entspricht diesem Schema die Gruppe \(\mathfrak{Q}' = S^{-1}\mathfrak{Q}S\). Soll nun \(\mathfrak{Q}'\) zu \(\mathfrak{P}\) theilerfremd sein, so müssen je zwei Symbole, die in dem Schema \(\mathfrak{q}'\) in einer Zeile stehen, in \(\mathfrak{p}\) in verschiedenen Zeilen stehen. Für die \(\beta_1\) Symbole der ersten Zeile von \(\mathfrak{q}'\) muss man daher aus jeder der \(\mu = \beta_1\) Zeilen von \(\mathfrak{p}\) ein Symbol wählen, etwa aus der ersten Zeile \(b_{11}\), aus der zweiten \(b_{21}, \cdots\), aus der \(\beta_1^{\text{ten}}\) \(b_{\beta_1,1}\). Streicht man diese \(\mu\) Symbole in \(\mathfrak{p}\), so enthält \(\mathfrak{p}\) nur noch \(\beta_2\) Zeilen, da die letzten \(\beta_1 - \beta_2\) Zeilen ganz wegfallen. Für die \(\beta_2\) Symbole der zweiten Zeile von \(\mathfrak{q}'\) muss man daher wieder aus jeder dieser \(\beta_2\) Zeilen ein Symbol wählen, etwa aus der ersten \(b_{12}\), aus der zweiten \(b_{22}, \cdots\), aus der \(\beta_2^{\text{ten}}\) \(b_{\beta_2,2}\). Folglich entsteht \(\mathfrak{q}'\), nachdem in jeder Zeile die Symbole passend vertauscht sind, durch Vertauschung der Zeilen und Spalten aus einem Schema
\[\begin{array}{cccccccc} b_{11} & b_{12} & \cdots & \cdot & \cdot & \cdot & \cdot & b_{1,\alpha_1} \\ b_{21} & b_{22} & \cdots & \cdot & \cdot & b_{2,\alpha_2} & \cdot & \cdot \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ b_{\mu 1} & b_{\mu 2} & \cdots & b_{\mu,\alpha_\mu} & \cdot & \cdot & \cdot & \cdot \end{array}, \tag{\(\mathfrak{p}''\)}\]
das aus \(\mathfrak{p}\) hervorgeht, indem man in jeder Zeile von \(\mathfrak{p}\) die Symbole in geeigneter Weise umstellt. Daher ist
\[P = \begin{pmatrix} a_{\varrho\sigma} \\ b_{\varrho\sigma} \end{pmatrix}\]
eine Substitution der Gruppe \(\mathfrak{P}\). Vertauscht man daher in \(\mathfrak{p}''\) die Zeilen und Spalten, so erhält man ein Schema \(\mathfrak{q}''\), dem die Gruppe \(P^{-1}\mathfrak{Q}P\) entspricht. Aus diesem aber geht \(\mathfrak{q}'\) hervor, indem man in jeder Zeile von \(\mathfrak{q}''\) die Symbole in gewisser Art vertauscht. Daher ist
\[P^{-1}QP = \begin{pmatrix} b_{\varrho\sigma} \\ c_{\varrho\sigma} \end{pmatrix}\]
eine Substitution der Gruppe \(P^{-1}\mathfrak{Q}P\). Folglich ist
\[S = \begin{pmatrix} a_{\varrho\sigma} \\ c_{\varrho\sigma} \end{pmatrix} = \begin{pmatrix} a_{\varrho\sigma} \\ b_{\varrho\sigma} \end{pmatrix} \begin{pmatrix} b_{\varrho\sigma} \\ c_{\varrho\sigma} \end{pmatrix} = P(P^{-1}QP) = QP.\]

Ist umgekehrt \(S = QP\) ein Element des Complexes \(\mathfrak{Q}\mathfrak{P}\), so sind \(\mathfrak{P} = P^{-1}\mathfrak{P}P\) und \(S^{-1}\mathfrak{Q}S = P^{-1}\mathfrak{Q}P\) theilerfremd, weil \(\mathfrak{P}\) und \(\mathfrak{Q}\) theilerfremd sind. So ergiebt sich der für die ganze Entwicklung grundlegende Satz:

\NFolio{F56}{347}I. \emph{Sind \(\mathfrak{P}\) und \(\mathfrak{Q}\) associirte Gruppen, so ist \(R^{-1}\mathfrak{P}R\) stets und nur dann ebenfalls mit \(\mathfrak{Q}\) associirt, also zu \(\mathfrak{Q}\) theilerfremd, wenn \(R = PQ\) dem Complexe \(\mathfrak{P}\mathfrak{Q}\) angehört.}

Gehört \(R\) dem Complexe \(\mathfrak{P}\mathfrak{Q}\) nicht an, so haben \(R^{-1}\mathfrak{P}R\) und \(\mathfrak{Q}\) eine Substitution gemeinsam, also haben sie, da ihre transitiven Constituenten symmetrische Gruppen sind, auch eine Transposition \(T\) gemeinsam.

Ein anderer Beweis, auf den ich hier nicht eingehe, stützt sich auf den Satz:

\emph{Bilden die mit \(\mathfrak{P}\) vertauschbaren Elemente der symmetrischen Gruppe \(\mathfrak{H}\) die Gruppe \(\mathfrak{P}'\), und ist \(\mathfrak{D}\) der grösste gemeinsame Theiler von \(\mathfrak{P}'\) und \(\mathfrak{Q}\), so ist \(\mathfrak{P}' = \mathfrak{P}\mathfrak{D} = \mathfrak{D}\mathfrak{P}\).}

Bezeichnet man jetzt mit \(\mathfrak{Q}\) eine beliebige der Gruppen \(\mathfrak{P}_\beta\), die der Zerlegung \((\beta)\) entsprechen, so kann man das obige Ergebniss auch so aussprechen:

II. \emph{Unter den Complexen}
\[\mathfrak{H} = \mathfrak{P}A\mathfrak{Q} + \mathfrak{P}B\mathfrak{Q} + \mathfrak{P}C\mathfrak{Q} + \cdots,\]
\emph{worin die Gruppe \(\mathfrak{H}\) nach dem Doppelmodul \(\mathfrak{P}, \mathfrak{Q}\) zerfällt, giebt es einen und nur einen, der aus \(pq\) verschiedenen Elementen besteht.}

Der Complex \(\mathfrak{P}A\mathfrak{Q}\) besteht aus \(\frac{pq}{a}\) verschiedenen Elementen, wenn \(a\) die Ordnung des grössten gemeinsamen Theilers der beiden Gruppen \(A^{-1}\mathfrak{P}A\) und \(\mathfrak{Q}\) ist. Von den Zahlen \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) ist also eine und nur eine gleich \(1\). Ist dies \(a\), so ist \(A\mathfrak{Q}A^{-1} = \mathfrak{Q}'\) eine mit \(\mathfrak{P}\) associirte Gruppe, und \(P^{-1}\mathfrak{Q}'P\) die allgemeinste.

Von der Bedeutung der in der Charakteristik \Go{de-q-F56-4-4}{(4.)}, \Go{de-F56-s4}{§ 4} auftretenden Zahlen giebt das Schema \(\mathfrak{p}\) eine besonders anschauliche Vorstellung. Der Rang \(r\) der Zerlegung \((\alpha)\) oder \((\beta)\) ist die Anzahl der in der Diagonale stehenden Symbole \(a_{11},\penalty300  a_{22},\penalty300  \cdots a_{rr}\). Rechts von der Diagonale stehen in der ersten Zeile \(a_1\) Symbole, in der zweiten \(a_2, \cdots\), in der \(r^{\text{ten}}\) \(a_r\), in den folgenden Zeilen keine. Links von der Diagonale stehen in der ersten Spalte \(b_1\) Symbole, in der zweiten \(b_2, \cdots\) in der \(r^{\text{ten}}\) \(b_r\), in den folgenden Spalten keine. Die Gesammtanzahl der ausserhalb der Diagonale stehenden Symbole ist (\emph{Sym.} \Go{de-F97-s4}{§ 4}, \Go{de-q-F97-4-7}{(7.)})
\[n - r = a_1 + a_2 + \cdots + a_r + b_1 + b_2 + \cdots + b_r.\]

Ist
\[\chi^{(\alpha)} = \chi \begin{pmatrix} b_1 & b_2 & \cdots & b_r \\ a_1 & a_2 & \cdots & a_r \end{pmatrix},\]
so ist (\emph{Sym.} \Go{de-F97-s6}{§ 6}, \Go{de-q-F97-6-6}{(6.)})
\[\chi^{(\beta)} = \chi \begin{pmatrix} a_1 & a_2 & \cdots & a_r \\ b_1 & b_2 & \cdots & b_r \end{pmatrix}.\]

\NFolio{F56}{348}\Head{\SecMark{F56-s8}{§ 8}§ 8.}
Bezeichnen \(A\), \(B\) und \(C\) dieselben Matrizen, wie in \Go{de-F56-s6}{§ 6}, so ist \(C\) nach Satz III, \Go{de-F56-s2}{§ 2} stets eine primitive Einheit von \(\mathfrak{H}\), wenn die Spur von \(A\bar{B}\) gleich 1 ist. Nach \Go{de-q-F56-3-8}{(8.)}, \Go{de-F56-s3}{§ 3} ist demnach zu zeigen, dass
\[\sum \vartheta(Q^{-1}) = \sum \vartheta(Q) = pq\]
ist, wenn über alle Lösungen der Gleichung
\[R^{-1}PR = Q\]
summirt wird. Entsprechend den \(h\) Elementen \(R\) theile ich die Summe in \(h\) Theilsummen,
\[\sum\limits_{\mathfrak{R}} \vartheta(Q),\]
worin \(Q\) die Elemente der Gruppe \(\mathfrak{R}\) durchläuft, die der grösste gemeinsame Theiler von \(R^{-1}\mathfrak{P}R\) und \(\mathfrak{Q}\) ist. Gehört \(R\) dem Complexe \(\mathfrak{P}\mathfrak{Q}\) nicht an, so enthält \(\mathfrak{R} = \mathfrak{R}T\) eine Transposition \(T\), und mithin ist
\[\sum\limits_{\mathfrak{R}} \vartheta(Q) = \sum \vartheta(QT) = -\sum \vartheta(Q) = 0.\]
Ist aber \(R\) eins der \(pq\) Elemente des Complexes \(\mathfrak{P}\mathfrak{Q}\), so besteht \(\mathfrak{R}\) nur aus dem Hauptelemente \(E\), und mithin ist
\[\sum\limits_{\mathfrak{R}} \vartheta(Q) = 1.\]
Damit ist bewiesen, dass die von den Einheiten \(A\) und \(B\) bestimmten zusammengesetzten Charaktere \(\varphi\) und \(\psi\) einen gewissen Charakter \(\chi\) von \(\mathfrak{H}\) jeder nur ein Mal enthalten, sonst aber keinen Charakter gemeinsam haben. Mit Hülfe der Gleichungen \(r_{\varkappa\varkappa} = r_{\varkappa'\varkappa'} = 1\) erkennt man dann aus \Go{de-q-F56-6-1}{(1.)}, \Go{de-F56-s6}{§ 6}, dass \(\chi = \chi^{(\varkappa)}\) ist. Demnach bestimmt \(C\) den Charakter
\[\chi_{\varrho} = \chi^{(\varkappa)}_{\varrho} = \sum\limits_{S} c_{S^{-1}RS} = \frac{h}{h_{\varrho}} \sum\limits_{(\varrho)} c_R,\]
falls in der letzten Summe \(R\) die \(h_{\varrho}\) verschiedenen Elemente der \(\varrho\)\textsuperscript{ten} Classe durchläuft. Folglich ist\FA{q-F56-8-1}
\[\frac{h_{\varrho}\chi_{\varrho}}{f} = \sum \vartheta(Q) \qquad (PQ = R). \tag{1.}\]
Die Summe erstreckt sich über alle Lösungen, welche die Gleichung \(PQ = R\) zulässt, falls \(P\) die Elemente von \(\mathfrak{P}\), \(Q\) die von \(\mathfrak{Q}\), und \(R\) die \(h_{\varrho}\) Elemente der \(\varrho\)\textsuperscript{ten} Classe durchläuft. Indem man \(P\) durch \(P^{-1}\) ersetzt, kann man die Summationsbedingung auch in der Form \(PR = Q\), oder indem man \(R\) durch \(P^{-1}RP\) ersetzt, in der Form \(RP = Q\) schreiben. Kann ein bestimmtes Element \(Q\) der Gruppe \(\mathfrak{Q}\) in verschiedener Art auf die Form \(PR\) gebracht werden, so ist es auch in die Summe \Go{de-q-F56-8-1}{(1.)} mehrfach aufzunehmen.

\NFolio{F56}{349}Aus der Gleichung \(\sum c_{R^{-1}} c_R = c_E\) ergiebt sich weiter
\[\frac{h}{f} = \sum \vartheta(QQ') \qquad (QP = P'Q'). \tag{2.}\]
Die Summe erstreckt sich nur über die Elemente \(R\), für die gleichzeitig \(R = P'Q'\) und \(R^{-1} = P^{-1}Q^{-1}\), also \(QP = P'Q'\) ist. So gelangt man zu den folgenden Sätzen, die wohl einige der merkwürdigsten Eigenschaften der symmetrischen Gruppe und ihrer Charaktere enthalten:

I. \emph{Sind \(P\) und \(P'\) veränderliche Elemente der Gruppe \(\mathfrak{P}\), und \(Q\) und \(Q'\) solche der associirten Gruppe \(\mathfrak{Q}\), so hat die Gleichung \(PQ = Q'P'\) mehr Lösungen, worin \(QQ'\) gerade ist, als Lösungen, worin \(QQ'\) ungerade ist. Der Überschuss ist gleich \(\frac{h}{f}\).}

II. \emph{Ist \(P\) ein veränderliches Element der Gruppe \(\mathfrak{P}\), und \(R\) ein veränderliches Element der \(\varrho\)\textsuperscript{ten} Classe, so ist \(\frac{h_{\varrho}\chi_{\varrho}}{f}\) gleich der Differenz zwischen der Anzahl der geraden und der Anzahl der ungeraden unter den Substitutionen \(PR\) (oder \(RP\)), die der zu \(\mathfrak{P}\) associirten Gruppe \(\mathfrak{Q}\) angehören.}

III. \emph{Sei \(\zeta(R) = 0\), wenn \(R\) dem Complexe \(\mathfrak{P}\mathfrak{Q}\) nicht angehört. Ist aber \(R = PQ\), so sei \(\zeta(R) = +1\) oder \(-1\), je nachdem die Substitution \(Q\) gerade oder ungerade ist. Dann ist \(\frac{f}{h}\zeta(R)\) eine für die symmetrische Gruppe charakteristische primitive Einheit, die den Charakter \(\chi(R)\) bestimmt. Ist \(\mathfrak{P} = \mathfrak{P}_{\varkappa}\), so ist \(\chi = \chi^{(\varkappa)}\).}

Da \(\frac{f}{h}\zeta(R)\) eine den Charakter \(\chi(R)\) bestimmende Einheit ist, so ist nach Satz III, \Go{de-F56-s1}{§ 1}
\[\frac{h}{f}\zeta(R) = \sum\limits_{S} \zeta(S^{-1})\chi(SR) = \sum\limits_{P,Q} \zeta(P^{-1}Q^{-1})\chi(QPR)\]
und mithin (vergl. \emph{D.} II, \Go{de-F96-s5}{§ 5} \Go{de-q-F96-5-10}{(10.)})
\[\frac{h}{f}\zeta(R) = \sum\limits_{P,Q} \vartheta(Q)\chi(PRQ). \tag{3.}\]

Die Eigenschaften der in Satz III definirten Function \(\zeta(R)\) hat Hr. A. \textsc{Young} untersucht in zwei sehr beachtenswerthen Arbeiten \emph{On Quantitative Substitutional Analysis}, Proceedings of the London Math. Soc., vol. 33 und 34, im Folgenden \emph{Y.} I und \emph{Y.} II citirt. Aber die Beziehung der Function \(\zeta(R)\) zu dem Charakter \(\chi(R)\) und der ihm entsprechenden primitiven Darstellung der symmetrischen Gruppe hat er nicht erkannt, und erst durch diese erhalten seine Arbeiten ihre rechte Bedeutung, da sonst die in seinen Formeln auftretenden Zahlencoefficienten meist unbestimmt bleiben. Nur die Zahl, welche ich mit \(f\) \NFolio{F56}{350}bezeichne und den Grad des Charakters \(\chi\) nenne, hat er (\emph{Y.} II, 5) wirklich berechnet. Aber nach dieser überaus complicirten Rechnung zu schliessen dürfte die Berechnung aller Werthe des Charakters \(\chi\) auf dem eingeschlagenen Wege recht mühsam sein (vergl. \Go{de-F56-s12}{§ 12}).

Hr. A. \textsc{Young} bedient sich der nicht commutativen hypercomplexen Zahlen \(e_R\), die ich \emph{D.} I, \Go{de-F93-s6}{§ 6} eingeführt habe, deren Multiplicationsgesetz \(e_R e_S = e_{RS}\) lautet, und schreibt für \(e_R\) einfach \(R\), so dass z. B. die Gleichung \Go{de-q-F56-1-1}{(1.)} \Go{de-F56-s1}{§ 1}
\[(\sum x_R R)\,(\sum y_R R) = \sum z_R R\]
lautet. Der von ihm mit \(T_{\alpha_1, \alpha_2},\penalty300  \cdots\) bezeichnete Ausdruck ist gleich \(\frac{h}{f^{(\alpha)}} \sum\limits_{R} \chi^{(\alpha)}(R)R\), die mit \(A^{-\frac{1}{2}}\) bezeichnete Zahl \(\frac{h}{f^{(\alpha)}}\).

Ich leite hier seine Resultate noch einmal her, und erreiche eine erhebliche Vereinfachung namentlich dadurch, dass ich den Satz des \Go{de-F56-s7}{§ 7}, welcher der gedankliche Ausdruck des ganzen in \Go{de-F56-s9}{§ 9} und § \Go{de-F56-s11}{11} aufgestellten Systems von Formeln ist, an den Anfang der Entwicklung stelle, während ihn Hr. A. \textsc{Young} erst am Ende vollständig ausspricht (\emph{Y.} II, 15). Von geringerer Bedeutung ist, dass ich mir den Gebrauch der hypercomplexen Grössen versage, weil diese, so bequem sie auch mitunter sind, doch nicht immer dazu beitragen, die Darstellung durchsichtiger zu gestalten.

Nachdem so die Charaktere der symmetrischen Gruppe \(\mathfrak{H}\) unabhängig von allen früheren Ergebnissen auf's Neue bestimmt sind, ohne die Resultate der \Go{de-F56-s4}{§§ 4} und \Go{de-F56-s5}{5} zu benutzen, beweise ich ihre Übereinstimmung mit den von mir auf einem anderen Wege vollständig berechneten Charakteren von \(\mathfrak{H}\), wonach auch die oben erwähnte Berechnung von \(f\) (\emph{Y.} II, 5) unnöthig wird, und zeige endlich in § 10\Sic{f527}, dass \(\frac{f}{h}\zeta(R)\) für \(\mathfrak{H}\) eine Einheit ist. Die ihr entsprechende hypercomplexe Grösse \(\sum \zeta(R)R\) bezeichnet Hr. A. \textsc{Young} mit \(G_1 \cdots G_h \Gamma'_1 \cdots \Gamma'_h\) oder einfacher mit \(PN\). Was er \(ATP\) und \(ATN\) nennt, sind die in \Go{de-F56-s11}{§ 11} mit \(\frac{f}{h} \sum \xi(R)R\) und \(\frac{f}{h} \sum \eta(R)R\) bezeichneten Einheiten.

\Head{\SecMark{F56-s9}{§ 9}§ 9.}
I. Seien \(\mathfrak{P}\) und \(\mathfrak{Q}\) zwei associirte Gruppen der Ordnungen
\[p = \alpha_1!\, \alpha_2! \cdots \alpha_{\mu}!\,, \qquad q = \beta_1!\, \beta_2! \cdots \beta_{\nu}!\,,\]
sei \(P\) ein variabeles Element von \(\mathfrak{P}\) und \(Q\) ein solches von \(\mathfrak{Q}\).

Aus der in Satz III, \Go{de-F56-s8}{§ 8} ausgesprochenen Definition der Function \(\zeta(R)\) ergiebt sich\FA{q-F56-9-1}
\[\zeta(PR) = \zeta(R)\,, \qquad \zeta(RQ) = \zeta(R)\zeta(Q). \tag{1.}\]

\NFolio{F56}{351}Ferner ist, wenn \(A\) und \(B\) beliebige Substitutionen sind (\emph{Y.} II, 11),\FA{q-F56-9-2}
\[\sum\limits_{P} \zeta(APB) = \sum\limits_{P} \zeta(AP)\zeta(B), \quad \sum\limits_{Q} \zeta(Q)\zeta(AQB) = \sum\limits_{Q} \zeta(A)\zeta(Q)\zeta(QB). \tag{2.}\]
Denn gehört \(B = P_1 Q\) dem Complexe \(\mathfrak{P}\mathfrak{Q}\) an, so ist die erste Gleichung eine Folge von \Go{de-q-F56-9-1}{(1.)}, weil \(PP_1\) zugleich mit \(P\) die Gruppe \(\mathfrak{P} = \mathfrak{P}P_1\) durchläuft. Ist dies aber nicht der Fall, so ist \(\zeta(B) = 0\) und ebenso verschwindet die Summe links. Denn die Gruppe \(B^{-1}\mathfrak{P}B = \mathfrak{P}'\) hat dann mit \(\mathfrak{Q}\) eine Transposition \(Q\) gemeinsam, für die \(\zeta(Q) = -1\) ist. Durchläuft also \(P'\) die Gruppe \(\mathfrak{P}' = \mathfrak{P}'Q\), so ist nach \Go{de-q-F56-9-1}{(1.)}
\[\sum\limits_{P'} \zeta(ABP') = \sum \zeta(ABP'Q) = \sum \zeta(ABP')\zeta(Q) = -\sum \zeta(ABP') = 0,\]
oder wenn man \(P' = B^{-1}PB\) setzt, \(\sum\limits_{P} \zeta(APB) = 0\). In derselben Weise erhält man die zweite Gleichung \Go{de-q-F56-9-2}{(2.)}, oder noch einfacher durch Vertauschung von \(\mathfrak{P}\) und \(\mathfrak{Q}\), wobei die Function \(\zeta(R)\) durch\FA{q-F56-9-3}
\[\zeta'(R) = \vartheta(R)\zeta(R^{-1}) \tag{3.}\]
zu ersetzen ist. Von zwei Formeln, die so aus einander erhalten werden, beweise ich auch im Folgenden immer nur die eine.

II. Nun sei \(\mathfrak{H}\) die symmetrische Gruppe \(\mathfrak{P}_0\) oder der grösseren Allgemeinheit halber eine Untergruppe von \(\mathfrak{P}_0\), die durch \(\mathfrak{P}\) oder durch \(\mathfrak{Q}\) theilbar ist, sei \(h\) ihre Ordnung, und seien \(R\), \(S\), \(T\) Elemente von \(\mathfrak{H}\), aber \(A\) und \(B\) beliebige Elemente von \(\mathfrak{P}_0\). Je nachdem \(\mathfrak{H}\) durch \(\mathfrak{P}\) oder durch \(\mathfrak{Q}\) theilbar ist, ist dann\FA{q-F56-9-4}
\[\begin{aligned} \sum\limits_{R} \zeta(R^{-1}ARB) &= \sum\limits_{R} \zeta(R^{-1}AR)\zeta(B) \qquad (\mathfrak{H} > \mathfrak{P}). \\ \sum\limits_{S} \zeta(AS^{-1}BS) &= \sum\limits_{S} \zeta(A)\zeta(S^{-1}BS) \qquad (\mathfrak{H} > \mathfrak{Q}). \end{aligned} \tag{4.}\]

Denn ist \(\mathfrak{H} > \mathfrak{P}\), also \(\mathfrak{H} = \mathfrak{H}P\), so bleibt die erste Summe ungeändert, wenn man \(R\) durch \(RP\) ersetzt. Summirt man dann nach \(P\), so erhält man nach \Go{de-q-F56-9-1}{(1.)} und \Go{de-q-F56-9-2}{(2.)}
\[p \sum\limits_{R} \zeta(R^{-1}ARB) = \sum\limits_{P,R} \zeta(R^{-1}ARPB) = \sum \zeta(R^{-1}ARP)\zeta(B) = p \sum \zeta(R^{-1}AR)\zeta(B).\]
Die letzte Umformung erhält man, indem man \(R\) wieder durch \(RP^{-1}\) ersetzt.

III. Ferner ist, falls \(\mathfrak{H} > \mathfrak{P}\) ist, nach \Go{de-q-F56-9-4}{(4.)}
\[\sum = \sum\limits_{R,S} \zeta(RSR^{-1}S^{-1}) = \sum \zeta(RSR^{-1})\zeta(S^{-1}).\]
Ersetzt man \(S\) durch \(SP\) und summirt dann nach \(P\), so erhält man nach \Go{de-q-F56-9-1}{(1.)} und \Go{de-q-F56-9-2}{(2.)}
\[p \sum = \sum\limits_{P,R,S} \zeta(RSPR^{-1})\zeta(S^{-1}) = \sum \zeta(RSP)\zeta(R^{-1})\zeta(S^{-1}),\]
und wenn man jetzt wieder \(S\) durch \(SP^{-1}\) ersetzt,\NFolio{F56}{352}
\[\Sigma = \sum\limits_{R, S} \zeta(RS)\zeta(R^{-1})\zeta(S^{-1}).\]
Ersetzt man nun \(R\) durch \(RP\), summirt nach \(P\), benutzt die Formel \Go{de-q-F56-9-2}{(2.)}, und ersetzt dann wieder \(R\) durch \(RP^{-1}\), so erhält man
\[\Sigma = \sum\limits_{R, S} \zeta(R)\zeta(S)\zeta(R^{-1})\zeta(S^{-1}),\]
also wenn man\FA{q-F56-9-5}
\[\sum\limits_{R} \zeta(R^{-1})\zeta(R) = \frac{h}{f} \tag{5.}\]
setzt,\FA{q-F56-9-6}
\[\sum\limits_{R, S} \zeta(RSR^{-1}S^{-1}) = \left(\frac{h}{f}\right)^2. \tag{6.}\]
Dasselbe gilt, wenn \(\mathfrak{H} > \mathfrak{Q}\) ist. Ersetzt man in der Gleichung
\[\left(\frac{h}{f}\right)^2 = \sum\limits_{R, S} \zeta(S^{-1}RS)\zeta(R^{-1})\]
\(R\) durch \(T^{-1}RT\) und dann \(S\) durch \(T^{-1}S\), so erhält man
\[\left(\frac{h}{f}\right)^2 = \sum\limits_{R, S} \zeta(S^{-1}RS)\zeta(T^{-1}R^{-1}T),\]
und wenn man nach \(T\) über die \(h\) Elemente von \(\mathfrak{H}\) summirt,
\[h\left(\frac{h}{f}\right)^2 = \sum\limits_{R} (\sum\limits_{S} \zeta(S^{-1}RS))(\sum\limits_{S} \zeta(S^{-1}R^{-1}S)).\]
Ist \(\mathfrak{H}\) die symmetrische Gruppe \(\mathfrak{P}_0\) oder eine der Gruppen \(\mathfrak{P}_\varkappa\), so sind \(R\) und \(R^{-1}\) in \(\mathfrak{H}\) conjugirt, und folglich ist (\emph{Y.} I, 15, p. 136)
\[\sum\limits_{S} \zeta(S^{-1}RS) = \sum\limits_{S} \zeta(S^{-1}R^{-1}S).\]
Aber diese Gleichung gilt auch, wenn \(R\) und \(R^{-1}\) nicht conjugirt sind. Denn nach der Definition von \(\zeta(R)\) ist
\[\sum\limits_{S} \zeta(S^{-1}RS) = \sum \vartheta(Q),\]
die Summe erstreckt sich über alle Lösungen, welche die Gleichung \(S^{-1}RS = PQ\) zulässt, wenn \(S\) die Elemente von \(\mathfrak{H}\), \(P\) die von \(\mathfrak{P}\) und \(Q\) die von \(\mathfrak{Q}\) durchläuft. Ersetzt man \(S\) durch \(SP^{-1}\), so erhält man \(S^{-1}RS = QP\), ersetzt man \(P\) durch \(P^{-1}\) und \(Q\) durch \(Q^{-1}\), wobei \(\vartheta(Q) = \vartheta(Q^{-1})\) ungeändert bleibt, \(S^{-1}R^{-1}S = PQ\), womit die Behauptung bewiesen ist.

Demnach ist
\[h\left(\frac{h}{f}\right)^2 = \sum\limits_{R} (\sum\limits_{S} \zeta(S^{-1}RS))^2.\]
Das Glied der Summe, das dem Elemente \(R = E\) entspricht, ist gleich \(h^2\). Folglich ist \(\frac{h}{f}\) von Null verschieden, eine der wichtigsten Feststellungen der Entwicklung.

\NFolio{F56}{353}IV. Setzt man also\FA{q-F56-9-7}
\[\sum\limits_{S} \zeta(S^{-1}RS) = \frac{h}{f} \chi(R), \tag{7.}\]
demnach \(\chi(E) = f\), so ist\FA{q-F56-9-8}
\[\sum\limits_{R} \chi(R^{-1})\zeta(R) = h. \tag{8.}\]
Die Function \(\chi(R)\) bleibt ungeändert, wenn \(R\) durch ein in \(\mathfrak{H}\) conjugirtes Element \(S^{-1}RS\) ersetzt wird, oder es ist\FA{q-F56-9-9}
\[\chi(RS) = \chi(SR). \tag{9.}\]
Ferner ist, wenn \(A\) und \(B\) Elemente von \(\mathfrak{H}\) sind,
\[\frac{h}{f} \sum\limits_{S} \chi(AS^{-1}BS) = \sum\limits_{R, S} \zeta(R^{-1}AS^{-1}BSR) = \sum \zeta(R^{-1}ARS^{-1}BS)\]
(indem man \(S\) durch \(SR^{-1}\) ersetzt), und folglich nach \Go{de-q-F56-9-4}{(4.)} und \Go{de-q-F56-9-7}{(7.)}\FA{q-F56-9-10}
\[\sum\limits_{S} \chi(AS^{-1}BS) = \frac{h}{f} \chi(A)\chi(B). \tag{10.}\]
Endlich ist, wenn \(\mathfrak{H} > \mathfrak{P}\) ist,
\[\frac{h}{f} \sum\limits_{P} \chi(P) = \sum\limits_{P, S} \zeta(S^{-1}PS) = \sum \zeta(S^{-1}P)\zeta(S) = p \sum\limits_{S} \zeta(S^{-1})\zeta(S)\]
(indem man \(S\) durch \(PS\) ersetzt), also\FA{q-F56-9-11}
\[\sum\limits_{P} \chi(P) = p \qquad (\mathfrak{H} > \mathfrak{P}), \tag{11.}\]
und ebenso\FA{q-F56-9-12}
\[\sum\limits_{Q} \vartheta(Q)\chi(Q) = q \qquad (\mathfrak{H} > \mathfrak{Q}). \tag{12.}\]

Nach \emph{D.} I, \Go{de-F93-s1}{§ 1} folgt aus \Go{de-q-F56-9-9}{(9.)} und \Go{de-q-F56-9-10}{(10.)}, dass \(\chi(R)\) einem Charakter der Gruppe \(\mathfrak{H}\) proportional ist, und aus \Go{de-q-F56-9-8}{(8.)}, dass der Proportionalitätsfactor gleich \(\pm 1\) ist. Nach \Go{de-q-F56-3-3}{(3.)}, \Go{de-F56-s3}{§ 3} ist \(\sum \chi(P)\) (oder \(\sum \vartheta(Q)\chi(Q)\)) positiv oder negativ, je nachdem \(\chi\) oder \(-\chi\) ein Charakter ist. Aus \Go{de-q-F56-9-11}{(11.)} oder \Go{de-q-F56-9-12}{(12.)} ergiebt sich also endlich, dass \(\chi(R)\) ein Charakter von \(\mathfrak{H}\) ist. Demnach ist \(\chi(E) = f\) eine ganze positive in \(h\) enthaltene Zahl.

Die Formel \Go{de-q-F56-9-6}{(6.)} ist in der Formel
\[\sum p_\alpha \chi_\alpha = \frac{h}{f} \tag{13.}\]
(\emph{\Go{de-F91}{Über Gruppencharaktere}}, \Go{de-F91-s4}{§ 4}, \Go{de-q-F91-4-11}{(11.)} und \Go{de-q-F91-4-13}{(13.)}) enthalten; denn \(\frac{h p_\alpha}{h_\alpha}\) ist die Anzahl der Lösungen der Gleichung \(ASR = RS\), worin \(A\) ein bestimmtes Element der \(\alpha\)\textsuperscript{ten} Classe, \(R\) und \(S\) veränderliche Elemente von \(\mathfrak{H}\) sind.

\NFolio{F56}{354}\Head{\SecMark{F56-s10}{§ 10}§ 10.}
Jetzt sei \(\mathfrak{H}\) die symmetrische Gruppe des Grades \(n\). Jeder der \(k\) Gruppen \(\mathfrak{P}_\varkappa\) entspricht dann eine Function \(\zeta^{(\varkappa)}(R)\) und ein Charakter \(\chi^{(\varkappa)}(R)\); die erstere hängt aber auch davon ab, welche der conjugirten Gruppen \(S^{-1}\mathfrak{P}S\) für \(\mathfrak{P}_\varkappa\) gewählt wird. Ordnet man die \(k\) Gruppen \(\mathfrak{P}_\varkappa\) wie in \Go{de-F56-s4}{§ 4}, so ist, wenn \(\varkappa < \lambda\) ist,
\[(\varkappa_1, \varkappa_2, \varkappa_3, \cdots) > (\lambda_1, \lambda_2, \lambda_3, \cdots).\]
Dann hat \(\mathfrak{P}_\varkappa\) mit der zu \(\mathfrak{P}_\lambda\) associirten Gruppe \(\mathfrak{Q}_\lambda\) einen Theiler, also eine Transposition gemeinsam. Denn sei \(\mathfrak{p}_\varkappa\) (\(\mathfrak{q}_\lambda\)) das der Gruppe \(\mathfrak{P}_\varkappa\) (\(\mathfrak{Q}_\lambda\)) entsprechende Schema (\Go{de-F56-s7}{§ 7}). Dann enthält \(\mathfrak{q}_\lambda\) \(\lambda_1\) Zeilen, und die erste Zeile von \(\mathfrak{p}_\varkappa\) \(\varkappa_1\) Symbole. Ist also \(\lambda_1 < \varkappa_1\), so muss mindestens eine jener \(\lambda_1\) Zeilen zwei dieser \(\varkappa_1\) Symbole enthalten, und daher haben \(\mathfrak{P}_\varkappa\) und \(\mathfrak{Q}_\lambda\) eine Substitution gemeinsam. Ist \(\varkappa_1 = \lambda_1\), und enthält keine der \(\lambda_1\) Zeilen von \(\mathfrak{q}_\lambda\) zwei der \(\varkappa_1\) Symbole, so enthält jede genau eins derselben. Dies stelle man an den Anfang jeder Zeile, da \(\mathfrak{Q}_\lambda\) ungeändert bleibt, wenn man in jeder Zeile von \(\mathfrak{q}_\lambda\) die Symbole beliebig umstellt. Dann streiche man in \(\mathfrak{p}_\varkappa\) die \(\varkappa_1\) Symbole der ersten Zeile, in \(\mathfrak{q}_\lambda\) dieselben Symbole, also die \(\lambda_1\) Symbole der ersten Spalte. Dann ist
\[(\varkappa_2, \varkappa_3, \cdots) > (\lambda_2, \lambda_3, \cdots),\]
und das neue Schema \(\mathfrak{p}'_\varkappa\) steht zu dem neuen \(\mathfrak{q}'_\lambda\) in derselben Beziehung, wie vorher \(\mathfrak{p}_\varkappa\) zu \(\mathfrak{q}_\lambda\). Daher gelten dieselben Schlüsse, und \(\mathfrak{P}_\varkappa\) und \(\mathfrak{Q}_\lambda\) haben eine Transposition \(T\) gemeinsam (\emph{Y.} I, 15, p. 135).

Ist also \(P_\varkappa\) ein variabeles Element der Gruppe \(\mathfrak{P}_\varkappa = \mathfrak{P}_\varkappa T\), so ist nach \Go{de-q-F56-10-1}{(1.)}, § 7\Sic{f528}, weil \(T\) auch der Gruppe \(\mathfrak{Q}_\lambda\) angehört,
\[\sum\limits_{P_\varkappa} \zeta^{(\lambda)}(P_\varkappa) = \sum \zeta^{(\lambda)}(P_\varkappa T) = \sum \zeta^{(\lambda)}(P_\varkappa)\zeta^{(\lambda)}(T) = -\sum \zeta^{(\lambda)}(P_\varkappa),\]
und mithin\FA{q-F56-10-1}
\[\sum\limits_{\mathfrak{P}_\varkappa} \zeta^{(\lambda)}(P_\varkappa) = 0 \qquad (\varkappa < \lambda). \tag{1.}\]
Die Eintheilung \(\mathfrak{p}_\varkappa\) kann für die Gruppe \(\mathfrak{P}_\varkappa\) ganz beliebig gewählt werden. Demnach kann \(\mathfrak{P}_\varkappa\) durch \(S^{-1}\mathfrak{P}_\varkappa S\) ersetzt werden, also in der Summe \(P_\varkappa\) durch \(S^{-1}P_\varkappa S\). Summirt man dann nach \(S\), so erhält man\FA{q-F56-10-2}
\[\sum\limits_{\mathfrak{P}_\varkappa} \chi^{(\lambda)}(P_\varkappa) = 0 \qquad (\varkappa < \lambda). \tag{2.}\]
Dagegen ist nach (11.), § 7\Sic{f529}
\[\sum\limits_{\mathfrak{P}_\lambda} \chi^{(\lambda)}(P_\lambda) = p_\lambda \tag{3.}\]
von Null verschieden. Demnach sind die \(k\) Charaktere \(\chi^{(\varkappa)}(R)\) alle von einander verschieden, und damit sind die \(k\) Charaktere von \(\mathfrak{H}\) in einer von der früheren Herleitung völlig unabhängigen Art bestimmt.

\NFolio{F56}{355}Vergleicht man aber das erhaltene Resultat mit dem früheren, so erkennt man, dass \(\chi^{(\lambda)}(R)\) der Charakter ist, der auch in \Go{de-F56-s4}{§ 4} die Ordnungsnummer \(\lambda\) erhalten hat. Denn setzt man in der Formel \Go{de-q-F56-10-2}{(2.)} für \(\varkappa\) der Reihe nach \(0,\penalty300  1,\penalty300  2 \cdots\), so ist \(\varkappa = \lambda\) der kleinste Werth, für welchen die linke Seite von Null verschieden ist. Nach \Go{de-q-F56-4-12}{(12.)}, \Go{de-F56-s4}{§ 4} steht der dort mit \(\chi^{(\lambda)}(R)\) bezeichnete Charakter zu den Gruppen \(\mathfrak{P}_0,\penalty300  \mathfrak{P}_1,\penalty300  \mathfrak{P}_2,\penalty300  \cdots\) in derselben Beziehung. Sind \((\varkappa')\) und \((\lambda')\) die zu \((\varkappa)\) und \((\lambda)\) associirten Zerlegungen, so haben \(\mathfrak{P}_{\lambda'} = \mathfrak{Q}_\lambda\) und \(\mathfrak{Q}_{\varkappa'} = \mathfrak{P}_\varkappa\) eine Transposition gemeinsam, und daraus ergiebt sich, wie oben,
\[\sum\limits_{\mathfrak{P}_{\lambda'}} \chi^{(\varkappa')}(P_{\lambda'}) = 0 \qquad (\varkappa < \lambda)\]
oder nach der in \Go{de-q-F56-4-10}{(10.)}, \Go{de-F56-s4}{§ 4} eingeführten Bezeichnung \(r_{\lambda'\varkappa'} = 0\). Demnach ist
\[r_{\varkappa\lambda} = 0 \qquad (\varkappa' > \lambda'). \tag{4.}\]

\Head{\SecMark{F56-s11}{§ 11}§ 11.}
Ich kehre nun zu den Bezeichnungen und Voraussetzungen des \Go{de-F56-s9}{§ 9} zurück, und will zeigen, dass \(\frac{f}{h} \zeta(R)\) eine für die Gruppe \(\mathfrak{H}\) charakteristische primitive Einheit ist, dass also (\emph{Y.} II, 5)\FA{q-F56-11-1}
\[\sum \zeta(R)\zeta(S) = \frac{h}{f} \zeta(T) \qquad (RS = T) \tag{1.}\]
ist. Sie bestimmt nach \Go{de-q-F56-9-7}{(7.)}, \Go{de-F56-s9}{§ 9} den Charakter \(\chi(R)\). Ist \(\mathfrak{H} > \mathfrak{P}\), so kann man in der Summe
\[\Sigma = \sum\limits_{R} \zeta(R)\zeta(R^{-1}T)\]
\(R\) durch \(P^{-1}R\) ersetzen. Summirt man dann nach \(P\), so erhält man nach \Go{de-q-F56-9-1}{(1.)} und \Go{de-q-F56-9-2}{(2.)}, \Go{de-F56-s9}{§ 9}
\[p\,\Sigma = \sum\limits_{P, R} \zeta(R)\zeta(R^{-1}PT) = \sum\limits_{P, R} \zeta(R)\zeta(R^{-1}P)\zeta(T) = p \sum\limits_{R} \zeta(R)\zeta(R^{-1})\zeta(T)\]
(indem man wieder \(R\) durch \(PR\) ersetzt), also nach \Go{de-q-F56-9-5}{(5.)}, \Go{de-F56-s9}{§ 9}
\[\Sigma = \frac{h}{f} \zeta(T).\]
Dieselbe Formel erhält man, wenn \(\mathfrak{H} > \mathfrak{Q}\) ist, aus \Go{de-q-F56-9-3}{(3.)}, \Go{de-F56-s9}{§ 9}, oder indem man \(\Sigma = \sum\limits_{S} \zeta(TS^{-1})\zeta(S)\) setzt.

Die Formel \Go{de-q-F56-3-4}{(4.)}, \Go{de-F56-s3}{§ 3} liefert noch zwei andere den Charakter \(\chi(R)\) bestimmende Einheiten \(\frac{f}{h} \xi(R)\) und \(\frac{f}{h} \eta(R)\), deren Beziehungen zu \(\frac{f}{h} \zeta(R)\) ich entwickeln will. Setzt man, falls \(\mathfrak{H} > \mathfrak{P}\) ist,
\[p\xi(R) = \sum\limits_{P} \chi(RP),\] \NFolio{F56}{356}so ist nach \Go{de-q-F56-9-2}{(2.)}, \Go{de-F56-s9}{§ 9} und \Go{de-q-F56-11-1}{(1.)}
\[\frac{ph}{f}\,\xi(R)=\sum\limits_{P,S}\zeta(S^{-1}RPS)=\sum\limits_{P,S}\zeta(S)\zeta(S^{-1}RP)=\frac{h}{f}\sum\limits_{P}\zeta(RP),\]
und mithin (\emph{Y}. II, 7)
\[p\xi(R)=\sum\limits_{P}\chi(RP)=\sum\limits_{P}\zeta(RP)\qquad(\mathfrak{H}>\mathfrak{P}).\tag{2.}\]
Ebenso ist
\[q\eta(R)=\sum\limits_{Q}\vartheta(Q)\chi(QR)=\sum\limits_{Q}\vartheta(Q)\zeta(QR)=\sum\limits_{Q}\zeta(Q^{-1}RQ)\qquad(\mathfrak{H}>\mathfrak{Q}).\tag{3.}\]
Daher ist \(p\,\xi(R)=\sum\vartheta(Q)\), die Summe erstreckt über alle Lösungen der Gleichung \(Q=P'RP\). Ist \(r\) die Ordnung des grössten gemeinsamen Theilers der beiden Gruppen \(R^{-1}\mathfrak{P}R\) und \(\mathfrak{P}\), so enthält der Complex \(\mathfrak{P}R\mathfrak{P}\) \(\frac{p^2}{r}\) verschiedene Elemente und stellt jedes \(r\) Mal dar. Daher ist
\[\frac{p}{r}\,\xi(R)=\sum\vartheta(Q)\qquad(Q<\mathfrak{P}R\mathfrak{P}),\tag{4.}\]
die Summe erstreckt über die verschiedenen Elemente \(Q\) der Gruppe \(\mathfrak{Q}\), die dem Complexe \(\mathfrak{P}R\mathfrak{P}\) angehören. Auch aus der ursprünglichen Definition von \(\xi(R)\) ist ersichtlich, dass diese Function für alle Elemente des Complexes \(\mathfrak{P}R\mathfrak{P}\) denselben Werth hat.

Ebenso ist, wenn der grösste gemeinsame Theiler von \(R^{-1}\mathfrak{Q}R\) und \(\mathfrak{Q}\) die Ordnung \(r\) hat,
\[\frac{q}{r}\,\eta(R)=\vartheta(R)\sum\vartheta(P)\qquad(P<\mathfrak{Q}R\mathfrak{Q}).\tag{5.}\]

\Head{\SecMark{F56-s12}{§ 12}§ 12.}
Die Berechnung von \(\chi\) mittels der Formel \Go{de-q-F56-8-1}{(1.)}, \Go{de-F56-s8}{§ 8} wird durch folgende Bemerkung vereinfacht: Ist \(PR=Q\), so kann ein Symbol \(b\), das in der Substitution \(R\) ungeändert bleibt, weder von \(P\) noch von \(Q\) ersetzt werden. Denn wenn etwa \(P^{-1}\) das Symbol \(b\) in \(a\) überführt, so ersetzt sowohl \(PR\) wie \(P\) \(a\) durch \(b\). Daher stehen \(a\) und \(b\) in derselben Zeile der Tabelle \(\mathfrak{p}\), also in verschiedenen Zeilen von \(\mathfrak{q}\), demnach kann \(Q\) nicht \(a\) in \(b\) überführen, und nicht \(PR=Q\) sein.

Ist also \((\varrho)=(2)\) die Classe der \(h_2=\frac{1}{2}n(n-1)\) Transpositionen der symmetrischen Gruppe \(\mathfrak{H}\), so hat für eine bestimmte Transposition \(R\) die Gleichung \(PQ=R\) nur die beiden Lösungen \(P=R\), \(Q=E\) und \(P=E\), \(Q=R\). Im ersten Falle ist \(\vartheta(Q)=+1\), im zweiten \(\vartheta(Q)=-1\). Folglich ist \(\frac{h_2\chi_2}{f}\) gleich der Differenz der Anzahlen der Transpositionen in \(\mathfrak{P}\) und in \(\mathfrak{Q}\).

Von den Zahlen \(\beta_1,\penalty300 \beta_2,\penalty300 \cdots\beta_\nu\) sind \(\alpha_1-\alpha_2\) gleich 1, \(\alpha_2-\alpha_3\) gleich 2 u. s. w. Ist also \(F(x)\) eine beliebige Function, so ist\NFolio{F56}{357}
\[F(\beta_1)+F(\beta_2)+\cdots+F(\beta_\nu)=(\alpha_1-\alpha_2)F(1)+(\alpha_2-\alpha_3)F(2)+\cdots+(\alpha_{\mu-1}-\alpha_\mu)F(\mu-1)+\alpha_\mu F(\mu)\]
oder
\[\begin{aligned}\sum F(\beta)&=\alpha_1F(1)+\alpha_2\bigl(F(2)-F(1)\bigr)+\alpha_3\bigl(F(3)-F(2)\bigr)+\cdots+\alpha_\mu\bigl(F(\mu)-F(\mu-1)\bigr)\\&=\sum\alpha_\varrho\bigl(F(\varrho)-F(\varrho-1)\bigr)+\alpha_1F(0).\end{aligned}\tag{1.}\]
Demnach ist\FA{q-F56-12-2}
\[\frac{h_2\chi_2}{f}=\sum\limits_{\alpha}\frac{1}{2}\alpha(\alpha-1)-\sum\limits_{\beta}\frac{1}{2}\beta(\beta-1)=\sum\limits_{\varrho}(\varrho-1)(\beta_\varrho-\alpha_\varrho)\tag{2.}\]
oder\FA{q-F56-12-3}
\[\frac{h_2\chi_2}{f}=\sum\limits_{\alpha}\frac{1}{2}\alpha(\alpha-1)-\sum\limits_{\varrho}(\varrho-1)\alpha_\varrho.\tag{3.}\]

Die letzte Formel findet sich in einem anderen Zusammenhang schon bei Hrn. A. \textsc{Hurwitz}, \emph{Über \textsc{Riemann}’sche Flächen mit gegebenen Verzweigungspunkten}, Math. Ann. Bd. 39. Ihre Bedeutung tritt in der Gestalt \Go{de-q-F56-12-2}{(2.)} deutlicher zu Tage.

Unter den Zahlen \(\alpha_1-1,\penalty300 \alpha_2-2,\penalty300 \cdots\alpha_\mu-\mu\) seien \(a_1,\cdots a_r\) die positiven (\(\geq 0\)), und \(-(b'_1+1),\cdots-(b'_{\mu-r}+1)\) die negativen (\(<0\)), unter den Zahlen \(\beta_1-1,\penalty300 \beta_2-2,\penalty300 \cdots\beta_\nu-\nu\) seien \(b_1,\cdots b_r\) die positiven, und \(-(a'_1+1),\cdots-(a'_{\nu-r}+1)\) die negativen. Dann sind die Zahlen \(b\) und \(b'\) zusammen die \(\mu\) Zahlen \(0,\penalty300 1,\penalty300 \cdots\mu-1\), und die Zahlen \(a\) und \(a'\) zusammen die Zahlen \(0,\penalty300 1,\penalty300 \cdots\nu-1\). Bewegt sich also \(\varrho\) von 1 bis \(\mu\), so ist
\[\begin{aligned}\sum\frac{1}{2}(\alpha_\varrho-\varrho)(\alpha_\varrho-\varrho+1)&=\sum\frac{1}{2}a(a+1)+\sum\frac{1}{2}b'(b'+1)\\\sum\frac{1}{2}\varrho(\varrho-1)&=\sum\frac{1}{2}b(b+1)+\sum\frac{1}{2}b'(b'+1),\end{aligned}\]
also
\[\sum\frac{1}{2}\alpha_\varrho(\alpha_\varrho+1)-\sum\varrho\alpha_\varrho=\sum\frac{1}{2}a(a+1)-\sum\frac{1}{2}b(b+1),\]
und folglich\FA{q-F56-12-4}
\[\frac{h_2\chi_2}{f}=\sum\frac{1}{2}a(a+1)-\sum\frac{1}{2}b(b+1).\tag{4.}\]

Benutzt man endlich die Charakteristik \Go{de-q-F56-3-3}{(3.)}, \Go{de-F56-s3}{§ 3}, so ergiebt sich
\[\frac{h_2\chi_2}{f}=\sum\frac{1}{2}(\lambda-m)(\lambda-m+1)-\frac{1}{6}m(m^2-1).\tag{5.}\]

In meiner Arbeit \emph{\Go{de-F91}{Über Gruppencharaktere}}, Sitzungsberichte 1896, habe ich \Go{de-F91-s4}{§ 4}, \Go{de-q-F91-4-2}{(2.)} gezeigt: Durchlaufen \(A,\penalty300 B,\penalty300 C,\penalty300 D,\penalty300 \cdots\) die Classen \(\alpha,\penalty300 \beta,\penalty300 \gamma,\penalty300 \delta,\penalty300 \cdots\), so ist die Anzahl der Lösungen der Gleichung\FA{q-F56-12-6}
\[ABCD\cdots=E,\tag{6.}\]
gleich
\[h_{\alpha\beta\gamma\delta\cdots}=\frac{1}{h}\sum\limits_{\varkappa}f^{(\varkappa)\,2}\,\frac{h_\alpha\chi^{(\varkappa)}_\alpha}{f^{(\varkappa)}}\,\frac{h_\beta\chi^{(\varkappa)}_\beta}{f^{(\varkappa)}}\,\frac{h_\gamma\chi^{(\varkappa)}_\gamma}{f^{(\varkappa)}}\,\frac{h_\delta\chi^{(\varkappa)}_\delta}{f^{(\varkappa)}}\cdots.\tag{7.}\]
Ist aber \(A\) in der Gleichung \Go{de-q-F56-12-6}{(6.)} ein bestimmtes Element der \(\alpha\)\textsuperscript{ten} Classe, so ist diese Zahl durch \(h_\alpha\) zu dividiren. Die \(m\) Classen \(\beta,\penalty300 \gamma,\penalty300 \delta,\penalty300 \cdots\) seien alle die Classe der Transpositionen. Die Zahl \Go{de-q-F56-12-3}{(3.)} werde für \(\chi=\chi^{(\varkappa)}\) mit \(t_\varkappa\) bezeichnet. Demnach giebt die Zahl\NFolio{F56}{358}
\[\sum\limits_{\varkappa}\frac{f^{(\varkappa)}\chi^{(\varkappa)}_\alpha}{h}\,t^m_\varkappa\tag{8.}\]
an, auf wie viele Arten sich eine Substitution der \(\alpha\)\textsuperscript{ten} Classe als ein Product von \(m\) Transpositionen darstellen lässt. Ist
\[n=\varkappa_1+\varkappa_2+\cdots+\varkappa_\mu\tag{\(\varkappa\)}\]
die Zerlegung \((\varkappa)\), so ist
\[\frac{h}{f^{(\varkappa)}}=\frac{\varkappa_\mu!\,(\varkappa_{\mu-1}+1)!\cdots(\varkappa_1+\mu-1)!}{\Delta(\varkappa_\mu,\varkappa_\mu+1,\cdots\varkappa_1+\mu-1)}.\text{\Sic{f530}}\tag{9.}\]
Die Anzahl der Darstellungen von \(E\) als Product von \(m\) Transpositionen ist
\[\frac{1}{h}\sum\limits_{\varkappa}f^{(\varkappa)\,2}t^m_\varkappa.\tag{10.}\]
Diese Anwendung meiner Entwicklungen benutzt Hr. A. \textsc{Hurwitz} in seiner Arbeit \emph{Über die Anzahl der \textsc{Riemann}’schen Flächen mit gegebenen Verzweigungspunkten}, Math. Ann. Bd. 55. Hr. \textsc{Netto} aber entnimmt in seiner Arbeit \emph{Über die Zusammensetzung von Substitutionen aus den Transpositionen}, Math. Ann. Bd. 55 die Werthe der Zahlen \(t_\varkappa\) der früheren Arbeit von A. \textsc{Hurwitz}, und berechnet die Werthe der Zahlen \(f^{(\varkappa)}\) und \(\chi^{(\varkappa)}_\alpha\) für kleinere Werthe von \(n\), ohne ihren Zusammenhang mit der Theorie der Charaktere der symmetrischen Gruppe zu bemerken.

Bestehen die Permutationen der Classen \Go{de-q-F56-12-3}{(3.)} und \Go{de-q-F56-12-4}{(4.)} aus je einem Cyklus von 3 oder 4 Symbolen, so ist analog
\[\begin{aligned}\frac{h_3\chi_3}{f}&=\sum\binom{\alpha}{3}+\sum\binom{\beta}{3}-\sideset{}{'}\sum(\alpha_\varrho-1)(\beta_\sigma-1)\\&=\sum\frac{1}{6}a(a+1)(2a+1)+\sum\frac{1}{6}b(b+1)(2b+1)-\binom{n}{2}\\&=\sum\frac{1}{6}(\lambda-m)(\lambda-m+1)(2\lambda-2m+1)+\frac{1}{12}m^2(m^2-1)-\binom{n}{2},\end{aligned}\text{\Sic{f531}}\tag{11.}\]
wo sich die Summe \(\sideset{}{'}\sum\) nur über die Paare der Indices \(\varrho=1,\penalty300 2,\penalty300 \cdots\mu\) und \(\sigma=1,\penalty300 2,\penalty300 \cdots\nu\) erstreckt, die einer der beiden äquivalenten Bedingungen
\[\alpha_\varrho\geq\sigma,\qquad\beta_\sigma\geq\varrho\tag{12.}\]
genügen. Und endlich ist
\[\begin{aligned}\frac{h_4\chi_4}{f}&=\sum\binom{\alpha}{4}-\sum\binom{\beta}{4}-\sideset{}{'}\sum(\alpha_\varrho-1)(\alpha_\varrho-2)(\beta_\sigma-1)\\&+\sideset{}{'}\sum(\beta_\sigma-1)(\beta_\sigma-2)(\alpha_\varrho-1)-\sum\limits_{(\varrho>\varrho')}\alpha_\varrho(\alpha_\varrho-1)(\alpha_{\varrho'}-1)+\sum\limits_{(\sigma>\sigma')}\beta_\sigma(\beta_\sigma-1)(\beta_{\sigma'}-1)\end{aligned}\text{\Sic{f532}}\tag{13.}\]
und
\[\begin{aligned}\frac{h_4\chi_4}{f}+(2n-3)\frac{h_2\chi_2}{f}&=\sum\Bigl(\frac{1}{2}a(a+1)\Bigr)^2-\sum\Bigl(\frac{1}{2}b(b+1)\Bigr)^2\\&=\sum\Bigl(\frac{1}{2}(\lambda-m)(\lambda-m+1)\Bigr)^2-\frac{1}{60}m(m^2-1)(3m^2-2).\end{aligned}\tag{14.}\]

\selectlanguage{german}\frenchspacing
\UnitStart{F57}{1}{1903b. Die Primfactoren der Gruppendeterminante. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1903, pp.~401–409}
\NFolio{F57}{401}\ChapTitle{Über die Primfactoren der Gruppendeterminante. II.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Sind \(P,\penalty300  Q,\penalty300  R,\penalty300  \cdots\) die Elemente einer Gruppe \(\mathfrak{H}\) der Ordnung \(h\), so nenne ich die Determinante \(h\)\textsuperscript{ten} Grades
\[\Theta = |x_{PQ^{-1}}| = \prod \Phi^e \tag{1.}\]
die Determinante der Gruppe \(\mathfrak{H}\). Die \(k\) verschiedenen Primfaktoren \(\Phi,\penalty300  \Phi',\penalty300  \cdots\), worin sie zerfällt, seien homogene Funktionen der \(h\) Variabeln \(x_P,\penalty300  x_Q,\penalty300  x_R,\penalty300  \cdots\) von den Graden \(f,\penalty300  f',\penalty300  \cdots\). Dann besteht das Hauptergebnis meiner Arbeit \emph{\Go{de-F92}{Über die Primfactoren der Gruppendeterminante}}, Sitzungsberichte 1896, in dem Satze, dass der Exponent \(e\) der in \(\Theta\) aufgehenden Potenz von \(\Phi\) dem Grade \(f\) dieser Funktion gleich ist.

Der Beweis, den ich dafür in \Go{de-F92-s9}{§ 9} gegeben habe, erfordert ziemlich weitläufige Rechnungen und umständliche Betrachtungen. Ich habe daher in \Go{de-F92-s10}{§ 10} versucht, den Satz auf einem einfacheren Wege herzuleiten, es gelang mir aber nur zu zeigen, dass \(e\) durch \(f\) teilbar ist. Zu diesem Ergebnis komme ich mit Hülfe der Determinante
\[|x_{PQ^{-1}} + y_{Q^{-1}P}| = \prod \Psi^{\frac{e}{f}}. \tag{2.}\]
Auch diese enthält, wenn die \(2k\)\Sic{f533} Variabeln \(x_R, y_R\) alle von einander unabhängig sind, \(k\) verschiedene Primfaktoren \(\Psi\). Dem Primfaktor \(f\)\textsuperscript{ten} Grades \(\Phi(x)\) von \(\Theta\) entspricht ein Primfaktor des Grades \(f^2\)
\[\Psi(x, y) = \prod (u_\alpha + v_\beta), \tag{3.}\]
wo \(u_1,\penalty300  u_2,\penalty300  \cdots u_f\) die \(f\) charakteristischen Wurzeln von \(\Phi(x)\) (d. h. die Wurzeln der Gleichung \(\Phi(u\varepsilon - x) = 0\)), \(v_1,\penalty300  v_2,\penalty300  \cdots v_f\) die von \(\Phi(y)\) sind.

Mit Hülfe der antistrophen Gruppe zeigt auch Herr \textsc{Burnside}, \emph{Proc. of the London Math. Soc.} vol. 29, p. 553, dass \(e \geq f\) ist (aber nicht, dass \(e = f\) ist, wie dort angegeben ist).

Ersetzt man \(x_R\) und \(y_R\) durch \(x_R + w\varepsilon_R\) und \(-x_R\), so erhält man\FA{q-F57-0-4}
\[|x_{PQ^{-1}} - x_{Q^{-1}P} + w\varepsilon_{PQ^{-1}}| = w^r \prod \Psi^{\frac{e}{f}}, \tag{4.}\]
wo\NFolio{F57}{402}
\[\Psi = \prod\limits_{\alpha<\beta} \left(w^2 - (u_\beta - u_\alpha)^2\right)\]
und
\[r = \sum e \tag{5.}\]
ist.

Den \(h\) linearen Gleichungen\FA{q-F57-0-6}
\[\sum\limits_{R} (x_{AR^{-1}} - x_{R^{-1}A}) y_R = 0 \tag{6.}\]
zwischen den \(h\) Unbekannten \(y_R\) genügen die Werte\FA{q-F57-0-7}
\[y_R = x_R^{(n)} \qquad (n = 0, 1, 2, \cdots). \tag{7.}\]

Ist\FA{q-F57-0-8}
\[g(u) = \prod \Phi(u\varepsilon - x) \tag{8.}\]
das Produkt der \(k\) verschiedenen Primfaktoren von \(\Theta(u\varepsilon - x)\), so ist \(g(X) = 0\) die \emph{reduzirte} Gleichung für die Gruppenmatrix \(X = (x_{PQ^{-1}})\). Ihr Grad ist
\[s = \sum f, \tag{9.}\]
und folglich sind unter den Lösungen \Go{de-q-F57-0-7}{(7.)} die ersten \(s\), und nur diese linear unabhängig.

Setzt man nun als bekannt voraus, dass \(e = f\), also \(r = s\) ist, so ergeben sich daraus, wie ich am Ende des \Go{de-F92-s10}{§ 10} gezeigt habe, zwei Folgerungen:

1. Der Rang der Matrix\FA{q-F57-0-10}
\[(x_{PQ^{-1}} - x_{Q^{-1}P}) \tag{10.}\]
ist \(h - r\), die \(r\) für \(w = 0\) verschwindenden Elementarteiler der Determinante \Go{de-q-F57-0-4}{(4.)} sind also alle linear, und

2. Die \(s\) Lösungen \Go{de-q-F57-0-7}{(7.)}, für \(n = 0,\penalty300  1,\penalty300  \cdots s - 1\), bilden ein vollständiges System.

Umgekehrt ergibt sich aus diesen beiden Sätzen leicht, dass \(r = s\), also \(e = f\) ist. Es ist mir jetzt gelungen, ihren direkten Beweis, den ich bei Abfassung jener Arbeit vergeblich gesucht habe, durch ziemlich einfache Betrachtungen zu erbringen.

\Head{\SecMark{F57-s2}{§ 2}§ 2.}
In der Gleichung \Go{de-q-F57-0-4}{(4.)} \Go{de-F57}{§ 1} erteile ich den \(h\) Variabeln \(x_R\) solche Werte, dass \(x_R\) und \(x_{R^{-1}}\) konjugirte komplexe Grössen werden. Für die der Gleichung \(R^2 = E\) genügenden Elemente der Gruppe \(\mathfrak{H}\) ist also \(x_R\) reell angenommen. Ist \(R = PQ^{-1}\) und \(S = Q^{-1}P\), so erhält man in der Matrix \Go{de-q-F57-0-10}{(10.)} \Go{de-F57}{§ 1} zu dem Elemente\NFolio{F57}{403}
\[x_{PQ^{-1}} - x_{Q^{-1}P} = x_R - x_S\]
durch Vertauschung von \(P\) und \(Q\) das konjugirte Element
\[x_{QP^{-1}} - x_{P^{-1}Q} = x_{R^{-1}} - x_{S^{-1}}.\]
Je zwei konjugirte Elemente haben also konjugirte komplexe Werte, die Hauptelemente (\(P = Q\)) sind reell (Null). Nach einem bekannten Satze sind daher für die betrachteten Werte der \(h\) Variabeln \(x_R\) die Elementarteiler der Determinante \Go{de-q-F57-0-4}{(4.)} \Go{de-F57}{§ 1} alle linear. Ist sie durch \(w^{r'}\) teilbar, so ist \(r' \geq r\), und weil die für \(w = 0\) verschwindenden Elementarteiler alle linear sind, so ist der Rang der Matrix \Go{de-q-F57-0-10}{(10.)} \Go{de-F57}{§ 1} gleich \(h - r' \leq h - r\). Jede Unterdeterminante \(D\) vom Grade \(h - r + 1\) ist daher Null.

Sind \(x_P,\penalty300  x_Q,\penalty300  x_R,\penalty300  \cdots\) jetzt wieder unbeschränkt veränderlich, so ist \(D\) eine ganze Funktion dieser \(h\) Variabeln. Ist \(R\) von \(R^{-1}\) verschieden, so führe man darin für \(x_R + x_{R^{-1}}\) und \(i(x_R - x_{R^{-1}})\) neue Variabele ein. Ist aber \(R^2 = E\), so behalte man \(x_R\) bei. Dann verschwindet \(D\), wie eben gezeigt, für alle reellen Werte der neuen Variabeln, also auch für alle komplexen Werte der neuen und der ursprünglichen Variabeln.

Weil die Determinante \Go{de-q-F57-0-4}{(4.)} \Go{de-F57}{§ 1} den Faktor \(w\) in der \(r\)\textsuperscript{ten} Potenz enthält, so kann der Rang der Matrix \Go{de-q-F57-0-10}{(10.)} \Go{de-F57}{§ 1} nicht \(< h - r\) sein. Da die Unterdeterminanten \((h - r + 1)\)\textsuperscript{ten} Grades verschwinden, so ist folglich ihr Rang gleich \(h - r\).

Für den Beweis des zweiten Satzes brauche ich einige Hülfssätze über vertauschbare Matrizen, aus denen sich auch noch ein anderer Beweis für den ersten Satz ergibt.

\Head{\SecMark{F57-s3}{§ 3}§ 3.}
I. \emph{Sind \(A\) und \(B\) zwei vertauschbare Matrizen \(n\)\textsuperscript{ten} Grades, so lassen sich ihre charakteristischen Wurzeln \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) und \(b_1,\penalty300  b_2,\penalty300  \cdots b_n\) einander so zuordnen, dass \(f(a_1,\penalty300  b_1),\penalty300  f(a_2,\penalty300  b_2),\penalty300  \cdots f(a_n,\penalty300  b_n)\) die charakteristischen Wurzeln der Matrix \(f(A, B)\) sind. Diese Zuordnung ist für jede ganze Funktion \(f(u, v)\) dieselbe.}

II. \emph{Zerfallen die charakteristischen Determinanten der beiden vertauschbaren Matrizen \(A\) und \(B\) in lauter lineare Elementarteiler, so hat jede Matrix \(f(A, B)\) dieselbe Eigenschaft.}

III. \emph{Ist ausserdem bei jener Zuordnung immer \(b_\varkappa = b_\lambda\), falls \(a_\varkappa = a_\lambda\) ist, so ist \(B\) eine ganze Funktion von \(A\).}

Den ersten Satz habe ich in meiner Arbeit \emph{\Go{de-F49}{Über vertauschbare Matrizen}}, Sitzungsberichte 1896, entwickelt. Einen besonders einfachen Beweis dafür hat Hr. \textsc{Issai Schur} in der Arbeit \emph{Über einen Satz} \NFolio{F57}{404}\emph{aus der Theorie der vertauschbaren Matrizen}, Sitzungsberichte 1902, gegeben.

Seien \(a_1,\penalty300  a_2,\penalty300  \cdots a_p\) die \(p\) verschiedenen unter den \(n\) charakteristischen Wurzeln \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) der Matrix \(A\). Ist dann
\[f(u) = (u-a_1)(u-a_2) \cdots (u-a_p),\]
so ist \(f(A) = 0\) die reduzirte Gleichung für \(A\), falls die Elementarteiler von \(|uE-A|\) alle linear sind. Ich bezeichne zunächst mit \(b_\varkappa\) nicht eine der Wurzel \(a_\varkappa\) zugeordnete Wurzel der Matrix \(B\), sondern mit \(b_1,\penalty300  b_2,\penalty300  \cdots b_q\) die \(q\) verschiedenen unter den \(n\) Wurzeln \(b_1,\penalty300  b_2,\penalty300  \cdots b_n\). Ist dann
\[g(u) = (u-b_1)(u-b_2) \cdots (u-b_q),\]
so ist \(g(B) = 0\) die reduzirte Gleichung für \(B\). Ist \(\chi(u, v)\) eine ganze Funktion von \(u\) und \(v\), so bezeichne ich mit \(c_1,\penalty300  c_2,\penalty300  \cdots c_r\) die \(r\) verschiedenen unter den \(pq\) Grössen
\[\chi(a_\alpha, b_\beta) \qquad (\alpha = 1, 2, \cdots p;\ \beta = 1, 2, \cdots q)\]
und setze
\[h(u) = (u-c_1)(u-c_2) \cdots (u-c_r).\]

Die Funktion \(h(\chi(u, b_\beta))\) verschwindet dann für die \(p\) verschiedenen Werte \(a_1,\penalty300  a_2,\penalty300  \cdots a_p\), und ist mithin durch \(f(u)\) teilbar. Ist \(\psi_\beta(u) = \sum \psi_\beta^{(\lambda)} u^\lambda\) der Quotient, so sei \(\psi^{(\lambda)}(v)\) die ganze Funktion \((q-1)\)\textsuperscript{ten} Grades, die für die \(q\) verschiedenen Werte \(v = b_\beta\) die Werte \(\psi_\beta^{(\lambda)}\) annimmt, und \(\psi(u, v) = \sum \psi^{(\lambda)}(v) u^\lambda\). Dann verschwindet \(h(\chi(u,\penalty300  v)) - f(u)\psi(u,\penalty300  v)\) für \(v = b_1,\penalty300  b_2,\penalty300  \cdots b_q\), und ist mithin durch \(g(v)\) teilbar. Da der Koeffizient von \(v^q\) in \(g(v)\) gleich 1 ist, so ist der Quotient \(\varphi(v, u)\) eine ganze Funktion von \(v\) und von \(u\). Die Gleichung
\[h(\chi(u, v)) = f(u)\psi(u, v) + g(v)\varphi(v, u)\]
bleibt eine identische, wenn man für \(u\) und \(v\) zwei vertauschbare Matrizen \(A\) und \(B\) setzt. Ist \(C = \chi(A, B)\), so ist daher \(h(C) = 0\). Ist \(\psi(C) = 0\) die reduzirte Gleichung für die Matrix \(C\), so ist daher \(h(u)\) durch \(\psi(u)\) teilbar. Mithin hat die Gleichung \(\psi(u) = 0\) keine mehrfachen Wurzeln, und folglich hat die charakteristische Determinante von \(\chi(A, B)\) lauter lineare Elementarteiler.

Jetzt bezeichne ich mit \(b_\varkappa\) die der Wurzel \(a_\varkappa\) zugeordnete Wurzel und nehme an, dass stets \(b_\varkappa = b_\lambda\) ist, wenn \(a_\varkappa = a_\lambda\) ist. Sei \(\varphi(u)\) die ganze Funktion \((p-1)\)\textsuperscript{ten} Grades, die für die \(p\) verschiedenen Werte \(a_1,\penalty300  a_2,\penalty300  \cdots a_p\) die Werte \(b_1,\penalty300  b_2,\penalty300  \cdots b_p\) annimmt, und folglich auch für jeden der \(n\) Werte \(a_\varkappa\) den Wert \(b_\varkappa\). Dann sind die \(n\) charakteristischen Wurzeln der Matrix \(C = B - \varphi(A)\) gleich \(b_\varkappa - \varphi(a_\varkappa) = 0\). Folglich verschwindet eine Potenz von \(C\). Nach dem Satze II sind aber die Elementarteiler von \(|uE-C|\) alle linear. Mithin verschwindet schon die erste Potenz von \(C\), und folglich ist \(B = \varphi(A)\).

\NFolio{F57}{405}\Head{\SecMark{F57-s4}{§ 4}§ 4.}
Die obigen drei Hülfssätze kann man auch durch Transformation der Matrizen oder der ihnen entsprechenden bilinearen Formen \(A\) und \(B\) beweisen. Wenn die Elementarteiler von \(|uE-A|\) alle linear sind, so kann man eine Substitution \(P\) so bestimmen, dass
\[P^{-1}AP = a_1x_1y_1 + a_2x_2y_2 + \cdots + a_nx_ny_n\]
wird. Sei etwa \(a_1 = a_2 = \cdots = a_\alpha\), \(a_{\alpha+1} = a_{\alpha+2} = \cdots = a_\beta\), \(a_{\beta+1} = a_{\beta+2} = \cdots = a_\gamma, \cdots\), und seien \(a_\alpha,\penalty300  a_\beta,\penalty300  a_\gamma \cdots\) verschieden. Sei
\[E_1 = x_1y_1 + \cdots + x_\alpha y_\alpha,\quad E_2 = x_{\alpha+1}y_{\alpha+1} + \cdots + x_\beta y_\beta,\quad \text{u. s. w.}\]
Dann ist \(P^{-1}AP = a_\alpha E_1 + a_\beta E_2 + a_\gamma E_3 + \cdots\). Ist nun \(B\) mit \(A\) vertauschbar, so ist auch \(P^{-1}BP\) mit \(P^{-1}AP\) vertauschbar. Durch eine leichte Rechnung ergibt sich daraus, dass \(P^{-1}BP\) in Teile \(B_1 + B_2 + B_3 + \cdots\) zerfällt, von denen \(B_\varkappa\) nur von den in \(E_\varkappa\) vorkommenden Variabeln abhängt. Nun sind aber die Elementarteiler der Determinante einer zerfallenden Matrix die ihrer einzelnen Teile zusammengenommen. Daher sind die Elementarteiler der Determinante \(\alpha\)\textsuperscript{ten} Grades \(|uE_1 - B_1|\) alle linear. Folglich kann man eine Matrix \(\alpha\)\textsuperscript{ten} Grades \(Q_1\) von nicht verschwindender Determinante oder eine bilineare Form \(Q_1\) der in \(E_1\) vorkommenden Variabeln so bestimmen, dass \(Q_1^{-1}B_1Q_1 = b_1x_1y_1 + \cdots + b_\alpha x_\alpha y_\alpha\) wird, ebenso eine Form \(Q_2\) so, dass \(Q_2^{-1}B_2Q_2 = b_{\alpha+1}x_{\alpha+1}y_{\alpha+1} + \cdots + b_\beta x_\beta y_\beta\) wird, u. s. w. Setzt man dann \(Q_1 + Q_2 + Q_3 + \cdots = Q\), und \(PQ = R\), so ist \(R^{-1}AR = Q^{-1}(P^{-1}AP)Q = P^{-1}AP\), also
\[R^{-1}AR = a_1x_1y_1 + a_2x_2y_2 + \cdots + a_nx_ny_n,\]
und
\[R^{-1}BR = b_1x_1y_1 + b_2x_2y_2 + \cdots + b_nx_ny_n.\]
Ist dann \(f(u, v)\) eine ganze Funktion von \(u\) und \(v\), so ist
\[R^{-1}f(A, B)R = f(a_1, b_1)x_1y_1 + f(a_2, b_2)x_2y_2 + \cdots + f(a_n, b_n)x_ny_n.\]
Mithin sind \(f(a_1,\penalty300  b_1),\penalty300  \cdots f(a_n,\penalty300  b_n)\) die charakteristischen Wurzeln der Matrix \(f(A, B)\), und die Elementarteiler von \(|uE - f(A, B)|\) sind alle linear.

Sind endlich die Bedingungen des Satzes III. erfüllt, so kann man wie oben \(\varphi(u)\) so bestimmen, dass für \(\varkappa = 1,\penalty300  2,\penalty300  \cdots,\penalty300  n\) \(b_\varkappa = \varphi(a_\varkappa)\) gesetzt wird. Dann ist
\[R^{-1}\varphi(A)R = \varphi(a_1)x_1y_1 + \varphi(a_2)x_2y_2 + \cdots + \varphi(a_n)x_ny_n = R^{-1}BR,\]
also \(B = \varphi(A)\).

Ich habe in meiner Arbeit \emph{\Go{de-F12}{Über lineare Substitutionen und bilineare Formen}}, \textsc{Crelle}'s Journal Bd. 84, S. 25 gezeigt: Ist \(B = f(A)\) und \(b = f(a)\), und ist \((r-a)^\alpha\) ein Elementarteiler von \(|rE-A|\), so ist, wenn \NFolio{F57}{406}\(f'(a)\) von Null verschieden ist, \((r-b)^\alpha\) ein Elementarteiler von \(|rE-B|\). Allgemeiner hat Hr. \textsc{Bromwich} in einer Arbeit \emph{Theorems on Matrices and Bilinear Forms}, Proc. of the Cambridge Phil. Soc. vol. XI, Pt. I, gezeigt: Ist \(f'(a) = \cdots = f^{(\beta-1)}(a) = 0\), aber \(f^{(\beta)}(a)\) von Null verschieden, so entsprechen dem Elementarteiler \((r-a)^\alpha\) von \((rE-A)\)\Sic{f534}, falls \(\beta \geq \alpha\) ist, \(\alpha\) lineare Elementarteiler \(r-b\) von \(|rE-B|\). Ist aber \(\alpha > \beta\), so sei \(\varkappa\) der Quotient und \(\lambda (< \beta)\) der Rest der Division von \(\alpha = \varkappa\beta + \lambda\) durch \(\beta\). Dann entsprechen dem Elementarteiler \((r-a)^\alpha\) \(\beta\) Elementarteiler, deren Exponenten möglichst gleich sind, also \(\beta - \lambda\) Elementarteiler \((r-b)^\varkappa\) und \(\lambda\) Elementarteiler \((r-b)^{\varkappa+1}\).

Dieser Satz war mir seit langer Zeit bekannt. Auch Hr. P. \textsc{Muth} hat ihn selbständig gefunden und mir vor einigen Jahren den Beweis mitgeteilt. Es wäre nützlich, den analogen Satz für eine Funktion \(f(A,\penalty300  B,\penalty300  C,\penalty300  \cdots)\) von mehreren Matrizen aufzustellen, von denen je zwei vertauschbar sind.

\Head{\SecMark{F57-s5}{§ 5}§ 5.}
Die Funktion \(s\)\textsuperscript{ten} Grades \Go{de-q-F57-0-8}{(8.)} \Go{de-F57}{§ 1}
\[g(u, x) = \prod \Phi(u\varepsilon - x)\]
ist ein Produkt von \(k\) verschiedenen ganzen Funktionen der Variabeln \(u\) von den Graden \(f,\penalty300  f',\penalty300  \cdots\), deren Koeffizienten ganze Funktionen der \(h\) unabhängigen Variabeln \(x_P,\penalty300  x_Q,\penalty300  x_R,\penalty300  \cdots\) sind. Jede einzelne jener \(k\) Funktionen von \(u\) ist irreduzibel, die \(s = \sum f\) Wurzeln \(u_1,\penalty300  u_2,\penalty300  \cdots u_s\) der Gleichung \(g(u, x) = 0\) sind daher alle unter einander verschieden. Die Gruppenmatrix \(X = (x_{PQ^{-1}})\) genügt der Gleichung \(g(X, x) = 0\). Da \(u_1, u_2 \cdots u_s\) verschieden sind, so sind die Elementarteiler der Determinante \(|uE-X|\) alle linear.

Die Gleichung \(g(X, x) = 0\) ist eine in den \(h\) Variabeln \(x_P,\penalty300  x_Q,\penalty300  x_R,\penalty300  \cdots\) identische Gleichung. Sie wird also auch durch jedes spezielle Wertsystem derselben erfüllt. Für ein solches brauchen die Elementarteiler von \(|uE-X|\) nicht sämmtlich linear zu sein. Wird aber \(x\) so gewählt, dass \(u_1,\penalty300  u_2,\penalty300  \cdots u_s\) alle verschieden sind, so sind sie stets alle linear (vergl. \Go{de-F57-s3}{§ 3}).

Nun besagen die Gleichungen \Go{de-q-F57-0-6}{(6.)} \Go{de-F57}{§ 1}, dass die Matrix \(Y = (y_{PQ^{-1}})\) mit \(X\) vertauschbar ist. Daher ist die Determinante\FA{q-F57-5-1}
\[|uX + vY + wE| = \prod \left(\Phi(ux + vy + w)\right)^e \tag{1.}\]
ein Produkt von linearen Faktoren \(uu_\alpha + vv_\alpha + w\), wo \(u_\alpha\) und \(v_\alpha\) zugeordnete charakteristische Wurzeln der beiden vertauschbaren Matrizen \(X\) und \(Y\) sind. Mithin ist auch\FA{q-F57-5-2}
\[\Phi(ux + vy + w) = \prod\limits_{\alpha}{}_1^f (uu_\alpha + vv_\alpha + w) \tag{2.}\]
ein Produkt linearer Funktionen von \(u,\penalty300  v,\penalty300  w\).

\NFolio{F57}{407}Setzt man \(v = 0\) oder \(u = 0\), so erkennt man, dass den \(f\) charakteristischen Wurzeln \(u_1,\penalty300  u_2,\penalty300  \cdots u_f\) von \(\Phi(x)\) die \(f\) Wurzeln \(v_1,\penalty300  v_2,\penalty300  \cdots v_f\) von \(\Phi(y)\) in einer bestimmten Reihenfolge zugeordnet sind, und folglich den \(s\) Wurzeln von \(g(u, x) = 0\) die \(s\) Wurzeln von \(g(v, y) = 0\). Da ferner \(u_1,\penalty300  u_2,\penalty300  \cdots u_s\) verschieden sind, so zeigen die Formeln \Go{de-q-F57-5-1}{(1.)} und \Go{de-q-F57-5-2}{(2.)}, dass je zwei gleichen Wurzeln \(u_\varkappa = u_\lambda\) von \(|uE - X| = 0\) gleiche Wurzeln \(v_\varkappa = v_\lambda\) von \(|vE - Y| = 0\) zugeordnet sind.

Ist \(l\) eine Constante, so sind \(v_1 - lu_1, \cdots v_s - lu_s\) die \(s\) Wurzeln der Gleichung \(g(w, y - lx) = 0\). Ist \(l\) nicht gleich einem der Brüche \(\frac{v_\varrho - v_\sigma}{u_\varrho - u_\sigma}\), so sind jene \(s\) Wurzeln alle verschieden. Da nun \(Z = Y - lX\) der Gleichung \(g(Z, y - lx) = 0\) genügt, so sind die Elementarteiler von \(|wE - Z|\) alle linear und mithin nach Satz II, da \(Y = lX + Z\) ist, auch die von \(|vE - Y|\). Nach Satz III ist folglich \(Y\) eine ganze Funktion von \(X\).

Damit ist bewiesen, dass die \(s\) Grössensysteme
\[y_R = x_R^{(n)} \qquad (n = 0, 1, \cdots s - 1)\]
ein vollständiges System unabhängiger Lösungen der linearen Gleichungen \Go{de-q-F57-0-6}{(6.)} \Go{de-F57}{§ 1} bilden. Folglich hat die Matrix ihrer Koeffizienten\FA{q-F57-5-3}
\[(x_{PQ^{-1}} - x_{Q^{-1}P}) \tag{3.}\]
den Rang \(h - s\).

Nun ist aber die Gruppenmatrix \((x_{PQ^{-1}})\) mit der antistrophen Gruppenmatrix \((x_{Q^{-1}P})\) vertauschbar, und die charakteristischen Determinanten beider haben lauter lineare Elementarteiler. Nach Satz II. gilt daher dasselbe von der Matrix \Go{de-q-F57-5-3}{(3.)}, und speziell von den für \(w = 0\) verschwindenden Elementarteilern ihrer charakteristischen Determinante \Go{de-q-F57-0-4}{(4.)} \Go{de-F57}{§ 1}. Da nun diese den Faktor \(w^r\) hat, so ist der Rang der Matrix \Go{de-q-F57-5-3}{(3.)} gleich \(h - r\). Folglich ist \(r = s\), \(e + e' + \cdots = f + f' + \cdots\). Nun ist aber \(e\) durch \(f\) teilbar, also \(e \geq f,\penalty300  e' \geq f',\penalty300  \cdots\). Daher ist allgemein \(e = f\).

\Head{\SecMark{F57-s6}{§ 6}§ 6.}
In der Arbeit \emph{Über Systeme höherer complexer Zahlen}, Math. Ann. Bd. 41, beweist Hr. \textsc{Molien} durch eine Reihe der scharfsinnigsten Betrachtungen den Satz:

29. \emph{Die Anzahl der Grundzahlen eines ursprünglichen Zahlensystems ist gleich dem Quadrat des Grades der Ranggleichung.}

Der Satz \(e = f\) ist eine unmittelbare Folge dieses Ergebnisses, wie Hr. \textsc{Molien} in zwei Arbeiten \emph{Eine Bemerkung zur Theorie der homogenen Substitutionsgruppen} und \emph{Über die Anzahl der Variabeln einer irreductibelen Substitutionsgruppe}, Sitzungsberichte der Naturforschergesellschaft \NFolio{F57}{408}zu Dorpat 1897, näher ausführt. Die Hülfssätze, die ihn zu jenem Ergebnis führen, haben mit den obigen Betrachtungen einige Berührungspunkte. Die der Gleichung \Go{de-q-F57-0-4}{(4.)} \Go{de-F57}{§ 1} analoge Gleichung\FA{q-F57-6-1}
\[\sum\limits_{l} (a^i_{kl} - a^i_{lk}) u_l - \delta_{ik} \varrho | = 0\text{\Sic{f535}} \tag{1.}\]
nennt er die \textsc{Killing}'sche Gleichung des Zahlensystems (\emph{Mol.} § 5 (2.)), und er beweist den Satz:

19. \emph{Wird ein Zahlensystem durch eine Form mit Polareigenschaft erzeugt, so besitzt seine \textsc{Killing}'sche Gleichung ebenso viele verschwindende Wurzeln, als es linear unabhängige, mit einer allgemein gewählten Zahl des Systems vertauschbare Zahlen giebt.}

Anders ausgedrückt: Die für \(\varrho = 0\) verschwindenden Elementarteiler der Determinante \Go{de-q-F57-6-1}{(1.)} sind alle linear, vorausgesetzt, dass die Determinante
\[|g_{ik}| \qquad (i, k = 1, 2, \cdots n)\]
einer gewissen quadratischen Form\FA{q-F57-6-2}
\[\sum g_{ik} x_i x_k \tag{2.}\]
von Null verschieden ist. Der Beweis aber, den Hr. \textsc{Molien} für diesen Satz gibt, ist nicht zureichend. Nachdem er über die letzten \(n - r\) Variabeln der Form \Go{de-q-F57-6-2}{(2.)} verfügt hat, behauptet er, man könne die ersten \(r\) durch Vermehrung um lineare Verbindungen der letzten \(n - r\) so abändern, dass die Form \Go{de-q-F57-6-2}{(2.)} in die zwei Formen
\[\sum_1^r g_{ik} x_i x_k + \sum_{r+1}^n g_{jh} x_j x_h\]
zerfällt, von denen die erste nur von \(x_1, \cdots x_r\), die andere nur von \(x_{r+1}, \cdots x_n\) abhängt. Dies ist aber nur möglich, wenn die Determinante \(r\)\textsuperscript{ten} Grades
\[D = |g_{ik}| \qquad (i, k = 1, 2, \cdots r) \tag{3.}\]
für die Form \Go{de-q-F57-6-2}{(2.)} von Null verschieden ist, was Hr. \textsc{Molien} jedoch nicht beweist. Dass aber gerade hierin der Kernpunkt der ganzen Deduktion steckt, zeigt das von Hrn. \textsc{Stickelberger} aufgestellte, für das Auftreten linearer Elementarteiler entscheidende Kriterium (\textsc{Muth}, \emph{Elementartheiler}, Satz 39, § 15):

\emph{Ist \(f(x,\penalty300  y) + sg(x,\penalty300  y)\) eine Schaar bilinearer Formen der Variabeln \(x_1, \cdots x_n\), \(y_1, \cdots y_n\), und besitzt jedes der beiden Systeme von je \(n\) linearen Gleichungen}
\[\frac{\partial f}{\partial y_\alpha} = 0 \qquad \textit{und} \qquad \frac{\partial f}{\partial x_\alpha} = 0 \qquad (\alpha = 1, 2, \cdots n)\]
\emph{\(k\) von einander unabhängige Lösungen}
\[x_1^{(\varkappa)}, \cdots x_n^{(\varkappa)} \qquad \textit{und} \qquad y_1^{(\varkappa)}, \cdots y_n^{(\varkappa)} \qquad (\varkappa = 1, 2, \cdots k),\] \NFolio{F57}{409}\emph{so ist die Anzahl der für \(s = 0\) verschwindenden linearen Elementarteiler der Determinante der Schaar \(f + sg\) gleich dem Range der Matrix}
\[g(x^{(\varkappa)}, y^{(\lambda)}) \qquad (\varkappa, \lambda = 1, 2, \cdots k).\]

Ob der Satz 19 in der von Hrn. \textsc{Molien} ausgesprochenen allgemeinen Form richtig ist, vermag ich nicht zu entscheiden. Für die Entwicklung seiner Theorie reicht es aus, ihn für ein ursprüngliches Zahlensystem zu beweisen. Für ein solches bilden nach Satz 27 die \(r\) linear unabhängigen Potenzen der Zahl \(u\) das volle System linear unabhängiger, mit \(u\) vertauschbarer Zahlen. Mit Hülfe dieses Ergebnisses kann man zeigen, dass die Determinante \(r\)\textsuperscript{ten} Grades \(D\) gleich der Diskriminante der Ranggleichung des ursprünglichen Zahlensystems ist, und diese Gleichung ist nach Satz 24 irreduzibel. Demnach macht der Satz von \textsc{Stickelberger} die von Hrn. \textsc{Molien} für den Satz 19. beigebrachten Beweisgründe völlig entbehrlich.

Weit einfacher aber ergibt sich der Satz 19, ebenso wie die analoge Eigenschaft der Determinante \Go{de-q-F57-0-4}{(4.)} \Go{de-F57}{§ 1} aus dem Satze II.

\selectlanguage{german}\frenchspacing
\UnitStart{F99}{1}{1903c. Hyperkomplexe Größen}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1903, pp.~504–537}
\NFolio{F99}{504}\ChapTitle{Theorie der hyperkomplexen Größen.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
\Center{(Vorgetragen am 16. April [s. oben S. 433].)}
\ShortRule
Die Methoden, die ich in meiner Arbeit \emph{\Go{de-F92}{Über die Primfactoren der Gruppendeterminante}}, Sitzungsberichte 1896 (im folgenden \emph{Gr.} zitiert) zur Erforschung der Eigenschaften der Determinante einer endlichen Gruppe entwickelt habe, reichen auch zur Untersuchung eines beliebigen aus \(n\) Grundzahlen gebildeten Systems hyperkomplexer Größen aus. Mit solchen Größen beschäftigt sich Hr. \textsc{Molien} in seiner grundlegenden Abhandlung \emph{Über Systeme höherer complexer Zahlen}, Math. Ann. Bd. 41 (im folgenden \textsc{Mol.} zitiert).

Das Verständnis seiner Arbeit hat er dadurch etwas erschwert, daß er nach Möglichkeit die Rechnung unterdrückt und den gedanklichen Inhalt der Beweise rein darzustellen versucht hat. So bin ich nicht darüber ins klare gekommen, ob die von ihm entwickelten Hülfsmittel zu einem strengen Beweise des Satzes 25 ausreichen. Umgekehrt hat er einen in \Go{de-F99-s5}{§ 5} gemachten Fehlschluß in einer Notiz im 42. Bande der Math. Ann. durch eine recht umständliche Rechnung berichtigt. Indem ich an Stelle der Gleichung, die er die \textsc{Killing}sche nennt, eine lineare Verbindung \(S(x) + T(y)\) der in verschiedenen Variabeln ausgedrückten Matrizen der beiden antistrophen Gruppen benutze, gelingt es mir, gerade diesen Beweis erheblich zu vereinfachen.

Außerdem aber findet sich, wie ich vor kurzem (auf S. 408 dieses Bandes) bemerkt habe, in seinem Beweise des Satzes 19 eine nicht unwesentliche Lücke. Aber ungeachtet dieser kleinen Mängel bedeutet seine bahnbrechende, gedankenreiche Arbeit, die er trotz eines ziemlich unvollkommenen Rüstzeuges mit unablässiger Beharrlichkeit und durchdringendem Scharfsinn durchgeführt hat, einen der wichtigsten Fortschritte auf dem Teilgebiete der Algebra, das man als Gruppentheorie bezeichnet. Aus den angeführten Gründen halte ich es für angemessen, die Untersuchung mit den Hülfsmitteln, die ich namentlich \NFolio{F99}{505}in meiner Arbeit \emph{\Go{de-F49}{Über vertauschbare Matrizen}}, Sitzungsberichte 1896, entwickelt habe, von neuem aufzunehmen.

Die Methoden von \textsc{Lie} werden in dieser rein algebraischen Arbeit gar nicht benutzt. Dagegen hat meine Darstellung manche Berührungspunkte mit der von \textsc{Dedekind} in seiner Abhandlung \emph{Zur Theorie der aus \(n\) Haupteinheiten gebildeten complexen Grössen}, Göttinger Nachrichten 1885 (im folgenden \textsc{Ded.} zitiert).

Die Grundlage meiner Untersuchung bildet die Formel \Go{de-q-F99-5-2}{(2)} \Go{de-F99-s5}{§ 5}. Mit ihrer Hülfe zeige ich in \Go{de-F99-s6}{§ 6} direkt, daß die in den verschiedenen Primfaktoren der Gruppendeterminante auftretenden Variabeln alle von einander unabhängig sind, und umgehe dadurch die Sätze 3, 4 und 5 von \textsc{Molien} sowie den Beweis des Satzes 25. Und mit derselben Formel beweise ich in \Go{de-F99-s7}{§ 7}, daß die Elementarteiler der Determinante einer einfachen Gruppe alle linear sind. Auf diesen beiden Ergebnissen aber beruht die ganze Entwicklung.

Zur Klassifikation der Gruppen, wozu bisher nur unzureichende Ansätze gemacht sind, erweisen sich als die geeignetsten Invarianten weniger die Exponenten und Grade der Elementarteiler, worin die Determinanten der beiden antistrophen Gruppen zerfallen, als vielmehr (\Go{de-F99-s9}{§ 9}) die nämlichen Zahlen für die bisher kaum beachtete parastrophe Matrix \(R(\xi)\), insbesondere der Rang von \(R(\sigma)\); bei nicht kommutativen Gruppen aber vor allem die elementaren Invarianten der Matrix \(uR(\xi) + vR'(\xi)\) und der von \(2n\) Variabeln abhängenden Matrizen \(S(x) + T(y)\) und \(R(\xi) + R'(\eta)\), und zwar sind diese Invarianten auch dann von Bedeutung, wenn etwa die Determinante von \(R(\xi)\) oder von \(R(\xi) + R'(\eta)\) identisch verschwindet.

Erst nach Vollendung dieser Untersuchung bin ich auf die ausgezeichnete Abhandlung des Hrn. \textsc{Cartan}, \emph{Sur les groupes bilinéaires et les systèmes de nombres complexes}, Ann. de Toulouse, tome XII, 1898, aufmerksam geworden, worin er die Resultate von \textsc{Molien} ableitet, ohne, wie es scheint, seine Arbeit zu kennen. Mit dessen Methoden und mit den hier benutzten hat der von Hrn. \textsc{Cartan} eingeschlagene Weg nicht das geringste gemeinsam. Die Transformation der Basis, der Ausgangspunkt und das Endziel seiner Untersuchung, ist von mir so lange wie irgend möglich vermieden worden (\Go{de-F99-s9}{§ 9}). Die von jeder Darstellung der Gruppe unabhängigen, invarianten Eigenschaften, mit denen ich beginne, ergeben sich bei ihm erst am Schluß durch Deutung einer Normalform der Gruppe, erhalten durch eine lange Reihe von Umformungen, deren Ziel erst am Ende der Entwicklung klar wird. Der Unterschied zwischen den beiden Methoden ist also derselbe, wie der zwischen dem Verfahren von \textsc{Weierstrass} und dem von \textsc{Kronecker} in der Theorie der Scharen von bilinearen \NFolio{F99}{506}Formen. Eine besonders beachtenswerte Formel des Hrn. \textsc{Cartan} (§ 65, (37.)), die sich bei \textsc{Molien} nicht findet, hatte ich (\Go{de-f-F99-529}{§ 12}, \Go{de-q-F99-11-5}{(5.)}) in der einfachsten Art durch die Zerlegung der Determinante \(|S(x) + T(y)|\) in Primfaktoren erhalten.

\Head{\SecMark{F99-s1}{§ 1}§ 1.}
Die \emph{Koordinaten} \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) der aus \(n\) \emph{Grundzahlen} \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots \varepsilon_n\) gebildeten \emph{hyperkomplexen Größe}
\[x = \varepsilon_1 x_1 + \varepsilon_2 x_2 + \cdots + \varepsilon_n x_n \tag{1.}\]
können alle reellen und komplexen Werte annehmen. Die Gesamtheit dieser Größen, die sich durch Addition und Multiplikation mit \emph{gewöhnlichen} Größen reproduzieren, nenne ich eine \emph{Gruppe} \((\varepsilon)\), wenn außerdem noch das Produkt von je zweien wieder dem Systeme angehört, und für die Multiplikation von je dreien das assoziative Gesetz \((xy)z = x(yz)\) gilt.

Die Grundzahlen können durch lineare Relationen miteinander verknüpft sein. Die Anzahl der unabhängigen unter ihnen nenne ich die \emph{Ordnung} der Gruppe. Diesen Fall kann man leicht auf den zurückführen, wo die Grundzahlen unabhängig sind. Ich nehme daher an, daß \(n\) die Ordnung der betrachteten Gruppe \((\varepsilon)\) ist.

Erfolgt die Multiplikation der Grundzahlen nach dem Gesetze\FA{q-F99-1-2}
\[\varepsilon_\beta \varepsilon_\gamma = \sum\limits_{\alpha} a_{\alpha\beta\gamma} \varepsilon_\alpha, \tag{2.}\]
so ergeben sich zwischen den hier auftretenden Koeffizienten aus dem assoziativen Prinzip und der Unabhängigkeit der Grundzahlen die Relationen\FA{q-F99-1-3}
\[\sum\limits_{\varkappa} a_{\varkappa\alpha\beta} a_{\gamma\varkappa\delta} = \sum\limits_{\varkappa} a_{\varkappa\beta\delta} a_{\gamma\alpha\varkappa}. \tag{3.}\]

Ist dann \(x = yz\) das Produkt der beiden Größen
\[y = \sum \varepsilon_\lambda y_\lambda, \qquad z = \sum \varepsilon_\lambda z_\lambda,\]
so ist\FA{q-F99-1-4}
\[x_\alpha = \sum\limits_{\beta, \gamma} a_{\alpha\beta\gamma} y_\beta z_\gamma, \tag{4.}\]
oder, wenn \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n\) Variable sind, deren System ich mit \(\xi\) bezeichne und einen \emph{Parameter} nenne,
\[\xi(x) = x(\xi) = \sum\limits_{\alpha} \xi_\alpha x_\alpha = F(\xi, y, z) = \sum\limits_{\alpha, \beta, \gamma} a_{\alpha\beta\gamma} \xi_\alpha y_\beta z_\gamma. \tag{5.}\]
Setzt man
\[r_{\alpha\beta}(\xi) = \sum\limits_{\varkappa} a_{\varkappa\alpha\beta} \xi_\varkappa, \qquad s_{\alpha\beta}(y) = \sum\limits_{\lambda} a_{\alpha\lambda\beta} y_\lambda, \qquad t_{\alpha\beta}(z) = \sum\limits_{\mu} a_{\alpha\beta\mu} z_\mu, \tag{6.}\]
also
\[s_{\alpha\beta}(y) = \frac{\partial x_\alpha}{\partial z_\beta}, \qquad t_{\alpha\beta}(z) = \frac{\partial x_\alpha}{\partial y_\beta},\] \NFolio{F99}{507}so ist demnach die trilineare Form\FA{q-F99-1-7}
\[F(\xi, y, z) = \sum r_{\beta\gamma}(\xi) y_\beta z_\gamma = \sum s_{\alpha\gamma}(y) \xi_\alpha z_\gamma = \sum t_{\alpha\beta}(z) \xi_\alpha y_\beta. \tag{7.}\]

Die aus jenen drei Systemen linearer Funktionen gebildeten Matrizen \(n\)\textsuperscript{ten} Grades bezeichne ich mit
\[R(\xi) = R_\xi = (r_{\alpha\beta}(\xi)), \qquad S(y) = S_y = (s_{\alpha\beta}(y)), \qquad T(z) = T_z = (t_{\alpha\beta}(z)).\]

Unter \(f(x)\) verstehe ich stets eine Funktion der \emph{Koordinaten} \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) der Größe \(x\), unter \(S(x)\) oder \(S_x\) eine Matrix, deren Elemente (lineare) Funktionen dieser Koordinaten sind. Wenn es sich um eine Funktion der hyperkomplexen Größe \(x\) selbst handelt, werde ich mich des Zeichens \(f((x))\) bedienen.

Die Bedingungen \Go{de-q-F99-1-3}{(3.)} des assoziativen Prinzips sind bequemer zu erörtern, wenn man sie dadurch zusammenfaßt, daß man sie mit Variabeln multipliziert und addiert. So erhält man, wenn \(x\) und \(y\) zwei beliebige Größen sind (\textsc{Ded.} (36.)),\FA{q-F99-1-8}
\[\sum\limits_{\lambda} s_{\alpha\lambda}(x) t_{\lambda\beta}(y) = \sum\limits_{\lambda} t_{\alpha\lambda}(y) s_{\lambda\beta}(x) \tag{8.}\]
oder einfacher\FA{q-F99-1-9}
\[S_x T_y = T_y S_x, \tag{9.}\]
und
\[\sum\limits_{\lambda} r_{\alpha\lambda}(\xi) s_{\lambda\beta}(x) = \sum\limits_{\lambda} t_{\lambda\alpha}(x) r_{\lambda\beta}(\xi) \tag{10.}\]
oder\FA{q-F99-1-11}
\[R_\xi S_x = T'_x R_\xi, \tag{11.}\]
wo \(T'\) die zu \(T\) \emph{konjugierte} Matrix ist.

Ich nenne \(S(x)\) und \(|S(x)|\) die \emph{Gruppenmatrix} und die \emph{Gruppendeterminante}, \(T(x)\) und \(|T(x)|\) die \emph{antistrophe Gruppenmatrix} und \emph{Gruppendeterminante}, \(R(\xi)\) und \(|R(\xi)|\) die \emph{parastrophe Matrix} und \emph{Determinante}. Der in der Formel \Go{de-q-F99-1-9}{(9.)} enthaltene Satz läßt sich in folgender Art aussprechen und umkehren:

\emph{Die Gruppenmatrix \(S(x)\) ist mit der antistrophen Matrix \(T(y)\) vertauschbar. Verschwindet die parastrophe Determinante nicht identisch, so läßt sich jede von \(x\) unabhängige Matrix, die für jeden Wert von \(x\) mit \(S(x)\) \((T(x))\) vertauschbar ist, auf die Form \(T(y)\) \((S(y))\) bringen.}

Denn sei der Parameter \(\xi\) so gewählt, daß die Determinante der Matrix \(R(\xi) = R = (r_{\alpha\beta})\) nicht verschwindet, und sei \(U = (u_{\alpha\beta})\) irgend eine von \(x\) unabhängige Matrix \(n\)\textsuperscript{ten} Grades, die für jedes \(x\) mit \(S(x)\) vertauschbar ist. Dann kann man \(y\) so bestimmen, daß für \(\lambda = 1,\penalty300  2,\penalty300  \cdots n\)
\[\sum\limits_{\varkappa} \xi_\varkappa u_{\varkappa\lambda} = \sum\limits_{\beta} r_{\lambda\beta} y_\beta = \sum \xi_\varkappa t_{\varkappa\lambda}(y)\] \NFolio{F99}{508}(nach \Go{de-q-F99-1-7}{(7.)}) ist. Nun ist \(SU = US\), also
\[\sum\limits_{\lambda} s_{\varkappa\lambda}(x) u_{\lambda\beta} = \sum\limits_{\lambda} u_{\varkappa\lambda} s_{\lambda\beta}(x)\]
und mithin
\[\sum\limits_{\varkappa, \lambda} \xi_\varkappa s_{\varkappa\lambda}(x) u_{\lambda\beta} = \sum \xi_\varkappa u_{\varkappa\lambda} s_{\lambda\beta}(x) = \sum \xi_\varkappa t_{\varkappa\lambda}(y) s_{\lambda\beta}(x),\]
also nach \Go{de-q-F99-1-8}{(8.)}
\[\sum\limits_{\varkappa, \lambda} \xi_\varkappa s_{\varkappa\lambda}(x) u_{\lambda\beta} = \sum \xi_\varkappa s_{\varkappa\lambda}(x) t_{\lambda\beta}(y).\]
Nun ist aber nach \Go{de-q-F99-1-7}{(7.)}
\[\sum\limits_{\varkappa} \xi_\varkappa s_{\varkappa\lambda}(x) = \sum\limits_{\alpha} r_{\alpha\lambda} x_\alpha.\]
Setzt man dies ein, so ergibt sich durch Vergleichung der Koeffizienten von \(x_\alpha\)
\[\sum\limits_{\lambda} r_{\alpha\lambda} u_{\lambda\beta} = \sum\limits_{\lambda} r_{\alpha\lambda} t_{\lambda\beta}(y),\]
und mithin, weil \(|R|\) von Null verschieden ist, \(u_{\alpha\beta} = t_{\alpha\beta}(y)\), \(U = T(y)\).

Ist speziell \(U = E = (e_{\alpha\beta})\) die \emph{Hauptmatrix}, so kann man eine Größe \(y = e\) so bestimmen, daß \(T(e) = E\) wird (\textsc{Ded.} (44.)). Nach \Go{de-q-F99-1-11}{(11.)} ist dann auch \(S(e) = E\). Diese Größe
\[e = \varepsilon_1 e_1 + \varepsilon_2 e_2 + \cdots + \varepsilon_n e_n \tag{12.}\]
heißt die \emph{Haupteinheit.} Ihre Koordinaten genügen den Bedingungen
\[s_{\alpha\beta}(e) = t_{\alpha\beta}(e) = e_{\alpha\beta} \tag{13.}\]
oder\FA{q-F99-1-14}
\[\sum\limits_{\lambda} a_{\alpha\lambda\beta} e_\lambda = e_{\alpha\beta}, \qquad \sum\limits_{\mu} a_{\alpha\beta\mu} e_\mu = e_{\alpha\beta}. \tag{14.}\]

Ist also \(S(x) = S(y)\) oder \(T(x) = T(y)\) oder \(S(x) = T(y)\), so ist \(x = y\); ist \(R(\xi) = R(\eta)\) oder \(R(\xi) = R'(\eta)\), so ist \(\xi = \eta\).

\Head{\SecMark{F99-s2}{§ 2}§ 2.}
Ist \(x = yz\), also\FA{q-F99-2-1}
\[x_\varkappa = \sum\limits_{\lambda, \mu} a_{\varkappa\lambda\mu} y_\lambda z_\mu = \sum\limits_{\mu} s_{\varkappa\mu}(y) z_\mu = \sum\limits_{\lambda} t_{\varkappa\lambda}(z) y_\lambda, \tag{1.}\]
so ist
\[s_{\alpha\beta}(x) = \sum\limits_{\varkappa} a_{\alpha\varkappa\beta} x_\varkappa = \sum\limits_{\varkappa, \lambda, \mu} a_{\alpha\varkappa\beta} a_{\varkappa\lambda\mu} y_\lambda z_\mu = \sum\limits_{\varkappa, \lambda, \mu} a_{\alpha\lambda\varkappa} a_{\varkappa\mu\beta} y_\lambda z_\mu = \sum\limits_{\varkappa} s_{\alpha\varkappa}(y) s_{\varkappa\beta}(z)\]
und
\[t_{\alpha\beta}(x) = \sum\limits_{\varkappa} a_{\alpha\beta\varkappa} x_\varkappa = \sum\limits_{\varkappa, \lambda, \mu} a_{\alpha\beta\varkappa} a_{\varkappa\lambda\mu} y_\lambda z_\mu = \sum\limits_{\varkappa, \lambda, \mu} a_{\alpha\varkappa\mu} a_{\varkappa\beta\lambda} y_\lambda z_\mu = \sum\limits_{\varkappa} t_{\alpha\varkappa}(z) t_{\varkappa\beta}(y).\]

Mit \(f(yz)\) oder \(S(yz)\) bezeichne ich das, was aus \(f(x)\) oder \(S(x)\) wird, falls man darin die \(n\) Variabeln \(x_\varkappa\) durch die Koordinaten \Go{de-q-F99-2-1}{(1.)} des Produktes \(yz\) ersetzt. Dann erhält man\FA{q-F99-2-2}
\[S(yz) = S(y)S(z), \qquad T(yz) = T(z)T(y). \tag{2.}\]

\NFolio{F99}{509}Ist \(S(x) = x_1 E_1 + x_2 E_2 + \cdots + x_n E_n\), so ist folglich\FA{q-F99-2-3}
\[E_\beta E_\gamma = \sum\limits_{\alpha} a_{\alpha\beta\gamma} E_\alpha, \tag{3.}\]
und da nur dann \(S(x) = 0\) ist, wenn \(x = 0\) ist, so sind die \(n\) konstanten Matrizen \(E_1,\penalty300  E_2,\penalty300  \cdots E_n\) linear unabhängig. Sie bilden mithin eine \emph{Darstellung} (vergl. \Go{de-F99-s16}{§ 16}) der Gruppe \((\varepsilon)\), und aus dieser folgt, daß die Voraussetzung der Unabhängigkeit der Grundzahlen mit den quadratischen Gleichungen \Go{de-q-F99-1-2}{(2.)} \Go{de-F99-s1}{§ 1} verträglich ist, deren Koeffizienten den Gleichungen \Go{de-q-F99-1-3}{(3.)} \Go{de-F99-s1}{§ 1} und den Ungleichheiten \Go{de-q-F99-3-1}{(1.)} \Go{de-F99-s3}{§ 3} genügen, oder daß aus diesen Bedingungen keine linearen Beziehungen zwischen den Grundzahlen fließen. Erst auf Grund dieser Gewißheit sind Beweise zulässig, wie der an Formel \Go{de-q-F99-3-3}{(3.)} \Go{de-F99-s3}{§ 3} anknüpfende, worin die hyperkomplexen Größen selbst benutzt werden.

Ist ferner \(T(x) = x_1 F_1 + x_2 F_2 + \cdots + x_n F_n\), so ist\FA{q-F99-2-4}
\[F_\beta F_\gamma = \sum\limits_{\alpha} a_{\alpha\gamma\beta} F_\alpha. \tag{4.}\]
Da für Matrizen das assoziative Gesetz gilt, so bilden \(F_1,\penalty300  F_2,\penalty300  \cdots F_n\) die \emph{Basis} einer Gruppe, der \emph{antistrophen Gruppe} \((\varepsilon')\). Eine andere Darstellung von \((\varepsilon)\) liefert die zu \(T\) konjugierte Matrix \(T'\). Man könnte daher auch \(T'\) als die Matrix der Gruppe \((\varepsilon)\) und \(S'\) als die der antistrophen Gruppe \((\varepsilon')\) bezeichnen.

Ist \(\zeta\) ein Parameter, und setzt man\FA{q-F99-2-5s}
\[\zeta_\mu = \sum\limits_{\varkappa, \lambda} a_{\varkappa\lambda\mu} \xi_\varkappa y_\lambda = \sum\limits_{\lambda} r_{\lambda\mu}(\xi) y_\lambda = \sum\limits_{\varkappa} s_{\varkappa\mu}(y) \xi_\varkappa, \tag{5*.}\]
so wird
\[r_{\alpha\beta}(\zeta) = \sum\limits_{\mu} a_{\mu\alpha\beta} \zeta_\mu = \sum\limits_{\varkappa, \mu} \xi_\varkappa s_{\varkappa\mu}(y) a_{\mu\alpha\beta}.\]
Dies ist der Koeffizient von \(z_\beta\) in
\[\sum\limits_{\beta} r_{\alpha\beta}(\zeta) z_\beta = \sum\limits_{\varkappa, \mu} \xi_\varkappa s_{\varkappa\mu}(y) t_{\mu\alpha}(z) = \sum\limits_{\varkappa, \mu} \xi_\varkappa t_{\varkappa\mu}(z) s_{\mu\alpha}(y) = \sum\limits_{\mu, \beta} s_{\mu\alpha}(y) r_{\mu\beta}(\xi) z_\beta.\]
Daher ist\FA{q-F99-2-5}
\[r_{\alpha\beta}(\zeta) = \sum\limits_{\mu} s_{\mu\alpha}(y) r_{\mu\beta}(\xi) \tag{5.}\]
oder
\[R(\zeta) = S'(y)R(\xi). \tag{5.}\]
Setzt man endlich
\[\eta_\lambda = \sum\limits_{\varkappa, \mu} a_{\varkappa\lambda\mu} \xi_\varkappa z_\mu = \sum\limits_{\mu} r_{\lambda\mu}(\xi) z_\mu = \sum\limits_{\varkappa} t_{\varkappa\lambda}(z) \xi_\varkappa, \tag{6*.}\]
so wird
\[r_{\alpha\beta}(\eta) = \sum\limits_{\lambda} a_{\lambda\alpha\beta} \eta_\lambda = \sum\limits_{\varkappa, \lambda} \xi_\varkappa t_{\varkappa\lambda}(z) a_{\lambda\alpha\beta}\]
und daher
\[\sum\limits_{\alpha} r_{\alpha\beta}(\eta) y_\alpha = \sum\limits_{\varkappa, \lambda} \xi_\varkappa t_{\varkappa\lambda}(z) s_{\lambda\beta}(y) = \sum\limits_{\varkappa, \lambda} \xi_\varkappa s_{\varkappa\lambda}(y) t_{\lambda\beta}(z) = \sum\limits_{\alpha, \lambda} r_{\alpha\lambda}(\xi) t_{\lambda\beta}(z) y_\alpha,\] \NFolio{F99}{510}mithin\FA{q-F99-2-6}
\[r_{\alpha\beta}(\eta) = \sum\limits_{\lambda} r_{\alpha\lambda}(\xi) t_{\lambda\beta}(z) \tag{6.}\]
oder
\[R(\eta) = R(\xi)T(z). \tag{6.}\]
Bei passend geänderter Bezeichnung ergibt sich daraus:

\emph{Wenn die parastrophe Determinante nicht identisch verschwindet, und für den Wert \(\zeta\) des Parameters die Determinante der Matrix \(R_\zeta = R = (r_{\alpha\beta})\) von Null verschieden ist, so geht \(R_\xi\) durch die Substitution \(\xi_\alpha = \sum\limits_{\beta} r_{\alpha\beta} x_\beta\) in \(RT_x\) über, und durch die konjugierte Substitution \(\xi_\beta = \sum\limits_{\alpha} r_{\alpha\beta} x_\alpha\) in \(S'_x R\).}

\emph{Unter jener Bedingung ist die Gruppendeterminante der antistrophen Gruppendeterminante identisch gleich, und bis auf den Faktor \(|R|\) auch gleich der Funktion, in welche die parastrophe Determinante durch irgend eine jener beiden konjugierten Substitutionen übergeht; und alle drei Determinanten stimmen in den Elementarteilern überein.}

Sind \(\xi,\penalty300  \eta,\penalty300  \zeta,\penalty300  \tau\) beliebige Parameter, so folgt aus \Go{de-q-F99-1-9}{(9.)} \Go{de-F99-s1}{§ 1}, daß \(R_\eta^{-1} R_\xi\) mit \(R'^{-1}_\tau R'_\zeta\) vertauschbar ist, oder daß die Matrix \(R'_\zeta R_\eta^{-1} R_\xi R'^{-1}_\zeta\) von \(\zeta\) unabhängig ist.

\Head{\SecMark{F99-s3}{§ 3}§ 3.}
Wenn \(|R(\xi)|\) nicht identisch verschwindet, so verschwindet keine der beiden Determinanten \(|S(x)|\) oder \(|T(x)|\) identisch, und es gibt eine Zahl \(e\), wofür \(S(e) = T(e) = E\) ist. Wenn aber identisch \(|R(\xi)| = 0\) ist, so füge ich zu den bisherigen Voraussetzungen die weitere hinzu, daß keine der beiden Determinanten\FA{q-F99-3-1}
\[|S(x)|, \qquad |T(x)| \tag{1.}\]
identisch Null ist. Wählt man \(z\) so, daß \(|S(z)|\) und \(|T(z)|\) beide von Null verschieden sind, so kann man (vergl. z. B. \textsc{Mol.} Satz 1), weil \(|S(z)|\) von Null verschieden ist, eine Zahl \(e\) bestimmen, die der Gleichung \(ze = z\) genügt. Ist ferner \(x\) eine beliebige Größe, so kann man, weil \(|T(z)|\) von Null verschieden ist, \(y\) so bestimmen, daß \(yz = x\) wird. Dann ist auch \(xe = x\) und \(zex = zx\), also weil \(|S(z)|\) von Null verschieden ist, \(ex = x\). Da ferner nach \Go{de-q-F99-2-2}{(2.)} \Go{de-F99-s2}{§ 2} \(S(z) = S(z)S(e)\) und \(T(z) = T(e)T(z)\) ist, so ist \(S(e) = T(e) = E\).

Der Satz des \Go{de-F99-s1}{§ 1} bleibt richtig, wenn weder \(|S(x)|\) noch \(|T(x)|\) identisch verschwindet, auch wenn identisch \(|R(\xi)| = 0\) ist. Denn setzt man \(\sum\limits_{\varkappa} u_{\alpha\varkappa} e_\varkappa = y_\alpha\), so ist
\[\sum\limits_{\beta, \varkappa} u_{\alpha\beta} s_{\beta\varkappa}(x) e_\varkappa = \sum\limits_{\gamma, \varkappa} s_{\alpha\gamma}(x) u_{\gamma\varkappa} e_\varkappa,\] \NFolio{F99}{511}also
\[\sum\limits_{\beta} u_{\alpha\beta} x_\beta = \sum\limits_{\gamma} s_{\alpha\gamma}(x) y_\gamma = \sum\limits_{\beta} t_{\alpha\beta}(y) x_\beta,\]
und mithin \(u_{\alpha\beta} = t_{\alpha\beta}(y)\).

Ist \(|S(x)|\) für eine bestimmte Größe \(x\) von Null verschieden, so kann man \(y\) so bestimmen, daß \(xy = e\) wird. Dann ist nach \Go{de-q-F99-2-2}{(2.)} \Go{de-F99-s2}{§ 2} \(T(y)T(x) = T(e) = E\). Ist also \(|S(x)|\) für den Wert \(x\) von Null verschieden, so ist auch \(|T(x)|\) von Null verschieden und umgekehrt. Ist also \(|S(x)| = 0\), so ist auch \(|T(x)| = 0\). Jeder Primfaktor \(\Phi(x)\) der Gruppendeterminante \(|S(x)|\) ist daher auch in der antistrophen Determinante \(|T(x)|\) enthalten und umgekehrt. In den beiden Zerlegungen\FA{q-F99-3-2}
\[|S(x)| = \prod \Phi(x)^s, \qquad |T(x)| = \prod \Phi(x)^t \tag{2.}\]
treten genau dieselben Primfaktoren \(\Phi(x)\) auf, doch können die Exponenten \(s\) und \(t\) verschieden sein, aber nur, wenn identisch \(|R(\xi)| = 0\) ist.

Das einfachste Beispiel für diese Möglichkeit liefert, wie mir \textsc{Molien} mitgeteilt hat, die einzige nicht kommutative Gruppe der Ordnung \(n = 3\), für die
\[x_1 = y_1 z_1, \qquad x_2 = y_2 z_2, \qquad x_3 = y_1 z_3 + y_3 z_2\]
ist. Demnach ist
\[R(\xi) = \left( \begin{array}{ccc} \xi_1 & 0 & \xi_3 \\ 0 & \xi_2 & 0 \\ 0 & \xi_3 & 0 \end{array} \right), \quad S(y) = \left( \begin{array}{ccc} y_1 & 0 & 0 \\ 0 & y_2 & 0 \\ 0 & y_3 & y_1 \end{array} \right), \quad T(z) = \left( \begin{array}{ccc} z_1 & 0 & 0 \\ 0 & z_2 & 0 \\ z_3 & 0 & z_2 \end{array} \right),\]
also, in Elementarteiler zerlegt,
\[|S(x)| = x_1 x_1 x_2, \quad |T(x)| = x_1 x_2 x_2, \quad |uR(\xi) + vR'(\xi)| = -(\xi_1 + \xi_2) \xi_3^2 uv(u + v).\]
Aus der Gleichung \Go{de-q-F99-2-2}{(2.)} \Go{de-F99-s2}{§ 2} folgt durch wiederholte Anwendung
\[S_x^\varkappa = S(x^\varkappa), \quad T_x^\varkappa = T(x^\varkappa).\]
Unter \(u,\penalty300  v,\penalty300  w\) verstehe ich hier stets gewöhnliche (nicht hyperkomplexe) Größen. Ist \(g(u)\) eine ganze Funktion der Variabeln \(u\), also \(g((x))\) eine ganze Funktion der hyperkomplexen Größe \(x\) selbst, so ist mithin\FA{q-F99-3-3}
\[g(S_x) = S(g((x))), \quad g(T_x) = T(g((x))). \tag{3.}\]
Wenn demnach einer der Ausdrücke \(g((x))\), \(g(S_x)\) oder \(g(T_x)\) für alle Werte von \(x\) verschwindet, so verschwinden auch die beiden anderen (\textsc{Mol.} § 4). Die Gleichung niedrigsten Grades, der eine Matrix \(S_x = S\) genügt, \(g(S) = 0\), wird ihre \emph{reduzierte Gleichung} genannt. Die Funktion \(g(u)\) erhält man, indem man die \emph{charakteristische Determinante} von \(S\), die Determinante der Matrix
\[uE - S(x) = S(ue - x), \tag{4.}\] \NFolio{F99}{512}durch den größten gemeinsamen Teiler ihrer Unterdeterminanten \((n - 1)\)\textsuperscript{ten} Grades dividiert. Nach \Go{de-q-F99-3-3}{(3.)} genügen \(S\) und \(T\) derselben reduzierten Gleichung \(g(S) = 0\) und \(g(T) = 0\), und diese ist zugleich die Gleichung niedrigsten Grades, der eine variable Größe \(x\) genügt, \(g((x)) = 0\). Wenn also auch die Determinanten der beiden antistrophen Gruppen verschieden sein können, so stimmen doch ihre ersten Elementarteiler immer überein.

Die reduzierte Funktion \(g(u)\) verschwindet für jede der \emph{charakteristischen Wurzeln} von \(S\), d. h. der Wurzeln der \emph{charakteristischen Gleichung} \(|uE - S| = 0\). Damit ist aufs neue bewiesen, daß die beiden antistrophen Gruppendeterminanten genau dieselben Primfaktoren enthalten.

\Head{\SecMark{F99-s4}{§ 4}§ 4.}
Ist \(\Theta(x) = |S(x)|\) die Gruppendeterminante, so ist nach \Go{de-q-F99-2-2}{(2.)} \Go{de-F99-s2}{§ 2} \(\Theta(yz) = \Theta(y)\Theta(z)\). In jedem Primfaktor \(\Phi(x)\) von \(\Theta(x)\) denke ich mir den konstanten Faktor so gewählt, daß \(\Phi(e) = 1\) ist. Ist dann \(\Phi(x)\) ein solcher Faktor oder auch ein Produkt von mehreren, so ist auch\FA{q-F99-4-1}
\[\Phi(yz) = \Phi(y)\Phi(z). \tag{1.}\]
Umgekehrt muß jede homogene Funktion \(\Phi(x)\), welche diese Eigenschaft besitzt, ein Produkt von Primfaktoren von \(\Theta(x)\) sein (\emph{Gr.} \Go{de-F92-s1}{§ 1}). Denn bestimmt man \(y\) so, daß \(xy = \Theta(x)e\) wird, so werden \(y_1,\penalty300  y_2,\penalty300  \cdots y_n\) aus \(n\) linearen Gleichungen mit der Determinante \(\Theta(x)\) gefunden, und sind daher \emph{ganze} Funktionen von \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\). Ist \(r\) der Grad von \(\Phi(x)\), so ist dann nach \Go{de-q-F99-4-1}{(1.)}
\[\Phi(x)\Phi(y) = \Theta(x)^r.\]

Die Wurzeln \(u_1,\penalty300  u_2,\penalty300  \cdots u_r\) der Gleichung \(\Phi(ue - x) = 0\) nenne ich die \emph{charakteristischen Wurzeln} von \(\Phi(x)\). Dann ist\FA{q-F99-4-2}
\[\Phi(ue - x) = u^r - \Phi_1(x)u^{r-1} + \Phi_2(x)u^{r-2} - \cdots \pm \Phi_r(x) = (u - u_1)(u - u_2) \cdots (u - u_r). \tag{2.}\]
Die Summe der \(r\) Wurzeln, \(\Phi_1(x)\) oder
\[u_1 + u_2 + \cdots + u_r = \chi(x) = \sum\limits_{\alpha} \chi_\alpha x_\alpha, \tag{3.}\]
nenne ich die \emph{Spur} von \(\Phi(x)\). Durch das System ihrer \(n\) Koeffizienten, das ich ebenfalls mit \(\chi\) bezeichne und den für \(\Phi(x)\) \emph{charakteristischen Parameter} nenne, ist die Funktion \(\Phi(x)\) vollständig bestimmt (\textsc{Mol.} § 3; \emph{Gr.} \Go{de-F92-s3}{§ 3}). Denn ist
\[g(u) = a(u + v_1)(u + v_2) \cdots (u + v_m)\]
eine ganze Funktion von \(u\), so ist auch
\[y = g((x)) = a(x + v_1 e)(x + v_2 e) \cdots (x + v_m e)\] \NFolio{F99}{513}und mithin nach \Go{de-q-F99-4-1}{(1.)}
\[\Phi(y) = a^r \Phi(x + v_1 e)\Phi(x + v_2 e) \cdots \Phi(x + v_m e).\]
Setzt man hierin
\[\Phi(x + ve) = (u_1 + v)(u_2 + v) \cdots (u_r + v),\]
so erhält man
\[\Phi(y) = g(u_1)g(u_2) \cdots g(u_r).\]
Ersetzt man nun \(g(u)\) durch \(g(u) - v\), so erkennt man, daß \(g(u_1), g(u_2) \cdots g(u_r)\) die charakteristischen Wurzeln von \(\Phi(y)\) sind. Daher ist
\[\chi(g((x))) = g(u_1) + g(u_2) + \cdots + g(u_r) \tag{4.}\]
und speziell\FA{q-F99-4-5}
\[\chi(x^\varkappa) = u_1^\varkappa + u_2^\varkappa + \cdots + u_r^\varkappa, \tag{5.}\]
also für \(\varkappa = 0\)
\[r = \chi(e) = \sum\limits_{\alpha} \chi_\alpha e_\alpha. \tag{6.}\]

Nach den bekannten Relationen zwischen den Koeffizienten einer Gleichung und den Potenzsummen ihrer Wurzeln ist daher identisch für Primfunktionen ersten Grades
\[\chi(x)\chi(y) - \chi(xy) = 0, \qquad \chi_\beta \chi_\gamma = \sum\limits_{\alpha} a_{\alpha\beta\gamma} \chi_\alpha, \tag{7.}\]
für solche zweiten Grades
\[\chi(x)\chi(y)\chi(z) - \chi(x)\chi(yz) - \chi(y)\chi(zx) - \chi(z)\chi(xy) + \chi(xyz) + \chi(xzy) = 0. \tag{8.}\]
Das allgemeine Gesetz für die Bildung dieser Gleichungen habe ich \emph{Gr.} \Go{de-F92-s3}{§ 3} auseinandergesetzt.

Insbesondere ist die Anzahl der verschiedenen linearen Primfunktionen gleich der Anzahl der Lösungen der Gleichungen \Go{de-q-F99-1-2}{(2.)} \Go{de-F99-s1}{§ 1} durch gewöhnliche Zahlen (\textsc{Ded.} (19.)). Wie ich in \Go{de-F99-s6}{§ 6} zeigen werde, sind diese Lösungen alle linear unabhängig.

Ist \(\Theta(x)\) für einen bestimmten Wert \(x\) von Null verschieden, so ist nach \Go{de-q-F99-4-1}{(1.)} \Go{de-F99-s4}{§ 4}
\[\Phi(x^{-1}yx + ue) = \Phi(x^{-1})\Phi(y + ue)\Phi(x) = \Phi(y + ue)\]
und mithin \(\chi(x^{-1}yx) = \chi(y)\), oder wenn man \(y\) durch \(xy\) ersetzt (\textsc{Mol.} Satz 14; \emph{Gr.} \Go{de-F92-s3}{§ 3}, \Go{de-q-F92-3-13}{(13.)}),\FA{q-F99-4-9}
\[\chi(xy) = \chi(yx). \tag{9.}\]
Die Matrix dieser symmetrischen bilinearen Form \(F(\chi,\penalty300  x,\penalty300  y)\) ist\FA{q-F99-4-10}
\[R_\chi = R'_\chi. \tag{10.}\]

Nennt man also \(\xi\) einen \emph{symmetrischen Parameter}, wenn es den Gleichungen \(r_{\alpha\beta}(\xi) = r_{\beta\alpha}(\xi)\) oder \(R_\xi = R'_\xi\) genügt, so ist \(\chi\) ein solcher Parameter.

\NFolio{F99}{514}Eine Größe \(x\) heißt eine \emph{invariante Größe} der Gruppe \((\varepsilon)\), wenn sie mit jeder Größe \(y\) dieser Gruppe vertauschbar ist, \(xy = yx\). Demnach ist
\[\sum\limits_{\gamma} a_{\alpha\beta\gamma} x_\gamma = \sum\limits_{\gamma} a_{\alpha\gamma\beta} x_\gamma \qquad \text{oder} \qquad t_{\alpha\beta}(x) = s_{\alpha\beta}(x).\]
Wird umgekehrt die Veränderlichkeit von \(x\) durch die Gleichung \(S(x) = T(x)\) beschränkt, so ist \(x\) eine invariante Größe von \((\varepsilon)\).

Auch die allgemeinere Gleichung \(S(x) = T(y)\) oder
\[x_1 E_1 + \cdots + x_n E_n = y_1 F_1 + \cdots + y_n F_n\]
kann nach \Go{de-q-F99-1-14}{(14.)} \Go{de-F99-s1}{§ 1} nur bestehen, wenn \(x = y\) eine invariante Größe ist. Die von den invarianten Größen gebildete Gruppe ist also der größte gemeinsame Divisor der beiden antistrophen Gruppen \Go{de-q-F99-2-3}{(3.)} und \Go{de-q-F99-2-4}{(4.)} \Go{de-F99-s2}{§ 2}.

Ist \(y\) unbeschränkt veränderlich, \(x\) aber eine invariante Variable, so ist \(S(x) = T(x)\) mit \(S(y)\) vertauschbar, und daher lassen sich die charakteristischen Wurzeln \(u_1,\penalty300  u_2,\penalty300  \cdots\) der Matrix \(S(x)\) den charakteristischen Wurzeln \(v_1,\penalty300  v_2,\penalty300  \cdots\) der Matrix \(S(y)\) so zuordnen, daß \(u_1 v_1, u_2 v_2 \cdots\) die charakteristischen Wurzeln von \(S(x)S(y) = S(xy)\) sind. Mithin ist auch
\[\Phi(ue - xy) = (u - u_1 v_1)(u - u_2 v_2) \cdots (u - u_r v_r),\]
wo \(u_1,\penalty300  u_2,\penalty300  \cdots u_r\) nur von \(x\) abhängen, \(v_1,\penalty300  v_2,\penalty300  \cdots v_r\) nur von \(y\). Setzt man \(y = e\), so erkennt man, daß \(u_1,\penalty300  u_2,\penalty300  \cdots u_r\) die charakteristischen Wurzeln von \(\Phi(x)\) sind, setzt man \(x = e\), daß \(v_1,\penalty300  v_2,\penalty300  \cdots v_r\) die von \(\Phi(y)\) sind.

Bei der Bestimmung der Art, wie diese Wurzeln in der obigen Zerlegung einander zugeordnet sind, beschränke ich mich auf den Fall, wo \(\Phi(y)\) eine Primfunktion ist. Dann ist \(\Phi(ue - y)\) als Funktion von \(u\) irreduzibel, d. h. kann nicht als Produkt ganzer Funktionen von \(u\) dargestellt werden, deren Koeffizienten rationale Funktionen der \(n\) unbeschränkt veränderlichen Größen \(y_1,\penalty300  y_2,\penalty300  \cdots y_n\) sind. Da \(u_1\) von diesen unabhängig ist, so ist die Funktion \(\Phi(ue - u_1 y)\) der Variabeln \(u\) in demselben Sinne irreduzibel. Die Funktion \(\Phi(ue - xy)\) hat mit ihr den Faktor \(u - u_1 v_1\) gemeinsam, und ist folglich mit ihr identisch \(\Phi(ue - xy) = \Phi(ue - u_1 y)\). Mithin ist \(\chi(xy) = u_1 \chi(y)\), also für \(y = e\) \(\chi(x) = ru_1\). Setzt man \(u = 0\), \(y = e\), so wird \(\Phi(x) = u_1^r\). So ergibt sich der Satz (\emph{Gr.} \Go{de-F92-s6}{§ 6}):

\emph{Ist \(\chi(x)\) die Spur des Primfaktors \(r\)\textsuperscript{ten} Grades \(\Phi(x)\) der Gruppendeterminante, ist \(y\) eine unbeschränkt veränderliche, \(x\) aber eine invariante Größe, so ist}\FA{q-F99-4-11}
\[\chi(x)\chi(y) = r\chi(xy) = \chi(e)\chi(xy), \tag{11.}\]
\emph{und}\NFolio{F99}{515}\FA{q-F99-4-12}
\[\Phi(x) = \left( \frac{1}{r} \chi(x) \right)^r, \qquad \Phi(ue - x) = \left( u - \frac{1}{r} \chi(x) \right)^r \tag{12.}\]
\emph{ist die \(r\)\textsuperscript{te} Potenz einer linearen Funktion, und die \(r\) charakteristischen Wurzeln von \(\Phi(x)\) sind alle gleich \(\frac{1}{r} \chi(x)\).}

\Head{\SecMark{F99-s5}{§ 5}§ 5.}
Ist \(t = xy\), so ist \(t + ux = x(y + ue)\) und folglich, wenn \(\Phi(x)\) ein Faktor einer Potenz von \(\Theta(x)\) ist, \(\Phi(t + ux) = \Phi(x)\Phi(y + ue)\). Vergleicht man darin die Koeffizienten von \(u^{r-1}\), so erhält man
\[\sum\limits_{\alpha} \frac{\partial \Phi(x)}{\partial x_\alpha} t_\alpha = \Phi(x)\chi(y),\]
also weil \(t_\alpha = \sum\limits_{\beta} s_{\alpha\beta}(x) y_\beta\) ist,
\[\sum\limits_{\alpha} \frac{\partial \Phi(x)}{\partial x_\alpha} s_{\alpha\beta} = \Phi(x)\chi_\beta.\]
Auf diese Weise, und durch die Zerlegung \(yx + ux = (y + ue)x\), erhält man (\emph{Gr.} \Go{de-F92-s5}{§ 5}, \Go{de-q-F92-5-3}{(3.)})
\[\sum\limits_{\varkappa} \frac{\partial \Phi(x)}{\partial x_\varkappa} s_{\varkappa\alpha}(x) = \sum\limits_{\varkappa} \frac{\partial \Phi(x)}{\partial x_\varkappa} t_{\varkappa\alpha}(x) = \Phi(x)\chi_\alpha. \tag{1.}\]
Setzt man also in der Formel \Go{de-q-F99-2-5s}{(5*.)} \Go{de-F99-s2}{§ 2} \(\xi_\varkappa = \frac{\partial \Phi}{\partial x_\varkappa}\), so wird \(\zeta_\mu = \Phi \chi_\mu\), und nach \Go{de-q-F99-2-5}{(5.)} und \Go{de-q-F99-2-6}{(6.)} \Go{de-F99-s2}{§ 2} ist daher (\emph{Gr.} \Go{de-F92-s4}{§ 4}, \Go{de-q-F92-4-1}{(1.)})\FA{q-F99-5-2}
\[S'(x)\, R\left( \frac{\partial \Phi}{\partial x} \right) = R\left( \frac{\partial \Phi}{\partial x} \right) T(x) = \Phi(x)\, R(\chi), \tag{2.}\]
wo die Matrix
\[R\left( \frac{\partial \Phi}{\partial x} \right) = \left( \sum\limits_{\varkappa} a_{\varkappa\alpha\beta} \frac{\partial \Phi}{\partial x_\varkappa} \right)\]
ist. Geht diese in
\[R_1 u^{r-1} + R_2 u^{r-2} + \cdots + R_r\]
über, falls man \(x\) durch \(ue - x\) ersetzt, so ist nach \Go{de-q-F99-4-2}{(2.)} \Go{de-F99-s4}{§ 4}
\[(R_1 u^{r-1} + \cdots + R_r)(Eu - T) = R_\chi (u^r - \Phi_1 u^{r-1} + \Phi_2 u^{r-2} - \cdots \pm \Phi_r).\]
Vergleicht man die Koeffizienten von \(u^r,\penalty300  u^{r-1},\penalty300  \cdots u^0\), so erhält man \(r + 1\) Gleichungen. Multipliziert man diese rechts mit \(T^r,\penalty300  T^{r-1},\penalty300  \cdots T^0\) und addiert sie, so ergibt sich (\emph{Gr.} \Go{de-F92-s4}{§ 4}, \Go{de-q-F92-4-5}{(5.)})\FA{q-F99-5-3}
\[R_\chi (T^r - \Phi_1 T^{r-1} + \Phi_2 T^{r-2} - \cdots \pm \Phi_r) = 0 \tag{3.}\]
oder einfacher
\[R_\chi \Phi(xE - eT) = 0.\] \NFolio{F99}{516}In derselben Weise ergibt sich \(\Phi(xE-eS')R_{\chi} = 0\), also wenn man die konjugierten Matrizen nimmt, nach \Go{de-q-F99-4-10}{(10.)} \Go{de-F99-s4}{§ 4}
\[R_{\chi}\Phi(xE-eS) = 0 \quad , \qquad R_{\chi}\Phi(xE-eT) = 0. \tag{3.}\]
Nach \Go{de-q-F99-3-3}{(3.)} \Go{de-F99-s3}{§ 3} kann man für \(\Phi(xE-eS)\) auch \(S\big(\Phi(x-((x))e)\big)\) schreiben, d. h. \(S(y)\), wo \(y = g((x))\) und \(g(u) = \Phi(x-ue)\) ist.

Zu der Formel \Go{de-q-F99-5-2}{(2.)}, worauf die folgende Entwicklung wesentlich beruht, gelangt man auch, indem man \(t = xyz\) (oder \(yzx\)) setzt, und in der Gleichung
\[\sum\limits_{\varkappa} \frac{\partial \Phi(x)}{\partial x_{\varkappa}}\, t_{\varkappa} = \Phi(x)\chi(yz),\]
worin
\[t_{\varkappa} = \sum a_{\varkappa\lambda\mu} x_{\lambda} a_{\mu\alpha\beta} y_{\alpha} z_{\beta} \quad , \qquad \chi(yz) = \sum r_{\alpha\beta}(\chi) y_{\alpha} z_{\beta}\]
ist, die Koeffizienten von \(y_{\alpha} z_{\beta}\) vergleicht.

\Head{\SecMark{F99-s6}{§ 6}§ 6.}
Die kleinste Anzahl unabhängiger linearer Verbindungen der Variabeln, wodurch sich eine Funktion oder ein System von Funktionen ausdrücken läßt, nenne ich seinen \emph{linearen Rang}, oder auch nur seinen \emph{Rang}, sobald eine Verwechslung mit dem Begriffe des Ranges einer Determinante oder Matrix ausgeschlossen ist. Der lineare Rang \(m\) einer quadratischen Funktion
\[\sum\limits_{\alpha,\beta} r_{\alpha\beta}(\chi) x_{\alpha} x_{\beta} = F(\chi, x, x) = \chi(x^2) = \Phi_1^2 - 2\Phi_2 \tag{1.}\]
ist gleich dem Range der aus ihren Koeffizienten gebildeten symmetrischen Matrix \(R_{\chi}\), und gleich dem linearen Range des Systems der \(n\) linearen Funktionen\FA{q-F99-6-2}
\[\sum\limits_{\beta} r_{\alpha\beta}(\chi) x_{\beta}, \tag{2.}\]
den halben Ableitungen der quadratischen Funktion. Durch irgend \(m\) gerade dieser linearen Funktionen, die von einander unabhängig sind, läßt sich \(\chi(x^2)\) darstellen. Ebenso kann man ihre Kovariante, die symmetrische bilineare Form
\[\sum\limits_{\alpha,\beta} r_{\alpha\beta}(\chi) x_{\alpha} y_{\beta} = F(\chi, x, y) = \chi(xy) = \chi(yx) \tag{3.}\]
durch jene \(m\) Variabeln ausdrücken und durch die \(m\), die unter den \(n\) Variabeln \(\sum\limits_{\beta} r_{\alpha\beta} y_{\beta}\) von einander unabhängig sind.

Die trilineare Funktion \(\chi(xyz) = \chi((xy)z)\) ist eine bilineare Funktion der Koordinaten von \(xy\) und von \(z\), läßt sich also durch die \(m\) Variabeln ausdrücken, die unter den \(n\) Variabeln \(\sum\limits_{\beta} r_{\alpha\beta} z_{\beta}\) von einander unabhängig sind. Sie ist gleich \(\chi(x(yz)) = \chi(z(xy)) = \chi((zx)y)\), \NFolio{F99}{517}also auch nur abhängig von den Variabeln \(\sum\limits_{\beta} r_{\alpha\beta} x_{\beta}\) und den Variabeln \(\sum\limits_{\beta} r_{\alpha\beta} y_{\beta}\). Dasselbe gilt von \(\chi(xyzt) = \chi(yztx) = \chi(ztxy) = (txyz)\)\Sic{f536}. Daher ist auch
\[\chi(x^{\varkappa}) = u_1^{\varkappa} + u_2^{\varkappa} + \cdots + u_r^{\varkappa}\]
nur von den Variabeln \Go{de-q-F99-6-2}{(2.)} abhängig, also auch das Produkt \(\Phi(x) = u_1 u_2 \cdots u_r\), das eine ganze Funktion jener Potenzsummen ist. Umgekehrt lassen sich durch die linearen Verbindungen der Variabeln \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\), von denen \(\Phi(x)\) abhängt, auch die in der Entwicklung von \(\Phi(ue-x)\) auftretenden Funktionen \(\Phi_1(x),\penalty300  \Phi_2(x),\penalty300  \cdots\) ausdrücken, also auch \(\chi(x^2)\).

I. \emph{Ist \(\Phi(x)\) ein Produkt von Primfaktoren der Gruppendeterminante, und \(\chi(x)\) die Spur von \(\Phi(x)\), so ist der lineare Rang von \(\Phi(x)\) gleich dem der quadratischen Funktion \(\chi(x^2)\), also gleich dem Range der Matrix \(R_{\chi}\), und die Funktion \(\Phi(x)\) läßt sich durch die Ableitungen von \(\chi(x^2)\) ausdrücken.}

Jetzt seien \(\Phi,\penalty300  \Phi',\penalty300  \Phi'',\penalty300  \cdots\) die \(k\) verschiedenen Primfaktoren von \(\Theta\), und \(\chi,\penalty300  \chi',\penalty300  \chi'',\penalty300  \cdots\) ihre Spuren. Sind dann \(C,\penalty300  C',\penalty300  C'',\penalty300  \ldots\) irgend welche Matrizen \(n\)\textsuperscript{ten} Grades, so will ich zeigen: Eine Relation\FA{q-F99-6-4}
\[C R_{\chi} + C' R_{\chi'} + C'' R_{\chi''} + \cdots = 0 \tag{4.}\]
kann nur bestehen, wenn einzeln
\[C R_{\chi} = C' R_{\chi'} = C'' R_{\chi''} = \cdots = 0\]
ist. Denn nach \Go{de-q-F99-5-2}{(2.)} \Go{de-F99-s5}{§ 5} ist
\[R_{\chi} = R\left(\frac{\partial l(\Phi)}{\partial x}\right) T(x)\]
und mithin, da \(|T(x)|\) von Null verschieden ist,
\[C R\left(\frac{\partial l(\Phi)}{\partial x}\right) + C' R\left(\frac{\partial l(\Phi')}{\partial x}\right) + C'' R\left(\frac{\partial l(\Phi'')}{\partial x}\right) + \cdots = 0.\]
Nun sei \(\Psi = \Phi'\Phi'' \cdots\) das Produkt der \(k-1\) von \(\Phi\) verschiedenen Primfunktionen. Multipliziert man mit \(\Phi\Psi\), so erkennt man, daß die Elemente der Matrix \(\Psi(x) C R\left(\frac{\partial \Phi}{\partial x}\right)\) alle durch die Funktion \(r\)\textsuperscript{ten} Grades \(\Phi(x)\) teilbar sind, also weil \(\Phi\) und \(\Psi\) teilerfremd sind, auch die der Matrix \(C R\left(\frac{\partial \Phi}{\partial x}\right)\). Da diese aber nur vom \((r-1)\)\textsuperscript{ten} Grade sind, so müssen sie Null sein. Mithin ist
\[0 = C R\left(\frac{\partial l(\Phi)}{\partial x}\right) T(x) = C R_{\chi}.\]

Zu diesem Ergebnis kann man auch mittels der Formel \Go{de-q-F99-5-3}{(3.)} \Go{de-F99-s5}{§ 5} gelangen. Nach dieser ist \(R_{\chi'}\Psi(xE-eS) = 0\), und weil je zwei ganze Funktionen der Matrix \(S\) mit einander vertauschbar sind, auch
\[R_{\chi''}\Psi(xE-eS) = R_{\chi''}\Phi''(xE-eS)\Phi'(xE-eS) \cdots = 0.\] \NFolio{F99}{518}Folglich ist auch
\[C R_{\chi}\big(\Psi(xE-eS) + \Phi(xE-eS)\big) = 0.\]
Die Determinante der in der Klammer stehenden Matrix, einer Funktion von \(S\), ist von Null verschieden, weil die Funktion \(\Psi(x-ue) + \Phi(x-ue)\) der Variabeln \(u\) für keine Wurzel der charakteristischen Gleichung \(\Theta(x-ue) = 0\) verschwindet. Folglich muß \(C R_{\chi} = 0\) sein.

Sind \(m,\penalty300  m',\penalty300  m'',\penalty300  \cdots\) die Rangzahlen der Matrizen \(R_{\chi},\penalty300  R_{\chi'},\penalty300  R_{\chi''},\penalty300  \cdots\), so sind unter den \(n\) Variabeln \(\sum\limits_{\beta} r_{\alpha\beta}(\chi') x_{\beta}\) genau \(m'\) unabhängig, unter den \(n\) Variabeln \(\sum\limits_{\beta} r_{\alpha\beta}(\chi'') x_{\beta}\) genau \(m''\), usw. Die so erhaltenen \(m + m' + m'' + \cdots\) linearen Verbindungen der \(n\) Variabeln \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) sind aber alle unter einander unabhängig. Denn eine in \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) identische Beziehung
\[\sum\limits_{\alpha} c_{\alpha}\big(\sum\limits_{\beta} r_{\alpha\beta}(\chi) x_{\beta}\big) + \sum\limits_{\alpha} c'_{\alpha}\big(\sum\limits_{\beta} r_{\alpha\beta}(\chi') x_{\beta}\big) + \sum\limits_{\alpha} c''_{\alpha}\big(\sum\limits_{\beta} r_{\alpha\beta}(\chi'') x_{\beta}\big) + \cdots = 0\]
kann nur bestehen, wenn die \(k\) Teilsummen einzeln verschwinden. Die \(n\) Gleichungen
\[\sum\limits_{\alpha} c_{\alpha} r_{\alpha\beta}(\chi) + \sum\limits_{\alpha} c'_{\alpha} r_{\alpha\beta}(\chi') + \sum\limits_{\alpha} c''_{\alpha} r_{\alpha\beta}(\chi'') + \cdots = 0\]
haben nämlich die Gestalt \Go{de-q-F99-6-4}{(4.)}, falls \(C\) eine Matrix ist, worin eine Zeile aus den Elementen \(c_1,\penalty300  c_2,\penalty300  \cdots c_n\) besteht, während die Elemente der anderen Zeilen verschwinden.

Da \(\sum\limits_{\alpha} \chi_{\alpha} x_{\alpha} = \sum\limits_{\alpha} e_{\alpha}\big(\sum\limits_{\beta} r_{\alpha\beta}(\chi) x_{\beta}\big)\) eine lineare Verbindung der \(n\) Variabeln \Go{de-q-F99-6-2}{(2.)} ist, so sind auch die \(k\) Funktionen\FA{q-F99-6-5}
\[\chi(x), \quad \chi'(x), \quad \chi''(x), \cdots \tag{5.}\]
linear unabhängig.

Ferner läßt sich \(\chi(x^2)\) als eine quadratische Funktion von \(m\) unabhängigen Variabeln mit nicht verschwindender Determinante ausdrücken \(\chi'(x^2)\) als eine Funktion von \(m'\) Variabeln vom Range \(m'\), usw., und diese \(m + m' + m'' + \cdots\) Variabeln sind alle unter einander unabhängig. Sind also \(c,\penalty300  c',\penalty300  c'',\penalty300  \cdots\) Konstanten, so ist der Rang der quadratischen Funktion
\[c\chi(x^2) + c'\chi'(x^2) + c''\chi''(x^2) + \cdots\]
gleich der Summe der Rangzahlen der einzelnen Summanden. Der Rang von \(c\chi(x^2)\) ist 0 oder \(m\), je nachdem \(c = 0\) ist, oder nicht.

II. \emph{Der Rang der Matrix \(c R_{\chi} + c' R_{\chi'} + c'' R_{\chi''} + \cdots\) ist gleich der Summe der Rangzahlen der Matrizen \(c R_{\chi},\penalty300  c' R_{\chi'},\penalty300  c'' R_{\chi''},\penalty300  \cdots\).}

\emph{Der lineare Rang eines Produktes von Primfaktoren der Gruppendeterminante ist gleich der Summe der Rangzahlen ihrer\Sic{f537} \Sperr{verschiedenen} Primfaktoren.}

\NFolio{F99}{519}\Head{\SecMark{F99-s7}{§ 7}§ 7.}
Die Spuren der Determinanten \(|S(x)|\) und \(|T(x)|\) bezeichne ich mit\FA{q-F99-7-1}
\[\sigma(x) = \sum\limits_{\alpha} \sigma_{\alpha} x_{\alpha} = \sum\limits_{\varkappa} s_{\varkappa\varkappa}(x) \quad , \qquad \tau(x) = \sum\limits_{\alpha} \tau_{\alpha} x_{\alpha} = \sum\limits_{\varkappa} t_{\varkappa\varkappa}(x). \tag{1.}\]
Ihre Koeffizienten sind\FA{q-F99-7-2}
\[\sigma_{\alpha} = \sum\limits_{\varkappa} a_{\varkappa\alpha\varkappa} \quad , \qquad \tau_{\alpha} = \sum\limits_{\varkappa} a_{\varkappa\varkappa\alpha}, \tag{2.}\]
und nach \Go{de-q-F99-3-2}{(2.)} \Go{de-F99-s3}{§ 3} ist
\[\begin{aligned} \sigma &= s\chi + s'\chi' + s''\chi'' + \cdots = \sum s\chi \quad , \\ \tau &= t\chi + t'\chi' + t''\chi'' + \cdots = \sum t\chi. \end{aligned} \tag{3.}\]
Daher haben nach Satz II, \Go{de-F99-s6}{§ 6} die Matrizen \(R_{\sigma}\) und \(R_{\tau}\) beide den Rang \(m + m' + m'' + \cdots\).

Eine Gruppe \((\varepsilon)\), wofür die Determinante der symmetrischen Matrix
\[R_{\sigma} = P = (p_{\alpha\beta}) \tag{4.}\]
von Null verschieden ist, nenne ich eine \emph{\textsc{Dedekind}sche Gruppe} (\textsc{Ded}. (27.)), da \textsc{Dedekind} zuerst wenigstens für die kommutativen Gruppen die Bedeutung dieser Bedingung erkannt hat. Für eine solche ist nach dem Satze des \Go{de-F99-s2}{§ 2} \(\Theta(x) = |S(x)| = |T(x)|\), also \(\sigma = \tau\), und der Rang von \(R_{\sigma}\)
\[n = m + m' + m'' + \cdots = \sum m.\]
Eine \textsc{Dedekind}sche Gruppe kann also auch als eine solche definiert werden, deren Ordnung dem linearen Range ihrer Determinante gleich ist. Ist
\[\psi = \chi + \chi' + \chi'' + \cdots = \sum \chi\]
die Spur des Produkts der \(k\) verschiedenen Primfaktoren von \(\Theta\)
\[\Psi(x) = \Phi\Phi'\Phi'' \cdots = \Pi\Phi(x),\]
so hat nach Satz II, \Go{de-F99-s6}{§ 6} auch \(R_{\psi}\) den Rang \(\sum m = n\). Demnach ist \(|R_{\psi}|\) von Null verschieden. Nach \Go{de-q-F99-5-3}{(3.)} \Go{de-F99-s5}{§ 5} ist aber
\[R_{\psi}\Psi(Se-Ex) = 0,\]
und folglich ist
\[\Psi(Se-Ex) = 0. \tag{5.}\]
Da die Funktion\FA{q-F99-7-6}
\[g(u) = \Psi(ue-x) = \Pi\Phi(ue-x) \tag{6.}\]
keine mehrfachen Faktoren hat, so ist mithin \(g(S) = 0\) die reduzierte Gleichung für die Matrix \(S\) (vergl. \textsc{Mol}. Satz 24).

\NFolio{F99}{520}Dies kann man auch so einsehen: Nach \Go{de-q-F99-5-2}{(2.)} \Go{de-F99-s5}{§ 5} ist
\[S' R\left(\frac{\partial \Theta}{\partial x}\right) = \Theta R_{\sigma}.\]
Nun ist \(\Theta S'^{-1} = \overline{S'}\) die zu \(S'\) adjungierte Matrix, und demnach ist (\textsc{Ded}. (63.))
\[\overline{S'} = R\left(\frac{\partial \Theta}{\partial x}\right) R_{\sigma}^{-1}. \tag{7.}\]
Die Elemente der Matrix \(\overline{S'}\) sind die Unterdeterminanten \((n-1)\)\textsuperscript{ten} Grades von \(\Theta\). Diese sind also lineare Verbindungen der Ableitungen von \(\Theta\) nach den \(n\) Variabeln \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\). Umgekehrt sind die Ableitungen einer Determinante lineare Verbindungen ihrer Unterdeterminanten. Daher ist der größte gemeinsame Divisor der Unterdeterminanten gleich dem der Ableitungen, also wenn man \(x\) durch \(ue-x\) ersetzt, gleich
\[\Pi\big(\Phi(ue-x)\big)^{s-1}.\]
Nach der in \Go{de-F99-s3}{§ 3} erwähnten Regel erhält man aber die reduzierte Gleichung \(g(S) = 0\), indem man
\[\Theta(ue-x) = \Pi\big(\Phi(ue-x)\big)^{s}\]
durch jenen Ausdruck dividiert, und folglich ist \(g(u)\) die Funktion \Go{de-q-F99-7-6}{(6.)}. Die Wurzeln \(u_1,\penalty300  u_2,\penalty300  \cdots u_p\) der Gleichung \(g(u) = 0\) sind die \(p = r + r' + r'' + \cdots\) verschiedenen unter den \(n\) Wurzeln \(u_1,\penalty300  u_2,\penalty300  \cdots u_n\) der Gleichung \(\Theta(ue-x) = 0\).

\Head{\SecMark{F99-s8}{§ 8}§ 8.}
Sind \(A\) und \(B\) zwei vertauschbare Matrizen \(n\)\textsuperscript{ten} Grades, so lassen sich ihre charakteristischen Wurzeln \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) und \(b_1,\penalty300  b_2,\penalty300  \cdots b_n\) einander so zuordnen, daß \(f(a_1,\penalty300  b_1),\penalty300  f(a_2,\penalty300  b_2),\penalty300  \cdots f(a_n,\penalty300  b_n)\) die charakteristischen Wurzeln der Matrix \(f(A, B)\) sind, und diese Zuordnung ist von der Wahl der ganzen Funktion \(f(u, v)\) unabhängig. In \Go{de-F99-s3}{§ 3} der vorstehenden Arbeit habe ich ferner bewiesen:

I. \emph{Zerfallen die charakteristischen Determinanten von zwei (oder mehr) mit einander vertauschbaren Matrizen \(A\) und \(B\) in lauter lineare Elementarteiler, so hat jede Matrix \(f(A, B)\) dieselbe Eigenschaft.}

II. \emph{Ist außerdem immer \(b_{\varkappa} = b_{\lambda}\), falls \(a_{\varkappa} = a_{\lambda}\) ist, so ist \(B\) eine ganze Funktion von \(A\).}

Nun ist
\[g(u, x) = \Pi\Phi(ue-x) \tag{1.}\]
eine ganze Funktion \(p\)\textsuperscript{ten} Grades von \(u\), deren Koeffizienten ganze Funktionen der \(n\) Variabeln \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) sind. Die \(p\) Wurzeln \(u_1,\penalty300  u_2,\penalty300  \cdots u_p\) der Gleichung \(g(u, x) = 0\) sind alle unter einander verschieden. Ist \NFolio{F99}{521}\(X = S(x)\), so sind die Elementarteiler von \(|uE-X|\) alle linear und \(X\) genügt der Gleichung \(g(X, x) = 0\).

Diese in \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) identische Gleichung wird daher auch durch jedes spezielle Wertsystem der Variabeln befriedigt. Für ein solches brauchen \(u_1,\penalty300  u_2,\penalty300  \cdots u_p\) nicht alle verschieden, die Elementarteiler von \(|uE-X|\) nicht alle linear, und es braucht \(g(X, x) = 0\) nicht die reduzierte Gleichung für \(X\) zu sein. Wenn aber \(x\) so gewählt wird, daß \(u_1,\penalty300  u_2,\penalty300  \cdots u_p\) verschieden sind, so ist \(g(X, x) = 0\) die reduzierte Gleichung für die Matrix \(X\). Denn mehr als \(p\) verschiedene Wurzeln kann die Gleichung \(|uE-X| = 0\) nicht haben, und ist \(\psi(X) = 0\), so muß \(\psi(u)\) für jede Wurzel dieser charakteristischen Gleichung verschwinden. Da dann die Gleichung \(g(u, x) = 0\) keine mehrfache Wurzel hat, so sind die Elementarteiler von \(|uE-X|\) alle linear.

Sei \(x\) so gewählt wie eben, und sei \(y\) eine mit \(x\) vertauschbare Größe. Dann ist auch die Matrix \(Y = S(y)\) mit \(X = S(x)\) vertauschbar. Daher ist die Determinante\FA{q-F99-8-2}
\[|uX + vY + wE| = |S(ux + vy + we)| = \Pi\big(\Phi(ux + vy + we)\big)^{s} \tag{2.}\]
ein Produkt von linearen Faktoren \(uu_{\alpha} + vv_{\alpha} + w\), worin \(u_{\alpha}\) und \(v_{\alpha}\) zugeordnete charakteristische Wurzeln der beiden vertauschbaren Matrizen \(X\) und \(Y\) sind, und mithin ist auch\FA{q-F99-8-3}
\[\Phi(ux + vy + we) = \mathop{\Pi^{r}}\limits_{\alpha} (uu_{\alpha} + vv_{\alpha} + w) \tag{3.}\]
ein Produkt linearer Funktionen von \(u,\penalty300  v,\penalty300  w\). Setzt man \(v = 0\) oder \(u = 0\), so erkennt man: den \(r\) charakteristischen Wurzeln \(u_1, \cdots u_r\) von \(\Phi(x)\) sind die \(r\) Wurzeln \(v_1, \cdots v_r\) von \(\Phi(y)\) in einer bestimmten Reihenfolge zugeordnet, und folglich auch den \(p\) Wurzeln \(u_1, \cdots u_p\) von \(g(u, x) = 0\) die \(p\) Wurzeln \(v_1, \cdots v_p\) von \(g(v, y) = 0\). Da ferner \(u_1, \cdots u_p\) verschieden sind, so zeigen die Formeln \Go{de-q-F99-8-2}{(2.)} und \Go{de-q-F99-8-3}{(3.)}, daß je zwei gleichen Wurzeln \(u_{\varkappa} = u_{\lambda}\) unter den \(n\) charakteristischen Wurzeln \(u_1, \cdots u_n\) von \(X\) gleiche Wurzeln \(v_{\varkappa} = v_{\lambda}\) von \(Y\) zugeordnet sind.

Ist \(l\) eine Konstante, so sind \(v_1 - lu_1, \cdots v_p - lu_p\) die Wurzeln der Gleichung \(g(w, y-lx) = 0\). Ist \(l\) nicht gleich einem der Brüche \(\frac{v_{\alpha} - v_{\beta}}{u_{\alpha} - u_{\beta}}\), so sind jene \(p\) Wurzeln alle verschieden, und folglich sind die Elementarteiler der charakteristischen Determinante der Matrix \(Z = Y - lX\) alle linear. Da \(X\) und \(Z\) vertauschbar sind, und \(Y = lX + Z\) eine Funktion von \(X\) und \(Z\) ist, so sind nach Satz I auch die Elementarteiler von \(|vE-Y|\) alle linear. Nach Satz II ist daher \(Y\) eine ganze Funktion von \(X\) (vergl. \textsc{Mol}. Satz 27).

Die Gleichung niedrigsten Grades, der \(x\) genügt, hat den Grad \(p\). Daher sind \(x^0,\penalty300  x^1,\penalty300  \cdots x^{p-1}\) linear unabhängig, jede ganze Funktion von \NFolio{F99}{522}\(x\) aber von diesen \(p\) abhängig. Die linearen Gleichungen \(xy - yx = 0\) zwischen den \(n\) Unbekannten \(y_1,\penalty300  y_2,\penalty300  \cdots y_n\) haben daher genau \(p\) unabhängige Lösungen. Die Matrix ihrer Koeffizienten \(S(x) - T(x)\) hat daher den Rang \(n-p\).

III. \emph{Sind für eine bestimmte Größe \(x\) einer \textsc{Dedekind}schen Gruppe die \(r + r' + r'' + \cdots\) Wurzeln der Gleichung \(\Pi\Phi(ue-x) = 0\) alle verschieden, so hat die Matrix \(S(x) - T(x)\) den Rang \(n - (r + r' + r'' + \cdots)\). Dann ist jede mit \(x\) vertauschbare Größe \(y\) eine ganze Funktion von \(x\), und es sind für jede solche Größe \(y\) die Elementarteiler von \(|vE - S(y)|\) alle linear.}

\Head{\SecMark{F99-s9}{§ 9}§ 9.}
Die Theorie der \textsc{Dedekind}schen Gruppen werde ich in den \Go{de-F99-s13}{§§ 13} bis \Go{de-F99-s16}{16} zu Ende führen. Jetzt kehre ich zur allgemeinen Theorie zurück. An Stelle der Basis \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots \varepsilon_n\) der Gruppe \((\varepsilon)\) kann man eine neue Basis durch eine lineare Substitution
\[\varepsilon_{\beta} = \sum\limits_{\alpha} c_{\alpha\beta} \bar{\varepsilon}_{\alpha} \tag{1.}\]
einführen, worin die Determinante der Matrix \(C = (c_{\alpha\beta})\) von Null verschieden ist. Ist dann\FA{q-F99-9-2}
\[\sum \varepsilon_{\alpha} x_{\alpha} = \sum \bar{\varepsilon}_{\alpha} \bar{x}_{\alpha}, \tag{2.}\]
so ist
\[\bar{x}_{\alpha} = \sum\limits_{\beta} c_{\alpha\beta} x_{\beta}. \tag{3.}\]
Die Größen \(\frac{\partial \Phi}{\partial x_{\alpha}},\penalty300  \xi_{\alpha},\penalty300  \chi_{\alpha},\penalty300  \sigma_{\alpha}\) sind den Grundzahlen \(\varepsilon_{\alpha}\) \emph{kogredient}, die Größen \(y_{\alpha}, z_{\alpha}\) sind den Koordinaten \(x_{\alpha}\) kogredient, den Grundzahlen \(\varepsilon_{\alpha}\) \emph{kontragredient}. Ferner ist\FA{q-F99-9-4}
\[\begin{aligned} S(x) &= C^{-1}\bar{S}(\bar{x})C, & T(x) &= C^{-1}\bar{T}(\bar{x})C, \\ R(\xi) &= C'\bar{R}(\bar{\xi})C, & R'(\xi) &= C'\bar{R}'(\bar{\xi})C. \end{aligned} \tag{4.}\]

Demnach sind die Exponenten und die Grade der Elementarteiler, worin die Determinanten der Matrizen \(R(\xi)\), \(S(x)\), \(T(x)\) zerfallen, \emph{Invarianten} der Gruppe. Dasselbe gilt aber für die Determinanten der von je \(2n\) Variabeln abhängenden Matrizen
\[S(x) + T(y) \; , \qquad R(\xi) + R'(\eta), \tag{5.}\]
insbesondere auch für die Elementarteiler der Determinante der Matrix der bilinearen Form \(uF(\xi,\penalty300  y,\penalty300  z) + vF(\xi,\penalty300  z,\penalty300  y)\) von \(y\) und \(z\)
\[uR(\xi) + vR'(\xi). \tag{6.}\]
Zur Erläuterung dieser Bemerkung betrachte ich einige Beispiele aus der Arbeit des Hrn. \textsc{Study}, \emph{Über Systeme von complexen Zahlen}, Göttinger Nachrichten 1889. Ist (\textsc{St}. IX)\NFolio{F99}{523}
\[R(\xi) = \left(\begin{array}{cccc} \xi_1 & \xi_2 & \xi_3 & \xi_4 \\ \xi_2 & \xi_4 & \xi_4 & 0 \\ \xi_3 & -\xi_4 & c\xi_4 & 0 \\ \xi_4 & 0 & 0 & 0 \end{array}\right), \tag{7.}\]
so sind jene Elementarteiler
\[\xi_4^3 \xi_4 (u+v)(u+v)\big((u-v)^2 + c(u+v)^2\big), \tag{8.}\]
worin der letzte Faktor für \(c = 0\) ein quadratischer Elementarteiler ist, sonst in zwei verschiedene lineare Elementarteiler zerfällt. Diese Formel zeigt, daß \(c\) eine (nicht numerische) Invariante der Gruppe ist.

Ist ferner (\textsc{St}. XIV)
\[R(\xi) = \left(\begin{array}{cccc} \xi_1 & \xi_2 & \xi_3 & \xi_4 \\ \xi_2 & 0 & \xi_4 & 0 \\ \xi_3 & -\xi_4 & 0 & 0 \\ \xi_4 & 0 & 0 & 0 \end{array}\right), \tag{9.}\]
so sind die Elementarteiler von \(|uR(\xi) + vR'(\xi)|\)
\[\xi_4^2 \xi_4^2 (u+v)(u+v)(u-v)(u-v), \tag{10.}\]
also wesentlich von den obigen (für \(c = 0\)) verschieden. Doch will ich hier auf die Klassifikation der Gruppen nicht näher eingehen.

Es ist möglich, daß die Größen \Go{de-q-F99-9-2}{(2.)} auch dann noch eine Gruppe \((\vartheta)\) bilden, wenn die Koordinaten gewissen linearen Relationen unterworfen werden. Dann wird \((\vartheta)\) eine Untergruppe von \((\varepsilon)\) genannt. Ihre Grundzahlen \(\vartheta_1,\penalty300  \vartheta_2,\penalty300  \cdots\) sind lineare Verbindungen der \(n\) Grundzahlen \(\varepsilon_{\alpha}\), und damit \((\vartheta)\) eine Gruppe sei, muß jedes der Produkte \(\vartheta_{\alpha} \vartheta_{\beta}\) eine lineare Verbindung der Größen \(\vartheta_1,\penalty300  \vartheta_2,\penalty300  \cdots\) sein.

Ist auch jedes der Produkte \(\varepsilon_{\alpha} \vartheta_{\beta}\) eine lineare Verbindung der Größen \(\vartheta_1,\penalty300  \vartheta_2,\penalty300  \cdots\), so heißt \((\vartheta)\) eine invariante Untergruppe\Fn{Ist \(\mathfrak{H}\) eine endliche Gruppe der Ordnung \(n\) und \(\mathfrak{G}\) eine Untergruppe der Ordnung \(\frac{n}{m}\), ist \(R\) ein Element von \(\mathfrak{H}\) und \(P\) ein Element von \(\mathfrak{G}\), so bilden die hyperkomplexen Größen \(\sum R\, x_R\) eine Gruppe \((\varepsilon)\) der Ordnung \(n\), und die Größen \(\sum P\, x_P\) eine Untergruppe \((\vartheta)\). Sie ist nicht etwa eine invariante Untergruppe von \((\varepsilon)\), wenn \(\mathfrak{G}\) eine solche von \(\mathfrak{H}\) ist. Ist aber \(\mathfrak{H} = \mathfrak{G} + \mathfrak{G}A + \mathfrak{G}B + \cdots\), so erhält man dann eine invariante Untergruppe der Ordnung \(n-m\) von \((\varepsilon)\), wenn man die Veränderlichkeit der \(n\) Koordinaten \(x_R\) durch die \(n\)\Sic{f538} Gleichungen \(\sum\limits_{P} x_P = 0\), \(\sum\limits_{P} x_{AP} = 0\), \(\sum\limits_{P} x_{BP} = 0, \cdots\) einschränkt. Die ihr komplementäre mit \((\varepsilon)\) homomorphe Gruppe \((\eta)\) steht zu der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{G}}\) in derselben Beziehung wie \((\varepsilon)\) zu \(\mathfrak{H}\).} von \((\varepsilon)\). Dann definieren die Formeln \Go{de-q-F99-1-2}{(2.)} \Go{de-F99-s1}{§ 1} auch dann noch eine Gruppe \((\eta)\), wenn man die \(n\) Grundzahlen \(\varepsilon_{\alpha}\) den linearen Relationen \(\vartheta_1 = 0,\penalty300  \vartheta_2 = 0,\penalty300  \cdots\) unterwirft, oder wenn man je zwei Größen von \((\varepsilon)\) als gleich mod. \((\vartheta)\) betrachtet, deren Differenz der Gruppe \((\vartheta)\) angehört. Sie wird die der invarianten Untergruppe \((\vartheta)\) \emph{komplementäre}, mit \((\varepsilon)\) \emph{homomorphe} Gruppe genannt (\emph{Begleitendes Zahlensystem} bei \textsc{Molien}).

\NFolio{F99}{524}Um dies einzusehen, transformiere man die Basis so, daß \(\vartheta_1,\penalty300  \vartheta_2,\penalty300  \cdots\) die Grundzahlen \(\varepsilon_{m+1}, \cdots \varepsilon_n\) werden. Dann wird die Untergruppe \((\vartheta)\) durch die \(m\) linearen Gleichungen \(x_1 = 0, \cdots x_m = 0\) zwischen den Koordinaten bestimmt. Damit \((\vartheta)\) eine Untergruppe sei, ist notwendig und hinreichend, daß \(a_{\alpha\beta\gamma} = 0\) ist, falls \(\alpha \leq m\), \(\beta > m\) und \(\gamma > m\) ist; damit \((\vartheta)\) eine invariante Untergruppe sei, daß \(a_{\alpha\beta\gamma} = 0\) ist, falls \(\alpha \leq m\) und auch nur eine der beiden Zahlen \(\beta\) oder \(\gamma > m\) ist (\textsc{Mol}. Satz 2). Dann definieren die Gleichungen \Go{de-q-F99-1-2}{(2.)} \Go{de-F99-s1}{§ 1} auch dann noch eine Gruppe, wenn \(\varepsilon_{m+1} = \cdots = \varepsilon_n = 0\) gesetzt wird. Denn in den Formeln \Go{de-q-F99-1-4}{(4.)} \Go{de-F99-s1}{§ 1} hängen \(x_1, \cdots x_m\) nur von \(y_1, \cdots y_m\) und \(z_1, \cdots z_m\) ab. In den beiden Matrizen \(S(x)\) und \(T(x)\) verschwinden daher alle Elemente, welche die ersten \(m\) Zeilen mit den letzten \(n-m\) Spalten gemeinsam haben. Demnach ist
\[S = \left(\begin{array}{cc} S_1 & 0 \\ S_{21} & S_2 \end{array}\right) \quad , \qquad T = \left(\begin{array}{cc} T_1 & 0 \\ T_{21} & T_2 \end{array}\right),\]
wo z. B. die Teilmatrix \(S_1\) nur die ersten \(m\) Zeilen und Spalten von \(S\) enthält. Aus \(S(y)S(z) = S(yz)\) folgt daher \(S_1(y)S_1(z) = S_1(yz)\), und da \(S_1(x) = x_1 E_1 + \cdots + x_m E_m\) nur von \(x_1, \cdots x_m\) abhängt, so definieren die Gleichungen
\[\varepsilon_{\beta} \varepsilon_{\gamma} = \mathop{\sum\nolimits_{1}^{m}}\limits_{\alpha} a_{\alpha\beta\gamma} \varepsilon_{\alpha} \qquad (\beta, \gamma = 1, 2, \cdots m)\]
eine \emph{Gruppe} \((\eta)\), die aus \((\varepsilon)\) hervorgeht, indem man \(\varepsilon_{m+1} = \cdots = \varepsilon_n = 0\) setzt. Weil \(|S| = |S_1||S_2|\) und \(|T| = |T_1||T_2|\) ist, so genügt \((\eta)\) auch den Bedingungen \Go{de-q-F99-3-1}{(1.)} \Go{de-F99-s3}{§ 3}. Ferner ist die Determinante der Gruppe \((\varepsilon)\) durch die Determinante jeder mit \((\varepsilon)\) homomorphen Gruppe \((\eta)\) teilbar, und dasselbe gilt von den mit \((\varepsilon)\) und \((\eta)\) antistrophen Gruppen.

Ist außerdem auch \(a_{\alpha\beta\gamma} = 0\), wenn \(\alpha > m\) und eine der beiden Zahlen \(\beta\) oder \(\gamma \leq m\) ist, so \emph{zerfällt} \((\varepsilon)\) in zwei Gruppen, deren jede sowohl eine invariante Untergruppe von \((\varepsilon)\) wie eine mit \((\varepsilon)\) homomorphe Gruppe ist.

\Head{\SecMark{F99-s10}{§ 10}§ 10.}
Sind \(m,\penalty300  m',\penalty300  m'',\penalty300  \cdots\) die Rangzahlen der \(k\) Matrizen \(R_{\chi},\penalty300  R_{\chi'},\penalty300  R_{\chi''},\penalty300  \cdots\), so hängt \(\Phi\) nur von den \(m\) unabhängigen unter den \(n\) linearen Funktionen \(\sum\limits_{\beta} r_{\alpha\beta}(\chi) x_{\beta}\) ab, \(\Phi'\) nur von den \(m'\) unabhängigen unter den Funktionen \(\sum\limits_{\beta} r_{\alpha\beta}(\chi') x_{\beta}\) usw., und diese \(m + m' + m'' + \cdots\) Variabeln sind alle unter einander unabhängig. Man kann daher die Grundzahlen so wählen, daß \(\Phi\) nur von \(x_1, \cdots x_m\) abhängt, \(\Phi'\) nur von \(x_{m+1}, \cdots x_{m+m'}\), usw. Dann hängt auch \(\chi(x^2) = \sum r_{\alpha\beta}(\chi) x_{\alpha} x_{\beta}\) nur von \(x_1, \cdots x_m\) ab. Daher ist \NFolio{F99}{525}\(r_{\alpha\beta}(\chi) = 0\), wenn \(\alpha\) oder \(\beta > m\) ist, und da \(R_{\chi}\) den Rang \(m\) hat, so ist die Determinante \(m\)\textsuperscript{ten} Grades
\[|r_{\varkappa\lambda}(\chi)| \qquad (\varkappa, \lambda = 1, 2 \cdots m)\]
von Null verschieden. Nach \Go{de-F99-s6}{§ 6} hängt ferner auch die trilineare Funktion
\[\chi(xyz) = \sum r_{\varkappa\alpha}(\chi) a_{\alpha\beta\gamma} x_{\varkappa} y_{\beta} z_{\gamma} = \sum r_{\varkappa\lambda}(\chi) a_{\lambda\beta\gamma} x_{\varkappa} y_{\beta} z_{\gamma}\]
nur von \(x_1,\penalty300  \cdots x_m,\penalty300  y_1,\penalty300  \cdots y_m,\penalty300  z_1,\penalty300  \cdots z_m\) ab. Ist daher \(\beta\) oder \(\gamma > m\), so ist \(\mathop{\sum\nolimits_{1}^{m}}\limits_{\lambda} r_{\varkappa\lambda}(\chi) a_{\lambda\beta\gamma} = 0\) und mithin \(a_{\lambda\beta\gamma} = 0\). Demnach entsprechen den \(k\) verschiedenen Primfaktoren von \(\Theta\) \(k\) mit \((\varepsilon)\) homomorphe Gruppen.

Oder noch einfacher: Alle Größen \(x\), deren Koordinaten den linearen Gleichungen \(\sum\limits_{\beta} r_{\alpha\beta}(\chi) x_{\beta} = 0\) genügen, bilden eine invariante Untergruppe \((\vartheta)\) von \((\varepsilon)\). Denn diese Gleichungen drücken aus, daß \(\chi(tx) = 0\) ist für jede Größe \(t\). Ist \(y\) eine beliebige Größe von \((\varepsilon)\), und ersetzt man \(t\) durch \(yt\) oder \(ty\), so erhält man \(\chi(t(xy)) = 0\) oder \(\chi(t(yx)) = 0\). Gehört also \(x\) dem Komplexe \((\vartheta)\) an, so gehören ihm auch \(xy\) und \(yx\) an. Folglich ist \((\vartheta)\) eine invariante Untergruppe von \((\varepsilon)\).

Eine Gruppe \((\varepsilon)\) der Ordnung \(r\)\Sic{f539} heißt \emph{einfach} (\textsc{Molien}: \emph{Ursprüngliches Zahlensystem}), wenn sie keine invariante Untergruppe hat (außer \((\varepsilon)\)), also wenn sie keine homomorphe Gruppe hat, deren Ordnung \(< n\) ist.

Nach der obigen Entwicklung darf die Determinante \(\Theta\) einer einfachen Gruppe keinen Primfaktor \(\Phi\) enthalten, dessen linearer Rang \(m < n\) ist. Nach Satz II, \Go{de-F99-s6}{§ 6} darf daher \(\Theta\) nicht zwei verschiedene Primfaktoren enthalten, muß also \(\Theta = \Phi^{s}\) eine Potenz einer Primfunktion und mithin \(\sigma = s\chi\) sein. Ferner muß der Rang \(m\) von \(\Phi\), also der Rang der Matrix \(R_{\sigma} = sR_{\chi}\) gleich \(m = n = rs\), also muß \((\varepsilon)\) eine \textsc{Dedekind}sche Gruppe sein.

Ist umgekehrt \(|R_{\sigma}|\) von Null verschieden, und \(\Theta = \Phi^{s}\) eine Potenz einer Primfunktion, so ist \((\varepsilon)\) eine einfache Gruppe, so ist sie nicht einer Gruppe \((\eta)\) homomorph, deren Ordnung \(n' < n\) ist (\textsc{Mol}. Satz 23). Denn die Determinante von \((\eta)\) ist ein Divisor von \(\Theta\), also gleich \(\Theta' = \Phi^{s'}\), und hat daher denselben Rang wie \(\Phi\), nämlich \(n\). Der Rang \(n\) von \(\Theta'\) kann aber nicht größer als die Ordnung \(n'\) von \((\eta)\) sein.

Da \(S(x)\) und \(T(y)\) vertauschbare Matrizen sind, so zerfällt die Determinante (\emph{Gr.} \Go{de-F92-s10}{§ 10}, \Go{de-q-F92-10-1}{(1.)})
\[|uS(x) + vT(y) + wE|\]
in ein Produkt linearer Funktionen von \(u,\penalty300  v,\penalty300  w\). Ist \(uu_1 + vv_1 + w\) einer davon, so erkennt man, indem man \(v = 0\) (\(u = 0\)) setzt, daß \(u_1\) (\(v_1\)) eine charakteristische Wurzel von \(\Phi(x)\) (\(\Phi(y)\)) ist. Betrachtet \NFolio{F99}{526}man \(y\) als konstant, \(x\) aber als variabel, so ist \(\Phi(ux + we)\) als Funktion von \(w\) irreduzibel, also auch \(\Phi(ux + (vv_1 + w)e)\). Mit dieser Funktion hat die Determinante den Faktor \(uu_1 + vv_1 + w\) gemeinsam, also alle \(r\) Faktoren \(uu_{\alpha} + vv_1 + w\). Betrachtet man dann \(x\) als konstant und \(y\) als variabel, so erkennt man, daß die Determinante jeden der \(r^2\) Faktoren
\[uu_{\alpha} + vv_{\beta} + w \qquad (\alpha, \beta = 1, 2, \cdots r)\]
und jeden gleich oft enthält. Mithin ist
\[|uS(x) + vT(y) + wE| = \big(\Pi(uu_{\alpha} + vv_{\beta} + w)\big)^{c}\]
und demnach \(s = rc\). Speziell ist (\emph{Gr.} \Go{de-F92-s10}{§ 10}, \Go{de-q-F92-10-8}{(8.)})\FA{q-F99-10-1}
\[|S(x) - T(x) + wE| = w^{s} \mathop{\Pi}\limits_{\beta > \alpha} \big(w^2 - (u_{\beta} - u_{\alpha})^2\big)^{c}. \tag{1.}\]

Die Elementarteiler der charakteristischen Determinanten der beiden vertauschbaren Matrizen \(S(x)\) und \(T(x)\) sind alle linear. Nach Satz I, \Go{de-F99-s8}{§ 8} sind es also auch die Elementarteiler der Determinante \Go{de-q-F99-10-1}{(1.)}, und insbesondere die \(s\) für \(w = 0\) verschwindenden. Folglich hat die Matrix \(S(x) - T(x)\) den Rang \(n-s\).

Nach Satz III, \Go{de-F99-s8}{§ 8} hat sie aber den Rang \(n-r\). Daher ist (\textsc{Mol}. Satz 29)
\[r = s \quad , \qquad m = n = r^2, \tag{2.}\]
mithin \(c = 1\) und\FA{q-F99-10-3}
\[|uS(x) + vT(y) + wE| = \mathop{\Pi_{1}^{r}}\limits_{\alpha,\beta} (uu_{\alpha} + vv_{\beta} + w). \tag{3.}\]

\emph{Die Determinante einer einfachen Gruppe ist eine Potenz einer Primfunktion, deren Exponent gleich dem Grade der Primfunktion ist. Der lineare Rang dieser Funktion, welcher mit der Ordnung der Gruppe übereinstimmt, ist gleich dem Quadrate ihres Grades.}

\Head{\SecMark{F99-s11}{§ 11}§ 11.}
Sind für eine bestimmte Größe \(h\) der einfachen Gruppe \((\varepsilon)\) der Ordnung \(n = r^2\) die \(r\) Wurzeln der Gleichung \(\Phi(ue-h) = 0\) alle verschieden, und ist \(a\) eine bestimmte dieser \(r\) Wurzeln, so hat die Determinante \(|S(ue-h)|\) lauter lineare Elementarteiler, und folglich die Matrix \(S(ae-h)\) den Rang \(n-r\). Daher haben (\textsc{Mol}. § 8) die linearen Gleichungen \((ae-h)t = 0\) zwischen den Koordinaten \(t_1, \cdots t_n\) der unbekannten Größe \(t\) genau \(r\) unabhängige Lösungen, \(t = t^{(1)},\penalty300  t^{(2)},\penalty300  \cdots t^{(r)}\).

Ist \(x\) eine variable Größe, so ist auch \(t^{(\varkappa)} x\) eine Lösung, und mithin ist
\[t^{(\varkappa)} x = \sum\limits_{\lambda} x_{\varkappa\lambda} t^{(\lambda)}.\] \NFolio{F99}{527}Da die \(r\) Lösungen \(t^{(\lambda)}\) unabhängig sind, so sind die Größen \(x_{\varkappa\lambda} = f_{\varkappa\lambda}(x)\) lineare Funktionen der Koordinaten \(x_1, \cdots x_n\). Sind \(y\) und \(z\) zwei andere Größen, und setzt man \(y_{\varkappa\lambda} = f_{\varkappa\lambda}(y)\), \(z_{\varkappa\lambda} = f_{\varkappa\lambda}(z)\), so ist auch
\[t^{(\varkappa)} y = \sum\limits_{\lambda} y_{\varkappa\lambda} t^{(\lambda)} \quad , \qquad t^{(\varkappa)} z = \sum\limits_{\lambda} z_{\varkappa\lambda} t^{(\lambda)}\]
und mithin
\[t^{(\varkappa)} yz = \sum\limits_{\mu} y_{\varkappa\mu} t^{(\mu)} z = \sum\limits_{\lambda,\mu} y_{\varkappa\mu} z_{\mu\lambda} t^{(\lambda)}.\]
Ist also \(x = yz\), so ist\FA{q-F99-11-1}
\[x_{\varkappa\lambda} = \sum\limits_{\mu} y_{\varkappa\mu} z_{\mu\lambda}. \tag{1.}\]
Unter den \(n = r^2\) linearen Funktionen \(x_{\varkappa\lambda} = f_{\varkappa\lambda}(x)\) seien \(m\) unabhängig. Ist dann \(x = yz\), so hängen diese \(m\) Verbindungen von \(x_1, \cdots x_n\) nach \Go{de-q-F99-11-1}{(1.)} von den nämlichen \(m\) Verbindungen von \(y_1, \cdots y_n\) und denen von \(z_1, \cdots z_n\) ab. Folglich hat \((\varepsilon)\) eine homomorphe Gruppe der Ordnung \(m\). Da aber \((\varepsilon)\) einfach ist, so ist \(m = n = r^2\), und mithin kann man \(r^2\) neue Grundzahlen \(\varepsilon_{\varkappa\lambda}\) einführen, so daß
\[\sum \varepsilon_{\alpha} x_{\alpha} = \sum \varepsilon_{\varkappa\lambda} x_{\varkappa\lambda}\]
wird. Für diese gehen die Formeln \Go{de-q-F99-1-4}{(4.)} \Go{de-F99-s1}{§ 1} in \Go{de-q-F99-11-1}{(1.)} und die Relationen \Go{de-q-F99-1-2}{(2.)} \Go{de-F99-s1}{§ 1} in
\[\varepsilon_{\alpha\beta} \varepsilon_{\beta\gamma} = \varepsilon_{\alpha\gamma} \quad , \qquad \varepsilon_{\alpha\delta} \varepsilon_{\beta\gamma} = 0 \qquad (\beta \gtrless \delta) \tag{2.}\]
über.

Den \(k\) verschiedenen Primfaktoren von \(\Theta\) entsprechen, wie am Anfang des \Go{de-F99-s10}{§ 10} gezeigt ist, \(k\) mit \((\varepsilon)\) homomorphe Gruppen. Die erste hat die Ordnung \(m\), ihre Determinante ist ein Teiler von \(\Theta\) und hängt nur von \(x_1, \cdots x_m\) ab. Da \(\Phi',\penalty300  \Phi'',\penalty300  \cdots\) von \(x_1, \cdots x_m\) unabhängig sind, so ist ihre Determinante eine Potenz von \(\Phi\), hat also, ebenso wie \(\Phi\), den linearen Rang \(m\). Weil ihre Ordnung ebenfalls gleich \(m\) ist, so ist sie nach \Go{de-F99-s10}{§ 10} eine einfache Gruppe. Folglich ist ihre Determinante gleich \(\Phi^{r}\), und der Rang von \(\Phi\) ist \(m = r^2\).

I. \emph{Der lineare Rang jedes Primfaktors der Gruppendeterminante ist gleich dem Quadrate seines Grades.}

Ich bezeichne jetzt die \(k\) verschiedenen Funktionen \(\Phi\) mit \(\Phi_1,\penalty300  \Phi_2,\penalty300  \cdots \Phi_k\). In der Gruppendeterminante \(S\) verschwinden alle Elemente \(s_{\alpha\beta}\), welche die ersten \(m_1\) Zeilen mit den letzten \(n - m_1\) Spalten gemeinsam haben, ebenso alle Elemente, welche die folgenden \(m_2\) Zeilen mit den ersten \(m_1\) und den letzten \(n - m_1 - m_2\) Spalten gemeinsam haben, ferner die, welche die folgenden \(m_3\) Zeilen mit den ersten \(m_1 + m_2\) und den letzten \(n - m_1 - m_2 - m_3\) Spalten gemeinsam haben usw., während über die letzten \(n - m_1 - \cdots - m_k\) Zeilen nichts bekannt ist. Dasselbe gilt von der antistrophen Matrix \(T\), also auch von \(uS(x) + vT(y) + wE\). Bilden die \NFolio{F99}{528}ersten \(m_1\) Zeilen und Spalten von \(S\) (\(T\)) die Matrix \(S_1\) (\(T_1\)), die folgenden \(m_2\) Zeilen und Spalten die Matrix \(S_2\) (\(T_2\)), \(\cdots\), so sei
\[U = \left(\begin{array}{cccc} S_1 & 0 & \cdots & 0 \\ 0 & S_2 & \cdots & 0 \\ . & . & \cdots & . \\ 0 & 0 & \cdots & S_k \end{array}\right) \quad , \qquad V = \left(\begin{array}{cccc} T_1 & 0 & \cdots & 0 \\ 0 & T_2 & \cdots & 0 \\ . & . & \cdots & . \\ 0 & 0 & \cdots & T_k \end{array}\right).\]
Dann ist
\[S = \left(\begin{array}{cc} U & 0 \\ U_0 & S_0 \end{array}\right) \quad , \qquad T = \left(\begin{array}{cc} V & 0 \\ V_0 & T_0 \end{array}\right).\]
Daraus ergibt sich der Satz von \textsc{Molien}:

II. \emph{Jede Gruppe ist einer \textsc{Dedekind}schen Gruppe homomorph, deren Determinante jeden Primfaktor ihrer Determinante \(\Theta\) enthält, und deren Ordnung gleich dem linearen Range von \(\Theta\) ist.}

Dieser Rang \(m\) ist gleich dem Range der quadratischen Form \(\sigma(x^2) = \sum p_{\alpha\beta} x_{\alpha} x_{\beta}\), und um jene Gruppe zu erhalten, braucht man nur die \(m\) unabhängigen unter den \(n\) Funktionen \(\sum\limits_{\beta} p_{\alpha\beta} x_{\beta}\) als neue Variable einzuführen; also in der Formel \Go{de-q-F99-9-4}{(4.)} \Go{de-F99-s9}{§ 9} die Substitution \(C\) so zu wählen, daß sie die Form \(\sigma(x^2)\) in eine Funktion von \(m\) Variabeln, etwa in eine Summe von \(m\) Quadraten transformiert. Es ist mir aber nicht gelungen, diesen Satz direkt, d. h. ohne Benutzung der Primfunktionen \(\Phi_{\varkappa}\), zu beweisen.

Ferner ist
\[|S| = |S_1| \cdots |S_k||S_0| \quad , \qquad |T| = |T_1| \cdots |T_k||T_0|\]
und
\[|uS(x) + vT(y) + wE| = |uS_1 + vT_1 + wE_1| \cdots |uS_k + vT_k + wE_k||uS_0 + vT_0 + wE_0|.\]
Da \(S_{\varkappa}\) die Matrix einer einfachen Gruppe ist, so ist nach \Go{de-q-F99-10-3}{(3.)} \Go{de-F99-s10}{§ 10}
\[\Psi_{\varkappa} = |uS_{\varkappa}(x) + vT_{\varkappa}(y) + wE_{\varkappa}| = \Pi(uu_{\alpha} + vv_{\beta} + w),\]
wo \(u_1, \cdots u_r\) die charakteristischen Wurzeln von \(\Phi_{\varkappa}(x)\) sind, \(v_1, \cdots v_r\) die von \(\Phi_{\varkappa}(y)\). Diese Resultate bleiben unverändert, wenn die Grundzahlen von \((\varepsilon)\) nicht in der oben beschriebenen Weise, sondern beliebig gewählt werden.

Auch \(\Psi_0 = |uS_0(x) + vT_0(y) + wE_0|\) zerfällt in lineare Faktoren \(uu_0 + vv_0 + w\). Hier ist \(u_0\) eine charakteristische Wurzel eines Primfaktors \(\Phi_{\varkappa}(x)\) und \(v_0\) eine solche eines Primfaktors \(\Phi_{\lambda}(y)\). Aus der Irreduzibilität von \(\Phi_{\varkappa}(ue-x)\) und \(\Phi_{\lambda}(ve-y)\) folgt dann, daß \(\Psi_0\) auch alle \(r_{\varkappa} r_{\lambda}\) Faktoren des Produktes \(\Pi(uu_{\alpha} + vv_{\beta} + w)\) enthält, worin \(u_{\alpha}\) die \(r_{\varkappa}\) charakteristischen Wurzeln von \(\Phi_{\varkappa}(x)\) und \(v_{\beta}\) die \(r_{\lambda}\) von \(\Phi_{\lambda}(y)\) durchläuft. Ist \(\varkappa = \lambda\), so tritt also der Faktor \(\Psi_{\varkappa}\) wiederholt auf. Wie das Beispiel des \Go{de-F99-s3}{§ 3} zeigt, kann aber auch \(\varkappa\) von \(\lambda\) verschieden sein.

\NFolio{F99}{529}Wählt man für \(x\) eine invariante Größe, so sind die \(r_{\varkappa}\) Größen \(u_{\alpha}\) nach \Go{de-q-F99-4-12}{(12.)} \Go{de-F99-s4}{§ 4} alle gleich \(\frac{1}{r_{\varkappa}} \chi^{(\varkappa)}(x)\). Die Formeln \Go{de-q-F99-8-2}{(2.)} und \Go{de-q-F99-8-3}{(3.)} \Go{de-F99-s8}{§ 8} zeigen aber, daß dann der Wurzel \(v_{\beta}\) die Wurzel \(\frac{1}{r_{\lambda}} \chi^{(\lambda)}(x)\) und nur diese zugeordnet ist. Demnach kann \(\varkappa\) nur dann von \(\lambda\) verschieden sein, wenn für eine invariante Größe \(x\)\FA{q-F99-11-1b}
\[\frac{1}{r_{\varkappa}} \chi^{(\varkappa)}(x) = \frac{1}{r_{\lambda}} \chi^{(\lambda)}(x) \qquad (S_x = T_x) \tag{1.}\]
ist.

Nun sei \(w = 0\), \(u = v = 1\) und
\[\Psi_{\varkappa\lambda}(x, y) = \Pi(u_{\alpha} + v_{\beta}), \tag{2.}\]
wo \(u_{\alpha}\) die \(r_{\varkappa}\) charakteristischen Wurzeln von \(\Phi_{\varkappa}(x)\) durchläuft, und \(v_{\beta}\) die \(r_{\lambda}\) von \(\Phi_{\lambda}(y)\). Dann ist \(\Psi_{\varkappa\lambda}\) eine irreduzibele Funktion von \(x_1,\penalty300  \cdots x_n,\penalty300  y_1,\penalty300  \cdots y_n\), in bezug auf jene vom Grade \(r_{\varkappa}\)\Sic{f540}, in bezug auf diese vom Grade \(r_{\lambda}\)\Sic{f541}, und es ist
\[\Psi(x, y) = |S(x) + T(y)| = \Pi\big(\Psi_{\varkappa\lambda}(x, y)\big)^{c_{\varkappa\lambda}}, \tag{3.}\]
wo die ganze Zahl \(c_{\lambda\lambda} > 0\), aber \(c_{\varkappa\lambda} \geq 0\) ist, und nur unter der Bedingung \Go{de-q-F99-11-1b}{(1.)} \(c_{\varkappa\lambda} > 0\) sein kann. Da
\[\Psi_{\varkappa\lambda}(x, 0) = \Phi_{\varkappa}(x)^{r_{\lambda}} \quad , \qquad \Psi_{\varkappa\lambda}(0, y) = \Phi_{\lambda}(y)^{r_{\varkappa}}\]
ist, so ergeben sich für die in den Zerlegungen
\[|S(x)| = \Pi\Phi_{\lambda}(x)^{s_{\lambda}} \quad , \qquad |T(x)| = \Pi\Phi_{\lambda}(x)^{t_{\lambda}} \tag{4.}\]
auftretenden Exponenten die Ausdrücke\FA{q-F99-11-5}
\[\begin{aligned} s_{\lambda} &= c_{\lambda 1} r_1 + c_{\lambda 2} r_2 + \cdots + c_{\lambda k} r_k, \\ t_{\lambda} &= c_{1\lambda} r_1 + c_{2\lambda} r_2 + \cdots + c_{k\lambda} r_k, \end{aligned} \tag{5.}\]
so daß stets\FA{q-F99-11-6}
\[s_{\lambda} \geq r_{\lambda} \quad , \qquad t_{\lambda} \geq r_{\lambda} \tag{6.}\]
ist. Die beiden Funktionen \(|S(x)|\) und \(|T(x)|\) haben denselben linearen Rang\FA{q-F99-11-7}
\[m = r_1^2 + r_2^2 + \cdots + r_k^2, \tag{7.}\]
dieser ist gleich dem Range der Matrix \(R_{\sigma}\) und dem von \(R_{\tau}\) und gleich der Summe der Rangzahlen der \(k\) Matrizen \(R(\chi^{(\varkappa)})\) oder der \(k\) Primfunktionen \(\Phi_{\varkappa}(x)\). Dagegen ist die Ordnung der Gruppe \((\varepsilon)\)\FA{q-F99-11-8}
\[n = r_1 s_1 + \cdots + r_k s_k = r_1 t_1 + \cdots + r_k t_k = \sum c_{\varkappa\lambda} r_{\varkappa} r_{\lambda}, \tag{8.}\]
wo \(r_{\varkappa} r_{\lambda}\), falls \(\varkappa\) von \(\lambda\) verschieden ist, den Koeffizienten \(c_{\varkappa\lambda} + c_{\lambda\varkappa}\) hat.

\NFolio{F99}{530}\Head{\SecMark{F99-s13}{§ 13}§ 13.}
Ich nehme jetzt die in den \Go{de-F99-s7}{§§ 7} und \Go{de-F99-s8}{8} begonnene Theorie der \textsc{Dedekind}schen Gruppen wieder auf. Für eine solche ist \(m = n\), also nach \Go{de-q-F99-11-6}{(6.)}, \Go{de-q-F99-11-7}{(7.)} und \Go{de-q-F99-11-8}{(8.)} \Go{de-f-F99-529}{§ 12} \(s_{\varkappa} = t_{\varkappa} = r_{\varkappa}\).

I. \emph{Der Exponent der in der Determinante einer \textsc{Dedekind}schen Gruppe aufgehenden Potenz einer Primfunktion ist dem Grade dieser Funktion gleich.}

Die Gruppe \((\varepsilon)\) zerfällt in \(k\) einfache Gruppen der Ordnungen \(r^2,\penalty300  r'^2,\penalty300  \cdots\), in jeder derselben zerfällt \(S(x)\) in \(r\) identische Matrizen \(r\)\textsuperscript{ten} Grades, und die \(r^2\) Elemente \(x_{\varkappa\lambda}\) einer solchen Matrix sind unter einander und von den Variabeln der anderen einfachen Gruppen unabhängig. In meiner Arbeit \emph{Über die Darstellung der endlichen Gruppen durch lineare Substitutionen} II., Sitzungsberichte 1899, \Go{de-F96-s5}{§ 5}, habe ich daraus den Satz abgeleitet:

II. \emph{Sind \(a\) und \(b\) zwei bestimmte Größen einer \textsc{Dedekind}schen Gruppe, und stimmen die elementaren Invarianten der beiden Matrizen \(S(ue-a)\) und \(S(ue-b)\) überein, so gibt es in der Gruppe eine Größe \(c\), wofür \(|S(c)|\) von Null verschieden ist, und die der Bedingung \(c^{-1}ac = b\) genügt.}

Die Determinante einer \textsc{Dedekind}schen Gruppe ist
\[\Theta(x) = |S(x)| = |T(x)| = \Pi\Phi^{r}, \tag{1.}\]
ihre Spur ist
\[\sigma = \tau = r\chi + r'\chi' + r''\chi'' + \cdots = \sum r\chi, \tag{2.}\]
demnach ist auch\FA{q-F99-13-3}
\[P = R_{\sigma} = rR_{\chi} + r'R_{\chi'} + r''R_{\chi''} + \cdots = \sum rR_{\chi}. \tag{3.}\]

Die Matrix \(R_{\chi}\) hat den Rang \(r^2\), die Matrix \(r'R_{\chi'} + r''R_{\chi''} + \cdots = P - rR_{\chi}\) nach Satz II, \Go{de-F99-s6}{§ 6} den Rang \(r'^2 + r''^2 + \cdots = n - r^2\). Die Determinante \(|uP - rR_{\chi}|\) verschwindet daher für \(u = 0\) mindestens von der Ordnung \(n - r^2\), für \(u = 1\) mindestens von der Ordnung \(r^2\), und da sie nicht für mehr als \(r\)\Sic{f542} Werte verschwindet, so ist nicht nur
\[|uP - rR_{\chi}| = |P|\, u^{n-r^2} (u-1)^{r^2}, \tag{4.}\]
sondern es sind auch die Elementarteiler dieser Determinante alle linear (weil sie sonst für \(u = 0\) oder 1 von höherer Ordnung verschwinden würde). Folglich genügt die Matrix \(H = rP^{-1}R_{\chi}\) der Gleichung \(H^2 = H\), also ist\FA{q-F99-13-5}
\[R_{\chi} P^{-1} R_{\chi} = \frac{1}{r} R_{\chi}. \tag{5.}\]
Fügt man daher in \Go{de-q-F99-13-3}{(3.)} links den Faktor \(R_{\chi} P^{-1}\) hinzu, so erhält man
\[0 = r'(R_{\chi} P^{-1}) R_{\chi'} + r''(R_{\chi} P^{-1}) R_{\chi''} + \cdots,\]
und mithin ist nach \Go{de-q-F99-6-4}{(4.)} \Go{de-F99-s6}{§ 6}
\[R_{\chi} P^{-1} R_{\chi'} = 0. \tag{6.}\] \NFolio{F99}{531}Bestehen zwischen \(\xi_1, \cdots \xi_n\) und \(x_1, \cdots x_n\) die Gleichungen
\[\xi_{\alpha} = \sum\limits_{\beta} p_{\alpha\beta} x_{\beta}, \tag{7.}\]
so nenne ich den Parameter \(\xi\) und die Größe \(r\)\Sic{f543} \emph{konjugiert}. Dann ist
\[R_{\xi} = S'_x P = P T_x \quad , \qquad R'_{\xi} = P S_x = T'_x P. \tag{8.}\]
Ist also \(R_{\xi} = R'_{\xi}\), so ist \(S_x = T_x\), einem symmetrischen Parameter ist eine invariante Größe konjugiert und umgekehrt.

Die dem \emph{charakteristischen Parameter} \(\xi = \chi\) konjugierte invariante Größe \(x = h\) nenne ich eine für die Primfunktion \(\Phi\) \emph{charakteristische Größe}. Dann ist
\[\chi_{\alpha} = \sum\limits_{\beta} p_{\alpha\beta} h_{\beta} \tag{9.}\]
und\FA{q-F99-13-10}
\[R_{\chi} = P S_h = P T_h. \tag{10.}\]
Aus \Go{de-q-F99-13-5}{(5.)} und \Go{de-q-F99-13-10}{(10.)} folgt \(\frac{1}{r} S(h) = S(h)^2 = S(h^2)\) und \(0 = S(h)S(h') = S(hh')\), also (\emph{Gr.} \Go{de-F92-s5}{§ 5} \Go{de-q-F92-5-9}{(9.)})\FA{q-F99-13-11}
\[h^2 = \frac{1}{r} h \quad , \qquad hh' = 0 \tag{11.}\]
und aus \Go{de-q-F99-13-3}{(3.)}\FA{q-F99-13-12}
\[e = rh + r'h' + r''h'' + \cdots = \sum rh, \tag{12.}\]
so daß der Parameter \(\sigma\) und die Haupteinheit \(e\) konjugiert sind. Ferner ist
\[r R_{\chi} S_h = R_{\chi} \quad , \qquad r \sum\limits_{\lambda} r_{\alpha\lambda}(\chi) s_{\lambda\beta}(h) = r_{\alpha\beta}(\chi).\]
Multipliziert man mit \(e_{\alpha} e_{\beta}\) und summiert nach \(\alpha\) und \(\beta\), so erhält man (vergl. \textsc{Ded}. \Go{de-q-F99-13-13}{(13.)})\FA{q-F99-13-13}
\[\sum\limits_{\alpha} \chi_{\alpha} h_{\alpha} = 1 \quad , \qquad \sum \chi'_{\alpha} h_{\alpha} = 0, \tag{13.}\]
oder wenn man
\[h(\xi) = h_1 \xi_1 + \cdots + h_n \xi_n\]
setzt,
\[\chi(h) = h(\chi) = 1 \quad , \qquad \chi(h') = h(\chi') = 0 \tag{14.}\]
oder endlich, wenn \(P^{-1} = Q = (q_{\alpha\beta})\) ist,
\[\sum p_{\alpha\beta} h_{\alpha} h_{\beta} = \sum q_{\alpha\beta} \chi_{\alpha} \chi_{\beta} = 1 \; , \qquad \sum p_{\alpha\beta} h_{\alpha} h'_{\beta} = \sum q_{\alpha\beta} \chi_{\alpha} \chi'_{\beta} = 0. \tag{15.}\]

\Head{\SecMark{F99-s14}{§ 14}§ 14.}
Seien \(u_1, \cdots u_r\) die charakteristischen Wurzeln von \(\Phi(x)\), \(v_1, \cdots v_r\) die von \(\Phi(y)\). Ist dann \(g(u, v)\) eine ganze Funktion von \(u\) und \(v\), so sind nach \Go{de-f-F99-529}{§ 12} die \(n\) charakteristischen Wurzeln der Matrix \(g(S_x, T_y)\) \NFolio{F99}{532}die \(r^2\) Größen \(g(u_{\alpha}, v_{\beta})\) und die \(r'^2,\penalty300  r''^2,\penalty300  \cdots\) Größen, die aus \(\Phi', \Phi''\) in der nämlichen Weise erhalten werden.

Ist \(x\) eine invariante Größe, so ist nach dem Satze des \Go{de-F99-s4}{§ 4} \(u_1 = \cdots = u_r = \frac{1}{r} \chi(x) = c\). Nach \Go{de-q-F99-13-13}{(13.)} \Go{de-F99-s13}{§ 13} ist daher die charakteristische Determinante von \(S_h = T_h\) gleich \(\left(u - \frac{1}{r}\right)^{r^2} u^{n-r^2}\), und die charakteristischen Wurzeln von \((S(x) - cE)\,T(h) = S((x-ce)h)\) sind alle Null. Mithin verschwindet eine Potenz dieser Matrix. Da sie aber mit jeder Gruppenmatrix \(S(y)\) vertauschbar ist, so sind nach Satz III, \Go{de-F99-s8}{§ 8} die Elementarteiler ihrer charakteristischen Determinante alle linear. Daher verschwindet die erste Potenz, und mithin ist
\[xh = ch = h \frac{1}{r} \chi(x). \tag{1.}\]
Multipliziert man also \Go{de-q-F99-13-12}{(12.)} \Go{de-F99-s13}{§ 13} mit \(x\), so erhält man\FA{q-F99-14-2}
\[x = rch + r'c'h' + r''c''h'' + \cdots = h\chi(x) + h'\chi'(x) + h''\chi''(x) + \cdots, \tag{2.}\]
wo die Koeffizienten \(rc = \chi(x)\), \(r'c' = \chi'(x), \cdots\) gewöhnliche Größen sind.

Die \(k\) Größen \(h,\penalty300  h',\penalty300  h'',\penalty300  \cdots\), die nach \Go{de-q-F99-6-5}{(5.)} \Go{de-F99-s6}{§ 6} oder nach \Go{de-q-F99-13-11}{(11.)} \Go{de-F99-s13}{§ 13} voneinander linear unabhängig sind, bilden also ein vollständiges System von Lösungen der linearen Gleichungen \(S(x) = T(x)\). Unter den \(n^2\) Gleichungen \(s_{\alpha\beta}(x) = t_{\alpha\beta}(x)\) sind demnach \(n-k\) unabhängige. Wenn nun die Größe \(x\) außerdem den Gleichungen \(\chi(x) = \chi'(x) = \cdots = 0\) genügt, so ist nach \Go{de-q-F99-14-2}{(2.)} \(x = 0\).

Dies kann man auch so einsehen: Ist \(xy = yx\), so ist nach \Go{de-q-F99-4-11}{(11.)} \Go{de-F99-s4}{§ 4} \(r\chi(xy) = \chi(x)\chi(y)\). Ist also \(\chi(x) = 0\), so ist auch \(\chi(xy) = 0\) oder \(\sum\limits_{\beta} r_{\alpha\beta}(\chi) x_{\beta} = 0\). Gilt dies auch für \(\chi',\penalty300  \chi'',\penalty300  \cdots\), so ergeben sich \(r^2 + r'^2 + \cdots = n\) unabhängige lineare Gleichungen, und mithin ist \(x_{\beta} = 0\).

I. \emph{Unter den \(n^2\) linearen Funktionen \(s_{\alpha\beta}(x) - t_{\alpha\beta}(x)\) der \(n\) Variabeln \(x_1, \cdots x_n\) sind \(n-k\) unabhängige. Sie bilden zusammen mit den \(k\) Funktionen \(\chi(x),\penalty300  \chi'(x),\penalty300  \cdots\) \(n\) unabhängige Funktionen. Die \(k\) charakteristischen Größen \(h,\penalty300  h',\penalty300  \cdots\) bilden ein vollständiges System unabhängiger Lösungen der Gleichungen \(s_{\alpha\beta}(x) = t_{\alpha\beta}(x)\).}

II. \emph{Unter den linearen Funktionen \(r_{\alpha\beta}(\xi) - r_{\beta\alpha}(\xi)\) der \(n\) Variabeln \(\xi_1, \cdots \xi_n\) sind \(n-k\) unabhängige. Sie bilden zusammen mit den \(k\) Funktionen \(h(\xi),\penalty300  h'(\xi),\penalty300  \cdots\) \(n\) unabhängige Funktionen. Die \(k\) charakteristischen Parameter \(\chi,\penalty300  \chi',\penalty300  \cdots\) bilden ein vollständiges System unabhängiger Lösungen der Gleichungen \(r_{\alpha\beta}(\xi) = r_{\beta\alpha}(\xi)\).}

Ein spezieller Fall dieser Sätze ist das elegante Kriterium, das Hr. \textsc{Molien} in Satz 9 und 10, \Go{de-F99-s3}{§ 3} für die Einfachheit einer Gruppe \NFolio{F99}{533}angibt. Jede einfache Gruppe ist nach \Go{de-F99-s10}{§ 10} eine \textsc{Dedekind}sche, und damit eine solche einfach sei, ist notwendig und hinreichend, daß \(k = 1\) ist.

III. \emph{Damit eine Gruppe einfach sei, ist notwendig und hinreichend, daß die Determinante \(n\)\textsuperscript{ten} Grades \(|\sum\limits_{\varkappa} \sigma_{\varkappa} a_{\varkappa\alpha\beta}|\) von Null verschieden ist, und daß \(\xi_{\varkappa} = \sigma_{\varkappa}\) die einzige Lösung der linearen Gleichungen}
\[\sum\limits_{\varkappa} (a_{\varkappa\alpha\beta} - a_{\varkappa\beta\alpha}) \xi_{\varkappa} = 0\]
\emph{ist.}

Oder auch:

IV. \emph{Damit eine Gruppe einfach sei, ist notwendig und hinreichend, daß die Determinante \(n\)\textsuperscript{ten} Grades \(|\sum\limits_{\varkappa} \sigma_{\varkappa} a_{\varkappa\alpha\beta}|\) von Null verschieden ist, und daß \(x_{\lambda} = e_{\lambda}\) die einzige Lösung der linearen Gleichungen}
\[\sum\limits_{\lambda} (a_{\alpha\lambda\beta} - a_{\alpha\beta\lambda}) x_{\lambda} = 0\]
\emph{ist.}

Daß hier jeder Satz in zwei verschiedenen Gestalten erscheint, hat seinen Grund darin, daß für die Gruppe selbst zwei \emph{konjugierte} Formen neben einander gestellt werden können. Sind den Parametern \(\xi,\penalty300  \eta,\penalty300  \zeta\) die Größen \(x,\penalty300  y,\penalty300  z\) konjugiert, so sei
\[F(\xi, y, z) = G(x, \eta, \zeta) = \sum b_{\alpha\beta\gamma} x_{\alpha} \eta_{\beta} \zeta_{\gamma}.\]
Dann ist
\[a_{\alpha\beta\gamma} = \sum\limits_{\lambda} b_{\beta\lambda\alpha} p_{\lambda\gamma} = \sum\limits_{\lambda} b_{\gamma\alpha\lambda} p_{\lambda\beta}. \tag{3.}\]
Durch diese Transformation geht also die Gruppe \((\varepsilon)\) in eine äquivalente Gruppe \((\bar{\varepsilon})\) über, die \emph{konjugierte} Gruppe. Bedient man sich für diese der Bezeichnungen \Go{de-q-F99-9-4}{(4.)} \Go{de-F99-s9}{§ 9}, so ergibt sich, falls in jenen Formeln \(C = P\) gesetzt wird,
\[R_x = \bar{T}_x P \; , \qquad R'_x = \bar{S}_x P \; , \qquad S_x = \bar{R}'_x P \; , \qquad T_x = \bar{R}_x P. \tag{4.}\]

Ferner ist \(\bar{\sigma}_{\alpha} = e_{\alpha}\). Ebenso, wie \(\bar{a}_{\alpha\beta\gamma} = b_{\alpha\beta\gamma}\) gesetzt ist, werde \(\bar{p}_{\alpha\beta} = q_{\alpha\beta}\) gesetzt. Dann ist \(q_{\alpha\beta} = \sum e_{\varkappa} b_{\varkappa\alpha\beta}\) und mithin
\[\sum\limits_{\lambda} p_{\alpha\lambda} q_{\lambda\beta} = \sum\limits_{\varkappa,\lambda} p_{\alpha\lambda} e_{\varkappa} b_{\varkappa\lambda\beta} = \sum\limits_{\varkappa} e_{\varkappa} a_{\beta\varkappa\alpha} = e_{\alpha\beta},\]
also \(Q = P^{-1}\). Folglich ist die konjugierte Gruppe von \((\bar{\varepsilon})\) wieder die ursprüngliche Gruppe,
\[b_{\alpha\beta\gamma} = \sum\limits_{\lambda} a_{\beta\lambda\alpha} q_{\lambda\gamma} = \sum a_{\gamma\alpha\lambda} q_{\lambda\beta}. \tag{5.}\]

\Head{\SecMark{F99-s15}{§ 15}§ 15.}
In \Go{de-F99-s6}{§ 6}, \Go{de-q-F99-6-5}{(5.)} ist gezeigt, daß die \(k\) Funktionen \(\chi(x),\penalty300  \chi'(x),\penalty300  \cdots\) linear unabhängig sind. Nach Satz I, \Go{de-F99-s14}{§ 14} ist dies auch dann noch der Fall, wenn \(x\) nicht unbeschränkt veränderlich ist, sondern nur \NFolio{F99}{534}die invarianten Größen von \((\varepsilon)\) durchläuft. Diese bilden eine Untergruppe \((\eta)\) von \((\varepsilon)\), deren Ordnung \(k\) ist (im allgemeinen keine invariante Untergruppe). Als Grundzahlen \(\eta_1,\penalty300  \eta_2,\penalty300  \cdots \eta_k\) von \((\eta)\) kann man die \(k\) Größen \(rh,\penalty300  r'h',\penalty300  \cdots\) wählen. Dann ist
\[\eta_{\varkappa}^2 = \eta_{\varkappa} \quad , \qquad \eta_{\varkappa} \eta_{\lambda} = 0. \tag{1.}\]
Folglich ist \((\eta)\) eine \textsc{Dedekind}sche kommutative Gruppe, deren Determinante, falls man die Größen \(\eta_1, \cdots \eta_k\) durch \(\varepsilon_1, \cdots \varepsilon_n\) ausdrückt, gleich \(\Pi \frac{1}{r} \chi(x)\) ist. In der Tat sind diese \(k\) linearen Faktoren, worin die Veränderlichkeit der Koordinaten durch die Bedingungen \(s_{\alpha\beta}(x) = t_{\alpha\beta}(x)\) eingeschränkt ist, linear unabhängig.

I. \emph{Ist \(k\) die Anzahl der verschiedenen Primfaktoren der Determinante einer \textsc{Dedekind}schen Gruppe, so bilden deren invariante Größen eine kommutative Gruppe der Ordnung \(k\), die ebenfalls eine \textsc{Dedekind}sche Gruppe ist. Ihre Determinante ist \(\Pi \frac{1}{r} \chi(x)\), während die Determinante der gegebenen Gruppe für eine invariante Variable \(x\) gleich \(\Pi \left(\frac{1}{r} \chi(x)\right)^{r^2}\) ist.}

Sind die Grade \(r = r' = \cdots = 1\), so ist \(k = n\), also ist nach Satz I, \Go{de-F99-s14}{§ 14} identisch \(s_{\alpha\beta}(x) = t_{\alpha\beta}(x)\), \(a_{\alpha\beta\gamma} = a_{\alpha\gamma\beta}\).

II. \emph{Die Determinante einer \textsc{Dedekind}schen Gruppe zerfällt stets, aber auch nur dann in lauter lineare Faktoren, wenn die Gruppe eine kommutative ist.}

Damit die Determinante einer beliebigen Gruppe in lauter lineare Faktoren zerfalle, ist nach Satz II, § 12\Sic{f544} notwendig und hinreichend, daß die ihr homomorphe \textsc{Dedekind}sche Gruppe der Ordnung \(m = \sum r^2\) diese Eigenschaft besitzt, demnach eine kommutative Gruppe ist. Dieselbe wird erhalten, indem man die \(m\) unabhängigen unter den \(n\) Funktionen \(\sum\limits_{\beta} p_{\alpha\beta} t_{\beta}\) als Koordinaten einer Größe \(t\) einführt. Setzt man also \(t = yz\), so müssen diese bilinearen Funktionen von \(y_1,\penalty300  \cdots y_n,\penalty300  z_1,\penalty300  \cdots z_n\) bei Vertauschung von \(y\) und \(z\) ungeändert bleiben. Ist \(x\) eine dritte Variable, so hat demnach die Funktion
\[\sum\limits_{\alpha,\beta} p_{\alpha\beta} x_{\alpha} t_{\beta} = \sigma(xt) = \sigma(xyz)\]
dieselbe Eigenschaft. Diese bleibt nach \Go{de-F99-s6}{§ 6} stets bei einer zyklischen Vertauschung von \(x,\penalty300  y,\penalty300  z\) ungeändert, in dem betrachteten Falle also bei jeder Vertauschung. Sie ist die Spur der Matrix \(S(xyz) = S(x)S(y)S(z)\), also gleich
\[\sigma(xyz) = \sum\limits_{\varkappa,\lambda,\mu} s_{\lambda\mu}(x) s_{\mu\varkappa}(y) s_{\varkappa\lambda}(z) = \sum a_{\lambda\alpha\mu} a_{\mu\beta\varkappa} a_{\varkappa\gamma\lambda} x_{\alpha} y_{\beta} z_{\gamma}. \tag{2.}\]
Benutzt man die antistrophe Gruppe, so tritt \(\tau(xyz)\) an Stelle von \(\sigma(xyz)\). Demnach ergibt sich der Satz (vergl. \textsc{Cartan}, \emph{I. Thèse, Sur} \NFolio{F99}{535}\emph{la structure des groupes de transformations finis et continus}, Paris 1894, p. 48, \Go{de-q-F99-15-5}{(5.)}):

III. \emph{Damit die Determinante einer Gruppe in lauter lineare Faktoren zerfalle, ist notwendig und hinreichend, daß die trilineare Funktion \(\sigma(xyz)\) (oder \(\tau(xyz)\)) bei Vertauschung von \(y\) und \(z\) ungeändert bleibt, mithin eine symmetrische Funktion der drei Reihen von Variabeln ist, daß also die Ausdrücke}\FA{q-F99-15-3}
\[\sum\limits_{\varkappa,\lambda,\mu} a_{\lambda\alpha\mu} a_{\mu\beta\varkappa} a_{\varkappa\gamma\lambda} \quad \text{\emph{oder}} \quad \sum\limits_{\varkappa,\lambda,\mu} a_{\lambda\mu\alpha} a_{\mu\varkappa\beta} a_{\varkappa\lambda\gamma} \tag{3.}\]
\emph{auch bei einer Transposition von \(\alpha,\penalty300  \beta,\penalty300  \gamma\) ungeändert bleiben.}

Da \(\sigma(xyz)\) auch die Spur von \(S(x)S(yz)\) ist, so können statt der Summen \Go{de-q-F99-15-3}{(3.)} auch die Ausdrücke
\[\sum\limits_{\varkappa,\lambda,\mu} a_{\varkappa\lambda\mu} a_{\mu\alpha\varkappa} a_{\lambda\beta\gamma} \quad \text{\emph{oder}} \quad \sum\limits_{\varkappa,\lambda,\mu} a_{\varkappa\lambda\mu} a_{\lambda\varkappa\alpha} a_{\mu\beta\gamma} \tag{4.}\]
genommen werden. Mittels der Formeln \Go{de-q-F99-7-1}{(1.)} und \Go{de-q-F99-7-2}{(2.)} \Go{de-F99-s7}{§ 7} erhält man endlich die Ausdrücke\FA{q-F99-15-5}
\[\begin{aligned} \sum\limits_{\varkappa,\lambda,\mu} a_{\varkappa\lambda\varkappa} a_{\lambda\alpha\mu} a_{\mu\beta\gamma} \quad &\text{\emph{oder}} \quad \sum\limits_{\varkappa,\lambda,\mu} a_{\varkappa\varkappa\lambda} a_{\lambda\alpha\mu} a_{\mu\beta\gamma}, \\ \sum\limits_{\varkappa,\lambda,\mu} a_{\varkappa\lambda\varkappa} a_{\lambda\mu\alpha} a_{\mu\beta\gamma} \quad &\text{\emph{oder}} \quad \sum\limits_{\varkappa,\lambda,\mu} a_{\varkappa\varkappa\lambda} a_{\lambda\mu\alpha} a_{\mu\beta\gamma}. \end{aligned} \tag{5.}\]

Mit Hülfe der obigen Sätze läßt sich die Zerlegung der Determinante einer \textsc{Dedekind}schen Gruppe in ihre Primfaktoren ausführen. Die linearen Gleichungen \(s_{\alpha\beta}(x) - t_{\alpha\beta}(x) = 0\) haben \(k\) unabhängige Lösungen. Nun stelle man die quadratischen Gleichungen zwischen den Unbekannten \(\chi_1,\penalty300  \chi_2,\penalty300  \cdots \chi_n\) auf, die aus
\[\chi(x)\chi(y) = \chi(e)\chi(xy) \tag{6.}\]
erhalten werden, indem man für \(x\) der Reihe nach jene \(k\) Lösungen, für \(y\) die \(n\) Grundzahlen setzt. Sie liefern in Verbindung mit den linearen Gleichungen \(r_{\alpha\beta}(\chi) = r_{\beta\alpha}(\chi)\) für die Verhältnisse \(\chi_1,\penalty300  \chi_2,\penalty300  \cdots \chi_n\) \(k\) verschiedene Wertsysteme. Den konstanten Faktor wähle man jedesmal so, daß \(\sum q_{\alpha\beta} \chi_{\alpha} \chi_{\beta} = 1\) und \(\sum \chi_{\alpha} e_{\alpha}\) positiv wird. Dann wird es gleich einer positiven ganzen Zahl \(r\), dem Grade der Primfunktion \(\Phi\), die durch den charakteristischen Parameter \(\chi\) bestimmt ist.

Oder man bezeichne \(k\) unabhängige Lösungen der Gleichungen \(s_{\alpha\beta}(x) = t_{\alpha\beta}(x)\) mit \(g,\penalty300  g',\penalty300  \cdots\) oder auch mit \(\eta_1,\penalty300  \eta_2,\penalty300  \cdots \eta_k\). Diese bilden die Basis einer kommutativen \textsc{Dedekind}schen Gruppe der Ordnung \(k\), es ist also \(\eta_{\beta} \eta_{\gamma} = \sum\limits_{\alpha} c_{\alpha\beta\gamma} \eta_{\alpha}\), wo \(c_{\alpha\beta\gamma} = c_{\alpha\gamma\beta}\) ist. Ihre Determinante ist ein Produkt von \(k\) unabhängigen linearen Funktionen, und gehe, wenn die Basis \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots \varepsilon_n\) wieder eingeführt wird, in \(\Pi \psi(x)\) über, wo \(\psi(x) = \sum \psi_{\alpha} x_{\alpha}\) ist. Dann bestimme man, da \(\psi_1,\penalty300  \psi_2,\penalty300  \cdots \psi_n\) einen \NFolio{F99}{536}willkürlichen konstanten Faktor enthalten, die Verhältnisse der Unbekannten \(\chi_1,\penalty300  \chi_2,\penalty300  \cdots \chi_n\) aus den linearen Gleichungen
\[r_{\alpha\beta}(\chi) - r_{\beta\alpha}(\chi) = 0 \quad , \qquad g(\chi) = g(\psi) \quad , \qquad g'(\chi) = g'(\psi), \cdots,\]
und daraus die wirklichen Werte wie oben.

\Head{\SecMark{F99-s16}{§ 16}§ 16.}
Sind \(E_1,\penalty300  E_2,\penalty300  \cdots E_n\) \(n\) Matrizen \(m\)\textsuperscript{ten} Grades, die den Bedingungen
\[E_{\beta} E_{\gamma} = \sum\limits_{\alpha} a_{\alpha\beta\gamma} E_{\alpha} \tag{1.}\]
genügen, so bilden sie eine \emph{Darstellung} der Gruppe \((\varepsilon)\). Sind diese \(n\) Matrizen nicht linear unabhängig (vergl. dagegen \textsc{Mol}. S. 126, Bedingung 1), so stellen sie eine mit \((\varepsilon)\) homomorphe Gruppe dar.

Ist dann\FA{q-F99-16-2}
\[(x_{\varkappa\lambda}) = \sum x_{\alpha} E_{\alpha}, \tag{2.}\]
so ist, falls \(x = yz\) ist,
\[(x_{\varkappa\lambda}) = (y_{\varkappa\lambda})(z_{\varkappa\lambda}).\]
Daher nenne ich die Matrix \Go{de-q-F99-16-2}{(2.)} eine zur Gruppe \((\varepsilon)\) \emph{gehörige Matrix}. Ist ihre Determinante von Null verschieden, so ist sie nach \Go{de-q-F99-4-1}{(1.)} \Go{de-F99-s4}{§ 4}
\[|x_{\varkappa\lambda}| = \Pi\, \Phi(x)^{s} \tag{3.}\]
ein Produkt von Primfaktoren der Gruppendeterminante \(\Theta\).

Ist \(C\) eine konstante Matrix \(m\)\textsuperscript{ten} Grades, deren Determinante von Null verschieden ist, so bilden auch die \(n\) Matrizen \(C^{-1}E_1 C,\penalty300  C^{-1}E_2 C,\penalty300  \cdots C^{-1}E_n C\) eine Darstellung von \((\varepsilon)\), die der ersten \emph{äquivalent} genannt wird. Kann man \(C\) nicht so wählen, daß diese \(n\) Matrizen die Gestalt
\[\left(\begin{array}{cc} E'_1 & 0 \\ E_1^{(0)} & E''_1 \end{array}\right) \quad , \qquad \left(\begin{array}{cc} E'_2 & 0 \\ E_2^{(0)} & E''_2 \end{array}\right) \quad , \quad \cdots \quad \left(\begin{array}{cc} E'_n & 0 \\ E_n^{(0)} & E''_n \end{array}\right)\]
annehmen, so nenne ich die Darstellung \emph{primitiv} oder \emph{irreduzibel}, ist dies aber möglich, so nenne ich sie \emph{imprimitiv} oder \emph{reduzibel}, sind auch \(E_1^{(0)}, \cdots E_n^{(0)} = 0\), \emph{zerfallend} oder \emph{zerlegbar}.

Die Methoden, die ich in meiner Arbeit \emph{\Go{de-F93}{Über die Darstellung der endlichen Gruppen durch lineare Substitutionen}}, II., Sitzungsberichte 1899, entwickelt habe, lassen sich (mit der am Ende des \Go{de-F99-s3}{§ 3} angedeuteten Modifikation) unmittelbar auf beliebige \textsc{Dedekind}sche Gruppen übertragen.

Die \(r^2\) linearen Funktionen von \(x_1, \cdots x_n\), die ich in \Go{de-F99-s11}{§ 11} mit \(x_{\varkappa\lambda}\) bezeichnet habe, bilden eine zur Gruppe \((\varepsilon)\) gehörige Matrix \(r\)\textsuperscript{ten} Grades, deren Determinante \(|x_{\varkappa\lambda}| = \Phi(x)\) ist. Die entsprechende Darstellung von \((\varepsilon)\) bezeichne ich mit \([\Phi]\). Die so erhaltenen, den \(k\) verschiedenen \NFolio{F99}{537}Primfaktoren der Gruppendeterminante \(\Theta\) entsprechenden Darstellungen sind die sämtlichen primitiven Darstellungen der Gruppe \((\varepsilon)\).

Eine mit der Darstellung \Go{de-q-F99-16-2}{(2.)} äquivalente zerfällt dann in \(s\) primitive Darstellungen \([\Phi]\), \(s'\) Darstellungen \([\Phi']\), usw. Der Koeffizient von \(u^{m-1}\) in der Determinante \(|x_{\varkappa\lambda} + ve_{\varkappa\lambda}|\)\Sic{f545}
\[\varphi(x) = \sum s\chi(x)\]
heißt die \emph{Spur} der Darstellung \Go{de-q-F99-16-2}{(2.)}. Damit zwei Darstellungen einer \textsc{Dedekind}schen Gruppe äquivalent sind, ist notwendig und hinreichend, daß ihre Spuren übereinstimmen.

\selectlanguage{german}\frenchspacing
\UnitStart{F100}{1}{1903d. Hyperkomplexe Größen. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1903, pp.~634–645}
\NFolio{F100}{634}\ChapTitle{Theorie der hyperkomplexen Größen. II.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
In meiner Arbeit \emph{\Go{de-F99}{Theorie der hyperkomplexen Größen}}, im folgenden mit \emph{H.} zitiert, behandle ich im Anschluß an meine Untersuchungen über die Determinanten der endlichen Gruppen vorzugsweise die Eigenschaften der \textsc{Dedekind}schen Gruppen. Wie Hr. \textsc{Molien} gezeigt hat (\emph{H.} \Go{de-F99-s11}{§ 11}, II), ist jede Gruppe \((\varepsilon)\) mit Haupteinheit einer \textsc{Dedekind}schen Gruppe \((\vartheta)\) homomorph, deren Determinante durch jeden Primfaktor der Determinante der ganzen Gruppe teilbar ist. Ist \((\eta)\) die größte invariante Untergruppe von \((\varepsilon)\), die aus lauter \emph{Wurzeln der Null} besteht --- ich nenne sie das \emph{Radikal} von \((\varepsilon)\) ---, so ist \((\varepsilon)\) mod. \((\eta) = (\vartheta)\), d. h. \((\vartheta)\) ist die Gruppe \((\varepsilon)\), falls man darin je zwei Größen als gleich betrachtet, deren Differenz in \((\eta)\) enthalten ist.

Wenn von den \(n\) unabhängigen Grundzahlen \(\varepsilon_1, \cdots \varepsilon_n\) einer Gruppe \((\varepsilon)\) die ersten \(m\) die Basis einer Gruppe \((\vartheta)\), die letzten \(n-m\) die einer Gruppe \((\eta)\) bilden, so nenne ich \((\varepsilon) = (\vartheta) + (\eta)\) die \emph{Summe} dieser beiden Untergruppen. Ist eine von ihnen \((\eta)\) eine invariante Untergruppe von \((\varepsilon)\), so ist die andere \((\vartheta)\) eine mit \((\varepsilon)\) homomorphe Gruppe, weil
\[\varepsilon_1 x_1 + \cdots + \varepsilon_m x_m + \varepsilon_{m+1} x_{m+1} + \cdots + \varepsilon_n x_n \equiv \varepsilon_1 x_1 + \cdots + \varepsilon_m x_m \pmod{\eta}\]
ist. Wenn beide Untergruppen invariante sind, so verschwindet das Produkt aus jeder Größe von \((\vartheta)\) und jeder von \((\eta)\), und \((\varepsilon)\) \emph{zerfällt} in die beiden Gruppen \((\vartheta)\) und \((\eta)\). (\emph{H.} \Go{de-F99-s9}{§ 9}.)

Eine in \((\varepsilon)\) enthaltene Gruppe \((\eta)\) heißt eine \emph{invariante Untergruppe} von \((\varepsilon)\), wenn \(xy\) und \(yx\) Größen von \((\eta)\) sind, falls \(y\) irgendeine Größe von \((\eta)\) und \(x\) irgendeine Größe von \((\varepsilon)\) ist. Ist \(n-m\) die Ordnung von \((\eta)\), so ist dann \((\varepsilon) \pmod{\eta}\) einer Gruppe \((\vartheta)\) der Ordnung \(m\) homomorph. Es braucht aber nicht immer eine Untergruppe \((\vartheta)\) von \((\varepsilon)\) zu geben der Art, daß \((\varepsilon) = (\vartheta) + (\eta)\) ist.

Hr. \textsc{Cartan} hat in seiner Arbeit \emph{Sur les groupes bilinéaires et les systèmes de nombres complexes}, Ann. de Toulouse, tome XII, 1898, (im folgenden mit C. zitiert), dem Satze von \textsc{Molien} eine präzisere Fassung gegeben, die ich zur Vervollständigung meiner Darstellung aus den Ergebnissen meiner ersten Arbeit herleiten will:

\NFolio{F100}{635}\emph{Jede Gruppe mit Haupteinheit ist die Summe ihres Radikals und einer \textsc{Dedekind}schen Gruppe, deren Determinante durch jeden Primfaktor der Determinante der ganzen Gruppe teilbar ist.}

Während aber die invariante Untergruppe \((\eta)\), die ich das \emph{Radikal} von \((\varepsilon)\) nenne, völlig bestimmt ist, kann die Untergruppe \((\vartheta)\) meist auf unendlich viele Arten gewählt werden.

Wenn eine Potenz einer Zahl verschwindet, so nenne ich sie eine \emph{Wurzel der Null} (\emph{Pseudo-Nul} bei \textsc{Cartan}, Nr. 21, \emph{nilpotent} bei \textsc{Peirce}). Eine Gruppe, die aus lauter Wurzeln der Null besteht, nenne ich eine \emph{Wurzelgruppe}.

Wenn eine Gruppe \((\varepsilon)\) die Summe einer \textsc{Dedekind}schen Gruppe \((\vartheta)\) der Ordnung \(m\) und einer Wurzelgruppe \((\eta)\) der Ordnung \(n-m\) ist, die eine invariante Untergruppe von \((\varepsilon)\) ist, so ist \((\eta)\) das Radikal von \((\varepsilon)\). Denn da \((\varepsilon)\) und \((\vartheta)\) homomorph sind, so ist (\emph{H.} \Go{de-F99-s9}{§ 9}) die Determinante der Gruppe \((\varepsilon)\) durch die der Gruppe \((\vartheta)\) teilbar. Der lineare Rang der Determinante einer \textsc{Dedekind}schen Gruppe \((\vartheta)\) ist ihrer Ordnung \(m\) gleich. Folglich ist der lineare Rang der Determinante von \((\varepsilon)\) \(\bar{m} \geq m\). Das Radikal \((\bar{\eta})\) von \((\varepsilon)\) hat die Ordnung \(n - \bar{m}\). Da \((\eta)\) in \((\bar{\eta})\) enthalten ist, so ist \(n - m \leq n - \bar{m}\). Mithin ist \(m = \bar{m}\) und \((\eta) = (\bar{\eta})\).

Ehe ich zum Beweise des \textsc{Cartan}schen Satzes (\Go{de-F100-s5}{§ 5}) übergehe, will ich die Haupteigenschaften der Wurzelgruppen kurz herleiten.

\Head{\SecMark{F100-s2}{§ 2}§ 2.}
Wenn keine der beiden Determinanten \(|S(x)|\) und \(|T(x)|\) identisch verschwindet, so besitzt die Gruppe \((\varepsilon)\) eine \emph{Haupteinheit} \(e\), und für jede Größe \(x\) in \((\varepsilon)\) ist
\[ex = xe = x. \tag{1.}\]

Umgekehrt hat Hr. \textsc{Cartan} (C. 15) gezeigt: Wenn für jede Größe \(x\) \(ex = x\) ist, so ist \(S(e) = E\), also \(|S(e)| = 1\), und wenn \(xe = x\) ist, so ist \(T(e) = E\), also \(|T(e)| = 1\). Denn sucht man \(x\) so zu bestimmen, daß \(ex = 0\) ist, so erhält man für die Koordinaten \(x_1, \cdots x_n\) \(n\) homogene lineare Gleichungen mit der Matrix \(S(e)\). Dann ist aber \(x = ex = 0\), also genügt diesen Gleichungen nur das Wertsystem \(x_1 = \cdots = x_n = 0\), und folglich ist ihre Determinante \(|S(e)|\) von Null verschieden. Weil nun \(S(e)^2 = S(e^2) = S(e)\) ist, so ist \(S(e) = E\).

Sind \(|S(x)| = \Theta\) und \(|T(x)| = \Theta'\) die beiden antistrophen Determinanten der Gruppe \(\varepsilon\)\Sic{f546}, so kann man zwei Größen \(y\) und \(z\), deren Koordinaten \emph{ganze} Funktionen von \(x_1, \cdots x_n\) sind, so bestimmen, daß \(xy = \Theta e\) und \(zx = \Theta' e\) wird. Dann ist \(T(y)T(x) = T(xy) = \Theta T(e)\), und mithin \(|T(y)|\Theta' = \Theta^{n}\), und ebenso \(|S(z)|\Theta = \Theta'^{n}\). Folglich ist \NFolio{F100}{636}jeder Primfaktor der einen der beiden Determinanten \(\Theta\) und \(\Theta'\) auch in der andern enthalten (\emph{H.} \Go{de-F99-s3}{§ 3}).

Da ich vielfach auch Gruppen ohne Haupteinheit zu betrachten habe, so schicke ich darüber die folgenden Bemerkungen voraus: Bestehen zwischen \((n-1)^3\) Größen \(a_{\alpha\beta\gamma}\) \((\alpha,\penalty300  \beta,\penalty300  \gamma = 1,\penalty300  2,\penalty300  \cdots n-1)\) die Relationen\FA{q-F100-2-2}
\[\sum\limits_{\varkappa} a_{\varkappa\alpha\beta} a_{\gamma\varkappa\delta} = \sum\limits_{\varkappa} a_{\varkappa\beta\delta} a_{\gamma\alpha\varkappa}, \tag{2.}\]
so gibt es immer eine Gruppe \((\bar{\varepsilon})\) mit \(n-1\) linear unabhängigen Grundzahlen \(\varepsilon_1, \cdots \varepsilon_{n-1}\), zwischen denen die Beziehungen
\[\varepsilon_{\beta} \varepsilon_{\gamma} = \sum\limits_{\alpha} a_{\alpha\beta\gamma} \varepsilon_{\alpha} \tag{3.}\]
bestehen. Besitzt \((\varepsilon)\)\Sic{f547} eine Haupteinheit, so habe ich dies \emph{H.} \Go{de-F99-s2}{§ 2} bewiesen (vergl. auch \textsc{Study} in der Enzyklopädie). Im andern Falle setze man
\[a_{\alpha 0 \alpha} = a_{\alpha\alpha 0} = 1 \qquad (\alpha = 0, 1, \cdots n-1), \tag{4.}\]
sonst aber \(a_{\alpha\beta\gamma} = 0\), falls einer der Indizes 0 ist. Dann gelten die Gleichungen \Go{de-q-F100-2-2}{(2.)} auch für die \(n^3\) Größen \(a_{\alpha\beta\gamma}\) \((\alpha,\penalty300  \beta,\penalty300  \gamma = 0,\penalty300  1,\penalty300  \cdots n-1)\). Bezeichnet man ferner für ein bestimmtes \(\lambda\) die Matrix \((a_{\alpha\lambda\beta})\) mit \(E_{\lambda}\), so ist \(E_0 = E\) und
\[E_{\beta} E_{\gamma} = \sum\limits_{\alpha} a_{\alpha\beta\gamma} E_{\alpha}. \tag{5.}\]

Wäre ferner \(\sum c_{\lambda} E_{\lambda} = 0\), so wäre \(\sum c_{\lambda} a_{\alpha\lambda 0} = 0\), also \(c_{\alpha} = 0\). Demnach bilden \(E_1, \cdots E_{n-1}\) eine Darstellung der Gruppe \((\bar{\varepsilon})\) der Ordnung \(n-1\) durch Matrizen des Grades \(n\).

Diese Gruppe \((\bar{\varepsilon})\) ist eine invariante Untergruppe einer Gruppe \((\varepsilon)\) mit der Basis \(\varepsilon_0,\penalty300  \varepsilon_1,\penalty300  \cdots \varepsilon_{n-1}\), für die \(\varepsilon_0\) die Haupteinheit ist. In ihren beiden antistrophen Matrizen \(S(x)\) und \(T(x)\) ist \(s_{00}(x) = t_{00}(x) = x_0\), aber \(s_{0\beta}(x) = t_{0\beta}(x) = 0\) (und \(s_{\alpha 0}(x) = t_{\alpha 0}(x) = x_{\alpha}\)). Läßt man die erste Zeile und Spalte weg, und setzt in den so erhaltenen Matrizen \((n-1)\)\textsuperscript{ten} Grades \(x_0 = 0\), so erhält man die beiden antistrophen Matrizen \(\bar{S}(x)\) und \(\bar{T}(x)\) von \((\bar{\varepsilon})\). Da von ihren Determinanten mindestens eine identisch verschwindet, so ist eine der beiden Determinanten \(|S(x)|\) oder \(|T(x)|\) durch \(x_0^2\) teilbar.

Sei umgekehrt \((\varepsilon)\) eine Gruppe der Ordnung \(n\) mit der Haupteinheit \(e\), die eine invariante Untergruppe \((\bar{\varepsilon})\) der Ordnung \(n-1\) enthält. Sei \(\varepsilon_1, \cdots \varepsilon_{n-1}\) eine Basis von \((\bar{\varepsilon})\), \(\varepsilon_0\) eine in \((\bar{\varepsilon})\) nicht enthaltene Größe von \((\varepsilon)\). Dann sind \(|S(x)|\) und \(|T(x)|\) beide durch \(x_0\) teilbar. Je nachdem keine dieser beiden Determinanten oder mindestens eine von beiden durch \(x_0^2\) teilbar ist, besitzt \((\bar{\varepsilon})\) eine Haupteinheit \((\bar{e})\) oder nicht. Wäre \(e\) in \((\bar{\varepsilon})\) enthalten, so wäre es nach der Definition einer invarianten Untergruppe auch \(e\varepsilon_0 = \varepsilon_0\). Daher kann man für \(\varepsilon_0\) immer die Haupteinheit \(e\) wählen.

\NFolio{F100}{637}\Head{\SecMark{F100-s3}{§ 3}§ 3.}
Sind \(A\) und \(B\) zwei Matrizen \(n\)\textsuperscript{ten} Grades, so sind die charakteristischen Funktionen von \(AB\) und \(BA\) einander gleich. Denn ist \(|B|\) von Null verschieden, so ist \(B^{-1}(BA)B = AB\) der Matrix \(BA\) ähnlich. Sind also die Elemente von \(A\) und \(B\) variable Größen, so gilt die Gleichung \(|uE-AB| = |uE-BA|\) für alle Werte dieser Veränderlichen, wofür \(|B|\) nicht Null ist, und folglich gilt sie identisch.

Sind \(y\) und \(z\) zwei Größen der Gruppe \((\varepsilon)\), so sind die Koordinaten ihres Produktes \(x = yz\)
\[x_{\alpha} = \sum\limits_{\beta,\gamma} a_{\alpha\beta\gamma} y_{\beta} z_{\gamma} = \sum\limits_{\gamma} s_{\alpha\gamma}(y) z_{\gamma}. \tag{1.}\]
Ist nun \(S(y) = 0\), genügen also \(y_1, \cdots y_n\) den linearen Gleichungen \(s_{\alpha\gamma}(y) = 0\), so ist \(yz = 0\), falls \(z\) eine beliebige Größe von \((\varepsilon)\) ist. Besitzt also \((\varepsilon)\) eine Haupteinheit, so ist \(y = 0\), in jedem Falle aber ist \(y^2 = 0\).

Ist allgemeiner \(x\) eine Größe von \((\varepsilon)\), für die \(S(x)^{m} = S(x^{m}) = 0\) ist, so ist \(x^{m} z = 0\) und \(x^{m+1} = 0\). Damit also \(x\) eine Wurzel der Null sei, ist notwendig und hinreichend, daß die Matrix \(S(x)\) (oder \(T(x)\)) eine Wurzel der Null ist, daß mithin die charakteristischen Wurzeln von \(S(x)\) alle verschwinden. Ist \(zy\) eine Wurzel der Null, so ist auch \(yz\) eine solche. Denn die charakteristischen Wurzeln der Matrix \(S(zy) = S(z)S(y)\) sind alle Null, und folglich auch die der Matrix \(S(y)S(z) = S(yz)\).

In einer Gruppe \((\varepsilon)\) heißt eine Größe \(y\) eine \emph{Wurzelgröße}, wenn \(yz\) stets eine Wurzel der Null ist, falls \(z\) eine beliebige Größe von \((\varepsilon)\) ist. Sind \(x\) und \(z\) irgend zwei Größen von \((\varepsilon)\), so ist dann auch \(y(zx) = (yz)x\) eine Wurzel der Null, demnach auch \(x(yz)\). Ist also \(y\) eine Wurzelgröße von \((\varepsilon)\), so sind es auch \(xy\), \(yz\) und \(xyz\).

Dann verschwinden die charakteristischen Wurzeln der Matrix \(S(yz)\), und folglich auch ihre Summe \(\sigma(yz)\). Sei umgekehrt \(\sigma(yz) = 0\) für jede Größe \(z\) von \((\varepsilon)\). Ersetzt man \(z\) durch \(z(yz)^{\varkappa-1}\), so erhält man \(\sigma((yz)^{\varkappa}) = 0\). Demnach verschwindet (\emph{H.} \Go{de-F99-s4}{§ 4}, \Go{de-q-F99-4-5}{(5.)}) die Summe der \(\varkappa\)\textsuperscript{ten} Potenzen der charakteristischen Wurzeln der Matrix \(S(yz)\), also auch diese Wurzeln selbst, und folglich ist \(yz\) eine Wurzel der Null. Die Koordinaten \(y_1, \cdots y_n\) der Wurzelgrößen \(y\) werden mithin gefunden durch Auflösung der homogenen linearen Gleichungen, die man erhält, indem man die Ableitungen der bilinearen Form \(\sigma(yz)\) nach \(z_1, \cdots z_n\) (oder die der quadratischen Form \(\sigma(y^2)\) nach \(y_1, \cdots y_n\)) gleich Null setzt. Daher reproduzieren sich die Wurzelgrößen von \((\varepsilon)\) durch Addition und durch Multiplikation mit gewöhnlichen Größen. Ferner sind \(yz\) und \(zy\) Wurzelgrößen, wenn \(y\) eine solche ist. Folglich bilden \NFolio{F100}{638}die Wurzelgrößen von \((\varepsilon)\) eine invariante Untergruppe, die ich das \emph{Radikal} von \((\varepsilon)\) nenne.

I. \emph{Das Radikal einer Gruppe \((\varepsilon)\) wird von allen Größen \(y\) gebildet, deren Koordinaten für jede Größe \(z\) den linearen Gleichungen \(\sigma(yz) = 0\) (oder \(\tau(yz) = 0\)) genügen.}

Daß auch bei Gruppen ohne Haupteinheit (\emph{H.} \Go{de-F99-s4}{§ 4}, \Go{de-q-F99-4-9}{(9.)})
\[\sigma(xy) = \sigma(yx) \tag{2.}\]
ist, ergibt sich aus \Go{de-q-F100-2-2}{(2.)}, \Go{de-F100-s2}{§ 2}, indem man \(\gamma = \delta\) setzt und nach \(\gamma\) summiert (\textsc{Mol}. § 3, (4.)).

Eine Wurzelgruppe kann auch als eine Gruppe definiert werden, die ihrem Radikal gleich ist. Nennt man eine von Null verschiedene Größe \(x\), die der Gleichung \(x^2 = x\) genügt, eine \emph{Einheit}, so hat \textsc{Peirce}, \emph{Linear Associative Algebra, Nr. 51} (American Journ. tome IV) gezeigt:

II. \emph{Damit eine Gruppe eine Wurzelgruppe sei, ist notwendig und hinreichend, daß sie keine Einheit enthält.}

Denn ist \(m\) der kleinste Exponent, für den \(x^{m} = 0\) ist, so kann nicht \(x = x^2\) sein, weil sonst \(x^{m-1} = x^{m} = 0\) wäre.

Sei ferner \(\psi((x)) = 0\) die \emph{reduzierte} Gleichung, der die Größe \(x\) der Gruppe \((\varepsilon)\) genügt. Dies ist die Gleichung niedrigsten Grades der Form \(px^0 + qx + rx^2 + \cdots = 0\) oder \(px + qx^2 + rx^3 + \cdots = 0\), je nachdem \((\varepsilon)\) eine Haupteinheit \(x^0 = e\) hat oder nicht. Sei \(\psi(u) = (u-a)^{\alpha} \chi(u)\) und \(\chi(a)\) von Null verschieden. Man bestimme (\emph{\Go{de-F49}{Über vertauschbare Matrizen}}, Sitzungsberichte 1896, \Go{de-F49-s3}{§ 3}) eine ganze Funktion \(f(u)\) so, daß \(f(u) - 1\) durch \((u-a)^{\alpha}\) teilbar ist. Besitzt \((\varepsilon)\) eine Haupteinheit, so sei ferner \(f(u)\) durch \(\chi(u)\) teilbar, ist dies aber nicht der Fall und ist \(a\) von Null verschieden, so sei \(f(u)\) durch \(u\chi(u)\) teilbar. Dann ist \(f(u)^2 - f(u)\) durch \(\psi(u)\) teilbar, \(f(u)\) selbst aber nicht. Ist also \(y = f((x))\), so ist \(y^2 = y\) und \(y\) von Null verschieden. Ist demnach \((\varepsilon)\) keine Wurzelgruppe, so enthält sie eine Einheit.

Hat \((\varepsilon)\) eine Haupteinheit, und ist
\[\psi(u) = (u-a)^{\alpha} (u-b)^{\beta} (u-c)^{\gamma} \cdots,\]
so mögen den verschiedenen Wurzeln \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) von \(\psi(u)\) in der angegebenen Weise die ganzen Funktionen \(f(u),\penalty300  g(u),\penalty300  h(u),\penalty300  \cdots\) entsprechen. Dann ist \(f(u)g(u)\) und \(f(u) + g(u) + h(u) + \cdots - 1\) durch \(\psi(u)\) teilbar, und mithin ist\FA{q-F100-3-3}
\[f((x))^2 = f((x)) \quad , \qquad f((x))g((x)) = 0 \tag{3.}\]
und
\[f((x)) + g((x)) + h((x)) + \cdots = e. \tag{4.}\] \NFolio{F100}{639}Auf diese Art läßt sich (C. 17) die Haupteinheit \(e\) in so viele unabhängige Einheiten zerlegen, als die Gleichung \(\psi(u) = 0\) verschiedene Wurzeln hat.

III. \emph{Wenn die Primfaktoren der Determinante einer Gruppe mit Haupteinheit alle linear sind, so besteht ihr Radikal aus allen in der Gruppe enthaltenen Wurzeln der Null.}

Denn sind \(x\) und \(y\) zwei Größen der Gruppe \((\varepsilon)\), so ist
\[|S(ux + vy + we)| = \Pi(uu_{\alpha} + vv_{\alpha} + w)\]
ein Produkt von linearen Faktoren. Setzt man \(v = 0\) oder \(u = 0\), so erkennt man, daß hierin \(u_1, \cdots u_n\) die charakteristischen Wurzeln von \(S(x)\) sind und \(v_1, \cdots v_n\) die von \(S(y)\). Ist \(y\) eine Wurzel der Null, so ist \(v_1 = \cdots = v_n = 0\). Ist \(z = g((y))\), so sind daher die charakteristischen Wurzeln von \(S(z)\) alle gleich \(g(0)\). Ist also \(v\) von Null verschieden und \(z = u(y + ve)^{-1}\), so sind sie alle gleich \(\frac{u}{v}\). Folglich ist
\[\left|S(x + u(y + ve)^{-1})\right| = \Pi\left(u_{\alpha} + \frac{u}{v}\right) \quad , \qquad |S(y + ve)| = v^{n},\]
also weil
\[S(x + u(y + ve)^{-1})\,S(y + ve) = S(xy + vx + ue)\]
ist
\[|S(xy + vx + ue)| = \Pi(u_{\alpha}v + u).\]
Da beide Seiten dieser Gleichung ganze Funktionen von \(v\) sind, so gilt sie auch für den bisher ausgeschlossenen Wert \(v = 0\). Demnach ist \(|S(xy + ue)| = u^{n}\), folglich ist (C. 28) \(xy\) eine Wurzel der Null und \(y\) eine Wurzelgröße von \((\varepsilon)\).

Die Umkehrung dieses Satzes ergibt sich aus den in \Go{de-F100-s5}{§ 5} erhaltenen Resultaten, wonach, wenn dort \(r > 1\) ist, \(\varepsilon_{12}^2 = 0\) ist, aber \(\varepsilon_{12}\) dem Radikale von \((\varepsilon)\) nicht angehört.

\Head{\SecMark{F100-s4}{§ 4}§ 4.}
I. \emph{In jeder Wurzelgruppe gibt es eine von Null verschiedene Größe \(x\), die den Gleichungen \(xy = yx = 0\) genügt, falls \(y\) eine beliebige Größe der Gruppe ist.}

Für diesen Satz gibt Hr. \textsc{Cartan} (Nr. 31--34) einen sehr scharfsinnigen, aber etwas umständlichen Beweis, den ich hier durch einen wesentlich einfacheren ersetzen will. Man kann den Satz auch so aussprechen:

II. \emph{Jede Wurzelgruppe enthält eine invariante Untergruppe der Ordnung} 1.

Daß beide Sätze identisch sind, folgt aus einem von Hrn. \textsc{Cartan} (C. 29) viel benutzten Lemma, worin \(x\) und \(y\) zwei Größen einer Gruppe mit oder ohne Haupteinheit bedeuten:

\NFolio{F100}{640}III. \emph{Ist \(xy = ax\) (oder \(yx = ax\)), wo \(a\) eine gewöhnliche Größe ist, und ist \(y\) eine Wurzel der Null, so ist entweder \(x = 0\) oder \(a = 0\).}

Nach Voraussetzung gibt es eine solche Zahl \(k\), daß \(y^{k} = 0\) ist, also auch eine solche Zahl \(l\), daß \(xy^{l} = 0\) ist. Sei nicht \(x = 0\), und sei \(m\) die kleinste Zahl dieser Art. Dann ist \(m > 0\), und \(xy^{m} = 0\), aber \(xy^{m-1}\) (worunter für \(m = 1\) \(x\) zu verstehen ist) von Null verschieden. Aus \(xy^{m} = axy^{m-1}\) folgt daher \(a = 0\). Zu demselben Resultate gelangt man, indem man die Gleichung \(x(y-a) = 0\) rechts mit \(y^{m-1} + y^{m-2}a + \cdots + a^{m-1}\) multipliziert. Der Satz läßt sich so verallgemeinern:

IV. \emph{Sind \(x_1,\penalty300  x_2,\penalty300  \cdots x_m\) Größen einer Wurzelgruppe, und ist das Produkt \(x_1 x_2 \cdots x_m\) von Null verschieden, so sind die \(m\) Größen}
\[x_1, \quad x_1 x_2, \quad x_1 x_2 x_3, \cdots \quad x_1 x_2 \cdots x_m\]
\emph{linear unabhängig.}

Denn sei
\[ax_1 \cdots x_l + bx_1 \cdots x_l x_{l+1} + cx_1 \cdots x_l x_{l+1} x_{l+2} + \cdots = 0,\]
wo \(a\) der erste von Null verschiedene Koeffizient ist. Dann ist
\[bx_{l+1} + cx_{l+1} x_{l+2} + \cdots = -y\]
eine Größe der Wurzelgruppe \((\eta)\), also eine Wurzel der Null, und es ist
\[x_1 \cdots x_l (a-y) = 0,\]
also \(x_1 \cdots x_l = 0\) und mithin auch \(x_1 \cdots x_m = 0\).

V. \emph{In einer Wurzelgruppe der Ordnung \(n-1\) verschwindet das Produkt von je \(n\) Größen.}

Denn wäre \(x_1 \cdots x_n\) von Null verschieden, so wären die \(n\) Größen
\[x_1, \quad x_1 x_2, \quad x_1 x_2 x_3, \cdots \quad x_1 x_2 \cdots x_n\]
linear unabhängig, also die Ordnung der Gruppe \(\geq n\).

Nach diesem Satze gibt es für eine Wurzelgruppe \((\eta)\) eine solche invariante Zahl \(m\), daß das Produkt von je \(m\) Größen von \((\eta)\) verschwindet, aber nicht das von je \(m-1\). Ist \(x\) ein nicht verschwindendes Produkt von \(m-1\) Größen von \((\eta)\), so ist \(xy\) und \(yx\) ein Produkt von \(m\) Größen, und folglich Null. Durch wiederholte Anwendung dieses Satzes ergibt sich (C. 31):

VI. \emph{Die Grundzahlen \(\eta_1,\penalty300  \eta_2,\penalty300  \cdots \eta_{n-1}\) einer Wurzelgruppe der Ordnung \(n-1\) kann man so wählen, daß das Produkt \(\eta_{\alpha} \eta_{\beta}\) eine lineare Verbindung der Grundzahlen ist, deren Index \(> \alpha\) und \(> \beta\) ist.}

Nach dem Satze V gibt es ferner für eine Wurzelgruppe \((\eta)\) eine invariante Zahl \(l\) \((\leq m)\), die kleinste der Art, daß die \(l\)\textsuperscript{te} Potenz jeder Größe der Gruppe verschwindet. Für eine kommutative Gruppe ist \(l = m\). Ferner gilt der Satz:

\NFolio{F100}{641}VII. \emph{Gibt es in einer Wurzelgruppe, deren Ordnung \(n-1\) ist, \(n-1\) Größen, deren Produkt \(x_1 x_2 \cdots x_{n-1}\) von Null verschieden ist, so ist auch \(x_1^{n-1}\) von Null verschieden, und die Gruppe ist die aus allen ganzen Funktionen von \(x_1\) gebildete kommutative Gruppe.}

Denn nach Satz IV sind die \(n-1\) Größen
\[x_1, \quad x_1 x_2, \quad x_1 x_2 x_3, \cdots \quad x_1 x_2 \cdots x_{n-1}\]
linear unabhängig, bilden also eine Basis der Gruppe \((\eta)\). Daher ist
\[x_{\varkappa} = a_{\varkappa 1} x_1 + a_{\varkappa 2} x_1 x_2 + \cdots + a_{\varkappa, n-1} x_1 x_2 \cdots x_{n-1} \qquad (\varkappa = 1, 2, \cdots n-1).\]
Da das Produkt von je \(n\) Größen der Gruppe \((\eta)\) verschwindet, so erhält man durch Multiplikation dieser \(n-1\) Gleichungen
\[x_1 x_2 \cdots x_{n-1} = a_{11} a_{21} \cdots a_{n-1,1} x_1^{n-1},\]
und mithin ist \(x_1^{n-1}\) von Null verschieden. Daher bilden auch, wenn man \(x_1 = x\) setzt,
\[x, \; x^2, \; \cdots \; x^{n-1}\]
eine Basis von \((\eta)\). Ergänzt man sie durch \(x^0 = e\) zu einer Gruppe \((\varepsilon)\) der Ordnung \(n\), die aus den Größen \(z = zx^0 + z_1 x + \cdots + z_{n-1} x^{n-1}\)\Sic{f548} besteht, so enthält deren Determinante \(|S(z)| = z^{n}\)\Sic{f549} nur einen Elementarteiler.

\Head{\SecMark{F100-s5}{§ 5}§ 5.}
Ich wende mich jetzt zum Beweise des Satzes von \textsc{Cartan}. Sei \((\varepsilon)\) eine Gruppe der Ordnung \(n\) mit Haupteinheit, sei \((\eta)\) ihr Radikal, \(n-m\) seine Ordnung. Dann ist \(m\) der lineare Rang der Determinante von \((\varepsilon)\)
\[\Theta(x) = |S(x)| = \Pi\Phi^{s}. \tag{1.}\]
Jeder ihrer \(k\) Primfaktoren kann durch passende Wahl der Grundzahlen auf die Form einer Determinante
\[\Phi(x) = |x_{\alpha\beta}| \qquad (\alpha, \beta = 1, 2, \cdots r) \tag{2.}\]
gebracht werden. Die
\[m = r^2 + r'^2 + r''^2 + \cdots \tag{3.}\]
Elemente\FA{q-F100-5-4}
\[x_{\alpha\beta} \quad , \qquad x'_{\alpha\beta} \quad , \qquad x''_{\alpha\beta}, \cdots \tag{4.}\]
der \(k\) verschiedenen Determinanten \(\Phi,\penalty300  \Phi',\penalty300  \Phi'',\penalty300  \cdots\) der Grade \(r,\penalty300  r',\penalty300  r'',\penalty300  \cdots\) sind lauter unabhängige Variable. Die Determinante der mit \((\varepsilon)\) homomorphen \textsc{Dedekind}schen Gruppe \((\vartheta)\) ist \(\Pi\Phi^{r}\), der Exponent \(r\) von \(\Phi\) ist dem Grade des Primfaktors gleich.

Man kann die \(n\) Grundzahlen von \((\varepsilon)\) so wählen, daß \(\varepsilon_{m+1}, \cdots \varepsilon_n\) die Basis des Radikals \((\eta)\) bilden, und daß die Größen \Go{de-q-F100-5-4}{(4.)} die Koordinaten \NFolio{F100}{642}von \(\varepsilon_1, \cdots \varepsilon_m\) werden. Diese \(m\) Grundzahlen bezeichne ich daher mit\FA{q-F100-5-5}
\[\varepsilon_{\alpha\beta}, \quad \varepsilon'_{\alpha\beta}, \quad \varepsilon''_{\alpha\beta}, \cdots, \tag{5.}\]
jene \(n-m\) mit \(\eta_1, \cdots \eta_{n-m}\), so daß
\[x = \sum x_{\alpha\beta} \varepsilon_{\alpha\beta} + \sum x'_{\alpha\beta} \varepsilon'_{\alpha\beta} + \sum x''_{\alpha\beta} \varepsilon''_{\alpha\beta} + \cdots + \sum y_r \eta_r \tag{6.}\]
eine beliebige Größe von \((\varepsilon)\) wird. Die charakteristische Determinante von \(S(x)\) ist dann
\[|S(ue-x)| = \Pi |ue_{\alpha\beta} - x_{\alpha\beta}|^{s}. \tag{7.}\]
Zwischen den Grundzahlen \Go{de-q-F100-5-5}{(5.)} bestehen die Relationen\FA{q-F100-5-8}
\[\varepsilon_{\alpha\beta} \varepsilon_{\beta\gamma} \equiv \varepsilon_{\alpha\gamma} \quad , \qquad \varepsilon_{\alpha\delta} \varepsilon_{\beta\gamma} \equiv 0 \quad , \qquad \varepsilon_{\alpha\delta} \varepsilon'_{\beta\gamma} \equiv 0 \pmod{\eta}, \tag{8.}\]
in der zweiten sind \(\beta\) und \(\delta\) als verschieden vorausgesetzt. Es ist zu zeigen, daß sich die Grundzahlen \Go{de-q-F100-5-5}{(5.)} mod. \((\eta)\) so abändern lassen, daß diese Gleichungen absolut gelten. Sei
\[z = a_1 \varepsilon_{11} + \cdots + a_r \varepsilon_{rr} + a_{r+1} \varepsilon'_{11} + \cdots + a_{r+r'} \varepsilon'_{r'r'} + \cdots,\]
oder wenn man
\[\varepsilon_{11} = \varepsilon_1, \cdots \varepsilon_{rr} = \varepsilon_r \quad , \qquad \varepsilon'_{11} = \varepsilon_{r+1}, \cdots \varepsilon'_{r'r'} = \varepsilon_{r+r'}, \cdots \tag{9.}\]
setzt, \(z = \sum \varepsilon_{\lambda} a_{\lambda}\). Die
\[p = r + r' + r'' + \cdots \tag{10.}\]
Koordinaten \(a_{\lambda}\) können in irgend einer bestimmten Weise gewählt werden, nur sollen sie alle untereinander verschieden sein. Dann ist
\[\varphi(u) = |S(ue-z)| = (u-a_1)^{s} \cdots (u-a_r)^{s} (u-a_{r+1})^{s'} \cdots (u-a_{r+r'})^{s'} \cdots,\]
und wenn \(f(u)\) eine ganze Funktion von \(u\) ist, nach \Go{de-q-F100-5-8}{(8.)}
\[f((z)) \equiv \sum \varepsilon_{\lambda} f(a_{\lambda}) \pmod{\eta}.\]

Wie in \Go{de-F100-s3}{§ 3}, \Go{de-q-F100-3-3}{(3.)} bestimme ich nun \(p\) ganze Funktionen \(f_{\lambda}(u)\) so, daß \((u-a_1)^{s} f_1(u)\) durch \(\varphi(u)\) und \(f_1(u) - 1\) durch \((u-a_1)^{s}\) teilbar ist. Dann ist
\[f_{\lambda}((z))^2 = f_{\lambda}((z)) \quad , \qquad f_{\varkappa}((z)) f_{\lambda}((z)) = 0 \tag{11*.}\]
und
\[\sum f_{\lambda}((z)) = e. \tag{12*.}\]

Ferner ist \(f_{\lambda}((z)) \equiv \varepsilon_{\lambda} \pmod{\eta}\), und daher kann man \(\varepsilon_{\lambda} \pmod{\eta}\) so abändern, daß \(f_{\lambda}(z) = \varepsilon_{\lambda}\)\Sic{f550} wird. Dann ist\FA{q-F100-5-11}
\[\varepsilon_{\alpha\alpha}^2 = \varepsilon_{\alpha\alpha} \quad , \qquad \varepsilon_{\alpha\alpha} \varepsilon_{\beta\beta} = 0 \quad , \qquad \varepsilon_{\alpha\alpha} \varepsilon'_{\beta\beta} = 0 \tag{11.}\]
und\FA{q-F100-5-12}
\[\sum \varepsilon_{\lambda} = e. \tag{12.}\]

\NFolio{F100}{643}Nun ist nach \Go{de-q-F100-5-8}{(8.)}
\[\varepsilon_{\alpha\beta} \equiv \varepsilon_{\alpha\alpha} \varepsilon_{\alpha\beta} \varepsilon_{\beta\beta} \quad , \qquad \varepsilon'_{\alpha\beta} \equiv \varepsilon'_{\alpha\alpha} \varepsilon'_{\alpha\beta} \varepsilon'_{\beta\beta}, \cdots \pmod{\eta}.\]

Ist \(\alpha = \beta\), so gelten die Gleichungen absolut. Ist \(\alpha\) von \(\beta\) verschieden, so ersetze man \(\varepsilon_{\alpha\beta}\) durch \(\varepsilon_{\alpha\alpha} \varepsilon_{\alpha\beta} \varepsilon_{\beta\beta}\). Dadurch wird diese Grundzahl \(\pmod{\eta}\) so abgeändert, daß nach \Go{de-q-F100-5-11}{(11.)} jetzt\FA{q-F100-5-13}
\[\varepsilon_{\alpha\alpha} \varepsilon_{\alpha\beta} = \varepsilon_{\alpha\beta} \quad , \qquad \varepsilon_{\alpha\beta} \varepsilon_{\beta\beta} = \varepsilon_{\alpha\beta} \tag{13.}\]
und\FA{q-F100-5-14}
\[\varepsilon_{\alpha\beta} \varepsilon_{\delta\gamma} = 0 \quad , \qquad \varepsilon_{\alpha\beta} \varepsilon'_{\delta\gamma} = 0 \tag{14.}\]
ist, falls in der ersten Gleichung \(\delta\) von \(\beta\) verschieden ist.

Die Grundzahlen \(\varepsilon_{\alpha\alpha},\penalty300  \varepsilon'_{\alpha\alpha},\penalty300  \cdots\) ändere ich nicht weiter ab, wohl aber die Grundzahlen \(\varepsilon_{\alpha\beta},\penalty300  \varepsilon'_{\alpha\beta},\penalty300  \cdots\), doch so, daß die bereits gewonnenen Relationen bestehen bleiben. Ist \(\eta\) eine beliebige Größe von \((\varepsilon)\), so nenne ich
\[\varepsilon_{\varkappa} \eta \varepsilon_{\lambda} = \eta_{\varkappa\lambda} \tag{15.}\]
eine Größe vom Typus \((\varkappa, \lambda)\). Sie genügt den Gleichungen
\[\varepsilon_{\varkappa} \eta_{\varkappa\lambda} = \eta_{\varkappa\lambda} \quad , \qquad \eta_{\varkappa\lambda} \varepsilon_{\lambda} = \eta_{\varkappa\lambda}, \tag{16.}\]
und wenn \(\mu\) von \(\varkappa\), und \(\nu\) von \(\lambda\) verschieden ist,\FA{q-F100-5-17}
\[\varepsilon_{\mu} \eta_{\varkappa\lambda} = 0 \quad , \qquad \eta_{\varkappa\lambda} \varepsilon_{\nu} = 0. \tag{17.}\]

Ist \(\eta\) eine Größe der invarianten Untergruppe \((\eta)\), so gehört auch \(\eta_{\varkappa\lambda}\) dem Radikal an. Dann kann man \(\varepsilon_{\alpha\beta}\) um eine beliebige Wurzelgröße \(\eta_{\alpha\beta}\) vom Typus \((\alpha, \beta)\) abändern, ohne daß die Gleichungen \Go{de-q-F100-5-13}{(13.)} und \Go{de-q-F100-5-14}{(14.)} sich ändern.

Nun ist \(\varepsilon_{\alpha\beta} \varepsilon_{\beta\alpha} \equiv \varepsilon_{\alpha\alpha}\), also\FA{q-F100-5-18}
\[\varepsilon_{\alpha\beta} \varepsilon_{\beta\alpha} = \varepsilon_{\alpha\alpha} - \eta_{\alpha\alpha}, \tag{18.}\]
wo \(\eta_{\alpha\alpha}\) eine Größe von \((\eta)\) ist, und zwar nach \Go{de-q-F100-5-13}{(13.)} eine solche vom Typus \((\alpha, \alpha)\). Daher ist die rechte Seite gleich \(\varepsilon_{\alpha\alpha}(e - \eta_{\alpha\alpha})\). Aus der Gleichung
\[e - x^{l} = (e-x)(x^0 + x + \cdots + x^{l-1})\]
folgt
\[e = (e-x)(x^0 + x + \cdots + x^{l-1})\]
falls \(x^{l} = 0\) ist. Ist nun \(\eta_{\alpha\alpha}^{l} = 0\), so multipliziere man die Gleichung \Go{de-q-F100-5-18}{(18.)} rechts mit
\[\eta_{\alpha\alpha}^{0} + \eta_{\alpha\alpha} + \cdots + \eta_{\alpha\alpha}^{l-1}.\]
Dann erhält man
\[\varepsilon_{\alpha\beta}(\varepsilon_{\beta\alpha} + \eta_{\beta\alpha}) = \varepsilon_{\alpha\alpha},\]
wo
\[\eta_{\beta\alpha} = \varepsilon_{\beta\alpha}(\eta_{\alpha\alpha} + \eta_{\alpha\alpha}^{2} + \cdots + \eta_{\alpha\alpha}^{l-1})\] \NFolio{F100}{644}eine Wurzelgröße vom Typus \((\beta, \alpha)\) ist. Ändert man also \(\varepsilon_{\beta\alpha}\) um \(\eta_{\beta\alpha}\) ab, so wird
\[\varepsilon_{\alpha\beta} \varepsilon_{\beta\alpha} = \varepsilon_{\alpha\alpha}. \tag{19.}\]
Dann ist aber auch immer (C. 52).
\[\varepsilon_{\beta\alpha} \varepsilon_{\alpha\beta} = \varepsilon_{\beta\beta}. \tag{20.}\]
Denn zunächst ist \(\varepsilon_{\beta\alpha} \varepsilon_{\alpha\beta} = \varepsilon_{\beta\beta} - \eta_{\beta\beta}\), und daraus ergibt sich wie eben \(\varepsilon_{\beta\alpha}(\varepsilon_{\alpha\beta} + \eta_{\alpha\beta}) = \varepsilon_{\beta\beta}\), also wenn man links mit \(\varepsilon_{\alpha\beta}\) multipliziert, \(\varepsilon_{\alpha\beta} + \eta_{\alpha\beta} = \varepsilon_{\alpha\beta}\) und mithin \(\eta_{\alpha\beta} = 0\).

Nun wähle man \(\varepsilon_{12}, \cdots \varepsilon_{1r}\) irgendwie (C. 67) den bisher aufgestellten Relationen gemäß, alsdann \(\varepsilon_{21}, \cdots \varepsilon_{r1}\) so, daß \(\varepsilon_{1\alpha} \varepsilon_{\alpha 1} = \varepsilon_{11}\), und folglich auch \(\varepsilon_{\alpha 1} \varepsilon_{1\alpha} = \varepsilon_{\alpha\alpha}\) ist. Dann gilt die Gleichung\FA{q-F100-5-21}
\[\varepsilon_{\alpha\beta} = \varepsilon_{\alpha 1} \varepsilon_{1\beta}, \tag{21.}\]
falls \(\alpha = 1\) oder \(\beta = 1\) oder \(\alpha = \beta\) ist, also für die Fälle, wo bereits über \(\varepsilon_{\alpha\beta}\) verfügt ist. Sind aber \(\alpha\) und \(\beta\) verschieden und beide \(> 1\), so ist \(\varepsilon_{\alpha\beta} = \varepsilon_{\alpha 1} \varepsilon_{1\beta} + \eta_{\alpha\beta}\), wo \(\eta_{\alpha\beta}\) eine Wurzelgröße vom Typus \((\alpha, \beta)\) ist. Daher kann man \(\varepsilon_{\alpha\beta}\) so abändern, daß die Gleichung \Go{de-q-F100-5-21}{(21.)} erfüllt wird. Dann ist
\[\varepsilon_{\alpha\beta} \varepsilon_{\beta\gamma} = \varepsilon_{\alpha 1}(\varepsilon_{1\beta} \varepsilon_{\beta 1})\varepsilon_{1\gamma} = \varepsilon_{\alpha 1} \varepsilon_{11} \varepsilon_{1\gamma} = \varepsilon_{\alpha 1} \varepsilon_{1\gamma} = \varepsilon_{\alpha\gamma}.\]
Die Gleichungen \Go{de-q-F100-5-8}{(8.)} gelten jetzt alle absolut, und mithin sind die \(m\) Größen \Go{de-q-F100-5-5}{(5.)} die Grundzahlen einer Gruppe \((\vartheta)\).

Nach \Go{de-q-F100-5-12}{(12.)} ist
\[\eta = (\varepsilon_1 + \cdots + \varepsilon_p)\, \eta\, (\varepsilon_1 + \cdots + \varepsilon_p) = \sum (\varepsilon_{\varkappa} \eta \varepsilon_{\lambda}).\]
Daher kann man die Wurzelgrößen alle aus den \((n-m)p^2\) Größen \(\varepsilon_{\varkappa} \eta_{\nu} \varepsilon_{\lambda}\) zusammensetzen. Wählt man aus diesen ein System unabhängiger aus, so gehört auch jede der Grundzahlen des Radikals zu einem bestimmten Typus \((\varkappa, \lambda)\). In der Untergruppe \((\vartheta)\) hat \(\varepsilon_{\alpha\beta}\), falls \(\alpha\) und \(\beta\) zwei der Zahlen von 1 bis \(r\) sind, den Typus \((\alpha, \beta)\). Dagegen enthält sie z. B. keine Größe vom Typus \((1, r+1)\).

Werden die \(n\) Grundzahlen von \((\varepsilon)\) in der angegebenen Weise gewählt, so lassen sich nach \Go{de-q-F100-5-17}{(17.)} alle Größen \(\xi_{\varkappa\lambda}\) vom Typus \((\varkappa, \lambda)\) nur durch die Grundzahlen ausdrücken, die denselben Typus haben. Die Grundzahlen vom Typus \((1, 1)\) bilden die Basis einer Gruppe, wofür \(\varepsilon_1 = \varepsilon_{11}\) die Haupteinheit und zugleich die einzige Einheit ist. Die übrigen Grundzahlen vom Typus \((1, 1)\) bilden die Basis ihres Radikals. Sind \(\alpha\) und \(\beta\) zwei der Zahlen \(1, 2 \cdots r\), so ist von den beiden Gleichungen
\[\varepsilon_{\alpha\beta} \xi_{\beta\lambda} = \xi_{\alpha\lambda} \quad , \qquad \varepsilon_{\beta\alpha} \xi_{\alpha\lambda} = \xi_{\beta\lambda}\]
jede die Folge der anderen. Daher erhält man (C. 57) alle Größen vom Typus \((\beta, \lambda)\), indem man \(\varepsilon_{\beta\alpha}\) mit allen Größen vom Typus \((\alpha, \lambda)\) multipliziert.

\NFolio{F100}{645}Ferner bilden alle Grundzahlen vom Typus
\[\begin{aligned} &(1, 1), (1, r+1), (1, r+r'+1), \cdots (r+1, 1)(r+1, r+r), (r+1, r+r'+1), \cdots \\ &(r+r'+1, 1), (r+r'+1, r+1), (r+r'+1, r+r'+1), \cdots \end{aligned}\text{\Sic{f551}}\]
zusammengenommen die Basis einer Gruppe \((\varepsilon')\), die \(k\) unter ihnen enthaltenen Größen von \((\vartheta)\), \(\varepsilon_1,\penalty300  \varepsilon_{r+1},\penalty300  \varepsilon_{r+r'+1},\penalty300  \cdots\) bilden die Basis einer kommutativen \textsc{Dedekind}schen Gruppe \((\vartheta')\), die übrigen die Basis einer Wurzelgruppe \((\eta')\), die eine invariante Untergruppe von \((\varepsilon')\) ist. Nach \Go{de-F100}{§ 1} ist daher \((\eta')\) das Radikal von \((\varepsilon')\). Da \((\vartheta')\) eine kommutative Gruppe ist, so zerfällt die Determinante von \((\varepsilon')\) in lauter lineare Faktoren. Wie sich aus den Relationen zwischen den Grundzahlen dieser Gruppe \((\varepsilon')\) die zwischen den Grundzahlen von \((\varepsilon)\) ableiten lassen, hat Hr. \textsc{Cartan} (C. 57--60) so ausführlich dargelegt, daß ich darauf hier nicht zurückkommen will.

\selectlanguage{german}\frenchspacing
\UnitStart{F58}{1}{1903e. Ein Fundamentalsatz der Gruppentheorie}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1903, pp.~987–991}
\NFolio{F58}{987}\ChapTitle{Über einen Fundamentalsatz der Gruppentheorie.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Die Ordnung einer Gruppe ist durch die Ordnung jedes ihrer Elemente teilbar. Diesen elementaren Satz habe ich in meiner Arbeit \emph{\Go{de-F46}{Verallgemeinerung des \textsc{Sylow}schen Satzes}}, Sitzungsberichte 1895, in folgender Art umgekehrt:

I. \emph{Ist \(n\) ein Divisor der Ordnung einer Gruppe, so ist die Anzahl der Elemente der Gruppe, die der Gleichung \(X^n = E\) genügen, ein Vielfaches von \(n\).}

Der dort geführte Beweis ist ziemlich umständlich und wenig durchsichtig. Zu einem naturgemäßeren bin ich erst gekommen, nachdem es mir gelungen war, den Satz zu verallgemeinern:

II. \emph{Die Anzahl der Elemente einer Gruppe der Ordnung \(h\), die der Gleichung \(X^n = A\) genügen, ist durch den größten gemeinsamen Divisor von \(n\) und \(g\) teilbar, wenn \(g\) die Anzahl der mit dem Elemente \(A\) der Gruppe vertauschbaren, also \(\frac{h}{g}\) die Anzahl der mit \(A\) konjugierten Elemente der Gruppe ist.}

Oder einfacher:

III. \emph{Ist \(A\) ein invariantes Element einer Gruppe und \(n\) ein Divisor ihrer Ordnung, so ist die Anzahl der Elemente der Gruppe, die der Gleichung \(X^n = A\) genügen, ein Vielfaches von \(n\).}

Wie im ersten Satze ist also die Anzahl der Lösungen \(kn\). Es besteht aber der Unterschied, daß dort stets \(k > 0\) ist, während hier auch \(k = 0\) sein kann. Im letzteren Falle bedarf der Satz keines Beweises; man kann daher bei seiner Herleitung stets voraussetzen, daß es in der Gruppe \(\mathfrak{H}\) ein der Gleichung \(X^n = A\) genügendes Element \(X\) gibt.

Es ist leicht, den Satz II, der den Satz III als besonderen Fall enthält, umgekehrt aus diesem abzuleiten. Denn wenn \(X^n = A\) ist, so ist das Element \(X\) mit \(A\) vertauschbar, gehört also der Gruppe \(\mathfrak{G}\) an, die von allen mit \(A\) vertauschbaren Elementen von \(\mathfrak{H}\) gebildet wird. In dieser aber ist \(A\) ein invariantes Element.

\NFolio{F58}{988}Ist \(g\) die Ordnung von \(\mathfrak{G}\), so ist \(X^g = E\). Ist also \(d\) der größte gemeinsame Divisor von \(n\) und \(g\), so ist \(A^{\frac{g}{d}} = (X^g)^{\frac{n}{d}} = E\). Dafür, daß die Gleichung \(X^n = A\) eine Lösung besitzt, ist folglich die Bedingung \(A^{\frac{g}{d}} = E\) notwendig (aber nicht hinreichend). Bestimmt man nun \(r\) und \(s\) so, daß \(nr - gs = d\) wird, so ergibt sich aus \(X^n = A\) und \(X^g = E\) die Gleichung \(X^d = A^r\), und umgekehrt aus dieser \(X^n = (A^r)^{\frac{n}{d}} = A(A^{\frac{g}{d}})^s = A\). Da \(d\) ein Divisor von \(g\), und \(A\) ein invariantes Element von \(\mathfrak{G}\) ist, so enthält \(\mathfrak{G}\) nach Satz III \(kd\) Elemente, die der Gleichung \(X^d = A^r\) genügen, und dies sind auch die sämtlichen Elemente von \(\mathfrak{H}\), welche die Gleichung \(X^n = A\) befriedigen.

\Head{\SecMark{F58-s2}{§ 2}§ 2.}
Ehe ich zum Beweise des Satzes II oder III übergehe, will ich ihn noch weiter verallgemeinern:

IV. \emph{Bilden die Elemente \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) einen invarianten Komplex in einer Gruppe der Ordnung \(h\), so ist die Anzahl der Elemente der Gruppe, die einer der Gleichungen \(X^n = A\) oder \(B\) oder \(C \cdots\) genügen, durch den größten gemeinsamen Divisor von \(n\) und \(h\) teilbar.}

Oder einfacher:

V. \emph{Ist \(n\) ein Divisor der Ordnung einer Gruppe, worin die Elemente \(A,\penalty300  B,\penalty300  C \cdots\) einen invarianten Komplex bilden, so ist die Anzahl der Elemente der Gruppe, die einer der Gleichungen \(X^n = A\) oder \(B\) oder \(C \cdots\) genügen, ein Vielfaches von \(n\).}

Ein Komplex \(\mathfrak{A} = A + B + C + \cdots\) von Elementen der Gruppe \(\mathfrak{H}\) heißt ein invarianter, wenn er mit jedem Elemente \(R\) von \(\mathfrak{H}\) vertauschbar ist, \(\mathfrak{A}R = R\mathfrak{A}\), oder wenn jeder der mit \(\mathfrak{A}\) konjugierten Komplexe \(R^{-1}\mathfrak{A}R = \mathfrak{A}\) ist. Ist also \(A\) in \(\mathfrak{A}\) enthalten, so ist es auch \(R^{-1}AR\). Durchläuft \(R\) alle Elemente von \(\mathfrak{H}\), so bilden die mit \(A\) konjugierten Elemente \(R^{-1}AR\) einen invarianten Komplex einfachster Art, und jeder andere entsteht durch Vereinigung von mehreren solchen. Es genügt daher den Satz für invariante Komplexe zu beweisen, deren Elemente alle miteinander konjugiert sind. Die Bedingung für \(X\) kann in der Form \(X^n < \mathfrak{A}\) geschrieben werden, d. h. die \(n\)\textsuperscript{te} Potenz des Elementes \(X\) soll in dem invarianten Komplex \(\mathfrak{A}\) enthalten sein.

Ist \(g\) die Anzahl der mit \(A\) vertauschbaren Elemente von \(\mathfrak{H}\), so ist \(\frac{h}{g}\) die Anzahl der verschiedenen mit \(A\) konjugierten Elemente \(A,\penalty300  B,\penalty300  C \cdots\). Ist \(B = R^{-1}AR\) und \(Y = R^{-1}XR\), so ist \(Y^n = B\), falls \(X^n = A\) ist. Jede der \(\frac{h}{g}\) Gleichungen \(X^n = A\) oder \(B\) oder \(C \cdots\) hat daher \NFolio{F58}{989}gleich viele Lösungen, und zwar nach Satz II \(kd\) Lösungen, wenn \(d\) der größte gemeinsame Divisor von \(n\) und \(g\) ist. Zusammen haben sie demnach \(l = \frac{kdh}{g}\) Lösungen. Da \(d = nr - gs\) ist, so ist \(l = kr\frac{h}{g}n - ksh\) durch den größten gemeinsamen Divisor von \(n\) und \(h\) teilbar.

Der Satz IV kann aus V in derselben Weise erhalten werden wie der Satz II aus III. Bei dieser Herleitung kann man annehmen, daß \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) die mit \(A\) konjugierten Elemente von \(\mathfrak{H}\) sind.

\Head{\SecMark{F58-s3}{§ 3}§ 3.}
Ich schicke dem Beweise zwei Hilfssätze voraus:

VI. \emph{Ist die Ordnung des Elementes \(A\) einer Gruppe durch jede in \(n\) aufgehende Primzahl teilbar, so ist die Anzahl der Elemente der Gruppe, die der Gleichung \(X^n = A\) genügen, ein Vielfaches von \(n\).}

Hier bedeutet \(A\) ein beliebiges Element von \(\mathfrak{H}\), nicht, wie in Satz III ein invariantes. Ist \(k\) die Ordnung von \(A\), so ist \(X^{nk} = A^k = E\). Ist aber \(p\) irgend eine in \(nk\) aufgehende Primzahl, so geht \(p\) nach Voraussetzung auch in \(k\) auf. Mithin ist \(X^{\frac{nk}{p}} = A^{\frac{k}{p}}\) von \(E\) verschieden. Daher ist \(nk\) die Ordnung von \(X\). Beiläufig folgt daraus, daß \(h\) durch \(n\) (und sogar \(g\) durch \(nk\)) teilbar ist. Diese Eigenschaft, die bei den obigen Sätzen vorausgesetzt werden mußte, ist hier eine Folge der übrigen Bedingungen und der Annahme, daß die Gleichung \(X^n = A\) mindestens eine Lösung besitzt.

Die Lösungen der Gleichung \(X^n = A\) teile ich in Klassen, indem ich zwei Lösungen zu derselben Klasse rechne, wenn jede eine Potenz der andern ist. Ist \(l \equiv 1 \pmod{k}\), so ist \((X^l)^n = A^l = A\). Damit umgekehrt eine Potenz von \(X\), \(Y = X^l\) der Gleichung \(Y^n = A\) genüge, muß \(l \equiv 1 \pmod{k}\) sein. Dann ist aber \(l\) zu \(nk\) teilerfremd, und mithin kann man \(m\) so bestimmen, daß \(lm \equiv 1 \pmod{nk}\) und folglich \(X = Y^m\) wird. Die Anzahl der \(\pmod{nk}\) verschiedenen Lösungen der Kongruenz \(l \equiv 1 \pmod{k}\) ist gleich \(n\). Daher besteht jede Klasse aus genau \(n\) Elementen, und folglich ist die gesamte Anzahl der Lösungen der Gleichung \(X^n = A\) durch \(n\) teilbar.

Der Vollständigkeit halber beweise ich auch den andern Hilfssatz:

VII. \emph{Eine kommutative Gruppe, deren Ordnung durch die Primzahl \(p\) teilbar ist, enthält ein Element der Ordnung \(p\).}

Sei \(h\) die Ordnung der kommutativen Gruppe \(\mathfrak{H}\), und \(p\) eine in \(h\) aufgehende Primzahl. Für Gruppen, deren Ordnung \(< h\) ist, sei der Satz bereits bewiesen. Sei \(A\) ein von \(E\) verschiedenes Element von \(\mathfrak{H}\), \(k\) seine Ordnung, \(q\) eine in \(k\) aufgehende Primzahl. Dann ist \NFolio{F58}{990}\(A^{\frac{k}{q}} = B\) ein Element der Ordnung \(q\). Ist \(q = p\), so ist der Satz bewiesen. Im andern Falle sei \(\mathfrak{B}\) die von den Potenzen von \(B\) gebildete Gruppe. Dann ist die Ordnung \(\frac{h}{q}\) der Gruppe \(\frac{\mathfrak{H}}{\mathfrak{B}}\) durch \(p\) teilbar und \(< h\). Daher enthält sie ein Element \(\mathfrak{B}C\) der Ordnung \(p\), d. h. \(C^p\) ist in \(\mathfrak{B}\) enthalten, aber \(C\) nicht. Demnach ist die Ordnung von \(C\) entweder \(p\) oder \(pq\). Im letzteren Falle hat \(C^q\) die Ordnung \(p\).

Einen anderen, ebenso einfachen Beweis für diesen Hilfssatz habe ich in meiner Arbeit \emph{\Go{de-F33}{Neuer Beweis des \textsc{Sylow}schen Satzes}}, \textsc{Crelles} Journal Bd. 100, gegeben.

\Head{\SecMark{F58-s4}{§ 4}§ 4.}
Die Sätze II---V sind, da aus jedem die andern folgen, nur verschiedene Formen eines und desselben Satzes. Für den Induktionsschluß, worauf ich den Beweis gründen werde, erweist sich der Satz V als die geeignetste Form.

Sind \(r\) und \(s\) relative Primzahlen, so gilt der Satz V für den Exponenten \(n = rs\), falls er für die Exponenten \(r\) und \(s\) gilt. Denn sei \(\mathfrak{A}\) ein invarianter Komplex in \(\mathfrak{H}\). Hat dann die Bedingung \(Y^r < \mathfrak{A}\) keine Lösung, so hat auch die Bedingung \(X^n < \mathfrak{A}\) keine, weil sich aus jeder Lösung \(X\) der letzteren die Lösung \(Y = X^s\) der ersteren ergibt. Besitzt aber die Bedingung \(Y^r < \mathfrak{A}\) Lösungen, so bilden sie einen invarianten Komplex \(\mathfrak{B}\), und die Anzahl \(l\) der Lösungen der Bedingung \(X^n < \mathfrak{A}\) ist gleich der Anzahl der Lösungen der Bedingung \(X^s < \mathfrak{B}\). Diese Zahl ist aber nach Voraussetzung durch \(s\) teilbar. Ebenso beweist man, daß \(l\) durch \(r\) teilbar ist. Sind also \(r\) und \(s\) teilerfremd, so ist \(l\) auch durch \(n = rs\) teilbar. Demnach genügt es, den Satz V für den Fall zu beweisen, wo \(n = p^\nu\) eine in \(h\) aufgehende Potenz einer Primzahl \(p\) ist.

Ferner setze ich ihn für jede (echte) Untergruppe \(\mathfrak{G}\) von \(\mathfrak{H}\) bereits als bewiesen voraus. Dann gilt für die Gruppe \(\mathfrak{G}\) auch der Satz IV. Ich teile nun die Elemente von \(\mathfrak{H}\) in Klassen konjugierter Elemente \(\mathfrak{H} = \mathfrak{A} + \mathfrak{B} + \mathfrak{C} + \cdots\). Ist \(A\) nicht ein invariantes Element von \(\mathfrak{H}\), so bilden die mit \(A\) konjugierten Elemente einen Komplex \(\mathfrak{A} = A + B + C + \cdots\), dessen Ordnung \(\frac{h}{g} > 1\) ist, und die mit \(A\) vertauschbaren Elemente von \(\mathfrak{H}\) eine Gruppe \(\mathfrak{G}\), deren Ordnung \(g < h\) ist. Die Gleichung \(X^n = A\) hat in \(\mathfrak{H}\) dieselben Lösungen wie in \(\mathfrak{G}\). Nach unserem Induktionsschlusse ist diese Anzahl durch den größten gemeinsamen Divisor von \(n\) und \(g\) teilbar. Daraus folgt aber, wie in \Go{de-F58-s2}{§ 2}, daß die Anzahl der Lösungen der Bedingung \(X^n < \mathfrak{A}\) ein Vielfaches von \(n\) ist.

\NFolio{F58}{991}Demnach ist für die Gruppe \(\mathfrak{H}\) nur noch der Satz III zu beweisen. Ist \(n = p^\nu\), und ist die Ordnung des invarianten Elementes \(A\) durch \(p\) teilbar, so ergibt sich die Behauptung aus Satz VI.

Die invarianten Elemente von \(\mathfrak{H}\), deren Ordnung nicht durch \(p\) teilbar ist, bilden eine Gruppe \(\mathfrak{F}\), deren Ordnung \(f\) nach Satz VII nicht durch \(p\) teilbar ist. Die Anzahl der Lösungen der Bedingung \(X^n < \mathfrak{H}\) ist gleich \(h\), also durch \(n\) teilbar. Ist \(\mathfrak{B}\) irgend einer der obigen Komplexe, der nicht in \(\mathfrak{F}\) enthalten ist, so ist auch die Anzahl der Lösungen der Bedingung \(X^n < \mathfrak{B}\) durch \(n\) teilbar. Folglich ist es auch die Anzahl der Lösungen der Bedingung \(X^n < \mathfrak{F}\).

Da \(n = p^\nu\) zu \(f\) teilerfremd ist, so kann man \(m\) so bestimmen, daß \(mn \equiv 1 \pmod{f}\) ist. Ist dann \(A\) ein Element von \(\mathfrak{F}\), so ist \(A^f = E\), und folglich ist, wenn \(A^m = B\) ist, \(B^n = A\). Ist also \(X^n = A\) und \(X = BY\), so ist, weil \(B\) ein invariantes Element von \(\mathfrak{H}\), also mit \(X\) und \(Y\) vertauschbar ist, \(Y^n = E\), und umgekehrt folgt aus \(Y^n = E\) die Gleichung \(X^n = A\). Die Anzahl \(l\) ihrer Lösungen ist also für jedes der \(f\) Elemente \(A\) von \(\mathfrak{F}\) dieselbe. Der Bedingung \(X^n < \mathfrak{F}\) genügen demnach \(fl\) Elemente von \(\mathfrak{H}\). Diese Zahl ist, wie oben gezeigt, durch \(n = p^\nu\) teilbar, während \(f\) nicht durch \(p\) teilbar ist. Folglich ist \(l\) ein Vielfaches von \(n\). Auch für den Satz I, den ich bei dieser Herleitung nicht benutzt habe, ist damit ein neuer Beweis geführt.

\selectlanguage{german}\frenchspacing
\UnitStart{F59}{1}{1904. Charaktere der mehrfach transitiven Gruppen}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1904, pp.~558–571}
\NFolio{F59}{558}\ChapTitle{Über die Charaktere der mehrfach transitiven Gruppen.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Eine zweifach transitive Gruppe von Permutationen hat den Charakter \(\chi(R) = \alpha - 1\), wenn \(\alpha\) die Anzahl der Symbole ist, welche die Substitution \(R\) ungeändert läßt. Dieser bekannte Satz bildet das erste Glied einer Reihe von Sätzen, die ich im folgenden entwickle: Eine vierfach transitive Gruppe besitzt außerdem die beiden Charaktere \(\frac{1}{2}\alpha(\alpha-3)+\beta\) und \(\frac{1}{2}(\alpha-1)(\alpha-2)-\beta\), wo \(\beta\) die Anzahl der binären Zyklen in der Substitution \(R\) ist. Bei noch höherer Transitivität hat die Gruppe noch andere Charaktere mit der symmetrischen Gruppe desselben Grades gemeinsam (\Go{de-F59-s3}{§ 3}). Diese Ergebnisse leite ich aus einem von Hrn. \textsc{Netto} gefundenen Satze über Substitutionengruppen (\Go{de-F59-s1}{§ 1}) ab.

Bei diesem Anlaß teile ich (\Go{de-F59-s4}{§ 4}) eine neue Darstellung der Charaktere der symmetrischen Gruppe mit, die für ihre Berechnung ganz besonders geeignet scheint. Mit Hilfe der gewonnenen Resultate berechne ich zum Schluß die Charaktere der beiden von \textsc{Mathieu} entdeckten fünffach transitiven Gruppen der Grade 12 und 24.

\Head{\SecMark{F59-s1}{§ 1}§ 1.}
Durch eine Verallgemeinerung von Sätzen, die von \textsc{Cauchy} und von mir aufgestellt waren, ist Hr. \textsc{Netto} in § 1 und § 2 seiner Arbeit \emph{Untersuchungen aus der Theorie der Substitutionen-Gruppen}, \textsc{Crelle's} Journal, Bd. 103 zu folgenden Resultaten gelangt:

I. \emph{Multipliziert man die Anzahl der Zyklen des Grades \(s\), die in allen Substitutionen einer Gruppe der Ordnung \(h\) vorkommen, mit der Zahl \(s\), so erhält man ein Vielfaches von \(h\), und wenn die Gruppe \(s\)-fach transitiv ist, die Zahl \(h\) selbst.}

II. \emph{Multipliziert man die Anzahl der Kombinationen von \(\varkappa\) Zyklen des Grades \(1\), \(\lambda\) Zyklen des Grades \(2\), \(\mu\) Zyklen des Grades \(3\) usw., die in allen Substitutionen einer Gruppe der Ordnung \(h\) vorkommen, mit der Zahl} \NFolio{F59}{559}\emph{\(s = 1^{\varkappa}\varkappa!\; 2^{\lambda}\lambda!\; 3^{\mu}\mu!\; \cdots\), so erhält man ein Vielfaches von \(h\), und wenn die Gruppe \(r = (\varkappa + 2\lambda + 3\mu + \cdots)\)-fach transitiv ist, die Zahl \(h\) selbst.}

Da dieser Satz die Grundlage der folgenden Untersuchung bildet, will ich hier auch seinen Beweis entwickeln.

Man schreibe \(\varkappa + \lambda + \mu + \cdots\) leere Klammern auf, von denen \(\varkappa\) einen Platz, \(\lambda\) zwei Plätze, \(\mu\) drei Plätze usw. enthalten. Man nehme \(\varkappa + 2\lambda + 3\mu + \cdots = r\) verschiedene Symbole und setze sie in allen möglichen Anordnungen an die leeren Plätze. Dann erhält man alle Substitutionen dieser Symbole, die aus \(\varkappa\) Zyklen des Grades \(1\), \(\lambda\) Zyklen des Grades \(2\), \(\mu\) Zyklen des Grades \(3\) usw. bestehen, und jede dieser Substitutionen \(s = 1^{\varkappa}\varkappa!\; 2^{\lambda}\lambda!\; 3^{\mu}\mu!\; \cdots\) mal.

Nun sei gegeben eine Gruppe \(\mathfrak{H}\) des Grades \(n\) und der Ordnung \(h\). Aus den \(n\) Symbolen wähle man \(r(\leq n)\) verschiedene \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\) aus. Durch die \(h\) Substitutionen der Gruppe \(\mathfrak{H}\) mögen sie in \(\alpha',\penalty300  \beta',\penalty300  \gamma',\penalty300  \cdots \vartheta'\), in \(\alpha'',\penalty300  \beta'',\penalty300  \gamma'',\penalty300  \cdots \vartheta''\) usw. übergeführt werden. Die \(p\) verschiedenen Systeme von Symbolen, die man so erhält, nenne ich \emph{konjugierte} Systeme (in bezug auf \(\mathfrak{H}\)). Enthält die Gruppe \(q\) Substitutionen, die jedes der \(r\) Symbole \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\) ungeändert lassen, so ist \(pq = h\) (\textsc{Cam. Jordan}, \emph{Traité des substitutions}, Nr. 44).

Sei \(R\) eine Substitution von \(\mathfrak{H}\), welche \(\varkappa\) Zyklen des Grades \(1\), \(\lambda\) Zyklen des Grades \(2\), \(\mu\) Zyklen des Grades \(3\) usw. enthält. Man ordne die Zyklen von \(R\) etwa so, daß erst die \(\varkappa\) Zyklen des Grades \(1\), dann die \(\lambda\) Zyklen des Grades \(2\) usw. stehen, und dann erst die übrigen Zyklen in beliebiger Anordnung folgen. Es ist nicht ausgeschlossen, daß \(R\) mehr als \(\varkappa,\penalty300  \lambda,\penalty300  \mu \cdots\) Zyklen der Grade \(1,\penalty300  2,\penalty300  3 \cdots\) enthält. Dann kann man \(R\) auf verschiedene Arten in der angegebenen Art schreiben. Die Anzahl solcher Substitutionen \(R\), jede so oft aufgezählt wie eben angegeben, sei \(v\). Dann ist \(v\) die Anzahl der Kombinationen von \(\varkappa\) Zyklen des Grades \(1\), \(\lambda\) Zyklen des Grades \(2\) usw., die in allen Substitutionen von \(\mathfrak{H}\) vorkommen.

In jeder dieser \(v\) Substitutionen kann man noch die ersten \(\varkappa\) Zyklen untereinander vertauschen, die \(\lambda\) folgenden untereinander vertauschen und jeden dieser \(\lambda\) Zyklen auf 2 Arten schreiben \((\alpha, \beta)\) oder \((\beta, \alpha)\) usw., also kann man jede dieser \(v\) Substitutionen auf \(s = 1^{\varkappa}\varkappa!\; 2^{\lambda}\lambda!\; 3^{\mu}\mu!\; \cdots\) Arten schreiben. Dann erhält man \(vs\) Substitutionen, die alle wenigstens der Form nach verschieden sind.

In einer dieser \(vs\) Substitutionen \(A\) mögen an den ersten \(r\) Plätzen innerhalb der Klammern die \(r\) Symbole \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\) in dieser Reihenfolge stehen. Seien \(E,\penalty300  B_1,\penalty300  B_2,\penalty300  \cdots B_{q-1}\) die \(q\) Substitutionen von \(\mathfrak{H}\), die jedes der \(r\) Symbole \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\) ungeändert lassen. Dann stehen in den \(q\) verschiedenen Substitutionen \(A,\penalty300  AB_1,\penalty300  AB_2 \cdots AB_{q-1}\), aber in keiner anderen, die \(r\) Symbole \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\) an derselben Stelle, wenigstens \NFolio{F59}{560}jedesmal in einer der verschiedenen Formen, in denen sich eine dieser Substitutionen unter den aufgestellten \(vs\) findet. Ist \(\alpha',\penalty300  \beta',\penalty300  \gamma',\penalty300  \cdots \vartheta'\) eines der \(p\) mit \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\) konjugierten Systeme, so finden sich auch genau \(q\) Substitutionen darunter, in denen \(\alpha',\penalty300  \beta',\penalty300  \gamma',\penalty300  \cdots \vartheta'\) in dieser Reihenfolge die ersten \(r\) Plätze einnehmen. Unter den \(vs\) betrachteten Substitutionen gibt es also \(pq = h\), worin die ersten \(r\) Plätze in den Klammern mit den Symbolen \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\), oder \(\alpha',\penalty300  \beta',\penalty300  \gamma',\penalty300  \cdots \vartheta'\), oder \(\alpha'',\penalty300  \beta'',\penalty300  \gamma'',\penalty300  \cdots \vartheta'',\penalty300  \cdots\) in dieser Reihenfolge besetzt sind. Diese \(h\) Substitutionen sind durch irgend eine von ihnen alle vollständig bestimmt. Enthält das aufgestellte System von \(vs\) Substitutionen noch eine weitere Substitution \(A_1\), so entspringen daraus wieder \(h\), die unter sich und von den \(h\) ersten, wenigstens der Form nach, verschieden sind. Mithin ist \(vs = mh\) ein Vielfaches von \(h\). Ist die Gruppe \(\mathfrak{H}\) \(r\)-fach transitiv, so ist \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\) mit jedem System von \(r\) verschiedenen Symbolen konjugiert. Daher ist \(m = 1\).

\Head{\SecMark{F59-s2}{§ 2}§ 2.}
Sei \(R\) eine Substitution von \(\mathfrak{H}\), die genau \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\) Zyklen der Grade \(1,\penalty300  2,\penalty300  3,\penalty300  \cdots\) enthält. Dann kommt \(R\) unter den oben aufgestellten \(v\) Substitutionen \(\binom{\alpha}{\varkappa}\binom{\beta}{\lambda}\binom{\gamma}{\mu}\cdots\) mal vor. Dies bleibt auch richtig, wenn nicht \(\alpha \geq \varkappa,\penalty300  \beta \geq \lambda,\penalty300  \gamma \geq \mu,\penalty300  \cdots\) ist, weil dann jene Zahl gleich Null ist. Folglich ist
\[v = \sum\limits_{R} \binom{\alpha}{\varkappa}\binom{\beta}{\lambda}\binom{\gamma}{\mu} \cdots = \frac{mh}{1^{\varkappa}\varkappa!\; 2^{\lambda}\lambda!\; 3^{\mu}\mu! \cdots},\]
wo die Summe über die \(h\) Substitutionen \(R\) von \(\mathfrak{H}\) zu erstrecken ist. Ist \(\mathfrak{H}\) \(r\)-fach transitiv, so ist \(m = 1\). Nun seien \(s_1,\penalty300  s_2,\penalty300  s_3,\penalty300  \cdots\) Variable, denen wir die Dimensionen (Gewichte) \(1,\penalty300  2,\penalty300  3,\penalty300  \cdots\) beilegen, so daß dem Produkte \(s_1^{\varkappa} s_2^{\lambda} s_3^{\mu} \cdots\) die Dimension \(\varkappa + 2\lambda + 3\mu + \cdots\) zu erteilen ist. Ist dann \(\mathfrak{H}\) \(r\)-fach transitiv, so verschwinden in der Differenz
\[\sum\limits_{\varkappa, \lambda, \mu, \cdots} \left( \sum\limits_{R} \binom{\alpha}{\varkappa}\binom{\beta}{\lambda}\binom{\gamma}{\mu} \cdots s_1^{\varkappa} s_2^{\lambda} s_3^{\mu} \cdots \right) - h\, e^{s_1 + \frac{1}{2}s_2 + \frac{1}{3}s_3 + \cdots}\]
die Koeffizienten der Glieder, deren Dimension \(\leq r\) ist. Für \(\varkappa,\penalty300  \lambda,\penalty300  \mu,\penalty300  \cdots\) können alle Werte \(0,\penalty300  1,\penalty300  2,\penalty300  \cdots\) gesetzt werden. Nach Vertauschung der Reihenfolge der beiden Summationen läßt sich die eine ausführen. Die Entwicklung der Differenz
\[\frac{1}{h} (\sum\limits_{R} (1+s_1)^{\alpha} (1+s_2)^{\beta} (1+s_3)^{\gamma} \cdots) - e^{s_1 + \frac{1}{2}s_2 + \frac{1}{3}s_3 + \cdots} \tag{1.}\]
beginnt also mit Gliedern, deren Dimension \(> r\) ist.

Nun seien \(x_1,\penalty300  x_2,\penalty300  \cdots x_{n-1},\penalty300  y_1,\penalty300  y_2,\penalty300  \cdots y_{n-1}\) Variable, die alle die Dimension \(1\) haben. Setzt man dann
\[1 + s_{\varkappa} = (1 + x_1^{\varkappa} + \cdots + x_{n-1}^{\varkappa})(1 + y_1^{\varkappa} + \cdots + y_{n-1}^{\varkappa}),\] \NFolio{F59}{561}so beginnt die Entwicklung von \(s_{\varkappa}\) mit Gliedern der Dimension \(\varkappa\). Daher fängt die Entwicklung der Differenz
\[\begin{aligned} &\frac{1}{h} \sum\limits_{R} (1 + x_1 + \cdots + x_{n-1})^{\alpha} (1 + x_1^2 + \cdots + x_{n-1}^2)^{\beta} \cdots (1 + y_1 + \cdots + y_{n-1})^{\alpha} \\ &\qquad\qquad\qquad\qquad\qquad\qquad (1 + y_1^2 + \cdots + y_{n-1}^2)^{\beta} \cdots \\ &\quad - e^{s_1 + \frac{1}{2}s_2 + \frac{1}{3}s_3 + \cdots} \end{aligned}\]
mit Gliedern an, deren Dimension \(> r\) ist.

In meiner Arbeit \emph{\Go{de-F97}{Über die Charaktere der symmetrischen Gruppe}}, Sitzungsberichte 1900, im folgenden mit S. zitiert, habe ich in \Go{de-F97-s3}{§ 3} gezeigt, daß
\[\begin{aligned} &(x_1 + x_2 + \cdots + x_n)^{\alpha} (x_1^2 + x_2^2 + \cdots + x_n^2)^{\beta} \cdots \Delta(x_1, x_2, \cdots x_n) \\ &\qquad\qquad = \sum\limits_{(\varkappa)} [\varkappa_1, \varkappa_2, \cdots \varkappa_n] \chi^{(\varkappa)}(R) x_1^{\varkappa_1} x_2^{\varkappa_2} \cdots x_n^{\varkappa_n} \end{aligned} \tag{2.}\]
ist. Hier ist \(\chi^{(\varkappa)}(R) = \chi^{(\varkappa)}_{\alpha, \beta, \gamma, \cdots}\) ein Charakter der symmetrischen Gruppe, genauer ausgedrückt, der Wert eines solchen Charakters für eine Substitution \(R\), die aus \(\alpha,\penalty300  \beta,\penalty300  \gamma \cdots\) Zyklen der Grade \(1,\penalty300  2,\penalty300  3 \cdots\) besteht. Ist \(\varkappa_n\) die größte der \(n\) Zahlen \(\varkappa_1, \varkappa_2 \cdots \varkappa_n\) des Systems \((\varkappa)\), so will ich (S. \Go{de-F97-s4}{§ 4}, \Go{de-q-F97-4-2}{(2.)})
\[\varkappa_1 + \cdots + \varkappa_{n-1} - \frac{1}{2}(n-1)(n-2) = 2n - 1 - \varkappa_n = n' \tag{3.}\]
die \emph{Dimension} des Charakters \(\chi\) nennen. Demnach gibt es nur einen Charakter der Dimension \(0\), den Hauptcharakter \(\chi = 1\), nur einen Charakter der Dimension \(1\), \(\chi\begin{bmatrix} 0 \\ 0 \end{bmatrix} = \alpha - 1\), zwei Charaktere der Dimension \(2\),\FA{q-F59-2-4}
\[\chi\begin{bmatrix} 0 \\ 1 \end{bmatrix} = \frac{1}{2}\alpha(\alpha-3) + \beta, \qquad \chi\begin{bmatrix} 1 \\ 0 \end{bmatrix} = \frac{1}{2}(\alpha-1)(\alpha-2) - \beta, \tag{4.}\]
drei Charaktere der Dimension \(3\),\FA{q-F59-2-5}
\[\begin{array}{llr} \chi\begin{bmatrix} 0 \\ 2 \end{bmatrix} & = \frac{1}{6}\alpha(\alpha-1)(\alpha-5) & + (\alpha-1)\beta + \gamma, \\ \chi\begin{bmatrix} 2 \\ 0 \end{bmatrix} & = \frac{1}{6}(\alpha-1)(\alpha-2)(\alpha-3) & - (\alpha-1)\beta + \gamma, \\ \chi\begin{bmatrix} 1 \\ 1 \end{bmatrix} & = \frac{1}{3}\alpha(\alpha-2)(\alpha-4) & - \gamma, \end{array} \tag{5.}\]
fünf Charaktere der Dimension \(4\),\FA{q-F59-2-6}
\[\begin{array}{lllllr} \chi\begin{bmatrix} 0 \\ 3 \end{bmatrix} & = \frac{1}{24}\alpha(\alpha-1)(\alpha-2)(\alpha-7) & + \frac{1}{2}(\alpha-1)(\alpha-2)\beta & + \frac{1}{2}\beta(\beta-3) & + (\alpha-1)\gamma & + \delta, \\ \chi\begin{bmatrix} 3 \\ 0 \end{bmatrix} & = \frac{1}{24}(\alpha-1)(\alpha-2)(\alpha-3)(\alpha-4) & - \frac{1}{2}(\alpha-1)(\alpha-2)\beta & + \frac{1}{2}\beta(\beta-1) & + (\alpha-1)\gamma & - \delta, \\ \chi\begin{bmatrix} 1 \\ 2 \end{bmatrix} & = \frac{1}{8}\alpha(\alpha-1)(\alpha-3)(\alpha-6) & + \frac{1}{2}(\alpha-1)(\alpha-2)\beta & - \frac{1}{2}\beta(\beta-1) & & - \delta, \\ \chi\begin{bmatrix} 2 \\ 1 \end{bmatrix} & = \frac{1}{8}\alpha(\alpha-2)(\alpha-3)(\alpha-5) & - \frac{1}{2}\alpha(\alpha-3)\beta & - \frac{1}{2}\beta(\beta-1) & & + \delta, \\ \chi\begin{bmatrix} 01 \\ 01 \end{bmatrix} & = \frac{1}{12}\alpha(\alpha-1)(\alpha-4)(\alpha-5) & & + \beta(\beta-2) & - (\alpha-1)\gamma, & \end{array} \tag{6.}\] \NFolio{F59}{562}sieben Charaktere der Dimension 5, und allgemein so viele Charaktere der Dimension \(n'\), wie sich \(n'\) als Summe von positiven (\(>0\)) Summanden darstellen läßt, oder wie sich \(\frac{1}{2}n'(n'+1)\) als Summe von \(n'\) verschiedenen nicht negativen (\(\geq 0\)) Summanden darstellen lässt.

Jede der hier aufgestellten Funktionen der Variabeln \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta,\penalty300  \cdots\) ist ein Charakter \(\chi\) für alle Werte von \(n\), die eine gewisse Grenze übersteigen. Für kleinere Werte aber kann er gleich \(-\chi\) oder auch stets gleich \(0\) sein (vgl. S. \Go{de-F97-s4}{§ 4}). Dies erkennt man daran, ob das erste Glied für \(\alpha = n\) positiv, negativ oder Null ist. Endlich kann für ein gegebenes \(n\) einer dieser Ausdrücke, der formal von höherer Dimension ist, mit einem von kleinerer Dimension dieselben Werte haben. Z. B. ist \(\chi\left[\begin{array}{cc} 0 & 1 \\ 0 & 1 \end{array}\right] = \chi\left[\begin{array}{c} 1 \\ 0 \end{array}\right]\) für \(n = 3\). Bei gegebenem \(n\) ist daher für jeden Charakter die Darstellung als Funktion von \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\) zu wählen, bei der seine Dimension möglichst klein ist. Dann ist die Anzahl der Charaktere des Grades \(n\) und der Dimension \(n'\) gleich der Anzahl der Zerlegungen von \(\frac{1}{2}n'(n'+1)\) in \(n'\) verschiedene Summanden, deren jeder \(< n\) ist. Die höchste Dimension, \(n-1\), hat nur der dem Hauptcharakter assoziierte Charakter \((-1)^{\beta+\delta+\cdots}\).

Jeder solchen Zerlegung\FA{q-F59-2-7}
\[\frac{1}{2}n'(n'+1) = \lambda_1 + \lambda_2 + \cdots + \lambda_{n'} \qquad (0 \leq \lambda_1 < \lambda_2 < \cdots < \lambda_{n'} < n) \tag{7.}\]
entspricht ein Charakter der Dimension \(n'\), der für \(\beta = \gamma = \cdots = 0\) den Wert
\[(\alpha-\lambda_1)(\alpha-\lambda_2)\cdots(\alpha-\lambda_{n'})\frac{\Delta(\lambda_1, \lambda_2, \cdots \lambda_{n'})}{\lambda_1!\,\lambda_2!\cdots\lambda_{n'}!} \tag{8.}\]
hat. Man kann ihn durch die \(n'\) den Bedingungen \Go{de-q-F59-2-7}{(7.)} genügenden Zahlen \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_{n'}\) charakterisieren, oder einfacher in folgender Art:

Seien \(n'-1-\alpha_1, \cdots n'-1-\alpha_{\varrho}\) die der Zahlen \(0,\penalty300  1,\penalty300  \cdots n'-1\), die nicht unter \(\lambda_1, \cdots \lambda_{n'}\) vorkommen, und seien \(n'+\beta_1, \cdots n'+\beta_{\varrho}\) die der Zahlen \(\lambda_1, \cdots \lambda_{n'}\), die \(\geq n'\) sind. Dann ist dieser Charakter oben mit \(\chi\left[\begin{array}{c} \alpha_1 \cdots \alpha_{\varrho} \\ \beta_1 \cdots \beta_{\varrho} \end{array}\right]\) bezeichnet.

\Head{\SecMark{F59-s3}{§ 3}§ 3.}
Die Entwicklung der Funktion \(\Delta(x_1,\penalty300  x_2,\penalty300  \cdots x_{n-1},\penalty300  x_n)\) beginnt, wenn \(x_n = 1\) ist, mit Gliedern der Dimension \(\frac{1}{2}(n-1)(n-2)\). Sei
\[V = \Delta(x_1, \cdots x_{n-1}, 1)\,\Delta(y_1, \cdots y_{n-1}, 1)\,e^{s_1+\frac{1}{2}s_2+\frac{1}{3}s_3+\cdots}\]
und
\[\begin{aligned} U = \frac{1}{h}\sum\limits_{(\varkappa)(\lambda)}\sum\limits_{R}\,&[\varkappa_1, \varkappa_2, \cdots \varkappa_n]\,[\lambda_1, \lambda_2, \cdots \lambda_n]\,\chi^{(\varkappa)}(R)\,\chi^{(\lambda)}(R) \\ &x_1^{\varkappa_1}x_2^{\varkappa_2}\cdots x_{n-1}^{\varkappa_{n-1}}\,y_1^{\lambda_1}y_2^{\lambda_2}\cdots y_{n-1}^{\lambda_{n-1}}, \end{aligned}\] \NFolio{F59}{563}wo \(R\) die \(h\) Substitutionen von \(\mathfrak{H}\) durchläuft, und
\[\varkappa_1 + \cdots + \varkappa_{n-1} + \varkappa_n = \lambda_1 + \cdots + \lambda_{n-1} + \lambda_n = \frac{1}{2}n(n+1)\]
ist. Dann beginnt die Entwicklung der Differenz \(U-V\) mit Gliedern, deren Dimension \(> r+(n-1)(n-2)\) ist. Dasselbe gilt für jede andere \(r\)-fach transitive Gruppe \(\mathfrak{H}'\) des Grades \(n\). Für diese bleibt der Ausdruck \(V\) derselbe, während \(U\) in eine Summe \(U'\) übergeht, worin \(R\) die \(h'\) Substitutionen von \(\mathfrak{H}'\) durchläuft. Folglich beginnt auch die Entwicklung von
\[(U-V)-(U'-V) = U-U'\]
mit Gliedern, deren Dimension \(> r+(n-1)(n-2)\) ist. Die Summe\FA{q-F59-3-1}
\[\frac{1}{h}\sum\limits_{R}\chi^{(\varkappa)}(R)\,\chi^{(\lambda)}(R^{-1}) \tag{1.}\]
hat daher für \(\mathfrak{H}\) und \(\mathfrak{H}'\) denselben Wert, falls
\[\varkappa_1 + \cdots + \varkappa_{n-1} + \lambda_1 + \cdots + \lambda_{n-1} \leq r+(n-1)(n-2)\]
ist. Der Umfang dieser Bedingung wird am weitesten, wenn man unter \(\varkappa_n\) (\(\lambda_n\)) die größte der Zahlen \(\varkappa_1, \cdots \varkappa_n\) (\(\lambda_1, \cdots \lambda_n\)) versteht. Dann besagt sie, daß die Summe der Dimensionen der beiden Charaktere \(\chi^{(\varkappa)}\) und \(\chi^{(\lambda)}\) \(\leq r\) ist. Sei jetzt
\[\varkappa_1 < \varkappa_2 < \cdots < \varkappa_n \quad , \quad \lambda_1 < \lambda_2 < \cdots < \lambda_n. \tag{2.}\]

Wählt man dann für \(\mathfrak{H}'\) die symmetrische Gruppe \(\mathfrak{S}\) des Grades \(n\), so verschwindet die Summe \Go{de-q-F59-3-1}{(1.)}, außer wenn \(\varkappa_1 = \lambda_1, \cdots \varkappa_n = \lambda_n\), kurz \((\varkappa) = (\lambda)\) ist; dann hat sie den Wert \(1\). Dasselbe gilt daher unter der obigen Bedingung für jede \(r\)-fach transitive Gruppe \(\mathfrak{H}\).

Nun ist \(\mathfrak{H}\) eine Untergruppe von \(\mathfrak{S}\). Folglich ist jeder Charakter \(\chi^{(\varkappa)}(R)\) von \(\mathfrak{S}\) eine lineare Verbindung der Charaktere von \(\mathfrak{H}\), deren Koeffizienten positive ganze Zahlen sind. Aus der Formel
\[\sum\limits_{R}\chi^{(\varkappa)}(R)\,\chi^{(\varkappa)}(R^{-1}) = h \qquad (2\varkappa \leq r),\]
worin \(R\) die Substitutionen von \(\mathfrak{H}\) (nicht von \(\mathfrak{S}\)) durchläuft, und aus den bilinearen Relationen, die zwischen den Charakteren von \(\mathfrak{H}\) bestehen, ergibt sich demnach der Satz:

I. \emph{Jeder Charakter der symmetrischen Gruppe, dessen Dimension \(\leq \frac{1}{2}r\) ist, ist auch ein Charakter jeder \(r\)-fach transitiven Gruppe.}

Und speciell:

\emph{II. Jede zweifach transitive Gruppe hat den Charakter \(\alpha-1\), und jede transitive Gruppe, welche diesen Charakter hat, ist zweifach transitiv.}

\emph{III. Jede vierfach transitive Gruppe hat die Charaktere}
\[\alpha-1 \quad , \quad \frac{1}{2}\alpha(\alpha-3)+\beta \quad , \quad \frac{1}{2}(\alpha-1)(\alpha-2)-\beta,\]
\emph{und jede transitive Gruppe, welche alle diese Charaktere hat, ist vierfach transitiv.}

\NFolio{F59}{564}Ist ferner \((\varkappa)\) von \((\lambda)\) verschieden, so ist
\[\sum\limits_{R}\chi^{(\varkappa)}(R)\,\chi^{(\lambda)}(R^{-1}) = 0,\]
falls die Summe der Dimensionen von \(\chi^{(\varkappa)}\) und \(\chi^{(\lambda)}\) \(\leq r\) ist. Ist also die Dimension von \(\chi^{(\lambda)} > \frac{1}{2}r\), und demnach die von \(\chi^{(\varkappa)} < \frac{1}{2}r\), so ist \(\chi^{(\varkappa)}\) ein Charakter von \(\mathfrak{H}\), \(\chi^{(\lambda)}\) aber eine lineare Verbindung von Charakteren von \(\mathfrak{H}\), unter denen der Charakter \(\chi^{(\varkappa)}\) nicht vorkommt.

\Head{\SecMark{F59-s4}{§ 4}§ 4.}
Definiert man den Charakter \(\chi^{(\lambda)}\), wie S. \Go{de-F97-s3}{§ 3}, durch \(m\) verschiedene Zahlen \(\lambda_1, \ldots \lambda_m\), deren größte \(\lambda_m\) ist, so ist seine Dimension
\[\lambda_1 + \cdots + \lambda_{m-1} - \frac{1}{2}(m-1)(m-2) = n+m-1-\lambda_m = n'. \tag{1.}\]

Dann ist\FA{q-F59-4-2}
\[\begin{aligned} (x_1 + \cdots + x_m)^{\alpha}\,(x_1^2 + \cdots + x_m^2)^{\beta}\,&(x_1^3 + \cdots + x_m^3)^{\gamma}\cdots\Delta(x_1, \cdots x_m) \\ &= \sum\limits_{(\lambda)}\chi^{(\lambda)}_{\alpha,\beta,\gamma}\cdots[\lambda_1, \lambda_2, \cdots \lambda_m]\,x_1^{\lambda_1}x_2^{\lambda_2}\cdots x_m^{\lambda_m}. \end{aligned} \tag{2.}\]

Damit ein bestimmter Charakter
\[\chi\left(\begin{array}{c} a_1, \cdots a_r \\ b_1, \cdots b_r \end{array}\right) \tag{3.}\]
in dieser Entwicklung vorkomme, genügt es \(m \geq a_r+1\) zu wählen. Nun ist nach S. \Go{de-F97-s4}{§ 4} \Go{de-q-F97-4-7}{(7.)}
\[a_1 + \cdots + a_r + b_1 \cdots + b_r = n-r,\text{\Sic{f552}}\]
also \(a_r+b_r \leq n-1\) und \(n' = n-1-b_r \geq a_r\). Daher kann man \(m = n'+1\) setzen, dann ist \(\lambda_m = n\), und der Charakter \(\chi^{(\lambda)}\) der Dimension \(n'\) ist durch die \(n'+1\) verschiedenen Zahlen\FA{q-F59-4-4}
\[(\chi^{(\lambda)}) \qquad (\lambda) : \lambda_1, \lambda_2, \cdots \lambda_{n'}, n \tag{4.}\]
charakterisiert, die der Bedingung \Go{de-q-F59-2-7}{(7.)}, \Go{de-F59-s2}{§ 2}, genügen.

Ich will nun zeigen, wie man \(\chi^{(\lambda)}\) durch den \emph{entsprechenden} Charakter
\[(\psi^{(\lambda)}) \qquad (\lambda) : \lambda_1, \lambda_2, \cdots \lambda_{n'} \tag{5.}\]
der symmetrischen Gruppe des Grades \(n'\) ausdrücken kann. Dabei benutze ich die folgende bekannte Formel: Ist
\[(x-x_1)(x-x_2)\cdots(x-x_n) = x^n + t_1x^{n-1} + \cdots + t_n \quad , \quad x_1^{\varkappa} + x_2^{\varkappa} + \cdots + x_n^{\varkappa} = s_{\varkappa},\]
so ist\FA{q-F59-4-6}
\[t_{\nu} = \sum\limits_{\alpha,\beta,\gamma\cdots}\frac{(-1)^{\alpha+\beta+\gamma+\cdots}s_1^{\alpha}s_2^{\beta}s_3^{\gamma}\cdots}{1^{\alpha}\alpha!\,2^{\beta}\beta!\,3^{\gamma}\gamma!\cdots}, \tag{6.}\]
wo sich die Summe über alle nicht negativen Zahlen \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\) erstreckt, die der Bedingung
\[\alpha+2\beta+3\gamma+\cdots = \nu\]
genügen.

\NFolio{F59}{565}In Formel \Go{de-q-F59-4-2}{(2.)} sei \(m = n'+1\), \(x_m = x\),
\[(x-x_1)\cdots(x-x_{n'}) = x^{n'} + t_1x^{n'-1} + \cdots + t_{n'}, \quad x_1^{\varkappa} + \cdots + x_{n'}^{\varkappa} = s_{\varkappa}.\]

Nach Absonderung des Faktors \(\Delta(x_1, \cdots x_{n'})\) ist dann die linke Seite gleich
\[(x+s_1)^{\alpha}\,(x^2+s_2)^{\beta}\,(x^3+s_3)^{\gamma}\cdots(x^{n'} + t_1x^{n'-1} + \cdots + t_{n'}),\]
worin \(t_{\nu}\) mittels der Formel \Go{de-q-F59-4-6}{(6.)} durch \(s_1,\penalty300  s_2,\penalty300  \cdots s_{n'}\) auszudrücken ist. Dann ist \(x^n\) mit Gliedern der Form \(s_1^{\alpha'}s_2^{\beta'}s_3^{\gamma'}\ldots\) multipliziert, worin\FA{q-F59-4-7}
\[\alpha'+2\beta'+3\gamma'+\cdots = n' \tag{7.}\]
ist. Um den Koeffizienten eines solchen Gliedes zu berechnen, hat man den Zahlenkoeffizienten
\[\binom{\alpha}{\varkappa}\binom{\beta}{\lambda}\binom{\gamma}{\mu}\cdots\]
von \(s_1^{\varkappa}s_2^{\lambda}s_3^{\mu}\cdots\) in \((x+s_1)^{\alpha}\,(x^2+s_2)^{\beta}\,(x^3+s_3)^{\gamma}\cdots\) mit dem Zahlenkoeffizienten von \(s_1^{\alpha'-\varkappa}s_2^{\beta'-\lambda}s_3^{\gamma'-\mu}\cdots\) in \(x^{n'} + t_1x^{n'-1} + \cdots + t_{n'}\) zu multiplizieren. Dieser ist nach \Go{de-q-F59-4-6}{(6.)}
\[\frac{(-1)^{\alpha'-\varkappa+\beta'-\lambda+\gamma'-\mu+\cdots}}{1^{\alpha'-\varkappa}(\alpha'-\varkappa)!\,2^{\beta'-\lambda}(\beta'-\lambda)!\,3^{\gamma'-\mu}(\gamma'-\mu)!\cdots}.\]

Man setze zur Abkürzung
\[\vartheta_{\varrho}(\xi, \eta) = \sum(-1)^{\varkappa}\varkappa!\,\varrho^{\varkappa}\binom{\xi}{\varkappa}\binom{\eta}{\varkappa}, \tag{8.}\]
wo sich \(\varkappa\) von \(0\) bis zur kleineren der beiden Zahlen \(\xi, \eta\) bewegt. Ist eine dieser beiden Null, so ist \(\vartheta_{\varrho} = 1\) zu setzen. Dann ist der Koeffizient von \(x^ns_1^{\alpha'}s_2^{\beta'}s_3^{\gamma'}\cdots\) gleich
\[\frac{(-1)^{\alpha'+\beta'+\gamma'+\cdots}}{1^{\alpha'}\alpha'!\,2^{\beta'}\beta'!\,3^{\gamma'}\gamma'!\cdots}\vartheta_1(\alpha, \alpha')\,\vartheta_2(\beta, \beta')\,\vartheta_3(\gamma, \gamma')\cdots.\]
Nun ist aber, wenn man den Faktor \(\Delta(x_1, \cdots x_{n'})\) wieder hinzugefügt\Sic{f553},
\[s_1^{\alpha'}s_2^{\beta'}s_3^{\gamma'}\cdots\Delta(x_1, \cdots x_{n'}) = \sum\psi^{(\lambda)}_{\alpha',\beta',\gamma',\cdots}[\lambda_1, \lambda_2, \cdots \lambda_{n'}]\,x_1^{\lambda_1}x_2^{\lambda_2}\cdots x_{n'}^{\lambda_{n'}}.\]
Durch Vergleichung der Koeffizienten von \(x_1^{\lambda_1}\cdots x_{n'}^{\lambda_{n'}}x^n\) in der Formel \Go{de-q-F59-4-2}{(2.)} erhält man daher
\[\chi_{\alpha,\beta,\gamma\cdots} = \sum\limits_{\alpha',\beta',\gamma'\cdots}\frac{\vartheta_1(\alpha, \alpha')\,\vartheta_2(\beta, \beta')\,\vartheta_3(\gamma, \gamma')\cdots}{1^{\alpha'}\alpha'!\,2^{\beta'}\beta'!\,3^{\gamma'}\gamma'!\cdots}(-1)^{\alpha'+\beta'+\gamma'+\cdots}\psi_{\alpha',\beta',\gamma',\cdots}, \tag{9.}\]
worin \(\psi = \psi^{(\lambda)}\) irgend ein Charakter des Grades \(n'\), und \(\chi = \chi^{(\lambda)}\) der ihm entsprechende Charakter des Grades \(n\) und der Dimension \(n'\) ist. Die Summe ist über alle Lösungen der Gleichung \Go{de-q-F59-4-7}{(7.)} zu erstrecken. Aus dieser allgemeinen Relation ergeben sich die Formeln \Go{de-q-F59-2-4}{(4.)}, \Go{de-q-F59-2-5}{(5.)}, \Go{de-q-F59-2-6}{(6.)}, \Go{de-F59-s2}{§ 2} in der einfachsten Weise.

\NFolio{F59}{566}Bedient man sich der S. \Go{de-F97-s4}{§ 4} eingeführten Charakteristik, so entspricht dem Charakter
\[\psi = \psi \begin{pmatrix} \alpha_1 \cdots \alpha_\varrho \\ \beta_1 \cdots \beta_\varrho \end{pmatrix}\]
nach der Bezeichnung von \Go{de-F59-s2}{§ 2} der Charakter
\[\chi = \chi \begin{bmatrix} \alpha_1 \cdots \alpha_\varrho \\ \beta_1 \cdots \beta_\varrho \end{bmatrix} = \chi \begin{pmatrix} a_1 \cdots a_r \\ b_1 \cdots b_r \end{pmatrix},\]
und nach \Go{de-q-F59-4-4}{(4.)} ist
\[\begin{pmatrix} a_1 \cdots a_r \\ b_1 \cdots b_r \end{pmatrix} = \left( \begin{array}{rrrr} 0, & \alpha_1 + 1, & \cdots \; \alpha_{\varrho-1} + 1, & \alpha_\varrho + 1 \\ \beta_1 - 1, & \beta_2 - 1, & \cdots \; \beta_\varrho - 1, & n - n' - 1 \end{array} \right), \tag{10.}\]
worin aber, falls \(\beta_1 = 0\) ist, oben \(0\) und unten \(-1\) zu streichen ist.

Durch Auflösung der Gleichungen (7\Sic{f554}.) erhält man die über alle Paare entsprechender Charaktere bezogene Summe\FA{q-F59-4-11}
\[(-1)^{\alpha' + \beta' + \gamma' + \cdots} \sum\limits_{(\lambda)} \chi^{(\lambda)}_{\alpha, \beta, \gamma, \cdots} \psi^{(\lambda)}_{\alpha', \beta', \gamma', \cdots} = \vartheta_1(\alpha, \alpha') \vartheta_2(\beta, \beta') \vartheta_3(\gamma, \gamma') \cdots . \tag{11.}\]

Nach S. \Go{de-F97-s3}{§ 3}, \Go{de-q-F97-3-6}{(6.)} ist für \(\alpha = n,\penalty300  \beta = 0,\penalty300  \gamma = 0,\penalty300  \cdots\)
\[\chi_{\alpha, 0, 0, \cdots} = \frac{\Delta(\lambda_1, \cdots \lambda_{n'}) (\alpha - \lambda_1) \cdots (\alpha - \lambda_{n'})}{\lambda_1! \cdots \lambda_{n'}!} = \frac{\psi_{n', 0, 0, \cdots}}{n'!} (\alpha - \lambda_1) \cdots (\alpha - \lambda_{n'}).\]

Setzt man diese Werte in der Formel \Go{de-q-F59-4-11}{(11.)} ein, so erhält man eine Eigenschaft der Charaktere des Grades \(n'\). Spricht man sie für die Gruppe des Grades \(n\) aus, so lautet sie
\[\sum f^{(\lambda)} \chi^{(\lambda)}_{\alpha, \beta, \gamma, \cdots} (\xi - \lambda_1) \cdots (\xi - \lambda_n) = (-1)^{\alpha + \beta + \gamma + \cdots} n! \, \vartheta_1(\xi, \alpha), \tag{12.}\]
wo \((\lambda)\) alle Zahlensysteme \(\lambda_1, \cdots \lambda_n\) durchläuft, die den Bedingungen
\[\lambda_1 + \cdots + \lambda_n = \frac{1}{2} n (n + 1) \qquad (0 \leq \lambda_1 < \lambda_2 < \cdots < \lambda_n) \tag{13.}\]
genügen, und wo \(\xi\) eine Variable ist. Setzt man auch hier \(\alpha = n,\penalty300  \beta = 0,\penalty300  \gamma = 0,\penalty300  \cdots\) so ergibt sich
\[\begin{aligned} \sum\limits_{(\lambda)} \left( \frac{\Delta(\lambda_1, \cdots \lambda_n)}{\lambda_1! \cdots \lambda_n!} \right)^2 (\xi - \lambda_1) \cdots (\xi - \lambda_n) &= \frac{(-1)^n}{n!} \vartheta_1(\xi, n) \\ &= \sum\limits_{\varkappa}{}_0^n \frac{(-1)^\varkappa}{\varkappa!} \binom{\xi}{n - \varkappa}. \end{aligned} \tag{14.}\]

Die Funktion \(\vartheta_\varrho(\xi, \eta)\) ergibt sich aus der Reihenentwicklung
\[\sum\limits_{\eta}{}_0^\infty \vartheta_\varrho(\xi, \eta) \frac{z^\eta}{\varrho^\eta \eta!} = e^{\frac{z}{\varrho}} (1 - z)^\xi\]
oder aus der Formel\NFolio{F59}{567}
\[e^z z^\xi \vartheta_\varrho(\xi, \eta) = D_z^\eta (e^z z^\xi) \qquad \left( z = -\frac{1}{\varrho} \right)\]
oder aus
\[e^{xy} x^\eta y^\xi \vartheta_\varrho(\xi, \eta) = D_x^\xi D_y^\eta e^{xy} \qquad \left( xy = -\frac{1}{\varrho} \right).\]

\Head{\SecMark{F59-s5}{§ 5}§ 5.}
Mit Benutzung der entwickelten Sätze habe ich die Charaktere aller mehrfach transitiven Gruppen berechnet, deren Grad \(\leq 24\) ist. Außer den symmetrischen und alternierenden Gruppen der verschiedenen Grade ist keine Gruppe bekannt, die mehr als fünffach transitiv ist, und man kennt nur zwei fünffach transitive Gruppen, die beide von \textsc{Mathieu} entdeckt sind, und deren Charaktere ich hier angeben will.

Die Substitutionen der fünffach transitiven Gruppe \(\mathfrak{M}_{12}\) des Grades \(n = 12\) und der Ordnung \(h = 12 \ldotp 11 \ldotp 10 \ldotp 9 \ldotp 8\) zerfallen in 15 Klassen. Zwei Substitutionen von \(\mathfrak{M}_{12}\) sind konjugiert, wenn sie in der alternierenden Gruppe des Grades 12 konjugiert sind. Daher bilden alle Substitutionen, die in gleich viele Zyklen desselben Grades zerfallen, eine Klasse, nur die Substitutionen der Ordnung 11 zerfallen in zwei inverse Klassen \((11)_+\) und \((11)_-\). In der ersten Spalte der Tabelle bezeichnet das Symbol \((6)\,(3)\,(2)\) die Klasse der Substitutionen, die in 4 Zyklen der Grade 6, 3, 2, 1 zerfallen, das Symbol \((3)^4\) die Klasse der Substitutionen, die in 4 Zyklen des Grades 3 zerfallen. Die Zyklen ersten Grades sind weggelassen, außer bei der Hauptklasse \((1)^{12}\).

In früheren Tabellen pflegte ich die Anzahl \(h_\varrho\) der Elemente der \(\varrho\)\textsuperscript{ten} Klasse anzugeben. Es scheint zweckmäßiger, sie durch \(\frac{h}{h_\varrho}\) zu ersetzen, die Anzahl der Elemente der Gruppe, die mit einer Substitution \(R\) der \(\varrho\)\textsuperscript{ten} Klasse vertauschbar sind, also die Ordnung einer gewissen Untergruppe. Die Summe der Normen der in einer Zeile stehenden Werte aller Charaktere ist gleich \(\frac{h}{h_\varrho}\). In der ersten Zeile findet sich der Grad \(f_\varkappa = \chi^{(\varkappa)}(E)\) jedes Charakters \(\chi^{(\varkappa)}\). Ich benutze diese Zahl zur Kennzeichnung von \(\chi^{(\varkappa)}\). Die drei Charaktere, wofür \(f_\varkappa = 55\) ist, unterscheide ich durch \(55^{(1)}\), \(55^{(2)}\), \(55^{(3)}\). In der letzten Spalte soll das Zeichen \(\overline{16}\) daran erinnern, daß von den beiden inversen Charakteren \(16^{(1)}\) und \(16^{(2)}\) nur der eine angegeben ist.

Nach den entwickelten Sätzen hat \(\mathfrak{M}_{12}\) die Charaktere \(\alpha - 1 : 11^{(1)}\), \(\frac{1}{2} (\alpha - 1) (\alpha - 2) - \beta : 55^{(1)}\) und \(\frac{1}{2} \alpha (\alpha - 3) + \beta : 54\). Die drei in Formel \Go{de-q-F59-2-5}{(5)}, \Go{de-F59-s2}{§ 2} aufgezählten Charaktere dritter Dimensionen\Sic{f555} der symmetrischen Gruppe \(\mathfrak{S}_{12}\) zerfallen jeder in zwei Charaktere von \(\mathfrak{M}_{12}\), nämlich \(99 + 55^{(3)}\), \(120 + 45\), \(144 + 176\). Die beiden ersten Charaktere der Formel \Go{de-q-F59-2-6}{(6)}, \Go{de-F59-s2}{§ 2} zerfallen in \(11^{(2)} + 54 + 66 + 144\) und \(66 + 120 + 144\).\NFolio{F59}{568}
\[h = 12 \ldotp 11 \ldotp 10 \ldotp 9 \ldotp 8\]

\FitTab{
\begin{tabular}{c|r|rrrrrrrrrrrrrr} \((1)^{12}\) & \(h\) & \(1\) & \(11^{(1)}\) & \(11^{(2)}\) & \(55^{(1)}\) & \(55^{(2)}\) & \(55^{(3)}\) & \(45\) & \(54\) & \(66\) & \(99\) & \(120\) & \(144\) & \(176\) & \(\overline{16}\) \\ \((2)^4\) & \(192\) & \(1\) & \(3\) & \(3\) & \(-1\) & \(-1\) & \(7\) & \(-3\) & \(6\) & \(2\) & \(3\) & \(-8\) & \(0\) & \(0\) & \(0\) \\ \((4)^2\) & \(32\) & \(1\) & \(3\) & \(-1\) & \(3\) & \(-1\) & \(-1\) & \(1\) & \(2\) & \(-2\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(0\) \\ \((3)^3\) & \(54\) & \(1\) & \(2\) & \(2\) & \(1\) & \(1\) & \(1\) & \(0\) & \(0\) & \(3\) & \(0\) & \(3\) & \(0\) & \(-4\) & \(-2\) \\ \((5)^2\) & \(10\) & \(1\) & \(1\) & \(1\) & \(0\) & \(0\) & \(0\) & \(0\) & \(-1\) & \(1\) & \(-1\) & \(0\) & \(-1\) & \(1\) & \(1\) \\ \((8)(2)\) & \(8\) & \(1\) & \(1\) & \(-1\) & \(-1\) & \(1\) & \(-1\) & \(-1\) & \(0\) & \(0\) & \(1\) & \(0\) & \(0\) & \(0\) & \(0\) \\ \((6)(3)(2)\) & \(6\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(0\) & \(1\) & \(0\) & \(0\) & \(0\) \\ \((11)_+\) & \(11\) & \(1\) & \(0\) & \(0\) & \(0\) & \(0\) & \(0\) & \(1\) & \(-1\) & \(0\) & \(0\) & \(-1\) & \(1\) & \(0\) & \(\frac{1}{2}(-1 + \sqrt{-11})\) \\
\end{tabular}}

Die Substitutionen von \(\mathfrak{M}_{12}\), die ein Symbol ungeändert lassen, bilden eine vierfach transitive Gruppe \(\mathfrak{M}_{11}\) des Grades 11 und der Ordnung \(11 \ldotp 10 \ldotp 9 \ldotp 8\). Ferner enthält \(\mathfrak{M}_{12}\) eine mit \(\mathfrak{M}_{11}\) isomorphe dreifach transitive Gruppe des Grades 12 und der Ordnung \(12 \ldotp 11 \ldotp 10 \ldotp 6\). Daher kann man \(\mathfrak{M}_{12}\) auch mittels dieser Gruppe als transitive Gruppe von Permutationen von 12 Symbolen darstellen, und erhält so einen äußeren Automorphismus von \(\mathfrak{M}_{12}\), wodurch sich die Klassen \((8)\,(2)\) und \((8)\,(4)\) und ihre Quadrate \((4)^2\) und \((4)^2(2)^2\) vertauschen. Durch diesen Automorphismus geht der Charakter \(11^{(1)}\) in \(11^{(2)}\), der Charakter \(55^{(1)}\) in \(55^{(2)}\) über. Die übrigen Charaktere sind mittels der Untergruppe \(\mathfrak{M}_{11}\) berechnet.

Mit Vorteil kann auch die folgende besonders bemerkenswerte Untergruppe von \(\mathfrak{M}_{12}\) benutzt werden: Sei \((1,\penalty300  2,\penalty300  3,\penalty300  4,\penalty300  5,\penalty300  6)\,(7,\penalty300  8,\penalty300  9)\,(10,\penalty300  11)\,(12)\) eine Substitution der Klasse \((6)\,(3)\,(2)\). Dann bilden alle Substitutionen \(R\) von \(\mathfrak{M}_{12}\), die nur die 6 ersten (und nur die 6 letzten) Symbole unter sich vertauschen, eine Gruppe der Ordnung \(6!\) Jede solche Substitution \(R\) zerfällt in zwei Substitutionen, \(R_1\), die nur die 6 ersten, und \(R_2\), die nur die 6 letzten Symbole unter sich vertauscht. Sowohl \(R_1\) wie \(R_2\) durchlaufen die \(6!\) Substitutionen der symmetrischen Gruppe \(\mathfrak{S}_6\) des Grades 6, und es entsprechen sich \(R_1\) und \(R_2\) in dem bekannten äußeren Automorphismus dieser Gruppe. In der Tat entsprechen so den Klassen \((6)\), \((3)^2\) und \((2)^3\) von \(\mathfrak{S}_6\) die Klassen \((3)\,(2)\), \((3)\) und \((2)\), und ihre Vereinigung ergibt die Klassen \((6)\,(3)\,(2)\), \((3)^3\) \NFolio{F59}{569}und \((2)^4\) von \(\mathfrak{M}_{12}\). Aus dem Hauptcharakter von \(\mathfrak{S}_6\) ergibt sich der zusammengesetzte Charakter \(1 + 11^{(1)} + 11^{(2)} + 54 + 55^{(3)}\) von \(\mathfrak{M}_{12}\), aus dem anderen linearen Charakter von \(\mathfrak{S}_6\) der Charakter \(11^{(2)} + 55^{(2)} + 66\), und so erhält man die beiden einfachen Charaktere \(55^{(3)}\) und \(66\). Dann liefern die obigen Formeln alle Charaktere bis auf \(16^{(1)}\) und \(16^{(2)}\), die sich aus den bilinearen Relationen leicht bestimmen lassen.

Ist \(\chi(R)\) ein Charakter von \(\mathfrak{H}\), so sind\FA{q-F59-5-1}
\[\frac{1}{2}\left(\chi(R)^2 - \chi(R^2)\right) \quad , \qquad \frac{1}{2}\left(\chi(R)^2 + \chi(R^2)\right) \tag{1.}\]
lineare Verbindungen der Charaktere mit ganzen positiven Koeffizienten. Wählt man für \(\chi(R)\) den Charakter \(16^{(1)}\), so erhält man so \(120\) und \(16^{(2)} + 54 + 66\).

\Head{\SecMark{F59-s6}{§ 6}§ 6.}
Die Substitutionen der fünffach transitiven Gruppe \(\mathfrak{M}_{24}\) des Grades \(n = 24\) und der Ordnung
\[h = 24\ldotp 23\ldotp 22\ldotp 21\ldotp 20\ldotp 48\]
zerfallen in 26 Klassen. Die Klasse \((7)^3_+\) enthält die Quadrate der Substitutionen der Klasse \((14)(7)(2)_+\) und die Kuben der Substitutionen der Klasse \((21)(3)_+\). Die Gruppe \(\mathfrak{M}_{24}\) hat den Charakter \(\alpha - 1 : 23\), die beiden Charaktere (4), \Go{de-F59-s2}{§ 2} : \(7\ldotp 36\) und \(23\ldotp 11\). Die drei Charaktere (5), \Go{de-F59-s2}{§ 2} sind: \(23\ldotp 21 + 23\ldotp 55\), \(23\ldotp 77\), \(55\ldotp 64\), die fünf Charaktere (6), \Go{de-F59-s2}{§ 2}:
\[\begin{gathered} 7\ldotp 36 + 55\ldotp 64 + 23\ldotp 21 + 23\ldotp 144 + 23\ldotp 45^{(3)}, \\ 23\ldotp 77 + 77\ldotp 72 + 770^{(1)} + 770^{(2)}, \\ 23\ldotp 55 + 55\ldotp 64 + 23\ldotp 99 + 23\ldotp 144 + 23\ldotp 11\ldotp 21 + 11\ldotp 35\ldotp 27, \\ 77\ldotp 72 + 11\ldotp 35\ldotp 27 + 11\ldotp 35\ldotp 27, \\ 23\ldotp 45 + 23\ldotp 88 + 23\ldotp 144 + 23\ldotp 21\ldotp 11 + 23\ldotp 7\ldotp 36. \end{gathered}\]

Die Substitutionen, die ein, zwei, drei Symbole ungeändert lassen, bilden die Gruppen \(\mathfrak{M}_{23}\), \(\mathfrak{M}_{22}\), \(\mathfrak{M}_{21}\). Außer \(\mathfrak{M}_{23}\) habe ich noch die beiden folgenden besonders bemerkenswerten Untergruppen zur Berechnung der Charaktere von \(\mathfrak{M}_{24}\) benutzt:

Teilt man eine Substitution \(R\) der Klasse \((15)(1)(5)(3)\) in die beiden Teile \(R_1 = (15)(1)\) und \(R_2 = (5)(3)\) (oder eine Substitution \(R = (14)(2)(7)(1)\) in \(R_1 = (14)(2)\) und \(R_2 = (7)(1)\)), so erhält man eine Einteilung der 24 Symbole in zwei Systeme von 16 und 8 Symbolen. Die Substitutionen von \(\mathfrak{M}_{24}\), die nur die Symbole jedes dieser beiden Systeme unter sich vertauschen, bilden eine intransitive Gruppe \(\mathfrak{M}_{16+8}\). Jede ihrer Substitutionen \(R\) entsteht durch die Vereinigung von zwei entsprechenden Substitutionen \(R_1\) und \(R_2\) zweier homomorphen \NFolio{F59}{570}transitiven Gruppen \(\mathfrak{M}_{16}\) und \(\mathfrak{T}_8\) der Grade 16 und 8. \(\mathfrak{M}_{16}\) ist die dreifach transitive lineare Gruppe der Ordnung
\[2^4(2^4 - 1)(2^4 - 2)(2^4 - 2^2)(2^4 - 2^3). \tag{1.}\]

Sie enthält die elementare Gruppe \(\mathfrak{R}\) der Ordnung 16 als invariante Untergruppe, und \(\frac{\mathfrak{M}_{16}}{\mathfrak{R}} = \mathfrak{T}_8\) ist der alternierenden Gruppe des Grades 8 isomorph.

Die Gruppe \(\mathfrak{M}_{16+8}\) kann auch in folgender Art erhalten werden: Die Substitutionen von \(\mathfrak{M}_{24}\), die 5 Symbole ungeändert lassen, bilden eine intransitive Gruppe der Ordnung 48 und des Grades \(16 + 3\). Sie enthält 32 Substitutionen der Klasse \((3)^6\) und 15 der Klasse \((2)^8\). Die letzteren bilden mit der identischen Substitution eine elementare Gruppe \(\mathfrak{R}\) der Ordnung 16. Die Gruppe \(\mathfrak{M}_{16+8}\) besteht aus allen mit \(\mathfrak{R}\) vertauschbaren Substitutionen von \(\mathfrak{M}_{24}\).

Die Gruppe \(\mathfrak{M}_{23}\) enthält demnach die beiden nicht isomorphen einfachen Gruppen der Ordnung \(\frac{1}{2}8!\) als Untergruppen. Die eine ist \(\mathfrak{M}_{21}\). Die andere, \(\mathfrak{T}_8\), erhält man, indem man mittels einer Substitution der Klasse \((15)(5)(3)\) die 23 Symbole in zwei Systeme von 15 und \(5 + 3 = 8\) Symbolen teilt. Die Substitutionen von \(\mathfrak{M}_{23}\), die nur die Symbole jedes dieser beiden Systeme unter sich vertauschen, bilden die Gruppe \(\mathfrak{T}_8\).

Die Charaktere von \(\mathfrak{M}_{24}\) findet man meist schon aus den Charakteren von \(\mathfrak{M}_{16}\), die zu der Gruppe \(\frac{\mathfrak{M}_{16}}{\mathfrak{R}} = \mathfrak{T}_8\) gehören. Die Charaktere von \(\mathfrak{T}_8\) habe ich in meiner Arbeit \emph{Über die Charaktere der alternierenden Gruppe}, Sitzungsberichte 1901, S. 309 mitgeteilt. Aus den Charakteren \(1\), \(14\), \(21\), \(\overline{21}\) von \(\mathfrak{T}_8\) entspringen die folgenden zusammengesetzten Charaktere von \(\mathfrak{M}_{24}\):
\[\begin{gathered} 1 + 23 + 7\ldotp 36 + 23\ldotp 21 = 23\ldotp 33\ldotp \quad 1 \\ 7\ldotp 36 + 55\ldotp 64 + 23\ldotp 21 + 23\ldotp 45^{(3)} + 23\ldotp 88 + 23\ldotp 144 = 23\ldotp 33\ldotp \quad 14 \\ 55\ldotp 64 + 23\ldotp 11 + 23\ldotp 77 + 11\ldotp 35\ldotp 27 = 23\ldotp 33\ldotp \quad 21 \\ 23\ldotp 11\ldotp 21 + 11\ldotp 35\ldotp 27 + \overline{11\ldotp 21} = 23\ldotp 33\ldotp \quad \overline{21}, \end{gathered}\]
wo \(23\ldotp 33\) das Verhältnis der Ordnungen von \(\mathfrak{M}_{24}\) und \(\mathfrak{M}_{16}\) ist.

Eine andere wichtige Untergruppe von \(\mathfrak{M}_{24}\) erhält man, indem man die 24 Symbole in passender Art in zwei Systeme von je 12 teilt. Die Substitutionen von \(\mathfrak{M}_{24}\), die nur die Symbole jedes dieser beiden Systeme unter sich vertauschen, bilden eine mit \(\mathfrak{M}_{12}\) isomorphe Gruppe. Ist \(R = R_1 R_2\) eine solche Substitution, so ist der Isomorphismus der beiden von \(R_1\) und \(R_2\) durchlaufenen Gruppen \(\mathfrak{M}_{12}\) der in \Go{de-F59-s5}{§ 5} erwähnte \NFolio{F59}{571}äußere Automorphismus dieser Gruppe. Z. B. entspringt aus dem Hauptcharakter von \(\mathfrak{M}_{12}\) der zusammengesetzte Charakter
\[1 + 23 + 7\ldotp 36 + 23\ldotp 55 + 23\ldotp 45 = 23\ldotp 7\ldotp 16\]
von \(\mathfrak{M}_{24}\), dessen Grad gleich dem Verhältnis der Ordnungen der beiden Gruppen ist.

Setzt man in den Formeln \Go{de-q-F59-5-1}{(1)} \Go{de-F59-s5}{§ 5} für \(\chi(R)\) den Charakter \(45^{(1)}\), so erhält man die beiden Charaktere \(45\ldotp 22^{(2)}\) und \(45\ldotp 23^{(3)}\).

\[h = 24\ldotp 23\ldotp 22\ldotp 21\ldotp 20\ldotp 48\]

\FitTab{
\begin{tabular}{c|r|rrrrrrrrr} \((1)^{24}\) & \(h\) & \(1\) & \(23\) & \(7\ldotp 36\) & \(23\ldotp 11\) & \(23\ldotp 77\) & \(55\ldotp 64\) & \(\overline{45}\) & \(\overline{22\ldotp 45}\) & \(\overline{23\ldotp 45}\) \\ \((2)^8\) & \(21\ldotp 2^{10}\) & \(1\) & \(7\) & \(28\) & \(13\) & \(-21\) & \(64\) & \(-3\) & \(-18\) & \(-21\) \\ \((3)^6\) & \(27\ldotp 40\) & \(1\) & \(5\) & \(9\) & \(10\) & \(16\) & \(10\) & \(0\) & \(0\) & \(0\) \\ \((5)^4\) & \(60\) & \(1\) & \(3\) & \(2\) & \(3\) & \(1\) & \(0\) & \(0\) & \(0\) & \(0\) \\ \((4)^4(2)^2\) & \(128\) & \(1\) & \(3\) & \(4\) & \(1\) & \(-5\) & \(0\) & \(1\) & \(2\) & \(3\) \\ \((7)^3_{+}(A^3=B^2)\) & \(42\) & \(1\) & \(2\) & \(0\) & \(1\) & \(0\) & \(-1\) & \(\frac{1}{2}(-1+\sqrt{-7})\) & \(\frac{1}{2}(-1+\sqrt{-7})\) & \(-1+\sqrt{-7}\) \\ \((7)^3_{-}(A^{-3}=B^{-2})\) & \(42\) & \(1\) & \(2\) & \(0\) & \(1\) & \(0\) & \(-1\) & \(\frac{1}{2}(-1-\sqrt{-7})\) & \(\frac{1}{2}(-1-\sqrt{-7})\) & \(-1-\sqrt{-7}\) \\ \((8)^2(4)(2)\) & \(16\) & \(1\) & \(1\) & \(0\) & \(-1\) & \(-1\) & \(0\) & \(-1\) & \(0\) & \(-1\) \\
\end{tabular}}

\FitTab{\begin{tabular}{c|rrrrrrrrrrrr} \((1)^{24}\) & \(23\ldotp 45^{(3)}\) & \(\overline{11\ldotp 21}\) & \(\overline{770}\) & \(23\ldotp 21\) & \(23\ldotp 55\) & \(23\ldotp 88\) & \(23\ldotp 99\) & \(23\ldotp 144\) & \(23\ldotp 11\ldotp 21\) & \(23\ldotp 7\ldotp 36\) & \(77\ldotp 72\) & \(11\ldotp 35\ldotp 27\) \\ \((2)^8\) & \(27\) & \(7\) & \(-14\) & \(35\) & \(49\) & \(8\) & \(21\) & \(48\) & \(49\) & \(-28\) & \(-56\) & \(-21\) \\ \((3)^6\) & \(0\) & \(-3\) & \(5\) & \(6\) & \(5\) & \(-1\) & \(0\) & \(0\) & \(-15\) & \(-9\) & \(9\) & \(0\) \\ \((5)^4\) & \(0\) & \(1\) & \(0\) & \(-2\) & \(0\) & \(-1\) & \(-3\) & \(-3\) & \(3\) & \(1\) & \(-1\) & \(0\) \\ \((4)^4(2)^2\) & \(-1\) & \(-1\) & \(-2\) & \(3\) & \(1\) & \(0\) & \(1\) & \(0\) & \(-3\) & \(4\) & \(0\) & \(-1\) \\ \((7)^3_{+}(A^3=B^2)\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(-2\) & \(1\) & \(2\) & \(1\) & \(0\) & \(0\) & \(0\) & \(0\) \\ \((7)^3_{-}(A^{-3}=B^{-2})\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(-2\) & \(1\) & \(2\) & \(1\) & \(0\) & \(0\) & \(0\) & \(0\) \\ \((8)^2(4)(2)\) & \(1\) & \(-1\) & \(0\) & \(-1\) & \(1\) & \(0\) & \(-1\) & \(0\) & \(-1\) & \(0\) & \(0\) & \(1\) \\
\end{tabular}}

\selectlanguage{german}\frenchspacing
\UnitStart{F60}{1}{1905. Zur Theorie der linearen Gleichungen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 129 (1905), pp.~175–180}
\NFolio{F60}{175}\ChapTitle{Zur Theorie der linearen Gleichungen.}
\Center{Von Herrn \emph{G. Frobenius} in Berlin.}
\ShortRule
Die Bedingungen für die Auflösbarkeit eines Systems nichthomogener linearer Gleichungen sind in allgemeiner Form zuerst von \emph{Fontené} (Théorème pour la discussion d'un système de \(n\) équations du premier degré à \(n\) inconnues. Nouv. Ann. (2) t. 14, 1875) und von \emph{Rouché} (Sur la discussion des équations du premier degré. Comptes Rendus, tome 81, 1875), bald darauf von mir (\Go{de-F10}{Über das \emph{Pfaff}sche Problem}, dieses Journal Bd. 82 am Ende des \Go{de-F10-s3}{§ 3}; 1876) ausgesprochen worden. Sie lassen sich bequemer formulieren mit Hilfe des Begriffes \emph{Rang} einer Matrix oder einer Determinante, dessen Bedeutung für die Theorie der linearen Gleichungen ich ebenda zuerst klargelegt habe. Auch den Namen \emph{Rang} habe ich in der Arbeit „\Go{de-F14}{Über homogene totale Differentialgleichungen}“, dieses Journal Bd. 86, \Go{de-F14-s1}{§ 1}, zuerst eingeführt, während ich mich bis dahin mit etwas weitläufigen Umschreibungen beholfen hatte. Wie sich mittels dieses Begriffes die obigen Bedingungen ausdrücken, habe ich in meiner Arbeit „Theorie der linearen Formen mit ganzen Koeffizienten“, dieses Journal Bd. 86 (§ 10, Satz III) ausgesprochen.

Sind
\[u_\alpha = a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n \qquad (\alpha = 1, 2, 3, \ldots) \tag{1.}\]
beliebig viele homogene lineare Funktionen der \(n\) Variabeln \(x_1,\penalty300  x_2,\penalty300  \ldots x_n\), so ist die Anzahl der linear unabhängigen unter ihnen gleich dem Range \(r\) ihres Koeffizientensystems\FA{q-F60-0-2}
\[a_{\alpha\beta}. \qquad (\alpha = 1, 2, \ldots n;\ \beta = 1, 2, 3, \ldots)\text{\Sic{f556}} \tag{2.}\]
Der Einfachheit halber setze ich die \(r\) ersten Funktionen als unabhängig voraus. Demnach sind die linearen Gleichungen \(u_{r+1} = 0\), \(u_{r+2} = 0, \ldots\) eine \NFolio{F60}{176}Folge der \(r\) unabhängigen Gleichungen\FA{q-F60-0-3}
\[a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n = 0. \qquad (\alpha = 1, 2, \ldots r) \tag{3.}\]
Es sei
\[x_1 = b_{\alpha 1},\ x_2 = b_{\alpha 2},\ \ldots\ x_n = b_{\alpha n} \qquad (\alpha = 1, 2, 3, \ldots)\]
ein \emph{vollständiges} System von Lösungen dieser Gleichungen.

Dann hat das Koeffizientensystem\FA{q-F60-0-4}
\[b_{\alpha\beta} \qquad (\alpha = 1, 2, \ldots n;\ \beta = 1, 2, 3, \ldots)\text{\Sic{f557}} \tag{4.}\]
den Rang \(s = n - r\). Infolge der Gleichungen
\[a_{\alpha 1} b_{\beta 1} + a_{\alpha 2} b_{\beta 2} + \cdots + a_{\alpha n} b_{\beta n} = 0 \tag{5.}\]
und der Beziehung \(r = n - s\) bilden auch die Größen
\[x_1 = a_{\alpha 1},\quad x_2 = a_{\alpha 2},\quad \ldots\quad x_n = a_{\alpha n}\]
ein vollständiges System von Lösungen der linearen Gleichungen\FA{q-F60-0-6}
\[v_\alpha = b_{\alpha 1} x_1 + b_{\alpha 2} x_2 + \cdots + b_{\alpha n} x_n = 0. \qquad (\alpha = 1, 2, 3, \ldots) \tag{6.}\]
Daher habe ich die beiden Systeme linearer Funktionen \(u_1,\penalty300  u_2,\penalty300  u_3,\penalty300  \ldots\) und \(v_1,\penalty300  v_2,\penalty300  v_3,\penalty300  \ldots\) adjungierte Systeme genannt, ebenso die beiden Systeme linearer Gleichungen \Go{de-q-F60-0-3}{(3.)} und \Go{de-q-F60-0-6}{(6.)}, und endlich auch die Systeme ihrer Koeffizienten \Go{de-q-F60-0-2}{(2.)} und \Go{de-q-F60-0-4}{(4.)}. Auch von den Funktionen \(v_\alpha\) will ich annehmen, daß die \(s\) ersten von einander unabhängig sind.

Die beiden adjungierten Matrizen
\[a_{\alpha\beta} \qquad (\alpha = 1, 2, \ldots n;\ \beta = 1, 2, \ldots r)\text{\Sic{f558}} \tag{R.}\]
und
\[b_{\alpha\beta} \qquad (\alpha = 1, 2, \ldots n;\ \beta = 1, 2, \ldots s)\text{\Sic{f559}} \tag{S.}\]
haben folgende Eigenschaft: Die Determinanten \(r\)-ten Grades der Matrix \(R\) verhalten sich wie die komplementären Determinanten \(s\)-ten Grades der adjungierten Matrix \(S\). (\emph{Jacobi}, de formatione et proprietatibus Determinantium, § 11 (12.), dieses Journal Bd. 22.)

Diesen Satz habe ich in \Go{de-F10-s3}{§ 3} meiner Arbeit „\Go{de-F10}{Über das \emph{Pfaff}sche Problem}“ hergeleitet, und ich habe bald nachher die im folgenden entwickelte zweite Eigenschaft der komplementären Teile von zwei adjungierten Matrizen gefunden, und in einer Vorlesung behandelt, wovon sich ebenda am Ende des § 3 die erste Spur findet.

\NFolio{F60}{177}Daß die Matrix \(R\) aus \(r\) Zeilen und \(n\) Spalten besteht, will ich, wenn es die Deutlichkeit erfordert, durch das Zeichen \(R_{r,n}\) andeuten. Jede der beiden adjungierten Matrizen \(R_{r,n}\) und \(S_{s,n}\), wo
\[r + s = n \tag{7.}\]
ist, teile ich in entsprechender Weise in zwei Teilmatrizen, indem ich in beiden etwa die ersten \(r'\) Spalten von den letzten \(s'\) Spalten absondere. Demnach ist auch
\[r' + s' = n. \tag{8.}\]
Die beiden Teile von \(R\) bezeichne ich mit \(A\) und \(B\), die von \(S\) mit \(C\) und \(D\). Das Schema
\[\left\{\begin{aligned} R_{r,n} &= A_{r,r'} \mid B_{r,s'} \\ S_{s,n} &= C_{s,r'} \mid D_{s,s'} \end{aligned}\right. \tag{9.}\]
möge diese Zerlegung zur Anschauung bringen. Man kann auch \(A\) und \(D\) (und ebenso \(B\) und \(C\)) als \emph{komplementäre} Teilmatrizen bezeichnen.

Wenn nun die Matrizen \(A\) und \(D\) die Rangzahlen \(\varrho\) und \(\sigma\) haben, so ist der zu beweisende Satz in der Gleichung
\[\varrho - \sigma = r - s' = r' - s \tag{10.}\]
ausgesprochen. Vielleicht liegt in dem nur scheinbaren Mangel an Symmetrie, den diese Formel aufweist, der Grund, daß dieser merkwürdige Satz trotz seines überaus elementaren Charakters der Aufmerksamkeit der Forscher meines Wissens bisher entgangen ist. Man kann sich seinen Inhalt auch in folgender Art zurechtlegen:

Ist etwa \(r \leq r'\), so ist \(s \geq s'\), weil \(r + s = r' + s' = n\) ist. Dann ist im allgemeinen der Rang der Matrix \(A_{r,r'}\) gleich \(r\), der von \(D_{s,s'}\) gleich \(s'\). In besonderen Fällen kann aber der Rang von \(A\) kleiner als \(r\), etwa \(\varrho = r - t\) sein. Dann ist auch der Rang von \(D\) gleich \(\sigma = s' - t\). Dasselbe gilt aber auch, wenn \(r \geq r'\) und \(s \leq s'\) ist. Ist der Rang von \(A\) um \(t\) kleiner, als er nach der Anzahl der Zeilen und Spalten von \(A\) höchstens sein kann, so ist auch der Rang der komplementären Matrix \(D\) um ebenso viel kleiner, als er höchstens sein kann.

Um den Satz zu beweisen, betrachte ich die \(r\) linearen Gleichungen\FA{q-F60-0-11}
\[a_{\alpha 1} x_1 + \cdots + a_{\alpha r'} x_{r'} = 0. \qquad (\alpha = 1, 2, \ldots r) \tag{11.}\] \NFolio{F60}{178}Die Matrix ihrer Koeffizienten ist \(A\), ihr Rang \(\varrho\). Ist\FA{q-F60-0-12}
\[x_1 = b_1, \ldots x_{r'} = b_{r'} \tag{12.}\]
eine ihrer Lösungen, so ist\FA{q-F60-0-13}
\[x_1 = b_1, \ldots x_{r'} = b_{r'},\; x_{r'+1} = 0, \ldots x_n = 0 \tag{13.}\]
eine Lösung der Gleichungen \Go{de-q-F60-0-3}{(3.)}. Ist umgekehrt \Go{de-q-F60-0-13}{(13.)} eine Lösung der Gleichungen \Go{de-q-F60-0-3}{(3.)}, so ist \Go{de-q-F60-0-12}{(12.)} eine solche für die Gleichungen \Go{de-q-F60-0-11}{(11.)}. Sind
\[\begin{array}{ccc} b_1, & \ldots & b_{r'}, \\ c_1, & \ldots & c_{r'}, \\ \dots & \dots & \dots \end{array}\]
mehrere unabhängige Lösungen der Gleichungen \Go{de-q-F60-0-11}{(11.)}, so sind auch
\[\begin{array}{cccc} b_1, \ldots & b_{r'}, & 0, \ldots & 0 \\ c_1, \ldots & c_{r'}, & 0, \ldots & 0 \\ \dots & \dots & \dots & \dots \end{array}\]
ebenso viele unabhängige Lösungen der Gleichungen (11.\Sic{f560}), und umgekehrt. Nun sind unter den Gleichungen \Go{de-q-F60-0-11}{(11.)} genau \(\varrho\) unabhängig, und da die Anzahl der Unbekannten \(r'\) ist, so besitzen sie genau \(r' - \varrho\) unabhängige Lösungen. Es gibt also genau \(r' - \varrho\) unabhängige Verbindungen der Lösungen
\[b_{\alpha 1}, \ldots b_{\alpha n}, \qquad (\alpha = 1, 2, \ldots s)\]
worin \(b_{r'+1} = \cdots = b_n = 0\) ist. Ist\FA{q-F60-0-14}
\[b_1 = \sum b_{\alpha 1} z_\alpha, \ldots b_n = \sum b_{\alpha n} z_\alpha \tag{14.}\]
eine solche Verbindung, so genügen \(z_1, \ldots z_s\) den \(n - r'\) Gleichungen\FA{q-F60-0-15}
\[\sum b_{\alpha, r'+1} z_\alpha = 0, \ldots \quad \sum b_{\alpha n} z_\alpha = 0. \tag{15.}\]
Die Matrix ihrer Koeffizienten ist \(D\) (genauer die zu \(D\) konjugierte Matrix \(D'\)), ihr Rang ist \(\sigma\). Diese Gleichungen zwischen den \(s\) Unbekannten \(z_1, \ldots z_s\) besitzen demnach \(s - \sigma\) unabhängige Lösungen.

Vermöge der Formeln \Go{de-q-F60-0-14}{(14.)} entsprechen ihnen ebenso viele Lösungen der Gleichungen \Go{de-q-F60-0-11}{(11.)} und auch diese \(s - \sigma\) Lösungen sind unabhängig: Denn sonst könnte man eine lineare Verbindung \(z_1, \ldots z_s\) von \(s - \sigma\) unabhängigen Lösungen der Gleichungen \Go{de-q-F60-0-15}{(15.)} so bestimmen, daß die entsprechenden Werte \(b_1, \ldots b_n\) alle Null wären, nicht nur die \(n - r'\) letzten \(b_{r'+1}, \ldots b_n\). Die \(s\) Größen \(z_1, \ldots z_s\) würden also den \(n\) Gleichungen\NFolio{F60}{179}
\[\sum b_{\alpha 1} z_\alpha = 0, \quad \ldots \quad \sum b_{\alpha n} z_\alpha = 0\]
genügen. Da aber unter diesen Gleichungen \(s\) unabhängige sind, so muß \(z_1 = \cdots = z_s = 0\) sein.

Demnach giebt es genau \(s - \sigma\) unabhängige Verbindungen der Lösungen \Go{de-q-F60-0-4}{(4.)}, wofür \(b_{r'+1} = \cdots = b_n = 0\) ist. Da aber diese Anzahl oben gleich \(r' - \varrho\) gefunden wurde, so ist \(r' - \varrho = s - \sigma\). Der Satz bleibt unverändert gültig, wenn statt der Matrizen \(R\) und \(S\) die Matrizen \Go{de-q-F60-0-2}{(2.)} und \Go{de-q-F60-0-4}{(4.)} genommen werden.

Das Kriterium für die Auflösbarkeit nichthomogener linearer Gleichungen ist ein spezieller Fall des abgeleiteten Satzes. Sollen die nichthomogenen Gleichungen\FA{q-F60-0-16}
\[a_{\alpha 0} = a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n \qquad (\alpha = 1, 2, 3, \ldots) \tag{16.}\]
eine Lösung besitzen, so müssen die homogenen Gleichungen
\[a_{\alpha 0} x_0 + a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n = 0\]
eine Lösung haben, worin \(x_0\) von Null verschieden ist. Teilt man also die Matrix \(R\) ihrer Koeffizienten und die Matrix \(S\) ihrer Lösungen
\[b_{\alpha 0}, b_{\alpha 1}, \quad \ldots \quad b_{\alpha n} \qquad (\alpha = 1, 2, 3, \ldots)\]
in je zwei Teile, \(R = A | B\) und \(S = C | D\), indem man die erste Spalte von den \(n\) letzten Spalten absondert, so haben die Gleichungen \Go{de-q-F60-0-16}{(16.)} eine Lösung, wenn der Rang von \(C\) \(\varepsilon = 1\) ist, aber keine, wenn \(\varepsilon = 0\) ist. Ist nun \(r'\) der Rang der Matrix \(R\)
\[a_{\alpha 0}, a_{\alpha 1}, \ldots a_{\alpha n} \qquad (\alpha = 1, 2, 3, \ldots) \tag{17.}\]
und \(r\) der der Matrix \(B\)
\[a_{\alpha 1}, \ldots a_{\alpha n}, \tag{18.}\]
so ist nach dem entwickelten Satze \(r' - r = 1 - \varepsilon\). Die Gleichungen \Go{de-q-F60-0-16}{(16.)} haben also eine Lösung, wenn \(r' = r\) ist, aber keine, wenn \(r' = r + 1\) ist.

\ShortRule
\Head{\SecMark{F60-h5455}{Anmerkung}Anmerkung.}
Ich benutze diesen Anlaß, um eine Angabe der Édition française de l'Encyclopédie, Tome I, vol. I, Fasc. I, pag. 90 richtig zu stellen. Die bekannte Definition der Determinante als Funktion von \(n^2\) unabhängigen \NFolio{F60}{180}Variabeln durch drei charakteristische Eigenschaften wird dort \emph{Kronecker} zugesprochen. Denselben Sinn hat wohl in der deutschen Ausgabe der Enzyklopädie die Wendung: \emph{Kronecker} legte in seinen Vorlesungen eine funktionentheoretische (Erklärung der Determinanten) zugrunde.

Diese Definition rührt aber von \emph{Weierstraß} her, wie alle seine Schüler wissen. Er hat sie schon seit 1864 (oder vielleicht noch früher) im mathematischen Seminar und in seinen Vorlesungen benutzt. Noch 10 Jahre später verhielt sich \emph{Kronecker} gegen diese funktionentheoretische Definition recht ablehnend. Die Erweiterung auf rechteckige Matrizen, die zum Beweise des allgemeinen Multiplikationstheorems und des \emph{Laplace}schen Zerlegungssatzes dient, habe ich (soviel ich weiß, zum ersten Male) in einer Vorlesung gegeben, die ich im Sommer 1874 in Berlin über Determinantentheorie gehalten habe.

\selectlanguage{german}\frenchspacing
\UnitStart{F61}{1}{1906a. Die reellen Darstellungen der endlichen Gruppen}{1}
\Source{With Issai Schur. \emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1906, pp.~186–208}
\NFolio{F61}{186}\ChapTitle{Über die reellen Darstellungen der endlichen Gruppen.}
\Center{Von G. \textsc{Frobenius} und I. \textsc{Schur}.}
\ShortRule
Um eine endliche oder unendliche Gruppe von reellen linearen Substitutionen in ihre irreduzibeln Bestandteile zu zerlegen, kann man sie zunächst in lauter reelle Teile spalten, die im Gebiete der reellen Größen irreduzibel sind. Diese sind nach den Untersuchungen des Hrn. A. \textsc{Loewy} (\emph{Über die Reduzibilität der reellen Gruppen linearer homogener Substitutionen}, Transactions of the American Math. Soc. Bd. 4) entweder auch im Bereiche der komplexen Größen irreduzibel, oder sie zerfallen in zwei konjugiert komplexe irreduzible Bestandteile. Die beiden Teile können einander äquivalent sein oder nicht, keiner von ihnen ist aber einer reellen Gruppe äquivalent. Entsprechend lassen sich die (absolut) irreduzibeln Darstellungen einer beliebigen Gruppe in drei \emph{Arten} teilen: 1. solche, die einer reellen Darstellung äquivalent sind, 2. solche, die der konjugiert komplexen, aber keiner reellen Darstellung äquivalent sind, 3. solche, die der konjugiert komplexen Gruppe nicht äquivalent sind (\emph{Arithmetische Untersuchungen über endliche Gruppen linearer Substitutionen} \Go{de-F61-s2}{§ 2}, Sitzungsberichte 1906). Beschränken wir uns auf \emph{vollständig zerlegbare} Gruppen, so ist demnach eine solche stets und nur dann einer reellen Gruppe äquivalent, wenn jeder irreduzible Bestandteil zweiter Art in gerader Anzahl, und jeder der dritten Art ebenso oft wie der konjugiert komplexe auftritt.

Eine irreduzible Darstellung einer \emph{endlichen} Gruppe \(\mathfrak{H}\) ist durch ihren Charakter \(\chi\) vollständig definiert. Die Kenntnis von \(\chi\) reicht aber, wie wir zeigen werden, auch aus, um die \emph{Art} der entsprechenden Darstellung zu bestimmen. Setzt man nämlich \(c = +1, -1\) oder \(0\), je nachdem die Darstellung zu der ersten, zweiten oder dritten Art gehört, so ist
\[\sum\limits_{R} \chi(R^2) = ch,\]
wo sich die Summe über die \(h\) Elemente \(R\) der Gruppe \(\mathfrak{H}\) erstreckt. Oder in anderer Fassung: Die \(k\) Konstanten \(c_\varkappa\), die den \(k\) Charakteren \(\chi^{(\varkappa)}\) entsprechen, sind dadurch bestimmt, daß\NFolio{F61}{187}
\[\sum\limits_{\varkappa} c_\varkappa \chi^{(\varkappa)}(R) = \zeta(R)\]
die Anzahl der Lösungen \(S\) der Gleichung \(S^2 = R\) in \(\mathfrak{H}\) ist.

Die endlichen Gruppen gehören zu der allgemeineren Klasse von Gruppen linearer Substitutionen, die eine positive \textsc{Hermite}sche Form \(F\) in sich transformieren; wir wollen sie \emph{\textsc{Hermite}sche Gruppen} nennen. Wenn es eine bilineare Form \(G\) gibt, die von den Substitutionen einer irreduzibeln Gruppe (kogredient) in sich transformiert wird, so ist \(G\) bis auf einen konstanten Faktor völlig bestimmt. Für eine Gruppe der dritten Art kann es eine solche Form nicht geben. Für eine \textsc{Hermite}sche Gruppe der ersten oder zweiten Art aber gibt es stets eine solche Form, und zwar ist sie für die Gruppen der ersten Art \emph{symmetrisch}, für die der zweiten \emph{alternierend.} Unter Benutzung der oben definierten Konstanten \(c\) ist also allgemein die zu \(G\) konjugierte Form \(G' = cG\). Ganz allgemein aber gilt auch für reduzible Gruppen der bemerkenswerte Satz:

\emph{Wenn die Substitutionen einer \textsc{Hermite}schen Gruppe eine quadratische Form von nicht verschwindender Determinante in sich transformieren, so ist die Gruppe einer reellen (orthogonalen) äquivalent.}

Umgekehrt transformieren die Substitutionen einer reellen \textsc{Hermite}schen Gruppe stets eine \Sperr{positive} quadratische Form in sich. Demnach ist die Gruppe einer reellen, orthogonalen äquivalent. Speziell ergibt sich:

\emph{Jede endliche Gruppe orthogonaler Substitutionen ist einer \Sperr{reellen} (orthogonalen) Gruppe äquivalent.}

Die \textsc{Hermite}schen Gruppen, deren Substitutionen eine alternierende Form von nicht verschwindender Determinante in sich transformieren, sind vollständig dadurch charakterisiert, daß sie jeden irreduzibeln Bestandteil erster Art in gerader Anzahl enthalten und jeden der dritten Art ebenso oft wie den konjugiert komplexen.

In seinen interessanten Untersuchungen \emph{Sur les groupes linéaires, réels et orthogonaux} (Bulletin de la Soc. Math. de France Bd. 30) kommt Hr. \textsc{Autonne} jenem Resultate sehr nahe. Daß aber eine Gruppe, die außer der \textsc{Hermite}schen Invariante \(F\) noch eine quadratische Invariante besitzt, einer reellen Gruppe äquivalent ist, gelingt ihm nur unter Hinzunahme der folgenden Voraussetzung zu beweisen: Nachdem man die Gruppe so umgeformt hat, daß \(F\) in die Hauptform \(E\) übergeht, soll die quadratische Invariante \(G\) eine \emph{unitäre} Form sein, d. h. der Bedingung \(G'G_0 = E\) genügen, wo \(G_0\) die zu \(G\) konjugiert komplexe Matrix ist. Diese für die Anwendung des Satzes lästige Voraussetzung erweist sich aber als überflüssig und läßt sich für den Fall, wo die Darstellung irreduzibel ist, aus der Annahme der Existenz der beiden Invarianten \(F\) und \(G\) ableiten.

\NFolio{F61}{188}Wir beschränken uns im folgenden auf die Betrachtung endlicher Gruppen. Aber die in den \Go{de-F61-s1}{§§ 1}, \Go{de-F61-s2}{2} und \Go{de-F61-s8}{8} durchgeführten Untersuchungen, in denen die Gruppencharaktere nicht vorkommen, lassen sich ohne weiteres auf unendliche \textsc{Hermite}sche Gruppen übertragen. Jede reduzible Gruppe \(\mathfrak{H}\) dieser Art ist vollständig reduzibel, und es gilt für sie der in \Go{de-F61-s3}{§ 3} benutzte und in \Go{de-F61-s8}{§ 8} verallgemeinerte Hilfssatz, falls man darin die Gruppenmatrix \(X\) durch ein veränderliches Element \(R\) von \(\mathfrak{H}\) ersetzt.

\Head{\SecMark{F61-s1}{§ 1}§ 1.}
Seien \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) \(h\) Matrizen \(f\)\textsuperscript{ten} Grades, deren Determinanten nicht verschwinden, und die eine Darstellung einer endlichen Gruppe \(\mathfrak{H}\) bilden. Ist \(R\) irgend eine Matrix, so ist \(R'R_0 = H\) die Matrix einer \textsc{Hermite}schen Form \(\sum h_{\alpha\beta} x_\alpha x_\beta^{(0)}\), worin \(h_{\alpha\beta}\) und \(h_{\beta\alpha}\) konjugiert komplexe Größen sind, also eine Matrix, die der Bedingung \(H' = H_0\) genügt; und wenn die Determinante von \(R\) nicht verschwindet, so ist \(H = \sum\limits_{\lambda} (\sum\limits_{\alpha} r_{\lambda\alpha} x_\alpha) \sum\limits_{\alpha} (r_{\lambda\alpha}^{(0)} x_\alpha^{(0)})\) eine \emph{positive} Form, d. h., wenn \(x_\alpha\) und \(x_\alpha^{(0)}\) konjugiert komplexe Größen sind, so ist der Wert von \(H\) positiv, und kann nicht verschwinden, wenn nicht die Variabeln \(x_\alpha\) sämtlich Null sind. Demnach ist, wenn die Variabeln \(x_\alpha\) als reell angenommen werden, die reelle quadratische Form \(2\sum h_{\alpha\beta} x_\alpha x_\beta\) eine positive. Ihre Matrix ist \(H + H' = H + H_0\). Mithin ist auch, falls \(k\) eine positive Konstante ist (vgl. A. \textsc{Loewy}, Comptes Rendus 1896, S. 168 und \textsc{Moore}, Math. Ann. Bd. 50, S. 213),\FA{q-F61-1-1}
\[A'A_0 + B'B_0 + C'C_0 + \cdots = \sum R'R_0 = kF \tag{1.}\]
eine positive \textsc{Hermite}sche Form (d. h. die Matrix einer solchen). Ferner ist
\[kA'FA_0 = \sum (RA)'(RA)_0 = \sum R'R_0 = kF,\]
weil \(RA\) zugleich mit \(R\) die \(h\) Matrizen der Gruppe \(\mathfrak{H}\) durchläuft. Daher transformiert jede der \(h\) Substitutionen \(R\) der Gruppe \(\mathfrak{H}\) die Form \(F\) in sich selbst,\FA{q-F61-1-2}
\[R'FR_0 = F. \tag{2.}\]
In dem speziellen Falle, wo die Matrizen von \(\mathfrak{H}\) alle reell sind, ist
\[kG = A'A + B'B + C'C + \cdots = \sum R'R \tag{3.}\]
eine quadratische Form (symmetrische Matrix), die von den \(h\) Substitutionen von \(\mathfrak{H}\) in sich transformiert wird. Daß es eine solche Form \(G\) gibt, folgt aber auch direkt aus der Existenz der Invariante \(F\). Denn ist \(R\) reell, so lautet die Gleichung \Go{de-q-F61-1-2}{(2.)} \(R'FR = F\). Mithin ist auch, wenn man zu den konjugierten Matrizen übergeht, \(R'F'R = F'\), und folglich, wenn man die positive quadratische Form \(F + F'\) mit \(G\) \NFolio{F61}{189}bezeichnet, \(R'GR = G\). Diese positive Form \(G\) läßt sich durch eine reelle Substitution in eine Summe von \(f\) Quadraten, also in die Hauptform \(E\) transformieren. Dadurch geht die betrachtete Darstellung von \(\mathfrak{H}\) in eine äquivalente Darstellung über, deren Substitutionen \emph{orthogonale} sind. Dieses Ergebnis läßt sich in der folgenden bemerkenswerten Weise umkehren:

\emph{Jede Darstellung einer endlichen Gruppe durch orthogonale Substitutionen ist einer \Sperr{reellen} Darstellung (durch orthogonale Substitutionen) äquivalent.}

Für unseren nächsten Zweck genügt es, den Satz für den Fall zu beweisen, wo die betrachtete Darstellung \emph{irreduzibel} ist. Auf reduzible Darstellungen werden wir den Beweis in \Go{de-F61-s8}{§ 8} ausdehnen.

Ist \(R\) eine orthogonale Substitution, so ist
\[R'R = RR' = E, \qquad R' = R^{-1}. \tag{4.}\]
Ist nun \(F\) die \textsc{Hermite}sche Form \Go{de-q-F61-1-1}{(1.)}, so ist\FA{q-F61-1-5}
\[F = R'FR_0, \qquad RF = FR_0, \qquad FR'_0 = R'F, \tag{5.}\]
mithin, wenn man die konjugierten Formen nimmt,
\[R_0F' = F'R\]
und folglich
\[R(FF') = (RF)F' = (FR_0)F' = F(R_0F') = F(F'R) = (FF')R.\]
Eine Matrix \(FF'\) kann aber (\emph{\Go{de-F93}{Über die Darstellung der endlichen Gruppen durch lineare Substitutionen}}, \Go{de-F93-s6}{§ 6}, Sitzungsberichte 1897, S. 1008) mit jeder Matrix \(R\) einer \Sperr{irreduzibeln} Darstellung nur dann vertauschbar sein, wenn sie bis auf einen konstanten Faktor \(c\) der Hauptmatrix gleich ist, \(FF' = cE\) (dies folgt auch aus dem in \Go{de-F61-s3}{§ 3} benutzten Hilfssatz). Da \(F' = F_0\) ist, so ist auch \(FF_0 = cE\), und folglich \(F'FF_0 = cF'\). Mithin ist \(c\) eine reelle positive Konstante. Denn \(F'\) ist eine positive \textsc{Hermite}sche Form, und ebenso \(F'FF_0\) und allgemeiner, wenn \(P\) eine Matrix nicht verschwindender Determinante ist, \(P'FP_0\). Denn in diese Form geht \(F\) durch die Substitution \(P\) über. Ersetzt man \(F\) durch \(\sqrt{c}F\), so erhält man eine positive \textsc{Hermite}sche Form, die der Relation\FA{q-F61-1-6}
\[FF' = F'F = E, \qquad FF_0 = F_0F = E \tag{6.}\]
genügt, also zugleich eine orthogonale Form ist. Da \(E\) und \(F\) zwei positive \textsc{Hermite}sche Formen sind, so ist auch \(E + F\) eine solche, hat also eine von Null verschiedene Determinante. Transformiert man nun jede der \(h\) Matrizen \(R\) von \(\mathfrak{H}\) durch die Substitution \(E + F\), so bilden die \(h\) Matrizen
\[(E + F)^{-1}R(E + F) = S \tag{7.}\] \NFolio{F61}{190}eine der gegebenen äquivalente Darstellung von \(\mathfrak{H}\). Nun ist nach \Go{de-q-F61-1-6}{(6.)}
\[F = \frac{E+F}{E+F_0}.\]
Setzt man diesen Ausdruck für \(F\) in die Formel \Go{de-q-F61-1-5}{(5.)}
\[F^{-1}RF = R_0\]
ein, so erhält man
\[(E+F)^{-1}R(E+F) = (E+F_0)^{-1}R_0(E+F_0),\]
und demnach ist jede der \(h\) transformierten Matrizen \(S = S_0\) reell.

Für eine irreduzible reelle Darstellung einer Gruppe muß die \textsc{Hermite}sche Invariante mit der quadratischen übereinstimmen (weil nicht mehr als eine Form \(F\) den \(h\) Bedingungen \(R'FR = F\) genügen kann). Im vorliegenden Falle ist dies leicht durch die Rechnung zu bestätigen. Denn die quadratische Form \(E\) geht durch die Substitution \(E+F\) in \((E+F')E(E+F)\) über und die \textsc{Hermite}sche Form \(F\) in
\[(E+F')F(E+F_0) = (E+F')(F+E).\]
Die Matrix
\[G = (E+F')(E+F) = (E+F_0)(E+F)\]
ist symmetrisch und wegen der Vertauschbarkeit von \(F\) und \(F_0\) reell, und da \(G\) als \textsc{Hermite}sche Form mit \(F\) äquivalent ist, so ist \(G\) eine positive quadratische Form. Diese kann man durch eine \Sperr{reelle} Substitution in die Hauptform \(E\) überführen, und so erhält man eine der gegebenen äquivalente Darstellung der Gruppe \(\mathfrak{H}\) durch reelle orthogonale Substitutionen.

\Head{\SecMark{F61-s2}{§ 2}§ 2.}
Die Methode des Hrn. \textsc{Autonne} unterscheidet sich von dem eben benutzten Beweisverfahren in folgenden Punkten: Während wir die quadratische Invariante \(G\) in die Hauptform transformiert haben, denkt er sich von vornherein die \textsc{Hermite}sche Invariante \(F\) in \(E\) übergeführt. Dann ist\FA{q-F61-2-1}
\[R'R_0 = R_0R' = E \tag{1.}\]
und\FA{q-F61-2-2}
\[R'GR = G. \tag{2.}\]
Daraus folgt
\[GR = R_0G, \qquad G_0R_0 = RG_0\]
und mithin
\[(G_0G)R = G_0R_0G = R(G_0G).\]
Ist also die Darstellung irreduzibel, so muß \(G_0G = cE\) sein. Da \(E\) und \(G_0G = G_0G'\) positive \textsc{Hermite}sche Formen sind, so ist \(c\) reell und positiv, und wenn man \(G\) durch \(\sqrt{c}G\) ersetzt, so ist\NFolio{F61}{191}
\[G_0G = GG_0 = E, \qquad G_0 = G^{-1}. \tag{3.}\]
Diese Gleichung, deren Bestehen in dem Beweise des Hrn. \textsc{Autonne} \Sperr{vorausgesetzt} wird, ist so zunächst als eine Folge der hier gemachten Annahmen erwiesen. Wenn nun die Determinante von \(E+G\) von Null verschieden ist, so ist
\[G = \frac{E+G}{E+G_0},\]
und wenn man dies in \(GRG^{-1} = R_0\) einsetzt, erhält man
\[(E+G)R(E+G)^{-1} = (E+G_0)R_0(E+G_0)^{-1}.\]
Dies besonders einfache Verfahren des obigen Beweises ist nun aber hier nicht allgemein zulässig, und man ist genötigt, einen komplizierteren Weg einzuschlagen, um \(G\) auf die Form
\[G = \frac{\Phi(G)}{\Phi_0(G_0)}\]
zu bringen, wo \(\Phi(r)\) eine ganze Funktion der Variabeln \(r\) ist, und \(\Phi_0(r)\) aus \(\Phi(r)\) hervorgeht, indem man jeden Koeffizienten durch die konjugiert komplexe Größe ersetzt.

Da die Determinante von \(G\) von Null verschieden ist, so gibt es eine ganze Funktion \(\Phi(G) = H\), die der Bedingung \(H^2 = G\) genügt. (\emph{\Go{de-F48}{Über die cogredienten Transformationen der bilinearen Formen}}, Sitzungsberichte 1896, S. 10.) Als Funktion von \(G\) ist \(H = H'\) ebenfalls symmetrisch, und da \(H_0 = \Phi_0(G_0) = \Phi_0(G^{-1})\) auch eine Funktion von \(G\) ist, so ist \(H\) mit \(H_0\) vertauschbar. Daher ist
\[(HH_0)^2 = H^2H_0^2 = GG_0 = E.\]
Da \(HH_0 = H'H_0\) eine positive \textsc{Hermite}sche Form ist, so ist auch \(HH_0+E\) eine solche, hat also eine von Null verschiedene Determinante, und mithin folgt aus der Gleichung \((HH_0+E)(HH_0-E) = 0\) die Relation
\[HH_0 = E.\]
Aus
\[GRG^{-1} = R_0, \qquad H^2RH^{-2} = R_0\]
ergibt sich demnach, daß
\[HRH^{-1} = H_0R_0H_0^{-1} = S\]
eine reelle Substitution ist.

Die quadratische Invariante \(G\) und die \textsc{Hermite}sche Form \(E\) gehen durch die Substitution \(H^{-1}\) in
\[H'^{-1}GH^{-1} = E, \qquad H'^{-1}EH_0^{-1} = E\]
über. Demnach sind die transformierten Substitutionen \(S\) orthogonale.

\NFolio{F61}{192}Wendet man dieselbe Methode auf eine irreduzible Darstellung der zweiten Art an, so gelangt man zu einem zwar weniger einfachen, aber doch der Erwähnung werten Ergebnis. In der Gleichung \Go{de-q-F61-2-2}{(2.)} ist dann, wie wir in \Go{de-F61-s3}{§ 3} zeigen werden, \(G = -G'\) eine alternierende Matrix, deren Grad, da ihre Determinante nicht verschwindet, eine gerade Zahl \(f = 2n\) sein muß. Durch Verbindung mit der Gleichung \Go{de-q-F61-2-1}{(1.)} erhält man bei passender Wahl des konstanten Faktors von \(G\)
\[G'G_0 = E, \qquad GG_0 = -E, \tag{4.}\]
und wenn wie oben \(H^2 = G\) ist, so sind je zwei der Matrizen \(H\), \(H'\) und \(H_0\) als Funktionen von \(G\) vertauschbar, und es ist
\[H'H_0 = E\]
(aber nicht \(H' = H\)). Durch die Substitution \(H^{-1}\) geht die alternierende Form \(G\) und die \textsc{Hermite}sche Form \(E\) in
\[H'^{-1}GH^{-1} = L, \qquad H'^{-1}EH_0^{-1} = E\]
über. Da \(G = H^2\) ist, so ist die alternierende Form
\[L = H'^{-1}H = H_0H = HH_0;\]
sie ist also reell, und genügt der Gleichung
\[L^2 = H^2H_0^2 = GG_0 = -E.\]

Von den Elementarteilern ihrer charakteristischen Determinante \(|sE-L|\) sind daher \(n\) gleich \(s-i\) und \(n\) gleich \(s+i\). Sei
\[J = \left(\begin{array}{rr} 0 & -E \\ E & 0 \end{array}\right), \tag{5.}\]
wo \(E\) in der Klammer die Hauptmatrix des Grades \(n\) bezeichnet. Dann ist auch \(J\) eine reelle alternierende Form, die der Gleichung \(J^2 = -E\) genügt. Mithin kann \(L\) durch eine \Sperr{reelle} orthogonale Substitution in \(J\) transformiert werden. (\emph{\Go{de-F48}{Über die cogredienten Transformationen der bilinearen Formen}} \Go{de-F48-s3}{§ 3}, Sitzungsberichte 1896, S. 15.) Eine solche Substitution läßt aber die \textsc{Hermite}sche Form \(E\) ungeändert. So erhält man für die Darstellungen der zweiten Art eine Normalform, für welche die \textsc{Hermite}sche Form gleich \(E\) und die alternierende Invariante gleich \(J\) ist. Ist
\[R = \left(\begin{array}{rr} A & B \\ C & D \end{array}\right)\]
eine Substitution von \(\mathfrak{H}\), so folgt aus \(JR = R_0J\), daß \(C = -B_0\) und \(D = -A_0\)\Sic{f561} ist, also \(R\) die Form
\[R = \left(\begin{array}{rr} A & B \\ -B_0 & A_0 \end{array}\right)\]
hat. Zwischen \(A\) und \(B\) bestehen dann Beziehungen, die sich aus den Gleichungen\NFolio{F61}{193}
\[R_0R' = R'R_0 = E\]
ergeben.

\emph{Anmerkung.} Die Methode des Herrn \emph{\textsc{Autonne}} läßt sich auch auf die in \Go{de-F61-s1}{§ 1} gemachten Voraussetzungen anwenden. Sei \(H = \Phi(F)\) eine ganze Funktion von \(F\), die der Gleichung \(H^2 = F\) genügt. Da die charakteristischen Wurzeln \(a,\penalty300  b,\penalty300  c,\penalty300  \ldots\) von \(F\) alle reell und positiv sind, so sind die Koeffizienten von \(\Phi(r)\) alle reell. Mithin ist \(H' = H_0\) eine \textsc{Hermite}sche Form. Bei der Bestimmung von \(\Phi(r)\) können die Vorzeichen von \(\sqrt{a},\penalty300  \sqrt{b},\penalty300  \sqrt{c} \ldots\) beliebig angenommen werden. Wählt man sie alle positiv, so wird \(H\) eine positive Form. Dann sind auch \(H'\) und \(H'HH_0\) positive Formen, und folglich ist die Determinante von \(H'+H'HH_0 = H'(E+HH_0)\), also auch die von \(E+HH_0\) von Null verschieden. Daraus ergibt sich wie oben die Gleichung
\[HH_0 = E.\]
Durch die Substitution \(H\) geht \(F\) in
\[H'FH_0 = E\]
über, und mithin sind die transformierten Substitutionen
\[H^{-1}RH = H_0^{-1}R_0H_0,\]
die reell sind, zugleich orthogonal.

\Head{\SecMark{F61-s3}{§ 3}§ 3.}
Wenn die Darstellung der Gruppe \(\mathfrak{H}\) durch die Matrizen \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots,\penalty300  R,\penalty300  \cdots\) reell ist oder einer reellen äquivalent ist, so ist auch der ihr entsprechende Charakter \(\chi(R)\) reell. Denn\FA{q-F61-3-1}
\[\chi(R) = \sum r_{\lambda\lambda} \tag{1.}\]
ist die Summe der Diagonalelemente der Matrix \(R\) und hat für äquivalente Matrizen \(P^{-1}RP\) denselben Wert.

Wenn umgekehrt der Charakter \(\chi(R)\) einer Darstellung reell ist (d. h. wenn die \(h\) Werte von \(\chi(R)\) sämtlich reell sind), so braucht darum keine der ihm entsprechenden Darstellungen reell zu sein. Wenn der Charakter \(\chi(R)\) imaginär ist (d. h. wenn die \(h\) Werte von \(\chi(R)\) nicht alle reell sind), so kann nach \Go{de-q-F61-3-1}{(1.)} keine der ihm entsprechenden (unter sich äquivalenten) Darstellungen reell sein. Demnach sind hier drei Fälle zu unterscheiden:

I. Eine dem Charakter \(\chi(R)\) entsprechende Darstellung ist reell.

II. Der Charakter \(\chi(R)\) ist zwar reell, ihm entspricht aber keine reelle Darstellung.

III. \(\chi(R)\) ist imaginär.

\NFolio{F61}{194}Bilden die \(h\) Matrizen\FA{q-F61-3-2}
\[A, B, C, \cdots \tag{2.}\]
eine Darstellung von \(\mathfrak{H}\), so bilden die Matrizen\FA{q-F61-3-3}
\[A'^{-1}, B'^{-1}, C'^{-1}, \cdots \tag{3.}\]
ebenfalls eine Darstellung. Denn ist etwa \(AB = C\), so ist auch \(A'^{-1}B'^{-1} = C'^{-1}\). Der Gleichung \(F^{-1}R'^{-1}F = R_0\) zufolge ist sie der zu \Go{de-q-F61-3-2}{(2.)} konjugiert komplexen Darstellung \(A_0,\penalty300  B_0,\penalty300  C_0,\penalty300  \cdots\) äquivalent. Ist die eine dieser beiden \emph{inversen} Darstellungen irreduzibel, so ist es auch die andere. Entspricht der ersten der Charakter \(\chi(R)\), so entspricht der andern der \emph{inverse} Charakter \(\chi(R^{-1})\) (weil konjugierte Matrizen dieselben Diagonalelemente haben). Nun sind \(\chi(R)\) und \(\chi(R^{-1})\) immer konjugiert komplexe Größen. Ist also \(\chi(R)\) reell, so ist \(\chi(R^{-1}) = \chi(R)\), demnach sind die beiden Darstellungen \Go{de-q-F61-3-2}{(2.)} und \Go{de-q-F61-3-3}{(3.)} äquivalent. Es gibt also eine Matrix \(G\), deren Determinante nicht verschwindet und die den \(h\) Gleichungen \(GRG^{-1} = R'^{-1}\) genügt. Schreibt man diese in der Form\FA{q-F61-3-4}
\[R'GR = G, \tag{4.}\]
so kann \(G\) als eine bilineare Form aufgefaßt werden, die von den \(h\) Substitutionen \(R\) der Gruppe \(\mathfrak{H}\) in sich transformiert wird.

Wenn es umgekehrt eine bilineare Form \(G\) gibt, die den \(h\) Gleichungen \Go{de-q-F61-3-4}{(4.)} genügt, so ist \(GR = R'^{-1}G\). Ist die Darstellung \Go{de-q-F61-3-2}{(2.)} irreduzibel, so muß daher die Determinante von \(G\) von Null verschieden sein. Dies folgt aus dem Satze (\emph{Neue Begründung der Theorie der Gruppencharaktere} \Go{de-F61-s2}{§ 2}, Sitzungsberichte 1905, S. 409):

\emph{Es seien \(X\) und \(X'\) zwei irreduzible Gruppenmatrizen der Grade \(f\) und \(f'\). Ist dann \(P\) eine konstante Matrix mit \(f\) Zeilen und \(f'\) Spalten, für die die Gleichung \(XP = PX'\) besteht, so ist entweder \(P = 0\), oder es sind \(X\) und \(X'\) äquivalent, und \(P\) ist eine quadratische Matrix des Grades \(f = f'\) von nicht verschwindender Determinante.}

Daher ist \(GRG^{-1} = R'^{-1}\), und folglich ist \(\chi(R) = \chi(R^{-1})\) ein reeller Charakter.

Ist die betrachtete Darstellung irreduzibel, so kann es nicht mehr als eine bilineare Form \(G\) geben, die den Bedingungen \Go{de-q-F61-3-4}{(4.)} genügt. Denn ist \(H = R'HR\) eine zweite, so ist \(R(G^{-1}H) = (G^{-1}H)R\), und mithin ist \(G^{-1}H = cE\), wo \(c\) eine Konstante ist und \(H = cG\). Nun folgt aber aus den Gleichungen \Go{de-q-F61-3-4}{(4.)} durch Übergang zu den konjugierten Matrizen \(R'G'R = G'\). Daher ist \(G' = cG\), und wenn man die konjugierten Matrizen nimmt, \(G = cG'\) und mithin \(G = c^2G\), demnach \(c = \pm 1\). Die Form \(G\) ist also entweder symmetrisch oder alternierend. Ist sie symmetrisch, so kann sie durch eine (vielleicht \NFolio{F61}{195}imaginäre) Substitution in \(E\) transformiert werden. Nach dem in \Go{de-F61-s1}{§ 1} entwickelten Satze ist daher die Darstellung \Go{de-q-F61-3-2}{(2.)} einer reellen äquivalent. Umgekehrt gibt es, wenn dies der Fall ist, eine quadratische Form \(G\), welche die Substitutionen von \(\mathfrak{H}\) zuläßt. Ist also der Charakter \(\chi(R)\) reell, ohne daß ihm eine reelle Darstellung von \(\mathfrak{H}\) entspricht, so muß \(G\) alternierend sein und umgekehrt. Demnach haben wir für das Eintreten eines der drei oben unterschiedenen Fälle das folgende Kriterium:

I. Es gibt eine symmetrische bilineare Form, welche die Substitutionen von \(\mathfrak{H}\) zuläßt.

II. Es gibt eine alternierende Form.

III. Es gibt keine Form dieser Art.

Wir wollen dem Charaker\Sic{f562} \(\chi(R)\) eine in der Gleichung \(G' = cG\) auftretende Konstante \(c\) zuordnen, die im ersten Falle gleich \(+1\), im zweitten\Sic{f563} \(-1\) ist, und die im dritten Falle gleich \(0\) sein soll. So entsprechen den \(k\) Charakteren \(\chi^{(\varkappa)}(R)\) der Gruppe \(\mathfrak{H}\) \(k\) Konstanten \(c_\varkappa\). Ist \(c_\varkappa = -1\), so ist der Grad \(f_\varkappa\) stets eine gerade Zahl, weil eine alternierende Determinante unpaaren Grades verschwindet.

\Head{\SecMark{F61-s4}{§ 4}§ 4.}
Sei \(U = (u_{\alpha\beta})\) eine Matrix, deren \(f^2\) Elemente \(u_{\alpha\beta}\) unabhängige Variable sind. Dann ist
\[\sum\limits_{R} R'UR = G\]
eine bilineare Form, welche die \(h\) Substitutionen von \(\mathfrak{H}\) zuläßt. Denn es ist
\[A'GA = \sum\limits_{R} (RA)'U(RA) = \sum\limits_{R} R'UR = G.\]
Im dritten Falle muß daher \(G\) identisch verschwinden. Folglich ist
\[\sum\limits_{R} \sum\limits_{\alpha,\beta} r_{\alpha\gamma} u_{\alpha\beta} r_{\beta\delta} = 0\]
und mithin
\[\sum\limits_{R} r_{\alpha\gamma} r_{\beta\delta} = 0.\]
Nun sind die \(f^2\) Größen
\[\sum\limits_{\lambda} r_{\alpha\lambda} r_{\lambda\beta} = r^{(2)}_{\alpha\beta}\]
die Elemente der Matrix \(R^2\). Daher ist
\[\sum\limits_{R} R^2 = 0,\]
und weil \(\chi(R)\) die Spur von \(R\) ist,
\[\sum\limits_{R} \chi(R^2) = 0.\]
In jedem Falle ist \(G = cG'\), folglich
\[\sum\limits_{R} \sum\limits_{\alpha,\beta} r_{\alpha\gamma} u_{\alpha\beta} r_{\beta\delta} = c \sum\limits_{R} \sum\limits_{\alpha,\beta} r_{\alpha\delta} u_{\alpha\beta} r_{\beta\gamma},\] \NFolio{F61}{196}mithin
\[\sum\limits_{R} r_{\alpha\gamma} r_{\beta\delta} = c \sum\limits_{R} r_{\alpha\delta} r_{\beta\gamma} \tag{1.}\]
und speziell
\[\sum\limits_{R} r_{\varkappa\lambda} r_{\lambda\varkappa} = c \sum\limits_{R} r_{\varkappa\varkappa} r_{\lambda\lambda}.\]
Nun ist
\[\sum\limits_{\varkappa} r_{\varkappa\varkappa} = \chi(R), \quad \sum\limits_{\varkappa,\lambda} r_{\varkappa\lambda} r_{\lambda\varkappa} = \sum\limits_{\varkappa} r^{(2)}_{\varkappa\varkappa} = \chi(R^2)\]
und demnach
\[\sum\limits_{R} \chi(R^2) = c \sum\limits_{R} \chi(R)\chi(R).\]

Es ist aber
\[\sum\limits_{R} \chi(R^{-1})\chi(R) = h, \tag{2.}\]
und wenn \(\psi\) ein von \(\chi\) verschiedener Charakter ist,
\[\sum\limits_{R} \psi(R^{-1})\chi(R) = 0. \tag{3.}\]
Mithin ist im dritten Falle
\[\sum\limits_{R} \chi(R)\chi(R) = 0,\]
in den beiden ersten aber
\[\sum\limits_{R} \chi(R)\chi(R) = h.\]
In Verbindung mit der obigen Gleichung ergibt sich daher für alle drei Fälle die Relation
\[\sum\limits_{R} \chi(R^2) = ch, \tag{4.}\]
wodurch die dem Charakter \(\chi(R)\) entsprechende Konstante \(c\) bestimmt ist.

Die Matrix \(\sum R^2\) ist mit jeder Matrix der Gruppe \(\mathfrak{H}\) vertauschbar, also gleich\FA{q-F61-4-5}
\[\sum\limits_{R} R^2 = \frac{ch}{f} E. \tag{5.}\]
Denn es ist
\[A^{-1}(\sum R^2)A = \sum (A^{-1}RA)^2 = \sum R^2,\]
weil \(A^{-1}RA\) zugleich mit \(R\) die \(h\) Matrizen der Gruppe \(\mathfrak{H}\) durchläuft. Jene Matrix kann sich daher von \(E\) nur durch einen konstanten Faktor unterscheiden, dessen Wert sich durch Vergleichung der Spuren ergibt.

Aus der Gleichung \Go{de-q-F61-4-5}{(5.)} folgt
\[\sum\limits_{R} AR^2 = \frac{ch}{f} A,\]
und daraus durch Vergleichung der Spuren\FA{q-F61-4-6}
\[\sum\limits_{R} \chi(AR^2) = \frac{ch}{f} \chi(A). \tag{6.}\]

Nimmt man in der Summe
\[\sum\limits_{S} \chi^{(\varkappa)}(S^2) = c_\varkappa h\] \NFolio{F61}{197}die Glieder zusammen, für die \(S^2\) denselben Wert \(R\) hat, so erhält man
\[\sum\limits_{R} \zeta(R)\chi^{(\varkappa)}(R) = c_\varkappa h,\]
wo \(\zeta(R)\) die Anzahl der Matrizen \(S\) von \(\mathfrak{H}\) ist, die der Gleichung \(S^2 = R\) genügen. Durch Auflösung dieser Gleichungen ergibt sich, da \(\zeta(R) = \zeta(R^{-1})\) ist,\FA{q-F61-4-7}
\[\zeta(R) = \sum\limits_{\varkappa} c_\varkappa \chi^{(\varkappa)}(R). \tag{7.}\]

\emph{Die Anzahl der Lösungen \(S\) der Gleichung \(S^2 = R\) ist}
\[\zeta(R) = \sum\limits_{\varkappa} c_\varkappa \chi^{(\varkappa)}(R).\]

\emph{In dieser Summe ist \(c_\varkappa = 0\), wenn \(\chi^{(\varkappa)}(R)\) imaginär ist. Ist aber der Charakter \(\chi^{(\varkappa)}(R)\) reell, so ist \(c_\varkappa = +1\) oder \(-1\), je nachdem ihm eine reelle Darstellung der Gruppe entspricht oder nicht.}

Speziell ist die Anzahl \(m = \zeta(E)\) der Lösungen der Gleichung \(S^2 = E\) gleich
\[m = \sum\limits_{\varkappa} c_\varkappa f_\varkappa, \tag{8.}\]
also gleich dem \Sperr{Überschuß} der Summe der Grade der reellen Darstellungen über die Summe der Grade der imaginären mit reellem Charakter. Die letztere Summe ist folglich stets kleiner als die erstere.

Die Formel \Go{de-q-F61-4-7}{(7.)} kann man auch aus der Gleichung \Go{de-q-F61-4-6}{(6.)} ableiten. Allgemeiner ist
\[h^{\mu-1} \sum\limits_{\lambda} \frac{c_\lambda^\mu}{f_\lambda^{\mu-2}} \tag{9.}\]
die Anzahl der Lösungen der Gleichung
\[R_1^2 R_2^2 \cdots R_\mu^2 = E. \tag{10.}\]
Insbesondere ist (für \(\mu = 2\)) die Anzahl der Lösungen der Gleichung \(R^2 = S^2\) gleich \(h\) mal der Anzahl der reellen Charaktere.

\Head{\SecMark{F61-s5}{§ 5}§ 5.}
Die im vorigen Paragraphen durchgeführten Rechnungen kann man durch die folgende Überlegung ersetzen (vgl. \textsc{Molien}, \emph{Über die Invarianten der linearen Substitutionsgruppen,} Sitzungsberichte 1897): Ist\FA{q-F61-5-1}
\[x_\alpha = \sum\limits_{\varkappa} r_{\alpha\varkappa} y_\varkappa \tag{1.}\]
die lineare Substitution, deren Matrix \(R\) ist, so ist
\[x_\alpha x_\beta = \sum\limits_{\varkappa,\lambda} r_{\alpha\varkappa} r_{\beta\lambda} y_\varkappa y_\lambda.\] \NFolio{F61}{198}Aus der gegebenen Substitution, wodurch für die \(f\) Variabeln \(x_\alpha\) die \(f\) neuen Variabeln \(y_\alpha\) eingeführt werden, ergibt sich so eine neue Substitution\FA{q-F61-5-2}
\[x_{\alpha\beta} = \sum\limits_{\varkappa,\lambda} \frac{1}{2} (r_{\alpha\varkappa} r_{\beta\lambda} + r_{\alpha\lambda} r_{\beta\varkappa}) y_{\varkappa\lambda}, \tag{2.}\]
wodurch für die \(\frac{1}{2} f(f+1)\) Variabeln \(x_{\alpha\beta} = x_{\beta\alpha}\) ebenso viele neue Variabeln \(y_{\alpha\beta} = y_{\beta\alpha}\) eingeführt werden. Die Spur dieser Substitution ist
\[\frac{1}{2} (\chi(R)\chi(R) + \chi(R^2)). \tag{3.}\]

Wenn es nun eine quadratische Form \(G = \sum a_{\alpha\beta} x_\alpha x_\beta\) gibt, welche die Substitution \Go{de-q-F61-5-1}{(1.)} zuläßt, so ist \(\sum a_{\alpha\beta} x_{\alpha\beta}\) eine lineare Form, die von der Substitution \Go{de-q-F61-5-2}{(2.)} in sich transformiert wird, und umgekehrt.

Bilden die \(h\) Substitutionen \Go{de-q-F61-5-1}{(1.)} eine Darstellung der Gruppe \(\mathfrak{H}\), so bilden auch die \(h\) neuen Substitutionen \Go{de-q-F61-5-2}{(2.)} eine solche Darstellung. In dieser kommt in dem betrachteten Falle die Hauptdarstellung vor, und zwar nur einmal, weil es nicht mehr als eine quadratische Form wie \(G\) gibt. Folglich ist in diesem Falle\FA{q-F61-5-4}
\[\sum\limits_{R} \frac{1}{2} (\chi(R)\chi(R) + \chi(R^2)) = h. \tag{4.}\]

Ist ferner
\[x'_\alpha = \sum\limits_{\varkappa} r_{\alpha\varkappa} y'_\varkappa\]
die Substitution \Go{de-q-F61-5-1}{(1.)}, in anderen Variabeln geschrieben, so ist
\[x_\alpha x'_\beta - x_\beta x'_\alpha = \sum\limits_{\varkappa,\lambda} (r_{\alpha\varkappa} r_{\beta\lambda} - r_{\alpha\lambda} r_{\beta\varkappa}) (y_\varkappa y'_\lambda - y_\lambda y'_\varkappa).\]
Auf diese Weise ergibt sich aus \Go{de-q-F61-5-1}{(1.)} die Substitution\FA{q-F61-5-5}
\[x_{\alpha\beta} = \sum\limits_{\varkappa,\lambda} (r_{\alpha\varkappa} r_{\beta\lambda} - r_{\alpha\lambda} r_{\beta\varkappa}) y_{\varkappa\lambda} \tag{5.}\]
vom Grade \(\frac{1}{2} f(f-1)\), deren Spur ist\FA{q-F61-5-6}
\[\frac{1}{2} (\chi(R)\chi(R) - \chi(R^2)). \tag{6.}\]

Wenn es nun eine alternierende Form gibt, welche die \(h\) Substitutionen \(R\) zuläßt, so enthält der (zusammengesetzte) Charakter \Go{de-q-F61-5-6}{(6.)} den Hauptcharakter einmal und nur einmal, und folglich ist in diesem Falle\FA{q-F61-5-7}
\[\sum \frac{1}{2} (\chi(R)\chi(R) - \chi(R^2)) = h. \tag{7.}\]
Wenn aber keine bilineare Form \(G\) die Substitutionen von \(\mathfrak{H}\) zuläßt, so hat jede der beiden eben berechneten Summen den Wert Null. Demnach ist allgemein\FA{q-F61-5-8}
\[\sum\limits_{R} \chi(R^2) = ch. \tag{8.}\]

\NFolio{F61}{199}Daß es nicht mehr als eine bilineare Form \(G\) gibt, die den Bedingungen \(R'GR = G\) genügt, braucht in der obigen Entwicklung nicht benutzt zu werden. Denn ist die Summe \Go{de-q-F61-5-4}{(4.)} gleich \(hp\) und \Go{de-q-F61-5-7}{(7.)} gleich \(hq\), so ist \(p + q = 1\), weil \(\sum \chi(R)\chi(R) = h\) ist, und folglich ist von den beiden positiven ganzen Zahlen \(p\) und \(q\) die eine \(0\) und die andere \(1\).

Das Vorkommen des Falles \(c = -1\) ist schon früher direkt (\emph{Über eine Klasse von endlichen Gruppen linearer Substitutionen}, Sitzungsberichte 1903, S. 80) an dem Beispiele der Quaternionengruppe gezeigt worden. Diese Gruppe der Ordnung \(h = 8\) enthält 2 invariante Elemente \(E\) und \(F\). Das Quadrat jedes der 6 andern Elemente \(G\) ist \(G^2 = F\), während \(F^2 = E\) ist. Von den 5 irreduzibeln Darstellungen der Gruppe sind 4 linear, die fünfte quadratrisch\Sic{f564}. Ist \(\chi\) der Charakter der letzteren, so ist \(\chi(E) = 2\), \(\chi(F) = -2\) und \(\chi(G) = 0\). Daher ist
\[\sum\limits_{R} \chi(R^2) = 2\chi(E) + 6\chi(F) = -8 = -h,\]
und mithin entspricht diesem reellen Charakter keine reelle Darstellung.

Andere Beispiele liefern die (erweiterten) Gruppen des Tetraeders, Oktaeders und Ikosaeders, deren Charaktere in der Arbeit \emph{\Go{de-F95}{Über die Composition der Charaktere einer Gruppe}}, Sitzungsberichte 1899, S. 339 mitgeteilt sind, und zwar tritt der Fall \(c = -1\) bei der Darstellung \Go{de-q-F61-5-4}{(4.)} der Tetraedergruppe, den Darstellungen \Go{de-q-F61-5-5}{(5.)}, \Go{de-q-F61-5-6}{(6.)} und \Go{de-q-F61-5-7}{(7.)} der Oktaedergruppe und den Darstellungen \Go{de-q-F61-5-5}{(5.)}, \Go{de-q-F61-5-6}{(6.)}, \Go{de-q-F61-5-7}{(7.)} und \Go{de-q-F61-5-8}{(8.)} der Ikosaedergruppe ein. Etwas wesentlich Neues aber liefern diese Beispiele nicht, weil alle diese Gruppen die Quaternionengruppe enthalten.

Daß diese Gruppen Darstellungen der zweiten Art enthalten, kann man auch aus dem folgenden leicht zu beweisenden Satze schließen:

\emph{Jede endliche Gruppe, die nur ein Element der Ordnung \(2\) enthält, und keinen Charakter der zweiten Art besitzt, ist das direkte Produkt einer zyklischen Gruppe der Ordnung \(2^n\) und einer Gruppe ungerader Ordnung.}

Umgekehrt besitzt eine Gruppe, die ein solches direktes Produkt ist, keine Darstellung der zweiten Art.

\Head{\SecMark{F61-s6}{§ 6}§ 6.}
Durchläuft \(R\) die \(h\) Elemente der Gruppe \(\mathfrak{H}\), so stellt \(R^{-1}AR\) die sämtlichen mit \(A\) \emph{konjugierten} Elemente dar (und jedes gleich oft). Nun ist \((R^{-1}AR)^\mu = R^{-1}A^\mu R\). Sind daher\FA{q-F61-6-1}
\[A, B, C, \cdots \tag{1.}\]
die Elemente einer Klasse (von konjugierten Elementen), so sind\FA{q-F61-6-2}
\[A^\mu, B^\mu, C^\mu, \cdots \tag{2.}\] \NFolio{F61}{200}ebenfalls die sämtlichen Elemente einer Klasse. Ist ferner \(\mu\) relativ prim zu \(h\), so sind die Elemente \Go{de-q-F61-6-2}{(2.)} auch untereinander verschieden. In diesem Falle nennen wir die beiden Klassen \Go{de-q-F61-6-1}{(1.)} und \Go{de-q-F61-6-2}{(2.)} \emph{konjugiert.} Sind zwei Klassen einer dritten konjugiert, so sind sie es auch untereinander.

Sind speziell die beiden Klassen \Go{de-q-F61-6-1}{(1.)} und \Go{de-q-F61-6-2}{(2.)} einander gleich, so sagen wir, die Klasse \Go{de-q-F61-6-1}{(1.)} läßt die Substitution \((R, R^\mu)\) zu. Eine Klasse, welche die Substitution \((R, R^{-1})\) zuläßt, heißt eine \emph{zweiseitige} Klasse.

Ist \(\mu\) relativ prim zu \(h\), so durchläuft \(R^\mu\) gleichzeitig mit \(R\) die \(h\) Elemente von \(\mathfrak{H}\), nur in anderer Reihenfolge. Daher unterscheiden sich die \(h\) Werte \(\chi(R^\mu)\) von den \(h\) Werten \(\chi(R)\) eines Charakters \(\chi\) nur durch die Anordnung. Nun ist jeder einzelne Wert \(\chi(R)\) eine ganze Funktion einer primitiven \(h^{\text{ten}}\) Einheitswurzel \(\omega\) mit ganzzahligen Koeffizienten, und \(\chi(R^\mu)\) geht daraus hervor, indem man \(\omega\) durch die (algebraisch) konjugierte Zahl \(\omega^\mu\) ersetzt. Die \(h\) Werte \(\chi(R)\) können aber als eine Lösung eines gewissen Systems algebraischer Gleichungen mit rationalen Koeffizienten definiert werden. Demnach genügt \(\chi(R^\mu) = \psi(R)\) den nämlichen Gleichungen, und ist folglich ein Charakter von \(\mathfrak{H}\). Zwei solche Charaktere nennen wir \emph{konjugiert.} Ist \(\psi(R) = \chi(R)\), so sagen wir, der Charakter \(\chi(R)\) läßt die Substitution \((R, R^\mu)\) zu. Dann gilt der Satz:

\emph{Die Anzahl der Charaktere, welche die Substitution \((R, R^\mu)\) zulassen, ist gleich der Anzahl der Klassen, welche dieselbe Eigenschaft besitzen.}

Um dies zu beweisen, betrachten wir die Summe
\[s = \sum\limits_{\varkappa} \sum\limits_{R} \chi^{(\varkappa)}(R^{-1}) \chi^{(\varkappa)}(R^\mu).\]
Wenn der Charakter \(\chi^{(\varkappa)}\) die Substitution \((R, R^\mu)\) nicht zuläßt, so ist \(\chi^{(\varkappa)}(R^\mu) = \chi^{(\lambda)}(R)\) ein von \(\chi^{(\varkappa)}\) verschiedener Charakter, und mithin ist
\[\sum\limits_{R} \chi^{(\varkappa)}(R^{-1}) \chi^{(\varkappa)}(R^\mu) = \sum\limits_{R} \chi^{(\varkappa)}(R^{-1}) \chi^{(\lambda)}(R) = 0.\]
Wenn aber \(\chi^{(\varkappa)}\) jene Substitution zuläßt, so ist diese Summe gleich \(h\). Folglich ist \(s = hm\), wo \(m\) die Anzahl der Charaktere ist, welche die Substitution \((R, R^\mu)\) zulassen.

Ferner ist die Summe
\[\sum\limits_{\varkappa} \chi^{(\varkappa)}(R^{-1}) \chi^{(\varkappa)}(R^\mu) = 0,\]
wenn \(R\) und \(R^\mu\) nicht konjugiert sind. Sind sie es aber, so ist jene Summe gleich \(\frac{h}{h_R}\). Denselben Wert hat sie für jedes der \(h_R\) Elemente der Klasse, der \(R\) angehört. Diese Klasse läßt die Substitution \((R, R^\mu)\) zu, und wenn man über die \(h_R\) Elemente dieser Klasse summiert, so \NFolio{F61}{201}erhält man \(\frac{h}{h_R} \cdot h_R = h\). Folglich ist \(s = hm'\), wo \(m'\) die Anzahl der Klassen ist, welche die Substitution \((R, R^\mu)\) zulassen. Demnach ist \(m = m'\). Speziell gilt der Satz:

\emph{Die Anzahl der reellen Charaktere einer Gruppe ist gleich der Anzahl der zweiseitigen Klassen.}

Durchläuft sowohl \(R\) wie \(S\) die \(h\) Elemente von \(\mathfrak{H}\), so ist \(hm\) die Anzahl der Lösungen der Gleichung \(SRS^{-1} = R^{-1}\). Denn diese Gleichung hat nur dann eine Lösung, wenn \(R\) einer zweiseitigen Klasse angehört. Ist \(R\) eins der \(h_R\) Elemente einer solchen Klasse, so gibt es \(\frac{h}{h_R}\) Elemente, die mit \(R\) vertauschbar sind, und ebenso viele, die \(R\) in das konjugierte Element \(R^{-1}\) transformieren. Setzt man für \(R\) der Reihe nach die \(h_R\) Elemente einer solchen Klasse, so erhält man \(\frac{h}{h_R} h_R = h\) Lösungen, und demnach hat die Gleichung \(SRS^{-1} = R^{-1}\) im ganzen \(hm\) Lösungen. Ersetzt man \(R\) durch \(RS^{-1}\), so nimmt jene Gleichung die Gestalt
\[R^2 = S^2 \tag{3.}\]
an (vgl. \Go{de-F61-s4}{§ 4}).

Wenn man die Anzahl der irreduzibeln Darstellungen von \(\mathfrak{H}\), die den drei in \Go{de-F61-s3}{§ 3} unterschiedenen Fällen entsprechen, mit \(k_1\), \(k_2\), \(k_3\) bezeichnet, so ist
\[k_1 + k_2 + k_3 = k, \qquad k_1 + k_2 = m,\]
wo \(k\) die Anzahl der Klassen, \(m\) die der zweiseitigen Klassen bezeichnet. Die Einzelwerte dieser Zahlen haben wir nicht ermitteln können. Die Zahl \(k_3\) ist immer gerade, weil jedem imaginären Charakter \(\chi(R)\) der von ihm verschiedene konjugiert imaginär\Sic{f565} oder inverse Charakter \(\chi(R^{-1})\) entspricht. Die Zahlen \(k_2\) und \(k_3\) können verschwinden, \(k_1\) ist immer \(> 0\), weil der Hauptcharakter von der ersten Art ist.

Ist \(h\) ungerade, so ist \(m = 1\) und folglich \(k_1 = 1\), \(k_2 = 0\), \(k_3 = k - 1\), d. h. es sind alle Charaktere außer dem Hauptcharakter imaginär. Dies kann man, wie Hr. \textsc{Burnside} (Proc. of the London Math. Soc. Bd. 33, S. 168) bemerkt hat, auch direkt aus der Gleichung
\[\sum\limits_{R} \chi(R) = 0\]
ableiten, die für jeden Charakter, außer dem Hauptcharakter gilt. Da \(h\) ungerade ist, so genügt nur das Hauptelement \(E\) der Gleichung \(R^2 = E\), sonst aber sind \(R\) und \(R^{-1}\) verschieden, daher kann man die obige Gleichung in der Form\NFolio{F61}{202}
\[\chi(E) + \sideset{}{'}\sum (\chi(R) + \chi(R^{-1})) = 0\]
schreiben, wo sich die Summe nur über \(\frac{1}{2}(h-1)\) Elemente erstreckt. Wäre nun \(\chi(R)\) reell, so wäre \(\chi(R^{-1}) = \chi(R)\) und mithin
\[2 \sideset{}{'}\sum \chi(R) = -f.\]
Folglich wäre \(\frac{1}{2} f\) eine ganze algebraische und demnach eine ganze rationale Zahl, während doch \(f\) als Divisor von \(h\) ungerade ist.

Ist aber \(h\) gerade, so ist \(k_1 > 1\), es gibt also mindestens eine reelle Darstellung von \(\mathfrak{H}\), außer der trivialen, die dem Hauptcharakter entspricht. Dies folgt aus der Relation \(h = \sum f_\varkappa^2\). Teilt man diese Summe in 3 Teile, entsprechend den 3 Arten von Darstellungen, so erhält man
\[h = \sum f_\alpha^2 + \sum f_\beta^2 + \sum f_\gamma^2.\]
In der dritten Summe sind die Glieder paarweise einander gleich, weil inverse Charaktere denselben Grad haben. In der zweiten ist jede einzelne der Zahlen \(f_\beta\) gerade. Daher ist die erste Summe gerade, und da für den Hauptcharakter \(f_0 = 1\) ist, so muß sie aus mindestens zwei Gliedern bestehen (und es muß außer \(f_0\) noch mindestens eine der Zahlen \(f_\alpha\) ungerade sein).

Sind \(\mu,\penalty300  \nu,\penalty300  \varrho,\penalty300  \cdots\) mehrere zu \(h\) teilerfremde Zahlen, so kann man die Klassen und die Charaktere zählen, welche die Substitutionen \((R, R^\mu)\), \((R, R^\nu)\), \((R,\penalty300  R^\varrho),\penalty300  \cdots\) gleichzeitig zulassen. Ob aber diese beiden Anzahlen übereinstimmen, haben wir nicht ergründen können. Aus dem obigen Satze aber ergibt sich noch eine merkwürdige Folgerung:

Durchläuft \(\mu\) die \(p = \varphi(h)\) Zahlen, die zu \(h\) teilerfremd sind, so sei \(p_\lambda\) die Anzahl der Substitutionen \((R, R^\mu)\), welche die \(\lambda\)\textsuperscript{te} Klasse von \(\mathfrak{H}\) zuläßt, und \(q_\mu\) die Anzahl der Klassen, welche eine bestimmte Substitution \((R, R^\mu)\) zulassen. Dann ist \(\sum p_\lambda = \sum q_\mu\) die Anzahl der Paare \((\lambda, \mu)\), die man erhält, indem man jedesmal den Index \(\lambda\) einer der \(k\) Klassen mit der Zahl \(\mu\) kombiniert, falls die \(\lambda\)\textsuperscript{te} Klasse die Substitution \((R, R^\mu)\) zuläßt.

Ebenso sei \(p'_\lambda\) die Anzahl der Substitutionen \((R, R^\mu)\), welche der Charakter \(\chi^{(\lambda)}(R)\) zuläßt, und \(q'_\mu\) die Anzahl der Charaktere, welche die Substitution \((R, R^\mu)\) zulassen. Dann ist ebenso \(\sum p'_\lambda = \sum q'_\mu\).

Nach jenem Satze ist nun \(q_\mu = q'_\mu\) und mithin \(\sum p_\lambda = \sum p'_\lambda\). Da die \(\lambda\)\textsuperscript{te} Klasse \(p_\lambda\) Substitutionen \((R, R^\mu)\) zuläßt, so ist diese Klasse mit \(\frac{p}{p_\lambda}\) verschiedenen Klassen konjugiert, und jede dieser \(\frac{p}{p_\lambda}\) Klassen läßt ebenfalls \(p_\lambda\) Substitutionen zu. Der auf diese \(\frac{p}{p_\lambda}\) Klassen bezügliche \NFolio{F61}{203}Teil der Summe \(\sum p_\lambda\) ist daher gleich \(\frac{p}{p_\lambda} p_\lambda = p\). Mithin ist die ganze Summe gleich \(pl\), wo \(l\) die Anzahl der nicht konjugierten Klassen bezeichnet. Ebenso ist \(\sum p'_\lambda = pl'\), wo \(l'\) die Anzahl der nicht konjugierten Charaktere ist. Folglich ist \(l = l'\).

\emph{Die Anzahl der nicht konjugierten Klassen ist gleich der Anzahl der nicht konjugierten Charaktere.}

Diese Anzahl ist gleich der Anzahl der verschiedenen im Körper der rationalen Zahlen irreduzibeln Darstellungen der Gruppe.

\Head{\SecMark{F61-s7}{§ 7}§ 7.}
Die bisher erhaltenen Resultate lassen sich verallgemeinern, indem man voraussetzt, es gibt eine bilineare Form \(G\), die von den Substitutionen der Gruppe \(\mathfrak{H}\) in sich transformiert wird, mit konstanten Faktoren multipliziert. Die in den Gleichungen\FA{q-F61-7-1}
\[R'GR = \eta_R G \tag{1.}\]
auftretenden Konstanten \(\eta_R\) haben die Eigenschaft
\[\eta_R \eta_S = \eta_{RS}, \tag{2.}\]
bilden also einen linearen Charakter von \(\mathfrak{H}\). Ist die betrachtete Darstellung irreduzibel, so muß die Determinante von \(G\) von Null verschieden sein, und es kann, wenn der lineare Charakter \(\eta_R = \eta(R)\) gegeben ist, nicht mehr als eine bilineare Form \(G\) geben, die den Bedingungen \Go{de-q-F61-7-1}{(1.)} genügt. Diese Form ist demnach entweder symmetrisch oder alternierend. Auch hier setzen wir, den drei möglichen Fällen entsprechend \(c = 1, -1\) oder \(0\), so daß \(G' = cG\) ist.

Ist die Form \(G\) symmetrisch, so kann sie in die Hauptform transformiert werden. Dann ist
\[R'R = RR' = \eta_R E, \tag{3.}\]
und die Substitution \(E + F\) führt dann die Matrix \(R\) in eine Matrix \(S\) über, die der Bedingung\FA{q-F61-7-4}
\[S = \eta_R S_0 \tag{4.}\]
genügt. Demnach ist \(\frac{1}{\sqrt{\eta_R}} S\) eine reelle Matrix.

Ist \(\chi(R)\) der Charakter der betrachteten Darstellung, so ist \(\frac{1}{\sqrt{\eta_R}} \chi(R)\) reell und demnach
\[\chi(R) = \eta_R \chi(R^{-1}). \tag{5.}\]

Wenn umgekehrt diese Bedingung erfüllt ist, so gibt es eine (und nur eine) Form \(G\), die der Bedingung \Go{de-q-F61-7-1}{(1.)} genügt. Ist diese Form \(G\) \NFolio{F61}{204}also alternierend, so gibt es keine dem Charakter \(\chi(R)\) entsprechende Darstellung, worin \(\frac{1}{\sqrt{\eta_R}} R\) reell ist.

Der Bedingung \Go{de-q-F61-7-1}{(1.)} genügt die Form
\[G = \sum \eta(R^{-1}) R'UR. \tag{6.}\]
Ihre Betrachtung führt zu der Formel
\[\sum \eta(R^{-1}) \chi(R^2) = ch \tag{7.}\]
für die Konstante \(c\).

Sei \(\zeta(R)\) die über die Lösungen \(S\) der Gleichung \(S^2 = R\) ausgedehnte Summe
\[\zeta(R) = \sum\limits_{S} \eta(S) \qquad (S^2 = R). \tag{8.}\]
Dann ist
\[\zeta(R) = \sum\limits_{\varkappa} c_\varkappa \chi^{(\varkappa)}(R). \tag{9.}\]

Ist \(\eta(R) = \vartheta(R)^2 = \vartheta(R^2)\) das Quadrat eines linearen Charakters, so sind die hier angedeuteten Resultate von den früheren nur unwesentlich verschieden. Denn dann ist \(\vartheta(R^{-1}) \chi(R)\) ein Charakter von \(\mathfrak{H}\), und die Matrizen \(\vartheta(R^{-1}) R\) bilden eine ihm entsprechende Darstellung. Es gibt aber Beispiele, wo dies nicht der Fall ist, wie der Charakter \Go{de-q-F61-7-4}{(4.)} der in \Go{de-F61-s5}{§ 5} erwähnten Oktaedergruppe, für den \(G\) alternierend ist.

\Head{\SecMark{F61-s8}{§ 8}§ 8.}
Der in \Go{de-F61-s3}{§ 3} benutzte Hilfssatz läßt sich in folgender Art verallgemeinern: Seien \(X\) und \(X'\) zwei Gruppenmatrizen der Grade \(n\) und \(n'\), und sei \(P\) eine konstante Matrix, für welche die Gleichung \(XP = PX'\) besteht. Ist dann \(r\) der Rang von \(P\), so werde \(n - r = s\) und \(n' - r = t\) gesetzt. Man bestimme nun zwei Matrizen \(A\) und \(B\) der Grade \(n\) und \(n'\), deren Determinanten nicht verschwinden, so, daß die Matrix \(APB = Q\) die Gestalt
\[Q = \left(\begin{array}{cc} E_r & N_{rt} \\ N_{sr} & N_{st} \end{array}\right)\]
annimmt. Setzt man dann
\[AXA^{-1} = X_1, \qquad B^{-1}X'B = X'_1,\]
so wird
\[X_1 Q = Q X'_1.\]
Schreibt man nun \(X_1\) und \(X'_1\) in den Formen
\[X_1 = \left(\begin{array}{cc} X_{rr} & X_{rt} \\ X_{sr} & X_{st} \end{array}\right), \qquad X'_1 = \left(\begin{array}{cc} X'_{rr} & X'_{rt} \\ X'_{sr} & X'_{st} \end{array}\right),\text{\Sic{f566}\Sic{f567}\Sic{f568}\Sic{f569}}\]
so folgt
\[\left(\begin{array}{cc} X_{rr} & N_{rt} \\ X_{sr} & N_{st} \end{array}\right) = \left(\begin{array}{cc} X'_{rr} & X'_{rt} \\ N_{sr} & N_{st} \end{array}\right).\] \NFolio{F61}{205}Daher ist zunächst \(X_{sr} = 0\) und \(X'_{rt} = 0\), und demnach ist sowohl \(X\) wie \(X'\) reduzibel, außer wenn \(r = n = n'\) ist\Rem{12}. Ferner aber ist \(X_{rr} = X'_{rr}\). Da \(X_{sr} = 0\), so ist \(X_{rr}\) ein Bestandteil von \(X\), und folglich haben die beiden Darstellungen einen Bestandteil des Grades \(r\) gemeinsam.

Ist die Gruppenmatrix \(X = \sum R x_R\), so bilden die \(h\) Matrizen \(R\) eine Darstellung der Gruppe \(\mathfrak{H}\). Ist \(F\) eine dazu gehörige positive \textsc{Hermite}sche Form, so ist \(R'FR_0 = F\). Wenn die Substitutionen \(R\) außerdem eine bilineare Form \(G\) von nicht verschwindender Determinante in sich transformieren, so ist \(R'GR = G\). Mithin ist \(G^{-1}R'^{-1}G = R\) und \(F^{-1}R'^{-1}F = R_0\), und demnach sind die beiden konjugiert komplexen Darstellungen \(R\) und \(R_0\) äquivalent. Ihre irreduzibeln Bestandteile müssen folglich übereinstimmen, und da für die Bestandteile von \(R_0\) die konjugiert komplexen zu denen von \(R\) genommen werden können, so muß jeder irreduzible Bestandteil der dritten Art ebenso oft vorkommen wie der konjugiert komplexe. Sei \(S\) eine irreduzible Darstellung von \(\mathfrak{H}\), die in der gegebenen Darstellung (durch die Matrizen \(R\)) \(g\) mal vorkommt. Ist also \(S\) von der dritten Art, so kommt \(S_0\) darin auch \(g\) mal vor. Ferner aber gilt der Satz:

\emph{Die Zahl \(g\) ist gerade, erstens wenn \(G\) symmetrisch und \(S\) von der zweiten Art ist, zweitens wenn \(G\) alternierend und \(S\) von der ersten Art ist.}

Sei die Form \(G\) symmetrisch, sei die Darstellung \(R\) vom Grade \(n\), die darin genau \(g\) mal enthaltene irreduzible Darstellung \(S\) vom Grade \(f\). Dann ist \(R\) einer zerfallenden Darstellung
\[\left(\begin{array}{cc} P & 0 \\ 0 & Q \end{array}\right)\]
äquivalent, wo \(P\) eine Darstellung des Grades \(fg\) ist, die in \(g\) mit \(S\) äquivalente Darstellungen zerfällt und \(Q\) eine Darstellung des Grades \(n - fg\), die \(S\) nicht enthält. Ist
\[\left(\begin{array}{cc} A & B \\ C & D \end{array}\right)\]
die quadratische Invariante, in die \(G\) für diese zerfallende Darstellung übergegangen ist, so ist
\[\left(\begin{array}{cc} A & B \\ C & D \end{array}\right) \left(\begin{array}{cc} P & 0 \\ 0 & Q \end{array}\right) = \left(\begin{array}{cc} P'^{-1} & 0 \\ 0 & Q'^{-1} \end{array}\right) \left(\begin{array}{cc} A & B \\ C & D \end{array}\right).\]
Mithin ist
\[BQ = P'^{-1}B.\]
Nun ist die Darstellung \(P'^{-1}\) der Darstellung \(P_0\) äquivalent, und folglich, wenn \(S\) von der zweiten Art ist, auch der Darstellung \(P\). Daher haben die beiden Darstellungen \(Q\) und \(P'^{-1}\) keinen Bestandteil gemeinsam. Jene Gleichung kann daher nach dem oben entwickelten Prinzip \NFolio{F61}{206}nicht anders bestehen, als wenn \(B = 0\) ist. Ebenso ist \(C = 0\). Daher ist \(A\) eine quadratische Form von nicht verschwindender Determinante, die der Gleichung \(P'AP = A\) zufolge von den Substitutionen \(P\) in sich transformiert wird.

Die Darstellung \(P\) hat die Gestalt
\[P = \left(\begin{array}{cccc} S & 0 & 0 & \cdots \\ 0 & S & 0 & \cdots \\ 0 & 0 & S & \cdots \\ \cdot & \cdot & \cdot & \cdots \end{array}\right).\]
Entsprechend sei
\[A = (L_{\alpha\beta}) \qquad (\alpha, \beta = 1, 2, \cdots g),\]
wo \(L_{\alpha\beta}\) eine Matrix des Grades \(f\) bezeichnet. Dann ist
\[S'L_{\alpha\beta}S = L_{\alpha\beta}.\]
Da die Darstellung \(S\) irreduzibel ist, so gibt es, von einem konstanten Faktor abgesehen, nur eine bilineare Form
\[M = (m_{\gamma\delta}) \qquad (\gamma, \delta = 1, 2, \cdots f),\]
die von den Substitutionen \(S\) in sich transformiert wird, und da \(S\) von der zweiten Art ist, so ist \(M = -M'\) alternierend. Demnach ist \(L_{\alpha\beta} = l_{\alpha\beta}M\). Da aber die Matrix \(A\) symmetrisch ist, so ist \(L_{\beta\alpha} = L'_{\alpha\beta}\) und mithin \(l_{\beta\alpha} = -l_{\alpha\beta}\). Nach einem bekannten Satze von \textsc{Kronecker} ist die Determinante von \(L\)
\[|L| = |l_{\alpha\beta}|^f |m_{\gamma\delta}|^g.\]
Daher ist die alternierende Determinante \(g\)\textsuperscript{ten} Grades \(|l_{\alpha\beta}|\) von Null verschieden, und folglich ist \(g\) eine gerade Zahl. Genau in derselben Art kann man den zweiten Teil des obigen Satzes beweisen.

Nunmehr läßt sich der im \Go{de-F61-s1}{§ 1} erhaltene Satz auf reduzible Gruppen ausdehnen:

\emph{Jede endliche Gruppe orthogonaler Substitutionen ist einer reellen (orthogonalen) Gruppe äquivalent.}

Die Substitutionen \(R\) der Gruppe \(\mathfrak{H}\) seien orthogonal, oder allgemeiner, sie mögen eine quadratische Form \(G\) von nicht verschwindender Determinante in sich transformieren. Sei \(S\) eine irreduzible Darstellung von \(\mathfrak{H}\), die genau \(g\) mal in \(R\) enthalten ist. Dann kann \(S\), wenn die Darstellung von der ersten Art ist, als reell vorausgesetzt werden. Ist sie von der zweiten Art, so ist \(S\) mit \(S_0\) äquivalent und \(g\) gerade. Daher können diese irreduzibelen Bestandteile von \(R\) so gewählt werden, daß sie sich zu Paaren konjugiert komplexer
\[T = \begin{pmatrix} S & 0 \\ 0 & S_0 \end{pmatrix} = \begin{pmatrix} U + iV & 0 \\ 0 & U - iV \end{pmatrix}\] \NFolio{F61}{207}zusammenfassen lassen. Dasselbe gilt von den Darstellungen der dritten Art. Setzt man nun entsprechend
\[\sqrt{2}\, H = \begin{pmatrix} E & iE \\ iE & E \end{pmatrix},\]
so wird
\[H^{-1}TH = \begin{pmatrix} U & -V \\ V & U \end{pmatrix}\]
reell. Wählt man \(S\) so, daß \(S'S_0 = E\) ist, so ist auch \(T'T_0 = E\). Da ebenfalls \(H'H_0 = E\) ist, so hat auch \(H^{-1}TH\) dieselbe Eigenschaft, ist also, weil es außerdem reell ist, orthogonal.

In der nämlichen Weise läßt sich der letzte Satz des \Go{de-F61-s2}{§ 2} ausdehnen.

\emph{Jede endliche Gruppe von Substitutionen, die eine alternierende Form von nicht verschwindender Determinante in sich transformieren, ist einer Gruppe äquivalent, für welche die \textsc{Hermite}sche Form gleich \(E\) und die alternierende gleich \(J\) wird.}

Wir wollen diese Form der Gruppe ihre \emph{Normalform} nennen. Wir denken uns die Darstellung so transformiert, daß sie in lauter irreduzible Teile \(S\) zerfällt. Jede dieser irreduziblen Darstellungen \(S\) können wir als \emph{unitär} annehmen, also so, daß \(S'S_0 = E\) ist, oder daß die zugehörige \textsc{Hermite}sche Form die Hauptform \(E\) ist. Ferner können wir von den Darstellungen der zweiten Art nach \Go{de-F61-s2}{§ 2} annehmen, daß sie bereits die Normalform besitzen. Endlich können wir voraussetzen, daß die Darstellungen der dritten Art paarweise konjugiert komplex, und die der ersten Art reell sind. Wir können dann jedes Paar konjugiert komplexer Darstellungen der dritten Art zu einer Darstellung
\[T = \begin{pmatrix} S & 0 \\ 0 & S_0 \end{pmatrix}\]
vereinigen, und ebenso können wir nach dem zweiten Teile des obigen Satzes mit den Darstellungen der ersten Art verfahren, nur daß dann \(S_0 = S\) ist; für die Darstellungen der zweiten Art setzen wir \(T = S\). Nun ist
\[\begin{pmatrix} 0 & -E \\ E & 0 \end{pmatrix} \begin{pmatrix} S & 0 \\ 0 & S_0 \end{pmatrix} = \begin{pmatrix} S_0 & 0 \\ 0 & S \end{pmatrix} \begin{pmatrix} 0 & -E \\ E & 0 \end{pmatrix}\]
oder
\[JT = T_0J\]
und da \(T'T_0 = E\) ist
\[T'JT = J.\]
Auf diese Weise zerfällt die Darstellung in Bestandteile \(T_1,\penalty300  T_2,\penalty300  T_3,\penalty300  \cdots\), welche die Formen \(J_1,\penalty300  J_2,\penalty300  J_3,\penalty300  \ldots\) in sich transformieren mögen. Die zerlegbare Form\NFolio{F61}{208}
\[\begin{array}{cccc} J_1 & 0 & 0 & \cdot \\ 0 & J_2 & 0 & \cdot \\ 0 & 0 & J_3 & \cdot \\ \cdot & \cdot & \cdot & \cdot \end{array}\]
hat zwar noch nicht genau dieselbe Gestalt wie \(J\), kann aber darauf gebracht werden durch Vertauschung der Zeilen und entsprechende Vertauschung der Spalten, also durch eine reelle orthogonale Substitution, welche die \textsc{Hermite}sche Form \(E\) ungeändert läßt.

Wenn die Substitutionen von \(\mathfrak{H}\) sowohl eine symmetrische als auch eine alternierende Form in sich transformieren, so tritt in der Darstellung \(R\) jeder Bestandteil erster und jeder zweiter Art in einer geraden Anzahl von Malen auf. Die Bestandteile erster Art \(S\) kann man daher paarweise zu
\[T = \begin{pmatrix} S & 0 \\ 0 & S \end{pmatrix}\]
vereinigen. Dabei kann man \(S\), also auch \(T\) als reell und orthogonal annehmen. Jeden Bestandteil der zweiten und dritten Art kann man mit dem konjugiert komplexen zu einer reellen und orthogonalen Matrix
\[T = \begin{pmatrix} U & -V \\ V & U \end{pmatrix}\]
vereinigen. In beiden Fällen ist dann
\[JT = TJ\]
und da \(T'T = E\) ist, auch
\[T'JT = J.\]
Demnach gibt es eine der gegebenen äquivalente, \emph{reelle} und orthogonale Gruppe, deren Substitutionen \(J\) in sich transformieren.

\selectlanguage{german}\frenchspacing
\UnitStart{F62}{1}{1906b. Äquivalenz der Gruppen linearer Substitutionen}{1}
\Source{With Issai Schur. \emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1906, pp.~209–217}
\NFolio{F62}{209}\ChapTitle{Über die Äquivalenz der Gruppen linearer Substitutionen.}
\Center{Von G. \textsc{Frobenius} und I. \textsc{Schur}.}
\ShortRule
Ein System \(\mathfrak{G}\) von endlich oder unendlich vielen linearen homogenen Substitutionen in \(n\) Variabeln soll im folgenden als eine \emph{Gruppe} bezeichnet werden, wenn das Produkt von je zwei Substitutionen von \(\mathfrak{G}\) wieder in \(\mathfrak{G}\) enthalten ist. Es wird also nicht verlangt, daß die Determinanten der Substitutionen von Null verschieden seien, und auch nicht, daß in jeder Gruppe ein Einheitselement \(E\) vorkommen soll, welches für jede Substitution \(A\) der Gruppe den Gleichungen \(AE = EA = A\) genügt.

Geht \(\mathfrak{G}\) durch eine lineare Transformation der Variabeln (von nicht verschwindender Determinante) in \(\mathfrak{G}'\) über, so nennen wir \(\mathfrak{G}\) und \(\mathfrak{G}'\) \emph{äquivalente} Systeme.

Jedem Element \(R\) der Gruppe \(\mathfrak{G}\) möge eine (und nur eine) Substitution \(H_R\) einer zweiten Gruppe \(\mathfrak{H}\) entsprechen, und jeder Substitution von \(\mathfrak{H}\) eine oder mehrere Substitutionen von \(\mathfrak{G}\). Wenn dann für je zwei Substitutionen \(R\) und \(S\) von \(\mathfrak{G}\) die Gleichung
\[H_R H_S = H_{RS}\]
besteht, so sagen wir, die Gruppe \(\mathfrak{H}\) sei der Gruppe \(\mathfrak{G}\) \emph{homomorph}. Entspricht insbesondere jeder Substitution von \(\mathfrak{H}\) nur eine Substitution von \(\mathfrak{G}\), so bezeichnet man \(\mathfrak{G}\) und \(\mathfrak{H}\) als \emph{isomorphe} Gruppen.

Ein System von Substitutionen \(\mathfrak{G}\) heißt \emph{reduzibel\Sic{f570}}, wenn sich kein ihm äquivalentes System \(\mathfrak{G}'\) angeben läßt, worin die Koeffizientenmatrix jeder Substitution die Gestalt
\[\left(\begin{array}{cc} R & 0 \\ S & T \end{array}\right)\]
hat, wo die den verschiedenen Substitutionen von \(\mathfrak{G}'\) entsprechenden Matrizen \(R\) denselben Grad besitzen.

In einer vor kurzem erschienenen Publikation (Proceedings of the London Mathematical Society, Ser. 2, Bd. 3, 1905, S. 430) hat Hr. \textsc{Burnside} folgenden Satz aufgestellt, der für die Theorie der Gruppen linearer Substitutionen von fundamentaler Bedeutung ist:

\NFolio{F62}{210}»Eine Gruppe von linearen Substitutionen \(A = (a_{\alpha\beta})\) in \(n\) Variabeln ist stets und nur dann irreduzibel, wenn sich keine lineare homogene Relation
\[\underset{\alpha,\beta}{\sum\nolimits_1^n} k_{\beta\alpha} a_{\alpha\beta} = 0\]
mit konstanten Koeffizienten \(k_{\beta\alpha}\) angeben läßt, die durch die Koeffizienten \(a_{\alpha\beta}\) jeder Substitution \(A\) der Gruppe befriedigt wird.«

In der vorliegenden Arbeit soll eine wichtige Verallgemeinerung des \textsc{Burnside}schen Satzes mitgeteilt werden:

I. \emph{Es seien}
\[\mathfrak{A},\ \mathfrak{B},\ \mathfrak{C},\ \cdots\]
\emph{\(r\) irreduzible Gruppen linearer Substitutionen, die einer gegebenen Gruppe \(\mathfrak{G}\) homomorph sind, und es mögen dem Element \(R\) von \(\mathfrak{G}\) in den Gruppen \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\cdots\) die Substitutionen}
\[A = (a_{\alpha\beta}), \qquad B = (b_{\gamma\delta}), \qquad C = (c_{\varepsilon\eta}),\ \cdots\]
\emph{entsprechen. Sind dann nicht zwei der Gruppen \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\cdots\) äquivalent, so kann es keine lineare homogene Relation}
\[\sum\limits_{\alpha,\beta} k_{\beta\alpha} a_{\alpha\beta} + \sum\limits_{\gamma,\delta} l_{\delta\gamma} b_{\gamma\delta} + \sum\limits_{\varepsilon,\eta} m_{\eta\varepsilon} c_{\varepsilon\eta} + \cdots = 0\]
\emph{mit konstanten Koeffizienten \(k_{\beta\alpha}\), \(l_{\delta\gamma}\), \(m_{\eta\varepsilon}\), \(\cdots\) geben, die durch die Koeffizienten \(a_{\alpha\beta}\), \(b_{\gamma\delta}\), \(c_{\varepsilon\eta}\), \(\cdots\) von je \(r\) zusammengehörigen Substitutionen \(A\), \(B\), \(C\), \(\cdots\) befriedigt wird.}

\Head{\SecMark{F62-s1}{§ 1}§ 1.}
Der besseren Übersicht wegen soll hier zunächst der Beweis des \textsc{Burnside}schen Satzes in etwas abgeänderter Gestalt mitgeteilt werden.

Besteht für die Koeffizienten \(a_{\alpha\beta}\) jeder Substitution (Matrix) \(A\) der irreduziblen Gruppe \(\mathfrak{G}\) die Relation\FA{q-F62-1-1}
\[\sum\limits_{\alpha,\beta} k_{\beta\alpha} a_{\alpha\beta} = 0, \tag{1.}\]
so bezeichne man die Matrix \((k_{\alpha\beta})\) mit \(K\). Die Gleichung \Go{de-q-F62-1-1}{(1.)} besagt dann, daß die Spur der Matrix \(KA\) gleich Null ist, also wenn man die Spur einer Matrix \(P\) mit \(\chi(P)\) bezeichnet,\FA{q-F62-1-2}
\[\chi(KA) = 0. \tag{2.}\]
Es seien nun unter den verschiedenen Matrizen \(K\), die diesen Bedingungen genügen, im ganzen \(s\) linear unabhängig, etwa \(K_1\), \(K_2\), \(\cdots\), \(K_s\). Dann muß sich jede Matrix \(K\), für welche die Gleichungen \Go{de-q-F62-1-2}{(2.)} bestehen, als lineare homogene Verbindung von \(K_1\), \(K_2\), \(\cdots\), \(K_s\) darstellen lassen. Denkt man sich nun das Element \(A\) von \(\mathfrak{G}\) festgehalten und versteht unter \(A'\) eine beliebige andere Substitution von \(\mathfrak{G}\), so wird, weil \(AA'\) ebenfalls in \(\mathfrak{G}\) enthalten ist, auch
\[\chi(KAA') = 0.\] \NFolio{F62}{211}Daher besitzt die Matrix \(KA\) dieselbe Eigenschaft wie die Matrix \(K\) und muß daher die Form \(\sum\limits_{\sigma=1}^{s} r_\sigma K_\sigma\) besitzen, wo die \(s\) Konstanten \(r_1\), \(r_2\), \(\cdots\) \(r_s\) wegen der Unabhängigkeit der Matrizen \(K_1\), \(K_2\), \(\cdots\) \(K_s\) völlig bestimmte Werte haben. Speziell sei\FA{q-F62-1-3}
\[K_\varrho A = \sum\limits_{\sigma=1}^{s} r_{\varrho\sigma} K_\varrho \qquad (\varrho = 1, 2, \cdots, s).\text{\Sic{f571}} \tag{3.}\]
Setzt man
\[K_\varrho = (k^{(\varrho)}_{\alpha\beta}),\]
so vertreten die \(s\) Gleichungen \Go{de-q-F62-1-3}{(3.)} die \(sn^2\) Gleichungen\FA{q-F62-1-4}
\[\sum\limits_{\gamma=1}^{n} k^{(\varrho)}_{\alpha\gamma} a_{\gamma\beta} = \sum\limits_{\sigma=1}^{s} r_{\varrho\sigma} k^{(\sigma)}_{\alpha\beta}. \tag{4.}\]
Man bezeichne nun die Matrix
\[\left(\begin{array}{cccc} r_{11} & r_{12} & \cdots & r_{1s} \\ r_{21} & r_{22} & \cdots & r_{2s} \\ \dots & \dots & \dots & \dots \\ r_{s1} & r_{s2} & \cdots & r_{ss} \end{array}\right)\]
mit \(R\) und die (rechteckige) Matrix
\[\left(\begin{array}{cccc} k^{(1)}_{\alpha 1} & k^{(1)}_{\alpha 2} & \cdots & k^{(1)}_{\alpha n} \\ k^{(2)}_{\alpha 1} & k^{(2)}_{\alpha 2} & \cdots & k^{(2)}_{\alpha n} \\ \dots & \dots & \dots & \dots \\ k^{(s)}_{\alpha 1} & k^{(s)}_{\alpha 2} & \cdots & k^{(s)}_{\alpha n} \end{array}\right)\]
mit \(P_\alpha\). Dann lassen sich die Gleichungen \Go{de-q-F62-1-4}{(4.)} auch in der Form\FA{q-F62-1-5}
\[P_\alpha A = R P_\alpha \tag{5.}\]
schreiben.

Wir benutzen nun folgenden Hilfssatz (\emph{Neue Begründung der Theorie der Gruppencharaktere}, \Go{de-F62-s2}{§ 2}, Sitzungsberichte 1905, S. 406):

»Bilden die Matrizen \(A\) des Grades \(n\) ein irreduzibles System \(\mathfrak{G}\), und ist \(P\) eine von Null verschiedene Matrix mit \(s\) Zeilen und \(n\) Spalten, welche die Eigenschaft besitzt, daß für jede Matrix \(A\) von \(\mathfrak{G}\)
\[PA = RP\]
wird, wo \(R\) eine gewisse Matrix \(s\)\textsuperscript{ten} Grades ist, so ist entweder das durch die Matrizen \(R\) gebildete System \(\mathfrak{R}\) reduzibel, oder es ist \(P\) eine quadratische Matrix des Grades \(s = n\) von nicht verschwindender Determinante. Dann sind wegen \(R = PAP^{-1}\) die Systeme \(\mathfrak{R}\) und \(\mathfrak{G}\) äquivalent.«

Für den Fall, daß die Matrizen \(R\) sämtlich gleich \(0\) sind, besagt dieser Satz, daß für die Substitutionen \(A\) eines irreduziblen Systems eine Gleichung der Form \(PA = 0\) nicht bestehen kann, ohne daß die Matrix \(P\) gleich \(0\) wird. Ebenso kann auch keine von Null verschiedene Matrix \(P\) existieren, die den Gleichungen \(AP = 0\) genügt.

\NFolio{F62}{212}Es mögen nun zunächst in unserem Fall die Matrizen \(R = (r_{\varrho\sigma})\) eine irreduzible Gruppe \(\mathfrak{R}\) bilden. Da die \(s\) Matrizen \(K_1,\penalty300  K_2,\penalty300  \cdots,\penalty300  K_s\) linear unabhängig sind, so können gewiß nicht alle \(n\) Matrizen \(P_\alpha\) gleich \(0\) sein. Nach unserem Hilfssatz ergibt sich daher aus den Gleichungen \Go{de-q-F62-1-5}{(5.)}, daß \(\mathfrak{R}\) eine der Gruppe \(\mathfrak{G}\) äquivalente Gruppe sein muß.

Bedeuten nun die Größen \(v_{\varrho\sigma}\) irgendwelche \(s^2\) Zahlen, die der Bedingung genügen, daß die Determinante \(|v_{\varrho\sigma}|\) der Matrix \(V = (v_{\varrho\sigma})\) von Null verschieden ist, und setzt man
\[K'_\varrho = \sum\limits_{\sigma = 1}^{s} v_{\varrho\sigma} K_\sigma\]
und
\[R' = VRV^{-1} = (r'_{\varrho\sigma}),\]
so erkennt man sofort, daß
\[K'_{\varrho\sigma} A = \sum\limits_{\sigma = 1}^{s} r'_{\varrho\sigma} K'_\sigma\text{\Sic{f572}}\]
wird. Daher kann in unserer Betrachtung die Gruppe \(R\)\Sic{f573} durch jede ihr äquivalente Gruppe \(\mathfrak{R}'\) ersetzt werden.

Wir können mithin auch annehmen, daß die Gruppe \(\mathfrak{R}\), falls sie irreduzibel ist, mit der ihr äquivalenten Gruppe \(\mathfrak{G}\) übereinstimmt, so daß \(R = A\) wird. Die Gleichungen \Go{de-q-F62-1-5}{(5.)} erhalten dann die einfachere Gestalt
\[P_\alpha A = A P_\alpha,\]
d. h. \(P_\alpha\) wird mit \(A\) vertauschbar. Nun muß jede Matrix \(P\), die mit allen Substitutionen einer irreduziblen Gruppe vertauschbar ist, die Form \(kE\) besitzen, wo \(E\) die Einheitsmatrix und \(k\) eine Konstante bedeutet. Es sei demnach \(P_\alpha = k_\alpha E\); dann wird also
\[k^{(\varrho)}_{\alpha\beta} = k_\alpha e_{\varrho\beta},\]
wo \(e_{\varrho\beta}\) gleich \(1\) oder gleich \(0\) wird, je nachdem \(\varrho = \beta\) oder \(\varrho \neq \beta\) ist. Da nun für jeden Wert von \(\varrho\)
\[\sum\limits_{\alpha, \beta} k^{(\varrho)}_{\beta\alpha} a_{\alpha\beta} = 0\]
sein soll, so erhalten wir die \(n\) Relationen\FA{q-F62-1-6}
\[\sum\limits_{\beta = 1}^{n} a_{\varrho\beta} k_\beta = 0. \tag{6.}\]
Das Bestehen dieser Relationen würde aber erfordern, daß die \(n\) Größen \(k_1,\penalty300  k_2,\penalty300  \cdots k_n\) gleich \(0\) sind. Dann\Sic{f574} bezeichnet man die Matrix
\[\left(\begin{array}{c} k_1 \\ k_2 \\ \dots \\ k_n \end{array}\right)\] \NFolio{F62}{213}mit \(F\), so wird das System der Gleichungen \Go{de-q-F62-1-6}{(6.)} identisch mit der Gleichung \(AF = 0\), und folglich muß nach dem früher Gesagten \(F = 0\) sein.

Es sei nun die Gruppe \(\mathfrak{R}\) reduzibel. Da man \(\mathfrak{R}\) durch jede äquivalente Gruppe ersetzen kann, so können wir ohne Beschränkung der Allgemeinheit annehmen, daß jede der Matrizen \(R\) die Form
\[R = \left(\begin{array}{cc} S & 0 \\ T & U \end{array}\right)\]
hat, wo die Matrizen \(S\) entweder Null sind oder eine irreduzible Gruppe \(\mathfrak{S}\) erzeugen. Ist nun etwa
\[S = \left(\begin{array}{cccc} s_{11} & s_{12} & \cdots & s_{1t} \\ s_{21} & s_{22} & \cdots & s_{2t} \\ \dots & \dots & \dots & \dots \\ s_{t1} & s_{t2} & \cdots & s_{tt} \end{array}\right),\]
so erhalten die \(t\) ersten der Gleichungen \Go{de-q-F62-1-3}{(3.)} die Form
\[K_\varrho A = \sum\limits_{\sigma = 1}^{t} s_{\varrho\sigma} K_\sigma \qquad (\varrho = 1, 2, \cdots, t).\]
Sind nun die Größen \(s_{\varrho\sigma}\) nicht sämtlich gleich \(0\), so schließt man in genau derselben Weise wie in dem zuerst behandelten Falle, wo wir die Gruppe \(\mathfrak{R}\) selbst als irreduzibel voraussetzten, daß die \(t\) Matrizen\FA{q-F62-1-7}
\[K_1, K_2, \cdots, K_t \tag{7.}\]
gleich \(0\) sein müßten. Dasselbe ergibt sich für den Fall, daß alle Größen \(s_{\varrho\sigma}\) verschwinden, direkt aus den Gleichungen
\[K_1 A = 0, \quad K_2 A = 0, \cdots, \quad K_t A = 0.\]
Da nun die Matrizen \Go{de-q-F62-1-7}{(7.)} linear unabhängig sein sollen, so werden wir in jedem der betrachteten Fälle auf einen Widerspruch geführt.

\Head{\SecMark{F62-s2}{§ 2}§ 2.}
Wir wenden uns nun zu dem Beweis unseres Satzes I. Besteht für die Gruppen \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots\) eine Relation\FA{q-F62-2-8}
\[\sum\limits_{\alpha, \beta} k_{\beta\alpha} a_{\alpha\beta} + \sum\limits_{\gamma, \delta} l_{\delta\gamma} b_{\gamma\delta} + \sum\limits_{\varepsilon, \eta} m_{\eta\varepsilon} c_{\varepsilon\eta} + \cdots = 0, \tag{8.}\]
so bezeichne man die Matrizen
\[(k_{\alpha\beta}), \; (l_{\gamma\delta}), \; (m_{\varepsilon\eta}), \cdots\]
mit \(K,\penalty300  L,\penalty300  M,\penalty300  \cdots\). Dann besagt die Gleichung \Go{de-q-F62-2-8}{(8.)}, daß die Summe der Spuren der Matrizen
\[KA, \; LB, \; MC, \cdots\]
gleich Null sein soll,
\[\chi(KA) + \chi(LB) + \chi(MC) + \cdots = 0.\]

\NFolio{F62}{214}Diese Gleichung müßte für jedes System von \(r\) Substitutionen \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) bestehen, die einem Element \(R\) der Gruppe \(\mathfrak{G}\) entsprechen.

Es mögen nun die Gleichungen \Go{de-q-F62-2-8}{(8.)} genau \(s\) linear unabhängige Lösungen
\[k^{(\varrho)}_{\beta\alpha}, \; l^{(\varrho)}_{\delta\gamma}, \; m^{(\varrho)}_{\eta\varepsilon}, \cdots \qquad (\varrho = 1, 2, \cdots s)\]
besitzen. Jede andere Lösung hat dann die Form
\[k_{\beta\alpha} = \sum\limits_{\varrho = 1}^{s} r_\varrho k^{(\varrho)}_{\beta\alpha}, \qquad l_{\delta\gamma} = \sum\limits_{\varrho = 1}^{s} r_\varrho l^{(\varrho)}_{\delta\gamma}, \qquad m_{\eta\varepsilon} = \sum\limits_{\varrho = 1}^{s} r_\varrho m^{(\varrho)}_{\eta\varepsilon}, \cdots.\]

Bezeichnet man die Matrizen
\[(k^{(\varrho)}_{\alpha\beta}), \; (l^{(\varrho)}_{\gamma\delta}), \; (m^{(\varrho)}_{\varepsilon\eta}), \cdots\]
mit \(K_\varrho,\penalty300  L_\varrho,\penalty300  M_\varrho,\penalty300  \cdots\), so wird daher
\[K = \sum\limits_{\varrho = 1}^{s} r_\varrho K_\varrho, \qquad L = \sum\limits_{\varrho = 1}^{s} r_\varrho L_\varrho, \qquad M = \sum\limits_{\varrho = 1}^{s} r_\varrho M_\varrho, \cdots.\]

Ist nun \(R\) ein festes Element und \(R'\) ein beliebiges Element von \(\mathfrak{G}\), dem in den Gruppen \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots\) die Substitutionen \(A',\penalty300  B',\penalty300  C',\penalty300  \cdots\) entsprechen, so entspricht, da ja die Gruppen \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots\) der Gruppe \(\mathfrak{G}\) homomorph sein sollen, dem Element \(RR'\) von \(\mathfrak{G}\) das System der Substitutionen \(AA',\penalty300  BB',\penalty300  CC',\penalty300  \cdots\). Daher muß auch
\[\chi(KAA') + \chi(LBB') + \chi(MCC') + \cdots = 0\]
sein. Hieraus folgt aber, daß die Matrizen
\[KA, \; LB, \; MC, \cdots\]
dieselbe Eigenschaft besitzen wie die Matrizen \(K,\penalty300  L,\penalty300  M,\penalty300  \cdots\) selbst. Daher müssen sich auch \(s^2\) Größen \(r_{\varrho\sigma}\) bestimmen lassen, so daß
\[K_\varrho A = \sum\limits_{\sigma = 1}^{s} r_{\varrho\sigma} K_\sigma, \qquad L_\varrho B = \sum\limits_{\sigma = 1}^{s} r_{\varrho\sigma} L_\sigma, \qquad M_\varrho C = \sum\limits_{\sigma = 1}^{s} r_{\varrho\sigma} M_\sigma, \cdots\]
wird.

Es mögen nun die Matrizen \(R = (r_{\varrho\sigma})\) die Gruppe \(\mathfrak{R}\) erzeugen. Man schließt dann wie in \Go{de-F62-s1}{§ 1}, daß man die Gruppe \(\mathfrak{R}\) durch jede ihr äquivalente Gruppe ersetzen kann, und daß es keine Beschränkung der Allgemeinheit bedeutet, wenn wir \(\mathfrak{R}\) als irreduzibel annehmen.

Aus den Gleichungen
\[K_\varrho A = \sum\limits_{\sigma = 1}^{s} r_{\varrho\sigma} K_\sigma\]
ergibt sich nun in genau derselben Weise wie früher, daß, wenn die Matrizen \(K_1,\penalty300  K_2,\penalty300  \cdots K_s\) nicht sämtlich \(0\) sind, die Gruppe \(\mathfrak{R}\) der Gruppe \(\mathfrak{A}\) äquivalent sein muß. Dasselbe gilt auch für die Gruppen \(\mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots\). Da nun unter den Gruppen \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots\) nicht zwei äquivalent sein sollen, so kann \(\mathfrak{R}\) höchstens einer unter diesen Gruppen äquivalent sein. Es sei dies etwa die Gruppe \(\mathfrak{A}\). Dann muß also
\[L_\varrho = 0, \qquad M_\varrho = 0, \ldots\] \NFolio{F62}{215}sein. Es ergibt sich aber dann, daß die Spur der Matrix \(AK_\varrho\) für jedes Element \(A\) von \(\mathfrak{A}\) gleich \(0\) wird. Da nun \(\mathfrak{A}\) irreduzibel ist, so muß nach dem \textsc{Burnside}schen Satze auch \(K_\varrho = 0\) sein.

\Head{\SecMark{F62-s3}{§ 3}§ 3.}
Der ebenbewiesene Satz I läßt interessante Folgerungen zu. Es ergibt sich zunächst:

II. \emph{Zwei isomorphe irreduzible Gruppen \(\mathfrak{A}\) und \(\mathfrak{B}\) sind stets und nur dann äquivalent, wenn je zwei einander entsprechende Substitutionen \(A\) und \(B\) dieselbe Spur besitzen.}

Denn ist etwa
\[A = (a_{\alpha\beta}) \quad , \qquad B = (b_{\gamma\delta}),\]
so erhält man für die Spuren \(\chi(A)\) und \(\chi(B)\) von \(A\) und \(B\)
\[\chi(A) = \sum\limits_{\alpha} a_{\alpha\alpha} \quad , \qquad \chi(B) = \sum\limits_{\gamma} b_{\gamma\gamma}.\]

Ist daher
\[\chi(A) = \chi(B),\]
so besteht zwischen den Koeffizienten von je zwei einander entsprechenden Substitutionen der beiden Gruppen \(\mathfrak{A}\) und \(\mathfrak{B}\) eine lineare homogene Relation. Dies ist aber nach Satz I nur möglich, wenn \(\mathfrak{A}\) und \(\mathfrak{B}\) äquivalent sind. Ist dies aber der Fall, so besteht bekanntlich stets die Gleichung \(\chi(A) = \chi(B)\).

Diese Betrachtung läßt sich noch verallgemeinern.

Es seien \(\mathfrak{G}\) und \(\mathfrak{H}\) zwei isomorphe Gruppen linearer Substitutionen in \(m\) und \(n\) Variabeln, die in der Beziehung zueinander stehen, daß die Spuren von je zwei einander entsprechenden Substitutionen \(G\) und \(H\) denselben Wert haben.

Man bestimme dann zwei Matrizen \(P\) und \(Q\) der Grade \(m\) und \(n\) von nicht verschwindenden Determinanten derart, daß
\[G' = PGP^{-1} = \left(\begin{array}{cccc} G_{11} & 0 & \cdots & 0 \\ G_{21} & G_{22} & \cdots & 0 \\ \cdot & \cdot & \cdots & \cdot \\ G_{p1} & G_{p2} & \cdots & G_{pp} \end{array}\right), \quad H' = QHQ^{-1} = \left(\begin{array}{cccc} H_{11} & 0 & \cdots & 0 \\ H_{21} & H_{22} & \cdots & 0 \\ \cdot & \cdot & \cdots & \cdot \\ H_{q1} & H_{q2} & \cdots & H_{qq} \end{array}\right)\]
wird, wo die den verschiedenen Substitutionen \(G\) und \(H\) entsprechenden Substitutionen \(G_{\lambda\lambda}\) (bzw. \(H_{\mu\mu}\)) entweder sämtlich \(0\) sind oder aber, wenn dies nicht der Fall ist, eine irreduzible Gruppe erzeugen. Es mögen auf diese Weise der Gruppe \(\mathfrak{G}\) die irreduziblen Gruppen\FA{q-F62-3-9}
\[\mathfrak{G}_1, \mathfrak{G}_2, \cdots, \mathfrak{G}_r, \tag{9.}\]
der Gruppe \(\mathfrak{H}\) die irreduziblen Gruppen\FA{q-F62-3-10}
\[\mathfrak{H}_1, \mathfrak{H}_2, \cdots, \mathfrak{H}_s \tag{10.}\] \NFolio{F62}{216}entsprechen. Die Gruppen \Go{de-q-F62-3-9}{(9.)} und \Go{de-q-F62-3-10}{(10.)} sind dann offenbar der Gruppe \(\mathfrak{G}\) homomorph. Gehört ferner zu \(G'\) die Substitution \(G_\lambda\) der Gruppe \(\mathfrak{G}_\lambda\) und zu \(H'\) die Substitution \(H_\mu\) der Gruppe \(\mathfrak{H}_\mu\), so wird
\[\begin{gathered} \chi(G') = \chi(G) = \sum\limits_{\lambda=1}^{r} \chi(G_\lambda), \\ \chi(H') = \chi(H) = \sum\limits_{\mu=1}^{s} \chi(H_\mu). \end{gathered}\]

Wir behaupten nun, daß \(r = s\) sein muß und daß die Gruppen \Go{de-q-F62-3-10}{(10.)} in einer gewissen Reihenfolge den Gruppen \Go{de-q-F62-3-9}{(9.)} äquivalent sein müssen.

In der Tat seien unter den \(r + s\) Gruppen \Go{de-q-F62-3-9}{(9.)} und \Go{de-q-F62-3-10}{(10.)} im ganzen \(k\) Gruppen.
\[\mathfrak{R}_1, \mathfrak{R}_2, \cdots \mathfrak{R}_k\]
vorhanden, von denen je zwei nicht einander äquivalent sind. Es mögen der Gruppe \(\mathfrak{R}_\varkappa\) unter den Gruppen \Go{de-q-F62-3-9}{(9.)} genau \(p_\varkappa\), unter den Gruppen \Go{de-q-F62-3-10}{(10.)} genau \(q_\varkappa\) äquivalent sein. Entspricht dann dem Element \(G\) der Gruppe \(\mathfrak{G}\) in der ihr homomorphen Gruppe \(\mathfrak{R}_\varkappa\) die Substitution \(R_\varkappa\), so wird
\[\begin{aligned} \chi(G) &= \sum\limits_{\varkappa} p_\varkappa \chi(R_\varkappa) \\ \chi(H) &= \sum\limits_{\varkappa} q_\varkappa \chi(R_\varkappa). \end{aligned}\]
Da nun \(\chi(G) = \chi(H)\) sein soll, so erhalten wir die Relation
\[\sum (p_\varkappa - q_\varkappa) \chi(R_\varkappa) = 0.\]

Wäre nun für einen Index \(\varkappa\) nicht \(p_\varkappa - q_\varkappa = 0\), so würde sich für die Koeffizienten von je \(k\) zusammengehörigen Substitutionen der \(k\) Gruppen \(\mathfrak{R}_1,\penalty300  \mathfrak{R}_2,\penalty300  \cdots \mathfrak{R}_k\) eine Relation ergeben, die nach Satz I nicht bestehen kann. Folglich muß stets \(p_\varkappa = q_\varkappa\) sein, und damit ist unsere Behauptung bewiesen.

Die über die Gruppen \(\mathfrak{G}\) und \(\mathfrak{H}\) gemachten Annahmen treffen jedenfalls zu, wenn \(\mathfrak{H} = \mathfrak{G}\) wird. Es ergibt sich auf diese Weise in etwas allgemeinerer Form der zuerst von Hrn. \textsc{Loewy} (Transactions of the American Mathematical Society, Bd. 4, 1903, S. 44) auf anderem Wege bewiesene Satz:

»Es sei \(\mathfrak{G}\) eine Gruppe linearer Substitutionen und \(\mathfrak{G}'\) eine ihr äquivalente Gruppe, in der die Koeffizientenmatrix jeder Substitution die Form
\[\left(\begin{array}{ccccc} G_{11} & 0 & 0 & \cdots & 0 \\ G_{21} & G_{22} & 0 & \cdots & 0 \\ G_{31} & G_{32} & G_{33} & \cdots & 0 \\ \cdot & \cdot & \cdot & \cdots & \cdot \\ G_{p1} & G_{p2} & G_{p3} & \cdots & G_{pp} \end{array}\right)\]
hat, wo die den verschiedenen Substitutionen von \(\mathfrak{G}'\) entsprechenden Matrizen \(G_{\lambda\lambda}\) (für ein bestimmtes \(\lambda\)) entweder sämtlich \(0\) sind oder \NFolio{F62}{217}eine irreduzible Gruppe erzeugen. Es mögen auf diese Weise zu der Gruppe \(\mathfrak{G}'\) die irreduziblen Gruppen \(\mathfrak{G}_1,\penalty300  \mathfrak{G}_2,\penalty300  \cdots \mathfrak{G}_s\) gehören. Betrachtet man dann zwei äquivalente irreduzible Gruppen als nicht voneinander verschieden, so sind die irreduziblen Gruppen \(\mathfrak{G}_1,\penalty300  \mathfrak{G}_2,\penalty300  \cdots,\penalty300  \mathfrak{G}_s\) abgesehen von der Reihenfolge allein durch die Gruppe \(\mathfrak{G}\) bestimmt und von der Wahl der Gruppe \(\mathfrak{G}'\) unabhängig.«

Die Gruppen \(\mathfrak{G}_1,\penalty300  \mathfrak{G}_2,\penalty300  \cdots,\penalty300  \mathfrak{G}_s\) werden als die \emph{irreduziblen Bestandteile} der Gruppe \(\mathfrak{G}\) bezeichnet.

Läßt sich für die Gruppe \(\mathfrak{G}\) eine ihr äquivalente Gruppe \(\mathfrak{G}'\) so wählen, daß für jede ihrer Substitutionen auch die Matrizen
\[G_{21}, \; G_{31}, \; G_{32}, \; \cdots \; G_{p1}, \; G_{p2}, \; G_{p3}, \; \cdots \; G_{p,p-1}\]
gleich \(0\) werden, so sagt man, \(\mathfrak{G}\) sei eine \emph{vollständig reduzible} Gruppe.

Das von uns gewonnene Resultat läßt sich auch folgendermaßen aussprechen:

III. \emph{Zwei isomorphe Gruppen von linearen Substitutionen in \(m\) und \(n\) Variabeln enthalten stets und nur dann dieselben irreduziblen Bestandteile, wenn je zwei einander entsprechende Substitutionen dieselbe Spur besitzen.}

Ist insbesondere \(m = n\) und sind \(\mathfrak{G}\) und \(\mathfrak{H}\) vollständig reduzible Gruppen, so folgt aus dem Übereinstimmen ihrer irreduziblen Bestandteile auch, daß die beiden Gruppen äquivalent sind. Es ergibt sich daher:

IV. \emph{Zwei vollständig reduzible Gruppen von linearen Substitutionen in \(n\) Variabeln sind stets und nur dann äquivalent, wenn je zwei einander entsprechende Substitutionen dieselbe Spur besitzen.}

\selectlanguage{german}\frenchspacing
\UnitStart{F63}{1}{1906c. Trägheitsgesetz der quadratischen Formen. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1906, pp.~657–663}
\NFolio{F63}{657}\ChapTitle{Über das Trägheitsgesetz der quadratischen Formen. II.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Zur Berechnung der \emph{Signatur} \(S\) einer quadratischen Form \(F = \sum a_{\alpha\beta} x_\alpha x_\beta\) von \(n\) Variabeln \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) hat Hr. \textsc{Gundelfinger} die folgende Regel entwickelt: Sei \(A_0 = 1\) und \(A_\lambda\) die Determinante der Form
\[F_\lambda = \sum\limits_{\alpha, \beta}{}_1^\lambda\, a_{\alpha\beta} x_\alpha x_\beta .\]
Wird der Einfachheit halber angenommen, daß \(A_n = A\) von Null verschieden ist, so kann man die \(n\) Variabeln so anordnen, daß von den \(n+1\) Größen \(A_0, A_1 \cdots A_n\) nicht zwei aufeinander folgende verschwinden. Ist dann \(s_\lambda = +1, -1\) oder \(0\), je nachdem \(A_\lambda\) positiv, negativ oder Null ist, so ist
\[S = \sum\limits_{\alpha}{}_1^n\, s_{\alpha-1} s_\alpha . \tag{1.}\]
Ist \(s_\lambda = 0\), so haben \(s_{\lambda-1}\) und \(s_{\lambda+1}\) entgegengesetzte Vorzeichen. Daher ist auch dann \(s_{\lambda-1} s_\lambda + s_\lambda s_{\lambda+1} = 0\), wenn \(s_\lambda\) für \(A_\lambda = 0\) beliebig anders definiert wird.

In einer Arbeit \emph{Die symmetrischen Zahlensysteme und der Satz von \textsc{Sturm}} im Bulletin international de l'Académie des Sciences de Bohême, 1906, zeigt Hr. \textsc{Petr}, wie man \(S\) berechnen kann, wenn von den Determinanten \(A_1, \cdots A_{n-1}\) beliebig viele verschwinden. Sei \(r_\lambda\) \((\leq \lambda)\) der Rang von \(A_\lambda\), \(r_0 = 0\), \(r_n = n\). Die Hauptunterdeterminanten des Grades \(r_\lambda\) von \(A_\lambda\) können nicht alle verschwinden, und die von Null verschiedenen haben alle dasselbe Vorzeichen \(s_\lambda\) \((s_0 = 1)\). Dann ist\FA{q-F63-0-2}
\[S = \sum\limits_{\gamma}{}_1^n\, s_{\gamma-1} s_\gamma . \tag{2.}\]

Zwischen den Vorzeichen \(s_\lambda\), die Hr. \textsc{Petr} in dieser scharfsinnigen Weise definiert hat, bestehen aber, wie er nicht bemerkt zu haben scheint, einfache Relationen, die es zunächst gestatten, seine Formel erheblich zu vereinfachen. Die Differenz \(r_\lambda - r_{\lambda-1}\) kann nämlich nur einen der Werte 0, 1 oder 2 haben. Ist \(r_\lambda = r_{\lambda-1}\), so ist, wie unmittelbar zu sehen, \(s_\lambda = s_{\lambda-1}\). Ist aber \(r_\lambda = r_{\lambda-1} + 2\), so ist stets \(s_\lambda = -s_{\lambda-1}\). Nur wenn \(r_\lambda = r_{\lambda-1} + 1\) ist, läßt sich zwischen \(s_\lambda\) und \(s_{\lambda-1}\) \NFolio{F63}{658}keine Beziehung angeben. Der Fall, wo \(r_\lambda = r_{\lambda-1}\) ist, kommt ebenso oft vor, wie der, wo \(r_\lambda = r_{\lambda-1} + 2\) ist. Daher heben sich die entsprechenden Glieder der Summe \Go{de-q-F63-0-2}{(2.)} paarweise auf, und es ist
\[S = \sum s_{\alpha-1} s_\alpha \qquad (r_\alpha = r_{\alpha-1} + 1), \tag{3.}\]
wo \(\alpha\) nur die unter den Indizes \(1,\penalty300  2,\penalty300  \cdots r\)\Sic{f575} durchläuft, für welche \(r_\alpha = r_{\alpha-1} + 1\) ist. In dieser reduzierten Gestalt stimmt aber die Formel des Hrn. \textsc{Petr} Glied für Glied mit der des Hrn. \textsc{Gundelfinger} überein, falls man in dieser die Summanden streicht, in denen \(s_\lambda = 0\) ist. Indessen besitzt jede der beiden Auffassungen der Formel ihre besonderen Vorzüge.

Meine Abhandlung \emph{\Go{de-F42}{Über das Trägheitsgesetz der quadratischen Formen}}, Sitzungsberichte 1904\Sic{f576}, von der die vorliegende Arbeit eine Fortsetzung bildet, zitiere ich im folgenden mit \emph{Tr}.

\Head{\SecMark{F63-s1}{§ 1}§ 1.}
Eine reelle quadratische Form \(F = \sum a_{\alpha\beta} x_\alpha x_\beta\) der \(n\) Variabeln \(x_1, \cdots x_n\) läßt sich durch eine reelle orthogonale Substitution auf die Gestalt
\[a_1 y_1^2 + \cdots + a_p y_p^2 - a_{p+1} y_{p+1}^2 - \cdots - a_{p+q} y_{p+q}^2\]
bringen, worin \(a_1,\penalty300  \cdots a_p,\penalty300  a_{p+1},\penalty300  \cdots a_{p+q}\) \emph{positive} \((> 0)\) Größen sind. Dann ist \(p + q = r\) der \emph{Rang} und \(p - q = S\) die \emph{Signatur} von \(F\). Ist \(\varepsilon\) eine unendlich kleine positive Größe, so geht die Form
\[F^+ = F + \varepsilon \sum x_\alpha^2\]
durch dieselbe Substitution in
\[(a_1 + \varepsilon) y_1^2 + \cdots (a_p + \varepsilon) y_p^2 - (a_{p+1} - \varepsilon) y_{p+1}^2 - \cdots - (a_r - \varepsilon) y_r^2 + \varepsilon y_{r+1}^2 + \cdots + \varepsilon y_n^2\text{\Sic{f577}}\]
über, und hat daher die Signatur
\[S^+ = S + (n - r). \tag{1.}\]
Dagegen ist die Signatur der Form
\[F^- = F - \varepsilon \sum x_\alpha^2\]
gleich
\[S^- = S - (n - r). \tag{2.}\]

Sei
\[F_\lambda = \sum\limits_{\alpha, \beta}{}_1^\lambda\, a_{\alpha\beta} x_\alpha x_\beta ,\]
sei \(A_\lambda\) die Determinante von \(F_\lambda\), \(r_\lambda\) der Rang und \(S_\lambda\) die Signatur von \(F_\lambda\). Ist dann
\[F_\lambda^+ = F_\lambda + \varepsilon \sum\limits_{\alpha}{}_1^\lambda\, x_\alpha^2 , \qquad F_\lambda^- = F_\lambda - \varepsilon \sum\limits_{\alpha}{}_1^\lambda\, x_\alpha^2 ,\] \NFolio{F63}{659}so ist
\[S_\lambda^+ = S_\lambda + (\lambda - r_\lambda), \qquad S_\lambda^- = S_\lambda - (\lambda - r_\lambda). \tag{3.}\]
Ist speziell \(r_\lambda = \lambda\), ist also die Determinante \(A_\lambda\) von Null verschieden, so ist
\[S_\lambda^+ = S_\lambda^- = S_\lambda . \tag{4.}\]

Sei \(s_\lambda\) das Vorzeichen der Determinante der Form \(F_\lambda^+\)
\[A_\lambda^+ = \begin{vmatrix} a_{11} + \varepsilon & \cdots & a_{1\lambda} \\ \cdot & \cdots & \cdot \\ a_{\lambda 1} & \cdots & a_{\lambda\lambda} + \varepsilon \end{vmatrix} = \varepsilon^\lambda + c_1 \varepsilon^{\lambda-1} + \cdots + c_\lambda .\]

Ist \(\varrho = r_\lambda\) der Rang von \(A_\lambda\), so ist \(c_\lambda = c_{\lambda-1} = \cdots = c_{\varrho+1} = 0\). Dagegen sind die Hauptunterdeterminanten \(\varrho\)\textsuperscript{ten} Grades von \(A_\lambda\) nicht alle Null (\emph{Tr}. \Go{de-F42-s2}{§ 2}, Satz 3). Ist \(\alpha,\penalty300  \beta,\penalty300  \cdots \vartheta\) ein System von \(\varrho\) verschiedenen der Indizes \(1,\penalty300  2,\penalty300  \cdots n\), und \(\varkappa,\penalty300  \lambda,\penalty300  \cdots \tau\) ein anderes, so setze ich
\[\left| a \begin{matrix} \alpha\beta \cdots \vartheta \\ \varkappa\lambda \cdots \tau \end{matrix} \right| = \begin{vmatrix} a_{\alpha\varkappa} & a_{\alpha\lambda} & \cdots & a_{\alpha\tau} \\ a_{\beta\varkappa} & a_{\beta\lambda} & \cdots & a_{\beta\tau} \\ \cdot & \cdot & \cdots & \cdot \\ a_{\vartheta\varkappa} & a_{\vartheta\lambda} & \cdots & a_{\vartheta\tau} \end{vmatrix} .\]

Dann ist, wenn \(\varrho\) der Rang von \(A_\lambda\) ist,
\[\left| a \begin{matrix} \alpha\beta \cdots \vartheta \\ \alpha\beta \cdots \vartheta \end{matrix} \right| \cdot \left| a \begin{matrix} \varkappa\lambda \cdots \tau \\ \varkappa\lambda \cdots \tau \end{matrix} \right| = \left| a \begin{matrix} \alpha\beta \cdots \vartheta \\ \varkappa\lambda \cdots \tau \end{matrix} \right|^2 ,\]
weil in einer Matrix des Ranges \(\varrho\) die Determinanten \(\varrho\)\textsuperscript{ten} Grades aus \(\varrho\) bestimmten Zeilen den entsprechenden Determinanten aus \(\varrho\) andern Zeilen proportional sind. Mithin haben die von Null verschiedenen Hauptunterdeterminanten \(\varrho\)\textsuperscript{ten} Grades von \(A_\lambda\) alle dasselbe Vorzeichen, ebenso ihre Summe \(c_\varrho\) und folglich auch für ein unendlich kleines \(\varepsilon\) die Funktion
\[c_\varrho \varepsilon^{\lambda-\varrho} + c_{\varrho+1} \varepsilon^{\lambda-\varrho+1} + \cdots + c_1 \varepsilon^{\lambda-1} + \varepsilon^\lambda .\text{\Sic{f578}}\]
Demnach kann \(s_\lambda\) auch als das gemeinsame Vorzeichen aller von Null verschiedenen Hauptunterdeterminanten \(r_\lambda\)\textsuperscript{ten} Grades von \(A_\lambda\) definiert werden (\textsc{Petr}. S. 6).

In derselben Weise erkennt man, daß das Vorzeichen der Determinante der Form \(F_\lambda^-\) gleich \((-1)^{\lambda-\varrho} s_\lambda\) ist.

Unter den Determinanten
\[A_0, A_1, \cdots A_n \tag{5.}\]
seien
\[A_0, A_\alpha, A_\beta, A_\gamma, \cdots A_\varkappa, A_\lambda, \cdots A_\nu\]
von Null verschieden, während alle anderen, z. B. \(A_{\varkappa+1}, \cdots A_{\lambda-1}\) verschwinden. Dann ist\FA{q-F63-1-6}
\[S = S_\alpha + (S_\beta - S_\alpha) + (S_\gamma - S_\beta) + \cdots + (S_\lambda - S_\varkappa) + \cdots + (S_n - S_\nu). \tag{6.}\] \NFolio{F63}{660}Da \(A_\lambda\) von Null verschieden ist, so ist \(S_\lambda^+ = S_\lambda^- = S_\lambda\). Für die Form \(F_\lambda^+\) sind aber die Determinanten \(A_1^+, \cdots A_\lambda^+\) alle von Null verschieden. Daher ist die Signatur von \(F_\lambda^+\) nach \textsc{Jacobi} gleich
\[S_\lambda = S_\lambda^+ = s_0 s_1 + \cdots + s_{\varkappa-1} s_\varkappa + s_\varkappa s_{\varkappa+1} + \cdots + s_{\lambda-1} s_\lambda .\]

Folglich ist\FA{q-F63-1-7}
\[S_\lambda - S_\varkappa = S_\lambda^+ - S_\varkappa^+ = s_\varkappa s_{\varkappa+1} + \cdots + s_{\lambda-1} s_\lambda . \tag{7.}\]

Ebenso ergibt sich
\[S_\lambda - S_\varkappa = S_\lambda^- - S_\varkappa^- = (-1)^{r_{\varkappa+1} - r_\varkappa - 1} s_\varkappa s_{\varkappa+1} + \cdots + (-1)^{r_\lambda - r_{\lambda-1} - 1} s_{\lambda-1} s_\lambda . \tag{8.}\]
Da \(S_\gamma\)\Sic{f579} aus \(S_{\gamma-1}\)\Sic{f580} durch Hinzufügung einer Zeile und einer Spalte entsteht, so kann \(r_\gamma - r_{\gamma-1}\) nur einen der Werte 0, 1 oder 2 haben. Demnach ist\FA{q-F63-1-9}
\[S_\lambda - S_\varkappa = \sum s_{\alpha-1} s_\alpha \qquad (r_\alpha = r_{\alpha-1} + 1), \tag{9.}\]
wo \(\alpha\) nur die unter den Werten \(\varkappa + 1\) bis \(\lambda\) durchläuft, für die \(r_\alpha - r_{\alpha-1}\) ungerade, also gleich 1 ist. Dagegen ist\FA{q-F63-1-10}
\[0 = \sum s_{\beta-1} s_\beta \qquad (r_\beta = r_{\beta-1} \text{ oder } r_{\beta-1} + 2), \tag{10.}\]
wo \(\beta\) nur die unter den Werten \(\varkappa + 1\) bis \(\lambda\) durchläuft, für die \(r_\beta - r_{\beta-1}\) gerade, also gleich 0 oder 2 ist.

Ist \(B\) eine von Null verschiedene Hauptunterdeterminante des Grades \(r_{\beta-1}\) von \(A_{\beta-1}\), und ist \(r_\beta = r_{\beta-1}\), so ist \(B\) auch eine von Null verschiedene Hauptunterdeterminante des Grades \(r_\beta\) von \(A_\beta\). Folglich ist \(s_\beta = s_{\beta-1}\). Ferner ist \(r_\varkappa = \varkappa\) und \(r_\lambda = \lambda\) und mithin
\[(r_{\varkappa+1} - r_\varkappa - 1) + (r_{\varkappa+2} - r_{\varkappa+1} - 1) + \cdots + (r_\lambda - r_{\lambda-1} - 1) = 0 .\]
Ein Glied \(r_\gamma - r_{\gamma-1} - 1\) dieser Summe kann aber nur einen der Werte \(0, +1\) oder \(-1\) haben. Da die Summe verschwindet, so sind ebenso viele ihrer Glieder gleich \(+1\), wie gleich \(-1\). Sind also \(t\) der Differenzen \(r_\gamma - r_{\gamma-1}\) gleich 0, so sind auch \(t\) derselben gleich 2. Die Summe \Go{de-q-F63-1-10}{(10.)} besteht aus \(2t\) Gliedern, deren jedes gleich \(\pm 1\) ist. Für \(t\) derselben ist \(r_\beta = r_{\beta-1}\), also \(s_{\beta-1} s_\beta = +1\). Die Summe kann also nur dann verschwinden, wenn die übrigen \(t\) Glieder, für die \(r_\beta = r_{\beta-1} + 2\) ist, den Wert \(-1\) haben.

\emph{Ist \(r_\beta = r_{\beta-1}\), so ist \(s_\beta = s_{\beta-1}\); ist aber \(r_\beta = r_{\beta-1} + 2\), so ist \(s_\beta = -s_{\beta-1}\).}

Speziell ist \(r_{\varkappa+1} < \varkappa + 1\), also da \(A_\varkappa\) von Null verschieden ist, \(r_{\varkappa+1} = \varkappa = r_\varkappa\). Dagegen ist \(r_{\lambda-1} < \lambda - 1 = r_\lambda - 1\) und \(r_\lambda - r_{\lambda-1} \leq 2\), also \(r_{\lambda-1} = r_\lambda - 2\). Daher ist stets
\[s_{\varkappa+1} = s_\varkappa, \quad s_{\lambda-1} = -s_\lambda; \quad r_{\varkappa+1} = r_\varkappa = \varkappa, \quad r_{\lambda-1} = r_\lambda - 2 = \lambda - 2 . \tag{11.}\]

In der Summe \Go{de-q-F63-1-7}{(7.)} heben sich demnach stets die beiden Glieder \(s_\varkappa s_{\varkappa+1} + s_{\lambda-1} s_\lambda\) auf, und mithin ist\FA{q-F63-1-12}
\[\begin{aligned} S_\lambda - S_\varkappa &= s_{\varkappa+1} s_{\varkappa+2} + s_{\varkappa+2} s_{\varkappa+3} + \cdots + s_{\lambda-3} s_{\lambda-2} + s_{\lambda-2} s_{\lambda-1} \\ &= s_\varkappa \; s_{\varkappa+2} + s_{\varkappa+2} s_{\varkappa+3} + \cdots + s_{\lambda-3} s_{\lambda-2} - s_{\lambda-2} s_\lambda . \end{aligned} \tag{12.}\]

\NFolio{F63}{661}\Head{\SecMark{F63-s2}{§ 2}§ 2.}
Ich betrachte jetzt einige spezielle Fälle. Ist \(\lambda - \varkappa = 2\), so ist \(s_\varkappa = s_{\varkappa+1} = -s_{\varkappa+2}\), also haben, wie bekannt, \(A_\varkappa\) und \(A_{\varkappa+2}\) entgegengesetzte Vorzeichen, und es ist
\[S_\lambda - S_\varkappa = 0 \qquad (\lambda - \varkappa = 2). \tag{1.}\]

Ist \(\lambda - \varkappa = 3\), so ist nach \Go{de-q-F63-1-12}{(12.)}, \Go{de-F63-s1}{§ 1} \(S_\lambda - S_\varkappa = s_{\varkappa+1} s_{\varkappa+2}\), oder weil \(s_{\varkappa+1} = s_\varkappa\) und \(s_{\varkappa+2} = -s_{\varkappa+3}\) ist,
\[S_\lambda - S_\varkappa = -s_\varkappa s_{\varkappa+3} \qquad (\lambda - \varkappa = 3). \tag{2.}\]
Diese Formel habe ich \emph{Tr}. \Go{de-F42-s4}{§ 4} auf einem anderen Wege abgeleitet.

Ist \(\lambda - \varkappa = 4\), so ist nach \Go{de-q-F63-1-12}{(12.)}, \Go{de-F63-s1}{§ 1}
\[S_\lambda - S_\varkappa = s_{\varkappa+2} (s_\varkappa - s_{\varkappa+4}) \qquad (\lambda - \varkappa = 4). \tag{3.}\]
Außer den Vorzeichen \(s_\varkappa\) und \(s_\lambda = s_{\varkappa+4}\) der Determinanten \(A_\varkappa\) und \(A_\lambda\) ist also nur noch das Vorzeichen \(s_{\varkappa+2}\) zu berechnen. Auch das ist unnötig, wenn \(s_\varkappa = s_\lambda\) ist. Dies tritt stets ein, wenn \(r_{\varkappa+2}\), das nur die Werte \(\varkappa\) oder \(\varkappa + 1\) haben kann, gleich \(\varkappa\) ist. Denn dann ist
\[s_\varkappa = s_{\varkappa+1} = s_{\varkappa+2} = -s_{\varkappa+3} = s_{\varkappa+4} .\]

Ist \(\lambda - \varkappa = 5\), so sind 4 Fälle möglich, es kann \(r_{\varkappa+2} = \varkappa\) oder \(\varkappa + 1\), \(r_{\varkappa+3} = \varkappa + 1\) oder \(\varkappa + 2\) sein.

Als den Normalfall betrachte ich den, wo
\[r_\gamma = \gamma - 1 \qquad (\gamma = \varkappa + 1, \cdots \lambda - 1)\]
ist, wo also die Differenzen \(r_\gamma - r_{\gamma-1}\) außer der ersten und der letzten alle gleich 1 sind. Dann läßt sich die Formel \Go{de-q-F63-1-12}{(12.)}, \Go{de-F63-s1}{§ 1}
\[S_\lambda - S_\varkappa = s_\varkappa s_{\varkappa+2} + s_{\varkappa+2} s_{\varkappa+3} - s_{\varkappa+3} s_{\varkappa+5} \qquad (\lambda - \varkappa = 5) \tag{4.}\]
nicht weiter vereinfachen. In jedem der drei andern Fälle aber ergibt sich
\[S_\lambda - S_\varkappa = s_\varkappa s_{\varkappa+5} \qquad (\lambda - \varkappa = 5). \tag{5.}\]

Ist \(\lambda - \varkappa = 6\), so sind 9 Fälle möglich. Die 8 nicht normalen Fälle lassen sich in folgender Art zusammenfassen: Es ist immer
\[S_\lambda - S_\varkappa = s_{\varkappa+2} (s_\varkappa + s_{\varkappa+6}), \qquad (r_{\varkappa+2} = \varkappa + 1), \tag{6.}\]
wenn \(r_{\varkappa+2} = \varkappa + 1\) ist. Ebenso ist
\[S_\lambda - S_\varkappa = s_{\varkappa+3} (s_\varkappa + s_{\varkappa+6}) \qquad (r_{\varkappa+3} = \varkappa + 1) \tag{7.}\]
und
\[S_\lambda - S_\varkappa = -s_{\varkappa+4} (s_\varkappa + s_{\varkappa+6}) \qquad (r_{\varkappa+4} = \varkappa + 3). \tag{8.}\]

Einer dieser drei Fälle tritt stets ein. Ist z. B. gleichzeitig \(r_{\varkappa+2} = \varkappa + 1\), \(r_{\varkappa+3} = \varkappa + 1\), \(r_{\varkappa+4} = \varkappa + 3\), so gilt jede der drei Formeln. Ist \(s_{\varkappa+6} = -s_\varkappa\), so ist (außer in dem normalen Falle) immer \(S_\lambda - S_\varkappa = 0\). \NFolio{F63}{662}Dies tritt stets ein, wenn \(r_{\varkappa+2},\penalty300  r_{\varkappa+3},\penalty300  r_{\varkappa+4}\) die Werte \(\varkappa,\penalty300  \varkappa,\penalty300  \varkappa + 2\) oder \(\varkappa,\penalty300  \varkappa + 2,\penalty300  \varkappa + 2\) haben, wenn also die Differenzen \(r_\gamma - r_{\gamma-1}\) alle gerade sind.

Ist \(\lambda - \varkappa = 7\), so ist \(S_\lambda - S_\varkappa\) in den 10 Fällen, wo nur eine der Differenzen \(r_\gamma - r_{\gamma-1} = 1\) ist, gleich \(-s_\varkappa s_{\varkappa+7}\), in den 10 Fällen, wo drei dieser Differenzen gleich 1 sind, ein dreigliedriger, und in dem normalen Falle ein fünfgliedriger Ausdruck.

Allgemein ist, wenn \(\lambda - \varkappa\) ungerade ist, und von den Differenzen \(s_\gamma - s_{\gamma-1}\)\Sic{f581} nur eine gleich 1 ist,
\[S_\lambda - S_\varkappa = (-1)^{\frac{1}{2}(\lambda - \varkappa - 1)} s_\varkappa s_\lambda , \tag{9.}\]
weil von den \(\lambda - \varkappa - 1\) übrigen Differenzen die Hälfte gleich 2 ist. (Vgl. \emph{Tr}. \Go{de-F43-s8}{§ 8}.) Ist aber \(\lambda - \varkappa\) gerade, und sind nur zwei der Differenzen \(s_\gamma - s_{\gamma-1}\)\Sic{f582} gleich 1, etwa \(s_\alpha - s_{\alpha-1}\)\Sic{f583} und \(s_\beta - s_{\beta-1}\)\Sic{f584}, so ist
\[S_\lambda - S_\varkappa = \pm s_\gamma \left( s_\lambda - (-1)^{\frac{1}{2}(\lambda - \varkappa)} s_\varkappa \right), \tag{10.}\]
wo \(\gamma\) einer der zwischen \(\alpha\) und \(\beta - 1\) liegenden Indizes ist.

Ich habe hier nur ein Glied \(S_\lambda - S_\varkappa\) der Summe \Go{de-q-F63-1-6}{(6.)}, \Go{de-F63-s1}{§ 1} betrachtet. Ist der Rang \(r < n\), so erfordert das letzte Glied \(S_n - S_\nu\) eine etwas abweichende Behandlung, auf die ich hier ihrer geringen praktischen Wichtigkeit halber nicht eingehe.

\Head{\SecMark{F63-s3}{§ 3}§ 4\Sic{f585}.}
Zu den erhaltenen Resultaten kann man auch dadurch gelangen, daß man die Formel des Hrn. \textsc{Petr} direkt in die des Hrn. \textsc{Gundelfinger} überführt. Sei \(B_{r_\gamma}\) eine von Null verschiedene Hauptunterdeterminante des Grades \(r_\gamma\) von \(A_\gamma\). Diese Determinanten kann man für \(\gamma = \varkappa + 1, \cdots \lambda\) so wählen, daß \(B_{r_{\gamma-1}}\) in \(B_{r_\gamma}\) enthalten ist. Ist \(r_\gamma = r_{\gamma-1}\), so kann man \(B_{r_\gamma} = B_{r_{\gamma-1}}\) setzen. Ist \(r_{\gamma-1} = r\) und \(r_\gamma = r + 1\), so ist \(B_{r_{\gamma-1}} = B_r\) eine von Null verschiedene Hauptunterdeterminante von \(A_{\gamma-1}\), also auch von \(A_\gamma\). Nun gilt der Satz (\emph{Tr}. \Go{de-F42-s2}{§ 2}):

\emph{Wenn in einem symmetrischen System die Hauptdeterminante \(r\)\textsuperscript{ten} Grades \(B\) von Null verschieden ist, aber alle Hauptdeterminanten \((r+1)\)\textsuperscript{ten} und \((r+2)\)\textsuperscript{ten} Grades verschwinden, die \(B\) enthalten, so verschwinden alle Determinanten \((r+1)\)\textsuperscript{ten} Grades.}

Die Hauptunterdeterminanten \((r+1)\)\textsuperscript{ten} und \((r+2)\)\textsuperscript{ten} Grades von \(A_\gamma\), die \(B_r\) enthalten, können demnach nicht alle verschwinden, da \(r + 1\) der Rang von \(A_\gamma\) ist. Aus demselben Grunde verschwinden aber alle Unterdeterminanten \((r+2)\)\textsuperscript{ten} Grades von \(A_\gamma\). Daher können die Hauptunterdeterminanten \((r+1)\)\textsuperscript{ten} Grades von \(A_\gamma\), die \(B_r\) enthalten, nicht alle verschwinden. Mithin kann man die Determinante \(B_{r_\gamma} = B_{r+1}\) so wählen, daß sie \(B_{r_{\gamma-1}} = B_r\) enthält.

\NFolio{F63}{663}Sei endlich \(r_{\gamma-1} = r\) und \(r_\gamma = r + 2\). Dann können die Hauptunterdeterminanten \((r+1)\)\textsuperscript{ten} Grades \(B_{r+1}\) und \((r+2)\)\textsuperscript{ten} Grades \(B_{r+2}\) von \(A_\gamma\), die \(B_{r_{\gamma-1}} = B_r\) enthalten, nicht alle verschwinden. Sind also die \(B_{r+1}\) alle Null, so gibt es eine von Null verschiedene Determinante \(B_{r+2} = B_{r_\gamma}\). Ist aber ein \(B_{r+1}\) von Null verschieden, so ergibt sich, wie im vorigen Falle, daß eine Determinante \(B_{r+2}\), die \(B_{r+1}\) enthält, von Null verschieden ist, weil \(r + 2\) der Rang von \(A_\gamma\) ist und folglich alle \(B_{r+3}\) verschwinden. Dann ist \(B_r = B_{r_{\gamma-1}}\) in \(B_{r+1}\), also auch in \(B_{r+2} = B_{r_\gamma}\) enthalten.

Demnach kann man der Reihe nach die Determinanten\FA{q-F63-3-1}
\[B_{r_\varkappa} = A_\varkappa , \quad B_{r_{\varkappa+1}} = A_\varkappa , \quad B_{r_{\varkappa+2}} , \cdots \quad B_{r_{\lambda-1}} , \quad B_{r_\lambda} = A_\lambda \tag{1.}\]
so bestimmen, daß jede die vorhergehenden enthält.

Nun ist \(s_\beta\) das Vorzeichen von \(B_{r_\beta}\). Ist also \(r_\beta = r_{\beta-1}\), so ist \(B_{r_\beta} = B_{r_{\beta-1}}\), also \(s_\beta = s_{\beta-1}\). Ist aber \(r_{\beta-1} = r\) und \(r_\beta = r + 2\), so sei \(B_r = B\) und \(B_{r+2} = D\). Dann muß \(D\) die \(\beta\)\textsuperscript{te} Zeile von \(A_\beta\) enthalten. Denn sonst wäre \(D = 0\) als Unterdeterminante \((r+2)\)\textsuperscript{ten} Grades von \(A_{\beta-1}\). Sei
\[B = \left| a \begin{matrix} \xi, \cdots \sigma \\ \xi, \cdots \sigma \end{matrix} \right| , \quad D = \left| a \begin{matrix} \xi, \cdots \sigma, \tau, \beta \\ \xi, \cdots \sigma, \tau, \beta \end{matrix} \right|\]
und
\[C = \left| a \begin{matrix} \xi \cdots \sigma, \tau \\ \xi \cdots \sigma, \tau \end{matrix} \right| , \quad C' = \left| a \begin{matrix} \xi \cdots \sigma \beta \\ \xi \cdots \sigma \tau \end{matrix} \right| , \quad C'' = \left| a \begin{matrix} \xi, \cdots \sigma, \beta \\ \xi, \cdots \sigma, \beta \end{matrix} \right| .\]
Dann ist \(BD = CC'' - C'^2\).

Als Unterdeterminante \((r+1)\)\textsuperscript{ten} Grades von \(A_{\beta-1}\) ist \(C = 0\). Daher haben \(B\) und \(D\) entgegengesetzte Vorzeichen, und mithin ist \(s_\beta = -s_{\beta-1}\).

In der Reihe \Go{de-q-F63-3-1}{(1.)} kommt es \(t\) mal vor, daß zwei aufeinander folgende Determinanten gleich sind. Läßt man von einem solchen Paar immer die eine weg, so hat man \(t\) Determinanten gestrichen. Ebenso kommt es \(t\) mal vor, daß die Grade zweier aufeinander folgender Determinanten \(B_{r_{\beta-1}} = B_r = B\) und \(B_{r_\beta} = B_{r+2} = D\) sich um 2 unterscheiden. Schiebt man zwischen diese \(C = B_{r+1} = 0\) ein, so hat man ebenso viele Determinanten eingefügt wie weggelassen.

Auf diese Weise führt man aber die Reihe der Determinanten, mittels deren Hr. \textsc{Petr} die Zeichen \(s_\gamma\) definiert, in die Reihe derer über, die Hr. \textsc{Gundelfinger} zu diesem Zweck benutzt. Läßt man also in dessen Formel \(s_{\lambda-1} s_\lambda + s_\lambda s_{\lambda+1}\) weg, falls \(A_\lambda = 0\) ist, so stimmt sie Glied für Glied mit der Formel \Go{de-q-F63-1-9}{(9.)} \Go{de-F63-s1}{§ 1} überein.

\selectlanguage{german}\frenchspacing
\UnitStart{F64}{1}{1907. Ein Fundamentalsatz der Gruppentheorie. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1907, pp.~428–437}
\NFolio{F64}{428}\ChapTitle{Über einen Fundamentalsatz der Gruppentheorie. II.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Im ersten Teile dieser Arbeit (Sitzungsberichte 1903) habe ich unter verschiedenen Formen den folgenden Satz abgeleitet:

\emph{Die Anzahl der Elemente einer Gruppe, die der Gleichung \(X^n = A\) genügen, ist durch den größten gemeinsamen Divisor von \(n\) und \(g\) teilbar, wenn \(g\) die Anzahl der mit \(A\) vertauschbaren Elemente der Gruppe ist.}

Dieser Satz läßt sich dahin verallgemeinern, daß an die Stelle der Anzahl dieser Elemente \(X = R\) die Summe \(\sum \chi(R)\) tritt, wo \(\chi\) irgendein Charakter der Gruppe \(\mathfrak{H}\) ist. Daraus ergibt sich dann das obige Theorem, indem man für \(\chi\) den Hauptcharakter wählt, der für jedes Element \(R\) den Wert \(1\) hat.

Es ist mir nicht gelungen, diesen allgemeineren Satz mit denselben einfachen Mitteln zu beweisen, wie den vorher behandelten speziellen Fall. Ich muß dazu Überlegungen zu Hilfe nehmen, wie sie Hr. \textsc{Blichfeldt} (\emph{Transactions of the American Math. Soc. 1904, p. 465}) zum Beweise des speziellen Satzes benutzt hat.

Das Wort \emph{Charakter} kann hier im weitesten Sinne genommen werden. Denn wenn der Satz für jeden \emph{einfachen} Charakter gilt, so gilt er auch für jede lineare Verbindung \(\chi\) dieser Charaktere, deren Koeffizienten \emph{positive} oder auch \emph{negative} ganze Zahlen sind. Im ersteren Falle nenne ich \(\chi\) einen \emph{zusammengesetzten} Charakter, im anderen einen Charakter \emph{im weitesten Sinne} oder auch einen \emph{uneigentlichen} Charakter.

Ist \(A = E\) das Hauptelement, so läßt sich der neue Satz auch auf die folgende bequeme Form bringen:

\emph{Ist \(n\) ein Divisor der Ordnung \(h\) einer Gruppe \(\mathfrak{H}\), und setzt man \(\vartheta(R) = \frac{h}{n}\), wenn \(R^n = E\) ist, aber \(\vartheta(R) = 0\), wenn nicht \(R^n = E\) ist, so ist \(\vartheta(R)\) ein (uneigentlicher) Charakter von \(\mathfrak{H}\).}

\Head{\SecMark{F64-s5}{§ 5}§ 5.}
In einer endlichen Gruppe \(\mathfrak{H}\) der Ordnung \(h\) sei \(R\) ein Element der Ordnung \(r\). Bei der normalen Darstellung der Gruppe durch Substitutionen von \(h\) Symbolen erscheint \(R\) als eine Permutation, die in \NFolio{F64}{429}\(\frac{h}{r}\) Zyklen von je \(r\) Symbolen zerfällt. Die charakteristische Funktion dieser Substitution ist \((1-x^r)^{\frac{h}{r}}\). Denn die \(r\) charakteristischen Wurzeln einer zyklischen Substitution von \(r\) Symbolen sind die Wurzeln der Gleichung \(x^r = 1\). Entwickelt man daher \((1-x^r)^{\frac{h}{r}}\) nach Potenzen von \(x\), so ist für jedes \(n\) der Koeffizient von \((-x)^n\) ein (zusammengesetzter) reeller Charakter von \(\mathfrak{H}\), d. h. ein Ausdruck von der Form \(\vartheta(R) = \vartheta(R^{-1}) = \sum c_\varkappa \chi^{(\varkappa)}(R) = \sum c_\varkappa \chi^{(\varkappa)}(R^{-1})\), wo \(c_\varkappa\) \((\varkappa = 0,\penalty300  1,\penalty300  \cdots k-1)\) eine positive ganze Zahl ist. (\emph{Über die Komposition der Charaktere einer Gruppe, \Go{de-F95-s2}{§ 2}; Sitzungsberichte 1899, S. 334.}) Ist also \(\chi(R)\) irgendeiner der \(k\) einfachen Charaktere, so ist \(\sum\limits_{R} \chi(R)\vartheta(R) = \sum\limits_{\varkappa} c_\varkappa \left(\sum\limits_{R} \chi^{(\varkappa)}(R^{-1})\chi(R)\right) = ch\), wo die positive ganze Zahl \(c\) angibt, wie oft der Charakter \(\chi(R)\) in \(\vartheta(R)\) auftritt. Folglich ist
\[\sum\limits_{R} \chi(R)(1-x^r)^{\frac{h}{r}} = h\Phi(x). \tag{1.}\]

Hier ist \(\Phi(x)\) eine ganze Funktion \(h\)\textsuperscript{ten} Grades von \(x\), worin der Koeffizient von \((-x)^n\) eine (positive) ganze Zahl ist. Ist \(\chi(R)\) nicht der Hauptcharakter, so ist \(\Phi(0) = 0\). Ferner kommt die erste Potenz von \(x\) nur in dem Gliede vor, worin \(r = 1\) ist, und hat daher in \(\Phi(x)\) den Koeffizienten \(-\chi(E) = -f\).

Ist \(r\) ein bestimmter Divisor von \(h\), so ist in der obigen Summe \((1-x^r)^{\frac{h}{r}}\) mit
\[\sum \chi(R) = b_r\]
multipliziert, wo \(R\) die Elemente von \(\mathfrak{H}\) durchläuft, deren Ordnung gleich \(r\) ist. Enthält \(\mathfrak{H}\) kein solches Element, so ist \(b_r = 0\) zu setzen. Dann ist
\[h\Phi(x) = \sum\limits_{r} b_r(1-x^r)^{\frac{h}{r}}, \tag{2.}\]
wo \(r\) die Divisoren von \(h\) durchläuft.

Zunächst betrachte ich einen speziellen Fall: Sei \(\mathfrak{H}\) eine zyklische Gruppe der Ordnung \(m\), gebildet von den Potenzen des Elementes \(A\). Dann ist \(\chi(A)\) eine \(m\)\textsuperscript{te} Einheitswurzel \(\varrho\), und wenn \(R = A^n\) ist, so ist \(\chi(R) = \varrho^n\). Bezeichnet man die Funktion \(\Phi(x)\) für diesen Fall mit \(\Phi_m(x)\), so ist\FA{q-F64-5-3}
\[m\Phi_m(x) = \sum \mu_d(1-x^d)^{\frac{m}{d}}. \tag{3.}\]
Hier durchläuft \(d\) die Divisoren von \(m\), und \(\mu_d\) ist die oben mit \(b_d\) bezeichnete Größe. Ist \(\varrho\) von \(1\) verschieden, so ist das konstante Glied dieser Funktion\FA{q-F64-5-4}
\[\sum\limits_{d} \mu_d = 0. \tag{4.}\] \NFolio{F64}{430}Braucht man die Formel \Go{de-q-F64-5-3}{(3.)} für verschiedene Werte von \(m\), so ist zu bedenken, daß \(\mu_d\) nicht nur von \(d\), sondern auch von \(m\) und von \(\varrho\) abhängt. Wählt man aber für \(\varrho\) eine \emph{primitive} \(m\)\textsuperscript{te} Wurzel der Einheit, so ist \(\mu_d\) die Summe der primitiven \(d\)\textsuperscript{ten} Wurzeln der Einheit, also von \(m\) (und von \(\varrho\)) unabhängig. Daher gilt dann die Formel \Go{de-q-F64-5-4}{(4.)} für alle Werte von \(m\), außer für \(m = 1\), wo \(\Phi_1(x) = 1-x\) und \(\mu_1 = 1\) ist. Indem man darin der Reihe nach \(m = 1,\penalty300  2,\penalty300  3,\penalty300  \cdots\) setzt, kann man daraus die Größen \(\mu_1,\penalty300  \mu_2,\penalty300  \mu_3,\penalty300  \cdots\) sukzessive berechnen.

Versteht man also unter \(\varrho\) eine primitive \(m\)\textsuperscript{te} Wurzel der Einheit, so ist \(\Phi_m(x)\) nur von \(m\), aber nicht von der Wahl von \(\varrho\) abhängig. Der Koeffizient von \(x\) in \(\Phi_m(x)\) ist \(-f = -1\).

Demnach ist, wenn \(d\) ein bestimmter Divisor von \(m\) ist,
\[d\Phi_d(x) = \sum \mu_r(1-x^r)^s,\]
die Summe erstreckt sich über alle Lösungen der Gleichung \(d = rs\). Durchläuft daher \(d\) alle Divisoren von \(m\), so ist
\[\sum d\Phi_d(x^{\frac{m}{d}}) = \sum \mu_r(1-x^{\frac{m}{s}})^s.\]
Hier durchlaufen \(r\) und \(s\) alle Paare von Zahlen, deren Produkt \(rs\) in \(m\) aufgeht. Für ein bestimmtes \(s\) durchläuft folglich \(r\) die Divisoren von \(\frac{m}{s}\), und mithin ist \(\sum \mu_r = 0\), außer wenn \(\frac{m}{s} = 1\) ist. Demnach ist
\[\sum\limits_{d} d\Phi_d(x^{\frac{m}{d}}) = (1-x)^m; \tag{5.}\]
wo \(d\) die Divisoren von \(m\) durchläuft.

Ich kehre nun zu der allgemeinen Untersuchung zurück. Wie eben gezeigt, ist
\[(1-x^r)^{\frac{h}{r}} = \sum\limits_{t} t\Phi_t(x^{\frac{h}{t}}),\]
wo \(t\) die Divisoren von \(\frac{h}{r} = st\) durchläuft, und mithin
\[h\Phi(x) = \sum\limits_{r} b_r(1-x^r)^{\frac{h}{r}} = \sum\limits_{r,t} b_r t\Phi_t(x^{\frac{h}{t}}) = \sum\limits_{r,s} b_r \frac{h}{rs} \Phi_{\frac{h}{rs}}(x^{rs}),\]
wo \(r\) und \(s\) alle Paare von Zahlen durchlaufen, deren Produkt \(rs = n\) in \(h\) aufgeht, oder
\[h\Phi(x) = \sum\limits_{r,n} b_r \frac{h}{n} \Phi_{\frac{h}{n}}(x^n),\]
wo \(n\) die Divisoren von \(h\), und \(r\) die von \(n\) durchläuft. Setzt man also
\[\sum\limits_{r} b_r = na_n,\]
wo \(r\) die Divisoren von \(n\) durchläuft, so ist\FA{q-F64-5-6}
\[\Phi(x) = \sum\limits_{n} a_n \Phi_{\frac{h}{n}}(x^n). \tag{6.}\] \NFolio{F64}{431}Hier durchläuft \(n\) die Divisoren von \(h\), und es ist
\[na_n = \sum \chi(R) \qquad (R^n = E), \tag{7.}\]
wo \(R\) alle Elemente von \(\mathfrak{H}\) durchläuft, deren Ordnung \(r\) in \(n\) aufgeht, oder die der Gleichung \(R^n = E\) genügen.

Entwickelt man die Summe \Go{de-q-F64-5-6}{(6.)} nach Potenzen von \(x\), so sind alle Koeffizienten ganze Zahlen. Daraus ist leicht zu schließen, daß auch die Größen \(a_n\) alle rationale ganze Zahlen sind. Denn zunächst ist \(a_1 = f\), \(a_h = 0\), außer für den Hauptcharakter, wo \(a_h = 1\) ist. Seien
\[1, \cdots l, m, \cdots p, \cdots s, h\]
die Divisoren von \(h\), der Größe nach geordnet. Angenommen, für \(n = 1, \cdots l\) sei schon bewiesen, daß \(a_n\) ganz ist. Streicht man dann in jener Summe die Glieder, die den Werten \(n = 1, \cdots l\) und dem Werte \(n = h\) entsprechen, so hat auch die übrigbleibende Summe
\[a_m \Phi_{\frac{h}{m}}(x^m) + \cdots + a_p \Phi_{\frac{h}{p}}(x^p) + \cdots + a_s \Phi_{\frac{h}{s}}(x^s)\]
die Eigenschaft, daß in ihrer Entwicklung nach Potenzen von \(x\) alle Koeffizienten ganze Zahlen sind. Die Potenz \(x^m\) kommt nur im ersten Gliede vor und hat den Koeffizienten \(-a_m\). Folglich ist \(a_m\) eine ganze Zahl.

\emph{Ist \(\chi(R)\) ein Charakter einer Gruppe \(\mathfrak{H}\) der Ordnung \(h\), ist \(n\) ein Divisor von \(h\), und durchläuft \(R\) die Elemente von \(\mathfrak{H}\), die der Gleichung \(R^n = E\) genügen, so ist \(\sum \chi(R)\) eine durch \(n\) teilbare rationale ganze Zahl.}

Wählt man für \(\chi\) den Charakter \(\chi^{(\varkappa)}\), so möge die (positive oder negative) ganze Zahl \(a_n\) mit \(a_n^{(\varkappa)}\) bezeichnet werden. Dann ist
\[na_n^{(\varkappa)} = \sum\limits_{R} \chi^{(\varkappa)}(R) \qquad (R^n = E).\]
Sei \(\varepsilon(E) = 1\), aber \(\varepsilon(R) = 0\), falls \(R\) von \(E\) verschieden ist. Dann kann man auch schreiben
\[na_n^{(\varkappa)} = \sum\limits_{R} \varepsilon(R^n)\chi^{(\varkappa)}(R) \qquad (\varkappa = 0, 1, \cdots k-1),\]
wo \(R\) alle \(h\) Elemente von \(\mathfrak{H}\) durchläuft. Mit Hilfe der zwischen den Werten der \(k\) Charaktere bestehenden bilinearen Relationen kann man diese Gleichungen auflösen, und erhält
\[\frac{h}{n} \varepsilon(R^n) = \sum\limits_{\varkappa} a_n^{(\varkappa)} \chi^{(\varkappa)}(R). \tag{8.}\]

\emph{Ist \(n\) ein Divisor von \(h\), so ist \(\frac{h}{n} \varepsilon(R^n)\) ein (uneigentlicher) Charakter von \(\mathfrak{H}\).}

Oder:

\NFolio{F64}{432}\emph{Ist \(n\) ein Divisor von \(h\), so erhält man einen uneigentlichen Charakter \(\vartheta(R)\) von \(\mathfrak{H}\), indem man, falls \(R^n = E\) ist, \(\vartheta(R) = \frac{h}{n}\), für alle anderen Elemente aber \(\vartheta(R) = 0\) setzt.}

\Head{\SecMark{F64-s6}{§ 6}§ 6.}
In der obigen Herleitung habe ich die Anwendung arithmetischer Hilfsmittel vermieden und die benutzten Hilfssätze durch gruppentheoretische Betrachtungen erhalten. Sonst kann man den Beweis mit Hilfe des bekannten Satzes führen:

Sei \(\varphi(m)\) eine für jeden Wert der positiven ganzen Zahl \(m\) eindeutig definierte Funktion, und sei\FA{q-F64-6-1}
\[f(m) = \sum \varphi(d), \tag{1.}\]
wo \(d\) alle Divisoren von \(m\) durchläuft. Dann ist umgekehrt\FA{q-F64-6-2}
\[\varphi(m) = \sum \mu_d f\left(\frac{m}{d}\right). \tag{2.}\]
Die hier auftretenden Zahlen \(\mu_k\) nennt man die \emph{\textsc{Möbius}schen Koeffizienten.} Ist \(k\) durch ein Quadrat \((> 1)\) teilbar, so ist \(\mu_k = 0\), ist aber \(k\) ein Produkt von \(\varkappa\) verschiedenen Primfaktoren, so ist \(\mu_k = (-1)^{\varkappa}\).

Umgekehrt folgt aus der Gleichung \Go{de-q-F64-6-2}{(2.)} die Relation \Go{de-q-F64-6-1}{(1.)}. Ist z. B. \(f(1) = 1\), aber \(f(m) = 0\), wenn \(m > 1\) ist, so ist \(\varphi(m) = \mu_m\). Da \(f(m)\) die Summe der \(m\)\textsuperscript{ten} Wurzeln der Einheit ist, so ist demnach \(\mu_m\) die Summe der primitiven \(m\)\textsuperscript{ten} Wurzeln der Einheit, und es ist
\[\sum \mu_d = 0, \tag{3.}\]
falls \(d\) die Divisoren einer Zahl \(m > 1\) durchläuft, aber \(\mu_1 = 1\).

Um eine andere Anwendung der obigen Formeln zu machen, sei\FA{q-F64-6-4}
\[m\,\Phi_m(x) = \sum\limits_{d} \mu_d (1-x^d)^{\frac{m}{d}}. \tag{4.}\]
Setzt man
\[\varphi(m) = m\,\Phi_m(x^{\frac{1}{m}}), \qquad f(m) = (1-x^{\frac{1}{m}})^m,\]
so besteht die Relation \Go{de-q-F64-6-2}{(2.)}, und mithin auch \Go{de-q-F64-6-1}{(1.)}. Daher ist\FA{q-F64-6-5}
\[(1-x)^m = \sum\limits_{d} d\,\Phi_d(x^{\frac{m}{d}}). \tag{5.}\]
Es ist \(\Phi_1(x) = 1-x\), ist aber \(m > 1\), so ist in \(\Phi_m(x)\) das konstante Glied \(0\), und der Koeffizient von \(x\) gleich \(-1\). Daß auch alle anderen Koeffizienten ganze Zahlen sind, kann man so einsehen:

Sei \(p^n\) die höchste in \(m\) aufgehende Potenz der Primzahl \(p\). In der Entwicklung der Summe \Go{de-q-F64-6-4}{(4.)} nach Potenzen von \(x\) sind dann alle Koeffizienten durch \(p^n\) teilbar. Denn die Summe besteht aus Paaren von Gliedern der Form\NFolio{F64}{433}
\[\pm\left[(1-x^r)^{p^n q} - (1-x^{pr})^{p^{n-1} q}\right],\]
wo \(m = p^n q r\) ist. Nun ist
\[(1-x^r)^p \equiv 1-x^{pr} \pmod{p}\]
und folglich
\[(1-x^r)^{p^n q} \equiv (1-x^{pr})^{p^{n-1} q} \pmod{p^n}.\]

Der Gleichung \Go{de-q-F64-6-5}{(5.)} zufolge ist
\[(1-x^r)^{\frac{h}{r}} = \sum\limits_{s} \frac{h}{rs} \Phi_{\frac{h}{sr}}(x^{rs}),\]
wo \(s\) die Divisoren von \(\frac{h}{r}\) durchläuft. Dafür kann man auch schreiben\FA{q-F64-6-6}
\[(1-x^r)^{\frac{h}{r}} = \sum\limits_{n} \frac{h}{n}\,\varepsilon(R^n)\,\Phi_{\frac{h}{n}}(x^n), \tag{6.}\]
wo \(n\) die Divisoren von \(h\) durchläuft, und \(R\) ein Element der Ordnung \(r\) bedeutet. Denn \(\varepsilon(R^n)\) ist nur dann von Null verschieden, wenn \(n = rs\) durch \(r\) teilbar ist. Da in der Entwicklung von \((1-x^r)^{\frac{h}{r}}\) nach Potenzen von \(x\) jeder Koeffizient ein Charakter der Gruppe \(\mathfrak{H}\) ist, so folgt aus dieser Gleichung, daß auch \(\frac{h}{n}\,\varepsilon(R^n)\) ein Charakter von \(\mathfrak{H}\) ist. Denn für \(n = 1\) ist \(h\,\varepsilon(R)\) ein Charakter, welcher der regulären Darstellung der Gruppe (durch Permutationen von \(h\) Symbolen) entspricht,
\[h\,\varepsilon(R) = \sum\limits_{\varkappa} f_{\varkappa}\chi^{(\varkappa)}(R). \tag{7.}\]
Für \(n = h\) ist \(\frac{h}{n}\,\varepsilon(R^n)\) der Hauptcharakter. Seien
\[1, \cdots l, m, \cdots p, \cdots s, h\]
die Divisoren von \(h\), und sei für \(n = 1, \cdots l\) bewiesen, daß \(\frac{h}{r}\,\varepsilon(R^n)\)\Sic{f586} ein Charakter ist. Nimmt man dann in der Gleichung \Go{de-q-F64-6-6}{(6.)} die Glieder, die den Werten \(n = h\) und \(n = 1, \cdots l\) entsprechen, auf die linke Seite, so ist in dem übrigbleibenden Ausdruck der Koeffizient von \(-x^m\) gleich \(\frac{h}{m}\,\varepsilon(R^m)\), und folglich ist dies ein Charakter von \(\mathfrak{H}\).

Sei für einen bestimmten Divisor \(n\) von \(h\)\FA{q-F64-6-8}
\[\frac{h}{n}\,\varepsilon(R^n) = \sum\limits_{\varkappa} a_{\varkappa}\chi^{(\varkappa)}(R), \tag{8.}\]
dann ist umgekehrt
\[\sum\limits_{R} \frac{h}{n}\,\varepsilon(R^n)\,\chi^{(\varkappa)}(R^{-1}) = h a_{\varkappa}\]
oder
\[\sum\limits_{R} \varepsilon(R^n)\,\chi^{(\varkappa)}(R) = n a_{\varkappa}\] \NFolio{F64}{434}oder in anderer Schreibweise
\[n a_{\varkappa} = \sum\limits_{R} \chi^{(\varkappa)}(R) \qquad (R^n = E),\]
wo die Summe über die Lösungen der Gleichung \(R^n = E\) zu erstrecken ist. Ist \(\chi^{(0)}\) der Hauptcharakter, so ist demnach \(n a_0\) die Anzahl der Lösungen der Gleichung \(R^n = E\).

Die Zahlen \(a_{\varkappa}\) gehören zu einem bestimmten Divisor \(n\) von \(h\). Entsprechen dem Divisor \(n'\) die Zahlen \(a'_{\varkappa}\) und dem Divisor \(n''\) die Zahlen \(a''_{\varkappa}\), so ist
\[\frac{h}{n'}\,\varepsilon(R^{n'}) = \sum\limits_{\varkappa} a'_{\varkappa}\chi^{(\varkappa)}(R^{-1}), \qquad \frac{h}{n''}\,\varepsilon(R^{n''}) = \sum\limits_{\lambda} a''_{\lambda}\chi^{(\lambda)}(R)\]
und mithin
\[\frac{h^2}{n'n''}\,\varepsilon(R^{n'})\,\varepsilon(R^{n''}) = \sum\limits_{\varkappa,\lambda} a'_{\varkappa}a''_{\lambda}\chi^{(\varkappa)}(R^{-1})\chi^{(\lambda)}(R).\]
Nun ist
\[\sum\limits_{R} \chi^{(\varkappa)}(R^{-1})\chi^{(\lambda)}(R) = 0,\]
außer für \(\varkappa = \lambda\), wo diese Summe gleich \(h\) ist. Folglich ist
\[\frac{h}{n'n''} \sum\limits_{R} \varepsilon(R^{n'})\,\varepsilon(R^{n''}) = \sum\limits_{\varkappa} a'_{\varkappa}a''_{\varkappa}.\]

Die Summe links ist gleich der Anzahl der Elemente \(R\), die gleichzeitig den Gleichungen \(R^{n'} = E\) und \(R^{n''} = E\) genügen, also der Gleichung \(R^n = E\), wo \(n\) der größte gemeinsame Divisor von \(n'\) und \(n''\) ist.

Ist also \(m = \frac{n'n''}{n}\) das kleinste gemeinschaftliche Vielfache von \(n'\) und \(n''\), so ist
\[\frac{h}{m} a_0 = \sum\limits_{\varkappa} a'_{\varkappa}a''_{\varkappa} \tag{9.}\]
und speziell
\[\frac{h}{n} a_0 = \sum\limits_{\varkappa} a_{\varkappa}^2. \tag{10.}\]

Die notwendige und hinreichende Bedingung dafür, daß die \(n a_0\) Lösungen der Gleichung \(R^n = E\) eine Gruppe bilden, besteht darin, daß der Charakter \Go{de-q-F64-6-8}{(8.)} ein \emph{eigentlicher} ist, daß also die Zahlen \(a_{\varkappa}\) sämtlich positiv sind. Dann ist entweder \(a_{\varkappa} = 0\) oder \(a_{\varkappa} = a_0 f_{\varkappa}\).

\Head{\SecMark{F64-s7}{§ 7}§ 7.}
In ähnlicher Weise lassen sich die übrigen Sätze verallgemeinern, die ich im ersten Teile dieser Arbeit entwickelt habe:

\emph{Ist \(h\) die Ordnung und \(\chi\) ein Charakter einer Gruppe \(\mathfrak{H}\), worin die Elemente \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) ein invariantes System bilden, und durchläuft \(R\) die Elemente von \(\mathfrak{H}\), die einer der Gleichungen \(R^n = A\) oder \(B\) oder \(C \cdots\)} \NFolio{F64}{435}\emph{genügen, so ist \(\sum \chi(R)\) eine ganze algebraische Zahl, die durch den größten gemeinsamen Divisor von \(n\) und \(h\) teilbar ist.}

Genau wie in \Go{de-F58-s4}{§ 4} erkennt man, daß es genügt, den Satz für den Fall zu beweisen, wo \(n = p^{\nu}\) eine Potenz einer Primzahl \(p\) ist. Der invariante Komplex möge zunächst nur aus einem invarianten Elemente \(A\) der Ordnung \(k\) bestehen.

Für \(A = E\) ist der Satz oben bewiesen. Ist \(k\) nicht durch \(p\) teilbar, also \(n = p^{\nu}\) zu \(k\) teilerfremd, so sei \(mn \equiv 1 \;\mathrm{mod.}\;k\). Ist dann \(B = A^m\), so ist \(B^n = A\). Als Potenz von \(A\) ist \(B\) ein invariantes Element von \(\mathfrak{H}\). Ist also \(R^n = A\) und \(R = BS\), so ist \(S^n = E\) und umgekehrt. Daher ist \(\sum \chi(S)\) durch den größten gemeinsamen Divisor \(d\) von \(n\) und \(h\) teilbar. Nun ist aber (\emph{Uber die Primfaktoren der Gruppendeterminante, \Go{de-F92-s12}{§ 12}, S. 1381, Sitzungsberichte 1896}), falls \(\chi\) ein einfacher Charakter ist,
\[\chi(R) = \frac{1}{f} \chi(B)\chi(S),\]
wo \(\frac{1}{f}\chi(R)\)\Sic{f587} eine Einheitswurzel ist. Mithin ist auch \(\sum \chi(R)\) durch \(d\) teilbar.

Ist zweitens \(k\) durch \(p\) teilbar, und ist \(R^n = A\), so ist \(nk\) die Ordnung von \(R\). Denn es ist \(R^{nk} = E\); ist aber \(q\) irgendeine Primzahl, die in \(nk\), also auch in \(k\) aufgeht, so ist
\[R^{\frac{nk}{q}} = (R^n)^{\frac{k}{q}} = A^{\frac{k}{q}}\]
von \(E\) verschieden. Ich teile nun die Lösungen der Gleichung \(R = A\)\Sic{f588} in Klassen, indem ich zwei Lösungen zu derselben Klasse rechne, wenn jede eine Potenz der andern ist. Ist \(l \equiv 1 \pmod{k}\), so ist \((R^l)^n = A^l = A\). Damit umgekehrt eine Potenz von \(R\), \(S = R^l\) der Gleichung \(S^n = A\) genüge, muß \(l \equiv 1 \pmod{k}\) sein. Dann ist aber \(l\) zu \(nk\) teilerfremd, und mithin kann man \(m\) so bestimmen, daß \(lm \equiv 1 \pmod{nk}\) und folglich \(R = S^m\) wird. Der Teil der Summe \(\sum \chi(R)\), der sich auf die Lösungen einer Klasse erstreckt, ist daher gleich
\[\sigma = \sum\limits_{\lambda}{}_{0}^{n-1} \chi(R^{1+\lambda k}).\]
Die Potenzen von \(R\) bilden eine zyklische Gruppe \(\mathfrak{R}\) der Ordnung \(nk\). Auch für diese ist \(\chi\) ein Charakter. Ist \(\vartheta\) einer der einfachen Charaktere von \(\mathfrak{R}\), aus denen \(\chi\) zusammengesetzt ist, so ist \(\vartheta(R) = \varrho\) eine \((nk)\)te Wurzel der Einheit. Daher ist
\[\sum\limits_{\lambda} \vartheta(R^{1+\lambda k}) = \varrho \sum\limits_{\lambda} \varrho^{\lambda k}\]
also gleich \(\varrho n\) oder \(0\), je nachdem \(\varrho^k = 1\) ist oder nicht. Mithin ist \(\sigma\) durch \(n\) teilbar, also auch \(\sum \chi(R)\), erstreckt über alle Lösungen der Gleichung \(R^n = A\).

\NFolio{F64}{436}Ist \(A\) irgendein Element von \(\mathfrak{H}\), so bilden die mit \(A\) vertauschbaren Elemente von \(\mathfrak{H}\) eine Gruppe \(\mathfrak{G}\) der Ordnung \(g\), worin \(A\) ein invariantes Element ist. Jedes Element \(R\) von \(\mathfrak{H}\), das der Gleichung \(R^n = A\) genügt, ist mit \(A\) vertauschbar, gehört also der Gruppe \(\mathfrak{G}\) an. Ein Charakter \(\chi\) von \(\mathfrak{H}\) ist auch ein Charakter von \(\mathfrak{G}\). Durchläuft also \(R\) die Lösungen der Gleichung \(R^n = A\), so ist, wie eben gezeigt, \(\sigma = \sum \chi(R)\) durch den größten gemeinsamen Teiler \(d\) von \(n\) und \(g\) teilbar.

Ist \(B = P^{-1}AP\) ein mit \(A\) konjugiertes Element von \(\mathfrak{H}\), und durchläuft \(R\) die Lösungen der Gleichung \(R^n = A\), so durchläuft \(S = P^{-1}RP\) die Lösungen der Gleichung \(S^n = B\). Ein Charakter \(\chi\) hat für konjugierte Elemente denselben Wert \(\chi(R) = \chi(S)\). Sind \(A,\penalty300  B,\penalty300  C \cdots\) die \(\frac{h}{g}\) Elemente von \(\mathfrak{H}\), die mit \(A\) konjugiert sind, und durchläuft \(R\) jetzt die Elemente von \(\mathfrak{H}\), die einer der Gleichungen \(R^n = A\) oder \(R^n = B\) oder \(R^n = C, \cdots\) genügen, so ist \(\sum \chi(R) = \frac{h}{g}\sigma\), also teilbar durch \(\frac{h}{g}d\), den größten gemeinsamen Divisor von \(h\) und \(n\frac{h}{g}\), also auch teilbar durch den größten gemeinsamen Divisor von \(h\) und \(n\).

\emph{Ist \(\chi\) ein Charakter der Gruppe \(\mathfrak{H}\), und durchläuft \(R\) die Elemente der Gruppe, die der Gleichung \(R^n = A\) genügen, und ist \(g\) die Anzahl der mit \(A\) vertauschbaren Elemente von \(\mathfrak{H}\), so ist \(\sum \chi(R)\) eine ganze algebraische Zahl, die durch den größten gemeinsamen Divisor von \(n\) und \(g\) teilbar ist.}

\Head{\SecMark{F64-s8}{§ 8}§ 8.}
Die über die Lösungen der Gleichung \(S^n = R\) erstreckte Summe
\[\sum\limits_{S} \chi(S) = \vartheta(R) \qquad (S^n = R) \tag{1.}\]
ist ein uneigentlicher Charakter von \(\mathfrak{H}\). Denn zunächst ist \(\chi(R^n) = \eta(R)\) ein solcher Charakter. Ein Charakter \(f\)\textsuperscript{ten} Grades ist nämlich eine Summe von \(f\) Einheitswurzeln
\[\chi(R) = \varrho_1 + \varrho_2 + \cdots + \varrho_f,\]
die einzeln dadurch bestimmt sind, daß für jedes \(n\)
\[\chi(R^n) = \varrho_1^n + \varrho_2^n + \cdots + \varrho_f^n = \sigma_n\]
ist. Nun sind die elementaren symmetrischen Funktionen von \(\varrho_1,\penalty300  \varrho_2,\penalty300  \cdots \varrho_f\) (zusammengesetzte) Charaktere von \(\mathfrak{H}\). (\emph{Über die Komposition der Charaktere einer Gruppe, \Go{de-F95-s2}{§ 2}; Sitzungsberichte 1899.}) Die Potenzsumme \(\sigma_n\) ist aber eine ganze ganzzahlige Funktion dieser Ausdrücke und mithin ebenfalls ein Charakter (im weitesten Sinne).

\NFolio{F64}{437}Für ein gegebenes \(n\) ist also
\[\chi^{(\lambda)}(R^n) = \sum\limits_{\varkappa} c_{\varkappa\lambda}\chi^{(\varkappa)}(R) \qquad (\varkappa, \lambda = 0, 1 \cdots k-1), \tag{2.}\]
wo die Koeffizienten \(c_{\varkappa\lambda}\) (positive oder negative) ganze Zahlen sind; und zwar ist
\[hc_{\varkappa\lambda} = \sum\limits_{S} \chi^{(\varkappa)}(S)\chi^{(\lambda)}(S^{-n}).\]

In dieser Summe nehme ich die Glieder zusammen, worin \(S^n\) einen und denselben Wert \(R\) hat. Sei
\[\sum\limits_{S} \chi^{(\varkappa)}(S) = \vartheta^{(\varkappa)}(R) \qquad (S^n = R).\]
Dann ist
\[hc_{\varkappa\lambda} = \sum\limits_{R} \vartheta^{(\varkappa)}(R)\chi^{(\lambda)}(R^{-1})\]
und mithin
\[\vartheta^{(\varkappa)}(R) = \sum\limits_{\lambda} c_{\varkappa\lambda}\chi^{(\lambda)}(R). \tag{3.}\]
Der Wert \(\vartheta(R)\) ist durch den größten gemeinsamen Divisor von \(n\) und \(\frac{h}{h_R}\) teilbar, wenn \(h_R\) die Anzahl der mit \(R\) konjugierten Elemente ist, also \(\frac{h}{h_R}\) die Anzahl der mit \(R\) vertauschbaren Elemente von \(\mathfrak{H}\). Die Größen \(h_R\vartheta(R)\) sind alle durch den größten gemeinsamen Divisor von \(n\) und \(h\) teilbar.

\selectlanguage{german}\frenchspacing
\UnitStart{F65}{1}{1908. Matrizen aus positiven Elementen}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1908, pp.~471–476}
\NFolio{F65}{471}\ChapTitle{Über Matrizen aus positiven Elementen.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Sind die Elemente einer Matrix alle reell und positiv, so hat ihre charakteristische Determinante und deren Unterdeterminanten einige merkwürdige Eigenschaften, von denen Hr. \textsc{Oskar Perron} die wichtigsten entdeckt und in zwei Abhandlungen \emph{Grundlagen für eine Theorie der \textsc{Jacobi}schen Kettenbruchalgorithmen} und \emph{Zur Theorie der Matrices} im 64. Bande der \emph{Mathematischen Annalen} abgeleitet hat. Den Beweis hat er, wie er selbst hervorhebt, nur mit Anwendung von Grenzbetrachtungen durchführen können. Es ist mir gelungen, diese zu vermeiden, die Beweise zu vereinfachen und die Sätze in einigen Punkten zu vervollständigen.

\Head{\SecMark{F65-s1}{§ 1}§ 1.}
\emph{Sind die Elemente einer Matrix \(A\) alle reell und positiv, so hat ihre charakteristische Gleichung eine Wurzel \(r\), die reell, positiv, einfach und absolut größer ist als jede andere Wurzel. Ist \(s \geq r\), so sind die Elemente der zu \(sE - A\) adjungierten Matrix alle positiv.}

Die Elemente \(a_{\varkappa\lambda}\) der Matrix \(n\)\textsuperscript{ten} Grades \(A\) seien alle positiv \((> 0)\). Die Determinante \(|sE - A|\) bezeichne ich mit \(\varphi(s)\) oder \(A(s)\), die dem Elemente \(se_{\varkappa\lambda} - a_{\varkappa\lambda}\) komplementäre Unterdeterminante \((n-1)\)\textsuperscript{ten} Grades mit \(A_{\lambda\varkappa}(s)\).

Ich nehme an, die Behauptung sei für eine Matrix, deren Grad \(< n\) ist, bereits bewiesen. Sind dann \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \nu\) die Zahlen \(1,\penalty300  2,\penalty300  3,\penalty300  \cdots n\) in irgendeiner Anordnung, und ist
\[B(s) = A_{\alpha\alpha}(s) = \begin{vmatrix} -a_{\beta\beta} + s & \cdots & -a_{\beta\nu} \\ \cdot & \cdots & \cdot \\ -a_{\nu\beta} & \cdots & -a_{\nu\nu} + s \end{vmatrix},\]
so hat die Gleichung \(B(s) = 0\) eine Wurzel \(q\), die positiv, einfach und absolut größer ist als jede andere Wurzel. Ferner ist die Unterdeterminante \((n-2)\)\textsuperscript{ten} Grades \(B_{\lambda\varkappa}(s)\), die dem Elemente \(se_{\varkappa\lambda} - a_{\varkappa\lambda}\) in \(B(s)\) komplementär ist, positiv \((> 0)\), falls \(s \geq q\) ist.

\NFolio{F65}{472}Nun ist
\[A(s) = (s - a_{\alpha\alpha}) B(s) - \sum\limits_{\varkappa, \lambda} a_{\alpha\varkappa} a_{\lambda\alpha} B_{\varkappa\lambda}(s),\]
wo \(\varkappa\) und \(\lambda\) die Werte \(\beta,\penalty300  \gamma,\penalty300  \cdots \nu\) durchlaufen. Da \(B(q) = 0\) und \(B_{\varkappa\lambda}(q) > 0\) ist, so ist \(A(q) < 0\). Folglich hat die Gleichung \(A(s) = 0\) eine positive Wurzel, die \(> q\) ist. Ist \(r\) die größte Wurzel dieser Art, so ist \(r > q\) für jeden Wert von \(\alpha\). Ist also \(s \geq r\), so ist \(s > q\), und mithin \(A_{\alpha\alpha}(s) > 0\). Sei
\[C(s) = \begin{vmatrix} -a_{\gamma\gamma} + s & \cdots & -a_{\gamma\nu} \\ \cdot & \cdots & \cdot \\ -a_{\nu\gamma} & \cdots & -a_{\nu\nu} + s \end{vmatrix}\]
und \(C_{\lambda\varkappa}(s)\) die Unterdeterminante \((n-3)\)\textsuperscript{ten} Grades, die dem Elemente \(se_{\varkappa\lambda} - a_{\varkappa\lambda}\) in \(C(s)\) komplementär ist. Ist \(p\) die größte positive Wurzel der Gleichung \(C(s) = 0\), so ist \(p < q < r\). Ist \(s > p\), so ist \(C(s)\) und \(C_{\varkappa\lambda}(s)\) positiv. Nun ist
\[-A_{\alpha\beta}(s) = \begin{vmatrix} -a_{\alpha\beta} & -a_{\alpha\gamma} & \cdots & -a_{\alpha\nu} \\ -a_{\gamma\beta} & -a_{\gamma\gamma} + s & \cdots & -a_{\gamma\nu} \\ \cdot & & & \\ -a_{\nu\beta} & -a_{\nu\gamma} & \cdots & -a_{\nu\nu} + s \end{vmatrix},\]
demnach
\[A_{\alpha\beta}(s) = a_{\alpha\beta} C(s) + \sum\limits_{\varkappa, \lambda} a_{\alpha\varkappa} a_{\lambda\beta} C_{\varkappa\lambda}(s). \tag{1.}\]
Daher ist \(A_{\alpha\beta}(s) > 0\), falls \(s \geq p\) ist, also um so mehr, falls \(s \geq r\) ist.

Ist \(\varphi(s) = A(s)\), so ist die Ableitung
\[\varphi'(s) = \sum\limits_{\alpha} A_{\alpha\alpha}(s)\]
die Summe aller Hauptunterdeterminanten \((n-1)\)\textsuperscript{ten} Grades der Matrix \(sE - A\). Daher ist \(\varphi'(r) > 0\), und mithin ist \(r\) eine einfache Wurzel der Gleichung \(\varphi(r) = 0\).

Wenn die Gleichung \(\varphi(s) = 0\) eine negative Wurzel hat, so sei \(-q\) die kleinste; dann kann nicht \(q = r\) sein. Denn auch die Elemente der Matrix \(A^2\) sind alle positiv. Ihre größte reelle positive charakteristische Wurzel wäre aber gleich \(r^2 = q^2\), sie wäre also keine einfache Wurzel.

Es kann aber auch nicht \(q > r\) sein. Denn sonst wären auch die Elemente der Matrix \(A + \frac{1}{2}(q - r)E\) alle positiv, ihre größte positive Wurzel wäre \(r' = \frac{1}{2}(q + r)\), ihre kleinste negative \(-q' = -\frac{1}{2}(q + r) = -r'\), was nicht möglich ist. Demnach ist \(q < r\).

Wie übrigens leicht zu sehen, ist sogar \(r - q > 2k\), wenn \(k\) kleiner ist als jedes der Hauptelemente \(a_{11},\penalty300  a_{22},\penalty300  \cdots a_{nn}\).

\NFolio{F65}{473}Sei \(a + bi\) eine Wurzel der Gleichung \(\varphi(r) = 0\), deren absoluter Betrag möglichst groß ist. Sollte es außer \(a \pm bi\) noch andere Wurzeln desselben absoluten Wertes geben, so wähle man \(a + bi\) so, daß \(a\) (mit Berücksichtigung des Zeichens) möglichst klein ist. Ist also \(a' + b'i\) eine von \(a \pm bi\) verschiedene Wurzel der Gleichung \(\varphi(r) = 0\), so ist \(a'^2 + b'^2 \leq a^2 + b^2\), und falls \(a'^2 + b'^2 = a^2 + b^2\) ist, so ist \(a' > a\). Dann kann man eine positive Größe \(g\) so wählen, daß, falls \(0 < k < g\) ist, für jede Wurzel \(a' + b'i\)
\[(a - k)^2 + b^2 > (a' - k)^2 + b'^2\]
ist, oder
\[a^2 + b^2 - a'^2 - b'^2 > 2k(a - a').\]
Denn ist \(a^2 + b^2 = a'^2 + b'^2\), so ist \(a - a' < 0\). Ebenso ist jene Bedingung von selbst erfüllt, wenn zwar \(a^2 + b^2 > a'^2 + b'^2\) ist, aber \(a \leq a'\) ist. Ist aber \(a > a'\), so muß dann
\[k < \frac{a^2 + b^2 - a'^2 - b'^2}{2(a - a')}\]
sein. Man bestimme diese positive Größe für jede von \(a \pm bi\) verschiedene Wurzel \(a' + b'i\), für die \(a' < a\) ist. Zu diesen Größen nehme man noch die Elemente \(a_{11},\penalty300  a_{22},\penalty300  \cdots a_{nn}\) hinzu und bezeichne mit \(g\) die kleinste aller dieser positiven Größen.

Ist dann \(0 < k < g\), so sind die Elemente der Matrix \(A - kE\) alle positiv. Ihre charakteristische Gleichung hat die Wurzeln \(a - k \pm bi\), jede andere ihrer Wurzeln \(a' - k + b'i\) ist absolut kleiner. In dem angegebenen Intervalle kann man ferner \(k\) so wählen, daß die \emph{Phase} der Größe \(a - k + bi = \varrho e^{i\vartheta}\) zu \(2\pi\) in einem rationalen Verhältnis \(\frac{l}{m}\) steht, \(\vartheta = \frac{2l\pi}{m}\). Dann sind auch alle Elemente der Matrix \((A - kE)^m\) positiv, und ihre absolut größte Wurzel ist \((a - k \pm bi)^m = \varrho^m\), ist also eine reelle positive Größe. Wäre also \(b\) von Null verschieden, so wäre diese Wurzel keine einfache. Die absolut größte Wurzel der Gleichung \(\varphi(s) = 0\) ist folglich reell; demnach ist, wie oben gezeigt, \(a\) positiv. Ist ferner \(a' + b'i\) eine andere Wurzel, so kann auch nicht \(a'^2 + b'^2 = a^2\) sein, weil sonst \(a' < a\) wäre.

Für die größte Wurzel \(r\) sind nicht nur die Unterdeterminanten \((n-1)\)\textsuperscript{ten} Grades von \(rE - A\) positiv, sondern auch alle Hauptunterdeterminanten aller Grade. Insbesondere ist \(r\) größer als jedes der Hauptelemente \(a_{11},\penalty300  a_{22},\penalty300  \cdots a_{nn}\).

\Head{\SecMark{F65-s2}{§ 2}§ 2.}
Sei \(q\) die größte Wurzel der Gleichung \(A_{\alpha\alpha}(s) = 0\), \(q'\) die von \(A_{\beta\beta}(s) = 0\), \(q''\) die von \(A_{\gamma\gamma}(s) = 0\) usw. Dann ist \(r\) die einzige positive Wurzel der Gleichung \(A(s) = 0\), die \(> q\) ist. Dies ist klar, wenn \NFolio{F65}{474}\(q\) die größte der Zahlen \(q,\penalty300  q',\penalty300  q'',\penalty300  \cdots\) ist. Denn ist dann \(s > q\), so sind die Größen \(A_{\alpha\alpha}(s)\), \(A_{\beta\beta}(s)\), \(A_{\gamma\gamma}(s), \cdots\) alle positiv, folglich auch ihre Summe \(\varphi'(s)\). Wenn demnach \(s\) von \(q\) an wächst, so wächst auch \(\varphi(s)\) beständig, kann also höchstens einmal verschwinden.

Es ist mithin nur noch zu zeigen, daß \(\varphi(s)\) nicht verschwindet, falls \(s\) zwischen irgend zwei jener Größen \(q\) und \(q'\) liegt. Nun ist
\[A(s)\, C(s) = A_{\alpha\alpha}(s)\, A_{\beta\beta}(s) - A_{\alpha\beta}(s)\, A_{\beta\alpha}(s).\]
Sei etwa \(q > q'\), dann ist \(q > q' > p\). Für die Determinante \((n-1)\)\textsuperscript{ten} Grades \(A_{\alpha\alpha}(s)\) kann die Behauptung schon als bewiesen angesehen werden. Diese verschwindet also für keinen Wert zwischen \(q\) und \(p\) und ist daher, weil \(q\) eine einfache Wurzel ist, in diesem Intervalle beständig negativ. \(A_{\beta\beta}(s)\) ist positiv, falls \(s > q'\) ist. \(A_{\alpha\beta}(s)\) und \(A_{\beta\alpha}(s)\) sind positiv, falls \(s > p\) ist. Daher kann \(A(s)\) zwischen \(q\) und \(q'\) nicht verschwinden.

Ist \(q > s > q'\), so kann \(A_{\alpha\alpha}(s)\) nicht verschwinden, weil \(q > s > p\) ist, und \(A_{\beta\beta}(s)\) nicht, weil \(s > q'\) ist. Ist \(q > q' > q''\), und liegt \(s\) zwischen \(q\) und \(q''\), so verschwindet \(A_{\beta\beta}(s)\) nur für \(s = q'\), aber für keinen Wert zwischen \(q\) und \(q'\) und keinen zwischen \(q'\) und \(q''\). In dem ganzen Intervall zwischen der größten und der kleinsten der Größen \(q,\penalty300  q',\penalty300  q'',\penalty300  \cdots\) verschwindet also \(A_{\alpha\alpha}(s)\) nur für \(s = q\), \(A_{\beta\beta}(s)\) nur für \(s = q'\) usw. Ist etwa \(q\) die größte und \(q'\) die kleinste dieser Größen, so ist
\[\begin{array}{lll} A_{\alpha\alpha}(q) = 0, & A_{\beta\beta}(q) \geq 0, & A_{\gamma\gamma}(q) \geq 0, \cdots \\ A_{\alpha\alpha}(q') \leq 0, & A_{\beta\beta}(q') = 0, & A_{\gamma\gamma}(q') \leq 0, \cdots. \end{array}\]
Mithin ist \(\varphi'(q) \geq 0\) und \(\varphi'(q') \leq 0\).

\emph{Die Gleichung \(\varphi'(s) = 0\) hat eine reelle positive Wurzel zwischen der größten und der kleinsten der Größen \(q_1,\penalty300  q_2,\penalty300  \cdots q_n\), falls \(q_\alpha\) die größte Wurzel der Gleichung \(A_{\alpha\alpha}(s) = 0\) ist.}

\emph{Hat die Gleichung \(\varphi(s) = 0\) noch andere positive Wurzeln als \(r\), so sind diese alle kleiner als die kleinste der Größen \(q_1,\penalty300  q_2,\penalty300  \cdots q_n\).}

\Head{\SecMark{F65-s3}{§ 3}§ 3.}
Wenn die charakteristische Gleichung \(\varphi(s) = 0\) der Matrix \(A\) eine einfache Wurzel \(r\) hat, die absolut größer ist als jede andere Wurzel, so ist die Reihe\FA{q-F65-3-1}
\[(sE - A)^{-1} = \frac{E}{s} + \frac{A}{s^2} + \frac{A^2}{s^3} + \cdots + \frac{A^k}{s^{k+1}} + \cdots \tag{1.}\]
konvergent, falls \(|s| > |r|\) ist. Denn sie ist die Entwicklung einer rationalen Funktion (d. h. von \(n^2\) rationalen Funktionen) mit dem Nenner \(\varphi(s)\), konvergiert also, falls \(s\) größer ist als jede Wurzel der \NFolio{F65}{475}Gleichung \(\varphi(s) = 0\). Die \emph{adjungierte Matrix} von \(P\) möge mit \(\bar{P}\) bezeichnet werden. Dann ist
\[(sE - A)^{-1} = \frac{1}{\varphi(s)}\, \overline{(sE - A)}.\]

Ist \(\varphi(s) = (s - r)\psi(s)\), so erhält man durch Partialbruchzerlegung\FA{q-F65-3-2}
\[(sE - A)^{-1} = \frac{1}{\varphi'(r)(s - r)}\, \overline{(rE - A)} + \frac{1}{\psi(s)}\, B, \tag{2.}\]
wo \(B\) eine ganze Funktion von \(s\) ist. Ist\FA{q-F65-3-3}
\[\frac{B}{\psi(s)} = \sum \frac{B_k}{s^{k+1}}, \tag{3.}\]
so konvergiert diese Reihe, falls \(s\) größer ist als jede Wurzel der Gleichung \(\psi(s) = 0\), also für \(s = r\). Daher ist
\[\lim \frac{B_k}{r^k} = 0 \qquad (k = \infty).\]

Nach \Go{de-q-F65-3-1}{(1.)}, \Go{de-q-F65-3-2}{(2.)} und \Go{de-q-F65-3-3}{(3.)} ist
\[A^k = \frac{1}{\varphi'(r)}\, \overline{(rE - A)}\; r^k + B_k\]
und folglich
\[\lim \frac{A^k}{r^k} = \frac{1}{\varphi'(r)}\, \overline{(rE - A)},\]
oder wenn die Elemente der Matrix \(A^k\) mit \(a^{(k)}_{\alpha\beta}\) bezeichnet werden,
\[\lim \frac{a^{(k)}_{\alpha\beta}}{r^k} = \frac{A_{\alpha\beta}(r)}{\varphi'(r)} \tag{4.}\]
und demnach, wenn \(A_{\alpha\beta}(r)\) von Null verschieden ist,\FA{q-F65-3-5}
\[\lim \frac{a^{(k+1)}_{\alpha\beta}}{a^{(k)}_{\alpha\beta}} = r. \tag{5.}\]

Die Formel \Go{de-q-F65-3-5}{(5.)} gilt auch, falls \(r\) eine mehrfache Wurzel der Gleichung \(\varphi(r) = 0\) ist, die absolut größer ist als jede andere Wurzel. Nur muß dann \(p_{\alpha\beta}\) von Null verschieden sein, falls die Matrix \(P = (p_{\alpha\beta})\) der Koeffizient des Anfangsgliedes in der Entwicklung von \((sE - A)^{-1}\) nach steigenden Potenzen von \(s - r\) ist.

\Head{\SecMark{F65-s4}{§ 4}§ 4.}
Wird von der Matrix \(A\) nur vorausgesetzt, daß ihre Elemente \(a_{\varkappa\lambda} \geq 0\) sind, so lassen sich durch Benutzung der obigen Beweismethoden und durch Stetigkeitsbetrachtungen leicht die Modifikationen feststellen, unter denen die entwickelten Sätze gültig bleiben. Die größte Wurzel \(r\) der Gleichung \(\varphi(s) = 0\) ist reell und positiv (\(\geq 0\)). \NFolio{F65}{476}Sie kann eine mehrfache Wurzel sein, aber nur, wenn die Hauptunterdeterminanten \(A_{\alpha\alpha}(r)\) sämtlich verschwinden. Ist sie eine \(k\)fache Wurzel, so verschwinden alle Hauptunterdeterminanten \((n-1)\)\textsuperscript{ten}, \((n-2)\)\textsuperscript{ten}, \(\cdots (n-k+1)\)\textsuperscript{ten} Grades der Matrix \(rE - A\).

Den Wert \(0\) kann \(r\) nur dann haben, wenn die Größen \(a_{\alpha\alpha}\), \(a_{\alpha\beta}a_{\beta\alpha}\), \(a_{\alpha\beta}a_{\beta\gamma}a_{\gamma\alpha}\), \(a_{\alpha\beta}a_{\beta\gamma}a_{\gamma\delta}a_{\delta\alpha}, \cdots\) sämtlich verschwinden.

Sind die Größen \(a_{\varkappa\lambda}\) beliebig, so liegen die reellen Teile der Wurzeln der Gleichung \(|a_{\varkappa\lambda} - se_{\varkappa\lambda}| = 0\) zwischen der größten und der kleinsten Wurzel der Gleichung
\[\left| \frac{1}{2}(a_{\varkappa\lambda} + \bar{a}_{\lambda\varkappa}) - se_{\varkappa\lambda} \right| = 0,\]
wo \(\bar{a}_{\varkappa\lambda}\) die zu \(a_{\varkappa\lambda}\) konjugierte komplexe Größe ist. (\textsc{Hirsch}, \emph{Sur les racines d'une équation fondamentale}, Acta math. Bd. 25.) Ist also \(a_{\varkappa\lambda}\) positiv, so ist die größte Wurzel \(r\) der Gleichung \(\varphi(s) = 0\) kleiner als die größte Wurzel der Gleichung\Rem{13}
\[\left| \frac{1}{2}(a_{\varkappa\lambda} + a_{\lambda\varkappa}) - se_{\varkappa\lambda} \right| = 0. \tag{1.}\]

Betrachtet man die \(n^2\) Elemente \(a_{\varkappa\lambda}\) als reelle positive Veränderliche, so ist \(r\) eine eindeutige Funktion derselben. Differenziert man die Gleichung \(\varphi(r) = 0\) nach \(a_{\varkappa\lambda}\), so erhält man
\[\varphi'(r) \frac{\partial r}{\partial a_{\varkappa\lambda}} = A_{\lambda\varkappa}(r).\]
Mithin ist die Ableitung positiv, und folglich wächst \(r\), wenn eins der Elemente zunimmt. Mit Hilfe dieser Bemerkung kann man auf verschiedene Arten Grenzen finden, zwischen denen \(r\) liegt.

\emph{Sind die Elemente \(a_{\varkappa\lambda}\) einer Matrix \(n\)\textsuperscript{ten} Grades alle positiv, so liegt ihre größte charakteristische Wurzel zwischen der größten und der kleinsten der \(n\) Zahlen}
\[a_\alpha = a_{\alpha 1} + a_{\alpha 2} + \cdots + a_{\alpha n} \qquad (\alpha = 1, 2, \cdots n).\]

Man addiere in der Determinante \(A(r) = 0\) zu den Elementen der \(\alpha\)\textsuperscript{ten} Spalte die der \((n-1)\) anderen Spalten und entwickle dann die Determinante nach den Elementen jener Spalte. So erhält man
\[(r - a_1)\, A_{\alpha 1}(r) + (r - a_2)\, A_{\alpha 2}(r) + \cdots + (r - a_n)\, A_{\alpha n}(r) = 0.\]
Da die Unterdeterminanten \(A_{\varkappa\lambda}(r)\) alle positiv sind, so können daher die Differenzen \(r - a_1\), \(r - a_2\), \(\cdots r - a_n\) nicht alle dasselbe Zeichen haben, und folglich muß \(r\) zwischen der größten und der kleinsten der Größen \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) liegen. Sind speziell diese Größen alle einander gleich, so muß auch \(r\) ihnen gleich sein.

\selectlanguage{german}\frenchspacing
\UnitStart{F66}{1}{1909a. Matrizen aus positiven Elementen. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1909, pp.~514–518}
\NFolio{F66}{514}\ChapTitle{Über Matrizen aus positiven Elementen. II.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Eine Matrix \(A\) nenne ich \emph{positiv}, \(A > 0\), wenn jedes Element \(a_{\alpha\beta} > 0\) ist, \emph{nicht negativ}, \(A \geq 0\), wenn \(a_{\alpha\beta} \geq 0\) ist. Die in meiner Arbeit \emph{\Go{de-F65}{Über Matrizen aus positiven Elementen}}, Sitzungsberichte 1908 entwickelten Sätze lassen sich verallgemeinern. Für den Satz, daß die größte positive Wurzel von \(A\) absolut größer ist als jede andere Wurzel, wird sich dabei ein erheblich einfacherer Beweis ergeben.

\Head{\SecMark{F66-s5}{§ 5}§ 5.}
Die charakteristische Gleichung \(\varphi(s) = 0\) jeder positiven Matrix \(A\) hat eine positive Wurzel. Die größte \(r\), die ich die \emph{Maximalwurzel} von \(A\) nennen will, ist eine einfache Wurzel, und für \(s \geq r\) sind die Unterdeterminanten \(A_{\alpha\beta}(s)\) der Determinante \(|sE - A|\) alle positiv. Daher kann man den \(n\) linearen Gleichungen
\[\sum\limits_{\beta} a_{\alpha\beta} z_{\beta} = r z_{\alpha} \qquad (\alpha = 1, 2, \cdots n)\]
durch lauter positive (\(> 0\)) Werte \(z_1,\penalty300  z_2,\penalty300  \cdots z_n\) genügen.

Dieser Satz läßt sich umkehren. Es sei \(q\) irgendeine Wurzel der Gleichung \(\varphi(s) = 0\), und es sei möglich, den \(n\) Gleichungen
\[\sum\limits_{\beta} a_{\alpha\beta} y_{\beta} = q y_{\alpha}\]
durch nicht negative Werte \(y_1,\penalty300  y_2,\penalty300  \cdots y_n\) zu genügen, die aber nicht alle Null sind; dann zeigen diese Gleichungen zunächst, daß \(q\) reell und positiv ist. Nun kann man, wenn \(r\) die Maximalwurzel von \(A\) ist, den Gleichungen
\[\sum\limits_{\alpha} a_{\alpha\beta} x_{\alpha} = r x_{\beta}\]
durch positive Werte \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) genügen. Daher ist
\[q \sum\limits_{\alpha} x_{\alpha} y_{\alpha} = \sum\limits_{\alpha, \beta} a_{\alpha\beta} x_{\alpha} y_{\beta} = r \sum\limits_{\beta} x_{\beta} y_{\beta},\]
also \(q = r\), da \(\sum x_{\alpha} y_{\alpha}\) von Null verschieden ist.

\NFolio{F66}{515}Die Maximalwurzel \(r\) ist als die größte positive Wurzel der Gleichung \(\varphi(s) = 0\) definiert. Ich will nun zeigen, daß sie auch absolut größer ist als jede negative oder komplexe Wurzel dieser Gleichung. Denn sei \(p\) eine solche. Dann kann man \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) so bestimmen, daß
\[\sum\limits_{\beta} a_{\alpha\beta} x_{\beta} = p x_{\alpha}\]
wird. Ist \(y_{\beta}\) der absolute Wert von \(x_{\beta}\), so ist
\[\left| \sum\limits_{\beta} a_{\alpha\beta} x_{\beta} \right| < \sum\limits_{\beta} a_{\alpha\beta} y_{\beta}.\]
Die Gleicheit\Sic{f589} ist ausgeschlossen. Denn sie könnte nur eintreten, wenn sich \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) von \(y_1,\penalty300  y_2,\penalty300  \cdots y_n\) alle um denselben komplexen oder negativen Faktor unterschieden. Dieser würde sich in der obigen Gleichung heben, es wäre \(\sum a_{\alpha\beta} y_{\beta} = p y_{\alpha}\), und mithin wäre \(p\) eine reelle positive Größe.

Ist also \(q\) der absolute Wert von \(p\), so ist
\[\sum\limits_{\beta} a_{\alpha\beta} y_{\beta} > q y_{\alpha}.\]
Nun kann man, da \(r\) die Maximalwurzel von \(A\) ist, \(n\) positive Größen \(z_1,\penalty300  z_2,\penalty300  \cdots z_n\) so bestimmen, daß
\[\sum\limits_{\alpha} a_{\alpha\beta} z_{\alpha} = r z_{\beta}\]
ist. Demnach ist
\[r \sum y_{\beta} z_{\beta} = \sum a_{\alpha\beta} z_{\alpha} y_{\beta} > q \sum y_{\alpha} z_{\alpha}\]
und mithin \(r > q\). Dieser überaus einfache Beweis zeigt die große Fruchtbarkeit der Methode von \textsc{Cauchy}.

Auf demselben Wege kann man aber zu einem weit allgemeineren Resultate gelangen. Die Elemente der Matrix \(A\) seien jetzt beliebige komplexe Größen. Ist \(p\) eine Wurzel von \(A\), so kann man \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) so bestimmen, daß
\[\sum\limits_{\beta} a_{\alpha\beta} x_{\beta} = p x_{\alpha}\]
wird. Seien \(y_{\beta}, q\) die absoluten Werte von \(x_{\beta}, p\), und sei \(b_{\alpha\beta}\) eine positive (\(> 0\)) Größe, die nicht kleiner als der absolute Wert von \(a_{\alpha\beta}\) ist. Dann ist
\[\sum\limits_{\beta} b_{\alpha\beta} y_{\beta} \geq q y_{\alpha}.\]

Ist \(r\) die Maximalwurzel der positiven Matrix \(B\), so kann man positive Größen \(z_1,\penalty300  z_2,\penalty300  \cdots z_n\) so bestimmen, daß
\[\sum\limits_{\alpha} b_{\alpha\beta} z_{\alpha} = r z_{\beta}\] \NFolio{F66}{516}wird. Aus diesen Beziehungen ergibt sich wie oben \(q \leq r\). Da diese Ungleichheit gilt, solange \(b_{\alpha\beta} > 0\) und \(b_{\alpha\beta}\) nicht kleiner als der absolute Wert von \(a_{\alpha\beta}\) ist, so bleibt sie bestehen, wenn für \(a_{\alpha\beta} = 0\) auch \(b_{\alpha\beta} = 0\) ist.

\emph{Ist \(b_{\alpha\beta}\) der absolute Wert der komplexen Größe \(a_{\alpha\beta}\), so ist keine Wurzel der Matrix \(A\) absolut größer als die Maximalwurzel der nicht negativen Matrix \(B\).}

Erst dieser Satz setzt die Bedeutung der Maximalwurzel einer nicht negativen Matrix in das rechte Licht. Sie ist die obere Grenze der absoluten Werte der Wurzeln aller Gleichungen \(|A - sE| = 0\), deren Elemente \(a_{\alpha\beta}\) absolut \(\leq b_{\alpha\beta}\) sind. Daraus ergibt sich ohne Benutzung der Differentialrechnung, daß \(r\) wächst, wenn irgendein Element der nicht negativen Matrix \(B\) zunimmt.

\Head{\SecMark{F66-s6}{§ 6}§ 6.}
Ist \(v\) die größte Wurzel der \emph{symmetrischen} positiven Matrix \(C\), und ist \(s > v\), so ist die quadratische Form
\[s \sum x_{\alpha}^2 - \sum c_{\alpha\beta} x_{\alpha} x_{\beta}\]
eine \emph{positive Form}, weil ihre Hauptunterdeterminanten alle positiv sind. Daher ist für alle Werte der Variabeln
\[\sum c_{\alpha\beta} x_{\alpha} x_{\beta} \leq v \sum x_{\alpha}^2.\]

Ist nun \(r\) die Maximalwurzel der positiven Matrix \(A\), und ist
\[\sum\limits_{\beta} a_{\alpha\beta} x_{\beta} = r x_{\alpha},\]
so ist
\[\sum\limits_{\alpha, \beta} a_{\alpha\beta} x_{\alpha} x_{\beta} = r \sum x_{\alpha}^2,\]
oder wenn man
\[a_{\alpha\beta} + a_{\beta\alpha} = 2 c_{\alpha\beta} = 2 c_{\beta\alpha}\]
setzt,
\[r \sum x_{\alpha}^2 = \sum c_{\alpha\beta} x_{\alpha} x_{\beta} < v \sum x_{\alpha}^2\]
und mithin \(r < v\)\Rem{14}. Der Beweis stimmt mit dem von \textsc{Hirsch} überein, benutzt aber nicht die Sätze über die Maxima und Minima der Funktionen mehrerer Variabeln.

Ferner ist, wenn \(x_1, \cdots x_n\) und \(y_1, \cdots y_n\) positive Größen sind,
\[(a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n)(a_{1\alpha} y_1 + \cdots + a_{n\alpha} y_n) > (\sqrt{a_{\alpha 1} x_1} \sqrt{a_{1\alpha} y_1} + \cdots + \sqrt{a_{\alpha n} x_n} \sqrt{a_{n\alpha} y_n})^2.\]

\NFolio{F66}{517}Nun sei
\[a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n = r x_\alpha, \qquad a_{1\alpha} y_1 + \cdots + a_{n\alpha} y_n = r y_\alpha\]
und
\[\sqrt{a_{\alpha\beta}\, a_{\beta\alpha}} = b_{\alpha\beta} = b_{\beta\alpha}, \qquad \sqrt{x_\alpha y_\alpha} = z_\alpha.\]
Dann ist\FA{q-F66-6-1}
\[b_{\alpha 1} z_1 + \cdots + b_{\alpha n} z_n < r z_\alpha. \tag{1.}\]

Nun sei \(u\) die größte Wurzel der symmetrischen positiven Matrix \(B\)\Rem{14} und\FA{q-F66-6-2}
\[b_{\alpha 1} t_1 + \cdots + b_{\alpha n} t_n = u t_\alpha, \tag{2.}\]
wo \(t_1, \cdots t_n\) positiv sind. Dann folgt aus \Go{de-q-F66-6-1}{(1.)} und \Go{de-q-F66-6-2}{(2.)}
\[u \sum t_\alpha z_\alpha = \sum b_{\alpha\beta} t_\alpha z_\beta < r \sum t_\alpha z_\alpha\]
und mithin ist \(r > u\). Demnach ist
\[u < r < v, \tag{3.}\]
wenn \(r,\penalty300  u,\penalty300  v\) die größten Wurzeln der Gleichungen
\[|a_{\varkappa\lambda} - s e_{\varkappa\lambda}| = 0, \qquad |\sqrt{a_{\varkappa\lambda}\, a_{\lambda\varkappa}} - s e_{\varkappa\lambda}| = 0, \qquad \left| \frac{1}{2} (a_{\varkappa\lambda} + a_{\lambda\varkappa}) - s e_{\varkappa\lambda} \right| = 0\]
sind.

\Head{\SecMark{F66-s7}{§ 7}§ 7.}
\emph{Ist \(\varphi(s)\) die charakteristische Funktion einer positiven Matrix, so hat die Gleichung \(\varphi^{(\mu)}(s) = 0\) eine reelle positive Wurzel. Die größte \(r_\mu\) ist eine einfache Wurzel, und es ist \(r_0 > r_1 > r_2 > \cdots > r_{n-1}\).}

\emph{Sind die Elemente der Matrix reelle positive Variabele, so wächst \(r_\mu\), wenn eins dieser Elemente zunimmt.}

Der letzte Teil dieses Satzes läßt sich noch schärfer so ausdrücken:

\emph{Ist \(r\) die größte positive Wurzel der Gleichung \(A^{(\mu)}(s) = 0\), und ist \(s \geq r\), so ist \(A^{(\mu)}_{\alpha\beta}(s) > 0\). Dagegen ist \(A^{(\mu-1)}(r) < 0\).}

Für positive Matrizen \(B,\penalty300  C,\penalty300  \cdots\), deren Grad \(< n\) ist, nehme ich diese Behauptungen schon als erwiesen an. Ist der Grad von \(A\) gleich \(n\), so ist der Satz für \(\mu = 0\) richtig. Ich setze ihn auch für alle Ableitungen von \(\varphi(s) = A(s)\) als richtig voraus, deren Ordnung \(< \mu\) ist.

Nach \Go{de-F65-s1}{§ 1} ist
\[A(s) = (s - a_{\alpha\alpha})\, B(s) - \sum\limits_{\varkappa, \lambda} a_{\alpha\varkappa} a_{\lambda\alpha} B_{\varkappa\lambda}(s)\]
und
\[A_{\alpha\beta}(s) = a_{\alpha\beta}\, C(s) + \sum\limits_{\varkappa, \lambda} a_{\alpha\varkappa} a_{\lambda\beta} C_{\varkappa\lambda}(s).\]

Differenziert man die erste Gleichung \(\mu\)mal, so erhält man
\[A^{(\mu)}(s) = (s - a_{\alpha\alpha})\, B^{(\mu)}(s) + \mu\, B^{(\mu-1)}(s) - \sum\limits_{\varkappa, \lambda} a_{\alpha\varkappa} a_{\lambda\alpha} B^{(\mu)}_{\varkappa\lambda}(s).\]

\NFolio{F66}{518}Da \(B(s) = A_{\alpha\alpha}(s)\) nur vom \((n-1)\)\textsuperscript{ten} Grade ist, so hat die Gleichung \(B^{(\mu)}(s) = 0\) eine positive Wurzel \(q\), wofür \(B^{(\mu)}_{\varkappa\lambda}(q) > 0\) und \(B^{(\mu-1)}(q) < 0\) ist. Daher ist \(A^{(\mu)}(q) < 0\). Folglich hat die Gleichung \(A^{(\mu)}(s) = 0\) eine positive Wurzel, die \(> q\) ist. Ist \(r\) die größte, so ist \(r > q\) für jeden Wert von \(\alpha\). Ist \(s \geq r\), so ist \(s > q\) und mithin \(A^{(\mu)}_{\alpha\alpha}(s) > 0\).

Ist \(p\) die größte positive Wurzel der Gleichung \(C^{(\mu)}(s) = 0\), so ist demnach \(p < q < r\). Ist \(s > p\), so ist \(C^{(\mu)}(s)\) und \(C^{(\mu)}_{\varkappa\lambda}(s)\) positiv, also auch
\[A^{(\mu)}_{\alpha\beta}(s) = a_{\alpha\beta}\, C^{(\mu)}(s) + \sum\limits_{\varkappa, \lambda} a_{\alpha\varkappa} a_{\lambda\beta} C^{(\mu)}_{\varkappa\lambda}(s).\]

Ist \(\mu = n - 2\), so ist
\[A^{(n-2)}_{\alpha\beta}(s) = (n-2)!\, a_{\alpha\beta}\]
eine positive Konstante. Endlich ist
\[A^{(\mu+1)}(s) = \sum\limits_{\alpha} A^{(\mu)}_{\alpha\alpha}(s).\]

Daher ist \(A^{(\mu+1)}(r) > 0\), also ist \(r\) eine einfache Wurzel der Gleichung \(A^{(\mu)}(s) = 0\).

Ist \(r'\) die größte positive Wurzel der Gleichung \(\psi(s) = A^{(\mu-1)}(s) = 0\), und ist \(s \geq r'\), so ist \(A^{(\mu-1)}_{\alpha\alpha}(s) > 0\) und mithin auch \(\psi'(s) = A^{(\mu)}(s) > 0\). Da nun \(A^{(\mu)}(r) = 0\) ist, so muß \(r < r'\) sein. Ferner ist \(r'\) die einzige Wurzel der Gleichung \(\psi(s) = 0\), die \(> r\) ist. Denn wäre auch \(r'' \geq r\), also \(r' > r'' \geq r\), so müßte nach dem Satze von \textsc{Rolle} \Sperr{zwischen} \(r'\) und \(r''\) eine Wurzel der Gleichung \(\psi'(s) = 0\) liegen, es wäre also \(r\) nicht die größte Wurzel der Gleichung \(\psi'(s) = 0\). Da \(r'\) eine einfache Wurzel der Gleichung \(\psi(s) = 0\) ist, so ist demnach \(A^{(\mu-1)}(r) < 0\).

Aus der Beziehung
\[A^{(\mu)}_{\alpha\beta}(s) = - \frac{\partial A^{(\mu)}(s)}{\partial a_{\alpha\beta}}\text{\Sic{f590}}\]
folgt, wie in \Go{de-F65-s4}{§ 4}, daß \(r = r_\mu\) wächst, falls irgendeine der Größen \(a_{\alpha\beta}\) zunimmt.

Ist \(s \geq r\), so sind auch die \(\mu\)ten Ableitungen aller Hauptunterdeterminanten von \(A(s)\) positiv, z. B. derjenigen vom Grade \(\mu + 1\), d. h. \(r\) ist größer als das arithmetische Mittel von irgend \(\mu + 1\) der Hauptelemente \(a_{11},\penalty300  a_{22},\penalty300  \cdots a_{nn}\).

Für \(\mu = n - 2\) ist z. B.
\[n r_{n-2} = a_{11} + \cdots + a_{nn} + \sqrt{\frac{1}{n-1} \sum \left( (a_{\alpha\alpha} - a_{\beta\beta})^2 + 2 n a_{\alpha\beta}\, a_{\beta\alpha} \right)},\]
wo \(\alpha, \beta\) die \(\frac{1}{2} n(n-1)\) Paare der Indizes \(1, 2 \cdots n\) durchlaufen.

\selectlanguage{german}\frenchspacing
\UnitStart{F67}{1}{1909b. Der Fermatsche Satz}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1909, pp.~1222–1224}
\NFolio{F67}{1222}\ChapTitle{Über den \textsc{Fermat}schen Satz.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Sei \(p\) eine ungerade Primzahl, und seien \(x,\penalty300  y,\penalty300  z\) drei durch \(p\) nicht teilbare Zahlen, die der \textsc{Fermat}schen Gleichung
\[x^p + y^p + z^p = 0\]
genügen. Dann ist\FA{q-F67-0-1}
\[x + y + z \equiv 0, \tag{1.}\]
nämlich mod. \(p\), wie stets im folgenden zu ergänzen ist, mithin
\[(x + y)^p \equiv -z^p = x^p + y^p \pmod{p^2}.\]
Ich setze nun
\[\varphi_n(t) = \sum\limits_{r} r^{n-1}(-t)^r, \tag{2.}\]
wo sich \(r\) von \(0\) bis \(p-1\) bewegt, also (abweichend von Hrn. \textsc{Mirimanoff})\FA{q-F67-0-3}
\[\varphi_1(t) = \sum (-t)^r = \frac{1+t^p}{1+t}; \tag{3.}\]
dann ist, wenn sich \(n\) von \(1\) bis \(p-1\) bewegt,
\[\varphi_{p-1}(t) \equiv \sum\limits_{n} \frac{1}{n}(-t)^n \equiv -\frac{1}{p} \sum \binom{p}{n} t^n\]
und mithin\FA{q-F67-0-4}
\[\varphi_{p-1}(t) \equiv \frac{1}{p}(1 + t^p - (1+t)^p). \tag{4.}\]
Der obigen Formel nach genügen folglich die 6 Zahlen
\[\frac{x}{y}, \frac{y}{x}, \frac{x}{z}, \frac{z}{x}, \frac{y}{z}, \frac{z}{y} \pmod{p}\]
der Kongruenz\FA{q-F67-0-5}
\[\varphi_{p-1}(t) \equiv 0. \tag{5.}\]
Von diesen Zahlen ist keine \(0\) und nach \Go{de-q-F67-0-1}{(1.)} auch keine \(-1\).

Außerdem genügen sie nach \textsc{Kummer} noch \(\frac{1}{2}(p-3)\) anderen Kongruenzen, die Hr. \textsc{Mirimanoff} auf die Form\FA{q-F67-0-6}
\[B_{2k}\varphi_{p-2k}(t) \equiv 0 \qquad (k = 1, 2, \cdots \tfrac{1}{2}(p-3)) \tag{6.}\] \NFolio{F67}{1223}gebracht hat. Hier sind \(B_2 = \frac{1}{6}\), \(B_4 = \frac{1}{30}\), \(\cdots\) die \textsc{Bernoulli}schen Zahlen.

Aus den Bedingungen \Go{de-q-F67-0-5}{(5.)} und \Go{de-q-F67-0-6}{(6.)} hat Hr. \textsc{Wieferich} in höchst scharfsinniger Weise die Kongruenz\FA{q-F67-0-7}
\[2^{p-1} \equiv 1 \pmod{p^2} \tag{7.}\]
abgeleitet in der Arbeit \emph{Zum letzten \textsc{Fermat}schen Theorem, \textsc{Crelles} Journal Bd. 136}, auf die ich wegen der Literaturangaben verweise. Zu diesem Ergebnis, das wegen seiner Brauchbarkeit für die Rechnung besonders beachtenswert ist, kann man sehr einfach auf folgendem Wege gelangen.

Nach Formel \Go{de-q-F67-0-4}{(4.)} ist die Kongruenz \Go{de-q-F67-0-7}{(7.)} gleichbedeutend mit\FA{q-F67-0-8}
\[\varphi_{p-1}(1) \equiv 0. \tag{8.}\]
Diese Relation bedarf aber nach \Go{de-q-F67-0-5}{(5.)} nur dann des Beweises, wenn \(t\) von \(1\) verschieden ist. Ich schließe daher für \(t\) die Werte \(1, 0\) und \(-1\) aus.

Die Doppelsumme\FA{q-F67-0-9}
\[L = \sum\limits_{r, s} (-1)^{r-s}(r-s)^{p-2} t^s, \tag{9.}\]
worin sich \(r\) und \(s\) von \(0\) bis \(p-1\) bewegen, ist gleich
\[L = \sum\limits_{n, r, s} (-1)^n \binom{p-2}{n-1} (-1)^r r^{n-1} (-1)^s s^{p-n-1} t^s,\]
wo \(r^{n-1} = 1\) zu setzen ist, falls \(r = n-1 = 0\) ist. Folglich ist
\[L = \sum\limits_{n} (-1)^n \binom{p-2}{n-1} \varphi_n(1) \varphi_{p-n}(t).\]
Nach \Go{de-q-F67-0-3}{(3.)} ist \(\varphi_1(t) \equiv 1\). Ferner ist, falls \(0 < k < \frac{1}{2}(p-1)\) ist,
\[\begin{aligned} \varphi_{2k+1}(1) &= \sum (-1)^n n^{2k} \equiv 0, \\ \varphi_{2k}(1) &= \sum (-1)^n n^{2k-1} \equiv (-1)^k B_{2k} \frac{1}{k}(2^{2k}-1). \end{aligned}\]

Die erste Formel ergibt sich, indem man \(n\) durch \(p-n\) ersetzt, die zweite aus der Kongruenz
\[S_n\left(\frac{1}{2}(p+1)\right) \equiv S_n\left(\frac{1}{2}\right), \text{ wo } S_n(x) \equiv \frac{1}{n+1} x^{n+1} - \frac{1}{2} x^n + \cdots\]
die \textsc{Bernoulli}sche Funktion ist. Nach \Go{de-q-F67-0-5}{(5.)} und \Go{de-q-F67-0-6}{(6.)} ist daher\FA{q-F67-0-10}
\[L \equiv \varphi_{p-1}(1). \tag{10.}\]

\NFolio{F67}{1224}Nun zerlege ich die Summe \Go{de-q-F67-0-9}{(9.)} in 2 Teilsummen \(M + N\), indem ich unterscheide, ob \(r-s\) positiv oder negativ ist.

Ist \(r-s = n > 0\), so ist
\[\begin{aligned} M &= \sum (-1)^n n^{p-2}(1 + t + \cdots + t^{p-1-n}) = \frac{1}{1-t} \sum (-1)^n n^{p-2}(1 - t^{p-n}) \\ &\equiv \frac{1}{1-t} \varphi_{p-1}(1) - \frac{1}{1-t} \sum (-1)^{p-n}(p-n)^{p-2} t^{p-n}, \end{aligned}\]
oder wenn man \(p-n\) durch \(n\) ersetzt,
\[M \equiv \frac{1}{1-t} \varphi_{p-1}(1) - \frac{1}{1-t} \varphi_{p-1}(t) \equiv \frac{1}{1-t} \varphi_{p-1}(1).\]

Ist aber \(r-s = -n < 0\), so ist
\[N = -\sum (-1)^n n^{p-2}(t^n + t^{n+1} + \cdots + t^{p-1}) = -\frac{1}{1-t} \sum (-1)^n n^{p-2}(t^n - t^p)\]
und mithin
\[N \equiv -\frac{1}{1-t} \varphi_{p-1}(t) + \frac{t}{1-t} \varphi_{p-1}(1) \equiv \frac{t}{1-t} \varphi_{p-1}(1).\]

Demnach ist
\[L = M + N \equiv \frac{1+t}{1-t} \varphi_{p-1}(1).\]

Vergleicht man dies Ergebnis mit der Formel \Go{de-q-F67-0-10}{(10.)}, so erhält man die zu beweisende Kongruenz \Go{de-q-F67-0-8}{(8.)}.

\selectlanguage{german}\frenchspacing
\UnitStart{F68}{1}{1910a. Die mit einer Matrix vertauschbaren Matrizen}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1910, pp.~3–15}
\NFolio{F68}{3}\ChapTitle{Über die mit einer Matrix vertauschbaren Matrizen.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Ist \(C\) eine Matrix des Grades \(n\), so ist die Anzahl \(r\) der linear unabhängigen Matrizen \(R\), die mit \(C\) vertauschbar sind,
\[r = n + 2(n_1 + n_2 + n_3 + \cdots),\]
wo \(n_k\) der Grad des größten gemeinsamen Divisors aller Determinanten \((n-k)\)ten Grades der Matrix
\[xE - C = B\]
ist. Diese Formel habe ich am Ende des \Go{de-F12-s7}{§ 7} meiner Arbeit \emph{\Go{de-F12}{Über lineare Substitutionen und bilineare Formen}, \textsc{Crelles} Journal, Bd. 84}, ohne Beweis angegeben. Hr. \textsc{Maurer} in seiner Dissertation \emph{Zur Theorie der linearen Substitutionen}, 1887, Hr. \textsc{Voss}, Sitzungsber. d. Bayr. Akad. d. Wiss. 1889, und Hr. \textsc{Hensel}, \textsc{Crelles} Journal Bd. 127, haben diese Formel aus der Transformation von \(C\) in die Normalform von \textsc{Weierstrass} hergeleitet. Einen anderen Beweis, der nur rationale Operationen erfordert, hat Hr. \textsc{Landsberg} in seiner Arbeit \emph{Über Fundamentalsysteme und bilineare Formen, \textsc{Crelles} Journal Bd. 116}, entwickelt mit Hilfe der Normalform \(A\), auf die ich \(B\) durch zwei Transformationen \(L\) und \(M\) gebracht habe, deren Koeffizienten ganze Funktionen von \(x\) sind, während ihre Determinanten von \(x\) unabhängig sind. Dieser Beweis ist aber durch das Hineinziehen des Begriffs des Fundamentalsystems unnötig kompliziert worden. Wenn die Transformation von \(B\) in \(A\) bekannt ist, so ist die folgende Methode, alle mit \(C\) vertauschbaren Matrizen \(R\) zu finden und die Anzahl \(r\) der unabhängigen darunter zu ermitteln, die natürlichste und einfachste.

\Head{\SecMark{F68-s1}{§ 1}§ 1.}
Wenn die Elemente einer Matrix ganze Funktionen einer Variabeln \(x\) sind (und nur solche Matrizen werden hier benutzt), so nenne ich sie eine \emph{ganze} Matrix; wenn die Elemente von \(x\) unabhängig sind, eine \emph{konstante} Matrix. Sind die Determinanten von \(L\) und \(M\) gleich \(1\), so sind auch die reziproken Matrizen \(L^{-1}\) und \(M^{-1}\) ganz.

\NFolio{F68}{4}Die Form \(B = xE - C\) gehe durch die Substitutionen \(L\) und \(M^{-1}\) in \(A\) über, so daß
\[LB = AM, \qquad LBM^{-1} = A \tag{1.}\]
ist. \(P\) und \(Q\) seien irgend zwei ganze Matrizen, die der Bedingung\FA{q-F68-1-2}
\[PA = AQ \tag{2.}\]
genügen; also nicht nur in \(P\), sondern auch in \(A^{-1}PA = Q\) sollen die Elemente ganze Funktionen von \(x\) sein. Dann ist
\[P(LBM^{-1}) = (LBM^{-1})Q, \qquad (L^{-1}PL)B = B(M^{-1}QM).\]

In der Form \(B\) ist die höchste Potenz von \(x\), die erste, mit der Form \(E\) multipliziert, deren Determinante nicht verschwindet. Daher kann man durch ein der Division verwandtes Verfahren eine ganze Matrix \(U\) und eine konstante Matrix \(R\) so bestimmen, daß
\[L^{-1}PL = BU + R\]
wird, und es sind der Quotient \(U\) und der Rest \(R\) völlig bestimmte Matrizen (\emph{Theorie der linearen Formen mit ganzen Koeffizienten}, \Go{de-F16-s13}{§ 13}; \emph{\textsc{Crelles} Journal Bd. 86}). Ebenso kann man
\[M^{-1}QM = U_1B + R_1\]
setzen, wo \(R_1\) eine konstante Matrix ist. Dann ist
\[(BU + R)B = B(U_1B + R_1), \qquad B(U - U_1)B = BR_1 - RB.\]

Wäre nun \(U - U_1\) von Null verschieden, so wäre die linke Seite in \(x\) mindestens vom zweiten, die rechte aber nur vom ersten Grade. Daher ist \(U_1 = U\) und \((xE - C)R_1 = R(xE - C)\), und mithin, da \(C\), \(R\) und \(R_1\) von \(x\) unabhängig sind, \(R_1 = R\) und \(CR = RC\). Aus jedem Matrizenpaar \(P\), \(Q\), das der Bedingung \Go{de-q-F68-1-2}{(2.)} genügt, ergibt sich so, wenn \(L\) und \(M\) bekannt sind, eindeutig eine konstante Matrix \(R\), die mit \(C\) vertauschbar ist.

Sei umgekehrt \(R\) irgendeine solche Matrix, also
\[RB = BR. \tag{3.}\]
Sei \(U\) eine willkürlich angenommene ganze Matrix, und
\[P = L(BU + R)L^{-1}, \qquad Q = M(UB + R)M^{-1}\]
oder\FA{q-F68-1-4}
\[L^{-1}PL = BU + R, \qquad M^{-1}QM = UB + R. \tag{4.}\]
Dann ist
\[(L^{-1}PL)B = B(M^{-1}QM), \qquad P(LBM^{-1}) = (LBM^{-1})Q,\]
und mithin \(PA = AQ\).

\NFolio{F68}{5}Der Matrix \(R\) entsprechen also unzählig viele Paare \(P\), \(Q\). Sei \(P\), \(Q\) ein bestimmtes Paar, erhalten mittels der bestimmten Matrix \(U\), sei \(P - P_0\), \(Q - Q_0\) irgendein anderes, erhalten mittels der Matrix \(U - U_0\), dann ist
\[L^{-1}P_0L = BU_0 = (L^{-1}AM)U_0, \qquad M^{-1}Q_0M = U_0B = U_0(L^{-1}AM),\]
oder wenn man \(MU_0L^{-1} = T\) setzt, \(P_0 = AT\), \(Q_0 = TA\).

Demnach ist, wenn \(T\) eine willkürliche ganze Matrix ist,
\[P - AT, \qquad Q - TA \tag{5.}\]
das allgemeinste Paar von Matrizen, das der konstanten, mit \(B\) vertauschbaren Matrix \(R\) entspricht.

Jetzt sei \(A\) die Normalform, also \(a_{\alpha\beta} = 0\), wenn \(\alpha\) von \(\beta\) verschieden ist, \(a_{\alpha\alpha} = a_\alpha\), und \(a_\alpha\) durch \(a_{\alpha+1}\) teilbar. Ist \(a_m\) der letzte \emph{Elementarteiler} von \(|B|\), der \(x\) enthält, so können \(a_{m+1} = \cdots = a_n = 1\) gesetzt werden. Die Bedingung \(PA = AQ\) ergibt dann
\[p_{\alpha\beta}a_\beta = a_\alpha q_{\alpha\beta}.\]
Sind daher \(s_{\alpha\beta}\) ganze Funktionen von \(x\), so ist, falls \(\alpha \leq \beta\) ist,
\[\begin{aligned} p_{\alpha\beta} &= \frac{a_\alpha}{a_\beta}s_{\alpha\beta}, & p_{\beta\alpha} &= s_{\beta\alpha}, \\ q_{\alpha\beta} &= s_{\alpha\beta}, & q_{\beta\alpha} &= \frac{a_\alpha}{a_\beta}s_{\beta\alpha}. \end{aligned}\]
Die Elemente von \(P - AT\) und \(Q - TA\) sind demnach
\[\begin{aligned} p_{\alpha\beta} - a_\alpha t_{\alpha\beta} &= \frac{a_\alpha}{a_\beta}(s_{\alpha\beta} - a_\beta t_{\alpha\beta}), & p_{\beta\alpha} - a_\beta t_{\beta\alpha} &= s_{\beta\alpha} - a_\beta t_{\beta\alpha}, \\ q_{\alpha\beta} - a_\beta t_{\alpha\beta} &= s_{\alpha\beta} - a_\beta t_{\alpha\beta}, & q_{\beta\alpha} - a_\alpha t_{\beta\alpha} &= \frac{a_\alpha}{a_\beta}(s_{\beta\alpha} - a_\beta t_{\beta\alpha}). \end{aligned}\]
Ist \(e_\beta\) der Grad von \(a_\beta\), so kann man \(t_{\alpha\beta}\) so wählen, daß der Grad von \(s_{\alpha\beta} - a_\beta t_{\alpha\beta}\) kleiner als \(e_\beta\) wird, und durch diese Bedingung ist der Quotient \(t_{\alpha\beta}\) und der Rest \(s_{\alpha\beta} - a_\beta t_{\alpha\beta}\) völlig bestimmt. Der Matrix \(R\) entspricht demnach nur ein Matrizenpaar\FA{q-F68-1-6}
\[P = \begin{array}{ccccc} s_{11} & \frac{a_1}{a_2}s_{12} & \frac{a_1}{a_3}s_{13} & \frac{a_1}{a_4}s_{14} & . \\ s_{21} & s_{22} & \frac{a_2}{a_3}s_{23} & \frac{a_2}{a_4}s_{24} & . \\ s_{31} & s_{32} & s_{33} & \frac{a_3}{a_4}s_{34} & . \\ s_{41} & s_{42} & s_{43} & s_{44} & . \\ . & . & . & . & . \end{array}, \quad Q = \begin{array}{ccccc} s_{11} & s_{12} & s_{13} & s_{14} & . \\ \frac{a_1}{a_2}s_{21} & s_{22} & s_{23} & s_{24} & . \\ \frac{a_1}{a_3}s_{31} & \frac{a_2}{a_3}s_{32} & s_{33} & s_{34} & . \\ \frac{a_1}{a_4}s_{41} & \frac{a_2}{a_4}s_{42} & \frac{a_3}{a_4}s_{43} & s_{44} & . \\ . & . & . & . & . \end{array}, \tag{6.}\] \NFolio{F68}{6}worin der Grad von \(s_{\alpha\beta}\) kleiner ist als die kleinere der beiden Zahlen \(e_\alpha\) und \(e_\beta\). Dann will ich das Paar \(P\), \(Q\) ein \emph{reduziertes} nennen. Die Anzahl der linear unabhängigen Matrizen \(R\) ist daher gleich der Anzahl solcher Matrizen \(P\) (oder \(Q\)). Nun enthält \(s_{11}\) als willkürliche ganze Funktion von \(x\) vom Grade \(e_1 - 1\) genau \(e_1\) willkürliche Konstanten. Jede der 3 Funktionen \(s_{21}\), \(s_{22}\), \(s_{12}\) enthält \(e_2\) Konstanten, jede der 5 Funktionen \(s_{31}\), \(s_{32}\), \(s_{33}\), \(s_{23}\), \(s_{13}\) enthält \(e_3\) Konstanten, jede der 7 Funktionen \(s_{41}\), \(s_{42}\), \(s_{43}\), \(s_{44}\), \(s_{34}\), \(s_{24}\), \(s_{14}\), worin der größere der beiden Indizes gleich \(4\) ist, enthält \(e_4\) Konstanten. Die Anzahl der unabhängigen Matrizen \(P\) oder \(Q\) oder \(R\) ist demnach\FA{q-F68-1-7}
\[r = e_1 + 3e_2 + 5e_3 + 7e_4 \cdots = \sum (2\mu - 1)e_\mu = \sum \mu^2(e_\mu - e_{\mu+1}).\text{\Sic{f591}} \tag{7.}\]
Ist
\[n_k = e_{k+1} + \cdots + e_m\]
der Grad des größten gemeinsamen Divisors
\[a_{k+1} \cdots a_m\]
aller Determinanten \((n-k)\)\textsuperscript{ten} Grades von \(A\) oder \(B\), so ist\FA{q-F68-1-8}
\[r = n + 2(n_1 + n_2 + \cdots + n_m). \tag{8.}\]

\Head{\SecMark{F68-s2}{§ 2}§ 2.}
Wenn man eine ganze Funktion \(p(x)\) durch eine lineare Funktion \(x - c\) dividiert, \(p(x) = (x - c)u(x) + r\), so kann man den konstanten Rest \(r\) auch finden, indem man \(x = c\) setzt, \(r = p(c)\). In ähnlicher Weise kann man aus der Bedingung
\[L^{-1}PL = (xE - C)U + R\]
die konstante Matrix \(R\) bestimmen. Ist, nach Potenzen von \(x\) entwickelt,
\[\begin{aligned} L^{-1}PL &= P_0 + P_1x + P_2x^2 + \cdots, \\ U &= U_0 + U_1x + U_2x^2 + \cdots, \end{aligned}\]
so ist
\[\begin{aligned} P_0 &= R - CU_0, \\ P_1 &= U_0 - CU_1, \\ P_2 &= U_1 - CU_2, \\ \dots & \dots \end{aligned}\]

Mithin ist
\[R = P_0 + CP_1 + C^2P_2 + \cdots \tag{1.}\]
und
\[U = P_1 + (C + rE)P_2 + (C^2 + rC + r^2E)P_3 + \cdots.\text{\Sic{f592}} \tag{2.}\]

\NFolio{F68}{7}Ist speziell \(P = Q = g(x)E\), wo \(g(x)\) eine ganze Funktion von \(x\) ist, so wird \(L^{-1}PL = g(x)E\) und
\[R = g(C). \tag{3.}\]

Entspricht einem Matrizenpaar \(P_1, Q_1\) vermöge der Beziehung \Go{de-q-F68-1-4}{(4.)}, \Go{de-F68-s1}{§ 1} die Matrix \(R_1\) und dem Paar \(P_2, Q_2\) die Matrix \(R_2\), so entspricht, wenn \(g_1\) und \(g_2\) Konstanten sind, dem Paar \(g_1P_1 + g_2P_2, g_1Q_1 + g_2Q_2\) die Matrix \(g_1R_1 + g_2R_2\), und dem Paar \(P_1P_2, Q_1Q_2\) (das auch der Bedingung \Go{de-q-F68-1-2}{(2.)}, \Go{de-F68-s1}{§ 1} genügt) die Matrix \(R_1R_2\). Denn aus
\[L^{-1}P_1L = BU_1 + R_1, \qquad L^{-1}P_2L = BU_2 + R_2\]
folgt
\[L^{-1}(P_1P_2)L = BU + R,\]
wo
\[R = R_1R_2, \qquad U = U_1BU_2 + U_1R_2 + U_2R_1\text{\Sic{f593}}\]
ist. Dem Paar \(g(x)P, g(x)Q\) entspricht daher die Matrix \(g(C)R = Rg(C)\). Entspricht dem Paare \(P_\varkappa, Q_\varkappa\) die Matrix \(R_\varkappa\), so entspricht dem Paare
\[P = \sum g_\varkappa(x)P_\varkappa, \qquad Q = \sum g_\varkappa(x)Q_\varkappa\]
die Matrix
\[R = \sum g_\varkappa(C)R_\varkappa.\]
Die allgemeinste mit \(C\) vertauschbare Matrix \(R\) haben wir aus \(r\) linear unabhängigen Matrizen \(R_\varrho\) zusammengesetzt,
\[R = \sum g_\varrho R_\varrho\]
mit \(r\) willkürlichen Konstanten \(g_\varrho\). Läßt man für die Faktoren \(g\) ganze Funktionen \(g(C)\) von \(C\) zu, so kann man \(R\) aus nur \(m^2\) Matrizen \(R_\mu\), aber nicht aus weniger, in der Form
\[R = \sum g_\mu(C)R_\mu\]
zusammensetzen.

Setzt man nämlich in dem \emph{reduzierten Paare} (6) \Go{de-F68-s1}{§ 1} \(s_{\varkappa\lambda} = 1\), aber alle anderen \(s_{\alpha\beta} = 0\), so möge man das Paar \(P_{\varkappa\lambda}, Q_{\varkappa\lambda}\) erhalten. Allgemein ist \(s_{\varkappa\lambda} = g_{\varkappa\lambda}(x)\) eine ganze Funktion, deren Grad gleich der kleineren der beiden Zahlen \(e_\varkappa - 1\) und \(e_\lambda - 1\) ist. Dann nimmt jene Formel die Gestalt
\[P = \sum g_{\varkappa\lambda}(x)P_{\varkappa\lambda}, \qquad Q = \sum g_{\varkappa\lambda}(x)Q_{\varkappa\lambda}\] \NFolio{F68}{8}an, wo sich \(\varkappa\) und \(\lambda\) von 1 bis \(m\) bewegen. Entspricht nun dem Paare \(P_{\varkappa\lambda}, Q_{\varkappa\lambda}\) die Matrix \(R_{\varkappa\lambda}\), so entspricht dem Paare \(P, Q\) die Matrix
\[R = \sum g_{\varkappa\lambda}(C)R_{\varkappa\lambda}. \tag{4.}\]
Auf diesem Wege kann man auch die Struktur der Gruppe ermitteln, die von den Matrizen \(R\) gebildet wird. Ist nämlich \(\beta\) von \(\gamma\) verschieden, so ist \(P_{\alpha\beta}P_{\gamma\delta} = 0\). Ist aber \(\alpha \leq \beta \leq \gamma\), so ist
\[\begin{aligned} P_{\alpha\beta}P_{\beta\gamma} &= P_{\alpha\gamma}, & P_{\gamma\beta}P_{\beta\alpha} &= P_{\gamma\alpha}, \\ P_{\alpha\gamma}P_{\gamma\beta} &= \frac{a_\beta}{a_\gamma}P_{\alpha\beta}, & P_{\beta\gamma}P_{\gamma\alpha} &= \frac{a_\beta}{a_\gamma}P_{\beta\alpha}, \\ P_{\beta\alpha}P_{\alpha\gamma} &= \frac{a_\alpha}{a_\beta}P_{\beta\gamma}, & P_{\gamma\alpha}P_{\alpha\beta} &= \frac{a_\alpha}{a_\beta}P_{\gamma\beta}. \end{aligned}\]

Daher ist auch \(R_{\alpha\beta}R_{\gamma\delta} = 0\), und wenn \(C_{\alpha\beta} = C_{\beta\alpha}\) die Matrix ist, die aus der ganzen Funktion \(\frac{a_\alpha}{a_\beta}\) erhalten wird, wenn man \(x\) durch \(C\) ersetzt, so ist, falls \(\alpha \leq \beta \leq \gamma\) ist,
\[\begin{aligned} R_{\alpha\beta}R_{\beta\gamma} &= R_{\alpha\gamma}, & R_{\gamma\beta}R_{\beta\alpha} &= R_{\gamma\alpha}, \\ R_{\alpha\gamma}R_{\gamma\beta} &= C_{\beta\gamma}R_{\alpha\beta}, & R_{\beta\gamma}R_{\gamma\alpha} &= C_{\beta\gamma}R_{\beta\alpha}, \\ R_{\beta\alpha}R_{\alpha\gamma} &= C_{\alpha\beta}R_{\beta\gamma}, & R_{\gamma\alpha}R_{\alpha\beta} &= C_{\alpha\beta}R_{\gamma\beta}. \end{aligned} \tag{5.}\]

Sei \(N_{\varkappa\lambda}\) die Matrix, wovon \(n_{\varkappa\lambda} = 1\), alle anderen \(n_{\alpha\beta} = 0\) sind. Ist dann \(\alpha \leq \beta\), so ist \(P_{\alpha\beta} = \frac{a_\alpha}{a_\beta}N_{\alpha\beta}\). Nun sei
\[L^{-1}N_{\alpha\beta}L = BV_{\alpha\beta} + S_{\alpha\beta}, \qquad M^{-1}N_{\beta\alpha}M = V_{\beta\alpha}B + S_{\beta\alpha},\]
wo \(S\) eine konstante Matrix ist. Dann ist
\[P_{\alpha\beta} = \frac{a_\alpha}{a_\beta}N_{\alpha\beta}, \qquad Q_{\beta\alpha} = \frac{a_\alpha}{a_\beta}N_{\beta\alpha},\]
und mithin
\[L^{-1}P_{\alpha\beta}L = B\frac{a_\alpha}{a_\beta}V_{\alpha\beta} + \frac{a_\alpha}{a_\beta}S_{\alpha\beta}, \qquad M^{-1}N_{\beta\alpha}M = \frac{a_\alpha}{a_\beta}V_{\beta\alpha}B + \frac{a_\alpha}{a_\beta}S_{\beta\alpha}.\text{\Sic{f594}}\]
Läßt man in der ersten Formel für einen Augenblick die Indizes \(\alpha\), \(\beta\) weg, und setzt \(\frac{a_\alpha}{a_\beta} = g(x)\), so ist
\[L^{-1}PL = B\left(g(x)V + \frac{g(xE) - g(C)}{xE - C}S\right) + g(C)S\]
und folglich ist \(R = g(C)S\) oder
\[R_{\alpha\beta} = C_{\alpha\beta}S_{\alpha\beta}, \qquad R_{\beta\alpha} = S_{\beta\alpha}C_{\beta\alpha} \qquad (\alpha < \beta). \tag{6.}\]
Mit \(S_{\alpha\beta}\) ist \(C\) nicht notwendig vertauschbar, es ist nur \(C_{\alpha\beta}(S_{\alpha\beta}C - CS_{\alpha\beta}) = 0\).

\NFolio{F68}{9}\Head{\SecMark{F68-s3}{§ 3}§ 3.}
Aus der Gleichung \(LB = AM\) folgt, da die Normalform \(A\) symmetrisch ist, durch Übergang zu den konjugierten Matrizen \(B'L' = M'A\) und mithin \(B'(L'M) = (M'L)B\), oder wenn man \(L'M = H\) setzt,
\[B'H = H'B, \tag{1.}\]
wo \(H\) eine ganze Matrix der Determinante 1 ist.

Nun bestimme man eine ganze Matrix \(V\) und eine konstante Matrix \(S\) so, daß
\[H = VB + S\]
ist. Dann ist
\[B'(VB + S) = (B'V' + S')B, \qquad B'(V - V')B = S'B - B'S.\]
Daraus folgt, wie oben, \(V' = V\) und \(S'(xE - C) = (xE - C')S\), also \(S' = S\) und
\[SB = B'S, \qquad SC = C'S.\]

Da \(H_1 = H^{-1}\) eine ganze Matrix ist, so kann man eine ganze Matrix \(V_1\) und eine konstante Matrix \(S_1\) so bestimmen, daß
\[H_1 = V_1B' + S_1\]
wird. Dann ist
\[E = H_1(VB + S) = H_1VB + (V_1B' + S_1)S,\]
oder weil \(B'S = SB\) ist,
\[E - S_1S = (H_1V + V_1S)B.\]
Daher ist \(H_1V + V_1S = 0\), weil sonst die rechte Seite in \(x\) mindestens vom ersten Grade wäre, während die linke konstant ist. Folglich ist
\[S_1S = E,\]
und mithin ist die Determinante von \(S\) nicht Null.

Demnach ist nicht nur \(S\) und \(P = S_1 = S^{-1}\) eine symmetrische Matrix, sondern auch \(SC = C'S = Q\), und folglich ist
\[C = PQ, \qquad C' = QP. \tag{2.}\]
So ergibt sich der merkwürdige Satz:

\emph{Jede Matrix läßt sich als Produkt von zwei symmetrischen Matrizen darstellen. Man kann diese stets so wählen, daß die Determinante der einen von Null verschieden ist.}

Oder:

\emph{Sind \(C\) und \(C'\) konjugierte Formen, so kann man eine symmetrische Substitution \(P\) von nicht verschwindender Determinante bestimmen, die \(C\) kontragredient in \(C'\) transformiert, \(P^{-1}CP = C'\).}

\NFolio{F68}{10}Eine symmetrische Matrix \(P\) kann man immer auf die Form \(RR'\) bringen. Dann nimmt die letzte Gleichung die Gestalt
\[R^{-1}CR = R'C'R'^{-1}\]
an.

\emph{Zu jeder bilinearen Form \(C\) gibt es eine ähnliche Form \(R^{-1}CR\), die symmetrisch ist.}

Sind die Elementarteiler von \(|xE-C|\) alle linear, so hat die Normalform von \(C\) diese Eigenschaft.

Sind die Elemente von \(C\) reell, so können die rationalen Operationen, wodurch \(C\) auf die Form \(PQ\) gebracht ist, alle im Gebiete der reellen Größen ausgeführt werden, so daß auch die Elemente der beiden symmetrischen Matrizen \(P\) und \(Q\) reell werden. Dann kann man \(P\) durch eine reelle orthogonale Substitution \(L\) in \(L'PL = R\) transformieren, worin \(r_{\alpha\beta} = 0\) ist, falls \(\alpha\) von \(\beta\) verschieden ist, und \(r_{\alpha\alpha} = r_\alpha\) reell und von Null verschieden ist. Setzt man \(L'QL = S\), so wird \(L'CL = RS\).

\emph{Jede reelle bilineare Form \(\sum c_{\alpha\beta} x_\alpha y_\beta\) kann, indem beide Reihen von Variabeln derselben reellen orthogonalen Substitution unterworfen werden, in eine Form \(\sum r_\alpha s_{\alpha\beta} x_\alpha y_\beta\) transformiert werden, worin \(s_{\alpha\beta} = s_{\beta\alpha}\) ist. Außerdem kann erreicht werden, daß die \(n\) reellen Größen \(r_\alpha\) alle von Null verschieden sind.}

Die obigen Ergebnisse kombiniere ich mit dem folgenden Satze (\emph{Wilson, Transactions of the Connecticut Acad. 1908, S. 41; Jackson, Transactions of the American Math. Soc. Bd. 10, S. 479}):

\emph{Jede Matrix, die der reziproken Matrix ähnlich ist, läßt sich aus zwei involutorischen Matrizen zusammensetzen.}

\emph{Ist die Form \(R\) der reziproken Form \(R^{-1}\) ähnlich, so kann \(R\) durch eine involutorische Substitution in \(R^{-1}\) transformiert werden.}

Für diesen Satz will ich zunächst einen einfachen Beweis mitteilen.

\emph{Involutorisch} heißt eine Matrix \(P\), wenn sie der Gleichung
\[P^2 = E, \qquad P = P^{-1}\]
genügt. Ist \(R = PQ\) das Produkt von zwei involutorischen Matrizen, so ist \(R^{-1} = QP\), also
\[P^{-1}RP = R^{-1}, \qquad Q^{-1}RQ = R^{-1}.\]

Sei umgekehrt die Matrix \(R\) der reziproken Matrix ähnlich. Ist \(A^{-1}RA = R^{-1}\), so ist \(R\) mit \(A^2\) vertauschbar, also auch mit jeder Funktion \(B = f(A^2)\) von \(A^2\). Ist \(C\) eine Matrix von nicht verschwindender Determinante, so kann man die Funktion \(B = f(C)\) so wählen, \NFolio{F68}{11}daß \(B^2 = C\) wird. Ist demnach \(C = A^2\), so ist \(B^2 = A^2\), und \(B = f(A^2)\) ist nicht nur mit \(R\), sondern auch mit \(A\) vertauschbar. Setzt man also
\[P = AB^{-1} = B^{-1}A,\]
so ist
\[P^2 = A^2B^{-2} = E\]
und
\[P^{-1}RP = A^{-1}(BRB^{-1})A = A^{-1}RA = R^{-1}.\]

Setzt man endlich
\[Q = PR = P^{-1}R, \qquad R = PQ,\]
so ist
\[Q^2 = (P^{-1}RP)R = R^{-1}R = E.\]

Ist nun \(R\) eine orthogonale Matrix, so kann man \(R\) durch eine symmetrische Substitution \(A\) in \(R' = R^{-1}\) transformieren. Dann ist auch \(B = f(A^2)\) und \(P = AB^{-1}\) symmetrisch als Funktion von \(A\), und folglich ist \(P = P^{-1} = P'\) eine orthogonale Matrix, und ebenso
\[Q = PR = R^{-1}P = R'P' = Q'.\]

\emph{Jede orthogonale Substitution kann aus zwei symmetrischen orthogonalen (involutorischen) Substitutionen zusammengesetzt werden.}

Ist die orthogonale Matrix \(R\) reell, so kann auch die symmetrische Matrix \(A\), die dem System linearer Gleichungen \(RA = AR'\) genügt, reell gewählt werden. Dann ist \(A^2 = AA'\) die Matrix einer positiven quadratischen Form und mithin sind ihre charakteristischen Wurzeln alle positiv. Demnach kann man auch der Gleichung \(f(A^2)^2 = A^2\) durch eine reelle Funktion \(f\) genügen. Eine reelle orthogonale Substitution kann folglich aus zwei reellen symmetrischen orthogonalen Substitutionen (Spiegelungen) zusammengesetzt werden.

\Head{\SecMark{F68-s4}{§ 4}§ 4.}
In der Formel \Go{de-q-F68-1-8}{(8.)}, \Go{de-F68-s1}{§ 1} kommt die Zahl \(n\) nur einfach, die Zahlen \(n_1\), \(n_2\), \(\cdots\) aber doppelt vor. Dieser etwas befremdende Umstand hat mich auf die Untersuchung geführt, zu der ich mich jetzt wende.

Die \emph{Spur} einer Matrix \(P\) bezeichne ich mit
\[\chi(P) = \sum\limits_{\alpha} p_{\alpha\alpha}.\]
Dann ist
\[\chi(PQ) = \chi(QP) = \sum\limits_{\alpha,\beta} p_{\alpha\beta}\, q_{\beta\alpha}\]
und mithin
\[\chi(PQR) = \chi(QRP) = \chi(RPQ).\]

\NFolio{F68}{12}Ist \(A\) eine konstante, \(R\) eine veränderliche Matrix, deren Elemente \(r_{\alpha\beta}\) \(n^2\) unabhängige Variable sind, so ist \(\chi(AR)\) eine lineare Funktion dieser Variabeln. Sind die Matrizen \(A\), \(B\), \(C\), \(\cdots\) linear unabhängig, so sind es auch die Funktionen \(\chi(AR)\), \(\chi(BR)\), \(\chi(CR)\), \(\cdots\).

Ist \(T\) eine \emph{alternierende} Matrix, deren Elemente \(t_{\alpha\beta} = -t_{\beta\alpha}\) unabhängige Variable sind, und ist \(A\) eine konstante alternierende Matrix, so ist \(\chi(AT)\) eine lineare Funktion der \(\frac{1}{2}n(n-1)\) Variable \(t_{\alpha\beta}\). Da \(t_{\alpha\alpha} = 0\) und \(a_{\alpha\beta}t_{\beta\alpha} = a_{\beta\alpha}t_{\alpha\beta}\) ist, so hat \(t_{\alpha\beta}\) den Koeffizienten \(2a_{\beta\alpha}\). Sind die alternierenden Matrizen \(A\), \(B\), \(C\), \(\cdots\) linear unabhängig, so sind es auch die linearen Funktionen \(\chi(AT)\), \(\chi(BT)\), \(\chi(CT)\), \(\cdots\).

Ähnliche Überlegungen gelten für eine \Sperr{symmetrische} Matrix \(S\), deren Elemente \(s_{\alpha\beta} = s_{\beta\alpha}\) \(\frac{1}{2}n(n+1)\) unabhängige Variable sind, falls die konstanten Matrizen \(A\), \(B\), \(C\), \(\cdots\) ebenfalls symmetrisch sind.

Ist \(C\) eine gegebene Matrix, so betrachte ich jetzt alle Matrizen \(R\), die der Gleichung\FA{q-F68-4-1}
\[CR = RC' \tag{1.}\]
genügen.

Da diese \(n^2\) Gleichungen zwischen den \(n^2\) Unbekannten \(r_{\alpha\beta}\) linear sind, so haben sie eine Anzahl \(r\) von unabhängigen Lösungen \(R_1\), \(R_2\), \(\cdots\), aus denen sich jede Lösung \(R = c_1R_1 + c_2R_2 + \cdots\) zusammensetzen läßt. Nun folgt aus \Go{de-q-F68-4-1}{(1.)} durch den Übergang zu den konjugierten Matrizen
\[CR' = R'C' \tag{2.}\]

Ist \(R + R' = 2S\) und \(R - R' = 2T\), also \(R = S + T\), so ist daher auch\FA{q-F68-4-3}
\[CS = SC', \qquad CT = TC', \tag{3.}\]
wo \(S\) eine symmetrische und \(T\) eine alternierende Matrix ist.

Sei \(s\) die Anzahl der unabhängigen symmetrischen Matrizen \(S_1\), \(S_2\), \(\cdots\), \(t\) die der alternierenden \(T_1\), \(T_2\), \(\cdots\), die der Bedingung \Go{de-q-F68-4-3}{(3.)} genügen. Zwischen den \(s + t\) Matrizen kann keine Gleichung
\[a_1S_1 + a_2S_2 + \cdots + b_1T_1 + b_2T_2 + \cdots = 0\]
bestehen, weil daraus durch den Übergang zu den konjugierten Matrizen folgen würde
\[a_1S_1 + a_2S_2 + \cdots - b_1T_1 - b_2T_2 - \cdots = 0.\]
Da ferner jede Lösung \(R\) der Gleichung \Go{de-q-F68-4-1}{(1.)} aus einer symmetrischen und einer alternierenden zusammengesetzt werden kann, so ist
\[r = s + t. \tag{4.}\]

\NFolio{F68}{13}Ist \(L\) irgendeine Matrix von nicht verschwindender Determinante, so folgt aus \Go{de-q-F68-4-1}{(1.)}
\[(LCL^{-1})(LRL') = (LRL')(L'^{-1}C'L'),\]
oder wenn man
\[LCL^{-1} = C_0, \qquad LRL' = R_0\]
setzt,
\[C_0R_0 = R_0C'_0.\]
Daher haben die Zahlen \(s\) und \(t\) für jede Form \(LCL^{-1}\), die der Form \(C\) ähnlich ist, dieselbe Bedeutung wie für \(C\). Nun kann man \(L\) so wählen, daß \(LCL^{-1} = C'\) wird. Mithin haben \(s\) und \(t\) auch für \(C'\) dieselbe Bedeutung wie für \(C\). Es gibt also \(s\) unabhängige symmetrische Formen \(P_1,\penalty300  P_2,\penalty300  \cdots\), die der Bedingung\FA{q-F68-4-5}
\[C'P = PC \tag{5.}\]
genügen.

Die \(\frac{1}{2}n(n-1)\) Elemente \(t_{\alpha\beta} = -t_{\beta\alpha}\) der alternierenden Matrix \(T\) seien unabhängige Variabeln. Dann ist
\[CT - TC' = S\]
eine symmetrische Matrix, deren \(\frac{1}{2}n(n+1)\) Elemente \(s_{\alpha\beta} = s_{\beta\alpha}\) lineare Funktionen der Variabeln \(t_{\alpha\beta}\) sind. Ist nun \(P\) eine Lösung der Gleichung \Go{de-q-F68-4-5}{(5.)}, so ist
\[\chi(PS) = \chi(PCT) - \chi(PTC') = \chi(PCT) - \chi(C'PT) = \chi((PC - C'P)T) = 0.\]
Ist umgekehrt \(P\) irgendeine solche konstante symmetrische Matrix, daß zwischen den Funktionen \(s_{\alpha\beta}\) der unabhängigen Variabeln \(t_{\alpha\beta}\) die identische Gleichung \(\chi(PS) = 0\) besteht, so ist \(\chi((PC - C'P)T) = 0\), und folglich verschwinden alle Elemente der alternierenden Matrix \(PC - C'P\).

Zwischen den \(\frac{1}{2}n(n+1)\) Funktionen \(s_{\alpha\beta}\) bestehen demnach genau \(s\) unabhängige lineare Relationen \(\chi(P_1S) = 0,\penalty300  \chi(P_2S) = 0,\penalty300  \cdots\). Folglich sind unter ihnen \(\frac{1}{2}n(n+1) - s\) unabhängige Funktionen. Die linearen Gleichungen \(CT - TC' = 0\) zwischen den \(\frac{1}{2}n(n-1)\) Unbekannten \(t_{\alpha\beta}\) haben mithin
\[\frac{1}{2}n(n-1) - \left(\frac{1}{2}n(n+1) - s\right) = s - n\]
unabhängige Lösungen. Da wir die Anzahl ihrer Lösungen mit \(t\) bezeichnet haben, so ist
\[s - t = n. \tag{6.}\]

\NFolio{F68}{14}Ist \(LCL^{-1} = C'\) und \(CR = RC'\), so ist
\[RLC = RC'L = CRL.\]
Daher ist \(RL = U\) mit \(C\) vertauschbar. Ist umgekehrt \(U\) mit \(C\) vertauschbar und \(R = UL^{-1}\), so ist \(CR = RC'\). Da die Determinante von \(L\) nicht verschwindet, so ist die Anzahl \(r\) der linear unabhängigen Matrizen \(R\) gleich der Anzahl der linear unabhängigen Matrizen \(U\):
\[r = n + 2n_1 + 2n_2 + \cdots. \tag{7.}\]
Demnach ist\FA{q-F68-4-8}
\[s = n + n_1 + n_2 + \cdots, \qquad t = n_1 + n_2 + \cdots. \tag{8.}\]

Ist \(n_1 = 0\), so ist auch \(n_2 = 0,\penalty300  n_3 = 0,\penalty300  \cdots\), und mithin \(r = s = n\) und \(t = 0\).

\emph{Wenn die Determinanten \((n-1)\)ten Grades der Matrix \(C - xE\) keinen Teiler gemeinsam haben, so ist jede Lösung \(R\) der Gleichung \(CR = RC'\) eine symmetrische Matrix.}

Zu diesen Formeln kann man aber auch auf dem vorher benutzten Wege gelangen: Sei \(\varepsilon = \pm 1\) und \(P\) so bestimmt, daß
\[PA = \varepsilon AP'\]
ist. Dann ist, da die Normalform \(A\) symmetrisch ist,
\[LB = AM, \qquad B'L' = M'A\]
und mithin
\[PM'^{-1}B'L' = \varepsilon LBM^{-1}P', \qquad (L^{-1}PM'^{-1})B' = \varepsilon B(M^{-1}P'L'^{-1}).\]

Nun sei
\[L^{-1}PM'^{-1} = BU + R,\]
wo \(R\) eine konstante Matrix ist. Dann ist
\[M^{-1}P'L'^{-1} = U'B' + R'\]
und folglich
\[(BU + R)B' = \varepsilon B(U'B' + R'), \qquad B(U - \varepsilon U')B' = \varepsilon BR' - RB'.\]

Daraus ergibt sich wie oben
\[U = \varepsilon U', \qquad R = \varepsilon R', \qquad BR = RB'.\]

Ist umgekehrt \(R = \varepsilon R'\) und \(BR = RB'\), so sei \(U\) eine willkürliche Matrix, die der Bedingung \(U = \varepsilon U'\) genügt. Setzt man dann \(P = L(BU + R)M'\), so ist \(PA = \varepsilon AP'\). Sind \(P\) und \(P - P_0\) zwei dieser Gleichung genügende Matrizen, denen dieselbe konstante Matrix \(R\) entspricht, so ist
\[L^{-1}P_0M'^{-1} = BU_0, \qquad P_0 = LBU_0M' = AMU_0M' = AT,\] \NFolio{F68}{15}wo \(T\) ebenso wie \(U_0\) der Bedingung \(T' = \varepsilon T\) genügt. Die Matrix \(P - AT\) kann man in derselben Weise wie oben reduzieren. Dann entspricht jeder konstanten Matrix \(R\), die den Bedingungen
\[R = \varepsilon R', \qquad CR = RC'\]
genügt, nur eine \emph{reduzierte} Matrix \(P\), die der Bedingung
\[PA = \varepsilon AP'\]
genügt. Demnach ist \(Q = \varepsilon P'\) und folglich auch \(s_{\beta\alpha} = \varepsilon s_{\alpha\beta}\). Dann ergeben sich aus \Go{de-q-F68-1-6}{(6.)}, \Go{de-F68-s1}{§ 1} die Formeln
\[s = e_1 + 2e_2 + 3e_3 + 4e_4 + \cdots, \qquad t = e_2 + 2e_3 + 3e_4 + \cdots,\]
die mit den Relationen \Go{de-q-F68-4-8}{(8.)} übereinstimmen.

Zum Schluß erwähne ich eine Verallgemeinerung der Relation \Go{de-q-F68-1-7}{(7.)}, \Go{de-F68-s1}{§ 1}, die auf demselben Wege erhalten wird, und die Bedeutung jener Formel noch klarer hervortreten läßt: Sind \(A\) und \(B\) zwei konstante Matrizen, und ist\FA{q-F68-4-9}
\[AR = RB, \tag{9.}\]
so ist bekanntlich der Rang von \(R\) nicht größer, als der Grad des größten gemeinsamen Divisors der beiden charakteristischen Funktionen \(|xE - A|\) und \(|xE - B|\).

Sind nun \(a_1,\penalty300  a_2,\penalty300  a_3,\penalty300  \cdots\) und \(b_1,\penalty300  b_2,\penalty300  b_3,\penalty300  \cdots\) die Elementarteiler dieser beiden Determinanten, so ist die Anzahl der linear unabhängigen Matrizen \(R\), die der Bedingung \Go{de-q-F68-4-9}{(9.)} genügen, gleich
\[\sum e_{\alpha\beta}, \tag{10.}\]
wo \(e_{\alpha\beta}\) den Grad des größten gemeinsamen Divisors von \(a_\alpha\) und \(b_\beta\) bedeutet.

\selectlanguage{german}\frenchspacing
\UnitStart{F69}{1}{1910b. Der Fermatsche Satz. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1910, pp.~200–208}
\NFolio{F69}{200}\ChapTitle{Über den \textsc{Fermat}schen Satz. II.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Wenn es für eine ungerade Primzahl \(p\) drei durch \(p\) nicht teilbare Zahlen gibt, die der Gleichung
\[a^p + b^p + c^p = 0\]
genügen, so muß \(p\), wie Hr. \textsc{Wieferich} gefunden hat, die Bedingung
\[2^{p-1} \equiv 1 \pmod{p^2}\]
erfüllen. Ist dann \(2^r - 1\) durch \(p\) teilbar und \(r\) ein Divisor von \(p - 1 = rs\), so ist \(2^r - 1\) durch \(p^2\) teilbar, weil
\[\frac{2^{p-1} - 1}{2^r - 1} = 1 + 2^r + 2^{2r} + \cdots + 2^{r(s-1)} \equiv s\]
den Faktor \(p\) nicht enthält, und dasselbe gilt für \(2^r + 1\).

Durch eine höchst geistvolle Analyse ist es Hrn. \textsc{Mirimanoff} (\emph{Comptes Rendus} 1910) gelungen, die wahre Quelle jener Beziehung zu entdecken, und daraus weitere Relationen herzuleiten, deren bemerkenswerteste die Bedingung
\[3^{p-1} \equiv 1 \pmod{p^2}\]
ist. Da er aber beim Beweise Einheitswurzeln und unendliche Reihen anwendet, so habe ich versucht, seine Resultate auf rationalem Wege abzuleiten, nur mit Benutzung der elementarsten Sätze der Algebra und Zahlentheorie, und dazu bin ich mit Hilfe der Rekursionsformel gelangt, wodurch die \textsc{Bernoulli}schen Zahlen definiert werden. Andere Eigenschaften dieser Zahlen setze ich nicht voraus, auch nicht den Satz von \textsc{Staudt}. Auch die Ergebnisse der Arbeit des Hrn. \textsc{Mirimanoff} im 128. Bande des \textsc{Crelle}schen Journals werde ich (\Go{de-F69-s3}{§ 3}), soweit ich sie brauche, aufs neue ableiten.

\Head{\SecMark{F69-s1}{§ 1}§ 1.}
Um mit den \textsc{Bernoulli}schen Zahlen bequem rechnen zu können, bezeichne ich sie nach \textsc{Lucas} als symbolische Potenzen
\[b^0 = 1, \qquad b^1 = -\frac{1}{2}, \qquad b^{2n} = (-1)^{n-1} B_n, \qquad b^{2n+1} = 0.\] \NFolio{F69}{201}Dann genügen sie der Rekursionsformel \((b+1)^n - b^n = 0\), mittels deren \(nb^{n-1}\) durch \(b^{n-2}, \cdots b^0\) ausgedrückt wird. Daher ist der Nenner von \(b^{n-1}\) ein Divisor von \(n!\). Für \(n = 1\) ist aber jene Formel durch \((b+1) - b = 1\) zu ersetzen. Fügt man mehrere solcher Relationen, mit Konstanten multipliziert, zusammen, so erhält man die allgemein gültige Formel
\[f(b+1) - f(b) = f'(0), \tag{1.}\]
worin \(f(x)\) irgendeine ganze Funktion von \(x\) bedeutet.

Bewegt sich \(r\) von \(0\) bis \(p-1\), so ist
\[F(x, y) = \sum \binom{y}{r} (x-1)^r \tag{2.}\]
eine ganze Funktion der beiden \emph{Unbestimmten} \(x\) und \(y\), die in bezug auf jede vom \((p-1)\)ten Grade ist. Entwickelt man sie nach Potenzen von \(y\), so ist das Anfangsglied \((r = 0)\) gleich \(1\). Ist \(n\) eine der Zahlen von \(1\) bis \(p-1\), so ist
\[\text{der Koeffizient von } y \text{ in } \binom{y}{n} = \frac{y(y-1)\cdots(y-n+1)}{1 \ldotp 2 \ldotp \cdots n} \text{ gleich } \frac{(-1)^{n-1}}{n}.\]
Daher ist\FA{q-F69-1-3}
\[-F'_y(x, 0) = f(x) = \sum \frac{(1-x)^n}{n}. \tag{3.}\]
Allgemein ist für \(s = 0,\penalty300  1,\penalty300  \cdots p-1\) (aber nicht für \(s \geq p\))
\[F(x, s) = x^s \qquad (s < p).\]
Die Funktion \((p-1)\)ten Grades \(F(0, y)\) hat demnach für \(y = 0\) den Wert \(1\), für \(y = 1,\penalty300  2,\penalty300  \cdots p-1\) den Wert \(0\), und ist mithin\FA{q-F69-1-4}
\[F(0, y) = \frac{(y-1)\cdots(y-p+1)}{1 \ldotp 2 \ldotp \cdots p-1} = \binom{y-1}{p-1}. \tag{4.}\]

Ist \(m\) eine positive ganze Zahl, so ist
\[\begin{aligned} F(x, s) x^m = x^{s+m} &= \sum\limits_{t} \binom{s+m}{t} (x-1)^t \\ &= \sum\limits_{r} \binom{s+m}{r} (x-1)^r + (x-1)^p H_s(x), \end{aligned}\]
wo sich \(r\) von \(0\) bis \(p-1\) bewegt und
\[H_s(x) = \sum\limits_{k} \binom{s+m}{p+k} (x-1)^k \tag{5.}\]
ist. Nun sei \(G(x, y)\) die ganze Funktion \((p-1)\)ten Grades der \emph{Variabeln} \(y\), die für \(y = s\) \((= 0,\penalty300  1,\penalty300  \cdots p-1)\) gleich \(H_s(x)\) ist. Dann stimmen die beiden ganzen Funktionen \((p-1)\)ten Grades von \(y\)
\[F(x, y) x^m = \sum \binom{y+m}{r} (x-1)^r + (x-1)^p G(x, y)\] \NFolio{F69}{202}für die \(p\) Werte \(y = s\), also identisch überein. Demnach ist
\[F(x, y)(x^m - 1) = F(x, y+m) - F(x, y) + (x-1)^p G(x, y). \tag{6.}\]

In dieser Gleichung ersetze ich die Potenzen von \(y\) durch die symbolischen Potenzen von \(mb\). Dann geht sie über in
\[F(x, mb)(x^m - 1) = F(x, m(b+1)) - F(x, mb) + (x-1)^p G(x, mb).\]
Nach (1) und (3) ist aber
\[F(x, m(b+1)) - F(x, mb) = m F'_y(x, 0) = -mf(x),\]
und mithin
\[F(x, mb)(x^m - 1) + mf(x) = (x-1)^p G(x, mb),\]
demnach für \(x = 0\)\FA{q-F69-1-7}
\[F(0, mb) - mpq = G(0, mb). \tag{7.}\]
Hier ist
\[f(0) = \sum \frac{1}{n} = pq,\]
folglich \(q\) \emph{ganz (mod. \(p\))}. So nenne ich einen Bruch, in dessen Nenner \(p\) nicht vorkommt. Setzt man also\FA{q-F69-1-8}
\[F(x, mb) - (F(0, mb) - mpq)(x-1)^{p-1} = m F(x) = m F_m(x) \tag{8.}\]
und\FA{q-F69-1-9}
\[G(x, mb) - G(0, mb) \frac{x^m - 1}{x - 1} = m x G(x) = m x G_m(x), \tag{9.}\]
so ergibt sich die Gleichung\FA{q-F69-1-10}
\[F(x)(x^m - 1) + f(x) = (x-1)^p x G(x), \tag{10.}\]
auf der die folgende Entwicklung beruht.

Von den hier benutzten \textsc{Bernoulli}schen Zahlen enthält nur \(b^{p-1}\) die Primzahl \(p\) im Nenner. Diese Zahl kommt aber in \(m F(x)\) nicht vor, weil nach \Go{de-q-F69-1-4}{(4)} der Koeffizient von \((x-1)^{p-1}\) bis auf \(mpq\) gleich
\[\binom{mb}{p-1} - \binom{mb-1}{p-1} = \binom{mb-1}{p-2} \equiv (mb)^{p-1} - (mb+1)^{p-1}\]
ist, das letztere, was hier nicht weiter gebraucht wird, auf Grund der Kongruenz
\[(y-1)\cdots(y-p+2) \equiv (y-1)\cdots(y-p+1) - y(y-1)\cdots(y-p+2) \equiv (y^{p-1} - 1) - ((y+1)^{p-1} - 1).\]

\NFolio{F69}{203}Da die ganze Funktion \((m-2)\)ten Grades \(G(x)\) gefunden wird, indem man die linke Seite der Gleichung \Go{de-q-F69-1-10}{(10)} durch \(x(x-1)^p\) dividiert, so hat auch diese Funktion \(\pmod{p}\) ganze Koeffizienten. Für \(m = 1\) ist
\[G_1 = 0, \qquad F_1(x) = \frac{f(x)}{1-x}.\]

\Head{\SecMark{F69-s2}{§ 2}§ 2.}
Nach (4), \Go{de-F69-s1}{§ 1} ist
\[(p-1)!\, F(0, y) = (y-1) \cdots (y-p+1) = y^{p-1} - 1 + p\psi(y),\]
wo \(\psi(y)\) eine ganze, ganzzahlige Funktion von \(y\) ist, deren Grad nur \(p-2\) ist. Daher ist
\[(p-1)!\, F(0, mb) = (mb)^{p-1} - 1 + p\psi(mb),\]
also da \(\psi(mb)\) ganz \(\pmod{p}\) ist,
\[(p-1)!\, F(0, mb) \equiv m^{p-1} b^{p-1} - 1. \tag{1.}\]
Eine solche Kongruenz nach dem Modul \(p\) bedeutet, daß die Differenz der beiden Ausdrücke ein Bruch ist, worin der Zähler durch \(p\) teilbar ist, der Nenner aber nicht. Wenn also in einzelnen Gliedern \(p\) im Nenner vorkommt, so müssen sich diese auf beiden Seiten aufheben. Bei der Benutzung solcher Kongruenzen muß man aber besonders vorsichtig sein und darf z. B. oben nicht \(m^{p-1}\) durch \(1\) oder \((p-1)!\) durch \(-1\) ersetzen.

Die Funktion \(G(x, y)\) ist für \(y = s\) gleich der Summe (5), \Go{de-F69-s1}{§ 1}. Sie ist also der Rest \((p-1)\)ten Grades, der bleibt, wenn man die Funktion \((p+m-1)\)ten Grades
\[\sum\limits_{k} \binom{y+m}{p+k} (x-1)^k\]
von \(y\) durch die Funktion \(p\)ten Grades
\[g(y) = y(y-1) \cdots (y-p+1) \tag{2.}\]
oder durch \(\binom{y}{p}\) dividiert. Daher ist \(G(1, y)\) der Rest, den man bei der Division der Funktion \(p\)ten Grades \(\binom{y+m}{p}\) durch \(\binom{y}{p}\) erhält, also gleich
\[G(1, y) = \binom{y+m}{p} - \binom{y}{p}.\]

Nach (1), \Go{de-F69-s1}{§ 1} ist daher
\[G(1, mb) = \frac{m}{p}.\]

\NFolio{F69}{204}Ferner ist nach \Go{de-q-F69-1-7}{(7)}, \Go{de-F69-s1}{§ 1}, und (1)
\[(p-1)!\, G(0, mb) \equiv m^{p-1} b^{p-1} - 1\]
und mithin nach \Go{de-q-F69-1-9}{(9)}, \Go{de-F69-s1}{§ 1}
\[(p-1!\, G(1) \equiv \frac{(p-1)!}{p} - m^{p-1} b^{p-1} + 1.\text{\Sic{f595}}\]

Für \(m = 1\) verschwindet \(G\) identisch. Daher ist (\textsc{Lerch}, Math. Ann. Bd. 60, S. 488)
\[b^{p-1} \equiv \frac{(p-1)!}{p} + 1. \tag{3.}\]
also, falls \(m\) nicht durch \(p\) teilbar ist,
\[F(0, mb) \equiv G(0, mb) \equiv \frac{m^{p-1}}{p} \tag{4.}\]
und folglich nach \Go{de-q-F69-1-9}{(9)}, \Go{de-F69-s1}{§ 1}\FA{q-F69-2-5}
\[G_m(1) \equiv \frac{1-m^{p-1}}{p}. \tag{5.}\]

Demnach ist
\[G_2 \equiv \frac{1-2^{p-1}}{p}. \tag{6.}\]

\Head{\SecMark{F69-s3}{§ 3}§ 3.}
Ist, wenn sich \(n\) von \(1\) bis \(p-1\) bewegt,\FA{q-F69-3-1}
\[(p-1)!\, F(x, y) + (x-1)^{p-1} = \sum f_{p-s}(x) y^s, \tag{1.}\]
so ist \(f_n(x)\) eine ganze, ganzzahlige Funktion \((p-1)\)ten Grades von \(x\),
\[f_1(x) = (x-1)^{p-1}, \qquad f_p(x) = (x-1)^{p-1} + (p-1)! \tag{2.}\]
und nach \Go{de-q-F69-1-3}{(3)}, \Go{de-F69-s1}{§ 1}
\[f_{p-1}(x) = -(p-1)!\, f(x). \tag{3.}\]

Setzt man in der Formel von \textsc{Lagrange}
\[F(x, y) = g(y) \sum \frac{F(x, s)}{g'(s)} \frac{1}{y-s}\]
ein
\[F(x, s) = x^s, \qquad g(y) \equiv y^p - y, \qquad g'(y) \equiv -1,\]
und trennt man das erste Glied von den \(p-1\) andern, so erhält man
\[-F(x, y) \equiv y^{p-1} - 1 + y \sum\limits_{n} \frac{y^{p-1} - n^{p-1}}{y-n} x^n.\]

Folglich ist nach \Go{de-q-F69-3-1}{(1)}
\[f_s(x) \equiv \sum\limits_{n} n^{s-1} x^n \tag{4.}\] \NFolio{F69}{205}und besonders\Rem{15}\FA{q-F69-3-5}
\[f_{p-1}(x) \equiv f(x) = \sum \frac{(1-x)^n}{n} \equiv \sum \frac{x^n}{n} = f(1-x) \equiv \frac{x^p - 1 - (x-1)^p}{p}. \tag{5.}\]

Ferner ist
\[f_1(x) \equiv \sum x^r = \frac{x^p-1}{x-1},\]
und wenn man sich des Zeichens der logarithmischen Ableitung bedient,
\[f_s(x) \equiv D^{s-1}_{l(x)} \frac{x^p-1}{x-1} \equiv (x^p-1) D^{s-1}_{l(x)} \frac{1}{x-1} \equiv (x-1)^p D^{s-1}_{l(x)} \frac{1}{x-1},\]
weil die Ableitungen von \(x^p-1\) kongruent \(0\) sind.

Setzt man
\[D^{s-1}_{l(x)} \frac{1}{x-1} = \frac{g_s(x)}{(x-1)^s},\]
so ist demnach
\[f_s(x) \equiv (x-1)^{p-s} g_s(x).\]

Nun ist
\[\frac{g_s(e^u)}{(e^u-1)^s} = D^{s-1}_u \frac{1}{e^u-1} = D^{s-1}_u \frac{1}{e^{u+v}-1} = D^{s-1}_v \frac{1}{e^{u+v}-1}\]
für \(v = 0\) und mithin
\[\frac{g_s(x)}{(x-1)^s} = D^{s-1}_v \left( \frac{1}{xe^v-1} + 1 \right) = D^s_v l(xe^v-1) \tag{6.}\]
für \(v = 0\).

Nach (4) ist, falls \(s > 1\) ist,
\[f_s(x) \equiv (-1)^{s-1} x^p f_s\left(\frac{1}{x}\right), \qquad f(x) \equiv -x^p f\left(\frac{1}{x}\right). \tag{7.}\]

Nun ist nach \Go{de-q-F69-1-8}{(8)}, \Go{de-F69-s1}{§ 1}\FA{q-F69-3-8}
\[m\left(\frac{1}{2} f(x) - F_m(x)\right) = f_p(x) + m^2 b^2 f_{p-2}(x) + m^4 b^4 f_{p-4}(x) + \cdots + m^{p-3} b^{p-3} f_3(x),\text{\Sic{f596}} \tag{8.}\]
also\FA{q-F69-3-9}
\[F(x) \equiv x^p F\left(\frac{1}{x}\right) + f(x) \tag{9.}\]
und mithin nach \Go{de-q-F69-1-10}{(10)}, \Go{de-F69-s1}{§ 1}
\[G(x) \equiv x^{m-2} G\left(\frac{1}{x}\right). \tag{10.}\]
Demnach ist \(G_3(-1) \equiv 0\) und nach (5), § 2\Rem{15}
\[G_3(x) \equiv \frac{1-3^{p-1}}{2p} (x+1), \qquad G_4(x) \equiv \frac{1-2^{p-1}}{4p} (x^2+6x+1). \tag{11.}\]

\NFolio{F69}{206}Für \(m = 1\) lautet die Gleichung \Go{de-q-F69-3-8}{(8)}\FA{q-F69-3-12}
\[\frac{1}{2}\,\frac{x+1}{x-1} f(x) = f_p(x) + b^2 f_{p-2}(x) + \cdots + b^{p-3} f_3(x).\text{\Sic{f597}} \tag{12.}\]

\Head{\SecMark{F69-s4}{§ 4}§ 4.}
\emph{Wenn} die Gleichung
\[a^p + b^p + c^p = 0\]
durch drei Zahlen erfüllt wird, die nicht durch \(p\) teilbar sind, so genügen, wie \textsc{Kummer} gezeigt hat, die 6 Zahlen
\[-\frac{a}{b}, \quad -\frac{c}{b}, \quad -\frac{a}{c}, \quad -\frac{b}{a}, \quad -\frac{b}{c}, \quad -\frac{c}{a} \tag{1.}\]
den Kongruenzen
\[g_{p-1}(x) \equiv 0, \quad B_n g_{p-2n}(x) = 0, \qquad (n = 1, 2, \ldots \tfrac{1}{2}(p-3))\text{\Sic{f598}}\]
wo \(g_s(x)\) die durch (6), \Go{de-F69-s3}{§ 3} definierte ganze Funktion \((s-1)\)ten Grades ist, oder
\[b^s f_{p-s}(x) \equiv 0 \qquad (s = 0, 1, \ldots p-2). \tag{2.}\]
Ist \(x\) eine dieser 6 Zahlen, so sind sie, da \(a+b+c \equiv 0\) ist, kongruent
\[x, \quad 1-x, \quad \frac{x}{x-1}, \quad \frac{1}{x}, \quad \frac{1}{1-x}, \quad \frac{x-1}{x}.\]
Keine von ihnen ist kongruent \(0\) oder \(1\). Sind sie nicht alle verschieden, so sind sie entweder paarweise kongruent \(-1,\penalty300  2,\penalty300  \frac{1}{2}\), oder, falls \(p = 6n+1\) ist, zu je dreien den Wurzeln der Kongruenz \(x^2-x+1 \equiv 0\).

Jene 6 Zahlen, von denen mindestens 2 verschieden sind, genügen nach \Go{de-q-F69-3-5}{(5)} und (8), \Go{de-F69-s3}{§ 3} den Kongruenzen \(F(x) \equiv 0\) und \(f(x) \equiv 0\), also nach \Go{de-q-F69-1-10}{(10)}, \Go{de-F69-s1}{§ 1} auch der Kongruenz \((m-2)\)ten Grades \(G(x) \equiv 0\). Für \(m = 2\) und \(3\) verschwindet daher \(G\) identisch, und folglich ist nach \Go{de-q-F69-2-5}{(5)}, \Go{de-F69-s2}{§ 2}
\[2^{p-1} \equiv 1 \text{ und } 3^{p-1} \equiv 1 \pmod{p^2}. \tag{3.}\]
Ist also \(m = 2^\alpha 3^\beta\), so ist auch \(m^{p-1} \equiv 1 \pmod{p^2}\), und mithin ist \(G_m(x)\) nach \Go{de-q-F69-2-5}{(5)}, \Go{de-F69-s2}{§ 2} für diese Werte von \(m\) durch \(x-1\) teilbar.

Für jedes \(m\) ist, da nach \Go{de-q-F69-3-5}{(5)}, \Go{de-F69-s3}{§ 3}
\[f(-1) \equiv \frac{2^p-2}{p} \equiv 0\]
ist, nach \Go{de-q-F69-3-9}{(9)}, \Go{de-F69-s3}{§ 3} auch \(F(-1) \equiv 0\) und folglich auch \(G(-1) \equiv 0\). Da \(xf'(x) \equiv f_p(x)\) ist, so ist \(f(x) \pmod{p}\) durch \((x+1)^2\) teilbar (aber nicht durch \((x+1)^3\)) und demnach wegen der Gleichung\NFolio{F69}{207}\FA{q-F69-4-4}
\[(x^m-1) F_m(x) + f(x) = (x-1)^p x G_m(x) \tag{4.}\]
auch \(G_{2n}(x)\). Dies kann man auch erkennen, indem man die Kongruenz (10), \Go{de-F69-s3}{§ 3} differenziert und dann \(x = -1\) setzt. Nach \textsc{Cauchy} ist die Funktion
\[\frac{x^p-1-(x-1)^p}{p} \equiv f(x)\]
durch \(x^2-x+1\) teilbar, also auch \(G_{6n}(x)\). Weil \(G_3 \equiv 0\) ist, so ist \(f(x) \equiv -(x^3-1) F_3(x)\) durch \(x^2+x+1\) teilbar, mithin auch \(G_{3n}(x)\). Die Funktion \(G_4(x)\) verschwindet für \(x = 1,\penalty300  -1,\penalty300  -1\), also identisch. Daher ist \(f(x)\) und \(G_{4n}(x)\) durch \(x^2+1\) teilbar. Die Funktion \(G_6(x)\) ist durch \((x-1)(x+1)^2(x^2-x+1)\) teilbar, also Null, ebenso, falls \(p > 5\) ist, \(G_8(x)\), das durch \((x-1)(x+1)^2(x^2+1)\) teilbar ist, und außerdem noch für zwei Werte (1) verschwindet. Demnach ist \(f(x)\) und \(G_{8n}(x)\) durch \(x^4+1\) teilbar. Also ist
\[(x-1) f(x) \text{ durch } (x^6-1)(x^8-1) \pmod{p}\]
teilbar. Dagegen läßt sich für \(G_5(x)\) auf diesem Wege nur feststellen, daß es einem der beiden Ausdrücke
\[-\frac{5^p-5}{2p}(x^3+1) \text{ oder } \frac{5^p-5}{2p}(x+1)(x-2)(2x-1)\text{\Sic{f599}\Sic{f600}}\]
kongruent ist, dem ersten nur, wenn \(p = 6n+1\) ist. Ist also nicht
\[5^{p-1} \equiv 1 \pmod{p^2},\]
so können die Kongruenzen (1\Sic{f601}) nur die Wurzeln \(-1,\penalty300  2,\penalty300  \frac{1}{2}\) gemeinsam haben oder wenn \(p = 6n+1\) ist, die Wurzeln der Kongruenz \(x^3 \equiv -1\).

\Head{\SecMark{F69-s5}{§ 5}§ 5.}
Da die beiden Funktionen
\[x(x-1)^{p-1} \text{ und } \frac{x^m-1}{x-1}\]
der Grade \(p\) und \(q = m-1\) teilerfremd sind, so kann man zwei ganze Funktionen
\[F(x) \text{ und } G(x)\]
der Grade \(p-1\) und \(q-1\) so bestimmen, daß
\[x(x-1)^{p-1} G(x) - \frac{x^m-1}{x-1} F(x)\]
gleich der gegebenen ganzen Funktion
\[\frac{f(x)}{x-1} = -\sum \frac{(1-x)^{n-1}}{n}\] \NFolio{F69}{208}wird, und weil deren Grad \(p-2 < p+q\) ist, so sind jene Funktionen durch diese Bedingung vollständig bestimmt (\textsc{Jacobi}, \textsc{Crelles} Journ. Bd. 15). Da diese beiden Funktionen \(\pmod{p}\) auch durch die Kongruenz
\[x(x-1)^p G(x) - (x^m-1)\left(F(x) - \frac{1}{2} f(x)\right) \equiv \frac{1}{2}(x^m+1) f(x)\]
völlig bestimmt sind, so erhält man, indem man \(x\) durch \(\frac{1}{x}\) ersetzt, die Relationen \Go{de-q-F69-3-9}{(9)} und (10), \Go{de-F69-s3}{§ 3}.

Ist \(\mu\) eine von \(1\) verschiedene \(m\)te Einheitswurzel, so ist nach \Go{de-q-F69-3-12}{(12)}, \Go{de-F69-s3}{§ 3}
\[(\mu-1)^p \mu G(\mu) = f(\mu) \tag{1.}\]
und mithin nach der Formel von \textsc{Lagrange}
\[m G_m(x) = \frac{(x^m-1)}{x-1} \sum\limits_{\mu} \frac{f(\mu)}{(1-\mu)^{p-1}}\,\frac{1}{x-\mu}. \tag{2.}\]

Da
\[\prod (x-\mu) = \frac{x^m-1}{x-1}, \qquad \prod (1-\mu) = m\]
ist, so sind die Koeffizienten von \(G(x)\) ganz \(\pmod{p}\), und folglich nach \Go{de-q-F69-4-4}{(4)}, \Go{de-F69-s4}{§ 4} auch die von \(F(x)\). Der Zweck der durchgeführten Untersuchung ist also von den beiden in dieser einfachen Weise definierten Funktionen nachzuweisen, daß sich \(F(x)\) aus den \(\frac{1}{2}(p+1)\) Funktionen \(b^s f_{p-s}(x) \pmod{p}\) zusammensetzen läßt (Formel \Go{de-q-F69-3-8}{(8)}, \Go{de-F69-s3}{§ 3}), und daß
\[G(1) \equiv \sum \frac{f(\mu)}{(1-\mu)^p} \equiv \frac{1-m^{p-1}}{p} \tag{3.}\]
ist. Ist nun für eine Primzahl \(p\) \(G_m \equiv 0\), so ist auch \(f(\mu) \equiv 0\). So ergeben sich die Bedingungen
\[1 + \frac{1}{2} + \cdots + \frac{1}{\left[\frac{p}{m}\right]} \equiv 0 \qquad (m = 2, 3, 4, 6, 8) \tag{4.}\]
oder in anderer Form
\[\sum \frac{1}{n} \equiv 0, \qquad n \equiv k \pmod{m}, \tag{5.}\]
wo \(n\) nur die der Zahlen \(1, 2 \cdots p-1\) durchläuft, die \(\pmod{m}\) denselben Rest \(k\) lassen.

\selectlanguage{german}\frenchspacing
\UnitStart{F71}{1}{1910c. Bernoullische Zahlen und Eulersche Polynome}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1910, pp.~809–847}
\NFolio{F71}{809}\ChapTitle{Über die \textsc{Bernoulli}schen Zahlen und die \textsc{Euler}schen Polynome.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
\Center{(Vorgetragen am 14. Juli 1910 [s. oben S. 687].)}
\ShortRule
Die Theorie der \textsc{Bernoulli}schen Zahlen, nach \textsc{Eulers} grundlegenden Entdeckungen eine Zeitlang vernachlässigt, hat infolge ihrer Beziehungen zum \textsc{Fermat}schen Satze und der geistreichen Verallgemeinerung des Hrn. \textsc{Hurwitz} wieder größere Beachtung gefunden. Die vorliegende Darstellung, die namentlich den arithmetischen Teil der Theorie berücksichtigt, enthält außer den bekannten Sätzen, die meist mit vereinfachten Beweisen versehen sind, eine Anzahl neuer Resultate, wozu besonders die Eigenschaften dieser Zahlen nach dem Modul \(2^n\) zählen. Um dem trockenen Gegenstande einen gewissen Reiz zu geben, habe ich auf die Benutzung transzendenter Funktionen verzichtet und gehe daher von der folgenden Definition der \textsc{Bernoulli}schen Zahlen \(h^n\) aus.

Es gibt eine ganze Funktion \((n+1)\)\textsuperscript{ten} Grades, die für jeden ganzzahligen positiven Wert der Variabeln \(x\) gleich
\[S_n(x) = 1^n + 2^n + \cdots + (x-1)^n\]
wird. Ihre Ableitung hat für \(x = 0\) den Wert \(h^n\) und für \(x = 1\) den Wert \((-h)^n\).

Statt der Potenzsummen kann man auch die elementaren symmetrischen Funktionen benutzen. Die Summe der Produkte von je \(n\) verschiedenen der Zahlen \(1,\penalty300  2,\penalty300  \cdots x-1\) ist eine ganze Funktion \(2n\)\textsuperscript{ten} Grades von \(x\), die für \(x = 1,\penalty300  2,\penalty300  \cdots n\) verschwindet, also durch \((x-1)(x-2)\cdots(x-n)\) teilbar ist. Ersetzt man darin \(x\) durch \(-x\), so wird sie für jeden positiven ganzzahligen Wert der neuen Variabeln gleich der Summe der Produkte von je \(n\) gleichen oder verschiedenen der Zahlen \(1, 2 \cdots x\), und, durch \(\binom{x+n}{n}\) dividiert, gleich (\textsc{Wronski})
\[T^n(x) = \frac{n!\,\Delta^x 0^{x+n}}{(x+n)!}.\] \NFolio{F71}{810}Diese Funktion hat für \(x = -1\) den Wert \(h^n\), und ihre Ableitung hat für \(x = 0\) den Wert \(\frac{1}{n}(-h)^n\). \textsc{Lucas}, dem diese Theorie so viel zu verdanken hat, scheint der Gedanke fern gelegen zu haben, \(T^n(x)\) als eine ganze \emph{Funktion einer Variabeln} aufzufassen, deren Werte für alle ganzzahligen Werte von \(x\), mit Ausschluß der Werte \(-1, -2 \cdots -n\) angebbar sind, so daß sie als bekannt angesehen werden, und für \(x = -1\) zur Definition der \textsc{Bernoulli}schen Zahlen benutzt werden kann. Die Bezeichnung der Werte \(T^n(-2), \cdots T^n(-n)\) als \textsc{Bernoulli}sche Zahlen höherer Ordnung oder gar als \emph{ultrabernoullische} Zahlen scheint mir wenig glücklich gewählt und mehr von abschreckender Wirkung zu sein.

Diese Entwicklungen hängen zusammen mit einer, wie ich glaube, neuen Darstellung der \textsc{Bernoulli}schen Zahlen durch Determinanten, deren Elemente nicht, wie in den trivialen Darstellungen, Binomialkoeffizienten, sondern die reziproken Werte der natürlichen Zahlen sind, und die ich aus einer halbvergessenen Formel von \textsc{Euler}
\[f'(x) = \Delta f(x) - \frac{1}{2}\Delta^2 f(x) + \frac{1}{3}\Delta^3 f(x) - \frac{1}{4}\Delta^4 f(x) + \cdots\]
erhalte.

Die \textsc{Euler}schen Zahlen, die man nicht mit den \textsc{Bernoulli}schen auf die gleiche Stufe stellen sollte, werden hier nur als spezielle Werte (für \(x = i\)) der \textsc{Euler}schen Polynome behandelt, die in \textsc{Kummers} Entwicklungen über den \textsc{Fermat}schen Satz eine so wichtige Rolle spielen. Setzt man darin für \(x\) eine primitive \(m\)\textsuperscript{te} Einheitswurzel, so ergeben sich (\textsc{Sylvester}, \emph{Comptes Rendus, tom. 52, S. 163}) die \textsc{Euler}schen Zahlen \(m\)\textsuperscript{ter} Ordnung, die namentlich für \(m = 3\) eine eingehendere Untersuchung verdienten. Für \(m = 2\), also für \(x = -1\) erhält man die Tangentenkoeffizienten, deren Theorie man in den bisherigen Darstellungen nicht scharf genug von der der eigentlichen \textsc{Bernoulli}schen Zahlen geschieden hat.

Die Reste der \textsc{Euler}schen Zahlen nach dem Modul \(2^n\) haben besonders merkwürdige Eigenschaften, die zum Teil \textsc{Stern} entdeckt, aber nicht bewiesen hat. Ebenso beweise ich alle Angaben von \textsc{Sylvester} über ihre Reste nach dem Modul \(p^n\).

Die \textsc{Bernoulli}sche Funktion \(S_n(x)\) spielt hier nicht die große Rolle, wie in andern Darstellungen. Die Anwendung der symbolischen Potenzen \(h^n\) macht ihre Benutzung überflüssig, und den Zweck, dem diese Funktion hauptsächlich dient, erreiche ich (\Go{de-F71-s9}{§ 9}) durch eine eigentümliche Methode, symbolische Differenzengleichungen in wirkliche zu verwandeln.

Auf die \textsc{Mac Laurin}sche Summenformel bin ich nicht eingegangen. Sie leistet im Grunde zu wenig, da sie nur für ganzzahlige Werte \NFolio{F71}{811}von \(x\) Formeln liefert, die man in der Theorie der Gammafunktion und ihrer logarithmischen Ableitungen für unbeschränkte Werte des Arguments braucht.

\Head{\SecMark{F71-s1}{§ 1}§ 1.}
Jede ganze Funktion von \(x\)
\[f(x) = c_0 + c_1 x + c_2 x^2 + \cdots + c_n x^n\]
läßt sich, und zwar nur in einer Art, auf die Form
\[f(x) = a_0 + a_1 x + a_2\, x(x-1) + \cdots + a_n\, x(x-1) \cdots (x-n+1)\]
bringen. Sind ferner die Koeffizienten \(c_0,\penalty300  c_1,\penalty300  \cdots c_n\) ganze Zahlen, so sind es auch \(a_0,\penalty300  a_1,\penalty300  \cdots a_n\). Denn durch Vergleichung der Koeffizienten von \(x^n\) ergibt sich \(a_n = c_n\). Ferner ist
\[f(x) - c_n\, x(x-1) \cdots (x-n+1)\]
eine ganze Funktion \((n-1)\)\textsuperscript{ten} Grades mit ganzzahligen Koeffizienten. Nimmt man für eine solche die drei aufgestellten Behauptungen als erwiesen an, so ergibt sich ihre Richtigkeit für die Funktion \(n\)\textsuperscript{ten} Grades \(f(x)\). Setzt man
\[\binom{x}{n} = \frac{x(x-1) \cdots (x-n+1)}{1 \ldotp 2 \cdots n}, \qquad \binom{x}{0} = 1.\]
so ist\FA{q-F71-1-1}
\[\Delta \binom{x}{n+1} = \binom{x+1}{n+1} - \binom{x}{n+1} = \binom{x}{n}. \tag{1.}\]
Wird also \(f(x)\) auf die Form
\[f(x) = b_0 + b_1 \binom{x}{1} + b_r \binom{x}{2} + \cdots + b_n \binom{x}{n} = \sum b_r \binom{x}{r}\text{\Sic{f602}}\]
gebracht und
\[g(x) = b + \sum b_r \binom{x}{r+1}\]
gesetzt, so ist
\[\Delta g(x) = g(x+1) - g(x) = f(x).\]

Die ganze Funktion \(g(x)\) ist, wenn \(f(x)\) beliebig gegeben ist, durch diese Bedingung bis auf eine additive Konstante \(b\) völlig bestimmt. Denn ist \(g(x) + h(x)\) eine andere, so ist \(h(x+1) = h(x)\), also \(k = h(0) = h(1) = h(2) = \cdots\), und folglich verschwindet \(h(x) - k\) identisch. Die Funktion \(g(x)\) ist vom \((n+1)\)\textsuperscript{ten} Grade, der Koeffizient von \(x^{n+1}\) ist \(\frac{c_n}{n+1}\). Ist \(g(0) = 0\), so setze ich \(g(x) = \Delta^{-1} f(x)\).

Sei \(S_n(x) = \Delta^{-1} x^n\) die ganze Funktion, die durch die Bedingungen\FA{q-F71-1-2}
\[S_n(x+1) - S_n(x) = x^n, \qquad S_n(0) = 0 \tag{2.}\] \NFolio{F71}{812}bestimmt ist (vgl. \textsc{Sonin}, \emph{\textsc{Crelles} Journ. Bd. 116, S. 133}). Dann ist
\[S'_n(x+1) - S'_n(x) = nx^{n-1},\]
und mithin
\[\frac{1}{n}\left(S'_n(x) - S'_n(0)\right) = S_{n-1}(x),\]
weil diese Funktion den Bedingungen genügt, die \(S_{n-1}(x)\) bestimmen. Setzt man also
\[S'_n(x) = h^0 x^n + nh^1 x^{n-1} + \binom{n}{2} h^2 x^{n-2} + \cdots + h^n,\]
so ist
\[S'_{n-1}(x) = h^0 x^{n-1} + (n-1)h^1 x^{n-2} + \binom{n-1}{2} h^2 x^{n-2} + \cdots + h^{n-1}.\text{\Sic{f603}}\]
Dort treten folglich dieselben Konstanten \(h^0,\penalty300  h^1,\penalty300  \cdots h^{n-1}\) auf, wie in \(S'_{n-1}(x)\). Dazu kommt noch die neue Zahl
\[S'_n(0) = h^n. \tag{3.}\]
Die so definierten \textsc{Bernoulli}schen Zahlen \(h^n\) fasse ich nach \textsc{Lucas} und \textsc{Cesàro} als symbolische Potenzen auf und schreibe
\[S'_n(x) = (x+h)^n, \qquad S_n(x) = \frac{1}{n+1}\left((x+h)^{n+1} - h^{n+1}\right). \tag{4.}\]
Setzt man dann in der Gleichung
\[(x+1+h)^n - (x+h)^n = nx^{n-1}\]
\(x = 0\), so erhält man\FA{q-F71-1-5}
\[(h+1)^n = h^n, \qquad (n > 1) \tag{5.}\]
außer für \(n = 1\), wo \((h+1) - h = 1\) ist. Durch diese Rekursionsformel, die \(nh^{n-1}\) durch \(h^{n-2}, \cdots h^1\) und \(h^0 = 1\) ausdrückt, sind die \textsc{Bernoulli}schen Zahlen vollständig bestimmt, und zwar ist \((n+1)!\,h^n\) eine ganze Zahl. Multipliziert man \Go{de-q-F71-1-5}{(5.)} mit einem\Sic{f604} beliebigen Konstanten \(c_n\), setzt \(n = 0,\penalty300  1,\penalty300  2,\penalty300  \cdots\) und addiert die so erhaltenen Gleichungen, so ergibt sich\FA{q-F71-1-6}
\[f(h+1) - f(h) = f'(0), \tag{6.}\]
und wenn man hier \(f(t)\) durch \(f(x+t)\) ersetzt,
\[f(x+h+1) - f(x+h) = f'(x), \quad \Delta^{-1} D f(x) = f(x+h) - f(h), \quad D \Delta^{-1} f(x) = f(x+h).\]
Ist also \(x\) eine positive ganze Zahl, so ist\FA{q-F71-1-7}
\[f'(0) + f'(1) + \cdots + f'(x-1) = f(x+h) - f(h) \tag{7.}\]
und insbesondere
\[0^n + 1^n + \cdots + (x-1)^n = \frac{1}{n+1}\left((x+h)^{n+1} - h^{n+1}\right) = S_n(x). \tag{8.}\]
Für \(n = 0\) ist hier \(0^0 = 1\) zu setzen.

\NFolio{F71}{813}Setzt man \(f(x)=\binom{x}{n+1}\), so ergibt sich aus \Go{de-q-F71-1-1}{(1.)} nach \Go{de-q-F71-1-6}{(6.)}\FA{q-F71-1-9}
\[\binom{h}{n}=\frac{(-1)^n}{n+1},\qquad h(h-1)\cdots(h-n+1)=\frac{(-1)^n n!}{n+1}. \tag{9.}\]

\Head{\SecMark{F71-s2}{§ 2}§ 2.}
Sei \(f(x)\) eine ganze Funktion, deren Koeffizienten ganze Zahlen sind. Bringt man sie auf die Form
\[f(x)=a_0+a_1x+a_2x(x-1)+\cdots+a_nx(x-1)\cdots(x-n+1),\]
so ist nach \Go{de-q-F71-1-9}{(9.)} \Go{de-F71-s1}{§ 1}
\[f(h)=\sum(-1)^r\frac{a_r r!}{r+1}, \tag{1.}\]
wo \(a_r\) eine ganze Zahl ist. Nun ist \(r!\) durch \(r+1\) teilbar, außer wenn \(r+1=2, 4\) oder eine ungerade Primzahl \(p\) ist. Für eine solche ist
\[S_n(p)=0^n+1^n+\cdots+(p-1)^n\equiv 0 \pmod{p}, \tag{2.}\]
auch für \(n=0\), wo \(0^0=1\) ist, aber nicht, wenn \(n>0\) und durch \(p-1\) teilbar ist. Denn ist \(g\) nicht durch \(p\) teilbar, so sind die Zahlen \(0g,\penalty300  1g,\penalty300  \cdots (p-1)g\) den Zahlen \(0,\penalty300  1,\penalty300  \cdots p-1\) kongruent, und mithin ist \(S_n(p)\equiv g^nS_n(p)\). Ist nun \(g\) eine primitive Wurzel von \(p\), so ist nur dann \(g^n\equiv 1\), wenn \(n\) durch \(p-1\) teilbar ist. In diesem Falle ist \(S_n(p)\equiv -1\).

Ist demnach \(\varphi(x)\) eine ganze Funktion \((p-2)\)\textsuperscript{ten} Grades, so ist auch
\[\varphi(0)+\varphi(1)+\cdots+\varphi(p-1)\equiv 0.\]

Ist \(\varphi(x)\) das Aggregat der ersten \(p-1\) Glieder von \(f(x)=\varphi(x)+\psi(x)\), so ist
\[\psi(x)=a_{p-1}x(x-1)\cdots(x-p+2)+a_px(x-1)\cdots(x-p+1)+\cdots,\]
also \(\psi(0)=\psi(1)=\ldots=\psi(p-2)=0\) und
\[\psi(p-1)=a_{p-1}(p-1)!.\]

Mithin ist
\[f(0)+f(1)+\cdots+f(p-1)\equiv a_{p-1}(p-1)! \pmod{p}.\]

Ferner ist
\[f(0)+f(1)+f(2)+f(3)=4a_0+6a_1+8a_2+6a_3\equiv 2a_1+2a_3 \pmod{4},\]
und demnach
\[f(h)=g+\sum\frac{f(0)+f(1)+\cdots+f(p-1)}{p}. \tag{3.}\]
Hier ist \(g\) eine ganze Zahl. Die von \(p\) durchlaufenen Werte sind die Zahl 4 und die ungeraden Primzahlen, die \(\leq n+1\) sind. Der zum Nenner \(p=4\) gehörige Zähler ist eine gerade Zahl. Insbesondere ist\NFolio{F71}{814}
\[h^n-\sum\frac{S_n(p)}{p}\]
eine ganze Zahl, also auch, wenn \(n\) gerade ist,\FA{q-F71-2-4}
\[h^n+\sum\frac{1}{p}, \tag{4.}\]
wo \(p\) nur die Primzahlen durchläuft, wofür \(n\) durch \(p-1\) teilbar ist.

Auf diesem Wege hat zuerst \textsc{Schläfli} (\emph{Quarterly Journ. vol. VI, 1864}; weder in der \emph{Enzyklopädie} noch bei \textsc{Saalschütz} zitiert) das v. \textsc{Staudt-Clausen}sche Theorem zu beweisen unternommen. Viele Autoren haben sich bemüht, den Beweis zu vereinfachen (\textsc{Kluyver}, \emph{Math. Ann. Bd. 53}). Die obige Darstellung unterscheidet sich von den bisherigen besonders dadurch, daß die Werte der ganzen Zahlen \(a_0,\penalty300  a_1,\penalty300  \cdots a_n\) gar nicht berechnet werden.

Da die Funktion \((n+1)\)\textsuperscript{ten} Grades \(S_n(x)\) für \(x=0\) verschwindet, so ist
\[S_n(x)=\sum a_r\, r!\binom{x}{r+1},\]
wo sich \(r\) von 0 bis \(n\) bewegt. Nach \Go{de-q-F71-1-1}{(1.)} und \Go{de-q-F71-1-2}{(2.)} \Go{de-F71-s1}{§ 1} ist daher
\[x^n=\sum a_r\, r!\binom{x}{r}.\]
Mithin ist \(a_r\) eine ganze Zahl und
\[0^n+1^n+\cdots+(p-1)^n\equiv a_{p-1}(p-1)! \pmod{p}.\]
Setzt man in dem Ausdruck
\[\frac{S_n(x)}{x}=\sum\frac{a_r\, r!}{r+1}\binom{x-1}{r}\]
für \(x\) eine positive ganze Zahl, so wird darin jedes Glied eine ganze Zahl, außer wenn \(r+1=2, 4\) oder \(p\) ist. Auch für \(r+1=p\) ist das entsprechende Glied ganz, außer wenn \(n\) durch \(p-1\) teilbar ist, also \(n\) gerade ist. Dann ist aber
\[\binom{x-1}{p-1}=\frac{(x-1)(x-2)\cdots(x-p+1)}{1\ldotp 2\cdots p-1}\]
durch \(p\) teilbar, es müßte denn \(x\) selbst durch \(p\) teilbar sein. Endlich ist \(a_1=1\) und, wenn \(n\) gerade ist, \(2(a_1+a_3)\equiv 1^n+2^n+3^n\equiv 2 \pmod{4}\), also \(a_3\) gerade. Daher ist
\[\frac{S_n(x)}{x}+\sum\frac{1}{p} \tag{5.}\]
eine ganze Zahl (v. \textsc{Staudt}). Hier durchläuft \(p\) nur die in \(x\) aufgehenden Primzahlen, wofür \(n\) durch \(p-1\) teilbar ist.

\NFolio{F71}{815}Ist aber \(n\) ungerade und \(>1\), so ist \(\frac{S_n(x)}{x}\) eine ganze Zahl, außer wenn \(x\equiv 2 \pmod{4}\) ist. Dann ist \(\frac{S_n(x)}{x}+\frac{1}{2}\) eine solche.

\Head{\SecMark{F71-s3}{§ 3}§ 3.}
Ersetzt man in der Gleichung
\[f(h+1)=f(h)+f'(0)\]
die Funktion \(f(t)\) durch \(f(-t)\), so erhält man
\[f(-h-1)=f(-h)-f'(0)\]
und mithin
\[f(h+1)+f(-h-1)=f(h)+f(-h),\]
oder wenn man \(f(t)\) durch \(f(x+t)\) ersetzt,
\[g(x)=f(x+h+1)-f(x-h)=f(x+h)-f(x-h-1)=g(x-1).\]
Daher ist \(g(x)\) eine Konstante, \(g'(x)=0\), und weil dies für jede Funktion \(f(x)\) gilt,\FA{q-F71-3-1}
\[f(-h)=f(h+1)=f(h)+f'(0), \tag{1.}\]
d. h. \(h^{2n+1}=0\), ausgenommen \(h^1=-\frac{1}{2}\). Z. B. ist
\[\binom{h}{n}=\binom{-h-1}{n}=(-1)^n\binom{h+n}{n},\]
also
\[\binom{h+n}{n}=\frac{1}{n+1}. \tag{2.}\]
Ferner ist, falls \(n>1\) ist, \((-h)^n=h^n\), und mithin\FA{q-F71-3-3}
\[S_n(x)=(-1)^{n+1}S_n(1-x)\qquad (n>0), \tag{3.}\]
was auch daraus folgt, daß der Ausdruck rechts den Bedingungen \Go{de-q-F71-1-2}{(2.)} \Go{de-F71-s1}{§ 1} genügt.

Ich nenne einen Bruch \emph{ganz} \(\pmod{m}\), wenn sein Nenner zu \(m\) teilerfremd ist, durch \(m\) \emph{teilbar}, oder kongruent 0 \(\pmod{m}\), wenn außerdem sein Zähler durch \(m\) teilbar ist. Zwei Brüche, die einzeln nicht ganz zu sein brauchen, heißen \emph{kongruent} \(\pmod{m}\), wenn ihre Differenz kongruent 0 ist. Ist ein Bruch ganz, so ist es auch jeder ihm kongruente Bruch.

Ist \(p\) eine ungerade Primzahl und \(x<p\) eine positive ganze Zahl, so ist
\[S_{p-1}(x+1)=1^{p-1}+2^{p-1}+\cdots+x^{p-1}\equiv x \pmod{p}.\]
Die Funktion \(S_{p-1}(x+1)-x\) der Variabeln \(x\) ist also für \(x=0,\penalty300  1,\penalty300  \cdots p-1\) durch \(p\) teilbar. Ist
\[\begin{aligned} S_{p-1}(x+1)-x=a_0+a_1x+a_2x(x-1)+\cdots+a_{p-1}x(x-1)\cdots(x-p+2)\\ +a_px(x-1)\cdots(x-p+1), \end{aligned}\] \NFolio{F71}{816}so ergibt sich durch Koeffizientenvergleichung \(a_p=\frac{1}{p}\). Setzt man aber der Reihe nach \(x=0,\penalty300  1,\penalty300  \cdots p-1\), so erkennt man, daß \(a_0,\penalty300  a_1,\penalty300  2a_2,\penalty300  \cdots (p-1)!\,a_{p-1}\) ganze, durch \(p\) teilbare Zahlen sind. Daher ist identisch
\[\frac{(x+h+1)^p}{p}-x\equiv\frac{1}{p}x(x-1)\cdots(x-p+1) \pmod{p},\]
also nach \Go{de-q-F71-3-1}{(1.)}
\[(x-h)^p-px\equiv x(x-1)\cdots(x-p+1) \pmod{p^2}\]
oder
\[(x+h)^p-px\equiv x(x+1)\cdots(x+p-1) \pmod{p^2}. \tag{4.}\]
Demnach ist
\[h^{p-1}\equiv\frac{(p-1)!}{p}+1 \pmod{p}, \tag{5.}\]
und wenn man
\[x(x-1)\cdots(x-p+1)=x^p+f_1x^{p-1}+\cdots+f_{p-1}x\]
setzt, so ist (\textsc{Glaisher}, \emph{Quarterly Journ. tom. 31, p. 321}).
\[nf_n\equiv -ph^n \pmod{p^2}. \tag{6.}\]

\Head{\SecMark{F71-s4}{§ 4}§ 4.}
Der ursprüngliche v. \textsc{Staudt}sche Beweis läßt sich erheblich vereinfachen, indem man die Kongruenz\FA{q-F71-4-1}
\[S_n(p)\equiv ph^n \pmod{p} \tag{1.}\]
durch Induktion beweist. Es ist \(S_0(p)=p\), und \(S_1(p)=\frac{1}{2}p(p-1)\equiv ph^1 \pmod{p}\), und wenn \(p>2\) ist, sogar \(\pmod{p^2}\). Man kann daher annehmen, daß für jeden Index \(m<n\) die Behauptung schon erwiesen ist. Da \(S_m(p)\) eine ganze Zahl ist, so ist mithin \(ph^m\) ganz \(\pmod{p}\), d. h. der Nenner von \(h^m\) enthält \(p\) höchstens in der ersten Potenz. Nun ist\FA{q-F71-4-2}
\[\begin{aligned} S_n(p)=ph^n+p\frac{n}{2}(ph^{n-1})+p^2\frac{n(n-1)}{2\ldotp 3}(ph^{n-2})+p^3\frac{n(n-1)(n-2)}{2\ldotp 3\ldotp 4}(ph^{n-3})\\ +\cdots+p\frac{p^{r-1}}{r+1}\binom{n}{r}(ph^{n-r})+\cdots, \end{aligned} \tag{2.}\]
woraus die Richtigkeit der Behauptung ersichtlich ist, falls \(p\) ungerade ist.

Ist \(n\) gerade, so ist \(h^{n-1}=h^{n-3}=\ldots=0\), also \(S_n(2)\equiv 2h^n \pmod{2}\), und falls \(n>2\) ist, sogar \(\pmod{4}\).

\NFolio{F71}{817}Ist aber \(n\) ungerade, so ist, da \(S_n(2) = 1\) ist, die Formel \Go{de-q-F71-4-1}{(1.)} nicht richtig. Dagegen ist stets \(2h^n \equiv \frac{1}{2} S_n(4) \pmod{2}\).

Ist also \(n\) gerade, so ist \(h^n - \frac{S_n(p)}{p}\) ein Bruch, dessen Nenner \(p\) nicht enthält. Durchläuft \(p\) die Primzahlen, die \(\leq n+1\) sind, so ist demnach
\[h^n - \sum \frac{S_n(p)}{p}\]
eine ganze Zahl, da der Nenner keine Primzahl enthält. Nun ist
\[S_n(p) = 0^n + 1^n + \cdots + (p-1)^n\]
durch \(p\) teilbar, außer wenn \(n\) durch \(p-1\) teilbar ist, und dann \(\equiv -1 \pmod{p}\). Damit ist der v. \textsc{Staudt}sche Satz bewiesen.

Mit Hilfe der Formel \Go{de-q-F71-4-1}{(1.)} erkennt man aus der Gleichung \Go{de-q-F71-4-2}{(2.)}, daß sogar, falls \(p > 3\) ist,\FA{q-F71-4-3}
\[S_n(p) \equiv p h^n \pmod{p^2} \tag{3.}\]
ist, außer wenn \(n \equiv 1 \pmod{p-1}\) ist, aber auch dann, wenn \(n = 1\) oder durch \(p\) teilbar ist.

Ist \(n \equiv 1 \pmod{p-1}\), also ungerade, so ist \(h^n = 0\) und \(p h^{n-1} \equiv -1 \pmod{p}\) und mithin (auch für \(p = 3\))
\[S_n(p) \equiv -\frac{n}{2} p \pmod{p^2} \qquad (n \equiv 1 \;\mathrm{mod.}\; p-1) \tag{4.}\]
Die Kongruenz \Go{de-q-F71-4-3}{(3.)} gilt daher stets (und auch für \(p = 3\)), wenn \(n < 2p-1\) ist. Nach den \textsc{Newton}schen Formeln ist
\[S_n + f_1 S_{n-1} + \cdots + f_{n-1} S_1 + n f_n = 0 \qquad (n < p-1).\]
Da nun \(f_1,\penalty300  \cdots f_{n-1},\penalty300  S_1,\penalty300  \cdots S_{n-1}\) durch \(p\) teilbar sind, so ist
\[-n f_n \equiv S_n \equiv p h^n \pmod{p^2}\]

Ist \(n\) ungerade, so ist in dem Produkte \(f_r S_{n-r}\) der Faktor mit ungeradem Index sogar durch \(p^2\) teilbar, und mithin ist
\[-n f_n \equiv S_n \equiv p^2 \frac{n}{2} h^{n-1} \pmod{p^3}\]
oder
\[\frac{2 f_n}{p^2} \equiv -h^{n-1} \pmod{p} \qquad (n \text{ \emph{ungerade}}). \tag{5.}\]

\NFolio{F71}{818}In ähnlicher Art findet man aus der Formel \(\frac{(2+h)^{2n+1}}{2n+1} = S^{2n}(2) = 1\)\Sic{f605},
\[(2n+1)(1-2h^{2n}) = 4 \binom{2n+1}{3} (2h^{2n-2}) + 16 \binom{2n+1}{5} (2h^{2n-4}) + \cdots,\]
daß\FA{q-F71-4-6}
\[2h^{2n} \equiv 4n+1 \pmod{16} \tag{6.}\]
ist, außer für \(n = 1\), wo die Kongruenz nur \(\pmod{8}\) gilt\Rem{16}. Schon v. \textsc{Staudt} hat jene Kongruenz \(\pmod{8}\) aufgestellt und als eine Beziehung zwischen der in Formel \Go{de-q-F71-2-4}{(4.)} \Go{de-F71-s2}{§ 2} auftretenden Summe \(\sum \frac{1}{p}\) und der Anzahl der darin vorkommenden Primzahlen \(p\) gedeutet (\textsc{Stern}, \emph{\textsc{Crelles} Journ. Bd. 81}). Dies ist aber nur eine scheinbare Relation, da für jedes System von \(n\) ungeraden Zahlen \(q\) die Summe von \(\sum \frac{1}{q} \equiv n \pmod{2}\) ist, und mehr geeignet, den wahren Charakter der Relation zu verhüllen als klarzulegen. Die eigentliche Quelle der Kongruenz \Go{de-q-F71-4-6}{(6.)} und allgemeinerer ähnlicher Art
\[2h^{2n} \equiv 1 - \frac{4}{3} n \pmod{32} \qquad (n > 2) \tag{7.}\]
\[2h^{2n} \equiv 1 - \frac{4}{3} n - 32 \binom{n}{2} \pmod{2^9} \qquad (n > 4) \tag{8.}\]
werde ich in \Go{de-F71-s6}{§ 6} aufdecken und zugleich den Umstand aufklären, daß sie für die kleinsten Werte von \(n\) nicht gelten.

\Head{\SecMark{F71-s5}{§ 5}§ 5.}
Infolge der Gleichungen \Go{de-q-F71-1-2}{(2.)} \Go{de-F71-s1}{§ 1} und \Go{de-q-F71-3-3}{(3.)} \Go{de-F71-s3}{§ 3} genügt es, den Verlauf der Funktion \(S_n(x)\) in dem Intervall von \(0\) bis \(\frac{1}{2}\) zu verfolgen. Nach \Go{de-q-F71-3-1}{(1.)} \Go{de-F71-s3}{§ 3} ist
\[(2h+1)^{2n-1} = 0.\]

Ich behaupte nun, daß\FA{q-F71-5-1}
\[(-1)^n (x+h)^{2n-1} > 0 \qquad \left(0 < x < \frac{1}{2}\right) \tag{1.}\]
ist. Denn angenommen, dies sei für einen Wert \(n\) bereits bewiesen. Dann ist auch\FA{q-F71-5-2}
\[(-1)^n ((x+h)^{2n} - h^{2n}) > 0. \qquad \left(0 < x \leq \frac{1}{2}\right) \tag{2.}\]
Denn diese Funktion wächst beständig, während sich \(x\) von \(0\) bis \(\frac{1}{2}\) bewegt, weil ihre Ableitung positiv ist; und da sie für \(x = 0\) verschwindet, so ist sie in dem ganzen Intervall positiv. Weil aber die \NFolio{F71}{819}Funktion \((x+h)^{2n+1}\) für \(x = 0\) und \(\frac{1}{2}\) Null ist, so verschwindet ihre Ableitung, also \((x+h)^{2n}\) für einen Wert \(a\) zwischen \(0\) und \(\frac{1}{2}\). Setzt man diesen in \Go{de-q-F71-5-2}{(2.)} ein, so erkennt man, daß\FA{q-F71-5-3}
\[(-1)^{n-1} h^{2n} = B_n > 0 \tag{3.}\]
positiv und von Null verschieden ist.

Die Funktion
\[(-1)^{n+1} (x+h)^{2n+1}\]
verschwindet für keinen Wert \(b\) zwischen \(0\) und \(\frac{1}{2}\). Denn sonst würde sie für die drei Werte \(0,\penalty300  b,\penalty300  \frac{1}{2}\) verschwinden, ihre erste Ableitung für zwei dazwischen liegende Werte, und ihre zweite Ableitung \Go{de-q-F71-5-1}{(1.)} noch für einen Wert zwischen \(0\) und \(\frac{1}{2}\), wider die Voraussetzung. Daher hat diese Funktion beständig dasselbe Zeichen, und da dies für kleine Werte von \(x\) mit dem Zeichen von \((-1)^{n+1} h^{2n}\) übereinstimmt, so ist sie beständig positiv. Diesen einfachen Induktionsbeweis entnehme ich dem Buche des Hrn. \textsc{Seliwanoff} über \emph{Differenzenrechnung}, § 33.

Dagegen hat \textsc{Euler} die Tatsache \Go{de-q-F71-5-3}{(3.)} aus einer Formel festgestellt, die \textsc{Lucas} in folgender Art verallgemeinert hat. Da \(F(x) = S_m(x) S_n(x)\) durch \(x^2\) teilbar ist, so ist \(F'(0) = 0\). Ferner ist nach \Go{de-q-F71-1-2}{(2.)}, \Go{de-F71-s1}{§ 1}
\[F(x+1) - F(x) = x^m S_n(x) + x^n S_m(x) + x^{m+n}.\]
Daher ist
\[h^m S_n(h) + h^n S_m(h) + h^{m+n} = 0\]
oder, wenn das Symbol \(h'\) dasselbe wie \(h\) bedeutet,
\[h^m \frac{(h+h')^{n+1} - h'^{n+1}}{n+1} + h^n \frac{(h+h')^{m+1} - h'^{m+1}}{m+1} = -h^{m+n}, \tag{4.}\]
demnach für \(m = 0\)\FA{q-F71-5-5}
\[(h+h')^n + (n-1) h^n + n h^{n-1} = 0, \tag{5.}\]
also, weil \((-h)^m = h^m\) ist, außer für \(m = 1\),
\[(h-h')^n = (h+h'+1)^n = -(n-1) h^n \qquad (n > 1). \tag{6.}\]
Schreibt man die \textsc{Euler}sche Gleichung \Go{de-q-F71-5-5}{(5.)} in der Form
\[(2n+1) B_n = \underset{r}{\sum}{}_{1}^{n-1} \binom{2n}{2r} B_r B_{n-r}, \tag{7.}\]
so zeigt sie, daß \(B_n\) positiv ist und von \(n = 4\) an beständig wächst.

\NFolio{F71}{820}\Head{\SecMark{F71-s6}{§ 6}§ 6.}
Nach Gleichung \Go{de-q-F71-1-7}{(7.)} \Go{de-F71-s1}{§ 1} ist
\[f'(x) + f'(x+1) + \cdots + f'(x+m-1) = f(x+m+h') - f(x+h'),\]
also wenn man die Potenzen von \(x\) durch die des Symbols \(mh\) ersetzt,
\[f'(mh) + f'(mh+1) + \cdots + f'(mh+m-1) = f(m(h+1)+h') - f(mh+h').\]
Nun ist nach \Go{de-q-F71-1-6}{(6.)} \Go{de-F71-s1}{§ 1}
\[f(m(h+1)+x) - f(mh+x) = m f'(x),\]
demnach die rechte Seite jener Formel gleich \(m f'(h)\). Ersetzt man \(f'\) durch \(f\), so erhält man die Relation\FA{q-F71-6-1}
\[f(mh) + f(mh+1) + \cdots f(mh+m-1) = m f(h).\text{\Sic{f606}} \tag{1.}\]

Ich übergehe die der Formel \Go{de-q-F71-5-5}{(5.)} \Go{de-F71-s5}{§ 5} analogen Relationen, zu denen man für kleine Werte von \(m\) geführt wird, indem man hier \(f(x) = S_n(x)\) setzt.

Aus den Gleichungen\FA{q-F71-6-2}
\[(2h)^n + (2h+1)^n = 2h^n \tag{2.}\]
und\FA{q-F71-6-3}
\[(4h)^n + (4h+1)^n + (4h+2)^n + (4h+3)^n = 4h^n \tag{3.}\]
in Verbindung mit der aus \Go{de-q-F71-3-1}{(1.)} \Go{de-F71-s3}{§ 3} folgenden Formel\FA{q-F71-6-4}
\[(4h+3)^n = (-1)^n (4h+1)^n \tag{4.}\]
ergibt sich
\[2h^n - 2^n h^n = (2h+1)^n = (4h+1)^n. \qquad (n \text{ \emph{gerade}}). \tag{5.}\]

Bezeichnet man diesen Ausdruck als symbolische Potenz mit \(k^n\), so ist auch für jede gerade Funktion \(f(x)\)
\[f(k) = f(2h+1) = f(4h+1),\]
demnach
\[(k^2-1)^m = 2^{2m} (h+h^2)^m = 2^{3m} (h+2h^2)^m.\]

Nun ist
\[2(h+2h^2)^m = (2h^m) + 2m(2h^{m+1}) + 4 \binom{m}{2} (2h^{m+2}) + \cdots,\]
also wenn \(m\) gerade ist, ungerade, aber wenn \(m > 1\) und ungerade ist, genau durch 2 teilbar. Daher ist \((k^2-1)^m\) genau durch \(2^{3m-1}\) oder \(2^{3m}\) teilbar, je nachdem \(m\) gerade oder ungerade ist. Die Zahl
\[\left(\frac{k^2-1}{8}\right)^m = \left(\frac{h+h^2}{2}\right)^m = (h+2h^2)^m\] \NFolio{F71}{821}hat für \(m = 1,\penalty300  2,\penalty300  \cdots 6\) die Werte
\[-\frac{1}{2\ldotp 3}, \frac{1}{2\ldotp 3\ldotp 5}, -\frac{1}{3\ldotp 5\ldotp 7}, \frac{1}{2\ldotp 3\ldotp 5\ldotp 7}, -\frac{1}{3\ldotp 7\ldotp 11}, \frac{191}{2\ldotp 3\ldotp 5\ldotp 7\ldotp 11\ldotp 13}.\]
Nun ist identisch
\[k^{2n} = (1 + (k^2 - 1))^n = 1 + n(k^2 - 1) + \binom{n}{2}(k^2 - 1)^2 + \binom{n}{3}(k^2 - 1)^3 + \cdots\]
und mithin\FA{q-F71-6-6}
\[\begin{aligned} 2h^{2n} - 2^{2n}h^{2n} = 1 &- \frac{2^2}{3}n + \frac{2^5}{3\ldotp 5}\binom{n}{2} - \frac{2^9}{3\ldotp 5\ldotp 7}\binom{n}{3} + \frac{2^{11}}{3\ldotp 5\ldotp 7}\binom{n}{4} \\ &- \frac{2^{15}}{3\ldotp 7\ldotp 11}\binom{n}{5} + \frac{2^{17}\ldotp 191}{3\ldotp 5\ldotp 7\ldotp 11\ldotp 13}\binom{n}{6} - \cdots. \end{aligned} \tag{6.}\]
An dieser Summe ist bemerkenswert, daß in jedem folgenden Gliede der Exponent von 2 um 2 oder 4 Einheiten größer ist als im vorhergehenden. Man kann folglich daraus eine für alle Werte von \(n\) gültige Kongruenz \(\pmod{2^m}\) machen, falls man die Reihe an einer passenden Stelle abbricht. So ergeben die oben hingeschriebenen Glieder den Rest der linken Seite \(\pmod{2^{21}}\). Zwei spezielle Fälle dieser Formel habe ich schon in \Go{de-F71-s4}{§ 4} erwähnt. Analog ist
\[2h^{2n} \equiv 1 - \frac{4}{3}n + \frac{32}{15}\binom{n}{2} - 2^9\binom{n}{3} \pmod{2^{11}} \qquad (n > 5). \tag{7.}\]

An die Stelle der gebrochenen Zahlen kann man links auch die ganzen Zahlen \(2(1 - 2^{2n})h^{2n}\) setzen.

Man kann die Formel \Go{de-q-F71-6-6}{(6.)} auch so in Worte kleiden: Bildet man von den ungeraden Brüchen
\[(2^{2n} - 2)B_n \qquad (n = 1, 2, 3, \cdots)\]
die Summen von je zwei aufeinander folgenden, so sind alle durch 4 teilbar. Die Quotienten sind alle ungerade. Bildet man von ihnen wieder die Summen von je zwei aufeinander folgenden, so sind sie (ausnahmsweise) alle durch 8 teilbar. Die Quotienten sind ungerade, ihre Summen alle durch 16 teilbar, die Quotienten ungerade, ihre Summen durch 4 teilbar, und so sind sie von hier an abwechselnd durch 16 und durch 4 teilbar. Daß diese Eigenschaften der \textsc{Bernoulli}schen Zahlen, soviel ich weiß, bisher der Aufmerksamkeit der Arithmetiker entgangen sind, liegt wohl hauptsächlich daran, daß sie einer Herleitung mit Hilfe der Exponentialfunktion schwer zugänglich sind.

In der obigen Darstellung treten die Summen von je zwei aufeinander folgenden Gliedern einer Reihe auf statt der Differenzen, weil die Zahlen \(k^{2n}\) abwechselnd positiv und negativ sind. Allgemein will ich eine Reihe \(u^0\), \(u^1\), \(u^2, \cdots\), eine \textsc{Stern}sche Reihe (\emph{\textsc{Crelles} Journ. Bd. 79, S. 96}) nennen, wenn sie der folgenden Bedingung genügt: Ist \NFolio{F71}{822}\(p^{s_n}\) die höchste in \(\Delta^n u^0\) enthaltene Potenz der Primzahl \(p\), so ist \(s_n > s_{n-1}\). Aus
\[(u - 1)^n u^r = (u - 1)^n u^0 + r(u - 1)^{n+1} u^0 + \binom{r}{2}(u - 1)^{n+2} u^0 + \cdots\]
folgt (vgl. \emph{\textsc{Jacobis} Werke Bd. 6, S. 174; \textsc{Crelles} Journ. Bd. 36, S. 135})
\[\Delta^n u^r = \Delta^n u^0 + r\Delta^{n+1} u^0 + \binom{r}{2}\Delta^{n+2} u^0 + \cdots.\]
Mithin sind in einer \textsc{Stern}schen Reihe die \(n\)\textsuperscript{ten} Differenzen
\[\Delta^n u^0, \Delta^n u^1, \Delta^n u^2, \cdots\]
alle genau durch \(p^{s_n}\) teilbar.

\Head{\SecMark{F71-s7}{§ 7}§ 7.}
Man hat die Rekursionsformel
\[(1 - h)^{m+1} = (-h)^{m+1} + m + 1\]
mit den \textsc{Newton}schen Formeln verglichen. Setzt man in der Gleichung
\[\frac{1}{m!} + \underset{r}{\sum}{}_{0}^{m} \frac{(-1)^{r+1} h^r}{(m + 1 - r)!\, r!} = 0\]
ein
\[f_n = \frac{1}{(n + 1)!}, \quad s_n = \frac{(-1)^{n+1} h^n}{n!},\]
so lautet sie
\[s_m + f_1 s_{m-1} + \cdots + f_{m-1} s_1 + m f_m = 0,\]
da
\[\frac{1}{m!} - \frac{1}{(m + 1)!} = m f_m\]
ist. Sind also \(z_1, \cdots z_{n-1}\) die Wurzeln der Gleichung
\[z^{n-1} + f_1 z^{n-2} + \cdots + f_{n-1} = 0,\]
so ist, falls \(m < n\) ist, \(s_m\) die Summe ihrer \(m\)\textsuperscript{ten} Potenzen. Setzt man \(z = \frac{1}{x}\), so folgt daraus:

\emph{Sind \(0,\penalty300  x_1,\penalty300  \cdots x_{n-1}\) die Wurzeln der Gleichung}\FA{q-F71-7-1}
\[x + \frac{x^2}{1\ldotp 2} + \cdots + \frac{x^n}{n!} = 0, \tag{1.}\]
\emph{und ist \(0 < m < n\), so ist}\FA{q-F71-7-2}
\[\frac{(-h)^m}{m!} = -\underset{r}{\sum}{}_{1}^{n-1} \frac{1}{x_r^m}. \tag{2.}\]

\NFolio{F71}{823}Nach einem Satze von \textsc{Hermite} sind diese Wurzeln alle imaginär, mit Ausnahme von einer, wenn \(n\) gerade ist. Die Formel bleibt auch richtig, wenn \(n\) unendlich groß wird. Dann sind \(\pm 2\pi i r\) die Wurzeln der Gleichung \(e^x = 1\), und es ist
\[\frac{(2\pi i h)^{2n}}{(2n)!} = -2 \underset{r}{\sum}{}_{1}^{\infty} \frac{1}{r^{2n}} = -2\zeta(2n), \tag{3.}\]
also weil
\[\zeta(1 - s) = \frac{2}{(2\pi)^s} \cos\left(\frac{\pi}{2}s\right)\Gamma(s)\zeta(s),\]
und \(\zeta(0) = -\frac{1}{2}\) ist (\textsc{Lipschitz}, \emph{\textsc{Crelles} Journ. Bd. 96}).
\[n\zeta(1 - n) = (-1)^{n-1} h^n. \tag{4.}\]
Diese Formel umfaßt alle seit \textsc{Abel} entwickelten Darstellungen der \textsc{Bernoulli}schen Zahlen als bestimmte Integrale.

Mit Hilfe der bekannten Darstellungen der Potenzsummen der Wurzeln einer Gleichung durch ihre Koeffizienten kann man aus \Go{de-q-F71-7-2}{(2.)} fertige, aber wenig brauchbare Darstellungen für die \textsc{Bernoulli}schen Zahlen ableiten. Allgemeinere Formeln dieser Art hat \textsc{Kronecker} gefunden, indem er die Gleichung \Go{de-q-F71-7-1}{(1.)} durch eine andere ersetzt, worin beliebig viele unbestimmte Größen vorkommen. Eine von der obigen wesentlich verschiedene Beziehung zu den Potenzsummen der Wurzeln von zwei Gleichungen werde ich in \Go{de-F71-s11}{§ 11} entwickeln.

Die einfachsten Ausdrücke für die \textsc{Bernoulli}schen Zahlen ergeben sich aus der Differenzrechnung. Aus den symbolischen Formeln
\[\Delta u^r = (u - 1)u^r, \; \Delta^n u^r = (u - 1)^n u^r, \; f(\Delta)u^r = f(u - 1)u^r, \; (1 + \Delta)^n u^r = u^{r+n}\]
folgt, wenn man \(u^r\) durch \(f(r)\) ersetzt,
\[f(m) = (1 + \Delta)^m f(0) = \sum \binom{m}{r} \Delta^r f(0)\]
und mithin identisch (\textsc{Newton})\FA{q-F71-7-5}
\[f(x) = \sum\limits_{r} \binom{x}{r} \Delta^r f(0), \tag{5.}\]
weil diese Gleichung \(n\)\textsuperscript{ten} Grades für jede positive Zahl \(x = m\) gilt. Nach \Go{de-q-F71-1-9}{(9.)} \Go{de-F71-s1}{§ 1} ist folglich
\[f(h) = \sum (-1)^r \frac{1}{r + 1} \Delta^r f(0), \tag{6.}\]
und wenn man \(f(t)\) durch \(f(x + t)\) ersetzt,
\[f(x + h) = \sum (-1)^r \frac{1}{r + 1} \Delta^r f(x),\] \NFolio{F71}{824}also für \(x = 1\) nach \Go{de-q-F71-3-1}{(1.)} \Go{de-F71-s3}{§ 3}
\[f(-h) = \sum (-1)^r \frac{1}{r + 1} \Delta^r f(1)\]
oder weil
\[\Delta^r f(1) - \Delta^r f(0) = \Delta^{r+1} f(0)\]
ist,
\[f(-h) - f(0) = \sum (-1)^{r+1} \frac{1}{r(r + 1)} \Delta^r f(0). \tag{7.}\]
Insbesondere ist\FA{q-F71-7-8}
\[h^n = \sum (-1)^r \frac{1}{r + 1} \Delta^r 0^n = (-1)^n \sum (-1)^{r+1} \frac{1}{r(r + 1)} \Delta^r 0^n. \tag{8.}\]

Aus der Grundformel\FA{q-F71-7-9}
\[f(x + z) = \sum \binom{z}{r} \Delta^r f(x) \tag{9.}\]
folgt
\[\begin{aligned} \sum \binom{z}{r} \Delta^r (x f(x)) = (x + z) f(x + z) &= \sum (x + z) \binom{z}{r} \Delta^r f(x) \\ &= \sum (x + r) \binom{z}{r} \Delta^r f(x) + \sum (r + 1) \binom{z}{r + 1} \Delta^r f(x) \end{aligned}\]
und daraus durch Koeffizientenvergleichung
\[\Delta^r (x f(x)) = (x + r)\Delta^r f(x) + r\Delta^{r-1} f(x) = x\Delta^r f(x) + r\Delta^{r-1} f(x + 1), \tag{10.}\]
z. B.\FA{q-F71-7-11}
\[\Delta^r 0^{n+1} = r(\Delta^r 0^n + \Delta^{r-1} 0^n) = r\Delta^{r-1} 1^n. \tag{11.}\]

Setzt man aber \(x = h\), \(z = 0\)\Sic{f607}, \(f(x) = x^n\), so erhält man\FA{q-F71-7-12}
\[h^{n+1} = \sum (-1)^{r+1} \frac{1}{(r + 1)(r + 2)} \Delta^r 0^n, \qquad h^n + h^{n+1} = \sum (-1)^r \frac{1}{r + 2} \Delta^r 0^n. \tag{12.}\]
Besondere Fälle der Gleichung \Go{de-q-F71-7-9}{(9.)} sind
\[x^n = \sum \binom{x}{r} \Delta^r 0^n = (-1)^n \sum (-1)^r \binom{x + r}{r} \Delta^r 1^n. \tag{13.}\]
Daraus folgt, wie in \Go{de-F71-s1}{§ 1},
\[S_n(x) = \sum \binom{x}{r + 1} \Delta^r 0^n = (-1)^n \sum (-1)^r \binom{x + r}{r + 1} \Delta^r 1^n. \tag{14.}\]

Setzt man
\[g_n(x) = \sum (-1)^r \Delta^r 0^n \frac{1}{x + r}, \qquad g_n(1) = h^n, \qquad g_n(2) = h^n + h^{n+1},\]
so ist nach \Go{de-q-F71-7-11}{(11.)}
\[\begin{aligned} \Delta g_n(x) &= \sum (-1)^r \Delta^r 0^n \left(\frac{1}{x + r + 1} - \frac{1}{x + r}\right) = \sum (-1)^{r-1} (\Delta^{r-1} 0^n + \Delta^r 0^n) \frac{1}{x + r} \\ &= \sum (-1)^{r-1} \Delta^r 0^{n-1} \frac{1}{r(x + r)} = \frac{1}{x} \sum (-1)^r \Delta^r 0^{n-1} \left(\frac{1}{x + r} - \frac{1}{r}\right), \end{aligned}\text{\Sic{f608}\Sic{f609}}\] \NFolio{F71}{825}und mithin, weil nach \Go{de-q-F71-7-5}{(5.)} \(\sum (-1)^r \frac{1}{r} \Delta^r 0^n = 0\) ist,
\[x \Delta g_n(x) = g_{n+1}(x), \qquad g_1(x) = -\frac{1}{x+1} = x \Delta \frac{1}{x}\]
und folglich (\textsc{Bauer}, \emph{\textsc{Crelles} Journ. Bd. 58, S. 296})
\[\sum (-1)^r \Delta^r 0^r \frac{1}{x+r} = (x\Delta)^n \frac{1}{x}.\text{\Sic{f610}} \tag{15.}\]

So merkwürdig diese Formel ist, so scheint doch die Funktion \(g_n(x)\) von geringer Bedeutung zu sein.

Die Formel
\[z^n = \sum \frac{1}{r!} \Delta^r 0^n \, z(z-1) \cdots (z-r+1)\]
kann man auch in der Gestalt
\[\sum \frac{1}{r!} \Delta^r 0^n x^r D_x^r x^z = z^n e^{zl(x)} = D_{l(x)}^x x^z\text{\Sic{f611}}\]
schreiben. Folglich ist auch identisch für jede Funktion \(y\) von \(x\)\FA{q-F71-7-16}
\[\sum \frac{1}{r!} \Delta^r 0^n x^r \frac{d^r y}{dx^r} = \frac{d^n y}{dl(x)^n}, \tag{16.}\]
weil eine lineare Differentialgleichung \(n\)\textsuperscript{ter} Ordnung nicht mehr als \(n\) linear unabhängige Integrale \(x^0,\penalty300  x^1,\penalty300  x^2,\penalty300  \cdots x^z,\penalty300  \cdots\) haben kann.

\Head{\SecMark{F71-s8}{§ 8}§ 8.}
Die entwickelten symbolischen Formeln zeigen eine Analogie mit den Eigenschaften einer periodischen Funktion \(\varphi(u)\), was ja aus der transzendenten Definition der \textsc{Bernoulli}schen Zahlen
\[\frac{v}{e^v-1} = e^{hv}, \qquad \frac{e^v}{e^v-1} = \sum \frac{(-h)^n v^{n-1}}{n!}, \tag{1.}\]
deren zweite mit \Go{de-q-F71-7-2}{(2.)} \Go{de-F71-s7}{§ 7} übereinstimmt, leicht erklärlich ist. Die Eigenschaft \Go{de-q-F71-3-1}{(1.)} \Go{de-F71-s3}{§ 3} entspricht der Beziehung zwischen \(\varphi(u)\) und \(\varphi(-u)\), die Formel \Go{de-q-F71-5-5}{(5.)} \Go{de-F71-s5}{§ 5} dem Additionstheorem, die Gleichung \Go{de-q-F71-6-1}{(1.)} \Go{de-F71-s6}{§ 6} dem Multiplikationstheorem. Durch diese Analogie bin ich darauf geführt worden, auch die Methode der Periodenteilung oder der \textsc{Lagrange}schen Resolvente auf die \textsc{Bernoulli}schen Zahlen zu übertragen.

Ist \(\varrho\) eine von 1 verschiedene Wurzel der Gleichung \(\varrho^m = 1\), so setze ich\FA{q-F71-8-2}
\[\begin{aligned} (mh)^n + \varrho^{-1}(mh+1)^n + \varrho^{-2}(mh+2)^n + \cdots &+ \varrho^{-m+1}(mh+m-1)^n \\ &= \frac{m\varrho}{1-\varrho} n H^{n-1}(\varrho), \end{aligned} \tag{2.}\] \NFolio{F71}{826}und nenne die hier auftretenden neuen symbolischen Potenzen \(H^n = H^n(\varrho)\) \textsc{Euler}sche Zahlen, und zwar \(m\)\textsuperscript{ter} Ordnung, wenn \(\varrho\) eine primitive \(m\)\textsuperscript{te} Einheitswurzel ist. Der Faktor\FA{q-F71-8-3}
\[\frac{m\varrho}{1-\varrho} = \varrho^{-1} + 2\varrho^{-2} + \cdots (m-1)\varrho^{-m+1}\text{\Sic{f612}} \tag{3.}\]
ist so gewählt, daß \(H^0 = 1\) ist, was für die symbolische Rechnung eine große Vereinfachung bedeutet. Die Größe \(H^n\) ist von \(n\), \(\varrho\) und \(m\) abhängig.

Ist wieder \(f(t)\) eine ganze Funktion von \(t\), so ist
\[f(mh) + \varrho^{-1} f(mh+1) + \cdots + \varrho^{-m+1} f(mh+m-1) = \frac{m\varrho}{1-\varrho} f'(H), \tag{4.}\]
also wenn man \(f(t)\) durch \(\varrho^{-1} f(t+1)\) ersetzt,
\[\varrho^{-1} f(mh+1) + \varrho^{-2} f(mh+2) + \cdots + \varrho^{-m} f(mh+m) = \frac{m}{1-\varrho} f'(H+1).\]

Nun ist
\[f(m(h+1)) = f(mh) + mf'(0)\]
und mithin, wenn man \(f'\) durch \(f\) ersetzt,
\[f(H+1) = \varrho f(H) + (1-\varrho) f(0), \tag{5.}\]
demnach \((H+1)^n = \varrho H^n\). Es bestimmt aber die Rekursionsformel
\[(H+1)^n = xH^n \qquad (n>0) \tag{6.}\]
ein System von rationalen Funktionen der Variabeln \(x\)
\[H^0 = 1, \quad H^1 = \frac{1}{x-1}, \quad H^2 = \frac{1+x}{(x-1)^2}, \quad H^3 = \frac{1+4x+x^2}{(x-1)^3}, \cdots,\]
allgemein
\[H^n(x) = \frac{R_n(x)}{(x-1)^n}, \tag{7.}\]
wo \(R_n(x)\) eine ganze Funktion \((n-1)\)\textsuperscript{ten} Grades mit ganzzahligen Koeffizienten ist. Diese Funktionen \(R_n(x)\) nenne ich die \emph{\textsc{Euler}schen Polynome}, trotzdem \textsc{Euler}, \emph{Calc. diff. II, Cap. VII, Nr. 178} davor warnt, die Einheitswurzel \(\varrho\) durch eine Veränderliche \(x\) \((p)\) zu ersetzen: \emph{Ex his perspicuum est, nisi \(p\) determinatum numerum significet, parum utilitatis hinc ad summas serierum proxime exhibendas redundare.} Die näherungsweise Summation von Reihen ist aber auch eine der geringsten Verwendungen dieser merkwürdigen Funktionen.

Das Ergebnis der obigen Entwicklung ist, daß \(H^n(\varrho)\) der Wert einer rationalen Funktion \(H^n(x)\) für \(x = \varrho\) ist, und daß diese von \(m\) ganz unabhängig ist. Ist also \(m = rs\) und \(\varrho\) eine \(r\)\textsuperscript{te} Einheitswurzel, so ist
\[\frac{1}{rs} ((rsh)^n + \varrho(rsh+1)^n + \cdots + \varrho^{rs-1}(rsh+rs-1)^n)\]
von \(s\) unabhängig.

\NFolio{F71}{827}Aus der Gleichung
\[(mh)^n + (mh+1)^n + (mh+2)^n + \cdots + (mh+m-1)^n = mh^n \tag{8.}\]
und der mit \(\varrho^l\) multiplizierten Gleichung \Go{de-q-F71-8-2}{(2.)} folgt durch Addition
\[(mh+l)^n = h^n - n \sum\limits_{\varrho} \frac{\varrho^{l+1} R_{n-1}(\varrho)}{(\varrho-1)^n},\]
wo \(\varrho\) die \(m-1\) von 1 verschiedenen \(m\)\textsuperscript{ten} Einheitswurzeln durchläuft. Demnach ist
\[m^n \frac{(mh+l)^n - h^n}{n} \tag{9.}\]
eine \emph{ganze} Zahl, weil \Go{de-q-F71-8-3}{(3.)} eine solche ist. Läßt man den Faktor \(m^n\) weg, so erhält man einen Bruch, dessen Nenner nur solche Primzahlen \(p\) enthält, die in \(m\) aufgehen. Anderseits enthält er nur Primzahlen, die in \(n\) oder in den Nennern der \textsc{Bernoulli}schen Zahlen aufgehen, die im Zähler vorkommen. Genügt \(p\) beiden Bedingungen, und ist \(r < n\), so ist \(h^r\) mit einer Potenz von \(m\) multipliziert, und \(mh^r\) enthält \(p\) nicht im Nenner. Ist aber \(n\) gerade, so ist \(h^n\) mit \(m^n - 1\) multipliziert. Ist also \(n'\) der Nenner von \(h^n\), aber gleich 1, falls \(n\) ungerade ist, und ist \(m'\) der größte gemeinsame Divisor von \(m^n\) und \(nn'\), so ist schon\FA{q-F71-8-10}
\[m' \frac{(mh+l)^n - h^n}{n} \tag{10.}\]
eine ganze Zahl, also da \(mn\) durch \(m'\) teilbar ist, stets
\[m((mh+l)^n - h^n). \tag{11.}\]
Dabei ist vorausgesetzt, daß \(l\) eine der Zahlen \(0,\penalty300  1,\penalty300  \cdots m-1\) ist. Die Resultate gelten aber für jedes \(l\), weil
\[\frac{1}{n}(mh+m+l)^n = \frac{1}{n}(mh+l)^n + ml^{n-1}\]
ist. Speziell ist für \(l = 0\)\FA{q-F71-8-12}
\[m'(m^n-1)\frac{h^n}{n}, \qquad m^n(m^n-1)\frac{h^n}{n}, \qquad m(m^n-1)h^n \tag{12.}\]
eine ganze Zahl. Daraus folgt:

\emph{Der Nenner von \(\frac{h^n}{n}\) enthält keine andere Primzahl als der Nenner von \(h^n\) selbst.}

Oder wenn \(n\) durch \(p^r\) teilbar ist, und nicht durch \(p-1\), so ist der Zähler von \(h^n\) durch \(p^r\) teilbar.

Durch Subtraktion von \Go{de-q-F71-8-10}{(10.)} und \Go{de-q-F71-8-12}{(12.)} ergibt sich, daß
\[m' \frac{(mh+l)^n - (mh)^n}{n} = m' m^n S_{n-1}\left(\frac{l}{m}\right) \tag{13.}\] \NFolio{F71}{828}eine ganze Zahl ist. Die nämliche Überlegung wie oben zeigt, daß es genügt, hier für \(m'\) den größten gemeinsamen Teiler von \(n\) und \(m^n\) zu nehmen.

\Head{\SecMark{F71-s9}{§ 9}§ 9.}
Die weiteren Fortschritte in der Theorie der \textsc{Bernoulli}schen Zahlen \(h^n\) sind von der Untersuchung der \textsc{Euler}schen Polynome
\[R_n(x) = (x-1)^n H^n(x) \tag{1.}\]
abhängig, die durch die Rekursionsformel\FA{q-F71-9-2}
\[f(H+1) = xf(H) + f(0)(1-x) \tag{2.}\]
bestimmt sind. Ersetzt man darin \(x\) durch \(\frac{1}{x}\), so erhält man
\[xf(H'+1) = f(H') - f(0)(1-x),\]
wo \(H'^n = H^n\left(\frac{1}{x}\right)\) ist. Ersetzt man dagegen \(f(t)\) durch \(f(-t)\), so findet man
\[f(-H-1) = xf(-H) + f(0)(1-x)\]
und mithin, wenn man noch \(f(t)\) durch \(f(t+z)\) ersetzt,
\[g(z) = (f(H'+z) - f(-H+z-1)) = x(f(H'+z+1) - f(-H+z)) = xg(z+1),\]
folglich \(g(z) = 0\). Denn wäre \(g(z) = kz^m + \cdots\) vom \(m\)\textsuperscript{ten} Grade, so wäre \(k = xk\). Folglich ist
\[f(H') = f(-H-1) \qquad \left(H'(x) = H\left(\frac{1}{x}\right)\right), \tag{3.}\]
also
\[H^n\left(\frac{1}{x}\right) = (-1)^n x H^n(x), \quad x^{n-1} R_n\left(\frac{1}{x}\right) = R_n(x) \qquad (n>0). \tag{4.}\]
Setzt man\FA{q-F71-9-5}
\[R_n(x, y) = y^{n-1} R_n\left(\frac{x}{y}\right), \tag{5.}\]
so ist demnach diese ganze homogene Funktion \((n-1)\)\textsuperscript{ten} Grades symmetrisch\FA{q-F71-9-6}
\[R_n(y, x) = R_n(x, y). \tag{6.}\]

Aus der Gleichung \Go{de-q-F71-9-2}{(2.)} folgt
\[f(H+z+1) = xf(H+z) + (1-x)f(z),\]
mithin, wenn \(H'\) dasselbe wie \(H\) bedeutet,
\[f(H+H'+1) = xf(H+H') + (1-x)f(H).\] \NFolio{F71}{829}Ersetzt man in \Go{de-q-F71-9-2}{(2.)} \(f(t)\) durch \(tf(t)\), so erhält man
\[(H+1)f(H+1) = xHf(H),\]
und folglich ist, falls man noch \(f(t)\) durch \(f(t+z)\) ersetzt,
\[\begin{aligned} g(z+1) &= xf(H+H'+z+1)+(1-x)(H+1)f(H+z+1)\\ &= x(xf(H+H'+z)+(1-x)(H+1)f(H+z)) = xg(z), \end{aligned}\]
also \(g(z) = 0\) oder\FA{q-F71-9-7}
\[f(H+H'+1) = -(1-x)Hf(H) \qquad (H' = H). \tag{7.}\]

Jetzt sei \(H'^n\) das, was aus \(H^n\) wird, wenn man \(x\) durch \(x'\) ersetzt, dann ist
\[\begin{aligned} f(H+H'+1) &= xf(H+H')+(1-x)f(H'),\\ f(H+H'+1) &= x'f(H+H')+(1-x')f(H), \end{aligned}\]
mithin
\[(x'-x)f(H+H'+1) = x'(1-x)f(H')-x(1-x')f(H)\]
und speziell
\[(H+H'+1)^n = (1-x)(1-x')\left(\frac{x'H'^n}{1-x'}-\frac{xH^n}{1-x}\right):(x'-x).\]
Setzt man jetzt \(x' = x\), so wird die linke Seite nach \Go{de-q-F71-9-7}{(7.)} gleich \(-(1-x)H^{n+1}\). Demnach ist
\[\frac{H^{n+1}}{1-x} = -D_x\frac{xH^n}{1-x}\]
oder\FA{q-F71-9-8}
\[\frac{R_n}{(1-x)^{n+1}} = D_x\frac{xR_{n-1}}{(1-x)^n}, \tag{8.}\]
demnach\FA{q-F71-9-9}
\[R_{n+1}(x) = (nx+1)R_n(x)+x(1-x)R'_n(x) = (n+1)xR_n(x)+(1-x)D(xR_n(x)) \tag{9.}\]
und noch einfacher nach \Go{de-q-F71-9-5}{(5.)}
\[R_{n+1}(x,y) = \frac{\partial(xyR_n)}{\partial x}+\frac{\partial(xyR_n)}{\partial y}. \tag{10.}\]
Daraus ergibt sich aufs neue die Formel \Go{de-q-F71-9-6}{(6.)}, und zugleich erkennt man, daß die Koeffizienten von \(R_n(x)\) positive ganze Zahlen sind. Die wiederholte Anwendung der Formel \Go{de-q-F71-9-8}{(8.)} führt zu dem Resultate\FA{q-F71-9-11}
\[\frac{xR_n(x)}{(1-x)^{n+1}} = D^n_{l(x)}\frac{1}{1-x}. \tag{11.}\]

Aus \Go{de-q-F71-9-9}{(9.)} schließt man leicht, daß die \(n-1\) Wurzeln der Gleichung \(R_n(x) = 0\) alle reell, negativ und verschieden sind und paarweise reziprok außer der Wurzel \(-1\) für ein gerades \(n\). Nimmt man dazu \NFolio{F71}{830}die beiden Zahlen \(0\) und \(-\infty\), so liegt zwischen je zwei aufeinander folgenden dieser \(n+1\) Größen eine und nur eine der \(n\) Wurzeln der Gleichung \(R_{n+1}(x) = 0\).

\Head{\SecMark{F71-s10}{§ 10}§ 10.}
Setzt man in der Gleichung \Go{de-q-F71-9-2}{(2.)} \Go{de-F71-s9}{§ 9}
\[f(z) = \binom{z}{n}, \qquad f(z+1)-f(z) = \binom{z}{n-1},\]
so erhält man
\[\binom{H}{n} = \frac{1}{x-1}\binom{H}{n-1}\]
und mithin\FA{q-F71-10-1}
\[\binom{H}{n} = \left(\frac{1}{x-1}\right)^n, \qquad \binom{H+n}{n} = \left(\frac{x}{x-1}\right)^n, \tag{1.}\]
das letztere, indem man \(x\) durch \(\frac{1}{x}\) ersetzt. Nun ist
\[f(z) = \sum \Delta^r f(0)\binom{z}{r}, \qquad f(-z) = \sum (-1)^r \Delta^r f(1)\binom{z+r}{r}\]
und folglich\FA{q-F71-10-2}
\[f(H) = \sum \Delta^r f(0)\frac{1}{(x-1)^r}, \qquad f(-H) = \sum \Delta^r f(1)\left(\frac{x}{1-x}\right)^r, \tag{2.}\]
also wenn man in der zweiten \(f(z) = (z-1)^n\) setzt (\textsc{Cesàro}, \emph{Nouv. Ann. tom. V, 1886, S. 315}),
\[\frac{xR_n(x)}{(1-x)^n} = \sum \Delta^r 0^n\left(\frac{x}{1-x}\right)^r, \tag{3.}\]
oder wenn man in der ersten \(f(z) = z^n\) setzt,\FA{q-F71-10-4}
\[R_n(x) = \sum \Delta^r 0^n(x-1)^{n-r}, \tag{4.}\]
und wenn man diesen Ausdruck in \Go{de-q-F71-9-9}{(9.)} \Go{de-F71-s9}{§ 9} einsetzt,\FA{q-F71-10-5}
\[xR_{n-1}(x) = \sum \frac{1}{r}\Delta^r 0^n(x-1)^{n-r}. \tag{5.}\]

Diese Darstellungen und die Differentialgleichung \Go{de-q-F71-9-9}{(9.)} \Go{de-F71-s9}{§ 9} hängen mit der Beziehung \Go{de-q-F71-7-11}{(11.)} \Go{de-F71-s7}{§ 7} nahe zusammen. Aus ihnen ergibt sich die Formel\FA{q-F71-10-6}
\[\frac{1}{(n-r)!}R_n^{n-r}(1) = \Delta^r 0^n, \qquad R_n(1) = n!, \tag{6.}\]
mittels deren die Gleichung \Go{de-q-F71-7-16}{(16.)} \Go{de-F71-s7}{§ 7} auf die Gestalt
\[D^n_{l(x)}f(x) = \frac{1}{n!}D^n_z(f(xz)R_n(z)) \qquad (z = 1) \tag{7.}\]
gebracht werden kann.

\NFolio{F71}{831}Die Beziehungen der Funktionen \(R_n\) und \(R_{n-1}\) zu der \textsc{Bernoulli}schen Zahl \(h^n\) werden uns noch ausführlich beschäftigen. Nach \Go{de-q-F71-7-8}{(8.)} \Go{de-F71-s7}{§ 7} können sie zunächst in der Form
\[h^n = \int\limits_{-\infty}^{0}\frac{R_n(x)\,dx}{(x-1)^{n+2}} = \int\limits_{-\infty}^{0}\frac{xR_n(x)\,dx}{(1-x)^{n+2}} = -\int\limits_{-\infty}^{0}\frac{xR_{n-1}(x)\,dx}{(x-1)^{n+2}} \tag{8.}\]
geschrieben werden.

Setzt man
\[R_n(x) = \sum_0^{n-1} a_r^{(n)}x^r,\]
so hat \textsc{Worpitzky} (\emph{\textsc{Crelles} Journ. Bd. 94}) gezeigt, daß
\[x^n = \sum\limits_r a_r^{(n)}\binom{x+r}{n}, \qquad S_n(x) = \sum\limits_r a_r^{(n)}\binom{x+r}{n+1} \tag{9.}\]
ist. Man braucht aber nur für \(R_n\) die bequemere Entwicklung nach Potenzen von \(x-1\) zu benutzen, um zu erkennen, daß dies die bekannten Relationen
\[x^n = \sum \Delta^r 0^n\binom{x}{r}, \qquad S_n(x) = \sum \Delta^r 0^n\binom{x}{r+1} \tag{10.}\]
sind. Denn da
\[\Delta^{n-r}\binom{x}{n} = \binom{x}{r}, \qquad (1+\Delta)^r f(x) = f(x+r)\]
ist, so ist nach \Go{de-q-F71-10-4}{(4.)}
\[x^n = \sum \Delta^r 0^n\Delta^{n-r}\binom{x}{n} = R_n(1+\Delta)\binom{x}{n} = \sum a_r^{(n)}(1+\Delta)^r\binom{x}{n} = \sum a_r^{(n)}\binom{x+r}{n}.\]

\Head{\SecMark{F71-s11}{§ 11}§ 11.}
Setzt man
\[f_n(z) = \binom{z}{n}, \qquad f'_n(0) = (-1)^{n-1}\frac{1}{n},\]
so ist
\[f'_n(z+1)-f'_n(z) = f'_{n-1}(z)\]
und mithin
\[f'_n(H+1)-f'_n(H) = f'_{n-1}(H),\]
also nach \Go{de-q-F71-9-2}{(2.)} \Go{de-F71-s9}{§ 9}
\[(x-1)f'_n(H)+(-1)^{n-1}\frac{1-x}{n} = f'_{n-1}(H),\]
oder
\[(x-1)^n f'_n(H)-(x-1)^{n-1}f'_{n-1}(H) = -\frac{1}{n}(1-x)^n\]
und folglich
\[-(x-1)^n f'_n(H) = 1-x+\frac{1}{2}(1-x)^2+\cdots+\frac{1}{n}(1-x)^n = L_n(x) \tag{1.}\] \NFolio{F71}{832}oder nach \Go{de-q-F71-10-1}{(1.)} \Go{de-F71-s10}{§ 10}
\[L_n(x)f_n(H)+f'_n(H) = 0. \tag{2.}\]
Ist daher \(m<n\), so ist
\[L_n(x)f_m(H)+f'_m(H)\]
eine durch \((1-x)\) teilbare ganze Funktion von \(x\) und ebenso ist
\[L_n(x)f(H)+f'(H) \tag{3.}\]
eine solche ganze Funktion \(n\)\textsuperscript{ten} Grades, wenn \(f(z) = \sum a_m f_m(z)\) irgendeine ganze Funktion \(n\)\textsuperscript{ten} Grades ist.

Ersetzt man \(x\) durch \(\frac{1}{x}\), so gilt dasselbe von der Funktion
\[x^n\left(L_n\left(\frac{1}{x}\right)f(-H-1)+f'(-H-1)\right),\]
oder wenn man \(f(t)\) durch \(f(-t-1)\) ersetzt, von
\[x^n\left(L_n\left(\frac{1}{x}\right)f(H)-f'(H)\right),\]
also auch, von
\[x^n\left(L_n(x)+L_n\left(\frac{1}{x}\right)\right)f(H).\]
Wählt man \(f = f_n\), so erkennt man, daß die ganze Funktion \(2n\)\textsuperscript{ten} Grades
\[x^n\left(L_n(x)+L_n\left(\frac{1}{x}\right)\right) \text{ \emph{durch} } (1-x)^{n+1} \text{ \emph{teilbar}} \tag{4.}\]
ist. Nun ist
\[L_{n+1} = L_n+\frac{1}{n+1}(1-x)^{n+1}, \qquad L_{n+1}f_n(H)+f'_n(H) = (-1)^n\frac{1-x}{n+1} = (1-x)f_n(h)\]

Ist also \(m<n\), so ist
\[L_{n+1}f_m(H)+f'_m(H)-(1-x)f_m(h)\]
und folglich auch
\[L_{n+1}(x)f(H)+f'(H)-(1-x)f(h) \tag{5.}\]
eine durch \((1-x)^2\) teilbare ganze Funktion. Eine gebrochene Funktion läßt sich nur auf eine Art in eine ganze Funktion und einen echten Bruch zerlegen. Der letztere ist für die Funktion
\[\frac{L_{n+1}R_n}{(1-x)^{n+1}} \text{ \emph{gleich} } \frac{nR_{n-1}}{(1-x)^n},\]
oder in der Entwicklung des Ausdrucks\FA{q-F71-11-6}
\[\frac{L_{n+1}}{1-x}R_n = nR_{n-1}+0(1-x)^{n-1}+(-h)^n(1-x)^n+\cdots \tag{6.}\] \NFolio{F71}{833}nach Potenzen von \(1-x\) stellt \(nR_{n-1}\) das Aggregat der Glieder von der nullten bis zur \((n-2)\)\textsuperscript{ten} Potenz dar. Nun ist
\[-D_x L_{n+1} = 1+(1-x)+\cdots+(1-x)^n = \frac{1}{x}(1-(1-x)^{n+1})\]
und mithin nach \Go{de-q-F71-9-8}{(8.)} \Go{de-F71-s9}{§ 9}\FA{q-F71-11-7}
\[L_{n+1}D\frac{xR_{n-1}}{(x-1)^n}+\frac{nxR_{n-1}}{(x-1)^n}DL_{n+1} = h^n+k(1-x)+\cdots \tag{7.}\]
oder
\[L^n_{n+1}D\frac{xR_{n-1}}{(x-1)^n}+\frac{xR_{n-1}}{(x-1)^n}DL^n_{n+1} = h^n(1-x)^{n-1}+k(1-x)^n+\cdots\]
und folglich nach \Go{de-q-F71-10-6}{(6.)} \Go{de-F71-s10}{§ 10}\FA{q-F71-11-8}
\[\left(\frac{L_{n+1}(x)}{1-x}\right)^n xR_{n-1}(x) = (n-1)!-\frac{1}{n}(-h)^n(1-x)^n+\cdots. \tag{8.}\]
Durch die Bedingung, daß in der Entwicklung dieses Ausdrucks die Potenzen von \(1-x\) von der ersten bis zur \((n-1)\)\textsuperscript{ten} fehlen, oder daß\FA{q-F71-11-9}
\[\left(1+\frac{1}{2}x+\cdots+\frac{1}{n+1}x^n\right)^n(1-x)R_{n-1}(1-x)-(n-1)! \tag{9.}\]
durch \(x^n\) teilbar ist, ist die ganze Funktion \((n-2)\)\textsuperscript{ten} Grades \(R_{n-1}(x)\) vollständig bestimmt. Der Koeffizient von \(x^n\) in jenem Ausdruck ist \(-\frac{1}{n}(-h)^n\).

Ersetzt man in \Go{de-q-F71-11-6}{(6.)} einmal \(L_{n+1}\) durch \(L_{n+2}\), und zweitens überall \(n\) durch \(n+1\), so kann man \(L_{n+2}\) eliminieren, und erkennt so, daß
\[nR_{n+1}R_{n-1}-(n+1)R_n^2 \text{ \emph{durch} } (x-1)^n \text{ \emph{teilbar}} \tag{10.}\]
ist, und daß darin der Koeffizient von
\[(x-1)^n \text{ \emph{gleich} } (n+1)!\,h^n\text{\Sic{f613}}\]
ist.

Die Formel \Go{de-q-F71-11-7}{(7.)} läßt sich in folgender Art deuten. Sei \(-s_n\) die Summe der \(n\)\textsuperscript{ten} Potenzen der Wurzeln der Gleichung\FA{q-F71-11-11}
\[x^n+\frac{1}{2}x^{n-1}+\frac{1}{3}x^{n-2}+\cdots+\frac{1}{n+1} = 0. \tag{11.}\]
Dann sind (\textsc{Glaisher}, \emph{Messenger of Math. 1877, vol. VI, S. 50})
\[s_0 = 1,\quad s_1 = \frac{1}{2},\quad s_2 = \frac{5}{12},\quad s_3 = \frac{3}{8},\quad s_4 = \frac{251}{720},\quad s_5 = \frac{95}{288}\cdots,\]
\[s_n = \int\limits_0^1\binom{z+n-1}{n}\,dz \tag{12.}\] \NFolio{F71}{834}positive echte Brüche, und es sind auch \(-s_1,\penalty300  -s_2,\penalty300  \cdots,\penalty300  -s_n\) die Summen der ersten, zweiten, \(\cdots\) \(n\)\textsuperscript{ten} Potenzen der Wurzeln der einen Gleichung \Go{de-q-F71-11-11}{(11)}. Diese Zahlen können aus der Rekursionsformel
\[s_n+\frac{1}{2}s_{n-1}+\frac{1}{3}s_{n-2}+\cdots+\frac{1}{n}s_1+\frac{1}{n+1}s_0 = 1 \tag{13.}\]
berechnet werden. Für die Gleichung \(n\)\textsuperscript{ten} Grades\FA{q-F71-11-14}
\[(z-1)\sum(-1)^r\Delta^r 0^{n-1}z^r \equiv \sum(-1)^r\frac{1}{r}\Delta^r 0^n z^r = 0, \tag{14.}\]
oder \(z(z-1)R_{n-1}(z-1, z) = 0\) sind dann die Potenzsummen der Wurzeln gleich
\[ns_1,\quad ns_2, \cdots\quad ns_{n-1}, \tag{15.}\]
dagegen ist die Summe ihrer \(n\)\textsuperscript{ten} Potenzen gleich
\[n(s_n+\frac{1}{n!}h^n). \tag{16.}\]
Während die Wurzeln der Gleichung \Go{de-q-F71-11-11}{(11.)} alle komplex sind, bis auf eine bei ungeradem \(n\), sind die der Gleichung \Go{de-q-F71-11-14}{(14.)} alle reell, liegen zwischen \(0\) und \(1\), und sind paarweise komplementär (\(z' = 1-z\)).

\Head{\SecMark{F71-s12}{§ 12}§ 12.}
Setzt man in der Gleichung \Go{de-q-F71-11-6}{(6.)} \Go{de-F71-s11}{§ 11} die Entwicklung \Go{de-q-F71-10-4}{(4.)} \Go{de-F71-s10}{§ 10} ein, so erhält man
\[\begin{aligned} &\sum\frac{1}{s}(1-x)^s\sum(-1)^t\Delta^t 0^n(1-x)^{-t}\\ &\qquad = -n\sum(-1)^r\Delta^r 0^{n-1}(1-x)^{-r}+0(1-x)^0+h^n(1-x)+\cdots, \end{aligned}\]
und daraus durch Koeffizientenvergleichung\FA{q-F71-12-1}
\[\sum\limits_{s}(-1)^s\frac{1}{s}\Delta^{r+s}0^n = -n\Delta^r 0^{n-1}, \tag{1.}\]
wo sich \(s\) von \(1\) bis \(n-r\) bewegt. Direkt erhält man diese Formel oder die allgemeinere
\[\sum(-1)^{s-1}\frac{1}{s}\Delta^{r+s}x^n = n\Delta^r x^{n-1},\]
indem man in der Gleichung
\[f'(x) = \sum(-1)^{s-1}\frac{1}{s}\Delta^s f(x) \tag{2.}\]
\(f(x) = \Delta^r x^n\) setzt. Diese Gleichung von \textsc{Euler} oder
\[Df(x) = l(1+\Delta)f(x)\] \NFolio{F71}{835}bezeichnet \textsc{Lacroix} (\emph{Traité, tom. III, § 937}) als die symbolische Umkehrung der \textsc{Taylor}schen Formel
\[f(x+1) = (1+\Delta)f(x) = e^D f(x).\]

Am einfachsten erhält man sie, indem man die Gleichung \Go{de-q-F71-7-9}{(9.)} \Go{de-F71-s7}{§ 7} nach \(z\) differenziert, und dann \(z = 0\) setzt, oder auch, indem man auf beiden Seiten der Gleichung
\[f(x+h) = \sum(-1)^{s-1}\frac{1}{s}\Delta^{s-1}f(x)\]
die Differenz nach \(x\) bildet.

Aus \Go{de-q-F71-12-1}{(1.)} ergibt sich, indem man \(r\) durch \(r-1\) und \(s\) durch \(s+1\) ersetzt,
\[\Delta^r 0^n+\sum(-1)^s\frac{1}{s+1}\Delta^{r+s}0^n = n\Delta^{r-1}0^{n-1}\]
und mithin nach \Go{de-q-F71-7-11}{(11.)} \Go{de-F71-s7}{§ 7}\FA{q-F71-12-3}
\[\sum\limits_{s}(-1)^s\frac{1}{s(s+1)}\Delta^{r+s}0^n+\frac{n-r}{r}\Delta^r 0^n = 0 \qquad (r = 1, 2, \cdots n-1). \tag{3.}\]

Mit Hilfe dieser \(n-1\) Relationen kann man aus der Gleichung \Go{de-q-F71-10-4}{(4.)} \Go{de-F71-s10}{§ 10} die Größen \(\Delta^r 0^n\) eliminieren und findet so die Formel
\[\begin{aligned} &\begin{vmatrix} \frac{1}{1\ldotp 2} & \frac{1}{n-1} & 0 & \dots & 0 & 0\\ \frac{1}{2\ldotp 3} & \frac{1}{1\ldotp 2} & \frac{2}{n-2} & \dots & 0 & 0\\ \frac{1}{3\ldotp 4} & \frac{1}{2\ldotp 3} & \frac{1}{1\ldotp 2} & \dots & 0 & 0\\ \dots & \dots & \dots & \dots & \dots & \dots\\ \frac{1}{n-1\ldotp n} & \frac{1}{n-2\ldotp n-1} & \frac{1}{n-3\ldotp n-2} & \dots & \frac{1}{1\ldotp 2} & \frac{n-1}{1}\\ (1-x)^{-n} & (1-x)^{-n+1} & (1-x)^{-n+2} & \dots & (1-x)^{-2} & (1-x)^{-1} \end{vmatrix}\\ &\qquad = -\frac{1}{n!}\sum(-1)^r\Delta^r 0^n(1-x)^{-r} = -\frac{R_n(x)}{n!(x-1)^n}. \end{aligned} \tag{4.}\]

Ersetzt man hier \((1-x)^{-r}\) durch \(\frac{1}{r\ldotp r+1}\), so ergibt sich nach \Go{de-q-F71-7-8}{(8.)} \Go{de-F71-s7}{§ 7}\FA{q-F71-12-5}
\[\begin{vmatrix} \frac{1}{1\ldotp 2} & \frac{1}{n-1} & 0 & \dots & 0 & 0\\ \frac{1}{2\ldotp 3} & \frac{1}{1\ldotp 2} & \frac{2}{n-2} & \dots & 0 & 0\\ \frac{1}{3\ldotp 4} & \frac{1}{2\ldotp 3} & \frac{1}{1\ldotp 2} & \dots & 0 & 0\\ \dots & \dots & \dots & \dots & \dots & \dots\\ \frac{1}{n-1\ldotp n} & \frac{1}{n-2\ldotp n-1} & \frac{1}{n-3\ldotp n-2} & \dots & \frac{1}{1\ldotp 2} & \frac{n-1}{1}\\ \frac{1}{n\ldotp n+1} & \frac{1}{n-1\ldotp n} & \frac{1}{n-2\ldotp n-1} & \dots & \frac{1}{2\ldotp 3} & \frac{1}{1\ldotp 2} \end{vmatrix} = \frac{(-1)^n h^n}{n!}. \tag{5.}\] \NFolio{F71}{836}Andere Determinanten erhält man, indem man \((1-x)^{-r}\) durch \(\frac{1}{r+1}\) ersetzt, oder nach \Go{de-q-F71-7-12}{(12.)} \Go{de-F71-s7}{§ 7} durch \(\frac{1}{r+1\ldotp r+2}\). Da die Rekursionsformeln für die \textsc{Bernoulli}schen Zahlen lineare Gleichungen sind, so kann man diese Zahlen auf mannigfache Art als Determinanten darstellen, erhält aber so kein Resultat, das mehr ausdrückt, als jene Formeln selbst.

\Head{\SecMark{F71-s13}{§ 13}§ 13.}
Aus den linearen Gleichungen \Go{de-q-F71-12-3}{(3.)} \Go{de-F71-s12}{§ 12} kann man die Größen \(\Delta^r 0^n\) berechnen. Setzt man, falls \(n\) eine feste, \(x\) eine unbestimmte positive ganze Zahl ist, \(T_n(x)\) oder
\[T^n(x) = \frac{n!\,\Delta^x 0^{x+n}}{(x+n)!}, \tag{1.}\]
so erhält man\FA{q-F71-13-2}
\[\begin{vmatrix} \frac{1}{1\ldotp 2} & \frac{1}{x-1} & 0 & \dots & 0 & 0\\ \frac{1}{2\ldotp 3} & \frac{1}{1\ldotp 2} & \frac{2}{x-2} & \dots & 0 & 0\\ \frac{1}{3\ldotp 4} & \frac{1}{2\ldotp 3} & \frac{1}{1\ldotp 2} & \dots & 0 & 0\\ \dots & \dots & \dots & \dots & \dots & \dots\\ \frac{1}{n-1\ldotp n} & \frac{1}{n-2\ldotp n-1} & \frac{1}{n-3\ldotp n-2} & \dots & \frac{1}{1\ldotp 2} & \frac{n-1}{x-n+1}\\ \frac{1}{n\ldotp n+1} & \frac{1}{n-1\ldotp n} & \frac{1}{n-2\ldotp n-1} & \dots & \frac{1}{2\ldotp 3} & \frac{1}{1\ldotp 2} \end{vmatrix} = \frac{T^n(x-n)}{(x-1)(x-2)\cdots(x-n)}, \tag{2.}\]
und folglich ist \(T^n(x)\) eine durch \(x\) teilbare ganze Funktion \(n\)\textsuperscript{ten} Grades von \(x\), z. B.:
\[\begin{aligned} &T^0 = 1,\quad 2T^1 = x,\quad 4T^2 = x\left(x+\frac{1}{3}\right),\quad 8T^3 = x^2(x+1),\\ &16T^4 = x\left(\left(x^2+\frac{1}{3}\right)(x+2)-\frac{4}{5}\right),\quad 32T^5 = x^2(x+1)\left(x^2+\frac{7}{3}x-\frac{2}{3}\right), \cdots. \end{aligned}\]

Nach \Go{de-q-F71-7-11}{(11.)} \Go{de-F71-s7}{§ 7} ist\FA{q-F71-13-3}
\[(x+n)T^n(x)-xT^n(x-1) = nxT^{n-1}(x). \tag{3.}\]

Aus \Go{de-q-F71-12-5}{(5.)} \Go{de-F71-s12}{§ 12} und \Go{de-q-F71-13-2}{(2.)} ergibt sich die zweite der beiden Formeln
\[T^n(-1) = h^n,\qquad T'_n(0) = \frac{1}{n}(-h)^n. \tag{4.}\]
Die erste erhält man daraus, indem man \Go{de-q-F71-13-3}{(3.)} durch \(x\) dividiert und dann \(x = 0\) setzt.

\NFolio{F71}{837}Zu diesen Formeln kann man auch auf ganz elementarem Wege gelangen. Setzt man
\[F_n(x) = (-1)^n \binom{x-1}{n} T^n(-x), \qquad G_n(x) = F_n(-x) = \binom{x+n}{n} T^n(x),\]
so geht die Formel \Go{de-q-F71-13-3}{(3.)} in
\[F_n(x+1) = F_n(x) + x F_{n-1}(x), \qquad G_n(x) = G_n(x-1) + x G_{n-1}(x)\]
über, woraus beiläufig\Rem{17}
\[\binom{x+n}{n} T^n(x) = \Delta^{-1}(x+1) \Delta^{-1}(x+2) \cdots \Delta^{-1}(x+n-1) \Delta^{-1}(x+n) \tag{5.}\]
folgt. Die zweite Formel zeigt, daß \(G_n(x)\) die Summe der Produkte von je \(n\) gleichen oder verschiedenen der Zahlen \(1,\penalty300  2,\penalty300  \cdots x\) ist; die erste, daß \(F_n(x)\) die Summe der Produkte von je \(n\) verschiedenen der Zahlen \(1,\penalty300  2,\penalty300  \cdots x-1,\penalty300  0,\penalty300  0,\penalty300  \cdots\) ist. Die letztere Summe ist also eine ganze Funktion \(2n\)\textsuperscript{ten} Grades von \(x\), die für \(x = 1,\penalty300  2,\penalty300  \cdots n\) verschwindet. Zwischen diesen elementaren symmetrischen Funktionen der Zahlen \(1,\penalty300  2,\penalty300  \cdots x-1\) und ihren Potenzsummen \(S_n(x)\) bestehen aber die \textsc{Newton}schen Formeln
\[\sum\limits_{r}{}_{0}^{n-1} (-1)^{n-r} S_{n-r}(x) F_r(x) = -n F_n(x),\]
oder wenn man \(x\) durch \(-x\) ersetzt, nach \Go{de-q-F71-3-3}{(3.)} \Go{de-F71-s3}{§ 3}\FA{q-F71-13-6}
\[\sum\limits_{r}{}_{0}^{n-1} \binom{x+r}{r} S_{n-r}(x+1) T^r(x) = n \binom{x+n}{n} T^n(x). \tag{6.}\]
Dividiert man durch \(x+1\), und setzt man dann \(x = -1\), so erhält man
\[T^n(-1) = S'_n(0) = h^n.\]

Ist \(n\) ungerade, so findet man aus \Go{de-q-F71-13-6}{(6.)} durch Vergleichung der Koeffizienten von \(x^2\)
\[T''_n(0) = \frac{n}{n-1} h^{n-1},\]
und durch Vergleichung der Koeffizienten von \((x+1)^2\)
\[T'_n(-1) = \frac{n(n-2)}{2(n-1)} h^{n-1}.\]

In der Gleichung
\[(H+1)^n = x H^n, \qquad \sum \binom{n}{s} \frac{R_s}{(x-1)^s} = \frac{x R_n}{(x-1)^n}\]
setze man die Entwicklungen \Go{de-q-F71-10-4}{(4.)} und \Go{de-q-F71-10-5}{(5.)} \Go{de-F71-s10}{§ 10} ein. Dann erhält man
\[\sum \binom{n}{s} \Delta^r 0^s (x-1)^{-r} = \sum \frac{1}{r} \Delta^r 0^{n+1} (x-1)^{-r+1},\] \NFolio{F71}{838}und daraus durch Koeffizientenvergleichung
\[\sum\limits_{s} \binom{n}{s} \Delta^r 0^s = \frac{1}{r+1} \Delta^{r+1} 0^{n+1}\]
oder wenn man \(r\) durch \(x\) und \(s\) durch \(x+s\) ersetzt,
\[\sum\limits_{s} \binom{n}{s} T^s(x) = \frac{x+n+1}{x+1} T^n(x+1),\]
also nach \Go{de-q-F71-13-3}{(3.)} in symbolischer Gestalt
\[(T+1)^n - T^n = n T^{n-1}(x+1). \tag{7.}\]
Daraus kann man, wie in \Go{de-F71-s9}{§ 9}, die Relationen
\[(x-T)^n = T^n, \qquad f(x-T) = f(T) \tag{8.}\]
und\FA{q-F71-13-9}
\[T^n(x+y) = (T(x)+T(y))^n, \qquad f(T(x+y)) = f(T(x)+T(y)) \tag{9.}\]
ableiten, aus denen sich die Formeln \Go{de-q-F71-3-1}{(1.)} \Go{de-F71-s3}{§ 3} und \Go{de-q-F71-5-5}{(5.)} \Go{de-F71-s5}{§ 5} für \(x = y = -1\) ergeben. Setzt man nur \(y = -1\), so erhält man
\[(T-h)^n - T^n = \frac{n}{x} T^n. \tag{10.}\]

Nun ist
\[\begin{aligned} (z-1)(z-2) \cdots (z-n+1) &= z^{n-1} - F_1(n) z^{n-2} + F_2(n) z^{n-3} - \cdots \\ &= z^{n-1} + (n-1) T^1(-n) z^{n-2} + \binom{n-1}{2} T^2(-n) z^{n-3} + \cdots \end{aligned}\]
oder
\[(z-1)(z-2) \cdots (z-n+1) = (z+T(-n))^{n-1}\]
mithin für \(z = T(x)\) nach \Go{de-q-F71-13-9}{(9.)}
\[(T-1)(T-2) \cdots (T-n+1) = T^{n-1}(x-n). \tag{11.}\]
Da aber
\[(z-1) \cdots (z-n) + n(z-1) \cdots (z-n+1) = z(z-1) \cdots (z-n+1)\]
ist, so ist nach \Go{de-q-F71-13-3}{(3.)}
\[T(T-1) \cdots (T-n+1) = \frac{x}{x-n} T^n(x-n). \tag{12.}\]
Mit Hilfe dieser Relation läßt sich die Entwicklung \Go{de-q-F71-10-5}{(5.)} \Go{de-F71-s10}{§ 10} auf die Gestalt
\[\frac{x R_{n-1}(x)}{(n-1)!} = \sum\limits_{r}{}_{0}^{n-1} \binom{T(n)}{r} (x-1)^r \equiv x^{T(n)} \pmod{(x-1)^n} \tag{13.}\]
bringen. Nun ist
\[\binom{u+v}{n} = \sum \binom{u}{r} \binom{v}{s}, \qquad \binom{T(x+y)}{n} = \sum \binom{T(x)}{r} \binom{T(y)}{s}, \qquad (n = r+s).\] \NFolio{F71}{839}Daher ist nach \Go{de-q-F71-11-8}{(8.)} \Go{de-F71-s11}{§ 11}\FA{q-F71-13-14}
\[\left(\frac{L_m(x)}{1-x}\right)^n \equiv \sum \binom{T(-n)}{r} (x-1)^r \pmod{(x-1)^m}, \tag{14.}\]
d. h. die Entwicklungen beider Funktionen nach Potenzen von \(x-1\) stimmen in den \(m\) ersten Gliedern überein.

Die obigen Betrachtungen und die Formel \Go{de-q-F71-13-9}{(9.)} führen demnach zu dem Ergebnis:

\emph{Es gibt eine durch \(x\) teilbare ganze Funktion \(n\)\textsuperscript{ten} Grades \(T^n(x)\), die folgende Werte hat: Das Produkt \(\binom{x+n}{n} T^n(x)\) ist, wenn \(x\) eine positive ganze Zahl ist, gleich der Summe der Produkte von je \(n\) gleichen oder verschiedenen der Zahlen \(1,\penalty300  2,\penalty300  \cdots x\); ist aber \(x < -n\) eine negative ganze Zahl, gleich der Summe der Produkte von je \(n\) verschiedenen der Zahlen \(1,\penalty300  2,\penalty300  \cdots -x-1\). Für die Werte \(x = -1,\penalty300  -2,\penalty300  \cdots -n\), wo jenes Produkt verschwindet, ist}
\[T^n(-1) = h^n, \qquad T^n(-2) = (h+h')^n, \qquad T^n(-3) = (h+h'+h'')^n, \cdots.\]
Diese Formeln kann man auch (vgl. \textsc{Lucas}, \emph{Messenger of Math. tom. VII, 1877, S. 82; Bulletin de la Soc. Math. de France, tom. VI, 1876, S. 57}) auf die Gestalt
\[T^n(-x) = (-1)^{x-1} x \binom{n}{x} f(h) \qquad (x = 1, 2, \cdots n)\]
bringen, wo
\[f(z) = \int\limits_{0}^{z} z^{n-x}(z+1)(z+2) \cdots (z+x-1) dz\]
ist, oder auch auf die Form
\[T^n(-x) = (-1)^x x \binom{n}{x} \int\limits_{0}^{1} \Delta_z^{-1} (z^{n-x}(z+1)(z+2) \cdots (z+x-1)) dz.\]
Endlich bemerke ich, daß
\[T^n(1) = \frac{1}{n+1}, \qquad T^n(-n-1) = (-1)^n n!, \qquad T^n(-n) = (-1)^n n! \, s_n\]
ist.

Mit Benutzung der Exponentialfunktion gestaltet sich die Ableitung so: Ist \(x\) eine positive ganze Zahl, so ist
\[\Delta_u e^{uv} = e^{uv}(e^v-1), \qquad e^{uv}(e^v-1)^x = \Delta_u^x e^{uv} = \sum \frac{v^n}{n!} \Delta_u^x u^n.\]
Ersetzt man \(u\) durch \(0\) und \(n\) durch \(x+n\), so ergibt sich
\[(e^v-1)^x = \sum \frac{\Delta^x 0^{x+n}}{(x+n)!} v^{x+n}\] \NFolio{F71}{840}oder
\[\left(\frac{e^v-1}{v}\right)^x = e^{vT}, \tag{15.}\]
woraus die obigen Formeln leicht folgen.

Setzt man \(e^v-1 = z\), so erhält man (\textsc{Laurent}, \emph{Nouv. Ann. sér. II, tom. XIV, 1875, p. 354}) die Formel
\[\left(\frac{l(1+z)}{z}\right)^{-x} = \sum\limits_{r} \binom{T(x)}{r} z^r = \sum\limits_{r} \frac{x}{x-r} T^r(x-r) \frac{z^r}{r!} \tag{16.}\]
die für \(x = -n\) der Gleichung \Go{de-q-F71-13-14}{(14.)} äquivalent ist.

Zu der Funktion \(G_n(x)\) führt analog die Entwicklung des Ausdrucks \(\frac{1}{1-uv}\).

\Head{\SecMark{F71-s14}{§ 14}§ 14.}
Von der Relation \Go{de-q-F71-11-9}{(9.)} \Go{de-F71-s11}{§ 11} mache ich eine elementare zahlentheoretische Anwendung. Ersetzt man darin \(x\) durch \(2x\), so verschwinden in der Entwicklung der Funktion
\[\left(1 + x + \frac{4x^2}{3} + 2x^3 + \cdots + \frac{2^n x^n}{n+1}\right)^{n+1} (1-2x) R_n(1-2x) - n!\]
die Koeffizienten von \(x^1\) bis \(x^n\). Die Koeffizienten des vor \(R_n\) stehenden Faktors sind ganz \(\pmod{2}\). Seine Entwicklung ergebe \(1 + a_1 x + a_2 x^2 + \cdots\). Dann zeigt diese Formel:

\emph{Der größte gemeinsame Divisor der Koeffizienten der Funktion \(R_n(1-2x)\) ist \(2^{n-n_0}\), wo \(n_0\) die Quersumme von \(n\) im dyadischen Zahlensystem ist.}

Denn in der Funktion \(R_n(1-2x) = b_0 + b_1 x + \cdots + b_{n-1} x^{n-1}\) ist \(b_0 = n!\) und \(b_{n-1} = \pm 2^{n-1}\). Der größte gemeinsame Divisor dieser beiden Zahlen ist \(2^{n-n_0}\), und durch diesen sind auch \(b_1,\penalty300  b_2,\penalty300  \cdots\) teilbar, weil \(b_1 + a_1 b_0 = 0\), \(b_2 + a_1 b_1 + a_2 b_0 = 0\), usw. ist. Ebenso ist der Teiler der Funktion \(R_n(1-kx)\) gleich dem größten gemeinsamen Divisor von \(k^{n-1}\) und \(n!\).

Den Teiler \(2^{n-n_0}\) hat auch die homogene Funktion \(R_n(y-2z, y)\), oder wenn man \(y = t+i, z = i\) setzt, die Funktion \(R_n(t-i, t+i)\). Ersetzt man in der Gleichung
\[\frac{e^u R_n(e^u)}{(1-e^u)^{n+1}} = D_u^n \frac{1}{1-e^u}\]
\(u\) durch \(2iu + i\pi\), so erhält man
\[\frac{-(2i)^n e^{2iu} R_n(-e^{2iu})}{(1+e^{2iu})^{n+1}} = D_u^n \frac{1}{1+e^{2iu}} = \frac{1}{2} D_u^n (1 - i \operatorname{tg} u),\]
also
\[D_u^n \operatorname{tg}(u) = (1 + \operatorname{tg}^2(u)) R_n(\operatorname{tg}(u) - i, \operatorname{tg}(u) + i). \tag{1.}\] \NFolio{F71}{841}So ergibt sich der Satz:

\emph{In der ganzen Funktion \((n+1)\)\textsuperscript{ten} Grades von \(\operatorname{tg}(u)\), die gleich \(\frac{1}{n!}\,D^n \operatorname{tg}(u)\) ist, haben alle Koeffizienten ungerade Nenner.}

\Head{\SecMark{F71-s15}{§ 15}§ 15.}
Setzt man in der Gleichung \Go{de-q-F71-10-2}{(2.)} \Go{de-F71-s10}{§ 10}
\[\Delta^r f(0) = \sum\limits_{s} (-1)^{r-s} \binom{r}{s} f(s),\]
so erhält man
\[f(H) = \sum\limits_{r,s} (-1)^s \binom{r}{s} f(s)(1-x)^{-r}.\]
Z. B. ist
\[H^a(1-H^b)^c = \sum (-1)^s \binom{r}{s} s^a(1-s^b)^c(1-x)^{-r}.\]
Nun sei \(p\) eine Primzahl, und \(b\) durch \(p^{e-1}(p-1)\) teilbar. Ist dann \(s\) nicht durch \(p\) teilbar, so ist \(1-s^b\) durch \(p^e\) teilbar. Ist aber \(s\) durch \(p\) teilbar, so ist \(s^a\) durch \(p^a\) teilbar. Daher ist\FA{q-F71-15-1}
\[H^a(1-H^b)^c \equiv 0 \pmod{(p^a, p^{ec})}, \tag{1.}\]
wo \((u, v)\) den größten gemeinsamen Divisor von \(u\) und \(v\) bezeichnet. Formeln dieser Art, die man bisher nur mit Hilfe der Exponentialfunktion abgeleitet hat, nennt man \textsc{Kummer}sche \emph{Kongruenzen} (\emph{\textsc{Crelles} Journ. Bd. 41}). Die linke Seite ist eine gebrochene Funktion von \(x\), deren Nenner eine Potenz von \(1-x\) ist. Wenn man mit dieser multipliziert, so wird der Ausdruck eine ganze Funktion von \(x\), deren Koeffizienten durch die kleinere der beiden Zahlen \(p^a\) und \(p^{ec}\) teilbar sind. Die linke Seite ist die \(c\)\textsuperscript{te} Differenz der Größen
\[H^a, \qquad H^{a+b}, \qquad H^{a+2b}, \cdots.\]

Speziell ist
\[1-H^b = \sum (-1)^s \binom{r}{s} (1-s^b)(1-x)^{-r}.\]
Ist \(s\) nicht durch \(p\) teilbar, so ist \(1-s^b \equiv 0 \pmod{p^e}\), ist aber \(s\) durch \(p\) teilbar, so ist \(s^b \equiv 0\). Daher ist
\[1-H^b \equiv \sum (-1)^s \binom{r}{s} (1-x)^{-r},\]
wo sich \(r\) von \(0\) bis \(b\) bewegt, und \(s\) nur die durch \(p\) teilbaren Zahlen von \(0\) bis \(r\) durchläuft. Die Summe ist also gleich
\[\frac{1}{p} \sum (-1)^s \binom{r}{s} \varrho^s(1-x)^{-r},\]
falls auch noch nach \(\varrho\) über die Wurzeln der Gleichung \(\varrho^p = 1\) summiert wird. Dies ist gleich\NFolio{F71}{842}
\[\frac{1}{p} \sum\limits_{r} \left(\frac{1-\varrho}{1-x}\right)^r = -\frac{1-x}{p} \sum \frac{1}{x-\varrho} \left(1-\left(\frac{1-\varrho}{1-x}\right)^{b+1}\right),\]
und \(\frac{1}{p}(1-\varrho)^b\) ist von \(p^{\frac{b}{p-1}-1}\) nur um eine Einheit verschieden, also durch \(p^e\) teilbar\Rem{18}; endlich ist
\[\sum \frac{1}{x-\varrho} = \frac{px^{p-1}}{x^p-1}.\]
Daher ist\FA{q-F71-15-2}
\[H^b \equiv \frac{x^{p-1}-1}{x^p-1} \pmod{p^e}. \tag{2.}\]
Ist \(b\) durch \(2^{e-1}\) teilbar\Rem{19}, so ist sogar
\[(x+1)\,R_b(x) \equiv (x-1)^b \pmod{2^{e+1}}. \tag{3.}\]

Ähnliche Betrachtungen lassen sich über die \textsc{Bernoulli}schen Zahlen anstellen. Setzt man in der Formel aus \Go{de-F71-s8}{§ 8}
\[k^n = \frac{(mh+l)^{n+1}-h^{n+1}}{n+1} = -\sum \frac{\varrho^{l+1} R_n(\varrho)}{(\varrho-1)^{n+1}}\]
ein
\[R_n(\varrho) = \sum \Delta^r 0^n (\varrho-1)^{n-r}, \qquad \Delta^r 0^n = \sum (-1)^{r-s} \binom{r}{s} s^n,\]
so erhält man
\[k^n = \sum \frac{(-1)^s \varrho^{l+1}}{(1-\varrho)^{r+1}} \binom{r}{s} s^n.\]
Geht die Primzahl \(p\) nicht in \(m\) auf, so ergibt sich daraus wie oben die \textsc{Kummer}sche Kongruenz\FA{q-F71-15-4}
\[k^a(1-k^b)^c \equiv 0 \pmod{(p^a, p^{ec})}. \tag{4.}\]

Zieht man von dem Ausdruck \(k^n\) den Wert für \(l = 0\) ab, so erkennt man, daß auch die symbolischen Potenzen
\[S^n = m^{n+1} S_n\left(\frac{l}{m}\right) \tag{5.}\]
der\Sic{f614} \textsc{Kummer}schen Kongruenzen genügen. Für \(l = 0\) erhält man die Größen
\[k^n = \frac{(m^{n+1}-1)\,h^{n+1}}{n+1}.\]
In der Kongruenz \Go{de-q-F71-15-4}{(4.)} kommen aber nur solche Größen \(k^n\) vor, worin \(n \equiv a \pmod{l}\)\Sic{f615} ist. Sei \(m\) eine primitive Wurzel von \(p\), so gewählt, daß \(m^l-1\)\Sic{f616} durch eine genügend hohe Potenz \(p^t\) teilbar ist. Dann ist
\[m^{n+1}-1 \equiv m^{a+1}-1 \pmod{p^t}.\]
Ist also \(a+1\) nicht durch \(p-1\) teilbar, so genügen auch die Zahlen
\[k^n = \frac{h^{n+1}}{n+1}\] \NFolio{F71}{843}selbst den \textsc{Kummer}schen Kongruenzen. Nicht erforderlich ist die von \textsc{Sylvester} (a. a. O. S. 307) ausgesprochene Bedingung, \(a+1\) dürfe auch durch \(p\) nicht teilbar sein.

\Head{\SecMark{F71-s16}{§ 16}§ 16.}
Nach \Go{de-q-F71-15-1}{(1.)} \Go{de-F71-s15}{§ 15} ist \(H^m \equiv H^n \pmod{p}\), falls \(m \equiv n \pmod{p-1}\) und beide Zahlen \(>0\) sind. Ist aber \(n<p\), so ist nach \Go{de-q-F71-9-11}{(11.)} \Go{de-F71-s9}{§ 9}
\[(1-x)^{p-1-n} x R_n(x) \equiv D^n_{l(x)} \frac{1-x^p}{1-x},\]
weil die Abteilungen\Sic{f617} von \((1-x)^p \equiv 1-x^p\) kongruent \(0\) sind. Folglich ist
\[(1-x)^{p-1-n} R_n(x) \equiv \sum\limits_{r}{}_{1}^{p-1} r^n x^{r-1} \pmod{p}, \qquad (0<n<p) \tag{1.}\]
und speziell
\[(1-x)\,R_{p-2}(x) \equiv 1+\frac{1}{2}x+\cdots+\frac{1}{p-1}x^{p-2}. \tag{2.}\]
Nun ist, falls \(n>0\) ist,
\[\left(1+\frac{1}{2}x+\cdots+\frac{1}{p-1}x^{p-2}\right)^{p-n}(1-x)\,R_{p-1-n}(1-x)-(p-1-n)!\]
durch \(x^{p-n}\) teilbar, also auch mod. \(p\)
\[((1-x)\,R_{p-2}(x))^p(1-x)\,R_{p-1-n}(1-x)-(p-1-n)!\,((1-x)\,R_{p-2}))^n.\text{\Sic{f618}}\]
Da aber
\[n!\,(p-1-n)! \equiv (-1)^{n-1}, \qquad f(x)^p \equiv f(x^p)\]
ist, so ist folglich
\[R_{p-1-n}(1-x)-\frac{1}{n!}(x-1)^{n-1} R_{p-2}(x)^n \pmod{p} \tag{3.}\]
durch \(x^{p-n}\) teilbar, und der Koeffizient von \(x^{p-n}\) ist, falls \(n>1\) ist, \(-\frac{1}{n}h^n\)\Sic{f619}. (Vgl. \textsc{Jacobi}, \emph{Werke, Bd. 6, S. 258}; \emph{\textsc{Crelles} Journ. Bd. 30.})

Daraus hat Hr. \textsc{Mirimanoff} (\emph{\textsc{Crelles} Journ. Bd. 128, S. 59}) drei merkwürdige Formeln abgeleitet, die fortzusetzen oder zu verallgemeinern leider noch nicht gelungen ist. Für \(n = 1\) ergibt sich
\[R_{p-2}(1-x) \equiv R_{p-2}(x). \tag{4.}\]

Ersetzt man für \(n = 2\) noch \(x\) durch \(1-x\), so erhält man durch Kombination der neuen Formel mit der ursprünglichen
\[x^{p-1} R_{p-3}(x)+(1-x)^{p-1} R_{p-3}(1-x) \equiv -\frac{1}{2} R_{p-2}(x)^2, \tag{5.}\]
weil die Differenz durch \(x^{p-2}(1-x)^{p-2}\) teilbar ist. Das letztere gilt auch für \(n>2\). Ersetzt man dann für \(n = 3\) auch noch \(x\) durch \(1-\frac{1}{x}\), und benutzt die zu Formel \Go{de-q-F71-11-9}{(9.)} \Go{de-F71-s11}{§ 11} gemachte Bemerkung, so findet man\NFolio{F71}{844}
\[\begin{aligned} & x^{p-2} R_{p-4}(x)+(1-x)^{p-2} R_{p-4}(1-x)-x^{p-2}(1-x)^{p-2} x^{p-5} R_{p-4}\left(1-\frac{1}{x}\right) \\ & \qquad \equiv \frac{1}{6} R_{p-2}(x)^3+\frac{1}{18} h^{p-3} x^{p-3}(1-x)^{p-3}. \end{aligned}\text{\Sic{f620}} \tag{6.}\]

\Head{\SecMark{F71-s17}{§ 17}§ 17.}
Ich kehre nun zu der Formel \Go{de-q-F71-8-2}{(2.)} \Go{de-F71-s8}{§ 8} zurück. Insbesondere pflegt man als \textsc{Euler}sche Zahlen die der Ordnung 4 zu bezeichnen, wofür \(m = 4\) und \(\varrho = i\) ist. Verbindet man die Gleichung
\[(4h)^n-i(4h+1)^n-(4h+2)^n+i(4h+3)^n = -2(1-i)n\,H^{n-1}(i)\]
mit den Relationen \Go{de-q-F71-6-2}{(2.)}, \Go{de-q-F71-6-3}{(3.)} und \Go{de-q-F71-6-4}{(4.)} \Go{de-F71-s6}{§ 6}, so erhält man, falls \(n\) ungerade ist,
\[n(1+i)\,H^{n-1}(i) = -(4h+1)^n.\]
Setzt man also symbolisch\FA{q-F71-17-1}
\[(4h+1)^n = -nk^{n-1} \qquad (n \text{ \emph{ungerade}}), \tag{1.}\]
so ist (\textsc{Scherk}; \textsc{Worpitzky})\FA{q-F71-17-2}
\[k^n = (1+i)\,H^n(i) = \frac{iR_n(i)}{(1-i)^{n-1}} \qquad (n>0 \text{ \emph{und gerade}}). \tag{2.}\]
Allgemein kann man das Symbol \(k^n\) durch die Gleichung
\[2nk^{n-1} = (4h+3)^n-(4h+1)^n \tag{3.}\]
definieren. Dann ist \(k^0 = 1\) und \(k^{2n+1} = 0\). Demnach ist
\[2f'(k) = f(4h+3)-f(4h+1), \qquad f'(k) = f(2h+1)-f(4h+1), \tag{4.}\]
und
\[2f'(k-1) = f(4h+2)-f(4h), \qquad f'(k-1) = f(2h)-f(4h), \tag{5.}\]
und folglich
\[(1+i)\,H^n(i) = k^n+i(k-1)^n. \tag{6.}\]

Ist \(n\) gerade, so ist \((k-1)^n = 0\), und folglich ist \(k^n\) eine ganze Zahl. Nach \Go{de-q-F71-5-1}{(1.)} \Go{de-F71-s5}{§ 5} und \Go{de-q-F71-17-1}{(1.)} ist \((-1)^n k^{2n}\) positiv. Ist aber \(n\) ungerade, so ist
\[(1-i)\,H^n(i) = (k-1)^n = -\frac{1}{n+1} 2^{n+1}(2^{n+1}-1)h^{n+1} \qquad (n \text{ \emph{ungerade}}). \tag{7.}\]

Wenn man aber in der Formel \Go{de-q-F71-8-2}{(2.)} \Go{de-F71-s8}{§ 8} \(m = 2\) setzt, so erhält man (\textsc{Laplace}, \textsc{Eytelwein})\FA{q-F71-17-8}
\[R_n(-1) = -\frac{1}{n+1} 2^{n+1}(2^{n+1}-1)\,h^{n+1} = (k-1)^n. \tag{8.}\]
Zwischen diesen \textsc{Euler}schen Zahlen zweiter Ordnung und den eigentlichen \textsc{Bernoulli}schen Zahlen hat man früher nicht scharf genug unterschieden; \NFolio{F71}{845}auf jene bezieht sich der größte Teil der Entwicklungen, die angeblich die \textsc{Bernoulli}schen Zahlen betreffen. Der Grund dafür ist leicht einzusehen, wenn man die Schwierigkeit der vorangehenden Entwicklungen mit der Einfachheit der Formel \Go{de-q-F71-17-8}{(8.)} vergleicht.

Mit Hilfe des Symbols \(k^n\) kann man nun den für \(h^n\) entwickelten Formeln mannigfache Gestalten geben, worin man sie kaum wiedererkennt, z. B.
\[f(2h+k) = f(4h+1). \tag{9.}\]

Ist \(p\) eine ungerade Primzahl, so ist in der Kongruenz \Go{de-q-F71-15-1}{(1.)} \Go{de-F71-s15}{§ 15} die durch \(p^{e-1}(p-1)\) teilbare Zahl \(b\) gerade. Ist also auch \(a\) gerade und \(> 0\), so erhält man durch Multiplikation mit \(1+i\) nach \Go{de-q-F71-17-2}{(2.)}
\[k^a(1-k^b)^c \equiv 0 \pmod{(p^a, p^{ec})}. \tag{10.}\]
Dagegen folgt aus \Go{de-q-F71-15-2}{(2.)} \Go{de-F71-s15}{§ 15}
\[k^b \equiv \frac{(1+i)(1-i^{p-1})}{1-i^p} \pmod{p^e}\]
und mithin (\textsc{Sylvester}, \emph{Comptes Rendus, tom. 52})
\[k^b \equiv 0 \text{ oder } 2 \pmod{p^e}, \tag{11.}\]
je nachdem \(p \equiv 1\) oder \(3 \pmod{4}\) ist.

\Head{\SecMark{F71-s18}{§ 18}§ 18.}
Sehr interessante Kongruenzen nach dem Modul \(2^n\) hat \textsc{Stern} (\emph{\textsc{Crelles} Journ. Bd. 79, S. 94}) für die \textsc{Euler}schen Zahlen durch Induktion gefunden, aber nicht bewiesen. Denn was er als Beweis gibt, ist nicht nur, wie \textsc{Bachmann} (\emph{Niedere Zahlentheorie Teil II, S. 37}) sagt, bedenklich, sondern unzulässig.

Nach \Go{de-q-F71-17-1}{(1.)} \Go{de-F71-s17}{§ 17} ist \(f'(k) = -f(4h+1)\), wenn \(f(x)\) eine ungerade Funktion ist. Sei
\[f(x) = x(x^2-1)^m, \qquad f'(x) = (2m+1)(x^2-1)^m + 2m(x^2-1)^{m-1},\]
dann ist
\[\begin{aligned} (2m+1)(k^2-1)^m + 2m(k^2-1)^{m-1} &= -(4h+1)(8h+16h^2)^m \\ &= -2^{3m}(1+4h)(h+2h^2)^m. \end{aligned}\]
Die rechte Seite ist genau durch \(2^{3m-1}\) oder \(2^{3m}\) teilbar, je nachdem \(m\) gerade oder ungerade ist. Setzt man \(E\) für das Symbol \(-k^2\), so erhält man\FA{q-F71-18-1}
\[(2m+1)(E+1)^m \equiv 2m(E+1)^{m-1} \pmod{2^{3m-1}}. \tag{1.}\]
Sei \(2^{r_n-1}\) die höchste Potenz von 2, die in \(m\) aufgeht. Dann ist
\[r_1 + r_2 + \cdots + r_m = 2m - m_0,\] \NFolio{F71}{846}also \(< 3m-1\). Dies ist also nach \Go{de-q-F71-18-1}{(1.)} der Exponent der höchsten in \((E+1)^m\) enthaltenen Potenz von 2, wenn man die entsprechende Behauptung für \((E+1)^{m-1}\) schon als erwiesen ansieht. Nun ist identisch
\[(-1)^n E^n = 1 - n(E+1) + \binom{n}{2}(E+1)^2 - \cdots,\]
also
\[(-1)^n E^n = 1 - 2n + 8\binom{n}{2} - 5\ldotp 2^4\binom{n}{3} + 13\ldotp 2^7\binom{n}{4} - 227\ldotp 2^8\binom{n}{5} + 2957\ldotp 2^{10}\binom{n}{6} - \cdots \tag{2.}\]
Bricht man an der angegebenen Stelle ab, so ist dies eine für jeden Wert von \(n\) gültige Kongruenz \(\pmod{2^{11}}\). Die Zahlen
\[E^0 = 1, \quad E^1 = 1, \quad E^2 = 5, \quad E^3 = 61, \quad E^4 = 1385, \quad E^5 = 50521, \cdots\]
bilden also, mit abwechselnden Zeichen genommen, eine \textsc{Stern}sche Reihe. Die Summe von je zwei aufeinanderfolgenden ist durch \(2^{r_1} = 2\) teilbar. Die Quotienten sind alle ungerade. Die Summe von je zwei aufeinanderfolgenden dieser Zahlen ist durch \(2^{r_2} = 4\) teilbar, die Quotienten sind alle ungerade usw.

Allgemeiner kann man \(f(x) = x^{2a+1}(x^2-1)^m\) setzen. Dann findet man z. B. für \(a = 1\)
\[(-1)^n E^{n+1} \equiv 1 - 2\ldotp 3n + 2^3\ldotp 9\binom{n}{2} - 2^4\ldotp 99\binom{n}{3} + 2^7\ldotp 9\ldotp 49\binom{n}{4} \pmod{9\ldotp 2^8}. \tag{3.}\]

Insbesondere ist (\textsc{Sylvester})
\[E^n \equiv 1 \pmod{4}, \qquad (-1)^n E^{n+1} \equiv 1 - 6n \pmod{72}. \tag{4.}\]

Wählt man endlich \(f(x) = x^{2a+1}(1-x^{2b})^c\), so erkennt man (\textsc{Stern}, \emph{\textsc{Crelles} Journ. Bd. 79, S. 94}), daß
\[k^{2a}(1-k^{2b})^c \quad \text{\emph{und}} \quad (2b)^c c! \tag{5.}\]
durch dieselbe Potenz von 2 teilbar sind.

Setzt man wieder \((-1)^n E^n = k^{2n}\), so ist
\[k^{2n} = \sum\limits_{s} \binom{n}{s}(k^2-1)^s = \sum\limits_{s} n(n-1)(n-s+1)\frac{(k^2-1)^s}{s!}.\text{\Sic{f621}}\]
Nun ist aber
\[\frac{(k^2-1)^s}{s!} = 2^s c_s,\]
wo \(c_s\) ungerade ist (d. h. ein Bruch ist, dessen Zähler und Nenner ungerade sind). Mithin ist
\[k^{2s} \equiv \sum\limits_{s}{}_{0}^{m-1} n(n-1)\cdots(n-s+1)c_s 2^s \pmod{2^m}\text{\Sic{f622}}\]
und folglich
\[k^{2a} - k^{2b} \equiv 2(a-b)\sum\limits_{s} \frac{a(a-1)\cdots(a-s+1) - b(b-1)\cdots(b-s+1)}{a-b} c_s 2^{s-1}.\] \NFolio{F71}{847}Da die Summe ungerade ist, so ist stets und nur dann \(k^{2a} \equiv k^{2b} \pmod{2^m}\), wenn \(a \equiv b \;\mathrm{mod.}\; 2^{m-1}\) ist. Demnach bilden die Zahlen
\[k^0, k^2, k^4 \cdots k^{2m-2},\text{\Sic{f623}}\]
die sich von da an \(\mathrm{mod.}\; 2^m\) periodisch wiederholen, ein vollständiges Restsystem ungerader Zahlen \(\mathrm{mod.}\; 2^m\). Diese Bemerkung verdanke ich einer Mitteilung des Hrn. J. \textsc{Schur}.

\Head{\SecMark{F71-s19}{§ 19}§ 19.}
Man kann auch die Betrachtung des \Go{de-F71-s6}{§ 6} auf die Funktionen \(H^n\) übertragen. Setzt man
\[H'^n = H^n(x^m),\]
so ist nach \Go{de-q-F71-9-2}{(2.)} \Go{de-F71-s9}{§ 9}
\[f(t+H'+1) = x^m f(t+H') + (1-x^m)f(t).\]
In der Gleichung
\[f(z+H+1) - xf(z+H) = (1-x)f(z)\]
ersetze man \(z\) durch \(z+1, z+2 \cdots z+m\)\Sic{f624}. Dann erhält man durch Kombination dieser Relationen
\[(1-x)(x^{m-1}f(z) + x^{m-2}f(z+1) + \cdots + f(z+m-1)) = f(z+m+H) - x^m f(z+H).\]
Setzt man hier \(z = mH'\), so wird
\[f(m(H'+1)+H) - x^m f(mH'+H) = (1-x^m)f(H),\]
und mithin
\[x^{m-1}f(mH') + x^{m-2}f(mH'+1) + \cdots + f(mH'+m-1) = \frac{1-x^m}{1-x}f(H). \tag{1.}\]
Ersetzt man hier \(x\) durch \(\varrho x\), so bleibt \(x^m\) und \(H'\) ungeändert. Man erhält so z. B.
\[\frac{m^{n+1}x^{m-1}R_n(x^m)}{(x^m-1)^{n+1}} = \sum\limits_{\varrho} \frac{\varrho^n R_n(\varrho^{-1}x)}{(x-\varrho)^{n+1}}, \tag{2.}\]
wo \(\varrho\) die \(m\) Wurzeln der Gleichung \(\varrho^m = 1\) durchläuft. Für \(m = 2\) findet man
\[2^{n+1}xR_n(x^2) = (1+x)^{n+1}R_n(x) - (1-x)^{n+1}R_n(-x). \tag{3.}\]

\selectlanguage{german}\frenchspacing
\UnitStart{F72}{1}{1911a. Der Rang einer Matrix}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1911, pp.~20–29}
\NFolio{F72}{20}\ChapTitle{Über den Rang einer Matrix}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Die Reduktion einer Schar von bilinearen Formen auf die Normalform von \textsc{Weierstrass} hat \textsc{Eduard Weyr} in seiner Abhandlung \emph{Zur Theorie der bilinearen Formen, Monatsberichte\Sic{f625} für Mathematik und Physik, 1. Jahrgang,} mit Hilfe der Matrizenrechnung ausgeführt. Die invarianten Zahlen, von denen die Normalform abhängt, hat er, ebenso wie \textsc{Weierstrass}, aber auf einem ganz anderen Wege, direkt definiert, nicht, wie \textsc{Camille Jordan} oder \textsc{Stickelberger}, ihre Bedeutung aus der Normalform nachträglich abgelesen.

Die Grundlage seiner Arbeit bildet außer der Formel von \textsc{Sylvester}
\[\varrho_{AB} \leq \varrho_A, \qquad \varrho_{AB} \leq \varrho_B \tag{1.}\]
die Beziehung\FA{q-F72-0-2}
\[\varrho_A + \varrho_B \leq n + \varrho_{AB}, \tag{2.}\]
worin \(\varrho_A\) den Rang der Matrix \(n\)ten Grades \(A\) bezeichnet. Beide Formeln sind enthalten in der Ungleichheit\FA{q-F72-0-3}
\[\varrho_{AB} + \varrho_{BC} \leq \varrho_B + \varrho_{ABC}, \tag{3.}\]
die sich, ebenso wie \Go{de-q-F72-0-2}{(2.)}, ohne weiteres aus dem Satze von \textsc{Weyr} (S. 15) ergibt:

\emph{I. Wenn die Spalte \(z\) die Lösungen der Gleichung \(ABz = 0\) durchläuft, so stellt \(Bz\) genau \(\varrho_B - \varrho_{AB}\) linear unabhängige Spalten dar.}

Die neue Ungleichheit \Go{de-q-F72-0-3}{(3.)} kann auf die schärfere Form
\[\varrho_{ABC} - \varrho_{AB} - \varrho_{BC} + \varrho_B = \varrho_{LBN} \qquad (LBC = ABN = 0) \tag{4.}\]
gebracht werden, worin \(L\) und \(N\) \emph{vollständige} Lösungen der Gleichungen \(LBC = 0\) und \(ABN = 0\) sind. Setzt man darin \(A = 0\), \(N = E\) oder \(C = 0\), \(L = E\), so erhält man\FA{q-F72-0-5}
\[\varrho_B - \varrho_{BC} = \varrho_{LB}, \qquad \varrho_B - \varrho_{AB} = \varrho_{BN}. \tag{5.}\]

Ersetzt man aber \(A,\penalty300  B,\penalty300  C\) durch \(A,\penalty300  E,\penalty300  B\), so findet man\FA{q-F72-0-6}
\[\varrho_A + \varrho_B - \varrho_{AB} = n - \varrho_{LM} \qquad (AM = LB = 0), \tag{6.}\] \NFolio{F72}{21}worin \(L\) und \(M\) vollständige Lösungen der Gleichungen \(AM = 0\) und \(LB = 0\) sind, oder in mehr symmetrischer Form
\[\varrho_A - \varrho_{AB} = \varrho_L - \varrho_{LM}, \qquad \varrho_B - \varrho_{AB} = \varrho_M - \varrho_{LM}. \tag{7.}\]

Sei \(A\) eine Matrix von verschwindender Determinante, und \(\varrho_\varkappa\) der Rang von \(A^\varkappa\). Ersetzt man nun \(A,\penalty300  B,\penalty300  C\) in \Go{de-q-F72-0-3}{(3.)} durch \(A,\penalty300  A^{\varkappa-1},\penalty300  A\), so erhält man die Ungleichheit\FA{q-F72-0-8}
\[\varrho_{\varkappa-1} - 2\varrho_\varkappa + \varrho_{\varkappa+1} \geq 0. \tag{8.}\]

Es sind also nicht nur die ersten, sondern auch die zweiten Differenzen der Rangzahlen \(\varrho_0 (= n),\penalty300  \varrho_1,\penalty300  \varrho_2,\penalty300  \cdots\) positiv. Ein besonderes Interesse gewinnt diese Beziehung dadurch, daß ihre linke Seite die Anzahl der Elementarteiler der Determinante \(|sE - A|\) ist, die gleich \(s^\varkappa\) sind (vgl. \textsc{Schlesinger}, \emph{Handbuch der Theorie der linearen Differentialgleichungen Bd. I S. 127}). Daher gilt der Satz:

II. \emph{Die Anzahl der Elementarteiler der Determinante \(|sE - A|\), die gleich \(s^\varkappa\) sind, ist gleich dem Range der Matrix \(PA^{\varkappa-1}Q\), falls \(P\) und \(Q\) vollständige Lösungen der Gleichungen \(PA^\varkappa = 0\) und \(A^\varkappa Q = 0\) bedeuten.}

Insbesondere ist die Anzahl ihrer für \(s = 0\) verschwindenden linearen Elementarteiler gleich dem Range der Matrix \(PQ\), wo \(P\) und \(Q\) vollständige Lösungen der Gleichungen \(PA = 0\) und \(AQ = 0\) sind. Diesen Satz hat schon \textsc{Stickelberger} gefunden, und seinen Beweis habe ich in meiner Arbeit \emph{Über die prinzipale Transformation der Thetafunktionen mehrerer Variabeln, \textsc{Crelles} Journ. Bd. 95 S. 267} wiedergegeben.

Setzt man
\[\varrho_{\varkappa-1} - \varrho_\varkappa = \lambda_\varkappa, \tag{9.}\]
so ist
\[\lambda_1 \geq \lambda_2 \geq \cdots \geq \lambda_\nu > 0,\]
und \(\lambda_\varkappa - \lambda_{\varkappa+1}\) ist die Anzahl der Elementarteiler von \(|sE - A|\), die gleich \(s^\varkappa\) sind, demnach \(\lambda_\varkappa\) die Anzahl derjenigen, deren Exponent \(\geq \varkappa\) ist. Enthält der größte gemeinsame Teiler der Unterdeterminanten des Grades \(n - \lambda\) von \(|sE - A|\) den Faktor \(s\) in der Potenz \(\delta_\lambda\), und setzt man\FA{q-F72-0-10}
\[\delta_{\lambda-1} - \delta_\lambda = \varkappa_\lambda \tag{10.}\]
so sind
\[\varkappa_1 \geq \varkappa_2 \geq \cdots \geq \varkappa_\mu > 0,\]
die \emph{invarianten Exponenten} jener Elementarteiler, und
\[\delta = \varkappa_1 + \varkappa_2 + \cdots + \varkappa_\mu = \lambda_1 + \lambda_2 + \cdots + \lambda_\nu\]
ist der Exponent der in \(|sE - A|\) enthaltenen Potenz von \(s\). Dann ist auch \(\varkappa_\lambda\) die Anzahl der \emph{Rangdifferenzen} \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_\nu\), die \(\geq \lambda\) sind, also \(\varkappa_1 = \nu\).

\NFolio{F72}{22}Zwei solche Zerlegungen einer Zahl \(\delta\) in positive Summanden habe ich \emph{assoziierte} genannt, \emph{\Go{de-F56}{Über die charakteristischen Einheiten der symmetrischen Gruppe}, Sitzungsberichte 1903 S. 342.} Sie bestimmen sich gegenseitig vollständig durch die Bedingungen, daß \(\varkappa_1 = \nu\), \(\lambda_1 = \mu\) ist, und daß die Zahlen \(\varkappa_\alpha + \lambda_\beta - \alpha - \beta + 1\) alle von Null verschieden sind. Zwischen ihnen besteht die Relation
\[\varkappa_1 + 3\varkappa_2 + 5\varkappa_3 + \cdots + (2\mu - 1)\varkappa_\mu = \lambda_1^2 + \lambda_2^2 + \cdots \lambda_\nu^2,\text{\Sic{f626}} \tag{11.}\]
die bei der Berechnung der Anzahl der linear unabhängigen, mit \(A\) vertauschbaren Matrizen eine Rolle spielt (vgl. \textsc{Hensel}, \emph{Theorie der Körper von Matrizen, \textsc{Crelles} Journ. Bd. 127 S. 159}). Sie ergibt sich aus der allgemeineren evidenten Formel
\[\Shrink{0.936}{\begin{aligned} F(\lambda_1) + F(\lambda_2) + \cdots + F(\lambda_\nu) &= (\varkappa_1 - \varkappa_2) F(1) + (\varkappa_2 - \varkappa_3) F(2) + \cdots + (\varkappa_{\mu-1} - \varkappa_\mu) F(\mu - 1) + \varkappa_\mu F(\mu) \\ &= \varkappa_1 F(1) + \varkappa_2 (F(2) - F(1)) + \varkappa_3 (F(3) - F(2)) + \cdots + \varkappa_\mu (F(\mu) - F(\mu - 1)) \end{aligned}}\]

Daß in der Tat \(\varrho_{\varkappa-1} - 2\varrho_\varkappa + \varrho_{\varkappa+1}\) die Anzahl der Elementarteiler \(s^\varkappa\) der Determinante \(|sE - A|\) ist, kann man leicht einsehen, wenn man die Normalform von \textsc{Weierstrass}, in die sich \(A\) durch kontragrediente Substitutionen transformieren läßt, als bekannt voraussetzt. Der Beweis wird aber durchsichtiger, wenn man die Normalform auf dem Wege von \textsc{Weyr} entwickelt. Daher will ich hier diese Herleitung in einer möglichst einfachen und deutlichen Form wiedergeben.

\Head{\SecMark{F72-s1}{§ 1}§ 1.}
Ist \(AB = 0\), ist \(\varrho\) der Rang von \(A\), und \(\sigma\) der von \(B\), so ist \(\varrho + \sigma \leq n\). Ist \(A\) gegeben, so kann man \(B\) so bestimmen, daß \(\varrho + \sigma = n\) wird. Dann heißt \(Y = B\) eine \emph{vollständige Lösung} der Gleichung \(AY = 0\), und wenn \(V\) eine willkürliche Matrix ist, so ist \(Y = BV\) ihre allgemeinste Lösung. Zugleich ist \(X = A\) eine vollständige Lösung der Gleichung \(XB = 0\) und \(X = UA\) ihre allgemeinste Lösung.

Ich bezeichne mit \((x)\) oder \(x\) eine (nicht quadratische) Matrix von \(n\) Zeilen und nur einer Spalte, worin \(n\) Größen \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) untereinander stehen; ich nenne sie eine \emph{einspaltige Matrix} oder kurz eine \emph{Spalte}. Z. B. ist \(y = Ax\) der symbolische Ausdruck für das System der \(n\) linearen Formen
\[\begin{array}{cccccccccc} y_1 & = & a_{11} x_1 & + & a_{12} x_2 & + & \cdots & + & a_{1n} x_n & , \\ y_2 & = & a_{21} x_1 & + & a_{22} x_2 & + & \cdots & + & a_{2n} x_n & , \\ \dots & & \dots & & \dots & & \dots & & \dots & , \\ y_n & = & a_{n1} x_1 & + & a_{n2} x_2 & + & \cdots & + & a_{nn} x_n & . \end{array}\]

Ist \(B\) eine vollständige Lösung der Gleichung \(AB = 0\), und ist \(x\) eine willkürliche Spalte, so ist \(y = Bx\) die allgemeinste Lösung der Gleichung \(Ay = 0\).

\NFolio{F72}{23}I. \emph{Wenn die Spalte \(z\) die Lösungen der Gleichung \(ABz = 0\) durchläuft, so stellt \(Bz\) genau \(\varrho_B - \varrho_{AB}\) linear unabhängige Spalten dar.}

Denn zu den \(\tau = n - \varrho_{AB}\) unabhängigen Lösungen der Gleichung \(ABz = 0\) gehören die \(\sigma = n - \varrho_B\) Lösungen \(z',\penalty300  z'',\penalty300  \cdots z^{(\sigma)}\) der Gleichung \(Bz = 0\). Werden sie durch \(z^{(\sigma+1)}, \cdots z^{(\tau)}\) zu einem vollständigen System von \(\tau\) Lösungen ergänzt, so sind die \(\tau - \sigma = \varrho_B - \varrho_{AB}\) Spalten \(Bz^{(\sigma+1)}, \cdots Bz^{(\tau)}\) unabhängig. Denn ist
\[0 = c_{\sigma+1} Bz^{(\sigma+1)} + \cdots + c_\tau Bz^{(\tau)} = B(c_{\sigma+1} z^{(\sigma+1)} + \cdots + c_\tau z^{(\tau)}),\]
wo \(c_1,\penalty300  c_2,\penalty300  \cdots\) \emph{skalare} Faktoren sind, so ist
\[c_{\sigma+1} z^{(\sigma+1)} + \cdots + c_\tau z^{(\tau)} = c_1 z' + \cdots + c_\sigma z^{(\sigma)},\]
und mithin \(c_1 = 0, \cdots c_\tau = 0\).

Ist \(L\) eine vollständige Lösung der Gleichung \(LB = 0\), so läßt sich \(y\) stets und nur dann in der Form \(y = Bz\) darstellen, wenn \(Ly = 0\) ist. Daher ist \(\varrho_B - \varrho_{AB}\) auch die Anzahl der unabhängigen Lösungen der \(2n\) Gleichungen \(Ay = 0\) und \(Ly = 0\). In dieser Form findet sich der Satz von \textsc{Weyr} in der Arbeit von \textsc{Karst}, \emph{Lineare Funktionen und Gleichungen, Programm (No. 127) der Realschule zu Lichtenberg, Ostern 1909 (S. 43).} Für die Anwendungen ist die folgende Form die bequemste:

III. \emph{Ist \(ABC = 0\), so ist \(\varrho_{AB} + \varrho_{BC} \leq \varrho_B\). Ist \(A\) eine vollständige Lösung der Gleichung \(A(BC) = 0\), oder ist \(C\) eine solche der Gleichung \((AB)C = 0\), so ist}
\[\varrho_{AB} + \varrho_{BC} = \varrho_B.\]

Seien zunächst \(A,\penalty300  B,\penalty300  C\) drei beliebige Matrizen. Ersetzt man in dem Satze I die Matrix \(B\) durch \(BC\), so ist \(\lambda = \varrho_{BC} - \varrho_{ABC}\) die Anzahl der Spalten \(y',\penalty300  y'',\penalty300  \cdots\), wofür \(ABCy = 0\) ist, und die Spalten \(BCy',\penalty300  BCy'',\penalty300  \cdots\) unabhängig sind. Dann genügen \(z' = Cy',\penalty300  z'' = Cy'',\penalty300  \cdots\) der Gleichung \(ABz = 0\), und die \(\lambda\) Spalten \(Bz' = BCy',\penalty300  Bz'' = BCy'',\penalty300  \cdots\) sind unabhängig. Da es aber nicht mehr als \(\varrho_B - \varrho_{AB}\) solche Spalten \(z',\penalty300  z'',\penalty300  \cdots\) gibt, so ist \(\lambda \leq \varrho_B - \varrho_{AB}\) oder\FA{q-F72-1-3}
\[\varrho_{AB} + \varrho_{BC} \leq \varrho_B + \varrho_{ABC}. \tag{3.}\]
Diese merkwürdige Relation ist also eine unmittelbare Folge des Satzes von \textsc{Weyr}. Ist speziell \(ABC = 0\), so ist \(\varrho_{AB} + \varrho_{BC} \leq \varrho_B\).

Ist \(C\) eine vollständige Lösung der Gleichung \((AB)C = 0\), und ist \(x\) eine willkürliche Spalte, so ist \(z = Cx\) die allgemeinste Lösung der Gleichung \((AB)z = 0\). Unter den Spalten \(Bz = BCx\), d. h. unter den \(n\) Spalten der Matrix \(BC\) sind aber \(\varrho_{BC}\) linear unabhängig. Nach Satz I ist daher \(\varrho_B - \varrho_{AB} = \varrho_{BC}\). (Vgl. Formel \Go{de-q-F72-0-5}{(5.)}). Jede der beiden in dem Satze III für das Bestehen dieser Gleichung ausgesprochenen \NFolio{F72}{24}Bedingungen ist hinreichend, aber nicht notwendig. Daher ist auch nicht die eine eine Folge der anderen.

Ist \(A\) eine vollständige Lösung der Gleichung \(A(BC) = 0\), so ist
\[\varrho_A + \varrho_{BC} = n, \qquad \varrho_{AB} + \varrho_{BC} = \varrho_B\]
und mithin
\[\varrho_A + \varrho_B = \varrho_{AB} + n.\]

Umgekehrt seien \(A\) und \(B\) irgend zwei gegebene Matrizen, die dieser Bedingung genügen. Ist dann \(C\) eine vollständige Lösung der Gleichung \((AB)C = 0\), so ist \(\varrho_{AB} + \varrho_{BC} = \varrho_B\), mithin \(\varrho_A + \varrho_{BC} = n\), und folglich ist \(A\) eine vollständige Lösung der Gleichung \(A(BC) = 0\). So gelangt man zu einer dritten Form des Satzes von \textsc{Weyr}:

IV. \emph{Stets und nur dann ist \(\varrho_A + \varrho_B = \varrho_{AB} + n\), wenn es eine solche Matrix \(C\) gibt, daß \(A\) eine vollständige Lösung der Gleichung \(A(BC) = 0\) ist, oder eine solche \(D\), daß \(B\) eine vollständige Lösung der Gleichung \((DA)B = 0\) ist. Allgemein ist}
\[\varrho_A + \varrho_B \leq \varrho_{AB} + n, \qquad (n - \varrho_A) + (n - \varrho_B) \geq n - \varrho_{AB}.\]

Von jenen beiden Bedingungen ist demnach jede eine Folge der anderen. Die Zahl \(n - \varrho_A\) nennt \textsc{Weyr} die \emph{Nullität} der Matrix \(A\). Doch ist es vorzuziehen, mit dem von \(n\) unabhängigen Begriffe \emph{Rang} zu operieren.

Nun seien wieder \(A\), \(B\), \(C\) drei beliebige Matrizen. Eine unmittelbare Folgerung aus der Relation \Go{de-q-F72-1-3}{(3.)} ist der Satz:

V. \emph{Ist der Rang von \(B\) gleich dem von \(AB\), so ist auch der Rang von \(BC\) gleich dem von \(ABC\).}

Zu einer schärferen Einsicht in die Bedeutung der Ungleichheit \Go{de-q-F72-1-3}{(3.)} führt die folgende Entwicklung. Seien \(L\) und \(N\) vollständige Lösungen der Gleichungen \(LBC = 0\) und \(ABN = 0\).

Ist dann \(U\) eine vollständige Lösung der Gleichung \(A(BC)U = 0\), so ist \(\varrho_{ABC} + \varrho_{BCU} = \varrho_{BC}\). Da \(X = CU\) eine Lösung der Gleichung \(ABX = 0\) ist, so ist \(CU = NV\), also \(LB(NV) = LB(CU) = (LBC)U = 0\) oder \(L(BN)V = 0\) und mithin \(\varrho_{LBN} + \varrho_{BNV} \leq \varrho_{BN}\), und weil \(\varrho_{BNV} = \varrho_{BCU} = \varrho_{BC} - \varrho_{ABC}\) ist,
\[\varrho_{BC} - \varrho_{ABC} \leq \varrho_{BN} - \varrho_{LBN}.\]

Ist dagegen \(V\) eine vollständige Lösung der Gleichung \(L(BN)V = 0\), so ist \(\varrho_{LBN} + \varrho_{BNV} = \varrho_{BN}\). Da \(Y = BNV\) der Gleichung \(LY = 0\) genügt, und da \(Y = BC\) eine vollständige Lösung dieser Gleichung ist, so ist \(BNV = BCU\) und mithin \(A(BC)U = 0\), also \(\varrho_{ABC} + \varrho_{BCU} \leq \varrho_{BC}\), und weil \(\varrho_{BCU} = \varrho_{BNV} = \varrho_{BN} - \varrho_{LBN}\) ist,
\[\varrho_{BN} - \varrho_{LBN} \leq \varrho_{BC} - \varrho_{ABC}.\]

Folglich ist
\[\varrho_{BC} - \varrho_{ABC} = \varrho_{BN} - \varrho_{LBN}, \qquad \varrho_{AB} + \varrho_{BN} = \varrho_B,\] \NFolio{F72}{25}und mithin\FA{q-F72-1-4}
\[\varrho_{ABC} - \varrho_{AB} - \varrho_{BC} + \varrho_B = \varrho_{LBN}. \tag{4.}\]

Diese Formel umfaßt alle bisher entwickelten Resultate.

\Head{\SecMark{F72-s2}{§ 2}§ 2.}
Aus der Gleichung \Go{de-q-F72-1-4}{(4.)} ergibt sich der Satz von \textsc{Weyr} (S. 17):

VI. \emph{Sind die ganzen Funktionen \(f(s)\) und \(g(s)\) teilerfremd, und ist \(n - \alpha\) der Rang von \(f(A)\), und \(n - \beta\) der von \(g(A)\), so ist \(n - \alpha - \beta\) der Rang von \(f(A)g(A)\).}

Man bestimme die ganzen Funktionen \(f_1(s)\) und \(g_1(s)\) so, daß \(f(s)f_1(s) + g(s)g_1(s) = 1\) wird, und setze \(f(A) = P\), \(f_1(A) = P_1\), \(g(A) = Q\), \(g_1(A) = Q_1\). Dann ist \(P_1P + QQ_1 = E\). Ferner ist nach \Go{de-q-F72-0-6}{(6.)}
\[\varrho_P + \varrho_Q - \varrho_{PQ} = n - \varrho_{LM},\]
wo \(L\) und \(M\) vollständige Lösungen der Gleichungen \(LQ = 0\) und \(PM = 0\) sind. Daher ist
\[LM = L(P_1P + QQ_1)M = LP_1(PM) + (LQ)Q_1M = 0,\]
und mithin
\[(n - \varrho_P) + (n - \varrho_Q) = n - \varrho_{PQ}.\]

Sind allgemeiner je zwei der Funktionen \(f(s),\penalty300  g(s),\penalty300  h(s),\penalty300  \cdots\) teilerfremd, und ist \(n - \gamma\) der Rang von \(h(A)\), so ist \(n - \alpha - \beta - \gamma - \cdots\) der Rang von \(f(A)g(A)h(A) \cdots\).

Da es nicht mehr als \(n^2\) unabhängige Matrizen \(n\)ten Grades gibt, so besteht zwischen den Potenzen \(A^0,\penalty300  A^1,\penalty300  A^2,\penalty300  \cdots\) eine lineare Beziehung. Sei \(\psi(A) = 0\) die Gleichung niedrigsten Grades, der \(A\) genügt, sei \(\varphi(s) = |sE - A|\) die charakteristische Determinante von \(A\), und seien \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) die Wurzeln der beiden Gleichungen \(\varphi(s) = 0\), und \(\psi(s) = 0\) zusammengenommen. Ist also
\[\varphi(s) = (s - a)^\alpha (s - b)^\beta (s - c)^\gamma, \cdots, \qquad \psi(s) = (s - a)^\varkappa (s - b)^\lambda (s - c)^\mu \cdots,\]
so sind \(\alpha\) und \(\varkappa\) nicht beide Null. Daher ist \(\alpha > 0\). Denn sonst wäre \(\varkappa > 0\) und \(|A - aE|\) von Null verschieden, und aus der Gleichung
\[(A - aE)^\varkappa (A - bE)^\lambda (A - cE)^\mu \cdots = 0\]
könnte man den Faktor \((A - aE)^\varkappa\) wegheben.

Ist \(n - \alpha'\) der Rang von \((A - aE)^\varkappa\), \(n - \beta'\) der von \((A - bE)^\lambda, \cdots\), so ist \(n - \alpha' - \beta' - \gamma' - \cdots\) der des Produktes, und demnach ist
\[\alpha' + \beta' + \gamma' + \cdots = n, \qquad (\alpha - \alpha') + (\beta - \beta') + (\gamma - \gamma') + \cdots = 0.\]

Ist etwa \(\varkappa = 0\), so ist \(\alpha' = 0\), also \(\alpha' < \alpha\). Ist aber \(\varkappa > 0\), so verschwinden in der Matrix \((A - aE)^\varkappa\) alle Determinanten \((n - 1)\)ten, \((n - 2)\)ten, \(\cdots\) \((n - \alpha' + 1)\)ten Grades. Für \(s = 0\) verschwindet folglich \NFolio{F72}{26}die Funktion \(|(A - aE)^\varkappa - sE|\) der Variabeln \(s\) nebst ihren ersten \(\alpha' - 1\) Ableitungen. Nun ist aber \(0\) eine \(\alpha\)fache charakteristische Wurzel der Matrix \(A - aE\) und folglich auch der Matrix \((A - aE)^\varkappa\). Daher ist
\[\alpha \geq \alpha', \; \beta \geq \beta', \; \gamma \geq \gamma', \; \cdots\]
und mithin
\[\alpha' = \alpha, \beta' = \beta, \gamma' = \gamma, \cdots,\]
also stets \(\alpha' > 0\), und demnach auch \(\varkappa > 0\). Ist \(\varrho_\tau\) der Rang von \((A - aE)^\tau\), so ergibt sich wie oben, daß \(\varrho_\tau \geq n - \alpha\) ist. Da aber \(\varrho_{\varkappa+1} \leq \varrho_\varkappa = n - \alpha\) ist, so ist \(\varrho_\varkappa = \varrho_{\varkappa+1} = \varrho_{\varkappa+2} = \cdots = n - \alpha\). Dagegen ist \(\varrho_{\varkappa-1} < n - \alpha\)\Sic{f627}. Denn sonst hätte nach Satz VI
\[(A - aE)^{\varkappa-1} (A - bE)^\lambda (A - cE)^\mu \cdots\]
den Rang \(n - \alpha - \beta - \gamma \cdots = 0\)\Sic{f628}, während \(\psi(A) = 0\) die Gleichung niedrigsten Grades für \(A\) ist. Nach \Go{de-q-F72-0-8}{(8.)} ist demnach
\[\varrho_0 > \varrho_1 > \cdots > \varrho_{\varkappa-1} > \varrho_\varkappa = \varrho_{\varkappa+1} = \varrho_{\varkappa+2} = \cdots = n - \alpha. \tag{12.}\]

Für die Reduktion von \(A\) auf die Normalform ist die Gleichung \(\varrho_\varkappa = n - \alpha\) von der größten Wichtigkeit. Es ist möglich, daß \(\varrho_1 > n - \alpha\) ist, daß also die Gleichung \((A - aE)x = 0\) weniger als \(\alpha\) unabhängige Lösungen besitzt. Dann gibt es aber einen solchen Exponenten \(\tau\), daß die Gleichung \((A - aE)^\tau x = 0\) genau \(\alpha\) Lösungen hat, und dies tritt stets und nur dann ein, wenn \(\tau \geq \varkappa\) ist.

\Head{\SecMark{F72-s3}{§ 3}§ 3.}
Der Einfachheit halber nehme ich jetzt an, die Matrix \(A\) habe die charakteristische Wurzel \(0\), \(\varphi(s)\) sei durch \(s^\delta\), \(\psi(s)\) durch \(s^\nu\) genau teilbar, \(A^\tau\) habe den Rang \(\varrho_\tau\). Die Gleichung \(A^\nu x = 0\) hat dann \(n - \varrho_\nu = \delta = \varrho_0 - \varrho_\nu\) unabhängige Lösungen, und genau dieselben hat die Gleichung \(A^{\nu+1}x = 0\) oder \(A^{\nu+2}x = v, \cdots\)\Sic{f629} weil \(\varrho_\nu = \varrho_{\nu+1} = \varrho_{\nu+2}, \cdots\) ist. Diese Lösungen wollen wir in folgender Art wählen: \(u,\penalty300  u',\penalty300  u'',\penalty300  \cdots\) seien \(\lambda_\nu = \varrho_{\nu-1} - \varrho_\nu\) Lösungen der Gleichung \(A^\nu x = 0\), wofür die Spalten \(A^{\nu-1}x\) unabhängig sind; \(v,\penalty300  v',\penalty300  v'',\penalty300  \cdots\) seien \(\lambda_{\nu-1} = \varrho_{\nu-2} - \varrho_{\nu-1}\) Lösungen der Gleichung \(A^{\nu-1}x = 0\), wofür die Spalten \(A^{\nu-2}x\) unabhängig sind; \(w,\penalty300  w',\penalty300  w'',\penalty300  \cdots\) seien \(\lambda_{\nu-2} = \varrho_{\nu-3} - \varrho_{\nu-2}\) Lösungen der Gleichung \(A^{\nu-2}x = 0\), wofür die Spalten \(A^{\nu-3}x\) unabhängig sind, usw. So erhält man\FA{q-F72-3-13}
\[\lambda_\nu + \lambda_{\nu-1} + \cdots + \lambda_1 = \varrho_0 - \varrho_\nu = \delta \tag{13.}\]
Spalten, die alle der Gleichung \(A^\nu x = 0\) genügen und unabhängig sind, also ein vollständiges System ihrer Lösungen bilden. Denn ist
\[x = au + a'u' + a''u'' + \cdots + bv + b'v' + \cdots + cw + c'w' + \cdots = 0,\]
so ist
\[A^{\nu-1}x = aA^{\nu-1}u + a'A^{\nu-1}u' + a''A^{\nu-1}u'' + \cdots = 0\] \NFolio{F72}{27}und mithin \(a = a' = a'' = \cdots = 0\); sodann
\[A^{\nu-2}x = bA^{\nu-2}v + b'A^{\nu-2}v' + \cdots = 0,\]
und mithin \(b = b' = \cdots = 0\), usw.

Die \(\lambda_\nu\) Lösungen \(u,\penalty300  u',\penalty300  u'',\penalty300  \cdots\) heißen \emph{primitive}, zum Exponenten \(\nu\) \emph{gehörende} Lösungen. Für \(\lambda_\nu\) der \(\lambda_{\nu-1}\) Lösungen \(v,\penalty300  v',\penalty300  v'',\penalty300  \cdots\) können und sollen die Spalten \(Au,\penalty300  Au',\penalty300  Au'',\penalty300  \cdots\) gewählt werden, da \(A^{\nu-2}(Au),\penalty300  A^{\nu-2}(Au'),\penalty300  \cdots\) unabhängig sind. Die übrigen \(\lambda_{\nu-1} - \lambda_\nu\) dieser Lösungen heißen primitive, zum Exponenten \(\nu-1\) gehörende Lösungen. Für \(\lambda_{\nu-1}\) der \(\lambda_{\nu-2}\) Lösungen \(w,\penalty300  w',\penalty300  w'',\penalty300  \cdots\) können und sollen die Spalten \(Av,\penalty300  Av',\penalty300  Av'',\penalty300  \cdots\) gewählt werden, von denen die Spalten \(A^2u,\penalty300  A^2u',\penalty300  A^2u'',\penalty300  \cdots\) einen Teil bilden. Die übrigen \(\lambda_{\nu-2} - \lambda_{\nu-1}\) dieser Lösungen heißen primitive, zum Exponenten \(\nu-2\) gehörende Lösungen usw. Die gesamte Anzahl der primitiven Lösungen ist
\[\lambda_\nu + (\lambda_{\nu-1} - \lambda_\nu) + (\lambda_{\nu-2} - \lambda_{\nu-1}) + \cdots + (\lambda_1 - \lambda_2) = \lambda_1 = \mu.\]
Die \(\mu\) Exponenten, zu denen sie gehören, mögen mit
\[\varkappa_1 \geq \varkappa_2 \geq \qquad \geq \varkappa_\mu > 0\text{\Sic{f630}}\]
bezeichnet werden. Ist \(\varkappa\) einer derselben, und \(p\) eine primitive, dazugehörende Lösung, so ist \(A^\varkappa p = 0\), und unter den oben gewählten \(\delta\) Lösungen, die \emph{Normallösungen} heißen mögen, befinden sich neben \(p\) die \(\varkappa-1\) daraus \emph{abgeleiteten} Lösungen \(Ap,\penalty300  A^2p,\penalty300  \cdots A^{\varkappa-1}p\). Ich nenne sie eine \emph{Kette} von Lösungen.

Demnach zerfallen die \(\delta\) Lösungen in \(\mu\) Ketten von je \(\varkappa_1, \varkappa_2 \cdots \varkappa_\mu\) Lösungen, und es ist\FA{q-F72-3-14}
\[\varkappa_1 + \varkappa_2 + \cdots + \varkappa_\mu = \delta \tag{14.}\]
die Gesamtzahl der Lösungen der Gleichung \(A^\nu x = 0\). Von den Zahlen \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_\mu\) sind \(\lambda_\nu\) gleich \(\nu\), \(\lambda_{\nu-1} - \lambda_\nu\) gleich \(\nu-1\), \(\cdots\) \(\lambda_{\beta-1} - \lambda_\beta\) gleich \(\beta\)\Sic{f631}. Daher sind \Go{de-q-F72-3-13}{(13.)} und \Go{de-q-F72-3-14}{(14.)} \emph{assoziierte} Zerlegungen von \(\delta\); d. h. unter den Zahlen \(\varkappa_1, \varkappa_2 \cdots \varkappa_\mu\) befinden sich \(\lambda_\beta\), die \(\geq \beta\) sind, und unter den Zahlen \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_\nu\) befinden sich folglich \(\varkappa_\alpha\), die \(\geq \alpha\) sind; insbesondere ist \(\varkappa_1 = \nu\) und \(\lambda_1 = \mu\). Oder, wenn von den Zahlen \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_\nu\)
\[\lambda_\varkappa \geq \alpha, \qquad \lambda_{\varkappa+1} < \alpha\]
ist, so ist \(\varkappa_\alpha = \varkappa\); und wenn von den Zahlen \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_\mu\)
\[\varkappa_\lambda \geq \beta, \qquad \varkappa_{\lambda+1} < \beta\]
ist, so ist \(\lambda_\beta = \lambda\).

Dies kann man am einfachsten graphisch einsehen. Denn ist z. B. \(\mu = 3\) und
\[\begin{aligned} \varkappa_1 &= 5 = 1+1+1+1+1 \\ \varkappa_2 &= 3 = 1+1+1 \\ \varkappa_3 &= 2 = 1+1, \end{aligned}\] \NFolio{F72}{28}so ist \(\nu = 5\), und \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_5\) sind die Summen der Elemente der Spalten des obigen Schemas. Das analoge Schema für \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_\nu\) ergibt sich also aus dem für \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_\mu\) durch Vertauschung der horizontalen und der vertikalen Reihen.

Nach \Go{de-q-F72-3-13}{(13.)} ist \(\nu \leq \delta\), also wenn wir zu den Bezeichnungen des \Go{de-F72-s2}{§ 2} zurückkehren,
\[0 < \varkappa \leq \alpha, \qquad 0 < \lambda \leq \beta, \qquad 0 < \mu \leq \gamma, \cdots.\]

Folglich ist \(\psi(s)\) ein Divisor von \(\varphi(s)\), der aber durch jeden Linearfaktor von \(\varphi(s)\) teilbar ist. Demnach ist \(\varphi(A) = 0\).

\Head{\SecMark{F72-s4}{§ 4}§ 4.}
Die \(\alpha\) Normallösungen der Gleichung \((A - aE)^\varkappa x = 0\) seien \(p,\penalty300  p',\penalty300  p'',\penalty300  \cdots\), so geordnet, daß auf jede primitive Lösung die aus ihr abgeleiteten folgen. Die \(\beta\) Normallösungen der Gleichung \((A - bE)^\lambda x = 0\) seien \(q,\penalty300  q',\penalty300  q'',\penalty300  \cdots\), die \(\gamma\) der Gleichung \((A - cE)^\mu x = 0\) seien \(r,\penalty300  r',\penalty300  r'',\penalty300  \cdots\). Die aus diesen \(\alpha + \beta + \gamma + \cdots = n\) Spalten gebildete Matrix \(n\)ten Grades
\[L = (p, p' \cdots; q, q', \cdots; r, r', \cdots; \cdots)\]
hat eine von \(0\) verschiedene Determinante. Denn sonst könnte man skalare Faktoren \(k,\penalty300  k',\penalty300  \cdots\) so bestimmen, daß
\[kp + k'p' + \cdots + lq + l'q' + \cdots + mr + m'r' + \cdots = 0\]
wäre. Setzt man \((s-b)^\lambda (s-c)^\mu \cdots = \chi(s)\), so folgt aus \((A - bE)^\lambda q = 0\) die Gleichung \(\chi(A)q = 0\); ebenso ist \(\chi(A)r = 0\). Daher wäre auch
\[\chi(A)(kp + k'p' + \cdots) = 0, \qquad (A - aE)^\varkappa (kp + k'p' + \cdots) = 0.\]

Bestimmt man \(f(s)\) und \(g(s)\) so, daß
\[\chi(s)f(s) + (s-a)^\varkappa g(s) = 1\]
wird, so ist dann auch
\[(f(A)\chi(A) + g(A)(A - aE)^\varkappa)(kp + k'p' + \cdots) = 0, \qquad kp + k'p' + \cdots = 0,\]
und mithin \(k = k' = \cdots = 0\).

Ist \(p\) eine primitive, zum Exponenten \(\varkappa\) gehörende Lösung, und sind
\[p' = (A - aE)p, \; p'' = (A - aE)p' = (A - aE)^2 p, \cdots p^{(\varkappa-1)} = (A - aE)p^{(\varkappa-2)} = (A - aE)^{\varkappa-1}p\]
die aus ihr abgeleiteten Lösungen, so ist
\[(A - aE)p^{(\varkappa-1)} = (A - aE)^\varkappa p = 0\]
und mithin
\[AL = (ap + p', \; ap' + p'', \cdots ap^{\varkappa-2} + p^{(\varkappa-1)}, \; ap^{(\varkappa-1)}; \cdots).\text{\Sic{f632}}\]

Ist \(B\) die Matrix \(n\)ten Grades der bilinearen Form
\[B = a(x_1y_1 + x_2y_2 + \cdots + x_\varkappa y_\varkappa) + (x_2y_1 + x_3y_2 + \cdots + x_\varkappa y_{\varkappa-1}) + \cdots,\] \NFolio{F72}{29}so ist
\[LB = (ap + p', ap' + p'', \cdots ap^{(\varkappa-2)} + p^{(\varkappa-1)}, ap^{(\varkappa-1)}; \cdots)\]
und mithin
\[AL = LB, \qquad L^{-1}AL = B.\]

Umgekehrt haben zwei \emph{ähnliche} Matrizen dieselben charakteristischen Wurzeln, und für jede solche Wurzel \(a\) die nämlichen Rangzahlen \(\varrho_0,\penalty300  \varrho_1,\penalty300  \varrho_2,\penalty300  \cdots\), also auch dieselben Zahlen \(\delta_0,\penalty300  \delta_1,\penalty300  \delta_2,\penalty300  \cdots\), deren Differenzen nach \Go{de-q-F72-0-10}{(10.)} die Zahlen \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \varkappa_3,\penalty300  \cdots\) sind, und demnach dieselbe \emph{Normalform} \(B\). Für \(B\) aber ist \((s-a)^{\delta\lambda}\)\Sic{f633} der größte gemeinsame Divisor der Unterdeterminanten \((n-\lambda)\)ten Grades von \(|sE - A|\), wie \textsc{Stickelberger}, \emph{Über Scharen von bilinearen und quadratischen Formen, \textsc{Crelles} Journ. Bd. 86 S. 30} und \emph{\textsc{Netto}, Zur Theorie der linearen Substitutionen, Acta math. Bd. 17 S. 267} gezeigt hat. Aus der am Ende des \Go{de-F72-s3}{§ 3} erhaltenen Relation \(\varkappa_1 = \nu\) folgt insbesondere, daß, wenn \(\psi(s) = \psi(s)\vartheta(s)\)\Sic{f634} ist, \(\vartheta(s)\) der größte gemeinsame Divisor der Unterdeterminanten \((n-1)\)\textsuperscript{ten} Grades von \(|sE - A| = \varphi(s)\) ist.

VII. \emph{Enthält die Determinante der Matrix \(A - sE\) den Faktor \(s\) in der Potenz \(s^\delta\), und enthält ihn der größte gemeinsame Divisor ihrer Determinanten \((n-\lambda)\)\textsuperscript{ten} Grades in der Potenz \(s^{\delta\lambda}\)\Sic{f635}, ist ferner \(\varrho_\lambda\) der Rang der Potenz \(A^\lambda\), so sind die beiden Zerlegungen von \(\delta\)}
\[\delta = (\delta_0 - \delta_1) + (\delta_1 - \delta_2) + (\delta_2 - \delta_3) + \cdots = (\varrho_0 - \varrho_1) + (\varrho_1 - \varrho_2) + (\varrho_2 - \varrho_3) + \cdots\]
\emph{assoziierte Zerlegungen.}

\selectlanguage{german}\frenchspacing
\UnitStart{F73}{1}{1911b. Der Rang einer Matrix. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1911, pp.~128–129}
\NFolio{F73}{128}\ChapTitle{Über den Rang einer Matrix. II.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
\Head{\SecMark{F73-s5}{§ 5}§ 5.}
Will man die Normalform \(B\) einer bilinearen Form \(A\) untersuchen, ohne auf die \textsc{Weierstrass}sche Definition der Elementarteiler zurückzugehen, so muß man die früheren Entwicklungen noch durch folgende Bemerkungen ergänzen.

Wenn die Matrix \(n\)ten Grades
\[A = \begin{pmatrix} A' & 0 \\ 0 & A'' \end{pmatrix}\]
in die beiden Matrizen \(A'\) und \(A''\) der Grade \(n'\) und \(n''\) \emph{vollständig zerfällt}, so ist
\[A^{\varkappa} = \begin{pmatrix} A'^{\varkappa} & 0 \\ 0 & A''^{\varkappa} \end{pmatrix},\]
und mithin in leicht verständlicher Bezeichnung
\[\varrho_{\varkappa} = \varrho'_{\varkappa} + \varrho''_{\varkappa}, \qquad \lambda_{\varkappa} = \lambda'_{\varkappa} + \lambda''_{\varkappa}, \qquad \delta = \delta' + \delta''.\]
Den Zerlegungen
\[\delta' = \lambda'_1 + \lambda'_2 + \cdots, \qquad \delta'' = \lambda''_1 + \lambda''_2 + \cdots\]
seien assoziiert die Zerlegungen
\[\delta' = \varkappa'_1 + \varkappa'_2 + \cdots, \qquad \delta'' + \varkappa''_1 + \varkappa''_2 + \cdots.\text{\Sic{f636}}\]
Unter den \(\mu'\) Zahlen \(\varkappa'_1,\penalty300  \varkappa'_2,\penalty300  \cdots\) befinden sich daher \(\lambda'_{\varkappa}\), die \(\geq \varkappa\) sind, und unter den \(\mu''\) Zahlen \(\varkappa''_1,\penalty300  \varkappa''_2,\penalty300  \cdots\) befinden sich \(\lambda''_{\varkappa}\) solche Zahlen. Unter den \(\mu' + \mu''\) Zahlen \(\varkappa'_1,\penalty300  \varkappa'_2,\penalty300  \cdots \varkappa''_1,\penalty300  \varkappa''_2,\penalty300  \cdots\) gibt es folglich \(\lambda'_{\varkappa} + \lambda''_{\varkappa} = \lambda_{\varkappa}\), die \(\geq \varkappa\) sind. Demnach ist der Zerlegung
\[\delta = \lambda_1 + \lambda_2 + \cdots + \lambda_{\nu}\]
assoziiert die Zerlegung
\[\delta = \varkappa'_1 + \varkappa'_2 + \cdots + \varkappa''_1 + \varkappa''_2 + \cdots,\]
worin die Summanden noch nicht der Größe nach geordnet sind. Die für \(s = 0\) verschwindenden Elementarteiler von \(|A - sE|\) haben daher die Exponenten \(\varkappa'_1,\penalty300  \varkappa'_2,\penalty300  \cdots \varkappa''_1,\penalty300  \varkappa''_2,\penalty300  \cdots\), d. h. es sind die Elementarteiler von \(|A' - sE'|\) und \(|A'' - sE''|\) zusammengenommen.

\NFolio{F73}{129}VIII. \emph{Die Elementarteiler der charakteristischen Determinante einer Matrix, die in mehrere Matrizen vollständig zerfällt, sind die der einzelnen Teile zusammengenommen.}

Ist \(F\) die Matrix der Form \(x_2 y_1 + x_3 y_2 + \cdots + x_{\varkappa} y_{\varkappa-1}\), so ist \(F^2\) die der Form \(x_3 y_1 + x_4 y_2 + \cdots + x_{\varkappa} y_{\varkappa-2}\), \(F^3\) die der Form \(x_4 y_1 + x_5 y_2 + \cdots + x_{\varkappa} y_{\varkappa-3}\), usw. Mithin ist \(\varrho_0 = \varkappa\), \(\varrho_1 = \varkappa - 1\), \(\varrho_2 = \varkappa - 2, \cdots\) und \(\lambda_1 = \lambda_2 = \cdots = \lambda_{\varkappa} = 1\). Die charakteristische Determinante der \emph{Elementarform}
\[C = a(x_1 y_1 + x_2 y_2 + \cdots + x_{\varkappa} y_{\varkappa}) + (x_2 y_1 + x_3 y_2 + \cdots + x_{\varkappa} y_{\varkappa-1})\]
hat folglich nur den einen Elementarteiler \((s - a)^{\varkappa}\). Mit Hilfe des obigen Satzes ergeben sich dann die Elementarteiler der charakteristischen Determinante der Normalform \(B\), die in eine Anzahl von Elementarformen der Gestalt \(C\) vollständig zerfällt.

\selectlanguage{german}\frenchspacing
\UnitStart{F74}{1}{1911c. Bieberbachs Beweis eines Satzes von Jordan}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1911, pp.~241–248}
\NFolio{F74}{241}\ChapTitle{Über den von L. \textsc{Bieberbach} gefundenen Beweis eines Satzes von C. \textsc{Jordan}.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
\emph{Jede endliche Gruppe von Matrizen \(n\)ten Grades besitzt eine kommutative invariante Untergruppe, deren Index eine gewisse nur von \(n\) abhängige Grenze nicht überschreitet.}

Für diesen Satz hat Hr. \textsc{Bieberbach} hier einen Beweis entwickelt, der die beiden bisher bekannten Beweise der HH. \textsc{Jordan} und \textsc{Blichfeldt} an Einfachheit weit übertrifft, wenn auch der letztere für die wirkliche Bestimmung der Gruppen des Grades \(n\) mehr leistet. Dieser neue Beweis läßt sich, ohne an seinem Gedankengange etwas wesentliches zu ändern, formal merklich vereinfachen.

Daß nämlich die Koeffizienten einer Matrix \(R\) kleine Werte haben, drücke ich dadurch aus, daß die Summe \(\vartheta\) ihrer \(n^2\) Normen unter einer gewissen Grenze \(\mu\) liegt, während Hr. \textsc{Bieberbach} dies von dem absoluten Betrage \(\eta\) des größten Koeffizienten aussagt. Die Größe \(\vartheta\) nun bleibt ungeändert, wenn \(R\) durch zwei \emph{unitäre} Substitutionen \(U\), \(V\) transformiert, also durch \(URV\) ersetzt wird, während \(\eta\) keinerlei Invarianteneigenschaft besitzt. Jene zuerst von Hrn. J. \textsc{Schur} in seiner Arbeit \emph{Über die charakteristischen Wurzeln einer linearen Substitution mit einer Anwendung auf die Theorie der Integralgleichungen, Math. Annalen Bd. 66} benutzte Größe \(\vartheta\) ist daher weit bequemer als \(\eta\) zu verwenden, und zugleich gewinnt die ganze Untersuchung auf diese Weise an Anschaulichkeit. Um den scharfsinnigen Beweis des Hrn. \textsc{Bieberbach} leichter zugänglich zu machen, will ich meine Vereinfachung seiner Entwicklung kurz darlegen.

\Head{\SecMark{F74-s1}{§ 1}§ 1.}
Die Substitutionen einer endlichen Gruppe \(\mathfrak{G}\) lassen eine positive \textsc{Hermite}sche Form ungeändert. Transformiert man diese durch zwei konjugiert komplexe Substitutionen in die Hauptform \(E\), so werden jene \emph{unitär}, genügen also den Bedingungen
\[U\bar{U}' = E, \qquad \bar{U}'U = E, \qquad \bar{U}' = U^{-1}, \tag{1.}\] \NFolio{F74}{242}wo \(\bar{U}\) die zu \(U\) konjugiert komplexe Matrix bezeichnet. Jede dieser drei Gleichungen ist eine Folge jeder andern.

Sind \(r_1,\penalty300  r_2,\penalty300  \cdots r_n\) die charakteristischen Wurzeln der Matrix der Form \(R = \sum r_{\varkappa\lambda} x_\varkappa y_\lambda\), so bezeichne ich mit
\[\chi(R) = \sum r_{\lambda\lambda} = \sum r_\lambda \tag{2.}\]
die \emph{Spur} von \(R\). Dann ist
\[\chi(RS) = \chi(SR) = \sum\limits_{\varkappa, \lambda} r_{\varkappa\lambda} s_{\lambda\varkappa}. \tag{3.}\]

Ferner bezeichne ich mit
\[\vartheta(R) = \chi(R\bar{R}') = \chi(\bar{R}'R) = \sum\limits_{\varkappa, \lambda} r_{\varkappa\lambda} \bar{r}_{\varkappa\lambda} \tag{4.}\]
die Summe der Normen der \(n^2\) Koeffizienten, die \emph{Spannung} von \(R\). Sind dann \(U\) und \(V\) unitäre Formen, so ist
\[\vartheta(UR) = \chi(\bar{R}'\bar{U}'UR) = \chi(\bar{R}'R) = \vartheta(R)\]
und\FA{q-F74-1-5}
\[\vartheta(R) = \vartheta(UR) = \vartheta(RV) = \vartheta(URV). \tag{5.}\]

Nun ist
\[A - B = (AB^{-1} - E)B = B(B^{-1}A - E).\]

Ist also \(B\) unitär, so ist\FA{q-F74-1-6}
\[\vartheta(A - B) = \vartheta(E - AB^{-1}) = \vartheta(E - B^{-1}A). \tag{6.}\]

Für je zwei Formen ist nach der \textsc{Schwarz}schen Ungleichheit\FA{q-F74-1-7}
\[\sqrt{\vartheta(P - Q} \leq \sqrt{\vartheta(P)} + \sqrt{\vartheta(Q)}.\text{\Sic{f637}} \tag{7.}\]

Jede unitäre Form \(A\) kann durch eine unitäre Substitution \(P\) in
\[L = P^{-1}AP = \bar{P}'AP = \sum a_\lambda x_\lambda y_\lambda\]
transformiert werden, worin \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\), die charakteristischen Wurzeln von \(A\), den absoluten Betrag \(1\) haben.

Denn ist \(a\) eine Wurzel der Gleichung \(|sE - A| = 0\), so kann man die \(n\) Größen \(q_{11},\penalty300  q_{21},\penalty300  \cdots q_{n1}\) so bestimmen, daß sie den Bedingungen
\[\sum\limits_{\lambda} a_{\varkappa\lambda} q_{\lambda 1} = a q_{\varkappa 1} \qquad (\varkappa = 1, 2, \cdots n) \qquad \text{und} \qquad \sum\limits_{\varkappa} q_{\varkappa 1} \bar{q}_{\varkappa 1} = 1\]
genügen. Zu der Spalte \(q_{11},\penalty300  q_{21},\penalty300  \cdots q_{n1}\) kann man der Reihe nach eine zweite, dritte, \(\cdots\) \(n\)te Spalte so bestimmen, daß die \(n^2\) Gleichungen \NFolio{F74}{243}\(Q'\bar{Q} = E\) erfüllt werden (\textsc{Schur}, \Go{de-F74-s1}{§ 1}). Bewegen sich \(\varrho\) und \(\sigma\) von \(2\) bis \(n\), so ist dann in der Form \(\bar{Q}'AQ = C\)
\[c_{11} = \sum\limits_{\varkappa, \lambda} \bar{q}_{\varkappa 1} a_{\varkappa\lambda} q_{\lambda 1} = a \sum\limits_{\varkappa} \bar{q}_{\varkappa 1} q_{\varkappa 1} = a, \quad c_{\varrho 1} = \sum\limits_{\varkappa, \lambda} \bar{q}_{\varkappa\varrho} a_{\varkappa\lambda} q_{\lambda 1} = a \sum\limits_{\varkappa} \bar{q}_{\varkappa\varrho} q_{\lambda 1} = 0.\text{\Sic{f638}}\]

Da ferner \(C\) eine unitäre Form ist, so ist
\[1 = \sum\limits_{\varkappa} \bar{c}_{\varkappa 1} c_{\varkappa 1} = \bar{a}a, \qquad 0 = \sum\limits_{\varkappa} \bar{c}_{\varkappa 1} c_{\varkappa\sigma} = \bar{a}c_{1\sigma}.\]
Daher zerfällt die Form
\[C = a x_1 y_1 + \sum\limits_{\varrho, \sigma} c_{\varrho\sigma} x_\varrho y_\sigma\]
vollständig in zwei Formen, die beide unitär sind. Nimmt man von der zweiten, die nur \(n - 1\) Variabelnpaare enthält, die Behauptung bereits als bewiesen an, so gilt sie auch von \(A\).

Man kann dabei die charakteristischen Wurzeln \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) in einer solchen Reihenfolge wählen, daß \(L = aE_1 + bE_2 + cE_3 + \cdots\) wird, worin \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) verschieden sind, und
\[E_1 = x_1 y_1 + \cdots + x_r y_r, \qquad E_2 = x_{r+1} y_{r+1} + \cdots + x_{r+s} y_{r+s}, \cdots\]
ist. Ist nun \(B\) eine mit \(A\) vertauschbare unitäre Form, so ist auch \(P^{-1}AP = L\) mit \(P^{-1}BP = M\) vertauschbar, und mithin ist die Form \(M = B_1 + B_2 + B_3 + \cdots\), worin \(B_1\) nur von den ersten \(r\) Variabelnpaaren abhängt, \(B_2\) nur von den folgenden \(s\) usw. Sei \(Q_1\) eine unitäre Substitution für \(x_1, \cdots x_r\), die \(B_1\) in die Normalform transformiert usw. Dann transformiert \(Q = Q_1 + Q_2 + Q_3 + \cdots\) die Form \(M\) in die Normalform. Ferner transformiert \(Q_1\) die Form \(aE_1\), \(Q_2\) die Form \(bE_2, \cdots\), mithin \(Q\) die Form \(L\) in sich selbst. Die unitäre Substitution \(PQ = U\) transformiert also die beiden miteinander vertauschbaren unitären Formen \(A\) und \(B\) gleichzeitig in die Normalformen
\[U^{-1}AU = \sum a_\lambda x_\lambda y_\lambda, \qquad U^{-1}BU = \sum b_\lambda x_\lambda y_\lambda.\]

\Head{\SecMark{F74-s2}{§ 2}§ 2.}
I. Sei \(C = ABA^{-1}B^{-1}\) \emph{der Kommutator der beiden unitären Formen \(A\) und \(B\), und sei \(\vartheta(E - B) < 4\). Ist dann \(A\) mit \(C\) vertauschbar, so ist auch \(A\) mit \(B\) vertauschbar, also \(C = E\).}

Ist \(A\) mit \(C = A(BAB^{-1})^{-1}\), also auch mit \(BAB^{-1}\) vertauschbar, so kann man \(A\) und \(B\) durch dieselbe unitäre Substitution \(U\) so transformieren, daß
\[A = \sum a_\lambda x_\lambda y_\lambda, \qquad BAB^{-1} = \sum b_\lambda x_\lambda y_\lambda\] \NFolio{F74}{244}wird. Die Spannung \(\vartheta(E - B)\) bleibt dabei nach \Go{de-q-F74-1-5}{(5.)} ungeändert, weil \(E - U^{-1}BU = U^{-1}(E - B)U\) ist. Da jene beiden Formen ähnlich sind, so müssen \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) mit \(b_1,\penalty300  b_2,\penalty300  \cdots b_n\) übereinstimmen, abgesehen von der Reihenfolge, und mithin ist \(BAB^{-1} = P^{-1}AP\), wo \(P\) eine Permutation ist, also eine Matrix der Determinante \(|P| = \pm 1\), worin in jeder Zeile und in jeder Spalte ein Koeffizient gleich \(1\) ist, die \(n - 1\) andern verschwinden. Ist z. B. \(P\) die Matrix der Substitution \(y_\alpha = v_1,\penalty300  y_\beta = v_2,\penalty300  y_\gamma = v_3,\penalty300  \cdots\), so ist \(P^{-1}AP = P'AP\) die der Form \(a_\alpha u_1 v_1 + a_\beta u_2 v_2 + a_\gamma u_3 v_3 + \cdots\), die durch diese Substitution und die kogrediente \(x_\alpha = u_1,\penalty300  x_\beta = u_2,\penalty300  x_\gamma = u_3,\penalty300  \cdots\) aus \(A = \sum a_\lambda x_\lambda y_\lambda\) hervorgeht.

Ist nun \(PB = Q\), so ist \(AQ = QA\). Wird dann, wie oben, \(A = aE_1 + bE_2 + \cdots\) gesetzt, so sei \(Q\) gleich
\[\begin{array}{ccc} Q_{11} & Q_{12} & . \\ Q_{21} & Q_{22} & . \\ . & . & . \end{array}\]
wo \(Q_{\alpha\beta} = E_\alpha Q E_\beta\) ist, also die Teilmatrix \(Q_{12}\) aus den Koeffizienten von \(Q\) besteht, welche die Zeilen \(1,\penalty300  2,\penalty300  \cdots r\) mit den Spalten \(r + 1,\penalty300  r + 2,\penalty300  \cdots r + s\) gemeinsam haben. Damit \(Q\) mit \(A\) vertauschbar sei, ist notwendig und hinreichend, daß \(Q_{\alpha\beta} = 0\) ist, falls \(\alpha\) von \(\beta\) verschieden ist.

Angenommen nun, \(P\) sei nicht mit \(A\) vertauschbar. Wird dann \(P\) in analoger Weise in die Teilmatrizen \(P_{\alpha\beta}\) zerlegt, so muß mindestens eine der Matrizen \(P_{\alpha\beta}\), worin \(\alpha\) von \(\beta\) verschieden ist, einen von Null verschiedenen Koeffizienten \(p_{\varkappa\lambda} = 1\) enthalten, etwa eine solche, worin \(\alpha < \beta\) ist, so daß auch \(\varkappa < \lambda\) ist. Da \(Q_{\alpha\beta} = 0\) ist, so ist \(q_{\varkappa\lambda} = 0\). Die übrigen Koeffizienten \(p_{\varkappa\sigma}\) der \(\varkappa\)ten Zeile von \(P\) sind dann \(0\), also alle Koeffizienten einer Zeile von \(P_{\alpha\alpha}\), so daß die Determinante \(|P_{\alpha\alpha}| = 0\) ist. Es muß aber auch mindestens eine der Matrizen \(P_{\gamma\delta}\), worin \(\gamma > \delta\) ist, einen Koeffizienten \(p_{\mu\nu} = 1\) \((\mu > \nu)\) enthalten. Sonst wäre nämlich \(|P| = |P_{11}| |P_{22}| |P_{33}| \cdots = 0\).

Da \(P\) eine (reelle orthogonale) unitäre Matrix ist, so ist nach \Go{de-q-F74-1-6}{(6.)}
\[\begin{aligned} &\vartheta(E - B) = \vartheta(E - P^{-1}Q) = \vartheta(P - Q) \\ &\qquad \geq |p_{\varkappa\lambda} - q_{\varkappa\lambda}|^2 + |p_{\mu\nu} - q_{\mu\nu}|^2 + \sum\limits_{\varrho} |p_{\varrho\lambda} - q_{\varrho\lambda}|^2 + \sum\limits_{\sigma} |p_{\varkappa\sigma} - q_{\varkappa\sigma}|^2, \end{aligned}\]
wo \(\varrho\) die Zahlen \(1,\penalty300  2,\penalty300  \cdots n\) mit Ausschluß von \(\varkappa\), und wo \(\sigma\) diese Zahlen mit Ausschluß von \(\lambda\) durchläuft. Denn da \(p_{\varkappa\lambda} = 1\) ist, so ist \(p_{\varrho\lambda} = p_{\varkappa\sigma} = 0\), und da \(p_{\mu\nu} = 1\) ist, so können die Indizes \(\mu, \nu\) weder mit \(\varrho, \lambda\) noch mit \(\varkappa, \sigma\) übereinstimmen. Nun ist \(Q\bar{Q}' = E\), mithin
\[1 = |q_{\varkappa\lambda}|^2 + \sum\limits_{\sigma} |q_{\varkappa\sigma}|^2 = 0 + \sum\limits_{\sigma} |p_{\varkappa\sigma} - q_{\varkappa\sigma}|^2,\]
und folglich ist
\[\vartheta(E - B) \geq 4.\]

\NFolio{F74}{245}Ist also \(\vartheta(E-B)<4\) oder allgemeiner \(\vartheta(L-B)<4\), wo \(L\) irgendeine mit \(A\) vertauschbare Form ist, so ist \(A\) mit \(B\) vertauschbar.

II. \emph{Ist \(C\) der Kommutator der beiden unitären Formen \(A\) und \(B\), so ist}\FA{q-F74-2-8}
\[\vartheta(E-C)\leq 2\vartheta(E-A)\vartheta(E-B).\tag{8.}\]

Transformiert man \(A\) und \(B\) durch eine unitäre Substitution \(U\) in \(U^{-1}AU\) und \(U^{-1}BU\), so geht auch \(C\) in \(U^{-1}CU\) über. Die Spannungen
\[\vartheta(E-A)=a,\qquad \vartheta(E-B)=b,\qquad \vartheta(E-C)=c\]
bleiben dabei ungeändert. Daher können wir annehmen, daß \(A\) die Normalform hat. Dann ist nach \Go{de-q-F74-1-6}{(6.)}
\[\begin{aligned} c&=\vartheta(E-AB(BA)^{-1})=\vartheta(BA-AB)=\vartheta(A(E-B)-(E-B)A)\\ &=\sum|a_\varkappa(e_{\varkappa\lambda}-b_{\varkappa\lambda})-(e_{\varkappa\lambda}-b_{\varkappa\lambda})a_\lambda|^2, \end{aligned}\]
demnach\FA{q-F74-2-9}
\[\vartheta(E-ABA^{-1}B^{-1})=\sum\limits_{\varkappa,\lambda}|a_\varkappa-a_\lambda|^2|e_{\varkappa\lambda}-b_{\varkappa\lambda}|^2=\sum\limits_{\varkappa<\lambda}|a_\varkappa-a_\lambda|^2(|b_{\varkappa\lambda}|^2+|b_{\lambda\varkappa}|^2)\tag{9.}\]
Nun ist \(|a_\varkappa-a_\lambda|\leq|1-a_\varkappa|+|1-a_\lambda|\). Bezeichnet man diese beiden positiven Summanden mit \(p\) und \(q\), so ist
\[a=\sum|1-a_\mu|^2\geq p^2+q^2=\frac{1}{2}(p+q)^2+\frac{1}{2}(p-q)^2\geq\frac{1}{2}(p+q)^2,\]
also \(|a_\varkappa-a_\lambda|^2\leq 2a\) und mithin
\[c\leq 2a\sum|e_{\varkappa\lambda}-b_{\varkappa\lambda}|^2=2ab.\]
Ist \(R\) unitär, so ist
\[\vartheta(E-R)=\chi((E-R)(E-\bar{R}'))=\chi(2E-R-\bar{R}),\]
weil \(\chi(S)=\chi(S')\) ist, und wenn \(e^{i\varphi_1},\cdots e^{i\varphi_n}\) die charakteristischen Wurzeln von \(R\) sind, also
\[\sum e^{i\varphi_\lambda}x_\lambda y_\lambda\]
die Normalform von \(R\) ist, so ist\FA{q-F74-2-10}
\[\vartheta(E-R)=\sum(1-e^{i\varphi_\lambda})(1-e^{-i\varphi_\lambda})=4\sum\sin^2\left(\frac{1}{2}\varphi_\lambda\right)\leq 4n.\tag{10.}\]

Ist z. B.
\[A=\begin{pmatrix}e^{i\alpha}&0\\0&e^{-i\alpha}\end{pmatrix},\qquad B=\begin{pmatrix}\cos(\beta)&-\sin(\beta)\\\sin(\beta)&\cos(\beta)\end{pmatrix},\]
so ist
\[a=8\sin^2\left(\frac{\alpha}{2}\right),\qquad b=8\sin^2\left(\frac{\beta}{2}\right)\] \NFolio{F74}{246}und nach \Go{de-q-F74-2-9}{(9.)}
\[c=2|e^{i\alpha}-e^{-i\alpha}|^2\sin^2(\beta)=8\sin^2(\alpha)\sin^2(\beta)=2ab\cos^2\left(\frac{\alpha}{2}\right)\cos^2\left(\frac{\beta}{2}\right).\]
Dies Beispiel, das ich Hrn. \textsc{Schur} verdanke, zeigt, daß in der Formel \Go{de-q-F74-2-8}{(8.)} der Zahlenfaktor 2 nicht durch einen kleineren, konstanten oder von \(n\) abhängigen, ersetzt werden kann. Der folgende Satz III ist auf diese beiden Matrizen nicht anwendbar, weil sie nicht eine endliche Gruppe erzeugen. Übrigens ist in \Go{de-q-F74-2-8}{(8.)} stets \(c<2ab\) und nur dann \(c=2ab\), wenn \(a\) oder \(b=0\) ist.

III. \emph{Sind \(A\) und \(B\) zwei unitäre Formen einer endlichen Gruppe, und ist}
\[\vartheta(E-A)<\frac{1}{2},\qquad \vartheta(E-B)<4,\]
\emph{so ist \(A\) mit \(B\) vertauschbar.}

Sei \(C\) der Kommutator von \(A\) und \(B\), \(D\) der von \(A\) und \(C,\cdots N\) der von \(A\) und \(M\). Dann ist
\[\vartheta(E-C)<2a\vartheta(E-B)=2ab,\qquad \vartheta(E-D)<2a\vartheta(E-C)<(2a)^2b,\]
allgemein
\[\vartheta(E-N)<(2a)^\nu b,\]
falls \(N\) die \(\nu\)te der Formen \(C,\penalty300 D,\penalty300 \cdots K,\penalty300 L,\penalty300 M,\penalty300 N\) ist. Ist nun die Größe \(2a<1\) (nicht \(=1\)), so nehmen ihre Potenzen unbeschränkt ab, und da die Gruppe \(\mathfrak{G}\) \emph{endlich} ist, so muß einmal \(\vartheta(E-N)=0\), also \(N=AMA^{-1}M^{-1}=E\) werden. Demnach ist \(A\) mit \(M\), dem Kommutator von \(A\) und \(L\), vertauschbar. Da außerdem \(\vartheta(E-L)\leq b<4\) ist, so ist \(A\) auch mit \(L\) vertauschbar, dem Kommutator von \(A\) und \(K\), also auch mit \(K\) und jeder vorhergehenden Form, mithin auch mit \(B\).

Insbesondere sind je zwei unitäre Formen einer endlichen Gruppe vertauschbar, für die \(2\vartheta(E-S)<1\) ist.

Sind \(A\) und \(B\) zwei vertauschbare unitäre Matrizen, so sind es auch \(e^{i\alpha}A\) und \(e^{i\beta}B\). Daher sind nach \Go{de-q-F74-2-10}{(10.)} zwei Matrizen stets vertauschbar, wenn in jeder die Sinus der halben \emph{Differenzen} der Phasen \(\varphi_1,\penalty300 \varphi_2,\penalty300 \cdots\varphi_n\) absolut \(<\frac{1}{\sqrt{8n}}\) sind.

\Head{\SecMark{F74-s3}{§ 3}§ 3.}
Seien \(E,\penalty300 S,\penalty300 T,\penalty300 U,\penalty300 \cdots\) die sämtlichen Formen der Gruppe \(\mathfrak{G}\), welche der Bedingung \(2\vartheta(E-S)<1\) genügen. Mit \(S\) genügt ihr auch \(S^{-1}\), weil \(E-S^{-1}=-S^{-1}(E-S)\) ist, und \(R^{-1}SR\), falls \(R\) irgendeine Form von \(\mathfrak{G}\) ist. Daher ist
\[\mathfrak{S}=E+S+T+U+\cdots=R^{-1}\mathfrak{S}R\] \NFolio{F74}{247}ein in \(\mathfrak{G}\) invarianter Komplex. Je zwei der Formen von \(\mathfrak{S}\) sind miteinander vertauschbar. Die von ihnen erzeugte Gruppe \(\mathfrak{R}\) ist also eine kommutative invariante Untergruppe von \(\mathfrak{G}\). Von ihrem Index \(r=(\mathfrak{G}:\mathfrak{R})\) gilt der Satz von \textsc{Jordan}.

Sei \(A\) ein Element von \(\mathfrak{G}\), das nicht in \(\mathfrak{S}\) enthalten ist, \(B\) ein Element, das weder in \(\mathfrak{S}\) noch in \(\mathfrak{S}A=A\mathfrak{S}\) enthalten ist, \(C\) ein Element, das weder in \(\mathfrak{S}\), noch in \(\mathfrak{S}A\), noch in \(\mathfrak{S}B\) enthalten ist, bis schließlich
\[\mathfrak{G}=\mathfrak{S}+\mathfrak{S}A+\mathfrak{S}B+\cdots+\mathfrak{S}P+\cdots+\mathfrak{S}Q+\cdots\]
ist. Die Anzahl dieser Komplexe sei \(s\). Da \(\mathfrak{S}\) in der Gruppe \(\mathfrak{R}\) enthalten ist, so ist auch
\[\mathfrak{G}=\mathfrak{R}+\mathfrak{R}A+\mathfrak{R}B+\cdots+\mathfrak{R}P+\cdots+\mathfrak{R}Q+\cdots.\]

Die Anzahl der verschiedenen unter diesen Komplexen ist \(r=(\mathfrak{G}:\mathfrak{R})\). Daher ist \(r\leq s\).

Zwei Komplexe \(\mathfrak{S}P\) und \(\mathfrak{S}Q\) können Elemente gemeinsam haben. Aber \(Q\) ist nicht in \(\mathfrak{S}P\) enthalten, und \(P\) nicht in \(\mathfrak{S}Q\). Denn wäre \(P=SQ\), so wäre \(Q=S^{-1}P\), wo \(S^{-1}\) in \(\mathfrak{S}\) enthalten ist. Für jedes Element \(SP\) des Komplexes \(\mathfrak{S}P\) ist
\[2\vartheta(P-SP)=2\vartheta(E-S)<1.\]

Ist umgekehrt für irgendein Element \(R\) von \(\mathfrak{G}\)
\[2\vartheta(P-R)=2\vartheta(E-RP^{-1})<1,\]
so ist \(RP^{-1}=S\) in \(\mathfrak{S}\), also \(R=SP\) in \(\mathfrak{S}P\) enthalten. Da \(Q\) nicht in \(\mathfrak{S}P\) enthalten ist, so ist demnach
\[2\vartheta(P-Q)\geq 1.\]

Ist \(p_{\varkappa\lambda}=x_{\varkappa\lambda}+ix'_{\varkappa\lambda}\), so ist
\[1=\sum\limits_{\lambda}p_{\varkappa\lambda}\bar{p}_{\varkappa\lambda}=\sum\limits_{\lambda}(x^2_{\varkappa\lambda}+x'^2_{\varkappa\lambda}).\]

Die \(m=2n^2\) reellen Größen \(x_{\varkappa\lambda},x'_{\varkappa\lambda}\), deren absolute Werte daher \(\leq 1\) sind, bezeichne ich in einer bestimmten Reihenfolge mit \(x_1,\penalty300 x_2,\penalty300 \cdots x_m\), ich nenne sie die Koordinaten von \(P\). Sind dann \(y_1,\penalty300 y_2,\penalty300 \cdots y_m\) die Koordinaten von \(Q\), so ist\FA{q-F74-3-11}
\[2\sum(x_\mu-y_\mu)^2\geq 1.\tag{11.}\]

Für jede unitäre Matrix \(P\) ist\FA{q-F74-3-12}
\[-1\leq x_1\leq+1,\qquad -1\leq x_2\leq+1,\cdots,\qquad -1\leq x_m\leq+1.\tag{12.}\]

Ich wähle nun eine positive Größe \(h\) und zerlege das Intervall \(-1\leq x\leq+1\) in die Teilintervalle
\[-1\leq x<-1+h,\qquad -1+h\leq x<-1+2h,\cdots\] \NFolio{F74}{248}Das ganze Intervall hat die Ausdehnung 2, jedes Teilintervall die Ausdehnung \(h\), nur das letzte hat eine kleinere Ausdehnung und kann unter Umständen aus der Zahl \(+1\) allein bestehen. Die Anzahl der Teilintervalle ist daher \(\leq\frac{2}{h}+1\). Wird diese Einteilung für jede der \(m\) Koordinaten ausgeführt, so zerfällt das Gebiet \Go{de-q-F74-3-12}{(12.)} in
\[s'\leq\left(\frac{2}{h}+1\right)^m\]
Teilgebiete. Liegen zwei Stellen \(x_1,\penalty300 x_2,\penalty300 \cdots x_m\) und \(y_1,\penalty300 y_2,\penalty300 \cdots y_m\) in demselben Teilgebiet, so ist
\[|x_\mu-y_\mu|<h,\qquad 2\sum(x_\mu-y_\mu)^2\leq 2mh^2=1,\text{\Sic{f639}}\]
falls
\[\frac{1}{h}=\sqrt{2m}=2n\]
gesetzt wird. Nach \Go{de-q-F74-3-11}{(11.)} kann daher in keinem der \(s'\) Teilgebiete mehr als eine der \(s\) Stellen \(E,\penalty300 A,\penalty300 B,\penalty300 C,\penalty300 \cdots\) liegen. Mithin ist \(s'\geq s\geq r\) und folglich
\[r\leq(4n+1)^{2n^2}.\tag{13.}\]

Diese Grenze kann man mit Hilfe bestimmter Integrale leicht verschärfen. Die Punkte \(E,\penalty300 A,\penalty300 B,\penalty300 \cdots\) liegen nämlich auf der Kugel \(\vartheta(P)=\sum x_\mu^2=n\), die mit dem Radius \(\varrho=\sqrt{n}\) um den Anfangspunkt beschrieben ist. Je zwei sind um mehr als \(2\sigma=\sqrt{\frac{1}{2}}\) voneinander entfernt. Beschreibt man um jeden eine Kugel vom Radius \(\sigma\), so haben nach \Go{de-q-F74-1-7}{(7.)} keine zwei dieser \(s\) Kugeln einen Punkt gemeinsam. Sie liegen alle zwischen den beiden mit den Radien \(\varrho+\sigma\) und \(\varrho-\sigma\) um den Nullpunkt beschriebenen Kugeln.

Ist aber das Volumen einer Kugel vom Radius 1 gleich \(\varkappa\), so ist das einer Kugel vom Radius \(\varrho\) gleich \(\varkappa\varrho^m\). Daher ist
\[s\sigma^m<(\varrho+\sigma)^m-(\varrho-\sigma)^m\]
und mithin
\[r<(\sqrt{8n}+1)^{2n^2}-(\sqrt{8n}-1)^{2n^2}.\tag{14.}\]

\selectlanguage{german}\frenchspacing
\UnitStart{F75}{1}{1911d. Unitäre Matrizen}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1911, pp.~373–378}
\NFolio{F75}{373}\ChapTitle{Über unitäre Matrizen.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Die folgende Untersuchung ist eine Fortsetzung meiner Arbeit \emph{\Go{de-F74}{Über den von L. \textsc{Bieberbach} gefundenen Beweis eines Satzes von C. \textsc{Jordan}},} hier, S. 241. Die (charakteristischen) Wurzeln einer unitären Form liegen auf dem mit dem Radius \(r = 1\) um den Nullpunkt beschriebenen Kreise. Dieser, und zwar die Linie, nicht die Fläche, ist hier stets gemeint, wenn von einem Kreise die Rede ist.

Der Beweis des Hrn. \textsc{Bieberbach} stützt sich auf eine Entdeckung, die nicht minder merkwürdig ist als der Satz von \textsc{Jordan}, nämlich daß in einer endlichen Gruppe unitärer Formen jede Form, deren Wurzeln einen hinlänglich kleinen Teil \(\sigma\) des Kreises einnehmen, mit jeder andern derselben Art vertauschbar ist. Da er aber nur die Herleitung des \textsc{Jordan}schen Satzes im Auge hat, macht er keinen Versuch, den Bogen \(\sigma\) genauer zu bestimmen. Auch nach den Ergebnissen meiner Arbeit, S. 246, scheint es noch, als ob \(\sigma\) von \(n\) abhängig ist und mit wachsendem \(n\) abnimmt. Demgegenüber zeige ich hier, daß für jedes \(n\) nur \(\sigma < \frac{\pi}{3}\) zu sein braucht:

IV. \emph{In einer \Sperr{endlichen} Gruppe unitärer Formen ist jede Form, deren Wurzeln \Sperr{nicht ganz} den sechsten Teil des Kreises einnehmen (worin die Differenz von je zwei Wurzeln absolut \Sperr{kleiner} als \(1\) ist), mit jeder Form derselben Art vertauschbar.}

Der neue Weg führt zu einer deutlichen Einsicht in die Bedeutung solcher Bedingungen, wie \(2\,\vartheta(E-A) < 1\) oder \(\vartheta(E-B) < 4\), die auf den ersten Blick seltsam genug anmuten. Sie werden hier durch die weiteren Bedingungen ersetzt, daß die Wurzeln von \(A\) nicht ganz den sechsten Teil, die von \(B\) nicht ganz die Hälfte des Kreises einnehmen.

\Head{\SecMark{F75-s4}{§ 4}§ 4.}
V. \emph{Sei \(C = ABA^{-1}B^{-1}\) der Kommutator der beiden unitären Formen \(A\) und \(B\). Die Wurzeln von \(B\) mögen nicht ganz einen Halbkreis einnehmen. Ist dann \(A\) mit \(C\) vertauschbar, so ist auch \(A\) mit \(B\) vertauschbar, also \(C = E\).}

\NFolio{F75}{374}Da man \(A\) und \(B\) derselben unitären Substitution unterwerfen kann, so nehme ich an, daß
\[B = \sum b_\varkappa x_\varkappa y_\varkappa = \sum e^{i\varphi_\varkappa} x_\varkappa y_\varkappa\]
die Normalform hat. Weil \(A\) mit \(BA^{-1}B^{-1}\) vertauschbar ist, so ergibt sich
\[C = A(BA^{-1}B^{-1}) = (BA^{-1}B^{-1})A = AB\bar{A}'\bar{B} = B\bar{A}'\bar{B}A,\]
demnach
\[c_{\alpha\alpha} = \sum\limits_{\varkappa} a_{\alpha\varkappa} b_\varkappa \bar{a}_{\alpha\varkappa} \bar{b}_\alpha = \sum\limits_{\varkappa} b_\alpha \bar{a}_{\varkappa\alpha} \bar{b}_\varkappa a_{\varkappa\alpha},\]
und mithin durch Vergleichung der imaginären Teile
\[\sum\limits_{\varkappa} (|a_{\alpha\varkappa}|^2 + |a_{\varkappa\alpha}|^2) \sin(\varphi_\varkappa - \varphi_\alpha) = 0.\]
Angenommen, es ist
\[\varphi_1 = \varphi_2 = \cdots = \varphi_\varrho < \varphi_{\varrho+1} \leq \varphi_{\varrho+2} \leq \cdots \leq \varphi_n < \varphi_1 + \pi;\]
dann sind für \(\alpha = 1, 2 \cdots \varrho\) alle Glieder der Summe positiv, und demnach ist \(a_{\alpha\varkappa} = a_{\varkappa\alpha} = 0\) für \(\varkappa = \varrho+1,\penalty300  \varrho+2,\penalty300  \cdots n\). Die Form \(A\) zerfällt also vollständig in zwei Formen \(A_1 + A_0\), worin \(A_1\) nur von den ersten \(\varrho\) Variabelnpaaren abhängt, \(A_0\) nur von den letzten \(n-\varrho\). Analog ist (vgl. S. 243) \(B = b_1 E_1 + B_0\), wo \(E_1 = x_1 y_1 + \cdots + x_\varrho y_\varrho\) ist. Für \(A_0\) und \(B_0\) gelten dieselben Voraussetzungen wie für \(A\) und \(B\). Sind also \(b_1,\penalty300  b_{\varrho+1},\penalty300  b_{\varrho+\sigma+1},\penalty300  \cdots\) die verschiedenen unter den Wurzeln von \(B\), so ist
\[A = A_1 + A_2 + A_3 + \cdots, \qquad B = b_1 E_1 + b_{\varrho+1} E_2 + b_{\varrho+\sigma+1} E_3 + \cdots,\]
und mithin ist \(A\) mit \(B\) vertauschbar.

\Head{\SecMark{F75-s5}{§ 5}§ 5.}
VI. \emph{Liegen die Wurzeln der unitären Matrix \(A\) \Sperr{oder} \(B\) auf einem Kreisbogen der Größe \(\sigma\), so liegen die Phasen der Wurzeln ihres Kommutators zwischen \(-\sigma\) und \(+\sigma\).}

Sei \(P = \sum p_{\varkappa\lambda} x_\varkappa \bar{x}_\lambda\) eine unitäre Form und
\[R = \sum p_\varkappa x_\varkappa \bar{x}_\varkappa = \sum (u_\varkappa + iv_\varkappa) x_\varkappa \bar{x}_\varkappa\]
ihre Normalform. Der Quotient
\[\frac{\sum u_\varkappa x_\varkappa \bar{x}_\varkappa}{\sum x_\varkappa \bar{x}_\varkappa} = u\]
liegt zwischen den \(n\) reellen Größen \(u_1,\penalty300  u_2,\penalty300  \cdots u_n\), d. h. zwischen der größten und der kleinsten von ihnen. Daher ist
\[R = \sum (u_\varkappa + iv_\varkappa) x_\varkappa \bar{x}_\varkappa = (u + iv) \sum x_\varkappa \bar{x}_\varkappa = (u + iv) E,\] \NFolio{F75}{375}wo \(v\) zwischen den \(n\) reellen Größen \(v_1,\penalty300  v_2,\penalty300  \cdots v_n\) liegt. Durch eine unitäre Substitution \(S\) gehen \(R\) und \(E\) in \(S'R\bar{S} = P\) und \(S'E\bar{S} = E\) über, und diese Gleichung in
\[P = \sum\limits_{\varkappa, \lambda} p_{\varkappa\lambda} x_\varkappa \bar{x}_\lambda = p \sum\limits_{\varkappa} x_\varkappa \bar{x}_\varkappa, \tag{15.}\]
wo die Abszisse von \(p = u + iv\) zwischen den Abszissen, die Ordinate zwischen den Ordinaten der Wurzeln von \(P\) liegt.

Ist \(Q\) eine zweite unitäre Form, so ist auch \(PQ^{-1}\) eine solche, und mithin hat jede Wurzel \(r\) der Gleichung
\[|PQ^{-1} - sE| = 0 \qquad \text{oder} \qquad |P - sQ| = 0\]
den absoluten Betrag \(1\). Nun kann man \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) so bestimmen, daß
\[\sum\limits_{\varkappa} p_{\varkappa\lambda} x_\varkappa = r \sum\limits_{\varkappa} q_{\varkappa\lambda} x_\varkappa \qquad (\lambda = 1, 2, \cdots n) \qquad \text{und} \qquad \sum\limits_{\varkappa} x_\varkappa \bar{x}_\varkappa = 1\]
wird. Dann ist
\[p = \sum\limits_{\varkappa, \lambda} p_{\varkappa\lambda} x_\varkappa \bar{x}_\lambda = r \sum\limits_{\varkappa, \lambda} q_{\varkappa\lambda} x_\varkappa \bar{x}_\lambda = rq.\]

Wenn nun die Phasen der Wurzeln von \(P\) und \(Q\) alle zwischen \(-\tau\) und \(+\tau\) liegen, wo \(0 < \tau < \frac{\pi}{2}\) ist, so liegen die Abszissen von \(p\) und \(q\) zwischen \(1\) und \(\cos(\tau)\), sind also von \(0\) verschieden, und die Ordinaten zwischen \(-\sin\tau\) und \(+\sin(\tau)\), und daher die Phasen zwischen \(-\tau\) und \(+\tau\). Folglich liegt die Phase von \(r = p : q\) zwischen \(-2\tau\) und \(+2\tau\).

Wenn nun die Wurzeln von \(A\) auf einem Kreisbogen der Größe \(\sigma = 2\tau\) liegen, so bestimme man \(\varphi\) so, daß die Phasen der Wurzeln von \(P = e^{i\varphi}A\) zwischen \(-\tau\) und \(+\tau\) liegen. Die Form \(Q = BPB^{-1}\) hat dieselben Wurzeln. Daher liegen die Phasen der Wurzeln von
\[PQ^{-1} = ABA^{-1}B^{-1} = C\]
zwischen \(-\sigma\) und \(+\sigma\). Dabei ist \(\sigma < \pi\) angenommen, denn nur dann hat die Aussage eine Bedeutung.

\Head{\SecMark{F75-s6}{§ 6}§ 6.}
VII. \emph{In einer \Sperr{endlichen} Gruppe unitärer Formen ist jede Form, deren Wurzeln nicht ganz den sechsten Teil des Kreises einnehmen, mit jeder Form vertauschbar, deren Wurzeln nicht ganz den halben Kreis einnehmen.}

\NFolio{F75}{376}Sei \(A = \sum a_\varkappa x_\varkappa \bar{x}_\varkappa\) eine unitäre Form, deren Wurzeln \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) nicht ganz den sechsten Teil des Kreises einnehmen, und \(B\) irgendeine andere. Dann liegen die Phasen der Wurzeln der Formen
\[ABA^{-1}B^{-1} = C, \quad ACA^{-1}C^{-1} = D, \cdots ALA^{-1}L^{-1} = M, \quad AMA^{-1}M^{-1} = N, \cdots\]
alle zwischen \(-\frac{\pi}{3}\) und \(+\frac{\pi}{3}\). Nun ist
\[\vartheta(E-C) = \sum\limits_{\varkappa, \lambda} |a_\varkappa - a_\lambda|^2 |e_{\varkappa\lambda} - b_{\varkappa\lambda}|^2. \tag{9.}\]
Hier ist \(|a_\varkappa - a_\lambda|\) kleiner als die Seite des regulären Sechsecks. Ist also \(k\) der größte der Werte \(|a_\varkappa - a_\lambda|^2\), so ist \(k < 1\). Ferner ist (S. 246)
\[\vartheta(E-C) < k\vartheta(E-B) = bk, \qquad \vartheta(E-D) < k\vartheta(E-C) < bk^2, \cdots\]
allgemein
\[\vartheta(E-N) < bk^\nu.\]
Erzeugen nun \(A\) und \(B\) eine endliche Gruppe, so muß einmal \(\vartheta(E-N) = 0\), demnach \(N = E\), \(AM = MA\), werden. Nach Satz V ist daher \(A\) mit \(L,\penalty300  K,\penalty300  \cdots D,\penalty300  C\) vertauschbar und, wenn die Wurzeln von \(B\) nicht ganz einen Halbkreis einnehmen, auch mit \(B\).

\Head{\SecMark{F75-s7}{§ 7}§ 7.}
Ich habe S. 245 gezeigt, daß die Größe \(k \leq 2a = 2\vartheta(E-A)\) ist. Ist also \(2a < 1\), so ist auch \(k < 1\), aber nicht umgekehrt. In ähnlicher Art hat die Voraussetzung \(\vartheta(E-B) < 4\) des Satzes I zur Folge, daß die Wurzeln von \(B\) alle auf einer Seite eines Durchmessers liegen; es braucht aber nicht notwendig \(\vartheta(E-B) < 4\) zu sein, wenn diese in Satz V gemachte Annahme erfüllt ist.

Wenn die \(n\) Wurzelpunkte der unitären Form \(R\) mehr als einen Halbkreis einnehmen, so kann man drei unter ihnen \(A,\penalty300  B,\penalty300  C\) so auswählen, daß sie ein spitzwinkliges Dreieck bilden. Ich schließe den Fall \(n = 2\) aus, der kein Interesse bietet, und die leicht zu erledigenden Grenzfälle, wo zwei der \(n\) Wurzeln von \(R\) gleich oder entgegengesetzt gleich sind.

Man wähle \(A\) und \(B\) so, daß ihr Abstand möglichst groß ist. Sei \(A'\) (\(B'\)) das Spiegelbild von \(A\) (\(B\)) in bezug auf den durch \(B\) (\(A\)) gehenden Durchmesser \(b\) (\(a\)). Dann befindet sich zwischen \(A\) und \(A'\) (\(B\) und \(B'\)) kein Wurzelpunkt \(P\), weil sonst \(BP > BA = BA'\) wäre. Nun liegen \(A\) und \(B\) beide auf derselben Seite eines Durchmessers, in den \(a\) durch eine unendlich kleine Drehung übergeht. Folglich muß es auf seiner andern Seite einen Wurzelpunkt \(C\) geben, dieser \NFolio{F75}{377}muß zwischen \(A'\) und \(B'\) liegen, und daher ist \(ABC\) ein spitzwinkliges Dreieck. Sind dann \(2\alpha,\penalty300  2\beta,\penalty300  2\gamma\) die Phasen der Punkte \(A,\penalty300  B,\penalty300  C\), so ist\FA{q-F75-7-16}
\[\sin^2(\alpha) + \sin^2(\beta) + \sin^2(\gamma) > 1, \tag{16.}\]
also um so mehr (vgl. (10.))
\[\vartheta(E-R) = 4 \sum \sin^2\left(\frac{1}{2}\varphi_\lambda\right) > 4.\]
Mit andern Worten, es genügt, die Behauptung für \(n = 3\) zu beweisen. Allgemeiner ist sogar, wenn nur die vier Punkte \(A,\penalty300  B,\penalty300  C,\penalty300  D\) nicht auf einem Halbkreise liegen,\FA{q-F75-7-17}
\[\sin^2(\alpha-\delta) + \sin^2(\beta-\delta) + \sin^2(\gamma-\delta) > 1, \tag{17.}\]
wo \(2\delta\) die Phase von \(D\) ist. Liegen sie nämlich alle auf einem Halbkreise, so sind die vier Dreiecke \(ABC,\penalty300  ABD,\penalty300  \cdots\) sämtlich stumpfwinklig. Liegen sie aber anders, so sind immer zwei von ihnen spitzwinklig, die beiden andern stumpfwinklig. Denn ist \(E\) der Schnittpunkt der beiden inneren Diagonalen des Vierecks, so liegt das Kreiszentrum \(O\) in einem der vier Dreiecke \(EAB,\penalty300  EBC,\penalty300  \cdots\), und mithin in genau zwei der vier Dreiecke \(ABC,\penalty300  ABD,\penalty300  \cdots\). Unter den drei Dreiecken \(DAB,\penalty300  DAC,\penalty300  DBC\) ist also mindestens eins spitzwinklig.

Sind aber \(\varkappa,\penalty300  \lambda,\penalty300  \mu\) die Winkel eines solchen Dreiecks, so ist
\[\mu < \frac{\pi}{2}, \qquad \varkappa + \lambda > \frac{\pi}{2}, \qquad \frac{\pi}{2} > \varkappa > \frac{\pi}{2} - \lambda > 0, \qquad \sin(\varkappa) > \cos(\lambda),\]
demnach
\[\sin^2(\varkappa) + \sin^2(\lambda) > 1.\]
Folglich ist, wenn das Dreieck \(DAB\) spitzwinklig ist,
\[\sin^2(\alpha-\delta) + \sin^2(\beta-\delta) > 1,\]
und daher besteht in jedem Falle die Ungleichheit \Go{de-q-F75-7-17}{(17.)}.

Ist das Dreieck \(ABC\) spitzwinklig, so kann man \(D\) beliebig wählen, niemals liegen die vier Punkte auf einem Halbkreise. Folglich gilt die Ungleichheit \Go{de-q-F75-7-17}{(17.)} für jeden Wert von \(\delta\) und geht für \(\delta = 0\) in \Go{de-q-F75-7-16}{(16.)} über.

Bei veränderlichem \(\delta\) ist das Minimum der linken Seite von \Go{de-q-F75-7-17}{(17.)}
\[1 + \frac{1}{2}(1-\varepsilon) = \frac{3}{2r}GD,\]
wo \(G\) der Schwerpunkt des Dreiecks \(ABC\) ist. Ist
\[h = e^{2\alpha i} + e^{2\beta i} + e^{2\gamma i}\]
die komplexe Größe, die den Höhenpunkt \(H\) darstellt, so ist \(\varepsilon = \frac{1}{r}OH\) die positive Quadratwurzel aus\NFolio{F75}{378}
\[\varepsilon^2 = h\bar{h} = 1 + 8\cos(\alpha-\beta)\cos(\alpha-\gamma)\cos(\beta-\gamma). \tag{18.}\]
Je nachdem das Dreieck spitzwinklig oder stumpfwinklig ist, ist aber das Produkt
\[\frac{\varrho'}{2r} = -\cos(\alpha-\beta)\cos(\alpha-\gamma)\cos(\beta-\gamma),\]
positiv \(\left(\text{und} < \frac{1}{8}\right)\)\Sic{f640} oder negativ, ist \(\varepsilon < 1\) oder \(\varepsilon > 1\), liegt \(H\) innerhalb des Dreiecks oder außerhalb des ihm umbeschriebenen Kreises. Nach \textsc{Feuerbach} ist \(\varrho'\) der Radius des Kreises um \(H\), der dem Dreieck einbeschrieben ist, dessen Ecken die Fußpunkte der Höhen von \(ABC\) sind.

VIII. \emph{Durchläuft ein Punkt den einem Dreieck umbeschriebenen Kreis, so ist das Minimum der Summe der Quadrate seiner Abstände von den drei Ecken größer oder kleiner als das Quadrat des Durchmessers, je nachdem das Dreieck spitzwinklig oder stumpfwinklig ist.}

Entsprechend ist das Maximum der Quadratsumme kleiner oder größer als das doppelte Quadrat des Durchmessers. Die beiden Punkte des Kreises, in denen das Minimum oder das Maximum erreicht wird, liegen auf der \textsc{Euler}schen Geraden \(HGO\) des Dreiecks, auf der Seite von \(G\), wo \(H\) oder \(O\) liegt.

\selectlanguage{german}\frenchspacing
\UnitStart{F76}{1}{1911e. Unzerlegbare diskrete Bewegungsgruppen}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1911, pp.~654–665}
\NFolio{F76}{654}\ChapTitle{Über die unzerlegbaren diskreten Bewegungsgruppen.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Die Bewegungsgruppen des \(n\)-dimensionalen euklidischen Raumes, insbesondere die mit einem endlichen Fundamentalbereich, hat Hr. L. \textsc{Bieberbach} in einer Mitteilung in den Göttinger Nachrichten 1910 bestimmt. Den \Sperr{algebraischen} Teil der Untersuchung hat er in einer im 70. Bande der Mathematischen Annalen erschienenen Abhandlung vollständig ausgeführt. Diese Entwicklungen lassen sich in ähnlicher Art vereinfachen, wie ich es hier vor kurzem von seinem Beweise des \textsc{Jordan}schen Satzes gezeigt habe, der mit jenen Untersuchungen im engsten Zusammenhang steht. Ich werde meine Arbeit \emph{\Go{de-F74}{Über den von L. \textsc{Bieberbach} gefundenen Beweis eines Satzes von C. \textsc{Jordan}}} und ihre Fortsetzung \emph{\Go{de-F75}{Über unitäre Matrizen}} mit J., die beiden Arbeiten des Hrn. \textsc{Bieberbach} mit G. und H. zitieren.

Durch eine lange Kette höchst scharfsinniger Überlegungen, die sich eng an die Betrachtungen anschließen, mittels deren Hr. \textsc{Schoenflies} die Einteilung der Kristalle für \(n = 3\) begründet hat, gelangt Hr. \textsc{Bieberbach} zu dem wichtigen Ergebnis, daß es bei gegebenem \(n\) nur eine endliche Anzahl von Bewegungsgruppen mit endlichem Fundamentalbereich, also (nach G. XV) von unzerlegbaren diskreten Bewegungsgruppen, gibt. Dabei sind zwei Gruppen nicht als verschieden betrachtet, wenn sie (einstufig) isomorph sind (G. S. 2 und 9). Da es aber in der Kristalltheorie nicht auf die Struktur der \emph{abstrakten} Gruppen, sondern auf ihre \emph{Darstellung} durch lineare Substitutionen von \(n = 3\) Variabeln ankommt, so betrachte ich hier zwei Gruppen nur dann als äquivalent, wenn sie \emph{ähnlich} sind, und ich beweise den Satz des Hrn. \textsc{Bieberbach} für diese engere Definition der Gleichheit.

Da nun die rotativen Teile der Bewegungen einer Gruppe doch jeder beliebigen Transformation unterworfen werden können, so ist es vorzuziehen, gleich von vornherein eine Bewegungsgruppe als eine Gruppe von Substitutionen zu definieren, deren rotative Teile irgendeine \emph{positive \textsc{Hermite}sche Form} ungeändert lassen. Gerade in dem letzten, rein \NFolio{F76}{655}arithmetischen Abschnitt der Entwicklung, deren Fortgang Hr. \textsc{Bieberbach} (G. S. 6--8) vollständig angedeutet, aber noch nicht ausgeführt hat, erweist sich diese Definition als besonders vorteilhaft. Nur für den Teil der Untersuchung, worin die Abschätzung der Größe der Koeffizienten der einzelnen Substitutionen eine Rolle spielt, ist es bequem, jene \textsc{Hermite}sche Form als die Hauptform vorauszusetzen.

\Head{\SecMark{F76-s1}{§ 1}§ 1.}
Setzt man zwei nichthomogene lineare Substitutionen\FA{q-F76-1-1}
\[x_\varkappa = p_\varkappa + \sum\limits_{\lambda} a_{\varkappa\lambda} y_\lambda \tag{1.}\]
und
\[y_\lambda = q_\lambda + \sum\limits_{\mu} b_{\lambda\mu} z_\mu\]
zusammen, wo sich jeder Index von \(1\) bis \(n\) bewegt, so erhält man eine Substitution
\[x_\varkappa = r_\varkappa + \sum\limits_{\mu} c_{\varkappa\mu} z_\mu,\]
deren Koeffizienten man auf folgende Art durch Komposition von Matrizen finden kann. Die aus den \(n^2\) Koeffizienten \(a_{\varkappa\lambda}\) gebildete Matrix bezeichne ich mit \(A\), die aus den \(n\) Größen \(p_\varkappa\) gebildete Spalte (oder einspaltige Matrix) mit \(p\), und die Matrix \((n+1)\)ten Grades
\[\begin{array}{cccc} a_{11} & \cdots & a_{1n} & p_1 \\ \dots & \dots & \dots & \dots \\ a_{n1} & \cdots & a_{nn} & p_n \\ 0 & \cdots & 0 & 1 \end{array} = \left(\begin{array}{cc} A & p \\ 0 & 1 \end{array}\right)\]
mit \((A, p)\). Dann ist (G.\Sic{f641} S. 327)\FA{q-F76-1-2}
\[(C, r) = (A, p)(B, q), \qquad C = AB, \qquad r = Aq + p, \tag{2.}\]
und insbesondere
\[(A, p)^{-1} = (A^{-1}, -A^{-1}p).\]

Eine aus solchen Substitutionen \((A,\penalty300  p),\penalty300  (B,\penalty300  q),\penalty300  (C,\penalty300  r),\penalty300  \cdots\) gebildete Gruppe \(\mathfrak{H}\) nenne ich eine \emph{Bewegungsgruppe der Dimension \(n\)}, wenn es eine positive \textsc{Hermite}sche Form \(H\) gibt, die von den homogenen Substitutionen \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) in sich transformiert wird, \(\bar{A}'HA = H\). Jedes \emph{Element} \((A, p)\) der Gruppe \(\mathfrak{H}\) nenne ich eine Bewegung, \(A\) ihren rotativen, \(p\) ihren translativen Teil. Ist \(E\) die Hauptmatrix, so nenne ich \((E, t)\) oder kurz \(t\) eine Translation. Da
\[(A, p)(E, t) = (E, At)(A, p), \qquad (E, s)(E, t) = (E, s + t) \tag{3.}\] \NFolio{F76}{656}ist, so bilden die Translationen von \(\mathfrak{H}\) eine invariante, kommutative Untergruppe \(\mathfrak{T}\), und wenn \(t\) eine Translation ist, so ist auch \(At\) eine solche. Nach \Go{de-q-F76-1-2}{(2.)} und
\[(A, p)(A, q)^{-1} = (E, p - q), \qquad (E, p)(A, q) = (A, p + q) \tag{4.}\]
bilden die rotativen Teile einer Bewegungsgruppe \(\mathfrak{H}\) eine mit \(\mathfrak{H}\) homomorphe, mit \(\mathfrak{H} : \mathfrak{T}\) isomorphe Gruppe \(\mathfrak{H}'\). Die Bewegung \((A,\penalty300  p) = (E,\penalty300  p)(A,\penalty300  0)\) läßt sich aus der Translation \(p\) und der Rotation \(A\) zusammensetzen. Diese brauchen aber nicht einzeln der Gruppe \(\mathfrak{H}\) anzugehören.

Ist \(U\) irgendeine Matrix \(n\)ten Grades von nicht verschwindender Determinante, so nenne ich die Bewegungsgruppe\FA{q-F76-1-5}
\[(U, s)^{-1} \mathfrak{H} (U, s) = \mathfrak{G} \tag{5.}\]
der Gruppe \(\mathfrak{H}\) \emph{äquivalent.} Die Substitutionen der zugeordneten Gruppe \(\mathfrak{G}'\) führen die Form \(\bar{U}'HU\) in sich über. Durch die \emph{Transformation} \((U, s)\) geht \(\mathfrak{H}\) in \(\mathfrak{G}\) und die Bewegung \((A, p)\) in
\[(U, s)^{-1}(A, p)(U, s) = \left(U^{-1}AU, U^{-1}(As - s + p)\right)\]
über. Insbesondere ist\FA{q-F76-1-6}
\[U^{-1}(A, p)U = (U^{-1}AU, U^{-1}p), \qquad (E, -s)(A, p)(E, s) = \left(A, p - (E - A)s\right). \tag{6.}\]
Links ist, wie stets in solchen Zusammensetzungen geschehen soll, \(U\) für \((U, 0)\) geschrieben.

Man kann \(U\) so wählen, daß \(\bar{U}'HU = E\) wird. Ist dies der Fall, so sind \(A,\penalty300  B,\penalty300  C \cdots\) \emph{unitäre} Substitutionen. Für den algebraischen (aber nicht für den arithmetischen) Teil der Untersuchung erweist sich die Annahme \(H = E\) als besonders bequem, und wird daher zunächst immer gemacht werden. Die abgeleiteten Sätze gelten aber alle unabhängig von dieser Voraussetzung. Ist in der Gleichung \Go{de-q-F76-1-5}{(5.)} \(U\) eine unitäre Matrix, so nenne ich \(\mathfrak{G}\) und \(\mathfrak{H}\) \emph{kongruent.}

Ich setze voraus, daß die Gruppe \(\mathfrak{H}\) unendlich und diskret ist, daß es also darin nicht zu jeder gegebenen Größe \(\varepsilon\) eine von \((E, 0)\) verschiedene Substitution \((A, p)\) gibt, in der \(\vartheta(E - A)\) und \(\vartheta(p) < \varepsilon\) ist. Mit \(\vartheta(p)\) wird die Summe der Normen der \(n^2\)\Sic{f642} Koeffizienten \(p_1,\penalty300  p_2,\penalty300  \cdots p_n\) bezeichnet.

Dadurch ist ausgeschlossen, daß die Substitutionen von \(\mathfrak{H}\) homogen sind, daß also darin die translativen Teile \(p,\penalty300  q,\penalty300  r \cdots\) sämtlich verschwinden. Denn da die Koeffizienten der unitären Matrizen \(A,\penalty300  B,\penalty300  C \cdots\) alle absolut \(\leq 1\) sind, so muß es in unendlich vielen Systemen von je \(n^2\) Koeffizienten eine Häufungsstelle geben (G.\Sic{f643} S. 327). In deren \NFolio{F76}{657}Umgebung gibt es zu jedem gegebenen \(\varepsilon\) zwei verschiedene Matrizen \(P\) und \(Q\) von \(\mathfrak{H}\), wofür \(\vartheta(P - Q) < \varepsilon\) ist. Da nun (\emph{J}\Go{de-q-F76-1-6}{(6.)})\FA{q-F76-1-7}
\[\vartheta(P - Q) = \vartheta(E - PQ^{-1}) \tag{7.}\]
ist, so ist \(R = PQ^{-1}\) von \(E\) verschieden und \(\vartheta(E - R) < \varepsilon\).

\Head{\SecMark{F76-s2}{§ 2}§ 2.}
I. \emph{In einer diskreten Bewegungsgruppe ist jede Matrix, worin die Differenz von je zwei Wurzeln absolut \Sperr{kleiner} als \(1\) ist, mit jeder andern Matrix derselben Art vertauschbar.}

Die \(n + 1\) Wurzeln der Matrix \((A, p)\) sind die Zahl \(1\) und die \(n\) auf dem Einheitskreise liegenden Wurzeln \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) der unitären Matrix \(A\). Demnach werden die Differenzen \(|a_\varkappa - a_\lambda|\) und \(|1 - a_\lambda|\) alle \(\leq k < 1\) vorausgesetzt. Diese Bedingungen sind sämtlich erfüllt, wenn \(2\vartheta(E - A) < 1\) ist (J. S. 245).

Ist \(U\) eine unitäre Matrix, und ist \(P\) eine Matrix von \(n\) Zeilen und einer beliebigen Anzahl von Spalten, so ist \(\vartheta(UP) = \vartheta(P)\) (J. \Go{de-q-F76-1-5}{(5.)}). Ist \(A\) eine unitäre Form, so kann man die unitäre Substitution \(U\) so bestimmen, daß
\[UAU^{-1} = \sum a_\lambda x_\lambda y_\lambda\]
die Normalform wird. Ist \(t\) eine Spalte, so ist auch \(Ut = s\) eine Spalte, deren Koeffizienten \(s_1,\penalty300  s_2,\penalty300  \cdots s_n\) seien. Dann ist die Spannung
\[\vartheta\left((E - A)t\right) = \vartheta\left(U(E - A)U^{-1}s\right) = \vartheta\left((E - UAU^{-1})s\right) = \sum |(1 - a_\lambda)s_\lambda|^2\]
und
\[\sum |s_\lambda|^2 = \vartheta(s) = \vartheta(t),\]
und mithin, wenn \(|1 - a_\lambda| \leq k\) ist,
\[\vartheta\left((E - A)t\right) \leq k^2 \vartheta(t).\]

Allgemein ist, wenn \(P\) und \(Q\) zwei beliebige Matrizen sind,
\[\vartheta(PQ) = \sum\limits_{\varkappa, \lambda} \left| \sum\limits_{\varrho} p_{\varkappa\varrho} q_{\varrho\lambda} \right|^2\]
und
\[\left| \sum\limits_{\varrho} p_{\varkappa\varrho} q_{\varrho\lambda} \right|^2 \leq \left( \sum\limits_{\varrho} |p_{\varkappa\varrho} q_{\varrho\lambda}| \right)^2 \leq \left( \sum\limits_{\varrho} |p_{\varkappa\varrho}|^2 \right) \left( \sum\limits_{\sigma} |q_{\sigma\lambda}|^2 \right)\]
und mithin
\[\vartheta(PQ) \leq \vartheta(P)\vartheta(Q). \tag{1.}\]

\NFolio{F76}{658}Der Kommutator von \((A, p)\) und \((B, q)\) sei \((C, r)\). Dann ist \(C = ABA^{-1}B^{-1}\) und\FA{q-F76-2-2}
\[r = p - ABA^{-1}p + Aq - ABA^{-1}B^{-1}q. \tag{2.}\]

Aus der Ungleichheit (J. \Go{de-q-F76-1-7}{(7.)})
\[\sqrt{\vartheta(P-Q)} \leq \sqrt{\vartheta(P)} + \sqrt{\vartheta(Q)}\]
folgt daher
\[\sqrt{\vartheta(r)} \leq \sqrt{\vartheta\bigl((E-ABA^{-1})p\bigr)} + \sqrt{\vartheta\bigl(A(E-BA^{-1}B^{-1})q\bigr)}.\]
Nun ist
\[\vartheta\bigl((E-ABA^{-1})p\bigr) \leq \vartheta(E-ABA^{-1})\vartheta(p) = \vartheta(E-B)\vartheta(p) = b\vartheta(p)\]
und
\[\vartheta\bigl(A(E-BA^{-1}B^{-1})q\bigr) = \vartheta\bigl((E-BA^{-1}B^{-1})q\bigr) \leq k^2\vartheta(q),\]
und folglich ist
\[\sqrt{\vartheta(r)} \leq k\sqrt{\vartheta(q)} + \sqrt{b\vartheta(p)}.\]

Jetzt sei \((D, s)\) der Kommutator von \((A, p)\) und \((C, r)\), \(\cdots\) \((M, v)\) der von \((A, p)\) und \((L, u)\), \((N, w)\) der von \((A, p)\) und \((M, v)\). Dann ist (J. S. 376), wenn \(|a_{\varkappa} - a_{\lambda}| \leq k\) ist,
\[\vartheta(E-C) \leq bk^2, \qquad \vartheta(E-D) \leq bk^4, \cdots \qquad \vartheta(E-M) \leq bk^{2\nu-2}\]
und
\[\vartheta(E-N) \leq bk^{2\nu}.\]

Ferner ist
\[\sqrt{\vartheta(s)} \leq k\sqrt{\vartheta(r)} + \sqrt{\vartheta(E-C)\vartheta(p)} \leq k^2\sqrt{\vartheta(q)} + 2k\sqrt{b\vartheta(p)}.\]
und wenn
\[\vartheta(v) \leq k^{\nu-1}\sqrt{\vartheta(q)} + (\nu-1)k^{\nu-2}\sqrt{b\vartheta(p)}\text{\Sic{f644}}\]
ist, auch
\[\vartheta(w) \leq k\sqrt{\vartheta(v)} + \sqrt{\vartheta(E-M)\vartheta(p)} \leq k^{\nu}\sqrt{\vartheta(q)} + \nu k^{\nu-1}\sqrt{b\vartheta(p)}.\text{\Sic{f645}}\]

Ist also \(k < 1\), so werden die Spannungen \(\vartheta(E-N)\) und \(\vartheta(w)\) mit wachsendem \(\nu\) unendlich klein. Ist daher \(\mathfrak{H}\) eine diskrete Gruppe, so muß einmal \(\vartheta(w) = 0\) und \(\vartheta(E-N) = 0\), demnach \((N,\penalty300  w) = (E,\penalty300  0)\) werden. Genügen nun die Wurzeln der Matrix \((B, q)\) denselben Bedingungen wie die von \((A, p)\), so ist nach J. \Go{de-F75-s6}{§ 6} auch \(M = E\), \(L = E\), \(\cdots\) \(C = E\), also \(AB = BA\). Dann ist aber nach \Go{de-q-F76-2-2}{(2.)}
\[r = (E-B)p - (E-A)q \tag{3.}\]
und
\[s = (A-E)r, \cdots \qquad w = (A-E)v = (A-E)^{\nu-1}r.\]
Da die Formen \(A\) und \(B\) miteinander vertauschbar sind, so kann man sie nach J. \Go{de-F74-s1}{§ 1} durch eine unitäre Substitution \(U\) gleichzeitig in ihre Normalformen transformieren, und weil
\[U(A, p)U^{-1} = (UAU^{-1}, Up)\] \NFolio{F76}{659}ist, so bleibt dabei \(\vartheta(p) = \vartheta(Up)\) ungeändert. Dann stellt \(w = 0\) die \(n\) Gleichungen
\[(1-a_{\lambda})^{\nu-1}\bigl((1-b_{\lambda})p_{\lambda} - (1-a_{\lambda})q_{\lambda}\bigr) = 0\]
dar. Nun kann man aber in dieser ganzen Entwicklung \(A\) und \(B\) vertauschen Für ein hinlänglich großes \(\nu\) ist also auch
\[(1-b_{\lambda})^{\nu-1}\bigl((1-b_{\lambda})p_{\lambda} - (1-a_{\lambda})q_{\lambda}\bigr) = 0,\]
mithin
\[r_{\lambda} = (1-b_{\lambda})p_{\lambda} - (1-a_{\lambda})q_{\lambda} = 0\]
oder symbolisch
\[r = (Aq+p) - (Bp+q) = 0.\]
Nach \Go{de-q-F76-1-2}{(2.)} \Go{de-F76-s1}{§ 1} ist daher \((A, p)\) mit \((B, q)\) vertauschbar.

\Head{\SecMark{F76-s3}{§ 3}§ 3.}
Der Komplex aller Elemente der Gruppe \(\mathfrak{H}\), welche die Bedingung des Satzes I erfüllen, sei
\[\mathfrak{S} = (A, p) + (B, q) + (C, r) + \cdots.\]
Insbesondere gehören dazu alle etwa in \(\mathfrak{H}\) enthaltenen Translationen \((E, t)\). Da
\[(L, u)(A, p)(L, u)^{-1} = (LAL^{-1}, v)\]
ist und \(LAL^{-1}\) dieselben Wurzeln wie \(A\) hat, so ist \(\mathfrak{S}\) ein in \(\mathfrak{G}\)\Sic{f646} invarianter Komplex. Je zwei der Bewegungen von \(\mathfrak{S}\) sind miteinander vertauschbar, also auch je zwei der Formen \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\). Man kann daher durch eine unitäre Substitution die linear unabhängigen unter ihnen und folglich alle gleichzeitig in ihre Normalformen transformieren. Für je zwei Bewegungen von \(\mathfrak{S}\) ist \(Aq+p = Bp+q\), also \((1-b_{\lambda})p_{\lambda} = (1-a_{\lambda})q_{\lambda}\), und mithin
\[p_{\lambda} : q_{\lambda} : r_{\lambda} : \cdots = 1-a_{\lambda} : 1-b_{\lambda} : 1-c_{\lambda} : \cdots.\]

Sind nun für einen Index \(\lambda\) die Differenzen auf der rechten Seite nicht alle \(0\), so ist
\[p_{\lambda} = (1-a_{\lambda})s_{\lambda}, \qquad q_{\lambda} = (1-b_{\lambda})s_{\lambda}, \qquad r_{\lambda} = (1-c_{\lambda})s_{\lambda}, \cdots.\]
In der Substitution \((A, p)\) lautet daher die \(\lambda\)te Gleichung
\[x_{\lambda} = a_{\lambda}y_{\lambda} + (1-a_{\lambda})s_{\lambda}, \qquad x_{\lambda} - s_{\lambda} = a_{\lambda}(y_{\lambda} - s_{\lambda}).\]

Durch eine Translation \(s\) des Koordinatensystems kann man folglich bewirken, daß \(p_{\lambda},\penalty300  q_{\lambda},\penalty300  r_{\lambda},\penalty300  \cdots\) alle verschwinden. Dies möge eintreten für die Zeilen \(\lambda = 1,\penalty300  2,\penalty300  \cdots k\). Dann hat jede Bewegung von \(\mathfrak{S}\) die Gestalt (H. S. 326).\FA{q-F76-3-1}
\[(A, p) = \begin{pmatrix} A_1 & 0 & 0 \\ 0 & E_2 & p_2 \\ 0 & 0 & 1 \end{pmatrix}, \tag{1.}\] \NFolio{F76}{660}wo jetzt \(p_2\) eine Spalte von \(n-k\) Koeffizienten bezeichnet. Ist \(\varkappa\) einer der Indizes \(1,\penalty300  2,\penalty300  \cdots k\), so sind die Differenzen \(1-a_{\varkappa},\penalty300  1-b_{\varkappa},\penalty300  1-c_{\varkappa},\penalty300  \cdots\) nicht alle Null. Mithin kann man unter den Bewegungen von \(\mathfrak{S}\) eine endliche Anzahl so auswählen, daß in keiner der \(k\) linearen Formen
\[(1-a_{\varkappa})\xi + (1-b_{\varkappa})\eta + (1-c_{\varkappa})\zeta + \cdots\]
der Variabeln \(\xi,\penalty300  \eta,\penalty300  \zeta,\penalty300  \ldots\) alle Koeffizienten verschwinden. Daher kann auch das Produkt dieser \(k\) Formen, also die Determinante der Matrix \(k\)ten Grades
\[\xi(E_1-A_1) + \eta(E_1-B_1) + \zeta(E_1-C_1) + \cdots \tag{2.}\]
nicht identisch verschwinden.

Ist die Gruppe \(\mathfrak{H}\) reell, so kann man die komplexe Normalform der Bewegungen von \(\mathfrak{S}\) zunächst dazu benutzen, aus ihnen, wie oben, eine endliche Anzahl \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) auszuwählen. Dann hat die Matrix \(\xi A + \eta B + \zeta C + \cdots\) die Wurzel \(\xi a_1 + \eta b_1 + \zeta c_1 + \cdots\), also wenn \(\xi,\penalty300  \eta,\penalty300  \zeta,\penalty300  \cdots\) reelle Variable sind, und \(a_1,\penalty300  b_1,\penalty300  c_1 \cdots\) nicht alle reell sind, auch die konjugiert komplexe Wurzel, etwa \(\xi a_2 + \eta b_2 + \zeta c_2 + \cdots\). Nun ist
\[
.\]
Seien jetzt \(A_1,\penalty300  B_1,\penalty300  C_1,\penalty300  \cdots\) die reellen orthogonalen reduzierten Formen, die man durch diese Umformung erhält. Dann behalten sie die Eigenschaft, daß die Determinante der Matrix (2) nicht identisch verschwindet. Ferner kann man die Substitution \(U\) so bestimmen, daß für jedes Element von \(\mathfrak{S}\) gleichzeitig
\[U^{-1}AU = %
, \cdots\]
wird. Da aber die rechten Seiten ebenso wie \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) reelle orthogonale Matrizen sind, so kann man dann auch eine reelle orthogonale Substitution \(U\) finden, die diesen Gleichungen genügt. Die Bewegung \((A, p)\) von \(\mathfrak{S}\) geht durch die Substitution \((U, 0)\) in
\[%
,\]
wo\Sic{f647} jetzt \(p_1\) eine Spalte von \(k\) Koeffizienten bedeutet. Aus der komplexen Normalform schließen wir, daß es eine Spalte \(s_1\) gibt, die gleichzeitig den Bedingungen
\[(E_1-A_1)s_1 = p_1, \qquad (E_1-B_1)s_1 = q_1, \qquad (E_1-C_1)s_1 = r_1, \cdots\]
genügt. Da die Koeffizienten dieser Gleichungen reell sind, so haben sie auch eine reelle Lösung. Durch diese Translation \(s_1\) gehen \((A_1, p_1)\), \((B_1, q_1)\), \(\cdots\) in \((A_1, 0)\), \((B_1, 0)\), \(\cdots\) über.

\NFolio{F76}{661}Irgendeine Bewegung von \(\mathfrak{H}\) sei
\[(L, u) = %
,\]
so geschrieben, daß die ersten \(k\) Zeilen und Spalten von den folgenden \(n-k\) abgetrennt sind. Zu jeder Matrix \((A, p)\) des invarianten Komplexes \(\mathfrak{S}\) gibt es eine andere \((B, q)\), so daß \((L,\penalty300  u)(A,\penalty300  p) = (B,\penalty300  q)(L,\penalty300  u)\) ist oder
\[%
.\]
Daher ist
\[L_{21}(E_1-A_1) = 0, \quad (E_1-B_1)L_{12} = 0, \quad (E_1-B_1)u_1 + L_{12}p_2 = 0,\]
also auch
\[L_{21}\bigl(\xi(E_1-A_1) + \eta(E_1-B_1) + \zeta(E_1-C_1) + \cdots\bigr) = 0\]
und mithin \(L_{21} = 0\). Ebenso ist \(L_{12} = 0\), demnach \((E_1-B_1)u_1 = 0\), und folglich \(u_1 = 0\). Jede Bewegung von \(\mathfrak{H}\) hat demnach die Gestalt\FA{q-F76-3-3}
\[(L, u) = %
. \tag{3.}\]

Nun kann nicht \(k = n\) sein. Denn sonst würde in jeder Bewegung \((L, u)\) der translative Teil \(u\) verschwinden. Ist \(k < n\) aber \(> 0\), so wird eine Gruppe von Bewegungen \emph{zerlegbar} genannt, wenn in einer kongruenten Gruppe alle Bewegungen die Gestalt \Go{de-q-F76-3-3}{(3.)} haben (H. § 8). Soll also \(\mathfrak{H}\) unzerlegbar sein, so muß \(k = 0\) sein, und folglich ist in jeder Bewegung \Go{de-q-F76-3-1}{(1.)} des Komplexes \(\mathfrak{S}\) der rotative Teil \(A = E\), also ist \((A,\penalty300  p) = (E,\penalty300  p)\) eine Translation. Da umgekehrt \(\mathfrak{S}\) alle Translationen enthält, so ist \(\mathfrak{S} = \mathfrak{T}\).

II. \emph{Jede Bewegung einer unendlichen diskreten unzerlegbaren Bewegungsgruppe, worin die Differenz von je zwei Wurzeln absolut kleiner als \(1\) ist, ist eine Translation.}

Ist also \((L, u)\) eine Bewegung einer solchen Gruppe, und ist \(L\) von \(E\) verschieden, so ist \(2\vartheta(E-L) \geq 1\).

\Head{\SecMark{F76-s4}{§ 4}§ 4.}
Sind \(P\) und \(Q\) zwei verschiedene Elemente von \(\mathfrak{H}'\), so ist \(PQ^{-1} = L\) von \(E\) verschieden, und mithin ist (J. \Go{de-q-F76-1-6}{(6.)})
\[\vartheta(P-Q) = \vartheta(E-L) \geq \frac{1}{2}.\] \NFolio{F76}{662}Es gibt aber nur eine endliche Anzahl unitärer Matrizen, von denen je zwei dieser Ungleichheit genügen. Diese Zahl liegt unterhalb einer bestimmten, nur von \(n\) abhängigen Grenze (J. (14.)). Daher ist \(\mathfrak{H}'\) eine endliche Gruppe. Würde nun \(\mathfrak{H}\) keine Translation enthalten, so würde jedem Elemente \(L\) von \(\mathfrak{H}'\) nur ein Element \((L, u)\) von \(\mathfrak{H}\) entsprechen, und folglich wäre auch \(\mathfrak{H}\) eine endliche Gruppe. Daher muß jede unzerlegbare, unendliche, diskrete Bewegungsgruppe Translationen enthalten.

Die Anzahl der linear unabhängigen Translationen von \(\mathfrak{H}\) kann höchstens \(n\) sein. Ist sie gleich \(n-k>0\), so kann man die Matrizen von \(\mathfrak{T}\) durch eine unitäre Substitution gleichzeitig in
\[(E, p) = \begin{pmatrix} E_1 & 0 & 0 \\ 0 & E_2 & p_2 \\ 0 & 0 & 1 \end{pmatrix} \tag{1.}\]
transformiert werden, wo die Spalte \(p_2\) nur \(n-k\) Koeffizienten hat. Denn man kann eine \emph{unitäre} Matrix \(U\) so bestimmen, daß jede ihrer \(k\) ersten Zeilen \(u_{\varkappa 1},\penalty300  u_{\varkappa 2},\penalty300  \cdots u_{\varkappa n}\) den Gleichungen
\[\sum\limits_{\lambda} p_\lambda u_{\varkappa\lambda} = 0, \qquad \sum\limits_{\lambda} q_\lambda u_{\varkappa\lambda} = 0, \qquad \sum\limits_{\lambda} r_\lambda u_{\varkappa\lambda} = 0, \cdots\]
genügt, unter denen \(n-k\) unabhängig sind. (Vgl. z. B. \textsc{Erhard Schmidt}, \emph{Dissertation} \Go{de-F76-s3}{§ 3}.) Dann ist
\[U(E, p)U^{-1} = (E, Up)\]
und in \(Up\) verschwinden die ersten \(k\) Koeffizienten.

Da \(\mathfrak{T}\) eine invariante Untergruppe von \(\mathfrak{H}\) ist, so ist
\[(L, u)(E, p) = (E, q)(L, u), \qquad Lp = q, \qquad L_{12}p_2 = 0,\]
also ist \(L_{12} = 0\), denn für \(p_2\) kann man \(n-k\) linear unabhängige Spalten setzen. Da \(L\) unitär ist, so muß, wenn \(L_{12} = 0\) ist, auch \(L_{21} = 0\) sein. Daher ist
\[(L, u) = \begin{pmatrix} L_1 & 0 & u_1 \\ 0 & L_2 & u_2 \\ 0 & 0 & 1 \end{pmatrix}.\]
Jedem der \(h\) verschiedenen Elemente \(L,\penalty300  M,\penalty300  N,\penalty300  \cdots\) von \(\mathfrak{H}'\) ordne man willkürlich ein Element\FA{q-F76-4-2}
\[(L, u), \qquad (M, v), \qquad (N, w), \cdots \tag{2.}\]
von \(\mathfrak{H}\) zu. Dann erhält man alle Elemente von \(\mathfrak{H}\), indem man in der Matrix
\[(E, p)(L, u) = \begin{pmatrix} L_1 & 0 & u_1 \\ 0 & L_2 & u_2 + p_2 \\ 0 & 0 & 1 \end{pmatrix}\] \NFolio{F76}{663}für \((L, u)\) der Reihe nach jene \(h\) ausgewählten Bewegungen und für \((E, p)\) alle Translationen setzt. In der Substitution \Go{de-q-F76-1-1}{(1.)} \Go{de-F76-s1}{§ 1}, die dieser Matrix entspricht, hängen die \(k\) Variabeln \(x_1, \cdots x_k\) nur von \(y_1, \cdots y_k\) ab. Die von den Koeffizienten dieses Teils der Substitutionen gebildeten Matrizen
\[\begin{pmatrix} L_1 & u_1 \\ 0 & 1 \end{pmatrix}\]
bilden eine endliche Gruppe. Durch eine Verlegung des Koordinatenanfangs (nach dem Schwerpunkt der \(h\) Punkte \(u_1,\penalty300  v_1,\penalty300  w_1,\penalty300  \cdots\)) kann man daher, wie ich in \Go{de-F76-s5}{§ 5} zeigen werde, erreichen, daß in jeder dieser \(h\) Bewegungen \(u_1 = 0\) wird. Ist dann \(k>0\), so ist \(\mathfrak{H}\) zerlegbar.

III. \emph{In einer unendlichen diskreten unzerlegbaren Bewegungsgruppe der Dimension \(n\) befinden sich \(n\) linear unabhängige Translationen. Die rotativen Teile der Bewegungen bilden eine endliche Gruppe, deren Ordnung eine bestimmte nur von \(n\) abhängige Schranke nicht überschreitet.}

\Head{\SecMark{F76-s5}{§ 5}§ 5.}
Die Summe der translativen Teile der ausgewählten \(h\) Bewegungen \Go{de-q-F76-4-2}{(2.)} \Go{de-F76-s4}{§ 4} bezeichne ich mit
\[hs = u + v + w + \cdots .\]
So lange jene Auswahl noch nicht getroffen ist, ist \(s\) nur bis auf den \(h\)ten Teil einer willkürlichen Translation genau bestimmt. Verlegt man den Koordinatenanfang nach \(s\), so geht \((L, u)\) in
\[(E, -s)(L, u)(E, s) = (L, Ls - s + u)\]
über. Ist nun \(LM = N\), so ist
\[(L, u)(M, v) = (N, w + z),\]
wo \(z\) eine Translation von \(\mathfrak{G}\)\Sic{f648} ist. Wenn man hier \((L, u)\) festhält, aber \((M, v)\) die \(h\) Bewegungen \Go{de-q-F76-4-2}{(2.)} \Go{de-F76-s4}{§ 4} durchlaufen läßt, so durchläuft auch \((N, w)\) diese \(h\) Bewegungen. Durch Addition der \(h\) Gleichungen
\[Lv + u = w + z\]
ergibt sich
\[hLs + hu = hs + t, \qquad h(Ls - s + u) = t,\]
wo \(t\) als Summe von Translationen in \(\mathfrak{H}\) auch eine solche ist.

IV. \emph{In einer unendlichen diskreten unzerlegbaren Bewegungsgruppe seien \(L,\penalty300  M,\penalty300  N,\penalty300  \cdots\) die \(h\) verschiedenen rotativen Teile der Bewegungen, und \((L,\penalty300  u),\penalty300  (M,\penalty300  v),\penalty300  (N,\penalty300  w),\penalty300  \cdots\) \(h\) beliebig ausgewählte Bewegungen, deren rotative Teile verschieden sind. Man verlege den Koordinatenanfang nach} \NFolio{F76}{664}\emph{dem Schwerpunkte der Punkte \(u,\penalty300  v,\penalty300  w,\penalty300  \cdots\). Ist dann \((A, p)\) irgendeine Bewegung der Gruppe, so ist \((E, hp)\) eine Translation der Gruppe.}

Dieselbe Betrachtung kann man in dem Falle anwenden, wo \(\mathfrak{H}\) eine endliche Gruppe ist. Verlegt man dann den Koordinatenanfang nach dem Schwerpunkte von \(u,\penalty300  v,\penalty300  w,\penalty300  \cdots\), so verschwinden in allen Bewegungen der Gruppe die translativen Teile, und man erhält eine mit der Darstellung \Go{de-q-F76-4-2}{(2.)} \Go{de-F76-s4}{§ 4} kongruente Darstellung der Gruppe durch homogene Substitutionen \((L,\penalty300  0),\penalty300  (M,\penalty300  0),\penalty300  (N,\penalty300  0),\penalty300  \cdots\). Durch diese Reduktionsmethode hat Hr. J. \textsc{Schur} in § 3 seiner Arbeit \emph{Neue Begründung der Theorie der Gruppencharaktere, Sitzungsber. 1905}, für endliche Gruppen die Methode von \textsc{Maschke} (H. S. 327) ersetzt.

Die weiteren Entwicklungen des Hrn. \textsc{Bieberbach} sind rein arithmetischer Natur, beziehen sich nur auf reelle Gruppen und stützen sich auf Sätze von \textsc{Minkowski}. Sein Hauptresultat läßt sich in etwas schärferer Fassung (indem \emph{Isomorphismus} durch \emph{Äquivalenz} ersetzt wird) so aussprechen:

V. \emph{Die unendlichen diskreten, unzerlegbaren, reellen Bewegungsgruppen der Dimension \(n\) zerfallen in eine endliche Anzahl äquivalenter Gruppen.}

Man kann eine endliche Anzahl von Bewegungsgruppen \(\mathfrak{H}\) (nicht in orthogonaler Gestalt) angeben, unter denen sich aus jeder Klasse mindestens eine findet.

Die Substitutionen jeder endlichen Gruppe \(\mathfrak{H}\) von Matrizen \(n\)ten Grades, deren Koeffizienten ganze Zahlen sind, transformieren eine positive quadratische Form in sich. Zwei solche Gruppen \(\mathfrak{G}\) und \(\mathfrak{H}\) nenne ich (G. S. 8) unimodular äquivalent, und ich rechne sie zu derselben Klasse, wenn \(\mathfrak{G}\) durch eine ganzzahlige Substitution der Determinante \(\pm 1\) in \(\mathfrak{H}\) transformiert werden kann. Aus einem Satze von \textsc{Minkowski} folgt dann, daß diese Gruppen in eine endliche Anzahl von Klassen zerfallen. Sei \(\mathfrak{H}' = A + B + C + \cdots\) der Repräsentant einer dieser Klassen, \(h\) die Ordnung von \(\mathfrak{H}'\). Die zu definierenden Bewegungsgruppen \(\mathfrak{H}\) haben alle dieselbe Translationsgruppe \(\mathfrak{T}\). Sie besteht aus allen Translationen \(t\), deren Koeffizienten ganze Zahlen sind. Die Gruppe \(\mathfrak{H}\) besteht aus den Substitutionen
\[\left(A, \frac{1}{h}t_A\right), \qquad \left(B, \frac{1}{h}t_B\right), \qquad \left(C, \frac{1}{h}t_C\right), \cdots, \tag{1.}\]
worin für \(t_A,\penalty300  t_B,\penalty300  t_C,\penalty300  \cdots\) alle Spalten ganzer Zahlen zu setzen sind, die einer bestimmten Spalte \(\pmod{h}\) kongruent sind. Die Spalten \(t_A,\penalty300  t_B,\penalty300  t_C\) bilden \(\pmod{h}\) \emph{eine} Lösung der Kongruenzen, die man aus
\[At_B + t_A = t_{AB} \pmod{h}\text{\Sic{f649}} \tag{2.}\]
erhält, indem man für \(A\) und \(B\) irgend zwei Elemente von \(\mathfrak{H}'\) setzt. Der Gruppe \(\mathfrak{H}'\) entsprechen so viele Gruppen \(\mathfrak{H}\), als diese Kongruenzen \NFolio{F76}{665}Systeme inkongruenter Lösungen zulassen. Ist \(s\) eine willkürliche Spalte ganzer Zahlen, so genügen die Spalten \(t_A = (E - A)s\) jenen Kongruenzen. Zwei Lösungen, deren Differenz diese Gestalt hat, führen auf kongruente Gruppen. Aus einer Lösung \(t_A,\penalty300  t_B,\penalty300  t_C,\penalty300  \cdots\) kann man eine neue \(Pt_A,\penalty300  Pt_B,\penalty300  Pt_C,\penalty300  \cdots\) ableiten, wenn \(P\), wie z. B. \(pE\) eine ganzzahlige Matrix ist, die mit jedem Elemente der Gruppe \(\mathfrak{H}'\) vertauschbar ist.

Jede Wurzel \(r\) der charakteristischen Gleichung \(f(s) = 0\) der Substitution \(A\) ist eine Einheitswurzel. Gehört sie zum Exponenten \(k\), so ist\FA{q-F76-5-3}
\[\varphi(k) \leq n. \tag{3.}\]
Da die Koeffizienten von \(f(s)\) ganze Zahlen sind, so genügen jener Gleichung auch die \(\varphi(k)\) mit \(r\) konjugierten Einheitswurzeln. Daraus ergibt sich leicht, daß \(2\vartheta(E - A) \geq 1\) ist, und so kann man die Geltung des Satzes I für die Substitutionen von \(\mathfrak{H}\) bestätigen.

\selectlanguage{german}\frenchspacing
\UnitStart{F77}{1}{1911f. Die 32 Kristallklassen}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1911, pp.~681–691}
\NFolio{F77}{681}\ChapTitle{Gruppentheoretische Ableitung der 32 Kristallklassen.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Die von Hrn. L. \textsc{Bieberbach} entwickelte Theorie der unzerlegbaren, unendlichen, diskreten Bewegungsgruppen habe ich in einer kürzlich hier erschienenen Arbeit vereinfacht. Die reellen Gruppen der Dimension 3 stehen in engster Beziehung zu den Symmetrieeigenschaften der Kristalle. Zwei Kristalle werden zu derselben \emph{Klasse} gerechnet, wenn die beiden ihren Gruppen \(\mathfrak{H}\) und \(\mathfrak{H}_0\) zugeordneten endlichen Gruppen \(\mathfrak{H}'\) und \(\mathfrak{H}'_0\) äquivalent sind, \(\mathfrak{H}'_0 = U^{-1}\mathfrak{H}'U\). Diese endlichen Gruppen sind dadurch charakterisiert, daß sie Gruppen äquivalent sind, deren Koeffizienten ganze Zahlen sind. Die Aufgabe ist also, alle nicht äquivalenten endlichen ternären Gruppen mit ganzzahligen Koeffizienten zu ermitteln.

Die Substitutionen einer solchen Gruppe, die ich jetzt mit \(\mathfrak{H}\) bezeichnen will, lassen eine positive quadratische Form mit ganzen Koeffizienten ungeändert. Die Gruppen können daher aus der Theorie der Reduktion der positiven ternären Formen abgeleitet werden. Hier aber will ich einen anderen Weg einschlagen und sie allein aus der Lehre von den \emph{Gruppencharakteren} entwickeln. Transformiert man jene quadratische Form in eine Summe von Quadraten, so erhält man eine mit \(\mathfrak{H}\) äquivalente Gruppe orthogonaler Substitutionen. In dieser Gestalt, die der geometrischen Deutung bequemer zugänglich ist, werden diese Gruppen gewöhnlich betrachtet. Aber eine Kristallklasse wird durch eine endliche orthogonale Gruppe nur dann definiert, wenn sie einer ganzzahligen Gruppe äquivalent ist. Glücklicherweise lassen sich 25 der 32 Gruppen \(\mathfrak{H}\) als ganzzahlige orthogonale Gruppen darstellen, nur die 7 Gruppen des hexagonalen Systems lassen eine solche Darstellung nicht zu.

Der Ausdruck \emph{Gruppe} wird hier meist in dem Sinne von \emph{Darstellung} einer abstrakten Gruppe gebraucht. Zwei endliche Gruppen von Matrizen \(\mathfrak{H} = A + B + C + \cdots\) und \(\mathfrak{H}_0 = A_0 + B_0 + C_0 + \cdots\) werden \emph{äquivalent} genannt, wenn es eine solche Substitution \(U\) gibt, daß \(U^{-1}AU\), \NFolio{F77}{682}\(U^{-1}BU\), \(U^{-1}CU\), \(\cdots\), \emph{abgesehen von der Reihenfolge} mit \(A_0,\penalty300  B_0,\penalty300  C_0,\penalty300  \cdots\) übereinstimmen. Dann gibt es, wenn \(\mathfrak{H}\) und \(\mathfrak{H}_0\) ganzzahlig sind, auch stets eine ganzzahlige Substitution \(U\), die \(\mathfrak{H}\) in \(\mathfrak{H}_0\) überführt. Denn die Koeffizienten von \(U\) sind aus linearen Gleichungen (z. B. \(AU = UC_0\)) zu berechnen.

Die eben aufgestellte Definition einer Kristallklasse findet sich nicht überall mit ausreichender Genauigkeit gegeben. Die Definition der Äquivalenz von zwei Darstellungen derselben abstrakten Gruppe \(\mathfrak{G}\) ist etwas schärfer, und erfordert, daß \(U^{-1}AU = A_0\), \(U^{-1}BU = B_0 \cdots\) ist. Dazu ist notwendig und hinreichend, daß \(\mathfrak{H} = A + B + C + \cdots\) und \(\mathfrak{H}_0 = A_0 + B_0 + C_0 + \cdots\) in dieser Reihenfolge der Substitutionen \emph{isomorph}, und mit \(\mathfrak{G}\) \emph{homomorph} sind, und daß entsprechende Substitutionen die gleiche \emph{Spur} \(\chi(A) = \chi(A_0)\), \(\chi(B) = \chi(B_0)\), \(\cdots\) haben. Dieser Satz gestattet genau zu erkennen, welche der ermittelten Gruppen äquivalent und welche wirklich verschieden sind.

\Head{\SecMark{F77-s1}{§ 1}§ 1.}
Die Sätze, die ich aus der Theorie der \emph{Gruppencharaktere} brauche, will ich hier kurz zusammenstellen. Ist \(\chi(R)\) der Charakter einer irreduzibeln oder transitiven Gruppe \(\mathfrak{H}\) der Ordnung \(h\), so ist\FA{q-F77-1-1}
\[\sum\limits_{R} \chi(R^{-1})\, \chi(R) = h. \tag{1.}\]
Ist \(\psi(R)\) ein von \(\chi(R)\) verschiedener Charakter, so ist\FA{q-F77-1-2}
\[\sum \psi(R^{-1})\, \chi(R) = 0, \tag{2.}\]
insbesondere ist, wenn \(\psi\) der Hauptcharakter ist,\FA{q-F77-1-3}
\[\sum \chi(R) \equiv \text{ oder } h,\text{\Sic{f650}} \tag{3.}\]
das letztere, wenn \(\chi(R)\) auch der Hauptcharakter ist. Sind \(f,\penalty300  f',\penalty300  f'',\penalty300  \cdots\) die Grade der sämtlichen verschiedenen transitiven Darstellungen von \(\mathfrak{H}\), so ist\FA{q-F77-1-4}
\[f^2 + f'^2 + f''^2 + \cdots = h. \tag{4.}\]
Ferner ist\FA{q-F77-1-5}
\[\sum \chi(R^2) = ch. \tag{5.}\]
Hier ist \(c = 1\), wenn die Darstellung reell (einer reellen äquivalent) ist, sonst ist \(c = -1\) oder \(0\), je nachdem sie der konjugiert komplexen Darstellung äquivalent ist oder nicht. (\emph{\Go{de-F61}{Uber die reellen Darstellungen der endlichen Gruppen}}, Sitzungsber. 1906.) Eine reelle Darstellung, die nur reell unzerlegbar ist, zerfällt in zwei konjugiert komplexe Darstellungen, die einander äquivalent sein können oder nicht.

\NFolio{F77}{683}Das Produkt von zwei Charakteren ist eine lineare Verbindung der Charaktere, deren Koeffizienten (positive oder negative) ganze Zahlen sind. Ist daher \(f(x)\) eine ganze Funktion der Variabeln \(x\), deren Koeffizienten ganze Zahlen sind, so ist auch \(f(\chi(R))\) eine solche Verbindung, und mithin ist nach \Go{de-q-F77-1-3}{(3.)}
\[\sum f(\chi(R)) \equiv 0 \pmod{h}. \tag{6.}\]
In der folgenden Untersuchung sind die \(h\) Werte von \(\chi(R)\) rationale ganze Zahlen. Kommen unter ihnen nur \(m\) verschiedene vor, \(v_1,\penalty300  v_2,\penalty300  \cdots v_m\), und zwar \(g_\lambda\) mal der Wert \(v_\lambda\), so ist demnach (vgl. J. \textsc{Schur}, \emph{Über eine Klasse von endlichen Gruppen linearer Substitutionen}, Sitzungsber. 1905)
\[\sum\limits_{\lambda} g_\lambda f(v_\lambda) \equiv 0 \pmod{h}, \tag{7.}\]
also für \(f(x) = (x - v_2)\,(x - v_3) \cdots (x - v_m)\)\FA{q-F77-1-8}
\[g_1(v_1 - v_2)\,(v_1 - v_3) \cdots (v_1 - v_m) \equiv 0 \pmod{h}. \tag{8.}\]
Diese Relation gilt aber auch, wenn \(v_1, \cdots v_m\) nicht rationale Zahlen sind. Es kann sogar unter \(\chi(R)\) eine lineare Verbindung
\[v = u'\chi'(R) + u''\chi''(R) + u'''\chi'''(R) + \cdots\]
der unabhängigen Variabeln \(u',\penalty300  u'',\penalty300  u''',\penalty300  \cdots\) verstanden werden, deren Koeffizienten mehrere verschiedene Charaktere sind, und unter \(v_1,\penalty300  v_2,\penalty300  \cdots v_m\) die verschiedenen unter diesen linearen Funktionen.

\Head{\SecMark{F77-s2}{§ 2}§ 2.}
Bei den abzuleitenden 32 Gruppen unterscheide ich 4 \emph{Typen}. Die Gruppen des letzten, \emph{regulären} Typus sind irreduzibel; die des ersten, \emph{elementaren} zerfallen in 3 reelle Komponenten, ihre Substitutionen haben alle die Ordnung 2. Die des zweiten und dritten Typus zerfallen in 2 Komponenten der Grade 1 und 2. Beim dritten, \emph{metazyklischen} Typus ist die binäre Komponente überhaupt irreduzibel, beim zweiten, \emph{zyklischen}, ist sie nur reell unzerlegbar. Der erste und der zweite Typus enthalten die kommutativen Gruppen.

Außerdem erreiche ich eine besondere Übersichtlichkeit, indem ich die Gruppen nicht wie üblich in 2, sondern in 3 \emph{Arten} teile. Die Substitutionen der betrachteten Gruppen haben die Determinante \(+1\) oder \(-1\). Je nachdem heißen sie \emph{eigentliche} Substitutionen (Drehungen), oder \emph{uneigentliche}. Es gibt nur eine Substitution, deren 3 charakteristische Wurzeln alle gleich \(-1\) sind, die \emph{Inversion} \(J = -E\). Die 11 Gruppen \(\mathfrak{A}\) der ersten Art enthalten nur Drehungen, die 11 Gruppen \(\mathfrak{C}\) der dritten Art enthalten die Inversion, die 10 Gruppen \(\mathfrak{B}\) der zweiten Art enthalten nicht die Inversion und nicht nur Drehungen.

\NFolio{F77}{684}Eine Substitution \(R\) einer dieser ternären Gruppen kann nur die Ordnung
\[k = 1, 2, 3, 4, 6\]
haben, weil nach der Formel \Go{de-q-F76-5-3}{(3.)} \Go{de-F76-s5}{§ 5} meiner Arbeit \emph{\Go{de-F76}{Über die unzerlegbaren diskreten Bewegungsgruppen}} \(\varphi(k) \leq 3\) sein muß. Die 3 Wurzeln einer solchen Matrix \(R\) sind durch die \emph{Spur} \(\chi(R)\) und die Determinante \(\varepsilon\) vollständig bestimmt, sie genügen der Gleichung
\[s^3 - \chi(R)s^2 + \chi(R)\varepsilon s - \varepsilon = 0.\]

Gehört die Matrix \(R\) einer Gruppe \(\mathfrak{A}\) der ersten Art an, ist also ihre Determinante gleich \(+1\), so sind für ihre 3 charakteristischen Wurzeln nur die folgenden 5 Kombinationen zulässig, worin \(\varrho\) eine primitive kubische Einheitswurzel bezeichnet:
\[\begin{array}{ccccc} 1 & 1 & 1 & 1 & 1 \\ 1 & -1 & i & \varrho & -\varrho \\ 1 & -1 & -i & \varrho^2 & -\varrho^2 \end{array}.\]
Die Summe der 3 Wurzeln oder der Charakter \(\chi(R)\) ist entsprechend
\[\begin{array}{cccccc} \chi: & 3 & -1 & 1 & 0 & 2 \end{array}.\]

Nach \Go{de-q-F77-1-8}{(8.)} \Go{de-F77-s1}{§ 1} geht daher die Ordnung \(h\) von \(\mathfrak{A}\), weil \(g_3 = 1\) ist, in \((3 + 1)\,(3 - 1)\,(3 - 0)\,(3 - 2) = 24\) auf. Unter den \(h\) Werten \(\chi(R)\) seien \(g_\lambda\) gleich \(\lambda\,(= 0,\penalty300  \pm 1,\penalty300  2,\penalty300  3)\).

Zerfällt die Gruppe \(\mathfrak{A}\) in 3 reelle Komponenten, so haben ihre Substitutionen die Gestalt\FA{q-F77-2-1}
\[x = \pm x', \quad y = \pm y', \quad z = \pm z', \tag{1.}\]
weil \(+1\) und \(-1\) die einzigen reellen Einheitswurzeln sind. Die 4 eigentlichen unter diesen 8 Substitutionen bilden die Vierergruppe \(\mathfrak{A}_{2 \cdot 2}\), worin die Gruppen \(\mathfrak{A}_1\) und \(\mathfrak{A}_2\) der Ordnungen 1 und 2 enthalten sind.

Ist dagegen \(\mathfrak{A}\) irreduzibel, so ist nach \Go{de-q-F77-1-1}{(1.)} \Go{de-F77-s1}{§ 1}, weil der Charakter \(\chi(R) = \chi(R^{-1})\) reell ist,
\[\sum g_\lambda \lambda^2 = h, \quad \sum g_\lambda = h, \quad \sum g_\lambda(\lambda^2 - 1) = 0,\]
also
\[g_0 = 8 + 3g_2, \tag{2.}\]
wo \(g_0\) und \(g_2\) die Anzahl der Substitutionen der Ordnungen 3 und 6 bezeichnen. Mithin ist \(h \geq g_3 + g_0 \geq 9\) (was auch aus \Go{de-q-F77-1-4}{(4.)} \Go{de-F77-s1}{§ 1} folgt), und daher \(h = 12\) oder \(24\).

Ist \(h = 12\), so ist \(g_2 = 0\). Sonst wäre \(h \geq g_3 + g_0 + g_2 \geq 9 + 4g_2 \geq 13\). Daher ist \(g_0 = 8\), und \(\mathfrak{A}\) enthält 4 Untergruppen \(\mathfrak{G}\) der Ordnung 3. Folglich ist die Gruppe \(\mathfrak{A}\) isomorph einer Gruppe von Permutationen von \NFolio{F77}{685}\((\mathfrak{A}:\mathfrak{G}) = 12:3 = 4\) Symbolen, der Tetraedergruppe. In der Tat läßt sich diese stets und nur in einer Art als irreduzible ternäre Gruppe \(\mathfrak{A}_{12}\) darstellen (\emph{\Go{de-F91}{Über Gruppencharaktere}}, \Go{de-F91-s8}{§ 8}; Sitzungsber. 1896).

Ist \(h = 24\), so ist nach \Go{de-q-F77-1-8}{(8.)} \Go{de-F77-s1}{§ 1}
\[g_2(2-3)(2+1)(2-1)(2-0) \equiv 0 \pmod{24}.\]
Ist also \(g_2 > 0\), so ist \(g_2 \geq 4\) und \(h \geq g_3 + g_0 + g_2 \geq 9 + 4g_2 \geq 25\). Daher ist \(g_2 = 0\), und \(\mathfrak{A}\) enthält 4 Untergruppen \(\mathfrak{G}\) der Ordnung 3. Die mit \(\mathfrak{G}\) vertauschbaren Substitutionen von \(\mathfrak{A}\) bilden eine Gruppe \(\mathfrak{G}'\) der Ordnung \(24:4 = 6\). Folglich ist \(\mathfrak{A}\) isomorph einer Gruppe von Permutationen von \((\mathfrak{A}:\mathfrak{G}') = 4\) Symbolen, der Oktaedergruppe, vorausgesetzt, daß \(\mathfrak{G}'\) keine invariante Untergruppe von \(\mathfrak{A}\) enthält (\emph{\Go{de-F45}{Über endliche Gruppen}}, \Go{de-F45-s4}{§ 4}; Sitzungsber. 1895). Nun ist \(\mathfrak{G} = E + L + L^2\) wohl in \(\mathfrak{G}'\), aber nicht in \(\mathfrak{A}\) invariant, eine Untergruppe \(\mathfrak{F} = E + M\) der Ordnung 2 ist aber nicht einmal in \(\mathfrak{G}'\) invariant, sonst wäre \(L\) mit \(M\) vertauschbar, und \(LM\) hätte die Ordnung 6, während \(g_2 = 0\) ist. In der Tat besitzt die Oktaedergruppe zwei und nicht mehr irreduzible ternäre Darstellungen, \(\mathfrak{A}_{24}\) und \(\mathfrak{B}_{24}\) (\emph{\Go{de-F91}{Über Gruppencharaktere}}, \Go{de-F91-s8}{§ 8}). Die letztere entsteht, indem man von der Gruppe aller Permutationen von 4 Symbolen die dem Hauptcharakter entsprechende Darstellung abspaltet, und enthält daher 12 eigentliche Substitutionen \((\mathfrak{A}_{12})\) und 12 uneigentliche. Multipliziert man diese 12 mit \(-E\), so erhält man die zu \(\mathfrak{B}_{24}\) \emph{assoziierte} Darstellung \(\mathfrak{A}_{24}\) (vgl. \Go{de-F77-s4}{§ 4}).

\Head{\SecMark{F77-s3}{§ 3}§ 3.}
Besitzt die Gruppe \(\mathfrak{A}\) zwei reelle Komponenten, so hat jede ihrer Substitutionen \(R\) die Gestalt
\[x = \alpha x' + \beta y', \qquad y = \gamma x' + \delta y', \qquad z = \varepsilon z'.\]

Hier ist \(\varepsilon = \pm 1\), und mithin \(\alpha\delta - \beta\gamma = \varepsilon\). Folglich ist \(R\) durch seinen binären Teil vollständig bestimmt; dieser allein soll daher in diesem Paragraphen mit \(R\) bezeichnet werden, und die von diesen Substitutionen \(R\) gebildete binäre Gruppe mit \(\mathfrak{A}\). Für die Wurzeln von \(R\) sind nur die folgenden 6 Kombinationen
\[\begin{array}{rrrrrr} 1 & -1 & i & \varrho & -\varrho & 1 \\ 1 & -1 & -i & \varrho^2 & -\varrho^2 & -1 \end{array}\]
zulässig, denen die Werte des Charakters
\[\begin{array}{lrrrrrr} \chi: & 2 & -2 & 0 & -1 & 1 & 0 \end{array}\]
entsprechen. Es ist \(g_2 = 1\), und \(g_{-2} = 1\) oder \(0\), je nachdem die Substitution \(F = -E\) in \(\mathfrak{A}\) vorkommt oder nicht.

\NFolio{F77}{686}Ist die Gruppe \(\mathfrak{A}\) nur reell unzerlegbar, so sind ihre beiden Komponenten konjugiert komplex (und nicht äquivalent); folglich kann keine Substitution von \(\mathfrak{A}\) die Wurzeln \(1\), \(-1\) haben.

Ist \(g_{-2} = 0\), so ist auch \(g_0 = 0\) und \(g_1 = 0\). Denn hat \(R\) die Wurzeln \(i\), \(-i\), so hat \(R^2\) die Wurzeln \(-1\), \(-1\). Nach \Go{de-q-F77-1-8}{(8.)} \Go{de-F77-s1}{§ 1} ist daher \(h\) ein Divisor von 3, und man erhält die zyklische Gruppe \(\mathfrak{A}_3\).

Ist \(g_{-2} = 1\), so schließe ich aus \Go{de-q-F77-1-1}{(1.)} und \Go{de-q-F77-1-2}{(2.)} \Go{de-F77-s1}{§ 1}
\[\sum g_\lambda \lambda^2 = 2h, \qquad \sum g_\lambda(\lambda^2 - 1) = h, \qquad g_0 = 6 - h,\]
demnach \(h = 4\) oder \(6\). Ist \(h = 4\), so ist \(g_0 = 2\); ist \(h = 6\), so ist \(g_0 = 0\), \(g_1 + g_{-1} = 4\). Da aber \(-E\) in \(\mathfrak{A}\) vorkommt, so ist \(g_1 = g_{-1} = 2\), weil jeder Substitution \(R\) der Ordnung 3 oder 6 eine Substitution \(-R\) der Ordnung 6 oder 3 entspricht. So erhält man die beiden zyklischen Gruppen \(\mathfrak{A}_4\) und \(\mathfrak{A}_6\).

Ist aber \(\mathfrak{A}\) im Bereiche aller Größen irreduzibel, so ist
\[\sum g_\lambda \lambda^2 = h, \qquad \sum g_\lambda(\lambda^2 - 1) = 0, \qquad g_0 = 3(g_2 + g_{-2}).\]

Ist \(g_{-2} = 0\), so ist \(g_0 = 3\), \(h \geq 4\), und nach \Go{de-q-F77-1-8}{(8.)} \Go{de-F77-s1}{§ 1} ist \(h\) ein Divisor von 6, demnach \(h = 6\). Folglich enthält \(\mathfrak{A}\) keine Substitution \(R\) der Ordnung 4 (mit den Wurzeln \(i\), \(-i\)), sondern \(g_0 = 3\) Substitutionen \(M\) der Ordnung 2 (mit den Wurzeln \(1\), \(-1\)), also kein Element der Ordnung 6, aber zwei Elemente \(L\) und \(L^{-1}\) der Ordnung 3. Daher ist \(M^{-1}LM = L^{-1}\), und wir erhalten eine Diedergruppe oder \emph{metazyklische} Gruppe. Diese besitzt eine und nach \Go{de-q-F77-1-4}{(4.)} \Go{de-F77-s1}{§ 1} nur eine binäre Darstellung \(\mathfrak{A}_{3\ldotp 2}\).

Ist aber \(g_{-2} = 1\), so ist \(g_0 = 6\). In diesem Falle müssen wir die Formel \Go{de-q-F77-1-5}{(5.)} \Go{de-F77-s1}{§ 1}
\[\sum \chi(R^2) = h\]
zu Hilfe nehmen. Von jenen \(g_0 = 6\) Substitutionen mögen \(g'\) die Wurzeln \(i\), \(-i\) haben, \(g''\) die Wurzeln \(1\), \(-1\). Dann ergibt sich
\[g' - g'' = 6 - h, \qquad 2g' = 12 - h, \qquad 2g'' = h.\]

Daher ist \(h \leq 12\), \(h \geq g_2 + g_{-2} + g_0 \geq 8\). Als Divisor von 24 ist daher \(h = 8\) oder \(12\).

Ist \(h = 8\), so enthält \(\mathfrak{A}\) genau \(g' = 2\) Substitutionen \(L\) und \(L^{-1}\) der Ordnung 4, also eine invariante Untergruppe \(\mathfrak{L}\) der Ordnung 4, und außer \(E\) und \(L^2 = F\) nur noch \(g'' = 4\) Substitutionen \(M\) der Ordnung 2. Demnach ist \(\mathfrak{A} = \mathfrak{L} + \mathfrak{L}M\), \((LM)^2 = E\), \(M^{-1}LM = L^{-1}\). Aus \Go{de-q-F77-1-4}{(4.)} \Go{de-F77-s1}{§ 1} ergibt sich leicht, daß diese (nicht kommutative) Diedergruppe eine und nur eine binäre Darstellung \(\mathfrak{A}_{4\ldotp 2}\) besitzt.

Ist \(h = 12\), so ist \(g' = 0\), \(g'' = 6\), \(g_1 + g_{-1} = 4\), mithin \(g_1 = g_{-1} = 2\). Die Gruppe enthält genau \(g_1 = 2\) Substitutionen \(L\) und \(L^{-1}\) der \NFolio{F77}{687}Ordnung 6, und außer \(F\) noch \(g'' = 6\) Substitutionen \(M\) der Ordnung 2, und es ist \(M^{-1}LM = L^{-1}\). Ihre Kommutatorgruppe \(E + L^2 + L^4\) hat die Ordnung 3. Daher hat die Gruppe \(12:3 = 4\) Darstellungen des Grades \(f = 1\). Ist \(\mathfrak{F} = E + F\), so ist die Gruppe \(\mathfrak{A}:\mathfrak{F}\) mit \(\mathfrak{A}_{3\ldotp 2}\) isomorph und besitzt daher eine binäre Darstellung, deren Charakter \(\psi(R)\) für \(R = F\) den Wert \(\psi(F) = +2\) hat. Außer diesen mit \(\mathfrak{A}\) homomorphen Darstellungen hat sie daher nach \Go{de-q-F77-1-4}{(4.)} \Go{de-F77-s1}{§ 1} eine und nur eine mit \(\mathfrak{A}\) isomorphe binäre Darstellung \(\mathfrak{A}_{6\ldotp 2}\), worin \(\chi(F) = -2\) ist.

Von den 6 abgeleiteten binären Gruppen enthalten \(\mathfrak{A}_3\), \(\mathfrak{A}_4\) und \(\mathfrak{A}_6\) nur eigentliche binäre Substitutionen, \(\mathfrak{A}_{3\ldotp 2}\), \(\mathfrak{A}_{4\ldotp 2}\) und \(\mathfrak{A}_{6\ldotp 2}\) auch uneigentliche. Mit Hilfe der Substitutionen\FA{q-F77-3-1}
\[L_4 = \left(\begin{array}{rr} 0 & -1 \\ 1 & 0 \end{array}\right), \quad L_3 = \left(\begin{array}{rr} -1 & -1 \\ 1 & 0 \end{array}\right), \quad L_6 = \left(\begin{array}{rr} 0 & -1 \\ 1 & 1 \end{array}\right), \quad M = \left(\begin{array}{rr} 0 & 1 \\ 1 & 0 \end{array}\right) \tag{1.}\]
lassen sich diese Gruppen ganzzahlig darstellen.

Es gibt zwei irreduzible binäre Gruppen \(\mathfrak{Q}\) und \(\mathfrak{Q}'\) der Ordnungen 8 und 12, die vollständig durch die Bedingungen bestimmt sind, daß sie nur ein Element der Ordnung 2 enthalten und doch nicht kommutativ sind. \(\mathfrak{Q}\) ist die bekannte Quaternionengruppe. Für die Wurzeln ihrer Substitutionen sind auch nur die obigen Kombinationen zulässig, ihre Charaktere sind reell, aber die Gruppen lassen sich nicht in reeller Gestalt darstellen, sondern sind der konjugiert komplexen Gruppe äquivalent. Daher ist \(\sum \chi(R^2) = -h\) und \(g'' = 0\). Um diese beiden Gruppen auszuschließen, mußte ich oben von der Formel \Go{de-q-F77-1-5}{(5.)} \Go{de-F77-s1}{§ 1} Gebrauch machen.

\Head{\SecMark{F77-s4}{§ 4}§ 4.}
In der obigen Entwicklung hätte ich, ohne die Schlüsse zu ändern, mit den Gruppen der ersten Art \(\mathfrak{A}\) auch gleich die der zweiten Art \(\mathfrak{B}\) ermitteln können. Eine deutlichere Einsicht in den Bau und die Beziehungen dieser Gruppen erhält man aber, wenn man sie auf die der ersten Art zurückführt.

Die eigentlichen Substitutionen einer Gruppe \(\mathfrak{B}\) bilden eine Gruppe der ersten Art \(\mathfrak{A}'\), deren Ordnung \(h\) die Hälfte der Ordnung \(2h\) von \(\mathfrak{B}\) ist. Die \(h\) Matrizen der uneigentlichen Substitutionen von \(\mathfrak{B}\), unter denen sich \(-E\) nicht befindet, seien \(-P,\penalty300  -Q,\penalty300  -R,\penalty300  \cdots\). Von den eigentlichen Substitutionen \(P,\penalty300  Q,\penalty300  R,\penalty300  \cdots\), deren Komplex ich mit \(\mathfrak{L}'\) bezeichne, ist keine in \(\mathfrak{A}'\) enthalten, denn sonst enthielte \(\mathfrak{B}\) die Substitutionen \(P\) und \(-P\), also auch die Inversion \(-E\). Sie bilden mit den Substitutionen von \(\mathfrak{A}'\) zusammen eine Gruppe \(\mathfrak{A}' + \mathfrak{L}' = \mathfrak{A}\) der ersten Art von der Ordnung \(2h\). Analog bezeichne ich den Komplex \(-P,\penalty300  -Q,\penalty300  -R,\penalty300  \cdots\) mit \(-\mathfrak{L}'\) und setze \(\mathfrak{B} = \mathfrak{A}' + (-\mathfrak{L}')\) oder kürzer \(\mathfrak{B} = \mathfrak{A}' - \mathfrak{L}'\). Mit Ausnahme \NFolio{F77}{688}von \(\mathfrak{B}_4\) enthält jede Gruppe der zweiten Art eine \emph{Spiegelung} \(S\), kann also \(\mathfrak{L}' = -\mathfrak{A}'S = -S\mathfrak{A}'\) gesetzt werden.

Sei umgekehrt \(\mathfrak{A}\) eine Gruppe der ersten Art von gerader Ordnung \(2h\), die invariante Untergruppen von Index 2 hat. Ist \(\mathfrak{A}'\) irgendeine solche, und \(\mathfrak{L}'\) der Komplex der \(h\) anderen Substitutionen, so ist \(\mathfrak{A}' - \mathfrak{L}' = \mathfrak{B}\) eine Gruppe der zweiten Art. Zwei Gruppen \(\mathfrak{A} = \mathfrak{A}' + \mathfrak{L}'\) und \(\mathfrak{B} = \mathfrak{A}' - \mathfrak{L}'\) werden \emph{assoziiert} genannt. \(\mathfrak{A}'\) ist der größte gemeinsame Divisor von \(\mathfrak{A}\) und \(\mathfrak{B}\).

Das hier benutzte allgemeine Prinzip der Gruppentheorie lautet so: Besitzt eine Gruppe einen Charakter ersten Grades \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\), so ergibt sich aus jeder ihrer Darstellungen durch die Matrizen \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) eine andere durch die Matrizen \(\alpha A,\penalty300  \beta B,\penalty300  \gamma C,\penalty300  \cdots\). Zwei solche Darstellungen werden \emph{assoziierte} genannt.

Jeder Gruppe \(\mathfrak{B}\) ist daher eine und nur eine Gruppe \(\mathfrak{A}\) assoziiert, einer Gruppe \(\mathfrak{A}\) aber, die invariante Untergruppen vom Index 2 hat, können auch mehrere Gruppen \(\mathfrak{B}\) assoziiert sein. Assoziierte Gruppen erhalten in der Tabelle dieselbe Nummer, welche ihrer Ordnung gleich ist.

Den Gruppen \(\mathfrak{A}_1\), \(\mathfrak{A}_3\) und \(\mathfrak{A}_{12}\), die keine invarianten Untergruppen vom Index 2 haben, ist keine Gruppe \(\mathfrak{B}\) assoziiert, den Gruppen \(\mathfrak{A}_2\), \(\mathfrak{A}_4\), \(\mathfrak{A}_6\), \(\mathfrak{A}_{3\ldotp 2}\) und \(\mathfrak{A}_{24}\) je eine. Die Substitutionen von \(\mathfrak{A}_{4\ldotp 2}\) zerfallen in die folgenden 5 Klassen konjugierter Elemente
\[E, \qquad L^2, \qquad L + L^3, \qquad M + L^2M, \qquad LM + L^3M.\]
Jeder dieser \emph{invarianten Komplexe} erzeugt eine Gruppe. Diese Gruppen und ihre Produkte sind die sämtlichen invarianten Untergruppen von \(\mathfrak{A}_{4\ldotp 2}\). Drei davon haben die Ordnung 4. Die eine, \(\mathfrak{A}_4\), wird von den Potenzen von \(L\) gebildet und führt zu \(\mathfrak{B}_{4\ldotp 2} = \mathfrak{A}_4 - \mathfrak{M}_4\). Die beiden andern sind Vierergruppen und führen zu den Gruppen zweiter Art
\[\begin{array}{cccccccc} E & L^2 & M & L^2M & -L & -L^3 & -LM & -L^3M \\ E & L^2 & LM & L^3M & -L & -L^3 & -L^2M & -M. \end{array}\]
Diese sind in der angegebenen Anordnung isomorph, und die entsprechenden Substitutionen haben denselben Charakter. Daher sind die Gruppen äquivalent. Die erste geht durch die Transformation\FA{q-F77-4-1}
\[U = \frac{E + (1 + \sqrt{2})L}{L + (1 + \sqrt{2})E} \tag{1.}\]
in die zweite über. Ist \(L\) orthogonal, so ist es auch \(U\), eine Drehung um dieselbe Achse wie \(L\), aber nur um den halben Winkel.

Wir erhalten also nur \Sperr{eine} zweite Gruppe \(\mathfrak{B}'_{4\ldotp 2} = \mathfrak{A}_{2\ldotp 2} - \mathfrak{L}_{2\ldotp 2}\). Ebenso ist es bei \(\mathfrak{A}_{6\ldotp 2}\) und \(\mathfrak{A}_{2\ldotp 2}\). Die der Gleichung \Go{de-q-F77-4-1}{(1.)} entsprechende Transformation erhält man bei \(\mathfrak{B}'_{6\ldotp 2}\), indem man \(\sqrt{2}\) durch \(\sqrt{3}\) ersetzt.

\NFolio{F77}{689}Die Zeichen \(\mathfrak{L}\) und \(\mathfrak{M}\) bedeuten hier nicht Gruppen, sondern Komplexe aus so vielen eigentlichen Substitutionen, wie ihr Index angibt. Insbesondere ist ein solcher Komplex stets und nur dann mit \(\mathfrak{M}\) bezeichnet, wenn seine Substitutionen alle die Ordnung 2 haben (also die von \(-\mathfrak{M}\) Spiegelungen sind).

Die Diedergruppen \(\mathfrak{A}_{\lambda\ldotp 2}\), \(\mathfrak{B}_{\lambda\ldotp 2}\) und \(\mathfrak{B}'_{\lambda\ldotp 2}\) werden von zwei Substitutionen \(L\) und \(M\) erzeugt, die den Bedingungen
\[L^{\lambda} = E, \qquad M^2 = E, \qquad M^{-1}LM = L^{-1} \tag{2.}\]
genügen. In \(\mathfrak{B}_{\lambda\ldotp 2}\) ist \(L\) eine eigentliche, \(M\) eine uneigentliche Substitution, in \(\mathfrak{B}'_{\lambda\ldotp 2}\) ist \(L\) eine uneigentliche Substitution, für \(M\) kann eine eigentliche oder eine uneigentliche gewählt werden.

\Head{\SecMark{F77-h6257}{Tabelle der 32 Kristallklassen}Tabelle der 32 Kristallklassen.}
\FitTab{\begin{tabular}{|lllll|}
\hline
 & 1. Art & 2. Art & & 3. Art \\
\multicolumn{5}{|c|}{\Sperr{Elementarer Typus.}} \\
1. & \(\mathfrak{A}_1\) & --- & & \(\mathfrak{C}_1\) \\
2. & \(\mathfrak{A}_2 = \mathfrak{A}_1 + \mathfrak{M}_1\) & \(\mathfrak{B}_2 = \mathfrak{A}_1 - \mathfrak{M}_1\) & & \(\mathfrak{C}_2\) \\
3. & \(\mathfrak{A}_{2\ldotp 2} = \mathfrak{A}_2 + \mathfrak{M}_2\) & \(\mathfrak{B}_{2\ldotp 2} = \mathfrak{A}_2 - \mathfrak{M}_2\) & & \(\mathfrak{C}_{2\ldotp 2}\) \\
\multicolumn{5}{|c|}{\Sperr{Zyklischer Typus.}} \\
4. & \(\mathfrak{A}_3\) & --- & & \(\mathfrak{C}_3\) \\
5. & \(\mathfrak{A}_4 = \mathfrak{A}_2 + \mathfrak{L}_2\) & \(\mathfrak{B}_4 = \mathfrak{A}_2 - \mathfrak{L}_2\) & & \(\mathfrak{C}_4\) \\
6. & \(\mathfrak{A}_6 = \mathfrak{A}_3 + \mathfrak{L}_3\) & \(\mathfrak{B}_6 = \mathfrak{A}_3 - \mathfrak{L}_3\) & & \(\mathfrak{C}_6\) \\
\multicolumn{5}{|c|}{\Sperr{Metazyklischer Typus.}} \\
4. & \(\mathfrak{A}_{3\ldotp 2} = \mathfrak{A}_3 + \mathfrak{M}_3\) & \(\mathfrak{B}_{3\ldotp 2} = \mathfrak{A}_3 - \mathfrak{M}_3\) & & \(\mathfrak{C}_{3\ldotp 2}\) \\
5. & \(\mathfrak{A}_{4\ldotp 2} = \mathfrak{A}_4 + \mathfrak{M}_4 = \mathfrak{A}_{2\ldotp 2} + \mathfrak{L}_{2\ldotp 2}\) & \(\mathfrak{B}_{4\ldotp 2} = \mathfrak{A}_4 - \mathfrak{M}_4\) & \(\mathfrak{B}'_{4\ldotp 2} = \mathfrak{A}_{2\ldotp 2} - \mathfrak{L}_{2\ldotp 2}\) & \(\mathfrak{C}_{4\ldotp 2}\) \\
6. & \(\mathfrak{A}_{6\ldotp 2} = \mathfrak{A}_6 + \mathfrak{M}_6 = \mathfrak{A}_{3\ldotp 2} + \mathfrak{L}_{3\ldotp 2}\) & \(\mathfrak{B}_{6\ldotp 2} = \mathfrak{A}_6 - \mathfrak{M}_6\) & \(\mathfrak{B}'_{6\ldotp 2} = \mathfrak{A}_{3\ldotp 2} - \mathfrak{L}_{3\ldotp 2}\) & \(\mathfrak{C}_{6\ldotp 2}\) \\
\multicolumn{5}{|c|}{\Sperr{Regulärer Typus.}} \\
7. & \(\mathfrak{A}_{12}\) & --- & & \(\mathfrak{C}_{12}\) \\
7. & \(\mathfrak{A}_{24} = \mathfrak{A}_{12} + \mathfrak{L}_{12}\) & \(\mathfrak{B}_{24} = \mathfrak{A}_{12} - \mathfrak{L}_{12}\) & & \(\mathfrak{C}_{24}\) \\
\hline
\end{tabular}}

\NFolio{F77}{690}Die Gruppen der dritten Art \(\mathfrak{C}\) enthalten die Inversion \(J = -E\), die mit jeder Substitution vertauschbar ist. Die eigentlichen Substitutionen von \(\mathfrak{C}\) bilden eine Gruppe \(\mathfrak{A}\) der ersten Art, die uneigentlichen den Komplex \(\mathfrak{A}J\). Ist also \(\mathfrak{J} = E + J\), so ist
\[\mathfrak{C} = \mathfrak{A} \times \mathfrak{J} \tag{3.}\]
das \emph{direkte Produkt} der beiden Gruppen \(\mathfrak{A}\) und \(\mathfrak{J}\). So entsprechen den 11 Gruppen \(\mathfrak{A}\) eindeutig 11 Gruppen \(\mathfrak{C}\). Die Ordnung von \(\mathfrak{C}\) ist doppelt so groß wie ihr Index. Ist \(\mathfrak{B}\) irgendeine mit \(\mathfrak{A}\) assoziierte Gruppe, so ist auch \(\mathfrak{C} = \mathfrak{B} \times \mathfrak{J}\). Die Gruppe \(\mathfrak{C}\) ist das kleinste gemeinschaftliche Vielfache von \(\mathfrak{A}\) und \(\mathfrak{B}\) (und \(\mathfrak{B}'\)).

Die außerordentliche Zweckmäßigkeit der hier eingeführten Bezeichnung für die 32 Kristallklassen, die ohne jede Willkür aus der Gruppentheorie geschöpft ist, ergibt sich auch bei der Einordnung der 32 Klassen in die bekannten 7 Kristallsysteme. Diese sind das 1. trikline, 2. monokline, 3. rhombische, 4. rhomboedrische, 5. tetragonale, 6. hexagonale, 7. reguläre System. Die Ziffern in der ersten Spalte der Tabelle geben an, zu welchem Systeme die Gruppen der Zeile gehören.

Wenn \(\mathfrak{C}_{\lambda}\) für \(\lambda = 4, 6\) dem zweiten, \(\mathfrak{C}_{\lambda\ldotp 2}\) dem dritten Typus zugerechnet ist, so ist damit nicht ausgedrückt, daß \(\mathfrak{C}_{\lambda}\) eine zyklische, \(\mathfrak{C}_{\lambda\ldotp 2}\) eine metazyklische Gruppe ist. Dies trifft nur für die Gruppen der beiden ersten Arten zu.

\Head{\SecMark{F77-s5}{§ 5}§ 5.}
Eine Substitution, die zugleich ganzzahlig und orthogonal ist, enthält in jeder Zeile und in jeder Spalte einen Koeffizienten \(\pm 1\) und zwei Koeffizienten \(0\). Solcher ganzzahliger Substitutionen, die \(x^2 + y^2 + z^2\) ungeändert lassen, gibt es 48, aus jeder der 6 Permutationen, z. B. \(x = y'\), \(y = z'\), \(z = x'\) entspringen 8, nämlich \(x = \pm y'\), \(y = \pm z'\), \(z = \pm x'\). Die von ihnen gebildete Gruppe muß also mit \(\mathfrak{C}_{24}\) identisch sein. Die 8 Substitutionen \Go{de-q-F77-2-1}{(1.)} \Go{de-F77-s2}{§ 2} bilden die Gruppe \(\mathfrak{C}_{2\ldotp 2}\), die 6 Permutationen bilden die Gruppe \(\mathfrak{B}_{3\ldotp 2}\), demnach ist
\[\mathfrak{C}_{24} = \mathfrak{B}_{3\ldotp 2}\, \mathfrak{C}_{2\ldotp 2}. \tag{1.}\]
Mit dieser einfachsten Darstellung von \(\mathfrak{C}_{24}\) ist zugleich für die meisten der 32 Gruppen eine \emph{normale Darstellung} gewonnen, weil sie fast alle Untergruppen von \(\mathfrak{C}_{24}\) sind. Ausgenommen sind allein die 7 Gruppen des hexagonalen Systems \(\mathfrak{A}_6\), \(\mathfrak{B}_6\), \(\mathfrak{C}_6\), \(\mathfrak{A}_{6\ldotp 2}\), \(\mathfrak{B}_{6\ldotp 2}\), \(\mathfrak{B}'_{6\ldotp 2}\) und \(\mathfrak{C}_{6\ldotp 2}\). Sie sind alle in der Gruppe \(\mathfrak{C}_{6\ldotp 2}\) enthalten, und diese besteht aus allen ganzzahligen Substitutionen, welche die beiden Formen \(x^2 + xy + y^2\) und \(z^2\) ungeändert lassen.

\NFolio{F77}{691}Die ternären Substitutionen \(R\) der Ordnung 6 zerfallen in 3 Arten, je nachdem \(\chi(R) = +2\), \(-2\) oder \(0\) ist. In \(\mathfrak{C}_{24}\) kommen nur solche vor, wofür \(\chi(R) = 0\) ist, d. h. \(-R\) die Ordnung 3 hat; in \(\mathfrak{C}_{6\ldotp 2}\) aber kommen nur solche vor, wofür \(\chi(R) = \pm 2\) ist\Rem{20}, d. h. \(R\) zugleich mit \(-R\) die Ordnung 6 hat. Die Substitutionen von \(\mathfrak{C}_{6\ldotp 2}\) lassen sich ganzzahlig darstellen (vgl. \Go{de-q-F77-3-1}{(1.)} \Go{de-F77-s3}{§ 3}), oder orthogonal, aber nicht, wie die von \(\mathfrak{C}_{24}\) gleichzeitig ganzzahlig und orthogonal.

Zu einer normalen Gestalt für die Substitutionen von \(\mathfrak{C}_{6\ldotp 2} = \mathfrak{B}_{6:2} \times \mathfrak{J}\)\Sic{f651}, worin sie zugleich rational und orthogonal sind, gelangt man, indem man die Substitutionen von \(\mathfrak{B}_{6\ldotp 2}\) aus den 6 Permutationen von \(\mathfrak{B}_{3\ldotp 2}\) und der Substitution
\[L^3 = \frac{1}{3} \begin{pmatrix} -1 & 2 & 2 \\ 2 & -1 & 2 \\ 2 & 2 & -1 \end{pmatrix}\]
entstehen läßt.

\selectlanguage{german}\frenchspacing
\UnitStart{F107}{1}{1911g. Gegenseitige Reduktion algebraischer Körper}{1}
\Source{\emph{Mathematische Annalen} 70 (1911), pp.~457–458}
\NFolio{F107}{457}\ChapTitle{Gegenseitige Reduktion algebraischer Körper.}
\Center{(Auszug aus einem Schreiben an H. Weber.)}
\Center{Von}
\Center{G. \textsc{Frobenius} in Berlin.}
\ShortRule
Anläßlich einer Berichtigung zu H. Webers Arbeit über zyklische Zahlkörper im 67. Bande dieser Annalen teilte Frobenius dem Verfasser in einem Schreiben vom 19. Juni 1909 folgendes mit:

„Der Satz von der gegenseitigen Reduktion zweier Körper findet sich im Traité des substitutions p. 269, art. 378 Théorème XIII\Fn{C. Jordan, Traité des substitutions, Paris 1871.}, möglicherweise auch schon früher. Vielleicht interessiert es Sie, wie ich diesen Gegenstand seit 1893 in meiner Vorlesung behandle, in Anlehnung an eine Bemerkung von Dedekind:

Seien \(\mathrm{A} = \Omega(\alpha)\) und \(\mathrm{B} = \Omega(\beta)\) zwei algebraische Körper über \(\Omega\). Mehrere Größen \(\alpha_1,\penalty300  \alpha_2,\penalty300  \alpha_3,\penalty300  \cdots\) von \(\mathrm{A}\) nenne ich abhängig in bezug auf \(\mathrm{B}\), wenn zwischen ihnen eine Gleichung \(\alpha_1\beta_1 + \alpha_2\beta_2 + \alpha_3\beta_3 + \cdots = 0\) besteht, worin \(\beta_1,\penalty300  \beta_2,\penalty300  \beta_3,\penalty300  \cdots\) dem Körper \(\mathrm{B}\) angehören. Mit \((\mathrm{A} : \mathrm{B})\) bezeichne ich die Anzahl der Größen des Körpers \(\mathrm{A}\), die in bezug auf \(\mathrm{B}\) unabhängig sind. Dann sind
\[a = (\mathrm{A} : \Omega) \quad \text{und} \quad b = (\mathrm{B} : \Omega)\]
die Grade von \(\mathrm{A}\) und \(\mathrm{B}\). Ist \(\mathrm{A}\) durch \(\mathrm{B}\) teilbar, so ist
\[(\mathrm{A} : \mathrm{B}) = \frac{a}{b}.\]
Im allgemeinen Fall sei \(\mathrm{M} = \Omega(\mu)\) das kleinste gemeinschaftliche Vielfache von \(\mathrm{A}\) und \(\mathrm{B}\), also
\[\alpha = \varphi(\mu), \quad \beta = \psi(\mu), \quad \mu = \chi(\alpha, \beta),\]
und \(m = (\mathrm{M} : \Omega)\) der Grad von \(\mathrm{M}\).

Nach Adjunktion von \(\beta\) lassen sich wegen
\[\alpha = \varphi(\mu), \quad \mu = \chi(\alpha, \beta)\] \NFolio{F107}{458}\(\alpha\) und \(\mu\) gegenseitig durch einander rational ausdrücken. Daher ist
\[(\mathrm{A} : \mathrm{B}) = (\mathrm{M} : \mathrm{B}) = \frac{m}{b}.\]
Mithin ist
\[\begin{gathered} a' = (\mathrm{A} : \mathrm{B}) = \frac{m}{b}, \qquad b' = (\mathrm{B} : \mathrm{A}) = \frac{m}{a}, \\ \frac{(\mathrm{A} : \mathrm{B})}{(\mathrm{B} : \mathrm{A})} = \frac{a'}{b'} = \frac{a}{b}, \quad m = a'b = b'a, \end{gathered}\]
aber es ist
\[\frac{a}{a'} = \frac{b}{b'}\]
nicht immer ganz.\Fn{Allgemein ist \[(\mathrm{A} : \mathrm{B})(\mathrm{B} : \Gamma)(\Gamma : \mathrm{A}) = (\mathrm{A} : \Gamma)(\Gamma : \mathrm{B})(\mathrm{B} : \mathrm{A}).\]}

Sei \(\Delta\) der größte gemeinsame Divisor von \(\mathrm{A}\) und \(\mathrm{B}\), \(d = (\Delta : \Omega)\) der Grad von \(\Delta\). Dann ist
\[(\mathrm{A} : \mathrm{B}) \leq (\mathrm{A} : \Delta)\]
oder
\[dm \leq ab.\]

„Wenn \emph{einer} der beiden Körper \(\mathrm{A} : \Delta\) oder \(\mathrm{B} : \Delta\) ein normaler ist, so ist \(dm = ab\)“.

Denn \(\alpha\) genüge, wenn \(\Delta\) der Rationalitätsbereich ist, der irreduzibeln Gleichung \(\Phi(\alpha) = 0\), die eine normale Gleichung sei. Adjungiert man \(\beta\), so sei \(\Psi(\alpha, \beta) = 0\) die irreduzible Gleichung für \(\alpha\). Dann ist \(\Phi(x)\) durch \(\Psi(x, \beta)\) teilbar.

Ist \(\Psi(x, \beta) = (x - \alpha)(x - \alpha')(x - \alpha'') \cdots\), so sind \(\alpha',\penalty300  \alpha'',\penalty300  \cdots\) rationale Funktionen (in \(\Delta\)) von \(\alpha\). Daher gehören die Koeffizienten von \(\Psi(x, \beta)\) dem Körper \(\mathrm{A}\) an. Außerdem gehören sie dem Körper \(\mathrm{B}\) an und mithin dem Körper \(\Delta\). In \(\Delta\) ist aber \(\Phi(x) = 0\) die irreduzible Gleichung für \(\alpha\). Daher ist \(\Psi(x, \beta)\) durch \(\Phi(x)\) teilbar. Mithin ist \(\Phi(x) = \Psi(x, \beta)\), also der Grad \(\frac{a}{d} = \frac{m}{b}\).

Ich kann mich nicht mehr erinnern, wie ich auf diesen Satz gekommen bin, ob ich ihn nicht in irgend einer anderen Einkleidung irgendwo gefunden und ihn in Dedekinds Sprache übertragen habe. Er ist etwas allgemeiner als Ihr Satz, weil er nur von \emph{einem} der beiden Körper voraussetzt, daß er normal ist, während Sie es von \emph{beiden} annehmen.

\selectlanguage{german}\frenchspacing
\UnitStart{F78}{1}{1912a. Ein Satz von Carathéodory}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1912, pp.~16–31}
\NFolio{F78}{16}\ChapTitle{Ableitung eines Satzes von \textsc{Carathéodory} aus einer Formel von \textsc{Kronecker}.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Sind \(a_1,\penalty300  a_2,\penalty300  \cdots a_m\) irgend \(m\) gegebene Größen, so kann man \(m\) reelle positive Größen \(r_1,\penalty300  r_2,\penalty300  \cdots r_m\) und \(m\) verschiedene Größen \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots \varepsilon_m\) vom absoluten Betrage 1 so bestimmen, daß
\[a_\lambda = r_1 \varepsilon_1^\lambda + r_2 \varepsilon_2^\lambda + \cdots + r_m \varepsilon_m^\lambda\]
wird. Die \(m\) \emph{Tensoren} \(r_\mu\) sind durch diese Bedingungen vollständig bestimmt, und, falls \(n\) derselben von Null verschieden sind, etwa \(r_1, \cdots r_n\), so sind es auch die entsprechenden \emph{Versoren} \(\varepsilon_1, \cdots \varepsilon_n\).

Ist \(a_{-\lambda}\) die zu \(a_\lambda\) konjugiert komplexe Größe und ist \(a_0\) die größte Wurzel der Gleichung
\[A_m = |a_{\nu-\mu}| = 0 \qquad (\mu, \nu = 0, 1, \cdots m),\]
so ist \(n\) der Rang dieser Determinante und auch dadurch bestimmt, daß
\[A_n = |a_{\lambda-\varkappa}| \qquad (\varkappa, \lambda = 0, 1, \cdots n)\]
verschwindet, während
\[A = A_{n-1} = |a_{\beta-\alpha}| \qquad (\alpha, \beta = 0, 1, \cdots n-1)\]
von Null verschieden ist. Die \(n\) Versoren \(\varepsilon_1, \cdots \varepsilon_n\) sind die Wurzeln der Gleichung
\[F(x) = |a_{\beta-\alpha} x - a_{\beta-\alpha+1}| = 0.\]
Es ist also zu zeigen, daß unter den gemachten Voraussetzungen erstens diese \(n\) Wurzeln alle untereinander verschieden sind, zweitens jede den absoluten Betrag 1 hat, und drittens die Versoren\Sic{f652} \(r_1, \cdots r_n\), die durch die \(n\) Gleichungen
\[a_\lambda = r_1 \varepsilon_1^\lambda + \cdots + r_n \varepsilon_n^\lambda \qquad (\lambda = 1, 2, \cdots n)\]
vollständig bestimmt sind, reell, positiv und von Null verschieden sind. Das letztere schließe ich aus der Auflösungsformel
\[\frac{A}{r_\varkappa} = - \begin{vmatrix} a_0 & \cdots & a_{n-1} & 1 \\ \dots & \dots & \dots & \dots \\ a_{-n+1} & \cdots & a_0 & \varepsilon_\varkappa^{-n+1} \\ 1 & \cdots & \varepsilon_\varkappa^{n-1} & 0 \end{vmatrix}.\]

\NFolio{F78}{17}Für die drei Behauptungen, die in diesem Satz des Hrn. \textsc{Carathéodory} ausgesprochen sind, hat Hr. \textsc{Schur} in der vorausgehenden Arbeit einen rein algebraischen Beweis gegeben, der auf den Eigenschaften der linearen Substitutionen beruht, die eine positive \textsc{Hermite}sche Form \(\varphi\) in sich selbst transformieren.

Ich habe bemerkt, daß man den Satz fast unmittelbar aus einer Identität ablesen kann, die \textsc{Kronecker} am Ende seiner Arbeit \emph{Zur Theorie der Elimination einer Variabeln aus zwei algebraischen Gleichungen, Sitzungsber. 1881}, abgeleitet hat,
\[F_n(x) F_{n-1}(y) - F_n(y) F_{n-1}(x) = C(x-y) H_n(x, y),\]
wo
\[C = |a_{\alpha+\beta}|, \quad F_n(x) = |a_{\alpha+\beta} x - a_{\alpha+\beta+1}| \qquad (\alpha, \beta = 0, 1, \cdots n-1)\]
oder
\[F_n(x) = \begin{vmatrix} a_0 & a_1 & \cdots & a_n \\ \dots & \dots & \dots & \dots \\ a_{n-1} & a_n & \cdots & a_{2n-1} \\ 1 & x & \cdots & x^n \end{vmatrix}, \quad H_n(x, y) = - \begin{vmatrix} a_0 & \cdots & a_{n-1} & 1 \\ \dots & \dots & \dots & \dots \\ a_{n-1} & \cdots & a_{2n-1} & y^{n-1} \\ 1 & \cdots & x^{n-1} & 0 \end{vmatrix}\text{\Sic{f653}}\]
ist.

Hr. \textsc{Schur} benutzt ausschließlich die positive Form \(\varphi\), in welche die Form
\[\psi = r_1 \bar{y}_1 y_1 + \cdots + r_n \bar{y}_n y_n\]
durch die Substitution
\[y_\nu = x_0 + \varepsilon_\nu x_1 + \cdots + \varepsilon_\nu^{n-1} x_{n-1}\]
transformiert wird und wahrt dadurch seiner Entwicklung den Vorzug einer großen Geschlossenheit und Durchsichtigkeit. Ich aber bediene mich mehr der (zur reziproken von \(\varphi\) konjugierten) Form \(\Phi : A\), welche durch die transponierte Substitution
\[x_\alpha = \varepsilon_1^\alpha y_1 + \cdots + \varepsilon_n^\alpha y_n\]
in die zu \(\psi\) reziproke Form
\[\Psi = \frac{1}{r_1} \bar{y}_1 y_1 + \cdots + \frac{1}{r_n} \bar{y}_n y_n\]
übergeht.

\Head{\SecMark{F78-s1}{§ 1}§ 1.}
Ersetzt man in der Formel von \textsc{Kronecker} jedes \(a_\lambda\) durch \(a_{\lambda-n+1}\), so geht sie über in
\[F(x) G(y) - F(y) G(x) = A(x-y) H(x, y). \tag{1.}\]
Hier ist, wenn man die \(n\) ersten Zeilen in der umgekehrten Reihenfolge schreibt,\NFolio{F78}{18}
\[A = |a_{\beta-\alpha}|, \quad F(x) = |a_{\beta-\alpha} x - a_{\beta-\alpha+1}| \qquad (\alpha, \beta = 0, 1, \cdots n-1) \tag{2.}\]
oder
\[F(x) = \begin{vmatrix} a_0 & a_1 & \cdots & a_{n-1} & a_n \\ a_{-1} & a_0 & \cdots & a_{n-2} & a_{n-1} \\ \dots & \dots & \dots & \dots & \dots \\ a_{-n+1} & a_{-n+2} & \cdots & a_0 & a_1 \\ 1 & x & \cdots & x^{n-1} & x^n \end{vmatrix} \tag{3.}\]
und
\[H(x, y) = - \begin{vmatrix} a_0 & \cdots & a_{n-1} & y^{n-1} \\ \dots & \dots & \dots & \dots \\ a_{-n+1} & \cdots & a_0 & 1 \\ 1 & \cdots & x^{n-1} & 0 \end{vmatrix}. \tag{4.}\]
In dieser Funktion \(H(x, y)\) ist \(G(x)\) der Koeffizient von \(y^{n-1}\), d. h. des letzten Elementes der ersten Zeile.

Zum besseren Verständnis der folgenden Entwicklung wiederhole ich den Beweis von \textsc{Kronecker} für die in dieser Gestalt geschriebene Identität. Die darin vorkommenden Größen \(x,\penalty300  y,\penalty300  a_0,\penalty300  a_1,\penalty300  \cdots a_n,\penalty300  a_{-1},\penalty300  \cdots a_{-n+1}\) betrachte ich als unabhängige Variable. Dann bestimme ich \(a_{-n}\) so, daß die Determinante \((n+1)\)ten Grades
\[A_n = |a_{\lambda-\varkappa}| \qquad (\varkappa, \lambda = 0, 1, \cdots n) \tag{5.}\]
verschwindet. Ist nun
\[F(x) = \sum b_\lambda x^\lambda,\]
so ist \(b_n = A\) und
\[\sum\limits_{\lambda} a_{\lambda-\varkappa} b_\lambda = 0 \qquad (\varkappa = 0, 1, \cdots n-1, n). \tag{6.}\]

Addiert man in der Determinante
\[A y H(x, y) = - \begin{vmatrix} a_0 b_n & \cdots & a_{n-1} b_n & y^n b_n \\ a_{-1} & \cdots & a_{n-2} & y^{n-1} \\ \dots & \dots & \dots & \dots \\ a_{-n+1} & \cdots & a_0 & y \\ 1 & \cdots & x^{n-1} & 0 \end{vmatrix}\]
zu den Elementen der ersten Zeile die der zweiten, mit \(b_{n-1}\) multipliziert, \(\cdots\), die der \(n\)ten, mit \(b_1\) multipliziert, so erhält man
\[- \begin{vmatrix} -a_{-n} b_0 & \cdots & -a_{-1} b_0 & F(y) - b_0 \\ a_{-1} & \cdots & a_{n-2} & y^{n-1} \\ \dots & \dots & \dots & \dots \\ a_{-n+1} & \cdots & a_0 & y \\ 1 & \cdots & x^{n-1} & 0 \end{vmatrix}.\] \NFolio{F78}{19}Darin ist das letzte Element der ersten Zeile mit \(G(x)\) multipliziert. Daher ist, wenn \(A_n = 0\) ist,
\[A y H(x, y) = F(y) G(x) + (-1)^n b_0 H_{-1}(x, y),\]
wo
\[H_{-1}(x, y) = - \begin{vmatrix} a_{-1} & \cdots & a_{n-2} & y^{n-1} \\ \dots & \dots & \dots & \dots \\ a_{-n+1} & \cdots & a_0 & y \\ a_{-n} & \cdots & a_{-1} & 1 \\ 1 & \cdots & x^{n-1} & 0 \end{vmatrix}\]
aus \(H(x, y)\) hervorgeht, indem man jedes \(a_\lambda\) durch \(a_{\lambda-1}\) ersetzt.

Nun ist \(H(x,\penalty300  y) = H(y,\penalty300  x)\) symmetrisch, und folglich auch \(H_{-1}(x, y)\). Um dies zu erkennen, braucht man nur die ersten \(n\) Zeilen in der umgekehrten Reihenfolge zu schreiben oder \(H\) auf die Form\FA{q-F78-1-7}
\[H(x, y) = |a_{\beta-\alpha}(x+y) - a_{\beta-\alpha+1} - a_{\beta-\alpha-1} x y| \qquad (\alpha, \beta = 0, 1, \cdots n-2) \tag{7.}\]
zu bringen. Folglich ist
\[A y H(x, y) - F(y) G(x) = A x H(x, y) - F(x) G(y),\]
und zwar identisch, weil hier \(a_{-n}\) nicht vorkommt.

Ein \Sperr{zweiter} Beweis geht aus von der Matrix
\[\begin{array}{ccccccc} (0) & & & & (1) & (2) & (3) \\ a_{-1} & a_0 & \cdots & a_{n-2} & a_{n-1} & y^{n-1} & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{-n} & a_{-n+1} & \cdots & a_{-1} & a_0 & 1 & 0 \\ 1 & x & \cdots & x^{n-1} & x^n & 0 & 1 \end{array}\]
von \(n+1\) Zeilen und \(n+3\) Spalten. Von den Spalten sind 4 mit \(0,\penalty300  1,\penalty300  2,\penalty300  3\) bezeichnet. Nimmt man zu den übrigen \(n-1\) Spalten zwei davon hinzu, etwa \(0\) und \(1\), so möge die Determinante \((n+1)\)ten Grades aus diesen \(n+1\) Spalten mit \(D_{01}\) bezeichnet werden. Dann ist
\[\begin{array}{lll} D_{01} = F_{-1}(x), & D_{02} = -H_{-1}(x, y), & D_{03} = A_{-1}, \\ D_{23} = G(y), & D_{13} = A, & D_{12} = -x H(x, y). \end{array}\]
Nun ist bekanntlich
\[D_{01} D_{23} + D_{02} D_{31} + D_{03} D_{12} = 0,\]
und mithin ist identisch
\[F_{-1}(x) G(y) + A H_{-1}(x, y) - A_{-1} x H(x, y) = 0.\]
In der verschwindenden Determinante \((n+1)\)ten Grades
\[A_n = \begin{vmatrix} a_0 & a_1 & \cdots & a_{n-1} & a_n \\ a_{-1} & a_0 & \cdots & a_{n-2} & a_{n-1} \\ \dots & \dots & \dots & \dots & \dots \\ a_{-n+1} & a_{-n+2} & \cdots & a_0 & a_1 \\ a_{-n} & a_{-n+1} & \cdots & a_{-1} & a_0 \end{vmatrix}\] \NFolio{F78}{20}verhalten sich die Determinanten \(n\)ten Grades aus den ersten \(n\) Zeilen wie die entsprechenden aus den letzten \(n\) Zeilen. Daher ist
\[F(x) : A_1 : A = F_{-1}(x) : A : A_{-1},\]
wo \(A_1 = (-1)^n b_0\) aus \(A\) hervorgeht, indem man jedes \(a_\lambda\) durch \(a_{\lambda+1}\) ersetzt. Mithin ist
\[F(x)\, G(y) + A_1 H_{-1}(x, y) - A x H(x, y) = 0.\]
Einen dritten Beweis, worin die Hilfsgrößen \(a_{-n}\) und \(b_\lambda\) nicht benutzt sind, habe ich in meiner Arbeit \emph{\Go{de-F42}{Über das Trägheitsgesetz der quadratischen Formen}, Sitzungsber.} 1894, \Go{de-F43-s11}{§ 11} gegeben, einen vierten werde ich in § 6\Sic{f654} entwickeln.

\Head{\SecMark{F78-s2}{§ 2}§ 2.}
Seien \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) gegebene Größen, und sei \(a_{-\lambda}\) die zu \(a_\lambda\) konjugiert komplexe Größe. Dann kann man, und nur in einer Weise, \(a_0\) so bestimmen, daß die Determinante \((n+1)\)ten Grades
\[A_n = |a_{\lambda-\varkappa}| \qquad (\varkappa, \lambda = 0, 1, \cdots n) \tag{1.}\]
verschwindet, und daß die \textsc{Hermite}sche Form\FA{q-F78-2-2}
\[\sum a_{\lambda-\varkappa} \bar{x}_\varkappa x_\lambda \tag{2.}\]
keine negativen Werte annimmt. Diese Größe \(a_0\) ist reell und positiv (\textsc{Schur} \Go{de-F78-s1}{§ 1}).

Ich mache nun zunächst die Voraussetzung, daß die Determinante \(n\)ten Grades\FA{q-F78-2-3}
\[A = A_{n-1} = |a_{\beta-\alpha}| \qquad (\alpha, \beta = 0, 1, \cdots n-1) \tag{3.}\]
von Null verschieden ist. Dann gilt bei Anwendung der obigen Bezeichnungen der Satz:

\emph{Jede Wurzel der Gleichung \(F(x) = 0\) hat den absoluten Betrag \(1\).}

Nach \Go{de-q-F78-2-3}{(3.)} sind durch die \(n\) ersten der \(n+1\) linearen Gleichungen
\[\sum\limits_{\lambda} a_{\lambda-\varkappa} b_\lambda = 0 \qquad (\varkappa = 0, 1, \cdots n) \tag{4.}\]
die Verhältnisse der \(n+1\) Größen \(b_0,\penalty300  b_1,\penalty300  \cdots b_n\) vollständig bestimmt, und \(b_n\) ist von Null verschieden. Wegen \(A_n = 0\) genügen diese Größen auch der letzten Gleichung.

Ist \(c_{n-\lambda}\) die zu \(b_\lambda\) konjugiert komplexe Größe, so folgt daraus
\[\sum\limits_{\lambda} a_{\varkappa-\lambda} c_{n-\lambda} = 0,\]
oder wenn man \(\varkappa\) und \(\lambda\) durch \(n-\varkappa\) und \(n-\lambda\) ersetzt,
\[\sum\limits_{\lambda} a_{\lambda-\varkappa} c_\lambda = 0.\] \NFolio{F78}{21}Demnach ist
\[b_0 : b_1 : \cdots : b_n = c_0 : c_1 : \cdots : c_n,\]
und weil \(b_n\) von Null verschieden ist, so ist es auch \(c_0\) und mithin auch \(b_0\). Daher sind die \(n\) Wurzeln der Gleichung \(n\)ten Grades \(F(x) = 0\) oder
\[\sum b_\lambda x^\lambda = 0\]
alle von Null verschieden, und wenn \(\bar{x} = \frac{1}{y}\) die zu \(x\) konjugiert komplexe Größe ist, so ist
\[\sum c_{n-\lambda} y^{-\lambda} = 0, \quad \sum b_{n-\lambda} y^{n-\lambda} = 0, \quad \sum b_\lambda y^\lambda = 0.\]
Da die \textsc{Hermite}sche Form\FA{q-F78-2-5}
\[\varphi = \sum a_{\beta-\alpha} \bar{x}_\alpha x_\beta \qquad (\alpha, \beta = 0, 1, \cdots n-1) \tag{5.}\]
positiv ist, so ist es auch die (zur adjungierten konjugierte) Form
\[\Phi = - \begin{vmatrix} a_0 & \cdots & a_{n-1} & \bar{x}_0 \\ \dots & \dots & \dots & \dots \\ a_{-n+1} & \cdots & a_0 & \bar{x}_{n-1} \\ x_0 & \cdots & x_{n-1} & 0 \end{vmatrix}, \tag{6.}\]
folglich hat die Determinante
\[y^{-n+1} H(x, y) = - \begin{vmatrix} a_0 & \cdots & a_{n-1} & 1 \\ \dots & \dots & \dots & \dots \\ a_{-n+1} & \cdots & a_0 & y^{-n+1} \\ 1 & \cdots & x^{n-1} & 0 \end{vmatrix}\]
einen positiven Wert, und demnach ist \(H(x, y)\) von Null verschieden. Da ferner \(F(x) = F(y) = 0\) ist, so folgt aus der Gleichung\FA{q-F78-2-7}
\[F(x)\, G(y) - F(y)\, G(x) = A(x-y)\, H(x, y), \tag{7.}\]
daß \(x = y\) ist. Daher ist
\[\bar{x} = \frac{1}{y} = \frac{1}{x}, \quad x\bar{x} = 1.\]
Ist also \(\varepsilon\) eine Wurzel der Gleichung \(F(x) = 0\), so ist \(\varepsilon^{-1}\) die zu \(\varepsilon\) konjugiert komplexe Größe, und folglich ist\FA{q-F78-2-8}
\[\varepsilon^{-n+1} H(\varepsilon, \varepsilon) = - \begin{vmatrix} a_0 & \cdots & a_{n-1} & 1 \\ \dots & \dots & \dots & \dots \\ a_{-n+1} & \cdots & a_0 & \varepsilon^{-n+1} \\ 1 & \cdots & \varepsilon^{n-1} & 0 \end{vmatrix} \tag{8.}\]
positiv und von Null verschieden.

Setzt man in der Gleichung \Go{de-q-F78-2-7}{(7.)}, worin \(x\) und \(y\) unbestimmte Größen bedeuten, \(y = \varepsilon\), so erhält man
\[F(x)\, G(\varepsilon) = A(x-\varepsilon)\, H(x, \varepsilon). \tag{9.}\] \NFolio{F78}{22}Die Funktion \(H(x, \varepsilon)\) verschwindet nicht für \(x = \varepsilon\), ist also nicht durch \(x-\varepsilon\) teilbar. Daher ist \(\varepsilon\) eine einfache Wurzel der Gleichung \(F(x) = 0\).

\emph{Die \(n\) Wurzeln der Gleichung \(F(x) = 0\) sind alle untereinander verschieden.}

Werden sie mit \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots \varepsilon_n\) bezeichnet, so sind die \(n\) Größen \(r_1,\penalty300  r_2,\penalty300  \cdots r_n\) durch die \(n\) linearen Gleichungen\FA{q-F78-2-10}
\[a_\lambda = r_1 \varepsilon_1^\lambda + r_2 \varepsilon_2^\lambda + \cdots + r_n \varepsilon_n^\lambda \qquad (\lambda = 1, 2, \cdots n) \tag{10.}\]
vollständig bestimmt, und weil
\[\sum\limits_{\lambda} b_\lambda \varepsilon_\varkappa^\lambda = 0, \quad \sum\limits_{\lambda} b_\lambda a_\lambda = 0\]
ist, und \(b_0\) von Null verschieden ist, so gilt die Gleichung \Go{de-q-F78-2-10}{(10.)} auch für \(\lambda = 0\). Ist also \(H(x, \varepsilon_\varkappa) = \sum h_\alpha x^\alpha\), so ist
\[\sum h_\alpha a_\alpha = r_1 H(\varepsilon_1, \varepsilon_\varkappa) + \cdots + r_n H(\varepsilon_n, \varepsilon_\varkappa) = r_\varkappa H(\varepsilon_\varkappa, \varepsilon_\varkappa),\]
weil nach \Go{de-q-F78-2-7}{(7.)}, falls \(\varkappa\) von \(\lambda\) verschieden ist, \(H(\varepsilon_\varkappa, \varepsilon_\lambda) = 0\) ist.

Nun ist aber
\[\sum h_\alpha a_\alpha = - \begin{vmatrix} a_0 & \cdots & a_{n-1} & \varepsilon_\varkappa^{n-1} \\ \dots & \dots & \dots & \dots \\ a_{-n+1} & \cdots & a_0 & 1 \\ a_0 & \cdots & a_{n-1} & 0 \end{vmatrix} = A \varepsilon_\varkappa^{n-1},\]
wie man erkennt, indem man die Elemente der ersten Zeile von denen der letzten abzieht. Folglich ist
\[r_\varkappa = \frac{A \varepsilon_\varkappa^{n-1}}{H(\varepsilon_\varkappa, \varepsilon_\varkappa)}. \tag{11.}\]
Nach \Go{de-q-F78-2-8}{(8.)} ist daher \(r_\varkappa\) reell und positiv, und demnach gilt die Gleichung \Go{de-q-F78-2-10}{(10.)} auch für \(\lambda = -1, \cdots -n\).

Oben ist von der Annahme, daß \Go{de-q-F78-2-2}{(2.)} eine nicht negative Form ist, kein Gebrauch gemacht, es ist nur benutzt, daß \Go{de-q-F78-2-5}{(5.)} eine positive Form ist, und daß die Determinante \(A_n\) von \Go{de-q-F78-2-2}{(2.)} verschwindet. Jene Annahme folgt aber aus diesen beiden Voraussetzungen. Denn wählt man die Größen \(b_\lambda\) so, daß \(b_n = -1\) wird, so zeigt eine leichte Rechnung, daß
\[\sum\limits_{\varkappa, \lambda} a_{\lambda-\varkappa} \bar{x}_\varkappa x_\lambda = \sum\limits_{\alpha, \beta} a_{\beta-\alpha} (\bar{x}_\alpha + \bar{b}_\alpha \bar{x}_n)(x_\beta + b_\beta x_n)\]
ist.

\Head{\SecMark{F78-s3}{§ 3}§ 3.}
Eine nicht negative Form, deren Determinante von Null verschieden ist, ist positiv. Umgekehrt ist in einer positiven Form nicht nur die Determinante, sondern auch jede ihrer Hauptunterdeterminanten \NFolio{F78}{23}positiv \((> 0)\). Wenn daher eine Hauptunterdeterminante \(C\) von \(A_m\) verschwindet, so verschwindet auch jede Hauptunterdeterminante \(B\), die \(C\) enthält. Denn sonst wäre \(B\) die Determinante einer positiven Form, und als Hauptunterdeterminante von \(B\) wäre \(C > 0\). Ist also
\[A_k = \begin{vmatrix} a_0 & \cdots & a_k \\ \dots & \dots & \dots \\ a_{-k} & \cdots & a_0 \end{vmatrix},\]
so ist in der Reihe der Determinanten \(A_0,\penalty300  A_1,\penalty300  \cdots A_m\), deren letzte Null ist, eine gewisse Anzahl \(n\) der ersten von Null verschieden, während alle folgenden verschwinden. Den Fall \(n = 0\), wo die Größen \(a_\mu\) sämtlich Null sind, schließe ich aus. Insbesondere ist \(A_n = 0\) und \(A_{n-1}\) die Determinante einer positiven Form.

Dann will ich, und zwar nur aus Determinantenrelationen, zeigen, daß \(n\) der \emph{Rang} der Determinante \(A_m\) ist. Dazu genügt es, nach einem Satze von \textsc{Kronecker} nachzuweisen, daß die Überdeterminanten \((n+1)\)ten Grades von \(A_{n-1}\)
\[D_{rs} = \begin{vmatrix} a_0 & \cdots & a_{n-1} & a_r \\ \dots & \dots & \dots & \dots \\ a_{-n+1} & \cdots & a_0 & a_{r-n+1} \\ a_{-s} & & a_{-s+n-1} & a_{r-s} \end{vmatrix}\]
sämtlich verschwinden. Ich zeige dies zunächst für die Determinanten \(D_{rr} = D_r\). Nach Voraussetzung ist \(D_n = A_n = 0\). Bei dem Beweise dafür, daß \(D_r = 0\) ist, kann ich daher die Gleichung \(D_{r-1} = 0\) schon als bewiesen ansehen. Nun verschwindet die Determinante
\[\begin{vmatrix} a_0 & a_1 & \cdots & a_n & a_r \\ a_{-1} & a_0 & \cdots & a_{n-1} & a_{r-1} \\ \dots & \dots & \dots & \dots & \dots \\ a_{-n} & a_{-n+1} & \cdots & a_0 & a_{r-n} \\ a_{-r} & a_{-r+1} & \cdots & a_{-r+n} & a_0 \end{vmatrix}\]
als Überdeterminante von \(D_n\). Den 4 in den Ecken stehenden Elementen seien komplementär die Determinanten \((n+1)\)ten Grades
\[\begin{array}{cc} D_{r-1} & B \\ C & D_n \end{array}.\]
Dann ist \(D_{r-1} = 0\), \(D_n = 0\), \(D_{r-1} D_n - BC = 0\), \(BC = 0\), und folglich, weil \(B\) und \(C\) konjugiert komplex sind, \(B = C = 0\). Die Determinante \(n\)ten Grades \(A_{n-1}\), die nach Streichung der ersten und der letzten Zeile und Spalte übrigbleibt, ist von Null verschieden, ihre 4 Überdeterminanten \((n+1)\)ten Grades verschwinden. Daher verschwinden alle Unterdeterminanten \((n+1)\)ten Grades, und mithin ist \(D_r = 0\).

\NFolio{F78}{24}Die Determinante \((n+2)\)ten Grades
\[\begin{vmatrix} a_0 & \cdots & a_{n-1} & a_r & a_s \\ \cdot & \cdots & \cdot & \cdot & \cdot \\ a_{-n+1} & \cdots & a_0 & a_{r-n+1} & a_{s-n+1} \\ a_{-r} & \cdots & a_{-r+n-1} & a_0 & a_{s-r} \\ a_{-s} & \cdots & a_{-s+n-1} & a_{r-s} & a_0 \end{vmatrix}\]
verschwindet als Überdeterminante von \(D_r\). Den 4 letzten Elementen
\[\begin{array}{cc} a_0 & a_{s-r} \\ a_{r-s} & a_0 \end{array}\]
sind komplementär die Unterdeterminanten
\[\begin{array}{cc} D_s & -D_{rs} \\ -D_{sr} & D_r. \end{array}\]
Daher ist \(D_s D_r - D_{r,s} D_{s,r} = 0\) und folglich \(D_{r,s} = 0\).

Daß \(n\) der Rang von \(A_m\) ist, kann man auch so einsehen: Aus \(D_n = 0\) ergibt sich, wie eben, daß auch \(D_{r,n} = 0\) ist. Setzt man der Reihe nach \(r = n+1,\penalty300  n+2,\penalty300  \cdots\), so findet man aus dieser Gleichung \(a_{n+1},\penalty300  a_{n+2},\penalty300  \cdots\) Wenn nämlich diese Größen schon bis \(a_{r-1}\) bestimmt sind, so ist \(D_{rn} = 0\) eine lineare Gleichung für \(a_r\), worin der Koeffizient \(Q\) von \(a_r\) nicht Null ist. Denn sind in der Determinante \(A_n = 0\) den 4 in den Ecken stehenden Elementen die Unterdeterminanten
\[\begin{array}{cc} A_{n-1} & Q \\ R & A_{n-1} \end{array}\]
komplementär, so ist \(QR = A_{n-1}^2\), und mithin ist \(Q\) von Null verschieden.

Da \(A_{n-1}\) die Determinante einer positiven Form und \(A_n = 0\) ist, so kann man nach \Go{de-F78-s2}{§ 2} \(n\) positive Tensoren \(r_1,\penalty300  r_2,\penalty300  \cdots r_n\) und \(n\) verschiedene Versoren \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots \varepsilon_n\) so bestimmen, daß für \(\lambda = 0,\penalty300  1,\penalty300  \cdots n\)
\[a_\lambda = r_1 \varepsilon_1^\lambda + \cdots + r_n \varepsilon_n^\lambda\]
wird. Setzt man dann für \(\lambda = 0,\penalty300  1,\penalty300  \cdots m,\penalty300  -1,\penalty300  \cdots -m\)
\[b_\lambda = r_1 \varepsilon_1^\lambda + \cdots + r_n \varepsilon_n^\lambda,\]
so hat die Matrix
\[b_{\lambda-\varkappa} \qquad (\varkappa, \lambda = 0, 1, \cdots m)\]
den Rang \(n\), und daher verschwinden die Determinanten \((\mathrm{n}+1)\)ten Grades, die den Determinanten \(D_{rn}\) aus den Elementen \(a_{\lambda-\varkappa}\) analog sind. Da aber \(b_0 = a_0,\penalty300  b_1 = a_1,\penalty300  \cdots b_n = a_n\) ist, so ist auch \(b_{n+1} = a_{n+1}, \cdots b_m = a_m\). Mithin ist \(n\) der Rang der Matrix \(A_m\). Damit ist zugleich der \textsc{Carathéodory}sche Satz auch für den Fall \(m > n+1\) bewiesen.

\NFolio{F78}{25}Endlich läßt sich nach Hrn. \textsc{Schur} (\Go{de-F78-s4}{§ 4}) das erhaltene Ergebnis auch so aussprechen: Wenn die größte Wurzel \(a_0\) der Gleichung \(A_m = 0\) dieselbe ist wie die der Gleichung \(A_n = 0\), so gilt die Relation \Go{de-q-F78-2-10}{(10.)} \Go{de-F78-s2}{§ 2} auch für \(\lambda = n+1,\penalty300  n+2,\penalty300  \cdots m\).

\Head{\SecMark{F78-s4}{§ 4}§ 4.}
Hr. \textsc{Ernst Fischer} hat in seiner Arbeit \emph{Über das \textsc{Carathéodory}sche Problem, Potenzreihen mit positivem reellen Teil, betreffend Rend. del Circ. Mat. di Palermo, tom. 32}, für den hier behandelten Satz einen Beweis entwickelt, worin er von einer reellen positiven rekurrierenden Form ausgeht, die sich als \textsc{Hermite}sche Form betrachtet, in \(\varphi\) transformieren läßt. Er hat es aber (S. 254) als wünschenswert hingestellt, analoge Untersuchungen für die Form \(\varphi\) selbst anzustellen. Dies will ich hier auf einem möglichst elementaren Wege ausführen, ohne die Ergebnisse der Theorie der Formenscharen zu benutzen.

In der Determinante
\[F(x) = | a_{\beta-\alpha} x - a_{\beta-\alpha+1} | \qquad (\alpha, \beta = 0, 1 \cdots n-1) \tag{1.}\]
sei \(F_{\alpha\beta}(x)\) die dem Elemente \(a_{\beta-\alpha} x - a_{\beta-\alpha+1}\) komplementäre Unterdeterminante. Dann ist
\[F'(x) = \sum\limits_{\alpha,\beta} a_{\beta-\alpha} F_{\alpha\beta}(x). \tag{2.}\]

Ferner ist
\[\sum a_\beta F_{0\beta}(x) = \begin{vmatrix} a_0 & a_1 & \cdots & a_{n-1} \\ a_{-1} x - a_0 & a_0 x - a_1 & \cdots & a_{n-2} x - a_{n-1} \\ a_{-2} x - a_{-1} & a_{-1} x - a_0 & \cdots & a_{n-3} x - a_{n-2} \\ \cdot & \cdot & \cdots & \cdot \end{vmatrix}.\]

Addiert man hier die Elemente der ersten Zeile zu denen der zweiten, dann die der zweiten Zeile nach Absonderung des Faktors \(x\), zu denen der dritten usw., so erhält man\FA{q-F78-4-3}
\[\sum a_\beta F_{0\beta}(x) = A x^{n-1}. \tag{3.}\]

Ist nun \(F(\varepsilon) = 0\), so kann man \(x_0,\penalty300  x_1,\penalty300  \cdots x_{n-1}\) so bestimmen, daß\FA{q-F78-4-4}
\[\sum\limits_{\beta} (a_{\beta-\alpha} \varepsilon - a_{\beta-\alpha+1}) x_\beta = 0 \qquad (\alpha = 0, 1, \cdots n-1) \tag{4.}\]
wird. Vertauscht man \(\alpha\) mit \(\beta\) und \(i\) mit \(-i\), so erhält man\FA{q-F78-4-5}
\[\sum\limits_{\alpha} (a_{\beta-\alpha} \bar{\varepsilon} - a_{\beta-\alpha-1}) \bar{x}_\alpha = 0. \tag{5.}\]
Nun sei, wie in \Go{de-F78-s1}{§ 1}
\[\sum\limits_{\beta} a_{\beta-\varkappa} b_\beta = -a_{n-\varkappa} b_n \qquad (\varkappa = 0, 1, \cdots n-1, n).\]

\NFolio{F78}{26}Multipliziert man dann \Go{de-q-F78-4-5}{(5.)} mit \(b_\beta\) und summiert nach \(\beta\) von \(0\) bis \(n-1\), so erkennt man, da \(b_n = A\) nicht verschwindet, daß diese Relation auch für \(\beta = n\) gilt. Ersetzt man \(\beta\) durch \(\beta+1\), so ist also\FA{q-F78-4-6}
\[\sum\limits_{\alpha} (a_{\beta-\alpha+1} \bar{\varepsilon} - a_{\beta-\alpha}) \bar{x}_\alpha = 0 \qquad (\beta = 0, 1, \cdots n-1). \tag{6.}\]

Multipliziert\Sic{f655} \Go{de-q-F78-4-6}{(6.)} mit \(x_\beta\) und summiert nach \(\beta\), multipliziert man \Go{de-q-F78-4-4}{(4.)} mit \(\bar{x}_\alpha\) und summiert nach \(\alpha\), so erhält man
\[\sum\limits_{\alpha,\beta} a_{\beta-\alpha} \bar{x}_\alpha x_\beta = \bar{\varepsilon} \sum a_{\beta-\alpha+1} \bar{x}_\alpha x_\beta = \bar{\varepsilon} \varepsilon \sum a_{\beta-\alpha} \bar{x}_\alpha x_\beta,\]
und mithin \(\bar{\varepsilon} \varepsilon = 1\). Nach \Go{de-q-F78-4-6}{(6.)} ist daher\FA{q-F78-4-7}
\[\sum\limits_{\alpha} (a_{\beta-\alpha} \varepsilon - a_{\beta-\alpha+1}) \bar{x}_\alpha = 0. \tag{7.}\]

Die \(n^2\) Größen \(F_{\alpha\beta}(\varepsilon)\) können nach \Go{de-q-F78-4-3}{(3.)} nicht alle Null sein und sind also nach \Go{de-q-F78-4-4}{(4.)} und \Go{de-q-F78-4-7}{(7.)} den Produkten \(\bar{x}_\alpha x_\beta\) proportional. Da nun \(\sum\limits_{\alpha,\beta} a_{\beta-\alpha} \bar{x}_\alpha x_\beta\) positiv ist, so kann \(\sum a_{\beta-\alpha} F_{\alpha\beta}(\varepsilon) = F'(\varepsilon)\) nicht verschwinden, und folglich sind die \(n\) Wurzeln \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots \varepsilon_n\) der Gleichung \(F(x) = 0\) alle untereinander verschieden.

Durch die umkehrbare Substitution
\[y_\lambda = \sum\limits_{\beta} \varepsilon_\lambda^\beta x_\beta\]
und die konjugiert komplexe geht \(\varphi\) in eine ganz bestimmte positive \textsc{Hermite}sche Form \(\sum r_{\varkappa\lambda} \bar{y}_\varkappa y_\lambda\) über. Darin sind die Koeffizienten \(r_{\varkappa\varkappa} = r_\varkappa\) reell und positiv.

Wie in \Go{de-F78-s2}{§ 2} ergibt sich die Formel
\[\sum\limits_{\beta} b_\beta \varepsilon_\lambda^\beta = -b_n \varepsilon_\lambda^n.\]

Folglich gilt die Gleichung\FA{q-F78-4-8}
\[a_{\beta-\alpha} = \sum\limits_{\varkappa,\lambda} r_{\varkappa\lambda} \varepsilon_\varkappa^{-\alpha} \varepsilon_\lambda^\beta \qquad (\alpha, \beta = 0, 1, \cdots n-1) \tag{8.}\]
auch für \(\beta = n\) (und \(\alpha = 0,\penalty300  1,\penalty300  \cdots n-1\)). Aus den konjugiert komplexen Gleichungen folgt, daß sie auch für \(\alpha = n\) (und \(\beta = 0,\penalty300  1,\penalty300  \cdots n-1,\penalty300  n\)) gilt. In jeder der \(n^2\) Gleichungen \Go{de-q-F78-4-8}{(8.)}, auch in denen, wo \(\alpha\) oder \(\beta\) gleich \(n-1\) ist, kann man daher \(\alpha\) und \(\beta\) durch \(\alpha+1\) und \(\beta+1\) ersetzen, und erhält so
\[a_{\beta-\alpha} = \sum\limits_{\varkappa,\lambda} s_{\varkappa\lambda} \varepsilon_\varkappa^{-\alpha} \varepsilon_\lambda^\beta,\]
wo
\[s_{\varkappa\lambda} = \varepsilon_\varkappa^{-1} \varepsilon_\lambda r_{\varkappa\lambda}\] \NFolio{F78}{27}ist. Da aber die \(n^2\) Größen \(r_{\varkappa\lambda}\) durch die \(n^2\) Gleichungen \Go{de-q-F78-4-8}{(8.)} völlig bestimmt sind, so ist \(s_{\varkappa\lambda} = r_{\varkappa\lambda}\) und mithin, falls \(\varkappa\) von \(\lambda\) verschieden ist, \(r_{\varkappa\lambda} = 0\). Demnach ist
\[a_{\beta-\alpha} = \sum\limits_{\varkappa} r_\varkappa \varepsilon_\varkappa^{\beta-\alpha} \qquad (\alpha, \beta = 0, 1, \cdots n-1, n). \tag{9.}\]

\Head{\SecMark{F78-s5}{§ 5}§ 5.}
In eine reelle rekurrierende Form läßt sich die \textsc{Hermite}sche Form \(\varphi\), wie Hr. \textsc{Fischer} gefunden hat, durch eine Substitution, die von den Koeffizienten von \(\varphi\) unabhängig ist, überführen: Seien \(p\) und \(q\) zwei Konstanten, \(\varepsilon\) eine Variable. Aus der Formel\FA{q-F78-5-1}
\[\sum x_\alpha \varepsilon^\alpha = \sum (p + \bar{p} \varepsilon)^{n-1-\beta} (q + \bar{q} \varepsilon)^\beta y_\beta \tag{1.}\]
erhält man durch Koeffizientenvergleichung für \(x_0,\penalty300  x_1,\penalty300  \cdots x_{n-1}\) lineare Funktionen von \(y_0,\penalty300  y_1,\penalty300  \cdots y_{n-1}\). Setzt man
\[\vartheta = \frac{q + \bar{q} \varepsilon}{p + \bar{p} \varepsilon}, \quad \varepsilon = \frac{p \vartheta - q}{\bar{q} - \bar{p} \vartheta}, \tag{2.}\]
so ergibt sich aus der Formel
\[(p \bar{q} - q \bar{p})^{n-1} \sum \vartheta^\beta y_\beta = \sum (\bar{q} - \bar{p} \vartheta)^{n-1-\alpha} (p \vartheta - q)^\alpha x_\alpha \tag{3.}\]
die umgekehrte Substitution, falls \(p \bar{q} - q \bar{p}\) nicht verschwindet, also \(p : q\) nicht reell ist. Alsdann ist
\[\begin{aligned} \varphi &= \sum a_{\beta-\alpha} \bar{x}_\alpha x_\beta = \sum\limits_{\varkappa} r_\varkappa (\sum\limits_{\alpha} \varepsilon_\varkappa^{-\alpha} \bar{x}_\alpha) (\sum\limits_{\beta} \varepsilon_\varkappa^\beta x_\beta) \\ &= \sum r_\varkappa (\bar{p} + p \bar{\varepsilon}_\varkappa)^{n-1-\alpha} (\bar{q} + q \varepsilon_\varkappa)^\alpha \bar{y}_\alpha (p + \bar{p} \varepsilon_\varkappa)^{n-1-\beta} (q + \bar{q} \varepsilon_\varkappa)^\beta y_\beta \\ &= \sum r_\varkappa \bar{\varepsilon}_\varkappa^{n-1} (p + \bar{p} \varepsilon_\varkappa)^{2n-2-\alpha-\beta} (q + \bar{q} \varepsilon_\varkappa)^{\alpha+\beta} \bar{y}_\alpha y_\beta, \end{aligned}\text{\Sic{f656}}\]
oder wenn man
\[c_\lambda = \sum\limits_{\varkappa} r_\varkappa \bar{\varepsilon}_\varkappa^{n-1} (p + \bar{p} \varepsilon_\varkappa)^{2n-2-\lambda} (q + \bar{q} \varepsilon_\varkappa)^\lambda \qquad (\lambda = 0, 1, \cdots 2n-2, 2n-1) \tag{4.}\]
setzt
\[\varphi = \sum a_{\beta-\alpha} \bar{x}_\alpha x_\beta = \sum c_{\alpha+\beta} \bar{y}_\alpha y_\beta. \tag{5.}\]

Hier ist \(c_\lambda = \bar{c}_\lambda\) reell, und, falls keine der Größen \(p + \bar{p} \varepsilon_\varkappa\) verschwindet,
\[c_\lambda x - c_{\lambda+1} = \sum\limits_{\varkappa} r_\varkappa \bar{\varepsilon}_\varkappa^n (p + \bar{p} \varepsilon_\varkappa)^{2n-2-\lambda} (q + \bar{q} \varepsilon_\varkappa)^\lambda \left( x - \frac{q + \bar{q} \varepsilon_\varkappa}{p + \bar{p} \varepsilon_\varkappa} \right).\text{\Sic{f657}}\]
Daher sind die Wurzeln der Gleichung
\[| c_{\alpha+\beta} x - c_{\alpha+\beta+1} | = 0 \tag{6.}\] \NFolio{F78}{28}die reellen Größen
\[\vartheta_\varkappa = \frac{q+\bar{q}\varepsilon_\varkappa}{p+\bar{p}\varepsilon_\varkappa}. \tag{7.}\]
Die Transformation \Go{de-q-F78-5-1}{(1.)} lautet für \(n = 2\)\FA{q-F78-5-8}
\[x_0 = py_0 + qy_1, \quad x_1 = \bar{p}y_0 + \bar{q}y_1 \tag{8.}\]
und für \(n = 3\)
\[\begin{array}{rcccccc} x_0 = & p^2 & y_0 + & pq & y_1 + & q^2 & y_2 \\ x_1 = & 2p\bar{p} & y_0 + & (p\bar{q}+q\bar{p}) & y_1 + & 2q\bar{q} & y_2 \\ x_2 = & \bar{p}^2 & y_0 + & \bar{p}\bar{q} & y_1 + & \bar{q}^2 & y_2 \end{array}\]
und ist allgemein nach der von Hrn. \textsc{Hurwitz} eingeführten Terminologie die \((n-1)\)te Potenztransformation von \Go{de-q-F78-5-8}{(8.)}. Sind \(y_0,\penalty300  y_1,\penalty300  \cdots y_{n-1}\) reell, so sind \(x_\alpha\) und \(x_{n-1-\alpha}\) konjugiert komplex (\textsc{Fischer}, \Go{de-F78-s7}{§ 7}).

\Head{\SecMark{F78-s6}{§ 6}§ 6.}
Der in \Go{de-F78-s4}{§ 4} gegebene Beweis fließt aus den Eigenschaften der Matrix \(Px-Q\), wo
\[P = (a_{\beta-\alpha}), \qquad Q = (a_{\beta-\alpha+1})\]
ist. An ihrer Stelle benutzt Hr. \textsc{Schur} die äquivalente Matrix
\[P^{-1}(Px-Q) = Ex-L.\]
Er hat entdeckt, daß die Substitution \(L = P^{-1}Q\) die positive Form \(P\) (oder \(\varphi\)) in sich transformiert,
\[\bar{L}'PL = P. \tag{1.}\]
Für diese Relation oder
\[\bar{Q}'P^{-1}Q = P \tag{2.}\]
will ich hier einen Beweis geben, der auf einem allgemeinen Satze über die Untermatrizen einer Matrix beruht.

In der Matrix \(m\)ten Grades
\[M = (a_{\mu\nu}) \qquad (\mu, \nu = 1, 2, \cdots m)\]
wähle ich \(n(<m)\) Zeilen mit den Indizes \(\varrho_1,\penalty300  \varrho_2,\penalty300  \cdots \varrho_n\) und \(n\) Spalten \(\sigma_1,\penalty300  \sigma_2,\penalty300  \cdots \sigma_n\) aus. Die aus ihren gemeinsamen Elementen gebildete Untermatrix \(n\)ten Grades von \(M\) bezeichne ich mit
\[V = (v_{\varkappa\lambda}) = a\left(\begin{array}{ccc} \varrho_1 & \cdots & \varrho_n \\ \sigma_1 & \cdots & \sigma_n \end{array}\right),\]
so daß
\[v_{\varkappa\lambda} = a_{\varrho_\varkappa, \sigma_\lambda} \qquad (\varkappa, \lambda = 1, 2, \cdots n)\]
ist. Sei
\[\begin{aligned} P &= (p_{\varkappa\lambda}) = a\left(\begin{array}{ccc} \alpha_1 & \cdots & \alpha_n \\ \gamma_1 & \cdots & \gamma_n \end{array}\right), & Q &= (q_{\varkappa\lambda}) = a\left(\begin{array}{ccc} \alpha_1 & \cdots & \alpha_n \\ \delta_1 & \cdots & \delta_n \end{array}\right), \\ R &= (r_{\varkappa\lambda}) = a\left(\begin{array}{ccc} \beta_1 & \cdots & \beta_n \\ \gamma_1 & \cdots & \gamma_n \end{array}\right), & S &= (s_{\varkappa\lambda}) = a\left(\begin{array}{ccc} \beta_1 & \cdots & \beta_n \\ \delta_1 & \cdots & \delta_n \end{array}\right). \end{aligned}\] \NFolio{F78}{29}Ist \(n\) der Rang der Matrix \(M\), so besteht zwischen den Determinanten dieser vier Matrizen die bekannte Beziehung
\[|P|:|Q| = |R|:|S|.\]
Unter der Voraussetzung, daß eine von ihnen, etwa \(|P|\), von Null verschieden\Sic{f658}, besteht zwischen den Matrizen selbst eine analoge Relation.

Der Rang einer Matrix bleibt ungeändert, wenn man die Reihen untereinander vertauscht, oder eine Reihe mehrfach schreibt. Daher hat auch die Matrix \(2n\)ten Grades
\[\begin{array}{cc} P & Q \\ R & S \end{array}\]
den Rang \(n\). Folglich ist die Determinante \((n+1)\)ten Grades
\[\begin{vmatrix} p_{11} & \cdots & p_{1n} & q_{1\beta} \\ \dots & \dots & \dots & \dots \\ p_{n1} & \cdots & p_{nn} & q_{n\beta} \\ r_{\alpha 1} & \cdots & r_{\alpha n} & s_{\alpha\beta} \end{vmatrix} = 0.\]

Setzt man \(P^{-1} = (t_{\varkappa\lambda})\), so erhält man durch Entwicklung dieser Determinante nach den Elementen der letzten Zeile und Spalte
\[s_{\alpha\beta} = \sum\limits_{\varkappa, \lambda} r_{\alpha\varkappa} t_{\varkappa\lambda} q_{\lambda\beta}\]
oder\FA{q-F78-6-3}
\[RP^{-1}Q = S. \tag{3.}\]

Zu diesem Resultat kann man auch gelangen, indem man die bilineare Form \(\sum a_{\mu\nu} x_\mu y_\nu\) durch zwei lineare Substitutionen
\[u_\lambda = \sum\limits_{\mu} g_{\mu\lambda} x_\mu, \quad v_\lambda = \sum\limits_{\nu} h_{\lambda\nu} y_\nu \qquad (\lambda = 1, 2 \cdots n)\]
in \(\sum u_\lambda v_\lambda\) transformiert. Setzt man
\[\begin{aligned} g\left(\begin{array}{ccc} \alpha_1 & \cdots & \alpha_n \\ 1 & \cdots & n \end{array}\right) &= A, & g\left(\begin{array}{ccc} \beta_1 & \cdots & \beta_n \\ 1 & \cdots & n \end{array}\right) &= B, \\ h\left(\begin{array}{ccc} 1 & \cdots & n \\ \gamma_1 & \cdots & \gamma_n \end{array}\right) &= C, & h\left(\begin{array}{ccc} 1 & \cdots & n \\ \delta_1 & \cdots & \delta_n \end{array}\right) &= D, \end{aligned}\]
so wird
\[\begin{aligned} P &= AC, & Q &= AD, \\ R &= BC, & S &= BD. \end{aligned}\]

In dem hier betrachteten Fall ist \(m = n+1\) und
\[\begin{aligned} P &= (a_{\beta-\alpha}), & Q &= (a_{(\beta+1)-\alpha}), \\ R &= (a_{\beta-(\alpha+1)}) = Q', & S &= (a_{(\beta+1)-(\alpha+1)}) = P \end{aligned}\text{\Sic{f659}}\]
und mithin
\[\bar{Q}'P^{-1}Q = P. \tag{2.}\]

\NFolio{F78}{30}Ist \(\varkappa\) eine positive oder negative Zahl, und entsteht \(P_\varkappa\) aus \(P\), indem jedes \(a_\lambda\) durch \(a_{\lambda+\varkappa}\) ersetzt wird, so ist \(Q = P_1\), \(R = P_{-1}\), und es ist \(P^{-1}P_{-1} = L^{-1}\) die zu \(P^{-1}P_1 = L\) reziproke Matrix. Allgemeiner ist
\[P^{-1}P_\varkappa = (P^{-1}P_1)^\varkappa. \tag{4.}\]

Die Matrizen \(L\) und \(L^{-1}\) sind z. B. für \(n = 4\)
\[L = \left(\begin{array}{cccc} 0 & 0 & 0 & -b_0:b_4 \\ 1 & 0 & 0 & -b_1:b_4 \\ 0 & 1 & 0 & -b_2:b_4 \\ 0 & 0 & 1 & -b_3:b_4 \end{array}\right), \qquad L^{-1} = \left(\begin{array}{cccc} -b_1:b_0 & 1 & 0 & 0 \\ -b_2:b_0 & 0 & 1 & 0 \\ -b_3:b_0 & 0 & 0 & 1 \\ -b_4:b_0 & 0 & 0 & 0 \end{array}\right).\]

\Head{\SecMark{F78-s7}{§ 7}§ 7.}
Zum Schluß will ich zeigen, wie man aus der Relation \Go{de-q-F78-6-3}{(3.)} \Go{de-F78-s6}{§ 6}
\[RP^{-1}Q = S, \quad QS^{-1}R = P\]
die Identität von \textsc{Kronecker} ableiten kann. Ist unter den Voraussetzungen des \Go{de-F78-s1}{§ 1}
\[P = (a_{\beta-\alpha}), \quad Q = (a_{\beta-\alpha+1}), \quad R = (a_{\beta-\alpha-1}),\]
so ist, weil \(S = P\) ist,
\[RP^{-1}Q = QP^{-1}R = P.\]
Nun ist identisch
\[(Ey-L)^{-1} - (Ex-L)^{-1} = (x-y)\left((Ex-L)(Ey-L)\right)^{-1}\]
oder
\[(L^{-1}y-E)^{-1} - (L^{-1}x-E)^{-1} = (x-y)(L^{-1}xy - E(x+y) + L)^{-1},\]
und wenn man
\[L = P^{-1}Q, \quad L^{-1} = P^{-1}R\]
setzt,\FA{q-F78-7-1}
\[(Ry-P)^{-1} - (Rx-P)^{-1} = -(x-y)\left(P(x+y) - Q - Rxy\right)^{-1}. \tag{1.}\]
Die Matrix \(V^{-1}\) erhält man, indem man die zu \(V\) adjungierte Matrix durch die Determinante von \(V\) dividiert. Ist also
\[F(x) = |Px-Q| = |Rx-P|\,|L| = |P|\,|Ex-L|,\]
so hat jedes Element von \((Rx-P)^{-1}\) die Gestalt \(G(x):F(x)\), wo \(G\) eine ganze Funktion \((n-1)\)ten Grades ist. Die Determinante von
\[P(x+y) - Q - Rxy = -R(Ex-L)(Ey-L)\]
ist bis auf einen konstanten Faktor gleich \(F(x)F(y)\).

\NFolio{F78}{31}In der dazu adjungierten Matrix ist nach \Go{de-q-F78-1-7}{(7.)} \Go{de-F78-s1}{§ 1} das letzte Element der letzten Zeile gleich \(H(x, y)\). Bestimmt man dasselbe Element auf der linken Seite der Gleichung \Go{de-q-F78-7-1}{(1.)}, so ergibt sich eine Relation von der Gestalt
\[\frac{G(y)}{F(y)} - \frac{G(x)}{F(x)} = \frac{A(x-y)H(x, y)}{F(x)F(y)}.\]
Für \(G(x)\) erhält man eine Darstellung, indem man in der Formel
\[F(x)G(y) - F(y)G(x) = A(x-y)H(x, y) \tag{2.}\]
auf beiden Seiten die Koeffizienten von \(y^n\) vergleicht.

\selectlanguage{german}\frenchspacing
\UnitStart{F79}{1}{1912b. Matrizen aus nicht negativen Elementen}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1912, pp.~456–477}
\NFolio{F79}{456}\ChapTitle{Über Matrizen aus nicht negativen Elementen.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
In meinen Arbeiten \emph{\Go{de-F65}{Über Matrizen aus positiven Elementen}}, Sitzungsberichte 1908 und 1909, die ich hier mit \emph{P. M.} zitieren werde, habe ich die Eigenschaften der positiven Matrizen entwickelt und durch Grenzbetrachtungen mit den nötigen Modifikationen auf nicht negative übertragen. Die letzteren aber erfordern eine weit eingehendere Untersuchung, worauf ich durch die in \Go{de-F79-s11}{§ 11} behandelte Aufgabe gekommen bin.

Eine nicht negative Matrix \(A\), die \emph{unzerlegbar} ist, hat fast alle Eigenschaften mit den positiven Matrizen gemeinsam (\Go{de-F79-s5}{§ 5}). Nur wenn \(r\) die größte positive Wurzel oder Maximalwurzel ihrer charakteristischen Gleichung \(\varphi(s) = 0\) ist, kann der absolute Betrag einer andern Wurzel zwar nie \(> r\), wohl aber \(= r\) sein. Jede der \(k\) Wurzeln \(r,\penalty300  r',\penalty300  r'',\penalty300  \cdots\), die absolut gleich \(r\) sind, ist einfach, und ihre Verhältnisse, \(1,\penalty300  \frac{r'}{r},\penalty300  \frac{r''}{r},\penalty300  \cdots\) sind die \(k\) Wurzeln der Gleichung \(\varrho^k = 1\).

Ist \(k = 1\), so nenne ich die Matrix \(A\) \emph{primitiv}, ist \(k > 1\), \emph{imprimitiv}. Jede Potenz einer primitiven Matrix ist wieder primitiv, eine gewisse Potenz und jede folgende ist positiv.

Ist \(A\) imprimitiv, so besteht \(A^m\) aus \(d\) unzerlegbaren \emph{Teilen}, wo \(d\) der größte gemeinsame Divisor von \(m\) und \(k\) ist, und zwar zerfällt \(A^m\) \emph{vollständig}. Die charakteristischen Funktionen der Teilmatrizen unterscheiden sich nur durch Potenzen von \(s\) untereinander.

Die Matrix \(A^k\) ist die niedrigste Potenz von \(A\), deren unzerlegbare Teile alle primitiv sind. Die Anzahl dieser Teile ist dem Exponenten \(k\) gleich. Ist
\[\psi(s) = s^m + a_1 s^{m-1} + a_2 s^{m-2} + \cdots + a_m\]
die charakteristische Funktion eines dieser \(k\) Teile, so ist
\[\varphi(s) = s^n + a_1 s^{n-k} + a_2 s^{n-2k} + \cdots + a_m s^{n-mk} = s^{n-mk} \psi(s^k)\]
die von \(A\). Die Maximalwurzel \(r^k\) der Gleichung \(\psi(s) = 0\) ist absolut größer als jede andere Wurzel.

\NFolio{F79}{457}In \Go{de-F79-s11}{§ 11} dehne ich die Untersuchung auf zerlegbare Matrizen aus, und in \Go{de-F79-s12}{§ 12} zeige ich, daß eine solche nur auf eine Art in unzerlegbare Teile zerfällt werden kann. Dabei ergibt sich der merkwürdige Determinantensatz:

I. \emph{Die Elemente einer Determinante \(n\)ten Grades seien \(n^2\) unabhängige Veränderliche. Man setze einige derselben Null, doch so, daß die Determinante nicht identisch verschwindet. Dann bleibt sie eine irreduzible Funktion, außer wenn für einen Wert \(m < n\) alle Elemente verschwinden, die \(m\) Zeilen mit \(n - m\) Spalten gemeinsam haben.}

\Head{\SecMark{F79-s1}{§ 1}§ 1.}
Ist die Matrix \(n\)ten Grades \(A > 0\), und ist \(q_m\) \((m \leq n)\) die Maximalwurzel der Gleichung
\[A_m(s) = \begin{vmatrix} -a_{11} + s & \cdots & -a_{1m} \\ \cdot & \cdots & \cdot \\ -a_{m1} & \cdots & -a_{mm} + s \end{vmatrix} = 0,\]
so ist \(q_1 < q_2 < \cdots < q_n = r\) (\emph{P. M.} \Go{de-F65-s1}{§ 1}). Ist \(A\) nicht negativ, so ergibt sich auf demselben Wege durch eine Grenzbetrachtung, daß
\[q_1 \leq q_2 \leq \cdots \leq q_n = r\]
ist. Daraus folgt, falls \(A \geq 0\) und \(r\) die Maximalwurzel von \(A\) ist:

II. \emph{Wenn eine Hauptunterdeterminante \(P(s)\) von \(A(s)\) für \(s = r\) verschwindet, so verschwinden auch alle Hauptunterdeterminanten von \(A(r)\), die \(P(r)\) enthalten. Ist aber \(P(r) > 0\), so sind auch alle Hauptunterdeterminanten jeden Grades von \(P(r)\) positiv.}

Ist \(A > 0\), so haben die \(n\) linearen Gleichungen\FA{q-F79-1-1}
\[a_{\varkappa 1} x_1 + \cdots + a_{\varkappa n} x_n = r x_\varkappa \qquad (\varkappa = 1, 2, \cdots n) \tag{1.}\]
nur eine Lösung, falls man von einem gemeinsamen Faktor absieht, und diesen kann man so wählen, daß die Werte der Unbekannten alle positiv werden. Aber auch wenn \(A \geq 0\) ist, kann man diesen Gleichungen immer durch Werte genügen, die alle nicht negativ, und nicht alle Null sind. Denn da ihre Determinante \(A(r) = 0\) ist, so ist eine dieser Gleichungen, etwa die \(\alpha\)te, eine Folge der \(n - 1\) andern, und kann daher weggelassen werden. Die übrig bleibenden seien (vgl. \emph{P. M.} \Go{de-F65-s1}{§ 1})
\[\begin{array}{cccc} -(a_{\beta\beta} - r) x_\beta - & \cdots & - a_{\beta\nu} x_\nu = & a_{\beta\alpha} x_\alpha, \\ \cdot & \cdots & \cdot & \cdot \\ -a_{\nu\beta} x_\beta - & \cdots & - (a_{\nu\nu} - r) x_\nu = & a_{\nu\alpha} x_\alpha. \end{array}\]

Ist \(B(r)\) ihre Determinante und \(q\) die Maximalwurzel der Gleichung \(B(s) = 0\), so ist \(q \leq r\). Ist \(q = r\), also \(B(r) = 0\), so setze man \(x_\alpha = 0\). Dann erhält man \(n - 1\) homogene lineare Gleichungen \NFolio{F79}{458}zwischen den \(n - 1\) Unbekannten \(x_\beta, \cdots x_\nu\) von derselben Beschaffenheit wie die \(n\) Gleichungen \Go{de-q-F79-1-1}{(1.)}. Da ihre Anzahl nur \(n - 1\) ist, so kann man annehmen, daß für sie die Behauptung bereits bewiesen ist.

Ist aber \(q < r\), so ist nicht nur die Determinante \(B(r) > 0\), sondern es sind auch, wie eine Grenzbetrachtung zeigt, ihre Unterdeterminanten \(B_{\varkappa\lambda}(r) \geq 0\). Setzt man dann \(x_\alpha = 1\), so wird
\[B(r) x_\beta = \sum\limits_{\tau} B_{\beta\tau}(r) a_{\tau\alpha}, \cdots \qquad B(r) x_\nu = \sum\limits_{\tau} B_{\nu\tau}(r) a_{\tau\alpha}.\]
Mithin ist \(x_\beta \geq 0, \cdots x_\nu \geq 0\) und \(x_\alpha > 0\).

\Head{\SecMark{F79-s2}{§ 2}§ 2.}
Eine Matrix oder Determinante des Grades \(p + q\) nenne ich \emph{zerfallend} oder \emph{zerlegbar}, wenn darin alle Elemente verschwinden, welche \(p\) Zeilen mit den \(q\) Spalten gemeinsam haben, deren Indizes den Indizes der \(p\) Zeilen \emph{komplementär} sind (sie zu \(1,\penalty300  2,\penalty300  \cdots p + q\) ergänzen). Unter den \(pq\) Elementen, deren Verschwinden die Zerlegbarkeit der Matrix bedingt, kommt also kein Hauptelement \(a_{\lambda\lambda}\) vor. Sei z. B.
\[A = \begin{pmatrix} P & V \\ U & Q \end{pmatrix},\]
seien \(P\) und \(Q\) Matrizen der Grade \(p\) und \(q\), \(V\) eine Matrix von \(p\) Zeilen und \(q\) Spalten, \(U\) eine Matrix von \(q\) Zeilen und \(p\) Spalten. Dann \emph{zerfällt} \(A\) in die \emph{komplementären Teile} \(P\) und \(Q\), wenn \(U = 0\) oder \(V = 0\) ist. Ist \(U = 0\) und \(V = 0\), so heißt \(A\) \emph{vollständig zerlegbar.}

Dasselbe gilt, wenn \(A\) erst nach einer Umstellung der Zeilen und der \emph{entsprechenden} Umstellung der Spalten auf jene Form gebracht werden kann. Eine solche \emph{kogrediente Permutation} der Zeilen und Spalten, wobei die Hauptelemente nur unter sich vertauscht werden und konjugierte Elemente konjugiert bleiben, ist im folgenden immer gemeint, wo von einer \emph{Umstellung der Reihen} einer Matrix gesprochen wird.

Jeder der beiden \emph{Teile} oder \emph{Teilmatrizen} kann weiter zerlegbar sein. So zerfällt die Matrix der Determinante\FA{q-F79-2-1}
\[\begin{vmatrix} P & 0 & 0 \\ U & Q & V \\ W & 0 & R \end{vmatrix} = |P|\,|Q|\,|R| \tag{1.}\]
in die 3 Teile \(P\), \(Q\) und \(R\), die verschwindenden Matrizen können in jedem der weiter zerlegbaren Teile beliebig links oder rechts von der Diagonale stehen. Durch Umstellung der Reihen kann man die Matrix auf die Formen
\[\begin{array}{ccc} P & 0 & 0 \\ W & R & 0 \\ U & V & Q \end{array} \qquad \begin{array}{ccc} Q & V & U \\ 0 & R & W \\ 0 & 0 & P \end{array}\] \NFolio{F79}{459}bringen. Ohne Beschränkung der Allgemeinheit kann man daher in die Definition der Zerlegbarkeit die Bedingung aufnehmen, daß die Elemente, deren Verschwinden das Zerfallen der Matrix bedingt, alle rechts von der Diagonale stehen, oder alle links.

\Head{\SecMark{F79-s3}{§ 3}§ 3.}
Ist \(A\), wie stets im folgenden, eine nicht negative Matrix, und zerfällt die Determinante \(A(s)\) in die Teile \(P(s),\penalty300  Q(s),\penalty300  R(s),\penalty300  \cdots\), so muß einer dieser Faktoren, also eine Hauptunterdeterminante von \(A(s)\) für \(s = r\) verschwinden. Umgekehrt gilt der Satz:

III. \emph{Wenn eine Hauptunterdeterminante \(P\) von \(A(r)\) verschwindet, so zerfällt \(A(r)\). Wenn außerdem keine Hauptunterdeterminante von \(P\) verschwindet, so ist \(P\) einer der unzerlegbaren Teile von \(A(r)\).}

Sei \(P = A_m(r)\), seien \(P_{\varkappa\lambda}\) \((\varkappa,\penalty300  \lambda = 1,\penalty300  2,\penalty300  \cdots m)\) die Unterdeterminanten \((m - 1)\)ten Grades von \(P\), sei stets \(P_{\varkappa\varkappa} > 0\). Ist \(P = 0\), so ist \(P_{\varkappa\lambda} P_{\lambda\varkappa} = P_{\varkappa\varkappa} P_{\lambda\lambda}\), also nicht \(P_{\varkappa\lambda} = 0\), und mithin \(P_{\varkappa\lambda} > 0\).

Daher kann man den \(m\) linearen Gleichungen
\[a_{1\varkappa} y_1 + \cdots + a_{m\varkappa} y_m = r y_\varkappa \qquad (\varkappa = 1, 2, \cdots m)\]
durch Werte genügen, die alle positiv sind. Ist \(Y\) eine Matrix von nur einer Zeile \(y_1,\penalty300  y_2,\penalty300  \cdots y_m\), so kann man diese Gleichungen in der Gestalt \(YP = 0\) schreiben, wo jetzt \(P\) die Matrix der Determinante \(A_m(r)\) bezeichnet. Ebenso kann man die \(n\) Gleichungen\FA{q-F79-3-1}
\[a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n = r x_\alpha \qquad (\alpha = 1, 2, \cdots n) \tag{1.}\]
in der Gestalt \(AX = rX\) schreiben, falls \(X\) eine Matrix von nur einer Spalte ist, worin die \(n\) nicht negativen Größen \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) untereinander stehen. Wir teilen \(X\) in \(U\) und \(Z\), wo \(U\) die Größen \(x_1, \cdots x_m\), \(Z\) die Größen \(x_{m+1}, \cdots x_n\) enthält. Ist
\[rE - A = \begin{pmatrix} P & L \\ M & N \end{pmatrix},\]
so nehmen die Gleichungen \Go{de-q-F79-3-1}{(1.)} die Gestalt
\[\begin{aligned} PU + LZ &= 0, \\ MU + NZ &= 0 \end{aligned}\]
an. Dann ist \(Y(PU + LZ) = 0\), also weil \(YP = 0\) ist, \(Y(LZ) = 0\), und da \(Y > 0\) und \(LZ \leq 0\) ist, \(LZ = 0\), mithin auch \(PU = 0\).

Sind \(x_{m+1}, \cdots x_n\) alle positiv, ist also \(Z > 0\), so ist \(L = 0\), da die Elemente von \(L\) alle negativ oder Null sind. (Das letztere gilt auch von \(M\), aber nicht von den Diagonalmatrizen \(P\) und \(N\).)

Sind dagegen \(x_{m+1}, \cdots x_n\) alle Null, ist also \(Z = 0\), so sind \(x_1, \cdots x_m\) nicht alle Null und genügen der Gleichung \(PU = 0\). Da \NFolio{F79}{460}diese aber nur eine Lösung hat, so ist \(U > 0\) (weil die Größen \(P_{\varkappa\lambda}\) alle \(> 0\) sind). Nun ist \(MU + NZ = 0\), also da \(Z = 0\), \(U > 0\) ist, \(M = 0\).

Ist aber \(L = 0\) oder \(M = 0\), so zerfällt \(A(r)\) in zwei Teile, von denen der eine \(P\) ist.

Endlich seien von den Größen \(x_{m+1}, \cdots x_n\) einige Null, die andern positiv. Dann besteht \(Z\) aus zwei Abteilungen \(V\) und \(W\), von denen \(V = 0\) und \(W > 0\) ist. Teilt man \(L,\penalty300  M,\penalty300  N\) entsprechend ein, so wird nach passender Umstellung der Reihen
\[rE - A = \begin{pmatrix} P & Q & R \\ P' & Q' & R' \\ P'' & Q'' & R'' \end{pmatrix},\]
und die Gleichungen \Go{de-q-F79-3-1}{(1.)} nehmen die Gestalt an
\[\begin{aligned} P\ U + Q\ V + R\ W &= 0, \\ P'\,U + Q'\,V + R'\,W &= 0, \\ P''U + Q''V + R''W &= 0. \end{aligned}\]
Wie oben gezeigt, zerfällt die erste in \(PU = 0\) und \(QV + RW = 0\). Da aber \(V = 0\) und \(W > 0\) ist, so ist \(R = 0\).

Die zweite Gleichung lautet, da \(V = 0\) ist, \(P'U + R'W = 0\). Da \(P' \leq 0\), \(R' \leq 0\) und \(U \geq 0\), \(W > 0\) ist, so muß einzeln \(P'U = 0\) und \(R'W = 0\) und mithin \(R' = 0\) sein.

Demnach ist \(R = 0\) und \(R' = 0\), und folglich zerfällt \(A(r)\) in \(|R''|\) und
\[T(r) = \begin{vmatrix} P & Q \\ P' & Q' \end{vmatrix}.\]

Da die Matrix dieser Determinante \(P\) enthält und in \(rE - A\) enthalten ist, so ist \(r\) nach Satz II in \Go{de-F79-s1}{§ 1} die Maximalwurzel der Gleichung \(T(s) = 0\). In \(T(r)\) verschwindet die Hauptunterdeterminante \(m\)ten Grades \(P\). Endlich ist der Grad von \(T(r)\) kleiner als der von \(A(r)\). Daher können wir für \(T(r)\) den behaupteten Satz bereits als erwiesen ansehen. Demnach zerfällt \(T(r)\) in Teile, deren einer \(P\) ist, und folglich gilt dasselbe von \(A(r)\).

\Head{\SecMark{F79-s4}{§ 4}§ 4.}
Ist \(A\) unzerlegbar, so verschwindet keine der Größen \(A_{\alpha\alpha}(r)\), und mithin ist \(r\) eine einfache Wurzel der charakteristischen Gleichung \(\varphi(s) = 0\). Wenn umgekehrt keine Hauptunterdeterminante \((n-1)\)ten Grades von \(A(r)\) verschwindet, so ist \(A\) unzerlegbar. Da \(A_{\alpha\beta}(r) A_{\beta\alpha}(r) = A_{\alpha\alpha}(r) A_{\beta\beta}(r)\) ist, so ist auch \(A_{\alpha\beta}(r) > 0\). (Ist \(A_{\alpha\alpha}(r) = 0\), aber \(A_{\beta\beta}(r) > 0\), so verschwindet \(A_{\alpha\beta}(s) A_{\beta\alpha}(s)\) identisch.)

\NFolio{F79}{461}Die adjungierte Matrix \(B\) von \(rE - A\) ist also positiv. Daraus ergibt sich ein Satz, der dem Satze von \textsc{Maschke} in der Gruppentheorie analog ist. Ist nämlich
\[\varphi(r, s) = \frac{\varphi(r) - \varphi(s)}{r - s},\]
so ist\FA{q-F79-4-1}
\[B = \varphi(r, A) \tag{1.}\]
eine ganze Funktion von \(A\), eine lineare Verbindung von \(A^0,\penalty300  A^1,\penalty300  \cdots A^{n-1}\). Die Elemente von \(A^k\) seien \(a^{(k)}_{\alpha\beta}\).

IV. \emph{In einer unzerlegbaren Matrix können bei keiner Wahl der Indizes die \(n\) Größen}
\[a^{(0)}_{\alpha\beta}, \quad a^{(1)}_{\alpha\beta}, \quad a^{(2)}_{\alpha\beta}, \cdots \quad a^{(n-1)}_{\alpha\beta}\]
\emph{sämtlich verschwinden (kann nicht identisch \(A_{\alpha\beta}(s) = 0\) sein).}

Denn sonst wäre auch das Element \(b_{\alpha\beta} = 0\), während doch \(b_{\alpha\beta} = A_{\alpha\beta}(r) > 0\) ist. In einer zerlegbaren Matrix kann man aber \(\alpha\) und \(\beta\) so wählen, daß \(a^{(k)}_{\alpha\beta}\) für jeden Wert von \(k\) verschwindet (daß also \(A_{\alpha\beta}(s)\) identisch verschwindet). Denn ist
\[A = \begin{pmatrix} P & 0 \\ L & Q \end{pmatrix},\]
so ist
\[A^k = \begin{pmatrix} P^k & 0 \\ L_k & Q^k \end{pmatrix}.\]

Jeder der unzerlegbaren Teile \(P(s),\penalty300  Q(s),\penalty300  R(s),\penalty300  \cdots\) von \(A(s)\), der für \(s = r\) Null wird, verschwindet nur von der ersten Ordnung. Daraus folgt:

V. \emph{Damit die Maximalwurzel \(r\) der Gleichung \(A(s) = 0\) eine \(k\)fache sei, ist notwendig und hinreichend, daß von den unzerlegbaren Teilen von \(A(s)\) genau \(k\) für \(s = r\) verschwinden.}

Daraus schließt man leicht:

VI. \emph{Ist die Maximalwurzel \(r\) der Gleichung \(A(s) = 0\) eine mehrfache, so ist sie entweder gleich dem größten der Hauptelemente \(a_{\alpha\alpha}\), oder in jeder Hauptunterdeterminante \((n-1)\)ten Grades verschwindet für \(s = r\) eine Hauptunterdeterminante \((n-2)\)ten Grades.}

Ist insbesondere \(r = 0\), so verschwinden die Hauptunterdeterminanten jeden Grades von \(A\), und daher zerfällt \(A\) in \(n\) Teile ersten Grades. Ist z. B. \(n = 4\), so kann jede Matrix vierten Grades durch Umstellung der Reihen auf die Form
\[\begin{array}{cccc} 0 & 0 & 0 & 0 \\ a_{21} & 0 & 0 & 0 \\ a_{31} & a_{32} & 0 & 0 \\ a_{41} & a_{42} & a_{43} & 0 \end{array}\] \NFolio{F79}{462}gebracht werden, wenn alle zyklischen Produkte
\[a_{\alpha\alpha} = 0, \quad a_{\alpha\beta} a_{\beta\alpha} = 0, \quad a_{\alpha\beta} a_{\beta\gamma} a_{\gamma\alpha} = 0, \quad a_{\alpha\beta} a_{\beta\gamma} a_{\gamma\delta} a_{\delta\alpha} = 0\]
sind.

\Head{\SecMark{F79-s5}{§ 5}§ 5.}
Ist \(q\) die Maximalwurzel der Gleichung \(A_{\alpha\alpha}(s) = 0\), so ist \(q \leq r\). Ist also \(s > r\), so ist auch \(s > q\) und mithin ist \(A_{\alpha\alpha}(s) > 0\). Hat \(p\) dieselbe Bedeutung wie in \emph{P. M.} \Go{de-F65-s1}{§ 1}, so gilt der Satz:

VII. \emph{Wenn \(A_{\alpha\beta}(s)\) \((\alpha \neq \beta)\) für einen Wert \(s > r\) (oder auch nur \(s > p\)) Null ist, so verschwindet \(A_{\alpha\beta}(s)\) identisch.}

Denn sei \(s_0 > p\) ein solcher Wert. Da für alle benachbarten Werte \(A_{\alpha\beta}(s) \geq 0\) ist, so verschwindet auch die Ableitung \(A'_{\alpha\beta}(s)\) für \(s = s_0\). Nun ist aber
\[-A_{\alpha\beta}(s) = \begin{vmatrix} -a_{\alpha\beta} & -a_{\alpha\gamma} & \cdots & -a_{\alpha\nu} \\ -a_{\gamma\beta} & -a_{\gamma\gamma} + s & \cdots & -a_{\gamma\nu} \\ . & . & \cdots & . \\ -a_{\nu\beta} & -a_{\nu\gamma} & \cdots & -a_{\nu\nu} + s \end{vmatrix}.\]
Daher ist \(A'_{\alpha\beta}(s)\) eine Summe von \(n - 2\) Determinanten \((n-2)\)ten Grades, \(A_\gamma(s) + \cdots + A_\nu(s)\), die zu den Hauptunterdeterminanten \(A_{\gamma\gamma}(s), \cdots A_{\nu\nu}(s)\) in derselben Beziehung stehen wie \(A_{\alpha\beta}(s)\) zu \(A(s)\). Hat \(p_\gamma\) für \(A_{\gamma\gamma}(s)\) dieselbe Bedeutung wie \(p\) für \(A(s)\), so ist \(p_\gamma \leq p\). Ist also \(s > p\), so ist auch \(s > p_\gamma\). Folglich ist \(A_\gamma(s) \geq 0\), und mithin verschwindet für \(s = s_0\) jede der Determinanten \(A_\gamma(s), \cdots A_\nu(s)\), und zwar jede nebst ihrer Ableitung. So erkennt man, daß alle Ableitungen von \(A_{\alpha\beta}(s)\) für \(s = s_0\) verschwinden, und mithin verschwindet diese Funktion identisch.

Nun ist aber
\[A(s)\,C(s) = A_{\alpha\alpha}(s) A_{\beta\beta}(s) - A_{\alpha\beta}(s) A_{\beta\alpha}(s).\]
Ist also identisch \(A_{\alpha\beta}(s) = 0\), oder ist auch nur \(A_{\alpha\beta}(r) = 0\), so verschwindet eine der beiden Größen \(A_{\alpha\alpha}(r)\) oder \(A_{\beta\beta}(r)\), und mithin ist \(A\) zerlegbar.

VIII. \emph{Ist \(A\) unzerlegbar, so sind die Unterdeterminanten \(A_{\alpha\beta}(s)\) für jeden Wert \(s \geq r\) positiv.}

Eine \emph{nicht negative unzerlegbare} Matrix besitzt demnach die meisten Eigenschaften einer \emph{positiven} Matrix: Die Maximalwurzel \(r\) der Gleichung \(A(s) = 0\) ist einfach, die Unterdeterminanten \((n-1)\)ten Grades und die Hauptunterdeterminanten jeden Grades von \(A(s)\) sind positiv, falls \(s \geq r\) ist.

Ist aber \(r'\) irgendeine von \(r\) verschiedene Wurzel, so ist stets \(r \geq |r'|\), aber nicht notwendig \(r > |r'|\). Eine unzerlegbare nicht negative \NFolio{F79}{463}Matrix nenne ich \emph{primitiv}, wenn ihre Maximalwurzel absolut größer ist als jede andre Wurzel, \emph{imprimitiv}, wenn sie dem absoluten Betrage einer andern Wurzel gleich ist.

\Head{\SecMark{F79-s6}{§ 6}§ 6.}
IX. \emph{Von jeder primitiven Matrix ist eine Potenz positiv. Ist \(A^p\) die niedrigste, so sind es auch alle folgenden \(A^{p+1},\penalty300  A^{p+2},\penalty300  \cdots\) Umgekehrt ist eine Matrix primitiv, wenn eine ihrer Potenzen positiv ist.}

Ist \(A^p\) positiv, so ist \(A\) unzerlegbar. Sonst wäre auch jede Potenz von \(A\) zerlegbar und enthielte verschwindende Elemente. Ferner ist stets \(r^p > |r'^p|\), und mithin \(r > |r'|\). Folglich ist \(A\) primitiv. Diese Bemerkung hat schon Hr. \textsc{Perron} am Schluß seiner Arbeit gemacht.

Ist \(P\) irgendeine positive Matrix, und \(A\) eine unzerlegbare, so ist auch \(PA = Q\) positiv. Denn wäre \(q_{\alpha\beta} = \sum p_{\alpha\lambda} a_{\lambda\beta} = 0\), so wäre \(a_{1\beta} = \cdots = a_{n\beta} = 0\), also \(A\) zerlegbar. Daher ist auch \(QA = PA^2\) positiv usw.

Hat umgekehrt \(A\) eine einfache Wurzel \(r\), die absolut größer ist als jede andere Wurzel \(r'\), so ist (\emph{P. M.} \Go{de-F65-s3}{§ 3})
\[\lim \frac{a^{(k)}_{\alpha\beta}}{r^k} = \frac{A_{\alpha\beta}(r)}{\varphi'(r)} \qquad (k = \infty).\]
Ist \(A\) unzerlegbar, so ist nach Satz VIII der Grenzwert positiv, mithin muß auch, falls \(k\) eine gewisse Grenze überschreitet, für je zwei Indizes \(a^{(k)}_{\alpha\beta} > 0\), also \(A^k > 0\) sein.

Da hier aber Grenzbetrachtungen benutzt sind, so werde ich von diesem Ergebnis nicht eher Gebrauch machen, bis ich es auch algebraisch bewiesen habe.

X. \emph{In einer imprimitiven Matrix sind die Hauptelemente sämtlich Null.}

Jedes Element \(a^{(k)}_{\alpha\beta}\) von \(A^k\) ist eine Summe von Produkten nicht negativer Größen, also positiv, sobald eins dieser Produkte positiv ist. Ist \(a_{11} > 0\), so ist auch \(a^{(k)}_{11} > 0\), weil es das Glied \(a^k_{11}\) enthält. Nach Satz IV gibt es eine Zahl \(k < n\), wofür \(a^{(k)}_{\alpha 1} > 0\) ist. In \(A^{k+1} = A^k A\) ist dann auch \(a^{(k+1)}_{\alpha 1} > 0\), weil es das Glied \(a^{(k)}_{\alpha 1} a_{11}\) enthält. Ist \(a^{(l)}_{1\beta} > 0\), so ist es auch \(a^{(l+1)}_{1\beta}\) in \(A^{l+1} = AA^l\). Spätestens für \(k = l = n-1\) sind demnach die \(2n-1\) Größen
\[a^{(k)}_{\alpha 1} \quad , \quad a^{(k)}_{1\beta} \qquad (\alpha, \beta = 1, 2, \cdots n)\]
sämtlich von Null verschieden. Folglich ist in \(A^{k+l} = A^k A^l\) jedes Element \(a^{(k+l)}_{\alpha\beta} > 0\), weil es das Glied \(a^{(k)}_{\alpha 1} a^{(l)}_{1\beta}\) enthält. Ist aber \(A^p > 0\), so ist \(A\) primitiv.

\NFolio{F79}{464}Ist umgekehrt \(A\) imprimitiv, so müssen daher \(a_{11},\penalty300  a_{22},\penalty300  \cdots a_{nn}\) sämtlich verschwinden, oder es muß, was dasselbe ist, ihre Summe
\[a_{11} + a_{22} + \cdots a_{nn} = r + r_1 + \cdots + r_{n-1} = 0\text{\Sic{f660}} \tag{1.}\]
sein, falls
\[\varphi(s) = (s-r)(s-r_1) \cdots (s-r_{n-1}) \tag{2.}\]
gesetzt wird. In jeder Potenz einer imprimitiven Matrix gibt es demnach verschwindende Elemente. Dies ist selbstverständlich, wenn die Matrix \(A^m\) zerlegbar ist. Ist sie aber unzerlegbar, so ist sie imprimitiv, weil \(|r'^m| = r^m\) ist, und dann verschwinden alle Hauptelemente.

XI. \emph{Jede Potenz einer primitiven Matrix ist primitiv. Sind umgekehrt \(A, A^2 \cdots A^n\) unzerlegbar, so ist \(A\) primitiv.}

Da die Matrix \Go{de-q-F79-4-1}{(1.)} \Go{de-F79-s4}{§ 4} positiv ist, so ist es auch die Matrix \(BA\), die eine lineare Verbindung von \(A, A^2 \cdots A^n\) ist. Daher können die \(n\) Größen
\[a_{11}, a^{(2)}_{11} \cdots a^{(n)}_{11}\]
nicht alle verschwinden. Ist \(a^{(m)}_{11} > 0\) und ist \(A\) imprimitiv, so ist \(A^m\) zerlegbar. Denn wäre \(A^m\) unzerlegbar, so wäre diese Matrix imprimitiv, und es wäre \(a^{(m)}_{11} = 0\).

Sind also umgekehrt \(A,\penalty300  A^2,\penalty300  \cdots A^n\) unzerlegbar, so muß \(A\) primitiv sein.

Der Beweis der ersten Hälfte des Satzes XI sowie der des Satzes IX, woraus jene sofort folgt, beruht auf den folgenden Überlegungen.

\Head{\SecMark{F79-s7}{§ 7}§ 7.}
Ist \(A\) unzerlegbar, so sind die Größen \(A_{\alpha\beta}(r)\) alle positiv. Daher haben die \(n\) linearen Gleichungen\FA{q-F79-7-1}
\[a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n = r x_\alpha \qquad (\alpha = 1, 2, \cdots n), \tag{1.}\]
falls man von einem gemeinsamen Faktor absieht, nur eine Lösung, und darin können \(x_1, \cdots x_n\) alle positiv angenommen werden. Dasselbe gilt von den Gleichungen\FA{q-F79-7-2}
\[a_{1\beta} y_1 + \cdots + a_{n\beta} y_n = r y_\beta \qquad (\beta = 1, 2, \cdots n). \tag{2.}\]
Betrachten wir die \(n\) Größen \(y_1, \cdots y_n\) als eine Matrix \(Y\) von nur einer Zeile. Ebenso sei \(X\) die Matrix, worin \(x_1, \cdots x_n\) in einer Spalte untereinander stehen. Dann ist \(X > 0\) und \(Y > 0\), und die Gleichungen \Go{de-q-F79-7-1}{(1.)} und \Go{de-q-F79-7-2}{(2.)} lauten
\[AX = rX \quad , \quad YA = rY. \tag{3.}\]
Sei umgekehrt \(Z\) eine Matrix, worin in einer Spalte \(n\) Größen \(z_1, \cdots z_2\)\Sic{f661} stehen, die alle nicht negativ, und nicht alle Null sind. Bestehen \NFolio{F79}{465}dann \(n\) Gleichungen \(AZ = sZ\), so muß zunächst \(\varphi(s) = 0\) sein. Ferner ist
\[YAZ = (YA)Z = rYZ = Y(AZ) = sYZ.\]
Die Matrix \(YZ\) ist vom ersten Grade und besteht aus der Größe \(y_1 z_1 + \cdots + y_n z_n > 0\). Mithin ist \(s = r\). Die linearen Gleichungen \(AX = sX\) oder \(YA = sY\) können also nur dann eine Lösung haben, deren Elemente alle nicht negativ und nicht alle Null sind, wenn \(s = r\) ist, und dann sind die Unbekannten alle positiv.

Nun sei \(A\) unzerlegbar, aber \(A^m\) zerlegbar. Nach passender Umstellung der Reihen von \(A\) können wir also
\[A^m = \begin{array}{ccccc} R_{11} & 0 & 0 & 0 & . \\ R_{21} & R_{22} & 0 & 0 & . \\ R_{31} & R_{32} & R_{33} & 0 & . \\ R_{41} & R_{42} & R_{43} & R_{44} & . \\ . & . & . & . & . \end{array}\]
setzen, wo die Teilmatrizen \(R_{11},\penalty300  R_{22},\penalty300  \cdots\) unzerlegbar sind, und \(R_{\alpha\beta} = 0\) ist, falls \(\beta > \alpha\) ist.

Bestimmt man \(X\) und \(Y\), wie oben, so ist auch
\[A^m X = r^m X, \quad YA^m = r^m Y.\]
Sei \(m_\lambda\) der Grad von \(R_{\lambda\lambda}\), sei \(X_1\) das System der ersten \(m_1\) der Größen \(x_1, \cdots x_n\), \(X_2\) das der folgenden \(m_2\) usw. Dann ist\FA{q-F79-7-4}
\[\sum\limits_{\beta} R_{\alpha\beta} X_\beta = s X_\alpha, \quad \sum\limits_{\alpha} Y_\alpha R_{\alpha\beta} = s Y_\beta, \tag{4.}\]
wo \(s = r^m\) ist. Die ersten dieser Gleichungen lauten\FA{q-F79-7-5}
\[R_{11} X_1 = s X_1 \tag{5.}\]
und
\[\sum Y_\alpha R_{\alpha 1} = s Y_1, \quad \sum Y_\alpha R_{\alpha 1} X_1 = s Y_1 X_1,\]
also weil das erste Glied dieser Summe \(Y_1(R_{11} X_1) = s Y_1 X_1\) ist,
\[Y_2 R_{21} X_1 + Y_3 R_{31} X_1 + Y_4 R_{41} X_1 + \cdots = 0,\]
und da jedes Glied \(\geq 0\) ist, \(Y_2 R_{21} X_1 = 0\). Besteht die Matrix \(R_{21}\) aus den Größen \(c_{\varkappa\lambda}\), so besteht \(Y_2 R_{21} X_1\) aus der einen Größe \(\sum y_\varkappa c_{\varkappa\lambda} x_\lambda\). Da \(x_\lambda\) und \(y_\varkappa\) positiv sind, so ist \(c_{\varkappa\lambda} = 0\), also
\[R_{21} = 0, \quad R_{31} = 0, \quad R_{41} = 0, \cdots.\]
Demnach lauten die zweiten der Gleichungen \Go{de-q-F79-7-4}{(4.)}\FA{q-F79-7-6}
\[R_{22} X_2 = s X_2 \tag{6.}\]
und
\[\sum Y_\alpha R_{\alpha 2} = s Y_2, \quad \sum Y_\alpha R_{\alpha 2} X_2 = s Y_2 X_2.\] \NFolio{F79}{466}Da \(R_{12} = 0\) ist, so ist das erste Glied dieser Summe \(Y_2 R_{22} X_2 = s Y_2 X_2\), und mithin ist
\[R_{32} = 0, \quad R_{42} = 0, \quad R_{52} = 0, \cdots,\]
allgemein \(R_{\alpha\beta} = 0\), falls \(\alpha > \beta\) ist. Daher zerfällt
\[A^m = \begin{array}{cccc} R_{11} & 0 & 0 & \dots \\ 0 & R_{22} & 0 & \dots \\ 0 & 0 & R_{33} & \dots \\ \dots & \dots & \dots & \dots \end{array}\]
vollständig.

XII. \emph{Zerfällt eine Potenz einer unzerlegbaren Matrix, so ist sie vollständig zerlegbar.}

Ferner zeigen die Gleichungen \Go{de-q-F79-7-5}{(5.)} und \Go{de-q-F79-7-6}{(6.)}, daß jeder der unzerlegbaren Teile \(R_{\lambda\lambda}\) die Wurzel \(r^m\) hat.

Da \(r\) eine einfache Wurzel von \(A\) ist, so ist dies nur möglich, wenn \(A\) eine von \(r\) verschiedene Wurzel \(r'\) besitzt, deren \(m\)te Potenz \(r'^m = r^m\) ist. Folglich ist \(|r'| = r\) und \(A\) imprimitiv.

Wenn also \(A\) primitiv ist, so ist jede Potenz von \(A\) unzerlegbar, und demnach, weil stets \(r'^m < r^m\)\Sic{f662} ist, primitiv. Ferner gibt es, wie schon oben gezeigt, eine Potenz \(A^m\), worin \(a_{11}^{(m)} > 0\) ist. Da außerdem \(A^m\) unzerlegbar ist, so ist nach den Überlegungen im Beweise des Satzes X eine Potenz von \(A^m\) positiv. Damit sind die Sätze IX und XI vollständig bewiesen. Aus der obigen Entwicklung ergibt sich noch das Resultat:

XIII. \emph{Ist \(A\) eine zerfallende Matrix, und haben sowohl die Gleichungen \(AX = rX\) als auch die Gleichungen \(YA = rY\) eine positive Lösung, so zerfällt \(A\) vollständig, und jeder unzerlegbare Teil von \(A\) hat die Maximalwurzel \(r\).}

\Head{\SecMark{F79-s8}{§ 8}§ 8.}
Wenn \(A\) unzerlegbar ist, so ist nach Satz III die Maximalwurzel der Gleichung \(A_{\alpha\alpha}(s) = 0\) \(q < r\). Ist \(q'\) irgendeine andre Wurzel dieser Gleichung, so ist \(|q'| \leq q < r\). Sei \(A\) imprimitiv und seien
\[r, \quad r', \quad r'', \cdots \tag{1.}\]
alle Wurzeln von \(A\), deren absoluter Betrag gleich \(r\) ist. Da \(|r'| > q\) ist, so ist \(A_{\alpha\alpha}(r')\) von Null verschieden, und da
\[A_{\alpha\beta}(r') A_{\beta\alpha}(r') = A_{\alpha\alpha}(r') A_{\beta\beta}(r')\]
ist, so ist es auch \(A_{\alpha\beta}(r')\). Mithin haben die \(n\) linearen Gleichungen
\[AZ = r'Z\]
nur eine Lösung, und deren Elemente \(z_1, \cdots z_n\) sind alle von Null verschieden. Dann ist aber auch\NFolio{F79}{467}
\[A^m Z = r'^m Z,\]
also
\[R_{11} Z_1 = r'^m Z_1, \quad R_{22} Z_2 = r'^m Z_2, \cdots.\]
Folglich hat jeder der unzerlegbaren Teile \(R_{\lambda\lambda}\) die Wurzeln\FA{q-F79-8-2}
\[r^m, \quad r'^m, \quad r''^m, \cdots. \tag{2.}\]
Sind diese nicht alle gleich \(r^m\), so ist jeder Teil \(R_{\lambda\lambda}\) imprimitiv, und mithin zerfällt eine Potenz von \(A^m\) in eine größere Anzahl von Teilen wie \(A^m\). Da die Anzahl der Teile nicht \(> n\) sein kann, so muß es eine Potenz \(A^m\) geben, die in lauter primitive Teile zerfällt. Dann ist \(r^m = r'^m = r''^m = \cdots\), und folglich sind\FA{q-F79-8-3}
\[1, \quad \frac{r'}{r}, \quad \frac{r''}{r}, \cdots \tag{3.}\]
Wurzeln der Gleichung \(\varrho^m = 1\).

In jedem unzerlegbaren Teile \(R_{\lambda\lambda}\) von \(A^m\) ist \(r^m\) die größte positive Wurzel, also einfach. Die Anzahl dieser Teile ist demnach gleich der Anzahl der Größen \Go{de-q-F79-8-2}{(2.)}, die gleich \(r^m\) sind. Wählt man \(m\) so, daß die Einheitswurzeln \Go{de-q-F79-8-3}{(3.)} alle der Gleichung \(\varrho^m = 1\) genügen, so sind die Größen \Go{de-q-F79-8-2}{(2.)} alle gleich \(r^m\), \(R_{\lambda\lambda}\) hat keine von \(r^m\) verschiedene Wurzel vom absoluten Betrage \(r^m\) und ist daher primitiv.

Der kleinste Exponent \(k\), wofür \(A^k\) in lauter primitive Teile \(R_{\lambda\lambda}\) zerfällt, ist folglich gleich dem kleinsten Exponenten \(k\), wofür die Größen \Go{de-q-F79-8-3}{(3.)} alle der Gleichung \(\varrho^k = 1\) genügen. Ist dann \(m\) nicht durch \(k\) teilbar, so genügen die Größen \Go{de-q-F79-8-3}{(3.)} nicht alle der Gleichung \(\varrho^m = 1\), sind die Größen \Go{de-q-F79-8-2}{(2.)} nicht alle gleich \(r^m\), ist jeder Teil \(R_{\lambda\lambda}\) von \(A^m\) imprimitiv, sind die Hauptelemente von \(R_{\lambda\lambda}\) alle Null.

Ist also \(m\) nicht durch \(k\) teilbar, so verschwindet die Summe der Hauptelemente von \(A^m\)
\[s_m = r^m + r_1^m + \cdots + r_{n-1}^m = 0.\]
Mithin ist auch \(c_m = 0\), wenn
\[\varphi(s) = s^n + c_1 s^{n-1} + \cdots + c_n\]
ist. Dies folgt aus den \textsc{Newton}schen Formeln
\[s_m + c_1 s_{m-1} + \cdots + c_{m-1} s_1 + m c_m = 0.\]
Denn wenn es für \(c_1, \cdots c_{m-1}\) schon bewiesen ist, so ist in jedem der \(m\) ersten Glieder \(c_\varkappa s_\lambda\) entweder \(c_\varkappa = 0\) oder \(s_\lambda = 0\), weil \(\varkappa + \lambda = m\) ist, also \(\varkappa\) und \(\lambda\) nicht beide durch \(k\) teilbar sind. Folglich ist auch \(c_m = 0\). Demnach ist
\[\varphi(s) = s^n + a_1 s^{n-k} + a_2 s^{n-2k} + \cdots. \tag{4.}\] \NFolio{F79}{468}Ist also \(\varrho\) irgendeine Wurzel der Gleichung \(\varrho^k = 1\), so ist \(r' = \varrho r\) eine Wurzel der Gleichung \(\varphi(s) = 0\). Ferner ist
\[\varphi'(r') = \varrho^{n-1} \varphi'(r),\]
und mithin ist \(r'\), ebenso wie \(r\), eine einfache Wurzel. Daher stimmen die Größen \Go{de-q-F79-8-3}{(3.)} mit den \(k\) verschiedenen Wurzeln der Gleichung \(\varrho^k = 1\) überein, und ihre Anzahl ist gleich \(k\).

XIV. \emph{Die charakteristische Funktion einer unzerlegbaren Matrix \(A\) sei}
\[\varphi(s) = s^n + a' s^{n'} + a'' s^{n''} + \cdots,\]
\emph{wo \(n > n' > n'' > \cdots\) ist, und \(a',\penalty300  a'',\penalty300  \cdots\) von Null verschieden sind. Der größte gemeinsame Divisor der Differenzen \(n - n',\penalty300  n' - n'',\penalty300  \cdots\) sei \(k\). Ist dann \(k = 1\), so ist \(A\) primitiv. Ist aber \(k > 1\), so ist \(A\) imprimitiv, \(A^k\) ist die niedrigste Potenz von \(A\), die in lauter primitive Teile (vollständig) zerfällt, und die Anzahl dieser Teile ist ebenfalls gleich \(k\). Setzt man}
\[\varphi(s) = s^n + a_1 s^{n-k} + a_2 s^{n-2k} + \cdots + a_m s^{n-mk}, \; \psi(s) = s^m + a_1 s^{m-1} + a_2 s^{m-2} + \cdots + a_m,\]
\emph{so hat die Gleichung \(\psi(s) = 0\) eine positive Wurzel, die einfach ist und absolut größer als jede andere ihrer Wurzeln.}

Der letzte Teil dieses Satzes zeigt am deutlichsten die geringe Modifikation, womit sich die Eigenschaften der positiven Matrizen auf imprimitive übertragen, während sie für primitive ganz unverändert gültig bleiben.

Die Zahl \(n - n' = h\) ist die kleinste Zahl, wofür

\Center{die Hauptelemente von \(A^h\)}
oder

\Center{die zyklischen Produkte \(a_{\alpha\beta} a_{\beta\gamma} a_{\gamma\delta} \cdots a_{\vartheta\alpha}\) von \(h\) Faktoren}
oder

\Center{die Hauptunterdeterminanten \(h\)ten Grades von \(A\)}
nicht sämtlich verschwinden.

Für irgendeine nicht negative Matrix ist jede dieser drei Bedingungen damit äquivalent, daß \(c_h\) der erste nicht verschwindende Koeffizient in \(\varphi(s) = s^n + c_1 s^{n-1} + c_2 s^{n-2} + \cdots\) ist.

Ist nun \(A\) unzerlegbar, so ist \(A\) primitiv oder imprimitiv, je nachdem \(A^h\) unzerlegbar oder zerlegbar ist.

Um diese Untersuchungen an einem Beispiel zu erläutern, sei \(\varphi(s) = s^n - a\), wo \(a\) nicht Null ist. Dann ist \(s_1 = 0,\penalty300  s_2 = 0,\penalty300  \cdots s_{n-1} = 0\), aber \(s_n\) von Null verschieden. Nun ist
\[s_1 = \sum a_{\alpha\alpha}, \quad s_2 = \sum a_{\alpha\beta} a_{\beta\alpha}, \quad s_3 = \sum a_{\alpha\beta} a_{\beta\gamma} a_{\gamma\alpha}, \cdots.\]
Mithin ist jedes zyklische Produkt von weniger als \(n\) Faktoren
\[a_{\alpha\beta} a_{\beta\gamma} a_{\gamma\delta} \cdots a_{\vartheta\alpha} = 0,\] \NFolio{F79}{469}aber nicht jedes von \(n\) Faktoren. Durch Umstellung der Reihen kann man bewirken, daß\FA{q-F79-8-4b}
\[a_{12} a_{23} a_{34} \cdots a_{n-1,n} a_{n1} > 0 \tag{4.}\]
ist. Da \(a_{12} > 0\) ist, so ist \(a_{21} = 0\), da \(a_{34} a_{45} > 0\) ist, so ist \(a_{53} = 0\), da \(a_{n-2,n-1} a_{n-1,n} a_{n1} a_{12} > 0\) ist, so ist \(a_{2,n-2} = 0\). So erkennt man, daß alle Elemente von \(A\) verschwinden, mit Ausnahme der \(n\) Elemente des Produkts \Go{de-q-F79-8-4b}{(4.)}. Für \(n = 4\) ist also\FA{q-F79-8-5}
\[A = \left(\begin{array}{cccc} 0 & a_{12} & 0 & 0 \\ 0 & 0 & a_{23} & 0 \\ 0 & 0 & 0 & a_{34} \\ a_{41} & 0 & 0 & 0 \end{array}\right). \tag{5.}\]

Ist \(A\) irgendeine nicht negative Matrix, und ist wie oben \(c_h\) der erste nicht verschwindende Koeffizient von \(\varphi(s)\), so kann jede Hauptunterdeterminante \(h\)ten Grades von \(A\), die von Null verschieden ist, durch Umstellung ihrer Reihen auf die Gestalt \Go{de-q-F79-8-5}{(5.)} gebracht werden.

\Head{\SecMark{F79-s9}{§ 9}§ 9.}
Jeder der \(k\) unzerlegbaren Teile \(R_{\lambda\lambda}\) von \(A^k\) ist primitiv. Mithin ist \(R_{\lambda\lambda}^l\) positiv, sobald \(l\) eine gewisse Grenze übersteigt. In einer Potenz von \(A^k\), etwa in \(A^{kp} = P\) sind folglich die Teile \(R_{\lambda\lambda}^p = P_{\lambda\lambda}\) alle positiv.

Man teile die Matrix \(A^m = M\) entsprechend in Submatrizen
\[M = \left(\begin{array}{cccc} M_{11} & M_{12} & \cdots & M_{1k} \\ M_{21} & M_{22} & \cdots & M_{2k} \\ \dots & \dots & \dots & \dots \\ M_{k1} & M_{k2} & \cdots & M_{kk} \end{array}\right).\]
Ist \(m_\lambda\) der Grad von \(R_{\lambda\lambda}\), so ist z. B. \(M_{12}\) die Matrix der Elemente aus den Zeilen \(1,\penalty300  2,\penalty300  \cdots m_1\) und den Spalten \(m_1 + 1, \cdots m_1 + m_2\) von \(M\). Ist nun \(m\) nicht durch \(k\) teilbar, so ist es auch \(m + kp\) nicht. Folglich verschwinden alle Hauptelemente der Matrix \(MP\), also auch von \(M_{\alpha\alpha} P_{\alpha\alpha}\). Ist \(M_{\alpha\alpha} = U\), \(P_{\alpha\alpha} = V\), so ist \(\sum\limits_{\lambda} u_{\varkappa\lambda} v_{\lambda\varkappa} = 0\), \(u_{\varkappa\lambda} v_{\lambda\varkappa} = 0\), und weil \(v_{\lambda\varkappa} > 0\) ist, \(u_{\varkappa\lambda} = 0\), d. h. \(M_{\alpha\alpha} = 0\).

Ist daher
\[A = \left(\begin{array}{cccc} L_{11} & L_{12} & \cdots & L_{1k} \\ L_{21} & L_{22} & \cdots & L_{2k} \\ \dots & \dots & \dots & \dots \\ L_{k1} & L_{k2} & \cdots & L_{kk} \end{array}\right),\]
so ist zunächst \(L_{\alpha\alpha} = 0\).

\NFolio{F79}{470}Ist \(k > 2\), so sind in der Matrix \(M = APA\) die Submatrizen
\[M_{\alpha\alpha} = \sum\limits_{\beta} L_{\alpha\beta} P_{\beta\beta} L_{\beta\alpha} = 0,\]
mithin ist \(L_{\alpha\beta} P_{\beta\beta} L_{\beta\alpha} = 0\), oder wenn man \(L_{\alpha\beta} = U\), \(P_{\beta\beta} = V\), \(L_{\beta\alpha} = W\) setzt, \(UVW = 0\),
\[\sum\limits_{\varrho, \sigma} u_{\varkappa\varrho} v_{\varrho\sigma} w_{\sigma\lambda} = 0, \quad u_{\varkappa\varrho} v_{\varrho\sigma} w_{\sigma\lambda} = 0, \quad u_{\varkappa\varrho} w_{\sigma\lambda} = 0,\]
also entweder \(U = 0\) oder \(W = 0\). Daher ist entweder \(L_{\alpha\beta}\) oder \(L_{\beta\alpha} = 0\).

Ist \(k > 3\), so sind in der Matrix \(M = APAPA\) die Submatrizen
\[M_{\alpha\alpha} = \sum\limits_{\beta, \gamma} L_{\alpha\beta} P_{\beta\beta} L_{\beta\gamma} P_{\gamma\gamma} L_{\gamma\alpha} = 0,\]
also \((L_{\alpha\beta} P_{\beta\beta} L_{\beta\gamma}) P_{\gamma\gamma} L_{\gamma\alpha} = 0\), demnach entweder \(L_{\gamma\alpha} = 0\) oder \(L_{\alpha\beta} P_{\beta\beta} L_{\beta\gamma} = 0\), mithin entweder \(L_{\beta\gamma} = 0\) oder \(L_{\alpha\beta} = 0\).

Sind allgemein \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta,\penalty300  \cdots \vartheta\) \(m < k\) verschiedene Indizes, so verschwindet eine der Submatrizen
\[L_{\alpha\beta}, L_{\beta\gamma}, L_{\gamma\delta}, \cdots L_{\vartheta\alpha}.\]
Dies gilt aber nicht für jeden Zyklus von \(k\) Matrizen. Sonst ist \(A^k = 0\), \(\varphi(s) = s^n\), \(r = 0\), und \(A\) zerfällt in \(n\) Teile. Denn jede der hier betrachteten Submatrizen von \(A^k\) ist eine Summe von Produkten von \(k\) Faktoren
\[L_{\alpha\beta} L_{\beta\gamma} L_{\gamma\delta} \cdots L_{\varkappa\lambda} L_{\lambda\mu} L_{\mu\nu}.\]
Da jeder Index einen der Werte \(1,\penalty300  2,\penalty300  \cdots k\) hat, so müssen von den den\Sic{f663} \(k + 1\) Indizes \(\alpha,\penalty300  \beta,\penalty300  \cdots \mu,\penalty300  \nu\) mindestens zwei einander gleich sein. Ist z. B. \(\beta = \mu\), so verschwindet eine der Matrizen des Zyklus
\[L_{\beta\gamma}, L_{\gamma\delta}, \cdots L_{\varkappa\lambda}, L_{\lambda\beta} (= L_{\lambda\mu}),\]
und folglich auch das Produkt.

Durch Umstellung der Reihen kann man bewirken, daß keine der Matrizen
\[L_{12}, L_{23}, L_{34}, \cdots L_{k-1,k}, L_{k,1}\]
verschwindet. Dann erkennt man wie am Schluß des \Go{de-F79-s8}{§ 8}, daß alle andern Submatrizen \(L_{\alpha\beta} = 0\) sind. Demnach ist z. B. für \(k = 4\)
\[A = \left(\begin{array}{cccc} 0 & L_{12} & 0 & 0 \\ 0 & 0 & L_{23} & 0 \\ 0 & 0 & 0 & L_{34} \\ L_{41} & 0 & 0 & 0 \end{array}\right),\]
und daraus folgt
\[R_{\lambda\lambda} = L_{\lambda,\lambda+1} L_{\lambda+1,\lambda+2} \cdots L_{k-1,k} L_{k,1} L_{12} \cdots L_{\lambda-1,\lambda}. \tag{1.}\]

\NFolio{F79}{471}\Head{\SecMark{F79-s10}{§ 10}§ 10.}
Sind \(P\) und \(Q\) zwei Matrizen \(n\)ten Grades, und ist \(|P|\) nicht Null, so ist
\[P^{-1}(PQ)P = QP\]
und mithin\FA{q-F79-10-1}
\[|sE - PQ| = |sE - QP|. \tag{1.}\]
Sind die Elemente von \(P\) unabhängige Variable, so gilt diese Gleichung für alle Werte der Veränderlichen, für die \(|P|\) von Null verschieden ist, und daher gilt sie identisch. (Die beiden Determinanten \Go{de-q-F79-10-1}{(1.)} brauchen aber nicht in den Elementarteilern übereinzustimmen.)

Ist \(P\) eine Matrix von \(m\) Zeilen und \(n\) Spalten, \(Q\) eine Matrix von \(n\) Zeilen und \(m\) Spalten, so hat \(PQ\) den Grad \(m\), \(QP\) den Grad \(n\). Seien \(\varphi(s)\) und \(\psi(s)\) ihre charakteristischen Funktionen. Ist etwa \(m < n\), so füge man zu den \(m\) Zeilen von \(P\) noch \(n - m\) Zeilen von je \(n\) verschwindenden Elementen und zu den \(m\) Spalten von \(Q\) noch \(n - m\) solche Spalten. Gehen so \(P\) und \(Q\) in \(P_0\) und \(Q_0\) über, so ist \(Q_0 P_0 = QP\), während \(P_0 Q_0\) aus \(PQ\) durch Hinzufügung von \(n - m\) Zeilen und Spalten verschwindender Elemente entsteht. Daher ist
\[\psi(s) = |sE - QP| = |sE - Q_0 P_0| = |sE - P_0 Q_0| = s^{n-m} \varphi(s).\]

Setzt man
\[L_{\varkappa,\varkappa+1} L_{\varkappa+1,\varkappa+2} \cdots L_{\lambda-1,\lambda} = P, \quad L_{\lambda,\lambda+1} L_{\lambda+1,\lambda+2} \cdots L_{\varkappa-1,\varkappa} = Q,\]
so ist
\[R_{\varkappa\varkappa} = PQ, \quad R_{\lambda\lambda} = QP.\]
Ist \(\varphi_\lambda(s)\) die charakteristische Funktion von \(R_{\lambda\lambda}\), und ist \(m_\varkappa\) die kleinste der Zahlen \(m_1,\penalty300  m_2,\penalty300  \cdots m_\varkappa\)\Sic{f664}, so ist
\[\varphi_\lambda(s) = s^{m_\lambda - m_\varkappa} \varphi_\varkappa(s),\]
oder wenn man \(m_\varkappa = m\) und \(\varphi_\varkappa(s) = \psi(s)\) setzt,
\[\varphi_\lambda(s) = s^{m_\lambda - m} \psi(s), \; (s - r^k)(s - r_1^k) \cdots (s - r_{n-1}^k) = \prod \varphi_\lambda(s) = s^{n-mk} \psi(s)^k.\]
Von den \(n\) Wurzeln \(r,\penalty300  r_1,\penalty300  \cdots r_{n-1}\) der Gleichung \(\varphi(s) = 0\) verschwinden also mindestens \(n - mk\). Ist
\[\varphi(s) = s^n + a_1 s^{n-k} + a_2 s^{n-2k} + \cdots + a_m s^{n-mk} = s^{n-mk}(s^k - r^k)(s^k - r_1^k) \cdots (s^k - r_{m-1}^k),\]
so ist die Funktion, deren Wurzeln die \(k\)ten Potenzen der Wurzeln von \(\varphi(s)\) sind,
\[s^{n-mk}(s - r^k)^k (s - r_1^k)^k \cdots (s - r_{m-1}^k)^k.\]
Folglich ist
\[\psi(s) = (s - r^k)(s - r_1^k) \cdots (s - r_{m-1}^k)\]
oder\NFolio{F79}{472}
\[\psi(s) = s^m + a_1 s^{m-1} + a_2 s^{m-2} + \cdots + a_m, \tag{2.}\]
und allgemein ist
\[\varphi_\lambda(s) = s^{m_\lambda} + a_1 s^{m_\lambda - 1} + a_2 s^{m_\lambda - 2} + \cdots + a_m s^{m_\lambda - m}. \tag{3.}\]

\Head{\SecMark{F79-s11}{§ 11}§ 11.}
Aus den Eigenschaften der unzerlegbaren Matrizen lassen sich analoge Eigenschaften der zerlegbaren herleiten. So gilt der Satz:

XV. \emph{Ist \(r\) die Maximalwurzel einer nicht negativen Matrix, so sind die Wurzeln von \(A\), die absolut gleich \(r\) sind, die sämtlichen Wurzeln einer Gleichung der Form}
\[(s^k - r^k)(s^l - r^l)(s^m - r^m) \cdots = 0.\]
Genügt also der charakteristischen Gleichung \(\varphi(s) = 0\) eine Größe \(\varrho r\), die der Maximalwurzel, \(r\) absolut gleich ist, so ist \(\varrho\) eine Einheitswurzel; der Gleichung \(\varphi(s) = 0\) genügt dann auch das Produkt aus \(r\) und jeder Potenz von \(\varrho\).

Anknüpfend an den Anfang des \Go{de-F79-s7}{§ 7} will ich jetzt auch für eine zerlegbare Matrix \(A\) untersuchen, unter welchen Bedingungen die \(n\) linearen Gleichungen \(AX = sX\) eine Lösung haben, worin \(x_1, \cdots x_n\) alle \(\geq 0\), aber nicht alle \(= 0\) sind. Ich schreibe diese Gleichungen in der Form\FA{q-F79-11-1}
\[\begin{array}{llllll} L_{11} X_1 & & & & & = s X_1, \\ L_{21} X_1 & + L_{22} X_2 & & & & = s X_2, \\ L_{31} X_1 & + L_{32} X_2 & + L_{33} X_3 & & & = s X_3, \\ \dots & \dots & \dots & \dots & & \dots \\ L_{m1} X_1 & + L_{m2} X_2 & + L_{m3} X_3 & + \cdots & + L_{mm} X_m & = s X_m. \end{array} \tag{1.}\]
Sei \(r_\varkappa\) die Maximalwurzel der unzerlegbaren Matrix \(L_{\varkappa\varkappa}\). Ist dann \(s\) keiner der Größen \(r_1,\penalty300  r_2,\penalty300  \cdots r_m\) gleich, so ist nach der ersten Gleichung \(X_1 = 0\), dann nach der zweiten \(X_2 = 0\), usw.

Ferner ist bei einer nicht negativen Lösung \(X\) immer entweder \(X_\varkappa = 0\) oder \(X_\varkappa > 0\), d. h. von den Unbekannten, die das Teilsystem \(X_\varkappa\) bilden, können nicht einige \(= 0\), andere \(> 0\) sein. Denn ist \(s > r_\varkappa\), so ist
\[(sE_\varkappa - L_{\varkappa\varkappa})^{-1} = P\]
eine positive Matrix und\FA{q-F79-11-2}
\[X_\varkappa = (sE_\varkappa - L_{\varkappa\varkappa})^{-1} (L_{\varkappa 1} X_1 + \cdots + L_{\varkappa,\varkappa-1} X_{\varkappa-1}) = PZ, \tag{2.}\]
wo \(Z \geq 0\) ist. \(X_\varkappa\) besteht also aus den Größen \(\sum\limits_{\beta} p_{\alpha\beta} z_\beta\). Da stets \(p_{\alpha\beta} > 0\) ist, so ist \(X_\varkappa > 0\), außer wenn \(Z = 0\) ist. Dann ist \(X_\varkappa = 0\).

Ist aber \(s \leq r_\varkappa\), so sei \(Y_\varkappa\) eine positive Lösung der Gleichung
\[Y_\varkappa L_{\varkappa\varkappa} = r_\varkappa Y_\varkappa.\] \NFolio{F79}{473}Dann ist
\[Y_\varkappa (L_{\varkappa 1} X_1 + \cdots + L_{\varkappa,\varkappa-1} X_{\varkappa-1} + (r_\varkappa - s) X_\varkappa) = 0, \tag{3.}\]
also da \(Y_\varkappa > 0\) ist und jeder Summand \(\geq 0\) ist,\FA{q-F79-11-4}
\[L_{\varkappa 1} X_1 = 0, \cdots L_{\varkappa,\varkappa-1} X_{\varkappa-1} = 0, \quad (r_\varkappa - s) X_\varkappa = 0, \tag{4.}\]
mithin\FA{q-F79-11-5}
\[X_\varkappa = 0, \text{ wenn } s < r_\varkappa \tag{5.}\]
ist. Ist aber \(s = r_\varkappa\), so folgt aus \Go{de-q-F79-11-4}{(4.)} und der \(\varkappa\)ten Gleichung \Go{de-q-F79-11-1}{(1.)} \(L_{\varkappa\varkappa} X_\varkappa = r_\varkappa X_\varkappa\), und daher ist entweder \(X_\varkappa = 0\) oder \(X_\varkappa > 0\).

Sollen nun die Gleichungen \Go{de-q-F79-11-1}{(1.)} eine nicht negative Lösung haben, so muß eine der Wurzeln \(r_1,\penalty300  r_2,\penalty300  \cdots r_m\) gleich \(s\) sein. Sind es mehrere, so bezeichne ich im folgenden stets mit \(r_\lambda\) die, deren Index \(\lambda\) am größten ist. Wenn dann\FA{q-F79-11-6}
\[r_\lambda > r_{\lambda+1}, \quad r_\lambda > r_{\lambda+2}, \quad \cdots r_\lambda > r_m \tag{6.}\]
ist, so haben die Gleichungen \Go{de-q-F79-11-1}{(1.)} eine nicht negative Lösung. (Ist \(\lambda = m\), so fallen die Bedingungen \Go{de-q-F79-11-6}{(6.)} weg.) Denn man setze \(X_1 = 0, \cdots X_{\lambda-1} = 0\) und wähle für \(X_\lambda\) die positive Lösung der Gleichung \(L_{\lambda\lambda} X_\lambda = r_\lambda X_\lambda\). Dann ergibt sich aus der \((\lambda + 1)\)ten Gleichung \Go{de-q-F79-11-1}{(1.)}, weil \(s > r_{\lambda+1}\) ist, nach \Go{de-q-F79-11-2}{(2.)} eine ganz bestimmte Matrix \(X_{\lambda+1}\), die \(> 0\) oder \(= 0\) ist, aus der \((\lambda + 2)\)ten \(X_{\lambda+2}\) usw.

Es ist möglich, daß die Gleichungen \Go{de-q-F79-11-1}{(1.)} auch bei anderer Anordnung der Gleichungen und der Unbekannten \(X_1,\penalty300  X_2,\penalty300  \cdots X_m\) dieselbe Gestalt haben, falls nämlich einige der Matrizen \(L_{\alpha\beta}\) \((\alpha > \beta)\) Null sind. Dann genügt es, wenn die Bedingungen \Go{de-q-F79-11-6}{(6.)} für irgendeine der möglichen Anordnungen erfüllt sind.

Wenn sie aber für keine erfüllt sind, so haben die Gleichungen \(AX = sX\), wie ich jetzt zeigen will, keine Lösung der betrachteten Art. Denn von den Matrizen \(X_1,\penalty300  X_2,\penalty300  \cdots X_m\) muß mindestens eine verschwinden. Sonst folgt aus der ersten Gleichung \Go{de-q-F79-11-1}{(1.)} \(s = r_1\) und aus \Go{de-q-F79-11-5}{(5.)} \(s \geq r_2, \cdots s \geq r_m\), und demnach sind die Bedingungen \Go{de-q-F79-11-6}{(6.)} (spätestens für \(\lambda = m\)) erfüllt.

Ist nun zunächst \(X_1 = 0\), so lauten die Gleichungen \Go{de-q-F79-11-1}{(1.)}\FA{q-F79-11-7}
\[\begin{array}{llll} L_{22} X_2 & & & = s X_2, \\ L_{32} X_2 & + L_{33} X_3 & & = s X_3, \\ \dots & \dots & \dots & \dots \end{array} \tag{7.}\]

Ist \(\lambda = 1\), so ist keine der Größen \(r_2,\penalty300  r_3,\penalty300  \cdots r_m\) gleich \(s\), und folglich ist \(X_2 = 0\), \(X_3 = 0\), \(\cdots X_m = 0\). Ist aber \(\lambda > 1\), so sind bei keiner der möglichen Anordnungen der Gleichungen \Go{de-q-F79-11-7}{(7.)} die Bedingungen \Go{de-q-F79-11-6}{(6.)} erfüllt. Da ihre Matrix nur aus \(m - 1\) Teilen besteht, so können wir für diese Gleichungen die behauptete Umkehrung schon \NFolio{F79}{474}als bewiesen voraussetzen, und schließen, daß \(X_2 = X_3 = \cdots = X_m = 0\) sein muß.

Wäre aber \(X_1 > 0, \cdots X_{\varkappa-1} > 0\) und zuerst \(X_\varkappa = 0\), so wäre
\[L_{\varkappa 1} X_1 + L_{\varkappa 2} X_2 + \cdots + L_{\varkappa, \varkappa-1} X_{\varkappa-1} = 0,\]
also, da kein Summand negativ, ist
\[L_{\varkappa 1} X_1 = 0, \quad L_{\varkappa 2} X_2 = 0, \cdots \quad L_{\varkappa, \varkappa-1} X_{\varkappa-1} = 0,\]
und mithin
\[L_{\varkappa 1} = 0, \quad L_{\varkappa 2} = 0, \cdots \quad L_{\varkappa, \varkappa-1} = 0.\]
Folglich kann man durch zyklische Vertauschung der ersten \(\varkappa\) Gleichungen und Unbekannten die \(\varkappa\)te Gleichung
\[L_{\varkappa\varkappa} X_\varkappa = s X_\varkappa\]
an die erste Stelle bringen, ohne daß die Gleichungen ihre Form ändern. Bei dieser Anordnung ist dann \(X_\varkappa\) das erste Teilsystem von \(X\), und \(X_\varkappa = 0\), und folglich verschwinden auch, wie oben gezeigt, alle andern Teilsysteme.

Ist \(s\) die größte der Wurzeln \(r_1,\penalty300  r_2,\penalty300  \cdots r_m\), so sind die Bedingungen \Go{de-q-F79-11-6}{(6.)} immer erfüllt. Daß dann die Gleichungen \Go{de-q-F79-11-1}{(1.)} eine nicht negative Lösung haben, ist schon im \Go{de-F79-s1}{§ 1} gezeigt worden.

\Head{\SecMark{F79-s12}{§ 12}§ 12.}
Daß eine Zerlegung einer Matrix \(A\) in unzerlegbare Teile nur in einer Weise möglich ist, kann man auf folgende Art einsehen. Jeder Teil von \(A\) ist durch die Hauptelemente (nicht ihre Werte, sondern ihre Indizes), die er enthält, vollständig bestimmt. Seien in zwei Zerlegungen \(Q\) und \(R\) zwei unzerlegbare Teile von \(A\), die ein Hauptelement gemeinsam haben. Es möge \(B\) ein unmittelbarer Teil von \(A\) heißen, wenn alle Elemente von \(A\) verschwinden, welche die Zeilen (oder Spalten) von \(B\) um\Sic{f665} die komplementären Spalten (oder Zeilen) enthalten. (Ein solcher ist z. B. in der Matrix \Go{de-q-F79-2-1}{(1.)} \Go{de-F79-s2}{§ 2} \(P\) und \(Q\), aber nicht \(R\).) Der zu \(B\) komplementäre Teil ist dann auch ein unmittelbarer.

Sei \(B\) ein solcher Teil, der \(Q\) enthält, \(C\) einer, der \(R\) enthält, dann können wir annehmen, daß die Zeilen (und Spalten) von \(B\) und \(C\) zusammen alle \(n\) Zeilen sind. Denn sonst sind \(B\) und \(C\) als unmittelbare Teile in einer Matrix enthalten, deren Grad kleiner als \(n\) ist, und für die wir es schon als erwiesen ansehen können, daß die unzerlegbaren Teile \(Q\) und \(R\) gleich sind, wenn sie ein Diagonalelement gemeinsam haben.

Es sind nun zwei (eigentlich vier) Fälle zu unterscheiden:

\NFolio{F79}{475}Erstens
\[A = \begin{array}{ccc} A_1 & B_1 & C_1 \\ A_2 & B_2 & C_2 \\ A_3 & B_3 & C_3 \end{array}, \quad B = \begin{array}{cc} A_1 & B_1 \\ A_2 & B_2 \end{array}, \quad C = \begin{array}{cc} A_1 & C_1 \\ A_3 & C_3 \end{array}.\]
\(A_1\) enthält alle Hauptelemente, die \(B\) und \(C\) gemeinsam haben. \(B\) ist ein unmittelbarer Teil von \(A\), weil die Elemente von \(A_3\) und \(B_3\) verschwinden, welche die \Sperr{Spalten} von \(B\) mit den komplementären Zeilen gemeinsam haben, \(C\) ist es, weil die Elemente von \(A_2\) und \(C_2\) verschwinden, welche die \Sperr{Spalten} von \(C\) mit den komplementären Zeilen gemeinsam haben. Weil \(A_2 = 0\) ist, ist \(A_1\) ein Teil von \(B\); weil \(A_3 = 0\) ist, ist \(A_1\) ein Teil von \(C\). Für die Matrizen \(B\) und \(C\) ist die Behauptung schon erwiesen. \(Q\) und \(R\) haben ein Hauptelement gemeinsam, also auch \(B\) und \(C\). Dies kommt demnach in \(A_1\) vor. Folglich ist \(Q\) ein Teil von \(A_1\), ebenso \(R\), und mithin ist \(Q = R\).

Zweitens
\[A = \begin{array}{ccc} A_1 & 0 & C_1 \\ A_2 & B_2 & 0 \\ 0 & 0 & C_3 \end{array}, \quad B = \begin{array}{cc} A_1 & 0 \\ A_2 & B_2 \end{array}, \quad C = \begin{array}{cc} A_1 & C_1 \\ 0 & C_3 \end{array}.\text{\Sic{f666}}\]
Hier verschwinden die Elemente von \(A_3\) und \(B_3\), welche die Spalten von \(B\) mit den komplementären Zeilen gemeinsam haben und die Elemente von \(B_1\) und \(B_3\), welche die \Sperr{Zeilen} von \(C\) mit den komplementären Spalten gemeinsam haben. Der Beweis ist derselbe.

Ein anderer Beweis desselben Satzes ist mehr algebraischer Natur. Die Zerlegbarkeit einer Matrix beruht darauf, daß gewisse Elemente außerhalb der Diagonale verschwinden, bleibt also ungeändert, wenn die nicht verschwindenden Elemente und alle Hauptelemente durch unabhängige Variable \(x_{\alpha\beta}\) ersetzt werden. Dadurch gehe die Determinante \(|A|\) in \(X\) über, eine ganze Funktion der unabhängigen Variabeln, die nicht verschwindet, weil sie das Glied \(x_{11} x_{22} \cdots x_{nn}\) enthält. Läßt sich \(X = PQ\) in zwei Faktoren zerlegen, die ganze Funktionen des\Sic{f667} Variabeln sind, so nenne ich \(X\) \emph{reduzibel.}

XII.\Sic{f668} \emph{Ist die nicht negative Matrix \(A\) unzerlegbar, so ist die ganze Funktion \(X\) irreduzibel.}

In \(X = PQ\) kommt die Variable \(x_{\alpha\alpha}\) wirklich vor, und \(X\) ist eine lineare Funktion von \(x_{\alpha\alpha}\). Daher kann \(x_{\alpha\alpha}\) nur in einem der beiden Faktoren \(P\) oder \(Q\) vorkommen. Es mögen \(x_{11}, \cdots x_{mm}\) in \(P\), \(x_{m+1,m+1} \cdots x_{nn}\) in \(Q\) vorkommen. In bezug auf diejenigen der Größen \(x_{\alpha 1},\penalty300  x_{\alpha 2},\penalty300  \cdots x_{\alpha n}\), die nicht Null sind, ist \(X\) eine homogene lineare Funktion. Daher kommen sie alle in demselben Faktor vor, der durch \(x_{\alpha\alpha}\) bestimmt ist, in \(P\), wenn \(\alpha \leq m\), in \(Q\), wenn \(\alpha > m\) ist. Dasselbe gilt von \(x_{1\beta},\penalty300  x_{2\beta},\penalty300  \cdots x_{n\beta}\). Ich nenne die Indizes \(\alpha, \beta\) ungleichartig, \NFolio{F79}{476}wenn einer \(\leq m\), der andere \(> m\) ist, aber gleichartig, wenn beide \(\leq m\) oder beide \(> m\) sind. Sind \(\alpha\) und \(\beta\) ungleichartig, so kommt demnach \(x_{\alpha\beta}\) weder in \(P\) noch in \(Q\) vor, also auch nicht in \(X = PQ\). Daraus folgt beiläufig, daß \(0 < m < n\) ist.

Daher ist \(x_{\alpha\beta} x_{\beta\alpha} = 0\). Denn sind \(\varrho,\penalty300  \sigma,\penalty300  \tau,\penalty300  \cdots\) die \(n - 2\) übrigen Indizes, so würde, wenn \(x_{\alpha\beta}\) und \(x_{\beta\alpha}\) beide nicht Null sind, in \(X\) das Glied \(x_{\alpha\beta} x_{\beta\alpha} x_{\varrho\varrho} x_{\sigma\sigma} x_{\tau\tau} \cdots\) vorkommen. Allgemeiner ist, wenn \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\) nicht alle gleichartig sind, das zyklische Produkt \(x_{\alpha\beta} x_{\beta\gamma} x_{\gamma\delta} \cdots x_{\vartheta\alpha} = 0\).

Ein solches Produkt bleibt bei zyklischer Vertauschung der Indizes ungeändert. Unter der gemachten Voraussetzung müssen von den Indizes \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\) zwei aufeinanderfolgende ungleichartig sein. Sind die Indizes nicht alle verschieden, und ist \(\alpha = \beta\), so ist das Produkt gleich \(x_{\alpha\alpha}(x_{\beta\gamma} x_{\gamma\delta} \cdots x_{\vartheta\beta})\), ist \(\alpha = \gamma\), gleich \((x_{\alpha\beta} x_{\beta\alpha})(x_{\gamma\delta} \cdots x_{\vartheta\gamma})\). In diesem Falle wäre nur die analoge Behauptung für ein zyklisches Produkt von weniger Faktoren zu beweisen, deren Indizes alle verschieden und nicht alle gleichartig sind. Wir können daher annehmen, daß alle Indizes verschieden sind, und daß \(\alpha\) und \(\beta\) ungleichartig sind.

Seien dann \(\alpha,\penalty300  \beta,\penalty300  \cdots \vartheta,\penalty300  \varrho,\penalty300  \sigma,\penalty300  \tau,\penalty300  \cdots\) die \(n\) verschiedenen Indizes. Wären \(x_{\alpha\beta},\penalty300  x_{\beta\gamma},\penalty300  \cdots x_{\vartheta\alpha}\) alle von Null verschieden, so würde \(X\) das Glied \(x_{\alpha\beta} x_{\beta\gamma} \cdots x_{\vartheta\alpha} x_{\varrho\varrho} x_{\sigma\sigma} x_{\tau\tau} \cdots\) enthalten, also die Variable \(x_{\alpha\beta}\), deren Indizes ungleichartig sind.

Sind \(\alpha\) und \(\beta\) ungleichartig, so ist \(x_{\alpha\beta} x_{\beta\varkappa} x_{\varkappa\alpha} = 0\), also auch \(x_{\alpha\beta} \sum\limits_{\varkappa} x_{\beta\varkappa} x_{\varkappa\alpha} = 0\) oder \(x_{\alpha\beta} x^{(2)}_{\beta\alpha} = 0\), allgemeiner \(x_{\alpha\varkappa} x_{\varkappa\beta} x_{\beta\lambda} x_{\lambda\mu} x_{\mu\alpha} = 0\), also auch \(\left(\sum\limits_{\varkappa} x_{\alpha\varkappa} x_{\varkappa\beta}\right)\left(\sum\limits_{\lambda, \mu} x_{\beta\lambda} x_{\lambda\mu} x_{\mu\alpha}\right) = 0\), oder \(x^{(2)}_{\alpha\beta} x^{(3)}_{\beta\alpha} = 0\), überhaupt
\[x^{(k)}_{\alpha\beta} x^{(l)}_{\beta\alpha} = 0,\]
daher sind entweder die Größen
\[x_{\alpha\beta}, \quad x^{(2)}_{\alpha\beta}, \quad x^{(3)}_{\alpha\beta}, \quad \cdots \quad x^{(n-1)}_{\alpha\beta}\]
sämtlich Null oder die Größen
\[x_{\beta\alpha}, \quad x^{(2)}_{\beta\alpha}, \quad x^{(3)}_{\beta\alpha}, \quad \cdots \quad x^{(n-1)}_{\beta\alpha}.\]
Legt man den Variabeln positive Werte bei, so folgt daraus nach Satz IV, daß \(A\), also auch \(X\) zerlegbar ist.

Wenn nun \(A\) in die unzerlegbaren Matrizen \(A_1,\penalty300  A_2,\penalty300  A_3,\penalty300  \cdots\) zerfällt, so zerfällt \(X\) entsprechend in die Determinanten \(X_1,\penalty300  X_2,\penalty300  X_3,\penalty300  \cdots\), und diese sind irreduzibel, und jede von ihnen kann durch die in \NFolio{F79}{477}ihr vorkommenden Hauptelemente charakterisiert werden. Da diese irreduzibeln Faktoren durch \(X\) vollständig bestimmt sind, so kann auch die Matrix \(A\) nur auf eine Art in unzerlegbare Teile zerfällt werden.

In einer Determinante kann man durch beliebige (auch nicht kogrediente) Umstellung der Zeilen und Spalten die Elemente jedes Gliedes in die Diagonale bringen. Folglich ergibt sich aus den obigen Erörterungen der Satz I.

\selectlanguage{german}\frenchspacing
\UnitStart{F80}{1}{1912c. Stridsbergs Beweis des Waringschen Satzes}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1912, pp.~666–670}
\NFolio{F80}{666}\ChapTitle{Über den \textsc{Stridsberg}schen Beweis des \textsc{Waring}schen Satzes.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Den berühmten \textsc{Hilbert}schen Beweis für den Satz von \textsc{Waring} hat \textsc{Hausdorff} in höchst scharfsinniger Weise erheblich vereinfacht (Math. Ann. Bd. 67). \textsc{Stridsberg} hat den glücklichen Gedanken gehabt, die von \textsc{Hausdorff} noch benutzten Integrale nach dem Vorbilde von \textsc{Gordan} durch Einführung einer symbolischen Potenz \(h^n\) zu vermeiden (Math. Ann. Bd. 72 S. 145). Nur an einer Stelle braucht er noch ein Integral, um zu zeigen, daß die \(m\) Größen \(\varrho_1, \cdots \varrho_m\), die durch die \(m\) linearen Gleichungen\FA{q-F80-0-1}
\[\sum\limits_{\lambda}{}_1^m \varrho_\lambda \vartheta_\lambda^\mu = h^\mu \qquad (\mu = 0, 1, \cdots m-1) \tag{1.}\]
bestimmt sind, \emph{positive} Werte haben. Aber auch zu diesem Resultate gelangt \textsc{Remak} (ebenda S. 153) auf algebraischem Wege: er beweist, daß\FA{q-F80-0-2}
\[F = \sum h^{\alpha+\beta} x_\alpha x_\beta \tag{2.}\]
eine \emph{positive} quadratische Form ist, indem er die Hauptunterdeterminanten ihrer Determinante berechnet.

Es bedarf aber, wie ich bemerkt habe, nur einer geringen Modifikation der Rechnungen von \textsc{Stridsberg}, um auf algebraischem Wege zu erkennen, daß die Größen \(\varrho_\varkappa\) positiv sind. Zur Auflösung der Gleichungen \Go{de-q-F80-0-1}{(1.)} verwendet \textsc{Stridsberg} nach dem Vorgange von \textsc{Hausdorff} die Funktion \((2m-2)\)ten Grades \(\left(\frac{H_m(x)}{x-\vartheta}\right)^2\). Statt dessen benutze ich, was ja auch natürlicher ist, die Funktion \((m-1)\)ten Grades \(\frac{H_m(x)}{x-\vartheta}\) und spare so auch den Nachweis, daß die Gleichungen \Go{de-q-F80-0-1}{(1.)} auch für \(\mu = m,\penalty300  m+1,\penalty300  \cdots 2m-1\) gelten. Endlich umgehe ich den Beweis von \textsc{Remak} dafür, daß \(F\) eine positive Form ist, dadurch, daß ich statt \(F\) die reziproke Form benutze.

\NFolio{F80}{667}Die symbolische Potenz \(h^n\) definiert \textsc{Stridsberg} durch die Gleichungen
\[h^{2n} = \frac{(2n)!}{n!}, \quad h^{2n+1} = 0, \tag{3.}\]
also durch die Rekursionsformel
\[h^{n+1} = 2nh^{n-1}, \quad h^0 = 1, \quad h^1 = 0.\]
Ist daher \(f(z)\) eine ganze Funktion der Variabeln \(z\), so ist\FA{q-F80-0-4}
\[hf(h) = 2f'(h). \tag{4.}\]
Folglich ist, wenn \(h = h_1 = h_2 = \cdots\) ist,
\[h_1(h_1x_1 + x_2 + \cdots + x_r)^n = 2nx_1(h_1x_1 + x_2 + \cdots + x_r)^{n-1},\]
oder wenn man \(x_2, \cdots x_r\) durch \(h_2x_2, \cdots h_rx_r\) ersetzt,
\[h_\varrho(h_1x_1 + h_2x_2 + \cdots + h_rx_r)^n = 2nx_\varrho(h_1x_1 + h_2x_2 + \cdots + h_rx_r)^{n-1}.\]
Multipliziert man mit \(x_\varrho\) und addiert die \(r\) Gleichungen, so findet man
\[(h_1x_1 + \cdots + h_rx_r)^{n+1} = 2n(x_1^2 + \cdots + x_r^2)(h_1x_1 + \cdots + h_rx_r)^{n-1}\]
und daraus durch wiederholte Anwendung
\[(h_1x_1 + \cdots + h_rx_r)^m = h^m(x_1^2 + \cdots + x_r^2)^{\frac{m}{2}}. \tag{5.}\]
Setzt man \(r = 2\), \(x_2 = ix_1\), so erhält man, falls \(m > 0\) ist,\FA{q-F80-0-6}
\[(h + h'i)^m = 0. \tag{6.}\]

Ist also\Fn{Andere Darstellungen dieser Funktionen sind \[\frac{H_{2m}(x)}{h^{2m}} = \left(\frac{x^2}{h^2} - 1\right)^m, \quad \frac{H_{2m-1}(x)}{h^{2m}} = \frac{x}{h^2}\left(\frac{x^2}{h^2} - 1\right)^{m-1}.\]}
\[H_m(x) = (x + ih)^m, \quad H_0 = 1, \quad H_1 = x, \tag{7.}\]
so ist\FA{q-F80-0-8}
\[H_m(h) = 0 \qquad (m > 0). \tag{8.}\]

Aus \Go{de-q-F80-0-4}{(4.)} erhält man für \(f(z) = (x + iz)^{m-1}\)
\[h(x + ih)^{m-1} = 2i(m-1)(x + ih)^{m-2}\]
oder
\[(x + ih)^m - x(x + ih)^{m-1} + 2(m-1)(x + ih)^{m-2} = 0,\]
demnach\FA{q-F80-0-9}
\[H_m(x) - xH_{m-1}(x) + 2(m-1)H_{m-2}(x) = 0, \tag{9.}\]
oder weil\FA{q-F80-0-10}
\[H'_m(x) = mH_{m-1}(x) \tag{10.}\]
ist,
\[mH_m(x) - xH'_m(x) + 2H''_m(x) = 0. \tag{11.}\]

\NFolio{F80}{668}Bis hierher stimmt die Entwicklung, von kleinen formalen Änderungen abgesehen, völlig mit der des Hrn. \textsc{Stridsberg} überein. Jetzt setze ich\FA{q-F80-0-12}
\[H_m(x)H_{m-1}(y) - H_m(y)H_{m-1}(x) = (x-y)G_m(x, y). \tag{12.}\]
Dann folgt aus der Gleichung \Go{de-q-F80-0-9}{(9.)} und der Gleichung
\[H_m(y) - yH_{m-1}(y) + 2(m-1)H_{m-2}(y) = 0\]
die Rekursionsformel
\[G_m(x, y) = H_{m-1}(x)H_{m-1}(y) + 2(m-1)G_{m-1}(x, y),\]
und mithin ist\FA{q-F80-0-13}
\[\begin{gathered} G_m(x, y) = H_{m-1}(x)H_{m-1}(y) + 2(m-1)H_{m-2}(x)H_{m-2}(y) \\ + 4(m-1)(m-2)H_{m-3}(x)H_{m-3}(y) + \cdots + 2^{m-2}(m-1)! \quad H_1(x)H_1(y) \\ + 2^{m-1}(m-1)! \quad H_0(x)H_0(y). \end{gathered} \tag{13.}\]

Die Koeffizienten von \(H_m(x)\) sind reell. Ist also \(\vartheta\) eine Wurzel der Gleichung \(H_m(x) = 0\) und \(\vartheta'\) die konjugiert komplexe Wurzel, so ist nach dieser Formel \(G_m(\vartheta, \vartheta')\) von Null verschieden, nach \Go{de-q-F80-0-12}{(12.)} aber \((\vartheta - \vartheta')G_m(\vartheta, \vartheta') = 0\), und folglich ist \(\vartheta\) reell\Fn{Diese Variante des Beweises, die auch für die Kugelfunktionen benutzt werden kann, kommt darauf hinaus, die Methode von \textsc{Sturm} durch das Verfahren zu ersetzen, das auf der Berechnung der \emph{Signatur} einer quadratischen Form beruht.}.

Setzt man \(H_m(x) = H(x)\), so ergibt sich aus \Go{de-q-F80-0-13}{(13.)} für ein reelles \(y = x\)
\[H'(x)^2 - H(x)H''(x) > 2^{m-1}m!.\text{\Sic{f669}}\]
Folglich hat die Gleichung \(H(x) = 0\) keine mehrfache Wurzel, ihre \(m\) Wurzeln \(\vartheta_1,\penalty300  \vartheta_2,\penalty300  \cdots \vartheta_m\) sind alle untereinander verschieden.

In Verbindung mit der Eigenschaft \Go{de-q-F80-0-8}{(8.)} erhält man weiter aus \Go{de-q-F80-0-13}{(13.)} die Relation
\[G_m(h, y) = 2^{m-1}(m-1)!, \tag{14.}\]
\(G_m(h, y)\) hat also einen von \(y\) unabhängigen positiven Wert.

Nun ist aber nach \Go{de-q-F80-0-10}{(10.)} und \Go{de-q-F80-0-12}{(12.)}
\[H(x)H'(\vartheta_\varkappa) = m(x - \vartheta_\varkappa)G_m(x, \vartheta_\varkappa).\]

Ist also
\[H(x) = (x - \vartheta_\varkappa)F(x),\]
so ist\FA{q-F80-0-15}
\[H'(\vartheta_\varkappa)F(h) = 2^{m-1}m! \tag{15.}\]

Um jetzt die \(m\) linearen Gleichungen
\[\sum\limits_{\lambda}{}_1^m \varrho_\lambda \vartheta_\lambda^\mu = h^\mu \qquad (\mu = 0, 1, \cdots m-1), \tag{1.}\] \NFolio{F80}{669}deren Determinante \(\Delta(\vartheta_1,\penalty300  \vartheta_2,\penalty300  \cdots \vartheta_m)\) nicht verschwindet, nach den Unbekannten \(\varrho_1,\penalty300  \varrho_2,\penalty300  \cdots \varrho_m\) aufzulösen, leitet man daraus die Gleichung
\[\sum \varrho_\lambda F(\vartheta_\lambda) = F(h)\]
ab und erhält so nach \Go{de-q-F80-0-15}{(15.)}
\[(H'(\vartheta_\varkappa))^2 \varrho_\varkappa = 2^{m-1} m!. \tag{16.}\]
Folglich ist \(\varrho_\varkappa\) \emph{positiv}.

I. \textsc{Schur} hat \textsc{Remak} und mich auf den folgenden Satz von \textsc{Ernst Fischer} (\emph{Über das \textsc{Carathéodory}sche Problem, Potenzreihen mit positivem reellen Teil betreffend; Rendiconti Palermo, tom. 32, S. 245}) aufmerksam gemacht:

Ist
\[F = \sum\limits_{\alpha, \beta}{}_{0}^{m-1} a_{\alpha+\beta} x_\alpha x_\beta\]
eine \emph{positive rekurrierende} Form, so kann man \(m\) verschiedene reelle Größen \(\vartheta_1, \cdots \vartheta_m\) und \(m\) positive (\(> 0\)) Größen \(\varrho_1, \cdots \varrho_m\) so bestimmen, daß
\[a_\mu = \sum\limits_{\lambda}{}_{1}^{m} \varrho_\lambda \vartheta_\lambda^\mu \qquad (\mu = 0, 1, \cdots 2m-2),\]
also\FA{q-F80-0-17}
\[F = \sum\limits_{\lambda}{}_{1}^{m} \varrho_\lambda (x_0 + \vartheta_\lambda x_1 + \cdots + \vartheta_\lambda^{m-1} x_{m-1})^2 \tag{17.}\]
wird. Diese \(2m\) Größen hängen von einem Parameter ab, den man so wählen kann, daß eine vorgeschriebene Größe \(a_{2m-1}\)
\[a_{2m-1} = \sum \varrho_\lambda \vartheta_\lambda^{2m-1}\]
wird. Dann sind \(\vartheta_1, \cdots \vartheta_m\) die Wurzeln der Gleichung \(H_m(x) = 0\), wo
\[H_n(x) = |a_{\alpha+\beta} x - a_{\alpha+\beta+1}| \qquad (\alpha, \beta = 0, 1 \cdots n-1) \tag{18.}\]
oder\FA{q-F80-0-19}
\[H_n(x) = \begin{vmatrix} a_0 & a_1 & \cdots & a_n \\ \cdot & \cdot & \cdots & \cdot \\ a_{n-1} & a_n & & a_{2n-1} \\ 1 & x & & x^n \end{vmatrix} \tag{19.}\]
ist.

Aus der Bemerkung von \textsc{Remak}, daß \Go{de-q-F80-0-2}{(2.)} eine positive Form ist, und diesem Satze von \textsc{Fischer} ergibt sich unmittelbar der erste Teil der Entwicklungen von \textsc{Stridsberg}.

Übrigens gelangt man auch zu diesem allgemeineren Satze sehr einfach auf dem obigen Wege. In meiner Arbeit \emph{\Go{de-F42}{Über das Trägheitsgesetz der quadratischen Formen}, Sitzungsber. 1894, S. 414} habe ich die \textsc{Jacobi}sche Rekursionsformel\NFolio{F80}{670}
\[A_n^2 H_{n+1} + (A_n A'_{n+1} - A_{n+1} A'_n - x A_n A_{n+1}) H_n + A_{n+1}^2 H_{n-1} = 0 \tag{20.}\]
direkt aus Determinantenrelationen abgeleitet. Hier ist
\[A_n = \begin{vmatrix} a_0 & \cdots & a_{n-1} \\ \cdot & \cdots & \cdot \\ a_{n-1} & \cdots & a_{2n-2} \end{vmatrix}, \quad A'_n = \begin{vmatrix} a_0 & \cdots & a_{n-2} & a_n \\ \cdot & \cdots & \cdot & \cdot \\ a_{n-1} & & a_{2n-3} & a_{2n-1} \end{vmatrix}.\]
Daraus erhält man wie oben die Gleichung\FA{q-F80-0-21}
\[\begin{aligned} &\frac{H_m(x) H_{m-1}(y) - H_m(y) H_{m-1}(x)}{A_m^2 (x-y)} = \frac{H_{m-1}(x) H_{m-1}(y)}{A_m A_{m-1}} \\ &+ \frac{H_{m-2}(x) H_{m-2}(y)}{A_{m-1} A_{m-2}} + \cdots + \frac{H_1(x) H_1(y)}{A_2 A_1} + \frac{H_0(x) H_0(y)}{A_1 A_0}, \end{aligned} \tag{21.}\]
eine Verbindung einer Formel von \textsc{Kronecker} (Sitzungsberichte 1912, S. 17) mit der \textsc{Jacobi}schen Transformation der quadratischen Formen.

Ist \(F\) positiv, so sind \(A_1,\penalty300  A_2,\penalty300  \cdots A_m\) positiv, und man erkennt wie oben, daß die \(m\) Wurzeln \(\vartheta_1, \cdots \vartheta_m\) der Gleichung \(H_m(x) = 0\) alle reell und verschieden sind. Ist symbolisch \(h^n = a_n\), so kann man nun \(\varrho_1, \cdots \varrho_m\) aus den \(m\) Gleichungen\FA{q-F80-0-1c}
\[\sum \varrho_\lambda \vartheta_\lambda^\mu = h^\mu \qquad (\mu = 0, 1, \cdots m-1) \tag{1.}\]
berechnen. Aus \Go{de-q-F80-0-19}{(19.)} folgt (vgl. \textsc{Stridsberg} \Go{de-q-F80-0-4}{(4.)})
\[h^\nu H_n(h) = 0 \qquad (\nu = 0, 1 \cdots n-1)\]
also, wenn \(g_\lambda(z)\) eine ganze Funktion \(\lambda\)ten Grades ist,
\[g_{n-1}(h) H_n(h) = 0.\]
Ist nun (vgl. \textsc{Stridsberg}, S. 149, \Go{de-q-F80-0-6}{(6.)})
\[f_{2m-1}(z) = g_{m-1}(z) H_m(z) + f_{m-1}(z),\]
so folgt aus
\[f_{m-1}(h) = \sum \varrho_\lambda f_{m-1}(\vartheta_\lambda),\]
daß auch
\[f_{2m-1}(h) = \sum \varrho_\lambda f_{2m-1}(\vartheta_\lambda)\]
ist, also die Gleichung \Go{de-q-F80-0-1c}{(1.)} auch für \(\mu = m,\penalty300  m+1,\penalty300  \cdots 2m-1\) gilt. Aus \Go{de-q-F80-0-17}{(17.)} oder \Go{de-q-F80-0-21}{(21.)} erkennt man dann, daß \(\varrho_1, \cdots \varrho_m\) positiv sind.

\selectlanguage{german}\frenchspacing
\UnitStart{F81}{1}{1912d. Quadratische Formen und viele Primzahlen}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1912, pp.~966–980}
\NFolio{F81}{966}\ChapTitle{Über quadratische Formen, die viele Primzahlen darstellen.}
\Center{Unter Benutzung einer Mitteilung des Hrn. Dr. R. \textsc{Remak}.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
\textsc{Euler} hat (\emph{Mémoires de l'Académie de Berlin, 1772, Histoire p. 36, Extrait d'une lettre à M. \textsc{Bernoulli}}) gezeigt, daß \(x^2-x+p\) für \(x<p\) eine Primzahl ist, falls
\[p = 3 \quad 5 \quad 11 \quad 17 \quad 41\]
ist, und \(2x^2+p\), falls
\[p = 3 \quad 5 \quad 11 \quad 29\]
ist. Hr. \textsc{Remak} hat mir eine Arbeit vorgelegt, worin er beweist, daß \(x^2-x-q\) eine Primzahl ist für die Zahlen
\[q = 3 \quad 7 \quad 13 \quad 43 \quad 73 \qquad (4q-3=p^2),\]
solange \(x<\frac{1}{2}(3p-1)\) ist, und für
\[q = 1 \quad 5 \quad 19 \quad 109 \qquad (4q+5=(p+2)^2),\]
solange \(x<\frac{1}{2}(3p+1)\) ist.

Ich habe gefunden, daß der Wert der \emph{homogenen} positiven Form \(x^2+xy+py^2\), solange er \(<p^2\) ist, eine Primzahl ist, und der Wert von \(2x^2+py^2\), wo \(y\) ungerade ist, solange er \(<p(2p+1)\) ist, und der Wert von \(x^2+2py^2\), wo \(x\) ungerade ist, solange er \(<p(p+2)\) ist. Ebenso ist der absolute Wert der indefiniten Form \(x^2+xy-qy^2\) eine Primzahl, im ersten Falle, solange er \(<(2p-3)^2\) und nicht durch \(p\) teilbar ist, im zweiten, solange er \(<(2p-1)^2\) und durch keine der beiden Primzahlen \(p\) oder \(p+4\) teilbar ist. Durch diese Verallgemeinerung gelang es mir zugleich, die wahre Quelle dieser Sätze aufzudecken und ihre Beweise so zu vereinfachen, daß Hr. \textsc{Remak} auf die Mitteilung seiner Beweise verzichtet und es mir überlassen hat, meiner Darstellung einen Bericht über seine Ergebnisse vorauszuschicken (\Go{de-F81-s1}{§ 1} und 2).

Bei einem so elementaren Gegenstande ist es fast unmöglich festzustellen, ob er nicht schon in ähnlicher Weise bearbeitet worden \NFolio{F81}{967}ist\Fn{Unzugänglich blieb mir die Arbeit von \textsc{Henry Stephen Smith}, \emph{Series of prime numbers, Proceedings of the Oxford Ashmolean Society, tom. 35} (1857).}. Über den Weg, der \textsc{Euler} zu seinen Ergebnissen geführt hat, habe ich keine Andeutung gefunden (auch nicht die Angabe über \(2x^2+29\)). Aber ohne Zweifel bilden seine \emph{Numeri idonei}\Fn{\textsc{Kummer} vergaß nie zu erwähnen, daß 1848 die letzte bekannte dieser merkwürdigen Zahlen ist. Die HH. \textsc{Cunningham} und \textsc{Cullen} haben wenigstens keine weitere unter 101200 gefunden (\emph{Report of the British Association 1901, p. 552}).} für ihn den Ausgangspunkt. Die Eigentümlichkeit dieser Sätze besteht darin, daß sie wohl nur für wenige kleine Zahlen gelten. Wenn die Ergebnisse daher auch theoretisch von geringer Bedeutung sind, so wird doch, hoffe ich, dieser Beitrag zur \emph{Arithmétique amusante} dem Liebhaber der elementaren Zahlentheorie einiges Vergnügen bereiten.

Ich zitiere im folgenden die \emph{Disquisitiones arithmeticae} mit G.

\Head{\SecMark{F81-s1}{§ 1. Positive Formen}§ 1.}
\Head{\Sperr{Positive Formen.}}
Ist \(2x-1=z\) und \(1-4p=D=-d\), so ist nach \textsc{Euler} \(\frac{1}{4}(z^2-D)\) eine Primzahl, falls die ungerade Zahl \(z<\frac{1}{2}(d-1)\) ist. Ist aber \(D=4q+1\), so ist nach Hrn. \textsc{Remak} \(\frac{1}{4}(D-z^2)\) eine Primzahl (oder 1), falls \(z<\sqrt{D}\) ist. Die Ermittlung der für \(D\) zulässigen Werte wird erleichtert durch den ersten der beiden Sätze:

I. \emph{Ist \(z\) ungerade und \(d\equiv 3 \pmod{4}\), und ist \(\frac{1}{4}(z^2+d)\) eine Primzahl, falls \(z\leq\sqrt{\frac{1}{3}d}\), so ist es auch eine, falls \(z<\frac{1}{2}(d-1)\).}

II. \emph{Ist \(z\) ungerade und \(D\equiv 1 \pmod{4}\), und ist \(\frac{1}{4}(D-z^2)\) eine Primzahl, falls \(z\leq\sqrt{\frac{1}{5}D}\) ist, so ist es auch eine, falls \(z<\sqrt{D}\) ist.}

Hier bedeuten alle Zeichen positive Zahlen. Der zweite Satz ist für \(D=5\) und \(9\) trivial. Sei also \(D\geq 13\). Dann ist \(\frac{1}{4}(D-1^2)>2\) eine ungerade Primzahl, mithin ist
\[D\equiv 5 \pmod{8} \tag{1.}\]
und \(\frac{1}{4}(D-z^2)\) ungerade. Ist nun
\[\sqrt{\frac{1}{5}D}<z<\sqrt{D},\] \NFolio{F81}{968}und ist die Zahl \(\frac{1}{4}(D-z^2)\) zusammengesetzt, so sei \(a\) ihr kleinster Primfaktor. Dann ist
\[a^2\leq\frac{1}{4}(D-z^2)<\frac{1}{4}\left(D-\frac{1}{5}D\right)=\frac{1}{5}D.\]
Sei \(b\equiv z \pmod{2a}\) und \(|b|\leq a\), daher auch \(|b|<\sqrt{\frac{1}{5}D}<z\). Dann ist, weil \(a\) ungerade ist, \(\frac{1}{4}(D-b^2)\equiv\frac{1}{4}(D-z^2)\equiv 0 \pmod{a}\), also da links eine Primzahl steht, \(a=\frac{1}{4}(D-b^2)>\frac{1}{4}(D-z^2)\geq a^2\), was nicht möglich ist.

Den Beweis des Satzes I, dessen Durchführung auf ähnlichem Wege beträchtlich umständlicher ist, übergehe ich, weil er sich aus meiner Entwicklung (\Go{de-F81-s3}{§ 3}) unmittelbar ergeben wird.

Es sind nun die Werte \(d\equiv 3 \pmod{4}\) zu bestimmen, für die der Satz von \textsc{Euler} gilt. Zunächst ist \(d\) selbst eine Primzahl. Dies stimmt für \(d=3,\penalty300  7,\penalty300  11\). Ist aber \(d\geq 15\) und zusammengesetzt, und ist \(q\) der kleinste Primfaktor von \(d\), so ist \(q\leq\sqrt{d}<\frac{1}{2}(d-1)\), während \(\frac{1}{4}(q^2+d)\) keine Primzahl ist.

Nach Satz I genügt es, \(d\) so zu wählen, daß \(m=\frac{1}{4}(z^2+d)\) eine Primzahl ist, falls \(z\leq\sqrt{\frac{1}{3}d}\) ist. Dazu ist notwendig und hinreichend, daß \(m\) durch keine Primzahl \(q\) teilbar ist, für die
\[q^2\leq m\leq\frac{1}{4}\left(\frac{1}{3}d+d\right)=\frac{1}{3}d, \qquad d>3q^2\]
ist, also für
\[\begin{array}{cccccccc} q & = & 2 & 3 & 5 & 7 & 11 & \ldots \\ d & \geq & 12 & 27 & 75 & 147 & 363 & \ldots \end{array}.\]

Für \(d<12\) ist also keine andere Bedingung zu erfüllen, als \(d\equiv 3 \pmod{4}\). Ist aber \(d>12\), so muß \(\frac{1}{4}(z^2+d)\) ungerade, also \(d\equiv 3 \pmod{8}\) sein, und dies ist auch hinreichend, solange \(d<27\) ist.

Sei \(d>27\) und \(q<\sqrt{\frac{1}{3}d}\). Durch die ungerade Primzahl \(q\) ist \(m=\frac{1}{4}(z^2-D)\) nicht teilbar, wenn \(D\) (quadratischer) Nichtrest von \(q\) ist; wenn aber \(D\) Rest ist, so ist \(m>q\) und für einen ungeraden Wert \(z<\sqrt{\frac{1}{3}d}\) durch \(q\) teilbar. Denn \(D\) ist als Primzahl \NFolio{F81}{969}nicht durch \(q\) teilbar, und von den beiden Zahlen (\(b\) und \(q-b\)) zwischen \(0\) und \(q\), deren Quadrat \(\equiv D \pmod{q}\) ist, ist die eine ungerade und \(<q\leq\sqrt{\frac{1}{3}d}\). Für diesen Wert \(z\) ist \(m\geq\frac{1}{4}(1+d)>\sqrt{\frac{1}{3}d}>q\).

Demnach muß \(D\) Nichtrest von \(3\) sein, \(d\equiv 1 \pmod{3}\), und dies ist hinreichend, solange \(d<75\) ist. Ist aber \(d>75\), so muß \(D\) außerdem Nichtrest von \(5\) sein, \(d\equiv\pm 1 \pmod{5}\)\Sic{f670}, und dies reicht hin, solange \(d<147\) ist. Ist aber \(d>147\), so muß \(D\) noch Nichtrest von \(7\) sein usw. Auf diesem Wege ergeben sich die Werte
\[d = 3 \quad 7 \quad 11 \qquad 19 \qquad 43 \quad 67 \qquad 163\]
und jedenfalls bis 10 000 keine anderen.

\Head{\SecMark{F81-s2}{§ 2. Indefinite Formen}§ 2.}
\Head{\Sperr{Indefinite Formen.}}
Dieselbe Untersuchung soll jetzt auch für positive Diskriminanten \(D\equiv 1 \pmod{4}\), die \(>9\) sind, durchgeführt werden. Es wird vorausgesetzt, daß \(m=\frac{1}{4}(D-z^2)\) für alle ungeraden Werte \(z<\sqrt{D}\) eine Primzahl ist. Wäre \(D\) ein Quadrat, so wäre \(\frac{1}{4}(D-1^2)\) zusammengesetzt. Wäre \(D=pqr\) ein Produkt von drei Faktoren, deren kleinster \(p\) (\(\geq 3\)) ist, so wäre \(\frac{1}{4}(D-p^2)=\frac{1}{4}(qr-p)p>p\) keine Primzahl. Mithin ist \(D\) entweder eine Primzahl (der Form \(4n+1\)) oder ein Produkt von zwei verschiedenen Primzahlen.

Die größte der Primzahlen \(m\) ist die in der Einleitung benutzte Zahl \(q=\frac{1}{4}(D-1)\). Um die kleinste zu erhalten, bezeichne man mit \(p\) die größte ungerade Zahl unter \(\sqrt{D}\). Dann ist die kleinste Zahl \(m\) gleich \(\frac{1}{4}(D-p^2)\), außer wenn diese Zahl gleich \(1\) ist, sonst \(\frac{1}{4}(D-(p-2^2))\)\Sic{f671}.

Im \Sperr{ersten} Falle ist\FA{q-F81-2-1}
\[D=p^2+4 \tag{1.}\]
und \(\frac{1}{4}(D-(p-2)^2)=p\) die kleinste Primzahl \(m\). Es läßt sich nun zeigen, daß \(m\) auch eine Primzahl ist, solange \(z<3p-2\) ist, während für \(z=3p\mp 2\) \(m=p(2p\mp 3)\) ist. Die hier auftretenden Faktoren \(2p-3\) und \(2p+3\) sind, ebenso wie \(D\) selbst, Primzahlen. Für jede dieser Zahlen weist \textsc{Remak} einzeln nach, daß die Annahme ihrer Zerlegbarkeit auf einen Widerspruch führt.

\NFolio{F81}{970}Im \Sperr{zweiten} Falle ist \(\frac{1}{4}(D-p^2) = q > 1\) die kleinste der Primzahlen \(m\). Nach der Definition von \(p\) ist
\[D < (p+2)^2 = p^2 + 4p + 4 = D - 4q + 4p + 4,\]
daher
\[p \geq q, \quad 2q - p \leq p, \quad p - 2q < p, \quad |2q - p| \leq p < \sqrt{D},\]
mithin ist \(\frac{1}{4}(D-(2q-p)^2)\) eine Primzahl. Da diese \(\equiv \frac{1}{4}(D-p^2) = q \equiv 0 \pmod{q}\), also durch \(q\) teilbar ist, so ist sie gleich \(q\) und mithin ist \(4q = D - p^2 = D - (2q-p)^2\), also \(q = p\) und\FA{q-F81-2-2}
\[D = p(p+4) \tag{2.}\]
ein Produkt von zwei Primzahlen. Ferner ist \(p\) die kleinste der Primzahlen \(m\), und \(2p-1\) (für \(z = p-2\)) die nächstkleinste. Es läßt sich zeigen, daß \(m\) auch eine Primzahl ist, solange \(z < 3p\) ist, während für \(z = 3p\) und \(3(p+4)\) \(m = p(2p-1)\) und \((p+4)(2p+9)\) ist. Die hier auftretenden Faktoren \(2p-1\) und \(2p+9\) (\(p > 3\)) sind auch Primzahlen.

In jedem der beiden Ausdrücke \Go{de-q-F81-2-1}{(1.)} und \Go{de-q-F81-2-2}{(2.)} ist \(p\) die größte ungerade Zahl unter \(\sqrt{D}\). Daher kann nur dann \(p(p+4) = r^2 + 4\) sein, wenn \(p = r\), also \(p = 1\), \(D = 5 = 1(1+4) = 1^2 + 4\) ist.

Damit \(D\) eine geeignete Zahl sei, muß es zunächst die Form \Go{de-q-F81-2-1}{(1.)} oder \Go{de-q-F81-2-2}{(2.)} besitzen. In beiden Fällen ist \(p\) nächst 1 die kleinste Zahl der Form \(m = \frac{1}{4}(D-z^2)\) für \(z < \sqrt{D}\). Weiter aber ist notwendig und hinreichend, daß \(m\) durch keine Primzahl \(q\) teilbar ist, für die
\[q^2 \leq \frac{1}{4}(D-z^2) < \frac{1}{4}D, \qquad D > 4q^2\]
ist. Daher muß für
\[\begin{array}{cccccccc} q & = & 2 & 3 & 5 & 7 & 11 & \ldots \\ D & > & 16 & 36 & 100 & 196 & 484 & \ldots \end{array}\]
sein. Für \(D < 16\) ist also keine andere Bedingung zu erfüllen, als \(D \equiv 1 \pmod{4}\). Ist aber \(D > 16\), so muß \(\frac{1}{4}(D-z^2)\) ungerade, also \(D \equiv 5 \pmod{8}\) sein, und dies ist hinreichend, solange \(D < 36\) ist.

Sei \(D > 36\) und sei \(q < \sqrt{\frac{1}{4}D} < p\) eine ungerade Primzahl. Durch diese kann \(D\) nicht teilbar sein, da \(D\) in keinem der beiden Fälle einen Primfaktor \(< p\) besitzt. Durch eine solche Primzahl \(q\) ist \(m = \frac{1}{4}(z^2-D)\)\Sic{f672} nicht teilbar, wenn \(D\) Nichtrest von \(q\) ist; wenn aber \(D\) Rest ist, so ist \(m > q\) und für einen ungeraden Wert \(z < \sqrt{D}\) \NFolio{F81}{971}durch \(q\) teilbar. Denn es gibt einen ungeraden Wert \(z < q < \sqrt{\frac{1}{4}D} < p\), für den \(m\) durch \(q\) teilbar ist, und wenn nicht \(m = 1\) ist, so ist \(m \geq p > q\).

Demnach muß \(D\) Nichtrest von 3 sein, \(D \equiv -1 \pmod{3}\), und dies ist hinreichend, solange \(D < 100\) ist, usw. So ergeben sich die Werte
\[\begin{array}{ccccccccccc} D & = & 5 & 13 & 21 & 29 & 53 & 77 & 173 & 293 & 437 \end{array}\]
und bis 10000 keine andern\Fn{Die Diskriminante der von \textsc{Speckmann}, \emph{\textsc{Grunerts} Archiv, Reihe II, Teil 16, S. 335,} erwähnten Form \(-x^2 + 7x + 7\) ist 77.}. Noch für 173 reicht die Betrachtung der Primzahlen \(q = 2, 3\) und 5 allein aus.

Die Bedingung \(4q^2 < D\) lautet im Falle \Go{de-q-F81-2-1}{(1.)} \(q < \frac{1}{2}(p+1)\) und im Falle \Go{de-q-F81-2-2}{(2.)} \(q < \frac{1}{2}(p+3)\). Es ist \textsc{Remak} entgangen, daß im zweiten Falle \(\frac{1}{2}(p+1)\) gerade [vgl. \Go{de-q-F81-2-3}{(3.)}], also keine Primzahl ist. In beiden Fällen genügt es demnach, wenn \(q < \frac{1}{2}p\) ist. Es ergibt sich also das Resultat:

I. \emph{Sei \(D = p^2 + 4\), wo \(p\) und \(D\) Primzahlen sind; oder sei \(D = p(p+4)\), wo \(p\) und \(p+4\) Primzahlen der Form \(4n+3\) sind. Ist dann \(D\) Nichtrest von jeder ungeraden Primzahl \(q < \frac{1}{2}p\), so ist \(\frac{1}{4}(z^2-D)\) eine Primzahl, solange die ungerade Zahl \(z\) im ersten Falle \(< 3p-2\), im zweiten \(< 3p\) ist.}

Vergleicht man die gefundenen Werte für negative und positive Diskriminanten \(-d\) und \(+D\),
\[\begin{array}{ccccccccccc} d & = & 3 & 7 & 11 & 19 & 43 & 67 & 163 & & \\ D & = & 13 & & 21 & 29 & 53 & 77 & 173 & 293 & 437, \end{array}\]
so erkennt man, daß außer für \(d = 7\) stets \(d + 10\) ein Wert von \(D\) ist. Diese merkwürdige Erscheinung erklärt sich so: Da \(d \equiv 3 \pmod{8}\) ist (außer für \(d = 7\)), so ist \(d + 10 \equiv 5 \pmod{8}\). Ist ferner \(d > 27\), so ist \(d \equiv 1 \pmod{3}\), also \(d + 10 \equiv -1 \pmod{3}\). Ist \(d > 75\), so ist \(d \equiv \pm 1 \pmod{5}\)\Sic{f673} und mithin auch \(d + 10\). Daher ist auch für die Zahl \(d = 163\), die Nichtrest von \(q = 7\) ist, \(D = 173\) eine geeignete Zahl, weil sie \(< 196\) ist und daher keiner Bedingung \(\pmod{7}\) zu genügen braucht.

Ich gehe nun zu meiner eigenen Ableitung, dieser und allgemeinerer Ergebnisse über und will gleich hier noch einen andern Beweis der Formeln \Go{de-q-F81-2-1}{(1.)} und \Go{de-q-F81-2-2}{(2.)} anschließen. Wir haben gesehen, daß \(D\) entweder eine Primzahl oder ein Produkt von zwei verschiedenen Primzahlen ist. Im ersten Falle läßt sich \(D = p^2 + (2s)^2\) in eine \NFolio{F81}{972}Summe von zwei Quadraten zerlegen. Dann ist \(\frac{1}{4}(D-p^2) = s^2\) eine Primzahl, also \(s = 1\), und \(D = p^2 + 4\). Ist aber \(D = pq\) ein Produkt von zwei Primzahlen und \(q > p\), so ist \(\frac{1}{4}(D-p^2) = \frac{1}{4}(q-p)p\) nur dann eine Primzahl, wenn \(\frac{1}{4}(q-p) = 1\), also \(q = p+4\) ist. Und zwar ist\FA{q-F81-2-3}
\[p \equiv 3 \pmod{4}. \tag{3.}\]
Denn wäre \(p \equiv q \equiv 1\), so ließe sich \(pq = D = r^2 + 4s^2\) in zwei Quadrate zerlegen, und es wäre wie oben \(s = 1\) und \(D = r^2 + 4 = p^2 + 4p\), was nur für \(D = 5\) möglich ist.

\Head{\SecMark{F81-s3}{§ 3. D = 1 – 4p}§ 3. \(D = 1 - 4p\).}
Eine positive Form
\[\varphi(x, y) = ax^2 + bxy + cy^2 = (a, b, c)\]
der (negativen) Diskriminante \(b^2 - 4ac = D = -d\) heißt reduziert, wenn
\[|b| \leq a \leq c \tag{1.}\]
ist. Dann ist\FA{q-F81-3-2}
\[|b| \leq a \leq \sqrt{\frac{1}{3}d}, \tag{2.}\]
und es sind\FA{q-F81-3-3}
\[a, \quad c, \quad a - |b| + c \tag{3.}\]
der Reihe nach die drei kleinsten Zahlen, die durch \(\varphi\) darstellbar sind (gemeint ist immer \emph{eigentlich darstellbar}). Daher gibt es in jeder Klasse nur eine reduzierte Form, außer wenn \(a = c\) oder \(c = a - |b| + c\) ist.

Ist \(D\) ungerade, also \(\equiv 1 \pmod{4}\), so ist, weil \(b \equiv D \pmod{2}\) ist, auch \(b\) ungerade. Jetzt nehme ich an, daß \(\frac{1}{4}(z^2+d)\) eine Primzahl ist für jede ungerade Zahl \(z < \sqrt{\frac{1}{3}d}\)\Sic{f674}. Dann ist \(\frac{1}{4}(1^2+d) = p\), also \(d = 4p-1\). Ist nun \(\varphi\) irgendeine reduzierte Form einer solchen Diskriminante, so ist \(\frac{1}{4}(b^2+d) = ac\) nach \Go{de-q-F81-3-2}{(2.)} eine Primzahl und mithin \(a = 1\) und \(|b| \leq a = 1\). Folglich gibt es nur die reduzierte Form
\[\varphi = x^2 + xy + py^2 = (1, 1, p)\]
und die mit \(\varphi\) äquivalente Form \((1,\penalty300  -1,\penalty300  p)\), demnach nur eine Klasse, die Hauptklasse.

\NFolio{F81}{973}Umgekehrt setze ich jetzt voraus, daß \(p\) irgendeine positive Zahl ist, und daß die positiven Formen der Diskriminante \(D = 1 - 4p\) alle einander, und mithin der Hauptform \(\varphi\) äquivalent sind. Wäre \(D\) durch ein Quadrat teilbar, so gäbe es eine \emph{Forma derivata}. Wäre \(p = ac\) \((1 < a \leq c)\) eine zusammengesetzte Zahl, so wäre \((a,\penalty300  1,\penalty300  c)\) eine von \(\varphi\) verschiedene reduzierte Form. Abgesehen von dem Falle \(p = 2\), \(D = -7\) ist \(p\) eine ungerade Primzahl, also
\[D \equiv 5 \pmod{8}. \tag{4.}\]

Die durch \(\varphi\) darstellbaren Zahlen \(m\) sind alle ungerade. Die notwendige Bedingung der Darstellbarkeit ist, daß \(D\) Rest ist von jedem Primfaktor von \(m\), der nicht in \(D\) aufgeht, und weil es nur eine Klasse gibt, so ist diese Bedingung auch hinreichend. Folglich ist zugleich mit \(m\) auch jeder Divisor von \(m\) durch \(\varphi\) darstellbar. Da 1 und \(p\) nach \Go{de-q-F81-3-3}{(3.)} die beiden kleinsten Werte von \(m\) sind, so ist keine Zahl zwischen 1 und \(p\) durch \(\varphi\) darstellbar, wie hier auch aus der Formel \(4\varphi = (2x+y)^2 + (4p-1)y^2\) unmittelbar ersichtlich ist. Daraus ergibt sich der Satz:

I. \emph{Wenn die positiven Formen der Diskriminante \(D = 1 - 4p\) alle einander äquivalent sind, so ist jede durch eine solche Form darstellbare Zahl, die \(< p^2\) ist, eine Primzahl.}

Denn sonst hätte \(m\) einen Faktor \(\leq \sqrt{m} < p\), und dieser müßte trotzdem durch \(\varphi\) darstellbar sein. So ist \(\varphi(1, -2) = d\) eine Primzahl, und von der Zahl \(\varphi(p+2, 1) = p^2 + 4p + 2\) erkennt man es in gleicher Weise. Speziell ist für \(y = -1\), falls \(x < p\) ist, \(x^2 - x + p\) eine Primzahl, oder wenn man \(2x - 1 = z\) setzt, \(\frac{1}{4}(z^2+d)\) für jede ungerade Zahl \(z < \frac{1}{2}(d-1)\). Damit ist dann auch der Satz I, \Go{de-F81-s1}{§ 1} bewiesen.

Aus der von \textsc{Euler} berechneten Tafel von 65 \emph{Numeri idonei} (G. § 303) ergeben sich als zulässig die Werte
\[\begin{array}{ccccccccc} p & = & 1 & 2 & 3 & 5 & 11 & 17 & 41 \\ d & = & 3 & 7 & 11 & 19 & 43 & 67 & 163. \end{array}\]

\Head{\SecMark{F81-s4}{§ 4. D = –8p oder –4p}§ 4. \(D = -8p\) oder \(-4p\).}
Nach derselben Methode will ich auch ein paar gerade Diskriminanten behandeln. Ist \((a,\penalty300  \pm 2b,\penalty300  c)\) irgendeine positive reduzierte Form der Diskriminante \(D = -8p\), so ist \(b \leq \sqrt{\frac{2}{3}p}\). Ich nehme nun an, daß \(x^2 + 2p\) eine Primzahl oder das Doppelte einer \NFolio{F81}{974}Primzahl ist (je nachdem \(x\) ungerade oder gerade ist) für jedes \(x \leq \sqrt{\frac{2}{3}p}\). Dann ist zunächst \(p\) eine Primzahl (\(x = 0\)), die ich \(> 2\) voraussetzen will. Da \(b^2 + 2p = ac\) ist, so kann nach der gemachten Annahme nur \(a = 1\) oder \(2\), und \(2b \leq a\) nur \(0\) oder \(2\) sein. Da aber nicht \(a = 2\), \(b = 1\) sein kann, so gibt es nur die beiden reduzierten Formen
\[\varphi = (1, 0, 2p), \qquad \psi = (2, 0, p), \tag{1.}\]
also genau zwei Klassen.

Umgekehrt setze ich jetzt voraus, daß es für die Diskriminante \(D = -8p\) (\(p\) ungerade) nicht mehr als zwei Klassen gibt, für deren Repräsentanten ich die zweiseitigen Formen \(\varphi\) und \(\psi\) wähle. Wäre \(p = ac\) eine zusammengesetzte Zahl, so wäre \((a,\penalty300  0,\penalty300  2c)\) eine weitere reduzierte Form.

Aus der Existenz der Geschlechter und ihrer Charaktere folgt unmittelbar, daß \(\varphi\) die Reste, \(\psi\) die Nichtreste \(\pmod{p}\) darstellt, also daß \(2\) ein Nichtrest,
\[p \equiv 3 \text{ oder } 5 \pmod{8} \tag{2.}\]
ist. Auf elementarem Wege kann man dies so einsehen.

Eine Form \((a,\penalty300  b,\penalty300  c)\) einer zweiseitigen Klasse kann durch eine uneigentliche Substitution \(\begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix}\) in sich selbst transformiert werden. Wenn man die erste der beiden Gleichungen\FA{q-F81-4-3}
\[\begin{aligned} a &= a\alpha^2 + b\alpha\gamma + c\gamma^2 \\ b &= 2a\alpha\beta + b(\alpha\delta + \beta\gamma) + 2c\gamma\delta \end{aligned} \tag{3.}\]
mit \(2\beta\) multipliziert, die zweite mit \(\alpha\), so erhält man durch Subtraktion, weil \(\alpha\delta - \beta\gamma = -1\) ist, (G. § 164, [5])\FA{q-F81-4-4}
\[a\beta + b\alpha - c\beta = 0.\text{\Sic{f675}} \tag{4.}\]

Ist nun \(2\) Rest von \(p\), so läßt sich \(p\) in der Form
\[p = a^2 - 2b^2\]
darstellen, wo \(a\) ungerade ist, und mithin ist \((2a,\penalty300  4b,\penalty300  a)\) eine Form der Diskriminante \(D = -8p\), gehört also einer zweiseitigen Klasse an. Für diese Form lauten die Gleichungen \Go{de-q-F81-4-3}{(3.)} und \Go{de-q-F81-4-4}{(4.)}
\[2a = 2a\alpha^2 + 4b\alpha\gamma + a\gamma^2\]
und
\[2a\beta + 4b\alpha - a\gamma = 0.\text{\Sic{f676}}\]
Folglich ist \(4b\alpha\) durch \(a\) teilbar, also auch \(\alpha\), weil \(4b\) und \(a\) teilerfremd sind. Setzt man \(\alpha = ay\), \(\gamma + 2by = x\), so wird die erste \NFolio{F81}{975}Gleichung \(2 = x^2 + 2py^2\), während keine Zahl zwischen \(1\) und \(2p\) durch \(\varphi\) darstellbar ist.

Ist \(m\) eine ungerade Zahl, die durch \(\varphi\) oder \(\psi\) darstellbar ist, so hat auch jeder Divisor von \(m\) dieselbe Eigenschaft. Ist \(m = rs\) die kleinste zusammengesetzte Zahl, die zu \(D\) teilerfremd und durch \(\psi\) darstellbar ist, so ist sie Nichtrest von \(p\), und daher ist von ihren Faktoren der eine, \(r\), Rest, der andere, \(s\), Nichtrest, und folglich ist \(r\) durch \(\varphi\), und \(s\) durch \(\psi\) darstellbar. Nach \Go{de-q-F81-3-3}{(3.)}, \Go{de-F81-s3}{§ 3} ist von den durch \(\varphi\) darstellbaren ungeraden Zahlen (\(> 1\)) die kleinste \(2p + 1\); von den durch \(\psi\) darstellbaren Zahlen ist \(p\) die kleinste. Mithin ist \(p(2p + 1) = \psi(p, 1)\) die gesuchte Zahl \(m\)\Rem{21}. Ebenso findet man, daß unter den durch \(\varphi\) darstellbaren ungeraden Zahlen \(\varphi(p, 1) = p(p + 2)\) die kleinste ist, die zusammengesetzt ist. Nimmt man also an, daß \(x^2 + 2p\) für jedes \(x \leq \sqrt{\frac{2}{3}p}\) eine Primzahl oder das Doppelte einer Primzahl ist, oder nimmt man an, daß für die Diskriminante \(D = -8p\) die Klassenzahl \(2\) ist, so gelten die Sätze:

I. \emph{Ist \(x\) ungerade, so ist jede Zahl der Form \(\varphi = x^2 + 2py^2\) eine Primzahl, falls \(\varphi < p(p + 2) = \varphi(p, 1)\) ist.}

II. \emph{Ist \(y\) ungerade, so ist jede Zahl der Form \(\psi = 2x^2 + py^2\) eine Primzahl, falls \(\psi < p(2p + 1) = \psi(p, 1)\) ist.}

III. \emph{Ist \(x < p\), so ist \(2x^2 + p\) eine Primzahl; ist \(x < \frac{1}{2}(p + 1)\), so ist \(4x(x - 1) + 2p + 1\) eine Primzahl.}

IV. \emph{Ist \(x^2 + 2p\) eine Primzahl oder das Doppelte einer Primzahl, wenn \(x \leq \sqrt{\frac{2}{3}p}\) ist, so ist dies auch der Fall, wenn \(x < p\) oder wenn \(x\) gerade und \(< 2p\) ist.}

Nach der \textsc{Euler}schen Tabelle sind
\[p = 3 \quad 5 \quad 11 \quad 29\]
geeignete Zahlen.

In derselben Art läßt sich die Grundzahl \(D = -4p\) behandeln, wo ich \(p \equiv 1 \pmod{4}\) voraussetze, damit keine abgeleitete Form existiert. Ich nehme an, daß \(x^2 + p\) für jedes \(x < \sqrt{\frac{1}{3}p}\) eine Primzahl oder das Doppelte einer Primzahl ist; oder ich nehme an, daß für die Diskriminante \(D = -4p\) die Klassenzahl \(2\) ist, so gelten, wenn man \(2q = p + 1\) setzt, die Sätze:

V. \emph{Jede ungerade Zahl der Form \(\varphi = x^2 + py^2 < q^2\), oder der Form \(\psi = 2x^2 + 2xy + qy^2 < pq\) ist eine Primzahl.}

VI. \emph{Sind \(x\) und \(y\) ungerade, so ist jede Zahl \(\frac{1}{2}(x^2 + py^2) < pq\) eine Primzahl.}

\NFolio{F81}{976}VII. \emph{Ist \(\varphi = x^2 + py^2\)} und \emph{\(\psi = 2x^2 + 2xy + qy^2\), so sind die kleinsten zusammengesetzten Zahlen, die durch \(\varphi\) oder \(\psi\) darstellbar sind,}
\[q^2 = \varphi\left(\frac{1}{2}(p - 1), 1\right), \qquad pq = \psi(q, -1).\]

VIII. \emph{Ist \(x < q\), so ist \(2x(x - 1) + q\) eine Primzahl.}

IX. \emph{Ist \(x^2 + p\) eine Primzahl oder das Doppelte einer Primzahl, wenn \(x < \sqrt{\frac{1}{3}p}\), so ist dies auch der Fall, wenn \(x < \frac{1}{2}(p - 1)\) oder wenn \(x\) ungerade und \(< p\) ist.}

Wäre nicht
\[p \equiv 5 \pmod{8}, \tag{5.}\]
so ließe sich \(p\) in der Form \(p = 2a^2 - b^2\) darstellen, und die Betrachtung einer uneigentlichen Transformation der Form \((2a,\penalty300  2b,\penalty300  a)\) in sich selbst würde zu einer Gleichung \(2 = x^2 + py^2\) führen. Die geeigneten Werte
\[p = 5 \quad 13 \quad 37, \qquad q = 3 \quad 7 \quad 19\]
sind leider sehr klein.

\Head{\SecMark{F81-s5}{§ 5. D = p2 + 4p oder p2 + 4}§ 5. \(D = p^2 + 4p\) oder \(p^2 + 4\).}
Eine indefinite Form \(\varphi = (a,\penalty300  b,\penalty300  c)\) der (positiven) Diskrimininante\Sic{f677} \(D\) heißt reduziert, wenn
\[b < \sqrt{D}, \qquad b > \sqrt{D} - 2|a|, \qquad b > \sqrt{D} - 2|c| \tag{1.}\]
ist. Daher ist \(b > 0\) und \(ac < 0\). Ist \(h\) die größte Zahl, die \(\equiv D \pmod{2}\) und \(< \sqrt{D}\) ist, und setzt man \(b = h - 2l\), so kann man diese Bedingungen in der Form
\[l \geq 0, \qquad l < |a|, \qquad l < |c| \tag{2.}\]
schreiben.

Ich setze voraus, daß \(m = \frac{1}{4}(D - z^2)\) eine Primzahl ist für jedes ungerade \(z < \sqrt{\frac{1}{5}D}\). Dann ist es auch eine, solange \(z < \sqrt{D}\) ist. Denn sei \(z = b\) der kleinste ungerade Wert für den \(\frac{1}{4}(D - b^2) = ac\) zusammengesetzt ist. Sollte \(b < \sqrt{D}\) sein, so ist doch \(b \geq \sqrt{\frac{1}{5}D}\), also \(5b^2 \geq D = b^2 + 4ac\), demnach \(b^2 \geq ac\). Man kann annehmen, daß \(b > a\) (\(> 1\)) ist, außer in dem Falle \(b = a = c = \sqrt{\frac{1}{5}D}\), der kein Interesse bietet. Dann ist\NFolio{F81}{977}
\[b - 2a < b, \quad 2a - b < b, \quad b' = |b - 2a| < b, \quad c' = c + b - a > 0\]
und \(m = \frac{1}{4}(D - b'^2) = ac'\). Da aber \(m\) für \(z = b' < b\) eine Primzahl ist, so ist \(c' = 1\), also \(a + c < b + c = a + 1\), was nicht möglich ist.

In jeder \emph{reduzierten} Form ist \(0 < b < \sqrt{D}\) und daher \(\frac{1}{4}(D - b^2) = ac\) eine Primzahl, mithin \(a\) oder \(c = \pm 1\) und folglich \(l = 0\), \(b = h\). Ist \(p\) eine ungerade Zahl und \(D = p^2 + 4\) oder \(p(p + 4)\), so ist \(h = p\). Im zweiten Falle
\[D = p(p + 4), \tag{3.}\]
gibt es demnach nur die 4 reduzierten Formen\FA{q-F81-5-4}
\[(1, p, -p)\ (-p, p, 1) \qquad (-1, p, p)\ (p, p, -1), \tag{4.}\]
die zwei verschiedene Perioden bilden. Mithin repräsentieren die zweiseitigen Formen
\[\varphi = (1, p, -p), \qquad \varphi' = (-1, p, p) \tag{5.}\]
zwei verschiedene Klassen.

Setzt man jetzt umgekehrt voraus, daß es für \(D = p(p + 4)\) nicht mehr als 2 Klassen gibt, so gibt es auch keine reduzierte Form, die von den 4 Formen \Go{de-q-F81-5-4}{(4.)} verschieden ist.

Eine zweiseitige Form \((a,\penalty300  b,\penalty300  c)\) ist der entgegengesetzten Form \((a,\penalty300  -b,\penalty300  c)\) eigentlich äquivalent (\(\infty\)). Daher ist \(-\varphi \infty \varphi'\) und kann statt \(\varphi'\) als Repräsentant der zweiten Klasse benutzt werden. Ist \(a\) durch \(\varphi\) darstellbar, so ist \(-a\) durch \(-\varphi \infty \varphi'\) darstellbar.

Die Form \(\varphi\) stellt nur ungerade Zahlen dar, z. B.\FA{q-F81-5-6}
\[\varphi(0, 1) = -p, \qquad \varphi(2, 1) = p + 4, \qquad \varphi(1, 2) = -(2p - 1), \qquad \varphi(3, 1) = 2p + 9. \tag{6.}\]
Ist die positive Zahl \(m\) durch \(|\varphi|\), d. h. durch \(+\varphi\) oder \(-\varphi\) darstellbar, so ist es auch jeder Divisor von \(m\).

Ist \(p = 3\), so sind \(1\), \(p = 3\), \(2p - 1 = 5\), \(p + 4 = 7\) die kleinsten durch \(|\varphi|\) darstellbaren Zahlen. Ist aber \(p > 3\), so will ich zeigen, daß
\[1, \quad p, \quad p + 4, \quad 2p - 1\]
der Reihe nach diese kleinsten Zahlen sind.

Sei \(a > 1\) eine durch \(|\varphi|\) darstellbare Zahl, und sei \(\psi = (a,\penalty300  b,\penalty300  \varepsilon c)\), wo \(\varepsilon = \pm 1\), \(c > 0\) ist, eine Form der Diskriminante \(D\), worin \(p \geq b > p - 2a\) ist, oder wenn man \(b = p - 2l\) setzt, \(l \geq 0\) und \(l < a\). Wäre auch \NFolio{F81}{978}\(< c\), so wäre \(\psi\) eine von den 4 Formen \Go{de-q-F81-5-4}{(4.)} verschiedene reduzierte Form, außer wenn \(a = p\) ist. Daher ist\FA{q-F81-5-7}
\[c \leq l < a . \tag{7.}\]
Ich betrachte zuerst den Fall \(c = 1\) und zeige, daß \(a = p\) oder \(p + 4\) sein muß, wenn \(1 < a < 2p - 1\) ist. Dann liegt \(b^2 = p^2 + 4p + 4\varepsilon a\) zwischen \(p^2 + 4p + 4\varepsilon\) und \(p^2 + 4p + 4\varepsilon(2p - 1)\), also für \(\varepsilon = +1\) zwischen \((p + 2)^2\) und \((p + 6)^2\), und für \(\varepsilon = -1\) zwischen \((p + 2)^2\) und \((p - 2)^2\). Zwischen \(p + 2\) und \(p + 6\) liegt aber nur eine ungerade Zahl \(|b|\). Für \(\varepsilon = +1\) ist daher \(|b| = p + 4\), \(a = p + 4\), für \(\varepsilon = -1\) aber \(|b| = p\), \(a = p\).

Jetzt sei \(c \geq 1\), und sei \(a\) die kleinste Zahl nächst 1, die durch \(|\varphi|\) darstellbar ist. Da nach \Go{de-q-F81-5-7}{(7.)} \(c < a\) ist, und da \(c\) durch \(|\varphi|\) darstellbar ist, so ist \(c = 1\), also \(a = p\). Folglich ist jede durch \(|\varphi|\) darstellbare Zahl \(m < p^2\) eine Primzahl, z. B. die Zahlen \Go{de-q-F81-5-6}{(6.)}. Auch \(p + 2\) wäre eine Primzahl, wenn es durch \(|\varphi|\) darstellbar wäre. Da aber \(p\), \(p + 2\), \(p + 4\) ein vollständiges Restsystem \(\pmod{3}\) bilden, so ist \(p + 2\) durch 3 teilbar, und mithin ist \(p + 2\) nicht durch \(|\varphi|\) darstellbar, sondern nächst \(p\) erst \(p + 4\).

Ist \(a\) die kleinste Zahl nächst \(p + 4\), die durch \(|\varphi|\) darstellbar ist, so ist nach \Go{de-q-F81-5-7}{(7.)} \(c = 1\), \(p\) oder \(p + 4\). Ist \(c = 1\), so ist \(a = 2p - 1\). Ist \(c = p\), so ist nach der Gleichung
\[(p - 2l)^2 - 4\varepsilon ac = p(p + 4)\]
\(l\) durch \(p\) teilbar, und nach \Go{de-q-F81-5-7}{(7.)} ist \(p \leq l < a \leq 2p - 1\), also ist \(l = p\), \(a = 1\). Ist \(c = p + 4\), so ist \(l + 2\) durch \(p + 4\) teilbar und \(p + 4 \leq l \leq 2p - 1\), also \(p + 4 < l + 2 < 2(p + 4)\), während zwischen diesen Grenzen keine durch \(p + 4\) teilbare Zahl liegt. Aus diesen Ergebnissen folgt:

I. \emph{Jede Zahl der Form \(\varphi = x^2 + pxy - py^2\), die absolut \(< (2p - 1)^2\), und nicht durch \(p\) oder \(p + 4\) teilbar ist, ist eine Primzahl.}

Setzt man \(y = 1\), \(z = 2x + p\), so wird \(\frac{1}{4}(z^2 - D)\) eine Primzahl, wenn \(z\) ungerade, und \(z^2 < p(p + 4) + 4(2p - 1)^2\) ist, außer für \(z = 3p\) und \(3(p + 4)\), wo es ein Produkt von zwei Primzahlen \(p(2p - 1)\) und \((p + 4)(2p + 9)\) ist. Übrigens ist \((4p - 1)^2 \leq p(p + 4) + 4(2p - 1)^2\), und das Gleichheitszeichen gilt nur für \(p = 3\).

II. \emph{Ist \(z\) ungerade und \(p > 3\), so ist \(\frac{1}{4}(z^2 - D)\) eine Primzahl, wenn \(z < 4p + 1\) ist, außer für \(z = 3p\) und \(3(p + 4)\).}

III. \emph{Ist \(x < 2p + 1\) \((p > 3)\), so ist \(x^2 - x - \frac{1}{4}(p^2 + 4p - 1)\) eine Primzahl, außer für \(x = \frac{1}{2}(3p + 1)\)} und \(x = \frac{1}{2}(3p + 13)\).

\NFolio{F81}{979}Geeignete Werte sind
\[\begin{array}{lccccc} p & = & 1 & 3 & 7 & 19 \\ p + 4 & = & 5 & 7 & 11 & 23 \\ D & = & 5 & 21 & 77 & 437 . \end{array}\]

Aus der Lehre von den Geschlechtern folgt, daß \(\varphi\) nur Reste, \(-\varphi\) nur Nichtreste von \(p\) oder \(p + 4\) darstellt. Daher ist \(-1\) Nichtrest, \(p = 4n + 3\). Man kann dies auch so einsehen: Ist \(p = 4n + 1\), so läßt sich \(D = b^2 + (2a)^2\) als Summe von zwei Quadraten darstellen, und \(\psi = (a,\penalty300  b,\penalty300  -a)\) ist eine Form der Diskriminante \(D\). Da \((a,\penalty300  b,\penalty300  c) \infty (c,\penalty300  -b,\penalty300  a)\) ist, so ist \(\psi \infty -\psi\). Nun ist \(\psi\) einer der beiden Formen \(\varphi\) oder \(-\varphi\) äquivalent, also \(-\psi\) der andern. Daher wäre \(\varphi \infty -\varphi \infty \varphi'\), während sie verschiedenen Perioden angehören.

Da \(2^2 \equiv -p \pmod{p + 4}\) und \(2^2 \equiv p + 4 \pmod{p}\) ist, so kann \(p + 4\) nur durch \(\varphi\), \(p\) nur durch \(-\varphi\) dargestellt werden.

In derselben Weise, nur noch einfacher, läßt sich der Fall
\[D = p^2 + 4 \tag{8.}\]
erledigen. Die Form
\[\varphi = (1, p, -1) \tag{9.}\]
bildet mit \(\varphi' = (-1,\penalty300  p,\penalty300  1)\) eine Periode reduzierter Formen. Setzt man also die Klassenzahl gleich 1 voraus, so sind \(\varphi\) und \(\varphi'\) die einzigen reduzierten Formen. Da auch \(-\varphi \infty \varphi\) sein muß, so ist mit \(m\) auch immer \(-m\) durch \(\varphi\) darstellbar, ebenso jeder Divisor von \(m\). Nur ungerade Zahlen können durch \(\varphi\) dargestellt werden, z. B.\FA{q-F81-5-10}
\[\varphi(1, 1) = p, \quad \varphi(1, 2) = 2p - 3, \quad \varphi(2, 1) = 2p + 3, \quad \varphi(2, p) = D. \tag{10.}\]
Unter den durch \(\varphi\) darstellbaren Zahlen sind 1, \(p\) und \(2p - 3\) die kleinsten. Daraus folgt:

IV. \emph{Jede Zahl der Form \(x^2 + pxy - y^2\), die absolut \(< (2p - 3)^2\) und die nicht durch \(p\) teilbar ist, ist eine Primzahl.}

Insbesondere gilt dies für die Zahlen \Go{de-q-F81-5-10}{(10.)}.

Setzt man \(y = 1\), \(2x + p = z\), so wird \(4\varphi = z^2 - D\). Ist also \(z\) ungerade und \(z^2 < p^2 + 4 + 4(2p - 3)^2\), so ist \(\varphi\) eine Primzahl oder durch \(p\) teilbar. Im letzteren Falle ist \(z^2 \equiv D \equiv 4 \pmod{p}\), also \(z \equiv \pm 2\). Für \(z = p \pm 2\) ist \(\varphi = \pm p\) eine Primzahl. Für \(z = 3p \pm 2\) ist \(\varphi = p(2p \pm 3)\) ein Produkt von zwei Primzahlen. Der Wert \(z = 5p - 2\) ist schon zu groß. Ich bemerke noch, daß \((4p - 5)^2 < p^2 + 4 + 4(2p - 3)^2\) ist, falls \(p > 5\) ist.

\NFolio{F81}{980}V. \emph{Ist \(z\) eine ungerade Zahl, so ist \(\frac{1}{4}(z^2 - D)\) eine Primzahl, wenn \(z < 3p - 2\), oder wenn (für \(p > 5\)) \(3p + 2 < z < 4p - 3\) ist.}

VI. \emph{Ist \(x < 2p - 1\), aber nicht gleich \(\frac{1}{2}(3p - 1)\) oder \(\frac{3}{2}(p + 1)\), so ist für \(p > 5\)}
\[x^2 - x - \frac{1}{4}(p^2 + 3)\]
\emph{eine Primzahl.}

Geeignete Werte sind
\[\begin{array}{lccccccc} p & = & 3 & 5 & 7 & 13 & 17 \\ D & = & 13 & 29 & 53 & 173 & 293 . \end{array}\]

Ähnliche Sätze lassen sich für jede Diskriminante ableiten, deren Formenklassen alle zweiseitige sind, so daß jedes Geschlecht nur eine Klasse enthält.

\selectlanguage{german}\frenchspacing
\UnitStart{F82}{1}{1913a. Reduktion der indefiniten quadratischen Formen}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1913, pp.~202–211}
\NFolio{F82}{202}\ChapTitle{Über die Reduktion der indefiniten binären quadratischen Formen.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Als Einleitung zu Untersuchungen über die indefiniten binären quadratischen Formen, die Hr. I. \textsc{Schur} hier veröffentlichen wird, möchte ich die Darstellung mitteilen, die ich von jeher für ihre \emph{Reduktion} gegeben habe. Diese Theorie ist bei \textsc{Gauss} und selbst bei \textsc{Dirichlet} noch recht kompliziert. Erst Hr. \textsc{Mertens} hat (\emph{\textsc{Crelles} Journal Bd. 89, S. 332}) die einfachste Herleitung gefunden, und seiner Methode schließe ich mich im wesentlichen an. Die Variante seiner Deduktion, die Hr. H. \textsc{Weber} in seinem \emph{Lehrbuch der Algebra, Bd. I,} § 132 gegeben hat, ist nur anwendbar in dem Falle, wo die Koeffizienten der Form ganze Zahlen sind, weil sie auf der Periodizität der Kettenbruchentwicklung beruht. Die Darstellung des Hrn. \textsc{Markoff}, \emph{Math. Ann. Bd. 15, S. 381}, sowie die spätere von \textsc{Minkowski}, \emph{Math. Ann. Bd. 54, S. 91}, gehen von dem Satze von \textsc{Lagrange} aus, der bei mir (\Go{de-F82-s5}{§ 5}) als Endresultat der Entwicklung erscheint.

\Head{\SecMark{F82-s1}{§ 1}§ 1.}
In der binären quadratischen Form
\[\varphi(x, y) = ax_2 + bxy + cy^2 = (a, b, c)\text{\Sic{f678}}\]
der positiven Diskriminante
\[b^2 - 4ac = D = R^2\]
seien die Koeffizienten beliebige reelle Größen, während die Variabeln nur ganzzahlige Werte annehmen sollen. Der Fall \(D = 0\) wird ausgeschlossen, ebenso der Fall, wo die Gleichung \(a + bz + cz^2 = 0\) rationale Wurzeln hat. Von diesen Wurzeln
\[r = -\frac{R + b}{2c} = \frac{2a}{R - b}, \qquad s = \frac{R - b}{2c} = -\frac{2a}{R + b}\]
nennt man \(r\) die \emph{erste}, \(s\) die \emph{zweite} (\(R > 0\)). Die Form \(\varphi\) nimmt also den Wert \(0\) nicht an, \(a\) und \(c\) sind stets von \(0\) verschieden, \(r\) und \NFolio{F82}{203}\(s\) weder \(0\) noch \(\infty\); nie ist \(b = \pm R\), oder wenn \(\beta\) eine ganze Zahl ist, \(\pm R = b' = b + 2a\beta\) (oder \(b + 2c\beta\)), weil \(b'\) der zweite Koeffizient einer äquivalenten (parallelen) Form ist.

Zwei Formen \(\varphi(x, y)\) und \(\varphi'(x', y')\) heißen (eigentlich) äquivalent, wenn \(\varphi\) in \(\varphi'\) durch eine Substitution\FA{q-F82-1-1}
\[P = \begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix}, \qquad \begin{aligned} x &= \alpha x' + \beta y' \\ y &= \gamma x' + \delta y' \end{aligned} \tag{1.}\]
übergeht, deren Koeffizienten \emph{ganze} Zahlen sind, und deren Determinante \(\alpha\delta - \beta\gamma = +1\) ist. Ist \(r'\) die erste Wurzel von \(\varphi'\), so ist dann\FA{q-F82-1-2}
\[r = \frac{\gamma + \delta r'}{\alpha + \beta r'}. \tag{2.}\]
Mit \((\delta)\) bezeichne ich die spezielle Substitution
\[(\delta) = \begin{pmatrix} 0 & -1 \\ +1 & \delta \end{pmatrix}, \qquad r = -\delta - \frac{1}{r'}. \tag{3.}\]
Durch diese geht \(\varphi = (a,\penalty300  b,\penalty300  a_1)\) in die (nach rechts) \emph{benachbarte} Form \(\varphi_1 = (a_1,\penalty300  b_1,\penalty300  a_2)\) über, wo\FA{q-F82-1-4}
\[b_1 + b = 2a_1\delta, \qquad a_2 = a - b\delta + a_1\delta^2 = a + \frac{1}{2}\delta(b - b_1)\text{\Sic{f679}} \tag{4.}\]
ist. Daß in der ersten Gleichung \(\delta\) eine ganze Zahl ist, drücke ich auch durch die Kongruenz \(b_1 \equiv -b \pmod{2a_1}\) aus.

Eine Form \((a,\penalty300  b,\penalty300  c)\) heißt \emph{reduziert}, wenn\FA{q-F82-1-5}
\[b < R, \qquad b > R - 2|a|, \qquad b > R - 2|c| \tag{5.}\]
ist. Dann ist
\[|R + b|(R - b) = 4|ac| > (R - b)^2, \qquad |R + b| > R - b, \qquad b > 0,\]
und
\[b^2 < R^2 = b^2 - 4ac, \qquad ac < 0\]
demnach
\[(b + 2|a|)^2 > R^2 = b^2 + 4|ac|, \qquad b > |c| - |a|,\]
ebenso \(b > |a| - |c|\), also \(b > |a + c|\), endlich
\[R^2 = b^2 - 4ac > (a + c)^2 - 4ac = (a - c)^2.\]

In jeder reduzierten Form ist also
\[b > 0, \qquad ac < 0, \qquad b > |a + c|, \qquad R > |a - c|. \tag{6.}\]

Die wichtigsten Folgerungen ergeben sich aber aus einer anderen Form der Reduktionsbedingungen:

\NFolio{F82}{204}I. \emph{Ist \(\varphi\) eine reduzierte Form, so ist \(b > |R - 2e|\), sowohl wenn \(e = |a|\) als auch wenn \(e = |c|\) ist. Wenn umgekehrt auch nur für einen der beiden äußeren Koeffizienten}\FA{q-F82-1-7}
\[R > b > |R - 2e| \tag{7.}\]
\emph{ist, so ist \(\varphi\) eine reduzierte Form.}

Denn weil in einer reduzierten Form\FA{q-F82-1-8}
\[4|ac| = R^2 - b^2 = (R + b)(R - b) \tag{8.}\]
ist, so folgen aus den beiden ersten der 4 Ungleichheiten\FA{q-F82-1-9}
\[\begin{aligned} 2|a| &> R - b, & \qquad 2|c| &> R - b, \\ 2|a| &< R + b, & \qquad 2|c| &< R + b, \end{aligned} \tag{9.}\]
die beiden andern. Mithin ist
\[b > R - 2e, \qquad b > 2e - R, \qquad b > |R - 2e|.\]
Umgekehrt folgt aus \Go{de-q-F82-1-7}{(7.)} etwa für \(e = |a|\) die erste und die dritte Ungleichheit \Go{de-q-F82-1-9}{(9.)}, und daraus nach \Go{de-q-F82-1-8}{(8.)} die beiden andern.

Die Bedeutung dieses Satzes will ich noch schärfer ins Licht setzen: Wenn man weiß, welche der beiden Größen \(|a|\) und \(|c|\) die kleinere ist, etwa \(|a|\), so ist von den 3 Bedingungen \Go{de-q-F82-1-5}{(5.)} die dritte eine Folge der zweiten. Aus \(R^2 = b^2 + 4|ac|\) folgt dann \(R - 2|a| > 0\). Aber nach dem Satze I. ist auch die Bedingung \(b > R - 2|c|\) allein hinreichend, vorausgesetzt, daß auch \(2|c| < R\) ist, was, wie ich zeigen werde, in der Regel der Fall ist. Sollte aber \(2|c| > R\) sein, so können die beiden letzten Bedingungen \Go{de-q-F82-1-5}{(5.)} durch \(b > 2|c| - R\) ersetzt werden. Ist für einen der beiden äußeren Koeffizienten\FA{q-F82-1-10}
\[R > b > R - 2e \geq 0, \tag{10.}\]
so ist \(\varphi\) sicher eine reduzierte Form.

Von den beiden Wurzeln der Form \(\varphi\) hat die erste \(r\) mit \(a\), die zweite \(s\) mit \(c\) das gleiche Vorzeichen. Aus \Go{de-q-F82-1-9}{(9.)} ergeben sich
\[|r| > 1, \qquad |s| < 1, \qquad rs < 0 \tag{11.}\]
als notwendige und hinreichende Reduktionsbedingungen. Ist also \(a > 0\), so ist \(r > 1 > 0 > s > -1\), ist aber \(a < 0\), so ist \(r < -1 < 0 < s < 1\). Von den drei Zahlen \(1,\penalty300  0,\penalty300  -1\) liegen stets zwei, aber auch nur zwei zwischen \(r\) und \(s\). Daher wird \(a + bz + cz^2\) für \(z = +1\) positiv, für \(z = -1\) negativ. So ergibt sich die \emph{rationale} Form der Reduktionsbedingungen
\[\varphi(1, 1) > 0, \qquad \varphi(1, -1) < 0, \qquad \varphi(1, 0)\,\varphi(0, 1) < 0 \tag{12.}\]
oder
\[b > |a + c|, \qquad ac < 0. \tag{13.}\]

\NFolio{F82}{205}\Head{\SecMark{F82-s2}{§ 2}§ 2.}
Jede reduzierte Form \(\varphi_0 = (a_0,\penalty300  b_0,\penalty300  -a_1)\) mit den Wurzeln \(r\) und \(s\) hat eine und nur eine nach rechts benachbarte Form \(\varphi_1 = (-a_1,\penalty300  b_1,\penalty300  a_2)\), die gleichfalls reduziert ist. Sind \(r'\) und \(s'\) ihre Wurzeln, so zeigen dies die Formeln\FA{q-F82-2-1}
\[\begin{aligned} r &= -\delta - \frac{1}{r'}, & \qquad |r| &= |\delta| + \frac{1}{|r'|}, \\ \frac{1}{s'} &= -\delta - s, & \qquad \frac{1}{|s'|} &= |\delta| + |s|. \end{aligned} \tag{1.}\]
\(\delta\) hat dasselbe Vorzeichen, wie \(-a_1\), und \(|\delta|\) ist die größte ganze Zahl \(E(|r|) = E\left(\frac{1}{|s'|}\right)\) unter \(|r|\) oder unter \(\frac{1}{|s'|}\). Ebenso hat \(\varphi_0\) eine und nur eine nach links benachbarte reduzierte Form \(\varphi_{-1} = (-a_{-1},\penalty300  b_{-1},\penalty300  a_0)\). Durch Fortsetzung dieses Verfahrens erhält man aus \(\varphi_0\) eine Kette reduzierter Formen
\[\cdots \varphi_{-2}, \varphi_{-1}, \varphi_0, \varphi_1, \varphi_2, \cdots,\]
worin die Form
\[\varphi_\lambda = ((-1)^\lambda a_\lambda, b_\lambda, (-1)^{\lambda+1} a_{\lambda+1}) \tag{2.}\]
der Form \(\varphi_{\lambda-1}\) benachbart ist, und \(\varphi_{\lambda-1}\) durch die Substitution \(((-1)^\lambda k_\lambda)\) in \(\varphi_\lambda\) übergeht. Durch jedes ihrer Glieder ist die ganze Kette bestimmt; die Kette von \(\varphi_0\) ist zugleich die von \(\varphi_\lambda\). Daher kann man \(a_0\) als positiv voraussetzen. Dann sind alle Größen \(a_\lambda\), \(b_\lambda\), \(k_\lambda\) positiv. Die unendlich vielen Glieder der Kette sind alle voneinander verschieden, außer wenn \(a_0\), \(b_0\), \(a_1\) in rationalen Verhältnissen stehen. Dann wiederholt sich eine endliche (gerade) Anzahl von Formen unendlich oft periodisch.

Nach \Go{de-q-F82-1-4}{(4.)} \Go{de-F82-s1}{§ 1} ist\FA{q-F82-2-3}
\[b_\lambda + b_{\lambda-1} = 2a_\lambda k_\lambda, \qquad a_{\lambda+1} = a_{\lambda-1} + \frac{1}{2}k_\lambda(b_{\lambda-1} - b_\lambda), \tag{3.}\]
und wenn \((-1)^\lambda r_\lambda\) und \(-(-1)^\lambda s_\lambda\) die Wurzeln von \(\varphi_\lambda\) sind,
\[r_\lambda = \frac{R + b_\lambda}{2a_{\lambda+1}} = \frac{2a_\lambda}{R - b_\lambda}, \qquad s_\lambda = \frac{R - b_\lambda}{2a_{\lambda+1}} = \frac{2a_\lambda}{R + b_\lambda} \tag{4.}\]
und nach \Go{de-q-F82-2-1}{(1.)}
\[r_{\lambda-1} = k_\lambda + \frac{1}{r_\lambda}, \qquad \frac{1}{s_\lambda} = k_\lambda + s_{\lambda-1}, \qquad k_\lambda = E(r_{\lambda-1}) = E\left(\frac{1}{s_\lambda}\right) \tag{5.}\]
und mithin, wenn \(\mu > \lambda\) ist, also \(\varphi_\mu\) rechts von \(\varphi_\lambda\) steht,
\[r_\lambda = (k_{\lambda+1}, k_{\lambda+2}, \cdots k_\mu, r_\mu), \qquad \frac{1}{s_\mu} = \left(k_\mu, k_{\mu-1}, \cdots k_{\lambda+1}, \frac{1}{s_\lambda}\right). \tag{6.}\]

\NFolio{F82}{206}Setzt man \((-1)^\lambda r_\lambda = r\) und \((-1)^\mu r_\mu = r'\), so geht also \(\varphi_\lambda\) durch die Substitution
\[(-1)^\lambda r = (k_{\lambda+1}, k_{\lambda+2}, \cdots k_\mu, (-1)^\mu r') \tag{7.}\]
in \(\varphi_\mu\), und umgekehrt \(\varphi_\mu\) durch die Substitution
\[(-1)^{\mu+1} \frac{1}{r'} = \left(k_\mu, k_{\mu-1}, \cdots k_{\lambda+1}, (-1)^{\lambda+1} \frac{1}{r}\right) \tag{8.}\]
in \(\varphi_\lambda\) über. Ferner ist
\[\begin{aligned} \frac{R + b_{\lambda-1}}{2a_\lambda} &= r_{\lambda-1} = (k_\lambda, k_{\lambda+1}, k_{\lambda+2}, \cdots), \\ \frac{R - b_{\lambda-1}}{2a_\lambda} &= s_{\lambda-1} = (0, k_{\lambda-1}, k_{\lambda-2}, \cdots), \end{aligned} \tag{9.}\]
\[\frac{R}{a_\lambda} = (k_\lambda, k_{\lambda+1}, k_{\lambda+2}, \cdots) + (0, k_{\lambda-1}, k_{\lambda-2}, \cdots), \tag{10.}\]
\[\frac{b_\lambda}{a_\lambda} = (k_\lambda, k_{\lambda-1}, k_{\lambda-2}, \cdots) - (0, k_{\lambda+1}, k_{\lambda+2}, \cdots). \tag{11.}\]

Betrachtet man \(\varphi\) und \(\psi\) im weiteren Sinne als äquivalent, wenn \(\varphi\) durch eine Substitution \Go{de-q-F82-1-1}{(1.)} \Go{de-F82-s1}{§ 1} in \(\varkappa\psi\) übergeführt werden kann, so ist also jede Formenklasse durch eine unendliche Reihe positiver \((> 0)\) ganzer Zahlen \(k_\lambda\) bestimmt.

Da \(b_\lambda < R\), \(b_\lambda > R - 2a_\lambda\), \(b_{\lambda-1} > R - 2a_\lambda\) ist, so folgt aus \Go{de-q-F82-2-3}{(3.)}
\[a_\lambda k_\lambda < R, \qquad a_\lambda (k_\lambda + 2) > R, \tag{12.}\]
demnach ist stets \(a_\lambda < R\), und in der Regel \(2a_\lambda < R\), nämlich nur dann nicht notwendig, wenn \(k_\lambda = 1\) ist. Ist \(K\) das Maximum der Zahlen \(k_\lambda\), und \(A\) die untere Grenze der Zahlen \(a_\lambda\), so ist
\[A k_\lambda < R, \qquad a_\lambda (K + 2) > R, \qquad AK < R < A(K + 2). \tag{13.}\]

Ist also \(A = 0\), so ist \(K = \infty\); ist aber \(A > 0\), so ist \(K\) endlich.

Für den Fall, wo die Koeffizienten \(a\), \(b\), \(c\) von \(\varphi\) ganze Zahlen sind, füge ich noch eine Bemerkung hinzu, die für die Bestimmung der Kette (Periode) der Form \(\varphi\) von praktischer Bedeutung ist, die ich aber trotz ihres elementaren Charakters weder bei \textsc{Euler} noch in einer andern der mir bekannten Darstellungen gefunden habe. Ist \(h\) die größte ganze Zahl, die \(< R\) und \(\equiv D \pmod{2}\) ist, so setze ich \(b = h - 2l\), wo \(l\) eine ganze Zahl ist. Dann lauten die Reduktionsbedingungen \Go{de-q-F82-1-5}{(5.)} \Go{de-F82-s1}{§ 1}
\[l \geq 0, \qquad l < |a|, \qquad l < |c|, \tag{14.}\]
und die Formeln \Go{de-q-F82-2-3}{(3.)}, wenn \(b_\lambda = h - 2l_\lambda\) ist,
\[h - l_{\lambda-1} = a_\lambda k_\lambda + l_\lambda, \qquad a_{\lambda+1} = a_{\lambda-1} + k_\lambda (l_\lambda - l_{\lambda-1}). \tag{15.}\] \NFolio{F82}{207}Wenn nun aus der Form \(\varphi_{\lambda-1}\) die Werte von \(a_{\lambda-1}\), \(a_\lambda\) und \(l_{\lambda-1}\) bekannt sind, so liefert die erste Formel mit einem Schlage die beiden positiven Zahlen \(k_\lambda\) und \(l_\lambda\). Denn weil \(l_\lambda < a_\lambda\) ist, so ist \(k_\lambda\) der Quotient und \(l_\lambda\) der Rest bei der Division von \(h - l_{\lambda-1}\) durch \(a_\lambda\). Dann liefert die zweite Formel \(a_{\lambda+1}\).

\Head{\SecMark{F82-s3}{§ 3}§ 3.}
Ich will nun zeigen, daß zwei reduzierte Formen \(\varphi\) und \(\varphi'\), die äquivalent sind, derselben Kette angehören. Sei \Go{de-q-F82-1-1}{(1.)} \Go{de-F82-s1}{§ 1} die Substitution, die \(\varphi\) in \(\varphi'\) transformiert, oder wenn es mehrere Substitutionen gibt, irgendeine derselben.

Wenn auf \(\varphi\) und \(\varphi'\) in ihren Ketten \(\varphi_1\) und \(\varphi'_1\) folgen, so sind je zwei dieser vier Formen äquivalent. Daher kann man von vornherein annehmen, daß in \(\varphi\) und \(\varphi'\) die ersten Koeffizienten positiv sind. Dann sind ihre ersten Wurzeln \(r\) und \(r'\) positiv, ihre zweiten Wurzeln, die ich mit \(-s\) und \(-s'\) bezeichnen will, negativ. Die Gleichung (1.)\Sic{f680} \Go{de-F82-s1}{§ 1} gilt dann auch, wenn man \(r\) und \(r'\) durch \(-s\) und \(-s'\) ersetzt. Die Koeffizienten von \(P\) haben in diesem Falle gewisse Eigenschaften:

\emph{Stets ist \(\beta\gamma \geq 0\) und nur dann \(\beta\gamma = 0\), wenn \(\beta = \gamma = 0\) ist.}

Da man \(P\) durch \(-P\) ersetzen kann, so sei \(\alpha > 0\), und sei \(\gamma > 0\), falls \(\alpha = 0\) ist. Dies kann aber nicht eintreten. Sonst wäre \(\beta\gamma = -1\), \(\beta = -1\), \(\gamma = 1\), \(r = -\delta - \frac{1}{r'}\), also \(\delta = -r - \frac{1}{r'} < -1\), zugleich aber auch \(\delta = +s + \frac{1}{s'} > 1\). Daher ist \(\alpha \geq 1\).

Die Gleichung \Go{de-q-F82-1-2}{(2.)} \Go{de-F82-s1}{§ 1} kann man auf die Form
\[(\alpha r - \gamma) \left(\frac{\alpha}{r'} + \beta\right) = 1, \qquad (\alpha s + \gamma) \left(\frac{\alpha}{s'} - \beta\right) = 1 \tag{1.}\]
bringen.

Ist \(\beta = 0\), so ist \(\alpha = \delta = 1\), \(\gamma = s' - s\), \(|\gamma| < 1\), also \(\gamma = 0\). Ist umgekehrt \(\gamma = 0\), so ist \(\beta = \frac{1}{r} - \frac{1}{r'}\), \(|\beta| < 1\), also \(\beta = 0\). Dann ist \(P\) die identische Substitution, also \(\varphi = \psi\)\Sic{f681}.

\emph{Ist \(\beta > 0\), so ist \(\gamma \geq \alpha\):}
\[\frac{\alpha}{r'} + \beta > 1, \qquad \alpha r - \gamma < 1, \qquad \gamma + 1 > \alpha r > \alpha.\]
\emph{Ist \(\gamma > 0\), so ist \(\beta \geq \alpha\):}
\[\alpha s + \gamma > 1, \qquad \frac{\alpha}{s'} - \beta < 1, \qquad \beta + 1 > \frac{\alpha}{s'} > \alpha.\]
Daher ist in allen Fällen \(\beta\gamma > 0\), \(\alpha\delta > 1\), also auch \(\delta\) positiv. Sollten \(\beta\) und \(\gamma\) beide negativ sein, so sind in der inversen Substitution\NFolio{F82}{208}
\[P^{-1} = \begin{pmatrix} \delta & -\beta \\ -\gamma & \alpha \end{pmatrix}\]
alle Koeffizienten positiv. Indem man nötigenfalls \(\varphi\) und \(\varphi'\) vertauscht, kann man erreichen, daß \(P\) selbst lauter positive Koeffizienten hat. Dann ist, wie oben gezeigt,
\[\begin{array}{lll} \gamma \geq \alpha, & \gamma\delta \geq \alpha\delta > \beta\gamma, & \delta > \beta, \\ \beta \geq \alpha, & \beta\delta \geq \alpha\delta > \beta\gamma, & \delta > \gamma, \end{array}\]
also
\[\beta \geq \alpha, \qquad \gamma \geq \alpha, \qquad \delta > \beta, \qquad \delta > \gamma. \tag{2.}\]

Sind \(\beta\) und \(\delta > \beta\) zwei positive teilerfremde Zahlen, so kann man stets und nur in einer Weise zwei positive Zahlen \(\xi = \alpha\) und \(\eta = \gamma\) so bestimmen, daß \(\delta\xi - \beta\eta = 1\) und außerdem \(\xi \leq \beta\), also \(\eta < \delta\) wird. Nach \textsc{Bachet} entwickle man
\[\frac{\delta}{\beta} = (k_1, k_2, \cdots k_\mu)\]
in einen Kettenbruch, worin \(k_2, \cdots k_\mu\) positiv sind. Man kann \(\mu\) gerade wählen, und dann ist der Kettenbruch vollständig bestimmt. Weil \(\delta > \beta\) ist, so ist auch \(k_1 > 0\). Die positiven teilerfremden Zahlen \(\alpha\) und \(\gamma\) sind jetzt durch die Gleichung
\[\frac{\gamma}{\alpha} = (k_1, k_2, \cdots k_{\mu-1})\]
bestimmt. Nach der Bezeichnung von \textsc{Euler} ist
\[\begin{array}{ll} \alpha = [k_2, \cdots k_{\mu-1}], & \beta = [k_2, \cdots k_\mu], \\ \gamma = [k_1, \cdots k_{\mu-1}], & \delta = [k_1, \cdots k_\mu], \end{array}\]
und mithin ist\FA{q-F82-3-3}
\[r = \frac{\gamma + \delta r'}{\alpha + \beta r'} = (k_1, k_2, \cdots k_{\mu-1}, k_\mu, r'). \tag{3.}\]

Ist z. B. \(\alpha = \gamma\), so ist \(\alpha = \gamma = 1\), \(\delta = \beta + 1\) und \(r = (1,\penalty300  \beta,\penalty300  r')\). Ist \(\alpha = \beta = 1\), so ist \(\delta = \gamma + 1\) und \(r = (\gamma,\penalty300  1,\penalty300  r')\). Da aber eine irrationale positive Größe \(r\) nur auf eine Art in einen Kettenbruch entwickelt werden kann, so sind, weil \(r' > 1\) ist, die positiven ganzen Zahlen \(k_1,\penalty300  k_2,\penalty300  \cdots k_\mu\) die ersten \(\mu\) Teilnenner des Kettenbruchs für \(r\), und folglich ist \Go{de-q-F82-3-3}{(3.)} die Substitution, die \(\varphi\) in \(\varphi_\mu\) überführt, und demnach ist \(\varphi' = \varphi_\mu\). Diese Form \(\varphi_\mu\) steht in der Kette rechts von \(\varphi\), weil wir \(\beta\) und \(\gamma\) als positiv vorausgesetzt haben. Hätten wir sie negativ gewählt, so würde \(\varphi'\) links von \(\varphi\) stehen.

\Head{\SecMark{F82-s4}{§ 4}§ 4.}
Es bleibt noch zu beweisen, daß jede Form \((a_0,\penalty300  b_0,\penalty300  a_1)\) einer reduzierten äquivalent ist. Sei \((a_1,\penalty300  b_1,\penalty300  a_2)\) eine benachbarte Form, worin \(|b_1| \leq |a_1|\) ist, \((a_2,\penalty300  b_2,\penalty300  a_3)\) eine dazu benachbarte Form, worin \(|b_2| \leq |a_2|\) \NFolio{F82}{209}ist, usw. Nach einer endlichen Anzahl von Schritten kommt man so zu einer Form \((a_n,\penalty300  b_n,\penalty300  a_{n+1})_1\)\Sic{f682}, worin \(a_n a_{n+1} < 0\) ist.

Denn in einer Form \((a,\penalty300  b,\penalty300  c)\), worin \(ac > 0\) und \(|b| \leq |a|\) ist, ist \(b^2 - 4|bc| \geq b^2 - 4|ac| > 0\), also \(|b| > 4|c|\).

Soweit also \(a,\penalty300  a_1,\penalty300  a_2,\penalty300  \cdots\) dasselbe Zeichen haben, ist
\[|a_1| \geq |b_1| > 4|a_2| \geq 4|b_2| > 16|a_3| \geq 16|b_3| > \cdots\]
also \(|b_1| > 4^{m-1}|b_m|\) und \(0 < 4a_m a_{m+1} = b_m^2 - D < 4^{-2m+2} b_1^2 - D\). Wählt man \(m\) so groß, daß diese Zahl negativ wird, so muß daher \(a_n a_{n+1}\) für einen Wert \(n < m\) negativ werden.

In einer Form \(\varphi = (a,\penalty300  b,\penalty300  c)\) aber, worin \(ac < 0\) ist, ist \(R^2 = b^2 + 4|ac|\), demnach ist die kleinere der beiden Größen \(2|a|\) oder \(2|c| \leq R\). Im zweiten Falle sei \((a',\penalty300  b',\penalty300  c)\) eine mit \(\varphi\) äquivalente Form, worin \(b' \equiv b \pmod{2c}\) und \(R > b' > R - 2|c|\) ist. Nach (10) \Go{de-F82-s1}{§ 1} ist diese Form eine reduzierte.

Zu demselben Ergebnis gelangt man nach \textsc{Hermite} auf folgendem Wege: Sei \(\varphi = \xi\eta = (px + qy)(rx + sy)\) eine Form der Diskriminante \(D = (ps - qr)^2 = R^2\). Die positive Form \(\xi^2 + \eta^2\) der Diskriminante \(-4\) geht durch die Substitution \(\xi = px + qy\), \(\eta = rx + sy\) in eine Form \(\psi(x, y)\) der Diskrimininate\Sic{f683} \(-\Delta = -4R^2\) über. Soll der Wert von \(\psi\) eine gegebene Grenze nicht überschreiten, so müssen die ganzen Zahlen \(x\) und \(y\) unter bestimmten Grenzen liegen. Folglich hat \(\psi\) ein Minimum \(k\), und es gibt eine mit \(\psi\) äquivalente Form \((k,\penalty300  l,\penalty300  m)\), worin \(|l| \leq k\) ist, und weil \(k\) das Minimum von \(\psi\) ist, \(k \leq m\) ist. Daher ist \(\Delta = 4km - l^2 \geq 4k^2 - k^2 = 3k^2\). Für die Werte von \(x\) und \(y\), wofür \(\psi = k\) ist, sei \(\varphi = a\). Dann ist
\[2|\xi\eta| \leq \xi^2 + \eta^2 \leq \sqrt{\frac{1}{3}\Delta}, \qquad |a| \leq \sqrt{\frac{1}{3}} R < R.\]
Daher gibt es eine zu \(\varphi\) äquivalente Form \((a,\penalty300  b,\penalty300  c)\), worin \(|b| \leq |a| < R\) ist. Ist aber \(b^2 < R^2 = b^2 - 4ac\), so ist \(ac\) negativ.

II. \emph{In jeder Klasse gibt es eine Form \((a,\penalty300  b,\penalty300  c)\), worin \(|b| \leq |a| \leq |c|\) und mithin \(ac < 0\) ist.}

Zunächst folgt aus \(4ac < b^2 < |ac|\)\Sic{f684}, daß \(ac < 0\) ist. Da ferner \((a,\penalty300  b,\penalty300  c)\) und \((c,\penalty300  -b,\penalty300  a)\) äquivalente Formen sind, so genügt es, in der Klasse \(\mathfrak{K}\) eine Form zu finden, worin \(|b| < |a|\)\Sic{f685} und \(|b| < |c|\)\Sic{f686} ist. Nun gibt es in \(\mathfrak{K}\) eine Form \((a,\penalty300  b,\penalty300  -a_1)\), worin \(a\) und \(a_1\) dasselbe Vorzeichen \(\varepsilon\) haben und \(|b| \leq \varepsilon a\) ist. Sollte nicht zugleich \(|b| \leq \varepsilon a_1\) sein, so genügt der Forderung die benachbarte Form \((-a_1,\penalty300  b_1,\penalty300  a_2)\), worin \(|b_1| \leq \varepsilon a_1\) ist. Denn es ist
\[|b_1| \leq \varepsilon a_1 < |b| \leq \varepsilon a < \varepsilon a_2.\] \NFolio{F82}{210}Die letzte Ungleichheit folgt aus Gleichung
\[b^2 - b_1^2 = 4\varepsilon a_1(\varepsilon a_2 - \varepsilon a).\]
Daher kann man eine zu \(+\psi\) oder \(-\psi\) (eigentlich oder uneigentlich) äquivalente Form \(\varphi = (a,\penalty300  b,\penalty300  -c)\) finden, worin \(a,\penalty300  b,\penalty300  c\) positiv sind und \(b \leq a \leq c\) ist. Ist \(\varphi(1, -1) = a - b - c = -a'\), so ist
\[D = b^2 + 4ac = (2a - b)^2 + 4aa' \geq a^2 + 4aa' \geq 5m^2,\]
wenn \(m\) die kleinere der beiden positiven Größen \(a\) und \(a'\) ist. Demnach ist
\[m \leq \sqrt{\frac{1}{5}D}, \tag{1.}\]
und die Gleichheit gilt nur dann, wenn \(a = b = a' = c\), also \(\varphi = a(1,\penalty300  1,\penalty300  -1)\) ist.

\Head{\SecMark{F82-s5}{§ 5}§ 5.}
Für die durch \(\varphi\) bestimmte Klasse \(\mathfrak{K}\) mögen die Formen
\[\varphi_\lambda = (a_\lambda, b_\lambda, a_{\lambda+1}), \tag{\(\mathfrak{K}\)}\]
wo sich \(\lambda\) von \(-\infty\) bis \(+\infty\) bewegt, die Kette der reduzierten Formen bilden. Ist dann \(a\) irgendeine durch \(\varphi\) (eigentlich) darstellbare Zahl, so gibt es in \(\mathfrak{K}\) eine Form \((a,\penalty300  b',\penalty300  c')\), deren erster Koeffizient \(a\) ist, und dazu eine parallele Form \(\psi = (a,\penalty300  b,\penalty300  c)\), worin \(R > b > R - 2|a|\) ist. Ist nun \(2|a| \leq R\), so ist \(\psi\) nach \Go{de-q-F82-1-10}{(10.)} \Go{de-F82-s1}{§ 1} eine reduzierte Form, also ist \(a\) eine der Zahlen \(a_\lambda\). So ergibt sich der Satz von \textsc{Lagrange}:

III. \emph{Unter den Zahlen \(a_\lambda\) finden sich alle durch \(\varphi\) darstellbaren Zahlen, die absolut \(\leq \frac{1}{2}R\) sind.}

Da \(R^2 = b_\lambda^2 + 4|a_\lambda a_{\lambda+1}|\) ist, so ist von je zwei aufeinander folgenden Größen \(a_\lambda\)\Sic{f687} mindestens eine \(< \frac{1}{2}R\). Wie in \Go{de-F82-s2}{§ 2} gezeigt, kann nur dann \(|a_\lambda| > \frac{1}{2}R\) sein, wenn \(k_\lambda = 1\) ist. Es gilt also der Satz:

IV. \emph{In einer reduzierten Form \((a,\penalty300  b,\penalty300  c)\), worin \(|a| > \frac{1}{2}R\) ist, ist \(-|a| + b + |c| < \frac{1}{2}R\); und in einer solchen, worin \(|c| > \frac{1}{2}R\) ist, ist \(|a| + b - |c| < \frac{1}{2}R\).}

Die Zahlen \(a_\lambda\), die absolut \(< \frac{1}{2}R\) sind, sind die absolut kleinsten durch \(\varphi\) darstellbaren Zahlen. Für die Zahlen \(a_\lambda\), die absolut \(> \frac{1}{2}R\) sind, trifft dies nicht zu. Denn ist z. B. \(\varphi = (1,\penalty300  9,\penalty300  -8)\) die \NFolio{F82}{211}Hauptform der Diskriminante \(D = 113\), so sind die Zahlen \(\pm a_\lambda\) gleich \(1,\penalty300  2,\penalty300  4\) und \(8\). Die durch \(\varphi\) darstellbare Zahl \(7 = 5^2 + 9 \ldotp 5 \ldotp 6 - 8 \ldotp 6^2\) kommt nicht unter ihnen vor.

Ähnliche Sätze gelten für die mittleren Koeffizienten \(b_\lambda\) der Formen der Kette \(\mathfrak{K}\).

V. \emph{Liegt der mittlere Koeffizient \(b\) irgendeiner Form \((a,\penalty300  b,\penalty300  c)\) der Klasse \(\mathfrak{K}\) zwischen \(-R\) und \(+R\), so ist, falls \(|a| \leq |c|\) ist, eine der Zahlen \(b_\lambda \equiv b \;\mathrm{mod}\; (2a)\).}

Da \(b^2 < R^2 = b^2 - 4ac\) ist, so ist \(ac\) negativ, also \(2|a| < R\). Ist nun \(b' \equiv b \;\mathrm{mod}\; (2a)\) und \(R > b' > R - 2|a|\), so ist die zu \((a,\penalty300  b,\penalty300  c)\) parallele Form \((a,\penalty300  b',\penalty300  c')\) nach \Go{de-q-F82-1-10}{(10.)} \Go{de-F82-s1}{§ 1} eine reduzierte Form \(\varphi_\lambda\). Daher ist \(a = a_\lambda\) und \(b' = b_\lambda \equiv b \pmod{2a}\).

VI. \emph{Liegt der mittlere Koeffizient \(b\) einer Form der Klasse \(\mathfrak{K}\) zwischen \(0\) und \(R\), so gibt es eine Größe \(b_\lambda \geq b\).}

Denn zwischen \(R\) und \(R - 2|a|\) gibt es nur eine Größe \(b_\lambda\), die \(\equiv b \pmod{2a}\) ist. Daher kann \(b\) nicht zwischen \(b_\lambda\) und \(R\) liegen.

Endlich sei \(b'_\lambda\) der absolut kleinste Rest von \(b_\lambda \pmod{2a_\lambda}\), also \(|b'_\lambda| \leq |a_\lambda|\).

VII. \emph{Liegt der mittlere Koeffizient \(b\) einer Form der Klasse \(\mathfrak{K}\) zwischen \(-R\) und \(+R\), so gibt es eine Größe \(b'_\lambda\), die absolut \(\leq b\)\Sic{f688} ist.}

Denn zwischen \(-a\) und \(+a\) gibt es nur eine Größe \(b'_\lambda\), die \(\equiv b_\lambda \equiv b \pmod{2a}\) ist. Daher kann \(b\) nicht zwischen \(-b'_\lambda\) und \(+b'_\lambda\) liegen.

\selectlanguage{german}\frenchspacing
\UnitStart{F83}{1}{1913b. Die Markoffschen Zahlen}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1913, pp.~458–487}
\NFolio{F83}{458}\ChapTitle{Über die \textsc{Markoff}schen Zahlen.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Hr. \textsc{Andrej Markoff} hat, \emph{Math. Annalen, Bd. 15 und 17,} zwei Arbeiten veröffentlicht \emph{Sur les formes quadratiques binaires indéfinies.} In der indefiniten Form
\[\psi = (a, b, c) = ax^2 + bxy + cy^2\]
seien die Koeffizienten \(a,\penalty300  b,\penalty300  c\) beliebige reelle Größen, die Variabeln \(x, y\) ganze Zahlen. Die Diskriminante von \(\psi\) sei \(D = b^2 - 4ac\), die untere Schranke aller Werte des absoluten Betrages \(|\psi|\) von \(\psi\) sei \(M\). Für die Form \(k\psi\) haben diese Größen die Werte \(k^2 D\) und \(kM\). Dann beweist Hr. \textsc{Markoff}:

\emph{Für die Gesamtheit aller indefiniten Formen \(\psi\) ist}
\[\text{lim. inf. } \frac{\sqrt{D}}{M} = 3.\]

\emph{Ist \(\sqrt{D} < 3M\), so ist \(\psi\), mit einem passenden Faktor \(k\) multipliziert, einer Form}
\[\varphi = px^2 + (3p - 2q)xy + (r - 3q)y^2\]
\emph{(eigentlich oder uneigentlich) äquivalent. Hier sind \(p,\penalty300  q,\penalty300  r\) positive ganze Zahlen, \(p\) genügt, zusammen mit zwei andern ganzen Zahlen, \(p_1\) und \(p_2\), der unbestimmten Gleichung}
\[p^2 + p_1^2 + p_2^2 = 3pp_1p_2,\]
\emph{\(\pm q\) ist der absolut kleinste Rest von \(\frac{p_1}{p_2} \pmod{p}\), und \(r\) ist durch die Gleichung \(pr - q^2 = 1\) bestimmt. Für diese Form \(\varphi\) ist}
\[D = 9p^2 - 4, \qquad M = p, \qquad \frac{\sqrt{D}}{M} = 3\sqrt{1 - 4 : 9p^2} < 3.\]
\emph{Die Form \(\varphi\) ist der Form \(-\varphi\) eigentlich äquivalent, und sogar jeder der vier Formen}
\[\pm (px^2 - 2qxy + ry^2) \pm 3y(px - qy).\]
\emph{Sind die Verhältnisse der Koeffizienten von \(\psi\) nicht rational, so ist stets \(M \leq \frac{1}{3}\sqrt{D}\).}

\NFolio{F83}{459}Trotz der außerordentlich merkwürdigen und wichtigen Resultate scheinen diese schwierigen Untersuchungen wenig bekannt zu sein. Selbst \textsc{Minkowski} erwähnt sie nicht bei der Behandlung einer verwandten Frage (\emph{Math. Annalen Bd. 54, S. 92}). Meines Wissens ist Hr. \textsc{Hurwitz} (\emph{Über eine Aufgabe der unbestimmten Analysis, Archiv der Math. u. Phys., Reihe 3, Bd. 11, S. 185}), der einzige, der über die \textsc{Markoff}sche Gleichung geschrieben hat. Die große, aber bisher wenig benutzte Theorie der Reduktion der indefiniten binären quadratischen Formen, die \textsc{Lagrange} geschaffen und \textsc{Gauss} vollendet hat, findet in den folgenden Entwicklungen eine weitgehende Anwendung.

Hr. \textsc{Markoff} führt die Beweise mit Hilfe der Kettenbrüche. Es ist mir gelungen (\Go{de-F83-s4}{§ 4}), die Eigenschaften der Form \(\varphi\) ohne dies Hilfsmittel abzuleiten, aber nicht, zu beweisen, daß die mit den Formen \(\varphi\) äquivalenten Formen die einzigen sind, wofür \(\sqrt{D} < 3M\) ist. Im zweiten Teile meiner Arbeit entwickle ich die explizite Darstellung der \textsc{Markoff}schen Zahlen \(p\) und der zugehörigen Zahlen \(q\) und \(r\) durch die Teilnenner eines Kettenbruchs. Dabei ergeben sich (\Go{de-F83-s11}{§ 11}) merkwürdige Beziehungen zu dem von \textsc{Christoffel} geschaffenen Begriff der Charakteristik einer rationalen Zahl (\emph{Lehrsätze über arithmetische Eigenschaften der Irrationalzahlen, Annali di Mat., ser. II, tom. 15, p. 270}).

Ich zitiere diese Arbeit im folgenden mit C., die zweite Arbeit des Hrn. \textsc{Markoff} (\emph{Math. Annalen, Bd. 17, S. 379}) mit M., die Arbeit des Hrn. \textsc{Hurwitz} mit H., und meine Arbeit (\emph{Über die Reduktion der indefiniten binären Formen, in diesen Sitzungsber. S. 202}) mit F.

\Head{\SecMark{F83-s1}{§ 1}§ 1.}
Die unbestimmte Gleichung\FA{q-F83-1-1}
\[a^2 + b^2 + c^2 = 3abc \tag{1.}\]
nenne ich die \textsc{Markoff}sche Gleichung, jede positive ganze Zahl \(p\), die in einer ihrer Lösungen vorkommt, eine \textsc{Markoff}sche Zahl.

I. \emph{Eine positive ganze Zahl \(p\) heißt eine \textsc{Markoff}sche Zahl, wenn \(-p^2\) durch die Hauptform der Diskriminante \(9p^2 - 4\) dargestellt werden kann.}

Nach dem Vorgange des Hrn. \textsc{Hurwitz} betrachte ich zunächst die allgemeinere Gleichung\FA{q-F83-1-2}
\[a^2 + b^2 + c^2 = kabc, \tag{2.}\]
worin alle Zeichen positive ganze Zahlen bedeuten.

Je nachdem \(a\) gerade oder ungerade ist, ist \(a^2 \equiv 0\) oder \(1 \pmod{4}\). Ist also \(k\) gerade, so müssen \(a,\penalty300  b,\penalty300  c\) alle gerade sein. Jede andere Annahme über ihre Reste \(\pmod{2}\) führt auf einen Widerspruch. Ist aber \(a = 2^n x,\penalty300  b = 2^n y,\penalty300  c = 2^n z\), wo \(x,\penalty300  y,\penalty300  z\) nicht alle gerade sind, so \NFolio{F83}{460}ist \(x^2 + y^2 + z^2 = 2^n kxyz\). Da diese Gleichung erfordert, daß \(x,\penalty300  y,\penalty300  z\) alle gerade sind, so kann demnach \(k\) überhaupt nicht gerade sein.

Je nachdem \(a\) durch \(3\) teilbar ist oder nicht, ist \(a^2 \equiv 0\) oder \(1 \pmod{3}\). Ist also \(k\) nicht durch \(3\) teilbar, so müssen \(a = 3x,\penalty300  b = 3y,\penalty300  c = 3z\) alle durch \(3\) teilbar sein. Jede andere Annahme erweist sich als unzulässig. Dann ist \(x^2 + y^2 + z^2 = 3kxyz\).

Nachdem so der Fall \(k = 2\) erledigt, und \(k = 1\) auf \(k = 3\) zurückgeführt ist, sei \(k \geq 3\). Ist \(b = c\), so ist \(a = bd\) durch \(b\) teilbar und \(d^2 + 2 = kbd\). Daher ist \(d = 1\) oder \(2\), ein Divisor von \(2\). In beiden Fällen ist \(3 = kb\), also \(k = 3\), \(b = c = 1\), \(a = d\). Ist also \(k > 3\), so können nie zwei der Zahlen \(a,\penalty300  b,\penalty300  c\) gleich sein. Für \(k = 3\) will ich die beiden Lösungen \(1,\penalty300  1,\penalty300  1\) und \(2,\penalty300  1,\penalty300  1\) \emph{singuläre} nennen. In jeder andern Lösung sind \(a,\penalty300  b,\penalty300  c\) verschieden. Von den zu entwickelnden Resultaten gelten viele für diese beiden Lösungen nicht, was ich nicht immer besonders erwähnen werde.

Hat die Gleichung \(f(x) = x^2 + b^2 + c^2 - kbcx = 0\) die beiden Wurzeln \(a\) und \(a'\), so ist \(a + a' = kbc, aa' = b^2 + c^2\). Also ist auch \(a'\) eine positive ganze Zahl und \(a',\penalty300  b,\penalty300  c\) eine neue Lösung der Gleichung \Go{de-q-F83-1-2}{(2.)}. Hr. \textsc{Hurwitz} nennt sie der Lösung \(a,\penalty300  b,\penalty300  c\) \emph{benachbart.} Ist \(a > b > c\), so ist \(f(b) < 3b^2 - kcb^2 \leq 0\). Daher liegt \(b\) zwischen den beiden Wurzeln \(a\) und \(a'\), es ist also \(a > b > a'\). Nennt man das Produkt \(abc\) das \emph{Gewicht} der Lösung \(a,\penalty300  b,\penalty300  c\), so hat demnach die neue Lösung ein kleineres Gewicht als die ursprüngliche. Dies Verfahren zur Bildung neuer Lösungen von kleinerem Gewicht kann stets fortgesetzt werden, wenn die drei Zahlen der Lösung verschieden sind. Folglich kann nicht \(k > 3\) sein. Ist aber \(k = 3\), so muß es schließlich auf eine singuläre Lösung führen.

Demnach ist die Gleichung \Go{de-q-F83-1-2}{(2.)} nur für \(k = 3\) und \(k = 1\) lösbar, und der zweite Fall läßt sich durch die Substitution \(a = 3x,\penalty300  b = 3y,\penalty300  c = 3z\) auf den ersten zurückführen.

Drei Zahlen, die der Gleichung \Go{de-q-F83-1-1}{(1.)} genügen, haben keinen Teiler gemeinsam (H. S. 194). Denn ist \(a = dx,\penalty300  b = dy,\penalty300  c = dz\), so ist \(x^2 + y^2 + z^2 = 3dxyz\), und mithin \(d = 1\). Folglich sind auch je zwei der Zahlen \(a,\penalty300  b,\penalty300  c\) teilerfremd, und die in I. erwähnte Darstellung ist immer eine eigentliche. Insbesondere kann höchstens eine von ihnen gerade sein. \(a\) kann aber nicht durch \(4\) teilbar sein. Sonst wäre \(0 \equiv 3abc = a^2 + b^2 + c^2 \equiv 0 + 1 + 1 \pmod{4}\). Da\FA{q-F83-1-3}
\[a + a' = 3bc, \qquad aa' = b^2 + c^2 \tag{3.}\]
ist, so muß jede ungerade Primzahl, die in \(a\) aufgeht, von der Form \(4n + 1\) sein. Daraus folgt:

\NFolio{F83}{461}II. \emph{Ist \(p\) eine \textsc{Markoff}sche Zahl, so ist entweder \(p \equiv 1 \pmod{4}\) oder \(p \equiv 2 \pmod{8}\).}

Aus den Gleichungen
\[a^2 + (b - c)^2 = bc(3a - 2), \qquad a^2 + (b + c)^2 = bc(3a + 2)\]
folgt:

III. \emph{Ist \(p\) eine \textsc{Markoff}sche Zahl, so ist jeder ungerade Primfaktor von \(p\), \(3p - 2\) und \(3p + 2\) von der Form \(4n + 1\).}

Diese Eigenschaft besitzen aber auch Zahlen, die, wie \(37\) oder \(61\), keine \textsc{Markoff}sche Zahlen sind.

Die singuläre Lösung \(1,\penalty300  1,\penalty300  1\) hat nur \Sperr{eine} benachbarte Lösung \(2,\penalty300  1,\penalty300  1\). Diese hat außer jener noch eine zweite \(5,\penalty300  2,\penalty300  1\). Jede andere Lösung \(a,\penalty300  b,\penalty300  c\) hat drei verschiedene benachbarte Lösungen (M. S. 397)
\[a', b, c \qquad a, b', c \qquad a, b, c',\]
wo
\[a' = 3bc - a, \qquad b' = 3ac - b, \qquad c' = 3ab - c \tag{4.}\]
ist. Ist \(a\) die größte der drei Zahlen \(a,\penalty300  b,\penalty300  c\), so ist
\[a' < a, \qquad b' > a, \qquad c' > a\]
und sogar \(a'\) kleiner als die größere der beiden Zahlen \(b\) und \(c\). Von den drei mit \(a,\penalty300  b,\penalty300  c\) benachbarten Lösungen hat also die eine, \(a',\penalty300  b,\penalty300  c\), ein kleineres Gewicht, jede der beiden andern ein größeres. Zu einer Lösung \(L\) gibt es eine und nur eine benachbarte Lösung \(L_1\) von kleinerem Gewicht, zu dieser wieder eine solche \(L_2\) usw. Die Reihe dieser Lösungen \(L,\penalty300  L_1,\penalty300  L_2,\penalty300  \cdots\) muß nach den obigen Ausführungen mit \(5,\penalty300  2,\penalty300  1\) \(2,\penalty300  1,\penalty300  1\) \(1,\penalty300  1,\penalty300  1\) schließen. Auf dem umgekehrten Wege gelangt man von \(1,\penalty300  1,\penalty300  1\) zu jeder Lösung. Will man aber von einer Lösung \(L\) zu Lösungen höheren Gewichtes aufsteigen, so kann dies an jeder Stelle auf zwei verschiedene Arten geschehen.

Bei Anwendung dieses Verfahrens auf eine gegebene Lösung \(p,\penalty300  a,\penalty300  b\) kann man sich die Beschränkung auferlegen, die Zahl \(p\) stets festzuhalten. Alle Lösungen, die man so erhält, will ich eine \emph{Kette} von Lösungen nennen (vgl. \Go{de-F83-s9}{§ 9}). Sie ist durch jedes ihrer Glieder völlig bestimmt. Sie enthält eine und nur eine Lösung, worin \(p\) die größte der drei Zahlen ist. Unentschieden ist bis jetzt die Frage, ob einer \textsc{Markoff}schen Zahl \(p\) zwei verschiedene Ketten entsprechen können, d. h. ob \(p\) in zwei Lösungen \(p,\penalty300  a,\penalty300  b\) und \(p,\penalty300  c,\penalty300  d\) die größte Zahl sein kann.

Aus \Go{de-q-F83-1-3}{(3.)} folgt
\[(a - a')^2 = 9b^2c^2 - 4(b^2 + c^2) = 4b^2c^2 + (b^2c^2 - 4) + 4(b^2 - 1)(c^2 - 1).\]
Ist \(a\) die größte der Zahlen \(a,\penalty300  b,\penalty300  c\), und sind \(b\) und \(c\) nicht beide \(1\), so ist demnach (vgl. \Go{de-q-F83-1-3}{(3.)})\FA{q-F83-1-5}
\[a - a' > 2bc, \qquad 3bc > a > 2bc. \tag{5.}\] \NFolio{F83}{462}Ist \(b > c\), so ist in der Lösung \(a',\penalty300  b,\penalty300  c\) die größte Zahl \(b\). Daher ist \(b > 2a'c\) und
\[a' < \frac{b}{2c}, \qquad a > 3bc - \frac{b}{2c} > \frac{5}{2}bc \qquad (b > c), \tag{6.}\]
also auch
\[b > \frac{5}{2}a'c > \frac{5}{2}c. \tag{7.}\]
Außer den singulären Lösungen bildet hiervon auch die ihnen benachbarte Lösung \(5,\penalty300  2,\penalty300  1\) eine Ausnahme.

\Head{\SecMark{F83-s2}{§ 2}§ 2.}
Aus der Relation
\[p^2 + p_1^2 + p_2^2 = 3pp_1p_2\]
haben wir geschlossen, daß je zwei der drei positiven ganzen Zahlen \(p_\varkappa\) teilerfremd sind. Mithin ist
\[\frac{p_1}{p_2} \equiv -\frac{p_2}{p_1} \pmod{p}. \tag{1.}\]
Sei \(\varepsilon = \pm 1\), und sei
\[\begin{aligned} \varepsilon q &\equiv \frac{p_1}{p_2} \equiv -\frac{p_2}{p_1} \pmod{p}, \\ \varepsilon q_1 &\equiv \frac{p_2}{p} \equiv -\frac{p}{p_2} \pmod{p_1}, \\ \varepsilon q_2 &\equiv \frac{p}{p_1} \equiv -\frac{p_1}{p} \pmod{p_2}, \end{aligned} \tag{2.}\]
wo \(q_\varkappa\) zwischen \(1\) und \(p_\varkappa - 1\) liegt. Dann ist
\[p_1^2(1 + q^2) \equiv p_1^2 + p_2^2 \equiv 0 \pmod{p}.\]
Daher bestimmen die Gleichungen\FA{q-F83-2-3}
\[pr - q^2 = 1, \quad p_1r_1 - q_1^2 = 1, \quad p_2r_2 - q_2^2 = 1 \tag{3.}\]
drei ganze Zahlen \(r_\varkappa\). Z. B. ist (vgl. \Go{de-F83-s5}{§ 5})
\[\begin{array}{lrrrrrrrrrrrrr} p = & 1 & 2 & 5 & 13 & 29 & 34 & 89 & 169 & 194 & 233 & 433 & 610 & 985 \\ q = & 0 & 1 & 2 & 5 & 12 & 13 & 34 & 70 & 75 & 89 & 179 & 233 & 408 \\ r = & 1 & 1 & 1 & 2 & 5 & 5 & 13 & 29 & 29 & 34 & 74 & 89 & 169. \end{array}\]

Ist nun \(p\) die größte der drei Zahlen \(p_\varkappa\), so ist\FA{q-F83-2-4}
\[\begin{aligned} p_1q_2 - p_2q_1 &= \varepsilon(p - 3p_1p_2) = -\varepsilon p', \\ p_2q - pq_2 &= \varepsilon p_1, \\ pq_1 - p_1q &= \varepsilon p_2. \end{aligned} \tag{4.}\]
Denn \(p_1q_2 - p_2q_1 + \varepsilon p'\) ist teilbar durch \(p_1\) und \(p_2\), also durch \(p_1p_2\), und ist \(\leq p_1(p_2 - 1) - p_2 + p' < p_1p_2\), weil \(p'\) kleiner ist als die größere der \NFolio{F83}{463}beiden Zahlen \(p_1\) und \(p_2\). Dagegen ist jene Zahl \(\geq p_1 - p_2(p_1 - 1) - p' > -p_1p_2\).

Man addiere die Gleichungen \Go{de-q-F83-2-4}{(4.)}, multipliziert mit \(p,\penalty300  p_1,\penalty300  p_2\) oder mit \(q,\penalty300  q_1,\penalty300  q_2\) oder man addiere ihre Quadrate. So gelangt man zu den Relationen:\FA{q-F83-2-5}
\[\begin{aligned} p^2 + p_1^2 + p_2^2 &= 3pp_1p_2, \\ pq + p_1q_1 + p_2q_2 &= 3qp_1p_2, \\ q^2 + q_1^2 + q_2^2 &= 3rp_1p_2 - 1, \\ pr + p_1r_1 + p_2r_2 &= 3rp_1p_2 + 2, \\ \frac{1}{3}(qr + q_1r_1 + q_2r_2) &= p_1q_2r + \varepsilon q_1^2 = p_2q_1r - \varepsilon q_2^2, \\ \frac{1}{3}(r^2 + r_1^2 + r_2^2) &= -pr_1r_2 + p_1rr_2 + p_2rr_1 + 3. \end{aligned} \tag{5.}\]
Die beiden letzten, die hier nicht gebraucht werden, habe ich nur der Vollständigkeit wegen hinzugefügt.

Setzt man
\[U_\varkappa = p_\varkappa u + q_\varkappa v + r_\varkappa w,\]
so kann man die 6 Relationen in die identische Gleichung\FA{q-F83-2-6}
\[U^2 + U_1^2 + U_2^2 + 3pU_1U_2 - 3p_1UU_2 - 3p_2UU_1 = 4uw - v^2 + 9w^2 \tag{6.}\]
zusammenfassen. Setzt man
\[P_\varkappa = p_\varkappa x^2 - 2q_\varkappa xy + r_\varkappa y^2, \tag{7.}\]
so ist demnach
\[P^2 + P_1^2 + P_2^2 + 3pP_1P_2 - 3p_1PP_2 - 3p_2PP_1 = 9y^4. \tag{8.}\]

Die ersten der Relationen \Go{de-q-F83-2-5}{(5.)} kann man auch in der Form\FA{q-F83-2-9}
\[p_1^2 + p_2^2 = pp', \quad p_1q_1 + p_2q_2 = qp', \quad p_1r_1 + p_2r_2 = rp' + 2 \tag{9.}\]
schreiben, oder zusammengefaßt
\[p_1P_1 + p_2P_2 = p'P + 2y^2, \tag{10.}\]
wo \(p' = 3p_1p_2 - p\) ist. Ist \(p > p_1 > p_2\), so lautet für die benachbarte Lösung \(p_1,\penalty300  p_2,\penalty300  p'\) der \textsc{Markoff}schen Gleichung die analoge Formel
\[p_2P_2 + p'P' = (3p_2p' - p_1)P_1 + 2y^2.\]
Aus diesen beiden Gleichungen folgt\FA{q-F83-2-11}
\[P' = 3p_2P_1 - P \qquad (p > p_1 > p_2) \tag{11.}\]
oder\FA{q-F83-2-12}
\[p' = 3p_1p_2 - p, \quad q' = 3p_2q_1 - q, \quad r' = 3p_2r_1 - r. \tag{12.}\]

Die dritte Gleichung \Go{de-q-F83-2-9}{(9.)} führt in Verbindung mit den Relationen \Go{de-q-F83-2-4}{(4.)} zu der Formel\NFolio{F83}{464}\FA{q-F83-2-13}
\[\begin{vmatrix} p & p_1 & p_2 \\ q & q_1 & q_2 \\ r & r_1 & r_2 \end{vmatrix} = 2\varepsilon. \tag{13.}\]

Quadriert man die Gleichungen \Go{de-q-F83-2-4}{(4.)}, so erhält man mit Benutzung der Formeln \Go{de-q-F83-2-3}{(3.)}
\[\begin{aligned} p_1r_2 + p_2r_1 - 2q_1q_2 &= 3p', \\ p_2r + pr_2 - 2q_2q &= 3p_1, \\ pr_1 + p_1r - 2qq_1 &= 3p_2. \end{aligned} \tag{14.}\]
Mithin ist die Diskriminante der quadratischen Form \(uP + vP_1 + wP_2\) der Variabeln \(x\) und \(y\) gleich \(-4\) mal
\[\begin{aligned} &(pu + p_1v + p_2w)(ru + r_1v + r_2w) - (qu + q_1v + q_2w)^2 \\ &\quad = u^2 + v^2 + w^2 + 3(p'vw + p_1wu + p_2uv). \end{aligned} \tag{15.}\]
Diese ternäre Form von \(u,\penalty300  v,\penalty300  w\) (vgl. \Go{de-q-F83-2-6}{(6.)}) hat daher nach \Go{de-q-F83-2-13}{(13.)} die Determinante \(1\). Die \textsc{Markoff}sche Gleichung
\[a^2 + b^2 + c^2 = 3abc\]
sagt also aus, daß die ternäre quadratische Form
\[u^2 + v^2 + w^2 + 3(avw + bwu + cuv) \tag{16.}\]
die Determinante \(1\) hat.

Schreibt man die Relationen \Go{de-q-F83-2-4}{(4.)} als homogene lineare Gleichungen zwischen \(p,\penalty300  p_1,\penalty300  p_2\), so kann man aus je zwei derselben die Verhältnisse dieser Unbekannten bestimmen. Z. B. ist
\[\begin{aligned} \varepsilon p - q_2p_1 + (q_1 - 3\varepsilon p_1)p_2 &= 0, \\ q_2p + \varepsilon p_1 - \qquad\quad q\,p_2 &= 0, \end{aligned}\]
und demnach
\[p : p_1 : p_2 = qq_2 - \varepsilon(q_1 - 3\varepsilon p_1) : q_2(q_1 - 3\varepsilon p_1) + \varepsilon q : p_2r_2.\]
So gelangt man zu den Formeln
\[\begin{aligned} p_1r - qq_1 &= -\varepsilon q_2, & pr_1 - qq_1 &= \varepsilon q_2 + 3p_2, \\ p_2r - qq_2 &= +\varepsilon q_1, & pr_2 - qq_2 &= -\varepsilon q_1 + 3p_1, \\ p_1r_2 - q_1q_2 &= +\varepsilon(q - 3p_1q_2), & p_2r_1 - q_1q_2 &= -\varepsilon(q - 3p_2q_1). \end{aligned} \tag{17.}\]

Nun kann man auch die Unterdeterminanten von \Go{de-q-F83-2-13}{(13.)} berechnen. Z. B. ist
\[qr_1 - q_1r = \varepsilon r_2 + 3q_2, \quad q_2r - qr_2 = \varepsilon r_1 - 3q_1, \quad q_1r_2 - q_2r_1 = \varepsilon(r - 3q_1q_2). \tag{18.}\]

\Head{\SecMark{F83-s3}{§ 3}§ 3.}
Die Formen \(P_1\) und \(P_2\) haben die Diskriminante \(-4\). Ihre simultane Invariante ist positiv:
\[p_1r_2 - 2q_1q_2 + r_1p_2 = -3\varepsilon(p_1q_2 - p_2q_1) \tag{1.}\]
oder
\[p_1r_2 - 2q_1q_2 + r_1p_2 = 3|p_1q_2 - p_2q_1|. \tag{2.}\] \NFolio{F83}{465}Umgekehrt folgt aus jenen drei Relationen
\[p_1^2 + p_2^2 + (p_1q_2 - p_2q_1)^2 = 3p_1p_2|p_1q_2 - p_2q_1|. \tag{3.}\]

Aus den Koeffizienten von \(P_1\) und \(P_2\) lassen sich die von \(P\) berechnen mittels der Formeln
\[\begin{aligned} \varepsilon(p - 3p_1p_2) &= p_1q_2 - p_2q_1, & \varepsilon(q - 3p_1q_2) &= p_1r_2 - q_1q_2, \\ -\varepsilon(q - 3p_2q_1) &= p_2r_1 - q_1q_2, & \varepsilon(r - 3q_1q_2) &= q_1r_2 - q_2r_1. \end{aligned} \tag{4.}\]
Man kann sie zu einer Relation zwischen Matrizen zusammenfassen. Setzt man
\[S_\varkappa = \begin{pmatrix} q_\varkappa & -r_\varkappa \\ p_\varkappa & -q_\varkappa \end{pmatrix}, \qquad T_\varepsilon = \begin{pmatrix} \varepsilon & 3 \\ 0 & \varepsilon \end{pmatrix}, \tag{5.}\]
so ist\FA{q-F83-3-6}
\[S = S_1T_\varepsilon S_2 = S_2T_{-\varepsilon}S_1. \tag{6.}\]
Die zweite erhält man aus der ersten mittels der Gleichung \(S_\varkappa^{-1} = -S_\varkappa\). Diese Formel ist die wichtigste der ganzen Entwicklung. Die Substitution \(S^{-1} = -S\) lautet
\[\begin{aligned} x &= -qt + rz, & t &= qx - ry \\ y &= -pt + qz, & z &= px - qy. \end{aligned}\]
Da nun \(pP = (pr - qy)^2 + y^2 = y^2 + z^2\)\Sic{f689} ist, so geht \(P\) durch die Substitution \(S\) in sich selbst über. Dagegen geht diese positive Form der Diskriminante \(-4\) durch die Substitution \(S_1\) in \(-P + 3p_2P_1\), durch \(S_2\) in \(-P + 3p_1P_2\) über. Denn die erste dieser beiden transformierten Formen hat, weil \(p_1r_1 - q_1^2 = 1\) ist, die Koeffizienten
\[\begin{aligned} pq_1^2 - 2qq_1p_1 + rp_1^2 &= -p + p_1(pr_1 - 2qq_1 + rp_1), \\ -2pq_1r_1 + 2q(q_1^2 + r_1p_1) - 2rp_1q_1 &= 2q - 2q_1(pr_1 - 2qq_1 + rp_1), \\ pr_1^2 - 2qr_1q_1 + rq_1^2 &= -r + r_1(pr_1 - 2qq_1 + rp_1). \end{aligned}\]

Setzt man ferner
\[z_\varkappa = p_\varkappa x - q_\varkappa y, \tag{7.}\]
so geht die Form \(yz = y(px - qy)\) durch die Substitution \(S\) in \(-yz\), durch \(S_1\) in \(-yz + \varepsilon p_2P_1\), durch \(S_2\) in \(-yz - \varepsilon p_1P_2\) über. Da die simultane Invariante von \(P\) und \(yz\) verschwindet, so ist die Diskriminante \(D\) der Form\FA{q-F83-3-8}
\[\varphi = P + 3yz = px^2 + (3p - 2q)xy + (r - 3q)y^2 \tag{8.}\]
gleich der Summe der Diskriminante \(-4\) von \(P\) und der Diskriminante \(9p^2\) von \(3yz\),
\[D = 9p^2 - 4. \tag{9.}\]
Diese indefinite Form \(\varphi = P + 3yz\) geht also durch \(S\) in die Form \(\psi = P - 3yz\) über, die der Form \(\varphi\) parallel ist, und mithin auch \NFolio{F83}{466}durch die Substitution \(T_{-1}\) daraus hervorgeht. Folglich geht \(\varphi\) durch die Substitution
\[ST_1 = \begin{pmatrix} q & 3q-r \\ p & 3p-q \end{pmatrix}\]
in sich selbst über (vgl. \Go{de-F83-s7}{§ 7}, \Go{de-q-F83-7-3}{(3.)}). Ferner geht \(\varphi\) durch \(S_1\) oder \(S_2\) in
\[-\varphi + 3(1+\varepsilon)p_2P_1, \qquad -\varphi + 3(1-\varepsilon)p_1P_2\]
über. Daher ist \(\varphi\) mit \(-\varphi\) (eigentlich) äquivalent und geht in \(-\varphi\) über, falls \(\varepsilon = +1\) ist, durch die Substitution \(S_2\) oder auch durch \(T_{-1}S_1T_1\), falls aber \(\varepsilon = -1\) ist, durch \(S_1\) oder auch durch \(T_{-1}S_2T_1\). Die vier Formen \(\pm P \pm 3yz\) gehören also alle derselben Klasse an.

Damit die Form \(\varphi = (a,\penalty300  b,\penalty300  c)\) durch die eigentliche Substitution
\[\begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix}\]
in \(-\varphi\) übergeht, sind die Bedingungen \(\alpha + \delta = 0\) und \(a\beta - b\alpha - c\gamma = 0\) notwendig und hinreichend. Die letztere lautet hier
\[pr_1 + rp_1 - 2qq_1 = 3\varepsilon(pq_1 - qp_1).\]

Durch die Substitution \(S_2\) geht die Form \(P_1\) in \(-P_1 + 3p'P_2\) über, die Form \(yz_1\) in \(-yz_1 + \varepsilon p'P_2\)\Sic{f690}, also die Form \(\varphi_1 = P_1 + 3yz_1\) in \(-\varphi_1 + 3(1-\varepsilon)p'P_2\) und \(\psi_1 = P_1 - 3yz_1\) in \(-\psi_1 + 3(1+\varepsilon)p'P_2\). Daher gehen die beiden Formen \(\varphi\) und \(\varphi_1\) simultan in \(-\varphi\) und \(-\varphi_1\) über, falls \(\varepsilon = +1\) ist, durch \(S_2\), falls aber \(\varepsilon = -1\) ist, durch \(T_{-1}S_2T_1\). Jede lineare Verbindung \(\chi\) von \(\varphi\) und \(\varphi_1\) ist also der Form \(-\chi\) äquivalent.

Ist \(m\) durch \(\varphi\) darstellbar, so ist es auch \(-m\). Das Produkt von zwei durch \(\varphi\) darstellbaren Zahlen ist aber durch die Hauptform der Diskriminante \(D\) darstellbar. Aus I, \Go{de-F83-s1}{§ 1} ergibt sich daher:

IV. \emph{Damit \(p\) eine \textsc{Markoff}sche Zahl sei, ist notwendig und hinreichend, daß \(p\) durch eine, mit \(-\varphi\) äquivalente Form \(\varphi\) der Diskriminante \(9p^2-4\) darstellbar ist.}

Ist z. B. \(\varepsilon = -1\), so geht \(\varphi = (a,\penalty300  b,\penalty300  c)\) durch die Substitution \(\begin{pmatrix} r_1 & q_1 \\ q_1 & p_1 \end{pmatrix}\) in \(\varphi' = (-c,\penalty300  b,\penalty300  -a)\) über. Ist \(2q < p\), so sind, wie wir sehen werden, \(\varphi\) und \(\varphi'\) beide reduzierte Formen, gehören also derselben Periode an. Dies ist der Weg, auf dem \(p_1,\penalty300  q_1,\penalty300  r_1\) aus \(p,\penalty300  q,\penalty300  r\) berechnet werden können.

\Head{\SecMark{F83-s4}{§ 4}§ 4.}
Ist \(p\) ungerade, so ist \(\varphi\) eine primitive Form. Ist aber \(p\) gerade, so ist \(\frac{1}{2}\varphi\) eine primitive Form der Diskriminante \(\frac{1}{4}D\). Im ersten Falle ist \(U = 1\), \(T = 3p\) die Fundamentallösung der \textsc{Pell}schen \NFolio{F83}{467}Gleichung \(t^2 - Du^2 = 4\). Im zweiten ist \(U = 2\), \(T = 3p\) die der \textsc{Pell}schen Gleichung \(t^2 - \frac{1}{4}Du^2 = 4\). In beiden Fällen ist
\[\frac{1}{2}\left(3p + \sqrt{9p^2-4}\right) = \frac{1}{4}\left(\sqrt{3p-2} + \sqrt{3p+2}\right)^2 \tag{1.}\]
die Fundamentaleinheit.

Sei \(\varphi = ax^2 + bxy + cy^2\) eine primitive Form der positiven Diskriminante \(D = b^2 - 4ac\). Sei \(T, U\) die Fundamentallösung der \textsc{Pell}schen Gleichung \(t^2 - Du^2 = 4\). Ist dann \(a\) positiv und \(m\) eine positive durch \(\varphi\) (eigentlich) darstellbare Zahl, so gibt es unter den unzählig vielen Darstellungen von \(m\) durch \(\varphi\) eine (die \emph{primäre}), worin die darstellenden Zahlen \(x, y\) den Bedingungen
\[y \geq 0, \qquad Ty < U(2ax + by) \tag{2.}\]
genügen. Dies ergibt für die Form \Go{de-q-F83-3-8}{(8.)} \Go{de-F83-s3}{§ 3} die Bedingungen\FA{q-F83-4-3}
\[y \geq 0, \qquad z > 0. \tag{3.}\]
Sei insbesondere \(m\) die kleinste durch \(\varphi\) darstellbare positive Zahl. Da \(\varphi\) und \(-\varphi\) äquivalent sind, so ist dann für alle ganzen Zahlen \(x, y\) stets \(|\varphi| \geq m\). Da aber \(\varphi = P + 3yz\) auch der Form \(P - 3yz\) äquivalent ist, so ist auch die Zahl \(P - 3yz\) durch \(\varphi\) darstellbar. Nun ist die positive Form \(P > 0\), und nach \Go{de-q-F83-4-3}{(3.)} auch \(yz \geq 0\), \(z > 0\). Folglich muß \(y = 0\) sein, sonst wäre \(|P - 3yz| < P + 3yz = m\). Ist aber \(y = 0\), so ist \(x = 1\) und \(m = p\).

V. \emph{Die Form \(\varphi = px^2 + (3p-2q)xy + (r-3q)y^2\) ist der Form \(-\varphi\) äquivalent. Die kleinste durch \(\varphi\) darstellbare Zahl ist \(p\). Das Verhältnis zwischen der Quadratwurzel aus der Diskriminante von \(\varphi\) und der kleinsten durch \(\varphi\) darstellbaren Zahl ist}
\[\sqrt{9p^2-4} : p = 3\sqrt{1-4:9p^2} < 3.\]

Sind \(\varphi = (a,\penalty300  b,\penalty300  c)\) und \(\varphi' = (a',\penalty300  b',\penalty300  c')\) zwei quadratische Formen, so gilt für ihre Funktionaldeterminante die identische Gleichung
\[\frac{1}{4}\left(\frac{\partial(\varphi, \varphi')}{\partial(x, y)}\right)^2 = (b'^2 - 4a'c')\varphi^2 + (b^2 - 4ac)\varphi'^2 - 2(bb' - 2ac' - 2ca')\varphi\varphi'. \tag{4.}\]

Nun ist
\[\frac{1}{4}\frac{\partial(P, P_1)}{\partial(x, y)} = -\varepsilon P_2 + 3yz_2, \qquad \frac{1}{4}\frac{\partial(P, P_2)}{\partial(x, y)} = \varepsilon P_1 + 3yz_1. \tag{5.}\]
Da die erste Form der Form \(\varphi_2\) äquivalent ist, so ist ihr absoluter Wert \(\geq p_2\). Aus der Gleichung
\[P^2 + P_1^2 - 3p_2PP_1 = -(P_2 - 3\varepsilon yz_2)^2 \tag{6.}\]
folgt daher\NFolio{F83}{468}
\[\begin{aligned} P^2 + P_1^2 + p_2^2 &\leq 3p_2PP_1, \\ P^2 + P_2^2 + p_1^2 &\leq 3p_1PP_2, \\ P_1^2 + P_1^2 + p'^2 &\leq 3p'P_1P_2, \end{aligned}\text{\Sic{f691}} \tag{7.}\]
die letzte Ungleichheit, indem man eine der beiden ersten Formeln auf die benachbarte Lösung \(p_1,\penalty300  p_2,\penalty300  p'\) anwendet.

\Head{\SecMark{F83-s5}{§ 5}§ 5.}
In den Formeln \Go{de-q-F83-2-4}{(4.)} \Go{de-F83-s2}{§ 2} ist \(p\) die größte der drei Zahlen \(p_\varkappa\). Über die Reihenfolge von \(p_1\) und \(p_2\) und über das Vorzeichen \(\varepsilon = \pm 1\) kann man willkürlich verfügen. Wenn man gleichzeitig \(p_1\) mit \(p_2\) vertauscht und \(\varepsilon\) durch \(-\varepsilon\) ersetzt, bleiben die Formeln ungeändert. Nimmt man aber nur eine dieser beiden Änderungen vor, so geht \(q\) in \(p-q\) über, \(r\) in \(r-2q+p\), und \(\varphi\) in die Form \((p,\penalty300  p+2q,\penalty300  q+r-2p)\), die der Form \(\varphi\) uneigentlich äquivalent ist. Von den beiden Zahlen \(q\) und \(p-q\) ist die eine \(<\), die andre \(> \frac{1}{2}p\). Ich wähle von jetzt an die Reihenfolge \(p_1, p_2\) und das Vorzeichen \(\varepsilon\) so, daß \(q < \frac{1}{2}p\) wird. Dann kann man immer noch eine jener beiden Festsetzungen willkürlich treffen, die andre aber ist dadurch mitbestimmt.

Die Zahl \(q\) ist positiv, und \(\pm q\) ist der absolut kleinste Rest von \(\frac{p_1}{p_2}\) oder \(\frac{p_2}{p_1} \pmod{p}\). Geht man mit Festhaltung von \(p\) zu einer benachbarten Lösung \(p,\penalty300  p_3,\penalty300  p_2\) über, so ist \(p_3 = 3pp_2 - p_1\). Daher bleibt \(\frac{p_1}{p_2} \pmod{p}\), abgesehen vom Vorzeichen, ungeändert, wenn man \(p_1\) durch \(p_3\) ersetzt. Wiederholt man dies Verfahren, immer mit Festhaltung von \(p\), beliebig oft, und gelangt man so zu der Lösung \(p,\penalty300  p_\varkappa,\penalty300  p_{\varkappa+1}\), so ist \(\pm q\) auch der absolut kleinste Rest von \(\frac{p_\varkappa}{p_{\varkappa+1}} \pmod{p}\). Sollte es für eine Zahl \(p\) mehrere Ketten geben, so würden ihr auch mehrere Lösungen \(q\) der Kongruenz \(q^2 \equiv -1 \pmod{p}\) entsprechen.

Nun ist \(pq_1 = qp_1 + \varepsilon p_2 < \frac{1}{2}pp_1 + p_2 < \frac{1}{2}pp_1 + \frac{p}{2p_1}\) (vgl. \Go{de-q-F83-1-5}{(5.)} \Go{de-F83-s1}{§ 1}). Also ist \(2q_1 < p_1 + \frac{1}{p_1}\), und mithin ist auch \(2q_1 < p_1\) (weil \(p_1\) und \(q_1\) teilerfremde Zahlen sind). Ebenso ist \(2q_2 < p_2\). Ist dagegen \(q > \frac{1}{2}p\), so ist \(pq_1 > \frac{1}{2}pp_1 - p_2 > \frac{1}{2}pp_1 - \frac{p}{2p_1}\), und mithin \(2q_1 > p_1\), \(2q_2 > p_2\).

Da \(p\) das Minimum der Form \(\varphi(x,\penalty300  y) = (p,\penalty300  3p-2q,\penalty300  r-3q)\) ist, so ist \(-\varphi(0, 1) = 3q - r > p\), also
\[p < 3q - r, \tag{1.}\]
um so mehr \(p < 3q\), also weil \(pr - q^2 = 1\) ist,\NFolio{F83}{469}\FA{q-F83-5-2}
\[2q < p < 3q, \qquad 2r < q < 3r. \tag{2.}\]
Ferner ist nicht \(\varphi(5, -2) > p\). Denn sonst wäre \(2(p-2q) + (p-2r) < 0\). Daher ist \(\varphi(5, -2) < -p\) oder
\[p > 2q + r. \tag{3.}\]
Für die \textsc{Markoff}schen Zahlen \(p\), für die \(p_2 = 1\) ist, und die ich in \Go{de-F83-s8}{§ 8} mit \(p_{\varkappa 1}\) bezeichnen werde, und nur für diese ist \(p = 3q - r\). Ebenso ist \(p = 2q + r\) nur für die Zahlen \(p = p_{1\lambda}\), für die \(p_2 = 2\) ist. Eliminiert man aus diesen Ungleichheiten \(r\) mit Hilfe der Gleichung \(pr - q^2 = 1\), so erhält man\FA{q-F83-5-4}
\[\frac{1}{2}(3 + \sqrt{5}) > \frac{p}{q} > 1 + \sqrt{2}, \tag{4.}\]
und zwischen denselben Grenzen liegt \(\frac{q}{r}\), außer für \(p = p_{1\lambda}\), wo zwar \(\frac{q}{r} < 1 + \sqrt{2}\), aber \(\frac{q+1}{r} > 1 + \sqrt{2}\) ist. Allgemeiner ist
\[3q - p - r > 3q_1 - p_1 - r_1,\]
wie man aus \Go{de-q-F83-2-12}{(12.)} \Go{de-F83-s2}{§ 2} durch Induktion erkennt. Die in Formel \Go{de-q-F83-5-4}{(4.)} angegebenen Schranken können nach \Go{de-q-F83-9-18}{(18.)} \Go{de-F83-s9}{§ 9} nicht durch engere ersetzt werden.

Die Form \(\varphi\) ist der Form\FA{q-F83-5-5}
\[(p, p - 2q, -(2p + q - r)) \tag{5.}\]
äquivalent (parallel). Eine solche Form \(\psi = (a,\penalty300  b,\penalty300  -c)\), worin \(a,\penalty300  b,\penalty300  c\) positiv sind, \(b \leq a\) ist, und \(a\) die kleinste durch \(\psi\) darstellbare Zahl ist, hat Hr. \textsc{Schur} (diese Sitzungsber. S. 214) eine Minimalform genannt. In jeder solchen Form ist\FA{q-F83-5-6}
\[c \geq 2a + b, \tag{6.}\]
und demnach ist \(3q > p + r\)\Sic{f692}.

\Head{\SecMark{F83-s6}{§ 6}§ 6.}
Einen \emph{geordneten Komplex} \(a_1a_2 \cdots a_r\) von Größen oder Symbolen will ich mit einem Buchstaben \(A\) bezeichnen (\textsc{Joh. Bernoulli}, Recueil pour les astronomes, tome I, M. § 6, S. 386, C. S. 265). Ist \(B = b_1b_2 \cdots b_s\), so bezeichne ich den Komplex \(a_1a_2 \cdots a_rb_1b_2 \cdots b_s\) mit \(AB\). Für diese Aneinanderreihung geordneter Komplexe gilt das \emph{assoziative} Gesetz \((AB)C = A(BC)\), aber nicht notwendig das \emph{kommutative} Gesetz \(AB = BA\). Auf Grund des assoziativen Gesetzes ist der Sinn des Zeichens \(A^4 = AAAA\) eindeutig bestimmt, ebenso der des Zeichens \(A^\alpha B^\beta C^\gamma \cdots\). Ist \(a\) eine einzelne Größe, so bezeichne ich den Komplex \(aaaa\) mit \((a)^4\), oder auch, wenn jede Mißdeutung ausgeschlossen ist, mit \(a^4\), um die Häufung von Klammern zu vermeiden. Den Komplex \(a_ra_{r-1} \cdots a_1\) nenne \NFolio{F83}{470}ich den zu \(A\) \emph{inversen} Komplex, ich bezeichne ihn mit \(A'\). Dann ist \((ABC)' = C'B'A'\). Ist \(S' = S\), so heißt der Komplex \(S\) \emph{symmetrisch}, er kann aus einer geraden oder aus einer ungeraden Anzahl von Symbolen bestehen.

Ist \(R = k_1 k_2 \cdots k_n\), so bezeichne ich den Kettenbruch
\[(k_1, k_2, \cdots k_n) = \frac{[k_1, k_2, \cdots k_n]}{[k_2, \cdots k_n]}\]
mit \((R)\), die \textsc{Euler}sche Funktion, die seinen Zähler bildet, mit \([R]\). Die Formel
\[[k_1 k_2 \cdots k_{n-1} k_n] = [k_n k_{n-1} \cdots k_2 k_1] \tag{1.}\]
lautet in dieser symbolischen Bezeichnung
\[[R] = [R'], \tag{1.}\]
die Formel
\[[k_1 \cdots k_n][k_2 \cdots k_{n-1}] - [k_1 \cdots k_{n-1}][k_2 \cdots k_n] = (-1)^n \tag{2.}\]
lautet
\[[pAq][A] - [pA][Aq] = (-1)^n, \tag{2.}\]
die Rekursionsformel\FA{q-F83-6-3}
\[[k_1 \cdots k_n] = [k_1 \cdots k_m][k_{m+1} \cdots k_n] + [k_1 \cdots k_{m-1}][k_{m+2} \cdots k_n] \tag{3.}\]
lautet
\[[ApqB] = [Ap][qB] + [A][B]. \tag{3.}\]
Speziell ist
\[[Apq] = [Ap]q + [A]. \tag{4.}\]
Daher kann man die letzte Gleichung in geänderter Bezeichnung auf die Form
\[\frac{[ApB]}{[B]} = \left[A, \frac{[pB]}{[B]}\right], \qquad \frac{[ApB]}{[A]} = \left[\frac{[Ap]}{[A]}, B\right] \tag{5.}\]
bringen. Insbesondere ist
\[\frac{1}{q}[Apq] = \left[A, \frac{pq+1}{q}\right], \qquad \frac{1}{p}[pqA] = \left[\frac{pq+1}{p}, A\right], \tag{6.}\]
woraus sich für \(q = 1\) die hier oft zu benutzenden Formeln
\[[A, p, 1] = [A, p+1], \qquad [1, p, A] = [p+1, A] \tag{7.}\]
ergeben.

VI. \emph{Ist \(pr - q^2 = 1\) und \(p > r\), so ist der Kettenbruch gerader Gliederzahl, in den sich \(\frac{p}{q}\) oder \(\frac{p}{p-q}\) entwickeln läßt, symmetrisch. Man kann also stets und nur in einer Weise positive ganze Zahlen \(k_1, \cdots k_n\) so bestimmen, daß}\NFolio{F83}{471}
\[\begin{aligned} p &= [k_1 \cdots k_n k_n \cdots k_1], \qquad r = [k_2 \cdots k_n k_n \cdots k_2], \\ q &= [k_1 \cdots k_n k_n \cdots k_2] = [k_2 \cdots k_n k_n \cdots k_1] \end{aligned}\]
\emph{wird.}

Man kann \(\frac{p}{q}\) stets und nur in einer Weise in einen Kettenbruch von gerader Gliederzahl
\[\frac{p}{q} = (k_1 k_2 \cdots k_{2n})\]
entwickeln. Dann ist
\[p = [k_1 \cdots k_{2n}], \qquad q = [k_2 \cdots k_{2n}].\]
Nun gibt es zwei positive ganze Zahlen \(p', q'\), die der Gleichung \(pq' - qp' = 1\) und den Ungleichheiten \(p' < p\), \(q' < q\) genügen, und durch diese Bedingungen sind
\[p' = [k_1, \cdots k_{2n-1}], \qquad q' = [k_2, \cdots k_{2n-1}]\]
völlig bestimmt. Nach der Voraussetzung ist \(q' = r\), \(p' = q\), also\FA{q-F83-6-8}
\[[k_1 \cdots k_{2n-1}] = [k_2 \cdots k_{2n}] \tag{8.}\]
oder
\[k_1[k_2 \cdots k_{2n-1}] + [k_3 \cdots k_{2n-1}] = [k_2 \cdots k_{2n-1}]k_{2n} + [k_2 \cdots k_{2n-2}].\]
Daher ist
\[[k_3 \cdots k_{2n-1}] \equiv [k_2 \cdots k_{2n-2}] \pmod{[k_2 \cdots k_{2n-1}]},\]
und weil beide Zahlen kleiner sind als der Modul,\FA{q-F83-6-9}
\[[k_2 \cdots k_{2n-2}] = [k_3 \cdots k_{2n-1}], \tag{9.}\]
und mithin ist \(k_1 = k_{2n}\). Die Gleichung \Go{de-q-F83-6-9}{(9.)} hat dieselbe Gestalt wie \Go{de-q-F83-6-8}{(8.)}, aus ihr folgt in derselben Weise \(k_2 = k_{2n-1}\) usw. Dasselbe gilt von dem Bruche \(\frac{p}{p-q}\), weil \(p(p-2q+r) - (p-q)^2 = 1\) ist.

Nach \Go{de-q-F83-2-4}{(4.)} \Go{de-F83-s2}{§ 2} ist \(pq_1 - qp_1 = \varepsilon p_2\) und nach \Go{de-q-F83-1-5}{(5.)} \Go{de-F83-s1}{§ 1} \(p > 2p_1p_2\). Daher ist
\[\left|\frac{q}{p} - \frac{q_1}{p_1}\right| = \frac{p_2}{pp_1} < \frac{1}{2p_1^2}.\]

Mithin ist \(\frac{q_1}{p_1}\) ein Näherungswert des Kettenbruchs für \(\frac{q}{p}\), und \(\frac{p_1}{q_1}\) ein solcher für \(\frac{p}{q}\).

\Head{\SecMark{F83-s7}{§ 7}§ 7.}
Sei \(\varphi = (a,\penalty300  b,\penalty300  -a_1)\) eine indefinite Form der Diskriminante \(D\), und \(h\) die kleinste ganze Zahl, die \(> \sqrt{D}\) und \(\equiv D \pmod{2}\) ist. Ist dann \(b = h - 2l\), so sind (F. § 2, (14.))
\[l > 0, \qquad l \leq |a|, \qquad l \leq |a_1| \tag{1.}\] \NFolio{F83}{472}die notwendigen und hinreichenden Bedingungen dafür, daß \(\varphi\) eine reduzierte Form ist. Für die Form
\[\varphi = \left(p, 3p-2q, -(3q-r)\right) \tag{2.}\]
ist \(D = 9p^2 - 4\), \(h = 3p\), \(l = q\). Daher ist \(\varphi\) eine reduzierte Form. Sei \(K = k_1 k_2 \cdots k_{2n}\) die Periode des Kettenbruchs, in den sich ihre erste Wurzel entwickeln läßt.

Ist \(p\) ungerade, so ist \(\varphi\) eine primitive Form, und \(T = 3p\), \(U = 1\) die Fundamentallösung der \textsc{Pell}schen Gleichung \(t^2 - Du^2 = 4\). Daher ist nach bekannten Formeln\FA{q-F83-7-3}
\[\begin{aligned} &\frac{1}{2}(T - bU) = [k_2 \cdots k_{2n-1}] = q, \quad a_1U = [k_2 \cdots k_{2n}] = 3q - r, \\ &aU = [k_1 \cdots k_{2n-1}] = p, \quad \frac{1}{2}(T + bU) = [k_1 \cdots k_{2n}] = 3p - q, \end{aligned} \tag{3.}\]
und folglich
\[\frac{p}{q} = (k_1 \cdots k_{2n-1}), \qquad \frac{3p-q}{p} = (k_{2n} \cdots k_1).\]
Dieselben Formeln gelten, wenn \(p\) gerade, also \(\frac{1}{2}\varphi\) primitiv ist. Nach den Ungleichheiten \Go{de-q-F83-5-2}{(2.)} \Go{de-F83-s5}{§ 5} ist daher \(k_1 = 2\), \(k_{2n} = 2\). Folglich ist
\[\frac{3p-q}{p} = 2 + \frac{1}{(k_{2n-1}, \cdots k_1)}, \qquad \frac{p}{p-q} = (k_{2n-1}, \cdots k_2, 1, 1).\]
Der letzte Kettenbruch, worin die Anzahl der Glieder gerade ist, muß aber nach dem Satze VI, \Go{de-F83-s6}{§ 6} symmetrisch sein. Mithin ist \(k_{2n-1} = k_{2n-2} = 1\) und
\[S = k_2 k_3 \cdots k_{2n-4} k_{2n-3} \tag{4.}\]
ein symmetrischer Komplex gerader Gliederzahl, endlich
\[K = 2\ S\ 1\ 1\ 2. \tag{5.}\]
Es ergeben sich also die Formeln\FA{q-F83-7-6}
\[\begin{aligned} p &= [2S2], & q &= [2S] = [S2], & r &= [S], \\ p - q &= [2S1], & p - 2q + r &= [1S1], & q - r &= [S1]. \end{aligned} \tag{6.}\]

Die Periode reduzierter Formen, die mit \(\varphi = \varphi_0\) beginnt, bestehe aus den \(2n\) Formen\FA{q-F83-7-7}
\[\varphi_\lambda = \left((-1)^\lambda a_\lambda, \quad 3p - 2l_\lambda, \quad (-1)^{\lambda+1} a_{\lambda+1}\right) \qquad (\lambda = 0, 1, \cdots 2n-1). \tag{7.}\]
Dann liefern die Formeln \Go{de-q-F83-7-3}{(3.)} die Ausdrücke
\[\begin{gathered} a_\lambda = [k_{\lambda+1} \cdots k_{\lambda+2n-1}], \qquad l_\lambda = [k_{\lambda+2} \cdots k_{\lambda+2n-1}], \\ 3p - l_\lambda = [k_{\lambda+1} \cdots k_{\lambda+2n}]. \end{gathered} \tag{8.}\]
Da \(\varphi\) und \(-\varphi\) äquivalent sind, so ist für einen gewissen Index \(m\)
\[k_\lambda = k_{2m-1-\lambda}, \qquad k_{m-1} = k_m, \qquad k_{m+n-1} = k_{m+n}. \tag{9.}\]

\NFolio{F83}{473}Setzt man also
\[\begin{aligned} \alpha &= [k_m \cdots k_{m+n-1}], & \beta &= [k_{m+1} \cdots k_{m+n-1}], \\ \gamma &= [k_m \cdots k_{m+n-2}], & \delta &= [k_{m+1} \cdots k_{m+n-2}], \end{aligned} \tag{10.}\]
so ist
\[\begin{gathered} \alpha\delta - \beta\gamma = \varepsilon = (-1)^n, \\ 3p - l_m = \alpha^2 + \gamma^2, \qquad a_m = \alpha\beta + \gamma\delta, \qquad l_m = \beta^2 + \delta^2, \\ 3p = \alpha^2 + \beta^2 + \gamma^2 + \delta^2, \\ 3p + 2\varepsilon = (\alpha + \delta)^2 + (\beta - \gamma)^2, \qquad 3p - 2\varepsilon = (\alpha - \delta)^2 + (\beta + \gamma)^2 \end{gathered}\]
im Einklang mit dem Satze III, \Go{de-F83-s1}{§ 1}.

Ist nach der Bezeichnung des \Go{de-F83-s8}{§ 8} \(p = p_{\lambda\lambda'}\), so ist \(n = \lambda + \lambda'\) und \(m = \varkappa + \varkappa'\), wo \(\varkappa\) und \(\varkappa'\) die beiden kleinsten positiven Zahlen sind, die der Bedingung \(\varkappa\lambda' - \varkappa'\lambda = +1\) genügen.

\Head{\SecMark{F83-s8}{§ 8}§ 8.}
Die Theorie der \textsc{Markoff}schen Zahlen \(p\), der zugehörigen Zahlentripel \(p,\penalty300  q,\penalty300  r\) und der positiven Formen \(P\) wird durch eine passende Bezeichnung erheblich vereinfacht. Dazu führt eine eindeutige Beziehung zwischen diesen Tripeln und den positiven rationalen Brüchen \(\varrho = \frac{\alpha}{\beta}\), wo \(\alpha\) und \(\beta\) ganze teilerfremde Zahlen sind. Die dem Bruche \(\varrho\) entsprechende \textsc{Markoff}sche Zahl bezeichne ich mit \(p_{\varrho}\), meistens aber mit \(p_{\alpha,\beta}\) oder \(p_{\alpha\beta}\). Ausnahmsweise brauche ich auch das Zeichen \(p_{-\alpha,-\beta} = p_{\alpha,\beta}\). Ich setze
\[p_{10} = 1, \qquad p_{01} = 2, \qquad p_{11} = 5 \tag{1.}\]
und berechne \(p_{\alpha\alpha'}\) so: es seien bereits alle Zahlen \(p_{\varkappa\varkappa'}\) bestimmt, wofür \((\varkappa,\penalty300  \varkappa') < (\alpha,\penalty300  \alpha')\) ist. Dies Zeichen bedeutet, daß \(\varkappa \leq \alpha\), \(\varkappa' \leq \alpha'\), aber nicht gleichzeitig \(\varkappa = \alpha\) und \(\varkappa' = \alpha'\) ist. Seien \(\beta, \beta'\) und \(\gamma, \gamma'\) die beiden kleinsten positiven Lösungen der beiden Gleichungen \(\alpha\varkappa' - \alpha'\varkappa = \pm 1\), also
\[\alpha = \beta + \gamma, \qquad \alpha' = \beta' + \gamma'. \tag{2.}\]

Ferner sei
\[\delta = |\beta - \gamma|, \qquad \delta' = |\beta' - \gamma'|. \tag{3.}\]
Dann setze ich\FA{q-F83-8-4}
\[p_{\alpha\alpha'} = 3 p_{\beta\beta'} p_{\gamma\gamma'} - p_{\delta\delta'}. \tag{4.}\]
So ergibt sich
\[\begin{gathered} p_{52} = 1325, \quad p_{53} = 7561, \quad p_{72} = 9077, \quad p_{73} = 51641, \quad p_{92} = 62210, \\ p_{83} = 135137, \quad p_{74} = 294685, \quad p_{11,2} = 426389, \quad p_{75} = 1686049, \\ p_{25} = 14701, \quad p_{35} = 37666, \quad p_{27} = 499393, \quad p_{37} = 1278818. \end{gathered}\] \NFolio{F83}{474}Zwei \textsc{Markoff}sche Zahlen \(a = p_{\alpha\alpha'}\) und \(b = p_{\beta\beta'}\) nenne ich \emph{konjugiert}, wenn \(\alpha\beta' - \alpha'\beta = \pm 1\) ist, drei Zahlen nenne ich \emph{konjugiert}, wenn es je zwei sind, dann gilt der Satz:

VII. \emph{Zwischen drei konjugierten Zahlen besteht die \textsc{Markoff}sche Gleichung}\FA{q-F83-8-5}
\[p_{\alpha\alpha'}^2 + p_{\beta\beta'}^2 + p_{\gamma\gamma'}^2 = 3 p_{\alpha\alpha'} p_{\beta\beta'} p_{\gamma\gamma'}. \tag{5.}\]
\emph{Ist für zwei konjugierte Zahlen \((\alpha,\penalty300  \alpha') > (\beta,\penalty300  \beta')\), so ist auch \(p_{\alpha\alpha'} > p_{\beta\beta'}\).}

Angenommen, dieser Satz sei schon bewiesen für die Zahlen \(p_{\varkappa\varkappa'}\), wo \((\varkappa,\penalty300  \varkappa') < (\alpha,\penalty300  \alpha')\) ist. Da die oben definierten Zahlen \(b = p_{\beta\beta'}\), \(c = p_{\gamma\gamma'}\) und \(d = p_{\delta\delta'}\) konjugiert sind, so ist
\[b^2 + c^2 + d^2 = 3bcd,\]
und \(d\) ist nicht die größte der drei Zahlen. Setzt man nach \Go{de-q-F83-8-4}{(4.)} hier \(d = 3bc - a\), so erhält man\FA{q-F83-8-6}
\[a^2 + b^2 + c^2 = 3abc, \tag{6.}\]
und \(a\) ist nach \Go{de-F83-s1}{§ 1} die größte der drei Zahlen. Endlich ist\FA{q-F83-8-7}
\[p_{\beta\beta'}^2 + p_{\gamma\gamma'}^2 = p_{\alpha\alpha'} p_{\delta\delta'}. \tag{7.}\]
Setzt man in den Formeln \Go{de-q-F83-8-4}{(4.)}, \Go{de-q-F83-8-5}{(5.)} und \Go{de-q-F83-8-7}{(7.)} \(\alpha = \beta + \gamma\), \(\delta = \beta - \gamma\), so erscheint die \textsc{Markoff}sche Gleichung als ein \emph{Additionstheorem} für die (eindeutige) Funktion \(p_{\varkappa\lambda}\) der Indizes \(\varkappa\) und \(\lambda\).

Jedem positiven Bruche \(\varrho = \frac{\varkappa}{\varkappa'}\) entspricht eine ganz bestimmte Zahl \(p_{\varrho}\). Es ist aber nicht ausgeschlossen, daß zwei verschiedenen Brüchen \(\varrho = \frac{\varkappa}{\varkappa'}\) und \(\sigma = \frac{\lambda}{\lambda'}\) dieselbe Zahl \(p_{\varrho} = p_{\sigma}\) entspricht, obwohl dafür kein Beispiel bekannt ist (vgl. \Go{de-F83-s1}{§ 1}).

Einem Zahlenpaar \((\alpha, \alpha')\) entsprechen zwei ganz bestimmte ihm konjugierte Paare \((\beta, \beta')\) und \((\gamma, \gamma')\), die \(< (\alpha, \alpha')\) sind, und eine bestimmte Zahl
\[\pm q_{\alpha\alpha'} \equiv \frac{p_{\beta\beta'}}{p_{\gamma\gamma'}} \pmod{p_{\alpha\alpha'}}. \tag{8.}\]
Einem Zahlentripel \(p,\penalty300  q,\penalty300  r\) entspricht eine ganz bestimmte \emph{Kette} von Lösungen der Gleichung \Go{de-q-F83-8-6}{(6.)} und ein ganz bestimmter Bruch \(\frac{\alpha}{\alpha'}\). Denn damit \(p,\penalty300  q,\penalty300  r\) ein Tripel sei, ist notwendig und hinreichend, daß \(pr - q^2 = 1\) ist und daß die beiden reduzierten Formen
\[(p, \; 3p - 2q, \; -(3q - r)) \qquad (3q - r, \; 3p - 2q, \; -p)\]
äquivalent sind. Dann gibt es eine Substitution mit positiven Koeffizienten, welche die erste in die zweite überführt (F. § 3). Diese \NFolio{F83}{475}muß die Form \(\begin{pmatrix} r_1 & q_1 \\ q_1 & p_1 \end{pmatrix}\) haben, und jede solche Substitution liefert nach \Go{de-F83-s3}{§ 3} ein konjugiertes Tripel \(p_1,\penalty300  q_1,\penalty300  r_1\).

Für die quadratische Form \(\varphi = \varphi_{\varkappa\lambda}\) ist es von Bedeutung, ob \(p = p_{\varkappa\lambda}\) gerade oder ungerade ist. Darüber gilt der Satz:

VIII. \emph{Die \textsc{Markoff}sche Zahl \(p_{\varkappa\lambda}\) ist stets und nur dann gerade, wenn \(\varkappa\) durch \(3\) teilbar ist.}

Sei \((\beta,\penalty300  \beta') > (\gamma,\penalty300  \gamma')\). Ist dann \(\alpha\beta' - \alpha'\beta = \varepsilon \; (= \pm 1)\), so ist \(\alpha\gamma' - \alpha'\gamma = -\varepsilon\), \(\alpha\delta' - \alpha'\delta = 2\varepsilon\). Ist \(\eta = |\gamma - \delta|\), \(\eta' = |\gamma' - \delta'|\), so ist weiter \(\alpha\eta' - \alpha'\eta = \pm 3\). Ist \(\alpha\) durch \(3\) teilbar, so ist es auch \(\eta\), aber nicht \(\beta,\penalty300  \gamma,\penalty300  \delta\). Wir können es daher schon als bewiesen ansehen, daß \(b = p_{\beta\beta'}\), \(c = p_{\gamma\gamma'}\) und \(d = p_{\delta\delta'}\) ungerade sind, aber \(e = p_{\eta\eta'}\) gerade ist. Dann ist \(a = 3bc - d\) gerade. Ist umgekehrt \(a\) gerade, so sind \(b, c\) und \(d = 3bc - a\) ungerade, dagegen \(e = 3cd - b\) gerade. Folglich ist \(\eta\) durch \(3\) teilbar und mithin auch \(\alpha\).

Ist \(\alpha\beta' - \alpha'\beta = \pm 1\) und \(\alpha > \alpha'\), so ist auch \(\beta > \beta'\). Daraus folgt: man nehme zu einer \textsc{Markoff}schen Zahl \(p_{\varkappa\lambda}\) eine konjugierte Zahl, dazu wieder eine konjugierte Zahl usw., bis man zu \(p_{\mu\nu}\) kommt. Vermeidet man dabei die Zahlen \(p_{10}\), \(p_{01}\) und \(p_{11}\), so muß, wenn \(\varkappa > \lambda\) ist, auch \(\mu > \nu\) sein. In der \Go{de-F83-s1}{§ 1} konstruierten Reihe von Lösungen \(L,\penalty300  L_1,\penalty300  L_2,\penalty300  \cdots\) kommen also nur solche \textsc{Markoff}sche Zahlen \(p_{\varkappa\lambda}\) vor, worin \(\varkappa > \lambda\) ist, oder nur solche, worin \(\varkappa < \lambda\) ist.

\Head{\SecMark{F83-s9}{§ 9}§ 9.}
Seien \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta\) vier positive Zahlen, die der Bedingung \(\alpha\delta - \beta\gamma = \pm 1\) genügen. Sei \(\varkappa\) eine positive oder negative Zahl und
\[p_{\varkappa} = p_{\alpha\varkappa+\beta, \gamma\varkappa+\delta},\]
also \(p_0 = p_{\beta\delta}\), \(p = p_{\infty} = p_{\alpha\beta}\)\Sic{f693}. Dann sind \(p,\penalty300  p_{\varkappa},\penalty300  p_{\varkappa+1}\) konjugierte Zahlen, und es ist \(p'_{\varkappa+1} = p_{\varkappa-1}\). Daher ist nach \Go{de-q-F83-8-7}{(7.)} und \Go{de-q-F83-8-4}{(4.)}, \Go{de-F83-s8}{§ 8}
\[p_{\varkappa+1} \, p_{\varkappa-1} - p_{\varkappa}^2 = p^2 \tag{1.}\]
und
\[p_{\varkappa+1} = 3p \, p_{\varkappa} - p_{\varkappa-1}. \tag{2.}\]

Ist nun \(D = 9p^2 - 4\) und
\[\frac{1}{2} (t_{\varkappa} + u_{\varkappa} \sqrt{D}) = \left( \frac{1}{2} (3p + \sqrt{9p^2 - 4}) \right)^{\varkappa} = E^{\varkappa}\]
also \(t_0 = 2\), \(u_0 = 0\), \(t_1 = 3p\), \(u_1 = 1\), so genügen die Zahlen \(t_{\varkappa}\) und \(u_{\varkappa}\) derselben Rekursionsformel (2), wie \(p_{\varkappa}\). Mithin besteht zwischen ihnen eine lineare Gleichung
\[2p_{\varkappa} = p_0 t_{\varkappa} + (2p_1 - 3pp_0) \, u_{\varkappa}. \tag{3.}\] \NFolio{F83}{476}Ist \(\varkappa > 0\), so ist \(p_{\varkappa+1} > p_{\varkappa} > p\) und mithin nach \Go{de-q-F83-2-11}{(11.)} und \Go{de-q-F83-2-12}{(12.)}, \Go{de-F83-s2}{§ 2}
\[q_{\varkappa+1} = 3p q_{\varkappa} - q_{\varkappa-1}, \quad r_{\varkappa+1} = 3p r_{\varkappa} - r_{\varkappa-1}, \quad P_{\varkappa+1} = 3p P_{\varkappa} - P_{\varkappa-1} \qquad (\varkappa > 0). \tag{4.}\]

Daher lassen sich \(q_{\varkappa}\) und \(r_{\varkappa}\) durch \(t_{\varkappa}\) und \(u_{\varkappa}\) oder durch \(p_{\varkappa}\) und \(p_{\varkappa-1}\) ausdrücken, auf die Form \(ap_{\varkappa} + bp_{\varkappa-1}\) bringen, wo \(a\) und \(b\) von \(\varkappa\) unabhängig sind und durch Einsetzen spezieller Werte für \(\varkappa\) berechnet werden können.

Diese Formeln will ich an einigen Beispielen erläutern. Zuerst sei
\[\begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix} = \begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix}.\]
Dann ist \(p = p_{10} = 1\), \(p_{\varkappa} = p_{\varkappa 1}\),
\[E = \frac{3 + \sqrt{5}}{2} = \left( \frac{1 + \sqrt{5}}{2} \right)^2 = \vartheta^2.\]
In abgeänderter Bezeichnung setze ich
\[\frac{1}{2} (t_{\varkappa} + u_{\varkappa} \sqrt{5}) = \vartheta^{\varkappa}, \quad u_{\varkappa} = \frac{\vartheta^{\varkappa} - (-\vartheta)^{-\varkappa}}{\vartheta + \vartheta^{-1}}.\]
Dann sind \(u_0 = 0\), \(u_1 = 1\), \(u_2 = 1\), \(u_3 = 2\), \(u_4 = 3, \cdots\) die \textsc{Fibonacci}schen Zahlen, wofür\FA{q-F83-9-5}
\[u_{\varkappa+1} = u_{\varkappa} + u_{\varkappa-1} \tag{5.}\]
ist, und
\[p_{\varkappa,1} = u_{2\varkappa+3} = u_{\varkappa+1}^2 + u_{\varkappa+2}^2 = \frac{\vartheta^{2\varkappa+3} + \vartheta^{-2\varkappa-3}}{\vartheta + \vartheta^{-1}}, \tag{6.}\]
\[q_{\varkappa,1} = p_{\varkappa-1,1}, \qquad r_{\varkappa,1} = p_{\varkappa-2,1}. \tag{7.}\]

Ist \(\varkappa > 0\), so ist nach \Go{de-q-F83-9-5}{(5.)} \(u_{\varkappa} = [(1)^{\varkappa-1}]\), also
\[p_{\varkappa 1} = [1^{2\varkappa+2}], \quad q_{\varkappa 1} = [1^{2\varkappa}], \quad r_{\varkappa 1} = [1^{2\varkappa-2}] \tag{8.}\]
oder nach \Go{de-q-F83-7-6}{(6.)} \Go{de-F83-s7}{§ 7}
\[p_{\varkappa 1} = [2 \; 1^{2\varkappa-2} 2], \qquad q_{\varkappa 1} = [2 \; 1^{2\varkappa-2}], \qquad S = (1)^{2\varkappa-2}. \tag{9.}\]

Z. B. ist
\[\begin{gathered} p_{21} = 13, \quad p_{31} = 34, \quad p_{41} = 89, \quad p_{51} = 233, \quad p_{61} = 610, \quad p_{71} = 1597, \\ p_{81} = 4181, \quad p_{91} = 10946, \quad p_{10,1} = 28657, \quad p_{11,1} = 75025, \quad p_{12,1} = 196418. \end{gathered}\]

Mit wachsendem \(\varkappa\) nähert sich \(\frac{p_{\varkappa 1}}{p_{\varkappa-1,1}} = \frac{p_{\varkappa 1}}{q_{\varkappa 1}}\) beständig wachsend der Grenze \(E\),\FA{q-F83-9-10}
\[\frac{p_{\varkappa 1}}{q_{\varkappa 1}} < \frac{p_{\varkappa+1,1}}{q_{\varkappa+1,1}} < \frac{3 + \sqrt{5}}{2}. \tag{10.}\]

Die obigen Formeln lassen sich mit Hilfe der allgemeinen Relation
\[u_{\varkappa} \, u_{\lambda-1} - u_{\lambda} \, u_{\varkappa-1} = (-1)^{\lambda} u_{\varkappa-\lambda} \tag{11.}\]
leicht bestätigen.

\NFolio{F83}{477}Als zweites Beispiel wähle ich
\[\begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix} = \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix},\]
also
\[p_\varkappa = p_{1\varkappa}, \qquad p = p_{01} = 2, \qquad E = 3 + 2\sqrt{2} = (1 + \sqrt{2})^2 = \eta^2.\]

Setzt man hier
\[\frac{1}{2}(t_\lambda + v_\lambda \sqrt{2}) = \eta^\lambda, \qquad v_\lambda = \frac{\eta^\lambda - (-\eta)^{-\lambda}}{\eta + \eta^{-1}},\text{\Sic{f694}}\]
so sind
\[v_0 = 0, \quad v_1 = 1, \quad v_2 = 2, \quad v_3 = 5, \quad v_4 = 12, \quad v_5 = 29, \cdots\]
die Zahlen, die \textsc{Lucas} die \textsc{Pell}schen, \textsc{Bachmann} die \textsc{Dupré}schen Zahlen nennt. Für diese ist\FA{q-F83-9-12}
\[v_{\lambda+1} = 2v_\lambda + v_{\lambda-1}. \tag{12.}\]

Demnach ist
\[p_{1,\lambda} = v_{2\lambda+1} = \frac{\eta^{2\lambda+1} + \eta^{-2\lambda-1}}{\eta + \eta^{-1}}, \tag{13.}\]
\[q_{1,\lambda} = v_{2\lambda} = \frac{1}{2}(p_{1,\lambda} - p_{1,\lambda-1}), \qquad r_{1,\lambda} = v_{2\lambda-1} = p_{1,\lambda-1}. \tag{14.}\]

Nach \Go{de-q-F83-9-12}{(12.)} ist \(v_\lambda = [2^{\lambda-1}]\), also
\[p_{1\lambda} = [2\; 2^{2\lambda-2} 2], \qquad q_{1\lambda} = [2\; 2^{2\lambda-2}], \qquad S_{1\lambda} = (2)^{2\lambda-2}. \tag{15.}\]

Z. B. ist
\[\begin{gathered} p_{12} = 29, \quad p_{13} = 169, \quad p_{14} = 985, \quad p_{15} = 5741, \quad p_{16} = 33461, \\ p_{17} = 195025, \quad p_{18} = 1136689, \quad p_{19} = 6625109. \end{gathered}\]

Mit wachsendem \(\lambda\) nähert sich \(\frac{p_{1\lambda}}{q_{1\lambda}}\) beständig abnehmend der Grenze \(\eta\)\FA{q-F83-9-16}
\[\frac{p_{1,\lambda-1}}{q_{1,\lambda-1}} > \frac{p_{1\lambda}}{q_{1\lambda}} > 1 + \sqrt{2}. \tag{16.}\]

Daher ist\FA{q-F83-9-17}
\[\frac{3 + \sqrt{5}}{2} > \frac{p_{\varkappa 1}}{q_{\varkappa 1}} > \frac{p_{11}}{q_{11}} > \frac{p_{1\lambda}}{q_{1\lambda}} > 1 + \sqrt{2}, \tag{17.}\]
und folglich allgemein (vgl. \Go{de-q-F83-5-4}{(4.)} \Go{de-F83-s5}{§ 5})\FA{q-F83-9-18}
\[\lim \frac{p_{\varkappa 1}}{q_{\varkappa 1}} = \frac{3 + \sqrt{5}}{2} > \frac{p_{\varkappa\lambda}}{q_{\varkappa\lambda}} > 1 + \sqrt{2} = \lim \frac{p_{1\lambda}}{q_{1\lambda}}. \tag{18.}\]

Denn nach \Go{de-q-F83-2-9}{(9.)} \Go{de-F83-s2}{§ 2} ist
\[\begin{aligned} p_{\beta\beta'}^2 \qquad + p_{\gamma\gamma'}^2 \qquad &= p_{\alpha\alpha'} p_{\delta\delta'} \\ p_{\beta\beta'} q_{\beta\beta'} + p_{\gamma\gamma'} q_{\gamma\gamma'} &= q_{\alpha\alpha'} p_{\delta\delta'}. \end{aligned}\]

Ist also \(p_{\beta\beta'} > \eta\, q_{\beta\beta'}\) und \(p_{\gamma\gamma'} > \eta\, q_{\gamma\gamma'}\), so ist auch \(p_{\alpha\alpha'} > \eta\, q_{\alpha\alpha'}\), und so ergibt sich aus \Go{de-q-F83-9-17}{(17.)} durch Induktion die Formel \Go{de-q-F83-9-18}{(18.)}.

\NFolio{F83}{478}Die obigen Formeln lassen sich mit Hilfe der allgemeinen Relation
\[v_\varkappa v_{\lambda-1} - v_\lambda v_{\varkappa-1} = (-1)^\lambda v_{\varkappa-\lambda} \tag{19.}\]
leicht bestätigen.

Als drittes Beispiel betrachte ich
\[\begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix} = \begin{pmatrix} 1 & 1 \\ 0 & 1 \end{pmatrix}.\text{\Sic{f695}}\]

Hier ist \(p = p_{11} = 5\), \(D = 9p^2 - 4 = 221\), \(p_\varkappa = p_{\varkappa+1,\varkappa}\), \(p_{-\varkappa} = p_{\varkappa-1,\varkappa}\). Setzt man
\[\frac{t_\varkappa + u_\varkappa \sqrt{221}}{2} = \left(\frac{15 + \sqrt{221}}{2}\right)^\varkappa,\]
so ist
\[2p_{\varkappa+1,\varkappa} = t_\varkappa + 11u_\varkappa, \qquad 2p_{\varkappa-1,\varkappa} = t_\varkappa - 11u_\varkappa\]
und
\[\begin{aligned} 5q_{\varkappa+1,\varkappa} &= 2p_{\varkappa+1,\varkappa} - p_{\varkappa-1,\varkappa}, & r_{\varkappa+1,\varkappa} &= p_{\varkappa-1,\varkappa} \\ 5q_{\varkappa,\varkappa+1} &= 2p_{\varkappa,\varkappa+1} + p_{\varkappa-1,\varkappa}, & r_{\varkappa,\varkappa+1} &= 3p_{\varkappa-1,\varkappa} - p_{\varkappa,\varkappa-1}. \end{aligned}\text{\Sic{f696}} \tag{20.}\]

Z. B. ist
\[\begin{aligned} p_{32} &= 194, & p_{43} &= 2897, & p_{54} &= 43261, & p_{65} &= 646018, \\ p_{23} &= 433, & p_{34} &= 6466, & p_{45} &= 96557, & p_{56} &= 1441889. \end{aligned}\]

Mit Hilfe der Ungleichheiten \Go{de-q-F83-9-10}{(10.)} und \Go{de-q-F83-9-16}{(16.)} kann man jetzt den Formeln \Go{de-q-F83-2-4}{(4.)} \Go{de-F83-s2}{§ 2} eine schärfere Fassung geben:

IX. \emph{Ist \(\alpha\beta' - \alpha'\beta = \pm 1\), so ist}
\[p_{\alpha\alpha'} q_{\beta\beta'} - p_{\beta\beta'} q_{\alpha\alpha'} = (\alpha\beta' - \alpha'\beta)\, p_{\alpha-\beta,\alpha'-\beta'}. \tag{21.}\]

Beide Seiten dieser Gleichung wechseln das Zeichen, wenn man \(\alpha, \alpha'\) mit \(\beta, \beta'\) vertauscht. Daher kann man \((\alpha,\penalty300  \alpha') > (\beta,\penalty300  \beta')\) annehmen. Dann ist \(p = p_{\alpha\alpha'} > p_{\beta\beta'} = p_1\). Ist \(\gamma = \alpha - \beta\), \(\gamma' = \alpha' - \beta'\), so ist auch \(p > p_{\gamma\gamma'} = p_2\).

Nach \Go{de-q-F83-2-4}{(4.)} \Go{de-F83-s2}{§ 2} ist \(pq_1 - qp_1 = \varepsilon p_2\). Es ist also nur noch zu zeigen, daß das hier auftretende Vorzeichen \(\varepsilon = \alpha\beta' - \alpha'\beta\) ist. Ist einer der beiden Indizes \(\alpha, \alpha'\) gleich \(1\), so folgt dies aus
\[\frac{p}{q} = \frac{p_{\varkappa+1,1}}{q_{\varkappa+1,1}} > \frac{p_{\varkappa 1}}{q_{\varkappa 1}} = \frac{p_1}{q_1}\]
oder aus
\[\frac{p}{q} = \frac{p_{1,\lambda+1}}{q_{1,\lambda+1}} < \frac{p_{1\lambda}}{q_{1\lambda}} = \frac{p_1}{q_1}.\]

Angenommen, es sei schon bewiesen, daß \(p_{\beta\beta'} q_{\gamma\gamma'} - p_{\gamma\gamma'} q_{\beta\beta'} = p_1 q_2 - p_2 q_1\) das Vorzeichen \(\beta\gamma' - \beta'\gamma\) hat. Nach \Go{de-q-F83-2-4}{(4.)} \Go{de-F83-s2}{§ 2} ist dann
\[-\varepsilon = \beta\gamma' - \beta'\gamma = \beta(\alpha' - \beta') - \beta'(\alpha - \beta) = -(\alpha\beta' - \alpha'\beta).\]

\NFolio{F83}{479}\Head{\SecMark{F83-s10}{§ 10}§ 10.}
Zu einer schärferen Einsicht in den Bau der \textsc{Markoff}schen Zahlen gelangt man, indem man in der Formel \Go{de-q-F83-3-6}{(6.)} \Go{de-F83-s3}{§ 3} die einzelnen Substitutionen in elementare zerlegt. Zu dem Zwecke setze ich darin nach \Go{de-q-F83-7-6}{(6.)} \Go{de-F83-s7}{§ 7} für \(\varkappa = 0,\penalty300  1,\penalty300  2\)
\[p_\varkappa = [2S_\varkappa 2], \qquad q_\varkappa = [2S_\varkappa] = [S_\varkappa 2], \qquad r_\varkappa = [S_\varkappa].\]
Ist \(\varepsilon = +1\), so ist
\[p = p_1(2p_2 + q_2) + (p_1 - q_1)p_2.\]
Hier ist
\[\begin{aligned} 2p_2 + q_2 &= 2[2S_2 2] + [S_2 2] = [22S_2 2], \\ p_1 - q_1 &= [2S_1 11] - [2S_1] = [2S_1 1] \end{aligned}\]
und mithin nach \Go{de-q-F83-6-3}{(3.)} \Go{de-F83-s6}{§ 6}
\[p = [2S_1 11][22S_2 2] + [2S_1 1][2S_2 2] = [2S_1 1122S_2 2].\]

Ebenso ist
\[\begin{gathered} q = q_1(2p_2 + q_2) + (q_1 - r_1)p_2 \\ = [S_1 11][22S_2 2] + [S_1 1][2S_2 2] = [S_1 1122S_2 2], \end{gathered}\]
und folglich ist
\[S = S_1 1122S_2 = S_2 2211S_1.\]
Die zweite Formel ergibt sich aus der ersten, weil \(S\), \(S_1\) und \(S_2\) symmetrische Komplexe sind. Ist \(\varepsilon = -1\), so erhält man in derselben Weise oder durch Vertauschung von \(p_1\) und \(p_2\)
\[S = S_2 1122S_1 = S_1 2211S_2.\]
Man setze
\[T_1 = 1122, \qquad T_{-1} = 2211 = T'_1. \tag{1.}\]
Ist
\[S = S_{\alpha\alpha'}, \qquad S_1 = S_{\beta\beta'}, \qquad S_2 = S_{\gamma\gamma'},\]
so ist \(\varepsilon = \alpha\beta' - \alpha'\beta = \gamma\beta' - \gamma'\beta\). So erhält man die grundlegende Formel (vgl. \Go{de-q-F83-3-6}{(6.)} \Go{de-F83-s3}{§ 3})\FA{q-F83-10-2}
\[S_{\alpha\alpha'} = S_{\beta\beta'} T_{\gamma\beta'-\gamma'\beta} S_{\gamma\gamma'} = S_{\gamma\gamma'} T_{\beta\gamma'-\beta'\gamma} S_{\beta\beta'}. \tag{2.}\]
Nun ist in \Go{de-F83-s9}{§ 9} gezeigt, daß\FA{q-F83-10-3}
\[S_{\varkappa 1} = 1^{2\varkappa-2}, \qquad S_{1\lambda} = 2^{2\lambda-2} \tag{3.}\]
ist. Die Formel \(S_{01} = (1)^{-2}\) kann man so auffassen, daß in einem zusammengesetzten Ausdruck, worin vor oder hinter \(S_{01}\) der Komplex \(11\) steht, dieser gegen \(S_{01}\) zu streichen ist.

\NFolio{F83}{480}Ich kehre jetzt zu der Bezeichnung \(p_\varrho\) und \(S_\varrho\) zurück. Ersetzt man den Bruch \(\varrho = \frac{\alpha}{\alpha'}\) durch den Kettenbruch \((\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_\nu)\), so schreibe ich für \(S_\varrho\) auch \(S(\varkappa_2, \varkappa_2 \cdots \varkappa_\nu)\)\Sic{f697}. Dann ist
\[\frac{\beta}{\beta'} = (\varkappa_1, \cdots \varkappa_{\nu-1}, \varkappa_\nu - 1), \qquad \frac{\gamma}{\gamma'} = (\varkappa_1, \cdots \varkappa_{\nu-1})\]
und \(\alpha\beta' - \beta\alpha' = (-1)^{\nu-1}\). Demnach lautet die Formel \Go{de-q-F83-10-2}{(2.)}
\[\begin{aligned} S(\varkappa_1, \cdots \varkappa_\nu) &= S(\varkappa_1, \cdots \varkappa_{\nu-1})\, T_{(-1)^\nu}\, S(\varkappa_1, \cdots \varkappa_{\nu-1}, \varkappa_\nu - 1) \\ &= S(\varkappa_1, \cdots \varkappa_{\nu-1}, \varkappa_\nu - 1)\, T_{(-1)^{\nu-1}}\, S(\varkappa_1, \cdots \varkappa_{\nu-1}). \end{aligned} \tag{4.}\]
Daraus folgt durch wiederholte Anwendung
\[\begin{aligned} S(\varkappa_1, \cdots \varkappa_\nu) &= \left(S(\varkappa_1, \cdots \varkappa_{\nu-1})\, T_{(-1)^\nu}\right)^{\varkappa_\nu} S(\varkappa_1, \cdots \varkappa_{\nu-2}) \\ &= S(\varkappa_1, \cdots \varkappa_{\nu-2}) \left(T_{(-1)^{\nu-1}}\, S(\varkappa_1, \cdots \varkappa_{\nu-1})\right)^{\varkappa_\nu}. \end{aligned} \tag{5.}\]
Demnach ist\FA{q-F83-10-6}
\[\begin{gathered} S_{\varkappa\lambda+1,\lambda} = (1^{2\varkappa} 2^2)^{\lambda-1} 1^{2\varkappa}, \qquad S_{\lambda,\varkappa\lambda+1} = (2^{2\varkappa} 1^2)^{\lambda-1} 2^{2\varkappa}. \\ S(\varkappa, \lambda, \mu) = ((1^{2\varkappa} 2^2)^\lambda 1^2)^\mu 1^{2\varkappa-2}, \\ S(\varkappa, \lambda, \mu, \nu) = (((1^{2\varkappa} 2^2)^\lambda 1^2)^\mu 1^{2\varkappa} 2^2)^\nu (1^{2\varkappa} 2^2)^{\lambda-1} 1^{2\varkappa}. \end{gathered} \tag{6.}\]

Aus der Formel \Go{de-q-F83-10-2}{(2.)} ergeben sich durch Induktion folgende Resultate, die man an den Beispielen \Go{de-q-F83-10-3}{(3.)} und \Go{de-q-F83-10-6}{(6.)} bestätigen kann:

Der Komplex \(S_{\lambda\mu}\) hat die Gestalt \(h_1\, h_1\, h_2\, h_2 \ldots h_\sigma\, h_\sigma\), worin \(\sigma = \lambda + \mu - 2\) ist. Von den \(\sigma\) Zahlen \(h_\nu\) sind \(\lambda - 1\) gleich \(1\), und \(\mu - 1\) sind gleich \(2\). Der Komplex \(S_{\mu\lambda}\) geht aus \(S_{\lambda\mu}\) hervor, indem man überall \(1\) mit \(2\) vertauscht, daher kann man sich auf den Fall \(\lambda > \mu\) beschränken. Dann kommt die Zahl \(2\) in \(S_{\lambda\mu}\) nie öfter als zweimal nacheinander vor, und es beginnt und schließt dieser symmetrische Komplex mit \(1^{2\varkappa}\), wo
\[\varkappa = \left[\frac{\lambda}{\mu}\right] \tag{7.}\]
die größte ganze Zahl in \(\frac{\lambda}{\mu}\) ist. Eine Ausnahme (vgl. \Go{de-q-F83-11-2}{(2.)} \Go{de-F83-s11}{§ 11}) macht der Fall \(\mu = 1\), wo\FA{q-F83-10-8}
\[S_{\lambda 1} = 1^{2\lambda-2} \tag{8.}\]
ist. Sonst hat \(S\) die Gestalt\FA{q-F83-10-9}
\[S_{\lambda\mu} = 1^{2\varkappa_1}\, 2^2\, 1^{2\varkappa_2}\, 2^2\, 1^{2\varkappa_3} \cdots 2^2\, 1^{2\varkappa_\mu}, \tag{9.}\]
wo \(\varkappa_1 = \varkappa_\mu = \varkappa\) und jeder der Exponenten \(\varkappa_2,\penalty300  \varkappa_3,\penalty300  \cdots \varkappa_{\mu-1}\) gleich \(\varkappa\) oder \(\varkappa + 1\) ist. Endlich ist\FA{q-F83-10-10}
\[\varkappa_1 + \varkappa_2 + \cdots \varkappa_\mu = \lambda - 1. \tag{10.}\]

\NFolio{F83}{481}Alle diese Behauptungen gelten für \(S_{\alpha\alpha'}\), wenn sie für \(S_{\beta\beta'}\) und und\Sic{f698} \(S_{\gamma\gamma'}\) richtig sind. In der Kettenbruchperiode \(K_{\lambda\mu} = 2\,S_{\lambda\mu}\,112\) sind \(2\lambda\) der \(2n\) Nenner \(k_1,\penalty300  k_2,\penalty300  \ldots k_{2n}\) gleich \(1\), und \(2\mu\) sind gleich \(2\), wo \(\lambda\) und \(\mu\) teilerfremd sind. Wenn man weiß, wie oft die \(1\) und wie oft die \(2\) in \(K\) vorkommt, so ist dadurch die Verteilung dieser Zahlen vollständig bestimmt. Aus allen diesen Ergebnissen erkennt man die Zweckmäßigkeit der in \Go{de-F83-s8}{§ 8} eingeführten Indizesbezeichnung.

Durch die Formel \Go{de-q-F83-10-9}{(9.)} ist die Bestimmung des Komplexes \(S_{\lambda\mu}\) für \(\lambda > \mu\) auf die des Komplexes
\[R_{\lambda\mu} = \varkappa_1 \varkappa_2 \cdots \varkappa_\mu \tag{11.}\]
zurückgeführt, der ebenfalls symmetrisch ist. Rekurrierend wird \(R_{\alpha\alpha'}\) nach \Go{de-q-F83-10-2}{(2.)} aus
\[R_{\beta\beta'} = \varkappa_1 \cdots \varkappa_{\beta'}, \qquad R_{\gamma\gamma'} = \varkappa_{\beta'+1} \cdots \varkappa_{\beta'+\gamma'}\]
so gefunden: In dem Komplexe \(R_{\beta\beta'}\, R_{\gamma\gamma'}\) ersetze man, wenn \(\gamma\beta' - \gamma'\beta = +1\) ist, \(\varkappa_{\beta'}\) durch \(\varkappa_{\beta'} + 1\), wenn aber \(\gamma\beta' - \gamma'\beta = -1\) ist, \(\varkappa_{\beta'+1}\) durch \(\varkappa_{\beta'+1} + 1\). Abgesehen von dem Ausnahmefalle \Go{de-q-F83-10-8}{(8.)} sind diese Zahlen \(\varkappa_{\beta'}\) und \(\varkappa_{\beta'+1}\), die letzte oder die erste in einem Komplexe \(R\) gleich
\[\varkappa = \left[\frac{\alpha}{\alpha'}\right] = \left[\frac{\beta}{\beta'}\right] = \left[\frac{\gamma}{\gamma'}\right], \qquad (\beta' > 1, \gamma' > 1)\]
die sie ersetzenden Zahlen gleich \(\varkappa + 1\), in Übereinstimmung mit der Feststellung, daß in \(R_{\lambda\mu}\) jede der Zahlen \(\varkappa_\nu\) gleich \(\varkappa\) oder \(\varkappa + 1\) ist.

Die angegebene Regel zur Bestimmung von \(R_{\alpha\alpha'}\) läßt sich durch eine einfachere ersetzen, wenn man bedenkt, daß \(R\) symmetrisch ist. Ist \(\beta'\) die größere der beiden Zahlen \(\beta'\) und \(\gamma'\), so ist \(2\beta' \geq \alpha'\), weil \(\alpha' = \beta' + \gamma'\) ist. Ist \(\alpha' = 2\tau\) gerade, und ist \(P = \varkappa_1 \ldots \varkappa_\tau\) der Komplex der ersten \(\tau\) Zahlen von \(R_{\beta\beta'}\), so ist \(R_{\alpha\alpha'} = PP'\). Ist aber \(\alpha' = 2\tau + 1\) ungerade, so ist\FA{q-F83-10-12}
\[R_{\alpha\alpha'} = P \varkappa_{\tau+1} P'. \tag{12.}\]

Eine Ausnahme tritt den obigen Darlegungen nach nur ein, wenn \(\beta' = \gamma' + 1\) und \(\gamma\beta' - \gamma'\beta = +1\) ist. Dann ist hier \(\varkappa_{\tau+1}\) \((= \varkappa_{\beta'})\) durch \(\varkappa_{\tau+1} + 1\) zu ersetzen. Die Formel \(R_{\alpha\alpha'} = PP'\) hat keine Ausnahme. Denn ist \(\beta' = \gamma'\), also \(= 1\), so ist \(\pm 1 = \gamma\beta' - \gamma'\beta = \gamma - \beta = -1\), weil \(\beta \geq \gamma\) ist.

\Head{\SecMark{F83-s11}{§ 11}§ 11.}
Man kann aber auch die Zahlen des Komplexes
\[R_\varrho = R_{\lambda\mu} = \varkappa_1 \varkappa_2 \cdots \varkappa_\mu,\]
wo \(\varrho = \frac{\lambda}{\mu}\) ist, \emph{independent} angeben. Es ist nämlich (vgl. C., S. 258)\NFolio{F83}{482}\FA{q-F83-11-1}
\[\varkappa_\nu = [\nu\varrho] - [(\nu - 1)\varrho] \qquad (\nu = 1, 2, \cdots \mu - 1), \tag{1.}\]
dagegen (vgl. \Go{de-q-F83-10-8}{(8.)} \Go{de-F83-s10}{§ 10})\FA{q-F83-11-2}
\[\varkappa_\mu = [\mu\varrho] - [(\mu - 1)\varrho] - 1 = [\varrho] = \varkappa_1, \tag{2.}\]
also in allen Fällen \(\varkappa_\nu\) gleich der Anzahl der ganzen Zahlen \Sperr{zwischen} \((\nu - 1)\varrho\) und \(\nu\varrho\), die Grenzen ausgeschlossen. Zunächst ist der aus diesen Zahlen gebildete Komplex symmetrisch. Denn wenn \(\varrho\) keine ganze Zahl ist, so ist
\[[\varrho] + [-\varrho] = -1,\]
und mithin, weil \(\mu\varrho\) eine ganze Zahl \(\lambda\) ist,
\[\begin{aligned} \varkappa_{\mu-\nu+1} &= [(\mu - \nu + 1)\varrho] - [(\mu - \nu)\varrho] = \lambda + [-(\nu - 1)\varrho] - \lambda - [-\nu\varrho] \\ &= [\nu\varrho] - [(\nu - 1)\varrho] = \varkappa_\nu \qquad (\nu = 2, 3, \cdots \mu - 1) \end{aligned}\]
Ferner ist, wie in Gleichung \Go{de-q-F83-10-10}{(10.)} \Go{de-F83-s10}{§ 10}\FA{q-F83-11-3}
\[\sum\limits_{\nu}{}_{1}^{\mu-1} ([\nu\varrho] - [(\nu - 1)\varrho]) + [\mu\varrho] - [(\mu - 1)\varrho] - 1 = [\mu\varrho] - 1 = \lambda - 1. \tag{3.}\]
Nun sei für den Komplex \(R_{\beta\beta'} = \varkappa_1 \varkappa_2 \cdots \varkappa_{\beta'}\) bereits bewiesen, daß
\[\varkappa_\nu = \left[\frac{\nu\beta}{\beta'}\right] - \left[\frac{(\nu - 1)\beta}{\beta'}\right]\]
ist. Es ist aber
\[\frac{\alpha}{\alpha'} = \frac{\beta \pm \frac{1}{\alpha'}}{\beta'}.\]
Ist also \(\beta' > 1\) und \(\nu < \beta'\), so ist
\[\left[\frac{\nu\beta}{\beta'}\right] = \left[\frac{\nu\alpha}{\alpha'}\right].\]
Daher gelten die Gleichungen \Go{de-q-F83-11-1}{(1.)} auch für \(R_{\alpha\alpha'}\). Nur in dem Ausnahmefalle, den die Formel \Go{de-q-F83-10-12}{(12.)} \Go{de-F83-s10}{§ 10} für \(\gamma' = \tau\), \(\beta' = \tau + 1\) erleiden kann, ergibt sich aus dieser Betrachtung noch nicht, daß jene Gleichungen auch für \(\varkappa_{\tau+1}\) zutreffen. Da sie aber für alle andern Zahlen von \(R_{\alpha\alpha'}\) richtig sind, so zeigt die Vergleichung der Formeln \Go{de-q-F83-10-10}{(10.)} \Go{de-F83-s10}{§ 10} und \Go{de-q-F83-11-3}{(3.)}, daß sie auch für \(\varkappa_{\tau+1}\) gelten. Demnach ist die \textsc{Markoff}sche Zahl \(p\) mit dem Index \(\varrho = \frac{\lambda}{\mu}\) gleich dem \textsc{Euler}schen Ausdruck\FA{q-F83-11-4}
\[p_\varrho = [1^{2\varrho_1+2}\, 2^2\, 1^{2\varrho_2-2\varrho_1}\, 2^2\, 1^{2\varrho_3-2\varrho_2}\, 2^2 \cdots 2^2\, 1^{2\varrho_\mu-2\varrho_{\mu-1}}], \tag{4.}\]
wo \(\varrho_\nu\) die größte ganze Zahl in \(\nu\varrho\) bedeutet, und \(p_{\mu\lambda}\) ergibt sich aus \(p_{\lambda\mu} = p_\varrho = [h_1 h_1 \cdots h_\sigma h_\sigma]\)\Sic{f699}, indem man jedes \(h\) (\(= 1\) oder \(2\)) durch \(3 - h\) (\(= 2\) oder \(1\)) ersetzt. Nach \Go{de-q-F83-7-6}{(6.)} \Go{de-F83-s7}{§ 7} ist daher
\[q_{\lambda\mu} + q_{\mu\lambda} \equiv r_{\lambda\mu} \equiv r_{\mu\lambda}, \qquad q_{\lambda\mu} - q_{\mu\lambda} \equiv p_{\lambda\mu} - p_{\mu\lambda} \pmod{3}. \tag{5.}\] \NFolio{F83}{483}Die sehr bemerkenswerte Formel \Go{de-q-F83-11-4}{(4.)}, wodurch die Abhängigkeit der Zahl \(p_\varrho\) von \(\varrho\) in der einfachsten Weise beschrieben wird, gilt auch, wenn \(\lambda < \mu\) ist, ist aber dann weniger praktisch.

Demnach sind die \textsc{Markoff}schen Zahlen ein spezieller Fall der Zahlen
\[[1^{2\alpha}\, 2^2\, 1^{2\beta}\, 2^2\, 1^{2\gamma} \cdots 2^2\, 1^{2\mu}] = h_{\alpha, \beta, \gamma, \cdots \mu}.\]
Hier ist \(h_\alpha = p_{\alpha-1}\) und nach \Go{de-q-F83-6-3}{(3.)} \Go{de-F83-s6}{§ 6}
\[h_{\alpha, \beta} = [1^{2\alpha}\, 2][2\, 1^{2\beta}] + [1^{2\alpha}][1^{2\beta}] = [1^{2\alpha+2}][1^{2\beta+2}] + [1^{2\alpha}][1^{2\beta}],\]
allgemein
\[h_{\alpha, \cdots \varkappa, \lambda, \mu, \nu, \cdots \omega} = h_{\alpha \cdots \varkappa, \lambda+1} h_{\mu+1, \nu, \cdots \omega} + h_{\alpha \cdots \varkappa, \lambda} h_{\mu, \nu, \cdots \omega},\]
und insbesondere
\[h_{\alpha, \cdots \varkappa, \lambda, \mu} = h_{\alpha, \cdots \varkappa, \lambda+1} p_\mu + h_{\alpha, \cdots \varkappa, \lambda} p_{\mu-1}.\]
Daher lassen sich für \(\varrho > 1\) die Zahlen \(h_\varrho\)\Sic{f700} durch \(p_\varkappa\) und \(p_{\varkappa+1}\) ausdrücken. Z. B. ist
\[\begin{gathered} p_{2\varkappa+1, 2} = p_\varkappa^2 + p_{\varkappa+1}^2 = 3p_\varkappa p_{\varkappa+1} - 1, \\ \begin{aligned} p_{3\varkappa+1, 3} &= 3p_\varkappa^3 + p_{\varkappa+1} p_{2\varkappa+1, 2}, & \qquad p_{3\varkappa+2, 3} &= 3p_{\varkappa+1}^3 + p_\varkappa p_{2\varkappa+1, 2}, \\ p_{4\varkappa+1, 4} &= 9p_\varkappa^4 + p_{2\varkappa+1, 2}^2, & \qquad p_{4\varkappa+3, 4} &= 9p_{\varkappa+1}^4 + p_{2\varkappa+1, 2}^2. \end{aligned} \end{gathered}\]

Das erhaltene Resultat \Go{de-q-F83-11-4}{(4.)} kann man mit Hilfe der Ergebnisse von \textsc{Christoffel} noch auf eine andere höchst einfache und seltsame Form bringen. Ist \(l\) relativ prim zu \(m\), so will ich unter \emph{Charakteristik} von \(l \pmod{m}\) das verstehen, was \textsc{Christoffel} ihren Hauptteil nennt (Observatio arithmetica, Annali di Mat. ser. II, tom. 6, S. 149). Sie ist ein \emph{symmetrischer} Komplex, gebildet aus den Symbolen \(c\) und \(d\) (die \emph{crescendo} und \emph{decrescendo} bedeuten). Seien \(r_1,\penalty300  r_2,\penalty300  \cdots r_{m-1}\) die kleinsten positiven Reste der Zahlen \(l,\penalty300  2l,\penalty300  3l,\penalty300  \cdots (m - 1)l \pmod{m}\). In dieser Reihe ordne ich jeder der ersten \(m - 2\) Zahlen \(r_1,\penalty300  r_2,\penalty300  \cdots r_{m-2}\) das Symbol \(c\) oder \(d\) zu, je nachdem die darauffolgende Zahl größer oder kleiner ist. Diese Charakteristik bleibt ungeändert, wenn \(l \pmod{m}\) geändert wird. Daher will ich unter \(l\) eine Zahl zwischen \(0\) und \(m\) verstehen. Dann kommt unter den \(m - 2\) Symbolen der Charakteristik \((l - 1)\) mal das Symbol \(d\), und \((m - l - 1)\) mal das Symbol \(c\) vor.

Ist nun \(\lambda > \mu\), so findet man \(S_{\lambda\mu}\), indem man in der Charakteristik von \(\mu \pmod{\lambda + \mu}\) jedes \(c\) durch \(1, 1\), und jedes \(d\) durch \(2, 2\) ersetzt. So ergibt sich die Charakteristik von \(1 \pmod{\varkappa + 1}\) aus der Reihe \(r_1 r_2 \cdots r_{\varkappa-1} r_\varkappa = 1\,2 \cdots \varkappa - 1,\penalty300  \varkappa\) gleich \(c^{\varkappa-1}\), und mithin ist \(S_{\varkappa 1} = 1^{2\varkappa-2}\). Oder für \(S_{74}\) gestaltet sich die Rechnung so:\FA{q-F83-11-6}
\[\begin{array}{cccccccccc} 4 & 8 & 1 & 5 & 9 & 2 & 6 & 10 & 3 & 7 \\ c & d & c & c & d & c & c & d & c & \end{array} \tag{6.}\] \NFolio{F83}{484}Die Zahlen der ersten Reihe erhält man, indem man immer zur vorhergehenden Zahl, falls sie \(< \lambda\) \((= 7)\) ist, \(\mu\) \((= 4)\) addiert, falls sie aber \(> 7\) ist, \(7\) subtrahiert. Demnach ist
\[S_{74} = 1^2\, 2^2\, 1^4\, 2^2\, 1^4\, 2^2\, 1^2,\]
und weil \(p = [2\,S\,2]\) ist,
\[p_{74} = [2\, 1^2\, 2^2\, 1^4\, 2]^2 + [2\, 1^2\, 2^2\, 1^4]^2 = 507^2 + 194^2 = 294685.\]
Allgemein lautet das Schema \Go{de-q-F83-11-6}{(6.)}:
\[\begin{gathered} \begin{array}{cccccccccc} \mu & 2\mu & \cdots & \varkappa\mu & (\varkappa + 1)\mu & (\varkappa + 1)\mu - \lambda & (\varkappa + 2)\mu - \lambda & \cdots & (\varkappa + \varkappa_1)\mu - \lambda \\ c & c & \cdots & c & d & c & c & \cdots & c \end{array} \\ \begin{array}{ccccc} (\varkappa + \varkappa_1 + 1)\mu - \lambda & (\varkappa + \varkappa_1 + 1)\mu - 2\lambda & (\varkappa + \varkappa_1 + 2)\mu - 2\lambda & \cdots & (\varkappa + \varkappa_1 + \varkappa_2)\mu - 2\lambda \\ d & c & c & \cdots & c \end{array} \\ \begin{array}{cccc} (\varkappa + \varkappa_1 + \varkappa_2 + 1)\mu - 2\lambda & (\varkappa + \varkappa_1 + \varkappa_2 + 1)\mu - 3\lambda & (\varkappa + \varkappa_1 + \varkappa_2 + 2)\mu - 3\lambda & \cdots \\ d & c & c & \cdots. \end{array} \end{gathered}\]
Es ist also \(\varkappa\mu < \lambda\), dagegen \((\varkappa + 1)\mu > \lambda\) und folglich \(\varkappa = \left[\frac{\lambda}{\mu}\right]\). Ebenso ist. \((\varkappa + \varkappa_1)\mu - \lambda < \lambda\), dagegen \((\varkappa + \varkappa_1 + 1)\mu - \lambda > \lambda\), und demnach \(\varkappa + \varkappa_1 = \left[\frac{2\lambda}{\mu}\right]\), \(\varkappa + \varkappa_1 + \varkappa_2 = \left[\frac{3\lambda}{\mu}\right]\) usw. Nach Formel \Go{de-q-F83-11-1}{(1.)} stimmt also die neue Regel mit der früheren überein.

\Head{\SecMark{F83-s12}{§ 12}§ 12.}
Um eine noch deutlichere Einsicht in das Wesen der Relation
\[\text{lim inf. } \frac{\sqrt{D}}{M} = 3 \tag{1.}\]
zu geben, betrachte ich zum Schluß zwei Systeme von quadratischen Formen, bei denen jener Quotient beliebig wenig \(> 3\) wird.

Sei \(p,\penalty300  q,\penalty300  1\), wie im Anfang des \Go{de-F83-s9}{§ 9}, eine Lösung der \textsc{Markoff}schen Gleichung, also
\[p^2 + q^2 + 1 = 3pq, \quad r = 3q - p, \quad p = p_{m-1}, \quad q = p_{m-2}, \quad r = p_{m-3}.\]
Die entsprechende Form
\[\varphi = (p, 3p - 2q, -p) \tag{2.}\]
der Diskriminante \(9p^2 - 4\) ist nach \Go{de-q-F83-5-5}{(5.)} \Go{de-F83-s5}{§ 5} der Minimalform\FA{q-F83-12-3}
\[(p, p - 2q, -(3p - 2q)) \tag{3.}\]
äquivalent. Ebenso ist (nach der Bezeichnung des \Go{de-F83-s3}{§ 3}) die reduzierte Form\FA{q-F83-12-4}
\[\varphi - \varphi_1 = \psi = (p - q, p + q, -(p - q)) \tag{4.}\] \NFolio{F83}{485}der Diskriminante \(9(p-q)^2+4\) äquivalent der Minimalform\FA{q-F83-12-5}
\[(p-q, r, -(p+q)). \tag{5.}\]
Den Nachweis zu führen, daß \(p-q\) die kleinste durch \(\psi\) darstellbare Zahl ist, ist mir nicht in so einfacher Weise gelungen, wie ich in \Go{de-F83-s4}{§ 4} das entsprechende Problem für die Form \(\varphi\) gelöst habe. Daß \(\psi\) mit \(-\psi\) äquivalent ist, ist aus \Go{de-q-F83-12-4}{(4.)} unmittelbar ersichtlich. Die Zahlen \(t = 3(p-q)\), \(u = 1\) bilden die kleinste positive Lösung der Gleichung \(t^2-Du^2 = -4\).

Besitzt diese Gleichung für eine Diskriminante \(D\) eine Lösung, so hat die Periode \(K\) der Kettenbruchnenner für jede reduzierte Form \(\psi = (a,\penalty300  b,\penalty300  -a_1)\) die Gestalt \(K = k_1 \cdots k_n k_1 \cdots k_n\), wo \(n = 2m-1\) ungerade ist. Dann ist (vgl. \Go{de-q-F83-7-3}{(3.)} \Go{de-F83-s7}{§ 7})
\[\begin{aligned} \frac{1}{2}(t-bu) &= [k_2 \cdots k_{n-1}] = p-2q, & a_1u &= [k_2 \cdots k_n] = p-q, \\ au &= [k_1 \cdots k_{n-1}] = p-q, & \frac{1}{2}(t+bu) &= [k_1 \cdots k_n] = 2p-q. \end{aligned} \tag{6.}\]

Daher ist
\[1+\frac{p}{p-q} = \frac{2p-q}{p-q} = (k_1 \cdots k_n) = (k_n \cdots k_1),\]
also \(k_\lambda = k_{n+1-\lambda}\) und \(k_1 = k_n = 2\), demnach
\[\frac{p}{p-q} = (1 k_2 \cdots k_{n-1} 1 1).\]
Dieser Kettenbruch, dessen Gliederzahl \(n+1\) gerade ist, muß nach dem Satze VI, \Go{de-F83-s6}{§ 6}, symmetrisch sein. Mithin ist \(k_2 = 1\), \(k_{\lambda+1} = k_{n+1-\lambda}\), also \(k_2 = k_3 = \cdots = k_{n-1} = 1\). Folglich ist
\[p = [1^{n+1}] = u_{n+2}, \quad p-q = [1^n] = u_{n+1}, \quad q = u_n.\]
Unter Benutzung der Bezeichnung \Go{de-q-F83-7-7}{(7.)} \Go{de-F83-s7}{§ 7} ist daher \(a = a_1 = [1^n]\) und
\[\begin{aligned} a_\lambda &= [1^{n-\lambda-1} 2 2 1^{\lambda-2}] > [1^{n-\lambda-1} 2][2 1^{\lambda-2}] \\ &= [1^{n-\lambda+1}][1^\lambda] = [1^{n-\lambda+1}]([1^{\lambda-1}]+[1^{\lambda-2}]) \\ &> [1^{n-\lambda+1}][1^{\lambda-1}]+[1^{n-\lambda}][1^{\lambda-2}] = [1^n] = a. \end{aligned}\]
Unter den Zahlen \(a_\lambda\) befinden sich aber (F. § 5, III) alle durch \(\psi\) darstellbaren Zahlen, die \(< \frac{1}{2}\sqrt{D}\) sind. Mithin ist \(a = p-q\) die kleinste Zahl, die durch \(\varphi\)\Sic{f701} dargestellt werden kann.

Ist die Gleichung \(t^2-Du^2 = -4\) lösbar, und ist \(\psi\) mit \(-\psi\) äquivalent, so ist die Klasse von \(\psi\) eine zweiseitige; denn von diesen drei Symmetrien, die eine Form \(\psi\) besitzen kann, ist jede eine Folge der \NFolio{F83}{486}beiden andern. Daher enthält die Periode von \(\psi\) zwei zweiseitige Formen \(\psi_m\) und \(\psi_{m+n}\). Wie leicht zu zeigen, ist hier
\[m = \frac{1}{2}(n+1), \quad a_m = b_m = 3u_m^2+2(-1)^m, \quad a_{m+1} = 3u_m^2,\]
und weil
\[p-q = u_{2m} = u_m(u_{m+1}+u_{m-1})\]
ist,
\[D = (3u_m^2+2(-1)^m)(15u_m^2+2(-1)^m).\]
Der Wert von \(b_m\) ergibt sich aus der Formel
\[ub_\lambda = [k_{\lambda+1} \cdots k_{\lambda+n}]-[k_{\lambda+2} \cdots k_{\lambda+n-1}].\]
Allgemein stellt der Ausdruck\FA{q-F83-12-7}
\[\chi_n = (u_n, u_{n-3}, -(2u_n+u_{n-3})) \tag{7.}\]
die Minimalform \Go{de-q-F83-12-3}{(3.)} oder \Go{de-q-F83-12-5}{(5.)} dar, je nachdem \(n\) ungerade oder gerade ist. Für \(n = \infty\) wird er der Minimalform\FA{q-F83-12-8}
\[\chi_\infty = a(1, \sqrt{5}-2, -\sqrt{5}) \tag{8.}\]
der Diskriminante \(D = 9a^2\) proportional. (Über diese Form vgl. \textsc{Markoff}, \emph{Math. Ann.} Bd. 15, S. 382 und 397.)

Wie Hr. \textsc{Remak} gefunden hat, sind \Go{de-q-F83-12-7}{(7.)} und \Go{de-q-F83-12-8}{(8.)} die einzigen Minimalformen, \(\chi = (a,\penalty300  b,\penalty300  -c)\), wofür
\[c = 2a+b \tag{9.}\]
ist (vgl. \Go{de-q-F83-5-6}{(6.)} \Go{de-F83-s5}{§ 5}). Dies kann man, wie mir Hr. \textsc{Schur} mitgeteilt hat, in einfacher Weise aus den Bedingungen \(|\chi(u_\lambda+u_{\lambda-2}, u_\lambda)| \geq a\) ableiten.

Ist \(n\) ungerade, so ist für \(\chi_n\)
\[\frac{\sqrt{D}}{M} = \frac{\sqrt{9u_n^2-4}}{u_n} < 3\]
und nähert sich mit wachsendem \(n\) beständig zunehmend dem lim inf. 3. Ist aber \(n\) gerade, so ist
\[\frac{\sqrt{D}}{M} = \frac{\sqrt{9u_n^2+4}}{u_n} > 3\]
und nähert sich mit wachsendem \(n\) beständig abnehmend der Grenze 3.

Ähnliche Resultate ergeben sich für \(p = p_{1m}\). Die reduzierte Form
\[\frac{1}{2}(\varphi-\varphi_1) = \psi = (q, 7q-2p, -(5p-11q))\]
hat die Diskriminante \(9q^2+4\). Die kleinste durch \(\psi\) darstellbare \NFolio{F83}{487}Zahl ist \(q\), die halbe Periode \(k_1 k_2 \cdots k_n = 2^{n-3} 112\), wo \(n = 2m+1\) ist. Für die zweiseitige Form \(\psi_{m-1}\) ist
\[a_{m-1} = 3v_m^2+(-1)^m, \quad b_{m-1} = 2a_{m-1}, \quad a_m = 3v_m^2,\]
woraus sich für \(D\) der Ausdruck
\[D = 4(3v_m^2+(-1)^m)(6v_m^2+(-1)^m)\]
ergibt. Die Formen \(\varphi\) und \(\psi\) sind äquivalent den Minimalformen
\[(p, p-2q, -(p+3q)), \quad (q, 5q-2p, -(3p-5q))\]
oder
\[(v_n, v_{n-2}, -(v_n+3v_{n-1})) \tag{10.}\]
je nachdem \(n\) ungerade oder gerade ist.

\selectlanguage{german}\frenchspacing
\UnitStart{F84}{1}{1914a. Das quadratische Reziprozitätsgesetz}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1914, pp.~335–349}
\NFolio{F84}{335}\ChapTitle{Über das quadratische Reziprozitätsgesetz.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Die vom \textsc{Gauss}ischen Lemma ausgehenden Beweise des Reziprozitätsgesetzes erfordern eine Abzählung von Gitterpunkten, die sich durch Zerschneiden und Zusammensetzen von Figuren in ähnlicher Weise ausführen läßt wie die zahlreichen Beweise des pythagoreischen Lehrsatzes. Die größte Bewunderung hat mit Recht die Art erregt, wie \textsc{Zeller} (Monatsber. 1874, S. 846) diese Abzählung ganz direkt ausführt. Aber auch seine Schlüsse lassen sich noch durch passende Anwendung jenes Verfahrens und konsequentere Benutzung seines Symmetrieprinzips vereinfachen. Für die Behauptung, daß
\[\varkappa = \frac{1}{4}(p-1)(q-1)+\lambda+\mu\]
gerade ist, erhält man so einen überaus anschaulichen und der geometrischen Deutung unmittelbar zugänglichen Beweis, der die Vorzüge des fünften Beweises von \textsc{Gauss} mit denen des dritten vereinigt. Seine von keiner Rechnung getrübte Durchsichtigkeit läßt deutlich erkennen, daß der Schluß, der in den meisten Darstellungen als der Nerv des Beweises erscheint, für die Herleitung des Reziprozitätsgesetzes selbst ganz überflüssig ist. Notwendig ist er, um zu zeigen, daß \(\varkappa\) durch 4 teilbar ist, was noch nirgends bemerkt worden zu sein scheint. Jene Behauptung begründe ich näher durch Vergleichung des Beweises mit dem fünften und dritten Beweise von \textsc{Gauss}.

Voraus schicke ich einige Bemerkungen über die Definition, die \textsc{Zolotareff} für das \textsc{Jacobi}sche Zeichen gegeben hat.

\Head{\SecMark{F84-s1}{§ 1. Das Zeichen von Zolotareff}§ 1.}
\Head{\Sperr{Das Zeichen von \textsc{Zolotareff}.}}
Ist \(p\) eine positive ungerade Zahl, so bezeichne ich mit \(\mathfrak{R}(x)\) den kleinsten positiven Rest der ganzen Zahl \(x \pmod{p}\). Ist \(q\) relativ prim zu \(p\), so stimmen die Zahlen\FA{q-F84-1-1}
\[\mathfrak{R}(q),\ \mathfrak{R}(2q),\ \cdots\ \mathfrak{R}((p-1)q) \tag{1.}\] \NFolio{F84}{336}abgesehen von der Reihenfolge mit den Zahlen\FA{q-F84-1-2}
\[1,\ 2,\ \cdots\ p-1 \tag{2.}\]
überein, bilden also eine Permutation derselben. Je nachdem diese gerade oder ungerade ist, hat das \textsc{Jacobi-Legendre}sche Zeichen \(\left(\frac{q}{p}\right)\) den Wert \(+1\) oder \(-1\). Diese Definition hat für den Fall, wo \(p\) eine Primzahl ist, \textsc{Zolotareff} gegeben in einer Arbeit über das Reziprozitätsgesetz, \emph{Nouv. Ann. (2) tom. XI, p. 354.} Darüber habe ich in den Fortschritten der Mathematik, Bd. 4 (1872), S. 75, berichtet, und ich habe jene Definition schon damals auf den Fall ausgedehnt, wo \(p\) irgendeine ungerade Zahl ist. Die Ausdehnung, die ich wiederholt in meinen Vorlesungen vorgetragen habe, ist seither auch von \textsc{Lerch} und anderen gefunden worden. Daß das \textsc{Jacobi}sche Zeichen ein \emph{Gruppencharakter} ist, tritt durch diese Definition am deutlichsten in Erscheinung. Dabei wird der Umstand benutzt, daß sich jede Gruppe als Gruppe von Permutationen darstellen läßt. Ist \(q \equiv r \pmod{p}\), so ist\FA{q-F84-1-3}
\[\left(\frac{q}{p}\right) = \left(\frac{r}{p}\right). \tag{3.}\]

Die Permutation \Go{de-q-F84-1-1}{(1.)} ist gerade oder ungerade, je nachdem darin die Anzahl \(\varkappa\) der Inversionen gerade oder ungerade ist. Sind \(x\) und \(y\) zwei verschiedene Zahlen der Reihe \Go{de-q-F84-1-2}{(2.)}, so entsteht eine Inversion, wenn\FA{q-F84-1-4}
\[x < y, \qquad \mathfrak{R}(xq) > \mathfrak{R}(yq) \tag{4.}\]
ist. Ersetzt man \(q\) durch \(-q\), so enthält die Permutation
\[\begin{gathered} \mathfrak{R}(-q),\ \mathfrak{R}(-2q),\ \cdots\ \mathfrak{R}(-(p-1)q) \\ \frac{1}{2}(p-1)(p-2)-\varkappa \end{gathered}\]
Inversionen, und folglich ist, weil \(p-2\) ungerade ist,\FA{q-F84-1-5}
\[\left(\frac{-q}{p}\right) = (-1)^{\frac{1}{2}(p-1)}\left(\frac{q}{p}\right) \tag{5.}\]
und insbesondere für \(q = 1\)
\[\left(\frac{-1}{p}\right) = (-1)^{\frac{1}{2}(p-1)}. \tag{6.}\]
Für \(q = 2\) enthält die Permutation
\[\begin{gathered} 2,\ 4,\ \cdots\ p-1,\ 1,\ 3,\ \cdots\ p-2 \\ 1+2+3+\cdots+\frac{1}{2}(p-1) = \frac{1}{8}(p^2-1) \end{gathered}\]
Inversionen, und mithin ist
\[\left(\frac{2}{p}\right) = (-1)^{\frac{1}{8}(p^2-1)}. \tag{7.}\] \NFolio{F84}{337}Ist allgemein
\[x+y' = p, \qquad y+x' = p,\]
so ist auch
\[\mathfrak{R}(xq)+\mathfrak{R}(y'q) = p, \qquad \mathfrak{R}(yq)+\mathfrak{R}(x'q) = p.\]

Unter den Bedingungen \Go{de-q-F84-1-4}{(4.)} ist auch
\[x' < y', \qquad \mathfrak{R}(x'q) > \mathfrak{R}(y'q).\]
Demnach können die Inversionen einander paarweise zugeordnet werden, und wenn die beiden Inversionen eines Paares verschieden sind, so können sie unberücksichtigt bleiben, weil es nur darauf ankommt, ob \(\varkappa\) gerade oder ungerade ist. Es braucht also nur die Anzahl \(\lambda\) der Inversionen gezählt zu werden, wofür \(x = x'\), also auch \(y = y'\) ist. Für solche ist
\[x+y = p, \qquad \mathfrak{R}(xq)+\mathfrak{R}(yq) = p,\]
und folglich nach \Go{de-q-F84-1-4}{(4.)}
\[x < \frac{1}{2}p, \qquad \mathfrak{R}(xq) > \frac{1}{2}p.\]
Demnach ist
\[\left(\frac{q}{p}\right) = (-1)^{\lambda}, \tag{8.}\]
wo \(\lambda\) angibt, wie oft der kleinste positive Rest von
\[q,\ 2q,\ \cdots\ \frac{1}{2}(p-1)q \pmod{p}\]
größer als \(\frac{1}{2}p\), oder der absolut kleinste Rest negativ ist (\textsc{Gauss}, \textsc{Schering}).

Aus dieser Eigenschaft des Zeichens von \textsc{Zolotareff} ergibt sich (\Go{de-F84-s2}{§ 2}) das Reziprozitätsgesetz\FA{q-F84-1-9}
\[\left(\frac{q}{p}\right)\left(\frac{p}{q}\right) = (-1)^{\frac{1}{4}(p-1)(q-1)}. \tag{9.}\]
In Verbindung mit \(\left(\frac{1}{p}\right) = 1\) genügen die Formeln \Go{de-q-F84-1-3}{(3.)}, \Go{de-q-F84-1-5}{(5.)} und \Go{de-q-F84-1-9}{(9.)} vollständig zur Berechnung des Zeichens \(\left(\frac{q}{p}\right)\). Nach \Go{de-q-F84-1-3}{(3.)} ist \(\left(\frac{q}{p}\right) = \left(\frac{\pm r}{p}\right)\), wo \(\pm r\) der absolut kleinste Rest von \(q \pmod{2p}\), also \(r < p\) und ungerade ist. Ist dieser Rest negativ, so führt \Go{de-q-F84-1-5}{(5.)} das Zeichen auf \(\left(\frac{+r}{p}\right)\), und dann \Go{de-q-F84-1-9}{(9.)} auf \(\left(\frac{p}{r}\right)\) zurück. Bei Fortsetzung dieses Verfahrens werden Zähler und Nenner immer kleiner, bis man auf \(\left(\frac{1}{p}\right) = 1\) kommt. (Auf diesem Wege findet man auch \(\left(\frac{2}{p}\right) = \left(\frac{2-p}{p}\right)\).) Da nun das \textsc{Jacobi}sche Zeichen dieselben Eigenschaften besitzt, so muß es mit dem Zeichen von \textsc{Zolotareff} übereinstimmen.

\NFolio{F84}{338}\Head{\SecMark{F84-s2}{§ 2. Das Reziprozitätsgesetz}§ 2.}
\Head{\Sperr{Das Reziprozitätsgesetz.}}
Sei \(x\) eine Veränderliche, deren \emph{Bereich} auf die Werte
\[1,\ 2,\ \cdots\ \frac{1}{2}(p-1) \tag{\(x\)}\]
beschränkt ist. Der absolut kleinste Rest von \(qx \pmod{p}\) ist \(qx-py\), falls \(y\) so gewählt wird, daß diese Differenz zwischen \(-\frac{1}{2}p\) und \(+\frac{1}{2}p\) liegt, was stets und nur in einer Weise möglich ist. Demnach gibt \(\lambda\) an, für wie viele Wertepaare \(x, y\)
\[0 > qx-py > -\frac{1}{2}p \tag{\(\lambda\)}\]
ist. Hier entspricht nicht jedem der \(\frac{1}{2}(p-1)\) Werte von \(x\) ein Wert von \(y\), sondern nur \(\lambda\) von ihnen, und jedem dieser \(\lambda\) Werte nur ein Wert \(y\). Da für diesen
\[py > qx > 0, \quad py < qx+\frac{1}{2}p < \frac{1}{2}qp+\frac{1}{2}p\]
ist, so kann \(y\) auf die Werte
\[1,\ 2,\ \cdots\ \frac{1}{2}(q-1) \tag{\(y\)}\]
beschränkt werden, deren Bereich ich mit \((y)\) bezeichne.

Ebenso gibt \(\mu\) an, für wieviel Stellen
\[0 > py-qx > -\frac{1}{2}q \tag{\(\mu\)}\]
ist, wenn \(x\) die Werte \(1,\penalty300  2,\penalty300  \cdots \frac{1}{2}(p-1)\) und \(y\) die Werte \(1,\penalty300  2,\penalty300  \cdots \frac{1}{2}(q-1)\) durchläuft. Solcher Wertepaare \(x, y\) gibt es
\[\varrho = \frac{1}{2}(p-1)(q-1),\text{\Sic{f702}}\]
deren Bereich ich mit \((x, y)\) bezeichne.

Für jede dieser \(\varrho\) Stellen ist entweder\FA{q-F84-2-1}
\[py-qx > \frac{1}{2}p \qquad (\delta) \tag{1.}\]
oder\FA{q-F84-2-2}
\[\frac{1}{2}p > py-qx > 0 \qquad (\lambda) \tag{2.}\]
oder\FA{q-F84-2-3}
\[0 > py-qx > -\frac{1}{2}q \qquad (\mu) \tag{3.}\]
oder\FA{q-F84-2-4}
\[-\frac{1}{2}q > py-qx. \qquad (\delta'). \tag{4.}\] \NFolio{F84}{339}An keiner Stelle ist\Fn{Haben \(p\) und \(q\) den größten gemeinsamen Divisor \(d\), so sind hier noch die \(\frac{1}{2}(d-1)\) Lösungen der Gleichung \(py = qx\) zu berücksichtigen, \(x = p',\penalty300  2p',\penalty300  \cdots \frac{1}{2}(d-1)p'\), wo \(p = dp'\) ist (vgl. \textsc{Fields}, \emph{Amer. J. Bd. 13, S. 189}).} \(py - qx = 0\). Der Bedingung \Go{de-q-F84-2-1}{(1.)} mögen \(\delta\), der Bedingung \Go{de-q-F84-2-4}{(4.)} \(\delta'\) Stellen genügen. Dann ist
\[\varrho = \lambda + \mu + \delta + \delta'. \tag{5.}\]

Nun ist aber\FA{q-F84-2-6}
\[\delta' = \delta. \tag{6.}\]
Denn die Ungleichheit \Go{de-q-F84-2-1}{(1.)} geht durch die Substitutionen\FA{q-F84-2-7}
\[x = \frac{1}{2}(p+1) - x', \quad y = \frac{1}{2}(q+1) - y' \tag{7.}\]
in \Go{de-q-F84-2-4}{(4.)} über, und wenn \(x\) die Werte \(1,\penalty300  2,\penalty300  \cdots \frac{1}{2}(p-1)\) durchläuft, so durchläuft \(x'\) dieselben Werte. Ebenso stimmt der Bereich \((y)\) mit \((y')\) überein. Mithin ist
\[\left(\frac{q}{p}\right)\left(\frac{p}{q}\right) = (-1)^{\frac{1}{4}(p-1)(q-1)}. \tag{8.}\]
Daß für ebenso viele Werte \(p(2y-1) > q\,2x\) ist, wie \(p\,2y < q(2x-1)\) erkennt man noch unmittelbarer, wenn man die Substitutionen \Go{de-q-F84-2-7}{(7.)} auf die Gestalt\FA{q-F84-2-9}
\[\begin{array}{llll} 2x & = p - (2x'-1), & 2y & = q - (2y'-1) \\ 2x-1 & = p - 2x', & 2y-1 & = q - 2y' \end{array} \tag{9.}\]
bringt.
% the drawing on p. 339 of the paper of 1914: p=11, q=7, O at the origin, unit of the squares 1; LL' and MM' are py-qx=p/2 and qx-py=q/2, OO' is py=qx, LT has half its slope
\begin{tikzpicture}[x=15mm,y=15mm,line width=.4pt,font=\sffamily\small,color=Ink]
\draw[step=15mm] (0,0) grid (6,4);
\draw (0,.5) -- (5.5,4);
\draw (.5,0) -- (6,3.5);
\draw[dashed] (0,0) -- (6,42/11);
\draw[dash pattern=on 6pt off 2pt on 1pt off 2pt] (0,.5) -- (5.5,.5) -- (5.5,4);
\draw[dash pattern=on 6pt off 2pt on 1pt off 2pt] (0,.5) -- (5.5,2.25);
\node[below left] at (0,0) {O}; \node[below] at (.5,0) {M}; \node[below right] at (6,0) {P};
\node[left] at (0,.5) {L}; \node[above left] at (0,4) {Q}; \node[above] at (5.5,4) {L$'$}; \node[above right] at (6,4) {R};
\node[right] at (6,3.82) {O$'$}; \node[right] at (6,3.47) {M$'$}; \node[above left] at (3,2) {C};
\node[above left,inner sep=1.5pt] at (5.46,3.52) {R$'$}; \node[right] at (5.5,2.25) {T}; \node[below right,inner sep=2pt] at (5.5,.5) {S};
\end{tikzpicture}%

\NFolio{F84}{340}Die geometrische Bedeutung dieser Schlüsse ist klar. In der Figur ist \(p = 11\), \(q = 7\). \(R\) hat die Koordinaten \(\frac{1}{2}(p+1)\), \(\frac{1}{2}(q+1)\), \(L,\penalty300  L',\penalty300  M,\penalty300  M'\) sind die Mitten der Seiten der betreffenden Quadrate. Die 3 parallelen Geraden \(OO',\penalty300  LL',\penalty300  MM'\) haben die Gleichungen
\[py = qx, \quad py = qx + \frac{1}{2}p, \quad py = qx - \frac{1}{2}q.\]

Die Substitution \Go{de-q-F84-2-7}{(7.)} ordnet je zwei Punkte einander zu, die zum Zentrum \(C\) des Rechtecks
\[a = \frac{1}{4}(p+1), \quad b = \frac{1}{4}(q+1)\]
symmetrisch liegen. Ich werde sie \emph{symmetrische} Punkte im Rechteck nennen.

Innerhalb des Rechtecks \(OPQR\) liegen \(\varrho\) Gitterpunkte, \(\lambda\) zwischen \(OO'\) und \(LL'\), \(\mu\) zwischen \(OO'\) und \(MM'\). Entfallen \(\delta\) Punkte auf das Dreieck \(LL'Q\), so entfallen auf das kongruente Dreieck \(MM'P\) ebenso viele, und mithin ist
\[\varrho = \lambda + \mu + 2\delta. \tag{10.}\]
Diesen anschaulichen Beweis hätte man längst gefunden, hätte nicht \textsc{Eisenstein} (\emph{\textsc{Crelles} Journal Bd. 28, S. 246}) seine Nachfolger irre geführt durch Zeichnen eines Rechtecks \(OP'Q'R'\), worin \(R'\) die Koordinaten \(\frac{1}{2}p\), \(\frac{1}{2}q\) besitzt, also auf \(OO'\) liegt. Übrigens hat \textsc{Eisenstein} nicht, wie häufig gesagt wird, durch geometrische Betrachtungen das Reziprozitätsgesetz bewiesen, sondern nur die Formel \Go{de-q-F84-2-15}{(15.)} aber nicht die Formel \Go{de-q-F84-2-6}{(6.)} oder \Go{de-q-F84-2-16}{(16.)}.

Um die Beziehungen des obigen Beweises zu anderen Darstellungen klarer darlegen zu können, bringe ich ihn noch auf folgende Form. Wenn an \(\lambda'\) Stellen des Bereiches \((x, y)\)\FA{q-F84-2-11}
\[py - qx < 0 \qquad (\lambda') \tag{11.}\]
ist, so ist nach \Go{de-q-F84-2-2}{(2.)} an \(\lambda + \lambda'\) Stellen\FA{q-F84-2-12}
\[py - qx < \frac{1}{2}p \qquad (\lambda + \lambda'). \tag{12.}\]
Auf diese Weise wird die Grenze \(0\) (die Grenzlinie \(OO'\)) entfernt, die allein die volle Symmetrie der Figur stört. Wenn an \(\mu'\) Stellen\FA{q-F84-2-13}
\[py - qx > 0 \qquad (\mu') \tag{13.}\]
ist, so ist nach \Go{de-q-F84-2-3}{(3.)} an \(\mu + \mu'\) Stellen\FA{q-F84-2-14}
\[qx - py < \frac{1}{2}q \qquad (\mu + \mu'). \tag{14.}\] \NFolio{F84}{341}Da \(py - qx\) an jeder der \(\varrho\) Stellen entweder positiv oder negativ ist, so ist nach \Go{de-q-F84-2-11}{(11.)} und \Go{de-q-F84-2-13}{(13.)}\FA{q-F84-2-15}
\[\lambda' + \mu' = \varrho. \tag{15.}\]
Weil die Bedingung \Go{de-q-F84-2-12}{(12.)} durch die Substitutionen \Go{de-q-F84-2-7}{(7.)} in \Go{de-q-F84-2-14}{(14.)} übergeht, so ist\FA{q-F84-2-16}
\[\lambda + \lambda' = \mu + \mu'. \tag{16.}\]
Mithin ist
\[\lambda + \mu \equiv \lambda' + \mu' = \frac{1}{4}(p-1)(q-1) \pmod{2}.\]

Macht man in der Ungleichheit \Go{de-q-F84-2-12}{(12.)} nur die eine der beiden Substitutionen \Go{de-q-F84-2-7}{(7.)}, so erkennt man, daß \(\lambda + \lambda' = \mu + \mu'\) die Anzahl der Stellen ist, die der symmetrischen Bedingung\FA{q-F84-2-17}
\[\frac{2x}{p} + \frac{2y}{q} > 1 \tag{17.}\]
genügen; oder auch der Bedingung
\[\frac{2x-1}{p} + \frac{2y-1}{q} < 1. \tag{18.}\]

Nun kann man auch dem Beweise von \textsc{Zeller} eine Form geben, die seinem Mangel an Symmetrie abhilft. Nach \Go{de-q-F84-2-2}{(2.)} und \Go{de-q-F84-2-3}{(3.)} ist \(\lambda + \mu\) die Anzahl der Stellen \(x, y\), die der Bedingung
\[\frac{1}{2}p > py - qx > -\frac{1}{2}q \qquad (\lambda + \mu)\]
genügen\Fn{Erst nach Abschluß dieser Arbeit ist mir die Mitteilung von \textsc{Dedekind} über die ursprüngliche Form des \textsc{Zeller}schen Beweises in der Festschrift für \textsc{Heinrich Weber} zu Gesicht gekommen. Bis zu dieser Stelle stimmt dieser Beweis mit dem obigen überein, nur daß \(p < q\) vorausgesetzt wird. Dies liegt daran, daß die im Anfang dieses Paragraphen bestimmten Grenzen für \(y\) nicht aus der Ungleichheit \Go{de-q-F84-2-2}{(2.)}, sondern aus \(\frac{1}{2}p > py - qx > -\frac{1}{2}p\) erhalten sind. Daß \(y > 0\) ist, kann man aber daraus nur schließen, wenn \(p < 2q\) ist.}. Diese aber geht durch die Substitution \Go{de-q-F84-2-7}{(7.)} in sich selbst über. Gehört \(x, y\) zu den \(\lambda + \mu\) Stellen, so gehört dazu auch \(x', y'\). Daher ist \(\lambda + \mu\) gerade, außer wenn
\[x = x' = \frac{1}{4}(p+1), \quad y = y' = \frac{1}{4}(q+1)\]
ganze Zahlen sind, wenn also \(p\) und \(q\) beide von der Form \(4n-1\) sind. Dann und nur dann ist \(\lambda + \mu\) ungerade.

Liegt der Punkt \(x, y\) auf dem Streifen zwischen \(LL'\) und \(MM'\) (dem Sechseck \(OLL'RM'M\), oder dem Parallelogramm \(LL'MM'\), dessen Diagonalen sich in \(C\) schneiden), so liegt der symmetrische \NFolio{F84}{342}Punkt \(x', y'\) auch darauf. Dieser Streifen nebst allen seinen Gitterpunkten kommt durch eine halbe Umdrehung um den Mittelpunkt \(C\) des Rechtecks mit sich selbst zur Deckung. Daher ist die Anzahl \(\lambda + \mu\) dieser Gitterpunkte gerade, außer wenn das Zentrum der Symmetrie
\[a = \frac{1}{4}(p+1), \quad b = \frac{1}{4}(q+1)\]
selbst ein Gitterpunkt ist. Bei diesem Beweise ist die Hinzunahme fremder Gitterpunkte gänzlich vermieden worden.

\Head{\SecMark{F84-s3}{§ 3. Der fünfte Beweis von Gauss}§ 3.}
\Head{\Sperr{Der fünfte Beweis von} \textsc{Gauss}.}
\textsc{Gauss} benutzt in seinem \emph{dritten} Beweise ebenfalls die Zahlen \(\lambda + \lambda'\) und \(\mu + \mu'\), die er in § 7 mit \(L\) und \(M\) bezeichnet. Leider ist ihm die Beziehung \(L = M\) entgangen; sonst hätte er uns viele Beweise des Reziprozitätsgesetzes erspart. Statt dessen zeigt er, daß \(L = \lambda + \lambda'\) gerade ist. Aus denselben Gründen ist auch \(\mu + \mu'\) gerade, und mithin ist
\[\lambda + \mu \equiv \lambda' + \mu' = \varrho \pmod{2}.\]

Demnach können die Beweise in zwei Klassen geteilt werden, je nachdem sie darauf ausgehen zu zeigen, daß \(L = M\) ist, oder daß \(L\) gerade ist. Den letzteren Weg halte ich für einen Umweg. Eine ähnliche Einteilung macht \textsc{Schering} (\emph{Gött. Nachr. 1879, S. 217}), der in dieses Gebiet nach \textsc{Gauss} am tiefsten eingedrungen ist.

Aus dem Prinzip der Symmetrie abzuleiten, daß \(\lambda + \lambda'\) gerade ist, ist mir nur durch die Deutung gelungen, die \textsc{Gauss} in seinem \emph{fünften} Beweise für diese Zahl entwickelt hat.

Er ordnet dort jeder Stelle \(u, v\) eine Zahl \(z\) zu, die zwischen \(-\frac{1}{2}pq\) und \(+\frac{1}{2}pq\) liegende Zahl, die den beiden Kongruenzen
\[z \equiv u \pmod{p}, \quad z \equiv v \pmod{q}\]
genügt. Unter den Zahlen \(z\), die den \(\varrho\) Stellen \(x, y\) entsprechen, seien \(\alpha\) positiv, \(\delta\) negativ. Unter den Zahlen \(z\), die den \(\varrho\) Stellen \(-x, y\) entsprechen, seien \(\beta\) positiv, \(\delta\)\Sic{f703} negativ. Dann ist
\[\varrho = \alpha + \delta = \beta + \gamma.\]

Ist \(x\) eine \emph{bestimmte} der Zahlen \(1,\penalty300  2,\penalty300  \cdots \frac{1}{2}(p-1)\), so sind \(\frac{1}{2}(q-1)\) der Zahlen \(1,\penalty300  2,\penalty300  \cdots \frac{1}{2}(pq-1)\) kongruent \(-x \pmod{p}\), nämlich
\[-x + p, \, -x + 2p, \, \cdots \, -x + \frac{1}{2}(q-1)p.\] \NFolio{F84}{343}\emph{Irgend}einem der \(\frac{1}{2}(p-1)\) Werte von \(-x\) sind daher \(\frac{1}{2}(p-1)\frac{1}{2}(q-1) = \varrho\) jener \(\frac{1}{2}(pq-1)\) Zahlen \(\pmod{p}\) kongruent. Von diesen \(\varrho\) Zahlen sind \(\beta\) irgendeinem der Werte von \(y \pmod{q}\) kongruent, \(\delta\) irgendeinem der Werte von \(-y\), und \(\lambda\) sind \(\equiv 0 \pmod{q}\). Dies sind die \(\lambda\) Zahlen aus der Reihe
\[q, \quad 2q, \cdots \frac{1}{2}(p-1)q,\]
die einem \(-x \pmod{p}\) kongruent sind. Daher ist
\[\varrho = \beta + \delta + \lambda = \gamma + \delta + \mu.\]
Aus diesen vier Gleichungen ergeben sich die Formeln
\[\begin{array}{lllll} 2\alpha = \varrho + \lambda + \mu, & \alpha = \lambda + \lambda' = \mu + \mu' & , & LL'P \cong MM'Q & , \\ 2\beta = \varrho - \lambda + \mu, & \beta = \lambda' & , & OO'P & , \\ 2\gamma = \varrho + \lambda - \mu, & \gamma = \mu' & , & OO'Q & , \\ 2\delta = \varrho - \lambda - \mu, & \delta = \lambda' - \mu = \mu' - \lambda & , & LL'Q \cong MM'P & . \end{array} \tag{1.}\]

In der ersten Spalte stehen die Formeln von \textsc{Gauss}, die Bedeutung der beiden anderen Spalten erläutere ich unten. Jede der vier Formeln beweist das Reziprozitätsgesetz. Ganz besonders deutlich zeigen sie, wie unnötig es für den Beweis dieses Satzes\Sic{f704} zu wissen, daß \(\alpha\) gerade ist.

Der fünfte Beweis von \textsc{Gauss} ist (aber nicht in der Darstellung von \textsc{Kronecker}) ebenso einfach wie der des \Go{de-F84-s2}{§ 2}, aber nicht so durchsichtig und anschaulich. Dafür hat er den Vorzug, daß man aus der darin benutzten Definition von \(\alpha\) leicht erkennen kann, daß \(\alpha\) gerade ist.

Ist das Zentrum der Symmetrie
\[a = \frac{1}{4}(p+1) \quad , \quad b = \frac{1}{4}(q+1)\]
ein Gitterpunkt, so ist \(p \equiv q \equiv -1\), also \(pq \equiv 1 \pmod{4}\), und folglich ist
\[c = -\frac{1}{4}(pq-1)\]
die ihm entsprechende Zahl \(z\), und diese ist negativ.

Entspricht aber dem Punkte \(x, y\) eine positive Zahl \(z\), so entspricht dem symmetrischen Punkte \(x', y'\) nach \Go{de-q-F84-2-7}{(7.)} \Go{de-F84-s2}{§ 2} die Zahl
\[z' = \frac{1}{2}(pq+1) - z, \tag{2.}\]
die ebenfalls positiv ist. Folglich zerfallen die \(\alpha\) \emph{positiven} Punkte \(x, y\), (denen ein positiver Wert von \(z\) entspricht), in \(\frac{1}{2}\alpha\) Paare symmetrischer \NFolio{F84}{344}Punkte. (Ist \(z\) negativ, so ist \(z' = -\frac{1}{2}(pq-1) - z\) ebenfalls negativ.)

Die zweite Spalte der obigen Tabelle erhält man, indem man die Formeln von \textsc{Gauss} mit den Relationen \Go{de-q-F84-2-15}{(15.)} und \Go{de-q-F84-2-16}{(16.)}, \Go{de-F84-s2}{§ 2} vergleicht. In der dritten Spalte habe ich mit \(OO'P\) und \(OO'Q\) die beiden Figuren bezeichnet, in die das Rechteck durch die Gerade \(OO'\) geteilt wird. Der Punkt \(O'\) liegt nämlich auf der Seite \(PR\) oder \(QR\), je nachdem \(p > q\) oder \(p < q\) ist. (Ist also \(p > q\), so ist \(\lambda' \leq \mu'\) und \(\lambda \geq \mu\).) In ähnlicher Weise bezeichne ich die Figuren, in die das Rechteck durch \(LL'\) oder \(MM'\) geteilt wird. Demnach ist \(LL'P\) das Fünfeck \(OLL'RP\), und enthält \(\alpha\) Gitterpunkte.

Mit voller Absicht habe ich hier das Zeichen und den Begriff der größten ganzen Zahl unter einer gegebenen Größe vermieden, weil er den Sinn der Beweise des Reziprozitätsgesetzes mehr verdunkelt als erhellt. (Vgl. z. B. den Beweis von \textsc{Hacks}, \emph{Acta Math. Bd. 12, S. 109}, der mit dem Beweise in \Go{de-F84-s2}{§ 2} nahe verwandt ist.) Dieser Ansicht scheint auch \textsc{Dedekind} zu sein. Dagegen werde ich mich im folgenden einer Zeichensprache bedienen, die eine Vereinfachung der von \textsc{Schering} benutzten ist. Sind die Variabeln \(x\) und \(y\) so beschränkt wie oben, so bezeichne ich die Anzahl der Stellen des Bereiches \((x, y)\), an denen \(f(x,\penalty300  y) < g(x,\penalty300  y)\) ist mit \([f(x,\penalty300  y) < g(x,\penalty300  y)]\). Ist nirgends \(f(x,\penalty300  y) = g(x,\penalty300  y)\), so ist, wie in der Formel \Go{de-q-F84-2-15}{(15.)} \Go{de-F84-s2}{§ 2}\FA{q-F84-3-3}
\[[f(x, y) < g(x, y)] + [f(x, y) > g(x, y)] = \varrho. \tag{3.}\]
Die Zahlen \(\lambda',\penalty300  \mu',\penalty300  \lambda,\penalty300  \mu\) sind dann durch die Gleichungen
\[\lambda' = [py < qx] \quad , \qquad \mu' = [py > qx], \tag{4.}\]
\[\lambda + \lambda' = [p(2y-1) < q2x] = \mu + \mu' = [p2y > q(2x-1)] \tag{5.}\]
definiert, die Zahlen von \textsc{Gauss} durch
\[\begin{array}{llllll} \alpha = & [p(2y-1) & < q2x] & = & [p2y & > q(2x-1)], \\ \beta = & [p2y & < q2x] & = & [p(2y-1) & > q(2x-1)], \\ \gamma = & [p(2y-1) & < q(2x-1)] & = & [p2y & > q2x], \\ \delta = & [p2y & < q(2x-1)] & = & [p(2y-1) & > q2x]. \end{array} \tag{6.}\]
Die zweite Formel geht jedesmal durch die Substitution \Go{de-q-F84-2-9}{(9.)} \Go{de-F84-s2}{§ 2} aus der ersten hervor.

Die Verteilung der \(\delta\) \emph{negativen} Punkte im Rechteck läßt sich genauer beschreiben: Ist \(\xi, \eta\) ein solcher (im Innern oder auch am Rande des Rechtecks, aber die 4 Ecken \(O,\penalty300  P,\penalty300  Q,\penalty300  R\) ausgeschlossen), so ist der entsprechende negative Wert \(z = \xi - py = \eta - qx\). Die Zahl \(\delta\) ist die Anzahl der Lösungen der Gleichung
\[py - qx = \xi - \eta, \tag{7.}\] \NFolio{F84}{345}wenn jeder der beiden Punkte \(x, y\) und \(\xi, \eta\) das Innere des Rechtecks durchläuft.

Die Bedingung hängt nur von \(\xi - \eta\) ab. Ist also \(\xi', \eta'\) ein Punkt des Rechtecks, für den \(\xi' - \eta' = \xi - \eta\) ist, so ist er auch ein negativer Punkt (dagegen ist \(\xi = \frac{1}{2}(p-1)\), \(\eta = \frac{1}{2}(q-1)\), \(z = \frac{1}{2}(pq-1)\) positiv, und \(\xi' = \frac{1}{2}(p+1)\), \(\eta' = \frac{1}{2}(q+1)\), \(z' = -\frac{1}{2}(pq-1)\) negativ). Daher braucht man nur die negativen Punkte auf dem Rande zu suchen (mit Ausschluß der Ecken). Sei wieder \(x\) auf das Gebiet \((x)\), \(y\) auf \((y)\), \Go{de-F84-s2}{§ 2} beschränkt. Von den absolut kleinsten Resten der Zahlen \(-qx \pmod{p}\) [bzw. \(-py \pmod{q}\)] seien \(\lambda\) \([\mu]\) positiv, \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_\lambda\) \([\eta_1,\penalty300  \eta_2,\penalty300  \cdots \eta_\mu]\). Man nehme auf \(OP\) die \(\lambda\) Punkte mit den Abszissen \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_\lambda\) und auf \(OQ\) die \(\mu\) Punkte mit den Ordinaten \(\eta_1,\penalty300  \eta_2,\penalty300  \cdots \eta_\mu\), und ziehe durch jeden dieser \(\lambda + \mu\) (negativen) Punkte eine Parallele zur Geraden \(y = x\), die den Winkel \(POQ\) halbiert. Die Punkte im Innern des Rechtecks, die auf diesen \(\lambda + \mu\) (zu \(C\) symmetrischen) Geraden liegen, sind die \(\delta\) negativen Punkte.

Ist \(p > q\), so ist \(\lambda \geq \mu\) und
\[\frac{1}{2}(q-1) \leq \lambda + \mu \leq \frac{1}{2}(p-1). \tag{8.}\]
Beide Grenzen werden erreicht, z. B. die untere für \(p - 2 = q = 4n+1\), die obere für \(p - 2 = q = 4n-1\). Denn die \(\lambda + \mu\) positiven Zahlen \(\xi_1,\penalty300  \cdots \xi_\lambda,\penalty300  \eta_1,\penalty300  \cdots \eta_\mu\) sind alle untereinander verschieden, die Zahlen \(1,\penalty300  2,\penalty300  \cdots \frac{1}{2}(q-1)\) kommen alle unter ihnen vor, von den Zahlen zwischen \(\frac{1}{2}q\) und \(\frac{1}{2}p\) fehlen \(\nu = \frac{1}{2}(p-1) - \lambda - \mu\). Sind dies \(\tau_1,\penalty300  \tau_2,\penalty300  \cdots \tau_\nu\), so ist\FA{q-F84-3-9}
\[\tau_1 + \tau_\nu = \tau_2 + \tau_{\nu-1} = \cdots = \frac{1}{2}(p+q), \tag{9.}\]
und in derselben Beziehung stehen die zwischen \(\frac{1}{2}q\) und \(\frac{1}{2}p\) liegenden Werte unter den Zahlen \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_\lambda\). Denn ist \(py - qx = \xi\), so ist \(qx < py \leq \frac{1}{2}(q-1)p < \frac{1}{2}(p-1)q\), also \(x \leq \frac{1}{2}(p-3)\). Daher ist auch\FA{q-F84-3-10}
\[\xi' = p\left(\frac{1}{2}(q+1) - y\right) - q\left(\frac{1}{2}(p-1) - x\right) = \frac{1}{2}(p+q) - \xi \tag{10.}\]
eine der Zahlen \(\xi_1, \cdots \xi_\lambda\). Wenn \(\frac{1}{4}(p+q)\) eine ganze Zahl ist, so ist sie ein \(\xi\) oder \(\tau\), d. h. ist die Gleichung \(py - qx = \frac{1}{4}(p+q)\) möglich oder nicht, je nachdem \(q \equiv -1\) oder \(+1 \pmod{4}\) ist; und dasselbe gilt für \(\frac{1}{4}(p-q)\). Aus diesen Überlegungen kann man nach \NFolio{F84}{346}\textsc{Zeller} schließen, daß \(\lambda + \mu\) nur dann ungerade ist, wenn \(p \equiv q \equiv -1 \pmod{4}\) ist. Man hat aber immer umständliche Betrachtungen anzustellen, wenn man sich, wie in Gleichung \Go{de-q-F84-3-10}{(10.)} einer anderen Symmetrie bedient, als der durch \Go{de-q-F84-2-7}{(7.)}, \Go{de-F84-s2}{§ 2} ausgedrückten. Solcher Symmetrien kann man übrigens leicht noch andere aufstellen, wenn man \(p > mq\) voraussetzt.

Ist \(\xi_1 > \xi_2 > \cdots > \xi_\lambda\) und \(\eta_1 > \eta_2 > \cdots \eta_\mu\)\Sic{f705}, so ergeben sich mit Hilfe von \Go{de-q-F84-2-7}{(7.)}, \Go{de-F84-s2}{§ 2} die Relationen\FA{q-F84-3-11}
\[\xi_1 - \eta_1 = \cdots = \xi_\mu - \eta_\mu = \xi_{\mu+1} + \xi_\lambda = \xi_{\mu+2} + \xi_{\lambda-1} = \cdots = \frac{1}{2}(p-q), \tag{11.}\]
demnach \(\xi_\mu > \frac{1}{2}(p-q) > \xi_{\mu+1}\). Endlich führt die am Ende des \Go{de-F84-s4}{§ 4} besprochene Methode von \textsc{Dirichlet} (vgl. \textsc{Dedekind} a. a. O. S. 33) zu den Gleichungen\FA{q-F84-3-12}
\[4(\xi_1 + \xi_2 + \cdots + \xi_\lambda) = p(\lambda + \mu) - \varrho, \; 4(\eta_1 + \eta_2 + \cdots + \eta_\mu) = q(\lambda + \mu) - \varrho. \tag{12.}\]

Da die \(\lambda - \mu\) verschiedenen Zahlen \(\xi_\lambda, \cdots \xi_{\mu+1} < \frac{1}{2}(p-q)\) sind, so ist
\[\lambda - \mu < \frac{1}{2}(p-q), \qquad \frac{1}{2}(p-1) - \lambda > \frac{1}{2}(q-1) - \mu. \tag{13.}\]

Zum Schluß erwähne ich noch eine Deutung der Formel \Go{de-q-F84-2-17}{(17.)}, \Go{de-F84-s2}{§ 2} in Verbindung mit den Formeln \Go{de-q-F84-2-11}{(11.)} und \Go{de-q-F84-2-13}{(13.)}, \Go{de-F84-s2}{§ 2}. Ordnet man jeder Stelle \(u, v\) eine Zahl \(t\) zu, den absolut kleinsten Rest von \(-pv - qu \equiv -(p+q)z \pmod{pq}\), so sind unter den Zahlen, die den \(\varrho\) Stellen \(x, y\) entsprechen, \(\alpha\) positiv und \(\delta\) negativ; und unter den Zahlen, die den \(\varrho\) Stellen \(-x, y\) entsprechen, \(\beta\) positiv und \(\gamma\) negativ.

\Head{\SecMark{F84-s4}{§ 4. Der dritte Beweis von Gauss}§ 4. \Sperr{Der dritte Beweis von \textsc{Gauss}.}}
Durchläuft \(x_0\) die geraden, \(x_1\) die ungeraden Werte von \(x\), so ist der Bereich \((x) = (x_0) + (x_1)\) und analog \((y) = (y_0) + (y_1)\). Ist \(p = 4n \pm 1\), so durchläuft \(x_1\) die \(n\) Werte \(1,\penalty300  3,\penalty300  \cdots 2n-1\). Dann gibt \textsc{Gauss} in seinem \emph{dritten} Beweise \Go{de-F84-s4}{§ 4}, VIII, die Formel
\[\frac{1}{2}(\lambda + \lambda') = \frac{1}{2}(q-1)n - [py < qx_1].\]
Hier muß also unterschieden werden, ob \(p\) die Form \(4n+1\) oder \(4n-1\) hat. Diesem Schönheitsfehler ist aber leicht abzuhelfen. Es ist nämlich \(\frac{1}{2}(q-1)n\) die Anzahl der Punkte im Rechteck, deren Abzisse \NFolio{F84}{347}ungerade ist. Daher erhält man, indem man das Rechteck durch \(OO'\) teilt, die Relation
\[\frac{1}{2}(\lambda+\lambda') = [py > qx_1] = [py > q(2x-1)].\]
Denn wenn \(q(2x-1) < py < \frac{1}{2}pq\) ist, so ist \(2x-1 < \frac{1}{2}p\), gehört also dem Bereiche \((x_1)\) an.

Nimmt man dazu die Gleichung \(\lambda+\lambda' = \mu+\mu'\), so erhält man die folgenden Sätze (vgl. \textsc{Schering}, Sitzungsber. 1885, S. 116 u. 117):\FA{q-F84-4-1}
\[\frac{1}{2}(\lambda'-\lambda) = [py_0 < qx] = [2py < qx] \tag{1.}\]
\emph{ist die Anzahl der Punkte in \(OO'P\) mit geradem \(y\).}
\[\frac{1}{2}(\mu'-\mu) = [py > qx_0] = [py > 2qx] \tag{2.}\]
\emph{ist die Anzahl der Punkte in \(OO'Q\) mit geradem \(x\).}
\[\begin{aligned} &\frac{1}{2}(\lambda+\lambda') = [py > qx_1] = [py > q(2x-1)] \\ = {}&\frac{1}{2}(\mu+\mu') = [py_1 < qx] = [p(2y-1) < qx] \end{aligned} \tag{3.}\]
\emph{ist die Anzahl der Punkte in \(OO'P\) mit ungeradem \(y\) und zugleich die Anzahl der Punkte in \(OO'Q\) mit ungeradem \(x\).}

Nach der Methode des \Go{de-F84-s2}{§ 2} lassen sich diese Sätze so erhalten: Durchläuft \(v\) die Werte \(1,\penalty300  2,\penalty300  \cdots q-1\), so ist der Bereich
\[(v) = (2y)+(2y-1) = (y)+(q-y)\]
und entsprechend ist \([pv < q2x]\) gleich
\[[p2y < q2x]+[p(2y-1) < q2x] = [py < q2x]+[p(q-y) < q2x].\]
Ersetzt man in dem letzten Ausdruck \(2x\) durch \(p-(2x-1)\), so geht er in \([py > q(2x-1)]\) über. Wendet man ferner auf zwei jener Ausdrücke die Formel \Go{de-q-F84-3-3}{(3.)} \Go{de-F84-s3}{§ 3} an, so erhält man
\[\varrho-[py > qx]+[p(2y-1) < q2x] = \varrho-[py > q2x]+[py > q(2x-1)]\]
oder nach \Go{de-q-F84-2-12}{(12.)} und \Go{de-q-F84-2-13}{(13.)}, \Go{de-F84-s2}{§ 2}
\[[py > q(2x-1)]-[py > q2x] = \lambda+\lambda'-\mu'.\]
Durchläuft \(u\) die Werte \(1,\penalty300  2,\penalty300  \cdots p-1\), so ist
\[[py > q(2x-1)]+[py > q2x] = [py > qu] = [py > qx] = \mu'.\] \NFolio{F84}{348}Denn wenn \(qu < py < \frac{1}{2}pq\) ist, so ist \(u < \frac{1}{2}p\), gehört also dem Bereich \((x)\) an. Mithin ist
\[\frac{1}{2}(\lambda+\lambda') = [py > q(2x-1)].\]

Die Gleichungen
\[(\lambda+\lambda') = [p(2y-1) < q2x], \quad \frac{1}{2}(\lambda+\lambda') = [p(2y-1) < qx] \tag{4.}\]
lassen die interessante geometrische Deutung zu:

Das rechtwinklige Dreieck \(LL'S\) mit den Katheten \(\frac{1}{2}p\) und \(\frac{1}{2}q\) wird durch seine Mittellinie \(LT\) (deren Gleichung \(p(2y-1) = qx\) ist) in zwei Dreiecke geteilt, die gleich viele Gitterpunkte enthalten. Wird dagegen die Ordinate \(P'R'\) des Punktes \(R'\) in \(V\) halbiert, so enthält nach \Go{de-q-F84-4-1}{(1.)} das Dreieck \(OP'V\) nur \(\frac{1}{2}(\lambda'-\lambda)\), das Dreieck \(OVR'\) aber \(\frac{1}{2}(\lambda'+\lambda)\) Gitterpunkte, so daß \(\lambda\) Gitterpunkte auf dem Streifen zwischen den beiden Parallelen \(LT\) und \(OV\) liegen, d. h. von den absolut kleinsten Resten der Zahlen
\[q, \qquad 2q, \qquad \frac{1}{2}(p-1)q \pmod{2p}\text{\Sic{f706}}\]
sind \(\lambda\) negativ.

Zu einer anderen Deutung der Zahl \(\frac{1}{2}(\lambda+\lambda')\) führt der Beweis, den \textsc{Dirichlet} in seinen Vorlesungen entwickelt hat:

\emph{Unter den \(\lambda+\lambda'\) Gitterpunkten in der Figur \(LL'P\) gibt es ebenso viele, an denen die Zahl \(py-qx\) gerade ist, wie solche, an denen sie ungerade ist.}

Denn durchläuft \(x, y\) die Stellen, für die \(p(2y-1) < q2x\) ist, so ist
\[\sum(-1)^{py-qx} = 0.\]
Ist nämlich \(g(x)\) die Anzahl der Werte von \(y\), die einem bestimmten Werte \(x\) entsprechen, so ist
\[pg(x)-qx = \pm x',\]
wo \(x'\) zugleich mit \(x\) die Werte \(1,\penalty300  2,\penalty300  \cdots \frac{1}{2}(p-1)\) durchläuft (\textsc{Gauss}, Beweis des Lemma). Dann ist die Partialsumme
\[\sum(-1)^y = \frac{1}{2}((-1)^{g(x)}-1),\] \NFolio{F84}{349}also, weil (vgl. \textsc{Kronecker}, Sitzungsber. 1884, S. 252)
\[g(x)+x \equiv x' \pmod{2}\]
ist,
\[2\sum(-1)^{x+y} = \sum(-1)^x((-1)^{g(x)}-1) = \sum(-1)^{x'}-\sum(-1)^x = 0.\]
Alle diese feineren Einteilungen sind aber, wie ich nochmals bemerke, zum Beweise des Reziprozitätsgesetzes selbst nicht notwendig. Dazu braucht man nicht zu wissen, daß die Zahl \(\varrho+\lambda+\mu\) durch 4 teilbar ist, sondern nur, daß sie gerade ist.

\selectlanguage{german}\frenchspacing
\UnitStart{F85}{1}{1914b. Das quadratische Reziprozitätsgesetz. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1914, pp.~484–488}
\NFolio{F85}{484}\ChapTitle{Über das quadratische Reziprozitätsgesetz. II.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Wenn ein System von Punkten symmetrisch um ein Zentrum \(C\) gelagert ist, so ist ihre Anzahl ungerade oder gerade, je nachdem \(C\) dem System angehört oder nicht. Nun ist \(\lambda\) die Anzahl der Punkte zwischen \(OO'\) und \(LL'\), und \(\mu\) die der Punkte zwischen \(OO'\) und \(MM'\). Keine dieser beiden Punktmengen ist symmetrisch. Werden sie aber vereinigt, so bilden die \(\lambda+\mu\) Punkte zwischen \(LL'\) und \(MM'\) eine symmetrische Menge. Ihr Mittelpunkt \(C\) ist zugleich das Zentrum der \(\rho\) Gitterpunkte im Rechteck \(OPQR\). Daher ist \(\lambda+\mu\) zugleich mit \(\rho\) gerade oder ungerade.

\textsc{Gauss} legt meistens, und auch in seinem dritten Beweise, großen Wert darauf, die \emph{Gleichungen} zu entwickeln, die zu den abzuleitenden \emph{Kongruenzen} führen. Beweise, die von vornherein mit Kongruenzen operieren, sind meist wenig durchsichtig. Es bleibt eben wenig von einer Gleichung übrig, wenn man sie in eine Kongruenz \(\pmod{2}\) verwandelt. Ich habe nun bemerkt, daß man dem geometrischen Beweise von \textsc{Eisenstein} (\emph{\textsc{Crelles} Journal Bd. 28}) durch unmerkliche Abänderungen eine Form geben kann, die der obigen Forderung gerecht wird. Im Grunde beruhen ja alle diese Beweise auf denselben Schlüssen, sie unterscheiden sich nur durch den Grad der Deutlichkeit, womit sie die entscheidenden Argumente ins Licht setzen. Die Beweisanordnung von \textsc{Eisenstein} verdient nun, wie mir scheint, vor der von \textsc{Gauss} den Vorzug, weil sie diejenige Deutung der Zahl \(\lambda\), welche die Kongruenz \(\lambda\equiv\lambda' \pmod{2}\) evident macht, unabhängig von der Definition von \(\lambda'\) entwickelt (Satz I, \Go{de-F85-s5}{§ 5}).

Im Anschluß an diesen Beweis werde ich die verschiedenen Anordnungen des \emph{dritten} Beweises von \textsc{Gauss} besprechen und miteinander vergleichen.

\Head{\SecMark{F85-s5}{§ 5. Die kleinsten positiven Reste}§ 5.}
\Head{\Sperr{Die kleinsten positiven Reste.}}
Sind \(p\) und \(q\) positive ungerade teilerfremde Zahlen, so durchlaufe \(x\) die Werte \(1,\penalty300  2,\penalty300  \cdots \frac{1}{2}(p-1)\), und sei \(r_x\) der kleinste positive Rest \(\pmod{p}\) von\NFolio{F85}{485}\FA{q-F85-5-1}
\[xq = p\left[\frac{xq}{p}\right]+r_x. \tag{1.}\]
Dann gibt \(\lambda\) an, wie viele unter den \(\frac{1}{2}(p-1)\) Resten \(r_x>\frac{1}{2}p\) sind. Ebenso sei
\[2xq = p\left[\frac{2xq}{p}\right]+r'_x. \tag{2.}\]
Ist dann \(r_x<\frac{1}{2}p\), so ist \(\left[\frac{2xq}{p}\right]=2\left[\frac{xq}{p}\right]\) gerade. Ist aber \(r_x>\frac{1}{2}p\), so ist \(\left[\frac{2xq}{p}\right]=2\left[\frac{xq}{p}\right]+1\) ungerade. Daher gibt \(\lambda\) an, wie viele unter den \(\frac{1}{2}(p-1)\) Quotienten \(\left[\frac{2xq}{p}\right]\) ungerade sind.

Durchläuft \(x_0\) die geraden, \(x_1\) die ungeraden unter den Werten von \(x\), so ist der Bereich \((x)=(x_0)+(x_1)\), und der Bereich \((2x)=(x_0)+(p-x_1)\). Daher zerfallen die Zahlen \(\left[\frac{2xq}{p}\right]\) in die Zahlen \(\left[\frac{x_0q}{p}\right]\) und
\[\left[\frac{(p-x_1)q}{p}\right]=q-1-\left[\frac{x_1q}{p}\right]\equiv\left[\frac{x_1q}{p}\right] \pmod{2},\]
weil \(q\) ungerade ist\Fn{Es werden demnach die Zahlen \(2x>\frac{1}{2}p\) durch \(p-(2x'-1)\) ersetzt, wo \(2x'-1=x_1<\frac{1}{2}p\) ist. Nach \Go{de-q-F84-2-9}{(9.)}, \Go{de-F84-s2}{§ 2} verbirgt sich also an dieser Stelle der Nerv des Beweises.}. Folglich ist \(\lambda\) auch die Anzahl der ungeraden unter den Zahlen \(\left[\frac{x_0q}{p}\right]\) und \(\left[\frac{x_1q}{p}\right]\) zusammengenommen, d. h. unter den Zahlen \(\left[\frac{xq}{p}\right]\).

I. \emph{Sind \(p\) und \(q\) zwei positive ungerade teilerfremde Zahlen, so dividiere man die Zahlen}
\[q, 2q, \cdots \frac{1}{2}(p-1)q\]
\emph{durch \(p\),}
\[xq = p\left[\frac{xq}{p}\right]+r_x.\]
\emph{Sind dann \(\lambda\) der kleinsten positiven Reste \(r_x>\frac{1}{2}p\), so sind auch genau \(\lambda\) der Quotienten \(\left[\frac{xq}{p}\right]\) ungerade, ebenso viele wie unter den Quotienten \(\left[\frac{2xq}{p}\right]\).}

\NFolio{F85}{486}Dieser Satz macht den Sinn der Kongruenz
\[\lambda\equiv\sum\left[\frac{xq}{p}\right]=\lambda' \pmod{2} \tag{3.}\]
vollständig klar. Hier ist
\[\lambda'=[py<qx]\]
die Anzahl der Gitterpunkte innerhalb des Dreiecks \(OP'R'\), wo der Punkt \(R'\) die Koordinaten \(OP'=\frac{1}{2}p\), \(P'R'=\frac{1}{2}q\) hat. Auf der Geraden \(OR'\) entspreche der Abzisse \(x=OG\) die Ordinate \(y=\frac{xq}{p}=GH\), und sei \(N\) die Mitte von \(GH\). Auf \(GH\) liegen \(\left[\frac{xq}{p}\right]=h\) Gitterpunkte. Ihre Ordinaten \(y=1,\penalty300  2,\penalty300  3,\penalty300  4,\penalty300  \cdots h\) sind abwechselnd ungerade und gerade. Die Anzahl der ungeraden Ordinaten ist der Anzahl der geraden gleich, wenn \(h\) gerade ist, aber um 1 größer, wenn \(h\) ungerade ist. Betrachtet man alle Gitterpunkte innerhalb des Dreiecks \(OP'R'\), so übersteigt demnach die Anzahl der Punkte mit ungerader Ordinate die der Punkte mit einer geraden um die Anzahl der ungeraden \(h\), d. h. um \(\lambda\).

II. \emph{In dem Dreieck \(OP'R'\) übertrifft die Anzahl der Punkte mit ungerader Ordinate um \(\lambda\) die der Punkte mit gerader Ordinate.}

Da das Dreieck \(\lambda'=[py<qx]\) Punkte enthält, so ist demnach (\textsc{Gauss})
\[\begin{aligned}\lambda&=[py_1<qx]-[py_0<qx],\\ \lambda'&=[py_1<qx]+[py_0<qx].\end{aligned} \tag{4.}\]

Das Bemerkenswerte an diesen Ergebnissen besteht darin, daß die Gitterpunkte innerhalb des Dreiecks \(OP'R'\) nicht nur die Zahl \(\lambda'\), sondern auch die Zahl \(\lambda\) völlig bestimmen.

Ist \(V\) die Mitte von \(P'R'\), so schneide die Gerade \(OV\) die Ordinate \(GH\) in \(N\). Ist \(h\) gerade, so liegen auf \(GN\) und \(NH\) je \(\frac{1}{2}h\) Punkte. Ist aber \(h\) ungerade, so liegen auf \(GN\) \(\frac{1}{2}(h-1)\) Punkte, auf \(NH\) aber \(\frac{1}{2}(h+1)\), also einer mehr. Folglich liegen im Dreieck \(OVR'\) \(\lambda\) Punkte mehr als im Dreieck \(OP'V\), nämlich \(\frac{1}{2}(\lambda'+\lambda)\) Punkte gegen \(\frac{1}{2}(\lambda'-\lambda)\).

\Head{\SecMark{F85-s6}{§ 6. Die absolut kleinsten Reste}§ 6.}
\Head{\Sperr{Die absolut kleinsten Reste.}}
Von der Gleichung \Go{de-q-F85-5-1}{(1.)}, \Go{de-F85-s5}{§ 5} sind wir zu der Gleichung \Go{de-q-F85-6-2}{(2.)} übergegangen, indem wir im Dividendus \(q\) durch \(2q\) ersetzt haben. Ersetzt man umgekehrt im Divisor \(p\) durch \(2p\), so erhalte man\NFolio{F85}{487}
\[xq = 2p\left[\frac{xq}{2p}\right] + s_x. \tag{1.}\]
Ist \(\left[\frac{xq}{p}\right]\) gerade, so ist \(s_x = r_x < p\). Ist aber \(\left[\frac{xq}{p}\right]\) ungerade, so ist \(s_x = r_x + p > p\). Daraus folgt:

I. \emph{Von den absolut kleinsten Resten der Zahlen \(q,\penalty300  2q,\penalty300  \cdots \frac{1}{2}(p-1)q\) \(\pmod{p}\) sind ebenso viele negativ, wie von ihren absolut kleinsten Resten \(\pmod{2p}\).}

Betrachten wir diese absolut kleinsten Reste. Sei\FA{q-F85-6-2}
\[xq = p\left[\frac{xq}{p} + \frac{1}{2}\right] + \varepsilon_x\varrho_x, \tag{2.}\]
wo \(0 < \varrho_x < \frac{1}{2}p\) und \(\varepsilon_x = \pm 1\) ist, und analog
\[xq = 2p\left[\frac{xq}{2p} + \frac{1}{2}\right] + \eta_x\sigma_x. \tag{3.}\]
Dann ist nach dem letzten Satze \(\sum \eta_x = \sum \varepsilon_x\). Ist \(\left[\frac{xq}{p} + \frac{1}{2}\right]\) gerade, so ist
\[\left[\frac{xq}{p} + \frac{1}{2}\right] = 2\left[\frac{xq}{2p} + \frac{1}{2}\right], \qquad \eta_x = \varepsilon_x, \qquad \sigma_x = \varrho_x.\]
Ist aber \(\left[\frac{xq}{p} + \frac{1}{2}\right] = 2m_x - \varepsilon_x\) ungerade, so ist
\[xq = p(2m_x - \varepsilon_x) + \varepsilon_x\varrho_x = 2pm_x - \varepsilon_x(p - \varrho_x),\]
also
\[\left[\frac{xq}{p} + \frac{1}{2}\right] = 2\left[\frac{xq}{2p} + \frac{1}{2}\right] - \varepsilon_x, \qquad \eta_x = -\varepsilon_x, \qquad \sigma_x = p - \varrho_x.\]
Die Gleichung \(\sum (\varepsilon_x - \eta_x) = 0\) reduziert sich demnach auf
\[\sideset{}{'}\sum \varepsilon_x = \sideset{}{'}\sum \eta_x = 0, \tag{4.}\]
wo \(x\) nur die Werte durchläuft, wofür \(\left[\frac{xq}{p} + \frac{1}{2}\right]\) ungerade ist. Durch Addition der \(\frac{1}{2}(p-1)\) Gleichungen
\[\left[\frac{xq}{p} + \frac{1}{2}\right] = 2\left[\frac{xq}{2p} + \frac{1}{2}\right] - \frac{1}{2}(\varepsilon_x - \eta_x) \tag{5.}\]
ergibt sich (\textsc{Schering})\FA{q-F85-6-6}
\[\lambda + \lambda' = \sum \left[\frac{xq}{p} + \frac{1}{2}\right] = 2\sum \left[\frac{xq}{2p} + \frac{1}{2}\right] \tag{6.}\]
oder
\[\lambda + \lambda' = [p(2y-1) < q\,2x] = 2[p(2y-1) < qx]. \tag{7.}\] \NFolio{F85}{488}d. h. die beiden Dreiecke, in die das rechtwinklige Dreieck \(LL'S\) durch seine Mittellinie \(LT\) zerlegt wird, enthalten gleich viele Gitterpunkte. Mit Hilfe der identischen Gleichung
\[[2z] = [z] + \left[z + \frac{1}{2}\right]\]
geht die Relation \Go{de-q-F85-6-6}{(6.)} in die Formel
\[\sum \left(\left[\frac{2xq}{p}\right] - 2\left[\frac{xq}{p}\right]\right) = \sum \left(\left[\frac{xq}{p}\right] - 2\left[\frac{xq}{2p}\right]\right) \tag{8.}\]
über, die dasselbe sagt wie der Satz I.

Die \(\lambda\) Zahlen \(\varrho_x\), für die \(\varepsilon_x = -1\) ist, sind in \Go{de-F84-s3}{§ 3} mit \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_\lambda\) bezeichnet worden. Durch Addition der Gleichungen \Go{de-q-F85-5-1}{(1.)}, \Go{de-F85-s5}{§ 5} hat \textsc{Dedekind} die erste der beiden Formeln \Go{de-q-F84-3-12}{(12.)}, \Go{de-F84-s3}{§ 3} erhalten. Dieselben sind aber bereits in den dort entwickelten Relationen \Go{de-q-F85-6-9}{(9.)} und (11.) enthalten. Denn die \(\frac{1}{2}(p-1)\) Zahlen \(\xi_1, \cdots \xi_\lambda\), \(\eta_1 \cdots \eta_\mu\), \(\tau_1, \cdots \tau_\nu\) stimmen mit den Zahlen \(1,\penalty300  2,\penalty300  \cdots \frac{1}{2}(p-1)\) überein. Da außerdem nach \Go{de-q-F84-3-9}{(9.)}, \Go{de-F84-s3}{§ 3}
\[4(\tau_1 + \cdots + \tau_\nu) = (p+q)\nu\]
ist, so ist
\[4(\xi_1 + \cdots + \xi_\lambda + \eta_1 + \cdots + \eta_\mu) = \frac{1}{2}(p^2-1) - (p+q)\nu = (p+q)(\lambda+\mu) - 2\varrho.\]

Durch Addition der Gleichungen \Go{de-q-F84-3-11}{(11.)}, \Go{de-F84-s3}{§ 3} ergibt sich aber
\[4(\xi_1 + \cdots + \xi_\lambda - \eta_1 - \cdots - \eta_\mu) = (p-q)(\lambda+\mu),\]
und mithin ist\FA{q-F85-6-9}
\[4(\xi_1 + \cdots + \xi_\lambda) = p(\lambda+\mu) - \varrho, \quad 4(\eta_1 + \cdots + \eta_\mu) = q(\lambda+\mu) - \varrho. \tag{9.}\]
Daraus folgt, daß \(\lambda + \mu + \varrho\) durch 4 teilbar ist.

Damit ist der Zusammenhang zwischen den verschiedenen Anordnungen des dritten Beweises von \textsc{Gauss} vollständig klargelegt.

\selectlanguage{german}\frenchspacing
\UnitStart{F86}{1}{1914c. Der Fermatsche Satz. III}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1914, pp.~653–681}
\NFolio{F86}{653}\ChapTitle{Über den \textsc{Fermat}schen Satz. III.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Unter \(p\) verstehe ich eine Primzahl, mit der als Exponent die \textsc{Fermat}sche Gleichung
\[a^p+b^p+c^p=0\]
durch drei rationale Zahlen \(a\), \(b\), \(c\) befriedigt werden kann, von denen keine durch \(p\) teilbar ist. Dann genügen die 6 Zahlen
\[t\equiv-\frac{b}{c},\quad-\frac{c}{b},\quad-\frac{c}{a},\quad-\frac{a}{c},\quad-\frac{a}{b},\quad-\frac{b}{a}\pmod{p}\tag{1.}\]
den \textsc{Kummer}schen Kongruenzen
\[b_nf_{p-n}(t)\equiv0\qquad(n=1,2,\ldots p-3).\tag{2.}\]
Hier sind
\[b_0=1,\quad b_1=-\frac{1}{2},\quad b_2=\frac{1}{6},\quad b_3=0,\quad b_4=-\frac{1}{30},\quad b_5=0,\cdots\]
die \textsc{Bernoulli}schen Zahlen, und es ist
\[f_n(x)=\sum\limits_{r}{}_{0}^{p-1}r^{n-1}x^r.\tag{3.}\]
Aus diesen Bedingungen hat Hr. \textsc{Wieferich} die Kongruenz\FA{q-F86-0-4}
\[m^{p-1}\equiv1\pmod{p^2}\tag{4.}\]
für \(m=2\) erschlossen. In meiner Arbeit \emph{\Go{de-F67}{Über den \textsc{Fermat}schen Satz}} (Sitzungsber. 1909) habe ich dafür eine kurze Herleitung gegeben. Von allen Zahlen unter 2000 ist, wie Hr. \textsc{Meissner} (Sitzungsber. 1913) gefunden hat, \(p=1093\) die einzige, wofür diese Kongruenz erfüllt ist.

Nach Hrn. \textsc{Mirimanoff} muß die Kongruenz \Go{de-q-F86-0-4}{(4.)} auch für \(m=3\) gelten. Da ihr dann \(p=1093\) nicht genügt, so kann im folgenden \(p>2000\) vorausgesetzt werden. Dies erleichtert die Untersuchung insofern, als die benutzten Schlüsse mitunter für kleine Werte von \(p\) nicht zulässig sind.

\NFolio{F86}{654}Die Resultate des Hrn. \textsc{Mirimanoff} fließen aus der identischen Kongruenz
\[(x^p-1)Q(x)-(x^m-1)P(x)\equiv mf(x).\pmod{p}.\]
Hier sind \(P\), \(Q\) und \(f\) ganze Funktionen von \(x\), deren Koeffizienten \(\pmod{p}\) ganz sind; \(m\) ist nicht durch \(p\) teilbar; \(P(t)\equiv0\) ist eine lineare Verbindung der \textsc{Kummer}schen Kongruenzen; \(\frac{1}{x}Q(x)\) ist eine symmetrische Funktion \((m-2)\)ten Grades, und \(f=f_{p-1}\). In meiner Arbeit \emph{\Go{de-F69}{Über den \textsc{Fermat}schen Satz. II}.} (Sitzungsber. 1910) habe ich dafür eine Herleitung gegeben, die aus der Theorie der \textsc{Bernoulli}schen Zahlen nur die Rekursionsformel \((h+1)^n=h^n\) voraussetzt.

In der Arbeit \emph{\Go{de-F71}{Über die \textsc{Bernoulli}schen Zahlen und die \textsc{Euler}schen Polynome}} (Sitzungsber. 1910) habe ich Eigenschaften der Zahlen \(h^n=b_n\) und der Polynome \(R_n(x)\) entwickelt, die eine direkte Herleitung der obigen Resultate gestatten. Sie können dann auf dem in der ersten Arbeit benutzten Wege erhalten werden.

Mit einer unscheinbaren Verallgemeinerung, die aber von großer Tragweite ist, wendet Hr. \textsc{Vandiver} (\emph{\textsc{Crelles} Journal, Bd. 144}) diese Methode an, um die Kongruenz \Go{de-q-F86-0-4}{(4.)} auch für \(m=5\) herzuleiten. So einfach aber sein Grundgedanke ist, so kompliziert sind die Rechnungen, mittels deren er ihn durchgeführt hat. Selbst ein so unerschrockner Rechner wie Hr. \textsc{Dickson} hat die Verantwortung für ihre Richtigkeit nicht übernehmen wollen.

Nun war es mir längst gelungen, die Methode meiner ersten Arbeit weiter zu vereinfachen. Auf demselben Wege konnte ich die neuen Resultate bequem herleiten, auch für größere \(k\), nicht nur für \(k=2\), wie Hr. \textsc{Vandiver}.

Es gelang mir zu zeigen, daß die Kongruenz \Go{de-q-F86-0-4}{(4.)} auch für \(m=11\) und \(17\) gilt, und falls \(p=6n-1\) ist, auch für \(m=7\), \(13\) und \(19\).

Die Bedingung \Go{de-q-F86-0-4}{(4.)} ist nur die bequemste von \(\frac{1}{2}(m-1)\) Bedingungen, die sich in den einfachsten Fällen dahin zusammenfassen lassen, daß \(f(x)\) \(\pmod{p}\) durch \(x^m-1\) teilbar ist, oder daß die Funktion
\[Q_m(x)\equiv\sum\limits_{l}{}_{1}^{m-1}S_{p-2}\left(\frac{l}{m}\right)x^l\pmod{p}\tag{5.}\]
identisch verschwindet, wo
\[S_n(x)=\frac{(x+h)^{n+1}-h^{n+1}}{n+1}\]
die \textsc{Bernoulli}sche Funktion ist. Für \(x=1\) und für die von \(1\) verschiedenen \(m\)ten Einheitswurzeln \(\varrho\) hat jene Funktion die Werte
\[Q_m(1)\equiv-\frac{m^p-m}{p},\qquad Q_m(\varrho)\equiv\frac{-mf(\varrho)}{1-\varrho^p}.\] \NFolio{F86}{655}Auch für kleine zusammengesetzte \(m\) gibt es \(\frac{1}{2}\varphi(m)\) Bedingungen dieser Art. Ich habe sie für alle Werte \(m=2,\penalty300 3,\penalty300 \cdots22,\penalty300 24,\penalty300 26\) entwickelt.

Je größer \(m\) wird, desto mehr Hilfsmittel sind zur Ableitung dieser Bedingungen erforderlich. Ich habe sie nicht vorab im Zusammenhang dargestellt, sondern allmählich, sobald sie erforderlich wurden, entwickelt.

\Head{\SecMark{F86-s1}{§ 1. Hilfssätze}§ 1. \Sperr{Hilfssätze.}}
Aus meiner Arbeit über die \textsc{Bernoulli}schen Zahlen brauche ich folgende Resultate: Aus \Go{de-F86-s8}{§ 8}, S. 827 die Formel
\[(mh+l)^n-h^n=-n\sideset{}{'}\sum\frac{\varrho^{l+1}R_{n-1}(\varrho)}{(\varrho-1)^n}\qquad(l=0,1,\cdots m-1).\]
Der Ausdruck links ist nach Potenzen des Symbols \(h\) zu entwickeln, und dann ist \(h^\lambda\) durch \(b_\lambda\) zu ersetzen. In der Summe rechts durchläuft \(\varrho\) die von \(1\) verschiedenen Wurzeln der Gleichung\FA{q-F86-1-1}
\[\varrho^m=1.\tag{1.}\]
Soll eine Summe über alle \(m\) Wurzeln dieser Gleichung erstreckt werden, so schreibe ich
\[\sum\limits_{\varrho}\varphi(\varrho)=\varphi(1)+\sideset{}{'}\sum\varphi(\varrho).\]
Für \(l=0\) ist
\[\frac{m^n-1}{n}b_n=-\sideset{}{'}\sum\frac{\varrho R_{n-1}(\varrho)}{(\varrho-1)^n}.\]
Aus § 16 brauche ich die Formel \Go{de-q-F86-1-1}{(1.)}
\[x(1-x)^{p-n}R_{n-1}(x)\equiv f_n(x)\pmod{p}.\]
Nunmehr ist\FA{q-F86-1-2}
\[(mh+l)^n-h^n\equiv(-1)^{n+1}n\sideset{}{'}\sum\frac{\varrho^lf_n(\varrho)}{1-\varrho^p},\tag{2.}\]
und für \(l=0\), falls \(m\) nicht durch \(p\) teilbar ist,
\[\frac{m^n-1}{n}b_n\equiv-\sideset{}{'}\sum\frac{f_n(\varrho)}{1-\varrho^p}\qquad(n=1,2,\cdots p-1),\tag{3.}\]
auch für \(n=1\), wo
\[f_1(x)=\sum\limits_{r}{}_{0}^{p-1}x^r=\frac{x^p-1}{x-1}\tag{4.}\] \NFolio{F86}{656}ist, weil
\[\sideset{}{'}\sum\frac{f_1(\varrho)}{1-\varrho^p}=\sideset{}{'}\sum\frac{1}{1-\varrho}=\frac{1}{2}(m-1)=-(m-1)b_1\]
ist. Z. B. ist für \(m=2\), \(\varrho=-1\)\FA{q-F86-1-5}
\[\frac{2^{n+1}-2}{n}b_n\equiv-f_n(-1).\tag{5.}\]
Endlich ist nach \Go{de-q-F86-3-5}{(5.)}, \Go{de-F86-s3}{§ 3}
\[b_{p-1}\equiv1+\frac{(p-1)!}{p}\pmod{p},\]
also\FA{q-F86-1-6}
\[(m^{p-1}-1)b_{p-1}\equiv-\frac{m^{p-1}-1}{p}\pmod{p}\tag{6.}\]
und folglich\FA{q-F86-1-7}
\[\frac{m^{p-1}-1}{p}\equiv-\sideset{}{'}\sum\frac{f(\varrho)}{1-\varrho^p}.\tag{7.}\]

\Head{\SecMark{F86-s2}{§ 2. Die Grundformel}§ 2. \Sperr{Die Grundformel.}}
Sind \(x\) und \(y\) unbestimmte Größen, und ist \(k\) eine durch \(p\) nicht teilbare positive ganze Zahl, so setze ich\FA{q-F86-2-1}
\[F(x,y)=\sum\limits_{n}{}_{1}^{p-2}\binom{p-2}{n-1}k^{p-n-1}f_{p-n}(x)f_n(y).\tag{1.}\]
Die veränderlichen Zahlen \(r\) und \(s\) durchlaufen, wenn nicht ausdrücklich anders verfügt wird, die Werte von \(0\) bis \(p-1\). Dann ist
\[\begin{aligned}F(x,y)+f_1(x)f(y)&=\sum\limits_{n}{}_{1}^{p-1}\binom{p-2}{n-1}k^{p-n-1}f_{p-n}(x)f_n(y)\\&=\sum\limits_{n}\sum\limits_{r,s}\binom{p-2}{n-1}k^{p-n-1}r^{p-n-1}x^rs^{n-1}y^s,\end{aligned}\]
also
\[F(x,y)+f_1(x)f(y)=\sum\limits_{r,s}(kr+s)^{p-2}x^ry^s.\tag{2.}\]
Nun erhält man, indem man \(r\) durch \(r+1\) ersetzt,
\[\begin{aligned}\sum\limits_{r}{}_{0}^{p-1}(kr+s)^{p-2}x^r&=\sum\limits_{r}{}_{-1}^{p-2}(kr+k+s)^{p-2}x^{r+1}\\&\equiv\sum\limits_{r}{}_{0}^{p-1}(kr+k+s)^{p-2}x^{r+1}-(x^p-1)s^{p-2},\end{aligned}\] \NFolio{F86}{657}und indem man \(s\) durch \(s-k\) ersetzt,
\[\begin{aligned} &\sideset{}{_0^{p-1}}\sum\limits_{s} (kr+k+s)^{p-2} y^{s+k} = \sideset{}{_k^{k+p-1}}\sum\limits_{s} (kr+s)^{p-2} y^s \\ &\equiv \sideset{}{_0^{p-1}}\sum\limits_{s} (kr+s)^{p-2} y^s + (y^p-1) \sideset{}{_0^{k-1}}\sum\limits_{l} (kr+l)^{p-2} y^l, \end{aligned}\]
d. h. die Koeffizienten der entsprechenden Potenzen der Unbestimmten sind \(\pmod{p}\) kongruent.

Daher ist
\[\begin{aligned} &y^k \sum\limits_{r,s} (kr+s)^{p-2} x^r y^s \equiv \sum\limits_{r,s} (kr+k+s) x^{r+1} y^{s+k} - (x^p-1) \sum\limits_{s} s^{p-2} y^{s+k} \\ &\equiv x \sum\limits_{r,s} (kr+s)^{p-2} x^r y^s + x(y^p-1) \sum\limits_{r,l} (kr+l)^{p-2} x^r y^l - (x^p-1) y^k f(y). \end{aligned}\text{\Sic{f707}}\]
Setzt man also für \(l = 0,\penalty300  1,\penalty300  \cdots k-1\)\FA{q-F86-2-3}
\[h_l^{(k)}(x) = h_l(x) = \sum\limits_{r} (kr+l)^{p-2} x^r, \quad h_0(x) = k^{p-2} f(x), \tag{3.}\]
so ist
\[(y^k-x)\bigl(F(x,y)+f_1(x)f(y)\bigr) + (x-1) y^k f_1(x) f(y) \equiv x(y^p-1) \sum\limits_{l} h_l(x) y\text{\Sic{f708}}\]
oder\FA{q-F86-2-4}
\[(y^k-x) F(x,y) + (y^k-1) x f_1(x) f(y) = x(y^p-1) \sideset{}{_0^{k-1}}\sum\limits_{l} h_l(x) y^l. \tag{4.}\]

In dieser identischen Kongruenz setze ich für die Unbestimmte \(y\) eine von 1 verschiedene \(m\)te Einheitswurzel \(\varrho\). Ist \(m\) nicht durch \(p\) teilbar, so ist \(1-\varrho^p\) relativ prim zu \(p\). Mithin ergibt sich\FA{q-F86-2-5}
\[(x-\varrho^k) \frac{F(x,\varrho)}{1-\varrho^p} + \frac{1-\varrho^k}{1-\varrho^p} f(\varrho) x f_1(x) \equiv x \sideset{}{_0^{k-1}}\sum\limits_{l} h_l(x) \varrho^l. \tag{5.}\]
Setzt man\FA{q-F86-2-6}
\[F_{m,k}(x) = - \sideset{}{'}\sum \frac{F(x,\varrho)}{1-\varrho^p}, \tag{6.}\]
so ist nach \Go{de-q-F86-2-3}{(3.)}, § 2\Sic{f709}
\[F_{m,k}(x) \equiv \sideset{}{_1^{p-2}}\sum\limits_{n} \binom{p-2}{n-1} k^{p-n-1} \frac{1}{n} (m^n-1) b_n f_{p-n}(x),\]
also\FA{q-F86-2-7}
\[F_{m,k}(x) \equiv - \sideset{}{_1^{p-2}}\sum\limits_{n} k^{p-n-1} (m^n-1) (-1)^n b_n f_{p-n}(x). \tag{7.}\]
Ferner sei
\[G_m^{(k)}(x) = G(x) = x \frac{x^m-1}{x-1} \sideset{}{'}\sum \frac{f(\varrho)}{1-\varrho^p} \frac{1-\varrho^k}{x-\varrho^k}, \tag{8.}\]
also \(\frac{1}{x} G(x)\) eine ganze Funktion \((m-2)\)ten Grades, und für \(k = 1\)
\[G_m^{(1)}(x) = Q_m(x) = Q(x) = x \frac{x^m-1}{x-1} \sideset{}{'}\sum \frac{f(\varrho)}{1-\varrho^p} \frac{1-\varrho}{x-\varrho}. \tag{9.}\] \NFolio{F86}{658}Dann ist\FA{q-F86-2-10}
\[Q_m(\varrho) = -m \frac{f(\varrho)}{1-\varrho^p}, \tag{10.}\]
und weil
\[Q(1) + \sideset{}{'}\sum Q(\varrho) = \sum\limits_{\varrho} Q(\varrho) = 0\]
ist, nach \Go{de-q-F86-1-7}{(7.)}, \Go{de-F86-s1}{§ 1}\FA{q-F86-2-11}
\[Q(1) = m \sideset{}{'}\sum \frac{f(\varrho)}{1-\varrho^p} \equiv - \frac{m^p-m}{p}. \tag{11.}\]
Ferner ist
\[m G(x) = -x \frac{x^m-1}{x-1} \sum\limits_{\varrho} Q(\varrho) \left( \frac{1-\varrho^k}{x-\varrho^k} - 1 \right)\]
und folglich\FA{q-F86-2-12}
\[m G_m^{(k)}(x) = x(x^m-1) \sum\limits_{\varrho} \frac{Q_m(\varrho)}{x-\varrho^k}. \tag{12.}\]
Setzt man endlich
\[H_{m,k}(x) = x(x^m-1) \sideset{}{_0^{k-1}}\sum\limits_{l} \sideset{}{'}\sum \frac{h_l(x) \varrho^l}{x-\varrho^k},\]
so folgt aus der Formel \Go{de-q-F86-2-5}{(5.)} die Kongruenz
\[(x^p-1) G_m^{(k)} - (x^m-1) F_{m,k} \equiv H_{m,k}.\]

Setzt man in \Go{de-q-F86-2-5}{(5.)} \(m = k\), so wird \(\varrho^k = 1\), und man erhält
\[(x-1) \frac{F(x,\varrho)}{1-\varrho^p} = x \sideset{}{_0^{k-1}}\sum\limits_{l} h_l(x) \varrho^l,\]
und wenn man nach \(\varrho\) summiert nach \Go{de-q-F86-2-6}{(6.)}\FA{q-F86-2-13}
\[F_{k,k}(x) \equiv - \frac{x f(x)}{x-1} + \frac{x}{x-1} \sideset{}{_0^{k-1}}\sum\limits_{l} h_l^{(k)}(x). \tag{13.}\]
Setzt man nun\FA{q-F86-2-14}
\[H_m^{(k)}(x) = x(x^m-1) \sideset{}{_0^{k-1}}\sum\limits_{l} \sum\limits_{\varrho} \frac{h_l^{(k)}(x) \varrho^l}{x-\varrho^k}, \tag{14.}\]
so ist
\[H_m^{(k)} = H_{m,k} + \frac{x(x^m-1)}{x-1} \sum h_l \equiv H_{m,k} + (x^m-1) \left( \frac{xf}{x-1} + F_{k,k} \right).\]
Daher ist\FA{q-F86-2-15}
\[(x^p-1) G_m^{(k)}(x) - (x^m-1) F_{m:k}(x) \equiv H_m^{(k)}(x), \tag{15.}\]
falls man
\[F_{m:k} = F_{m,k} - F_{k,k} - \frac{xf}{x-1}\] \NFolio{F86}{659}setzt. Nach \Go{de-q-F86-2-7}{(7.)} ist folglich\FA{q-F86-2-16}
\[-F_{m:k}(x) = \frac{x f(x)}{x-1} + \sideset{}{_1^{p-2}}\sum\limits_{n} \left( \left( \frac{m}{k} \right)^n - 1 \right) (-1)^n b_n f_{p-n}(x), \tag{16.}\]
hängt also, wie schon durch die Wahl der Bezeichnung angedeutet ist, nur von dem Verhältnis \(m:k\) ab.

Die Grundformel \Go{de-q-F86-2-15}{(15.)} bildet das Fundament der folgenden Entwicklung. Ihre Wichtigkeit beruht auf den drei Eigenschaften: 1. \(F(x)\) ist eine lineare Verbindung der linken Seiten der \textsc{Kummer}schen Kongruenzen, \(f(x)\) und
\[b_n f_{p-n}(x). \qquad (n = 2, 4, \cdots p-3) \tag{17.}\]
2. \(\frac{1}{x} G(x)\) ist eine (symmetrische) ganze Funktion vom Grade \(m-2\). 3. Die \(k\) Funktionen \(h_l(x)\), aus denen \(H\) zusammengesetzt ist, sind von \(m\) unabhängig. In allen diesen Funktionen sind die Koeffizienten \emph{ganz} \(\pmod{p}\).

Daß die oben benutzte Funktion \(\frac{f(x)}{x-1}\) ganz ist, folgt aus \(f(1) \equiv 0\). Der Quotient läßt sich auch leicht als ganze Funktion darstellen, weil
\[f(x) \equiv \sideset{}{_1^{p-1}}\sum\limits_{n} \frac{x^n}{n} \equiv \frac{x^p+(1-x)^p-1}{p} \equiv \sum \frac{(1-x)^n}{n}\text{\Sic{f710}} \tag{18.}\]
ist. Eine andere Darstellung liefert die Formel (\textsc{Fermat} II, \Go{de-q-F86-3-12}{(12.)}, \Go{de-F86-s3}{§ 3})\FA{q-F86-2-19}
\[\frac{x f(x)}{x-1} \equiv \sideset{}{_0^{p-2}}\sum\limits_{n} (-1)^n b_n f_{p-n}(x), \tag{19.}\]
wo der allgemeinen Definition entsprechend
\[f_p(x) = (x-1)^{p-1} - 1 \equiv f_1(x) - 1\]
ist. Bezeichnet man nämlich die Summe mit \(T\), so ist
\[T = \sideset{}{_0^{p-2}}\sum\limits_{n} \sideset{}{_0^{p-1}}\sum\limits_{r} \binom{p-1}{n} h^n r^{p-n-1} x^r = \sideset{}{_0^{p-1}}\sum\limits_{r} \bigl((h+r)^{p-1} - h^{p-1}\bigr) x^r.\]
Das dem Werte \(r = 0\) entsprechende Glied verschwindet. Für \(r = p\) ist
\[(h+p)^{p-1} - h^{p-1} \equiv 0,\]
weil sich in der Entwicklung \(h^{p-1}\) aufhebt und die übrigen Glieder \(p\) im Zähler, aber nicht im Nenner enthalten. Daher ist
\[T \equiv \sideset{}{_1^{p}}\sum\limits_{r} \bigl((h+r)^{p-1} - h^{p-1}\bigr) x^r = \sideset{}{_0^{p-1}}\sum\limits_{r} \bigl((h+r+1)^{p-1} - h^{p-1}\bigr) x^{r+1}.\]
Nun ist aber
\[\varphi(h+1) = \varphi(h) + \varphi'(0), \; (h+1+r)^{p-1} \equiv (h+r)^{p-1} - r^{p-2}\]
und mithin \(T \equiv xT - xf\).

\NFolio{F86}{660}Mittels \Go{de-q-F86-2-19}{(19.)} ergibt sich aus \Go{de-q-F86-2-7}{(7.)} und \Go{de-q-F86-2-13}{(13.)}
\[\frac{x f(x)}{x-1} + F_{k,k}(x) \equiv \frac{x}{x-1} \sideset{}{_0^{k-1}}\sum\limits_{l} h_l^{(k)}(x) \equiv \sideset{}{_0^{p-2}}\sum\limits_{n} (-k)^{-n} b_n f_{p-n}(x) \tag{20.}\]
und aus \Go{de-q-F86-2-16}{(16.)}\FA{q-F86-2-21}
\[F_{m:k}(x) \equiv - \sideset{}{_0^{p-2}}\sum\limits_{n} \left( - \frac{m}{k} \right)^n b_n f_{p-n}(x). \tag{21.}\]

\emph{Anmerkung}: Auf demselben Wege ergibt sich die Formel:
\[\sideset{}{_0^{m-1}}\sum\limits_{n} \binom{m}{n} b_n f_{m-n+1}(x) \equiv \frac{x m f_m(x)}{1-x} \tag{22.}\]
oder
\[\sideset{}{_0^{m-1}}\sum\limits_{m} \binom{m}{n} (-h)^n f_{m-n+1}(x) \equiv \frac{m f_m(x)}{1-x}.\text{\Sic{f711}}\]
Hr. \textsc{Mirimanoff} leitet (\emph{\textsc{Crelles} Journal Bd. 128, S. 66}) daraus durch Multiplikation mit \(1-x^p = (1-x) f_1(x)\) und Anwendung der Operation \(D_{l(x)}^{p-m-1}\) die Relationen
\[(1-x^p) \sideset{}{_0^{m-1}}\sum\limits_{n} \binom{m}{n} (-1)^n b_n f_{p-n}(x) \equiv m \sideset{}{_1^{p-m}}\sum\limits_{n} \binom{p-m-1}{n-1} f_n(x) f_{p-n}(x)\]
ab, mittels deren er die \textsc{Kummer}schen Kongruenzen in
\[f_n(t) f_{p-n}(t) \equiv 0 \qquad (n = 1, 2, \cdots p-1) \tag{23.}\]
transformiert. Aus \Go{de-q-F86-2-1}{(1.)} und \Go{de-q-F86-2-4}{(4.)} folgt daher (vgl. \Go{de-F86-s7}{§ 7})\FA{q-F86-2-24}
\[\sideset{}{_0^{k-1}}\sum\limits_{l} t^l h_l^{(k)}(t) \equiv 0 \tag{24.}\]

\Head{\SecMark{F86-s3}{§ 3. k = 1, m = 2, 3}§ 3. \(k = 1,\penalty300  \quad m = 2,\penalty300  3\).}
Für die Zahlen \Go{de-q-F86-3-1}{(1.)} der Einleitung ist \(F(t) \equiv 0\). Von diesen 6 Zahlen\FA{q-F86-3-1}
\[t, \quad \frac{1}{t}, \quad 1-t, \quad \frac{1}{1-t}, \quad \frac{t-1}{t}, \quad \frac{t}{t-1} \tag{1.}\]
ist nach der Voraussetzung keine \(\equiv 0\), und weil \(a+b+c \equiv 0\) ist, auch keine \(\equiv 1\). Sind sie alle verschieden, so ist auch keine \(\equiv -1\). Sind sie nicht verschieden, so sind sie entweder paarweise kongruent\FA{q-F86-3-2}
\[t \equiv 2, \quad \frac{1}{2}, \quad -1, \tag{2.}\] \NFolio{F86}{661}oder falls \(p = 6n+1\) ist, zu je dreien kongruent den beiden Wurzeln der Kongruenz\FA{q-F86-3-3}
\[z^2 - z + 1 \equiv 0, \tag{3.}\]
die ich im folgenden stets mit \(z\) und \(z^{-1} \equiv 1 - z\) bezeichne.

Ist nun zuerst \(k = 1\), so ist
\[H(x) = x(x^m - 1) f(x) \sum\limits_{\varrho} \frac{1}{x - \varrho} = m x^m f(x).\]

Setzt man also
\[F_m(x) + m f(x) = P_m(x),\]
so erhält man die in der Einleitung erwähnte Formel\FA{q-F86-3-4}
\[(x^p - 1) Q_m(x) - (x^m - 1) P_m(x) \equiv m f(x), \tag{4.}\]
aus der sich\FA{q-F86-3-5}
\[G^{(1)}_m(t) \equiv 0 \tag{5.}\]
ergibt. Die Funktion \(\frac{1}{x} Q(x)\) verschwindet also für mindestens zwei verschiedene Werte \(t\). Da sie nur vom \((m-2)\)ten Grade ist, so muß sie für \(m = 2\) und \(3\) identisch verschwinden. (\textsc{Mirimanoff}.) Demnach ist \(Q(1) \equiv 0\) oder nach \Go{de-q-F86-2-11}{(11.)}, \Go{de-F86-s2}{§ 2}\FA{q-F86-3-6}
\[2^{p-1} \equiv 1, \quad 3^{p-1} \equiv 1 \pmod{p^2}. \tag{6.}\]

Nach \Go{de-q-F86-3-4}{(4.)} ist daher \(2f(x) \equiv -(x^2 - 1) P_2(x)\) und mithin\FA{q-F86-3-7}
\[f(-1) = f_{p-1}(-1) \equiv 0. \tag{7.}\]

Da ferner\FA{q-F86-3-8}
\[f_n(x) \equiv (-1)^{n-1} x^p f_n\left(\frac{1}{x}\right), \quad f(x) \equiv -x^p f\left(\frac{1}{x}\right) \tag{8.}\]
ist, so ist für ein gerades \(n\) auch \(f_{p-n}(-1) \equiv 0\) (vgl. \Go{de-q-F86-1-5}{(5.)}, \Go{de-F86-s1}{§ 1}). Demnach genügt auch \(t \equiv -1\) den \textsc{Kummer}schen Kongruenzen und allen, die aus ihnen abgeleitet sind, und ist, außer in dem Falle \Go{de-q-F86-3-2}{(2.)}, von den andern bekannten Wurzeln verschieden.

\emph{Anmerkung:} Der Fall \Go{de-q-F86-3-2}{(2.)} kann nur eintreten, wenn\FA{q-F86-3-9}
\[2^{p-1} \equiv 1 \pmod{p^4} \tag{9.}\]
ist. Wie Hr. \textsc{Vandiver}, \emph{American Transactions}, vol. 15, S. 202 gefunden hat, ergibt sich dies unmittelbar aus den Kongruenzen\FA{q-F86-3-10}
\[a^p \equiv a, \quad b^p \equiv b, \quad c^p \equiv c, \quad a + b + c \equiv 0 \pmod{p^3}. \tag{10.}\]

\NFolio{F86}{662}Die nämliche Bedingung erhält man aus der Voraussetzung \(t^2 + 1 \equiv 0\) (vgl. \Go{de-q-F86-7-7}{(7.)}, \Go{de-F86-s7}{§ 7}). Aus der Annahme \Go{de-q-F86-3-3}{(3.)} läßt sich keine Folgerung dieser Art ziehen. Ist aber \(t^2 + t + 1 \equiv 0\), so muß
\[3^{p-1} \equiv 1 \pmod{p^4} \tag{11.}\]
sein. Denn ist
\[a^2 + b^2 \equiv ab, \quad a^3 \equiv -b^3 \pmod{p},\]
so ist nach \Go{de-q-F86-3-10}{(10.)}
\[\begin{gathered} a^{3p} \equiv -b^{3p} \pmod{p^2}, \quad a^3 \equiv -b^3 \pmod{p^2}, \quad a^{3p} \equiv -b^{3p} \pmod{p^3}, \\ a^3 + b^3 \equiv 0 \pmod{p^3}, \quad a^{3p} + b^{3p} \equiv 0 \pmod{p^4}, \end{gathered}\]
und wenn man durch \(a + b\) bz. \(a^p + b^p\) dividiert,
\[a^2 + b^2 \equiv ab \pmod{p^3}, \quad a^{2p} + b^{2p} \equiv a^p b^p \pmod{p^4}.\]
Aus
\[a + b \equiv -c \pmod{p^3}, \quad a^p + b^p = -c^p\]
folgt daher
\[c^2 \equiv 3ab \pmod{p^3}, \quad c^{2p} \equiv 3a^p b^p \pmod{p^4}\]
und aus der ersten dieser beiden Kongruenzen
\[c^{2p} \equiv 3^p a^p b^p \pmod{p^4}.\]

Die Kongruenzen \Go{de-q-F86-3-10}{(10.)} erhält Hr. \textsc{Vandiver} aus dem Satze des Hrn. \textsc{Furtwängler}: Für jeden Divisor \(r\) von \(abc\) ist\FA{q-F86-3-12}
\[r^{p-1} \equiv 1 \pmod{p^2}. \tag{12.}\]
Man kann sie aber nach \textsc{Sophie Germain} auch ganz elementar ableiten: Nach den Formeln
\[a = -uu_1, \quad b = -vv_1, \quad c = -ww_1, \tag{13.}\]
\[\FA{q-F86-3-14}\mathopen{}b + c = u^p, \quad c + a = v^p, \quad a + b = w^p, \tag{14.}\]
\[\FA{q-F86-3-15}\mathopen{}\frac{b^p + c^p}{b + c} = u_1^p, \quad \frac{c^p + a^p}{c + a} = v_1^p, \quad \frac{a^p + b^p}{a + b} = w_1^p \tag{15.}\]
ist für einen Primfaktor \(r\) von \(w_1\)
\[a^p + b^p \equiv 0, \quad \text{aber nicht} \quad a + b \equiv 0 \pmod{r},\]
weil \(w\) und \(w_1\) teilerfremd sind. Da aber
\[a \equiv v^p, \quad b \equiv u^p \pmod{r}\]
ist, so ist
\[\left(-\frac{u}{v}\right)^{p^2} \equiv 1, \quad \text{aber nicht} \quad \left(-\frac{u}{v}\right)^p \equiv 1 \pmod{r}.\]
Daher gehört \(-\frac{u}{v} \pmod{r}\) zum Exponenten \(p^2\), und folglich ist
\[r \equiv 1 \pmod{p^2} \tag{16.}\] \NFolio{F86}{663}für jeden Primfaktor \(r\) von \(w_1\) oder \(u_1\) oder \(v_1\), und mithin ist, da \(u_1,\penalty300  v_1,\penalty300  w_1\) positiv sind, auch
\[u_1 \equiv v_1 \equiv w_1 \equiv 1 \pmod{p^2}, \tag{17.}\]
demnach
\[w_1^p \equiv 1 \pmod{p^3}, \quad a^p + b^p \equiv a + b \pmod{p^3}.\]
Kombiniert man diese Kongruenz mit den analogen für \(a, c\) und \(b, c\), so erhält man die Formeln \Go{de-q-F86-3-10}{(10.)}.

Für die Primfaktoren \(r\) von \(uvw\) scheint sich die Kongruenz \Go{de-q-F86-3-12}{(12.)} nicht elementar beweisen zu lassen. Aus \(a + (b + c) \equiv 0\) oder
\[u_1 \equiv u^{p-1}, \quad v_1 \equiv v^{p-1}, \quad w_1 \equiv w^{p-1} \pmod{p^3} \tag{18.}\]
folgt nur
\[u^{p-1} \equiv v^{p-1} \equiv w^{p-1} \equiv 1 \pmod{p^2}. \tag{19.}\]

Ich benutze diese Gelegenheit, auch für das Hauptergebnis des Hrn. \textsc{Wendt} (\emph{\textsc{Crelles} Journal Bd. 113, S. 346, VI}) eine einfache Herleitung mitzuteilen. Ist \(w\) durch \(r\) teilbar, so ist nach \Go{de-q-F86-3-14}{(14.)} \(b \equiv -a \pmod{r}\) und nach \Go{de-q-F86-3-15}{(15.)} \(v_1^p \equiv a^{p-1}\) und \(w_1^p = a^{p-1} - a^{p-2}b + \cdots + b^{p-1} \equiv pa^{p-1}\), also
\[w_1^p \equiv p v_1^p \pmod{r}. \tag{20.}\]
Ist die Primzahl \(r\) von der Form \(r = mp + 1\), so ist demnach
\[w_1^{r-1} \equiv p^m v_1^{r-1}\]
und folglich\FA{q-F86-3-21}
\[p^m \equiv 1, \quad m^m \equiv 1 \pmod{r}. \tag{21.}\]
Für den Beweis des Satzes von \textsc{Legendre} und seine Verallgemeinerungen leisten die Kongruenzen \Go{de-q-F86-3-12}{(12.)} und \Go{de-q-F86-3-21}{(21.)} dasselbe.

\Head{\SecMark{F86-s4}{§ 4. k = 2, m = 5}§ 4. \(k = 2, \quad m = 5\).}
Die Funktion \(G^{(k)}_m\) bleibt ungeändert, wenn \(k\) durch \(k' \equiv k \pmod{m}\) ersetzt wird. Nach \Go{de-q-F86-2-10}{(10.)}, \Go{de-F86-s2}{§ 2} und \Go{de-q-F86-3-8}{(8.)}, \Go{de-F86-s3}{§ 3} ist \(Q(\varrho) = Q(\varrho^{-1})\). Da \(\varrho^{-1}\) zugleich mit \(\varrho\) die \(m\)ten Einheitswurzeln durchläuft, so folgt aus \Go{de-q-F86-2-12}{(12)}, \Go{de-F86-s2}{§ 2}\FA{q-F86-4-1}
\[G^{(m-k)}_m(x) = G^{(k)}_m(x). \tag{1.}\]
Ersetzt man in jener Formel zugleich \(x\) durch \(x^{-1}\), so erhält man\FA{q-F86-4-2}
\[G(x) = x^m G\left(\frac{1}{x}\right). \tag{2.}\]
Ist also \(G(1) \equiv 0\), so ist auch \(G'(1) \equiv 0\). Ist \(m\) ungerade, so ist \(G(-1) \equiv 0\), und ist für ein gerades \(m\) \(G(-1) \equiv 0\), so ist auch \(G'(-1) \equiv 0\).

\NFolio{F86}{664}Daher ist in der Funktion
\[Q(x) = a_1 x + a_2 x^2 + \cdots + a_{m-2} x^{m-2} + a_{m-1} x^{m-1} = \sum\limits_{\mu}{}_{1}^{m-1} a_\mu x^\mu \tag{3}\]
\(a_\mu = a_{m-\mu}\). Setzt man also \(a_0 = 0\) und \(a_\lambda = a_\mu\), wenn \(\lambda \equiv \mu \pmod{m}\) ist, so gilt diese Gleichung auch, wenn \(\lambda \equiv -\mu\) ist. Nun ist nach \Go{de-q-F86-2-12}{(12.)}, \Go{de-F86-s2}{§ 2}
\[m G^{(k)}(x) = \sum\limits_{\varrho} (a_1 \varrho + a_2 \varrho^2 + \cdots + a_{m-1} \varrho^{m-1})(\varrho^{-k} x + \varrho^{-2k} x^2 + \cdots + x^m).\]

Führt man die Multiplikation aus, so ist
\[a_\lambda x^\mu \sum\limits_{\varrho} \varrho^\lambda \varrho^{-k\mu} = 0,\]
außer wenn \(\lambda \equiv k\mu \pmod{m}\) ist. Daher ist\FA{q-F86-4-4}
\[G^{(k)}(x) = a_k x + a_{2k} x^2 + \cdots + a_{(m-2)k} x^{m-2} + a_{(m-1)k} x^{m-1}. \tag{4.}\]
Sind also \(k\) und \(m\) teilerfremd, so ist\FA{q-F86-4-5}
\[G^{(k)}(1) = Q(1). \tag{5.}\]

Ist \(m = 2q + 1\) eine Primzahl, so folgt aus \Go{de-q-F86-4-4}{(4.)}
\[G^{(1)} + G^{(2)} + \cdots + G^{(m-1)} = (a_1 + \cdots + a_{m-1}) x \frac{x^{m-1} - 1}{x - 1}\]
oder nach \Go{de-q-F86-4-1}{(1.)}\FA{q-F86-4-6}
\[G^{(1)} + G^{(2)} + \cdots + G^{(q)} = \frac{1}{2} Q(1) x \frac{x^{m-1} - 1}{x - 1}. \tag{6.}\]
Diese wichtige Relation kann man auch direkt aus \Go{de-q-F86-2-12}{(12.)} \Go{de-F86-s2}{§ 2} erhalten.

Nach Formel \Go{de-q-F86-2-13}{(13.)}, \Go{de-F86-s2}{§ 2} ist für \(x = t\), weil \(h_0 \equiv 0\) ist,\FA{q-F86-4-7}
\[h_1 + h_2 + \cdots + h_{k-1} \equiv 0. \tag{7.}\]

Ist nun \(k = 2\), so ist demnach \(h_1 \equiv 0\) und folglich \(H(t) \equiv 0\) und nach \Go{de-q-F86-2-15}{(15.)}, \Go{de-F86-s2}{§ 2}\FA{q-F86-4-8}
\[G^{(2)}_m(t) \equiv 0. \tag{8.}\]

Ist jetzt \(m = 5\), so ist nach \Go{de-q-F86-4-6}{(6.)} \(Q(1)(t^4 - 1) \equiv 0\) und folglich \(Q(1) \equiv 0\), d. h.
\[5^{p-1} \equiv 1 \pmod{p^2}. \tag{9.}\]
Denn es kann nicht \(t^4 \equiv 1\) sein für die 6 verschiedenen Werte \Go{de-q-F86-3-1}{(1.)}, \Go{de-F86-s3}{§ 3}, auch nicht für \(t = z\), weil die beiden Kongruenzen \(x^4 \equiv 1\) und \(x^3 \equiv -1\) nur die Wurzel \(x \equiv -1\) gemeinsam haben; endlich auch nicht für \(t \equiv 2\), falls \(p > 5\) ist. Ferner ist identisch
\[Q_5(x) \equiv 0, \tag{10.}\] \NFolio{F86}{665}weil diese Funktion vierten Grades für \(x = 0,\penalty300  1,\penalty300  1,\penalty300  -1\) und noch für mindestens zwei Werte \(t\) verschwindet.

Die Kongruenz
\[h_1^{(2)}(t) = \sum\limits_{r}{}_{0}^{p-1} (2r+1)^{p-2} t^r \equiv 0 \tag{11.}\]
ist eine neue, von Hrn. \textsc{Vandiver} entdeckte Kombination der \textsc{Kummer}schen Kongruenzen, die er direkt abgeleitet hat. Nimmt man darin je zwei Glieder zusammen, die den Werten \(r\) und \(p-1-r\) entsprechen, so erhält man \(\sum\limits_{r}{}_{0}^{q-1} (2r+1)^{p-2}(t^r - t^{-r}) \equiv 0\), wo \(p = 2q+1\) ist, oder \(\sum\limits_{r}{}_{1}^{q} (2r-1)^{p-2}(t^{r-1} - t^{-r+1}) \equiv 0\), und wenn man \(2r-1 = p-2s\) setzt, \(\sum\limits_{s}{}_{1}^{q} s^{p-2} t^s \equiv \sum s^{p-2} t^{-s}\). Nimmt man aber in der Kongruenz \(f(t) \equiv 0\) je zwei Glieder zusammen, die den Werten \(r\) und \(p-r\) entsprechen, so findet man \(\sum s^{p-2} t^s \equiv t \sum s^{p-2} t^{-s}\). So erhält man die neue Kongruenz in der Form, worin sie Hr. \textsc{Vandiver} gegeben hat,
\[\sum\limits_{r}{}_{1}^{q} \frac{t^r}{r} \equiv 0, \qquad \sum\limits_{r}{}_{1}^{q} \frac{t^r}{2r-1} \equiv 0. \tag{12.}\]

\Head{\SecMark{F86-s5}{§ 5. k = 3, m = 7}§ 5. \(k = 3, \quad m = 7.\)}
Setzt man in der Formel \Go{de-q-F86-2-5}{(5.)}, \Go{de-F86-s2}{§ 2} \(m = 2\), \(\varrho = -1\), so erhält man nach \Go{de-q-F86-3-7}{(7.)}, \Go{de-F86-s3}{§ 3}
\[(x - (-1)^k)\, F_{2,k}(x) \equiv -x \sum (-1)^l h_k(x)\text{\Sic{f712}}\]
und folglich für \(x = t\)\FA{q-F86-5-1}
\[T_{0,2} = h_2 + h_4 + h_6 + \cdots \equiv 0, \quad T_{1,2} \equiv h_1 + h_3 + h_5 + \cdots \equiv 0. \tag{1.}\]
Dies sind aber nicht, wie die Relation \Go{de-q-F86-4-7}{(7.)}, \Go{de-F86-s4}{§ 4}, unmittelbar lineare Verbindungen der \textsc{Kummer}schen Kongruenzen, sondern folgen daraus erst, wenn \(f(-1) \equiv 0\) ist. Ist \(k = 3\), so ist \(h_1 \equiv h_2 \equiv 0\), also \(H(t) \equiv 0\) und mithin\FA{q-F86-5-2}
\[G_m^{(3)}(t) \equiv 0. \tag{2.}\]
Ist also \(m = 7\), so ist nach \Go{de-q-F86-4-6}{(6.)}, \Go{de-F86-s4}{§ 4} \(Q(1)(t^6 - 1) \equiv 0\). Nun verschwindet \(t^6 - 1\) für \(t = \pm 1\), kann also nicht noch für 6 voneinander und von \(t = \pm 1\) verschiedene Werte \(\equiv 0\) sein, auch nicht für \(t = 2\), falls \(p > 7\) ist. Der Fall \(t = z\) kann nur eintreten, wenn \(p = 6n+1\) ist. Ist also \(p = 6n-1\), so ist \(G(1) \equiv 0\) oder
\[7^{p-1} \equiv 1 \pmod{p^2} \qquad (p = 6n-1). \tag{3.}\] \NFolio{F86}{666}Ist \(p = 6n+1\), so ist nicht ausgeschlossen, daß \(Q(1) \equiv 0\) ist. Ob dies aber notwendig ist, läßt sich mit den hier entwickelten Hilfsmitteln nicht entscheiden.

Ist umgekehrt \(Q(1) \equiv 0\), so ist
\[Q(x) \equiv ax(x-1)^2(x+1)(x^2 - cx + 1).\]
Ist nicht \(a \equiv 0\), so kann \(c\) nur \(1\) oder \(\frac{5}{2}\) sein. Aus
\[Q \equiv a(x - (c+1)x^2 + cx^3 + cx^4 - (c+1)x^5 + x^6)\]
folgt nach \Go{de-q-F86-4-4}{(4.)}, \Go{de-F86-s4}{§ 4}
\[\begin{aligned} G^{(2)} &= a(-(c+1)x + cx^2 + x^3 + x^4 + cx^5 - (c+1)x^6) \\ &= -ax(x-1)^2(x+1)((c+1)x^2 + x + c + 1). \end{aligned}\]
Da aber \(G\) nach \Go{de-q-F86-4-2}{(2.)}, \Go{de-q-F86-4-5}{(5.)} und \Go{de-q-F86-4-8}{(8.)}, \Go{de-F86-s4}{§ 4} für dieselben Werte verschwindet wie \(Q\), so kann es sich von \(Q\) nur um einen konstanten Faktor unterscheiden. Durch Koeffizientenvergleichung findet man \(c^2 + c + 1 \equiv 0\). Dieser Bedingung genügt aber weder \(c = 1\) noch \(c = \frac{5}{2}\), falls \(p > 13\) ist. Daher ist \(a \equiv 0\) und identisch \(Q_7(x) \equiv 0\).

Ist aber \(G(1)\) von Null verschieden, so kann nur \(t = z\) sein; es ist also \(G^{(k)}(z) \equiv 0\). Da
\[G^{(k)}(z) = a_k(z + z^6) + a_{2k}(z^2 + z^5) + a_{3k}(z^3 + z^4)\]
und
\[z + z^6 \equiv z + 1, \quad z^2 + z^5 \equiv 0, \quad z^3 + z^4 \equiv -1 - z\]
ist, so ist demnach \(a_k \equiv a_{3k}\), also \(a_1 \equiv a_2 \equiv a_3\) und folglich\FA{q-F86-5-4}
\[G_7^{(k)}(x) = Q_7(x) = \frac{1}{6}\, Q(1)\, x\, \frac{x^6 - 1}{x - 1}, \tag{4.}\]
und diese Formel gilt auch, wenn \(Q(1) \equiv 0\) ist.

\Head{\SecMark{F86-s6}{§ 6. m = 4, 6, 8, 9, 10, 12}§ 6. \(m = 4,\penalty300  6,\penalty300  8,\penalty300  9,\penalty300  10,\penalty300  12.\)}
Die Funktion \(Q_m(x)\) verschwindet identisch für \(m = 2,\penalty300  3,\penalty300  5\) und, wie ich gleich zeigen werde, auch für andere Werte von \(m\). Ist dies der Fall, so ist \(mf(x) \equiv -(x^m - 1) P_m(x)\) durch \(x^m - 1\) teilbar, und weil
\[(x-1)^p Q_{mn} - (x^{mn} - 1) P_{mn} \equiv mnf\]
ist, so ist \(Q_{mn}(x)\) durch \(\frac{x^m - 1}{x - 1}\) teilbar.

\NFolio{F86}{667}Demnach ist \(f(x)\) durch \(x^2 - 1\), \(x^3 - 1\), \(x^5 - 1\) teilbar, \(Q_{3n}(x)\) durch \(x^2 + x + 1\), \(Q_{5n}(x)\) durch \(\frac{x^5 - 1}{x - 1}\). Nach \Go{de-q-F86-2-11}{(11.)}, \Go{de-F86-s2}{§ 2} ist \(Q_m(1) \equiv 0\), wenn \(m\) durch keine von \(2\), \(3\) und \(5\) verschiedene Primzahl teilbar ist. Die Funktion \(Q_4(x)\) verschwindet daher identisch, weil sie durch \(x(x-1)^2(x+1)^2\) teilbar ist, und mithin sind \(f(x)\) und \(Q_{4n}(x)\) durch \(x^2 + 1\) teilbar. \(Q_6(x)\) verschwindet identisch, weil es durch \(x(x-1)^2(x+1)^2(x^2 + x + 1)\) teilbar ist, und mithin sind \(f(x)\) und \(Q_{6n}(x)\) durch \(x^2 - x + 1\) teilbar. \(Q_8(x)\) verschwindet identisch, weil es durch \(x(x-1)^2(x+1)^2(x^2 + 1)\) teilbar ist und noch durch mindestens zwei Faktoren \(x - t\), und mithin sind \(f(x)\) und \(Q_{8n}(x)\) durch \(x^4 + 1\) teilbar. \(Q_{10}(x)\) verschwindet identisch, weil es durch \(x(x+1)^2(x-1)(x^5 - 1)\) teilbar ist und noch durch mindestens zwei Faktoren \(x - t\) (wenigstens für \(p > 31\)), und mithin sind \(f(x)\) und \(Q_{10n}(x)\) durch \(x^5 + 1\) teilbar. Da
\[Q_9(x) \equiv ax(x^3 - 1)(x^2 - 1)(x^2 - cx + 1) \equiv a\left(x + x^8 - c(x^2 + x^7) + (c-1)(x^4 + x^5)\right)\]
ist, so ist nach \Go{de-q-F86-4-4}{(4.)}, \Go{de-F86-s4}{§ 4}
\[\begin{aligned} G_9^{(2)}(x) &\equiv a\left(-c(x + x^8) + (c-1)(x^2 + x^7) + x^4 + x^5\right) \\ &= -ax(x^3 - 1)(x^2 - 1)\left(c(x^2 - x + 1) + x\right). \end{aligned}\]

Die Funktion \((x^2 + x + 1)(x^2 - cx + 1)\) kann nicht für 6 verschiedene Werte \(t\) verschwinden. Daher ist \(t = z\) oder \(2\), und für \(x = t\) verschwindet nicht \(x^2 + x + 1\), sondern \(x^2 - cx + 1\) und nach \Go{de-q-F86-4-8}{(8.)}, \Go{de-F86-s4}{§ 4} auch \(c(x^2 - x + 1) + x\). Ist nicht \(a \equiv 0\), so ist also \(c^2 - c + 1 \equiv 0\). Dies ist aber, da \(c = 1\) oder \(\frac{5}{2}\) ist, nicht der Fall, wenn \(p > 19\) ist. Daher verschwindet auch \(Q_9(x)\) identisch. Da
\[\begin{aligned} Q_{12}(x) &\equiv ax(x^2 - 1)^2(x^2 + 1)(x^2 + x + 1)(x^2 - x + 1) \\ &\equiv ax(x^6 - 1)(x^4 - 1) \equiv a(x - x^5 - x^7 + x^{11}) \end{aligned}\]
ist, so ist
\[G^{(1)} \equiv -G^{(5)} \equiv -G^{(7)} \equiv G^{(11)}\]
und für alle anderen Werte von \(k\) \(G^{(k)}(x) \equiv 0\). Ebenso wie bei \(m = 7\) folgt daraus zunächst, daß stets \(G_{12}^{(k)}(t) \equiv 0\) ist. Ist nicht \(a \equiv 0\), so verschwindet \(Q_{12}(t)\) nicht für \(t = 2\), falls \(p > 7\) ist, aber auch nicht für die 6 verschiedenen Werte \Go{de-q-F86-3-1}{(1.)}, \Go{de-F86-s3}{§ 3}; denn für diese ist \(x^2 - x + 1\) von Null verschieden, und \((x^2 + 1)(x^2 + x + 1)\) nur vom vierten Grade. Daher muß \(t = z\) sein, in jedem anderen Falle ist identisch \(Q_{12}(x) \equiv 0\), also stets für \(p = 6n-1\). Dasselbe gilt für \(Q_7(x)\).

\NFolio{F86}{668}\Head{\SecMark{F86-s7}{§ 7. k = 4, 5, …9}§ 7. \(k = 4,\penalty300  5,\penalty300  \cdots 9.\)}
In dem Ausdruck \Go{de-q-F86-2-14}{(14.)}, \Go{de-F86-s2}{§ 2} von \(H\) kommen die \(k\) Funktionen \(h_l\) nur in gewissen Verbindungen vor,
\[T_{l,m}^{(k)} = T_l = \sum\limits_{n} h_n^{(k)} \qquad (n \equiv l \pmod{m}), \tag{1.}\]
wo \(n\) nur die unter den Werten \(0,\penalty300  1,\penalty300  \cdots k-1\) durchläuft, die \(\equiv l \pmod{m}\) sind. Demnach ist \(T_l = T_{l'}\), wenn \(l \equiv l' \pmod{m}\) ist. In
\[H = x(x^m - 1) \sum\limits_{l}{}_{0}^{m-1} \sum\limits_{\varrho} \frac{T_l \varrho^l}{x - \varrho^k}\]
bewegt sich dann \(l\) nicht von \(0\) bis \(k-1\), sondern von \(0\) bis \(m-1\). Aus
\[H = \sum\limits_{\varrho} (T_0 + T_1 \varrho + \cdots T_{m-1} \varrho^{m-1})(\varrho^{-k} x + \varrho^{-2k} x^2 + \cdots + x^m)\text{\Sic{f713}}\]
folgt aber\FA{q-F86-7-2}
\[H_m^{(k)}(x) = m \sum\limits_{l}{}_{1}^{m} x^l T_{kl,m}^{(k)}(x). \tag{2.}\]
Ist nun für gewisse Werte von \(m\) und \(k\)\FA{q-F86-7-3}
\[G_m^{(k)}(t) \equiv 0, \tag{3.}\]
so ist nach \Go{de-q-F86-2-15}{(15.)}, \Go{de-F86-s2}{§ 2} auch \(H(t) \equiv 0\). Daher ist für jeden Wert von \(k\)\FA{q-F86-7-4}
\[\sum\limits_{l}{}_{1}^{m} t^{l-1} T_{kl,m}^{(k)} \equiv 0 \qquad (m = 2, 3, \cdots 10, 12), \tag{4.}\]
wo \(T = T(t)\) ist.

Ich habe \Go{de-q-F86-3-5}{(5.)}, \Go{de-F86-s3}{§ 3} und \Go{de-q-F86-4-8}{(8.)}, \Go{de-F86-s4}{§ 4} und \Go{de-q-F86-5-2}{(2.)}, \Go{de-F86-s5}{§ 5} gezeigt, daß für jedes \(m\)
\[G^{(k)}(t) \equiv 0\]
ist, falls \(k = 1,\penalty300  2,\penalty300  3\) ist. Die entwickelte Formel bietet die Möglichkeit, diese Kongruenz auf die Werte \(k = 4,\penalty300  5,\penalty300  \cdots 11\) auszudehnen.

Ist \(k = 4\), so ist nach \Go{de-q-F86-5-1}{(1.)}, \Go{de-F86-s5}{§ 5} \(h_1 + h_3 \equiv 0\) und \(h_2 \equiv 0\). Für \(m = 3\) lautet die Formel \Go{de-q-F86-7-4}{(4.)}
\[T_{4,3} + t\, T_{8,3} + t^2\, T_{0,3} \equiv 0, \quad h_1 + t h_2 + t^2 h_3 \equiv 0.\]
Demnach ist \((t+1)\, h_l \equiv 0\), und \((t+1)\, H \equiv 0\), also \((t+1)\, G \equiv 0\) und mithin \(G^{(4)}(t) \equiv 0\).

Denn für alle Werte von \(m\) und \(k\) ist
\[G(-1) \equiv 0. \tag{5.}\] \NFolio{F86}{669}Ist \(m\) ungerade, so folgt dies aus \Go{de-q-F86-4-2}{(2.)}, \Go{de-F86-s4}{§ 4}. Ist aber \(m\) gerade, so sei zunächst \(k\) zu \(m\) teilerfremd, also ungerade. Dann ist nur dann \(\varrho^k = -1\), wenn \(\varrho = -1\) ist. In der Summe \Go{de-q-F86-2-14}{(14.)}, \Go{de-F86-s2}{§ 2} entspricht daher dem Nenner \(x + 1\) der Zähler (\Go{de-F86-s5}{§ 5})
\[x \sum (-1)^l h_l = -(x + 1) F_{2,k}(x).\]
Wegen des Faktors \(x^m - 1\) ist daher \(H(-1) \equiv 0\), und folglich nach \Go{de-q-F86-2-15}{(15.)}, \Go{de-F86-s2}{§ 2} auch \(G(-1) \equiv 0\). Der Fall, wo \(m\) und \(k\) einen Teiler gemeinsam haben, läßt sich mittels der Formel \Go{de-q-F86-9-2}{(2.)}, \Go{de-F86-s9}{§ 9} auf den betrachteten zurückführen.

Ist \(k = 5\), so ist \(h_1 + h_3 \equiv 0\) und \(h_2 + h_4 \equiv 0\). Die Formel \Go{de-q-F86-7-4}{(4.)} liefert für \(m = 3\)
\[T_{5,3} + t T_{10,3} + t^2 T_{0,3} \equiv 0, \quad h_2 + t(h_1 + h_4) + t^2 h_3 \equiv 0,\]
und für \(m = 4\) (vgl. \Go{de-q-F86-2-24}{(24.)}, \Go{de-F86-s2}{§ 2})
\[T_{5,4} + t T_{10,4} + t^2 T_{15,4} + t^3 T_{0,4} \equiv 0, \quad h_1 + t h_2 + t^2 h_3 + t^3 h_4 \equiv 0.\]
Demnach ist \((t + 1) h_l \equiv 0\) und \(G^{(5)}(t) \equiv 0\).

Ist \(k\) keine Primzahl, so benutzt man mit Vorteil die aus \Go{de-q-F86-2-3}{(3.)}, \Go{de-F86-s2}{§ 2} fließende Relation\FA{q-F86-7-6}
\[h_l^{(k)}(x) = d^{p-2} h_{l'}^{(k')}(x), \tag{6.}\]
wo \(d\) ein gemeinsamer Divisor von \(k = dk'\) und \(l = dl'\) ist.

Für \(k = 6\) ist demnach
\[h_2^{(6)} = 2^{p-2} h_1^{(3)} \equiv 0, \quad h_4^{(6)} = 2^{p-2} h_2^{(3)} \equiv 0, \quad h_3^{(6)} = 3^{p-2} h_1^{(2)} \equiv 0.\]
Dazu kommt die Relation \(h_1 + h_3 + h_5 \equiv 0\) und
\[h_1 + t h_2 + t^2 h_3 + t^3 h_4 + t^4 h_5 \equiv 0.\]
Daher ist \((t + 1)(t^2 + 1) h_l \equiv 0\) und\FA{q-F86-7-7}
\[(t^2 + 1) G^{(6)}(t) \equiv 0. \tag{7.}\]
In derselben Weise findet man
\[(t^2 + t + 1) G^{(7)}(t) \equiv 0 \tag{8.}\]
und
\[M_8 G^{(8)}(t) \equiv 0, \quad M_6 M_9 G^{(9)}(t) \equiv 0, \quad M_7 M_{10} G^{(10)}(t) \equiv 0, \tag{9.}\]
falls man
\[M_6 = t^2 + 1, \quad M_7 = t^2 + t + 1, \quad M_{10} = t^2 - t + 1 \tag{10.}\]
setzt, und wenn \(u = t + t^{-1}\) ist,\FA{q-F86-7-11}
\[M_8 = t^6 + 1 + t^5 + t + 3(t^4 + t^2) + t^3 = t^3(u^3 + u^2 - 1), \tag{11.}\]
\[M_9 = t^8 + 1 + t^7 + t + 4(t^6 + t^2) + 3(t^5 + t^3) + 5t^4 = t^4(u^4 + u^3 - 1). \tag{12.}\]

\NFolio{F86}{670}Mit Hilfe dieser Ergebnisse kann man nun wieder für größere Werte von \(m\), zunächst für \(m = 11\) und 13 die Gültigkeit der Kongruenz \Go{de-q-F86-7-3}{(3.)} für alle Werte von \(k\) nachweisen. Das Gelingen dieses alternierenden Verfahrens, das abwechselnd zu größeren Werten von \(m\) und \(k\) führt, beruht darauf, daß die Ausdrücke \(h_l^{(k)}\) von \(m\) unabhängig sind, und daß \(G_m^{(k)}\) für ein gegebenes \(m\) nur \(\left[\frac{m}{2}\right]\) verschiedene Funktionen darstellt.

Leider macht das Auftreten des Faktors \(t^2 - t + 1\) in \(M_{10}\) wenigstens für Primzahlen \(p = 6n + 1\) jeden weiteren Fortschritt unmöglich, insbesondere die Behandlung des Falles \(m = 23\).

\Head{\SecMark{F86-s8}{§ 8. m = 11, 13}§ 8. \(m = 11, 13\).}
Die Formel \Go{de-q-F86-4-6}{(6.)}, \Go{de-F86-s4}{§ 4}, die unsere Entwicklungen wesentlich gefördert hat, läßt sich verallgemeinern. Sei \(m = 2q + 1\) eine Primzahl, \(g\) eine primitive Wurzel von \(m\), und
\[\begin{gathered} k \equiv g^{\varkappa}, \quad l \equiv g^{\lambda} \pmod{m}, \\ G^{(k)} = Q^{(\varkappa)}, \quad a_l = c_{\lambda}, \quad x^l + x^{m-l} = x_{\lambda}, \quad t^l + t^{m-l} = t_{\lambda}. \end{gathered}\]
Dann bleiben \(Q^{(\varkappa)},\penalty300  c_{\varkappa},\penalty300  x_{\varkappa}\) ungeändert, wenn \(\varkappa \pmod{q}\) geändert wird (nicht nur \(\pmod{2q}\)). Soll \(x_{\lambda}\) für einen gegebenen Index \(\lambda\) berechnet werden, so ist zu beachten, daß \(l \equiv g^{\lambda}\) zwischen 0 und \(m\) liegt, und nicht, wie in \(a_l\), \(\pmod{m}\) geändert werden darf. Dann ist
\[Q(x) = \sum\limits_{\lambda} c_{\lambda} x_{\lambda}, \quad Q^{(\varkappa)}(x) = \sum\limits_{\lambda} c_{\varkappa+\lambda} x_{\lambda}, \tag{1.}\]
wo \(\lambda\) irgendein vollständiges Restsystem \(\pmod{q}\) durchläuft. Sei \(\vartheta\) irgendeine Wurzel der Gleichung
\[\vartheta^q = 1. \tag{2.}\]
Dann ist
\[\sum\limits_{\varkappa} \vartheta^{-\varkappa} Q^{(\varkappa)} = \sum\limits_{\varkappa,\lambda} \vartheta^{-\varkappa} c_{\varkappa+\lambda} x_{\lambda} = \sum\limits_{\varkappa,\lambda} \vartheta^{\lambda-\varkappa} c_{\varkappa} x_{\lambda},\]
da man in der zweiten Summe \(\varkappa\) durch \(\varkappa - \lambda\) ersetzen kann. Daher ist\FA{q-F86-8-3}
\[\sum\limits_{\varkappa} \vartheta^{-\varkappa} Q^{(\varkappa)}(x) = \left(\sum\limits_{\varkappa} \vartheta^{-\varkappa} c_{\varkappa}\right) \left(\sum\limits_{\varkappa} \vartheta^{\varkappa} x_{\varkappa}\right). \tag{3.}\]
Für \(\vartheta = 1\) ist dies die Formel \Go{de-q-F86-4-6}{(6.)}, \Go{de-F86-s4}{§ 4}. Ist \(q\) gerade, also \(m = 4n + 1\), und \(\vartheta = -1\), so ist
\[\sum (-1)^{\varkappa} Q^{(\varkappa)} = \left(\sum (-1)^{\varkappa} c_{\varkappa}\right) \left(\sum (-1)^{\varkappa} x_{\varkappa}\right).\]

\NFolio{F86}{671}Ist also \(G^{(k)}(t) = 0\)\Sic{f714} für \(k = 1,\penalty300  2,\penalty300  \cdots q\), so ist entweder
\[\sum (-1)^{\varkappa} c_{\varkappa} = \sum\limits_{l}{}_{1}^{m-1} \left(\frac{l}{m}\right) a_l\]
durch \(p\) teilbar, oder \(\sum (-1)^{\varkappa} t_{\varkappa}\). Aus der Gleichung \Go{de-q-F86-8-3}{(3.)} aber kann man die analoge Folgerung nur ziehen, wenn \(p\) in dem Körper \(P(\vartheta)\) eine Primzahl ist. Ist \(N\) das Zeichen der Norm in \(P(\vartheta)\), so ist entweder
\[N\left(\sum \vartheta^{\varkappa} t_{\varkappa}\right) \equiv 0 \text{ oder } \sum \vartheta^{\varkappa} c_{\varkappa} \equiv 0.\]
Ist z. B. \(m = 7\), \(g = 3\), \(q = 3\), \(\vartheta^2 + \vartheta + 1 = 0\) und \(t = 2\), so ist
\[N \frac{1}{6} (t + t^6 + \vartheta(t^3 + t^4) + \vartheta^2(t^2 + t^5)) = 9 \ldotp 7 \ldotp 13.\text{\Sic{f715}}\]
Auch auf dem in \Go{de-F86-s5}{§ 5} eingeschlagenen Wege ergab sich, daß der Wert \(p = 13\) ausgeschlossen werden muß.

Analog ist für \(m = 11\), \(g = 2\), \(q = 5\), \(\frac{\vartheta^5 - 1}{\vartheta - 1} = 0\),\FA{q-F86-8-4}
\[\begin{gathered} N \frac{1}{6} (2 + 2^{10} + \vartheta(2^2 + 2^9) + \vartheta^2(2^4 + 2^7) + \vartheta^3(2^3 + 2^8) + \vartheta^4(2^5 + 2^6)) \\ = N(20186 + 2047\sqrt{5}) = \\ 386523551 = 311 \ldotp 1242841 \end{gathered} \tag{4.}\]
und für \(m = 13\), \(g = 2\), \(q = 6\), \(t = 2\), \(\vartheta^2 + \vartheta + 1 = 0\),
\[\begin{gathered} \frac{1}{6} \sum (-1)^{\lambda} t_{\lambda} = 521 \\ N\left(\frac{1}{6} \sum \vartheta^{\lambda} t_{\lambda}\right) = 287823 = 3 \ldotp 37 \ldotp 2593, \\ N\left(\frac{1}{6} \sum (-\vartheta)^{\lambda} t_{\lambda}\right) = 517171 = 463 \ldotp 1117. \end{gathered}\]
Für die Primzahl \(p = 2593 = 1 + 32 \ldotp 81\) ist
\[2^{81} \equiv 1 - 275p \pmod{p^2}.\]
Für die Primzahl \(p = 1242841 = 1 + 8 \ldotp 3 \ldotp 5 \ldotp 10357\) ist\FA{q-F86-8-5}
\[2^{5 \ldotp 10357} \equiv -1 \pmod{p} \tag{5.}\]
aber wohl kaum \(\pmod{p^4}\), wie es nach \Go{de-q-F86-3-9}{(9.)}, \Go{de-F86-s3}{§ 3} sein müßte, wenn \(p\) eine Ausnahmeprimzahl wäre. Die Kongruenz \Go{de-q-F86-8-5}{(5.)} und die Zerlegung \Go{de-q-F86-8-4}{(4.)} oder
\[(20186 + 2047\sqrt{5}) = (34 + 13\sqrt{5})(1799 - 630\sqrt{5})\text{\Sic{f716}}\]
verdanke ich Hrn. \textsc{Cunningham}.

\NFolio{F86}{672}Ist \(m = 11\), so gilt die Kongruenz \(G^{(k)}(t) \equiv 0\) für \(k = 1,\penalty300  2,\penalty300  \cdots 5\). Nach (5\Sic{f717}.), \Go{de-F86-s4}{§ 4} ist daher \(Q(1)(t^{10} - 1) \equiv 0\), und mithin \(Q(1) \equiv 0\) und
\[11^{p-1} \equiv 1 \pmod{p^2}. \tag{6.}\]
Denn die Kongruenz \(t^{10} \equiv 1\) gilt nicht für alle Werte von \(t\), nicht für \(t = z\), weil die Funktionen \(x^{10} - 1\) und \(x^3 + 1\) nur den Faktor \(x + 1\) gemeinsam haben; nicht für \(t = 2\), falls \(p > 31\) ist. Sind aber die 6 Werte \Go{de-q-F86-3-1}{(1.)}, \Go{de-F86-s3}{§ 3} verschieden, so müßte jeder einer der beiden Kongruenzen
\[\frac{x^5 - 1}{x - 1} \equiv 0 \quad \text{oder} \quad \frac{x^5 + 1}{x + 1} \equiv 0\]
genügen. Diese haben keinen Faktor gemeinsam, und sind beide symmetrisch, haben also neben der Wurzel \(t\) immer auch die Wurzel \(t^{-1}\). Keiner können alle 6 Werte genügen. Daher genügen der einen \(t\) und \(t^{-1}\), der andern die 4 andern Werte. Die letztere muß also, wenn \(tw = (t - 1)^2\) gesetzt wird, mit
\[\begin{aligned} \Psi(x) &= (x - (1 - t)) \left(x - \frac{1}{1 - t}\right) \left(x - \frac{t - 1}{t}\right) \left(x - \frac{t}{t - 1}\right) \\ &= x^4 + 1 + (w - 1)(x^3 + x) - \left(2w + \frac{1}{w}\right) x^2 \end{aligned} \tag{7.}\]
übereinstimmen. Da nicht \(w - 1 = -1\) sein kann, so muß
\[\Psi(x) = x^4 + x^3 + x^2 + x + 1\]
sein. Durch Koeffizientenvergleichung ergibt sich \(w \equiv 2\), \(2w^2 + w + 1 \equiv 0\), was für \(p > 11\) unvereinbar ist.

Nun kann man zeigen, daß identisch \(Q(x) \equiv 0\) ist. Sollte \(t = z\) den Kongruenzen \(G^{(k)}(t) \equiv 0\) genügen, so wäre \(A_k = a_{2k} + a_{3k} - a_{5k} \equiv 0\), also weil
\[A_k - 2A_{2k} + 3A_{3k} + 4A_{4k} + 5A_{5k} \equiv 11a_k\]
ist, auch \(a_k \equiv 0\). Der Fall \(t = 2\) ist schon oben erledigt. Seien endlich die 6 Werte \Go{de-q-F86-3-1}{(1.)}, \Go{de-F86-s3}{§ 3} verschieden. Sie sind die Wurzeln der Gleichung \(\Phi = 0\), wo\FA{q-F86-8-8}
\[\begin{gathered} \Phi(x) = (x^2 - x + 1)^3 - v(x^2 - x)^2 = \left((x + 1)(x - 2)\left(x - \frac{1}{2}\right)\right)^2 \\ - \left(v - \frac{27}{4}\right)(x^2 - x)^2 = x^6 + 1 - 3(x^5 + x) - (v - 6)(x^4 + x^2) + (2v - 7)x^3 \end{gathered} \tag{8.}\]
ist, falls \((t^2 - t)^2 v = (t^2 - t + 1)^3\) gesetzt wird. Dann ist
\[Q(x) \equiv ax(x - 1)^2(x + 1)\Phi(x).\] \NFolio{F86}{673}Ist also nicht \(a \equiv 0\), so ist
\[\frac{1}{a} Q(x) \equiv x + x^{10} - 4(x^2 + x^9) - (v-8)(x^3 + x^8) - 3(v-3)(x^4 + x^7) - 2(v-2)(x^5 + x^6)\text{\Sic{f718}}\]
und mithin
\[\begin{aligned} \frac{1}{a} G^{(2)}(x) &= -4(x + x^{10}) + 3(v-3)(x^2 + x^9) - 2(v-2)(x^3 + x^8) - (v-8)(x^4 + x^7) + x^5 + x^6 \\ &= ax(x-1)^2(x+1)\left(-4(x^6+1) + (3v-13)(x^5+x) + (v-13)(x^4+x^2) + (3v-14)x^3\right). \end{aligned}\text{\Sic{f719}}\]
Da diese Funktion nach \Go{de-q-F86-8-8}{(8.)}, § 9\Sic{f720} für dieselben Werte wie \(Q\) verschwindet, so müßte sie der Funktion \(Q\) proportional sein, was aber unmöglich ist. Daher ist \(Q_{11}(x) \equiv 0\).

Ist \(m = 13\), so gilt nach \Go{de-F86-s7}{§ 7} die Kongruenz \((t^2+1)G^{(k)}(t) \equiv 0\) für \(k = 1,\penalty300  2,\penalty300  \cdots 6\) und folglich nach \Go{de-q-F86-4-1}{(1.)}, \Go{de-F86-s4}{§ 4} auch für \(k = 7,\penalty300  8,\penalty300  \cdots 12\). Ist zunächst \(t = z\), so reduziert sie sich auf \(G^{(k)}(z) \equiv 0\) oder \(A_k = a_k - a_{3k} - a_{4k} + a_{6k} \equiv 0\). Nun ist
\[2(A_k - A_{3k}) - 3(A_{4k} - A_{5k}) + A_{6k} = 7(a_k - a_{2k}),\]
und folglich \(a_1 \equiv a_2 \equiv \cdots \equiv a_6\), demnach
\[G^{(k)}_{13}(x) = Q_{13}(x) = \frac{1}{12} Q_{13}(1)\, x\, \frac{x^{12}-1}{x-1}. \tag{9.}\]
Schließen wir diesen Fall aus, so ist nach \Go{de-q-F86-4-6}{(6.)}, \Go{de-F86-s4}{§ 4} \(Q(1)(t^2+1)(t^{12}-1) \equiv 0\) und mithin \(Q(1) \equiv 0\) und\FA{q-F86-8-10}
\[13^{p-1} \equiv 1 \pmod{p^2}. \tag{10.}\]
Denn für alle Werte von \(t\) kann nicht \(t^{12} \equiv 1\) sein. Für \(t = 2\) nicht, wenn \(p > 13\) ist. Sind aber die 6 Werte von \(t\) alle verschieden, so genügen sie (nach Aufhebung des Faktors \(t^2 - t + 1\)) der Kongruenz
\[(t^2+1)(t^2+t+1)(t^4-t^2+1) \equiv 0.\]
Daraus schließt man wie oben, daß \(\Psi(x)\) mit
\[x^4 - x^2 + 1 \quad \text{oder} \quad (x^2+1)(x^2+x+1)\]
übereinstimmen muß, was nicht möglich ist.

Besteht aber die Kongruenz \Go{de-q-F86-8-10}{(10.)}, was für \(p = 6n-1\) sicher eintreten muß, so ist \(G^{(1)} + \cdots + G^{(5)} + G^{(6)} \equiv 0\) und mithin auch \(G^{(6)} \equiv 0\), ohne den Faktor \(t^2+1\). Daher ist, wie sich durch Koeffizientenvergleichung ergibt,
\[Q(x) = x(x-1)^2(x+1)\Phi(x)\left(c_0(x^2+4x+1) + c_1 x\right)\]
und, wenn man \(x(x-1)^2(x+1)\Phi(x) = L\) setzt, allgemeiner
\[Q^{(\varkappa)}(x) = \left(c_\varkappa(x^2+4x+1) + c_{\varkappa+1} x\right) L.\] \NFolio{F86}{674}Setzt man \(C = \sum \vartheta^{-\varkappa} c_\varkappa\), so folgt daraus nach \Go{de-q-F86-8-3}{(3.)}, daß identisch
\[C\left[(x^2 + (4+\vartheta)x + 1)L - \sum \vartheta^\varkappa x_\varkappa\right] \equiv 0.\]
Durch Kombination der Kongruenzen, die sich hieraus durch Koeffizientenvergleichung ergeben, erkennt man, daß für jede Wurzel der Gleichung \(\vartheta^6 = 1\) \(C \equiv 0\) sein muß. Daher ist \(c_0 \equiv c_1 \equiv \cdots \equiv c_5 \equiv 0\), und \(Q_{13}(x) \equiv 0\).

\Head{\SecMark{F86-s9}{§ 9. m = 14, 18, 22, 26}§ 9. \(m = 14,\penalty300  18,\penalty300  22,\penalty300  26\).}
Aus der Formel \Go{de-q-F86-7-6}{(6.)}, \Go{de-F86-s7}{§ 7} ergibt sich: Haben \(m = dm'\) und \(k = dk'\) den gemeinsamen Divisor \(d\), so ist
\[d\,T^{(k)}_{kl,m} \equiv T^{(k')}_{k'l,m'}.\]
Nach \Go{de-q-F86-7-2}{(2.)}, \Go{de-F86-s7}{§ 7} ist daher
\[H^{(k)}_m \equiv m' \underset{l}{\sum\nolimits_{1}^{m}} x^l S^{(k')}_{k'l,m'}.\text{\Sic{f721}}\]
Die Summe der ersten \(m'\) Glieder ist \(H' = H^{(k')}_{m'}\), die der folgenden \(m'\) Glieder \(x^{m'}H'\), die der weiteren \(x^{2m'}H'\) usw., und daher ist
\[H^{(k)}_m(x) = \frac{x^m-1}{x^{m'}-1} H^{(k')}_{m'}(x). \tag{1.}\]
Verbindet man diese Formel mit der Grundformel \Go{de-q-F86-2-15}{(15.)}, \Go{de-F86-s2}{§ 2} und der analogen Formel für \(m'\), \(k'\), so erhält man\FA{q-F86-9-2}
\[G^{(k)}_m(x) = \frac{x^m-1}{x^{m'}-1} G^{(k')}_{m'}(x). \tag{2.}\]
Die gebrochenen Funktionen
\[\frac{G^{(k)}_m(x)}{x^m-1} = G_{m:k}(x), \quad \frac{H^{(k)}_m(x)}{x^m-1} = H_{m:k}(x) \tag{3.}\]
hängen also, ebenso wie \(F_{m:k}\) nur von dem Verhältnis \(m:k\) ab, aber nicht wie \(F_{m:k}\) von \(m:k\) \((\mathrm{mod}\; p)\).

Den Koeffizienten von \(x^l\) in \(Q_m\) will ich jetzt, um auch seine Abhängigkeit von \(m\) auszudrücken, mit \(a_{l:m}\) bezeichnen. Aus \Go{de-q-F86-9-2}{(2.)} erhält man durch Vergleichung der Koeffizienten der Anfangsglieder \(a_{k:m} = a_{k':m'}\), d. h. \(a_{k:m}\) hängt nur von dem Verhältnis \(k:m\) ab. Ist z. B. identisch \(Q_m(x) \equiv 0\), so verschwindet in \(Q_{mn}\) der Koeffizient jeder Potenz von \(x\), deren Exponent durch \(n\) teilbar ist. Wegen der Wichtigkeit dieser Ergebnisse will ich sie noch auf einem anderen Wege herleiten.

\NFolio{F86}{675}Nach \Go{de-q-F86-1-2}{(2.)}, \Go{de-F86-s1}{§ 1} ist, aber nur für \(l = 0,\penalty300  1,\penalty300  \cdots m-1\),
\[(mh+l)^{p-1} - h^{p-1} = \sideset{}{'}\sum \frac{\varrho^l f(\varrho)}{1-\varrho^p} = -\frac{1}{m} \sum\limits_{\varrho} \varrho^l Q_m(\varrho) + \frac{1}{m} Q(1),\]
also weil nach \Go{de-q-F86-1-6}{(6.)}, \Go{de-F86-s1}{§ 1} und \Go{de-q-F86-2-11}{(11.)}, \Go{de-F86-s2}{§ 2}
\[\frac{1}{m} Q(1) \equiv -\frac{m^{p-1}-1}{p} \equiv (m^{p-1}-1)h^{p-1}\]
ist,
\[(mh+l)^{p-1} - (mh)^{p-1} \equiv -\frac{1}{m} \sum\limits_{\varrho} \varrho^{-l} Q_m(\varrho),\]
also\FA{q-F86-9-4}
\[-a_{l:m} \equiv (mh+l)^{p-1} - (mh)^{p-1} \tag{4.}\]
oder
\[-a_{l:m} \equiv \underset{n}{\sum\nolimits_{0}^{p-2}} \binom{p-1}{n} b_n m^n l^{p-1-n} \equiv \sum b_n \left(-\frac{m}{l}\right)^n.\]
Das Glied mit dem Faktor \(b_{p-1}\), das allein \(p\) im Nenner enthält, hebt sich auf. Demnach hängt\FA{q-F86-9-5}
\[a_{l:m} = a_{kl:km} \tag{5.}\]
nur von dem Verhältnis \(l:m\) ab. Sei
\[S_n(x) = \frac{(x+h)^{n+1} - h^{n+1}}{n+1} \tag{6.}\]
die \textsc{Bernoulli}sche Funktion \((n+1)\)ten Grades, die durch die Bedingungen
\[S_n(x+1) = S_n(x) + x^n, \quad S_n(0) = 0 \tag{7.}\]
bestimmt ist. Dann ist nach \Go{de-q-F86-9-4}{(4.)}\FA{q-F86-9-8}
\[a_{l:m} \equiv S_{p-2}\left(\frac{l}{m}\right) \tag{8.}\]
und\FA{q-F86-9-9}
\[Q_m(x) = \underset{l}{\sum\nolimits_{0}^{m-1}} S_{p-2}\left(\frac{l}{m}\right) x^l. \tag{9.}\]

Dies ergibt sich auch aus \Go{de-q-F86-2-21}{(21.)}, \Go{de-F86-s2}{§ 2}
\[\begin{aligned} -F_m(x) &\equiv \underset{n}{\sum\nolimits_{0}^{p-2}} (-1)^n m^n b_n f_{p-n}(x) \equiv \underset{r}{\sum\nolimits_{0}^{p-1}} \sum\limits_{n} \binom{p-1}{n} m^n h^n r^{p-n-1} x^r \\ &\equiv \sum\limits_{r} \left(\left(h+\frac{r}{m}\right)^{p-1} - h^{p-1}\right) x^r, \end{aligned}\] \NFolio{F86}{676}also\FA{q-F86-9-10}
\[F_m(x) \equiv \sum\limits_{r}{}_{0}^{p-1} S_{p-2} \left(\frac{r}{m}\right) x^r. \tag{10.}\]
Denn nach Formel \Go{de-q-F86-3-4}{(4.)}, \Go{de-F86-s3}{§ 3} ist \(Q_m\) das Aggregat der ersten \(m\) Glieder in der Entwicklung von \(F_m = P_m - mf\) nach Potenzen von \(x\). Umgekehrt läßt sich jene Formel aus den Darstellungen \Go{de-q-F86-9-9}{(9.)} und \Go{de-q-F86-9-10}{(10.)} herleiten:

Es bewege sich \(r\) von \(0\) bis \(p-1\), und \(l\) von \(0\) bis \(m-1\). Ist \(S = S_{p-2}\), so ist \(S(x+1) = S(x) + x^{p-2}\) und
\[\begin{gathered} \sum\limits_{n}{}_{0}^{m+p-1} S\left(\frac{n}{m}\right) x^n = \\ \sum\limits_{r} S\left(\frac{r}{m}\right) x^r + \sum\limits_{l} S\left(\frac{p+l}{m}\right) x^{p+l} = \sum\limits_{l} S\left(\frac{l}{m}\right) x^l + \sum\limits_{r} S\left(\frac{m+r}{m}\right) x^{m+r}, \end{gathered}\]
also weil
\[S\left(\frac{p+l}{m}\right) \equiv S\left(\frac{l}{m}\right), \qquad S\left(\frac{r}{m} + 1\right) = S\left(\frac{r}{m}\right) + \left(\frac{r}{m}\right)^{p-2}\]
ist,
\[F_m + x^p Q_m \equiv Q_m + x^m (F_m + mf)\]
oder
\[(x^p - 1) Q_m - (x^m - 1) P_m = mf. \tag{11.}\]

Ist \(l'\) die zwischen \(0\) und \(p\) liegende Zahl, die der Kongruenz \(ml' \equiv l \pmod{p}\) genügt, so ist nach \Go{de-q-F86-9-8}{(8.)}
\[a_{l:m} \equiv 1 + \frac{1}{2} + \frac{1}{3} + \cdots + \frac{1}{l'-1}. \tag{12.}\]
Ist \(kp + l = ml'\), so ist \(l' - 1 = \left[\frac{kp}{m}\right]\) und
\[a_{l:m} \equiv s_1 + s_2 + \cdots + s_k. \tag{13.}\]
Hier ist
\[s_{k,m} = s_k = \sum \frac{1}{n}, \qquad \left(\frac{(k-1)p}{m} < n < \frac{kp}{m}\right), \tag{14.}\]
falls das Intervall von \(0\) bis \(p\) in \(m\) gleiche Teile geteilt wird, und \(n\) die ganzen Zahlen des \(k\)ten Intervalles durchläuft.

Dann ist \(s_{m-k+1} \equiv -s_k\), und wenn \(Q_m(x) \equiv 0\) ist, so ist \(s_1 \equiv s_2 \equiv \cdots \equiv s_m \equiv 0\). Ist aber z. B. \(m = 7\), so folgt aus \(a_1 \equiv a_2 \equiv a_3\), daß \(s_2 \equiv s_3 \equiv 0\) ist, während \(s_1\) von Null verschieden sein kann. Ist \(m = 12\), so ist \(s_3 \equiv s_4 \equiv 0\), \(s_1 + s_2 \equiv s_5 + s_6 \equiv 0\) und aus \(a_1 \equiv -a_5\) folgt \(s_1 \equiv -s_5\), so daß \(s_1 \equiv -s_2 \equiv -s_5 \equiv s_6\) ist.

\NFolio{F86}{677}Ist \(m = 14\), so ist \(Q_{14} - 2Q_7\) nach \Go{de-q-F86-2-11}{(11.)}, \Go{de-F86-s2}{§ 2} und \Go{de-q-F86-3-6}{(6.)}, \Go{de-F86-s3}{§ 3} durch \(x - 1\) teilbar und mithin nach \Go{de-q-F86-3-4}{(4.)}, \Go{de-F86-s3}{§ 3} durch \(x^7 - 1\). Dasselbe gilt von
\[Q_{14} - 2Q_7 - (x^7 - 1) Q_7 = Q_{14} - (x^7 + 1) Q_7 = D.\]
In \(Q_7\) haben nach \Go{de-q-F86-5-4}{(4.)}, \Go{de-F86-s5}{§ 5} alle Glieder den nämlichen Koeffizienten \(a\). Denselben Wert haben nach \Go{de-q-F86-9-5}{(5.)} die Koeffizienten der geraden Potenzen von \(x\) in \(Q_{14}\). Daher ist \(D\) eine ungerade Funktion, ist also auch durch \(x^7 + 1\), folglich durch \(x^{14} - 1\) teilbar, und mithin ist \(D = 0\), demnach
\[Q_{14}(x) = (x^7 + 1) Q_7(x), \quad Q_{26}(x) = (x^{13} + 1) Q_{13}(x). \tag{15.}\]
Auf demselben Wege, nur noch einfacher, erhält man
\[Q_{18}(x) \equiv 0, \quad Q_{22}(x) \equiv 0. \tag{16.}\]

\Head{\SecMark{F86-s10}{§ 10. m = 15, 16, 20, 21, 24}§ 10. \(m = 15,\penalty300  16,\penalty300  20,\penalty300  21,\penalty300  24.\)}
Daß eine Funktion \(L(x)\), z. B. \(Q_m(x)\) identisch \(\pmod{p}\) verschwindet, haben wir für kleine Werte von \(m\) meist daraus geschlossen, daß \(L\) durch eine Funktion höheren Grades teilbar ist. Dies ist uns in \Go{de-F86-s9}{§ 9} noch für \(m = 26\) gelungen. Für größere Werte von \(m\) wird der Anwendungsbereich dieses Schlusses immer enger. Wir werden ihn durch den Schluß ersetzen, daß \(L(x)\) und \(L(1-x)\) keinen Teiler gemeinsam haben. Die in der Resultante \(R\) dieser beiden Funktionen aufgehenden Primzahlen sind dann auszunehmen. Es handelt sich hier immer um symmetrische Funktionen,
\[L(x) = (x - x_1)(x - x_2) \cdots (x - x_{2m}) = x^m M(y),\]
wo \(xy = (x-1)^2\) ist. In der Resultante
\[R = \prod (x_\alpha + x_\beta - 1) \tag{1.}\]
ergeben die Faktoren, worin \(x_\alpha = x_\beta\) ist, im wesentlichen \(L(2)\), die Faktoren, worin \(x_\alpha = x_\beta^{-1}\) ist, \(M(-1)\). Diese Zahl ist durch die Primzahlen \(p\) teilbar, für die als Moduln \(L(z)\) und \(z^2 - z + 1\) einen Teiler gemeinsam haben. Die übrigen Faktoren können zu vieren zusammengefaßt werden,
\[\begin{gathered} (x_\alpha + x_\beta - 1)(x_\alpha + x_\beta^{-1} - 1)(x_\alpha^{-1} + x_\beta - 1)(x_\alpha^{-1} + x_\beta^{-1} - 1) \\ = 1 - y_\alpha y_\beta (y_\alpha + y_\beta - 3). \end{gathered}\text{\Sic{f722}} \tag{2.}\]

Ist z. B. \(L\) die Funktion \(M_8\) (\Go{de-q-F86-7-11}{(11.)}, \Go{de-F86-s7}{§ 7}), so ergibt diese Formel als Ausnahme die Primzahl 103, während \(L(2) = 167\) ist.

\NFolio{F86}{678}Die in \(R\) aufgehenden Primzahlen \(p\) werde ich im folgenden nicht in jedem einzelnen Falle berechnen, sondern mich meist damit begnügen festzustellen, daß \(R\) von Null verschieden ist. Für den besonders häufig eintretenden Fall, wo \(x_1,\penalty300  x_2,\penalty300  \cdots\) Einheitswurzeln sind, bemerke ich noch: Ist \(\varrho\) eine Einheitswurzel, so kann \(1 - \varrho = \sigma\) nur dann eine Einheitswurzel sein, wenn \(\varrho\) (also auch \(\sigma\)) zum Exponenten 6 gehört, da \((1 - \varrho)(1 - \varrho^{-1}) = 1\) sein muß. Nur in diesem Falle kann also \(R = 0\) sein.

Ist \(m = 15\), so verschwinden in \(Q\) die Koeffizienten aller Potenzen von \(x\), deren Exponent durch 3 oder 5 teilbar ist. Daher ist
\[Q_{15} = a_1(x + x^{14}) + a_2(x^2 + x^{13}) + a_4(x^4 + x^{11}) + a_7(x^7 + x^8).\]
Dieser Ausdruck ist durch \(x^5 - 1\) teilbar. Daß eine Funktion durch \(x^\mu - 1\) teilbar ist, bedeutet, daß alle Summen \(a_\lambda + a_{\lambda+\mu} + a_{\lambda+2\mu} + \cdots\) verschwinden. Daher ist hier \(a_1 + a_6 + a_{11} \equiv 0\) oder \(a_1 + a_4 \equiv 0\), \(a_2 + a_7 \equiv 0\), also
\[Q = a_1(x + x^{14} - x^4 - x^{11}) + a_2(x^2 + x^{13} - x^7 - x^8),\]
oder wenn man
\[\varphi_1 = \frac{x^5 + 1}{x + 1}, \quad \varphi_2 = x(x^2 - x + 1)\]
setzt,
\[Q = x(x^5 - 1)(x^3 - 1)(x + 1)(a_1\varphi_1 + a_2\varphi_2),\]
und ebenso, weil \(a_4 = -a_1\) ist,
\[G^{(2)} = G = x(x^5 - 1)(x^3 - 1)(x + 1)(a_2\varphi_1 - a_1\varphi_2).\]
Aus den Kongruenzen \(Q(t) \equiv 0\), \(G(t) \equiv 0\) folgt für \(t = z\) und \(t = 2\) unmittelbar, daß \(Q(x) \equiv 0\) ist (falls \(p > 157\) ist). Wenn endlich die 6 Werte \(t\) verschieden sind, so kann \(a_1\varphi_1 + a_2\varphi_2\) nicht für mehr als 4 davon verschwinden, und \(L(x) = (x^5 - 1)(x^3 - 1)\) nicht für mehr als ein Paar reziproker Werte, etwa \(t\) und \(t^{-1}\), weil \(R\) nach den obigen Bemerkungen von Null verschieden ist. Daher ist
\[a_1\varphi_1 + a_2\varphi_2 \equiv a_1\Psi \equiv a_1(x^4 + (w - 1)x^3 - \left(2w + \frac{1}{w}\right)x^2 + \cdots),\]
also ist, falls nicht \(a_1 \equiv 0\) ist,
\[w^2 + w + 1 \equiv 0, \quad t^4 - 3t^3 + 5t^2 - 3t + 1 \equiv 0.\]
Daher kann nicht \(L(t) \equiv 0\) sein, falls \(p > 13\) ist. Folglich ist \(a_1 \equiv 0\), und weil \(G(t) \equiv 0\) ist, auch \(a_2 \equiv 0\).

In genau derselben Weise erledigen sich die Fälle \(m = 16\) (falls \(p > 457\) ist) und \(m = 20\) (falls \(p > 61\) ist). Nur ist \(G = G^{(3)}\) zu setzen. Demnach ist also
\[Q_{15}(x) \equiv 0, \quad Q_{16}(x) \equiv 0, \quad Q_{20}(x) \equiv 0. \tag{3.}\]

\NFolio{F86}{679}Ist \(m = 24\), so benutze ich die Gleichung
\[Q_{12} = a_2 x (x^6 - 1) (x^4 - 1),\]
wo \(a_2 = a_{2:24} = a_{1:12}\) ist. Daher ist \(a_{10} = a_{5:12} = -a_2\). Außer für \(t = z\) ist \(a_2 \equiv 0\). In der Differenz \(D = Q_{24}(x) - Q_{12}(x^2)\) verschwinden die Koeffizienten aller Potenzen von \(x\), deren Exponent durch 2 oder 3 teilbar ist. Daher ist
\[D = a_1 (x + x^{23}) + a_5 (x^5 + x^{19}) + a_7 (x^7 + x^{17}) + a_{11} (x^{11} + x^{13}).\]
Weil \(D\) durch \(x^8 - 1\) teilbar ist, muß \(a_1 + a_7 \equiv 0\), \(a_5 + a_{11} \equiv 0\) sein. Setzt man also
\[\varphi_2 = x (x^6 + 1), \quad \varphi_1 = x^8 + 1, \quad \varphi_5 = x^4,\]
so ist
\[Q = Q_{24} = x (x^8 - 1) (x^6 - 1) (a_2 \varphi_2 + a_1 \varphi_1 + a_5 \varphi_5)\]
und
\[G = G^{(5)}_{24} = x (x^8 - 1) (x^6 - 1) (-a_2 \varphi_2 + a_5 \varphi_1 + a_1 \varphi_5).\]

Ist \(t = z\), so haben die Funktionen \(G^{(k)}\) alle den Faktor \(x^6 - 1\) und verschwinden für \(x = z\). Schließen wir diesen Fall aus, so ist \(a_2 \equiv 0\). Für \(t = 2\) ist
\[257 a_1 + 16 a_5 \equiv 0, \quad 16 a_1 + 257 a_5 \equiv 0,\]
also \(a_1 \equiv a_5 \equiv 0\), falls \(p > 241\) ist. Sind aber die 6 Werte von \(t\) alle verschieden, so sei
\[\begin{gathered} C = \frac{(x^8 - 1) (x^3 - 1)}{(x^2 - 1) (x - 1)}, \; A = \frac{\varphi_1 + \varphi_5}{x^2 - x + 1} = \frac{x^{12} - 1}{(x^4 - 1) (x^2 - x + 1)}, \\ B = \varphi_1 - \varphi_5 = \frac{x^{12} + 1}{x^4 + 1}. \end{gathered}\]
Aus \(Q \pm G \equiv 0\) ergibt sich dann
\[(a_1 + a_5) AC \equiv 0, \quad (a_1 - a_5) BC \equiv 0.\]

Nun verschwindet \(AC\) ebenso wie \(BC\) nur für Einheitswurzeln, kann also höchstens für zwei Werte von \(t\) durch \(p\) teilbar sein. Daher ist \(a_1 \equiv a_5 \equiv 0\) und \(Q_{24}(x) \equiv 0\). In jedem Falle ist für alle Werte von \(k\)
\[G^{(k)}_{24}(t) \equiv 0. \tag{4.}\]

Ist \(m = 21\), so enthält
\[Q_{21}(x) - (x^{14} + x^7 + 1) Q_7(x) = D\]
keine Potenz von \(x\), deren Exponent durch 3 oder 7 teilbar ist,
\[\begin{aligned} D = {} & d_1 (x + x^{20}) + d_2 (x^2 + x^{19}) + d_4 (x^4 + x^{17}) \\ & + d_5 (x^5 + x^{16}) + d_8 (x^8 + x^{13}) + d_{10} (x^{10} + x^{11}), \end{aligned}\] \NFolio{F86}{680}und ist durch \(x^7 - 1\) teilbar. Daher ist
\[d_1 + d_8 \equiv 0, \quad d_2 + d_5 \equiv 0, \quad d_4 + d_{10} \equiv 0\]
und
\[D \equiv x (x^7 - 1) (x^3 - 1) (x + 1) (d_1 \varphi_1 + d_4 \varphi_4 + d_5 \varphi_5),\]
wo
\[\varphi_1 = (x^6 + 1) (x^2 - x + 1), \quad \varphi_4 = x^3 (x^2 - x + 1), \quad \varphi_5 = -x \frac{x^7 + 1}{x + 1}\]
ist. Die Funktionen \(D^{(4)}\) und \(D^{(5)}\) unterscheiden sich von \(D\) nur durch den letzten Faktor, der bei ihnen
\[d_4 \varphi_1 + d_5 \varphi_4 + d_1 \varphi_5 \quad \text{und} \quad d_5 \varphi_1 + d_1 \varphi_4 + d_4 \varphi_5\]
lautet. Für \(x = z\) ist \(\varphi_1 \equiv \varphi_4 \equiv 0\). Daher ist nach \Go{de-F86-s7}{§ 7} \(d_5 \equiv d_1 \equiv d_4 \equiv 0\). Für \(x = 2\) ergeben sich drei Kongruenzen, deren Determinante \(7 \ldotp 13 \ldotp 661\)\Sic{f723} ist. Sind die 6 Werte von \(t\) verschieden, so ist
\[(d_1 + d_4 \vartheta + d_5 \vartheta^2) (\varphi_1 + \varphi_4 \vartheta^2 + \varphi_5 \vartheta) \equiv 0,\]
wo \(\vartheta^3 = 1\) ist. Sowohl für \(L(x) = \varphi_1 + \varphi_4 + \varphi_5\) wie für \(L(x) = N(\varphi_1 + \varphi_4 \vartheta^2 + \varphi_5 \vartheta)\) ist \(R\) von Null verschieden. Daher ist für die drei Werte von \(\vartheta\) \(d_1 + d_4 \vartheta + d_5 \vartheta^2 \equiv 0\) und mithin \(d_1 \equiv d_4 \equiv d_5 \equiv 0\). Demnach ist
\[Q_{21}(x) \equiv (x^{14} + x^7 + 1) Q_7(x) = G^{(k)}_{21}(x), \tag{5.}\]
außer für \(k = 7\) und \(14\). Ist nicht \(t = z\), so ist \(Q_{21}(x) \equiv 0\).

\Head{\SecMark{F86-s11}{§ 11. m = 17, 19}§ 11. \(m = 17, 19\).}
Ist \(m = 17\), so ist für \(k = 1,\penalty300  2,\penalty300  \cdots 8\) nach \Go{de-F86-s7}{§ 7} \(M_6 M_7 M_8 G^{(k)}_{17}(t) \equiv 0\) und mithin nach \Go{de-q-F86-4-6}{(6.)}, \Go{de-F86-s4}{§ 4} \(M_1 M_8 Q(1) (t^{16} - 1) \equiv 0\)\Sic{f724} (weil \(M_6 = t^2 + 1\) in \(t^{16} - 1\) enthalten ist). Daher ist \(Q(1) \equiv 0\) und
\[17^{p-1} \equiv 1 \pmod{p^2}. \tag{1.}\]
Dies ist klar für \(t = z\) und \(t = 2\). Sind aber die 6 Werte von \(t\) verschieden, so kann jeder der beiden Faktoren \(M_8\) und \(M_7 (t^{16} - 1)\) nur für zwei reziproke Werte verschwinden.

Folglich ist identisch
\[G^{(1)} + \cdots + G^{(6)} + G^{(7)} + G^{(8)} \equiv 0,\]
also für \(x = t\) nach \Go{de-F86-s7}{§ 7} \(M_6 M_7 G^{(8)} \equiv 0\), und \(M_8 G^{(8)} \equiv 0\), demnach \(G^{(8)} \equiv 0\) und in derselben Weise \(G^{(7)} \equiv 0\) und \(G^{(6)} \equiv 0\). Für \(t = z\) ergeben sich die Relationen
\[A_k = a_{2k} + a_{3k} - a_{5k} - a_{6k} + a_{8k} \equiv 0.\] \NFolio{F86}{681}Daher ist auch
\[A_{1k} + A_{4k} - A_{3k} - A_{7k} + 4 (A_{2k} + A_{8k}) + 2 A_{5k} + 5 A_{6k} \equiv 15 a_k \equiv 0.\]
Allgemein ergibt sich aus den 8 Kongruenzen \(G^{(k)}(t) \equiv 0\) das Verschwinden der zyklischen Determinante achten Grades
\[|t_{\varkappa+\lambda}| = \prod\limits_{\vartheta} \left(\sum\limits_{\varkappa} t_\varkappa \vartheta^\varkappa\right),\]
wo \(\vartheta\) die 8 Wurzeln der Gleichung \(\vartheta^8 = 1\) durchläuft. Ist \(t = 2\), so erhält man so die auszuschließenden Primzahlen. Für den allgemeinen Fall muß gezeigt werden, daß die in 4 rationale Faktoren zerlegbare Funktion
\[L(x) = |x_{\varkappa+\lambda}|\]
zu \(L(1 - x)\) teilerfremd ist. Dann kann man schließen, daß für jeden der 8 Werte von \(\vartheta\) \(\sum c_\varkappa \vartheta^\varkappa \equiv 0\), also \(c_\varkappa \equiv 0\) und
\[Q_{17}(x) \equiv 0 \tag{2.}\]
ist.

Ist \(m = 19\), so muß, falls \(t = z\) ist,
\[A_k = a_k - a_{3k} - a_{4k} + a_{6k} + a_{7k} - a_{9k} \equiv 0\]
sein. Setzt man, wenn \(l_1, \cdots l_9\) unbestimmte Größen sind
\[\sum l_k A_k = \sum L_k a_k, \quad \sum l_k = L_0,\]
so ist \(L_1 + \cdots + L_9 = 0\) und
\[\begin{aligned} 9 \ldotp 19 l_k = {} & 19 L_0 + 25 L_{1k} - 3 L_{2k} - 21 L_{3k} - 27 L_{4k} + 24 L_{5k} + 39 L_{6k} \\ & + 28 L_{7k} + 4 L_{8k} - 12 L_{9k}. \end{aligned}\]
Ist z. B. \(L_k = 171\), \(L_{2k} = -171\), und sind alle andern \(L_r = 0\), so erhält man
\[\begin{gathered} 28 A_k - 37 A_{2k} + 11 A_{3k} + 36 A_{4k} - 31 A_{5k} - 60 A_{6k} + 25 A_{7k} + 4 A_{8k} + 24 A_9 \\ = 9 \ldotp 19 (a_k - a_{2k}), \end{gathered}\text{\Sic{f725}}\]
und folglich ist \(a_1 \equiv a_2 \equiv \cdots \equiv a_9\),
\[Q_{19}(x) = \frac{1}{18} Q_{19}(1) x \frac{x^{18} - 1}{x - 1}. \tag{3.}\]
Dieselbe Formel gilt aber auch, falls nicht \(t = z\) ist, nur ist dann \(Q(1) \equiv 0\),
\[19^{p-1} \equiv 1 \pmod{p^2}, \tag{4.}\]
und demnach \(Q_{19}(x) \equiv 0\). Dies tritt also sicher ein, wenn \(p = 6n - 1\) ist.

\selectlanguage{german}\frenchspacing
\UnitStart{F87}{1}{1915. Der gemischte Flächeninhalt zweier Ovale}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1915, pp.~387–404}
\NFolio{F87}{387}\ChapTitle{Über den gemischten Flächeninhalt zweier Ovale.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Bewegt sich eine Ebene parallel mit sich selbst durch einen konvexen Körper, so nimmt der Inhalt der Schnittfläche beständig zu bis zu einem Maximum und nimmt dann wieder beständig ab. Möglicherweise bleibt das Maximum für einen Teil der Schnittflächen unverändert; dann bilden diese zusammen einen Zylinder. Diese beiden Sätze hat, auch für Bereiche von mehr Dimensionen, Hr. H. \textsc{Brunn} gefunden und auf ganz elementarem Wege in seiner Dissertation bewiesen (\emph{Über Ovale und Eiflächen, München 1887}; hier mit Br. zitiert). Sie sind nach ihm (Br. III, 4--13) der geometrische Ausdruck der für positive Größen geltenden Ungleichheit
\[\sqrt[n]{(a_1 + b_1)(a_2 + b_2)\cdots(a_n + b_n)} \geq \sqrt[n]{a_1a_2\cdots a_n} + \sqrt[n]{b_1b_2\cdots b_n},\]
worin das Gleichheitszeichen nur dann gilt, wenn \(a_1 : a_2 : \cdots : a_n = b_1 : b_2 \cdots : b_n\)\Sic{f726} oder \(a_\lambda = b_\lambda = 0\) ist. Dieselbe ergibt sich durch Anwendung der Formel von \textsc{Hölder} (\emph{Göttinger Nachr. 1889}) und \textsc{Jensen} (\emph{Acta math.} Bd. 30) auf die konvexe Funktion \(l(1 + e^x)\).

Die Anwendbarkeit jener beiden überaus fruchtbaren Sätze hat \textsc{Minkowski} (\emph{Volumen und Oberfläche, Math. Ann. Bd. 57}; \emph{Werke, Bd. II,} hier mit Mk. zitiert) noch erhöht durch Einführung des Begriffs des \emph{gemischten Inhalts} von zwei Ovalen (vgl. Mk. S. 125). Der erste lautet dann \(M^2 \geq FF'\). Hier sind \(F\) und \(F'\) die Inhalte von zwei Ovalen, die in einer Ebene oder in zwei parallelen Ebenen liegen, und \(M\) ist ihr gemischter Flächeninhalt. Der zweite Satz, für den \textsc{Minkowski} einen strengeren Beweis gegeben hat, besagt, daß nur dann \(M^2 = FF'\) sein kann, wenn die beiden Bereiche \emph{homothetisch} sind.

Einen neuen elementaren Beweis für diese Sätze gibt Hr. \textsc{Blaschke}, \emph{Beweise zu Sätzen von \textsc{Brunn} und \textsc{Minkowski} über die Minimaleigenschaft des Kreises, Jahresbericht der deutschen Mathematiker-Vereinigung, Bd. 23}; er beruht auf der Approximation von Kurven durch ungeschriebene\Sic{f727} Polygone. Mit Recht bemerkt er hier, daß der Beweis von \textsc{Minkowski} für den zweiten Satz schwer zu überblicken ist. Ebenso \NFolio{F87}{388}undurchsichtig ist der strengere Beweis, den Hr. \textsc{Brunn} (\emph{Exakte Grundlagen für eine Theorie der Ovale, Sitzungsber. der Bayer. Akad. 1894, Bd. 24}) für den zweiten Satz entwickelt hat. Es ist mir nun gelungen, diese Beweise durch eine höchst einfache und anschauliche Betrachtung zu ersetzen. Ihr Ausgangspunkt ist der zunächst seltsam erscheinende Gedanke, die Fläche zwischen dem gegebenen Oval und einem es umschließenden Tangentendreieck zu berechnen. Für diese Fläche \(F\) und die entsprechende \(F'\) ist nämlich \(M^2 \leq FF'\), während für die beiden entsprechenden Tangentendreiecke \(M^2 = FF'\) ist.

Um den Satz von \textsc{Minkowski} für zwei gleichgerichtete \(n\)-Ecke zu beweisen, benutzt Hr. \textsc{Blaschke} als Elementarfigur das Viereck, offenbar von dem Gedanken geleitet, zwei gleichgerichtete Dreiecke sind immer ähnlich, für sie ist stets \(M^2 = FF'\), erst für zwei gleichgerichtete Vierecke kann \(M^2 > FF'\) sein.

Ich habe aber bemerkt, daß man auch mit dem Dreieck als Elementarfigur auskommen kann, man muß nur mit der in \(F\), \(F'\) und \(M\) linearen Form \(Fx^2 + 2Mxy + F'y^2\) operieren, und nicht von vornherein mit ihrer in diesen Größen quadratischen Determinante. Die Herleitung wird dann beinahe trivial, man braucht nicht (mit Berufung auf einen Satz von \textsc{Weierstrass}) von der Existenz eines Maximums von \(F'\) bei gegebenem \(F\) und \(M\) auszugehen und spart die etwas gekünstelte Konstruktion auf Seite 220 und 221. Außerdem erhält man bei der Zusammensetzung des \(n\)-Ecks aus Dreiecken eine vollständige Einsicht in die algebraische Seite der Entwicklung und erkennt: Der Inhalt eines veränderlichen \(n\)-Ecks, dessen Seiten denen eines festen \(n\)-Ecks parallel sind, ist eine quadratische Funktion des Ranges \(n - 2\) von den Abständen der Seiten von einem festen Punkte. Ist das feste \(n\)-Eck konvex, so hat diese Funktion den Trägheitsindex 1.

\Head{\SecMark{F87-h6929}{I. Ovale}I. Ovale.}
\Head{\SecMark{F87-s1}{§ 1}§ 1.}
Sind \(P\) und \(P'\) zwei Punkte, \(x\) und \(y\) zwei Zahlen, deren Summe \(x + y = 1\) ist, so verstehe ich unter \(xP + yP'\) den Punkt \(P''\), der die Strecke \(PP'\) nach dem Verhältnis
\[\frac{PP''}{P''P'} = \frac{y}{x}\]
teilt. Sind \(g\) und \(g'\) zwei parallele Gerade (oder Ebenen), so sei \(xg + yg'\) die in der Ebene \((g, g')\) liegende ihnen parallele Gerade (oder Ebene) \(g''\), die ihren Abstand nach dem Verhältnis \(y : x\) teilt, also von \(P''\) durchlaufen wird, wenn sich \(P\) auf \(g\), \(P'\) auf \(g'\) bewegt. \NFolio{F87}{389}Sind \(\mathfrak{K}\) und \(\mathfrak{K}'\) zwei Flächen, die in einer Ebene liegen oder in zwei parallelen Ebenen, so sei \(x\mathfrak{K} + y\mathfrak{K}'\) die Fläche \(\mathfrak{K}''\), die der Punkt \(P''\) durchläuft, wenn \(P\) die Punkte von \(\mathfrak{K}\) durchläuft, \(P'\) die von \(\mathfrak{K}'\). Sind \(\mathfrak{K}\) und \(\mathfrak{K}'\) Ovale, d. h. endliche konvexe Flächen, so ist auch \(\mathfrak{K}''\) ein Oval.

Die Grenzlinie \(\mathfrak{P}\) einer Fläche \(\mathfrak{K}\) wird im positiven Sinne durchlaufen, wenn dabei das Innere von \(\mathfrak{K}\) links liegt. Ist \(\mathfrak{K}\) ein Oval und \(t\) eine Tangente von \(\mathfrak{P}\), so liegt \(\mathfrak{P}\) ganz auf einer Seite von \(t\), und die Tangente \(t\) wird im positiven Sinne durchlaufen, wenn \(\mathfrak{P}\) links von \(t\), also in der von \(t\) begrenzten Halbebene liegt. Die Richtung von \(t\) bestimme ich durch den Winkel \(\varphi\), den \(t\) mit einer festen Richtung bildet.

In einem Punkte \(E\) kann ein Oval mehrere Tangenten haben. Die Tangenten in einer solchen \emph{Ecke} (die positiven Halbstrahlen) erfüllen einen Winkel. Mit Ausnahme seiner Schenkel nenne ich sie uneigentliche Tangenten.

In einer gegebenen Richtung \(\varphi\) aber hat ein Oval nur eine Tangente \(t = t_\varphi\). Daher kann man die gleichgerichteten Tangenten \(t_\varphi\) und \(t'_\varphi\) zweier Ovale \(\mathfrak{P}\) und \(\mathfrak{P}'\) in derselben oder in zwei parallelen Ebenen einander gegenseitig eindeutig zuordnen, ebenso ihre Berührungspunkte \(P\) und \(P'\), wenn auch diese nicht immer eindeutig.

Hat \(t\) mit \(\mathfrak{P}\) eine \emph{Kante} \(XY\) gemeinsam, und \(t'\) mit \(\mathfrak{P}'\) die Kante \(X'Y'\), so kann jeder Punkt von \(XY\) jedem Punkte von \(X'Y'\) zugeordnet werden. Ebenso können einer Ecke \(E\) von \(\mathfrak{P}\) alle Punkte eines Bogens von \(\mathfrak{P}'\) entsprechen. Die Punkte einer Kante \(XY\) nenne ich uneigentliche Punkte, \(X\) und \(Y\) selbst ausgenommen.

Zu je zwei entsprechenden Tangenten \(t\) und \(t'\) bestimme man die Gerade \(t'' = xt + yt'\). Die von \(t''\) umhüllte Linie bezeichne ich mit \(\mathfrak{P}'' = x\mathfrak{P} + y\mathfrak{P}'\). Sie ist stets und nur dann die Grenzlinie der Fläche \(x\mathfrak{K} + y\mathfrak{K}'\), wenn \(x\) und \(y\) positiv sind. Unter dieser Voraussetzung, die ich von hier an mache, ist daher \(\mathfrak{P}''\) ein Oval. Betrachtet man \(t''\) als mit \(t\) gleichgerichtet, so besteht die Fläche \(\mathfrak{K}''\) aus den gemeinsamen Punkten der Halbebenen, die von den so orientierten Geraden \(t''\) begrenzt werden. Wie leicht zu sehen (Mk. S. 177), hat diese Fläche \Sperr{jede} der Geraden \(t''\) zur Tangente (vgl. dagegen Mk. S. 107). Ich werde von jetzt an \(\mathfrak{K}\) als die Fläche \(\mathfrak{P}\) bezeichnen.

Liegen \(\mathfrak{P}\) und \(\mathfrak{P}'\) in zwei verschiedenen parallelen Ebenen \(\mathfrak{E}\) und und\Sic{f728} \(\mathfrak{E}'\), so liegt \(\mathfrak{P}'' = x\mathfrak{P} + y\mathfrak{P}'\) in der Ebene \(\mathfrak{E}'' = x\mathfrak{E} + y\mathfrak{E}'\), und ist der Durchschnitt von \(\mathfrak{E}''\) mit der Fläche, die von den Ebenen \((t, t')\) umhüllt wird. Diese Fläche ist zwischen \(\mathfrak{E}\) und \(\mathfrak{E}'\) die (nach Oberfläche und Volumen) kleinste durch \(\mathfrak{P}\) und \(\mathfrak{P}'\) gehende konvexe Fläche (Br. III, 14, 15).

\NFolio{F87}{390}Sind \(u\), \(u'\) und \(u'' = xu + yu'\) drei andere entsprechende Tangenten der Ovale \(\mathfrak{P}\), \(\mathfrak{P}'\) und \(\mathfrak{P}''\), und ist \(V\) der Schnittpunkt von \(t\) und \(u\), \(V'\) der von \(t'\) und \(u'\), so liegt der Punkt \(V'' = xV + yV'\) sowohl auf \(t''\), wie auf \(u''\). Ist \(u = t_{(\varphi + d\varphi)}\), so ist daher \(P'' = xP + yP'\) der Berührungspunkt von \(t''\), wenn \(P\) und \(P'\) die entsprechenden Berührungspunkte von \(t\) und \(t'\) sind. Demnach erhält man die Punkte von \(\mathfrak{P}''\), indem man zu je zwei entsprechenden Punkten \(P\) und \(P'\) von \(\mathfrak{P}\) und \(\mathfrak{P}'\) den Punkt \(P'' = xP + yP'\) bestimmt (Mk. 25).

Drei Tangenten von \(\mathfrak{P}\) bilden ein Dreieck \(\mathfrak{Q}\) mit den Ecken \(U\), \(V\), \(W\). Die beiden Flächen \(\mathfrak{P}\) und \(\mathfrak{Q}\) haben entweder kein Flächenstück gemeinsam oder \(\mathfrak{P}\) liegt ganz innerhalb \(\mathfrak{Q}\). Je nachdem nenne ich \(\mathfrak{Q}\) ein \emph{anschließendes} oder ein \emph{umschließendes} Dreieck, im letzteren Falle auch ein \emph{Kappendreieck}. Die (positiven) Längen der Seiten von \(\mathfrak{Q}\) seien \(u\), \(v\), \(w\). Analoge Bezeichnungen brauche ich für die entsprechenden Dreiecke \(\mathfrak{Q}'\) und \(\mathfrak{Q}''\) in \(\mathfrak{E}'\) und \(\mathfrak{E}''\). Da die entsprechenden Seiten dieser Dreiecke parallel sind, so sind sie homothetisch, d. h. das eine kann durch Dilatation oder Translation in das andere übergeführt werden. Die drei Geraden \(UU'U''\), \(VV'V''\), \(WW'W''\) schneiden sich in einem Punkte, dem Ähnlichkeitszentrum
\[S = \frac{uU' - u'U}{u - u'} = \frac{uV' - u'V}{u - u'} = \frac{vU' - v'U}{v - v'},\]
und es ist \(u'' = xu + yu'\).

\Head{\SecMark{F87-s2}{§ 2}§ 2.}
Ist \(\mathfrak{Q}\) ein bestimmtes Kappendreieck von \(\mathfrak{P}\), so schneide die Tangente von \(\mathfrak{P}\) in \(P\) (der positive Halbstrahl) die Begrenzung von \(\mathfrak{Q}\) in \(Q\). Dann nenne ich die (positive) Strecke \(PQ = t = t(\varphi)\) die Länge der Tangente. Ist \(PR = t(\varphi + d\varphi)\), so ist \(\frac{1}{2}t^2d\varphi\) der Inhalt des Dreiecks \(PQR\). Folglich ist
\[\frac{1}{2}\int t^2d\varphi = G - F,\]
wo \(G\) und \(F\) die Flächen von \(\mathfrak{Q}\) und \(\mathfrak{P}\) sind. Das Integral erstreckt sich von 0 bis \(2\pi\).

Dem Tangentendreieck \(PQR\) von \(\mathfrak{P}\) entspricht in \(\mathfrak{P}'\) und \(\mathfrak{P}''\) das Dreieck \(P'Q'R'\) und \(P''Q''R''\). Liegt \(P\) zwischen den Berührungspunkten \(A\) und \(C\) von \(VW\) und \(VU\), so schneidet \(t\) die Seite \(VW\). Dann liegt \(P'\) zwischen \(A'\) und \(C'\), und folglich schneidet \(t'\) die Seite \(V'W'\). Daher ist \(t'' = xt + yt'\) und
\[G'' - F'' = \frac{1}{2}\int(xt + yt')^2d\varphi.\] \NFolio{F87}{391}% the drawing on p. 391 of the paper of 1915, redrawn after the print
\begin{tikzpicture}[x=.0098cm,y=-.0098cm,line width=.45pt,font=\itshape\small,color=Ink]
\draw (232,60) -- (68,566) -- (1073,566) -- cycle;
\draw (470,566) .. controls (546,566) and (612,532) .. (628,458) .. controls (643,390) and (573,265) .. (470,203.2)
 .. controls (419,172) and (365,158) .. (305,158) .. controls (245,158) and (189,193) .. (172,245.2)
 .. controls (158,288) and (179,356) .. (212,418) .. controls (262,514) and (355,566) .. (470,566);
\draw (200.2,158) -- (305,158); \draw (660,317.5) -- (628,458);
\draw (212,418) -- (290,566); \draw (223,438) -- (310,566);
\draw[->] (115,283) -- (93,352); \draw[->] (207,462) -- (228,507); \draw[->] (313,484) -- (354,515); \draw[->] (474,240) .. controls (463,224) and (450,216) .. (433,209);
\node[above] at (235,58) {U}; \node[below left,inner sep=2pt] at (66,570) {V}; \node[right] at (1073,562) {W};
\node[below] at (276,568) {Q}; \node[below] at (322,568) {R}; \node[below] at (472,568) {A};
\node[above right,inner sep=1.5pt] at (472,200) {B}; \node[left] at (166,243) {C}; \node[above right,inner sep=1pt] at (217,418) {P};
\end{tikzpicture}%

Nun ist \(2G = uv\sin\gamma\) und \(2G'' = (ux + u'y)(vx + v'y)\sin\gamma\), also weil \(u : u' = v : v'\) ist,
\[G'' = (cx + c'y)^2, \tag{1.}\]
wo \(c\) und \(c'\) positiv sind, und
\[G = c^2, \quad G' = c'^2 \tag{2.}\]
ist.

Die quadratische Form\FA{q-F87-2-3}
\[F''(x, y) = (cx + c'y)^2 - \frac{1}{2}\int(xt + yt')^2d\varphi = Fx^2 + 2Mxy + F'y^2 \tag{3.}\]
ist gleich dem Inhalte \(F''\) der Fläche \(\mathfrak{P}''\), wenn \(x\) und \(y\) positive Größen sind, deren Summe 1 ist. Dadurch sind ihre Koeffizienten\FA{q-F87-2-4}
\[F = c^2 - \frac{1}{2}\int t^2d\varphi, \quad F' = c'^2 - \frac{1}{2}\int t'^2d\varphi, \quad M = cc' - \frac{1}{2}\int tt'd\varphi \tag{4.}\]
völlig bestimmt. Die Form selbst aber ist für beliebige Werte von \(x\) und \(y\) durch die Gleichung \Go{de-q-F87-2-3}{(3.)} definiert, hat dann aber nicht mehr dieselbe geometrische Bedeutung.

Die so definierte Größe \(M = M(\mathfrak{P}, \mathfrak{P}')\) heißt der \emph{gemischte Flächeninhalt} von \(\mathfrak{P}\) und \(\mathfrak{P}'\). Die Formel \Go{de-q-F87-2-4}{(4.)} für \(M\) zeigt, daß \(M\) bei jeder Translation von \(\mathfrak{P}\) ungeändert bleibt, auch bei einer Parallelverschiebung nach einer anderen Ebene, aber nicht notwendig wie \(F = M(\mathfrak{P}, \mathfrak{P})\), auch bei einer Rotation.

Da \(F\) und \(F'\) positiv sind, so kann \(F''(x, y)\) positive Werte annehmen. Für\FA{q-F87-2-5}
\[-\frac{y}{x} = \frac{c}{c'} = \frac{u}{u'} = \frac{v}{v'} = \frac{w}{w'} \tag{5.}\] \NFolio{F87}{392}ist \(F''\) negativ, ausgenommen nur, wenn für diesen Wert das Integral verschwindet, also auch \(F''(c', -c) = 0\) ist. Daher ist \(F''(x, y)\) eine indefinite Form, ihre Determinante ist negativ, es ist
\[M^2 \geq FF'. \tag{6.}\]
Ist \(M^2 = FF'\), so verschwinden notwendig die Ausdrücke von \(G''\) und \(F''\) für den Wert \Go{de-q-F87-2-5}{(5.)}, und zwar auch die Form \(F''\) von der zweiten Ordnung, weil ihre Determinante Null ist. Das Verhältnis \(c : c' = \sqrt{F} : \sqrt{F'}\) hängt also nur von \(\mathfrak{P}\) und \(\mathfrak{P}'\) ab, aber nicht von der Wahl des Kappendreiecks.

Durch Dilatation entstehe aus \(\mathfrak{P}'\) das mit \(\mathfrak{P}'\) homothetische Oval \(\mathfrak{R} = \frac{c}{c'}\mathfrak{P}'\). Dann sind je zwei entsprechende umschließende Dreiecke von \(\mathfrak{P}\) und \(\mathfrak{R}\) kongruent. Von zwei entsprechenden Kappenvierecken enthält jedes zwei (von drei der Seiten gebildete) umschließende und zwei anschließende Dreiecke. Aus der Kongruenz der entsprechenden umschließenden Dreiecke folgt die der anschließenden.

Bringt man durch eine Translation das Dreieck \(UVW\) mit dem entsprechenden um \(\mathfrak{R}\) zur Deckung, so fallen je zwei entsprechende Tangenten zusammen, und folglich sind \(\mathfrak{P}\) und \(\mathfrak{P}'\) homothetisch. Die Verbindungslinien von je zwei entsprechenden eigentlichen Punkten \(P\) und \(P'\) gehen alle durch das Ähnlichkeitszentrum
\[S = \frac{cP' - c'P}{c - c'},\]
die Linie
\[\frac{c\mathfrak{P}' - c'\mathfrak{P}}{c - c'}\]
reduziert sich auf einen Punkt. Sind umgekehrt \(\mathfrak{P}\) und \(\mathfrak{P}'\) homothetisch, so ist \(M^2 = FF'\).

I. \emph{Sind \(F\) und \(F'\) die Inhalte zweier Ovale \(\mathfrak{P}\) und \(\mathfrak{P}'\), und ist \(M\) ihr gemischter Flächeninhalt, so ist \(M^2 \geq FF'\), und stets und nur dann \(M^2 = FF'\), wenn \(\mathfrak{P}\) und \(\mathfrak{P}'\) homothetisch sind.}

Nach der Ungleichheit \(F''(c', -c) \leq 0\) oder
\[2\sqrt{GG'}M \geq FG' + F'G \tag{7.}\]
ist \(M > 0\) und demnach (Br.)
\[\sqrt{F''} \geq x\sqrt{F} + y\sqrt{F'}. \tag{8.}\]

Nach der Ungleichheit\FA{q-F87-2-9}
\[2\sqrt{GG'}(M - \sqrt{FF'}) \geq (\sqrt{FG'} - \sqrt{F'G})^2 \tag{9.}\]
ist ferner \(M \geq \sqrt{FF'}\) und nur dann \(M^2 = FF'\), wenn für je zwei entsprechende Kappendreiecke \(G : G' = F : F'\) ist. Dies ist aber, wie \NFolio{F87}{393}oben gezeigt, nur möglich, wenn \(\mathfrak{P}\) und \(\mathfrak{P}'\) homothetisch sind. Ist dies nicht der Fall, so kann man auf diese Ungleichheit \Go{de-q-F87-2-9}{(9.)} die Betrachtungen Mk. 23 und 26 (Schluß) anwenden, und damit auch den Fall erledigen, wo \(\mathfrak{P}\) und \(\mathfrak{P}'\) nicht aus Stücken analytischer Kurven bestehen. (Vgl. auch H. A. \textsc{Schwarz}, \emph{Math. Abh. II, S. 339.})

\Head{\SecMark{F87-s3}{§ 3}§ 3.}
Sind \(\mathfrak{P}_1\), \(\mathfrak{P}_2, \cdots \mathfrak{P}_n\) \(n\) Ovale in parallelen Ebenen, und sind \(x_1\), \(x_2, \cdots x_n\) positive Größen, deren Summe 1 ist, so ergibt sich für den Flächeninhalt \(F\) des Ovals \(\mathfrak{P} = x_1\mathfrak{P}_1 + x_2\mathfrak{P}_2 + \cdots + x_n\mathfrak{P}_n\) in derselben Weise wie oben
\[F = (c_1x_1 + \cdots + c_nx_n)^2 - \frac{1}{2}\int(x_1t_1 + \cdots + x_nt_n)^2d\varphi = h^2 - G. \tag{1.}\]
Ist
\[F = \sum a_{\varkappa\lambda}x_\varkappa x_\lambda, \quad G = \sum b_{\varkappa\lambda}x_\varkappa x_\lambda, \quad h = \sum c_\lambda x_\lambda,\]
so sind die Koeffizienten
\[a_{\varkappa\lambda} = M(\mathfrak{P}_\varkappa, \mathfrak{P}_\lambda)\]
der quadratischen Form \(F\) alle positiv, ebenso die der linearen Form \(h\), worin
\[c_\varkappa c_\lambda = M(\mathfrak{Q}_\varkappa, \mathfrak{Q}_\lambda)\]
ist. Endlich ist \(G\) eine nicht negative Form, deren Koeffizienten
\[b_{\varkappa\lambda} = c_\varkappa c_\lambda - a_{\varkappa\lambda} = \frac{1}{2}\int t_\varkappa t_\lambda d\varphi\]
auch alle positiv sind. Ist \(s\) der Rang der Form \(G\), so kann sie in \(y_1^2 + y_2^2 \cdots + y_s^2\)\Sic{f729} transformiert werden, wo \(y_1,\penalty300  y_2,\penalty300  \cdots y_s\) unabhängige lineare Funktionen von \(x_1\), \(x_2, \cdots x_n\) sind.

Ist \(y_0\) eine von diesen unabhängige Variable, so ist \(F\) unter der Form \(y_0^2 - y_1^2 - \cdots - y_s^2\) enthalten. Nun lautet das Trägheitsgesetz der quadratischen Formen in seiner allgemeinsten Gestalt:

\emph{Eine reelle quadratische Form \(H\) lasse sich in \(p + q\) Quadrate unabhängiger reeller linearer Funktionen zerlegen, von denen \(p\) positiv und \(q\) negativ sind. Für eine andere Form \(H'\) mögen \(p'\) und \(q'\) dieselbe Bedeutung haben. Ist dann \(H'\) unter \(H\) enthalten, so ist \(p \geq p'\) und \(q \geq q'\). Enthalten sich \(H\) und \(H'\) gegenseitig, so ist \(p = p'\) und \(q = q'\).}

Daher kann der Trägheitsindex \(p\) von \(F\) nur 1 oder 0 sein. Im letzteren Falle würde \(F\) nur negative Werte darstellen. Da aber die Koeffizienten von \(F\) alle positiv sind, so ist \(p = 1\). Dies Resultat leitet \textsc{Minkowski} (Mk. § 39) aus dem Satze ab:

\emph{Sei \(F(x_1, \cdots x_n) = \sum a_{\varkappa\lambda}x_\varkappa x_\lambda\) eine reelle quadratische Form, die für \(x_1 = c_1, \cdots x_n = c_n\) den positiven Wert \(F'\) hat, und sei \(M = \sum a_{\varkappa\lambda}c_\varkappa x_\lambda\). Ist dann stets \(M^2 \geq FF'\), so hat \(F\) den Trägheitsindex} 1.

\NFolio{F87}{394}Geht eine reelle quadratische Form \(H\) durch eine reelle lineare Substitution der Determinante \(\pm 1\) in \(s_1y_1^2 + \cdots + s_ny_n^2\) über, so ist die Determinante von \(H\)
\[D = s_1s_2\cdots s_n.\]
Von den Größen \(s_1\), \(s_2, \cdots s_n\) sind \(p\) positiv, \(q\) negativ und \(n - p - q\) Null. Ist \(D\) von Null verschieden, so ist \(n = p + q\), und \(D\) hat das Zeichen \((-1)^q = (-1)^{n-p}\). In jedem Falle ist folglich\FA{q-F87-3-2}
\[(-1)^{n-p}D = (-1)^qD \geq 0. \tag{2.}\]
Für die Form \(F\) ergibt sich daher (Mk. § 39) das Resultat:

II. \emph{Die quadratische Form \(F = \sum M(\mathfrak{P}_\varkappa, \mathfrak{P}_\lambda)x_\varkappa x_\lambda\) hat den Trägheitsindex} 1. \emph{Ist \(A\) ihre Determinante, so ist}\FA{q-F87-3-3}
\[(-1)^{n-1}A \geq 0. \tag{3.}\]

\Head{\SecMark{F87-s4}{§ 4}§ 4.}
Ich will jetzt zeigen, daß nur dann \(A = 0\) ist, wenn man den beiden Gleichungen \(G = 0\) und \(h = 0\) durch reelle Werte \(x_1 = a_1, \cdots x_n = a_n\) genügen kann, die nicht alle Null sind. Da \(G\) eine nicht negative Form ist, so kann nur an solchen Stellen \(G = 0\) sein, wo auch alle Ableitungen von \(G\) verschwinden. Die Bedingungen \(G = h = 0\) sind daher mit den Gleichungen
\[\frac{\partial F}{\partial x_1} = 0, \cdots \frac{\partial F}{\partial x_n} = 0, \quad h = 0 \tag{1.}\]
identisch. Ist \(r\) der Rang von \(F\), so sind unter den \(n\) Ableitungen von \(F\) genau \(r\) unabhängig. Ist \(A = 0\), so ist \(r < n\). Ist \(r < n - 1\), so ist die Anzahl der unabhängigen unter jenen \(n + 1\) homogenen linearen Gleichungen zwischen \(n\) Unbekannten kleiner als \(n\), und daher haben sie stets eine Lösung. Ist \(r = n - 1\), so sind die Unterdeterminanten \(A_{\varkappa\lambda}\) von \(A\) nicht alle Null, und weil \(A = 0\) ist, ist \(A_{\varkappa\lambda} = \pm a_\varkappa a_\lambda\). Hier sind \(a_1, \cdots a_n\) reelle Werte, für welche die \(n\) Ableitungen von \(F\) verschwinden. Setzt man \(x_\lambda = 0\), so erhält man aus \(F\) eine unter \(F\) enthaltene Form von \(n - 1\) Variabeln, die nach dem Trägheitsgesetz und weil \(a_{\varkappa\varkappa} > 0\) ist, den Trägheitsindex 1 hat. Nach \Go{de-q-F87-3-2}{(2.)} \Go{de-F87-s3}{§ 3} ist daher
\[(-1)^nA_{\lambda\lambda} \geq 0, \quad A_{\varkappa\lambda} = (-1)^na_\varkappa a_\lambda.\]

Nun ist
\[(-1)^nB = |-b_{\varkappa\lambda}| = |a_{\varkappa\lambda} - c_\varkappa c_\lambda| = A - \sum A_{\varkappa\lambda}c_\varkappa c_\lambda = 0 - (-1)^n\sum a_\varkappa a_\lambda c_\varkappa c_\lambda.\] \NFolio{F87}{395}Da aber \(G\) eine nicht negative Form ist, so ist ihre Determinante \(B \geq 0\). Die Gleichung
\[B = -\left(\sum c_\lambda a_\lambda\right)^2\]
erfordert daher, daß \(0 = B\) und \(0 = \sum c_\lambda a_\lambda = h(a_1, \cdots a_n)\) ist.

In einem zweiten Beweise, der einen schärferen Einblick gibt, will ich weniger voraussetzen, nämlich nur, daß\FA{q-F87-4-2}
\[\sum b_{\lambda\lambda} < \sum c_\lambda^2 = c \tag{2.}\]
ist, und daß \(G\) eine nicht negative Form ist; und ich will mehr beweisen, nämlich, daß \Sperr{jede} Lösung der Gleichungen\FA{q-F87-4-3}
\[\frac{\partial F}{\partial x_1} = 0, \cdots \frac{\partial F}{\partial x_n} = 0 \tag{3.}\]
auch die Gleichung \(h = 0\) befriedigt.

Ich betrachte zuerst den Fall, wo \(b_{\varkappa\lambda} = 0\) ist, falls \(\varkappa\) von \(\lambda\) verschieden ist, also \(G = \sum b_\lambda x_\lambda^2\), \(b_\lambda \geq 0\) ist. Dann lauten die Gleichungen \Go{de-q-F87-4-3}{(3.)}
\[b_\lambda x_\lambda = hc_\lambda.\]
Daher ist
\[\sum b_\lambda x_\lambda^2 = h^2, \quad \sum b_\lambda^2x_\lambda^2 = ch^2, \quad \sum b_\lambda(c - b_\lambda)x_\lambda^2 = 0.\]
In der letzten Summe ist aber kein Glied negativ, weil \(c > \sum b_\lambda \geq b_\lambda\) ist. Folglich ist
\[b_\lambda x_\lambda = 0, \quad hc_\lambda = 0, \quad h = 0,\]
weil nach \Go{de-q-F87-4-2}{(2.)} \(c > \sum b_\lambda \geq 0\) ist.

Auf diesen speziellen Fall \(b_{\varkappa\lambda} = 0\) läßt sich der allgemeine durch eine reelle orthogonale Substitution zurückführen. Durch eine solche kann man die nicht negative Form \(G\) in \(\sum b_\lambda y_\lambda^2\) transformieren. Wird dann \(h = \sum c_\lambda x_\lambda = \sum d_\lambda y_\lambda\), so ist \(\sum d_\lambda^2 = \sum c_\lambda^2 = c\). Die Größen \(b_\lambda\) \((\geq 0)\) sind die Wurzeln der Gleichung \(|b_{\varkappa\lambda} - se_{\varkappa\lambda}| = 0\). Daher ist \(\sum b_\lambda = \sum b_{\lambda\lambda} < 0\)\Sic{f730}.

Ist \(\sum c_\lambda a_\lambda = 0\), so können die Größen \(a_\lambda\) nicht alle dasselbe Zeichen haben. Seien etwa \(a_1, \cdots a_m\) positiv, \(a_{m+1}, \cdots a_n\) negativ,
\[\begin{gathered} a_1 + \cdots + a_m = a, \quad a_{m+1} + \cdots + a_n = a' \\ \frac{1}{a}(a_1\mathfrak{P}_1 + \cdots + a_m\mathfrak{P}_m) = \mathfrak{P}, \quad \frac{1}{a'}(a_{m+1}\mathfrak{P}_{m+1} + \cdots + a_n\mathfrak{P}_n) = \mathfrak{P}'. \end{gathered}\]
Ist dann \(x + y = 1\), \(x \geq 0\), \(y \geq 0\), so ist der Inhalt der Fläche \(x\mathfrak{P} + y\mathfrak{P}'\)\NFolio{F87}{396}
\[\begin{gathered} \left((a_1c_1 + \cdots + a_mc_m)\frac{x}{a} + (a_{m+1}c_{m+1} + \cdots + a_nc_n)\frac{y}{a'}\right)^2 \\ -\frac{1}{2}\int\left((a_1t_1 + \cdots + a_mt_m)\frac{x}{a} + (a_{m+1}t_{m+1} + \cdots + a_nt_n)\frac{y}{a'}\right)^2d\varphi \\ = h_0(x, y)^2 - G_0(x, y). \end{gathered}\]
Die nicht negativen Formen \(h_0^2\) und \(G_0\) verschwinden für \(x = a\), \(y = a'\). Daher müssen, wie oben gezeigt, \(\mathfrak{P}\) und \(\mathfrak{P}'\) homothetisch sein. Es ist also
\[(-1)^{n-1}|M(\mathfrak{P}_\varkappa, \mathfrak{P}_\lambda)| \geq 0, \tag{4.}\]
und stets und nur dann \(= 0\), wenn unter den Kurven \(x_1\mathfrak{P}_1 + \cdots + x_n\mathfrak{P}_n\) \((x_1 + \cdots + x_n = 1,\penalty300  x_1 \geq 0,\penalty300  \cdots x_n \geq 0)\) zwei homothetisch (oder identisch) sind, die verschiedenen (positiven) Werte von \(x_1, \cdots x_n\) entsprechen. Läßt man für \(x_1, \cdots x_n\) auch negative Werte zu, so kann man auch sagen, daß eine der Kurven \(x_1\mathfrak{P}_1 + \cdots + x_n\mathfrak{P}_n\) sich auf einen Punkt \(S\) reduziert, den Ähnlichkeitspunkt von \(\mathfrak{P}\) und \(\mathfrak{P}'\), der auch unendlich fern liegen kann.

\Head{\SecMark{F87-s5}{§ 5}§ 5.}
Ist \(\mathfrak{P}'\) der Einheitskreis, so ist \(2M(\mathfrak{P}, \mathfrak{P}') = l\) der Umfang von \(\mathfrak{P}\) (Mk. § 28). Denn sind \(\xi\), \(\eta\) die rechtwinkligen Koordinaten von \(P\), und \(\xi'\), \(\eta'\) die von \(P'\), so sind \(x\xi + y\xi'\), \(x\eta + y\eta'\) die von \(xP + yP'\). Nun ist
\[2F = \int(\xi d\eta - \eta d\xi),\]
erstreckt über \(\mathfrak{P}\). Als unabhängige Variable wähle man den Winkel \(\varphi\) der Tangente mit der positiven Ordinatenachse. Wendet man diese Formel auf \(x\mathfrak{P} + y\mathfrak{P}'\) an, so erhält man\FA{q-F87-5-1}
\[2M = \int(\xi d\eta' - \eta d\xi') = \int(\xi'd\eta - \eta'd\xi). \tag{1.}\]
Die beiden Integrale sind einander gleich, weil (Mk. § 18) ihre Differenz
\[\int d(\xi\eta' - \eta\xi') = 0\]
ist. Ist nun \(\mathfrak{P}'\) der mit dem Radius 1 um den Koordinatenanfang beschriebene Kreis, so ist
\[\xi' = \cos\varphi, \quad \eta' = \sin\varphi, \quad d\xi = -\sin\varphi ds, \quad d\eta = \cos\varphi ds\]
und mithin nach der zweiten Formel \Go{de-q-F87-5-1}{(1.)}
\[2M = \int ds = l.\]

Für \(n = 3\) ist nach \Go{de-q-F87-3-3}{(3.)} \Go{de-F87-s3}{§ 3}\FA{q-F87-5-2}
\[a_{11}a_{23}^2 - 2a_{12}a_{23}a_{13} + a_{22}a_{13}^2 \leq a_{33}(a_{11}a_{22} - a_{12}^2) \leq 0, \tag{2.}\]

Daher verschwindet der Ausdruck links stets und nur dann, wenn \(\mathfrak{P}_1\) und \(\mathfrak{P}_2\) homothetisch sind. Denn ist \(a_{12} = \sqrt{a_{11}a_{22}}\), so wird er \NFolio{F87}{397}gleich \((a_{23}\sqrt{a_{11}} - a_{13}\sqrt{a_{22}})^2 \geq 0\), also \(= 0\), weil er immer \(\leq 0\) ist. Jedes Oval \(\mathfrak{P}_3\) liefert demnach ein Wertsystem \(y : x = -a_{13} : a_{23}\), wofür \(a_{11}x^2 + 2a_{12}xy + a_{22}y^2 \leq 0\) ist.

Ist z. B. \(\mathfrak{Q}\) eine (gerade) Strecke der Länge \(k\), so ist
\[M(\mathfrak{P}, \mathfrak{Q}) = \frac{1}{2}kl, \tag{3.}\]
wo \(l\) der Abstand der beiden mit \(k\) parallelen Tangenten von \(\mathfrak{P}\) ist. Daher ist\FA{q-F87-5-4}
\[Fl'^2 - 2Ml'l + F'l^2 \leq 0, \tag{4.}\]
und nur dann \(= 0\), wenn \(\mathfrak{P}\) und \(\mathfrak{P}'\) homothetisch sind. Nach \Go{de-q-F87-2-5}{(5.)} \Go{de-F87-s2}{§ 2} gilt diese Ungleichheit allgemein, wenn \(l\) eine Seite eines umschließenden (aber nicht eines anschließenden) Tangentendreiecks von \(\mathfrak{P}\) ist (und \(l'\) die entsprechende Strecke für \(\mathfrak{P}'\)). Auch kann \(l(= u + v + w)\) der Umfang eines Tangentendreiecks \(\mathfrak{Q}\) sein, oder \(l = \sqrt{G}\).

Ist \(\mathfrak{P}_3\) der Einheitskreis, so sind \(2a_{13}\) und \(2a_{23}\) die Perimeter von \(\mathfrak{P}_1\) und \(\mathfrak{P}_2\). Demnach kann \(l\) in \Go{de-q-F87-5-4}{(4.)} auch der Umfang von \(\mathfrak{P}\) sein. Diese einfache Herleitung einer Ungleichheit, die sich aus den Formeln (54.) und (55.) des Hrn. \textsc{Blaschke} ergibt, hat mir Hr. I. \textsc{Schur} mitgeteilt.

Endlich kann \(l\) auch der Umfang oder die Quadratwurzel aus dem Inhalt einer beliebigen \emph{Kappe} \(\mathfrak{Q}\) von \(\mathfrak{P}\) sein. So nennt \textsc{Minkowski} eine \(\mathfrak{P}\) umschließende endliche Fläche, wenn jede eigentliche Tangente von \(\mathfrak{Q}\) auch eine Tangente von \(\mathfrak{P}\) ist.

Sind nämlich \(F\) und \(G\) die Inhalte von \(\mathfrak{P}\) und \(\mathfrak{Q}\), und ist \(t\) das Stück der Tangente von \(\mathfrak{P}\) von ihrem Berührungspunkte bis zu ihrem Schnittpunkte \(Q\) mit \(\mathfrak{Q}\), so ist
\[G - F = \frac{1}{2}\int t^2d\varphi.\]
Ist \(\mathfrak{P} = x_1\mathfrak{P}_1 + \cdots + x_n\mathfrak{P}_n\), so ist auch \(\mathfrak{Q} = x_1\mathfrak{Q}_1 + \cdots + x_n\mathfrak{Q}_n\) und
\[F(x_1, \cdots x_n) = G(x_1, \cdots x_n) - \frac{1}{2}\int(t_1x_1 + \cdots + t_nx_n)^2d\varphi, \tag{5.}\]
und jede Lösung der Gleichungen \(\frac{\partial F}{\partial x_\lambda} = 0\) genügt auch den Gleichungen \(\frac{\partial G}{\partial x_\lambda} = 0\). Ist \(n = 2\), und sind \(l_1\) und \(l_2\) die Perimeter von \(\mathfrak{Q}_1\) und \(\mathfrak{Q}_2\), so ist nach \Go{de-q-F87-5-4}{(4.)} \(G(l_2, -l_1) \leq 0\), und folglich ist auch \(F(l_2, -l_1) < 0\)\Sic{f731}.

Die Formel \Go{de-q-F87-2-9}{(9.)} \Go{de-F87-s2}{§ 2} macht die beiden Sätze des Hrn. \textsc{Brunn} unmittelbar evident. Von seinen Ausführungen kann nur der Beweis für den ersten Satz als elementar und durchsichtig gelten. Besonders \NFolio{F87}{398}interessant erscheint mir daher die Bemerkung des Hrn. I. \textsc{Schur}, daß man jene Formel aus dem ersten Satze direkt ableiten und so den Beweis des zweiten Satzes auf den des ersten zurückführen kann.

Ist nämlich \(\mathfrak{Q}\) eine Kappe von \(\mathfrak{P}\), \(\mathfrak{Q}'\) die entsprechende Kappe von \(\mathfrak{P}'\), so ist, wie leicht zu sehen (Mk. S. 224; \textsc{Blaschke}, S. 221),
\[M(\mathfrak{P}, \mathfrak{Q}') = M(\mathfrak{Q}, \mathfrak{Q}').\]
Ist \(\mathfrak{Q}\) ein Dreieck und sind \(G\) und \(G'\) die Inhalte von \(\mathfrak{Q}\) und \(\mathfrak{Q}'\), so ist \(M(\mathfrak{Q}, \mathfrak{Q}') = \sqrt{GG'}\). Wählt man also in der Formel \Go{de-q-F87-5-2}{(2.)}, die nach der Methode Mk. S. 260 erhalten werden kann, für \(\mathfrak{P}_3\) das Dreieck \(\mathfrak{Q}\), so wird \(a_{13} = a_{33} = G\), \(a_{23} = \sqrt{GG'}\), und sie geht in die Ungleichheit \Go{de-q-F87-2-9}{(9.)} \Go{de-F87-s2}{§ 2} über. Man erhält diese sogar in der verschärften Form
\[(2\sqrt{GG'} - \sqrt{FF'} - M)(M - \sqrt{FF'}) \geq (\sqrt{FG'} - \sqrt{F'G})^2. \tag{6.}\]

Eine ähnliche Bemerkung knüpft sich an die geistreichen, aber viel angefochtenen Beweise \textsc{Steiners} über den Kreis. Nach dem ersten Satze des Hrn. \textsc{Brunn} ist \(l^2 \geq 4\pi F\), wenn \(l\) der Umfang und \(F\) der Inhalt einer Fläche \(\mathfrak{P}\) ist. Ist nun \(\mathfrak{P}\) kein Kreis, so kann nicht \(l^2 = 4\pi F\) sein. Denn sonst könnte man nach \textsc{Steiner} eine Fläche \(\mathfrak{P}'\) konstruieren, wofür \(l = l'\) und \(F < F'\), also \(l'^2 < 4\pi F'\) wäre.

\Head{\SecMark{F87-h6977}{II. Polygone}II. Polygone.}
\Head{\SecMark{F87-s6}{§ 6}§ 6.}
Die positive Richtung \(\varrho\) auf einer orientierten Geraden wird durch zwei verschiedene Punkte \(AB\) in dieser Reihenfolge definiert. Der positive Drehungssinn einer orientierten Ebene wird durch drei Punkte \(ABC\), die nicht auf einer Geraden liegen, in dieser Reihenfolge definiert, oder durch zwei Richtungen \(\varrho\sigma\), die nicht gleich oder entgegengesetzt sind, und zwar ist der Drehungssinn
\[ABC = AB, AC = BCA = BC, BA = CAB = CA, CB.\]

In einer orientierten Ebene sei gegeben ein Punkt \(O\) und \(n\) durch \(O\) gehende orientierte Gerade \(\varrho_1,\penalty300  \varrho_2,\penalty300  \cdots \varrho_n\). Eine solche Figur nenne ich einen \emph{Achsenstern}. Zu seiner Bestimmung gehört das \emph{Zentrum} \(O\), die \(n\) Richtungen, und die (willkürlich aber fest) gewählte \emph{zyklische Reihenfolge}, in der sie mit \(\varrho_1,\penalty300  \varrho_2,\penalty300  \cdots \varrho_n\) bezeichnet sind. Ich nehme an, daß zwei aufeinanderfolgende Richtungen \(\varrho_\varkappa\) und \(\varrho_{\varkappa+1}\) weder gleich noch entgegengesetzt sind. Zwei Sterne, die sich nur durch die Lage von \(O\) unterscheiden, heißen \emph{gleichgerichtet}.

Sind nun \(n\) Zahlen (\emph{Koordinaten}) \(h_1\), \(h_2, \cdots h_n\) gegeben, so bestimmen sie in folgender Art ein \(n\)-Eck \(ABCDE\cdots\). Man trage die Strecke \(|h_\varkappa|\) auf dem Halbstrahl \(\varrho_\varkappa\) oder dem entgegengesetzten ab, je nachdem \(h_\varkappa\) positiv oder negativ ist. Durch den Endpunkt \(H_\varkappa\) lege man eine \NFolio{F87}{399}Senkrechte zu \(\varrho_\varkappa\), und gebe ihr eine solche Richtung \(\sigma_\varkappa\), daß \(\varrho_\varkappa\sigma_\varkappa\) den positiven Drehungssinn der Ebene definiert. Schneiden sich \(\sigma_1\) und \(\sigma_2\) in \(B\), \(\sigma_2\) und \(\sigma_3\) in \(C,\penalty300  \cdots,\penalty300  \sigma_n\) und \(\sigma_1\) in \(A\), so bezeichne ich in dem Polygon \(ABCD\cdots\) die Seite \(AB\) mit \(s_1\), \(BC\) mit \(s_2, \cdots\), wobei \(s_1\) das positive oder negative Zeichen erhält, je nachdem die Richtung \(AB\) der Richtung \(\sigma_1\) gleich oder entgegengesetzt ist. Die \(n\) Seiten \(s_\varkappa\) sind durch die \(n\) Koordinaten \(h_\varkappa\) völlig bestimmt, ebenso der Inhalt \(F_n = F\) des Polygons \(\mathfrak{P}_n = \mathfrak{P}\). Der Ausdruck
\[2F = \sum h_\varkappa s_\varkappa \tag{1.}\]
ist von der Lage von \(O\) unabhängig. Umgekehrt kann man von den Seiten \(s_\varkappa\) eines gegebenen \(n\)-Ecks \(\mathfrak{P}_n\) ausgehen, die auf \(n\) willkürlich orientierten Geraden \(\sigma_\varkappa\) liegen und dazu durch ein beliebig gewähltes Zentrum \(O\) den Achsenstern konstruieren. Ist, wie meist im folgenden, \(\mathfrak{P}\) ein im positiven Sinne umlaufenes konvexes Polygon mit positiven Seiten, und wählt man \(O\) im Innern von \(\mathfrak{P}\), so folgen die positiven Halbstrahlen \(\varrho_1,\penalty300  \varrho_2,\penalty300  \cdots \varrho_n\) in natürlicher Reihe aufeinander, der Winkel \(\varrho_\varkappa\varrho_{\varkappa+1}\) liegt zwischen 0 und \(\pi\), und in diesem Winkel liegt kein anderer Halbstrahl.

So entspricht bei gegebenem Achsenstern jedem System von \(n\) Koordinaten \(h_\varkappa\) ein Polygon \(\mathfrak{P}_n = \mathfrak{P}\), einem anderen System \(h'_\varkappa\) ein mit \(\mathfrak{P}\) \emph{gleichgerichtetes} Polygon \(\mathfrak{P}'_n = \mathfrak{P}'\) mit den Seiten \(s'_\varkappa\). Sind dann \(x\) und \(y\) zwei Unbestimmte, so bezeichne ich das den Koordinaten \(xh_\varkappa + yh'_\varkappa\) entsprechende Polygon mit \(x\mathfrak{P} + y\mathfrak{P}'\). Seine Seiten sind \(xs_\varkappa + ys'_\varkappa\). Ist \(x + y = 1\), so ist dies Polygon von der Lage von \(O\) unabhängig. Sonst sind zwei verschiedenen Zentren entsprechende Polypone\Sic{f732} \(x\mathfrak{P} + y\mathfrak{P}'\) kongruent und können durch Translation ineinander übergeführt werden. Ihr Inhalt ist
\[2G_n(x, y) = \sum(h_\varkappa x + h'_\varkappa y)(s_\varkappa x + s'_\varkappa y) = Fx^2 + 2Mxy + F'y^2.\text{\Sic{f733}} \tag{2.}\]
Die so definierte, von \(O\) unabhängige Größe \(M = M(\mathfrak{P}, \mathfrak{P}')\) heißt der \emph{gemischte Flächeninhalt von \(\mathfrak{P}\) und \(\mathfrak{P}'\)}.

\Head{\SecMark{F87-s7}{§ 7}§ 7.}
Die Gesamtheit aller Polygone \(x\mathfrak{P} + y\mathfrak{P}'\) bezeichnet \textsc{Minkowski} als eine \Sperr{Polygonschar}, \(\mathfrak{P}\) und \(\mathfrak{P}'\) bilden eine \emph{Basis} der Schar. Als Basis können auch irgend zwei Polygone \(\alpha\mathfrak{P} + \beta\mathfrak{P}'\) und \(\gamma\mathfrak{P} + \delta\mathfrak{P}'\) genommen werden, falls \(\alpha\delta - \beta\gamma\) von Null verschieden ist.

Sind \(\mathfrak{P}\) und \(\mathfrak{P}'\) homothetisch und kongruent, so ist, falls \(x + y = 1\) ist, auch \(x\mathfrak{P} + y\mathfrak{P}'\) ihnen kongruent. Daher ist
\[G(x, y) = Fx^2 + 2Mxy + F'y^2 = F = F(x + y)^2,\] \NFolio{F87}{400}und mithin ist \(M = F\). Der Bequemlichkeit halber setze ich \(y = 1\) und bezeichne \(G(x, y)\) mit \(G_n(x) = G(x) = G_n = G\). Sind \(\mathfrak{P}\) und \(\mathfrak{P}'\) homothetisch, aber nicht kongruent, so haben sie einen endlichen Ähnlichkeitspunkt. Wählt man diesen für \(O\), so ist \(h'_\varkappa = ch_\varkappa\), \(s'_\varkappa = cs_\varkappa\),
\[2G = \sum h_\varkappa(x + c)s_\varkappa(x + c) = 2F(x + c)^2.\]
Dies gilt auch für die Kongruenz, wo \(c = 1\) ist. Nun beweise ich den Satz:

\emph{Enthält eine Schar ein konvexes Polygon, und sind ihre Basispolygone nicht homothetisch, so ist \(G(x, y)\) eine indefinite Form.}

Wir können annehmen, daß \(\mathfrak{P}\) ein im positiven Sinne umlaufenes konvexes Polygon ist, so daß der Inhalt \(F\) von \(\mathfrak{P}\) positiv ist. Dann ist nur zu beweisen, daß es Werte von \(x\) gibt, für die
\[G_n(x) = F_nx^2 + 2M_nx + F'_n\]
negativ \((< 0)\) ist. Da \(\mathfrak{P}\) und \(\mathfrak{P}'\) nicht homothetisch sind, so ist \(n > 3\). Ist \(n = 4\) und \(\mathfrak{P}\) ein Parallelogramm, so ist
\[\begin{aligned} F &= c(h_1 + h_3)(h_2 + h_4), \\ G &= c(x(h_1 + h_3) + h'_1 + h'_3)(x(h_2 + h_4) + h'_2 + h'_4). \end{aligned}\]
Da nicht \(h_1 + h_3 : h_2 + h_4 = h'_1 + h'_3 : h'_2 + h'_4\) ist, so ist \(G\) indefinit.

Schließen wir das Dreieck und das Parallelogramm aus, so gibt es immer eine Seite \(BC\), deren anliegende innere Polygonwinkel zusammen \(\beta + \gamma > \pi\) sind. Denn wäre stets \(\beta + \gamma \leq \pi\), so wäre
\[2(n - 2)\pi = 2\sum\alpha = \sum(\beta + \gamma) \leq n\pi,\]
also entweder \(n = 3\), oder \(n = 4\) und dann immer \(\beta + \gamma = \pi\), also \(\mathfrak{P}\) ein Parallelogramm.

Ist nun \(\beta + \gamma > \pi\), so schneiden sich die Verlängerungen von \(AB\) und \(DC\) in einem Punkte \(L\) außerhalb \(\mathfrak{P}_n\). Das \((n - 1)\)-Eck \(\mathfrak{P}_{n-1} = ALDE\cdots\) ist konvex, und hat in bezug auf den Stern \(\varrho_1\), \(\varrho_3, \cdots \varrho_n\) die Koordinaten \(h_1\), \(h_3, \cdots h_n\). Sein Inhalt \(F_{n-1}\) ist positiv. Dasselbe gilt von dem Inhalt \(F_3\) des Dreiecks \(\mathfrak{P}_3 = CBL\), das in bezug auf den Stern \(\varrho_1\), \(\varrho_2\), \(\varrho_3\) die Koordinaten \(h_1\), \(h_2\), \(h_3\) hat. Macht man für \(\mathfrak{P}'_n\) dieselbe Konstruktion, so ist
\[F_n = F_{n-1} - F_3, \quad G_n = G_{n-1} - G_3.\]
Hier ist \(G_3 = F_3(x + b)^2\) ein positives Quadrat.

Sind \(\mathfrak{P}_{n-1}\) und \(\mathfrak{P}'_{n-1}\) homothetisch, so ist \(G_{n-1} = F_{n-1}(x + a)^2\). Es ist aber nicht \(a = b\), sonst wären auch \(\mathfrak{P}_n\) und \(\mathfrak{P}'_n\) homothetisch. Daher ist
\[G_n(x) = F_{n-1}(x + a)^2 - F_3(x + b)^2\]
für \(x = -a\) negativ. Damit ist der Fall \(n = 4\) erledigt.

\NFolio{F87}{401}Seien \(\mathfrak{P}_{n-1}\) und \(\mathfrak{P}'_{n-1}\) nicht homothetisch. Wir können annehmen, die Behauptung sei für eine Schar von \((n - 1)\)-Ecken schon bewiesen. Dann gibt es Werte von \(x\), für die \(G_{n-1}(x)\) negativ ist. Für dieselben Werte ist auch
\[G_n(x) = G_{n-1}(x) - F_3(x + b)^2\]
negativ.

Je drei Seiten eines Polygons, von denen nicht zwei parallel sind, bilden ein Dreieck \(\mathfrak{T}\). Ist \(\mathfrak{P}\) konvex, so liegt entweder \(\mathfrak{P}\) ganz in \(\mathfrak{T}\), oder \(\mathfrak{P}\) und \(\mathfrak{T}\) haben kein Flächenstück gemeinsam. Je nachdem nenne ich \(\mathfrak{T}\) ein umschließendes oder anschließendes Dreieck. Ein konvexes Polygon \(\mathfrak{P}\) kann in der Gestalt
\[\mathfrak{P} = \mathfrak{U} - \mathfrak{V}_1 - \mathfrak{V}_2 - \cdots - \mathfrak{V}_{n-3}\]
dargestellt werden, wo \(\mathfrak{U}\) ein umschließendes, \(\mathfrak{V}_1,\penalty300  \mathfrak{V}_2,\penalty300  \cdots \mathfrak{V}_{n-3}\) anschließende Dreiecke sind. Die Bezeichnung hat mit der in \Go{de-F87-s6}{§ 6} gebrauchten nichts gemeinsam, sondern drückt nur aus, daß von der Fläche von \(\mathfrak{U}\) die Flächen von \(\mathfrak{V}_1,\penalty300  \mathfrak{V}_2,\penalty300  \cdots \mathfrak{V}_{n-3}\) weggenommen werden. Für \(\mathfrak{U}\) kann jedes umschließende Dreieck gewählt werden. Sind \(s_1,\penalty300  s_2,\penalty300  \cdots s_n(s_{n+1} = s_1,\penalty300  \cdots)\) die aufeinanderfolgenden Seiten von \(\mathfrak{P}\), so bestimmen die Seiten \(s_\varkappa,\penalty300  s_\lambda,\penalty300  s_\mu(\varkappa < \lambda < \mu)\) das Dreieck \(\mathfrak{T}_{\varkappa\lambda\mu}\). Ist dies ein umschließendes, so ist, wie die Figur unmittelbar zeigt,
\[\begin{aligned} \mathfrak{P} = \mathfrak{T}_{\varkappa,\lambda,\mu} &- \mathfrak{T}_{\varkappa,\varkappa+1,\lambda} - \mathfrak{T}_{\varkappa+1,\varkappa+2,\lambda} - \cdots - \mathfrak{T}_{\lambda-2,\lambda-1,\lambda} \\ &- \mathfrak{T}_{\lambda,\lambda+1,\mu} - \mathfrak{T}_{\lambda+1,\lambda+2,\mu} - \cdots - \mathfrak{T}_{\mu-2,\mu-1,\mu} \\ &- \mathfrak{T}_{\mu,\mu+1,\varkappa} - \mathfrak{T}_{\mu+1,\mu+2,\varkappa} - \cdots - \mathfrak{T}_{\varkappa-2,\varkappa-1,\varkappa}. \end{aligned}\]
Diese Formel ist mit der Gleichung \Go{de-q-F87-2-3}{(3.)} \Go{de-F87-s2}{§ 2} identisch. Kann man eine Seite \(s_\varkappa\) so wählen, daß sie keiner andern parallel ist, so gibt es eine Ecke \((\lambda, \lambda + 1)\), so daß die durch sie zu \(s_\varkappa\) gezogene Parallele ganz außerhalb \(\mathfrak{P}\) liegt. Dann ist (\emph{\textsc{Moebius}, Bestimmung des Inhaltes eines Polyeders, § 32, Werke, Bd. II, S. 506})
\[\mathfrak{P} = \mathfrak{T}_{\varkappa,1,2} + \mathfrak{T}_{\varkappa,2,3} + \cdots + \mathfrak{T}_{\varkappa,n-1,n} + \mathfrak{T}_{\varkappa,n,1}.\]
Unter diesen Dreiecken ist \(\mathfrak{T}_{\varkappa,\lambda,\lambda+1}\) das einzige, das \(\mathfrak{P}\) umschließt. Für die Polarfigur, worin nicht die Seiten, sondern die Ecken mit \(1,\penalty300  2,\penalty300  \cdots n\) bezeichnet sind, ist dies eine wohlbekannte Formel.

\Head{\SecMark{F87-h6993}{§ 7}§ 7.}
Auf zwei Ovalen \(\mathfrak{P}\) und \(\mathfrak{P}'\) ordnen wir je zwei Punkte \(P\) und \(P'\) einander zu, in denen die Tangenten gleichgerichtet sind. Sind \(P,\penalty300  Q,\penalty300  R,\penalty300  S,\penalty300  \cdots\) \(n\) aufeinanderfolgende Punkte von \(\mathfrak{P}\), und sind \(P',\penalty300  Q',\penalty300  R',\penalty300  S',\penalty300  \cdots\) entsprechende Punkte von \(\mathfrak{P}'\), so bilden die Tangenten in diesen Punkten zwei gleichgerichtete, konvexe, umschriebene \(n\)-Ecke \(\mathfrak{P}_n\) und \(\mathfrak{P}'_n\). Für diese ist \(M_n^2 \geq F_nF'_n\). Läßt man \(n\) über alle Grenzen wachsen, \NFolio{F87}{402}und die Punkte \(P,\penalty300  Q,\penalty300  R,\penalty300  \cdots\) einander unendlich naherücken, so erhält man durch Grenzübergang \(M^2 \geq FF'\). Auf die geringen Abänderungen, welche diese Betrachtungen erfordern, wenn \(\mathfrak{P}\) Ecken oder Kanten hat, will ich der Kürze halber nicht näher eingehen.

Für Polygone gilt die Gleichheit nur, wenn \(\mathfrak{P}_n\) und \(\mathfrak{P}'_n\) ähnlich sind. Um für \(\mathfrak{P}\) und \(\mathfrak{P}'\) dasselbe zu beweisen, wähle ich die \(n\) Berührungspunkte \(PQRST\cdots\) von \(\mathfrak{P}_n = ABCDE\cdots\) so, daß sie die \(n - 1\) Berührungspunkte \(PRST\cdots\) von \(\mathfrak{P}_{n-1} = ALDE\cdots\) enthalten. Umgekehrt entsteht dann \(\mathfrak{P}_{n-1}\) aus \(\mathfrak{P}_n\), indem man die Seiten \(AB\) und \(DC\) verlängert, bis sie sich in \(L\) schneiden. Sind \(\mathfrak{P}\) und \(\mathfrak{P}'\) nicht homothetisch, falls man entsprechende Punkte \(P\) und \(P'\) einander zuordnet, so können auch \(\mathfrak{P}_m\) und \(\mathfrak{P}'_m\) nicht für jedes \(m\) homothetisch sein. Sind \(\mathfrak{P}_{n-1}\) und \(\mathfrak{P}'_{n-1}\) nicht homothetisch, so ist \(G_{n-1}(x)\) indefinit, und es gibt einen Wert \(x = a\), wofür \(G_{n-1}(a) = -k_{n-1}\) negativ ist. Nach \Go{de-F87-s6}{§ 6} ist
\[G_n(x) = G_{n-1}(x) - F_3(x + b)^2,\]
wo \(F_3\) positiv ist. Ist also \(G_n(a) = -k_n\), so ist \(k_n \geq k_{n-1}\). Nähern sich \(F_m\), \(F'_m\) und \(M_m\) mit wachsendem \(m\) den Grenzen \(F\), \(F'\) und \(M\), so nähert sich \(-k_m = F_ma^2 + 2M_ma + F'_m\) der Grenze \(-k = Fa^2 + 2Ma + F' = G(a)\). Weil \(k_{n-1} \leq k_n \leq k_{n+1} \leq \cdots\) so ist, so ist\Sic{f734} auch \(k \geq k_{n-1} > 0\). Folglich ist die Form \(G(x)\) indefinit, und ihre Diskriminante ist \(M^2 - FF' > 0\) und nicht \(= 0\).

\Head{\SecMark{F87-s8}{§ 8}§ 8.}
Um das Verständnis des entwickelten Beweises zu vertiefen, füge ich noch die folgenden Bemerkungen hinzu. In dem Ausdruck von \(F_n = F\) sind \(h_1\), \(h_2, \cdots h_n\) \(n\) voneinander unabhängige Veränderliche. Zwischen \(s_1\), \(s_2, \cdots s_n\) dagegen bestehen zwei lineare Relationen, die man erhält, indem man die geschlossene Linie \(\mathfrak{P}_n\) auf zwei verschiedene Richtungen projiziert. Die Seiten \(s_\varkappa\) sind lineare Verbindungen
\[s_\varkappa = \sum\limits_\lambda a_{\varkappa\lambda}h_\lambda = \frac{\partial F}{\partial h_\varkappa}\]
der \(n\) Koordinaten \(h_\varkappa\), in denen \(a_{\varkappa\lambda} = a_{\lambda\varkappa}\) ist. Denn in dem Viereck \(OH_1BH_2\) sind die Winkel bei \(H_1\) und \(H_2\) Rechte, und ist \(OH_1 = h_1\), \(OH_2 = h_2\). Projiziert man die gebrochene Linie \(OH_2B\) auf \(\varrho_1\), so erhält man\FA{q-F87-8-1}
\[h_1 = h_2\cos(\varrho_1\varrho_2) + BH_2\sin(\varrho_1\varrho_2) \tag{1.}\]
und ebenso aus dem Viereck \(OH_2CH_3\)
\[h_3 = h_2\cos(\varrho_2\varrho_3) + H_2C\sin(\varrho_2\varrho_3).\] \NFolio{F87}{403}Mithin ist\FA{q-F87-8-2}
\[h_1 \sin(\varrho_2\varrho_3) + h_3 \sin(\varrho_1\varrho_2) = h_2 \sin(\varrho_1\varrho_3) + s_2 \sin(\varrho_1\varrho_2) \sin(\varrho_2\varrho_3). \tag{2.}\]

Setzt man
\[c_{\varkappa\lambda} = \sin(\varrho_\varkappa\varrho_\lambda)\]
und
\[a_{\varkappa\varkappa} = -\frac{c_{\varkappa-1,\varkappa+1}}{c_{\varkappa-1,\varkappa}c_{\varkappa,\varkappa+1}}, \quad a_{\varkappa,\varkappa-1} = \frac{1}{c_{\varkappa-1,\varkappa}}, \quad a_{\varkappa,\varkappa+1} = \frac{1}{c_{\varkappa,\varkappa+1}},\]
und in allen anderen Fällen \(a_{\varkappa\lambda} = 0\), so ist
\[s_\varkappa = a_{\varkappa,\varkappa-1}h_{\varkappa-1} + a_{\varkappa\varkappa}h_\varkappa + a_{\varkappa,\varkappa+1}h_{\varkappa+1} = \sum\limits_\lambda a_{\varkappa\lambda}h_\lambda. \tag{3.}\]
Demnach ist
\[2F = \sum\limits_{\varkappa,\lambda} a_{\varkappa\lambda}h_\varkappa h_\lambda, \tag{4.}\]
und weil \(a_{\varkappa\lambda} = a_{\lambda\varkappa}\) ist,\FA{q-F87-8-5}
\[2M = \sum\limits_{\varkappa,\lambda} a_{\varkappa\lambda}h_\varkappa h'_\lambda = \sum a_{\varkappa\lambda}h'_\varkappa h_\lambda = \sum h_\varkappa s'_\varkappa = \sum h'_\varkappa s_\varkappa. \tag{5.}\]

Die Formel \(dF = \sum s_\varkappa dh_\varkappa\) ist auch geometrisch evident.

Umgekehrt erhält man, wenn man \(O\) nach \(A\) verlegt, \(h_1 = h_n = 0\) und durch Projektion der gebrochenen Linie \(s_1s_2\cdots s_{\lambda-1}\) auf \(\varrho_\varkappa\)\Sic{f735}
\[\begin{aligned} h_\lambda &= c_{1\lambda}s_1 + c_{2\lambda}s_2 + \cdots + c_{\lambda-1,\lambda}s_{\lambda-1} \\ &= c_{\lambda,\lambda+1}s_{\lambda+1} + c_{\lambda,\lambda+2}s_{\lambda+2} + \cdots + c_{\lambda n}s_n. \end{aligned} \tag{6.}\]
Mithin ist (\textsc{L'Huilier}, \emph{polygonométrie, VIII})
\[2F = \sum\limits_{\varkappa<\lambda} c_{\varkappa\lambda}s_\varkappa s_\lambda \qquad (\lambda = 2, 3, \cdots n - 1), \tag{7.}\]
wo sich \(\lambda\) von 2 bis \(n - 1\) bewegt, oder auch von 2 bis \(n\), und nach \Go{de-q-F87-8-5}{(5.)} ist
\[2M = \sum\limits_{\varkappa<\lambda} c_{\varkappa\lambda}s_\varkappa s'_\lambda = \sum\limits_{\varkappa<\lambda} c_{\varkappa\lambda}s'_\varkappa s_\lambda. \tag{8.}\]
Diese Formeln zeigen, daß \(M\) bei einer Translation von \(\mathfrak{P}\) ungeändert bleibt. Endlich ist
\[c_{12}s_2 + c_{13}s_3 + \cdots + c_{1n}s_n = 0, \quad c_{1n}s_1 + c_{2n}s_2 + \cdots + c_{n-1,n}s_{n-1} = 0.\]
Alle diese Formeln hat Hr. \textsc{Blaschke}, S. 217--219, entwickelt.

Für ein Dreieck mit den Winkeln \(\alpha\), \(\beta\), \(\gamma\) ist nach \Go{de-q-F87-8-2}{(2.)}
\[2\sin\alpha\sin\beta\sin\gamma F_3 = (h_1\sin\alpha + h_2\sin\beta + h_3\sin\gamma)^2. \tag{9.}\]
In der Formel
\[F_n = F_{n-1} - F_3\]
ist daher \(F_3\) ein positives Quadrat einer linearen Funktion von \(h_1\), \(h_2\), \(h_3\), worin \(h_2\) vorkommt, und \(F_{n-1}\) eine quadratische Funktion von \(h_1\), \(h_3, \cdots h_n\), \NFolio{F87}{404}worin \(h_2\) nicht vorkommt (vgl. die obigen Formeln für \(a_{\varkappa\lambda}\)). Ebenso kann man \(F_{n-1}\) in \(F_{n-2}\) und ein negatives Quadrat zerlegen, und erhält demnach durch wiederholte Anwendung jener Formel eine Darstellung des Inhalts \(F_n = F\) eines konvexen \(n\)-Ecks durch \(n - 2\) Quadrate unabhängiger reeller linearer Funktionen von \(h_1\), \(h_2, \cdots h_n\), von denen eins positiv ist, die \(n - 3\) andern negativ sind. Ihr Rang ist also \(n - 2\), ihr Trägheitsindex 1. Eine in \(F(h_1,\penalty300  h_2,\penalty300  \cdots h_n)\) enthaltene Form \(G(x, y)\) vom Range 2 mit positiven Koeffizienten hat also ebenfalls den Trägheitsindex 1 und ist daher indefinit.

Ist z. B. \(n = 4\), so kann \(F_4\) aus einem positiven und einem negagativen\Sic{f736} Quadrate zusammengesetzt werden. Seien \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) die Winkel des konvexen Vierecks \(\mathfrak{P}_4 = ABCD\). Die Gegenseiten \(AB = a\) und \(CD = c\) mögen sich in \(P\) schneiden, die Gegenseiten \(BC = b\) und \(DA = d\) in \(Q\), endlich die Halbierungslinien der Winkel \(P\) und \(Q\) in \(O\). Dann hat \(O\) von \(a\) und \(c\) die gleiche Entfernung \(OH_1 = OH_3 = h_1 = h_3 = p\), und von \(b\) und \(d\) die gleiche Entfernung \(OH_2 = OH_4 = h_2 = h_4 = q\). In dem Viereck \(OH_1BH_2\) ist nach \Go{de-q-F87-8-1}{(1.)}
\[\begin{aligned} p &= -q\cos\beta + BH_2\sin\beta, \\ q &= -p\sin\beta + H_1B\sin\beta, \end{aligned}\text{\Sic{f737}}\]
und mithin ist
\[\begin{aligned} H_1B + BH_2 &= (p + q)\frac{1 + \cos\beta}{\sin\beta} = (p + q)\cot\frac{\beta}{2} \\ H_1B - BH_2 &= -(p - q)\frac{1 - \cos\beta}{\sin\beta} = -(p - q)\operatorname{tg}\frac{\beta}{2}. \end{aligned}\]
Entsprechende Formeln erhält man für die Vierecke, die an \(A\), \(C\) und \(D\) angrenzen. Setzt man
\[f = \cot\frac{\alpha}{2} + \cot\frac{\beta}{2} + \cot\frac{\gamma}{2} + \cot\frac{\delta}{2}, \quad g = \operatorname{tg}\frac{\alpha}{2} + \operatorname{tg}\frac{\beta}{2} + \operatorname{tg}\frac{\gamma}{2} + \operatorname{tg}\frac{\delta}{2},\]
so folgt daraus durch Addition
\[a + b + c + d = (p + q)f, \quad a - b + c - d = -(p - q)g.\]

Nun ist
\[2F = p(a + c) + q(b + d), \quad 4F = (p + q)(a + b + c + d) + (p - q)(a - b + c + d)\text{\Sic{f738}}\]
und mithin
\[4F = \frac{(a + b + c + d)^2}{f} - \frac{(a - b + c - d)^2}{g}, \tag{10.}\]
die Darstellung von \(F\) durch ein positives und ein negatives Quadrat. Diese merkwürdige Formel bildet die Grundlage der Entwicklungen des Hrn. \textsc{Blaschke}.

\selectlanguage{german}\frenchspacing
\UnitStart{F88}{1}{1916. Die Kompositionsreihe einer Gruppe}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1916, pp.~542–547}
\NFolio{F88}{542}\ChapTitle{Über die Kompositionsreihe einer Gruppe.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Gibt es für eine Gruppe zwei verschiedene Kompositionsreihen, so lassen sich die von ihnen abgeleiteten Kompositionsfaktoren der Gruppe einander so zuordnen, daß die entsprechenden gleiche Ordnung haben. Diesen Satz von \textsc{Camille Jordan} hat \textsc{Hoelder} dahin verallgemeinert, daß die entsprechenden Kompositionsfaktoren selbst isomorphe Gruppen sind. (\emph{Zurückführung einer beliebigen algebraischen Gleichung auf eine Kette von Gleichungen; Math. Ann. Bd. 34.}) In § 392 des \emph{Traité des substitutions} wird weiter gezeigt, daß die Ordnung jedes Kompositionsfaktors einer Untergruppe in der Ordnung eines gewissen Kompositionsfaktors der ganzen Gruppe enthalten ist (von \textsc{Burnside} in § 57 seiner \emph{Theory of groups} reproduziert). Diesen Satz verallgemeinere ich hier in analoger Weise, und ebenso die bisher wenig beachteten und schwer zugänglichen Sätze, die \textsc{Jordan} in § 393--397 entwickelt hat.

\Head{\SecMark{F88-s1}{§ 1}§ 1.}
Sind \(\mathfrak{A}\) und \(\Beta\) zwei Gruppen, die aus verschiedenartigen Elementen bestehen können, so nenne ich \(\Beta\) einen \emph{Teil} oder eine \emph{Teilgruppe} von \(\mathfrak{A}\), wenn der Gruppe \(\Beta\) eine Untergruppe von \(\mathfrak{A}\) \emph{homomorph} ist,
\[\Beta \sim \frac{\mathfrak{B}}{\mathfrak{C}},\]
wo \(\mathfrak{B}\) eine Untergruppe von \(\mathfrak{A}\), und \(\mathfrak{C}\) eine invariante Untergruppe von \(\mathfrak{B}\) ist, und wo \(\sim\) »\emph{isomorph}« bezeichnet.

I. \emph{Ein Teil von einem Teile einer Gruppe ist auch ein Teil der ganzen Gruppe.}

Denn ist \(\Beta \sim \frac{\mathfrak{B}}{\mathfrak{B}'}\), so enthält \(\frac{\mathfrak{B}}{\mathfrak{B}'}\) eine Untergruppe \(\frac{\mathfrak{C}}{\mathfrak{B}'}\), und diese eine invariante Untergruppe \(\frac{\mathfrak{C}'}{\mathfrak{B}'}\), so daß
\[\Gamma \sim \frac{\mathfrak{C}}{\mathfrak{B}'} : \frac{\mathfrak{C}'}{\mathfrak{B}'}\] \NFolio{F88}{543}ein Teil von \(\Beta\) ist. Dann ist aber \(\mathfrak{C}'\) eine invariante Untergruppe von \(\mathfrak{C}\), und
\[\Gamma \sim \frac{\mathfrak{C}}{\mathfrak{C}'}.\]

II. \emph{Eine einfache Teilgruppe einer Gruppe ist ein Teil eines der einfachen Kompositionsfaktoren derselben.}

Ist \(\mathfrak{A}'\) eine invariante Untergruppe von \(\mathfrak{A}\), so sind die einfachen Faktoren von \(\mathfrak{A}\) die von \(\mathfrak{A}'\) und die von \(\frac{\mathfrak{A}}{\mathfrak{A}'}\) zusammengenommen. Daher kann man den Satz auch so aussprechen:

III. \emph{Ist \(\mathfrak{A}'\) eine invariante Untergruppe von \(\mathfrak{A}\), so ist eine einfache Teilgruppe von \(\mathfrak{A}\) ein Teil von \(\mathfrak{A}'\) oder von \(\frac{\mathfrak{A}}{\mathfrak{A}'}\).}

Sei \(\Beta \sim \frac{\mathfrak{B}}{\mathfrak{B}'}\) eine einfache Teilgruppe von \(\mathfrak{A}\). Wenn man verschiedene Untergruppen \(\mathfrak{B}\) von \(\mathfrak{A}\) finden kann, die mit \(\Beta\) homomorph sind, so wähle man \(\mathfrak{B}\) möglichst klein. Ist \(\mathfrak{A}'\) durch \(\mathfrak{B}\) teilbar, so ist \(\Beta\) ein Teil von \(\mathfrak{A}'\). Ist \(\mathfrak{A}'\) nicht durch \(\mathfrak{B}\) teilbar, so sei \(\mathfrak{D}\) der größte gemeinsame Divisor und \(\mathfrak{C}\) das kleinste gemeinschaftliche Vielfache der Gruppen \(\mathfrak{A}'\) und \(\mathfrak{B}\), \(\mathfrak{D} = dv(\mathfrak{A}', \mathfrak{B})\) und \(\mathfrak{C} = mp(\mathfrak{A}', \mathfrak{B})\). Dann ist \(\mathfrak{D}\) eine invariante Untergruppe von \(\mathfrak{B}\), und
\[\frac{\mathfrak{C}}{\mathfrak{A}'} \sim \frac{\mathfrak{B}}{\mathfrak{D}}.\]
(\emph{\Go{de-F45}{Über endliche Gruppen} \Go{de-F45-s1}{§ 1}, V}; Sitzungsber. 1895, S. 169.)

Ich werde nun zeigen, daß \(\frac{\mathfrak{B}}{\mathfrak{D}}\) homomorph \(\Beta\) ist. Dann ist \(\Beta\) auch ein Teil von \(\frac{\mathfrak{C}}{\mathfrak{A}'}\), also auch von \(\frac{\mathfrak{A}}{\mathfrak{A}'}\).

Da \(\mathfrak{D}\) invariant in \(\mathfrak{B}\) ist, so gibt es eine Reihe \(\mathfrak{B},\penalty300  \mathfrak{B}_1,\penalty300  \mathfrak{B}_2,\penalty300  \cdots\), der \(\mathfrak{D}\) angehört, \(\mathfrak{D} = \mathfrak{B}_\lambda\), wo \(\lambda > 0\) ist. Weil \(\frac{\mathfrak{B}}{\mathfrak{B}'}\) eine einfache Gruppe ist, so gibt es eine Reihe \(\mathfrak{B},\penalty300  \mathfrak{B}',\penalty300  \mathfrak{B}'',\penalty300  \cdots\) Daher ist
\[\frac{\mathfrak{B}}{\mathfrak{B}'} \sim \frac{\mathfrak{B}_\varkappa}{\mathfrak{B}_{\varkappa+1}},\]
und zwar ist \(\varkappa = 0\), weil \(\mathfrak{B}\) möglichst klein gewählt ist. Nun ist \(\mathfrak{D} = \mathfrak{B}_\lambda\) invariant in \(\mathfrak{B}\), also auch in \(\mathfrak{B}_1\). Daher ist
\[B \sim \frac{\mathfrak{B}}{\mathfrak{B}'} \sim \frac{\mathfrak{B}}{\mathfrak{B}_1} \sim \frac{\mathfrak{B}}{\mathfrak{D}} : \frac{\mathfrak{B}_1}{\mathfrak{D}}\text{\Sic{f739}}\]
homomorph \(\frac{\mathfrak{B}}{\mathfrak{D}}\), und demnach ist \(B\)\Sic{f740} ein Teil von \(\frac{\mathfrak{A}}{\mathfrak{A}'}\).

\Head{\SecMark{F88-s2}{§ 2}§ 2.}
Eine Gruppe \(\Beta\) heißt ein \emph{wesentlicher Teil} von \(\mathfrak{A}\), wenn \(\Beta\) ein Teil jeder mit \(\mathfrak{A}\) homomorphen Gruppe \(\left(\text{außer der Hauptgruppe } \mathfrak{E} \sim \frac{\mathfrak{A}}{\mathfrak{A}}\right)\) \NFolio{F88}{544}ist. Dazu genügt es, daß \(\Beta\) ein Teil jeder Gruppe \(\frac{\mathfrak{A}}{\mathfrak{A}'}\) ist, wo \(\mathfrak{A}'\) irgendeine \emph{maximale} echte invariante Untergruppe von \(\mathfrak{A}\) ist. Denn ist \(\mathfrak{A}''\) invariant in \(\mathfrak{A}\), und \(\mathfrak{A} > \mathfrak{A}' > \mathfrak{A}''\), so ist
\[\frac{\mathfrak{A}}{\mathfrak{A}'} = \frac{\mathfrak{A}}{\mathfrak{A}''} : \frac{\mathfrak{A}'}{\mathfrak{A}''}\]
ein Teil von \(\frac{\mathfrak{A}}{\mathfrak{A}''}\).

IV. \emph{Ist \(\Alpha\) eine einfache Teilgruppe von \(\mathfrak{G}\), so gibt es eine ganz bestimmte Untergruppe \(\mathfrak{A}\) von \(\mathfrak{G}\), die durch jede der beiden Bedingungen bestimmt ist:}

1. \emph{\(\mathfrak{A}\) ist die Untergruppe höchster Ordnung von \(\mathfrak{G}\), von der \(\Alpha\) ein wesentlicher Teil ist.}

2. \emph{\(\mathfrak{A}\) ist die invariante Untergruppe niedrigster Ordnung von \(\mathfrak{G}\), für die \(\Alpha\) nicht ein Teil von \(\frac{\mathfrak{G}}{\mathfrak{A}}\) ist (ausgenommen, wenn \(\Alpha\) die Hauptgruppe, also \(\mathfrak{A} = \mathfrak{G}\) ist).}

\emph{\(\mathfrak{A}\) ist eine charakteristische Untergruppe von \(\mathfrak{G}\), die dem Teil \(\Alpha\) \Sperr{entsprechend} heißt.}

V. \emph{Ist \(\mathfrak{B}\) eine Untergruppe von \(\mathfrak{G}\), von der \(\Alpha\) ein wesentlicher Teil ist, so ist \(\mathfrak{A}\) durch \(\mathfrak{B}\) teilbar.}

\emph{Ist \(\mathfrak{B}\) eine invariante Untergruppe von \(\mathfrak{G}\), und ist \(\Alpha\) nicht ein Teil von \(\frac{\mathfrak{G}}{\mathfrak{B}}\), so ist \(\mathfrak{B}\) durch \(\mathfrak{A}\) teilbar.}

Ist \(\Alpha\) nicht ein wesentlicher Teil von \(\mathfrak{G}\) selbst, so gibt es eine echte invariante Untergruppe \(\mathfrak{G}'\) der Art, daß \(\Alpha\) nicht ein Teil von \(\frac{\mathfrak{G}}{\mathfrak{G}'}\) ist. Dann muß aber nach III die einfache Gruppe \(\Alpha\) ein Teil von \(\mathfrak{G}'\) sein. Ist \(\Alpha\) nicht ein wesentlicher Teil von \(\mathfrak{G}'\), so ist \(\Alpha\) wieder ein Teil einer echten Untergruppe \(\mathfrak{G}''\) von \(\mathfrak{G}'\). Indem man so fortfährt, gelangt man zu einer Untergruppe, von der \(\Alpha\) ein wesentlicher Teil ist.

Seien \(\mathfrak{A}\) und \(\mathfrak{B}\) zwei derartige Untergruppen, sei \(\mathfrak{C} = mp(\mathfrak{A}, \mathfrak{B})\), und \(\mathfrak{C}'\) irgendeine echte invariante Untergruppe von \(\mathfrak{C}\). Dann sind, weil \(\mathfrak{C}' < \mathfrak{C}\) ist, \(\mathfrak{A}\) und \(\mathfrak{B}\) nicht beide in \(\mathfrak{C}'\) enthalten, etwa \(\mathfrak{A}\). Dann ist \(\mathfrak{A}' = dv(\mathfrak{A}, \mathfrak{C}')\) kleiner als \(\mathfrak{A}\). Ferner ist \(\mathfrak{C}'\) mit jedem Elemente von \(\mathfrak{A}\) (und sogar von \(\mathfrak{C}\)) vertauschbar, und folglich ist \(mp(\mathfrak{A}, \mathfrak{C}') = \mathfrak{A}\mathfrak{C}'\). Daher ist
\[\frac{\mathfrak{A}\mathfrak{C}'}{\mathfrak{C}'} \sim \frac{\mathfrak{A}}{\mathfrak{A}'}.\]
Nun ist \(\Alpha\) ein Teil von \(\frac{\mathfrak{A}}{\mathfrak{A}'}\), also auch von \(\frac{\mathfrak{A}\mathfrak{C}'}{\mathfrak{C}'}\), mithin, da \(\mathfrak{A}\mathfrak{C}' < \mathfrak{C}\) (d. h. in \(\mathfrak{C}\) enthalten) ist, auch von \(\frac{\mathfrak{C}}{\mathfrak{C}'}\). Folglich ist \(\Alpha\) ein wesentlicher Teil von \(\mathfrak{C}\).

\NFolio{F88}{545}Ist also jetzt \(\mathfrak{A}\) die Gruppe höchster Ordnung, von der \(\Alpha\) ein wesentlicher Teil ist, so ist \(\mathfrak{A}\ (= \mathfrak{C})\) durch \(\mathfrak{B}\) teilbar, und wenn beide dieselbe Ordnung haben, so ist \(\mathfrak{B} = \mathfrak{A}\). Insbesondere ist \(\mathfrak{B} = \mathfrak{A}\), wenn \(\mathfrak{B}\) mit \(\mathfrak{A}\) isomorph ist. Folglich ist \(\mathfrak{A}\) eine charakteristische Untergruppe von \(\mathfrak{G}\).

\(\Alpha\) ist nicht ein Teil von \(\frac{\mathfrak{G}}{\mathfrak{A}}\). Denn sonst sei \(\frac{\mathfrak{C}}{\mathfrak{A}}\) eine Untergruppe von \(\frac{\mathfrak{G}}{\mathfrak{A}}\), von der \(\Alpha\) ein wesentlicher Teil ist, und sei \(\mathfrak{C}'\) irgendeine echte invariante Untergruppe von \(\mathfrak{C}\). Ist \(\mathfrak{C}'\) durch \(\mathfrak{A}\) teilbar, so ist \(\Alpha\) ein Teil von
\[\frac{\mathfrak{C}}{\mathfrak{C}'} = \frac{\mathfrak{C}}{\mathfrak{A}} : \frac{\mathfrak{C}'}{\mathfrak{A}}.\]
Ist aber \(\mathfrak{C}'\) nicht durch \(\mathfrak{A}\) teilbar, so ist, wie oben, \(\Alpha\) ein Teil von
\[\frac{\mathfrak{A}\mathfrak{C}'}{\mathfrak{C}'} \sim \frac{\mathfrak{A}}{\mathfrak{A}'},\]
also auch von \(\frac{\mathfrak{C}}{\mathfrak{C}'}\). Mithin wäre \(\Alpha\) ein wesentlicher Teil von \(\mathfrak{C}\), während \(\mathfrak{C}\) größer als \(\mathfrak{A}\) ist.

Sei \(\mathfrak{B}\) irgendeine invariante Untergruppe von \(\mathfrak{G}\), derart, daß \(\Alpha\) kein Teil von \(\frac{\mathfrak{G}}{\mathfrak{B}}\) ist. Sei \(\mathfrak{C} = mp\,(\mathfrak{A},\penalty300  \mathfrak{B})\) und \(\mathfrak{D} = dv\,(\mathfrak{A},\penalty300  \mathfrak{B})\). Dann ist
\[\frac{\mathfrak{C}}{\mathfrak{B}} \sim \frac{\mathfrak{A}}{\mathfrak{D}}.\]
Wäre \(\mathfrak{D}\) kleiner als \(\mathfrak{A}\), so wäre \(\Alpha\) ein Teil von \(\frac{\mathfrak{A}}{\mathfrak{D}}\), also auch von \(\frac{\mathfrak{C}}{\mathfrak{B}}\), mithin auch von \(\frac{\mathfrak{G}}{\mathfrak{B}}\). Da dies nicht der Fall ist, so ist \(\mathfrak{D} = \mathfrak{A}\), folglich ist \(\mathfrak{B}\) durch \(\mathfrak{A}\) teilbar, und wenn beide dieselbe Ordnung haben, so ist \(\mathfrak{B} = \mathfrak{A}\).

\Head{\SecMark{F88-s3}{§ 3}§ 3.}
Sei \(\mathfrak{G}\) eine \emph{primitive} Gruppe von Permutationen von \(n\) Symbolen \(0,\penalty300  1,\penalty300  \cdots n-1\). Die Substitutionen, die ein Symbol \(0\) ungeändert lassen, bilden eine Gruppe \(\mathfrak{G}_0\). Diese ist, wenn \(\mathfrak{G}\) primitiv ist, eine maximale Untergruppe von \(\mathfrak{G}\): Ist \(\mathfrak{G} > \mathfrak{R} > \mathfrak{G}_0\), so muß \(\mathfrak{R} = \mathfrak{G}\) oder \(= \mathfrak{G}_0\) sein.

VI. \emph{Ist \(\Alpha\) eine einfache Teilgruppe von \(\mathfrak{G}_0\), so versetzen die Substitutionen der ihr entsprechenden charakteristischen Untergruppe \(\mathfrak{A}\) von \(\mathfrak{G}_0\) die \(n-1\) Symbole \(1,\penalty300  2,\penalty300  \cdots n-1\) sämtlich.}

Ist \(\mathfrak{G}\) primitiv, so versetzen die Substitutionen von \(\mathfrak{G}_0\) die \(n-1\) Symbole \(1,\penalty300  2,\penalty300  \cdots n-1\) sämtlich, außer wenn die Ordnung von \(\mathfrak{G}\) eine \NFolio{F88}{546}Primzahl \((n)\), also \(\mathfrak{G}_0\) die Hauptgruppe ist. Daher ist der Satz richtig, wenn \(\Alpha\) die Hauptgruppe, und mithin \(\mathfrak{A} = \mathfrak{G}_0\) ist.

Sei \(\Alpha\) nicht die Hauptgruppe. Angenommen, alle Substitutionen von \(\mathfrak{A}\) lassen das Symbol \(1\) ungeändert. Sei \(R\) eine Substitution der (transitiven) Gruppe \(\mathfrak{G}\), die \(0\) in \(1\) überführt. Dann besteht \(R^{-1}\mathfrak{G}_0 R = \mathfrak{G}_1\) aus allen Substitutionen von \(\mathfrak{G}\), die \(1\) ungeändert lassen, und \(R^{-1}\mathfrak{A} R = \mathfrak{A}_1\) ist die dem Teile \(\Alpha\) entsprechende charakteristische Untergruppe von \(\mathfrak{G}_1\). Nun ist aber \(\mathfrak{A} < \mathfrak{G}_1\), also ist \(\mathfrak{A}\) eine Untergruppe von \(\mathfrak{G}_1\), von der \(\Alpha\) ein wesentlicher Teil ist. Mithin ist \(\mathfrak{A} = \mathfrak{A}_1 = R^{-1}\mathfrak{A} R\).

Die Substitutionen von \(\mathfrak{G}\), die mit \(\mathfrak{A}\) vertauschbar sind, bilden eine Gruppe \(\mathfrak{A}'\). Diese ist größer als \(\mathfrak{G}_0\), weil sie außer \(\mathfrak{G}_0\) noch \(R\) enthält. Sie ist aber kleiner als \(\mathfrak{G}\), sonst wäre \(\mathfrak{A}\) eine invariante Untergruppe der primitiven Gruppe \(\mathfrak{G}\), und müßte demnach, da sie von der Hauptgruppe verschieden ist, transitiv sein, während die Substitutionen von \(\mathfrak{A}\) das Symbol \(0\) ungeändert lassen. Folglich wäre \(\mathfrak{G}_0\) nicht eine maximale Untergruppe von \(\mathfrak{G}\).

VII. \emph{Ist \(\mathfrak{G}_0\) intransitiv, so ist jede einfache Teilgruppe von \(\mathfrak{G}_0\) ein Teil jeder transitiven Komponente von \(\mathfrak{G}_0\), und folglich ist auch jede einfache Teilgruppe einer ihrer Komponenten ein Teil jeder andern Komponente.}

Man zerlege die \(n-1\) Symbole \(1,\penalty300  2,\penalty300  \cdots n-1\) in zwei Systeme, so daß keine Substitution der intransitiven Gruppe \(\mathfrak{G}_0\) ein Symbol \(1,\penalty300  2,\penalty300  \cdots\) des ersten Systems in eins des zweiten überführt. Da \(\mathfrak{G}\) primitiv ist, so besteht jedes System aus mehr als einem Symbol. Die Substitutionen von \(\mathfrak{G}_0\), welche die Symbole \(1,\penalty300  2,\penalty300  \cdots\) des ersten Systems ungeändert lassen, bilden eine Gruppe \(\mathfrak{L}\), eine invariante Untergruppe von \(\mathfrak{G}_0\). Behält man von jeder Substitution von \(\mathfrak{G}_0\) nur den Teil bei, der sich auf die Symbole \(1,\penalty300  2,\penalty300  \cdots\) des ersten Systems bezieht, so erhält man eine Komponente \(\Lambda\) der intransitiven Gruppe \(\mathfrak{G}_0\). Dann ist
\[\Lambda \sim \frac{\mathfrak{G}_0}{\mathfrak{L}},\]
weil \(\Lambda\) mit \(\mathfrak{G}_0\) homomorph ist, und der identischen Substitution von \(\Lambda\) die Gruppe \(\mathfrak{L}\) in \(\mathfrak{G}_0\) entspricht.

Sei \(\Alpha\) eine einfache Teilgruppe von \(\mathfrak{G}_0\). Dann ist immer \(\Alpha\) ein Teil\Sic{f741} \(\frac{\mathfrak{G}_0}{\mathfrak{L}}\). Denn sonst wäre nach V \(\mathfrak{L}\) durch \(\mathfrak{A}\) teilbar, und mithin würden die Substitionen\Sic{f742} von \(\mathfrak{A}\) die Symbole \(1,\penalty300  2,\penalty300  \cdots\) ungeändert lassen. Folglich ist \(\Alpha\) ein Teil von \(\Lambda\).

Ist \(\Alpha\) ein Teil einer anderen Komponente
\[\Mu \sim \frac{\mathfrak{G}_0}{\mathfrak{M}},\]
so ist \(\Alpha\) auch ein Teil von \(\mathfrak{G}_0\), also auch von \(\Lambda\).

\NFolio{F88}{547}Ist \(k\) die Ordnung eines einfachen Kompositionsfaktors der Gruppe \(\mathfrak{G}_0\) oder einer ihrer Komponenten, so muß auch die Ordnung jeder Komponente von \(\mathfrak{G}_0\) durch \(k\) teilbar sein. Insbesondere muß jede Primzahl, die in der Ordnung von \(\mathfrak{G}_0\), oder der einer Komponente von \(\mathfrak{G}_0\) aufgeht, auch in der Ordnung jeder anderen (transitiven oder intransitiven) Komponente enthalten sein.

\selectlanguage{german}\frenchspacing
\UnitStart{F89}{1}{1917. Zerlegbare Determinanten}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1917, pp.~274–277}
\NFolio{F89}{274}\ChapTitle{Über zerlegbare Determinanten.}
\Center{Von G. \textsc{Frobenius}.}
\ShortRule
Am Schluß meiner Arbeit \emph{\Go{de-F79}{Über Matrizen aus nicht negativen Elementen}}, Sitzungsberichte 1912, habe ich den Satz bewiesen:

I. \emph{Die Elemente einer Determinante \(n\)ten Grades seien \(n^2\) unabhängige Veränderliche. Man setze einige derselben Null, doch so, daß die Determinante nicht identisch verschwindet. Dann bleibt sie eine irreduzible Funktion, außer wenn für einen Wert \(p < n\) alle Elemente verschwinden, die \(p\) Zeilen mit \(n - p\) Spalten gemeinsam haben.}

Der Beweis, den ich dort für diesen Satz gegeben habe, ist ein Gelegenheitsergebnis, das aus verborgenen Eigenschaften der Determinanten mit nicht negativen Elementen fließt. Der elementare Beweis, den ich hier für den Satz entwickeln werde, ergibt sich aus dem Hilfssatze:

II. \emph{Wenn in einer Determinante \(n\)ten Grades alle Elemente verschwinden, welche \(p\) \((\leq n)\) Zeilen mit \(n - p + 1\) Spalten gemeinsam haben, so verschwinden alle Glieder der entwickelten Determinante.}

\emph{Wenn alle Glieder einer Determinante \(n\)ten Grades verschwinden, so verschwinden alle Elemente, welche \(p\) Zeilen mit \(n - p + 1\) Spalten gemeinsam haben für \(p = 1\) oder \(2, \cdots\) oder \(n\).}

\Head{\SecMark{F89-s1}{§ 1}§ 1.}
Wenn in einer Matrix \(n\)ten Grades \(M\) alle Elemente \(x_{\alpha\beta}\) einer Reihe verschwinden, so verschwindet jedes Glied der Determinante \(|M|\), weil jedes ein Element dieser Reihe als Faktor enthält. Da die obigen Sätze von der Reihenfolge der Zeilen und Spalten unabhängig sind, so betrachte ich hier Matrizen, die sich nur durch diese Reihenfolge unterscheiden, als äquivalent. In der Matrix \(M\) trenne ich die ersten \(p\) Zeilen von den letzten \(n - p\) und die ersten \(p\) Spalten von den letzten \(n - p\) und setze
\[M = \begin{array}{cc} A & B \\ C & D \end{array} = \begin{array}{cc} A_{p,p} & B_{p,n-p} \\ C_{n-p,p} & D_{n-p,n-p} \end{array}. \tag{1.}\] \NFolio{F89}{275}Hier bezeichnet \(A = A_{p,p}\) die Teilmatrix von \(M\), die aus den Elementen der ersten \(p\) Zeilen und Spalten besteht, \(B = B_{p,n-p}\) die Teilmatrix, die aus den Elementen der ersten \(p\) Zeilen und der letzten \(n - p\) Spalten besteht usw. Ist nun \(B = 0\), so ist jedes Glied von \(|M|\), das etwa nicht verschwindet, das Produkt aus einem Gliede \(a\) von \(A\) und einem Gliede \(d\) von \(D\). Wenn also in \(A\) noch die Elemente der letzten Spalte verschwinden, so ist stets \(a = 0\) und also auch jedes Glied \(ad\) von \(|M|\) Null.

Dies Ergebnis läßt sich umkehren. Der zweite Teil des Satzes II ist richtig (für \(p = 1\)), wenn alle Elemente einer Zeile verschwinden. Wenn aber \(x_{n1}\) von Null verschieden ist, so verschwinden alle Glieder von \(|M|\), die den Faktor \(x_{n1}\) enthalten, also alle Glieder der zu \(x_{n1}\) komplementären Unterdeterminante \((n - 1)\)ten Grades, deren Matrix \(N\) sei.

Nun nehme ich an, die Behauptung sei für Determinanten, deren Grad \(< n\) ist, schon bewiesen (für Determinanten zweiten Grades müssen die Elemente einer Reihe verschwinden). Dann verschwinden in \(N\) alle Elemente, welche etwa die ersten \(p\) Zeilen mit den letzten \(n - 1 - p + 1\) Spalten gemeinsam haben; es ist also \(B = 0\). Daher ist jedes Glied von \(M\) das Produkt aus einem Gliede \(a\) von \(|A|\) und einem Gliede \(d\) von \(|D|\). Wenn nun diese Produkte \(ad,\penalty300  ad',\penalty300  \cdots,\penalty300  a'd,\penalty300  a'd',\penalty300  \cdots\) alle Null sind, so müssen entweder die Größen \(a,\penalty300  a',\penalty300  \cdots\) oder die Größen \(d,\penalty300  d',\penalty300  \cdots\) sämtlich verschwinden. Im ersten Falle verschwinden alle Glieder der Determinante \(|A|\). Da deren Grad \(p < n\) ist, so ist für sie die Behauptung schon bewiesen, es ist also
\[A_{p,p} = \begin{array}{cc} P_{q,q-1} & Q_{q,p-q+1} \\ R_{p-q,q-1} & S_{p-q,p-q+1} \end{array},\]
wo \(Q_{q,p-q+1} = 0\) ist. Demnach ist
\[M = \begin{array}{ccc} P_{q,q-1} & Q_{q,p-q+1} & U_{q,n-p} \\ R_{p-q,q-1} & S_{p-q,p-q+1} & V_{p-q,n-p} \\ X_{n-p,q-1} & Y_{n-p,p-q+1} & D_{n-p,n-p} \end{array}.\]
Hier verschwinden alle Elemente der Matrix
\[B = \begin{array}{c} U_{q,n-p} \\ V_{p-q,n-p} \end{array},\]
also auch alle Elemente der Matrix
\[\begin{array}{cc} Q_{q,p-q+1} & U_{q,n-p} \end{array}.\]
Das sind alle Elemente von \(M\), welche die ersten \(q\) Zeilen mit den letzten \(n - q + 1\) Spalten gemeinsam haben.

\NFolio{F89}{276}\Head{\SecMark{F89-s2}{§ 2}§ 2.}
Aus dem Hilfssatze II ergibt sich leicht der Satz I. Die von Null verschiedenen Elemente \(x_{a\beta}\)\Sic{f743} der Determinante \(n\)ten Grades \(|M|\) seien unabhängige Veränderliche. Wenn nicht \(|M| = 0\) ist, so muß ein Glied der Determinante von Null verschieden sein. Durch Umstellung der Spalten kann man erreichen, daß dies das Diagonalglied \(x_{11} x_{22} \cdots x_{nn}\) ist.

Die Determinante möge in zwei Faktoren zerfallen. Da sie in bezug auf die Variabeln einer Reihe eine homogene linare\Sic{f744} Funktion ist, so können diese nur in einem der beiden Faktoren vorkommen. Es mögen die Variabeln der \(p\) ersten Zeilen im ersten Faktor vorkommen, also nicht im zweiten, und die Variabeln der \(n - p\) letzten Zeilen im zweiten Faktor, also nicht im ersten. Dann kommen mit \(x_{11},\penalty300  x_{22},\penalty300  \cdots x_{pp}\) auch die Variabeln der ersten \(p\) Spalten im ersten Faktor vor, und die der letzten \(n - p\) Spalten im zweiten.

Ich benutze nun die Bezeichnung (1) \Go{de-F89-s1}{§ 1}. Sind die Variabeln von \(C\) alle Null, so ist der Satz richtig. Ist \(x_{n1}\) nicht Null, so kommt diese Variable, weil sie der \(n\)ten Zeile angehört, nicht im ersten Faktor vor, und weil sie der ersten Spalte angehört, nicht im zweiten. Daher ist \(|M|\) von \(x_{n1}\) unabhängig, und folglich ist die zu \(x_{n1}\) komplementäre Unterdeterminante \(|N| = 0\). Da ihre Elemente aber unabhängige Veränderliche oder Null sind, so verschwinden ihre Glieder sämtlich. Nach Satz II verschwinden daher in \(N\), also auch in \(M\), alle Elemente, welche \(q\) Zeilen mit \(n - 1 - q + 1\) Spalten gemeinsam haben.

\Head{\SecMark{F89-s3}{§ 3}§ 3.}
Aus dem Satze II ergibt sich auch leicht ein Ergebnis des Hrn. \textsc{Dénis König}, \emph{Uber Graphen und ihre Anwendung auf Determinantentheorie und Mengenlehre, Math. Ann. Bd. 77.}

\emph{Wenn in einer Determinante aus nicht negativen Elementen die Größen jeder Zeile und jeder Spalte dieselbe, von Null verschiedene Summe haben, so können ihre Glieder nicht sämtlich verschwinden.}

Denn wenn alle Glieder von \(|M|\) verschwinden, so verschwinden etwa die Elemente von \(B\) und die der letzten Spalte von \(A\). Haben nun die Größen jeder Reihe die Summe \(s\), so ist die Summe der Größen der \(p\) ersten Reihen, also der Elemente von \(A\) und \(B\), gleich \(ps\), und ebenso die Summe der Größen der \(p\) ersten Spalten, also der Elemente von \(A\) und \(C\). Folglich ist die Summe der Elemente von \(C\) gleich der der Elemente von \(B\), und da diese alle Null sind, und jene nicht \NFolio{F89}{277}negativ, so verschwinden alle Elemente von \(C\), demnach alle Elemente der \(p\)ten Spalte, und mithin ist \(s = 0\).

Die Theorie der Graphen, mittels deren Hr. \textsc{König} den obigen Satz abgeleitet hat, ist nach meiner Ansicht ein wenig geeignetes Hilfsmittel für die Entwicklung der Determinantentheorie. In diesem Falle führt sie zu einem ganz speziellen Satze von geringem Werte. Was von seinem Inhalt Wert hat, ist in dem Satze II ausgesprochen.

\selectlanguage{german}\frenchspacing
\UnitStart{F90}{1}{Letters. Dedekinds Briefe an Frobenius}{1}
\Source{Richard Dedekind, \emph{Gesammelte mathematische Werke}, volume~II (Braunschweig: Vieweg, 1931), pp.~414–442}
\NFolio{F90}{414}\ChapTitle{Aus Briefen an \Sperr{Frobenius}.}
\Center{8. \Sperr{Juni 1882}.}
\ldots{} Die Ihnen bekannte \Sperr{Existenz} einer Substitution \(F\) (bei mir Permutation \(\psi_0\)), für welche \(\omega^p \equiv F\omega \pmod{\mathfrak{p}}\), bildet auch bei mir die eigentliche Basis; Sie schreiben zwar: „Ich irre wohl nicht, wenn ich annehme, dass der durch diesen Satz angedeutete Weg einer von denen ist, die auch Sie früher einmal eingeschlagen, dann aber wohl schliesslich verlassen und durch einen bessern ersetzt haben.“ Aber ich glaube kaum, dass es einen besseren Weg giebt. Mit Hülfe der Theorie der höheren Congruenzen und mit viel Geduld und Zeit ist es mir nach und nach gelungen, die Schwierigkeiten zu überwinden und die Gesetze möglichst einfach zu gestalten. In diesen ist auch, wie Sie vermuthen, der Satz enthalten, für den Sie einen Beweis wünschen, und den Sie so aussprechen:

\Sperr{Ist eine rationale Primzahl \(\mathfrak{o}' p = \mathfrak{p}'_1 \mathfrak{p}'_2 \cdots \mathfrak{p}'_{e'}\), wo \(\mathfrak{p}'_1, \mathfrak{p}'_2 \cdots \mathfrak{p}'_{e'}\) verschiedene Primideale in \(\mathfrak{o}'\) von den Graden \(f'_1,\penalty300  f'_2,\penalty300  \cdots f'_{e'}\) sind, so giebt es in der Gruppe \(\Phi\) des Körpers \(\Omega'\) eine Substitution \(\psi_0\), die aus \(e'\) Cyklen von \(f'_1,\penalty300  f'_2,\penalty300  \cdots f'_{e'}\) Elementen besteht.}

In der That, wenn alle \(a_r = 1\), mithin alle \(g_r = g\) sind, so ist \(X\) gemeinschaftlicher Theiler aller \(\varphi_r \Phi' \varphi_r^{-1}\) und überhaupt aller mit \(\Phi'\) conjugirten Gruppen \(\varphi \Phi' \varphi^{-1}\); da diese aber, wenn wirklich \(\Phi\) die \NFolio{F90}{415}Gruppe von \(\Omega'\), d. h. \(\Omega\) die Norm von \(\Omega'\) ist, keinen gemeinsamen Theiler haben, so muß \(X = 1\), \(g = 1\) sein, d. h. \(p\) ist durch kein Primidealquadrat in \(\Omega\) theilbar. Dann ist
\[\Psi'_r = 1 + \psi_r^{f'_r} + \psi_r^{2 f'_r} + \cdots + \psi_r^{(f_r - 1) f'_r},\]
wo \(\psi_r = \varphi_r^{-1} \psi_0 \varphi_r\),
\[\Phi' \varphi_r^{-1} \Psi = \Phi' \varphi_r^{-1} + \Phi' \varphi_r^{-1} \psi_0 + \Phi' \varphi_r^{-1} \psi_0^2 + \cdots + \Phi' \varphi_r^{-1} \psi_0^{f'_r - 1};\]
ersetzt man in der Zerlegung
\[\Phi = \Phi' \varphi_1^{-1} \Psi + \cdots + \Phi' \varphi_{e'}^{-1} \Psi\]
jeden einzelnen Complex \(\Phi' \varphi_r^{-1} \Psi\) durch das vorstehende System der \(f'_r\) Complexe, so wird \(\Phi\) überhaupt in
\[n' = f'_1 + f'_2 + \cdots + f'_{e'}\]
Complexe \(\Phi' \varphi\) zerlegt, deren jedem bekanntlich eine Permutation von \(\Omega'\) (eine Wurzel der irreductibeln Gleichung vom Grade \(n'\)) entspricht; die Permutation \(\psi_0\) verwandelt dieselben in die Complexe \(\Phi' \varphi \psi_0\), bringt also eine Permutation dieser \(n'\) Complexe (Elemente) \(\Phi' \varphi\) hervor, bei welcher die in \(\Phi' \varphi_r^{-1} \Psi\) enthaltenen \(f'_r\) Complexe (Elemente, Wurzeln) cyklisch in einander übergehen.

\Center{14. \Sperr{Juni 1882}.}
\ldots{} Auf den hiermit wieder zurückerfolgenden Blättern (13--15) haben Sie die Existenz einer Permutation \(\psi_0\) (oder Substitution \(F\)) sehr kurz bewiesen. Bei mir ergiebt sich dieselbe z. B. aus der leicht zu beweisenden Existenz einer ganzen Zahl \(\Theta\), welche \(\pmod{\mathfrak{p}}\) einer irreductibelen Congruenz \(f\)\textsuperscript{ten} Grades mit rationalen Coefficienten genügt, und welche man zugleich (für unseren Zweck) so wählen kann, dass sie nicht durch \(\mathfrak{p}\), wohl aber durch jedes andere in \(p\) aufgehende Primideal theilbar ist; wenn nun \(f(t) = \Pi(t - \Theta \mid \varphi)\), so ist \(f(\Theta) = 0\), mithin \(f(\Theta^p) \equiv 0 \pmod{\mathfrak{p}}\), folglich \(\Theta^p \equiv \Theta \mid \psi_0 \pmod{\mathfrak{p}}\); wäre ferner \(\mathfrak{p} \mid \psi_0^{-1}\) verschieden von \(\mathfrak{p}\), so wäre \(\Theta \equiv 0 \pmod{\mathfrak{p} \mid \psi_0^{-1}}\), also \(\Theta \mid \psi_0 \equiv 0 \pmod{\mathfrak{p}}\), also \(\Theta^p \equiv 0 \pmod{\mathfrak{p}}\), also auch \(\Theta \equiv 0 \pmod{\mathfrak{p}}\), contra hyp. Also \(\mathfrak{p} \mid \psi_0^{-1} = \mathfrak{p}\); \(\mathfrak{p} \mid \psi_0 = \mathfrak{p}\). Nun ist (zufolge Def. von \(\Theta\)) \NFolio{F90}{416}\Sperr{jede} ganze Zahl \(\omega \equiv F(\Theta) \pmod{\mathfrak{p}}\), wo \(F(t)\) eine ganze Function mit ganzen rationalen Coefficienten; mithin \(\omega \mid \psi_0 \equiv F(\Theta) \mid \psi_0 = F(\Theta \mid \psi_0) \equiv F(\Theta^p) \equiv F(\Theta)^p \equiv \omega^p \pmod{\mathfrak{p} \mid \psi_0 = \mathfrak{p}}\).

\Center{5. \Sperr{Februar 1883}.}
\ldots{} Ihr thätiges Interesse an der Zahlentheorie ist mir sehr erfreulich, und die grosse Abkürzung der Untersuchung über die Discriminante, die Sie und Hr. \Sperr{Stickelberger} aufgefunden haben, gefällt mir besonders deshalb, weil die mir immer unliebsame Zuziehung der Theorie der höheren Congruenzen (mit Variabeln) wieder aufgehoben wird. Ihr rationales \(R(\omega)\) ist mir freilich lange bekannt gewesen, aber ich habe nie daran gedacht, es auf so glückliche Weise zu verwenden. Immerhin lege ich aus besonderen, persönlichen Gründen einigen Werth auf den Satz, dass es immer eine reguläre Ordnung giebt, deren Führer durch ein gegebenes Primideal nicht theilbar ist; hierin besteht für mich der letzte Rest und wirkliche Kern ehemaliger Vermuthungen, die zu klären ich lange Zeit gebraucht habe. Zwar weiss ich nicht mehr, ob ich jemals geglaubt habe, jedes System \(\mathfrak{o}\) aller in einem Körper \(\Omega\) enthaltenen ganzen Zahlen sei eine reguläre Ordnung (welcher Fall für die ersten \Sperr{Kummer}'schen Untersuchungen so sehr günstig gewesen ist), aber lange Zeit habe ich es für äusserst wahrscheinlich gehalten und kaum bezweifelt, dass es immer reguläre Ordnungen \(\mathfrak{n}\) gebe, für welche \((\mathfrak{o}, \mathfrak{n})\) durch eine gegebene rationale Primzahl nicht theilbar ist; meine alten Papiere enthalten viele Beweisversuche, die natürlich immer im Sande verlaufen, bis endlich die bessere Erkenntniss kam; und dann hat es wieder lange gedauert, bis ich (etwa vor zwei Jahren, wie ich glaube) das oben genannte Residuum sicher stellen konnte.

Ihr Kriterium darüber, ob ein Ideal \(\mathfrak{k}\) Führer einer Ordnung sein kann, scheint mir mit dem meinigen auch äusserlich fast identisch zu werden, sobald man die Elementartheiler Ihrer Determinante als invariante Theiler der Classenanzahl \((\mathfrak{b}, \mathfrak{a})\) für beliebige Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) auffasst, die ganz unabhängig von Determinanten definirt werden können und von denen der erste der kleinste Multiplicator \NFolio{F90}{417}ist, der \(\mathfrak{b}\) in ein Multiplum von \(\mathfrak{a}\) verwandelt. Sie haben, wie Sie schreiben, aus Ihrer Form noch keinen Nutzen ziehen können für die Beantwortung der Frage nach den Ordnungen, die ein solches Ideal zum Führer haben; dasselbe gilt auch für meine Form. Diese Aufgabe will besonders angegriffen sein. Es leuchtet ein, dass das kleinste gemeinschaftliche Vielfache beliebig vieler Ordnungen \(\mathfrak{n}_1, \mathfrak{n}_2 \cdots\) immer wieder eine Ordnung \(\mathfrak{n}\) ist, deren Führer \(\mathfrak{k}\) zugleich das kleinste gemeinschaftliche Vielfache von den Führern \(\mathfrak{k}_1, \mathfrak{k}_2 \cdots\) jener Ordnungen ist; und dieser Satz lässt sich wenigstens dahin umkehren, dass jede Ordnung \(\mathfrak{n}\) das kleinste gemeinschaftliche Vielfache solcher Ordnungen \(\mathfrak{n}_1, \mathfrak{n}_2 \cdots\) ist, für welche \((\mathfrak{o},\penalty300  \mathfrak{n}_1),\penalty300  (\mathfrak{o},\penalty300  \mathfrak{n}_2) \cdots\) die verschiedenen in \((\mathfrak{o}, \mathfrak{n})\) aufgehenden höchsten Primzahlpotenzen sind; dadurch wird die Untersuchung auf die Betrachtung solcher Ordnungsführer \(\mathfrak{k}\) zurückgeführt, deren Normen Primzahlpotenzen sind. Die nähere Untersuchung, die mehr lästig, als principiell schwierig ist, ergiebt eine große Reichhaltigkeit; die Grundlage bildet der einfachste Fall, wo \(\mathfrak{k}\) ein Primideal \(\mathfrak{p}\) vom Grade \(f\) ist: die Anzahl der verschiedenen Ordnungen \(\mathfrak{n}\), welche \(\mathfrak{p}\) zum Führer haben, ist um eins kleiner, als die Anzahl der Divisoren \(m\) von \(f\); jedem echten Divisor \(m\) entspricht eine Ordnung \(\mathfrak{n}\), welche aus den sämmtlichen Wurzeln \(\nu\) der Congruenz
\[\nu^{p^m} \equiv \nu \pmod{\mathfrak{p}}\]
besteht; \((\mathfrak{n}, \mathfrak{p}) = p^m\); \(N(\mathfrak{p}) = p^f\).

Diese Untersuchung bildet ein Capitel der allgemeinen Theorie der \(n\)-gliedrigen Moduln in einem Körper \(n\)\textsuperscript{ten} Grades, welche in meiner \Sperr{Gauss}-Festschrift (1877), wie ich dort ausdrücklich bemerkt habe, keineswegs vollständig behandelt ist; aber ihre wichtigsten Grundlagen sind doch in dieser Schrift enthalten. Es kommt hierbei auf den Unterschied zwischen umkehrbaren und nicht umkehrbaren Moduln an; ich nenne einen Modul \(\mathfrak{a}\) umkehrbar (auch im allgemeinsten Sinn des Worts Modul), wenn ein Modul \(\mathfrak{b}\) existirt, für welchen \(\mathfrak{a}\mathfrak{b} = \mathfrak{a}^0\), d. h. gleich der Ordnung von \(\mathfrak{a}\) wird; alle solche Moduln \(\mathfrak{b}\) liefern ein und dasselbe Product \(\mathfrak{b}\mathfrak{a}^0\), das ich mit \(\mathfrak{a}^{-1}\) bezeichne, und dessen Ordnung immer \(= \mathfrak{a}^0\) ist; jedes Product von umkehrbaren Moduln ist wieder ein umkehrbarer Modul, und seine Ordnung ist das Product aus den Ordnungen der Factoren. Unter den \(n\)-gliedrigen Moduln eines Körpers \(\Omega\) vom Grade \(n\) sind die einfachsten die Moduln, deren Ordnung \(= \mathfrak{o}\); sie sind alle umkehrbar und identisch \NFolio{F90}{418}mit den Ideal-Quotienten; die Regeln ihrer Multiplication und Division stimmen genau mit denjenigen für rationale Brüche überein; die Definition der Norm ist selbstverständlich. Ähnliches (mit Modification) gilt für die Moduln einer jeden regulären, allgemeiner jeder solchen Ordnung \(\mathfrak{n}\), deren Complement \(\mathfrak{n}'\) umkehrbar ist (weil für jeden solchen Modul \(\mathfrak{a}\) immer \(\mathfrak{a}\mathfrak{a}' = \mathfrak{n}'\) ist). Aber sobald \(n > 2\) ist, haben durchaus nicht mehr alle Ordnungen diese Eigenschaft. Ist nun \(\mathfrak{m}\) ein beliebiger Modul, \(\mathfrak{n}\) seine Ordnung, so ist \(\mathfrak{m}\mathfrak{o}\) immer ein Modul der Ordnung \(\mathfrak{o}\), also ein Ideal-Quotient, und der Führer von \(\mathfrak{m}\), d. h. der Quotient \(\frac{\mathfrak{m}}{\mathfrak{o}}\) ist \(= \mathfrak{k}\mathfrak{m}\), wo \(\mathfrak{k}\) der Führer von \(\mathfrak{n}\); \(N(\mathfrak{m})\) wird definirt als \(N(\mathfrak{m}\mathfrak{o})\). Umgekehrt, ist \(\mathfrak{a}\) ein Modul der Ordnung \(\mathfrak{o}\), so folgt aus der Festschrift (1877) die wichtige Existenz mindestens eines umkehrbaren Moduls \(\mathfrak{m}\) jeder Ordnung \(\mathfrak{n}\), für welchen \(\mathfrak{m}\mathfrak{o} = \mathfrak{a}\) wird; und die sämmtlichen Moduln \(\mathfrak{m}_1\) derselben Ordnung \(\mathfrak{n}\), welche derselben Forderung \(\mathfrak{m}_1\mathfrak{o} = \mathfrak{a}\) genügen, sind die sämmtlichen Producte \(\mathfrak{m}\mathfrak{e}\), wo \(\mathfrak{e}\) alle diejenigen Moduln der Ordnung \(\mathfrak{n}\) durchläuft, für welche \(\mathfrak{e}\mathfrak{o} = \mathfrak{o}\) wird. Der Reichthum an solchen Moduln \(\mathfrak{e}\) ist sehr gross; sie sind natürlich lauter ganze Moduln, d. h. Vielfache von \(\mathfrak{o}\), und zugleich Theiler des Führers \(\mathfrak{k}\), da \(\frac{\mathfrak{e}}{\mathfrak{o}} = \frac{\mathfrak{n}}{\mathfrak{o}} = \mathfrak{k}\) ist.

Hierin bestehen, wenn ich mich recht erinnere, die hauptsächlichsten Gedanken der genannten Theorie, die ich übrigens noch niemals vollständig ausgearbeitet habe; doch hoffe ich, Ihnen nichts Unrichtiges geschrieben zu haben. Wichtig ist diese Theorie, und namentlich scheint sie unerlässlich für die Aufstellung der allgemeinsten Gesetze, welche die bisher bekannten, sogenannten Reciprocitätssätze in sich schliessen. Bei cubischen Körpern \(\Omega\) z. B. kommt die Primideal-Zerlegung derjenigen rationalen Primzahlen \(p\), von denen die Grundzahl \(D = \Delta(\Omega)\) quadratischer Rest ist (die übrigen \(p\) machen keine Schwierigkeit), auf die Betrachtung der ursprünglichen quadratischen Formen \((a,\penalty300  \frac{1}{2} b,\penalty300  c)\) zurück, deren Discriminante \(b^2 - 4ac = D\) ist; die Anzahl der Classen dieser Formen oder der entsprechenden Modul-Classen ist immer durch 3 theilbar, und ein gewisses Drittel dieser Classen bildet eine Gruppe; je nachdem \(p\) durch eine Form dieser Gruppe darstellbar ist oder nicht, ist \(\mathfrak{o}p\) in \(\Omega\) ein Product von drei Primidealen ersten Grades oder ein Primideal dritten Grades. Für negative \(D\) hängt dies mit der complexen Multiplication der \NFolio{F90}{419}elliptischen Functionen zusammen, was auch \Sperr{Kronecker} vollständig erkannt zu haben scheint. Ich habe diesen Satz, der ohne jeden Zweifel ganz allgemein, auch für positive \(D\) gilt, vor 11 Jahren durch Induction gefunden (\Sperr{Schlömilch}'s Zeitschrift, Jahrgang 18; 1873. Literaturzeitung S. 22 und S. 43, wo der durch die Schuld des Herrn \Sperr{Schlömilch} ausgelassene Zusatz steht), gestehe aber gern, dass ich ihn noch nicht für alle Fälle bewiesen habe; doch hoffe ich dies noch zu erreichen. Er gilt sogar, wenn \(D\) eine positive Quadratzahl, mithin \(\Omega\) ein Normalkörper ist, der aus der Kreistheilung entspringt. Ich glaube gewiss, man wird dereinst ganz allgemeine Gesetze finden, welche gestatten, die Primideale eines Körpers unmittelbar abzuleiten aus seiner Discriminante und seinen übrigen Invarianten (die auch Ideale verwandter Körper sein können); doch mögen wir wohl noch recht weit von diesem Ziele entfernt sein! In den letzten Jahren habe ich mich sehr wenig mit diesen Fragen beschäftigt, zu denen ich aber grosse Lust habe zurückzukehren, weil sie mir von allen die interessantesten zu sein scheinen. \ldots

\Center{8. \Sperr{Februar 1895}.}
\ldots{} Auf Ihre Arbeit über die Gruppen bin ich sehr gespannt, da die Einfachheit Ihrer Methoden, unter Anderem Ihr Beweis, dass in einer Gruppe, deren Grad durch die Primzahl \(p\) theilbar ist, es immer ein Element \(p\)\textsuperscript{ter} Ordnung giebt, mich sehr erfreut hat; ich war in den ersten Jahren meiner Gruppen-Studien (1855--1858) auf einem viel umständlicheren Wege dahin gekommen. Auch später habe ich gewisse Gruppen-Fragen immer nur so weit verfolgt, wie es Veranlassungen von anderer Seite her mit sich brachten; sollte es also der Zufall wollen, dass ich mich mit dem Gegenstande Ihrer Arbeit schon jemals beschäftigt hätte, so würde ich doch gewiss weit hinter Ihnen zurückgeblieben sein. Um auf gut Glück zu rathen, frage ich: drängen sich in Ihre Untersuchung auch übercomplexe \Sperr{Grössen} ein mit nicht commutativer Multiplication? Doch will ich Sie keineswegs mit der Bitte um eine Antwort bemühen, die \NFolio{F90}{420}ich am besten durch Ihre Abhandlung erhalten werde. Ihre äusserst scharfsinnige Untersuchung über die Elementartheiler der Determinanten habe ich mit grossem Interesse studirt; ich leugne nicht, dass ich bei dem Beweise in §. 1 die unbestimmte Empfindung habe, als könnte er auch wohl ohne die Gleichung \Go{de-q-F90-0-6}{(6)} auf S. 4 gelingen, aber ich bin ganz ausser Stande, etwas Anderes an die Stelle zu setzen. \ldots

\Center{\Sperr{12. Februar 1895}.}
\ldots{} Keine Entschuldigung habe ich für meine gewagte Bemerkung bezüglich Ihrer Abhandlung über die Elementartheiler --- die unbestimmte Empfindung entspringt aus einer in diesem Falle wohl sehr thörichten Abneigung gegen Potenzen-Folgen --- um so mehr muss ich um Nachsicht wegen deren Äusserung bitten. Auch meine Frage wegen der Benutzung übercomplexer Grössen in der Gruppen-Theorie war sehr dreist; sie ging hervor aus einer Beobachtung, die ich im Februar 1886 gemacht, dann aber nicht weiter verfolgt habe, obwohl sie mir merkwürdig genug erschien; vielleicht darf ich mir einmal erlauben, sie Ihnen vorzulegen, auf die Gefahr hin, dass sie vor Ihrer Kritik gänzlich dahin schwindet, möglicherweise auch gar nicht einmal neu ist. \ldots

\Center{\Sperr{25. März 1896}.}
\ldots{} Da ich einmal von Gruppen spreche, so möchte ich noch eine andere Betrachtung erwähnen, auf die ich im Februar 1886 gekommen bin. Zu jeder \Sperr{Gruppe} \(n\)\textsuperscript{ten} Grades \(G\) bilde ich eine \Sperr{Form} \(n\)\textsuperscript{ten} Grades \(H\) mit \(n\) Variabelen, die ich die \Sperr{Determinante} von \(G\) nenne: sind \(1, 2 \cdots n\) die in irgend einer Ordnung aufgeschriebenen Elemente von \(G\), so lasse ich jedem Elemente \(r\) der Gruppe \(G\) eine Variabele \(x_r\) entsprechen, und bilde die Determinante
\[H = \begin{vmatrix} x_{11'}, & x_{21'} & \cdots & x_{n1'} \\ x_{12'}, & x_{22'} & \cdots & x_{n2'} \\ \dots & \dots & \dots & \dots \\ x_{1n'}, & x_{2n'} & \cdots & x_{nn'} \end{vmatrix},\]
wo \(r'\) das zu \(r\) reciproke Element von \(G\) bedeutet. Ist \(G\) eine \Sperr{Abel}'sche Gruppe, und sind \(\psi', \psi'' \cdots \psi^{(n)}\) die ihr entsprechenden \Sperr{Charaktere} (Einheitswurzeln), so ist die Determinante \(H\) eine zerlegbare Form, nämlich das Product der \(n\) linearen Factoren
\[\sum\limits^{r} \psi^{(s)}(r) x_r = \psi^{(s)}(1) x_1 + \cdots + \psi^{(s)}(n) x_n,\] \NFolio{F90}{421}die den \(n\) Werthen von \(s\) entsprechen (ein Satz, welcher in \Sperr{dieser} Allgemeinheit, wie ich glaube, noch nicht ausgesprochen ist). Wenn aber \(G\) keine \Sperr{Abel}'sche Gruppe ist, so besitzt ihre Determinante \(H\), soweit ich es untersucht habe, ausser linearen Factoren (wie z. B. immer \(x_1 + x_2 + \cdots + x_n\)) auch Factoren höheren Grades, die im gewöhnlichen Sinne unzerlegbar sind; aber diese werden wieder zerlegbar in lineare Factoren, wenn man ausser den gewöhnlichen Zahlen als Coefficienten auch \Sperr{übercomplexe} Zahlen (mit nicht commutativer Multiplication) gestattet, die den Gesetzen der Gruppe \(G\) entsprechen. Bei der obigen Quaternion-Gruppe \(Q\) z. B. treten auf diese Weise bei der erzwungenen Zerlegung ihrer Determinante in lineare Factoren (deren vier gewöhnliche Coefficienten haben) in der That \Sperr{Hamilton}'s Quaternion-\Sperr{Zahlen} auf. Man darf überhaupt wohl vermuthen, dass die Eigenschaften einer Gruppe \(G\) hinsichtlich ihrer Theiler sich in der Zerlegung ihrer Determinante \(H\) wiederspiegeln werden; ausser einer Spur, die auf einen Zusammenhang zwischen der Anzahl der gewöhnlichen linearen Factoren von \(H\) und denjenigen Normaltheilern \(A\) von \(G\) hindeutet, welche die Eigenschaft \(Ars = Asr\) besitzen, habe ich aber noch gar Nichts gefunden, und es ist überhaupt wohl möglich, dass bei der ganzen Sache vorläufig wenig herauskommen wird. \ldots

\Center{3. \Sperr{April 1896}.}
\ldots{} Erwähnen möchte ich noch Folgendes. Man sieht leicht, dass \(Q\) durch 24 Transformationen, bei welchen sich nur die sechs \Sperr{Buchstaben} \(\alpha,\penalty300  \alpha^{-1},\penalty300  \beta,\penalty300  \beta^{-1},\penalty300  \gamma,\penalty300  \gamma^{-1}\) mit einander vertauschen, isomorph in sich selbst übergeht; die Gruppe \(T\) dieser Transformationen ist also eine Untergruppe von der Gruppe \(V_6\) aller 720 Versetzungen von 6 Elementen, und zwar habe ich gefunden, dass diese Gruppe \(T\) isomorph ist mit der Gruppe \(V_4\) aller 24 Versetzungen von 4 Elementen \(a,\penalty300  b,\penalty300  c,\penalty300  d\). Bezeichnet man nämlich allgemein mit \((a, d)\) die Vertauschung (Transposition) von nur zwei verschiedenen Elementen \(a, d\), so wird die Gruppe \(T\) \Sperr{erzeugt} durch die drei Elemente zweiten Grades
\[\begin{aligned} (\alpha, \alpha^{-1})(\beta, \gamma)(\beta^{-1}, \gamma^{-1}) &\equiv (a, d), \\ (\beta, \beta^{-1})(\gamma, \alpha)(\gamma^{-1}, \alpha^{-1}) &\equiv (b, d), \\ (\gamma, \gamma^{-1})(\alpha, \beta)(\alpha^{-1}, \beta^{-1}) &\equiv (c, d), \end{aligned}\] \NFolio{F90}{422}wo das Zeichen \(\equiv\) das isomorphische Entsprechen bedeuten soll. Dass die Gruppe \(V_6\) eine solche transitive Untergruppe \(T \equiv V_4\) (vom Index 30) besitzt, wird wohl schon lange bekannt sein; jedenfalls soll dies von meinem Aufsatz über die \Sperr{Hamilton}'schen Gruppen ausgeschlossen werden.

Ebenso wenig werde ich dort von der \Sperr{allgemeinen} Bedeutung der Commutatoren \(\psi^{-1} \varphi^{-1} \psi \varphi\) sprechen, auf welche ich vor vielen Jahren bei der Aufgabe gekommen bin, aus irgend einem Normal-Körper alle darin enthaltenen \Sperr{Abel}'schen Körper auszuscheiden. Man findet leicht (--- was, wie ich aus Ihrem Briefe schliesse, auch Ihnen gewiss bekannt ist ---) den Satz: „Die erforderliche und hinreichende Bedingung dafür, dass \(A\) ein invarianter Theiler der Gruppe \(G\), und zugleich \(G/A\) eine \Sperr{Abel}'sche Gruppe ist (\(Ars = Asr\)), besteht darin, dass alle Commutatoren von je zwei Elementen \(r, s\) der Gruppe \(G\) in der Gruppe \(A\) enthalten sind; die \Sperr{kleinste} solche Gruppe \(A\) (diejenige nämlich, welche durch alle Commutatoren \Sperr{erzeugt} wird) ist der gemeinsame Theiler von allen \(A\).“ Ich erwähne dies auch nur, um nochmals auf die von Ihnen günstig aufgenommene \Sperr{Determinante} \(H\) irgend einer Gruppe \(G\) zurückzukommen, welche ich vor 10 Jahren an einigen sehr speciellen Beispielen (\(V_3\) vom Grade 6, \(Q\) vom Grade 8) und einigen allgemeineren (complexe Multiplication) untersucht habe. Auf Ihre Anfrage wegen des einen Punctes gestehe ich, dass ich nichts Bestimmtes \Sperr{weiss}, aber ich \Sperr{vermuthe} allerdings, dass die Anzahl der linearen Factoren der Determinante \(H\) der Index der eben genannten kleinsten Gruppe \(A\), also der Grad der \Sperr{Abel}'schen Gruppe \(G/A\) ist, und dass diese Factoren in gewisser Weise den \Sperr{Charakteren} dieser letzteren Gruppe entsprechen. Es würde mich sehr freuen, wenn Sie sich in diese Dinge versenken wollten, weil ich deutlich fühle, dass ich hier Nichts zu Stande bringen werde. Dass Ihre Determinante der Charakteristiken-Gruppe in den Thetafunctionen wesentlich mit meinem \(H\) übereinstimmt (besser umgekehrt), scheint mir nach Einblick in Ihre Abhandlung (Crelle 96, S. 100) ganz unzweifelhaft, und Ihnen gebührt daher auch die volle Priorität für diese Gruppen-Determinanten. Was den Fall der \Sperr{Abel}'schen \NFolio{F90}{423}Gruppen betrifft, so habe ich wohl in den Wiener Sitzungs-Berichten einige darauf bezügliche Aufsätze (von \Sperr{Gegenbauer}?) gesehen; doch glaube ich nicht, dass der Satz in seiner Allgemeinheit dort ausgesprochen ist. \ldots

\Center{6. \Sperr{April 1896}.}
\ldots{} Für den Fall, dass Sie sich noch näher mit den Gruppen-Determinanten beschäftigen wollen, erlaube ich mir hiermit, Ihnen wenigstens zwei von den Beispielen zu senden, die ich im Februar 1886 ausgerechnet habe; doch übergehe ich die übercomplexe Zerlegung der nicht linearen Factoren.

\Center{Beispiel 1.}
\Center{Gruppe \(V_3\) der sechs Versetzungen von drei Buchstaben \(a,\penalty300  b,\penalty300  c\).}
\Center{Bezeichnung und Composition der Substitutionen:}
\FitTab{
\begin{tabular}{c||c|c|c} \hline & \(a\) & \(b\) & \(c\) \\ \hline\hline 1 & \(a\) & \(b\) & \(c\) \\ \hline 2 & \(b\) & \(c\) & \(a\) \\ \hline 3 & \(c\) & \(a\) & \(b\) \\ \hline 4 & \(a\) & \(c\) & \(b\) \\ \hline 5 & \(c\) & \(b\) & \(a\) \\ \hline 6 & \(b\) & \(a\) & \(c\) \end{tabular}}

\FitTab{\begin{tabular}{c||c|c|c|c|c|c} \hline & \(1^{-1}\) & \(2^{-1}\) & \(3^{-1}\) & \(4^{-1}\) & \(5^{-1}\) & \(6^{-1}\) \\ \hline\hline 1 & 1 & 3 & 2 & 4 & 5 & 6 \\ \hline 2 & 2 & 1 & 3 & 5 & 6 & 4 \\ \hline 3 & 3 & 2 & 1 & 6 & 4 & 5 \\ \hline 4 & 4 & 5 & 6 & 1 & 3 & 2 \\ \hline 5 & 5 & 6 & 4 & 2 & 1 & 3 \\ \hline 6 & 6 & 4 & 5 & 3 & 2 & 1 \end{tabular}}

\noindent Setzt man
\[1 + \varrho + \varrho^2 = 0\]
und
\[\begin{aligned} u &= x_1 + x_2 + x_3, & v &= x_4 + x_5 + x_6, \\ u_1 &= x_1 + \varrho x_2 + \varrho^2 x_3, & v_1 &= x_4 + \varrho x_5 + \varrho^2 x_6, \\ u_2 &= x_1 + \varrho^2 x_2 + \varrho x_3, & v_2 &= x_4 + \varrho^2 x_5 + \varrho x_6, \end{aligned}\]
so wird die Gruppen-Determinante
\[\left|\begin{array}{ccc|ccc} x_1 & x_3 & x_2 & x_4 & x_5 & x_6 \\ x_2 & x_1 & x_3 & x_5 & x_6 & x_4 \\ x_3 & x_2 & x_1 & x_6 & x_4 & x_5 \\ \hline x_4 & x_5 & x_6 & x_1 & x_3 & x_2 \\ x_5 & x_6 & x_4 & x_2 & x_1 & x_3 \\ x_6 & x_4 & x_5 & x_3 & x_2 & x_1 \end{array}\right| = (u + v)(u - v)(u_1 u_2 - v_1 v_2)^2\] \NFolio{F90}{424}am kürzesten wohl durch Multiplication mit der Determinante
\[\left|\begin{array}{ccc|ccc} 1 & 1 & 1 & 1 & 1 & 1 \\ 1 & \varrho & \varrho^2 & 1 & \varrho & \varrho^2 \\ 1 & \varrho^2 & \varrho & 1 & \varrho^2 & \varrho \\ \hline 1 & 1 & 1 & -1 & -1 & -1 \\ 1 & \varrho & \varrho^2 & -1 & -\varrho & -\varrho^2 \\ 1 & \varrho^2 & \varrho & -1 & -\varrho^2 & -\varrho \end{array}\right| = 6^3 = 216.\]

Die Gruppe \(1 + 2 + 3\) der Commutatoren hat den Index \Sperr{zwei}, gleich der Anzahl der linearen Factoren.

\Center{Beispiel 2.}
Bezeichnet man die Elemente \(1,\penalty300  \varepsilon,\penalty300  \alpha,\penalty300  \alpha^{-1},\penalty300  \beta,\penalty300  \beta^{-1},\penalty300  \gamma,\penalty300  \gamma^{-1}\) der Quaternion-Gruppe \(Q\) mit \(1,\penalty300  2,\penalty300  3,\penalty300  4,\penalty300  5,\penalty300  6,\penalty300  7,\penalty300  8\), so ist die entsprechende Gruppen-Determinante
\[\begin{aligned} & \left|%
\right\} = x_7 \pm x_8.\]

Die Anzahl \Sperr{vier} der linearen Factoren ist zugleich der Index der Commutator-Gruppe \([2] = 1 + 2\). Die Quadratsumme \(v_1^2 + v_2^2\) \NFolio{F90}{425}\(+ v_3^2 + v_4^2\) hat mich damals sehr erfreut und dazu veranlasst, auch andere Gruppen-Determinanten in lineare Factoren mit übercomplexen Coefficienten zu zerlegen; dies gelingt zwar, aber herausgekommen ist dabei \Sperr{Nichts}!

Mit dem Wunsche, dass diese immerhin merkwürdigen Erscheinungen Sie zu einer tieferen Ergründung reizen mögen, verbleibe ich \ldots

\Center{27. \Sperr{April 1896}.}
\ldots{} Aber so viel sehe ich zu meiner unaussprechlichen Freude auch jetzt schon, dass Sie in raschem Siegeslaufe wahrhaft bewunderungswürdige Erfolge errungen haben, und wenn ich heute auch ausser Stande bin, über die Sache selbst zu schreiben, so will ich doch nicht länger zögern, Ihnen meine herzlichsten Glückwünsche zu diesen Erfolgen zu senden, denen ich eine sehr hohe Bedeutung für die Gruppen-Theorie zuschreibe. Meine Bewunderung ist um so grösser, je aufrichtiger ich mir eingestehen muss, dass ich nimmermehr zu solchen Erfolgen hätte gelangen können, weil meiner gar zu einseitigen Bildung das erforderliche Rüstzeug fehlt, das Sie wie kein Anderer beherrschen. Ich würde daher auch Bedenken tragen, die beiliegenden Bogen Ihrer Einsicht zu unterbreiten, aber da Sie mich in einem Ihrer Briefe zur Mittheilung fernerer Beispiele von Gruppen-Determinanten aufgefordert haben, so sende ich Ihnen hierbei ein altes Beispiel 3. und ein daraus durch Verallgemeinerung kürzlich entstandenes Beispiel 4. auf die Gefahr hin, dass Sie über meine ungeübte Handhabung der Technik lächeln werden. Von der schon mehrmals erwähnten Zerlegung in hypercomplexe lineare Factoren, die, wie schwach sie mir augenblicklich auch erscheint, doch vielleicht den Keim von etwas Brauchbarem enthalten kann, werde ich mir ein anderes Mal zu schreiben erlauben, wenn mein Denken sich gebessert hat. \ldots

\Head{\SecMark{F90-h7097}{Gruppen-Determinanten}Gruppen-Determinanten.}
\Center{\Sperr{Beispiel 3 (vom 17. Februar 1886)}.}
Verallgemeinerung von Beispiel 1. --- Es sei \(\mathfrak{A}\) eine \Sperr{Abel}'sche Gruppe von \(m\) Elementen
\[\alpha = 1, 2, 3 \cdots m,\]
und es seien
\[\psi = \psi_1, \psi_2, \psi_3 \cdots \psi_m\] \NFolio{F90}{426}die \Sperr{Charaktere} von \(\mathfrak{A}\) (\Sperr{Dirichlet}, Aufl. 3, S. 581; Aufl. 4, S. 612); dieselben bilden eine (mit \(\mathfrak{A}\) isomorphe) Gruppe in der Weise, dass je zwei solche \(\psi', \psi''\) einen Charakter \(\psi'\psi''\) erzeugen, welcher durch \(\psi'\psi''(\alpha) = \psi'(\alpha)\psi''(\alpha)\) für alle \(\alpha\) definirt ist; \(\psi^{-1}(\alpha) = \psi(\alpha^{-1})\); \(\psi\psi^{-1} = \psi^0\) ist der Haupt-Charakter, \(\psi^0(\alpha) = 1\) für alle \(\alpha\) und alle \(\psi\). Die aus den \(m^2\) Einheits-Wurzeln \(\psi(\alpha)\) gebildete Determinante
\[\Psi = \begin{vmatrix} \psi_1(1) & \cdots & \psi_1(m) \\ \dots & \dots & \dots \\ \psi_m(1) & \cdots & \psi_m(m) \end{vmatrix} = \pm \Psi' = \pm \begin{vmatrix} \psi_1^{-1}(1) & \cdots & \psi_1^{-1}(m) \\ \dots & \dots & \dots \\ \psi_m^{-1}(1) & \cdots & \psi_m^{-1}(m) \end{vmatrix}\]
ist von Null verschieden; \(\Psi\Psi' = m^m\).~---

Nun bilde ich aus \(\mathfrak{A}\) durch Hinzufügung eines Elementes \Sperr{zweiter} Ordnung \(\beta\), welches sich mit den \(\alpha\) nach dem Gesetze
\[\beta\alpha = \alpha^{-1}\beta\]
verbindet, das System
\[\mathfrak{G} = \mathfrak{A} + \mathfrak{A}\beta,\]
welches, wie man leicht sieht (vergl. das folgende Beispiel 4), eine \Sperr{Gruppe} ist (im Beispiel 1. war \(m = 3\)). Es soll die \Sperr{Determinante} \(D\) dieser Gruppe \(\mathfrak{G}\) gebildet werden, also eine Function von \(2m\) Variabelen \(x_\alpha, y_\alpha\), die resp. den Elementen \(\alpha, \alpha\beta\) entsprechen, nämlich
\[D = \left|\begin{array}{ccc|ccc} x_{11^{-1}} & \cdots & x_{m1^{-1}} & y_{11} & \cdots & y_{m1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ x_{1m^{-1}} & \cdots & x_{mm^{-1}} & y_{1m} & \cdots & y_{mm} \\ \hline y_{11} & \cdots & y_{m1} & x_{11^{-1}} & \cdots & x_{m1^{-1}} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ y_{1m} & \cdots & y_{mm} & x_{1m^{-1}} & \cdots & x_{mm^{-1}} \end{array}\right|\]
Um sie umzuformen, multiplicire ich sie \Sperr{zeilenweise} mit
\[\Psi\Psi' = \left|\begin{array}{ccc|ccc} \psi_1(1) & \cdots & \psi_1(m) & 0 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ \psi_m(1) & \cdots & \psi_m(m) & 0 & \cdots & 0 \\ \hline 0 & \cdots & 0 & \psi_1^{-1}(1) & \cdots & \psi_1^{-1}(m) \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \cdots & 0 & \psi_m^{-1}(1) & \cdots & \psi_m^{-1}(m) \end{array}\right|\]
und zwar (\Sperr{wie immer im Folgenden}) in der Weise, dass die \Sperr{Spalte} des Productes durch die Zeile des \Sperr{Multiplicands} \(D\), die \Sperr{Zeile} des \NFolio{F90}{427}Productes durch die Zeile des \Sperr{Multiplicators} \(\Psi\Psi'\) bestimmt wird; führt man noch die Bezeichnungen
\[\begin{aligned} u_\mu &= \sum\limits^{\alpha} x_\alpha \psi_\mu(\alpha), & v_\mu &= \sum\limits^{\alpha} y_\alpha \psi_\mu(\alpha), \\ u'_\mu &= \sum\limits^{\alpha} x_\alpha \psi_\mu^{-1}(\alpha), & v'_\mu &= \sum\limits^{\alpha} y_\alpha \psi_\mu^{-1}(\alpha) \end{aligned}\]
ein, so wird das Product
\[D\Psi\Psi' = \left|\begin{array}{ccc|ccc} u_1\psi_1(1) & \cdots & u_1\psi_1(m) & v_1\psi_1^{-1}(1) & \cdots & v_1\psi_1^{-1}(m) \\ \dots & \dots & \dots & \dots & \dots & \dots \\ u_m\psi_m(1) & \cdots & u_m\psi_m(m) & v_m\psi_m^{-1}(1) & \cdots & v_m\psi_m^{-1}(m) \\ \hline v'_1\psi_1(1) & \cdots & v'_1\psi_1(m) & u'_1\psi_1^{-1}(1) & \cdots & u'_1\psi_1^{-1}(m) \\ \dots & \dots & \dots & \dots & \dots & \dots \\ v'_m\psi_m(1) & \cdots & v'_m\psi_m(m) & u'_m\psi_m^{-1}(1) & \cdots & u'_m\psi_m^{-1}(m) \end{array}\right|.\]
Diese Determinante ist aber zugleich das Product aus Multiplicand
\[\Psi\Psi' = \left|\begin{array}{ccc|ccc} \psi_1(1) & \cdots & \psi_m(1) & 0 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ \psi_1(m) & \cdots & \psi_m(m) & 0 & \cdots & 0 \\ \hline 0 & \cdots & 0 & \psi_1^{-1}(1) & \cdots & \psi_m^{-1}(1) \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \cdots & 0 & \psi_1^{-1}(m) & \cdots & \psi_m^{-1}(m) \end{array}\right|\]
und Multiplicator
\[\prod\limits^{\mu} (u_\mu u'_\mu - v_\mu v'_\mu) = \left|\begin{array}{ccc|ccc} u_1 & \cdots & 0 & v_1 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \cdots & u_m & 0 & \cdots & v_m \\ \hline v'_1 & \cdots & 0 & u'_1 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \cdots & v'_m & 0 & \cdots & u'_m \end{array}\right|.\]
Mithin ist unsere Gruppen-Determinante
\[D = \prod\limits^{\mu} (u_\mu u'_\mu - v_\mu v'_\mu) = \prod\limits^{\mu} \begin{vmatrix} u_\mu, & v_\mu \\ v'_\mu, & u'_\mu \end{vmatrix}\]
zunächst ein Product von \(m\) Factoren zweiten Grades. Bedeutet nun \(a\) die Anzahl der \Sperr{zweiseitigen} (ambigen) Elemente \(\alpha = \alpha^{-1}\) der Gruppe \(\mathfrak{A}\), so ist \(m = aa'\), wo \(a'\) die Anzahl aller verschiedenen \NFolio{F90}{428}\Sperr{Quadrate} \(\alpha^2\) bedeutet. Zugleich ist \(a\) die Anzahl aller zweiseitigen Charaktere \(\psi = \psi^{-1}\); dies folgt unmittelbar aus der oben erwähnten Isomorphie der Gruppe \(\mathfrak{A}\) mit der ihrer Charaktere, oder auch aus der Betrachtung der \Sperr{Gruppe} \(\mathfrak{A}'\) der \(a'\) Quadrate \(\alpha^2\), weil ihr Index \((\mathfrak{A}', \mathfrak{A}) = a\) nach einem allgemeinen Satz zugleich die Anzahl derjenigen Charaktere \(\psi\) von \(\mathfrak{A}\) sein muß, welche den Haupt- (oder jeden anderen bestimmten) Charakter der Untergruppe \(\mathfrak{A}'\) in sich schliessen, also die Eigenschaft \(\psi(\alpha^2) = 1\), d. h. \(\psi = \psi^{-1}\) haben. Für jeden zweiseitigen Charakter \(\psi_\mu\) wird \(u'_\mu = u_\mu\), \(v'_\mu = v_\mu\), also \(u_\mu u'_\mu - v_\mu v'_\mu = (u_\mu + v_\mu)(u_\mu - v_\mu)\), woraus \(2a\) verschiedene lineare Factoren von \(D\) entspringen. Die übrigen \(m - a\) Charaktere zerfallen in \(1/2(m - a)\) Paare \(\psi_\mu\) und \(\psi_{\mu'} = \psi_\mu^{-1}\), und da \(u_{\mu'} = u'_\mu\), \(v_{\mu'} = v'_\mu\), \(u'_{\mu'} = u_\mu\), \(v'_{\mu'} = v_\mu\), so entspricht jedem Paar das Quadrat \((u_\mu u'_\mu - v_\mu v'_\mu)^2\) einer quadratischen Function, welche (im gewöhnlichen Sinne) unzerlegbar ist. Die \Sperr{Commutatoren} von je zwei Elementen der Gruppe \(\mathfrak{G}\) sind, wie man leicht findet, die \(a'\) Quadrate \(\alpha^2\); die von ihnen gebildete Gruppe \(\mathfrak{A}'\) hat in \(\mathfrak{G}\) den Index \((\mathfrak{A}',\penalty300  \mathfrak{G}) = (\mathfrak{A}',\penalty300  \mathfrak{A})(\mathfrak{A},\penalty300  \mathfrak{G}) = 2a\), welcher mit der Anzahl der linearen Factoren von \(D\) übereinstimmt.~---

\Head{\SecMark{F90-h7101}{Gruppen-Determinanten}Gruppen-Determinanten.}
\Center{\Sperr{Beispiel 4 (vom 18. April 1896)}.}
Verallgemeinerung von Beispiel 3. --- Zu der \Sperr{Abel}'schen Gruppe \(\mathfrak{A}\) von \(m\) Elementen \(\alpha\) (und \(m\) Charakteren \(\psi\)) lasse ich eine \Sperr{beliebige} Gruppe \(\mathfrak{B}\) von \(n\) Elementen \(\beta\) hinzutreten, welche sich mit jenen nach dem Gesetze
\[\beta\alpha = \alpha^{\beta'}\beta \tag{1}\]
verbinden, unter der \Sperr{Annahme}, dass die den \(n\) Elementen \(\beta\) entsprechenden \(n\) Exponenten \(\beta'\) relative Primzahlen zu \(m\) sind und dem Gesetze
\[(\beta_1\beta_2)' \equiv \beta'_1\beta'_2 \pmod{m} \tag{2}\]
genügen. Ich nehme ferner an, dass \(\mathfrak{A}\) und \(\mathfrak{B}\) nur das Haupt-Element \(\alpha^0 = \beta^0\) gemeinsam haben; dann bildet der aus \(mn\) verschiedenen Elementen \(\alpha\beta\) bestehende Complex
\[\mathfrak{G} = \mathfrak{A}\mathfrak{B} \tag{3}\]
eine \Sperr{Gruppe}. Dies ergiebt sich am deutlichsten, wenn man die Gruppen \(\mathfrak{A}\), \(\mathfrak{B}\) zunächst ganz \Sperr{getrennt} betrachtet und jeder Combination \NFolio{F90}{429}eines Elementes \(\alpha\) von \(\mathfrak{A}\) mit einem Elemente \(\beta\) von \(\mathfrak{B}\) ein etwa mit \((\alpha, \beta)\) zu bezeichnendes Element eines neuen Systems \(\mathfrak{G}\) entsprechen läßt, mit der Bedingung, daß diese \(mn\) Elemente \((\alpha, \beta)\) alle von einander verschieden sein sollen (der Einfachheit wegen); die Composition dieser Elemente definire man durch
\[(\alpha_1, \beta_1)(\alpha_2, \beta_2) = (\alpha_1\alpha_2^{\beta'_1}, \beta_1\beta_2), \tag{4}\]
so ist \(\mathfrak{G}\) wirklich eine \Sperr{Gruppe}. Denn \Sperr{erstens} gehorcht diese Composition (4) zufolge (2) dem associativen Gesetz; \Sperr{zweitens} ist
\[(\alpha^0, \beta^0)(\alpha, \beta) = (\alpha, \beta)(\alpha^0, \beta^0) = (\alpha, \beta), \tag{5}\]
weil \((\beta^0)' \equiv 1 \pmod{m}\); definirt man ferner die \(n\) \Sperr{Zahlen} \(\beta''\) durch\FA{q-F90-0-6}
\[\beta'\beta'' \equiv 1 \pmod{m}, \tag{6}\]
woraus auch
\[(\beta_1\beta_2)'' \equiv \beta''_1\beta''_2 \pmod{m} \tag{7}\]
folgt, so ist \Sperr{drittens}
\[(\alpha, \beta)(\alpha^{-\beta''}, \beta^{-1}) = (\alpha^{-\beta''}, \beta^{-1})(\alpha, \beta) = (\alpha^0, \beta^0). \tag{8}\]
Hiermit ist die Gruppen-Eigenschaft von \(\mathfrak{G}\) bekanntlich erwiesen, und man kann
\[(\alpha, \beta)^0 = (\alpha^0, \beta^0), \quad (\alpha, \beta)^{-1} = (\alpha^{-\beta''}, \beta^{-1}) \tag{9}\]
setzen. Zufolge (4) ist nun
\begin{align} (\alpha, \beta) &= (\alpha, \beta^0)(\alpha^0, \beta), \tag{10} \\ (\alpha_1, \beta^0)(\alpha_2, \beta^0) &= (\alpha_1\alpha_2, \beta^0), \tag{11} \\ (\alpha^0, \beta_1)(\alpha^0, \beta_2) &= (\alpha^0, \beta_1\beta_2). \tag{12} \end{align}
Es giebt also in \(\mathfrak{G}\) eine mit \(\mathfrak{A}\) isomorphe \Sperr{Abel}'sche Gruppe von \(m\) Elementen \((\alpha, \beta^0)\), und eine mit \(\mathfrak{B}\) isomorphe Gruppe von \(n\) Elementen \((\alpha^0, \beta)\), und zufolge (10) ist \(\mathfrak{G}\) das Product aus diesen beiden Gruppen, welche nur das Haupt-Element \((\alpha^0, \beta^0)\) gemeinsam haben; hieraus folgt die Berechtigung, in \(\mathfrak{G}\) jedes Element \((\alpha, \beta^0)\) kurz durch \(\alpha\), jedes Element \((\alpha^0, \beta)\) kurz durch \(\beta\) zu bezeichnen, woraus dann \(\alpha^0 = \beta^0\) und \((\alpha, \beta) = \alpha\beta\), \(\mathfrak{G} = \mathfrak{A}\mathfrak{B}\) folgt. Die Composition (4) lautet
\[\alpha_1\beta_1\alpha_2\beta_2 = \alpha_1\alpha_2^{\beta'_1}\beta_1\beta_2,\]
worin (1) enthalten ist. (In diesem Winter habe ich mich mit viel allgemeineren Zusammensetzungen von zwei Gruppen \(\mathfrak{A}\), \(\mathfrak{B}\) zu einer Product-Gruppe \(\mathfrak{A}\mathfrak{B}\) beschäftigt).~---

\NFolio{F90}{430}Bezeichnet man nun der Einfachheit halber die dem Elemente \(\alpha\beta\) entsprechende Variabele der Gruppen-Determinante \(D\) selbst mit \(\alpha\beta\) (statt mit \(x_{\alpha\beta}\)), und ordnet die letztere in \(n^2\) Felder von je \(m^2\) Elementen, so wird
\[D = \left|\begin{array}{c|c|c} \cdots (\alpha\beta_1)(\alpha_1\beta_1)^{-1} \cdots & \cdots & \cdots (\alpha\beta_n)(\alpha_1\beta_1)^{-1} \cdots \\ \dots & \dots & \dots \\ \cdots (\alpha\beta_1)(\alpha_m\beta_1)^{-1} \cdots & \cdots & \cdots (\alpha\beta_n)(\alpha_m\beta_1)^{-1} \cdots \\ \hline \dots & \dots & \dots \\ \hline \cdots (\alpha\beta_1)(\alpha_1\beta_n)^{-1} \cdots & \cdots & \cdots (\alpha\beta_n)(\alpha_1\beta_n)^{-1} \cdots \\ \dots & \dots & \dots \\ \cdots (\alpha\beta_1)(\alpha_m\beta_n)^{-1} \cdots & \cdots & \cdots (\alpha\beta_n)(\alpha_m\beta_n)^{-1} \cdots \end{array}\right|,\]
wo \(\alpha\) in jeder Zeile jedes Feldes alle \(m\) Elemente \(\alpha_1, \alpha_2 \cdots \alpha_m\) von \(\mathfrak{A}\) in derselben Ordnung durchläuft. Nun bilde ich aus jedem Charakter \(\psi\) von \(\mathfrak{A}\) und jedem Element \(\beta\) von \(\mathfrak{B}\) die lineare Function von \(m\) Variabelen
\[(\beta, \psi) = \sum\limits^{\alpha} (\alpha\beta)\psi(\alpha);\]
die Charakter-Potenzen \(\psi^{\beta''}\) sind ebenfalls Charaktere \(\psi\), und man erhält
\[\begin{aligned} \sum\limits^{\alpha} (\alpha\beta)(\alpha_\mu\beta_\nu)^{-1}\psi^{\beta''}(\alpha) &= \sum\limits^{\alpha} (\alpha\beta\beta_\nu^{-1}\alpha_\mu^{-1})\psi^{\beta''}(\alpha) \\ = \sum\limits^{\alpha} \left(\alpha\alpha_\mu^{-\beta'\beta''_\nu}\beta\beta_\nu^{-1}\right)\psi^{\beta''}(\alpha) &= \sum\limits^{\alpha} \left(\alpha\beta\beta_\nu^{-1}\right)\psi^{\beta''}\left(\alpha\alpha_\mu^{\beta'\beta''_\nu}\right) \\ &= \left(\beta\beta_\nu^{-1}, \psi^{\beta''}\right)\psi^{\beta''_\nu}(\alpha_\mu). \end{aligned}\]
Multiplicirt man daher (wie im Beispiel 3) den Multiplicand \(D\) mit dem Multiplicator
\[\pm \Psi^n = \left|
\begin{array}{ccc|ccc|ccc} \cdots & \psi_1^{\beta''_1}(\alpha) & \cdots & 0 & \cdot & 0 & 0 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ \cdots & \psi_m^{\beta''_1}(\alpha) & \cdots & 0 & \cdot & 0 & 0 & \cdots & 0 \\ \hline 0 & \cdots & 0 & & & & 0 & \cdots & 0 \\ \hline 0 & \cdots & 0 & 0 & \cdot & 0 & \cdots & \psi_1^{\beta''_n}(\alpha) & \cdots \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \cdots & 0 & 0 & \cdot & 0 & \cdots & \psi_m^{\beta''_n}(\alpha) & \cdots \end{array}\right|,\] \NFolio{F90}{431}so erhält man
\[\pm D\Psi^n = \left|\begin{array}{c|c|c} \cdots \left(\beta_1\beta_1^{-1}, \psi_1^{\beta''_1}\right)\psi_1^{\beta''_1}(\alpha) \cdots & \cdots & \cdots \left(\beta_1\beta_n^{-1}, \psi_1^{\beta''_1}\right)\psi_1^{\beta''_n}(\alpha) \cdots \\ \dots & \dots & \dots \\ \cdots \left(\beta_1\beta_1^{-1}, \psi_m^{\beta''_1}\right)\psi_m^{\beta''_1}(\alpha) \cdots & \cdots & \cdots \left(\beta_1\beta_n^{-1}, \psi_m^{\beta''_1}\right)\psi_m^{\beta''_n}(\alpha) \cdots \\ \hline \dots & \dots & \dots \\ \hline \cdots \left(\beta_n\beta_1^{-1}, \psi_1^{\beta''_n}\right)\psi_1^{\beta''_1}(\alpha) \cdots & \cdots & \cdots \left(\beta_n\beta_n^{-1}, \psi_1^{\beta''_n}\right)\psi_1^{\beta''_n}(\alpha) \cdots \\ \dots & \dots & \dots \\ \cdots \left(\beta_n\beta_1^{-1}, \psi_m^{\beta''_n}\right)\psi_m^{\beta''_1}(\alpha) \cdots & \cdots & \cdots \left(\beta_n\beta_n^{-1}, \psi_m^{\beta''_n}\right)\psi_m^{\beta''_n}(\alpha) \cdots \end{array}\right|.\]
Dies ist wieder das Product aus dem Multiplicand
\[\pm \Psi^n = \left|\begin{array}{ccc|ccc|ccc} \psi_1^{\beta''_1}(\alpha_1) & \cdots & \psi_m^{\beta''_1}(\alpha_1) & 0 & \cdot & 0 & 0 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ \psi_1^{\beta''_1}(\alpha_m) & \cdots & \psi_m^{\beta''_1}(\alpha_m) & 0 & \cdot & 0 & 0 & \cdots & 0 \\ \hline 0 & \cdots & 0 & \dots & \dots & \dots & 0 & \cdots & 0 \\ \hline 0 & \cdots & 0 & 0 & \cdot & 0 & \psi_1^{\beta''_n}(\alpha_1) & \cdots & \psi_m^{\beta''_n}(\alpha_1) \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \cdots & 0 & 0 & \cdot & 0 & \psi_1^{\beta''_n}(\alpha_m) & \cdots & \psi_m^{\beta''_n}(\alpha_m) \end{array}\right|\]
und dem Multiplicator
\[\left|\begin{array}{ccc|c|ccc} \left(\beta_1\beta_1^{-1}, \psi_1^{\beta''_1}\right) & \cdots & 0 & \cdots & \left(\beta_1\beta_n^{-1}, \psi_1^{\beta''_1}\right) & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \cdots & \left(\beta_1\beta_1^{-1}, \psi_m^{\beta''_1}\right) & \cdots & 0 & \cdots & \left(\beta_1\beta_n^{-1}, \psi_m^{\beta''_1}\right) \\ \hline \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ \hline \left(\beta_n\beta_1^{-1}, \psi_1^{\beta''_n}\right) & \cdots & 0 & \cdots & \left(\beta_n\beta_n^{-1}, \psi_1^{\beta''_n}\right) & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \cdots & \left(\beta_n\beta_1^{-1}, \psi_m^{\beta''_n}\right) & \cdots & 0 & \cdots & \left(\beta_n\beta_n^{-1}, \psi_m^{\beta''_n}\right) \end{array}\right|,\]
welcher folglich \(= D\) ist. Mithin ergiebt sich, wenn
\[D_\psi = %
\] \NFolio{F90}{432}gesetzt wird, unsere Gruppen-Determinante
\[D = \prod\limits^{\psi} D_\psi\]
als Product von \(m\) Factoren \(n\)\textsuperscript{ten} Grades.~---

Jeder Commutator der Gruppe \(\mathfrak{B}\), d. h. jedes Element von der Form
\[\gamma = \beta_1^{-1}\beta_2^{-1}\beta_1\beta_2\]
ist permutabel mit jedem Element \(\alpha\) von \(\mathfrak{A}\), weil
\[\gamma' \equiv \beta''_1\beta''_2\beta'_1\beta'_2 \equiv 1 \pmod{m},\]
also \(\gamma\alpha = \alpha^{\gamma'}\gamma = \alpha\gamma\). Die von allen diesen Commutatoren \(\gamma\) \Sperr{erzeugte} Gruppe sei \(\mathfrak{C}\). Unter den Commutatoren der Product-Gruppe \(\mathfrak{G} = \mathfrak{A}\mathfrak{B}\) sind zunächst die folgenden
\[\beta^{-1}\alpha^{-1}\beta\alpha = \alpha^{1 - \beta''}\]
zu bemerken; bedeutet \(e\) den grössten gemeinsamen Theiler aller \(n\) Zahlen \(1 - \beta''\) oder \(1 - \beta'\) mit \(m\) (oder mit dem höchsten Element-Grade in \(\mathfrak{A}\)), so bilden diese Commutatoren die Gruppe \(\mathfrak{A}'\) aller \(a'\) verschiedenen Potenzen \(\alpha^e\), und es ist \(m = aa'\), wo \(a = (\mathfrak{A}', \mathfrak{A})\) die Anzahl aller \(e\)-seitigen, d. h. derjenigen Elemente \(\alpha\) bedeutet, welche der Bedingung \(\alpha^e = \alpha^0\) genügen; da jedem Charakter \(\chi\) der Gruppe \(\mathfrak{A}'\), z. B. ihrem Hauptcharakter genau \(a\) Charaktere \(\psi\) der Gruppe \(\mathfrak{A}\) entsprechen, welche \Sperr{Multipla} von \(\chi\) sind oder \(\chi\) \Sperr{einschliessen}, d. h. für alle Elemente von \(\mathfrak{A}'\) mit \(\chi\) übereinstimmen, so ist \(a\) auch die Anzahl aller \(e\)-seitigen Charaktere \(\psi = \psi^{\beta'} = \psi^{\beta''}\) von \(\mathfrak{A}\), was auch aus der Isomorphie von \(\mathfrak{A}\) mit der Charakter-Gruppe folgen würde. Da ferner jeder beliebige Commutator der Gruppe \(\mathfrak{G}\) von der Form
\[\begin{gathered} (\alpha_1\beta_1)^{-1}(\alpha_2\beta_2)^{-1}(\alpha_1\beta_1)(\alpha_2\beta_2) \\ = \alpha_1^{\beta''_1(\beta''_2 - 1)}\alpha_2^{\beta''_2(1 - \beta''_1)} \cdot \beta_1^{-1}\beta_2^{-1}\beta_1\beta_2 = \alpha^e\gamma \end{gathered}\]
ist, so \Sperr{erzeugen} alle diese Commutatoren die Gruppe \(\mathfrak{A}'\mathfrak{C}\), deren Index \((\mathfrak{A}'\mathfrak{C},\penalty300  \mathfrak{A}\mathfrak{B}) = (\mathfrak{A}'\mathfrak{C},\penalty300  \mathfrak{A}\mathfrak{C})(\mathfrak{A}\mathfrak{C},\penalty300  \mathfrak{A}\mathfrak{B}) = a(\mathfrak{C},\penalty300  \mathfrak{B})\) ist. Wenn nun \(\psi\) ein \(e\)-seitiger Charakter ist, so geht der ihm entsprechende Factor
\[D_\psi = \begin{vmatrix} (\beta_1\beta_1^{-1}, \psi) & \cdots & (\beta_n\beta_1^{-1}, \psi) \\ \dots & \dots & \dots \\ (\beta_1\beta_n^{-1}, \psi) & \cdots & (\beta_n\beta_n^{-1}, \psi) \end{vmatrix},\]
von \(D\) aus der Determinante
\[\begin{vmatrix} y_{\beta_1\beta_1^{-1}} & \cdots & y_{\beta_n\beta_1^{-1}} \\ \dots & \dots & \dots \\ y_{\beta_1\beta_n^{-1}} & \cdots & y_{\beta_n\beta_n^{-1}} \end{vmatrix}\] \NFolio{F90}{433}der Gruppe \(\mathfrak{B}\) offenbar durch die lineare Transformation \(y_\beta = (\beta, \psi)\) hervor und enthält folglich dieselbe Anzahl linearer Factoren. Aber mehr kann man auf diese Weise wohl nicht schliessen.

\Center{8. \Sperr{Juli 1896}.}
\ldots{} Nochmals bitte ich sehr um Entschuldigung für meine Saumseligkeit, für die ich nur wenige gute, aber viele schlechte Gründe angeben könnte; zu den letzteren gehört meine tadelnswerthe Schwäche, mich oft von Nebenfragen, die für die Hauptsache einer Untersuchung ganz werthlos sind, so gefangen nehmen zu lassen, dass ich darüber das eigentliche Ziel aus den Augen verliere. Zu den guten Gründen darf ich wohl den rechnen, dass ich in Folge Ihrer Anregung meine Papiere vom Februar 1886 über Gruppen-Determinanten und deren hypercomplexe lineare Factoren wieder durchstöbert habe.

Auf Ihre Frage, \Sperr{wann} ich den allgemeinen Satz über die Zerlegung der \Sperr{Abel}'schen Gruppen-Determinanten in lineare Charakter-Factoren gefunden habe, geben diese Papiere (12 Folioseiten vom 2. bis 17. Februar datirt, mit Formeln und nur wenigen Worten) nur den Aufschluss, dass dies schon in \Sperr{früherer} Zeit geschehen sein muss. Sie behandeln nämlich (mit einer einzigen Ausnahme) nur noch Beispiele von \Sperr{nicht} \Sperr{Abel}'schen Gruppen, unter denen das vom 17. Februar 1886, welches ich Ihnen im April d. J. mitgetheilt habe, eine Gruppe \(\mathfrak{G}\) betrifft, in der die allgemeinste \Sperr{Abel}'sche Gruppe \(\mathfrak{A}\) als Theiler enthalten ist; hierin steckt natürlich auch der obige Satz A über die \Sperr{Abel}'schen Gruppen \(\mathfrak{A}\), und die ganze Behandlung der Determinante von \(\mathfrak{G}\) ist offenbar derjenigen nachgebildet, welche zur Zerlegung der Determinante von \(\mathfrak{A}\), also zu dem Satze A führt; aber dieser Satz A wird \Sperr{nirgends} mehr erwähnt. Auf den Begriff der allgemeinen Gruppen-Determinante bin ich zuerst bei dem Studium der Discriminante eines beliebigen Normalkörpers \(\Omega\) geführt, indem ich solche (sehr nützliche) \Sperr{Basen} von \(\Omega\) betrachtete, die aus den Conjugirten einer einzigen Zahl \(\omega\) bestehen (bisweilen besitzt auch das System \(\mathfrak{o}\) aller \Sperr{ganzen} Zahlen in \(\Omega\) eine solche Basis, z. B. wenn \(\omega\) eine \(m\)\textsuperscript{te} Einheits-Wurzel, und \(m\) durch kein Quadrat theilbar \NFolio{F90}{434}ist, und dasselbe gilt dann auch von allen Divisoren von \(\Omega\), z. B. allen quadratischen Körpern von ungerader Grundzahl); dieses Studium fällt wahrscheinlich in die Zeit um 1880 oder noch früher, und damals werde ich wohl den Satz A gefunden haben; was mich aber veranlasst hat, im Februar 1886 auf die Gruppen-Determinanten zurückzukommen, weiss ich nicht mehr.

Ich füge einige Bemerkungen über die \Sperr{Charaktere} der \Sperr{Abel}'schen Gruppen \(\mathfrak{A}\) hinzu. Das älteste Beispiel ihrer Anwendung ist wohl in den Resolventen von \Sperr{Lagrange} (für cyklische \(\mathfrak{A}\)) zu erkennen. Sodann ist das (von \Sperr{Jacobi} verallgemeinerte) Symbol von \Sperr{Legendre} zu nennen. Die von \Sperr{Gauss} (Art. 131) benutzten Zeichen \(R\), \(N\) sind weniger glücklich, als die bestimmte Einführung der Einheits-Wurzeln \(\pm 1\) durch \Sperr{Legendre}, und so kommt es (Art. 230), dass er auch unter dem \Sperr{Charakter} einer Formen-Classe oder eines Geschlechtes eine Relation, nicht eine Zahl versteht; die der Zusammensetzung der Geschlechter entsprechende Zusammensetzung der Charaktere tritt zwar deutlich hervor (Art. 246--248), aber nicht als Multiplication von Zahlen. Die Umwandlung der \Sperr{Gauss}'schen Geschlechts-Charaktere in Zahlen hat \Sperr{Dirichlet} (Recherches sur diverses applications etc. §. 3) durch Benutzung des Symbols von \Sperr{Legendre} bewirkt. Ferner hat \Sperr{Dirichlet} in der Abhandlung über die arithmetische Progression \Sperr{alle} Charaktere \(\psi\) (--- ohne diesen Namen zu gebrauchen ---) der \Sperr{Abel}'schen Gruppe \(G^{(m)}\) benutzt, welche von den \(\varphi(m)\) Classen relativer Primzahlen zu \(m\) gebildet wird, und ebenso \Sperr{alle} Charaktere der Gruppe der Formen-Classen (in der Skizze über die Darstellung unendlich vieler Primzahlen durch eine quadratische Form). Nach allem diesen lag es nahe, den Begriff und Namen der Charaktere für jede \Sperr{Abel}'sche Gruppe \(\mathfrak{A}\) einzuführen, wie ich es in der dritten Auflage von \Sperr{Dirichlet}'s Zahlentheorie gethan habe. Ich habe dort (in der vierten Auflage S. 612) zur Begründung der Existenz der Charaktere auf §. 149, also auf die \Sperr{Darstellung} der Elemente von \(\mathfrak{A}\) als Producte von Potenzen von Fundamental-Elementen hingedeutet; doch ziehe ich principiell den folgenden Weg vor, der Nichts von dieser Darstellung voraussetzt. Ist \(\mathfrak{A}\) ein Theiler von \(\mathfrak{B}\), so ist in jedem Charakter \(\chi\) von \(\mathfrak{B}\) ein Charakter \(\psi\) von \(\mathfrak{A}\) \Sperr{enthalten} (der für alle Elemente von \(\mathfrak{A}\) mit \(\chi\) übereinstimmt); ich nenne \(\psi\) \Sperr{den} auf \(\mathfrak{A}\) bezüglichen Divisor von \(\chi\), umgekehrt \(\chi\) \Sperr{ein} Multiplum von \(\psi\). Dann ergiebt sich ganz leicht durch Induction \NFolio{F90}{435}der \Sperr{Satz}: Ist \(\psi\) ein Charakter von \(\mathfrak{A}\), so ist der Index \((\mathfrak{A}, \mathfrak{B})\) [--- mit \((\mathfrak{A}, \mathfrak{B})\) bezeichne ich auch in der \Sperr{allgemeinen} Gruppen-Theorie die Anzahl der verschiedenen Complexe \(\mathfrak{A}\beta\), aus denen der Complex \(\mathfrak{A}\mathfrak{B}\) besteht ---] zugleich die genaue Anzahl der verschiedenen Charaktere \(\chi\) von \(\mathfrak{B}\), welche Multipla von \(\psi\) sind. Dies leuchtet ein für \((\mathfrak{A}, \mathfrak{B}) = 1\), also \(\mathfrak{A} = \mathfrak{B}\), und wenn es für alle Fälle \((\mathfrak{A}, \mathfrak{B}) < m\) bewiesen ist, so gilt es auch für \((\mathfrak{A}, \mathfrak{B}) = m\); denn entweder giebt es eine von \(\mathfrak{A}\) und \(\mathfrak{B}\) verschiedene Gruppe \(\mathfrak{C}\), die Theiler von \(\mathfrak{B}\) und Vielfaches von \(\mathfrak{A}\) ist, oder nicht; in beiden Fällen ergiebt sich der Schluss leicht, weil im ersten Fall \(m = (\mathfrak{A},\penalty300  \mathfrak{B}) = (\mathfrak{A},\penalty300  \mathfrak{C})(\mathfrak{C},\penalty300  \mathfrak{B})\), also \((\mathfrak{A}, \mathfrak{C})\) und \((\mathfrak{C}, \mathfrak{B}) < m\) ist, und weil im zweiten Falle \(\mathfrak{B} = \mathfrak{A} + \mathfrak{A}\beta + \mathfrak{A}\beta^2 + \cdots\) ist. Hierin ist aber Alles über Existenz und Anzahl der Charaktere enthalten, und der Satz ist ausserdem sehr nützlich.

Die Art, wie \Sperr{Dirichlet} (bei der arithmetischen Progression) darthut, dass seine Reihen \(L_2\) der zweiten Art von Null verschiedene Grenzwerthe haben, weil diese als Factoren der Classen-Anzahl der quadratischen Formen auftreten, führte mich, da ich die quadratischen Körper als Kreiskörper kannte, zu der Bemerkung (Aufl. 3, S. 596 und Aufl. 4, S. 625), dass eine ähnliche Schlussart auch für die Reihen \(L_3\) der dritten Art gilt; denn wenn man den aus den \(m\)\textsuperscript{ten} Einheits-Wurzeln gebildeten Kreiskörper \(K_m\) betrachtet, und \Sperr{Kummer}'s Satz über dessen Primideale anwendet, so ist das Product aller \(\varphi(m)\) \Sperr{Dirichlet}'schen Reihen \(L\) identisch mit der Summe \(\sum N(\mathfrak{a})^{-s}\), wo \(\mathfrak{a}\) alle \Sperr{relativen Primideale} zu \(m\) durchläuft. Ich weiss nicht, ob \Sperr{Kummer} selbst diese Anwendung ausgesprochen hat, glaube es aber kaum.

Da Sie bei Ihrer Frage nach der Auffindungs-Zeit des obigen Satzes A die Classen-Anzahl der Ideale in einem beliebigen Kreiskörper erwähnen, so möchte ich Ihnen (wie neulich auch \Sperr{Weber}) noch von einer schönen \Sperr{Sparsamkeit} schreiben\Fn{[Vergl. XLI.]}, auf die Gefahr hin, dass dieselbe Ihnen, wie mir, schon lange bekannt ist. Die Identität
\[\sum\limits^{\mathfrak{a}} N(\mathfrak{a})^{-s} = \prod\limits^{\psi} \sum\limits^{n} \psi(n) n^{-s} \tag{1}\]
gilt nämlich auch dann, wenn \(\mathfrak{a}\) \Sperr{alle} Ideale in \(K_m\), und \(n\) \Sperr{alle natürlichen} Zahlen durchläuft, falls jeder der \(\varphi(m)\) Charaktere \(\psi\) der \NFolio{F90}{436}Gruppe \(G^{(m)}\) eine erweiterte Bedeutung erhält, so dass \(\psi\) für \Sperr{jede ganze rationale} Zahl \(x\) einen bestimmten Werth \(\psi(x)\) annimmt, der mit dem ursprünglichen \(\psi(x)\) übereinstimmt, wenn \(x\) relative Primzahl zu \(m\) ist, und ausserdem die Gesetze \(\psi(x + m) = \psi(x)\) und \(\psi(xy) = \psi(x)\psi(y)\) erfüllt. Eine solche Erweiterung eines gegebenen Charakters \(\psi\) von \(G^{(m)}\) lässt sich im Allgemeinen auf mehrere Arten herstellen (deren Anzahl eine Potenz von 2 ist); von diesen genügt aber nur eine \Sperr{einzige} der obigen Ideal-Identität (1), und zwar ist sie dadurch vollkommen bestimmt, daß \(\psi(x)\) für \Sperr{möglichst wenige} Zahlen \(x\) \Sperr{verschwinden} soll. Einen so erweiterten Charakter \(\psi\) nenne ich einen \Sperr{natürlichen} Charakter von \(G^{(m)}\). Die oben gerühmte \Sperr{Sparsamkeit} besteht nun zunächst darin, dass, wenn \(a\) ein Divisor von \(m\), alle \(\varphi(a)\) natürlichen Charaktere von \(G^{(a)}\) auch natürliche Charaktere von \(G^{(m)}\) sind; bezeichnet man daher mit \(\varphi'(m)\) die Anzahl aller \Sperr{primitiven}, nämlich derjenigen natürlichen Charaktere von \(G^{(m)}\), welche zu keiner Gruppe \(G^{(a)}\) mit kleinerem \(a\) gehören, so ist
\[\sum \varphi'(a) = \varphi(m); \tag{2}\]
mithin ist \(\varphi'(ab) = \varphi'(a)\varphi'(b)\), wenn \(a\), \(b\) relative Primzahlen sind, und für eine Primzahl \(p\) ist \(\varphi'(p) = p - 2\) und \(\varphi'(p^n) = (p - 1)^2 p^{n-2}\), falls \(n > 1\); ferner ist \(\varphi'(2m) = 0\), wenn \(m\) ungerade (es ist ja auch \(K_{2m} = K_m\)). Am schönsten offenbart sich aber die \Sperr{Sparsamkeit} dadurch, dass die Identität (1) im folgenden Sinne für \Sperr{jeden} Kreiskörper \(\Omega\) gilt. Hat man \(m\) so gewählt, dass \(\Omega\) Divisor von \(K_m\) wird, und ist \(H\) die Gruppe der Zahlclassen \(h \pmod{m}\), zu welcher \(\Omega\) gehört, also \(H\) Theiler von \(G^{(m)}\), so gilt die Identität (1), wenn \(\mathfrak{a}\) alle Ideale in \(\Omega\), und \(\psi\) alle diejenigen natürlichen Charaktere von \(G^{(m)}\) durchläuft, welche der Bedingung \(\psi(h) = 1\) genügen (alle Multipla des Haupt-Charakters von \(H\)); dies ist gewissermassen der analytische Ausdruck für meinen allgemeinen Satz über die Primideale von \(\Omega\) (C. R. der Pariser Akademie vom 24. Mai 1880).~---

Zu einem gründlichen Studium Ihrer Abhandlung „\Go{de-F49}{Über vertauschbare Matrizen}“ bin ich aus den oben erwähnten schlechten Gründen noch nicht gekommen; doch glaube ich versichern zu können, dass ich auch bei meinen \Sperr{nach} 1887 gelegentlich wieder aufgenommenen Versuchen, die Zerlegung in lineare Factoren auf einfachere Weise abzuleiten, durchaus \Sperr{nicht} auf Ihre Wege gekommen bin. Doch \NFolio{F90}{437}muthet mich Manches darin ähnlich an, wie meine übercomplexen Factoren der Gruppen-Determinanten, auf die ich aber heute nicht mehr eingehen kann. Vielleicht komme ich morgen dazu, die Armada dieser seltsamen Schiffe in See stechen zu lassen; doch wird es wohl heissen: Frobenius afflavit et dissipavit! \ldots

\Center{13. \Sperr{Juli 1896}.}
\ldots{} Zuerst erwähne ich, dass mein Beispiel vom 17. Februar 1886 vollständiger und hübscher in der Gestalt \(AB = BC\) dargestellt wird, wo \(A\), \(B\), \(C\) nicht Determinanten, sondern folgende Systeme, Matrizen, Formen bedeuten:
\[\begin{gathered} \left\{\begin{array}{ccc|ccc} x_{11^{-1}} & \cdots & x_{m1^{-1}} & y_{11} & \cdots & y_{m1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ x_{1m^{-1}} & \cdots & x_{mm^{-1}} & y_{1m} & \cdots & y_{mm} \\ \hline y_{11} & \cdots & y_{m1} & x_{11^{-1}} & \cdots & x_{m1^{-1}} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ y_{1m} & \cdots & y_{mm} & x_{1m^{-1}} & \cdots & x_{mm^{-1}} \end{array}\right\} = A. \\ \left\{\begin{array}{cc|c|cc} \psi_1(1), & 0 & \cdots & \psi_m(1), & 0 \\ \dots & \dots & \dots & \dots & \dots \\ \psi_1(m), & 0 & \cdots & \psi_m(m), & 0 \\ \hline 0, & \psi_1^{-1}(1) & \cdots & 0, & \psi_m^{-1}(1) \\ \dots & \dots & \dots & \dots & \dots \\ 0, & \psi_1^{-1}(m) & \cdots & 0, & \psi_m^{-1}(m) \end{array}\right\} = B, \\ \left\{\begin{array}{cc|ccc|cc} u_1, & v'_1 & 0 & \cdots & 0 & 0, & 0 \\ v_1, & u'_1 & 0 & \cdots & 0 & 0, & 0 \\ \hline 0, & 0 & \dots & \dots & \dots & 0, & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ 0, & 0 & \dots & \dots & \dots & 0, & 0 \\ \hline 0, & 0 & 0 & \cdots & 0 & u_m, & v'_m \\ 0, & 0 & 0 & \cdots & 0 & v_m, & u'_m \end{array}\right\} = C. \end{gathered}\]
Hieraus folgt dann der Satz über die Zerlegung der Gruppen-Determinante \(D\) in die Factoren \(u_\mu u'_\mu - v_\mu v'_\mu\). Doch das müssen Sie längst durchschaut haben. Im Folgenden beschäftige ich mich ausschliesslich mit dem \Sperr{ersten} Beispiel (Fall \(m = 3\)) vom 2. und 3. Februar 1886; an diesem Beispiel habe ich damals auch \Sperr{zuerst} die Zerlegung in hypercomplexe lineare Factoren ausgeführt, und \NFolio{F90}{438}erst dieser Erfolg hat mich etwas \Sperr{später} (jedenfalls vor dem 15. Februar) zu der Beschäftigung mit der Quaternion-Gruppe veranlasst; ich habe Ihnen, wie ich glaube, geschrieben, dass die Reihenfolge die umgekehrte gewesen ist; das war aber ein Irrthum. Nun also! Es war \(1 + \varrho + \varrho^2 = 0\) und
\[\begin{vmatrix} x_1 & x_2 & x_3 & x_4 & x_5 & x_6 \\ x_3 & x_1 & x_2 & x_5 & x_6 & x_4 \\ x_2 & x_3 & x_1 & x_6 & x_4 & x_5 \\ x_4 & x_5 & x_6 & x_1 & x_2 & x_3 \\ x_5 & x_6 & x_4 & x_3 & x_1 & x_2 \\ x_6 & x_4 & x_5 & x_2 & x_3 & x_1 \end{vmatrix} = (u + v)(u - v)(u_1 u_2 - v_1 v_2)^2.\]
\[\begin{aligned} u &= x_1 + x_2 + x_3, & u_1 &= x_1 + \varrho x_2 + \varrho^2 x_3, & u_2 &= x_1 + \varrho^2 x_2 + \varrho x_3, \\ v &= x_4 + x_5 + x_6, & v_1 &= x_4 + \varrho x_5 + \varrho^2 x_6, & v_2 &= x_4 + \varrho^2 x_5 + \varrho x_6; \end{aligned}\]
also
\[\begin{aligned} u_1 u_2 &= x_1^2 + x_2^2 + x_3^2 - x_1 x_2 - x_1 x_3 - x_2 x_3, \\ v_1 v_2 &= x_4^2 + x_5^2 + x_6^2 - x_4 x_5 - x_4 x_6 - x_5 x_6. \end{aligned}\]
Nun sei
\[\begin{gathered} u_1 u_2 - v_1 v_2 = \alpha\beta, \\ \begin{aligned} \alpha &= \alpha_1 x_1 + \alpha_2 x_2 + \alpha_3 x_3 + \alpha_4 x_4 + \alpha_5 x_5 + \alpha_6 x_6, \\ \beta &= \beta_1 x_1 + \beta_2 x_2 + \beta_3 x_3 + \beta_4 x_4 + \beta_5 x_5 + \beta_6 x_6. \end{aligned} \end{gathered}\]
Bei der Addition, Subtraction, Multiplication rechne ich mit den 12 Coefficienten \(\alpha_r\), \(\beta_r\) wie mit gewöhnlichen Zahlen und verzichte nur bei ihrer Multiplication \Sperr{mit einander} auf das commutative Gesetz, während dasselbe bei ihrer Multiplication mit gewöhnlichen Zahlen und den Variabelen \(x_r\) bestehen bleiben soll. Ebenso wird durchweg das associative und distributive Gesetz angenommen. Die Forderung der Identität der Coefficienten \((rs)\) von \(x_r x_s\) in \(u_1 u_2 - v_1 v_2\) und in \(\alpha\beta\) ergiebt dann 21 Bedingungen; um mit ihnen etwas anfangen zu können, setze ich (wenn dadurch auch die Allgemeinheit beeinträchtigt wird)
\[\alpha_1 = 1, \quad \beta_1 = 1, \tag{A}\]
wodurch die Forderung \((11) = \alpha_1\beta_1 = 1\) erfüllt ist. Dann folgt:
\[\left\{ \begin{aligned} (12) &= \alpha_2 + \beta_2 = -1, & \beta_2 &= -1 - \alpha_2, \\ (13) &= \alpha_3 + \beta_3 = -1, & \beta_3 &= -1 - \alpha_3, \\ (14) &= \alpha_4 + \beta_4 = 0, & \beta_4 &= -\alpha_4, \\ (15) &= \alpha_5 + \beta_5 = 0, & \beta_5 &= -\alpha_5, \\ (16) &= \alpha_6 + \beta_6 = 0, & \beta_6 &= -\alpha_6, \end{aligned} \right. \tag{B}\] \NFolio{F90}{439}sodann
\[\left\{ \begin{aligned} (22) &= \alpha_2\beta_2 = 1, & \alpha_2^2 &= -1 - \alpha_2, \\ (33) &= \alpha_3\beta_3 = 1, & \alpha_3^2 &= -1 - \alpha_3, \\ (23) &= \alpha_2\beta_3 + \alpha_3\beta_2 = -1, & \alpha_2\alpha_3 + \alpha_3\alpha_2 &= +1 - \alpha_2 - \alpha_3, \end{aligned} \right. \tag{C}\]
ferner
\[\left\{ \begin{aligned} (44) &= \alpha_4\beta_4 = -1, & \alpha_4^2 &= 1, \\ (55) &= \alpha_5\beta_5 = -1, & \alpha_5^2 &= 1, \\ (66) &= \alpha_6\beta_6 = -1, & \alpha_6^2 &= 1, \\ (45) &= \alpha_4\beta_5 + \alpha_5\beta_4 = 1, & \alpha_4\alpha_5 + \alpha_5\alpha_4 &= -1, \\ (46) &= \alpha_4\beta_6 + \alpha_6\beta_4 = 1, & \alpha_4\alpha_6 + \alpha_6\alpha_4 &= -1, \\ (56) &= \alpha_5\beta_6 + \alpha_6\beta_5 = 1, & \alpha_5\alpha_6 + \alpha_6\alpha_5 &= -1, \end{aligned} \right. \tag{D}\]
endlich
\[\left\{ \begin{aligned} (24) &= \alpha_2\beta_4 + \alpha_4\beta_2 = 0, & \alpha_2\alpha_4 + \alpha_4\alpha_2 &= -\alpha_4, \\ (34) &= \alpha_3\beta_4 + \alpha_4\beta_3 = 0, & \alpha_3\alpha_4 + \alpha_4\alpha_3 &= -\alpha_4, \\ (25) &= \alpha_2\beta_5 + \alpha_5\beta_2 = 0, & \alpha_2\alpha_5 + \alpha_5\alpha_2 &= -\alpha_5, \\ (35) &= \alpha_3\beta_5 + \alpha_5\beta_3 = 0, & \alpha_3\alpha_5 + \alpha_5\alpha_3 &= -\alpha_5, \\ (26) &= \alpha_2\beta_6 + \alpha_6\beta_2 = 0, & \alpha_2\alpha_6 + \alpha_6\alpha_2 &= -\alpha_6, \\ (36) &= \alpha_3\beta_6 + \alpha_6\beta_3 = 0, & \alpha_3\alpha_6 + \alpha_6\alpha_3 &= -\alpha_6. \end{aligned} \right. \tag{E}\]
Zunächst folgt aus (A) und (B) ein Hoffnungsstrahl! Es wird nämlich
\[\alpha + \beta = 2x_1 - x_2 - x_3, \quad \text{mithin} \quad \beta\alpha = \alpha\beta, \tag{F}\]
d. h. die linearen Factoren der Gruppen-Determinante sind alle \Sperr{permutabel} mit einander, wodurch ihre Brauchbarkeit erheblich gewinnt.

Bedenkt man nun, dass aus (C) auch
\[\alpha_2^3 = \alpha_3^3 = 1,\]
ferner aus (D) z. B.
\[(\alpha_4\alpha_5)^2 = -1 - \alpha_4\alpha_5 = \alpha_5\alpha_4, \quad (\alpha_4\alpha_5)^3 = (\alpha_5\alpha_4)^3 = 1,\]
und aus (C) und (E) z. B.
\[\alpha_2\alpha_4 = \alpha_4\alpha_2^2, \quad \alpha_4\alpha_2 = \alpha_2^2\alpha_4, \quad (\alpha_2\alpha_4)^2 = (\alpha_4\alpha_2)^2 = 1\]
folgt, so wird man fast mit Gewalt zu der Bemerkung getrieben, dass die 15 Bedingungen (C), (D), (E) widerspruchsfrei erfüllt werden, \NFolio{F90}{440}wenn man \Sperr{zum Beispiel annimmt}, dass die sechs Zahlen \(\alpha_r\) bei ihrer Multiplication die Gesetze unserer \Sperr{Gruppe}
\[\begin{array}{c||c|c|c|c|c} \hline 1 & \alpha_2 & \alpha_3 & \alpha_4 & \alpha_5 & \alpha_6 \\ \hline\hline \alpha_2 & \alpha_3 & 1 & \alpha_5 & \alpha_6 & \alpha_4 \\ \hline \alpha_3 & 1 & \alpha_2 & \alpha_6 & \alpha_4 & \alpha_5 \\ \hline \alpha_4 & \alpha_6 & \alpha_5 & 1 & \alpha_3 & \alpha_2 \\ \hline \alpha_5 & \alpha_4 & \alpha_6 & \alpha_2 & 1 & \alpha_3 \\ \hline \alpha_6 & \alpha_5 & \alpha_4 & \alpha_3 & \alpha_2 & 1 \end{array} \tag{G}\]
befriedigen, und dass ausserdem die beiden Summen
\[\eta = 1 + \alpha_2 + \alpha_3, \quad \omega = \alpha_4 + \alpha_5 + \alpha_6 \tag{H}\]
\Sperr{verschwinden}; zugleich bilden dann die Zahlen \(\beta_r^{-1}\) eine isomorphe Gruppe.

Mit diesem Ergebniss habe ich mich damals (am 3. Februar 1886) durchaus begnügt, und ich bin, weil es mir sehr merkwürdig schien, gleich zu anderen Beispielen übergegangen, erst zu einer Gruppe zehnten Grades, dann aber zu der Quaternion-Gruppe (deren Existenz nahe lag, mir aber bis dahin wahrscheinlich unbekannt geblieben war), und hier wurde ich durch das Auftreten der Summe von vier Quadraten beglückt. Damals habe ich auch zuerst Beispiele von Normalkörpern mit Quaternion-Gruppe construirt, was mir erst nach mehreren vergeblichen Versuchen gelang, als ich erkannte, dass der darin enthaltene biquadratische \Sperr{Abel}'sche Körper (Product von drei quadratischen Körpern) durchaus \Sperr{reell} sein muss. Dass aber diese Quaternion-Gruppe eine so grosse Rolle in den nicht \Sperr{Abel}'schen (\Sperr{Hamilton}'schen) Gruppen spielt, die nur Normaltheiler besitzen, habe ich erst im vorigen Jahre gefunden (zu der Vollendung der Abhandlung bin ich aber noch immer nicht gekommen).

Ich kehre zu dem obigen Beispiele der Versetzungen von drei Buchstaben zurück. Offenbar ist die durch (G) in Verbindung mit \(\eta = 0\), \(\omega = 0\) bestimmte Lösung der Bedingungen (C), (D), (E) nur eine particuläre, wie man schon daraus erkennt, dass die letzteren symmetrisch sowohl in Bezug auf \(\alpha_2\), \(\alpha_3\), als auch in Bezug auf \(\alpha_4\), \(\alpha_5\), \(\alpha_6\) sind. Aber wahrscheinlich giebt es ausser diesen zwei Lösungen \NFolio{F90}{441}noch unendlich viele andere Arten, die sämmtlichen Producte der Zahlen \(\alpha_r\) linear durch die letzteren so darzustellen, dass die Bedingungen (C), (D), (E) erfüllt werden unter Wahrung des associativen und distributiven Gesetzes. Man kann nämlich zwar leicht beweisen, dass
\[\eta^2 = 0, \quad \omega^2 = 0, \quad \eta\omega + \omega\eta = 0\]
sein muss; dass aber \(\eta\) und \(\omega\) selbst \(= 0\) sein müssen, habe ich \Sperr{nicht} herstellen können. Freilich dürfte man ja sagen: da \(u_1\), \(u_2\) nur von den Differenzen \(x_2 - x_1\), \(x_3 - x_1\), und ebenso \(v_1\), \(v_2\) nur von den Differenzen \(x_5 - x_4\), \(x_6 - x_4\) abhängen, so kann man von vornherein verlangen, dass auch \(\alpha\), \(\beta\) nur von diesen vier Differenzen abhängen, worin ja die Bedeutung der Bedingungen \(\eta = 0\), \(\omega = 0\) liegt. Da ferner diese Differenzen umgekehrt durch die vier unabhängigen Variabelen \(u_1\), \(u_2\), \(v_1\), \(v_2\) sich ausdrücken lassen, so kommt das Ganze schliesslich auf eine Zerlegung der bilinearen Form oder \Sperr{Determinante}
\[u_1 u_2 - v_1 v_2 = \alpha\beta\]
in lineare Factoren
\[\alpha = \varkappa_1 u_1 + \varkappa_2 u_2 + \lambda_1 v_1 + \lambda_2 v_2, \quad \beta = \mu_1 u_1 + \mu_2 u_2 + \nu_1 v_1 + \nu_2 v_2\]
hinaus, wo die Coefficienten \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\) zufolge der obigen Lösung sehr niedliche \Sperr{Theiler der Null} werden!

Ich habe mich in der letzten Woche ziemlich viel mit den Bedingungen (C), (D), (E) beschäftigt, und wenn Sie es wünschen, so will ich Ihnen gern noch Alles aufschreiben, was ich dabei gefunden habe. Aber ich halte es für sehr wohl möglich, dass Sie nach der heutigen Probe auf die ganze Zerlegung in hypercomplexe Factoren gar keinen Werth legen; meine eigene Meinung darüber schwankt hin und her. \ldots

\Center{5. \Sperr{Dezember 1896}.}
\ldots{} Die Correctur habe ich sogleich mit dem besten Willen angegriffen, die Sache selbst dabei gründlich durchzunehmen, aber ich habe bald eingesehen, dass ich dazu viel mehr Zeit gebrauchen würde, als Ihnen erwünscht wäre; mein Anlauf hat daher nur bis etwa zur zehnten Seite ausgereicht, und dann habe ich mich begnügt, das \NFolio{F90}{442}Übrige nur durchzulesen, um den hauptsächlichen Inhalt in mich aufzunehmen. Derselbe erfüllt mich mit aufrichtiger Bewunderung; so schwierig die grosse Aufgabe war, so belohnend ist auch die Frucht Ihrer gewaltigen Arbeit geworden, die Ihrem Ruhmeskranze ein neues Blatt hinzufügt. Mir gefällt noch ganz besonders, dass nun auch Ihre Vorarbeiten in neuem Lichte erscheinen.

Alles Dies würde ich, wie ich Ihnen schon einmal gesagt habe, niemals zu Stande gebracht haben, aber desto mehr freue ich mich, Ihnen die erste Veranlassung zu dieser schönen Arbeit gegeben zu haben. \ldots

\Center{13. \Sperr{April 1897}.}
\ldots{} Ich bin daher auch noch nicht im Stande, Ihre Mittheilungen über die Gruppen mit der erforderlichen vollständigen Klarheit in mich aufzunehmen; aber eine große Freude haben Sie mir doch durch dieselben bereitet; denn soweit ich sie verstehe, bleibt mir kein Zweifel, dass Sie einen neuen grossen Schritt auf Ihrer Siegesbahn gethan haben, und wenn dabei mein Luftschloss der Scheinzahlen vernichtet wird, so bin ich gar nicht betrübt darüber, sondern erfreut, dass Sie den wirklichen Kern der Sache aufdecken; auch zweifle ich gar nicht, dass Sie die letzten Schwierigkeiten ebenso überwinden werden wie im vorigen Jahr. \ldots

\clearpage\endgroup
\begingroup\EnterLanguage{en}{de}{English}{Original}
\bookmark[dest=Frobenius-en-1,level=0]{English AI translation}
% Georg Frobenius, the mathematical papers of 1871 to 1917, and Richard Dedekind's letters to him. English translation.
% AI translation from the original text of this edition by OpenAI GPT-6.2 Sol at reasoning effort max and Claude Opus 5.6 at effort high, 24 December 2026, read beside the original
% and corrected by Claude Opus 5.6. The formulas are carried over from the original by program. CC0 1.0.
% part 1 of english.tex
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{F01}{1}{1871. Expansion of Analytic Functions in Series}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 73 (1871), pp.~1–30}
\NFolio{F01}{1}\ChapTitle{On the Expansion of Analytic Functions in Series of Given Functions}
\Center{(By Mr. \emph{G. Frobenius}.)}
\ShortRule
Among the infinite series whose general term is the product of an arbitrary constant \(c_n\) and a definite function \(F_nx\) of a complex variable, the only ones that have so far been treated in detail, as far as I know, are, apart from the power series, those in circular functions, spherical harmonics, or cylinder functions\Fn{In the theory of factorial series, no one has yet succeeded in finding the necessary and sufficient conditions for a function to be expandable.}. In what follows I want to investigate two other systems of functions, which are somewhat more general and richer in peculiarities than those just mentioned. In the first example I will choose for \(F_nx\) the product of the first \(n\) factors of an infinite product, in the second the \(n\)\textsuperscript{th} numerator or the \(n\)\textsuperscript{th} denominator among the convergents of an infinite continued fraction.

\Head{\SecMark{F01-s1}{§ 1}§ 1.}
If \(a_0\), \(a_1\), \(\ldots\) are constant quantities that are finite for finite values of the index, and if
\[P_0x=1,\quad P_nx=(x-a_0)(x-a_1)\ldots(x-a_{n-1}),\]
then the recursion formulas
\[P_{n+1}x+a_nP_nx=xP_nx,\quad \frac{1}{P_nx}+\frac{a_n}{P_{n+1}x}=\frac{x}{P_{n+1}x}\qquad(n=0,1,\ldots)\]
hold. If the points \(0\), \(a_0\), \(a_1\), \(\ldots\) are excluded from the domain of the variable \(y\), and if we set
\[S=\sum_0^{n-1}\frac{P_\nu x}{P_{\nu+1}y},\]
\NFolio{F01}{2}then these formulas give
\[\begin{gathered}xS=\sum_0^{n-1}\frac{xP_\nu x}{P_{\nu+1}y}=\sum_0^{n-1}\frac{P_{\nu+1}x}{P_{\nu+1}y}+\sum_0^{n-1}\frac{a_\nu P_\nu x}{P_{\nu+1}y},\\ yS=\sum_0^{n-1}\frac{yP_\nu x}{P_{\nu+1}y}=\sum_0^{n-1}\frac{P_\nu x}{P_\nu y}+\sum_0^{n-1}\frac{a_\nu P_\nu x}{P_{\nu+1}y},\\ (y-x)S=1-\frac{P_nx}{P_ny},\end{gathered}\]
from which it follows that
\[\sum_0^{n-1}\frac{P_\nu x}{P_{\nu+1}y}=\frac{1}{y-x}\left(1-\frac{P_nx}{P_ny}\right).\]

The investigation cannot be carried further without making some additional restrictive assumptions about the quantities \(a_0\), \(a_1\), \(\ldots\). I will therefore suppose, to begin with, that the series \(\sum a_\nu\) is unconditionally convergent.

If \(x\) coincides with none of the values \(0\), \(a_0\), \(a_1\), \(\ldots\), and if the absolute values of \(x\), \(a_0\), \(a_1\), \(\ldots\) are denoted by \(\xi\), \(\alpha_0\), \(\alpha_1\), \(\ldots\), then, because the absolute value of a sum is not greater than the sum of the absolute values,\Fn{Of two complex quantities I call that one the greater which has the greater absolute value.} we have
\[P_nx=x^n\left(1-\frac{a_0}{x}\right)\cdots\left(1-\frac{a_{n-1}}{x}\right)<x^n\left(1+\frac{\alpha_0}{\xi}\right)\cdots\left(1+\frac{\alpha_{n-1}}{\xi}\right)<x^n\prod_0^\infty\left(1+\frac{\alpha_\nu}{\xi}\right).\]
But because the sum \(\sum\alpha_\nu\) is convergent, the product
\[\prod\left(1+\frac{\alpha_\nu}{\xi}\right)\]
also converges to a finite nonzero value \(g\), and hence for all values of \(n\)\FA{q-F01-1-1}
\[P_nx<gx^n.\tag{1.}\]
In this inequality \(g\) has the same value for all points \(x\) of a circle described about the origin.

Among the quantities \(a_0\), \(a_1\), \(\ldots\) there can be, because their sum is convergent, only a finite number whose absolute values are equal to \(\xi\), if there are any at all. Let \(a_\lambda\) be any one whose absolute value is equal to \(\xi\), and \(a_\mu\) any one whose absolute value is different from \(\xi\). Then one proves in the same way as before that, if the finite nonzero absolute value of the expression
\[\prod\left(1-\frac{a_\lambda}{x}\right)\prod\left(1-\frac{\alpha_\mu}{\xi}\right)\]
\NFolio{F01}{3}is denoted by \(h\), we have\FA{q-F01-1-2}
\[P_nx>hx^n\tag{2.}\]
for all values of \(n\). If \(\xi\) is different from \(\alpha_0\), \(\alpha_1\), \(\ldots\), then \(h\) in this inequality is the same quantity for all values of \(x\) that are equal in absolute value.

At a point \(x\) different from \(0\), \(a_0\), \(a_1\), \(\ldots\), therefore, the quotient \(\frac{P_nx}{x^n}\) lies for every value of \(n\) between two definite bounds, of which the lower is not zero and the upper is not infinite. I therefore call the two systems of functions
\[P_0x,\quad P_1x,\ldots\quad\text{and}\quad x^0,\quad x^1,\ldots\]
\emph{equivalent} for this value of \(x\), and express their \emph{equivalence} by the formula\FA{q-F01-1-3}
\[P_nx\sim x^n,\tag{3.}\]
which is valid as long as \(P_nx\) and \(x^n\) are different from zero. The equivalence \Go{en-q-F01-1-3}{(3.)} replaces the two inequalities \Go{en-q-F01-1-1}{(1.)} and \Go{en-q-F01-1-2}{(2.)}.

The number of those among the quantities \(a_0\), \(a_1\), \(\ldots\) that are not smaller than an arbitrarily assumed quantity \(\varrho\) is finite, say equal to \(m\). If the product of these \(m\) quantities has the value \(p\), then for \(n>m\) we have \(P_n0<\frac{p}{\varrho^m}\varrho^n\). If the series \(\sum c_\nu x^\nu\) is not absolutely divergent, let \(\sigma\) be greater than zero and smaller than the radius of its circle of convergence. Since all terms of the convergent series \(\sum c_\nu\sigma^\nu\) must then be smaller than a certain quantity \(q\), we have \(c_n<\frac{q}{\sigma^n}\). So if we choose \(\varrho<\sigma\), the series \(\sum_m^\infty c_\nu P_\nu0<\frac{pq}{\varrho^m}\sum_m^\infty\frac{\varrho^\nu}{\sigma^\nu}\) and is hence convergent. But from this and from the equivalence \Go{en-q-F01-1-3}{(3.)} it follows that, for every value of \(x\) different from \(a_0\), \(a_1\), \(\ldots\), the two series
\[\sum c_\nu P_\nu x\quad\text{and}\quad\sum c_\nu x^\nu\]
converge and diverge together.

Let \(a_m\) be the last of the quantities \(a_0\), \(a_1\), \(\ldots\) that has a certain value \(a\). Then
\[\sum_0^\infty c_\nu P_\nu x=\sum_0^mc_\nu P_\nu x+P_{m+1}x\sum_{m+1}^\infty c_\nu\frac{P_\nu x}{P_{m+1}x}.\]
It follows from what has just been proved that, for every value of \(x\) different from \(a_{m+1}\), \(a_{m+2}\), \(\ldots\), the series \(\sum_{m+1}^\infty c_\nu\frac{P_\nu x}{P_{m+1}x}\) is convergent and divergent together with \(\sum c_\nu x^\nu\). So if \(a\) lies inside the circle of convergence \NFolio{F01}{4}of the series \(\sum c_\nu x^\nu\), then \(\sum_{m+1}^\infty c_\nu\frac{P_\nu x}{P_{m+1}x}\) converges to a finite value for \(x=a_m\), and the product of \(P_{m+1}x\) and this series is equal to zero. Therefore \(\sum c_\nu P_\nu x\) breaks off for \(x=a\) and is hence convergent. But if \(a\) lies outside the circle of convergence of the series \(\sum c_\nu x^\nu\), nothing general can be said about the behavior of \(\sum c_\nu P_\nu x\) at the point \(a\)\Fn{Cf. \emph{Gauss} Werke, vol. III, p. 143.}. All these considerations yield the theorem: \emph{If \(\sum a_\nu\) is convergent, the region of convergence of the series \(\sum c_\nu P_\nu x\) is a circle about the origin whose radius is equal to that of the circle of convergence of the series \(\sum c_\nu x^\nu\).}

\Head{\SecMark{F01-s2}{§ 2}§ 2.}
Let \(\xi\), \(\alpha_0\), \(\alpha_1\), \(\ldots\), \(\gamma_0\), \(\gamma_1\), \(\ldots\) be the absolute values of \(x\), \(a_0\), \(a_1\), \(\ldots\), \(c_0\), \(c_1\), \(\ldots\), and let
\[Q_n\xi=(\xi+\alpha_0)(\xi+\alpha_1)\ldots(\xi+\alpha_{n-1}).\]
If the series \(\sum c_\nu P_\nu x\) converges for a certain value \(a\) of \(x\) whose absolute value is \(\alpha\), then the same is true of \(\sum c_\nu x^\nu\) and \(\sum\gamma_\nu\xi^\nu\), and so also of \(\sum\gamma_\nu Q_\nu\xi\). Therefore all terms of the series \(\sum\gamma_\nu Q_\nu\alpha\) lie below a certain bound \(g\), or
\[\gamma_\nu<\frac{g}{Q_\nu\alpha}.\]
Hence
\[\sum_n^\infty c_\nu P_\nu x<\sum_n^\infty\gamma_\nu Q_\nu\xi<g\sum_n^\infty\frac{Q_\nu\xi}{Q_\nu\alpha}.\]
If \(p\), \(q\), \(r\) are three positive quantities and \(p>q\), then also
\[\frac{p}{q}>\frac{p+r}{q+r}.\]
So if \(\xi<\alpha\)\Rem{1}, we have
\[\frac{Q_\nu\xi}{Q_\nu\alpha}<\left(\frac{\xi}{\alpha}\right)^\nu,\]
and therefore
\[\sum_n^\infty c_\nu P_\nu x<g\sum_n^\infty\left(\frac{\xi}{\alpha}\right)^\nu=\frac{g\alpha}{\alpha-\xi}\left(\frac{\xi}{\alpha}\right)^n.\]
Now if \(\alpha'<\alpha\), a definite number \(n\) can be given such that, for \emph{all} values of \(\xi\) that are not greater than \(\alpha'\), this expression is smaller than an arbitrarily assumed quantity \(\varepsilon\). From this flows the theorem: \emph{Inside a circle described about the origin whose radius} \NFolio{F01}{5}\emph{is smaller than the radius of convergence of the series \(\sum c_\nu P_\nu x\), this series is uniformly convergent.} By well-known theorems of the theory of functions, this has the following important consequences: 1) Inside its region of convergence the series \(\sum c_\nu P_\nu x\) represents a continuous function which, if \(a\) is a definite point in the interior of this region, can be expanded in a convergent series of positive integral powers of \(x-a\), and which therefore has the character of an entire function. 2) The series can be differentiated and integrated, and this by carrying out the operations in question on the individual terms.

If \(y\) has a value different from \(0\), \(a_0\), \(a_1\), \(\ldots\), it follows from the equivalence \Go{en-q-F01-1-3}{(3.)} in \Go{en-F01-s1}{§ 1} that the two series
\[\sum\frac{c_\nu}{y^{\nu+1}}\quad\text{and}\quad\sum\frac{c_\nu}{P_{\nu+1}y}\]
converge and diverge together. But if \(k\) of the quantities \(a_0\), \(a_1\), \(\ldots\) have the value \(a\), which lies in the region of convergence of the series \(\sum\frac{c_\nu}{y^{\nu+1}}\), one finds, just as before, that \(\sum\frac{c_\nu(y-a)^k}{P_{\nu+1}y}\) is finite and continuous in the neighborhood of \(a\). Therefore, at those of the points \(a_0\), \(a_1\), \(\ldots\) that lie inside its region of convergence, the series, if it does not remain finite, can become infinite only in the way a rational function does; and because the function it represents is an analytic one, which presents no removable discontinuities, the series must converge to the true value of this function.

\Head{\SecMark{F01-s3}{§ 3}§ 3.}
I assume that outside the circle described about the origin with radius \(\varrho\), which I will denote by \(C\varrho\), the function \(fy\) has the character of a rational function, is finite throughout, and vanishes at infinity. If \(y\) then lies outside \(C\varrho\) and is different from \(a_0\), \(a_1\), \(\ldots\), while \(x\) runs through the circle \(C\varrho'\) \((\varrho<\varrho'<y)\), which winds around the origin in the positive sense, then \emph{Cauchy}'s equation holds:
\[fy=\frac{1}{2\pi i}\int\frac{fx\,dx}{y-x}.\]
Therefore the identity developed in \Go{en-F01-s1}{§ 1},\FA{q-F01-3-1}
\[\frac{1}{y-x}=\sum_0^{n-1}\frac{P_\nu x}{P_{\nu+1}y}+\frac{1}{y-x}\frac{P_nx}{P_ny}\tag{1.}\]
\NFolio{F01}{6}yields the equation
\[fy=\sum_0^{n-1}\frac{c_\nu}{P_{\nu+1}y}+\frac{1}{2\pi i}\int\frac{fx\,dx}{y-x}\frac{P_nx}{P_ny},\]
if we set
\[c_\nu=\frac{1}{2\pi i}\int fxP_\nu x\,dx.\]
If \(\xi\), \(\eta\), \(\alpha_0\), \(\alpha_1\), \(\ldots\) are the absolute values of \(x\), \(y\), \(a_0\), \(a_1\), \(\ldots\), and if \(0<\varepsilon<\frac{\eta-\xi}{2}\), then from a certain index \(m\) on the quantities \(\alpha_m\), \(\alpha_{m+1}\), \(\ldots\) must all be smaller than \(\varepsilon\). Therefore, for \(n>m\),
\[\frac{(x-a_m)(x-a_{m+1})\ldots(x-a_n)}{(y-a_m)(y-a_{m+1})\ldots(y-a_n)}<\frac{(\xi+\alpha_m)(\xi+\alpha_{m+1})\ldots(\xi+\alpha_n)}{(\eta-\alpha_m)(\eta-\alpha_{m+1})\ldots(\eta-\alpha_n)}<\left(\frac{\xi+\varepsilon}{\eta-\varepsilon}\right)^{n-m},\]
and this expression, because \(\xi+\varepsilon<\eta-\varepsilon\), becomes infinitely small as \(n\) increases. Therefore the quotient \(\frac{P_nx}{P_ny}\) approaches the limit zero, as also follows from the considerations of \Go{en-F01-s1}{§ 1}, and does so to the same extent for all points \(x\) of the circle \(C\varrho'\). Hence the remainder
\[\frac{1}{2\pi i}\int\frac{fx\,dx}{y-x}\frac{P_nx}{P_ny}\]
also sinks below every assignable value as \(n\) increases, and we have
\[fy=\sum_0^\infty\frac{c_\nu}{P_{\nu+1}y}.\]

If a function could be represented by a series of this kind in two different ways, then subtracting the two representations would give an expansion of zero, \(\sum\frac{c_\nu}{P_{\nu+1}y}=0\), which would converge outside the larger of the circles of convergence of the two series of equal value. If one multiplies by \(y\) (or \(y-a_0\)) and lets \(y\) grow beyond all bounds, as the convergence of the series permits, one sees that \(c_0\) is smaller than any arbitrary quantity, and so equal to zero. In the same way one shows that \(c_1\), \(c_2\), \(\ldots\) all vanish. Therefore \(fy\) can be expanded in these functions in only a single way.

Further, if the series \(\sum\frac{c_\nu}{P_{\nu+1}y}\) converges outside the curve \(C\varrho\), and if of the points \(a_0\), \(a_1\), \(\ldots\) those lying outside this curve are \(a_\alpha\), \(a_\beta\), \(\ldots\), then the series represents a function that has the character of a rational one and that, outside \(C\varrho\), can become infinitely large, of a certain order, only at the points \(a_\alpha\), \(a_\beta\), \(\ldots\). So if \(fy\) loses the character of a rational function on the curve \(C\varrho\), or if it \NFolio{F01}{7}becomes infinite of the \(k\)\textsuperscript{th} order at a point \(a\) that occurs fewer than \(k\) times among \(a_\alpha\), \(a_\beta\), \(\ldots\), then the convergence of the series \(\sum\frac{c_\nu}{P_{\nu+1}y}\) cannot reach beyond \(C\varrho\). For otherwise the analytic function \(\sum\frac{c_\nu}{P_{\nu+1}y}\) would agree with the analytic function \(fy\) not inside the whole region of convergence of this series but only outside \(C\varrho\), whereas an analytic function defined in one part of the plane can, after all, be continued beyond it continuously and as a single-valued function in only a single way. But if \(a\) is found among \(a_0\), \(a_1\), \(\ldots\) no fewer than \(k\) times, then the series must actually converge beyond \(C\varrho\), provided that no other points lie on this curve that prevent further convergence. For \(fy\) can then be brought into the form
\[fy=\frac{g_0}{(y-a)^k}+\frac{g_1}{(y-a)^{k-1}}+\cdots+\frac{g_{k-1}}{y-a}+gy.\]
Since \(gy\) no longer becomes infinite for \(y=a\), the series for \(gy\) converges beyond \(C\varrho\). The series, however, in which \(\frac{1}{(y-a)^\varkappa}\) \((\varkappa=1,\penalty300 2,\penalty300 \ldots k)\) can be expanded consists of only a finite number of terms. For if \(a_{n-1}\) is the \(\varkappa\)\textsuperscript{th} of the quantities \(a_0\), \(a_1\), \(\ldots\) that is equal to \(a\), then, by differentiating equation \Go{en-q-F01-3-1}{(1.)} \(\varkappa-1\) times with respect to \(x\) and then setting \(x=a\), one obtains
\[\frac{1}{(y-a)^\varkappa}=\frac{1}{1\ldotp2\ldots\varkappa-1}\sum_{\varkappa-1}^{n-1}\frac{P_\nu^{(\varkappa-1)}a}{P_{\nu+1}y}.\tag{2.}\]

After these considerations, if \(fy\) is sufficiently well known, the true region of convergence of the series \(\sum\frac{c_\nu}{P_{\nu+1}y}\) can easily be stated before the expansion is carried out.

\Head{\SecMark{F01-s4}{§ 4}§ 4.}
If the function \(fx\) has the character of an entire function inside the circle \(C\varrho\) and not beyond it, if \(x\) lies in this region, if \(y\) runs through the line \(C\varrho'\) \((\varrho>\varrho'>x)\), which winds around the origin in the positive sense, and if none of the points \(a_0\), \(a_1\), \(\ldots\) lies on \(C\varrho'\) or between \(C\varrho\) and \(C\varrho'\), then from \emph{Cauchy}'s theorem
\[fx=\frac{1}{2\pi i}\int\frac{fy\,dy}{y-x}\]
\NFolio{F01}{8}and from formula \Go{en-q-F01-3-1}{(1.)} in \Go{en-F01-s3}{§ 3} there follows the equation
\[fx=\sum_0^{n-1}c_\nu P_\nu x+\frac{1}{2\pi i}\int\frac{fy\,dy}{y-x}\frac{P_nx}{P_ny},\]
if we set
\[c_\nu=\frac{1}{2\pi i}\int\frac{fy\,dy}{P_{\nu+1}y},\]
and from this, as in \Go{en-F01-s3}{§ 3},
\[fx=\sum_0^\infty c_\nu P_\nu x.\]
This series converges inside the curve \(C\varrho\) and, as is shown by a consideration similar to that in \Go{en-F01-s3}{§ 3}, diverges outside it.

Suppose that not only \(\varrho>\varrho'>x\) but also \(\varrho>\varrho''>x\), and let \(\varrho'\) and \(\varrho''\) be chosen, as is always possible for sufficiently small values of \(x\), so that some of the points \(a_0\), \(a_1\), \(\ldots\) lie in the ring-shaped part of the plane enclosed by the circles \(C\varrho'\) and \(C\varrho''\). Finally, let the integral
\[\frac{1}{2\pi i}\int\frac{fy\,dy}{P_{\nu+1}y}\]
have the value \(c'_\nu\) when extended over \(C\varrho'\), and the value \(c''_\nu\) when taken over \(C\varrho''\). Then \(c'_\nu\) and \(c''_\nu\) are in general different from each other, and the two equations
\[fx=\sum c'_\nu P_\nu x\quad\text{and}\quad fx=\sum c''_\nu P_\nu x,\]
if we set \(c'_\nu-c''_\nu=c_\nu\), give
\[\sum c_\nu P_\nu x=0.\]
Since this formula makes it plain that every function can be expanded in several different ways, the task arises of finding \emph{all} representations of one and the same function, and this task is obviously solved once all expansions of zero have been given. When several \emph{expansions of zero} have been found, a new one arises by multiplying them by arbitrary constants and adding them together. The one so obtained is called \emph{dependent} on those from which it is composed in the way described. On the other hand, the expansions of zero \(S\), \(S'\), \(\ldots\) are called \emph{independent} of one another if the constants \(h\), \(h'\), \(\ldots\) cannot be determined so that all coefficients in the series \(hS+h'S'+\ldots\) vanish. This remark transforms the task before us into the more elegant problem \emph{of setting up a complete system of mutually independent expansions of zero.}

\NFolio{F01}{9}I will show that the mutually independent expansions of zero to which all those converging inside a certain finite circle and beyond it can be reduced are finite in number. Under this hypothesis the problem just mentioned can be stated still more precisely. Quite generally, if \(S_1\), \(S_2\), \(\ldots\) \(S_n\) are several series converging unconditionally inside the regions \(C_1\), \(C_2\), \(\ldots\) \(C_n\), if no two of these regions are equal to each other, and if they are such that each one completely encloses the next, then the series \(S=h_1S_1+h_2S_2+\cdots+h_nS_n\), if \(h_n\) is different from zero, converges inside \(C_n\) and no further, because otherwise \(S-h_1S_1-\cdots-h_{n-1}S_{n-1}=h_nS_n\) would also converge beyond \(C_n\). But if the regions of convergence of the series \(S_1\) and \(S_2\) coincide, the region of convergence of \(h_1S_1+h_2S_2\) can be wider. --- So if one considers all the circles \(C\varrho\) that appear as boundaries of convergence of expansions of zero, and assigns to each of these circles one of the expansions of zero that converge up to it and not beyond it, then these are all independent of one another. Therefore the number of boundaries of convergence of all expansions of zero that converge inside a certain region \(C\varrho\) and beyond it is not greater than the number of mutually independent expansions of zero in terms of which all of them can be expressed linearly; hence the number of circles of convergence of expansions of zero that are larger than a certain circle \(C\varrho\) is likewise finite. Let \(C_1\), \(C_2\), \(\ldots\) be the circles that occur at all as boundaries of convergence of expansions of zero, and let \(C_1>C_2>\ldots\). If one first considers only the expansions of zero that converge inside \(C_1\), they can be reduced to a finite number of mutually independent ones \(S_1\), \(S'_1\), \(\ldots\). If one then turns to all expansions of zero that converge inside \(C_2\) or further, they can be expressed linearly in terms of \(S_1\), \(S'_1\), \(\ldots\) and some new ones \(S_2\), \(S'_2\), \(\ldots\), none of which depends on the others and on \(S_1\), \(S'_1\), \(\ldots\). Continuing in this way, one obtains a complete system of mutually independent expansions of zero, which I will call a \emph{fundamental system}, and which is distinguished by the following characteristic properties:

1. Every expansion of zero composed of the series of a fundamental system converges inside the region inside which all the series of the fundamental system used to represent it converge, \emph{and no further.}

\NFolio{F01}{10}2. To represent a given expansion of zero, only those series of a fundamental system are used that converge inside the same region as the given one or further.

3. The number of arbitrary constants that an expansion of zero converging inside a given region can contain is equal to the number of series of a fundamental system that converge inside this region or beyond it.

Conversely, if a system of mutually independent expansions of zero has the property stated in one of these three theorems, then it is a fundamental system.

After these considerations I return once more to the original problem of finding all expansions of a given function \(fx\) that satisfies the conditions stated at the beginning of this section. None of these infinitely many representations can converge beyond \(C\varrho\), because otherwise \(fx\) would have to have the character of an entire function everywhere on the line \(C\varrho\) as well. If \(S\) is the completely determined series for \(fx\) given above, and if \(S_1\), \(S'_1\), \(\ldots\), \(S_2\), \(S'_2\), \(\ldots\), \(\ldots\) are the expansions of zero of a fundamental system that converge inside \(C_1\), \(C_2\), \(\ldots\), then every other representation of the function is of the form \(S+h_1S_1+h'_1S'_1+\cdots+h_nS_n+h'_nS'_n+\cdots=S'\). If the constants \(h\), \(h'\), \(\ldots\) whose index is equal to \(n\) are not all equal to zero, while those whose index is greater than \(n\) all vanish, then this series converges, if \(C_n\geq C\varrho\), inside \(C\varrho\) and no further; but if \(C_n<C\varrho\), it converges only inside \(C_n\). For if \(S'\) converged further, so would \(S'-h_1S_1-h'_1S'_1-\cdots-h_{n-1}S_{n-1}-h'_{n-1}S'_{n-1}-\cdots=h_nS_n+h'_nS'_n+\cdots\), which is indeed possible for an arbitrary system of mutually independent expansions of zero, but not for a fundamental system. This yields the theorem: \emph{All representations of a given function converge either inside the circle beyond which it no longer has the character of an entire function everywhere, or inside a region of convergence, smaller than that circle, of a series of a fundamental system of mutually independent expansions of zero.}

I now proceed to the solution of the problem I have set out.

\Head{\SecMark{F01-s5}{§ 5}§ 5.}
If the expansion of zero \(\sum c_\nu P_\nu x\) has the circle \(C\varrho\) as the boundary of its region of convergence, the points \(a_0\), \(a_1\), \(\ldots\) cannot \NFolio{F01}{11}all lie inside this curve; for otherwise, by setting \(x=a_0\), \(a_1\), \(\ldots\) one after another, one would find \(c_0=0\), \(c_1=0\), \(\ldots\). Moreover, only a finite number of them can fail to lie inside that line; for otherwise the series \(\sum a_\nu\) would not be convergent. So among those not lying in the interior let \(a_n\) be the one whose index is greatest. If we set
\[Rx=-\sum_0^nc_\nu\frac{P_\nu x}{P_{n+1}x},\quad Q_\nu x=\frac{P_{n+\nu}x}{P_{n+1}x},\]
then the same theorems hold for the system of functions \(Q_1x\), \(Q_2x\), \(\ldots\) as for that of the functions \(P_0x\), \(P_1x\), \(\ldots\), and we have
\[Rx=\sum_1^\infty c_{n+\nu}Q_\nu x,\]
a series that converges only as long as \(x\) moves inside \(C\varrho\). At those of the points \(a_0\), \(a_1\), \(\ldots\) \(a_n\) that may lie in the interior of \(C\varrho\), \(Rx\) has a finite value, because otherwise the region of convergence of the series \(\sum_1^\infty c_{n+\nu}Q_\nu x\) would have to be narrower. Now if none of the points \(a_0\), \(a_1\), \(\ldots\) \(a_n\) lay on the line \(C\varrho\), and if \(a_\alpha\) were then one of those outside it whose absolute value \(\varrho'\) is a minimum, a representation \(Rx=\sum_1^\infty c'_{n+\nu}Q_\nu x\) could be found that converged inside \(C\varrho'\), and because \(\varrho'>\varrho\), the differences \(c_{n+\nu}-c'_{n+\nu}\) would not all vanish. Hence the expansion of zero \(\sum_1^\infty(c_{n+\nu}-c'_{n+\nu})Q_\nu x\) would have as the boundary of its region of convergence the curve \(C\varrho\), inside which \(a_{n+1}\), \(a_{n+2}\), \(\ldots\) all lie; and this is impossible for the reason given above. It follows that \emph{only those circles can bound regions of convergence of expansions of zero which pass through one of the points \(a_0\), \(a_1\), \(\ldots\).}

By \Go{en-F01-s4}{§ 4}, \(\frac{1}{a_n-x}\) can be expanded in a series of the form \(\sum_1^\infty c_{n\,n+\nu}Q_\nu x\) that converges in the interior of the circle passing through the point \(a_n\). Multiplying by \(P_{n+1}x\), one obtains from this the expansion of zero, convergent in the same region,
\[S_n\equiv\sum_n^\infty c_{n\,\nu}P_\nu x,\]
in which \(c_{n\,n}=1\), and which I will call \emph{belonging to \(a_n\)}. If all coefficients of the series \(h_0S_0+h_1S_1+\cdots\) vanish, then \(h_0\), as the coefficient of \(P_0x\), is equal to \(0\), consequently \(h_1\), as that of \(P_1x\), is equal to \(0\), and so on, and therefore the expansions of zero \(S_0\), \(S_1\), \(\ldots\) are independent of one another.

Further, let \(Sx\equiv\sum c_\nu P_\nu x\) be any expansion of zero that converges inside a certain circle \(C\varrho\); let \(a_\alpha\), \(a_\beta\), \(\ldots\) be those of the points \(a_0\), \(a_1\), \(\ldots\) not situated in the interior \NFolio{F01}{12}of this curve, whose number is finite, and \(a_\lambda\), \(a_\mu\), \(\ldots\) \((\lambda<\mu<\ldots)\) the remaining ones, which lie in the interior of \(C\varrho\). Then the following equations must hold: \(Sa_\lambda=0\), which gives a completely determined expression for \(c_\lambda\) in terms of \(c_\alpha\), \(c_\beta\), \(\ldots\); next, if \(a_\mu\) is different from \(a_\lambda\), \(Sa_\mu=0\), but if \(a_\mu=a_\lambda\), \(S'a_\mu=0\), from which \(c_\mu\) is found expressed in terms of the same quantities; and so on. Therefore, if in two expansions of zero converging inside \(C\varrho\) the coefficients of \(P_\alpha x\), \(P_\beta x\), \(\ldots\) are equal to each other, all the other coefficients in corresponding places must also agree. But now, by linear equations that can be solved one after another (and whose determinant is equal to 1), the constants \(h_\alpha\), \(h_\beta\), \(\ldots\) can be determined so that in the series \(h_\alpha S_\alpha+h_\beta S_\beta+\cdots\), which converges inside \(C\varrho\), the coefficients of \(P_\alpha x\), \(P_\beta x\), \(\ldots\) take arbitrarily given values \(c_\alpha\), \(c_\beta\), \(\ldots\). But then all like coefficients of the series \(S\) and \(h_\alpha S_\alpha+h_\beta S_\beta+\cdots\) agree. Therefore the system of mutually independent expansions of zero \(S_0\), \(S_1\), \(\ldots\) is complete, and because only those of the series \(S_0\), \(S_1\), \(\ldots\) that converge inside \(C\varrho\) or beyond it are needed to express \(S\), it is a fundamental system.

I do not go into the treatment of series of the form
\[\sum_0^\infty c_\nu P_\nu x+\frac{c'_\nu}{P_{\nu+1}x}\]
here. I will discuss the methods to be applied in their theory later (\Go{en-F01-s10}{§ 10} and 11).

\Head{\SecMark{F01-s6}{§ 6}§ 6.}
I have now completely worked through the case in which the sum of the quantities \(a_0\), \(a_1\), \(\ldots\) converges. I want to touch briefly on two other cases, although I have not succeeded in treating them just as exhaustively.

If the series \(\sum\frac{1}{a_\nu}\) is unconditionally convergent, I will set, for convenience,
\[P_nx=\left(1-\frac{x}{a_0}\right)\left(1-\frac{x}{a_1}\right)\cdots\left(1-\frac{x}{a_{n-1}}\right).\]
Because under the assumption made the product
\[Px=\prod_0^\infty\left(1-\frac{x}{a_\nu}\right)\]
\NFolio{F01}{13}converges for finite values of \(x\), the formula
\[\frac{1}{x-y}\left(1-\frac{P_nx}{P_ny}\right)=\sum_0^{n-1}\frac{P_\nu x}{a_\nu P_{\nu+1}y}\]
yields the equation
\[\frac{1}{x-y}\left(1-\frac{Px}{Py}\right)=\sum_0^\infty\frac{P_\nu x}{a_\nu P_{\nu+1}y}.\]
It is not a defect of this method that one does not arrive at an expansion of \(\frac{1}{y-x}\): this expression cannot be expanded in a series of such functions at all. For if \(x\) coincides with none of the points \(a_0\), \(a_1\), \(\ldots\), then, in the notation of \Go{en-F01-s1}{§ 1}, for all values of \(n\)
\[P_nx<\prod_0^\infty\left(1+\frac{\xi}{\alpha_\nu}\right)\quad\text{and}\quad>\prod\left(1-\frac{x}{a_\lambda}\right)\left(1-\frac{\xi}{\alpha_\mu}\right),\]
and hence the two series
\[\sum c_\nu P_\nu x\quad\text{and}\quad\sum c_\nu\]
are convergent and divergent together. Therefore the series \(\sum c_\nu P_\nu x\) converges either not at all or everywhere in the finite plane. Since, further, at all points \(x\) inside a circle described about the origin with radius \(\varrho\) we have
\[P_nx<\prod_0^\infty\left(1+\frac{\varrho}{\alpha_\nu}\right)\]
for all values of \(n\), one easily convinces oneself that, if \(\sum c_\nu\) converges, the series \(\sum c_\nu P_\nu x\) converges uniformly inside every finite region. Therefore the function it represents must have the character of an entire function everywhere in the finite plane, and hence \(\frac{1}{y-x}\) cannot be expanded in a series of this kind. If \(x\) runs through a closed curve that winds once around the points \(a_0\), \(a_1\), \(\ldots\) \(a_n\) in the positive sense, then
\[\frac{1}{2\pi i}\int\frac{P_nx\,dx}{a_nP_{n+1}x}=-1,\quad\frac{1}{2\pi i}\int\frac{P_\nu x\,dx}{P_{n+1}x}=0\qquad(\nu\gtrless n).\]
So if
\[fx=\sum_0^\infty c_\nu P_\nu x,\]
then, because this series can be integrated by carrying out the integration on its individual terms, the equation
\[c_\nu=-\frac{1}{2\pi i}\int\frac{fy\,dy}{a_\nu P_{\nu+1}y}\]
\NFolio{F01}{14}must hold, and
\[\sum_0^{n-1}c_\nu P_\nu x=\frac{1}{2\pi i}\int fy\,dy\left(\frac{1}{y-x}-\frac{1}{y-x}\frac{P_nx}{P_ny}\right)\]
and hence
\[\sum_n^\infty c_\nu P_\nu x=\frac{1}{2\pi i}\int\frac{fy\,dy}{y-x}\frac{P_nx}{P_ny}.\]
The function \(fx\), which has the character of an entire function everywhere in the finite plane, can therefore be expanded in a series of the form \(\sum c_\nu P_\nu x\) or not, according as the integral
\[\int\frac{fy\,dy}{(y-x)P_ny},\]
in which the path of \(y\) encloses the points \(a_0\), \(a_1\), \(\ldots\) \(a_{n-1}\), converges to zero or not as \(n\) increases.

\Head{\SecMark{F01-s7}{§ 7}§ 7.}
In the case where \(a_0\), \(a_1\), \(\ldots\) grow beyond all bounds without \(\sum\frac{1}{a_\nu}\) converging, the following theorem, which I take from a lecture course of Mr. \emph{Weierstrass} on elliptic functions, can often be applied to advantage:

\emph{“If there are positive numbers \(m\) for which \(\sum\frac{1}{a_\nu^m}\) converges, and if \(n\) is the smallest among them, and if we set}
\[g(x,a)=\frac{x}{a}+\frac{x^2}{2a^2}+\cdots+\frac{x^{n-1}}{(n-1)a^{n-1}},\]
\emph{then the product}
\[\prod\left(1-\frac{x}{a_\nu}\right)e^{g(x,a_\nu)}\]
\emph{converges for all finite values of \(x\).”}

To prove this, one must show that, if
\[1-\varphi_\nu x=\left(1-\frac{x}{a_\nu}\right)e^{g(x,a_\nu)},\]
the series \(\sum\varphi_\nu x\) converges. Since
\[\varphi'_\nu x=\frac{x^{n-1}}{a_\nu^n}e^{g(x,a_\nu)}\quad\text{and}\quad\varphi_\nu0=0,\]
we have
\[\varphi_\nu x=\frac{1}{a_\nu^n}\int_0^xx^{n-1}e^{g(x,a_\nu)}dx\]
\NFolio{F01}{15}and consequently
\[\varphi_\nu x\sim\frac{1}{a_\nu^n}.\]
So if \(\sum\frac{1}{a_\nu^n}\) converges, then \(\sum\varphi_\nu x\) is convergent too.

If, for example, we set
\[P_nx=\left(1-\frac{x}{1}\right)\left(1-\frac{x}{2}\right)\cdots\left(1-\frac{x}{n}\right),\]
then
\[P_nx=\left[\left(1-\frac{x}{1}\right)e^{\frac{x}{1}}\left(1-\frac{x}{2}\right)e^{\frac{x}{2}}\ldots\left(1-\frac{x}{n}\right)e^{\frac{x}{n}}\right]e^{-x\left(1+\frac{1}{2}+\ldots+\frac{1}{n}\right)}\]
or
\[P_nx\sim e^{-x\left(1+\frac{1}{2}+\ldots+\frac{1}{n}\right)},\]
and because
\[1+\frac{1}{2}+\cdots+\frac{1}{n}-\operatorname{lg}n\]
lies between \(1\) and \(\frac{1}{2}\) for all values of \(n\),
\[P_nx\sim\frac{1}{n^x}.\]

Hence if \(x\) lies to the right of \(y\), that is, if the real part of \(x-y\) is positive, then
\[\frac{1}{x-y}=\sum_0^\infty\frac{P_\nu x}{(\nu+1)P_{\nu+1}y}.\]
It is clear that every polynomial \(gx\) of degree \(n\) can be expanded in a series of the form \(\sum_0^nc_\nu P_\nu x\). If, further, \(hx\) has the character of a rational function in the neighborhood of the point at infinity, then it can be decomposed into a polynomial \(gx\) and a function \(fx\) that vanishes for \(x=\infty\). Let \(x\) lie to the right of all singular points of \(fx\), and let it be separated from them by the straight line \(C\) parallel to the axis of ordinates; and let \(y\) run through a closed curve lying to the left of \(C\) that winds around all singular points of \(fx\) in the positive sense. Then
\[\begin{gathered}fx=\sum_0^{n-1}c_\nu P_\nu x+\frac{1}{2\pi i}\int\frac{fy\,dy}{x-y}\frac{P_nx}{P_ny}.\\ c_\nu=\frac{1}{2\pi i}\int\frac{fy\,dy}{(\nu+1)P_{\nu+1}y}\end{gathered}\]
and
\[fx=\sum_0^\infty c_\nu P_\nu x.\]
\NFolio{F01}{16}Consequently every function that has the character of a rational one in the neighborhood of the point at infinity can be expanded in a series that proceeds by the polynomials \(P_nx\) and converges to the right of all singular points.

For finding the expansions of zero \(\sum c_\nu P_\nu x\), the discussions given in \Go{en-F01-s5}{§ 5} are sufficient.

\ShortRule
\Head{\SecMark{F01-s8}{§ 8}§ 8.}
I now pass to another class of systems of functions, which appear when given functions are expanded in continued fractions. Assuming that none of the quantities \(a_0\), \(a_1\), \(\ldots\) vanishes or becomes infinitely large for finite values of the index, and that the continued fraction
\[R_0x=\cfrac{1}{a_0x-\cfrac{1}{a_1x-\cfrac{1}{a_2x-\ldots}}}\]
is convergent in a certain part of the plane, I denote the \(n\)\textsuperscript{th} convergent by \(\frac{P_nx}{Q_nx}\) and the remainder by \(\frac{R_nx}{Q_nx}\), so that the following equations hold:
\[\begin{gathered}R_0x=\frac{P_nx}{Q_nx}+\frac{R_nx}{Q_nx}\\ \begin{array}{ll}P_{n+1}x+P_{n-1}x=a_nxP_nx\,(n=1,2,\ldots)&P_0=0,\ P_1=1,\ \ldots\\ Q_{n+1}x+Q_{n-1}x=a_nxQ_nx\,(n=0,1,\ldots)&Q_{-1}=0,\ Q_0=1,\ \ldots\\ R_{n+1}x+R_{n-1}x=a_nxR_nx\,(n=0,1,\ldots)&R_{-1}=1,\ \ldots.\end{array}\end{gathered}\]

Hence if we set
\[S=\sum_0^na_\nu Q_\nu xR_\nu y,\]
then
\[\begin{gathered}xS=\sum_0^n(a_\nu xQ_\nu x)R_\nu y=\sum_0^n(Q_{\nu+1}x+Q_{\nu-1}x)R_\nu y,\\ yS=\sum_0^nQ_\nu x(a_\nu yR_\nu y)=\sum_0^nQ_\nu x(R_{\nu+1}y+R_{\nu-1}y),\\ (y-x)S=1+Q_nxR_{n+1}y-Q_{n+1}xR_ny.\end{gathered}\]
In this extremely simple way the following system of formulas is \NFolio{F01}{17}found:
\[\begin{array}{lcrl}\sum a_\nu P_\nu xP_\nu y&=&&\frac{P_nxP_{n+1}y-P_{n+1}xP_ny}{y-x}\\ \sum a_\nu P_\nu xQ_\nu y&=&\frac{1}{y-x}+&\frac{P_nxQ_{n+1}y-P_{n+1}xQ_ny}{y-x}\\ \sum a_\nu P_\nu xR_\nu y&=&\frac{R_0y}{y-x}+&\frac{P_nxR_{n+1}y-P_{n+1}xR_ny}{y-x}\\ \sum a_\nu Q_\nu xQ_\nu y&=&&\frac{Q_nxQ_{n+1}y-Q_{n+1}xQ_ny}{y-x}\\ \sum a_\nu Q_\nu xR_\nu y&=&\frac{1}{y-x}+&\frac{Q_nxR_{n+1}y-Q_{n+1}xR_ny}{y-x}\\ \sum a_\nu R_\nu xR_\nu y&=&\frac{R_0x-R_0y}{y-x}+&\frac{R_nxR_{n+1}y-R_{n+1}xR_ny}{y-x}\\ \sum a_\nu(P_\nu x)^2&=&&P_nxP'_{n+1}x-P_{n+1}xP'_nx\\ \sum a_\nu P_\nu xQ_\nu x&=&&P_nxQ'_{n+1}x-P_{n+1}xQ'_nx\\ \sum a_\nu P_\nu xR_\nu x&=&R'_0x+&P_nxR'_{n+1}x-P_{n+1}xR'_nx\\ \sum a_\nu(Q_\nu x)^2&=&&Q_nxQ'_{n+1}x-Q_{n+1}xQ'_nx\\ \sum a_\nu Q_\nu xR_\nu x&=&&Q_nxR'_{n+1}x-Q_{n+1}xR'_nx\\ \sum a_\nu(R_\nu x)^2&=&-R'_0x+&R_nxR'_{n+1}x-R_{n+1}xR'_nx.\end{array}\]
The same formulas hold when \(P_nx\), \(Q_nx\) and \(R_nx\) refer to the more general continued fraction
\[\cfrac{1}{a_0x+b_0-\cfrac{1}{a_1x+b_1-\cfrac{1}{a_2x+b_2-\cdots}}}.\]

\(P_nx\) and \(Q_nx\) are polynomials of degree \((n-1)\) and \(n\). If we suppose that \(R_0x\) can be expanded in a series that proceeds by descending powers of \(x\) and is convergent in the neighborhood of the point \(x=\infty\), and whose initial term is then \(\frac{1}{a_0x}\), then by virtue of the equation
\[R_nx=R_0xQ_nx-P_nx,\]
\(R_nx\) can likewise be expanded in a series by descending powers of \(x\), which begins with the \(-(n+1)\)\textsuperscript{th} power and, for finite values of the index, has at least the same region of convergence as the series for \(R_0x\).

\Head{\SecMark{F01-s9}{§ 9}§ 9.}
I will now examine what conclusions can be drawn from the formulas we have found \NFolio{F01}{18}when we set
\[R_0x=\frac{F(\alpha,\beta+1,\gamma+1,x^{-2})}{xF(\alpha,\beta,\gamma,x^{-2})}.\]
In this equation \(F(\alpha,\penalty300 \beta,\penalty300 \gamma,\penalty300 x)\) denotes, as usual, the hypergeometric function, which is defined inside the circle of radius 1 about the origin by the power series
\[1+\frac{\alpha\beta}{\gamma}x+\frac{\alpha(\alpha+1)\beta(\beta+1)}{\gamma(\gamma+1)}\frac{x^2}{1\ldotp2}+\cdots.\]
But \(R_0x\) means, here and in what follows, only that branch of the function \(\frac{F(\alpha,\beta+1,\gamma+1,x^{-2})}{xF(\alpha,\beta,\gamma,x^{-2})}\) which is represented by the continued fraction, and which therefore has the character of a rational function in the whole plane with the exception of the straight line joining the points \(+1\) and \(-1\), which I will call the segment \(C1\), and vanishes at infinity. On the line \(C1\) itself, on the other hand, it must be kept in mind that \(R_0x\) as well as \(R_1x\), \(R_2x\), \(\ldots\) are not defined at all.

In this example \(a_0=1\) and
\[\begin{aligned}a_{2n-1}&=\frac{(\beta+1)\ldots(\beta+n-1)(\gamma-\alpha+1)\ldots(\gamma-\alpha+n-1)}{\alpha\ldots(\alpha+n-1)(\gamma-\beta)\ldots(\gamma-\beta+n-1)}\gamma(\gamma+2n-1),\\ a_{2n}&=\frac{\alpha\ldots(\alpha+n-1)(\gamma-\beta)\ldots(\gamma-\beta+n-1)}{(\beta+1)\ldots(\beta+n)(\gamma-\alpha+1)\ldots(\gamma-\alpha+n)}\frac{\gamma+2n}{\gamma}.\end{aligned}\]
I assume that \(\alpha\), \(\gamma\), \(\gamma-\beta\) do not vanish, and that \(\alpha\), \(\beta\), \(\gamma\), \(\gamma-\alpha\), \(\gamma-\beta\) are not negative integers. By \Go{en-F01-s7}{§ 7} we have
\[(x+1)(x+2)\ldots(x+n)\sim1\ldotp2\ldots n\ldotp n^x\]
and therefore, because \((n-1)^x\sim n^x\),
\[a_{2n-1}\sim\frac{1\ldotp2\ldots n-1\ldotp n^\beta\ldotp1\ldotp2\ldots n-1\ldotp n^{\gamma-\alpha}}{1\ldotp2\ldots n-1\ldotp n^\alpha\ldotp1\ldotp2\ldots n-1\ldotp n^{\gamma-\beta}}\cdot n=n^{-2\alpha+2\beta+1}.\]
In this way, if we set
\[N=n^{\alpha-\beta-\frac{1}{2}}\quad\text{or}\quad=n^{-\alpha+\beta+\frac{1}{2}}\]
according as \(n\) is odd or even, we find the equivalence
\[a_n\sim N^{-2}.\]

Of the roots of the equation \(1-2xz+z^2=0\), whose product is equal to 1, let the one that is \(>1\) be denoted by \(x+\sqrt{x^2-1}=\varphi x\) and the one that is \(<1\) by \(x-\sqrt{x^2-1}=(\varphi x)^{-1}\). If we also set
\[S_nx=\frac{R_nx}{R_0x},\]
\NFolio{F01}{19}then from the investigations of Mr. \emph{Thomé} on the convergence of the continued fraction \(R_0x\)\Fn{This Journal, vol. 66, p. 322, and vol. 67, p. 299.} the following conclusion can be drawn: The series\FA{q-F01-9-1}
\[\sum c_\nu P_\nu x\quad\text{and}\quad\sum c_\nu N(\varphi x)^\nu,\tag{1.}\]
\[\FA{q-F01-9-2}\mathopen{}\sum c_\nu Q_\nu x\quad\text{and}\quad\sum c_\nu N(\varphi x)^\nu,\tag{2.}\]
\[\FA{q-F01-9-3}\mathopen{}\sum c_\nu R_\nu x\quad\text{and}\quad\sum c_\nu N(\varphi x)^{-\nu},\tag{3.}\]
\[\FA{q-F01-9-4}\mathopen{}\sum c_\nu S_\nu x\quad\text{and}\quad\sum c_\nu N(\varphi x)^{-\nu}\tag{4.}\]
have the same regions of convergence, provided the radius of the circle of convergence of the series \(\sum c_\nu x^\nu\) is different from 1. From the domain of the quantity \(x\), however, we must exclude in \Go{en-q-F01-9-3}{(3.)} and \Go{en-q-F01-9-4}{(4.)} the segment \(C1\), on which \(R_nx\) and \(S_nx\) have no meaning, and besides this, in \Go{en-q-F01-9-1}{(1.)} and \Go{en-q-F01-9-4}{(4.)} the points \(u\) at which \(R_0x\) vanishes outside \(C1\), and in \Go{en-q-F01-9-2}{(2.)} and \Go{en-q-F01-9-3}{(3.)} the points \(v\) at which it becomes infinite outside \(C1\).

From the linear differential equation of the second order that the hypergeometric function satisfies, it can be concluded that the equation \(F(\alpha,\penalty300 \beta,\penalty300 \gamma,\penalty300 x)=0\) has no multiple roots. From this and from the formula
\[\beta\gamma F(\alpha,\beta,\gamma,x)-\beta(\gamma-\alpha)F(\alpha,\beta+1,\gamma+1,x)=\gamma(1-x)\frac{dF(\alpha,\beta,\gamma,x)}{dx}\]
it follows that the two equations
\[F(\alpha,\beta,\gamma,x)=0\quad\text{and}\quad F(\alpha,\beta+1,\gamma+1,x)=0\]
have no root in common.

If \(u\) is a root, lying outside \(C1\), of the equation
\[F(\alpha,\beta+1,\gamma+1,x^{-2})=0\]
and \(v\) a root, satisfying the same condition, of the equation
\[F(\alpha,\beta,\gamma,x^{-2})=0\FnM,\]\FnT{Mr. \emph{Thomé} has shown (this Journal, vol. 67, p. 309) that such roots exist at least for certain values of the elements \(\alpha\), \(\beta\), \(\gamma\).}
then it follows from the formulas
\[P_nx+R_nx=R_0xQ_nx\quad\text{and}\quad\frac{P_nx}{R_0x}+S_nx=Q_nx\]
that
\[P_nu=-R_nu\quad\text{and}\quad Q_nv=S_nv.\]
Hence the series
\[\begin{gathered}\sum c_\nu P_\nu u\quad\text{and}\quad\sum c_\nu N(\varphi u)^{-\nu},\\ \sum c_\nu Q_\nu v\quad\text{and}\quad\sum c_\nu N(\varphi v)^{-\nu}\end{gathered}\]
converge and diverge together.

In the same way as in \Go{en-F01-s2}{§ 2} it can be shown that the series \Go{en-q-F01-9-1}{(1.)} \NFolio{F01}{20}\Go{en-q-F01-9-2}{(2.)} \Go{en-q-F01-9-3}{(3.)} and \Go{en-q-F01-9-4}{(4.)} have the same degree of convergence for all points of a region lying entirely inside their region of convergence, and from this the same conclusions can then be drawn as in the section just named.

If one of the points \(v\) lies inside the region of convergence of the series \(\sum c_\nu R_\nu x\), then the series \(\sum c_\nu S_\nu x=\sum c_\nu\frac{R_\nu x}{R_0x}\) remains finite and continuous in the neighborhood of \(v\). Hence at the point \(v\) the former series, if it does not remain finite, can become infinite only of the first order, and for \(x=v\) too it converges to the true value of the analytic function it represents.

Let the ellipse with foci \(+1\) and \(-1\) and semiaxes \(\frac{1}{2}(\varrho+\varrho^{-1})\) and \(\frac{1}{2}(\varrho-\varrho^{-1})\), on which the absolute value of \(\varphi x\) has the constant value \(\varrho\), be denoted by \(C\varrho\). If \(\varrho\) is then the radius of the circle of convergence of the series \(\sum c_\nu x^\nu\), the series \Go{en-q-F01-9-1}{(1.)} and \Go{en-q-F01-9-2}{(2.)} converge, when \(\varrho>1\), inside the ellipse \(C\varrho\), and the series \Go{en-q-F01-9-3}{(3.)} and \Go{en-q-F01-9-4}{(4.)}, when \(\varrho<1\), outside the ellipse \(C\varrho^{-1}\), and no further.

The formulas found in \Go{en-F01-s8}{§ 8} now give the following equations:
\[\begin{array}{lcll}\sum a_\nu P_\nu xR_\nu y&=&\frac{R_0y}{y-x}&\varphi x<\varphi y\\ \sum a_\nu Q_\nu xR_\nu y&=&\frac{1}{y-x}&\varphi x<\varphi y\\ \sum a_\nu R_\nu xR_\nu y&=&\frac{R_0x-R_0y}{y-x}&\varphi x>1,\ \varphi y>1\\ \sum a_\nu\int_x^\infty(R_\nu x)^2dx&=&R_0x&\varphi x>1\\ \sum a_\nu P_\nu uP_\nu x&=&0&\varphi x<\varphi u\text{ and }x=u'\\ \sum a_\nu P_\nu uQ_\nu x&=&\frac{1}{x-u}&\varphi x<\varphi u\text{ and }x=v\\ \sum a_\nu P_\nu uR_\nu x&=&\frac{R_0x}{x-u}&\varphi x>1.\\ \sum a_\nu Q_\nu vP_\nu x&=&\frac{1}{v-x}&\varphi x<\varphi v\text{ and }x=u\\ \sum a_\nu Q_\nu vQ_\nu x&=&0&\varphi x<\varphi v\text{ and }x=v'\\ \sum a_\nu Q_\nu vR_\nu x&=&\frac{1}{x-v}&\varphi x>1\\ \sum a_\nu(P_\nu u)^2&=&-R'_0u&\sum a_\nu P_\nu uP_\nu u'=0\\ \sum a_\nu(Q_\nu v)^2&=&\left(\frac{1}{R_0x(x-v)}\right)_{x=v}&\sum a_\nu Q_\nu vQ_\nu v'=0.\end{array}\]

\NFolio{F01}{21}In these formulas \(u'\) is a value different from \(u\) for which \(R_0x\) vanishes, and \(v'\) one different from \(v\) for which it becomes infinite.

A function can be expanded in a series of the form \(\sum c_\nu R_\nu y\) in only a single way, as is easily seen from the considerations that underlie the method of undetermined coefficients. (Cf. \Go{en-F01-s3}{§ 3}.) If \(fy\) has the character of a rational function outside the ellipse \(C\varrho\), is always finite there and vanishes at infinity, and if \(y\) lies outside \(C\varrho\), and \(x\) runs through the line \(C\varrho'\) \((\varrho<\varrho'<\varphi y)\) in the positive sense, then
\[\begin{gathered}fy=\sum_0^nc_\nu R_\nu y-\frac{1}{2\pi i}\int\frac{Q_nxR_{n+1}y-Q_{n+1}xR_ny}{y-x}fx\,dx,\\ c_\nu=\frac{a_\nu}{2\pi i}\int Q_\nu xfx\,dx\end{gathered}\]
and
\[fy=\sum_0^\infty c_\nu R_\nu y,\]
and this series certainly converges outside \(C\varrho\), and no further either, unless \(fy\) has the character of a rational function beyond \(C\varrho\) and on this line becomes infinite only at a point \(v\), and there of the first order. In this case the region of convergence of the series representing the function cannot be bounded by the curve \(C\varrho\), because the series
\[\frac{1}{y-v}=\sum a_\nu Q_\nu vR_\nu y\]
converges in the whole plane with the exception of the segment \(C1\). (Cf. \Go{en-F01-s3}{§ 3}.)

If assumptions similar to those at the beginning of \Go{en-F01-s4}{§ 4} are made about \(fx\), \(x\) and \(y\), then
\[\begin{gathered}fx=\sum_0^nc_\nu Q_\nu x-\frac{1}{2\pi i}\int\frac{Q_nxR_{n+1}y-Q_{n+1}xR_ny}{y-x}fy\,dy,\\ c_\nu=\frac{a_\nu}{2\pi i}\int fyR_\nu y\,dy\end{gathered}\]
and
\[fx=\sum_0^\infty c_\nu Q_\nu x,\]
and this series converges inside \(C\varrho\) and no further.

Finally, if \(fx\) has the character of an entire function in the ring-shaped piece of the plane bounded by the ellipses \(C\varrho\) and \(C\varrho_0\) \((\varrho>\varrho_0)\), and \(x\) lies in this domain, determine two quantities \(\varrho'\) \NFolio{F01}{22}and \(\varrho'_0\) such that
\[\varrho>\varrho'>\varphi x>\varrho'_0>\varrho_0\]
and none of the points \(v\) lies between \(C\varrho\) and \(C\varrho'\). If \(y\) and \(y_0\) then run through the curves \(C\varrho'\) and \(C\varrho'_0\) in the positive sense, we have
\[fx=\frac{1}{2\pi i}\int\frac{fy\,dy}{y-x}+\frac{1}{2\pi i}\int\frac{fy_0\,dy_0}{x-y_0},\]
consequently
\[fx=\sum_0^\infty c_\nu Q_\nu x+c'_\nu R_\nu x,\]
if we set
\[c_\nu=\frac{a_\nu}{2\pi i}\int fyR_\nu y\,dy\quad\text{and}\quad c'_\nu=\frac{a_\nu}{2\pi i}\int fy_0Q_\nu y_0dy_0.\]
This series diverges outside \(C\varrho\) and does not converge inside \(C\varrho_0\), except in the case mentioned above.

\Head{\SecMark{F01-s10}{§ 10}§ 10.}
To every root \(v\) of the equation \(R_0x=\infty\) lying outside the segment \(C1\) there \emph{belongs} an expansion of zero
\[\sum a_\nu Q_\nu vQ_\nu x=0,\]
which converges inside the ellipse on which \(v\) lies, and no further. The number of points \(v\) that lie outside a given ellipse \(C\varrho\) \((\varrho>1)\) is finite. For since \(R_0x\) can be expanded in the neighborhood of the point at infinity in a convergent series proceeding by descending powers of \(x\), all roots of the equation \(R_0x=\infty\) that satisfy the above condition lie in a finite part of the plane, namely inside the circle of convergence of that series and outside \(C\varrho\). But a function, as Mr. \emph{Weierstrass} has shown\Fn{This Journal, vol. 52, p. 334.}, can become infinite at only a finite number of places in a finite region in whose interior \emph{and on whose boundary} it has everywhere the character of a rational one. Now let
\[S\equiv\sum c_\nu Q_\nu x\]
be any expansion of zero that converges inside the ellipse \(C\varrho\); let \(v_1\), \(v_2\), \(\ldots\) \(v_n\) be the roots of the equation \(R_0x=\infty\) that do not lie inside \(C\varrho\), let \(S_1\), \(S_2\), \(\ldots\) \(S_n\) be the expansions of zero belonging to them, and \(v_{n+1}\), \(v_{n+2}\), \(\ldots\) \NFolio{F01}{23}the remaining roots, which lie in the interior of \(C\varrho\). The series \(\sum c_\nu R_\nu x\), which converges in the whole plane with the exception of the segment \(C1\), defines a function \(Rx\) that has everywhere outside \(C1\) the character of a rational one, and that can become infinite only for the values \(x=v_1\), \(v_2\), \(\ldots\) \(v_n\) and \(v_{n+1}\), \(v_{n+2}\), \(\ldots\), and there of the first order. The series \(\sum c_\nu P_\nu x\) converges inside the ellipse \(C\varrho\), and if \(x\) is restricted to a part of the plane that lies outside \(C1\) and inside \(C\varrho\) and contains none of the points \(v_{n+1}\), \(v_{n+2}\), \(\ldots\), then it follows from the equations
\[P_nx+R_nx=R_0xQ_nx\quad\text{and}\quad\sum c_\nu Q_\nu x=0\]
that not only
\[Rx=\sum c_\nu R_\nu x,\tag{1.}\]
but also\FA{q-F01-10-2}
\[Rx=-\sum c_\nu P_\nu x.\tag{2.}\]
But because \(\sum c_\nu P_\nu x\) represents an analytic function inside \(C\varrho\), and \(Rx\) is defined as an analytic function, equation \Go{en-q-F01-10-2}{(2.)}, which is valid in a part of the interior of \(C\varrho\), must hold for all points of this region. Hence the function \(Rx\) must, first, be finite for \(x=v_{n+1}\), \(v_{n+2}\), \(\ldots\) and, second, have the character of a rational one everywhere inside \(C\varrho\). It therefore has the character of a rational function in the whole infinite plane, and consequently, by a well-known theorem of the theory of functions, it must be a rational function, which, because it can become infinite only at the points \(v_1\), \(v_2\), \(\ldots\) \(v_n\), and there of the first order, and vanishes at infinity, necessarily has the form
\[Rx=\frac{h_1}{x-v_1}+\frac{h_2}{x-v_2}+\cdots+\frac{h_n}{x-v_n}.\]
But since
\[\frac{1}{x-v}=\sum a_\nu Q_\nu vR_\nu x,\]
we find
\[Rx=\sum c_\nu R_\nu x=\sum a_\nu(h_1Q_\nu v_1+\cdots+h_nQ_\nu v_n)R_\nu x.\]
Hence we must have
\[c_\nu=a_\nu(h_1Q_\nu v_1+\cdots+h_nQ_\nu v_n),\]
and consequently the two series
\[S\quad\text{and}\quad h_1S_1+\cdots+h_nS_n\]
agree in their coefficients. It is therefore proved that the system \(S_1\), \(S_2\ldots\) is complete.

Now if these expansions of zero were not independent of one \NFolio{F01}{24}another, if, that is, the constants \(h_1\), \(h_2\), \(\ldots\) could be determined so that all coefficients of the expression \(h_1S_1+\cdots+h_nS_n\) vanished, or so that for all values of \(\nu\)
\[h_1Q_\nu v_1+\cdots+h_nQ_\nu v_n=0,\]
then
\[\sum a_\nu(h_1Q_\nu v_1+\cdots+h_nQ_\nu v_n)R_\nu x=\frac{h_1}{x-v_1}+\cdots+\frac{h_n}{x-v_n}\]
would also have to vanish identically, which is impossible unless \(h_1\), \(h_2\), \(\ldots\) \(h_n\) are all zero. That \(S_1\), \(S_2\), \(\ldots\) \(S_n\) are independent of one another also follows from the fact that the determinant
\[\sum\pm Q_0v_1Q_1v_2\ldots Q_{n-1}v_n\]
is different from zero. For it is equal to the product of the coefficients of the highest powers of the functions \(Q_0x\), \(Q_1x\), \(\ldots\) \(Q_{n-1}x\) and of the differences of the quantities \(v_1\), \(v_2\), \(\ldots\) \(v_n\).

Hence \(S_1\), \(S_2\), \(\ldots\) form a complete system of expansions of zero independent of one another; and since, to represent an arbitrary expansion of zero \(S\), only those among the series \(S_1\), \(S_2\), \(\ldots\) are used that converge in the same region as \(S\) or further, this system is a fundamental system.

Let \(S\) be any expansion of zero that converges inside the ellipse \(C\varrho\) and diverges outside it. Now if none of the points \(v\) lay on the line \(C\varrho\), then, with \(v_1\), \(v_2\), \(\ldots\) \(v_n\) lying outside \(C\varrho\) and \(S_1\), \(S_2\), \(\ldots\) \(S_n\) belonging to them, \(S\) could be brought to the form \(h_1S_1+\cdots+h_nS_n\) and would consequently converge beyond \(C\varrho\). It follows that \emph{only those ellipses bound regions of convergence of expansions of zero that pass through one of the points \(v_1\), \(v_2\), \(\ldots\) \(v_n\).}

Let
\[S'\equiv\sum c_\nu Q_\nu x-c'_\nu R_\nu x\]
be an expansion of zero that converges between the curves \(C\varrho\) and \(C\varrho_0\) \((\varrho>\varrho_0)\). If we set
\[Rx=\sum_0^\infty c_\nu Q_\nu x,\]
then also
\[Rx=\sum_0^\infty c'_\nu R_\nu x.\]
This function consequently has the character of a rational one inside \(C\varrho\) because of the first equation, outside \(C\varrho_0\) because of the second, and therefore in the whole plane because of both. So it must be a rational function that, because of the first equation, is always finite inside \(C\varrho\), that, because of the second, can become infinite \NFolio{F01}{25}only at the points \(v_1\), \(v_2\), \(\ldots\) \(v_n\) not lying inside \(C\varrho\), and there of the first order, and that vanishes for \(x=\infty\). Therefore
\[Rx=\frac{h'_1}{x-v_1}+\cdots+\frac{h'_n}{x-v_n}\]
and
\[\sum c'_\nu R_\nu x=\sum a_\nu(h'_1Q_\nu v_1+\cdots+h'_nQ_\nu v_n)R_\nu x,\]
and so
\[c'_\nu=a_\nu(h'_1Q_\nu v_1+\cdots+h'_nQ_\nu v_n).\]
If, further, \(R_\nu^0v\) is the constant term in the expansion of \(R_\nu x\) in powers of \(x-v\), then
\[\frac{1}{x-v}=\sum a_\nu R_\nu^0vQ_\nu x,\]
and this series converges in the interior of the ellipse on which \(v\) lies. Hence
\[\sum c_\nu Q_\nu x=\sum a_\nu(h'_1R_\nu^0v_1+\cdots+h'_nR_\nu^0v_n)Q_\nu x\]
and consequently
\[c_\nu=a_\nu(h'_1R_\nu^0v_1+\cdots+h'_nR_\nu^0v_n+h_1Q_\nu v_1+\cdots+h_nQ_\nu v_n).\]
So if we set
\[S_\lambda\equiv\sum a_\nu Q_\nu v_\lambda Q_\nu x\quad\text{and}\quad S'_\lambda=\sum a_\nu(R_\nu^0v_\lambda Q_\nu x-Q_\nu v_\lambda R_\nu x),\]
it is clear that the system of expansions of zero \(S_1\), \(S_2\), \(\ldots\), \(S'_1\), \(S'_2\), \(\ldots\) is complete.

But if the constants \(h_1\), \(\ldots\) \(h_n\), \(h'_1\), \(\ldots\) \(h'_n\) are determined so that all coefficients of the expression
\[h_1S_1+\cdots+h_nS_n+h'_1S'_1+\cdots+h'_nS'_n\]
vanish, then the coefficient of \(-a_\nu R_\nu x\) is \(h'_1Q_\nu v_1+\cdots+h'_nQ_\nu v_n=0\), and consequently \(h'_1=0\), \(\ldots\) \(h'_n=0\); hence all coefficients of the series \(h_1S_1+\cdots+h_nS_n\) are equal to zero, and for that reason \(h_1=0\), \(\ldots\) \(h_n=0\). Hence \(S_1\), \(S_2\), \(\ldots\) \(S'_1\), \(S'_2\), \(\ldots\) form a complete system of expansions of zero independent of one another and indeed, for the same reason as above, a fundamental system. Further, we have the theorem: \emph{The regions of convergence of expansions of zero are bounded either by an ellipse that passes through one of the points \(v\), or by such an ellipse and the segment \(C1\).}

I do not go here into the theory of the series
\[\sum c_\nu P_\nu x\quad\text{and}\quad\sum c_\nu S_\nu x,\]
which can be treated by the same methods as that of the series
\[\sum c_\nu Q_\nu x\quad\text{and}\quad\sum c_\nu R_\nu x.\]

\NFolio{F01}{26}\Head{\SecMark{F01-s11}{§ 11}§ 11.}
Having derived the theory of the expansions of zero by special routes in the two examples carried out, I will, in conclusion, mention one more method, which leads to the goal in both cases. For this purpose I first put together briefly the hypotheses on which its application rests, and which are fulfilled in the two examples treated.

1) Let the points at which the absolute value of a certain function \(\varphi x\) has a constant value \(\varrho\) form a closed curve \(C\varrho\), inside which the function is always smaller than \(\varrho\), and outside which it is everywhere greater. If then \(\varrho'>\varrho\), the line \(C\varrho\) is completely enclosed by \(C\varrho'\); for all points at which \(\varphi x\leq\varrho\) also satisfy the condition \(\varphi x<\varrho'\). If for all values of \(x\) the value \(\varphi x\) lies between \(\varrho_1\) and \(\varrho_2\) \((\varrho_1<\varrho_2)\), and if the curves \(C\varrho\) taken together fill the whole plane, then the \emph{minimal domain} \(C\varrho_1\) is not a surface but is composed of lines and points, while \(C\varrho_2\) has no point in the finite plane. Let the series\FA{q-F01-11-1}
\[\sum c_\nu F_\nu x\quad\text{and}\quad\sum c_\nu(\varphi x)^\nu,\tag{1.}\]
\[\FA{q-F01-11-2}\mathopen{}\sum c_\nu G_\nu x\quad\text{and}\quad\sum c_\nu(\varphi x)^{-\nu}\tag{2.}\]
have the same regions of convergence. If, then, \(\varrho\) is the radius of the circle of convergence of the series \(\sum c_\nu z^\nu\), \Go{en-q-F01-11-1}{(1.)} converges inside \(C\varrho\) if \(\varrho\) lies between \(\varrho_1\) and \(\varrho_2\), and \Go{en-q-F01-11-2}{(2.)} converges outside \(C\varrho^{-1}\) if \(\varrho^{-1}\) lies between the same limits. In general the lines \(C\varrho\) form a system of confocal curves, which the equation \(z=\varphi x\) maps to a system of concentric circles about the origin of the \(z\)-plane.

2) For finite values of the index, let the functions \(F_0x\), \(F_1x\), \(\ldots\) have the character of entire functions everywhere in the finite plane, while their behavior at infinity is left undetermined; and let \(G_0x\), \(G_1x\), \(\ldots\) have the character of rational functions outside the minimal domain \(C\varrho_1\) and vanish for \(x=\infty\), while nothing is laid down about their nature in \(C\varrho_1\). Let \(v_1\), \(v_2\), \(\ldots\) be the points for which any of the functions \(G_0x\), \(G_1x\), \(\ldots\) becomes infinite outside \(C\varrho_1\), ordered so that \(\varphi v_1\geq\varphi v_2\geq\ldots\). I assume that only a finite number of the points \(v\) lies outside each finite region \(C\varrho\). At a given point \(v\) the functions \(G_0x\), \(G_1x\), \NFolio{F01}{27}\(\ldots\) can become infinite of different orders, though for finite values of the index only of a finite order. I suppose that there is a maximum \(k\) for the magnitudes of these orders, which I will call the order number of the point \(v\).

From the assumptions about the way the series \Go{en-q-F01-11-1}{(1.)} and \Go{en-q-F01-11-2}{(2.)} converge and about the nature of the functions \(F_nx\) and \(G_nx\) it follows, by the route taken in \Go{en-F01-s2}{§ 2}, that these series have the same degree of convergence for all points of a region lying inside their region of convergence.

3) If \(x\) is different from \(v\) and \(\varphi x<\varphi y\), let\FA{q-F01-11-3}
\[\frac{1}{y-x}=\sum F_\nu xG_\nu y.\tag{3.}\]
But if \(k\) is the order number of \(v\), \(\varkappa\leq k\) and
\[F_\nu^\varkappa v=\frac{1}{1\ldotp2\ldots\varkappa}(D_x^\varkappa F_\nu x)_{x=v},\]
let the series\FA{q-F01-11-4}
\[\frac{1}{(y-v)^\varkappa}=\sum F_\nu^{\varkappa-1}vG_\nu y\tag{4.}\]
be convergent in the whole plane with the exception of the minimal domain, or even with the minimal domain included.

4) Let a given function be expandable in the functions \(G_0x\), \(G_1x\), \(\ldots\) in only a single way.

These assumptions are enough to give a complete foundation for the theory of the expansions of zero of the form of the series \Go{en-q-F01-11-1}{(1.)}.

Let the curve \(C\varrho\) pass through the point \(v\), whose order number is \(k\), let \(x\) lie in the interior of \(C\varrho\), let \(\varrho'\) be chosen so that \(\varrho>\varrho'>\varphi x\), and let \(y\) run through a circle described about \(v\) that lies entirely outside \(C\varrho'\) and encloses no point \(v'\) different from \(v\). If equation \Go{en-q-F01-11-3}{(3.)} is then multiplied by \((y-v)^{\varkappa-1}\) and integrated with respect to \(y\), the result is
\[\sum G_{\nu\varkappa}vF_\nu x=0,\]
where \(G_{\nu\varkappa}v\) is the coefficient of \((y-v)^{-\varkappa}\) in the expansion of \(G_\nu y\) in powers of \(y-v\). This series certainly converges when \(x\) lies inside \(C\varrho\). When \(v=v_\lambda\), I will denote it by \(S_{\lambda\varkappa}\) and call it the \(\varkappa\)\textsuperscript{th} expansion of zero belonging to \(v_\lambda\).

Let \(C\varrho_0\) be a line that encloses all the points \(v\), and let \(v_1\), \(v_2\), \(\ldots\) \(v_n\) be those among these points that do not lie inside a given curve \(C\varrho\) \((\varrho<\varrho_0)\); let \(\varrho'<\varrho\) and be chosen so that no point \(v\) lies either on \(C\varrho'\) or between \(C\varrho\) \NFolio{F01}{28}and \(C\varrho'\). Let the variables \(x_0\) and \(x\) run through the lines \(C\varrho_0\) and \(C\varrho'\) in the positive sense, and \(x_1\), \(x_2\), \(\ldots\) \(x_n\) through circles described about \(v_1\), \(v_2\), \(\ldots\) \(v_n\) with radii so small that each encloses only a single one of the points \(v\). Then it follows from \Go{en-q-F01-11-3}{(3.)} that
\[G_\mu y=\sum\left(\frac{1}{2\pi i}\int F_\nu x_0G_\mu x_0dx_0\right)G_\nu y.\]
But since a function can be expanded in the functions \(G_0y\), \(G_1y\), \(\ldots\) in only a single way, this gives the equation
\[\frac{1}{2\pi i}\int F_\nu x_0G_\mu x_0dx_0=\varepsilon,\]
in which \(\varepsilon\) is equal to 0 or 1 according as \(\nu\) is different from \(\mu\) or not. Now, however,
\[\int F_\nu x_0G_\mu x_0dx_0=\int F_\nu xG_\mu x\,dx+\int F_\nu x_1G_\mu x_1dx_1+\cdots+\int F_\nu x_nG_\mu x_ndx_n.\]
So if \(k_1\), \(k_2\), \(\ldots\) \(k_n\) are the order numbers of \(v_1\), \(v_2\), \(\ldots\) \(v_n\), the equation
\[\begin{gathered}-\frac{1}{2\pi i}\int F_\nu xG_\mu x\,dx=F_\nu^0v_1G_{\mu1}v_1+F_\nu^1v_1G_{\mu2}v_1+\cdots+F_\nu^{k_1-1}v_1G_{\mu k_1}v_1+\cdots\\ +F_\nu^0v_nG_{\mu1}v_n+\cdots+F_\nu^{k_n-1}v_nG_{\mu k_n}v_n-\varepsilon=\sideset{}{'}\sum F_\nu^{\varkappa-1}v_\lambda G_{\mu\varkappa}v_\lambda-\varepsilon\end{gathered}\]
holds. Now if \(S\equiv\sum c_\nu F_\nu x\) is any expansion of zero that converges inside \(C\varrho\), multiplying by \(G_\mu x\) and integrating over \(C\varrho'\) we get
\[\sum c_\nu\sideset{}{'}\sum F_\nu^{\varkappa-1}v_\lambda G_{\mu\varkappa}v_\lambda-c_\mu=0.\]
Since the series \(\sum F_\nu^{\varkappa-1}vG_\nu x\) converges in the whole plane outside the minimal domain \(C\varrho_1\), it follows, if we choose \(\varrho_1<\varrho'_1<\varrho'<\varrho\), that \(\sum F_\nu^{\varkappa-1}v{\varrho'_1}^{-\nu}\) is convergent and therefore \(F_\nu^{\varkappa-1}v<g{\varrho'_1}^\nu\); and \(\sum c_\nu{\varrho'}^\nu\) is convergent, since \(C\varrho\) bounds the region of convergence of the series \(\sum c_\nu F_\nu x\), and therefore \(c_\nu<h{\varrho'}^{-\nu}\). Consequently we have for the series \(\sum c_\nu F_\nu^{\varkappa-1}v<gh\sum{\varrho'_1}^\nu\ldotp{\varrho'}^{-\nu}\), and for that reason it is convergent. So if we set
\[\sum c_\nu F_\nu^{\varkappa-1}v_\lambda=h_{\lambda\varkappa},\]
then \(h_{\lambda\varkappa}\) has a quite definite finite value, and
\[c_\mu=\sideset{}{'}\sum h_{\lambda\varkappa}G_{\mu\varkappa}v_\lambda.\]
Hence the coefficients of the series \(S\) agree with those of the expression
\[\sideset{}{'}\sum h_{\lambda\varkappa}S_{\lambda\varkappa},\]
and the system of expansions of zero belonging to the points \(v\) is complete.

From the series \Go{en-q-F01-11-4}{(4.)}, which converges in the whole plane with the exception of the minimal domain, comparison of coefficients or integration \NFolio{F01}{29}along a closed path gives the equations
\[\begin{array}{ll}\sum F_\nu^{\varkappa-1}vG_{\nu\varkappa}v=1&\\ \sum F_\nu^{\varkappa-1}vG_{\nu\lambda}v=0&(\lambda\gtrless\varkappa)\\ \sum F_\nu^{\varkappa-1}vG_{\nu\lambda}v'=0&(\lambda=1,2,\ldots k'.).\end{array}\]
So if the constants \(h_{\lambda\varkappa}\) are determined so that all coefficients of the series
\[\sideset{}{'}\sum h_{\lambda\varkappa}S_{\lambda\varkappa}\]
vanish, then for all values of \(\mu\) we must have
\[\sideset{}{'}\sum h_{\lambda\varkappa}G_{\mu\varkappa}v_\lambda=0.\]
If we multiply this equation by \(F_\mu^{\varkappa-1}v_\lambda\) and sum over \(\mu\), we get
\[h_{\lambda\varkappa}=0.\]
Consequently the series \(S_{\lambda\varkappa}\) form a complete system of expansions of zero independent of one another, and indeed a fundamental system.

If \(C\varrho\) passes through \(v_\lambda\), it has been shown above that \(S_{\lambda\varkappa}\) certainly converges inside this line. Now if the series still converged beyond \(C\varrho\), it could be expressed linearly by the expansions of zero that belong to the points \(v\) lying outside \(C\varrho\). Since \(v_\lambda\) is not among these, the series \(S_{\lambda\varkappa}\) would depend on a number of expansions of zero, different from it, of the fundamental system we have set up, which is not the case. Hence \(S_{\lambda\varkappa}\) must diverge outside \(C\varrho\). Now since the region of convergence of any expansion of zero whatever must agree with that of some series of a fundamental system, we have the theorem: \emph{Only those curves \(C\varrho\) bound regions of convergence of expansions of zero that pass through one of the points \(v\).}

Further, let \(\sum c_\nu F_\nu x-c'_\nu G_\nu x\) be any expansion of zero that converges between the curves \(C\varrho\) and \(C\varrho_0\) \((\varrho>\varrho_0)\), let \(v_1\), \(v_2\), \(\ldots\) \(v_n\) be the points \(v\) not lying inside \(C\varrho\), and let \(\varrho'<\varrho\), \(>\varrho_0\) and be chosen so that no point \(v\) lies between \(C\varrho\) and \(C\varrho'\). Let \(F_\nu^\varkappa v\) and \(G_\nu^\varkappa v\) denote the coefficients of \((x-v)^\varkappa\) in the expansion of \(F_\nu x\) and \(G_\nu x\) in powers of \(x-v\), and \(G_{\nu\varkappa}v\) the coefficient of \((x-v)^{-\varkappa}\) in that of \(G_\nu x\). If we then multiply the equation
\[\sum c_\nu F_\nu x-c'_\nu G_\nu x=0\]
by \(G_\mu x\) and integrate over \(C\varrho'\), we get
\[c_\mu-\sum c_\nu\sideset{}{'}\sum F_\nu^{\varkappa-1}v_\lambda G_{\mu\varkappa}v_\lambda-\sum c'_\nu\sideset{}{'}\sum G_\nu^{\varkappa-1}v_\lambda G_{\mu\varkappa}v_\lambda-\sum c'_\nu\sideset{}{'}\sum G_{\nu\varkappa}v_\lambda G_\mu^{\varkappa-1}v_\lambda=0.\]
\NFolio{F01}{30}So if we set
\[\sum c_\nu F_\nu^{\varkappa-1}v_\lambda+c'_\nu G_\nu^{\varkappa-1}v_\lambda=h_{\lambda\varkappa}\quad\text{and}\quad\sum c'_\nu G_{\nu\varkappa}v_\lambda=h'_{\lambda\varkappa},\]
then
\[c_\mu=\sideset{}{'}\sum h_{\lambda\varkappa}G_{\mu\varkappa}v_\lambda+h'_{\lambda\varkappa}G_\mu^{\varkappa-1}v_\lambda\]
and
\[\sum c_\nu F_\nu x=\sideset{}{'}\sum h'_{\lambda\varkappa}G_\nu^{\varkappa-1}v_\lambda F_\nu x=\sideset{}{'}\sum\frac{h'_{\lambda\varkappa}}{(x-v_\lambda)^\varkappa}.\]
But since a function can be expanded in the functions \(G_0x\), \(G_1x\), \(\ldots\) in only a single way, from
\[\sum c'_\nu G_\nu x=\sideset{}{'}\sum\frac{h'_{\lambda\varkappa}}{(x-v_\lambda)^\varkappa}=\sideset{}{'}\sum h'_{\lambda\varkappa}\sum F_\nu^{\varkappa-1}v_\lambda G_\nu x\]
follows the equation
\[c'_\nu=\sideset{}{'}\sum h'_{\lambda\varkappa}F_\nu^{\varkappa-1}v_\lambda.\]
So if we set
\[S_{\lambda\varkappa}\equiv\sum G_{\nu\varkappa}v_\lambda F_\nu x\quad\text{and}\quad S'_{\lambda\varkappa}\equiv\sum G_\nu^{\varkappa-1}v_\lambda F_\nu x-F_\nu^{\varkappa-1}v_\lambda G_\nu x,\]
these series form a complete system of expansions of zero independent of one another, and indeed a fundamental system. At the same time we see that \(C\varrho\) must pass through one of the points \(v\), and that \(C\varrho_0\), unless \(c'_0\), \(c'_1\), \(\ldots\) all vanish, must be the minimal domain.

Berlin, October 1870.

\UnitStart{F02}{1}{1872. Algebraic Solvability of Equations}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 74 (1872), pp.~254–272}
\NFolio{F02}{254}\ChapTitle{On the Algebraic Solvability of Equations Whose Coefficients Are Rational Functions of One Variable}
\Center{(By Mr. \emph{G. Frobenius}.)}
\ShortRule
Much of the work on the solvability of algebraic equations by radicals is concerned not so much with finding the values of the individual roots as with finding the relations between them. This includes all arguments that rest on the concept of irreducibility and the theory of substitutions, but excludes those that make use of the method of solving equations by means of \emph{Lagrange}'s resolvent. The algebraic investigations just described bear a strong resemblance to arguments in analysis in which quantities are not thought of as existing independently of their position. This observation suggests that, in the special case where the coefficients of the equation are rational functions of one variable, that abstract theory might become easier to grasp and to visualize if it were clothed in the geometric garb so convenient in analysis. The following lines are devoted to carrying out this idea, which I was led to by considering linear differential equations that can be integrated by algebraic functions. They bring no new results, but seek only to shed light on a familiar theory from a new angle.

The more exclusively we attend in these investigations to the relations of position among the quantities under consideration, the fewer tools we need to reach our goal. An example of how far we can dispense with metric relations, and how little preparation we can get by with, is given in \Go{en-F02-s1}{§ 1}, where we go straight to establishing the relation discovered \NFolio{F02}{255}by \emph{Galois} among the roots of solvable equations of prime degree. The following sections do little more than break down the method used in the first into its separate steps and translate the geometric expressions used there into the language of algebra. The latter task in particular requires a knowledge of the lemmas from analysis developed in \Go{en-F02-s3}{§ 3}.

\Head{\SecMark{F02-s1}{§ 1}§ 1.}
By an algebraic function \(y\) expressible by radicals, with an unrestricted variable \(x\) whose values we picture as points of an unbounded plane, we mean a quantity formed from the variable and several constants by finitely many operations of addition, subtraction, multiplication, division, and extraction of roots with prime indices. Points where the function becomes infinite, or where two of its values that are in general distinct become equal, will be called \emph{singular} points and excluded once and for all from the domain of the variable. If for a particular value \(a\) of \(x\) we make an arbitrary choice of values for the roots that must be extracted to compute \(y\), and if we further require the function to vary continuously with the variable, then at each point of the plane the function, together with all the roots in its expression, has a value uniquely determined once the path by which the variable reaches that point from the starting point \(a\) is given. Thus if \(x\) describes a closed path from \(a\), the initial value \(y_0\) of \(y\) passes into another, quite definite value of the function. The number of values that \(y\) can thus take for \(x=a\) is also finite, since all the roots that enter the expression for \(y\) have only finitely many values. But between these different values there are certain relations that in a particular case can be summed up as follows:

\emph{If the number of values that an algebraic function of one variable expressible by radicals takes at a} \NFolio{F02}{256}\emph{nonsingular point as the variable, starting from that point, describes all possible closed paths that pass through no singular point is a prime number, then on every path on which two of these values do not change, all the others also remain unchanged.}

We arrange the roots that occur in the expression for \(y\), whose indices we may assume to be prime numbers, as follows. We put first, in any order, those extracted from rational functions of \(x\), then, again in an arbitrary order, those whose radicands are rational functions of the variable and of one or more roots extracted from rational functions of \(x\), and so on. We then restrict the motion of the point \(x\) by letting it describe, from \(a\), only those closed paths on which none of these roots changes, up to and including a certain \(R=S^{\frac{1}{p}}\). In this expression \(p\) is a prime number and \(S\) is a rational function of \(x\) and some of the roots preceding \(R\). There are then two possibilities: the initial value \(y_0\) can either still pass into all the values it could reach when the variable moved freely, or pass into only a certain number of them. If \(R\) comes last in the sequence just described, the function returns to its initial value on every closed path. So if we stop in turn at the first, second, third root, and so on, the second case must occur sooner or later. If \(R\) is the root at which this first happens, we allow the variable for the time being only those closed paths starting at \(a\) on which the roots preceding \(R\) do not change. Despite the restriction this imposes on the variable, the function can still pass from the value \(y_0\) into any other value it has at \(a\). There is, however, a value \(y_1\) that \(y\) can no longer reach at the point \(a\) unless \(R\) changes along the path that takes it there. Since \(R^p\) returns to its initial value, \(R\) then passes into \(\varrho R\), where \(\varrho\) is a primitive \(p\)\textsuperscript{th} root of unity. We denote by \(A\) a particular path on which \(y_0\) passes into \(y_1\) and \(R\) into \(\varrho R\).

\NFolio{F02}{257}If, on an arbitrary path \(B\) on which \(y_0\) remains unchanged, \(R\) passes into \(\sigma R\), then, unless \(\sigma=1\), we must have \(\varrho=\sigma^\beta\). Now let \(x\) traverse the path \(B\) in reverse \(\beta\) times and then traverse the path \(A\). On the resulting path, which we will denote in a readily understood notation by \(B^{-\beta}A\), \(R\) does not change, while \(y\) goes from \(y_0\) to \(y_1\). But since \(R\) cannot pass into itself and \(y_0\) into \(y_1\) on the same path, we must have \(\sigma=1\); that is, \(R\) also remains unchanged on a path on which \(y_0\) does not change.

As we describe all the paths on which \(R\) does not change, let the values into which \(y_0\) passes be
\[y_0,\ y_{01},\ \cdots\ y_{0\,q-1}.\]
If these pass along the path \(A^\alpha\) into
\[y_\alpha,\ y_{\alpha1},\ \cdots\ y_{\alpha\,q-1},\]
then the quantities \(y_{\alpha\beta}\), as \(\alpha\) runs from \(0\) to \(p-1\) and \(\beta\) from \(0\) to \(q-1\), give all the values that \(y\) can take at \(a\). For if \(B\) is any of the paths allowed to the point \(x\), and if \(R\) passes into \(\varrho^\alpha R(\alpha<p)\) along it, then on the path \(BA^{-\alpha}\), since \(R\) remains unchanged on it, \(y_0\) passes into \(y_{0\beta}(\beta<q)\), and hence passes into \(y_{\alpha\beta}\) on \(B\). Moreover, the values just listed are all distinct. For if \(y_{\alpha\beta}=y_{\gamma\delta}\), and if \(B_\beta\) and \(B_\delta\) are particular paths taking \(y_0\) to \(y_{0\beta}\) and \(y_{0\delta}\) while taking \(R\) back to itself, then \(y_0\), and hence also \(R\), remains unchanged on the path \(B_\beta A^\alpha A^{-\gamma}B_\delta^{-1}\). Since \(R\) consequently does not change on the path \(A^{\alpha-\gamma}\), we have \(\alpha=\gamma\). But if we let the variable traverse the path \(A^{-\alpha}\) with \(y\) starting at the value \(y_{\alpha\beta}=y_{\alpha\delta}\), then we arrive at the uniquely determined final value \(y_{0\beta}=y_{0\delta}\), and this equality gives \(\beta=\delta\). So the number of values that \(y\) can take at the point \(a\) is \(pq\). If we assume it is a prime number, we must have \(q=1\), and \(y_0\) must also remain unchanged on any path on which \(R\) does not change.

If \(B\) is a path on which \(y_0\), and hence \(R\) as well, does not change, then \(R\), and hence also \(y_0\), returns to its initial value along \(A^\alpha BA^{-\alpha}\), so \(y_\alpha\) does not change along \(B\). We thus reach the conclusion that on a path on which \(y_0\) and the quantities preceding \(R\) return to the values they started with, the other \(p-1\) values of the function \(y\) must also remain unchanged.

\NFolio{F02}{258}We now gradually lift the restrictions we placed on the motion of the point \(x\). If \(Q\) is the root that immediately precedes \(R\) in the sequence described above, let \(B\) be a path on which the quantities preceding \(Q\) do not change. If on this path \(y_0\) passes into \(y_\beta\) and \(y_1\) into \(y_{\alpha+\beta}\), then on the path
\[BA^\alpha B^{-1}A^{-1}=C\]
neither \(y_0\) nor the quantities preceding \(R\) change, and so \(y_1\), \(y_2\), \(\ldots\) \(y_{p-1}\) also remain unchanged. Consequently, on the path
\[A^{-1}C^{-1}BA^\alpha=B\]
\(y_2\) passes into \(y_{2\alpha+\beta}\), hence \(y_3\) into \(y_{3\alpha+\beta}\), and in general \(y_\lambda\) into \(y_{\alpha\lambda+\beta}\), where the indices are to be taken modulo \(p\).

If \(P\) is the root immediately preceding \(Q\), let \(B\) now be a path on which the quantities preceding \(P\) do not change. If on this path \(y_0\) passes into \(y_\beta\) and \(y_1\) into \(y_{\alpha+\beta}\), then on the path
\[BA^\alpha B^{-1}A^{-1}=C\]
neither \(y_0\) nor the quantities preceding \(Q\) change. If \(y_1\) did change on it, passing into \(y_\gamma\) with index \(\gamma>1\), then by what we have just proved \(y_\lambda\) would pass into \(y_{\gamma\lambda}\). There would then be a number \(\mu\) satisfying the congruence
\[\gamma\mu+1\equiv\mu\;\mathrm{mod}\;p,\]
and if \(y_\mu\) passed into \(y_\nu\) on the path \(B\), then \(y_\nu\) would remain unchanged on the path
\[B^{-1}CAB=A^\alpha,\]
although it must pass into \(y_{\nu+\alpha}\). Thus on the path \(C\), \(y_1\) returns to its initial value, and hence so do \(y_2\), \(y_3\), \(\ldots\) \(y_{p-1}\). From this we conclude, as before, that \(y_\lambda\) passes into \(y_{\alpha\lambda+\beta}\) on the path \(B\).

Continuing in this way, we find that the result just obtained holds even when no restriction at all is placed on the choice of the path \(B\). If, then, \(y_0\) and \(y_1\) remain unchanged on any path, so that \(\beta=0\) and \(\alpha=1\), \(y_2\), \(y_3\), \(\ldots\) \(y_{p-1}\) do not change along it either.

\NFolio{F02}{259}\Head{\SecMark{F02-s2}{§ 2}§ 2.}
By a fundamental theorem of algebra, every rational symmetric function of the roots of an algebraic equation can be written as a rational function of the coefficients of the equation. But for a rational function of the roots of an equation to be expressible rationally in terms of the known quantities, it need not always be symmetric, that is, left unchanged by every substitution of the roots. It is enough, as \emph{Galois} observed, that it be left unchanged by every substitution in a certain system of conjugate substitutions, which has therefore also been called the conjugate system belonging to the equation. This condition is not only sufficient but also necessary. The order of the conjugate system so defined can be reduced by including some irrational quantities among the known ones or, as \emph{Galois} puts it, by adjoining them to the equation. We will develop the properties of this conjugate system, which plays so large a part in the theory of equations solvable by radicals, for the case in which the coefficients of the equation are rational functions of one variable. We will, however, start from a definition other than the one just mentioned.

If \(f(x,y)\) is a polynomial in \(x\) and \(y\) which, viewed as a function of the latter variable, has no square divisor and is of the \(n\)\textsuperscript{th} degree, we call the values of \(x\) for which two roots \(y\) of the equation \(f(x,y)=0\) coincide, or one is infinite, the \emph{singular} points of the algebraic function \(y\) of \(x\) defined by this equation. By the \emph{neighborhood} of a given singular or nonsingular point we mean the disk bounded by the circle that passes through the singular point nearest to the given point. If \(a\) is an arbitrary nonsingular point, then the \(n\) values of \(y\) corresponding to a point \(x\) in the neighborhood of \(a\) can be represented by \(n\) series in integer powers of \(x-a\) that converge in this neighborhood. Following Mr. \emph{Weierstrass}, we call such a series an \emph{element} of the algebraic function \(y\). Now if \(x\) describes a closed path from \(a\) that passes through no singular \NFolio{F02}{260}point, then one of those \(n\) function elements, since it cannot cease to satisfy the given equation, can only pass into another of them if it changes at all. But two distinct roots cannot pass into the same third root. For otherwise that root would pass into each of the first two on the reverse path. Such indeterminacy could occur only in the case we have ruled out, where the path described by the variable passes through a singular point. Thus when \(x\) describes a closed path from \(a\), the roots of the equation under consideration undergo a definite substitution. If we then imagine \(x\) describing all possible closed paths from \(a\) in turn, we find a certain number of substitutions of these roots. If \(S\) and \(T\) are two of them, and \(A\) and \(B\) are the paths that give them, then \(TS\) is also among them, since the path \(AB\) gives it. These substitutions therefore form a conjugate system which, as one readily sees, is entirely independent of the choice of the starting point \(a\) and which we call \emph{the conjugate system of the equation \(f(x,y)=0\)}.

Let \(z\), \(z'\), \(\ldots\) be elements of algebraic functions of \(x\) for which \(a\) is not a singular point, so that we can think of them as represented by series in integer powers of \(x-a\). If we let \(x\) describe, from \(a\), all the closed paths on which these function elements do not change, then the roots of the given equation undergo a certain number of substitutions, all of which are in its conjugate system. If \(S\) and \(T\) are two of these substitutions, given by the paths \(A\) and \(B\), then \(TS\) is also among them, since it is given by the path \(AB\), on which those series do not change. These substitutions therefore form a conjugate system, which we call the conjugate system of the equation \(f(x,y)=0\) when the function elements \(z\), \(z'\), \(\ldots\) are \emph{adjoined} to it. Before we can investigate the properties of the conjugate system of an equation to which several algebraic functions have been adjoined, we must develop two lemmas from analysis, which are familiar theorems of the theory of functions when the number of adjoined function elements is reduced to zero.

\NFolio{F02}{261}\Head{\SecMark{F02-s3}{§ 3}§ 3.}
I. \emph{If \(y\), \(z\), \(z'\), \(\ldots\) are elements of algebraic functions of \(x\), defined and single-valued in the neighborhood of a point \(a\) that is singular for none of these functions, and if \(y\) remains unchanged when \(x\), starting at \(a\), traverses all possible closed paths that pass through no singular point and on which \(z\), \(z'\), \(\ldots\) do not change, then \(y\) can be expressed rationally in terms of \(x\), \(z\), \(z'\), \(\ldots\).}

II. \emph{If \(z\), \(z'\), \(\ldots\) are elements of algebraic functions of \(x\) determined as single-valued functions in the neighborhood of a nonsingular point \(a\), and if \(f(x,y)\) is an indecomposable polynomial in \(y\) whose coefficients are rational functions of \(x\), \(z\), \(z'\), \(\ldots\), then there are closed paths starting at \(a\) on which \(z\), \(z'\), \(\ldots\) remain unchanged and along which a root of the equation \(f(x,y)=0\) defined and single-valued in the neighborhood of \(a\) can pass into any other root of the same equation defined and single-valued there.}

We first assume that only one function element \(z\) is given. Let it satisfy an irreducible equation of the \(m\)\textsuperscript{th} degree, \(\varphi(x,z)=0\), whose other roots in the neighborhood of \(a\) are represented by the function elements
\[z_1,\ z_2,\ \ldots\ z_{m-1}.\]
Since the equation \(\varphi(x,z)=0\) is irreducible, a theorem first stated and proved by \emph{Puiseux} gives \(m-1\) paths
\[A_1,\ A_2,\ \ldots\ A_{m-1},\]
on which \(z\) passes into the other roots. On those paths, let \(y\) pass into
\[y_1,\ y_2,\ \cdots\ y_{m-1},\]
where \(y_\alpha\) need not be distinct from \(y_\beta\). If \(x\) describes an arbitrary closed path \(A\) starting at \(a\), and \(z_\alpha\) reaches the value \(z_\beta\) on it, then \(z\), and hence by hypothesis also \(y\), does not change on the path \(A_\alpha AA_\beta^{-1}=B\). Thus on the path \(A=A_\alpha^{-1}BA_\beta\), \(y_\alpha\) passes into \(y_\beta\), and therefore \(z_\alpha^\lambda y_\alpha\) into \(z_\beta^\lambda y_\beta\). So when \(x\) traverses the path \(A\), the quantities
\[z^\lambda y,\ z_1^\lambda y_1,\ \ldots\ z_{m-1}^\lambda y_{m-1}\]
are permuted in the same way as
\[z,\ z_1,\ \ldots\ z_{m-1}.\]
\NFolio{F02}{262}Since, then, the algebraic function
\[z^\lambda y+z_1^\lambda y_1+\cdots+z_{m-1}^\lambda y_{m-1}=t_\lambda\]
does not change on any of the closed paths starting at \(a\), it must be a rational function of \(x\). If in the \(m\) equations obtained from the last one by giving \(\lambda\) the values from \(0\) to \(m-1\) we interchange \(z_\alpha\) and \(z_\beta\), then only the values for \(y_\alpha\) and \(y_\beta\) that we can compute from them are interchanged, while the value they give for \(y\) remains unchanged. Thus \(y\) is a symmetric function of
\[z_1,\ z_2,\ \cdots\ z_{m-1},\]
the roots of the equation
\[\frac{\varphi(x,s)}{s-z}=0,\]
and can therefore be expressed rationally in terms of \(x\) and \(z\).

To prove the second theorem now for the case in which only one function element is adjoined, suppose that
\[y_1,\ y_2,\ \cdots\ y_{n-1}\]
are the roots of the equation \(f(x,y)=0\) into which its root \(y\) can pass without \(z\) changing, and that
\[A_1,\ A_2,\ \ldots\ A_{n-1}\]
are particular paths on which \(y\) passes into those roots under the stated condition. If \(A\) is any path on which \(z\) does not change, then \(A_\alpha A\) is also such a path. So on it \(y\) passes into one of the roots
\[y,\ y_1,\ \cdots\ y_{n-1},\]
say \(y_\beta\), and hence \(y_\alpha\) reaches the value \(y_\beta\) on the path \(A\). Since, moreover, no two roots can pass into the same third root on this path, those \(n\) roots undergo a definite substitution on it. Thus a symmetric function of them also remains unchanged on every path on which \(z\) does not change, and is therefore a rational function of \(x\) and \(z\). Hence they satisfy an equation of the \(n\)\textsuperscript{th} degree whose coefficients can be expressed rationally in terms of \(x\) and \(z\). But since by hypothesis \(f(x,y)\) has no divisor whose coefficients are rational functions of \(x\) and \(z\), the equation \(f(x,y)=0\) must be of the \(n\)\textsuperscript{th} degree, and so \(y\) must be able to pass into any other root of it without \(z\) changing.

\NFolio{F02}{263}Now suppose that a function element \(z'\) has already been adjoined to the equation for \(y\) and that a new one, \(z\), is adjoined to it, a root of an irreducible equation of the \(m\)\textsuperscript{th} degree \(\varphi(x,\penalty300 z',\penalty300 z)=0\). Using the theorem just proved, that there are paths on which \(z\) passes into every other root of this equation without \(z'\) changing, we find as before that
\[yz^\lambda+y_1z_1^\lambda+\cdots+y_{m-1}z_{m-1}^\lambda=t_\lambda\]
remains unchanged on all closed paths on which \(z'\) does not change, and is thus a rational function of \(x\) and \(z'\). From this it again follows readily that \(y\) can be expressed rationally in terms of \(x\), \(z\), and \(z'\). With this theorem we then prove the second theorem for the case in which two function elements are adjoined, and with the help of that theorem we prove the first for the case in which three are adjoined, and so on.

\Head{\SecMark{F02-s4}{§ 4}§ 4.}
If the substitutions of a conjugate system allow an element to be put in the place of any other, we call the system \emph{transitive}, following \emph{Cauchy}, and in the opposite case \emph{intransitive}. If the substitutions allow \(\mu\) specified elements to be put in the places of any \(\mu\) others, we call the system \(\mu\)-\emph{fold transitive}. With these terms, the second theorem of the preceding section can also be stated as follows:

I. \emph{The conjugate system of an irreducible equation is transitive.}

But if the equation \(f(x,y)=0\) is reducible and \(g(x,y)\) is an irreducible divisor of its left-hand side, a root of the equation \(g(x,y)=0\) cannot cease to satisfy that equation along paths on which the adjoined irrational quantities do not change, and can therefore pass only into another root of the same equation. For by a theorem of the theory of functions, several function elements defined in the neighborhood of a given point and related by an algebraic equation must still satisfy it when the variable traverses any path that passes through no point where one of those function elements ceases to admit an expansion in positive integer powers of the increments of the variable. So if \(f(x,y)\) has no square divisor, a root \NFolio{F02}{264}of the equation \(g(x,y)=0\) cannot pass into a root of the equation \(\frac{f(x,y)}{g(x,y)}=0\), and hence the conjugate system of a reducible equation that does not have two equal roots for every value of the variable is intransitive. Thus the preceding theorem has the following converse:

II. \emph{If the conjugate system of an equation whose left-hand side has no square divisor is transitive, then the equation is irreducible.}

By a theorem of \emph{Cauchy}, the order \(m\) of a \(\mu\)-fold transitive system of conjugate substitutions of \(n\) elements is a multiple of \(n(n-1)\ldots(n-\mu+1)\), and the order of the conjugate system formed by those substitutions of that system that do not move \(\mu\) specified elements is \(\frac{m}{n(n-1)\ldots(n-\mu+1)}\). From this follows the theorem:

III. \emph{The order of the conjugate system of an irreducible equation is a multiple of its degree, and is divided by its degree when one of its roots is adjoined to the equation.}

A further consequence of \emph{Cauchy}'s theorem on the numbers that can occur as the order of an intransitive system is:

IV. \emph{The order of the conjugate system of a reducible equation with no square divisor is divisible by the orders of the conjugate systems of its irreducible divisors and divides the product of those orders.}

The following theorem, which is easy to prove, generalizes the first three theorems of this section:

V. \emph{If the first \(\lambda+1(\lambda=0,\penalty300 1,\penalty300 \ldots\mu-1)\) of \(\mu\) roots of an equation of the \(n\)\textsuperscript{th} degree satisfy no equation in which the degree in the \((\lambda+1)\)\textsuperscript{st} root is lower than the \((n-\lambda)\)\textsuperscript{th}, then the conjugate system of the equation is \(\mu\)-fold transitive, and its order is a multiple of \(n(n-1)\ldots(n-\mu+1)\) and is divided by \(n(n-1)\ldots(n-\mu+1)\) when those \(\mu\) roots are adjoined to the equation. If, further, those \(\mu\) roots and a \((\mu+1)\)\textsuperscript{st} satisfy an equation of lower than the \((n-\mu)\)\textsuperscript{th} degree in the latter root, then the system is exactly \(\mu\)-fold transitive.}

Finally, this series of theorems closes with the following:

VI. \emph{For the conjugate system of an equation of the \(n\)\textsuperscript{th} degree \NFolio{F02}{265}to be of} \emph{order \(1\ldotp2\ldots n\), it is necessary and sufficient that a particular root cannot be expressed rationally in terms of fewer than \(n-1\) others.}

\Head{\SecMark{F02-s5}{§ 5}§ 5.}
Let several elements of algebraic functions, \(z'\), \(z''\), \(\ldots\), be adjoined to the equation of the \(n\)\textsuperscript{th} degree \(f(x,y)=0\), which we assume has no square divisor. These elements are defined and single-valued in the neighborhood of a point \(a\), which we choose so that it is not singular for any of the algebraic functions that occur in the course of the investigation. In what follows, then, the variable \(x\) may traverse only closed paths starting at \(a\) that pass through no singular point and on which the irrational quantities already adjoined to the equation do not change. Let \(\varphi(x,z)=0\) be an irreducible equation of the \(m\)\textsuperscript{th} degree whose coefficients are rational functions of \(x\), \(z'\), \(z''\), \(\ldots\), and let \(z_0\) be a function element that satisfies this equation and is defined and single-valued in the neighborhood of \(a\). If we now also adjoin the irrational quantity \(z_0\) to the equation \(f(x,y)=0\), let \(\Gamma\) be its new conjugate system.

As the point \(x\) traverses all the paths allowed to it on which the roots of the equation \(f(x,y)=0\) all remain unchanged, \(z_0\) passes into a certain number of other roots of the equation \(\varphi(x,z)=0\), which we denote by
\[z_0,\ z_{01},\ \cdots\ z_{0q-1}.\tag{\(Z_0\)}\]
Let \(B_\beta\) be a particular path on which \(z_0\) passes into \(z_{0\beta}\) without the roots of the equation \(f(x,y)=0\) changing. If the group \(Z_0\) does not contain all the roots, let \(z_1\) be one of the remaining roots. Since the equation \(\varphi(x,z)=0\) is irreducible, there is a path \(A_1\) on which \(z_0\) passes into \(z_1\). Along it, let the roots of the group \(Z_0\) pass into
\[z_1,\ z_{11},\ \cdots\ z_{1q-1}.\tag{\(Z_1\)}\]
Continuing in this way, we arrange the roots of the equation \(\varphi(x,z)=0\) in \(p\) \NFolio{F02}{266}groups:
\[\begin{array}{lllll}z_0,&z_{01},&\ldots&z_{0q-1},&(Z_0)\\ z_1,&z_{11},&\ldots&z_{1q-1},&(Z_1)\\ \dots&\dots&\dots&\dots&\dots\\ z_{p-1},&z_{p-11},&\ldots&z_{p-1q-1}.&(Z_{p-1}).\end{array}\]
Here we assume that the first root \(z_\alpha\) of the group \(Z_\alpha\) does not belong to any of the preceding groups and that the group \(Z_\alpha\) is obtained from \(Z_0\) by letting \(x\) traverse a particular path \(A_\alpha\).

Now suppose the equality \(z_{\alpha\beta}=z_{\gamma\delta}\) holds, where we may assume that \(\alpha\) is not less than \(\gamma\). Then \(z_0\) remains unchanged on the path \(B_\beta A_\alpha A_\gamma^{-1}B_\delta^{-1}\), and the roots of the equation \(f(x,y)=0\) therefore undergo on it a substitution \(T\) of the conjugate system \(\Gamma\). But since these roots do not change on the paths \(B_\beta\) and \(B_\delta\), they must undergo the substitution \(T\) on the path \(A_\alpha A_\gamma^{-1}\). Now there is a path \(B\) on which the substitution \(T\) occurs without \(z_0\) changing. Since the roots of the equation \(f(x,y)=0\) then do not change on the path \(B^{-1}A_\alpha A_\gamma^{-1}\), \(z_0\) passes on it into a root \(z_{0\lambda}\) of the group \(Z_0\), and consequently into \(z_{\gamma\lambda}\) on the path \(B^{-1}A_\alpha\); hence \(z_\alpha=z_{\gamma\lambda}\). Now \(\alpha\) is not less than \(\gamma\), and if \(\alpha\) is greater than \(\gamma\), then \(z_\alpha\) is not in the group \(Z_\gamma\). So \(\alpha=\gamma\) and \(z_{\alpha\beta}=z_{\alpha\delta}\). But since two distinct roots, \(z_{0\beta}\) and \(z_{0\delta}\), cannot pass on the path \(A_\alpha\) into the same third root \(z_{\alpha\beta}=z_{\alpha\delta}\), we must have \(\beta=\delta\). Thus in these \(p\) groups of \(q\) function elements each, no root of the equation of the \(m\)\textsuperscript{th} degree \(\varphi(x,z)=0\) occurs more than once, and therefore \(m=pq\).

If \(B\) is a particular path on which \(z_0\) passes into \(z'_0\) without the roots of the equation \(f(x,y)=0\) undergoing a substitution, and \(A\) is any path on which \(z_0\) remains unchanged, then \(z'_0\) does not change on the path \(B^{-1}AB\). But on this path the same substitution of the \(y\)'s occurs as on \(A\). If, on the other hand, \(A'\) is any path on which \(z'_0\) does not change, then \(BA'B^{-1}\) is a path on which \(z_0\) remains unchanged and the same substitution of the \(y\)'s occurs as on \(A'\). Thus the same conjugate system \(\Gamma\) belongs to the equation \(f(x,y)=0\) whichever root of the group \(Z_0\) is adjoined to it.

If \(A\) is a path on which \(z_{\alpha\beta}\) does not change, then \(z_{0\beta}\) remains unchanged on the path \(A_\alpha AA_\alpha^{-1}=B\), and the \(y\)'s therefore undergo a substitution \(T\) of the system \(\Gamma\) on it. So if \(S_\alpha\) is the substitution \NFolio{F02}{267}given by the path \(A_\alpha\), then the \(y\)'s undergo the substitution \(S_\alpha TS_\alpha^{-1}\) on the path \(A=A_\alpha^{-1}BA_\alpha\). Now all substitutions of this form make up a conjugate system \(\Gamma_\alpha\) similar to \(\Gamma\) and entirely independent of the value of \(\beta\). We can state the result of these considerations as follows:

I. \emph{The roots of the equation \(\varphi(x,z)=0\) break up into \(p\) groups of \(q\) roots each. The conjugate system that belongs to the equation \(f(x,y)=0\) when a root of the irreducible auxiliary equation is adjoined to it is the same for all roots of a group. The \(p\) conjugate systems obtained by adjoining a root from each group separately are similar to one another.}

This theorem is the first in a series of four theorems. To bring out their connection more clearly, we state it once more in a different form:

II. \emph{If \(x\) traverses all the paths on which a root of the group \(Z_\alpha\) remains unchanged, the roots of the equation \(f(x,y)=0\) undergo all the substitutions of the conjugate system \(\Gamma_\alpha\) and no others.}

This leads first to the theorem:

III. \emph{If \(x\) traverses all the paths on which the roots of the equation \(f(x,y)=0\) do not change, then a root of the group \(Z_\alpha\) passes into every other root of the same group, but into none in any other group.}

If \(B\) is a particular path on which \(z_0\) passes into the root \(z'_0\) of the group \(Z_0\) without the \(y\)'s undergoing a substitution, and \(A\) is any path on which the \(y\)'s do not change, then they also remain unchanged along the path \(BA\), so \(z_0\) passes on it into a root \(z''_0\) of the group \(Z_0\). Thus \(z'_0\) must pass into \(z''_0\) on the path \(A\). Since, then, along a path on which the \(y\)'s do not undergo a substitution, a root of the group \(Z_0\) can pass only into another of the same group, \(z_{0\beta}\) must pass into \(z_{0\gamma}\) on the path \(A_\alpha BA_\alpha^{-1}\), and hence \(z_{\alpha\beta}\) must pass into \(z_{\alpha\gamma}\) on \(B\). Moreover, if \(z_{\alpha\beta}\) and \(z_{\alpha\gamma}\) are any two roots of the group \(Z_\alpha\), then on the path \(A_\alpha^{-1}B_\beta^{-1}B_\gamma A_\alpha\), along which the \(y\)'s do not change, \(z_{\alpha\beta}\) passes into \(z_{\alpha\gamma}\).

IV. \emph{If \(x\) traverses all the paths on which the roots of the group \(Z_\alpha\) pass into one another, the roots of the equation \(f(x,y)=0\) undergo all the substitutions of the conjugate system \(\Gamma_\alpha\) and no others.}

\NFolio{F02}{268}If \(A\) is any path on which a root of the group \(Z_\alpha\) passes into any other root of that group, there is a path \(B\) on which the same thing happens without the \(y\)'s changing. Then that root remains unchanged on the path \(AB^{-1}\), so the \(y\)'s undergo a substitution of the system \(\Gamma_\alpha\) on it, and hence on \(A\) as well.

V. \emph{If \(x\) traverses all the paths on which the roots of the equation \(f(x,y)=0\) undergo a substitution of the conjugate system \(\Gamma_\alpha\), a root of the group \(Z_\alpha\) passes into every other root of the same group, but into none in another group.}

If \(A\) is any path that gives a substitution of the system \(\Gamma_\alpha\), there is a path \(B\) that gives the same substitution without \(z_{\alpha\beta}\) changing. Then the \(y\)'s remain unchanged on the path \(B^{-1}A\), so \(z_{\alpha\beta}\) passes into another root of the group \(Z_\alpha\) on that path, and hence on \(A\) as well.

\Head{\SecMark{F02-s6}{§ 6}§ 6.}
I. \emph{If an irreducible equation becomes reducible when all the roots of another equation are adjoined to it, then the irreducible equations into which it breaks up are all of the same degree. The coefficients of each of these equations can be expressed rationally in terms of one of its own roots, without using the roots of the auxiliary equation.}

By Theorem III of \Go{en-F02-s5}{§ 5}, once all the roots of the equation \(f(x,y)=0\) are adjoined to the irreducible equation \(\varphi(x,z)=0\), a root of the group \(Z_\alpha\) can pass only into another root of the same group. A symmetric function of the roots in the group \(Z_\alpha\) therefore remains unchanged along all paths still allowed to the point \(x\), and can thus be expressed rationally in terms of \(x\) and the adjoined function elements. Hence the roots of the group \(Z_\alpha\) satisfy an equation of the \(q\)\textsuperscript{th} degree whose coefficients are rational functions of \(x\) and the adjoined function elements, and which is irreducible because a root of the group \(Z_\alpha\) can pass into any other of the same group without the \(y\)'s changing. If \(x\) traverses any path on which \(z_{\alpha\beta}\) remains unchanged, then the \(y\)'s undergo a substitution of the conjugate system \(\Gamma_\alpha\), and hence every \NFolio{F02}{269}root of the group \(Z_\alpha\) passes into another of the same group. The coefficients of the equation of the \(q\)\textsuperscript{th} degree satisfied by the roots of the group \(Z_\alpha\) therefore also remain unchanged on a path on which \(z_{\alpha\beta}\) does not change, so they can be expressed rationally in terms of \(x\) and \(z_{\alpha\beta}\). From the two parts of the theorem just proved we can draw two consequences:

II. \emph{If an irreducible equation whose degree is a prime number becomes reducible when all the roots of another equation are adjoined to it, then adjoining them solves it.}

III. \emph{If an equation whose conjugate system is more than one-fold transitive becomes reducible when all the roots of another equation are adjoined to it, then adjoining them solves it.}

For if \(q>1\), then, as we have just shown, along a path on which a root \(z_\alpha\) of the group \(Z_\alpha\) remains unchanged, another root \(z'_\alpha\) in that group would have to pass into a root of the same group again. But since the conjugate system of the equation \(\varphi(x,z)=0\) is more than one-fold transitive, there is a path on which \(z_\alpha\) passes into itself and \(z'_\alpha\) into any other root of that equation. We would thus have \(q=m\), contrary to the hypothesis.

IV. \emph{If the left-hand side of an irreducible equation breaks up into \(p\) indecomposable factors when all the roots of another equation are adjoined to it, then the order of the conjugate system of the latter equation is divided by \(p\) when a root of the former is adjoined to it.}

If \(A\) is an arbitrary path and \(z_{\alpha\beta}\) is the root into which \(z_0\) passes on it, then the path \(AA_\alpha^{-1}=B\) gives a substitution \(T\) of the system \(\Gamma\), since on that path \(z_0\) passes into \(z_{0\beta}\). So if \(S_\alpha\) is the substitution given by \(A_\alpha\), then on the path \(A=BA_\alpha\) the \(y\)'s undergo the substitution \(S_\alpha T\). Further, if \(T\) and \(T'\) are two substitutions of \(\Gamma\) and \(S_\alpha T=S_\beta T'\), then on the path \(A_\alpha A_\beta^{-1}\) we get the substitution \(S_\beta^{-1}S_\alpha=T'T^{-1}\), which lies in the system \(\Gamma\). Thus \(z_0\) passes on this path into a root \(z_{0\gamma}\) of the group \(Z_0\) and hence on \(A_\alpha\) into \(z_{\beta\gamma}\). It follows that \(\alpha=\beta\) and hence also \(T=T'\). If, then,
\[T_0,\ T_1,\ \ldots\ T_{r-1}\]
are the substitutions of \(\Gamma\), the conjugate system of the equation \(f(x,y)=0\) consists \NFolio{F02}{270}of the substitutions
\[\begin{array}{cccc} T_0, & T_1, & \ldots & T_{r-1}, \\ S_1T_0, & S_1T_1, & \ldots & S_1T_{r-1}, \\ \dots & \dots & \dots & \dots \\ S_{p-1}T_0, & S_{p-1}T_1, & \ldots & S_{p-1}T_{r-1}, \end{array}\]
and hence its order is \(pr\). This proves the assertion, which includes Theorem III of \Go{en-F02-s4}{§ 4} as a special case. The following theorem gives an interesting application of these two theorems:

V. \emph{If an irreducible equation whose degree \(n\) is a prime number becomes reducible when a root of an irreducible equation of the \(m\)\textsuperscript{th} degree is adjoined to it, then \(n\) is a divisor of \(m\).}

The order of the conjugate system of the irreducible equation of the \(n\)\textsuperscript{th} degree is divisible by \(n\). If it breaks up, when a root of an irreducible auxiliary equation of the \(m\)\textsuperscript{th} degree is adjoined to it, into several irreducible factors of degrees \(a\), \(b\), \(c\), \(\ldots\), then, as is easy to see, the order of the conjugate system of the now reducible equation is a divisor of \(1\ldotp 2\ldots a\ldotp 1\ldotp 2\ldots b\ldotp 1\ldotp 2\ldots c\ldots\). Hence, since \(n\) is a prime number and \(a\), \(b\), \(c\), \(\ldots\) are all less than \(n\), the order is no longer divisible by \(n\). But the order of the conjugate system the equation now has is a divisor of the order of the system it had before. The latter order must therefore have been divided by a multiple of \(n\) when the root of the auxiliary equation was adjoined to the equation of the \(n\)\textsuperscript{th} degree. But the number it is divided by is a divisor of \(m\), and so \(n\) must also divide \(m\).

VI. \emph{If the conjugate system \(G\) of an equation is reduced to the conjugate system \(\Gamma\) by adjoining all the roots of another equation, then the system \(\Gamma\) is left unchanged if we apply any substitution of \(G\) within the cycles of all the system's substitutions.}

If \(A\) is any path allowed to the point \(x\), and \(B\) is a path on which, besides the irrational quantities already adjoined, the roots of the auxiliary equation also remain unchanged, then \(A\) gives a substitution \(S\) of \(G\) and \(B\) a substitution \(T\) of \(\Gamma\). Since the roots of the auxiliary equation do not change on the path \(A^{-1}BA\) either, the substitution \(STS^{-1}\) effected on it must lie in the system \(\Gamma\). But, as is well known, this substitution is obtained by applying the substitution \(S\) within the cycles of \(T\).

\NFolio{F02}{271}VII. \emph{If the conjugate system \(G\) of an equation is reduced to the conjugate system \(\Gamma\) by adjoining a root of an irreducible equation, and if all the roots of the latter can be expressed rationally in terms of one of them, then the system \(\Gamma\) is left unchanged if we apply any substitution of \(G\) within the cycles of all the system's substitutions.}

If \(z_0\) and \(z_1\) are two roots of the irreducible auxiliary equation, there is a path \(A\) on which \(z_0\) passes into \(z_1\). We can also find a number \(r\) such that \(z_0\) returns to its initial value along \(A^r\). If \(B\) is any path along which \(z_1\) does not change, then when the variable describes the path \(ABA^{-1}=C\), \(z_0\) remains unchanged, and so does \(z_1\), provided it can be expressed rationally in terms of \(x\) and \(z_0\). Hence \(z_0\), and thus also \(z_1\), does not change on the path \(ACA^{-1}=A^2BA^{-2}\) either. Thus, since \(z_1\) passes into itself on the path \(A^{r-1}BA^{-(r-1)}\), as repeated use of this argument shows, but on \(A^{r-1}\) passes into \(z_0\), \(z_0\) must likewise remain unchanged on a path \(B\) on which \(z_1\) does not change.

Now by hypothesis all the roots of the auxiliary equation are rational functions of \(x\) and \(z_0\). So when the variable describes all the paths on which one of these roots does not change, it has also traversed all the paths on which all the roots return to their initial values. Thus the conjugate system \(G\) of an equation is reduced, when a root of the auxiliary equation is adjoined to it, to the same conjugate system \(\Gamma\) as when all the roots of that equation are adjoined to it. This reduces the theorem asserted to the preceding one.

VIII. \emph{The conjugate system that belongs to an equation when a rational function of its roots is adjoined to it consists of those substitutions of its former conjugate system that leave that function unchanged.}

This theorem follows directly from the definition we gave of the conjugate system of an equation to which certain algebraic functions have been adjoined. All that remains, then, is to show that this definition agrees with the one given by \emph{Galois}. The following theorem does that:

IX. \emph{Every rational function of an equation's roots that} \NFolio{F02}{272}\emph{is left unchanged by the substitutions of the equation's conjugate system can be expressed rationally in terms of the known quantities, and if a rational function of the roots can be expressed rationally in terms of the known quantities, then it is left unchanged by the substitutions of the equation's conjugate system.}

When the variable traverses, from a nonsingular point, all the closed paths it is allowed to take, the roots of the given equation undergo the substitutions of its conjugate system. A rational function of the roots that is left unchanged by these substitutions is therefore an algebraic function that recovers its original value on all closed paths, and hence a rational function of the independent variable and the adjoined irrational quantities. Conversely, if a rational function of the roots can be expressed rationally in terms of the known quantities, then it does not change on any path the variable is allowed to traverse; and since the roots of the given equation undergo all the substitutions of their conjugate system on such paths, none of these substitutions changes it.

Berlin, October 1871.

\UnitStart{F03}{1}{1873a. Integration of Linear Differential Equations}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 76 (1873), pp.~214–235}
\ChapTitle{On the Integration of Linear Differential Equations by Series}
\NFolio{F03}{214}If all the integrals of a homogeneous linear differential equation of the \(\lambda\)\textsuperscript{th} order have the property of remaining finite, in the neighborhood of a particular point, when multiplied by a certain power of the variable \(x\), and if for simplicity we take that point to be the origin of the plane of construction, then, as Mr. \emph{Fuchs} (this Journal, vol. 66, p. 146 and vol. 68, 360) first proved and Mr. \emph{Thomé} (this Journal, vol. 74, p. 200) later proved by a shorter route, the equation must have, for all values of \(x\) that do not exceed a certain bound, the form
\[p(x)x^{\lambda}y^{(\lambda)}+p_1(x)x^{\lambda-1}y^{(\lambda-1)}+\cdots+p_{\lambda}(x)y = 0,\]
where \(y^{(\varkappa)}\) denotes the \(\varkappa\)\textsuperscript{th} derivative of \(y\) with respect to \(x\), \(p(x)\), \(p_1(x)\), \(\ldots\) \(p_{\lambda}(x)\) are convergent series proceeding in positive integral powers of \(x\), and \(p(x)\) does not vanish at \(x=0\). Conversely, if a linear differential equation has the stated form, then all its integrals too become finite when multiplied by a certain power of \(x\), and hence, by the general form of the integrals of linear differential equations (cf. Mr. \emph{Fuchs}'s paper, this Journal, vol. 66, p. 136), have in the neighborhood of the origin the form
\[y = x^{\varrho}\sum\limits_{\nu}{}_0^{\infty}\,(g_{\nu}^{(\varkappa)}+g_{\nu}^{(\varkappa-1)}\log x+g_{\nu}^{(\varkappa-2)}(\log x)^2+\cdots+g_{\nu}(\log x)^{\varkappa})x^{\nu},\]
where \(\varrho\) is a root of a certain equation \(f(\varrho)=0\) of the \(\lambda\)\textsuperscript{th} degree, readily formed from the coefficients of the differential equation, and the quantities \(g_0^{(\varkappa)}\), \(g_0^{(\varkappa-1)}\), \(\ldots\) \(g_0\) do not all vanish.

To show that the \(\lambda\) roots of this equation really do have \(\lambda\) independent integrals corresponding to them, Mr. \emph{Fuchs} (this Journal, vol. 68, p. 362) divides them into groups, putting in the same group all roots that differ only by real integers. If \(\varrho_0\), \(\varrho_1\), \(\ldots\) \(\varrho_{\mu}\) are then the roots of a group, ordered so that when \(\alpha<\beta\), \(\varrho_{\alpha}-\varrho_{\beta}\) is a positive \NFolio{F03}{215}integer, he first proves that the root \(\varrho_0\) has a corresponding integral of the form
\[y_0 = x^{\varrho_0}\sum g_{\nu}x^{\nu}.\]
To do this he compares the given differential equation with another that is satisfied by a series of the form
\[\sum c_{\nu}x^{\nu},\]
in which the absolute value of \(c_{\nu}\) is greater than that of \(g_{\nu}\). He then uses the latter differential equation to work out the coefficients \(c_{\nu}\) explicitly and determines the radius \(R\) of the region of convergence of the second series from their values. He concludes that the series for \(y_0\) also converges, at least inside the circle of radius \(R\) centered at the origin. He now makes the substitution
\[y = y_0\int z\,dx\]
in the given differential equation and applies the same reasoning to the linear differential equation of the \((\lambda-1)\)\textsuperscript{st} order that he finds for \(z\).

This is the same method of proof that Mr. \emph{Weierstrass} used to establish in general the existence of integrals for all algebraic differential equations. It was therefore to be expected that for linear equations simpler methods would lead to the goal. In pursuing this thought I found that for any differential equation of the form given above, the coefficients of the series that satisfy it are just as easy to compute as for the particular differential equation with which Mr. \emph{Fuchs} compares the general one, and the region of convergence of these series can be determined from their values with little more trouble than for that equation. It also turned out that by this method the integrals corresponding to the roots of a group, whose expansions usually contain logarithms, can be computed directly without using differential equations of lower order, and that for these series, too, the extent of the region of convergence can readily be inferred from the form of the coefficients.

\Head{\SecMark{F03-s1}{§ 1}§ 1.}
Suppose the coefficients of the differential equation\FA{q-F03-1-1}
\[p(x)x^{\lambda}y^{(\lambda)}+p_1(x)x^{\lambda-1}y^{(\lambda-1)}+\cdots+p_{\lambda}(x)y = 0, \tag{1.}\]
\NFolio{F03}{216}whose left-hand side we will denote by \(P(y)\), satisfy the hypotheses made above, under which all its integrals become finite in the neighborhood of the origin when multiplied by a certain power of \(x\). These hypotheses continue to hold if the equation is divided by \(p(x)\). To simplify the proofs we therefore assume for now that \(p(x)=1\). In the differential equation \Go{en-q-F03-1-1}{(1.)} we substitute for \(y\) a series of the form\FA{q-F03-1-2}
\[g(x,\varrho) = \sum g_{\nu}x^{\varrho+\nu}.\tag{2.}\]
Here and in what follows, unless the limits of summation are explicitly given, the summation index \(\nu\) runs through the numbers from \(0\) to \(\infty\). To begin with, we can readily see that
\[P(\sum g_{\nu}x^{\varrho+\nu}) = \sum g_{\nu}P(x^{\varrho+\nu}).\]
But now
\[P(x^{\varrho}) = x^{\varrho}f(x,\varrho),\]
if we set
\[f(x,\varrho) = \varrho(\varrho-1)\ldots(\varrho-\lambda+1)p(x)+\varrho(\varrho-1)\ldots(\varrho-\lambda+2)p_1(x)+\cdots+p_{\lambda}(x).\tag{3.}\]
Consequently
\[P(g(x,\varrho)) = \sum g_{\nu}f(x,\varrho+\nu)x^{\varrho+\nu}.\]
Since \(p_1(x)\), \(p_2(x)\), \(\ldots\) \(p_{\lambda}(x)\) can be expanded in convergent series proceeding in positive integral powers of \(x\), the series
\[f(x,\varrho) = \sum f_{\nu}(\varrho)x^{\nu}, \tag{4.}\]
whose coefficients are polynomials of at most the \(\lambda\)\textsuperscript{th} degree in \(\varrho\), also converges. Thus the left-hand side of the differential equation \Go{en-q-F03-1-1}{(1.)}, when \(y\) is replaced by the function \(g(x,\varrho)\), takes the form
\[\sum(g_{\nu}f(\varrho+\nu)+g_{\nu-1}f_1(\varrho+\nu-1)+\cdots+g_1f_{\nu-1}(\varrho+1)+gf_{\nu}(\varrho))x^{\varrho+\nu}.\]
(Cf. Mr. \emph{Fuchs}'s paper, this Journal, vol. 68, p. 375.) So if the series \Go{en-q-F03-1-2}{(2.)} is to satisfy the differential equation, its coefficients must be determined by the recursion formulas\FA{q-F03-1-5}
\[\left\{\begin{aligned}&gf(\varrho) = 0,\\&g_1f(\varrho+1)+gf_1(\varrho) = 0, \quad \text{and so on,}\\&g_{\nu}f(\varrho+\nu)+g_{\nu-1}f_1(\varrho+\nu-1)+\cdots+g_1f_{\nu-1}(\varrho+1)+gf_{\nu}(\varrho) = 0.\end{aligned}\right. \tag{5.}\]
Suppose that \(gx^{\varrho}\) really is the leading term \NFolio{F03}{217}of the series \Go{en-q-F03-1-2}{(2.)}, so that \(g\) is nonzero. Then, since \(gf(\varrho)=0\), \(\varrho\) must be a root of the equation \(f(\varrho)=0\) of the \(\lambda\)\textsuperscript{th} degree. But it is convenient to be able to treat \(\varrho\) as variable to begin with, so for now we will set aside the equation \(gf(\varrho)=0\) and, taking \(g\) to be an arbitrary function of \(\varrho\), use formula \Go{en-q-F03-1-5}{(5.)} to determine \(g_1\), \(g_2\), \(\ldots\) as functions of \(\varrho\). It is easy to see that \(g_\nu(\varrho)\) has the form
\[g_\nu(\varrho) = \frac{g(\varrho)h_\nu(\varrho)}{f(\varrho+1)f(\varrho+2)\ldots f(\varrho+\nu)},\tag{6.}\]
where \(h_\nu(\varrho)\) denotes a polynomial in \(\varrho\). We find its value by solving the system of equations given by formula \Go{en-q-F03-1-5}{(5.)} when we successively set \(\nu\) equal to the numbers \(1,\penalty300  2,\penalty300  \ldots \nu\):
\[(-1)^\nu \ldotp h_\nu(\varrho) = \begin{vmatrix} f_1(\varrho+\nu-1) & f_2(\varrho+\nu-2) & \ldots & f_{\nu-1}(\varrho+1) & f_\nu(\varrho) \\ f(\varrho+\nu-1) & f_1(\varrho+\nu-2) & \ldots & f_{\nu-2}(\varrho+1) & f_{\nu-1}(\varrho) \\ 0 & f(\varrho+\nu-2) & \ldots & f_{\nu-3}(\varrho+1) & f_{\nu-2}(\varrho) \\ \dots & \dots & \dots & \dots & \dots \\ 0 & 0 & \ldots & f(\varrho+1) & f_1(\varrho) \end{vmatrix}. \tag{7.}\]

We restrict the range of \(\varrho\) to neighborhoods of the roots of the equation \(f(\varrho)=0\). Since the absolute values of all the roots of the equation \(f(\varrho)=0\) lie below a certain bound, these regions can, as is easy to see, be chosen so small that in the domain of the variable \(\varrho\) the denominators of the rational functions \(g_\nu(\varrho)\) vanish only at roots of the equation \(f(\varrho)=0\). But even this can be prevented by a suitable choice of the arbitrary function \(g(\varrho)\). Indeed, if the roots of the equation \(f(\varrho)=0\) are divided into groups in the way described above, and the maximum difference between two roots in any one group is \(\varepsilon\), we need only set
\[g(\varrho) = f(\varrho+1)f(\varrho+2)\ldots f(\varrho+\varepsilon)C(\varrho),\tag{8.}\]
where \(C(\varrho)\) is an arbitrary function of \(\varrho\).

Then the functions \(g_\nu(\varrho)\) are finite for all values of \(\varrho\) under consideration, and if the series \Go{en-q-F03-1-2}{(2.)} converges, \(y=g(x,\varrho)\) is an integral of the differential equation
\[P(y) = f(\varrho)g(\varrho)x^\varrho.\]
The first thing to do, then, is to prove that the series \Go{en-q-F03-1-2}{(2.)} converges.

\NFolio{F03}{218}\Head{\SecMark{F03-s2}{§ 2}§ 2.}
If \(\nu>\varepsilon\), then \(f(\varrho+\nu+1)\) cannot vanish for any value in the domain of the variable \(\varrho\), so formula \Go{en-q-F03-1-5}{(5.)} gives the equation
\[g_{\nu+1} = -\frac{1}{f(\varrho+\nu+1)}(g_\nu f_1(\varrho+\nu)+g_{\nu-1}f_2(\varrho+\nu-1)+\cdots+gf_{\nu+1}(\varrho)).\]
If we denote the absolute values of the functions \(f_\nu(\varrho)\) and \(g_\nu(\varrho)\) by \(F_\nu(\varrho)\) and \(G_\nu(\varrho)\), it follows, since the absolute value of a sum is no greater than the sum of the absolute values of its terms, that
\[G_{\nu+1} \leq \frac{1}{F(\varrho+\nu+1)}(G_\nu F_1(\varrho+\nu)+G_{\nu-1}F_2(\varrho+\nu-1)+\cdots+GF_{\nu+1}(\varrho)).\]
Let \(R\) be the radius of a circle centered at the origin, arbitrarily little smaller than that of the circle within which \(p_1(x)\), \(p_2(x)\), \(\ldots\) \(p_\lambda(x)\) all converge. Then the series
\[f(x,\varrho) = \sum f_\nu(\varrho)x^\nu\]
and
\[f'(x,\varrho) = \sum (\nu+1)f_{\nu+1}(\varrho)x^\nu\]
also converge for all values of \(x\) whose absolute value is no greater than \(R\). If, then, \(M(\varrho)\) is the greatest value that the absolute value of \(f'(x,\varrho)\) takes on the circumference of the circle of radius \(R\) centered at the origin, a well-known theorem gives
\[F_{\nu+1}(\varrho) < \frac{1}{\nu+1}M(\varrho)R^{-\nu} < M(\varrho)R^{-\nu},\]
and consequently
\[G_{\nu+1} < \frac{1}{F(\varrho+\nu+1)}(G_\nu M(\varrho+\nu)+G_{\nu-1}M(\varrho+\nu-1)R^{-1}+\cdots+GM(\varrho)R^{-\nu}).\]
If we denote the right-hand side of this inequality by \(a_{\nu+1}\), then
\[a_{\nu+1} = \frac{G_\nu M(\varrho+\nu)}{F(\varrho+\nu+1)}+\frac{a_\nu F(\varrho+\nu)}{RF(\varrho+\nu+1)},\]
or, since \(G_\nu<a_\nu\),
\[a_{\nu+1} < a_\nu\left(\frac{M(\varrho+\nu)}{F(\varrho+\nu+1)}+\frac{1}{R}\frac{F(\varrho+\nu)}{F(\varrho+\nu+1)}\right).\]
Thus if the quantities \(b_\nu(\nu>\varepsilon)\) are computed by the recursion formula
\[b_{\nu+1} = b_\nu\left(\frac{M(\varrho+\nu)}{F(\varrho+\nu+1)}+\frac{1}{R}\frac{F(\varrho+\nu)}{F(\varrho+\nu+1)}\right),\]
\NFolio{F03}{219}then, for a suitable choice of \(b_\varepsilon\),
\[G_\nu < a_\nu < b_\nu.\]
Now since \(f(\varrho)\) is a polynomial of the \(\lambda\)\textsuperscript{th} degree in \(\varrho\), the ratio \(\frac{f(\varrho+\nu)}{f(\varrho+\nu+1)}\), and therefore its absolute value \(\frac{F(\varrho+\nu)}{F(\varrho+\nu+1)}\), approaches the limit one as \(\nu\) increases. Moreover, since we assumed \(p(x)=1\), so that \(f'(x,\varrho)\) is a polynomial of at most the \((\lambda-1)\)\textsuperscript{st} degree in \(\varrho\), and since \(M(\varrho)\) denotes the maximum of this function for values of \(x\) whose absolute value is \(R\), it is easy to see that \(\frac{M(\varrho+\nu)}{F(\varrho+\nu+1)}\) approaches the limit zero as \(\nu\) increases, as will also be proved rigorously at the end of this section. Hence
\[\lim \frac{b_{\nu+1}}{b_\nu} = \frac{1}{R},\]
and so the series \(\sum b_\nu x^\nu\), and with it\FA{q-F03-2-2}
\[g(x,\varrho) = \sum g_\nu(\varrho)x^{\varrho+\nu},\tag{2.}\]
converges inside the circle of radius \(R\) centered at the origin.

For the conclusions we will draw in the next section from the result just reached, it is also important to show that the series \Go{en-q-F03-2-2}{(2.)} converges uniformly for all values of \(\varrho\) under consideration: that is, if \(\delta\) is an arbitrarily given small quantity, we can give a finite number \(\varkappa\) such that the absolute value of the sum
\[\sum\nolimits_{\varkappa}^{\infty} g_\nu(\varrho)x^{\varrho+\nu}\]
is less than \(\delta\) for all admissible values of \(\varrho\). To this end we denote the absolute value of \(\varrho\) by \(\sigma\), and the maxima of the absolute values of the functions \(p'_1(x)\), \(p'_2(x)\), \(\ldots\) \(p'_\lambda(x)\) for values of \(x\) on the circle of radius \(R\) centered at the origin by \(M_1\), \(M_2\), \(\ldots\) \(M_\lambda\). If we then\Fn{I would point out that from here on \(\varrho\) is to be taken as varying without restriction until \(\varrho+\nu\) appears again as the argument.} set
\[\psi(\sigma) = \sigma(\sigma+1)\ldots(\sigma+\lambda-2)M_1+\sigma(\sigma+1)\ldots(\sigma+\lambda-3)M_2+\cdots+M_\lambda,\]
then
\[M(\varrho) < \psi(\sigma).\]
\NFolio{F03}{220}Furthermore, \(f(\varrho)=\varrho^\lambda+(f(\varrho)-\varrho^\lambda)\), and since the absolute value of a sum is no smaller than the difference of the absolute values of its terms,
\[F(\varrho) \geq \sigma^\lambda-[f(\varrho)-\varrho^\lambda],\]
where the expression in square brackets is to be replaced by its absolute value. But
\[f(\varrho) = \varrho(\varrho-1)\ldots(\varrho-\lambda+1)+p_1(0)\varrho(\varrho-1)\ldots(\varrho-\lambda+2)+\cdots+p_\lambda(0). \tag{9.}\]
So if the absolute values of \(p_1(0)\), \(p_2(0)\), \(\ldots\) \(p_\lambda(0)\) are denoted by \(P_1\), \(P_2\), \(\ldots\) \(P_\lambda\) and we set
\[\varphi(\sigma) = \sigma(\sigma+1)\ldots(\sigma+\lambda-1)+P_1\sigma(\sigma+1)\ldots(\sigma+\lambda-2)+\cdots+P_\lambda-\sigma^\lambda,\]
then
\[[f(\varrho)-\varrho^\lambda] < \varphi(\sigma),\]
and hence
\[F(\varrho) > \sigma^\lambda-\varphi(\sigma),\]
provided only that \(\sigma\) is chosen large enough to make the right-hand side of this inequality positive. This can always be done, since \(\varphi(\sigma)\) is only of the \((\lambda-1)\)\textsuperscript{st} degree.

The inequalities we have derived give
\[\frac{M(\varrho+\nu)}{F(\varrho+\nu+1)} < \frac{\psi[\varrho+\nu]}{[\varrho+\nu+1]^\lambda-\varphi[\varrho+\nu+1]}.\]
But now
\[[\varrho+\nu]<\nu+\sigma \quad \text{and} \quad [\varrho+\nu+1]>\nu-\sigma,\]
and since the positive functions \(\psi(\sigma)\) and \(\sigma^\lambda-\varphi(\sigma)\) grow steadily with their argument beyond a certain bound, we have, for sufficiently large values of \(\nu\),
\[\frac{M(\varrho+\nu)}{F(\varrho+\nu+1)} < \frac{\psi(\nu+\sigma)}{(\nu-\sigma)^\lambda-\varphi(\nu-\sigma)}.\]
Since its numerator is a polynomial of lower degree in \(\nu\) than its denominator, the latter expression approaches the limit zero as \(\nu\) increases. This gives, first of all, the promised proof that \(\lim \frac{M(\varrho+\nu)}{F(\varrho+\nu+1)}=0\).

Since all roots of the equation \(f(\varrho)=0\) lie in a bounded region and \(\varrho\) can vary only in their immediate neighborhoods, \(\sigma\) is always less than a certain quantity \(\tau\). As long as \(\nu\) is large \NFolio{F03}{221}enough, we have
\[\frac{M(\varrho+\nu)}{F(\varrho+\nu+1)} < \frac{\psi(\nu+\tau)}{(\nu-\tau)^{\lambda}-\varphi(\nu-\tau)}\]
and
\[\frac{F(\varrho+\nu)}{F(\varrho+\nu+1)} < \frac{(\nu+\tau)^{\lambda}+\varphi(\nu+\tau)}{(\nu-\tau)^{\lambda}-\varphi(\nu-\tau)}.\]
If these inequalities hold from \(\nu=\mu\) onward, and the quantities \(c_{\nu}\) are computed from \(\nu=\mu\) onward by the recursion formula
\[c_{\nu+1} = c_{\nu}\left(\frac{\psi(\nu+\tau)}{(\nu-\tau)^{\lambda}-\varphi(\nu-\tau)}+\frac{1}{R}\,\frac{(\nu+\tau)^{\lambda}+\varphi(\nu+\tau)}{(\nu-\tau)^{\lambda}-\varphi(\nu-\tau)}\right),\]
then if we choose \(c_{\mu}>b_{\mu}\), we also have \(b_{\nu}<c_{\nu}\). Now since \(\lim\frac{c_{\nu+1}}{c_{\nu}}=\frac{1}{R}\), the series \(\sum c_{\nu}r^{\nu}\) must converge if \(r\) is arbitrarily little smaller than \(R\). We can therefore set aside a finite number of terms so that the sum of all the remaining terms \(\sum_{\varkappa}^{\infty} c_{\nu}r^{\nu}\) is less than an arbitrarily given quantity \(\delta r^{-\sigma}\). Since we can choose \(\varkappa>\mu\), it follows all the more that
\[[\sum\nolimits_{\varkappa}^{\infty} g_{\nu}(\varrho)x^{\varrho+\nu}] < \delta\]
for all values of \(\varrho\) in the neighborhoods of the roots of the equation \(f(\varrho)=0\) and for the points \(x\) inside the circle of radius \(r\) centered at the origin.

The series \Go{en-q-F03-2-2}{(2.)} therefore converges uniformly for all values of \(\varrho\) under consideration and can thus be differentiated with respect to \(\varrho\), by differentiating it term by term.

\Head{\SecMark{F03-s3}{§ 3}§ 3.}
Let \(\varrho_0\), \(\varrho_1\), \(\ldots\) \(\varrho_{\mu}\) be the \(\mu+1\) roots of the equation \(f(\varrho)=0\) belonging to one group, ordered so that if \(\alpha<\beta\), then \(\varrho_{\alpha}-\varrho_{\beta}\) is a positive integer. Some of these quantities may be equal to one another. If \(\varrho_0\), \(\varrho_{\alpha}\), \(\varrho_{\beta}\), \(\varrho_{\gamma}\), \(\ldots\) are the distinct roots of the group, then \(\varrho_0=\varrho_1=\cdots=\varrho_{\alpha-1}\) is a root of multiplicity \(\alpha\), \(\varrho_{\alpha}=\varrho_{\alpha+1}=\cdots=\varrho_{\beta-1}\) a root of multiplicity \((\beta-\alpha)\), \(\varrho_{\beta}=\varrho_{\beta+1}=\cdots=\varrho_{\gamma-1}\) a root of multiplicity \((\gamma-\beta)\), and so on, of the equation \(f(\varrho)=0\). Since we have set
\[g(\varrho) = f(\varrho+1)f(\varrho+2)\ldots f(\varrho+\varepsilon)C(\varrho)\tag{8.}\]
and \(\varepsilon\geq\varrho_0-\varrho_{\mu}\), \(g(\varrho)\) is nonzero for \(\varrho=\varrho_0=\varrho_1=\cdots=\varrho_{\alpha-1}\) \NFolio{F03}{222}and vanishes to the \(\alpha\)\textsuperscript{th} order for \(\varrho=\varrho_{\alpha}=\varrho_{\alpha+1}=\cdots=\varrho_{\beta-1}\), to the \(\beta\)\textsuperscript{th} order for \(\varrho=\varrho_{\beta}=\varrho_{\beta+1}=\cdots=\varrho_{\gamma-1}\), and so on; in general, for \(\varrho=\varrho_{\varkappa}\) it vanishes to at most the \(\varkappa\)\textsuperscript{th} order. By contrast, the expression \(f(\varrho)g(\varrho)x^{\varrho}\) vanishes to the \(\alpha\)\textsuperscript{th} order for \(\varrho=\varrho_0=\varrho_1=\cdots=\varrho_{\alpha-1}\), to the \(\beta\)\textsuperscript{th} order for \(\varrho=\varrho_{\alpha}=\varrho_{\alpha+1}=\cdots=\varrho_{\beta-1}\), and so on, and in general to at least the \((\varkappa+1)\)\textsuperscript{st} order for \(\varrho=\varrho_{\varkappa}\). Hence its \(\varkappa\)\textsuperscript{th} derivative with respect to \(\varrho\) must vanish for \(\varrho=\varrho_{\varkappa}\).

Now the function \(g(x,\varrho)\) was chosen so that
\[P(g(x,\varrho)) = f(\varrho)g(\varrho)x^{\varrho}\]
is an identity. We differentiate it \(\varkappa\) times with respect to \(\varrho\) and then set \(\varrho=\varrho_{\varkappa}\). Since the differentiations with respect to the two variables \(x\) and \(\varrho\) can be performed in any order, if we set
\[\frac{d^{\varkappa}g(x,\varrho)}{d\varrho^{\varkappa}} = g^{(\varkappa)}(x,\varrho),\tag{10.}\]
this gives the equation
\[P(g^{(\varkappa)}(x,\varrho_{\varkappa})) = 0,\]
which shows that
\[y = g^{(\varkappa)}(x,\varrho_{\varkappa})\tag{11.}\]
is an integral of the differential equation \(P(y)=0\). From the equation
\[g(x,\varrho) = x^{\varrho}\sum g_{\nu}(\varrho)x^{\nu}\tag{2.}\]
and the uniform convergence of this series we get the equation\FA{q-F03-3-12}
\[\left\{\begin{aligned} g^{(\varkappa)}(x,\varrho_{\varkappa}) = x^{\varrho_{\varkappa}}\sum\Big(g_{\nu}^{(\varkappa)}(\varrho_{\varkappa})+\varkappa g_{\nu}^{(\varkappa-1)}(\varrho_{\varkappa})(\log x)+\frac{\varkappa(\varkappa-1)}{1\ldotp 2}g_{\nu}^{(\varkappa-2)}(\varrho_{\varkappa})(\log x)^2+\cdots \\ \cdots+g_{\nu}(\varrho_{\varkappa})(\log x)^{\varkappa}\Big)x^{\nu}. \end{aligned}\right. \tag{12.}\]
Since \(g(\varrho)\) can vanish to at most the \(\varkappa\)\textsuperscript{th} order for \(\varrho=\varrho_{\varkappa}\), \(g(\varrho_{\varkappa})\), \(g^{(1)}(\varrho_{\varkappa})\), \(\ldots\) \(g^{(\varkappa)}(\varrho_{\varkappa})\) cannot all be zero. It follows that this integral, to use Mr. \emph{Fuchs}'s wording (this Journal, vol. 66, p. 155), belongs to the exponent \(\varrho_{\varkappa}\).

If \(\varkappa<\alpha\), then \((\log x)^{\varkappa}\) in \(g^{(\varkappa)}(x,\varrho_{\varkappa})\) is multiplied by \(x^{\varrho_{\varkappa}}\sum g_{\nu}(\varrho_{\varkappa})x^{\nu}\). Since \(g(\varrho_{\varkappa})=g(\varrho_0)\), this series does not vanish identically, so \(\varkappa\) is the exponent of the highest power of \(\log x\) that actually occurs in this integral. Continuing this reasoning, we find that in general, in the integrals of the differential equation \(P(y)=0\) belonging to equal roots of the equation \(f(\varrho)=0\), \NFolio{F03}{223}the highest powers of \(\log x\) that occur have different exponents. It follows that these integrals are independent of one another, and since the same is immediately obvious for those belonging to different roots, we find in the end\Fn{This line of reasoning is developed in more detail in a paper by Mr. \emph{Thomé}, this Journal, vol. 74, p. 195.} that the \(\lambda\) integrals \(g^{(\varkappa)}(x,\varrho_{\varkappa})\) belonging to the individual roots of the equation \(f(\varrho)=0\) are all independent of one another.

The integral \(g^{(\varkappa)}(x,\penalty300 \varrho_{\varkappa})(\varkappa=0,\penalty300 1,\penalty300 \ldots\mu)\) does not change its form if the integrals \(g^{(\varkappa-1)}(x,\varrho_{\varkappa-1})\), \(\ldots\) \(g(x,\varrho_0)\), multiplied by arbitrary constants, are added to it. Consequently the most general integral belonging to the root \(\varrho_{\varkappa}\) contains \(\varkappa+1\) arbitrary constants. If \(g(x,\varrho)\) becomes \(h(x,\varrho)\) when we give the arbitrary function \(C(\varrho)\), which occurs as a factor in all the coefficients of the series \(\sum g_{\nu}(\varrho)x^{\varrho+\nu}\), the constant value one, then \(g(x,\penalty300 \varrho)=C(\varrho)h(x,\penalty300 \varrho)\), and hence
\[g^{(\varkappa)}(x,\varrho) = Ch^{(\varkappa)}(x,\varrho)+\varkappa C^{(1)}h^{(\varkappa-1)}(x,\varrho)+\cdots+C^{(\varkappa)}h(x,\varrho),\]
where the superscripts denote derivatives with respect to \(\varrho\). The functions \(h^{(\varkappa)}(x,\varrho_{\varkappa})\), \(h^{(\varkappa-1)}(x,\varrho_{\varkappa})\), \(\ldots\) \(h(x,\varrho_{\varkappa})\) are independent of one another, though I will not go into this here. Thus \(g^{(\varkappa)}(x,\varrho_{\varkappa})\) contains the \(\varkappa+1\) arbitrary constants \(C\), \(C^{(1)}\), \(\ldots\) \(C^{(\varkappa)}\) and, even if we do not add arbitrary constant multiples of
\[g^{(\varkappa-1)}(x,\varrho_{\varkappa-1}),\quad \ldots\quad g(x,\varrho_0),\]
is the most general integral belonging to the root \(\varrho_{\varkappa}\).

In particular, the integral \(g(x,\varrho_0)\) belonging to the root \(\varrho_0\) contains just one arbitrary constant. Thus an integral of the differential equation \(P(y)=0\) is completely determined up to a constant factor by the conditions that, when divided by \(x^{\varrho}\), it be single-valued in the neighborhood of the origin and finite at \(x=0\) itself, provided \(\varrho\) satisfies the equation \(f(\varrho)=0\) and no other root of that equation exceeds it by a positive integer.

To keep the coefficients of the series \(g(x,\varrho)\) from becoming infinitely large at any value in the domain of the variable \(\varrho\), we set
\[g(\varrho) = f(\varrho+1)f(\varrho+2)\ldots f(\varrho+\varepsilon)C(\varrho)\tag{8.}\]
and chose \(\varepsilon\) to be the maximum difference between \NFolio{F03}{224}two roots in any one group. But, as is easy to see, we may set \(\varepsilon\) equal to any still larger integer. This is particularly convenient when we actually want to compute the function \(g(x,\varrho)\) up to a certain power of \(x\), say the \((\varrho+\varkappa)\)\textsuperscript{th}. If we set \(\varepsilon=\varkappa\), then the coefficients \(g_{\nu}(\varrho)\) are all polynomials in \(\varrho\), and we avoid the inconvenience of having to differentiate fractional functions of \(\varrho\). The function \(C(\varrho)\) can still be chosen so that the arbitrary constants take the values prescribed by the problem.

Another way to simplify the computation is to drop the assumption, made so far, that \(p(x)\) equals one. If the coefficients of the differential equation are rational functions, we can put them all over the same denominator and multiply the whole equation by it. Then \(p(x)\), \(p_1(x)\), \(\ldots\) \(p_{\lambda}(x)\), and consequently \(f(x,\varrho)\) as well, are all polynomials in \(x\). If in this case too we compute the functions \(g_{\nu}(\varrho)\) by the recursion formula\FA{q-F03-3-5}
\[g_{\nu}f(\varrho+\nu)+g_{\nu-1}f_1(\varrho+\nu-1)+\cdots+gf_{\nu}(\varrho) = 0,\tag{5.}\]
the series \(g(x,\varrho)\) converges inside a circle centered at the origin in whose interior \(p(x)\) vanishes nowhere. The proof of this assertion, which I will not go into here, can be reduced to the proof of convergence given in \Go{en-F03-s2}{§ 2}. With \(f(x,\varrho)\) now having this meaning, the coefficients \(g_{\nu}(\varrho)\) are easier to compute because the functions \(f_{\nu}(\varrho)\) all vanish as soon as \(\nu\) exceeds the degree of the polynomial \(f(x,\varrho)\).

\Head{\SecMark{F03-s4}{§ 4}§ 4.}
From formula \Go{en-q-F03-3-12}{(12.)} it is easy to derive the conditions under which no logarithms occur in the integral of the differential equation \(P(y)=0\) belonging to a root \(\varrho_{\varkappa}\) of the equation \(f(\varrho)=0\). (Cf. the derivation of these conditions in Mr. \emph{Fuchs}'s paper, this Journal, vol. 68, pp. 373--378.) For this it is first necessary that the equation \(f(\varrho)=0\) have no multiple roots, since, as shown above, at least \(\alpha-1\) of the integrals belonging to \(\alpha\) equal roots contain logarithms. Thus in this case the roots \(\varrho_0\), \(\varrho_1\), \(\ldots\) \(\varrho_{\mu}\) \NFolio{F03}{225}of the group to which \(\varrho_\varkappa\) belongs are all distinct.

Since the expression for \((g^{(\varkappa)}(x, \varrho_\varkappa))\) given by equation \Go{en-q-F03-3-12}{(12.)} represents the most general integral belonging to the root \(\varrho_\varkappa\), a necessary and sufficient condition for it to contain no logarithms is that the functions \(g_\nu(\varrho)\) all vanish to the \(\varkappa\)\textsuperscript{th} order for \(\varrho = \varrho_\varkappa\). But
\[g_\nu(\varrho) = \frac{g(\varrho) h_\nu(\varrho)}{f(\varrho+1) f(\varrho+2) \ldots f(\varrho+\nu)}, \tag{6.}\]
and \(g(\varrho)\) vanishes to the \(\varkappa\)\textsuperscript{th} order for \(\varrho = \varrho_\varkappa\). Therefore
\[\frac{h_\nu(\varrho)}{f(\varrho+1) f(\varrho+2) \ldots f(\varrho+\nu)} = H_\nu(\varrho)\]
must not become infinite for \(\varrho = \varrho_\varkappa\). But since
\[H_\nu(\varrho) = \frac{g_\nu(\varrho)}{g(\varrho)},\]
equation \Go{en-q-F03-3-5}{(5.)} gives the recursion formula for these functions:
\[H_\nu f(\varrho+\nu) + H_{\nu-1} f_1(\varrho+\nu-1) + \cdots + H f_\nu(\varrho) = 0.\]
So if \(H_{\nu-1}\), \(H_{\nu-2}\), \(\ldots\) \(H\) are all finite for \(\varrho = \varrho_\varkappa\), so is \(H_\nu f(\varrho+\nu)\). Since \(H = 1\), it follows that \(H_\nu(\varrho_\varkappa)\) is finite for all values of \(\nu\) if it does not become infinite for those for which \(\varrho_\varkappa + \nu\) equals a root of the equation \(f(\varrho) = 0\), that is, for the values \(\varrho_{\varkappa-1} - \varrho_\varkappa\), \(\varrho_{\varkappa-2} - \varrho_\varkappa\), \(\ldots\) \(\varrho_0 - \varrho_\varkappa\). For \(H_\nu(\varrho_\varkappa)\) to be finite when \(\nu = \varrho_{\varkappa-1} - \varrho_\varkappa\), it is necessary and sufficient that \(h_\nu(\varrho)\) vanish to the first order for \(\varrho = \varrho_\varkappa\). For \(\nu = \varrho_{\varkappa-2} - \varrho_\varkappa\) and \(\varrho = \varrho_\varkappa\),
\[H_\nu(\varrho) f(\varrho+\nu) = \frac{h_\nu(\varrho)}{f(\varrho+1) f(\varrho+2) \ldots f(\varrho+\nu-1)}\]
is then finite, so \(h_\nu(\varrho)\) vanishes to the first order. Thus for \(H_\nu(\varrho)\) also to be finite, it only remains for \(h'_\nu(\varrho_\varkappa)\) to vanish as well. Continuing in this way, we find the following necessary and sufficient conditions for the integral belonging to the root \(\varrho_\varkappa\) to contain no logarithms:

If \(h_\nu(\varrho)\) denotes \NFolio{F03}{226}the determinant\FA{q-F03-4-7}
\[(-1)^\nu h_\nu(\varrho) = \begin{vmatrix} f_1(\varrho+\nu-1) & f_2(\varrho+\nu-2) & \ldots & f_{\nu-1}(\varrho+1) & f_\nu(\varrho) \\ f(\varrho+\nu-1) & f_1(\varrho+\nu-2) & \ldots & f_{\nu-2}(\varrho+1) & f_{\nu-1}(\varrho) \\ 0 & f(\varrho+\nu-2) & \ldots & f_{\nu-3}(\varrho+1) & f_{\nu-2}(\varrho) \\ \dots & \dots & \dots & \dots & \dots \\ 0 & 0 & \ldots & f(\varrho+1) & f_1(\varrho) \end{vmatrix}, \tag{7.}\]
then the equations
\[\begin{array}{rcl} h_\nu(\varrho) = 0 & \text{for} & \nu = \varrho_{\varkappa-1} - \varrho_\varkappa, \\ h'_\nu(\varrho) = 0 & \text{for} & \nu = \varrho_{\varkappa-2} - \varrho_\varkappa, \\ \dots & \dots & \dots \\ h^{(\varkappa-1)}_\nu(\varrho) = 0 & \text{for} & \nu = \varrho_0 - \varrho_\varkappa\end{array}\]
must be satisfied by the value \(\varrho = \varrho_\varkappa\).

\Head{\SecMark{F03-s5}{§ 5}§ 5.}
We have reduced the integration of the linear differential equation \(P(y) = 0\) to finding the function
\[g(x, \varrho) = \sum g_\nu(\varrho) x^{\varrho+\nu},\tag{2.}\]
which in addition to the variable \(x\) contains the variable parameter \(\varrho\). To compute the coefficients \(g_\nu(\varrho)\) we found the equation\FA{q-F03-5-5}
\[g_\nu(\varrho) f(\varrho+\nu) + g_{\nu-1}(\varrho) f_1(\varrho+\nu-1) + \cdots + g_1(\varrho) f_{\nu-1}(\varrho+1) + g(\varrho) f_\nu(\varrho) = 0. \tag{5.}\]
From it we will now derive another recursion formula, which can be used just as conveniently to determine the functions \(g_\nu(\varrho)\).

For this purpose we introduce the notation
\[G_\nu(\varrho) = \frac{g_\nu(\varrho)}{f(\varrho) g(\varrho)}\tag{13.}\]
and\FA{q-F03-5-14}
\[G(x, \varrho) = \sum G_\nu(\varrho) x^{\varrho+\nu} = \frac{g(x, \varrho)}{f(\varrho) g(\varrho)}.\tag{14.}\]
When \(\varrho\) is variable, the function \(G(x, \varrho)\) is completely defined by the conditions that it satisfy the differential equation
\[P(y) = x^\varrho,\]
that it go into itself multiplied by a constant when the variable \(x\) makes a circuit around the origin, and that, when divided by \(x^\varrho\), it take the value\NFolio{F03}{227}
\[G(\varrho) = \frac{1}{f(\varrho)}\tag{15.}\]
at \(x = 0\). The coefficients \(G_\nu(\varrho)\) of the series \Go{en-q-F03-5-14}{(14.)} can be found from the identity
\[\sum G_\nu(\varrho) f(x, \varrho+\nu) x^{\varrho+\nu} = x^\varrho.\tag{16.}\]
Indeed, from it we get
\[G(\varrho) = \frac{1}{f(\varrho)},\tag{15.}\]
and the functions \(G_\nu(\varrho)\) obey the same recursion formula \Go{en-q-F03-5-5}{(5.)} as \(g_\nu(\varrho)\). But since this recursion formula is an identity in \(\varrho\), in it we may also substitute \(\varrho+1\), \(\varrho+2\), and so on for \(\varrho\). This gives the equations
\[\Shrink{0.922}{\left\{\begin{array}{lllll} G_\nu(\varrho) & f(\varrho+\nu) + G_{\nu-1}(\varrho) & f_1(\varrho+\nu-1) + \cdots + G_1(\varrho) & f_{\nu-1}(\varrho+1) + G(\varrho) f_\nu(\varrho) & = 0, \\ G_{\nu-1}(\varrho+1) & f(\varrho+\nu) + G_{\nu-2}(\varrho+1) & f_1(\varrho+\nu-1) + \cdots + G(\varrho+1) & f_{\nu-1}(\varrho+1) & = 0, \\ \dots & \dots & \dots & \dots & \dots \\ G_1(\varrho+\nu-1) & f(\varrho+\nu) + G(\varrho+\nu-1) & f_1(\varrho+\nu-1) & & = 0. \end{array}\right.} \tag{17.}\]
We multiply them in order by \(f(\varrho)\), \(f_1(\varrho)\), \(\ldots\) \(f_{\nu-1}(\varrho)\) and add them. If for brevity we set
\[f(\varrho) G_\nu(\varrho) + f_1(\varrho) G_{\nu-1}(\varrho+1) + \cdots + f_{\nu-1}(\varrho) G_1(\varrho+\nu-1) + f_\nu(\varrho) G(\varrho+\nu) = F_\nu,\]
we get in this way
\[F_\nu f(\varrho+\nu) + F_{\nu-1} f_1(\varrho+\nu-1) + \cdots + F_1 f_{\nu-1}(\varrho+1) + f(\varrho) G(\varrho) f_\nu(\varrho) = f(\varrho+\nu) G(\varrho+\nu) f_\nu(\varrho).\]
But since
\[f(\varrho) G(\varrho) = f(\varrho+\nu) G(\varrho+\nu) = 1,\]
the preceding equation gives
\[F_\nu f(\varrho+\nu) + F_{\nu-1} f_1(\varrho+\nu-1) + \cdots + F_1 f_{\nu-1}(\varrho+1) = 0.\]
Now
\[F_1 = f(\varrho) G_1(\varrho) + f_1(\varrho) G(\varrho+1) = \frac{G_1(\varrho)}{G(\varrho)} + \frac{f_1(\varrho)}{f(\varrho+1)} = \frac{G_1(\varrho) f(\varrho+1) + G(\varrho) f_1(\varrho)}{G(\varrho) f(\varrho+1)} = 0.\]
Thus if we set \(\nu = 2\) in the recursion formula found for \(F_\nu\), we see that \(F_2 = 0\) as well, and so on. In general, then, \(F_\nu = 0\), or
\[f(\varrho) G_\nu(\varrho) + f_1(\varrho) G_{\nu-1}(\varrho+1) + \cdots + f_{\nu-1}(\varrho) G_1(\varrho+\nu-1) + f_\nu(\varrho) G(\varrho+\nu) = 0. \tag{17*.}\]
This is the second form of the recursion formula, which can also be used to compute \(G_\nu(\varrho)\) and \(g_\nu(\varrho)\).

\NFolio{F03}{228}If we multiply it by \(x^{\varrho+\nu}\) and then sum over \(\nu\), we get\FA{q-F03-5-16s}
\[\sum f_\nu(\varrho)G(x,\varrho+\nu) = x^\varrho. \tag{16*.}\]
If \(f(x,\varrho)\) is a polynomial in \(x\), this equation, whose left-hand side is then only a finite sum, is a functional equation that \(G(x,\varrho)\) must satisfy.

We will draw further conclusions from this equation in the next section. To show its usefulness now, let us apply it to the two cases in which \(f(x,\varrho)\) is a polynomial of the 0\textsuperscript{th} or 1\textsuperscript{st} degree.

In the first case
\[P(y) = ax^\lambda y^{(\lambda)}+a_1x^{\lambda-1}y^{(\lambda-1)}+\cdots+a_\lambda y,\]
with constant coefficients \(a,\penalty300  a_1,\penalty300  \ldots a_\lambda\), so \(P(y)=0\) is the familiar differential equation first considered by Cauchy (Exercices, vol. I., p. 262). In this case formula \Go{en-q-F03-5-16s}{(16*.)} reads
\[f(\varrho)G(x,\varrho) = x^\varrho.\]
Thus
\[g(x,\varrho) = g(\varrho)x^\varrho\]
satisfies the differential equation
\[P(y) = f(\varrho)g(\varrho)x^\varrho,\]
where we can take for \(g(\varrho)\) an arbitrary function \(C\) of \(\varrho\). To a simple root \(\varrho\) of the equation
\[f(\varrho) = a\varrho(\varrho-1)\ldots(\varrho-\lambda+1)+a_1\varrho(\varrho-1)\ldots(\varrho-\lambda+2)+\cdots+a_\lambda = 0\]
there therefore corresponds the integral \(Cx^\varrho\), and to a root of multiplicity \(\varkappa\),
\[x^\varrho(C^{(\varkappa)}+C^{(\varkappa-1)}\log x+\cdots+C(\log x)^\varkappa).\]

In the second case\Fn{On this differential equation, cf. the paper by \emph{Malmsten}, this Journal, vol. 39, p. 99.} we have
\[P(y) = (a+bx)x^\lambda y^{(\lambda)}+(a_1+b_1x)x^{\lambda-1}y^{(\lambda-1)}+\cdots+(a_\lambda+b_\lambda x)y,\]
where the constant \(a\) must not vanish. Equation \Go{en-q-F03-5-16s}{(16*.)} gives the relation
\[f(\varrho)G(x,\varrho)+f_1(\varrho)G(x,\varrho+1) = x^\varrho,\]
in which we are to set
\[\begin{aligned} f(\varrho) &= a\varrho(\varrho-1)\ldots(\varrho-\lambda+1)+a_1\varrho(\varrho-1)\ldots(\varrho-\lambda+2)+\cdots+a_\lambda, \\ f_1(\varrho) &= b\varrho(\varrho-1)\ldots(\varrho-\lambda+1)+b_1\varrho(\varrho-1)\ldots(\varrho-\lambda+2)+\cdots+b_\lambda.\end{aligned}\]
\NFolio{F03}{229}This gives the equation
\[G(x,\varrho) = \frac{x^\varrho}{f(\varrho)}-\frac{f_1(\varrho)}{f(\varrho)}G(x,\varrho+1),\]
and applying it repeatedly gives
\[\begin{aligned} G(x,\varrho) = {} & \sum_0^\varkappa(-1)^\nu\frac{f_1(\varrho)f_1(\varrho+1)\ldots f_1(\varrho+\nu-1)}{f(\varrho)f(\varrho+1)\ldots f(\varrho+\nu-1)}\frac{x^{\varrho+\nu}}{f(\varrho+\nu)} \\ & +(-1)^{\varkappa+1}\frac{f_1(\varrho)f_1(\varrho+1)\ldots f_1(\varrho+\varkappa)}{f(\varrho)f(\varrho+1)\ldots f(\varrho+\varkappa)}G(x,\varrho+\varkappa+1). \end{aligned}\]
As in this case, whenever \(f(x,\varrho)\) is a polynomial in \(x\), we can use formula \Go{en-q-F03-5-16s}{(16*.)} to find the remainder of the series \(G(x,\varrho)\). Since we know that this series converges, its remainder must become infinitely small as \(\varkappa\) increases. So finally
\[G(x,\varrho) = \sum_0^\infty(-1)^\nu\frac{f_1(\varrho)f_1(\varrho+1)\ldots f_1(\varrho+\nu-1)}{f(\varrho)f(\varrho+1)\ldots f(\varrho+\nu-1)}\frac{x^{\varrho+\nu}}{f(\varrho+\nu)}.\]
The region of convergence of this series is a circle centered at the origin inside which \(p(x)=a+bx\) does not vanish, so the point \(-\frac{a}{b}\) lies on its circumference.

Eliminating \(x^\varrho\) from the two equations
\[\begin{aligned} f(\varrho)G(x,\varrho)+f_1(\varrho)\quad & G(x,\varrho+1) = x^\varrho, \\ f(\varrho+1)G(x,\varrho+1)+f_1(\varrho+1) & G(x,\varrho+2) = x^{\varrho+1}\end{aligned}\]
gives
\[f(\varrho)xG(x,\varrho)-(f(\varrho+1)-f_1(\varrho)x)G(x,\varrho+1)-f_1(\varrho+1)G(x,\varrho+2) = 0,\]
or
\[\frac{G(x,\varrho+1)}{G(x,\varrho)} = \frac{f(\varrho)x}{f(\varrho+1)-f_1(\varrho)x+f_1(\varrho+1)\frac{G(x,\varrho+2)}{G(x,\varrho+1)}}.\]
This gives, for
\[G(x,\varrho) = \frac{x^\varrho}{f(\varrho)+f_1(\varrho)\frac{G(x,\varrho+1)}{G(x,\varrho)}},\]
the continued fraction expansion\Fn{Cf. \emph{Euler}, Introductio in Analysin infinitorum, Tom. I., Cap. 18, 373.}
\[G(x,\varrho) = \frac{x^\varrho}{f(\varrho)+\frac{f(\varrho)f_1(\varrho)x}{f(\varrho+1)-f_1(\varrho)x+\frac{f(\varrho+1)f_1(\varrho+1)x}{f(\varrho+2)-f_1(\varrho+1)x+\cdots}}}.\]
\NFolio{F03}{230}Since this continued fraction agrees term by term with the series for \(G(x,\varrho)\), it converges for the same values of \(x\) as the series.

A special case of the series just considered is the hypergeometric series \(F(\alpha,\penalty300 \beta,\penalty300 \gamma,\penalty300 x)\), which satisfies the differential equation
\[(1-x)x^2y''+(\gamma-(\alpha+\beta+1)x)xy'-\alpha\beta xy = 0.\]

\Head{\SecMark{F03-s6}{§ 6}§ 6.}
If \(f(x,\varrho)\) is not a polynomial, the left-hand side of equation \Go{en-q-F03-6-16s}{(16*.)} is an infinite series. To determine its region of convergence, we must find the limit that \(G(x,\varrho)\) approaches as \(\varrho\) increases. In the expression
\[f(\varrho)x^{-\varrho}G(x,\varrho)\]
the coefficient of \(x^\nu\) is
\[f(\varrho)G_\nu(\varrho) = \frac{h_\nu(\varrho)}{f(\varrho+1)f(\varrho+2)\ldots f(\varrho+\nu)},\]
where the polynomial \(h_\nu(\varrho)\) is given in the form of a determinant by equation \Go{en-q-F03-4-7}{(7.)}. Each term of this determinant is a product of \(\nu\) factors, with one element from each column, and hence has the form
\[\pm f_{\mu_1}(\varrho)f_{\mu_2}(\varrho+1)\ldots f_{\mu_\nu}(\varrho+\nu-1),\]
where \(\mu_1,\penalty300  \mu_2,\penalty300  \ldots \mu_\nu\) are numbers from 0 to \(\nu\). If we set
\[p(x) = \sum a_\nu x^\nu,\]
then
\[\lim\frac{f_{\mu_\varkappa}(\varrho+\varkappa-1)}{f(\varrho+\varkappa)} = \frac{a_{\mu_\varkappa}}{a}, \qquad (\varrho=\infty),\]
and consequently
\[\lim\frac{f_{\mu_1}(\varrho)f_{\mu_2}(\varrho+1)\ldots f_{\mu_\nu}(\varrho+\nu-1)}{f(\varrho+1)f(\varrho+2)\ldots f(\varrho+\nu)} = \frac{a_{\mu_1}a_{\mu_2}\ldots a_{\mu_\nu}}{a^\nu}.\]
Therefore, as \(\varrho\) increases, \(f(\varrho)G_\nu(\varrho)\) approaches the limit
\[b_\nu = \frac{(-1)^\nu}{a^\nu}\begin{vmatrix} a_1 & a_2 & \ldots & a_{\nu-1} & a_\nu \\ a & a_1 & \ldots & a_{\nu-2} & a_{\nu-1} \\ 0 & a & \ldots & a_{\nu-3} & a_{\nu-2} \\ \dots & \dots & \dots & \dots & \dots \\ 0 & 0 & \ldots & a & a_1 \end{vmatrix}.\]
\NFolio{F03}{231}Recalling how equation \Go{en-q-F03-4-7}{(7.)} was derived from formula \Go{en-q-F03-5-5}{(5.)}, we get the recursion formula for computing \(b_\nu\):
\[ab_\nu+a_1b_{\nu-1}+\cdots+a_\nu b = 0.\]

We can use it to prove convergence of the series \(\sum b_\nu x^\nu\) by the method used in \Go{en-F03-s2}{§ 2}. Indeed, if \(A_\nu\) and \(B_\nu\) are the absolute values of \(a_\nu\) and \(b_\nu\), then
\[B_{\nu+1} \leq \frac{1}{A}(B_\nu A_1+B_{\nu-1}A_2+\cdots+BA_{\nu+1}).\]
Now if the series for \(p(x)\) converges for values of \(x\) on the circle of radius \(R\) centered at the origin, and the absolute value of this function does not exceed \(M\), then
\[A_\nu < MR^{-\nu},\]
and consequently
\[B_{\nu+1} < \frac{M}{A}(B_\nu R^{-1}+B_{\nu-1}R^{-2}+\cdots+BR^{-(\nu+1)}).\]
If we denote the right-hand side of this inequality by \(C_{\nu+1}\), then
\[C_{\nu+1} = \frac{MB_\nu}{AR}+\frac{C_\nu}{R},\]
or, since \(B_\nu<C_\nu\),
\[\frac{C_{\nu+1}}{C_\nu} < \frac{M+A}{AR}.\]
Hence the series \(\sum C_\nu x^\nu\) converges inside the circle of radius \(\frac{AR}{M+A}\) centered at the origin, and all the more so does \(\sum b_\nu x^\nu\).

But
\[\sum a_\nu x^\nu\ldotp\sum b_\nu x^\nu = \sum(ab_\nu+a_1b_{\nu-1}+\cdots+a_\nu b)x^\nu = a,\]
since \(b=1\). Consequently
\[\sum b_\nu x^\nu = \frac{a}{p(x)}\FnM\]\FnT{In passing, this gives the theorem: \Par If for values of \(x\) on the circle of radius \(R\) centered at the origin the series \(p(x)=\sum a_\nu x^\nu\) converges and does not exceed the quantity \(M\) in absolute value, and if its constant term does not vanish but has absolute value \(A\), then no root of the equation \(p(x)=0\) lies below the bound \(\frac{AR}{M+A}\) in absolute value.}
\NFolio{F03}{232}and hence
\[\lim G(x, \varrho) = \frac{a}{p(x)} \lim \frac{x^{\varrho}}{f(\varrho)}, \qquad (\varrho = \infty).\]
The following\Fn{Mr. \emph{Thomé} (this Journal, vol. 66, p. 329) first used this method to find the limit approached by the denominators of the convergents of \emph{Gauss's} continued fractions.} method leads to the same result: The function \(G(x, \varrho)\) is completely defined by the conditions that it satisfy the differential equation \(P(y) = x^{\varrho}\) and, when divided by \(x^{\varrho}\), be single-valued in the neighborhood of the origin and equal to \(\frac{1}{f(\varrho)}\) at \(x = 0\). If we set
\[y = \frac{x^{\varrho}}{f(\varrho)} z,\]
the differential equation \(P(y) = x^{\varrho}\) takes the form
\[\frac{p(x)}{f(\varrho)} x^{\lambda} z^{(\lambda)} + \frac{p_1(x, \varrho)}{f(\varrho)} x^{\lambda-1} z^{(\lambda-1)} + \cdots + \frac{p_{\lambda-1}(x, \varrho)}{f(\varrho)} x z^{(1)} + \frac{f(x, \varrho)}{f(\varrho)} z = 1,\]
where \(p_{\varkappa}(x, \varrho)\) \((\varkappa = 1,\penalty300  2,\penalty300  \ldots \lambda - 1)\) is a polynomial of the \(\varkappa\)\textsuperscript{th} degree in \(\varrho\). For all values of \(\varrho\) at which \(f(\varrho)\) does not vanish, the coefficients of this differential equation are definite, finite functions of \(x\). If, then, we exclude from the domain of \(\varrho\) not only the roots of the equation \(f(\varrho) = 0\) but also all quantities that are smaller than these roots by positive integers, then, by a theorem stated further on, this differential equation has a uniquely determined integral that is single-valued in the neighborhood of the origin and takes the value 1 at \(x = 0\). As the considerations at the beginning of this section show, it and its derivatives remain finite as \(\varrho\) approaches the limit \(\infty\). If we set \(\varrho = \infty\), then, since the coefficient of \(\varrho^{\lambda}\) in \(f(x, \varrho)\) is \(p(x)\) and in \(f(\varrho)\) is \(a\), the differential equation reads
\[\frac{p(x)}{a} z = 1,\]
and that again gives
\[\lim f(\varrho) x^{-\varrho} G(x, \varrho) = \frac{a}{p(x)}.\]
The assumption that \(p(x)\) differs from one is useful only if it makes \(f(x, \varrho)\) a polynomial in \(x\). If it does not, we are to assume \(p(x) = 1\). Then
\[\lim G(x, \varrho) = \lim \frac{x^{\varrho}}{f(\varrho)},\]
\NFolio{F03}{233}and therefore the series\FA{q-F03-6-16s}
\[\sum f_{\nu}(\varrho) G(x, \varrho + \nu) = x^{\varrho}\tag{16*.}\]
converges as far as
\[\sum \frac{f_{\nu}(\varrho) x^{\varrho+\nu}}{f(\varrho + \nu)},\]
or as far as
\[\sum f_{\nu}(\varrho) x^{\nu} = f(x, \varrho),\]
that is, inside the circle within which \(G(x, \varrho)\), \(G(x, \varrho + 1)\), \(\ldots\) all converge.

For these functions always to remain finite in this region, we exclude, as above, the roots of the equations \(f(\varrho) = 0\), \(f(\varrho + 1) = 0\), \(\ldots\) from the domain of \(\varrho\). If we then multiply the equations
\[\begin{gathered} \sum f_{\nu}(\varrho) G(x, \varrho + \nu) = x^{\varrho}, \\ \sum f_{\nu}(\varrho + 1) G(x, \varrho + \nu + 1) = x^{\varrho+1} \quad \text{and so on}\end{gathered}\]
by certain coefficients \(a\), \(a_1\), \(\ldots\) and add them, we get an equation of the form
\[\sum a_{\nu} x^{\varrho+\nu} = \sum c_{\nu} G(x, \varrho + \nu).\]
We conclude that a function which, when divided by \(x^{\varrho}\), is single-valued in the neighborhood of the origin and takes the nonzero value \(a\) at \(x = 0\) can be expanded in a series of the form \(\sum c_{\nu} G(x, \varrho + \nu)\). The theorem can be proved more rigorously as follows.

Let \(H(x)\) be a function which, when divided by \(x^{\varrho}\), is single-valued in the neighborhood of the origin and does not vanish at \(x = 0\), and hence has the form \(\sum c_{\nu} x^{\varrho+\nu}\). If \(\varrho\) is neither a root of the equation \(f(\varrho) = 0\) nor smaller than such a root by an integer, then a function \(F(x)\) is fully determined by the conditions that it satisfy the differential equation
\[P(y) = H(x)\]
and that in the neighborhood of the origin it be expandable in a series of the form \(\sum a_{\nu} x^{\varrho+\nu}\) in which \(a\) is nonzero. For this function \(F(x)\) also satisfies the homogeneous linear differential equation
\[H(x) \frac{dP(y)}{dx} - H'(x) P(y) = 0,\]
whose determining fundamental equation at the origin, by a theorem of Mr. \emph{Fuchs} (this Journal, vol. 68, p. 372), is satisfied by \(\varrho\) \NFolio{F03}{234}and the roots of the equation \(f(\varrho) = 0\). Under our hypotheses, \(\varrho\) either forms a group by itself or is the root with greatest real part in a group. The integral of this differential equation belonging to the root \(\varrho\) is therefore fully determined up to a constant factor.

Conversely, if the function \(F(x)\) is given by the series
\[F(x) = \sum a_{\nu} x^{\varrho+\nu},\]
in which \(a\) does not vanish and which converges inside a circle centered at the origin, then the series
\[P(F(x)) = \sum c_{\nu} x^{\varrho+\nu}\]
also converges and has a nonvanishing leading term \(c = a f(\varrho)\). A function that satisfies the differential equation
\[P(y) = \sum c_{\nu} x^{\varrho+\nu}\]
and, when divided by \(x^{\varrho}\), is single-valued in the neighborhood of the origin and takes the value \(a = \frac{c}{f(\varrho)}\) at \(x = 0\) cannot then differ from \(F(x)\). But the series
\[\sum c_{\nu} G(x, \varrho + \nu)\]
satisfies all these conditions. For it converges in the region where \(\sum c_{\nu} x^{\varrho+\nu}\) and \(G(x, \varrho)\) converge and satisfies the differential equation
\[P(y) = \sum c_{\nu} x^{\varrho+\nu},\]
since
\[P(\sum c_{\nu} G(x, \varrho + \nu)) = \sum c_{\nu} P(G(x, \varrho + \nu))\]
and
\[P(G(x, \varrho + \nu)) = x^{\varrho+\nu}.\]
So we must have
\[F(x) = \sum c_{\nu} G(x, \varrho + \nu).\]

Thus, for example, the relation used in \Go{en-F03-s1}{§ 1},
\[P(x^{\varrho}) = x^{\varrho} f(x, \varrho) = \sum f_{\nu}(\varrho) x^{\varrho+\nu},\]
gives the equation
\[\sum f_{\nu}(\varrho) G(x, \varrho + \nu) = x^{\varrho}. \tag{16*.}\]
This is a simple verification of the formula derived above by a laborious computation.

\NFolio{F03}{235}If no root of the equation \(f(\varrho) = 0\) is a positive integer or zero, then every function of \(x\) that is single-valued and continuous in the neighborhood of the origin can be expanded in a series in the functions
\[G(x, 0), \quad G(x, 1), \quad \ldots\]
that converges inside a circle centered at the origin within which both the function to be expanded and the expansion functions are single-valued and continuous.

Berlin, April 15, 1873.

\UnitStart{F04}{1}{1873b. Irreducibility of Linear Differential Equations}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 76 (1873), pp.~236–270}
\NFolio{F04}{236}\ChapTitle{On the Concept of Irreducibility in the Theory of Linear Differential Equations}
\Center{(By Mr. \emph{G. Frobenius}.)}
\ShortRule
The general integral of an ordinary differential equation of the \(\lambda\)\textsuperscript{th} order depends not on one independent variable but on \(\lambda+1\). Of these, the one with respect to which the function sought is differentiated in the given equation is called the variable, while the remaining \(\lambda\), which do not enter the differential equation, are called arbitrary constants. For this reason we are accustomed to viewing a differential equation as the result of eliminating the arbitrary constants from a function and its derivatives.

More recently, however, a somewhat different view of differential equations has also gained ground. It was noticed that, if so imprecise an expression is allowed, the integrals of differential equations are usually multivalued to a greater degree than their coefficients; thus, to stay with the simplest case, the integrals of differential equations with single-valued coefficients are as a rule multivalued functions. We may therefore now also view differential equations as equations in whose coefficients the multivaluedness of the functions that satisfy them has been wholly or partly effaced, and which are therefore particularly well suited to defining multivalued functions.

On the first view, to integrate a differential equation of the \(\lambda\)\textsuperscript{th} order completely is to give an expression satisfying it that contains \(\lambda\) mutually independent arbitrary constants; on the second, it is to follow the course of the analytic functions that satisfy it throughout the plane, especially in the neighborhood of the values at which they branch or become discontinuous. The first task is of greater interest to applied analysis, the second to pure analysis. Still, there is no denying that the difference between the two views is not as great as it may seem, and concerns the form more than the substance.

\NFolio{F04}{237}My efforts to bring the concept of irreducibility—which is of such outstanding importance throughout mathematics, and especially in the theory of algebraic equations—into the theory of differential equations as well remained unsuccessful as long as I held to the earlier view. A comparison with algebraic equations will readily make clear why. As long as we view their left-hand sides as products of linear factors, they are always reducible. But if we start from an irrational number given in some way, for example by a periodic continued fraction, and ask which algebraic equations with rational coefficients it satisfies, we are led at once to call the one that occurs as a factor in all the others irreducible, and the others reducible.

Taking the second view of differential equations as my starting point, I call a differential equation whose coefficients are single-valued analytic functions defined in a certain part of the plane irreducible if it has no integral in common with any differential equation of lower order, or of lower degree at the same order, whose coefficients are single-valued analytic functions in the same part of the plane. By this definition, for example, every algebraic differential equation whose integrals include algebraic functions is reducible, since it has integrals in common with an algebraic differential equation of order zero.

But since little more is known of the general theory of differential equations than Mr. \emph{Weierstrass}'s theorem on the existence of their integrals, I will, to explain the concept of irreducibility, restrict myself, among differential equations of order higher than the first, to the only ones whose theory has been explored more thoroughly, the linear ones. And since, in introducing a new concept, I care less about generality than about precision, I will bring within the scope of my investigations only that remarkable class of homogeneous linear differential equations first studied by Mr. \emph{Fuchs} (this Journal, vol. 66, p. 146), whose integrals have only finitely many singular points and at each such point, \(a\), remain finite when multiplied by a finite power of \(x-a\) \(\left(\text{or } \frac{1}{x} \text{ for } a=\infty\right)\). If such an equation has an integral in common with another of the same kind but of lower \NFolio{F04}{238}order, it will be called reducible, and in the opposite case irreducible. Whenever I speak simply of a linear differential equation in what follows, I always mean an equation of this kind. But before I can go on to derive the properties of irreducible linear differential equations, I must prove two lemmas on which most of the further development rests.

\Head{\SecMark{F04-s1}{§ 1}§ 1.}
Let the functions \(y_1\), \(y_2\), \(\ldots\) \(y_\lambda\) be defined by \(\lambda\) series in positive integer powers of \(x-x_0\), all converging inside the circle of radius \(r\) drawn around the point \(x_0\). We then restrict the range of \(x\) for the time being to the disk bounded by this circle. If these functions satisfy a homogeneous linear equation with constant coefficients
\[c_1y_1+c_2y_2+\cdots+c_\lambda y_\lambda = 0,\]
then by differentiating it repeatedly and eliminating the constants \(c_1\), \(c_2\), \(\ldots\) \(c_\lambda\) from it and the first \(\lambda-1\) equations derived from it, we find that the determinant
\[D = \sum\pm y_1y_2^{(1)}\ldots y_\lambda^{(\lambda-1)}\]
vanishes, where \(y_\alpha^{(\beta)}\) denotes the \(\beta\)\textsuperscript{th} derivative of \(y_\alpha\). But the converse also holds: if the expression \(D\), which we will call \emph{the determinant of the functions} \(y_1\), \(y_2\), \(\ldots\) \(y_\lambda\), vanishes, then the \(\lambda\) functions satisfy a homogeneous linear equation with constant coefficients.

To prove this, first suppose that the minor of order \(\lambda-1\), \(D'\), which is the coefficient of \(y_\lambda^{(\lambda-1)}\) in the expansion of \(D\), does not vanish identically. When we then solve the \(\lambda-1\) homogeneous linear equations
\[\left\{\begin{array}{llll} z_1y_1 & +z_2y_2 & +\cdots+z_\lambda y_\lambda & = 0, \\ z_1y_1^{(1)} & +z_2y_2^{(1)} & +\cdots+z_\lambda y_\lambda^{(1)} & = 0, \\ \dots & \dots & \dots & \\ z_1y_1^{(\lambda-2)} & +z_2y_2^{(\lambda-2)} & +\cdots+z_\lambda y_\lambda^{(\lambda-2)} & = 0\end{array}\right. \tag{A.}\]
for the unknowns \(z_1\), \(z_2\), \(\ldots\) \(z_\lambda\), our hypothesis gives completely determined finite functions for the ratios
\[\frac{z_1}{z_\lambda}, \quad \frac{z_2}{z_\lambda}, \quad \ldots \quad \frac{z_{\lambda-1}}{z_\lambda}.\]
\NFolio{F04}{239}By the assumption \(D=0\), these must also satisfy the equation
\[z_1y_1^{(\lambda-1)}+z_2y_2^{(\lambda-1)}+\cdots+z_\lambda y_\lambda^{(\lambda-1)} = 0.\]
Taking this equation into account and differentiating the system of equations (A.), we get the following:
\[\left\{\begin{array}{llll} z'_1y_1 & +z'_2y_2 & +\cdots+z'_\lambda y_\lambda & = 0, \\ z'_1y_1^{(1)} & +z'_2y_2^{(1)} & +\cdots+z'_\lambda y_\lambda^{(1)} & = 0, \\ \dots & \dots & \dots & \\ z'_1y_1^{(\lambda-2)} & +z'_2y_2^{(\lambda-2)} & +\cdots+z'_\lambda y_\lambda^{(\lambda-2)} & = 0, \end{array}\right. \tag{B.}\]
where \(z'_\varkappa\) denotes the derivative of \(z_\varkappa\). But since equations (A.) completely determine the ratios
\[\frac{z_1}{z_\lambda}, \quad \frac{z_2}{z_\lambda}, \quad \ldots \quad \frac{z_{\lambda-1}}{z_\lambda},\]
the system of equations (B.), which is identical to (A.), must give the same values for the ratios
\[\frac{z'_1}{z'_\lambda}, \quad \frac{z'_2}{z'_\lambda}, \quad \ldots \quad \frac{z'_{\lambda-1}}{z'_\lambda},\]
or, for \(\varkappa=1,\penalty300  2,\penalty300  \ldots \lambda-1\), we must have
\[\frac{z_\varkappa}{z_\lambda}=\frac{z'_\varkappa}{z'_\lambda}, \quad \frac{d}{dx}\frac{z_\varkappa}{z_\lambda}=0, \quad \frac{z_\varkappa}{z_\lambda}=\frac{c_\varkappa}{c_\lambda},\]
where \(c_1\), \(c_2\), \(\ldots\) \(c_\lambda\) are constants, of which \(c_\lambda\) is arbitrary but nonzero. Hence the first equation of the system (A.) gives the relation
\[c_1y_1+c_2y_2+\cdots+c_\lambda y_\lambda = 0. \tag{C.}\]

If \(D'=0\) but the minor of order \(\lambda-2\), \(D''\), which is the coefficient of \(y_{\lambda-1}^{(\lambda-2)}\) in \(D'\), does not vanish identically, the same argument gives a relation of the form
\[c_1y_1+c_2y_2+\cdots+c_{\lambda-1}y_{\lambda-1} = 0,\]
in which \(c_{\lambda-1}\) is nonzero. Continuing the argument in this way, we prove that the assumption \(D=0\) always implies an equation of the form (C.) in which the constants \(c_1\), \(c_2\), \(\ldots\) \(c_\lambda\) do not all vanish, once we note that the equation \(y_1=0\) is of this form too.

In what follows, we will call several functions independent \NFolio{F04}{240}of one another if there is no homogeneous linear equation with constant coefficients relating them. We can then state the theorem:

\emph{If several functions are independent of one another, their determinant is nonzero; if, however, they are not independent of one another, their determinant is zero.}

So far this has been proved only for the interior of the circle of radius \(r\) drawn around the point \(x_0\). By a familiar theorem of the theory of functions, it follows that the result holds in all parts of the plane to which we can continue all \(\lambda\) functions, provided that by \(y_1\), \(y_2\), \(\ldots\) \(y_\lambda\) we always mean simultaneous values of these functions, that is, values they take when all are continued along the same path.

The theorem just proved is usually derived from the theory of linear differential equations. My aim here was to establish it independently of that theory.

\Head{\SecMark{F04-s2}{§ 2}§ 2.}
Again let one or more functions \(u\), \(v\), \(w\), \(\ldots\) be defined by series in positive integer powers of \(x-x_0\) that converge in the neighborhood of the point \(x_0\). We assume that they can be continued throughout the plane except for finitely many singular points and that at each singular point, \(a\), they remain finite when multiplied by a finite power of \(x-a\) \(\left(\text{or } \frac{1}{x} \text{ for } a=\infty\right)\). If we imagine the independent variable \(x\) traversing all possible closed paths from \(x_0\) that pass through no singular point, then the given function elements pass into all the distinct branches of the functions \(u\), \(v\), \(w\), \(\ldots\). We assume that these can all be written in the form
\[c_1y_1+c_2y_2+\cdots+c_\lambda y_\lambda,\]
where \(c_1\), \(c_2\), \(\ldots\) \(c_\lambda\) are constants and \(y_1\), \(y_2\), \(\ldots\) \(y_\lambda\) denote mutually independent branches of the functions \(u\), \(v\), \(w\), \(\ldots\); or, to put this condition, which will recur often in what follows, more briefly, we assume that among the distinct branches of the functions \(u\), \(v\), \(w\), \(\ldots\) there are only \(\lambda\) that are mutually independent.

\NFolio{F04}{241}Now if we set
\[\sum\pm yy_1^{(1)}\ldots y_\lambda^{(\lambda)} = Dy^{(\lambda)}+D_1y^{(\lambda-1)}+\cdots+D_\lambda y,\]
then \(D\), as the determinant of \(\lambda\) mutually independent functions, is nonzero, and the linear differential equation
\[P = y^{(\lambda)}+\frac{D_1}{D}y^{(\lambda-1)}+\cdots+\frac{D_\lambda}{D}y = 0\]
has as particular integrals the functions \(y_1\), \(y_2\), \(\ldots\) \(y_\lambda\) and thus also their linear combinations \(u\), \(v\), \(w\), \(\ldots\). If \(x\) traverses any closed path, \(y_\varkappa\) passes by hypothesis into an expression of the form
\[c_{\varkappa1}y_1+c_{\varkappa2}y_2+\cdots+c_{\varkappa\lambda}y_\lambda,\]
and hence, by the multiplication theorem for determinants, \(D\), \(D_1\), \(\ldots\) \(D_\lambda\) pass into themselves multiplied by the determinant
\[C = \sum\pm c_{11}c_{22}\ldots c_{\lambda\lambda}.\]

If the constant \(C\) had the value zero for any of the closed paths that \(x\) can traverse, then along that path \(D\) would pass into \(CD=0\), and so one branch of the function \(D\) would vanish identically. But then the analytic function \(D\) would have to be zero altogether, which is impossible. Since, then, \(C\) has a definite, nonzero, finite value for each path, we can reduce the fraction \(\frac{CD_\varkappa}{CD}\) by canceling \(C\), so the coefficients of the linear differential equation \(P=0\) are single-valued functions of \(x\). But since they, like \(u\), \(v\), \(w\), \(\ldots\), remain finite at each point, \(a\), when multiplied by a finite power of \(x-a\) \(\left(\text{or } \frac{1}{x} \text{ for } a=\infty\right)\), they must be rational functions of \(x\). Since their denominators, taken together, cannot vanish at infinitely many points, the differential equation \(P=0\) has only finitely many singular points\Fn{The singular points of a linear differential equation are not the same as the singular points of the functions that satisfy it. At the latter points the integrals cease to admit expansions in positive integer powers of the increment of the argument; at the former, if the coefficient of the highest derivative is equal to one, the coefficients cease to admit such expansions. Besides the singular points of the integrals, the singular points of the differential equation include the apparent singular points. (Cf. Mr. \emph{Fuchs}'s paper, this Journal, vol. 68, p. 378.)} and so, because of the nature \NFolio{F04}{242}of its integrals, it has the form
\[y^{(\lambda)}+\frac{p_1}{p}y^{(\lambda-1)}+\frac{p_2}{p^2}y^{(\lambda-2)}+\cdots+\frac{p_\lambda}{p^\lambda}y = 0,\]
where \(p\), \(p_1\), \(\ldots\) \(p_\lambda\) are polynomials, \(p\) has no square divisor, and \(p_\varkappa\), if \(p\) is of the \(\mu\)\textsuperscript{th} degree, does not exceed the \(\varkappa(\mu-1)\)\textsuperscript{th} degree. This proves the theorem:

\emph{If several analytic functions that can be continued throughout the plane have only finitely many singular points and at each of them remain finite when multiplied by a finite power of the increment of the argument, and if among their distinct branches there are only \(\lambda\) that are mutually independent, then they satisfy a linear differential equation of the \(\lambda\)\textsuperscript{th} order.}

Functions of this kind are, for example, the roots of an algebraic equation whose coefficients are rational functions of one variable. For these, then, we have the theorem:

\emph{If the roots of an algebraic equation can be expressed linearly with constant coefficients in terms of \(\lambda\) of them but not of fewer than \(\lambda\), then they satisfy a linear differential equation of the \(\lambda\)\textsuperscript{th} order.}

Conversely, we can ask under what conditions a linear differential equation has algebraic integrals. If a differential equation is satisfied by a root \(y\) of an irreducible algebraic equation between \(x\) and \(y\), it must also be satisfied by all the distinct branches of the function \(y\), that is, by all the roots of that irreducible equation. If these can be expressed linearly, with constant coefficients, in terms of \(\mu\) of them, then \(y\) satisfies a linear differential equation of the \(\mu\)\textsuperscript{th} order that has only algebraic integrals, whereas the given differential equation may have others as well. The question whether a linear differential equation can be integrated by algebraic functions thus breaks up into two questions: whether a linear differential equation has integrals in common with another of lower order, and whether it has only algebraic functions as integrals\Fn{Cf. \emph{Abel}, oeuvres complètes, Tom. II., pag. 189.}. And it is to the first of these problems that I wish to draw attention in this paper.

\NFolio{F04}{243}\Head{\SecMark{F04-s3}{§ 3}§ 3.}
After these preliminary theorems, we turn to explaining the concept of an irreducible linear differential equation as defined in the introduction.

Among all the branches of a function satisfying a linear differential equation of the \(\lambda\)\textsuperscript{th} order with single-valued coefficients, there can be no more than \(\lambda\) that are mutually independent. If there are only \(\mu\) such branches, with \(\mu<\lambda\), then by the theorem developed in \Go{en-F04-s2}{§ 2} the function satisfies a linear differential equation of the \(\mu\)\textsuperscript{th} order, so the given differential equation of the \(\lambda\)\textsuperscript{th} order is reducible. Conversely, it follows that:

I. \emph{The number of mutually independent branches of \emph{every} particular integral of an irreducible linear differential equation is exactly equal to the order of the differential equation.}

But if the differential equation of the \(\lambda\)\textsuperscript{th} order is reducible and has an integral in common with one of the \(\mu\)\textsuperscript{th} order \((\mu<\lambda)\), then, since this function satisfies a linear differential equation of the \(\mu\)\textsuperscript{th} order, there are no more than \(\mu\) mutually independent branches among its distinct branches, and so certainly fewer than \(\lambda\). From this we conclude:

II. \emph{Among the integrals of a reducible linear differential equation there are always some among whose distinct branches there are fewer mutually independent ones than the order of the differential equation indicates.}

If a function \(y\) satisfies a linear differential equation, all the distinct branches of this function satisfy it as well. Suppose \(y\) is an integral of an irreducible differential equation of the \(\mu\)\textsuperscript{th} order. Then among its distinct branches there are exactly \(\mu\) mutually independent ones, \(y_1\), \(y_2\), \(\ldots\) \(y_\mu\), in terms of which all the others can be expressed linearly. If \(y\) also satisfies another differential equation, of the \(\lambda\)\textsuperscript{th} order, then \(y_1\), \(y_2\), \(\ldots\) \(y_\mu\) must satisfy it too, and so must the expression \(c_1y_1+c_2y_2+\cdots+c_\mu y_\mu\), with entirely arbitrary constants \(c_1\), \(c_2\), \(\ldots\) \(c_\mu\), that is, the general integral of the irreducible differential equation. Thus we have the theorem:

III. \emph{If a linear differential equation shares \emph{one} integral with an irreducible one, it also shares \emph{all} the integrals of the latter.}

If a differential equation of the \(\lambda\)\textsuperscript{th} order is reducible, it has an integral \(y\) in common with one of the \(\mu\)\textsuperscript{th} \NFolio{F04}{244}order \((\mu<\lambda)\). The distinct branches of this function can be expressed linearly in terms of some of their number, \(y_1\), \(y_2\), \(\ldots\) \(y_\nu\), that are mutually independent. Their number \(\nu\) can be at most \(\mu\). Then, by the theorem of \Go{en-F04-s2}{§ 2}, \(y\) satisfies a differential equation of the \(\nu\)\textsuperscript{th} order whose general integral is \(c_1y_1+c_2y_2+\cdots+c_\nu y_\nu\). But \(y_1\), \(y_2\), \(\ldots\) \(y_\nu\) must satisfy every differential equation that \(y\) satisfies. Thus \(c_1y_1+c_2y_2+\cdots+c_\nu y_\nu\) satisfies the reducible differential equation of the \(\lambda\)\textsuperscript{th} order. From this follows the theorem:

IV. \emph{If a linear differential equation is reducible, there is a linear differential equation of lower order \emph{all} of whose integrals it shares.}

The latter may in turn be reducible. Then there is again a linear differential equation of lower order all of whose integrals it shares, and if this one is not yet irreducible, there is one for it too. But since the orders of these different differential equations form a decreasing sequence that can have no more than \(\lambda\) terms, we conclude:

V. \emph{If a linear differential equation is reducible, there are one or more irreducible differential equations all of whose integrals it shares.}

Let me point out at once, however, that here, unlike with reducible algebraic equations, there need not always be \emph{several} irreducible differential equations all of whose integrals a reducible one shares, and that if there are several, the sum of their orders can be less than the order of the reducible differential equation.

\Head{\SecMark{F04-s4}{§ 4}§ 4.}
If the linear differential equation \(P=0\) has all integrals in common with the linear differential equation \(Q=0\) of lower order, then, since it also has integrals that do not make \(Q\) vanish, it can also have singular points at which the denominators of the coefficients of \(Q\) do not vanish. But conversely, the differential equation \(Q=0\) too, even though all its integrals satisfy the equation \(P=0\), can have singular points at which the coefficients of \(P\) do not become infinite. If \(a\) is such a point, then to be sure no integral of the differential equation \(Q=0\) can become discontinuous or branch there, since otherwise an integral of \(P=0\) \NFolio{F04}{245}too, and consequently this differential equation itself, would have a singular point at \(a\). Hence \(a\) must be an apparent singular point of the differential equation \(Q=0\).

The difference between a nonsingular point and an apparent singular point of a differential equation \(Q=0\) of order \(\mu\) is, as is well known, this: at a nonsingular point \(a\) one can find \(\mu\) integrals whose expansions in positive integral powers of \(x-a\) begin in turn with
\[(x-a)^0, \quad (x-a)^1, \quad \ldots \quad (x-a)^{\mu-1},\]
but at an apparent singular point \(a\) one can find \(\mu\) integrals whose expansions in positive integral powers of \(x-a\) begin with
\[(x-a)^{\varrho_1}, \quad (x-a)^{\varrho_2}, \quad \ldots \quad (x-a)^{\varrho_\mu},\]
where the positive integers \(\varrho_1\), \(\varrho_2\), \(\ldots\) \(\varrho_\mu\), which are different from one another, do not coincide with the numbers \(0\), \(1\), \(\ldots\) \(\mu-1\), and so are not all smaller than \(\mu\). If
\[Q = y^{(\mu)}+q_1y^{(\mu-1)}+\cdots+q_\mu y\]
and
\[f(x, \varrho) = \varrho(\varrho-1)\ldots(\varrho-\mu+1)+(x-a)q_1\varrho(\varrho-1)\ldots(\varrho-\mu+2)+\cdots+(x-a)^\mu q_\mu,\]
then \(\varrho_1\), \(\varrho_2\), \(\ldots\) \(\varrho_\mu\) are the roots of the equation of degree \(\mu\)
\[f(a, \varrho) = 0,\]
which Mr. \emph{Fuchs} calls the \emph{determining fundamental equation} belonging to the singular point \(a\). If one of its roots is greater than \(\lambda-1\), then \(a\) is an apparent singular point for the differential equation \(P=0\) of order \(\lambda\) as well. This gives the theorem:

I. \emph{If a linear differential equation has all integrals in common with another of lower order, then all singular points of the latter that are not at the same time singular points of the former are apparent singular points for which the roots of the corresponding determining fundamental equation are smaller than the order of the first differential equation.}

If a differential equation is reducible, there is a differential equation of lower order with which it has all integrals in common. Now in the neighborhood of a singular point \(a\) the latter always has integrals that go over into themselves, multiplied by a constant, when the variable makes a circuit around the point \(a\). Hence one of those integrals of the reducible differential \NFolio{F04}{246}equation that have this same property must satisfy a differential equation of lower order. The number of these integrals is in general finite, if two integrals whose quotient is constant are not counted as different. Unless the reducible differential equation happens to be an exception to this rule, one can therefore name a definite number of its integrals among which those that satisfy a differential equation of lower order must be found. Since this general case thus deserves special attention, we set ourselves the task of finding the conditions under which it suffers no exception.

If an integral of a linear differential equation of order \(\lambda\) goes over into itself, multiplied by \(r\), when \(x\) makes a circuit around \(a\), then \(r\) is a root of a certain equation of degree \(\lambda\), which Mr. \emph{Fuchs} calls the fundamental equation belonging to the singular point \(a\). If \(r\) is a simple root of it, there is only a single integral that is multiplied by \(r\) when the variable makes a circuit around \(a\) (cf. the paper of Mr. \emph{Fuchs}, this Journal, vol. 66, p. 132, in particular the system of equations \Go{en-q-F04-7-5}{(5.)}). But if \(r\) is a \((\varkappa+1)\)-fold root, then exactly \(\varkappa+1\) mutually independent integrals correspond to it. In the neighborhood of \(a\) these have the form
\[y = \varphi_0+\varphi_1\log(x-a)+\cdots+\varphi_\varkappa(\log(x-a))^\varkappa,\]
where \(\varphi_0\), \(\varphi_1\), \(\ldots\) \(\varphi_\varkappa\) are functions that go over into themselves, multiplied by \(r\), when \(x\) makes a circuit around \(a\), and some of which may also vanish identically. The exponent of the highest power of \(\log(x-a)\) that actually occurs in these integrals cannot be greater than \(\varkappa\). If it is equal to \(\varkappa\), then only a single integral in which no logarithms occur corresponds to the root \(r\).

Before proving this assertion we make a general remark. If \(y_\mu\) is an integral of the form
\[y_\mu = \varphi_{\mu,0}+\varphi_{\mu,1}\log(x-a)+\cdots+\varphi_{\mu,\mu}(\log(x-a))^\mu,\]
where \(\varphi_{\mu,\mu}\) is different from zero, then \(y_\mu\) goes over into \(r(y_\mu+2\pi i\mu y_{\mu-1})\) when \(x\) makes a circuit around \(a\), where
\[y_{\mu-1} = \varphi_{\mu-1,0}+\varphi_{\mu-1,1}\log(x-a)+\cdots+\varphi_{\mu-1,\mu-1}(\log(x-a))^{\mu-1}\]
and \(\varphi_{\mu-1,\mu-1}=\varphi_{\mu,\mu}\), and is therefore different from zero. Since \(y_{\mu-1}\) must also be an integral of the differential equation, we conclude: \NFolio{F04}{247}If to the root \(r\) there corresponds an integral in which the highest power of \(\log(x-a)\) that occurs is the \(\mu\)\textsuperscript{th}, then to it there also corresponds an integral in which this power is the \(\nu\)\textsuperscript{th}, where \(\nu\) can be any number from \(0\) to \(\mu-1\).

If, therefore, to the root \(r\) there corresponds an integral in which the highest power of \(\log(x-a)\) that appears is the \(\varkappa\)\textsuperscript{th}, then to it there correspond \(\varkappa+1\) integrals, \(y_0\), \(y_1\), \(\ldots\) \(y_\varkappa\), in which this power is in turn the \(0\)\textsuperscript{th}, \(1\)\textsuperscript{st}, \(\ldots\) \(\varkappa\)\textsuperscript{th}, and which are for that reason independent of one another. Since no more than \(\varkappa+1\) mutually independent integrals correspond to a \((\varkappa+1)\)-fold root \(r\), every integral \(y'_0\) that goes over into itself, multiplied by \(r\), when \(x\) makes a circuit around \(a\) must be representable in the form
\[y'_0 = c_0y_0+c_1y_1+\cdots+c_\varkappa y_\varkappa.\]
Comparing the coefficients of \((\log(x-a))^\varkappa\) on the two sides of this equation, one sees that \(c_\varkappa=0\); comparing then those of \((\log(x-a))^{\varkappa-1}\), one finds that \(c_{\varkappa-1}=0\) too, and so on. Hence \(y'_0=c_0y_0\), and so is not different from \(y_0\).

Conversely, for the differential equation to have only a single integral that goes over into itself when \(x\) makes a circuit around \(a\), multiplied by the \((\varkappa+1)\)-fold root \(r\) of the fundamental equation belonging to \(a\), the exponent of the highest power of \(\log(x-a)\) that occurs in the integrals corresponding to the root \(r\) must not be smaller than \(\varkappa\). To prove this, let \(y_0\) be the integral that is multiplied by \(r\) when \(x\) makes a circuit around \(a\). If \(\varkappa>0\), the differential equation must have still other integrals belonging to the root \(r\), and since \(y_0\) is to be the only integral of its kind, these must contain logarithms. But by the remark made above, if any integrals with logarithms correspond to the root \(r\) at all, there must also be one among them of the form
\[y_1 = \varphi_{1,0}+\varphi_{1,1}\log(x-a).\]
By a theorem of Mr. \emph{Fuchs} (this Journal, vol. 68, p. 356) the coefficient of the highest power of \(\log(x-a)\) that appears in an integral likewise satisfies the differential equation, and it is multiplied by \(r\) when \(x\) makes a circuit around \(a\); so, if the constant factor contained in \(y_1\) is suitably chosen, we must have \(\varphi_{1,1}=y_0\) and hence
\[y_1 = \varphi_{1,0}+y_0\log(x-a).\]
If there is yet a second integral in which the highest \NFolio{F04}{248}power of \(\log(x-a)\) that occurs is the first, it has the form
\[y'_1 = \varphi'_{1,0}+y_0\log(x-a).\]
Hence
\[y'_1-y_1=\varphi'_{1,0}-\varphi_{1,0}=c_0y_0,\]
because this difference of two integrals satisfies the differential equation and is multiplied by \(r\) when \(x\) makes a circuit around \(a\). Every integral corresponding to the root \(r\) that contains \(\log(x-a)\) only to the first power can therefore be expressed linearly by \(y_0\) and \(y_1\). But if \(\varkappa>1\), then more than two mutually independent integrals correspond to the root \(r\). In these, then, higher powers of \(\log(x-a)\) must appear, and consequently there is also one among them of the form
\[y_2 = \varphi_{2,0}+\varphi_{2,1}\log(x-a)+y_0(\log(x-a))^2.\]
If
\[y'_2 = \varphi'_{2,0}+\varphi'_{2,1}\log(x-a)+y_0(\log(x-a))^2\]
is a second one of the same form, then
\[y'_2-y_2=(\varphi'_{2,0}-\varphi_{2,0})+(\varphi'_{2,1}-\varphi_{2,1})\log(x-a)=c_0y_0+c_1y_1.\]
Hence all integrals that contain \(\log(x-a)\) at most to the second power can be expressed linearly by \(y_0\), \(y_1\), \(y_2\). Continuing to reason in this way, one sees that if only a single integral without logarithms is to correspond to the root \(r\), the highest power of \(\log(x-a)\) that occurs in the integrals corresponding to the root \(r\) must be the \(\varkappa\)\textsuperscript{th}. We can therefore state the theorem:

II. \emph{For a linear differential equation to have only a finite number of integrals that go over into themselves, multiplied by a constant, when the variable \(x\) makes a circuit around a singular point \(a\), it is necessary and sufficient either that the roots of the fundamental equation belonging to the point \(a\) are all different from one another, or that the highest power of \(\log(x-a)\) that actually occurs in the integrals corresponding to a \((\varkappa+1)\)-fold root is the \(\varkappa\)\textsuperscript{th}.}

If one now recalls the starting point of this whole development, one arrives at the theorem:

III. \emph{If the roots of the fundamental equation that belongs to a singular point \(a\) of a reducible linear differential equation are all different from one another, or if the highest power of \(\log(x-a)\) that occurs in the integrals corresponding to a \((\varkappa+1)\)-fold root} \emph{is \NFolio{F04}{249}the \(\varkappa\)\textsuperscript{th}, then one of the integrals that contain no logarithms in the neighborhood of \(a\), and whose number is at most equal to the order of the differential equation, must satisfy a differential equation of lower order.}

Now if one can integrate a differential equation of order \(\lambda\) that has a singular point of the kind described, that is, if one is able to follow the course of its integrals through the whole plane, then this theorem puts one in a position to decide the question whether it is reducible or irreducible. For one has only to find out whether, among the integrals that go over into themselves, multiplied by a constant, when \(x\) makes a circuit around \(a\), there is one whose different branches include fewer than \(\lambda\) that are independent of one another. To carry out this investigation one needs to know only the linear relations that hold between the integrals of the different fundamental systems corresponding to the individual singular points\Fn{On these relations cf. the paper of Mr. \emph{Fuchs}, this Journal, vol. 75, p. 212.}.

The condition for a given differential equation of order \(\lambda\) to have all integrals in common with one of order \(\mu\) can be stated in an especially simple way when none of the fundamental equations belonging to the singular points has multiple roots. Connect one branch point \(a\) with all the others by lines \(L\) that do not pass through any branch point. The system of integrals that go over into themselves on a circuit around a branch point, multiplied by the different roots of the fundamental equation belonging to it, is completely determined under the assumption made; it will be called the fundamental system corresponding to this singular point. Let \(y_1\), \(y_2\), \(\ldots\) \(y_\lambda\) be the integrals of the fundamental system belonging to the branch point \(a\), and \(z_1\), \(z_2\), \(\ldots\) \(z_\lambda\) those of the one belonging to another, \(b\), and let \(y_\varkappa\), when it is continued from \(a\) along the line \(L\) leading to \(b\), change into \(c_{\varkappa,1}z_1+c_{\varkappa,2}z_2+\cdots+c_{\varkappa,\lambda}z_\lambda\). Then among these \(\lambda\) linear expressions there must be \(\mu\) that contain only \(\mu\) of the \(\lambda\) functions \(z_1\), \(z_2\), \(\ldots\) \(z_\lambda\); or, if the notation for the integrals is suitably chosen, continuation along the line \(L\) must take
\[\begin{array}{ccl} y_1 & \text{into} & c_{1,1}z_1+c_{1,2}z_2+\cdots+c_{1,\mu}z_\mu, \\ y_2 & \text{into} & c_{2,1}z_1+c_{2,2}z_2+\cdots+c_{2,\mu}z_\mu, \\ \dots & \dots & \dots \\ y_\mu & \text{into} & c_{\mu,1}z_1+c_{\mu,2}z_2+\cdots+c_{\mu,\mu}z_\mu,\end{array}\]
\NFolio{F04}{250}while the coefficients \(c_{1,\mu+1}\), \(c_{1,\mu+2}\), \(\ldots\) \(c_{1,\lambda}\), \(c_{2,\mu+1}\), \(\ldots\) \(c_{\mu,\lambda}\) all vanish. That this condition is fulfilled for the passage from \(a\) to every other branch point, made along the lines \(L\), is necessary and sufficient for the given differential equation of order \(\lambda\) to have all integrals in common with one of order \(\mu\).

That this condition is necessary follows from the theorem developed above: since none of the fundamental equations belonging to the branch points has multiple roots, \(\mu\) of the integrals of the fundamental system corresponding to each singular point must, by that theorem, satisfy the differential equation of order \(\mu\). But that it is also sufficient one sees by taking any closed path that starts from a point \(a'\) in the neighborhood of \(a\) and replacing it, by \emph{Puiseux}'s method, by a series of elementary contours, that is, of closed stretches that lead from \(a'\) along the line \(L\) connecting \(a\) with another branch point \(b\) to a point \(b'\) of this path lying just before \(b\), then from \(b'\) in a very small circle around \(b\), and finally from \(b'\) along \(L\) back to \(a'\).

If, accordingly, neither of the fundamental equations belonging to two singular points of a linear differential equation of order \(\lambda\) has multiple roots, and if, in the linear relations that, for a particular connection of these two points, express the integrals of the fundamental system corresponding to the one by the integrals of the fundamental system corresponding to the other, none of the \(\lambda^2\) coefficients vanishes, then the differential equation is irreducible. This is already the case when, among the linear expressions for the \(\lambda\) integrals of the fundamental system corresponding to the first point, one cannot find \(\mu\) \((\mu=1,\penalty300  2,\penalty300  \ldots \lambda-1)\) that contain only \(\mu\) of the integrals of the one corresponding to the second point.

\Head{\SecMark{F04-s5}{§ 5}§ 5.}
As an example of the solution just developed for the problem we set, I will treat the differential equation
\[x(1-x)y''+(\gamma-(\alpha+\beta+1)x)y'-\alpha\beta y = 0,\]
which is satisfied by the hypergeometric series
\[F(\alpha, \beta, \gamma, x) = 1+\frac{\alpha\beta}{\gamma}x+\frac{\alpha(\alpha+1)\beta(\beta+1)}{\gamma(\gamma+1)1\ldotp 2}x^2+\cdots.\]
Its singular points are the points \(0\), \(\infty\) and \(1\). So that \NFolio{F04}{251}logarithms do not appear in the expansions of the integrals at any of them, we assume that \(\gamma\), \(\alpha+\beta-\gamma\) and \(\alpha-\beta\) are not integers. Then none of the fundamental equations belonging to the branch points has multiple roots. The fundamental systems corresponding to the singular points are formed\Fn{The properties of the hypergeometric series used here are found in the paper of Mr. \emph{Kummer}, this Journal, vol. 15, pp. 52--60, and in \emph{Gauss}'s Werke, vol. 3, pp. 207--220.}

for the value \(\infty\) by the integrals
\[v=\left(\frac{1}{x}\right)^\alpha F\left(\alpha, \alpha-\gamma+1, \alpha-\beta+1, \frac{1}{x}\right), \quad v'=\left(\frac{1}{x}\right)^\beta F\left(\beta, \beta-\gamma+1, \beta-\alpha+1, \frac{1}{x}\right),\]

for the value \(0\) by
\[u=F(\alpha, \beta, \gamma, x), \quad u'=x^{1-\gamma}F(\alpha-\gamma+1, \beta-\gamma+1, 2-\gamma, x),\]

for the value \(1\) by
\[w=F(\alpha, \beta, \alpha+\beta-\gamma+1, 1-x), \quad w'=(1-x)^{\gamma-\alpha-\beta}F(\gamma-\alpha, \gamma-\beta, \gamma-\alpha-\beta+1, 1-x).\]

To be able to define these functions uniquely, we exclude the negative axis of abscissas from the domain of the variable \(x\) (or \(1-x\) for \(w\) and \(w'\)) by making a cut along it through the plane of construction. In the surface that arises in this way the function \(\log(x)\) is uniquely defined if it is given the value \(0\) at the point \(1\), and so is the function \(x^n\), even for fractional and irrational values of the exponent, if one takes for it the value determined by the equation
\[x^n = e^{n\log x}.\]
For the point \(a\) we choose the point \(1\), because the region of convergence of the series \(w\) and \(w'\) has a piece in common both with that of the series \(u\) and \(u'\) and with that of the series \(v\) and \(v'\). For this reason it is also unnecessary here to connect the point \(1\) with the points \(0\) and \(\infty\) by lines. Between the integrals of the fundamental systems corresponding to the different singular points the following relations then hold:
\[\begin{aligned} w &= \frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}u+\frac{\Pi(\alpha+\beta-\gamma)\Pi(\gamma-2)}{\Pi(\alpha-1)\Pi(\beta-1)}u', \\ w' &= \frac{\Pi(\gamma-\alpha-\beta)\Pi(-\gamma)}{\Pi(-\alpha)\Pi(-\beta)}u+\frac{\Pi(\gamma-\alpha-\beta)\Pi(\gamma-2)}{\Pi(\gamma-\alpha-1)\Pi(\gamma-\beta-1)}u', \\ w &= \frac{\Pi(\alpha+\beta-\gamma)\Pi(\beta-\alpha-1)}{\Pi(\beta-\gamma)\Pi(\beta-1)}v+\frac{\Pi(\alpha+\beta-\gamma)\Pi(\alpha-\beta-1)}{\Pi(\alpha-\gamma)\Pi(\alpha-1)}v', \\ w' &= \frac{\Pi(\gamma-\alpha-\beta)\Pi(\beta-\alpha-1)}{\Pi(-\alpha)\Pi(\gamma-\alpha-1)}v+\frac{\Pi(\gamma-\alpha-\beta)\Pi(\alpha-\beta-1)}{\Pi(-\beta)\Pi(\gamma-\beta-1)}v'. \end{aligned}\]

\NFolio{F04}{252}These equations are valid for all points of the pieces of surface that are common to the regions of convergence of the series on their right and on their left sides.

For the given differential equation of the second order to be reducible, that is, to have an integral in common with one of the first order, one of the coefficients must vanish either in each of the two expressions for \(w\) or in each of the two expressions for \(w'\). Since \(\Pi(x)\) does not vanish for any finite value of \(x\) and becomes infinitely large for all negative integers, a mere glance at the equations above shows that this condition is fulfilled if either \(\alpha\) (or \(\beta\)) or \(\gamma-\alpha\) (or \(\gamma-\beta\)) is an integer. If \(\nu\) denotes a positive integer or zero, the given differential equation is accordingly reducible in the following eight cases:

1) \(\alpha=\nu+1\). By the well-known relation
\[F(\alpha, \beta, \gamma, x) = (1-x)^{\gamma-\alpha-\beta}F(\gamma-\alpha, \gamma-\beta, \gamma, x)\]
the integral is
\[u'=x^{1-\gamma}F(\alpha-\gamma+1, \beta-\gamma+1, 2-\gamma, x)=x^{1-\gamma}(1-x)^{\gamma-\alpha-\beta}F(1-\alpha, 1-\beta, 2-\gamma, x).\]

But since \(1-\alpha=-\nu\), the series \(F(1-\alpha,\penalty300  1-\beta,\penalty300  2-\gamma,\penalty300  x)\) breaks off and represents a polynomial of degree \(\nu\). The equation
\[F(1-\alpha, 1-\beta, 2-\gamma, x) = 0\]
has no multiple roots, as one can see from the linear differential equation of the second order that its left side satisfies. Hence
\[u' = Cx^{1-\gamma}(1-x)^{\gamma-\alpha-\beta}(x-a_1)(x-a_2)\ldots(x-a_\nu),\]
where the quantities \(0\), \(1\), \(a_1\), \(a_2\), \(\ldots\) \(a_\nu\) are all different from one another. The points \(a_1\), \(a_2\), \(\ldots\) \(a_\nu\) are the apparent singular points of the differential equation of the first order that is satisfied by the integrals \(u'\), \(v'\) and \(w'\), which differ only by constant factors. The exponents to which the integral of the linear differential equation of the first order belongs in the neighborhoods of these points are, by the theorem developed above, smaller than the order of the reducible differential equation, and so are all equal to \(1\).

2) \(\alpha=-\nu\). In this case
\[u = F(\alpha, \beta, \gamma, x)\]
is a polynomial of degree \(\nu\), and the linear differential equation of the first order that \(u\), \(v\) and \(w\) satisfy has only apparent singular points.

\NFolio{F04}{253}3) \(\gamma-\alpha=\nu+1\). In this case
\[u' = x^{1-\gamma}F(\alpha-\gamma+1, \beta-\gamma+1, 2-\gamma, x),\]
together with \(v\) and \(w\), is the integral of the differential equation of the first order.

4) \(\gamma-\alpha=-\nu\). In this case
\[w' = (1-x)^{\gamma-\alpha-\beta}F(\gamma-\alpha, \gamma-\beta, \gamma-\alpha-\beta+1, 1-x),\]
together with \(u\) and \(v'\), satisfies the differential equation of the first order.

The interchange of \(\alpha\) and \(\beta\), which leaves the differential equation unchanged, gives the other four cases from these. The conditions we have found can be summed up as follows:

I. \emph{For Gauss's differential equation to be reducible, it is necessary and sufficient that one of the hypergeometric series with the fourth element \(x\), \(1-x\), \(\frac{1}{x}\), \(\frac{1}{1-x}\), \(\frac{x-1}{x}\), \(\frac{x}{x-1}\) which, multiplied by a power of \(x\) or \(1-x\), satisfy it, consists of only a finite number of terms.}

To put the meaning of this condition in a brighter light, we will treat as a second example the general differential equation of the second order with three singular points, but in doing so take a different route, one that does not presuppose knowledge of the relations that hold between the integrals of the fundamental systems corresponding to the different branch points. This differential equation, which was first completely integrated by \emph{Riemann} (Beiträge zur Theorie der durch die \emph{Gauss}sche Reihe \(F(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  x)\) darstellbaren Functionen \textup{[Contributions to the Theory of the Functions Representable by Gauss's Series \(F(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  x)\)]}), has the remarkable property that its constants are completely determined when the exponents are given to which the integrals of the fundamental systems corresponding to the singular points belong. (Cf. the paper of Mr. \emph{Fuchs}, this Journal, vol. 66, p. 160.) By a linear transformation of the independent variable one can always move the three singular points to the points \(0\), \(\infty\) and \(1\). If then \(\alpha\) and \(\alpha'\) are the roots of the determining fundamental equation belonging to \(0\), \(\beta\) and \(\beta'\) those of the one belonging to \(\infty\), \(\gamma\) and \(\gamma'\) those of the one belonging to \(1\), the differential equation has the form
\[\Shrink{0.897}{\begin{aligned} & x^2(1-x)^2y''-((\alpha+\alpha'-1)+(\beta+\beta'+1)x)x(1-x)y' \\ & \qquad +(\alpha\alpha'+(\gamma\gamma'-\alpha\alpha'-\beta\beta')x+\beta\beta'x^2)y = 0. \end{aligned}}\]
By a theorem of Mr. \emph{Fuchs} (this Journal, vol. 66, pp. 142 and 145), \NFolio{F04}{254}the sum of the roots of the determining fundamental equations belonging to the singular points is, for a differential equation of order \(\lambda\) with \(\mu\) finite singular points, equal to \((\mu-1)\frac{\lambda(\lambda-1)}{2}\). Hence we must have
\[\alpha+\alpha'+\beta+\beta'+\gamma+\gamma' = 1.\]
An integral of a linear differential equation of the first order goes over into itself, multiplied by a constant, on every closed path. Hence a linear combination of the two integrals of the fundamental system belonging to a singular point, with two coefficients that are both different from zero, cannot satisfy a differential equation of the first order, unless the difference of the two exponents is an integer and the expansions of the integrals nevertheless contain no logarithms. So if the given differential equation is reducible, one sees from this that, whether that difference is an integer or not, the one of its integrals that satisfies a differential equation of the first order must always belong to one of the two exponents corresponding to the singular point. Let the notation for the roots of the determining fundamental equations belonging to the singular points be so chosen that the integral satisfying the differential equation of the first order belongs, in the neighborhoods of the points \(0\), \(\infty\), \(1\), to the exponents \(\alpha\), \(\beta\), \(\gamma\).

The general form of a differential equation of the first order is
\[y'-\left(\frac{\alpha_1}{x-a_1}+\frac{\alpha_2}{x-a_2}+\cdots+\frac{\alpha_\mu}{x-a_\mu}\right)y = 0,\]
and that of its integral is therefore
\[y = C(x-a_1)^{\alpha_1}(x-a_2)^{\alpha_2}\ldots(x-a_\mu)^{\alpha_\mu}.\]
Its singular points are the points \(a_1\), \(a_2\), \(\ldots\) \(a_\mu\), \(\infty\). If \(\alpha_0\) is the exponent that belongs to the point \(\infty\), then
\[\alpha_0+\alpha_1+\cdots+\alpha_\mu = 0.\]
The differential equation of the first order with which the given one has an integral in common can have, besides the points \(0\), \(\infty\) and \(1\), only apparent singular points, whose exponents must be smaller than \(2\) and so equal to \(1\). Hence its integral has the form
\[y = Cx^\alpha(1-x)^\gamma(x-a_1)(x-a_2)\ldots(x-a_\nu),\]
where the quantities \(0\), \(1\), \(a_1\), \(\ldots\) \(a_\nu\) are all different from one another.

\NFolio{F04}{255}Since the exponent \(\beta\) belongs to the point \(\infty\), and the sum of all the exponents must be equal to zero, we have
\[\alpha+\beta+\gamma+\nu = 0\]
and hence
\[\alpha+\beta+\gamma=-\nu, \quad \alpha'+\beta'+\gamma'=\nu+1.\]
This, then, is the necessary condition for the given differential equation to be reducible. To show that it is also sufficient, we make the substitution
\[y = x^\alpha(1-x)^\gamma z.\]

Then for \(z\) one gets a linear differential equation of the second order with the three singular points \(0\), \(\infty\) and \(1\). If \(a\) and \(a'\), \(b\) and \(b'\), \(c\) and \(c'\) are the corresponding exponents, then
\[a+b+c=-\nu, \quad a'+b'+c'=\nu+1,\]
and since moreover
\[a=0, \quad a'=\alpha'-\alpha, \quad c=0, \quad c'=\gamma'-\gamma,\]
we must have
\[b=-\nu, \quad b'=\beta'-\beta-\nu.\]
Hence the differential equation that \(z\) satisfies reads
\[x(1-x)z''+((\alpha-\alpha'+1)-(-\nu+\beta'-\beta-\nu+1)x)z'-(-\nu)(\beta'-\beta-\nu)z = 0.\]

It is satisfied by the integral (cf. the paper of \emph{Riemann}, Art. VIII, p. 21)
\[u = F(-\nu, \beta'-\beta-\nu, \alpha-\alpha'+1, x),\]
that is, by a polynomial without a square divisor, which does not vanish at the points \(0\) and \(1\), unless \(\alpha'-\alpha\) should happen to be a positive integer.

In that case it is satisfied by the polynomial
\[v = x^\nu F\left(-\nu, \alpha'-\alpha-\nu, \beta-\beta'+1, \frac{1}{x}\right),\]
unless \(\beta'-\beta\) too is a positive integer. It is then satisfied by the polynomial
\[w = F(-\nu, \beta'-\beta-\nu, \gamma-\gamma'+1, 1-x),\]
unless \(\gamma'-\gamma\) too is a positive integer. Since the sum of the three differences \(\alpha'-\alpha\), \(\beta'-\beta\) and \(\gamma'-\gamma\) is equal to \(2\nu+1\), at least one of them must, if they are all positive and greater than zero, be no greater than \(\nu\).

If this is \(\alpha'-\alpha\), then
\[u' = x^{\alpha'-\alpha}F(\alpha'-\alpha-\nu, \gamma-\gamma'+\nu+1, \alpha'-\alpha+1, x),\]
\NFolio{F04}{256}if it is \(\beta'-\beta\), then
\[v' = x^{\nu+\beta-\beta'}F\left(\beta'-\beta-\nu, \gamma-\gamma'+\nu+1, \beta'-\beta+1, \frac{1}{x}\right),\]
if it is \(\gamma'-\gamma\), then
\[w' = (1-x)^{\gamma'-\gamma}F(\gamma'-\gamma-\nu, \alpha-\alpha'+\nu+1, \gamma'-\gamma+1, 1-x)\]
is a polynomial that satisfies the differential equation.

We thus arrive at the result:

II. \emph{For the general differential equation of the second order with three singular points (Riemann's) to be reducible, it is necessary and sufficient that the sum of three exponents, among which there is one from each singular point, be equal to an integer.}

\Head{\SecMark{F04-s6}{§ 6}§ 6.}
The theorems developed in \Go{en-F04-s3}{§ 3}, which bring to light the analogy between irreducible algebraic equations and irreducible linear differential equations, were proved by a method that, for algebraic equations, can be applied only in the special case when their coefficients are rational functions of one variable. We will now derive them by another route, which is more like the one usual for algebraic equations and gives further insight into the character of the reducible differential equations (cf. \emph{Libri}, this Journal, vol. 10, p. 193, as well as the paper of Mr. \emph{Brassinne} in the appendix to \emph{Sturm}, Cours d'analyse (tome II., Note III.)).

If
\[P = y^{(\lambda)}+p_1y^{(\lambda-1)}+\cdots+p_\lambda y\]
and
\[Q = y^{(\mu)}+q_1y^{(\mu-1)}+\cdots+q_\mu y\]
are two differential expressions, and if \(\lambda\geq\mu\) and \(\lambda-\mu=\nu\), then, as is easy to see, one can bring \(P\) into the form
\[P = Q^{(\nu)}+r_1Q^{(\nu-1)}+\cdots+r_\nu Q+r_0R,\]
where \(Q^{(\varkappa)}\) denotes the \(\varkappa\)\textsuperscript{th} derivative of \(Q\) with respect to \(x\), \(r_\varkappa\) a rational function of \(x\), which can also be zero, and \(R\) a differential expression whose order is \(\varrho<\mu\) and in which the coefficient of the highest derivative of \(y\) is equal to \(1\). From this equation it follows that all common integrals of the two differential equations \(P=0\) and \(Q=0\) also make \(R\) \NFolio{F04}{257}vanish. Since we will use equations of this same form several more times, we write them in the abbreviated form
\[P \equiv R \pmod{Q}.\]
In such a congruence \(P\), \(Q\) and \(R\) denote differential expressions in which the coefficient of the highest derivative of \(y\) is equal to \(1\), and whose orders \(\lambda\), \(\mu\), \(\varrho\) satisfy the inequalities
\[\lambda\geq\mu>\varrho.\]
If all integrals of the differential equation \(Q=0\) also make \(P\) vanish, then it follows from the congruence
\[P \equiv R \pmod{Q}\]
that they all satisfy the differential equation \(R=0\) as well. Accordingly the differential equation \(R=0\) of order \(\varrho\) has \(\mu\) integrals that are independent of one another. But a linear differential equation with single-valued coefficients cannot have more mutually independent integrals than its order indicates without vanishing identically. (Cf. \Go{en-F04-s1}{§ 1}.) From this it follows:

I. \emph{If the differential equation \(P=0\) has all integrals in common with the differential equation \(Q=0\), then \(P\) can be represented in the form}
\[P = Q^{(\nu)}+r_1Q^{(\nu-1)}+\cdots+r_\nu Q,\]
\emph{or we have}
\[P \equiv 0 \pmod{Q}.\]

If the differential equation \(P=0\) has an integral \(y\) in common with the irreducible differential equation \(Q=0\), then the order of \(Q\) is not higher than that of \(P\). If then
\[P \equiv R \pmod{Q}\]
\(y\) also satisfies the differential equation \(R=0\). But since the irreducible differential equation \(Q=0\) can have no integral in common with the differential equation \(R=0\) of lower order, \(R\) must vanish identically, and hence we must have
\[P \equiv 0 \pmod{Q}.\]
Thus the theorem holds:

II. \emph{If a linear differential equation has \emph{one} integral in common with an irreducible one, then it also has \emph{all} integrals in common with it.}

If \(P\) and \(P_1\) are two differential expressions of orders \(\lambda\) and \(\lambda_1\), one can determine the differential equation that the common \NFolio{F04}{258}integrals of the two differential equations \(P=0\) and \(P_1=0\) satisfy by the method of the greatest common divisor. If \(\lambda\geq\lambda_1\), the congruences that serve for this are
\[\begin{array}{lll} P & \equiv P_2 & \pmod{P_1}, \\ P_1 & \equiv P_3 & \pmod{P_2}, \\ \dots & \dots & \dots \\ P_{\mu-1} & \equiv P_{\mu+1} & \pmod{P_\mu}. \end{array}\]
If \(\lambda_\varkappa\) is the order of \(P_\varkappa\), then \(\lambda\geq\lambda_1>\lambda_2>\cdots\), and hence \(\lambda_\varkappa\) must vanish for \(\varkappa=1+\lambda_1\) at the latest. If \(\lambda_{\mu+1}=0\), but \(\lambda_\mu\) is different from zero, then \(P_{\mu+1}\) is equal either to \(y\) or to zero. In the first case the two differential equations are satisfied jointly only by \(y=0\), that is, they have no integral in common with each other. In the other case all common integrals of \(P=0\) and \(P_1=0\) must also satisfy the differential equation \(P_\mu=0\), and all integrals of the latter must also satisfy the two former. From this follows the theorem:

III. \emph{If a linear differential equation is reducible, then there is a linear differential equation of lower order with which it has \emph{all} integrals in common.}

Now if \(P=0\) is a reducible differential equation, and \(Q=0\) a differential equation of lower order with which it has all integrals in common, then
\[P \equiv 0 \pmod{Q}.\]
The left side of every reducible differential equation therefore has the form
\[P = Q^{(\nu)}+r_1Q^{(\nu-1)}+\cdots+r_\nu Q.\]

Up to now we have used the letter \(P\) to denote a differential expression. Now it is to be used as a symbol of operation. That is, we write
\[y^{(\lambda)}+p_1y^{(\lambda-1)}+\cdots+p_\lambda y = P(y),\]
so that \(P\) denotes an operation to be carried out on the function \(y\), namely
\[P(y) = \left(\frac{d^\lambda}{dx^\lambda}+p_1\frac{d^{\lambda-1}}{dx^{\lambda-1}}+\cdots+p_\lambda\right)(y).\]

The condition for the differential equation \(P(y)=0\) to have all integrals in common with \(Q(y)=0\), which up to now was expressed by the congruence \(P\equiv0 \pmod{Q}\), can now also be written in the form
\[P(y) = R(Q(y)),\]
\NFolio{F04}{259}where the operation
\[R(y) = \left(\frac{d^\nu}{dx^\nu}+r_1\frac{d^{\nu-1}}{dx^{\nu-1}}+\cdots+r_\nu\right)(y)\]
is to be performed on the differential expression \(Q(y)\) of order \(\mu\), and \(\lambda=\mu+\nu\).

If \(w\) is the general integral of the differential equation \(R(y)=0\) and \(u\) an integral of the differential equation \(Q(y)=w\), then the function \(u\) also makes \(P(y)\) vanish, and so has only a finite number of singular points and, at each of them, \(a\), is finite when multiplied by a finite power of \(x-a\) \(\left(\text{or } \frac{1}{x} \text{ for } a=\infty\right)\). The same is accordingly true of the function \(w=Q(u)\) too, and consequently \(R(y)=0\) also has the form that is always assumed here for linear differential equations.

The differential equation \(Q(y)=w\), with the \(\nu\) arbitrary constants contained in \(w\), must therefore be regarded as an integral equation for the reducible differential equation, from which one can derive the latter by differentiating and eliminating the arbitrary constants.

We can accordingly state the result:

IV. \emph{If a linear differential equation of order \(\lambda\) has all integrals in common with one of order \(\mu\), \(Q(y)=0\), then each of its integrals satisfies a differential equation of the form \(Q(y)=w\), in which \(w\) is an integral of a certain differential equation of order \((\lambda-\mu)\).}

Conversely, every linear differential equation is reducible if it is integrated by a differential equation of the form \(Q(y)=w\). This form of the integral equations is the characteristic property of the reducible linear differential equations.

\Head{\SecMark{F04-s7}{§ 7}§ 7.}
Every linear differential expression
\[P(y) = y^{(\lambda)}+p_1y^{(\lambda-1)}+\cdots+p_\lambda y\]
can be brought to the form
\[P(y) = R(Q(y)),\]
where
\[Q(y) = y^{(\mu)}+q_1y^{(\mu-1)}+\cdots+q_\mu y\]
and
\[R(y) = y^{(\nu)}+r_1y^{(\nu-1)}+\cdots+r_\nu y\]
\NFolio{F04}{260}are two linear differential expressions and \(\lambda=\mu+\nu\), provided that we drop the condition that the coefficients of \(Q(y)\) and \(R(y)\) are to be rational functions. If we equate the coefficients of the same derivatives of \(y\) on the two sides of the equation \(P(y)=R(Q(y))\), we get, for determining the \(\lambda\) unknown functions \(q_1\), \(q_2\), \(\ldots\) \(q_\mu\), \(r_1\), \(r_2\), \(\ldots\) \(r_\nu\), the same number of differential equations. For the differential equation \(P(y)=0\) then to have all integrals in common with one of order \(\mu\) of the same form, it must be possible to satisfy these \(\lambda\) differential equations by \(\lambda\) rational functions.

Let us find, along the path just indicated, the condition for the differential equation \(P(y)=0\) of order \(\lambda\) to have all integrals in common with one of order \((\lambda-1)\). For this we must first determine the \(\lambda\) functions \(q_1\), \(q_2\), \(\ldots\) \(q_{\lambda-1}\) and \(r\) in such a way that the equation
\[\begin{gathered} y^{(\lambda)}+p_1y^{(\lambda-1)}+\cdots+p_\lambda y \\ = \frac{d}{dx}(y^{(\lambda-1)}+q_1y^{(\lambda-2)}+\cdots+q_{\lambda-1}y)+r(y^{(\lambda-1)}+q_1y^{(\lambda-2)}+\cdots+q_{\lambda-1}y)\end{gathered}\]
becomes an identity. If we set
\[z=e^{\int rdx}, \quad z_1=q_1z, \quad \ldots \quad z_{\lambda-1}=q_{\lambda-1}z,\]
it takes the form
\[z(y^{(\lambda)}+p_1y^{(\lambda-1)}+\cdots+p_\lambda y) = \frac{d}{dx}(zy^{(\lambda-1)}+z_1y^{(\lambda-2)}+\cdots+z_{\lambda-1}y),\]
from which we see that \(z\) is the multiplier (integrating factor) of the differential equation \(P(y)=0\). (Cf. the paper of Mr. \emph{Thomé}, this Journal, vol. 75, p. 272.) To determine \(z_\varkappa\) we have the equation
\[zp_\varkappa = \frac{dz_{\varkappa-1}}{dx}+z_\varkappa,\]
which, if we set \(z_\lambda=0\), holds for \(\varkappa=1,\penalty300  2,\penalty300  \ldots \lambda\). From this we get\FA{q-F04-7-1}
\[z_\varkappa = zp_\varkappa-\frac{d(zp_{\varkappa-1})}{dx}+\frac{d^2(zp_{\varkappa-2})}{dx^2}-\cdots+(-1)^\varkappa\frac{d^\varkappa z}{dx^\varkappa}. \tag{1.}\]
Since \(z_\lambda=0\), \(z\) satisfies the linear differential equation\FA{q-F04-7-2}
\[P'(z)=\frac{d^\lambda z}{dx^\lambda}-\frac{d^{\lambda-1}(zp_1)}{dx^{\lambda-1}}+\cdots+(-1)^\lambda zp_\lambda=0. \tag{2.}\]
For the given differential equation \(P(y)=0\) of order \(\lambda\) to have all integrals in common with one of order \((\lambda-1)\) of the same form, \NFolio{F04}{261}\(\frac{z'}{z}\), \(\frac{z_1}{z}\), \(\ldots\) \(\frac{z_{\lambda-1}}{z}\) must be rational functions. Because of the relation
\[\frac{z_\varkappa}{z} = p_\varkappa-\frac{d}{dx}\left(\frac{z_{\varkappa-1}}{z}\right)-\frac{z_{\varkappa-1}}{z}\cdot\frac{z'}{z},\]
these conditions are all fulfilled if \(\frac{z'}{z}\) is a rational function, or more precisely, if \(z\) satisfies a linear differential equation of the first order of the form assumed here. So for a linear differential equation of order \(\lambda\) to have all integrals in common with one of order \((\lambda-1)\), it is necessary and sufficient that the linear differential equation of order \(\lambda\) which its multiplier satisfies have the integral in common with one of the first order. This theorem is a special case of the more general one:

I. \emph{If a linear differential equation of order \(\lambda\) has all integrals in common with one of order \(\mu\), then the linear differential equation of order \(\lambda\) which its multiplier satisfies has all integrals in common with one of order \((\lambda-\mu)\).}

Before we prove it, let us briefly recall the properties of the multipliers of a linear differential equation. For this purpose we disregard the differential equation \Go{en-q-F04-7-2}{(2.)} for the time being, understand by \(z\) an indeterminate function of \(x\), by \(z_\varkappa\) the linear differential expression of order \(\varkappa\) defined by equation \Go{en-q-F04-7-1}{(1.)}, and set
\[P(y, z) = zy^{(\lambda-1)}+z_1y^{(\lambda-2)}+\cdots+z_{\lambda-1}y. \tag{3.}\]
This differential expression, which contains two indeterminate functions, \(y\) and \(z\), together with their derivatives up to order \((\lambda-1)\), is a homogeneous linear function both of \(y\), \(y^{(1)}\), \(\ldots\) \(y^{(\lambda-1)}\) and of \(z\), \(z^{(1)}\), \(\ldots\) \(z^{(\lambda-1)}\), in which the coefficient of \(y^{(\lambda-1)}\) is equal to \(z\) and that of \(z^{(\lambda-1)}\) is equal to \((-1)^{\lambda-1}y\). Its characteristic property is that, if \(v\) denotes any integral of the differential equation \(P'(z)=0\), we have\FA{q-F04-7-4}
\[vP(y) = \frac{d}{dx}P(y, v).\tag{4.}\]
Consequently the differential equation
\[\frac{d}{dx}P(y, z)-zP(y) = 0,\]
which is of order \(\lambda\) in \(z\), and in which the coefficient of \(z^{(\lambda)}\) is equal to \((-1)^{\lambda-1}y\), is satisfied by all integrals \(v\) of the differential equation \(P'(z)=0\).

\NFolio{F04}{262}But two linear differential equations of order \(\lambda\) that have the same integrals, and in which the coefficients of the \(\lambda\)\textsuperscript{th} derivatives of the unknown functions agree, must be identical, since their difference is a linear differential equation of order \((\lambda-1)\) that has \(\lambda\) integrals independent of one another.

Hence the left side of the differential equation just set up is identical with \((-1)^{\lambda-1}yP'(z)\), or we have\FA{q-F04-7-5}
\[\frac{d}{dx}P(y, z) = zP(y)-(-1)^\lambda yP'(z). \tag{5.}\]
If in this identity we put for \(y\) any integral \(u\) of the differential equation \(P(y)=0\), we get
\[(-1)^{\lambda-1}uP'(z) = \frac{d}{dx}P(u, z), \tag{6.}\]
in accordance with the well-known theorem that the multipliers of the differential equation \(P'(z)=0\) are the integrals of the original differential equation \(P(y)=0\).

After these preparations we return to the hypothesis that the differential equation \(P(y)=0\) of order \(\lambda\) has all integrals in common with one of order \(\mu\), \(Q(y)=0\), or that
\[P(y) = R(Q(y)).\tag{7.}\]
If \(R'(z)\) and \(R(y, z)\) have the same meaning for \(R(y)\) as \(P'(z)\) and \(P(y, z)\) have for \(P(y)\), and if \(w\) is any integral of the differential equation \(R'(z)=0\), then by \Go{en-q-F04-7-4}{(4.)}
\[wR(y) = \frac{d}{dx}(R(y, w)).\]
If in this identity we replace \(y\) by \(Q(y)\), we get
\[wP(y) = \frac{d}{dx}R(Q(y), w).\]

This shows that \(w\) is a multiplier of \(P(y)=0\), and so satisfies the differential equation \(P'(z)=0\). The latter therefore has all integrals in common with the differential equation \(R'(z)=0\) of order \((\lambda-\mu)\), and with this the theorem stated above is proved. Incidentally, we also get the theorem:

II. \emph{If the linear differential equation \(P(y)=0\) has all integrals in common with \(Q(y)=0\) and \(P(y)=R(Q(y))\), then every multiplier of \(R(y)=0\) is also a multiplier of \(P(y)=0\).}

Since the differential equation \(P'(z)=0\) of order \(\lambda\) has all integrals in common with the one of order \(\nu\), \NFolio{F04}{263}\(R'(z)=0\), we have \(P'(z)=S'(R'(z))\), where \(S'(z)\) is a differential expression of order \(\mu\). But just as \(P'(z)=S'(R'(z))\) follows from \(P(y)=R(Q(y))\), so from this equation we get \(P(y)=T(S(y))\). This leads us to suspect that \(S(y)=Q(y)\). We prove it as follows:

For the differential equation \(R(y)=0\) the identity \Go{en-q-F04-7-5}{(5.)} reads
\[\frac{d}{dx}R(y, z) = zR(y)-(-1)^\nu yR'(z).\]
If in it we replace \(y\) by \(Q(y)\), we get
\[(-1)^\nu R'(z)Q(y) = zP(y)-\frac{d}{dx}R(Q(y), z).\]
If we take for \(z\) any integral \(v\) of the differential equation \(P'(z)=0\), then from this and from equation \Go{en-q-F04-7-4}{(4.)} it follows that
\[(-1)^\nu R'(v)Q(y) = \frac{d}{dx}[P(y, v)-R(Q(y), v)].\]
Consequently \(R'(v)\) is a multiplier of the differential equation \(Q(y)=0\). So if \(Q'(z)=0\) is the linear differential equation of order \(\mu\) which the multipliers of \(Q(y)=0\) satisfy, then
\[Q'(R'(v)) = 0.\]
Hence the linear differential equation of order \(\lambda\)
\[Q'(R'(z)) = 0,\]
in which the coefficient of \(z^{(\lambda)}\) is equal to one, is satisfied by all integrals \(v\) of the differential equation \(P'(z)=0\) of order \(\lambda\), and must therefore be identical with it.

We can therefore state the theorem:

III. \emph{If the multipliers of the linear differential equations}
\[P(y)=0, \quad Q(y)=0, \quad R(y)=0\]
\emph{satisfy the linear differential equations}
\[P'(y)=0, \quad Q'(y)=0, \quad R'(y)=0\]
\emph{then, if}
\[P(y) = R(Q(y))\]
\emph{, we must also have}
\[P'(y) = Q'(R'(y))\]
\emph{.}

To give a better insight into the nature of this theorem, \NFolio{F04}{264}I will present yet another proof of it, one that proceeds more by calculation. If \(\frac{1}{v_0}\) is an integral of the differential equation \(P(y)=0\), in which the coefficient of \(y^{(\lambda)}\) need not be equal to one, and if we set
\[y = \frac{1}{v_0}\int zdx,\]
we get for \(z\) a linear differential equation \(Q(z)=0\) of order \((\lambda-1)\). If the coefficient of \(z^{(\lambda-1)}\) in \(Q(z)\) is taken equal to that of \(y^{(\lambda)}\) in \(P(y)\), divided by \(v_0\), then
\[P(y) = Q\left(\frac{dv_0y}{dx}\right).\]
By applying this transformation repeatedly, we bring \(P(y)\) to the form
\[P(y) = v_\lambda\frac{d}{dx}v_{\lambda-1}\frac{d}{dx}v_{\lambda-2}\cdots\frac{d}{dx}v_1\frac{d}{dx}v_0y.\]

Hence \(\frac{1}{v_\lambda}\) is a multiplier of the differential equation \(P(y)=0\). But to find all its multipliers, the simplest way, with \(P(y)\) in this form, is to apply \emph{Lagrange}'s method of integration by parts. For we have
\[\begin{gathered} \int zP(y)dx \\ = (v_\lambda z)\left(v_{\lambda-1}\frac{d}{dx}v_{\lambda-2}\cdots\frac{d}{dx}v_0y\right)-\int\left(v_{\lambda-1}\frac{d}{dx}v_\lambda z\right)\left(\frac{d}{dx}v_{\lambda-2}\frac{d}{dx}v_{\lambda-3}\cdots\frac{d}{dx}v_0y\right)dx. \end{gathered}\]
So if we set, for brevity,
\[\begin{gathered} P(y, z) = \\ (v_\lambda z)\left(v_{\lambda-1}\frac{d}{dx}v_{\lambda-2}\cdots\frac{d}{dx}v_0y\right)-\left(v_{\lambda-1}\frac{d}{dx}v_\lambda z\right)\left(v_{\lambda-2}\frac{d}{dx}v_{\lambda-3}\cdots\frac{d}{dx}v_0y\right) \\ +\left(v_{\lambda-2}\frac{d}{dx}v_{\lambda-1}\frac{d}{dx}v_\lambda z\right)\left(v_{\lambda-3}\frac{d}{dx}v_{\lambda-4}\cdots\frac{d}{dx}v_0y\right)-\cdots+(-1)^{\lambda-1}\left(v_1\frac{d}{dx}v_2\cdots\frac{d}{dx}v_\lambda z\right)(v_0y)\end{gathered}\]
and
\[P'(z)=v_0\frac{d}{dx}v_1\frac{d}{dx}v_2\cdots\frac{d}{dx}v_\lambda z,\]
then repeated integration by parts leads us to the equation
\[\int zP(y)dx = P(y, z)+(-1)^\lambda\int yP'(z)dx\]
\NFolio{F04}{265}or
\[\frac{d}{dx}P(y, z) = zP(y)-(-1)^\lambda yP'(z).\]
Hence \(P'(z)=0\) is the differential equation which the multipliers of \(P(y)=0\) must satisfy. We thus have the theorem:

IV. \emph{The multipliers of the linear differential equation}
\[v_\lambda\frac{d}{dx}v_{\lambda-1}\frac{d}{dx}v_{\lambda-2}\cdots\frac{d}{dx}v_1\frac{d}{dx}v_0y = 0\]
\emph{satisfy the linear differential equation}
\[v_0\frac{d}{dx}v_1\frac{d}{dx}v_2\cdots\frac{d}{dx}v_{\lambda-1}\frac{d}{dx}v_\lambda y = 0.\]

If we now set
\[\begin{aligned} Q(y) &= v_\mu\frac{d}{dx}v_{\mu-1}\cdots\frac{d}{dx}v_1\frac{d}{dx}v_0y, \\ R(y) &= v_\lambda\frac{d}{dx}v_{\lambda-1}\cdots\frac{d}{dx}v_{\mu+1}\frac{d}{dx}y, \end{aligned}\]
then
\[P(y) = R(Q(y)).\]
But then, by the theorem just derived,
\[\begin{aligned} Q'(z) &= v_0\frac{d}{dx}v_1\cdots\frac{d}{dx}v_{\mu-1}\frac{d}{dx}v_\mu z, \\ R'(z) &= \frac{d}{dx}v_{\mu+1}\cdots\frac{d}{dx}v_{\lambda-1}\frac{d}{dx}v_\lambda z\end{aligned}\]
and therefore
\[P'(z) = Q'(R'(z)).\]
Conversely, one can also derive Theorem (IV.) by applying this theorem repeatedly.

\Head{\SecMark{F04-s8}{§ 8}§ 8.}
Here we want to give yet another proof of the first theorem of the preceding section, one that connects it with the solution of our problem developed in \Go{en-F04-s4}{§ 4} and sheds further light on the multipliers of a linear differential equation.

If \(y_1\), \(y_2\), \(\ldots\) \(y_\lambda\) are any \(\lambda\) integrals, independent of one another, of the linear differential equation \(P(y)=0\) of order \(\lambda\), then the \(\lambda\) \NFolio{F04}{266}functions \(z_1\), \(z_2\), \(\ldots\) \(z_\lambda\) which are determined by the equations\FA{q-F04-8-1}
\[z_1y_1+z_2y_2+\cdots+z_\lambda y_\lambda = 0, \tag{1.}\]
\[\FA{q-F04-8-2}\mathopen{}z_1y_1^{(1)}+z_2y_2^{(1)}+\cdots+z_\lambda y_\lambda^{(1)} = 0, \tag{2.}\]
\[\begin{array}{ccccc} \dots & \dots & \dots & \dots & \dots\end{array}\]
\[z_1y_1^{(\lambda-2)}+z_2y_2^{(\lambda-2)}+\cdots+z_\lambda y_\lambda^{(\lambda-2)} = 0, \tag{\(\lambda-1.\)}\]
\[z_1y_1^{(\lambda-1)}+z_2y_2^{(\lambda-1)}+\cdots+z_\lambda y_\lambda^{(\lambda-1)} = 1\tag{\(\lambda.\)}\]
are likewise independent of one another. For if there were a relation between them of the form\FA{q-F04-8-0}
\[z_1c_1+z_2c_2+\cdots+z_\lambda c_\lambda = 0, \tag{0.}\]
it would follow from the equations \Go{en-q-F04-8-0}{(0.)}, \Go{en-q-F04-8-1}{(1.)}, \(\ldots\) (\(\lambda-1.\)) that the determinant
\[\sum\pm c_1y_2y_3^{(1)}\ldots y_{\lambda-1}^{(\lambda-3)}y_\lambda^{(\lambda-2)} = 0.\]
Hence we would also have to have, for its derivative,
\[\sum\pm c_1y_2y_3^{(1)}\ldots y_{\lambda-1}^{(\lambda-3)}y_\lambda^{(\lambda-1)} = 0.\]
But then the equations \Go{en-q-F04-8-0}{(0.)}, \Go{en-q-F04-8-1}{(1.)}, \(\ldots\) (\(\lambda-2.\)) would imply that the expression
\[z_1y_1^{(\lambda-1)}+z_2y_2^{(\lambda-1)}+\cdots+z_\lambda y_\lambda^{(\lambda-1)}\]
vanishes too, whereas in fact it has the value \(1\).

The functions \(y_1\), \(\ldots\) \(y_{\varkappa-1}\), \(y_{\varkappa+1}\), \(\ldots\) \(y_\lambda\) satisfy the linear differential equation of order \((\lambda-1)\)
\[(\sum\pm y^{(\lambda-1)}y_1^{(\lambda-2)}\ldots y_{\varkappa-1}^{(\lambda-\varkappa)}y_{\varkappa+1}^{(\lambda-\varkappa-1)}\ldots y_\lambda):(\sum\pm y_1^{(\lambda-2)}\ldots y_{\varkappa-1}^{(\lambda-\varkappa)}y_{\varkappa+1}^{(\lambda-\varkappa-1)}\ldots y_\lambda) = 0,\]
whose left side we will denote by
\[Q(y) = y^{(\lambda-1)}+q_1y^{(\lambda-2)}+\cdots+q_{\lambda-1}y.\]
If we multiply the equations \Go{en-q-F04-8-1}{(1.)}, \Go{en-q-F04-8-2}{(2.)}, \(\ldots\) (\(\lambda.\)) in turn by \(q_{\lambda-1}\), \(q_{\lambda-2}\), \(\ldots\) \(q_1\), \(1\) and then add, we get
\[z_\varkappa Q(y_\varkappa)=1, \quad z_\varkappa=\frac{1}{Q(y_\varkappa)}.\]
Hence \(z_\varkappa\) is a multiplier of the differential equation \(P(y)=0\). (Cf. the paper of Mr. \emph{Thomé}, this Journal, vol. 75, p. 271.) For the differential equation of order \(\lambda\)
\[\frac{d}{dx}\frac{Q(y)}{Q(y_\varkappa)} = 0\]
is satisfied by the \(\lambda\) integrals \(y_1\), \(y_2\), \(\ldots\) \(y_\lambda\) \NFolio{F04}{267}of the differential equation \(P(y)=0\), which are independent of one another, and consequently
\[\frac{P(y)}{Q(y_\varkappa)} = \frac{d}{dx}\frac{Q(y)}{Q(y_\varkappa)}.\]
The functions \(z_1\), \(z_2\), \(\ldots\) \(z_\lambda\) are therefore \(\lambda\) multipliers of the differential equation \(P(y)=0\) that are independent of one another. For any other system of \(\lambda\) integrals \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_\lambda\) of this differential equation, independent of one another, we can likewise find, by means of the equations \Go{en-q-F04-8-1}{(1.)}, \Go{en-q-F04-8-2}{(2.)}, \(\ldots\) (\(\lambda.\)), \(\lambda\) multipliers \(\zeta_1\), \(\zeta_2\), \(\ldots\) \(\zeta_\lambda\) independent of one another. Now if
\[y_\varkappa = a_{\varkappa1}\eta_1+a_{\varkappa2}\eta_2+\cdots+a_{\varkappa\lambda}\eta_\lambda, \tag{A.}\]
then the equations \Go{en-q-F04-8-1}{(1.)}, \Go{en-q-F04-8-2}{(2.)}, \(\ldots\) (\(\lambda.\)) give
\[\begin{array}{ll} \sum(a_{1\varkappa}z_1+a_{2\varkappa}z_2+\cdots+a_{\lambda\varkappa}z_\lambda)\eta_\varkappa & = 0, \\ \sum(a_{1\varkappa}z_1+a_{2\varkappa}z_2+\cdots+a_{\lambda\varkappa}z_\lambda)\eta_\varkappa^{(1)} & = 0, \\ \dots & \dots \\ \sum(a_{1\varkappa}z_1+a_{2\varkappa}z_2+\cdots+a_{\lambda\varkappa}z_\lambda)\eta_\varkappa^{(\lambda-2)} & = 0, \\ \sum(a_{1\varkappa}z_1+a_{2\varkappa}z_2+\cdots+a_{\lambda\varkappa}z_\lambda)\eta_\varkappa^{(\lambda-1)} & = 1. \end{array}\]
Hence
\[a_{1\varkappa}z_1+a_{2\varkappa}z_2+\cdots+a_{\lambda\varkappa}z_\lambda = \zeta_\varkappa.\]
So if in the determinant \(\sum\pm a_{11}a_{22}\ldots a_{\lambda\lambda}\) we denote the coefficient of \(a_{\alpha\beta}\), divided by the determinant, by \(b_{\alpha\beta}\), then
\[z_\varkappa = b_{\varkappa1}\zeta_1+b_{\varkappa2}\zeta_2+\cdots+b_{\varkappa\lambda}\zeta_\lambda. \tag{B.}\]
From this we conclude, with the help of the theorem proved in \Go{en-F04-s2}{§ 2}, that \(z_1\), \(z_2\), \(\ldots\) \(z_\lambda\) are the integrals of a linear differential equation \(P'(z)=0\) of order \(\lambda\) with rational coefficients.

Now if the differential equation \(P(y)=0\) of order \(\lambda\) has all integrals in common with one of order \(\mu\) of the same form, \(Q(y)=0\), then into every fundamental system of integrals of the first differential equation we can take \(\mu\) integrals of the second that are independent of one another. But if \(y_1\), \(y_2\), \(\ldots\) \(y_\mu\) and \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_\mu\) are two fundamental systems of integrals of the differential equation \(Q(y)=0\), then there are \(\mu\) linear relations between them alone, and therefore we must have \(a_{\alpha\beta}=0\) if \(\alpha<\mu+1\) and \(\beta>\mu\). Consequently \(b_{\alpha\beta}=0\) if \(\alpha>\mu\) and \(\beta<\mu+1\). For a determinant of order \((\lambda-1)\) must vanish identically if all the elements in it that \(\mu\) columns have in common with more than \(\lambda-1-\mu\) rows are equal to zero. So between \(z_{\mu+1}\), \(z_{\mu+2}\), \(\ldots\) \(z_\lambda\) and \(\zeta_{\mu+1}\), \(\zeta_{\mu+2}\), \(\ldots\) \(\zeta_\lambda\) \NFolio{F04}{268}there are \(\lambda-\mu\) linear equations. Now since among all the different branches of the functions \(y_1\), \(y_2\), \(\ldots\) \(y_\mu\) there are only \(\mu\) that are independent of one another, all branches of the functions \(z_{\mu+1}\), \(z_{\mu+2}\), \(\ldots\) \(z_\lambda\) can be expressed linearly by these \(\lambda-\mu\) branches. These functions therefore satisfy a linear differential equation of order \((\lambda-\mu)\), with which the differential equation \(P'(z)=0\) has all integrals in common.

\Head{\SecMark{F04-s9}{§ 9}§ 9.}
So far we have considered only differential equations whose integrals have only a finite number of singular points and at each of these, \(a\), become finite when multiplied by a finite power of \(x-a\) \(\left(\text{or } \frac{1}{x} \text{ for } a=\infty\right)\). So as not to have to subject the theorem that is still to be proved here to unnecessary restrictions, we will now consider quite generally linear differential equations whose coefficients are everywhere single-valued functions, and call such an equation irreducible if it has no integral in common with any differential equation of lower order whose coefficients are likewise everywhere single-valued functions. The theorems developed in \Go{en-F04-s2}{§§ 2}, \Go{en-F04-s3}{3}, and 6 can be proved for such differential equations too, by exactly the same methods.

If a differential equation \(P=0\) of the form assumed earlier is reducible in the earlier sense, then it is so in the present sense too. If, further, it is reducible according to the new definition, then there is a differential equation of lower order with which it has all integrals in common, and which consequently belongs to the special class of differential equations that we have dealt with up to now. Hence the differential equation \(P=0\) is reducible in the earlier sense too. It follows that a differential equation of the form considered so far is reducible or irreducible according to the present definition, depending on which it was according to the earlier one.

In the paper already mentioned above, Mr. \emph{Brassinne} proves the theorem that a differential equation is reducible if it has two integrals \(y_0\) and \(y_1\) between which the relation \(y_1=xy_0\) holds. This theorem is only a special case of the following general theorem:

\emph{If, of two different integrals of a homogeneous linear} \NFolio{F04}{269}\emph{differential equation with single-valued coefficients, one is a homogeneous linear differential expression, with single-valued coefficients, in the other, then the differential equation is reducible.}

Let \(q_0\), \(q_1\), \(\ldots\) \(q_\mu\) be single-valued functions of \(x\) and let
\[Q(y) = q_0y^{(\mu)}+q_1y^{(\mu-1)}+\cdots+q_\mu y\]
be a homogeneous linear differential expression of order \(\mu\) in \(y\). Further, let \(y_0\) and \(y_1\) be two integrals, independent of one another, of the linear differential equation
\[P(y) = p_0y^{(\lambda)}+p_1y^{(\lambda-1)}+\cdots+p_\lambda y = 0,\]
whose coefficients are single-valued functions of \(x\). Between them let the relation
\[y_1 = Q(y_0)\]
hold. If then, contrary to the assertion of the above theorem, \(P(y)=0\) is irreducible, the linear differential equation \(P(Q(y))=0\) has all integrals in common with \(P(y)=0\), because it has one, \(y_0\), in common with it. So if \(y\) is any integral of the differential equation \(P(y)=0\), then \(Q(y)\) is one too. Hence this differential equation is satisfied by the functions
\[y_0, \quad Q(y_0), \quad Q(Q(y_0))=Q^2(y_0), \quad Q(Q^2(y_0))=Q^3(y_0), \quad \ldots.\]
But since it cannot have more than \(\lambda\) integrals independent of one another, there must be in the series of these integrals one, \(Q^\nu(y_0)\), that can be expressed linearly by the preceding ones, while these are still independent of one another; in other words, there must be an equation of the form
\[a_0y_0+a_1Q(y_0)+\cdots+a_\nu Q^\nu(y_0) = 0\]
in which \(a_\nu\) is different from zero, while between the functions
\[y_0, \quad y_1=Q(y_0), \quad \ldots \quad y_{\nu-1}=Q^{\nu-1}(y_0)\]
there is no homogeneous linear relation with constant coefficients. The number \(\nu\) must be greater than one, because \(y_1\) is by assumption an integral different from \(y_0\). If \(\nu<\lambda\), we can find \(\lambda-\nu\) integrals \(y_\nu\), \(y_{\nu+1}\), \(\ldots\) \(y_{\lambda-1}\) which together with \(y_0\), \(y_1\), \(\ldots\) \(y_{\nu-1}\) form a complete system of integrals independent of one another. We now set
\[f(r) = a_0+a_1r+\cdots+a_\nu r^\nu\]
and
\[\frac{f(r)-f(s)}{r-s} = f_1(r)+f_2(r)s+\cdots+f_\nu(r)s^{\nu-1},\]
\NFolio{F04}{270}so that
\[\begin{array}{ll} f_1(r) & = a_1+a_2r+\cdots+a_\nu r^{\nu-1}, \\ f_2(r) & = a_2+a_3r+\cdots+a_\nu r^{\nu-2}, \\ \dots & \dots \\ f_\nu(r) & = a_\nu. \end{array}\]
If, further,
\[R(y) = f_1(r)y+f_2(r)Q(y)+\cdots+f_\nu(r)Q^{\nu-1}(y),\]
then
\[R(Q(y)) = f_1(r)Q(y)+f_2(r)Q^2(y)+\cdots+f_\nu(r)Q^\nu(y).\]
But since
\[f_\nu(r)Q^\nu(y_0)=a_\nu Q^\nu(y_0)=-a_0y_0-a_1Q(y_0)-\cdots-a_{\nu-1}Q^{\nu-1}(y_0),\]
the last equation gives
\[\begin{aligned} R(Q(y_0)) &= -a_0y_0+(f_1(r)-a_1)Q(y_0)+\cdots+(f_{\nu-1}(r)-a_{\nu-1})Q^{\nu-1}(y_0) \\ &= r(f_1(r)y_0+f_2(r)Q(y_0)+\cdots+f_\nu(r)Q^{\nu-1}(y_0))-f(r)y_0. \end{aligned}\]
So if \(r\) is a root of the equation \(f(r)=0\), then
\[R(Q(y_0)) = rR(y_0).\]
Consequently every integral \(y\) of the irreducible differential equation \(P(y)=0\) must satisfy the differential equation
\[R(Q(y)) = rR(y).\]
Hence
\[R(y_2)=R(Q(Q(y_0)))=rR(Q(y_0))=r^2R(y_0)\]
and in general, if \(\varkappa<\nu\),
\[R(y_\varkappa) = r^\varkappa R(y_0).\]
Now if the variable \(x\), starting from a definite point, runs through any closed path, \(y_0\) must turn into an expression of the form
\[c_0y_0+c_1y_1+\cdots+c_{\nu-1}y_{\nu-1}+c_\nu y_\nu+\cdots+c_{\lambda-1}y_{\lambda-1}.\]
On this path the function \(R(y_0)\) goes over into
\[(c_0+c_1r+\cdots+c_{\nu-1}r^{\nu-1})R(y_0)+c_\nu R(y_\nu)+\cdots+c_{\lambda-1}R(y_{\lambda-1}),\]
and consequently all branches of this function can be expressed linearly, with constant coefficients, by
\[R(y_0), \quad R(y_\nu), \quad \ldots \quad R(y_{\lambda-1}).\]
Hence \(R(y_0)\) satisfies a linear differential equation of order at most \((\lambda-\nu+1)\) with single-valued coefficients. The differential equation \(P(y)=0\) therefore has an integral
\[R(y_0) = f_1(r)y_0+f_2(r)y_1+\cdots+f_\nu(r)y_{\nu-1}\]
in common with a differential equation of lower order, and so cannot be irreducible.

Berlin, April 24, 1873.

\UnitStart{F05}{1}{1874a. The Determinant of Several Functions}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 77 (1874), pp.~245–257}
\NFolio{F05}{245}\ChapTitle{On the Determinant of Several Functions of One Variable}
\Center{(By Mr. \emph{G. Frobenius}.)}
\ShortRule
To represent the general integral of a complete linear differential equation by the integrals of the reduced one, we need certain expressions formed rationally from these integrals and their derivatives which, as solutions of a system of linear equations, have the form of quotients of two determinants. These expressions are, as I have noticed, at the same time the multipliers of the differential equation. This observation gives added interest to the relations between the integrals and the multipliers of a linear differential equation, which have lately drawn attention from the most varied quarters, and so it seems to me worth the trouble to put them together briefly. But because they are purely formal in nature, I also want to prove them by pure calculation, without making any essential use of analytic theorems from the theory of linear differential equations. They then form a theory of the determinants that are built from \(\lambda\) functions of one variable and their derivatives up to order \((\lambda-1)\), and that are no less rich in remarkable properties than the functional determinants which \emph{Jacobi} treated at length.

\Head{\SecMark{F05-s1}{§ 1}§ 1.}
If \(y_1\), \(y_2\), \(\cdots\) \(y_\lambda\) are functions of a variable \(x\), and \(y_\alpha^{(\beta)}\) is the \(\beta\)th derivative of \(y_\alpha\), I call the expression
\[\sum\pm y_1y_2^{(1)}\cdots y_\lambda^{(\lambda-1)}=\begin{vmatrix} y_1 & y_2 & \cdots & y_\lambda \\ y_1^{(1)} & y_2^{(1)} & \cdots & y_\lambda^{(1)} \\ \dots & \dots & \dots & \dots \\ y_1^{(\lambda-1)} & y_2^{(\lambda-1)} & \cdots & y_\lambda^{(\lambda-1)}\end{vmatrix}\]
\NFolio{F05}{246}the determinant of these \(\lambda\) functions and denote it by \(D(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda)\). If \(y\) is a function of \(x\), and we multiply the determinant
\[\begin{vmatrix} y & 0 & 0 & \cdots & 0 \\ y^{(1)} & y & 0 & \cdots & 0 \\ y^{(2)} & 2y^{(1)} & y & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots \\ y^{(\lambda-1)} & (\lambda-1)y^{(\lambda-2)} & \frac{(\lambda-1)(\lambda-2)}{1\ldotp 2}y^{(\lambda-3)} & \cdots & y \end{vmatrix}=y^\lambda\]
by \(D(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda)\), composing its rows with the columns of the latter, we arrive at the equation
\[D(y_1y, y_2y, \cdots y_\lambda y)=y^\lambda D(y_1, y_2, \cdots y_\lambda). \tag{1.}\]

If in particular we set \(y=\frac{1}{y_1}\), then in the determinant on the left side the elements of the first column vanish except for the first, which becomes equal to \(1\), and the determinant therefore reduces to that of the \(\lambda-1\) functions
\[\frac{d}{dx}\frac{y_2}{y_1}=\frac{D(y_1, y_2)}{y_1^2}, \cdots \frac{d}{dx}\frac{y_\lambda}{y_1}=\frac{D(y_1, y_\lambda)}{y_1^2}.\]

So if we set
\[D(y_1, y_2)=y'_2, \cdots D(y_1, y_\lambda)=y'_\lambda,\]
then
\[D(y_1, y_2, \cdots y_\lambda)=\frac{1}{y_1^{\lambda-2}}D(y'_2, y'_3, \cdots y'_\lambda).\]

From this formula we get, first of all, a simple proof of the theorem:

\emph{If several functions are independent of one another, their determinant is different from zero; but if they are not independent of one another, their determinant is equal to zero.}

In this theorem, as is usual in the theory of linear differential equations, several functions are called independent of one another if there is no homogeneous linear equation with constant coefficients between them. The second part of it is easy to prove. To establish the first part as well, we assume it has been proved for \(\lambda-1\) functions that, if their determinant vanishes, there is a linear relation between them, and we show that the same then \NFolio{F05}{247}holds for \(\lambda\) functions. Since the assertion is plainly correct for one function, it is thereby proved in general.

If \(y_1\) does not vanish identically, which would amount to a linear relation between \(y_1\), \(y_2\), \(\cdots\) \(y_\lambda\), then from the vanishing of the determinant \(D(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda)\) it follows that \(D(y'_2,\penalty300  y'_3,\penalty300  \cdots y'_\lambda)=0\) too. Hence there is an equation of the form
\[c_2y'_2+c_3y'_3+\cdots+c_\lambda y'_\lambda=0.\]

Dividing by \(y_1^2\), we get from it
\[c_2\frac{d}{dx}\frac{y_2}{y_1}+c_3\frac{d}{dx}\frac{y_3}{y_1}+\cdots+c_\lambda\frac{d}{dx}\frac{y_\lambda}{y_1}=0\]
and, integrating,
\[c_1y_1+c_2y_2+\cdots+c_\lambda y_\lambda=0,\]
which proves the assertion.

From the formula
\[D(y_1, y_2, \cdots y_\lambda)=\frac{1}{y_1^{\lambda-2}}D(y'_2, y'_3, \cdots y'_\lambda)\]
it follows that
\[\begin{gathered} D(y_1, y_2, y_3)=\frac{1}{y_1}D(y'_2, y'_3), \quad D(y_1, y_2, y_4)=\frac{1}{y_1}D(y'_2, y'_4), \cdots \\ D(y_1, y_2, y_\lambda)=\frac{1}{y_1}D(y'_2, y'_\lambda), \end{gathered}\]
and further
\[D(y'_2, y'_3, \cdots y'_\lambda)=\frac{1}{{y'_2}^{\lambda-3}}D(D(y'_2, y'_3), D(y'_2, y'_4), \cdots D(y'_2, y'_\lambda)).\]

Combining these formulas with one another, we arrive at the equation
\[D(y_1, y_2, \cdots y_\lambda)=\frac{1}{D(y_1, y_2)^{\lambda-3}}D(D(y_1, y_2, y_3), D(y_1, y_2, y_4), \cdots D(y_1, y_2, y_\lambda)).\]

By repeating this argument we finally find the theorem:

\emph{If \(u_1\), \(u_2\), \(\cdots\) \(u_\mu\), \(v_1\), \(v_2\), \(\cdots\) \(v_\nu\) are functions of \(x\) and}
\[w_1=D(u_1, u_2, \cdots u_\mu, v_1), w_2=D(u_1, u_2, \cdots u_\mu, v_2), \cdots w_\nu=D(u_1, u_2, \cdots u_\mu, v_\nu)\]
\emph{then}
\[D(u_1, u_2, \cdots u_\mu, v_1, v_2, \cdots v_\nu)=\frac{D(w_1, w_2, \ldots w_\nu)}{D(u_1, u_2, \ldots u_\mu)^{\nu-1}}. \tag{2.}\]

\NFolio{F05}{248}\Head{\SecMark{F05-s2}{§ 2}§ 2.}
A special case of the formula just developed is the equation
\[D(y_1, \cdots y_{\varkappa-1}, y_{\varkappa+1}, \cdots y_\lambda, y_\varkappa, y)=\frac{D(D(y_1, \ldots y_{\varkappa-1}, y_{\varkappa+1}, \ldots y_\lambda, y_\varkappa), D(y_1, \ldots y_{\varkappa-1}, y_{\varkappa+1}, \ldots y_\lambda, y))}{D(y_1, \ldots y_{\varkappa-1}, y_{\varkappa+1}, \ldots y_\lambda)},\]
which can also be written in the form\FA{q-F05-2-3}
\[\frac{D(y_1, \ldots y_{\varkappa-1}, y_{\varkappa+1}, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_\lambda)}\frac{D(y, y_1, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_\lambda)}=-\frac{d}{dx}\frac{D(y, y_1, \ldots y_{\varkappa-1}, y_{\varkappa+1}, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_\lambda)}.\tag{3.}\]
We assume that the functions \(y_1\), \(y_2\), \(\cdots\) \(y_\lambda\) are independent of one another, and set for brevity\FA{q-F05-2-4}
\[z_\varkappa=(-1)^{\lambda+\varkappa}\frac{D(y_1, \ldots y_{\varkappa-1}, y_{\varkappa+1}, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_\lambda)}, \tag{4.}\]
\[P(y)=(-1)^\lambda\frac{D(y, y_1, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_\lambda)},\tag{5.}\]
\[P(y, z_\varkappa)=(-1)^{\varkappa-1}\frac{D(y, y_1, \ldots y_{\varkappa-1}, y_{\varkappa+1}, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_\lambda)}. \tag{6.}\]

Equation \Go{en-q-F05-2-3}{(3.)} then reads\FA{q-F05-2-7}
\[z_\varkappa P(y)=\frac{d}{dx}P(y, z_\varkappa). \tag{7.}\]

The determinant
\[\begin{vmatrix} y_1 & y_2 & \cdots & y_\lambda \\ y_1^{(1)} & y_2^{(1)} & \cdots & y_\lambda^{(1)} \\ \dots & \dots & \dots & \dots \\ y_1^{(\lambda-2)} & y_2^{(\lambda-2)} & \cdots & y_\lambda^{(\lambda-2)} \\ y_1^{(\varkappa)} & y_2^{(\varkappa)} & \cdots & y_\lambda^{(\varkappa)}\end{vmatrix}\]
has the value zero if \(\varkappa<\lambda-1\), but the value \(D(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda)\) if \(\varkappa=\lambda-1\). Expanding it by the elements in the last row, we arrive at the system of equations\FA{q-F05-2-8}
\[\left\{\begin{array}{llll} y_1z_1 & +y_2z_2 & +\cdots+y_\lambda z_\lambda & =0, \\ y_1^{(1)}z_1 & +y_2^{(1)}z_2 & +\cdots+y_\lambda^{(1)}z_\lambda & =0, \\ \dots & \dots & \dots & \dots, \\ y_1^{(\lambda-2)}z_1 & +y_2^{(\lambda-2)}z_2 & +\cdots+y_\lambda^{(\lambda-2)}z_\lambda & =0, \\ y_1^{(\lambda-1)}z_1 & +y_2^{(\lambda-1)}z_2 & +\cdots+y_\lambda^{(\lambda-1)}z_\lambda & =1. \end{array}\right. \tag{8.}\]

If we set
\[s_{\alpha,\beta}=y_1^{(\alpha)}z_1^{(\beta)}+y_2^{(\alpha)}z_2^{(\beta)}+\cdots+y_\lambda^{(\alpha)}z_\lambda^{(\beta)}, \tag{9.}\]
\NFolio{F05}{249}we can write those equations more briefly in the form
\[s_{0,0} = 0,\; s_{1,0} = 0, \cdots\; s_{\lambda-2,0} = 0,\; s_{\lambda-1,0} = 1.\]
But now
\[\begin{aligned} \frac{d\,s_{\varkappa-1,0}}{dx} &= s_{\varkappa,0} + s_{\varkappa-1,1}, \\ \frac{d^2\,s_{\varkappa-2,0}}{dx^2} &= s_{\varkappa,0} + 2 s_{\varkappa-1,1} + s_{\varkappa-2,2}, \\ \dots\quad &\quad\dots\quad\dots\quad\dots\quad\dots \\ \frac{d^\varkappa s_{0,0}}{dx^\varkappa} &= s_{\varkappa,0} + \varkappa s_{\varkappa-1,1} + \frac{\varkappa(\varkappa-1)}{1\ldotp 2} s_{\varkappa-2,2} + \cdots + s_{0,\varkappa}. \end{aligned}\]

If \(\varkappa < \lambda - 1\), these equations show that in general \(s_{\alpha,\beta} = 0\) if \(\alpha + \beta < \lambda - 1\). If we set \(\varkappa = \lambda - 1\), it follows from them, with the help of the well-known identity
\[(1 - 1)^\mu = 1 - \mu + \frac{\mu(\mu-1)}{1\ldotp 2} - \cdots + (-1)^\mu = 0\]
that \(s_{\lambda-1,0},\penalty300  s_{\lambda-2,1},\penalty300  \cdots\) are alternately equal to \(+1\) and \(-1\). If, finally, \(\varkappa = \lambda\), we conclude in the same way that \(s_{\lambda,0} = -s_{\lambda-1,1} = +s_{\lambda-2,2} = \cdots = (-1)^\lambda s_{0,\lambda}\). We thus have the theorem:

\emph{The expression}\FA{q-F05-2-9b}
\[s_{\alpha,\beta} = y_1^{(\alpha)} z_1^{(\beta)} + y_2^{(\alpha)} z_2^{(\beta)} + \cdots + y_\lambda^{(\alpha)} z_\lambda^{(\beta)}\tag{9.}\]
\emph{is equal to zero if \(\alpha + \beta < \lambda - 1\), and equal to \((-1)^\beta\) if \(\alpha + \beta = \lambda - 1\).}

Among the relations just developed are the equations\FA{q-F05-2-10}
\[\left\{\begin{array}{lllllll} z_1 & y_1 + & z_2 & y_2 + & \cdots + & z_\lambda & y_\lambda = 0, \\ z_1^{(1)} & y_1 + & z_2^{(1)} & y_2 + & \cdots + & z_\lambda^{(1)} & y_\lambda = 0, \\ \dots & & \dots & & \cdots & \dots & \dots, \\ z_1^{(\lambda-2)} & y_1 + & z_2^{(\lambda-2)} & y_2 + & \cdots + & z_\lambda^{(\lambda-2)} & y_\lambda = 0, \\ z_1^{(\lambda-1)} & y_1 + & z_2^{(\lambda-1)} & y_2 + & \cdots + & z_\lambda^{(\lambda-1)} & y_\lambda = (-1)^{\lambda-1}. \end{array}\right. \tag{10.}\]

If we had \(D(z_1,\penalty300  z_2,\penalty300  \cdots z_\lambda) = 0\), it would follow from the equations \(s_{0,0} = 0\), \(s_{0,1} = 0,\penalty300  \cdots s_{0,\lambda-2} = 0\) that \(s_{0,\lambda-1}\) vanishes too, whereas in fact this expression has the value \((-1)^{\lambda-1}\). Hence the functions \(z_1,\penalty300  z_2,\penalty300  \cdots z_\lambda\) are independent of one another. If we compare the equations \Go{en-q-F05-2-8}{(8.)} with the equations \Go{en-q-F05-2-10}{(10.)}, we see that the relation between the functions \(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda\) and \(z_1,\penalty300  z_2,\penalty300  \cdots z_\lambda\) is a reciprocal one, \NFolio{F05}{250}apart from the sign when \(\lambda\) is even. From every relation between these two systems of functions we can therefore derive a new one by interchanging
\[\text{with}\quad \begin{array}{llll} y_1, \cdots & y_\lambda, & z_1, \cdots & z_\lambda \\ (-1)^{\lambda-1} z_1, \cdots & (-1)^{\lambda-1} z_\lambda & y_1, \cdots & y_\lambda.\end{array}\]
In this way we get, for example, from equation \Go{en-q-F05-2-4}{(4.)}\FA{q-F05-2-11}
\[y_\varkappa = (-1)^{\varkappa-1} \frac{D(z_1, z_2, \ldots z_{\varkappa-1}, z_{\varkappa+1}, \ldots z_\lambda)}{D(z_1, z_2, \ldots z_\lambda)}. \tag{11.}\]
For this reason we call \(z_1,\penalty300  z_2,\penalty300  \cdots z_\lambda\) the functions \emph{adjoint} to the functions \(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda\) \Fn{I had originally used the expression “reciprocal functions,” but exchanged it for the expression “adjoint functions” after the paper of Mr. \emph{Fuchs} (this Journal, vol. 76) had come to my knowledge.}.

\Head{\SecMark{F05-s3}{§ 3}§ 3.}
If, composing row by row, we form the product of the two determinants
\[
,\]
one of which is equal to \(D(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda)\) and the other to \(D(z_{\varkappa+1},\penalty300  z_{\varkappa+2},\penalty300  \cdots z_\lambda)\), we get
\[%
.\]

Since all the elements of this determinant that the first \(\varkappa\) rows have in common with the last \(\lambda - \varkappa\) columns vanish, it reduces to the product of the two determinants
\[%
.\]

\NFolio{F05}{251}The first is equal to \(D(y_1,\penalty300  y_2,\penalty300  \cdots y_\varkappa)\). In the other, all the elements to the left of the diagonal that runs from upper right to lower left vanish. Hence the only nonvanishing term in its expansion is
\[(-1)^{\frac{1}{2}(\lambda-\varkappa)(\lambda-\varkappa-1)} s_{\lambda-1,0}\, s_{\lambda-2,1} \cdots s_{\varkappa,\lambda-\varkappa-1} = 1.\]
We thus arrive at the equation
\[D(y_1, y_2, \cdots y_\lambda)\, D(z_{\varkappa+1}, z_{\varkappa+2}, \cdots z_\lambda) = D(y_1, y_2, \cdots y_\varkappa).\]
If we set \(\varkappa = 0\), it reads\FA{q-F05-3-12}
\[D(y_1, y_2, \cdots y_\lambda)\, D(z_1, z_2, \cdots z_\lambda) = 1. \tag{12.}\]

This shows once more that, if \(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda\) are independent of one another, there can be no linear relation between \(z_1,\penalty300  z_2,\penalty300  \cdots z_\lambda\) either. As the result of this development we can state the theorems:

\emph{The product of the determinant of several functions and the determinant of the functions adjoint to them is equal to 1.}

\emph{If \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \varrho,\penalty300  \sigma,\penalty300  \tau,\penalty300  \cdots\) denotes a permutation of the numbers \(1,\penalty300  2,\penalty300  \cdots \lambda\), then}
\[D(y_\alpha, y_\beta, y_\gamma, \cdots) = \varepsilon\, D(z_\varrho, z_\sigma, z_\tau, \cdots)\, D(y_1, y_2, \cdots y_\lambda)\tag{13.}\]
\emph{and}
\[D(z_\alpha, z_\beta, z_\gamma, \cdots) = \varepsilon\, D(y_\varrho, y_\sigma, y_\tau, \cdots)\, D(z_1, z_2, \cdots z_\lambda) \tag{14.}\]
\emph{where \(\varepsilon = +1\) or \(-1\) depending on whether the permutation belongs to the first or the second class.}

This theorem yields a simple proof of formula \Go{en-q-F05-3-2}{(2.)}. For if the functions adjoint to the functions
\[u_1, u_2, \cdots u_\mu, v_1, v_2, \cdots v_\nu\]
are
\[u_1', u_2', \cdots u_\mu', v_1', v_2', \cdots v_\nu',\]
and if we set
\[w_\varkappa = D(u_1, u_2, \cdots u_\mu, v_\varkappa),\]
then we also have
\[w_\varkappa = (-1)^{\varkappa-1} D(v_1', v_2' \cdots v_{\varkappa-1}', v_{\varkappa+1}', \cdots v_\nu')\, D(u_1, u_2, \cdots u_\mu, v_1, v_2, \cdots v_\nu).\]

If, further, the functions adjoint to the functions \(v_1',\penalty300  v_2',\penalty300  \cdots v_\nu'\) are \(v_1'',\penalty300  v_2'',\penalty300  \cdots v_\nu''\), then
\[\begin{gathered} v_\varkappa'' = (-1)^{\nu+\varkappa} \frac{D(v_1', v_2', \ldots v_{\varkappa-1}', v_{\varkappa+1}', \ldots v_\nu')}{D(v_1', v_2', \ldots v_\nu')} \\ = \frac{(-1)^{\nu-1} w_\varkappa}{D(v_1', v_2', \ldots v_\nu')\, D(u_1, u_2, \ldots u_\mu, v_1, v_2, \ldots v_\nu)} = \frac{(-1)^{\nu-1} w_\varkappa}{D(u_1, u_2, \ldots u_\mu)}. \end{gathered}\]
\NFolio{F05}{252}Hence
\[\begin{gathered} \frac{D(u_1, u_2, \ldots u_\mu, v_1, v_2, \ldots v_\nu)}{D(u_1, u_2, \ldots u_\mu)} = \frac{1}{D(v_1', v_2', \ldots v_\nu')} = D(v_1'', v_2'', \cdots v_\nu'') \\ = \frac{D(w_1, w_2, \ldots w_\nu)}{(D(u_1, u_2, \ldots u_\mu))^\nu}, \end{gathered}\]
or\FA{q-F05-3-2}
\[D(u_1, u_2, \cdots u_\mu, v_1, v_2, \cdots v_\nu) = \frac{D(w_1, w_2, \ldots w_\nu)}{(D(u_1, u_2, \ldots u_\mu))^{\nu-1}}. \tag{2.}\]

\Head{\SecMark{F05-s4}{§ 4}§ 4.}
So far we have dealt only with the quantities \(z_\varkappa\). We now turn to the expressions
\[P(y, z_\varkappa) = (-1)^{\varkappa-1} \frac{D(y, y_1, \ldots y_{\varkappa-1}, y_{\varkappa+1}, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_\lambda)}. \tag{6.}\]
The determinant
\[\begin{vmatrix} y & y_1 & \cdots & y_\lambda \\ y^{(1)} & y_1^{(1)} & \cdots & y_\lambda^{(1)} \\ \dots & \dots & \dots & \dots \\ y^{(\lambda-1)} & y_1^{(\lambda-1)} & \cdots & y_\lambda^{(\lambda-1)} \\ y^{(\varkappa)} & y_1^{(\varkappa)} & \cdots & y_\lambda^{(\varkappa)}\end{vmatrix}\]
vanishes identically if \(\varkappa < \lambda\). If we expand it by the elements in the last row, we arrive at the equation
\[y^{(\varkappa)} D(y_1, y_2, \cdots y_\lambda) - y_1^{(\varkappa)} D(y, y_2, \cdots y_\lambda) + \cdots + (-1)^\lambda y_\lambda^{(\varkappa)} D(y, y_1, \cdots y_{\lambda-1}) = 0.\]
Dividing by \(D(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda)\), we get from it\FA{q-F05-4-15}
\[y^{(\varkappa)} = y_1^{(\varkappa)} P(y, z_1) + y_2^{(\varkappa)} P(y, z_2) + \cdots + y_\lambda^{(\varkappa)} P(y, z_\lambda) \qquad (\varkappa < \lambda). \tag{15.}\]

We now set ourselves the task of forming a function \(P(y, z)\) which is a homogeneous linear differential expression of order \((\lambda-1)\) both in \(y\) and in \(z\), and which for \(z = z_\varkappa\) takes the value \(P(y, z_\varkappa)\). If we set
\[P(y, z) = Yz + Y_1 z^{(1)} + \cdots + Y_{\lambda-1} z^{(\lambda-1)},\]
where \(Y,\penalty300  Y_1,\penalty300  \cdots Y_{\lambda-1}\) denote homogeneous linear differential expressions of order \((\lambda-1)\) in \(y\), then to determine these \(\lambda\) unknown coefficients we have the \(\lambda\) linear equations
\[P(y, z_\varkappa) = Y z_\varkappa + Y_1 z_\varkappa^{(1)} + \cdots + Y_{\lambda-1} z_\varkappa^{(\lambda-1)},\]
whose determinant \(D(z_1,\penalty300  z_2,\penalty300  \cdots z_\lambda)\) is different from zero. Hence the function \(P(y, z)\) is completely determined by the conditions it is to satisfy. To find it conveniently, we take the path by which \NFolio{F05}{253}one usually derives \emph{Lagrange}'s interpolation formula. We first form a homogeneous bilinear differential expression that vanishes for \(z = z_1,\penalty300  \cdots z_{\varkappa-1},\penalty300  z_{\varkappa+1},\penalty300  \cdots z_\lambda\) and has the value \(P(y, z_\varkappa)\) for \(z = z_\varkappa\). Such an expression is
\[D(y, y_1, \cdots y_{\varkappa-1}, y_{\varkappa+1}, \cdots y_\lambda)\, D(z, z_1, \cdots z_{\varkappa-1}, z_{\varkappa+1}, \cdots z_\lambda).\]
Then, adding up all the expressions formed in this way, we get
\[\begin{gathered} P(y, z) = D(y, y_2, y_3, \cdots y_\lambda)\, D(z, z_2, z_3, \cdots z_\lambda) \\ + D(y, y_1, y_3, \cdots y_\lambda)\, D(z, z_1, z_3, \cdots z_\lambda) + \cdots + D(y, y_1, y_2, \cdots y_{\lambda-1})\, D(z, z_1, z_2, \cdots z_{\lambda-1}). \end{gathered} \tag{16.}\]
From this it follows that\FA{q-F05-4-17}
\[P(y_\varkappa, z) = (-1)^{\varkappa-1} \frac{D(z, z_1, \ldots z_{\varkappa-1}, z_{\varkappa+1}, \ldots z_\lambda)}{D(z_1, z_2, \ldots z_\lambda)}. \tag{17.}\]

For these expressions we have the equations, analogous to the relations \Go{en-q-F05-4-15}{(15.)},
\[z^{(\varkappa)} = z_1^{(\varkappa)} P(y_1, z) + z_2^{(\varkappa)} P(y_2, z) + \cdots + z_\lambda^{(\varkappa)} P(y_\lambda, z) \qquad (\varkappa < \lambda). \tag{18.}\]

From equation \Go{en-q-F05-2-3}{(3.)} we get
\[\frac{D(z_1 \ldots z_{\varkappa-1}, z_{\varkappa+1}, \ldots z_\lambda)}{D(z_1, z_2, \ldots z_\lambda)} \cdot \frac{D(z, z_1, \ldots z_\lambda)}{D(z_1, z_2 \ldots z_\lambda)} = -\frac{d}{dx} \frac{D(z, z_1 \ldots z_{\varkappa-1}, z_{\varkappa+1}, \ldots z_\lambda)}{D(z_1, z_2, \ldots z_\lambda)}.\]

Hence it follows from the equations \Go{en-q-F05-2-11}{(11.)} and \Go{en-q-F05-4-17}{(17.)}, if we also set
\[P'(z) = (-1)^\lambda \frac{D(z, z_1, \ldots z_\lambda)}{D(z_1, z_2, \ldots z_\lambda)},\tag{19.}\]
that\FA{q-F05-4-20}
\[y_\varkappa P'(z) = (-1)^{\lambda-1} \frac{d}{dx} P(y_\varkappa, z). \tag{20.}\]

\Head{\SecMark{F05-s5}{§ 5}§ 5.}
The expressions \(P(y)\) and \(P'(z)\) are defined as quotients of determinants, and the function \(P(y, z)\) is represented as a sum of products of determinants. We now want to bring all these expressions into the form of determinants.

By equation \Go{en-q-F05-3-12}{(12.)} we have
\[P(y) = (-1)^\lambda \frac{D(y, y_1, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_\lambda)} = (-1)^\lambda D(y, y_1, \cdots y_\lambda)\, D(z_1, z_2, \cdots z_\lambda)\]
or, equally,
\[(-1)^\lambda
. \tag{22.}\]

If, as above, we set
\[-P(y, z) + Yz + Y_1 z^{(1)} + \cdots + Y_{\lambda-1} z^{(\lambda-1)} = 0,\]
equation \Go{en-q-F05-4-15}{(15.)} goes over into
\[-y^{(\varkappa)} + Y s_{\varkappa,0} + Y_1 s_{\varkappa,1} + \cdots + Y_{\lambda-1} s_{\varkappa,\lambda-1} = 0.\]
Eliminating the \(\lambda + 1\) quantities
\[-1, Y, Y_1, \cdots Y_{\lambda-1}\]
from these \(\lambda + 1\) homogeneous linear equations, we find the equation
\[%
 = 0.\]

On the left side the coefficient of \(P(y, z)\) is the determinant \(\sum \pm s_{0,0}\, s_{1,1} \cdots s_{\lambda-1,\lambda-1}\). In it all the elements above the diagonal that runs from upper right to lower left vanish. Hence it reduces to the term
\[(-1)^{\frac{1}{2}\lambda(\lambda-1)} s_{0,\lambda-1}\, s_{1,\lambda-2} \cdots s_{\lambda-1,0} = 1.\]

Consequently\FA{q-F05-5-23}
\[P(y, z) = - %
. \tag{23.}\]

The equations \Go{en-q-F05-2-7}{(7.)} and \Go{en-q-F05-4-20}{(20.)} give the value of the derivative of \(P(y, z)\) when either \(y\) has one of the values \(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda\) or \(z\) has \NFolio{F05}{255}one of the values \(z_1,\penalty300  z_2,\penalty300  \cdots z_\lambda\). In general, this derivative can be calculated as follows:

In equation \Go{en-q-F05-5-23}{(23.)}, which is to be differentiated with respect to \(x\), imagine that \(s_{\alpha,\beta}\) has been replaced by its value from formula \Go{en-q-F05-2-9b}{(9.)}. Then let the derivative of the determinant on the right side of equation \Go{en-q-F05-5-23}{(23.)} have the value \(P_1\) when \(z,\penalty300  z_1,\penalty300  \cdots z_\lambda\) are treated as constant, but the value \(P_2\) when \(y,\penalty300  y_1,\penalty300  \cdots y_\lambda\) are treated as constant. By a well-known theorem of the differential calculus we have, under these assumptions,
\[\frac{d}{dx} P(y, z) = P_1 + P_2.\]

In this equation
\[P_1 = - \begin{vmatrix} 0 & z & \cdots & z^{(\lambda-2)} & z^{(\lambda-1)} \\ y & s_{0,0} & \cdots & s_{0,\lambda-2} & s_{0,\lambda-1} \\ \dots & \dots & \dots & \dots & \dots \\ y^{(\lambda-2)} & s_{\lambda-2,0} & \cdots & s_{\lambda-2,\lambda-2} & s_{\lambda-2,\lambda-1} \\ y^{(\lambda)} & s_{\lambda,0} & \cdots & s_{\lambda,\lambda-2} & s_{\lambda,\lambda-1} \end{vmatrix}, P_2 = - \begin{vmatrix} 0 & z & \cdots & z^{(\lambda-2)} & z^{(\lambda)} \\ y & s_{0,0} & \cdots & s_{0,\lambda-2} & s_{0,\lambda} \\ \dots & \dots & \dots & \dots & \dots \\ y^{(\lambda-2)} & s_{\lambda-2,0} & \cdots & s_{\lambda-2,\lambda-2} & s_{\lambda-2,\lambda} \\ y^{(\lambda-1)} & s_{\lambda-1,0} & \cdots & s_{\lambda-1,\lambda-2} & s_{\lambda-1,\lambda} \end{vmatrix}.\]

The determinant
\[(-1)^\lambda \begin{vmatrix} z & 0 & z & \cdots & z^{(\lambda-1)} \\ s_{0,0} & y & s_{0,0} & \cdots & s_{0,\lambda-1} \\ \dots & \dots & \dots & \dots & \dots \\ s_{\lambda,0} & y^{(\lambda)} & s_{\lambda,0} & \cdots & s_{\lambda,\lambda-1}\end{vmatrix}\]
vanishes identically, because the elements of the first column agree with those of the third. If we expand it by the elements in the first column, only three of which are different from zero, we get
\[z\, P(y) - s_{\lambda-1,0}\, P_1 + s_{\lambda,0}\, P(y, z) = 0.\]

In a similar way we arrive at the equation
\[y\, P'(z) - s_{0,\lambda-1}\, P_2 + s_{0,\lambda}\, P(y, z) = 0.\]
But now
\[s_{\lambda-1,0} = 1,\; s_{0,\lambda-1} = (-1)^{\lambda-1},\; s_{0,\lambda} = (-1)^\lambda s_{\lambda,0}.\]

Consequently the preceding equations give
\[\frac{d}{dx} P(y, z) = z\, P(y) - (-1)^\lambda y\, P'(z). \tag{24.}\]

\NFolio{F05}{256}\Head{\SecMark{F05-s6}{§ 6}§ 6.}
Let us make some applications of the relations we have developed to the theory of linear differential equations. From the equations \Go{en-q-F05-2-7}{(7.)} and \Go{en-q-F05-2-11}{(11.)} we immediately get the theorem:

\emph{Of two systems of adjoint functions, each contains the multipliers of the linear differential equation whose integrals are the functions of the other, and in which the coefficient of the highest derivative is equal to one.}

So if
\[P(y) = \frac{d^\lambda y}{dx^\lambda} + p_1 \frac{d^{\lambda-1} y}{dx^{\lambda-1}} + \cdots + p_\lambda y, \tag{25.}\]
then
\[P'(z) = \frac{d^\lambda z}{dx^\lambda} - \frac{d^{\lambda-1}(p_1 z)}{dx^{\lambda-1}} + \cdots + (-1)^\lambda p_\lambda z\tag{26.}\]
and
\[\begin{gathered} P(y, z) = z \frac{d^{\lambda-1} y}{dx^{\lambda-1}} + \left(p_1 z - \frac{dz}{dx}\right) \frac{d^{\lambda-2} y}{dx^{\lambda-2}} + \left(p_2 z - \frac{d(p_1 z)}{dx} + \frac{d^2 z}{dx^2}\right) \frac{d^{\lambda-3} y}{dx^{\lambda-3}} \\ + \cdots + \left(p_{\lambda-1} z - \frac{d(p_{\lambda-2} z)}{dx} + \cdots + (-1)^{\lambda-1} \frac{d^{\lambda-1} z}{dx^{\lambda-1}}\right) y. \end{gathered} \tag{27.}\]

If \(p\) is a given function of \(x\), and \(y\) is an integral of the complete linear differential equation
\[P(y) = p,\]
then it follows from the equations \Go{en-q-F05-2-7}{(7.)} and \Go{en-q-F05-4-15}{(15.)} that
\[y^{(\varkappa)} = y_1^{(\varkappa)} \int z_1\, p\, dx + y_2^{(\varkappa)} \int z_2\, p\, dx + \cdots + y_\lambda^{(\varkappa)} \int z_\lambda\, p\, dx.\]

This gives the theorem:

\emph{If \(y_1,\penalty300  y_2,\penalty300  \cdots y_\lambda\) are integrals, independent of one another, of the homogeneous linear differential equation \(P(y) = 0\) of order \(\lambda\), in which the coefficient of the highest derivative is equal to 1, and if \(z_1,\penalty300  z_2,\penalty300  \cdots z_\lambda\) are the functions adjoint to them, then}
\[y = y_1 \int z_1\, p\, dx + y_2 \int z_2\, p\, dx + \cdots + y_\lambda \int z_\lambda\, p\, dx\]
\emph{is the general integral of the complete linear differential equation \(P(y) = p\).}

For \(\varkappa = \lambda\) formula \Go{en-q-F05-2-3}{(3.)} reads
\[\frac{D(y, y_1, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_\lambda)} = - \frac{D(y_1, y_2, \ldots y_\lambda)}{D(y_1, y_2, \ldots y_{\lambda-1})} \frac{d}{dx} \frac{D(y, y_1, \ldots y_{\lambda-1})}{D(y_1, y_2, \ldots y_\lambda)}.\]

\NFolio{F05}{257}If we set for brevity
\[D_\varkappa = D(y_1, y_2, \cdots y_\varkappa),\; D_0 = 1,\]
then by applying this formula repeatedly we arrive at the equation\FA{q-F05-6-28}
\[P(y) = \frac{D_\lambda}{D_{\lambda-1}} \frac{d}{dx} \frac{D_{\lambda-1}^2}{D_\lambda D_{\lambda-2}} \frac{d}{dx} \cdots \frac{d}{dx} \frac{D_1^2}{D_2 D_0} \frac{d}{dx} \frac{y}{D_1}. \tag{28.}\]

For \(\varkappa = 1\) we get from formula \Go{en-q-F05-2-3}{(3.)}
\[\frac{D(z, z_1, \ldots z_\lambda)}{D(z_1, z_2, \ldots z_\lambda)} = - \frac{D(z_1, z_2, \ldots z_\lambda)}{D(z_2, z_3, \ldots z_\lambda)} \frac{d}{dx} \frac{D(z, z_2, \ldots z_\lambda)}{D(z_1, z_2, \ldots z_\lambda)}.\]

If we bear in mind that
\[D(z_{\varkappa+1}, z_{\varkappa+2}, \cdots z_\lambda) = \frac{D_\varkappa}{D_\lambda},\]
we find by applying this formula repeatedly the equation\FA{q-F05-6-29}
\[P'(z) = \frac{1}{D_1} \frac{d}{dx} \frac{D_1^2}{D_2 D_0} \frac{d}{dx} \cdots \frac{d}{dx} \frac{D_{\lambda-1}^2}{D_\lambda D_{\lambda-2}} \frac{d}{dx} \frac{D_\lambda z}{D_{\lambda-1}}. \tag{29.}\]

The theorem contained in the equations \Go{en-q-F05-6-28}{(28.)} and \Go{en-q-F05-6-29}{(29.)} can be stated like this:

\emph{The multipliers of the linear differential equation}
\[v_\lambda \frac{d}{dx} v_{\lambda-1} \frac{d}{dx} \cdots \frac{d}{dx} v_1 \frac{d}{dx} v_0\, y = 0\]
\emph{satisfy the linear differential equation}
\[v_0 \frac{d}{dx} v_1 \frac{d}{dx} \cdots \frac{d}{dx} v_{\lambda-1} \frac{d}{dx} v_\lambda\, z = 0.\]

Berlin, June 1873.

\UnitStart{F06}{1}{1874b. Interchange of Argument and Parameter}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 78 (1874), pp.~93–96}
\NFolio{F06}{93}\ChapTitle{On the Interchange of Argument and Parameter in the Integrals of Linear Differential Equations\Fn{This paper first appeared as an occasional publication on October 31, 1873, to celebrate the fifty-year jubilee of the director, Mr. \emph{Bonnell}.}}
\Center{(By Mr. \emph{G. Frobenius}.)}
\ShortRule
The theorem on the interchange of argument and parameter in those integrals of algebraic functions that involve logarithms was already extended by \emph{Abel} (Oeuvres complètes, vol. II, p. 58) to the integrals of functions which satisfy homogeneous linear differential equations with rational functions as coefficients. \emph{Jacobi} (this Journal, vol. 32, p. 189) gave the result a more elegant form, and most recently Mr. \emph{Fuchs} (this Journal, vol. 76, p. 177) has taken it as the starting point for new investigations. While studying \emph{Jacobi}'s paper I noticed that the expressions appearing in his somewhat complicated formula have a very simple meaning: they are the well-known representations of the integrals of certain complete linear differential equations by the integrals of the reduced ones. I will derive that theorem briefly here in the form to which I have brought it, without going further into the developments by which I succeeded in penetrating the meaning of \emph{Jacobi}'s formula, and without using the relations that are partly proved, partly assumed in his paper.

If one can completely integrate the two ordinary linear differential equations\FA{q-F06-0-1}
\[P_x(y) = p_0(x) y + p_1(x) \frac{dy}{dx} + \cdots + p_\lambda(x) \frac{d^\lambda y}{dx^\lambda} \qquad \text{and}\tag{1.}\]
\[P'_{x'}(z) = q_0(x') z + q_1(x') \frac{dz}{dx'} + \cdots + q_\lambda(x') \frac{d^\lambda z}{dx'^\lambda},\tag{2.}\]
then one can also give the general integral of the partial differential equation\FA{q-F06-0-3}
\[P_x P'_{x'}(w) = 0.\tag{3.}\]
For if \(y_1,\penalty300  y_2,\penalty300  \ldots y_\lambda\) form a complete system of integrals, independent of one another, of the differential equation \Go{en-q-F06-0-1}{(1.)}, and if \(f'_1,\penalty300  f'_2,\penalty300  \ldots f'_\lambda\) are arbitrary functions of \(x'\), then \(f'_1 y_1 + f'_2 y_2 + \cdots + f'_\lambda y_\lambda\) is its general integral, and therefore \(w\) satisfies the differential equation\FA{q-F06-0-4}
\[P'_{x'}(w) = f'_1 y_1 + f'_2 y_2 + \cdots + f'_\lambda y_\lambda. \tag{4.}\]

\NFolio{F06}{94}If \(\zeta'_\varkappa\) is a function of \(x'\) alone that satisfies the differential equation \(P'_{x'}(z) = f'_\varkappa\), and so, just like \(f'_\varkappa\), an arbitrary function of \(x'\), then \(\zeta'_1 y_1 + \zeta'_2 y_2 + \cdots + \zeta'_\lambda y_\lambda\) is a particular integral of the differential equation \Go{en-q-F06-0-4}{(4.)}, since we can assume that \(y_1,\penalty300  y_2,\penalty300  \ldots y_\lambda\) do not contain the variable \(x'\). So if \(z'_1,\penalty300  z'_2,\penalty300  \ldots z'_\lambda\) are integrals, independent of one another, of the differential equation \(P'_{x'}(z) = 0\), and \(\eta_1,\penalty300  \eta_2,\penalty300  \ldots \eta_\lambda\) are arbitrary functions of \(x\), then
\[w = \zeta'_1 y_1 + \cdots + \zeta'_\lambda y_\lambda + \eta_1 z'_1 + \cdots + \eta_\lambda z'_\lambda\tag{5.}\]
is the general integral, containing \(2\lambda\) arbitrary functions, of \Go{en-q-F06-0-4}{(4.)} and consequently also of the partial differential equation \Go{en-q-F06-0-3}{(3.)}.

If \(p_0(x),\penalty300  p_1(x),\penalty300  \ldots p_\lambda(x)\) are polynomials in \(x\), then, provided that \(x' < x\) in absolute value, we can expand
\[P_x\left(\frac{1}{x - x'}\right)\]
in a series that proceeds by positive integral powers of \(x'\) and contains only finitely many positive powers of \(x\), but infinitely many negative ones. If
\[\sum C_{\alpha\beta} x^\alpha x'^\beta\]
is the sum of the terms with positive exponents, then \(C_{\alpha\beta}\) occurs in the term
\[P_x\left(\frac{x'^\beta}{x^{\beta+1}}\right)\]
and is equal to the coefficient of \(x^\alpha\) in
\[P_x\left(\frac{1}{x^{\beta+1}}\right).\]
So if \(\xi\) describes a circle that winds once, in the positive sense, around the origin of the plane of construction, then
\[C_{\alpha\beta} = \frac{1}{2\pi i} \int P_\xi\left(\frac{1}{\xi^{\beta+1}}\right) \frac{d\xi}{\xi^{\alpha+1}}. \tag{6.}\]

The sum of the powers of \(x\) with negative exponents is the coefficient of \(\xi^{-1}\) in the expansion of the expression
\[\frac{1}{x - \xi} P_\xi\left(\frac{1}{\xi - x'}\right)\]
in powers of \(\xi\), if we assume \(x > \xi > x'\) in absolute value. That sum is therefore equal to
\[\frac{1}{2\pi i} \int \frac{1}{x - \xi} P_\xi\left(\frac{1}{\xi - x'}\right) d\xi.\]

The value of this integral is easy to find. For it is a sum of \(\lambda + 1\) terms of the form
\[\frac{1}{2\pi i} \int \frac{p_\varkappa(\xi)}{x - \xi} \frac{d^\varkappa}{d\xi^\varkappa} \left(\frac{1}{\xi - x'}\right) d\xi = \frac{(-1)^\varkappa}{2\pi i} \int \frac{p_\varkappa(\xi)}{x - \xi} \frac{d^\varkappa}{dx'^\varkappa} \left(\frac{1}{\xi - x'}\right) d\xi.\]

\NFolio{F06}{95}But now, since \(x\) lies outside and \(x'\) inside the circle described by \(\xi\),
\[\frac{p_\varkappa(x')}{x - x'} = \frac{1}{2\pi i} \int \frac{p_\varkappa(\xi)}{x - \xi} \frac{d\xi}{\xi - x'}\]
and therefore
\[\frac{d^\varkappa}{dx'^\varkappa} \left(\frac{p_\varkappa(x')}{x - x'}\right) = \frac{1}{2\pi i} \int \frac{p_\varkappa(\xi)}{x - \xi} \frac{d^\varkappa}{dx'^\varkappa} \left(\frac{1}{\xi - x'}\right) d\xi.\]

So if we set
\[P'_{x'}(z) = -p_0(x') z + \frac{d(p_1(x') z)}{dx'} - \cdots + (-1)^{\lambda-1} \frac{d^\lambda(p_\lambda(x') z)}{dx'^\lambda}, \tag{7.}\]
the integral to be calculated is equal to
\[P'_{x'}\left(\frac{1}{x' - x}\right).\]

We thus arrive at the formula found by \emph{Jacobi}\FA{q-F06-0-8}
\[P_x\left(\frac{1}{x - x'}\right) - P'_{x'}\left(\frac{1}{x' - x}\right) = \sum C_{\alpha\beta} x^\alpha x'^\beta. \tag{8.}\]

If we assume \(x' > x\) when expanding the left side of this equation, we get a further determination of \(C_{\alpha\beta}\):
\[C_{\alpha\beta} = - \frac{1}{2\pi i} \int P'_\xi\left(\frac{1}{\xi^{\alpha+1}}\right) \frac{d\xi}{\xi^{\beta+1}}. \tag{9.}\]

We now assume that the functions
\[F(x, x') \quad\text{and}\quad F'(x', x)\]
satisfy the complete linear differential equations
\[P_x(y) = \frac{1}{x - x'} \quad\text{and}\quad P'_{x'}(z) = \frac{1}{x' - x}.\]
Then
\[u = F(x, x') - F'(x', x)\]
is a solution of the partial differential equation
\[P_x P'_{x'}(u) = P'_{x'}\left(\frac{1}{x - x'}\right) - P_x\left(\frac{1}{x' - x}\right).\]

If, further,
\[F_\alpha(x) \quad\text{and}\quad F'_\beta(x')\]
are integrals of the differential equations
\[P_x(y) = x^\alpha \quad\text{and}\quad P'_{x'}(z) = x'^\beta,\]
then the function
\[v = \sum C_{\alpha\beta} F_\alpha(x) F'_\beta(x')\]
satisfies the partial differential equation
\[P_x P'_{x'}(v) = \sum C_{\alpha\beta} x^\alpha x'^\beta.\]

By equation \Go{en-q-F06-0-8}{(8.)}, therefore, \(w = u - v\) is a solution of the partial \NFolio{F06}{96}differential equation
\[P_x P'_{x'}(w) = 0,\]
and consequently
\[F(x, x') - F'(x', x) = \sum C_{\alpha\beta} F_\alpha(x) F'_\beta(x') + \zeta'_1 y_1 + \cdots + \zeta'_\lambda y_\lambda + \eta_1 z'_1 + \cdots + \eta_\lambda z'_\lambda.\]

Now suppose that the arbitrary constants contained in the functions \(F_\alpha(x)\) and \(F'_\beta(x')\) have been fixed in some definite way. Then, since
\[F(x, x') - \zeta'_1 y_1 - \cdots - \zeta'_\lambda y_\lambda \quad\text{and}\quad F'(x', x) + \eta_1 z'_1 + \cdots + \eta_\lambda z'_\lambda\]
are the general integrals of the differential equations
\[P_x(y) = \frac{1}{x - x'} \quad\text{and}\quad P'_{x'}(z) = \frac{1}{x' - x},\]
the functions \(F(x, x')\) and \(F'(x', x)\) can always be chosen so that\FA{q-F06-0-10}
\[F(x, x') - F'(x', x) = \sum C_{\alpha\beta} F_\alpha(x) F'_\beta(x').\tag{10.}\]
Conversely, it is easy to convince oneself that, if \(F(x, x')\) and \(F'(x', x)\) are unambiguously defined, the functions \(F_\alpha(x)\) and \(F'_\beta(x')\) can always be chosen so that equation \Go{en-q-F06-0-10}{(10.)} is fulfilled. Now since an equation between two expressions that contain many-valued quantities can, if it is a complete one, have no other meaning than that to every value of the left side there corresponds a value of the right, and conversely, we have proved the theorem:

\emph{If}
\[P_x(y) = p_0(x) y + p_1(x) \frac{dy}{dx} + \cdots + p_\lambda(x) \frac{d^\lambda y}{dx^\lambda}\]
\emph{and}
\[P'_{x'}(z) = -p_0(x') z + \frac{d(p_1(x') z)}{dx'} - \cdots + (-1)^{\lambda-1} \frac{d^\lambda(p_\lambda(x') z)}{dx'^\lambda}\]
\emph{, and if the functions}
\[F(x, x'), \qquad F'(x', x), \qquad F_\alpha(x), \qquad F'_\beta(x')\]
\emph{satisfy the differential equations}
\[P_x(y) = \frac{1}{x - x'}, \qquad P'_{x'}(z) = \frac{1}{x' - x}, \qquad P_x(y) = x^\alpha, \qquad P'_{x'}(z) = x'^\beta\]
\emph{, then}
\[F(x, x') - F'(x', x) = \sum C_{\alpha\beta} F_\alpha(x) F'_\beta(x')\]
\emph{where the summation indices of the finite double sum run from zero on through all positive values for which}
\[C_{\alpha\beta} = \frac{1}{2\pi i} \int P_\xi\left(\frac{1}{\xi^{\beta+1}}\right) \frac{d\xi}{\xi^{\alpha+1}} = - \frac{1}{2\pi i} \int P'_\xi\left(\frac{1}{\xi^{\alpha+1}}\right) \frac{d\xi}{\xi^{\beta+1}}\]
\emph{has a nonvanishing value.}

Berlin, May 1873.

\UnitStart{F07}{1}{1875a. Determinants and Metric Geometry}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 79 (1875), pp.~185–247}
\NFolio{F07}{185}\ChapTitle{Applications of the Theory of Determinants to Metric Geometry}
\Center{(By Mr. \emph{G. Frobenius}.)}
\ShortRule
In 1868 a prize question set by the philosophical faculty of the University of Berlin led me to take up the applications of the theory of determinants to metric geometry, and at that time I wrote several papers on this subject, which other work has until now kept me from publishing. Meanwhile I came to see the paper by Mr. \emph{Darboux}, Sur les relations entre les groupes de points, de cercles et de sphères dans le plan et dans l'espace \textup{[On the Relations between Groups of Points, Circles, and Spheres in the Plane and in Space]}, (Annales de l'Ecole Normale, 2\textsuperscript{e} Série, Tome I, année 1872 p. 323), just as I was putting together a short summary of my investigations. In that paper I found a large part of the metric relations and geometric constructions that I had treated, developed in a very elegant and original way. But while in Mr. \emph{Darboux} the geometric constructions have no connection with the metric relations, it is precisely one of the main purposes of my work to show how the solutions of complicated geometric problems can be read off from a few metric relations with the greatest ease and simplicity.

Partly for this reason, and partly because it is difficult to present those of my results that are not contained in that paper separately from the others, I will communicate my developments here in condensed form.

Since the relations that hold in the plane are found in the same way as the corresponding ones in space, I will not go into them in detail, but will instead consider the figures on the surface of the sphere before those in space. I cite the third edition of Mr. \emph{Baltzer}'s theory of determinants as B. and the paper by Mr. \emph{Darboux} as D.

\NFolio{F07}{186}\Head{\SecMark{F07-h425}{I. Relations in systems of circles, points and great circles on the sphere}I.}
\Head{Relations in systems of circles, points and great circles on the sphere.}
\Head{\SecMark{F07-s1}{§ 1}§ 1.}
A circle on a sphere of radius 1 has two spherical centers, which are antipodal points, and four spherical radii, of which any two that belong to the same center add up to \(2\pi\). When the center and radius of a circle are given, we understand by its interior that one of the two parts of the spherical surface bounded by it on which its center lies, or the other one, according as its radius is smaller or greater than \(\pi\), and by its positive sense of rotation the one opposite to that of the hand of a clock lying on the surface of the sphere in the interior of the circle. Let \(F\) be one of the two points of intersection of two circles that intersect, and let \(G\) and \(H\) be the points that follow immediately after \(F\) on the two circles in the positive sense. If we then pass, in the sense of rotation we have fixed, from the tangent \(FG\) to the tangent \(FH\), we describe the angle that the two circles make at the point \(F\). Now intuition shows that the angles that two circles make at their two points of intersection add up to \(2\pi\). Nevertheless we can speak of \emph{the} angle of two circles, as long as we consider only the cosine of the angle. When other functions of the angle are needed, we will, if the line of centers of the two circles is given, give one of their two points of intersection preference over the other, for example the one lying to the left of the line of centers. If this is \(F\), and if we join it to the centers \(A\) and \(B\) by those arcs of great circles that are equal to the radii of the two circles, then the angle \(AFB\) is equal to the angle formed by the two circles.

Hence, if \(\varphi\) is the angle of two intersecting circles with the radii \(r\) and \(s\), and \(a\) is the distance of their centers, then
\[\sin r \sin s \cos \varphi = \cos a - \cos r \cos s. \tag{1.}\]
When the points of intersection are not real, or the circles are not real, the angle \(\varphi\) is defined by this equation up to sign. If the second circle is a great circle, then \(\sin r \cos \varphi = \cos a\), or, if \(p\) denotes the distance of the center of the circle \(r\) from the great circle,
\[\cos \varphi = \frac{\sin p}{\sin r}. \tag{2.}\]
\NFolio{F07}{187}The distance of a point from a great circle is to be taken as positive or negative according as the point lies on the same side of the great circle as its pole or not. If the first circle is a point and the second a great circle, then accordingly
\[\lim \sin r \cos \varphi = \sin p. \tag{3.}\]
If the second circle is a point, and \(\tau\) is the length of the spherical tangent drawn from it to the first, then \(\cos a = \cos r \cos \tau\) and therefore
\[\lim \sin s \cos \varphi = -2 \cot r \sin^2 \frac{\tau}{2}. \tag{4.}\]
If both circles are points and \(\tau\) is their distance, then
\[\lim \sin r \sin s \cos \varphi = -2 \sin^2 \frac{\tau}{2}. \tag{5.}\]
The relations that hold in systems of circles therefore include, as special cases, those that hold in groups of points, circles and great circles.

As coordinate triangle we choose a triangle with three right angles, whose first, second and third vertices follow one another in the positive sense of rotation. By the coordinates of a point we understand the cosines of its spherical distances from the vertices of the coordinate triangle.

\Head{\SecMark{F07-s2}{§ 2}§ 2.}
In a system of five circles I call \(r_\varkappa\) the radius of the \(\varkappa\)\textsuperscript{th} circle and \(x_\varkappa,\penalty300  y_\varkappa,\penalty300  z_\varkappa\) the coordinates of its center. In a second system I denote the analogous quantities by primes. If \(c_{\varkappa\lambda}\) is then the cosine of the distance of the centers of the \(\varkappa\)\textsuperscript{th} circle in the first system and the \(\lambda\)\textsuperscript{th} in the second, and \(\varphi_{\varkappa\lambda}\) is the angle at which these two circles intersect, then
\[\sin r_\varkappa \sin r'_\lambda \cos \varphi_{\varkappa\lambda} = c_{\varkappa\lambda} - \cos r_\varkappa \cos r'_\lambda = x_\varkappa x'_\lambda + y_\varkappa y'_\lambda + z_\varkappa z'_\lambda - \cos r_\varkappa \cos r'_\lambda.\]
Now form the product of the two identically vanishing determinants
\[(0, x, y, z, \cos r)(0, x', y', z', -\cos r').\]
These symbols denote determinants whose rows are obtained by giving the quantities that occur in them the indices 1, 2, \(\ldots\) 5 in turn. One then sees that\FA{q-F07-2-6}
\[\sum \pm \cos \varphi_{11} \ldots \cos \varphi_{55} = 0,\tag{6.}\]
\NFolio{F07}{188}and that in two systems of more than five circles the analogous determinants vanish as well. The same equation is found by taking the determinant
\[\begin{vmatrix} 1 & \cos r'_1 & \ldots & \cos r'_5 \\ \cos r_1 & c_{11} & \ldots & c_{15} \\ \dots & \dots & \dots & \dots \\ \cos r_5 & c_{51} & \ldots & c_{55} \end{vmatrix},\]
which vanishes because of the known relation (B. § 17, 3)\FA{q-F07-2-7}
\[\sum \pm c_{11} \ldots c_{44} = 0,\tag{7.}\]
and subtracting the elements of the first row, multiplied by \(\cos r_\varkappa\), from those of the \((\varkappa+1)\)\textsuperscript{th}.

If the first four circles of the first system have the same orthogonal circle \(R\), and we take this as the last circle of the second system, then in the determinant \Go{en-q-F07-2-6}{(6.)} the elements of the last column vanish except for the last one, and therefore the angles at which four circles with a common radical center are cut by four arbitrary others satisfy the relation\FA{q-F07-2-8}
\[\sum \pm \cos \varphi_{11} \ldots \cos \varphi_{44} = 0. \tag{8.}\]
If \(R'\) is the orthogonal circle of the first three circles of the second system, and \(R'\) is cut at right angles by \(R\), then we can choose \(R'\) as the fourth circle of the first system. Since in the determinant \Go{en-q-F07-2-8}{(8.)} the elements of the last row then vanish except for the last one, the angles of two systems of circles whose orthogonal circles intersect at right angles satisfy the relation\FA{q-F07-2-9}
\[\sum \pm \cos \varphi_{11} \cos \varphi_{22} \cos \varphi_{33} = 0. \tag{9.}\]
The condition that \(R\) form a right angle with \(R'\) is fulfilled when the circles of the second system have the same radical axis, because then among their infinitely many orthogonal circles there is always one that cuts \(R\) at right angles; also when the centers of the three circles of the second system lie on a great circle that passes through the center of \(R\), or when the three circles of the second system meet \(R\) in one point, or when the six circles of both systems pass through one point. If the second system is identical with the first, only the last case remains possible, and therefore equation \Go{en-q-F07-2-9}{(9.)} is then \NFolio{F07}{189}the condition for the three circles to meet in one point. The results we have found can be summed up in the theorem:

\emph{The determinant formed from the cosines of the angles at which \(n\) circles are cut by \(n\) others vanishes unconditionally when \(n > 4\); when \(n = 4\), if the four circles of one of the systems have the same radical center; when \(n = 3\), if the orthogonal circles of the two systems intersect at right angles.}

One special case of formula \Go{en-q-F07-2-9}{(9.)} I will mention right here. If the three circles of the first system have the same radical axis, and \(r'_1\) and \(r'_2\) coincide with \(r_1\) and \(r_2\), while \(r'_3\) is an arbitrary circle that cuts the circles \(r_1,\penalty300  r_2,\penalty300  r_3\) at the angles \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\), then
\[\begin{vmatrix} 1 & \cos(r_1 r_2) & \cos \varphi_1 \\ \cos(r_2 r_1) & 1 & \cos \varphi_2 \\ \cos(r_3 r_1) & \cos(r_3 r_2) & \cos \varphi_3 \end{vmatrix} = 0,\]
where \((r_1 r_2)\) denotes the angle of the circles \(r_1\) and \(r_2\). In this determinant the coefficient of \(\cos \varphi_1\) is
\[-(\cos(r_3 r_1) - \cos(r_3 r_2) \cos(r_2 r_1)) = \sin(r_3 r_2) \sin(r_2 r_1),\]
because quite generally \((r_3 r_1) = (r_3 r_2) + (r_2 r_1)\). Dropping the factor \(\sin(r_1 r_2)\), we get the following relation between the angles at which three circles with a common radical axis are cut by an arbitrary fourth:
\[\sin(r_2 r_3) \cos \varphi_1 + \sin(r_3 r_1) \cos \varphi_2 + \sin(r_1 r_2) \cos \varphi_3 = 0. \tag{10.}\]
If, for example, \(\varphi_3 = \frac{\pi}{2}\), then
\[\frac{\sin(r_1 r_3)}{\cos \varphi_1} = \frac{\sin(r_2 r_3)}{\cos \varphi_2}, \tag{11.}\]
in words:

\emph{The sines of the angles at which all the circles of a pencil cut one among them are to one another as the cosines of the angles at which they cut an orthogonal circle of that one.}

From this it follows:

\emph{The circles that form a right angle with a definite circle cut the circles that pass through two fixed points of it at angles with proportional cosines.}

\emph{The circles that pass through two fixed points of a definite circle} \NFolio{F07}{190}\emph{cut the circles that form a right angle with this circle at angles with proportional cosines.}

I will come back to the converses of these theorems below (\Go{en-F07-s5}{§ 5}). Here there may be room for the following remark. If \(A,\penalty300  B,\penalty300  C\) are the centers of the circles \(r_1,\penalty300  r_2,\penalty300  r_3\), and \(F\) is one of their points of intersection, then in the triangles \(ACF\) and \(BCF\) we have
\[\frac{\sin(r_1 r_3)}{\sin(ACF)} = \frac{\sin(AC)}{\sin(AF)} \quad\text{and}\quad \frac{\sin(r_2 r_3)}{\sin(BCF)} = \frac{\sin(BC)}{\sin(BF)}.\]
But if the common line of centers of the circles under consideration is always traversed in one and the same sense, then \(ACF = BCF\). Consequently
\[\frac{\sin(r_1 r_3)}{\sin(r_2 r_3)} = \frac{\sin(AC)}{\sin(CB)} : \frac{\sin(AF)}{\sin(FB)},\]
and therefore, if \(D\) is the center of similitude of the two circles \(r_1\) and \(r_2\),
\[\frac{\sin(r_1 r_3)}{\sin(r_2 r_3)} = \frac{\sin(AC)}{\sin(CB)} : \frac{\sin(AD)}{\sin(DB)}\]
or, using the customary notation for the cross ratio,
\[\frac{\cos \varphi_1}{\cos \varphi_2} = (ABCD). \tag{12.}\]
We thus have the theorem:

\emph{The radical center of all circles that cut two given circles at angles whose cosines stand in a constant ratio divides, together with the center of similitude of the two circles, their line of centers in a cross ratio that is equal to that constant ratio.}

We take up formula \Go{en-q-F07-2-9}{(9.)} once more. If the angles at which three given circles are cut by three other circles satisfy the relation\FA{q-F07-2-13}
\[\cos \varphi_{\varkappa 3} = k_1 \cos \varphi_{\varkappa 1} + k_2 \cos \varphi_{\varkappa 2},\tag{13.}\]
in which \(k_1\) and \(k_2\) are two parameters independent of \(\varkappa\), then \(\sum \pm \cos \varphi_{11} \cos \varphi_{22} \cos \varphi_{33} = 0\), and therefore the orthogonal circle \(R\) of the given circles forms a right angle with the orthogonal circle \(R'\) of the cutting circles. So if we let the third cutting circle \(r'_3\) vary in accordance with condition \Go{en-q-F07-2-13}{(13.)}, the circle \(R'\) remains unchanged, because it is completely determined by the condition that it cut the first two cutting circles and the circle \(R\) at right angles. This gives the theorem:

\emph{All circles that cut three given circles at angles whose cosines are the same three linear functions of the cosines of the angles} \NFolio{F07}{191}\emph{at which the three given circles are cut by two definite circles have, together with the orthogonal circle of the given circles, the same radical center.}

\Head{\SecMark{F07-s3}{§ 3}§ 3.}
We now set ourselves the task of finding out what values the left-hand sides of the equations treated in the preceding section take when the conditions under which they vanish are not fulfilled.

If 1, 2 and 3 are three points, of which the \(\varkappa\)\textsuperscript{th} has the coordinates \(x_\varkappa,\penalty300  y_\varkappa,\penalty300  z_\varkappa\), then, following \emph{v. Staudt}, I call the expression
\[m = \sin(123) = \sum \pm x_1 y_2 z_3\]
the sine of the spherical triangle (123). If 1, 2, 3, 4 are the centers of four circles, I put\FA{q-F07-3-14}
\[m_1 = \sin(432),\quad m_2 = \sin(413),\quad m_3 = \sin(421),\quad m_4 = \sin(123), \tag{14.}\]
where a rule is followed that is analogous to \emph{Möbius}'s “law of edges” (B. § 17, 2). In a second system of four circles I denote the corresponding quantities by primes. Further I put\FA{q-F07-3-15}
\[r_{\varkappa\lambda} = \sin r_\varkappa \sin r'_\lambda \cos \varphi_{\varkappa\lambda} = c_{\varkappa\lambda} - \cos r_\varkappa \cos r'_\lambda. \tag{15.}\]
Then, by multiplying the two determinants
\[(x, y, z, \cos r) =(m_1 \cos r_1 + \cdots + m_4 \cos r_4)\]
and
\[(x', y', z', -\cos r') = - (m'_1 \cos r'_1 + \cdots + m'_4 \cos r'_4),\]
we arrive at the equation\FA{q-F07-3-16}
\[\sum \pm r_{11} \ldots r_{44} = -(m_1 \cos r_1 + \cdots + m_4 \cos r_4)(m'_1 \cos r'_1 + \cdots + m'_4 \cos r'_4). \tag{16.}\]

The same formula is found by bringing the determinant \(\sum \pm r_{11} \ldots r_{44}\) into the form
\[\begin{vmatrix} 1 & \cos r'_1 & \ldots & \cos r'_4 \\ \cos r_1 & c_{11} & \ldots & c_{14} \\ \dots & \dots & \dots & \dots \\ \cos r_4 & c_{41} & \ldots & c_{44}\end{vmatrix}\]
and then expanding it by the elements standing in the first row and column (B. § 3, 16 and § 16, 2 and 3).

From equation \Go{en-q-F07-3-16}{(16.)} we get once again, for two systems \NFolio{F07}{192}of five circles, the relation\FA{q-F07-3-6}
\[\sum \pm r_{11} \ldots r_{55} = 0. \tag{6.}\]
For this determinant of order five is (B. § 6, 1) the fourth root of the determinant of the adjoint system. But in the latter, by equation \Go{en-q-F07-3-16}{(16.)}, the elements of any two rows, and of any two columns, are proportional, and therefore it vanishes identically.

To be able to draw further conclusions from formula \Go{en-q-F07-3-16}{(16.)}, we must examine the expression
\[m_1 \cos r_1 + \cdots + m_4 \cos r_4\]
more closely. If the points 1, 2 and 3 lie on a great circle, then \(m_4 = 0\). We give this great circle the direction in which one must move from the point 1 to the point 2 if one does not want to pass the point 3. This convention determines the sign of the distance \(h\) of the point 4 from the great circle. The three segments into which the great circle is divided by the points 1, 2 and 3, and whose sum is \(2\pi\), we call
\[a_1 = (23),\quad a_2 = (31),\quad a_3 = (12).\]
Then
\[m_\varkappa = \sin a_\varkappa \sin h \qquad (\varkappa = 1, 2, 3)\]
and therefore
\[m_1 \cos r_1 + \cdots + m_4 \cos r_4 = \sin h (\sin a_1 \cos r_1 + \cdots + \sin a_3 \cos r_3).\]

If the points 1, 2 and 3 do not lie on a great circle, we transform the expression under consideration by means of the known relation (B. § 17, 3)\FA{q-F07-3-17}
\[c_1 m_1 + \cdots + c_4 m_4 = 0, \tag{17.}\]
in which \(c_1, \ldots c_4\) are the cosines of the distances of an arbitrary point from the points 1, \(\ldots\) 4. If \(\tau_1, \ldots \tau_4\) are the tangents drawn from this point to the circles, then
\[c_\varkappa = \cos r_\varkappa \cos \tau_\varkappa\]
and consequently\FA{q-F07-3-18}
\[m_1 \cos r_1 \cos \tau_1 + \cdots + m_4 \cos r_4 \cos \tau_4 = 0. \tag{18.}\]
If the arbitrary point is the center of the orthogonal circle of the first three circles, whose radius we denote by \(R_4\), then \(\tau_1 = \tau_2 = \tau_3 = R_4\), and therefore, omitting the index 4,\FA{q-F07-3-19}
\[m_1 \cos r_1 + \cdots + m_4 \cos r_4 = -m \sin r \tan R \cos(rR), \tag{19.}\]
\NFolio{F07}{193}where \((rR)\) denotes the angle of the two circles \(r\) and \(R\). When \(R\) approaches the value \(\frac{1}{2}\pi\), we get \(\tan R = \infty\) and \(m = 0\) at the same time. The limit of the expression just considered is then, as shown above,
\[\sin h (\sin a_1 \cos r_1 + \cdots + \sin a_3 \cos r_3).\]
If we let the two circles \(r\) and \(R\) coincide, we therefore have
\[\lim m \tan R = -(\sin a_1 \cos r_1 + \cdots + \sin a_3 \cos r_3). \tag{20.}\]

If no three of the four centers lie on a great circle, then equation \Go{en-q-F07-3-19}{(19.)} shows that the expression
\[m_\varkappa \sin r_\varkappa \tan R_\varkappa \cos(r_\varkappa R_\varkappa)\tag{21.}\]
has the same value whether we put \(\varkappa = 1,\penalty300  2,\penalty300  3,\penalty300 \) or 4. Since the relation of a system of four circles to the system of their four orthogonal circles is a reciprocal one, it follows that, if \(M_\varkappa\) has the same meaning in the system of the orthogonal circles as \(m_\varkappa\) has in the system of the given circles,
\[M_\varkappa \sin R_\varkappa \tan r_\varkappa \cos(r_\varkappa R_\varkappa)\tag{22.}\]
too, and therefore also
\[\frac{m_\varkappa \cos r_\varkappa}{M_\varkappa \cos R_\varkappa},\tag{23.}\]
is a constant quantity. As a consequence, equation \Go{en-q-F07-3-18}{(18.)} yields the relations
\[\sum \frac{\cos \tau_\varkappa}{\tan r_\varkappa \tan R_\varkappa \cos(r_\varkappa R_\varkappa)} = 0 \quad\text{and}\quad \sum M_\varkappa \cos R_\varkappa \cos \tau_\varkappa = 0, \tag{24.}\]
and, if \(T_1, \ldots T_4\) are the tangents drawn from the arbitrary point to the circles \(R_1, \ldots R_4\),
\[\sum \frac{\cos T_\varkappa}{\tan r_\varkappa \tan R_\varkappa \cos(r_\varkappa R_\varkappa)} = 0 \quad\text{and}\quad \sum m_\varkappa \cos r_\varkappa \cos T_\varkappa = 0. \tag{25.}\]

With the help of formula \Go{en-q-F07-3-19}{(19.)} we can bring equation \Go{en-q-F07-3-16}{(16.)} into the form\FA{q-F07-3-26}
\[\sum \pm r_{11} \ldots r_{44} = -m \sin r \tan R \cos(rR)\, m' \sin r' \tan R' \cos(r'R').\tag{26.}\]
If the four circles of the first system have the same orthogonal circle, then \(\cos(rR) = 0\) as well, and therefore\FA{q-F07-3-27}
\[\sum \pm r_{11} \ldots r_{44} = 0\tag{27.}\]
or\FA{q-F07-3-28}
\[m_1 \cos r_1 + \cdots + m_4 \cos r_4 = 0, \tag{28.}\]
as follows immediately from \Go{en-q-F07-3-18}{(18.)} by letting the arbitrary point \NFolio{F07}{194}coincide with the center of the orthogonal circle. Formula \Go{en-q-F07-3-16}{(16.)} shows, moreover, that equation \Go{en-q-F07-3-27}{(27.)} is always fulfilled when the four circles of one of the systems are great circles.

Relation \Go{en-q-F07-3-26}{(26.)} can be written still more elegantly. If three circles \(r_1,\penalty300  r_2,\penalty300  r_3\) are cut by a circle \(r (= r'_4)\) at the angles \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\), and three other circles \(r'_1,\penalty300  r'_2,\penalty300  r'_3\) by a circle \(r' (= r_4)\) at the angles \(\varphi'_1,\penalty300  \varphi'_2,\penalty300  \varphi'_3\), then\FA{q-F07-3-29}
\[\begin{vmatrix} \cos(rr') & \sin r'_1 \cos \varphi'_1 & \ldots & \sin r'_3 \cos \varphi'_3 \\ \sin r_1 \cos \varphi_1 & r_{11} & \ldots & r_{13} \\ \dots & \dots & \dots & \dots \\ \sin r_3 \cos \varphi_3 & r_{31} & \ldots & r_{33} \end{vmatrix} = -m \operatorname{tg} R\; m' \operatorname{tg} R' \cos(rR') \cos(r'R). \tag{29.}\]
If, in particular, the circles \(r\) and \(r'\) are the orthogonal circles of the two systems of three circles under consideration, then\FA{q-F07-3-30}
\[\sum \pm r_{11} r_{22} r_{33} = -m \tan R\; m' \tan R' \cos(RR'), \tag{30.}\]
or, if \(A\) is the distance of the centers of the two orthogonal circles,
\[\sum \pm r_{11} r_{22} r_{33} = mm' \left(1 - \frac{\cos A}{\cos R \cos R'}\right). \tag{31.}\]
Dividing formulas \Go{en-q-F07-3-30}{(30.)} and \Go{en-q-F07-3-29}{(29.)}, we get the equation\FA{q-F07-3-32}
\[\frac{\sum \pm \cos \varphi_{11} \cos \varphi_{22} \cos \varphi_{33}}{\sum \pm \cos \varphi_{11} \ldots \cos \varphi_{44}} = \frac{\cos(RR')}{\cos(r_4 R) \cos(r'_4 R')}. \tag{32.}\]
If \(R_1, \ldots R_4\) and \(R'_1, \ldots R'_4\) are the orthogonal circles of two systems of four circles, and \(R_{\varkappa\lambda} = \sin R_\varkappa \sin R'_\lambda \cos(R_\varkappa R'_\lambda)\), then equation \Go{en-q-F07-3-30}{(30.)} shows that the determinant \(\sum \pm R_{11} \ldots R_{44}\) is equal, up to a factor that is easily taken out, to the determinant adjoint to \(\sum \pm r_{11} \ldots r_{44}\). But it may be enough here to have pointed to the relations that follow from this remark.

If four circles with a common orthogonal circle \(R\) are cut by four arbitrary others, then by equation \Go{en-q-F07-3-27}{(27.)}
\[\begin{vmatrix} r_{11} & \ldots & r_{13} & \sin r_1 \cos \varphi_1 \\ \dots & \dots & \dots & \dots \\ r_{41} & \ldots & r_{43} & \sin r_4 \cos \varphi_4 \end{vmatrix} = 0,\]
where \(\varphi_\varkappa\) is written for \(\varphi_{\varkappa 4}\). With the help of formula \Go{en-q-F07-3-30}{(30.)} we can expand this equation by the elements standing in the last column, and after suppressing the factor \(m' \tan R' \cos(RR')\) we get, between the angles at which four circles with the same radical center \NFolio{F07}{195}are cut by an arbitrary other circle, the relation\FA{q-F07-3-33}
\[m_1 \sin r_1 \cos \varphi_1 + \cdots + m_4 \sin r_4 \cos \varphi_4 = 0. \tag{33.}\]
If we apply it to four arbitrary cutting circles, we get four linear equations, from which formula \Go{en-q-F07-3-27}{(27.)} results again. Equation \Go{en-q-F07-3-33}{(33.)} also holds between the angles at which four arbitrary circles are cut by a great circle.

\Head{\SecMark{F07-s4}{§ 4}§ 4.}
We now turn to the formulas that are found by polarization from those developed so far. When the cosine of the angle at which two circles intersect is equal to one, we say that the two circles touch. Accordingly every tangent of a circle has a definite direction, and consequently two circles have only two common tangents. To determine the length of one of them, we must traverse it in the positive direction from its point of contact with the first circle to its point of contact with the second. So if \(\tau\) is the length of one common tangent, the length of the other is \(2\pi - \tau\). Hence the cosine of the common tangent is a uniquely defined function.

If \(a\) is the distance of the centers of the two circles \(r\) and \(s\), then
\[\cos r \cos s \cos \tau = \cos a - \sin r \sin s. \tag{34.}\]
If the circle \(s\) is a great circle, \(p\) the distance of the center of the circle \(r\) from it, and \(\varphi\) the angle \((rs)\), then
\[\lim \cos s \cos \tau = -2 \tan r \sin^2 \frac{1}{2}\varphi. \tag{35.}\]
If \(r\) and \(s\) are both great circles, then
\[\lim \cos r \cos s \cos \tau = -2 \sin^2 \frac{1}{2}\varphi. \tag{36.}\]

If in two systems of five (or more) circles \(\tau_{\varkappa\lambda}\) is the common tangent of the circles \(r_\varkappa\) and \(r'_\lambda\), then\FA{q-F07-4-37}
\[\sum \pm \cos \tau_{11} \ldots \cos \tau_{55} = 0. \tag{37.}\]
By the axis of similitude of three circles we understand the great circle that cuts them at equal angles. Hence the axis of similitude is the polar of the radical center of the three polar circles, that is, of the point from which the tangents to the three polar circles are of equal length. The polar circle of the orthogonal circle of three circles is a circle whose common \NFolio{F07}{196}tangents with the three polar circles are quadrants, and which we will therefore call their \emph{quadrant circle}. Since the radical center is the center of the orthogonal circle, the following theorems hold:

\emph{The center of the quadrant circle of three circles is the pole of their axis of similitude, and its radius is the complement of the angle at which the axis of similitude cuts the three circles.}

\emph{The quadrant circle of three circles is that parallel circle of their axis of similitude whose latitude is equal to the angle at which the axis of similitude cuts the three circles.}

\emph{The great circles that have their axis of similitude in common with three given circles envelop the quadrant circle of these three.}

Now if in equation \Go{en-q-F07-4-37}{(37.)} the first four circles of the first system have the same axis of similitude, then they also have the same quadrant circle. Taking this as the fifth circle of the second system, we get, between the common tangents of four circles with the same axis of similitude and four arbitrary other circles, the relation
\[\sum \pm \cos \tau_{11} \ldots \cos \tau_{44} = 0. \tag{38.}\]
Finally, the equation
\[\sum \pm \cos \tau_{11} \cos \tau_{22} \cos \tau_{33} = 0\tag{39.}\]
says that the quadrant circle of the circles of one system has the same axis of similitude with the circles of the other system. This condition is always fulfilled when the circles of one of the systems have the same center of similitude, and so touch the same two great circles. For the tangents that an arbitrary circle has in common with three circles that have the same center of similitude, this gives the relation
\[\sin \tau_{23} \cos \tau_1 + \sin \tau_{31} \cos \tau_2 + \sin \tau_{12} \cos \tau_3 = 0. \tag{40.}\]

If \(\tau_3 = \frac{1}{2}\pi\), then consequently
\[\frac{\cos \tau_1}{\cos \tau_2} = \frac{\sin \tau_{13}}{\sin \tau_{23}}. \tag{41.}\]
To be able to interpret this equation more simply, we construct the polar of the center of \(r_3\), which we also call the equatorial circle of \(r_3\). It is the axis of similitude of the cutting circle and the two great circles that form the common tangents of the circles \(r_1,\penalty300  r_2,\penalty300  r_3\). If one of these two great circles cuts that axis of similitude in \(O\) and touches the two circles \(r_1\) and \(r_2\) in \(O_1\) and \(O_2\), then \(OO_1 = \frac{1}{2}\pi \pm \tau_{13}\) \NFolio{F07}{197}and \(OO_2 = \frac{1}{2}\pi \pm \tau_{23}\) and therefore
\[\frac{\cos \tau_1}{\cos \tau_2} = \frac{\cos(OO_1)}{\cos(OO_2)}, \tag{42.}\]
in words:

\emph{If a circle has the same axis of similitude with two great circles, then the cosines of the tangents that it has in common with all the circles touching the two great circles are to one another as the cosines of the distances of the points of contact with one of the two great circles from the point where this great circle cuts that axis of similitude.}

This gives the theorems:

\emph{The circles that have a definite great circle as axis of similitude have tangents with proportional cosines in common with the circles that touch two great circles contained among those circles.}

\emph{The circles that touch two fixed great circles have tangents with proportional cosines in common with the circles that have the same axis of similitude with those great circles.}

\emph{The axis of similitude of all circles that have in common with two given circles tangents whose cosines stand in a constant ratio divides, together with the radical axis of the two circles, the angle of their equatorial circles in a cross ratio that is equal to that constant ratio.}

Finally we get the theorem:

\emph{All circles that have in common with three given circles tangents whose cosines are the same three linear functions of the cosines of the tangents that the three given circles have in common with two definite circles have, together with the axis of similitude of the given circles, the same axis of similitude.}

If \(c_{\varkappa\lambda}\) is the cosine of the distance of the centers of the circles \(r_\varkappa\) and \(r'_\lambda\), and
\[t_{\varkappa\lambda} = \cos r_\varkappa \cos r'_\lambda \cos \tau_{\varkappa\lambda} = c_{\varkappa\lambda} - \sin r_\varkappa \sin r'_\lambda, \tag{43.}\]
then\FA{q-F07-4-44}
\[\sum \pm t_{11} \ldots t_{44} = -(m_1 \sin r_1 + \cdots + m_4 \sin r_4)(m'_1 \sin r'_1 + \cdots + m'_4 \sin r'_4). \tag{44.}\]
If \(p_1, \ldots p_4\) are the distances of the centers of the circles of the first system from an arbitrary great circle, then
\[m_1 \sin p_1 + \cdots + m_4 \sin p_4 = 0. \tag{45.}\]
If this great circle cuts the circle \(r_\varkappa\) at the angle \(\varphi_\varkappa\), then
\[\sin p_\varkappa = \cos \varphi_\varkappa \sin r_\varkappa\]
\NFolio{F07}{198}and therefore
\[m_1 \sin r_1 \cos \varphi_1 + \cdots + m_4 \sin r_4 \cos \varphi_4 = 0. \tag{46.}\]
Let \(T\) be the axis of similitude of the circles \(r_1,\penalty300  r_2,\penalty300  r_3\) and at the same time the size of the angle at which it cuts the three circles. Letting the arbitrary great circle coincide with \(T\), we then get, omitting the index 4,\FA{q-F07-4-47}
\[m_1 \sin r_1 + \cdots + m_4 \sin r_4 = m \sin r \left(1 - \frac{\cos(rT)}{\cos T}\right), \tag{47.}\]
where \((rT)\) denotes the angle of the circles \(r\) and \(T\). Therefore\FA{q-F07-4-48}
\[\sum \pm t_{11} \ldots t_{44} = 0\tag{48.}\]
both, as formula \Go{en-q-F07-4-44}{(44.)} shows, when the circles of one of the systems are points, and also, as formula \Go{en-q-F07-4-47}{(47.)} shows, when the circles of one of the systems have the same axis of similitude. Finally, by \Go{en-q-F07-4-47}{(47.)}, four circles have the same axis of similitude under the condition\FA{q-F07-4-48s}
\[m_1 \sin r_1 + \cdots + m_4 \sin r_4 = 0. \tag{48*.}\]

If \(\tau_1,\penalty300  \tau_2,\penalty300  \tau_3\) are the common tangents of a circle \(r\) with the circles \(r_1,\penalty300  r_2,\penalty300  r_3\), and \(\tau'_1,\penalty300  \tau'_2,\penalty300  \tau'_3\) those of a circle \(r'\) with the circles \(r'_1,\penalty300  r'_2,\penalty300  r'_3\), and if \(\tau\) is the common tangent of the circles \(r\) and \(r'\), then\FA{q-F07-4-49}
\[\left\{\begin{aligned} & \begin{vmatrix} \cos \tau & \cos r'_1 \cos \tau'_1 & \ldots & \cos r'_3 \cos \tau'_3 \\ \cos r_1 \cos \tau_1 & t_{11} & \ldots & t_{13} \\ \dots & \dots & \dots & \dots \\ \cos r_3 \cos \tau_3 & t_{31} & \ldots & t_{33} \end{vmatrix} \\ & = -m \tan r\; m' \tan r' \left(1 - \frac{\cos(r'T)}{\cos T}\right) \left(1 - \frac{\cos(rT')}{\cos T'}\right). \end{aligned}\right. \tag{49.}\]

If in this formula \(r\) and \(r'\) are the quadrant circles of the circles of the two systems, and \(C\) is the distance of their centers, and so the angle of the two axes of similitude, then
\[\cos r \cos r' \cos \tau = \cos C - \sin r \sin r'\]
or
\[\sin T \sin T' \cos \tau = \cos C - \cos T \cos T'.\]
Since, further, the distance of the center of \(r'\) from the great circle \(T\) is equal to \(\frac{1}{2}\pi - C\), we have
\[\cos(r'T) = \frac{\cos C}{\sin r'} = \frac{\cos C}{\cos T'}.\]
Substituting these values, we get
\[\sum \pm t_{11} t_{22} t_{33} = mm' \left(1 - \frac{\cos C}{\cos T \cos T'}\right). \tag{50.}\]
\NFolio{F07}{199}If the centers of the three circles of the first system lie on a great circle, the right-hand side of this formula is to be transformed with the help of the limit equation
\[\lim m \tan T = \sin a_1 \sin r_1 + \sin a_2 \sin r_2 + \sin a_3 \sin r_3.\tag{51.}\]

For the common tangents of four circles with the same axis of similitude and an arbitrary other circle, formula \Go{en-q-F07-4-48}{(48.)} gives the relation
\[m_1 \cos r_1 \cos \tau_1 + \cdots + m_4 \cos r_4 \cos \tau_4 = 0. \tag{52.}\]
The same equation holds between the tangents drawn from a point to four arbitrary circles.

\Head{\SecMark{F07-s5}{§ 5}§ 5.}
To give an idea of how fruitful these investigations are, we will show that formula \Go{en-q-F07-5-30}{(30.)} is completely sufficient for solving the problem of constructing a circle that cuts three given circles at given angles.

Let the circles \(r_1,\penalty300  r_2,\penalty300  r_3\) be given, and let them not meet in one point. Let two circles \(r = r'_1\) and \(s = r'_2\) cut the circle \(r_\varkappa\) at the angles \(\varphi_\varkappa = \varphi_{\varkappa 1}\) and \(\psi_\varkappa = \varphi_{\varkappa 2}\). Further let \(r'_3\) be a circle that does not pass through a point of intersection of the circles \(r\) and \(s\), but otherwise lies quite arbitrarily. If \(r'_3\) cuts the circle \(r_\varkappa\) at the angle \(\varphi_{\varkappa 3}\), then\FA{q-F07-5-30}
\[\sum \pm r_{11} r_{22} r_{33} = -m \tan R\; m' \tan R' \cos(RR'). \tag{30.}\]
So if \(\cos(RR') = 0\), then \(\sum \pm r_{11} r_{22} r_{33}\) vanishes too, and therefore, if the circle \(r'_3\) is not to be subjected to any further restriction, the elements of the first two columns in this determinant must be proportional. We must therefore have\FA{q-F07-5-53}
\[\frac{\cos \varphi_1}{\cos \psi_1} = \frac{\cos \varphi_2}{\cos \psi_2} = \frac{\cos \varphi_3}{\cos \psi_3} = k,\tag{53.}\]
where \(k\) is a parameter independent of the value of the index. Conversely, it follows from these equations that the determinant vanishes, and hence also \(\cos(RR')\), since by the assumptions made both \(m \tan R\) and \(m' \tan R'\) are different from zero. Because the circle \(r'_3\) is arbitrary, the equation \(\cos(RR') = 0\) says that \NFolio{F07}{200}every circle \(R'\) that cuts \(r\) and \(s\) orthogonally also forms a right angle with \(R\), or that the circles \(r\), \(s\) and \(R\) have the same radical axis. If we hold the circles \(r_1,\penalty300  r_2,\penalty300  r_3\) and \(s\) fixed, but let \(r\) run through all circles that satisfy condition \Go{en-q-F07-5-53}{(53.)}, then \(r\) always passes through the points of intersection of \(R\) and \(s\). But if we hold \(r\), \(s\) and \(r_1\) fixed, and let \(r_2\) and \(r_3\) vary under the restriction \Go{en-q-F07-5-53}{(53.)}, then \(R\) remains fixed, because this circle is completely determined by the conditions that it pass through the points of intersection of \(r\) and \(s\) and cut \(r_1\) orthogonally. We thus have the theorems:

\emph{All circles that cut three given circles at angles with proportional cosines pass through two fixed points of the orthogonal circle of these three.}

\emph{All circles that cut two given circles at angles with proportional cosines cut at right angles a definite circle passing through the points of intersection of these two.}

The converses of these theorems were already mentioned at the end of \Go{en-F07-s2}{§ 2}. It was also shown there that
\[k = \frac{\sin(rR)}{\sin(sR)} = (ABCD)\tag{54.}\]
if \(A\), \(B\) and \(C\) are the centers of the circles \(r\), \(s\) and \(R\), and \(D\) is the center of similitude of the circles \(r\) and \(s\).

To learn more precisely where the two fixed points of the circle \(R\) that occur in the first theorem lie, we try to determine the radical axis of the pencil of circles that cut the three given circles at angles with proportional cosines. It is that circle of the pencil which is a great circle. If we choose this circle for \(s\), and call \(p_1,\penalty300  p_2,\penalty300  p_3\) the distances of the centers of the circles \(r_1,\penalty300  r_2,\penalty300  r_3\) from \(s\), then
\[\cos \psi_\varkappa = \frac{\sin p_\varkappa}{\sin r_\varkappa}\]
and therefore
\[k = \frac{\sin r_\varkappa \cos \varphi_\varkappa}{\sin p_\varkappa}.\]
We construct three circles concentric with the circles \(r_\varkappa\), whose radii \(r'_\varkappa\) are determined by the equation
\[\sin r'_\varkappa = \sin r_\varkappa \cos \varphi_\varkappa.\tag{55.}\]
These are enveloped, as is easy to see, by the chords \NFolio{F07}{201}that cut the circles \(r_\varkappa\) at the respective angles \(\varphi_\varkappa\). Then
\[\frac{\sin p_\varkappa}{\sin r'_\varkappa} = \frac{1}{k},\]
so the great circle \(s\) cuts the three auxiliary circles \(r'_1,\penalty300  r'_2,\penalty300  r'_3\) at equal angles and is therefore their axis of similitude. This consideration gives the theorem:

\emph{If three angles vary in such a way that the ratios of their cosines do not change, then the chords that cut three given circles at these three angles respectively envelop three variable circles with a fixed axis of similitude; and all circles that cut the three given circles at these three angles pass through the points where the orthogonal circle of the given circles meets that axis of similitude.}

If \(F\) is a point of intersection of the circles \(r\) and \(r_\varkappa\), which form the angle \(\varphi_\varkappa\), then the tangent to \(r\) at \(F\) cuts the circle \(r_\varkappa\) at the angle \(\varphi_\varkappa\), and so is also a tangent of the circle \(r'_\varkappa\). Hence, if \(2\tau_\varkappa\) is the length of the chord that cuts the circle \(r_\varkappa\) at the angle \(\varphi_\varkappa\), then \(\tau_1,\penalty300  \tau_2,\penalty300  \tau_3\) are the tangents that the circle \(r\) has in common with the circles \(r'_1,\penalty300  r'_2,\penalty300  r'_3\). Since the problem just treated is consequently not essentially different from the polar problem, and since solving the latter must tell us something new about the position of the circle \(r\), we will briefly go through the theorems polar to the results we have found.

\emph{All circles that have tangents with proportional cosines in common with three given circles touch two fixed great circles, which have the same axis of similitude with the three given circles.}

\emph{All circles that have tangents with proportional cosines in common with two given circles are cut by a definite great circle, normal to the line of centers of these two, at the same angles as the common tangents of the two circles.}

\emph{If three arcs vary in such a way that the ratios of their cosines do not change, then the points that lie on the tangents of three given circles at the distance of these arcs respectively from the points of contact describe three variable circles with a fixed radical center; and all circles that have tangents of the length of these arcs in common with the three given circles touch the two} \NFolio{F07}{202}\emph{great circles through that radical center which have the same axis of similitude with the three given circles.}

The problem of constructing a circle that cuts three given circles \(r_1,\penalty300  r_2,\penalty300  r_3\) at the angles \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\) (or has the tangents \(\tau_1,\penalty300  \tau_2,\penalty300  \tau_3\) in common with three given circles \(r'_1,\penalty300  r'_2,\penalty300  r'_3\)) is now completely solved. Construct three auxiliary circles \(r'_1,\penalty300  r'_2,\penalty300  r'_3\), the envelopes of the chords that cut the three given circles at the angles \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\) respectively. (Construct three auxiliary circles \(r_1,\penalty300  r_2,\penalty300  r_3\), the loci of the points that lie on the tangents of the three given circles at the distance of the arcs \(\tau_1,\penalty300  \tau_2,\penalty300  \tau_3\) respectively from the points of contact.) Let \(R\) be the orthogonal circle of the circles \(r_1,\penalty300  r_2,\penalty300  r_3\), let \(T'\) be the axis of similitude of the circles \(r'_1,\penalty300  r'_2,\penalty300  r'_3\) and at the same time the size of the angle at which it cuts these circles, and let \(F\) and \(G\) be the points of intersection of the orthogonal circle with the axis of similitude. Through the center of \(R\) draw the two great circles \(f\) and \(g\) that form the angle \(T'\) with the axis of similitude. Then the two circles \(r\) and \(r'\) that pass through \(F\) and \(G\) and touch \(f\) and \(g\) are the required circles. The two circles concentric with them whose radii are \(r\) and \(2\pi - r'\) we call \emph{conjugate cutting circles.}

The theorems we have developed yield two further constructions, less symmetric ones.

Through \(F\) and \(G\) draw an arbitrary circle \(s\), let it cut the circles \(R,\penalty300  r_1,\penalty300  r_2,\penalty300  r_3\) at the angles \(\psi,\penalty300  \psi_1,\penalty300  \psi_2,\penalty300  \psi_3\), and construct an angle \(\varphi\) according to the proportion
\[\frac{\sin \varphi}{\sin \psi} = \frac{\cos \varphi_\varkappa}{\cos \psi_\varkappa}, \tag{56.}\]
then the circle through \(F\) and \(G\) that makes the angle \(\varphi\) with \(R\) is the required one.

Or:

Construct any circle that touches \(f\) and \(g\). Let it have the tangents \(\sigma_1,\penalty300  \sigma_2,\penalty300  \sigma_3\) in common with the circles \(r'_1,\penalty300  r'_2,\penalty300  r'_3\), and let its point of contact \(Q\) with \(f\) be at the distance \(OQ = \sigma\) from the point \(O\) in which \(f\) and \(T'\) intersect. If we then construct the arc \(\tau\) according to the proportion
\[\frac{\cos \tau}{\cos \sigma} = \frac{\cos \tau_\varkappa}{\cos \sigma_\varkappa}, \tag{57.}\]
\NFolio{F07}{203}the required circle, among those that touch \(f\) and \(g\), is the one that touches \(f\) in the point \(P\) whose distance from \(O\) is \(OP = \tau\).

We consider a few more especially interesting cases in which the proportion \Go{en-q-F07-5-53}{(53.)} is fulfilled. As already mentioned, we call two circles \(r\) and \(s\) that cut three given circles at supplementary angles conjugate cutting circles. For such circles \(\cos \varphi_\varkappa = -\cos \psi_\varkappa\) and therefore \(\sin(rR) = \sin(Rs)\). If we had \((rR) = \pi - (Rs)\), and so \((rs) = \pi\), then the circles \(r\) and \(s\), since they pass through \(F\) and \(G\), would coincide and differ only in their sense of rotation. Therefore \((rR) = (Rs)\). Since, further, \((ABCD) = -1\), we have the theorems:

\emph{The orthogonal circle of three circles passes through the points of intersection of any two conjugate cutting circles and bisects the angles formed by them.}

\emph{The radical center of three circles is the internal center of similitude of any two conjugate cutting circles.}

The first of these contains the solution of the problem: given a circle that cuts three given circles, to construct the one conjugate to it.

For the case that the angles \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\) (or the tangents \(\tau_1,\penalty300  \tau_2,\penalty300  \tau_3\)) are equal to one another, we get further the theorems:

\emph{All circles by which three given circles are cut at equal angles pass through the points where the orthogonal circle of these three meets their axis of similitude.}

\emph{All circles that form equal angles with two given circles cut at right angles the circle that passes through the points of intersection of these two and has their center of similitude as its center.}

\emph{All circles that have tangents of equal length in common with three given circles touch the two great circles through the radical center of these three that have the same axis of similitude with them.}

\emph{All circles that have tangents of equal length in common with two given circles are cut by the radical axis of these two at the same angle as the common tangents of the two given circles.}

All these theorems also hold conversely. With their help one can construct the circle that cuts four given circles at equal angles. For if we determine, for every three of them, the points where their orthogonal circle meets their axis of similitude, the eight points obtained lie on the circle we are looking for. Its center is the point of intersection \NFolio{F07}{204}of the four normals dropped from the radical centers of every three of the given circles onto their axis of similitude.

If the circle \(r\) both forms equal angles with the three given circles \(r_1,\penalty300  r_2,\penalty300  r_3\) and has equal tangents in common with them, then, because of the relation
\[\tan \tau_\varkappa = \sin \varphi_\varkappa \tan r_\varkappa,\tag{58.}\]
it must touch all three of them, unless the radii of the given circles are equal to one another. Hence the theorem:

\emph{The two tangent circles of three given circles pass through the points where the orthogonal circle of these three meets their axis of similitude, and touch the two great circles starting from the radical center that have their axis of similitude in common with the three given circles.}

From this \emph{Gergonne}'s construction follows without any trouble: Let \(S\) and \(T\) be the radical center and the axis of similitude of the three given circles, \(\varrho\) and \(\varrho'\) their tangent circles, and \(L\) and \(M\) the points where these touch the circle \(r_1\). Since \(S\) is the center of similitude of the two circles \(\varrho\) and \(\varrho'\), the points \(L\), \(M\) and \(S\) lie on a great circle, the axis of similitude of \(\varrho\), \(\varrho'\) and \(r_1\). Since, further, \(T\) is the radical axis of the two circles \(\varrho\) and \(\varrho'\), the two tangents of the circle \(r_1\) in \(L\) and \(M\) intersect in a point of \(T\), the radical center of \(\varrho\), \(\varrho'\) and \(r_1\). Consequently the pole of \(LM\) with respect to the circle \(r_1\) lies on \(T\), and therefore the pole of \(T\) with respect to \(r_1\) lies on \(LM\). So \(L\) and \(M\) are the points of intersection of the circle \(r_1\) and the line joining the radical center of the three given circles to the pole of their axis of similitude with respect to the circle \(r_1\).

\Head{\SecMark{F07-s6}{§ 6}§ 6.}
We now turn to a closer consideration of relation \Go{en-q-F07-3-6}{(6.)}. If four circles \(r_1, \ldots r_4\) are cut by a fifth circle \(r\) at the angles \(\varphi_1, \ldots \varphi_4\), and four other circles \(r'_1, \ldots r'_4\) by a fifth circle \(r'\) at the angles \(\varphi'_1, \ldots \varphi'_4\), then by \Go{en-q-F07-3-6}{(6.)} we have, for computing the angle \(\varphi\) at which \(r\) and \(r'\) intersect, the equation
\[\begin{vmatrix} \cos \varphi & \cos \varphi'_1 & \ldots & \cos \varphi'_4 \\ \cos \varphi_1 & \cos \varphi_{11} & \ldots & \cos \varphi_{14} \\ \dots & \dots & \dots & \dots \\ \cos \varphi_4 & \cos \varphi_{41} & \ldots & \cos \varphi_{44} \end{vmatrix} = 0.\]
If we expand the determinant with the help of formula \Go{en-q-F07-3-32}{(32.)} \NFolio{F07}{205}by the elements standing in the first row and column, we get\FA{q-F07-6-59}
\[\cos \varphi = \sum \frac{\cos(R_\varkappa R'_\lambda)}{\cos(r_\varkappa R_\varkappa) \cos(r'_\lambda R'_\lambda)} \cos \varphi_\varkappa \cos \varphi'_\lambda. \tag{59.}\]
If, in particular, the circles of the second system \((r'_\varkappa)\) coincide with the orthogonal circles of the circles of the first system \((R_\varkappa)\), and consequently the circles \(r_\varkappa\) with the circles \(R'_\varkappa\), then this equation takes the simple form
\[\cos \varphi = \sum \frac{\cos \varphi_\varkappa \cos \varphi'_\varkappa}{\cos(r_\varkappa R_\varkappa)}. \tag{60.}\]
For a system of five circles \((r_\varkappa)\) construct a second one, whose circles \((r'_\varkappa)\) cut those of the first, each time with the exception of one, at equal angles \((\varphi_\varkappa)\). If we denote the angle \((r_\varkappa r'_\varkappa)\) by \(\psi_\varkappa\), then
\[\begin{vmatrix} \cos \psi_1 & \cos \varphi_2 & \ldots & \cos \varphi_5 \\ \cos \varphi_1 & \cos \psi_2 & \ldots & \cos \varphi_5 \\ \dots & \dots & \dots & \dots \\ \cos \varphi_1 & \cos \varphi_2 & \ldots & \cos \psi_5 \end{vmatrix} = 0.\]
But now
\[\begin{vmatrix} a_1 & 1 & \ldots & 1 \\ 1 & a_2 & \ldots & 1 \\ \dots & \dots & \dots & \dots \\ 1 & 1 & \ldots & a_n \end{vmatrix} = (a_1 - 1) \ldots (a_n - 1) \left(\frac{1}{a_1 - 1} + \cdots + \frac{1}{a_n - 1} + 1\right),\]
and therefore
\[\sum \frac{\cos \varphi_\varkappa}{\cos \varphi_\varkappa - \cos \psi_\varkappa} = 1. \tag{61.}\]
If the circle \(r\) cuts the four circles \(r_1, \ldots r_4\) at the same angle \(\varphi\), then formula \Go{en-q-F07-6-59}{(59.)} gives, for computing this angle, the equation
\[\frac{1}{\cos^2 \varphi} = \sum \frac{\cos(R_\varkappa R_\lambda)}{\cos(r_\varkappa R_\varkappa) \cos(r_\lambda R_\lambda)}. \tag{62.}\]
A more convenient expression, in which the orthogonal circles do not occur, is found by applying formula \Go{en-q-F07-3-6}{(6.)} directly. For from this formula it follows that
\[\begin{vmatrix} \frac{1}{\cos^2 \varphi} & 1 & \ldots & 1 \\ 1 & \cos \varphi_{11} & \ldots & \cos \varphi_{14} \\ \dots & \dots & \dots & \dots \\ 1 & \cos \varphi_{41} & \ldots & \cos \varphi_{44} \end{vmatrix} = 0\]
\NFolio{F07}{206}or
\[\begin{vmatrix} 1 & 1 & \ldots & 1 \\ 1 & \cos \varphi_{11} & \ldots & \cos \varphi_{14} \\ \dots & \dots & \dots & \dots \\ 1 & \cos \varphi_{41} & \ldots & \cos \varphi_{44} \end{vmatrix} \begin{aligned} &= -\tan^2 \varphi \sum \pm \cos \varphi_{11} \ldots \cos \varphi_{44} \\ &= \left(\frac{\tan \varphi (m_1 \cos r_1 + \cdots + m_4 \cos r_4)}{\sin r_1 \ldots \sin r_4}\right)^2. \end{aligned}\]
If in the determinant on the left-hand side we subtract the elements of the first row from those of the others, it turns into
\[16 \sum \pm \sin^2 \frac{\varphi_{11}}{2} \cdots \sin^2 \frac{\varphi_{44}}{2}\]
and can (B. § 3, 17) be decomposed into four factors. So if, for brevity, we put
\[\Pi(a \pm b \pm c) = (a + b + c)(a + b - c)(a - b + c)(a - b - c),\]
we get, for computing the angle \(\varphi\), the equation
\[\left\{\begin{gathered} \tan \varphi (m_1 \cos r_1 + \cdots + m_4 \cos r_4) \\ = 4 \sin r_1 \ldots \sin r_4 \sqrt{\Pi\left(\sin \frac{\varphi_{12}}{2} \sin \frac{\varphi_{34}}{2} \pm \sin \frac{\varphi_{13}}{2} \sin \frac{\varphi_{42}}{2} \pm \sin \frac{\varphi_{14}}{2} \sin \frac{\varphi_{23}}{2}\right)}. \end{gathered}\right. \tag{63.}\]
The radius \(r\) of the circle that cuts the four given circles at the same angle \(\varphi\) is easy to find. For if in equation \Go{en-q-F07-3-17}{(17.)} we let the arbitrary point coincide with the center of \(r\), then
\[c_\varkappa = \sin r \sin r_\varkappa \cos \varphi + \cos r \cos r_\varkappa\]
and therefore
\[\sum m_\varkappa (\sin r_\varkappa \cos \varphi + \cos r_\varkappa \cot r) = 0\]
or
\[\frac{\cot r}{\cos \varphi} = -\frac{m_1 \sin r_1 + \cdots + m_4 \sin r_4}{m_1 \cos r_1 + \cdots + m_4 \cos r_4}. \tag{64.}\]
This gives once again the condition \Go{en-q-F07-3-28}{(28.)} under which the four circles have the same orthogonal circle, and the condition \Go{en-q-F07-4-48s}{(48*.)} under which they have the same axis of similitude.

If \(s\) is the radius of the circle that has tangents of equal length in common with the given circles, then the polar consideration leads to the formula
\[\frac{\tan s}{\cos \tau} = -\frac{m_1 \cos r_1 + \cdots + m_4 \cos r_4}{m_1 \sin r_1 + \cdots + m_4 \sin r_4}, \tag{65.}\]
from which we get the remarkable relation
\[\frac{\tan s}{\tan r} = \cos \varphi \cos \tau\tag{66.}\]
\NFolio{F07}{207}as well. To determine \(\tau\) we have the equation
\[\left\{\begin{gathered} \tan \tau (m_1 \sin r_1 + \cdots + m_4 \sin r_4) \\ = 4 \cos r_1 \ldots \cos r_4 \sqrt{\Pi\left(\sin \frac{\tau_{12}}{2} \sin \frac{\tau_{34}}{2} \pm \sin \frac{\tau_{13}}{2} \sin \frac{\tau_{42}}{2} \pm \sin \frac{\tau_{14}}{2} \sin \frac{\tau_{23}}{2}\right)}. \end{gathered}\right. \tag{67.}\]
The condition for four circles to be touched by one and the same fifth circle is therefore, as Mr. \emph{Darboux} (D. p. 347) has also stated,
\[\sin \frac{\varphi_{12}}{2} \sin \frac{\varphi_{34}}{2} \pm \sin \frac{\varphi_{13}}{2} \sin \frac{\varphi_{42}}{2} \pm \sin \frac{\varphi_{14}}{2} \sin \frac{\varphi_{23}}{2} = 0\tag{68.}\]
or
\[\sin \frac{\tau_{12}}{2} \sin \frac{\tau_{34}}{2} \pm \sin \frac{\tau_{13}}{2} \sin \frac{\tau_{42}}{2} \pm \sin \frac{\tau_{14}}{2} \sin \frac{\tau_{23}}{2} = 0. \tag{69.}\]

We add a few related formulas right here. If \(\varrho\) is a tangent circle of three given circles \(r_1,\penalty300  r_2,\penalty300  r_3\), then by formula \Go{en-q-F07-3-29}{(29.)}
\[\begin{vmatrix} 1 & 1 & \ldots & 1 \\ 1 & \cos \varphi_{11} & \ldots & \cos \varphi_{13} \\ \dots & \dots & \dots & \dots \\ 1 & \cos \varphi_{31} & \ldots & \cos \varphi_{33} \end{vmatrix} = -\left(\frac{m \tan R \cos(\varrho R)}{\sin r_1 \sin r_2 \sin r_3}\right)^2.\]
If in this determinant we subtract the elements of the first row from those of the others, we get the equation\FA{q-F07-6-70}
\[4 \sin r_1 \sin r_2 \sin r_3 \sin \frac{\varphi_{23}}{2} \sin \frac{\varphi_{31}}{2} \sin \frac{\varphi_{12}}{2} = m \tan R \cos(\varrho R). \tag{70.}\]
The omitted sign \(\pm\) refers to the fact that the two tangent circles cut the orthogonal circle at supplementary angles. If the three circles are great circles, \Go{en-q-F07-6-70}{(70.)} turns into a known formula (\emph{Baltzer}, El. d. Math., Book II, \Go{en-F07-s5}{§ 5}, 12).

In a similar way formula \Go{en-q-F07-4-49}{(49.)} gives the equation
\[4 \cos r_1 \cos r_2 \cos r_3 \sin \frac{\tau_{23}}{2} \sin \frac{\tau_{31}}{2} \sin \frac{\tau_{12}}{2} = m \tan \varrho \left(1 - \frac{\cos(\varrho T)}{\cos T}\right). \tag{71.}\]

\Head{\SecMark{F07-s7}{§ 7}§ 7.}
For two systems of four circles, multiplying the two vanishing determinants
\[\begin{vmatrix} 0 & 0 & 0 & 0 & -1 \\ 0 & x_1 & y_1 & z_1 & \cos r_1 \\ \dots & \dots & \dots & \dots & \dots \end{vmatrix} \begin{vmatrix} 0 & 0 & 0 & 0 & 1 \\ 0 & x'_1 & y'_1 & z'_1 & -\cos r'_1 \\ \dots & \dots & \dots & \dots & \dots\end{vmatrix}\]
\NFolio{F07}{208}gives the relation\FA{q-F07-7-72}
\[\begin{vmatrix} -1 & \cos r'_1 & \ldots & \cos r'_4 \\ \cos r_1 & r_{11} & \ldots & r_{14} \\ \dots & \dots & \dots & \dots \\ \cos r_4 & r_{41} & \ldots & r_{44} \end{vmatrix} = 0\tag{72.}\]
or\FA{q-F07-7-73}
\[\begin{vmatrix} -1 & \cot r'_1 & \ldots & \cot r'_4 \\ \cot r_1 & \cos \varphi_{11} & \ldots & \cos \varphi_{14} \\ \dots & \dots & \dots & \dots \\ \cot r_4 & \cos \varphi_{41} & \ldots & \cos \varphi_{44} \end{vmatrix} = 0. \tag{73.}\]
All determinants of higher order formed in the same way vanish too. If in the determinant \Go{en-q-F07-7-72}{(72.)} we add the first row, multiplied by \(\cos r_\varkappa\), to the \((\varkappa+1)\)\textsuperscript{st}, we see that this formula is no different from equation \Go{en-q-F07-2-7}{(7.)}.

In the same way in which formula \Go{en-q-F07-6-59}{(59.)} was found, \Go{en-q-F07-7-73}{(73.)} yields the equation
\[\sum \frac{\cos(R_\varkappa R'_\lambda)}{\cos(r_\varkappa R_\varkappa) \cos(r'_\lambda R'_\lambda)} \cot r_\varkappa \cot r'_\lambda + 1 = 0, \tag{74.}\]
or, if the circles of the second system cut those of the first at right angles, each time with one exception,
\[\sum \frac{1}{\tan r_\varkappa \tan R_\varkappa \cos(r_\varkappa R_\varkappa)} + 1 = 0. \tag{75.}\]

By transforming the equation
\[\sum \pm c_{11} c_{22} c_{33} = mm'\tag{76.}\]
or by multiplying the determinants
\[\begin{vmatrix} 0 & 0 & 0 & -1 \\ x_1 & y_1 & z_1 & \cos r_1 \\ \dots & \dots & \dots & \dots \end{vmatrix} \begin{vmatrix} 0 & 0 & 0 & 1 \\ x'_1 & y'_1 & z'_1 & -\cos r'_1 \\ \dots & \dots & \dots & \dots\end{vmatrix}\]
we get for two systems of three circles the relation
\[\begin{vmatrix} -1 & \cos r'_1 & \ldots & \cos r'_3 \\ \cos r_1 & r_{11} & \ldots & r_{13} \\ \dots & \dots & \dots & \dots \\ \cos r_3 & r_{31} & \ldots & r_{33} \end{vmatrix} = -mm'. \tag{77.}\]
If \(r'_3 (r_3)\) is the line of centers of the circles \(r_1\) and \(r_2\) (\(r'_1\) and \(r'_2\)), whose length \NFolio{F07}{209}we denote by \(a\) \((a')\), then
\[m = \sin a \cos(aa'),\quad m' = \sin a' \cos(aa')\]
and therefore
\[\begin{vmatrix} -1 & \cos r'_1 & \cos r'_2 \\ \cos r_1 & r_{11} & r_{12} \\ \cos r_2 & r_{21} & r_{22} \end{vmatrix} = -\sin a \sin a' \cos(aa'). \tag{78.}\]
The polar argument leads to the formulas
\[\begin{vmatrix} -1 & \sin r'_1 & \ldots & \sin r'_4 \\ \sin r_1 & t_{11} & \ldots & t_{14} \\ \dots & \dots & \dots & \dots \\ \sin r_4 & t_{41} & \ldots & t_{44} \end{vmatrix} = 0\tag{79.}\]
or
\[\begin{vmatrix} -1 & \tan r'_1 & \ldots & \tan r'_4 \\ \tan r_1 & \cos \tau_{11} & \ldots & \cos \tau_{14} \\ \dots & \dots & \dots & \dots \\ \tan r_4 & \cos \tau_{41} & \ldots & \cos \tau_{44} \end{vmatrix} = 0. \tag{80.}\]
Furthermore
\[\begin{vmatrix} -1 & \sin r'_1 & \ldots & \sin r'_3 \\ \sin r_1 & t_{11} & \ldots & t_{13} \\ \dots & \dots & \dots & \dots \\ \sin r_3 & t_{31} & \ldots & t_{33} \end{vmatrix} = -mm'\tag{81.}\]
and
\[\begin{vmatrix} -1 & \sin r'_1 & \sin r'_2 \\ \sin r_1 & t_{11} & t_{12} \\ \sin r_2 & t_{21} & t_{22} \end{vmatrix} = -\sin a \sin a' \cos(aa'). \tag{82.}\]

\Head{\SecMark{F07-s8}{§ 8}§ 8.}
Let three circles \(r_1,\penalty300  r_2,\penalty300  r_3\) be cut by a fourth \(r (= r'_0)\) at the angles \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\), and three others \(r'_1,\penalty300  r'_2,\penalty300  r'_3\) by a fourth \(r' (= r_0)\) at the angles \(\varphi'_1,\penalty300  \varphi'_2,\penalty300  \varphi'_3\). If in the relation
\[\sum \pm c_{00} \ldots c_{33} = 0\tag{7.}\]
between the cosines of the distances of the centers of these two systems of four circles we put
\[\begin{aligned} c_{00} &= r_{00} + \cos r_0 \cos r'_0 = \sin r \sin r' \cos(rr') + \cos r \cos r', \\ c_{\varkappa 0} &= r_{\varkappa 0} + \cos r_\varkappa \cos r'_0 = \sin r \sin r_\varkappa \cos \varphi_\varkappa + \cos r \cos r_\varkappa, \\ c_{0\lambda} &= r_{0\lambda} + \cos r_0 \cos r'_\lambda = \sin r' \sin r'_\lambda \cos \varphi'_\lambda + \cos r' \cos r'_\lambda, \end{aligned}\]
\NFolio{F07}{210}we get the equation\FA{q-F07-8-83}
\[\begin{vmatrix} \cos(rr') + \cot r \cot r' & \sin r'_1 \cos \varphi'_1 + \cos r'_1 \cot r' & \ldots & \sin r'_3 \cos \varphi'_3 + \cos r'_3 \cot r' \\ \sin r_1 \cos \varphi_1 + \cos r_1 \cot r & c_{11} & \ldots & c_{13} \\ \dots & \dots & \dots & \dots \\ \sin r_3 \cos \varphi_3 + \cos r_3 \cot r & c_{31} & \ldots & c_{33} \end{vmatrix} = 0. \tag{83.}\]

We assume that in neither of the two systems do the centers of the three circles lie on a great circle. If
\[a_1 = (23),\quad a_2 = (31),\quad a_3 = (12)\]
are the distances of the centers in the first system and \(a'_1,\penalty300  a'_2,\penalty300  a'_3\) those in the second, we put
\[a_{\varkappa\lambda} = \frac{\sin a_\varkappa \sin a'_\lambda \cos(a_\varkappa a'_\lambda)}{mm'}\tag{84.}\]
or
\[a_{\varkappa\lambda} = \frac{1}{\sin a'_\varkappa \sin a_\lambda} \frac{\cos(a_\varkappa a'_\lambda)}{\sin(a_\varkappa a_\lambda) \sin(a'_\varkappa a'_\lambda)}\tag{85.}\]
or finally
\[a_{\varkappa\lambda} = \frac{\cos(h_\varkappa h'_\lambda)}{\sin h_\varkappa \sin h'_\lambda}, \tag{86.}\]
where \(h_\varkappa\) and \(h'_\lambda\) are the altitudes belonging to the sides \(a_\varkappa\) and \(a'_\lambda\) in the triangles formed by the centers. Then
\[\sum \pm c_{11} c_{22} c_{33} = mm' \quad\text{and}\quad \sum \pm a_{11} a_{22} a_{33} = \frac{1}{mm'}\]
are reciprocal determinants, that is, \(a_{\varkappa\lambda} (c_{\varkappa\lambda})\) is the coefficient of \(c_{\varkappa\lambda} (a_{\varkappa\lambda})\) in the first (second) determinant, divided by the whole determinant. Expanding the determinant \Go{en-q-F07-8-83}{(83.)} by the elements in the first row and column, we therefore get the equation\FA{q-F07-8-87}
\[\left\{\begin{gathered} \sum a_{\varkappa\lambda} (\sin r_\varkappa \cos \varphi_\varkappa + \cos r_\varkappa \cot r)(\sin r'_\lambda \cos \varphi'_\lambda + \cos r'_\lambda \cot r') \\ = \cos(rr') + \cot r \cot r' = \frac{\cos a}{\sin r \sin r'}, \end{gathered}\right. \tag{87.}\]
where \(a\) is the distance of the centers of the two circles \(r\) and \(r'\).

If the angles \(\varphi_\varkappa\) and \(\varphi'_\lambda\) are all equal to \(\frac{1}{2}\pi\), so that \(r = R\) and \(r' = R'\), and if \(A\) is the distance of the centers of the circles \(R\) and \(R'\), then formulas \Go{en-q-F07-8-83}{(83.)} and \Go{en-q-F07-8-87}{(87.)} give the relations
\[\begin{vmatrix} \frac{\cos A}{\cos R \cos R'} & \cos r'_1 & \ldots & \cos r'_3 \\ \cos r_1 & c_{11} & \ldots & c_{13} \\ \dots & \dots & \dots & \dots \\ \cos r_3 & c_{31} & \ldots & c_{33} \end{vmatrix} = 0\tag{88.}\]
\NFolio{F07}{211}and\FA{q-F07-8-89}
\[\sum a_{\varkappa\lambda} \cos r_\varkappa \cos r'_\lambda = \frac{\cos A}{\cos R \cos R'}. \tag{89.}\]

If the angles \(\varphi_\varkappa = \frac{1}{2}\pi\), the angles \(\varphi'_\lambda\) are equal to one another, and \(r' = \frac{1}{2}\pi\), so that \(r = R\) and \(\varphi'_\lambda = T'\), and if \(B\) is the distance of the radical center of the circles of the first system from the axis of similitude of the circles of the second system, then
\[\begin{vmatrix} \frac{\sin B}{\cos R \cos T'} & \sin r'_1 & \ldots & \sin r'_3 \\ \cos r_1 & c_{11} & \ldots & c_{13} \\ \dots & \dots & \dots & \dots \\ \cos r_3 & c_{31} & \ldots & c_{33} \end{vmatrix} = 0\tag{90.}\]
or\FA{q-F07-8-91}
\[\sum a_{\varkappa\lambda} \cos r_\varkappa \sin r'_\lambda = \frac{\sin B}{\cos R \cos T'}. \tag{91.}\]

If, finally, \(C\) is the angle at which the axis of similitude of the circles of the first system cuts that of the circles of the second, then
\[\begin{vmatrix} \frac{\cos C}{\cos T \cos T'} & \sin r'_1 & \ldots & \sin r'_3 \\ \sin r_1 & c_{11} & \ldots & c_{13} \\ \dots & \dots & \dots & \dots \\ \sin r_3 & c_{31} & \ldots & c_{33} \end{vmatrix} = 0\tag{92.}\]
or\FA{q-F07-8-93}
\[\sum a_{\varkappa\lambda} \sin r_\varkappa \sin r'_\lambda = \frac{\cos C}{\cos T \cos T'}. \tag{93.}\]

With the help of formula \Go{en-q-F07-8-89}{(89.)}, equation \Go{en-q-F07-8-87}{(87.)} can be brought into the form\FA{q-F07-8-94}
\[\left\{\begin{aligned} & \cot r \cot r' \tan R \tan R' \cos(RR') + \cot r \sum a_{\varkappa\lambda} \cos r_\varkappa \sin r'_\lambda \cos \varphi'_\lambda \\ & + \cot r' \sum a_{\varkappa\lambda} \sin r_\varkappa \cos \varphi_\varkappa \cos r'_\lambda + \sum a_{\varkappa\lambda} \sin r_\varkappa \cos \varphi_\varkappa \sin r'_\lambda \cos \varphi'_\lambda = \cos(rr').\end{aligned}\right. \tag{94.}\]
If we take for the circle \(r\) the orthogonal circle \(R\), we therefore have\FA{q-F07-8-95}
\[\sum a_{\varkappa\lambda} \cos r_\varkappa \sin r'_\lambda \cos \varphi'_\lambda = \cot r' (\operatorname{tg} R \operatorname{tg} r' \cos(Rr') - \operatorname{tg} R \operatorname{tg} R' \cos(RR')). \tag{95.}\]

If we substitute this value in equation \Go{en-q-F07-8-94}{(94.)}, we finally also get\FA{q-F07-8-96}
\[\left\{\begin{aligned} & \sum a_{\varkappa\lambda} \sin r_\varkappa \cos \varphi_\varkappa \sin r'_\lambda \cos \varphi'_\lambda = \cot r \cot r' (\operatorname{tg} r \operatorname{tg} r' \cos(rr') + \\ & \operatorname{tg} R \operatorname{tg} R' \cos(RR') - \operatorname{tg} r \operatorname{tg} R' \cos(rR') - \operatorname{tg} R \operatorname{tg} r' \cos(Rr'))\end{aligned}\right. \tag{96.}\]
\NFolio{F07}{212}or
\[\sum a_{\varkappa\lambda} \sin r_\varkappa \cos \varphi_\varkappa \sin r'_\lambda \cos \varphi'_\lambda = -\operatorname{tg} R \operatorname{tg} R' \begin{vmatrix} 0 & \cot r' & \cot R' \\ \cot r & \cos(rr') & \cos(rR') \\ \cot R & \cos(Rr') & \cos(RR') \end{vmatrix}. \tag{97.}\]

If in equations \Go{en-q-F07-8-95}{(95.)} and \Go{en-q-F07-8-96}{(96.)} we take for \(r\) and \(r'\) the radii of the tangent circles, their left sides become identical with those of equations \Go{en-q-F07-8-91}{(91.)} and \Go{en-q-F07-8-93}{(93.)}. However, I will not go further here into the relations that follow from this remark, since they can all be proved directly from the theorems developed in \Go{en-F07-s5}{§ 5}.

From equations \Go{en-q-F07-8-91}{(91.)} and \Go{en-q-F07-8-93}{(93.)} yet another group of formulas can be derived, as I will explain by an example. Take three circles concentric with the circles \(r_1,\penalty300  r_2,\penalty300  r_3\) whose radii are \(r_1,\penalty300  2\pi - r_2,\penalty300  2\pi - r_3\); their axis of similitude we call an internal axis of similitude of the circles \(r_1,\penalty300  r_2,\penalty300  r_3\). If it cuts the circle \(r_1\) at the angle \(T_1\), it forms the angle \(\pi - T_1\) with \(r_2\) and \(r_3\). Formula \Go{en-q-F07-8-91}{(91.)} now gives the theorem:

\emph{If \(B,\penalty300  B_1,\penalty300  B_2,\penalty300  B_3\) are the distances of an arbitrary point from the axes of similitude \(T,\penalty300  T_1,\penalty300  T_2,\penalty300  T_3\) of three circles, then}
\[\frac{\sin B}{\cos T} + \frac{\sin B_1}{\cos T_1} + \frac{\sin B_2}{\cos T_2} + \frac{\sin B_3}{\cos T_3} = 0. \tag{98.}\]

From this it follows:

\emph{The cosines of the angles at which three circles are cut by two of their four axes of similitude are to each other as the sines of the distances of these two axes from the point of intersection of the other two axes of similitude.}

\Head{\SecMark{F07-s9}{§ 9}§ 9.}
We now let the second system of three circles coincide with the first. If the three circles \(r_1,\penalty300  r_2,\penalty300  r_3\) are cut by a circle \(r\) at the angles \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\) and by a circle \(s\) at the angles \(\psi_1,\penalty300  \psi_2,\penalty300  \psi_3\), then\FA{q-F07-9-99}
\[\left\{\begin{gathered} \cot r \cot s \operatorname{tg}^2 R + \cot r \sum a_{\varkappa\lambda} \cos r_\varkappa \sin r_\lambda \cos \psi_\lambda + \cot s \sum a_{\varkappa\lambda} \cos r_\varkappa \sin r_\lambda \cos \varphi_\lambda \\ + \sum a_{\varkappa\lambda} \sin r_\varkappa \cos \varphi_\varkappa \sin r_\lambda \cos \psi_\lambda = \cos(rs), \end{gathered}\right. \tag{99.}\]
or, if we eliminate the first two sums with the help \NFolio{F07}{213}of formula \Go{en-q-F07-8-95}{(95.)},
\[\left\{\begin{gathered} \sum a_{\varkappa\lambda} \sin r_\varkappa \cos \varphi_\varkappa \sin r_\lambda \cos \psi_\lambda \\ = \cos(rs) + \operatorname{tg}^2 R \cot r \cot s - \operatorname{tg} R (\cot r \cos(sR) + \cot s \cos(rR)). \end{gathered}\right. \tag{100.}\]

Those two sums can be eliminated in yet another way. For if we let the two circles \(r\) and \(s\) coincide, we get, for computing the radius of a circle that cuts three given circles at the angles \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\), the quadratic equation
\[\cot^2 r \operatorname{tg}^2 R + 2 \cot r \sum a_{\varkappa\lambda} \cos r_\varkappa \sin r_\lambda \cos \varphi_\lambda + \sum a_{\varkappa\lambda} \sin r_\varkappa \cos \varphi_\varkappa \sin r_\lambda \cos \varphi_\lambda = 1. \tag{101.}\]

If its roots are denoted by \(r\) and \(2\pi - r'\), so that \(r\) and \(r'\) are the radii of two conjugate cutting circles, then
\[\sum a_{\varkappa\lambda} \cos r_\varkappa \sin r_\lambda \cos \varphi_\lambda = \operatorname{tg}^2 R \frac{\cot r' - \cot r}{2}\tag{102.}\]
and
\[\sum a_{\varkappa\lambda} \sin r_\varkappa \cos \varphi_\varkappa \sin r_\lambda \cos \varphi_\lambda = 1 - \operatorname{tg}^2 R \cot r \cot r'. \tag{103.}\]
With the help of relation (102.), equation \Go{en-q-F07-9-99}{(99.)} can be brought into the form
\[\sum a_{\varkappa\lambda} \sin r_\varkappa \cos \varphi_\varkappa \sin r_\lambda \cos \psi_\lambda = \cos(rs) - \operatorname{tg}^2 R \frac{\cot r \cot s' + \cot s \cot r'}{2}.\tag{104.}\]
From this it follows, if we put \(s = R\), that
\[\cos(rR) = \operatorname{tg} R \frac{\cot r + \cot r'}{2}, \tag{105.}\]
a relation by means of which either of the two formulas (100.) and (104.) can be derived from the other. Furthermore, equation (104.) gives the theorem:

\emph{The angle between two cutting circles of three given circles is equal to the angle between the two conjugate cutting circles.}

From the formulas developed here, all the results of \Go{en-F07-s5}{§ 5} can be derived anew, and in the process a great number of metric relations come out for the figure treated there. I will pick out only a few main points here.

For three given circles \(r_1,\penalty300  r_2,\penalty300  r_3\), construct three auxiliary circles \(r'_1,\penalty300  r'_2,\penalty300  r'_3\), the envelopes of the chords that cut the three given circles at the angles \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\) respectively. Then
\[\sin r_\varkappa \cos \varphi_\varkappa = \sin r'_\varkappa, \tag{55.}\]
and therefore equation (101.) takes the form
\[\cot^2 r \operatorname{tg}^2 R + 2 \cot r \sum a_{\varkappa\lambda} \cos r_\varkappa \sin r'_\lambda + \sum a_{\varkappa\lambda} \sin r'_\varkappa \sin r'_\lambda = 1.\]
If \(B\) is the distance of the radical center of the given circles from the axis \NFolio{F07}{214}of similitude \(T'\) of the auxiliary circles, then it follows by formulas \Go{en-q-F07-8-91}{(91.)} and \Go{en-q-F07-8-93}{(93.)} that
\[\cot^2 r \tan^2 R + 2 \cot r \frac{\sin B}{\cos R \cos T'} + \tan^2 T' = 0. \tag{106.}\]

If it is to be possible to satisfy this equation by three values \(r\), \(s\) and \(t\), its coefficients must vanish. But this, as is easy to see, is the case only when the circles \(r_1,\penalty300  r_2,\penalty300  r_3\) pass through the same two points. So if we regard the circles \(r,\penalty300  s,\penalty300  t\) as the given ones and \(r_1,\penalty300  r_2,\penalty300  r_3\) as three cutting circles, it follows that all circles that cut three given circles at equal angles pass through the same two points. Since the orthogonal circle and the axis of similitude of the circles \(r,\penalty300  s,\penalty300  t\) also belong to these cutting circles, we have again the theorem:

\emph{All circles that are cut by three given circles at equal angles pass through the points of intersection of the orthogonal circle of these with their axis of similitude.}

If the circles \(r_1,\penalty300  r_2,\penalty300  r_3\) are cut by the circle \(s\) at the angles \(\psi_1,\penalty300  \psi_2,\penalty300  \psi_3\) and by the circle \(s'\) at the supplementary angles, then
\[\sum a_{\varkappa\lambda} \cos r_\varkappa \sin r_\lambda \cos \psi_\lambda = \tan^2 R \frac{\cot s' - \cot s}{2}. \tag{102.}\]
If \(s_\varkappa\) is the radius of a circle that cuts the circle \(r_\varkappa\) at the angle \(\psi_\varkappa\), but \(r_\lambda\) and \(r_\mu\) at the angles \(\pi - \psi_\lambda\) and \(\pi - \psi_\mu\), and if \(s'_\varkappa\) is the radius of the conjugate cutting circle, then \(s,\penalty300  \ldots s_3,\penalty300  s',\penalty300  \ldots s'_3\) are the radii of the eight circles that cut the three given circles at the angles \(\psi_1,\penalty300  \psi_2,\penalty300  \psi_3\), if the sense in which the given circles are to be traversed is left undetermined. Formula (102.) now gives the relation
\[\cot s + \cot s_1 + \cot s_2 + \cot s_3 = \cot s' + \cot s'_1 + \cot s'_2 + \cot s'_3. \tag{107.}\]
In particular, the following theorem holds:

\emph{If we construct the eight circles that touch three given circles, then the sum of the cotangents of the radii of the four circles that touch an even number of the given circles positively is equal to the sum of the cotangents of the radii of the four circles that touch an odd number of the given circles positively.}

\NFolio{F07}{215}In a similar way, formula (104.) gives the relation
\[\left\{\begin{gathered} \cos(rs) + \cos(rs_1) + \cos(rs_2) + \cos(rs_3) \\ = \cos(rs') + \cos(rs'_1) + \cos(rs'_2) + \cos(rs'_3). \end{gathered}\right. \tag{108.}\]

\Head{\SecMark{F07-s10}{§ 10}§ 10.}
In conclusion we mention a few more special cases, which one gets from the formulas developed here by letting the given circles, all or some of them, pass into points or great circles.

If the two circles \(r\) and \(s\) form the angle \(\varphi\), then, when \(s\) passes into a point,
\[\lim \sin s \cos \varphi = -2 \cot r \sin^2 \frac{1}{2}\tau, \tag{4.}\]
where \(\tau\) is the tangent drawn from this point to \(r\). Therefore the tangents that can be drawn from five points to five circles satisfy not only equation \Go{en-q-F07-4-37}{(37.)} but also, by formula \Go{en-q-F07-3-6}{(6.)}, the relation
\[\sum \pm \sin^2 \frac{\tau_{11}}{2} \cdots \sin^2 \frac{\tau_{55}}{2} = 0. \tag{109.}\]
If the five circles too reduce to points, this equation is no different from the well-known relation between the squares of the segments that join five points of a sphere to five other points of the same sphere (or of another).

For two systems of four points we have, by \Go{en-q-F07-3-16}{(16.)},
\[\sum \pm \sin^2 \frac{\tau_{11}}{2} \cdots \sin^2 \frac{\tau_{44}}{2} = -\frac{1}{16}(m_1 + \cdots + m_4)(m'_1 + \cdots + m'_4), \tag{110.}\]
as \emph{Joachimsthal} has already stated for the case that the second system is no different from the first (B. § 16, 7). In this case the determinant on the left side can be decomposed into four factors, and as the condition for four points to lie on a circle we get the equation
\[\sin \frac{\tau_{12}}{2} \sin \frac{\tau_{34}}{2} \pm \sin \frac{\tau_{13}}{2} \sin \frac{\tau_{42}}{2} \pm \sin \frac{\tau_{14}}{2} \sin \frac{\tau_{23}}{2} = 0, \tag{111.}\]
which is identical with Ptolemy's theorem. The same condition is expressed by the equation
\[m_1 + \cdots + m_4 = 0\tag{112.}\]
which is easy to verify.

\NFolio{F07}{216}For two systems of three points we have \Go{en-q-F07-5-30}{(30.)}
\[\sum \pm \sin^2 \frac{\tau_{11}}{2} \sin^2 \frac{\tau_{22}}{2} \sin^2 \frac{\tau_{33}}{2} = \frac{1}{8} m \tan R\; m' \tan R' \cos(RR'), \tag{113.}\]
where \(R\) and \(R'\) are the radii of the circumscribed circles of the triangles formed by the two groups of points. If the two systems coincide, this formula passes into a well-known equation (cf. \Go{en-F07-s6}{§ 6}).

If \(p_1,\penalty300  p_2,\penalty300  p_3\) are the distances of three points from a great circle and \(p'_1,\penalty300  p'_2,\penalty300  p'_3\) those of three other points from another great circle, then by formula \Go{en-q-F07-8-96}{(96.)} the angle \(\varphi\) formed by these two great circles is found from the equation
\[\sum a_{\varkappa\lambda} \sin p_\varkappa \sin p'_\lambda = \cos \varphi. \tag{114.}\]
If the sides of a triangle are cut by a circle \(r\) at the angles \(\varphi_1,\penalty300  \varphi_2,\penalty300  \varphi_3\) and those of another triangle by a circle \(r'\) at the angles \(\varphi'_1,\penalty300  \varphi'_2,\penalty300  \varphi'_3\), and if \(a\) is the distance of the centers of the two circles, then by \Go{en-q-F07-10-87}{(87.)}
\[\sum a_{\varkappa\lambda} \cos \varphi_\varkappa \cos \varphi'_\lambda = \frac{\cos a}{\sin r \sin r'}, \tag{115.}\]
where the expressions \(a_{\varkappa\lambda}\) refer to the two groups of points formed by the poles of the sides of the triangles. From this follow the well-known equations for the radii of the inscribed and escribed circles of a spherical triangle.

\Head{\SecMark{F07-h545}{II. Relations in systems of spheres, points and planes}II.}
\Head{Relations in systems of spheres, points and planes.}
\Head{\SecMark{F07-h547}{§ 1}§ 1.}
By the angle \(\varphi\) between two spheres with real radii \(r\) and \(s\) and a real curve of intersection we understand the angle between two radii leading to the same point of the curve of intersection, or its supplement, according as \(r\) and \(s\) have the same or opposite signs. Since the square of the distance of the centers of two such spheres is consequently
\[d = r^2 + s^2 - 2rs \cos \varphi\tag{1.}\]
the angle between two spheres that do not intersect in real points, or that are themselves imaginary, is to be defined by this equation. If the second sphere passes into a point, then
\[\lim s \cos \varphi = \frac{d - r^2}{-2r} = -\frac{t}{2r}, \tag{2.}\]
\NFolio{F07}{217}where \(t\) is the power of the point with respect to the sphere \(r\). If the first sphere also reduces to a point, then
\[\lim r s \cos\varphi = -\frac{d}{2}, \tag{3.}\]
where \(d\) is the square of the distance between the two points. If the second sphere is a plane, and \(p\) is its distance from the center of the first sphere, then
\[\cos\varphi = \frac{p}{r}. \tag{4.}\]
If, therefore, the first sphere passes into a point, then
\[\lim r \cos\varphi = p. \tag{5.}\]

In a system of six spheres I call \(r_\varkappa\) the radius of the \(\varkappa\)\textsuperscript{th} sphere and \(x_\varkappa\), \(y_\varkappa\), \(z_\varkappa\) the orthogonal coordinates of its center. In a second system I denote the analogous quantities by primes. If \(d_{\varkappa\lambda}\) is then the square of the distance of the centers of the \(\varkappa\)\textsuperscript{th} sphere in the first system and the \(\lambda\)\textsuperscript{th} in the second, and \(\varphi_{\varkappa\lambda}\) the angle at which these two spheres cut each other, then
\[\begin{aligned} r_\varkappa r'_\lambda \cos\varphi_{\varkappa\lambda} &= \tfrac{1}{2}(r_\varkappa^2+r'^2_\lambda-d_{\varkappa\lambda}) \\ &= x_\varkappa x'_\lambda+y_\varkappa y'_\lambda+z_\varkappa z'_\lambda+\tfrac{1}{2}(r_\varkappa^2-x_\varkappa^2-y_\varkappa^2-z_\varkappa^2+r'^2_\lambda-x'^2_\lambda-y'^2_\lambda-z'^2_\lambda). \end{aligned}\]
Multiplying the two identically vanishing determinants
\[(0, x, y, z, 1, \tfrac{1}{2}(r^2-x^2-y^2-z^2))(0, x', y', z', \tfrac{1}{2}(r'^2-x'^2-y'^2-z'^2), 1)\]
therefore gives the relation
\[\sum \pm \cos\varphi_{11} \ldots \cos\varphi_{66} = 0 \tag{6.}\]
between the angles of two systems of six spheres. Between the angles at which five spheres with a common radical center are cut by five arbitrary others, there is the equation\FA{q-F07-1-7}
\[\sum \pm \cos\varphi_{11} \ldots \cos\varphi_{55} = 0. \tag{7.}\]

Furthermore (for the proof compare the analogous derivations on page 188) the condition\FA{q-F07-1-8}
\[\sum \pm \cos\varphi_{11} \ldots \cos\varphi_{44} = 0\tag{8.}\]
is necessary and sufficient for the orthogonal sphere \(R\) of the four spheres of the first system to form a right angle with the orthogonal sphere \(R'\) of those of the second. It is always satisfied if the four spheres of one system have the same radical axis. (D. p. 352.)

\NFolio{F07}{218}Finally,\FA{q-F07-1-9}
\[\sum \pm \cos\varphi_{11} \ldots \cos\varphi_{33} = 0, \tag{9.}\]
if the planes of centers of the two systems are perpendicular to each other, which can always be brought about, for example, if the spheres of one system have the same radical plane. We can therefore state the theorem:

\emph{The determinant formed from the cosines of the angles at which \(n\) spheres are cut by \(n\) others vanishes, when \(n > 5\), unconditionally; when \(n = 5\), if the five spheres of one system have the same radical center; when \(n = 4\), if the orthogonal spheres of the two systems cut each other at right angles; when \(n = 3\), if the planes of centers of the two systems are perpendicular to each other.}

The last part of this theorem has no converse.

\Head{\SecMark{F07-h554}{§ 2}§ 2.}
We now consider the product of the two determinants
\[(x, y, z, 1, \tfrac{1}{2}(r^2-x^2-y^2-z^2))(x', y', z', \tfrac{1}{2}(r'^2-x'^2-y'^2-z'^2), 1),\]
which is equal to
\[\sum \pm r_{11} \ldots r_{55}\]
if we put
\[r_{\varkappa\lambda} = r_\varkappa r'_\lambda \cos\varphi_{\varkappa\lambda}.\]

We expand the first factor by the elements in the last column, the second by those in the last column but one. Let 1, 2, \(\ldots\) 5 be the centers of the five spheres of the first system,
\[v_1 = (2345), \quad v_2 = (3451), \quad \ldots \quad v_5 = (1234)\]
the volumes of the tetrahedra formed by them, and \(t_\varkappa\) the power of the origin of coordinates, that is, of an arbitrary point, with respect to the \(\varkappa\)\textsuperscript{th} sphere.

Then
\[(x, y, z, 1, \tfrac{1}{2}(r^2-x^2-y^2-z^2)) = 3(v_1 t_1+\cdots+v_5 t_5).\]
If we describe about the origin of coordinates an arbitrary sphere of radius \(r\), which cuts the spheres \(r_1\), \(\ldots\) \(r_5\) at the angles \(\varphi_1\), \(\ldots\) \(\varphi_5\), then because of the well-known relation\FA{q-F07-2-10b}
\[v_1+\cdots+v_5 = 0\tag{10.}\]
the expression
\[v_1 t_1+\cdots+v_5 t_5 = v_1(t_1-r^2)+\cdots+v_5(t_5-r^2) = -2r(v_1 r_1 \cos\varphi_1+\cdots+v_5 r_5 \cos\varphi_5).\]

\NFolio{F07}{219}In the way indicated we therefore arrive at the formula (D. p. 364)\FA{q-F07-2-11b}
\[\left\{ \begin{gathered} \sum \pm r_{11} \ldots r_{55} \\ = -36 r r'(v_1 r_1 \cos\varphi_1+\cdots+v_5 r_5 \cos\varphi_5)(v'_1 r'_1 \cos\varphi'_1+\cdots+v'_5 r'_5 \cos\varphi'_5). \end{gathered} \right. \tag{11.}\]
Since, consequently, in the adjoint determinant of \(\sum \pm r_{11} \ldots r_{66}\) the elements of any two rows (or of any two columns) are proportional, this determinant vanishes identically, and therefore so does its fifth root:
\[\sum \pm r_{11} \ldots r_{66} = 0. \tag{6.}\]

Equation \Go{en-q-F07-2-11b}{(11.)} gives the theorem:

\emph{If \(v_1\), \(\ldots\) \(v_5\) are the volumes of the tetrahedra formed by the centers of five given spheres \(r_1\), \(\ldots\) \(r_5\), and \(\varphi_1\), \(\ldots\) \(\varphi_5\) the angles at which these are cut by an arbitrary sphere \(r\), then the expression}
\[r(v_1 r_1 \cos\varphi_1+\cdots+v_5 r_5 \cos\varphi_5) = k\tag{12.}\]
\emph{is independent of the position and size of this sphere.}

Consequently the expression vanishes if the five given spheres have the same orthogonal sphere, since its terms vanish one by one when we choose the orthogonal sphere for \(r\). Thus the identity \Go{en-q-F07-2-11b}{(11.)} gives us again the equation of condition \Go{en-q-F07-2-7}{(7.)}.

If the five spheres have no common radical center, and \(R_\varkappa\) is the radius of the sphere that cuts them all at right angles with the exception of the \(\varkappa\)\textsuperscript{th}, then, letting the arbitrary point coincide with the center of the sphere \(R_\varkappa\), we get
\[r(v_1 r_1 \cos\varphi_1+\cdots+v_5 r_5 \cos\varphi_5) = v_\varkappa r_\varkappa R_\varkappa \cos(r_\varkappa R_\varkappa),\]
where \((r_\varkappa R_\varkappa)\) is the angle formed by the spheres \(r_\varkappa\) and \(R_\varkappa\).

This shows that the expression\FA{q-F07-2-12s}
\[v_\varkappa r_\varkappa R_\varkappa \cos(r_\varkappa R_\varkappa) = k\tag{12*.}\]
has the same value for all values of the index \(\varkappa\).

With the help of the transformation just carried out, equation \Go{en-q-F07-2-11b}{(11.)} can be brought into the form
\[\sum \pm r_{11} \ldots r_{55} = -36 r R \cos(r R) v r' R' \cos(r' R') v'\tag{13.}\]
where on the right side the index \(\varkappa\) is omitted. If, therefore, four spheres \(r_1\), \(\ldots\) \(r_4\) are cut by a fifth \(r(= r'_5)\) at the angles \(\varphi_1\), \(\ldots\) \(\varphi_4\) and four others \(r'_1\), \(\ldots\) \(r'_4\) by a fifth \(r'(= r_5)\) \NFolio{F07}{220}at the angles \(\varphi'_1\), \(\ldots\) \(\varphi'_4\), then\FA{q-F07-2-14}
\[\begin{vmatrix} \cos(r r') & r'_1 \cos\varphi'_1 & \ldots & r'_4 \cos\varphi'_4 \\ r_1 \cos\varphi_1 & r_{11} & \ldots & r_{14} \\ \dots & \dots & \dots & \dots \\ r_4 \cos\varphi_4 & r_{41} & \ldots & r_{44} \end{vmatrix} = -36 v R v' R' \cos(r R') \cos(r' R). \tag{14.}\]
If, in particular, the spheres \(r\) and \(r'\) are the orthogonal spheres \(R\) and \(R'\) of the two systems of four spheres under consideration, then (D. p. 356)\FA{q-F07-2-15}
\[\sum \pm r_{11} \ldots r_{44} = -36 v v' R R' \cos(R R'). \tag{15.}\]
If we let the spheres pass into points, we get as special cases of this relation the theorems developed by Mr. \emph{Siebeck} (this Journal vol. 62) on the product of the volumes of two tetrahedra with the radii of their circumscribed spheres. Dividing formulas \Go{en-q-F07-2-15}{(15.)} and \Go{en-q-F07-2-14}{(14.)} gives\FA{q-F07-2-16}
\[\frac{\sum \pm \cos\varphi_{11} \ldots \cos\varphi_{44}}{\sum \pm \cos\varphi_{11} \ldots \cos\varphi_{55}} = \frac{\cos(R_5 R'_5)}{\cos(r_5 R_5) \cos(r'_5 R'_5)}. \tag{16.}\]
In equation \Go{en-q-F07-2-15}{(15.)} we choose as the fourth sphere of the second (first) system the plane of centers of the first three spheres of the first (second) system. If \(a(a')\) is the area of the triangle formed by the centers of the first three spheres of the first (second) system and \(\varphi\) the angle \((aa')\), then
\[\lim \frac{v}{r'_4} = \tfrac{1}{3}a \cos\varphi \quad \text{and} \quad \lim \frac{v'}{r_4} = \tfrac{1}{3}a' \cos\varphi.\]
If \(P(P')\) is the point in which the radical axis of the three spheres of the first (second) system is cut by the plane of centers of the three spheres of the second (first), \(t(t')\) the common power of the point \(P(P')\) with respect to the spheres of the first (second) system, and \(d\) the square of the distance between the points \(P\) and \(P'\), then
\[-2 R R' \cos(R R') = d-t-t'\]
and therefore
\[\sum \pm r_{11} r_{22} r_{33} = 2aa' \cos(aa')(d-t-t'). \tag{17.}\]

In conclusion we mention a few more consequences that can be drawn from the theorem found in this section,\FA{q-F07-2-12c}
\[v_1 r_1 \cos\varphi_1+\cdots+v_5 r_5 \cos\varphi_5 = \frac{k}{r}\tag{12.}\]
where \(k\) denotes a constant independent of the position and size of the sphere \(r\). From \NFolio{F07}{221}formula \Go{en-q-F07-2-12s}{(12*.)} and from the identity \Go{en-q-F07-2-10b}{(10.)} it follows that
\[\frac{1}{r_1 R_1 \cos(r_1 R_1)}+\cdots+\frac{1}{r_5 R_5 \cos(r_5 R_5)} = 0. \tag{18.}\]
If we take a plane for the sphere \(r\) and denote its distance from the center of the sphere \(r_\varkappa\) by \(p_\varkappa\), then \(r_\varkappa \cos\varphi_\varkappa = p_\varkappa\), and therefore formula \Go{en-q-F07-2-12c}{(12.)} gives
\[v_1 p_1+\cdots+v_5 p_5 = 0, \tag{19.}\]
as one proves directly by making this plane the \(yz\)-plane and expanding the determinant
\[(x, 1, x, y, z) = 0\]
by the elements in the first column.

If the arbitrary plane is the plane of similitude \(T_5\) of the first four spheres, that is, the plane that cuts these four spheres all at the same angle \(T_5\), then
\[v_1 r_1+\cdots+v_5 r_5 = v_5 r_5+\frac{v_1 p_1+\cdots+v_4 p_4}{\cos T_5} = v_5 r_5\left(1-\frac{\cos(r_5 T_5)}{\cos T_5}\right).\]
The symbol \(T_5\) means at once the size of the angle at which the first four spheres are cut by their plane of similitude, and the position of this plane, just as the symbol \(r\) is used both for a sphere and for the size of its radius. Therefore \((r_5 T_5)\) means the angle between the sphere \(r_5\) and the plane \(T_5\).

By the equation just developed, five spheres have the same plane of similitude under the condition
\[v_1 r_1+\cdots+v_5 r_5 = 0. \tag{20.}\]

If in the relation \Go{en-q-F07-2-12c}{(12.)} the sphere \(r\) coincides with the sphere \(\varrho_5\) that touches the spheres \(r_1\), \(\ldots\) \(r_4\), then, with the index 5 omitted,
\[\frac{k}{\varrho} = v_1 r_1+\cdots+v_4 r_4+v r \cos(r \varrho) = v r\left(\cos(r \varrho)-\frac{\cos(r T)}{\cos T}\right),\]
and therefore, by formula \Go{en-q-F07-2-12s}{(12*.)},
\[R \cos(r R) = \varrho \cos(r \varrho)-\frac{\varrho}{\cos T} \cos(r T). \tag{21.}\]
Since \(R\), \(T\) and \(\varrho\) depend only on the position and size of the first \NFolio{F07}{222}four spheres, \(r\) in this equation means an arbitrary sphere. Letting this sphere coincide with \(R\), \(T\) and \(\varrho\) in turn, we get three equations, from which, when \(\cos(R\varrho)\) and \(\cos(T\varrho)\) are eliminated, it follows that
\[R^2 \cdot \frac{1}{\varrho^2}+\frac{2B}{\cos T} \cdot \frac{1}{\varrho}+\tan^2(T) = 0, \tag{22.}\]
where \(B = R \cos(R T)\) denotes the distance of the radical center from the plane of similitude.

If about the centers of the first four spheres we construct four auxiliary spheres with the radii
\[r'_1 = r_1 \cos\varphi_1, \quad \ldots \quad r'_4 = r_4 \cos\varphi_4,\]
then
\[\frac{k}{r} = v_1 r'_1+\cdots+v_4 r'_4+v_5 r_5 \cos(r r_5) = v_5 r_5\left(\cos(r r_5)-\frac{\cos(r_5 T')}{\cos(T')}\right),\]
where \(T'\) means the plane of similitude of the spheres \(r'_1\), \(\ldots\) \(r'_4\). If we eliminate the constant \(k\) from this equation and formula \Go{en-q-F07-2-12s}{(12*.)}, we get
\[R \cos(s R) = r \cos(r s)-\frac{r}{\cos T'} \cos(s T'), \tag{21*.}\]
where we have put \(r_5 = s\) and \(R_5 = R\). If in this relation we let the arbitrary sphere \(s\) coincide with \(R\), \(T'\) and \(r\) in turn, we get three equations, from which, when \(\cos(r R)\) and \(\cos(r T')\) are eliminated, it follows that\FA{q-F07-2-22s}
\[R^2 \cdot \frac{1}{r^2}+\frac{2B}{\cos T'} \cdot \frac{1}{r}+\tan^2 T' = 0, \tag{22*.}\]
where \(B = R \cos(R T')\) denotes the distance of the radical center of the given spheres from the plane of similitude of the auxiliary spheres. To equation \Go{en-q-F07-2-22s}{(22*.)}, which serves for computing the radii of the two spheres that cut four given spheres \(r_1\), \(\ldots\) \(r_4\) at given angles \(\varphi_1\), \(\ldots\) \(\varphi_4\), I will come back once more below (\Go{en-F07-s9}{§ 9}).

If in the relation \Go{en-q-F07-2-11b}{(11.)} the five spheres pass into points, it reads
\[\sum \pm d_{11} \ldots d_{55} = 288(v_1 d_1+\cdots+v_5 d_5)(v'_1 d'_1+\cdots+v'_5 d'_5), \tag{23.}\]
where \(d_1\), \(\ldots\) \(d_5\) (\(d'_1\), \(\ldots\) \(d'_5\)) mean the squares of the distances of an arbitrary point from the five points of the first (second) system. This gives the theorem:

\NFolio{F07}{223}\emph{If \(v_1\), \(\ldots\) \(v_5\) are the volumes of the tetrahedra formed by five points, and if \(d_\varkappa\) is the square of the distance of an arbitrary point from the \(\varkappa\)\textsuperscript{th} point, then the expression}
\[v_1 d_1+\cdots+v_5 d_5 = k\]
\emph{is independent of the position of this point, and vanishes if the five points lie on a sphere.}

\emph{Möbius}, in the 26th volume of this Journal, derived this theorem from the property of the center of gravity discovered by \emph{Lagrange}. If we let the arbitrary point coincide with the center of the sphere \(R_5\) circumscribed about the tetrahedron \(v_5\), we get
\[k = (v_1+\cdots+v_4)R_5^2+v_5 d_5 = v_5(d_5-R_5^2) = v_5 t_5,\]
where \(t_5\) means the power of the fifth point with respect to the sphere \(R_5\). From this it follows (cf. \emph{Bauer}, Bemerkungen über einige Determinanten geometrischer Bedeutung \textup{[Remarks on Some Determinants with Geometric Meaning]}, Sitzungsberichte d. math. phys. Classe d. Acad. d. Wissenschaften zu München, Jahrgang 1872, p. 351):

\emph{In a system of five points, the product of the volume of the tetrahedron formed by any four of them and the power of the fifth with respect to the sphere circumscribed about this tetrahedron is constant.}

From the equation \(t_1 v_1 = \cdots = t_5 v_5\) and formula \Go{en-q-F07-2-10b}{(10.)} it follows that
\[\frac{1}{t_1}+\cdots+\frac{1}{t_5} = 0.\]

That is, \emph{the sum of the reciprocal powers of each of five given points with respect to the sphere passing through the four others is equal to zero.}

\Head{\SecMark{F07-h576}{§ 3}§ 3.}
If in formula \Go{en-q-F07-1-9}{(9.)} the three spheres \(r_1\), \(r_2\), \(r_3\) have the same radical plane, \(r'_1\) and \(r'_2\) coincide with \(r_1\) and \(r_2\), but \(r'_3\) is an arbitrary sphere that forms the angles \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) with \(r_1\), \(r_2\), \(r_3\), then
\[\begin{vmatrix} 1 & \cos(r_1 r_2) & \cos\varphi_1 \\ \cos(r_2 r_1) & 1 & \cos\varphi_2 \\ \cos(r_3 r_1) & \cos(r_3 r_2) & \cos\varphi_3 \end{vmatrix} = 0,\]
or, after the factor \(\sin(r_1 r_2)\) is suppressed,
\[\sin(r_2 r_3) \cos\varphi_1+\sin(r_3 r_1) \cos\varphi_2+\sin(r_1 r_2) \cos\varphi_3 = 0, \tag{24.}\]
where for \((r_2 r_3)\), \((r_3 r_1)\) and \((r_1 r_2)\), to distinguish them from their complements to \(2\pi\), \NFolio{F07}{224}one must take the angles between the circles in which the three spheres are cut by a plane passing through their common line of centers.

If in formula \Go{en-q-F07-1-8}{(8.)} the four spheres \(r_1\), \(\ldots\) \(r_4\) have the same radical axis, \(r'_1\), \(r'_2\), \(r'_3\) coincide with \(r_1\), \(r_2\), \(r_3\), but \(r'_4\) is an arbitrary sphere that cuts \(r_1\), \(\ldots\) \(r_4\) at the angles \(\varphi_1\), \(\ldots\) \(\varphi_4\), then
\[\begin{vmatrix} 1 & \cos(r_1 r_2) & \cos(r_1 r_3) & \cos\varphi_1 \\ \cos(r_2 r_1) & 1 & \cos(r_2 r_3) & \cos\varphi_2 \\ \cos(r_3 r_1) & \cos(r_3 r_2) & 1 & \cos\varphi_3 \\ \cos(r_4 r_1) & \cos(r_4 r_2) & \cos(r_4 r_3) & \cos\varphi_4 \end{vmatrix} = 0\]
or, after the factor \(\sin(r_1 r_2 r_3)\) is suppressed,
\[\left\{ \begin{aligned} \sin(r_4 r_3 r_2) \cos\varphi_1+\sin(r_4 r_1 r_3) \cos\varphi_2+\sin(r_4 r_2 r_1) \cos\varphi_3 & \\ +\sin(r_1 r_2 r_3) \cos\varphi_4 = 0. \end{aligned} \right. \tag{25.}\]
Here \(\sin(r_1 r_2 r_3)\) means the sine of the solid angle formed by the three radii that join one of the two common points of intersection of the four given spheres to the centers of the spheres \(r_1\), \(r_2\), \(r_3\). If one point of intersection is interchanged with the other, \(\sin(r_1 r_2 r_3)\) changes sign. The four sines that occur in the last formula all refer to the same point of intersection.

If five spheres with a common radical center are cut by five arbitrary others, then by formula \Go{en-q-F07-1-7}{(7.)}
\[\begin{vmatrix} r_{11} & \ldots & r_{14} & r_1 \cos\varphi_1 \\ \dots & \dots & \dots & \dots \\ r_{51} & \ldots & r_{54} & r_5 \cos\varphi_5 \end{vmatrix} = 0,\]
where \(\varphi_\varkappa\) is written for \(\varphi_{\varkappa 5}\). If we expand this determinant with the help of relation \Go{en-q-F07-3-15}{(15.)} by the elements in the last column, we get, after suppressing the factor \(-36 R v'_5 R'_5 \cos(R R'_5)\), the equation
\[v_1 r_1 \cos\varphi_1+\cdots+v_5 r_5 \cos\varphi_5 = 0, \tag{26.}\]
which was derived above from the relation \Go{en-q-F07-2-12c}{(12.)}.

If five spheres \(r_1\), \(\ldots\) \(r_5\) are cut by a sixth \(r\) at the angles \(\varphi_1\), \(\ldots\) \(\varphi_5\) and five other spheres \(r'_1\), \(\ldots\) \(r'_5\) by a sixth \(r'\) at the angles \(\varphi'_1\), \(\ldots\) \(\varphi'_5\), then by formula \Go{en-q-F07-3-6}{(6.)} we have, for computing the angle \((r r') = \varphi\), \NFolio{F07}{225}the equation
\[\begin{vmatrix} \cos\varphi & \cos\varphi'_1 & \ldots & \cos\varphi'_5 \\ \cos\varphi_1 & \cos\varphi_{11} & \ldots & \cos\varphi_{15} \\ \dots & \dots & \dots & \dots \\ \cos\varphi_5 & \cos\varphi_{51} & \ldots & \cos\varphi_{55} \end{vmatrix} = 0.\]
If we expand this determinant with the help of formula \Go{en-q-F07-3-16}{(16.)} by the elements in the first row and column, we get the equation\FA{q-F07-3-27b}
\[\cos\varphi = \sum \frac{\cos(R_\varkappa R'_\lambda)}{\cos(r_\varkappa R_\varkappa) \cos(r'_\lambda R'_\lambda)} \cos\varphi_\varkappa \cos\varphi'_\lambda. \tag{27.}\]
If, in particular, the spheres of the second system cut those of the first at right angles, each time with one exception, then
\[\cos\varphi = \sum \frac{\cos\varphi_\varkappa \cos\varphi'_\varkappa}{\cos(r_\varkappa R_\varkappa)}. \tag{28.}\]
If for a system of six spheres we construct a second whose spheres cut those of the first, each time with one left out, at equal angles \((\varphi_\varkappa)\), and if we denote the angle \((r_\varkappa r'_\varkappa)\) by \(\psi_\varkappa\), then
\[\sum \frac{\cos\varphi_\varkappa}{\cos\varphi_\varkappa-\cos\psi_\varkappa} = 1. \tag{29.}\]

If the sphere \(r\) cuts the five spheres \(r_1\), \(\ldots\) \(r_5\) at the same angle \(\varphi\), then formula \Go{en-q-F07-3-27b}{(27.)} gives for computing this angle the equation
\[\frac{1}{\cos^2\varphi} = \sum \frac{\cos(R_\varkappa R_\lambda)}{\cos(r_\varkappa R_\varkappa) \cos(r_\lambda R_\lambda)}. \tag{30.}\]
By applying formula \Go{en-q-F07-3-6}{(6.)} directly we find for \(\varphi\) the equation\FA{q-F07-3-31b}
\[3k \tan\varphi = 2r_1 \ldots r_5 \sqrt{\left(-2 \sum \pm \sin^2 \frac{\varphi_{11}}{2} \cdots \sin^2 \frac{\varphi_{55}}{2}\right)}, \tag{31.}\]
in which \(k\) has the same meaning as in equation \Go{en-q-F07-2-12c}{(12.)}. For the radius \(r\) we find from \Go{en-q-F07-2-12c}{(12.)}
\[r = \frac{k}{\cos\varphi(v_1 r_1+\cdots+v_5 r_5)}. \tag{32.}\]

From \Go{en-q-F07-3-31b}{(31.)} it follows that five spheres are touched by the same sphere under the condition (D. p. 369)
\[\sum \pm \sin^2 \frac{\varphi_{11}}{2} \cdots \sin^2 \frac{\varphi_{55}}{2} = 0. \tag{31*.}\]

When the cosine of the angle that two spheres \NFolio{F07}{226}form is equal to 1, we say that the spheres touch. If \(\varrho\) is a tangent sphere of the spheres \(r_1\), \(\ldots\) \(r_4\), then by formula \Go{en-q-F07-3-14}{(14.)}
\[\begin{vmatrix} 1 & 1 & \ldots & 1 \\ 1 & \cos\varphi_{11} & \ldots & \cos\varphi_{14} \\ \dots & \dots & \dots & \dots \\ 1 & \cos\varphi_{41} & \ldots & \cos\varphi_{44} \end{vmatrix} = -\left(\frac{6v R \cos(R\varrho)}{r_1 \ldots r_4}\right)^2\]
or, applying the transformation used in I. \Go{en-F07-s6}{§ 6},
\[\left\{ \begin{gathered} 3v R \cos(R\varrho) \\ = 2r_1 \ldots r_4 \sqrt{-\Pi\left(\sin\frac{\varphi_{12}}{2} \sin\frac{\varphi_{34}}{2} \pm \sin\frac{\varphi_{13}}{2} \sin\frac{\varphi_{42}}{2} \pm \sin\frac{\varphi_{14}}{2} \sin\frac{\varphi_{23}}{2}\right)}. \end{gathered} \right. \tag{33.}\]

\Head{\SecMark{F07-h584}{§ 4}§ 4.}
By the interior of a sphere we understand the space in which its center lies, or the space in which it does not lie, according as its radius is positive or negative. The inner normal we regard as the positive normal both of the sphere and of its tangent plane at the foot of the normal. The angle between two spheres is the angle between their positive normals at a common point. Two planes lying one on the other we call coincident only when their positive normals have the same (not opposite) directions. According to these definitions, the common tangent planes of two spheres envelop not two tangent cones but only one, whose apex is the center of similitude of the two spheres. Furthermore, three spheres have only one axis of similitude, the straight line that cuts them at equal angles, and four spheres only one plane of similitude, the plane that forms equal angles with them.

If \(t\) is the square of the common tangent of two spheres \(r\) and \(s\), \(\varphi\) their angle and \(d\) the square of the distance of their centers, then quite generally
\[t = d-(r-s)^2 = 4rs \sin^2 \tfrac{1}{2}\varphi. \tag{34.}\]

If the first sphere is a point, \(t\) is its power with respect to the other sphere. If both spheres are points, \(t\) is the square of their distance. If \(s\) is a plane and \(p\) its distance from the center of \(r\), then
\[\lim \frac{t}{s} = 4r \sin^2 \tfrac{1}{2}\varphi = 2(r-p). \tag{35.}\]
If \(r\) passes into a point, we therefore have
\[\lim \frac{t}{s} = -2p. \tag{36.}\]
\NFolio{F07}{227}If \(r\) and \(s\) are planes, then
\[\lim \frac{t}{rs} = 4 \sin^2 \tfrac{1}{2}\varphi. \tag{37.}\]

If in two systems of six spheres \(t_{\varkappa\lambda}\) is the square of the common tangent of the \(\varkappa\)\textsuperscript{th} sphere of the first system and the \(\lambda\)\textsuperscript{th} of the second, then multiplying the two determinants
\[
\]
gives, between the common tangents of two systems of six spheres, the equation (D. p. 366)
\[%
 = 0. \tag{38.}\]

For two systems of five spheres, multiplying the determinants
\[%
\]
gives the relation\FA{q-F07-4-39b}
\[%
 = 576(v_1 r_1+\cdots+v_5 r_5)(v'_1 r'_1+\cdots+v'_5 r'_5). \tag{39.}\]

Now, with the index 5 omitted,
\[v_1 r_1+\cdots+v_5 r_5 = v r\left(1-\frac{\cos(r T)}{\cos T}\right),\]
where \(T\) is the plane of similitude of the first four spheres. Therefore equation \Go{en-q-F07-4-39b}{(39.)} takes the form\FA{q-F07-4-40b}
\[%
 = 576 v v' r r'\left(1-\frac{\cos(r T)}{\cos T}\right)\left(1-\frac{\cos(r' T')}{\cos T'}\right). \tag{40.}\]
\NFolio{F07}{228}The determinant that we get by composition of the two systems of elements
\[%
\]
is equal to the sum of six products of determinants, of which the last two vanish. The fourth has the value \(-36vv'\), and the sum of the first three, in the notation of \Go{en-F07-s8}{§ 8}, is equal to \(36vv' \sum a_{\varkappa\lambda} r_\varkappa r'_\lambda\). But now, as we will show later,
\[\sum a_{\varkappa\lambda} r_\varkappa r'_\lambda = \frac{\cos C}{\cos T \cos T'}, \tag{76.}\]
where \(C\) denotes the angle between the two planes of similitude \(T\) and \(T'\). We therefore arrive at the result\FA{q-F07-4-41b}
\[%
 = 288vv'\left(1-\frac{\cos C}{\cos T \cos T'}\right). \tag{41.}\]
Equation \Go{en-q-F07-4-40b}{(40.)} gives, between the tangents that five spheres with the same plane of similitude have in common with five arbitrary others, the relation
\[%
 = 0. \tag{42.}\]

If in formula \Go{en-q-F07-4-41b}{(41.)} the centers of the four spheres of the first system lie on a plane, then \(v = 0\), but at the same time \(\cos T = 0\), except in the case where the four spheres have the same axis of similitude and where \(T\) is indeterminate. Between the tangents that four spheres with the same axis of similitude have in common with four arbitrary other spheres there is therefore the relation
\[%
 = 0. \tag{43.}\]
\NFolio{F07}{229}If in this case the first three spheres of the first system have the same center of similitude, any sphere whatever can be taken for \(r_4\). If we choose for it the common tangent plane of the first three spheres of the second system, we get the relation
\[%
 = 0. \tag{44.}\]

\Head{\SecMark{F07-h592}{§ 5}§ 5.}
Suppose that between the angles at which four given spheres are cut by four others there is the relation\FA{q-F07-5-45}
\[\cos\varphi_{\varkappa 4} = k_1 \cos\varphi_{\varkappa 1}+k_2 \cos\varphi_{\varkappa 2}+k_3 \cos\varphi_{\varkappa 3}\tag{45.}\]
where \(k_1\), \(k_2\), \(k_3\) are three parameters independent of \(\varkappa\). Then
\[\sum \pm \cos\varphi_{11} \ldots \cos\varphi_{44} = 0\]
and therefore, by formula \Go{en-q-F07-2-15}{(15.)}, \(\cos(R R') = 0\). Hence \(R'\) is the orthogonal sphere of the four spheres \(r'_1\), \(r'_2\), \(r'_3\) and \(R\), and so remains unchanged when \(r'_4\) varies in accordance with the condition \Go{en-q-F07-5-45}{(45.)}.

\emph{All spheres that cut four given spheres at angles whose cosines are the same four homogeneous linear functions of the cosines of the angles at which the four given spheres are cut by three definite spheres share one and the same radical center with the orthogonal sphere of the given spheres.}

If the sphere \(r'_4\) is arbitrary and if\FA{q-F07-5-46}
\[\cos\varphi_{\varkappa 3} = k_1 \cos\varphi_{\varkappa 1}+k_2 \cos\varphi_{\varkappa 2}, \tag{46.}\]
then again \(\cos(R R') = 0\), and therefore every sphere \(R'\) that forms a right angle with \(r'_1\), \(r'_2\), \(r'_3\) also cuts \(R\) orthogonally, or: the spheres \(r'_1\), \(r'_2\), \(r'_3\) and \(R\) have the same radical axis. Since this axis is already determined by the spheres \(r'_1\), \(r'_2\) and \(R\), we get, by letting the sphere \(r'_3\) vary in accordance with the condition \Go{en-q-F07-5-46}{(46.)}, the theorem:

\emph{All spheres that cut four given spheres at angles whose cosines are the same four homogeneous linear functions of the cosines of the angles at which the four given spheres are cut by two definite spheres pass through two fixed points of the orthogonal sphere of the given spheres.}

\NFolio{F07}{230}In an analogous way, formula \Go{en-q-F07-4-41b}{(41.)} gives the theorems:

\emph{If the \(\varkappa\)\textsuperscript{th} of four given spheres has the tangents \(\sqrt{t_{\varkappa 1}}\), \(\sqrt{t_{\varkappa 2}}\), \(\sqrt{t_{\varkappa 3}}\) in common with three fixed spheres and the tangent \(\sqrt{t_\varkappa}\) in common with a variable sphere, and if}
\[t_\varkappa = \frac{k_1 t_{\varkappa 1}+k_2 t_{\varkappa 2}+k_3 t_{\varkappa 3}+k_4}{k_1+k_2+k_3}\tag{47.}\]
\emph{then the variable sphere has a fixed plane of similitude together with the three fixed spheres.}

\emph{If the \(\varkappa\)\textsuperscript{th} of four given spheres has the tangents \(\sqrt{t_{\varkappa 1}}\) and \(\sqrt{t_{\varkappa 2}}\) in common with two fixed spheres and the tangent \(\sqrt{t_\varkappa}\) in common with a variable sphere, and if}
\[t_\varkappa = \frac{k_1 t_{\varkappa 1}+k_2 t_{\varkappa 2}+k_3}{k_1+k_2}\tag{48.}\]
\emph{then the variable sphere has a fixed axis of similitude together with the two fixed spheres.}

We now turn to the solution of the two problems of finding a sphere that cuts four given spheres at given angles, or one that has tangents of given length in common with them.

If in formula \Go{en-q-F07-2-15}{(15.)} \(r'_3\) and \(r'_4\) are arbitrary spheres, then \(R'\) is any orthogonal sphere of the spheres \(r'_1\) and \(r'_2\), which we will here denote by \(r\) and \(s\). Let the angles \(\varphi_{\varkappa 1}\) and \(\varphi_{\varkappa 2}\) be called \(\varphi_\varkappa\) and \(\psi_\varkappa\). If then\FA{q-F07-5-49}
\[\frac{\cos\varphi_1}{\cos\psi_1} = \frac{\cos\varphi_2}{\cos\psi_2} = \frac{\cos\varphi_3}{\cos\psi_3} = \frac{\cos\varphi_4}{\cos\psi_4} = k, \tag{49.}\]
we have \(\sum \pm \cos\varphi_{11} \ldots \cos\varphi_{44} = 0\) and therefore \(\cos(R R') = 0\). Hence every sphere \(R'\) that cuts \(r\) and \(s\) at right angles also forms a right angle with \(R\), and consequently the spheres \(r\), \(s\) and \(R\) have the same radical plane. Letting the sphere \(s\) vary in accordance with the condition \Go{en-q-F07-5-49}{(49.)}, we get the theorem:

\emph{All spheres that cut four given spheres at angles with proportional cosines pass through a fixed circle of the orthogonal sphere of the given spheres.}

It is easy to show that\FA{q-F07-5-50}
\[k = \frac{\sin(r R)}{\sin(s R)} = (A B C D)\tag{50.}\]
if \(A\), \(B\), \(C\) are the centers of the spheres \(r\), \(s\), \(R\) and \(D\) is the center of similitude of the spheres \(r\) and \(s\). Among the spheres that pass \NFolio{F07}{231}through the curve of intersection of \(r\) and \(R\) there is also a plane. If we choose this for the sphere \(s\) and call \(p_1\), \(\ldots\) \(p_4\) its distances from the centers of the spheres \(r_1\), \(\ldots\) \(r_4\), then
\[\cos\psi_\varkappa = \frac{p_\varkappa}{r_\varkappa}, \quad k = \frac{r_\varkappa \cos\varphi_\varkappa}{p_\varkappa}.\]
We construct four spheres concentric with the given ones, with the radii
\[r'_\varkappa = r_\varkappa \cos\varphi_\varkappa. \tag{51.}\]
These are enveloped by the planes that cut the given spheres at the angles \(\varphi_1\), \(\ldots\) \(\varphi_4\) respectively. Then
\[\frac{p_\varkappa}{r'_\varkappa} = \frac{1}{k},\]
or: the plane \(s\) cuts the four auxiliary spheres at equal angles and is therefore their plane of similitude.

\emph{If four angles vary in such a way that the ratios of their cosines do not change, then the planes that cut four given spheres at these angles respectively envelop four variable spheres with a fixed plane of similitude, and a sphere that cuts the given spheres at these angles respectively passes through the curve of intersection of their orthogonal sphere with that plane of similitude.}

If \(F\) is a point of intersection of the spheres \(r\) and \(r_\varkappa\), which form the angle \(\varphi_\varkappa\), then the tangent plane to the sphere \(r\) at \(F\) cuts the sphere \(r_\varkappa\) at the angle \(\varphi_\varkappa\), and so is a tangent plane of the sphere \(r'_\varkappa\). If, therefore, \(\sqrt{t_\varkappa}\) is the radius of the circle in which this plane cuts the sphere \(r_\varkappa\), then \(t_1\), \(\ldots\) \(t_4\) are the squares of the tangents that the sphere \(r\) has in common with the spheres \(r'_1\), \(\ldots\) \(r'_4\).

We now break off this investigation for a moment and turn to formula \Go{en-q-F07-4-41b}{(41.)}. In it we regard the spheres \(r'_1\), \(\ldots\) \(r'_4\) as given, \(r_3\) and \(r_4\) as arbitrary, and denote \(r_1\) and \(r_2\) by \(r\) and \(s\), \(t_{1\varkappa}\) and \(t_{2\varkappa}\) by \(t_\varkappa\) and \(u_\varkappa\). If then\FA{q-F07-5-52}
\[t_1-u_1 = t_2-u_2 = t_3-u_3 = t_4-u_4 = k, \tag{52.}\]
the determinant on the left side of formula \Go{en-q-F07-4-41b}{(41.)} vanishes, and therefore
\[\cos C = \cos T \cos T',\]
where \(T\) means any plane that cuts the spheres \(r\) and \(s\) at equal angles, and so passes through their center of similitude. If \(T\) \NFolio{F07}{232}is, in particular, one of their common tangent planes, then
\[\cos C = \cos T'.\]
The common tangent planes of the spheres \(r\) and \(s\) thus have the plane of similitude \(T'\) in common with the given spheres \(r'_1\), \(\ldots\) \(r'_4\), that is, they are cut by it at the angle \(T'\). Therefore the line of centers of the spheres \(r\) and \(s\) is perpendicular to the plane \(T'\), and their common tangent cone forms the angle \(T'\) with this plane. Consequently the cone does not change when the sphere \(r\) stays fixed but \(s\) varies in accordance with the condition \Go{en-q-F07-5-52}{(52.)}.

\emph{All spheres that have in common with four given spheres tangents whose squares differ by the same quantity have the same center of similitude, and their common tangent planes have the same plane of similitude as the given spheres.}

A relation analogous to equation \Go{en-q-F07-5-50}{(50.)} comes from the following consideration. If \(r'\) is any sphere that has the same plane of similitude as the given spheres \(r'_1\), \(\ldots\) \(r'_4\), and if \(t\) and \(u\) are the squares of the tangents that the spheres \(r\) and \(s\) have in common with \(r'\), then \(t-u = k\). For \(r'\) we can choose the sphere that passes through the curve of intersection of the cone mentioned above with the plane \(T'\) and touches this cone, since this sphere, just like the cone, cuts the plane \(T'\) at the angle \(T'\). If \(O\) is the point of intersection of a generator of the cone with \(T'\), and \(P\) and \(Q\) are its points of contact with \(r\) and \(s\), then \(OP^2 = t\), \(OQ^2 = u\) and
\[t-u = t_\varkappa-u_\varkappa. \tag{53.}\]

Among the spheres that touch that cone there is also a point \(S\), the apex of the cone. If we choose this for \(s\), then
\[u_\varkappa = d_\varkappa-r'^2_\varkappa,\]
where \(d_\varkappa\) is the square of the distance of the point \(S\) from the center of the sphere \(r'_\varkappa\). If we construct four spheres concentric with the spheres \(r'_\varkappa\), whose radii \(r_\varkappa\) are determined by the equation
\[r_\varkappa^2 = t_\varkappa+r'^2_\varkappa\tag{54.}\]
then
\[k = t_\varkappa-u_\varkappa = -(d_\varkappa-r_\varkappa^2).\]
The tangents that can be drawn from \(S\) to the spheres \(r_1\), \(\ldots\) \(r_4\) are thus of equal length, or: \(S\) is the radical center of the spheres \(r_1\), \(\ldots\) \(r_4\).

\NFolio{F07}{233}\emph{If four segments vary in such a way that the differences of their squares do not change, then the points that lie on the tangents of four given spheres at the distance of these segments respectively from the points of contact describe four variable spheres with a fixed radical center; and a sphere that has tangents of the length of these segments in common with the four given spheres touches the planes passing through that radical center that have the same plane of similitude as the given spheres.}

The theorems developed here give three constructions of the sphere \(r\) that cuts four given spheres \(r_1\), \(\ldots\) \(r_4\) at given angles \(\varphi_1\), \(\ldots\) \(\varphi_4\) (has tangents of given length \(\sqrt{t_1}\), \(\ldots\) \(\sqrt{t_4}\) in common with four given spheres \(r'_1\), \(\ldots\) \(r'_4\)), of which we will carry out only one here.

Construct the auxiliary spheres \(r'_1\), \(\ldots\) \(r'_4\), the envelopes of the planes that cut the given spheres at the angles \(\varphi_1\), \(\ldots\) \(\varphi_4\) respectively. (Construct the auxiliary spheres \(r_1\), \(\ldots\) \(r_4\), the loci of the points that lie on the tangents of the given spheres at the distances \(\sqrt{t_1}\), \(\ldots\) \(\sqrt{t_4}\) respectively from the points of contact.) Through the center of the orthogonal sphere \(R\) of the spheres \(r_1\), \(\ldots\) \(r_4\) draw a right cone whose generators form the angle \(T'\) with the plane of similitude \(T'\) of the spheres \(r'_1\), \(\ldots\) \(r'_4\). Then the two spheres \(r\) and \(r'\) that touch this cone and pass through the curve of intersection of the plane \(T'\) with the sphere \(R\) are the ones required.

The two spheres concentric with them whose radii are \(r\) and \(-r'\), and which thus cut the given spheres at supplementary angles, we call \emph{conjugate cutting spheres}. For these one proves, as in I. \Go{en-F07-s5}{§ 5}, the theorems:

\emph{The orthogonal sphere of four spheres passes through the curve of intersection of any two conjugate cutting spheres and bisects the angles formed by them.}

\emph{The radical center of four spheres is the internal center of similitude of any two conjugate cutting spheres.}

Furthermore, we have the theorems:

\emph{All spheres that cut four given spheres at equal angles pass through the curve of intersection of the orthogonal sphere of these with their plane of similitude.}

\emph{All spheres that cut three given spheres at equal angles have the axis of similitude of these as their radical axis.}

\NFolio{F07}{234}\emph{All spheres that cut two given spheres at equal angles have the center of similitude of these as their radical center.}

\emph{All spheres that have tangents of equal length in common with four given spheres touch the cone, passing through the radical center of these, whose tangent planes have the same plane of similitude as the given spheres.}

\emph{All spheres that have tangents of equal length in common with three given spheres have the radical axis of these as their axis of similitude.}

\emph{All spheres that have tangents of equal length in common with two given spheres have the radical plane of these as their plane of similitude.}

Finally, it follows from this:

\emph{The two tangent spheres of four given spheres pass through the curve of intersection of the orthogonal sphere of these with their plane of similitude, and touch the planes passing through the radical center that have the plane of similitude in common with the four given spheres.}

In the way indicated at the end of \Go{en-F07-s5}{§ 5}, I., this theorem yields \emph{Gergonne}'s solution of the tangency problem of \emph{Apollonius}.

\Head{\SecMark{F07-h626}{§ 6}§ 6.}
For one system of six spheres and a second of five, multiplying the determinants
\[\begin{vmatrix} 0 & x_1 & y_1 & z_1 & 1 & \tfrac{1}{2}(r_1^2-x_1^2-y_1^2-z_1^2) \\ 0 & x_2 & y_2 & z_2 & 1 & \tfrac{1}{2}(r_2^2-x_2^2-y_2^2-z_2^2) \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & x_6 & y_6 & z_6 & 1 & \tfrac{1}{2}(r_6^2-x_6^2-y_6^2-z_6^2) \end{vmatrix} \begin{vmatrix} 0 & 0 & 0 & 0 & 1 & 0 \\ 0 & x'_1 & y'_1 & z'_1 & \tfrac{1}{2}(r'^2_1-x'^2_1-y'^2_1-z'^2_1) & 1 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & x'_5 & y'_5 & z'_5 & \tfrac{1}{2}(r'^2_5-x'^2_5-y'^2_5-z'^2_5) & 1\end{vmatrix}\]
gives the relation
\[\begin{vmatrix} 1 & r_{11} & \ldots & r_{15} \\ 1 & r_{21} & \ldots & r_{25} \\ \dots & \dots & \dots & \dots \\ 1 & r_{61} & \ldots & r_{65} \end{vmatrix} = 0. \tag{55.}\]
For one system of five spheres and a second of four, multiplying the determinants\NFolio{F07}{235}
\[\begin{vmatrix} x_1 & y_1 & z_1 & 1 & \tfrac{1}{2}(r_1^2-x_1^2-y_1^2-z_1^2) \\ x_2 & y_2 & z_2 & 1 & \tfrac{1}{2}(r_2^2-x_2^2-y_2^2-z_2^2) \\ \dots & \dots & \dots & \dots & \dots \\ x_5 & y_5 & z_5 & 1 & \tfrac{1}{2}(r_5^2-x_5^2-y_5^2-z_5^2) \end{vmatrix} \begin{vmatrix} 0 & 0 & 0 & 1 & 0 \\ x'_1 & y'_1 & z'_1 & \tfrac{1}{2}(r'^2_1-x'^2_1-y'^2_1-z'^2_1) & 1 \\ \dots & \dots & \dots & \dots & \dots \\ x'_4 & y'_4 & z'_4 & \tfrac{1}{2}(r'^2_4-x'^2_4-y'^2_4-z'^2_4) & 1\end{vmatrix}\]
yields, along the path indicated in \Go{en-F07-s2}{§ 2}, the equation\FA{q-F07-6-56}
\[\begin{vmatrix} 1 & r_{11} & \ldots & r_{14} \\ 1 & r_{21} & \ldots & r_{24} \\ \dots & \dots & \dots & \dots \\ 1 & r_{51} & \ldots & r_{54} \end{vmatrix} = -36v'r(v_1 r_1 \cos\varphi_1+\cdots+v_5 r_5 \cos\varphi_5), \tag{56.}\]
where, as in \Go{en-F07-s2}{§ 2}, \(\varphi_1\), \(\ldots\) \(\varphi_5\) are the angles at which the spheres \(r_1\), \(\ldots\) \(r_5\) are cut by an arbitrary sphere \(r\). When the radii of the spheres vanish, this relation turns into a formula that Mr. \emph{Bauer} developed in the paper cited above (\Go{en-F07-s2}{§ 2}) (p. 345). If \(r\) is the orthogonal sphere \(R\) of the first four spheres of the first system, then
\[r(v_1 r_1 \cos\varphi_1+\cdots+v_5 r_5 \cos\varphi_5) = v r_5 R \cos(r_5 R).\]
Dividing equation \Go{en-q-F07-6-56}{(56.)} by \(r_5\), we therefore get\FA{q-F07-6-57}
\[\begin{vmatrix} \frac{1}{r'} & r'_1 \cos\varphi'_1 & \ldots & r'_4 \cos\varphi'_4 \\ 1 & r_{11} & \ldots & r_{14} \\ \dots & \dots & \dots & \dots \\ 1 & r_{41} & \ldots & r_{44} \end{vmatrix} = -36vv' R \cos(r' R), \tag{57.}\]
where \(\varphi'_1\), \(\ldots\) \(\varphi'_4\) are the angles at which the spheres of the second system are cut by the sphere \(r'\) \((= r_5)\). If, in particular, \(r'\) is the plane of similitude \(T'\) of the four spheres of the second system, then\FA{q-F07-6-58}
\[\begin{vmatrix} 0 & r'_1 & \ldots & r'_4 \\ 1 & r_{11} & \ldots & r_{14} \\ \dots & \dots & \dots & \dots \\ 1 & r_{41} & \ldots & r_{44} \end{vmatrix} = -36vv' \frac{B}{\cos T'}, \tag{58.}\]
where \(B\) is the distance of the radical center of the spheres of the first system from the plane of similitude of those of the second. Equation \Go{en-q-F07-6-58}{(58.)} has the form
\[\frac{B}{\cos T'} = k_1 r'_1+\cdots+k_4 r'_4,\]
where the quantities \(k_1\), \(\ldots\) \(k_4\) remain unchanged when the radii \(r'_1\), \(\ldots\) \(r'_4\) change their signs. From this remark there follow a number \NFolio{F07}{236}of relations for the eight planes of similitude of four spheres, which I will not go into here.

If in equation \Go{en-q-F07-6-57}{(57.)} the fourth sphere \(r'_4\) of the second system is the orthogonal sphere \(R\) of the spheres of the first system, then there follows from it the formula
\[\begin{vmatrix} 1 & r_{11} & \ldots & r_{13} \\ \dots & \dots & \dots & \dots \\ 1 & r_{41} & \ldots & r_{43} \end{vmatrix} = -12v f' R \cos(f' R), \tag{59.}\]
where \(f'\) is the area of the triangle formed by the centers of the spheres of the second system and \((f' R)\) is the angle that the plane of this triangle makes with the sphere \(R\).

\Head{\SecMark{F07-h629}{§ 7}§ 7.}
For two systems of five spheres, multiplying the two determinants
\[\begin{vmatrix} 0 & 0 & 0 & 0 & 0 & 1 \\ 0 & x_1 & y_1 & z_1 & 1 & \tfrac{1}{2}(r_1^2-x_1^2-y_1^2-z_1^2) \\ \dots & \dots & \dots & \dots & \dots & \dots \end{vmatrix} \begin{vmatrix} 0 & 0 & 0 & 0 & 1 & 0 \\ 0 & x'_1 & y'_1 & z'_1 & \tfrac{1}{2}(r'^2_1-x'^2_1-y'^2_1-z'^2_1) & 1 \\ \dots & \dots & \dots & \dots & \dots & \dots\end{vmatrix}\]
gives the relation (D. p. 364)\FA{q-F07-7-60}
\[\begin{vmatrix} 0 & 1 & \ldots & 1 \\ 1 & r_{11} & \ldots & r_{15} \\ \dots & \dots & \dots & \dots \\ 1 & r_{51} & \ldots & r_{55} \end{vmatrix} = 0. \tag{60.}\]
This is, to be sure, no different from the well-known relation (B. § 16, 13) between the squares of the segments that join five points of space to five others, but it is far more useful for applications of the most varied kinds, because it contains twice five undetermined parameters \(r_1\), \(\ldots\) \(r_5\), \(r'_1\), \(\ldots\) \(r'_5\), to which one can assign finite, vanishing or infinitely large values. When we divide by these, formula \Go{en-q-F07-7-60}{(60.)} takes the form (D. p. 383)\FA{q-F07-7-61}
\[\begin{vmatrix} 0 & \frac{1}{r'_1} & \ldots & \frac{1}{r'_5} \\ \frac{1}{r_1} & \cos\varphi_{11} & \ldots & \cos\varphi_{15} \\ \dots & \dots & \dots & \dots \\ \frac{1}{r_5} & \cos\varphi_{51} & \ldots & \cos\varphi_{55} \end{vmatrix} = 0. \tag{61.}\]
\NFolio{F07}{237}Let \(R_1\), \(\ldots\) \(R_5\) be the orthogonal spheres of the five spheres of the first system, \(V_1\), \(\ldots\) \(V_5\) the volumes of the tetrahedra formed by the centers of the orthogonal spheres, and let
\[R_{\varkappa\lambda} = R_\varkappa R'_\lambda \cos(R_\varkappa R'_\lambda).\]
If we expand relation \Go{en-q-F07-7-60}{(60.)} with the help of formula \Go{en-q-F07-2-15}{(15.)} by the elements in the first row and column, we get the equation\FA{q-F07-7-62}
\[\sum v_\varkappa v'_\lambda R_{\varkappa\lambda} = 0. \tag{62.}\]
Since the spheres \(r_1\), \(\ldots\) \(r_5\) are the orthogonal spheres of the spheres \(R_1\), \(\ldots\) \(R_5\), we also have
\[\sum V_\varkappa V'_\lambda r_{\varkappa\lambda} = 0. \tag{63.}\]
If we divide relation \Go{en-q-F07-7-61}{(61.)} by \(\sum \pm \cos\varphi_{11} \ldots \cos\varphi_{55}\) and expand it with the help of formula \Go{en-q-F07-2-16}{(16.)} by the elements in the first row and column, we find\FA{q-F07-7-64}
\[\sum \frac{\cos(R_\varkappa R'_\lambda)}{\cos(r_\varkappa R_\varkappa) \cos(r'_\lambda R'_\lambda)} \frac{1}{r_\varkappa r'_\lambda} = 0. \tag{64.}\]
Likewise
\[\sum \frac{\cos(r_\varkappa r'_\lambda)}{\cos(r_\varkappa R_\varkappa) \cos(r'_\lambda R'_\lambda)} \frac{1}{R_\varkappa R'_\lambda} = 0. \tag{65.}\]
If the spheres \(r'_\varkappa\) coincide with the spheres \(R_\varkappa\), formulas \Go{en-q-F07-7-62}{(62.)} and \Go{en-q-F07-7-64}{(64.)} take the form
\[\sum v_\varkappa V_\varkappa r_\varkappa R_\varkappa \cos(r_\varkappa R_\varkappa) = 0\tag{66.}\]
and (D. p. 384)
\[\sum \frac{1}{r_\varkappa R_\varkappa \cos(r_\varkappa R_\varkappa)} = 0. \tag{67.}\]
Multiplying the two determinants
\[
\]
gives the relation (D. p. 356)\FA{q-F07-7-68}
\[%
 = -36vv'. \tag{68.}\]
\NFolio{F07}{238}We divide the last row (column) by \(r_4\) \((r'_4)\) and choose for \(r'_4\) \((r_4)\) the plane of centers of the first three spheres of the first (second) system. If \(f(f')\) is the area of the triangle formed by the centers of the spheres of the first (second) system, then
\[\lim \frac{v}{r'_4} = \tfrac{1}{3} f \cos(ff'), \quad \lim \frac{v'}{r_4} = \tfrac{1}{3} f' \cos(ff')\]
and therefore (D. p. 361)\FA{q-F07-7-69}
\[%
 = -4ff' \cos(ff'). \tag{69.}\]
We divide the last row (column) by \(r_3(r'_3)\). Let \(l(l')\) be the line of centers of the spheres \(r_1\) and \(r_2\) (\(r'_1\) and \(r'_2\)). We construct the straight line that cuts \(l\) and \(l'\) at right angles, and about a point of it we describe a sphere, \(r'_3(r_3)\), that passes through the centers of \(r_1\) and \(r_2\) (\(r'_1\) and \(r'_2\)). Then \(\cos(ff') = \cos(ll')\), and when that point moves off to infinity,
\[\lim \frac{f}{r'_3} = \tfrac{1}{2} l, \quad \lim \frac{f'}{r_3} = \tfrac{1}{2} l'\]
and therefore\FA{q-F07-7-70}
\[%
 = -ll' \cos(ll'). \tag{70.}\]

\Head{\SecMark{F07-h631}{§ 8}§ 8.}
If four spheres \(r_1\), \(\ldots\) \(r_4\) are cut by a fifth, \(r\), at the angles \(\varphi_1\), \(\ldots\) \(\varphi_4\), and four other spheres \(r'_1\), \(\ldots\) \(r'_4\) by a fifth, \(r'\), at the angles \(\varphi'_1\), \(\ldots\) \(\varphi'_4\), then by formula \Go{en-q-F07-7-60}{(60.)}
\[%
 = 0.\]
We expand this determinant with the help of formulas \Go{en-q-F07-2-15}{(15.)}, \Go{en-q-F07-6-57}{(57.)}, \Go{en-q-F07-7-68}{(68.)} \NFolio{F07}{239}and \Go{en-q-F07-7-69}{(69.)} by the elements in the first row and column. Let the faces of the tetrahedron \(v = (1234)\) formed by the centers 1, 2, 3, 4 of the spheres \(r_1\), \(\ldots\) \(r_4\) be
\[a_1 = (432), \quad a_2 = (413), \quad a_3 = (421), \quad a_4 = (123), \tag{71.}\]
and the corresponding altitudes \(h_1\), \(\ldots\) \(h_4\). In the second system let the analogous quantities be denoted by primes. Further, let \((a_\varkappa a'_\lambda)\) be the angle between the positive normals of the planes \(a_\varkappa\) and \(a'_\lambda\), and
\[a_{\varkappa\lambda} = \frac{a_\varkappa a'_\lambda \cos(a_\varkappa a'_\lambda)}{9vv'} = \frac{\cos(h_\varkappa h'_\lambda)}{h_\varkappa h'_\lambda}. \tag{72.}\]
The path indicated then leads to the formula
\[\left\{ \begin{gathered} \sum a_{\varkappa\lambda} r_\varkappa \cos\varphi_\varkappa r'_\lambda \cos\varphi'_\lambda \\ = \frac{1}{r r'}(r r' \cos(r r')+R R' \cos(R R')-r R' \cos(r R')-R r' \cos(R r'))\end{gathered} \right. \tag{73.}\]
or
\[\sum a_{\varkappa\lambda} r_\varkappa \cos\varphi_\varkappa r'_\lambda \cos\varphi'_\lambda = -R R' \begin{vmatrix} 0 & \frac{1}{r'} & \frac{1}{R'} \\ \frac{1}{r} & \cos(r r') & \cos(r R') \\ \frac{1}{R} & \cos(R r') & \cos(R R')\end{vmatrix} \tag{74.}\]
or finally, with the help of equation \Go{en-q-F07-7-70}{(70.)},
\[\sum a_{\varkappa\lambda} r_\varkappa \cos\varphi_\varkappa r'_\lambda \cos\varphi'_\lambda = \frac{ll' \cos(ll')}{r r'}, \tag{75.}\]
where \(l\) denotes the line of centers of the spheres \(r\) and \(R\), and \(l'\) that of the spheres \(r'\) and \(R'\).

If, in particular, the spheres \(r\) and \(r'\) are the planes of similitude \(T\) and \(T'\) of the two systems of four spheres, then\FA{q-F07-8-76}
\[\sum a_{\varkappa\lambda} r_\varkappa r'_\lambda = \frac{\cos C}{\cos T \cos T'}, \tag{76.}\]
where \(C\) is the angle formed by the planes of similitude.

\Head{\SecMark{F07-h634}{§ 9}§ 9.}
If in formula \Go{en-q-F07-7-60}{(60.)} the two systems coincide, we get, for calculating the radius \(r\) of a sphere that cuts four given spheres \(r_1\), \(\ldots\) \(r_4\) at given angles \(\varphi_1\), \(\ldots\) \(\varphi_4\), the quadratic \NFolio{F07}{240}equation\FA{q-F07-9-77}
\[\begin{vmatrix} 1 & \frac{1}{r} & r_1 \cos\varphi_1 & \ldots & r_4 \cos\varphi_4 \\ \frac{1}{r} & 0 & 1 & \ldots & 1 \\ r_1 \cos\varphi_1 & 1 & r_{11} & \ldots & r_{14} \\ \dots & \dots & \dots & \dots & \dots \\ r_4 \cos\varphi_4 & 1 & r_{41} & \ldots & r_{44} \end{vmatrix} = 0. \tag{77.}\]
In this equation the coefficient of \(\frac{1}{r^2}\) is, by formula \Go{en-q-F07-2-15}{(15.)}, equal to \(36v^2 R^2\). The constant term, expanded by formulas \Go{en-q-F07-7-68}{(68.)} and \Go{en-q-F07-7-69}{(69.)}, is
\[36v^2\left(\sum a_{\varkappa\lambda} r_\varkappa \cos\varphi_\varkappa r_\lambda \cos\varphi_\lambda-1\right).\]
If we construct four auxiliary spheres, concentric with the spheres \(r_\varkappa\), whose radii are \(r'_\varkappa = r_\varkappa \cos\varphi_\varkappa\), then by formula \Go{en-q-F07-8-76}{(76.)} this expression is, up to the factor \(36v^2\),
\[\sum a_{\varkappa\lambda} r'_\varkappa r'_\lambda-1 = \frac{1}{\cos^2 T'}-1 = \tan^2 T',\]
if \(T'\) is the plane of similitude of the auxiliary spheres. Finally, the coefficient of \(-\frac{2}{r}\) is equal to
\[\begin{vmatrix} 0 & r'_1 & \ldots & r'_4 \\ 1 & r_{11} & \ldots & r_{14} \\ \dots & \dots & \dots & \dots \\ 1 & r_{41} & \ldots & r_{44} \end{vmatrix}.\]
If in this determinant we multiply the elements of the first column by \(\tfrac{1}{2}(r_\lambda^2-r'^2_\lambda)\) and subtract them from those of the \((\lambda+1)\)\textsuperscript{th} column, the \((\varkappa+1)\)\textsuperscript{th} element of the latter becomes
\[r_{\varkappa\lambda}-\tfrac{1}{2}(r_\lambda^2-r'^2_\lambda) = \tfrac{1}{2}(r_\varkappa^2+r_\lambda^2-d_{\varkappa\lambda})-\tfrac{1}{2}(r_\lambda^2-r'^2_\lambda) = r_\varkappa r'_\lambda \cos(r_\varkappa r'_\lambda).\]
Hence, by formula \Go{en-q-F07-6-58}{(58.)}, the determinant has the value
\[-36v^2 \frac{B}{\cos T'},\]
where \(B\) is the distance of the center of \(R\) from the plane \(T'\). The quadratic equation \Go{en-q-F07-9-77}{(77.)} therefore takes the form \Go{en-q-F07-2-22s}{(22*.)}
\[R^2 \frac{1}{r^2}+\frac{2B}{\cos T'} \frac{1}{r}+\tan^2 T' = 0. \tag{78.}\]
We denote its roots by \(r\) and \(-r'\), so that \(r\) and \(r'\) are \NFolio{F07}{241}the radii of two conjugate cutting spheres. Then
\[\frac{1}{r}-\frac{1}{r'} = -\frac{2B}{R^2 \cos T'}\tag{79.}\]
and
\[\frac{1}{r r'} = -\frac{\tan^2 T'}{R^2}. \tag{80.}\]
From the determinant form of these coefficients it is clear that\FA{q-F07-9-81}
\[\frac{1}{r}-\frac{1}{r'} = k_1 r_1+\cdots+k_4 r_4\tag{81.}\]
and\FA{q-F07-9-82}
\[\frac{1}{r r'} = \sum k_{\varkappa\lambda} r_\varkappa r_\lambda+\frac{1}{R^2},\tag{82.}\]
where the quantities \(k_\varkappa\) and \(k_{\varkappa\lambda}\) remain unchanged when the radii \(r_1\), \(\ldots\) \(r_4\) change their signs. From this remark there follow five relations between the radii of the 16 spheres that cut four given spheres at given angles, and in particular of those that touch four given spheres (where the radii of the given spheres are not, as has always been assumed so far, given exactly, down to the sign). One of these relations, the one that follows from formula \Go{en-q-F07-9-82}{(82.)}, is contained in the theorem:

\emph{The sum of the reciprocal products of the radii of two conjugate tangent spheres that touch an even number of the given spheres positively is equal to the sum of the reciprocal products of the radii of two conjugate tangent spheres that touch an odd number of the given spheres positively.}

Being told of this theorem prompted Mr. \emph{Schubert} to look for the other four relations as well, those that follow from formula \Go{en-q-F07-9-81}{(81.)}. (Zeitschrift für Math. und Phys. 1869, p. 506). Brought to the simplest form, they can be summed up in the theorem:

\emph{The sum of the reciprocal radii of four tangent spheres, no two of which are conjugate, and which together touch each of the given spheres twice positively and twice negatively, is equal to the sum of the reciprocal radii of the four conjugate tangent spheres.}

\Head{\SecMark{F07-h639}{§ 10}§ 10.}
From the discussion in \Go{en-F07-s1}{§ 1} and formulas \Go{en-q-F07-7-60}{(60.)} and \Go{en-q-F07-7-61}{(61.)} there follows the general theorem:

\emph{If two systems of five elements, points, planes or spheres,} \NFolio{F07}{242}\emph{are given, and if \(b_{\varkappa\lambda}\) denotes, when the \(\varkappa\)\textsuperscript{th} element of the first system and the \(\lambda\)\textsuperscript{th} of the second are points, the square of their distance; when they are a point and a plane, the perpendicular distance; when a point and a sphere, the power; when two planes, the negative half cosine of their angle; when a sphere and a plane, the cosine of their angle multiplied by the radius; when two spheres, the negative double cosine multiplied by the radii; if, further, \(b_{00} = 0\) and \(b_{\varkappa 0}(b_{0\varkappa})\) is equal to 0 or 1 according as the \(\varkappa\)\textsuperscript{th} element of the first (second) system is a plane or not, then}\FA{q-F07-10-83}
\[\sum \pm b_{00} b_{11} \ldots b_{55} = 0. \tag{83.}\]
If, for example, \(t_1\), \(\ldots\) \(t_4\) are the powers of a point with respect to four spheres, and \(t'_1\), \(\ldots\) \(t'_4\) those of another point with respect to four other spheres, then for calculating the squared distance \(d\) of these two points from each other we have the equation
\[\begin{vmatrix} 0 & -2 & 1 & \ldots & 1 \\ -2 & -2d & t'_1 & \ldots & t'_4 \\ 1 & t_1 & r_{11} & \ldots & r_{14} \\ \dots & \dots & \dots & \dots & \dots \\ 1 & t_4 & r_{41} & \ldots & r_{44} \end{vmatrix} = 0. \tag{84.}\]

When, of the two systems of five elements, one contains only points and the other only points and planes, the theorem above can be extended, by introducing a peculiar way of measuring, as follows:

\emph{If a system of five points and a second system of five points or planes are given, and if \(b_{\varkappa\lambda}\) is, when the \(\lambda\)\textsuperscript{th} element of the second system is a point, the square of its distance from the \(\varkappa\)\textsuperscript{th} point of the first system, divided by the square of that semidiameter of a fixed ellipsoid which is parallel to the line joining them, but when it is a plane, its distance from that point, divided by the distance of the parallel tangent plane from the center of the ellipsoid; if, further, \(b_{00} = 0\), \(b_{\varkappa 0} = 1\) and \(b_{0\varkappa} = 0\) or 1 according as the \(\varkappa\)\textsuperscript{th} element of the second system is a plane or not, then}
\[\sum \pm b_{00} b_{11} \ldots b_{55} = 0. \tag{85.}\]

A special case that is not contained in this general theorem is the following: If four points and a plane are given, and if \(\partial_{\varkappa\lambda}\) is the square of the distance of the \(\varkappa\)\textsuperscript{th} point from the \(\lambda\)\textsuperscript{th}, divided by the square \NFolio{F07}{243}of that semidiameter of a fixed ellipsoid which is parallel to the line joining them, and \(\pi_\varkappa\) the distance of the \(\varkappa\)\textsuperscript{th} point from the plane, divided by the distance of the center of that ellipsoid from the parallel tangent plane, then
\[\begin{vmatrix} -\tfrac{1}{2} & 0 & \pi_1 & \ldots & \pi_4 \\ 0 & 0 & 1 & \ldots & 1 \\ \pi_1 & 1 & \partial_{11} & \ldots & \partial_{14} \\ \dots & \dots & \dots & \dots & \dots \\ \pi_4 & 1 & \partial_{41} & \ldots & \partial_{44} \end{vmatrix} = 0. \tag{86.}\]

When each of the two systems of five points or planes contains a point, the determinant of order six in relation \Go{en-q-F07-10-83}{(83.)} can be transformed into a determinant of order four. For if, in two systems of four planes, \(c_{\varkappa\lambda}\) is the cosine of the angle between the \(\varkappa\)\textsuperscript{th} plane of the first system and the \(\lambda\)\textsuperscript{th} plane of the second, then\FA{q-F07-10-7}
\[\sum \pm c_{11} \ldots c_{44} = 0, \tag{7.}\]
an equation that comes out of relation \Go{en-q-F07-10-83}{(83.)} if in both systems we choose planes for the first four elements, but a sphere for the fifth. To the first system of four planes we now add a point \(P\), and to the second a point \(P'\). Then the \(\varkappa\)\textsuperscript{th} plane of the first system can be replaced by a point \(P_\varkappa\) such that the line joining it to \(P\) is perpendicular to the plane. For if \(PP_\varkappa = r_\varkappa\), and we multiply the \(\varkappa\)\textsuperscript{th} row of the determinant \Go{en-q-F07-10-7}{(7.)} by \(r_\varkappa\), the \(\lambda\)\textsuperscript{th} element of this row becomes \(r_\varkappa c_{\varkappa\lambda}\), or equal to the difference of the distances of the points \(P_\varkappa\) and \(P\) from the \(\lambda\)\textsuperscript{th} plane of the second system. This plane too can be replaced by a point \(P'_\lambda\) such that the line joining it to \(P'\) is perpendicular to the plane. If we multiply the \(\lambda\)\textsuperscript{th} column of the determinant \Go{en-q-F07-10-7}{(7.)} by \(r'_\lambda = P'P'_\lambda\), the \(\lambda\)\textsuperscript{th} element of the \(\varkappa\)\textsuperscript{th} row becomes \(r_\varkappa r'_\lambda c_{\varkappa\lambda}\). We thus have the theorem:

\emph{If two systems of four elements, points or planes, are given, to which the points \(P\) and \(P'\) are added as fifth elements, and if \(c_{\varkappa\lambda}\) is, when the \(\varkappa\)\textsuperscript{th} element of the first system and the \(\lambda\)\textsuperscript{th} of the second are planes, the cosine of their angle; when they are points \(P_\varkappa\) and \(P'_\lambda\), the product of the segments \(PP_\varkappa\) and \(P'P'_\lambda\) and the cosine of their angle; when one is a point \(P_\varkappa(P'_\lambda)\) and the other a plane, the difference of the distances of the points \(P_\varkappa\) and \(P\) (\(P'_\lambda\) and \(P'\)) from that plane, then}\FA{q-F07-10-87}
\[\sum \pm c_{11} \ldots c_{44} = 0. \tag{87.}\]

\NFolio{F07}{244}\Head{\SecMark{F07-s11}{§ 11}§ 11.}
We mention a few more special cases of the general theorems we have developed. If \(d_1\), \(\ldots\) \(d_4\) are the squares of the distances of a point from the vertices of a tetrahedron \(v\), and \(d'_1\), \(\ldots\) \(d'_4\) the squares of the distances of another point from the vertices of another tetrahedron \(v'\), then for calculating the squared distance \(d\) of these two points from each other we get the equation
\[
. \tag{88.}\]

If \(d_1\), \(\ldots\) \(d_4\) are the squares of the distances of a point from the vertices of the first tetrahedron and \(p'_1\), \(\ldots\) \(p'_4\) the distances of a plane from the vertices of the second, and if \(p\) is the distance of the point from the plane, then
\[%
. \tag{89.}\]

If \(p_1\), \(\ldots\) \(p_4\) are the distances of a plane from the vertices of the first tetrahedron and \(p'_1\), \(\ldots\) \(p'_4\) those of another plane from the vertices of the second, then for calculating the angle \(\varphi\) between these two planes we have the equation
\[%
. \tag{90.}\]
For geometric reasons it is clear that this relation can depend only on the differences of the distances. If we set
\[p_\varkappa-p_4 = q_\varkappa \quad \text{and} \quad p'_\varkappa-p'_4 = q'_\varkappa\]
denote the edges (41), (42), (43) of the first (second) \NFolio{F07}{245}tetrahedron by \(r_1\), \(r_2\), \(r_3\) (\(r'_1\), \(r'_2\), \(r'_3\)), and set
\[c_{\varkappa\lambda} = r_\varkappa r'_\lambda \cos(r_\varkappa r'_\lambda),\]
then the relations just established can be transformed into
\[%
. \tag{91.}\]

With the help of the notation introduced in \Go{en-F07-s8}{§ 8}, these determinants can be expanded by the elements in the first row and column, and we get
\[\cos\varphi = \sideset{}{_1^4}\sum\limits_{\varkappa,\lambda} a_{\varkappa\lambda} p_\varkappa p'_\lambda \quad \text{and} \quad \cos\varphi = \sideset{}{_1^3}\sum\limits_{\varkappa,\lambda} a_{\varkappa\lambda} q_\varkappa q'_\lambda. \tag{92.}\]
(Cf. formula \Go{en-q-F07-8-76}{(76.)}.) The second relation can be derived from the first by means of the equation (B. § 17, 2)
\[a_{\varkappa 1}+a_{\varkappa 2}+a_{\varkappa 3}+a_{\varkappa 4} = 0.\]
With its help the first can also be brought to the form\Rem{2}
\[\cos\varphi = -\sum a_{\varkappa\lambda}(p_\varkappa-p_\lambda)(p'_\varkappa-p'_\lambda) \qquad (\varkappa < \lambda). \tag{93.}\]
If, in a rectangular coordinate system, \(x_\varkappa\), \(y_\varkappa\), \(z_\varkappa\) (\(x'_\varkappa\), \(y'_\varkappa\), \(z'_\varkappa\)) are the coordinates of the \(\varkappa\)\textsuperscript{th} vertex of the first (second) tetrahedron, and we let the two planes coincide with the three coordinate planes one after the other, we get three equations, the first of which is
\[\sum a_{\varkappa\lambda}(x_\varkappa-x_\lambda)(x'_\varkappa-x'_\lambda) = -1.\]
If, therefore, \(b_{\varkappa\lambda}\) is the product of the two edges that join the \(\varkappa\)\textsuperscript{th} vertices to the \(\lambda\)\textsuperscript{th} in the two tetrahedra, multiplied by the cosine of the angle they form, then adding these three equations gives
\[\sum a_{\varkappa\lambda} b_{\varkappa\lambda} = -3 \qquad (\varkappa < \lambda). \tag{94.}\]

If \(d_{23}\), \(d_{31}\) and \(d_{12}\) are the squares of the sides of a triangle, \(p_1\), \(p_2\), \(p_3\) the distances of one plane from the three vertices and \(p'_1\), \(p'_2\), \(p'_3\) those of another, then for calculating the angle \(\varphi\) of the two planes we have \NFolio{F07}{246}the equation
\[\begin{vmatrix} -\tfrac{1}{2} & -\tfrac{1}{2} \cos\varphi & 0 & p_1 & p_2 & p_3 \\ -\tfrac{1}{2} \cos\varphi & -\tfrac{1}{2} & 0 & p'_1 & p'_2 & p'_3 \\ 0 & 0 & 0 & 1 & 1 & 1 \\ p_1 & p'_1 & 1 & 0 & d_{12} & d_{13} \\ p_2 & p'_2 & 1 & d_{21} & 0 & d_{23} \\ p_3 & p'_3 & 1 & d_{31} & d_{32} & 0 \end{vmatrix} = 0. \tag{95.}\]
This relation too contains only the differences of the distances. If \(q_\varkappa = p_\varkappa-p_3\) and \(q'_\varkappa = p'_\varkappa-p'_3\), then
\[\begin{vmatrix} 1 & \cos\varphi & q_1 & q_2 \\ \cos\varphi & 1 & q'_1 & q'_2 \\ q_1 & q'_1 & c_{11} & c_{12} \\ q_2 & q'_2 & c_{21} & c_{22} \end{vmatrix} = 0, \tag{96.}\]
where we have set \(c_{11} = d_{13}\), \(c_{22} = d_{23}\) and, when the sides of the triangle are denoted by \(a_1 = \sqrt{d_{23}}\), \(a_2 = \sqrt{d_{31}}\), \(a_3 = \sqrt{d_{12}}\), \(c_{12} = -a_2 a_1 \cos(a_2 a_1)\). Further, let
\[a_{\varkappa\lambda} = a_\varkappa a_\lambda \cos(a_\varkappa a_\lambda),\]
where \((a_\varkappa a_\lambda)\) denotes the angle between the positive directions of the sides \(a_\varkappa\) and \(a_\lambda\) (and so the exterior angle of the triangle). Expanding these determinants then gives
\[\left\{ \begin{aligned} & \quad \sum a_{\varkappa\lambda}(q_\varkappa q_\lambda-2q_\varkappa q'_\lambda \cos\varphi+q'_\varkappa q'_\lambda) = 4f^2 \sin^2\varphi+(q_1 q'_2-q'_1 q_2)^2 \\ & \text{and} \\ & \quad \sum a_{\varkappa\lambda}(p_\varkappa p_\lambda-2p_\varkappa p'_\lambda \cos\varphi+p'_\varkappa p'_\lambda) = 4f^2 \sin^2\varphi+P^2, \end{aligned} \right. \tag{97.}\]
where for brevity we have set
\[P = \begin{vmatrix} 1 & p_1 & p'_1 \\ 1 & p_2 & p'_2 \\ 1 & p_3 & p'_3\end{vmatrix}.\]

Let us consider, finally, three planes and two points. Let \(\varphi_{\varkappa\lambda}\) be the angle between the \(\varkappa\)\textsuperscript{th} and the \(\lambda\)\textsuperscript{th} plane, \(p_\varkappa\) \((p'_\varkappa)\) the distance of the first (second) point from the \(\varkappa\)\textsuperscript{th} plane, and \(d\) the square of the distance between the two \NFolio{F07}{247}points. Then
\[\begin{vmatrix} 0 & -\tfrac{1}{2}d & 1 & p_1 & p_2 & p_3 \\ -\tfrac{1}{2}d & 0 & 1 & p'_1 & p'_2 & p'_3 \\ 1 & 1 & 0 & 0 & 0 & 0 \\ p_1 & p'_1 & 0 & 1 & \cos\varphi_{12} & \cos\varphi_{13} \\ p_2 & p'_2 & 0 & \cos\varphi_{21} & 1 & \cos\varphi_{23} \\ p_3 & p'_3 & 0 & \cos\varphi_{31} & \cos\varphi_{32} & 1 \end{vmatrix} = 0. \tag{98.}\]
If we set \(q_\varkappa = p_\varkappa-p'_\varkappa\), this equation can be brought to the form
\[\begin{vmatrix} d & q_1 & q_2 & q_3 \\ q_1 & 1 & \cos\varphi_{12} & \cos\varphi_{13} \\ q_2 & \cos\varphi_{21} & 1 & \cos\varphi_{23} \\ q_3 & \cos\varphi_{31} & \cos\varphi_{32} & 1 \end{vmatrix} = 0.\tag{99.}\]
Let \(m\) be the sine of the solid angle formed by the normals of the three planes, \(r_1\), \(r_2\), \(r_3\) the directions of their lines of intersection, \(\alpha_1 = \sin\varphi_{23}\), \(\alpha_2 = \sin\varphi_{31}\), \(\alpha_3 = \sin\varphi_{12}\) and
\[\alpha_{\varkappa\lambda} = \frac{\alpha_\varkappa \alpha_\lambda \cos(r_\varkappa r_\lambda)}{m^2},\]
then expanding this determinant gives the equation
\[\sum \alpha_{\varkappa\lambda} q_\varkappa q_\lambda = d. \tag{100.}\]

Berlin, May 1874.

\UnitStart{F08}{1}{1875b. Algebraically Integrable Differential Equations}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 80 (1875), pp.~183–193}
\NFolio{F08}{183}\ChapTitle{On Algebraically Integrable Linear Differential Equations}
\Center{(By Mr. \emph{G. Frobenius}.)}
\ShortRule
\Head{\SecMark{F08-s1}{§ 1}§ 1.}
A homogeneous linear differential equation with single-valued coefficients whose integrals are all algebraic functions of the variable belongs to the more general class of linear differential equations, first investigated by Mr. \emph{Fuchs} (this Journal vol. 66, p. 146), that have only a finite number of singular points and remain finite at each of them when they are multiplied by a finite power of the change of the argument (that is, when the point \(a\) is finite, of \(x-a\), but when it lies at infinity, of \(\left.\frac{1}{x}\right)\). It therefore has the form
\[P = p_0 p^\lambda y^{(\lambda)}+p_1 p^{\lambda-1} y^{(\lambda-1)}+\cdots+p_\lambda y = 0,\]
where \(p\) is a polynomial of degree \(\mu\) without a square divisor that vanishes for the singular values, and \(p_\varkappa\) is a polynomial of degree at most \(\varkappa(\mu-1)\).

If one branch \(y_1\) of an algebraic function satisfies a linear differential equation with single-valued coefficients, then all the other branches of this function must satisfy it too, that is, all roots of the irreducible equation that has \(y_1\) as one of its roots and whose coefficients are rational functions of \(x\). Hence, if all integrals of such a differential equation of order \(\lambda\) are algebraic, it must be possible to give an algebraic equation of degree \(\nu(\geq \lambda)\) in \(y\), without a square divisor, whose coefficients are rational functions of \(x\), and of whose roots \(\lambda\) form a complete system of mutually independent integrals, while the other \(\nu-\lambda\) can be expressed linearly with constant coefficients in terms of those \(\lambda\) roots. If \(y_1\), \(y_2\), \(\ldots\) \(y_\nu\) are the roots of that equation, the constants \(c_1\), \(c_2\), \(\ldots\) \(c_\nu\) can be chosen in infinitely many ways so that the \(1 \ldotp 2 \ldots \nu\) values that the function \(y = c_1 y_1+c_2 y_2+\cdots+c_\nu y_\nu\) takes when the \(\nu\) roots are interchanged with one another in all \NFolio{F08}{184}possible ways are all different from one another. But then, by a well-known theorem of \emph{Abel} and \emph{Galois}, \(y_1\), \(y_2\), \(\ldots\) \(y_\nu\), and with them their linear combinations, can be represented as rational functions of \(y\) and \(x\). We thus arrive at the result:

\emph{If all integrals of a homogeneous linear differential equation with single-valued coefficients are algebraic functions, then it has an integral in terms of which all the others can be expressed rationally.}

This theorem prompts the question to what extent its converse is correct, or, put more precisely, the problem of finding all functions \(y\) that satisfy a differential equation of the form \(P = 0\) whose integrals are \emph{not} all algebraic functions, but can nevertheless all be expressed rationally in terms of \(y\). Solving this problem must lead us to a characteristic property of the algebraically integrable linear differential equations.

\Head{\SecMark{F08-s2}{§ 2}§ 2.}
Lemma: \emph{If all branches of a \emph{transcendental} analytic function can be expressed rationally in terms of one of them, then they can all be expressed linearly in terms of that one.}

Proof: If \(y\) is an element of a transcendental analytic function of \(x\), then every algebraic equation between \(x\) and \(y\) must be an identity, and so must remain valid when \(y\) is understood to be a variable independent of \(x\). Now if \(y\) goes over into \(z\) on a closed line \(A\) that passes through no singular point, then \(z\), if it is an element of the analytic function under consideration different from \(y\), must by assumption be a rational function of \(y\),
\[z = f(y),\]
whose coefficients are rational functions of \(x\). If \(y\) goes over into \(u\) on the path \(A\) traversed in the opposite direction, which we denote by \(A^{-1}\), then \(u = g(y)\) is also a rational function of \(y\) and \(x\). On the path \(A\), \(u\) then takes the value \(y\). But on the path \(A\), on which \(y\) changes into \(z\), \(u = g(y)\) takes the value \(g(z)\). Hence we must have
\[y = g(z).\]
From the two relations we have found there follows \NFolio{F08}{185}the algebraic equation
\[y = g(f(y))\]
between \(x\) and \(y\), which by hypothesis must hold identically. Consequently, even when \(y\) and \(z\) are two variables independent of \(x\), the equation \(z = f(y)\) must be solved by the equation \(y = g(z)\). But of two quantities that vary without restriction, each can be a rational function of the other only if each is a linear function of the other. Hence all branches of the transcendental function under investigation can be expressed linearly in terms of \(y\).

\Head{\SecMark{F08-s3}{§ 3}§ 3.}
If the integrals of the linear differential equation \(P = 0\) are not all algebraic functions, but can all be expressed rationally in terms of the integral \(y\), then \(y\) cannot be an algebraic function. Nor may it be a single-valued function. For a single-valued function that has only a finite number of singular points, and remains finite at each of them when it is multiplied by a finite power of the change of the variable, is a rational function. But \(y\) is not an algebraic function, and so not a rational one either. Now since all branches of the many-valued transcendental function determined by the element \(y\) also satisfy the differential equation \(P = 0\), it must be possible to express them all rationally in terms of \(y\), and consequently, by the lemma just proved, they must be integral or fractional linear functions of \(y\).

On a closed path \(A\) let \(y\) change into an expression of the form \(y_1 = ky+r\), in which \(k\) and \(r\) are rational functions of \(x\). Then when \(x\) runs through the stretch \(A\) twice in succession, that is, on a path that we will denote by \(A^2\), \(y\) goes over into \(y_2 = k(ky+r)+r = k^2 y+(k+1)r\), on the path \(A^3\) into \(y_3 = k^3 y+(k^2+k+1)r\), and so on. Since these functions cannot all be independent of one another, there is a linear equation with constant coefficients \(cy+c_1 y_1+\cdots+c_\nu y_\nu = 0\) between a certain number of them, which, as an algebraic equation between \(x\) and \(y\), must be an identity. In it, therefore, the coefficient of \(y\) must be \(c+c_1 k+c_2 k^2+\cdots+c_\nu k^\nu = 0\). Hence \(k\), as a root of an algebraic equation with constant coefficients, is a constant quantity. It is different from zero, \NFolio{F08}{186}since otherwise the rational function \(y_1 = r\) would go over on the path \(A^{-1}\) into the transcendental function \(y\). So if \(y\) goes over on a closed path into an integral linear function \(ky+r\), then \(k\) is a nonzero constant. We investigate first the case where all branches of the function \(y\) have this form, and then the one where some branches are fractional linear functions of \(y\).

\Head{\SecMark{F08-s4}{§ 4}§ 4.}
If \(y\) and \(ky+r\) are two integrals of the differential equation \(P = 0\), then \(r\) must satisfy it too. Now when \(x\), starting from a definite initial point, runs through one closed path after another, both the constant \(k\) and the rational function \(r\) in the expressions \(ky+r\) into which \(y\) goes over take one value after another. But since the functions \(r\) all satisfy the differential equation \(P = 0\), it must be possible to express them linearly in terms of a certain number of them, \(r_1\), \(r_2\), \(\ldots\) \(r_\nu\), that are independent of one another. The various branches of the function \(y\) therefore all have the form
\[ky+k_1 r_1+k_2 r_2+\cdots+k_\nu r_\nu\]
and consequently those of the function
\[t = \begin{vmatrix} y^{(\nu)} & y^{(\nu-1)} & \ldots & y \\ r_1^{(\nu)} & r_1^{(\nu-1)} & \ldots & r_1 \\ r_2^{(\nu)} & r_2^{(\nu-1)} & \ldots & r_2 \\ \dots & \dots & \dots & \dots \\ r_\nu^{(\nu)} & r_\nu^{(\nu-1)} & \ldots & r_\nu \end{vmatrix} : \begin{vmatrix} r_1^{(\nu-1)} & \ldots & r_1 \\ r_2^{(\nu-1)} & \ldots & r_2 \\ \dots & \dots & \dots \\ r_\nu^{(\nu-1)} & \ldots & r_\nu \end{vmatrix} = y^{(\nu)}+q_1 y^{(\nu-1)}+\cdots+q_\nu y\]
all have the form \(kt\). Since \(r_1\), \(r_2\), \(\ldots\) \(r_\nu\) are independent of one another, this function is not identically infinite, and since \(y\), \(r_1\), \(r_2\), \(\ldots\) \(r_\nu\) are also independent of one another, it is not identically zero. Accordingly \(\frac{d\log t}{dx}\) is a function defined and single-valued everywhere, and consequently, because it remains finite at every point when it is multiplied by a finite power of the change of the variable, a rational function of \(x\). Because \(t\) likewise has the property just mentioned, this rational function must have the form
\[\frac{\alpha_1}{x-a_1}+\frac{\alpha_2}{x-a_2}+\cdots+\frac{\alpha_\mu}{x-a_\mu}.\]
Hence
\[t = \alpha(x-a_1)^{\alpha_1}(x-a_2)^{\alpha_2} \ldots (x-a_\mu)^{\alpha_\mu}.\]

\NFolio{F08}{187}Now \(y\) satisfies the complete linear differential equation
\[y^{(\nu)}+q_1 y^{(\nu-1)}+\cdots+q_\nu y = t,\]
and the functions \(r_1\), \(r_2\), \(\ldots\) \(r_\nu\) form a complete system of mutually independent integrals of the reduced differential equation
\[y^{(\nu)}+q_1 y^{(\nu-1)}+\cdots+q_\nu y = 0.\]

If, therefore, \(s_1\), \(s_2\), \(\ldots\) \(s_\nu\) are the functions adjoint to them, then by well-known rules (\emph{Baltzer}, Determinanten § 9, \Go{en-F08-s4}{4}. Cf. this Journal vol. 77, p. 256)
\[y = r_1 \int s_1 t\,dx+r_2 \int s_2 t\,dx+\cdots+r_\nu \int s_\nu t\,dx = T.\]

Conversely, it is easy to convince oneself that the expression \(T\) found for the function \(y\) meets all the demands made on it, unless it should happen to represent an algebraic function.

The characteristic property of the function \(T\) is that all its branches can be represented in the form \(kT+r\). So it still remains to find out under what conditions a function \(y\) that goes over on every closed path into an expression of the form \(ky+r\) satisfies an algebraic equation. In this case, for every path for which \(k = 1\), we must have \(r = 0\). For if \(y\) went over into \(y+r\) on the line \(A\), it would change into \(y+2r\) on \(A^2\), into \(y+3r\) on \(A^3\), and so on, and so would take infinitely many values, and consequently would not be an algebraic function. We can therefore set \(r = (1-k)u\). If \(y\) then goes over into \(ky+(1-k)u\) on the path \(A\), it changes into \(k^2 y+(1-k^2)u\) on \(A^2\), into \(k^3 y+(1-k^3)u\) on \(A^3\), and so on. Since an algebraic function, when the variable runs through a closed path several times, finally returns to its initial value, there must be a number \(\alpha\) for which \(k^\alpha y+(1-k^\alpha)u = y\) or \((1-k^\alpha)(y-u) = 0\). Then either \(y = u\) is a rational, hence single-valued, function, and consequently \(k = 1\) for all paths, or else \(1-k^\alpha = 0\) and consequently \(k\) is a root of unity. If \(y\) goes over into \(ky+(1-k)u\) on the path \(A\) and into \(ly+(1-l)v\) on \(B\), where \(k\) and \(l\) are taken to be different from one, then the two roots of unity \(k\) and \(l\) can be represented as powers of a single root of unity \(\varrho\), \(k = \varrho^\alpha\), \(l = \varrho^\beta\), and \(\varrho\) can be chosen so that \(\alpha\) and \(\beta\) have no divisor in common. For if \(\gamma\) were their greatest common divisor, one would only need to replace \(\varrho\) by \(\varrho^\gamma\). If we then \NFolio{F08}{188}determine two integers \(\alpha'\) and \(\beta'\) so that \(\alpha\alpha'+\beta\beta' = 1\), \(y\) goes over on the path \(A^{\alpha'} B^{\beta'} = C\) into an expression of the form \(\varrho y+(1-\varrho)w\). Hence it changes into \(y+(1-\varrho^\alpha)(w-u)\) on the path \(C^\alpha A^{-1}\) and into \(y+(1-\varrho^\beta)(w-v)\) on \(C^\beta B^{-1}\). Since the coefficients of \(y\) in these expressions are equal to one, the terms independent of \(y\) must vanish. But we have assumed that \(k = \varrho^\alpha\) and \(l = \varrho^\beta\) are different from one. Hence \(w = u\) and \(w = v\), and consequently \(v = u\). In other words, if \(y\) goes over into \(ky+(1-k)u\) on any path \(A\), then \(u\) is one and the same function for all paths. So if the expression \(T\) is to represent an algebraic function, we must have \(\nu = 1\) in it.

On a path on which \(y\) takes the value \(ky+(1-k)u\), \(y-u\) goes over into \(k(y-u)\). Since none of the exponents to which the various roots of unity \(k\) belong may exceed the degree of the irreducible equation that \(y\) satisfies, a number \(\varkappa\) can be determined so that \(k^\varkappa\) is equal to 1 for all values of \(k\). Then \((y-u)^\varkappa = v\) is a single-valued algebraic function, hence a rational one. Consequently \(y = u+\sqrt[\varkappa]{v}\). So for the expression \(T\) to represent an algebraic function, we must have
\[\nu = 1, \quad r_1 = u, \quad s_1 = \frac{1}{u}, \quad t = u \frac{d}{dx} \sqrt[\varkappa]{w}\]
where \(u\) and \(w\) \(\left(= \frac{v}{u^\varkappa}\right)\) are rational functions.

\Head{\SecMark{F08-s5}{§ 5}§ 5.}
We now assume that among the various branches of the function \(y\) there are also some that can be represented as \emph{fractional} linear functions of \(y\). These we can bring to the form \(s+\frac{v}{y-u}\), where \(s\), \(u\) and \(v\) are rational functions of \(x\), of which \(v\) cannot vanish identically, since otherwise the transcendental function \(y\) could go over into the rational function \(s\).

All the branches of the function \(y\) can be expressed linearly in terms of a certain number of them, between which there is no linear equation with constant coefficients. In such a complete system of mutually independent functions, let
\[y_1 = s_1+\frac{v_1}{y-u_1}, \quad y_2 = s_2+\frac{v_2}{y-u_2}, \quad \cdots \quad y_\nu = s_\nu+\frac{v_\nu}{y-u_\nu}\]
be representable as fractional functions of \(y\), and \(y_{\nu+1}\), \(y_{\nu+2}\), \NFolio{F08}{189}\(\ldots\) as integral ones. If \(s+\frac{v}{y-u}\) is then any other fractional function into which \(y\) goes over on the path \(A\), we have
\[s+\frac{v}{y-u} = c_1 y_1+c_2 y_2+\cdots+c_\nu y_\nu+c_{\nu+1} y_{\nu+1}+c_{\nu+2} y_{\nu+2}+\cdots,\]
and this equation, as an algebraic equation between \(x\) and \(y\), must hold identically. Hence \(u\) must be equal to one of the functions \(u_1\), \(u_2\), \(\ldots\) \(u_\nu\). For otherwise, since each of the equations \(u-u_1 = 0\), \(u-u_2 = 0\), \(\ldots\) \(u-u_\nu = 0\) would have only a finite number of roots, there would be infinitely many values of \(x\) for which \(u\) would not agree in value with any of the functions \(u_1\), \(u_2\), \(\ldots\) \(u_\nu\). For each of these values, expanding the above equation in powers of \(y-u\) and comparing the coefficients of \(\frac{1}{y-u}\) on both sides, we would find \(v = 0\). As a rational function, \(v\) would therefore have to be identically zero, since it would vanish for infinitely many values, and that cannot be. Hence \(u\) must be equal to one of the functions \(u_1\), \(u_2\), \(\ldots\) \(u_\nu\), and so must \(s\), because \(y\) goes over into \(u+\frac{v}{y-s}\) on the path \(A^{-1}\).

The integral linear functions of \(y\) into which \(y\) can change are of the form \(ky+r\), where \(r\) is a rational function and \(k\) a nonzero constant. What matters is to show that this constant takes infinitely many different values when \(x\) runs one after the other through all possible closed lines on which \(y\) goes over into an integral linear function of \(y\). If \(y\) changes into \(s+\frac{v}{y-u}\) on the path \(A\) and into \(s'+\frac{v'}{y-u}\) on another path \(A'\), where \(u\) is to be the same function for both paths, then on the path \(A' A^{-1}\) it takes the value
\[s'+\frac{v'}{u+\frac{v}{y-s}-u} = \frac{v'}{v} y-\frac{v'}{v} s+s',\]
and since this is an integral linear function of \(y\), the coefficient \(\frac{v'}{v}\) of \(y\) is a constant \(k\), or \(v' = kv\). Now if \(k\) were capable of only a finite number of values, then the function \(v\) too, in all the fractional linear functions of \(y\) that occur in which \(u\) has the same meaning, could accordingly take only a finite number of values. Since \(s\) and \(u\) too can have only a finite number \NFolio{F08}{190}of values, there would altogether be only a finite number of fractional functions of \(y\) into which \(y\) could go over. If \(y\) changes into \(s+\frac{v}{y-u}\) on the path \(A\) and into \(ky+r\) on \(B\), then it goes over into \(s+\frac{v}{ky+r-u}\) on \(AB\), and consequently \(\frac{u-r}{k} = u'\), where each of the two quantities \(u\) and \(u'\) has one of the values \(u_1\), \(u_2\), \(\ldots\) \(u_\nu\). Hence \(r\) too could take only a finite number of different values. So altogether \(y\) could go over into only a finite number of different values. If \(x\) runs through any closed path \(C\) that passes through no singular point, the various branches of the function \(y\) are merely interchanged with one another. For if both \(y_\alpha\) and \(y_\beta\) went over into \(y_\gamma\), then on \(C^{-1}\) \(y_\gamma\) would go over both into \(y_\alpha\) and into \(y_\beta\), and therefore we would have \(y_\alpha = y_\beta\). A symmetric polynomial in the various branches of the function \(y\) would thus be a single-valued function of \(x\) and consequently, by an inference we have already used several times, a rational one. Therefore \(y\) would be a root of an algebraic equation whose coefficients would be rational functions of \(x\). But since \(y\) is a transcendental function, the number of values of \(k\) must be unlimited.

Now there is only a finite number of roots of unity that belong to an exponent not exceeding a certain bound, say \(\nu\). Hence there must exist a line \(B\) on which \(y\) goes over into \(ky+r\), where \(k\) is not such a root of unity. If \(y\) changes into \(s+\frac{v}{y-u}\) on the path \(A\), then it goes over on \(AB\) into
\[s+\frac{k^{-1}v}{y-k^{-1}(u-r)}, \quad \text{on } AB^2 \text{ into} \quad s+\frac{k^{-2}v}{y-k^{-2}(u-(1+k)r)}\]
and so on. Since consequently each of the expressions
\[u, \quad k^{-1}(u-r), \quad k^{-2}(u-(1+k)r), \quad k^{-3}(u-(1+k+k^2)r), \quad \ldots\]
must be equal to one of the functions \(u_1\), \(u_2\), \(\ldots\) \(u_\nu\), there is an equation of the form
\[k^{-\alpha}(u-(1+k+k^2+\cdots+k^{\alpha-1})r) = k^{-\beta}(u-(1+k+k^2+\cdots+k^{\beta-1})r),\]
in which \(\alpha\) and \(\beta\) denote two different integers between zero and \(\nu\). From this it follows that
\[(k^\alpha-k^\beta)(r-(1-k)u) = 0,\]
and, since \(k\) is not a root of unity whose exponent is \(\leq \nu\),
\[u = \frac{r}{1-k}.\]
\NFolio{F08}{191}By combining all lines \(A\) on which \(y\) goes over into a fractional linear function of \(y\) with the line \(B\), we see that for each of them the expression \(u\) denotes one and the same function. Since \(y\) goes over into \(u+\frac{v}{y-s}\) on the path \(A^{-1}\), we also have \(s = u\). The various values of \(v\) can therefore, as already shown above, differ from one another only by constant factors, and accordingly all fractional functions into which \(y\) can change are of the form \(u+\frac{kv}{y-u}\), where \(u\) and \(v\) have the same meaning in all of them.

If \(y\) goes over into \(u+\frac{v}{y-u}\) on the line \(A\) and into \(ky+r\) on \(B\), then on \(AB\) it takes the value \(u+\frac{k^{-1}v}{y-k^{-1}(u-r)}\), and therefore \(k^{-1}(u-r) = u\) or \(r = (1-k)u\). All the different values of \(y\) are therefore contained in one of the two forms \(ky+(1-k)u\) and \(u+\frac{kv}{y-u}\), where only the constant \(k\) has different values for the different branches, and indeed infinitely many. All branches of the function \(y-u\) thus have one of the two forms \(k(y-u)\) or \(\frac{kv}{y-u}\), and all branches of the function \(\frac{y-u}{\sqrt{v}} = z\) one of the two forms \(kz\) or \(\frac{k}{z}\). Consequently \(\left(\frac{d\log z}{dx}\right)^2 = w\) is a single-valued and therefore a rational function of \(x\). But for \(z\) to remain finite at every point when it is multiplied by a finite power of the change of the argument, this rational function must have the form
\[w = \frac{w_2}{w_0^2},\]
where \(w_0\) denotes a polynomial of degree \(\mu\) without a square divisor and \(w_2\) a polynomial of degree at most \((2\mu-2)\). Conversely, it is easy to show that the expression found for the function \(y\),
\[y = u+\sqrt{v} e^{\int \sqrt{w}\,dx} = U,\]
meets all the demands made on it, provided that it does not represent an algebraic function.

In that case \(z = e^{\int \sqrt{w}\,dx}\) is also an algebraic function. It is characterized by the fact that all its branches have the form \(kz\) or \(\frac{k}{z}\). For it to be algebraic, it must be possible to determine a number \(\varkappa\) so \NFolio{F08}{192}that \(k^\varkappa\) is equal to 1 for all values of \(k\) that occur. (Cf. \Go{en-F08-s4}{§ 4}.) Then on a path on which it changes, \(z^\varkappa\) can go over only into \(z^{-\varkappa}\), and therefore \(z^\varkappa+z^{-\varkappa} = 2t\) is a single-valued algebraic, hence a rational, function of \(x\). Accordingly
\[y = u+\sqrt{v} \sqrt[\varkappa]{t+\sqrt{t^2-1}}.\]
(Cf. \emph{Abel}, œuvres complètes, tom. I. p. 33.)

\Head{\SecMark{F08-s6}{§ 6}§ 6.}
We have arrived at the result that a differential equation of the form \(P = 0\) is algebraically integrable if it has an integral in terms of which all its other integrals can be expressed rationally, unless this integral has one of the two forms \(T\) or \(U\). In one particularly important case this result can be stated more elegantly.

I call a differential equation of the form \(P = 0\) irreducible if it has no integral in common with any differential equation of lower order of the same form, and in the opposite case reducible (see this Journal vol. 76, p. 236). The differential equation that \(T\) satisfies is also satisfied by \(r_1\), \(r_2\), \(\ldots\) \(r_\nu\). But each of these rational functions satisfies a differential equation of the first order of the form \(P = 0\). So as long as \(\nu\) is different from zero, \(T\) satisfies a reducible differential equation. But if \(\nu = 0\), then \(T = t\) and satisfies a differential equation of the first order of the form \(P = 0\).

The differential equation that \(U\) satisfies is also satisfied by expressions of the form \(kU+(1-k)u\), in which \(k\), if \(U\) is a transcendental function, can take infinitely many values. Hence the rational function \(u\) satisfies it too, and consequently the equation is reducible as long as \(u\) is different from zero. But if \(u = 0\), then \(y = \sqrt{v} e^{\int \sqrt{w}\,dx}\) satisfies the differential equation
\[\left(\frac{d\log\left(\frac{y}{\sqrt{v}}\right)}{dx}\right)^2 = w\]
or the linear differential equation of the second order
\[\frac{d^2 y}{dx^2}-\left(\frac{v'}{v}+\tfrac{1}{2}\frac{w'}{w}\right)\frac{dy}{dx}+\left(\tfrac{3}{4}\left(\frac{v'}{v}\right)^2-\tfrac{1}{2}\frac{v''}{v}+\tfrac{1}{4}\frac{v'w'}{vw}-w\right)y = 0.\]
\NFolio{F08}{193}It can be shown that this equation, if \(y\) is a transcendental function, is reducible only when \(w\) is a square. From our considerations there now follows the theorem:

\emph{If an irreducible linear differential equation \(P = 0\) of order higher than the second has an integral in terms of which all the others can be expressed rationally, then all its integrals are algebraic functions.}

Berlin, January 15, 1875.

\UnitStart{F09}{1}{1875c. Regular Integrals}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 80 (1875), pp.~317–333}
\NFolio{F09}{317}\ChapTitle{On the Regular Integrals of Linear Differential Equations}
\Center{(By Mr. \emph{G. Frobenius}.)}
\ShortRule
The integrals of a homogeneous linear differential equation whose coefficients are single-valued analytic functions in the neighborhood of the origin have the form\Fn{\emph{Fuchs}, this Journal vol. 66 p. 16.}
\[x^{\varrho}(u_0(lx)^{\varkappa}+u_1(lx)^{\varkappa-1}+\cdots+u_{\varkappa}),\]
where \(u_0\), \(u_1\), \(\ldots\) \(u_{\varkappa}\) can be expanded in series of positive and negative integral powers of \(x\), or else they are linear combinations of several expressions of this form. Up to now it has been possible to find the coefficients of those power series only when they contain no more than a finite number of negative powers of the variable. Such integrals have therefore been called \emph{regular} integrals\Fn{\emph{Thomé}, this Journal vol. 75 p. 266.}. After Mr. \emph{Fuchs} had treated in detail those differential equations that have regular integrals exclusively, Mr. \emph{Thomé} extended the investigation to those that have only a limited number of regular integrals, and in doing so arrived at some remarkable results. The concept of irreducibility, which I introduced into the theory of linear differential equations\Fn{This Journal vol. 76 p. 236.}, allowed me to derive some of his theorems in a very simple way and without the slightest computation. The path I took is what I intend to describe briefly here. To make the whole easier to survey, I begin with some formal considerations in the first three sections.

\Head{\SecMark{F09-s1}{§ 1}§ 1.}
In what follows we are concerned with differential equations of the form\NFolio{F09}{318}
\[P_0y+P_1Dy+\cdots+P_{\alpha}D^{\alpha}y=0,\]
whose coefficients have the character of rational functions in the neighborhood of the origin, and so can be expanded in series of integral powers of \(x\) that contain only a finite number of negative powers. Hence, wherever I speak simply of differential equations, \emph{linear ones of the form just given} are always meant. I denote the left side of such an equation by \(P(y)\), or just by \(P\).

If in the differential expression \(P(y)\) we put the function \(x^{\varrho}\) in place of the indeterminate function \(y\), we get an expression \(P(x^{\varrho})\), which I will call the \emph{characteristic function} of the differential equation \(P=0\) or of the differential expression \(P\). Just like \(P_0\), \(P_1\), \(\ldots\) \(P_{\alpha}\),
\[x^{-\varrho}P(x^{\varrho})=P_0+P_1x^{-1}\varrho+\cdots+P_{\alpha}x^{-\alpha}\varrho(\varrho-1)\ldots(\varrho-\alpha+1)\]
too can be expanded in a series of ascending powers of \(x\) that contains only a finite number of negative powers, and whose coefficients are polynomials in \(\varrho\) of degree at most \(\alpha\). The coefficient of the initial term of this series, \(f(\varrho)\), I call the \emph{indicial function}\Fn{The equation \(f(\varrho)=0\) was called the “\emph{determining fundamental equation}” by Mr. \emph{Fuchs} (this Journal vol. 68 p. 15). I propose to say “\emph{indicial equation}” for short. This brings out its meaning sufficiently, and we gain the further advantage that we can call its left side the “\emph{indicial function}.” If \(\beta\) is the degree of \(f(\varrho)\), Mr. \emph{Thomé} (this Journal vol. 75 p. 267) calls the number \(\alpha-\beta=h\) the “\emph{characteristic index}” of the differential equation \(P=0\). To me, however, it seems superfluous to introduce a special name for the degree of that function.} of the differential equation \(P=0\) or of the differential expression \(P\).

When a differential expression \(P(y)\) is given, its characteristic function \(P(x^{\varrho})\) is known as well. But conversely, the differential expression is also completely determined by the characteristic function, that is, by a polynomial in \(\varrho\) multiplied by \(x^{\varrho}\). For a polynomial in \(\varrho\) can always be brought, and in only one way, into the form
\[g(\varrho)=\sum a_{\nu}\varrho(\varrho-1)\ldots(\varrho-\nu+1).\]
Namely, if \(\Delta g(\varrho)=g(\varrho+1)-g(\varrho)\), then
\[a_{\nu}=\left[\frac{\Delta^{\nu}g(\varrho)}{1\ldotp2\ldots\nu}\right]_{\varrho=0}.\]
\NFolio{F09}{319}So if \(f(x,\varrho)\) is a polynomial in \(\varrho\) whose coefficients are functions of \(x\), then the differential expression whose characteristic function is \(x^{\varrho}f(x,\varrho)\) is
\[\sum\frac{\Delta^{\nu}f(x,\varrho)}{1\ldotp2\ldots\nu}x^{\nu}D^{\nu}y,\]
where the sign \(\Delta\) refers to the parameter \(\varrho\), and \(\varrho=0\) is to be set after the operation has been carried out\Fn{With the help of this remark, some frequently used transformations of linear differential equations are easily carried out. For example, if the differential expression \(P_x(y)\equiv P_0y+P_1D_xy+\cdots+P_{\alpha}D_x^{\alpha}y\) is turned into \(Q_t(y)\) by the substitution \(x=t^{-1}\), then \(P_x(x^{-\varrho})\equiv Q_t(t^{\varrho})\). Hence, if \(P_x(x^{\varrho})=x^{\varrho}f(x,\varrho)\) is the characteristic function of the expression \(P\), then \(Q_t(t^{\varrho})=t^{\varrho}f(t^{-1},-\varrho)\) is that of the transformed expression. If we bring this into the form \(\sum Q_{\nu}\varrho(\varrho-1)\ldots(\varrho-\nu+1)\), then \(Q_t(y)\equiv Q_0y+Q_1tD_ty+\cdots+Q_{\alpha}t^{\alpha}D_t^{\alpha}y\). The substitutions \(x=\log t\) and \(x=e^t\) can be carried out in a similar way.}.

To get a more vivid picture of the characteristic function and the indicial function of a differential equation, I imagine the equation brought into the form
\[A(y)\equiv A_0y+A_1xDy+\cdots+A_{\alpha}x^{\alpha}D^{\alpha}y=0\FnM,\]\FnT{We use the sign \(\equiv\) to denote the identity of two differential expressions.}
which can always be done by multiplying by a suitable power of \(x\); here the series \(A_0\), \(A_1\), \(\ldots\) \(A_{\alpha}\) contain only positive powers of \(x\) and do not all vanish for \(x=0\). This form of the left side of a differential equation I will call its \emph{normal form}. The characteristic function of the differential expression \(A\),
\[A(x^{\varrho})=x^{\varrho}(A_0+A_1\varrho+\cdots+A_{\alpha}\varrho(\varrho-1)\ldots(\varrho-\alpha+1)),\]
contains, when divided by \(x^{\varrho}\), only positive powers of \(x\), and does not vanish identically for \(x=0\). Its constant term is the indicial function. Conversely, it is easy to see that a differential expression has the normal form if its characteristic function satisfies those two conditions. I will make use of this criterion in the next sections.

\Head{\SecMark{F09-s2}{§ 2}§ 2.}
If
\[A(y)\equiv P_0y+P_1Dy+\cdots+P_{\alpha}D^{\alpha}y\]
is a homogeneous linear differential expression, then
\[\Alpha(\eta)\equiv P_0\eta-D(P_1\eta)+\cdots+(-1)^{\alpha}D^{\alpha}(P_{\alpha}\eta)\]
\NFolio{F09}{320}is called the \emph{adjoint} differential expression\Fn{\emph{Fuchs}, this Journal vol. 76 p. 183.}. As is well known,
\[\eta A(y)-y\Alpha(\eta)\equiv DP(y,\eta),\]
where \(P(y,\eta)\) is a homogeneous linear differential expression both in \(y\) and in \(\eta\). The coefficients of this bilinear differential expression are integral linear functions of \(P_0\), \(P_1\), \(\ldots\) \(P_{\alpha}\) and their derivatives. If in the identity above we set \(y=x^{-\varrho-\nu-1}\) and \(\eta=x^{\varrho}\), where \(\nu\) is a positive or negative integer, we get
\[x^{\varrho}A(x^{-\varrho-\nu-1})-x^{-\varrho-\nu-1}\Alpha(x^{\varrho})=DP(x^{-\varrho-\nu-1},x^{\varrho}).\]
The left side of this equation, in which only \emph{integral} powers of \(x\) occur, is thus the derivative of a power series, and consequently does not contain \(x^{-1}\). But if
\[A(x^{\varrho})=\sum f_{\lambda}(\varrho)x^{\varrho+\lambda}\]
is the characteristic function of \(A\), then the coefficient of \(x^{-1}\) in \(x^{\varrho}A(x^{-\varrho-\nu-1})\) is equal to \(f_{\nu}(-\varrho-\nu-1)\); and if
\[\Alpha(x^{\varrho})=\sum\varphi_{\lambda}(\varrho)x^{\varrho+\lambda}\]
is the characteristic function of \(\Alpha\), then the coefficient of \(x^{-1}\) in \(x^{-\varrho-\nu-1}\Alpha(x^{\varrho})\) is equal to \(\varphi_{\nu}(\varrho)\). Hence\Fn{Cf. \emph{Jacobi}, Mathematische Werke, vol. I, p. 369.}
\[\varphi_{\nu}(\varrho)=f_{\nu}(-\varrho-\nu-1),\quad f_{\nu}(\varrho)=\varphi_{\nu}(-\varrho-\nu-1),\]
or:
\[\Alpha(x^{\varrho})=\sum f_{\nu}(-\varrho-\nu-1)x^{\varrho+\nu}\]
is the characteristic function of the adjoint differential expression, and once it is given, this differential expression is completely determined, as shown above.

When \(A\) has the normal form, \(f_{\nu}(\varrho)\) vanishes for negative \(\nu\), but not for \(\nu=0\). The same is true of \(\varphi_{\nu}(\varrho)=f_{\nu}(-\varrho-\nu-1)\), and consequently, by the criterion developed at the end of the previous section, \(\Alpha(\eta)\) has the normal form too\Fn{Cf. \emph{Fuchs}, this Journal vol. 76 p. 180.}. The indicial functions of the two differential expressions are then connected by the relations\Fn{Cf. \emph{Fuchs}, this Journal vol. 76 p. 180. \emph{Thomé}, this Journal vol. 76. p. 284.}
\[\varphi(\varrho)=f(-\varrho-1),\quad f(\varrho)=\varphi(-\varrho-1).\]
The two indicial functions are therefore of the same degree\Fn{\emph{Thomé}, this Journal vol. 75 p. 276.}.

\NFolio{F09}{321}In passing I will also mention that the relation we have found between the two characteristic functions
\[A(x^{\varrho})=x^{\varrho}f(x,\varrho)\quad\text{and}\quad\Alpha(x^{\varrho})=x^{\varrho}\varphi(x,\varrho)\]
can be brought into the elegant form
\[\varphi(x,\varrho)=\sum\frac{x^{\nu}}{1\ldotp2\ldots\nu}D^{\nu}\Delta^{\nu}f(x,-\varrho-1),\]
where the sign \(D\) refers to the variable \(x\) and the sign \(\Delta\) to the parameter \(\varrho\).

\Head{\SecMark{F09-s3}{§ 3}§ 3.}
If \(A\) and \(B\) are two differential expressions, I denote by \(AB\equiv C\) the differential expression that we get by applying the operation expressed by the sign \(A\) to the expression \(B\), and I say that \(C\) is \emph{composed} of \(A\) and \(B\) (in this order). If the coefficients of \(A\) and \(B\), as we assume here, have the character of rational functions in the neighborhood of the origin, the same is true of the coefficients of \(C\). If
\[\begin{aligned}A(x^{\varrho})&=x^{\varrho}f(x,\varrho)=\sum f_{\lambda}(\varrho)x^{\varrho+\lambda},\\B(x^{\varrho})&=x^{\varrho}g(x,\varrho)=\sum g_{\mu}(\varrho)x^{\varrho+\mu},\\C(x^{\varrho})&=x^{\varrho}h(x,\varrho)=\sum h_{\nu}(\varrho)x^{\varrho+\nu}\end{aligned}\]
are the characteristic functions of these differential expressions, then
\[C(x^{\varrho})=AB(x^{\varrho})=A(\sum g_{\mu}(\varrho)x^{\varrho+\mu})=\sum g_{\mu}(\varrho)A(x^{\varrho+\mu})\]
or
\[\sum\limits_{\nu}h_{\nu}(\varrho)x^{\nu}=\sum\limits_{\lambda,\mu}f_{\lambda}(\varrho+\mu)g_{\mu}(\varrho)x^{\lambda+\mu}.\]

It follows from this that if two of the differential expressions \(A\), \(B\), \(C\) have the normal form, the third must have it too. If we then set \(x=0\) on both sides of this equation, we get between the indicial functions of the three differential expressions the relation
\[h(\varrho)=f(\varrho)\ldotp g(\varrho).\]
This relation is very important for the theory of linear differential equations, and we state it in the form of a theorem as follows\Fn{Cf. \emph{Thomé}, this Journal vol. 76, p. 284 bottom and p. 285 top. A special case of this theorem was already given by Mr. \emph{Fuchs} (this Journal vol. 68, p. 20, Theorem II.).}:

\emph{If a differential expression is composed of two or more differential} \NFolio{F09}{322}\emph{expressions in normal form, then it too has the normal form, and its indicial function is the product of the indicial functions of its constituents.}

The degree of \(h(\varrho)\) is accordingly the sum of the degrees of \(f(\varrho)\) and \(g(\varrho)\)\Fn{\emph{Thomé}, this Journal, vol. 76, p. 282.}. In passing I also mention that the relation found between the characteristic functions of \(A\), \(B\) and \(C\) can be brought into the form
\[h(x,\varrho)=\sum\frac{x^{\nu}}{1\ldotp2\ldots\nu}\Delta^{\nu}f(x,\varrho)\ldotp D^{\nu}g(x,\varrho).\]

\Head{\SecMark{F09-s4}{§ 4}§ 4.}
After these formal considerations we now turn to the real subject of our investigation. Mr. \emph{Fuchs}\Fn{This Journal vol. 66, p. 19 and vol. 75, p. 206.} has shown that the task of integrating linear differential equations comes down to solving two problems which, as it appears up to now, are completely independent of each other. The first consists in establishing the character of the integrals of the differential equation in the neighborhood of the singular points, the other in finding the linear relations that hold between two complete systems of mutually independent integrals defined in the neighborhoods of two singular points. The questions that I raised in my paper “\emph{\Go{en-F04}{Ueber den Begriff der Irreductibilität in der Theorie der linearen Differentialgleichungen}}” (this Journal vol. 76, p. 236) are very closely related to the second problem. Here, by contrast, we are dealing exclusively with the first problem, with the investigation of a linear differential equation of the form given in \Go{en-F09-s1}{§ 1} in the neighborhood of one particular point, for which I have chosen the origin for the sake of simplicity. This is the radical difference between the concept of irreducibility that I will use here and the concept defined in the paper just cited.

A linear differential equation whose coefficients have the character of rational functions in the neighborhood of the origin I call \emph{reducible} if it has an integral in common with a linear differential equation of lower order whose coefficients have the same \NFolio{F09}{323}character in the neighborhood of the origin, and in the opposite case \emph{irreducible}. Most of the theorems and proofs that I gave in the paper mentioned above hold for this different concept of irreducibility as well. The purpose of introducing this concept is to split the first problem stated above into two tasks in turn, namely first\Fn{A special case of this task has already been treated by Mr. \emph{Thomé} (this Journal vol. 76, p. 292), namely the question whether a given differential equation has an integral in common with one of the first order.}, to recognize whether a given differential equation is reducible or not, and second, to find out the nature of the integrals of the irreducible differential equations.

In this paper, however, we will deal only with a remarkable case of the first task, to which the following considerations lead. If a differential equation \(C=0\) has a regular integral, then it also has one of the form \(x^{\varrho}v\), where \(v\) is a series proceeding in positive integral powers of \(x\) that does not vanish for \(x=0\)\Fn{\emph{Fuchs}, this Journal vol. 68, pp. 4 and 5.}. But this satisfies the differential equation of the first order
\[B_1\equiv(\varrho v+xv')y-xvDy=0,\]
and hence the given differential equation is reducible. The question first raised by Mr. \emph{Thomé}, what a differential equation must be like for there to be regular ones among its integrals, thus presents itself as a particular case of the first task.

\Head{\SecMark{F09-s5}{§ 5}§ 5.}
If we substitute an expression of the form
\[w=x^{\varrho}(w_0(lx)^{\varkappa}+w_1(lx)^{\varkappa-1}+\cdots+w_{\varkappa}),\]
where \(w_0\), \(w_1\), \(\ldots\) \(w_{\varkappa}\) have the character of rational functions in the neighborhood of the origin, into a differential expression \(B\), we get, as is easily seen,
\[B(w)=u=x^{\varrho}(u_0(lx)^{\varkappa}+u_1(lx)^{\varkappa-1}+\cdots+u_{\varkappa}),\]
where \(u_0\), \(u_1\), \(\ldots\) \(u_{\varkappa}\) likewise have the character of rational functions in the neighborhood \NFolio{F09}{324}of the origin\Fn{The actual computation is simplest with the help of the equation \(B(x^{\varrho}(lx)^{\varkappa})=D_{\varrho}^{\varkappa}(x^{\varrho}g(x,\varrho))\), derived from the equation \(B(x^{\varrho})=x^{\varrho}g(x,\varrho)\) by \(\varkappa\)-fold differentiation with respect to \(\varrho\).}. Hence, if in the expression
\[v=x^{\sigma}(v_0(lx)^{\lambda}+v_1(lx)^{\lambda-1}+\cdots+v_{\lambda})\]
the series \(v_0\), \(v_1\), \(\ldots\) \(v_{\lambda}\), which proceed in integral powers of \(x\), contain, all or some of them, an infinite number of negative powers, then the differential equation \(B=v\) cannot have a regular integral. For if it had one, \(y=w\), then we would have \(u=v\) and hence\Fn{\emph{Fuchs}, this Journal, vol. 68, p. 4. \emph{Thomé}, this Journal, vol. 74, p. 195.}
\[\varkappa=\lambda,\quad x^{\varrho}u_0=x^{\sigma}v_0,\quad x^{\varrho}u_1=x^{\sigma}v_1,\quad\ldots,\]
which contradicts the assumptions.

The integrals of the differential equation \(AB=0\) satisfy either the differential equation \(B=0\) or, if \(u\) denotes any integral of the differential equation \(A=0\), the differential equation \(B=u\). Let \(v_1\), \(v_2\), \(\ldots\) \(v_{\mu}\) be the mutually independent \emph{regular} integrals of the differential equation \(B=0\), and \(v_1\), \(v_2\), \(\ldots\) \(v_{\mu}\), \(w_1\), \(w_2\), \(\ldots\) \(w_{\nu}\) those of \(AB=0\). Then \(B(w_1)=u_1\), \(\ldots\) \(B(w_{\nu})=u_{\nu}\) are integrals, and by the remark above regular integrals, of the differential equation \(A=0\). They are independent of one another. For if we had \(c_1u_1+\cdots+c_{\nu}u_{\nu}=0\), then we would have \(B(c_1w_1+\cdots+c_{\nu}w_{\nu})=0\), and consequently \(c_1w_1+\cdots+c_{\nu}w_{\nu}\) would be an integral, and a regular integral at that, of the differential equation \(B=0\). Hence we would have
\[c_1w_1+\cdots+c_{\nu}w_{\nu}=b_1v_1+\cdots+b_{\mu}v_{\mu},\]
whereas these functions are, after all, supposed to be independent of one another. The differential equation \(A=0\) thus has at least \(\nu\) regular integrals, and with this the theorem is proved:

1. \emph{The differential equation \(AB=0\) has no fewer regular integrals than \(B=0\) and no more than \(A=0\) and \(B=0\) together.}

The two bounds for the number of regular integrals of \(AB=0\) coincide when \(A=0\) has no regular integrals at all. From this it follows:

2. \emph{If the differential equation \(A=0\) has no regular integrals, then the regular integrals of \(AB=0\) all satisfy the differential equation \(B=0\).}

We also have the following consequences:

\NFolio{F09}{325}3. \emph{A differential equation composed of several differential equations has no more regular integrals than the individual differential equations of which it consists have together.}

4. \emph{If we compose several differential equations that have no regular integrals, we again get a differential equation that has no regular integrals.}

If the differential equation \(C=0\) of order \(\gamma\) has a regular integral, then, as was remarked at the end of the previous section, it has a regular integral in common with a differential equation of the first order \(B_1=0\). Hence \(C\) can be brought into the form\Fn{Cf. this Journal vol. 76, p. 257.}
\[C\equiv A'B_1,\]
where \(A'\) is a differential expression of order \((\gamma-1)\). If \(A'=0\) has a regular integral too, then again
\[A'\equiv A''B_2,\]
where \(B_2=0\) is a differential equation of the first order with a regular integral, and \(A''\) is a differential expression of order \((\gamma-2)\). Continuing in this way, we bring \(C\) into the form
\[C\equiv AB,\]
where
\[B\equiv B_{\beta}B_{\beta-1}\ldots B_2B_1\]
and \(B_1=0\), \(\ldots\) \(B_{\beta}=0\) are differential equations of the first order with a regular integral, while \(A=0\) is a differential equation of order \((\gamma-\beta)\) without regular integrals. By Theorem 2, therefore, the regular integrals of the differential equation \(C=0\) all satisfy the differential equation \(B=0\). So if all integrals of \(C=0\) are to be regular, we must have \(C\equiv B\).

5. \emph{A differential equation that has only regular integrals can be composed entirely of differential equations of the first order, each of which has a regular integral.}

The converse of this theorem holds too. For the differential equation \(B=0\) is satisfied, first, by the (regular) integral \(y_1\) of \(B_1=0\). Further, if \(z\) is the (regular) integral of \(B_2=0\), it is satisfied by the integral of the differential equation \(B_1=z\). But if \(w\) is the coefficient of \(Dy\) \NFolio{F09}{326}in \(B_1\), then by the formula for the integration of complete linear differential equations of the first order this integral is
\[y=y_1\int\frac{z}{w}\frac{dx}{y_1},\]
and so likewise a regular integral\Fn{\emph{Fuchs}, this Journal vol. 66, p. 35.}. Continuing to argue in this way, we get the theorem:

6. \emph{If we compose differential equations of the first order, each of which has a regular integral, we get a differential equation all of whose integrals are regular.}

We showed earlier that every differential expression \(C\) that is made to vanish by any regular integral at all can be brought into the form \(AB\), where \(A=0\) has no regular integrals and \(B=0\) is composed entirely of differential equations of the first order, each of which has a regular integral. Hence, by Theorem 6., \(B=0\) has only regular integrals, and by 2., \(C=0\) has no regular integral other than the integrals of \(B=0\). We thus arrive at the important theorems:

7. \emph{The regular integrals of a linear differential equation whose coefficients have the character of rational functions in the neighborhood of the origin satisfy, by themselves, a linear differential equation of the same kind again.}

8. \emph{If \(B=0\) is the differential equation satisfied by the regular integrals of the differential equation \(C=0\), and \(C\) is brought into the form \(AB\), then the differential equation \(A=0\) has no regular integrals.}

If \(A=0\) and \(B=0\) are two differential equations all of whose integrals are regular, then by Theorem 5. they can be composed entirely of differential equations of the first order, each of which has a regular integral. The same is therefore true of the differential equation \(AB=0\), and hence by Theorem 6. all of its integrals are regular. As a generalization of 6. we therefore get the theorem:

9. \emph{If we compose several differential equations all of whose integrals are regular, we again get a differential equation that has only regular integrals.}

If all integrals of \(B=0\) are regular, but not all those of \(A\), then by Theorem 7. we can bring \(A\) into the form \(SR\), where all integrals of \(R=0\) are regular, \NFolio{F09}{327}but none of \(S=0\). Then \(C\equiv AB\equiv S(RB)\), and by Theorem 2. the regular integrals of \(C=0\) all satisfy the differential equation \(RB=0\). But by Theorem 9. all integrals of this equation are regular. This gives the theorem:

10. \emph{If all integrals of the differential equation \(B=0\) are regular, then \(AB=0\) has exactly as many regular integrals as \(A=0\) and \(B=0\) taken together.}

To conclude, I will give a second proof of Theorem 7. Let \(u=x^{\varrho}(u_0z^{\varkappa}+u_1z^{\varkappa-1}+\cdots+u_{\varkappa})\) be a polynomial of degree \(\varkappa\) in \(z\), and let \(\Delta u\), \(\Delta^2u\), \(\ldots\) be its differences. If \(u_0\), \(u_1\), \(\ldots\) \(u_{\varkappa}\) stand for functions of \(x\) that have the character of rational functions in the neighborhood of the origin, and if we set \(z=\frac{lx}{2\pi i}\), then \(u\) is the form of a regular integral of a differential equation \(C=0\). When \(x\) goes once around the origin, this integral turns into \(r(u+\Delta u)\) \((r=e^{2\pi i\varrho})\), on a second circuit into \(r^2(u+2\Delta u+\Delta^2u)\), etc.\Fn{\emph{Hamburger}, this Journal, vol. 76, p. 122.}. Hence \(\Delta u\), \(\Delta^2u\), \(\ldots\) are also integrals of \(C=0\), and, as their form shows, regular ones. All values into which \(u\) can turn without \(x\) leaving the neighborhood of the origin can be expressed linearly with constant coefficients in terms of \(u\), \(\Delta u\), \(\Delta^2u\), \(\ldots\), and so are again regular integrals. Since an arbitrary regular integral has the form \(au+bv+cw+\cdots\), where \(a\), \(b\), \(c\), \(\ldots\) are constants and \(v\), \(w\), \(\ldots\) are functions of the same kind as \(u\), a regular integral can, on a circuit of \(x\) around the origin, only ever turn into a regular one again.

If we now consider the totality of the regular integrals of \(C=0\), it must be possible to express them all linearly in terms of a certain number among them, \(y_1\), \(y_2\), \(\ldots\) \(y_{\beta}\), that are independent of one another. On a circuit of the argument \(x\) around the origin, each of these, \(y_{\varkappa}\), turns again into a regular integral, that is, into an expression of the form \(c_{\varkappa1}y_1+\cdots+c_{\varkappa\beta}y_{\beta}\). Hence\Fn{Cf. this Journal vol. 76, p. 241.} the coefficients of the differential expression
\[B\equiv\begin{vmatrix}y&y_1&\ldots&y_{\beta}\\Dy&Dy_1&\ldots&Dy_{\beta}\\\dots&\dots&\dots&\dots\\D^{\beta}y&D^{\beta}y_1&\ldots&D^{\beta}y_{\beta}\end{vmatrix}:\begin{vmatrix}y_1&\ldots&y_{\beta}\\Dy_1&\ldots&Dy_{\beta}\\\dots&\dots&\dots\\D^{\beta-1}y_1&\ldots&D^{\beta-1}y_{\beta}\end{vmatrix}\]
\NFolio{F09}{328}are single-valued functions in the neighborhood of the origin, and, as the way they are built shows, they remain finite when they are multiplied by a certain power of \(x\); so they have the character of rational functions. With this, Theorem 7. is proved.

I will also mention that several theorems of this section can be expressed as properties of the adjoint differential equation as well, with the help of the reciprocity theorem for linear differential equations, which I found at the same time as Mr. \emph{Thomé}\Fn{This Journal vol. 76, p. 263; \emph{Thomé}, this Journal vol. 76, p. 277.}, and which I have brought into the elegant form:

11. \emph{If \(\Alpha\) and \(\Beta\) are the adjoint differential expressions of \(A\) and \(B\), then \(\Beta\Alpha\) is the adjoint differential expression of \(AB\).}

Or more generally:

\emph{If a differential expression is composed of several, then the adjoint differential expression is composed of the adjoint ones in the reverse order.}

With its help we conclude, for example, from Theorems 5. and 6.:

12. \emph{If all integrals of a differential equation are regular, then all integrals of the adjoint differential equation are regular too.}

A very simple proof of the reciprocity theorem just mentioned, in which the \emph{integrals} of the differential equation do not come into consideration at all, rests on the following observations:

1) If the differential expressions
\[A\equiv A_0y+A_1Dy+\cdots+A_{\alpha}D^{\alpha}y\]
and
\[\Alpha\equiv\Alpha_0y+\Alpha_1Dy+\cdots+\Alpha_{\alpha}D^{\alpha}y\]
are adjoint, then
\[A\equiv\Alpha_0y-D(\Alpha_1y)+\cdots+(-1)^{\alpha}D^{\alpha}(\Alpha_{\alpha}y)\]
and
\[\Alpha=A_0y-D(A_1y)+\cdots+(-1)^{\alpha}D^{\alpha}(A_{\alpha}y).\]

Hence, if \(v\) is a function of \(x\), then
\[A(vy)=\Alpha_0vy-D(\Alpha_1vy)+\cdots+(-1)^{\alpha}D^{\alpha}(\Alpha_{\alpha}vy).\]
The adjoint differential expression of \(A(vy)\) is therefore
\[\Alpha_0vy+\Alpha_1vDy+\cdots+\Alpha_{\alpha}vD^{\alpha}y=v\Alpha(y).\]

\NFolio{F09}{329}2) The adjoint differential expression of
\[A(D^{\varkappa}y)\equiv A_0D^{\varkappa}y+A_1D^{1+\varkappa}y+\cdots+A_{\alpha}D^{\alpha+\varkappa}y\]
is
\[(-1)^{\varkappa}D^{\varkappa}(A_0y)+(-1)^{\varkappa+1}D^{\varkappa+1}(A_1y)+\cdots+(-1)^{\varkappa+\alpha}D^{\varkappa+\alpha}(A_{\alpha}y)\equiv(-1)^{\varkappa}D^{\varkappa}\Alpha(y).\]
Hence the adjoint differential expression to \(A(vD^{\varkappa}y)\) is
\[(-1)^{\varkappa}D^{\varkappa}(v\Alpha(y)).\]

3) If \(\Alpha\) and \(\Beta\) are adjoint to \(A\) and \(B\), then it is immediately clear that \(\Alpha+\Beta\) is adjoint to \(A+B\)\Fn{\emph{Hesse}, this Journal vol. 54, p. 232.}. The same is true of a larger number of differential expressions. Hence, if
\[B\equiv B_0y+B_1Dy+\cdots+B_{\beta}D^{\beta}y,\]
then
\[AB\equiv A(B_0y)+A(B_1Dy)+\cdots+A(B_{\beta}D^{\beta}y)\]
and hence the adjoint differential expression is
\[B_0\Alpha(y)-D(B_1\Alpha(y))+\cdots+(-1)^{\beta}D^{\beta}(B_{\beta}\Alpha(y))\equiv\Beta\Alpha(y).\]

Now that the theorem has been proved in this way for two differential expressions, it extends to several without further ado.

\Head{\SecMark{F09-s6}{§ 6}§ 6.}
We preface the following investigations with some remarks on differential equations of the first order
\[B\equiv uy+vxDy=0,\]
whose left side we assume to be in normal form. The values \(u_0\), \(v_0\) that \(u\) and \(v\) take for \(x=0\) are therefore finite and not both zero. The integral of \(B=0\) is
\[y=e^{-\int\frac{u\,dx}{vx}}.\]
Hence, if \(v_0\) is different from zero, \(y\) is of the form \(x^{c}F(x)\), where \(F(x)\) is a series proceeding in positive integral powers of \(x\) that does not vanish for \(x=0\); \(y\) is thus a regular integral. But if \(v\) vanishes to the \(n\)\textsuperscript{th} order for \(x=0\), then \(y\) is \NFolio{F09}{330}of the form
\[e^{\frac{c_n}{x^n}+\cdots+\frac{c_1}{x}}x^{c}F(x),\]
and so is not a regular integral. The characteristic function of the differential expression \(B\) is \(x^{\varrho}(u+v\varrho)\), its indicial function \(u_0+v_0\varrho\). In the first case the latter is a polynomial of the first degree in \(\varrho\), in the other case a constant.

If a differential equation has only regular integrals, then by Theorem 5. of the previous section it can be composed entirely of differential equations of the first order, each of which has a regular integral. The indicial function of each of them is therefore of the first degree, and since by \Go{en-F09-s3}{§ 3} the indicial function of the given differential equation is the product of all these indicial functions of the first degree, its degree is equal to the order of the differential equation.

1. \emph{If all integrals of a differential equation are regular, then the degree of its indicial function is equal to its order}\Fn{\emph{Fuchs}, this Journal vol. 66, p. 26 and vol. 68, p. 8. \emph{Thomé}, this Journal vol. 74, p. 200.}.

As is well known, the condition we have found is not only necessary but also sufficient, and establishing the converse of the theorem just stated amounts to a proof of convergence\Fn{\emph{Fuchs}, this Journal vol. 66, p. 29. Cf. also this Journal vol. 76, p. 218.}.

If the differential equation \(C=0\) has \(\beta\) regular ones among its integrals, then by \Go{en-F09-s5}{§ 5}, Theorem 7. \(C\) can be brought into the form \(AB\), where none of the integrals of \(A=0\) and all of the integrals of \(B=0\) are regular. The indicial function \(g(\varrho)\) of the differential equation \(B=0\), of order \(\beta\), is therefore of degree \(\beta\).

If \(f(\varrho)\) is the indicial function of \(A\), then by the theorem proved in \Go{en-F09-s3}{§ 3} that of \(C\equiv AB\) is
\[h(\varrho)=f(\varrho)\ldotp g(\varrho),\]
and hence the degree of \(h(\varrho)\) is at least equal to \(\beta\). From this it follows\Fn{\emph{Thomé}, this Journal vol. 74, p. 204, vol. 75, p. 268.}:

2. \emph{The number of regular integrals of a linear differential equation is not greater than the degree of its indicial function.}

Of an expression
\[x^{\varrho}(u_0(lx)^{\varkappa}+u_1(lx)^{\varkappa-1}+\cdots+u_{\varkappa}),\]
in which the series \(u_0\), \(u_1\), \(\ldots\) \(u_{\varkappa}\), proceeding in positive integral powers of \(x\), do \NFolio{F09}{331}not all vanish for \(x=0\), we say that it \emph{belongs to the exponent} \(\varrho\)\Fn{\emph{Fuchs}, this Journal vol. 66, p. 35.}. Since the differential equation \(B=0\) has only regular integrals, we can give a complete system of mutually independent integrals that belong in turn to the roots of the indicial equation \(g(\varrho)=0\) of \(B\). But because \(h(\varrho)=f(\varrho)g(\varrho)\), the roots of the equation \(g(\varrho)=0\) are \(\beta\) of the roots of the equation \(h(\varrho)=0\). This gives the theorem\Fn{\emph{Thomé}, this Journal vol. 74, p. 210.}:

3. \emph{The regular integrals of a linear differential equation belong to just as many roots of its indicial equation.}

If the number \(\beta\) of regular integrals of \(C=0\) is equal to the degree of \(h(\varrho)\), then \(f(\varrho)\) must be a constant. This condition has a converse: Let the indicial function of a differential equation \(C=0\) of order \(\gamma\) be of degree \(\beta\), and suppose that \(C\) can be brought into the form \(AB\), where \(A\) is of order \((\gamma-\beta)\) and has a constant as its indicial function, while nothing is assumed about \(B\). Then we can conclude from this that \(C=0\) has exactly \(\beta\) regular integrals. For because \(C\) is of order \(\gamma\) and \(A\) of order \((\gamma-\beta)\), \(B\) is of order \(\beta\); and because \(f(\varrho)\) is a constant and \(h(\varrho)\) is of degree \(\beta\), \(g(\varrho)\) is of degree \(\beta\). Hence, by the converse of Theorem 1., all integrals of \(B=0\) are regular. The differential equation \(A=0\), however, whose indicial function is of degree zero, cannot, by Theorem 2., have regular integrals. Consequently, by \Go{en-F09-s5}{§ 5}, \Go{en-F09-s2}{2}., the differential equation \(C\equiv AB=0\) has exactly \(\beta\) regular integrals.

The necessary and sufficient condition just found is most conveniently expressed with the help of the adjoint differential equation. Namely, if \(\Alpha\), \(\Beta\) and \(\Gamma\) are the adjoint differential expressions of \(A\), \(B\) and \(C\), then from the equation \(C\equiv AB\) it follows by the reciprocity theorem that
\[\Gamma\equiv\Beta\Alpha.\]
Further, by \Go{en-F09-s2}{§ 2} the indicial functions of \(A\) and \(\Alpha\) are of the same degree, and so both are constants. Thus the theorem holds\Fn{\emph{Thomé}, this Journal vol. 76, p. 285.}:

4. \emph{For a differential equation of order \(\gamma\) whose indicial function is of degree \(\beta\) to have exactly \(\beta\) regular integrals, it is necessary} \NFolio{F09}{332}\emph{and sufficient that the adjoint differential equation share all the integrals of a differential equation of order \((\gamma-\beta)\) whose indicial function is a constant.}

If, for example, \(\beta=\gamma-1\), so that \(C=0\) is to have exactly \(\gamma-1\) regular integrals, then \(h(\varrho)\) cannot be of a lower degree than \((\gamma-1)\), nor can it be of a higher one. For otherwise \(h(\varrho)\) would be of degree \(\gamma\), and all integrals of \(C=0\) would be regular. By the remarks I made at the beginning of this section about the form of the integrals of differential equations of the first order, we can therefore state the corollary\Fn{\emph{Thomé}, this Journal vol. 75, p. 278.}:

5. \emph{For the number of regular integrals of a linear differential equation of order \(\gamma\) to be exactly equal to \(\gamma-1\), it is necessary and sufficient that its indicial function be of degree \((\gamma-1)\), and that an integral of the form}
\[e^{\frac{c_n}{x^n}+\cdots+\frac{c_1}{x}}\sum\limits_{\nu}{}_0^{\infty}a_{\nu}x^{\varrho+\nu}\]
\emph{satisfy the adjoint differential equation.}

\Head{\SecMark{F09-s7}{§ 7}§ 7.}
Since no irreducible differential equations have presented themselves to us in the course of our investigation, it may not be superfluous to show that there are such things at all. Let \(h(x,\varrho)\) be a polynomial of degree \(\gamma\) in \(\varrho\) whose coefficients have the character of entire functions in the neighborhood of the origin and do not all vanish for \(x=0\). Then, as was shown in \Go{en-F09-s1}{§ 1}, there is a differential equation \(C=0\) of order \(\gamma\) whose characteristic function is \(C(x^{\varrho})=x^{\varrho}h(x,\varrho)\). Now let \(h(x,\varrho)=\sum h_{\nu}(\varrho)x^{\nu}\) be chosen so that \(h(\varrho)=1\) and \(h_1(\varrho)\) is of degree \(\gamma\). \(C\) then has the form
\[C_0y+C_1x^2Dy+C_2x^3D^2y+\cdots+C_{\gamma}x^{\gamma+1}D^{\gamma}y,\]
where \(C_0\) and \(C_{\gamma}\) do not vanish for \(x=0\). If this differential equation were reducible, there would be a differential equation \(B=0\) of lower order all of whose integrals it shared\Fn{This Journal vol. 76, p. 244 and p. 258.}, and we would have \(C\equiv AB\), where the orders \(\alpha\) and \(\beta\) of \(A\) and \(B\) are less than \(\gamma\), and \(\alpha+\beta=\gamma\). \NFolio{F09}{333}In the notation of \Go{en-F09-s3}{§ 3} we would then have
\[\sum h_{\nu}(\varrho)x^{\nu}=\sum f_{\lambda}(\varrho+\mu)g_{\mu}(\varrho)x^{\lambda+\mu},\]
and so
\[\begin{aligned}h(\varrho)&=f(\varrho)g(\varrho),\\h_1(\varrho)&=f(\varrho+1)g_1(\varrho)+g(\varrho)f_1(\varrho)\quad\text{and so on}.\end{aligned}\]
Since \(h(\varrho)\) is a constant, by the first equation \(f(\varrho)\) and \(g(\varrho)\) would be constants too, and hence by the second a polynomial \(h_1(\varrho)\) of degree \(\gamma\) would be equal to a polynomial whose degree does not exceed the greater of the two numbers \(\alpha\) and \(\beta\), which is impossible. With this, the existence of irreducible differential equations of arbitrary order is proved.

Berlin, April 22, 1875.

\UnitStart{F10}{1}{1877a. Pfaff's Problem}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 82 (1877), pp.~230–315}
\NFolio{F10}{230}\ChapTitle{On Pfaff's Problem}
\Center{(By Mr. \emph{Frobenius} in Zurich.)}
\ShortRule
\Head{\SecMark{F10-h769}{Introduction}Introduction.}
Following \emph{Jacobi}'s preliminary work (this Journal, vol. 2, p. 347; vol. 17, p. 128; vol. 29, p. 236), \emph{Pfaff}'s problem has been studied in detail chiefly by Mr. \emph{Natani} (this Journal, vol. 58, p. 301) and by \emph{Clebsch} (this Journal, vol. 60, p. 193, vol. 61, p. 146). In his first paper, \emph{Clebsch} reduces the solution of the problem to integrating several systems of homogeneous linear partial differential equations by an indirect method that, as he later says himself (vol. 61, p. 146), is not altogether suited to showing the nature of the equations in question in its true light. In his second paper he therefore attacked the problem by another, direct route, but treated only differential equations
\[X_1 dx_1 + X_2 dx_2 + \cdots + X_p dx_p = 0\]
for which the determinant of the quantities
\[a_{\alpha\beta} = \frac{\partial X_\alpha}{\partial x_\beta} - \frac{\partial X_\beta}{\partial x_\alpha}\]
is nonzero.

It seems to me desirable to settle by a similar direct method the more general case, too, in which this determinant vanishes along with a number of its minors, all the more so because for this case I cannot convince myself from the papers cited that the methods developed for integrating the \emph{Pfaff}ian differential equation really must lead to the goal. (Cf. \Go{en-F10-s22}{§ 22}, Note I, \Go{en-F10-s23}{§ 23}, Note I.) Under the hypothesis just mentioned, the very first step toward solving the problem leads not to a single homogeneous linear partial differential equation but to a system of several of them. Such a system must, however, satisfy certain integrability conditions if it is to have an integral other than a constant (cf., for example, \emph{Clebsch}, this Journal, vol. 65, p. 257). \emph{Clebsch} says (vol. 60, p. 196) that \NFolio{F10}{231}\emph{Natani}'s paper did not show how to find an integral of the simultaneous systems that arise, a criticism he later withdraws (vol. 61, p. 146, note). But when the determinant \(|a_{\alpha\beta}|\) vanishes, what I miss in both authors is a rigorous proof that the partial differential equations to be integrated are compatible.

\emph{Clebsch} distinguishes two cases in \emph{Pfaff}'s problem, which he calls the \emph{determinate} and the \emph{indeterminate}. The conditions for the first to occur were derived by \emph{Jacobi} (vol. 29, p. 242) and Mr. \emph{Natani} (vol. 58, p. 316). But \emph{Clebsch} did not correctly identify the criteria by which the two cases can be distinguished. He seems to have looked for the distinction in this: if the greatest order of the nonvanishing minors of the system \(a_{\alpha\beta}\) is \(2m\) (vol. 60, p. 208), then the determinate case occurs; but if that order is \(2m+1\) (loc. cit., p. 218), the indeterminate case occurs. I will show, however, that in a determinant in which all minors of the \((2m+2)\)\textsuperscript{nd} order are zero, all those of the \((2m+1)\)\textsuperscript{st} order must vanish as well. So if \emph{Clebsch}'s distinction were correct, the indeterminate case could not occur at all.

To integrate a first-order linear differential equation, \emph{Clebsch} reduces its left-hand side to a canonical form that stands out for its great formal simplicity. But in trying to justify the proposed canonical forms on intrinsic grounds (cf. \emph{Kronecker}, Berl. Monatsberichte 1874, January, über Schaaren von quadratischen Formen [on pencils of quadratic forms], p. 16), I came upon a new way of formulating \emph{Pfaff}'s problem, which I will explain first.

\Head{\SecMark{F10-s1}{§ 1. A new formulation of Pfaff's problem}§ 1. A new formulation of \emph{Pfaff}'s problem.}
In the first-order linear differential expression\FA{q-F10-1-1}
\[a_1 dx_1 + \cdots + a_n dx_n = \sum a dx,\tag{1.}\]
let \(a_1, \ldots a_n\) be given (analytic) functions of the independent variables \(x_1, \ldots x_n\). Since the investigation here is to be carried out in such generality that no special case is excluded, we may, for example, have \(a_n, \ldots a_{k+1}\) all zero and \(x_n, \ldots x_{k+1}\) absent from \(a_1, \ldots a_k\), so that \NFolio{F10}{232}the expression under consideration actually contains only \(k\) variables.

We transform the differential expression \Go{en-q-F10-1-1}{(1.)} by means of equations\FA{q-F10-1-2}
\[x_\alpha = \varphi_\alpha(x'_1, \ldots x'_n), \qquad (\alpha = 1, \ldots n)\tag{2.}\]
that do not restrict the variation of \(x_1, \ldots x_n\), so that in these equations \(\varphi_1, \ldots \varphi_n\) are \(n\) independent (analytic) functions of \(x'_1, \ldots x'_n\). Conversely, then,\FA{q-F10-1-2s}
\[x'_\alpha = \varphi'_\alpha(x_1, \ldots x_n)\tag{2*.}\]
are also \(n\) independent functions of \(x_1, \ldots x_n\). If we set
\[x_{\alpha\beta} = \frac{\partial x_\alpha}{\partial x'_\beta}, \quad x'_{\alpha\beta} = \frac{\partial x'_\alpha}{\partial x_\beta},\]
then\FA{q-F10-1-3}
\[dx_\alpha = \sum\limits_{\beta} x_{\alpha\beta} dx'_\beta\tag{3.}\]
and\FA{q-F10-1-3s}
\[dx'_\alpha = \sum\limits_{\beta} x'_{\alpha\beta} dx_\beta, \tag{3*.}\]
and substitutions \Go{en-q-F10-1-2}{(2.)} and \Go{en-q-F10-1-3}{(3.)} turn the differential expression \Go{en-q-F10-1-1}{(1.)} into another of the form\FA{q-F10-1-1s}
\[a'_1 dx'_1 + \cdots + a'_n dx'_n = \sum a' dx',\tag{1*.}\]
in which \(a'_1, \ldots a'_n\) are functions of the new variables \(x'_1, \ldots x'_n\), while the inverse substitutions \Go{en-q-F10-1-2s}{(2*.)} and \Go{en-q-F10-1-3s}{(3*.)} turn the differential expression \Go{en-q-F10-1-1s}{(1*.)} into \Go{en-q-F10-1-1}{(1.)}.

Two first-order linear differential expressions that can be transformed into each other in this way will be called \emph{equivalent}.

It might seem more general to call two differential expressions \Go{en-q-F10-1-1}{(1.)} and \Go{en-q-F10-1-1s}{(1*.)}, in which the number of quantities \(x\) need not equal the number of quantities \(x'\), equivalent if relations can be set up between the mutually independent variables \(x\) and the likewise mutually independent variables \(x'\) such that the following holds identically:\FA{q-F10-1-4}
\[\sum a dx = \sum a' dx'.\tag{4.}\]
But it is easy to show that two differential expressions equivalent by this definition can always also be transformed into each other by substitutions of the form \Go{en-q-F10-1-2}{(2.)} and \Go{en-q-F10-1-3}{(3.)}. For if, say, the number \(k\) of the variables \(x\) is smaller than the number \(n\) of the variables \(x'\), we add to the former \(n-k\) new independent variables that do not occur in the differential expression \Go{en-q-F10-1-1}{(1.)}. The \NFolio{F10}{233}relations between the variables \(x\) and \(x'\) must not restrict the variation of the quantities \(x\) (nor that of the quantities \(x'\)). Thus no equation free of the quantities \(x'\) (or \(x\)), relating only the variables \(x\) (or \(x'\)), may be deduced from them. If these relations, of which let \(p\) be independent, make equation \Go{en-q-F10-1-4}{(4.)} an identity, it remains an identity when we add another \(n-p\) relations (say, linear ones). These can always be chosen (most simply in the form \(x_\alpha=x'_\beta\)) so that, together with the \(p\) given relations, they do not restrict the variation of the \(n\) quantities \(x\) (or \(x'\)). If we solve the \(n\) equations so formed for one of the two systems of variables, the transformation equations take the form \Go{en-q-F10-1-2}{(2.)} or \Go{en-q-F10-1-2s}{(2*.)}.

Conversely, if \Go{en-q-F10-1-1}{(1.)} and \Go{en-q-F10-1-1s}{(1*.)} denote two \emph{given} differential expressions, we now set ourselves the problem of deciding whether they are equivalent or not, and, if they are, the further problem of finding all the substitutions that turn one into the other.

\Head{\SecMark{F10-s2}{§ 2. The bilinear covariant}§ 2. The bilinear covariant.}
If the differential expressions \Go{en-q-F10-1-1}{(1.)} and \Go{en-q-F10-1-1s}{(1*.)} are equivalent and are transformed into one another by substitutions \Go{en-q-F10-1-2}{(2.)} or \Go{en-q-F10-1-2s}{(2*.)}, then equation \Go{en-q-F10-1-4}{(4.)} must still hold if we take \(x_1, \ldots x_n\) to be arbitrary functions of one or more independent variables \(u,\penalty300  v,\penalty300  \ldots\) and \(x'_1, \ldots x'_n\) to be the functions of the same variables determined by equations \Go{en-q-F10-1-2s}{(2*.)}.

We must therefore have
\[\sum a\frac{\partial x}{\partial u}=\sum a'\frac{\partial x'}{\partial u},\quad \sum a\frac{\partial x}{\partial v}=\sum a'\frac{\partial x'}{\partial v},\]
and hence also
\[\frac{\partial}{\partial v}\left(\sum a\frac{\partial x}{\partial u}\right)-\frac{\partial}{\partial u}\left(\sum a\frac{\partial x}{\partial v}\right)=\frac{\partial}{\partial v}\left(\sum a'\frac{\partial x'}{\partial u}\right)-\frac{\partial}{\partial u}\left(\sum a'\frac{\partial x'}{\partial v}\right),\]
or, on carrying out the calculation,
\[\sum\limits_{\alpha,\beta}\left(\frac{\partial a_\alpha}{\partial x_\beta}-\frac{\partial a_\beta}{\partial x_\alpha}\right)\frac{\partial x_\alpha}{\partial u}\frac{\partial x_\beta}{\partial v}=\sum\limits_{\alpha,\beta}\left(\frac{\partial a'_\alpha}{\partial x'_\beta}-\frac{\partial a'_\beta}{\partial x'_\alpha}\right)\frac{\partial x'_\alpha}{\partial u}\frac{\partial x'_\beta}{\partial v}.\]

If we set
\[\begin{aligned}\frac{\partial x_\alpha}{\partial u}&=u_\alpha,&\frac{\partial x_\alpha}{\partial v}&=v_\alpha,\quad\ldots\\ \frac{\partial x'_\alpha}{\partial u}&=u'_\alpha,&\frac{\partial x'_\alpha}{\partial v}&=v'_\alpha,\quad\ldots,\end{aligned}\]
\NFolio{F10}{234}then \(u_\alpha,\penalty300  v_\alpha,\penalty300  \ldots\) may be treated as entirely arbitrary variables, wholly independent of the other quantities that occur. The simplest way to see this is to take for \(x_\alpha\) the linear function \(u_\alpha u+v_\alpha v+\cdots\) with arbitrary constants \(u_\alpha,\penalty300  v_\alpha,\penalty300  \ldots\). By equations \Go{en-q-F10-1-3}{(3.)} and \Go{en-q-F10-1-3s}{(3*.)} they are related to \(u'_\alpha,\penalty300  v'_\alpha,\penalty300  \ldots\) by the equations\FA{q-F10-2-5}
\[u_\alpha=\sum\limits_{\beta}x_{\alpha\beta}u'_\beta,\quad v_\alpha=\sum\limits_{\beta}x_{\alpha\beta}v'_\beta,\quad\ldots\tag{5.}\]
and\FA{q-F10-2-5s}
\[u'_\alpha=\sum\limits_{\beta}x'_{\alpha\beta}u_\beta,\quad v'_\alpha=\sum\limits_{\beta}x'_{\alpha\beta}v_\beta,\quad\ldots\qquad(\alpha=1, 2, \ldots n). \tag{5*.}\]
If, further, we set for brevity
\[a_{\alpha\beta}=\frac{\partial a_\alpha}{\partial x_\beta}-\frac{\partial a_\beta}{\partial x_\alpha},\quad a'_{\alpha\beta}=\frac{\partial a'_\alpha}{\partial x'_\beta}-\frac{\partial a'_\beta}{\partial x'_\alpha}, \tag{6.}\]
the formulas we have derived show that substitutions \Go{en-q-F10-2-5}{(5.)} or \Go{en-q-F10-2-5s}{(5*.)} give not only\FA{q-F10-2-7}
\[\sum a_\alpha u_\alpha=\sum a'_\alpha u'_\alpha, \tag{7.}\]
but also, at the same time,\FA{q-F10-2-8}
\[\sum a_{\alpha\beta}u_\alpha v_\beta=\sum a'_{\alpha\beta}u'_\alpha v'_\beta.\tag{8.}\]
These equations become identities under substitutions \Go{en-q-F10-2-5}{(5.)} or \Go{en-q-F10-2-5s}{(5*.)} when the variables \(x_1, \ldots x_n\) and \(x'_1, \ldots x'_n\) and their functions \(a_\alpha,\penalty300  a'_\alpha,\penalty300  a_{\alpha\beta},\penalty300  a'_{\alpha\beta},\penalty300  x_{\alpha\beta},\penalty300  x'_{\alpha\beta}\) are all expressed in terms of \(u,\penalty300  v,\penalty300  \ldots\), and hence they are identities too if functions of any other variables are substituted in turn for \(u,\penalty300  v,\penalty300  \ldots\). If we now take the number of independent variables \(u,\penalty300  v,\penalty300  \ldots\) to be \(n\) and take \(x_1, \ldots x_n\) to be independent functions of them, then conversely \(u,\penalty300  v,\penalty300  \ldots\) can in turn be expressed as functions of \(x_1, \ldots x_n\). The quantities \(a_\alpha,\penalty300  a_{\alpha\beta},\penalty300  x'_{\alpha\beta}\) then become the given functions of \(x_1, \ldots x_n\) again; but the quantities \(a'_\alpha,\penalty300  a'_{\alpha\beta},\penalty300  x_{\alpha\beta}\) must be expressed as functions of \(x_1, \ldots x_n\) using equations \Go{en-q-F10-1-2s}{(2*.)} if equations \Go{en-q-F10-2-7}{(7.)} and \Go{en-q-F10-2-8}{(8.)} are to become identities under substitutions \Go{en-q-F10-2-5}{(5.)} or \Go{en-q-F10-2-5s}{(5*.)}.

A necessary condition for the differential expressions \Go{en-q-F10-1-4}{(4.)} to be equivalent, then, is the algebraic equivalence of the forms \Go{en-q-F10-2-7}{(7.)} and \Go{en-q-F10-2-8}{(8.)}. But we will see that it is also sufficient.

The quantities \(u_1, \ldots u_n\) and \(v_1, \ldots v_n\) plainly denote the ratios of the differentials of the variables \(x_1, \ldots x_n\) taken in two different directions. Thus, with \(d\) and \(\delta\) denoting differentials \NFolio{F10}{235}in different directions, we have
\[\sum a_{\alpha\beta}dx_\alpha\delta x_\beta=\sum a'_{\alpha\beta}dx'_\alpha\delta x'_\beta,\]
and so we will call the bilinear differential expression
\[\delta(\sum a\,dx)-d(\sum a\,\delta x)=\sum(\delta a\,dx-da\,\delta x)=\sum a_{\alpha\beta}dx_\alpha\delta x_\beta\tag{9.}\]
the \emph{bilinear covariant} of the differential expression \Go{en-q-F10-1-1}{(1.)}. (Cf. \emph{Lipschitz}, this Journal, vol. 70, p. 73.)

The whole investigation now falls into two parts. First we must investigate the necessary and sufficient conditions for the algebraic equivalence of two pairs of forms, each consisting of a linear form and an alternating bilinear form. Then we must determine whether further analytic conditions are needed for two given linear differential expressions (and hence also their bilinear covariants) to be transformed into one another. (Cf. \emph{Christoffel}, this Journal, vol. 70, p. 60.) In the first investigation, then, our main concern for two equivalent pairs of forms must be to find \emph{all} the substitutions that turn one into the other. For only then will we be able to decide whether among them there are any that can transform two differential expressions \Go{en-q-F10-1-1}{(1.)} and \Go{en-q-F10-1-1s}{(1*.)} into one another.

We therefore put two preparatory sections before the main investigation: an algebraic one on the equivalence of the pairs of forms just mentioned, and an analytic one on the integrability conditions for a system of first-order linear differential equations.

\ShortRule
\NFolio{F10}{236}\Head{\SecMark{F10-h789}{On linear equations and alternating bilinear forms}On linear equations and alternating bilinear forms.}
\Head{\SecMark{F10-s3}{§ 3. On adjoint systems of homogeneous linear equations}§ 3. On adjoint systems of homogeneous linear equations.}
Let there be given \(m\) independent homogeneous linear equations\FA{q-F10-3-10}
\[a_1^{(\mu)}u_1+\cdots+a_n^{(\mu)}u_n=0,\qquad(\mu=1, \ldots m)\tag{10.}\]
in the \(n(>m)\) unknowns \(u_1, \ldots u_n\). If
\[a_1u_1+\cdots+a_nu_n=0\]
is any linear combination of them, we count it as part of the system \Go{en-q-F10-3-10}{(10.)} as well. This system can also be replaced by \(m\) independent linear combinations of its equations. Under such a change, the determinants of the \(m\)\textsuperscript{th} order that can be formed from the coefficients \(a_\alpha^{(\mu)}\), and that do not all vanish because the equations are independent, are all multiplied by the same nonzero factor.

If \(A_1, \ldots A_n\) and \(B_1, \ldots B_n\) are any two \emph{particular} solutions of equations \Go{en-q-F10-3-10}{(10.)}, then \(aA_1+bB_1, \ldots aA_n+bB_n\) is also a solution. Several particular solutions
\[A_1^{(\varkappa)},\quad\ldots\quad A_n^{(\varkappa)},\qquad(\varkappa=1, \ldots k)\]
will therefore be called \emph{independent} or \emph{distinct} if \(c_1A_\alpha^{(1)}+\cdots+c_kA_\alpha^{(k)}\) cannot vanish for \(\alpha=1, \ldots n\) without \(c_1, \ldots c_k\) all being zero, in other words, if the \(k\) linear forms \(A_1^{(\varkappa)}u_1+\cdots+A_n^{(\varkappa)}u_n\) are independent.

Since the determinants of the \(m\)\textsuperscript{th} order formed from the quantities \(a_\alpha^{(\mu)}\) do not all vanish, the quantities \(U_\alpha^{(\nu)}\) can be chosen so that the determinant
\[D=\begin{vmatrix}a_1^{(1)}&\ldots&a_n^{(1)}\\ \dots&\dots&\dots\\ a_1^{(m)}&\ldots&a_n^{(m)}\\ U_1^{(1)}&\ldots&U_n^{(1)}\\ \dots&\dots&\dots\\ U_1^{(n-m)}&\ldots&U_n^{(n-m)}\end{vmatrix}\]
is nonzero. If we denote the coefficient of \(U_\alpha^{(\nu)}\) in \(D\) by \(A_\alpha^{(\nu)}\), then\FA{q-F10-3-11}
\[a_1^{(\mu)}A_1^{(\nu)}+\cdots+a_n^{(\mu)}A_n^{(\nu)}=0,\qquad(\mu=1, \ldots m; \nu=1, \ldots n-m), \tag{11.}\]
and hence\FA{q-F10-3-12}
\[A_1^{(\nu)}, \ldots A_n^{(\nu)},\qquad(\nu=1, \ldots n-m)\tag{12.}\]
are \(n-m\) solutions of equations \Go{en-q-F10-3-10}{(10.)}.

\NFolio{F10}{237}If \(\varkappa,\penalty300  \ldots \lambda,\penalty300  \varrho,\penalty300  \ldots \sigma\) is a positive permutation of the numbers \(1, \ldots n\), then the determinant of the \(m\)\textsuperscript{th} order \(\sum \pm a^{(1)}_{\varkappa} \ldots a^{(m)}_{\lambda}\) and the determinant of the \((n-m)\)\textsuperscript{th} order \(\sum \pm A^{(1)}_{\varrho} \ldots A^{(n-m)}_{\sigma}\) will be called \emph{complementary} determinants of the two systems of elements \(a^{(\mu)}_{\alpha}\) and \(A^{(\nu)}_{\alpha}\). By a well-known theorem, the latter determinant is the product of the former and \(D^{n-m-1}\). The determinants of the \(m\)\textsuperscript{th} order of the system \(a^{(\mu)}_{\alpha}\) are therefore in the same ratios as the complementary determinants of the \((n-m)\)\textsuperscript{th} order of the system \(A^{(\nu)}_{\alpha}\). Since the determinants of the \(m\)\textsuperscript{th} order of the system \(a^{(\mu)}_{\alpha}\) do not all vanish, and \(D\) is nonzero, the determinants of the \((n-m)\)\textsuperscript{th} order of the system \(A^{(\nu)}_{\alpha}\) are not all zero either, and hence the \(n-m\) solutions \Go{en-q-F10-3-12}{(12.)} are independent.

But equations \Go{en-q-F10-3-10}{(10.)} cannot have more than \(n-m\) distinct solutions. For if \(B^{(\nu)}_1,\penalty300  \ldots B^{(\nu)}_n (\nu = 1,\penalty300  \ldots n-m+1)\) are \(n-m+1\) solutions, and if \(c_1 B^{(1)}_{\alpha} + \cdots + c_{n-m+1} B^{(n-m+1)}_{\alpha} = B_{\alpha}\), then \(B_1, \ldots B_n\) is also a solution. Among the determinants of the \(m\)\textsuperscript{th} order of the system \(a^{(\mu)}_{\alpha}\), let, say, \(M = \sum \pm a^{(1)}_1 \ldots a^{(m)}_m\) be nonzero. We can choose the constants \(c_1, \ldots c_{n-m+1}\) so that any \(n-m\) of the quantities \(B_1, \ldots B_n\) are zero, since \(n-m\) homogeneous linear equations in \(n-m+1\) unknowns \(c_1, \ldots c_{n-m+1}\) always admit a solution. But if we set \(B_{m+1} = \cdots = B_n = 0\), the \(m\) linear equations \(a^{(\mu)}_1 B_1 + \cdots + a^{(\mu)}_m B_m = 0\) with nonvanishing determinant \(M\) imply that \(B_1 = \cdots = B_m = 0\) as well. Consequently the \(n-m+1\) solutions \(B^{(\nu)}_1, \ldots B^{(\nu)}_n\) are not independent. Thus \(m\) independent homogeneous linear equations in \(n\) unknowns have exactly \(n-m\) distinct solutions, and hence any \(m\) homogeneous linear equations in \(n\) unknowns have at least \(n-m\) distinct solutions.

If \(c_1, \ldots c_{n-m}\) are \emph{arbitrary constants}, then
\[A_1 = \sum c_{\nu} A^{(\nu)}_1, \quad \ldots \quad A_n = \sum c_{\nu} A^{(\nu)}_n\]
will be called the \emph{most general solution} of equations \Go{en-q-F10-3-10}{(10.)}. We can get every particular solution from it by giving the arbitrary constants definite values. Thus if \(B^{(\nu)}_1,\penalty300  \ldots B^{(\nu)}_n (\nu = 1,\penalty300  \ldots n-m)\) are any \(n-m\) distinct solutions, then \(B^{(\nu)}_{\alpha} = c_{\nu,1} A^{(1)}_{\alpha} + \cdots + c_{\nu,n-m} A^{(n-m)}_{\alpha}\), and the determinants of the \((n-m)\)\textsuperscript{th} order of the system \(B^{(\nu)}_{\alpha}\) differ from the corresponding ones of the system \(A^{(\nu)}_{\alpha}\) only by the nonzero factor \(|c_{\varrho\sigma}|\). They are therefore in the same ratios as the complementary determinants of the \(m\)\textsuperscript{th} order of the system \(a^{(\mu)}_{\alpha}\).

\NFolio{F10}{238}Let the quantities \Go{en-q-F10-3-12}{(12.)} now denote any \(n-m\) distinct solutions of equations \Go{en-q-F10-3-10}{(10.)}. Then\FA{q-F10-3-13}
\[A^{(\nu)}_1 u_1 + \cdots + A^{(\nu)}_n u_n = 0\tag{13.}\]
are \(n-m\) independent homogeneous linear equations in the unknowns \(u_1, \ldots u_n\), and by relations \Go{en-q-F10-3-11}{(11.)},
\[a^{(\mu)}_1, \ldots a^{(\mu)}_n \qquad (\mu = 1, \ldots m)\tag{14.}\]
are \(m\) distinct solutions of these equations. The two systems of linear equations \Go{en-q-F10-3-10}{(10.)} and \Go{en-q-F10-3-13}{(13.)}, and likewise the systems of their coefficients \(a^{(\mu)}_{\alpha}\) and \(A^{(\nu)}_{\alpha}\), will be called \emph{associated} with one another or \emph{adjoint}. Between their most general solutions we have the relation
\[a_1 A_1 + \cdots + a_n A_n = 0. \tag{11*.}\]
The coefficients of either system of equations are the solutions of the other. The determinants of the \(m\)\textsuperscript{th} order of the system \(a^{(\mu)}_{\alpha}\) are in the same ratios as the complementary determinants of the \((n-m)\)\textsuperscript{th} order of the associated system \(A^{(\nu)}_{\alpha}\). More generally, we can show that if \(k > n-m\), every minor of the \((n-k)\)\textsuperscript{th} order formed from \(n-k\) \((< m)\) columns of the system \(a^{(\mu)}_{\alpha}\) is, up to a power of \(D\), a homogeneous linear function of the determinants of the \((n-m)\)\textsuperscript{th} order formed from the remaining \(k\) columns of the associated system \(A^{(\nu)}_{\alpha}\)\Fn{If the \(m\) linear forms \Go{en-q-F10-3-10}{(10.)} are transformed by any linear substitution and the \(n-m\) linear forms \Go{en-q-F10-3-13}{(13.)} by the transposed substitution, we again get two systems of associated linear forms.}.

If, in the system of \(n-m\) distinct solutions \Go{en-q-F10-3-12}{(12.)} of equations \Go{en-q-F10-3-10}{(10.)}, we look not at the values of all the unknowns but only at those of a certain number \(u_1, \ldots u_k\), the question is whether the solutions
\[A^{(\nu)}_1, \quad \ldots \quad A^{(\nu)}_k \qquad (\nu = 1, \ldots n-m)\tag{\(\alpha\).}\]
are also independent. This question has meaning only if \(k \geq n-m\). The conditions under which these solutions are then not independent follow at once from the last theorem, but they are also easily derived directly. If \(A_{\alpha} = \sum\limits_{\nu} c_{\nu} A^{(\nu)}_{\alpha}\), then \(A_1, \ldots A_n\) is a solution of equations \Go{en-q-F10-3-10}{(10.)}. Since the solutions (\(\alpha\).) are not independent, we can choose the constants \(c_1, \ldots c_{n-m}\) so that \(A_1, \ldots A_k\) are zero. Consequently the quantities \(A_{k+1}, \ldots A_n\) satisfy the equations
\[a^{(\mu)}_{k+1} u_{k+1} + \cdots + a^{(\mu)}_n u_n = 0 \qquad (\mu = 1, \ldots m)\tag{\(\beta\).}\]
\NFolio{F10}{239}and, since the solutions \Go{en-q-F10-3-12}{(12.)} are independent, are not all zero. Hence in the system of elements
\[\left\{\begin{array}{ccc} a^{(1)}_{k+1} & \ldots & a^{(1)}_n \\ \dots & \dots & \dots \\ a^{(m)}_{k+1} & \ldots & a^{(m)}_n\end{array}\right. \tag{\(\gamma\).}\]
all minors of the \((n-k)\)\textsuperscript{th} order must vanish.

Conversely, if all the determinants of the \((n-k)\)\textsuperscript{th} order in the system (\(\gamma\).) vanish, then in \emph{every} system of \(n-m\) distinct solutions the values of the first \(k\) unknowns are not independent. For under that hypothesis equations (\(\beta\).) are compatible with one another (cf. \Go{en-F10-s4}{§ 4}.), so we can get a particular solution of equations \Go{en-q-F10-3-10}{(10.)} by setting \(A_1 = \cdots = A_k = 0\) and determining \(A_{k+1}, \ldots A_n\) from equations (\(\beta\).). Since this particular solution must be expressible in terms of any system \Go{en-q-F10-3-12}{(12.)} of \(n-m\) distinct solutions, the constants \(c_1, \ldots c_{n-m}\) can be chosen so that \(c_1 A^{(1)}_{\alpha} + \cdots + c_{n-m} A^{(n-m)}_{\alpha}\) vanishes for \(\alpha = 1, \ldots k\).

\Head{\SecMark{F10-s4}{§ 4. On the relations among the minors of a system of elements}§ 4.}
\Head{On the relations among the minors of a system of elements.}
In the system of elements \(a_{\alpha\beta}\), arranged in rows and columns, the numbers of which need not be equal, let a minor of the \(m\)\textsuperscript{th} order, say \(M = \sum \pm a_{11} \ldots a_{mm}\), be nonzero. Then, by a theorem of Mr. \emph{Kronecker} (\emph{Baltzer}, Det. § 4, 7; this Journal, vol. 72, p. 152), for all minors of the \((m+1)\)\textsuperscript{st} order to vanish, all that is needed is that those be zero whose elements are found by adjoining to the elements of \(M\) those of any row and column of the system \(a_{\alpha\beta}\), that is, all determinants
\[\begin{vmatrix} a_{11} & \ldots & a_{1m} & a_{1\sigma} \\ \dots & \dots & \dots & \dots \\ a_{m1} & \ldots & a_{mm} & a_{m\sigma} \\ a_{\varrho 1} & \ldots & a_{\varrho m} & a_{\varrho\sigma} \end{vmatrix},\]
where we need only let \(\varrho\) and \(\sigma\) run through all pairs of numbers greater than \(m\).

\NFolio{F10}{240}Then
\[\begin{vmatrix} a_{11} & \ldots & a_{1m} & a_{11} A_1 + \cdots + a_{1n} A_n \\ \dots & \dots & \dots & \dots \\ a_{m1} & \ldots & a_{mm} & a_{m1} A_1 + \cdots + a_{mn} A_n \\ a_{\alpha 1} & \ldots & a_{\alpha m} & a_{\alpha 1} A_1 + \cdots + a_{\alpha n} A_n \end{vmatrix} = 0,\]
the determinant being a homogeneous linear function of \(A_1, \ldots A_n\) whose coefficients vanish, some identically and the rest by hypothesis. (\emph{Kronecker}, \emph{Baltzer}, Det. § 8, 3).

Now if \(A_1, \ldots A_n\) is a solution of the equations
\[a_{\mu 1} u_1 + \cdots + a_{\mu n} u_n = 0, \qquad (\mu = 1, \ldots m),\tag{\(\alpha\).}\]
the equation above reduces to \(M(a_{\alpha 1} A_1 + \cdots + a_{\alpha n} A_n) = 0\). Since \(M\) is nonzero, it follows that all solutions of equations (\(\alpha\).) must also satisfy the equations
\[a_{\alpha 1} u_1 + \cdots + a_{\alpha n} u_n = 0 \qquad (\alpha = 1, \ldots m, \; m+1, m+2, \ldots).\tag{\(\beta\).}\]
But since the \(m\) independent equations (\(\alpha\).) have \(n-m\) distinct solutions, equations (\(\beta\).) also have \(n-m\) independent solutions.

Conversely, if more than \(m\) equations in \(n\) \((> m)\) variables have \(n-m\) distinct solutions, then all minors of the \((m+1)\)\textsuperscript{st} order in the system of coefficients must vanish. For take any \(m+1\) of these equations. If the determinants of the \((m+1)\)\textsuperscript{st} order formed from their coefficients did not all vanish, so that the equations were independent, they could have no more than \(n-m-1\) distinct solutions.

Now let \(A^{(\nu)}_1, \ldots A^{(\nu)}_n\) \((\nu = 1, \ldots n-m)\) be any \(n-m\) distinct solutions of equations (\(\alpha\).), and thus of equations (\(\beta\).) as well. If we pick any \(m\) of these equations, they are either independent or not. In the former case the determinants of the \(m\)\textsuperscript{th} order that can be formed from their coefficients are in the same ratios as the complementary determinants of the \((n-m)\)\textsuperscript{th} order of the solutions \(A^{(\nu)}_{\alpha}\). But the same theorem holds in the other case, too, since then the minors of the \(m\)\textsuperscript{th} order of the coefficients all vanish. We draw the following conclusion: (Cf. \emph{Kronecker}, Berl. Monatsberichte, 1874, April, Ueber die congruenten Transf. etc. [On congruent transformations, etc.], last page.)

I. \emph{In a system of elements in which all minors of the \((m+1)\)\textsuperscript{st} order vanish, any \(m\) rows yield} \NFolio{F10}{241}\emph{minors of the \(m\)\textsuperscript{th} order in the same ratios as the corresponding minors of the \(m\)\textsuperscript{th} order formed from any \(m\) other rows.}

Here determinants of the \(m\)\textsuperscript{th} order are called corresponding if they are formed from the same \(m\) columns (in the same order). Thus if \(P\) and \(Q\) are two determinants of the \(m\)\textsuperscript{th} order formed from \(m\) specified rows, and \(P'\) and \(Q'\) are the corresponding ones formed from any \(m\) other rows, then \(PQ' = P'Q\). So if \(P'\) and \(Q\) are both nonzero, \(P\) cannot vanish either. This gives the theorem:

II. \emph{If it is possible to choose \(m\) rows and \(m\) columns from a system of elements in which all minors of the \((m+1)\)\textsuperscript{st} order vanish, so that neither the \(m\) rows nor the \(m\) columns have all their minors of the \(m\)\textsuperscript{th} order equal to zero, then the minor of the \(m\)\textsuperscript{th} order common to these rows and columns must also be nonzero.}

This theorem can also be derived as follows. Let all minors of the \((m+1)\)\textsuperscript{st} order in the system of elements \(a_{\alpha\beta}\) be zero. Let also \(M = \sum \pm a_{11} \ldots a_{mm} = 0\). But suppose that the first \(m\) rows also contain a nonzero determinant of the \(m\)\textsuperscript{th} order. By this last hypothesis, every set of values of \(u_1, \ldots u_n\) that satisfies equations (\(\alpha\).) must also satisfy equations (\(\beta\).). Now we can satisfy equations (\(\alpha\).) by setting \(u_{m+1} = \cdots = u_n = 0\) and determining \(u_1, \ldots u_m\) from the equations \(a_{\mu 1}u_1 + \cdots + a_{\mu m}u_m = 0\) \((\mu = 1, \ldots m)\), which are compatible with one another by the hypothesis \(M = 0\). Since the values found in this way also satisfy equations (\(\beta\).), we must have
\[a_{\alpha 1}u_1 + \cdots + a_{\alpha m}u_m = 0 \qquad (\alpha = 1, \ldots m, m+1, m+2, \ldots).\]
Consequently all determinants of the \(m\)\textsuperscript{th} order in the system
\[a_{\alpha 1}, \ldots a_{\alpha m} \qquad (\alpha = 1, \ldots m, m+1, m+2, \ldots)\]
must vanish. If, then, the determinants of the \(m\)\textsuperscript{th} order in this system are not all zero, we may conclude, conversely, that \(M\) must be nonzero, which proves Theorem II.

Suppose now that the system \(a_{\alpha\beta}\) has equally many rows and columns and is symmetric \((a_{\alpha\beta} = a_{\beta\alpha})\) or alternating \((a_{\alpha\beta} = -a_{\beta\alpha}, a_{\alpha\alpha} = 0)\). Then the minors of the \(m\)\textsuperscript{th} order formed from any \(m\) \NFolio{F10}{242}rows are equal, in the corresponding order and up to sign, to those formed from the \(m\) columns bearing the same indices. Thus if we call a minor whose diagonal consists only of elements of the diagonal of the whole determinant a principal minor, Theorem II gives the following consequence:

III. \emph{If all minors of the \((m+1)\)\textsuperscript{st} order vanish in the determinant of a symmetric or an alternating system, then in every set of \(m\) rows in which some minor of the \(m\)\textsuperscript{th} order does not vanish, the principal minor must also be nonzero.}

Thus in every set of \(m\) rows in which the principal minor is zero, all the other minors of the \(m\)\textsuperscript{th} order must vanish as well. This always happens if the system \(a_{\alpha\beta}\) is alternating and \(m\) is odd. For then the principal minors of the \(m\)\textsuperscript{th} order are skew determinants of odd order, and so are identically zero. This gives the theorems:

IV. \emph{If \(m\) is the greatest order of a nonvanishing minor in a skew determinant, then \(m\) is necessarily even, and among the nonvanishing minors of the \(m\)\textsuperscript{th} order there are principal minors as well.}

V. \emph{If all minors of the \(2r\)\textsuperscript{th} order of a skew determinant vanish, then all those of the \((2r-1)\)\textsuperscript{st} order are zero as well.}

Since these properties of skew determinants are very important for the investigations that follow, we will derive them by another route as well.

\Head{\SecMark{F10-s5}{§ 5. Skew determinants}§ 5.}
\Head{Skew determinants.}
If \(A_{\alpha\beta}\) is the coefficient of \(a_{\alpha\beta}\) in the vanishing determinant \(M = \sum \pm a_{11} \ldots a_{mm}\), then \(A_{\alpha\alpha}A_{\beta\beta} = A_{\alpha\beta}A_{\beta\alpha}\). Now if \(M\) is a skew determinant and \(m\) is an even number \((= 2r)\), then \(A_{\alpha\beta} = -A_{\beta\alpha}\) and \(A_{\alpha\alpha} = A_{\beta\beta} = 0\). Hence \(A_{\alpha\beta} = 0\). Or:

The determinant \(M\) is the square of a polynomial in \(a_{\alpha\beta}\). So if it is zero, it vanishes to second order, and hence its derivative also satisfies \(\frac{\partial M}{\partial a_{\alpha\beta}} = 2A_{\alpha\beta} = 0\). Thus if a skew \NFolio{F10}{243}determinant of order \(2r\) vanishes, all its minors of order \((2r-1)\) are zero as well.

Following \emph{Jacobi}, we denote by \((1,\penalty300  2,\penalty300  \ldots m)\) the (\emph{Pfaff}ian) expression whose square is the determinant \(M\) and in which the term \(a_{12}a_{34} \ldots a_{m-1,m}\) has coefficient \(+1\). For such expressions a theorem holds that is quite analogous to Mr. \emph{Kronecker}'s theorem on determinants:

I. \emph{If the Pfaffian expression of degree \(r\), \((1,\penalty300  2,\penalty300  \ldots 2r)\), is nonzero, but all the expressions of degree \((r+1)\) obtained from \((1,\penalty300  2,\penalty300  \ldots 2r,\penalty300  \varrho,\penalty300  \sigma)\) by taking all distinct pairs of unequal numbers greater than \(2r\) for \(\varrho\), \(\sigma\) vanish, then all expressions \((\alpha,\penalty300  \beta,\penalty300  \gamma \ldots)\) of degree \((r+1)\) vanish.}

This theorem follows from the more general theorem:

II. \emph{If in a skew determinant a principal minor of order \(2r\) is nonzero, but all the principal minors of order \((2r+2)\) obtained from it by adding any two rows and the columns with the same indices vanish, then all minors of order \((2r+1)\) vanish.}

Let \(m = 2r\), let \(M = \sum \pm a_{11} \ldots a_{mm} = (1,\penalty300  2,\penalty300  \ldots m)^2\) be nonzero, and suppose that for all distinct pairs of unequal numbers \(\varrho\), \(\sigma\) greater than \(2r\) we have
\[\begin{vmatrix} a_{11} & \ldots & a_{1m} & a_{1\varrho} & a_{1\sigma} \\ \dots & \dots & \dots & \dots & \dots \\ a_{m1} & \ldots & a_{mm} & a_{m\varrho} & a_{m\sigma} \\ a_{\varrho 1} & \ldots & a_{\varrho m} & a_{\varrho\varrho} & a_{\varrho\sigma} \\ a_{\sigma 1} & \ldots & a_{\sigma m} & a_{\sigma\varrho} & a_{\sigma\sigma} \end{vmatrix} = (1, 2, \ldots m, \varrho, \sigma)^2 = 0.\]

Since the order \(2r+2\) of this vanishing skew determinant is even, by the theorem proved above all its minors of order \((2r+1)\) are zero as well. For example, the coefficient of \(a_{\sigma\varrho}\) is
\[\begin{vmatrix} a_{11} & \ldots & a_{1m} & a_{1\sigma} \\ \dots & \dots & \dots & \dots \\ a_{m1} & \ldots & a_{mm} & a_{m\sigma} \\ a_{\varrho 1} & \ldots & a_{\varrho m} & a_{\varrho\sigma} \end{vmatrix} = 0,\]
if \(\varrho\) differs from \(\sigma\). If \(\varrho = \sigma\), this determinant vanishes identically. By Mr. \emph{Kronecker}'s theorem, however, it follows \NFolio{F10}{244}from this that all minors of order \((2r+1)\) vanish. Hence all minors of order \((2r+2)\) vanish as well, and consequently so do the square roots of the principal minors of order \((2r+2)\), the \emph{Pfaff}ian expressions of degree \((r+1)\), \((\alpha,\penalty300  \beta,\penalty300  \gamma \ldots)\).

It follows further that if all principal minors of order \((2r+2)\) vanish, so do all minors of order \((2r+1)\), provided that some principal minor of order \(2r\) is nonzero. If no principal minor of order \(2r\) were nonzero but some principal minor of order \((2r-2)\) were, it would follow in the same way that all minors of order \((2r-1)\), and consequently all those of order \((2r+1)\), vanish. Continuing this argument, we arrive at the theorem:

III. \emph{If in a skew determinant all principal minors of order \(2r\) are zero, then all minors of order \((2r-1)\) vanish as well.}

If we omit the last column from the skew determinant
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1 \\ \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n \\ -a_1 & \ldots & -a_n & 0\end{vmatrix}, \tag{\(\alpha\).}\]
and if all minors of order \((2r+1)\) vanish in the remaining system of elements
\[\left\{\begin{array}{ccc} a_{11} & \ldots & a_{1n} \\ \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} \\ -a_1 & \ldots & -a_n,\end{array}\right. \tag{\(\beta\).}\]
then all minors of order \((2r+2)\) in determinant \((\alpha.)\) are zero, since they are homogeneous linear functions of minors of order \((2r+1)\) of system \((\beta.)\). By Theorem III, all minors of order \((2r+1)\) of determinant \((\alpha.)\) therefore vanish as well. Thus for all minors of order \((2r+1)\) in determinant \((\alpha.)\) to vanish, it is necessary and sufficient that they do so in system \((\beta.)\).

\NFolio{F10}{245}Suppose that in the skew determinant \(\sum \pm a_{11} \ldots a_{nn}\) the highest order of a nonvanishing minor is \(m = 2r\). Then the linear equations
\[a_{\alpha 1} u_1 + \cdots + a_{\alpha n} u_n = 0 \qquad (\alpha = 1, \ldots n)\tag{\(\gamma\).}\]
have \(n-m\) independent solutions. According as all these solutions also satisfy
\[a_1 u_1 + \cdots + a_n u_n = 0\tag{\(\delta\).}\]
or not, that is, according as equation \((\delta.)\) is or is not a linear combination of equations \((\gamma.)\), the minors of order \((m+1)\) in system \((\beta.)\), and consequently in determinant \((\alpha.)\), are or are not all zero.

\Head{\SecMark{F10-s6}{§ 6. Simultaneous transformation of a bilinear form and several pairs of linear forms}§ 6. Simultaneous transformation of a bilinear form and several pairs of linear forms.}
Let the bilinear form
\[W = \sum a_{\alpha\beta} u_\alpha v_\beta\]
be transformed by the substitutions
\[u_\alpha = \sum\limits_{\beta} x_{\alpha\beta} u'_\beta, \quad v_\alpha = \sum\limits_{\beta} y_{\alpha\beta} v'_\beta, \tag{\(\alpha\).}\]
whose determinants are nonzero, into
\[W' = \sum a'_{\alpha\beta} u'_\alpha v'_\beta.\]
Then (\emph{Weierstrass}, Berl. Monatsberichte, 1868, May, p. 311) every minor of order \(m\) of either of the two systems of coefficients \(a_{\alpha\beta}\) and \(a'_{\alpha\beta}\) is a homogeneous linear function of the minors of order \(m\) of the other. Thus all minors of order \(m\) of the system \(a'_{\alpha\beta}\) are zero or nonzero according as those of the system \(a_{\alpha\beta}\) are zero or nonzero. The highest order of a nonvanishing minor is consequently the same for both systems.

Besides the bilinear form, let a pair of linear forms
\[\sum\limits_{\alpha} a_{\alpha,n+1} u_\alpha \quad \text{and} \quad \sum\limits_{\beta} a_{n+1,\beta} v_\beta\]
be given, and let the substitutions \((\alpha.)\) transform them into
\[\sum a'_{\alpha,n+1} u'_\alpha \quad \text{and} \quad \sum a'_{n+1,\beta} v'_\beta.\]
Then the bilinear form\Fn{The method I have used here to study the simultaneous transformation of a bilinear form and one or more pairs of linear forms has already been used by Mr. \emph{Stickelberger} (De problemate quodam ad duarum formarum bilinearium vel quadraticarum transformationem pertinente \textup{[On a Certain Problem Concerning the Transformation of Two Bilinear or Quadratic Forms]}. Diss. inaug. Berolini 1874. pag. 10) and by Mr. \emph{Darboux} (\emph{Liouv.} Journ. Ann. 1874, p. 351).}\NFolio{F10}{246}
\[\sum\limits_{\alpha,\beta}{}_1^n a_{\alpha\beta} u_\alpha v_\beta + v_{n+1} \sum\limits_{\alpha}{}_1^n a_{\alpha,n+1} u_\alpha + u_{n+1} \sum\limits_{\beta}{}_1^n a_{n+1,\beta} v_\beta + a_{n+1,n+1} u_{n+1} v_{n+1},\]
where \(a_{n+1,n+1}\) is an arbitrary quantity, or, more briefly, the form
\[\sum\limits_{\alpha,\beta}{}_1^{n+1} a_{\alpha\beta} u_\alpha v_\beta,\]
is transformed by those substitutions together with
\[u_{n+1} = u'_{n+1}, \quad v_{n+1} = v'_{n+1}\]
into
\[\sum\limits_{\alpha,\beta}{}_1^{n+1} a'_{\alpha\beta} u'_\alpha v'_\beta,\]
where \(a'_{n+1,n+1} = a_{n+1,n+1}\). The highest order of a nonvanishing minor must therefore be invariant not only in the determinant of order \(n\), \(\sum \pm a_{11} \ldots a_{nn}\), but also in the determinant of order \((n+1)\), \(\sum \pm a_{11} \ldots a_{nn} a_{n+1,n+1}\). If, besides the bilinear form, \(k\) pairs of linear forms
\[\sum\limits_{\alpha} a_{\alpha,n+\varkappa} u_\alpha \quad \text{and} \quad \sum\limits_{\beta} a_{n+\varkappa,\beta} v_\beta \qquad (\varkappa = 1, \ldots k)\]
are given and are transformed by the substitutions \((\alpha.)\) into
\[\sum a'_{\alpha,n+\varkappa} u'_\alpha \quad \text{and} \quad \sum a'_{n+\varkappa,\beta} v'_\beta,\]
then the bilinear form
\[\sum\limits_{\alpha,\beta}{}_1^{n+k} a_{\alpha\beta} u_\alpha v_\beta,\]
in which the quantities \(a_{n+\varkappa,n+\lambda}\) are arbitrary, is transformed by those substitutions together with
\[u_{n+\varkappa} = u'_{n+\varkappa}, \quad v_{n+\varkappa} = v'_{n+\varkappa}, \qquad (\varkappa = 1, \ldots k)\]
into
\[\sum\limits_{\alpha,\beta}{}_1^{n+k} a'_{\alpha\beta} u'_\alpha v'_\beta,\]
where \(a'_{n+\varkappa,n+\lambda} = a_{n+\varkappa,n+\lambda}\). Hence the highest order of a nonvanishing minor must also be invariant in the determinant
\[\sum \pm a_{11} \ldots a_{nn} a_{n+1,n+1} \ldots a_{n+k,n+k}.\]
This must be so, for example, in the determinant
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_{1,n+1} & \ldots & a_{1,n+k} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_{n,n+1} & \ldots & a_{n,n+k} \\ a_{n+1,1} & \ldots & a_{n+1,n} & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n+k,1} & \ldots & a_{n+k,n} & 0 & \ldots & 0\end{vmatrix},\]
in which the arbitrary quantities are set to zero.

\NFolio{F10}{247}\Head{\SecMark{F10-s7}{§ 7. Simultaneous congruent transformation of an alternating bilinear form and a linear form. The invariant p}§ 7. Simultaneous congruent transformation of an alternating bilinear form and a linear form. The invariant \(p\).}
If the alternating bilinear form
\[W = \sum\limits_{\alpha,\beta}{}_1^n a_{\alpha\beta} u_\alpha v_\beta\]
is transformed by \emph{congruent} (\emph{Kronecker}, Berl. Monatsberichte, 1874, April) substitutions with nonvanishing determinant\FA{q-F10-7-5}
\[u_\alpha = \sum\limits_{\beta} x_{\alpha\beta} u'_\beta, \quad v_\alpha = \sum\limits_{\beta} x_{\alpha\beta} v'_\beta \qquad (\alpha = 1, \ldots n)\tag{5.}\]
into
\[W' = \sum a'_{\alpha\beta} u'_\alpha v'_\beta,\]
then \(W'\) is also an alternating bilinear form. If this substitution takes the linear form
\[U = \sum\limits_{\alpha} a_\alpha u_\alpha\]
into
\[U' = \sum a'_\alpha u'_\alpha,\]
the pair of forms \(U\), \(W\) will be called \emph{equivalent} to the pair of forms \(U'\), \(W'\).

Conversely, given two pairs of forms, each consisting of a linear form and an alternating bilinear form, we are to decide whether they are equivalent or not, and, if they are, find all substitutions that take the first pair into the second. Since the coefficients \(a_\alpha\) may all be zero, this problem includes the problem of congruent transformation of an alternating bilinear form as a special case.

Substitution \Go{en-q-F10-7-5}{(5.)} also takes the linear form \(\sum -a_\beta v_\beta\) into \(\sum -a'_\beta v'_\beta\). It therefore follows from the discussion in \Go{en-F10-s6}{§ 6} that the highest orders of nonvanishing minors in the two determinants\FA{q-F10-7-15}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} \\ \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn}\end{vmatrix} \tag{15.}\]
and\FA{q-F10-7-16}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1 \\ \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n \\ -a_1 & \ldots & -a_n & 0\end{vmatrix} \tag{16.}\]
are invariants.

\NFolio{F10}{248}In the skew determinant \Go{en-q-F10-7-15}{(15.)} the highest order \(m\) of a nonvanishing minor is an even number \(2r\), and among the nonzero minors of order \(m\) there are also principal minors (\Go{en-F10-s4}{§ 4}, IV.). Whenever necessary, therefore, we may assume without loss of generality that
\[M = \sum \pm a_{11} \ldots a_{mm}\]
is nonzero.

In the skew determinant \Go{en-q-F10-7-16}{(16.)}, then, all minors of order \((m+3)\) are zero. Now it is possible, \emph{first}, that those of order \((m+2)\) all vanish as well. Then, since \(m+2\) is an even number, those of order \((m+1)\) must likewise all be zero, while those of order \(m\) are plainly not all zero. Or it is possible, \emph{second}, that the minors of order \((m+2)\) in determinant \Go{en-q-F10-7-16}{(16.)} do not all vanish. There is no third possibility.

This relation between the two invariants just found allows us to reduce them to a single invariant. The highest order of a nonvanishing minor is \(2r\) for determinant \Go{en-q-F10-7-15}{(15.)} in both cases, but for determinant \Go{en-q-F10-7-16}{(16.)} it is \(2r\) in the first case and \(2r+2\) in the other. The arithmetic mean of these two invariants, which we will denote by \(p\), is \(2r\) in the first case and so is even, and \(2r+1\) in the other and so is odd. Conversely, then, if \(p\) is even, the highest order of a nonvanishing minor must be \(p\) for both \Go{en-q-F10-7-15}{(15.)} and \Go{en-q-F10-7-16}{(16.)}; but if \(p\) is odd, it must be \(p-1\) for \Go{en-q-F10-7-15}{(15.)} and \(p+1\) for \Go{en-q-F10-7-16}{(16.)}. Thus the arithmetic mean \(p\) of the highest orders of nonvanishing minors in \Go{en-q-F10-7-15}{(15.)} and \Go{en-q-F10-7-16}{(16.)} is an invariant that replaces both the invariants named above. I will show, however, that for two pairs of forms to be equivalent it is not only necessary but also sufficient that their invariant \(p\) agree. Thus if we call the totality of pairs of forms equivalent to a given one a \emph{class} of pairs of forms, we can count all pairs of forms with invariant \(p\) as belonging to the \(p\)\textsuperscript{th} class.

If we set \(a_{\alpha 0} = a_{\alpha}\) and \(a_{0\beta} = -a_{\beta}\), then by \Go{en-F10-s5}{§ 5}, (I.) the difference between pairs of forms of even and odd class can be characterized briefly as follows (cf. \emph{Jacobi}, this Journal, vol. 29, p. 242, \emph{Natani}, this Journal, vol. 58, p. 316):

\NFolio{F10}{249}If the \emph{Pfaff}ian expression of degree \(r\)
\[(1, 2, \ldots m)\tag{I.}\]
is nonzero, while the \emph{Pfaff}ian expressions of degree \((r+1)\) satisfy
\[(1, 2, \ldots m, \varrho, \sigma) = 0,\tag{II.}\]
where all distinct pairs of unequal numbers from \(m+1\) to \(n\) are to be taken for \(\varrho\), \(\sigma\), then the invariant \(p\) is \(m(=2r)\) or \(m+1(=2r+1)\), according as the \emph{Pfaff}ian expressions of degree \((r+1)\)
\[(1, 2, \ldots m, \varrho, 0), \qquad (\varrho = m+1, \ldots n)\tag{III.}\]
all vanish or do not all vanish.

If \(m = n\), then \(p(=n)\) is always even, and conditions (II.) and (III.) drop out. If \(m = n-1\), conditions (II.) drop out, and \(p\) is even \((=n-1)\) or odd \((=n)\) according as expression (III.) vanishes or not (\emph{Jacobi}, this Journal, vol. 2, p. 356).

If \(m\) is the highest order of a nonvanishing minor in determinant \Go{en-q-F10-7-15}{(15.)}, then the \(n\) forms
\[a_{\alpha 1} u_1 + \cdots + a_{\alpha n} u_n, \qquad (\alpha = 1, \ldots n),\]
which are the derivatives of \(-W\) with respect to \(v_1, \ldots v_n\), can all be expressed as linear combinations of \(m\) of their number. By the remark at the end of \Go{en-F10-s5}{§ 5}, the highest order of a nonvanishing minor in determinant \Go{en-q-F10-7-16}{(16.)} is \(m\) or \(m+2\), according as the form
\[U = a_1 u_1 + \cdots + a_n u_n\]
can or cannot be expressed as a linear combination of those forms.

If determinant \Go{en-q-F10-7-15}{(15.)} of the bilinear form \(W\) does not vanish, then its \(n\) derivatives are \(n\) independent linear forms in \(n\) variables, and any other linear form in the same variables can be expressed as a linear combination of them. For a bilinear form \(W\) with vanishing determinant, however, the linear forms \(U\) fall into two groups. For the forms in one group the highest order of a nonvanishing minor is the same in \Go{en-q-F10-7-16}{(16.)} as in \Go{en-q-F10-7-15}{(15.)}. They form with \(W\) a pair of forms of even class and can be expressed as linear combinations of the derivatives of \(W\). For the forms in the other group the highest order of a nonvanishing minor in \Go{en-q-F10-7-16}{(16.)} is two greater than in \Go{en-q-F10-7-15}{(15.)}. They form with \(W\) a pair of forms with an odd invariant and cannot be expressed as linear combinations of the derivatives of \(W\).

\NFolio{F10}{250}\Head{\SecMark{F10-s8}{§ 8. Equivalence of pairs of forms with even invariant p = 2r}§ 8.}
\Head{Equivalence of pairs of forms with even invariant \(p = 2r\).}
To prove that agreement of the invariant \(p\), which we will first assume to be even \((=m=2r)\), is not only a necessary but also a sufficient condition for two pairs of forms to be equivalent, we need to find a substitution that takes one into the other. Such a substitution is usually derived with the help of associated forms (\emph{Aronhold}, this Journal, vol. 62, p. 316). The point is that for an associated form we know the transformed form without having to know the substitution that takes one system of forms into the other. We will let a very similar idea guide us here.

If substitution \Go{en-q-F10-7-5}{(5.)} is given, then for any linear form \(\sum c_{\alpha} u_{\alpha}\) we can find the transformed form \(\sum c'_{\alpha} u'_{\alpha}\). Conversely, though, if we can find enough linear forms for which we can give the transformed forms without knowing substitution \Go{en-q-F10-7-5}{(5.)}, we can use the equations \(\sum c_{\alpha} u_{\alpha} = \sum c'_{\alpha} u'_{\alpha}\) to determine substitution \Go{en-q-F10-7-5}{(5.)}. The following consideration leads us to such linear functions in the present case.

If substitution \Go{en-q-F10-7-5}{(5.)} transforms not only the bilinear form \(W\) into \(W'\) and the linear form \(U\) into \(U'\) but also the linear forms
\[U_{\varrho} = a_1^{(\varrho)} u_1 + \cdots + a_n^{(\varrho)} u_n \qquad (\varrho = 1, 2, \ldots)\]
into
\[U'_{\varrho} = a_1^{(\varrho)\prime} u'_1 + \cdots + a_n^{(\varrho)\prime} u'_n,\]
then by \Go{en-F10-s6}{§ 6} the highest order of a nonvanishing minor in the determinant
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1 & a_1^{(1)} & \ldots & a_1^{(k)} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n & a_n^{(1)} & \ldots & a_n^{(k)} \\ -a_1 & \ldots & -a_n & 0 & 0 & \ldots & 0 \\ -a_1^{(1)} & \ldots & -a_n^{(1)} & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -a_1^{(k)} & \ldots & -a_n^{(k)} & 0 & 0 & \ldots & 0\end{vmatrix} \tag{\(\alpha\).}\]
must be the same as in the analogous determinant formed from the coefficients of the transformed forms. If the linear forms \(U_{\varrho}\) are quite \NFolio{F10}{251}arbitrary, that order will in general be a number \(l\) that we need not determine here. For special linear forms, however, it can be less than \(l\), and then it is also less than \(l\) for the transformed forms. Thus if the coefficients of the forms \(U_{\varrho}\) satisfy the equations that say that this order is less than \(l\), then the coefficients of \(U'_{\varrho}\) satisfy equations formed from the coefficients of \(W'\) and \(U'\) in the same way as those equations are formed from the coefficients of \(W\) and \(U\). The smaller the highest order of a nonvanishing minor in (\(\alpha\).) is, the greater the number of these equations. Since that order cannot be less than \(m\), we will try to find as many independent linear forms \(U_{\varrho}\) as possible for which that order in (\(\alpha\).) is \(m\)\Fn{Mr. \emph{Darboux} (\emph{Liouv.} Journ. Ann. 1874 p. 350) introduced determinants of the form (\(\alpha\).) into the study of the equivalence of quadratic forms. But he leaves the forms \(U_{\varrho}\) general, that is, he chooses them so that the highest order of a nonvanishing minor in (\(\alpha\).) is as large as possible.}.

There can be no more than \(r\) such forms. For if in determinant (\(\alpha\).) \(k = r+1\) and all minors of order \((2r+1)\) are zero, then all principal minors of order \((2r+2)\) vanish as well. For example, if \(\alpha,\penalty300  \beta,\penalty300  \ldots \varepsilon\) are any \(r+1\) distinct numbers from 1 to \(n\), then
\[\begin{vmatrix} a_{\alpha\alpha} & \ldots & a_{\alpha\varepsilon} & a_{\alpha}^{(1)} & \ldots & a_{\alpha}^{(r+1)} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varepsilon\alpha} & \ldots & a_{\varepsilon\varepsilon} & a_{\varepsilon}^{(1)} & \ldots & a_{\varepsilon}^{(r+1)} \\ -a_{\alpha}^{(1)} & \ldots & -a_{\varepsilon}^{(1)} & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ -a_{\alpha}^{(r+1)} & \ldots & -a_{\varepsilon}^{(r+1)} & 0 & \ldots & 0 \end{vmatrix} = \begin{vmatrix} a_{\alpha}^{(1)} & \ldots & a_{\varepsilon}^{(1)} \\ \dots & \dots & \dots \\ a_{\alpha}^{(r+1)} & \ldots & a_{\varepsilon}^{(r+1)} \end{vmatrix}^2 = 0.\]
Thus in the system \(a_{\alpha}^{(\varrho)}\) all determinants of order \((r+1)\) are zero, and hence the forms \(U_1, \ldots U_{r+1}\) are not independent. I will show, however, that it is always possible to choose \(r\) independent forms \(U_1, \ldots U_r\) so that all minors of order \((2r+1)\) vanish in the determinant\FA{q-F10-8-17}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1 & a_1^{(1)} & \ldots & a_1^{(r)} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n & a_n^{(1)} & \ldots & a_n^{(r)} \\ -a_1 & \ldots & -a_n & 0 & 0 & \ldots & 0 \\ -a_1^{(1)} & \ldots & -a_n^{(1)} & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -a_1^{(r)} & \ldots & -a_n^{(r)} & 0 & 0 & \ldots & 0\end{vmatrix}. \tag{17.}\]
\NFolio{F10}{252}But it follows in just the same way as above that the forms \(U\), \(U_1\ldots U_r\) are not independent, so that, since \(U_1\ldots U_r\) are independent, there is a relation between them of the form\FA{q-F10-8-18}
\[U = c_1U_1+\cdots+c_rU_r.\tag{18.}\]
Second, I will show that in this relation \(c_1, \ldots c_r\) can have any \emph{given} values, subject to two restrictions arising from the fact that \(U\) is given and \(U_1\ldots U_r\) are to be independent. For if the coefficients of \(U\) are not all zero, then \(c_1, \ldots c_r\) must not all be taken to be zero; but if \(U\) vanishes identically, then \(c_1, \ldots c_r\) must all be zero, and relation \Go{en-q-F10-8-18}{(18.)} must reduce to \(U=0\).

Since \(m\) is the highest order of a nonvanishing minor in determinant \Go{en-q-F10-7-16}{(16.)}, the equations
\[\left\{\begin{aligned} &a_{\alpha1}u_1+\cdots+a_{\alpha n}u_n+a_\alpha u=0, \qquad (\alpha=1,\ldots n)\\ &a_1u_1+\cdots+a_nu_n=0\end{aligned}\right. \tag{\(\beta\).}\]
have \(n+1-m\) independent solutions. In these solutions the values of the first \(n\) unknowns are also independent, unless \(a_1, \ldots a_n\) all vanish (\Go{en-F10-s3}{§ 3}.). In this case equations (\(\beta\).) give \(n-m\) independent sets of values for \(u_1, \ldots u_n\).

Now for all minors of order \((m+1)\) to vanish also in the skew determinant
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1 & a_1^{(1)}\\ \dots & \dots & \dots & \dots & \dots\\ a_{n1} & \ldots & a_{nn} & a_n & a_n^{(1)}\\ -a_1 & \ldots & -a_n & 0 & 0\\ -a_1^{(1)} & \ldots & -a_n^{(1)} & 0 & 0 \end{vmatrix}, \tag{\(\gamma\).}\]
which has one more row and column than \Go{en-q-F10-7-16}{(16.)}, it is necessary and sufficient, by the discussion at the end of \Go{en-F10-s5}{§ 5}, that the equation
\[a_1^{(1)}u_1+\cdots+a_n^{(1)}u_n = 0\]
be satisfied by all solutions of equations (\(\beta\).). Thus the coefficients
\[a_1^{(1)}, \ldots a_n^{(1)}\tag{\(\delta\).}\]
must satisfy all the equations represented by
\[A_1u_1+\cdots+A_nu_n = 0\tag{\(\varepsilon\).}\]
\NFolio{F10}{253}when we substitute for \(A_1, \ldots A_n\) in turn all the values for the first \(n\) unknowns given by equations (\(\beta\).). There are at most \(n+1-m\) such equations, so they have at least \(n-(n+1-m)=m-1\) independent solutions. The last equation of (\(\beta\).) shows that \(a_1, \ldots a_n\) is one of them. If relation \Go{en-q-F10-8-18}{(18.)} has the form \(U=0\), take any solution of equations (\(\varepsilon\).) for (\(\delta\).). If, on the other hand, the relation has the form \(U=c_1U_1\), where \(c_1\) is nonzero, we must set
\[a_1^{(1)}=\frac{a_1}{c_1}, \ldots a_n^{(1)}=\frac{a_n}{c_1}.\]
If relation \Go{en-q-F10-8-18}{(18.)} has neither of these two forms, take for (\(\delta\).) a solution independent of \(a_1, \ldots a_n\). Then \(m\) is the highest order of a nonvanishing minor in determinant (\(\gamma\).).

Now suppose that \(k\) independent forms \(U_1, \ldots U_k\) have already been chosen so that all minors of order \((m+1)\) in determinant (\(\alpha\).) vanish. Suppose further that if relation \Go{en-q-F10-8-18}{(18.)} has the form \(U=c_1U_1+\cdots+c_kU_k\), where \(c_1, \ldots c_k\) may be all or partly zero, it is already satisfied. If it does not have this form, suppose that \(U_1, \ldots U_k\) are independent of \(U\) as well.

Then the equations
\[\left\{\begin{aligned} &a_{\alpha1}u_1+\cdots+a_{\alpha n}u_n+a_\alpha u+a_\alpha^{(1)}u_{n+1}+\cdots+a_\alpha^{(k)}u_{n+k}=0, \qquad (\alpha=1,\ldots n)\\ &a_1u_1+\cdots+a_nu_n=0,\\ &a_1^{(\varkappa)}u_1+\cdots+a_n^{(\varkappa)}u_n=0 \qquad (\varkappa=1,\ldots k)\end{aligned}\right. \tag{\(\zeta\).}\]
have \(n+1+k-m\) independent solutions. For all minors of order \((m+1)\) to vanish also in the determinant\NFolio{F10}{254}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1 & a_1^{(1)} & \ldots & a_1^{(k)} & a_1^{(k+1)}\\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots\\ a_{n1} & \ldots & a_{nn} & a_n & a_n^{(1)} & \ldots & a_n^{(k)} & a_n^{(k+1)}\\ -a_1 & \ldots & -a_n & 0 & 0 & \ldots & 0 & 0\\ -a_1^{(1)} & \ldots & -a_n^{(1)} & 0 & 0 & \ldots & 0 & 0\\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots\\ -a_1^{(k)} & \ldots & -a_n^{(k)} & 0 & 0 & \ldots & 0 & 0\\ -a_1^{(k+1)} & \ldots & -a_n^{(k+1)} & 0 & 0 & \ldots & 0 & 0\end{vmatrix},\]
it is necessary and sufficient that all solutions of equations (\(\zeta\).) also satisfy the equation
\[a_1^{(k+1)}u_1+\cdots+a_n^{(k+1)}u_n = 0.\]
Thus
\[a_1^{(k+1)}, \ldots a_n^{(k+1)}\tag{\(\eta\).}\]
must satisfy all the equations we get from
\[A_1u_1+\cdots+A_nu_n = 0\tag{\(\vartheta\).}\]
by putting for \(A_1, \ldots A_n\) in turn all the values for the first \(n\) unknowns given by equations (\(\zeta\).). There are at most \(n+1+k-m\) equations (\(\vartheta\).), so they have at least \(n-(n+1+k-m)=m-k-1\) independent solutions. By the last \(k+1\) equations in (\(\zeta\).), these include
\[a_1, \ldots a_n, \tag{\(\iota\).}\]
and
\[a_1^{(\varkappa)}, \ldots a_n^{(\varkappa)} \qquad (\varkappa=1,\ldots k). \tag{\(\varkappa\).}\]
If relation \Go{en-q-F10-8-18}{(18.)} has the form \(U=c_1U_1+\cdots+c_kU_k\), then of these \(k+1\) solutions only the last \(k\) are independent. Equations (\(\vartheta\).) then have \(m-2k-1\) further solutions independent of these, hence at least one as long as \(k<r\). Take any one of these \(m-2k-1\) solutions for (\(\eta\).).

If, on the other hand, relation \Go{en-q-F10-8-18}{(18.)} has the form \(U=c_1U_1+\cdots+c_kU_k+c_{k+1}U_{k+1}\), where \(c_{k+1}\) is nonzero, then by the assumptions we have made the solution (\(\iota\).) is independent of the \(k\) solutions (\(\varkappa\).). Hence the solution
\[a_1^{(k+1)}=\frac{a_1-c_1a_1^{(1)}-\cdots-c_ka_1^{(k)}}{c_{k+1}}, \ldots a_n^{(k+1)}=\frac{a_n-c_1a_n^{(1)}-\cdots-c_ka_n^{(k)}}{c_{k+1}}\]
is also independent of the \(k\) solutions (\(\varkappa\).) and must be taken for (\(\eta\).) if relation \Go{en-q-F10-8-18}{(18.)} is to be satisfied. This case arises, if not sooner, at the latest when \(k=r-1\).

But if \(k<r-1\), there is still a third possibility: relation \Go{en-q-F10-8-18}{(18.)} has neither of the two forms mentioned. Then by hypothesis the \(k+1\) solutions (\(\iota\).) and (\(\varkappa\).) are independent, and equations (\(\vartheta\).) have \(m-2k-2(>0)\) further solutions independent of these, any one of which we can take for (\(\eta\).).

Thus as long as \(k<r\) we can always find a new form \(U_{k+1}\) independent of \(U_1, \ldots U_k\) \NFolio{F10}{255}that meets the stated conditions. This proves that \(r\) independent linear forms \(U_1, \ldots U_r\) can be chosen so that \(m\) is the highest order of a nonvanishing minor in determinant \Go{en-q-F10-8-17}{(17.)} and a prescribed relation \Go{en-q-F10-8-18}{(18.)} holds between them and the form \(U\).

\Head{\SecMark{F10-s9}{§ 9. The reduced form of pairs of forms of even class}§ 9. The reduced form of pairs of forms of even class.}
Since the forms \(U_1, \ldots U_r\) are independent, the minors of order \(r\) of their coefficients are not all zero. Suppose, for example, that
\[R = \sum\pm a_1^{(1)}\ldots a_r^{(r)}\]
is nonzero. Then the minor of order \(2r\)
\[\begin{vmatrix} a_{11} & \ldots & a_{1r} & a_1^{(1)} & \ldots & a_1^{(r)}\\ \dots & \dots & \dots & \dots & \dots & \dots\\ a_{r1} & \ldots & a_{rr} & a_r^{(1)} & \ldots & a_r^{(r)}\\ -a_1^{(1)} & \ldots & -a_r^{(1)} & 0 & \ldots & 0\\ \dots & \dots & \dots & \dots & \dots & \dots\\ -a_1^{(r)} & \ldots & -a_r^{(r)} & 0 & \ldots & 0 \end{vmatrix} = R^2\]
of determinant \Go{en-q-F10-8-17}{(17.)} is also nonzero. In contrast, in the determinant
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1^{(1)} & \ldots & a_1^{(r)}\\ \dots & \dots & \dots & \dots & \dots & \dots\\ a_{n1} & \ldots & a_{nn} & a_n^{(1)} & \ldots & a_n^{(r)}\\ -a_1^{(1)} & \ldots & -a_n^{(1)} & 0 & \ldots & 0\\ \dots & \dots & \dots & \dots & \dots & \dots\\ -a_1^{(r)} & \ldots & -a_n^{(r)} & 0 & \ldots & 0 \end{vmatrix},\]
which is a minor of \Go{en-q-F10-8-17}{(17.)}, all minors of order \((2r+1)\) vanish. Thus of the equations
\[a_{\alpha1}u_1+\cdots+a_{\alpha n}u_n+a_\alpha^{(1)}u_{n+1}+\cdots+a_\alpha^{(r)}u_{n+r} = 0, \qquad (\alpha=1,\ldots n)\tag{\(\alpha\).}\]
and
\[a_1^{(\varrho)}u_1+\cdots+a_n^{(\varrho)}u_n = 0 \qquad (\varrho=1,\ldots r)\tag{\(\beta\).}\]
only \(2r\), the first \(r\) and the last \(r\), are independent of one another. To solve them, we can take any solution of equations (\(\beta\).) for \(u_1, \ldots u_n\). For since \(R\) is nonzero, we can always find corresponding values of \(u_{n+1}, \ldots u_{n+r}\) from the first \(r\) equations (\(\alpha\).). Now if
\[\begin{array}{cccccc} A_1, & \ldots & A_n, & A_{n+1}, & \ldots & A_{n+r}\\ B_1, & \ldots & B_n, & B_{n+1}, & \ldots & B_{n+r}\end{array}\]
\NFolio{F10}{256}are any two solutions of equations (\(\alpha\).) and (\(\beta\).), so that
\[A_1, \ldots A_n \quad \text{and} \quad B_1, \ldots B_n\]
are any two solutions of equations (\(\beta\).), then
\[\begin{aligned} &a_{\alpha 1} B_1 + \cdots + a_{\alpha n} B_n + a_\alpha^{(1)} B_{n+1} + \cdots + a_\alpha^{(r)} B_{n+r} = 0, \qquad (\alpha = 1, \ldots n) \\ &a_1^{(\varrho)} A_1 + \cdots + a_n^{(\varrho)} A_n = 0 \qquad (\varrho = 1, \ldots r). \end{aligned}\]
So if we multiply the first \(n\) equations in turn by \(A_1, \ldots A_n\) and add them, the last \(r\) equations give
\[\sum\limits_{\alpha,\beta}{}_1^n a_{\alpha\beta} A_\alpha B_\beta = 0.\]
Thus the bilinear form \(W\) vanishes when any two solutions of the equations \(U_1 = 0, \ldots U_r = 0\) are substituted for the variables.

It is easy to see that these equations give the smallest number of congruent linear relations that must hold among the variables of the bilinear form \(W\) for it to vanish. For let \(W = \sum a_{\alpha\beta} u_\alpha v_\beta\) be a bilinear form, not necessarily alternating, and for now make no assumptions about its determinant. Let
\[U_\varrho = a_1^{(\varrho)} u_1 + \cdots + a_n^{(\varrho)} u_n \qquad (\varrho = 1, \ldots r)\]
be \(r\) independent linear forms, with \(r\) for now unspecified. We assume that \(W = 0\) when any two solutions of the equations \(U_1 = 0, \ldots U_r = 0\) are substituted for the variables.

If \(B_1, \ldots B_n\) is any solution of these equations, so that
\[a_1^{(\varrho)} B_1 + \cdots + a_n^{(\varrho)} B_n = 0, \qquad (\varrho = 1, \ldots r),\tag{\(\gamma\).}\]
then
\[\sum\limits_{\alpha} (\sum\limits_{\beta} a_{\alpha\beta} B_\beta) u_\alpha\]
is a linear form that vanishes when all the forms \(U_1, \ldots U_r\) are zero. We must therefore be able to find \(r\) multipliers \(B_{n+1}, \ldots B_{n+r}\) such that
\[\sum\limits_{\alpha} (\sum\limits_{\beta} a_{\alpha\beta} B_\beta) u_\alpha = -B_{n+1} U_1 - \cdots - B_{n+r} U_r.\]
The values of the multipliers are determined from \(r\) of the \(n\) equations
\[\sum\limits_{\beta} a_{\alpha\beta} B_\beta + a_\alpha^{(1)} B_{n+1} + \cdots + a_\alpha^{(r)} B_{n+r} = 0, \qquad (\alpha = 1, \ldots n),\tag{\(\delta\).}\]
chosen so that the determinant of order \(r\) \NFolio{F10}{257}of the coefficients \(a_\alpha^{(\varrho)}\) in them does not vanish. The values so determined also satisfy the remaining \(n-r\) equations (\(\delta\).). Together, equations (\(\gamma\).) and (\(\delta\).) give \(n+r\) equations among the quantities \(B_1,\penalty300  \ldots B_n,\penalty300  B_{n+1},\penalty300  \ldots B_{n+r}\), and all values of the unknowns that satisfy \(2r\) of these equations (namely the \(r\) equations (\(\gamma\).) and a suitable \(r\) of equations (\(\delta\).)) also satisfy the remaining \(n-r\). Hence in the determinant formed from the coefficients of these equations
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1^{(1)} & \ldots & a_1^{(r)} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n^{(1)} & \ldots & a_n^{(r)} \\ -a_1^{(1)} & \ldots & -a_n^{(1)} & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ -a_1^{(r)} & \ldots & -a_n^{(r)} & 0 & \ldots & 0\end{vmatrix}\]
all minors of order \((2r+1)\) must vanish. If, then, in the determinant \(\sum \pm a_{11} \ldots a_{nn}\), which is a minor of that determinant, \(m\) is the highest order of a nonvanishing minor, it is impossible to find fewer than \(\frac{m}{2}\) or \(\frac{m+1}{2}\) congruent linear relations among the variables \(u_1, \ldots u_n\) and \(v_1, \ldots v_n\) such that the bilinear form \(W\) vanishes.

After this digression, we return to our original assumptions. Let \(U'_{r+1}, \ldots U'_n\) be any \(n-r\) linear forms in \(u_1, \ldots u_n\) that, together with \(U_1, \ldots U_r\), form \(n\) independent forms. Let the same forms in the variables \(v_1, \ldots v_n\) be denoted by \(V_1,\penalty300  \ldots V_r,\penalty300  V'_{r+1},\penalty300  \ldots V'_n\). If we introduce these quantities as new variables in \(W\) and in the transformed form denote the factor of \(U_\varrho\) by \(V_{r+\varrho}\) and that of \(V_\varrho\) by \(-U_{r+\varrho}\), then
\[W = \sum\limits_{\varrho}{}_1^r U_\varrho V_{r+\varrho} - U_{r+\varrho} V_\varrho + W_1,\]
where \(W_1\) is a bilinear form in \(U'_{r+1},\penalty300  \ldots U'_n; V'_{r+1},\penalty300  \ldots V'_n\) that vanishes identically. For, like \(W\), it becomes zero when the \(2r\) quantities \(U_\varrho\) and \(V_\varrho\) vanish, and hence without any relation holding among its variables.

Since the substitution applied to \(W\) was congruent, \(W\) remains an alternating form. In such a form, \NFolio{F10}{258}however, the factors of \(U_\varrho\) and \(-V_\varrho\) differ only in the names of the variables. That is, the coefficients of the linear function \(V_{r+\varrho}\) of the variables \(V_1,\penalty300  \ldots V_r,\penalty300  V'_{r+1},\penalty300  \ldots V'_n\) agree in order with the coefficients of the linear function \(U_{r+\varrho}\) of the variables \(U_1,\penalty300  \ldots U_r,\penalty300  U'_{r+1},\penalty300  \ldots U'_n\). Hence if, expressed in the original variables,
\[U_{r+\varrho} = a_1^{(r+\varrho)} u_1 + \cdots + a_n^{(r+\varrho)} u_n,\]
then we must also have
\[V_{r+\varrho} = a_1^{(r+\varrho)} v_1 + \cdots + a_n^{(r+\varrho)} v_n.\]

Equation\FA{q-F10-9-18}
\[U = c_1 U_1 + \cdots + c_r U_r\tag{18.}\]
and equation\FA{q-F10-9-19}
\[W = \sum\limits_{\varrho}{}_1^r U_\varrho V_{r+\varrho} - U_{r+\varrho} V_\varrho\tag{19.}\]
give a distinctive recasting of the given pair of forms. But before drawing further conclusions from them, let us briefly settle whether the forms \(U\) and \(W\) can be reduced to forms \Go{en-q-F10-9-18}{(18.)} and \Go{en-q-F10-9-19}{(19.)} in a way other than the one given here.

Let \(r\) for the moment be arbitrary, and let
\[U_\varrho = a_1^{(\varrho)} u_1 + \cdots + a_n^{(\varrho)} u_n \qquad (\varrho = 1, \ldots 2r)\]
be \(2r\) linear forms not assumed for now to be independent. If further
\[V_\varrho = a_1^{(\varrho)} v_1 + \cdots + a_n^{(\varrho)} v_n,\]
then
\[\sum\limits_{\varrho}{}_1^r U_\varrho V_{r+\varrho} - U_{r+\varrho} V_\varrho = \sum\limits_{\alpha,\beta}{}_1^n a_{\alpha\beta} u_\alpha v_\beta\]
is an alternating bilinear form. We also consider the linear form
\[\sum\limits_{\varrho}{}_1^r c_\varrho U_\varrho = \sum\limits_{\alpha}{}_1^n a_\alpha u_\alpha,\]
where \(c_1, \ldots c_r\) are given constants.

The coefficients of these two forms are determined by the equations
\[\begin{aligned} a_{\alpha\beta} &= \sum\limits_{\varrho}{}_1^r a_\alpha^{(\varrho)} a_\beta^{(r+\varrho)} - a_\alpha^{(r+\varrho)} a_\beta^{(\varrho)}, \\ a_\alpha &= \sum\limits_{\varrho}{}_1^r c_\varrho a_\alpha^{(\varrho)}.\end{aligned}\]
By composing the two systems \NFolio{F10}{259}of elements
\[\begin{array}{cccccc} a_1^{(1)} & \ldots & a_1^{(r)} & a_1^{(r+1)} & \ldots & a_1^{(2r)} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_n^{(1)} & \ldots & a_n^{(r)} & a_n^{(r+1)} & \ldots & a_n^{(2r)} \\ 0 & \ldots & 0 & c_1 & \ldots & c_r \\ 0 & \ldots & 0 & 1 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & 0 & 0 & \ldots & 1 \\ -1 & \ldots & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & -1 & 0 & \ldots & 0 \end{array} \qquad \begin{array}{cccccc} a_1^{(r+1)} & \ldots & a_1^{(2r)} & -a_1^{(1)} & \ldots & -a_1^{(r)} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_n^{(r+1)} & \ldots & a_n^{(2r)} & -a_n^{(1)} & \ldots & -a_n^{(r)} \\ c_1 & \ldots & c_r & 0 & \ldots & 0 \\ 1 & \ldots & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & 1 & 0 & \ldots & 0 \\ 0 & \ldots & 0 & 1 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & 0 & 0 & \ldots & 1\end{array}\]
row by row, we therefore get the determinant\FA{q-F10-9-20}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1 & a_1^{(1)} & \ldots & a_1^{(r)} & a_1^{(r+1)} & \ldots & a_1^{(2r)} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n & a_n^{(1)} & \ldots & a_n^{(r)} & a_n^{(r+1)} & \ldots & a_n^{(2r)} \\ -a_1 & \ldots & -a_n & 0 & 0 & \ldots & 0 & c_1 & \ldots & c_r \\ -a_1^{(1)} & \ldots & -a_n^{(1)} & 0 & 0 & \ldots & 0 & 1 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -a_1^{(r)} & \ldots & -a_n^{(r)} & 0 & 0 & \ldots & 0 & 0 & \ldots & 1 \\ -a_1^{(r+1)} & \ldots & -a_n^{(r+1)} & -c_1 & -1 & \ldots & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -a_1^{(2r)} & \ldots & -a_n^{(2r)} & -c_r & 0 & \ldots & -1 & 0 & \ldots & 0 \end{vmatrix}. \tag{20.}\]

Since each of the two systems from which this determinant is composed has only \(2r\) columns, all its minors of order \((2r+1)\) must vanish.

This theorem is easily reversed. If all minors of order \((2r+1)\) in determinant \Go{en-q-F10-9-20}{(20.)} vanish, the same is true of the system of elements we get from \Go{en-q-F10-9-20}{(20.)} by omitting the \((n+1)\)\textsuperscript{st} column. The determinant formed from the last \(2r\) rows and columns equals 1 and so is not 0. Thus if we determine the values of the unknowns
\[v_1, \ldots v_n, -V_{r+1}, \ldots -V_{2r}, V_1, \ldots V_r\]
from \(2r\) linear equations whose coefficients are the elements of the last \(2r\) rows of that system of elements, those values also satisfy every equation whose coefficients are the elements of any row \NFolio{F10}{260}of the system. Hence from the \(2r\) equations
\[a_1^{(\varrho)}v_1+\cdots+a_n^{(\varrho)}v_n = V_\varrho \qquad (\varrho=1, \ldots 2r)\]
we get the equations
\[\begin{aligned} a_1v_1+\cdots+a_nv_n &= c_1V_1+\cdots+c_rV_r, \\ a_{\alpha1}v_1+\cdots+a_{\alpha n}v_n &= a_\alpha^{(1)}V_{r+1}+\cdots+a_\alpha^{(r)}V_{2r}-a_\alpha^{(r+1)}V_1-\cdots-a_\alpha^{(2r)}V_r \qquad (\alpha=1, \ldots n). \end{aligned}\]

If we multiply the latter equation by \(u_\alpha\) and sum over \(\alpha\), then on also setting, for brevity,
\[a_1^{(\varrho)}u_1+\cdots+a_n^{(\varrho)}u_n = U_\varrho \qquad (\varrho=1, \ldots 2r),\]
we get\FA{q-F10-9-19b}
\[\underset{\alpha,\beta}{\sum\nolimits_1^n} a_{\alpha\beta}u_\alpha v_\beta = \underset{\varrho}{\sum\nolimits_1^r} U_\varrho V_{r+\varrho}-U_{r+\varrho}V_\varrho. \tag{19.}\]

Since determinant \Go{en-q-F10-8-17}{(17.)} is a minor of \Go{en-q-F10-9-20}{(20.)}, all its minors of order \((2r+1)\) must also vanish. It follows readily that the procedure given above finds all transformations of the forms \(U\) and \(W\) into forms \Go{en-q-F10-9-18}{(18.)} and \Go{en-q-F10-9-19b}{(19.)}.

\Head{\SecMark{F10-s10}{§ 10. The most general transformation of two pairs of forms with the same invariant p=2r into one another}§ 10.}
\Head{The most general transformation of two pairs of forms with the same invariant \(p=2r\) into one another.}
Under the hypotheses of the preceding section, all minors of order \((2r+1)\) in determinant \Go{en-q-F10-7-15}{(15.)}, which is a minor of \Go{en-q-F10-9-20}{(20.)}, must vanish, since it is formed by composing the two systems of elements
\[\begin{array}{cccccc} a_1^{(1)} & \ldots & a_1^{(r)} & a_1^{(r+1)} & \ldots & a_1^{(2r)} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_n^{(1)} & \ldots & a_n^{(r)} & a_n^{(r+1)} & \ldots & a_n^{(2r)} \end{array} \qquad \begin{array}{cccccc} a_1^{(r+1)} & \ldots & a_1^{(2r)} & -a_1^{(1)} & \ldots & -a_1^{(r)} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_n^{(r+1)} & \ldots & a_n^{(2r)} & -a_n^{(1)} & \ldots & -a_n^{(r)}.\end{array}\]
If all determinants of order \(2r\) in these systems were zero, that is, if the \(2r\) forms \(U_1, \ldots U_{2r}\) were not independent, then all minors of order \(2r\) in \Go{en-q-F10-7-15}{(15.)} would also vanish. Thus if \(2r\) equals the highest order \(m\) of a nonvanishing minor in \Go{en-q-F10-7-15}{(15.)}, those \(2r\) forms must be independent. Consequently the right side of equation \Go{en-q-F10-9-19b}{(19.)} is an alternating bilinear form in the \(2\ldotp 2r\) \emph{independent} variables \(U_1, \ldots U_{2r}\); \(V_1, \ldots V_{2r}\), \NFolio{F10}{261}while the right side of \Go{en-q-F10-9-18}{(18.)} is a linear form in \(U_1, \ldots U_r\). These forms will be called the \emph{reduced forms} of \(U\) and \(W\).

In making this reduction we have made no assumption about the given pair of forms beyond the fact that its invariant \(p\) has the value \(m=2r\). Thus if a second pair of forms with the same invariant is given, it can be brought to the form
\[\begin{aligned} \sum a'_{\alpha\beta}u'_\alpha v'_\beta &= \underset{\varrho}{\sum\nolimits_1^r} U'_\varrho V'_{r+\varrho}-U'_{r+\varrho}V'_\varrho, \\ \sum a'_\alpha u'_\alpha &= \underset{\varrho}{\sum\nolimits_1^r} c_\varrho U'_\varrho,\end{aligned}\]
where \(U'_1, \ldots U'_{2r}\) are \(2r\) independent linear forms in \(u'_1, \ldots u'_n\), and \(V'_1, \ldots V'_{2r}\) are the same forms in \(v'_1, \ldots v'_n\), and where we can take for \(c_1, \ldots c_r\) the same quantities as in \Go{en-q-F10-9-18}{(18.)}\Fn{If \(a_1, \ldots a_n\) were all zero, this would be possible only if \(a'_1, \ldots a'_n\) all vanished too.}.

Thus if we set
\[U_\varrho=U'_\varrho \quad \text{and} \quad V_\varrho=V'_\varrho \qquad (\varrho=1, \ldots 2r),\]
the first pair of forms becomes identical to the second. Since \(U_1, \ldots U_{2r}\) (and likewise \(U'_1, \ldots U'_{2r}\)) are independent, we can adjoin to these \(2r\) linear forms another \(n-2r\) forms \(U_{2r+1}, \ldots U_n\) (\(U'_{2r+1}, \ldots U'_n\)) that together with them give \(n\) independent forms in \(u_1, \ldots u_n\) (\(u'_1, \ldots u'_n\)). Solving the equations
\[U_\alpha = U'_\alpha \qquad (\alpha=1, \ldots n)\]
for \(u_1, \ldots u_n\) or \(u'_1, \ldots u'_n\), we get a substitution that, together with the congruent one, transforms the two given pairs of forms into one another. Thus for two pairs of forms, agreement of the invariant \(p=2r\) is a sufficient condition for equivalence\Fn{Of course, there is also the condition that when \(a_1, \ldots a_n\) all vanish, \(a'_1, \ldots a'_n\) must all vanish as well.}.

It is easy to prove that this procedure gives all (congruent) transformations of the two pairs of forms into one another. For let \Go{en-q-F10-7-5}{(5.)} be any substitution under which we have
\[\sum a_{\alpha\beta}u_\alpha v_\beta=\sum a'_{\alpha\beta}u'_\alpha v'_\beta \quad \text{and} \quad \sum a_\alpha u_\alpha=\sum a'_\alpha u'_\alpha.\]
\NFolio{F10}{262}Then if \(c_1, \ldots c_r\) are given constants, \(2r\) independent linear forms \(U'_\varrho\) in \(u'_1, \ldots u'_n\) can be chosen so that
\[\sum a'_{\alpha\beta}u'_\alpha v'_\beta=\sum U'_\varrho V'_{r+\varrho}-U'_{r+\varrho}V'_\varrho \quad \text{and} \quad \sum a'_\alpha u'_\alpha=\sum c_\varrho U'_\varrho,\]
where \(V'_\varrho\) is the same function of \(v'_1, \ldots v'_n\) as \(U'_\varrho\) is of \(u'_1, \ldots u'_n\). Now if the inverse substitution \Go{en-q-F10-2-5s}{(5*.)} takes \(U'_\varrho\) and \(V'_\varrho\) into \(U_\varrho\) and \(V_\varrho\), it turns these equations into
\[\sum a_{\alpha\beta}u_\alpha v_\beta=\sum U_\varrho V_{r+\varrho}-U_{r+\varrho}V_\varrho \quad \text{and} \quad \sum a_\alpha u_\alpha=\sum c_\varrho U_\varrho.\]
Hence by \Go{en-F10-s9}{§ 9} the functions \(U_\varrho\) and \(V_\varrho\) are among those found by the procedure described in \Go{en-F10-s8}{§ 8} and § \Go{en-F10-s9}{9}. To the \(2r\) equations \(U_\varrho=U'_\varrho\) that follow from \Go{en-q-F10-7-5}{(5.)} we can always add \(n-2r\) more that, together with those \(2r\), fully replace equations \Go{en-q-F10-7-5}{(5.)}. So if we bring one of two given pairs of forms to its reduced form in a particular way, and the other in the most general way, the equations
\[U_\varrho = U'_\varrho \qquad (\varrho=1, \ldots 2r)\]
give the most general (congruent) transformation of the two pairs of forms into one another. Consequently every transformation can be put in a form in which it contains only \(p(=2r)\) necessary equations, but \(n-p\) superfluous ones that can be dropped without the substitution ceasing to take one pair of forms into the other.

\Head{\SecMark{F10-s11}{§ 11. Equivalence of pairs of forms with odd invariant p=2r+1}§ 11.}
\Head{Equivalence of pairs of forms with odd invariant \(p=2r+1\).}
The case in which the invariant \(p\) of the given pair of forms is an odd number \(m+1=2r+1\), so that the highest order of a nonvanishing minor is \(m\) in determinant \Go{en-q-F10-7-15}{(15.)} but \(m+2\) in \Go{en-q-F10-7-16}{(16.)}, is easily reduced to the case just treated. In this case the linear form \(U\) belongs to the second of the groups characterized in detail in \Go{en-F10-s7}{§ 7}, but it can easily be turned into a form of the first group by subtracting another linear form
\[U_0 = a_1^{(0)}u_1+\cdots+a_n^{(0)}u_n.\]

For example, we can take \(U_0=U\). But the most general form of this kind is found by setting \(U_0-U\) equal to a homogeneous linear function of the derivatives of \(W\) with arbitrary coefficients. Since \NFolio{F10}{263}the invariant of the pair of forms \(U-U_0\), \(W\) is then \(2r\), the linear forms
\[\begin{aligned} U_\varrho &= a_1^{(\varrho)}u_1+\cdots+a_n^{(\varrho)}u_n, \\ V_\varrho &= a_1^{(\varrho)}v_1+\cdots+a_n^{(\varrho)}v_n, \end{aligned} \qquad (\varrho = 1, \ldots 2r)\]
can be chosen so that we have\FA{q-F10-11-18s}
\[U = U_0+\sum\limits_{\varrho}{}_1^r c_\varrho U_\varrho, \tag{18*.}\]
and\FA{q-F10-11-19s}
\[W = \sum\limits_{\varrho}{}_1^r U_\varrho V_{r+\varrho}-U_{r+\varrho}V_\varrho,\tag{19*.}\]
where \(c_1, \ldots c_r\) are arbitrary given constants, which must all be zero if \(U_0 = U\), and must not all vanish otherwise. Conversely, if the forms \(U\) and \(W\) have been brought in any way to forms \Go{en-q-F10-11-18s}{(18*.)} and \Go{en-q-F10-11-19s}{(19*.)}, then the invariant of the pair of forms \(U-U_0\), \(W\) is \(2r\), so \(U_0\) is found in the way described above, and the procedure given in \Go{en-F10-s8}{§ 8} and § \Go{en-F10-s9}{9} then gives the forms \(U_1, \ldots U_{2r}\). The procedure we have followed here thus gives the most general reduction of the given pair of forms to forms \Go{en-q-F10-11-18s}{(18*.)} and \Go{en-q-F10-11-19s}{(19*.)}.

But it follows from these equations that
\[\begin{aligned} a_{\alpha\beta} &= \sum\limits_{\varrho}{}_1^r a_\alpha^{(\varrho)}a_\beta^{(r+\varrho)}-a_\alpha^{(r+\varrho)}a_\beta^{(\varrho)}, \\ a_\alpha &= a_\alpha^{(0)}+\sum\limits_{\varrho}{}_1^r c_\varrho a_\alpha^{(\varrho)}.\end{aligned}\]
Therefore determinant \Go{en-q-F10-7-16}{(16.)} is formed by composing the two systems of elements
\[\begin{array}{cccccccc} 0 & a_1^{(0)} & a_1^{(1)} & \ldots & a_1^{(r)} & a_1^{(r+1)} & \ldots & a_1^{(2r)} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & a_n^{(0)} & a_n^{(1)} & \ldots & a_n^{(r)} & a_n^{(r+1)} & \ldots & a_n^{(2r)} \\ 1 & 0 & 0 & \ldots & 0 & c_1 & \ldots & c_r \end{array} \qquad \begin{array}{cccccccc} -a_1^{(0)} & 0 & a_1^{(r+1)} & \ldots & a_1^{(2r)} & -a_1^{(1)} & \ldots & -a_1^{(r)} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -a_n^{(0)} & 0 & a_n^{(r+1)} & \ldots & a_n^{(2r)} & -a_n^{(1)} & \ldots & -a_n^{(r)} \\ 0 & 1 & c_1 & \ldots & c_r & 0 & \ldots & 0. \end{array}\]
Now since the highest order of a nonvanishing minor in determinant \Go{en-q-F10-7-16}{(16.)} is \(2r+2\), the determinants of order \((2r+2)\) in these systems cannot all vanish, and so in the system of elements
\[\begin{array}{ccccccc} a_\alpha^{(0)} & a_\alpha^{(1)} & \ldots & a_\alpha^{(r)} & a_\alpha^{(r+1)} & \ldots & a_\alpha^{(2r)} \end{array} \qquad (\alpha = 1, \ldots n)\]
not all determinants of order \((2r+1)\) are zero. Consequently the \(2r+1\) linear forms \(U_0,\penalty300  U_1,\penalty300  \ldots U_{2r}\) are independent, and the right sides \NFolio{F10}{264}of the equations are a linear form and an alternating bilinear form in the \(2r+1\) \emph{independent} variables \(U_0,\penalty300  U_1,\penalty300  \ldots U_{2r}\). These will be called the \emph{reduced forms} of \(U\) and \(W\).

The theorems derived in the preceding section for pairs of forms with even invariant now carry over directly to those with odd invariant. For two given pairs of forms, agreement of the invariant \(p\) is a sufficient condition for equivalence. The most general transformation of two pairs of forms of the \(p\)\textsuperscript{th} class into one another is found by bringing one in a particular way, the other in the most general way, to its reduced form, and then equating in order the \(p\) variables of one reduced form with those of the other. Every substitution can be put in a form in which it contains only \(p\) necessary equations, but \(n-p\) superfluous ones.

\Head{\SecMark{F10-s12}{§ 12. On transforming a bilinear form into another with fewer variables}§ 12.}
\Head{On transforming a bilinear form into another with fewer variables.}
Let the derivatives of the bilinear form
\[W = \sum\limits_{\alpha,\beta}{}_1^n a_{\alpha\beta}u_\alpha v_\beta\]
(which need not be alternating) be denoted by
\[U_\alpha = \frac{\partial W}{\partial u_\alpha} = \sum\limits_{\beta} a_{\alpha\beta}v_\beta, \quad V_\beta = \frac{\partial W}{\partial v_\beta} = \sum\limits_{\alpha} a_{\alpha\beta}u_\alpha.\]
If the form is transformed by the substitutions
\[u_\alpha = \sum\limits_{\varkappa}{}_1^n x_{\alpha\varkappa}u'_\varkappa, \quad v_\beta = \sum\limits_{\lambda}{}_1^n y_{\beta\lambda}v'_\lambda, \tag{\(\alpha\).}\]
whose determinants are nonzero, into
\[W' = \sum a'_{\varkappa\lambda}u'_\varkappa v'_\lambda,\]
then we have
\[a'_{\varkappa\lambda} = \sum\limits_{\alpha,\beta} a_{\alpha\beta}x_{\alpha\varkappa}y_{\beta\lambda},\]
or, on setting
\[\sum\limits_{\beta} a_{\alpha\beta}y_{\beta\lambda} = U_{\alpha\lambda}, \quad \sum\limits_{\alpha} a_{\alpha\beta}x_{\alpha\varkappa} = V_{\beta\varkappa},\]
we have
\[a'_{\varkappa\lambda} = \sum\limits_{\alpha} x_{\alpha\varkappa}U_{\alpha\lambda} = \sum\limits_{\beta} y_{\beta\lambda}V_{\beta\varkappa}.\]

Suppose that the form \(W'\) contains only the variables \(u'_1, \ldots u'_m\); \(v'_1, \ldots v'_m\). If then \(\nu\) is a number from \(m+1\) to \(n\), and \(\varkappa\) and \(\lambda\) are \NFolio{F10}{265}numbers from 1 to \(n\), we must have
\[a'_{\varkappa\nu} = 0, \quad a'_{\nu\lambda} = 0.\]
But since the determinant \(|x_{\alpha\varkappa}|\) of the \(n\) linear equations
\[a'_{\varkappa\nu} = \sum\limits_{\alpha} x_{\alpha\varkappa}U_{\alpha\nu} = 0 \qquad (\varkappa = 1, \ldots n)\]
is nonzero, we must have
\[U_{\alpha\nu} = \sum\limits_{\beta} a_{\alpha\beta}y_{\beta\nu} = 0,\]
so
\[y_{1\nu}, \ldots y_{n\nu} \qquad (\nu = m+1, \ldots n)\tag{\(\beta\).}\]
must be \(n-m\) solutions of the equations
\[U_\alpha = \sum\limits_{\beta} a_{\alpha\beta}v_\beta = 0 \qquad (\alpha = 1, \ldots n).\tag{\(\gamma\).}\]
Since the determinant of order \(n\), \(|y_{\beta\lambda}|\), is nonzero, the minors of order \((n-m)\) of the system \(y_{\beta\nu}\) cannot all vanish either, and so the \(n-m\) solutions (\(\beta\).) are independent. Similarly,
\[x_{1\nu}, \ldots x_{n\nu} \qquad (\nu = m+1, \ldots n)\tag{\(\delta\).}\]
are \(n-m\) independent solutions of the equations
\[V_\beta = \sum\limits_{\alpha} a_{\alpha\beta}u_\alpha = 0 \qquad (\beta = 1, \ldots n). \tag{\(\varepsilon\).}\]
But for equations (\(\gamma\).) or (\(\varepsilon\).) to have \(n-m\) independent solutions, all minors of order \((m+1)\) in the system of elements \(a_{\alpha\beta}\) must vanish.

Conversely, if this condition is satisfied, then equations (\(\gamma\).) have \(n-m\) independent solutions (\(\beta\).), and equations (\(\varepsilon\).) have \(n-m\) independent solutions (\(\delta\).). Since solutions (\(\beta\).) are independent, we can choose the quantities
\[y_{1\mu}, \ldots y_{n\mu} \qquad (\mu = 1, \ldots m)\]
so that the determinant of order \(n\), \(|y_{\beta\lambda}|\), is not zero. Similarly, we can choose the quantities
\[x_{1\mu}, \ldots x_{n\mu} \qquad (\mu = 1, \ldots m)\]
so that \(|x_{\alpha\varkappa}|\) does not vanish. Then the substitutions (\(\alpha\).) transform the form \(W\) into a form \(W'\) that contains only \(m\) variables in each set, and, as proved above, this is the most general way to transform a bilinear form for \NFolio{F10}{266}which all minors of order \((m+1)\) in its system of coefficients vanish into another with \(m\) pairs of variables.

If the form \(W\) is symmetric or alternating, then equations (\(\gamma\).) are identical with equations (\(\varepsilon\).). Hence we can choose first
\[y_{\alpha\nu} = x_{\alpha\nu} \qquad (\nu = m+1, \ldots n)\]
and then also
\[y_{\alpha\mu} = x_{\alpha\mu} \qquad (\mu = 1, \ldots m),\]
so that the substitutions (\(\alpha\).) become congruent. (Cf. \emph{Darboux}, \emph{Liouv}. Journ., Ann. 1874, p. 359--365.)

\ShortRule
\NFolio{F10}{267}\Head{\SecMark{F10-h891}{On the integrability conditions for a system of first-order linear differential equations}On the integrability conditions for a system of first-order linear differential equations.}
\Head{\SecMark{F10-s13}{§ 13. On adjoint systems of total and partial differential equations}§ 13.}
\Head{On adjoint systems of total and partial differential equations.}
Let\FA{q-F10-13-21}
\[a_1^{(\mu)}dx_1+\cdots+a_n^{(\mu)}dx_n = 0 \qquad (\mu=1,\ \ldots\ m)\tag{21.}\]
be a system of \(m(<n)\) independent first-order linear differential equations whose coefficients \(a_\alpha^{(\mu)}\) are given functions of \(x_1,\ \ldots\ x_n\). The differential equations are called independent if none of them can be expressed as a linear combination of the others, or if the determinants of order \(m\) of the coefficients do not all vanish. If we multiply them by any functions of \(x_1,\ \ldots\ x_n\) and add them, we say that such a linear combination\FA{q-F10-13-22}
\[a_1dx_1+\cdots+a_ndx_n = 0 \tag{22.}\]
also belongs to system \Go{en-q-F10-13-21}{(21.)}. This system of equations can also be replaced by any \(m\) independent linear combinations of its equations.

It may happen that among the linear combinations of the differential expressions \Go{en-q-F10-13-21}{(21.)} there is one that is the exact differential \(df\) of a function \(f(x_1, \ldots\ x_n)\). We then call the equation \(f=\alpha\), where \(\alpha\) is an arbitrary constant, an integral of the differential equations \Go{en-q-F10-13-21}{(21.)}. As is well known, several functions \(f_1,\penalty300 \ f_2,\penalty300 \ \ldots\) are independent or not according as their differentials \(df_1,\penalty300 \ df_2,\penalty300 \ \ldots\) are or are not independent linear functions of the differentials \(dx_1,\ \ldots\ dx_n\). This observation shows that \(m\) differential equations \Go{en-q-F10-13-21}{(21.)} can have no more than \(m\) independent (distinct) integrals. For no more than \(m\) independent combinations of the differential expressions \Go{en-q-F10-13-21}{(21.)} can be formed at all, and hence no more than \(m\) that are exact differentials.

A system of \(m\) linear differential equations that has \(m\) independent integrals will be called a \emph{complete system}. If \(m=n-1\) (or \(n\)), then system \Go{en-q-F10-13-21}{(21.)} is always complete.

\NFolio{F10}{268}According as the expression
\[df = \frac{\partial f}{\partial x_1}dx_1+\cdots+\frac{\partial f}{\partial x_n}dx_n\]
can or cannot be expressed as a linear combination of expressions \Go{en-q-F10-13-21}{(21.)}, the determinants of order \((m+1)\) in the system of elements\FA{q-F10-13-23s}
\[\left\{\begin{array}{ccc} a_1^{(1)} & \ldots & a_n^{(1)} \\ \dots & \dots & \dots \\ a_1^{(m)} & \ldots & a_n^{(m)} \\ \frac{\partial f}{\partial x_1} & \ldots & \frac{\partial f}{\partial x_n}\end{array}\right. \tag{23*.}\]
all vanish or do not all vanish. If we set these determinants equal to zero, however, we get a system of homogeneous linear partial differential equations (cf. \emph{Hamburger}, this Journal, vol. 81, p. 252), which therefore has as many solutions as system \Go{en-q-F10-13-21}{(21.)} has integrals. Now for all determinants of order \((m+1)\) in \Go{en-q-F10-13-23s}{(23*.)} to vanish, it is necessary and sufficient that all values of \(u_1,\ \ldots\ u_n\) that satisfy the equations\FA{q-F10-13-10}
\[a_1^{(\mu)}u_1+\cdots+a_n^{(\mu)}u_n = 0 \qquad (\mu=1,\ \ldots\ m)\tag{10.}\]
also satisfy the equation
\[\frac{\partial f}{\partial x_1}u_1+\cdots+\frac{\partial f}{\partial x_n}u_n = 0.\]
Thus if\FA{q-F10-13-12}
\[A_1^{(\nu)},\ \ldots\ A_n^{(\nu)} \qquad (\nu=1,\ \ldots\ n-m)\tag{12.}\]
are \(n-m\) independent solutions of equations \Go{en-q-F10-13-10}{(10.)}, then\FA{q-F10-13-23}
\[A_1^{(\nu)}\frac{\partial f}{\partial x_1}+\cdots+A_n^{(\nu)}\frac{\partial f}{\partial x_n} = 0 \qquad (\nu=1,\ \ldots\ n-m)\tag{23.}\]
are \(n-m\) independent partial differential equations satisfied by every function \(f\) that, when set equal to an arbitrary constant, gives an integral of the total differential equations \Go{en-q-F10-13-21}{(21.)}. Thus we will call \Go{en-q-F10-13-23}{(23.)} or \Go{en-q-F10-13-23s}{(23*.)} the system of partial differential equations \emph{adjoint} to or \emph{associated} with the system of total differential equations \Go{en-q-F10-13-21}{(21.)}. (Cf. \emph{Boole}, Differential-Equations, Suppl. Vol. Chapt. XXV, p. 75--78.) If system \Go{en-q-F10-13-21}{(21.)} is complete, the number \(m\) of solutions of the partial differential equations \Go{en-q-F10-13-23}{(23.)} equals the difference between the number of independent variables \(n\) and the number of equations \(n-m\). \NFolio{F10}{269}Following \emph{Clebsch} (this Journal, vol. 65, p. 258), we call such a system complete.

Now, conversely, let a system of \(n-m\) independent partial differential equations \Go{en-q-F10-13-23}{(23.)} be given. We also count every linear combination of these equations as belonging to this system. If they have a solution \(f\), the linear equations\FA{q-F10-13-13}
\[A_1^{(\nu)}u_1+\cdots+A_n^{(\nu)}u_n = 0 \qquad (\nu=1,\ \ldots\ n-m)\tag{13.}\]
have the solution
\[u_1 = \frac{\partial f}{\partial x_1},\ \ldots\ u_n = \frac{\partial f}{\partial x_n}.\]

Now if\FA{q-F10-13-14}
\[a_1^{(\mu)},\ \ldots\ a_n^{(\mu)} \qquad (\mu=1,\ \ldots\ m)\tag{14.}\]
are \(m\) independent solutions of equations \Go{en-q-F10-13-13}{(13.)}, then any particular solution, including the one just mentioned, can be expressed as a linear combination of them. Consequently the expression
\[\frac{\partial f}{\partial x_1}dx_1+\cdots+\frac{\partial f}{\partial x_n}dx_n\]
can be expressed as a linear combination of the expressions
\[a_1^{(\mu)}dx_1+\cdots+a_n^{(\mu)}dx_n \qquad (\mu=1,\ \ldots\ m),\]
and so by the definition above the equation \(f=\alpha\) is an integral of the differential equations \Go{en-q-F10-13-21}{(21.)}. Since those differential equations are formed by substituting each solution of the linear equations \Go{en-q-F10-13-13}{(13.)} into the equation
\[dx_1u_1+\cdots+dx_nu_n = 0,\]
they can also be found by setting the determinants of order \((n-m+1)\) of the system of elements\FA{q-F10-13-21s}
\[\left\{\begin{array}{ccc} A_1^{(1)} & \ldots & A_n^{(1)} \\ \dots & \dots & \dots \\ A_1^{(n-m)} & \ldots & A_n^{(n-m)} \\ dx_1 & \ldots & dx_n\end{array}\right. \tag{21*.}\]
equal to zero.

We will call the system of equations \Go{en-q-F10-13-21}{(21.)} or \Go{en-q-F10-13-21s}{(21*.)} the system \NFolio{F10}{270}of total differential equations \emph{associated} with or \emph{adjoint} to the system of partial differential equations \Go{en-q-F10-13-23}{(23.)}.

The number of solutions of the partial differential equations \Go{en-q-F10-13-23}{(23.)} equals the number of integrals of the associated total differential equations \Go{en-q-F10-13-21}{(21.)}. If one system is complete, so is the other; if one is not, neither is the other. The conditions for the system of total differential equations \Go{en-q-F10-13-21}{(21.)} or the adjoint system of partial differential equations \Go{en-q-F10-13-23}{(23.)} to be complete will be called the \emph{integrability conditions}.

\Head{\SecMark{F10-s14}{§ 14. Derivation of the integrability conditions from the Jacobi-Clebsch theory of partial differential equations}§ 14.}
\Head{Derivation of the integrability conditions from the \emph{Jacobi-Clebsch} theory of partial differential equations.}
According to \emph{Jacobi} and \emph{Clebsch} (this Journal, vol. 65, p. 258), the following condition is necessary and sufficient for the system of partial differential equations \Go{en-q-F10-13-23}{(23.)} to be complete.

If
\[\begin{aligned} A(f) &= A_1\frac{\partial f}{\partial x_1}+\cdots+A_n\frac{\partial f}{\partial x_n} = 0, \\ B(f) &= B_1\frac{\partial f}{\partial x_1}+\cdots+B_n\frac{\partial f}{\partial x_n} = 0\end{aligned}\]
are any two of the differential equations \Go{en-q-F10-13-23}{(23.)} (or linear combinations of them), then
\[A(B(f))-B(A(f)) = (A(B_1)-B(A_1))\frac{\partial f}{\partial x_1}+\cdots+(A(B_n)-B(A_n))\frac{\partial f}{\partial x_n} = 0\]
must also belong to the system. Thus all values
\[u_1 = a_1,\ \ldots\ u_n = a_n\]
that satisfy equations \Go{en-q-F10-13-13}{(13.)} must also satisfy the equation
\[\sum\limits_{\alpha}(A(B_\alpha)-B(A_\alpha))a_\alpha = 0,\]
which, when written out, reads
\[\sum\limits_{\alpha,\beta}\left(A_\beta\frac{\partial B_\alpha}{\partial x_\beta}-B_\beta\frac{\partial A_\alpha}{\partial x_\beta}\right)a_\alpha = 0.\]
But we have
\[\sum A_\alpha a_\alpha = 0, \quad \sum B_\alpha a_\alpha = 0\]
\NFolio{F10}{271}and hence
\[\sum\limits_{\alpha}\frac{\partial A_\alpha}{\partial x_\beta}a_\alpha=-\sum\limits_{\alpha}A_\alpha\frac{\partial a_\alpha}{\partial x_\beta},\quad \sum\limits_{\alpha}\frac{\partial B_\alpha}{\partial x_\beta}a_\alpha=-\sum\limits_{\alpha}B_\alpha\frac{\partial a_\alpha}{\partial x_\beta}.\]

So in place of the equation above we can write
\[-\sum\limits_{\alpha,\beta}A_\beta B_\alpha\frac{\partial a_\alpha}{\partial x_\beta}+\sum\limits_{\alpha,\beta}B_\beta A_\alpha\frac{\partial a_\alpha}{\partial x_\beta}=0,\]
or, if for brevity we set
\[a_{\alpha\beta}=\frac{\partial a_\alpha}{\partial x_\beta}-\frac{\partial a_\beta}{\partial x_\alpha},\tag{6.}\]
we can write
\[\sum a_{\alpha\beta}A_\alpha B_\beta=0.\]

In this equation, for \(A_1, \ldots A_n\); \(B_1, \ldots B_n\) we need only take each pair of distinct rows of the quantities \Go{en-q-F10-13-12}{(12.)}, and for \(a_1, \ldots a_n\) only the quantities \Go{en-q-F10-13-14}{(14.)} taken in turn. The equation then also holds (cf. \emph{Clebsch}, this Journal, vol. 65, p. 258) if we set
\[a_\alpha=\sum\limits_{\mu}m_\mu a_\alpha^{(\mu)},\quad A_\alpha=\sum\limits_{\varrho}r_\varrho A_\alpha^{(\varrho)},\quad B_\alpha=\sum\limits_{\sigma}s_\sigma A_\alpha^{(\sigma)}.\]
For if we set
\[a_{\alpha\beta}^{(\mu)}=\frac{\partial a_\alpha^{(\mu)}}{\partial x_\beta}-\frac{\partial a_\beta^{(\mu)}}{\partial x_\alpha},\tag{6*.}\]
its left side becomes
\[\sum\left(m_\mu a_{\alpha\beta}^{(\mu)}r_\varrho A_\alpha^{(\varrho)}s_\sigma A_\beta^{(\sigma)}+\left(a_\alpha^{(\mu)}\frac{\partial m_\mu}{\partial x_\beta}-a_\beta^{(\mu)}\frac{\partial m_\mu}{\partial x_\alpha}\right)r_\varrho A_\alpha^{(\varrho)}s_\sigma A_\beta^{(\sigma)}\right),\]
where the sum extends over all the indices. But this expression is a linear combination of the sums
\[\sum\limits_{\alpha,\beta}a_{\alpha\beta}^{(\mu)}A_\alpha^{(\varrho)}A_\beta^{(\sigma)},\quad \sum\limits_{\alpha}a_\alpha^{(\mu)}A_\alpha^{(\varrho)},\quad \sum\limits_{\beta}a_\beta^{(\mu)}A_\beta^{(\sigma)},\]
the first of which vanishes by hypothesis and the other two by equation \Go{en-q-F10-3-11}{(11.)}.

Thus for the system of total differential equations \Go{en-q-F10-13-21}{(21.)} to be complete, it is necessary and sufficient that the \(m\) alternating bilinear forms (covariants)
\[W_\mu=\sum\limits_{\alpha,\beta}a_{\alpha\beta}^{(\mu)}u_\alpha v_\beta\]
vanish when any two solutions of the linear equations \Go{en-q-F10-13-10}{(10.)} \NFolio{F10}{272}are substituted for the variables. If \Go{en-q-F10-13-22}{(22.)} denotes (as it always will below) any of equations \Go{en-q-F10-13-21}{(21.)} or a linear combination of them, then the covariant
\[W=\sum a_{\alpha\beta}u_\alpha v_\beta\]
also vanishes when the linear equations \Go{en-q-F10-13-10}{(10.)}, together with the congruent equations, hold among the variables.

\Head{\SecMark{F10-s15}{§ 15. Direct derivation of the integrability conditions following Deahna}§ 15.}
\Head{Direct derivation of the integrability conditions following \emph{Deahna}.}
The result of the preceding section was derived directly by \emph{Deahna} (this Journal, vol. 20, p. 340), without reducing the total differential equations to partial ones. His proof, presented in a more symmetric and algebraic form, is as follows.

If the total differential equations \Go{en-q-F10-13-21}{(21.)} have \(m\) independent integrals \(f_1=\alpha_1, \ldots f_m=\alpha_m\), we adjoin to the \(m\) independent functions \(f_1, \ldots f_m\) another \(n-m\) functions \(t_1, \ldots t_{n-m}\) of \(x_1, \ldots x_n\) that together with them give \(n\) independent functions. Then \(x_1, \ldots x_n\) are likewise \(n\) independent functions of \(f_1, \ldots f_m\), \(t_1, \ldots t_{n-m}\), and consequently the determinant
\[\sum\pm\frac{\partial x_1}{\partial f_1}\cdots\frac{\partial x_m}{\partial f_m}\frac{\partial x_{m+1}}{\partial t_1}\cdots\frac{\partial x_n}{\partial t_{n-m}}\]
is nonzero. Hence in the last \(n-m\) columns of this determinant, that is, in the system of elements \(\frac{\partial x_\alpha}{\partial t_\nu}\), the minors of order \((n-m)\) cannot all vanish. Now let the differential expression \Go{en-q-F10-15-22}{(22.)} become
\[g_1df_1+\cdots+g_mdf_m+h_1dt_1+\cdots+h_{n-m}dt_{n-m}\]
when we introduce \(f_1, \ldots f_m\), \(t_1, \ldots t_{n-m}\) as independent variables in place of \(x_1, \ldots x_n\). Since \Go{en-q-F10-15-22}{(22.)} vanishes when \(df_1, \ldots df_m\) are zero, we must have
\[h_1dt_1+\cdots+h_{n-m}dt_{n-m}=0\]
without any relation holding among the variables \(t_1, \ldots t_{n-m}\); thus we must have
\[h_\nu=a_1\frac{\partial x_1}{\partial t_\nu}+\cdots+a_n\frac{\partial x_n}{\partial t_\nu}=0\qquad(\nu=1, \ldots n-m).\tag{\(\alpha\).}\]
\NFolio{F10}{273}Consequently (cf. \Go{en-F10-s2}{§ 2}) we must also have
\[\frac{\partial}{\partial t_\sigma}\left(\sum\limits_{\alpha}a_\alpha\frac{\partial x_\alpha}{\partial t_\varrho}\right)-\frac{\partial}{\partial t_\varrho}\left(\sum\limits_{\alpha}a_\alpha\frac{\partial x_\alpha}{\partial t_\sigma}\right)=\sum\limits_{\alpha,\beta}a_{\alpha\beta}\frac{\partial x_\alpha}{\partial t_\varrho}\frac{\partial x_\beta}{\partial t_\sigma}=0.\tag{\(\beta\).}\]

Equations (\(\alpha\).) and (\(\beta\).) hold on the assumption that in the functions \(a_\alpha\) and \(a_{\alpha\beta}\) the variables \(x_1, \ldots x_n\) are expressed in terms of \(t_1, \ldots t_{n-m}\), \(\alpha_1, \ldots \alpha_m\). But if their left sides vanish identically as functions of the \(n\) independent variables \(t_1, \ldots t_{n-m}\), \(\alpha_1, \ldots \alpha_m\), they must also vanish when we substitute for these variables functions of any other variables, for example, \(f_\mu(x_1\ldots x_n)\) for \(\alpha_\mu\) and its expression in terms of \(x_1, \ldots x_n\) for \(t_\nu\). The symbols \(a_\alpha\) and \(a_{\alpha\beta}\) then regain their original meaning, while \(\frac{\partial x_\alpha}{\partial t_\nu}\) becomes a function of \(x_1, \ldots x_n\) that we will denote by \(x_\alpha^{(\nu)}\). These functions satisfy identically the equations
\[a_1x_1^{(\nu)}+\cdots+a_nx_n^{(\nu)}=0,\tag{\(\gamma\).}\]
and
\[\sum\limits_{\alpha,\beta}a_{\alpha\beta}x_\alpha^{(\varrho)}x_\beta^{(\sigma)}=0.\tag{\(\delta\).}\]
Since the first of these represents the \(m\) equations
\[a_1^{(\mu)}x_1^{(\nu)}+\cdots+a_n^{(\mu)}x_n^{(\nu)}=0\qquad(\mu=1, \ldots m),\]
\[x_1^{(\nu)}, \ldots x_n^{(\nu)}\qquad(\nu=1, \ldots n-m)\tag{\(\gamma\).}\]
are \(n-m\) solutions of equations \Go{en-q-F10-13-10}{(10.)}. The determinants of order \((n-m)\) of the quantities \(x_\alpha^{(\nu)}\) are functions of \(x_1, \ldots x_n\). If they were identically zero, they would remain so if we substituted for \(x_1, \ldots x_n\) their expressions in terms of \(t_1, \ldots t_{n-m}\), \(f_1, \ldots f_m\). But the determinants of order \((n-m)\) of the derivatives \(\frac{\partial x_\alpha}{\partial t_\nu}\), into which the quantities \(x_\alpha^{(\nu)}\) are transformed by this substitution, are not all zero. Thus the \(n-m\) solutions (\(\gamma\).) are independent, and every other solution of equations \Go{en-q-F10-13-10}{(10.)} can be expressed as a linear combination of them. So if \(A_1, \ldots A_n\); \(B_1, \ldots B_n\) are any two solutions of these equations, then
\[A_\alpha=\sum\limits_{\varrho}r_\varrho x_\alpha^{(\varrho)},\qquad B_\beta=\sum\limits_{\sigma}s_\sigma x_\beta^{(\sigma)}\]
and hence
\[\sum\limits_{\alpha,\beta}a_{\alpha\beta}A_\alpha B_\beta=\sum\limits_{\varrho,\sigma}r_\varrho s_\sigma(\sum\limits_{\alpha,\beta}a_{\alpha\beta}x_\alpha^{(\varrho)}x_\beta^{(\sigma)})=0.\]
\NFolio{F10}{274}Thus for the differential equations \Go{en-q-F10-13-21}{(21.)} to form a complete system, the covariant
\[W = \sum a_{\alpha\beta} u_\alpha v_\beta\]
(which represents \(m\) bilinear forms \(W_1, \ldots W_m\)) must vanish when any two solutions of equations \Go{en-q-F10-13-10}{(10.)} are substituted for the variables.

\emph{Deahna} proves as follows that the conditions found to be necessary are also sufficient:

As shown above, these conditions remain satisfied if we replace the given \(m\) differential equations \Go{en-q-F10-13-21}{(21.)} by \(m\) independent linear combinations of them. But they also continue to hold when new variables \(x'_1, \ldots x'_n\) are introduced in place of \(x_1, \ldots x_n\), since by \Go{en-F10-s2}{§ 2} the forms \(W\) are covariants. I will now show that by using these two transformations we can replace the given differential equations by \(m\) others that contain one fewer variable.

First I consider the special case in which the differential of a particular variable, say \(dx_n\), has coefficient zero in all equations \Go{en-q-F10-13-21}{(21.)}. Among the determinants of order \(m\) of the quantities \(a^{(\mu)}_\alpha\), which do not all vanish, suppose that
\[M = \sum \pm a^{(1)}_1 \ldots a^{(m)}_m\]
is nonzero. If \(a_1, \ldots a_m\) are any given quantities, we can always form a linear combination of the differential expressions \Go{en-q-F10-13-21}{(21.)} in which the coefficients of \(dx_1, \ldots dx_m\) have the values \(a_1, \ldots a_m\), since to do so we need only solve \(m\) linear equations with nonvanishing determinant \(M\). Hence we can form a linear combination of the given differential equations\FA{q-F10-15-22}
\[a_1 dx_1 + \cdots + a_m dx_m + a_{m+1} dx_{m+1} + \cdots + a_{n-1} dx_{n-1} = 0\tag{22.}\]
in which \(a_1, \ldots a_m\) do not contain the variable \(x_n\). Then the bilinear form
\[W = \sum a_{\alpha\beta} u_\alpha v_\beta\]
must vanish for every pair of solutions of equations \Go{en-q-F10-13-10}{(10.)}. Now in such a solution the value of \(v_n\) is completely arbitrary, since \(v_n\) has coefficient zero in all equations \Go{en-q-F10-13-10}{(10.)}. Thus in \(W\) \NFolio{F10}{275}the factor of \(v_n\),
\[\frac{\partial a_{m+1}}{\partial x_n} u_{m+1} + \cdots + \frac{\partial a_{n-1}}{\partial x_n} u_{n-1},\tag{\(\delta\).}\]
must vanish when \(u_1, \ldots u_{n-1}\) satisfy the equations
\[a^{(\mu)}_1 u_1 + \cdots + a^{(\mu)}_{n-1} u_{n-1} = 0 \qquad (\mu = 1, \ldots m).\]
But in solving these equations, since \(M\) is nonzero, we can assign completely arbitrary values to the quantities \(u_{m+1}, \ldots u_{n-1}\). Hence the coefficients in the linear form (\(\delta\).) must satisfy \(\frac{\partial a_\alpha}{\partial x_n} = 0\). So the variable \(x_n\) no longer occurs at all in expression \Go{en-q-F10-15-22}{(22.)}.

Now if \(b^{(\sigma)}_\varrho\) \((\varrho,\penalty300  \sigma = 1,\penalty300  \ldots m)\) are \(m^2\) functions of \(x_1, \ldots x_{n-1}\) for which the determinant \(|b^{(\sigma)}_\varrho|\) is nonzero (for example, \(b^{(\sigma)}_\varrho\) equal to \(0\) or \(-1\) according as \(\varrho\) and \(\sigma\) are different or equal), we can form \(m\) linear combinations of the differential equations \Go{en-q-F10-13-21}{(21.)} such that in the \(\sigma\)\textsuperscript{th} combination the coefficient of \(dx_\varrho\) is \(b^{(\sigma)}_\varrho\). They are independent of one another because \(|b^{(\sigma)}_\varrho|\) does not vanish, and they no longer contain the variable \(x_n\), because the coefficients of the differentials \(dx_1, \ldots dx_m\) are free of \(x_n\).

The general case can be reduced to the special case just dealt with by introducing new variables. This is clear for \(m = n-1\). For if we introduce the \(n-1\) integrals in place of \(n-1\) variables, the differential of the \(n\)\textsuperscript{th} variable no longer occurs in the transformed differential expressions. To reduce the case \(m < n-1\) to the case \(m = n-1\), we adjoin to the given \(m\) differential equations another \(n-m-1\) (for example, \(dx_{m+2} = 0, \ldots dx_n = 0\)). In other words:

Let \(A_1, \ldots A_n\) be any solution of equations \Go{en-q-F10-13-10}{(10.)} in which, say, \(A_n\) is nonzero. Then the differential equations
\[dx_1 : dx_2 : \ldots : dx_n = A_1 : A_2 : \ldots : A_n\]
have as integrals \(n-1\) equations that contain \(n-1\) arbitrary constants \(x'_1, \ldots x'_{n-1}\) and can be put in the form
\[x_\alpha = \varphi_\alpha(x_n, x'_1, \ldots x'_{n-1}) \qquad (\alpha = 1, \ldots n-1).\tag{\(\varepsilon\).}\]
Since consequently
\[dx_1 : \ldots : dx_{n-1} : dx_n = \frac{\partial \varphi_1}{\partial x_n} : \ldots : \frac{\partial \varphi_{n-1}}{\partial x_n} : 1,\]
\NFolio{F10}{276}we also have
\[A_1 : \ldots : A_{n-1} : A_n = \frac{\partial \varphi_1}{\partial x_n} : \ldots : \frac{\partial \varphi_{n-1}}{\partial x_n} : 1,\]
and since \(A_1, \ldots A_n\) satisfy equations \Go{en-q-F10-13-10}{(10.)} and
\[a_1 u_1 + \cdots + a_n u_n = 0\]
is a linear combination of them, we have
\[a_1 \frac{\partial \varphi_1}{\partial x_n} + \cdots + a_{n-1} \frac{\partial \varphi_{n-1}}{\partial x_n} + a_n = 0,\]
if we substitute the expressions \(\varphi_1, \ldots \varphi_{n-1}\) for the variables \(x_1, \ldots x_{n-1}\) in the functions \(a_1, \ldots a_n\). If we now use equations (\(\varepsilon\).) to introduce the quantities \(x'_1, \ldots x'_{n-1}\) as new variables in place of \(x_1, \ldots x_{n-1}\), we get
\[a_1 dx_1 + \cdots + a_n dx_n = a'_1 dx'_1 + \cdots + a'_{n-1} dx'_{n-1} + a'_n dx'_n,\]
where
\[a'_n = a_1 \frac{\partial \varphi_1}{\partial x_n} + \cdots + a_{n-1} \frac{\partial \varphi_{n-1}}{\partial x_n} + a_n = 0.\]
The new differential equations therefore no longer contain \(dx_n\), and so they can be replaced by \(m\) independent linear combinations in which \(x_n\) no longer occurs at all.

By repeating this procedure, we reduce the \(m\) given differential equations \Go{en-q-F10-13-21}{(21.)} in \(n\) variables to \(m\) differential equations in \(m\) independent variables \(f_1, \ldots f_m\),
\[h^{(\mu)}_1 df_1 + \cdots + h^{(\mu)}_m df_m = 0 \qquad (\mu = 1, \ldots m), \tag{\(\zeta\).}\]
which, when \(f_1, \ldots f_m\) are expressed in terms of \(x_1, \ldots x_n\), are linear combinations of equations \Go{en-q-F10-13-21}{(21.)}. Since the \(m\) expressions (\(\zeta\).) are independent, conversely \(df_1, \ldots df_m\) can be expressed as linear combinations of them and hence of expressions \Go{en-q-F10-13-21}{(21.)}. Thus there are \(m\) independent linear combinations of expressions \Go{en-q-F10-13-21}{(21.)} that are exact differentials, and therefore the differential equations \Go{en-q-F10-13-21}{(21.)} form a complete system.

\Head{\SecMark{F10-h921}{§ 15. Second form of the integrability conditions}§ 15.}
\Head{Second form of the integrability conditions.}
We have already determined in \Go{en-F10-s9}{§ 9} the necessary and sufficient conditions for the bilinear form
\[W = \sum a_{\alpha\beta} u_\alpha v_\beta\]
\NFolio{F10}{277}to vanish when any two solutions of the linear equations \Go{en-q-F10-13-10}{(10.)} are substituted for the variables. They can be summed up by saying that in the determinant\FA{q-F10-15-24}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a^{(1)}_1 & \ldots & a^{(m)}_1 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a^{(1)}_n & \ldots & a^{(m)}_n \\ -a^{(1)}_1 & \ldots & -a^{(1)}_n & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ -a^{(m)}_1 & \ldots & -a^{(m)}_n & 0 & \ldots & 0\end{vmatrix} \tag{24.}\]
all minors of order \((2m+1)\) vanish.

We can arrive directly at this second form of the integrability conditions (in which we are to substitute for the coefficients of \(W\) those of \(W_1, \ldots W_m\) in turn) as follows. If \(df_1, \ldots df_m\) are \(m\) independent combinations of the \(m\) differential expressions \Go{en-q-F10-13-21}{(21.)}, then conversely the latter are \(m\) independent combinations of \(df_1, \ldots df_m\),
\[a^{(\mu)}_1 dx_1 + \cdots + a^{(\mu)}_n dx_n = g^{(\mu)}_1 df_1 + \cdots + g^{(\mu)}_m df_m. \tag{\(\alpha\).}\]
If, in addition to the \(m\) independent equations \Go{en-q-F10-13-21}{(21.)}, the given system of differential equations contains others
\[a^{(\lambda)}_1 dx_1 + \cdots + a^{(\lambda)}_n dx_n = 0 \qquad (\lambda = m+1, \ldots l)\]
that are linear combinations of them, these will be called \emph{superfluous}. (Cf. \emph{Christoffel}, this Journal, vol. 68, p. 247.) Since their left sides can also be expressed as linear combinations of \(df_1, \ldots df_m\), equations of the form (\(\alpha\).) also hold for \(\mu = m+1, \ldots l\), from which it follows that
\[a^{(\mu)}_\alpha = g^{(\mu)}_1 \frac{\partial f_1}{\partial x_\alpha} + \cdots + g^{(\mu)}_m \frac{\partial f_m}{\partial x_\alpha} \qquad (\mu = 1, \ldots m, m+1, \ldots l).\]
Finally, if \Go{en-q-F10-15-22}{(22.)} is any one of the differential equations \Go{en-q-F10-13-21}{(21.)} or a linear combination of them, then \(a_\alpha\) likewise has the form
\[a_\alpha = g_1 \frac{\partial f_1}{\partial x_\alpha} + \cdots + g_m \frac{\partial f_m}{\partial x_\alpha},\]
and consequently
\[a_{\alpha\beta} = \frac{\partial a_\alpha}{\partial x_\beta} - \frac{\partial a_\beta}{\partial x_\alpha} = \sum\limits_{\mu} \frac{\partial f_\mu}{\partial x_\alpha} \frac{\partial g_\mu}{\partial x_\beta} - \frac{\partial f_\mu}{\partial x_\beta} \frac{\partial g_\mu}{\partial x_\alpha}. \tag{\(\beta\).}\]
By composing the two systems \NFolio{F10}{278}of elements
\[
\begin{array}{cccccc} \frac{\partial f_1}{\partial x_1} & \ldots & \frac{\partial f_m}{\partial x_1} & \frac{\partial g_1}{\partial x_1} & \ldots & \frac{\partial g_m}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ \frac{\partial f_1}{\partial x_n} & \ldots & \frac{\partial f_m}{\partial x_n} & \frac{\partial g_1}{\partial x_n} & \ldots & \frac{\partial g_m}{\partial x_n} \\ 0 & \ldots & 0 & g_1^{(1)} & \ldots & g_m^{(1)} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & 0 & g_1^{(l)} & \ldots & g_m^{(l)} \end{array} \qquad \begin{array}{cccccc} \frac{\partial g_1}{\partial x_1} & \ldots & \frac{\partial g_m}{\partial x_1} & -\frac{\partial f_1}{\partial x_1} & \ldots & -\frac{\partial f_m}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ \frac{\partial g_1}{\partial x_n} & \ldots & \frac{\partial g_m}{\partial x_n} & -\frac{\partial f_1}{\partial x_n} & \ldots & -\frac{\partial f_m}{\partial x_n} \\ g_1^{(1)} & \ldots & g_m^{(1)} & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ g_1^{(l)} & \ldots & g_m^{(l)} & 0 & \ldots & 0,\end{array}\]
we therefore get the determinant\FA{q-F10-15-24s}
\[%
. \tag{24*.}\]

Since each of the two systems of elements has only \(2m\) columns, all minors of order \((2m+1)\) in this determinant must vanish.

\Head{\SecMark{F10-s16}{§ 16. Third form of the integrability conditions}§ 16. Third form of the integrability conditions.}
Among the determinants of order \(m\) of the system \(a_{\alpha}^{(\mu)}\), which do not all vanish, let, as above,
\[M = \sum \pm a_1^{(1)} \ldots a_m^{(m)}\]
be different from zero. Then the minor of order \(2m\) of the determinant \Go{en-q-F10-15-24}{(24.)}
\[%
 = M^2\]
is not zero. By \Go{en-F10-s5}{§ 5}, therefore, for all its minors of order \((2m+1)\) to vanish it is necessary and sufficient that those principal minors of order \((2m+2)\) be zero which one gets \NFolio{F10}{279}from
\[%
 = 0\tag{\(\alpha\).}\]
by putting for \(\varrho\) and \(\sigma\) all the different pairs of unequal numbers from \(m+1\) to \(n\). It follows that the system \Go{en-q-F10-13-21}{(21.)} is complete if the \(\frac{(n-m)(n-m-1)}{2}\) systems
\[a_1^{(\mu)}dx_1 + \cdots + a_m^{(\mu)}dx_m + a_{\varrho}^{(\mu)}dx_{\varrho} + a_{\sigma}^{(\mu)}dx_{\sigma} = 0 \qquad (\mu = 1, \ldots m), \tag{\(\beta\).}\]
in which \(x_{m+1}, \ldots x_n\), with the exception of \(x_{\varrho}\), \(x_{\sigma}\), are to be considered as constants, are complete. Now the determinants (\(\alpha\).) are squares. Instead of calculating the expressions of which they are the squares, we will derive this third form of the integrability conditions in another way.

We first consider the case \(m = n-2\), to which, by the remark just made, the general case can be reduced. \(n-2\) independent linear forms in \(n\) variables
\[a_1^{(\mu)}u_1 + \cdots + a_n^{(\mu)}u_n \qquad (\mu = 1, \ldots n-2)\]
have an associated bilinear form
\[\begin{vmatrix} a_1^{(1)} & \ldots & a_n^{(1)} \\ \dots & \dots & \dots \\ a_1^{(n-2)} & \ldots & a_n^{(n-2)} \\ U_1 & \ldots & U_n \\ V_1 & \ldots & V_n \end{vmatrix} = \sum A_{\alpha\beta}U_{\alpha}V_{\beta}\FnM,\]\FnT{Since this form changes sign when \(U_1, \ldots U_n\) are interchanged with \(V_1, \ldots V_n\), it is an alternating one; thus \(A_{\alpha\alpha} = 0\) and \(A_{\alpha\beta} = -A_{\beta\alpha}\). If one chooses, as is possible, the \(2n\) quantities \(a_{\alpha}^{(n-1)}\) and \(a_{\alpha}^{(n)}\) \((\alpha = 1, \ldots n)\) in such a way that the determinant \(N = \sum \pm a_1^{(1)} \ldots a_n^{(n)}\) does not vanish, then the substitution \(U_{\alpha} = a_{\alpha}^{(1)}U'_1 + \cdots + a_{\alpha}^{(n)}U'_n\) \((\alpha = 1, \ldots n)\) (and the congruent one) takes that form into another \((N(U'_{n-1}V'_n - U'_nV'_{n-1}))\), which contains only two pairs of variables. Therefore (§ 12) the minors of the third and higher orders of the system \(A_{\alpha\beta}\) must vanish. The square roots of the principal minors of order four give the known relation \[A_{\alpha\beta}A_{\gamma\delta} + A_{\alpha\gamma}A_{\delta\beta} + A_{\alpha\delta}A_{\beta\gamma} = 0.\]}
\NFolio{F10}{280}where \(U_1, \ldots U_n\); \(V_1, \ldots V_n\) are variables that are to be transformed contragrediently to the variables \(u_1, \ldots u_n\), that is, by the transposed substitution. But if \(\sum A_{\alpha\beta}U_{\alpha}V_{\beta}\) and \(\sum a_{\alpha\beta}u_{\alpha}v_{\beta}\) are a contravariant and a covariant of a system of forms, then (cf., for example, \emph{Aronhold}, this Journal, vol. 62, p. 339) \(\sum A_{\alpha\beta}a_{\alpha\beta}\) is an invariant of that system. Now if
\[f_1 = \alpha_1, \ldots f_{n-2} = \alpha_{n-2}\]
are \(n-2\) independent integrals of the differential equations \Go{en-q-F10-13-21}{(21.)}, then the substitution \(f_1 = x'_1, \ldots f_{n-2} = x'_{n-2}\) takes the expression \Go{en-q-F10-15-22}{(22.)} into \(a'_1dx'_1 + \cdots + a'_{n-2}dx'_{n-2}\), where \(a'_{n-1} = a'_n = 0\) and therefore also \(a'_{n-1,n} = \frac{\partial a'_{n-1}}{\partial x'_n} - \frac{\partial a'_n}{\partial x'_{n-1}} = 0\). Consequently, for the \(n-2\) differential expressions into which this substitution takes the expressions \Go{en-q-F10-13-21}{(21.)}, the invariant \(\sum A'_{\alpha\beta}a'_{\alpha\beta}\) vanishes, since the determinants \(A'_{\alpha\beta}\) vanish with the exception of \(A'_{n-1,n}\), and this one is multiplied by \(a'_{n-1,n}\). But if this invariant vanishes for the transformed system of forms, then for the original system too we must have
\[\sum A_{\alpha\beta}a_{\alpha\beta} = 0\tag{25*.}\]
\Fn{On the exact sense of the names used above I add the following: If the substitutions \Go{en-q-F10-1-2}{(2.)} and \Go{en-q-F10-1-3}{(3.)} take the differential expressions \Go{en-q-F10-13-21}{(21.)} and \Go{en-q-F10-15-22}{(22.)} into \(\sum\limits_{\alpha} a_{\alpha}^{(\mu)'}dx'_{\alpha}\) and \(\sum\limits_{\alpha} a'_{\alpha}dx'_{\alpha}\), then the functions \(J = \sum A_{\alpha\beta}a_{\alpha\beta}\) and \(J' = \sum A'_{\alpha\beta}a'_{\alpha\beta}\), to be calculated from the coefficients of the original and of the transformed differential expressions, are, up to a power of the determinant of the substitution \(|x_{\alpha\beta}|\), not identically equal, as is the case in algebra, but equal only by virtue of the equations \Go{en-q-F10-1-2}{(2.)}. So if \(J' = 0\), one can only conclude that \(J\) is equal to zero by virtue of the equations \Go{en-q-F10-1-2}{(2.)} (that is, as a function of \(x'_1, \ldots x'_n\)). But since these equations do not restrict the variability of \(x_1, \ldots x_n\), \(J\) must also vanish identically as a function of these variables.}.

If \(m < n-2\), the system \Go{en-q-F10-13-21}{(21.)} is complete if all the systems (\(\beta\).) are. From this remark the integrability conditions follow (cf. \emph{Deahna}, this Journal, vol. 20, p. 348) in the following form: If \(M\) is different from zero, and if
\[\begin{vmatrix} a_1^{(1)} & \ldots & a_m^{(1)} & a_{\varrho}^{(1)} & a_{\sigma}^{(1)} \\ \dots & \dots & \dots & \dots & \dots \\ a_1^{(m)} & \ldots & a_m^{(m)} & a_{\varrho}^{(m)} & a_{\sigma}^{(m)} \\ U_1 & \ldots & U_m & U_{\varrho} & U_{\sigma} \\ V_1 & \ldots & V_m & V_{\varrho} & V_{\sigma} \end{vmatrix} = \sum\limits_{\alpha,\beta} A_{\alpha\beta}^{(\varrho\sigma)}U_{\alpha}V_{\beta},\]
\NFolio{F10}{281}then we must have\FA{q-F10-16-25}
\[\sum\limits_{\alpha,\beta} A_{\alpha\beta}^{(\varrho\sigma)}a_{\alpha\beta}^{(\mu)} = 0 \qquad (\mu = 1, \ldots m)\tag{25.}\]
where for \(\varrho\), \(\sigma\) all the different pairs of unequal numbers from \(m+1\) to \(n\) are to be put. The left-hand sides of the equations \Go{en-q-F10-16-25}{(25.)} are the square roots of the alternating determinants (\(\alpha\).).

\Head{\SecMark{F10-s17}{§ 17. New derivation of the integrability conditions}§ 17. New derivation of the integrability conditions.}
The three forms in which we have set up the integrability conditions can also be reached in the following very simple way. The differential equations \Go{en-q-F10-13-21}{(21.)} form a complete system if from their left-hand sides one can form \(m\) mutually independent linear combinations that are exact differentials,
\[df_{\lambda} = \sum\limits_{\mu} G_{\mu}^{(\lambda)}(a_1^{(\mu)}dx_1 + \ldots + a_n^{(\mu)}dx_n) \qquad (\lambda = 1, \ldots m).\]
If we put the value that follows from this, \(\frac{\partial f_{\lambda}}{\partial x_{\alpha}} = \sum\limits_{\mu} G_{\mu}^{(\lambda)}a_{\alpha}^{(\mu)}\), into the equation (\(\beta\).) of \Go{en-F10-s15}{§ 15}, we get
\[a_{\alpha\beta} = \sum\limits_{\lambda,\mu} \left(G_{\mu}^{(\lambda)}a_{\alpha}^{(\mu)}\frac{\partial g_{\lambda}}{\partial x_{\beta}} - G_{\mu}^{(\lambda)}a_{\beta}^{(\mu)}\frac{\partial g_{\lambda}}{\partial x_{\alpha}}\right),\]
or, if for short we set \(\sum\limits_{\lambda} G_{\mu}^{(\lambda)}\frac{\partial g_{\lambda}}{\partial x_{\alpha}} = b_{\alpha}^{(\mu)}\),\FA{q-F10-17-26}
\[a_{\alpha\beta} = \sum\limits_{\mu} (a_{\alpha}^{(\mu)}b_{\beta}^{(\mu)} - a_{\beta}^{(\mu)}b_{\alpha}^{(\mu)}). \tag{26.}\]

From this it follows, \emph{first}, that the bilinear form
\[\sum\limits_{\alpha,\beta} a_{\alpha\beta}u_{\alpha}v_{\beta} = \sum\limits_{\mu} [(\sum\limits_{\alpha} a_{\alpha}^{(\mu)}u_{\alpha})(\sum\limits_{\beta} b_{\beta}^{(\mu)}v_{\beta}) - (\sum\limits_{\beta} a_{\beta}^{(\mu)}v_{\beta})(\sum\limits_{\alpha} b_{\alpha}^{(\mu)}u_{\alpha})]\]
vanishes when any two solutions of the equations \Go{en-q-F10-13-10}{(10.)} are put for the variables.

If, \emph{second}, \(B_1, \ldots B_n\) is any solution of these equations, so that
\[a_1^{(\mu)}B_1 + \cdots + a_n^{(\mu)}B_n = 0, \qquad (\mu = 1, \ldots m), \tag{\(\alpha\).}\]
then \Go{en-q-F10-17-26}{(26.)} gives \(\sum\limits_{\beta} a_{\alpha\beta}B_{\beta} = \sum\limits_{\mu} a_{\alpha}^{(\mu)}(\sum\limits_{\beta} b_{\beta}^{(\mu)}B_{\beta})\), or, if \NFolio{F10}{282}we set \(\sum\limits_{\beta} b_{\beta}^{(\mu)} B_{\beta} = -B_{n+\mu}\),
\[\sum\limits_{\beta} a_{\alpha\beta} B_{\beta} + \sum\limits_{\mu} a_{\alpha}^{(\mu)} B_{n+\mu} = 0. \qquad (\alpha = 1, \ldots n).\tag{\(\beta\).}\]
But from the equations \((\beta.)\) and \((\alpha.)\) one can conclude, as in \Go{en-F10-s9}{§ 9}, that in the determinant \Go{en-q-F10-15-24}{(24.)} all minors of order \((2m+1)\) vanish.

To the \emph{third} form of the integrability conditions we will give a more symmetric shape. Let \(U_{\alpha}^{(\nu)}\) \((\alpha = 1,\penalty300  \ldots n; \nu = 1,\penalty300  \ldots n-m-2)\) be arbitrary quantities, and let
\[\begin{vmatrix} a_1^{(1)} & \ldots & a_n^{(1)} \\ \dots & \dots & \dots \\ a_1^{(m)} & \ldots & a_n^{(m)} \\ U_1^{(1)} & \ldots & U_n^{(1)} \\ \dots & \dots & \dots \\ U_1^{(n-m-2)} & \ldots & U_n^{(n-m-2)} \\ U_1 & \ldots & U_n \\ V_1 & \ldots & V_n \end{vmatrix} = \sum A_{\alpha\beta} U_{\alpha} V_{\beta}.\]
Since this determinant vanishes when \(U_1, \ldots U_n\) are set equal to \(a_1^{(\mu)}, \ldots a_n^{(\mu)}\), we have identically \(\sum\limits_{\alpha,\beta} A_{\alpha\beta} a_{\alpha}^{(\mu)} V_{\beta} = 0\) and therefore
\[\sum\limits_{\alpha} A_{\alpha\beta} a_{\alpha}^{(\mu)} = 0 \quad \text{and likewise} \quad \sum\limits_{\beta} A_{\alpha\beta} a_{\beta}^{(\mu)} = 0.\]

So if we multiply the equation \Go{en-q-F10-17-26}{(26.)} by \(A_{\alpha\beta}\) and sum over \(\alpha\) and \(\beta\), we get\FA{q-F10-17-25s}
\[\sum A_{\alpha\beta} a_{\alpha\beta} = 0. \tag{25*.}\]

The left-hand side of this equation is a polynomial in the arbitrary quantities \(U_{\alpha}^{(\nu)}\). Since its coefficients must vanish one by one, the equation \Go{en-q-F10-17-25s}{(25*.)} gathers all the equations \Go{en-q-F10-16-25}{(25.)} into one.

By \Go{en-F10-s3}{§ 3} one can always determine two solutions of the equations \Go{en-q-F10-13-10}{(10.)} in such a way that
\[A_{\alpha\beta} = A_{\alpha} B_{\beta} - A_{\beta} B_{\alpha},\]
a remark by which the third form of the integrability conditions can be reduced immediately to the first.

\NFolio{F10}{283}\Head{\SecMark{F10-s18}{§ 18. Properties of complete systems}§ 18. Properties of complete systems.}
The equations
\[f_1 = \alpha_1, \ldots f_m = \alpha_m\tag{\(\alpha\).}\]
are \(m\) different integrals of the complete system \Go{en-q-F10-13-21}{(21.)} if \(df_1, \ldots df_m\) are \(m\) independent linear combinations of the differential expressions \Go{en-q-F10-13-21}{(21.)}, or the latter are \(m\) independent combinations of the former. Consequently the determinants of order \(m\) of the coefficients \(a_{\alpha}^{(\mu)}\) are to one another as the corresponding determinants of order \(m\) of the derivatives \(\frac{\partial f_{\mu}}{\partial x_{\alpha}}\), and such a determinant of the one system, for example \(\sum \pm \frac{\partial f_1}{\partial x_1} \cdots \frac{\partial f_m}{\partial x_m}\), vanishes or not according as the corresponding one of the other, \(\sum \pm a_1^{(1)} \ldots a_m^{(m)}\), is zero or not. Further, if \(k < m\), then a minor of order \(k\) formed from the elements of any \(k\) columns of one of the two systems of elements \(a_{\alpha}^{(\mu)}\) or \(\frac{\partial f_{\mu}}{\partial x_{\alpha}}\) is a homogeneous linear combination of those minors of order \(k\) that can be formed from the corresponding \(k\) columns of the other system. So all the determinants of order \(k\) that can be formed from \(k\) columns of the one system, say
\[\frac{\partial f_{\mu}}{\partial x_1} \cdots \frac{\partial f_{\mu}}{\partial x_k} \qquad (\mu = 1, \ldots m)\tag{\(\beta\).}\]
must vanish or not according as all the determinants of order \(k\) that can be formed from the corresponding \(k\) columns of the other system
\[a_1^{(\mu)} \ldots a_k^{(\mu)} \qquad (\mu = 1, \ldots m)\tag{\(\gamma\).}\]
are zero or not.

Since the functions \(f_1, \ldots f_m\) of the variables \(x_1, \ldots x_n\) are independent, they must also be independent when considered as functions of a certain \(m\) of these variables. For such a set of \(m\) variables the equations \((\alpha.)\) can be solved. But it may be that there are groups of \(m\) variables with respect to which those functions are not independent; it can even happen that there are groups of \(k\) \((< m)\) variables with respect to which no \(k\) of those functions are independent, \NFolio{F10}{284}and for which, therefore, the equations \((\alpha.)\) cannot be solved. The variables \(x_1, \ldots x_k\) form such a group or not according as in the system \((\beta.)\), and consequently also in the system \((\gamma.)\), all determinants of order \(k\) vanish or not. Thus \(m\) different integrals \((\alpha.)\) of the differential equations \Go{en-q-F10-13-21}{(21.)} can be solved for \(k (\leq m)\) variables or not according as the differential equations can be solved for the differentials of these \(k\) variables or not.

Let us now consider \(m+k\) independent differential equations
\[b_1^{(\lambda)} dx_1 + \cdots + b_{n+k}^{(\lambda)} dx_{n+k} = 0 \qquad (\lambda = 1, \ldots m+k)\tag{\(\delta\).}\]
between \(n+k\) variables, which can be solved for \(dx_{n+1}, \ldots dx_{n+k}\). By eliminating these differentials one can derive from them exactly \(m\) independent differential equations that do not contain \(dx_{n+1}, \ldots dx_{n+k}\). We will now assume that from \((\delta.)\) one can put together \(m\) different differential equations that are free not only of those differentials but also of the variables \(x_{n+1}, \ldots x_{n+k}\) themselves. The equations \((\delta.)\) can then be replaced by \(m+k\) combinations of the form
\[a_1^{(\mu)} dx_1 + \cdots + a_n^{(\mu)} dx_n = 0 \qquad (\mu = 1, \ldots m), \tag{\(\varepsilon\).}\]
\[a_1^{(m+\varkappa)} dx_1 + \cdots + a_n^{(m+\varkappa)} dx_n = dx_{n+\varkappa} \qquad (\varkappa = 1, \ldots k)\tag{\(\zeta\).}\]
in which the coefficients \(a_{\alpha}^{(\mu)}\) no longer contain the variables \(x_{n+1}, \ldots x_{n+k}\). I now assert that the \(m\) differential equations \((\varepsilon.)\) form a complete system by themselves. If
\[a_1 dx_1 + \cdots + a_n dx_n = 0\]
is any one of these equations, or a linear combination of them that is free of \(x_{n+1}, \ldots x_{n+k}\), then its bilinear covariant
\[W = \sum a_{\alpha\beta} u_{\alpha} v_{\beta}\]
vanishes for every pair of solutions of the \(m+k\) linear equations
\[a_1^{(\mu)} u_1 + \cdots + a_n^{(\mu)} u_n = 0 \qquad (\mu = 1, \ldots m), \tag{\(\eta\).}\]
\[a_1^{(m+\varkappa)} u_1 + \cdots + a_n^{(m+\varkappa)} u_n = u_{n+\varkappa} \qquad (\varkappa = 1, \ldots k). \tag{\(\vartheta\).}\]
But only the first \(n\) variables of each series occur in \(W\), and in solving the \(m+k\) equations one can take the values of the first \(n\) unknowns from the \(m\) equations \((\eta.)\) alone, \NFolio{F10}{285}since \((\vartheta.)\) always gives suitable values of \(u_{n+1}, \ldots u_{n+k}\) to go with them. Since \(W\) therefore vanishes for any two solutions of the equations \((\eta.)\), the \(m\) differential equations \((\varepsilon.)\) form a complete system. Because they are free of \(x_{n+1}, \ldots x_{n+k}\), their integrals \((\alpha.)\) need not contain these variables either.

\emph{If from a complete system of \(m+k\) independent differential equations one can derive \(m\) independent differential equations that do not contain \(k\) of the variables, and if the given differential equations can be solved for the differentials of these \(k\) variables, then they have \(m\) different integrals that do not contain these \(k\) variables.}

If we now make the further assumption that the coefficients of the differential equations \((\zeta.)\) do not contain the variables \(x_{n+1}, \ldots x_{n+k}\) either, then, once the differential equations \((\varepsilon.)\) have been integrated, the equations \((\zeta.)\) can be integrated one by one by carrying out quadratures. For let \(x\) be any one of the variables \(x_{n+1}, \ldots x_{n+k}\) (or a linear combination of them with constant coefficients), and let
\[a_1 dx_1 + \cdots + a_n dx_n - dx = 0\tag{\(\iota\).}\]
be any one of the differential equations \((\zeta.)\) (or a combination). Since \((\varepsilon.)\) and \((\zeta.)\) together form a complete system, the bilinear covariant of \((\iota.)\)
\[\sum a_{\alpha\beta} u_{\alpha} v_{\beta},\]
in which the variables \(u_{n+1}, \ldots u_{n+k}\); \(v_{n+1}, \ldots v_{n+k}\) do not occur, must be equal to zero when for the variables we put any two solutions of the equations \((\eta.)\) and \((\vartheta.)\), or, what says the same thing, of the equations \((\eta.)\) alone.

If \(t_1, \ldots t_{n-m}\) are functions of \(x_1, \ldots x_n\) which together with \(f_1, \ldots f_m\) form \(n\) independent functions of \(x_1, \ldots x_n\), then \(x_1, \ldots x_n\) are also functions of \(t_1, \ldots t_{n-m}\), \(f_1, \ldots f_m\). If \(x_{\alpha}^{(\nu)}\) denotes what \(\frac{\partial x_{\alpha}}{\partial t_{\nu}}\) becomes when \(x_1, \ldots x_n\) are introduced into it as variables, then by \Go{en-F10-s14}{§ 14}\textsuperscript{\emph{a}}\Fn{p. 273; in the heading of the section on p. 272, \Go{en-F10-s15}{§ 15} stands by mistake instead of \Go{en-F10-s14}{§ 14}\textsuperscript{\emph{a}}.}
\[x_1^{(\nu)}, \ldots x_n^{(\nu)} \qquad (\nu = 1, \ldots n-m)\]
are \(n-m\) solutions of the equations \((\eta.)\). Therefore
\[\sum\limits_{\alpha,\beta} a_{\alpha\beta} x_{\alpha}^{(\varrho)} x_{\beta}^{(\sigma)} = 0,\]
\NFolio{F10}{286}and consequently, if we express \(x_1, \ldots x_n\) by \(t_1,\penalty300  \ldots t_{n-m},\penalty300  f_1,\penalty300  \ldots f_m\), we also have
\[0 = \sum\limits_{\alpha,\beta} a_{\alpha\beta} \frac{\partial x_\alpha}{\partial t_\varrho} \frac{\partial x_\beta}{\partial t_\sigma} = \frac{\partial}{\partial t_\sigma} \left( \sum\limits_{\alpha} a_\alpha \frac{\partial x_\alpha}{\partial t_\varrho} \right) - \frac{\partial}{\partial t_\varrho} \left( \sum\limits_{\alpha} a_\alpha \frac{\partial x_\alpha}{\partial t_\sigma} \right).\]

Hence
\[\sum\limits_{\nu} \left( \sum\limits_{\alpha} a_\alpha \frac{\partial x_\alpha}{\partial t_\nu} \right) dt_\nu\]
is the exact differential of a function \(\psi(t_1,\penalty300  \ldots t_{n-m},\penalty300  f_1,\penalty300  \ldots f_m) = \varphi(x_1,\penalty300  \ldots x_n)\), provided that \(f_1, \ldots f_m\) are considered as constants in the differentiation; it is thus equal to
\[\sum\limits_{\nu} \frac{\partial \psi}{\partial t_\nu} dt_\nu = d\varphi - \sum\limits_{\mu} \frac{\partial \psi}{\partial f_\mu} df_\mu,\]
and therefore
\[a_1 dx_1 + \cdots + a_n dx_n - dx = g_1 df_1 + \cdots + g_m df_m + d(\varphi - x),\]
where
\[g_\mu = \sum\limits_{\alpha} a_\alpha \frac{\partial x_\alpha}{\partial f_\mu} - \frac{\partial \psi}{\partial f_\mu}.\]
Consequently \(x - \varphi = \alpha\) is an integral of the differential equations (\(\delta\).). Once the integrals (\(\alpha\).) of the differential equations (\(\varepsilon\).) have been determined, it is found by a quadrature. (Cf. \emph{Natani}, this Journal, vol. 58, p. 305.)

\Head{\SecMark{F10-s19}{§ 19. Example of a complete system}§ 19.}
\Head{Example of a complete system.}
\emph{If \(a_1, \ldots a_n\) are any \(n\) functions of \(x_1, \ldots x_n\) and if}
\[a_{\alpha\beta} = \frac{\partial a_\alpha}{\partial x_\beta} - \frac{\partial a_\beta}{\partial x_\alpha}\]
\emph{then the differential equations}\FA{q-F10-19-27}
\[a_{\alpha 1} dx_1 + \cdots + a_{\alpha n} dx_n = 0 \qquad (\alpha = 1, \ldots n)\tag{27.}\]
\emph{form a complete system.}

Since this is self-evident in the case where the determinant of order \(n\) \(|a_{\alpha\beta}|\) is different from zero, we assume that in it \(m\) is the highest order of nonvanishing minors. Then the system \Go{en-q-F10-19-27}{(27.)} contains \(m\) independent and \(n-m\) superfluous differential equations. If
\[A_1, \ldots A_n; \quad B_1, \ldots B_n\]
are any two solutions of the linear equations
\[a_{\alpha 1} u_1 + \cdots + a_{\alpha n} u_n = 0 \qquad (\alpha = 1, \ldots n), \tag{\(\alpha\).}\]
then differentiating
\[\sum\limits_{\beta} a_{\alpha\beta} B_\beta = 0\]
\NFolio{F10}{287}with respect to \(x_\gamma\) gives the equation
\[\sum\limits_{\beta} \left( \frac{\partial a_{\alpha\beta}}{\partial x_\gamma} B_\beta + a_{\alpha\beta} \frac{\partial B_\beta}{\partial x_\gamma} \right) = 0.\]
If we multiply by \(A_\alpha\) and sum over \(\alpha\), we get from this, because
\[\sum\limits_{\alpha} a_{\alpha\beta} A_\alpha = 0,\]
the relation
\[\sum\limits_{\alpha,\beta} \frac{\partial a_{\alpha\beta}}{\partial x_\gamma} A_\alpha B_\beta = 0,\]
which with the help of the identity
\[\frac{\partial a_{\alpha\beta}}{\partial x_\gamma} + \frac{\partial a_{\beta\gamma}}{\partial x_\alpha} + \frac{\partial a_{\gamma\alpha}}{\partial x_\beta} = 0\]
can be brought to the form
\[\sum\limits_{\alpha,\beta} \left( \frac{\partial a_{\gamma\alpha}}{\partial x_\beta} - \frac{\partial a_{\gamma\beta}}{\partial x_\alpha} \right) A_\alpha B_\beta = 0.\]
The bilinear covariants of the differential equations \Go{en-q-F10-19-27}{(27.)}
\[W_\gamma = \sum\limits_{\alpha,\beta} \left( \frac{\partial a_{\gamma\alpha}}{\partial x_\beta} - \frac{\partial a_{\gamma\beta}}{\partial x_\alpha} \right) u_\alpha v_\beta \qquad (\gamma = 1, \ldots n)\]
therefore vanish when any two solutions of the equations (\(\alpha\).) are put for the variables, and consequently the system \Go{en-q-F10-19-27}{(27.)} is complete.

The relations in which the integrals of the differential equations \Go{en-q-F10-19-27}{(27.)} stand to the differential equation \Go{en-q-F10-15-22}{(22.)} will be treated later (\Go{en-F10-s27}{§ 27}).

\Head{\SecMark{F10-s20}{§ 20. On incomplete systems of linear differential equations of the first order}§ 20.}
\Head{On incomplete systems of linear differential equations of the first order.}
I close this part with some remarks on incomplete systems of total differential equations. If to the differential equations \Go{en-q-F10-13-21}{(21.)}, which are now supposed not to satisfy the integrability conditions, we add \(n-m-1\) further differential equations (the simplest way is to set the exact differentials of \(n-m-1\) arbitrary functions equal to zero) which together with \Go{en-q-F10-13-21}{(21.)} form \(n-1\) independent differential equations, then the system we get is complete. But it may be that the system \Go{en-q-F10-13-21}{(21.)} can already be completed by fewer than \(n-m-1\) equations. If \(r-m\) \((r \leq n-1)\) is the smallest number of differential equations that do this, then there are \(r\) combinations, \(df_1, \ldots df_r\), of the \(m\) differential expressions \NFolio{F10}{288}\Go{en-q-F10-13-21}{(21.)} and the \(r-m\) added to complete them, that are exact differentials; consequently the differential expressions \Go{en-q-F10-13-21}{(21.)} can also, conversely, be put together linearly from \(df_1, \ldots df_r\),
\[a_1^{(\mu)} dx_1 + \cdots + a_n^{(\mu)} dx_n = g_1^{(\mu)} df_1 + \cdots + g_r^{(\mu)} df_r,\]
and it is clear that all of them together cannot be put together from fewer exact differentials. The problem of integrating an incomplete system consists in determining the integrals of a complete system to which it has been completed by the smallest possible number of equations\Fn{By \Go{en-F10-s13}{§ 13}, \(f = \alpha\) is called an integral of the (complete or incomplete) system \Go{en-q-F10-13-21}{(21.)} if \(df\) is a linear combination of the differential expressions \Go{en-q-F10-13-21}{(21.)}. The integrals (in this sense) are found as simultaneous solutions of the partial differential equations \Go{en-q-F10-13-23}{(23.)}. To speak of integrals of the incomplete system \Go{en-q-F10-13-21}{(21.)} in another sense, say to call each of the equations \(f_1 = \alpha_1, \ldots f_r = \alpha_r\) \emph{an} integral, is something I do not consider useful. On the other hand I will say that the differential equations \Go{en-q-F10-13-21}{(21.)} are integrated by the finite equations \(f_1 = \alpha_1, \ldots f_r = \alpha_r\).}.

The differential equations \Go{en-q-F10-13-21}{(21.)} joined with \(df_1 = 0, \ldots df_r = 0\) form a complete system, which contains \(r\) independent and \(m\) superfluous equations. So if \Go{en-q-F10-15-22}{(22.)} is any one of the differential expressions \Go{en-q-F10-13-21}{(21.)} or a linear combination of them, and if
\[a_{\alpha\beta} = \frac{\partial a_\alpha}{\partial x_\beta} - \frac{\partial a_\beta}{\partial x_\alpha},\]
then by \Go{en-q-F10-15-24s}{(24*.)} all minors of order \((2r+1)\) in the determinant\FA{q-F10-20-28}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1^{(1)} & \ldots & a_1^{(m)} & \frac{\partial f_1}{\partial x_1} & \cdots & \frac{\partial f_r}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n^{(1)} & \ldots & a_n^{(m)} & \frac{\partial f_1}{\partial x_n} & \cdots & \frac{\partial f_r}{\partial x_n} \\ -a_1^{(1)} & \ldots & -a_n^{(1)} & 0 & \ldots & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -a_1^{(m)} & \ldots & -a_n^{(m)} & 0 & \ldots & 0 & 0 & \ldots & 0 \\ -\frac{\partial f_1}{\partial x_1} & \cdots & -\frac{\partial f_1}{\partial x_n} & 0 & \ldots & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -\frac{\partial f_r}{\partial x_1} & \cdots & -\frac{\partial f_r}{\partial x_n} & 0 & \ldots & 0 & 0 & \ldots & 0\end{vmatrix} \tag{28.}\]
must vanish\Fn{In this case the bilinear covariants of the differential expressions \Go{en-q-F10-13-21}{(21.)} vanish only for any two of a certain \(n-r\) independent solutions of the linear equations \Go{en-q-F10-13-10}{(10.)}.}. \NFolio{F10}{289}If, then, for \Go{en-q-F10-15-22}{(22.)} we take the most general combination of the differential expressions \Go{en-q-F10-13-21}{(21.)}, and if \(2s\) is then the highest order of nonvanishing minors in the determinant \Go{en-q-F10-15-24}{(24.)}, which is a minor of \Go{en-q-F10-20-28}{(28.)}, then \(r\) cannot be smaller than \(s\). For the case \(m = 1\) it will be proved in the next part that \(r\) is actually equal to \(s\).

If, conversely, it is possible to determine \(r\) independent functions \(f_1, \ldots f_r\) in such a way that in the determinant \Go{en-q-F10-20-28}{(28.)} all minors of order \((2r+1)\) vanish, then the principal minors of order \((2r+2)\) are also zero; for example, if \(\alpha,\penalty300  \beta,\penalty300  \ldots \varepsilon\) denote any \(r+1\) of the numbers from 1 to \(n\),
\[\begin{vmatrix} a_{\alpha\alpha} & \ldots & a_{\alpha\varepsilon} & a_\alpha^{(\mu)} & \frac{\partial f_1}{\partial x_\alpha} & \cdots & \frac{\partial f_r}{\partial x_\alpha} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varepsilon\alpha} & \ldots & a_{\varepsilon\varepsilon} & a_\varepsilon^{(\mu)} & \frac{\partial f_1}{\partial x_\varepsilon} & \cdots & \frac{\partial f_r}{\partial x_\varepsilon} \\ -a_\alpha^{(\mu)} & \ldots & -a_\varepsilon^{(\mu)} & 0 & 0 & \ldots & 0 \\ -\frac{\partial f_1}{\partial x_\alpha} & \cdots & -\frac{\partial f_1}{\partial x_\varepsilon} & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -\frac{\partial f_r}{\partial x_\alpha} & \cdots & -\frac{\partial f_r}{\partial x_\varepsilon} & 0 & 0 & \ldots & 0 \end{vmatrix} = \begin{vmatrix} a_\alpha^{(\mu)} & \ldots & a_\varepsilon^{(\mu)} \\ \frac{\partial f_1}{\partial x_\alpha} & \cdots & \frac{\partial f_1}{\partial x_\varepsilon} \\ \dots & \dots & \dots \\ \frac{\partial f_r}{\partial x_\alpha} & \cdots & \frac{\partial f_r}{\partial x_\varepsilon} \end{vmatrix}^2 = 0.\]
So in the system of elements
\[\begin{array}{ccc} a_1^{(\mu)} & \ldots & a_n^{(\mu)} \\ \frac{\partial f_1}{\partial x_1} & \cdots & \frac{\partial f_1}{\partial x_n} \\ \dots & \dots & \dots \\ \frac{\partial f_r}{\partial x_1} & \cdots & \frac{\partial f_r}{\partial x_n}\end{array}\]
all determinants of order \((r+1)\) vanish, and therefore the \(r+1\) expressions
\[\sum\limits_{\alpha} a_\alpha^{(\mu)} dx_\alpha, \quad \sum\limits_{\alpha} \frac{\partial f_1}{\partial x_\alpha} dx_\alpha, \quad \ldots \quad \sum\limits_{\alpha} \frac{\partial f_r}{\partial x_\alpha} dx_\alpha\]
are not independent. But since the last \(r\) of them are, the first can be put together linearly from them,\Fn{From the assumption that the independent functions \(f_1, \ldots f_r\) can be determined in such a way that in the determinant \Go{en-q-F10-20-28}{(28.)} all minors of order \((2r+1)\) vanish, this conclusion could be drawn even if the sign \(a_{\alpha\beta}\) did not have the meaning presupposed above, but denoted a completely arbitrary quantity. Cf. \Go{en-F10-s23}{§ 23}, Note II.}
\[a_1^{(\mu)} dx_1 + \cdots + a_n^{(\mu)} dx_n = g_1^{(\mu)} df_1 + \cdots + g_r^{(\mu)} df_r.\]

\ShortRule
\NFolio{F10}{290}\Head{\SecMark{F10-h957}{On the transformation of linear differential expressions of the first order}On the transformation of linear differential expressions of the first order.}
\Head{\SecMark{F10-s21}{§ 21. The invariant p}§ 21.}
\Head{The invariant \(p\).}
After these preparations we now turn to the real subject of our investigation, the solution of the problem set up in \Go{en-F10-s1}{§ 1}. In doing so I will rely as little as possible on the developments in \Go{en-F10-s6}{§§ 6}--\Go{en-F10-s11}{11}, and use them more as a parallel than as a foundation.

In \Go{en-F10-s2}{§ 2} it was shown that two differential expressions \Go{en-q-F10-1-4}{(4.)} can be equivalent only if the forms \Go{en-q-F10-2-7}{(7.)} and \Go{en-q-F10-2-8}{(8.)} are equivalent. But for this it is required, by \Go{en-F10-s7}{§ 7}, that in the determinant \Go{en-q-F10-7-15}{(15.)} of the bilinear covariant \(W\) of the differential expression \Go{en-q-F10-1-1}{(1.)} the highest order \(m\) of nonvanishing minors be the same as in the determinant of the bilinear covariant \(W'\) of the transformed differential expression \Go{en-q-F10-1-1s}{(1*.)}\Fn{At first, it is true, one can only conclude: On the hypothesis that the variables \(x'_1, \ldots x'_n\) are expressed by \(x_1, \ldots x_n\) by means of the equations \Go{en-q-F10-1-2s}{(2.*)}, all minors of order \((m+1)\) vanish in the determinant \(\sum \pm a'_{11}, \ldots a'_{nn}\). But a function of \(n\) independent variables that vanishes when \(n\) new independent variables are introduced for them must be identically zero.}.

When the substitution \Go{en-q-F10-1-2}{(2.)} takes the differential expression \Go{en-q-F10-1-1}{(1.)} into \Go{en-q-F10-1-1s}{(1.*)}, the same substitution, joined with \(x_0 = x'_0\), turns the differential expression \(x_0 \sum a_\alpha dx_\alpha\) into \(x'_0 \sum a'_\alpha dx'_\alpha\). Therefore the highest order of nonvanishing minors must be invariant also for the determinant of the bilinear covariant of this differential expression,
\[\begin{vmatrix} x_0 a_{11} & \ldots & x_0 a_{1n} & a_1 \\ \dots & \dots & \dots & \dots \\ x_0 a_{n1} & \ldots & x_0 a_{nn} & a_n \\ -a_1 & \ldots & -a_n & 0\end{vmatrix}\]
whatever the value of \(x_0\) may be. But since, as is easy to see, a power of \(x_0\) comes out as a factor in every minor, it is enough to set the indeterminate quantity \(x_0 = 1\).

\NFolio{F10}{291}The two invariants we have found, the highest orders of the nonvanishing minors in \Go{en-q-F10-7-15}{(15.)} and \Go{en-q-F10-7-16}{(16.)}, can be replaced, as in \Go{en-F10-s7}{§ 7}, by a single one, their arithmetic mean \(p\). Here too it will turn out that agreement of the invariant \(p\) is not only a necessary but also the sufficient condition for the equivalence of two differential expressions. So if we call the totality of the differential expressions into which a given one can be transformed a \emph{class} of differential expressions, we can count all expressions with the invariant \(p\) in the \(p\)th class.

Here too it will prove necessary to treat the differential expressions of even and of odd class separately. The criteria by which these two cases can be told apart were developed at length in \Go{en-F10-s7}{§ 7}\Fn{So it is these criteria that must be put in the place of those given by \emph{Clebsch} (vol. 60, p. 218), which by \Go{en-F10-s4}{§ 4}, Theorem IV, cannot be correct.}. But to avoid repetitions I will at first consider the differential expressions of even and odd class together, although the following investigations lead to the goal only in the case of an even invariant.

\Head{\SecMark{F10-s22}{§ 22. The associated partial differential equations}§ 22.}
\Head{The associated partial differential equations.}
I assume that in the alternating determinant \Go{en-q-F10-7-16}{(16.)} \(m = 2r\) is the highest order of nonvanishing minors. In the determinant \Go{en-q-F10-7-15}{(15.)} this order can then, by \Go{en-F10-s7}{§ 7}, have only one of the two values \(2r\) or \(2r-2\). In the first case the invariant \(p\) is even \((2r)\), in the other odd \((2r-1)\).

If the substitution \Go{en-q-F10-1-2}{(2.)} is given, one can calculate for every function \(f(x_1, \ldots x_n)\) the transformed function \(f'(x'_1, \ldots x'_n)\). But conversely, if one is able to find a sufficient number of functions \(f\) for which one can state the transformed functions \(f'\) without knowing the substitution \Go{en-q-F10-1-2}{(2.)}, one can also use the equations \(f = f'\) to determine the substitution \Go{en-q-F10-1-2}{(2.)}. Such functions are reached by the following consideration.

If \(z_1, \ldots z_k\) are functions of \(x_1, \ldots x_n\) which the substitution \Go{en-q-F10-1-2}{(2.)} takes into \(z'_1, \ldots z'_k\), then the differential \NFolio{F10}{292}expression
\[x_0 \sum a_\alpha dx_\alpha + x_{n+1} dz_1 + \cdots + x_{n+k} dz_k = \sum b_\gamma dx_\gamma\]
is turned by that substitution, joined with
\[x_0 = x'_0, \quad x_{n+\varkappa} = x'_{n+\varkappa} \qquad (\varkappa = 1, \ldots k)\]
into
\[x'_0 \sum a'_\alpha dx'_\alpha + x'_{n+1} dz'_1 + \cdots + x'_{n+k} dz'_k.\]
So if we set
\[b_{\alpha\beta} = \frac{\partial b_\alpha}{\partial x_\beta} - \frac{\partial b_\beta}{\partial x_\alpha},\]
then in the determinant
\[\sum \pm b_{00} b_{11} \ldots b_{nn} b_{n+1,n+1} \ldots b_{n+k,n+k}\tag{\(\alpha\).}\]
the highest order of nonvanishing minors must be invariant.

Now if \(\alpha, \beta\) denote numbers from 1 to \(n\), and \(\varkappa, \lambda\) numbers from 1 to \(k\), we have
\[b_0 = 0, \; b_\alpha = x_0 a_\alpha + x_{n+1} \frac{\partial z_1}{\partial x_\alpha} + \cdots + x_{n+k} \frac{\partial z_k}{\partial x_\alpha}, \; b_{n+\varkappa} = 0,\]
and therefore
\[b_{\alpha\beta} = x_0 a_{\alpha\beta}, \; b_{\alpha 0} = a_\alpha, \; b_{\alpha,n+\lambda} = \frac{\partial z_\lambda}{\partial x_\alpha}, \; b_{n+\varkappa,0} = b_{n+\varkappa,n+\lambda} = 0. \tag{\(\beta\).}\]

Since, consequently, a power of \(x_0\) comes out as a factor in every minor of (\(\alpha\).), it is enough to set \(x_0 = 1\).

So in the determinant
\[\begin{vmatrix} a_{11} & \cdots & a_{1n} & a_1 & \frac{\partial z_1}{\partial x_1} & \cdots & \frac{\partial z_k}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \cdots & a_{nn} & a_n & \frac{\partial z_1}{\partial x_n} & \cdots & \frac{\partial z_k}{\partial x_n} \\ -a_1 & \cdots & -a_n & 0 & 0 & \cdots & 0 \\ -\frac{\partial z_1}{\partial x_1} & \cdots & -\frac{\partial z_1}{\partial x_n} & 0 & 0 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -\frac{\partial z_k}{\partial x_1} & \cdots & -\frac{\partial z_k}{\partial x_n} & 0 & 0 & \cdots & 0\end{vmatrix} \tag{\(\gamma\).}\]
the highest order of nonvanishing minors must be the same as in the determinant formed analogously from the transformed system. If \(z_1, \ldots z_k\) are completely arbitrary functions, that order will in general be a certain number \(l\). But for special functions it can also be smaller than \(l\), and then it is likewise \NFolio{F10}{293}smaller than \(l\) for the transformed functions. So if the functions \(z_1, \ldots z_k\) satisfy the partial differential equations which say that this order is smaller than \(l\), then \(z'_1, \ldots z'_k\) satisfy partial differential equations whose coefficients are composed of the quantities \(a'_\alpha\) and their derivatives in just the same way as the coefficients of the former differential equations are composed of the quantities \(a_\alpha\) and their derivatives. The number of these equations is the greater, the smaller the highest order of nonvanishing minors in (\(\gamma\).) is. Since it cannot be smaller than \(m\), we will try to determine as many independent functions \(z_1, \ldots z_k\) as possible in such a way that this order is equal to \(m\). In the same way as in \Go{en-F10-s8}{§ 8} it follows that the number of such functions cannot be greater than \(r\). But I will show that \(r\) independent functions can always be determined in accordance with the conditions imposed.

We will assume that \(k\) independent functions \(z_1, \ldots z_k\) (where \(k<r\) and can also be zero) have already been determined in such a way that in the determinant (\(\gamma\).) all minors of order \((m+1)\) vanish. For all minors of order \((m+1)\) then to vanish in the determinant
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1 & \frac{\partial z_1}{\partial x_1} & \ldots & \frac{\partial z_k}{\partial x_1} & \frac{\partial z_{k+1}}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n & \frac{\partial z_1}{\partial x_n} & \ldots & \frac{\partial z_k}{\partial x_n} & \frac{\partial z_{k+1}}{\partial x_n} \\ -a_1 & \ldots & -a_n & 0 & 0 & \ldots & 0 & 0 \\ -\frac{\partial z_1}{\partial x_1} & \ldots & -\frac{\partial z_1}{\partial x_n} & 0 & 0 & \ldots & 0 & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -\frac{\partial z_k}{\partial x_1} & \ldots & -\frac{\partial z_k}{\partial x_n} & 0 & 0 & \ldots & 0 & 0 \\ -\frac{\partial z_{k+1}}{\partial x_1} & \ldots & -\frac{\partial z_{k+1}}{\partial x_n} & 0 & 0 & \ldots & 0 & 0\end{vmatrix} \tag{\(\delta\).}\]
too, it is necessary and sufficient, by the remark at the end of \Go{en-F10-s5}{§ 5}, that \(f = z_{k+1}\) satisfy the partial differential equations which one gets from\FA{q-F10-22-29}
\[A_1 \frac{\partial f}{\partial x_1} + \cdots + A_n \frac{\partial f}{\partial x_n} = 0\tag{29.}\]
by putting for \(A_1, \ldots A_n\) all the values that the equations
\[\left\{ \begin{aligned} & a_{\alpha 1} u_1 + \cdots + a_{\alpha n} u_n + a_\alpha u + \frac{\partial z_1}{\partial x_\alpha} u_{n+1} + \cdots + \frac{\partial z_k}{\partial x_\alpha} u_{n+k} && = 0 \qquad (\alpha = 1, \ldots n) \\ & a_1 u_1 + \cdots + a_n u_n && = 0 \\ & \frac{\partial z_\varkappa}{\partial x_1} u_1 + \cdots + \frac{\partial z_\varkappa}{\partial x_n} u_n && = 0 \qquad (\varkappa = 1, \ldots k)\end{aligned} \right. \tag{\(\varepsilon\).}\]
give for the unknowns \(u_1, \ldots u_n\). The \NFolio{F10}{294}left-hand sides of these partial differential equations, which in the transformation considered here take the place of the associated forms, are to be called the \emph{partial differential expressions associated} with the differential expression \Go{en-q-F10-1-1}{(1.)}. By the last \(k\) equations (\(\varepsilon\).), the functions \(z_1, \ldots z_k\) satisfy the differential equations \Go{en-q-F10-22-29}{(29.)}. The question now is, 1) whether these have yet another solution \(z_{k+1}\), independent of \(z_1, \ldots z_k\), and if this is the case, 2) whether for \(z_{k+1}\) one can take any arbitrary solution independent of \(z_1, \ldots z_k\)\Fn{The latter comes into question only if after \(z_{k+1}\) one still has a further function \(z_{k+2}\) to determine. For the coefficients of the differential equations that \(z_{k+2}\) must satisfy depend on the value chosen for \(z_{k+1}\). So it would be quite possible that the differential equations for determining \(z_{k+2}\) had a simultaneous solution independent of \(z_1, \ldots z_{k+1}\) only for special values of \(z_{k+1}\).}.

To settle these questions, I consider the system of total differential equations
\[\begin{gathered} b_{\alpha 0} dx_0 + b_{\alpha 1} dx_1 + \cdots + b_{\alpha n} dx_n + b_{\alpha, n+1} dx_{n+1} + \cdots + b_{\alpha, n+k} dx_{n+k} = 0 \\ (\alpha = 0, 1, \ldots n, n+1, \ldots n+k)\end{gathered}\]
or, by the equations (\(\beta\).), the system (cf. \emph{Natani}, this Journal, vol. 58, pp. 319--321)\FA{q-F10-22-30}
\[\left\{ \begin{aligned} & x_0 a_{\alpha 1} dx_1 + \cdots + x_0 a_{\alpha n} dx_n + a_\alpha dx_0 + \frac{\partial z_1}{\partial x_\alpha} dx_{n+1} + \cdots + \frac{\partial z_k}{\partial x_\alpha} dx_{n+k} && = 0 \\ & && (\alpha = 1, \ldots n) \\ & a_1 dx_1 + \cdots + a_n dx_n && = 0 \\ & \frac{\partial z_\varkappa}{\partial x_1} dx_1 + \cdots + \frac{\partial z_\varkappa}{\partial x_n} dx_n && = 0 \qquad (\varkappa = 1, \ldots k). \end{aligned} \right. \tag{30.}\]

By \Go{en-F10-s19}{§ 19} this system is complete, and since in the determinant (\(\gamma\).) \(m\) is the highest order of nonvanishing minors, it contains \(m\) independent equations, and so has \(m\) different integrals.

As long as \(k<r\), the differential equations \Go{en-q-F10-22-30}{(30.)} can be solved for \(dx_0,\penalty300  dx_{n+1},\penalty300  \ldots dx_{n+k}\). For otherwise, by \Go{en-F10-s18}{§ 18}, the determinants of order \((k+1)\) in the system of elements
\[a_\alpha, \quad \frac{\partial z_1}{\partial x_\alpha}, \quad \ldots \quad \frac{\partial z_k}{\partial x_\alpha} \qquad (\alpha = 1, \ldots n)\tag{\(\zeta\).}\]
\NFolio{F10}{295}would vanish. The expressions
\[\sum a_\alpha dx_\alpha, \quad \sum \frac{\partial z_1}{\partial x_\alpha} dx_\alpha, \quad \ldots \quad \sum \frac{\partial z_k}{\partial x_\alpha} dx_\alpha\]
would then not be independent, and since the last \(k\) of them are, the multipliers \(Z_1, \ldots Z_k\) could be determined in such a way that
\[\sum a dx = Z_1 dz_1 + \cdots + Z_k dz_k.\tag{\(\eta\).}\]
But this requires, as will be proved in \Go{en-F10-s24}{§ 24}, that in the determinant \Go{en-q-F10-7-16}{(16.)} all minors of order \((2k+1)\) vanish, and so it is impossible as long as \(k<r\).

Since in the determinant \Go{en-q-F10-7-16}{(16.)} \(m\) is the highest order of nonvanishing minors, there are already among the first \(n+1\) of the differential equations \Go{en-q-F10-22-30}{(30.)} \(m\) independent ones, of which all the others are linearly composed. From these one can derive \(m-k-1\) independent differential equations that do not contain the \(k+1\) variables \(x_0,\penalty300  x_{n+1},\penalty300  \ldots x_{n+k}\). For the \(k+1\) equations
\[\begin{aligned} & a_1 v_1 + \cdots + a_n v_n = 0 \\ & \frac{\partial z_\varkappa}{\partial x_1} v_1 + \cdots + \frac{\partial z_\varkappa}{\partial x_n} v_n = 0 \qquad (\varkappa = 1, \ldots k)\end{aligned}\]
are, as just shown, independent of one another, and therefore have \(n-k-1\) different solutions
\[B_1^{(\varrho)} \quad \ldots \quad B_n^{(\varrho)} \qquad (\varrho = 1, \ldots n-k-1),\]
which need not, and are not to, contain the quantities \(x_0,\penalty300  x_{n+1},\penalty300  \ldots x_{n+k}\). Since the determinants of order \((n-k-1)\) of the quantities \(B_\alpha^{(\varrho)}\) do not all vanish, one can choose the quantities
\[B_1^{(\sigma)} \quad \ldots \quad B_n^{(\sigma)} \qquad (\sigma = n-k, \ldots n)\]
in such a way that the determinant of order \(n\) \(|B_\alpha^{(\beta)}|\) is different from zero. If we now multiply the first \(n\) equations \Go{en-q-F10-22-30}{(30.)} in turn by
\[B_1^{(\beta)} \quad \ldots \quad B_n^{(\beta)}, \qquad (\beta = 1, \ldots n-k-1, n-k, \ldots n),\]
we get \(n\) equations of the form
\[c_{\varrho 1} dx_1 + \cdots + c_{\varrho n} dx_n = 0 \qquad (\varrho = 1, \ldots n-k-1), \tag{\(\vartheta\).}\]
\[\left\{ \begin{aligned} & c_{\sigma 1} dx_1 + \cdots + c_{\sigma n} dx_n + c_\sigma dx_0 + c_{\sigma, n+1} dx_{n+1} + \cdots + c_{\sigma, n+k} dx_{n+k} = 0 \\ & \qquad (\sigma = n-k, \ldots n), \end{aligned} \right. \tag{\(\iota\).}\]
which, joined with
\[a_1 dx_1 + \cdots + a_n dx_n = 0,\tag{\(\varkappa\).}\]
\NFolio{F10}{296}completely replace the first \(n+1\) equations \Go{en-q-F10-22-30}{(30.)}, since these can also, conversely, be put together linearly from those. Among the equations (\(\vartheta\).), (\(\iota\).) and (\(\varkappa\).), therefore, just as many are independent as among the first \(n+1\) equations \Go{en-q-F10-22-30}{(30.)}, that is, \(m\). If we now leave out the \(k+1\) equations (\(\iota\).), then among the remaining equations (\(\vartheta\).) and (\(\varkappa\).), which are free of \(x_0,\penalty300  x_{n+1},\penalty300  \ldots x_{n+k}\), at least \(m-k-1\) are still independent.

But if from a complete system of \(m\) independent differential equations one can derive \(m-(k+1)\) independent differential equations that do not contain \(k+1\) of the variables, and if the given differential equations can be solved for the differentials of these \(k+1\) variables, then they have \(m-k-1\) different integrals that do not contain these \(k+1\) variables (\Go{en-F10-s18}{§ 18}). Now if \(f = \alpha\) is any integral of the total differential equations \Go{en-q-F10-22-30}{(30.)}, then \(f\) is a solution of the partial differential equations that one gets from
\[\frac{A_1}{x_0} \frac{\partial f}{\partial x_1} + \cdots + \frac{A_n}{x_0} \frac{\partial f}{\partial x_n} + A \frac{\partial f}{\partial x_0} + A_{n+1} \frac{\partial f}{\partial x_{n+1}} + \cdots + A_{n+k} \frac{\partial f}{\partial x_{n+k}} = 0\]
by putting for
\[A_1, \quad \ldots \quad A_n, \quad A, \quad A_{n+1}, \quad \ldots \quad A_{n+k}\]
in turn all the different solutions of the equations
\[\begin{aligned} & x_0 a_{\alpha 1} \frac{u_1}{x_0} + \cdots + x_0 a_{\alpha n} \frac{u_n}{x_0} + a_\alpha u + \frac{\partial z_1}{\partial x_\alpha} u_{n+1} + \cdots + \frac{\partial z_k}{\partial x_\alpha} u_{n+k} = 0 \qquad (\alpha = 1, \ldots n), \\ & a_1 \frac{u_1}{x_0} + \cdots + a_n \frac{u_n}{x_0} = 0, \\ & \frac{\partial z_\varkappa}{\partial x_1} \frac{u_1}{x_0} + \cdots + \frac{\partial z_\varkappa}{\partial x_n} \frac{u_n}{x_0} = 0 \qquad (\varkappa = 1, \ldots k), \end{aligned}\]
that is, of the equations (\(\varepsilon\).) (\Go{en-F10-s13}{§ 13}). If \(f\) is independent of \(x_0,\penalty300  x_{n+1},\penalty300  \ldots x_{n+k}\), so that
\[\frac{\partial f}{\partial x_0} = 0, \quad \frac{\partial f}{\partial x_{n+1}} = 0, \quad \ldots \quad \frac{\partial f}{\partial x_{n+k}} = 0,\]
then \(f\) satisfies the partial differential equations \Go{en-q-F10-22-29}{(29.)}. Consequently these have \(m-k-1\) different solutions\Fn{In the case where \(m = n+1\), that is, where \(n\) is odd and the determinant \Go{en-q-F10-7-16}{(16.)} is different from zero, the determinant (\(\delta\).) vanishes identically for \(k = 0\), and therefore \(z_1\) remains entirely arbitrary. But this is also the \emph{only} case in which one of the functions \(z_\varrho\) remains completely undetermined. That this case is to be considered a singular one in this respect was already remarked by \emph{Clebsch} (this Journal, vol. 60, p. 228).}.

\NFolio{F10}{297}The equations (\(\varepsilon\).), of which \(m\) are independent, have \(n+1+k-m\) different solutions. In these the values of \(u_1, \ldots u_n\) are also independent, since otherwise (\Go{en-F10-s3}{§ 3}) the determinants of order \((k+1)\) in the system of elements (\(\zeta\).) would vanish. The number of the differential equations \Go{en-q-F10-22-29}{(29.)} is therefore \(n+1+k-m\). Since they have \(n-(n+1+k-m) = m-k-1\) solutions, they form a complete system. As already remarked above, they are satisfied by the functions \(z_1, \ldots z_k\). They therefore have \(m-2k-1\) solutions independent of these and of one another, and so at least one, as long as \(k<r\).

In this proof nothing more was assumed about the functions \(z_1, \ldots z_k\) than that they are independent, and that in the determinant (\(\gamma\).) all minors of order \((m+1)\) vanish. So for \(z_{k+1}\) one can take a completely arbitrary one of those \(m-2k-1\) solutions. Then \(z_1, \ldots z_{k+1}\) are independent, and in the determinant (\(\delta\).) all minors of order \((m+1)\) vanish. Consequently, if \(k+1<r\), the partial differential equations analogous to the differential equations \Go{en-q-F10-22-29}{(29.)}, which \(z_{k+2}\) must satisfy, again form a complete system and have a solution independent of \(z_1, \ldots z_{k+1}\).

\Head{\SecMark{F10-s23}{§ 23. The reduced form of differential expressions of the first order}§ 23. The reduced form of differential expressions of the first order.}
This proves that \(r\) independent functions \(z_1, \ldots z_r\) can be determined so that in the determinant\FA{q-F10-23-31}
\[ \tag{31.}\]
all minors of order \((m+1)\) vanish (see Note I below). Hence the principal minors of order \((m+2)\) are zero as well: for example, if \(\alpha, \beta \ldots \varepsilon\) are any \(r+1\) different numbers from 1 to \(n\), \NFolio{F10}{298}then
\[%
^2 = 0.\]
So all determinants of order \((r+1)\) of the system (see Note II below)
\[\left\{\begin{array}{ccc} a_1 & \ldots & a_n \\ \frac{\partial z_1}{\partial x_1} & \ldots & \frac{\partial z_1}{\partial x_n} \\ \dots & \dots & \dots \\ \frac{\partial z_r}{\partial x_1} & \ldots & \frac{\partial z_r}{\partial x_n}\end{array}\right. \tag{\(\alpha\).}\]
vanish, and consequently the \(r+1\) expressions
\[\begin{gathered} a_1\,dx_1+\cdots+a_n\,dx_n = \sum a\,dx \\ \frac{\partial z_\varrho}{\partial x_1}\,dx_1+\cdots+\frac{\partial z_\varrho}{\partial x_n}\,dx_n = dz_\varrho \qquad (\varrho = 1, \ldots r)\end{gathered}\]
are not independent. But since the last \(r\) of them are, the multipliers \(z_{r+1}, \ldots z_{2r}\) can be determined (and this merely by solving linear equations) so that\FA{q-F10-23-32}
\[\sum a\,dx = z_{r+1}\,dz_1+\cdots+z_{2r}\,dz_r.\tag{32.}\]
The functions \(z_1, \ldots z_r\), with whose help we meant to derive the substitution \Go{en-q-F10-1-2}{(2.)}, have thus led us first of all to a peculiar recasting of the differential expression \Go{en-q-F10-1-1}{(1.)}. Before we draw further conclusions from this, we will turn to the converse of the result we have found.

Note I. When it is a matter of integrating the differential equation \(\sum a\,dx = 0\), the following two ways, one of an analytic, the other of an algebraic nature, seem to me to be the simplest.

By \Go{en-F10-s20}{§ 20}, integrating this differential equation consists in completing it, by the smallest possible number of equations, to a complete system, and integrating that system. If \(z_1 = \gamma_1, \ldots z_r = \gamma_r\) are the integrals of such a complete system, then \(z_1, \ldots z_r\) are \NFolio{F10}{299}to be determined so that in the determinant \Go{en-q-F10-20-28}{(28.)}, which for the case of \emph{one} differential equation turns into \Go{en-q-F10-23-31}{(31.)}, all minors of order \((2r+1)\) vanish. That this is possible if \(2r\) denotes the highest order of nonvanishing minors in \Go{en-q-F10-7-16}{(16.)} has been proved in \Go{en-F10-s22}{§ 22}.

Or more simply still: to integrate the given differential equation means to give the smallest number of exact differentials \(dz_1, \ldots dz_r\) that must vanish in order that \(\sum a\,dx = 0\). If \(d\) and \(\delta\) denote differentials in two directions, then
\[\begin{aligned} \frac{\partial z_\varrho}{\partial x_1}\,dx_1+\cdots+\frac{\partial z_\varrho}{\partial x_n}\,dx_n &= 0 \\ \frac{\partial z_\varrho}{\partial x_1}\,\delta x_1+\cdots+\frac{\partial z_\varrho}{\partial x_n}\,\delta x_n &= 0 \end{aligned} \qquad (\varrho = 1, \ldots r)\]
are the smallest number of congruent linear relations (whose left-hand sides are exact differentials) that must hold between the differentials of the independent variables in order that
\[\sum a\,dx = 0, \quad \sum a\,\delta x = 0\]
and therefore also
\[\delta \sum (a\,dx) - d(\sum a\,\delta x) = \sum a_{\alpha\beta}\,dx_\alpha\,\delta x_\beta = 0.\]
The most general \emph{algebraic} solution of this problem (in which the condition that the left-hand sides of those relations are to be exact differentials is disregarded) was worked out in \Go{en-F10-s9}{§ 9}. It comes down to solving a number of linear equations (\Go{en-F10-s8}{§ 8}, (\(\vartheta\).)). Now it is remarkable that it contains at the same time the analytic solution of \emph{Pfaff}'s problem, that is, that the partial differential equations \Go{en-q-F10-22-29}{(29.)}, which take the place of those algebraic equations, all form complete systems, as was shown in \Go{en-F10-s22}{§ 22}. If one omits this proof, then, one is solving not \emph{Pfaff}'s problem but an algebraic problem related to it.

Note II. \emph{Clebsch} proves this theorem (this Journal vol. 61, p. 151) for the case \(m = n\) by multiplying three determinants, and he attaches great weight to his proof. As one sees, however, that multiplication is quite unnecessary.

Incidentally, the remark that \NFolio{F10}{300}\emph{Clebsch} makes for \(m = n\) (this Journal vol. 61, p. 165) can also be extended to arbitrary values of \(m\). Let \(c_{\alpha\beta}\) be any \(n^2\) quantities satisfying the condition that in the determinant
\[\begin{vmatrix} c_{11} & \ldots & c_{1n} & a_1 \\ \dots & \dots & \dots & \dots \\ c_{n1} & \ldots & c_{nn} & a_n \\ a_1 & \ldots & a_n & 0\end{vmatrix}\]
\(m\) is the highest order of nonvanishing minors, and let \(M\) be a nonzero minor of order \(m\). Suppose further that it is possible to determine \(r\left(\geq \frac{m-1}{2}\right)\) independent functions \(z_1, \ldots z_r\) so that in the determinant \(C\), which arises from \Go{en-q-F10-23-31}{(31.)} when \(a_{\alpha\beta}\) is replaced by \(c_{\alpha\beta}\), all those minors of order \((m+1)\) vanish whose elements are found by adding to those of \(M\) the elements of any one row and column of \(C\). By the theorem of Mr. \emph{Kronecker} cited in \Go{en-F10-s4}{§ 4}, all minors of order \((m+1)\) then vanish, and so do those of order \((2r+2)\). From this it follows, as above, that in the system (\(\alpha\).) all determinants of order \((r+1)\) vanish.

The quantities denoted here by \(c_{\alpha\beta}\) are, for the case \(m = n\), not identical with those that \emph{Clebsch}, loc. cit., denotes by \(b_{\alpha\beta}\); they are the elements of the adjoint system. (\emph{Baltzer}, Det. § 6.)

\Head{\SecMark{F10-s24}{§ 24. Most general transformation of a differential expression into the reduced form}§ 24. Most general transformation of a differential expression into the reduced form.}
Let \(z_1, \ldots z_m\) be any \(m = 2r\) functions of \(x_1, \ldots x_n\), which need not be independent, and let
\[\sum\limits_{\varrho}{}_1^r z_{r+\varrho}\,dz_\varrho = \sum\limits_{\alpha}{}_1^n a_\alpha\,dx_\alpha,\]
so that
\[a_\alpha = \sum\limits_{\varrho} z_{r+\varrho}\frac{\partial z_\varrho}{\partial x_\alpha}\]
and therefore
\[a_{\alpha\beta} = \frac{\partial a_\alpha}{\partial x_\beta}-\frac{\partial a_\beta}{\partial x_\alpha} = \sum\limits_{\varrho}\left(\frac{\partial z_\varrho}{\partial x_\alpha}\frac{\partial z_{r+\varrho}}{\partial x_\beta}-\frac{\partial z_{r+\varrho}}{\partial x_\alpha}\frac{\partial z_\varrho}{\partial x_\beta}\right).\]
By composition of the two systems \NFolio{F10}{301}of elements
\[
\begin{array}{cccccc} \frac{\partial z_1}{\partial x_1} & \cdots & \frac{\partial z_r}{\partial x_1} & \frac{\partial z_{r+1}}{\partial x_1} & \cdots & \frac{\partial z_{2r}}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ \frac{\partial z_1}{\partial x_n} & \cdots & \frac{\partial z_r}{\partial x_n} & \frac{\partial z_{r+1}}{\partial x_n} & \cdots & \frac{\partial z_{2r}}{\partial x_n} \\ 0 & \ldots & 0 & z_{r+1} & \ldots & z_{2r} \\ 0 & \ldots & 0 & 1 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & 0 & 0 & \ldots & 1 \\ -1 & \ldots & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & -1 & 0 & \ldots & 0 \end{array} \qquad \begin{array}{cccccc} \frac{\partial z_{r+1}}{\partial x_1} & \cdots & \frac{\partial z_{2r}}{\partial x_1} & -\frac{\partial z_1}{\partial x_1} & \cdots & -\frac{\partial z_r}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ \frac{\partial z_{r+1}}{\partial x_n} & \cdots & \frac{\partial z_{2r}}{\partial x_n} & -\frac{\partial z_1}{\partial x_n} & \cdots & -\frac{\partial z_r}{\partial x_n} \\ z_{r+1} & \ldots & z_{2r} & 0 & \ldots & 0 \\ 1 & \ldots & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & 1 & 0 & \ldots & 0 \\ 0 & \ldots & 0 & 1 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & 0 & 0 & \ldots & 1\end{array}\]
we therefore obtain the determinant\FA{q-F10-24-33}
\[%
. \tag{33.}\]
Since each of those two systems of elements contains only \(m\) columns, all minors of order \((m+1)\) must vanish in this determinant. This yields the partial differential equations for \(z_{r+1}, \ldots z_{2r}\) that \emph{Clebsch} gave for the case \(m = n\), this Journal vol. 61, p. 150. It shows further that if in the determinant \Go{en-q-F10-7-16}{(16.)}, a minor of \Go{en-q-F10-24-33}{(33.)}, not all minors of order \((2r+1)\) vanish, then the expression \Go{en-q-F10-1-1}{(1.)} cannot be brought to the form \Go{en-q-F10-23-32}{(32.)}, a result of which we have already made use in \Go{en-F10-s22}{§ 22} (formula \(\eta\).). Finally it follows that, however the differential expression \Go{en-q-F10-1-1}{(1.)} may have been brought to the form \Go{en-q-F10-23-32}{(32.)}, \(z_1, \ldots z_r\) \NFolio{F10}{302}must always be determined so that in the determinant \Go{en-q-F10-23-31}{(31.)}, a minor of \Go{en-q-F10-24-33}{(33.)}, all minors of order \((m+1)\) vanish. The procedure taught in \Go{en-F10-s22}{§ 22} therefore finds \emph{all} functions \(z_1, \ldots z_r\) by means of which the differential expression \Go{en-q-F10-1-1}{(1.)} can be reduced to the form \Go{en-q-F10-23-32}{(32.)}.

\Head{\SecMark{F10-s25}{§ 25. The equivalence of differential expressions of even invariant p = 2r}§ 25.}
\Head{The equivalence of differential expressions of even invariant \(p = 2r\).}
We have based our investigations so far on the assumption that in the determinant \Go{en-q-F10-7-16}{(16.)} the highest order of nonvanishing minors is \(m = 2r\). Under this hypothesis the invariant \(p\) of the differential expression \Go{en-q-F10-1-1}{(1.)} is either \(2r\) or \(2r-1\). These two cases we will now discuss more closely.

If \(p = m = 2r\), then the minors of order \(2r\) in the determinant \Go{en-q-F10-7-15}{(15.)} are not all zero. Since this determinant arises by composition of the two systems
\[\frac{\partial z_1}{\partial x_\alpha} \cdots \frac{\partial z_r}{\partial x_\alpha} \quad \frac{\partial z_{r+1}}{\partial x_\alpha} \cdots \frac{\partial z_{2r}}{\partial x_\alpha} \qquad (\alpha = 1, \ldots n)\tag{\(\alpha\).}\]
and
\[\frac{\partial z_{r+1}}{\partial x_\beta} \cdots \frac{\partial z_{2r}}{\partial x_\beta} \quad -\frac{\partial z_1}{\partial x_\beta} \cdots -\frac{\partial z_r}{\partial x_\beta} \qquad (\beta = 1, \ldots n)\]
(cf. \emph{Clebsch}, vol. 60, p. 203), in neither of them can all determinants of order \(2r\) vanish, and consequently the \(2r\) functions \(z_1, \ldots z_m\) are independent.

Now if the differential expression \Go{en-q-F10-1-1s}{(1*.)} also has the invariant \(p = 2r\), then, in the same way in which \Go{en-q-F10-1-1}{(1.)} can be brought to the form\FA{q-F10-25-32}
\[\sum a dx = \sum\limits_{\varrho}{}_{1}^{r} z_{r+\varrho} dz_\varrho,\tag{32.}\]
it must be possible to reduce it to the form\FA{q-F10-25-32s}
\[\sum a' dx' = \sum\limits_{\varrho} z'_{r+\varrho} dz'_\varrho,\tag{32*.}\]
where \(z'_1, \ldots z'_m\) are independent of one another, just as \(z_1, \ldots z_m\) are. The substitution\FA{q-F10-25-34}
\[z_\mu = z'_\mu \qquad (\mu = 1, \ldots m), \tag{34.}\]
which restricts neither the variability of \(x_1, \ldots x_n\) nor that of \(x'_1, \ldots x'_n\), therefore carries the two differential expressions \Go{en-q-F10-1-1}{(1.)} and \Go{en-q-F10-1-1s}{(1*.)} into each other. Agreement in the invariant \(p = 2r\) \NFolio{F10}{303}is thus the sufficient condition for equivalence. Accordingly, if \(z_1, \ldots z_m\) are independent variables, the expression\FA{q-F10-25-35}
\[z_{r+1} dz_1 + \cdots + z_{2r} dz_r, \tag{35.}\]
into which all differential expressions of invariant \(2r\) can be transformed, is a \emph{reduced form} (in the sense of number theory), in that it makes the equivalence of all forms of invariant \(2r\) evident, and it may therefore rightly be put forward as the \emph{representative} of the differential expressions of class \(2r\).

If one brings \Go{en-q-F10-1-1s}{(1*.)} to the reduced form in one particular way and \Go{en-q-F10-1-1}{(1.)} in the most general way, then the equations \Go{en-q-F10-25-34}{(34.)} represent the most general transformation\Fn{Of the transformations of the reduced form into itself I will mention here at least one, which is analogous to \emph{Legendre}'s substitution. If \(\varkappa\) is a particular one of the numbers from 1 to \(r\) and
\[\sum\limits_{\varrho}{}_{1}^{r} \frac{z_\varrho z_{r+\varrho}}{z_{r+\varkappa}} = Z_\varkappa,\]
then
\[dZ_\varkappa = \sum z_\varrho d \frac{z_{r+\varrho}}{z_{r+\varkappa}} + \sum \frac{z_{r+\varrho}}{z_{r+\varkappa}} dz_\varrho.\]
From this we get the equation
\[\sum z_{r+\varrho} dz_\varrho = z_{r+\varkappa} dZ_\varkappa - \sum z_\varrho z_{r+\varkappa} d \frac{z_{r+\varrho}}{z_{r+\varkappa}},\]
whose right-hand side, since \(d \frac{z_{r+\varkappa}}{z_{r+\varkappa}} = 0\), consists of only \(r\) terms. As a consequence, the quotients \(\frac{z_{r+\varrho}}{z_{r+\varkappa}}\) satisfy the very same partial differential equations as the functions \(z_\varrho\) themselves.} of the two equivalent differential expressions into each other, which can be proved in the same way as in \Go{en-F10-s11}{§ 11}. Every substitution that carries \Go{en-q-F10-1-1}{(1.)} into \Go{en-q-F10-1-1s}{(1*.)} can therefore be brought to such a form that it contains only \(p\) necessary equations, and \(n-p\) superfluous ones.

But if we assume that the invariant \(p\) of the differential expression \Go{en-q-F10-1-1}{(1.)} is equal to \(m-1 = 2r-1\), then in the determinant \Go{en-q-F10-7-15}{(15.)} all minors of order \(2r\) (and of order \((2r-1)\)) are zero. Hence in the system (\(\alpha\).) too all determinants of order \(2r\) must vanish, and consequently there is a relation between \(z_1, \ldots z_m\)\Fn{If there were more than one relation between \(z_1, \ldots z_m\), then in the system (\(\alpha\).) all minors of order \((2r-1)\) would be zero. So all determinants of order \(2r\) would vanish in the two systems
\[\begin{array}{cccccc} \frac{\partial z_1}{\partial x_1} & \cdots & \frac{\partial z_r}{\partial x_1} & \frac{\partial z_{r+1}}{\partial x_1} & \cdots & \frac{\partial z_{2r}}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ \frac{\partial z_1}{\partial x_n} & \cdots & \frac{\partial z_r}{\partial x_n} & \frac{\partial z_{r+1}}{\partial x_n} & \cdots & \frac{\partial z_{2r}}{\partial x_n} \\ 0 & \ldots & 0 & z_{r+1} & \ldots & z_{2r} \end{array} \qquad \begin{array}{cccccc} \frac{\partial z_{r+1}}{\partial x_1} & \cdots & \frac{\partial z_{2r}}{\partial x_1} & -\frac{\partial z_1}{\partial x_1} & \cdots & -\frac{\partial z_r}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ \frac{\partial z_{r+1}}{\partial x_n} & \cdots & \frac{\partial z_{2r}}{\partial x_n} & -\frac{\partial z_1}{\partial x_n} & \cdots & -\frac{\partial z_r}{\partial x_n} \\ z_{r+1} & \ldots & z_{2r} & 0 & \ldots & 0\end{array}\]
and therefore also in the determinant \Go{en-q-F10-7-16}{(16.)} composed of them, contrary to the hypothesis. This proof is to be put in the place of the incorrect proof by \emph{Clebsch} (vol. 60, p. 218).}. Because \(z_1, \ldots z_r\) are independent, this relation contains one of the quantities \(z_{r+1}, \ldots z_m\), say \(z_m\), and so can be brought \NFolio{F10}{304}to the form
\[z_m = f(z_1, \ldots z_{m-1}).\tag{\(\beta\).}\]
Now if another differential expression \Go{en-q-F10-1-1s}{(1*.)} of invariant \(2r-1\) is brought to the form \Go{en-q-F10-25-32s}{(32*.)}, where
\[z'_m = f'(z'_1, \ldots z'_{m-1}),\]
then \(f'\) will in general be a different function from \(f\). But then the equations \Go{en-q-F10-25-34}{(34.)} would contradict one another and would not form a transformation of the two differential expressions into each other. Since the path we have taken therefore leads to the goal only for differential expressions of even class\Fn{For integrating the differential equation \(\sum a\,dx = 0\) the method given is usable in the case \(p = 2r-1\) too, and agrees with the second method of \emph{Clebsch} (vol. 60, § 10, p. 224). \emph{Clebsch} does not bring out clearly enough that in this way the differential expression \Go{en-q-F10-1-1}{(1.)} is in general \emph{not} brought to the form \Go{en-q-F10-25-32}{(32.)} in such a way that the relation (\(\beta\).) has the form \(z_m = 1\).}, we will try to reduce the case of an odd invariant to that of an even one.

\Head{\SecMark{F10-s26}{§ 26. The equivalence of differential expressions of odd invariant p = 2r+1}§ 26. The equivalence of differential expressions of odd invariant \(p = 2r+1\).}
We now assume that the highest order of nonvanishing minors is equal to \(m = 2r\) in the determinant \Go{en-q-F10-7-15}{(15.)}, but equal to \(m+2\) in \Go{en-q-F10-7-16}{(16.)}, so that the invariant \(p\) of the differential expression \Go{en-q-F10-1-1}{(1.)} is equal to \(2r+1\). To reduce this case to that of an even invariant, we will change \(a_1, \ldots a_n\) in such a way that the highest order of nonvanishing minors remains equal to \(m\) in \Go{en-q-F10-7-15}{(15.)}, but in \Go{en-q-F10-7-16}{(16.)} becomes \(m\) as well. The first condition would be satisfied if the elements \(a_{\alpha\beta}\) of the determinant \Go{en-q-F10-7-15}{(15.)} remained unchanged. This is the case only when \(a_1, \ldots a_n\) are changed by the partial derivatives of a function \(z_0\) of \(x_1, \ldots x_n\), that is, when \(a_\alpha\) is replaced by \(a_\alpha - \frac{\partial z_0}{\partial x_\alpha}\). We will therefore \NFolio{F10}{305}try to determine a function \(z_0\) so that in the determinant\FA{q-F10-26-36}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & \left(a_1 - \frac{\partial z_0}{\partial x_1}\right) \\ \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & \left(a_n - \frac{\partial z_0}{\partial x_n}\right) \\ -\left(a_1 - \frac{\partial z_0}{\partial x_1}\right) & \cdots & -\left(a_n - \frac{\partial z_0}{\partial x_n}\right) & 0\end{vmatrix} \tag{36.}\]
all minors of order \((m+1)\) vanish. If this succeeds, then
\[\left(a_1 - \frac{\partial z_0}{\partial x_1}\right)dx_1 + \cdots + \left(a_n - \frac{\partial z_0}{\partial x_n}\right)dx_n = \sum a\,dx - dz_0\tag{\(\alpha\).}\]
is a differential expression of class \(2r\). So \(m\) independent functions \(z_1, \ldots z_m\) can be found such that\FA{q-F10-26-37}
\[\sum a\,dx = dz_0 + \underset{\varrho}{\sum\nolimits_1^r} z_{r+\varrho}\,dz_\varrho.\tag{37.}\]
The \(r\) functions \(z_1, \ldots z_r\) are to be determined so that in the determinant\FA{q-F10-26-38}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & \left(a_1 - \frac{\partial z_0}{\partial x_1}\right) & \frac{\partial z_1}{\partial x_1} & \cdots & \frac{\partial z_r}{\partial x_1} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & \left(a_n - \frac{\partial z_0}{\partial x_n}\right) & \frac{\partial z_1}{\partial x_n} & \cdots & \frac{\partial z_r}{\partial x_n} \\ -\left(a_1 - \frac{\partial z_0}{\partial x_1}\right) & \cdots & -\left(a_n - \frac{\partial z_0}{\partial x_n}\right) & 0 & 0 & \ldots & 0 \\ -\frac{\partial z_1}{\partial x_1} & \cdots & -\frac{\partial z_1}{\partial x_n} & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -\frac{\partial z_r}{\partial x_1} & \cdots & -\frac{\partial z_r}{\partial x_n} & 0 & 0 & \ldots & 0\end{vmatrix} \tag{38.}\]
all minors of order \((m+1)\) vanish. The functions \(z_{r+1}, \ldots z_{2r}\) are then found by solving linear equations. This is at the same time the most general way of reducing the differential expression \Go{en-q-F10-1-1}{(1.)} to the form \Go{en-q-F10-26-37}{(37.)}. For it follows from \Go{en-q-F10-26-37}{(37.)} that (\(\alpha\).) is a differential expression of class \(2r\). Hence \(z_0\) must be determined so that in \Go{en-q-F10-26-36}{(36.)} all minors of order \((m+1)\) vanish. But once \(z_0\) has been found, the assertion follows from \Go{en-F10-s24}{§ 24}. So everything comes down to proving that a function \(z_0\) satisfying the conditions imposed exists, and to stating \NFolio{F10}{306}how all such functions are found. Here I will go to work more generally from the start and show that the \(r+1\) functions \(z_0,\penalty300  z_1,\penalty300  \ldots z_r\) can be determined in any order whatever so that \(z_1, \ldots z_r\) are independent and all minors of order \((m+1)\) vanish in \Go{en-q-F10-26-38}{(38.)}. In the way given in \Go{en-F10-s22}{§ 22} one finds \(z_1, \ldots z_r\) in the most general manner when \(z_0\) is known, and more generally \(z_{k+1}, \ldots z_r\) \((k < r)\) after \(z_1, \ldots z_k\) and then \(z_0\) have been found. It therefore only remains to show 1) that the functions \(z_1,\penalty300  z_2,\penalty300  \ldots\) can be determined in accordance with the conditions imposed even without first finding \(z_0\), and 2) that after \(k\) of these functions have been found (where \(k\) is one of the numbers from 0 to \(r\)), one is still able to give suitable values for \(z_0\). For this purpose it is evidently enough to prove the following two assertions.

Suppose that \(k\) independent functions \(z_1, \ldots z_k\) (where \(k\) may also be zero) have already been determined so that in the determinant
\[ \tag{\(\beta\).}\]
all minors of order \((m+1)\) vanish. Then one can 1), as long as \(k < r\), determine a function \(z_{k+1}\) independent of \(z_1, \ldots z_k\) so that in the determinant
\[%
 \tag{\(\gamma\).}\]
\NFolio{F10}{307}too all minors of order \((m+1)\) vanish; 2) if \(k \leq r\), determine a function \(z_0\) so that in the determinant
\[%
 \tag{\(\delta\).}\]
all minors of order \((m+1)\) vanish.

Since \(m\) is the highest order of nonvanishing minors in the determinant (\(\beta\).), the equations
\[\left\{\begin{aligned} &a_{\alpha 1}u_1 + \cdots + a_{\alpha n}u_n + \frac{\partial z_1}{\partial x_\alpha}u_{n+1} + \cdots + \frac{\partial z_k}{\partial x_\alpha}u_{n+k} & &= 0 \qquad (\alpha = 1, \ldots n) \\ &\frac{\partial z_\varkappa}{\partial x_1}u_1 + \cdots + \frac{\partial z_\varkappa}{\partial x_n}u_n & &= 0 \qquad (\varkappa = 1, \ldots k)\end{aligned}\right. \tag{\(\varepsilon\).}\]
have \(n+k-m\) different solutions. In these the values of \(u_1, \ldots u_n\) are independent as well. For otherwise (\Go{en-F10-s3}{§ 3}) all determinants of order \(k\) would vanish in the system
\[\frac{\partial z_1}{\partial x_\alpha} \cdots \frac{\partial z_k}{\partial x_\alpha} \qquad (\alpha = 1, \ldots n),\tag{\(\zeta\).}\]
whereas \(z_1, \ldots z_k\) have after all been assumed to be independent.

1) Now in order that all minors of order \((m+1)\) vanish in (\(\gamma\).) too, it is necessary and sufficient that \(f = z_{k+1}\) satisfy the \(n+k-m\) partial differential equations that one obtains from
\[A_1\frac{\partial f}{\partial x_1} + \cdots + A_n\frac{\partial f}{\partial x_n} = 0\tag{\(\eta\).}\]
by putting for \(A_1, \ldots A_n\) in turn all the values that the equations (\(\varepsilon\).) give for \(u_1, \ldots u_n\). But these differential equations are satisfied by all functions free of \(x_{n+1}, \ldots x_{n+k}\) which, when set equal to arbitrary constants, are integrals of the total differential \NFolio{F10}{308}equations
\[\left\{\begin{aligned} &a_{\alpha 1}\,dx_1+\cdots+a_{\alpha n}\,dx_n+\frac{\partial z_1}{\partial x_\alpha}\,dx_{n+1}+\cdots+\frac{\partial z_k}{\partial x_\alpha}\,dx_{n+k} &&=0 \qquad (\alpha=1,\ \ldots\ n)\\ &\frac{\partial z_\varkappa}{\partial x_1}\,dx_1+\cdots+\frac{\partial z_\varkappa}{\partial x_n}\,dx_n &&=0 \qquad (\varkappa=1,\ \ldots\ k).\end{aligned}\right. \tag{\(\vartheta\).}\]
If \(\alpha\), \(\beta\) denote numbers from 1 to \(n\) and \(\varkappa\), \(\lambda\) numbers from 1 to \(k\), and if we put
\[b_\alpha=a_\alpha+\frac{\partial z_1}{\partial x_\alpha}\,x_{n+1}+\cdots+\frac{\partial z_k}{\partial x_\alpha}\,x_{n+k},\quad b_{n+\varkappa}=0\]
and
\[b_{\alpha\beta}=\frac{\partial b_\alpha}{\partial x_\beta}-\frac{\partial b_\beta}{\partial x_\alpha},\]
then
\[b_{\alpha\beta}=a_{\alpha\beta},\quad b_{\alpha,n+\varkappa}=\frac{\partial z_\varkappa}{\partial x_\alpha},\quad b_{n+\varkappa,n+\lambda}=0.\]
Hence the differential equations (\(\vartheta\).) can be written in the form
\[\begin{gathered} b_{\alpha 1}\,dx_1+\cdots+b_{\alpha n}\,dx_n+b_{\alpha,n+1}\,dx_{n+1}+\cdots+b_{\alpha,n+k}\,dx_{n+k}=0\\ \qquad (\alpha=1,\ \ldots\ n,\ n+1,\ \ldots\ n+k).\end{gathered}\]
By \Go{en-F10-s19}{§ 19} it follows from this that they form a complete system.

Since not all determinants of order \(k\) vanish in the system (\(\zeta\).), the differential equations (\(\vartheta\).) can be solved for \(dx_{n+1},\ \ldots\ dx_{n+k}\). Among the differential equations (\(\vartheta\).), and indeed already among the first \(n\) of them, \(m\) are independent. From these, as in \Go{en-F10-s22}{§ 22}, \(m-k\) equations free of the variables \(x_{n+1},\ \ldots\ x_{n+k}\) can be derived. By \Go{en-F10-s18}{§ 18} they therefore have \(m-k\) integrals free of these variables. Since the \(n-(m-k)\) partial differential equations (\(\eta\).) consequently have \(m-k\) independent solutions, they form a complete system. By the last \(k\) equations (\(\varepsilon\).), the functions \(z_1,\ \ldots\ z_k\) are among those \(m-k\) solutions. The differential equations (\(\eta\).) therefore have \(m-2k\) solutions independent of these and of one another, hence at least two as long as \(k<r\).

2) In order that all minors of order \((m+1)\) vanish in the determinant (\(\delta\).), it is necessary and sufficient that all values of \(u_1,\ \ldots\ u_n\) that satisfy the equations (\(\varepsilon\).) also satisfy the equation
\[\left(a_1-\frac{\partial z_0}{\partial x_1}\right)u_1+\cdots+\left(a_n-\frac{\partial z_0}{\partial x_n}\right)u_n=0,\]
\NFolio{F10}{309}or, if we put
\[a_1u_1+\cdots+a_nu_n=u,\tag{\(\iota\).}\]
the equation
\[\frac{\partial z_0}{\partial x_1}\,u_1+\cdots+\frac{\partial z_0}{\partial x_n}\,u_n=u.\]
So \(x=z_0\) must satisfy the system of nonhomogeneous linear partial differential equations that one obtains from
\[A_1\frac{\partial x}{\partial x_1}+\cdots+A_n\frac{\partial x}{\partial x_n}=A\tag{\(\varkappa\).}\]
by putting for \(A,\penalty300 \ A_1,\penalty300 \ \ldots\ A_n\) in turn all the values that the equations (\(\varepsilon\).) and (\(\iota\).) give for \(u,\penalty300 \ u_1,\penalty300 \ \ldots\ u_n\). If we think of \(x\) as determined as a function of \(x_1,\ \ldots\ x_n\) by an equation \(f(x,\penalty300 \ x_1,\penalty300 \ \ldots\ x_n)=\alpha\), then \(f\) satisfies the system of homogeneous partial differential equations
\[A\frac{\partial f}{\partial x}+A_1\frac{\partial f}{\partial x_1}+\cdots+A_n\frac{\partial f}{\partial x_n}=0.\]
So we must find all solutions of these differential equations that actually contain \(x\). If such a solution is set equal to a constant, it is (\Go{en-F10-s13}{§ 13}) an integral, free of \(x_{n+1},\ \ldots\ x_{n+k}\), of the system of total differential equations formed by the equations (\(\vartheta\).) together with
\[a_1\,dx_1+\cdots+a_n\,dx_n-dx=0.\tag{\(\lambda\).}\]
Every solution of the partial differential equations (\(\varkappa\).) is therefore obtained by taking an integral of the total differential equations (\(\vartheta\).) and (\(\lambda\).) that contains the variable \(x\), but not \(x_{n+1},\ \ldots\ x_{n+k}\), and solving it for \(x\).

The total differential equations (\(\vartheta\).) have \(m\) independent integrals, of which \(m-k\),
\[f_{k+1}=\alpha_{k+1},\quad \ldots\quad f_m=\alpha_m,\tag{\(\mu\).}\]
are free of \(x_{n+1},\ \ldots\ x_{n+k}\). Once these have been found, \Go{en-F10-s18}{§ 18} gives for \(x_{n+1},\ \ldots\ x_{n+k}\), by quadratures, expressions of the form
\[x_{n+1}=f_1+\alpha_1,\quad \ldots\quad x_{n+k}=f_k+\alpha_k,\tag{\(\nu\).}\]
in which \(f_1,\ \ldots\ f_k\) are functions of \(x_1,\ \ldots\ x_n\). The \(m-k\) \NFolio{F10}{310}equations (\(\mu\).) and the \(k\) equations (\(\nu\).) form \(m\) independent integrals of the differential equations (\(\vartheta\).). Because \(f_{k+1},\ \ldots\ f_m\) are independent, it is possible to choose \(n-(m-k)\) functions \(u,\penalty300 \ v,\penalty300 \ \ldots\) of the variables \(x_1,\ \ldots\ x_n\) so that \(f_{k+1},\penalty300 \ \ldots\ f_m,\penalty300 \ u,\penalty300 \ v,\penalty300 \ \ldots\) are \(n\) independent functions of these variables. Then conversely \(x_1,\ \ldots\ x_n\) are also functions of those quantities, or, because of (\(\mu\).), of \(u,\penalty300 \ v,\penalty300 \ \ldots\) alone, and by means of the equations (\(\nu\).) \(x_{n+1},\ \ldots\ x_{n+k}\) can be expressed in terms of these variables too. The functions of the variables \(u,\penalty300 \ v,\penalty300 \ \ldots\) determined in this way satisfy the equations
\[\begin{aligned} &a_{\alpha 1}\frac{\partial x_1}{\partial v}+\cdots+a_{\alpha n}\frac{\partial x_n}{\partial v}+\frac{\partial z_1}{\partial x_\alpha}\,\frac{\partial x_{n+1}}{\partial v}+\cdots+\frac{\partial z_k}{\partial x_\alpha}\,\frac{\partial x_{n+k}}{\partial v}=0 &&\qquad (\alpha=1,\ \ldots\ n)\\ &\frac{\partial z_\varkappa}{\partial x_1}\,\frac{\partial x_1}{\partial u}+\cdots+\frac{\partial z_\varkappa}{\partial x_n}\,\frac{\partial x_n}{\partial u}=0 &&\qquad (\varkappa=1,\ \ldots\ k).\end{aligned}\]
If we multiply the first \(n\) equations in turn by \(\frac{\partial x_1}{\partial u},\ \ldots\ \frac{\partial x_n}{\partial u}\) and add them, then in consequence of the last \(k\) equations we obtain
\[\underset{\alpha,\beta}{\sum\nolimits_1^n}a_{\alpha\beta}\frac{\partial x_\alpha}{\partial u}\,\frac{\partial x_\beta}{\partial v}=0\]
or
\[\frac{\partial}{\partial v}\left(\sum a_\alpha\frac{\partial x_\alpha}{\partial u}\right)-\frac{\partial}{\partial u}\left(\sum a_\alpha\frac{\partial x_\alpha}{\partial v}\right)=0.\]
Hence \(a_1\,dx_1+\cdots+a_n\,dx_n\) becomes an exact differential when \(x_1,\ \ldots\ x_n\) are replaced by their expressions in \(u,\penalty300 \ v,\penalty300 \ \ldots\). Integrating the differential equation (\(\lambda\).) therefore gives an equation of the form
\[x=\psi(u,\ v,\ \ldots)+\alpha,\]
or, because \(u,\penalty300 \ v,\penalty300 \ \ldots\) are functions of \(x_1,\ \ldots\ x_n\) \emph{alone},
\[x=\varphi(x_1,\ \ldots\ x_n)+\alpha.\]
The functions \(\varphi\) found in this way are all the solutions there are of the system of partial differential equations (\(\varkappa\).).

Now that both of the above assertions have been proved, it is clear that the functions \(z_0,\penalty300 \ z_1,\penalty300 \ \ldots\ z_r\) can be determined in any order whatever so that in \Go{en-q-F10-26-38}{(38.)} all minors of order \((m+1)\) vanish. One can, for example, first determine \(z_1,\ \ldots\ z_r\) and then find \(z_0\) by a quadrature. This is the method given by \emph{Clebsch} (vol. 60, § 9, p. 222).

The equation \Go{en-q-F10-26-37}{(37.)} gives
\[a_\alpha=\frac{\partial z_0}{\partial x_\alpha}+\sum\limits_{\varrho}z_{r+\varrho}\frac{\partial z_\varrho}{\partial x_\alpha}\]
\NFolio{F10}{311}and therefore
\[a_{\alpha\beta}=\sum\limits_{\varrho}\frac{\partial z_\varrho}{\partial x_\alpha}\,\frac{\partial z_{r+\varrho}}{\partial x_\beta}-\frac{\partial z_{r+\varrho}}{\partial x_\alpha}\,\frac{\partial z_\varrho}{\partial x_\beta}.\]
Consequently the determinant \Go{en-q-F10-7-16}{(16.)} arises by composition of the two systems
\[\begin{array}{cccccccc@{\qquad}cccccccc} 0 & \frac{\partial z_0}{\partial x_1} & \frac{\partial z_1}{\partial x_1} & \ldots & \frac{\partial z_r}{\partial x_1} & \frac{\partial z_{r+1}}{\partial x_1} & \ldots & \frac{\partial z_{2r}}{\partial x_1} & -\frac{\partial z_0}{\partial x_1} & 0 & \frac{\partial z_{r+1}}{\partial x_1} & \ldots & \frac{\partial z_{2r}}{\partial x_1} & -\frac{\partial z_1}{\partial x_1} & \ldots & -\frac{\partial z_r}{\partial x_1}\\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots\\ 0 & \frac{\partial z_0}{\partial x_n} & \frac{\partial z_1}{\partial x_n} & \ldots & \frac{\partial z_r}{\partial x_n} & \frac{\partial z_{r+1}}{\partial x_n} & \ldots & \frac{\partial z_{2r}}{\partial x_n} & -\frac{\partial z_0}{\partial x_n} & 0 & \frac{\partial z_{r+1}}{\partial x_n} & \ldots & \frac{\partial z_{2r}}{\partial x_n} & -\frac{\partial z_1}{\partial x_n} & \ldots & -\frac{\partial z_r}{\partial x_n}\\ 1 & 0 & 0 & \ldots & 0 & z_{r+1} & \ldots & z_{2r} & 0 & 1 & z_{r+1} & \ldots & z_{2r} & 0 & \ldots & 0. \end{array}\]
Since the highest order of nonvanishing minors in \Go{en-q-F10-7-16}{(16.)} is equal to \(m+2\), in neither of these two systems can all determinants of order \((m+2)\) be equal to zero. Accordingly, in the system
\[\begin{array}{cccc} \frac{\partial z_0}{\partial x_\alpha} & \frac{\partial z_1}{\partial x_\alpha} & \ldots & \frac{\partial z_m}{\partial x_\alpha} \end{array} \qquad (\alpha=1,\ \ldots\ n)\]
not all determinants of order \((m+1)\) can vanish, and consequently the \(m+1\) functions \(z_0,\penalty300 \ z_1,\penalty300 \ \ldots\ z_m\) are independent of one another.

Now the same conclusions can be drawn from the equation \Go{en-q-F10-26-37}{(37.)} as were drawn in \Go{en-F10-s25}{§ 25} from the equation \Go{en-q-F10-25-32}{(32.)}. All differential expressions of invariant \(p=2r+1\) are equivalent. Their reduced form is\FA{q-F10-26-39}
\[dz_0+z_{r+1}\,dz_1+\cdots+z_{2r}\,dz_r. \tag{39.}\]
They form the class \((2r+1)\), whose \emph{representative} is the expression \Go{en-q-F10-26-39}{(39.)} when \(z_0,\penalty300 \ z_1,\penalty300 \ \ldots\ z_{2r}\) in it denote independent variables. The most general transformation of two differential expressions of class \(p\) into each other is found by bringing the one to the reduced form in one particular way and the other in the most general way, and then setting the \(p\) variables of the one reduced form equal in turn to those of the other. Every substitution that carries one differential expression of class \(p\) into another can be brought to such a form that it contains only \(p\) necessary equations, and \(n-p\) superfluous ones.

This completes the division of the linear differential expressions of the first order into classes. The differential expressions of the first class are the exact differentials; their representative is \(dz_0\). Those of the second \NFolio{F10}{312}class can be made into an exact differential by a factor; their representative is \(z_2dz_1\), where \(z_1\) and \(z_2\) are independent. If \(z_0,\penalty300  z_1,\penalty300  \ldots z_{2r}\) are independent variables, then \Go{en-q-F10-25-35}{(35.)} represents the differential expressions of class \(2r\) and \Go{en-q-F10-26-39}{(39.)} those of class \((2r+1)\).

\Head{\SecMark{F10-s27}{§ 27. Transformation of a differential expression into another with fewer variables}§ 27. Transformation of a differential expression into another with fewer variables.}
\emph{Clebsch} has shown (this Journal, vol. 61, p. 147) that a differential expression \(a_1dx_1+\cdots+a_mdx_m\) for which the determinant \(\sum\pm a_{11}\ldots a_{mm}\) is nonzero, so that \(m\) is an even number \((=2r)\), can be brought to the form \(z_{r+1}dz_1+\cdots+z_{2r}dz_r\), in which \(z_1, \ldots z_m\) are independent functions of \(x_1, \ldots x_m\). If this result is assumed to be known, then the theorem that for any two differential expressions agreement in the invariant \(p\) is the sufficient condition for equivalence can easily be proved in the following way, which is an extension of \emph{Pfaff}'s original method (cf. \Go{en-F10-s12}{§ 12}).

If \(m(=2r)\) is the highest order of nonvanishing minors in the determinant \Go{en-q-F10-7-15}{(15.)}, then the system\FA{q-F10-27-27}
\[a_{\alpha1}dx_1+\cdots+a_{\alpha n}dx_n=0 \qquad (\alpha=1, \ldots n),\tag{27.}\]
which is complete by \Go{en-F10-s19}{§ 19}, contains \(m\) independent differential equations and has \(m\) independent integrals \(y_\mu=\beta_\mu\,(\mu=1,\penalty300  \ldots m)\). Now it is possible to choose the \(n-m\) functions \(y_\nu\,(\nu=m+1,\penalty300  \ldots n)\) of the variables \(x_1, \ldots x_n\) so that \(y_1, \ldots y_n\) are \(n\) independent functions. (If, for example, \(\sum\pm a_{11}\ldots a_{mm}\) is nonzero, which can be assumed without loss of generality, then (\Go{en-F10-s18}{§ 18}) \(y_1, \ldots y_m\), considered as functions of \(x_1, \ldots x_m\), are independent, and one can therefore put \(y_\nu=x_\nu\) \((\nu=m+1, \ldots n)\).) Then \(x_1, \ldots x_n\) are \(n\) independent functions of \(y_1, \ldots y_n\) which satisfy the equations
\[a_{\alpha1}\frac{\partial x_1}{\partial y_\nu}+\cdots+a_{\alpha n}\frac{\partial x_n}{\partial y_\nu}=0 \qquad (\alpha=1, \ldots n;\ \nu=m+1, \ldots n).\tag{\(\alpha\).}\]
Now when \(y_1, \ldots y_n\) are introduced as independent variables, let the differential expression \Go{en-q-F10-1-1}{(1.)} turn into
\[\sum a\,dx=b_1dy_1+\cdots+b_mdy_m+b_{m+1}dy_{m+1}+\cdots+b_ndy_n=\sum b_\mu dy_\mu+\sum b_\nu dy_\nu,\tag{\(\beta\).}\]
\NFolio{F10}{313}where
\[b_\gamma=\sum a\frac{\partial x}{\partial y_\gamma} \qquad (\gamma=1, \ldots n),\tag{\(\gamma\).}\]
and \(\mu\) (here as in what follows) runs through the numbers from 1 to \(m\), \(\nu\) through those from \(m+1\) to \(n\). If we multiply the equation (\(\alpha\).) by \(\frac{\partial x_\alpha}{\partial y_\gamma}\) and sum over \(\alpha\) from 1 to \(n\), we obtain
\[\sum\limits_{\alpha,\beta}a_{\alpha\beta}\frac{\partial x_\alpha}{\partial y_\gamma}\frac{\partial x_\beta}{\partial y_\nu}=0\]
or
\[\frac{\partial}{\partial y_\nu}\left(\sum a\frac{\partial x}{\partial y_\gamma}\right)-\frac{\partial}{\partial y_\gamma}\left(\sum a\frac{\partial x}{\partial y_\nu}\right)=0\]
or finally, by (\(\gamma\).),
\[b_{\gamma\nu}=\frac{\partial b_\gamma}{\partial y_\nu}-\frac{\partial b_\nu}{\partial y_\gamma}=0 \qquad (\gamma=1, \ldots n;\ \nu=m+1, \ldots n). \tag{\(\delta\).}\]
So \(b_{\alpha\beta}\) vanishes when one of the numbers \(\alpha\) or \(\beta\) is greater than \(m\). Of the minors of order \(m\) of the determinant \(|b_{\alpha\beta}|\) of order \(n\), therefore, only \(\sum\pm b_{11}\ldots b_{mm}=B\) can be nonzero. But since (\Go{en-F10-s21}{§ 21}) the highest order of nonvanishing minors is just as great in \(|b_{\alpha\beta}|\) as in \(|a_{\alpha\beta}|\), that is, equal to \(m\), \(B\) must be nonzero. Two cases are now to be distinguished:

1) Suppose that the expression \Go{en-q-F10-1-1}{(1.)} can be composed linearly from the expressions \Go{en-q-F10-27-27}{(27.)}. Then (\Go{en-F10-s7}{§ 7}) \(m\) is the highest order of nonvanishing minors in the determinant \Go{en-q-F10-7-16}{(16.)} too, and the invariant \(p\) is equal to \(2r\).

In this case it follows from the equations (\(\alpha\).) that
\[b_\nu=a_1\frac{\partial x_1}{\partial y_\nu}+\cdots+a_n\frac{\partial x_n}{\partial y_\nu}=0.\]
By formula (\(\delta\).), therefore,
\[\frac{\partial b_\gamma}{\partial y_\nu}=0\]
and by equation (\(\beta\).)
\[\sum a\,dx=\sum b_\mu dy_\mu,\]
where \(b_1, \ldots b_m\) contain only the variables \(y_1, \ldots y_m\), and the determinant \(B\) is nonzero. By the theorem of \emph{Clebsch} that we have assumed to be known, \(m(=2r)\) independent functions \(z_1, \ldots z_m\) \NFolio{F10}{314}of \(y_1, \ldots y_m\) can therefore be determined so that
\[\sum b_\mu dy_\mu=\sum\limits_{\varrho}{}_1^r z_{r+\varrho}dz_\varrho.\]
If \(y_1, \ldots y_m\) are expressed in terms of \(x_1, \ldots x_n\), then \(z_1, \ldots z_m\) are \(m\) independent functions of \(x_1, \ldots x_n\) which satisfy the equation
\[\sum a\,dx=\sum\limits_{\varrho}{}_1^r z_{r+\varrho}dz_\varrho.\tag{32.}\]

2) Suppose that the expression \Go{en-q-F10-1-1}{(1.)} cannot be composed linearly from the expressions \Go{en-q-F10-27-27}{(27.)}. Then \(m+2\) is the highest order of nonvanishing minors in the determinant \Go{en-q-F10-7-16}{(16.)}, and the invariant \(p\) is equal to \(2r+1\). The equations (\(\delta\).) show that \(\sum b_\nu dy_\nu\), when \(y_1, \ldots y_m\) are considered constant, is the exact differential of a function \(z_0\) of \(y_1, \ldots y_n\), so that
\[b_\nu=\frac{\partial z_0}{\partial y_\nu}, \qquad (\nu=m+1, \ldots n),\tag{\(\varepsilon\).}\]
\[\sum b_\nu dy_\nu=\sum\frac{\partial z_0}{\partial y_\nu}dy_\nu=dz_0-\sum\frac{\partial z_0}{\partial y_\mu}dy_\mu\]
and therefore, by equation (\(\beta\).),
\[\sum a\,dx=dz_0+\sum c_\mu dy_\mu,\tag{\(\zeta\).}\]
where we have put
\[c_\mu=b_\mu-\frac{\partial z_0}{\partial y_\mu} \qquad (\mu=1, \ldots m).\tag{\(\eta\).}\]
Since by the formulas (\(\varepsilon\).) and (\(\eta\).)
\[\frac{\partial b_\mu}{\partial y_\nu}-\frac{\partial b_\nu}{\partial y_\mu}=\frac{\partial c_\mu}{\partial y_\nu},\]
equation (\(\delta\).) gives
\[\frac{\partial c_\mu}{\partial y_\nu}=0.\]
So the functions \(c_1, \ldots c_m\) depend only on \(y_1, \ldots y_m\). If, further, \(\alpha\) and \(\beta\) are both at most \(m\), then by formula (\(\eta\).)
\[c_{\alpha\beta}=\frac{\partial c_\alpha}{\partial y_\beta}-\frac{\partial c_\beta}{\partial y_\alpha}=b_{\alpha\beta}.\]
Consequently the determinant is
\[\sum\pm c_{11}\ldots c_{mm}=B,\]
\NFolio{F10}{315}and so nonzero. Hence \(m\) independent functions \(z_1, \ldots z_m\) of \(y_1, \ldots y_m\) can be determined so that
\[\sum c_\mu dy_\mu=\sum\limits_{\varrho}{}_1^r z_{r+\varrho}dz_\varrho\]
and consequently, by (\(\zeta\).),
\[\sum a\,dx=dz_0+\sum\limits_{\varrho}{}_1^r z_{r+\varrho}dz_\varrho.\tag{37.}\]
The independence of the \(m+1\) functions \(z_0,\penalty300  z_1,\penalty300  \ldots z_m\) has already been proved in \Go{en-F10-s26}{§ 26}, p. 311, from the hypothesis that \(m+2\) is the highest order of nonvanishing minors in the determinant \Go{en-q-F10-7-16}{(16.)}.

Zurich, September 1876.

\ShortRule
\Head{\SecMark{F10-h1018}{Misprints}Misprints.}
P. 231, line 15: for “in a determinant” read “in a skew determinant.”

\UnitStart{F11}{1}{1877b. On the Theory of Elliptic Functions}{1}
\Source{With Ludwig Stickelberger. \emph{Journal für die reine und angewandte Mathematik} 83 (1877), pp.~175–179}
\NFolio{F11}{175}\ChapTitle{On the Theory of Elliptic Functions}
\Center{(By Messrs. \emph{Frobenius} and \emph{Stickelberger} in Zurich.)}
\ShortRule
The remarkable formula that Mr. \emph{Hermite} communicated in a recently published note on elliptic functions (this Journal vol. 82, p. 343) prompts us to point out the connection between some related formulas. To get from the general equation with which we start to the more special one of Mr. \emph{Hermite}, and from there to the still more special one on which Mr. \emph{Kiepert}\Fn{\emph{Kiepert}, Wirkliche Ausführung der ganzzahligen Multiplication der elliptischen Functionen, this Journal vol. 76, p. 21. There one finds the definition of the functions \(\sigma(u)\) and \(\wp(u)\), which Mr. \emph{Weierstrass} introduced into the theory of elliptic functions, as well as a short summary of their most important properties. For the formulas and theorems from this theory that we will need in what follows, we therefore refer to that paper.} based his solution of the multiplication problem, we make use of a passage to the limit, which we first want to present in general.

Let
\[f_0(u),\quad f_1(u),\quad\ldots\quad f_n(u)\]
be \(n+1\) convergent series arranged in positive integral powers of \(u\), and
\[u_0,\quad u_1,\quad\ldots\quad u_n\]
any values within their common region of convergence. Then the determinant of order \((n+1)\)
\[|f_{\alpha}(u_{\beta})|=F(u_0,u_1,\ldots u_n)\]
can be expanded in a convergent series proceeding in powers of \(u_0\), \(u_1\), \(\ldots\) \(u_n\), and this series, being an alternating function, can be brought into the form
\[F=G(u_0,u_1,\ldots u_n)\prod(u_{\alpha}-u_{\beta}),\]
where the symmetric function \(G\) is likewise a convergent series proceeding in \emph{positive} powers of \(u_0\), \(u_1\), \(\ldots\) \(u_n\). (In the product of differences, here and in what follows, \(\alpha\) and \(\beta\) are to run through the pairs of the numbers \(0,\penalty300 1,\penalty300 \ldots n\) in such a way that \(\alpha>\beta\).) Then the value that the function \(G(u_0,\penalty300 u_1,\penalty300 \ldots u_n)\) takes \NFolio{F11}{176}when the \(n+1\) variables are all set equal to \(u\) is easily given in the form of a determinant. If for the sake of simplicity, with \(h\) meaning a small quantity, we set
\[u_{\beta}=u+\beta h,\quad(\beta=0,1,\ldots n)\]
and use the notation
\[\Delta f(u)=f(u+h)-f(u),\]
then by a well-known theorem on determinants
\[|f_{\alpha}(u_{\beta})|=|\Delta^{\beta}f_{\alpha}(u)|\]
and consequently
\[G=\frac{F}{\prod(u_{\alpha}-u_{\beta})}=\frac{1}{\prod(\alpha-\beta)}\left|\frac{\Delta^{\beta}f_{\alpha}(u)}{h^{\beta}}\right|.\]

From this, by letting \(h\) approach the limit 0, we get the relation we were looking for,\FA{q-F11-0-1}
\[\lim\frac{F(u_0,u_1,\ldots u_n)}{\prod(u_{\alpha}-u_{\beta})}=\frac{1}{\prod(\alpha-\beta)}|f_{\alpha}^{(\beta)}(u)|.\tag{1.}\]

Here the arguments on the left side are to be set all equal to \(u\) only after the quotient has been expanded in a series proceeding in positive powers of \(u_0\), \(u_1\), \(\ldots\) \(u_n\).

We now apply a similar procedure to the determinant
\[R=\begin{vmatrix}0&1&\ldots&1\\1&\psi(u_0+v_0)&\ldots&\psi(u_0+v_n)\\\dots&\dots&\dots&\dots\\1&\psi(u_n+v_0)&\ldots&\psi(u_n+v_n)\end{vmatrix},\]
where
\[\psi(u)=\frac{d\log\sigma(u)}{du}.\]
The difference \(\psi(u+v)-\psi(u)\) is a doubly periodic function of \(u\). Hence, by subtracting the elements of the first row of \(R\), multiplied by \(\psi(u_0)\), from those of the second row, we see that this determinant is a doubly periodic function of \(u_0\). Since the very same argument can be applied to the other variables that enter into \(R\), this function of \(2n+2\) arguments thus has the remarkable property of being doubly periodic in every one of them.

The function \(\psi(u)\) becomes infinite only for \(u=0\) (and the congruent values), and its expansion in ascending powers of \(u\) \NFolio{F11}{177}begins with \(\frac{1}{u}\). Considered as a function of \(u_0\), \(R\) therefore becomes infinitely large, of the first order, only for the \(n+1\) values
\[u_0=-v_0,\quad-v_1,\quad\ldots\quad-v_n\]
and the congruent ones. On the other hand, \(R\) obviously vanishes for
\[u_0=u_1,\quad\ldots\quad u_n.\]

Now an elliptic function\Fn{Following Mr. \emph{Weierstrass}, we give the name \emph{elliptic function} to every doubly periodic function that has the character of a rational one at every finite point, that is, that can be expanded in the neighborhood of every finite value \(a\) in a convergent series arranged in integral powers of \(u-a\) that contains only a finite number of negative powers.} is zero for just as many values as it is infinite, and (by \emph{Abel}'s theorem) the sum of the values for which it vanishes is congruent to the sum of the values for which it becomes infinite. (\emph{Briot} et \emph{Bouquet}, Fonctions elliptiques, II. éd., p. 241, Théor. III; p. 242, Théor. V. \emph{Kiepert}, loc. cit. pp. 24 and 25.) Consequently \(R\) must vanish for one more value of \(u_0\), an \((n+1)\)\textsuperscript{th}, which is to be calculated from the equation
\[u_0+v_0+\cdots+u_n+v_n=0.\]
By a well-known theorem (\emph{Briot} et \emph{Bouquet}, p. 242, Théor. IV; p. 243, Théor. VI. \emph{Kiepert}, loc. cit.) that determinant is therefore, up to a factor independent of \(u_0\), equal to
\[\frac{\sigma(u_0+v_0+\cdots+u_n+v_n)\sigma(u_1-u_0)\sigma(u_2-u_0)\ldots\sigma(u_n-u_0)}{\sigma(u_0+v_0)\sigma(u_0+v_1)\ldots\sigma(u_0+v_n)}.\]
If we examine in a similar way how it depends on the other \(2n+1\) arguments, we find\Fn{For \(n=1\) this formula agrees in essence with the one that \emph{Jacobi} gave in the 15th volume of this Journal (p. 204, 13).}, up to a constant factor,\FA{q-F11-0-2}
\[\left\{\begin{aligned}&-\begin{vmatrix}0&1&\ldots&1\\1&\frac{\sigma'(u_0+v_0)}{\sigma(u_0+v_0)}&\ldots&\frac{\sigma'(u_0+v_n)}{\sigma(u_0+v_n)}\\\dots&\dots&\dots&\dots\\1&\frac{\sigma'(u_n+v_0)}{\sigma(u_n+v_0)}&\ldots&\frac{\sigma'(u_n+v_n)}{\sigma(u_n+v_n)}\end{vmatrix}\\&=\frac{\sigma(u_0+v_0+\cdots+u_n+v_n)\prod\sigma(u_{\alpha}-u_{\beta})\prod\sigma(v_{\alpha}-v_{\beta})}{\prod\sigma(u_{\alpha}+v_{\beta})}.\end{aligned}\right.\tag{2.}\]
In the denominator of the right side the product is to be extended over all pairs of the numbers from 0 to \(n\), in the numerator only over those for which \(\alpha>\beta\).

\NFolio{F11}{178}That the constant factor in equation \Go{en-q-F11-0-2}{(2.)} is given correctly can be seen at once for \(n=0\), and easily in general by the inference from \(n\) to \(n+1\). Namely, if on the left side we multiply the elements of the last row by \(u_n+v_n\) and then set \(u_n=-v_n\), they vanish with the exception of the last, which becomes equal to 1. Hence \(R\) turns into the determinant formed analogously from the \(n\) pairs of arguments \(u_0\), \(v_0\), \(\ldots\) \(u_{n-1}\), \(v_{n-1}\). In the expression on the right side of equation \Go{en-q-F11-0-2}{(2.)} we have, for \(u_n=-v_n\),
\[\begin{gathered}\lim\frac{u_n+v_n}{\sigma(u_n+v_n)}=1,\\\frac{\sigma(u_n-u_{\beta})\sigma(v_n-v_{\beta})}{\sigma(v_n+u_{\beta})\sigma(u_n+v_{\beta})}=1\quad(\beta=0,1,\ldots n-1).\end{gathered}\]
So this expression likewise turns into the function formed analogously from the \(n\) pairs of arguments \(u_0\), \(v_0\), \(\ldots\) \(u_{n-1}\), \(v_{n-1}\).

In equation \Go{en-q-F11-0-2}{(2.)} we now set
\[v_{\beta}=\beta h\quad(\beta=0,1,\ldots n)\]
and transform its left side, by the method already used above, into a determinant whose \((\alpha+2)\)\textsuperscript{th} row contains the elements
\[1,\quad\psi(u_{\alpha}),\quad\Delta\psi(u_{\alpha}),\quad\Delta^2\psi(u_{\alpha}),\quad\ldots\quad\Delta^n\psi(u_{\alpha}).\]
Since under this transformation the elements of the first row become
\[0,\quad1,\quad0,\quad0,\quad\ldots\quad0,\]
the left side reduces to a determinant of order \((n+1)\), which we denote, in a way that is easily understood, by
\[-R=|1,\quad\Delta\psi(u_{\alpha}),\quad\Delta^2\psi(u_{\alpha}),\quad\ldots\quad\Delta^n\psi(u_{\alpha})|.\]
Consequently
\[\begin{aligned}&\left|1,\quad\frac{\Delta\psi(u_{\alpha})}{h},\quad\frac{\Delta^2\psi(u_{\alpha})}{h^2},\quad\ldots\quad\frac{\Delta^n\psi(u_{\alpha})}{h^n}\right|\\&=\frac{\sigma(u_0+v_0+\cdots+u_n+v_n)\prod\sigma(u_{\alpha}-u_{\beta})}{\prod\sigma(u_{\alpha}+v_{\beta})}\prod\frac{\sigma(v_{\alpha}-v_{\beta})}{h},\end{aligned}\]
and so, when \(h\) approaches the limit zero,
\[|1,\quad\psi'(u_{\alpha}),\quad\psi''(u_{\alpha}),\quad\ldots\quad\psi^{(n)}(u_{\alpha})|=\frac{\sigma(u_0+\cdots+u_n)\prod\sigma(u_{\alpha}-u_{\beta})\prod(\alpha-\beta)}{(\prod\sigma(u_{\alpha}))^{n+1}}.\]
If, following Mr. \emph{Weierstrass}, we set
\[-\psi'(u)=-\frac{d^2\log\sigma(u)}{du^2}=\wp(u),\]
\NFolio{F11}{179}then this formula reads
\[\begin{vmatrix}1&\wp(u_0)&\wp'(u_0)&\ldots&\wp^{(n-1)}(u_0)\\1&\wp(u_1)&\wp'(u_1)&\ldots&\wp^{(n-1)}(u_1)\\\dots&\dots&\dots&\dots&\dots\\1&\wp(u_n)&\wp'(u_n)&\ldots&\wp^{(n-1)}(u_n)\end{vmatrix}=\frac{(-1)^n\prod(\alpha-\beta)\sigma(u_0+\cdots+u_n)\prod\sigma(u_{\alpha}-u_{\beta})}{(\prod\sigma(u_{\alpha}))^{n+1}}.\tag{3.}\]

This is in essence the equation given by Mr. \emph{Hermite} in the letter cited above. To it we now apply once more the passage to the limit explained at the beginning, choosing in formula \Go{en-q-F11-0-1}{(1.)}
\[f_0(u)=1,\quad f_1(u)=\wp(u),\quad\ldots\quad f_n(u)=\wp^{(n-1)}(u).\]
Then in the determinant \(|f_{\alpha}^{(\beta)}(u)|\) the elements of the first column vanish with the exception of the first, and it reduces to a determinant of order \(n\). We thus arrive at the formula of Mr. \emph{Kiepert} (loc. cit. p. 31, formula (29\textsuperscript{\emph{a}}.))
\[\begin{vmatrix}\wp'(u)&\wp''(u)&\ldots&\wp^{(n)}(u)\\\wp''(u)&\wp'''(u)&\ldots&\wp^{(n+1)}(u)\\\dots&\dots&\dots&\dots\\\wp^{(n)}(u)&\wp^{(n+1)}(u)&\ldots&\wp^{(2n-1)}(u)\end{vmatrix}=\frac{(-1)^n(\prod(\alpha-\beta))^2\sigma((n+1)u)}{\sigma(u)^{(n+1)(n+1)}}.\tag{4.}\]

Zurich, March 10, 1877.

\UnitStart{F101}{1}{1877c. Quadratic Forms in Any Number of Variables}{1}
\Source{\emph{Comptes rendus hebdomadaires des séances de l’Académie des sciences} 85 (1877), pp.~131–133}
\NFolio{F101}{131}\ChapTitle{Note on the Theory of Quadratic Forms in Any Number of Variables}
“Some time ago you replied to an objection that Mr. Bachmann had made to your formulas for the transformation of ternary quadratic forms into themselves, by showing that the only possible exception was contained in the general type, when the three parameters were given values that became infinite according to a definite law. I have succeeded in extending this investigation to the case of \(n\) independent variables, which seems to me to offer difficulties of quite a different kind.

To simplify, I use a symbolic notation. If
\[\mathrm{A} = \sum a_{\alpha\beta} x_\alpha y_\beta \quad \text{and} \quad \mathrm{B} = \sum b_{\alpha\beta} x_\alpha y_\beta\]
are two given bilinear forms, I call the form \(\sum \frac{\partial \mathrm{A}}{\partial y_k} \frac{\partial \mathrm{B}}{\partial x_k}\) their product, and I denote it by \(\mathrm{AB}\). You see that this operation is nothing other than the composition of linear substitutions that you have used so often. Further, I set \(\mathrm{C} = \sum x_\alpha y_\alpha\) and denote by \(\mathrm{A}^{-1}\) the form \(\mathrm{X}\) satisfying the equation \(\mathrm{AX} = \mathrm{C}\), which has no solution or \NFolio{F101}{132}only a single one, according as the determinant of the form \(\mathrm{A}\) vanishes or not. Finally, I call \emph{conjugate form of} \(\mathrm{A}\), and denote by \(\mathrm{A}'\), the form that one gets by interchanging the variables \(x_1 y_1,\penalty300  \ldots,\penalty300  x_n y_n\).

Using these symbols, I can state the problem of the transformation of a quadratic form \(\sum s_{\alpha\beta} x_\alpha x_\beta\) into itself as follows: “Given a symmetric bilinear form \(\mathrm{S} = \sum s_{\alpha\beta} x_\alpha y_\beta\) \((\mathrm{S}' = \mathrm{S})\) whose determinant is different from zero, find all the forms \(\mathrm{U} = \sum u_{\alpha\beta} x_\alpha y_\beta\) (substitutions) whose determinant does not vanish and which satisfy the equation\FA{q-F101-0-1}
\[\mathrm{U}'\mathrm{SU} = \mathrm{S}.\text{”}\tag{1}\]
When the determinant of \(\mathrm{C} + \mathrm{U}\) is not zero, we have
\[\mathrm{U} = (\mathrm{S} + \mathrm{T})^{-1} (\mathrm{S} - \mathrm{T}), \tag{2}\]
where
\[\mathrm{T} = \mathrm{S}(\mathrm{C} + \mathrm{U})^{-1} (\mathrm{C} - \mathrm{U}) = (\mathrm{C} + \mathrm{U}')^{-1} (\mathrm{U}'\mathrm{S} - \mathrm{SU}) (\mathrm{C} + \mathrm{U})^{-1}\tag{3}\]
represents an arbitrary alternating form \((\mathrm{T}' = -\mathrm{T})\) with finite coefficients, such that the determinant of \(\mathrm{S} + \mathrm{T}\) is different from zero.

Moreover, every form \(\mathrm{U}\) that satisfies equation \Go{en-q-F101-0-1}{(1)} and whose determinant is \(+1\) (proper substitution) can be reduced to\FA{q-F101-0-4}
\[\mathrm{U} = \lim (\mathrm{S} + \mathrm{T}_h)^{-1} (\mathrm{S} - \mathrm{T}_h), \tag{4}\]
where \(\mathrm{T}_h = \sum t_{\alpha\beta} x_\alpha y_\beta\) denotes an alternating form whose coefficients \(t_{\alpha\beta}\) are rational functions of a parameter \(h\) and do not all have finite values for \(h = 0\) when the determinant of \(\mathrm{C} + \mathrm{U}\) is zero.

Let us first consider the particular case where the determinant of \(\mathrm{C} - \mathrm{U}\) is different from zero. The number \(n\) being necessarily even, let us imagine any alternating form \(\mathrm{H}\) whose determinant is different from zero; equation \Go{en-q-F101-0-4}{(4)} is satisfied by setting
\[\mathrm{T}_h = \mathrm{S} [\mathrm{C} + \mathrm{U} + h (\mathrm{C} - \mathrm{U}) \mathrm{HS}]^{-1} (\mathrm{C} - \mathrm{U}). \tag{5}\]

The required form \(\mathrm{T}_h\) is still more complicated when the determinant of \(\mathrm{C} - \mathrm{U}\) vanishes at the same time as that of \(\mathrm{C} + \mathrm{U}\). Suppose that the determinant of \(r\mathrm{C} - \mathrm{U}\) is divisible by \((r + 1)^m\), and let us call \(\mathrm{A}\) the coefficient of \((r + 1)^{-1}\) in the expansion of the form \((r\mathrm{C} - \mathrm{U})^{-1}\) in increasing powers of \(r + 1\). One proves that all the minors of order \(m + 1\) of the determinant of \(\mathrm{A}\) \NFolio{F101}{133}(and of order \(n - m + 1\) of the determinant of \(\mathrm{C} - \mathrm{A}\)) are equal to zero, while those of order \(m\) (resp. \(n - m\)) are not all zero. It follows that these forms can be transformed into
\[\begin{aligned} \mathrm{A} &= \sum (f_{\mu 1} x_1 + \ldots + f_{\mu n} x_n) (g_{\mu 1} y_1 + \ldots + g_{\mu n} y_n) \quad (\mu = 1, 2, \ldots, m), \\ \mathrm{C} - \mathrm{A} &= \sum (f_{\nu 1} x_1 + \ldots + f_{\nu n} x_n) (g_{\nu 1} y_1 + \ldots + g_{\nu n} y_n) \quad (\nu = m + 1, \ldots, n). \end{aligned}\]

If we now set
\[\mathrm{G} = \sum g_{\alpha\beta} x_\alpha y_\beta,\]
we find
\[\mathrm{GUG}^{-1} = \mathrm{U}_1 + \mathrm{U}_2, \quad \mathrm{G}'^{-1} \mathrm{SG}^{-1} = \mathrm{S}_1 + \mathrm{S}_2,\]
equations in which the forms \(\mathrm{U}_1\), \(\mathrm{S}_1\) contain only the variables \(x_\mu y_\mu\) \((\mu = 1,\penalty300  \ldots,\penalty300  m)\), and \(\mathrm{U}_2\), \(\mathrm{S}_2\) only the variables \(x_\nu y_\nu\) \((\nu = m + 1, \ldots n)\). The number \(m\) being necessarily even, let us imagine an alternating form \(\mathrm{H}_1\) in the variables \(x_\mu y_\mu\) whose determinant is different from zero. Finally, let us set
\[\mathrm{C}_1 = \sum x_\mu y_\mu \quad (\mu = 1, \ldots, m), \quad \mathrm{C}_2 = \sum x_\nu y_\nu \quad (\nu = m + 1, \ldots, n).\]
The required form will be
\[\left\{ \begin{aligned} \mathrm{T}_h = \mathrm{G}' \{ \mathrm{S}_1 [\mathrm{C}_1 + \mathrm{U}_1 + h (\mathrm{C}_1 - \mathrm{U}_1) \mathrm{H}_1 \mathrm{S}_1]^{-1} (\mathrm{C}_1 - \mathrm{U}_1) & \\ + \mathrm{S}_2 (\mathrm{C}_2 + \mathrm{U}_2)^{-1} (\mathrm{C}_2 - \mathrm{U}_2) \} \mathrm{G}. \end{aligned} \right. \tag{6}\]

It is almost needless to observe that in this formula the sign \((\mathrm{C}_2 + \mathrm{U}_2)^{-1}\), for example, represents the form \(\mathrm{X}_2\) that satisfies the equation \((\mathrm{C}_2 + \mathrm{U}_2) \mathrm{X}_2 = \mathrm{C}_2\) (and not \(= \mathrm{C}\)).

It will be easy for you to verify the results I have indicated. My proofs, together with a large number of analogous developments and of corollaries that follow from them, will be found in a memoir that is to appear in one of the next issues of Mr. Borchardt's journal.

For fear of taking up too much of your time, I cite, among the results I have found in the theory of linear substitutions, only the following:

\emph{The number of linearly independent forms \(\mathrm{X}\) that commute with a given form \(\mathrm{A}\), that is, that satisfy the equation \(\mathrm{AX} = \mathrm{XA}\), is equal to}
\[n + 2 (n_1 + n_2 + n_3 + \ldots),\]
where \(n_k\) denotes the degree of the greatest common divisor of the minors of order \(n - k\) of the determinant of the form \(r\mathrm{C} - \mathrm{A}\).”

\UnitStart{F12}{1}{1878a. Linear Substitutions and Bilinear Forms}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 84 (1878), pp.~1–63}
\NFolio{F12}{1}\ChapTitle{On Linear Substitutions and Bilinear Forms}
\Center{(By Mr. \emph{Frobenius} in Zurich.)}
\ShortRule
Until now, investigations into the transformation of quadratic forms into themselves have been confined to the general case, while the exceptions to the results that arise in certain special cases have been treated exhaustively only for ternary forms (\emph{Bachmann}, this Journal, vol. 76, p. 331; \emph{Hermite}, this Journal, vol. 78, p. 325). I have therefore tried to fill the gap both in the proof of the formulas that Mr. \emph{Cayley} (this Journal, vol. 32, p. 119) and Mr. \emph{Hermite} (this Journal, vol. 47, p. 309) gave for the coefficients of the substitution and in Mr. \emph{Rosanes}'s discussion of the character of the transformation (this Journal, vol. 80, p. 52). In treating symmetric bilinear forms in place of quadratic forms, I was led to extend my investigations to alternating forms as well. Whether similar rational representations exist for the transformation of every bilinear form with cogredient variables into itself is a question that still awaits an answer. If the form is general, that is, if the roots of a certain equation are all distinct, Mr. \emph{Christoffel} has given such a representation (this Journal, vol. 68, p. 260).

If at first only one set of variables of a bilinear form is subjected to a linear substitution, the coefficients of the original form enter the expressions for the coefficients of the transformed form in the same way as the coefficients of the substitution. If we regard the form as an operand and the substitution as an operation performed on the form, then in the result the distinction between operand and operator becomes blurred in the same way as the distinction between multiplicand and multiplier in multiplication, or, in the calculus of quaternions, between a system of two line segments in space and the operation of stretching and rotating that carries one such system \NFolio{F12}{2}into another. These considerations led me to study the composition of linear substitutions rather than the transformation of bilinear forms.

\Head{\SecMark{F12-s1}{§ 1. Multiplication}§ 1. Multiplication.}
1. If \(A\) and \(B\) are two bilinear forms in the variables \(x_1, \ldots x_n\); \(y_1, \ldots y_n\), then
\[P = \sum\nolimits_1^n \frac{\partial A}{\partial y_\varkappa} \frac{\partial B}{\partial x_\varkappa}\]
is also a bilinear form in the same variables. I call it the form \emph{composed} of the forms \(A\) and \(B\) (in that order)\Fn{\emph{Borchardt}, Neue Eigenschaft der Gleichung, mit deren Hülfe man die saeculären Störungen der Planeten bestimmt \textup{[A New Property of the Equation That Determines the Secular Perturbations of the Planets]}. This Journal, vol. 30, p. 38. \Par \emph{Cayley, Remarques sur la notation des fonctions algébriques} \textup{[Remarks on the Notation for Algebraic Functions]}. This Journal, vol. 50, p. 282. \Par \emph{Hesse}, Neue Eigenschaften der linearen Substitutionen, welche gegebene homogene Functionen des zweiten Grades in andere transformiren, die nur die Quadrate der Variabeln enthalten \textup{[New Properties of the Linear Substitutions That Transform Given Homogeneous Functions of the Second Degree into Others Containing Only the Squares of the Variables]}. This Journal, vol. 57, p. 175. \Par \emph{Christoffel}, Theorie der bilinearen Formen \textup{[Theory of Bilinear Forms]}. This Journal, vol. 68, p. 253. \Par \emph{Rosanes}, Ueber die Transformation einer quadratischen Form in sich selbst \textup{[On the Transformation of a Quadratic Form into Itself]}. This Journal, vol. 80, p. 52.}. In what follows, the only operations performed on bilinear forms will be ones that leave them bilinear\Fn{I bring together, under the image of a bilinear form, a system of \(n^2\) quantities arranged in \(n\) rows and \(n\) columns. An equation between two bilinear forms therefore represents a complex of \(n^2\) equations. I will sometimes set aside the image of the form and understand by the symbol \(A\) the system of \(n^2\) quantities \(a_{\alpha\beta}\), and by the equation \(A = B\) the system of \(n^2\) equations \(a_{\alpha\beta} = b_{\alpha\beta}\).}. I will, for example, multiply a form by a constant (a quantity independent of \(x_1,\penalty300  y_1; \ldots x_n,\penalty300  y_n\)), add two forms, or differentiate a form whose coefficients depend on a parameter with respect to that parameter. But I will not multiply two forms together. For this reason no misunderstanding can arise if I denote the form \(P\) composed of \(A\) and \(B\) by
\[AB = \sum \frac{\partial A}{\partial y_\varkappa} \frac{\partial B}{\partial x_\varkappa}\]
and call it the \emph{product} of the forms \(A\) and \(B\), and these the \emph{factors} of \(P\). For this operation we have

\(\alpha\)) the \emph{distributive} law:
\[\begin{gathered} A(B+C) = AB+AC, \qquad (A+B)C = AC+BC, \\ (A+B)(C+D) = AC+BC+AD+BD. \end{gathered}\]
\NFolio{F12}{3}If \(a\) and \(b\) are constants, then
\[\begin{gathered} (aA)B = A(aB) = a(AB), \\ (aA+bB)C = aAC+bBC. \end{gathered}\]

\(\beta\)) the \emph{associative} law:
\[(AB)C = A(BC),\]
so this composition can be written simply as \(ABC\). For \(AB\) is formed either by replacing the variables \(y_\varkappa\) in \(A\) by \(\frac{\partial B}{\partial x_\varkappa}\), linear functions of \(y_1, \ldots y_n\), or by replacing the variables \(x_\varkappa\) in \(B\) by \(\frac{\partial A}{\partial y_\varkappa}\), linear functions of \(x_1, \ldots x_n\). Thus the form \((AB)C\) is formed by first replacing the variables \(x_\varkappa\) in \(B\) by the linear functions \(\frac{\partial A}{\partial y_\varkappa}\) of \(x_1, \ldots x_n\) and then replacing the variables \(y_\varkappa\) by the linear functions \(\frac{\partial C}{\partial x_\varkappa}\) of \(y_1, \ldots y_n\). But the order of these two substitutions is obviously immaterial.

\(\gamma\)) The \emph{commutative} law, however, does not hold in general. The forms \(AB\) and \(BA\) are in general different. If \(AB = BA\), the forms \(A\) and \(B\) are said to \emph{commute}. It follows from the distributive law that:

I. \emph{If each of the forms \(A,\penalty300  B,\penalty300  C,\penalty300  \ldots\) commutes with each of the forms \(P,\penalty300  Q,\penalty300  R,\penalty300  \ldots\), then the form \(aA+bB+cC+\cdots\) also commutes with the form \(pP+qQ+rR+\cdots\).}

If, further, \(B\) and \(C\) both commute with \(A\), the associative law gives
\[A(BC) = (AB)C = (BA)C = B(AC) = B(CA) = (BC)A,\]
so \(BC\) also commutes with \(A\). (This is a special case of the \emph{Jacobi}–\emph{Poisson} theorem in the theory of first-order partial differential equations.) Repeated application gives:

II. \emph{If each form in one list commutes with each form in another list, then every form composed of the forms in the first list also commutes with every form composed of those in the other list.}

A form built from several forms by a finite number of operations of composition, multiplication by constant \NFolio{F12}{4}coefficients, and addition will be called a \emph{polynomial} in those forms. The theorems above then give:

III. \emph{If each form in one list commutes with each form in another list, then every polynomial in the forms in the first list also commutes with every polynomial in the forms in the other list.}

2. The form that results from \(A\) when the variables \(x_1, \ldots x_n\) and \(y_1, \ldots y_n\) are interchanged is called the \emph{conjugate form} of \(A\) (\emph{Jacobi}, this Journal, vol. 53, p. 265) and will always be denoted below by \(A'\). The conjugate form of \(aA\) is \(aA'\), and that of \(A+B\) is \(A'+B'\). The conjugate form of
\[AB = \sum \frac{\partial A}{\partial y_\varkappa} \frac{\partial B}{\partial x_\varkappa}\]
is
\[\sum \frac{\partial A'}{\partial x_\varkappa} \frac{\partial B'}{\partial y_\varkappa} = B'A'.\]

IV. \emph{If a form is composed of several forms, its conjugate is composed of their conjugates in reverse order.}

Hence if \(A\) commutes with \(B\), then \(A'\) also commutes with \(B'\). For if we take the conjugate forms on both sides of the equation \(AB = BA\), we get \(B'A' = A'B'\).

A form is called \emph{symmetric} if it equals its conjugate and \emph{alternating} if it equals the negative of its conjugate. Every form can be represented as the sum of a symmetric form and an alternating form, and in only one way. For if \(A = S+T\), where \(S\) is symmetric and \(T\) alternating, then \(A' = S-T\), and hence \(S = \frac{1}{2}(A+A')\), \(T = \frac{1}{2}(A-A')\).

The form \(A'A\) is symmetric by Theorem IV. The coefficient of \(x_\alpha y_\alpha\) in it is \(a_{1\alpha}^2+a_{2\alpha}^2+\cdots+a_{n\alpha}^2\). Thus if the coefficients of \(A\) are real, \(A'A\) can vanish identically only if \(A\) is zero. More generally, if the corresponding coefficients \(a_{\alpha\beta}\) and \(b_{\alpha\beta}\) of the forms \(A\) and \(B\) are complex conjugate quantities, then \(AB'\) can vanish only if \(A\) is zero. For the coefficient of \(x_\alpha y_\alpha\) in this form is \(a_{\alpha 1}b_{\alpha 1}+a_{\alpha 2}b_{\alpha 2}+\cdots+a_{\alpha n}b_{\alpha n}\).

3. The equation \(P = AB\) sums up symbolically the \(n^2\) equations
\[p_{\alpha\beta} = \sum\limits_{\varkappa} a_{\alpha\varkappa} b_{\varkappa\beta} \qquad (\alpha, \beta = 1, 2, \ldots n).\]
\NFolio{F12}{5}Thus the determinant of \(P\), which I will denote by \(|P|\), is the product of the determinants \(|A|\) and \(|B|\). Moreover, every minor of order \(m\) of \(|P|\) is a sum of products, each of one minor of order \(m\) of \(|A|\) and one minor of order \(m\) of \(|B|\). Repeated application of these theorems gives:

V. \emph{The determinant of a product of several forms is the product of the determinants of the factors; every minor of order \(m\) of the determinant of a product is a homogeneous linear function of the minors of order \(m\) of each individual factor.}

This has the following consequences:

VI. \emph{If the determinant of a product vanishes, the determinant of some factor must also vanish; if all the minors of order \(m\) vanish in one factor of a product, they vanish in the product as well.}

In particular, for \(m = 2\) and \(m = 1\) we get:

VII. \emph{If a factor of a product breaks up into two linear factors, so does the product; if a factor of a product vanishes, the product is also zero.}

But the converse of the latter does not hold. For example, if \(A\) does not contain the variables \(y_1, \ldots y_m\) and \(B\) does not contain the variables \(x_{m+1} \ldots x_n\), then \(AB = 0\).

The determinant of \(aA\) is \(a^n|A|\).

The determinant of the conjugate form \(A'\) is equal to that of \(A\). The full collection of minors of order \(m\) of \(|A'|\) is identical with that of \(|A|\).

\Head{\SecMark{F12-s2}{§ 2. Division}§ 2. Division.}
1. Given a form \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\), our problem is to find all forms \(X = \sum x_{\alpha\beta} x_\alpha y_\beta\) that satisfy the equation \(AX = 0\). This equation represents the system of \(n^2\) equations
\[a_{\alpha 1} x_{1\beta} + a_{\alpha 2} x_{2\beta} + \cdots + a_{\alpha n} x_{n\beta} = 0.\]

Thus if the determinant of the form \(A\) is nonzero, the quantities \(x_{\alpha\beta}\) must all be zero.

I. \emph{If \(AX = 0\) and the determinant of \(A\) is not zero, then \(X = 0\).}

\NFolio{F12}{6}Thus if the determinant of \(C\) is not zero, it follows from the equation \(AC = BC\) that \(A = B\).

For \(AX = 0\) to hold, the \(n\) lists of values
\[x_{1\beta}, \quad x_{2\beta}, \quad \ldots \quad x_{n\beta} \qquad (\beta = 1, 2, \ldots n)\]
must be solutions of the \(n\) linear equations\FA{q-F12-2-1}
\[a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n = 0 \qquad (\alpha = 1, 2 \ldots n).\tag{1.}\]
If the highest order of a nonvanishing minor in the determinant of \(A\) is \(m\), these equations have \(n - m\) independent solutions and no more. Thus the highest order of a nonvanishing minor in the determinant of \(X\) cannot exceed \(n - m\), and there are solutions \(X\) of the equation \(AX = 0\) in whose determinant this order is indeed \(n - m\). If
\[X = P = \sum p_{\alpha\beta} x_\alpha y_\beta\]
is such a solution, then among the lists of values
\[p_{1\varkappa}, \quad p_{2\varkappa}, \quad \ldots \quad p_{n\varkappa} \qquad (\varkappa = 1, 2, \ldots n)\]
there are \(n - m\) independent solutions of the linear equations \Go{en-q-F12-2-1}{(1.)} (and \(m\) solutions dependent on these). Hence every other solution can be formed as a linear combination of them. Thus if \(x_{1\beta},\penalty300  x_{2\beta},\penalty300  \ldots x_{n\beta}\) is any solution of equations \Go{en-q-F12-2-1}{(1.)}, then
\[x_{1\beta} = \sum\limits_{\varkappa} p_{1\varkappa} q_{\varkappa\beta}, \quad \ldots \quad x_{n\beta} = \sum\limits_{\varkappa} p_{n\varkappa} q_{\varkappa\beta},\]
and consequently \(X = PQ\).

Conversely, if \(X = P\) is any particular solution of the equation \(AX = 0\) and \(Q\) is an arbitrary form, then \(0 = (AP)Q = A(PQ)\), and so \(X = PQ\) is also a solution of that equation.

If the form \(PA = 0\), then its conjugate form \(A'P' = 0\) as well. Hence the solutions of the equation \(XA = 0\) are the conjugate forms of the solutions of the equation \(A'X = 0\). Thus if the highest order of a nonvanishing minor in the determinant of \(A\) is \(m\), then in no solution of the equation \(XA = 0\) does this order exceed \(n - m\). But there are solutions for which it is indeed \(n - m\). If \(P\) is such a solution and \(Q\) an arbitrary form, then \(X = QP\) is the most general solution of the equation \(XA = 0\).

2. If \(m = n - 1\), so that the determinant of \(A\) is zero but its first minors do not all vanish, then \NFolio{F12}{7}every solution of the equation \(AX = 0\) or \(XA = 0\) breaks up into two linear factors.

If \(b_{\alpha\beta}\) is the coefficient of \(a_{\beta\alpha}\) in the determinant of the form \(A\), then the form \(B = \sum b_{\alpha\beta} x_\alpha y_\beta\) is called the \emph{adjoint form} of \(A\). In the product \(AB\) the coefficient of \(x_\alpha y_\beta\) is \(a_{\alpha 1} b_{1\beta} + a_{\alpha 2} b_{2\beta} + \cdots + a_{\alpha n} b_{n\beta}\), and is therefore zero or \(|A|\) according as \(\alpha\) differs from \(\beta\) or not; the same holds for the product \(BA\). So if we set, as we will throughout what follows,
\[E = \sum x_\alpha y_\alpha,\]
then\FA{q-F12-2-2}
\[AB = BA = |A|E. \tag{2.}\]

If the determinant of \(A\) is zero but its first minors do not all vanish, then \(AB = BA = 0\), and \(B\) is not identically zero. Thus \(B\) breaks up into two linear factors, and if \(Q\) is an arbitrary form, then \(X = BQ\) (\(X = QB\)) is the most general solution of the equation \(AX = 0\) (\(XA = 0\)).

3. If the determinant of the form \(A\) vanishes, the equation\FA{q-F12-2-3}
\[AX = E \quad \text{or} \quad XA = E\tag{3.}\]
cannot be satisfied, because the determinant of \(E (= 1)\) must be the product of the determinants of \(A\) and \(X\).

But if the determinant of \(A\) does not vanish, it follows from \Go{en-q-F12-2-2}{(2.)} that \(X = B : |A|\) satisfies both equations. Nor can there be any other form that satisfies either of equations \Go{en-q-F12-2-3}{(3.)}. For if \(AX = E\) and \(AY = E\), then \(A(X - Y) = 0\) and hence \(X - Y = 0\) (I.). The adjoint form divided by the determinant, or the form uniquely defined by either of equations \Go{en-q-F12-2-3}{(3.)}, will be called the \emph{reciprocal form} of \(A\) and denoted by \(A^{-1}\). From the equations\FA{q-F12-2-4}
\[AA^{-1} = E, \quad A^{-1}A = E\tag{4.}\]
it follows that the equation \(XA^{-1} = E\) is satisfied by the form \(X = A\). The reciprocal form of the reciprocal form is therefore the original form again. Since \(E\) is symmetric, the conjugate form of \(AA^{-1} = E\) is \((A^{-1})'A' = E\). Hence \((A^{-1})' = (A')^{-1}\).

By equations \Go{en-q-F12-2-4}{(4.)}, the product of the determinants of \(A\) and \(A^{-1}\) equals the determinant of \(E\), and so equals one. The determinant of \(A^{-1}\) is therefore \(|A|^{-1}\).

\NFolio{F12}{8}It follows from the definition of composition that a form is unchanged whether it is composed with \(E\) or \(E\) is composed with it, so that
\[AE = EA = A.\tag{5.}\]

If the determinants of \(A\) and \(B\) are nonzero, then \((AB)(B^{-1}A^{-1}) = A(BB^{-1})A^{-1} = AEA^{-1} = AA^{-1} = E\), so \(X = B^{-1}A^{-1}\) satisfies the equation \((AB)X = E\) and is consequently the reciprocal form of \(AB\).

II. \emph{If a form of nonvanishing determinant is composed of several forms, its reciprocal form is composed of their reciprocal forms in reverse order.}

4. If the determinant of \(A\) is not zero, the equation \(AX = B\) always has the solution \(X = A^{-1}B\) and no other. But if that determinant is zero, the equation has a solution only under certain conditions, and then it has infinitely many, which we can get from any one of them by adding the solutions of the equation \(AX = 0\). These conditions can be summed up by saying that all solutions of the linear equations \(\frac{\partial A}{\partial y_1} = 0, \ldots \frac{\partial A}{\partial y_n} = 0\) must also satisfy the equations \(\frac{\partial B}{\partial y_1} = 0, \ldots \frac{\partial B}{\partial y_n} = 0\), or that the highest order of a nonvanishing minor in the system of elements
\[\begin{array}{cccccc} a_{11} & \ldots & a_{1n} & b_{11} & \ldots & b_{1n} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & b_{n1} & \ldots & b_{nn} \end{array}\]
must be the same as in the determinant of \(A\).

5. If \(A\) commutes with \(B\) and the determinant of \(B\) is not zero, then
\[AB^{-1} = (B^{-1}B)(AB^{-1}) = B^{-1}(BA)B^{-1} = B^{-1}(AB)B^{-1} = B^{-1}A,\]
so \(A\) also commutes with \(B^{-1}\). We will therefore write
\[AB^{-1} = B^{-1}A = \frac{A}{B}\]
and call this form the quotient of \(A\) by \(B\). But we will not use quotient notation for forms that do not commute.

Since the determinant of \(B^{-1}\) is \(|B|^{-1}\), the determinant of a quotient of two forms equals the quotient of their determinants. \NFolio{F12}{9}The conjugate form of \(\frac{A}{B}\) is \(\frac{A'}{B'}\). If the determinants of \(A\) and \(B\) are both nonzero, the reciprocal form of \(\frac{A}{B}\) is \(\frac{B}{A}\). If \(A\), \(B\), \(C\) are any three forms, with \(B\) and \(C\) of nonvanishing determinant, then
\[\begin{aligned} AB^{-1} &= ACC^{-1}B^{-1} = (AC)(BC)^{-1}, \\ B^{-1}A &= B^{-1}C^{-1}CA = (CB)^{-1}(CA). \end{aligned}\]
Thus if these forms commute in pairs, then
\[\frac{A}{B} = \frac{AC}{BC} = \frac{AC}{CB} = \frac{CA}{BC} = \frac{CA}{CB}.\]

\Head{\SecMark{F12-s3}{§ 3. Rational Functions}§ 3. Rational Functions.}
1. The form obtained by composing \(\alpha\) copies of \(A\) is denoted by \(A^{\alpha}\) and called the \(\alpha\)\textsuperscript{th} \emph{power} of \(A\). Repeated application of the associative law gives the formula (cf. \emph{Borchardt}, this Journal, vol. 30, p. 42)\FA{q-F12-3-1}
\[A^{\alpha}A^{\beta} = A^{\beta}A^{\alpha} = A^{\alpha+\beta}. \tag{1.}\]
If we set
\[A^0 = E,\]
it remains valid, by \Go{en-F12-s2}{§ 2}., formula \Go{en-q-F12-3-5}{(5.)}, when either or both exponents are zero. If the determinant of \(A\) is not zero, composing \(\alpha\) copies of \(A^{-1}\) gives a form denoted by \(A^{-\alpha}\). It is then easy to show that equation \Go{en-q-F12-3-1}{(1.)} remains valid for negative values of the exponents as well. Thus \(A^{-\alpha}\) is the reciprocal form of \(A^{\alpha}\). For positive and negative values of the exponent, \(E^{\alpha} = E\). If \(a\) is a constant, then \((aA)^{\alpha} = a^{\alpha}A^{\alpha}\).

If \(g(r) = a_0 + a_1 r + \cdots + a_m r^m\) is a polynomial in \(r\), then the form \(a_0 A^0 + a_1 A^1 + \cdots + a_m A^m\) is called a \emph{polynomial of degree \(m\)} in \(A\) and is denoted by \(g(A)\). By Theorem III of \Go{en-F12-s1}{§ 1}., every polynomial \(g(A)\) in \(A\) commutes with every other polynomial \(h(A)\). If the determinant of \(h(A)\) is nonzero, the quotient \(\frac{g(A)}{h(A)}\) is called a \emph{rational function} of \(A\) and is denoted by \(f(A)\) if \(\frac{g(r)}{h(r)} = f(r)\).

\NFolio{F12}{10}By Theorem IV of \Go{en-F12-s1}{§ 1}., the conjugate form of \(A^{\alpha}\) is \(A'^{\alpha}\), so the conjugate form of \(g(A) = \sum a_{\alpha}A^{\alpha}\) is \(g(A')\). Since the conjugate form of a quotient is the quotient of the conjugate forms, the conjugate form of a rational function \(f(A)\) is \(f(A')\). Every rational function of a symmetric form is again symmetric. For an alternating form, every even function is symmetric and every odd function alternating.

If \(A\) commutes with \(B\), then every polynomial \(g(A)\) also commutes with every polynomial \(G(B)\) (Theorem III of \Go{en-F12-s1}{§ 1}.). If, further, the determinants of the polynomials \(h(A)\) and \(H(B)\) are nonzero, then \((h(A))^{-1}\) also commutes with \((H(B))^{-1}\); consequently \(g(A)(h(A))^{-1}\) also commutes with \(G(B)(H(B))^{-1}\).

I. \emph{If two forms commute, every rational function of one also commutes with every rational function of the other.}

\emph{Any two rational functions of the same form commute with each other.}

By Theorem V of \Go{en-F12-s1}{§ 1}., the determinant of \(A^{\alpha}\) is \(|A|^{\alpha}\). Since the determinant of \(A^{-1}\) is \(|A|^{-1}\), this also holds for negative values of the exponent. The determinant of \(rE - A\) is a polynomial of degree \(n\) in \(r\) and will be called the \emph{characteristic determinant} or \emph{function} of \(A\) (\emph{Cauchy}, Mémoire sur l'intégration des équations linéaires \textup{[Memoir on the Integration of Linear Equations]}; Exerc. d'analyse et de phys. math., vol. I, p. 53). I set
\[\varphi(r) = |rE - A| = (r - r_1)(r - r_2) \ldots (r - r_n),\]
thus denoting by \(r_1\), \(r_2\), \(\ldots\) \(r_n\) the roots of the characteristic equation of \(A\), each counted as many times as its multiplicity indicates. If
\[g(r) = a_0 r^m + a_1 r^{m-1} + \cdots + a_m = a(s_1 - r) \ldots (s_m - r)\]
is a polynomial in \(r\), then obviously
\[g(A) = a_0 A^m + a_1 A^{m-1} + \cdots + a_m A^0 = a(s_1 E - A) \ldots (s_m E - A).\]

Since the determinant of a product is the product of the determinants of its factors, it follows that
\[\begin{gathered} |g(A)| = a^n |s_1 E - A| \ldots |s_m E - A| = a^n \varphi(s_1) \ldots \varphi(s_m) \\ = a(s_1 - r_1) \ldots (s_m - r_1) \ldots a(s_1 - r_n) \ldots (s_m - r_n) = g(r_1) \ldots g(r_n). \end{gathered}\]
Since, further, the determinant of a quotient \(f(A) = \frac{g(A)}{h(A)}\) is the quotient of the determinants, we have
\[|f(A)| = \frac{g(r_1) \ldots g(r_n)}{h(r_1) \ldots h(r_n)} = f(r_1) \ldots f(r_n).\]

\NFolio{F12}{11}II. \emph{If \(r_1\), \(r_2\), \(\ldots\) \(r_n\) are the roots of the characteristic equation of a form \(A\), then the determinant of a rational function \(f(A)\) of \(A\) is \(f(r_1)f(r_2) \ldots f(r_n)\).}

\emph{The determinant of a polynomial \(g(A)\) is the resultant of \(g(r)\) and the characteristic function of \(A\).}

If we apply the first theorem to the form \(rE - f(A)\), we find (cf. \emph{Borchardt}, this Journal, vol. 30, p. 41) that its determinant is \((r - f(r_1)) \ldots (r - f(r_n))\):

III. \emph{If \(r_1\), \(r_2\), \(\ldots\) \(r_n\) are the roots of the characteristic equation of \(A\), then \(f(r_1)\), \(f(r_2)\), \(\ldots\) \(f(r_n)\) are the roots of the characteristic equation of \(f(A)\).}

2. Several forms \(A\), \(B\), \(C\), \(\ldots\) are called \emph{independent} if the equation \(aA + bB + cC + \cdots = 0\) requires that the constants \(a\), \(b\), \(c\), \(\ldots\) all vanish. Since a form has \(n^2\) coefficients, there are exactly \(n^2\) independent forms. Hence the powers of a form cannot all be independent. Let \(A^0\), \(A^1\), \(\ldots\) \(A^{p-1}\) be independent, but let \(A^p\) be connected to them by a relation\FA{q-F12-3-2}
\[\psi(A) = a_0 A^0 + a_1 A^1 + \cdots + a_p A^p = 0,\tag{2.}\]
in which \(a_p\) is nonzero, while some or all of the remaining coefficients may vanish. Composing this (vanishing) form with \(A^{\nu}\) gives
\[a_0 A^{\nu} + a_1 A^{\nu+1} + \cdots + a_p A^{\nu+p} = 0.\]

Thus if we multiply the series
\[S = \frac{A^0}{r} + \frac{A^1}{r^2} + \frac{A^2}{r^3} + \cdots,\]
which converges for sufficiently large values of \(r\), by the polynomial of degree \(p\)
\[\psi(r) = a_0 + a_1 r + \cdots + a_p r^p,\]
the negative powers of \(r\) cancel, and we are left with a polynomial \(G(r)\) of degree \((p-1)\) (that is, a form whose coefficients are polynomials of degree \((p-1)\) in \(r\)).

The proper rational fraction \(\frac{G(r)}{\psi(r)}\) thus found for the recurrent series \(S\) is irreducible. For if it were equal to another fraction whose denominator \(\chi(r)\) was of degree \(q < p\), multiplying \NFolio{F12}{12}\(S\) by \(\chi(r)\) and comparing coefficients would show that there was already an equation relating \(A^0\), \(A^1\), \(\ldots\) \(A^q\), contrary to the hypothesis.

The series \(S\) is easy to sum. For
\[\begin{array}{lcrl} S\ A & = & & \frac{A}{r} + \frac{A^2}{r^2} + \cdots \\ SrE & = & A^0 + & \frac{A}{r} + \frac{A^2}{r^2} + \cdots,\end{array}\]
and hence (cf. \emph{Christoffel}, this Journal, vol. 68, p. 272)
\[S(rE - A) = A^0 = E, \quad S = (rE - A)^{-1},\]
so
\[\frac{A^0}{r} + \frac{A^1}{r^2} + \frac{A^2}{r^3} + \cdots = (rE - A)^{-1} = \frac{F(r)}{\varphi(r)}, \tag{3.}\]
where
\[(-1)^n F(r) = \begin{vmatrix} 0 & x_1 & \ldots & x_n \\ y_1 & a_{11} - r & \ldots & a_{1n} \\ \ldotp & \ldotp & \ldots & \ldotp \\ y_n & a_{n1} & \ldots & a_{nn} - r \end{vmatrix}, \quad (-1)^n \varphi(r) = \begin{vmatrix} a_{11} - r & \ldots & a_{1n} \\ \ldotp & \ldots & \ldotp \\ a_{n1} & \ldots & a_{nn} - r\end{vmatrix}.\]
The greatest common divisor of the numerator and denominator of \(S\) is the greatest common divisor of the first minors of \(\varphi(r)\). If this divisor is a polynomial of degree \(m\) in \(r\), the denominator \(\psi(r)\) of the reduced fraction is of degree \(n - m = p\). By the preceding arguments, the first \(p\) of the forms \(A^0\), \(A^1\), \(A^2\), \(\ldots\) are therefore independent, and all the subsequent ones depend on them.

If \(r = a\) is a root of multiplicity \(\alpha\) of the characteristic equation \(\varphi(r) = 0\) of \(A\), then the greatest common divisor of the first minors of \(\varphi(r)\) is either not divisible by \(r - a\) or is divisible only by a power lower than the \(\alpha\)\textsuperscript{th}. Thus \(\varphi(r)\) vanishes at the same values as \(\psi(r)\), only possibly to higher order at some of them, and at a value at which \(\psi(r)\) is not zero, \(\varphi(r)\) cannot vanish either.

If the determinant of \(A\) is not zero, the constant term of \(\psi(r)\) cannot vanish. Otherwise, by composing \(\psi(A)\) with \(A^{-1}\), we would get a polynomial in \(A\) of lower degree that was zero. In this case any \(n - m = p\) consecutive powers among all the positive and negative powers of \(A\) are independent, and all the others depend on them.

\NFolio{F12}{13}3. By formula \Go{en-q-F12-3-2}{(2.)}, every form \(A\) satisfies a certain equation, and its equation of lowest degree, \(\psi(A)=0\), has degree no greater than \(n\). If \(f(r)\) is a polynomial divisible by \(\psi(r)\), \(f(r)=\psi(r)\chi(r)\), then \(f(A)=\psi(A)\chi(A)=0\). Since the characteristic function \(\varphi(r)\) is divisible by \(\psi(r)\), it follows that \(\varphi(A)=0\) always holds. If \(f(r)\) and \(g(r)\) are any two polynomials in \(r\), and \(h(r)\) is their greatest common divisor, then two polynomials \(F(r)\) and \(G(r)\) can be chosen so that \(f(r)G(r)-g(r)F(r)=h(r)\). Hence \(f(A)G(A)-g(A)F(A)=h(A)\) as well. Thus if \(A\) satisfies the equations \(f(A)=0\) and \(g(A)=0\), it must also satisfy the equation \(h(A)=0\).

Thus if \(A\) satisfies the equation \(f(A)=0\), then \(f(r)\) must be divisible by \(\psi(r)\). For if \(\chi(r)\) were the greatest common divisor of \(f(r)\) and \(\psi(r)\), then \(\chi(A)=0\), whereas \(\psi(A)=0\) is the equation of lowest degree that \(A\) satisfies. If a rational function \(f(A)=\frac{g(A)}{h(A)}\) vanishes, then \(g(A)=0\) must hold, since the determinant of \((h(A))^{-1}\) is nonzero. Hence \(g(r)\) is divisible by \(\psi(r)\). Consequently, at a root of multiplicity \(\alpha\) of the equation \(\psi(r)=0\), \(f(r)\) must vanish along with its first \(\alpha-1\) derivatives.

Using the equation \(\psi(A)=0\) of degree \(p\), we can represent every polynomial in \(A\) as a polynomial of degree at most \((p-1)\). Now let \(f(A)=\frac{g(A)}{h(A)}\) be any rational function of \(A\). The determinant of \(h(A)\) is \(h(r_1)h(r_2)\ldots h(r_n)\). Since it is nonzero, \(h(r)\) has no divisor in common with \(\varphi(r)\) and hence none with \(\psi(r)\). We can therefore choose two polynomials \(F(r)\) and \(G(r)\) so that \(h(r)F(r)-\psi(r)G(r)=g(r)\). Hence \(h(A)F(A)-\psi(A)G(A)=g(A)\), or, since \(\psi(A)=0\), \(F(A)=\frac{g(A)}{h(A)}\). Every fractional rational function of \(A\) can thus also be represented as a polynomial in \(A\). Nevertheless, we will use rational functions, because in many cases the fractional form is more convenient.

Let \(B=h(A)\) be a rational function of \(A\). It is equal to a polynomial \(f(A)\). Since the rational function \(h(A)-f(A)\) vanishes, \(h(r)-f(r)=0\) as well at every root of the equation \(\psi(r)=0\), and at a root of multiplicity \(\alpha\) of this equation, the first \(\alpha-1\) derivatives of \(h(r)\) and \(f(r)\) also agree. If \(\psi(r)=(r-r_1)(r-r_2)\ldots(r-r_p)\), \NFolio{F12}{14}then \((f(r)-f(r_1))\ldots(f(r)-f(r_p))\) is divisible by \(\psi(r)\), so \((f(A)-f(r_1)E)\ldots(f(A)-f(r_p)E)=0\), or \((B-h(r_1)E)\ldots(B-h(r_p)E)=0\). Thus \(B\) also satisfies an equation of degree \(p\). Now if this form does not satisfy an equation of lower degree, \(A\) can also be represented as a rational function of \(B\). For \(f(A)\), \((f(A))^2\), \((f(A))^3\), \(\ldots\) can be represented as polynomials \(f_1(A),\penalty300  f_2(A),\penalty300  f_3(A),\penalty300  \ldots\) of degree at most \((p-1)\). If in the \(p\) equations \(B^0=A^0\), \(B^1=f_1(A)\), \(\ldots\) \(B^{p-1}=f_{p-1}(A)\) we regard the forms \(A^0\), \(A^1\), \(\ldots\) \(A^{p-1}\) as the unknowns, their determinant is nonzero. Otherwise there would be an equation with constant coefficients relating their right-hand sides, whereas \(B^0\), \(B^1\), \(\ldots\) \(B^{p-1}\) are assumed independent. Solving these linear equations therefore gives \(A=g(B)\), where \(g(r)\) is a polynomial.

From this equation and from \(B=f(A)\) it follows that \(g(f(A))=A\). Hence \(g(f(r))-r\) is divisible by \(\psi(r)\). If \(a\) and \(b\) are two distinct roots of the equation \(\psi(r)=0\), then \(f(a)\) and \(f(b)\) are distinct, since otherwise \(g(f(a))=a\) and \(g(f(b))=b\) would also be equal. If, further, \(r\) is a multiple root of that equation, then \(g'(f(r))f'(r)-1=0\) at that root, so \(f'(r)\) is nonzero. It can be shown that these conditions are also sufficient, so the following theorem holds:

IV. \emph{For it to be possible to choose a polynomial \(g(r)\) so that \(g(f(r))-r\) is divisible by \(\psi(r)\), where \(f(r)\) and \(\psi(r)\) are two given polynomials, it is necessary and sufficient that \(f(r)\) take distinct values at any two distinct roots of the equation \(\psi(r)=0\) and that \(f'(r)\) vanish at no multiple root of that equation.}

This immediately gives the theorem:

V. \emph{If \(\psi(A)=0\) is the equation of lowest degree that \(A\) satisfies and \(B=f(A)\) is a rational function of \(A\), then \(A\) in turn is a rational function of \(B\) if and only if \(f(r)\) takes distinct values at the distinct roots of the equation \(\psi(r)=0\) and \(f'(r)\) does not vanish at any of its multiple roots.}

Later (\Go{en-F12-s7}{§ 7}.) the theory of forms itself will yield a simple proof of this theorem. I will therefore not go further into the proof of the algebraic lemma above.

4. The theorems we have developed give a method for finding a form \(X\) that satisfies a given equation \(f(X)=0\). We will illustrate it with a couple of examples.

\NFolio{F12}{15}There are forms that are not zero but have a power that vanishes. If \(X^p\) is the lowest power of \(X\) that vanishes, then every higher power of \(X\) is also zero. If \(\psi(X)=0\) is the equation of lowest degree that \(X\) satisfies, then \(\psi(r)\) is a divisor of \(r^p\), hence a power of \(r\), and so is equal to \(r^p\); since the characteristic function \(\varphi(r)\) of \(X\) vanishes only at values for which \(\psi(r)=0\) also holds, we must have \(\varphi(r)=r^n\). Since, conversely, \(\varphi(X)=0\) always holds, we have the following theorem:

VI. \emph{For a power of a form to vanish, it is necessary and sufficient that its characteristic function be equal to \(r^n\).}

Since \(|X|^p=0\), we also have \(|X|=0\). If the first minors of \(|X|\) also all vanish, and if \(r^m\) is the greatest common divisor of the first minors of \(|rE-X|\), then \(p=n-m\). Thus the first minors of \(|X|\) are all zero or not all zero according as \(p<n\) or \(p=n\). If a power of \(X\) is zero and \(k>1\), then a power of the form \(X^k\) lower than the \(n\)\textsuperscript{th} is zero. The first minors of this form must therefore all vanish.

Setting \(r=-1\) in the equation \(\varphi(r)=r^n\) gives \(|X+E|=1\). If \(A\) is a form that commutes with \(X\) and \(s\) is an indeterminate number, then \((A+sE)^{-1}\) also commutes with \(X\). So if we set \((A+sE)^{-1}X=B\), then \(B^p=(A+sE)^{-p}X^p=0\), and consequently \(|B+E|=1\). But now \((A+sE)(B+E)=X+A+sE\), and hence
\[|X+A+sE|=|A+sE|.\]
Both sides of this equation are polynomials in \(s\). Setting \(s=0\) in them gives the theorem:

VII. \emph{If the form \(A\) commutes with the form \(X\), a power of which vanishes, then the determinant of \(A+X\) equals that of \(A\).}

As a second example I take up the problem of finding the forms that have only finitely many distinct powers. Among the forms \(X^0\), \(X^1\), \(\ldots\), let \(X^{\varkappa+\lambda}\) be the first to equal an earlier one, and specifically let \(X^{\varkappa+\lambda}=X^\varkappa\), or \(X^\varkappa(X^\lambda-E)=0\). If \(\psi(X)=0\) is the equation of lowest degree that \(X\) satisfies, then \(\psi(r)\) is a divisor of \(r^\varkappa(r^\lambda-1)\) and so vanishes only at \(r=0\) and at roots of unity, and at the latter only to first order. Hence the characteristic determinant \(\varphi(r)\) of \(X\) also vanishes only at \(r=0\) and at \NFolio{F12}{16}roots of unity; and if \(a\) is a root of unity at which \(\varphi(r)\) vanishes to order \(\alpha\), the first minors of \(\varphi(r)\) must all vanish to order \((\alpha-1)\) at \(r=a\). If we use the notion of elementary divisors (\Go{en-F12-s6}{§ 6}.), we arrive at the theorem:

VIII. \emph{For a form to have only finitely many distinct powers, it is necessary and sufficient that its characteristic determinant vanish only at zero and at roots of unity, and that those of its elementary divisors that vanish at the latter all be simple.}

5. If \(\varphi(r)\) is the characteristic function of the form \(A\) and
\[\frac{\varphi(r)-\varphi(s)}{r-s} = \varphi_0(r)s^{n-1}+\varphi_1(r)s^{n-2}+\cdots+\varphi_{n-1}(r),\]
then
\[\frac{\varphi(r)E-\varphi(A)}{rE-A} = \varphi_0(r)A^{n-1}+\varphi_1(r)A^{n-2}+\cdots+\varphi_{n-1}(r)E,\]
or, since \(\varphi(A)=0\),\FA{q-F12-3-4}
\[\frac{E}{rE-A} = \frac{\varphi_0(r)}{\varphi(r)}A^{n-1}+\frac{\varphi_1(r)}{\varphi(r)}A^{n-2}+\cdots+\frac{\varphi_{n-1}(r)}{\varphi(r)}E. \tag{4.}\]

Thus we find the expansion of \((rE-A)^{-1}\) in powers of \(r-a\), or in any functions of \(r\), by substituting the expansions of \(\frac{\varphi_0(r)}{\varphi(r)}, \ldots\) into this formula. It follows that:

IX. \emph{Whenever \((rE-A)^{-1}\) can be expanded in only one way in functions of \(r\), the coefficients are polynomials in \(A\).}

Formula\FA{q-F12-3-5}
\[\frac{\varphi(r)E}{rE-A} = \varphi_0(A)r^{n-1}+\varphi_1(A)r^{n-2}+\cdots+\varphi_{n-1}(A)\tag{5.}\]
gives the theorem:

X. \emph{The adjoint form of \(rE-A\) is a polynomial of degree \((n-1)\) in \(r\) whose coefficients are polynomials in \(A\).}

\Head{\SecMark{F12-s4}{§ 4. Differentiation}§ 4. Differentiation.}
If the coefficients of a form \(A=\sum a_{\alpha\beta}x_\alpha y_\beta\) are functions of a parameter \(r\), the differential (the derivative) of the form, \(dA=\sum(da_{\alpha\beta})x_\alpha y_\beta\), is again a bilinear form. Moreover,
\[d(AB)=d\sum\frac{\partial A}{\partial y_\varkappa}\frac{\partial B}{\partial x_\varkappa}=\sum\frac{\partial(dA)}{\partial y_\varkappa}\frac{\partial B}{\partial x_\varkappa}+\frac{\partial A}{\partial y_\varkappa}\frac{\partial(dB)}{\partial x_\varkappa},\]
\NFolio{F12}{17}or
\[d(AB)=(dA)B+A(dB). \tag{1.}\]
Hence
\[\begin{aligned} d(A^2) &= (dA)A+A(dA). \\ d(ABC) &= (dA)BC+A(dB)C+AB(dC). \\ d(A^\alpha) &= (dA)A^{\alpha-1}+A(dA)A^{\alpha-2}+A^2(dA)A^{\alpha-3}+\cdots+A^{\alpha-1}(dA). \end{aligned}\]
Further, since the coefficients of the form \(E\) are independent of \(r\),
\[d(A^0) = dE = 0,\]
and consequently
\[0=d(AA^{-1})=Ad(A^{-1})+(dA)A^{-1},\]
so
\[d(A^{-1}) = -A^{-1}(dA)A^{-1} \tag{2.}\]
(\emph{Weierstrass, B. M.}\Fn{I cite the Monatsberichte der Berliner Academie as \emph{B. M.}.} 1858, p. 214). For example, if the coefficients of \(A\) do not depend on \(r\), then\FA{q-F12-4-3}
\[\frac{d(rE-A)^{-1}}{dr}=-(rE-A)^{-1}E(rE-A)^{-1}=-(rE-A)^{-2}. \tag{3.}\]
Further, if the coefficients of \(A\) are functions of \(r\), then
\[d(A^{-\alpha}) = -A^{-\alpha}(dA^\alpha)A^{-\alpha},\]
or
\[-d(A^{-\alpha}) = A^{-\alpha}(dA)A^{-1}+A^{-(\alpha-1)}(dA)A^{-2}+\cdots+A^{-1}(dA)A^{-\alpha}.\]

\Head{\SecMark{F12-s5}{§ 5. Decomposable Forms}§ 5. Decomposable Forms.}
If the variables \(x_\alpha\), \(x_\beta\), \(\ldots\) do not occur in the form \(A\), they are absent from \(AB\) too, and consequently from \(ABCD=A(BCD)\). If the variables \(y_\varkappa\), \(y_\lambda\), \(\ldots\) do not occur in \(D\), they are absent from \(CD\) too, and consequently from \(ABCD\).

I. \emph{Absent from a product are the variables \(x\) that do not occur in the first factor and the variables \(y\) that do not occur in the last factor.}

If \(A\) commutes with \(B\), then in \(P=AB\) the variables \(x\) are absent, and in \(P=BA\) the variables \(y\) are absent, whenever they do not occur in \(A\).

II. \emph{In the product of two or more commuting forms, no variable absent from any one of the factors occurs.}

A form is called \emph{decomposable} if it is the sum of several forms, no two of which have a pair of variables in common. Thus if \(A_1+A_2+A_3+\cdots\) are the \emph{parts} of the decomposable form \(A\), and the pair \NFolio{F12}{18}of variables \(x_1\), \(y_1\) occurs in \(A_1\) (that is, these variables are not both absent from \(A_1\)), then neither \(x_1\) nor \(y_1\) occurs in any of the forms \(A_2\), \(A_3\), \(\ldots\). The determinant of a decomposable form is the product of the determinants of the individual parts. The characteristic function of a decomposable form is the product of the characteristic functions of the individual parts. If \(A\) is decomposable into the parts \(A_1+A_2+\cdots\) and \(B\) into \(B_1+B_2+\cdots\), and if \(B_1\) contains the same pairs of variables as \(A_1\), \(B_2\) the same as \(A_2\), and so on, then \(B\) is said to be decomposable in the same way as \(A\). It is not necessary, though, for \(B_\varrho\) actually to contain every pair of variables that occurs in \(A_\varrho\).

The form \(E\) is decomposable in any way we please. If \(A\) is decomposable, its conjugate form \(A'\) is decomposable in the same way. If \(A\) and \(B\) are decomposable in the same way, so is \(A+B\). Let \(A=\sum A_\varrho\) and \(B=\sum B_\varrho\), with the corresponding parts (those containing the same pairs of variables) denoted by the same index. Then if \(\varrho\) and \(\sigma\) are distinct, \(A_\varrho B_\sigma=0\), because the pairs of variables that occur in \(A_\varrho\) are all absent from \(B_\sigma\). Hence \(AB=\sum A_\varrho B_\varrho\). Since the product \(A_\varrho B_\varrho\) contains only pairs of variables that occur in \(A_\varrho\) and \(B_\varrho\), it follows that:

III. \emph{If several forms are decomposable in the same way, their product is decomposable in that same way.}

Thus if a form is decomposable, every power of it is decomposable in the same way. If the determinant of the form is nonzero, this theorem also holds for negative powers. For since the determinant of the decomposable form \(A=\sum A_\varrho\) is the product of the determinants of the individual parts, the determinant of \(A_\varrho\) is also nonzero under our hypothesis. If the form \(E\) is decomposed into \(\sum E_\varrho\) in the same way as \(A\), there is consequently a form \(B_\varrho\) that satisfies the equation \(A_\varrho B_\varrho=E_\varrho\) and contains the same pairs of variables as \(A_\varrho\) and \(E_\varrho\). Thus if \(\varrho\) and \(\sigma\) are distinct, \(A_\varrho B_\sigma=0\), and hence
\[\sum A_\varrho\sum B_\varrho=\sum A_\varrho B_\varrho=\sum E_\varrho=E.\]
Thus the form \(\sum B_\varrho=A^{-1}\) is decomposable in the same way as \(A\).

If two forms \(A=\sum A_\varrho\) and \(B=\sum B_\varrho\) decomposable in the same way commute, then \(\sum A_\varrho B_\varrho=\sum B_\varrho A_\varrho\), so \(A_\varrho B_\varrho=B_\varrho A_\varrho\). Since, further, \(A_\varrho B_\sigma=B_\sigma A_\varrho=0\), every part of \(A\) commutes with \NFolio{F12}{19}every part of \(B\). If, further, the determinant of \(B\) is nonzero, then \(A\) also commutes with \(B^{-1}=\sum B_\varrho^{-1}\), where \(B_\varrho^{-1}\) is understood to mean the form \(Y_\varrho\) that satisfies the equation \(B_\varrho Y_\varrho=E_\varrho\) (not \(E\)). Thus \(\frac{A}{B}=\sum\frac{A_\varrho}{B_\varrho}\), where the symbol \(\frac{A_\varrho}{B_\varrho}\) denotes the form \(X_\varrho\) that satisfies the equation \(A_\varrho=B_\varrho X_\varrho\). Since \(A^\alpha=\sum\limits_{\varrho}A_\varrho^\alpha\), we also have \(\sum\limits_{\alpha}a_\alpha A^\alpha=\sum\limits_{\varrho}(\sum\limits_{\alpha}a_\alpha A_\varrho^\alpha)\), so if \(g(r)\) is a polynomial, \(g(A)=\sum g(A_\varrho)\). If \(h(A)\) is another polynomial of nonvanishing determinant, then \(h(A)=\sum h(A_\varrho)\) as well, and hence\FA{q-F12-5-1}
\[f(A)=\frac{g(A)}{h(A)}=\sum\frac{g(A_\varrho)}{h(A_\varrho)}=\sum f(A_\varrho). \tag{1.}\]
Thus if a form is decomposable, every rational function of it is decomposable in the same way.

\Head{\SecMark{F12-s6}{§ 6. Equivalence}§ 6. Equivalence.}
A form \(B\) is called \emph{equivalent} to a form \(A\) if two forms \(P\) and \(Q\) of nonvanishing determinant can be found that satisfy the equation
\[PAQ = B\]
and that may also be subject to a further restriction. This restriction must, however, be such that \(A\) is equivalent to \(B\) if \(B\) is equivalent to \(A\), and that two forms equivalent to a third are also equivalent to each other. (Oral communication from Mr. \emph{Kronecker}.) The forms \(P\) and \(Q\) are called the \emph{substitutions} that take \(A\) into \(B\). All forms equivalent to a given one make up a \emph{class} of forms.

For example, the restriction may be that \(P\) is to be equal to \(Q\) or \(Q'\) or \(Q^{-1}\)\Fn{If \(P=Q'\), the two substitutions are called \emph{cogredient}; if \(P=Q^{-1}\), they are called \emph{contragredient}.}, or that \(P\) and \(Q\) are not to contain a parameter that occurs in \(A\) and \(B\). Once the notion of equivalence has been fixed in this way, a form is called \emph{elementary} or \emph{irreducible} if it is neither decomposable itself nor equivalent to a decomposable form, and \emph{reducible} otherwise\Fn{It is easy to see that a finite number of algebraic operations suffice to decide whether a form given numerically is irreducible or not. Without this proof the general definitions above would be vague.} (\emph{Kronecker, B. M.} 1874, p. 441). It follows from \NFolio{F12}{20}this definition that every form is equivalent to one that can be decomposed entirely into elementary forms; or, if a form of this kind is called a \emph{reduced} form, that there are reduced forms in every class. I will now briefly set out the results that Mr. \emph{Weierstrass} and Mr. \emph{Kronecker} obtained for some particularly important kinds of equivalence (\emph{B. M.} 1868 and 1874).

1) If \(r\) is a varying parameter that does not occur in the forms \(A\) and \(B\), the collection of forms \(rA-B\) is called a \emph{pencil of forms.} Two pencils \(rA-B\) and \(rC-D\) are called equivalent if two substitutions \(P\), \(Q\) independent of \(r\) (of nonvanishing determinant) can be found that satisfy
\[P(rA-B)Q = rC-D,\]
or, equivalently, satisfy both equations
\[PAQ = C, \quad PBQ = D.\]
If there are four forms \(K\), \(L\), \(M\), \(N\), independent of \(r\) and of nonvanishing determinant, that satisfy the equation
\[K(rA-B)L = M(rC-D)N,\]
then the pencil \(rA-B\) is equivalent to the pencil \(rC-D\) and is carried into it by the substitutions
\[P = M^{-1}K, \quad Q = LN^{-1}.\]

For two pencils of forms to be equivalent, their determinants must have the same elementary divisors. This condition is also sufficient if those determinants do not vanish identically. But if the highest order of a nonvanishing minor in the determinant of \(rA-B\) is \(m\), we must find \(n-m\) independent solutions of each of the equations \((rA-B)X = 0\) and \(Y(rA-B) = 0\), whose coefficients are polynomials in \(r\) of the lowest possible degrees. If these degrees as well as the elementary divisors agree for two pencils of forms, then the pencils are equivalent.

For a pencil of forms to be irreducible, it is necessary and sufficient that there be no value of \(r\) at which the first minors of its determinant all vanish, and that its determinant vanish either identically or at only a single value of \(r\).

If two pencils of forms \(rA-B\) and \(rC-D\) are equivalent, and if the forms \(A\), \(B\), \(C\), \(D\) are either all symmetric or \NFolio{F12}{21}all alternating, or if \(A\) and \(C\) are symmetric and \(B\) and \(D\) alternating, or if \(A\) and \(B\), and likewise \(C\) and \(D\), are conjugate forms, then the two pencils can be transformed into one another by \emph{cogredient} substitutions.

2) Two forms \(A\) and \(B\) are called \emph{similar} if they can be transformed into one another by \emph{contragredient} substitutions, that is, if a substitution \(P\) can be found such that
\[P^{-1}AP = B.\]
For example, \(CD\) and \(DC\) are similar forms if the determinant of \(C\) or of \(D\) is nonzero, since
\[C^{-1}(CD)C = DC.\]
Since
\[P^{-1}EP = E,\]
we also have
\[P^{-1}(rE-A)P = rE-B.\]
Thus for \(A\) and \(B\) to be similar, it is necessary and sufficient that the pencils of forms \(rE-A\) and \(rE-B\) be equivalent, or that the elementary divisors of the characteristic functions of \(A\) and \(B\) agree. Hence, for example, two conjugate forms \(A\) and \(A'\) are always similar to one another.

The elementary divisors of the characteristic function of a decomposable form are the elementary divisors of the characteristic functions of its individual parts taken together.

For a form with contragredient variables to be irreducible, it is necessary and sufficient that its characteristic determinant vanish at only one value and that its first minors not all vanish at that value.

If two symmetric or alternating forms are similar, they can be transformed into one another by orthogonal substitutions.

It is possible to construct a form \(A\) whose characteristic function has arbitrarily prescribed elementary divisors, \(\varphi(r) = (r-a)^{\alpha}(r-b)^{\beta}\ldots\), where \(a\), \(b\), \(\ldots\) are finite numbers that need not be distinct, and \(\alpha+\beta+\cdots = n\). For example, such a form is
\[\begin{gathered} a(x_1y_1+\cdots+x_{\alpha}y_{\alpha})+(x_1y_2+x_2y_3+\cdots+x_{\alpha-1}y_{\alpha}) \\ +b(x_{\alpha+1}y_{\alpha+1}+\cdots+x_{\alpha+\beta}y_{\alpha+\beta})+(x_{\alpha+1}y_{\alpha+2}+\cdots+x_{\alpha+\beta-1}y_{\alpha+\beta})+\cdots. \end{gathered}\]

\NFolio{F12}{22}3) Two forms \(A\) and \(B\) are called \emph{congruent} if they can be transformed into one another by \emph{cogredient} substitutions, that is, if a substitution \(P\) can be found such that
\[P'AP = B\]
\Fn{If, as in the theory of algebraic equations, we restrict ourselves to substitutions that are permutations, or more generally to orthogonal substitutions, congruence coincides with similarity.}. Taking the conjugate forms on both sides of this equation gives
\[P'A'P = B'.\]
Hence we also have
\[P'(rA-A')P = rB-B'.\]
Conversely, if the pencils of forms \(rA-A'\) and \(rB-B'\) are equivalent, the forms \(A\) and \(B\) are congruent. A form \(A\) with cogredient variables is irreducible if and only if the determinant of \(rA-A'\) is zero 1) identically, or 2) only for \(r = 1\), or 3) only for \(r = -1\), or 4) only for two reciprocal values other than \(\pm 1\), and in all these cases there is no value of \(r\) at which its first minors all vanish; or if that determinant is zero 5) only for \(r = 1\), to order \(4\varkappa\), while the greatest common divisor of its first minors is \((r-1)^{2\varkappa}\), or 6) only for \(r = -1\), to order \(4\varkappa+2\), while the greatest common divisor of its first minors is \((r+1)^{2\varkappa+1}\), and in both these cases there is no value of \(r\) at which its second minors all vanish (\emph{B. M.} 1874, p. 440). Here we should note that the number of variables is always odd in cases 1) and 2), but even in cases 3) and 4). This is connected with a theorem that will be important in what follows (\emph{B. M.} 1874, p. 441):

I. \emph{In the determinant of the pencil \(uA+vA'\), elementary divisors of the form \((u+v)^{2\varkappa+1}\) or \((u-v)^{2\varkappa}\) always occur in pairs.}

It is possible to construct a pencil \(rA-A'\) with conjugate basic forms whose determinant has prescribed elementary divisors, provided that they come in pairs of the same degree that vanish at reciprocal values, except for those that vanish to odd order at \(r = 1\) or to even order at \(r = -1\).

\NFolio{F12}{23}\Head{\SecMark{F12-s7}{§ 7. Similarity}§ 7. Similarity.}
Repeated application of the identities
\[P^{-1}(AB)P = (P^{-1}AP)(P^{-1}BP), \quad P^{-1}(aA+bB)P = aP^{-1}AP+bP^{-1}BP\]
leads to the theorem:

I. \emph{To transform a polynomial in several forms by contragredient substitutions, we can transform each form separately and then form the polynomial.}

If \(A\) and \(B\) are commuting forms, then
\[(P^{-1}AP)(P^{-1}BP) = P^{-1}(AB)P = P^{-1}(BA)P = (P^{-1}BP)(P^{-1}AP).\]

II. \emph{If two commuting forms are transformed by the same contragredient substitutions, the two resulting forms again commute.}

If \(g(A)\) is a polynomial in \(A\), then by Theorem I,
\[P^{-1}g(A)P = g(P^{-1}AP).\]
If \(h(A)\) is a polynomial in \(A\) with nonvanishing determinant, and \(f(A) = \frac{g(A)}{h(A)}\), then (\Go{en-F12-s2}{§ 2}, II.)
\[\begin{aligned} P^{-1}f(A)P &= (P^{-1}g(A)P)(P^{-1}(h(A))^{-1}P) = (P^{-1}g(A)P)(P^{-1}h(A)P)^{-1} \\ &= g(P^{-1}AP)(h(P^{-1}AP))^{-1} = f(P^{-1}AP), \end{aligned}\]
so
\[P^{-1}f(A)P = f(P^{-1}AP). \tag{1.}\]

If \(\psi(A) = 0\) is an equation that \(A\) satisfies, and if \(B = P^{-1}AP\) is a form similar to \(A\), then
\[\psi(B) = P^{-1}\psi(A)P = 0.\]
Since, conversely, \(\psi(B) = 0\) also implies \(\psi(A) = 0\), all forms in the same class satisfy the same equations and, in particular, the same equation of lowest degree. If \(\psi(r)\) is the quotient of the characteristic determinant \(\varphi(r)\) of the form \(A\) by the greatest common divisor of its first minors, then \(\psi(A) = 0\) is the equation of lowest degree that \(A\) satisfies. If \(A\) is an elementary form, then by \Go{en-F12-s6}{§ 6}, \Go{en-F12-s2}{2},
\[\varphi(r) = |rE-A| = (r-a)^n,\]
and the first minors of \(\varphi(r)\) do not all vanish \NFolio{F12}{24}at \(r = a\). Thus \(\psi(r) = \varphi(r)\), and
\[(A - aE)^n = 0\]
is the equation of lowest degree that \(A\) satisfies.

III. \emph{For a form with contragredient variables to be irreducible, it is necessary and sufficient that the left-hand side of the equation of lowest degree that it satisfies be the \(n\)\textsuperscript{th} power of a linear function.}

Thus if \(k > 1\), by \Go{en-F12-s3}{§ 3}, VI. the first minors of the determinant of the form \((A - aE)^k\) vanish, so this form is not elementary.

If \(n = 1\), every form \(A\), and hence every rational function \(f(A)\), is an elementary form. Now let \(n > 1\) and let \(f(A)\) be a rational function of the irreducible form \(A\), so that \(f(r)\) is a rational function of \(r\) whose denominator does not vanish at \(r = a\) (\Go{en-F12-s3}{§ 3}.). Then (\Go{en-F12-s3}{§ 3}, II.) the characteristic function of the form \(f(A)\) is
\[|rE - f(A)| = (r - f(a))^n.\]
Let also
\[f(r) - f(a) = (r - a)^k g(r),\]
where the rational function \(g(r)\) is neither zero nor infinite at \(r = a\). The number \(k\) is greater than one or equal to one according as \(f'(a)\) vanishes or not. Then
\[f(A) - f(a)E = (A - aE)^k g(A),\]
where the determinant of \(g(A)\) is \((g(a))^n\) and is therefore nonzero. Hence (\Go{en-F12-s1}{§ 1}, V.) the highest order of a nonvanishing minor in the determinant of the form \(f(A) - f(a)E\) is the same as in the determinant of \((A - aE)^k\). Consequently the first minors in the characteristic function of \(f(A)\) do or do not all vanish at \(r = f(a)\) according as \(k > 1\) or \(k = 1\). Thus in the first case \(f(A)\) is reducible, and in the other it is irreducible.

IV. \emph{For a rational function \(f(A)\) of an elementary form \(A\) to be irreducible, it is necessary and sufficient that either \(n = 1\), or that, if \(n > 1\), \(f'(r)\) not vanish at the root of the characteristic equation of \(A\).}

If now \(A\) is an arbitrary form, it is similar to a reduced form, or in other words a substitution \(P\) can be found such that
\[P^{-1}AP = \sum A_\varrho,\]
\NFolio{F12}{25}where \(A_1\), \(A_2\), \(\ldots\) are elementary forms, no two of which have a pair of variables in common. If \(f(A)\) is a rational function of \(A\), then by \Go{en-F12-s5}{§ 5}, \Go{en-q-F12-5-1}{(1.)} we have
\[P^{-1}f(A)P = f(P^{-1}AP) = f(\sum A_\varrho) = \sum f(A_\varrho).\]

The forms \(f(A_1)\), \(f(A_2)\), \(\ldots\) are elementary if and only if \(f'(r)\) vanishes at no value at which a multiple elementary divisor of the characteristic function \(\varphi(r)\) of \(A\) vanishes. In this case, then, \(\sum f(A_\varrho)\) is a reduced form of \(f(A)\). The relation between the elementary forms into which the reduced form of a given form can be decomposed and the elementary divisors into which its characteristic function breaks up gives the theorem:

V. \emph{If \((r - a)^\alpha\), \((r - b)^\beta\), \(\ldots\) are the elementary divisors of the characteristic function of \(A\), if \(f(A)\) is a rational function of \(A\), and if \(f'(r)\) is nonzero at every value at which a multiple elementary divisor vanishes, then \((r - f(a))^\alpha\), \((r - f(b))^\beta\), \(\ldots\) are the elementary divisors of the characteristic function of \(f(A)\).}

In particular, if the determinant of \(A\) is not zero, then \((r - a^k)^\alpha\), \((r - b^k)^\beta\), \(\ldots\) are the elementary divisors of the characteristic function of \(A^k\), and
\[\left(r - \frac{1}{a}\right)^\alpha, \quad \left(r - \frac{1}{b}\right)^\beta, \quad \ldots\]
are those of the characteristic function of \(A^{-1}\). The latter also follows because, by the equation
\[rE - A = -A(E - rA^{-1}),\]
the pencils of forms \(rE - A\) and \(E - rA^{-1}\) are equivalent.

Let \(a\) be a root of the characteristic equation \(\varphi(r) = 0\) of the form \(A\), let the highest order of a nonvanishing minor in the determinant of \(aE - A\) be \(n - k\), and let \(l_\varkappa (\varkappa = 0,\penalty300  1,\penalty300  \ldots k - 1)\) be the exponent of the highest power of \(r - a\) that divides all the minors of order \((n - \varkappa)\) of \(\varphi(r)\). Then (\emph{Weierstrass, B. M.} 1868, pp. 311 and 330)
\[l > l_1 > l_2 > \cdots > l_{k-1} > 0,\]
and
\[(r - a)^{l - l_1}(r - a)^{l_1 - l_2} \ldots (r - a)^{l_{k-1}}\]
are the elementary divisors of \(\varphi(r)\) that vanish at \(r = a\). Further,
\[l - l_1 \geq l_1 - l_2 \geq \cdots \geq l_{k-1}.\]
\NFolio{F12}{26}Thus if \((r - a)^\alpha\), \((r - a)^{\alpha_1}\), \(\ldots\) are the elementary divisors of \(\varphi(r)\) that vanish at \(r = a\), in any order, and if \(\alpha\) is the greatest of the numbers \(\alpha\), \(\alpha_1\), \(\ldots\), then \(\alpha = l - l_1\). Let \(b\) be a root of the equation \(\varphi(r) = 0\) distinct from \(a\), and let \((r - b)^\beta\) be the elementary divisor of highest degree that vanishes at \(r = b\), and so on. Then \(\psi(r) = (r - a)^\alpha (r - b)^\beta \ldots\) is the quotient of the determinant \(\varphi(r)\) by the greatest common divisor of its first minors, and consequently \(\psi(A) = 0\) is the equation of lowest degree that \(A\) satisfies.

VI. \emph{If for each of the distinct roots of the characteristic equation of a form \(A\) we find the elementary divisor of highest degree that vanishes at that root, and denote the product of these elementary divisors by \(\psi(r)\), then \(\psi(A) = 0\) is the equation of lowest degree that \(A\) satisfies.}

This gives, in passing:

VII. \emph{If \(f(A) = 0\) is an equation that \(A\) satisfies, and \(f(r) = 0\) is an equation with no multiple roots, then the characteristic function of \(A\) has only simple elementary divisors.}

For since \(f(r)\) is divisible by \(\psi(r)\), the equation \(\psi(r) = 0\) cannot have any multiple roots either. Thus the numbers \(\alpha\), \(\beta\), \(\ldots\) are all one, and so the exponents of all the elementary divisors of \(\varphi(r)\) are one. For example, let \(R\) be an orthogonal form (\Go{en-F12-s12}{§ 12}.), so \(RR' = E\). If \(R\) is also symmetric, then \(R' = R\) and hence \(R^2 = E\). Thus the elementary divisors of \(R\) are all simple and vanish at \(r = \pm 1\). If, on the other hand, \(R\) is also alternating, then \(R' = -R\) and hence \(R^2 = -E\). Thus the elementary divisors of \(R\) are all simple and vanish at \(r = \pm i\). Since
\[|rE - R| = |rE - R'| = |rE + R| = (-1)^n |-rE - R|,\]
as many elementary divisors vanish at \(r = i\) as at \(r = -i\).

VIII. \emph{If a form is both orthogonal and symmetric, the elementary divisors of its characteristic function are all simple and vanish at the values \(1\) and \(-1\).}

IX. \emph{If a form is both orthogonal and alternating, the elementary divisors of its characteristic function are all simple, half vanishing at \(i\) and half at \(-i\).}

Let \(\psi(A) = 0\) be the equation of lowest degree that a form \(A\) satisfies, and let \(f(A)\) be a rational function of \(A\). Then by Theorems V and VI, the equation of lowest degree that \(f(A)\) satisfies \NFolio{F12}{27}is not of lower degree than \(\psi(A)\) if and only if, at a value at which a multiple elementary divisor of \(\varphi(r)\) vanishes, that is, at a multiple root of the equation \(\psi(r) = 0\), the derivative \(f'(r)\) is nonzero, and if \(f(r)\) does not take equal values at two distinct roots of the equation \(\varphi(r) = 0\) (or \(\psi(r) = 0\)). This proves Theorem V, already stated in \Go{en-F12-s3}{§ 3}.

The conditions under which two forms \(A\) and \(B\) are similar, and thus under which the equation \(P^{-1}AP = B\) is possible, were set out in \Go{en-F12-s6}{§ 6}, \Go{en-F12-s2}{2}. I add a few remarks on when the equation \(AP = PB\) is possible if the determinant of \(P\) vanishes. As is well known, for two bilinear forms to be transformable into one another by two substitutions subject to no restriction beyond having nonvanishing determinants, it is necessary and sufficient that the highest order of a nonvanishing minor be the same in the determinants of both forms. Thus if \(m\) is this order in the determinant of \(P\), and we set
\[E_1 = \sum x_\mu y_\mu, \quad E_2 = \sum x_\nu y_\nu \qquad (\mu = 1, \ldots m; \; \nu = m + 1, \ldots n),\]
then substitutions \(U\), \(V\) of nonvanishing determinant can be found such that
\[UPV = E_1.\]
Now the equation \(AP = PB\) gives the equation
\[(UAU^{-1})(UPV) = (UPV)(V^{-1}BV),\]
or, if we set
\[UAU^{-1} = A_0, \quad V^{-1}BV = B_0,\]
\[A_0 E_1 = E_1 B_0.\]
Since \(E_1 E_2 = E_2 E_1 = 0\) and \(E_1^2 = E_1\), we get
\[E_1 A_0 E_1 = E_1 B_0 E_1, \quad E_2 A_0 E_1 = 0, \quad E_1 B_0 E_2 = 0,\]
or, if we set
\[E_\varrho A_0 E_\sigma = A_{\varrho\sigma}, \quad E_\varrho B_0 E_\sigma = B_{\varrho\sigma},\]
\[A_{11} = B_{11}, \quad A_{21} = 0, \quad B_{12} = 0.\]

Clearly \(A_{11}\) means the part of \(A_0\) that contains only the variables \(x_\mu\), \(y_\mu\) \((\mu = 1, \ldots m)\), and \(A_{12}\) the part that contains only \(x_\mu\), \(y_\nu\) \((\nu = m + 1, \ldots n)\), \NFolio{F12}{28}and so on. Now a determinant in which all the elements common to \(m\) columns and \(n-m\) rows vanish breaks up into the product of a determinant of the \(m^{\mathrm{th}}\) order and one of the \((n-m)^{\mathrm{th}}\) order. Since \(A_{21}=0\), we therefore have
\[|rE-A_0| = |rE_1-A_{11}||rE_2-A_{22}|,\]
and so, because \(A\) and \(A_0\) are similar, we also have
\[\begin{aligned} |rE-A| &= |rE_1-A_{11}||rE_2-A_{22}|, \\ |rE-B| &= |rE_1-B_{11}||rE_2-B_{22}|. \end{aligned}\]
Since \(A_{11}=B_{11}\), the characteristic functions of the forms \(A\) and \(B\) consequently have a common divisor of the \(m^{\mathrm{th}}\) degree.

X. \emph{If \(AP=PB\), the highest order of a nonvanishing minor in the determinant of \(P\) cannot exceed the degree of the greatest common divisor of the characteristic functions of \(A\) and \(B\).}

XI. \emph{If the characteristic functions of \(A\) and \(B\) are relatively prime, and if \(AP=PB\), then \(P\) is zero.}

I will not go further here into finding the substitutions that transform a form with contragredient variables into itself or, what comes to the same thing, finding the forms that commute with a given form. Of the results I have obtained on this question, I give only the following:

XII. \emph{If the forms \(A\) and \(B\) commute, the roots of their characteristic equations can be associated with one another so that each root of the characteristic equation of \(AB\) is the product of two corresponding roots of those equations.}

XIII. \emph{If the first minors of the characteristic determinant of a form have no divisor in common, the polynomials in that form are the only forms that commute with it.}

XIV. \emph{If \(\psi(A)=0\) is the equation of lowest degree that \(A\) satisfies, if the roots \(r_1, \ldots r_p\) of the equation \(\psi(r)=0\) are all distinct, if \(\frac{\psi(r)}{r-r_\lambda}=\psi_\lambda(r)\), and if \(C_\lambda\) \((\lambda=1, \ldots p)\) are arbitrary forms, then the expression}
\[\sum\psi_\lambda(A)C_\lambda\psi_\lambda(A)\]
\emph{represents all forms that commute with \(A\).}

\NFolio{F12}{29}XV. \emph{If in the characteristic determinant of a form the greatest common divisor of the minors of order \((n-\varkappa)\) is of degree \(n_\varkappa\), then}
\[n+2(n_1+n_2+\cdots)\]
\emph{is the number of linearly independent forms that commute with the form.}

For the form \(E\), for example, \(n_\varkappa=n-\varkappa\), so the number above is equal to
\[n+2((n-1)+(n-2)+\cdots+1) = n^2.\]

\Head{\SecMark{F12-s8}{§ 8. Transformation of bilinear forms into themselves}§ 8. Transformation of bilinear forms into themselves.}
Let \(A\) be an arbitrary form, and let \(P\), \(Q\) be two substitutions that transform \(A\) into itself, that is, two forms with nonzero determinant satisfying the equation\FA{q-F12-8-1}
\[PAQ = A.\tag{1.}\]
If \(P_1\) and \(Q_1\) also transform the form \(A\) into itself, then
\[(P_1P)A(QQ_1)=P_1(PAQ)Q_1=P_1AQ_1=A,\]
and so \(P_1P\), \(QQ_1\) are also two substitutions of the same kind. Thus \(P^\nu\), \(Q^\nu\) also transform the form \(A\) into itself, even when \(\nu\) is negative, since
\[P^{-1}AQ^{-1}=P^{-1}(PAQ)Q^{-1}=A.\]
From the equation \(P^\nu AQ^\nu=A\) it follows that
\[P^\nu A=AQ^{-\nu},\quad (\sum a_\nu P^\nu)A=A(\sum a_\nu Q^{-\nu}),\]
so if \(g(r)\) is a polynomial in \(r\), we have
\[g(P)A = Ag(Q^{-1}).\]
If \(h(r)\) is another polynomial, then likewise
\[h(P)A = Ah(Q^{-1}).\]
From these two equations we get
\[\begin{aligned} h(P)g(P)A &= h(P)Ag(Q^{-1}), \\ g(P)h(P)A &= g(P)Ah(Q^{-1}); \end{aligned}\]
hence, since \(g(P)\) commutes with \(h(P)\),
\[g(P)Ah(Q^{-1}) = h(P)Ag(Q^{-1}),\]
and so, if the determinants of \(h(P)\) and \(h(Q^{-1})\) are nonzero,
\[(h(P))^{-1}g(P)A = Ag(Q^{-1})(h(Q^{-1}))^{-1},\]
\NFolio{F12}{30}or, if we put \(\frac{g(r)}{h(r)}=f(r)\),
\[f(P)A=Af(Q^{-1}),\quad f(P)A(f(Q^{-1}))^{-1}=A.\]

If, then, the determinants of \(f(P)\) and \(f(Q^{-1})\) are nonzero, this equation gives the theorem:

I. \emph{If the form \(A\) is carried into itself by the substitutions \(P\), \(Q\), then it is also transformed into itself by the substitutions \(f(P)\), \((f(Q^{-1}))^{-1}\).}

Thus if \(g(P^{-1})\) is any rational function of \(P\), then
\[f(P)A=Af(Q^{-1}),\quad Ag(Q)=g(P^{-1})A,\]
and hence
\[f(P)Ag(Q)=Af(Q^{-1})g(Q)=f(P)g(P^{-1})A. \tag{2.}\]
(Cf. \emph{Rosanes}, this Journal, vol. 80, p. 70.)

Since \(f(P)\) commutes with \(P\), it follows from \Go{en-q-F12-8-1}{(1.)} that
\[P(f(P)Ag(Q))Q=f(P)(PAQ)g(Q)=f(P)Ag(Q).\]

II. \emph{If \(A\) is a form that is transformed into itself by the substitutions \(P\), \(Q\), then \(f(P)Ag(Q)\) is also such a form.}

If \(U\) and \(V\) are two forms with nonzero determinant, then \Go{en-q-F12-8-1}{(1.)} gives
\[(UPU^{-1})(UAV)(V^{-1}QV) = (UAV),\]
or, on setting
\[UAV=A_1,\quad UPU^{-1}=P_1,\quad V^{-1}QV=Q_1,\]
we have
\[P_1A_1Q_1 = A_1.\]

III. \emph{If a form is carried into itself by two substitutions, then every equivalent form is transformed into itself by two substitutions similar to them.}

I now turn to determining the relations between two substitutions that can transform a form \(A\) into itself, and I begin by assuming that the determinant of \(A\) is not zero. Then \Go{en-q-F12-8-1}{(1.)} gives
\[P = AQ^{-1}A^{-1}.\]

\NFolio{F12}{31}IV. \emph{For two substitutions to be capable of transforming a form with nonzero determinant into itself, it is necessary and sufficient that one be similar to the reciprocal of the other.}

Furthermore, \Go{en-q-F12-8-1}{(1.)} gives
\[(rE-P)AQ=rAQ-PAQ=rAQ-A=A(rQ-E).\]
The pencils of forms \(rE-P\) and \(rQ-E\) are thus equivalent. Conversely, if these pencils are equivalent, we can find two forms \(A\) and \(B\) with nonzero determinant such that
\[A(rQ-E)B = rE-P,\]
or
\[AB=P,\quad AQB=E.\]
It follows that
\[(PAQ)B=P(AQB)=P=(A)B,\]
so, since the determinant of \(B\) is not zero,
\[PAQ = A.\]

V. \emph{For the substitutions \(P\), \(Q\) to be capable of transforming a form with nonzero determinant into itself, it is necessary and sufficient that the pencils of forms \(rE-P\) and \(rQ-E\) be equivalent.}

Thus if the characteristic function of \(P\), decomposed into elementary divisors, is
\[|rE-P| = (r-a)^\alpha(r-b)^\beta\ldots,\]
then we have
\[|rQ-E| = |Q|(r-a)^\alpha(r-b)^\beta\ldots,\]
or, on replacing \(r\) by \(\frac{1}{r}\) and multiplying by \((-r)^n\),
\[|rE-Q| = \left(r-\frac{1}{a}\right)^\alpha\left(r-\frac{1}{b}\right)^\beta\cdots.\]

VI. \emph{For two substitutions to be capable of transforming a form with nonzero determinant into itself, it is necessary and sufficient that the elementary divisors of their characteristic functions can be associated with one another so that corresponding divisors are of the same degree and vanish at reciprocal values.}

I now consider substitutions \(P\), \(Q\) that transform a form \(A\) into itself, \NFolio{F12}{32}where \(m\) is the highest order of a nonzero minor in the determinant of \(A\). If we put
\[E_1 = \sum x_\mu y_\mu, \quad E_2 = \sum x_\nu y_\nu, \qquad (\mu = 1, \ldots m; \; \nu = m+1, \ldots n),\]
then
\[E_1 + E_2 = E, \quad E_\varrho^2 = E_\varrho, \quad E_1 E_2 = E_2 E_1 = 0.\]

Since \(A\) and \(E_1\) are equivalent, by Theorem III. there are two substitutions \(P_0\), \(Q_0\) that are similar to the substitutions \(P\), \(Q\) and transform \(E_1\) into itself. But from the equation
\[P_0 E_1 Q_0 = E_1\]
and the relations just mentioned it follows that
\[(E_1 P_0 E_1)(E_1 Q_0 E_1) = E_1, \quad (E_\varrho P_0 E_1)(E_1 Q_0 E_\sigma) = 0,\]
provided \(\varrho\) and \(\sigma\) are not both equal to one. If we put (cf. \Go{en-F12-s7}{§ 7}, X.)
\[E_\varrho P_0 E_\sigma = P_{\varrho\sigma}, \quad E_\varrho Q_0 E_\sigma = Q_{\varrho\sigma},\]
then
\[P_{11} Q_{11} = E_1, \quad P_{\varrho 1} Q_{1\sigma} = 0.\]

Since, then, the product of the determinants of the forms \(P_{11}\) and \(Q_{11}\) in the variables \(x_\mu\), \(y_\mu\) \((\mu = 1, \ldots m)\) is one, neither of these determinants vanishes. Hence the equation \(P_{11} Q_{12} = 0\) implies that \(Q_{12} = 0\), and \(P_{21} Q_{11} = 0\) that \(P_{21} = 0\).\Fn{For the equation \(P_{11} Q_{12} = 0\) represents the system of equations
\[p_{\mu 1} q_{1\nu} + \cdots + p_{\mu m} q_{m\nu} = 0.\]
Taking \(\mu = 1, \ldots m\), we see from these \(m\) equations with nonzero determinant that
\[q_{1\nu}, \ldots q_{m\nu}\]
vanish (cf. \Go{en-F12-s2}{§ 2}, I.).} Thus
\[\begin{aligned} |rE - P| &= |rE - P_0| = |rE_1 - P_{11}| \cdot |rE_2 - P_{22}|, \\ |rE - Q| &= |rE - Q_0| = |rE_1 - Q_{11}| \cdot |rE_2 - Q_{22}|. \end{aligned}\]
Since \(P_{11}\) and \(Q_{11}\) are reciprocal forms in the variables \(x_\mu\), \(y_\mu\), this gives (\Go{en-F12-s3}{§ 3}, III.):

VII. \emph{For two substitutions to be capable of transforming into itself a form for which the highest order of a nonzero minor in its determinant is \(m\), their characteristic equations must have \(m\) reciprocal roots.}

VIII. \emph{If a form is transformed into itself by two substitutions, the highest order of a nonzero minor in its determinant cannot exceed the number of reciprocal roots that the characteristic equations of the two substitutions have.}

\NFolio{F12}{33}IX. \emph{If a form is transformed into itself by two substitutions whose characteristic equations have no reciprocal roots, then it must vanish identically.}

These theorems also hold when the number of variables \(x_\alpha\) in the form \(A\) is not equal to the number of variables \(y_\beta\), and they do not presuppose any correspondence at all between the variables \(x_\alpha\), \(y_\alpha\) bearing the same index.

\Head{\SecMark{F12-s9}{§ 9. Transformation of bilinear forms with cogredient variables into themselves}§ 9. Transformation of bilinear forms with cogredient variables into themselves.}
Let \(A\) be a form with cogredient variables, and let \(P\) be a substitution with nonzero determinant that transforms it into itself, so that\FA{q-F12-9-1}
\[P'AP = A. \tag{1.}\]
Taking conjugate forms on both sides gives\FA{q-F12-9-2}
\[P'A'P = A'. \tag{2.}\]
The theorems developed in \Go{en-F12-s8}{§ 8} give the following in this case: If \(A\) is a form that is transformed into itself by the substitution \(P\), then
\[f(P')Ag(P) + f_1(P')A'g_1(P)\]
is also such a form, where \(f(r)\), \(g(r)\), \(\ldots\) are rational functions. If several substitutions transform a form into itself, then every substitution composed from them must also transform the form into itself. Since, for example, \((-E)A(-E) = A\), if \(P\) satisfies equation \Go{en-q-F12-9-1}{(1.)}, then \(-P\) must satisfy it too.

Further, if \(g(r)\) is a rational function, then (\Go{en-F12-s8}{§ 8}, I.)
\[g(P')A(g(P^{-1}))^{-1} = A.\]
Now if
\[g(r) = r^k \frac{f(r)}{f(r^{-1})},\]
then
\[(g(P^{-1}))^{-1} = g(P).\]
Since \(g(P')\) is the conjugate form of \(g(P)\), we have:

I. \emph{If \(P\) is a substitution that transforms the form \(A\) into itself, then}
\[P^k \frac{f(P)}{f(P^{-1})}\]
\emph{is also such a substitution.}

\NFolio{F12}{34}If \(G\) is a form with nonzero determinant, equation \Go{en-q-F12-9-1}{(1.)} gives
\[(G'P'G'^{-1})(G'AG)(G^{-1}PG) = G'AG.\]
If we put
\[\begin{aligned} G'AG &= A_0, \\ G^{-1}PG &= P_0, \end{aligned}\]
then (\Go{en-F12-s1}{§ 1}, IV.)
\[G'P'G'^{-1} = P'_0,\]
and hence
\[P'_0 A_0 P_0 = A_0.\]

II. \emph{If a substitution transforms a form into itself, then every similar substitution transforms a congruent form into itself.}

If the determinant of \(A\) is not zero, neither is that of \(A_0\). If \(A\) is symmetric or alternating, so is \(A_0\).

If the determinant of \(A\) is not zero, equation \Go{en-q-F12-9-1}{(1.)} gives
\[P' = AP^{-1}A^{-1}, \quad (rE - P')AP = A(rP - E).\]
So the form \(P'\) is similar to the form \(P^{-1}\), or the pencils of forms \(rE - P'\) and \(rP - E\) are equivalent. But \(P'\) and \(P\) are similar (\Go{en-F12-s6}{§ 6}), since the elementary divisors of their characteristic functions agree. This gives (cf. \Go{en-F12-s8}{§ 8}, Theorems IV., V., VI.):

III. \emph{For a substitution \(P\) to be capable of transforming a form with nonzero determinant into itself, it is necessary and sufficient,}

\emph{that it be similar to its reciprocal substitution,} \emph{or}

\emph{that the pencils of forms \(rE - P\) and \(rP - E\) be equivalent,} \emph{or}

\emph{that the elementary divisors of its characteristic function occur in pairs of the same degree and vanish at reciprocal values, except for those that vanish at the value \(1\) or \(-1\),} \emph{or}

\emph{that its characteristic determinant and the greatest common divisors of the minors of each order in that determinant be reciprocal functions.}

\NFolio{F12}{35}If the determinant of \(A\) is not zero, it follows from \Go{en-q-F12-9-1}{(1.)} that the square of the determinant of \(P\) is one. The transformation is called \emph{proper} or \emph{improper} according as this determinant, which I denote by \(\varepsilon\), has the value \(+1\) or \(-1\). The product of all \(n\) roots of the equation \(|rE - P| = 0\) is \(\varepsilon\). For every root \(a\) other than \(\pm 1\) there is a corresponding root \(\frac{1}{a}\), and the product of two such reciprocal roots is \(+1\). Thus if \(p\) roots of this equation are \(+1\) and \(q\) are \(-1\), the product of all the roots is\FA{q-F12-9-3}
\[(-1)^q = \varepsilon, \tag{3.}\]
and since \(n - p - q\) is equal to twice the number of pairs of reciprocal roots and so is even, we also have\FA{q-F12-9-4}
\[(-1)^{n-p} = \varepsilon. \tag{4.}\]
If \(\varepsilon = -1\), then \(q\) is therefore odd, hence at least one. If \(\varepsilon = -1\) and \(n\) is even, then \(p\) is odd.

IV. \emph{If \(P\) is a substitution that transforms a form with nonzero determinant improperly into itself, then the determinant of \(E + P\) vanishes, and if \(n\) is even, so does that of \(E - P\).}

If \(n\) is odd, then, when \(\varepsilon = 1\), \(p\) is odd, and when \(\varepsilon = -1\), \(q\) is odd. Hence \(\varepsilon\) is a root of the characteristic equation of \(P\), or the determinant of \(E - \varepsilon P\) is zero.

From \Go{en-F12-s8}{§ 8}, Theorem VII., we also have (cf. \emph{Rosanes}, this Journal, vol. 80, p. 64):

V. \emph{For a substitution to be capable of transforming into itself a form for which the highest order of a nonzero minor in its determinant is \(m\), its characteristic function must be divisible by a reciprocal function of the \(m\)\textsuperscript{th} degree.}

Let me add the following remark, which I will use later. Let \(A\) be any form, and \(P\) a substitution that transforms it into itself and can be decomposed into two parts \(P_1\) and \(P_2\), the first of which contains only the variables \(x_\mu\), \(y_\mu\) \((\mu = 1, \ldots m)\) and the other only \(x_\nu\), \(y_\nu\) \((\nu = m+1, \ldots n)\). If we put
\[E_1 = \sum x_\mu y_\mu, \quad E_2 = \sum x_\nu y_\nu,\]
then
\[P_\varrho = E_\varrho P = P E_\varrho = E_\varrho P E_\varrho = E_\varrho P_\varrho = P_\varrho E_\varrho.\]
\NFolio{F12}{36}Equation \Go{en-q-F12-9-1}{(1.)} therefore gives
\[E_\varrho A E_\sigma = E_\varrho(P' A P) E_\sigma = (E_\varrho P') A (P E_\sigma) = (P'_\varrho E_\varrho) A (E_\sigma P_\sigma),\]
or, if we put \(E_\varrho A E_\sigma = A_{\varrho\sigma}\),
\[P'_\varrho A_{\varrho\sigma} P_\sigma = A_{\varrho\sigma}.\]
I now make the further assumption that no root of the characteristic equation of \(P_1\) is reciprocal to a root of that of \(P_2\). Since \(P_1\) has the same characteristic function as \(P'_1\) and \(P_2\) the same as \(P'_2\), it follows from \(P'_1 A_{12} P_2 = A_{12}\), by \Go{en-F12-s8}{§ 8}, Theorem IX., that \(A_{12} = 0\), and from \(P'_2 A_{21} P_1 = A_{21}\) that \(A_{21} = 0\). Thus the form \(A\) can be decomposed into \(A_{11} + A_{22}\).

VI. \emph{If a form is transformed into itself by a decomposable substitution, and the characteristic functions of the two parts of that substitution have no reciprocal roots, then the form is decomposable in the same way as the substitution.}

If the determinant of \(A\) does not vanish, and we take reciprocal forms on both sides of equation \Go{en-q-F12-9-1}{(1.)}, we get \(P^{-1} A^{-1} P'^{-1} = A^{-1}\), and hence, by equation \Go{en-q-F12-9-2}{(2.)}, \((P^{-1} A^{-1} P'^{-1})(P' A' P) = A^{-1} A'\), or, on setting
\[U = A^{-1} A',\tag{5.}\]
\Fn{Mr. \emph{Rosanes} (this Journal, vol. 80, p. 61) calls a substitution of the form \(\pm A^{-1} A'\) \emph{antisymmetric.} Since \(-U\) is composed of \(U\) and \(-E\), this substitution is not considered separately in what follows.} we get
\[P^{-1} U P = U, \quad U P = P U.\]

VII. \emph{For a substitution to be capable of transforming a form \(A\) with nonzero determinant into itself, it must commute with \(A^{-1} A'\).}

\(U\) itself is a substitution that transforms \(A\) into itself.\Fn{More generally, if the determinants of the forms \(A\) and \(B\) do not vanish, then
\[P = A B^{-1}, \qquad Q = A^{-1} B\]
are two substitutions that transform the pencil of forms \(A - rB\) into itself.} For we have
\[\begin{gathered} U = A^{-1} A', \qquad U' = A A'^{-1}, \\ U' A U = A(A'^{-1}(A A^{-1}) A') = A. \end{gathered}\]

VIII. \emph{A form \(A\) with nonzero determinant is transformed properly into itself by the substitution \(A^{-1} A'\).}

\NFolio{F12}{37}\Head{\SecMark{F12-s10}{§ 10. Transformation of symmetric and alternating forms into themselves}§ 10. Transformation of symmetric and alternating forms into themselves.}
Let \(A\) be a form with nonzero determinant, and let
\[\begin{gathered} A + A' = 2S, \quad A - A' = 2T, \\ S + T = A, \qquad S - T = A'. \end{gathered}\]
If we also put\FA{q-F12-10-1}
\[U = A^{-1} A' = (S + T)^{-1}(S - T), \tag{1.}\]
then
\[A(E + U) = 2S, \quad A(E - U) = 2T,\]
or\FA{q-F12-10-2}
\[(S + T)(E + U) = 2S, \quad (S + T)(E - U) = 2T. \tag{2.}\]
Now by \Go{en-F12-s9}{§ 9}, Theorem VIII., we have
\[U' A U = A, \quad U' A' U = A'.\]
Adding and subtracting gives
\[U' S U = S, \quad U' T U = T. \tag{3.}\]

I. \emph{If \(S\) is a given symmetric form and \(T\) an arbitrary alternating form for which the determinant of \(S + T\) is not zero, then}
\[U = (S + T)^{-1}(S - T)\]
\emph{is a substitution that transforms the form \(S\) properly into itself, and if the determinant of \(S\) does not vanish, then neither does that of \(E + U\).}

II. \emph{If \(T\) is a given alternating form and \(S\) an arbitrary symmetric form for which the determinant of \(S + T\) is not zero, then}
\[U = (S + T)^{-1}(S - T)\]
\emph{is a substitution that transforms the form \(T\) properly into itself, and if the determinant of \(T\) does not vanish, then neither does that of \(E - U\).}

The converses of both theorems hold.\Fn{Theorems I. and III. were discovered by Mr. \emph{Hermite}, this Journal, vol. 47, p. 309. Cf. also \emph{Cayley,} this Journal, vol. 50, p. 288, and \emph{Rosanes,} this Journal, vol. 80, p. 66. For Theorem II. cf. \emph{Kronecker,} this Journal, vol. 68, p. 282.}

III. \emph{Every substitution \(U\) that transforms a symmetric form \(S\) with nonzero determinant into itself, and for which the} \NFolio{F12}{38}\emph{determinant of \(E + U\) is not zero, can be put, in one way only, in the form}
\[U = (S + T)^{-1}(S - T),\]
\emph{where}\FA{q-F12-10-4}
\[T = S\frac{E - U}{E + U}\tag{4.}\]
\emph{is a (finite) alternating form.}

IV. \emph{Every substitution \(U\) that transforms an alternating form \(T\) with nonzero determinant into itself, and for which the determinant of \(E - U\) is not zero, can be put, in one way only, in the form}
\[U = (S + T)^{-1}(S - T),\]
\emph{where}\FA{q-F12-10-5}
\[S = T\frac{E + U}{E - U}\tag{5.}\]
\emph{is a (finite) symmetric form.}\Fn{The word \emph{properly,} which occurs in Theorems I. and II., is absent from III. and IV. Cf. \Go{en-F12-s9}{§ 9}, Theorem IV. An alternating form with nonzero determinant admits only proper substitutions into itself, because the square root of its determinant is a rational skew invariant of the form.}

For now let \(S\) and \(T\) be arbitrary forms, not necessarily symmetric or alternating; let the determinant of \(S + T\) be nonzero, and let \(U\) be defined by equation \Go{en-q-F12-10-1}{(1.)}. This gives equations \Go{en-q-F12-10-2}{(2.)}, and consequently, if the determinant of \(S\) \([T]\) does not vanish, that of \(E + U\) \([E - U]\) cannot be zero either. Furthermore, \Go{en-q-F12-10-1}{(1.)} gives
\[(S + T)U = S - T, \quad SU + TU = S - T, \quad T + TU = S - SU,\]
and hence\FA{q-F12-10-6}
\[T(E + U) = S(E - U). \tag{6.}\]
From this, if the determinant of \(S\) \([T]\), and hence that of \(E + U\) \([E - U]\), does not vanish, we get equation \Go{en-q-F12-10-4}{(4.)} [\Go{en-q-F12-10-5}{(5.)}].

I now claim that the expression on the right-hand side of equation \Go{en-q-F12-10-4}{(4.)} is always an alternating form when \(S\) is a symmetric form and \(U\) is a substitution that transforms \(S\) into itself, that is, when
\[U' S U = S.\]
\NFolio{F12}{39}For that expression is meaningful only if the determinant of \(E + U\) does not vanish. In that case, however, the forms \(T\) and
\[T_0 = (E + U') T (E + U)\]
are congruent. Now \Go{en-q-F12-10-4}{(4.)} gives equation \Go{en-q-F12-10-6}{(6.)}, and from it we have
\[T_0 = (E + U') S (E - U) = S + U' S - SU - U' S U = U' S - SU.\]
The conjugate form of the last expression is \(SU - U' S\). Consequently \(T_0\) is alternating, and so is the congruent form \(T\).

In the same way the proof of Theorem IV. follows from the equations
\[S_0 = (E - U') S (E - U) = (E - U') T (E + U) = TU - U' T.\]

Before I examine equations \Go{en-q-F12-10-1}{(1.)}, \Go{en-q-F12-10-4}{(4.)}, and \Go{en-q-F12-10-5}{(5.)} more closely, I want to use them to find what characterizes the substitutions that can transform symmetric [alternating] forms with nonzero determinant into themselves. If the substitution \(P\) satisfies the conditions of Theorem III., \Go{en-F12-s9}{§ 9}, then there is a form \(A\) with nonzero determinant satisfying the equation
\[P' A P = A,\]
and hence also the equations
\[P' A' P = A', \quad P'(A + A')P = A + A', \quad P'(A - A')P = A - A'.\]
Under this assumption, then, there is also a symmetric and an alternating form that are carried into themselves by the substitution \(P\). But their determinants may vanish; one of the two forms may even be zero. The question, then, is what characterizes a substitution that transforms a symmetric or alternating form with nonzero determinant into itself. (Cf. \emph{Rosanes,} this Journal, vol. 80, p. 62.)

I first make the special assumption that the characteristic function of \(P\) vanishes at just one value \(r = \varepsilon\), whose square is one. The determinant of the form \(\varepsilon E + P\) is therefore nonzero. Now if \(S\) \([T]\) is a symmetric [alternating] form with nonzero determinant that is transformed into itself by the substitution \(P\), then \(U = \varepsilon P\) \([-\varepsilon P]\) is a substitution that carries \(S\) \([T]\) into itself and for which the determinant of \(E + U\) \([E - U]\) \NFolio{F12}{40}does not vanish. Consequently we have\Fn{If we prefer not to use this theorem, we can also give the proof as follows: If \((r-\varepsilon)^{\alpha}(r-\varepsilon)^{\beta}\ldots\) are the elementary divisors of the characteristic function of \(P\), then \((r-\varepsilon^2)^{\alpha}(r-\varepsilon^2)^{\beta}\ldots=(r-1)^{\alpha}(r-1)^{\beta}\ldots\) are the elementary divisors of that of \(P^2\) (\Go{en-F12-s7}{§ 7}, Theorem V.). Now
\[P'SP=S,\qquad [P'TP=T],\]
and hence
\[P'S(rE-P^2)=rP'S-SP.\quad [P'T(rE-P^2)=rP'T-TP].\]
The conjugate form of \(B=P'S\) \([P'T]\) is \(B'=SP\) \([-TP]\). Consequently the pencil \(rE-P^2\) is equivalent to the pencil \(rB-B'\) \([rB+B']\) with conjugate basic forms. Thus, by \Go{en-F12-s6}{§ 6}, I., the even [odd] exponents among \(\alpha\), \(\beta\), \(\ldots\) must always occur in pairs.}
\[U=(S+T)^{-1}(S-T),\]
or, if we put \(S+T=A\),
\[\begin{gathered}\varepsilon P=A^{-1}A',\qquad [-\varepsilon P=A^{-1}A'],\\ A(rE-P)=rA-\varepsilon A',\quad [A(rE-P)=rA+\varepsilon A'].\end{gathered}\]
But in the determinant of the pencil \(rA-\varepsilon A'\), \([rA+\varepsilon A']\) with conjugate basic forms, the elementary divisors of the form \((r-\varepsilon)^{2\varkappa}\), \([(r-\varepsilon)^{2\varkappa+1}]\) always occur in pairs, by \Go{en-F12-s6}{§ 6}, I. The same, then, is true of the equivalent pencil \(rE-P\).

I now consider any substitution \(P\) that transforms a symmetric form into itself. [For alternating forms the proof is the same.] Let the characteristic function of \(P\) be \(\varphi(r)=\varphi_1(r)\ldotp\varphi_2(r)\), where \(\varphi_1(r)\) is the product of all the elementary divisors that vanish at \(r=\varepsilon\). Thus \(\varphi_2(r)\) does not vanish at \(r=\varepsilon\), but it may be zero at \(r=-\varepsilon\). Let \(m\) be the degree of \(\varphi_1(r)\), let \(P_1\) be a form in the variables \(x_{\mu}\), \(y_{\mu}(\mu=1,\ldots m)\) whose characteristic function is equal to \(\varphi_1(r)\) (including its elementary divisors), and let \(P_2\) be a form in the variables \(x_{\nu}\), \(y_{\nu}(\nu=m+1,\ldots n)\) whose characteristic function is equal to \(\varphi_2(r)\). Then, by \Go{en-F12-s5}{§ 5}, the characteristic function of \(P_0=P_1+P_2\) is \(\varphi(r)\), and consequently the forms \(P\) and \(P_0\) are similar. Thus if there is a symmetric form \(S\) with nonzero determinant that is transformed into itself by \(P\), then by \Go{en-F12-s9}{§ 9}, II. there is also a congruent form \(S_0\) that is carried into itself by the substitution \(P_0\). Now \(P_0\) is decomposable, and the characteristic function of one part vanishes only at \(r=\varepsilon\), while that of the other does not vanish at \(r=\frac{1}{\varepsilon}(=\varepsilon)\). So by \Go{en-F12-s9}{§ 9}, VI., \(S_0\) is decomposable into \(S_1+S_2\) in the same way as \(P_0\). \NFolio{F12}{41}The determinant of \(S_0\) is therefore the product of the determinants of \(S_1\) and \(S_2\). Since the former is not zero, the latter cannot vanish either. Moreover, since \(S_0\) is symmetric, so are \(S_1\) and \(S_2\). Finally, the equation \(P'_0S_0P_0=S_0\) splits into two, one of which is \(P'_1S_1P_1=S_1\). Thus the symmetric form \(S_1\) with nonzero determinant is transformed into itself by the substitution \(P_1\), whose characteristic function vanishes only at \(r=\varepsilon\). The even exponents of the elementary divisors of this function must therefore always occur in pairs.

I now claim that the conditions we have found, together with those of Theorem III., \Go{en-F12-s9}{§ 9}, are also sufficient, so that the following theorem holds:

V. \emph{For a substitution to be capable of transforming a symmetric [alternating] form with nonzero determinant into itself, it is necessary and sufficient that the elementary divisors of its characteristic function occur in pairs of the same degree and vanish at reciprocal values, except for those that vanish at the value \(+1\) or \(-1\) and have an odd [even] exponent.}

In the proof I again restrict myself to symmetric forms. Let the characteristic function of \(P\) be \(\varphi(r)=\varphi_1(r)\varphi_2(r)\), where \(\varphi_1(r)\) is the product of all the elementary divisors that vanish at \(r=-1\). Under these hypotheses, then, by \Go{en-F12-s6}{§ 6}, \Go{en-F12-s3}{3} there is a pencil of forms \(rA_1+A'_1\) in the variables \(x_{\mu}\), \(y_{\mu}(\mu=1,\ldots m)\) whose determinant is equal to the \(m\)\textsuperscript{th}-degree function \(\varphi_1(r)\) (including its elementary divisors), and a pencil of forms \(rA_2-A'_2\) in the variables \(x_{\nu}\), \(y_{\nu}(\nu=m+1,\ldots n)\) whose determinant is equal to \(\varphi_2(r)\). Since the determinant of \(rA_1+A'_1\) vanishes only at \(r=-1\), that of \(A_1+A'_1=S_1\) is not zero,\Fn{If \(m=0\), the proof above requires a modification that is easy to make.} and neither is the determinant of \(A_2+A'_2=S_2\), hence neither is that of \(S_1+S_2=S_0\). If we also put
\[-A_1^{-1}A'_1=P_1,\quad A_2^{-1}A'_2=P_2,\]
then
\[A_1(rE_1-P_1)=rA_1+A'_1,\quad A_2(rE_2-P_2)=rA_2-A'_2.\]
Thus the characteristic function of \(P_1\) equals \(\varphi_1(r)\) and that of \(P_2\) equals \(\varphi_2(r)\), so that the characteristic function of \(P_1+P_2=P_0\) equals \(\varphi(r)\). Now by \Go{en-F12-s9}{§ 9}, VIII. we have
\[P'_1S_1P_1=S_1,\quad P'_2S_2P_2=S_2,\]
\NFolio{F12}{42}and hence by \Go{en-F12-s5}{§ 5}, III.
\[P'_0S_0P_0=S_0.\]
So there is a symmetric form \(S_0\) with nonzero determinant that is carried into itself by the substitution \(P_0\). Consequently, by \Go{en-F12-s9}{§ 9}, II. the substitution \(P\), which is similar to \(P_0\), also transforms a form \(S\) congruent to \(S_0\), and thus a symmetric form with nonzero determinant, into itself.

In this section and the preceding one I have worked out the properties that the elementary divisors of the determinant of \(rE-P\) have when \(P\) is a substitution that transforms a bilinear form into itself, in particular one with nonzero determinant, and more particularly a symmetric or alternating one. The elementary divisors of the determinant of \(rQ-P\) have all these properties as well when \(P\) and \(Q\) are two substitutions that carry the same form into itself. For then \(PQ^{-1}\) is also such a substitution, so the elementary divisors of the determinant of the pencil
\[rE-PQ^{-1}=(rQ-P)Q^{-1}\]
have the properties in question, and hence so do those of the determinant of the equivalent pencil \(rQ-P\).

\Head{\SecMark{F12-s11}{§ 11. Investigation of the limiting cases}§ 11. Investigation of the limiting cases.}
The fact that the substitution \(U\) carries the given symmetric form \(S\) with nonzero determinant into itself is expressed by a system of \(\frac{1}{2}n(n+1)\) equations, which are of the second degree in the \(n^2\) coefficients \(u_{\alpha\beta}\) of the form \(U\) and are summed up in the formula\FA{q-F12-11-1}
\[U'SU=S.\tag{1.}\]
The solutions of these equations are given by the formula\FA{q-F12-11-2}
\[U=(S+T)^{-1}(S-T),\tag{2.}\]
which expresses the unknowns \(u_{\alpha\beta}\) as rational functions of \(\frac{1}{2}n(n-1)\) parameters \(t_{\alpha\beta}\), the coefficients of the arbitrary form \(T\). The only restrictions on these parameters are that their values be finite and that they not make the determinant of \(S+T\), the common denominator of those rational functions, vanish; and formula \Go{en-q-F12-11-2}{(2.)} represents \NFolio{F12}{43}only finite solutions of the system of equations \Go{en-q-F12-11-1}{(1.)} for which the determinant of \(E+U\) does not vanish. To gain a deeper insight into the nature of the relations between the quantities \(u_{\alpha\beta}\), whose variation is restricted (by equation \Go{en-q-F12-11-1}{(1.)}), and the quantities \(t_{\alpha\beta}\), whose variation is (almost) unrestricted, we need to examine the nature of the conditions just mentioned more closely.

The quadratic equations \Go{en-q-F12-11-1}{(1.)} are satisfied identically when the values from formula \Go{en-q-F12-11-2}{(2.)} are substituted for the quantities \(u_{\alpha\beta}\). Therefore, as algebraic equations, they must still hold when the quantities \(t_{\alpha\beta}\) approach one of the excluded systems of values. The independent variables \(t_{\alpha\beta}\) and the dependent variables \(u_{\alpha\beta}\) are related by equation \Go{en-q-F12-11-2}{(2.)} or by the equation\FA{q-F12-11-3}
\[(S+T)(E+U)=2S.\tag{3.}\]
Thus as long as the quantities \(t_{\alpha\beta}\) and \(u_{\alpha\beta}\) have finite values, the product of the determinants of \(S+T\) and \(E+U\) is not zero. Now let the variables \(t_{\alpha\beta}\) approach a point (that is, substitute rational functions of \emph{one} variable for the quantities \(t_{\alpha\beta}\) and let this variable converge to a value) at which the determinant of \(S+T\) vanishes. Then equation \Go{en-q-F12-11-3}{(3.)} can still hold only if not all the coefficients of \(U\) remain finite. In this way, then, formula \Go{en-q-F12-11-2}{(2.)} gives the infinite solutions of the system of equations \Go{en-q-F12-11-1}{(1.)}. Next, assign infinitely large values to the variables \(t_{\alpha\beta}\) in \Go{en-q-F12-11-2}{(2.)} (that is, substitute rational functions of \emph{one} parameter \(h\) for the quantities \(t_{\alpha\beta}\) and let this parameter approach a value for which some or all of these functions become infinite). Then we must get substitutions \(U\) that transform \(S\) into itself and, if finite, make the determinant of \(E+U\) vanish. For if it were not zero, then by formula \Go{en-q-F12-11-3}{(3.)} (or formula \Go{en-q-F12-10-4}{(4.)}, \Go{en-F12-s10}{§ 10}) all the coefficients of \(T\) would be finite. But these considerations do not decide whether formula \Go{en-q-F12-11-2}{(2.)}, when the coefficients \(t_{\alpha\beta}\) are given infinitely large values, represents \emph{all} substitutions \(U\) that transform \(S\) into itself and for which the determinant of \(E+U\) vanishes. The following theorem answers this difficult question:

I. \emph{Every substitution \(U\) that transforms a symmetric form \(S\) with nonzero determinant \emph{properly} into itself, and for} \NFolio{F12}{44}\emph{which the determinant of \(E+U\) vanishes, can be put in the form}
\[U=\lim(S+T_h)^{-1}(S-T_h),\qquad (h=0),\]
\emph{where \(T_h\) is an alternating form whose coefficients are rational functions of \(h\).}

II. \emph{Every substitution \(U\) that transforms an alternating form \(T\) with nonzero determinant into itself, and for which the determinant of \(E-U\) vanishes, can be put in the form}
\[U=\lim(S_h+T)^{-1}(S_h-T),\qquad (h=0),\]
\emph{where \(S_h\) is a symmetric form whose coefficients are rational functions of \(h\).}

In proving the first theorem I begin with the special case in which the determinant of \(E-U\) does not vanish. Then (cf. the proof of Theorem III., \Go{en-F12-s10}{§ 10})
\[T=\frac{E+U}{E-U}S^{-1}\tag{4.}\]
is an alternating form, as the equations
\[(E-U')STS(E-U)=(E-U')S(E+U)=SU-U'S\]
show. Moreover, in equation \Go{en-q-F12-9-4}{(4.)}, \Go{en-F12-s9}{§ 9},
\[(-1)^{n-p}=\varepsilon=|U|=+1,\]
the number \(p\) of roots \(+1\) of the characteristic equation of \(U\) is zero, and hence \(n\) is even. It is therefore possible to form an alternating form \(H\) in the \(n\) pairs of variables \(x_\alpha\), \(y_\alpha\) whose determinant does not vanish. Thus the determinant of the alternating form \(T+2hH\) is a polynomial in the parameter \(h\) that does not vanish identically, since it is not zero for sufficiently large values of \(h\). Consequently
\[T_h=(T+2hH)^{-1}\tag{5.}\]
is also an alternating form. Now
\[\begin{aligned}(T+2hH)(S+T_h)&=TS+2hHS+E=\frac{E+U}{E-U}+E+2hHS\\&=\frac{2E}{E-U}+2hHS=2(E-U)^{-1}(E+h(E-U)HS),\end{aligned}\]
and hence
\[(S+T_h)^{-1}(T+2hH)^{-1}=\frac{1}{2}(E+h(E-U)HS)^{-1}(E-U).\]
\NFolio{F12}{45}Further,
\[\begin{aligned}(T+2hH)(S-T_h)&=TS+2hHS-E=\frac{E+U}{E-U}-E+2hHS\\&=\frac{2U}{E-U}+2hHS=2(E-U)^{-1}(U+h(E-U)HS).\end{aligned}\]
Composing the two equations gives
\[(S+T_h)^{-1}(S-T_h)=(E+h(E-U)HS)^{-1}(U+h(E-U)HS).\tag{6.}\]
The right-hand side of this formula remains meaningful for values of \(h\) below a certain bound, since the determinant of the negative power that occurs in it becomes one at \(h=0\). If we now let \(h\) approach zero, we get
\[\lim(S+T_h)^{-1}(S-T_h)=U.\]
I note also that \(T_h\) can be put in the form
\[T_h=S(E+U+2h(E-U)HS)^{-1}(E-U),\tag{7.}\]
which makes the variation of formula \Go{en-q-F12-10-4}{(4.)}, \Go{en-F12-s10}{§ 10}, apparent.

I now turn to the more general case in which the characteristic function \(\varphi(r)\) of \(U\) vanishes at both \(r=1\) and \(r=-1\). By equation \Go{en-q-F12-9-3}{(3.)}, \Go{en-F12-s9}{§ 9},
\[(-1)^q=\varepsilon=|U|=+1,\]
\(\varphi(r)\) vanishes at \(r=-1\) to an even order \(q\), which I will denote here by \(m\). Let \(\varphi(r)=\varphi_1(r)\varphi_2(r)\), where \(\varphi_1(r)\) is the product of the elementary divisors of \(\varphi(r)\) that vanish at \(r=-1\). Let \(U_1\) be a form in the variables \(x_\mu\), \(y_\mu\) \((\mu=1,\ldots m)\) whose characteristic function equals \(\varphi_1(r)\) (including its elementary divisors), and let \(U_2\) be a form in the variables \(x_\nu\), \(y_\nu\) \((\nu=m+1,\ldots n)\) whose characteristic function equals \(\varphi_2(r)\). Then (cf. the proof of Theorem V., § 10.) \(U_0=U_1+U_2\) is similar to the form \(U\). If
\[GUG^{-1}=U_0,\]
then the form
\[G'^{-1}SG^{-1}=S_0\]
is decomposable into \(S_1+S_2\) in the same way as \(U_0\), and the equation
\[U'_0S_0U_0=S_0\]
\NFolio{F12}{46}splits into the two equations
\[U'_1S_1U_1=S_1,\quad U'_2S_2U_2=S_2.\]
Since \(\varphi_1(r)\) vanishes only at \(r=-1\), the determinant of \(E_1-U_1\) is not zero, and since \(m\) is even, we can form an alternating form \(H_1\) in the \(m\) pairs of variables \(x_\mu\), \(y_\mu\) whose determinant does not vanish. Now\FA{q-F12-11-8}
\[T_1=\frac{E_1+U_1}{E_1-U_1}S_1^{-1},\quad T_2=S_2\frac{E_2-U_2}{E_2+U_2}\tag{8.}\]
are alternating forms, and consequently\FA{q-F12-11-9}
\[T_h=G'((T_1+2hH_1)^{-1}+T_2)G\tag{9.}\]
is also an alternating form. Further, we have
\[\begin{aligned}(S+T_h)&=G'(S_1+(T_1+2hH_1)^{-1}+S_2+T_2)G,\\(S-T_h)&=G'(S_1-(T_1+2hH_1)^{-1}+S_2-T_2)G,\end{aligned}\]
and hence (\Go{en-F12-s5}{§ 5}, III.)
\[\begin{gathered}(S+T_h)^{-1}(S-T_h)\\=G^{-1}[(S_1+(T_1+2hH_1)^{-1})^{-1}(S_1-(T_1+2hH_1)^{-1})+(S_2+T_2)^{-1}(S_2-T_2)]G,\end{gathered}\]
so that
\[\lim(S+T_h)^{-1}(S-T_h)=G^{-1}(U_1+U_2)G=U.\]

According to Mr. \emph{Kronecker}, a system of algebraic equations whose solutions form a \(k\)-dimensional manifold is called \emph{irreducible} if every other system of equations that has a \(k\)-dimensional manifold of solutions in common with it is satisfied by all the solutions of the first system. The result we have found can therefore also be stated as follows:

III. \emph{The system of \(\frac{1}{2}n(n+1)\) equations satisfied by the \(n^2\) coefficients of a substitution that transforms a given symmetric form with nonzero determinant into itself becomes irreducible when we adjoin to it the value \(+1\) for the determinant of the substitution.}

To illustrate this theory with an example, let \(U\) be a proper substitution whose characteristic function \(\varphi(r)\) vanishes only at \(r=+1\) and \(-1\) and has only simple elementary divisors. Then we can choose \(U_1=-E_1\), \(U_2=E_2\), so that by formula \Go{en-q-F12-11-8}{(8.)} \(T_1=0\) and \(T_2=0\), and hence \(T_h=G'(2hH_1)^{-1}G\), or, if we denote the alternating form \(\frac{1}{2}G'H_1^{-1}G\), which does not depend on \(h\), \NFolio{F12}{47}by \(T\), we have \(T_h=h^{-1}T\). Thus
\[U=\lim(S+h^{-1}T)^{-1}(S-h^{-1}T)=\lim(hS+T)^{-1}(hS-T).\]

Conversely, if \(T\) denotes any alternating form for which the coefficients of this expression are finite, the expression always represents a substitution \(U\) of the kind described. If the determinant of \(T\) is not zero, so that \(n\) is even, then \(U=T^{-1}(-T)=-E\). If, however, the determinant of \(T\) vanishes, write the expansion in ascending powers of \(h\) as\FA{q-F12-11-10}
\[(hS+T)^{-1}=Ah^{-\alpha}+Bh^{-\alpha+1}+\cdots,\tag{10.}\]
where \(A\) is not zero and \(\alpha\geq 1\). Then\FA{q-F12-11-11}
\[\begin{gathered}E=(Ah^{-\alpha}+Bh^{-\alpha+1}+\cdots)(T+hS)=ATh^{-\alpha}+(AS+BT)h^{-\alpha+1}+\cdots,\\(hS+T)^{-1}(hS-T)=-ATh^{-\alpha}+(AS-BT)h^{-\alpha+1}+\cdots.\end{gathered}\tag{11.}\]
For the latter expression to approach a finite limit at \(h=0\), the coefficients of the negative powers of \(h\) must vanish. Thus if \(\alpha>1\), then we would have \(AS-BT=0\) and, by \Go{en-q-F12-11-11}{(11.)}, also \(AS+BT=0\). So \(AS\) would be zero, and since the determinant of \(S\) does not vanish, so would \(A\). Therefore \(\alpha=1\) and hence by \Go{en-q-F12-11-11}{(11.)}\FA{q-F12-11-12}
\[AS+BT=E,\tag{12.}\]
so that
\[U=\lim(hS+T)^{-1}(hS-T)=AS-BT=2AS-E.\]
From expansion \Go{en-q-F12-11-10}{(10.)} it follows that
\[E=(T+hS)(Ah^{-1}+\cdots)=TAh^{-1}+\cdots.\]
Therefore \(TA=0\). But now by \Go{en-q-F12-11-12}{(12.)}
\[(AS+BT)A=A,\]
and hence
\[ASA=A.\]
Consequently
\[U^2=(2AS-E)^2=4(AS)^2-4AS+E=4(ASA-A)S+E=E.\]
But by \Go{en-F12-s7}{§ 7}, VII., the equation \(U^2=E\) implies that the elementary divisors of the characteristic function of \(U\) are all simple and vanish at \(r=1\) or \(-1\).

\NFolio{F12}{48}If we replace \(T\) in equation \Go{en-q-F12-11-2}{(2.)} by \(h^{-1}T\), it becomes\FA{q-F12-11-13}
\[U = (hS+T)^{-1}(hS-T)\tag{13.}\]
and expresses the coefficients of \(U\) as homogeneous functions of \(\frac{1}{2}n(n-1)+1\) quantities \(t_{\alpha\beta}\) and \(h\). Even if we assign all possible finite values to these variables, we still do not get all the proper substitutions \(U\) that transform \(S\) into itself. Of the finite substitutions, we get only those whose characteristic function either does not vanish at \(r=-1\) or has only simple elementary divisors, each vanishing at \(r=-1\) or \(+1\).

Only for \emph{ternary} forms does expression \Go{en-q-F12-11-13}{(13.)} represent, at finite values of \(h\), \(t_{23}\), \(t_{31}\), \(t_{12}\), all the proper substitutions \(U\)\Fn{\emph{Bachmann}, this Journal, vol. 76, p. 338; \emph{Hermite}, this Journal, vol. 78, p. 328.}. For if the characteristic function \(\varphi(r)\) of \(U\) is zero at \(r=-1\), it vanishes to even order, hence to second order, and since the product of the three roots of the equation \(\varphi(r)=0\) is one, the third root is one. The double root \(-1\) cannot correspond to an elementary divisor of degree two, since by \Go{en-F12-s10}{§ 10}, V. the elementary divisors of even degree that vanish at \(r=-1\) must occur in pairs.

\Head{\SecMark{F12-s12}{§ 12. Orthogonal forms}§ 12. Orthogonal forms.}
A form reciprocal to its conjugate form is called an orthogonal form. Since every form commutes with its reciprocal, an orthogonal form \(R\) commutes with its conjugate form
\[R' = R^{-1}\]
and satisfies the equations
\[R'R = RR' = E, \quad R'ER = E.\]
Since, then, orthogonal substitutions transform the symmetric form \(E\) into itself, \Go{en-F12-s9}{§ 9} and \Go{en-F12-s10}{10} give the following: The product of several orthogonal forms is again an orthogonal form. If \(R\) is an orthogonal form and \(f(R)\) a rational function of \(R\) with nonzero determinant, then \(R^k\frac{f(R')}{f(R)}\) is also an orthogonal form. The elementary divisors of the characteristic function of an orthogonal form occur in pairs of the same degree and vanish at reciprocal values, \NFolio{F12}{49}except for those that vanish at the value \(+1\) or \(-1\) and have an odd exponent. So elementary divisors of the form \((r-1)^{2\varkappa}\) or \((r+1)^{2\varkappa}\) always occur in pairs. Conversely, if \(\varphi(r)\) is a product of elementary divisors of the kind described, then there is an orthogonal form whose characteristic function decomposes into the same elementary divisors as \(\varphi(r)\). For if \(P\) is any form whose characteristic function equals \(\varphi(r)\), then by \Go{en-F12-s10}{§ 10}, V. there is a symmetric form \(S\) with nonzero determinant that is transformed into itself by the substitution \(P\). But the form \(S\) is congruent to the form \(E\) (by the theorem that every quadratic form with nonzero determinant can be represented as a sum of \(n\) squares of independent linear forms). So by \Go{en-F12-s9}{§ 9}, II. there is a substitution \(R\) similar to the substitution \(P\) that transforms \(E\) into itself, and since \(R\) and \(P\) are similar, their characteristic functions agree in their elementary divisors.

I. \emph{If \(A\) is a form with nonzero determinant that commutes with its conjugate form, then}
\[R = \frac{A'}{A}\]
\emph{is a proper orthogonal form.}

For the conjugate form of \(R\) is \(R'=\frac{A}{A'}\), so \(RR'=E\).

II. \emph{If a symmetric form \(S\) commutes with an alternating form \(T\), and the determinant of \(S+T\) is not zero, then}
\[R = \frac{S-T}{S+T}\]
\emph{is a proper orthogonal form.}

For if we decompose the form \(A\) of Theorem I. into \(S+T\), then \(A'=S-T\), and the forms \(A\) and \(A'\) commute or fail to commute according as \(S\) and \(T\) do or do not commute.

III. \emph{If \(T\) is an alternating form and \(f(T)\) a rational function of \(T\) with nonzero determinant, then}
\[R = \frac{f(-T)}{f(T)}\]
\emph{is a proper orthogonal form.}

For the conjugate form of \(A=f(T)\) is \(A'=f(-T)\), and these two forms commute with each other (\Go{en-F12-s3}{§ 3}, I.).

\NFolio{F12}{50}IV. \emph{If \(T\) is an alternating form and the determinant of \(E+T\) is not zero, then}\FA{q-F12-12-1}
\[R = \frac{E-T}{E+T}\tag{1.}\]
\emph{is a proper orthogonal form for which the determinant of \(E+R\) does not vanish.}

This theorem of Mr. \emph{Cayley} follows from II., since \(E\) is a symmetric form that commutes with any form whatever, or from III. by setting \(f(r)=1+r\). It is particularly remarkable because its converse holds. (Cf. \Go{en-F12-s10}{§ 10}, III.) For equation \Go{en-q-F12-12-1}{(1.)} gives
\[\begin{aligned} R(E+T) &= E-T, \\ (E+R)(E+T) &= 2E. \end{aligned} \tag{2.}\]
Hence the determinant of the form \(E+R\) is nonzero. Furthermore,
\[\begin{aligned} R+RT &= E-T, \\ T+RT &= E-R, \\ (E+R)T &= E-R, \\ T &= \frac{E-R}{E+R}. \end{aligned} \tag{3.}\]
Conversely, the right-hand side of this equation is always an alternating form if \(R\) is any orthogonal form. For its conjugate form is
\[\frac{E-R'}{E+R'} = \frac{(E-R')R}{(E+R')R} = \frac{R-E}{R+E} = -T.\]

V. \emph{Every orthogonal form \(R\) for which the determinant of \(E+R\) does not vanish can be put, in one way only, in the form}
\[R = \frac{E-T}{E+T},\]
\emph{where}
\[T = \frac{E-R}{E+R}\]
\emph{is an alternating form.}

If the coefficients of \(T\) are real, then so are those of \(R\), and conversely. If the coefficients of \(T\) are purely imaginary, then the complex conjugate of \(T\) (with the variables regarded as real) is \(-T\), and that of \(R\) is
\[\frac{E+T}{E-T} = R'.\]
\NFolio{F12}{51}Thus the conjugate coefficients in \(R\), \(r_{\alpha\beta}\) and \(r_{\beta\alpha}\), have complex conjugate values, and conversely.

If \(R\) is an orthogonal form and the determinant of \(R+iE\) is not zero, then by \Go{en-F12-s9}{§ 9}, I.\FA{q-F12-12-4}
\[R_0 = \frac{E+iR}{R+iE}\tag{4.}\]
is also such a form, and
\[T_0 = \frac{E-R_0}{E+R_0} = \frac{(E-R_0)(R+iE)}{(E+R_0)(R+iE)} = \frac{R+iE-E-iR}{R+iE+E+iR} = \frac{(i-1)(E-R)}{(i+1)(E+R)} = iT.\]
Thus if \(T\) is real, \(T_0\) is purely imaginary. Consequently formula \Go{en-q-F12-12-4}{(4.)} assigns to every orthogonal form with real coefficients \(R\) an orthogonal form \(R_0\) whose conjugate coefficients are complex conjugates.

I now turn to examining the nature of an orthogonal form with real coefficients.

Let \(a\) be a root of the characteristic equation of \(R\). The form \((rE-R)^{-1}\) is then a fractional rational function of \(r\) whose denominator is the characteristic function and vanishes at \(r=a\) to higher order than the numerator. If its expansion in ascending powers of \(r-a\) begins with\FA{q-F12-12-5}
\[(rE-R)^{-1} = A(r-a)^{-\alpha}+\cdots, \tag{5.}\]
then among the elementary divisors of the characteristic function of \(R\) that vanish at \(r=a\), the one of highest degree has exponent \(\alpha\). Composing both sides with \(rE-R=(r-a)E-(R-aE)\) gives
\[E = -A(R-aE)(r-a)^{-\alpha}+\cdots,\]
and comparing coefficients gives
\[A(R-aE) = 0.\]
Let \(b\) be the complex conjugate of \(a\) (so it equals \(a\) if \(a\) is real), and let \(B\) be the complex conjugate form of \(A\). Then the equation
\[AR = aA\]
becomes
\[BR = bB\]
on interchanging \(i\) with \(-i\), and passing to the conjugate forms turns this into
\[R'B' = bB'.\]
\NFolio{F12}{52}Hence
\[(AR)(R'B') = abAB',\]
or, since \(RR' = E\),
\[AB'(1-ab) = 0.\]
But \(AB'\) cannot vanish identically (\Go{en-F12-s1}{§ 1}., 2.). Therefore
\[ab = 1.\]
This gives the theorem\Fn{\emph{Brioschi}, Liouv. Journal 19, p. 253. Mr. \emph{Brioschi}'s proof rests on Theorem V., so it does not apply when the determinant of \(E+R\) vanishes. Mr. \emph{Schläfli}, this Journal, vol. 65, p. 186, indicates another proof. The method of proof above is the one \emph{Cauchy} used to prove the analogous theorem for symmetric forms.}:

VI. \emph{The roots of the characteristic equation of a real orthogonal form lie on the circle of radius one about the origin.}

They are therefore complex quantities if they are not equal to \(\pm 1\). For the roots \(+1\) and \(-1\), the theorems developed in \Go{en-F12-s9}{§ 9} for arbitrary cogredient transformations of a bilinear form into itself apply.

The series \Go{en-q-F12-12-5}{(5.)} converges for the points \(r\) inside a certain circle drawn about \(a\) \emph{(circle of convergence)}. The point \(a\) itself lies on the circle of radius one about the origin \emph{(unit circle)}. I now let \(r\) vary only over the part of the circumference of the unit circle that lies inside the circle of convergence. If we compose both sides of equation \Go{en-q-F12-12-5}{(5.)} with
\[(r^{-1}R^{-1})^{-1} = rR,\]
we get
\[(R'-r^{-1}E)^{-1} = rRA(r-a)^{-\alpha}+\cdots,\]
and from this, by passing to the conjugate forms,
\[(R-r^{-1}E)^{-1} = rA'R'(r-a)^{-\alpha}+\cdots.\]
Now if we interchange \(i\) with \(-i\), then, since the complex conjugate of \(r\) is \(r^{-1}\) and that of \(a\) is \(a^{-1}\), we get
\[\begin{aligned}(R-rE)^{-1} &= B'R'r^{-1}(r^{-1}-a^{-1})^{-\alpha}+\cdots,\\ (rE-R)^{-1} &= B'R'(-1)^{\alpha-1}a^{\alpha}r^{\alpha-1}(r-a)^{-\alpha}+\cdots,\end{aligned}\]
\NFolio{F12}{53}or, if we expand \(r^{\alpha-1}\) in powers of \(r-a\) and denote the constant \((-1)^{\alpha-1}a^{2\alpha-1}\) by \(c\),
\[(rE-R)^{-1} = cB'R'(r-a)^{-\alpha}+\cdots.\]
Comparing this expansion with \Go{en-q-F12-12-5}{(5.)} gives
\[\begin{aligned}A &= cB'R',\\ AA &= c(AB')R'.\end{aligned}\]
Since the form \(AB'\) is nonzero and the determinant of \(R'\) does not vanish, \(A^2\) cannot, therefore, be zero.

Now, by differentiating equation \Go{en-q-F12-12-5}{(5.)} with respect to \(r\) (\Go{en-F12-s4}{§ 4}, \Go{en-q-F12-4-3}{(3.)}), we get
\[-(rE-R)^{-2} = -\alpha A(r-a)^{-\alpha-1}+\cdots,\]
whereas by composing it with itself we get
\[(rE-R)^{-2} = A^2(r-a)^{-2\alpha}+\cdots.\]
Since \(A^2\) does not vanish, comparing the exponents of the leading terms shows that
\[-2\alpha = -\alpha-1, \quad \alpha = 1\]
(cf. \emph{Weierstrass, B. M.} 1858, p. 215).

VII. \emph{The characteristic function of a real orthogonal form has only simple elementary divisors.}

All the theorems developed here about the characteristic function of an orthogonal form also hold for the determinant of the pencil \(rQ-P\), where \(P\) and \(Q\) denote any two orthogonal forms.

If in formula \Go{en-q-F12-11-9}{(9.)}, \Go{en-F12-s11}{§ 11} we use the symmetric form \(S = E\) and take the substitution \(U\) to be a proper real orthogonal substitution, then, as I will show in the next section, we can take a real orthogonal form for \(G\). Then \(U_1\) and \(U_2\) are real forms too, and hence \(T_2\) is also real. Moreover, since the characteristic function of the form \(U_1\) in the variables \(x_\mu\), \(y_\mu\) \((\mu = 1, \ldots m)\) is \((r+1)^m\) and decomposes into \(m\) simple elementary divisors, \(U_1\) is similar to the form \(-E_1\). Thus there is a substitution \(P_1\) satisfying the equation \(P_1^{-1}(-E_1)P_1 = U_1\), so that \(U_1 = -E_1\) and hence, by formula \Go{en-q-F12-11-8}{(8.)}, \Go{en-F12-s11}{§ 11}., \(T_1 = 0\). Therefore
\[T_h = G'((2hH_1)^{-1}+T_2)G,\]
\NFolio{F12}{54}where we can choose a real form for \(H_1\). If, then, we put
\[G'(2H_1)^{-1}G = H, \quad G'T_2G = T,\]
\(H\) and \(T\) are real alternating forms, and we have
\[R = \lim \frac{h(E-T)-H}{h(E+T)+H}. \tag{6.}\]

\Head{\SecMark{F12-s13}{§ 13. Similar orthogonal forms}§ 13. Similar orthogonal forms.}
Let \(A\) be a form whose characteristic function \(\varphi(r)\) vanishes at more than one value, let \(a\) be a root of multiplicity \(m\) of the equation \(\varphi(r) = 0\), and let \((r-a)^m = \varphi_1(r)\) and \(\varphi(r) = \varphi_1(r)\varphi_2(r)\). Let \(\psi(A) = 0\) be the equation of lowest degree that \(A\) satisfies, let \(a\) be a root of multiplicity \(k\) of the equation \(\psi(r) = 0\), and let \((r-a)^k = \psi_1(r)\) and \(\psi(r) = \psi_1(r)\psi_2(r)\). Then by \Go{en-F12-s3}{§ 3} the leading term in the expansion in ascending powers of \(r-a\)\FA{q-F12-13-1}
\[(rE-A)^{-1} = \sum A_\lambda(r-a)^{\lambda-1}\tag{1.}\]
is \(A_{-k+1}(r-a)^{-k}\). Since by \Go{en-F12-s3}{§ 3}, IX. the coefficients of this series are polynomials in \(A\), they commute with \(A\) and with one another. Composing both sides of equation \Go{en-q-F12-13-1}{(1.)} with \(rE-A = (r-a)E-(A-aE)\) gives
\[E = \sum(A_\lambda-A_{\lambda+1}(A-aE))(r-a)^\lambda,\]
and hence\FA{q-F12-13-2}
\[A_\lambda = A_{\lambda+1}(A-aE) \qquad (\lambda \gtrless 0), \tag{2.}\]
\[A_0-E = A_1(A-aE). \tag{3.}\]
Applying these repeatedly, if \(\lambda\) is a positive number, we get\FA{q-F12-13-4}
\[A_{-\lambda} = A_0(A-aE)^\lambda, \tag{4.}\]
\[A_0-E = A_\lambda(A-aE)^\lambda,\tag{5.}\]
and hence
\[A_\lambda A_{-\lambda} = A_\lambda A_0(A-aE)^\lambda = A_0A_\lambda(A-aE)^\lambda = A_0(A_0-E).\]
If we put \(\lambda = k\) (or \(> k\)), then \(A_{-k} = 0\) and hence\Fn{The following investigation of the form \(A_0\) can also be carried out very simply with the help of formula \Go{en-q-F12-3-4}{(4.)} \Go{en-F12-s3}{§ 3}.}\FA{q-F12-13-6}
\[A_0^2-A_0 = 0. \tag{6.}\]
In series \Go{en-q-F12-13-1}{(1.)} all the coefficients of the negative powers, \(A_{-k+1}, \ldots A_0\), are nonzero. For if one of them were zero, then \NFolio{F12}{55}by \Go{en-q-F12-13-2}{(2.)} all the preceding ones would have to vanish as well. Now if \(\psi_0(A_0) = 0\) is the equation of lowest degree that \(A_0\) satisfies, then by equation \Go{en-q-F12-13-6}{(6.)} \(\psi_0(r)\) is a divisor of \(r(r-1)\). Since we do not have \(A_0 = 0\), neither do we have \(\psi_0(r) = r\). Furthermore, by \Go{en-q-F12-13-4}{(4.)},
\[0 = A_{-k} = A_0(A-aE)^k.\]
So if \(\psi_0(r) = r-1\), and thus \(A_0-E = 0\), then we would have \((A-aE)^k = 0\), and consequently, by \Go{en-F12-s3}{§ 3}, VI., the characteristic function of \(A-aE\) would be \(r^n\) and that of \(A\) would be \((r-a)^n\), whereas we have assumed that \(\varphi(r)\) vanishes at more than one value. Thus \Go{en-q-F12-13-6}{(6.)} is the equation of lowest degree that \(A_0\) satisfies.

Since the coefficients of series \Go{en-q-F12-13-1}{(1.)} are polynomials in \(A\), let \(A_0 = f(A)\). Then \(A_{-k} = f(A)(A-aE)^k = 0\), whereas for \(\varkappa < k\) the form \(A_{-\varkappa} = f(A)(A-aE)^\varkappa\) does not vanish. Thus \(f(r)(r-a)^k\) is divisible by \(\psi(r) = (r-a)^k\psi_2(r)\), and consequently \(f(r)\) by \(\psi_2(r)\). On the other hand \(f(a)\) is not zero, for otherwise even for \(\varkappa < k\) the function \(f(r)(r-a)^\varkappa\) would be divisible by \(\psi(r)\). Since \(\varphi_2(r)\) is zero at the same values as \(\psi_2(r)\), \(f(r)\) vanishes at the roots of the \((n-m)\)\textsuperscript{th}-degree equation \(\varphi_2(r) = 0\), but not at the root \(a\) of the \(m\)\textsuperscript{th}-degree equation \(\varphi_1(r) = 0\). So by \Go{en-F12-s3}{§ 3}, II. the characteristic function \(\varphi_0(r)\) of the form \(A_0 = f(A)\) is divisible by exactly the \((n-m)\)\textsuperscript{th} power of \(r\). But \(\varphi_0(r)\) vanishes only at values for which \(\psi_0(r) = 0\) as well, hence only at \(r = 0\) and 1. Consequently \(\varphi_0(r) = (r-1)^mr^{n-m}\), and so \(f(a) = 1\). Thus the determinant of the form \(rE-A_0\) is divisible by \(r^{n-m}\), but by the rule for forming \(\psi_0(r) = (r-1)r\) its first minors are all divisible by \(r^{n-m-1}\). Hence its second minors are all divisible by \(r^{n-m-2}\), and so on, and consequently the highest order of a nonzero minor in the determinant of \(A_0\) is \(m\). In the same way we can show that this order in the determinant of \(E-A_0\) is \(n-m\). Therefore \(A_0\) and \(E-A_0\) are equivalent to the forms
\[E_1 = \sum_1^m x_\mu y_\mu, \quad E_2 = \sum_{m+1}^n x_\nu y_\nu,\]
or can be put in the form
\[\begin{aligned}A_0 &= \sum_1^m(p_{1\mu}x_1+\cdots+p_{n\mu}x_n)(q_{\mu 1}y_1+\cdots+q_{\mu n}y_n),\\ E-A_0 &= \sum_{m+1}^n(p_{1\nu}x_1+\cdots+p_{n\nu}x_n)(q_{\nu 1}y_1+\cdots+q_{\nu n}y_n).\end{aligned}\]
Adding these equations, if we put
\[\sum p_{\alpha\beta}x_\alpha y_\beta = P, \quad \sum q_{\alpha\beta}x_\alpha y_\beta = Q,\]
we get
\[E = PQ, \quad Q = P^{-1}.\]
\NFolio{F12}{56}Consequently
\[A_0 = PE_1P^{-1}, \quad E-A_0 = PE_2P^{-1}.\]
Since \(A\) commutes with \(A_0\), by \Go{en-F12-s7}{§ 7}, II.
\[B = P^{-1}AP\]
also commutes with
\[E_1 = P^{-1}A_0P, \quad E_2 = P^{-1}(E-A_0)P.\]
Of the forms
\[E_1B = B_1, \quad E_2B = B_2,\]
the first, then, contains only the variables \(x_\mu\), \(y_\mu\) \((\mu = 1, \ldots m)\), by \Go{en-F12-s5}{§ 5}, II., and the other only \(x_\nu\), \(y_\nu\) \((\nu = m+1, \ldots n)\). Thus
\[B = EB = (E_1+E_2)B = E_1B+E_2B\]
is a decomposable form. But now
\[\begin{aligned} B_1 &= E_1B = P^{-1}A_0PP^{-1}AP = P^{-1}A_0AP, \\ B_2 &= E_2B = P^{-1}(E-A_0)PP^{-1}AP = P^{-1}(E-A_0)AP. \end{aligned}\]
Hence the characteristic function of \(B_1\) equals that of \(A_0A = Af(A)\). Since \(rf(r)\) vanishes at the roots of the equation \(\varphi_2(r) = 0\) but is \(a\) at \(r = a\), we thus have
\[|rE-B_1| = (r-a)^m r^{n-m}.\]
Moreover, since \(rE-B_1\) is decomposable into \((rE_1-B_1)+rE_2\), we have
\[|rE-B_1| = |rE_1-B_1||rE_2| = |rE_1-B_1|r^{n-m},\]
and hence
\[|rE_1-B_1| = (r-a)^m = \varphi_1(r).\]

The characteristic function of \(B\), like that of the similar form \(A\), is \(\varphi(r)\). Now since \(B\) is decomposable into \(B_1+B_2\), we have
\[\varphi(r) = \varphi_1(r)\varphi_2(r) = |rE_1-B_1||rE_2-B_2|,\]
and hence
\[|rE_2-B_2| = \varphi_2(r).\]
If in particular \(A_0\) is a symmetric form, then (by the familiar theorem on decomposing a quadratic form into a sum of squares) we can put
\[\begin{aligned} A_0 &= \sum(p_{1\mu}x_1+\cdots+p_{n\mu}x_n)(p_{1\mu}y_1+\cdots+p_{n\mu}y_n), \\ E-A_0 &= \sum(p_{1\nu}x_1+\cdots+p_{n\nu}x_n)(p_{1\nu}y_1+\cdots+p_{n\nu}y_n).\end{aligned}\]
\NFolio{F12}{57}Thus \(P^{-1} = Q = P'\), so \(P\) is an orthogonal substitution. If \(A_0\) is real, we can choose \(P\) to be real too. For since a quadratic form in whose determinant the highest order of a nonzero minor is \(m\) can always be turned into a sum of \(m\) real squares with positive or negative signs, we can choose \(P\) so that
\[p_{1\mu}, \quad p_{2\mu}, \quad \ldots \quad p_{n\mu}\]
are all purely imaginary for those values of \(\mu\) for which they are not all real. But since \(P\) is an orthogonal form, this is impossible, for otherwise we would not have
\[p_{1\mu}^2+\cdots+p_{n\mu}^2 = 1.\]

If \(A\) is an orthogonal form \(R\) for which the determinant of \(E+R\) vanishes, and \(a = -1\), then passing to the conjugate forms in equation\FA{q-F12-13-7}
\[\frac{E}{rE-R} = \sum A_\lambda(r+1)^{\lambda-1}\tag{7.}\]
gives
\[\frac{E}{rE-R'} = \sum A'_\lambda(r+1)^{\lambda-1}.\]
Now we can take \(r\) so close to \(-1\) that \(\frac{1}{r}\) also lies in the neighborhood of this point. Replacing \(r\) by \(\frac{1}{r}\) and multiplying the numerator and denominator on the left-hand side by \(R\), we get
\[\frac{R}{R-rE} = \sum A'_\lambda(r+1)^{\lambda-1}r^{-\lambda},\]
or
\[\frac{E}{r}-\frac{E}{rE-R} = \sum A'_\lambda(r+1)^{\lambda-1}r^{-\lambda-1}.\]
If \(\lambda\) is a negative number \(-\varkappa\) or a positive number, then in the expansion of \((r+1)^{-\varkappa-1}r^{\varkappa-1}\) or \((r+1)^{\lambda-1}r^{-\lambda-1}\) in ascending powers of \(r+1\) the \((-1)\)\textsuperscript{st} power does not occur. If \(\lambda = 0\), the expansion of \(\frac{1}{r(r+1)}\) begins with \(-\frac{1}{r+1}\). Comparing the last expansion with \Go{en-q-F12-13-7}{(7.)} therefore gives \(A'_0 = A_0\). Thus \(A_0\) is a symmetric form, and we can choose an orthogonal substitution for \(P\). An orthogonal form \(R\) whose characteristic function vanishes at \(r = -1\) can thus \NFolio{F12}{58}be decomposed by an orthogonal substitution \(P\) into two forms, of whose characteristic functions one is not zero at \(r = -1\), while the other vanishes only at \(r = -1\). Thus in formula \Go{en-q-F12-11-9}{(9.)}, \Go{en-F12-s11}{§ 11}, if \(S = E\) and \(U = R\), we can choose an orthogonal substitution for \(G\).

With the help of these developments I now want to derive a theorem about two similar orthogonal forms \(R\) and \(S\), which Mr. \emph{Schläfli} has already stated for real forms (this Journal, vol. 65, p. 185). If the determinant of \(E+R\), and hence that of \(E+S\), is not zero, then we can find two alternating forms \(T\) and \(U\) such that
\[R = \frac{E-T}{E+T}, \quad S = \frac{E-U}{E+U}.\]
By hypothesis the two pencils
\[rE-\frac{E-T}{E+T}, \quad rE-\frac{E-U}{E+U}\]
are equivalent to each other, and therefore so are the pencils equivalent to them,
\[r(E+T)-(E-T), \quad r(E+U)-(E-U).\]
But since these pencils have conjugate basic forms, by \Go{en-F12-s6}{§ 6}, \Go{en-F12-s1}{1}. they can be transformed into one another by cogredient substitutions; that is, we can choose \(G\) so that
\[G'(r(E+T)-(E-T))G = r(E+U)-(E-U),\]
and hence, at \(r = -1\),
\[G'G = E.\]
Thus \(G\) is an orthogonal substitution.

But if the determinant of \(rE-R\), and hence that of \(rE-S\), vanishes at \(r = -1\) to the \(m\)\textsuperscript{th} order, then we can find two orthogonal substitutions \(P\) and \(Q\) such that
\[P'RP = R_1+R_2, \quad Q'SQ = S_1+S_2,\]
where \(R_1\) and \(S_1\) are similar orthogonal forms in the variables \(x_\mu\), \(y_\mu\) \((\mu = 1, \ldots m)\) whose characteristic function vanishes only at \(r = -1\), while \(R_2\) and \(S_2\) are such forms in the variables \(x_\nu\), \(y_\nu\) \((\nu = m+1, \ldots n)\) whose characteristic function is not zero at \(r = -1\). Thus there are two orthogonal substitutions \(G_1\) and \(G_2\), the first of which transforms \(-R_1\) into \(-S_1\) and the other \(R_2\) into \(S_2\). So if we put \(P(G_1+G_2)Q^{-1} = G\), then \(G'RG = S\), and \(G\), as the product of three orthogonal forms, is again an orthogonal form.

\emph{If two orthogonal forms are similar, then they are also congruent and can be transformed into each other by orthogonal substitutions.}

\NFolio{F12}{59}\Head{\SecMark{F12-s14}{§ 14. Complex numbers}§ 14. Complex numbers.}
From the algorithm for composing forms, that is, systems of \(n^2\) quantities arranged in \(n\) rows and \(n\) columns, we can derive countless other algorithms. Several independent forms \(E\), \(E_1\), \(\ldots\) \(E_m\) constitute a \emph{system of forms} if the products of any two of them can be expressed as linear combinations of the forms of the system. If then \(A = \sum a_\varkappa E_\varkappa\) and \(B = \sum b_\varkappa E_\varkappa\), we can put \(AB\) in the form \(\sum c_\varkappa E_\varkappa\). Particularly remarkable are those systems of real forms in which the determinant of \(\sum a_\varkappa E_\varkappa\) cannot vanish for real values\Fn{Instead of requiring the coefficients to be real, we can impose other restrictions on them, for example, that they be integers or polynomials with integer coefficients in certain irrationalities.} of \(a\), \(a_1\), \(\ldots\) \(a_m\) unless all these coefficients are zero. In this case the form \(\sum a_\varkappa E_\varkappa\) is called a \emph{number complex} or, alternatively, a \emph{complex number}, \(E\), \(E_1\), \(\ldots\) \(E_m\) are called the \emph{units}, and the determinant of the form is called the \emph{norm} of the complex number. Since the norm of a product equals the product of the norms of the factors, under these hypotheses a product cannot vanish unless one of its factors is zero.

Conversely, we can also use this property to define a system of complex numbers. For let \(A = \sum a_\varkappa E_\varkappa\) be a form of the system whose determinant is zero. If then \(\psi(A) = 0\) is the equation of lowest degree that \(A\) satisfies, the characteristic function of this form, and hence also \(\psi(r)\), vanishes at \(r = 0\). If \(\psi(r) = r\chi(r)\), then \(\chi(A)\), as a polynomial in \(A\) with real coefficients, belongs to the system of forms under consideration and does not vanish, since \(\chi(r)\) is of lower degree than \(\psi(r)\). On the other hand, \(A\chi(A) = \psi(A) = 0\). If the system of forms under consideration has the property that a product cannot vanish unless one of its factors is zero, this equation implies that \(A = 0\). Thus if the determinant of a form of the system is zero, the form itself must vanish.

It is easy to construct all possible systems of complex numbers. Let \(E\), \(E_1\), \(\ldots\) \(E_m\) be the independent units of such a system, let \(A = \sum a_\varkappa E_\varkappa\) be any number of the system, and let \(\psi(A) = 0\) be the equation of lowest degree that \(A\) satisfies. Then \(\psi(r)\) must be of the first \NFolio{F12}{60}or second degree. For otherwise we could factor \(\psi(r)\) and, correspondingly, \(\psi(A)=0\) into (real) factors of the first or second degree, and a product would vanish without any of its factors being zero (\emph{Hoüel, Théorie des quantités complexes \textup{[Theory of Complex Quantities]}, num.} 402). If \(\psi(r)\) is of the first degree, then \(\psi(A)=A-aE=0\), so \(A=aE\). If \(\psi(r)\) is of the second degree without being decomposable into (real) factors of the first degree, then
\[\psi(A)=A^2-2pA+(p^2+q^2)E=0,\]
so that if we put \(A=pE+qJ\), we have \(J^2=-E\). We can therefore think of the units as chosen so that, except for \(E\), they each satisfy the equation\FA{q-F12-14-1}
\[X^2=-E.\tag{1.}\]
Then the square of the determinant of \(X\) is \((-1)^n\), so, since the coefficients of this form are assumed to be real, \(n\) is even as soon as \(m>0\).

If \(m=1\) and \(J\) is a form satisfying equation \Go{en-q-F12-14-1}{(1.)}, then, since \(E\) and \(J\) commute, any two of the numbers \(aE+bJ\) commute too \emph{(ordinary complex numbers)}. For example, for \(n=2\) one such system of forms is
\[E=xy+x'y',\quad J=xy'-x'y.\]
For since \(E\) is a symmetric and \(J\) an alternating unit, the conjugate form of \(A=aE+bJ\) is \(A'=aE-bJ\), and hence
\[AA'=(a^2+b^2)E.\]
Thus the square of the determinant of \(A\) is \((a^2+b^2)^2\), so this determinant can vanish only if \(a=b=0\), that is, if \(A=0\). If \(a^2+b^2=1\), the complex number \(aE+bJ\) is an orthogonal form.

Next, equation \Go{en-q-F12-14-1}{(1.)} shows that \(m\) cannot equal 2. For otherwise the product \(E_1E_2\) would have to be expressible as a linear combination of the three units \(E\), \(E_1\), \(E_2\),
\[E_1E_2=aE+bE_1+cE_2.\]
Multiplying by \(E_2\) would therefore give
\[-E_1=aE_2+bE_1E_2-cE,\]
and eliminating \(E_1E_2\) would then give
\[(ab-c)E+(b^2+1)E_1+(bc+a)E_2=0,\]
so by the independence of the three units we would have \(b^2+1=0\), even though \(b\) is a real number.

\NFolio{F12}{61}Now let \(m>2\), and let \(E_\varkappa\) and \(E_\lambda\) be two units that are independent of each other and of \(E\) and satisfy equation \Go{en-q-F12-14-1}{(1.)}. Then the complex numbers \(E_\varkappa+E_\lambda\) and \(E_\varkappa-E_\lambda\), like all the others, satisfy equations of the first or second degree. But because the three units \(E\), \(E_\varkappa\), \(E_\lambda\) are independent, those equations cannot be of the first degree. So let
\[\begin{aligned}(E_\varkappa+E_\lambda)^2+a(E_\varkappa+E_\lambda)+bE&=0,\\(E_\varkappa-E_\lambda)^2+a'(E_\varkappa-E_\lambda)+b'E&=0\end{aligned}\]
be the equations of the second degree that these forms satisfy. Adding them gives, by equation \Go{en-q-F12-14-1}{(1.)},
\[(a+a')E_\varkappa+(a-a')E_\lambda+(b+b'-4)E=0,\]
so by the independence of the three units \(a=a'=0\). The first of the above equations therefore reduces to
\[(E_\varkappa+E_\lambda)^2+bE=0,\]
or, if we put \(2-b=2s_{\varkappa\lambda}=2s_{\lambda\varkappa}\), to
\[E_\varkappa E_\lambda+E_\lambda E_\varkappa=2s_{\varkappa\lambda}E.\]
If we put \(s_{\varkappa\varkappa}=-1\), this equation remains valid for \(\varkappa=\lambda\) as well.

Now if \(u_1,\ldots u_m\) are indeterminate (real) numbers and
\[U=\sum\limits_{\varkappa}{}_1^m u_\varkappa E_\varkappa\]
is a complex number, then
\[U^2=\sum u_\varkappa u_\lambda E_\varkappa E_\lambda=(\sum s_{\varkappa\lambda}u_\varkappa u_\lambda)E\]
cannot vanish unless \(u_1,\ldots u_m\) are all zero. Consequently the quadratic form \(\sum s_{\varkappa\lambda}u_\varkappa u_\lambda\) is a definite form with nonzero determinant, and since \(s_{\varkappa\varkappa}=-1\), it is a negative form. It can therefore be transformed by a (real) linear substitution
\[u_\varkappa=\sum\limits_{\lambda}a_{\varkappa\lambda}v_\lambda\]
into a sum of \(m\) negative squares,
\[\sum s_{\varkappa\lambda}u_\varkappa u_\lambda=-\sum v_\lambda^2.\]
If we now put\FA{q-F12-14-2}
\[J_\lambda=\sum\limits_{\varkappa}a_{\varkappa\lambda}E_\varkappa, \tag{2.}\]
then
\[U=\sum u_\varkappa E_\varkappa=\sum v_\lambda J_\lambda,\]
\NFolio{F12}{62}and therefore
\[U^2=(-\sum v_\lambda^2)E=\sum v_\varkappa v_\lambda J_\varkappa J_\lambda,\]
so that
\[J_\varkappa^2=-E,\quad J_\varkappa J_\lambda=-J_\lambda J_\varkappa. \tag{3.}\]

With these equations it is easy to show that \(m\) cannot be greater than 3. For if \(J_1\), \(J_2\), \(J_\varkappa\) are three distinct units from \Go{en-q-F12-14-2}{(2.)}, then
\[\begin{gathered}(J_1J_2J_\varkappa)^2=J_1J_2(J_\varkappa J_1)J_2J_\varkappa=-J_1J_2(J_1J_\varkappa)J_2J_\varkappa\\=+J_1^2J_2J_\varkappa J_2J_\varkappa=-J_2J_\varkappa J_2J_\varkappa=+J_2^2J_\varkappa^2=E,\end{gathered}\]
and hence
\[(J_1J_2J_\varkappa+E)(J_1J_2J_\varkappa-E)=0.\]
Consequently, since one of the two factors must vanish,
\[J_1J_2J_\varkappa=\pm E,\]
from which, on multiplying by \(J_\varkappa\), we get
\[J_1J_2=\mp J_\varkappa.\]
We are still free to choose the signs of the units \(J_\varkappa(\varkappa=3,\penalty300 4,\penalty300 \ldots m)\); let us choose them so that the upper sign holds in these equations. If \(m>3\), then we would have \(J_1J_2=-J_3=-J_4\), whereas \(J_3\) and \(J_4\) are supposed to be independent.

The case \(m=3\), on the other hand, is possible. For the units
\[\begin{aligned}E&=xy+x_1y_1+x_2y_2+x_3y_3,\\J_1&=xy_1-x_1y+x_2y_3-x_3y_2,\\J_2&=xy_2-x_2y+x_3y_1-x_1y_3,\\J_3&=xy_3-x_3y+x_1y_2-x_2y_1\end{aligned}\]
satisfy the equations
\[\begin{gathered}\begin{array}{ccc}J_1^2=-E,&J_2^2=-E,&J_3^2=-E,\\J_2J_3=-J_3J_2=-J_1,&J_3J_1=-J_1J_3=-J_2,&J_1J_2=-J_2J_1=-J_3,\end{array}\\J_1J_2J_3=E.\end{gathered}\]

Moreover, since \(J_1\), \(J_2\), \(J_3\) are alternating forms, the conjugate form of \(A=aE+\sum a_\varkappa J_\varkappa\) is \(A'=aE-\sum a_\varkappa J_\varkappa\). Their product is
\[AA'=(aE)^2-(\sum a_\varkappa J_\varkappa)^2=a^2E-a_1^2J_1^2-\cdots-a_1a_2(J_1J_2+J_2J_1)-\cdots,\]
so
\[AA'=(\sum_0^3 a_\mu^2)E.\]
\NFolio{F12}{63}Thus the square of the determinant of \(A\) is \((\sum a_\mu^2)^4\), so the determinant can vanish only if \(a_\mu=0\) \((\mu=0,\penalty300 1,\penalty300 2,\penalty300 3)\), that is, if \(A=0\). If \(\sum a_\mu^2=1\), then \(AA'=E\) and so \(A\) is an orthogonal form.

We have thus reached the result that, apart from the real numbers \((m=0)\), the imaginary numbers \((m=1)\), and the quaternions \((m=3)\), there are no other complex numbers in the sense defined above.

Zurich, May 1877.

\UnitStart{F13}{1}{1878b. Adjoint Linear Differential Expressions}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 85 (1878), pp.~185–213}
\NFolio{F13}{185}\ChapTitle{On Adjoint Linear Differential Expressions}
\Center{(By Mr. \emph{G. Frobenius} in Zurich.)}
\ShortRule
In his investigations of the second variation of single integrals, \emph{Jacobi} arrived at several theorems on linear differential expressions that have been derived and developed further by many others, notably by \emph{Hesse} (this Journal, vol. 54, p. 227)\Fn{The earlier literature can be found in \emph{Hesse} (loc. cit.), the more recent literature in Mr. \emph{Mayer}, this Journal, vol. 69, p. 238. Cf. also \emph{Horner}, Quarterly Journal No. 55, (1876, Oct.) p. 218.}. The calculations these proofs require are sometimes cumbersome, but they can be avoided altogether if we define the differential expression usually called, following Mr. \emph{Fuchs} (this Journal, vol. 76, p. 183), the \emph{adjoint} of another, not by its formal representation but by its characteristic property of making a certain bilinear differential expression an exact differential. This approach also readily gives the relations, first stated by \emph{Clebsch}, among the constants entering the reduced form of the second variation, relations that \emph{Hesse} had given only in a rather undeveloped form. I will first derive the theorems I have mentioned for ordinary differential expressions, then briefly indicate how they apply to transforming the second variation, and finally extend some of them to partial differential expressions.

\Head{\SecMark{F13-s1}{§ 1. On the composition of linear differential expressions}§ 1. On the composition of linear differential expressions.}
If \(A_0\), \(A_1\), \(\ldots\) \(A_n\) are fixed (given) functions and \(u\) is an indeterminate function of \(x\), I call the expression\FA{q-F13-1-1}
\[A_0u+A_1Du+A_2D^2u+\cdots+A_nD^nu\tag{1.}\]
a (homogeneous) linear differential expression and denote it by \(A(u)\) or simply by \(A\). In the latter case, then, \(A\) denotes the expression itself, while in the former it is an operator symbol. If we replace the function \(u\) in the expression \(A(u)\) by a linear differential expression \(B(u)\), we get another linear differential expression \(A(B(u))\), \NFolio{F13}{186}which I call the \emph{composition} of \(A\) and \(B\) (in that order) and denote by \(AB(u)\) or simply by \(AB\) (cf. this Journal, vol. 80, p. 321). Its order is the sum of the orders of \(A\) and \(B\).

I. \emph{The coefficient of the highest derivative in a composite differential expression is the product of the coefficients of the highest derivatives in its parts.}

A number of consequences follow from this simple observation. A differential expression is called (identically) zero if all its coefficients are zero. If we compose several differential expressions, none of which is zero, we get a differential expression that does not vanish. For by the theorem above, the coefficient of the highest derivative is nonzero. Thus if a composite differential expression vanishes, one of its parts must be zero. If \(AB=0\) and \(A\) is not zero, then \(B=0\). If \(ABC=0\) and neither \(A\) nor \(C\) is zero, then \(B=0\). If \(AC=BC\) (or \(CA=CB\)) and \(C\) is not zero, then \(A=B\). If, for example, \(DA=DB\) (where \(D\) is the differentiation symbol), then \(A=B\).

A linear differential expression in the indeterminate function \(u\) whose coefficients are linear differential expressions in another indeterminate function \(v\) is called a \emph{bilinear differential expression} and is denoted by \(A(u,v)\). It is called \emph{symmetric} if \(A(u,\penalty300 v)=A(v,\penalty300 u)\), and \emph{alternating} if \(A(u,\penalty300 v)=-A(v,\penalty300 u)\). The sum of the orders of the derivatives of \(u\) and \(v\) multiplied together in a given term of \(A(u,v)\) is called the \emph{dimension} of that term.

\Head{\SecMark{F13-s2}{§ 2. Definition of adjoint linear differential expressions}§ 2. Definition of adjoint linear differential expressions.}
If \(A(u)\) denotes the differential expression \Go{en-q-F13-1-1}{(1.)}, then\FA{q-F13-2-2}
\[(A_0u)-D(A_1u)+D^2(A_2u)-\cdots+(-1)^nD^n(A_nu)\tag{2.}\]
is called the \emph{adjoint differential expression} of \(A\) and will always be denoted below by \(A'(u)\) or \(A'\). We will make little use of this definition, however, and will instead define the adjoint differential expression by a characteristic property of it. Since that property forms the basis of the investigations that follow, we will briefly derive it.

We start from the familiar formula, easily \NFolio{F13}{187}verified,
\[D\sum\limits_{\lambda}{}_0^{\nu-1}(-1)^{\nu-1-\lambda}D^{\lambda}u\ldotp D^{\nu-1-\lambda}v=vD^{\nu}u-u(-1)^{\nu}D^{\nu}v,\tag{\(\alpha\).}\]
on which the method of integration by parts rests. The differential expression \(vD^{\nu}u-u(-1)^{\nu}D^{\nu}v\) is thus the exact differential of a bilinear differential expression
\[P_{\nu}(u,v)=\sum\limits_{\lambda}{}_0^{\nu-1}(-1)^{\nu-1-\lambda}D^{\lambda}u\ldotp D^{\nu-1-\lambda}v,\tag{\(\beta\).}\]
whose terms are all of the \((\nu-1)\)\textsuperscript{th} dimension and have coefficients \(+1\) and \(-1\) in alternation. Replacing \(v\) in (\(\alpha\).) by the product \(A_{\nu}v\) gives
\[v(A_{\nu}D^{\nu}u)-u((-1)^{\nu}D^{\nu}(A_{\nu}v))=DP_{\nu}(u,A_{\nu}v).\tag{\(\gamma\).}\]
If the bilinear differential expression \(P_{\nu}(u,A_{\nu}v)\), which is of the \((\nu-1)\)\textsuperscript{th} order in both \(u\) and \(v\), is arranged by derivatives of \(u\) and \(v\), the highest dimension that occurs is the \((\nu-1)\)\textsuperscript{th}, and the terms of that dimension have coefficients \(+A_{\nu}\) and \(-A_{\nu}\) in alternation.

I will call the differential expression\FA{q-F13-2-3}
\[\sum\limits_{\nu}{}_1^nP_{\nu}(u,A_{\nu}v)=\sum\limits_{\nu}{}_1^n\sum\limits_{\lambda}{}_0^{\nu-1}(-1)^{\nu-1-\lambda}D^{\lambda}u\ldotp D^{\nu-1-\lambda}(A_{\nu}v)=\sum\limits_{\lambda,\mu}(-1)^{\mu}D^{\lambda}u\ldotp D^{\mu}(A_{\lambda+\mu+1}v)\tag{3.}\]
the \emph{bilinear concomitant} of the expression \(A(u)\)\Fn{If the coefficients of \(A\) are single-valued functions of the complex variable \(x\) in a certain region, then as \(x\) traverses a closed curve lying within that region, \(n\) independent integrals \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) of the differential equation \(A=0\) undergo a linear substitution with constant coefficients. One can then choose \(n\) independent integrals \(v_0\), \(v_1\), \(\ldots\) \(v_{n-1}\) of the differential equation \(A'=0\) so that along this path they undergo the transposed substitution and are thus contragredient to the quantities \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) (this Journal, vol. 76, p. 194 and p. 267). This is why \(A'\) is called the associated or adjoint expression of \(A\). (This observation gives at once, for example, the theorems that Mr. \emph{Jürgens}, this Journal, vol. 80, p. 150, derived on the fundamental systems of adjoint differential equations.) The expression \(A(u,v)\) may thus be compared with the algebraic objects that Mr. \emph{Aronhold} called intermediate forms and Mr. \emph{Sylvester} called concomitants. That is why I call it the bilinear concomitant.} and denote it by \(A(u,v)\). It is of the \((n-1)\)\textsuperscript{th} order in both \(u\) and \(v\), and the highest dimension that occurs is likewise \emph{only} the \((n-1)\)\textsuperscript{th}. The terms of the \((n-1)\)\textsuperscript{th} dimension have coefficients \(+A_n\) and \(-A_n\) in alternation. The coefficients of both \(A'(u)\) and \(A(u,v)\) are linear differential expressions in the coefficients of \(A(u)\).

\NFolio{F13}{188}Summing equation (\(\gamma\).) over \(\nu\) gives the relation\Fn{\emph{Jacobi}, this Journal, vol. 32, p. 189.}\FA{q-F13-2-4}
\[vA(u)-uA'(v)=DA(u,v)\tag{4.}\]
between the differential expressions \Go{en-q-F13-1-1}{(1.)}, \Go{en-q-F13-2-2}{(2.)}, and \Go{en-q-F13-2-3}{(3.)}. Conversely, if \(A(u)\) and \(B(u)\) are two differential expressions such that \(vA(u)-uB(v)\) is the derivative of a bilinear differential expression \(C(u,v)\), then \(B(u)=A'(u)\) and \(C(u,\penalty300 v)=A(u,\penalty300 v)\). For if we subtract equation \Go{en-q-F13-2-4}{(4.)} from the equation
\[vA(u)-uB(v)=DC(u,v),\]
we get
\[u(A'(v)-B(v))=D(C(u,v)-A(u,v)).\tag{\(\delta\).}\]
If we take any fixed function for \(v\), then \(C(u,\penalty300 v)-A(u,\penalty300 v)\) is a homogeneous linear differential expression in \(u\). If it were not identically zero and the highest derivative of \(u\) actually occurring in it were the \(m\)\textsuperscript{th}, then the highest derivative of \(u\) actually occurring in its derivative would be the \((m+1)\)\textsuperscript{th}. By equation (\(\delta\).) we would thus have \(m+1=0\), yet \(m\) cannot be negative.

\Head{\SecMark{F13-s3}{§ 3. The reciprocity of adjoint differential expressions}§ 3. The reciprocity of adjoint differential expressions.}
All the properties of the adjoint differential expression can readily be read off from the characteristic property \Go{en-q-F13-2-4}{(4.)}, which we can now use to define it. It immediately gives \emph{Lagrange}'s theorem that the adjoint expression of \(A'\) is \(A\).

If, further, on introducing a new independent variable \(x'\) in place of \(x\), the expression \(A\) becomes (the linear differential expression) \(P\), \(A'\) becomes \(Q\), and \(A(u,v)\) becomes \(R(u,v)\), then
\[vP(u)-uQ(v)=\frac{dR(u,v)}{dx'}\frac{dx'}{dx};\]
or, if we multiply by \(\frac{dx}{dx'}\) and replace \(v\) by \(v\frac{dx'}{dx}\),
\[vP(u)-uQ\left(v\frac{dx'}{dx}\right)\frac{dx}{dx'}=\frac{d}{dx'}R\left(u,v\frac{dx'}{dx}\right).\]
The adjoint differential expression of \(P(u)\) is therefore \(Q\left(u\frac{dx'}{dx}\right)\frac{dx}{dx'}\), and its bilinear concomitant is \(R\left(u,v\frac{dx'}{dx}\right)\).

\NFolio{F13}{189}If \(B\) is a linear differential expression, \(B'\) its adjoint, and \(B(u,v)\) its bilinear concomitant, then
\[vB(u)-uB'(v)=DB(u,v).\]
Replacing \(v\) by \(A'(v)\) gives
\[A'(v)\ldotp B(u)-uB'A'(v)=DB(u,A'(v)).\]
Replacing \(u\) by \(B(u)\) in equation \Go{en-q-F13-2-4}{(4.)} gives
\[vAB(u)-B(u)\ldotp A'(v)=DA(B(u),v).\]
Adding these equations gives
\[vAB(u)-uB'A'(v)=D[A(B(u),v)+B(u,A'(v))].\]
It follows that:

I. \emph{If \(P=AB\), then \(P'=B'A'\), and}
\[P(u,v)=A(B(u),v)+B(u,A'(v)).\]
Repeated application of this theorem gives the more general result that the adjoint expression of \(ABC\ldots\) is \(\ldots C'B'A'\).

II. \emph{If a differential expression is composed of several expressions, its adjoint is composed of their adjoints in reverse order.}

Since I will refer to this theorem often, I will call it the \emph{reciprocity theorem}. (Cf. this Journal, vol. 76, p. 263 and p. 277; vol. 77, p. 257; vol. 80, p. 328.)

The following theorem of \emph{Hesse} (this Journal, vol. 54, p. 232) is immediately apparent both from the characteristic equation \Go{en-q-F13-2-4}{(4.)} and from the formal representations \Go{en-q-F13-2-2}{(2.)} and \Go{en-q-F13-2-3}{(3.)}:

III. \emph{The adjoint linear differential expression (and the bilinear concomitant) of a sum is equal to the sum of the adjoint linear differential expressions (and the bilinear concomitants) of the individual summands.}

The reciprocity theorem and \emph{Hesse}'s theorem make it easy to find the adjoint of a differential expression, whatever form it is given in. The adjoint expression of \(au\), where \(a\) denotes a fixed function of \(x\), is \(au\), and that of \(Du\) is \(-Du\). Thus the adjoint expression of \(a\ldotp A(u)\) is \(A'(au)\), and that of \(DA(u)\) is \(-A'D(u)\).

There are two ways to form the adjoint of a bilinear differential expression \(A(u,v)\): either take \(v\) as \NFolio{F13}{190}the indeterminate function and give \(u\) a fixed value, or take \(u\) as indeterminate. Let \(A'(u,v)\) be the adjoint expression of \(A(u,v)\) in the former sense. If we now put a fixed function in place of \(u\) in equation \Go{en-q-F13-2-4}{(4.)} and take the adjoint expressions on both sides, we get the formula\FA{q-F13-3-5}
\[vA(u)-A(uv)=-A'(u,Dv).\tag{5.}\]
If we take for \(u\) an integral \(\frac{1}{c_0}\) of the differential equation \(A(u)=0\) and replace \(v\) by \(c_0v\), we find
\[A(v)=A'\left(\frac{1}{c_0},Dc_0v\right);\]
or, if we introduce the notation
\[A'\left(\frac{1}{c_0},v\right)=A_1(v),\]
we have
\[A(v)=A_1D(c_0v).\]
In the same way we can put the \((n-1)\)\textsuperscript{th}-order differential expression \(A_1(v)\) in the form
\[A_1(v)=A_2D(c_1v),\]
where \(\frac{1}{c_1}\) is an integral of the differential equation \(A_1(v)=0\) and \(A_2(v)\) is a differential expression of the \((n-2)\)\textsuperscript{th} order. Continuing in this way, we finally put the expression \(A\) in the form
\[A(u)=c_nDc_{n-1}Dc_{n-2}\ldots c_2Dc_1Dc_0u,\tag{6.}\]
in which it is composed entirely of first-order differential expressions. By the reciprocity theorem, its adjoint expression is
\[A'(u)=(-1)^nc_0Dc_1Dc_2\ldots c_{n-2}Dc_{n-1}Dc_nu.\tag{7.}\]

\Head{\SecMark{F13-s4}{§ 4. Differential expressions equal to their adjoints}§ 4. Differential expressions equal to their adjoints.}
By the reciprocity theorem, the adjoint differential expression of \(A'A(u)\) is \(A'A(u)\), and if \(a\) is a fixed function of \(x\), that of \(A'aA(u)\) is \(A'aA(u)\)\Fn{The adjoint differential expression of \(A'DA(u)\) is \(-A'DA(u)\).}.

Conversely, let \(P(u)\) be any differential expression of the \(m\)\textsuperscript{th} order equal to its adjoint. If the coefficient of the highest \NFolio{F13}{191}derivative in \(P\) is \(p\), then in \(P'\) it is \((-1)^mp\). If \(P=P'\) is to hold, then \(m\) must be even (\(=2n\)). Let \(P_0(u)\), \(P_1(u)\), \(\ldots\) \(P_n(u)\) be \(n+1\) arbitrarily chosen differential expressions, with \(P_{\nu}(u)\) of the \(\nu\)\textsuperscript{th} order. Let \(q\) be the coefficient of \(D^nu\) in \(P_n(u)\) and let \(p_n\) be determined by the equation
\[p=(-1)^nq^2p_n.\]
Then in the expression \(P'_np_nP_n(u)\) the coefficient of \(D^{2n}u\) is \(p\), so the expression
\[P(u)-P'_np_nP_n(u)\]
is at most of the \((2n-1)\)\textsuperscript{th} order. But since it is equal to its adjoint and hence of even order, it can be at most of the \((2n-2)\)\textsuperscript{th} order (cf. \emph{Hesse}, this Journal, vol. 54, p. 234). Let \(p'\) be the coefficient of \(D^{2n-2}u\) in that expression and \(q'\) that of \(D^{n-1}u\) in \(P_{n-1}\). If
\[p'=(-1)^{n-1}q'^2p_{n-1},\]
then
\[P(u)-P'_np_nP_n(u)-P'_{n-1}p_{n-1}P_{n-1}(u)\]
is a differential expression equal to its adjoint and of at most the \((2n-4)\)\textsuperscript{th} order. Continuing the calculation in this way, we finally bring \(P\) to the form\Fn{In much the same way, any expression equal to the negative of its adjoint can be brought into the form
\[\pm P'_np_nDp_nP_n(u)\pm P'_{n-1}p_{n-1}Dp_{n-1}P_{n-1}(u)+\cdots\pm P'_0p_0Dp_0P_0(u)\]
(\emph{Jacobi}, this Journal, vol. 32, p. 196).}\FA{q-F13-4-8}
\[P(u)=P'_np_nP_n(u)+P'_{n-1}p_{n-1}P_{n-1}(u)+\cdots+P'_0p_0P_0(u).\tag{8.}\]
If, for example, \(P_{\nu}(u)=D^{\nu}u\), and hence \(P'_{\nu}(u)=(-1)^{\nu}D^{\nu}u\), we see from this that every differential expression equal to its adjoint can be brought into the form\FA{q-F13-4-9}
\[P(u)=p_0u-Dp_1Du+D^2p_2D^2u-\cdots+(-1)^nD^np_nD^nu\tag{9.}\]
(\emph{Jacobi}, this Journal, vol. 17, p. 71).

Since \emph{Jacobi}, whenever one has wanted to prove that an expression is equal to its adjoint, one has tried, conversely, to put it in this form. But since this is usually impossible without lengthy calculations, and since, moreover, as its generalization \Go{en-q-F13-4-8}{(8.)} already shows, this form is only an inessential feature of such differential expressions, I will make no use of it in what follows.

\NFolio{F13}{192}In the form \Go{en-q-F13-4-8}{(8.)} or \Go{en-q-F13-4-9}{(9.)}, a differential expression equal to its adjoint can be represented by rational operations and differentiation. More important, though, is \emph{Jacobi}'s discovery that every such differential expression can be brought by integration into the form \(A'A(u)\), or into the form \(A'aA(u)\) if it is to be done in real form.

With the reciprocity theorem, \emph{Jacobi}'s proof of this theorem can be given in the following simple way:

Let \(P(u)\) be an expression of the \(2n\)\textsuperscript{th} order equal to its adjoint, and let \(P(u,v)\) be its bilinear concomitant. Then\FA{q-F13-4-10}
\[vP(u)-uP(v)=DP(u,v).\tag{10.}\]
The left-hand side changes sign when we interchange \(u\) and \(v\). Hence
\[DP(u,v)=D(-P(v,u)),\]
and consequently by \Go{en-F13-s1}{§ 1}
\[P(u,v)=-P(v,u).\]

I. \emph{If a differential expression is equal to its adjoint, its bilinear concomitant is alternating}\Fn{If a differential expression is equal to the negative of its adjoint, its bilinear concomitant is symmetric.}.

Thus \(P(u,v)\) vanishes when \(u=v\). If we take for \(v\) in equation \Go{en-q-F13-4-10}{(10.)} an integral \(\frac{1}{c_0}\) of the differential equation \(P(v)=0\), we get
\[P(u)=c_0DP\left(u,\frac{1}{c_0}\right).\]
Since the \((2n-1)\)\textsuperscript{th}-order differential expression \(P\left(u,\frac{1}{c_0}\right)\) vanishes for \(u=\frac{1}{c_0}\), it can be brought (\Go{en-F13-s3}{§ 3}.) into the form \(P_1D(c_0u)\), where \(P_1(u)\) is a differential expression of the \((2n-2)\)\textsuperscript{th} order. Consequently
\[P(u)=c_0DP_1Dc_0u.\]
Taking the adjoint expressions on both sides gives, by the reciprocity theorem,
\[P(u)=c_0DP'_1Dc_0u,\]
and hence
\[c_0DP'_1Dc_0u=c_0DP_1Dc_0u,\]
\NFolio{F13}{193}so that by \Go{en-F13-s1}{§ 1}
\[P'_1=P_1.\]
If \(\frac{1}{c_1}\) is now an integral of the differential equation \(P_1=0\), then
\[P_1(u)=c_1DP_2Dc_1u,\]
where \(P_2\) is a differential expression of the \((2n-4)\)\textsuperscript{th} order equal to its adjoint. Continuing in this way brings the given expression to the form
\[P(u)=c_0Dc_1Dc_2\ldots Dc_{n-1}DcDc_{n-1}\ldots c_2Dc_1Dc_0u.\]
Since the coefficient \(p\) of the highest derivative in a composite differential expression \(P\) is the product of the coefficients of the highest derivatives in its parts,
\[p=c_0c_1\ldots c_{n-1}cc_{n-1}\ldots c_1c_0=c(c_0c_1\ldots c_{n-1})^2.\]
Thus if the coefficients of \(P\) are all real and only real integrals have been used in the transformation, \(c\) has the same sign as \(p\). Let \(a\) be any function with the same sign as \((-1)^np\), and let
\[c=(-1)^nac_n^2.\]
If we then set
\[c_nDc_{n-1}\ldots c_1Dc_0u=A(u),\tag{6.}\]
we have
\[A'(u)=(-1)^nc_0Dc_1\ldots c_{n-1}Dc_n(u),\tag{7.}\]
and therefore
\[P(u)=A'aA(u).\tag{11.}\]
The simplest choice is \(a=\pm1\), or, if we are not dealing with real expressions, \(a=1\). But if the coefficient of the highest derivative in \(A\) is to be one, we must choose\FA{q-F13-4-12}
\[a=(-1)^np.\tag{12.}\]

\Head{\SecMark{F13-s5}{§ 5. A new proof of Jacobi's theorem}§ 5. A new proof of \emph{Jacobi}'s theorem.}
It follows from equation \Go{en-q-F13-5-11}{(11.)} that all \(n\) integrals of the differential equation \(A=0\) also satisfy the differential equation \(P=0\). But, as we will see, they are not just any \(n\) integrals of \(P=0\): they must satisfy certain conditions. It is difficult, \NFolio{F13}{194}however, to find these conditions in their simplest form by the method we have just followed\Fn{One way to do so is indicated in Remark I to \Go{en-F13-s6}{§ 6}.}. I will therefore derive \emph{Jacobi}'s theorem in another way, in which those relations follow at once.

If we replace \(v\) in equation \Go{en-q-F13-2-4}{(4.)} by \(aA(v)\), we get, using the notation \Go{en-q-F13-5-11}{(11.)},
\[aA(v)A(u)-uP(v)=DA(u,aA(v)).\]
Interchanging \(u\) and \(v\) and subtracting the new equation from the original gives
\[vP(u)-uP(v)=D(A(u,aA(v))-A(v,aA(u))).\]
It follows not only that the differential expression \(P\) is equal to its adjoint, but also that its bilinear concomitant is
\[P(u,v)=A(u,aA(v))-A(v,aA(u)).\]
But the right-hand side of this equation vanishes if \(u\) and \(v\) are any two integrals of the differential equation \(A=0\). Thus \(P(u,v)=0\) must hold if \(u\) and \(v\) both satisfy the differential equation \(A=0\).

Now, conversely, let \(P\) be any differential expression of the \(2n\)\textsuperscript{th} order equal to its adjoint. Then, as shown above, its bilinear concomitant \(P(u,v)\) is alternating. I claim that we can find \(n\) independent integrals of the differential equation \(P=0\), any two of which make the expression \(P(u,v)\) vanish. For let \(a_0\), \(a_1\), \(\ldots\) \(a_{2n-1}\) be any \(2n\) independent integrals of \(P=0\), and let
\[P(a_{\alpha},a_{\beta})=a_{\alpha\beta}.\]
Since \(P(u,v)\) is alternating, \(a_{\alpha\beta}=-a_{\beta\alpha}\) and \(a_{\alpha\alpha}=0\). And since, by equation \Go{en-q-F13-4-10}{(10.)},
\[DP(a_{\alpha},a_{\beta})=a_{\beta}P(a_{\alpha})-a_{\alpha}P(a_{\beta})=0,\]
\(a_{\alpha\beta}\) is a constant. Now let \(x_0\), \(x_1\), \(\ldots\) \(x_{2n-1}\) and \(y_0\), \(y_1\), \(\ldots\) \(y_{2n-1}\) be arbitrary constants, and let
\[u=\sum\limits_{\alpha}{}_0^{2n-1}a_{\alpha}x_{\alpha},\quad v=\sum\limits_{\beta}{}_0^{2n-1}a_{\beta}y_{\beta}\]
be any two integrals of the differential equation \(P=0\). Then
\[P(u,v)=\sum\limits_{\alpha\beta}a_{\alpha\beta}x_{\alpha}y_{\beta}=Z\]
is an alternating bilinear form. In the next section I will give \NFolio{F13}{195}several ways to find \(n\) independent rows of values\FA{q-F13-5-13}
\[x_0^{(\nu)},\quad x_1^{(\nu)},\quad\ldots\quad x_{2n-1}^{(\nu)}\qquad(\nu=0,1,\ldots n-1),\tag{13.}\]
any two of which make the form \(Z\) vanish. Then
\[u_{\nu}=\sum\limits_{\alpha}{}_0^{2n-1}x_{\alpha}^{(\nu)}a_{\alpha}\qquad(\nu=0,1,\ldots n-1)\]
are \(n\) independent integrals of the differential equation \(P=0\) that satisfy the equation \(P(u,v)=0\) in pairs.\Fn{To define the \(n\) independent functions \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\), in addition to the \(\frac{n(n-1)}{2}\) equations \(P(u_{\mu},u_{\nu})=0\) (\(\mu,\penalty300 \nu=0,\penalty300 1,\penalty300 \ldots n-1\)) we need not all \(n\) equations \(P(u_{\nu})=0\) (\(\nu=0,\penalty300 1,\penalty300 \ldots n-1\)), but only one of them, say \(P(u_0)=0\).}

Given, however, any \(n\) independent functions \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\), we can form a differential equation \(A=0\) of the \(n\)\textsuperscript{th} order that they satisfy. If the coefficient of the highest derivative in \(A\) is to be one, then\FA{q-F13-5-14}
\[A(u)=\sum\pm u_0u'_1\ldots u_{n-1}^{(n-1)}u^{(n)}:\sum\pm u_0u'_1\ldots u_{n-1}^{(n-1)}.\tag{14.}\]

If, further, all integrals of a differential equation \(A=0\) of the \(n\)\textsuperscript{th} order satisfy a differential equation \(P=0\) of the \(2n\)\textsuperscript{th} order, we can put \(P\) in the form
\[P=BA,\]
where \(B\) is a differential expression of the \(n\)\textsuperscript{th} order (cf. this Journal, vol. 76, p. 257). If \(B'\) is the adjoint expression of \(B\) and \(B(u,v)\) its bilinear concomitant, then
\[vB(u)-uB'(v)=DB(u,v).\]
Replacing \(u\) by \(A(u)\) gives
\[vP(u)-A(u)B'(v)=DB(A(u),v).\]
Interchanging \(u\) and \(v\) and subtracting the new equation from the original gives
\[vP(u)-uP(v)-A(u)B'(v)+A(v)B'(u)=D[B(A(u),v)-B(A(v),u)],\]
or, by \Go{en-q-F13-4-10}{(10.)},
\[A(v)B'(u)-A(u)B'(v)=D[B(A(u),v)-B(A(v),u)-P(u,v)]=DC(u,v).\]

By its construction, the expression \(C(u,v)\) vanishes if we put in place of \(u\) and \(v\) any two of the functions \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\), which individually make \(A(u)\) vanish and in pairs make \(P(u,v)\) vanish. Its \NFolio{F13}{196}derivative is \(A(v)B'(u)-A(u)B'(v)\) and thus is at most of the \(n\)\textsuperscript{th} order in \(u\) and \(v\). Hence \(C(u,v)\) can be at most of the \((n-1)\)\textsuperscript{th} order in \(u\) and \(v\) (\Go{en-F13-s1}{§ 1}). But if the \((n-1)\)\textsuperscript{th}-order differential expression \(C(u_{\nu},v)\) vanishes for \(n\) independent functions \(v=u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\), it must vanish identically. Consequently, no matter what fixed function we put in place of \(v\), the expression \(C(u,v)\), which in \(u\) is of the \((n-1)\)\textsuperscript{th} order, must vanish for \(u=u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) and hence identically. Thus
\[A(v)B'(u)-A(u)B'(v)=0,\]
or
\[\frac{B'(u)}{A(u)}=\frac{B'(v)}{A(v)}\]
is an expression independent of the choice of the indeterminate function \(u\), that is, a fixed function \(a\). But if
\[B'(u)=aA(u),\]
then by the reciprocity theorem
\[B(u)=A'(au),\]
and therefore\FA{q-F13-5-11}
\[P(u)=A'aA(u).\tag{11.}\]
If we take for \(A\) the expression \Go{en-q-F13-5-14}{(14.)}, in which the coefficient of the highest derivative is one, we must choose the function \Go{en-q-F13-4-12}{(12.)} for \(a\).

\Head{\SecMark{F13-s6}{§ 6. A lemma on alternating bilinear forms}§ 6. A lemma on alternating bilinear forms.}
To complete the proof just given, it remains to show how to find \(n\) independent rows of values \Go{en-q-F13-5-13}{(13.)} that make the alternating bilinear form
\[Z=\sum\limits_{\alpha,\beta}{}_0^{2n-1}a_{\alpha\beta}x_{\alpha}y_{\beta}\]
vanish in pairs. The simplest way is to find them one at a time. Choose the quantities
\[x_0^{(0)},\quad x_1^{(0)},\quad\ldots\quad x_{2n-1}^{(0)}\]
arbitrarily (but not all zero). Since \(Z\) is alternating, they satisfy the linear equation
\[\sum\limits_{\alpha}(\sum\limits_{\beta}a_{\alpha\beta}x_{\beta}^{(0)})x_{\alpha}=0.\]
For \(x_0^{(1)}\), \(x_1^{(1)}\), \(\ldots\) \(x_{2n-1}^{(1)}\) take any second solution of this equation independent of the first, and so on. If we have already found \(m\) independent \NFolio{F13}{197}rows of values
\[x_0^{(\mu)},\quad x_1^{(\mu)},\quad\ldots\quad x_{2n-1}^{(\mu)}\qquad(\mu=0,1,\ldots m-1)\]
satisfying the \(m\) linear equations
\[\sum\limits_{\alpha}(\sum\limits_{\beta}a_{\alpha\beta}x_{\beta}^{(\mu)})x_{\alpha}=0,\]
then \(x_0^{(m)}\), \(x_1^{(m)}\), \(\ldots\) \(x_{2n-1}^{(m)}\) must be a new solution of these equations, independent of those \(m\). Now \(m\) homogeneous linear equations in \(2n\) unknowns have at least \(2n-m\) independent solutions, so there is room for another \(2n-2m\) besides the \(m\) already known, hence at least 2, as long as \(m<n\).

Before explaining a \emph{second} method for finding the quantities \Go{en-q-F13-5-13}{(13.)}, I will prove that the determinant \(|a_{\alpha\beta}|\) is nonzero. The bilinear differential expression
\[P(u,v)=\sum p_{\varkappa\lambda}D^{\varkappa}uD^{\lambda}v\]
is of the \((2n-1)\)\textsuperscript{th} order in \(u\) and \(v\). Since it contains no term of dimension higher than the \((2n-1)\)\textsuperscript{th}, \(p_{\varkappa\lambda}=0\) if \(\varkappa+\lambda>2n-1\). The determinant \(|p_{\varkappa\lambda}|\) therefore reduces to a single term
\[|p_{\varkappa\lambda}|=(-1)^np_{2n-1,0}p_{2n-2,1}\cdots p_{0,2n-1},\]
or, since the terms of the \((2n-1)\)\textsuperscript{th} dimension are alternately \(+p\) and \(-p\), to
\[|p_{\varkappa\lambda}|=p^{2n}.\]
Moreover, we have
\[a_{\alpha\beta}=P(a_{\alpha},a_{\beta})=\sum\limits_{\varkappa,\lambda}p_{\varkappa\lambda}a_{\alpha}^{(\varkappa)}a_{\beta}^{(\lambda)},\]
and hence
\[|a_{\alpha\beta}|=|p_{\alpha\beta}|\ldotp|a_{\alpha}^{(\varkappa)}|^2=(p^n\ldotp|a_{\alpha}^{(\varkappa)}|)^2.\]
The determinant of the bilinear form \(Z\) is thus nonzero.\Fn{It follows that there are no more than \(n\) independent rows of values \Go{en-q-F13-5-13}{(13.)} that make \(Z\) vanish in pairs (cf. this Journal, vol. 82, p. 256).} By linear substitutions we can therefore reduce \(Z\) to the form
\[Z=\sum\limits_{\nu}{}_0^{n-1}X_{\nu}Y'_{\nu}-X'_{\nu}Y_{\nu},\]
where \(X_{\nu}\), \(X'_{\nu}\) (\(\nu=0,\penalty300 1,\penalty300 \ldots n-1\)) are \(2n\) independent homogeneous linear functions of \(x_0\), \(x_1\), \(\ldots\) \(x_{2n-1}\), and \(Y_{\nu}\), \(Y'_{\nu}\) denote the same functions of \(y_0\), \(y_1\), \(\ldots\) \(y_{2n-1}\). The quantities \Go{en-q-F13-5-13}{(13.)} thus meet the stated conditions if they satisfy the \(n\) linear equations \(X_{\nu}=0\), which \NFolio{F13}{198}do indeed have \(2n-n\) independent solutions, or, more generally (\emph{Clebsch}, this Journal, vol. 55, p. 344), if they are determined from the \(n\) equations
\[X'_{\mu}=\sum\limits_{\nu}{}_0^{n-1}c_{\mu\nu}X_{\nu}\quad(\mu=0,1,\ldots n-1),\]
where
\[c_{\mu\nu}=c_{\nu\mu}\]
are \(\frac{n(n+1)}{2}\) arbitrary constants.

Finally, a \emph{third} way to find \(n\) integrals \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) that satisfy the equation \(P(u,v)=0\) in pairs is this. Let \(x'\) be a nonsingular point for the differential equation \(P=0\), and let \(e_{\alpha}\) be its integral whose expansion in the neighborhood of \(x'\) begins with
\[e_{\alpha}=\frac{(x-x')^{\alpha}}{1\ldotp2\ldots\alpha}+e_{\alpha,2n}(x-x')^{2n}+\cdots\qquad(\alpha=0,1,\ldots2n-1).\]
Then \(e_{\alpha}^{(\varkappa)}\) (\(\alpha,\penalty300 \varkappa=0,\penalty300 1,\penalty300 \ldots2n-1\)) at \(x=x'\) is 0 or 1 according as \(\alpha\) differs from or equals \(\varkappa\). Since the expression
\[P(e_{\alpha},e_{\beta})=\sum\limits_{\varkappa,\lambda}p_{\varkappa\lambda}e_{\alpha}^{(\varkappa)}e_{\beta}^{(\lambda)}\]
is constant, it is unchanged when the variable \(x\) is given the value \(x'\). Hence it equals the value of \(p_{\alpha\beta}\) at \(x=x'\), and is thus zero if \(\alpha+\beta>2n-1\).

Hence \(e_n\), \(e_{n+1}\), \(\ldots\) \(e_{2n-1}\) satisfy the equation \(P(u,v)=0\) in pairs, and so do any two linear combinations of them. Thus we may take as \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) any \(n\) independent integrals whose expansions in powers of \(x-x'\) begin with no power lower than the \(n\)\textsuperscript{th}.

Remark I. The relations among the constants \Go{en-q-F13-5-13}{(13.)} were found by \emph{Clebsch}, while their simplest form had escaped \emph{Hesse}. Given the importance of \emph{Hesse}'s work, it may be of interest to know exactly what he overlooked.

Let \(u_0=\frac{1}{c_0}\) be an integral, and hence also a multiplier, of the differential equation \(P=0\). Then \(P(u)=c_0DQ_1(u)\), where the \((2n-1)\)\textsuperscript{th}-order differential expression \(Q_1(u)\) vanishes for \(u=\frac{1}{c_0}\) and can therefore be put in the form \(Q_1(u)=P_1Dc_0u\). To reduce it further, we must not use just any second integral \(u_1\) of \(P=0\), but \NFolio{F13}{199}one for which \(Q_1=0\) as well. Then \(\frac{1}{c_1}=Dc_0u_1\) is an integral of \(P_1=0\), and so (\Go{en-F13-s4}{§ 4}) also a multiplier of \(P_1\) and consequently of \(Q_1\). Thus \(Q_1=c_1DQ_2\), and \(Q_2(u)=P_2Dc_1Dc_0u\). If \(u_2\) is then an integral of \(P=0\) independent of \(u_0\) and \(u_1\) for which \(Q_2=0\) as well, then \(\frac{1}{c_2}=Dc_1Dc_0u_2\) is an integral of \(P_2=0\), and hence also a multiplier of \(P_2\) and consequently of \(Q_2\). Thus \(Q_2=c_2DQ_3\) and so on.

The equation \(Q_1(u_1)=0\) is a relation between \(u_0\) and \(u_1\); the equation \(Q_2(u_2)=0\) splits into two relations among \(u_0\), \(u_1\), \(u_2\); \(Q_3(u_3)=0\) into three among \(u_0\), \(u_1\), \(u_2\), \(u_3\); and so on (\emph{Hesse}, vol. 54, p. 253). The reason \emph{Hesse}'s efforts to improve this rather opaque form of the relations failed was that he missed the peculiar composition of the differential expressions \(Q_1\), \(Q_2\), \(Q_3\), \(\ldots\). For the \((2n-m)\)\textsuperscript{th}-order expression \(Q_m\) can be put in the form
\[Q_m(u)=v_0P(u,u_0)+v_1P(u,u_1)+\cdots+v_{m-1}P(u,u_{m-1}),\]
where the ratios of the functions \(v_0\), \(v_1\), \(\ldots\) \(v_{m-1}\) are already determined by the fact that \(Q_m\) is only of the \((2n-m)\)\textsuperscript{th} order, so that on the right-hand side the coefficients of \(D^{2n-1}u\), \(D^{2n-2}u\), \(\ldots\) \(D^{2n-m+1}u\) must vanish. Up to a factor, then, \(Q_m\) is equal to
\[\begin{vmatrix}P(u,u_0)&P(u,u_1)&\ldots&P(u,u_{m-1})\\u_0&u_1&\ldots&u_{m-1}\\u_0^{(1)}&u_1^{(1)}&\ldots&u_{m-1}^{(1)}\\\dots&\dots&\dots&\dots\\u_0^{(m-2)}&u_1^{(m-2)}&\ldots&u_{m-1}^{(m-2)}\end{vmatrix},\]
and \(v_0\), \(v_1\), \(\ldots\) \(v_{m-1}\) are in the same ratios as the functions that I (this Journal, vol. 77, p. 250) have called the \emph{adjoints} of \(u_0\), \(u_1\), \(\ldots\) \(u_{m-1}\). They are therefore (loc. cit. p. 249) independent of one another. Now \(u_m\) must satisfy the equation \(Q_m(u)=0\), or we must have
\[v_0P(u_m,u_0)+v_1P(u_m,u_1)+\cdots+v_{m-1}P(u_m,u_{m-1})=0.\]
But since the quantities \(P(u_m,u_{\mu})\) are constants, the independence of \(v_0\), \(v_1\), \(\ldots\) \(v_{m-1}\) means that this equation requires
\[P(u_m,u_{\mu})=0,\quad(\mu=0,1,\ldots m-1;\;m=0,1,\ldots n-1).\]
This is the form \emph{Clebsch} gave to the relations.

\NFolio{F13}{200}Remark II. Let the coefficients of the \(m\)\textsuperscript{th}-order linear differential equation \(P=0\) be analytic functions defined in the neighborhood of a nonsingular point \(x_0\) by convergent series in ascending positive integer powers of \(x-x_0\). In what follows, a path \(L\) starting at \(x_0\) and returning to \(x_0\) will be called \emph{closed} only if the coefficients of \(P\) can be continued simultaneously through a strip (of finite width) that surrounds the path and closes on itself, without losing the character of rational functions, and along this path return to the original function elements. When \(x\) traverses such a path \(L\), \(m\) independent integrals \(a_0\), \(a_1\), \(\ldots\) \(a_{m-1}\) of the differential equation \(P=0\) turn into \(m\) independent linear combinations \(a'_0\), \(a'_1\), \(\ldots\) \(a'_{m-1}\) with constant coefficients, and thus undergo a linear substitution \(a_{\alpha}=\sum\limits_{\beta}k_{\alpha\beta}a'_{\beta}\), which I call the substitution \(K\) \emph{corresponding} to the path \(L\). If instead of the functions \(a_0\), \(a_1\), \(\ldots\) \(a_{m-1}\) we choose any \(m\) other independent integrals, they are linear combinations of the former (\(h_{\alpha0}a_0+\cdots+h_{\alpha,m-1}a_{m-1}\)), and hence along the path \(L\) they undergo a substitution \emph{similar} to the substitution \(K\). (\(H^{-1}KH\); cf. this Journal, vol. 84, p. 21 and 23.) Thus what corresponds to a closed path \(L\) is not a particular substitution but a whole \emph{class} of similar substitutions. Such a class is completely determined when its characteristic determinant, decomposed into elementary divisors, is given. For a linear differential equation, then, each closed path has a corresponding characteristic function that decomposes into definite elementary divisors.

Now let \(P(u)\) be a differential expression equal to its adjoint, and let us use the same notation as above. Along the closed path \(L\), let the integral \(u=\sum x_{\alpha}a_{\alpha}\) go over into \(u'=\sum x'_{\alpha}a_{\alpha}\) and the integral \(v=\sum y_{\alpha}a_{\alpha}\) into \(v'=\sum y'_{\alpha}a_{\alpha}\). Then the \(2n\) constants \(x'_{\alpha}\) are linear functions of the constants \(x_{\alpha}\), and the linear substitution taking the quantities \(x_{\alpha}\) into \(x'_{\alpha}\) is contragredient to the one that the \(2n\) integrals \(a_{\alpha}\) undergo along the path \(L\). For if \(a_{\alpha}=\sum\limits_{\beta}k_{\alpha\beta}a'_{\beta}\), then \(x'_{\beta}=\sum\limits_{\alpha}k_{\alpha\beta}x_{\alpha}\) and likewise \(y'_{\beta}=\sum\limits_{\alpha}k_{\alpha\beta}y_{\alpha}\). Now the bilinear expression is transformed as follows:
\[P(u,v)=\sum a_{\alpha\beta}x_{\alpha}y_{\beta}=Z\quad\text{into}\quad P(u',v')=\sum a_{\alpha\beta}x'_{\alpha}y'_{\beta}=Z'.\]
But since \(P(u,v)\) is a quantity independent of \(x\), it cannot change \NFolio{F13}{201}along the path \(L\), and hence \(Z=Z'\) must hold. Thus the linear substitution taking the quantities \(x_{\alpha}\) into \(x'_{\alpha}\) has the property of transforming into itself an alternating bilinear form in cogredient variables with nonvanishing determinant. Consequently (this Journal, vol. 84, p. 41) the elementary divisors of its characteristic function must pair off by equal degree and vanish at reciprocal values, except for those that vanish at the values \(\pm1\). But among the latter, those with an odd exponent must likewise occur in pairs. The characteristic determinant of the contragredient substitution \(K\) must therefore have the same properties (loc. cit. p. 25 and 21). This also follows from the fact that the substitution \(K\) transforms the reciprocal form of \(Z\) into itself.

\emph{The elementary divisors of the characteristic function corresponding to a closed path for a differential equation equal to [equal to the negative of] its adjoint must pair off by equal degree and vanish at reciprocal values, except for those that vanish at the values \(\pm1\) and have an even [odd] exponent.}

\Head{\SecMark{F13-s7}{§ 7. Transformation of a determinant}§ 7. Transformation of a determinant.}
Since the determinant of the functions \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) plays an important part in the calculus of variations, let us examine it a little more closely.

Let \(b_{\alpha\beta}\) be the coefficient of \(a_{\beta\alpha}\) in the nonvanishing \(2n\)\textsuperscript{th}-order determinant \(|a_{\alpha\beta}|\), divided by the entire determinant, and let
\[Y=\sum b_{\alpha\beta}x_{\alpha}y_{\beta}\]
be the adjoint form of \(Z\), hence likewise an alternating form. Further, let\FA{q-F13-7-15}
\[y_0^{(\nu)},\quad y_1^{(\nu)},\quad\ldots\quad y_{2n-1}^{(\nu)}\qquad(\nu=0,1,\ldots n-1)\tag{15.}\]
be \(n\) independent rows of values that make \(Y\) vanish in pairs. I claim that any two solutions of the \(n\) independent linear equations
\[\sum\limits_{\alpha}{}_0^{2n-1}y_{\alpha}^{(\nu)}x_{\alpha}=0\qquad(\nu=0,1,\ldots n-1)\tag{\(\varrho\).}\]
make the form \(Z\) vanish. For by the equations
\[\sum\limits_{\alpha,\beta}b_{\alpha\beta}y_{\alpha}^{(\mu)}y_{\beta}^{(\nu)}=0\qquad(\mu,\nu=0,1,\ldots n-1),\tag{\(\alpha\).}\]
the expressions
\[x_{\alpha}^{(\mu)}=\sum\limits_{\beta}b_{\alpha\beta}y_{\beta}^{(\mu)}\qquad(\alpha=0,1,\ldots2n-1;\;\mu=0,1,\ldots n-1)\tag{\(\sigma\).}\]
\NFolio{F13}{202}are \(n\) independent solutions of equations (\(\varrho\).), since
\[\sum\limits_{\alpha}x_{\alpha}^{(\mu)}y_{\alpha}^{(\nu)}=0\qquad(\mu,\nu=0,1,\ldots n-1)\tag{\(\beta\).}\]
holds. But solving equations (\(\sigma\).) gives
\[y_{\alpha}^{(\nu)}=\sum\limits_{\beta}a_{\alpha\beta}x_{\beta}^{(\nu)}.\tag{\(\tau\).}\]
Multiplying this equation by \(x_{\alpha}^{(\mu)}\) and summing over \(\alpha\) gives, by (\(\beta\).),
\[\sum\limits_{\alpha,\beta}a_{\alpha\beta}x_{\alpha}^{(\mu)}x_{\beta}^{(\nu)}=0.\tag{\(\gamma\).}\]
Since the \(n\) rows of values \(x_{\alpha}^{(\nu)}\) defined by equations (\(\sigma\).) are independent, and since the \(n\) independent linear equations (\(\varrho\).) in \(2n\) unknowns have no more than \(2n-n\) independent solutions, every solution is a linear combination of the \(n\) solutions (\(\sigma\).). But since, as formulas (\(\gamma\).) show, the \(n\) rows of values (\(\sigma\).) make the form \(Z\) vanish in pairs, any two linear combinations of them must have the same property, since \(Z\) is alternating. Thus the \(n\) rows of values \Go{en-q-F13-5-13}{(13.)} also make the form \(Z\) vanish in pairs if they are not given by formulas (\(\sigma\).) but are defined as any \(n\) independent solutions of equations (\(\varrho\).); that is, equations (\(\alpha\).) and (\(\beta\).) always imply equations (\(\gamma\).) (even without the help of equations (\(\sigma\).) or (\(\tau\).)). Likewise, equations (\(\gamma\).) and (\(\beta\).) imply equations (\(\alpha\).) (but it is not the case that (\(\alpha\).) and (\(\gamma\).) imply (\(\beta\).)). I have called two systems of quantities \Go{en-q-F13-5-13}{(13.)} and \Go{en-q-F13-7-15}{(15.)} linked by equations (\(\beta\).) \emph{adjoint} (this Journal, vol. 82, p. 238), and have shown that the \(n\)\textsuperscript{th}-order determinants of the one (\(x_{\alpha}^{(\nu)}\)) equal, up to a common nonzero factor, the complementary \(n\)\textsuperscript{th}-order determinants of the other (\(y_{\alpha}^{(\nu)}\)).

I. \emph{If \(n\) independent rows of values make an alternating bilinear form in \(2n\) pairs of variables with nonvanishing determinant vanish in pairs, then the \(n\) rows of quantities adjoint to them make the adjoint form vanish in pairs.}

By the extended multiplication theorem, the \(n\)\textsuperscript{th}-order determinant of the quantities
\[u_{\mu}^{(\nu)}=\sum\limits_{\alpha}{}_0^{2n-1}x_{\alpha}^{(\mu)}a_{\alpha}^{(\nu)}\qquad(\mu,\nu=0,1,\ldots n-1)\tag{\(\delta\).}\]
can be expanded into a sum of products, each consisting of an \(n\)\textsuperscript{th}-order determinant of the system \(a_{\alpha}^{(\nu)}\) and the corresponding determinant of the system \(x_{\alpha}^{(\nu)}\). By \emph{Laplace}'s theorem on determinants, \NFolio{F13}{203}the determinant\FA{q-F13-7-16}
\[\begin{vmatrix}y_0^{(0)}&y_1^{(0)}&\ldots&y_{2n-1}^{(0)}\\\dots&\dots&\dots&\dots\\y_0^{(n-1)}&y_1^{(n-1)}&\ldots&y_{2n-1}^{(n-1)}\\a_0&a_1&\ldots&a_{2n-1}\\\dots&\dots&\dots&\dots\\a_0^{(n-1)}&a_1^{(n-1)}&\ldots&a_{2n-1}^{(n-1)}\end{vmatrix}\tag{16.}\]
can be expanded into a sum of products, each consisting of an \(n\)\textsuperscript{th}-order determinant of the system \(a_{\alpha}^{(\nu)}\) and the complementary determinant of the system \(y_{\alpha}^{(\nu)}\). But since the \(n\)\textsuperscript{th}-order determinants of the system \(x_{\alpha}^{(\nu)}\) are in the same ratios as the complementary determinants of the system \(y_{\alpha}^{(\nu)}\), the \(n\)\textsuperscript{th}-order determinant \(|u_{\mu}^{(\nu)}|\) equals, up to a constant factor, the \(2n\)\textsuperscript{th}-order determinant \Go{en-q-F13-7-16}{(16.)}. The same result follows if we multiply \Go{en-q-F13-7-16}{(16.)} by a \(2n\)\textsuperscript{th}-order determinant whose first \(n\) rows consist of the quantities \(x_{\alpha}^{(\nu)}\) and whose last \(n\) rows consist of arbitrary constants \(c_{\alpha}^{(\nu)}\). What is particularly noteworthy about this transformation is that the constants \Go{en-q-F13-7-15}{(15.)} entering \Go{en-q-F13-7-16}{(16.)} need not be referred back to the constants \Go{en-q-F13-5-13}{(13.)} by equations (\(\beta\).), but can be defined independently by requiring that they make the alternating bilinear form \(Y\) vanish in pairs.

We get a system of quantities \Go{en-q-F13-7-15}{(15.)} in a particularly simple way if we choose for \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) the special system, mentioned at the end of \Go{en-F13-s6}{§ 6}, of \(n\) independent integrals none of whose expansions in powers of \(x-x'\) contains a power lower than the \(n\)\textsuperscript{th}. For if we put \(x=x'\) in (\(\delta\).), the left-hand side of the equation vanishes, so we satisfy equations (\(\beta\).) by taking for \(y_{\alpha}^{(\nu)}\) the value that \(a_{\alpha}^{(\nu)}\) takes at \(x=x'\) (\emph{Mayer}, this Journal, vol. 79, p. 257). The \(n\) rows of values found in this way are independent. For if all the \(n\)\textsuperscript{th}-order determinants of these quantities \(y_{\alpha}^{(\nu)}\) vanished, then the \(2n\)\textsuperscript{th}-order determinant \(|a_{\alpha}^{(\beta)}|\) would vanish at \(x=x'\), and \(x'\) would therefore be a singular value (essential or inessential) for the differential equation \(P=0\).

\Head{\SecMark{F13-s8}{§ 8. On the second variation of single integrals}§ 8. On the second variation of single integrals.}
Let
\[F=\int_{x_0}^{x_1}f(x,y,y^{(1)},\ldots y^{(m)})\,dx\]
be a definite integral containing an unknown function \(y\) and its derivatives \NFolio{F13}{204}up to the \(m\)\textsuperscript{th}, let \(u\) be an indeterminate function of \(x\) and \(\varepsilon\) a very small number, and let
\[\int_{x_0}^{x_1}f(x,y+\varepsilon u,y^{(1)}+\varepsilon u^{(1)},\ldots y^{(m)}+\varepsilon u^{(m)})\,dx=F+\varepsilon G+\frac{\varepsilon^2}{1\ldotp2}H+\cdots,\]
so that
\[G=\int_{x_0}^{x_1}R(u)\,dx,\quad H=\int_{x_0}^{x_1}S(u,u)\,dx,\quad\ldots,\]
where
\[R(u)=\sum\limits_{\nu}\frac{\partial f}{\partial y^{(\nu)}}D^{\nu}u,\quad S(u,v)=\sum\limits_{\mu,\nu}\frac{\partial^2f}{\partial y^{(\mu)}\partial y^{(\nu)}}D^{\mu}uD^{\nu}v,\quad\ldots\]
(cf. \emph{Hesse}, loc. cit. p. 227--229). If \(R'(u)\) is the adjoint expression of the linear differential expression \(R(u)\) and \(R(u,v)\) is its bilinear concomitant, then
\[vR(u)-uR'(v)=DR(u,v),\]
and therefore for \(v=1\) we have
\[R(u)=uR'(1)+DR(u,1),\]
where\FA{q-F13-8-17}
\[R'(1)=\sum(-1)^{\nu}D^{\nu}\left(\frac{\partial f}{\partial y^{(\nu)}}\right).\tag{17.}\]
Hence
\[G=\int_{x_0}^{x_1}R(u)\,dx=\int_{x_0}^{x_1}dR(u,1)+\int_{x_0}^{x_1}uR'(1)\,dx.\]

In the calculus of variations we infer from this that the integral \(F\) can have a maximum or minimum only for functions \(y\) that satisfy the differential equation \(R'(1)=0\), or\FA{q-F13-8-17s}
\[\frac{\partial f}{\partial y}-D\frac{\partial f}{\partial y^{(1)}}+D^2\frac{\partial f}{\partial y^{(2)}}-\cdots+(-1)^mD^m\frac{\partial f}{\partial y^{(m)}}=0.\tag{17*.}\]
In what follows, then, \(y\) will mean the function determined by this differential equation and the side conditions of the problem (\emph{Hesse}, loc. cit. p. 229).

If we take the function \(v\) as indeterminate in the \emph{symmetric} bilinear differential expression \(S(u,v)\), let \(S'(u,v)\) be its adjoint expression and \(S(u;v,w)\) its bilinear concomitant in \(v\) and \(w\). Both expressions are also linear in \(u\) (\Go{en-F13-s2}{§ 2}). Now if we interchange \(u\) and \(v\) in the equation
\[wS(u,v)-vS'(u,w)=DS(u;v,w)\tag{\(\alpha\).}\]
\NFolio{F13}{205}and subtract the original equation from the new one, we get, since \(S(u,\penalty300 v)=S(v,\penalty300 u)\),
\[vS'(u,w)-uS'(v,w)=D[S(v;u,w)-S(u;v,w)].\]
It follows that the expression \(S'(u,w)\), with a fixed function in place of \(w\) and with \(u\) taken as indeterminate, is identical to its adjoint\Fn{If \(S(u_1,\penalty300 u_2,\penalty300 \ldots u_k)\) is a differential expression linear (and homogeneous) in each of the indeterminate functions \(u_1\), \(u_2\), \(\ldots\) \(u_k\), we can first take \(u_{\alpha}\) alone as indeterminate and compute the adjoint expression \(S_{\alpha}(u_1,\ldots u_k)\); in that expression we can in turn take \(u_{\beta}\) alone as indeterminate and find the adjoint expression \(S_{\alpha\beta}\), and so on. The relations among the differential expressions \(S_{\alpha}\), \(S_{\alpha\beta}\), \(S_{\alpha\beta\gamma}\), \(\ldots\) can be found by the same procedure used to derive the particular theorem above.} (cf. the laborious proof by \emph{Hesse}, loc. cit. p. 233--239).

I. \emph{If \(S(u,v)\) is a symmetric bilinear differential expression and \(S'(u,v)\) is its adjoint when \(v\) is taken as indeterminate, then the expression \(S'(u,v)\), when \(u\) is taken as indeterminate, is identical to its adjoint.}

Putting \(w=1\), we find that the expression
\[S'(u,1)=P(u)=\sum\limits_{\mu,\nu}(-1)^{\nu}D^{\nu}\left(\frac{\partial^2f}{\partial y^{(\mu)}\partial y^{(\nu)}}D^{\mu}u\right)\tag{18.}\]
is therefore equal to its adjoint.\Fn{Since the adjoint expression of \(D^{\nu}u\) is \((-1)^{\nu}D^{\nu}u\), the adjoint of \((-1)^{\nu}D^{\nu}(f_{\mu\nu}D^{\mu}u)\) is, by the reciprocity theorem, \((-1)^{\mu}D^{\mu}(f_{\mu\nu}D^{\nu}u)\). We see again from this that the expression \(\sum(-1)^{\nu}D^{\nu}(f_{\mu\nu}D^{\mu}u)\) is equal to its adjoint, provided that \(f_{\mu\nu}=f_{\nu\mu}\).} Hence it is of even order (\(2n\)) and can be brought (\Go{en-F13-s5}{§ 5}) into the form
\[P(u)=A'aA(u).\tag{11.}\]
If we put \(v=aA(u)\) in the equation
\[vA(u)-uA'(v)=DA(u,v),\tag{4.}\]
we get
\[a(A(u))^2-uP(u)=DA(u,aA(u)).\]
If we also put \(u=v\) and \(w=1\) in equation (\(\alpha\).), then, since \(S'(u,1)\) is denoted by \(P(u)\), we get
\[S(u,u)-uP(u)=DS(u;u,1).\]
Subtracting the two equations finally gives
\[S(u,u)=D[S(u;u,1)-A(u,aA(u))]+a(A(u))^2,\]
and with it \emph{Jacobi}'s transformation of the second variation
\[H=\int_{x_0}^{x_1}S(u,u)\,dx=\int_{x_0}^{x_1}d[S(u;u,1)-A(u,aA(u))]+\int_{x_0}^{x_1}a(A(u))^2dx.\tag{19.}\]

\NFolio{F13}{206}When \(y\) denotes an indeterminate function, \Go{en-q-F13-8-17}{(17.)} is a nonlinear differential expression whose order is at most \(2m\). If we substitute for \(y\) a function of two independent variables \(x\) and \(h\) and differentiate with respect to \(h\), we get\FA{q-F13-8-20}
\[\frac{\partial R'(1)}{\partial h}=\sum\limits_{\mu,\nu}(-1)^{\nu}D^{\nu}\left(\frac{\partial^2f}{\partial y^{(\mu)}\partial y^{(\nu)}}\frac{\partial y^{(\mu)}}{\partial h}\right)=P\left(\frac{\partial y}{\partial h}\right).\tag{20.}\]

Since the order of the expression \(P(u)\) is \(2n\), it follows that \(R'(1)\) is also of the \(2n\)\textsuperscript{th} order in \(y\) (cf. the examples of \emph{Spitzer}, Sitzungsberichte der Wiener Akademie, 1854, p. 1014 and 1855, p. 41).

II. \emph{The order of the differential equation} \Go{en-q-F13-8-17s}{(17*.)} \emph{is always an even number.}

If \(y\) is its general integral with the \(2n\) arbitrary constants \(h_0\), \(h_1\), \(\ldots\) \(h_{2n-1}\), then the \(2n\) functions
\[a_{\alpha}=\frac{\partial y}{\partial h_{\alpha}}\qquad(\alpha=0,1,\ldots2n-1)\]
are linearly independent (\emph{Jacobi}, this Journal, vol. 23, p. 55 and 56) and, by the identity \Go{en-q-F13-8-20}{(20.)}, satisfy the linear differential equation \(P(u)=0\). If we form from them (\Go{en-F13-s6}{§ 6}) \(n\) independent integrals \(u_0\), \(u_1\), \(\ldots\) \(u_{n-1}\) that make the bilinear concomitant \(P(u,v)\) (\(=S(v;u,\penalty300 1)-S(u;v,\penalty300 1)\)) vanish in pairs, then the expression \(A(u)\) is given by equation \Go{en-q-F13-5-14}{(14.)} and the function \(a\) by \Go{en-q-F13-4-12}{(12.)}. If \(\frac{\partial^2f}{\partial y^{(m)2}}\) is nonzero, then the order of the differential equation \Go{en-q-F13-8-17s}{(17*.)} is \(2m\) and
\[a=\frac{\partial^2f}{\partial y^{(m)2}}.\]

\Head{\SecMark{F13-s9}{§ 9. On adjoint linear partial differential expressions}§ 9. On adjoint linear partial differential expressions.}
The relations between adjoint linear ordinary differential equations can be extended to partial differential equations as far as they do not concern the integrals.

If \(u\) and \(v\) are two functions of \(x_1\), \(\ldots\) \(x_n\), then by \Go{en-F13-s2}{§ 2}, (\(\alpha\).),
\[v\frac{\partial^{\nu_{\alpha}}u}{\partial x_{\alpha}^{\nu_{\alpha}}}-u(-1)^{\nu_{\alpha}}\frac{\partial^{\nu_{\alpha}}v}{\partial x_{\alpha}^{\nu_{\alpha}}}=\frac{\partial P}{\partial x_{\alpha}},\]
where
\[P=\sum\limits_{\lambda}{}_0^{\nu_{\alpha}-1}(-1)^{\nu_{\alpha}-1-\lambda}\frac{\partial^{\lambda}u}{\partial x_{\alpha}^{\lambda}}\frac{\partial^{\nu_{\alpha}-1-\lambda}v}{\partial x_{\alpha}^{\nu_{\alpha}-1-\lambda}}\]
\NFolio{F13}{207}is a bilinear differential expression in \(u\) and \(v\). If in this equation we replace
\[u\quad\text{by}\quad\frac{\partial^{\nu_{\alpha+1}+\cdots+\nu_n}u}{\partial x_{\alpha+1}^{\nu_{\alpha+1}}\ldots\partial x_n^{\nu_n}},\]
and
\[v\quad\text{by}\quad(-1)^{\nu_1+\cdots+\nu_{\alpha-1}}\frac{\partial^{\nu_1+\cdots+\nu_{\alpha-1}}v}{\partial x_1^{\nu_1}\ldots\partial x_{\alpha-1}^{\nu_{\alpha-1}}},\]
we get
\[\begin{gathered}(-1)^{\nu_1+\cdots+\nu_{\alpha-1}}\frac{\partial^{\nu_1+\cdots+\nu_{\alpha-1}}v}{\partial x_1^{\nu_1}\ldots\partial x_{\alpha-1}^{\nu_{\alpha-1}}}\frac{\partial^{\nu_{\alpha}+\cdots+\nu_n}u}{\partial x_{\alpha}^{\nu_{\alpha}}\ldots\partial x_n^{\nu_n}}-(-1)^{\nu_1+\cdots+\nu_{\alpha}}\frac{\partial^{\nu_1+\cdots+\nu_{\alpha}}v}{\partial x_1^{\nu_1}\ldots\partial x_{\alpha}^{\nu_{\alpha}}}\frac{\partial^{\nu_{\alpha+1}+\cdots+\nu_n}u}{\partial x_{\alpha+1}^{\nu_{\alpha+1}}\ldots\partial x_n^{\nu_n}}\\=\frac{\partial Q_{\alpha}}{\partial x_{\alpha}}.\end{gathered}\]
If we take in turn for \(\alpha\) the numbers \(1,\penalty300 2,\penalty300 \ldots n\) and add the corresponding equations, we get
\[v\frac{\partial^{\nu_1+\cdots+\nu_n}u}{\partial x_1^{\nu_1}\ldots\partial x_n^{\nu_n}}-u(-1)^{\nu_1+\cdots+\nu_n}\frac{\partial^{\nu_1+\cdots+\nu_n}v}{\partial x_1^{\nu_1}\ldots\partial x_n^{\nu_n}}=\frac{\partial Q_1}{\partial x_1}+\cdots+\frac{\partial Q_n}{\partial x_n}.\]
If, finally, we also replace \(v\) by the product of \(v\) and a fixed function \(A_{\nu_1\ldots\nu_n}\), we find
\[v\left(A_{\nu_1\ldots\nu_n}\frac{\partial^{\nu_1+\cdots+\nu_n}u}{\partial x_1^{\nu_1}\ldots\partial x_n^{\nu_n}}\right)-u\left((-1)^{\nu_1+\cdots+\nu_n}\frac{\partial^{\nu_1+\cdots+\nu_n}(A_{\nu_1\ldots\nu_n}v)}{\partial x_1^{\nu_1}\ldots\partial x_n^{\nu_n}}\right)=\frac{\partial R_1}{\partial x_1}+\cdots+\frac{\partial R_n}{\partial x_n},\]
where \(R_1\), \(\ldots\) \(R_n\) are bilinear differential expressions in \(u\) and \(v\).

If
\[A(u)=\sum A_{\nu_1\ldots\nu_n}\frac{\partial^{\nu_1+\cdots+\nu_n}u}{\partial x_1^{\nu_1}\ldots\partial x_n^{\nu_n}}\]
is a linear (partial) differential expression, then
\[A'(u)=\sum(-1)^{\nu_1+\cdots+\nu_n}\frac{\partial^{\nu_1+\cdots+\nu_n}(A_{\nu_1\ldots\nu_n}u)}{\partial x_1^{\nu_1}\ldots\partial x_n^{\nu_n}}\]
is called the \emph{adjoint} differential expression. Summing the last formula gives the relation\FA{q-F13-9-21}
\[vA(u)-uA'(v)=\sum\frac{\partial A_{\nu}(u,v)}{\partial x_{\nu}}\tag{21.}\]
between these two differential expressions, where \(A_{\nu}(u,v)\) (\(\nu=1,\penalty300 2,\penalty300 \ldots n\)) are \(n\) bilinear differential expressions in \(u\) and \(v\).

The significance of this equation is that, conversely, we can infer from it that \(A'(u)\) is the adjoint expression of \(A(u)\). \NFolio{F13}{208}This is all the more remarkable because the bilinear expressions \(A_\nu(u, v)\) are by no means determined, but can take many forms. The proof of the assertion rests on the following lemma:

I. \emph{If \(A_1,\penalty300  A_2,\penalty300  \ldots A_n\) are linear differential expressions in \(u\), then in the adjoint expression of}
\[\frac{\partial A_1}{\partial x_1}+\frac{\partial A_2}{\partial x_2}+\cdots+\frac{\partial A_n}{\partial x_n}\]
\emph{the coefficient of \(u\) is zero.}

If \(a\) is a fixed function of \(x_1, \ldots x_n\), then
\[\frac{\partial}{\partial x_1}\left(a\frac{\partial^{\nu_1+\nu_2+\ldots+\nu_n}u}{\partial x_1^{\nu_1}\partial x_2^{\nu_2}\ldots\partial x_n^{\nu_n}}\right) = \frac{\partial a}{\partial x_1}\frac{\partial^{\nu_1+\nu_2+\ldots+\nu_n}u}{\partial x_1^{\nu_1}\partial x_2^{\nu_2}\ldots\partial x_n^{\nu_n}}+a\frac{\partial^{\nu_1+1+\nu_2+\ldots+\nu_n}u}{\partial x_1^{\nu_1+1}\partial x_2^{\nu_2}\ldots\partial x_n^{\nu_n}}.\]
Its adjoint differential expression is
\[(-1)^{\nu_1+\ldots+\nu_n}\left[\frac{\partial^{\nu_1+\nu_2+\ldots+\nu_n}\left(\frac{\partial a}{\partial x_1}u\right)}{\partial x_1^{\nu_1}\partial x_2^{\nu_2}\ldots\partial x_n^{\nu_n}}-\frac{\partial^{\nu_1+1+\nu_2+\ldots+\nu_n}au}{\partial x_1^{\nu_1+1}\partial x_2^{\nu_2}\ldots\partial x_n^{\nu_n}}\right],\]
so it vanishes for \(u = 1\). Thus if we arrange it by derivatives of \(u\), the coefficient of \(u\) is zero. The assertion above follows from this and the observation that the adjoint expression of a sum is the sum of the adjoint expressions of its summands.

Now let \(A(u)\) and \(B(u)\) be two linear differential expressions, and suppose \(n\) bilinear differential expressions \(C_\nu(u, v)\) \((\nu = 1,\penalty300  2,\penalty300  \ldots n)\) have been chosen in any way such that
\[vA(u)-uB(v) = \sum\frac{\partial C_\nu}{\partial x_\nu}.\]
Subtracting equation \Go{en-q-F13-9-21}{(21.)} gives
\[u(A'(v)-B(v)) = \sum\frac{\partial(C_\nu-A_\nu)}{\partial x_\nu}.\]
If we take a fixed function for \(v\), both sides of this equation are linear differential expressions in \(u\). The adjoint expression of the left-hand side is \(u(A'(v)-B(v))\). In the adjoint expression of the right-hand side the coefficient of \(u\) is zero. Hence \(B(v) = A'(v)\).

From now on, then, we can define the adjoint expression of another expression by the characteristic equation \Go{en-q-F13-9-21}{(21.)}. It follows immediately that the adjoint expression of \(A'(u)\) is \(A(u)\).

\NFolio{F13}{209}\Head{\SecMark{F13-s10}{§ 10. The reciprocity theorem}§ 10. The reciprocity theorem.}
If in the equation\FA{q-F13-10-21}
\[vA(u)-uA'(v) = \sum\frac{\partial A_\nu(u, v)}{\partial x_\nu}\tag{21.}\]
we put \(B(u)\) in place of \(u\), we get
\[vAB(u)-B(u)A'(v) = \sum\frac{\partial A_\nu(B(u), v)}{\partial x_\nu}.\]

If, further, in the equation
\[vB(u)-uB'(v) = \sum\frac{\partial B_\nu(u, v)}{\partial x_\nu}\]
we put \(A'(v)\) in place of \(v\), we get
\[A'(v)B(u)-uB'A'(v) = \sum\frac{\partial B_\nu(u, A'(v))}{\partial x_\nu}.\]

Adding the two equations gives
\[vAB(u)-uB'A'(v) = \sum\frac{\partial[A_\nu(B(u), v)+B_\nu(u, A'(v))]}{\partial x_\nu}.\]
Hence \(B'A'\) is the adjoint expression of \(AB\).

I. \emph{If a differential expression is composed of several expressions, its adjoint is composed of their adjoints in reverse order.}

The adjoint expression of \(\frac{\partial A(u)}{\partial x_\alpha}\) is therefore \(-A'\left(\frac{\partial u}{\partial x_\alpha}\right)\), which shows that the coefficient of \(u\) in it vanishes.

In equation \Go{en-q-F13-10-21}{(21.)}, put a fixed function in place of \(u\) and take the adjoint expression on both sides. If \(A'_\nu(u, v)\) denotes the adjoint expression of \(A_\nu(u, v)\) when \(v\) is taken as the indeterminate function, we get\FA{q-F13-10-22}
\[vA(u)-A(uv) = -\sum A'_\nu\left(u, \frac{\partial v}{\partial x_\nu}\right). \tag{22.}\]

We can draw much the same kinds of consequences from this equation as from \Go{en-q-F13-3-5}{(5.)}. Here we will use it only to find the most general form of the bilinear expressions \(A_\nu(u, v)\). Let us arrange the bilinear differential expression \(A(uv)-vA(u)\), which vanishes for \(v = 1\), by derivatives of \(v\), and suppose we get
\[A(uv)-vA(u) = \sum\limits_\nu P_\nu(u)\frac{\partial v}{\partial x_\nu}+\sum\limits_{\nu,\alpha}P_{\nu\alpha}(u)\frac{\partial^2 v}{\partial x_\nu\partial x_\alpha}+\sum\limits_{\nu,\alpha,\beta}P_{\nu\alpha\beta}(u)\frac{\partial^3 v}{\partial x_\nu\partial x_\alpha\partial x_\beta}+\cdots,\]
\NFolio{F13}{210}where the coefficients are linear differential expressions in \(u\). More precisely, if \(\nu\) and \(\alpha\) are different, let \(P_{\nu\alpha}+P_{\alpha\nu}\) denote the coefficient of \(\frac{\partial^2 v}{\partial x_\nu\partial x_\alpha}\) split in any way into two summands, let \(P_{\alpha\nu\nu}+P_{\nu\alpha\nu}+P_{\nu\nu\alpha}\) denote the coefficient of \(\frac{\partial^3 v}{\partial x_\nu^2\partial x_\alpha}\) split arbitrarily into three parts, and so on. Nor need we end the expansion above with the highest-order terms that actually occur; we can add arbitrarily many higher-order terms in which the different coefficients of the same derivative add to zero. Then equation \Go{en-q-F13-10-22}{(22.)} is satisfied identically if we set\FA{q-F13-10-23}
\[A_\nu(u, v) = P_\nu(u)v-\sum\limits_\alpha\frac{\partial(P_{\nu\alpha}(u)\ldotp v)}{\partial x_\alpha}+\sum\limits_{\alpha,\beta}\frac{\partial^2(P_{\nu\alpha\beta}(u)v)}{\partial x_\alpha\partial x_\beta}-\cdots.\tag{23.}\]
But if we take the adjoint expressions with respect to \(v\) on both sides of \Go{en-q-F13-10-22}{(22.)}, we get equation \Go{en-q-F13-10-21}{(21.)} again. Moreover, since any bilinear differential expression can be written in the form \Go{en-q-F13-10-23}{(23.)}, we need only retrace these steps to see that \Go{en-q-F13-10-23}{(23.)} is the most general form of the \(n\) bilinear differential expressions entering equation \Go{en-q-F13-10-21}{(21.)}.

\Head{\SecMark{F13-s11}{§ 11. Principle of the last multiplier}§ 11. Principle of the last multiplier.}
I now turn to the question of what becomes of the relations between adjoint differential expressions when new independent variables are introduced in place of the old ones. For this I need \emph{Jacobi}'s formula, which underlies the principle of the last multiplier. I will therefore give a new derivation of that formula in a short digression.

If the (total) linear differential expression
\[a_1dx_1+\cdots+a_ndx_n = \sum a\,dx,\]
whose coefficients are functions of \(x_1, \ldots x_n\), becomes \(\sum a'dx'\) when \(n\) new independent variables are introduced, then the bilinear differential expression
\[\delta(\sum a\,dx)-d(\sum a\,\delta x) = \sum\limits_{\alpha,\beta}\left(\frac{\partial a_\alpha}{\partial x_\beta}-\frac{\partial a_\beta}{\partial x_\alpha}\right)dx_\alpha\delta x_\beta\tag{\(\alpha\).}\]
at the same time becomes \(\sum\left(\frac{\partial a'_\alpha}{\partial x'_\beta}-\frac{\partial a'_\beta}{\partial x'_\alpha}\right)dx'_\alpha\delta x'_\beta\), and is therefore called the \emph{bilinear covariant} of the linear differential expression (this Journal, vol. 70, p. 73; vol. 82, \NFolio{F13}{211}p. 235). The differentials of the original variables are related to those of the new ones by the linear equations
\[dx_\alpha = \sum\limits_\beta\frac{\partial x_\alpha}{\partial x'_\beta}dx'_\beta \qquad (\alpha = 1, 2, \ldots n)\]
with determinant
\[\left|\frac{\partial x_\alpha}{\partial x'_\beta}\right| = D.\]
Under this substitution (cf. vol. 82, p. 279), suppose the \(n-2\) independent differential expressions are transformed as follows:
\[a_{\mu 1}dx_1+\cdots+a_{\mu n}dx_n \quad\text{into}\quad a'_{\mu 1}dx'_1+\cdots+a'_{\mu n}dx'_n \qquad (\mu = 1, 2, \ldots n-2).\]
Let \(u\) and \(v\) be two indeterminate functions of \(x_1, \ldots x_n\), and let
\[W = \begin{vmatrix} \frac{\partial u}{\partial x_1} & \ldots & \frac{\partial u}{\partial x_n} \\ \frac{\partial v}{\partial x_1} & \ldots & \frac{\partial v}{\partial x_n} \\ a_{11} & \ldots & a_{1n} \\ \dots & \dots & \dots \\ a_{n-2,1} & \ldots & a_{n-2,n} \end{vmatrix} = \sum A_{\alpha\beta}\frac{\partial u}{\partial x_\alpha}\frac{\partial v}{\partial x_\beta}.\]
Since \(A_{\alpha\beta} = -A_{\beta\alpha}\) and \(A_{\alpha\alpha} = 0\), \(W\) is an alternating bilinear partial differential expression. If \(W'\) denotes the determinant formed in the same way from the transformed functions \(u\), \(v\) and the coefficients of the transformed forms, then
\[W' = WD.\]
Hence \(W\) is a \emph{contravariant} of the \((n-2)\) differential expressions under consideration (\emph{Christoffel}, this Journal, vol. 70, p. 64). Now if (\(\alpha\).) is a covariant and \(W\) a contravariant of a system of forms, then (\emph{Aronhold}, this Journal, vol. 62, p. 339)
\[J = \frac{1}{2}\sum\limits_{\alpha,\beta}A_{\alpha\beta}\left(\frac{\partial a_\alpha}{\partial x_\beta}-\frac{\partial a_\beta}{\partial x_\alpha}\right) = \sum A_{\alpha\beta}\frac{\partial a_\alpha}{\partial x_\beta} = -\sum A_{\alpha\beta}\frac{\partial a_\beta}{\partial x_\alpha}\tag{\(\beta\).}\]
is an invariant of that system; and if \(J'\) is formed from the coefficients of the transformed forms in the same way as \(J\) from those of the given forms, then
\[J' = JD.\]

\NFolio{F13}{212}Now let us consider a system of \(n-1\) independent differential expressions
\[a_{\mu 1}dx_1+\cdots+a_{\mu n}dx_n \qquad (\mu = 1, 2, \ldots n-1). \tag{\(\gamma\).}\]
They have a linear contravariant
\[U = \begin{vmatrix} \frac{\partial u}{\partial x_1} & \ldots & \frac{\partial u}{\partial x_n} \\ a_{11} & \ldots & a_{1n} \\ \dots & \dots & \dots \\ a_{n-1,1} & \ldots & a_{n-1,n} \end{vmatrix} = \sum A_\alpha\frac{\partial u}{\partial x_\alpha},\]
called the partial differential expression \emph{adjoint} to them (this Journal, vol. 82, p. 268). It is related to the analogous contravariant of the transformed system by the equation
\[U' = UD.\tag{\(\delta\).}\]
Moreover, by (\(\beta\).) the \(n-1\) expressions
\[J_\mu = \sum\limits_{\alpha,\beta}\frac{\partial A_\alpha}{\partial a_{\mu\beta}}\frac{\partial a_{\mu\beta}}{\partial x_\alpha} \qquad (\mu = 1, 2, \ldots n-1)\]
are invariants of the system of forms (\(\gamma\).), so their sum
\[J = \sum\limits_\mu J_\mu = \sum\limits_\alpha\sum\limits_{\mu,\beta}\frac{\partial A_\alpha}{\partial a_{\mu\beta}}\frac{\partial a_{\mu\beta}}{\partial x_\alpha} = \sum\limits_\alpha\frac{\partial A_\alpha}{\partial x_\alpha}\]
is also an invariant of that system, related to the same invariant of the transformed system by the equation
\[J' = JD.\tag{\(\varepsilon\).}\]
But if the substitution used gives
\[U = A_1\frac{\partial u}{\partial x_1}+\cdots+A_n\frac{\partial u}{\partial x_n} = A'_1\frac{\partial u}{\partial x'_1}+\cdots+A'_n\frac{\partial u}{\partial x'_n},\]
then by (\(\delta\).)
\[U' = (A'_1D)\frac{\partial u}{\partial x'_1}+\cdots+(A'_nD)\frac{\partial u}{\partial x'_n},\]
so that
\[J' = \sum\frac{\partial(A'_\alpha D)}{\partial x'_\alpha},\]
and hence by (\(\varepsilon\).)
\[\sum\frac{\partial(A'_\alpha D)}{\partial x'_\alpha} = D\sum\frac{\partial A_\alpha}{\partial x_\alpha}. \tag{24.}\]
(\emph{Jacobi}, this Journal, vol. 27, p. 243. The derivation above generalizes the method by which \emph{Jacobi}, loc. cit. p. 203, established a special case of the theorem above.)

\NFolio{F13}{213}If \(A_1, \ldots A_n\) are linear differential expressions in one indeterminate function, or multilinear differential expressions in several indeterminate functions, then
\[A'_\alpha = \sum\limits_\beta A_\beta\frac{\partial x'_\alpha}{\partial x_\beta}, \qquad (\alpha = 1, 2, \ldots n)\]
are also linear differential expressions.

Suppose now that, when the new variables are introduced, the differential expressions \(A(u)\), \(A'(u)\), \(A_\nu(u, v)\) entering equation \Go{en-q-F13-10-21}{(21.)} become \(P(u)\), \(Q(u)\), and \(R_\nu(u, v)\). Then
\[vP(u)-uQ(v) = \sum\frac{\partial R_\nu(u, v)}{\partial x_\nu} = \frac{1}{D}\sum\frac{\partial(R'_\nu(u, v)\ldotp D)}{\partial x'_\nu},\]
where \(R'_\nu(u, v)\) are bilinear differential expressions and the determinant \(D\) of the substitution is a fixed function of \(x'_1, \ldots x'_n\). Multiplying by \(D\) and replacing \(v\) by \(\frac{v}{D}\) gives
\[vP(u)-u\left(Q\left(\frac{v}{D}\right)\ldotp D\right) = \sum\frac{\partial}{\partial x'_\nu}\left(R'_\nu\left(u, \frac{v}{D}\right)\ldotp D\right).\]
Hence \(Q\left(\frac{u}{D}\right)\ldotp D\) is the adjoint expression of \(P(u)\).

Zurich, February 1877.

\UnitStart{F14}{1}{1879a. Homogeneous Total Differential Equations}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 86 (1879), pp.~1–19}
\NFolio{F14}{1}\ChapTitle{On Homogeneous Total Differential Equations}
\Center{(By Mr. \emph{G. Frobenius} in Zurich.)}
\ShortRule
\Head{\SecMark{F14-s1}{§ 1}§ 1.}
\emph{Euler} illustrated the integration of total differential equations in three variables satisfying the integrability condition with a series of examples, in almost all of which the coefficients are homogeneous functions of the same degree. (Inst. calc. int. vol. III, 1--26.) I therefore set myself the task here of investigating in general the properties of homogeneous total differential equations in \(n\) variables. For that purpose I first recall some general theorems from my paper \emph{\Go{en-F10}{Ueber das Pfaffsche Problem}} (this Journal, vol. 82, p. 230), which I will cite as \emph{A.} for short.

Every linear differential expression\FA{q-F14-1-1}
\[a_1\,dx_1+a_2\,dx_2+\cdots+a_n\,dx_n = \sum a\,dx, \tag{1.}\]
in which \(a_1, \ldots a_n\) are functions of \(x_1, \ldots x_n\), can be put into one of the two forms\FA{q-F14-1-2}
\[z_{r+1}\,dz_1+\cdots+z_{2r}\,dz_r\tag{2.}\]
or\FA{q-F14-1-2s}
\[dz+z_{r+1}\,dz_1+\cdots+z_{2r}\,dz_r,\tag{2*.}\]
where \(z, z_1 \ldots z_{2r}\) denote independent functions of \(x_1, \ldots x_n\). In the first case it is said to be of the \(2r\)th class, in the other of the \((2r+1)\)th class. The class \(p\) is the least number of independent variables in terms of which the differential expression can be represented. The following rule serves to compute it. If in a determinant all minors of order \(m+1\) vanish but not all those of order \(m\) are zero, I call \(m\) the \emph{rank} of the determinant.

\NFolio{F14}{2}Now if\FA{q-F14-1-3}
\[a_{\alpha\beta} = \frac{da_\alpha}{dx_\beta}-\frac{da_\beta}{dx_\alpha}, \tag{3.}\]
and if the rank of the skew determinant\FA{q-F14-1-4}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} \\ \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn}\end{vmatrix} \tag{4.}\]
is \(2r\) while that of the skew determinant\FA{q-F14-1-5}
\[\begin{vmatrix} a_{11} & \ldots & a_{1n} & a_1 \\ \dots & \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn} & a_n \\ -a_1 & \ldots & -a_n & 0\end{vmatrix} \tag{5.}\]
is \(2s\), then the class of the differential expression \Go{en-q-F14-1-1}{(1.)} is\FA{q-F14-1-6}
\[p = r+s. \tag{6.}\]

Under any transformation of the differential expression the numbers \(r\), \(s\), and hence \(p\) as well, are invariant. The invariant \(r\) can also be defined as the least number of cogredient linear relations that must hold among the variables \(u_1, \ldots u_n\); \(v_1, \ldots v_n\) to make the form
\[W = \sum a_{\alpha\beta}\,u_\alpha v_\beta,\]
called the \emph{bilinear covariant} of the differential expression \Go{en-q-F14-1-1}{(1.)}, vanish. The invariant \(s\) can also be described as the least number of cogredient linear relations that must hold among the same variables to make not only the bilinear form \(W\) but also the linear forms
\[U = \sum a_\alpha u_\alpha, \qquad V = \sum a_\beta v_\beta\]
vanish. At the same time \(s\) is the number of integrals of the differential equation
\[a_1\,dx_1+\cdots+a_n\,dx_n = 0, \tag{7.}\]
that is, the least number of exact differentials from which the expression \Go{en-q-F14-1-1}{(1.)} can be formed by linear combination.

The two numbers \(r\) and \(s\) are related in that \(s\) is either \(r\) or \(r+1\). Thus by equation \Go{en-q-F14-1-6}{(6.)} we get the following relations among the invariants \(p\), \(r\), \(s\):

If \(s = r\), then \(p = 2r = 2s\), so it is even.

If \(s = r+1\), then \(p = 2r+1 = 2s-1\), so it is odd.

\NFolio{F14}{3}If \(p\) is even, then \(r = \frac{p}{2}\) and \(s = \frac{p}{2}\).

If \(p\) is odd, then \(r = \frac{p-1}{2}\) and \(s = \frac{p+1}{2}\).

By \emph{A.} \Go{en-F10-s7}{§ 7} the class \(p\) of the differential expression \Go{en-q-F14-1-1}{(1.)} is even or odd according as the form
\[V = a_1v_1+\cdots+a_nv_n\]
can or cannot be formed as a linear combination of the forms
\[V_\alpha = a_{\alpha 1}v_1+\cdots+a_{\alpha n}v_n \qquad (\alpha = 1, \ldots n).\]
It follows that \(p\) is even or odd according as the equations\FA{q-F14-1-8}
\[a_{\alpha 1}u_1+\cdots+a_{\alpha n}u_n+a_\alpha u = 0 \qquad (\alpha = 1, \ldots n)\tag{8.}\]
can be satisfied by a nonzero value of \(u\) or only by the value \(u = 0\). For if we multiply equations \Go{en-q-F14-1-8}{(8.)}, or, since \(a_{\alpha\beta} = -a_{\beta\alpha}\), the equations
\[a_{1\beta}u_1+\cdots+a_{n\beta}u_n = a_\beta u \qquad (\beta = 1, \ldots n),\]
in turn by \(v_1, \ldots v_n\) and add them, we get\FA{q-F14-1-8s}
\[V_1u_1+\cdots+V_nu_n = Vu. \tag{8*.}\]

Thus if equations \Go{en-q-F14-1-8}{(8.)} are satisfied by a nonzero value of \(u\), then \(V\) can be formed as a linear combination of \(V_1, \ldots V_n\), and \(p\) is even. Conversely, if \(V\) can be formed as a linear combination of \(V_1, \ldots V_n\), there is an equation of the form \Go{en-q-F14-1-8s}{(8*.)} in which \(u\) is nonzero, and comparing the coefficients of \(v_1, \ldots v_n\) gives equations \Go{en-q-F14-1-8}{(8.)}. Consequently, if equations \Go{en-q-F14-1-8}{(8.)} can be satisfied only by the value \(u = 0\), then \(p\) must be odd. (Cf. \emph{Christoffel}, this Journal, vol. 70, p. 242; \emph{Darboux}, \emph{Liouv.} Journ. 1874, p. 361.)

\Head{\SecMark{F14-s2}{§ 2}§ 2.}
If we divide the differential expression \Go{en-q-F14-1-2}{(2.)} by \(z_{r+\varrho}\), its class is lowered by 1; but if we multiply the expression \Go{en-q-F14-1-2s}{(2*.)} by \(w\), where \(w\) is a function of \(x_1, \ldots x_n\) independent of \(z, z_1 \ldots z_{2r}\), its class is \NFolio{F14}{4}raised by 1. If we subtract \(dz\) from the expression \Go{en-q-F14-1-2s}{(2*.)}, its class is decreased by 1; but if we add \(dz\) to the expression \Go{en-q-F14-1-2}{(2.)} and \(z\) is independent of \(z_1, \ldots z_{2r}\), its class is increased by 1. These observations lead to the question of how the class of a differential expression changes in general when the expression is multiplied by a factor or increased by an exact differential.

Let\FA{q-F14-2-9}
\[w\sum a\,dx = \sum a'\,dx, \tag{9.}\]
and let the numbers \(p'\), \(r'\), \(s'\) have the same meaning for this expression as \(p\), \(r\), \(s\) have for the expression \Go{en-q-F14-1-1}{(1.)}. Then \(s'\) is the least number of cogredient linear relations that must hold among the variables \(u_1, \ldots u_n\); \(v_1, \ldots v_n\) to make the linear forms
\[w\sum a_\alpha u_\alpha = wU, \qquad w\sum a_\beta v_\beta = wV\]
as well as the bilinear form
\[\begin{aligned} w\sum a_{\alpha\beta}u_\alpha v_\beta+\left(\sum\frac{\partial w}{\partial x_\beta}v_\beta\right)\left(\sum a_\alpha u_\alpha\right)&-\left(\sum\frac{\partial w}{\partial x_\alpha}u_\alpha\right)\left(\sum a_\beta v_\beta\right) \\ &= wW+\left(\sum\frac{\partial w}{\partial x_\beta}v_\beta\right)U-\left(\sum\frac{\partial w}{\partial x_\alpha}u_\alpha\right)V\end{aligned}\]
vanish. But since these forms are zero for exactly the same values as \(U\), \(V\), \(W\), we have \(s' = s\). Or:

The number \(s\) is the least number of exact differentials from which the expression \Go{en-q-F14-1-1}{(1.)} can be formed. But if
\[\sum a\,dx = \sideset{}{_1^s}\sum\limits_\sigma g_\sigma\,df_\sigma,\]
then
\[\sum a'\,dx = \sideset{}{_1^s}\sum\limits_\sigma w\,g_\sigma\,df_\sigma.\]
Thus the least number of exact differentials from which the expression \Go{en-q-F14-2-9}{(9.)} can be formed satisfies \(s' \leq s\). But since \Go{en-q-F14-1-1}{(1.)} comes from \Go{en-q-F14-2-9}{(9.)} by multiplication by \(\frac{1}{w}\), we also have \(s \leq s'\) and hence \(s' = s\). Consequently \(r'\) is either \(s\) or \(s-1\).

If, then, \(s = r\), \(r'\) is either \(r\) or \(r-1\), so by \Go{en-q-F14-1-6}{(6.)} \(p'\) is either \(p\) or \(p-1\).

\NFolio{F14}{5}But if \(s = r+1\), then \(r'\) is either \(r+1\) or \(r\), and so \(p'\) is either \(p+1\) or \(p\).

Next, let \(z\) be a function of \(x_1, \ldots x_n\) and let
\[\sum(a\,dx)+dz = \sum a'dx;\tag{9*.}\]
again let \(p'\), \(r'\), \(s'\) have the same meaning for this expression as \(p\), \(r\), \(s\) have for \Go{en-q-F14-1-1}{(1.)}. Then
\[a'_{\alpha\beta} = \frac{\partial a'_\alpha}{\partial x_\beta}-\frac{\partial a'_\beta}{\partial x_\alpha} = \frac{\partial}{\partial x_\beta}\left(a_\alpha+\frac{\partial z}{\partial x_\alpha}\right)-\frac{\partial}{\partial x_\alpha}\left(a_\beta+\frac{\partial z}{\partial x_\beta}\right) = a_{\alpha\beta}.\]

Since \(2r\) is the rank of determinant \Go{en-q-F14-1-4}{(4.)}, we must therefore have \(r' = r\). Consequently \(s'\) is either \(r\) or \(r+1\).

If, then, \(r = s\), \(s'\) is either \(s\) or \(s+1\), and hence \(p'\) is either \(p\) or \(p+1\).

But if \(r = s-1\), then \(s'\) is either \(s-1\) or \(s\), and hence \(p'\) is either \(p-1\) or \(p\). This gives the following theorems:

I. \emph{If a differential expression is multiplied by a factor, the invariant \(s\) remains unchanged; if it is increased by an exact differential, the invariant \(r\) remains unchanged.}

II. \emph{If the class of a differential expression does not remain unchanged when the expression is multiplied by a factor, it is lowered by 1 if it is even and raised by 1 if it is odd.}

III. \emph{If the class of a differential expression does not remain unchanged when the expression is increased by an exact differential, it is raised by 1 if it is even and lowered by 1 if it is odd.}

Since \(p\) is the least number of independent variables in terms of which the expression \Go{en-q-F14-1-1}{(1.)} can be represented, \(p\) cannot be greater than \(n\). Thus Theorems II and III give the following consequence:

IV. \emph{If the class of a differential expression equals the number of independent variables, it remains unchanged when the expression is increased by an exact differential if the class is even, and when the expression is multiplied by a factor if the class is odd.}

\NFolio{F14}{6}\Head{\SecMark{F14-s3}{§ 3}§ 3.}
I now assume that \(a_1, \ldots a_n\) are homogeneous functions of the same degree \(g\) in \(x_1, \ldots x_n\). Then
\[\frac{\partial a_\alpha}{\partial x_1}x_1+\cdots+\frac{\partial a_\alpha}{\partial x_n}x_n = ga_\alpha.\]

If we also set\FA{q-F14-3-10}
\[a_1x_1+\cdots+a_nx_n = a, \tag{10.}\]
differentiating with respect to \(x_\alpha\) gives
\[\frac{\partial a_1}{\partial x_\alpha}x_1+\cdots+\frac{\partial a_n}{\partial x_\alpha}x_n+a_\alpha = \frac{\partial a}{\partial x_\alpha}.\]
Subtracting these two equations and using notation \Go{en-q-F14-1-3}{(3.)} gives\FA{q-F14-3-11}
\[a_{\alpha 1}x_1+\cdots+a_{\alpha n}x_n = (g+1)a_\alpha-\frac{\partial a}{\partial x_\alpha}. \qquad (\alpha = 1, \ldots n).\tag{11.}\]

First let \(a = 1\) (or a nonzero constant). Since \(a\) is a homogeneous function of degree \((g+1)\), we must have \(g+1 = 0\) in this case. Equations \Go{en-q-F14-3-10}{(10.)} and \Go{en-q-F14-3-11}{(11.)},
\[\begin{aligned} a_1x_1+\cdots+a_nx_n &= 1, \\ a_{\alpha 1}x_1+\cdots+a_{\alpha n}x_n &= 0 \qquad (\alpha = 1, \ldots n),\end{aligned}\]
show that the linear forms \(V_\alpha\) vanish for \(v_1 = x_1, \ldots v_n = x_n\), while \(V\) does not vanish for this system of values. Thus \(V\) cannot be formed as a linear combination of the forms \(V_1, \ldots V_n\), and hence the class \(p\) of the differential expression \Go{en-q-F14-1-1}{(1.)} is odd.

I. \emph{If \(a = 1\), so that \(g = -1\), then \(p\) is odd.}

But if \(a = 0\) and \(g\) is not equal to \(-1\), equations \Go{en-q-F14-3-11}{(11.)},
\[a_{\alpha 1}x_1+\cdots+a_{\alpha n}x_n = (g+1)a_\alpha,\]
show that the linear equations \Go{en-q-F14-1-8}{(8.)} are satisfied by a nonzero value \(u = g+1\). Hence \(p\) is even.

II. \emph{If \(a = 0\) and \(g\) is not equal to \(-1\), then \(p\) is even.}

\NFolio{F14}{7}Let \(p\) be even and \(a\) nonzero. Then the expression
\[\frac{1}{a}(a_1\,dx_1+\cdots+a_n\,dx_n)\]
satisfies the hypothesis of Theorem I. Its class is therefore odd and so, since \(p\) is even, is not equal to \(p\). By \Go{en-F14-s2}{§ 2}, II. it is consequently \(p-1\).

III. \emph{If the class of the differential expression \(a_1\,dx_1+\cdots+a_n\,dx_n\), whose coefficients are homogeneous functions of the same degree, is even, and if \(a = a_1x_1+\cdots+a_nx_n\) is nonzero, then the class is lowered by 1 when the expression is divided by \(a\).}

Let \(p\) be odd and \(g\) not equal to \(-1\). Then we can choose a homogeneous function \(z\) of degree \((g+1)\) so that the (homogeneous) differential expression
\[a_1\,dx_1+\cdots+a_n\,dx_n-dz\]
satisfies the hypotheses of Theorem II. For this we must have
\[\left(a_1-\frac{\partial z}{\partial x_1}\right)x_1+\cdots+\left(a_n-\frac{\partial z}{\partial x_n}\right)x_n = 0,\]
or
\[a = a_1x_1+\cdots+a_nx_n = \frac{\partial z}{\partial x_1}x_1+\cdots+\frac{\partial z}{\partial x_n}x_n = (g+1)z.\]
The class of the new differential expression is then even and so, since \(p\) is odd, differs from \(p\). By \Go{en-F14-s2}{§ 2}, III. it is therefore equal to \(p-1\).

IV. \emph{If the class of the differential expression \(a_1\,dx_1+\cdots+a_n\,dx_n\), whose coefficients are homogeneous functions of degree \(g\), is odd, and if \(g\) is not equal to \(-1\), then the class is lowered by 1 by subtracting from the expression}
\[d\,\frac{a_1x_1+\cdots+a_nx_n}{g+1}.\]

Under the hypotheses of Theorems III and IV, then, we can reduce the class of the differential expression \Go{en-q-F14-1-1}{(1.)} by 1. But the hypotheses are such that the two reductions cannot be carried out one after the other.

For \(p = 1\), Theorem IV yields the following consequence, which is also immediately apparent from \emph{Euler}'s theorem on homogeneous functions:

\NFolio{F14}{8}V. \emph{If the differential expression \Go{en-q-F14-1-1}{(1.)} is an exact differential and \(g\) is not equal to \(-1\), then}
\[\int(a_1\,dx_1+\cdots+a_n\,dx_n) = \frac{1}{g+1}(a_1x_1+\cdots+a_nx_n).\]

From this flows the following corollary:

VI. \emph{If \(a = 0\) and \(a_1, \ldots a_n\) do not all vanish, the differential expression \Go{en-q-F14-1-1}{(1.)} can be an exact differential only if \(g = -1\).}

For \(p = 2\), Theorem III gives the following consequence:

VII. \emph{If the differential equation \(a_1\,dx_1+\cdots+a_n\,dx_n = 0\) is satisfied by a single finite equation, that equation is}
\[\int\frac{a_1\,dx_1+\cdots+a_n\,dx_n}{a_1x_1+\cdots+a_nx_n} = k,\]
\emph{provided that \(a_1x_1+\cdots+a_nx_n\) is nonzero.}

The class \(p\) of the differential expression \Go{en-q-F14-1-1}{(1.)} cannot be greater than \(n\). For \(p = n\) it is necessary and sufficient that determinant \Go{en-q-F14-1-4}{(4.)} be nonzero for even \(n\), and determinant \Go{en-q-F14-1-5}{(5.)} for odd \(n\). If \(a = 0\), it follows from equations \Go{en-q-F14-3-10}{(10.)} and \Go{en-q-F14-3-11}{(11.)},
\[\begin{aligned} a_{\alpha 1}x_1+\cdots+a_{\alpha n}x_n &= (g+1)a_\alpha, \qquad (\alpha = 1, \ldots n) \\ a_1x_1+\cdots+a_nx_n &= 0, \end{aligned}\]
that determinant \Go{en-q-F14-1-5}{(5.)} vanishes.

VIII. \emph{If \(a = 0\) and \(n\) is odd, then \(p < n\).}

If not only \(a = 0\) but also \(g = -1\), equations \Go{en-q-F14-3-11}{(11.)},
\[a_{\alpha 1}x_1+\cdots+a_{\alpha n}x_n = 0, \qquad (\alpha = 1, \ldots n),\]
show that determinant \Go{en-q-F14-1-4}{(4.)} vanishes.

IX. \emph{If \(a = 0\) and \(g = -1\), then \(p < n\).}

Theorems VIII and IX can also be inferred easily from the identity
\[a_1\,dx_1+\cdots+a_n\,dx_n = a\frac{dx_1}{x_1}+x_1a_2\,d\frac{x_2}{x_1}+\cdots+x_1a_n\,d\frac{x_n}{x_1}.\]

\NFolio{F14}{9}Let \(a = 0\), let \(g\) be different from \(-1\), and let \(p = n\), so that by Theorem II \(n\) is even. If \(w\) is then any homogeneous function of degree \((g+1)\), the expression
\[\frac{1}{w}(a_1\,dx_1+\cdots+a_n\,dx_n)\]
satisfies the hypotheses of Theorem IX. Its class is therefore less than \(n\), and hence by \Go{en-F14-s2}{§ 2}, II equal to \(n-1\).

X. \emph{If \(a = 0\), \(g\) is not equal to \(-1\), and \(p = n\), the class of the differential expression \Go{en-q-F14-1-1}{(1.)} is lowered by 1 when the expression is divided by an arbitrary homogeneous function of degree \((g+1)\).}

\Head{\SecMark{F14-s4}{§ 4}§ 4.}
I will now use the theorems developed in \Go{en-F14-s3}{§ 3} in a few examples to put the expression \Go{en-q-F14-1-1}{(1.)} in the reduced form \Go{en-q-F14-1-2}{(2.)} or \Go{en-q-F14-1-2s}{(2.*)}. If \(a_1, \ldots a_n\) are integral homogeneous linear functions of \(x_1, \ldots x_n\),
\[a_\alpha = c_{1\alpha}x_1+c_{2\alpha}x_2+\cdots+c_{n\alpha}x_n, \qquad (\alpha = 1, 2, \ldots n),\]
a linear substitution will do this in many cases.

1) Let \(a_1x_1+\cdots+a_nx_n = 0\), so that (\Go{en-F14-s3}{§ 3}, II.) \(p\) is even \((= 2r)\). Then \(a_1y_1+\cdots+a_ny_n\) is an alternating bilinear form in \(x_1, \ldots x_n\); \(y_1, \ldots y_n\), whose determinant has rank \(2r\). It can therefore (\emph{A.} \Go{en-F10-s9}{§ 9}.) be reduced to the form
\[a_1y_1+\cdots+a_ny_n = \sideset{}{_1^r}\sum\limits_\varrho X_\varrho Y_{r+\varrho}-X_{r+\varrho}Y_\varrho,\]
where the quantities \(X_\mu\) \((\mu = 1, \ldots 2r)\) are independent homogeneous linear functions of \(x_1, \ldots x_n\), and the quantities \(Y_\mu\) denote the same functions of \(y_1, \ldots y_n\). Thus replacing \(y_\alpha\) by \(dx_\alpha\) gives
\[\sum a\,dx = \sideset{}{_1^r}\sum\limits_\varrho X_\varrho\,dX_{r+\varrho}-X_{r+\varrho}\,dX_\varrho = \sideset{}{_1^r}\sum\limits_\varrho X_\varrho^2\,d\,\frac{X_{r+\varrho}}{X_\varrho}.\]
(Cf. \emph{Euler}, Inst. calc. int. vol. III, 13.)

2) Let \(p\) be odd \((= 2r+1)\). Then the expression
\[a_1\,dx_1+\cdots+a_n\,dx_n-\frac{1}{2}\,da\]
\NFolio{F14}{10}satisfies (\Go{en-F14-s3}{§ 3}, IV.) the hypotheses of the preceding case, and hence
\[a_1\,dx_1+\cdots+a_n\,dx_n = \frac{1}{2}\,da+\sum\limits_\varrho X_\varrho^2\,d\,\frac{X_{r+\varrho}}{X_\varrho}.\]
The \(2r+1\) functions that occur on the right-hand side of this equation are independent of one another, since the expression \Go{en-q-F14-1-1}{(1.)} cannot be represented by fewer than \(p = 2r+1\) independent variables. The equation contains the familiar decomposition of a bilinear form into a symmetric and an alternating form.

3) Let \(p\) be even \((= 2r)\) and less than \(n\). Then the rank of determinant \Go{en-q-F14-1-4}{(4.)} is \(2r\). Label the variables so that the first \(2r\) rows of \Go{en-q-F14-1-4}{(4.)} contain a nonzero minor of order \(2r\). Then (\emph{A.} \Go{en-F10-s27}{§ 27}) we can begin to reduce the differential expression \Go{en-q-F14-1-1}{(1.)} by integrating the system of differential equations
\[a_{\alpha 1}\,dx_1+\cdots+a_{\alpha n}dx_n = 0 \qquad (\alpha = 1, \ldots n),\]
in which only the first \(2r\) equations are independent. Since the coefficients \(a_{\alpha\beta}\) are constant,
\[a_{\mu 1}x_1+\cdots+a_{\mu n}x_n = k_\mu \qquad (\mu = 1, \ldots 2r)\]
are \(2r\) independent integrals of the system. Thus if we introduce the quantities
\[y_\mu = a_{\mu 1}x_1+\cdots+a_{\mu n}x_n \qquad (\mu = 1, \ldots 2r)\]
as new variables, the differential expression \Go{en-q-F14-1-1}{(1.)} becomes, by \emph{A.} \Go{en-F10-s27}{§ 27}, another expression containing only the variables \(y_1, \ldots y_{2r}\) and with invariant \(p = 2r\). (Cf. \emph{Kronecker}, Monatsberichte der Berliner Akademie 1874, p. 402.)

4) Let \(p = 2r = n\). Then determinant \Go{en-q-F14-1-4}{(4.)} is nonzero. So if
\[a_1y_1+\cdots+a_ny_n = \sum c_{\alpha\beta}x_\alpha y_\beta,\]
the determinant \(|uc_{\alpha\beta}+vc_{\beta\alpha}|\) is not identically zero, since it does not vanish for \(u = 1\), \(v = -1\). We restrict ourselves to the case in which all the elementary divisors of this determinant are linear, so that a \(k\)-fold linear factor of the determinant is also a \((k-1)\)-fold linear factor of all its minors of order \((n-1)\). Then (\emph{Kronecker}, Monatsberichte, 1874, p. 440; this Journal, vol. 68, \NFolio{F14}{11}p. 275.)
\[\sum c_{\alpha\beta}x_\alpha y_\beta = \sideset{}{_1^r}\sum\limits_\varrho\lambda_\varrho X_\varrho Y_{r+\varrho}+\lambda_{r+\varrho}X_{r+\varrho}Y_\varrho,\]
where
\[|uc_{\alpha\beta}+vc_{\beta\alpha}| = \sideset{}{_1^r}\prod\limits_\varrho(u\lambda_\varrho+v\lambda_{r+\varrho})(u\lambda_{r+\varrho}+v\lambda_\varrho)\]
is the determinant decomposed into its elementary divisors, the quantities \(X_\alpha\) \((\alpha = 1, \ldots n)\) are linear functions of \(x_1, \cdots x_n\), and the quantities \(Y_\alpha\) denote the same functions of \(y_1, \ldots y_n\). Hence
\[\sum a\,dx = \sideset{}{_1^r}\sum\limits_\varrho\lambda_\varrho X_\varrho\,dX_{r+\varrho}+\lambda_{r+\varrho}X_{r+\varrho}dX_\varrho = \sideset{}{_1^r}\sum\limits_\varrho X_\varrho^{1-\lambda_{r+\varrho}}X_{r+\varrho}^{1-\lambda_\varrho}\,d\left(X_\varrho^{\lambda_{r+\varrho}}X_{r+\varrho}^{\lambda_\varrho}\right).\]

\Head{\SecMark{F14-s5}{§ 5}§ 5.}
As a second example I consider the differential equation\FA{q-F14-5-12}
\[a_1\,dx_1+a_2\,dx_2+a_3\,dx_3 = 0, \tag{12.}\]
whose coefficients are homogeneous polynomials of degree two. Since there are 3 independent variables, \(p\) can only be 1, 2, or 3. If \(p = 1\), the integral follows from \Go{en-F14-s3}{§ 3}, V.; if \(p = 2\) and \(a\) is not zero, from \Go{en-F14-s3}{§ 3}, VII. The case \(p = 3\) can likewise be reduced, by \Go{en-F14-s3}{§ 3}, IV., to the remaining case \(p = 2\), \(a = 0\).

So let\FA{q-F14-5-13}
\[a_1x_1+a_2x_2+a_3x_3 = 0. \tag{13.}\]

Then (\Go{en-F14-s3}{§ 3}, II, VIII) \(p\) is even, and thus equal to 2. Hence the integrability condition\FA{q-F14-5-14}
\[a_1a_{23}+a_2a_{31}+a_3a_{12} = 0\tag{14.}\]
follows from equation \Go{en-q-F14-5-13}{(13.)}. Let \(h\) be an arbitrary constant and let
\[A_1 = \frac{1}{3}a_{23}+hx_1, \qquad A_2 = \frac{1}{3}a_{31}+hx_2, \qquad A_3 = \frac{1}{3}a_{12}+hx_3.\]

Then by equation \Go{en-q-F14-3-11}{(11.)},
\[3a_1 = a_{11}x_1+a_{12}x_2+a_{13}x_3 = 3(x_2A_3-x_3A_2),\]
so that\FA{q-F14-5-15}
\[a_1 = x_2A_3-x_3A_2, \qquad a_2 = x_3A_1-x_1A_3, \qquad a_3 = x_1A_2-x_2A_1, \tag{15.}\]
where the quantities
\[A_\alpha = c_{1\alpha}x_1+c_{2\alpha}x_2+c_{3\alpha}x_3 \qquad (\alpha = 1, 2, 3)\]
are homogeneous linear functions of \(x_1,\penalty300  x_2,\penalty300  x_3\). Conversely, if \(A_1,\penalty300  A_2,\penalty300  A_3\) are given linear forms, the homogeneous \NFolio{F14}{12}functions of degree two \(a_1,\penalty300  a_2,\penalty300  a_3\) determined by equations \Go{en-q-F14-5-15}{(15.)} satisfy equation \Go{en-q-F14-5-13}{(13.)}, and thus also equation \Go{en-q-F14-5-14}{(14.)}. Consequently the differential equation \Go{en-q-F14-5-12}{(12.)}, or\FA{q-F14-5-12s}
\[\begin{vmatrix} dx_1 & dx_2 & dx_3 \\ x_1 & x_2 & x_3 \\ A_1 & A_2 & A_3 \end{vmatrix} = 0,\tag{12*.}\]
can be integrated by a single finite equation, or forms a \emph{complete system} on its own. (\emph{A.} \Go{en-F10-s13}{§ 13}.) Thus the partial differential equations \emph{adjoint} to it,\FA{q-F14-5-16}
\[\left\{\begin{aligned} x_1\frac{\partial f}{\partial x_1}+x_2\frac{\partial f}{\partial x_2}+x_3\frac{\partial f}{\partial x_3} &= 0, \\ A_1\frac{\partial f}{\partial x_1}+A_2\frac{\partial f}{\partial x_2}+A_3\frac{\partial f}{\partial x_3} &= 0,\end{aligned}\right. \tag{16.}\]
also form a complete system and so have a common solution \(f\); putting \(f\) equal to an arbitrary constant \(k\) gives the integral of the total differential equation \Go{en-q-F14-5-12}{(12.)}. The first partial differential equation \Go{en-q-F14-5-16}{(16.)} says that \(f\) is a homogeneous function of degree zero. The general solution of the second is a function of \(x_1,\penalty300  x_2,\penalty300  x_3\), independent of \(t\), that becomes equal to an arbitrary constant by virtue of the integral equations of the system of linear differential equations\FA{q-F14-5-17}
\[\frac{dx_\alpha}{dt} = A_\alpha \qquad (\alpha = 1, 2, 3).\tag{17.}\]
(Cf. \emph{Allégret}, \emph{Comptes rendus tome} 83, p. 1171.) The following theorem holds more generally:

\emph{If \(A_1,\penalty300  A_2,\penalty300  A_3\) are homogeneous functions of the same degree in \(x_1,\penalty300  x_2,\penalty300  x_3\), there is a homogeneous function \(f(x_1,\penalty300  x_2,\penalty300  x_3)\) of degree zero, independent of \(t\), that becomes equal to an arbitrary constant by virtue of the integral equations of the system of differential equations \Go{en-q-F14-5-17}{(17.)}. The equation \(f = k\) is also the integral of the total differential equation \Go{en-q-F14-5-12s}{(12*.)}.}

In integrating the differential equations \Go{en-q-F14-5-17}{(17.)} we restrict ourselves to the case in which the roots \(\lambda_1,\penalty300  \lambda_2,\penalty300  \lambda_3\) of the equation
\[\varphi(\lambda) = \begin{vmatrix} c_{11}-\lambda & c_{12} & c_{13} \\ c_{21} & c_{22}-\lambda & c_{23} \\ c_{31} & c_{32} & c_{33}-\lambda \end{vmatrix} = 0\]
are all distinct.

\NFolio{F14}{13}Let
\[F(\lambda) = -\begin{vmatrix} 0 & x_1 & x_2 & x_3 \\ \xi_1 & c_{11}-\lambda & c_{12} & c_{13} \\ \xi_2 & c_{21} & c_{22}-\lambda & c_{23} \\ \xi_3 & c_{31} & c_{32} & c_{33}-\lambda \end{vmatrix},\]
where \(\xi_1,\penalty300  \xi_2,\penalty300  \xi_3\) and \(\lambda\) are constant parameters. By virtue of the integral equations of the system \Go{en-q-F14-5-17}{(17.)}, \(F(\lambda)\) is a function of \(t\). We form its derivative (with respect to \(t\)) by replacing \(x_\alpha\) in the first row by \(\frac{dx_\alpha}{dt} = c_{1\alpha}x_1+c_{2\alpha}x_2+c_{3\alpha}x_3\). After some easy reductions we get
\[\frac{dF(\lambda)}{dt} = \lambda F(\lambda)+(x_1\xi_1+x_2\xi_2+x_3\xi_3)\varphi(\lambda),\]
and hence
\[\begin{aligned} \frac{dF(\lambda_\alpha)}{dt} &= \lambda_\alpha F(\lambda_\alpha), \\ F(\lambda_\alpha) &= k_\alpha e^{\lambda_\alpha t}. \qquad (\alpha = 1, 2, 3.).\end{aligned}\]

If \(\mu_1,\penalty300  \mu_2,\penalty300  \mu_3\) are constants, then
\[F(\lambda_1)^{\mu_1}F(\lambda_2)^{\mu_2}F(\lambda_3)^{\mu_3} = ke^{(\lambda_1\mu_1+\lambda_2\mu_2+\lambda_3\mu_3)t}\]
is a more general integral of the system \Go{en-q-F14-5-17}{(17.)}. For it to be independent of \(t\), we must have
\[\lambda_1\mu_1+\lambda_2\mu_2+\lambda_3\mu_3 = 0,\]
and for the left-hand side to be a homogeneous function of degree zero, we must have
\[\mu_1+\mu_2+\mu_3 = 0.\]
Both equations are satisfied by the values
\[\mu_1 = \lambda_2-\lambda_3, \quad \mu_2 = \lambda_3-\lambda_1, \quad \mu_3 = \lambda_1-\lambda_2.\]

Consequently
\[F(\lambda_1)^{\lambda_2-\lambda_3}F(\lambda_2)^{\lambda_3-\lambda_1}F(\lambda_3)^{\lambda_1-\lambda_2} = k\tag{18.}\]
is the integral of the total differential equation \Go{en-q-F14-5-12}{(12.)}. (Cf. \emph{Jacobi}, this Journal, vol. 24, p. 1.)

\Head{\SecMark{F14-s6}{§ 6}§ 6.}
In closing I turn to a generalization of \emph{Jacobi}'s differential equation that the following considerations lead to.

\NFolio{F14}{14}Given two bilinear forms in \(n\) pairs of variables
\[A = \sum a_{\alpha\beta}x_\alpha\xi_\beta, \qquad B = \sum b_{\alpha\beta}x_\alpha\xi_\beta,\]
I call the bilinear form
\[\sum\frac{\partial A}{\partial\xi_\varkappa}\frac{\partial B}{\partial x_\varkappa} = \sum\limits_{\alpha,\beta}(\sum\limits_\varkappa a_{\alpha\varkappa}b_{\varkappa\beta})x_\alpha\xi_\beta\]
the composition of \(A\) and \(B\) and denote it by \((AB)\). (Cf. my paper \emph{\Go{en-F12}{Ueber lineare Substitutionen und bilineare Formen}}, this Journal, vol. 84, p. 1.) Now let
\[\frac{\partial A}{\partial\xi_\alpha} = A_\alpha, \qquad \frac{\partial B}{\partial\xi_\alpha} = B_\alpha\]
and let
\[A(f) = \sum A_\alpha\frac{\partial f}{\partial x_\alpha}, \qquad B(f) = \sum B_\alpha\frac{\partial f}{\partial x_\alpha},\]
where \(A\) and \(B\) are now operator symbols, or, in other words, where the homogeneous linear partial differential expression \(A(f)\) arises from the bilinear form \(A\) by replacing the variables \(\xi_\alpha\) by the derivatives \(\frac{\partial f}{\partial x_\alpha}\). Then
\[\begin{gathered} A(B_\beta)-B(A_\beta) = \sum\limits_\alpha A_\alpha\frac{\partial B_\beta}{\partial x_\alpha}-B_\alpha\frac{\partial A_\beta}{\partial x_\alpha}, \\ \sum\limits_\beta(A(B_\beta)-B(A_\beta))\xi_\beta = \sum\frac{\partial A}{\partial\xi_\alpha}\frac{\partial B}{\partial x_\alpha}-\frac{\partial B}{\partial\xi_\alpha}\frac{\partial A}{\partial x_\alpha} = (AB)-(BA). \end{gathered}\]

Now if the forms \(A\) and \(B\) \emph{commute}, that is, if \((AB) = (BA)\), it follows that
\[\begin{gathered} A(B_\beta)-B(A_\beta) = 0 \\ \sum\limits_\beta(A(B_\beta)-B(A_\beta))\frac{\partial f}{\partial x_\beta} = A(B(f))-B(A(f)) = 0. \end{gathered}\]

Thus if \(A,\penalty300  B,\penalty300  C,\penalty300  \ldots\) are several forms, any two of which commute, then the partial differential equations
\[A(f) = 0, \quad B(f) = 0, \quad C(f) = 0, \ldots\]
form a \emph{Jacobi} system. (\emph{Clebsch}, this Journal, vol. 65, p. 259.)

Let \(A^{(r)}\) be the bilinear form given by the \(r\)-fold composition of \(A\) with itself, and let
\[A^{(0)} = x_1\xi_1+\cdots+x_n\xi_n = E.\]

\NFolio{F14}{15}Then the forms \(A^{(0)},\penalty300  A^{(1)},\penalty300  A^{(2)},\penalty300  \ldots\) commute in pairs. (This Journal, vol. 84, p. 10.) Thus if we set
\[A_\alpha^{(r)} = \frac{\partial A^{(r)}}{\partial\xi_\alpha},\]
the differential equations
\[A_1^{(r)}\frac{\partial f}{\partial x_1}+\cdots+A_n^{(r)}\frac{\partial f}{\partial x_n} = 0 \qquad (r = 0, 1, 2 \ldots)\]
form a \emph{Jacobi} system. Let
\[\varphi(\lambda) = \begin{vmatrix} a_{11}-\lambda & \ldots & a_{1n} \\ \dots & \dots & \dots \\ a_{n1} & \ldots & a_{nn}-\lambda \end{vmatrix}.\]
For simplicity I restrict myself to the case in which all \(n\) roots \(\lambda_1, \ldots \lambda_n\) of the equation \(\varphi(\lambda) = 0\) are distinct. Then, as I will show below,
\[A_1^{(r)}\xi_1+\cdots+A_n^{(r)}\xi_n \qquad (r = 0, 1, \ldots n-1)\]
are \(n\) independent linear forms in \(\xi_1, \ldots \xi_n\).

Now if the \(n-1\) independent partial differential equations
\[A_1^{(r)}\frac{\partial f}{\partial x_1}+\cdots+A_n^{(r)}\frac{\partial f}{\partial x_n} = 0 \qquad (r = 0, 1, \ldots n-2)\]
form a complete system, then (\emph{A.} \Go{en-F10-s13}{§ 13}) the total differential equation \emph{adjoint} to them,\FA{q-F14-6-19}
\[\begin{vmatrix} dx_1 & \ldots & dx_n \\ A_1^{(0)} & \ldots & A_n^{(0)} \\ \dots & \dots & \dots \\ A_1^{(n-2)} & \ldots & A_n^{(n-2)} \end{vmatrix} = 0,\tag{19.}\]
can be integrated by a single finite equation.

The integral of this differential equation, a generalization of \emph{Jacobi}'s, is found as follows.

If
\[F(\lambda) = -\begin{vmatrix} 0 & x_1 & \ldots & x_n \\ \xi_1 & a_{11}-\lambda & \ldots & a_{1n} \\ \dots & \dots & \dots & \dots \\ \xi_n & a_{n1} & \ldots & a_{nn}-\lambda\end{vmatrix}\]
\NFolio{F14}{16}is the \emph{adjoint} form of \(A-\lambda E\), then the form composed of the two satisfies
\[\left((A-\lambda E)F(\lambda)\right) = \varphi(\lambda)E;\]
that is,
\[\left(AF(\lambda)\right) = \lambda F(\lambda)+\varphi(\lambda)E,\]
and consequently
\[\left(AF(\lambda_\alpha)\right) = \lambda_\alpha F(\lambda_\alpha).\]

Composing both sides of this equation with \(A\) gives
\[\left(A^2F(\lambda_\alpha)\right) = \lambda_\alpha\left(AF(\lambda_\alpha)\right) = \lambda_\alpha^2F(\lambda_\alpha),\]
and repeating this procedure gives
\[\left(A^{(r)}F(\lambda_\alpha)\right) = \lambda_\alpha^rF(\lambda_\alpha),\]
or
\[\sum\frac{\partial A^{(r)}}{\partial\xi_\varkappa}\frac{\partial F(\lambda_\alpha)}{\partial x_\varkappa} = \lambda_\alpha^rF(\lambda_\alpha).\]

Multiplying the two determinants
\[\begin{vmatrix} dx_1 & \ldots & dx_n \\ A_1^{(0)} & \ldots & A_n^{(0)} \\ \dots & \dots & \dots \\ A_1^{(n-2)} & \ldots & A_n^{(n-2)} \end{vmatrix} \qquad \begin{vmatrix} \frac{\partial F(\lambda_1)}{\partial x_1} & \ldots & \frac{\partial F(\lambda_1)}{\partial x_n} \\ \frac{\partial F(\lambda_2)}{\partial x_1} & \ldots & \frac{\partial F(\lambda_2)}{\partial x_n} \\ \dots & \dots & \dots \\ \frac{\partial F(\lambda_n)}{\partial x_1} & \ldots & \frac{\partial F(\lambda_n)}{\partial x_n} \end{vmatrix},\]
the second of which is a constant, we therefore get from the differential equation \Go{en-q-F14-6-19}{(19.)}
\[\begin{vmatrix} dF(\lambda_1) & \ldots & dF(\lambda_n) \\ F(\lambda_1) & \ldots & F(\lambda_n) \\ \lambda_1F(\lambda_1) & \ldots & \lambda_nF(\lambda_n) \\ \dots & \dots & \dots \\ \lambda_1^{n-2}F(\lambda_1) & \ldots & \lambda_n^{n-2}F(\lambda_n) \end{vmatrix} = 0,\]
or, up to a constant factor,
\[F(\lambda_1)\ldots F(\lambda_n)\left[\frac{1}{\varphi'(\lambda_1)}\frac{dF(\lambda_1)}{F(\lambda_1)}+\cdots+\frac{1}{\varphi'(\lambda_n)}\frac{dF(\lambda_n)}{F(\lambda_n)}\right] = 0.\]

\NFolio{F14}{17}Thus
\[F(\lambda_1)^{\frac{1}{\varphi'(\lambda_1)}}\ldots F(\lambda_n)^{\frac{1}{\varphi'(\lambda_n)}} = k\tag{20.}\]
is the integral of the differential equation \Go{en-q-F14-6-19}{(19.)}, and the product \(F(\lambda_1)\ldots F(\lambda_n)\) is its integrating divisor. Up to a constant factor, this divisor is equal (cf. \emph{Hermite}, this Journal, vol. 47, p. 314, \emph{Hesse}, this Journal, vol. 57, p. 175.) to\FA{q-F14-6-21}
\[M = \begin{vmatrix} A_1^{(0)} & \ldots & A_n^{(0)} \\ \dots & \dots & \dots \\ A_1^{(n-1)} & \ldots & A_n^{(n-1)} \end{vmatrix}, \tag{21.}\]
as we see from the formula
\[\begin{vmatrix} \frac{\partial A^{(0)}}{\partial\xi_1} & \ldots & \frac{\partial A^{(0)}}{\partial\xi_n} \\ \dots & \dots & \dots \\ \frac{\partial A^{(n-1)}}{\partial\xi_1} & \ldots & \frac{\partial A^{(n-1)}}{\partial\xi_n} \end{vmatrix}\begin{vmatrix} \frac{\partial F(\lambda_1)}{\partial x_1} & \ldots & \frac{\partial F(\lambda_1)}{\partial x_n} \\ \dots & \dots & \dots \\ \frac{\partial F(\lambda_n)}{\partial x_1} & \ldots & \frac{\partial F(\lambda_n)}{\partial x_n} \end{vmatrix} = F(\lambda_1)\ldots F(\lambda_n)\begin{vmatrix} 1 & \ldots & 1 \\ \dots & \dots & \dots \\ \lambda_1^{n-1} & \ldots & \lambda_n^{n-1}\end{vmatrix}.\]
The same formula also shows that the linear forms
\[A_1^{(\nu)}\xi_1+\cdots+A_n^{(\nu)}\xi_n \qquad (\nu = 0, 1, \ldots n-1)\]
are independent as long as the first minors of \(\varphi(\lambda)\) have no common divisor.

Finally, multiplying the two determinants
\[\begin{vmatrix} \frac{\partial A^{(0)}}{\partial\xi_1} & \ldots & \frac{\partial A^{(0)}}{\partial\xi_n} \\ \dots & \dots & \dots \\ \frac{\partial A^{(n-1)}}{\partial\xi_1} & \ldots & \frac{\partial A^{(n-1)}}{\partial\xi_n} \end{vmatrix}\begin{vmatrix} \frac{\partial A^{(0)}}{\partial x_1} & \ldots & \frac{\partial A^{(0)}}{\partial x_n} \\ \dots & \dots & \dots \\ \frac{\partial A^{(n-1)}}{\partial x_1} & \ldots & \frac{\partial A^{(n-1)}}{\partial x_n} \end{vmatrix},\]
the first of which is \(M\) and the second a constant, shows that the integrating divisor is equal to the determinant
\[\begin{vmatrix} A^{(0)} & A^{(1)} & \ldots & A^{(n-1)} \\ A^{(1)} & A^{(2)} & \ldots & A^{(n)} \\ \dots & \dots & \dots & \dots \\ A^{(n-1)} & A^{(n)} & \ldots & A^{(2n-2)} \end{vmatrix} = (-1)^{\frac{n(n-1)}{2}}F(\lambda_1)\ldots F(\lambda_n).\]

\NFolio{F14}{18}That the expression \Go{en-q-F14-6-21}{(21.)} is the integrating divisor of the differential equation \Go{en-q-F14-6-19}{(19.)} is a special case of the following theorem, in which \(A_{\alpha\beta}\) \((\alpha,\penalty300  \beta = 1,\penalty300  2,\penalty300  \ldots n)\) denote any \(n^2\) functions of \(x_1, \ldots x_n\):

\emph{If any two of the \(n\) independent differential expressions}
\[A_\alpha(f) = A_{\alpha 1}\frac{\partial f}{\partial x_1}+\cdots+A_{\alpha n}\frac{\partial f}{\partial x_n} \qquad (\alpha = 1, \ldots n)\]
\emph{satisfy the condition}
\[A_\alpha(A_\beta(f)) = A_\beta(A_\alpha(f)),\]
\emph{then}\FA{q-F14-6-22}
\[\begin{vmatrix} A_{11} & \ldots & A_{1n} \\ \dots & \dots & \dots \\ A_{n-1,1} & \ldots & A_{n-1,n} \\ dx_1 & \ldots & dx_n \end{vmatrix} : \begin{vmatrix} A_{11} & \ldots & A_{1n} \\ \dots & \dots & \dots \\ \dots & \dots & \dots \\ A_{n1} & \ldots & A_{nn}\end{vmatrix} \tag{22.}\]
\emph{is an exact differential.}

If we prefer not to use the theory of integrating a complete system of partial differential equations, this theorem can be proved as follows. Since the \(n\) differential expressions \(A_\alpha(f)\) are independent, the determinant \(|A_{\alpha\beta}|\) of order \(n\) is nonzero. We can therefore find \(n\) quantities \(a_1, \ldots a_n\) satisfying the \(n\) equations
\[\begin{aligned} A_{\alpha 1}a_1+\cdots+A_{\alpha n}a_n &= 0 \qquad (\alpha = 1, 2, \ldots n-1) \\ A_{n1}a_1+\cdots+A_{nn}a_n &= 1.\end{aligned}\]
The assertion, then, is that the expression
\[a_1\,dx_1+\cdots+a_n\,dx_n\]
is an exact differential provided that the relations
\[\sum\limits_\varkappa A_{\alpha\varkappa}\frac{\partial A_{\beta\lambda}}{\partial x_\varkappa}-A_{\beta\varkappa}\frac{\partial A_{\alpha\lambda}}{\partial x_\varkappa} = 0 \qquad (\alpha, \beta, \lambda = 1, \ldots n)\]
hold. Differentiating the equation
\[\sum\limits_\lambda A_{\beta\lambda}a_\lambda = \text{const.} \qquad (\beta = 1, \ldots n)\]
with respect to \(x_\varkappa\) gives
\[-\sum\limits_\lambda A_{\beta\lambda}\frac{\partial a_\lambda}{\partial x_\varkappa} = \sum\limits_\lambda a_\lambda\frac{\partial A_{\beta\lambda}}{\partial x_\varkappa}.\]

\NFolio{F14}{19}Multiplying by \(A_{\alpha\varkappa}\) and summing over \(\varkappa\) gives
\[-\sum\limits_{\varkappa,\lambda}A_{\alpha\varkappa}A_{\beta\lambda}\frac{\partial a_\lambda}{\partial x_\varkappa} = \sum\limits_{\varkappa,\lambda}a_\lambda A_{\alpha\varkappa}\frac{\partial A_{\beta\lambda}}{\partial x_\varkappa}.\]

Interchanging \(\alpha\) and \(\beta\) and subtracting the new equation from the original gives
\[-\sum\limits_{\varkappa,\lambda}(A_{\alpha\varkappa}A_{\beta\lambda}-A_{\alpha\lambda}A_{\beta\varkappa})\frac{\partial a_\lambda}{\partial x_\varkappa} = \sum\limits_\lambda\left(a_\lambda\sum\limits_\varkappa\left(A_{\alpha\varkappa}\frac{\partial A_{\beta\lambda}}{\partial x_\varkappa}-A_{\beta\varkappa}\frac{\partial A_{\alpha\lambda}}{\partial x_\varkappa}\right)\right).\]

The right-hand side of this equation is zero. If we sum only over pairs of numbers \(\varkappa, \lambda\) from 1 to \(n\) for which \(\varkappa > \lambda\), the left-hand side can be put in the form
\[\sum\limits_{\varkappa,\lambda}(A_{\alpha\varkappa}A_{\beta\lambda}-A_{\alpha\lambda}A_{\beta\varkappa})\left(\frac{\partial a_\varkappa}{\partial x_\lambda}-\frac{\partial a_\lambda}{\partial x_\varkappa}\right) = 0.\]
The determinant of these \(\frac{n(n-1)}{2}\) homogeneous linear equations in the \(\frac{n(n-1)}{2}\) quantities \(\frac{\partial a_\varkappa}{\partial x_\lambda}-\frac{\partial a_\lambda}{\partial x_\varkappa}\) is the \((n-1)\)th power of the determinant \(|A_{\alpha\beta}|\) of order \(n\), and hence is nonzero. Thus \(\frac{\partial a_\varkappa}{\partial x_\lambda} = \frac{\partial a_\lambda}{\partial x_\varkappa}\), so the expression \Go{en-q-F14-6-22}{(22.)} is an exact differential.

Zurich, June 1877.

\UnitStart{F15}{1}{1879b. The Skew Invariant}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 86 (1879), pp.~44–71}
\NFolio{F15}{44}\ChapTitle{On the Skew Invariant of a Bilinear or Quadratic Form}
\Center{(By Mr. \emph{G. Frobenius} in Zurich.)}
\ShortRule
Two bilinear forms \(A=\sum a_{\alpha\beta}x_\alpha y_\beta\) and \(B=\sum b_{\alpha\beta}x_\alpha y_\beta\) are called \emph{congruent} if \(A\) can be transformed into \(B\) by cogredient linear substitutions with nonzero determinant. Since the same substitutions also take the form \(A'=\sum a_{\beta\alpha}x_\alpha y_\beta\), which is called the \emph{conjugate} form of \(A\), into the conjugate form \(B'\) of \(B\), they also transform the pencil of bilinear forms \(rA-A'\) into the pencil \(rB-B'\) (\emph{Kronecker}, this Journal, vol. 68, p. 276). Thus, if we denote the determinant of the substitution by \(p\), and in general the determinant of a bilinear form \(G\) by \(|G|\), we have
\[|rB-B'|=|rA-A'|\,p^2.\tag{1.}\]
If the determinant of the pencil \(rA-A'\) is identically zero (for every value of the parameter \(r\)), this gives no definite value for \(p\). But if it does not vanish identically, we have the equation
\[p^2=|rB-B'|:|rA-A'|.\tag{2.}\]
The right-hand side of this formula must therefore be independent of \(r\), and the square of the determinant must have the same value for all the countless substitutions that transform \(A\) into \(B\). Now two cases are possible: the determinant \(p\) may have one and the same value for all these substitutions, or it may take now one, now the other of two opposite values. I therefore set myself the task here of deciding when the first of these cases occurs and when the second does, and, in the first case, of finding the sign of the transformation modulus \(p\) without looking for a substitution that takes \(A\) into \(B\).

\NFolio{F15}{45}Just as with two congruent bilinear forms, one can ask for the value of the determinant of the substitution for two equivalent pencils of quadratic forms. For if such a pencil \(rA-B=\sum(ra_{\alpha\beta}-b_{\alpha\beta})x_\alpha x_\beta\), where \(a_{\alpha\beta}=a_{\beta\alpha}\) and \(b_{\alpha\beta}=b_{\beta\alpha}\), is transformed into another by a linear substitution, the theorem still holds that the determinant of the transformed pencil equals that of the original pencil multiplied by the square of the determinant of the substitution. Answering this question calls for quite different means from answering the one raised above. While the solution of the first problem rests essentially on the theorem that a skew determinant of even order is the square of a polynomial in its elements, the solution of the second, which lies much deeper, rests on the duplication of a certain form of degree \(n\) in \(n\) variables, decomposable into linear factors, which is a contravariant of the pencil of quadratic forms.

In what follows I cite Mr. \emph{Kronecker}'s paper “\emph{Ueber die congruenten Transformationen der bilinearen Formen},” \textup{[On the Congruent Transformations of Bilinear Forms]} Berl. Mon. 1874, April, as \emph{Kr.}, the preceding paper by Mr. \emph{Stickelberger}, “\emph{Ueber Schaaren von bilinearen und quadratischen Formen},” \textup{[On Pencils of Bilinear and Quadratic Forms]} as \emph{St.}, and my paper “\emph{\Go{en-F12}{Ueber lineare Substitutionen und bilineare Formen}},” this Journal, vol. 84, as \emph{Fr.}

\Head{\SecMark{F15-s1}{§ 1. The determinant of a transformation of a form into itself}§ 1.}
\Head{The determinant of a transformation of a form into itself.}
All substitutions that take a bilinear form \(A\) with cogredient variables into another form \(B\) are found by composing any one of them with all the substitutions that transform \(A\) into itself. The moduli of all transformations of \(A\) into \(B\) therefore have one and the same value or two opposite values, according as all the substitutions that take \(A\) into itself have determinant \(+1\) (are \emph{proper}) or some of them have determinant \(-1\) (are \emph{improper}).

\NFolio{F15}{46}If a bilinear form is transformed into itself by a certain substitution, every congruent form is taken into itself by a \emph{similar} substitution (\emph{Fr.} \Go{en-F12-s9}{§ 9}, II.). Now similar substitutions have equal determinants, so in finding the determinant of the substitutions that take a form into itself, we may replace the given form by any congruent form.

1) If the determinant of the pencil \(rA-A'\) vanishes identically, then \(A\) is congruent to a \emph{decomposable} (\emph{Fr.}, \Go{en-F12-s5}{§ 5}) form \(A_1+A_2\), where
\[A_1=x_1y_2+x_2y_3+\cdots+x_{m-1}y_m,\]
and \(A_2\) contains only the variables \(x_\nu\), \(y_\nu\) \((\nu=m+1, \ldots n)\), and where \(m\) is an odd number (\emph{Kr.}, § 3, IV, 1). This latter form now goes into itself if we replace
\[x_1,\quad x_2,\quad x_3,\quad x_4, \ldots x_m;\; x_{m+1}, \ldots x_n\]
in order by
\[px_1,\; \frac{1}{p}x_2,\; px_3,\; \frac{1}{p}x_4, \ldots px_m;\; x_{m+1}, \ldots x_n\]
(and apply the cogredient substitution to \(y_1,\penalty300  y_2,\penalty300  \ldots y_n\)). The modulus of this transformation is \(p\), since \(m\) is odd.

I. \emph{If the determinant of the pencil \(rA-A'\) with conjugate basic forms vanishes identically, then the form \(A\) can be transformed into itself by a substitution whose determinant has any prescribed nonzero value}\Fn{If there is a linear relation with constant coefficients (independent of \(r\)) among the derivatives of \(rA-A'\) with respect to \(y_1, \ldots y_n\), then \(p=0\) is also possible; in all other cases, however, \(p\) must be nonzero (cf. \emph{Kr.} § 3, III).}.

2) If the determinant of the pencil \(rA-A'\) has an elementary divisor \((r-1)^m\), where \(m\) is an odd number, then \(A\) is congruent to a decomposable form \(A_1+A_2\), where \(A_1\) contains only the variables \(x_\mu, y_\mu\) \((\mu=1, \ldots m)\) and \(A_2\) only the variables \(x_\nu, y_\nu\) \((\nu=m+1, \ldots n)\), and where the determinant of \(rA_1-A'_1\) has only the elementary divisor \((r-1)^m\) (\emph{Kr.} § 3, \NFolio{F15}{47}IV, 2). This form goes into itself if we replace the variables \(x_\mu\) by \(-x_\mu\) and leave the variables \(x_\nu\) unchanged. The modulus of this transformation is \((-1)^m=-1\).

II. \emph{If the determinant of the pencil \(rA-A'\) has an elementary divisor with odd exponent that vanishes at \(r=1\), then the form \(A\) admits improper transformations into itself.}

3) If the determinant of the pencil \(rA-A'\) has the elementary divisor \((r-a)^\alpha\), and \(a\) is not equal to \(\pm 1\), then it also has the elementary divisor \((r-\frac{1}{a})^\alpha\). (For \(a=0\), if the determinant of \(uA+vA'\) has the elementary divisor \(u^\alpha\), it must also have the elementary divisor \(v^\alpha\).) Moreover, elementary divisors that vanish at \(r=-1\) and have odd exponent always occur in pairs. (\emph{Kr.}, § 3., IV., 3.) Thus, if \(F\) is one of the elementary forms into which the reduced form of \(A\) decomposes, the number of pairs of variables in \(F\) can be odd only if the determinant of \(rF-F'\) vanishes identically or at \(r=1\).

I now assume that the determinant of the pencil \(rA-A'\) is neither identically zero nor has an elementary divisor with odd exponent that vanishes at \(r=1\). The number \(n\) of pairs of variables in \(A\), which equals the sum of the exponents of all the elementary divisors of \(|rA-A'|\), must then be even, and if \(A\) is transformed in any way into a decomposable form \(A_1+A_2\), the number of pairs of variables in \(A_1\) must also be even. For the elementary divisors of \(|rA-A'|\) are those of \(|rA_1-A'_1|\) and \(|rA_2-A'_2|\) taken together. (Cf. \emph{St.} § 2.)

Now let \(P\) be a substitution that transforms \(A\) into itself (the letter \(P\) represents the system of \(n^2\) substitution coefficients \(p_{\alpha\beta}\)), and let the \emph{characteristic function} of \(P\) (\emph{Fr.}, \Go{en-F12-s3}{§ 3}, 1) be \(\varphi(r)=\varphi_1(r)\varphi_2(r)\), where \(\varphi_1(r)=(r+1)^m\) and \(\varphi_2(r)\) does not vanish at \(r=-1\) (\(m\) may also be zero). Then \(P\) is similar to a decomposable substitution \(P_0=P_1+P_2\), with \(P_1\) having characteristic function \(\varphi_1(r)\) and \(P_2\) having \(\varphi_2(r)\). Since the form \(A\) goes into itself under the substitution \(P\), there is a form \(A_0\) \NFolio{F15}{48}congruent to \(A\) that is transformed into itself by the similar substitution \(P_0\) (\emph{Fr.}, \Go{en-F12-s9}{§ 9}, II.). But because the characteristic function \(\varphi_1(r)\) of \(P_1\) vanishes only at \(r=-1\) and that of \(P_2\) is not zero at the reciprocal of \(-1\), the form \(A_0\) must split, just as the substitution \(P_0\) does, into two parts \(A_1+A_2\), the first containing \(m\) pairs of variables and being transformed into itself by \(P_1\), while the other contains the remaining \(n-m\) pairs of variables and is transformed into itself by \(P_2\) (\emph{Fr.}, \Go{en-F12-s9}{§ 9}, VI; \Go{en-F15-s8}{§ 8}, IX.). By the argument above, the number \(m\) of pairs of variables in \(A_1\) must therefore be even. But now, if \(-1\) is a root of multiplicity \(m\) of the equation \(\varphi(r)=0\), the determinant \(p\) of \(P\) is equal to \((-1)^m\) (\emph{Fr.}, \Go{en-F12-s9}{§ 9}, \Go{en-q-F12-9-3}{(3.)}). Hence \(p\) must be \(+1\).

III. \emph{If the determinant of the pencil \(rA-A'\) is neither identically zero nor has an elementary divisor with odd exponent that vanishes at \(r=1\), then the form \(A\) admits only proper transformations into itself.}

Under the hypotheses of this theorem, let \(B\) be a form congruent to \(A\). The determinant of a substitution \(P\) that transforms \(A\) into \(B\) is then
\[p=\sqrt{(|rB-B'|:|rA-A'|)},\tag{1.}\]
and by the theorem just proved, the square root must always have the same value, whichever of the countless substitutions that take \(A\) into \(B\) we choose for \(P\). This value of the square root can be found without having to determine any of the substitutions \(P\). I will give a nonzero rational function \(a\) of the coefficients \(a_{\alpha\beta}\) that is connected with the function \(b\) formed in the same way from the coefficients \(b_{\alpha\beta}\) by the relation
\[b=ap.\tag{2.}\]
I call this expression \(a\) the \emph{skew invariant} of the form \(A\).

Arguments like those just given for pencils of bilinear forms with conjugate basic forms yield the following theorems for pencils of quadratic forms:

\NFolio{F15}{49}IV. \emph{If the determinant of a pencil of quadratic forms vanishes identically, then the pencil can be transformed into itself by a substitution whose determinant has any prescribed nonzero value.}

If there is a linear relation with constant coefficients among the derivatives of the pencil of forms, the transformation modulus may also be zero; otherwise it must be nonzero.

V. \emph{If the determinant of a pencil of quadratic forms has an elementary divisor with odd exponent, then the pencil admits improper transformations into itself.}

VI. \emph{If the determinant of a pencil of quadratic forms is not identically zero, and if all its elementary divisors have even exponents, then the pencil admits only proper transformations into itself.}

\Head{\SecMark{F15-s2}{§ 2. Finding the skew invariant of a bilinear form in two special cases}§ 2.}
\Head{Finding the skew invariant of a bilinear form in two special cases.}
Let a bilinear form \(A\) for which the determinant of the pencil \(rA-A'\) is neither identically zero nor has an elementary divisor with odd exponent that vanishes at \(r=1\) go into the form \(B\) under an arbitrary substitution \(P\) with nonzero determinant \(p\). If we can form from the coefficients of \(A\) a nonzero rational expression \(a\) that is connected with the expression \(b\) formed in the same way from the coefficients of \(B\) by the equation \(b^2=a^2p^2\), then necessarily \(b=+ap\). For if we give the variables \(p_{\alpha\beta}\) the values 0 or 1 according as \(\alpha\) differs from \(\beta\) or equals \(\beta\), then \(p=1\) and \(b_{\alpha\beta}=a_{\alpha\beta}\), so \(b=+ap\). Moreover, the rational function \(\frac{b}{ap}\) of the \(n^2\) variables \(p_{\alpha\beta}\), which are subject only to the restriction that they form a nonzero determinant \(p\), can by hypothesis equal only \(+1\) or \(-1\); and because it varies continuously, it can never jump from its initial value \(+1\) to the value \(-1\). (Cf. \emph{Stickelberger}, “\emph{Ueber reelle} \emph{orthogonale Substitutionen},” \NFolio{F15}{50}\textup{[On Real Orthogonal Substitutions]} \Go{en-F15-s4}{§ 4}; Programm der eidgenössischen polyt. Schule, 1877.)

In the simplest case, where the determinant of \(rA-A'\) does not vanish at \(r=1\), setting \(r=1\) in equation \Go{en-q-F15-2-1}{(1.)} of the introduction gives
\[|B-B'|=|A-A'|\,p^2.\]
But the nonzero skew determinant \(|A-A'|\) is the square of a polynomial \(a\) in the coefficients \(a_{\alpha\beta}\), the \emph{Pfaff}ian function\Fn{By the \emph{Pfaff}ian function of \(\frac{n(n-1)}{2}\) variables \(t_{\alpha\beta}=-t_{\beta\alpha}\), \((t_{\alpha\alpha}=0)\), where \(n\) is even, I always mean a particular value of the square root of the determinant \(|t_{\alpha\beta}|\), namely the one in which the term \(t_{12}\,t_{34}\ldots t_{n-1,n}\) has coefficient \(+1\).} of the quantities \(a_{\alpha\beta}-a_{\beta\alpha}\), and the determinant \(|B-B'|\) is the square of the \emph{Pfaff}ian function \(b\) of the quantities \(b_{\alpha\beta}-b_{\beta\alpha}\). By the preceding remark, then, \(b=ap\), so \(a\) is a skew invariant of the form \(A\)\Fn{It follows from the arguments above that an alternating form, if its determinant is not zero, admits only proper transformations into itself. But if its determinant vanishes, the modulus of a transformation of the form into itself can have any value at all (including zero). (Cf. \emph{Fr.} \Go{en-F12-s10}{§ 10}, IV.)}.

But if the determinant of the pencil \(rA-A'\) vanishes at \(r=1\), I will show that the leading term in the expansion of \(|rA-A'|\) in ascending powers of \(r-1\) is the square of a rational function \(a\), in fact a fractional one, of the coefficients \(a_{\alpha\beta}\). More precisely, one can give a rational function of the variable quantities \(a_{\alpha\beta}\) whose square equals that leading term, provided these variables are subject to restrictions such that the determinant of \(rA-A'\) is neither identically zero nor has an elementary divisor with odd exponent that vanishes at \(r=1\).

To show more clearly the particular form that the skew invariant \(a\) takes under this hypothesis, I will precede the general investigation with the special case in which the elementary divisors of \(|rA-A'|\) that vanish at \(r=1\) all have the same (even) exponent \(e\). Suppose, then, that \NFolio{F15}{51}this determinant is divisible by exactly the \(em\)th power of \(r-1\), the greatest common divisor of its first minors by the \(e(m-1)\)th, that of its second minors by the \(e(m-2)\)th, and so on, that of its \((m-1)\)st minors by the \(e\)th power, while its \(m\)th minors no longer all vanish at \(r=1\). The rank \(n-m\) of a skew determinant \(|A-A'|\) is always even, and among its nonzero minors of order \((n-m)\) there are principal minors as well (this Journal, vol. 82, p. 242, IV.). It follows, first, that \(m\) is even, because by \Go{en-F15-s1}{§ 1}, \Go{en-F15-s3}{3}, \(n\) must be even. But it also follows that the \(nm\) quantities\FA{q-F15-2-1}
\[x_1^{(\mu)},\quad x_2^{(\mu)},\ldots x_n^{(\mu)}\qquad(\mu=1,2,\ldots m)\tag{1.}\]
can be chosen so that the (skew) determinant
\[\begin{vmatrix} a_{11}-a_{11} & \cdots & a_{1n}-a_{n1} & x_1^{(1)} & \cdots & x_1^{(m)} \\ \cdot & \cdots & \cdot & \cdot & \cdots & \cdot \\ a_{n1}-a_{1n} & \cdots & a_{nn}-a_{nn} & x_n^{(1)} & \cdots & x_n^{(m)} \\ -x_1^{(1)} & \cdots & -x_n^{(1)} & 0 & \cdots & 0 \\ \cdot & \cdots & \cdot & \cdot & \cdots & \cdot \\ -x_1^{(m)} & \cdots & -x_n^{(m)} & 0 & \cdots & 0 \end{vmatrix}=h_m=a_m^2\]
is nonzero. For if, for example, the principal minor of order \((n-m)\), \(|a_{m+\varkappa,\,m+\lambda}-a_{m+\lambda,\,m+\varkappa}|\) \((\varkappa,\penalty300 \lambda=1,\penalty300 2,\penalty300 \ldots n-m)\), is nonzero, we need only set \(x_1^{(1)}=x_2^{(2)}=\cdots=x_m^{(m)}=1\) and otherwise \(x_\alpha^{(\mu)}=0\).

Now let \(ra_{\alpha\beta}-a_{\beta\alpha}=c_{\alpha\beta}\) and set
\[\begin{vmatrix} c_{11} & \cdots & c_{1n} & y_1 \\ \cdot & \cdots & \cdot & \cdot \\ c_{n1} & \cdots & c_{nn} & y_n \\ -x_1 & \cdots & -x_n & 0 \end{vmatrix}=W,\quad \begin{vmatrix} c_{11} & \cdots & c_{1n} & x_1^{(1)} & \cdots & x_1^{(m)} \\ \cdot & \cdots & \cdot & \cdot & \cdots & \cdot \\ c_{n1} & \cdots & c_{nn} & x_n^{(1)} & \cdots & x_n^{(m)} \\ -x_1^{(1)} & \cdots & -x_n^{(1)} & 0 & \cdots & 0 \\ \cdot & \cdots & \cdot & \cdot & \cdots & \cdot \\ -x_1^{(m)} & \cdots & -x_n^{(m)} & 0 & \cdots & 0 \end{vmatrix}=w_m,\]
\NFolio{F15}{52}with \(|c_{\alpha\beta}|=w\). Denote by \(G_{\varkappa\lambda}\) the value a bilinear form \(G\) takes when the variables
\[x_1, \ldots x_n; \quad y_1, \ldots y_n\]
are given the values
\[x_1^{(\varkappa)}, \ldots x_n^{(\varkappa)}; \quad x_1^{(\lambda)}, \ldots x_n^{(\lambda)}.\]
Then, by an identity I will derive in \Go{en-F15-s3}{§ 3}, the determinant of order \(m\) satisfies\FA{q-F15-2-2}
\[|W_{\varkappa\lambda}|=w_m\,w^{m-1}. \tag{2.}\]
If the expansions of \(W\) and \(w\) in ascending powers of \(r-1\) begin with
\[W=H(r-1)^{e(m-1)}+\cdots, \quad w=h(r-1)^{em}+\cdots,\]
then the expansion of the right-hand side of this equation begins with
\[h_m\,h^{m-1}(r-1)^{em(m-1)},\]
and comparing the \(em(m-1)\)th powers on the two sides gives the relation\FA{q-F15-2-3}
\[|H_{\varkappa\lambda}|=h_m\,h^{m-1}, \tag{3.}\]
from which it follows that \(|H_{\varkappa\lambda}|\) is nonzero. But if we interchange the variables \(x_1, \ldots x_n\) with \(y_1, \ldots y_n\) and \(r\) with \(\frac{1}{r}\) in the determinant \(W\), it becomes \(\frac{W}{(-r)^{n-1}}\), as we can see by rearranging the rows and columns. Hence
\[\frac{W}{(-r)^{n-1}}=H'\left(\frac{1}{r}-1\right)^{e(m-1)}+\cdots,\]
where \(H'\) is the conjugate form of \(H\). Or, since \(n\) and \(e\) are even,
\[W=-H'(r-1)^{e(m-1)}\,r^{n-1-e(m-1)}+\cdots,\]
and on expanding the right-hand side in powers of \(r-1\), we get
\[W=-H'(r-1)^{e(m-1)}+\cdots.\]
Thus \(H'=-H\), so \(H\) is an alternating form and hence \(H_{\varkappa\lambda}=-H_{\lambda\varkappa}\) and \(H_{\varkappa\varkappa}=0\). Consequently \(|H_{\varkappa\lambda}|\) is the square of the \emph{Pfaff}ian function \(A_m\) of the quantities \(H_{\varkappa\lambda}\). Formula \Go{en-q-F15-2-3}{(3.)} therefore gives\FA{q-F15-2-4}
\[a=\sqrt{h}=h^{\frac{1}{2}m}\,\frac{a_m}{A_m}. \tag{4.}\]
\NFolio{F15}{53}Since \(h\) is the coefficient of the leading term of \(w\), this equation shows that \(\frac{a_m}{A_m}=\sqrt{\frac{h_m}{|H_{\varkappa\lambda}|}}\) is independent of the variables \Go{en-q-F15-2-1}{(1.)}.

If the form \(A\) goes into \(B\) under the substitution \(P\), and if the quantities \Go{en-q-F15-2-1}{(1.)} are transformed by the contragredient substitution, then \(w\) is an invariant and \(W_{\varkappa\lambda}\) is an associated form of \(A\), so by formula \Go{en-q-F15-2-2}{(2.)} \(w_m\) is an associated form with several sets of independent variables. Since these expressions contain the parameter \(r\), the coefficients of their expansions in powers of \(r-1\) are also invariants and associated forms. On the right-hand side of equation \Go{en-q-F15-2-4}{(4.)}, then, \(h^{\frac{1}{2}m}\) is an (integral) power of an invariant, and \(a_m\) and \(A_m\) are rational associated forms whose quotient is an invariant. Thus, when we form the function \(b\) corresponding to the expression \(a\) for the form \(B\) congruent to \(A\), for which the determinant of \(rB-B'\) decomposes into the same elementary divisors as that of \(rA-A'\), we may give the quantities \Go{en-q-F15-2-1}{(1.)} any values we please for which the function corresponding to the expression \(h_m\) is nonzero. We need not take the values that come from applying the (unknown) contragredient substitution of \(P\) to the quantities \Go{en-q-F15-2-1}{(1.)}. Since \(w\), and thus also \(h\), is multiplied by the square of the determinant of the substitution in the transformation of \(A\) into \(B\), we have \(b^2=a^2p^2\), and hence
\[p=\frac{b}{a}. \tag{5.}\]

\Head{\SecMark{F15-s3}{§ 3. Sylvester's determinant theorem}§ 3. Sylvester's determinant theorem.}
If, in the determinant \(w\) of the \(n^2\) quantities \(c_{\alpha\beta}\), we denote the coefficient of \(c_{\beta\alpha}\) by \(w_{\alpha\beta}\), then solving the \(n\) linear equations
\[w_{\alpha1}\,y_1+w_{\alpha2}\,y_2+\cdots+w_{\alpha n}\,y_n=\mathrm{Y}_\alpha\]
\NFolio{F15}{54}gives the equations
\[c_{\alpha1}\,\mathrm{Y}_1+c_{\alpha2}\,\mathrm{Y}_2+\cdots+c_{\alpha n}\,\mathrm{Y}_n=w\,y_\alpha.\]
Thus if \(z_{\varkappa\lambda}\) \((\varkappa,\penalty300  \lambda=1,\penalty300  2,\penalty300  \ldots m)\) are arbitrary quantities and we set
\[\begin{aligned} \mathrm{X}_\alpha^{(\varkappa)}&=w_{1\alpha}\,x_1^{(\varkappa)}+w_{2\alpha}\,x_2^{(\varkappa)}+\cdots+w_{n\alpha}\,x_n^{(\varkappa)},\\ \mathrm{Y}_\alpha^{(\varkappa)}&=w_{\alpha1}\,y_1^{(\varkappa)}+w_{\alpha2}\,y_2^{(\varkappa)}+\cdots+w_{\alpha n}\,y_n^{(\varkappa)},\\ W_{\varkappa\lambda}&=z_{\varkappa\lambda}\,w-\sum\limits_{\alpha,\beta}w_{\alpha\beta}\,x_\alpha^{(\varkappa)}\,y_\beta^{(\lambda)}=z_{\varkappa\lambda}\,w-\sum\limits_{\alpha}x_\alpha^{(\varkappa)}\,\mathrm{Y}_\alpha^{(\lambda)}, \end{aligned}\]
then composing the two determinants
\[\begin{vmatrix} c_{11} & \cdots & c_{1n} & y_1^{(1)} & \cdots & y_1^{(m)}\\ \dots & \dots & \dots & \dots & \dots & \dots\\ c_{n1} & \cdots & c_{nn} & y_n^{(1)} & \cdots & y_n^{(m)}\\ x_1^{(1)} & \cdots & x_n^{(1)} & z_{11} & \cdots & z_{1m}\\ \dots & \dots & \dots & \dots & \dots & \dots\\ x_1^{(m)} & \cdots & x_n^{(m)} & z_{m1} & \cdots & z_{mm} \end{vmatrix}=w_m, \quad \begin{vmatrix} w_{11} & \cdots & w_{1n} & \mathrm{Y}_1^{(1)} & \cdots & \mathrm{Y}_1^{(m)}\\ \dots & \dots & \dots & \dots & \dots & \dots\\ w_{n1} & \cdots & w_{nn} & \mathrm{Y}_n^{(1)} & \cdots & \mathrm{Y}_n^{(m)}\\ 0 & \cdots & 0 & -w & \cdots & 0\\ \dots & \dots & \dots & \dots & \dots & \dots\\ 0 & \cdots & 0 & 0 & \cdots & -w \end{vmatrix}=(-1)^m w^{n-1+m}\]
gives the determinant
\[\begin{vmatrix} w & \cdots & 0 & 0 & \cdots & 0\\ \dots & \dots & \dots & \dots & \dots & \dots\\ 0 & \cdots & w & 0 & \cdots & 0\\ \mathrm{X}_1^{(1)} & \cdots & \mathrm{X}_n^{(1)} & -W_{11} & \cdots & -W_{1m}\\ \dots & \dots & \dots & \dots & \dots & \dots\\ \mathrm{X}_1^{(m)} & \cdots & \mathrm{X}_n^{(m)} & -W_{m1} & \cdots & -W_{mm} \end{vmatrix}=(-1)^m\,w^n\,|W_{\varkappa\lambda}|,\]
and hence
\[|W_{\varkappa\lambda}|=w^{m-1}\,w_m.\]
This formula, which is of the greatest use in many investigations of the relations between minors, was found by Mr. \emph{Sylvester}, Phil. Mag. 1851, April. (Cf. also \emph{Kronecker}, this Journal, vol. 72, p. 152.)

\NFolio{F15}{55}\Head{\SecMark{F15-s4}{§ 4. General representation of the skew invariant of a bilinear form}§ 4. General representation of the skew invariant of a bilinear form.}
Suppose the determinant of the pencil \(rA-A'\) does not vanish identically, and suppose the factor \(r-1\) occurs in it to exactly the \(l\)th power, and in the greatest common divisor of its first, second, \(\ldots\) \((m-1)\)st minors to exactly the \(l_1\)th, \(l_2\)th, \(\ldots\) \(l_{m-1}\)th powers, in that order, while its \(m\)th minors do not all vanish at \(r=1\). I assume that the numbers
\[l-l_1=e_1, \quad l_1-l_2=e_2, \ldots \quad l_{m-1}=e_m\]
are even, or, what comes to the same thing, that the numbers \(l_\mu\) are all even. Since the elementary divisors of \(|rA-A'|\) that vanish at \(r=1\) and have even exponent occur in pairs (\emph{Kr.}, § 3, IV, 2), we have
\[e_1=e_2\geq e_3=e_4\geq e_5\ldots\geq e_{m-1}=e_m,\]
so \(m\) is even.

Now let \(ra_{\alpha\beta}-a_{\beta\alpha}=c_{\alpha\beta}\) and set
\[\begin{vmatrix} c_{11} & \cdots & c_{1n} & x_1^{(1)} & \cdots & x_1^{(\mu)} & y_1\\ \dots & \dots & \dots & \dots & \dots & \dots & \dots\\ c_{n1} & \cdots & c_{nn} & x_n^{(1)} & \cdots & x_n^{(\mu)} & y_n\\ -x_1^{(1)} & \cdots & -x_n^{(1)} & 0 & \cdots & 0 & 0\\ \dots & \dots & \dots & \dots & \dots & \dots & \dots\\ -x_1^{(\mu)} & \cdots & -x_n^{(\mu)} & 0 & \cdots & 0 & 0\\ -x_1 & \cdots & -x_n & 0 & \cdots & 0 & 0 \end{vmatrix}=W^{(\mu)}, \quad \begin{vmatrix} c_{11} & \cdots & c_{1n} & x_1^{(1)} & \cdots & x_1^{(\mu)}\\ \dots & \dots & \dots & \dots & \dots & \dots\\ c_{n1} & \cdots & c_{nn} & x_n^{(1)} & \cdots & x_n^{(\mu)}\\ -x_1^{(1)} & \cdots & -x_n^{(1)} & 0 & \cdots & 0\\ \dots & \dots & \dots & \dots & \dots & \dots\\ -x_1^{(\mu)} & \cdots & -x_n^{(\mu)} & 0 & \cdots & 0 \end{vmatrix}=w_\mu,\]
and let \(H^{(\mu)}\) and \(h_\mu\) be the coefficients of the leading terms in the expansions of \(W^{(\mu)}\) and \(w_\mu\) in ascending powers of \(r-1\). Finally, let \(G_{\varkappa\lambda}\) denote the value a bilinear form \(G\) takes when the variables
\[x_1, \ldots x_n; \quad y_1, \ldots y_n\]
are given the values
\[x_1^{(\varkappa)}, \ldots x_n^{(\varkappa)}; \quad x_1^{(\lambda)}, \ldots x_n^{(\lambda)}.\]

\NFolio{F15}{56}Now, as in \Go{en-F15-s2}{§ 2}, we find that the coefficient \(H\) of the leading term in the expansion of \(W\) in ascending powers of \(r-1\) is an alternating form, so that \(H_{12}=-H_{21}\) and \(H_{11}=H_{22}=0\). If we further choose the quantities
\[x_1^{(1)}, \ldots x_n^{(1)}; \quad x_1^{(2)}, \ldots x_n^{(2)},\]
as we always can, so that the determinant
\[\begin{vmatrix} c_{11} & \cdots & c_{1n} & x_1^{(2)} \\ \cdot & \cdots & \cdot & \cdot \\ c_{n1} & \cdots & c_{nn} & x_n^{(2)} \\ -x_1^{(1)} & \cdots & -x_n^{(1)} & 0 \end{vmatrix} = W_{12}\]
is not divisible by any power of \(r-1\) higher than the \(l_1\)th, then \(H_{12}\) is nonzero. Thus if we expand the left-hand side of the familiar relation\FA{q-F15-4-1}
\[W_{11}W_{22}-W_{12}W_{21}=w\,w_2\tag{1.}\]
in ascending powers of \(r-1\), then
\[(H_{11}H_{22}-H_{12}H_{21})(r-1)^{2l_1}=(H_{12})^2(r-1)^{2l_1}\]
is the actual (nonzero) leading term. Since \(w\) is divisible by exactly the \(l\)th power of \(r-1\), equation \Go{en-q-F15-4-1}{(1.)} gives exactly \(2l_1-l\) for the exponent of the power of \(r-1\) dividing \(w_2\), or, since \(l-l_1=l_1-l_2\), exactly \(l_2\). And from the formula
\[(H_{12})^2=h\,h_2,\]
which follows by comparing coefficients in \Go{en-q-F15-4-1}{(1.)}, it follows that \(h\) is a square if \(h_2\) is.

We can now apply the same arguments to \(h_2\) as to \(h\). The quantities
\[x_1^{(3)}, \ldots x_n^{(3)}; \quad x_1^{(4)}, \ldots x_n^{(4)}\]
can be chosen so that the determinant
\[-\begin{vmatrix} c_{11} & \cdots & c_{1n} & x_1^{(2)} & x_1^{(1)} & x_1^{(4)} \\ \cdot & \cdots & \cdot & \cdot & \cdot & \cdot \\ c_{n1} & \cdots & c_{nn} & x_n^{(2)} & x_n^{(1)} & x_n^{(4)} \\ -x_1^{(1)} & \cdots & -x_n^{(1)} & 0 & 0 & 0 \\ -x_1^{(2)} & \cdots & -x_n^{(2)} & 0 & 0 & 0 \\ -x_1^{(3)} & \cdots & -x_n^{(3)} & 0 & 0 & 0 \end{vmatrix} = W_{34}^{(2)}\]
\NFolio{F15}{57}is not divisible by any power of \(r-1\) higher than the \(l_3\)th. For if we omit the last two rows and columns, we get a determinant \(W_{12}\) containing the factor \(r-1\) to exactly the \(l_1\)th power; but if we omit only the last row and column, the resulting minor, \(w_2\), is divisible, as shown above, by exactly the \(l_2\)th power of \(r-1\). The assertion therefore follows from the theorem in \emph{St.}, § 2, III. All the remaining arguments are the same, and so
\[\left(H_{34}^{(2)}\right)^2=h_2h_4,\]
and hence \(h_4\) is a square if \(h_2\) is. Likewise,
\[\left(H_{56}^{(4)}\right)^2=h_4h_6, \ldots \left(H_{m-1,m}^{(m-2)}\right)^2=h_{m-2}\,h_m.\]
Since \(w_m\) does not vanish at \(r=1\), \(h_m\) is given by the same determinant as in \Go{en-F15-s2}{§ 2} and is thus the square of a \emph{Pfaff}ian function. Hence \(h\) is the square of an expression \(a\) formed rationally from rational contravariants. This expression is independent of the variables \(x_\alpha^{(\mu)}\) and hence is an invariant, since \(h\) is the coefficient of the leading term in the expansion of \(w\) in powers of \(r-1\).

As in \Go{en-F15-s2}{§ 2}, we can simplify the calculation of the skew invariant \(a\) here as well: instead of passing from \(h\) to \(h_2\), from there to \(h_4\), and so on, if
\[e_1=e_2=\cdots=e_\alpha>e_{\alpha+1}=e_{\alpha+2}=\cdots=e_\beta>e_{\beta+1}=\cdots,\]
we can pass directly from \(h\) to \(h_\alpha\), from there to \(h_\beta\), and so on. In thus establishing in general the existence of a skew invariant under our hypotheses, we have at the same time arrived at a new proof of Theorem III, \Go{en-F15-s1}{§ 1}. The result can be viewed as a generalization of \emph{Cayley}'s theorem that every skew determinant of even order is the square of a rational function of its elements, and it can be stated in a slightly different form as follows:

\emph{If \(s_{\alpha\beta}=s_{\beta\alpha}\), \(t_{\alpha\beta}=-t_{\beta\alpha}\), \(t_{\alpha\alpha}=0\), if the determinant \(|r\,s_{\alpha\beta}+t_{\alpha\beta}|\) is not identically zero, and if its elementary divisors that vanish at \(r=0\) all have even exponents, then the coefficient of the leading term in the expansion of this determinant in ascending powers of \(r\) is the square of a rational function of the quantities \(s_{\alpha\beta}\) and \(t_{\alpha\beta}\).}

\NFolio{F15}{58}If in particular \(s_{\alpha\beta}=0\) when \(\alpha\) differs from \(\beta\), and \(s_{\alpha\alpha}\) is 1 for some values of \(\alpha\) and 0 for others, then that leading term is a sum of principal minors of even order of the system \(t_{\alpha\beta}\), hence a sum of squares of polynomials. Under the above hypotheses this sum of squares can be represented as the square of a single fractional rational function of the quantities \(t_{\alpha\beta}\).

\Head{\SecMark{F15-s5}{§ 5. On the decomposable contravariant of degree n of a pencil of bilinear forms in 2n variables}§ 5.}
\Head{On the decomposable contravariant of degree \(n\) of a pencil of bilinear forms in \(2n\) variables.}
The skew invariant of a pencil of quadratic forms whose determinant does not vanish identically and has only elementary divisors with even exponents follows from a formula in the theory of composition of forms of degree \(n\) in \(n\) variables that decompose into linear factors. I will derive this formula quite generally for a pencil of bilinear forms
\[C=rA-B=\sum c_{\alpha\beta}\,x_\alpha\,y_\beta=\sum(ra_{\alpha\beta}-b_{\alpha\beta})\,x_\alpha\,y_\beta,\]
assuming only that the determinant \(a\) of the form \(A\) is nonzero. I set
\[W_\nu=\begin{vmatrix} c_{11} & \ldots & c_{1n} & y_1^{(1)} & \ldots & y_1^{(\nu)} & y_1 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ c_{n1} & \ldots & c_{nn} & y_n^{(1)} & \ldots & y_n^{(\nu)} & y_n \\ x_1^{(1)} & \ldots & x_n^{(1)} & 0 & \ldots & 0 & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ x_1^{(\nu)} & \ldots & x_n^{(\nu)} & 0 & \ldots & 0 & 0 \\ x_1 & \ldots & x_n & 0 & \ldots & 0 & 0 \end{vmatrix}, \quad w_\nu=\begin{vmatrix} c_{11} & \ldots & c_{1n} & y_1^{(1)} & \ldots & y_1^{(\nu)} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ c_{n1} & \ldots & c_{nn} & y_n^{(1)} & \ldots & y_n^{(\nu)} \\ x_1^{(1)} & \ldots & x_n^{(1)} & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ x_1^{(\nu)} & \ldots & x_n^{(\nu)} & 0 & \ldots & 0 \end{vmatrix},\]
where the quantities \(x_\alpha^{(\varrho)}\), \(y_\alpha^{(\varrho)}\) \((\alpha=1,\penalty300  \ldots n;\ \varrho=1,\penalty300  \ldots \nu)\) are to be chosen so that \(w_\nu\) is divisible by exactly the \(l_\nu\)th power of \(r-c\) if \(r-c\) is a linear divisor of multiplicity \(l_\nu\) common to all the \(\nu\)th minors of \(w\). (\emph{St.} § 2.)

\NFolio{F15}{59}If \(l_{\nu-1}-l_\nu=e_\nu\) and hence \(l=e_1+e_2+\cdots\), write the expansions in ascending powers of \(r-c\) as
\[\begin{aligned} \frac{W}{w}&=\frac{Z_1}{(r-c)^{e_1}}+\frac{Z_2}{(r-c)^{e_1-1}}+\cdots+\frac{Z_{e_1}}{r-c}+T_0+T_1(r-c)+\cdots, \\ \frac{W_1}{w_1}&=\frac{Z_{e_1+1}}{(r-c)^{e_2}}+\frac{Z_{e_1+2}}{(r-c)^{e_2-1}}+\cdots+\frac{Z_{e_1+e_2}}{r-c}+\cdots, \\ \dots&\dots.\end{aligned}\]
Thus let \(Z_1\), \(Z_2\), \(\ldots\) \(Z_l\) be, in any order, the coefficients of all the negative powers in the expansions of the quotients \(\frac{W_\nu}{w_\nu}\) \((\nu=0,\penalty300  1,\penalty300  2,\penalty300  \ldots)\) in ascending powers of \(r-c\). Further, let \(H_\nu\) be the coefficient of the leading term, that is, of the \(-e_\nu\)th power of \(r-c\), in the expansion of the difference \(\frac{W_\nu}{w_\nu}-\frac{W_{\nu-1}}{w_{\nu-1}}\).

If, further, \(c'\) is a root of multiplicity \(l'\) of the equation \(w=0\) distinct from \(c\), let the quantities \(x_\alpha^{(\nu)\prime}\), \(y_\alpha^{(\nu)\prime}\) (corresponding to the quantities \(x_\alpha^{(\nu)}\), \(y_\alpha^{(\nu)}\)) be chosen so that the determinant \(w'_\nu\) (corresponding to the determinant \(w_\nu\)) is not divisible by a higher power of \(r-c'\) than all the \(\nu\)th minors of \(w\). Denote the coefficients of the negative powers of \(r-c'\) in the expansions of the expressions \(\frac{W'_\nu}{w'_\nu}\) by \(Z_{l+1}\), \(Z_{l+2}\), \(\ldots\) \(Z_{l+l'}\), and the coefficients of the leading terms of the differences \(\frac{W'_\nu}{w'_\nu}-\frac{W'_{\nu-1}}{w'_{\nu-1}}\) by \(H'_\nu\), and so on. In this way we get \(l+l'+l''+\cdots=n\) bilinear forms \(Z_1\), \(Z_2\), \(\ldots\) \(Z_n\) in the variables \(x_\alpha\), \(y_\alpha\), the coefficients of the negative powers of \(r-c\), \(r-c'\), \(r-c''\), \(\ldots\) in the expansions of the forms
\[\frac{W_\nu}{w_\nu},\ \frac{W'_\nu}{w'_\nu},\ \frac{W''_\nu}{w''_\nu}, \ldots \qquad (\nu=0, 1, 2, \ldots)\]
in ascending powers, and also a system of forms \(H_1\), \(H_2\), \(\ldots\), \(H'_1\), \(H'_2\), \(\ldots\), each of which is associated with one of the elementary divisors \((r-c)^{e_1}\), \((r-c)^{e_2}\), \(\ldots\) \((r-c')^{e'_1}\), \((r-c')^{e'_2}\), \(\ldots\) of the determinant \(w\).

\NFolio{F15}{60}I will derive the following relation between these forms:\FA{q-F15-5-1}
\[a\left|\frac{\partial Z_\alpha}{\partial y_\beta}\right|\;\left|\frac{\partial Z_\alpha}{\partial x_\beta}\right|=(-1)^{\sum\frac{1}{2}e(e-1)}\,\Pi(H^e),\tag{1.}\]
where each form \(H\) in the product has the same exponent \(e\) as the corresponding elementary divisor of \(w\). (Cf. \emph{Hermite}, this Journal, vol. 47, p. 314, and \emph{Hesse}, this Journal, vol. 57, p. 178.) I note that the left-hand side of this formula remains unchanged if the forms \(Z_1,\penalty300  Z_2,\penalty300  \ldots Z_n\) are interchanged, or if one of them is given the opposite sign, or, more generally, if \(Z_\alpha\) is replaced by \(k_{\alpha 1}Z_1+\cdots+k_{\alpha n}Z_n\) and the determinant of the constant quantities \(k_{\alpha\beta}\) is \(\pm 1\).

\Head{\SecMark{F15-s6}{§ 6. On a special case of the stated theorem}§ 6. On a special case of the stated theorem.}
Before giving the general proof of formula \Go{en-q-F15-5-1}{(1.)}, \Go{en-F15-s5}{§ 5}, I will consider the special case in which the first minors of \(w\) have no common divisor, so that \(w_1\) does not vanish at \(r=c,\penalty300  c',\penalty300  \ldots\). To shorten the presentation, I will use the symbolic notation I explained in the paper cited above (\emph{Fr.}).

From the identity
\[(rA-B)\left((rA-B)^{-1}-(sA-B)^{-1}\right)(sA-B)=(sA-B)-(rA-B)=(s-r)A\]
(in which the products and powers have the meaning defined in \emph{Fr.} \Go{en-F12-s1}{§ 1} and 2) we get\FA{q-F15-6-1}
\[-\frac{(rA-B)^{-1}-(sA-B)^{-1}}{r-s}=(rA-B)^{-1}A(sA-B)^{-1}.\tag{1.}\]

If \(c,\penalty300  c',\penalty300  \ldots\) are the distinct roots of the equation \(w=0\), if \(w=a(r-c)^e(r-c')^{e'}\ldots\), and if the decomposition into partial fractions gives
\[\begin{aligned}-\frac{W}{w}=(rA-B)^{-1}&=\frac{Z_1}{(r-c)^e}+\frac{Z_2}{(r-c)^{e-1}}+\cdots+\frac{Z_e}{r-c}\\&+\frac{Z_{e+1}}{(r-c')^{e'}}+\frac{Z_{e+2}}{(r-c')^{e'-1}}+\cdots+\frac{Z_{e+e'}}{r-c'}+\cdots,\end{aligned}\]
\NFolio{F15}{61}then, on expanding the numerator on the left-hand side of formula \Go{en-q-F15-6-1}{(1.)} in ascending powers of \(r-c\) and \(s-c'\), we get
\[-\frac{1}{(r-c)-(s-c')+(c-c')}\left(\frac{Z_1}{(r-c)^e}+\cdots+\frac{Z_e}{r-c}+\cdots-\frac{Z_{e+1}}{(s-c')^{e'}}-\cdots-\frac{Z_{e+e'}}{s-c'}-\cdots\right).\]
Since only positive powers of \(r-c\) and \(s-c'\) occur in the expansion of the first factor, the expansion of the left-hand side of formula \Go{en-q-F15-6-1}{(1.)} contains no negative power of \(r-c\) multiplied by a negative power of \(s-c'\). But terms of this kind occur in the expansion of the right-hand side of this formula,
\[\left(\frac{Z_1}{(r-c)^e}+\cdots+\frac{Z_e}{r-c}+\cdots\right)A\left(\frac{Z_{e+1}}{(s-c')^{e'}}+\cdots+\frac{Z_{e+e'}}{s-c'}+\cdots\right),\]
so their coefficients must vanish. We must therefore have\FA{q-F15-6-2}
\[(Z_\alpha A Z_{e+\beta})=0\tag{2.}\]
(the parentheses are meant to indicate the symbolic character of the product).

If we further expand the left-hand side of formula \Go{en-q-F15-6-1}{(1.)} in ascending powers of \(r-c\) and \(s-c\), we get
\[\begin{aligned}&\frac{1}{(r-c)(s-c)}\,\frac{1}{(r-c)^{-1}-(s-c)^{-1}}\Big[Z_1\left((r-c)^{-e}-(s-c)^{-e}\right)+\cdots\\&+Z_e\left((r-c)^{-1}-(s-c)^{-1}\right)\Big]-\frac{1}{(r-c)-(s-c)}\Big[T_0-T_0+T_1\left((r-c)-(s-c)\right)\\&+T_2\left((r-c)^2-(s-c)^2\right)+\cdots\Big]=\\&\frac{1}{(r-c)(s-c)}\Big[Z_1\left((r-c)^{-e+1}+(r-c)^{-e+2}(s-c)^{-1}+\cdots+(s-c)^{-e+1}\right)\\&+\cdots+Z_e\Big]-T_1-T_2\left((r-c)+(s-c)\right)-\cdots.\end{aligned}\]
Here \(r-c\) and \(s-c\) occur in no terms of dimension less than \(-(e+1)\), and all terms of the same dimension have the same coefficient. Comparing this with the expansion of the right-hand side of formula \Go{en-q-F15-6-1}{(1.)}, we see that\FA{q-F15-6-3}
\[(Z_\alpha A Z_\beta)=0\tag{3.}\]
if \(\alpha+\beta<e+1\), but \NFolio{F15}{62}that\FA{q-F15-6-4}
\[(Z_1 A Z_e)=(Z_2 A Z_{e-1})=\cdots=(Z_e A Z_1)=Z_1=H.\tag{4.}\]
By formulas \Go{en-q-F15-6-2}{(2.)} the determinant of order \(n\)
\[|(Z_\alpha A Z_\beta)|\qquad(\alpha, \beta=1, 2, \ldots n)\]
decomposes into the product of several determinants of orders \(e,\penalty300  e',\penalty300  \cdots\). In the first of these, of order \(e\), all the entries on the secondary diagonal are equal to \(H\) by formula \Go{en-q-F15-6-4}{(4.)}, and all those to the left of that diagonal are zero by \Go{en-q-F15-6-3}{(3.)}. It therefore equals \((-1)^{\frac{1}{2}e(e-1)}H^e\) (where the power is not meant symbolically), and so the determinant of order \(n\) under consideration equals
\[(-1)^{\sum\frac{1}{2}e(e-1)}\,\Pi\,H^e.\]

But since
\[(Z_\alpha A Z_\beta)=\sum\limits_{\varkappa}\frac{\partial Z_\alpha}{\partial y_\varkappa}\,\frac{\partial(AZ_\beta)}{\partial x_\varkappa},\]
we have
\[|(Z_\alpha A Z_\beta)|=\left|\frac{\partial Z_\alpha}{\partial y_\beta}\right|\;\left|\frac{\partial(AZ_\alpha)}{\partial x_\beta}\right|,\]
and since
\[(AZ_\alpha)=\sum\limits_{\varkappa}\frac{\partial A}{\partial y_\varkappa}\,\frac{\partial Z_\alpha}{\partial x_\varkappa},\quad\frac{\partial(AZ_\alpha)}{\partial x_\beta}=\sum\limits_{\varkappa}a_{\beta\varkappa}\,\frac{\partial Z_\alpha}{\partial x_\varkappa},\]
we have
\[\left|\frac{\partial(AZ_\alpha)}{\partial x_\beta}\right|=a\left|\frac{\partial Z_\alpha}{\partial x_\beta}\right|.\]
This proves formula \Go{en-q-F15-5-1}{(1.)} \Go{en-F15-s5}{§ 5} for the special case under consideration.

\Head{\SecMark{F15-s7}{§ 7. Proof of the theorem in § 5}§ 7. Proof of the theorem in § 5.}
In the general proof of formula \Go{en-q-F15-5-1}{(1.)} \Go{en-F15-s5}{§ 5}, I will define the forms \(Z_1,\penalty300  Z_2,\penalty300  \ldots Z_n\) a little differently than I did there, namely \NFolio{F15}{63}by the expansions
\[\begin{aligned}\frac{W_1}{w_1}-\frac{W}{w}&=\frac{Z_1}{(r-c)^{e_1}}+\cdots+\frac{Z_{e_1}}{r-c}+\cdots,\\\frac{W_2}{w_2}-\frac{W_1}{w_1}&=\frac{Z_{e_1+1}}{(r-c)^{e_2}}+\cdots+\frac{Z_{e_1+e_2}}{r-c}+\cdots,\text{ and so on}.\end{aligned}\]
As is easy to see, this change amounts to one of the alterations of the left-hand side of that formula mentioned at the end of \Go{en-F15-s5}{§ 5}.

Let \(U_\nu\) be the linear form in the variables \(x_1, \ldots x_n\) that we get from \(W_{\nu-1}\) by setting \(y_\alpha=y_\alpha^{(\nu)}\), and let \(V_\nu\) be the linear form in \(y_1, \ldots y_n\) that we get from \(W_{\nu-1}\) by setting \(x_\alpha=x_\alpha^{(\nu)}\). Then (\emph{St.} § 1. \Go{en-q-F15-7-1}{(1.)})
\[W_\nu w_{\nu-1}=W_{\nu-1}w_\nu-U_\nu V_\nu,\]
so
\[\frac{W_1}{w_1}-\frac{W}{w}=-\frac{U_1V_1}{w\,w_1}.\]
Let
\[-ww_1=(r-c)^{l+l_1}p_1q_1,\]
where \(p_1\) and \(q_1\) are polynomials in \(r\) or series in ascending positive integral powers of \(r-c\), and let
\[\begin{aligned}\frac{U_1}{p_1}&=(r-c)^{l_1}(\mathrm{X}_1+\mathrm{X}_2(r-c)+\cdots+\mathrm{X}_{l_1}(r-c)^{l_1}+\cdots)\\\frac{V_1}{q_1}&=(r-c)^{l_1}(\mathrm{Y}_1+\mathrm{Y}_2(r-c)+\cdots+\mathrm{Y}_{l_1}(r-c)^{l_1}+\cdots),\end{aligned}\]
where \(X_\alpha\) is a linear function of \(x_1, \ldots x_n\) and \(Y_\alpha\) is a linear function of \(y_1, \ldots y_n\). Then
\[-\frac{U_1V_1}{w\,w_1}=\frac{1}{(r-c)^{e_1}}(\mathrm{X}_1+\mathrm{X}_2(r-c)+\cdots)(\mathrm{Y}_1+\mathrm{Y}_2(r-c)+\cdots)=\frac{Z_1}{(r-c)^{e_1}}+\frac{Z_2}{(r-c)^{e_1-1}}+\cdots,\]
so
\[Z_1=\mathrm{X}_1\mathrm{Y}_1=H_1,\qquad Z_\alpha=\mathrm{X}_1\mathrm{Y}_\alpha+\mathrm{X}_2\mathrm{Y}_{\alpha-1}+\cdots+\mathrm{X}_\alpha\mathrm{Y}_1.\]

The coefficients \(Z_1,\penalty300  Z_2,\penalty300  \ldots Z_n\) of all the negative powers of \(r-c\), \(r-c', \ldots\) in the expansions of the expressions\FA{q-F15-7-1}
\[\frac{W_\nu}{w_\nu}-\frac{W_{\nu-1}}{w_{\nu-1}},\quad\frac{W'_\nu}{w'_\nu}-\frac{W'_{\nu-1}}{w'_{\nu-1}},\cdots\tag{1.}\]
can therefore be represented by \(n\) linear combinations \(X_\alpha\) of the variables \(x_\alpha\) \NFolio{F15}{64}and by \(n\) combinations \(Y_\alpha\) of the variables \(y_\alpha\). It has been shown (\emph{St.} § 1) that both \(X_1, \ldots X_n\) and \(Y_1, \ldots Y_n\) are sets of linearly independent forms\Fn{It is the difficulty of proving the independence of these linear forms directly that makes the general proof of formula \Go{en-q-F15-5-1}{(1.)} \Go{en-F15-s5}{§ 5} so much more involved than the proof of its special case developed in \Go{en-F15-s6}{§ 6}.}.

Adding all the terms with negative powers in all the expansions of the expressions \Go{en-q-F15-7-1}{(1.)} gives the partial fraction decomposition of
\[\left(\frac{W_1}{w_1}-\frac{W}{w}\right)+\left(\frac{W_2}{w_2}-\frac{W_1}{w_1}\right)+\cdots=-\frac{W}{w}=(rA-B)^{-1}.\]
If we then expand these partial fractions individually in descending powers of \(r\), the coefficient \(G\) of \(r^{-1}\) is made up of the coefficients of \((r-c)^{-1}\), \((r-c')^{-1}\), \(\ldots\) in those various expansions, and so it equals
\[G=\sum(\mathrm{X}_1\mathrm{Y}_e+\mathrm{X}_2\mathrm{Y}_{e-1}+\cdots+\mathrm{X}_e\mathrm{Y}_1).\]
In the symbolic notation used above, the change just made can be expressed as follows: Let \(P\) be the substitution that takes the variables \(X_\alpha\) into \(x_\alpha\), and let \(Q\) be the substitution that takes \(Y_\alpha\) into \(y_\alpha\). Then we have\Fn{If a bilinear form \(A=\sum a_{\alpha\beta}x_\alpha y_\beta\) goes into \(B=\sum b_{\alpha\beta}x'_\alpha y'_\beta\) under the linear substitutions \(x_\alpha=p_{1\alpha}x'_1+\cdots+p_{n\alpha}x'_n\), \(y_\beta=q_{\beta1}y'_1+\cdots+q_{\beta n}y'_n\), then \(b_{\alpha\beta}=\sum\limits_{\varkappa,\lambda}p_{\alpha\varkappa}a_{\varkappa\lambda}q_{\lambda\beta}\), so the system of quantities \(b_{\alpha\beta}\) comes from composing the three systems \(p_{\alpha\beta}\), \(a_{\alpha\beta}\), \(q_{\alpha\beta}\). [\emph{Weierstrass}, Berl. Mon. 1868, § 1, (9.)--(12.)] Thus, if we denote the systems of quantities \(a_{\alpha\beta}\), \(b_{\alpha\beta}\), \(p_{\alpha\beta}\), \(q_{\alpha\beta}\) by the letters \(A\), \(B\), \(P\), \(Q\), then \(B=(PAQ)\). The same equation holds when these letters denote the bilinear forms \(\sum a_{\alpha\beta}x_\alpha y_\beta\), \(\sum b_{\alpha\beta}x_\alpha y_\beta\), \(\sum p_{\alpha\beta}x_\alpha y_\beta\), \(\sum q_{\alpha\beta}x_\alpha y_\beta\). For the algorithm used above to compose bilinear forms is identical to the one for composing linear substitutions.}
\[\begin{aligned}&(PZ_1Q)=x_1y_1,\quad(PZ_\alpha Q)=x_1y_\alpha+x_2y_{\alpha-1}+\cdots+x_\alpha y_1,\\&(PZ_{e_1+1}Q)=x_{e_1+1}y_{e_1+1},\ldots;\end{aligned}\]
finally, the coefficient of \(r^{-1}\) in the expansion of \(P(rA-B)^{-1}Q\) in descending powers of \(r\) is
\[(PGQ)=\sum(x_1y_e+x_2y_{e-1}+\cdots+x_ey_1).\]

\NFolio{F15}{65}Composing both sides of the equation
\[(rA-B)^{-1}=\frac{G}{r}+\frac{G_1}{r^2}+\cdots\]
with \(rA-B\) gives (\emph{Fr.} \Go{en-F12-s3}{§ 3})
\[E=(rA-B)\left(\frac{G}{r}+\frac{G_1}{r^2}+\cdots\right).\]
Comparing the constant terms then gives
\[E=(AG),\quad G=A^{-1},\]
and hence
\[(PA^{-1}Q)=\sum(x_1y_e+x_2y_{e-1}+\cdots+x_ey_1).\]

Hence the reciprocal forms\Fn{The reciprocal form of the decomposable form \(\sum(x_1y_e+\cdots+x_ey_1)\) is the sum of the reciprocal forms of its individual parts (\emph{Fr.} \Go{en-F12-s5}{§ 5}). Further, if
\[F=x_1y_n+x_2y_{n-1}+\cdots+x_ny_1,\]
then
\[F^2=\sum\frac{\partial F}{\partial y_\varkappa}\frac{\partial F}{\partial x_\varkappa}=x_1y_1+\cdots+x_ny_n=E,\]
and consequently \(F=F^{-1}\).} are equal as well:
\[(Q^{-1}AP^{-1})=\sum(x_1y_e+x_2y_{e-1}+\cdots+x_ey_1).\]
Since the (symbolic) product of two forms that have no pair of variables in common is zero, we have, if \(\varrho\leq e\),
\[\begin{aligned}&(x_1y_\varrho+\cdots+x_\varrho y_1)\sum(x_1y_e+\cdots+x_ey_1)=(x_1y_\varrho+\cdots+x_\varrho y_1)(x_1y_e+\cdots+x_ey_1)\\&=x_\varrho y_e+x_{\varrho-1}y_{e-1}+\cdots+x_1y_{e-\varrho+1}.\end{aligned}\]

Now if \(Z_\alpha\) and \(Z_\beta\) do not occur as coefficients in the same series expansion, the forms
\[(PZ_\alpha Q)=x_1y_\varrho+\cdots+x_\varrho y_1,\quad(PZ_\beta Q)=x_{\varkappa+1}y_{\varkappa+\sigma}+\cdots+x_{\varkappa+\sigma}y_{\varkappa+1}\]
have no pair of variables in common, and so
\[\begin{aligned}&(PZ_\alpha AZ_\beta Q)=(PZ_\alpha Q)(Q^{-1}AP^{-1})(PZ_\beta Q)=\\&(x_1y_\varrho+\cdots+x_\varrho y_1)\left(\sum(x_1y_e+\cdots+x_ey_1)\right)(x_{\varkappa+1}y_{\varkappa+\sigma}+\cdots+x_{\varkappa+\sigma}y_{\varkappa+1})=\\&(x_\varrho y_e+x_{\varrho-1}y_{e-1}+\cdots+x_1y_{e-\varrho+1})(x_{\varkappa+1}y_{\varkappa+\sigma}+\cdots+x_{\varkappa+\sigma}y_{\varkappa+1})=0.\end{aligned}\]
\NFolio{F15}{66}Since the determinants of \(P\) and \(Q\) do not vanish (\emph{Fr.} \Go{en-F12-s2}{§ 2}, I.), it follows that
\[(Z_\alpha AZ_\beta)=0.\]
But if \(Z_\alpha\) and \(Z_\beta\) occur as coefficients in the same expansion, then
\[(PZ_\alpha Q)=x_1y_\alpha+\cdots+x_\alpha y_1,\quad(PZ_\beta Q)=x_1y_\beta+\cdots+x_\beta y_1,\]
and consequently
\[\begin{aligned}&(PZ_\alpha AZ_\beta Q)=(PZ_\alpha Q)(Q^{-1}AP^{-1})(PZ_\beta Q)=\\&(x_1y_\alpha+\cdots+x_\alpha y_1)\left(\sum(x_1y_e+\cdots+x_ey_1)\right)(x_1y_\beta+\cdots+x_\beta y_1)=\\&(x_\alpha y_e+x_{\alpha-1}y_{e-1}+\cdots+x_1y_{e-\alpha+1})(x_1y_\beta+\cdots+x_\beta y_1).\end{aligned}\]
If \(e-\alpha+1>\beta\), or \(\alpha+\beta<e+1\), this product is zero, so we also have
\[(Z_\alpha AZ_\beta)=0.\]
But if \(\alpha+\beta=e+1\), the product equals
\[x_1y_1=(PZ_1Q)=(PHQ),\]
and hence
\[(Z_\alpha AZ_\beta)=H\qquad(\alpha+\beta=e+1).\]
The relations just derived give formula \Go{en-q-F15-5-1}{(1.)} \Go{en-F15-s5}{§ 5} in exactly the same way as in the preceding section.

\Head{\SecMark{F15-s8}{§ 8. The skew invariant of a pencil of quadratic forms}§ 8.}
\Head{The skew invariant of a pencil of quadratic forms.}
I now assume that \(c_{\alpha\beta}=c_{\beta\alpha}\), and in what follows I take \(W_\nu\), \(Z_\alpha\), \(H\), \(A\), \(B\) to mean the quadratic forms into which the bilinear forms previously denoted by these letters pass when we set \(y_\alpha=x_\alpha\) and also \(y_\alpha^{(\nu)}=x_\alpha^{(\nu)}\) (cf. \emph{St.} § 5. pp. 39, 40). Formula \Go{en-q-F15-5-1}{(1.)} \Go{en-F15-s5}{§ 5} then becomes
\[(-1)^{\sum\frac{e(e-1)}{2}}a\left|\frac{1}{2}\frac{\partial Z_\alpha}{\partial x_\beta}\right|^2=\Pi H^e.\]
\NFolio{F15}{67}If we further assume that the numbers \(e\) are all even (\Go{en-F15-s1}{§ 1}, VI.), then
\[\frac{e(e-1)}{2}\equiv\frac{e}{2}\pmod{2},\quad\sum e=n,\]
and hence\FA{q-F15-8-1}
\[\sqrt{(-1)^{\frac{n}{2}}a}=\prod\left(H^{\frac{e}{2}}\right):\left|\frac{1}{2}\frac{\partial Z_\alpha}{\partial x_\beta}\right|.\tag{1.}\]

If the pencil of quadratic forms
\[rA-B=\sum(ra_{\alpha\beta}-b_{\alpha\beta})x_\alpha x_\beta\]
is transformed into \(rL-M\) by a substitution with determinant \(p\), then the determinant of \(L\) equals \(ap^2\). If, then, we form the counterpart of the right-hand side of formula \Go{en-q-F15-8-1}{(1.)} for the transformed pencil, whose determinant decomposes into the same elementary divisors as \(w\), it equals the original expression multiplied by \(+p\) (\Go{en-F15-s2}{§ 2}). This expression, which by equation \Go{en-q-F15-8-1}{(1.)} must be independent of all the variables \(x_\alpha\) and \(x_\alpha^{(\nu)}\), \(x_\alpha^{(\nu)'}, \ldots\), is therefore a skew invariant of the pencil of forms \(rA-B\).

To illustrate formula \Go{en-q-F15-8-1}{(1.)} with an example, let \(n=2\) and
\[A=ax^2+2bxy+cy^2,\quad B=\alpha x^2+2\beta xy+\gamma y^2.\]
If the determinant of \(rA-B\) is to vanish at \(r=0\) and have only the elementary divisor \(r^2\), we must have\FA{q-F15-8-2}
\[\alpha\gamma-\beta^2=0,\quad a\gamma+c\alpha-2b\beta=0,\tag{2.}\]
while \(\alpha\), \(\beta\), \(\gamma\) do not all vanish. With these equations we can easily verify the relations\FA{q-F15-8-3}
\[\sqrt{b^2-ac}=\frac{a\beta-b\alpha}{\alpha}=\frac{a\gamma-c\alpha}{2\beta}=\frac{b\gamma-c\beta}{\gamma}=\frac{(ax+by)(\beta x+\gamma y)-(bx+cy)(\alpha x+\beta y)}{\alpha x^2+2\beta xy+\gamma y^2},\tag{3.}\]
where at least one of the first three quotients is not of the indeterminate form \(\frac{0}{0}\)\Fn{According to \emph{Gauss}, Disqu. arithm., pp. 244 and 249 (bottom), if we set
\[\begin{aligned}\mathrm{X}&=pxx'+p'xy'+p''yx'+p'''yy'\\\mathrm{Y}&=qxx'+q'xy'+q''yx'+q'''yy',\end{aligned}\]
then
\[\begin{vmatrix} \frac{\partial X}{\partial x'} & \frac{\partial X}{\partial y'} \\ \frac{\partial Y}{\partial x'} & \frac{\partial Y}{\partial y'} \end{vmatrix} \begin{vmatrix} \frac{\partial X}{\partial x} & \frac{\partial X}{\partial y} \\ \frac{\partial Y}{\partial x} & \frac{\partial Y}{\partial y} \end{vmatrix} = - \begin{vmatrix} pY-qX & p'Y-q'X \\ p''Y-q''X & p'''Y-q'''X\end{vmatrix}\]
is the identity on which the theory of composition of binary quadratic forms rests. The formula for duplication follows if \(X\) and \(Y\) are symmetric bilinear (or quadratic) forms (loc. cit., p. 337). If in this case we set \(p=a\), \(p'=p''=b\), \(p'''=c\); \(q=\alpha\), \(q'=q''=\beta\), \(q'''=\gamma\); \(x'=x\), \(y'=y\), \(X=A\), \(Y=B\), we get the identity
\[\frac{1}{16}\left(\frac{\partial A}{\partial x}\frac{\partial B}{\partial y}-\frac{\partial A}{\partial y}\frac{\partial B}{\partial x}\right)^2=(b^2-ac)B^2+(a\gamma+c\alpha-2b\beta)BA+(\beta^2-\alpha\gamma)A^2,\]
from which equation \Go{en-q-F15-8-3}{(3.)} follows under conditions \Go{en-q-F15-8-2}{(2.)}.}.

\NFolio{F15}{68}Using the theory of multiple roots and symmetric functions, we can show that the skew invariant \Go{en-q-F15-8-1}{(1.)} can be expressed rationally in terms of the coefficients of the forms \(A\) and \(B\), so that the following theorem holds:

\emph{If the elementary divisors of the determinant of a pencil of quadratic forms all have even exponents, then the square root of the determinant of each individual form in the pencil can be expressed rationally in terms of the coefficients of the basic forms.}

But instead of going into the general proof of this theorem, in the next section I will derive directly, for the special case in which the first minors of \(w\) have no common divisor, a representation of the skew invariant that is independent of the roots of the equation \(w=0\).

\Head{\SecMark{F15-s9}{§ 9. Rational representation of the skew invariant}§ 9. Rational representation of the skew invariant.}
The resultant of the two polynomials \(f(x)\) and
\[\varphi(x)=a(x-r_1)(x-r_2)\ldots(x-r_n),\]
where \(r_1,\penalty300  r_2,\penalty300  \ldots r_n\) need not all be distinct, or \NFolio{F15}{69}the norm of \(f(r)\), can be written in the following form: If \(c_\nu\) is the coefficient of \(x^{-\nu-1}\) in the expansion of \(\frac{f(x)}{\varphi(x)}\) in descending powers of \(x\), and
\[\begin{vmatrix} c_0 & c_1 & \ldots & c_{n-1} \\ c_1 & c_2 & \ldots & c_n \\ \dots & \dots & \dots & \dots \\ c_{n-1} & c_n & \ldots & c_{2n-2} \end{vmatrix} = C,\]
then (cf. \emph{Joachimsthal}, this Journal, vol. 48, p. 393)\FA{q-F15-9-1}
\[\Pi f(r)=(-1)^{\frac{n(n-1)}{2}}a^n C, \tag{1.}\]
where the product is to be taken over all the roots of the equation \(\varphi(x)=0\). The quantities \(c_\nu\) are polynomials in the coefficients of \(f(x)\) and \(\varphi(x)\) divided by a power of \(a\).

If \(\varphi(x)=a(\psi(x))^2\) is the square of a polynomial, the coefficients of \(\psi(x)\) can be expressed rationally in terms of those of \(\varphi(x)\). If \(n=2m\), if \(d_\nu\) is the coefficient of \(x^{-\nu-1}\) in the expansion of \(\frac{f(x)}{\psi(x)}\) in descending powers of \(x\), and if
\[\begin{vmatrix} d_0 & d_1 & \ldots & d_{m-1} \\ d_1 & d_2 & \ldots & d_m \\ \dots & \dots & \dots & \dots \\ d_{m-1} & d_m & \ldots & d_{2m-2} \end{vmatrix} = D,\]
then
\[\Pi' f(r)=\pm D,\]
where the product is to be taken only over the roots of the equation \(\psi(x)=0\). Consequently
\[\Pi f(r)=D^2.\]
Formula \Go{en-q-F15-9-1}{(1.)} therefore gives the theorem:

\emph{If \(f(x)\) is a polynomial and \(\varphi(x)\) is the square of a} \NFolio{F15}{70}\emph{polynomial of degree \(m\), and if \(c_\nu\) is the coefficient of \(x^{-\nu-1}\) in the expansion of \(\frac{f(x)}{\varphi(x)}\) in descending powers of \(x\), then the determinant of order \(2m\), \(|c_{\alpha+\beta-2}|\), can be represented as the square of a rational function\Rem{3} of the coefficients of \(f(x)\) and \(\varphi(x)\) whose denominator is a power of the coefficient of \(x^{2m}\) in \(\varphi(x)\).}

If the first minors of the determinant \(w=\varphi(r)\) of the bilinear form
\[C=rA-B=\sum(ra_{\alpha\beta}-b_{\alpha\beta})x_\alpha y_\beta\]
have no common divisor, then the fraction
\[-\frac{W}{w}=(rA-B)^{-1}\]
is irreducible as a function of \(r\). If \(Z_\nu\) is the coefficient of \(r^{-\nu-1}\) in its expansion in descending powers of \(r\), formula \Go{en-q-F15-6-1}{(1.)} \Go{en-F15-s6}{§ 6} gives
\[\begin{gathered} \sum(Z_\alpha A Z_\beta)r^{-\alpha-1}s^{-\beta-1}=\frac{1}{rs}\sum Z_\nu\frac{r^{-\nu-1}-s^{-\nu-1}}{r^{-1}-s^{-1}}= \\ \frac{1}{rs}\sum Z_\nu(r^{-\nu}+r^{-\nu+1}s^{-1}+\cdots+s^{-\nu}),\end{gathered}\]
and hence
\[(Z_\alpha A Z_\beta)=Z_{\alpha+\beta}.\]
Thus the determinant
\[Z=\begin{vmatrix} Z_0 & Z_1 & \ldots & Z_{n-1} \\ Z_1 & Z_2 & \ldots & Z_n \\ \dots & \dots & \dots & \dots \\ Z_{n-1} & Z_n & \ldots & Z_{2n-2}\end{vmatrix}\]
equals the determinant
\[|(Z_\alpha A Z_\beta)|=a\left|\frac{\partial Z_\alpha}{\partial y_\beta}\right|\left|\frac{\partial Z_\alpha}{\partial x_\beta}\right|.\]
Now if \(w\) is a square, then by the lemma above
\[Z=(-1)^{\frac{n}{2}}H^2,\]
\NFolio{F15}{71}where \(H\) is a rational function of the coefficients of \(W\) and \(w\), and thus of the quantities \(a_{\alpha\beta}\), \(b_{\alpha\beta}\), \(x_\alpha\), \(y_\beta\). If now \(c_{\alpha\beta}=c_{\beta\alpha}\) and we set \(y_\alpha=x_\alpha\), the formulas just derived give
\[\sqrt{(-1)^{\frac{n}{2}}a}=H:\left|\frac{1}{2}\frac{\partial Z_\alpha}{\partial x_\beta}\right|\tag{2.}\]
as a rational skew invariant of the pencil of quadratic forms \(rA-B\).

Zurich, February 1878.

\UnitStart{F16}{1}{1879c. Linear Forms with Integer Coefficients}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 86 (1879), pp.~146–208}
\NFolio{F16}{146}\ChapTitle{Theory of Linear Forms with Integer Coefficients}
\Center{(By Mr. \emph{G. Frobenius} in Zurich.)}
\ShortRule
If the two bilinear forms
\[A' = \sum a'_{\alpha\beta} x_\alpha y_\beta, \quad A'' = \sum a''_{\alpha\beta} x_\alpha y_\beta\]
in the variables \(x_1,\penalty300  y_1,\penalty300  \cdots x_n,\penalty300  y_n\) are transformed by the linear substitutions
\[(P.) \quad x_\alpha = \sum\limits_{\gamma} p_{\gamma\alpha} x'_\gamma, \qquad (Q.) \quad y_\beta = \sum\limits_{\delta} q_{\beta\delta} y'_\delta\]
into the two forms
\[B' = \sum b'_{\gamma\delta} x'_\gamma y'_\delta, \quad B'' = \sum b''_{\gamma\delta} x'_\gamma y'_\delta,\]
then the form
\[A = r A' + A'' = \sum a_{\alpha\beta} x_\alpha y_\beta\]
with the indeterminate parameter \(r\) goes under the same substitutions into
\[B = r B' + B'' = \sum b_{\gamma\delta} x'_\gamma y'_\delta.\]
If the determinants of the substitutions \(P\), \(Q\) are nonzero, the inverse substitutions
\[(R.) \quad x'_\gamma = \sum\limits_{\alpha} r_{\alpha\gamma} x_\alpha, \qquad (S.) \quad y'_\delta = \sum\limits_{\beta} s_{\delta\beta} y_\beta\]
take the form \(B\) back into \(A\). When the parameter \(r\) is given all possible values, the totality of the forms \(rA' + A''\) is called a \emph{pencil} of forms, and two pencils of forms that can be transformed into each other in the way indicated are called \emph{equivalent}. If the determinants of the pencils \(A\) and \(B\) do not vanish identically, then according to Mr. \emph{Weierstrass}, the necessary and sufficient condition for equivalence is that (for \(\lambda = 1,\penalty300  2,\penalty300  \ldots n\)) the greatest common divisor \(d_\lambda\) of the determinants of order \(\lambda\) of \(A\) equal that of the determinants of order \(\lambda\) of \(B\). Since the equation \(A = B\) becomes an identity under the substitutions \(P\) and \(S\), we have
\[\sum\limits_{\alpha} p_{\gamma\alpha} a'_{\alpha\beta} = \sum\limits_{\delta} b'_{\gamma\delta} s_{\delta\beta}, \quad \sum\limits_{\alpha} p_{\gamma\alpha} a''_{\alpha\beta} = \sum\limits_{\delta} b''_{\gamma\delta} s_{\delta\beta}.\]
\NFolio{F16}{147}Now if \(A\) and \(B\) are equivalent, these \(2n^2\) homogeneous linear equations in the \(2n^2\) unknowns \(p_{\gamma\alpha}\), \(s_{\delta\beta}\) must have a vanishing determinant, and it must be possible to give the arbitrary constants that enter into their most general solution values for which the determinants of order \(n\), \(|p_{\gamma\alpha}|\) and \(|s_{\delta\beta}|\), are nonzero. This gives the substitution \(P\) and, by solving the linear equations \(S\), the substitution \(Q\).

Thus by rational operations we can decide whether or not two given forms are equivalent, and in the former case we can find by rational operations all the substitutions that transform one into the other. The proofs I know of Mr. \emph{Weierstrass}'s theorem\Fn{\emph{Weierstrass, Monatsber. d. Berl. Ak.} 1868. --- \emph{Kronecker, ibid.} 1874. --- \emph{Camille Jordan, Compt. rend.} 1871, II. \emph{sém., p.} 787 and \emph{Liouv. Journ.} 1874, \emph{p.} 35. --- \emph{Darboux, Liouv. Journ.} 1874, \emph{p.} 347. --- \emph{Hamburger}, this Journal, vol. 76, p. 113.}, on the other hand, all pass through irrational operations, for they rely on transforming \(A\) into a reduced form whose coefficients depend on the roots of the equation \(|a_{\alpha\beta}| = 0\). I had therefore set myself the task long ago of finding a proof of that theorem involving only rational operations. But I did not solve it (\Go{en-F16-s13}{§ 13}) until I had treated the number-theoretic problem that is the subject of this paper.

In this paper I consider the different shapes a bilinear form with integer coefficients takes when new variables are introduced for both sets of variables (\Go{en-F16-s1}{§§ 1}--7) or for only one set (\Go{en-F16-s12}{§ 12}). In \Go{en-F16-s8}{§§ 8}--\Go{en-F16-s11}{11} I apply the first investigation to the theory of linear equations and congruences, which forms the basis of the second investigation\Fn{It was only after completing this work that I saw the papers of Mr. \emph{Smith:} \Par \emph{On Systems of Linear Indeterminate Equations and Congruences, Phil. Trans. vol.} 151, \emph{p.} 293. \Par \emph{On the Arithmetical Invariants of a Rectangular Matrix, of which the Constituents are Integral Numbers, Proceedings of the London Math. Soc.} 1873, \emph{p.} 236. \Par \emph{On Systems of Linear Congruences, ibid. p.} 241. I will cite the first below as \emph{Sm.}}.

\NFolio{F16}{148}\Head{\SecMark{F16-s1}{§ 1. The conditions for equivalence of bilinear forms}§ 1. The conditions for equivalence of bilinear forms.}
Let there be given a finite system \(A\) of quantities \(a_{\alpha\beta}\) (\(\alpha = 1, \ldots m\); \(\beta = 1, \ldots n\)) arranged in rows and columns. If all its determinants of order \((l+1)\) vanish, but those of order \(l\) are not all zero, then \(l\) is called the \emph{rank} of the system. If the elements \(a_{\alpha\beta}\) are real integers (or polynomials in a parameter \(r\)), let \(d_\lambda\) be the (positive) greatest common divisor of all determinants of order \(\lambda\) of \(A\) if \(\lambda \leq l\), and let \(d_\lambda = 0\) if \(\lambda > l\). Since every determinant of order \(\lambda\) is a homogeneous linear function of determinants of order \((\lambda - 1)\), \(d_\lambda\) is divisible by \(d_{\lambda-1}\). The quotient \(e_\lambda = \frac{d_\lambda}{d_{\lambda-1}}\) (\(e_1 = d_1\), \(e_{l+\mu} = 0\)) is called the \(\lambda\)th elementary divisor of the system \(A\). I will show that \(e_\lambda\) is divisible by \(e_{\lambda-1}\). Thus if the values of the \(l\) elementary divisors of \(A\) are given in arbitrary order, we need only arrange them by size to know which is the \(\lambda\)th. To bring the numbers of the system, to which any number of rows and columns of zero elements can be added, into a convenient arrangement that can be taken in at a glance, I will multiply the elements of the \(\alpha\)th row by a variable \(x_\alpha\) and those of the \(\beta\)th column by \(y_\beta\), and add the products. I thus gather the system \(A\) into the picture of a bilinear form
\[A = \sum a_{\alpha\beta} x_\alpha y_\beta,\]
which I will denote by the same letter as the system of elements and take as the representative of the system of its coefficients. If the form \(A\) goes under the substitutions
\[(P.) \quad x_\alpha = \sum\limits_{\gamma} p_{\gamma\alpha} x'_\gamma, \qquad (Q.) \quad y_\beta = \sum\limits_{\delta} q_{\beta\delta} y'_\delta,\]
whose coefficients are integers, into the form
\[B = \sum b_{\gamma\delta} x'_\gamma y'_\delta,\]
then \(B\) is said to be \emph{contained in \(A\).} The number of new variables may be equal to, greater than, or less than the number \NFolio{F16}{149}of original variables. If \(P\) and \(Q\) denote the systems of substitution coefficients \(p_{\alpha\beta}\) and \(q_{\alpha\beta}\), or the bilinear forms
\[P = \sum p_{\alpha\beta} x_\alpha y_\beta, \quad Q = \sum q_{\alpha\beta} x_\alpha y_\beta,\]
I say that the form \(A\) goes into \(B\) under the substitutions \(P\), \(Q\). Then we have the identity
\[\sum a_{\alpha\beta} \frac{\partial P}{\partial y_\alpha} \frac{\partial Q}{\partial x_\beta} = \sum b_{\alpha\beta} x_\alpha y_\beta,\]
or, in the symbolic notation I introduced\Fn{“\emph{\Go{en-F12}{Ueber lineare Substitutionen und bilineare Formen}},” this Journal, vol. 84. I will cite this paper below as \emph{Fr.}},
\[P A Q = B.\]

Every determinant of order \(\lambda\) of the system \(B\) of coefficients of the form \(B\) is a homogeneous linear function of the determinants of order \(\lambda\) of \(A\), and hence divisible by \(d_\lambda\). Thus the greatest common divisor \(d'_\lambda\) of the determinants of order \(\lambda\) of \(B\) is also divisible by \(d_\lambda\), and consequently the rank of \(B\) is no greater than that of \(A\). Two forms that contain each other are called \emph{equivalent.} If \(A\) and \(B\) are equivalent, then not only is \(d'_\lambda\) divisible by \(d_\lambda\), but \(d_\lambda\) is also divisible by \(d'_\lambda\), so \(d_\lambda = d'_\lambda\) and therefore also \(\frac{d_\lambda}{d_{\lambda-1}} = \frac{d'_\lambda}{d'_{\lambda-1}}\), and so the rank of \(A\) equals that of \(B\). I will prove that these conditions are not only necessary but also sufficient, so that the following theorem holds:

I. \emph{For two bilinear forms to be equivalent, it is necessary and sufficient that the elementary divisors of one equal those of the other in order.}

But first I will use equivalence in a somewhat narrower sense. If the number of variables \(x'_\gamma\) equals the number of variables \(x_\alpha\), then \(P = \sum p_{\alpha\beta} x_\alpha y_\beta\) is a form in \(m^2\) variables, whose determinant I denote by \(|P| = |p_{\alpha\beta}|\) and call the \emph{determinant of the substitution} or the \emph{transformation modulus}. Two forms \(A\) and \(B\) will now be called equivalent if \(A\) goes into \(B\) under substitutions whose determinants equal \(\pm 1\) (are \emph{unimodular}). Since \NFolio{F16}{150}the inverse substitutions taking \(B\) into \(A\) then also have integer coefficients, two forms that are equivalent in this sense must also be equivalent in the former sense. But I will show that any two forms that contain each other can always be transformed into each other by unimodular substitutions\Fn{Here the two forms must be understood to depend on equally many variables; thus if one has fewer, we think of it as having additional terms with vanishing coefficients.}, so that the second, narrower definition agrees completely with the first, broader one.

\Head{\SecMark{F16-s2}{§ 2. Unimodular determinants}§ 2. Unimodular determinants.}
Since I will make frequent use of unimodular determinants below, I will briefly give here the construction that \emph{Gauss} (D. A., § 279) taught. Four others were given by \emph{Jacobi} (this Journal, vol. 69).

I. \emph{Suppose \(m < n\), let \(\alpha\) and \(\beta\) run from \(1\) to \(n\) and \(\varkappa\) and \(\lambda\) from \(1\) to \(m\), let \(e_{\alpha\beta}\) be \(1\) or \(0\) according as \(\alpha\) and \(\beta\) are equal or distinct, and let \(a_{\varkappa\alpha}\) give \(m\) rows and \(b_{\alpha\varkappa}\) give \(m\) columns, each of \(n\) numbers, satisfying the relations}\FA{q-F16-2-1}
\[\sum\limits_{\alpha} a_{\varkappa\alpha} b_{\alpha\lambda} = e_{\varkappa\lambda}.\tag{1.}\]
\emph{Then one can construct a unimodular determinant of order \(n\), \(|a_{\alpha\beta}| = 1\), in which the coefficient of \(a_{\varkappa\alpha}\) is \(b_{\alpha\varkappa}\).}

Since \(m < n\), there are \(n\) integers \(a_{\alpha}\) with no common divisor that satisfy the \(m\) homogeneous linear equations
\[\sum\limits_{\alpha} a_{\alpha} b_{\alpha\lambda} = 0 \qquad (\lambda = 1, 2, \ldots m)\]
(cf. this Journal, vol. 82, p. 236). If \(n\) numbers \(b_{\alpha}\) are then chosen so that
\[\sum\limits_{\alpha} a_{\alpha} b_{\alpha} = 1,\]
let
\[\sum\limits_{\alpha} a_{\varkappa\alpha} b_{\alpha} = h_{\varkappa}.\]

\NFolio{F16}{151}If we now set
\[a_{m+1,\alpha} = a_{\alpha}, \quad b_{\alpha,m+1} = b_{\alpha} - \sum\limits_{\lambda} h_{\lambda} b_{\alpha\lambda},\]
then
\[\begin{gathered} \sum\limits_{\alpha} a_{m+1,\alpha} b_{\alpha\lambda} = 0 = e_{m+1,\lambda}, \\ \sum\limits_{\alpha} a_{\varkappa\alpha} b_{\alpha,m+1} = \sum\limits_{\alpha} a_{\varkappa\alpha} b_{\alpha} - \sum\limits_{\lambda} h_{\lambda} (\sum\limits_{\alpha} a_{\varkappa\alpha} b_{\alpha\lambda}) = h_{\varkappa} - \sum\limits_{\lambda} h_{\lambda} e_{\varkappa\lambda} = h_{\varkappa} - h_{\varkappa} = 0 = e_{\varkappa,m+1}. \\ \sum\limits_{\alpha} a_{m+1,\alpha} b_{\alpha,m+1} = \sum a_{\alpha} b_{\alpha} - \sum\limits_{\lambda} h_{\lambda} (\sum\limits_{\alpha} a_{\alpha} b_{\alpha\lambda}) = 1 = e_{m+1,m+1}. \end{gathered}\]
We have thus added an \((m+1)\)st row to the \(m\) rows \(a_{\varkappa\alpha}\) and an \((m+1)\)st column to the \(m\) columns \(b_{\alpha\varkappa}\), so that equations \Go{en-q-F16-2-1}{(1.)} hold for \(\varkappa,\penalty300  \lambda = 1,\penalty300  2,\penalty300  \ldots m,\penalty300  m+1\). If \(m+1 < n\), we can in the same way add an \((m+2)\)nd row and column, and so on, until we have two systems of \(n^2\) quantities for which equations \Go{en-q-F16-2-1}{(1.)} hold for \(\varkappa,\penalty300  \lambda = 1,\penalty300  2 \ldots n\).

These equations, however, give
\[|a_{\alpha\beta}| \; |b_{\alpha\beta}| = |e_{\alpha\beta}| = 1,\]
and hence either
\[|a_{\alpha\beta}| = 1, \quad |b_{\alpha\beta}| = 1\]
or
\[|a_{\alpha\beta}| = -1, \quad |b_{\alpha\beta}| = -1.\]

Since relations \Go{en-q-F16-2-1}{(1.)} remain unchanged when we reverse the signs of \(a_{n\alpha}\) and \(b_{\alpha n}\), we can make either set of equations hold at will.

Thus if, for example, \(a_{\alpha}\), \(b_{\alpha}\) are \(2n\) numbers satisfying the equation \(\sum a_{\alpha} b_{\alpha} = 1\), we can give a unimodular determinant whose first row consists of the numbers \(a_{\alpha}\) and in which the coefficient of \(a_{\alpha}\) equals \(b_{\alpha}\).

\Head{\SecMark{F16-s3}{§ 3. Solving the equation aαβ xα yβ = f}§ 3. Solving the equation \(\sum a_{\alpha\beta} x_{\alpha} y_{\beta} = f\).}
I. \emph{If \(f\) is the greatest common divisor of the coefficients of the bilinear form \(A = \sum a_{\alpha\beta} x_{\alpha} y_{\beta}\), then the equation \(A = f\) can be solved in integers.}

Let the index \(\alpha\) run through the numbers from \(1\) to \(m\) and the index \(\beta\) through those from \(1\) to \(n\). Take \(n\) arbitrary numbers \(q_{\beta}\) with no common divisor for which the \(m\) expressions
\[\sum\limits_{\beta} a_{\alpha\beta} q_{\beta} = h P_{\alpha}\]
\NFolio{F16}{152}do not all vanish. Let \(h\) be their greatest common divisor, so that it is nonzero, positive, and divisible by \(f\). Since the numbers \(P_{\alpha}\) then have no common divisor, we can choose the numbers \(p_{\alpha}\) so that
\[\sum P_{\alpha} p_{\alpha} = 1, \quad \text{hence} \; \sum a_{\alpha\beta} p_{\alpha} q_{\beta} = h.\]
If now \(h = f\), the problem is solved. But if \(h > f\), and if \(h'\) is the greatest common divisor of the numbers
\[\sum\limits_{\alpha} a_{\alpha\beta} p_{\alpha} = h' Q_{\beta},\]
then
\[h' \sum Q_{\beta} q_{\beta} = h,\]
so \(h'\) is a divisor of \(h\). Now choose the numbers \(q'_{\beta}\) so that
\[\sum Q_{\beta} q'_{\beta} = 1, \quad \text{hence} \; \sum a_{\alpha\beta} p_{\alpha} q'_{\beta} = h'.\]
If \(h' < h\) and \(h''\) is the greatest common divisor of the numbers
\[\sum\limits_{\beta} a_{\alpha\beta} q'_{\beta} = h'' P'_{\alpha},\]
then
\[h'' \sum P'_{\alpha} p_{\alpha} = h',\]
so \(h''\) is a divisor of \(h'\). Then choose the numbers \(p'_{\alpha}\) so that
\[\sum P'_{\alpha} p'_{\alpha} = 1, \quad \text{hence} \; \sum a_{\alpha\beta} p'_{\alpha} q'_{\beta} = h''.\]
If \(h'' < h'\), continue in the same way.

Since the numbers \(h \geq h' \geq h'' \geq \cdots\) are all nonzero, positive, and divisible by \(f\), we must eventually have \(h^{(\nu)} = h^{(\nu+1)}\). At the latest, when \(h^{(\nu)} = f\), we must also have \(h^{(\nu+1)} = f\). Since each of the numbers \(h,\penalty300  h',\penalty300  \ldots\) is represented by the form \(A\), in the latter case the equation \(A = f\) is already solved.

Before describing what to do when \(h^{(\nu)} = h^{(\nu+1)}\), I make the following observations: If the form \(A\) goes into \(B = \sum b_{\gamma\delta} x_{\gamma} y_{\delta}\) when we replace \(x_{\alpha}\) by \(\sum\limits_{\gamma} p_{\gamma\alpha} x_{\gamma}\) and \(y_{\beta}\) by \(\sum\limits_{\delta} q_{\beta\delta} y_{\delta}\), and if both substitution determinants equal \(\pm 1\), then the greatest common divisor of the numbers \(a_{\alpha\beta}\) equals that of the numbers \(b_{\gamma\delta}\), and every solution of the equation \(B = f\) gives a solution of the equation \(A = f\). Moreover, if \(A = y_1 \sum a_{\alpha} x_{\alpha}\) contains only one variable of one set, we solve the equation \(A = f\) by setting \(y_1 = 1\) and making \(\sum a_{\alpha} x_{\alpha} = f\).

\NFolio{F16}{153}For ease of notation, suppose now that \(h = h'\), so that
\[\sum\limits_{\beta} a_{\alpha\beta} q_{\beta} = h P_{\alpha}, \quad \sum\limits_{\alpha} a_{\alpha\beta} p_{\alpha} = h Q_{\beta}, \quad \sum\limits_{\alpha,\beta} a_{\alpha\beta} p_{\alpha} q_{\beta} = h.\]
Since the numbers \(q_{\beta}\) have no common divisor, we can choose a determinant of order \(n\), \(|q_{\beta\delta}| = 1\), whose first column has entries \(q_{\beta 1} = q_{\beta}\), and likewise a determinant of order \(m\), \(|p_{\gamma\alpha}| = 1\), whose first row has entries \(p_{1\alpha} = p_{\alpha}\). Now if \(A\) goes into \(B\) when we replace \(x_{\alpha}\) by \(\sum\limits_{\gamma} p_{\gamma\alpha} x_{\gamma}\) and \(y_{\beta}\) by \(\sum\limits_{\delta} q_{\beta\delta} y_{\delta}\), then
\[\begin{aligned} b_{11} &= \sum\limits_{\alpha,\beta} a_{\alpha\beta} p_{1\alpha} q_{\beta 1} = h, \\ b_{1\delta} &= \sum\limits_{\alpha,\beta} a_{\alpha\beta} p_{1\alpha} q_{\beta\delta} = h \sum\limits_{\beta} Q_{\beta} q_{\beta\delta} = h c_{1\delta}, \\ b_{\gamma 1} &= \sum\limits_{\alpha,\beta} a_{\alpha\beta} p_{\gamma\alpha} q_{\beta 1} = h \sum\limits_{\alpha} P_{\alpha} p_{\gamma\alpha} = h c_{\gamma 1}. \end{aligned}\]

But now
\[b_{11} B = \frac{\partial B}{\partial y_1} \; \frac{\partial B}{\partial x_1} + B_1,\]
where
\[B_1 = \sum (b_{11} b_{\gamma\delta} - b_{\gamma 1} b_{1\delta}) x_{\gamma} y_{\delta}\]
does not contain the variables \(x_1, y_1\). Thus
\[B = h (x_1 + c_{21} x_2 + \cdots + c_{m1} x_m) (y_1 + c_{12} y_2 + \cdots + c_{1n} y_n) + \sum (b_{\gamma\delta} - b_{\gamma 1} c_{1\delta}) x_{\gamma} y_{\delta}.\]
If, then, we replace
\[x_1 + c_{21} x_2 + \cdots + c_{m1} x_m\]
by \(x_1\) and leave \(x_2, \ldots x_m\) unchanged (which is a unimodular substitution), and likewise replace
\[y_1 + c_{12} y_2 + \cdots + c_{1n} y_n\]
by \(y_1\), then \(B\) goes into
\[C = h x_1 y_1 + G,\]
where \(G = \sum g_{\gamma\delta} x_{\gamma} y_{\delta}\) does not contain the variables \(x_1\), \(y_1\). We have already dealt with the case where \(G\) vanishes identically, so that \(h = f\). If the form \(G\) is not zero, let \(g\) be the greatest common divisor of its coefficients. If we now assume that the problem is already solved for forms \(G\) with at least one fewer variable in each set than \(A\), we can choose the numbers \(u_{\gamma}\), \(v_{\delta}\) so that
\[\sum g_{\gamma\delta} u_{\gamma} v_{\delta} = g.\]
Since \(f\) is the greatest common divisor of \(g\) and \(h\), we \NFolio{F16}{154}can find two numbers \(z\) and \(w\) satisfying the equation
\[hz + gw = f \text{ or } hz + w \sum g_{\gamma\delta} u_\gamma v_\delta = f.\]
If we now write \(z\) as a product of two factors \(x_1 y_1\) in any way and \(w\) as \(uv\), and set \(u u_\gamma = x_\gamma\), \(v v_\delta = y_\delta\), we get a solution of the equation \(C = f\) from which a solution of the equation \(A = f\) can be derived.

This method of solving the equation \(A = f\) is modeled on the procedure taught by \emph{Gauss} (D. A. 236) (cf. Remark 3.). I add the following remarks:

1) Since \(\sum P_\alpha p_\alpha = 1\) and \(\sum Q_\beta q_\beta = 1\), we can choose the determinant \(|p_{\gamma\alpha}| = 1\) by \Go{en-F16-s2}{§ 2} so that not only \(p_{1\alpha} = p_\alpha\), but the coefficient of \(p_{1\alpha}\) in this determinant is also \(P_\alpha\); and similarly for the determinant \(|q_{\beta\delta}|\). Then \(b_{\gamma 1} = b_{1\delta} = 0\), and \(A\) goes directly under the substitutions \(P\), \(Q\) into \(h x_1 y_1 + G\), where \(G\) does not contain the variables \(x_1\), \(y_1\).

2) Just as the form \(A\) was transformed above by unimodular substitutions into \(h_1 x_1 y_1 + A_1\), where \(A_1\) does not contain the variables \(x_1\) \(y_1\), the form \(A_1\), if it is not zero, can be transformed into \(h_2 x_2 y_2 + A_2\), where \(A_2\) does not contain the variables \(x_1\), \(y_1\), \(x_2\), \(y_2\), and so on. Since we must eventually reach a vanishing form, \(A\) is finally transformed in this way into
\[H = h_1 x_1 y_1 + h_2 x_2 y_2 + \cdots + h_l x_l y_l.\]
The coefficients of this form \(H\), which is equivalent to the form \(A\), will be examined more closely in \Go{en-F16-s6}{§ 6}.

3) If the rank \(l\) of the form \(A\) equals 2, if \(f = 1\), \(a_{\alpha\beta} = -a_{\beta\alpha}\), \(a_{\alpha\alpha} = 0\), and \(m = n\), then in the proof above, if \(h > 1\), we must already have \(h' = 1\). For if we set, for brevity,
\[\sum a_{\alpha\beta} u_\alpha v_\beta = (uv), \text{ hence } (uu) = 0, (uv) = -(vu),\]
then the skew determinant of order four satisfies
\[\sum \pm (xx)(yy)(pp)(qq) = 0,\]
since it is a linear combination entirely of determinants of order four of \(A\). Hence its square root also vanishes:
\[(xy)(pq) + (xp)(qy) + (xq)(yp) = 0.\]
\NFolio{F16}{155}In other words,
\[hA = (\sum h P_\alpha x_\alpha)(\sum h' Q_\beta y_\beta) - (\sum h P_\beta y_\beta)(\sum h' Q_\alpha x_\alpha),\]
and therefore
\[a_{\alpha\beta} = h'(P_\alpha Q_\beta - P_\beta Q_\alpha).\]

Thus if the greatest common divisor \(f\) of the coefficients \(a_{\alpha\beta}\) is 1, then \(h' = 1\) must hold. For \(l = 2\), that is, for the determinants of order three of \(A\) all to be zero, it is necessary and sufficient that the principal minors of order four of \(A\), which are squares, all vanish (this Journal, vol. 82, p. 244). This gives the theorem:

II. \emph{If the \(n^2\) numbers \(a_{\alpha\beta}\) have no common divisor and satisfy the equations}
\[a_{\alpha\alpha} = 0, a_{\alpha\beta} + a_{\beta\alpha} = 0, a_{\alpha\beta} a_{\gamma\delta} + a_{\alpha\gamma} a_{\delta\beta} + a_{\alpha\delta} a_{\beta\gamma} = 0,\]
\emph{then we can choose \(2n\) numbers \(P_\alpha\), \(Q_\beta\) so that \(a_{\alpha\beta} = P_\alpha Q_\beta - P_\beta Q_\alpha\).}

If \(h' = 1\), then we must also have \(h'' = 1\). But the calculation just carried out remains unchanged if we use the numbers \(q'_\beta\) in place of the numbers \(q_\beta\) and the numbers \(P'_\alpha\) in place of the numbers \(P_\alpha\). It follows that:

III. \emph{If the \(n^2\) numbers \(a_{\alpha\beta}\) have no common divisor and satisfy the equations}
\[a_{\alpha\alpha} = 0, a_{\alpha\beta} + a_{\beta\alpha} = 0, a_{\alpha\beta} a_{\gamma\delta} + a_{\alpha\gamma} a_{\delta\beta} + a_{\alpha\delta} a_{\beta\gamma} = 0,\]
\emph{then we can choose \(2n\) numbers \(p_\alpha\), \(q_\beta\) so that, if we set \(\sum\limits_{\beta} a_{\alpha\beta} q_\beta = P_\alpha\) and \(\sum\limits_{\alpha} a_{\alpha\beta} p_\alpha = Q_\beta\), we have \(a_{\alpha\beta} = P_\alpha Q_\beta - P_\beta Q_\alpha\).}

\Head{\SecMark{F16-s4}{§ 4. Solving the equation aαβ xαyβ= f by another method}§ 4. Solving the equation \(\sum a_{\alpha\beta} x_\alpha y_\beta = f\) by another method.}
I. \emph{If \(f\) is the greatest common divisor of the numbers \(a_{\alpha\beta}\), then we can choose \(y_1,\penalty300  y_2,\penalty300  \ldots y_n\) so that the numbers}
\[A_\alpha = a_{\alpha 1} y_1 + a_{\alpha 2} y_2 + \cdots + a_{\alpha n} y_n\]
\emph{also have no common divisor greater than \(f\).}

For the numbers \(A_\alpha\) are all divisible by \(f\), and if
\[\sum a_{\alpha\beta} x_\alpha y_\beta = \sum A_\alpha x_\alpha = f,\]
then they cannot all be divisible by a number greater than \(f\). The above \NFolio{F16}{156}theorem can be proved independently of \Go{en-F16-s3}{§ 3} as follows\Fn{The case in which the rank of the system of coefficients equals \(m \leq n\) offers particular simplifications here, so it can easily be dealt with even without arguing from \(n - 1\) to \(n\). Cf. \emph{Sm.} p. 314.}:

If \(a_\alpha\), \(b_\alpha\) are \(2m\) numbers with no common divisor, we can choose \(x\) so that the \(m\) numbers \(a_\alpha x + b_\alpha\) are not all divisible by an arbitrarily given prime number \(p\). Indeed, if \(b_\alpha\) is not divisible by \(p\) and \(x \equiv 0 \pmod{p}\), then \(a_\alpha x + b_\alpha\) is not divisible by \(p\); but if \(b_1, \ldots b_m\) all have the divisor \(p\), then \(a_1, \ldots a_m\) cannot all have it. If \(a_\alpha\) is not divisible by \(p\) and \(x \equiv 1 \pmod{p}\), then \(a_\alpha x + b_\alpha\) is not divisible by \(p\). If \(p,\penalty300  q,\penalty300  \ldots\) are several prime numbers, we can also choose \(x\) so that none of them divides all the \(m\) numbers \(a_\alpha x + b_\alpha\). For several congruences \(x \equiv 0\) or \(1 \pmod{p}\), \(x \equiv 0\) or \(1 \pmod{q}\), \(\ldots\) can be satisfied at the same time. Thus if \(d\) is any given number, we can give the quantity \(x\) a value for which the \(m + 1\) numbers \(a_\alpha x + b_\alpha\) and \(d\) have no common divisor. A common divisor of the \(m\) numbers \(a_\alpha x + b_\alpha\) also divides the determinants
\[a_\alpha (a_\beta x + b_\beta) - a_\beta (a_\alpha x + b_\alpha) = a_\alpha b_\beta - a_\beta b_\alpha.\]
If these are not all zero, if \(d\) is their greatest common divisor, and if the \(m + 1\) numbers \(a_\alpha x + b_\alpha\) and \(d\) have no common divisor, then the \(m\) numbers \(a_\alpha x + b_\alpha\) alone cannot have a common divisor either. We can therefore choose \(x\) and \(y\) (for example, \(y = 1\)) so that the \(m\) numbers \(a_\alpha x + b_\alpha y\) have no common divisor.

But if the determinants \(a_\alpha b_\beta - a_\beta b_\alpha\) are all zero, then \(a_\alpha x + b_\alpha y = c_\alpha (ax + by)\), where \(c_\alpha\) is the greatest common divisor of \(a_\alpha\) and \(b_\alpha\). Since the \(2m\) numbers \(a_\alpha\), \(b_\alpha\) are relatively prime, so are the \(m\) numbers \(c_\alpha\), and so are the two numbers \(a\) and \(b\). Thus if we choose \(x\) and \(y\) so that \(ax + by = 1\), the \(m\) numbers \(a_\alpha x + b_\alpha y\) have no common divisor in this case either. More generally, if \(f\) is the greatest common divisor of the \(2m\) numbers \(a_\alpha\), \(b_\alpha\), then we can give the variables \(x\), \(y\) values for which \(f\) is also the greatest common divisor of the \(m\) numbers \(a_\alpha x + b_\alpha y\).

\NFolio{F16}{157}Let us now assume that the theorem to be proved holds for linear forms in \(n - 1\) variables. If \(g\) is the greatest common divisor of the numbers \(a_{\alpha\delta}\) (\(\alpha = 1,\penalty300  2,\penalty300  \ldots m\); \(\delta = 2,\penalty300  3,\penalty300  \ldots n\)), we can then choose \(v_2,\penalty300  v_3,\penalty300  \ldots v_n\) so that \(g\) is also the greatest common divisor of the \(m\) numbers
\[b_\alpha = a_{\alpha 2} v_2 + a_{\alpha 3} v_3 + \cdots + a_{\alpha n} v_n.\]
Since \(f\) is then the greatest common divisor of the \(2m\) numbers \(a_{\alpha 1}\), \(b_\alpha\), we can choose \(y_1\), \(v\) so that the \(m\) numbers \(a_{\alpha 1} y_1 + b_\alpha v\), or, setting \(v v_\delta = y_\delta\), the \(m\) numbers
\[A_\alpha = a_{\alpha 1} y_1 + a_{\alpha 2} y_2 + \cdots + a_{\alpha n} y_n,\]
also have no common divisor greater than \(f\).

We can then choose the \(m\) numbers \(x_\alpha\) so that
\[f = \sum A_\alpha x_\alpha = \sum a_{\alpha\beta} x_\alpha y_\beta.\]

If \(f\) is the greatest common divisor of the numbers \(a_{\alpha\beta\gamma}\), we can choose the numbers \(z_\gamma\) so that \(f\) is also the greatest common divisor of the numbers \(\sum\limits_{\gamma} a_{\alpha\beta\gamma} z_\gamma = A_{\alpha\beta}\). But then we can choose the numbers \(x_\alpha\), \(y_\beta\) so that
\[f = \sum A_{\alpha\beta} x_\alpha y_\beta = \sum a_{\alpha\beta\gamma} x_\alpha y_\beta z_\gamma.\]
Applying this argument repeatedly gives the theorem:

II. \emph{A function that is homogeneous and linear in each of several sets of variables can take any value divisible by the greatest common divisor of its coefficients.}

\Head{\SecMark{F16-s5}{§ 5. Reduction of a bilinear form to normal form}§ 5. Reduction of a bilinear form to normal form.}
If the coefficients of the bilinear form
\[A = \sum a_{\alpha\beta} x_\alpha y_\beta\]
have greatest common divisor \(f_1\), its variables \(x_1, \ldots x_m\); \(y_1, \ldots y_n\) can be given values \(x_\alpha = p_{1\alpha}\), \(y_\beta = q_{\beta 1}\) for which \(A = f_1\), so that
\[\sum \frac{a_{\alpha\beta}}{f_1} p_{1\alpha} q_{\beta 1} = 1.\]
The \(m\) numbers \(p_{1\alpha}\) therefore have no common divisor, and neither do the \(n\) numbers \(q_{\beta 1}\), so we can form a determinant of order \(m\), \(|p_{\alpha\beta}| = 1\), and a determinant of order \(n\), \(|q_{\alpha\beta}| = 1\).

\NFolio{F16}{158}If then
\[P = \sum p_{\alpha\beta} x_\alpha y_\beta, \quad Q = \sum q_{\alpha\beta} x_\alpha y_\beta\]
and
\[\sum a_{\alpha\beta} \frac{\partial P}{\partial y_\alpha} \frac{\partial Q}{\partial x_\beta} = f_1 \sum g_{\alpha\beta} x_\alpha y_\beta = f_1 G,\]
we have \(g_{11} = 1\), and hence
\[G = \frac{\partial G}{\partial y_1} \frac{\partial G}{\partial x_1} + A_1,\]
where the form
\[A_1 = \sum (g_{\alpha\beta} - g_{\alpha 1} g_{1\beta}) x_\alpha y_\beta\]
does not contain the variables \(x_1\), \(y_1\). If we replace
\[\frac{\partial G}{\partial y_1} = x_1 + g_{21} x_2 + \cdots + g_{m1} x_m\]
by \(x_1\) and leave \(x_2, \ldots x_m\) unchanged (which is a unimodular substitution), and likewise replace \(\frac{\partial G}{\partial x_1}\) by \(y_1\), we get the form equivalent to \(A\),
\[f_1 x_1 y_1 + f_1 A_1.\]

If the form \(A_1\) does not vanish identically and the greatest common divisor of its coefficients equals \(f_2\), it can be transformed in the same way into
\[f_2 x_2 y_2 + f_2 A_2,\]
where \(A_2\) does not contain the variables \(x_1\), \(y_1\), \(x_2\), \(y_2\). If we continue until we reach an identically vanishing form \(A_l\), we will have transformed \(A\) by unimodular substitutions into
\[F = f_1 x_1 y_1 + f_1 f_2 x_2 y_2 + f_1 f_2 f_3 x_3 y_3 + \cdots + f_1 f_2 \cdots f_l x_l y_l,\tag{1.}\]
or, setting
\[e_\lambda = f_1 f_2 \cdots f_\lambda,\tag{2.}\]
into
\[F = e_1 x_1 y_1 + e_2 x_2 y_2 + e_3 x_3 y_3 + \cdots + e_l x_l y_l. \tag{3.}\]
This form, in which \(e_\lambda\) is nonzero, positive, and divisible by \(e_{\lambda-1}\), is called the \emph{reduced form} of the form \(A\). (For the case \(l = m\) cf. \emph{Sm.} p. 314.) The rank of \(F\) equals \(l\), and because \(e_\lambda\) is divisible by \(e_{\lambda-1}\), the greatest common divisor of all the determinants of order \(\lambda\) of \(F\) equals
\[d_\lambda = e_1 e_2 \cdots e_\lambda = f_1^\lambda f_2^{\lambda-1} \cdots f_\lambda. \tag{4.}\]

\NFolio{F16}{159}Thus
\[e_\lambda = \frac{d_\lambda}{d_{\lambda-1}}\tag{5.}\]
is the \(\lambda\)th elementary divisor of the form
\[F = d_1 x_1 y_1 + \frac{d_2}{d_1} x_2 y_2 + \frac{d_3}{d_2} x_3 y_3 + \cdots + \frac{d_l}{d_{l-1}} x_l y_l. \tag{6.}\]

Now since \(A\) is equivalent to the form \(F\), by \Go{en-F16-s1}{§ 1} the rank of \(A\) must also equal \(l\), and the \(\lambda\)th elementary divisor of \(A\) must equal \(e_\lambda\). The equation
\[f_\lambda = \frac{e_\lambda}{e_{\lambda-1}}\tag{7.}\]
therefore gives the theorem:

I. \emph{If, in a system of integers arranged in rows and columns, \(d_\lambda\) is the greatest common divisor of all the determinants of order \(\lambda\), then not only the quotients \(\frac{d_\lambda}{d_{\lambda-1}} = e_\lambda\) but also the quotients \(\frac{e_\lambda}{e_{\lambda-1}} = f_\lambda\) are integers.}

Thus if \(d_1 = d_2 = \cdots = d_\varkappa = 1\), so that \(e_1 = e_2 = \cdots = e_\varkappa = 1\) and \(f_1 = f_2 = \cdots = f_\varkappa = 1\), and if \(d_{\varkappa+1} = e_{\varkappa+1} = f_{\varkappa+1}\) is different from 1, then
\[\begin{aligned} & d_l > d_{l-1} > \cdots > d_{\varkappa+1} > d_\varkappa = d_{\varkappa-1} = \cdots = d_1 = 1, \\ & e_l \geq e_{l-1} \geq \cdots \geq e_{\varkappa+1} > e_\varkappa = e_{\varkappa-1} = \cdots = e_1 = 1. \end{aligned}\]

Two equivalent forms have the same rank and the same elementary divisors. The elementary divisors also determine the rank \(l\), in that \(e_{l+1} = 0\) and \(e_l\) is nonzero. Now since the coefficients of \(F\) are the elementary divisors of \(F\), two reduced forms cannot be equivalent unless they are identical. Moreover, two forms with the same elementary divisors can be transformed by unimodular substitutions into the same reduced form, and hence into each other. Thus agreement of the elementary divisors is the necessary and sufficient condition for two forms to be equivalent, or, in other words, the numbers \(e_1\), \(e_2, \ldots e_l\) form a complete system of invariants of the form \(A\).

\NFolio{F16}{160}If, for example, two forms have the same rank \(l\), and the greatest common divisor of the determinants of order \(l\) is the same product of distinct prime numbers for both, then they are equivalent.

If we call the form \(A' = \sum a_{\alpha\beta} y_\alpha x_\beta\) in the variables \(x_1, \ldots x_n\); \(y_1, \ldots y_m\) the \emph{conjugate} form of \(A\), then \(A\) and \(A'\) have the same elementary divisors. Consequently every form is equivalent to its conjugate.

If two forms contain each other, then by \Go{en-F16-s1}{§ 1} they have the same elementary divisors and can therefore be transformed into each other by unimodular substitutions.

If the rank \(l\) of the form \(A\) is less than \(m\) or \(n\), then \(A\) is equivalent to a form in \(l\) pairs of variables whose determinant is nonzero (cf. \Go{en-F16-s3}{§ 3}, Remark 2). But if \(l = m = n\), so that the form \(A\) contains \(n\) variables from each set, and if its determinant \(\pm d\) is nonzero, then \(A\) can be reduced to the form
\[F = f_1 x_1 y_1 + f_1 f_2 x_2 y_2 + \cdots + f_1 f_2 \cdots f_n x_n y_n,\]
and
\[d = f_1^n f_2^{n-1} \cdots f_n.\]

The number of ways in which \(d\) can be represented in this way is therefore the number \(h(d)\) of classes of inequivalent forms into which the bilinear forms with nonzero determinant of order \(n\), \(\pm d\), fall. If we split \(d\) into two relatively prime factors \(d' d''\), then, as is easy to see, \(h(d) = h(d') \cdot h(d'')\). If \(a\) is a prime number and \(d = a^\alpha\), then there are as many ways of representing \(d\) as above as there are ways of putting the exponent into the form
\[\alpha = n\alpha_1 + (n-1)\alpha_2 + \cdots + \alpha_n.\]
This number is the coefficient of \(x^\alpha\) in the series expansion
\[\frac{1}{(1-x)(1-x^2) \cdots (1-x^n)} = h_0 + h_1 x + h_2 x^2 + \cdots.\]

Thus if \(a\), \(b\), \(c, \ldots\) are distinct prime numbers, then the forms of determinant \(\pm d = a^\alpha b^\beta c^\gamma \ldots\) fall into \(h_\alpha h_\beta h_\gamma \ldots\) classes (cf. \emph{Cayley}, this Journal, vol. 50, p. 315). This number does not depend on which prime numbers divide \(d\); it is determined only by the exponents with which these prime numbers occur in \(d\).

\NFolio{F16}{161}If the determinant of the form \(A\) in \(n\) pairs of variables is nonzero, then
\[A^{-1} = - \begin{vmatrix} a_{\alpha\beta} & y_\alpha \\ x_\beta & 0 \end{vmatrix} : |a_{\alpha\beta}|\]
is called the \emph{reciprocal} form of \(A\) (\emph{Fr.} p. 7). If \(P\) and \(Q\) are the substitutions that transform \(A\) into the reduced form
\[F = e_1 x_1 y_1 + e_2 x_2 y_2 + \cdots + e_n x_n y_n,\]
then by passing to the reciprocal forms and multiplying by the constant \(k\) (\emph{Fr.} \Go{en-F12-s2}{§ 2}, II), we get from the equation
\[P A Q = F\]
the equation
\[Q^{-1} (k A^{-1}) P^{-1} = k F^{-1} = \frac{k}{e_1} x_1 y_1 + \frac{k}{e_2} x_2 y_2 + \cdots + \frac{k}{e_n} x_n y_n.\]
If \(k\) is divisible by \(e_n\)\Fn{If we say that a fraction \(a\) is divisible by another fraction \(b\) when the quotient \(\frac{a}{b}\) is an integer, we can extend the notion of greatest common divisor (measure) to fractions as well. The denominator of the greatest common divisor of several fractions is their least common denominator. Thus \(e_n e_{n-1} \ldots e_{\lambda+1} = \frac{d_n}{d_\lambda}\) is the least common denominator of all the determinants of order \((n-\lambda)\) of \(A^{-1}\).}, then the coefficients of the forms \(k A^{-1}\) and \(k F^{-1}\) are integers. So are the coefficients of the unimodular substitutions \(Q^{-1}\) and \(P^{-1}\). Since, further, \(\frac{k}{e_\lambda}\) is divisible by \(\frac{k}{e_{\lambda+1}}\), \(k F^{-1}\) is the reduced form of \(k A^{-1}\).

II. \emph{If \(e_\lambda\) is the \(\lambda\)th elementary divisor of a form in \(n\) pairs of variables with nonzero determinant and \(k\) is divisible by \(e_n\), then \(\frac{k}{e_{n-\lambda+1}}\) is the \(\lambda\)th elementary divisor of the reciprocal form multiplied by \(k\).}

\Head{\SecMark{F16-s6}{§ 6. Simple elementary divisors and systems of composite elementary divisors}§ 6. Simple elementary divisors and systems of composite elementary divisors.}
From Theorem I, \Go{en-F16-s5}{§ 5} we get the corollary (cf. \emph{Cayley}, this Journal, vol. 50, p. 314):

I. \emph{If a prime number occurs with exponent \(\delta_\lambda\) in the greatest common divisor of all the determinants of order \(\lambda\) of a system of elements, then} \NFolio{F16}{162}\emph{not only the first but also the second differences of the numbers \(\delta_\lambda\) are nonnegative.}

Thus if \(\varepsilon_\lambda = \delta_\lambda - \delta_{\lambda-1}\) and if \(\delta_\varkappa = 0\) while \(\delta_{\varkappa+1}\) is nonzero, then
\[\begin{gathered} \delta_l > \delta_{l-1} > \cdots > \delta_{\varkappa+1} > \delta_\varkappa = \delta_{\varkappa-1} = \cdots = \delta_1 = 0, \\ \varepsilon_l \geq \varepsilon_{l-1} \geq \cdots \geq \varepsilon_{\varkappa+1} > \varepsilon_\varkappa = \varepsilon_{\varkappa-1} = \cdots = \varepsilon_1 = 0. \end{gathered}\]
Every prime number that divides \(d_\lambda\) must therefore also occur in \(e_\lambda\), though possibly to a lower power. If the prime factorization is
\[e_\lambda = a^{\alpha_\lambda} b^{\beta_\lambda} c^{\gamma_\lambda} \cdots,\]
then \(a^{\alpha_\lambda}\), \(b^{\beta_\lambda}\), \(\ldots\) \((\lambda = 1,\penalty300  2,\penalty300  \ldots l)\) are called the \emph{simple elementary divisors}\Fn{Mr. \emph{Kronecker} (Monatsber. d. Berl. Ak. 1874, March) uses this name in quite a different sense, namely for an elementary divisor \(a^\alpha\) whose exponent \(\alpha = 1\). But one can just as easily say “elementary divisor of the first degree,” and so easily do without a special name.} of the system \(A\), and \(a\) is called the base and \(\alpha\) the degree of the simple elementary divisor \(a^\alpha\). If all the simple elementary divisors \(a^\alpha\), \(a^{\alpha'}\), \(\ldots\) \(b^\beta\), \(\ldots\) are known in any order, the inequality \(\alpha_\lambda \geq \alpha_{\lambda-1}\) lets us easily combine them into the elementary divisors \(e_\lambda\). The highest powers of \(a\), \(b\), \(\ldots\) are the factors of \(e_l\), the next highest are those of \(e_{l-1}\), and so on. I will use this observation to determine the elementary divisors of the form
\[H = h_1 x_1 y_1 + h_2 x_2 y_2 + \cdots + h_l x_l y_l\]
of rank \(l\), whose coefficients \(h_\lambda\) are all nonzero. Let a prime number \(a\) dividing \(h_1 h_2 \ldots h_l = d_l\) occur in \(h_\lambda\) to the power \(\varrho_\lambda\), and let the greatest of the numbers \(\varrho_\lambda\) be \(\alpha_l\), the next greatest \(\alpha_{l-1}\), and so on. Then \(d_l\) contains the prime number \(a\) to the power \(\alpha_1 + \alpha_2 + \cdots + \alpha_l\). The nonvanishing determinants of order \((l-1)\) of \(H\), namely \(h_2 h_3, \cdots h_l\), \(h_1 h_3 \cdots h_l\), \(\cdots\) \(h_1 h_2 \cdots h_{l-1}\), all contain the prime number \(a\) to the power \(\alpha_1 + \alpha_2 + \cdots + \alpha_{l-1}\), and one contains it to no higher power. Thus the greatest common divisor \(d_{l-1}\) of the determinants of order \((l-1)\) of \(H\) contains it to the same power. Consequently \(\frac{d_l}{d_{l-1}} = e_l\) is divisible by the \(\alpha_l\)th power of \(a\), and likewise \NFolio{F16}{163}\(\frac{d_{l-1}}{d_{l-2}} = e_{l-1}\) by the \(\alpha_{l-1}\)th, and so on. Hence the numbers \(a^{\alpha_\lambda}\) \((\lambda = l,\penalty300  l-1,\penalty300  \ldots 1)\), or in another order the numbers \(a^{\varrho_\lambda}\), are the simple elementary divisors of \(H\) with base \(a\). Thus we find the simple elementary divisors of \(H\) by factoring each coefficient \(h_\lambda\) into powers of distinct prime numbers. Then \(e_l\) is the product of the highest powers to which the different prime numbers occur in the numbers \(h_\lambda\), \(e_{l-1}\) the product of the next highest, and so on, and \(e_1\) the product of the lowest powers. Thus \(e_l\) is the least common multiple and \(e_1\) the greatest common divisor of the coefficients \(h_\lambda\), and we see that the notion of elementary divisors generalizes the notions of the least common multiple and greatest common divisor of two numbers to systems of more than two numbers. If we now call \(l\) numbers \(h_\lambda\) a \emph{system of composite elementary divisors} of the form \(A\) of rank \(l\) when the powers of distinct prime numbers of which they are products are all the simple elementary divisors of \(A\), we get the theorems:

II. \emph{If a form \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) is transformed in any way by unimodular substitutions into \(H = \sum h_\lambda x_\lambda y_\lambda\), then the number of pairs of variables in \(H\) equals the rank of \(A\), and the coefficients of \(H\) form a system of composite elementary divisors of \(A\).}

III. \emph{If the numbers \(h_\lambda\) form any system of composite elementary divisors of a form, then the form \(\sum h_\lambda x_\lambda y_\lambda\) is equivalent to it.}

A form is called \emph{decomposable} if it is the sum of two or more forms that have no variable in common. If, for example, \(A'\) depends only on the variables \(x_1, \ldots x_r\); \(y_1, \ldots y_s\) and \(A''\) only on the variables \(x_{r+1}, \ldots x_m\); \(y_{s+1}, \ldots y_n\), then \(A = A' + A''\) decomposes into the two parts \(A'\) and \(A''\). Every nonzero determinant of order \(\lambda\) of \(A\) is the product of a determinant of order \(\varkappa\) of \(A'\) and one of order \((\lambda-\varkappa)\) of \(A''\). The rank of a decomposable form equals the sum of the ranks of its individual parts. If \(d_\lambda\), \(d'_\lambda\), \(d''_\lambda\) are the greatest common divisors of the determinants of order \(\lambda\) in the forms \(A\), \(A'\), \(A''\), then \(d_\lambda\) is the greatest common divisor of the numbers \(d'_\lambda\), \(d'_{\lambda-1} d''_1\), \(d'_{\lambda-2} d''_2\), \(\cdots\) \(d'_1 d''_{\lambda-1}\), \(d''_\lambda\).

\NFolio{F16}{164}By \Go{en-F16-s3}{§ 3}, if \(k\) denotes the rank of \(A'\) and \(l-k\) that of \(A''\), we can transform \(A'\) by unimodular substitutions into
\[H' = h_1 x_1 y_1 + h_2 x_2 y_2 + \cdots + h_k x_k y_k\]
and \(A''\) into
\[H'' = h_{k+1} x_{k+1} y_{k+1} + \cdots + h_l x_l y_l,\]
and thus \(A = A' + A''\) into
\[H = H' + H'' = h_1 x_1 y_1 + h_2 x_2 y_2 + \cdots + h_l x_l y_l.\]
Since equivalent forms have the same simple elementary divisors, Theorem II gives:

IV. \emph{The simple elementary divisors of a decomposable form are those of its individual parts taken together.}

If, for example, \(q_\beta\) are \(n\) arbitrary numbers with no common divisor for which the \(m\) expressions \(\sum\limits_{\beta} a_{\alpha\beta} q_\beta = h P_\alpha\) do not all vanish, if \(h\) is their greatest common divisor, and if \(\sum P_\alpha p_\alpha = 1\), then the greatest common divisor \(h'\) of the \(n\) numbers \(\sum\limits_{\alpha} a_{\alpha\beta} p_\alpha = h' Q_\beta\) is either equal to \(h\) or a divisor of \(h\) (\Go{en-F16-s3}{§ 3}). If \(h' = h\), then \(A\) is equivalent to a decomposable form \(C = h x_1 y_1 + G\), where \(G\) does not contain the variables \(x_1\), \(y_1\). The simple elementary divisors of \(C\) are therefore those of \(G\) together with the powers of distinct prime numbers that occur in \(h\). It follows that:

V. \emph{If \(h = \sum\limits_{\alpha,\beta} a_{\alpha\beta} p_\alpha q_\beta\) is a common divisor of the numbers \(\sum\limits_{\beta} a_{\alpha\beta} q_\beta\) and \(\sum\limits_{\alpha} a_{\alpha\beta} p_\alpha\), then the powers of distinct prime numbers whose product is \(h\) are simple elementary divisors of the system \(a_{\alpha\beta}\).}

Thus if \(h\) does not meet this condition, we must have \(h' < h\).

To give an example of Theorem II., let \(\varphi(m)\) be an integer calculated from the number \(m\) by any rule, and, as \(d\) runs through all the divisors of \(m\), let
\[\sum \varphi(d) = f(m).\]
Let \(a_\lambda\) \((\lambda = 1,\penalty300  2,\penalty300  \ldots n)\) be \(n\) distinct integers, and suppose that whenever \(m\) is among them, all the divisors of \(m\) are among them too. If \(p_{\alpha\beta} = 1\) when \(a_\alpha\) divides \(a_\beta\) and is otherwise \(0\), then \(p_{\alpha\alpha} = 1\), and if \(a_1 < a_2 < \cdots < a_n\), then \(p_{\alpha\beta} = 0\) for \(\alpha > \beta\). The determinant of order \(n\) is therefore \(|p_{\alpha\beta}| = 1\), even when the numbers \(a_\lambda\) are not arranged by size. Now if the quadratic form \(\sum \varphi(a_\lambda) y_\lambda^2\) goes under the unimodular \NFolio{F16}{165}substitution \(y_\lambda = \sum\limits_{\gamma} p_{\lambda\gamma} x_\gamma\) into \(\sum b_{\alpha\beta} x_\alpha x_\beta\), then \(b_{\alpha\beta} = \sum\limits_{\lambda} \varphi(a_\lambda) p_{\lambda\alpha} p_{\lambda\beta}\). The product \(p_{\lambda\alpha} p_{\lambda\beta}\) is nonzero and equal to \(1\) only when \(a_\lambda\) divides both \(a_\alpha\) and \(a_\beta\), and hence also their greatest common divisor \(a_{\alpha\beta}\). Thus \(b_{\alpha\beta} = \sum \varphi(d)\), where \(d\) runs through all the divisors of \(a_{\alpha\beta}\), or \(b_{\alpha\beta} = f(a_{\alpha\beta})\). The quadratic form \(\sum f(a_{\alpha\beta}) x_\alpha x_\beta\) is therefore equivalent to the form \(\sum \varphi(a_\lambda) y_\lambda^2\) (\emph{Smith, Proceedings of the London mathematical society, vol. VII, p.} 208). If \(a_\lambda = \lambda\) and \(\varphi(m)\) is the number of elements of a complete residue system \(\pmod{m}\) that are relatively prime to \(m\), then \(f(m) = m\). Thus if \(a_{\alpha\beta}\) is the greatest common divisor of \(\alpha\) and \(\beta\), then \(\varphi(1)\), \(\varphi(2)\), \(\ldots\) \(\varphi(n)\) are \(n\) composite elementary divisors of the system \(a_{\alpha\beta}\), and the quadratic form \(\sum a_{\alpha\beta} x_\alpha x_\beta\) is equivalent to the form \(\sum \varphi(\lambda) y_\lambda^2\)\Fn{If \(a_{\alpha\beta\gamma\ldots\varkappa}\) is the greatest common divisor of the \(k\) \((\leq n)\) numbers \(a_\alpha\), \(a_\beta\), \(a_\gamma\), \(\ldots\) \(a_\varkappa\), then likewise the form of degree \(k\), \(\sum f(a_{\alpha\beta\gamma\ldots\varkappa}) x_\alpha x_\beta x_\gamma \ldots x_\varkappa\), is equivalent to the form \(\sum \varphi(a_\lambda) y_\lambda^k\). Thus if, in an algebraic invariant of the former form, we replace those coefficients \(f(a_{\alpha\beta\gamma\ldots\varkappa})\) whose indices are not all equal by zero, and those whose indices are all equal to \(\lambda\) by \(\varphi(a_\lambda)\), the invariant remains unchanged.}.

\Head{\SecMark{F16-s7}{§ 7. Alternating bilinear forms}§ 7. Alternating bilinear forms.}
If \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) is a bilinear form in the variables \(x_1, \ldots x_m\); \(y_1, \ldots y_n\), then the determinant
\[\begin{vmatrix} A & \frac{\partial A}{\partial y_1} & \cdots & \frac{\partial A}{\partial y_k} \\ \frac{\partial A}{\partial x_1} & a_{11} & \cdots & a_{1k} \\ \dots & \dots & \dots & \dots \\ \frac{\partial A}{\partial x_k} & a_{k1} & \cdots & a_{kk}\end{vmatrix}\]
represents a bilinear form that is independent of \(x_1\), \(y_1\), \(\ldots\) \(x_k\), \(y_k\). I will use this remark to replace the normal form \(F\) (\Go{en-F16-s5}{§ 5}) by another one in the case where \(A\) is an alternating form, so that \(a_{\alpha\beta} = -a_{\beta\alpha}\), \(a_{\alpha\alpha} = 0\), \(m = n\).

\NFolio{F16}{166}Let \(f_1\) be the greatest common divisor of the coefficients of \(A\), and let \(x_\alpha = p_{1\alpha}\), \(y_\beta = p_{2\beta}\) be values for which
\[\sum a_{\alpha\beta}\, p_{1\alpha}\, p_{2\beta} = f_1.\]
If we write this equation in the form
\[\sum \frac{a_{\alpha\beta}}{f_1}\, (p_{1\alpha}\, p_{2\beta} - p_{1\beta}\, p_{2\alpha}) = 1, \qquad (\alpha > \beta),\]
we see that the determinants \(p_{1\alpha}\, p_{2\beta} - p_{1\beta}\, p_{2\alpha}\) do not all have a divisor in common. Hence (cf. \Go{en-F16-s8}{§ 8}, VI) we can determine \(n\,(n-2)\) numbers \(p_{3\alpha}, \ldots p_{n\alpha}\) in such a way that \(|p_{\alpha\beta}| = 1\) for the determinant of order \(n\). Then
\[\sum a_{\alpha\beta}\, (p_{1\alpha}\, x_1 + \cdots + p_{n\alpha}\, x_n)\, (p_{1\beta}\, y_1 + \cdots + p_{n\beta}\, y_n) = f_1 \sum h_{\gamma\delta}\, x_\gamma\, y_\delta = f_1\, H\]
is a form equivalent to \(A\), which is alternating because it arises from \(A\) by cogredient substitutions, and in which \(h_{12} = -h_{21} = 1\).

If we now set
\[A_1 = \begin{vmatrix} H & \frac{\partial H}{\partial y_1} & \frac{\partial H}{\partial y_2} \\ \frac{\partial H}{\partial x_1} & h_{11} & h_{12} \\ \frac{\partial H}{\partial x_2} & h_{21} & h_{22} \end{vmatrix} = \begin{vmatrix} H & \frac{\partial H}{\partial y_1} & \frac{\partial H}{\partial y_2} \\ \frac{\partial H}{\partial x_1} & 0 & 1 \\ \frac{\partial H}{\partial x_2} & -1 & 0 \end{vmatrix},\]
then
\[H = \frac{\partial H}{\partial y_2}\, \frac{\partial H}{\partial x_1} - \frac{\partial H}{\partial y_1}\, \frac{\partial H}{\partial x_2} + A_1,\]
and by the theorem mentioned above \(A_1\) is independent of \(x_1,\penalty300  y_1,\penalty300  x_2,\penalty300  y_2\). If in the form \(H\) we replace
\[\begin{array}{rlll} \frac{\partial H}{\partial y_2} = & x_1 & & + h_{32}\, x_3 + \cdots + h_{n2}\, x_n \text{ by } x_1, \\ -\frac{\partial H}{\partial y_1} = & & x_2 & + h_{13}\, x_3 + \cdots + h_{1n}\, x_n \text{ by } x_2, \\ -\frac{\partial H}{\partial x_2} = & y_1 & & + h_{32}\, y_3 + \cdots + h_{n2}\, y_n \text{ by } y_1, \\ \frac{\partial H}{\partial x_1} = & & y_2 & + h_{13}\, y_3 + \cdots + h_{1n}\, y_n \text{ by } y_2, \end{array}\]
and leave \(x_3,\penalty300  y_3,\penalty300  \ldots x_n,\penalty300  y_n\) unchanged (these are cogredient unimodular substitutions), then \(H\) goes over into \(x_1\, y_2 - x_2\, y_1 + A_1\). Consequently \(A\) can be transformed by cogredient substitutions into
\[f_1\, (x_1\, y_2 - x_2\, y_1) + f_1\, A_1\]
\NFolio{F16}{167}\Fn{The two transformations above can be drawn together into one, by determining the numbers \(p_{3\alpha}, \ldots p_{n\alpha}\) according to \Go{en-F16-s2}{§ 2} in such a way that \(\sum\limits_{\beta} \frac{a_{\alpha\beta}}{f_1}\, p_{2\beta}\) becomes the coefficient of \(p_{1\alpha}\) and \(\sum\limits_{\alpha} \frac{a_{\alpha\beta}}{f_1}\, p_{1\alpha}\) the coefficient of \(p_{2\beta}\) in the determinant \(|p_{\alpha\beta}| = 1\) of order \(n\).}, where the form \(A_1\) is alternating and does not contain the variables \(x_1,\penalty300  y_1,\penalty300  x_2,\penalty300  y_2\). If it is not zero, and if \(f_2\) is the greatest common divisor of its coefficients, then it can be transformed in the same way into
\[f_2\, (x_3\, y_4 - x_4\, y_3) + f_2\, A_2,\]
where \(A_2\) does not contain the variables \(x_1,\penalty300  y_1,\penalty300  \ldots x_4,\penalty300  y_4\). If we continue this procedure until we arrive at a form that vanishes, we have transformed \(A\) by cogredient unimodular substitutions into
\[\begin{aligned} G &= f_1\, (x_1\, y_2 - x_2\, y_1) + f_1 f_2\, (x_3 y_4 - x_4 y_3) + \cdots + f_1 f_2 \cdots f_l (x_{2l-1}\, y_{2l} - x_{2l}\, y_{2l-1}) \\ &= e_2\, (x_1\, y_2 - x_2\, y_1) + e_4\, (x_3\, y_4 - x_4\, y_3) + \cdots + e_{2l}\, (x_{2l-1}\, y_{2l} - x_{2l}\, y_{2l-1}).\end{aligned} \tag{1.}\]
The rank of \(G\) is \(2l\). If \(d_\lambda\) is the greatest common divisor of the determinants of order \(\lambda\) of \(G\), we find, either as in \Go{en-F16-s5}{§ 5} or else with the help of Theorem IV, \Go{en-F16-s6}{§ 6},
\[d_{2\lambda} = (e_2\, e_4 \cdots e_{2\lambda})^2 = (f_1^{\lambda}\, f_2^{\lambda-1} \cdots f_\lambda)^2,\tag{2.}\]
\[d_{2\lambda} = e_{2\lambda}\, d_{2\lambda-1}, \quad d_{2\lambda-1} = e_{2\lambda}\, d_{2\lambda-2}. \tag{3.}\]

Hence\FA{q-F16-7-4}
\[d_{2\lambda}\, d_{2\lambda-2} = d_{2\lambda-1}^2, \tag{4.}\]
or, if we set \(\frac{d_\lambda}{d_{\lambda-1}} = e_\lambda\),
\[e_{2\lambda} = e_{2\lambda-1}. \tag{5.}\]
Since the form \(A\), being equivalent to the form \(G\), has the same rank and the same elementary divisors, the following theorems result:

I. \emph{In a skew determinant the \(2\lambda\)th elementary divisor is equal to the \((2\lambda - 1)\)th, and so the rank is always an even number.}

II. \emph{In a skew determinant the greatest common divisor of the minors of the same even order is a square.}

\NFolio{F16}{168}III. \emph{If two alternating forms are equivalent, they can be transformed into each other by cogredient substitutions.}

The simplicity of the last theorem seems all the more remarkable, the more complicated the conditions are under which two symmetric bilinear forms can be transformed into each other by cogredient substitutions.

\Head{\SecMark{F16-s8}{§ 8. Linear equations}§ 8. Linear equations.}
The result we gained in \Go{en-F16-s5}{§§ 5} and \Go{en-F16-s6}{6} can also be expressed as follows: Let
\[A_\alpha = a_{\alpha1}\, x_1 + a_{\alpha2}\, x_2 + \cdots + a_{\alpha n}\, x_n \qquad (\alpha = 1, 2, \ldots m)\]
be \(m\) linear forms in the variables \(x_1,\penalty300  x_2,\penalty300  \ldots x_n\), and let \(A'_\alpha\) be \(m\) linear combinations of them, by which the forms \(A_\alpha\) can also conversely be expressed (with integer coefficients):
\[A_\alpha = b_{\alpha1}\, A'_1 + b_{\alpha2}\, A'_2 + \cdots + b_{\alpha m}\, A'_m.\]

Furthermore, in place of the given variables let \(n\) new variables be introduced by a unimodular substitution
\[x'_\beta = c_{\beta1}\, x_1 + c_{\beta2}\, x_2 + \cdots + c_{\beta n}\, x_n \qquad (\beta = 1, 2, \ldots n).\]
If now \(l\) is the rank of the system \(A\) of the coefficients \(a_{\alpha\beta}\), and if the \(l\) numbers \(h_\lambda\) form any system of composite elementary divisors of \(A\), then the two transformations can be chosen in such a way that
\[A'_\lambda = h_\lambda\, x'_\lambda, \quad A'_{l+\mu} = 0 \qquad (\lambda = 1, 2, \ldots l).\]
They can, for example, be arranged so that \(h_\lambda\) becomes the \(\lambda\)th elementary divisor of \(A\), and so \(h_\lambda\) is divisible by \(h_{\lambda-1}\). In the system of coefficients of the \(l\) linear forms
\[x'_\lambda = c_{\lambda1}\, x_1 + c_{\lambda2}\, x_2 + \cdots + c_{\lambda n}\, x_n \qquad (\lambda = 1, 2, \ldots l)\]
the determinants of order \(l\) have no divisor in common, because the determinant \(|c_{\alpha\beta}| = \pm 1\) of order \(n\) is a homogeneous linear function of those determinants. Likewise, in the equations
\[A_\alpha = b_{\alpha1}\, A'_1 + b_{\alpha2}\, A'_2 + \cdots + b_{\alpha l}\, A'_l\]
the determinants of order \(l\) of the coefficients have no divisor in common. We thus have the theorems:

\NFolio{F16}{169}I. \emph{If \(l\) is the rank of the system of the \(m\) linear forms}
\[A_\alpha = a_{\alpha1}\, x_1 + a_{\alpha2}\, x_2 + \cdots + a_{\alpha n}\, x_n\]
\emph{and if \(h_\lambda\) are any \(l\) composite elementary divisors of these forms,}

1) \emph{then the forms can be transformed by unimodular substitutions into}
\[A_\alpha = b_{\alpha1}\, h_1\, x'_1 + b_{\alpha2}\, h_2\, x'_2 + \cdots + b_{\alpha l}\, h_l\, x'_l,\]
\emph{where the determinants of order \(l\) of the system of coefficients \(b_{\alpha\lambda}\) have no divisor in common;}

2) \emph{then there are \(l\) linear combinations of these forms}
\[A'_\lambda = h_\lambda\, (c_{\lambda1}\, x_1 + c_{\lambda2}\, x_2 + \cdots + c_{\lambda n}\, x_n)\]
\emph{in which the determinants of order \(l\) of the coefficients \(c_{\lambda\beta}\) have no divisor in common, and from which conversely the \(m\) forms \(A_\alpha\) can also be linearly composed.}

These theorems form the foundation for the theory of (integral) linear equations.

First let \(m > n = l\). Suppose that the values of the \(m\) forms \(A_\alpha\) are integers, while the variables have fractional values \(x_\beta = \frac{a_\beta}{a}\), where \(a,\penalty300  a_1,\penalty300  \ldots a_n\) have no divisor in common. Then the values of the \(n\) forms \(A'_\beta = h_\beta\, x'_\beta\) \((\beta = 1,\penalty300  2,\penalty300  \ldots n)\) are also integers, while \(x'_\beta = \frac{a'_\beta}{a}\), where \(a,\penalty300  a'_1,\penalty300  \ldots a'_n\) have no divisor in common. Since (\Go{en-F16-s6}{§ 6}) the \(n\)th elementary divisor \(e_n\) of \(A\) is the least common multiple of the \(n\) numbers \(h_\beta\), it follows that the \(n\) numbers \(e_n\, \frac{a'_\beta}{a}\) are integers too, and therefore \(a\) is a divisor of \(e_n\). If \(h_\lambda = e_\lambda\), then the values of the forms \(A'_\beta\) are integers when we set \(x'_n = \frac{1}{e_n}\) and otherwise \(x'_\beta = 0\). So there really are fractions with the least common denominator \(e_n\) for which the forms \(A_\alpha\) take integral values. Since \(e_n = 0\) if \(l < n\), the following theorem holds in general:

II. \emph{If several homogeneous linear functions of \(n\) variables become equal to integers when fractions are put for the variables, then the \(n\)th elementary divisor of their system of coefficients is divisible by the least common denominator of these fractions.}

\NFolio{F16}{170}Secondly let \(n > m = l\), and so let
\[A_\alpha = a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n = 0 \qquad (\alpha = 1, 2, \ldots m)\]
be \(m\) independent linear equations. We can replace them by \(m\) independent linear combinations, and so bring them into the form
\[h_\alpha (c_{\alpha 1} x_1 + c_{\alpha 2} x_2 + \cdots + c_{\alpha n} x_n) = 0\]
or
\[C_\alpha = c_{\alpha 1} x_1 + c_{\alpha 2} x_2 + \cdots + c_{\alpha n} x_n = 0,\]
where the determinants of order \(m\) of the coefficients \(c_{\alpha\beta}\) have no divisor in common. These equations have \(n - m\) independent solutions
\[x_1 = b_{1\beta}, \quad x_2 = b_{2\beta}, \ldots \quad x_n = b_{n\beta}, \qquad (\beta = 1, 2, \ldots n - m)\]
which we can assume to be integers. The most general rational solution is then\FA{q-F16-8-1}
\[x_1 = \sum b_{1\beta} z_\beta, \quad x_2 = \sum b_{2\beta} z_\beta, \ldots x_n = \sum b_{n\beta} z_\beta, \tag{1.}\]
where the quantities \(z_\beta\) are arbitrary rational numbers. The \(n - m\) linear equations
\[B_\beta = b_{1\beta} x_1 + b_{2\beta} x_2 + \cdots + b_{n\beta} x_n = 0\]
I have called (this Journal, vol. 82, p. 236) \emph{adjoint} to the \(m\) equations \(A_\alpha = 0\). In two adjoint systems of equations, the coefficients of the one form a complete system of independent solutions of the other. Without changing this relation, we can replace the equations \(B_\beta = 0\) by \(n - m\) arbitrary independent linear combinations
\[D_\beta = d_{1\beta} x_1 + d_{2\beta} x_2 + \cdots + d_{n\beta} x_n = 0,\]
for example by ones for which the determinants of order \((n - m)\) of the coefficients \(d_{\alpha\beta}\) have no divisor in common. All rational solutions of the given equations are then also represented by the formulas\FA{q-F16-8-2}
\[x_1 = \sum d_{1\beta} z_\beta, \quad x_2 = \sum d_{2\beta} z_\beta, \ldots x_n = \sum d_{n\beta} z_\beta.\tag{2.}\]
If the quantities \(z_\beta\) are integers, then the solutions \Go{en-q-F16-8-1}{(1.)} or \Go{en-q-F16-8-2}{(2.)} are integers too. If the formulas \Go{en-q-F16-8-1}{(1.)} also represent integral solutions when the quantities \(z_\beta\) are given fractional values, then the least common denominator of these fractions is a divisor of the \((n - m)\)th elementary divisor of the system of coefficients \(b_{\alpha\beta}\). Since the \((n - m)\)th elementary \NFolio{F16}{171}divisor of the system of coefficients \(d_{\alpha\beta}\) is equal to one, the formulas \Go{en-q-F16-8-2}{(2.)} must represent all integral solutions for integral values of the quantities \(z_\beta\). Several integral solutions form a \emph{fundamental system} if every integral solution can be composed from them by multiplying them by integers and adding. Accordingly we have the theorem:

III. \emph{For several solutions of \(m\) independent homogeneous linear equations in \(n\) unknowns to form a fundamental system, it is necessary and sufficient that the determinants of order \((n - m)\) that can be formed from them have no divisor in common.}

Here the number of solutions can be equal to \(n - m\) or also greater than \(n - m\).

Finally I will sketch a picture of the totality of values that \(m\) linear forms can take for integral values of the variables; that is, I will look for the conditions under which the \(m\) nonhomogeneous linear equations\FA{q-F16-8-3}
\[a_{\alpha 0} + a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n = 0\tag{3.}\]
are satisfied by integral values of the unknowns. Let \(A\) be the system of the coefficients \(a_{\alpha 1}, \ldots a_{\alpha n}\) and \(C\) that of the coefficients \(a_{\alpha 0},\penalty300  a_{\alpha 1},\penalty300  \ldots a_{\alpha n}\) \((\alpha = 1,\penalty300  2,\penalty300  \ldots m)\). I take any \(\mu\) of the \(m\) equations \Go{en-q-F16-8-3}{(3.)} and form all determinants of order \(\mu\) from their coefficients. If such a determinant belongs to the system \(C\) and not to the system \(A\), so that it contains elements \(a_{\alpha 0}\), then by virtue of the equations \Go{en-q-F16-8-3}{(3.)} it can be represented as a linear combination of determinants of \(A\). In the \(\mu\) equations under consideration, therefore, the greatest common divisor of the determinants of order \(\mu\) of \(C\) is just as large (that is, no smaller) as that of the determinants of order \(\mu\) of \(A\). Hence the greatest common divisor of all determinants of order \(\mu\) of \(C\) is also equal to that of all determinants of order \(\mu\) of \(A\), and the rank of \(C\) is equal to the rank \(l\) of \(A\). But these conditions are not independent of one another; rather, the following theorem holds: (For the case \(l = m\) cf. \emph{Sm.} p. 310.)

IV. \emph{For several nonhomogeneous linear equations to be satisfiable by integral values of the unknowns, it is necessary} \NFolio{F16}{172}\emph{and sufficient that the rank \(l\) and the greatest common divisor of the determinants of order \(l\) of the system of the coefficients of the unknowns do not change when the constant terms of the equations are added to this system.}

By replacing the given equations by linear combinations and transforming the variables by a unimodular substitution, we can bring them into the form\FA{q-F16-8-4}
\[a_1 + h_1 x'_1 = 0, \ldots \quad a_l + h_l x'_l = 0, \quad a_{l+1} = 0, \ldots a_m = 0,\tag{4.}\]
where the numbers \(a_\alpha\) are linear combinations of the numbers \(a_{\alpha 0}\). Under this transformation (\Go{en-F16-s1}{§ 1}) the rank of \(A\) and of \(C\), and the greatest common divisor of the determinants of order \(\lambda\) of \(A\) and of \(C\), remain unchanged. Now since the rank of \(C\) is assumed equal to \(l\), the determinants of order \((l + 1)\)
\[h_1 h_2 \ldots h_l a_{l+1}, \ldots \quad h_1 h_2 \ldots h_l a_m\]
must vanish in the transformed system too, and so, because \(h_1 h_2 \ldots h_l = d_l\) is different from zero, \(a_{l+1}, \ldots a_m\) must be equal to zero. Accordingly the equations \Go{en-q-F16-8-4}{(4.)} contain no contradiction, and they can be solved in rational numbers. The nonzero determinants of order \(l\) of the transformed system \(C\) are
\[h_1 h_2 h_3 \ldots h_l, \; a_1 h_2 h_3 \ldots h_l, \; h_1 a_2 h_3 \ldots h_l, \ldots h_1 h_2 \ldots h_{l-1} a_l.\]
Since by assumption their greatest common divisor is to be equal to \(h_1 h_2 \ldots h_l\), \(a_1\) must be divisible by \(h_1\), \(a_2\) by \(h_2, \ldots a_l\) by \(h_l\). Consequently the equations \Go{en-q-F16-8-4}{(4.)}, and so also the equations \Go{en-q-F16-8-3}{(3.)}, are satisfied by integral values of the unknowns. If \(d_l = 1\), we have the corollary:

V. \emph{If, in the system of coefficients of several homogeneous linear functions, those determinants whose order is equal to the rank of the system have no divisor in common, then for integral values of the variables the functions can take all integral values that satisfy the linear relations holding between them.}

I will prove Theorem IV in yet another way, but will restrict myself to the case where the \(m\) forms \(A_\alpha\) are \NFolio{F16}{173}independent, so that \(l = m \leq n\). If the form \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) goes over by the unimodular substitutions
\[x'_\gamma = \sum\limits_{\alpha} b_{\alpha\gamma} x_\alpha, \quad y'_\gamma = \sum\limits_{\beta} c_{\gamma\beta} y_\beta\]
into \(H = \sum h_\gamma x'_\gamma y'_\gamma\), then \(a_{\alpha\beta} = \sum\limits_{\gamma} b_{\alpha\gamma} h_\gamma c_{\gamma\beta}\), and so
\[\begin{vmatrix} a_{11} & \cdots & a_{1n} \\ \cdot & \cdots & \cdot \\ a_{m1} & \cdots & a_{mn} \\ c_{m+1,1} & \cdots & c_{m+1,n} \\ \cdot & \cdots & \cdot \\ c_{n1} & \cdots & c_{nn} \end{vmatrix} = \begin{vmatrix} b_{11} h_1 & \cdots & b_{1m} h_m & 0 & \cdots & 0 \\ \cdot & \cdots & \cdot & \cdot & \cdots & \cdot \\ b_{m1} h_1 & \cdots & b_{mm} h_m & 0 & \cdots & 0 \\ 0 & \cdots & 0 & 1 & \cdots & 0 \\ \cdot & \cdots & \cdot & \cdot & \cdots & \cdot \\ 0 & \cdots & 0 & 0 & \cdots & 1 \end{vmatrix} \begin{vmatrix} c_{11} & \cdots & c_{1n} \\ \cdot & \cdots & \cdot \\ \cdot & \cdots & \cdot \\ \cdot & \cdots & \cdot \\ \cdot & \cdots & \cdot \\ c_{n1} & \cdots & c_{nn} \end{vmatrix} = h_1 h_2 \cdots h_m = d_m.\]

VI. \emph{If \(m\) rows of \(n (> m)\) integers each are given, then \(n - m\) rows of \(n\) integers each can be added to them in such a way that the determinant of order \(n\) of the whole system of numbers becomes equal to the greatest common divisor of the determinants of order \(m\) of the given system.}

Now in the equations \Go{en-q-F16-8-3}{(3.)} let the rank of \(A\), and so also that of \(C\), be equal to \(m\), and let the greatest common divisor of the determinants of order \(m\), both of \(A\) and of \(C\), be equal to \(d\). To the \(m\) rows of \(n\) elements each
\[a_{\alpha 1}, a_{\alpha 2}, \cdots a_{\alpha n} \qquad (\alpha = 1, 2, \ldots m)\]
add \(n - m\) rows of \(n\) elements each
\[a_{\beta 1}, a_{\beta 2}, \cdots a_{\beta n} \qquad (\beta = m + 1, \ldots n)\]
in such a way that \(|a_{\alpha\beta}| = d\) for the determinant of order \(n\). Then determine the unknowns \(x_\beta\) from the \(m\) equations \Go{en-q-F16-8-3}{(3.)} together with the \(n - m\) equations
\[a_{\beta 0} + a_{\beta 1} x_1 + a_{\beta 2} x_2 + \cdots + a_{\beta n} x_n = 0 \qquad (\beta = m + 1, \ldots n),\]
where \(a_{\beta 0}\) are arbitrary numbers. This gives
\[d\, x_\beta = - |a_{\gamma 1}, \cdots a_{\gamma, \beta-1}, \; a_{\gamma 0}, \; a_{\gamma, \beta+1}, \cdots a_{\gamma n}|.\]
But this determinant is a homogeneous linear combination of determinants of order \(m\) of the system \(C\), and so is divisible by \(d\). Hence \(x_\beta\) is an integer. This is at the same time the most general solution of the equations \Go{en-q-F16-8-3}{(3.)}, with the \(n - m\) arbitrary constants \(a_{m+1,0},\penalty300  \ldots a_{n0}\), and, if \(a_{10} = \cdots = a_{m0} = 0\), the most general integral solution of the homogeneous equations \(A_\alpha = 0\).

\NFolio{F16}{174}\Head{\SecMark{F16-s9}{§ 9. Modules}§ 9. Modules.}
If in a system of \(m\) independent linear forms
\[K_\alpha = k_{\alpha 1} y_1 + k_{\alpha 2} y_2 + \cdots + k_{\alpha p} y_p \qquad (\alpha = 1, 2, \ldots m)\]
the greatest common divisor \(r\) of the determinants of order \(m\) is greater than 1, then these forms cannot represent all integers for integral values of the variables. The totality of the systems of values that can be represented by these forms is called a module\Fn{\emph{Dedekind, Sur la théorie des nombres entiers algébriques \textup{[On the Theory of Algebraic Integers]}, Paris} 1877. \Go{en-F16-s1}{§ 1}. I will cite this work in what follows as \emph{Dk.}} and will be denoted by the same letter \(K\) as the system of the coefficients \(k_{\alpha\beta}\). The number \(m\) is called the rank of the module \(K\). Every system of \(m\) numbers that can be represented by the forms \(K_\alpha\) is called congruent to \(0 \pmod{K}\). Two systems of numbers \(a_\alpha\), \(b_\alpha\) are called \emph{congruent} \(\pmod{K}\), in symbols \(a_\alpha \equiv b_\alpha \pmod{K}\), if \(a_\alpha - b_\alpha \equiv 0 \pmod{K}\), that is, if the integers \(y_\beta\) can be determined in such a way that
\[a_\alpha = b_\alpha + k_{\alpha 1} y_1 + k_{\alpha 2} y_2 + \cdots + k_{\alpha p} y_p.\]
If this is not possible, the two systems of numbers are called \emph{incongruent} \(\pmod{K}\). The module \(K\) remains unchanged when the variables \(y_\beta\) are transformed by a unimodular substitution. In this way we can always make the number \(p\) of the variables \(y_\beta\) equal to the rank \(m\) of the module \(K\). If \(K_\alpha = k y_\alpha\), I denote the module \(K\) simply by \(k\), and so call two systems of numbers \(a_\alpha\), \(b_\alpha\) congruent \(\pmod{k}\) if \(a_\alpha \equiv b_\alpha \pmod{k}\).

Let \(|p_{\alpha\beta}| = \pm 1\) be a determinant of order \(m\), and let \(K'\) be the module formed by the \(m\) linear forms
\[K'_\alpha = p_{\alpha 1} K_1 + p_{\alpha 2} K_2 + \cdots + p_{\alpha m} K_m.\]
If to every system of \(m\) integers \(x_\alpha\) we let correspond, by the equations\FA{q-F16-9-1}
\[x'_\alpha = p_{\alpha 1} x_1 + p_{\alpha 2} x_2 + \cdots + p_{\alpha m} x_m,\tag{1.}\]
a system of \(m\) integers \(x'_\alpha\), and if the systems \(a'_\alpha\), \(b'_\alpha\) \NFolio{F16}{175}correspond to the systems of numbers \(a_\alpha\), \(b_\alpha\), then the system \(a'_\alpha - b'_\alpha\) corresponds to the system \(a_\alpha - b_\alpha\). If \(a_\alpha \equiv b_\alpha \pmod{K}\), then \(a'_\alpha \equiv b'_\alpha \pmod{K'}\), and conversely; consequently, if \(a_\alpha\) and \(b_\alpha\) are incongruent \(\pmod{K}\), then \(a'_\alpha\) and \(b'_\alpha\) must also be incongruent \(\pmod{K'}\). The number of systems of numbers incongruent \(\pmod{K}\) is therefore equal to the number of those incongruent \(\pmod{K'}\). Now by a suitable choice of the forms \(K'_\alpha\) and of their variables we can bring it about that \(K'_\alpha = k_\alpha y'_\alpha\), where \(k_1 k_2 \ldots k_m = r\) is the greatest common divisor of the determinants of order \(m\) of \(K\). But we get all systems of numbers incongruent \(\pmod{K'}\) by letting \(x'_\alpha\) run through a complete residue system \(\mathrm{mod.}\;k_\alpha\). Their number is therefore equal to \(k_1 k_2 \ldots k_m = r\).

I. \emph{With respect to a module formed by \(m\) independent linear forms, the number of incongruent systems of numbers is equal to the greatest common divisor of the determinants of order \(m\) that can be formed from the coefficients of the forms.}

The \(m\)th elementary divisor \(k\) of \(K\) is the least common multiple of \(k_1,\penalty300  k_2,\penalty300  \ldots k_m\). If the numbers \(x'_\alpha\) correspond to \(m\) arbitrary numbers \(x_\alpha\) by the equations \Go{en-q-F16-9-1}{(1.)}, then the numbers \(k x'_\alpha\) correspond to the numbers \(k x_\alpha\). Now if \(K'_\alpha = k_\alpha y'_\alpha\), then \(k x'_\alpha \equiv 0 \;\mathrm{mod.}\;K'\) and therefore also \(k x_\alpha \equiv 0 \;\mathrm{mod.}\;K\). From this it follows:

II. \emph{If \(k\) is the \(m\)th elementary divisor of the module \(K\) of rank \(m\), then any two systems of numbers that are congruent \(\pmod{k}\) are also congruent \(\pmod{K}\).}

Among the countless systems of numbers that the \(m\) linear forms
\[A_\alpha = a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n\]
can represent, only a finite number are incongruent \(\pmod{K}\), because there are only \(r\) systems of numbers incongruent \(\pmod{K}\) in the first place. If \(A\) is the system of the coefficients of the forms \(A_\alpha\), this number is denoted by \((A, K)\). Likewise the number of systems of numbers incongruent \(\pmod{k}\) that the forms \(A_\alpha\) can represent is denoted by \((A, k)\). (\emph{Dk.} § 2, p. 15.) This number remains unchanged when new variables are introduced for \(x_1, \ldots x_n\) by unimodular substitutions. If, furthermore, \(D\) is the system of the coefficients of the \(m\) \NFolio{F16}{176}forms
\[D_\alpha = a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n + k_{\alpha 1} x_{n+1} + \cdots + k_{\alpha p} x_{n+p},\]
then \((A,\penalty300  K) = (D,\penalty300  K)\). [\emph{Dk.} § 2: \((\mathfrak{b},\penalty300  \mathfrak{a}) = (\mathfrak{d},\penalty300  \mathfrak{a})\)]. For, given any system of values of the variables, the forms \(A_\alpha\) and \(D_\alpha\) represent two systems of numbers that are congruent \(\pmod{K}\). If \(|p_{\alpha\beta}| = \pm 1\) is a determinant of order \(m\), if \(D'\) is the system of the coefficients of the \(m\) forms
\[D'_\alpha = p_{\alpha 1} D_1 + p_{\alpha 2} D_2 + \cdots + p_{\alpha m} D_m\]
and \(K'\) the module formed by the \(m\) forms
\[K'_\alpha = p_{\alpha 1} K_1 + p_{\alpha 2} K_2 + \cdots + p_{\alpha m} K_m,\]
then \((A,\penalty300  K) = (D',\penalty300  K')\). For to every system of numbers that can be represented by the forms \(D_\alpha\) there corresponds one that can be represented by the forms \(D'_\alpha\), and the differences of two systems of numbers that can be represented by the forms \(D_\alpha\) can or cannot be represented by the forms \(K_\alpha\) according as the differences of the corresponding systems of numbers can or cannot be represented by the forms \(K'_\alpha\). By \Go{en-F16-s8}{§ 8}, I, however, we can choose the substitution coefficients \(p_{\alpha\beta}\) in such a way that
\[D'_\alpha = h_\alpha (a'_{\alpha 1} x_1 + \cdots + a'_{\alpha n} x_n + k'_{\alpha 1} x_{n+1} + \cdots + k'_{\alpha p} x_{n+p}) = h_\alpha D''_\alpha,\]
and consequently
\[K'_\alpha = h_\alpha (k'_{\alpha 1} y_1 + \cdots + k'_{\alpha p} y_p) = h_\alpha K''_\alpha,\]
where \(h_1 h_2 \ldots h_m = s\) is the greatest common divisor of the determinants of order \(m\) of \(D\), and the determinants of order \(m\) of the system of coefficients of the forms \(D''_\alpha\) have no divisor in common. By \Go{en-F16-s8}{§ 8}, V, therefore, any arbitrary system of \(m\) numbers \(b_\alpha\) can be represented by the forms \(D''_\alpha\). Consequently, for the numbers \(c_\alpha\) to be representable by the forms \(D'_\alpha\), it is necessary and sufficient that \(c_\alpha\) be divisible by \(h_\alpha\), that is, that \(c_\alpha = h_\alpha b_\alpha\). If, furthermore, \(a_\alpha\) and \(b_\alpha\) are two quite arbitrary systems of numbers, so that \(h_\alpha a_\alpha\) and \(h_\alpha b_\alpha\) are any two systems of numbers that can be represented by the forms \(D'_\alpha\), then the differences \(h_\alpha (a_\alpha - b_\alpha)\) can or cannot be represented by the forms \(K'_\alpha = h_\alpha K''_\alpha\) according as the numbers \(a_\alpha - b_\alpha\) can or cannot be represented by the forms \(K''_\alpha\). Consequently \((D', K')\) is equal to the number of systems of numbers incongruent \(\pmod{K''}\), and so by Theorem I equal to the greatest common divisor of the determinants of order \(m\) of the system of coefficients of the forms \(K''_\alpha\). \NFolio{F16}{177}But this is equal to the greatest common divisor \(r\) of the determinants of order \(m\) of \(K'\), divided by \(h_1 h_2 \ldots h_m = s\). Hence
\[(A, K) = (D, K) = (D', K') = \frac{r}{s}.\]

III. \emph{If \(K\) is the system of the coefficients of the \(m\) independent linear forms}
\[K_\alpha = k_{\alpha 1} y_1 + k_{\alpha 2} y_2 + \cdots + k_{\alpha p} y_p\]
\emph{and \(A\) the system of the coefficients of the \(m\) linear forms}
\[A_\alpha = a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n\]
\emph{then the number \((A, K)\) of systems of numbers incongruent \(\pmod{K}\) that the forms \(A_\alpha\) can represent is found by dividing the greatest common divisor of the determinants of order \(m\) of \(K\) by the greatest common divisor of the determinants of order \(m\) of the system}
\[a_{\alpha 1}, \cdots a_{\alpha n}, k_{\alpha 1}, \cdots k_{\alpha p} \qquad (\alpha = 1, 2, \ldots m)\]
\emph{.}

We arrive at another formulation of this result by the following consideration: If \(f(u,\penalty300  u_1,\penalty300  \ldots u_n)\) is a polynomial with integer coefficients that is linear in each of the variables \(u_\alpha\), then the greatest common divisor \(t\) of all numbers that can be represented by this function is equal to the greatest common divisor of the coefficients of \(f\). For if \(f = u g(u_1,\penalty300  \ldots u_n) + h(u_1,\penalty300  \ldots u_n)\) is divisible by \(t\) for all values of \(u\), we see by setting \(u = 0\) and \(1\) that \(g\) and \(h\) must be divisible by \(t\). So if the assertion is correct for functions of \(n\) variables, it is thus proved for functions of \(n + 1\) variables as well.

Now think of the number \(n\) of the variables \(x_\beta\) as made equal to \(m\) or greater than \(m\), if necessary by adding terms with vanishing coefficients. If the arbitrary integers \(u_{\alpha\beta}\) \((\alpha = 1,\penalty300  2,\penalty300  \ldots p; \beta = 1,\penalty300  2,\penalty300  \ldots n)\) are the elements of the system \(U\), then \(a_{\alpha\beta} + k_{\alpha 1} u_{1\beta} + k_{\alpha 2} u_{2\beta} + \cdots + k_{\alpha p} u_{p\beta}\) are the elements of the system \(A + KU\). All determinants of order \(m\) of this system are polynomials in the variables \(u_{\alpha\beta}\) that are linear in each of them, and whose coefficients are all the determinants of order \(m\) of \(D\). By Theorem III it follows from this:

\NFolio{F16}{178}IV. \emph{If \(U\) is an arbitrary form, then \((A, K)\) is found by dividing the greatest common divisor of the determinants of order \(m\) of \(K\) by that of all determinants of order \(m\) of all the forms \(A + KU\).}

If from now on we understand by the symbol \((A, K)\) the quotient \(\frac{r}{s}\) of the greatest common divisors of the determinants of order \(m\) of \(K\) and \(D\), then it also has a meaning in the case where the coefficients of \(A\) and \(K\) have fractional values (\Go{en-F16-s5}{§ 5}, note). If \(G\) is a system of \(m^2\) integers or fractions \(g_{\alpha\beta}\) whose determinant \(g\) is different from zero, and if \(K'\), \(A'\), \(D'\) are the systems of coefficients of the linear forms
\[\begin{aligned} K'_\alpha &= g_{\alpha 1} K_1 + g_{\alpha 2} K_2 + \cdots + g_{\alpha m} K_m, \\ A'_\alpha &= g_{\alpha 1} A_1 + g_{\alpha 2} A_2 + \cdots + g_{\alpha m} A_m, \\ D'_\alpha &= g_{\alpha 1} D_1 + g_{\alpha 2} D_2 + \cdots + g_{\alpha m} D_m, \end{aligned}\]
so that symbolically
\[K' = GK, \quad A' = GA, \quad D' = GD,\]
then every determinant of order \(m\) of \(K'\) or \(D'\) is equal to the analogous determinant of \(K\) or \(D\), multiplied by \(g\). Consequently
\[(A', K') = \frac{gr}{gs} = \frac{r}{s} = (A, K).\]

V. \emph{If the determinant of order \(m\) of the system \(G\), whose elements are integers or fractions, is different from zero, then}
\[(A, K) = (GA, GK).\]

If in the module \(K\) the number of variables \(p = m\), and if \(g_{\alpha\beta}\) is the coefficient of \(k_{\beta\alpha}\) in the determinant \(r\) of the system \(K\), divided by \(r\), so that \(G = K^{-1}\), and if we set\FA{q-F16-9-2}
\[g_{\alpha 1} a_{1\beta} + g_{\alpha 2} a_{2\beta} + \cdots + g_{\alpha m} a_{m\beta} = a'_{\alpha\beta}, \tag{2.}\]
then the system \(D' = K^{-1}D\) consists of the elements
\[\begin{array}{cccccccc} a'_{11} & a'_{12} & \cdots & a'_{1n} & 1 & 0 & \cdots & 0 \\ a'_{21} & a'_{22} & \cdots & a'_{2n} & 0 & 1 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a'_{m1} & a'_{m2} & \cdots & a'_{mn} & 0 & 0 & \cdots & 1. \end{array}\]

The determinants of order \(m\) of this system are the number 1 and the determinants of all orders of the system \(A' = K^{-1}A\). If \(q\) is \NFolio{F16}{179}the least common denominator of these fractions, then their greatest common divisor, because the number 1 is among them, is equal to \(\frac{1}{q}\). Since the determinant of \(K'\) is equal to 1, it follows that \((A', K') = q\). We thus have the theorem: (\emph{Dk.} § 4, 4\textsuperscript{0}.)

VI. \emph{The least common denominator of the determinants of all orders of the system \(K^{-1}A\) is equal to \((A, K)\).}

If \(r'\) is the greatest common divisor of the determinants of order \((m-1)\) and \(k\) the \(m\)th elementary divisor of \(K\), then \(r = kr'\). If we now take for \(g_{\alpha\beta}\) the coefficient of \(k_{\beta\alpha}\) in \(r\), divided by \(r'\), and so set \(G = kK^{-1}\), then, with the notation \Go{en-q-F16-9-2}{(2.)}, the system \(D'\) consists of the elements
\[\begin{array}{cccccccc} a'_{11} & a'_{12} & \cdots & a'_{1n} & k & 0 & \cdots & 0 \\ a'_{21} & a'_{22} & \cdots & a'_{2n} & 0 & k & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a'_{m1} & a'_{m2} & \cdots & a'_{mn} & 0 & 0 & \cdots & k, \end{array}\]
which are all integers.

VII. \emph{If \(k\) is the \(m\)th elementary divisor of the module \(K\) of rank \(m\), then \((A,\penalty300  K) = (kK^{-1}A,\penalty300  k)\).}

In what follows we can therefore restrict ourselves to considering the module \(k\). For this module the general results above first of all give the special theorems:

VIII. \emph{The least common denominator of the determinants of all orders that can be formed from the elements \(\frac{a_{\alpha\beta}}{k}\) is equal to \((A, k)\).}

IX. \emph{If \(d_\lambda\) is the greatest common divisor of the determinants of order \(\lambda\) of \(A\), then \((A, k)\) is the least common denominator of the fractions \(\frac{d_\lambda}{k^\lambda}\).}

X. \emph{If \(l\) is the rank of \(A\) or greater than it, then \((A, k)\) is found by dividing \(k^l\) by the greatest common divisor of the numbers}
\[k^l, \; k^{l-1} d_1, \; k^{l-2} d_2, \cdots d_l\]
\emph{.}

Let \(\frac{d_\lambda}{d_{\lambda-1}} = e_\lambda\) be the \(\lambda\)th elementary divisor of \(A\), and let \(a\) be \NFolio{F16}{180}a prime number that is contained in \(k\) and \(e_\lambda\) to the degrees \(\varkappa\) and \(\varepsilon_\lambda\). Since \(\varepsilon_1 \leq \varepsilon_2 \leq \varepsilon_3 \leq \cdots\), let \(\varepsilon_\nu < \varkappa \leq \varepsilon_{\nu+1}\) (where, if necessary, we may set \(\varepsilon_0 = 0\) and \(\varepsilon_{l+1} = \infty\)). Then \(a\) is contained in \(d_\lambda\) to the power \(\varepsilon_1 + \varepsilon_2 + \cdots + \varepsilon_\lambda = \delta_\lambda\), and in the denominator of the reduced fraction \(\frac{d_\lambda}{k^\lambda}\) to the power \((\varkappa - \varepsilon_1) + (\varkappa - \varepsilon_2) + \cdots + (\varkappa - \varepsilon_\lambda)\) if \(\varkappa\lambda > \delta_\lambda\), but otherwise not at all. The exponent of the power of \(a\) that divides the least common denominator of the fractions \(\frac{d_\lambda}{k^\lambda}\) is therefore the greatest of the numbers
\[(\varkappa - \varepsilon_1), \; (\varkappa - \varepsilon_1) + (\varkappa - \varepsilon_2), \; (\varkappa - \varepsilon_1) + (\varkappa - \varepsilon_2) + (\varkappa - \varepsilon_3), \cdots,\]
or, if these numbers should all be negative, equal to zero. But since \(\varkappa - \varepsilon_1\), \(\varkappa - \varepsilon_2, \cdots \varkappa - \varepsilon_\nu\) are positive, while \(\varkappa - \varepsilon_{\nu+1}\), \(\varkappa - \varepsilon_{\nu+2}\) are zero or negative, \((\varkappa - \varepsilon_1) + (\varkappa - \varepsilon_2) + \cdots + (\varkappa - \varepsilon_\nu)\) is the greatest of those numbers. If \(s_\lambda\) is the greatest common divisor of \(k\) and \(e_\lambda\), then \(a\) is contained in \(\frac{k}{s_\lambda}\) to the power \(\varkappa - \varepsilon_\lambda\) if \(\lambda \leq \nu\), and not at all if \(\lambda > \nu\); hence it is contained in the product \(\prod \left(\frac{k}{s_\lambda}\right)\) to the power \((\varkappa - \varepsilon_1) + (\varkappa - \varepsilon_2) + \cdots + (\varkappa - \varepsilon_\nu)\). Consequently \((A, k) = \prod \left(\frac{k}{s_\lambda}\right)\) (cf. \emph{Sm.} p. 320). If the \(l\) numbers \(h_\lambda\) form any system of composite elementary divisors of \(A\), and if \(a\) is contained in \(h_\lambda\) to the power \(\varrho_\lambda\), then the numbers \(\varrho_\lambda\) are, apart from their order, identical with the numbers \(\varepsilon_\lambda\). So if \(p_\lambda\) is the greatest common divisor of \(k\) and \(h_\lambda\), then also \((A, k) = \prod \left(\frac{k}{p_\lambda}\right)\).

XI. \emph{If the \(l\) numbers \(h_\lambda\) form any system of composite elementary divisors of the form \(A\) of rank \(l\), and if \(p_\lambda\) is the greatest common divisor and \(q_\lambda\) the least common multiple of \(k\) and \(h_\lambda\), then}
\[(A, k) = \prod \left(\frac{k}{p_\lambda}\right) = \prod \left(\frac{q_\lambda}{h_\lambda}\right).\]

If, for example, \(k = e_\mu\), then \(s_\lambda = e_\lambda\) if \(\lambda < \mu\), and \(s_\lambda = e_\mu\) if \(\lambda > \mu\); hence \((A, k) = \frac{k^\mu}{e_1 e_2 \cdots e_\mu}\), and so\FA{q-F16-9-3}
\[(A, e_\mu) = \frac{e_\mu^\mu}{d_\mu} = \frac{e_\mu^{\mu-1}}{d_{\mu-1}}. \tag{3.}\]

\NFolio{F16}{181}\Head{\SecMark{F16-s10}{§ 10. Linear congruences}§ 10. Linear congruences.}
Let \(K\) be the module formed by the \(m\) independent linear forms
\[K_\alpha = k_{\alpha 1} y_1 + k_{\alpha 2} y_2 + \cdots + k_{\alpha p} y_p.\]
For the sake of simplicity I will mostly assume that the number of variables \(p\) has been made equal to the number of forms \(m\). The solutions of the \(m\) homogeneous linear congruences
\[A_\alpha = a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n \equiv 0 \pmod{K}\]
are the values of the unknowns \(x_\beta\) that satisfy the equations
\[D_\alpha = a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n + k_{\alpha 1} y_1 + \cdots + k_{\alpha p} y_p = 0.\]
These have \(n + p - m\), and so, if \(p = m\), \(n\) independent (integral) solutions
\[x_1 = b_{1\beta}, \cdots x_n = b_{n\beta}, \; y_1 = l_{1\beta}, \cdots y_m = l_{m\beta}, \qquad (\beta = 1, 2, \ldots n)\]
which can be chosen in such a way that the determinants of order \(n\) that can be formed from them have no divisor in common. The formulas
\[x_1 = \sum b_{1\beta} z_\beta, \cdots x_n = \sum b_{n\beta} z_\beta, \; y_1 = \sum l_{1\beta} z_\beta, \cdots y_m = \sum l_{m\beta} z_\beta\]
then represent all integral solutions of the equations \(D_\alpha = 0\) when all possible integers are put for the variables \(z_\beta\). Hence
\[x_1 = \sum b_{1\beta} z_\beta, \cdots x_n = \sum b_{n\beta} z_\beta\]
are all the solutions of the congruences \(A_\alpha \equiv 0\). The determinants of order \(m\) of the system of elements
\[a_{\alpha 1}, \cdots a_{\alpha n}, \; k_{\alpha 1}, \cdots k_{\alpha m} \qquad (\alpha = 1, \ldots m)\tag{\(D\).}\]
are to one another (this Journal, vol. 82, p. 237) as the complementary determinants of order \(n\) of the system
\[b_{1\beta}, \cdots b_{n\beta}, \; l_{1\beta}, \cdots l_{m\beta} \qquad (\beta = 1, 2, \ldots n). \tag{\(D'\).}\]
The latter have no divisor in common. So if the greatest common divisor of the former is equal to \(s\), then every determinant of order \(n\) of \(D'\) is equal to the complementary determinant of order \(m\) of \(D\), divided by \(s\). If therefore \(r\) is the determinant of order \(m\) of the system \(K\) and \(q\) the determinant \(|b_{\alpha\beta}|\) of order \(n\), then (cf. \emph{Dk.} § 2: \((\mathfrak{b},\penalty300  \mathfrak{a}) = (\mathfrak{b},\penalty300  \mathfrak{m})\))
\[q = \frac{r}{s} = (A, K).\]
\NFolio{F16}{182}If, conversely,
\[x_1 = b_{1\beta}, \cdots x_n = b_{n\beta}\]
are \(n\) (or more) solutions of the congruences \(A_\alpha \equiv 0\) whose determinant (or for which the greatest common divisor of the determinants of order \(n\)) is equal to \((A, K)\), and if
\[y_1 = l_{1\beta}, \cdots y_m = l_{m\beta}\]
are the values of the variables \(y_\alpha\) that together with them satisfy the equations \(D_\alpha = 0\), then we see in the same way that the determinants of order \(n\) of the system \(D'\) have no divisor in common. From this it follows:

I. \emph{A system of homogeneous linear congruences in \(n\) unknowns has \(n\) solutions whose determinant is equal to the number of incongruent values that the left sides of the congruences can take.}

II. \emph{For all solutions of a system of homogeneous linear congruences in \(n\) unknowns to be linearly composable from several of them, it is necessary and sufficient that the number of these be equal to \(n\) or greater than \(n\), and that the greatest common divisor of the determinants of order \(n\) that can be formed from them be equal to the number of incongruent values that the left sides of the congruences can take.}

The solutions of the \(m\) nonhomogeneous linear congruences\FA{q-F16-10-1}
\[a_{\alpha 0} + a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n \equiv 0 \pmod{K}\tag{1.}\]
are the solutions of the equations\FA{q-F16-10-2}
\[a_{\alpha 0} + a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n + k_{\alpha 1} y_1 + \cdots + k_{\alpha p} y_p = 0. \tag{2.}\]

I denote the system of coefficients of the congruences \Go{en-q-F16-10-1}{(1.)} by \(C\), that of the equations \Go{en-q-F16-10-2}{(2.)} by \(F\), and keep the symbols \(A\) and \(D\) in the sense defined above. The systems \(D\) and \(F\) have the same rank \(m\). So for the equations \Go{en-q-F16-10-2}{(2.)} to have an integral solution, it is (\Go{en-F16-s8}{§ 8}, IV) necessary and sufficient that the greatest common divisor \(s\) of the determinants of order \(m\) of \(D\) be equal to that of the determinants of order \(m\) of \(F\). Then \((A, K) = \frac{r}{s}\) and \((C, K) = \frac{r}{s}\), and hence\FA{q-F16-10-3}
\[(A, K) = (C, K)\tag{3.}\]
\NFolio{F16}{183}is the necessary and sufficient condition for the congruences \Go{en-q-F16-10-1}{(1.)} to be solvable (cf. \emph{Sm.} p. 320). From one solution we find all the others by adding to it all solutions of the homogeneous congruences \(A_\alpha \equiv 0\).

III. \emph{For the system of nonhomogeneous linear congruences}
\[a_{\alpha 0} + a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n \equiv 0 \pmod{K}\]
\emph{to have a solution, it is necessary and sufficient that the number of systems of numbers incongruent \(\pmod{K}\) that the forms}
\[A_\alpha = a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n\]
\emph{can represent be just as large as the number of those that can be represented by the forms}
\[C_\alpha = a_{\alpha 0} x_0 + a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n\]
\emph{.}

This theorem can also easily be proved without using the theory of linear equations. Every system of numbers that can be represented by the forms \(A_\alpha\) can also be represented by the forms \(C_\alpha\), by setting \(x_0 = 0\). Therefore \((A,\penalty300  K) \leq (C,\penalty300  K)\). Now if the congruences \Go{en-q-F16-10-1}{(1.)} have a solution \(x_\alpha = a_\alpha\), then
\[a_{\alpha 1} (x_1 - a_1 x_0) + \cdots + a_{\alpha n} (x_n - a_n x_0) \equiv a_{\alpha 0} x_0 + a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n.\]
Every system of numbers that can be represented by the forms \(C_\alpha\) is thus congruent to one that can be represented by the forms \(A_\alpha\), and consequently \((A,\penalty300  K) = (C,\penalty300  K)\). If, conversely, \((A,\penalty300  K) = (C,\penalty300  K)\), then every system of numbers that can be represented by the forms \(C_\alpha\) must be congruent to one that can be represented by the forms \(A_\alpha\). For otherwise we would have \((A,\penalty300  K) < (C,\penalty300  K)\). Now \(C_\alpha = - a_{\alpha 0}\) when we set \(x_0 = -1\), \(x_1 = \cdots = x_n = 0\). Consequently it must also be possible to have \(A_\alpha \equiv - a_{\alpha 0}\).

If \(k\) is the \(m\)th elementary divisor of \(K\), and \(x_\alpha \equiv 0 \pmod{k}\), then also
\[A_\alpha = a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n \equiv 0 \pmod{k}\]
and hence (\Go{en-F16-s9}{§ 9}, II) also \(A_\alpha \equiv 0 \pmod{K}\). We could therefore count two solutions of the congruences \Go{en-q-F16-10-1}{(1.)} that are congruent \(\pmod{k}\) as not different. But instead of going into this more closely, I will show \NFolio{F16}{184}how the congruences \Go{en-q-F16-10-1}{(1.)}, in which we may also have \(a_{\alpha 0} = 0\), can in general be reduced to others with respect to the modulus \(k\). If \(r\) is the determinant of \(K\) \((p = m)\), if \(r'\) is the greatest common divisor of the determinants of order \((m-1)\) of \(K\), so that \(r = kr'\), and if \(g_{\alpha\beta}\) is the coefficient of \(k_{\beta\alpha}\) in \(r\), divided by \(r'\), then, multiplying the equations \Go{en-q-F16-10-2}{(2.)} in turn by \(g_{\alpha 1}, \cdots g_{\alpha m}\) and adding, we get
\[a'_{\alpha 0} + a'_{\alpha 1} x_1 + \cdots + a'_{\alpha n} x_n + k y_\alpha = 0,\]
where
\[a'_{\alpha\beta} = g_{\alpha 1} a_{1\beta} + \cdots + g_{\alpha m} a_{m\beta}.\]
Since the determinant \(|g_{\alpha\beta}|\) is different from zero, these equations or, what comes to the same thing, the congruences
\[a'_{\alpha 0} + a'_{\alpha 1} x_1 + \cdots + a'_{\alpha n} x_n \equiv 0 \pmod{k}\]
are satisfied by exactly the same values as the equations \Go{en-q-F16-10-2}{(2.)} or the congruences \Go{en-q-F16-10-1}{(1.)}. In what follows we can therefore restrict ourselves to considering congruences \(\pmod{k}\).

The number \(p\) of the solutions, incongruent \(\pmod{k}\), of the homogeneous linear congruences
\[A_\alpha = a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n \equiv 0 \pmod{k}\]
I denote by \(|A, k|\). If we let each of the \(n\) variables \(x_\beta\) run through a complete residue system \(\pmod{k}\), we get \(k^n\) systems of values, among which there are always groups of \(p\) that are congruent to one another. The number of systems of values incongruent \(\pmod{k}\) that the forms \(A_\alpha\) can represent is consequently \((A, k) = \frac{k^n}{p}\); in other words,\FA{q-F16-10-4}
\[|A, k| \, (A, k) = k^n. \tag{4.}\]

The nonhomogeneous congruences\FA{q-F16-10-5}
\[a_{\alpha 0} + a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n \equiv 0 \pmod{k}\tag{5.}\]
have \(|A, k|\) or \(0\) solutions, according as \((A,\penalty300  k) = (C,\penalty300  k)\) or \(< (C, k)\). If \(l\) is the rank of \(A\), then that of \(C\) is either \(l\) or \(l + 1\). If \(d_\lambda\) and \(d'_\lambda\) are the greatest common divisors of the determinants of order \(\lambda\) of \(A\) and \(C\), then \((A, k)\) is equal to \(k^l\) divided by the greatest common divisor of the numbers \(k^l\), \(k^{l-1} d_1, \ldots d_l\), and \((C, k)\) is equal to \(k^{l+1}\) \NFolio{F16}{185}divided by the greatest common divisor \(t\) of the numbers \(k^{l+1}\), \(k^l d'_1, \cdots k d'_l\), \(d'_{l+1}\) (where we may also have \(d'_{l+1} = 0\)). If we now assume that \(d_l\) is relatively prime to \(k\), then \((A, k) = k^l\). Since the system \(A\) forms a part of the system \(C\), \(d'_\lambda\) is a divisor of \(d_\lambda\), and so \(d'_l\) is relatively prime to \(k\), and hence \(t\) is the greatest common divisor of \(k\) and \(d'_{l+1}\). Now for \((A,\penalty300  k) = (C,\penalty300  k)\), that is, \(k^l = \frac{k^{l+1}}{t}\), \(t = k\), it is necessary and sufficient that \(d'_{l+1}\) be divisible by \(k\). Since \(d'_{l+1}\) is divisible by \(d_l\), and \(d_l\) is relatively prime to \(k\), \(\frac{d'_{l+1}}{d_l}\) is then already divisible by \(k\). By equation \Go{en-q-F16-10-4}{(4.)}, \(|A, k| = k^{n-l}\) in this case.

IV. \emph{If \(l\) is the rank of the system of the coefficients of the unknowns in the nonhomogeneous linear congruences}
\[a_{\alpha 0} + a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n \equiv 0 \pmod{k}\]
\emph{if the determinants of order \(l\) of this system have no divisor in common with \(k\), and if the determinants of order \((l + 1)\) of the system of all coefficients are divisible by \(k\), then the congruences have \(k^{n-l}\) incongruent solutions.}

Although the developments of \Go{en-F16-s3}{§ 3} would be entirely sufficient for solving the congruences \Go{en-q-F16-10-5}{(5.)}, it does seem to me more fitting to use for this an analogous investigation in which the concept of equality is replaced throughout by that of congruence (\Go{en-F16-s11}{§ 11}). Here I will only add the following remark: If \(l\) is the rank of \(A\), and if the \(l\) numbers \(h_\lambda\) form a system of composite elementary divisors of \(A\), then the congruences \Go{en-q-F16-10-5}{(5.)} can be reduced to the congruences\FA{q-F16-10-6}
\[a_1 + h_1 x'_1 \equiv 0, \cdots \quad a_l + h_l x'_l \equiv 0, \; a_{l+1} \equiv 0, \cdots \quad a_m \equiv 0 \pmod{k},\tag{6.}\]
just as in \Go{en-F16-s8}{§ 8} the equations \Go{en-q-F16-10-3}{(3.)} were transformed into the equations \Go{en-q-F16-10-4}{(4.)}. If the rank of \(C\) is also equal to \(l\), then \(a_{l+\mu} = 0\). If it is not equal to \(l\), it is equal to \(l + 1\). The greatest common divisor of the determinants of order \(l\) of \(A\) is \(d = h_1 h_2 \cdots h_l\); the greatest common divisor \(d'\) of the determinants of order \((l + 1)\) of \(C\) is \NFolio{F16}{186}that of the numbers \(h_1 h_2 \cdots h_l a_{l+\mu}\) \((\mu = 1,\penalty300  2,\penalty300  \cdots m-l)\). Hence \(\frac{d'}{d}\) is the greatest common divisor of the numbers \(a_{l+\mu}\). Now for the congruences \Go{en-q-F16-10-6}{(6.)} not to contradict one another, the numbers \(a_{l+\mu}\) must all be divisible by \(k\), and so must their greatest common divisor \(\frac{d'}{d}\).

V. \emph{If in a system of nonhomogeneous congruences}
\[a_{\alpha 0} + a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n \equiv 0,\]
\emph{the rank of the system of all coefficients is equal to \(l+1\) and the greatest common divisor of the determinants of order \((l+1)\) is equal to \(d'\), while the rank of the system of the coefficients of the unknowns is equal to \(l\) and the greatest common divisor of the determinants of order \(l\) in this system is equal to \(d\), then the congruences have no solution if the modulus does not divide \(\frac{d'}{d}\).}

If \(k\) is relatively prime to \(d\), this condition is by Theorem IV not only necessary but also sufficient, as can easily be confirmed from the normal form \Go{en-q-F16-10-6}{(6.)}. If, for example, the \(m+1\) numbers \(a_\alpha\) and \(k\) have no divisor in common, and if the determinants \(a_\alpha b_\beta - a_\beta b_\alpha\) are all divisible by \(k\), then the \(m\) congruences \(a_\alpha x \equiv b_\alpha \pmod{k}\) have one and only one solution. If we determine the numbers \(c_\alpha\) and \(j\) in such a way that \(\sum a_\alpha c_\alpha + kj = 1\), then \(x \equiv \sum b_\alpha c_\alpha\). (\emph{Arndt}, this Journal, vol. 56, p. 67). With the help of this result, Theorem II, \Go{en-F16-s3}{§ 3} can also be proved as follows: Since the numbers \(a_{\alpha\beta}\) are not all to vanish, let \(a_{12}\) be different from zero and let \(h\) be the greatest common divisor of the numbers \(a_{11},\penalty300  a_{12},\penalty300  \ldots a_{1n}\). Now because, by the hypothesis of that theorem,
\[a_{1\alpha} a_{2\beta} - a_{1\beta} a_{2\alpha} = a_{12} a_{\alpha\beta},\]
the determinants
\[\frac{a_{1\alpha}}{h} a_{2\beta} - \frac{a_{1\beta}}{h} a_{2\alpha} = k a_{\alpha\beta}\]
are, if we set \(a_{12} = hk\), all divisible by \(k\). We can therefore determine a number \(x = a\) that satisfies the \(n\) congruences
\[\frac{a_{1\alpha}}{h} x \equiv a_{2\alpha} \pmod{k}.\]

\NFolio{F16}{187}If we then set
\[a_{1\alpha} = h P_\alpha, \quad a_{2\alpha} h - a_{1\alpha} a = hk Q_\alpha,\]
we have
\[h^2 k (P_\alpha Q_\beta - P_\beta Q_\alpha) = h (a_{1\alpha} a_{2\beta} - a_{1\beta} a_{2\alpha}) = h^2 k a_{\alpha\beta},\]
and so (cf. \emph{Gauss}, D. A., § 243)
\[a_{\alpha\beta} = P_\alpha Q_\beta - P_\beta Q_\alpha.\]

\Head{\SecMark{F16-s11}{§ 11. The equivalence of bilinear forms with respect to a modulus}§ 11. The equivalence of bilinear forms with respect to a modulus.}
Two forms \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) and \(G = \sum g_{\alpha\beta} x_\alpha y_\beta\) in the variables \(x_1,\penalty300  \ldots x_m; y_1,\penalty300  \ldots y_n\) are called \emph{congruent} \(\pmod{k}\) if \(a_{\alpha\beta} \equiv g_{\alpha\beta} \pmod{k}\). All forms congruent to \(A\) have the shape \(A + kU\), where \(U = \sum u_{\alpha\beta} x_\alpha y_\beta\) is a form with arbitrary coefficients. If the substitutions\FA{q-F16-11-1}
\[x_\alpha = \sum\limits_{\gamma} p_{\gamma\alpha} x'_\gamma, \quad y_\beta = \sum\limits_{\delta} q_{\beta\delta} y'_\delta\tag{1.}\]
carry \(A\) into \(B + kD\), then every form \(A + kU\) congruent to \(A\) is also transformed into a form \(B + kV\) congruent to \(B\), by those same substitutions or by others whose coefficients are congruent to theirs, each to each. To have a short expression for this relation, I will say that \(A\) is carried into \(B\) by the substitutions\FA{q-F16-11-2}
\[x_\alpha \equiv \sum\limits_{\gamma} p_{\gamma\alpha} x'_\gamma, \quad y_\beta \equiv \sum\limits_{\delta} q_{\beta\delta} y'_\delta \pmod{k},\tag{2.}\]
where by the sign \(x_\alpha \equiv \sum p_{\gamma\alpha} x'_\gamma\) I understand any one of the substitutions \(x_\alpha = \sum (p_{\gamma\alpha} + k w_{\gamma\alpha}) x'_\gamma\), whose coefficients and determinants are congruent \(\pmod{k}\). Now let each of the two determinants of the substitutions,
\[|p_{\gamma\alpha}| = p, \quad |q_{\beta\delta}| = q,\]
be relatively prime to \(k\), let
\[pp' \equiv 1, \quad qq' \equiv 1, \quad pp'qq' = 1 + kj,\]
and let \(r_{\alpha\gamma}\) \([s_{\delta\beta}]\) be the product of \(p'\) \([q']\) and the coefficient by which \(p_{\gamma\alpha}\) \([q_{\beta\delta}]\) is multiplied in the determinant \(p\) \([q]\). Then the substitutions\FA{q-F16-11-3}
\[x'_\alpha = \sum\limits_{\gamma} r_{\gamma\alpha} x_\gamma, \quad y'_\beta = \sum s_{\beta\delta} y_\delta, \tag{3.}\]
\NFolio{F16}{188}whose determinants \(p^{m-1} p'^m\) and \(q^{n-1} q'^n\) are relatively prime to \(k\), carry \(B + kD\) into
\[pp'qq'A = A + k(jA) = A + kC;\]
in other words, \(B\) is transformed into \(A\) by the substitutions\FA{q-F16-11-4}
\[x'_\alpha \equiv \sum\limits_{\gamma} r_{\gamma\alpha} x_\gamma, \quad y'_\beta \equiv \sum\limits_{\delta} s_{\beta\delta} y_\delta \pmod{k}.\tag{4.}\]
The equations \Go{en-q-F16-11-3}{(3.)} are not the solutions of the equations \Go{en-q-F16-11-1}{(1.)}, but the congruences \Go{en-q-F16-11-4}{(4.)} are, if the variables have integral values, the solutions of the congruences \Go{en-q-F16-11-2}{(2.)}.

Two forms, each of which can be carried into a form congruent to the other by substitutions whose determinants are relatively prime to the modulus \(k\), are called \emph{equivalent} \(\pmod{k}\). If \(A \equiv B \pmod{k}\), then the two forms are also equivalent \(\pmod{k}\). If two forms are equivalent (in the sense of \Go{en-F16-s1}{§ 1}), then they are equivalent with respect to every modulus.

A determinant of order \(\lambda\) of \(A + kU\) is a polynomial in the variables \(u_{\alpha\beta}\) that is linear in each of them. The greatest common divisor of all values of this function is therefore (\Go{en-F16-s9}{§ 9}) equal to the greatest common divisor of its coefficients. But these are 1) a certain determinant \(d\) of order \(\lambda\) of \(A\), 2) every first minor of \(d\), multiplied by \(k\), 3) every second minor of \(d\), multiplied by \(k^2\), and so on, \(\lambda + 1\)) the number \(k^\lambda\). So if for every form congruent to \(A\) we form all determinants of order \(\lambda\), then the greatest common divisor \(r_\lambda\) of all these determinants is equal to that of the numbers
\[d_\lambda, \quad d_{\lambda-1} k, \quad d_{\lambda-2} k^2, \ldots k^\lambda, \tag{5.}\]
where \(d_\lambda\) denotes the greatest common divisor of the determinants of order \(\lambda\) of \(A\). This number \(r_\lambda\) is called the greatest common divisor of the determinants of order \(\lambda\) of \(A \pmod{k}\). Since the determinants of order \(\lambda\) of all forms congruent to \(A\) are all divisible by \(r_{\lambda-1}\), \(r_\lambda\) too is divisible by \(r_{\lambda-1}\). The quotient \(\frac{r_\lambda}{r_{\lambda-1}} = s_\lambda\) is called the \(\lambda\)th elementary divisor of \(A \pmod{k}\). I will prove that \(s_\lambda\) is divisible by \(s_{\lambda-1}\). If \(s_{l+1} \equiv 0 \pmod{k}\), but \(s_l\) is not, then \(l\) is called the rank of \(A \pmod{k}\).

\NFolio{F16}{189}Now let \(B\) be a form equivalent to the form \(A \pmod{k}\), and \(r'_\lambda\) the greatest common divisor of the determinants of order \(\lambda\) of \(B \pmod{k}\). If \(U\) is an arbitrary form and the substitutions \Go{en-q-F16-11-1}{(1.)} carry \(A + kU\) into \(B + kV\), then the substitutions \Go{en-q-F16-11-3}{(3.)} transform \(B + kV\) into \((1 + kj)(A + kU)\). Consequently every determinant of order \(\lambda\) of the latter form is a linear combination of determinants of order \(\lambda\) of the form \(B + kV\), and so is divisible by \(r'_\lambda\). Therefore the greatest common divisor of the determinants of order \(\lambda\) of all forms \((1 + kj)(A + kU)\), that is, \((1 + kj)^\lambda r_\lambda\), is also divisible by \(r'_\lambda\). But now \(r'_\lambda\) is a divisor of \(k^\lambda\), hence relatively prime to \(1 + kj\), and so \(r_\lambda\) is divisible by \(r'_\lambda\). Since it can be shown in just the same way that \(r'_\lambda\) is also divisible by \(r_\lambda\), it follows that \(r'_\lambda = r_\lambda\). The numbers \(r_\lambda\), and therefore also the numbers \(s_\lambda\), thus have the same values for all forms that are equivalent \(\pmod{k}\).

That conversely two forms are equivalent \(\pmod{k}\) if they agree in their elementary divisors \(\pmod{k}\) can be shown in exactly the same way as in \Go{en-F16-s3}{§§ 3}--\Go{en-F16-s5}{5}. So as not to have to go once more through the whole series of considerations carried out there, I prefer to reduce the proof to the result obtained there. If \(e_\mu\) is the \(\mu\)th elementary divisor of \(A\), then \(A\) is equivalent to the form \(F = \sum e_\mu x_\mu y_\mu\). Since \(e_\mu\) is divisible by \(e_{\mu-1}\), let \(e_{l+1}\) be divisible by \(k\), but \(e_l\) not. Then \(F\) is congruent to the form \(G = \sum e_\lambda x_\lambda y_\lambda\), where \(\lambda\) runs from 1 to \(l\). If \(s_\lambda\) is the greatest common divisor of \(k\) and \(e_\lambda\), then we can find a number \(q_\lambda\) that satisfies the congruence \(e_\lambda y \equiv s_\lambda \pmod{k}\) and is relatively prime to \(k\). For if \(b\) is any particular root of the congruence \(\frac{e_\lambda}{s_\lambda} y \equiv 1 \pmod{\frac{k}{s_\lambda}}\), then \(q_\lambda = \frac{k}{s_\lambda} x + b\), and since \(b\) and \(\frac{k}{s_\lambda}\) are relatively prime, we can (\Go{en-F16-s4}{§ 4}) choose \(x\) so that \(q_\lambda\) is relatively prime to \(k\). If we now replace the variables \(y_\lambda\) in \(G\) by \(q_\lambda y_\lambda\), we are carrying out a substitution whose determinant \(q = q_1 q_2 \ldots q_l\) is relatively prime to \(k\). Therefore \(A\) is equivalent \(\pmod{k}\) to the form \(\sum e_\lambda q_\lambda x_\lambda y_\lambda\), and consequently also to the form congruent to it,
\[S = s_1 x_1 y_1 + s_2 x_2 y_2 + \cdots + s_l x_l y_l.\tag{6.}\]
\NFolio{F16}{190}Since \(e_\lambda\) is divisible by \(e_{\lambda-1}\), the greatest common divisor \(s_{\lambda-1}\) of \(k\) and \(e_{\lambda-1}\) is also a common divisor of \(k\) and \(e_\lambda\), and so \(s_\lambda\) is divisible by \(s_{\lambda-1}\). Because, further, \(s_\lambda\) is a divisor of \(k\), the determinants of order \(\lambda\) of all forms \(S+kW\), where \(W\) is an arbitrary form, are divisible by \(s_1 s_2 \ldots s_\lambda = r_\lambda\), and one particular determinant of order \(\lambda\) of \(S\) is equal to \(r_\lambda\). Since \(A\) and \(S\) are equivalent \(\pmod{k}\), it follows that \(r_\lambda\) must also be the greatest common divisor of the determinants of order \(\lambda\), and \(s_\lambda = \frac{r_\lambda}{r_{\lambda-1}}\) the \(\lambda\)th elementary divisor, of \(A\) \(\pmod{k}\). From this it follows first of all:

I. \emph{If, in a system of integers arranged in rows and columns, \(r_\lambda\) is the greatest common divisor of the determinants of order \(\lambda\) \(\pmod{k}\), then not only the quotients \(\frac{r_\lambda}{r_{\lambda-1}} = s_\lambda\), but also the quotients \(\frac{s_\lambda}{s_{\lambda-1}}\) and \(\frac{k}{s_\lambda}\) are integers.}

This theorem can also be deduced from the remark that the numbers \(s_\lambda\) are the elementary divisors of the system
\[\begin{array}{cccccccc} a_{11} & a_{12} & \cdots & a_{1n} & k & 0 & \cdots & 0 \\ a_{21} & a_{22} & \cdots & a_{2n} & 0 & k & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{m1} & a_{m2} & \cdots & a_{mn} & 0 & 0 & \cdots & k.\end{array}\]
Further, we find:

II. \emph{If \(d_\lambda\) is the greatest common divisor of the determinants of order \(\lambda\) of a form and \(r_\lambda\) the same \(\pmod{k}\), and if \(e_\lambda\) is the \(\lambda\)th elementary divisor of the form and \(s_\lambda\) the same \(\pmod{k}\), then \(r_\lambda\) is the greatest common divisor of the numbers \(d_\lambda\), \(d_{\lambda-1}k\), \(d_{\lambda-2}k^2, \ldots k^\lambda\), and \(s_\lambda\) that of \(k\) and \(e_\lambda\).}

That the numbers \(r_\lambda\) and \(s_1 s_2 \ldots s_\lambda\) calculated by these two rules agree was proved directly in \Go{en-F16-s9}{§ 9}. If \(l\) is the rank of \(A\) (\Go{en-F16-s1}{§ 1}), I have set \(e_{l+\mu} = d_{l+\mu} = 0\). In keeping with the theorem just proved, I will set \(s_{l+\mu} = k\) and \(r_{l+\mu} = r_l k^\mu\) when \(l\) denotes the rank of \(A\) \(\pmod{k}\).

Since \(A\) can be reduced to a normal form \(S\) whose coefficients are the elementary divisors of \(A\) \(\pmod{k}\), it follows, as \NFolio{F16}{191}in \Go{en-F16-s5}{§ 5}, that agreement of the elementary divisors \(\pmod{k}\) is the sufficient condition for the equivalence of two forms \(\pmod{k}\). The variables \(x_\lambda\) of the form \(S\) are the same as those of the form \(F\), and so arise from the variables \(x_\lambda\) of the form \(A\) by a unimodular substitution. From this it follows:

III. \emph{Two forms that are equivalent \(\pmod{k}\) can be transformed into each other by two substitutions, one of whose determinants is equal to one and the other relatively prime to \(k\).}

If the rank of \(A\) (in the sense of \Go{en-F16-s1}{§ 1}) is equal to \(l\) and the modulus \(k = e_l\), then the greatest common divisor \(s_\lambda\) of \(k\) and \(e_\lambda\) is equal to \(e_\lambda\). From this it follows:

IV. \emph{If two forms have the same rank \(l\) and the same \(l\)th elementary divisor \(k\), and if they are equivalent \(\pmod{k}\), then they are absolutely equivalent.}

V. \emph{If two forms have the same rank \(l\) and the same \(l\)th elementary divisor \(k\), and if they are congruent \(\pmod{k}\), then they are equivalent.}

If the substitutions \Go{en-q-F16-11-2}{(2.)} carry the form \(A\) into \(B\), and the substitutions \Go{en-q-F16-11-4}{(4.)} carry the latter into \(A\), and if we set
\[\begin{aligned} A_\alpha &= a_{\alpha 1} y_1 + a_{\alpha 2} y_2 + \cdots + a_{\alpha n} y_n, \\ B_\alpha &= b_{\alpha 1} y'_1 + b_{\alpha 2} y'_2 + \cdots + b_{\alpha n} y'_n, \end{aligned}\]
then
\[B_\gamma \equiv \sum\limits_{\alpha} p_{\gamma\alpha} A_\alpha, \qquad A_\alpha \equiv \sum\limits_{\gamma} r_{\alpha\gamma} B_\gamma, \tag{7.}\]
\[\FA{q-F16-11-8}\mathopen{}y_\beta \equiv \sum\limits_{\delta} q_{\beta\delta} y'_\delta, \qquad y'_\delta \equiv \sum\limits_{\beta} s_{\delta\beta} y_\beta. \tag{8.}\]
These congruences assign to every system of values \(A_\alpha\) a system of values \(B_\alpha\). To two congruent systems of values \(A_\alpha\) there correspond two congruent systems of values \(B_\alpha\), and conversely. Consequently, to two incongruent systems of values \(A_\alpha\) there must also correspond two incongruent systems of values \(B_\alpha\). So the forms \(B_\alpha\) can represent just as many systems of numbers incongruent \(\pmod{k}\) as the forms \(A_\alpha\).

VI. \emph{If the forms \(A\) and \(B\) are equivalent \(\pmod{k}\), then \((A,\penalty300  k) = (B,\penalty300  k)\).}

So if \(A\) and \(B\) are absolutely equivalent, then \((A,\penalty300  k) = (B,\penalty300  k)\). Since, for example, \(A\) is equivalent to the conjugate form \(A' = \sum a_{\beta\alpha} x_\alpha y_\beta\) (\Go{en-F16-s5}{§ 5}), we have \((A,\penalty300  k) = (A',\penalty300  k)\):

\NFolio{F16}{192}VII. \emph{The number of systems of numbers, incongruent \(\pmod{k}\), that the \(m\) forms}
\[a_{\alpha 1} y_1 + a_{\alpha 2} y_2 + \cdots + a_{\alpha n} y_n\]
\emph{can represent is just as large as the number of systems of numbers, incongruent \(\pmod{k}\), that the \(n\) forms}
\[a_{1\beta} x_1 + a_{2\beta} x_2 + \cdots + a_{m\beta} x_m\]
\emph{can represent.}

From every solution of the congruences \(A_\alpha \equiv 0\) the formulas \Go{en-q-F16-11-8}{(8.)} yield a solution of the congruences \(B_\alpha \equiv 0\), and conversely. Since to two congruent solutions of the one system of congruences there correspond two congruent solutions of the other, both systems have equally many solutions, \(|A,\penalty300  k| = |B,\penalty300  k|\). If \(B\) is the normal form, then \(B_\lambda = s_\lambda y'_\lambda\), \(B_{l+\mu} = 0\). But the number of solutions of these congruences is, because \(k\) is divisible by \(s_\lambda\), equal to \(s_1 s_2 \ldots s_l k^{n-l}\), or, if we set \(s_{l+\mu} = k\), \(s_1 s_2 \ldots s_n = r_n\). If we note in addition that to the congruences \(A_\alpha \equiv 0\) we can add any number of identically satisfied ones, and so to the system \(A\) any number of rows of elements divisible by \(k\), then we can state the theorem:

VIII. \emph{The number of incongruent solutions of the homogeneous linear congruences}
\[a_{\alpha 1} y_1 + a_{\alpha 2} y_2 + \cdots + a_{\alpha n} y_n \equiv 0 \pmod{k}\]
\emph{is equal to the greatest common divisor of the determinants of order \(n\) of all systems congruent to the system \(A\) of the coefficients \(a_{\alpha\beta}\); or, if \(d_\lambda\) is the greatest common divisor of the determinants of order \(\lambda\) and \(e_\lambda\) the \(\lambda\)th elementary divisor of \(A\), and \(s_\lambda\) the greatest common divisor of \(k\) and \(e_\lambda\), equal to the greatest common divisor of the numbers \(k^n\), \(k^{n-1} d_1\), \(k^{n-2} d_2, \ldots d_n\), or equal to \(s_1 s_2 \ldots s_n\).}

By means of the relation \Go{en-q-F16-10-4}{(4.)}, \Go{en-F16-s10}{§ 10}, this yields the various determinations of the number \((A, k)\) developed in \Go{en-F16-s9}{§ 9}. The congruences \(s_\lambda y'_\lambda \equiv 0\) have the \(n\) solutions
\[y'_1 = 0, \ldots y'_{\beta-1} = 0,\ y'_\beta = \frac{k}{s_\beta},\ y'_{\beta+1} = 0, \ldots y'_n = 0 \qquad (\beta = 1, 2, \ldots n),\]
\NFolio{F16}{193}whose determinant is \(\prod \left(\frac{k}{s_\beta}\right) = (A, k)\). Since by Theorem III we can assume that the substitution \Go{en-q-F16-11-8}{(8.)} is unimodular, this gives us Theorem I, \Go{en-F16-s10}{§ 10}, once again. If the rank of \(A\) is equal to \(n\) and if \(e_n\) and \(k\) are relatively prime, then \(s_n = 1\), \(s_\beta = 1\), \(r_n = 1\). Since every prime number that divides \(e_n\) is also contained in \(d_n\), it follows from this:

IX. \emph{A system of homogeneous linear congruences in \(n\) unknowns is satisfied solely and exclusively by values congruent to zero if and only if the greatest common divisor of the determinants of order \(n\) of the system of coefficients is relatively prime to the modulus.}

But if \(e_n = k\), then \(s_\beta = e_\beta\), \(r_\beta = d_\beta\). Together with Theorem I, \Go{en-F16-s10}{§ 10}, and formula \Go{en-q-F16-9-3}{(3.)}, \Go{en-F16-s9}{§ 9}, it follows from this:

X. \emph{If, in a system of homogeneous linear congruences in \(n\) unknowns, the greatest common divisor of the determinants of order \(n\) is equal to \(d\) and that of the determinants of order \((n-1)\) is equal to \(d'\), then with respect to the modulus \(k = \frac{d}{d'}\) the congruences have exactly \(d\) incongruent solutions, and they have a system of \(n\) solutions whose determinant is equal to \(\frac{k^n}{d}\).}

Finally, Theorem II, \Go{en-F16-s8}{§ 8}, can also be stated like this:

XI. \emph{For several homogeneous linear congruences in \(n\) unknowns to be satisfied by \(n\) numbers that have no divisor in common, it is necessary and sufficient that the modulus divide the \(n\)th elementary divisor of the system of coefficients.}

If several solutions of the congruences
\[A_\alpha = a_{\alpha 1} y_1 + a_{\alpha 2} y_2 + \cdots + a_{\alpha n} y_n \equiv 0 \pmod{k}\]
have been found,\FA{q-F16-11-9}
\[y_1 \equiv b_{1\beta}, \quad y_2 \equiv b_{2\beta}, \cdots y_n \equiv b_{n\beta}, \qquad (\beta = 1, 2, 3, \ldots), \tag{9.}\]
then from them we can compose new solutions\FA{q-F16-11-10}
\[y_1 \equiv \sum b_{1\beta} z_\beta, \quad y_2 \equiv \sum b_{2\beta} z_\beta, \cdots y_n \equiv \sum b_{n\beta} z_\beta.\tag{10.}\]
If all incongruent solutions are obtained in this way, then the system of solutions \Go{en-q-F16-11-9}{(9.)} is called a fundamental system, \NFolio{F16}{194}and the congruences
\[B_\beta = b_{1\beta} x_1 + b_{2\beta} x_2 + \cdots + b_{n\beta} x_n \equiv 0 \pmod{k}\]
are called \emph{adjoint} to the congruences \(A_\alpha \equiv 0\).

Between the coefficients of two adjoint systems of congruences there hold the relations\FA{q-F16-11-11}
\[a_{\alpha 1} b_{1\beta} + a_{\alpha 2} b_{2\beta} + \cdots + a_{\alpha n} b_{n\beta} \equiv 0. \tag{11.}\]
If \(B\) is the system of coefficients of the forms \(B_\beta\), then by Theorem VII the number \((B, k)\) of systems of numbers, incongruent \(\pmod{k}\), that the forms \(B_\beta\) can represent is equal to the number of those that can be represented by the \(n\) forms \Go{en-q-F16-11-10}{(10.)} in the variables \(z_\beta\). For all values of the variables \(z_\beta\) these forms represent solutions of the congruences \(A_\alpha \equiv 0\). But these congruences have \(|A, k|\) incongruent solutions. So if the solutions \Go{en-q-F16-11-9}{(9.)} form a fundamental system, then the linear forms \Go{en-q-F16-11-10}{(10.)} must be able to represent \((B,\penalty300  k) = |A,\penalty300  k|\) systems of numbers that are incongruent \(\pmod{k}\). By the equations (\Go{en-F16-s10}{§ 10}, \Go{en-q-F16-10-4}{(4.)})
\[|A, k|\ (A, k) = k^n, \quad |B, k|\ (B, k) = k^n\tag{12.}\]
the necessary and sufficient condition for the solutions \Go{en-q-F16-11-9}{(9.)} of the congruences \(A_\alpha \equiv 0\) to form a fundamental system is therefore expressed by each of the four equations
\[\begin{array}{ll} |A, k| = (B, k), & (A, k) = |B, k|, \\ |A, k|\ |B, k| = k^n, & (A, k)\ (B, k) = k^n.\end{array} \tag{13.}\]
Together with the relations \Go{en-q-F16-11-11}{(11.)}, it follows from the symmetry of these equations that the numbers
\[x_1 \equiv a_{\alpha 1}, \quad x_2 \equiv a_{\alpha 2}, \cdots x_n \equiv a_{\alpha n} \qquad (\alpha = 1, 2, 3, \ldots)\]
form a fundamental system of solutions of the congruences \(B_\beta \equiv 0\). So if the forms \(B_\beta\) are adjoint to the forms \(A_\alpha\), then the forms \(A_\alpha\) are also adjoint to the forms \(B_\beta\).

\Head{\SecMark{F16-s12}{§ 12. Equivalence of systems of linear forms}§ 12. Equivalence of systems of linear forms.}
If the \(m\) independent linear forms
\[A_\alpha = a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n \qquad (\alpha = 1, 2, \ldots m)\]
with integer coefficients are carried by the linear substitution
\[x_\beta = p_{\beta 1} y_1 + p_{\beta 2} y_2 + \cdots + p_{\beta n} y_n \qquad (\beta = 1, 2, \ldots n)\tag{\(P\).}\]
\NFolio{F16}{195}of determinant \(\pm 1\) into the \(m\) forms
\[B_\alpha = b_{\alpha 1} y_1 + b_{\alpha 2} y_2 + \cdots + b_{\alpha n} y_n,\]
then the two systems of forms are called \emph{equivalent.} The inverse substitution
\[y_\beta = q_{\beta 1} x_1 + q_{\beta 2} x_2 + \cdots + q_{\beta n} x_n\tag{\(Q\).}\]
then carries the forms \(B_\alpha\) into the forms \(A_\alpha\), and the equations\FA{q-F16-12-1}
\[b_{\alpha\beta} = a_{\alpha 1} p_{1\beta} + a_{\alpha 2} p_{2\beta} + \cdots + a_{\alpha n} p_{n\beta}, \tag{1.}\]
\[\FA{q-F16-12-2}\mathopen{}a_{\alpha\beta} = b_{\alpha 1} q_{1\beta} + b_{\alpha 2} q_{2\beta} + \cdots + b_{\alpha n} q_{n\beta} \tag{2.}\]
hold. The system \(B\) of the coefficients \(b_{\alpha\beta}\) is thus composed of the systems \(A\) and \(P\) of the coefficients \(a_{\alpha\beta}\) and \(p_{\alpha\beta}\), and the system \(A\) of \(B\) and \(Q\). If the \(m\) forms \(A_\alpha\) are equivalent to the \(m\) forms \(B_\alpha\), then any \(\mu\) of the forms \(A_\alpha\) are also equivalent to the corresponding \(\mu\) forms \(B_\alpha\). If \(A'\) and \(B'\) are the systems of coefficients of these two sets of \(\mu\) forms, then every determinant of order \(\mu\) of \(B'\) is a linear combination of the determinants of order \(\mu\) of \(A'\), and conversely. Consequently the greatest common divisor of the determinants of order \(\mu\) of \(A'\) is equal to that of the determinants of order \(\mu\) of \(B'\). But all these conditions together are still not sufficient for the forms \(A_\alpha\) and \(B_\alpha\) to be equivalent, as is shown already by the example \(m = n = 2\), \(A_1 = ax\), \(A_2 = bx + cx'\) (cf. \emph{Gauss,} D. A. 206).

If we denote the system of coefficients
\[a_{\alpha 1}, \cdots a_{\alpha n}, b_{\alpha 1}, \cdots b_{\alpha n} \qquad (\alpha = 1, 2, \ldots m)\]
by \(D\), then every determinant of order \(m\) of \(D\) can be represented as a linear combination of determinants of order \(m\) of \(A\) [or \(B\)]. Since, further, the system \(A\) [or \(B\)] forms a part of \(D\), the greatest common divisor \(h\) of the determinants of order \(m\) must be just as large in the system \(D\) as in \(A\) [or \(B\)]. I now assert:

I. \emph{For the systems of forms \(A_\alpha\) and \(B_\alpha\) to be equivalent, it is necessary and sufficient that the greatest common divisor of the determinants of order \(m\) have the same value in the three systems \(A\), \(B\) and \(D\).}

\NFolio{F16}{196}In other words (\Go{en-F16-s9}{§ 9}, III):

II. \emph{For the systems of forms \(A_\alpha\) and \(B_\alpha\) to be equivalent, it is necessary and sufficient that \((A,\penalty300  B) = (B,\penalty300  A) = 1\).}

To the \(m\) rows of the system \(A\) we can add \(n - m\) rows of \(n\) elements \(a_{\nu\beta}\) each \((\nu = m + 1,\penalty300  \ldots n;\ \beta = 1,\penalty300  \ldots n)\), and to the \(m\) rows of \(B\) another \(n - m\) rows \(b_{\nu\beta}\), in such a way that the determinants of order \(n\), \(|a_{\alpha\beta}|\) and \(|b_{\alpha\beta}|\), become equal to \(h\) (\Go{en-F16-s8}{§ 8}, VI). If solving the \(n\) equations\FA{q-F16-12-3}
\[a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n = b_{\alpha 1} y_1 + b_{\alpha 2} y_2 + \cdots + b_{\alpha n} y_n\tag{3.}\]
now gives the equations\FA{q-F16-12-4}
\[x_\beta = p_{\beta 1} y_1 + p_{\beta 2} y_2 + \cdots + p_{\beta n} y_n,\tag{4.}\]
then the determinant \(|p_{\alpha\beta}|\) is equal to the quotient of the two determinants \(|a_{\alpha\beta}|\) and \(|b_{\alpha\beta}|\), and so equal to 1. If, further, we set
\[r_{\alpha\beta} = |a_{\gamma 1}, \cdots a_{\gamma, \alpha - 1}, b_{\gamma\beta}, a_{\gamma, \alpha + 1}, \cdots a_{\gamma n}|,\]
then \(h p_{\alpha\beta} = r_{\alpha\beta}\). But now \(r_{\alpha\beta}\) is a homogeneous linear function of determinants of order \(m\) of the system \(D\), hence divisible by \(h\), and so the coefficients \(p_{\alpha\beta}\) of the substitution are all integers. Finally, it is easy to see that in the way indicated one finds the most general unimodular substitution that transforms the forms \(A_\alpha\) into the forms \(B_\alpha\).

If a condition for equivalence can be brought to the form \(i = j\), where \(i\) denotes a quantity calculated in a definite way, and uniquely, from the numbers \(a_{\alpha\beta}\), and \(j\) the quantity calculated in the same way from the numbers \(b_{\alpha\beta}\), then \(i\) is called an \emph{invariant} of the forms \(A_\alpha\). Now the necessary and sufficient conditions for equivalence set up above have the disadvantage that they are not of the form \(i = j\). So the question is whether it is possible to find a system of necessary and sufficient conditions for equivalence of the form \(i = j\), that is, to set up a complete system of invariants of the forms \(A_\alpha\).

If \(k\) is any number, then by the equations \Go{en-q-F16-12-1}{(1.)} every solution of the \(n\) linear congruences\FA{q-F16-12-5}
\[a_{1\beta} z_1 + a_{2\beta} z_2 + \cdots + a_{m\beta} z_m \equiv 0 \pmod{k} \qquad (\beta = 1, 2, \ldots n)\tag{5.}\]
\NFolio{F16}{197}must also satisfy the congruences\FA{q-F16-12-6}
\[b_{1\beta} z_1 + b_{2\beta} z_2 + \cdots + b_{m\beta} z_m \equiv 0 \pmod{k},\tag{6.}\]
and by the equations \Go{en-q-F16-12-2}{(2.)} every solution of the latter must also satisfy the former. Now one can in various ways set up systems of congruences such that, whenever the above condition is fulfilled for them, the systems of forms \(A_\alpha\) and \(B_\alpha\) must always be equivalent as well. I will give three such systems of congruences here, one consisting of homogeneous congruences, the two others of nonhomogeneous ones, which in the second can be set up directly, in the third only one after another.

III. \emph{For the systems of forms \(A_\alpha\) and \(B_\alpha\) to be equivalent, it is necessary and sufficient that their systems of coefficients have the same \(m\)th elementary divisor \(k\), and that the totality of the (incongruent) solutions of the congruences \Go{en-q-F16-12-5}{(5.)} agree with the totality of those of the congruences \Go{en-q-F16-12-6}{(6.)}.}

The number of solutions of the congruences \Go{en-q-F16-12-5}{(5.)} [or \Go{en-q-F16-12-6}{(6.)}] is, by \Go{en-F16-s11}{§ 11}, X, equal to the greatest common divisor \(h\) \([h']\) of the determinants of order \(m\) of the system \(A\) \([B]\). So if the solutions of the congruences \Go{en-q-F16-12-5}{(5.)} and \Go{en-q-F16-12-6}{(6.)} agree one by one, then we must also have \(h = h'\). By \Go{en-F16-s11}{§ 11}, X, the congruences \Go{en-q-F16-12-5}{(5.)} have a system of \(m\) solutions
\[z_1 = g_{\alpha 1}, z_2 = g_{\alpha 2}, \cdots z_m = g_{\alpha m},\]
whose determinant is equal to \((A, k) = \frac{k^m}{h}\). Now choose the numbers \(a_{\nu\beta}\) and \(b_{\nu\beta}\), exactly as above, so that the determinants of order \(n\) are \(|a_{\alpha\beta}| = |b_{\alpha\beta}| = h\), and determine the substitution \Go{en-q-F16-12-4}{(4.)} by solving the linear equations \Go{en-q-F16-12-3}{(3.)}. To show then that the coefficients \(p_{\alpha\beta} = \frac{r_{\alpha\beta}}{h}\) of the substitution are integers, I multiply the determinant
\[\begin{vmatrix} g_{11} & \cdots & g_{1m} & 0 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ g_{m1} & \cdots & g_{mm} & 0 & \cdots & 0 \\ 0 & \cdots & 0 & 1 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \cdots & 0 & 0 & \cdots & 1 \end{vmatrix} = \frac{k^m}{h}\]
\NFolio{F16}{198}by the determinant \(r_{\alpha\beta}\). In the product the \(\nu\)th element of the \(\mu\)th row \((\mu \leq m)\) is
\[g_{\mu 1}a_{1\nu} + g_{\mu 2}a_{2\nu} + \cdots + g_{\mu m}a_{m\nu},\]
or, if \(\nu = \alpha\),
\[g_{\mu 1}b_{1\beta} + g_{\mu 2}b_{2\beta} + \cdots + g_{\mu m}b_{m\beta}.\]
Since by assumption these numbers are all divisible by \(k\), the determinant in question, whose value is \(r_{\alpha\beta}\frac{k^m}{h}\), must be divisible by \(k^m\), and consequently \(r_{\alpha\beta}\) by \(h\).

To pass to the \emph{second} system of congruences, let \(h_\lambda\) be the greatest common divisor of the determinants of order \(\lambda\) that can be formed from the first \(\lambda\) rows of the system \(A\), and let \(H_\mu\) be the system of elements
\[\begin{array}{llll} a_{11} & a_{12} & \cdots & a_{1n} \\ a_{21}h_1 & a_{22}h_1 & \cdots & a_{2n}h_1 \\ a_{31}h_2 & a_{32}h_2 & \cdots & a_{3n}h_2 \\ \dots & \dots & \dots & \dots \\ a_{\mu 1}h_{\mu-1} & a_{\mu 2}h_{\mu-1} & \cdots & a_{\mu n}h_{\mu-1}. \end{array}\]
Since \(h_\lambda\) is divisible by \(h_{\lambda-1}\), all elements of this system have the divisor \(h_1\) in common, and the elements of the first row no greater divisor; all determinants of order two have the divisor \(h_1h_2 = g_2\) in common, and those formed from the elements of the first two rows no greater divisor. Let us consider in general a determinant of order \(\lambda\), formed from the elements of the rows \(\varrho_1,\penalty300  \varrho_2,\penalty300  \ldots \varrho_\lambda\) \((\varrho_1 < \varrho_2 \ldots < \varrho_\lambda \leq \mu)\). If \(\varrho_1 > 1\), then it contains the factor \(h_{\varrho_1-1}h_{\varrho_2-1} \ldots h_{\varrho_\lambda-1}\), and so is divisible by \(h_1h_2 \ldots h_\lambda = g_\lambda\). But if \(\varrho_1 = 1, \ldots \varrho_\varkappa = \varkappa\), \(\varrho_{\varkappa+1} > \varkappa+1\), then the determinant in question, once the factor \(h_1h_2 \ldots h_{\varkappa-1}h_{\varrho_{\varkappa+1}-1} \ldots h_{\varrho_\lambda-1}\) has been taken out, is a homogeneous linear function of determinants of order \(\varkappa\) formed from the elements of the first \(\varkappa\) rows of \(A\), and so is divisible by \(h_\varkappa\). Hence the determinant is divisible by \(h_1h_2 \ldots h_{\varkappa-1}h_\varkappa h_{\varkappa+1} \ldots h_\lambda = g_\lambda\). Finally, the determinants of order \(\lambda\) that can be formed from the elements of the first \(\lambda\) rows have no \NFolio{F16}{199}greater divisor than \(g_\lambda\) in common. Therefore \(\frac{g_\lambda}{g_{\lambda-1}} = h_\lambda\) is the \(\lambda\)th elementary divisor of the system \(H_\mu\). Now if \(s_\alpha\) denotes the greatest common divisor of \(k\) and the \(\alpha\)th elementary divisor \(e_\alpha\) of the system \(A\), then \((A, k) = \prod\left(\frac{k}{s_\alpha}\right)\). Consequently
\[\begin{aligned} (H_\mu, h_\mu) &= \frac{h_\mu}{h_1}\frac{h_\mu}{h_2} \cdots \frac{h_\mu}{h_{\mu-1}}\frac{h_\mu}{h_\mu}, \\ (H_{\mu-1}, h_\mu) &= \frac{h_\mu}{h_1}\frac{h_\mu}{h_2} \cdots \frac{h_\mu}{h_{\mu-1}}, \end{aligned}\]
and so
\[(H_\mu, h_\mu) = (H_{\mu-1}, h_\mu).\]
Hence, by \Go{en-F16-s10}{§ 10}, III, the linear congruences
\[a_{1\beta}z_1 + a_{2\beta}h_1z_2 + \cdots + a_{\mu-1,\beta}h_{\mu-2}z_{\mu-1} + a_{\mu\beta}h_{\mu-1} \equiv 0 \pmod{h_\mu} \qquad (\beta = 1, 2, \ldots n)\tag{7.}\]
are compatible with one another. Let\FA{q-F16-12-8}
\[z_1 = h_{\mu 1}, \quad z_2 = h_{\mu 2}, \cdots z_{\mu-1} = h_{\mu,\mu-1}\tag{8.}\]
be any solution of them. If then \(h_\mu\) \((\mu = 1,\penalty300  2,\penalty300  \ldots m)\) is also the greatest common divisor of the determinants of order \(\mu\) that can be formed from the elements of the first \(\mu\) rows of the system \(B\), and if the numbers \Go{en-q-F16-12-8}{(8.)} also satisfy the congruences
\[b_{1\beta}z_1 + b_{2\beta}h_1z_2 + \cdots + b_{\mu-1,\beta}h_{\mu-2}z_{\mu-1} + b_{\mu\beta}h_{\mu-1} \equiv 0 \pmod{h_\mu},\tag{9.}\]
then the systems of forms \(A_\alpha\) and \(B_\alpha\) are equivalent.

To prove this, we proceed exactly as above. If we then multiply the determinant
\[\begin{vmatrix} 1 & 0 & 0 & \cdots & 0 & 0 & \cdots & 0 \\ h_{21} & h_1 & 0 & \cdots & 0 & 0 & \cdots & 0 \\ h_{31} & h_1h_{32} & h_2 & \cdots & 0 & 0 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ h_{m1} & h_1h_{m2} & h_2h_{m3} & \cdots & h_{m-1} & 0 & \cdots & 0 \\ 0 & 0 & 0 & \cdots & 0 & 1 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & 0 & 0 & \cdots & 0 & 0 & \cdots & 1 \end{vmatrix} = h_1h_2 \ldots h_{m-1}\]
by \(r_{\alpha\beta}\), the \(\nu\)th element of the \(\mu\)th row \((\mu \leq m)\) \NFolio{F16}{200}is
\[h_{\mu 1}a_{1\nu} + h_1h_{\mu 2}a_{2\nu} + h_2h_{\mu 3}a_{3\nu} + \cdots + h_{\mu-2}h_{\mu,\mu-1}a_{\mu-1,\nu} + h_{\mu-1}a_{\mu\nu},\]
or, for \(\nu = \alpha\),
\[h_{\mu 1}b_{1\beta} + h_1h_{\mu 2}b_{2\beta} + h_2h_{\mu 3}b_{3\beta} + \cdots + h_{\mu-2}h_{\mu,\mu-1}b_{\mu-1,\beta} + h_{\mu-1}b_{\mu\beta}.\]
So the elements of the \(\mu\)th row are all divisible by \(h_\mu\); hence the whole determinant, whose value is \(r_{\alpha\beta}h_1h_2 \ldots h_{m-1}\), is divisible by \(h_1h_2 \ldots h_m\), and consequently \(r_{\alpha\beta}\) by \(h_m = h\).

The \emph{third} system of congruences, to which I now turn, I will use to reduce each of the two given systems of forms to a third one, whose coefficients are all invariants. If \(\frac{h_\lambda}{h_{\lambda-1}} = k_\lambda\), and \(a_{1\beta} = k_1c_{1\beta}\), then the \(n\) numbers \(c_{1\beta}\) have no divisor in common, and the determinants of order two of the system \(c_{1\beta}\), \(a_{2\beta}\) have the greatest common divisor \(k_2\). By \Go{en-F16-s10}{§ 10}, IV, the congruences
\[c_{1\beta}z \equiv a_{2\beta} \pmod{k_2}\tag{10.}\]
therefore have one and only one solution \(z \equiv k_{21} \pmod{k_2}\), where \(k_{21}\) may be taken positive and \(< k_2\). If we now set
\[a_{2\beta} - k_{21}c_{1\beta} = k_2c_{2\beta},\]
then the determinants of order two of the system \(c_{1\beta}\), \(c_{2\beta}\) have no divisor in common, and the determinants of order three of the system \(c_{1\beta}\), \(c_{2\beta}\), \(a_{3\beta}\) have the greatest common divisor \(k_3\). Consequently the congruences
\[c_{1\beta}z + c_{2\beta}z' \equiv a_{3\beta} \pmod{k_3}\tag{11.}\]
have one and only one solution \(z \equiv k_{31}\), \(z' \equiv k_{32} \pmod{k_3}\), where \(k_{31}\) and \(k_{32}\) are to be positive and \(< k_3\). If we then set
\[a_{3\beta} - k_{31}c_{1\beta} - k_{32}c_{2\beta} = k_3c_{3\beta},\]
the determinants of order three of the system \(c_{1\beta}\), \(c_{2\beta}\), \(c_{3\beta}\) have no divisor in common, and the determinants of order four of the system \(c_{1\beta}\), \(c_{2\beta}\), \(c_{3\beta}\), \(a_{4\beta}\) have the greatest common divisor \(k_4\). Consequently the congruences
\[c_{1\beta}z + c_{2\beta}z' + c_{3\beta}z'' \equiv a_{4\beta} \pmod{k_4}\tag{12.}\]
have one and only one solution \(z \equiv k_{41}\), \(z' \equiv k_{42}\), \(z'' \equiv k_{43}\), and so on.

\NFolio{F16}{201}In this way we arrive at the equations
\[a_{\alpha\beta} = k_{\alpha 1}c_{1\beta} + k_{\alpha 2}c_{2\beta} + \cdots + k_{\alpha,\alpha-1}c_{\alpha-1,\beta} + k_\alpha c_{\alpha\beta} \qquad (\alpha = 1, \ldots m; \; \beta = 1, \ldots n), \tag{13.}\]
where the determinants of order \(m\) of the system \(c_{1\beta},\penalty300  c_{2\beta},\penalty300  \ldots c_{m\beta}\) have no divisor in common. By \Go{en-F16-s8}{§ 8}, VI, we can therefore determine \(n - m\) rows of \(n\) elements each, \(c_{m+1,\beta},\penalty300  \ldots c_{n\beta}\), so that the determinant of order \(n\) becomes \(|c_{\alpha\beta}| = 1\). The substitution
\[c_{\alpha 1}x_1 + c_{\alpha 2}x_2 + \cdots + c_{\alpha n}x_n = u_\alpha \qquad (\alpha = 1, 2, \ldots n)\tag{14.}\]
then carries the forms \(A_\alpha\) into
\[K_\alpha = k_{\alpha 1}u_1 + k_{\alpha 2}u_2 + \cdots + k_{\alpha,\alpha-1}u_{\alpha-1} + k_\alpha u_\alpha \qquad (\alpha = 1, 2, \ldots m).\tag{15.}\]
So a system of \(m\) independent linear forms can be reduced to another in which \(k_{\alpha\alpha}\) is positive and different from zero, and in which, if \(\beta > \alpha\), \(k_{\alpha\beta} = 0\), and if \(\beta < \alpha\), \(k_{\alpha\beta}\) is not negative and \(< k_{\alpha\alpha}\).

If the \(m\) forms \(K_\alpha\) are equivalent to the \(m\) forms
\[L_\alpha = l_{\alpha 1}v_1 + l_{\alpha 2}v_2 + \cdots + l_{\alpha,\alpha-1}v_{\alpha-1} + l_\alpha v_\alpha,\]
then the greatest common divisor of the determinants of order \(\lambda\) that can be formed from the elements of the first \(\lambda\) rows must be the same for both systems of forms; so \(k_1k_2 \ldots k_\lambda = l_1l_2 \ldots l_\lambda\), and hence \(k_\lambda = l_\lambda\). From the equation \(k_1u_1 = k_1v_1\) it therefore follows that \(u_1 = v_1\); hence from the equation
\[k_{21}u_1 + k_2u_2 = l_{21}u_1 + k_2v_2,\]
if we give the variable \(u_1\) the value 1, that \(k_{21} \equiv l_{21} \pmod{k_2}\), and so, if \(l_{21}\) too lies between 0 and \(l_2\), that \(k_{21} = l_{21}\), and therefore, by the equation above, that \(u_2 = v_2\). From the equation
\[k_{31}u_1 + k_{32}u_2 + k_3u_3 = l_{31}u_1 + l_{32}u_2 + k_3v_3\]
it follows in the same way, on setting \(u_1 = 1\), \(u_2 = 0\), that \(k_{31} = l_{31}\), and on setting \(u_1 = 0\), \(u_2 = 1\), that \(k_{32} = l_{32}\), and therefore \(u_3 = v_3\), and so on. So two \emph{reduced systems of forms} cannot be equivalent without agreeing in their coefficients. Consequently the moduli \(k_\alpha\) and the roots \(k_{\alpha\beta}\) of the congruences form a complete system of invariants of the forms \(A_\alpha\), \NFolio{F16}{202}and these invariants are independent insofar as they have only to satisfy certain inequalities, but can otherwise be assumed arbitrarily.

\Head{\SecMark{F16-s13}{§ 13. Equivalence of pencils of bilinear forms}§ 13. Equivalence of pencils of bilinear forms.}
The theorems that I have developed about systems \(A\) whose elements \(a_{\alpha\beta}\) are integers also hold for systems whose elements are polynomials in a parameter \(r\). Two bilinear forms \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) and \(B = \sum b_{\alpha\beta} x_\alpha y_\beta\) are called equivalent if they can be carried into each other by substitutions whose coefficients are polynomials in \(r\) and whose determinants are independent of \(r\) and different from zero. For two forms to be equivalent, it is necessary and sufficient that they have the same elementary divisors, and so also the same rank. If \(d_\lambda\) is the greatest common divisor of the determinants of order \(\lambda\) of \(A\), then not only the quotients \(\frac{d_\lambda}{d_{\lambda-1}} = e_\lambda\), but also the quotients \(\frac{e_\lambda}{e_{\lambda-1}} = f_\lambda\) are polynomials. If \(l\) is the rank and \(e_\lambda\) the \(\lambda\)th elementary divisor of \(A\), then this form can be transformed into \(F = e_1 x_1 y_1 + e_2 x_2 y_2 + \cdots + e_l x_l y_l\), which is called the reduced form of \(A\). If two alternating forms are equivalent, then they can be transformed into each other by cogredient substitutions. In an alternating form the \(2\lambda\)th elementary divisor is equal to the \((2\lambda-1)\)th, the rank is an even number, and the greatest common divisor of the determinants of order \(2\lambda\) is a square.

The coefficients of the substitutions that transform two equivalent forms into each other are found from the coefficients of the forms by rational operations. If, therefore, the coefficients of the individual powers of \(r\) in the polynomials \(a_{\alpha\beta}\) and \(b_{\alpha\beta}\) are algebraic numbers of a certain field, then \(A\) can be transformed into \(B\) by substitutions whose coefficients belong to the same field. The powers of the irreducible factors into which \(e_\lambda\) can be decomposed are called the simple elementary divisors of \(A\). Under all circumstances, that is, even if the coefficients of the individual powers of \(r\) \NFolio{F16}{203}in \(a_{\alpha\beta}\) are not algebraic numbers, one can call the powers of the distinct linear factors whose product is \(e_\lambda\) the simple elementary divisors of \(A\). The simple elementary divisors of a decomposable form are those of the individual parts taken together.

If the coefficients of the form \(A\) are polynomials of degree \(\alpha\), then \(\alpha\) will be called the degree of the form \(A\). A form of degree \(\alpha\) can be brought to the shape \(A = A_0 r^\alpha + A_1 r^{\alpha-1} + \cdots + A_\alpha\), where the bilinear forms \(A_\varkappa\) do not contain the parameter \(r\) and the coefficients of \(A_0\) do not all vanish. I now assume that the number \(m\) of the variables \(x_\alpha\) is equal to the number \(n\) of the variables \(y_\beta\). If then \(B = B_0 r^\beta + B_1 r^{\beta-1} + \cdots + B_\beta\) is a form of degree \(\beta\) and the determinant of order \(n\) of the form \(B_0\) does not vanish, then the (symbolic) product \(AB = A_0 B_0 r^{\alpha+\beta} + (A_0 B_1 + A_1 B_0) r^{\alpha+\beta-1} + \cdots\) is exactly of degree \(\alpha + \beta\). For since the determinant of \(B_0\) does not vanish, we cannot have \(A_0 B_0 = 0\) without having \(A_0 = 0\) (\emph{Fr.} \Go{en-F12-s2}{§ 2}, I). More generally, the degree of \(ABC\) is equal to the sum of the degrees of \(A\), \(B\) and \(C\) if in two of the factors, for example in \(A\) and \(C\), the determinants of the forms that are multiplied by the highest powers of \(r\) do not vanish. Further, the following theorem holds:

I. \emph{If the bilinear forms \(A\) and \(B\) are of degrees \(\alpha\) and \(\beta \leq \alpha\) in the parameter \(r\), and if the determinant of the form that is the coefficient of \(r^\beta\) in \(B\) is different from zero, then there is one and only one form \(Q\) of degree \(\alpha - \beta\) and one form \(C\) of degree lower than \(\beta\) that satisfy the equation}
\[A = QB + C \text{ \emph{or} } A = BQ + C.\]

If \(\gamma = \alpha - \beta\), then the form \(Q = Q_0 r^\gamma + Q_1 r^{\gamma-1} + \cdots + Q_\gamma\) is to be determined so that the degree of the form \(A - QB = C\) becomes smaller than \(\beta\). Therefore we must have
\[\begin{aligned} &A_0 = Q_0 B_0,\ A_1 = Q_1 B_0 + Q_0 B_1,\ A_2 = Q_2 B_0 + Q_1 B_1 + Q_0 B_2, \ldots \\ &A_\gamma = Q_\gamma B_0 + Q_{\gamma-1} B_1 + \cdots + Q_0 B_\gamma.\end{aligned}\]
Since the determinant of \(B_0\) does not vanish, these equations give in succession
\[Q_0 = A_0 B_0^{-1},\ Q_1 = (A_1 - Q_0 B_1) B_0^{-1} = A_1 B_0^{-1} - A_0 B_0^{-1} B_1 B_0^{-1}, \text{ and so on}.\]

\NFolio{F16}{204}In exactly the same way one finds the forms \(Q\) and \(C\) that satisfy the equation \(A = BQ + C\).

Now let \(A = A_0 r + A_1\) and \(B = B_0 r + B_1\) be two forms that are of the first degree in \(r\) and in which the determinants of \(A_0\) and \(B_0\) do not vanish. Then the rank of \(A\), like that of \(B\), is equal to \(n\). If, further, both forms have the same elementary divisors, then they are equivalent, and by rational operations two substitutions \(P_0\), \(Q_0\) can be determined so that
\[P_0 A Q_0 = B.\]
The coefficients of \(P_0\) and \(Q_0\) are polynomials in \(r\), but their determinants are independent of \(r\) and different from zero. Therefore the coefficients of the inverse substitutions
\[P_0^{-1} = R_0, \quad Q_0^{-1} = S_0\]
are also polynomials in \(r\), and the equations
\[P_0 A = B S_0, \quad A Q_0 = R_0 B\]
hold. Now determine the forms \(P,\penalty300  P_1,\penalty300  \ldots S,\penalty300  S_1\) so that
\[\begin{aligned} &P_0 = B P_1 + P, \quad Q_0 = Q_1 B + Q, \\ &R_0 = A R_1 + R, \quad S_0 = S_1 A + S,\end{aligned}\]
and so that the degree of \(R\), for example, is smaller than that of \(A\); that is, because \(A\) and \(B\) are of the first degree, so that \(P,\penalty300  Q,\penalty300  R,\penalty300  S\) do not contain the parameter \(r\). Then
\[\begin{gathered} P_0 A = B S_0 = B P_1 A + P A = B S_1 A + B S, \\ B (P_1 - S_1) A = B S - P A. \end{gathered}\]
Now if \(P_1 - S_1\) were not zero, the degree of the left side would be at least equal to 2, while the right side can only be of the first degree. Therefore we must have \(P_1 = S_1\) and\FA{q-F16-13-1}
\[BS = PA.\tag{1.}\]
The reciprocal form \(S_0\) of \(Q_0\) is defined by the equation
\[Q_0 S_0 = E = x_1 y_1 + x_2 y_2 + \cdots + x_n y_n.\]
Accordingly
\[E = Q_0 S_1 A + Q_0 S = Q_0 S_1 A + Q_1 B S + Q S,\]
\NFolio{F16}{205}or, by equation \Go{en-q-F16-13-1}{(1.)},
\[E - QS = Q_0 S_1 A + Q_1 P A = (Q_0 S_1 + Q_1 P) A.\]
Now if \(Q_0 S_1 + Q_1 P\) were not zero, the right side would be at least of the first degree, while the left is independent of \(r\). Hence\FA{q-F16-13-2}
\[QS = E. \tag{2.}\]
So \(S\) is the reciprocal form of \(Q\), and the determinants of both are different from zero, because their product is equal to one, the determinant of \(E\). From the equations \Go{en-q-F16-13-1}{(1.)} and \Go{en-q-F16-13-2}{(2.)} we get
\[PAQ = B, \tag{3.}\]
and because the determinant of \(B\) does not vanish, that of \(P\) cannot be zero either.

II. \emph{If two forms of nonvanishing determinant that contain a parameter in the first degree have the same elementary divisors, then they can be transformed into each other by substitutions whose coefficients are independent of the parameter\Rem{4}.}

This is the theorem of Mr. \emph{Weierstrass} on the equivalence of pencils of bilinear forms that was discussed in the introduction. If \(A\) and \(B\) are alternating forms, then we can transform them into each other by cogredient substitutions, and so, if we denote the conjugate form of any form \(C\) by \(C'\), we can assume \(Q_0 = P'_0\) (\emph{Fr.} p. 22). If we then interchange the variables \(x_\alpha\), \(y_\alpha\) with each other in the equation \(P_0 = B P_1 + P\), we get
\[P'_0 = P'_1 (-B) + P' = (-P'_1) B + P' = Q_0 = Q_1 B + Q\]
and therefore \(Q_1 = -P'_1\) and \(Q = P'\). So if two pencils of alternating forms whose determinants do not vanish have the same elementary divisors, then they can be transformed into each other by cogredient substitutions independent of \(r\).

The question remains whether there are forms of the first degree that have arbitrarily prescribed elementary divisors. The form
\[R = (r - a) (x_1 y_1 + \cdots + x_\varepsilon y_\varepsilon) - (x_1 y_2 + \cdots + x_{\varepsilon-1} y_\varepsilon)\]
has the determinant \((r - a)^\varepsilon\) of order \(\varepsilon\). Of its determinants of order \((\varepsilon-1)\), one is equal to 1, namely that of the form \(x_1 y_2 + \cdots + x_{\varepsilon-1} y_\varepsilon\). \NFolio{F16}{206}Therefore \(R\) has only the one elementary divisor \((r-a)^{\varepsilon}\). Likewise
\[R'=(r-a')(x_{\varepsilon+1}y_{\varepsilon+1}+\cdots+x_{\varepsilon+\varepsilon'}y_{\varepsilon+\varepsilon'})-(x_{\varepsilon+1}y_{\varepsilon+2}+\cdots+x_{\varepsilon+\varepsilon'-1}y_{\varepsilon+\varepsilon'})\]
has only the one elementary divisor \((r-a')^{\varepsilon'}\), and so on, where \(a\), \(a'\), \(\ldots\) need not all be distinct. Since the simple elementary divisors of the decomposable form \(R+R'+\cdots\) are those of its individual parts together, one can consequently construct a form with prescribed simple elementary divisors\Fn{The alternating form \((r-a)(x_1y_{2\varepsilon}-x_2y_{2\varepsilon-1}+\cdots-x_{2\varepsilon}y_1)-(x_1y_{2\varepsilon-2}-x_2y_{2\varepsilon-3}+\cdots-x_{2\varepsilon-2}y_1)\) has the determinant \((r-a)^{2\varepsilon}\) of order \(2\varepsilon\), and of its determinants of order \((2\varepsilon-2)\) one is equal to 1. By formula \Go{en-q-F16-7-4}{(4.)}, \Go{en-F16-s7}{§ 7}, the greatest common divisor of its determinants of order \((2\varepsilon-1)\) is therefore equal to \((r-a)^{\varepsilon}\). So one can also construct an alternating form of the first degree with prescribed pairs of elementary divisors.}.

If, more generally, \(\varphi(r)\), \(\varphi_1(r)\), \(\ldots\) are polynomials in \(r\) whose coefficients are algebraic numbers of a certain field, and which are irreducible in this field, then the question is whether there is a form of the first degree whose coefficients belong to the same field and which has the simple elementary divisors \((\varphi(r))^{\varepsilon}\), \((\varphi_1(r))^{\varepsilon'}\), \(\ldots\). If \(\varphi(r)=r^{\alpha}+a_1r^{\alpha-1}+\cdots+a_{\alpha}\), then
\[\varphi(r)=\begin{vmatrix} r+a_1 & -1 & 0 & 0 & \cdots & 0 \\ a_2 & r & -1 & 0 & \cdots & 0 \\ a_3 & 0 & r & -1 & \cdots & 0 \\ a_4 & 0 & 0 & r & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\alpha} & 0 & 0 & 0 & \cdots & r \end{vmatrix},\]
and so it is equal to the determinant of the form
\[r(x_1y_1+\cdots+x_{\alpha}y_{\alpha})+y_1(a_1x_1+\cdots+a_{\alpha}x_{\alpha})-(x_1y_2+\cdots+x_{\alpha-1}y_{\alpha}).\]

Hence the form in \(\alpha\varepsilon=\nu\) pairs of variables\Fn{The terms \(x_{\alpha}y_{\alpha+1}\), \(x_{2\alpha}y_{2\alpha+1}\), \(\ldots\), which deserve particular attention, have been given the coefficients \(-1\) only for the sake of symmetry. One could also give them any other coefficients different from zero.}
\[\begin{aligned} &S=r(x_1y_1+\cdots+x_{\alpha}y_{\alpha}+x_{\alpha+1}y_{\alpha+1}+\cdots+x_{\nu}y_{\nu})+y_1(a_1x_1+\cdots+a_{\alpha}x_{\alpha})\\ &+y_{\alpha+1}(a_1x_{\alpha+1}+\cdots+a_{\alpha}x_{2\alpha})+\cdots+y_{\nu-\alpha+1}(a_1x_{\nu-\alpha+1}+\cdots+a_{\alpha}x_{\nu})\\ &-(x_1y_2+\cdots+x_{\alpha-1}y_{\alpha}+x_{\alpha}y_{\alpha+1}+x_{\alpha+1}y_{\alpha+2}+\cdots+x_{\nu-1}y_{\nu})\end{aligned}\]
\NFolio{F16}{207}has the determinant \((\varphi(r))^{\varepsilon}\) of order \(\nu\). Since, further, one of its determinants of order \((\nu-1)\) is equal to 1, \(S\) has only the one elementary divisor \((\varphi(r))^{\varepsilon}\). Exactly as above, one can now construct a (decomposable) form \(S+S'+\cdots\) whose simple elementary divisors are arbitrarily given powers of irreducible functions.

The principles developed here remain applicable also in the case where the elements \(a_{\alpha\beta}\) of the system \(A\) are polynomials in \(r\) with integer coefficients, and two such functions are not regarded as distinct if their coefficients are congruent, each to each, with respect to the prime modulus \(p\). If the determinants of order \(\lambda\) have \(\pmod{p}\) the (primary) greatest common divisor \(d_{\lambda}\), then the polynomial \(e_{\lambda}\) determined by the congruence \(d_{\lambda-1}e_{\lambda}\equiv d_{\lambda}\pmod{p}\) is called the \(\lambda\)th elementary divisor of \(A\). The powers of the distinct primary prime functions whose products are the functions \(e_{\lambda}\) are called the simple elementary divisors of \(A\). Two bilinear forms are called equivalent if the one can be carried into a form congruent to the other by substitutions whose coefficients are polynomials in \(r\) with integer coefficients, and whose determinants are congruent \(\pmod{p}\) to nonvanishing numbers.

If the equivalent forms \(A=A_0r+A_1\) and \(B=B_0r+B_1\) are of the first degree in \(r\), if \(m=n\), and if the determinant of order \(n\) of \(A\) is not divisible by \(p\) for all values of \(r\), then \(A\) can be transformed into \(B\) by substitutions whose coefficients are independent of \(r\), and which therefore turn \(A_0\) into \(B_0\) and \(A_1\) into \(B_1\) at the same time. If \((\varphi(r))^{\varepsilon}\), \((\varphi_1(r))^{\varepsilon'}\), \(\ldots\) are the simple elementary divisors of \(A\), so that \(\varphi(r)\), \(\varphi_1(r)\), \(\ldots\) are prime functions \(\pmod{p}\), then \(A\) can be reduced to a normal form of the shape \(S+S'+\cdots\), where \(S\) has the meaning given above. If one makes use of the complex numbers introduced by \emph{Galois}, one can also call the powers of the distinct linear factors \((r-a)^{\varepsilon}\), \((r-a')^{\varepsilon'}\), \(\ldots\), into which the functions \(e_{\lambda}\) can be decomposed, the complex simple elementary divisors of \(A\), and transform the bilinear form \(A\), if the determinant of \(A_0\) is not divisible by \(p\), into
\[\sum((r-a)(x_1y_1+\cdots+x_{\varepsilon}y_{\varepsilon})-(x_1y_2+\cdots+x_{\varepsilon-1}y_{\varepsilon})).\]
\NFolio{F16}{208}With a slight modification (which makes it possible for the determinant of \(A_1\) to be divisible by \(p\)), this is the normal form to which Mr. \emph{Camille Jordan} (\emph{traité des substitutions,} pp. 114--126) reduced the form \(A_0r+A_1\).

Zurich, April 1878.

\UnitStart{F17}{1}{1879d. Groups of Commuting Elements}{1}
\Source{With Ludwig Stickelberger. \emph{Journal für die reine und angewandte Mathematik} 86 (1879), pp.~217–262}
\NFolio{F17}{217}\ChapTitle{On Groups of Commuting Elements}
\Center{(By Messrs. \emph{Frobenius} and \emph{Stickelberger} in Zurich.)}
\ShortRule
The theory of finite groups of commuting elements was founded by \emph{Euler} and \emph{Gauss} on the one side, and by \emph{Lagrange} and \emph{Abel} on the other: by the former in their number-theoretic investigations of power residues, by the latter in their algebraic works on the solution of equations. After these fundamental investigations, \emph{Gauss} and Mr. \emph{Schering} developed the theory further. \emph{Gauss} (\emph{Démonstration de quelques théorèmes concernant les périodes des classes des formes binaires du second degré \textup{[Proof of Some Theorems on the Periods of the Classes of Binary Forms of the Second Degree]}, Werke}, vol. II, p. 266) teaches the decomposition of a group into primary groups whose orders are relatively prime (\Go{en-F17-s4}{§ 4}), Mr. \emph{Schering} (\emph{Die Fundamentalklassen der zusammensetzbaren arithmetischen Formen \textup{[The Fundamental Classes of Composable Arithmetic Forms]}, Göttinger Abhandlungen, vol.} 14) its decomposition into elementary groups, each of whose orders is divisible by the next (\Go{en-F17-s6}{§ 6}). The former decomposition is completely determined, but the latter can be carried out in various ways. This remark was the starting point of our investigation, for it led us to the question whether there were certain properties common to all these decompositions. We recognized first that the orders of the elementary groups into which Mr. \emph{Schering} decomposes the whole group are constant numbers, independent of the choice of the partial groups. When we then combined \emph{Gauss}'s decomposition with \emph{Schering}'s and so penetrated to the indecomposable constituents of the group, we succeeded further, with the help of a sharper version of the concept of primitive roots (\Go{en-F17-s3}{§ 3}), in establishing how far the irreducible factors of a group are independent of one another and how far they are dependent.

\NFolio{F17}{218}The main difficulty in this investigation lay, much as in the theory of complex integers, in recasting the concepts that elementary number theory offers. While there, for example, one calls a number a prime number if it is divisible only by 1 and itself, here we had to call a group irreducible if it cannot be decomposed into two factors without one of them being equal to the whole group (\Go{en-F17-s8}{§ 8}). While there one understands by a primitive root of the congruence \(x^n \equiv 1\) a number of which no lower power than the \(n\)th is congruent to 1, here we were led to call a root of that congruence primitive only if no lower power of it than the \(n\)th is an \(n\)th power residue.

After settling the problem developed in \Go{en-F17-s1}{§ 1} in \Go{en-F17-s2}{§§ 2}--\Go{en-F17-s9}{9}, without using more of number theory than its first elements, we reduce in \Go{en-F17-s10}{§ 10} the whole theory of groups to the theory of linear forms with integer coefficients (\emph{modules} in the sense of Mr. \emph{Dedekind}). To be able to present the abstract development as conveniently and intelligibly as possible, we attach it to the investigation of the classes of numbers that are incongruent with respect to a given modulus and relatively prime to it, without making use of the special properties of these elements. The theory of these classes of numbers we have then treated briefly in \Go{en-F17-s11}{§§ 11} and \Go{en-F17-s12}{12} as an application of the general investigation.

\Head{\SecMark{F17-s1}{§ 1. Definitions}§ 1. Definitions.}
The elements of our investigation are the \(\varphi(M)\) classes of (real) integers that are incongruent with respect to a modulus \(M\) and relatively prime to it. Two elements are called \emph{equal}, \(A = B\), if they are represented by numbers that are congruent \(\pmod{M}\). A number of these elements form a (finite)\Fn{There are also groups of infinitely many elements; for example, the units of an algebraic field, if they are not all roots of 1, form an infinite group of finite rank.} group if the product of any two of them is again contained among them. For \NFolio{F17}{219}example, the totality of the \(\varphi(M)\) numbers forms a finite group\Fn{There are also systems of infinitely many elements from which finite groups can be formed, for example the roots of unity of all degrees.}. The element \(E\) (this is how we denote in what follows the class of numbers whose representative is 1) is called the \emph{principal element}. By itself it forms a group, which we will denote by \(\mathfrak{E}\) and call the \emph{principal group}. The number of distinct elements of which a group consists is called the \emph{order} of the group. A group is called \emph{primary} if its order is a power of a prime number.

If \(A\) is an element of a group, then all powers of \(A\) belong to the group too. Since every group contains only a finite number of elements, these powers cannot all be distinct from one another. If \(A^s = A^{s+t}\), then \(A^t = E\). The exponent of the lowest power of \(A\) that is equal to \(E\) is called the exponent to which \(A\) \emph{belongs.} If it is equal to \(e\), and if we set \(A^{-1} = A^{e-1}\), then \(AA^{-1} = E (= A^0)\). If, further, \(A^t = E\), then \(t\) must be divisible by \(e\). For if \(t = ef + g\) and \(0 \leq g < e\), then \(E = (A^e)^f A^g = A^g\) and consequently \(g = 0\). So for \(A^r = A^s\) to hold, it is necessary and sufficient that \(r \equiv s \pmod{e}\). Consequently the number \(e\) is the order of the group formed by the powers of \(A\), and it is therefore also called the \emph{order of the element \(A\)}. (\emph{Cauchy, Mémoire sur les arrangements etc. \textup{[Memoir on Arrangements]} p.} 157\emph{, Exerc. d'analyse et de phys. math. tom. III.})

If \(A,\penalty300  B,\penalty300  C,\penalty300  \ldots\) are several elements of a group, then all elements of the form \(A^x B^y C^z \ldots\) belong to the group too. Several elements of a group form a \emph{basis} of it if all elements of the group can be composed from them by raising to powers and multiplying. If a group has a basis of \(r\) elements and no basis of fewer than \(r\) elements, then \(r\) is called the \emph{rank} of the group. A group is called \emph{elementary} if it is of the first rank, that is, if all its elements can be represented as powers of one of them. Such an element is called a \emph{primitive element} of the group.

Two groups are called equal, \(\mathfrak{A} = \mathfrak{B}\), if they contain the same \NFolio{F17}{220}elements. --- If we multiply every element of a group \(\mathfrak{A}\) by every element of another group \(\mathfrak{B}\), then the products, so far as they are distinct, again form a group, which is called the \emph{product} of the groups \(\mathfrak{A}\) and \(\mathfrak{B}\) and is denoted by \(\mathfrak{A}\mathfrak{B} (= \mathfrak{B}\mathfrak{A})\). If we multiply every element of \(\mathfrak{A}\mathfrak{B}\) by every element of the group \(\mathfrak{C}\), the products form a group \((\mathfrak{A}\mathfrak{B})\mathfrak{C} = \mathfrak{A}(\mathfrak{B}\mathfrak{C}) = \mathfrak{A}\mathfrak{B}\mathfrak{C}\). \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C}\) are called the \emph{factors} of the product \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\). Obviously \(\mathfrak{A}\mathfrak{A} = \mathfrak{A}\).

If all elements of the group \(\mathfrak{B}\) also belong to the group \(\mathfrak{A}\), then \(\mathfrak{A}\) is called \emph{divisible} by \(\mathfrak{B}\), or \(\mathfrak{B}\) is said to be \emph{contained} in \(\mathfrak{A}\), or \(\mathfrak{B}\) is called a \emph{divisor} of \(\mathfrak{A}\). Every group is divisible by the principal group \(\mathfrak{E}\). Since the group \(\mathfrak{A}\mathfrak{B} = \mathfrak{C}\) contains the product of every element of \(\mathfrak{A}\) with the principal element \(E\) of \(\mathfrak{B}\), \(\mathfrak{C}\) is divisible by \(\mathfrak{A}\). Conversely, if \(\mathfrak{C}\) is divisible by \(\mathfrak{A}\), then one can determine a group \(\mathfrak{B}\), and as a rule in various ways, that satisfies the equation \(\mathfrak{A}\mathfrak{B} = \mathfrak{C}\). For obviously \(\mathfrak{B} = \mathfrak{C}\) fulfills this condition, because \(\mathfrak{A}\mathfrak{C} = \mathfrak{C}\) if \(\mathfrak{A}\) divides \(\mathfrak{C}\).

All elements that two or more groups have in common form a group, which is called the \emph{greatest common divisor} of those groups. Two groups whose greatest common divisor is the principal group are called \emph{relatively prime.} If \(A\) is an element of \(\mathfrak{A}\), and \(B\) an element of \(\mathfrak{B}\), and if \(\mathfrak{A}\) and \(\mathfrak{B}\) are relatively prime, then the equation \(AB = E\) can hold only if \(A = B = E\), since \(A = B^{-1}\) belongs both to the group \(\mathfrak{A}\) and to the group \(\mathfrak{B}\). Several groups are called relatively prime\Fn{If a group is relatively prime to two others, it need not be relatively prime to their product. If, for example, the modulus is \(M = 8\), and the group \(\mathfrak{A}\) consists of the elements 1, 3, \(\mathfrak{B}\) of 1, 5, \(\mathfrak{C}\) of 1, 7, then any two of these groups are relatively prime, while each divides the product of the other two.} if the product of an element of the first, one of the second, one of the third, and so on, cannot be equal to the principal element unless each factor by itself is equal to it. If \(\mathfrak{A}\) and \(\mathfrak{B}\mathfrak{C}\mathfrak{D}\), \(\mathfrak{B}\) and \(\mathfrak{C}\mathfrak{D}\), \(\mathfrak{C}\) and \(\mathfrak{D}\) are relatively prime, then \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \mathfrak{D}\) are relatively prime too. Several elements \(A,\penalty300  B,\penalty300  C,\penalty300  \ldots\) are called \emph{independent} if the elementary groups whose bases they form are relatively prime, that is, if the equation \(A^x B^y C^z \ldots = E\) can hold only when \(A^x = B^y = C^z = \cdots = E\).

\NFolio{F17}{221}A group \(\mathfrak{H}\) is called \emph{decomposable} into the factors \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) if \(\mathfrak{H} = \mathfrak{A}\mathfrak{B}\mathfrak{C}\ldots\) and \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) are relatively prime. If a group cannot be decomposed into two (relatively prime) factors, it is called \emph{indecomposable} or \emph{irreducible.} By a finite number of trials one can either find a decomposition of a given group or convince oneself that it is irreducible: First find all divisors of the group, by forming all possible combinations of its elements and discarding all those that do not form a group. Multiply together any two of these divisors that have no element in common except \(E\), and see whether one of these products is equal to the whole group. If this yields a decomposition of the given group into two factors, each of them can be examined for decomposability in the same way. If \(\mathfrak{H}\) is decomposable into \(\mathfrak{A}\mathfrak{B}\), and neither of the two factors is equal to \(\mathfrak{H}\), then \(\mathfrak{A}\) as well as \(\mathfrak{B}\) must contain fewer elements than \(\mathfrak{H}\). Hence, by the path indicated, one must arrive after a finite number of operations at a decomposition of the given group into nothing but irreducible factors.

I. \emph{A group that is not irreducible can be decomposed into nothing but irreducible factors.}

Such a decomposition is as a rule possible in many different ways. But however one may carry it out, one still always gets the same number of irreducible factors, and in two different decompositions these can be assigned to one another in such a way that the corresponding factors are of equal order. The proof of this assertion (\Go{en-F17-s8}{§ 8}), together with the exact characterization of the irreducible factors of a decomposable group (\Go{en-F17-s9}{§ 9}), is the main subject of the following investigation.

The definitions above and everything developed below also remain correct if the concept of equality of two elements is taken somewhat more broadly than has been done so far (cf. \emph{Kronecker}, \emph{Auseinandersetzung einiger Eigenschaften der Klassenanzahl idealer complexer Zahlen \textup{[Exposition of Some Properties of the Class Number of Ideal Complex Numbers]}, Berliner Monatsberichte} 1870, p. 881). For if \(\mathfrak{M}\) is a particular group, we will call two elements equal to each other with respect to the group \(\mathfrak{M}\), \NFolio{F17}{222}\(A = B\), if \(AB^{-1}\) is contained in \(\mathfrak{M}\). All elements of \(\mathfrak{M}\) itself are then equal to \(E\). That is why \(\mathfrak{M}\) is called the principal group: with this meaning of the concept of equality it plays the same role as the group \(\mathfrak{E}\) does with the narrower meaning. If the elements \(A\) and \(B\) of the group \(\mathfrak{H}\) are equal to each other with respect to \(\mathfrak{M}\), then \(AB^{-1}\) is contained both in \(\mathfrak{H}\) and in \(\mathfrak{M}\), and so also in the greatest common divisor of \(\mathfrak{H}\) and \(\mathfrak{M}\). When we consider the relative equality of the elements of a group \(\mathfrak{H}\) with respect to a group \(\mathfrak{M}\), we can therefore restrict ourselves to the case where \(\mathfrak{M}\) is a divisor of \(\mathfrak{H}\). Thus the elements of a group \(\mathfrak{H}\) can be divided, with respect to any divisor \(\mathfrak{M}\) of \(\mathfrak{H}\), into \emph{genera}, by counting two elements in the same genus or not, according as they are equal or different with respect to \(\mathfrak{M}\). Among these genera only a single one forms a group, namely that of the elements of \(\mathfrak{M}\), which is called the \emph{principal genus}.

If the equations \(A = B\) and \(C = D\) hold with respect to \(\mathfrak{M}\), then also \(AC = BD\), and conversely from the equations \(AC = BD\) and \(A = B\) it follows that \(C = D\). Therefore, if \(A = B\), then also \(A^n = B^n\). The exponent of the lowest power of \(A\) that is an element of \(\mathfrak{M}\) is called the exponent to which \(A\) belongs with respect to \(\mathfrak{M}\). If \(A = B\) with respect to \(\mathfrak{M}\), then \(A\) and \(B\) belong to the same exponent with respect to \(\mathfrak{M}\). If \(A\) belongs to the exponent \(e\) with respect to \(\mathfrak{M}\), then the exponent of every power of \(A\) that is contained in \(\mathfrak{M}\) is a multiple of \(e\). If an element \(H\) belongs to the exponent \(a\) with respect to the group \(\mathfrak{A}\) and to \(b\) with respect to \(\mathfrak{B}\), and if \(\mathfrak{A}\) is divisible by \(\mathfrak{B}\), then \(b\) is divisible by \(a\). For \(H^b\) is an element of \(\mathfrak{B}\), hence also of \(\mathfrak{A}\), and consequently \(a\) divides \(b\). Therefore, if \(H\) belongs to the exponent \(a\) with respect to \(\mathfrak{A}\), then \(a\) divides the order of \(H\).

For convenience of presentation we will give the proofs in what follows only for the narrower meaning of the concept of equality, but will carry the most important theorems over to its broader meaning as well.

\NFolio{F17}{223}\Head{\SecMark{F17-s2}{§ 2. The order of a group}§ 2. The order of a group.}
Let \(a\), \(b\), \(c \ldots\) be the orders of the groups \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C} \ldots\), and let \(h\) be the order of their product \(\mathfrak{H} = \mathfrak{A}\mathfrak{B}\mathfrak{C}\ldots\). If we multiply each of the \(a\) elements of \(\mathfrak{A}\) by each of the \(b\) elements of \(\mathfrak{B}\), and the products by each of the \(c\) elements of \(\mathfrak{C}\), and so on, we get \(abc\ldots\) elements. If an element is found several times among these products, then every other one also occurs among them equally often. For if \(A\), \(A_1\), \(A_2\) \([B,\penalty300  B_1,\penalty300  B_2;\ C,\penalty300  C_1,\penalty300  C_2; \ldots]\) are elements of \(\mathfrak{A}\) \([\mathfrak{B}, \mathfrak{C} \ldots]\) between which the equations
\[A_1^{-1}A_2 = A,\ B_1^{-1}B_2 = B, \ldots \text{ or } A_2 = A_1A,\ B_2 = B_1B, \ldots\]
hold, then the equation \(ABC\ldots = E\) follows from the equation \(A_1B_1C_1\ldots = A_2B_2C_2\ldots\), and conversely the former equation from the latter. So if \(g\) of those products are equal to \(E\), then every element of \(\mathfrak{H}\) also occurs \(g\) times among them. Hence the number of products that are really distinct is \(h = \frac{abc\ldots}{g}\), or
\[abc\ldots = gh.\]

I. \emph{The order of the product of several groups divides the product of the orders of the individual factors.}

If the groups \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C} \ldots\) are relatively prime, then the equation \(ABC\ldots = E\) can hold only if \(A = B = C\ldots = E\), and hence \(g = 1\). If the groups are not relatively prime, then \(g > 1\). From this it follows (cf. \emph{Cauchy}, loc. cit. p. 229):

I\textsuperscript{a}. \emph{If a group is decomposable into several factors, its order is equal to the product of the orders of the individual factors; and if the order of a product is equal to the product of the orders of the factors, then the factors are relatively prime.}

If \(\mathfrak{A}\) \([\mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \ldots]\) is the group of the powers of \(A\) \([B,\penalty300  C,\penalty300  \ldots]\), and if \(A^a = E\) \([B^b = E, C^c = E \ldots]\), then the order of \(\mathfrak{A}\) is equal to the order of \(A\), and so is a divisor of \(a\). From this it follows:

I\textsuperscript{b}. \emph{If the elements \(A\), \(B\), \(C \ldots\) of the basis of a group satisfy the} \NFolio{F17}{224}\emph{equations \(A^a = E\), \(B^b = E\), \(C^c = E \ldots\), then the order \(h\) of the group is a divisor of \(abc \ldots\).}

So if \(p\) is a prime number that divides the order \(h\) of the group, then one of the numbers \(a,\penalty300  b,\penalty300  c \ldots\) must be divisible by \(p\). If, in particular, \(a,\penalty300  b,\penalty300  c \ldots\) are the exponents to which \(A,\penalty300  B,\penalty300  C \ldots\) belong, and if \(a\) is divisible by \(p\), then \(A^{\frac{a}{p}}\) belongs to the exponent \(p\). This gives the theorem (\emph{Cauchy}, loc. cit. p. 250):

I\textsuperscript{c}. \emph{In a group whose order is divisible by the prime number \(p\), there are elements that belong to the exponent \(p\).}

From Theorem I\textsuperscript{b} we also get the following corollaries:

I\textsuperscript{d}. \emph{The order of a group of rank \(r\) whose elements all satisfy the equation \(X^k = E\) is a divisor of \(k^r\).}

I\textsuperscript{e}. \emph{The order of a group whose elements all satisfy the equation \(X^k = E\) is not divisible by any prime number that does not divide \(k\).}

The smallest number \(k\) with the property that all elements of a group satisfy the equation \(X^k = E\) is called the \emph{first invariant} of this group.

I\textsuperscript{f}. \emph{The order of a group is not divisible by any prime number that does not divide the first invariant of the group.}

If \(A_1,\penalty300  A_2,\penalty300  \ldots A_a\) are the elements of the group \(\mathfrak{A}\), if the group \(\mathfrak{C}\) is divisible by \(\mathfrak{A}\), and if \(B_1, B_2 \ldots B_b\) are all the elements of the group \(\mathfrak{C}\) that are different with respect to \(\mathfrak{A}\), then the products \(A_\alpha B_\beta\) (\(\alpha = 1, 2 \ldots a\); \(\beta = 1, 2 \ldots b\)) are all (absolutely) distinct from one another and form all the elements of \(\mathfrak{C}\). For if we had \(A_\alpha B_\beta = A_\gamma B_\delta\), then we would have \(B_\beta B_\delta^{-1} = A_\alpha^{-1} A_\gamma = A_\varepsilon\), and so \(B_\beta\) and \(B_\delta\) would be equal to each other with respect to the group \(\mathfrak{A}\). If, further, an element \(B\) of the group \(\mathfrak{C}\) were equal to none of the products \(A_\alpha B_\beta\), then \(B\) would be equal to none of the elements \(B_\beta\) with respect to \(\mathfrak{A}\); so \(B_1, B_2 \ldots B_b\) would not be all the elements of \(\mathfrak{C}\) that are different with respect to \(\mathfrak{A}\). Hence the order of \(\mathfrak{C}\) is equal to \(ab\). This gives the theorem of \emph{Lagrange} (\emph{Réflexions sur la résolution algébrique des équations \textup{[Reflections on the Algebraic Solution of Equations]}, No. 99. Oeuvres publiées par Serret, t. III.}):

\NFolio{F17}{225}II. \emph{The order of a group is divisible by the order of each of its divisors.}

II\textsuperscript{a}. \emph{Every divisor of a primary group is again a primary group.}

If the element \(A\) of the group \(\mathfrak{H}\) belongs to the exponent \(e\), then the group of the powers of \(A\) is a divisor of \(\mathfrak{H}\) whose order is equal to \(e\).

II\textsuperscript{b}. \emph{The order of a group is divisible by the order of each of its elements.}

In what follows, several numbers are called relatively prime only if no two of them have a common divisor. If the orders \(a,\penalty300  b,\penalty300  c \ldots\) of the groups \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C} \ldots\) are relatively prime numbers, then the order \(h\) of their product is divisible by each of the numbers \(a,\penalty300  b,\penalty300  c \ldots\), and so also by their product, and hence \(h = abc \ldots\), since \(h\) cannot be greater than the product. By Theorem I\textsuperscript{a}, therefore, the groups \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C} \ldots\) are relatively prime.

III. \emph{If the orders of several groups are relatively prime, then the groups are relatively prime.}

For two groups the theorem also follows from the fact that the order of a common divisor of two groups must be a common divisor of the orders of the two groups.

\Head{\SecMark{F17-s3}{§ 3. Powers and primitive roots}§ 3. Powers and primitive roots.}
1. All elements of a group \(\mathfrak{H}\) that satisfy the equation \(X^k = E\) form a group \(\mathfrak{K}\), which is a divisor of \(\mathfrak{H}\) and whose order we denote by \(|k, \mathfrak{H}|\). From Theorem I\textsuperscript{e}, \Go{en-F17-s2}{§ 2} it follows:

I. \emph{The number \(|k, \mathfrak{H}|\) is not divisible by any prime number that does not divide \(k\).}

Hence \(|p^\pi, \mathfrak{H}|\) is a power of the prime number \(p\), as \emph{Gauss} (Werke, vol. II, p. 266) proved by an entirely different route. --- If \(a\) is divisible by \(b\), then all roots of the equation \(X^b = E\) also satisfy the equation \(X^a = E\). Therefore the group \(\mathfrak{A}\) of the roots \NFolio{F17}{226}of the equation \(X^a = E\) is divisible by the group \(\mathfrak{B}\) of the roots of the equation \(X^b = E\). Hence it follows from Theorem II, \Go{en-F17-s2}{§ 2}:

II. \emph{If \(a\) is divisible by \(b\), then \(|a, \mathfrak{H}|\) is also divisible by \(|b, \mathfrak{H}|\).}

If \(\mathfrak{H}\) is decomposable into \(\mathfrak{A}\mathfrak{B}\mathfrak{C} \ldots\), then every element \(H\) of \(\mathfrak{H}\) is the product of an element \(A\) of \(\mathfrak{A}\), an element \(B\) of \(\mathfrak{B}\), and so on, \(H = ABC \cdots\). Now if \(E = H^k = A^k B^k C^k \ldots\), then we must have \(E = A^k = B^k = C^k = \cdots\), because the groups \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C} \ldots\) are assumed to be relatively prime.

III. \emph{If the group \(\mathfrak{H}\) is decomposable into the factors \(\mathfrak{A}\mathfrak{B}\mathfrak{C} \ldots\), then a root of the equation \(X^k = E\) in the group \(\mathfrak{H}\) can always, and in only one way, be represented as the product of a root of this equation in the group \(\mathfrak{A}\), a root of it in the group \(\mathfrak{B}\), etc., and we have}
\[|k, \mathfrak{H}| = |k, \mathfrak{A}| \; |k, \mathfrak{B}| \; |k, \mathfrak{C}| \cdots.\]

Let \(k\) be equal to the product of the relatively prime numbers \(abc \ldots\), and let \(\mathfrak{A}\) \([\mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \ldots]\) be the group of those elements of \(\mathfrak{H}\) that satisfy the equation \(X^a = E\) \([X^b = E,\penalty300 \; X^c = E,\penalty300  \ldots]\); then \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \ldots\) are relatively prime. For if \(ABC \ldots = E\), where \(A\) \([B,\penalty300  C,\penalty300  \ldots]\) is an element of \(\mathfrak{A}\) \([\mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \ldots]\), then \(E = (ABC \ldots)^{\frac{k}{a}} = A^{\frac{k}{a}}\) and hence also \((A^a)^x (A^{\frac{k}{a}})^y = E\); so if we determine \(x\) and \(y\) in such a way that \(ax + \frac{k}{a} y = 1\), we have \(A = E\), and likewise \(B = C = \cdots = E\). (This result can also be derived from Theorem I in conjunction with Theorem III, \Go{en-F17-s2}{§ 2}.) The product \(ABC \ldots = H\) satisfies the equation \(X^k = E\). Conversely, if \(H\) is any element of \(\mathfrak{H}\) that satisfies this equation, if, decomposed into partial fractions, \(\frac{1}{k} = \frac{x}{a} + \frac{y}{b} + \frac{z}{c} + \cdots\), and if we set \(H^{\frac{kx}{a}} = A\), \(H^{\frac{ky}{b}} = B, \ldots\), then \(A^a = E\), \(B^b = E, \ldots\) and \(ABC \ldots = H\). Therefore the group \(\mathfrak{K}\) formed by the elements of the group \(\mathfrak{H}\) that satisfy the equation \(X^k = E\) is decomposable into the groups \(\mathfrak{A}\mathfrak{B}\mathfrak{C} \ldots\).

IV. \emph{If the number \(k\) is equal to the product of the relatively prime numbers \(abc \ldots\), then a root of the equation \(X^k = E\) in the group \(\mathfrak{H}\) can always, \NFolio{F17}{227}and in only} \emph{one way, be represented as the product of a root of the equation \(X^a = E\), a root of the equation \(X^b = E\), etc., and we have}
\[|k, \mathfrak{H}| = |a, \mathfrak{H}| \; |b, \mathfrak{H}| \; |c, \mathfrak{H}| \cdots.\]

2. An element \(A\) of \(\mathfrak{H}\) is called a \(k\)th power in the group \(\mathfrak{H}\) if there is an element \(U\) in \(\mathfrak{H}\) that satisfies the equation \(U^k = A\). All \(k\)th powers in \(\mathfrak{H}\) form a group \(\mathfrak{K}\), which is a divisor of \(\mathfrak{H}\) and whose order we denote by \((k, \mathfrak{H})\). If \(U^k = A\) and \(V^k = A\), and if \(U^{-1}V = W\), so that \(V = UW\), then \(W^k = E\). So if \(W_1\), \(W_2\), \(\ldots\) \(W_i\) are all the elements of \(\mathfrak{H}\) that satisfy the equation \(X^k = E\), and if \(U\) is a root of the equation \(U^k = A\), then \(UW_1\), \(UW_2\), \(\ldots\) \(UW_i\) are all the distinct roots of this equation. If we raise all \(h\) elements of the group \(\mathfrak{H}\) to the \(k\)th power, these \(k\)th powers are accordingly equal to one another in sets of \(i\), and hence there are \(\frac{h}{i}\) distinct \(k\)th powers in the group \(\mathfrak{H}\)\Fn{If the elements of \(\mathfrak{H}\) are classes of equivalent binary quadratic forms of the same determinant, \emph{Gauss} calls the group of the second powers (that is, of the classes that arise by duplication) the principal genus, and counts two elements in the same genus or not, according as they are equal or different with respect to the principal genus (cf. \Go{en-F17-s1}{§ 1}). By the proof of Theorem II, \Go{en-F17-s2}{§ 2}, every genus contains equally many classes, and therefore the number of genera is equal to the quotient of the number \(h\) of all classes by the number \((2, \mathfrak{H})\) of classes in the principal genus. The elements of \(\mathfrak{H}\) that satisfy the equation \(X^2 = E\) are called the ambiguous classes. By Theorem V above, consequently, the number of genera is equal to the number of ambiguous classes (cf. \emph{Disqu. arithm.} 258, 261, 287).}.

V. \emph{The product of the number of \(k\)th powers in a group and the number of elements whose \(k\)th powers are equal to the principal element is equal to the order of the group:}
\[|k, \mathfrak{H}| \; (k, \mathfrak{H}) = h.\]

If \(\mathfrak{H}\) is decomposable into \(\mathfrak{A}\mathfrak{B}\), then every element \(W\) \([C]\) of \(\mathfrak{H}\) can be represented, and in only one way, as the product of an element \(U\) \([A]\) of \(\mathfrak{A}\) and an element \(V\) \([B]\) of \(\mathfrak{B}\). Now if \(C = W^k\), then \(AB = U^k V^k\), and consequently the element \(U^{-k}A = V^k B^{-1}\) belongs both to the group \(\mathfrak{A}\) and to the group \(\mathfrak{B}\); since these are relatively prime, it is therefore equal to \(E\), and hence \(A = U^k\) and \(B = V^k\).

\NFolio{F17}{228}VI. \emph{Every \(k\)th power in the product of several relatively prime groups is a product of nothing but \(k\)th powers in the individual factors.}

VI\textsuperscript{a}. \emph{If two groups are relatively prime, then an element of the first that is a \(k\)th power in the product of the two groups is also a \(k\)th power in the first group.}

3. An element of the group \(\mathfrak{H}\) that satisfies the equation \(X^k = E\) is called a \emph{primitive root} of this equation \emph{in the group \(\mathfrak{H}\)} if it belongs to the exponent \(k\) with respect to the group that consists of the \(k\)th powers in \(\mathfrak{H}\). Accordingly, no power of such an element lower than the \(k\)th (which is equal to \(E\)) may be equal to a \(k\)th power in \(\mathfrak{H}\), and the equation \(A^x = U^k\) may be satisfied by an element \(U\) of \(\mathfrak{H}\) only if \(x\) is divisible by \(k\).

VII. \emph{If \(\mathfrak{A}\) and \(\mathfrak{B}\) are relatively prime, then an element of \(\mathfrak{A}\) that is a primitive root of the equation \(X^k = E\) in the group \(\mathfrak{A}\) is also a primitive root of this equation in the group \(\mathfrak{A}\mathfrak{B}\).}

For if \(A^t = W^k\), where \(A\) belongs to the group \(\mathfrak{A}\) and \(W\) to the group \(\mathfrak{A}\mathfrak{B}\), then by Theorem VI\textsuperscript{a} we also have \(A^t = U^k\), where \(U\) is an element of \(\mathfrak{A}\), and hence, if \(A\) is a primitive root of the equation \(X^k = E\) in the group \(\mathfrak{A}\), \(t\) is divisible by \(k\).

VIII. \emph{If \(k\) is the product of the relatively prime numbers \(abc\ldots\), then we get every primitive root of the equation \(X^k = E\) in the group \(\mathfrak{H}\) by multiplying every primitive root of the equation \(X^a = E\) by every one of the equation \(X^b = E\), the products by every one of the equation \(X^c = E\), etc.}

For let \(A\), \(B\), \(C\), \(\ldots\) be primitive roots of the equations \(X^a = E\), \(X^b = E\), \(X^c = E\), \(\ldots\) in the group \(\mathfrak{H}\), and let \(H = ABC\ldots\). If then \(H^t = U^k\), where \(U\) is an element of \(\mathfrak{H}\), we have \(H^{\frac{tk}{a}} = (ABC\ldots)^{\frac{tk}{a}} = A^{\frac{tk}{a}} = \left(U^{\frac{k^2}{a^2}}\right)^a\). Consequently \(t\frac{k}{a}\) is divisible by \(a\), and so \(t\) is divisible by \(a\). Likewise \(t\) is divisible by \(b\), \(c\), \(\ldots\), and so also by \(abc\ldots = k\), and hence \(H\) is a primitive root of the equation \(X^k = E\). Further, every root \(H\) of the equation \(X^k = E\) can be represented, and in only one way, as a product \(ABC\ldots\) of one root each of the equations \(X^a = E\), \(X^b = E\), \(X^c = E\), \(\ldots\). \NFolio{F17}{229}Now if \(H\) is a primitive root of the equation \(X^k = E\), then \(A\) is also a primitive root of the equation \(X^a = E\). For if \(A^x = U^a\), then \(H^{\frac{xk}{a}} = (ABC\ldots)^{\frac{xk}{a}} = A^{\frac{xk}{a}} = U^k\). Consequently \(\frac{xk}{a}\) is divisible by \(k\), and so \(x\) is divisible by \(a\).

Several primitive roots \(A\), \(B\), \(C\), \(\ldots\) of the equation \(X^k = E\) in the group \(\mathfrak{H}\) are called \emph{independent} of one another if the group of the powers of \(A\), that of the powers of \(B\), and so on, and the group of the \(k\)th powers in \(\mathfrak{H}\) are relatively prime. Accordingly, the equation \(A^x B^y C^z \ldots = U^k\) can be satisfied by an element \(U\) of the group \(\mathfrak{H}\) only if \(x\), \(y\), \(z\), \(\ldots\) are all divisible by \(k\), that is, only if the factors of the left side are individually equal to \(E\). The method by which we have just proved Theorem VIII leads, when applied to systems of independent primitive roots, to this result: If \(A_1\), \(A_2\), \(\ldots\) \(A_\varkappa\) [\(B_1\), \(B_2\), \(\ldots\) \(B_\varkappa\); \(C_1\), \(C_2\), \(\ldots\) \(C_\varkappa\); \(\ldots\)] are \(\varkappa\) independent primitive roots of the equation \(X^a = E\) [\(X^b = E\), \(X^c = E\), \(\ldots\)], and if \(a\), \(b\), \(c\), \(\ldots\) are relatively prime numbers, then \(A_1 B_1 C_1 \ldots = H_1\), \(A_2 B_2 C_2 \ldots = H_2\), \(\ldots\), \(A_\varkappa B_\varkappa C_\varkappa \ldots = H_\varkappa\) are \(\varkappa\) independent primitive roots of the equation \(X^{abc\cdots} = E\); conversely, if \(H_1\), \(H_2\), \(\ldots\) \(H_\varkappa\) are any \(\varkappa\) such roots, and if \(H_\varrho = A_\varrho B_\varrho C_\varrho \ldots\), then \(A_1\), \(A_2\), \(\ldots\) \(A_\varkappa\) are \(\varkappa\) independent primitive roots of the equation \(X^a = E\).

A system of independent primitive roots of the equation \(X^k = E\) in the group \(\mathfrak{H}\) is called \emph{complete} if there is no primitive root of this equation in \(\mathfrak{H}\) that is independent of them. If we choose for \(A\) an arbitrary primitive root of the equation \(X^k = E\), for \(B\) an arbitrary one independent of \(A\), for \(C\) an arbitrary one independent of \(A\) and \(B\), and so on, we get in the most general way a complete system of independent primitive roots of the equation \(X^k = E\) in the group \(\mathfrak{H}\). Whether every such system consists of equally many elements or not is left undecided for the time being (cf. \Go{en-F17-s9}{§ 9}, I).

\Head{\SecMark{F17-s4}{§ 4. Decomposition of a group into primary factors}§ 4. Decomposition of a group into primary factors.}
If \(A_1\), \(A_2\), \(\ldots\) \(A_h\) are the elements of a group \(\mathfrak{H}\) \NFolio{F17}{230}of order \(h\), then \(A_1A_\alpha\), \(A_2A_\alpha\), \(\ldots\) \(A_hA_\alpha\) are also all the \(h\) distinct elements of it, and so can differ from \(A_1,\penalty300  A_2,\penalty300  \ldots A_h\) only in their arrangement\Fn{If we denote by \(S_\alpha\) the substitution that permutes the elements \(A_1, \ldots A_h\) among themselves in such a way that they become equal, in order, to \(A_1A_\alpha, \ldots A_hA_\alpha\), then \(S_\alpha S_\beta = S_\beta S_\alpha\), and \(S_1 \ldots S_h\) form a (transitive) group \(\mathfrak{M}\) of \(h\) (commuting) substitutions on \(h\) letters. So the elements of any finite group can also be thought of as substitutions. (Mr. \emph{Camille Jordan} calls the groups \(\mathfrak{H}\) and \(\mathfrak{M}\) \emph{isomorphic. Traité des substitutions} \textup{[Treatise on Substitutions]}, p. 56; this Journal, vol. 84, p. 101.)}. Hence \(A_1A_\alpha \ldots A_hA_\alpha = A_1 \ldots A_h\) and consequently \(A_\alpha^h = E\). --- Or: If the element \(A\) of the group \(\mathfrak{H}\) belongs to the exponent \(e\), then by Theorem II\textsuperscript{b}, \Go{en-F17-s2}{§ 2}, \(h\) is divisible by \(e\), and hence the equation \(A^h = E\) follows from the equation \(A^e = E\).

I. \emph{Every element of a group of order \(h\) satisfies the equation \(X^h = E\) (Fermat's theorem).}

Therefore \(|h, \mathfrak{H}| = h\). If \(h\) is the product of the relatively prime numbers \(ab\), then by Theorem IV, \Go{en-F17-s3}{§ 3} we have \(|a,\penalty300  \mathfrak{H}|\,|b,\penalty300  \mathfrak{H}| = |h,\penalty300  \mathfrak{H}| = h = ab\), and consequently, because by Theorem I, \Go{en-F17-s3}{§ 3} \(|a, \mathfrak{H}|\) contains no prime factors other than those of \(a\), and \(|b, \mathfrak{H}|\) none other than those of \(b\), we have \(|a, \mathfrak{H}| = a\) and \(|b, \mathfrak{H}| = b\) (cf. \emph{Gauss}, Werke, vol. II, p. 267).

II. \emph{If \(h\) is the order of the group \(\mathfrak{H}\) and \(a\) a divisor of \(h\) that is relatively prime to its complementary divisor, then \(|a, \mathfrak{H}| = a\).}

So if \(h\) is equal to the product of the relatively prime numbers \(abc\ldots\), then the group \(\mathfrak{A}\) \([\mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \ldots]\) of those elements of \(\mathfrak{H}\) that satisfy the equation \(X^a = E\) \([X^b = E,\penalty300  X^c = E,\penalty300  \ldots]\) is exactly of order \(a\) \([b,\penalty300  c,\penalty300  \ldots]\). Since, further, every root of the equation \(X^h = E\) can be represented, and in only one way, as the product of one root each of the equations \(X^a = E\), \(X^b = E\), \(X^c = E \ldots\), \(\mathfrak{H}\) is decomposable into \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\ldots\). Conversely, if the group \(\mathfrak{H}\) of order \(abc\ldots\) is represented in any way as a product of groups \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \ldots\) of orders \(a,\penalty300  b,\penalty300  c \ldots\), then by Theorem I all elements of \(\mathfrak{A}\) must satisfy the equation \(X^a = E\).

III. \emph{If \(a,\penalty300  b,\penalty300  c,\penalty300  \ldots\) are relatively prime numbers, then a group of order \(abc\ldots\) can always, and in only one way, be decomposed into factors of orders \(a\), \(b\), \(c\), \(\ldots\).}

\NFolio{F17}{231}If we take for \(a,\penalty300  b,\penalty300  c,\penalty300  \ldots\) the powers of distinct prime numbers whose product is \(h\), we get the following theorem, which reduces the general theory of groups to that of primary groups:

IV. \emph{A group can always, and in only one way, be decomposed into nothing but primary factors whose orders are relatively prime numbers.}

\Head{\SecMark{F17-s5}{§ 5. The rank of a group}§ 5. The rank of a group.}
If \(A_1, A_2 \ldots A_p\) form a basis of the group \(\mathfrak{A}\) of rank \(p\) and \(B_1, B_2 \ldots B_q\) a basis of the group \(\mathfrak{B}\) of rank \(q\), then these \(p + q\) elements together form a basis of the product \(\mathfrak{A}\mathfrak{B}\). Therefore the rank of this group is \(r \leq p + q\).

I. \emph{The rank of a product is not greater than the sum of the ranks of the factors.}

If \(A_1, A_2 \ldots A_n\) form a basis of the group \(\mathfrak{A}\), and if \(x_1, x_2 \ldots x_n\) run through all positive and negative integers, then the expression \(A_1^{x_1} A_2^{x_2} \ldots A_n^{x_n}\) represents all elements of the group, and each one of them infinitely often. To derive all representations of a given element from one of them, we have to find all solutions of the equation\FA{q-F17-5-1}
\[A_1^{v_1} A_2^{v_2} \ldots A_n^{v_n} = E.\tag{1.}\]
Let \(\mathfrak{A}_\alpha\) be the group with the basis \(A_1, A_2 \ldots A_{\alpha-1}\) \((\mathfrak{A}_1 = \mathfrak{E})\), let \(A_\alpha\) belong to the exponent \(a_{\alpha\alpha}\) with respect to this group, and let\FA{q-F17-5-2}
\[A_\alpha^{a_{\alpha\alpha}} = A_1^{-a_{\alpha 1}} A_2^{-a_{\alpha 2}} \ldots A_{\alpha-1}^{-a_{\alpha,\alpha-1}}. \tag{2.}\]
Then if \(x_1, x_2 \ldots x_n\) run through all positive and negative integers independently of one another, the linear forms\FA{q-F17-5-3}
\[\left\{\begin{array}{lllllll} v_1 & = & a_{11}x_1 & + & a_{21}x_2 & + \cdots + & a_{n1}x_n \\ v_2 & = & & & a_{22}x_2 & + \cdots + & a_{n2}x_n \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ v_n & = & & & & & a_{nn}x_n\end{array}\right. \tag{3.}\]
represent all solutions of equation \Go{en-q-F17-5-1}{(1.)}. For if an element \(A\) of a group \(\mathfrak{A}\) belongs to the exponent \(a\) (absolutely or with respect to a given group \(\mathfrak{B}\)), \NFolio{F17}{232}and if \(A^v = E\) (or \(A^v\) is contained in the group \(\mathfrak{B}\)), then \(v\) is divisible by \(a\), \(v = ax\). With this, the theorem above is already proved for \(n = 1\). By equation \Go{en-q-F17-5-1}{(1.)}, or
\[A_n^{v_n} = A_1^{-v_1} A_2^{-v_2} \ldots A_{n-1}^{-v_{n-1}},\]
\(A_n^{v_n}\) is contained in the group \(\mathfrak{A}_n\), and consequently \(v_n\) must be divisible by \(a_{nn}\), \(v_n = a_{nn}x_n\). Combining equation \Go{en-q-F17-5-1}{(1.)} with the relation
\[A_1^{a_{n1}} A_2^{a_{n2}} \ldots A_n^{a_{nn}} = E,\]
which follows from \Go{en-q-F17-5-2}{(2.)}, we further get
\[A_1^{v_1-a_{n1}x_n} A_2^{v_2-a_{n2}x_n} \ldots A_{n-1}^{v_{n-1}-a_{n,n-1}x_n} = E.\]
So if we assume that the theorem has already been proved for a basis of \(n-1\) elements, it follows that it is correct for a basis of \(n\) elements. Since, further, the numbers \(a_{11},\penalty300  a_{22},\penalty300  \ldots a_{nn}\) are all different from zero, and hence the \(n\) linear forms \Go{en-q-F17-5-3}{(3.)} cannot vanish unless \(x_1, x_2 \ldots x_n\) are all equal to zero, they represent every solution of equation \Go{en-q-F17-5-1}{(1.)} only a single time (cf. \emph{Gauss}, Werke, vol. II, p. 266).

If in the argument above the equality sign does not mean absolute equality, but only relative equality, with respect to a certain group \(\mathfrak{B}\), then, if we set (absolutely) \(A_1^{a_{\alpha 1}} A_2^{a_{\alpha 2}} \ldots A_\alpha^{a_{\alpha\alpha}} = B_\alpha\), the expression \(B_1^{x_1} B_2^{x_2} \ldots B_n^{x_n}\) represents all elements of \(\mathfrak{A}\) that are contained in \(\mathfrak{B}\), and so, if \(\mathfrak{B}\) is a divisor of \(\mathfrak{A}\), all elements of \(\mathfrak{B}\); and hence \(B_1, B_2 \ldots B_n\) form a basis of the group \(\mathfrak{B}\). Consequently, if \(n\) is the rank of \(\mathfrak{A}\), the rank of \(\mathfrak{B}\) cannot be greater than \(n\).

II. \emph{The rank of a divisor of a group is not greater than the rank of the whole group.}

II\textsuperscript{a}. \emph{Every divisor of an elementary group is again an elementary group.}

If the orders \(a,\penalty300  b,\penalty300  c \ldots\) of the groups \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C} \ldots\) are relatively prime numbers, then the order of their product \(\mathfrak{H} = \mathfrak{A}\mathfrak{B}\mathfrak{C} \ldots\) is equal to \(h = abc\ldots\). If, further, \(A_1, A_2 \ldots\) form a basis of \(\mathfrak{A}\), \(B_1, B_2 \ldots\) a basis of \(\mathfrak{B}\), and so on, then \(A_1B_1C_1 \ldots = H_1\), \(A_2B_2C_2 \ldots = H_2\) form \NFolio{F17}{233}a basis of \(\mathfrak{H}\). For every element \(H\) of \(\mathfrak{H}\) can be represented, and in only one way, as a product of elements
\[A = A_1^{a_1} A_2^{a_2} \ldots, \; B = B_1^{b_1} B_2^{b_2} \ldots, \; C = C_1^{c_1} C_2^{c_2} \ldots, \ldots\]
that belong to the groups \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C} \ldots\) respectively. Since by Theorem I, \Go{en-F17-s4}{§ 4} all elements of the group \(\mathfrak{A}\) of order \(a\) satisfy the equation \(A^a = E\), we also have \(A^x = A^y\) if \(x \equiv y \pmod{a}\). Now because \(a,\penalty300  b,\penalty300  c \ldots\) are relatively prime numbers, we can determine a number \(x_\varrho\) that satisfies the congruences
\[x_\varrho \equiv a_\varrho \pmod{a}, \; x_\varrho \equiv b_\varrho \pmod{b}, \; x_\varrho \equiv c_\varrho \pmod{c} \ldots\]
simultaneously. Then
\[A = A_1^{x_1} A_2^{x_2} \ldots, \; B = B_1^{x_1} B_2^{x_2} \ldots, \; C = C_1^{x_1} C_2^{x_2} \ldots, \ldots\]
and therefore
\[H = ABC \ldots = H_1^{x_1} H_2^{x_2} \ldots.\]
So if among the groups \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \ldots\) there is at least one of rank \(r\) and none of higher rank, then the rank of \(\mathfrak{H}\) is not greater than \(r\). But by Theorem II it is not smaller than \(r\) either.

III. \emph{The rank of a product of several groups whose orders are relatively prime numbers is equal to the rank of those factors that are of the highest rank.}

If the orders of the groups \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \ldots\) are relatively prime numbers, if \(A_1, A_2 \ldots\) belong to the group \(\mathfrak{A}\), \(B_1, B_2 \ldots\) to the group \(\mathfrak{B}\), and so on, and if \(H_1 = A_1 B_1 C_1 \ldots\), \(H_2 = A_2 B_2 C_2 \ldots\), and so on, form a basis of the group \(\mathfrak{H} = \mathfrak{A}\mathfrak{B}\mathfrak{C} \ldots\), then \(A_1, A_2 \ldots\) form a basis of \(\mathfrak{A}\). For if \(A\) is any element of \(\mathfrak{A}\), it is also an element of \(\mathfrak{H}\), and so can be brought into the form \(A = H_1^{a_1} H_2^{a_2} \ldots\). Since, further, \(a\) and \(\frac{h}{a}\) are relatively prime numbers, we can determine a number \(x\) that satisfies the congruences \(x \equiv 1 \pmod{a}\), \(x \equiv 0 \pmod{\frac{h}{a}}\) simultaneously. Then
\[A = A^x = H_1^{a_1 x} H_2^{a_2 x} \ldots = A_1^{a_1 x} A_2^{a_2 x} \ldots,\]
because the \(\frac{h}{a}\)th powers of \(B_\varrho, C_\varrho \ldots\) are all equal to \(E\). From these arguments we get the corollary:

\NFolio{F17}{234}III\textsuperscript{a}. \emph{The product of several elementary groups whose orders are relatively prime numbers is again an elementary group. The product of one element from each of these groups is a primitive element of the product group if and only if each individual factor is a primitive element of its group.}

\Head{\SecMark{F17-s6}{§ 6. Decomposition of a group into elementary groups}§ 6. Decomposition of a group into elementary groups.}
The least common multiple \(e\) of several numbers \(a,\penalty300  b,\penalty300  c \ldots\) can be decomposed into factors \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots\) that are relatively prime numbers, and of which \(\alpha\) divides \(a\), \(\beta\) divides \(b\), \(\gamma\) divides \(c \ldots\) (\emph{Gauss}, D. A., 73). Now if \(A,\penalty300  B,\penalty300  C \ldots\) belong to the exponents \(a,\penalty300  b,\penalty300  c \ldots\), then \(A^{\frac{a}{\alpha}},\penalty300  B^{\frac{b}{\beta}},\penalty300  C^{\frac{c}{\gamma}} \ldots\) belong to the exponents \(\alpha,\penalty300  \beta,\penalty300  \gamma \ldots\), and since these are relatively prime numbers, by Theorem III\textsuperscript{a}, \Go{en-F17-s5}{§ 5}, \(A^{\frac{a}{\alpha}} B^{\frac{b}{\beta}} C^{\frac{c}{\gamma}} \ldots\) belongs to the exponent \(e\).

I. \emph{If \(e\) is the least common multiple of the exponents to which the basis elements of a group belong, then the order of every element of the group is a divisor of \(e\), and there are elements in the group whose order is equal to \(e\).}

Therefore \(e\) is the greatest of all exponents to which elements of \(\mathfrak{H}\) belong. Consequently, if \(e\) is the greatest among the orders of all elements of a group, every other one must divide \(e\), and hence the \(e\)th power of every element of \(\mathfrak{H}\) must be equal to \(E\).

All these theorems also hold for the relative equality of elements. If, among all exponents to which the elements of \(\mathfrak{H}\) belong with respect to the group \(\mathfrak{A}\) [\(\mathfrak{B}\)], \(a\) [\(b\)] is the greatest, and if \(\mathfrak{A}\) is divisible by \(\mathfrak{B}\), then \(b\) is divisible by \(a\). For the \(b\)th power of every element \(H\) of \(\mathfrak{H}\) is contained in \(\mathfrak{B}\), hence also in \(\mathfrak{A}\); so if \(H\) belongs to the exponent \(a\) with respect to the group \(\mathfrak{A}\), then by \Go{en-F17-s1}{§ 1} \(a\) must divide \(b\).

If \(e_1\) is the greatest of the exponents to which the elements of the group \(\mathfrak{H}\) of order \(h\) belong, then by Theorem II\textsuperscript{b}, \Go{en-F17-s2}{§ 2} the number \(h\) \NFolio{F17}{235}is divisible by \(e_1\), and the \(e_1\)th power of every element is equal to \(E\). If the element \(H_1\) of the group \(\mathfrak{H}\) belongs to the exponent \(e_1\), and if \(\mathfrak{H}_1\) is the group of the powers of \(H_1\), then \(\mathfrak{H} = \mathfrak{H}_1\) if \(h = e_1\). But if \(h > e_1\), and if \(e_2\) is the greatest of the exponents to which the elements of \(\mathfrak{H}\) belong with respect to \(\mathfrak{H}_1\), then \(e_2 > 1\) and is a divisor of \(e_1\), and the \(e_2\)th power of every element of \(\mathfrak{H}\) is an element of \(\mathfrak{H}_1\). If \(A\) is an element of the group \(\mathfrak{H}\) that belongs to the exponent \(e_2\) with respect to \(\mathfrak{H}_1\), and \(A^{e_2} = H_1^a\), then
\[E = A^{e_1} = H_1^{ae_1:e_2},\]
consequently \(ae_1 : e_2\) is divisible by \(e_1\), and so \(a\) is divisible by \(e_2\). If we therefore set \(AH_1^{-a:e_2} = H_2\), then \(H_2^{e_2} = E\), and since \(A\) and \(H_2\) are equal to each other with respect to \(\mathfrak{H}_1\), \(H_2\) belongs with respect to \(\mathfrak{H}_1\) to the same exponent \(e_2\) as \(A\). The equation \(H_1^{x_1} H_2^{x_2} = E\) or \(H_2^{x_2} = H_1^{-x_1}\) can therefore hold only if \(x_2\) is divisible by \(e_2\), so that \(H_2^{x_2} = E\), and consequently also \(H_1^{x_1} = E\), so that \(x_1\) is divisible by \(e_1\). The group \(\mathfrak{H}_2\) of the powers of \(H_2\) is consequently relatively prime to the group \(\mathfrak{H}_1\), and hence the order of the group \(\mathfrak{H}_1 \mathfrak{H}_2\) is equal to \(e_1 e_2\). Since this group is a divisor of \(\mathfrak{H}\), \(h\) is divisible by \(e_1 e_2\). If \(h = e_1 e_2\), then \(\mathfrak{H} = \mathfrak{H}_1 \mathfrak{H}_2\). But if \(h > e_1 e_2\), and if \(e_3\) is the greatest of the exponents to which the elements of \(\mathfrak{H}\) belong with respect to \(\mathfrak{H}_1 \mathfrak{H}_2\), then \(e_3 > 1\) and is a divisor of \(e_2\), and the \(e_3\)th power of every element of \(\mathfrak{H}\) is an element of \(\mathfrak{H}_1 \mathfrak{H}_2\). If \(B\) belongs to the exponent \(e_3\) with respect to \(\mathfrak{H}_1 \mathfrak{H}_2\), and if \(B^{e_3} = H_1^a H_2^b\), then
\[H_2^{be_2:e_3} = B^{e_2} H_1^{-ae_2:e_3}.\]
Since the \(e_2\)th power of every element \(B\) belongs to the group \(\mathfrak{H}_1\), the \(be_2:e_3\)th power of \(H_2\) is therefore an element of \(\mathfrak{H}_1\), and consequently, since \(H_2\) belongs to the exponent \(e_2\) with respect to \(\mathfrak{H}_1\), \(be_2 : e_3\) is divisible by \(e_2\), and so \(b\) is divisible by \(e_3\). Further,
\[E = B^{e_1} = H_1^{ae_1:e_3} H_2^{be_1:e_3},\]
and consequently \(ae_1 : e_3\) is divisible by \(e_1\), and so \(a\) is divisible by \(e_3\). If we therefore set \(BH_1^{-a:e_3} H_2^{-b:e_3} = H_3\), then \(H_3^{e_3} = E\), and \(H_3\) belongs to the exponent \(e_3\) with respect to \(\mathfrak{H}_1 \mathfrak{H}_2\). If \(\mathfrak{H}_3\) is the group of the powers of \(H_3\), \NFolio{F17}{236}then \(\mathfrak{H}_1 \mathfrak{H}_2\) and \(\mathfrak{H}_3\) are relatively prime, and \(h\) is divisible by the order \(e_1 e_2 e_3\) of the group \(\mathfrak{H}_1 \mathfrak{H}_2 \mathfrak{H}_3\). If \(h = e_1 e_2 e_3\), then \(\mathfrak{H} = \mathfrak{H}_1 \mathfrak{H}_2 \mathfrak{H}_3\); if \(h > e_1 e_2 e_3\), we continue the procedure. Since the numbers \(e_1, e_2 \ldots e_\varrho\) are all greater than 1 and \(h\) is divisible by their product, the procedure must come to an end after a finite number of steps. Hence \(\mathfrak{H}\) can be decomposed into the factors \(\mathfrak{H}_1 \mathfrak{H}_2 \ldots \mathfrak{H}_r\), where \(\mathfrak{H}_\varrho\) is an elementary group. So every element of \(\mathfrak{H}\) can be brought into the form \(H_1^{x_1} H_2^{x_2} \ldots H_r^{x_r}\), where the elements \(H_1, H_2 \ldots H_r\) are independent of one another. If \(H_\varrho\) belongs to the exponent \(e_\varrho\), then each of the numbers \(e_1, e_2 \ldots e_r\) is divisible by the one that follows it\Fn{The deduction above forms the main content of the paper by Mr. \emph{Schering} cited in the introduction, and has been reproduced by Mr. \emph{Kronecker} loc. cit. Another derivation of the results above will be found in \Go{en-F17-s10}{§ 10}.}.

II. \emph{Every group that is not elementary can be decomposed into factors that are elementary groups, and these can be chosen and arranged in such a way that each of their orders is divisible by the one that follows it.}

\Head{\SecMark{F17-s7}{§ 7. The invariants of a group}§ 7. The invariants of a group.}
A system \(H_1,\penalty300  H_2,\penalty300  \ldots H_r\) of elements of the group \(\mathfrak{H}\) will be called a \emph{normal basis} of this group if it has the following three properties:

1) Every element of \(\mathfrak{H}\) can be brought into the form \(H_1^{x_1} H_2^{x_2} \ldots H_r^{x_r}\),

2) the equation \(H_1^{v_1} H_2^{v_2} \ldots H_r^{v_r} = E\) can hold only if each individual factor of the left side is by itself equal to \(E\),

3) if \(H_\varrho\) belongs to the exponent \(e_\varrho\), then \(e_\varrho\) is divisible by \(e_{\varrho+1}\), and \(e_r > 1\).

If then \(H_1^{x_1} \ldots H_r^{x_r} = H_1^{y_1} \ldots H_r^{y_r}\), we have \(H_1^{x_1-y_1} \ldots H_r^{x_r-y_r} = E\) and therefore \(x_1 \equiv y_1 \pmod{e_1} \ldots x_r \equiv y_r \pmod{e_r}\). So for the element \(X = H_1^{x_1} \ldots H_r^{x_r}\) to satisfy the equation \(X^k = E\), it is necessary and sufficient that \(kx_\varrho \equiv 0 \pmod{e_\varrho}\) (\(\varrho = 1,\penalty300  2,\penalty300  \ldots r\)). The number of solutions of the congruence \NFolio{F17}{237}\(kx_\varrho \equiv 0 \pmod{e_\varrho}\) that are incongruent \(\pmod{e_\varrho}\) is equal to the greatest common divisor \(s_\varrho\) of \(k\) and \(e_\varrho\). The number of distinct elements of \(\mathfrak{H}\) that satisfy the equation \(X^k = E\) is consequently equal to
\[|k, \mathfrak{H}| = s_1 s_2 \ldots s_r. \tag{1.}\]

If \(k\) is equal to \(e_r\) or a divisor of \(e_r\), then \(s_\varrho = k\) and therefore \(|k, \mathfrak{H}| = k^r\). Since the group \(\mathfrak{H}\) has a basis of \(r\) elements, we have, if the rank of \(\mathfrak{H}\) is denoted by \(q\), \(q \leq r\). If, further, \(p\) is the rank of the group \(\mathfrak{K}\) formed by the elements of \(\mathfrak{H}\) that satisfy the equation \(X^k = E\), then by Theorem II, \Go{en-F17-s5}{§ 5} we have \(p \leq q \leq r\). The order \(|k, \mathfrak{H}|\) of this group is by Theorem I\textsuperscript{d}, \Go{en-F17-s2}{§ 2} a divisor of \(k^p\). Now if \(k = e_r\), then \(|k, \mathfrak{H}| = k^r\), accordingly \(k^r\) is a divisor of \(k^p\), and therefore \(r \leq p\). Hence \(p = q = r\)\Fn{That \(r\) is the rank of \(\mathfrak{H}\) is stated by Mr. \emph{Kronecker} (Berl. Mon. Ber. 1877, p. 847) without further justification.}. --- If \(k\) is not a divisor of \(e_r\), then \(s_r < k\) and \(s_\varrho \leq k\) \((\varrho = 1, 2 \ldots r-1)\) and therefore \(|k, \mathfrak{H}| < k^r\). From this it follows:

I. \emph{The rank \(r\) of a group is determined by the fact that there are numbers \(k > 1\) for which \(|k, \mathfrak{H}| = k^r\), and no number \(k\) for which \(|k, \mathfrak{H}| > k^r\).}

This gives the corollary (\emph{Gauss}, D. A., 84):

I\textsuperscript{a}. \emph{For a group to be elementary, it is necessary and sufficient that for no value of \(k\) does the equation \(X^k = E\) have more than \(k\) roots in the group.}

If \(h = a^\alpha\) is a power of a prime number \(a\), then \(e_r\) is also a power of \(a\), and so is divisible by \(a\).

I\textsuperscript{b}. \emph{The rank \(r\) of a primary group whose order is a power of the prime number \(a\) is determined by the equation \(|a, \mathfrak{H}| = a^r\).}

By Theorem I the number \(r\) is independent of the choice of the normal basis. The same is true of the number \(e_r\); for it is the greatest number \(k\) for which \(|k, \mathfrak{H}| = k^r\), and only if \(k\) is a divisor of \(e_r\) can this equation hold.

If \(k\) is divisible by \(e_r\) and is a divisor of \(e_{r-1}\), then \(s_r = e_r\), \NFolio{F17}{238}\(s_\varrho = k\) \((\varrho = 1,\penalty300  2,\penalty300  \ldots r-1)\) and therefore \(|k, \mathfrak{H}| = e_r k^{r-1}\). If \(k\) is not divisible by \(e_r\), then \(s_r < e_r\), \(s_\varrho \leq k\) and consequently \(|k, \mathfrak{H}| < e_r k^{r-1}\). If \(k\) is not a divisor of \(e_{r-1}\), then \(s_r \leq e_r\), \(s_{r-1} < k\), \(s_\varrho \leq k\) \((\varrho = 1, 2 \ldots r-2)\) and therefore \(|k, \mathfrak{H}| < e_r k^{r-1}\). Therefore \(e_{r-1}\) is the greatest number \(k\) for which \(|k, \mathfrak{H}| = e_r k^{r-1}\), and only if \(k\) is a divisor of \(e_{r-1}\) and divisible by \(e_r\) can this equation hold.

In general, once \(e_r\), \(e_{r-1} \ldots e_{\varrho+1}\) have been defined independently of the choice of the normal basis, \(e_\varrho\) is given by the following rule: \(e_\varrho\) is the greatest number \(k\) for which\FA{q-F17-7-2}
\[|k, \mathfrak{H}| = e_r e_{r-1} \ldots e_{\varrho+1} k^\varrho,\tag{2.}\]
and only if \(k\) is a divisor of \(e_\varrho\) and divisible by \(e_{\varrho+1}\) can this equation hold. Therefore \(e_\varrho\) can also be defined as the greatest number \(k\) divisible by \(e_{\varrho+1}\) that satisfies equation \Go{en-q-F17-7-2}{(2.)}.

The numbers \(e_1, e_2 \ldots e_r\), whose product is equal to \(h\), are consequently independent of the choice of the normal basis; they are called the \emph{elementary divisors} of the order \(h\) or the \emph{invariants} of the group \(\mathfrak{H}\)\Fn{What we call an elementary group \emph{Gauss} calls a regular group, and he calls the number \(e_2 e_3 \ldots e_r = \frac{h}{e_1}\) the exponent of irregularity. But since not only the order \(h\) and its first elementary divisor \(e_1\), but all the other elementary divisors as well, are invariants, it seemed to us fitting to depart from this name. The problem of determining the exponent of irregularity of a determinant \(D\), about which \emph{Gauss} (D. A. 306) gives some hints, would accordingly have to be stated more precisely as follows: to decompose the class number of the forms of determinant \(D\) into its elementary divisors. Cf. \emph{Stephen Smith, Report of the 32. meeting of the Brit. Ass. for the adv. of science 1862. p. 524.}}, and specifically \(e_\varrho\) is called the \(\varrho\)th invariant. It is convenient to set \(e_\varrho = 1\) if \(\varrho > r\).

Above we defined first \(e_r\), then \(e_{r-1}\), and so on, and last \(e_1\), independently of the choice of the normal basis. But these numbers can also be characterized in the reverse order: \(e_1\) is the smallest number \(k\) for which \((k, \mathfrak{H}) = 1\), and only if \(k\) is a multiple of \(e_1\) can this equation hold. \(e_2\) is the smallest number \(k\) for which \((k, \mathfrak{H}) = \frac{e_1}{k}\), and only if \(k\) is a multiple of \(e_2\) and a divisor of \(e_1\) can this equation hold. In general, \(e_{\varrho+1}\) is the smallest number \(k\) for \NFolio{F17}{239}which\FA{q-F17-7-3}
\[(k, \mathfrak{H}) = \frac{e_1 e_2 \ldots e_\varrho}{k^\varrho},\tag{3.}\]
and only if \(k\) is a multiple of \(e_{\varrho+1}\) and a divisor of \(e_\varrho\) can this equation hold; \(e_{\varrho+1}\) is thus the smallest divisor of \(e_\varrho\) that satisfies equation \Go{en-q-F17-7-3}{(3.)}.

If \(\mathfrak{K}\) is the group of the \(k\)th powers in \(\mathfrak{H}\) and \(r_k\) the rank of \(\mathfrak{K}\), so that \(r_1 = r\), then the proof that the numbers \(e_\varrho\) are invariant can also be based on considering the rank \(r_k\) of the group \(\mathfrak{K}\) instead of its order \((k, \mathfrak{H})\). If \(q_\varrho\) is the least common multiple of \(k\) and \(e_\varrho\), then \(H_\varrho^k\) belongs to the exponent \(q_\varrho : k\). If \(k\) is divisible by \(e_{s+1}\) but not by \(e_s\), then the expression
\[(H_1^{x_1} H_2^{x_2} \ldots H_r^{x_r})^k = (H_1^k)^{x_1} (H_2^k)^{x_2} \ldots (H_s^k)^{x_s}\]
represents all elements of \(\mathfrak{K}\), and consequently \(H_1^k,\penalty300  H_2^k,\penalty300  \ldots H_s^k\) form a basis of \(\mathfrak{K}\), and indeed a normal one, because they are independent of one another, \(q_\sigma : k\) is divisible by \(q_{\sigma+1} : k\), and \(q_s : k > 1\). By the argument above, therefore, \(s\) is the rank of \(\mathfrak{K}\).

II. \emph{If \(e_\varrho\) is the \(\varrho\)th invariant of a group \(\mathfrak{H}\), and if \(k\) is divisible by \(e_{s+1}\) but not by \(e_s\), then \(s\) is the rank of the group of the \(k\)th powers in \(\mathfrak{H}\).}

II\textsuperscript{a}. \emph{If the rank of the group of the \(k\)th powers in a group \(\mathfrak{H}\) is smaller than \(\varrho\), then \(k\) is divisible by the \(\varrho\)th invariant of the group.}

So if \(e_\lambda > e_{\lambda+1} = e_{\lambda+2} = \cdots = e_{\lambda+\mu} > e_{\lambda+\mu+1}\), we have \(r_k = \lambda\) if \(k = e_{\lambda+1}\), but \(r_k \geq \lambda + \mu\) if \(k < e_{\lambda+1}\), and \(r_k = \lambda + \mu\) if \(k = e_{\lambda+\mu+1}\). From this it follows:

III. \emph{If \(e_\varrho\) is the \(\varrho\)th invariant of a group \(\mathfrak{H}\) and \(r_k\) the rank of the group of the \(k\)th powers in \(\mathfrak{H}\), then, if \(r_e\) is smaller by \(\mu\) than the smallest of the numbers \(r_1, r_2 \ldots r_{e-1}\), exactly \(\mu\) of the numbers \(e_\varrho\) are equal to \(e\); but if \(r_e\) is not smaller than each of the numbers \(r_1, r_2 \ldots r_{e-1}\), then none of the numbers \(e_\varrho\) is equal to \(e\).}

Hence the numbers \(e_\varrho\) are independent of the choice of the normal basis.

If \(k = e_\varrho\), then by Theorem II the rank of \(\mathfrak{K}\) is smaller than \(\varrho\). Now if \(\mathfrak{H}'\) is any divisor of \(\mathfrak{H}\), and if \(\mathfrak{K}'\) is the group of the \(k\)th \NFolio{F17}{240}powers in \(\mathfrak{H}'\), then \(\mathfrak{K}'\) is also a divisor of \(\mathfrak{K}\). Hence by Theorem II, \Go{en-F17-s5}{§ 5} the rank of \(\mathfrak{K}'\) is not greater than the rank of \(\mathfrak{K}\), and so is likewise smaller than \(\varrho\). By Theorem II\textsuperscript{a}, consequently, \(k\) is divisible by the \(\varrho\)th invariant \(e'_\varrho\) of \(\mathfrak{H}'\).

IV. \emph{The \(\varrho\)th invariant of a divisor of a group divides the \(\varrho\)th invariant of the group.}

Conversely, if \(e'_1,\penalty300  e'_2,\penalty300  \ldots e'_s > 1\) are any \(s\) numbers of which \(e'_\sigma\) divides \(e'_{\sigma-1}\) and \(e_\sigma\), then \(H_1^{e_1 : e'_1},\penalty300  H_2^{e_2 : e'_2},\penalty300  \ldots H_s^{e_s : e'_s}\) form a normal basis of a divisor of \(\mathfrak{H}\) whose \(\sigma\)th invariant is \(e'_\sigma\).

Remark. If \(\mathfrak{F}\) is the group of those elements of \(\mathfrak{H}\) that satisfy the equation \(X^2 = E\), then the first invariant of \(\mathfrak{F}\) is equal to 2 (except for \(\mathfrak{F} = \mathfrak{E}\)), and consequently all the others are equal to 2 as well. If \(s\) is the rank of this group, and if \(F_1, F_2 \ldots F_s\) form a normal basis of it, then the expression \(F_1^{x_1} F_2^{x_2} \ldots F_s^{x_s}\) represents all elements of \(\mathfrak{F}\), and each only once, if we give each of the variables \(x_\sigma\), independently of the others, the values 0 and 1. The product of all elements of \(\mathfrak{F}\) is therefore equal to \((F_1 F_2 \ldots F_s)^{2^{s-1}}\), and so equal to \(E\) if \(s > 1\), and equal to \(F_1\) if \(s = 1\). If \(A\) is an element of \(\mathfrak{H}\) that does not satisfy the equation \(X^2 = E\), then \(A^{-1}\) does not satisfy it either and is different from \(A\); the product of these two elements is equal to \(E\). From this (\emph{Wilson}'s) theorem follows easily:

\emph{The product of all elements of a group is equal to \(E\), except when there is in this group only a single element \(F\) different from \(E\) that satisfies the equation \(X^2 = E\); in this case that product is equal to \(F\).}

\Head{\SecMark{F17-s8}{§ 8. Decomposition of a group into irreducible factors}§ 8. Decomposition of a group into irreducible factors.}
A group whose order is divisible by more than one prime number can, by \Go{en-F17-s4}{§ 4}, be decomposed into several primary groups, and a group whose rank is \(r > 1\) can, by \Go{en-F17-s6}{§ 6}, be decomposed into \(r\) elementary groups. For a group to be indecomposable, it is therefore necessary that its order be a power of a prime number, \(p^\pi\), and that its rank be equal to 1. But these conditions are also sufficient; indeed, a group \(\mathfrak{H}\) that satisfies them cannot even be represented as a product of two factors \(\mathfrak{A}\) and \(\mathfrak{B}\) \NFolio{F17}{241}unless one of them is equal to the whole group. For since \(\mathfrak{H}=\mathfrak{A}\mathfrak{B}\) is divisible by \(\mathfrak{A}\) and \(\mathfrak{B}\), the orders of \(\mathfrak{A}\) and \(\mathfrak{B}\) must, by Theorem II, \Go{en-F17-s2}{§ 2}, be powers of \(p\), say \(p^{\alpha}\) and \(p^{\beta}\), where \(\alpha\) and \(\beta\) are not greater than \(\pi\). Every element \(H\) of the group \(\mathfrak{H}\) is the product of an element \(A\) of \(\mathfrak{A}\) and an element \(B\) of \(\mathfrak{B}\). Now since, by Theorem I, \Go{en-F17-s4}{§ 4}, \(A^{p^{\alpha}}=E\) and \(B^{p^{\beta}}=E\), we also have, if \(\alpha\geq\beta\), \(H^{p^{\alpha}}=E\). But in the elementary group \(\mathfrak{H}\) there are primitive elements, which belong to the exponent \(p^{\pi}\); if we choose such an element for \(H\), we see that \(\alpha\) cannot be less than \(\pi\). Hence we must have \(\alpha=\pi\) and consequently \(\mathfrak{A}=\mathfrak{H}\). Accordingly, the definition of an indecomposable group that we gave in \Go{en-F17-s1}{§ 1} can also be replaced by the following:

\emph{A group is called indecomposable or irreducible if it cannot be equal to the product of two factors unless one of them is equal to the whole group.}

I. \emph{For a group to be indecomposable, it is necessary and sufficient that it be primary and elementary.}

A group \(\mathfrak{H}\) that is not indecomposable can, by \Go{en-F17-s1}{§ 1}, be decomposed into nothing but irreducible factors\FA{q-F17-8-1}
\[\mathfrak{H}=\mathfrak{A}_1\mathfrak{A}_2\ldots\mathfrak{B}_1\mathfrak{B}_2\ldots\mathfrak{C}_1\mathfrak{C}_2\ldots.\tag{1.}\]
Let their orders be\FA{q-F17-8-2}
\[a^{\alpha_1}, a^{\alpha_2}\ldots b^{\beta_1}, b^{\beta_2}\ldots c^{\gamma_1}, c^{\gamma_2}\ldots, \tag{2.}\]
where \(a,\penalty300  b,\penalty300  c\ldots\) denote distinct prime numbers. If \(A_{\varrho},\penalty300  B_{\varrho},\penalty300  C_{\varrho}\ldots\) are primitive elements of the elementary groups \(\mathfrak{A}_{\varrho},\penalty300  \mathfrak{B}_{\varrho},\penalty300  \mathfrak{C}_{\varrho}\ldots\), then they are also called primitive elements of the group \(\mathfrak{H}\), and the basis formed by them,\FA{q-F17-8-3}
\[A_1, A_2\ldots B_1, B_2\ldots C_1, C_2\ldots,\tag{3.}\]
is called a \emph{reduced basis} of the group \(\mathfrak{H}\). If we now set
\[\mathfrak{A}_1\mathfrak{A}_2\ldots=\mathfrak{A},\ \mathfrak{B}_1\mathfrak{B}_2\ldots=\mathfrak{B},\ \mathfrak{C}_1\mathfrak{C}_2\ldots=\mathfrak{C}\ldots, \tag{4.}\]
\[\alpha_1+\alpha_2+\cdots=\alpha,\ \beta_1+\beta_2+\cdots=\beta,\ \gamma_1+\gamma_2+\cdots=\gamma\ldots, \tag{5.}\]
then \(a^{\alpha},\penalty300  b^{\beta},\penalty300  c^{\gamma}\ldots\) are the orders of the primary groups \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C}\ldots\), and \(h=a^{\alpha}b^{\beta}c^{\gamma}\ldots\) is the order of their product \(\mathfrak{H}=\mathfrak{A}\mathfrak{B}\mathfrak{C}\ldots\). So however the decomposition \Go{en-q-F17-8-1}{(1.)} may have been carried out, by \Go{en-F17-s4}{§ 4} the groups \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C}\ldots\) must still always be the same.

\NFolio{F17}{242}If the number of irreducible factors \(\mathfrak{A}_1, \mathfrak{A}_2\ldots\) of \(\mathfrak{A}\) is equal to \(r\), and if we think of them as ordered in such a way that the numbers \(\alpha_1, \alpha_2\ldots\alpha_r\) form a decreasing sequence, then \(A_1, A_2\ldots A_r\) form a normal basis of \(\mathfrak{A}\), since \(\mathfrak{A}_1, \mathfrak{A}_2\ldots\mathfrak{A}_r\) are relatively prime, the exponent \(a^{\alpha_{\varrho}}\) to which \(A_{\varrho}\) belongs is divisible by \(a^{\alpha_{\varrho+1}}\), and \(a^{\alpha_r}>1\). The rank \(r\) of the group \(\mathfrak{A}\) and its \(\varrho\)th invariant \(a^{\alpha_{\varrho}}\) are therefore, by \Go{en-F17-s7}{§ 7}, independent of the way in which \(\mathfrak{A}\) has been decomposed into the irreducible factors \(\mathfrak{A}_1, \mathfrak{A}_2\ldots\mathfrak{A}_r\). So if we call the numbers \Go{en-q-F17-8-2}{(2.)} the \emph{simple elementary divisors of the order}
\[h=a^{\alpha_1}a^{\alpha_2}\ldots b^{\beta_1}b^{\beta_2}\ldots c^{\gamma_1}c^{\gamma_2}\ldots\]
or the \emph{primary invariants of the group} \(\mathfrak{H}\), we can state the theorem:

II. \emph{However a group is decomposed into irreducible factors, the orders of these factors and their number always have the same values.}

If \(\mathfrak{H}\) is decomposed into two factors \(\mathfrak{F}\mathfrak{G}\), then in order to decompose \(\mathfrak{H}\) into irreducible factors, we can decompose \(\mathfrak{F}\) and \(\mathfrak{G}\) separately. From this it follows:

III. \emph{The primary invariants of a decomposable group are those of its individual factors taken together.}

If \(\mathfrak{H}\) is decomposable into \(\mathfrak{F}\mathfrak{G}\), and if \(\mathfrak{G}\) is an elementary group of order \(g=pq\ldots\), where \(p, q\ldots\) are powers of distinct prime numbers, then \(\mathfrak{G}\) can always be decomposed, and in only one way, into primary groups of orders \(p, q\ldots\). By Theorem II\textsuperscript{a}, \Go{en-F17-s5}{§ 5}, these are elementary and consequently, by Theorem I, irreducible. Therefore \(p, q\ldots\) are primary invariants of \(\mathfrak{H}\). A number \(g\) is called (in the wider sense) an \emph{invariant} of the group \(\mathfrak{H}\) if the powers of distinct prime numbers whose product is this number are all primary invariants of \(\mathfrak{H}\). Hence we have the theorem:

IV. \emph{If a group is decomposed in any way into two factors, one of which is an elementary group, then the order of this factor is an invariant of the group.}

Several numbers \(g_1, g_2\ldots g_n\) form a \emph{complete system of invariants of the group} \(\mathfrak{H}\) (or a \emph{complete system of composite elementary divisors of \(h\)}) if the powers of distinct prime \NFolio{F17}{243}numbers whose products are these numbers are all the primary invariants of \(\mathfrak{H}\). Accordingly, the following theorem also holds:

V. \emph{If a group is decomposed in any way into nothing but elementary factors, then their orders form a complete system of invariants of the group.}

If \(g=a^{\alpha_{\varrho}}b^{\beta_{\sigma}}c^{\gamma_{\tau}}\ldots\) is any invariant of \(\mathfrak{H}\), and if \(\mathfrak{A}_{\varrho}\mathfrak{B}_{\sigma}\mathfrak{C}_{\tau}\ldots=\mathfrak{G}\), and the product of the remaining irreducible factors \Go{en-q-F17-8-1}{(1.)} of \(\mathfrak{H}\) is equal to \(\mathfrak{F}\), then \(\mathfrak{H}\) is decomposable into \(\mathfrak{F}\mathfrak{G}\), and by Theorem III\textsuperscript{a}, \Go{en-F17-s5}{§ 5}, \(\mathfrak{G}\) is an elementary group of order \(g\).

VI. \emph{A group of which \(g\) is an invariant can be decomposed into two factors, one of which is an elementary group of order \(g\).}

VII. \emph{If \(g_1, g_2\ldots g_n\) form any complete system of invariants of a group, then the group can be decomposed into \(n\) elementary factors of orders \(g_1, g_2\ldots g_n\).}

If, in the wider sense, we call a basis \(G_1, G_2\ldots G_n\) of \(\mathfrak{H}\) \emph{reduced} when its elements are independent of one another, then the orders \(g_1, g_2\ldots g_n\) of the elements of every reduced basis form a complete system of invariants of the group, and conversely, to every complete system of invariants \(g_1, g_2\ldots g_n\) there corresponds a reduced basis \(G_1, G_2\ldots G_n\).

Since \(\mathfrak{H}\) can be decomposed into the elementary groups \(\mathfrak{H}_1, \mathfrak{H}_2\ldots\mathfrak{H}_r\) of \Go{en-F17-s6}{§ 6}, \(e_1, e_2\ldots e_r\) form a complete system of invariants of the group \(\mathfrak{H}\). To distinguish it from other systems, it may be called the system of \emph{normal invariants}.

VIII. \emph{If the elementary divisors of the order of a group are decomposed into powers of distinct prime numbers, we get all the primary invariants of the group.}

From a complete system of invariants \(g_1, g_2\ldots g_n\) the normal invariants \(e_1, e_2\ldots e_r\) are computed as follows: First decompose each of the numbers \(g_{\nu}\) into powers of distinct prime numbers \Go{en-q-F17-8-2}{(2.)}; order the simple elementary divisors of \(h\) found in this way so that the numbers \(\alpha_1, \alpha_2\ldots\) form a decreasing sequence (to which a few zeros may also be added), and likewise the numbers \(\beta_1, \beta_2\ldots\); \NFolio{F17}{244}\(\gamma_1, \gamma_2\ldots\). From the fact that \(e_{\varrho}\) must be divisible by \(e_{\varrho+1}\), it then follows easily that
\[e_{\varrho}=a^{\alpha_{\varrho}}b^{\beta_{\varrho}}c^{\gamma_{\varrho}}\ldots.\]
--- Without decomposing the numbers \(g_{\nu}\) into prime factors, we can also compute the numbers \(e_{\varrho}\) from them as follows (cf. \emph{Frobenius}, this Journal, vol. 86, p. 163): Let \(d_n\) be the greatest common divisor of the numbers \(g_1, g_2\ldots g_n\), let \(d_{n-1}\) be the greatest common divisor of the products of any two of them, in general \(d_{n-\lambda+1}\) the greatest common divisor of the products of any \(\lambda\) of them, and \(d_1=g_1g_2\ldots g_n=h\): Then not only the quotients \(\frac{d_{\lambda}}{d_{\lambda+1}}=e_{\lambda}\) \((d_n=e_n)\), but also the quotients \(\frac{e_{\lambda}}{e_{\lambda+1}}\) are integers, and the numbers \(e_1, e_2\ldots e_n\), so far as they are greater than 1, are the normal invariants of the group \(\mathfrak{H}\). So if the greatest common divisor of \(g_1, g_2\ldots g_n\) is greater than 1, then \(r=n\); but if it is equal to 1, then \(r<n\).

That the orders \Go{en-q-F17-8-2}{(2.)} of the irreducible factors into which the group \(\mathfrak{H}\) can be decomposed are invariants can also be seen, independently of the developments of \Go{en-F17-s7}{§ 7}, as follows. If \(G_1, G_2\ldots G_n\) form any reduced basis of \(\mathfrak{H}\) (for example the basis \Go{en-q-F17-8-3}{(3.)}), and if \(G_{\varrho}\) belongs to the exponent \(g_{\varrho}\), then it follows as in \Go{en-F17-s7}{§ 7} that the number of roots of the equation \(X^k=E\) in the group \(\mathfrak{H}\) is
\[|k, \mathfrak{H}|=s_1s_2\ldots s_n,\]
where \(s_{\nu}\) denotes the greatest common divisor of \(k\) and \(g_{\nu}\). If \(a\) is a prime number, \(g_{\nu}\) is exactly divisible by \(a^{\alpha_{\nu}}\), and \(\alpha_{\lambda}\geq\alpha\), \(\alpha_{\mu}<\alpha\), then, if we set \(k=a^{\alpha}\), we have \(s_{\lambda}=a^{\alpha}\) and \(s_{\mu}=a^{\alpha_{\mu}}\), and if we take \(k=a^{\alpha-1}\), we have \(s_{\lambda}=a^{\alpha-1}\) and \(s_{\mu}=a^{\alpha_{\mu}}\). So if we set
\[\frac{|a^{\alpha}, \mathfrak{H}|}{|a^{\alpha-1}, \mathfrak{H}|}=a^{\psi(\alpha)}, \tag{6.}\]
then the function \(\psi(\alpha)\) tells how many of the numbers \(g_1, g_2\ldots g_n\) are divisible by \(a^{\alpha}\), and the difference \(\psi(\alpha)-\psi(\alpha+1)\) tells how many of those numbers are exactly divisible by \(a^{\alpha}\). But from this it follows easily that the powers of distinct prime numbers \Go{en-q-F17-8-2}{(2.)} whose products are \NFolio{F17}{245}the numbers \(g_1, g_2 \ldots g_n\) depend only on the constitution of the group \(\mathfrak{H}\) and not on the choice of the reduced basis \(G_1, G_2 \ldots G_n\).

IX. \emph{If \(a\) is a prime number and \(|a^{\alpha}, \mathfrak{H}| = f(\alpha)\), then in every complete system of invariants of \(\mathfrak{H}\)}
\[\frac{\log f(\alpha) - \log f(\alpha - 1)}{\log a}\]
\emph{numbers are divisible by \(a^{\alpha}\), and the number of primary invariants that are equal to \(a^{\alpha}\) is}
\[\frac{2 \log f(\alpha) - \log f(\alpha + 1) - \log f(\alpha - 1)}{\log a}.\]

Incidentally, we get the consequence that the difference \(\psi(\alpha) - \psi(\alpha + 1)\) is never negative:

X. \emph{If \(a\) is a prime number, and if we set \(|a^{\alpha}, \mathfrak{H}| = f(\alpha)\), then not only \(\frac{f(\alpha)}{f(\alpha - 1)} = g(\alpha)\), but also \(\frac{g(\alpha)}{g(\alpha + 1)}\) is an integer.}

The function \(a^{\psi(\alpha)}\) can also be defined as the number of those roots of the equation \(X^a = E\) which are \(a^{\alpha-1}\)th powers in the group \(\mathfrak{H}\), or as the number of distinct elements that we get by raising all roots of the equation \(X^{a^{\alpha}} = E\) in the group \(\mathfrak{H}\) to the \(a^{\alpha-1}\)th power.

To this we add the following two theorems, which are easy to prove:

XI. \emph{The number of elements of a group \(\mathfrak{H}\) that belong to the exponent \(k = a^{\alpha} b^{\beta} c^{\gamma} \ldots\) is equal to}
\[\begin{aligned} &|k, \mathfrak{H}| - \sum \left|\frac{k}{a}, \mathfrak{H}\right| + \sum \left|\frac{k}{ab}, \mathfrak{H}\right| - \sum \left|\frac{k}{abc}, \mathfrak{H}\right| + \cdots = \\ &= \prod \{|a^{\alpha}, \mathfrak{H}| - |a^{\alpha-1}, \mathfrak{H}|\} = |k, \mathfrak{H}| \prod (1 - a^{-\psi(\alpha)}). \end{aligned}\]

XII. \emph{If \(k = a^{\alpha} b^{\beta} c^{\gamma} \ldots\), then the number of primitive roots of the equation \(X^k = E\) is equal to}
\[\prod \frac{|a^{\alpha}, \mathfrak{H}| \, |a^{\alpha}, \mathfrak{H}| - |a^{\alpha+1}, \mathfrak{H}| \, |a^{\alpha-1}, \mathfrak{H}|}{|a^{\alpha}, \mathfrak{H}|} = |k, \mathfrak{H}| \prod (1 - a^{\psi(\alpha+1) - \psi(\alpha)}).\]

\NFolio{F17}{246}\Head{\SecMark{F17-s9}{§ 9. Primitive elements of a group}§ 9. Primitive elements of a group.}
In turning to the characterization of those elements of a group that are suited to form a reduced basis of it, we restrict ourselves at first to considering a primary group \(\mathfrak{A}\). If its order is a power of the prime number \(a\), then by Theorem II\textsuperscript{b}, \Go{en-F17-s2}{§ 2}, the order of every element of \(\mathfrak{A}\) is also a power of \(a\). If \(a^{\alpha_1}\) is the greatest of these orders, give the number \(\alpha\) successively the values from \(\alpha_1\) down to 1, and examine for each of them whether the equation\FA{q-F17-9-1}
\[X^{a^{\alpha}} = E\tag{1.}\]
has primitive roots or not (\Go{en-F17-s3}{§ 3}, 3). In the former case, find any complete system of independent primitive roots of it. The totality of the elements \(A_1, A_2 \ldots A_r\) found in this way we call a \emph{complete system of primitive elements} of \(\mathfrak{A}\). If we order them so that their orders \(a^{\alpha_1},\penalty300  a^{\alpha_2},\penalty300  \ldots a^{\alpha_r}\) form a decreasing sequence, and if, say,\FA{q-F17-9-2}
\[\alpha_1 = \alpha_2 = \cdots = \alpha_{\xi} > \alpha_{\xi+1} = \cdots = \alpha_{\eta} > \alpha_{\eta+1} = \cdots = \alpha_{\zeta} > \alpha_{\zeta+1} \ldots, \tag{2.}\]
then accordingly \(A_1,\penalty300  A_2,\penalty300  \ldots A_{\xi}\) form a complete system of independent primitive roots of the equation \Go{en-q-F17-9-1}{(1.)} for \(\alpha = \alpha_{\xi}\); \(A_{\xi+1}, \ldots A_{\eta}\) form one for \(\alpha = \alpha_{\eta}\); \(A_{\eta+1}, \ldots A_{\zeta}\) for \(\alpha = \alpha_{\zeta}\), and so on; and if \(\alpha\) is equal to none of the numbers \Go{en-q-F17-9-2}{(2.)}, then the equation \Go{en-q-F17-9-1}{(1.)} has no primitive root.

We now assert that the equation\FA{q-F17-9-3}
\[A_1^{u_1} A_2^{u_2} \ldots A_r^{u_r} = U^{a^{\alpha}}\tag{3.}\]
cannot be satisfied by an element \(U\) of the group \(\mathfrak{A}\) unless the exponents of those factors of the left-hand side that are different from \(E\) are all divisible by \(a^{\alpha}\). For, after suppressing the factors equal to the principal element \(E\), let \(a^{\beta}\) be the highest power of \(a\) that divides all the exponents \(u_{\varrho}\), let \(\lambda\) be the smallest number for which \(u_{\lambda+1}\) is exactly divisible by \(a^{\beta}\) (so that \(u_1, \ldots u_{\lambda}\) contain the prime number \(a\) at least to the \((\beta + 1)\)th power), and let \(\alpha_{\lambda+1} = \cdots = \alpha_{\mu} > \alpha_{\mu+1}\). Since \(A_{\lambda+1}^{u_{\lambda+1}}\) is assumed to be different from \(E\), \(u_{\lambda+1}\) is not divisible by \(a^{\alpha_{\lambda+1}}\), \NFolio{F17}{247}and so \(\alpha_{\lambda+1} (= \alpha_{\mu}) > \beta\). If we then raise the equation \Go{en-q-F17-9-3}{(3.)} to the power \(a^{\alpha_{\mu}-\beta-1}\), we get an equation of the form
\[A_1^{v_1} A_2^{v_2} \ldots A_r^{v_r} = U^{a^{\alpha_{\mu}+\alpha-\beta-1}}.\]
In it, the exponents \(v_{\varrho}\) of those factors of the left-hand side that are different from \(E\) are all divisible by \(a^{\alpha_{\mu}-1}\), and consequently \(A_{\mu+1}^{v_{\mu+1}}, \ldots A_r^{v_r}\) are equal to \(E\). Further, \(v_1, \ldots v_{\lambda}\) contain the prime number \(a\) to the \(\alpha_{\mu}\)th power, \(v_1 = -a^{\alpha_{\mu}} w_1, \ldots v_{\lambda} = -a^{\alpha_{\mu}} w_{\lambda}\). Finally, \(v_{\lambda+1}, \ldots v_{\mu}\) are divisible by \(a^{\alpha_{\mu}-1}\), and \(v_{\lambda+1}\) by no higher power of \(a\). Now if we had \(\beta < \alpha\) and set
\[A_1^{w_1} \ldots A_{\lambda}^{w_{\lambda}} U^{a^{\alpha-\beta-1}} = W,\]
then we would have
\[A_{\lambda+1}^{v_{\lambda+1}} \ldots A_{\mu}^{v_{\mu}} = W^{a^{\alpha_{\mu}}}\]
with \(A_{\lambda+1}^{v_{\lambda+1}}\) different from \(E\). Consequently the primitive roots \(A_{\lambda+1}, \ldots A_{\mu}\) of the equation \(X^{a^{\alpha_{\mu}}} = E\) would not be \emph{independent} of one another. Hence we must have \(\alpha \leq \beta\).

Since the \(a^{\alpha_1}\)th power of every element of \(\mathfrak{A}\) is equal to \(E\), the result just found gives, for \(\alpha = \alpha_1\), the consequence that the equation
\[A_1^{u_1} A_2^{u_2} \ldots A_r^{u_r} = E\]
can hold only if each factor of the left-hand side is by itself equal to \(E\).

The group \(\mathfrak{D}\) whose basis is formed by the independent elements \(A_1, A_2 \ldots A_r\) is a divisor of \(\mathfrak{A}\). With respect to \(\mathfrak{D}\), every element of \(\mathfrak{A}\) belongs to a certain exponent, which is a power of \(a\). If \(a^{\alpha}\) is the greatest of these exponents, then the \(a^{\alpha}\)th power of every element of \(\mathfrak{A}\) is contained in \(\mathfrak{D}\). If the element \(U\) of \(\mathfrak{A}\) belongs to the exponent \(a^{\alpha}\) with respect to \(\mathfrak{D}\), and if \(U^{a^{\alpha}} = \prod (A_{\varrho}^{u_{\varrho}})\), then, after the factors of the product that are equal to the principal element have been suppressed, the exponents \(u_{\varrho}\) are all divisible by \(a^{\alpha}\), \(u_{\varrho} = -a^{\alpha} v_{\varrho}\). So if we set \(U \prod (A_{\varrho}^{v_{\varrho}}) = V\), then \(V^{a^{\alpha}} = E\), and \(V\), just like \(U\), belongs to the exponent \(a^{\alpha}\) with respect to \(\mathfrak{D}\) (cf. \Go{en-F17-s6}{§ 6}). Now if we had \(\alpha > 0\), then \(V^v\) would not be contained in \(\mathfrak{D}\) for \(0 < v < a^{\alpha}\), and so, because every \(a^{\alpha}\)th power \NFolio{F17}{248}belongs to the group \(\mathfrak{D}\), it would not be an \(a^{\alpha}\)th power. Hence \(V\) would be a primitive root of the equation \Go{en-q-F17-9-1}{(1.)}, and so \(\alpha\) would be equal to one of the numbers \Go{en-q-F17-9-2}{(2.)}. Let \(\alpha = \alpha_{\lambda+1} = \cdots = \alpha_{\mu}\) and \(\alpha_{\lambda} > \alpha > \alpha_{\mu+1}\). If then \(W\) is any element of \(\mathfrak{A}\), then \(A_{\lambda+1}, \ldots A_{\mu}\) and \(W^{a^{\alpha}}\) are contained in \(\mathfrak{D}\), and consequently, since \(V\) belongs to the exponent \(a^{\alpha}\) with respect to \(\mathfrak{D}\), the equation \(V^v = A_{\lambda+1}^{u_{\lambda+1}} \ldots A_{\mu}^{u_{\mu}} W^{a^{\alpha}}\) can hold only if \(v\) is divisible by \(a^{\alpha}\). Hence \(V\) would be a primitive root of the equation \Go{en-q-F17-9-1}{(1.)} independent of \(A_{\lambda+1}, \ldots A_{\mu}\). But since, by assumption, \(A_{\lambda+1}, \ldots A_{\mu}\) form a \emph{complete} system of primitive roots of it, we must have \(\alpha = 0\), so that every element of \(\mathfrak{A}\) belongs to the group \(\mathfrak{D}\) and consequently \(\mathfrak{D} = \mathfrak{A}\). Therefore the elements \(A_1, A_2 \ldots A_r\) form a basis of \(\mathfrak{A}\), and, because they are independent of one another, a reduced basis. Since the numbers \Go{en-q-F17-9-2}{(2.)} have the same values for every reduced basis, every complete system of independent primitive roots consists of equally many elements.

Conversely, let \(A_1, A_2 \ldots A_r\) now be the elements of any reduced basis of the primary group \(\mathfrak{A}\), ordered so that their orders \(a^{\alpha_1}, a^{\alpha_2} \ldots a^{\alpha_r}\) form a decreasing sequence. Then for \(X = A_1^{x_1} A_2^{x_2} \ldots A_r^{x_r}\) to satisfy the equation \Go{en-q-F17-9-1}{(1.)}, it is necessary and sufficient that, if \(\alpha_{\lambda} > \alpha \geq \alpha_{\lambda+1}\), \(x_1\) be divisible by \(a^{\alpha_1-\alpha}, \ldots x_{\lambda}\) by \(a^{\alpha_{\lambda}-\alpha}\). Suppose first that \(\alpha\) is equal to none of the numbers \Go{en-q-F17-9-2}{(2.)}, so that \(\alpha_{\lambda} > \alpha > \alpha_{\lambda+1}\); then, if we set\FA{q-F17-9-4}
\[A_1^{\frac{x_1}{a}} A_2^{\frac{x_2}{a}} \ldots A_{\lambda}^{\frac{x_{\lambda}}{a}} = U,\tag{4.}\]
we have \(X^{a^{\alpha-1}} = U^{a^{\alpha}}\), and hence the equation \Go{en-q-F17-9-1}{(1.)} has no primitive root. If, on the other hand, \(\alpha = \alpha_{\lambda+1} = \cdots = \alpha_{\mu}\) and \(\alpha_{\lambda} > \alpha > \alpha_{\mu+1}\), then \(A_{\lambda+1}, \ldots A_{\mu}\) form a complete system of independent primitive roots of the equation \Go{en-q-F17-9-1}{(1.)}. For if \(A_{\lambda+1}^{x_{\lambda+1}} \ldots A_{\mu}^{x_{\mu}} = U^{a^{\alpha}}\) and \(U = A_1^{u_1} \ldots A_r^{u_r}\), then \(U^{a^{\alpha}} = A_1^{u_1 a^{\alpha}} \ldots A_{\lambda}^{u_{\lambda} a^{\alpha}}\), and so \(A_1^{-u_1 a^{\alpha}} \ldots A_{\lambda}^{-u_{\lambda} a^{\alpha}} A_{\lambda+1}^{x_{\lambda+1}} \ldots A_{\mu}^{x_{\mu}} = E\). Therefore, because the elements of a reduced basis are independent, \(A_{\lambda+1}^{x_{\lambda+1}}, \ldots A_{\mu}^{x_{\mu}}\) must each be equal to \(E\). Finally, if \(X = A_1^{x_1} \ldots A_r^{x_r}\) is any root of the equation \Go{en-q-F17-9-1}{(1.)}, then, in the notation \NFolio{F17}{249}\Go{en-q-F17-9-4}{(4.)}, \(X^{a^{\alpha-1}} A_{\lambda+1}^{-a^{\alpha-1}x_{\lambda+1}} \ldots A_{\mu}^{-a^{\alpha-1}x_{\mu}} = U^{a^{\alpha}}\), and consequently \(X\) is not independent of \(A_{\lambda+1}, \ldots A_{\mu}\). --- We therefore get every reduced basis of a primary group \(\mathfrak{A}\) by finding, in every possible way, a complete system of primitive elements.

A group \(\mathfrak{H}\) of order \(a^\pi f\), where \(f\) is not divisible by the prime number \(a\), can be decomposed, and in only one way, into two groups \(\mathfrak{A}\) and \(\mathfrak{F}\) of orders \(a^\pi\) and \(f\). A primitive root, or a complete system of independent primitive roots, of the equation \Go{en-q-F17-9-1}{(1.)} in the group \(\mathfrak{A}\) is also one in the group \(\mathfrak{H}\). Accordingly, the developments above, together with the discussion in \Go{en-F17-s3}{§ 3}, \Go{en-F17-s3}{3}, yield the following theorems, in which \(a\) denotes a prime number:

I. \emph{Every complete system of independent primitive roots of the equation \(X^k = E\) in a group consists of equally many elements.}

II. \emph{If \(k\) is not an invariant of the group \(\mathfrak{H}\), then the equation \(X^k = E\) has no primitive root in that group.}

III. \emph{If in one complete system of invariants of a group \(\varkappa\) invariants are equal to \(k\), and in no such system more than \(\varkappa\) are equal to \(k\), then the equation \(X^k = E\) has exactly \(\varkappa\) independent primitive roots in the group.}

IV. \emph{The elements of a reduced basis of a group that belong to the exponent \(k\) are independent primitive roots of the equation \(X^k = E\) in the group.}

V. \emph{A group in which the equation \(X^k = E\) has one or more independent primitive roots can be decomposed into two groups, for one of which those roots form a reduced basis.}

VI. \emph{The number of independent primitive roots of the equation \(X^{a^{\alpha}} = E\) is equal to the number of primary invariants of the group that are equal to \(a^{\alpha}\).}

VII. \emph{The elements of a reduced basis of a primary group that belong to the exponent \(a^{\alpha}\) form a complete system of independent primitive roots of the equation \(X^{a^{\alpha}} = E\) in the group.}

VIII. \emph{If \(\alpha_1 = \alpha_2 = \cdots = \alpha_{\xi} > \alpha_{\xi+1} = \cdots = \alpha_{\eta} > \alpha_{\eta+1} = \cdots = \alpha_{\zeta} > \alpha_{\zeta+1} \cdots\) are the exponents of the invariants \(a^{\alpha_1}, \ldots a^{\alpha_r}\) of a primary group, \NFolio{F17}{250}and if} \emph{\(A_1,\penalty300  A_2,\penalty300  \ldots A_{\xi}\) are any \(\xi\) independent primitive roots of the equation \(X^{a^{\alpha_{\xi}}} = E\), \(A_{\xi+1}, \ldots A_{\eta}\) any \(\eta - \xi\) such roots of the equation \(X^{a^{\alpha_{\eta}}} = E\), and so on, then \(A_1,\penalty300  A_2,\penalty300  \ldots A_r\) form a normal basis of the group.}

\Head{\SecMark{F17-s10}{§ 10. The associated bilinear forms of a group}§ 10. The associated bilinear forms of a group.}
If the elements \(A_1, A_2 \ldots A_n\) form a basis of the group \(\mathfrak{H}\), if \(s_{\delta\beta}\) \((\delta,\penalty300  \beta = 1,\penalty300  2 \ldots n)\) are any \(n^2\) integers whose determinant is equal to \(\pm 1\), and if \(q_{\beta\delta}\) is the coefficient of \(s_{\delta\beta}\) in the determinant \(\pm |s_{\delta\beta}| = 1\), then each of the two systems of \(n\) equations\FA{q-F17-10-1}
\[B_{\delta} = A_1^{s_{\delta 1}} A_2^{s_{\delta 2}} \ldots A_n^{s_{\delta n}}, \quad A_{\beta} = B_1^{q_{\beta 1}} B_2^{q_{\beta 2}} \ldots B_n^{q_{\beta n}}\tag{1.}\]
is a consequence of the other, and therefore \(B_1, B_2 \ldots B_n\) likewise form a basis of \(\mathfrak{H}\).

If
\[v_1 = a_{\alpha 1}, \; v_2 = a_{\alpha 2} \ldots, \; v_n = a_{\alpha n} \qquad (\alpha = 1, 2 \ldots m)\]
are several solutions of the equation\FA{q-F17-10-2}
\[A_1^{v_1} A_2^{v_2} \ldots A_n^{v_n} = E, \tag{2.}\]
then it is also satisfied by all numbers that are represented by the linear forms\FA{q-F17-10-3}
\[v_1 = \sum a_{\alpha 1} x_{\alpha}, \; v_2 = \sum a_{\alpha 2} x_{\alpha} \ldots v_n = \sum a_{\alpha n} x_{\alpha}\tag{3.}\]
as \(x_1, x_2 \ldots x_m\) run independently of one another through all positive and negative integers; and the numbers \(a_{\alpha\beta}\) can be chosen in infinitely many ways so that the linear forms \Go{en-q-F17-10-3}{(3.)} represent all solutions of the equation \Go{en-q-F17-10-2}{(2.)} (one special way, in which \(a_{\alpha\beta}\) is different from zero for \(\alpha = \beta\) and equal to zero for \(\alpha < \beta\), we have set out in \Go{en-F17-s5}{§ 5}). We then say that the \(n\) linear forms \Go{en-q-F17-10-3}{(3.)} \emph{belong} to the basis \(A_1, A_2 \ldots A_n\).

I. \emph{\(n\) linear forms that belong to a basis of \(n\) elements are independent of one another.}

For an equation \(k_1 v_1 + k_2 v_2 + \cdots + k_n v_n = 0\) with constant coefficients cannot hold unless these coefficients all vanish. Indeed, if \(A_{\beta}\) belongs to the exponent \(l_{\beta}\), then we satisfy \NFolio{F17}{251}the equation \Go{en-q-F17-10-2}{(2.)} by setting \(v_{\beta} = l_{\beta}\) and, if \(\delta\) is different from \(\beta\), \(v_{\delta} = 0\). Hence we must have \(k_{\beta} l_{\beta} = 0\) and, because \(l_{\beta}\) is different from zero, \(k_{\beta} = 0\). From the independence of the linear forms \Go{en-q-F17-10-3}{(3.)} it follows that \(m \geq n\), and that the determinants of order \(n\) that can be formed from the coefficients of the forms do not all vanish.

If \(p_{\gamma\alpha}\) \((\gamma,\penalty300  \alpha = 1,\penalty300  2 \ldots m)\) are any \(m^2\) integers whose determinant is equal to \(\pm 1\), and if \(r_{\alpha\gamma}\) is the coefficient of \(p_{\gamma\alpha}\) in the determinant \(\pm |p_{\gamma\alpha}| = 1\), then each of the two systems of \(m\) equations\FA{q-F17-10-4}
\[x_{\alpha} = p_{1\alpha} x'_1 + p_{2\alpha} x'_2 + \cdots + p_{m\alpha} x'_m, \; x'_{\gamma} = r_{1\gamma} x_1 + r_{2\gamma} x_2 + \cdots + r_{m\gamma} x_m\tag{4.}\]
is a consequence of the other. So if the linear forms \Go{en-q-F17-10-3}{(3.)} are carried by the substitutions \Go{en-q-F17-10-4}{(4.)} into\FA{q-F17-10-5}
\[w_1 = \sum c_{\gamma 1} x'_{\gamma}, \; w_2 = \sum c_{\gamma 2} x'_{\gamma} \ldots w_n = \sum c_{\gamma n} x'_{\gamma},\tag{5.}\]
then every system of values that is represented by one of the two systems of linear forms \Go{en-q-F17-10-3}{(3.)} and \Go{en-q-F17-10-5}{(5.)} can also be represented by the other. It can be shown that, conversely, any two systems of linear forms that represent exactly the same systems of values can always be transformed into each other by unimodular substitutions\Fn{Here both systems must be regarded as depending on equally many variables; so if one of them in reality contains fewer, we must imagine that the coefficients of the missing variables are equal to zero.}. If we therefore call all systems of forms into which a given system can be transformed by unimodular substitutions a \emph{class of equivalent systems of forms}, we have the theorem:

II. \emph{The systems of \(n\) linear forms that belong to a basis of \(n\) elements are all the individuals of a class of equivalent systems of forms.}

If \(A_1, A_2 \ldots A_n\) form any basis of the group \(\mathfrak{H}\), and if \Go{en-q-F17-10-3}{(3.)} are any \(n\) linear forms that belong to this basis, then the bilinear form
\[A = \sum a_{\alpha\beta} x_{\alpha} y_{\beta}\]
in the \(m\) variables \(x_1, x_2 \ldots x_m\) and the \(n\) variables \(y_1, y_2 \ldots y_n\) is called a bilinear \NFolio{F17}{252}form \emph{belonging} to the group \(\mathfrak{H}\) (\emph{associated} with it or \emph{adjoint} to it). The derivatives of such a form,\FA{q-F17-10-6}
\[v_1 = \frac{\partial A}{\partial y_1}, \quad v_2 = \frac{\partial A}{\partial y_2} \cdots v_n = \frac{\partial A}{\partial y_n},\tag{6.}\]
form a system of linear forms that belongs to a certain basis of the group \(\mathfrak{H}\) consisting of \(n\) elements. By Theorem I, the rank of the form \(A\) is equal to \(n\).

III. \emph{If an associated bilinear form of a group contains \(m\) variables of the one set and \(n\) of the other set, then the rank of the form is equal to the smaller of the two numbers \(m\) and \(n\).}

If the variables \(x_{m+1},\penalty300  x_{m+2} \ldots [y_{n+1},\penalty300  y_{n+2} \ldots]\) are independent of \(x_1, x_2 \ldots x_m\) \([y_1, y_2 \ldots y_n]\), then \(A + x_{m+1} y_{n+1} + x_{m+2} y_{n+2} + \cdots\) is also a form belonging to the group \(\mathfrak{H}\); for its derivatives with respect to the variables \(y\) belong to the basis \(A_1,\penalty300  A_2 \ldots A_n,\penalty300  E,\penalty300  E \ldots\) of the group \(\mathfrak{H}\).

Let the bilinear form \(A\) be carried by the unimodular substitutions\Fn{Here it does not matter whether the variables \(x_{\alpha}\) of the substitution \Go{en-q-F17-10-7}{(7.)} all occur in \(A\) or not; on the other hand, no more than \(n\) variables \(y_{\beta}\) may occur in the substitution.}\FA{q-F17-10-7}
\[x_{\alpha} = \sum\limits_{\gamma} p_{\gamma\alpha} x'_{\gamma}, \; y_{\beta} = \sum\limits_{\delta} q_{\beta\delta} y'_{\delta}\tag{7.}\]
into the bilinear form
\[B = \sum b_{\gamma\delta} x'_{\gamma} y'_{\delta}.\]
Then the derivatives\FA{q-F17-10-8}
\[v'_1 = \frac{\partial B}{\partial y'_1}, \quad v'_2 = \frac{\partial B}{\partial y'_2} \cdots v'_n = \frac{\partial B}{\partial y'_n}\tag{8.}\]
of the form \(B\) are connected with the derivatives \Go{en-q-F17-10-6}{(6.)} of the form \(A\) by the equations
\[\begin{aligned} v'_1 &= \sum q_{\beta 1} v_{\beta}, & v'_2 &= \sum q_{\beta 2} v_{\beta} \ldots & v'_n &= \sum q_{\beta n} v_{\beta} \\ v_1 &= \sum s_{\delta 1} v'_{\delta}, & v_2 &= \sum s_{\delta 2} v'_{\delta} \ldots & v_n &= \sum s_{\delta n} v'_{\delta};\end{aligned}\]
hence the linear forms \Go{en-q-F17-10-8}{(8.)} represent all solutions of the equation
\[B_1^{v'_1} B_2^{v'_2} \ldots B_n^{v'_n} = E,\]
where the elements \(B_{\delta}\) are defined by the equations \Go{en-q-F17-10-1}{(1.)} and so likewise form a basis of the group \(\mathfrak{H}\). So if we call all bilinear forms \NFolio{F17}{253}into which a particular form can be transformed by unimodular substitutions a class of equivalent forms, and if the form \(A\) (depending on \(n\) variables \(y\)) belongs to the group \(\mathfrak{H}\), then every form \(B\) equivalent to \(A\) (and depending on no more than \(n\) variables \(y\)) also belongs to the group \(\mathfrak{H}\).

Now if \(e_\delta\) is the \(\delta\)th elementary divisor\Fn{If \(d_{n-\lambda+1}\) is the greatest common divisor of the determinants of order \(\lambda\) of \(A\), then \(d_\lambda : d_{\lambda+1} = e_\lambda\) is called the \(\lambda\)th elementary divisor of the form \(A\).} of the form \(A\), then this form can be carried by unimodular substitutions into
\[H = e_1 x_1 y_1 + e_2 x_2 y_2 + \cdots + e_n x_n y_n.\]
If \(H_1, H_2 \ldots H_n\) is the corresponding basis of \(\mathfrak{H}\), then the equation\FA{q-F17-10-9}
\[H_1^{v_1} H_2^{v_2} \ldots H_n^{v_n} = E\tag{9.}\]
can hold only when, and must hold always when, \(v_1 = e_1 x_1\), \(v_2 = e_2 x_2 \ldots v_n = e_n x_n\), that is, when \(v_1\) is divisible by \(e_1\), \(v_2\) by \(e_2 \ldots\), \(v_n\) by \(e_n\). Therefore \(H_\delta\) belongs to the exponent \(e_\delta\), and the equation \Go{en-q-F17-10-9}{(9.)} requires that each factor of the left-hand side be by itself equal to \(E\). If \(e_r > 1\) and \(e_{r+1} = 1\), and if \(r < n\), then also \(e_{r+2} = \cdots = e_n = 1\), and \(H_{r+1}, H_{r+2} \ldots H_n\) belong to the exponent 1, and so are equal to \(E\). Hence the elements \(H_1, H_2 \ldots H_r\) already form a basis of the group \(\mathfrak{H}\) by themselves, and indeed, since they are independent of one another, and since \(e_\varrho\) is divisible by \(e_{\varrho+1}\) and \(e_r > 1\), a normal basis.

With this, the fundamental theorem of Mr. \emph{Schering} derived in \Go{en-F17-s6}{§ 6} is proved anew. Since, further, it was shown in \Go{en-F17-s7}{§ 7} that the numbers \(e_1, e_2 \ldots e_r\) have the same values for every normal basis, we have the theorem:

IV. \emph{The elementary divisors of every bilinear form that belongs to a group are, so far as they are different from 1, the normal invariants of the group.}

Since two bilinear forms that have the same rank and the same elementary divisors are always equivalent, it follows from this (\emph{Frobenius}, this Journal, vol. 86, p. 159):

\NFolio{F17}{254}V. \emph{All bilinear forms of the same rank that belong to a group are equivalent.}

The bilinear forms of rank \(n\) that belong to a group are thus all those individuals of a class of equivalent bilinear forms that depend on \(n\) variables \(y\).

From the theorems developed on pages 177--179 of this volume it follows that
\[(k, \mathfrak{H}) = (k, A)\]
if \(A\) is any bilinear form that belongs to the group \(\mathfrak{H}\).

\Head{\SecMark{F17-s11}{§ 11. The residues of the powers of rational integers with respect to a composite modulus}§ 11. The residues of the powers of rational integers with respect to a composite modulus.}
We want to apply the theory of groups to the theory of power residues for a composite modulus
\[M = 2^\mu P P' P'' \ldots,\]
where \(P,\penalty300  P',\penalty300  P'' \ldots\) are certain powers of distinct odd prime numbers. If the number of these is equal to \(\pi\), let \(n = \pi\) if \(\mu = 0\) or \(1\), \(n = \pi + 1\) if \(\mu = 2\), and \(n = \pi + 2\) if \(\mu > 2\). Further, let\FA{q-F17-11-1}
\[g_1, g_2 \ldots g_n\tag{1.}\]
be the numbers \(\varphi(P),\penalty300  \varphi(P'),\penalty300  \varphi(P'') \ldots\) and in addition, if \(\mu = 2\), the number \(\varphi(4) = 2 (= g_1)\), and if \(\mu > 2\), the two numbers \(2 (= g_1)\) and \(2^{\mu-2} (= g_2)\). If \(g_\varrho = \varphi(P)\), then, since \(P\) and \(\frac{M}{P}\) are relatively prime numbers, we can find a number \(G_\varrho\) that is congruent to a primitive root of \(P\) \(\pmod{P}\) and to the number 1 \(\left(\text{mod. } \frac{M}{P}\right)\). If \(\mu = 2\), let \(G_1 \equiv 3 \pmod{4}\) and \(G_1 \equiv 1 \left(\text{mod. } \frac{M}{4}\right)\). If \(\mu > 2\), let \(G_2 \equiv 3\) or \(5 \pmod{8}\) and \(G_2 \equiv 1 \left(\text{mod. } \frac{M}{2^\mu}\right)\); then \(G_2^{2^{\mu-3}} = G\) is one of the four distinct roots \(\pm 1\), \(2^{\mu-1} \pm 1\) of the congruence \(X^2 \equiv 1 \pmod{2^\mu}\). (If \(\mu = 3\), then \(G \equiv G_2\); if \(\mu > 3\), then \(G \equiv 2^{\mu-1} + 1\).) If \(G'\) is one of the two \NFolio{F17}{255}roots different from 1 and \(G\), let \(G_1 \equiv G' \pmod{2^\mu}\) and \(G_1 \equiv 1 \left(\text{mod. } \frac{M}{2^\mu}\right)\). (Cf. \emph{Gauss}, D. A. 90.)

Since \(G_\varrho^{g_\varrho} \equiv 1 \pmod{P}\) and \(G_\varrho \equiv 1 \left(\text{mod. } \frac{M}{P}\right)\), we have \(G_\varrho^{g_\varrho} \equiv 1 \pmod{M}\). Conversely, if \(G_\varrho^v \equiv 1 \pmod{M}\), then also \(G_\varrho^v \equiv 1 \pmod{P}\), and therefore \(v\) is divisible by \(g_\varrho\). Consequently \(G_\varrho \pmod{M}\) belongs to the exponent \(g_\varrho\). Likewise, if \(\mu > 1\), \(G_1\) belongs to the exponent 2, and if \(\mu > 2\), \(G_2\) belongs to the exponent \(2^{\mu-2}\).

We assert further that the elements \(G_1,\penalty300  G_2,\penalty300  \ldots G_n\) are independent of one another. For if\FA{q-F17-11-2}
\[G_1^{v_1} G_2^{v_2} \ldots G_n^{v_n} \equiv 1 \pmod{M}, \tag{2.}\]
then the same congruence holds \(\pmod{P}\). But because \(G_1, G_2 \ldots G_n\), with the exception of \(G_\varrho\), are congruent to \(1 \pmod{P}\), we have \(G_\varrho^{v_\varrho} \equiv 1 \pmod{P}\), and because \(G_\varrho \equiv 1 \left(\text{mod. } \frac{M}{P}\right)\), we have \(G_\varrho^{v_\varrho} \equiv 1 \pmod{M}\). Hence the congruence \Go{en-q-F17-11-2}{(2.)} reduces, if \(\mu = 2\), to \(G_1^{v_1} \equiv 1 \pmod{M}\), and if \(\mu > 2\), to \(G_1^{v_1} G_2^{v_2} \equiv 1 \pmod{M}\). In the latter case we also have \(G_1^{v_1} G_2^{v_2} \equiv 1 \pmod{2^\mu}\). If we square both sides, we get, since \(G_1^2 \equiv 1 \pmod{2^\mu}\), \(G_2^{2v_2} \equiv 1 \pmod{2^\mu}\). Therefore \(2v_2\) is divisible by \(2^{\mu-2}\), and so \(v_2 = -2^{\mu-3} v\). Hence \(G_1^{v_1} \equiv G^v \pmod{2^\mu}\). Now if \(v_1\) were odd, we would have \(G_1^{v_1} \equiv G_1 \equiv G^v \pmod{2^\mu}\). But since, by the congruence \(G^2 \equiv 1 \pmod{2^\mu}\), \(G^v\) can be congruent only to one of the two numbers 1 or \(G\), and \(G_1\) is assumed to be different from both of these, \(v_1\) cannot be odd. But if \(v_1\) is even, then \(G_1^{v_1} \equiv 1 \pmod{2^\mu}\), and so also \(\pmod{M}\), and hence the congruence \Go{en-q-F17-11-2}{(2.)} reduces to \(G_2^{v_2} \equiv 1 \pmod{M}\).

Since, consequently, \(G_1, G_2 \ldots G_n\) are independent, and since \(G_\varrho\) belongs to the exponent \(g_\varrho\), the expression \(X = G_1^{x_1} G_2^{x_2} \ldots G_n^{x_n}\), when \(x_1, x_2 \ldots x_n\) run through all integers, represents \(g_1 g_2 \ldots g_n = \varphi(M) = h\) classes of numbers, that is, all those that are distinct \(\pmod{M}\) and relatively prime to \(M\). Therefore \(G_1, G_2 \ldots G_n\) form a reduced basis of the group \(\mathfrak{H}\) formed by these \(h\) classes of numbers, and \(g_1, g_2 \ldots g_n\) form a complete system of invariants of this group (\Go{en-F17-s8}{§ 8}). Since these numbers are all divisible by 2, the rank of the group \(\mathfrak{H}\) is equal to \(n\). If \(d_{n-\lambda+1}\) is \NFolio{F17}{256}the greatest common divisor of the products of any \(\lambda\) of the numbers \Go{en-q-F17-11-1}{(1.)}, then, by \Go{en-F17-s8}{§ 8}, \(\frac{d_\lambda}{d_{\lambda+1}} = e_\lambda\) \((d_n = e_n)\) is the \(\lambda\)th elementary divisor of \(h\)\Fn{Examples on which this rule can be confirmed are found in \emph{Cayley, Specimen table \(M \equiv a^\alpha b^\beta \pmod{N}\) for any Prime or Composite Modulus, Quart. Journ. X. p.} 95--96.}. If \(s_\lambda\) is the greatest common divisor of \(k\) and \(g_\lambda\), then
\[|k, \mathfrak{H}| = s_1 s_2 \ldots s_n\]
is the number of distinct roots of the congruence \(X^k \equiv 1 \pmod{M}\), and
\[(k, \mathfrak{H}) = \frac{h}{s_1 s_2 \ldots s_n}\]
is the number of distinct \(k\)th power residues \(\pmod{M}\); for example, \(|2, \mathfrak{H}| = 2^n\). The number of numbers that belong to the exponent \(k = a^\alpha b^\beta c^\gamma \ldots\) is
\[|k, \mathfrak{H}| \, \Pi (1 - a^{-\psi(\alpha)}),\]
where \(\psi(\alpha)\) tells how many of the numbers \Go{en-q-F17-11-1}{(1.)} are divisible by \(a^\alpha\). If, for example, \(k = e_1\), then, since \(e_1\) is the least common multiple of the numbers \Go{en-q-F17-11-1}{(1.)}, \(|k, \mathfrak{H}| = g_1 g_2 \ldots g_n = h\), and \(\psi(\alpha)\) is at least 1. Therefore the number of numbers that belong to the exponent \(e_1\) is \(\geq h \, \Pi \left(1 - \frac{1}{a}\right) = \varphi(h) = \varphi(\varphi(M))\).

Finally, we want to show that there are groups that have arbitrarily prescribed invariants \(e_1, e_2 \ldots e_n\). Since an arithmetic progression whose initial term and difference are relatively prime contains infinitely many prime numbers, we can determine \(n\) distinct odd prime numbers \(p_1, p_2 \ldots p_n\) that satisfy the congruences \(p_\nu \equiv 1 \pmod{e_\nu}\) \((\nu = 1, 2 \ldots n)\). If then \(M = p_1 p_2 \ldots p_n\), and if \(G_1, G_2 \ldots G_n\) have the same meaning for this modulus as above, and if we set \(H_\nu \equiv G_\nu^{\frac{p_\nu-1}{e_\nu}} \pmod{M}\), then the group with the basis \(H_1, H_2 \ldots H_n\) has the invariants \(e_1, e_2 \ldots e_n\).

\Head{\SecMark{F17-s12}{§ 12. The residues of the powers of complex integers}§ 12. The residues of the powers of complex integers.}
To illustrate the theory of groups by a second example, we consider an order \(\mathfrak{o}\) of the integers of an algebraic \NFolio{F17}{257}field of degree \(n\)\Fn{On the concepts and theorems that we use here, compare the works of Mr. \emph{Dedekind}: \emph{Vorlesungen über Zahlentheorie \textup{[Lectures on Number Theory]} von Lejeune-Dirichlet}, 2nd ed., Supplem. 10; \emph{Sur la théorie des nombres entiers algébriques} \textup{[On the Theory of Algebraic Integers]} (\emph{Darboux}, bulletin 1\textsuperscript{re} sér. t. XI et 2\textsuperscript{e} sér. t. I); \emph{Ueber die Anzahl der Idealklassen in den verschiedenen Ordnungen eines endlichen Körpers} \textup{[On the Number of Ideal Classes in the Different Orders of a Field of Finite Degree]}, Braunschweig 1877.}. Let \(\mathfrak{p}\) be a prime ideal of degree \(f\) in \(\mathfrak{o}\), so that, if \(p\) is the smallest rational integer divisible by \(\mathfrak{p}\), \(N(\mathfrak{p})=p^f\). Here we restrict ourselves to the case that \(p>2\) and is not divisible by \(\mathfrak{p}^2\). (The latter happens only when the prime number \(p\) divides the discriminant of the field.)

If \(A\) and \(B\) are numbers of the order \(\mathfrak{o}\) and \(A-B=P\), then by the binomial theorem \(A^p\equiv B^p+P^p\pmod{p}\), and so also \(\pmod{\mathfrak{p}}\). If \(P\) is not divisible by \(\mathfrak{p}\), then \(P^p\) is not divisible by \(\mathfrak{p}\) either. Repeated application of this argument gives the theorem:

I. \emph{If \(A-B\) is not divisible by \(\mathfrak{p}\), then \(A^{p^\mu}-B^{p^\mu}\) is not divisible by \(\mathfrak{p}\) either.}

If \(A-B=P\), then
\[A^m=B^m+mB^{m-1}P+\frac{m(m-1)}{1\ldotp 2}B^{m-2}P^2+\cdots+P^m.\]
If \(P\) is exactly divisible by \(\mathfrak{p}^\lambda\) (that is, by \(\mathfrak{p}^\lambda\) and not by \(\mathfrak{p}^{\lambda+1}\)), where \(\lambda>0\), and if \(A\) and \(B\) are not divisible by \(\mathfrak{p}\), then, if \(m\) is not divisible by \(p\),
\[A^m\equiv B^m\pmod{\mathfrak{p}^\lambda}\text{ and }A^m\equiv B^m+mB^{m-1}P\pmod{\mathfrak{p}^{\lambda+1}}\]
therefore \(A^m-B^m\) is divisible by \(\mathfrak{p}^\lambda\), but not by \(\mathfrak{p}^{\lambda+1}\). If, on the other hand, \(m=p\), then
\[A^p\equiv B^p\pmod{\mathfrak{p}^{\lambda+1}}\text{ and }A^p\equiv B^p+pB^{p-1}P\pmod{\mathfrak{p}^{\lambda+2}}\]
therefore \(A^p-B^p\) is divisible by \(\mathfrak{p}^{\lambda+1}\), but not by \(\mathfrak{p}^{\lambda+2}\) (this would not be correct if \(p=2\) or were divisible by \(\mathfrak{p}^2\)). By applying this argument repeatedly and combining it with the previous one, we get the theorem:

II. \emph{If \(A-B\) is exactly divisible by \(\mathfrak{p}^\lambda\) \((\lambda>0)\), while \(A\) and \(B\) are not divisible by \(\mathfrak{p}\), and if \(m\) is exactly divisible by \(p^\mu\), then \(A^m-B^m\) is exactly divisible by \(\mathfrak{p}^{\lambda+\mu}\).}

\NFolio{F17}{258}Every number \(A\) of the order \(\mathfrak{o}\) that is not divisible by \(\mathfrak{p}\) satisfies the congruence \(A^{p^f-1}\equiv 1\pmod{\mathfrak{p}}\). By Theorem II, therefore, \(A^{(p^f-1)p^{\mu-1}}\equiv 1\pmod{\mathfrak{p}^\mu}\). Further, there are numbers \(B\) of the order \(\mathfrak{o}\) that belong \(\pmod{\mathfrak{p}}\) to the exponent \(p^f-1\), primitive roots of the prime ideal \(\mathfrak{p}\). Among the numbers \(A\) that satisfy the congruence \(A\equiv B\pmod{\mathfrak{p}}\), there are also some for which \(A^{p^f-1}-1\) is not divisible by \(\mathfrak{p}^2\). For if \(B\) itself does not fulfill this condition, and if \(P\) is divisible by \(\mathfrak{p}\), but not by \(\mathfrak{p}^2\), then it is satisfied by \(A=B+P\). For we have
\[\begin{aligned}(B+P)^{p^f-1}-1&=B^{p^f-1}-1+(p^f-1)B^{p^f-2}P+\binom{p^f-1}{2}B^{p^f-3}P^2+\cdots\\&\equiv(p^f-1)B^{p^f-2}P\pmod{\mathfrak{p}^2},\end{aligned}\]
and hence this number is not divisible by \(\mathfrak{p}^2\).

Now if \(A\) is a primitive root of \(\mathfrak{p}\) for which \(A^{p^f-1}-1\) is exactly divisible by \(\mathfrak{p}\), then \(A^{(p^f-1)p^\lambda}-1\) is exactly divisible by \(\mathfrak{p}^{\lambda+1}\), and so is divisible by \(\mathfrak{p}^\mu\) if and only if \(\lambda\geq\mu-1\). Therefore \((p^f-1)p^{\mu-1}\) is divisible by the exponent \(e\) to which \(A\) belongs with respect to the modulus \(\mathfrak{p}^\mu\). Further, this exponent \(e\) is divisible by \(p^f-1\), since \(A^e\equiv 1\pmod{\mathfrak{p}^\mu}\), and so also \(\pmod{\mathfrak{p}}\), and since \(A\) is a primitive root of \(\mathfrak{p}\). Hence \(e=(p^f-1)d\), where \(d\) is a divisor of \(p^{\mu-1}\), so a power of \(p\), and consequently equal to \(p^{\mu-1}\). Accordingly, \(A\) belongs to the exponent \((p^f-1)p^{\mu-1}\) for the modulus \(\mathfrak{p}^\mu\). Conversely, as is easy to prove, if the element \(A\) belongs to the exponent \((p^f-1)p^{\mu-1}\) for the modulus \(\mathfrak{p}^\mu\), it must be a primitive root of \(\mathfrak{p}\) for which \(A^{p^f-1}-1\) is not divisible by \(\mathfrak{p}^2\).

The number of classes of numbers that are incongruent \(\pmod{\mathfrak{p}^\mu}\) and relatively prime to \(\mathfrak{p}^\mu\) is equal to
\[h=(p^f-1)p^{(\mu-1)f}.\]
They form a group \(\mathfrak{H}\); let its rank be \(r\) and its normal invariants \(e_1, e_2\ldots e_r\). The greatest exponent to which any number of \(\mathfrak{H}\) belongs is equal to
\[e_1=(p^f-1)p^{\mu-1}.\]
Now since \(e_1e_2\ldots e_r=h\), it follows that
\[e_2e_3\ldots e_r=p^{(\mu-1)(f-1)},\]
\NFolio{F17}{259}and so \(e_\varrho\) \((\varrho>1)\) is a power of \(p\) whose exponent, because \(e_\varrho\) divides \(e_1\), is less than or equal to \(\mu-1\).

If \(X-1\) is not divisible by \(\mathfrak{p}\), then \(X^p-1\) is not divisible by \(\mathfrak{p}\) either; if \(X-1\) is exactly divisible by \(\mathfrak{p}^{\mu-\lambda}\) \((\mu>\lambda)\), then \(X^p-1\) is exactly divisible by \(\mathfrak{p}^{\mu-\lambda+1}\); therefore, for \(X^p-1\) to be divisible by \(\mathfrak{p}^\mu\) \((\mu>1)\), it is necessary and sufficient that \(X-1\) be divisible by \(\mathfrak{p}^{\mu-1}\). The number of numbers \(Y\) that are divisible by \(\mathfrak{p}^{\mu-1}\) and incongruent \(\pmod{\mathfrak{p}^\mu}\) is equal to
\[(\mathfrak{p}^{\mu-1},\mathfrak{p}^\mu)=\frac{N(\mathfrak{p}^\mu)}{N(\mathfrak{p}^{\mu-1})}=N(\mathfrak{p})=p^f.\]
The number of numbers incongruent \(\pmod{\mathfrak{p}^\mu}\) that are \(\equiv 1\pmod{\mathfrak{p}^{\mu-1}}\) is therefore also equal to \(p^f\), and consequently the congruence \(X^p-1\equiv 0\pmod{\mathfrak{p}^\mu}\) has exactly \(p^f\) incongruent roots. But since \(e_r\) is divisible by \(p\), this congruence must, by \Go{en-F17-s7}{§ 7}, have \(p^r\) distinct roots, and consequently \(r=f\). Accordingly,
\[e_2e_3\ldots e_r=(p^{\mu-1})^{r-1},\ e_\varrho\leq p^{\mu-1}\ (\varrho>1).\]
So if the invariant \(e_\varrho<p^{\mu-1}\) for even a single value of \(\varrho\), that equation could not hold. The group \(\mathfrak{H}\) is therefore of rank \(f\), and its invariants are\FA{q-F17-12-1}
\[e_1=(p^f-1)p^{\mu-1},\ e_2=p^{\mu-1}\ldots e_f=p^{\mu-1}.\tag{1.}\]

Without using the general theory of groups, we can also derive this result as follows (cf. \emph{Lejeune-Dirichlet}, Untersuchungen über die Theorie der complexen Zahlen \textup{[Investigations on the Theory of Complex Numbers]}, \Go{en-F17-s2}{§ 2}; Abh. der Berl. Akad. 1841). The number of numbers that are divisible by \(\mathfrak{p}\) and incongruent \(\pmod{\mathfrak{p}^2}\) is equal to \((\mathfrak{p},\mathfrak{p}^2)=p^f\). Let \(P_1\) be such a number not divisible by \(\mathfrak{p}^2\), and \(x\) a rational integer; then for \(xP_1\) to be divisible by \(\mathfrak{p}^2\), it is necessary and sufficient that \(x\) be divisible by \(\mathfrak{p}\), and so also by \(p\), because \(p\) is the smallest rational number that \(\mathfrak{p}\) divides. The congruence \(xP_1\equiv yP_1\pmod{\mathfrak{p}^2}\) consequently holds if and only if \(x\equiv y\pmod{p}\). So if \(x\) runs through all rational integers, \(xP_1\) represents exactly \(p\) numbers that are incongruent \(\pmod{\mathfrak{p}^2}\), and we get them by letting \(x\) run \NFolio{F17}{260}through a complete residue system \(\pmod{p}\). If \(f = 1\), these are all the classes of numbers that are divisible by \(\mathfrak{p}\) and incongruent \(\pmod{\mathfrak{p}^2}\). But if \(f > 1\), let \(P_2\) be a further number of this kind. Then the congruence \(x_1 P_1 + x_2 P_2 \equiv 0 \pmod{\mathfrak{p}^2}\) can hold only if \(x_1\) and \(x_2\) are both divisible by \(p\). For if \(x_2\) were not divisible by \(p\), and \(x_2 a + 1 \equiv 0 \pmod{p}\), then we would also have \(0 \equiv a x_1 P_1 + a x_2 P_2 \equiv a x_1 P_1 - P_2 \pmod{\mathfrak{p}^2}\), whereas \(P_2\) is, after all, not of the form \(x P_1\). Hence \(x_2\) is divisible by \(p\), so \(x_1 P_1 \equiv - x_2 P_2 \equiv 0 \pmod{\mathfrak{p}^2}\), and therefore \(x_1\) is also divisible by \(p\). So if each of the numbers \(x_1\), \(x_2\) runs through a complete residue system \(\pmod{p}\), the expression \(x_1 P_1 + x_2 P_2\) represents exactly \(p^2\) numbers that are divisible by \(\mathfrak{p}\) and incongruent \(\pmod{\mathfrak{p}^2}\). If \(f > 2\), let \(P_3\) be a further such number that is not contained in this form, and so on. In this way we arrive at a system of \(f\) numbers \(P_1, P_2 \ldots P_f\), divisible by \(\mathfrak{p}\) but not by \(\mathfrak{p}^2\), between which the relation
\[x_1 P_1 + x_2 P_2 + \ldots + x_f P_f \equiv 0 \pmod{\mathfrak{p}^2}\]
can hold only if \(x_1, x_2 \ldots x_f\) are all divisible by \(p\). So if each of the numbers \(x_1, x_2 \ldots x_f\) runs through a complete residue system for the modulus \(p\), the expression \(x_1 P_1 + x_2 P_2 + \ldots + x_f P_f\) represents all \(p^f\) numbers divisible by \(\mathfrak{p}\) that are incongruent \(\pmod{\mathfrak{p}^2}\)\Fn{If \(A_1, A_2 \ldots A_n\) form a basis of the module \(\mathfrak{p}\) and \(B_1, B_2 \ldots B_n\) a basis of the module \(\mathfrak{p}^2\), then, because \(\mathfrak{p}^2\) is divisible by \(\mathfrak{p}\), we can find \(n^2\) (completely determined) rational integers \(a_{\alpha\beta}\) that satisfy the equations
\[B_\alpha = a_{\alpha 1} A_1 + a_{\alpha 2} A_2 + \cdots + a_{\alpha n} A_n \qquad (\alpha = 1, 2 \ldots n).\]
The determinant of these numbers is
\[|a_{\alpha\beta}| = \frac{N(\mathfrak{p}^2)}{N(\mathfrak{p})} = p^f.\]
By the discussion above, the elementary divisors of this determinant are \(e_1 = p,\penalty300  \ldots e_f = p,\penalty300  e_{f+1} = 1 \ldots e_n = 1\). We can therefore (\emph{Frobenius}, loc. cit., p. 158) transform the basis \(A_1, A_2 \ldots A_n\) into a basis \(P_1, P_2 \ldots P_n\) of \(\mathfrak{p}\) and the basis \(B_1, B_2 \ldots B_n\) into a basis \(Q_1, Q_2 \ldots Q_n\) of \(\mathfrak{p}^2\) by unimodular substitutions in such a way that
\[Q_1 = p P_1, \ldots Q_f = p P_f; \; Q_{f+1} = P_{f+1}, \ldots Q_n = P_n.\]
}.

Now it was shown above that there is a number \(H\) that belongs \(\pmod{\mathfrak{p}^\mu}\) to the exponent \((p^f - 1) p^{\mu-1}\). If we set \(H^{p^f - 1} = H_1\), \NFolio{F17}{261}then \(H_1 - 1\) is divisible by \(\mathfrak{p}\), but not by \(\mathfrak{p}^2\), and so can be taken for the number \(P_1\) in the development above. For this number, determine the numbers \(P_2, P_3 \ldots P_f\) so that the congruence \(x_1 P_1 + x_2 P_2 + \cdots + x_f P_f \equiv 0 \pmod{\mathfrak{p}^2}\) can hold only if \(x_1, x_2 \ldots x_f\) are all divisible by \(p\), and set \(H_\varrho = 1 + P_\varrho\). Since \(H_\varrho - 1\) is exactly divisible by \(\mathfrak{p}\), \(H_\varrho^{p^\lambda} - 1\) is exactly divisible by \(\mathfrak{p}^{\lambda+1}\), and so is divisible by \(\mathfrak{p}^\mu\) if and only if \(\lambda \geq \mu - 1\). Therefore the exponent to which \(H_\varrho \pmod{\mathfrak{p}^\mu}\) belongs is a divisor of \(p^{\mu-1}\), so a power of \(p\), and consequently equal to \(p^{\mu-1}\). We assert further that the congruence\FA{q-F17-12-2}
\[H^v H_2^{v_2} \ldots H_f^{v_f} \equiv 1 \pmod{\mathfrak{p}^\mu}\tag{2.}\]
can hold only if each factor of the left-hand side is by itself \(\equiv 1\). For if this congruence holds \(\pmod{\mathfrak{p}^\mu}\), it must also hold \(\pmod{\mathfrak{p}}\), and because \(H_2 \equiv \ldots \equiv H_f \equiv 1 \pmod{\mathfrak{p}}\), it follows that \(H^v \equiv 1 \pmod{\mathfrak{p}}\); so, since \(H \pmod{\mathfrak{p}}\) belongs to the exponent \(p^f - 1\), \(v = (p^f - 1) v_1\), and hence
\[H_1^{v_1} H_2^{v_2} \ldots H_f^{v_f} \equiv 1 \pmod{\mathfrak{p}^\mu}. \tag{3.}\]

But this congruence can hold only if \(v_1, v_2 \ldots v_f\) are all divisible by \(p^{\mu-1}\). For let \(p^{\mu-\lambda}\) be the highest power of \(p\) that divides all these numbers, and let \(v_\varrho\) be equal to \(p^{\mu-\lambda} x_\varrho\), where \(x_1, x_2 \ldots x_f\) are not all divisible by \(p\). Then by Theorems I and II we must have\FA{q-F17-12-4}
\[H_1^{x_1} H_2^{x_2} \ldots H_f^{x_f} \equiv 1 \pmod{\mathfrak{p}^\lambda}.\tag{4.}\]
But now, by the binomial theorem,
\[H_\varrho^{x_\varrho} \equiv (1 + P_\varrho)^{x_\varrho} \equiv 1 + x_\varrho P_\varrho \pmod{\mathfrak{p}^2}\]
and therefore
\[\begin{aligned} H_1^{x_1} H_2^{x_2} \ldots H_f^{x_f} &\equiv (1 + x_1 P_1)(1 + x_2 P_2) \ldots (1 + x_f P_f) \\ &\equiv 1 + x_1 P_1 + x_2 P_2 + \ldots + x_f P_f \pmod{\mathfrak{p}^2}. \end{aligned}\]
Now if we had \(\lambda > 1\), then by the congruence \Go{en-q-F17-12-4}{(4.)} we would have
\[H_1^{x_1} H_2^{x_2} \ldots H_f^{x_f} \equiv 1 \pmod{\mathfrak{p}^2},\]
and hence
\[x_1 P_1 + x_2 P_2 + \ldots + x_f P_f \equiv 0 \pmod{\mathfrak{p}^2}\]
\NFolio{F17}{262}but that is not possible if \(x_1, x_2 \ldots x_f\) are not all divisible by \(p\).

Since \(H\) belongs to the exponent \((p^f - 1) p^{\mu-1}\) and \(H_\varrho\) to the exponent \(p^{\mu-1}\), and since the congruence \Go{en-q-F17-12-2}{(2.)} can hold only if \(v\) is divisible by \((p^f - 1) p^{\mu-1}\) and \(v_\varrho\) by \(p^{\mu-1}\), the expression
\[H^x H_2^{x_2} \ldots H_f^{x_f}\]
when \(x,\penalty300  x_2,\penalty300  \ldots x_f\) run through all rational integers, represents exactly \((p^f - 1) p^{(\mu-1)f}\) classes of numbers, and so all those that are incongruent \(\pmod{\mathfrak{p}^\mu}\) and not divisible by \(\mathfrak{p}\). Hence \(H, H_2 \ldots H_f\) form a normal basis of the group \(\mathfrak{H}\), and the numbers \Go{en-q-F17-12-1}{(1.)} are the invariants of this group.

Zurich, July 1878.

\UnitStart{F18}{1}{1880a. Linear Forms with Integer Coefficients (cont.)}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 88 (1880), pp.~96–116}
\NFolio{F18}{96}\ChapTitle{Theory of Linear Forms with Integer Coefficients}
\Center{(Continuation of the paper in vol. 86 of this Journal.)}
\Center{(By Mr. \emph{G. Frobenius} in Zurich.)}
\ShortRule
Having treated the theory of the \emph{equivalence} of bilinear forms in the first part of this work, I now turn to the question of which conditions are necessary and sufficient for one form to be \emph{contained} in another. As my starting point I take the theory of relative containment, with respect to a modulus (\Go{en-F18-s14}{§§ 14}--17). In \Go{en-F18-s18}{§ 18} I apply it to the theory of linear congruences, and in \Go{en-F18-s21}{§ 21} I reduce the theory of absolute containment to it.

If \(k\) is a (positive) integer, and if the bilinear form \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) in the \(m+n\) variables\Fn{If \(A\) contains exactly \(\mu\) variables \(x_1,\penalty300  x_2,\penalty300  \ldots x_\mu\), one can choose for \(m\) any number that is \(\geq \mu\); so the numbers \(m\) and \(n\) can be taken arbitrarily above certain limits. For every form we operate with in what follows, it is assumed that a definite choice of the numbers \(m\) and \(n\) has been made in it.} \(x_1, \ldots x_m\); \(y_1, \ldots y_n\) passes by the linear substitutions\FA{q-F18-0-1}
\[x_\alpha \equiv \sum\limits_{\gamma} p_{\gamma\alpha} x'_\gamma, \quad y_\beta \equiv \sum\limits_{\delta} q_{\beta\delta} y'_\delta \pmod{k}\tag{1.}\]
into \(B = \sum b_{\gamma\delta} x'_\gamma y'_\delta\) (the definition of this short turn of phrase is found in the first part, \Go{en-F16-s11}{§ 11}), then the form \(B\) is said to be \emph{contained} in \(A\) \(\pmod{k}\). The number of new variables can be equal to the number of original ones, but it can also be smaller or greater. If, \(\pmod{k}\), \(B\) is contained in \(A\) and \(C\) in \(B\), then \(C\) is also contained in \(A\). If \(B\) is contained in \(A\) \(\pmod{k}\), and if \(h\) is a divisor of \(k\), then \(B\) is also contained in \(A\) \(\pmod{h}\). Two forms that contain each other \(\pmod{k}\) are called \emph{equivalent} \(\pmod{k}\). If two forms are equivalent to a third, they are also equivalent to each other. The totality of the forms that are equivalent to a particular one is called a \emph{class} of forms. If \(B\) is contained in \(A\), \NFolio{F18}{97}then every form equivalent to \(B\) is also contained in every form equivalent to \(A\); in other words, the class of forms represented by \(B\) is contained in the one represented by \(A\).

If \(A\) and \(B\) are equivalent, and if \(A\) passes into \(B\) by the substitutions \Go{en-q-F18-0-1}{(1.)}, and \(B\) into \(A\) by the substitutions\FA{q-F18-0-2}
\[x'_\gamma \equiv \sum\limits_{\alpha} r_{\alpha\gamma} x_\alpha, \quad y'_\delta \equiv \sum\limits_{\beta} s_{\delta\beta} y_\beta \pmod{k},\tag{2.}\]
then the congruences \Go{en-q-F18-0-2}{(2.)} need not be the solutions of the congruences \Go{en-q-F18-0-1}{(1.)}. Above (\Go{en-F16-s11}{§ 11}) I called two forms \(A\) and \(B\) equivalent \(\pmod{k}\) only if the number of variables \(x'_\gamma\) \([y'_\delta]\) is likewise equal to \(m\) \([n]\), that is, if both forms are regarded as depending on equally many variables; if, furthermore, the determinants of orders \(m\) and \(n\), \(|p_{\gamma\alpha}|\) and \(|q_{\beta\delta}|\), are relatively prime to \(k\); and if the congruences \Go{en-q-F18-0-2}{(2.)} are the solutions of the congruences \Go{en-q-F18-0-1}{(1.)}. I will show that this narrower definition coincides completely with the wider one given here.

\Head{\SecMark{F18-s14}{§ 14. The reduction of bilinear forms}§ 14. The reduction of bilinear forms.}
I. \emph{If a form is linear with respect to several sets of variables, one can give the variables such values that the form becomes congruent to the greatest common divisor of its coefficients and the modulus, and that the variables of each set have no divisor in common with an arbitrarily given number.}

Take, for example, a trilinear form \(A = \sum a_{\alpha\beta\gamma} x_\alpha y_\beta z_\gamma\) that is homogeneous and linear with respect to the \(r\) variables \(x_\alpha\), the \(s\) variables \(y_\beta\) and the \(t\) variables \(z_\gamma\). Let the modulus be \(k = p^\pi p'^{\pi'} \ldots\), where \(p,\penalty300  p',\penalty300  \ldots\) are distinct prime numbers, and let the greatest common divisor of the modulus \(k\) and all the coefficients \(a_{\alpha\beta\gamma}\) be \(f\). For \(A \equiv f \pmod{k}\) to hold, it is then necessary and sufficient that this congruence be satisfied with respect to each of the moduli \(p^\pi,\penalty300  p'^{\pi'},\penalty300  \ldots\). Let \(p^\varrho\) be the highest power of \(p\) that divides all the coefficients \(a_{\alpha\beta\gamma}\). If \(\varrho < \pi\), then \(f\) is divisible by exactly \(p^\varrho\). So if \(a_{\varkappa\lambda\mu}\) is one of the coefficients that are divisible by exactly \(p^\varrho\), and if one sets
\[x_\varkappa \equiv 1, \quad y_\lambda \equiv 1, \quad \frac{a_{\varkappa\lambda\mu}}{p^\varrho} z_\mu \equiv \frac{f}{p^\varrho} \pmod{p^{\pi-\varrho}},\]
and, when \(\alpha,\penalty300  \beta,\penalty300  \gamma\) are different from \(\varkappa,\penalty300  \lambda,\penalty300  \mu\),
\[x_\alpha \equiv 0, \quad y_\beta \equiv 0, \quad z_\gamma \equiv 0 \pmod{p^{\pi-\varrho}},\]
\NFolio{F18}{98}then \(A \equiv f \pmod{p^\pi}\), and none of the three numbers \(x_\varkappa,\penalty300  y_\lambda,\penalty300  z_\mu\) is divisible by \(p\). But if \(\varrho \geq \pi\), then \(f\) is divisible by \(p^\pi\), and consequently \(A \equiv f \pmod{p^\pi}\) for all values of the unknowns. One can therefore set the unknowns \(x_\alpha\) congruent \(\pmod{p}\) to \(r\) numbers that are not all divisible by \(p\), and likewise the unknowns \(y_\beta\) and the unknowns \(z_\gamma\). Proceed in the same way with the factors \(p'^{\pi'},\penalty300  p''^{\pi''},\penalty300  \ldots\) of the modulus \(k\). If, furthermore, \(q,\penalty300  q',\penalty300  \ldots\) are arbitrarily given prime numbers different from \(p,\penalty300  p',\penalty300  \ldots\), then in each set of variables set one congruent to \(1 \pmod{q}\), one congruent to \(1 \pmod{q'}\), and so on. In this way one gets, to determine each single variable, a system of congruences whose moduli are relatively prime, and which can therefore all be satisfied simultaneously. The values found in this way have the property that the variables of each set have no divisor in common with \(pp' \ldots qq' \ldots\).

For example, a determinant of order \(n\) in which the elements of the first \(m\) \((< n)\) rows are given numbers and those of the last \(n-m\) rows are variables is a homogeneous linear function of the elements of each of these last rows, and the coefficients of this \((n-m)\)-fold linear function are the determinants of order \(m\) that can be formed from the elements of the first \(m\) rows. So if \(f\) is the greatest common divisor of these determinants and the modulus \(k\), one can give the elements of the last \(n-m\) rows such values that the whole determinant becomes congruent to \(f \pmod{k}\). If in particular \(m = 1\), so that \(n\) numbers \(p_1,\penalty300  p_2,\penalty300  \ldots p_n\) are given whose greatest common divisor with the modulus is \(f\), then one can form a determinant of order \(n\), \(|p_{\alpha\beta}| \equiv f \pmod{k}\), in which \(p_{1\beta} = p_\beta\). This theorem holds, however, only under the hypothesis that \(n > 1\).

Now let \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) be a bilinear form in the \(m\) variables \(x_1, \ldots x_m\) and the \(n\) variables \(y_1, \ldots y_n\), let \(f_1\) be the greatest common divisor of the modulus \(k\) and all the coefficients \(a_{\alpha\beta}\), and let \(x_\alpha \equiv p_{1\alpha}\) and \(y_\beta \equiv q_{\beta 1}\) be values that satisfy the congruence \(A \equiv f_1 \pmod{k}\), and indeed values such that neither the \(m+1\) numbers \(p_{1\alpha}\) and \(k\) nor the \(n+1\) numbers \(q_{\beta 1}\) and \(k\) have a divisor in common. Then, if the numbers \(m\) and \(n\) are both greater than 1, one can form a determinant of order \(m\), \(|p_{\gamma\alpha}| \equiv 1\), and a determinant of order \(n\), \(|q_{\beta\delta}| \equiv 1 \pmod{k}\). By the substitutions
\[x_\alpha \equiv \sum\limits_{\gamma} p_{\gamma\alpha} x'_\gamma, \quad y_\beta \equiv \sum\limits_{\delta} q_{\beta\delta} y'_\delta\]
\NFolio{F18}{99}the form \(A\) passes into
\[f_1 C = f_1 \sum c_{\gamma\delta} x'_\gamma y'_\delta,\]
where
\[f_1 c_{11} \equiv \sum\limits_{\alpha,\beta} p_{1\alpha} a_{\alpha\beta} q_{\beta 1} \equiv f_1 \pmod{k},\]
so that \(c_{11} \equiv 1 \left(\text{mod.}\, \frac{k}{f_1}\right)\). Hence
\[C \equiv (x'_1 + c_{21} x'_2 + \cdots + c_{m1} x'_m)(y'_1 + c_{12} y'_2 + \cdots + c_{1n} y'_n) + A_1 \quad \left(\text{mod.}\, \frac{k}{f_1}\right),\]
where
\[A_1 = \sum (c_{\gamma\delta} - c_{\gamma 1} c_{1\delta}) x'_\gamma y'_\delta\]
does not contain the variables \(x'_1, y'_1\). If one therefore sets
\[x'_1 + c_{21} x'_2 + \cdots + c_{m1} x'_m = x''_1, \quad y'_1 + c_{12} y'_2 + \cdots + c_{1n} y'_n = y''_1,\]
then \(C\) passes into \(x''_1 y''_1 + A_1\), and consequently (if one drops the primes on the new variables) \(A\) can be transformed, by substitutions whose determinants are congruent to \(1 \pmod{k}\), into \(f_1 x_1 y_1 + f_1 A_1 \pmod{k}\), where \(A_1\) contains only the variables \(x_2, \ldots x_m\); \(y_2, \ldots y_n\).

But if, for example, \(m = 1\), so that
\[A = x_1 (a_{11} y_1 + a_{12} y_2 + \cdots + a_{1n} y_n),\]
then by Theorem I one can satisfy the congruence
\[a_{11} y_1 + a_{12} y_2 + \cdots + a_{1n} y_n \equiv f_1 \pmod{k}\]
by \(n\) numbers \(y_\beta \equiv q_{\beta 1}\) that have no divisor in common with \(k\), and then, if \(n > 1\), proceed exactly as above; since \(p_{11} = 1\), one thus transforms \(A\) into \(f_1 x_1 y_1\) by substitutions whose determinants are congruent to 1. But if \(n = 1\) as well, so that \(q_{11}\) is relatively prime to \(k\), then \(A\) passes into \(f_1 x'_1 y'_1\) by the substitutions \(x_1 \equiv x'_1, y_1 \equiv q_{11} y'_1\), whose determinants are relatively prime to \(k\).

If the coefficients of \(f_1 A_1\) are not all divisible by \(k\), and if \(f_1 f_2\) is the greatest common divisor of these coefficients and the modulus \(k\), then in the very same way one can transform \(f_1 A_1\) into
\[f_1 f_2 x_2 y_2 + f_1 f_2 A_2 \pmod{k},\]
where \(A_2\) contains only the variables \(x_3, \ldots x_m\); \(y_3, \ldots y_n\), and one can continue this procedure until one arrives at a form \(f_1 f_2 \ldots f_r A_r\) whose coefficients are all congruent to zero \(\pmod{k}\). The number \(r\) cannot be greater than the smaller of the two numbers \(m\) and \(n\). The form \(A\) can thus be transformed, by substitutions whose determinants \NFolio{F18}{100}are relatively prime to \(k\), into
\[G = f_1x_1y_1+f_1f_2x_2y_2+f_1f_2f_3x_3y_3+\cdots+f_1f_2\ldots f_rx_ry_r \pmod{k},\]
or, if one sets
\[f_1f_2\ldots f_\varrho = g_\varrho,\]
into
\[G = g_1x_1y_1+g_2x_2y_2+\cdots+g_rx_ry_r,\]
where \(g_\varrho\) is divisible by \(g_{\varrho-1}\), and \(k\) by \(g_r\), and \(k>g_r\). So let a form \(\sum g_{\varrho\sigma}x_\varrho y_\sigma\) in the \(r+r\) variables \(x_1,\penalty300  \ldots x_r;\ y_1,\penalty300  \ldots y_r\) be called a \emph{reduced form} \(\pmod{k}\) if \(g_{\varrho\sigma}=0\) whenever \(\varrho\) is different from \(\sigma\), and if \(g_{\varrho\varrho}<k\) is a divisor of \(k\) and divisible by \(g_{\varrho-1,\varrho-1}\). This proves the theorem:

II. \emph{Every bilinear form is equivalent \(\pmod{k}\) to a reduced form.}

To examine whether two reduced forms can be equivalent, we rely on the concept of the \emph{rank} of a form \(\pmod{k}\).

\Head{\SecMark{F18-s15}{§ 15. The rank of a bilinear form with respect to a modulus}§ 15. The rank of a bilinear form with respect to a modulus.}
Two systems of \(m\) linear forms each are called congruent \(\pmod{k}\) if the coefficients of the one are congruent, in order, to the corresponding coefficients of the other. They are called equivalent \(\pmod{k}\) if each can be transformed by linear substitutions into a system congruent to the other.

I. \emph{\(m\) linear forms in arbitrarily many variables are equivalent \(\pmod{k}\) to \(m\) others that depend on at most \(m\) variables.}

If
\[A_\alpha = a_{\alpha1}y_1+a_{\alpha2}y_2+\cdots+a_{\alpha n}y_n \qquad (\alpha = 1, 2, \ldots m)\]
are \(m\) \((<n)\) linear forms, then the bilinear form
\[A = \sum A_\alpha x_\alpha = \sum a_{\alpha\beta}x_\alpha y_\beta\]
can be transformed by substitutions
\[x'_\gamma \equiv \sum\limits_{\alpha} b_{\alpha\gamma}x_\alpha, \quad y_\beta \equiv \sum\limits_{\delta} q_{\beta\delta}y'_\delta, \qquad (\alpha, \gamma = 1, \ldots m;\ \beta, \delta = 1, \ldots n),\]
whose determinants are relatively prime to \(k\), into a reduced form \(\sum\limits_{\varrho}{}_1^r\, g_\varrho x'_\varrho y'_\varrho\), where \(r \leq m\). Accordingly
\[\sum\limits_{\beta} a_{\alpha\beta}q_{\beta\delta} \equiv b_{\alpha\delta}g_\delta \quad (\delta = 1, \ldots r), \qquad \sum\limits_{\beta} a_{\alpha\beta}q_{\beta\delta} \equiv 0 \quad (\delta = r+1, \ldots n),\]
and hence, by the substitution \(y_\beta \equiv \sum\limits_{\delta} q_{\beta\delta}y'_\delta\), the \(m\) \NFolio{F18}{101}forms \(A_\alpha\) pass into the \(m\) forms
\[A'_\alpha \equiv b_{\alpha1}g_1y'_1+b_{\alpha2}g_2y'_2+\cdots+b_{\alpha r}g_ry'_r,\]
which depend on \(r \leq m\) variables.

In a class of bilinear forms equivalent \(\pmod{k}\), those forms for which the number \(m+n\) of the variables \(x_1,\penalty300  \ldots x_m;\ y_1,\penalty300  \ldots y_n\) is a minimum must have \(m=n\). For if in the form \(A\), for example, \(m<n\), then \(A\) is equivalent to a reduced form that depends on at most \(m+m\), and so on fewer than \(m+n\), variables. If one form of a class contains \(r+r\) variables and none contains fewer than \(r+r\) variables, then \(r\) is called the \emph{rank} of the class \(\pmod{k}\), and also the rank of each single form of the class.

Let \(A\) be a form of rank \(r\) \(\pmod{k}\) and \(A' = \sum a_{\alpha\beta}x_\alpha y_\beta\) a form in \(r+r\) variables equivalent to it \(\pmod{k}\). If \(A\) contains the form \(B\), then \(A'\) too can be transformed into \(B\) by linear substitutions\FA{q-F18-15-1}
\[x_\alpha \equiv \sum\limits_{\gamma} p_{\gamma\alpha}x'_\gamma, \quad y_\beta \equiv \sum\limits_{\delta} q_{\beta\delta}y'_\delta \qquad (\alpha, \beta = 1, 2, \ldots r).\tag{1.}\]
If the number of variables \(x'_\gamma\) \([y'_\delta]\) is not \(\leq r\), then the \(r\) linear forms \(x_\alpha[y_\beta]\) can be transformed, by substitutions\FA{q-F18-15-2}
\[x'_\gamma \equiv \sum\limits_{\varkappa} r_{\varkappa\gamma}x''_\varkappa, \quad y'_\delta \equiv \sum\limits_{\lambda} s_{\delta\lambda}y''_\lambda, \tag{2.}\]
whose determinants are relatively prime to \(k\), into \(r\) forms\FA{q-F18-15-3}
\[x_\alpha \equiv \sum\limits_{\varkappa} t_{\varkappa\alpha}x''_\varkappa, \quad y_\beta \equiv \sum\limits_{\lambda} u_{\beta\lambda}y''_\lambda\tag{3.}\]
that depend on at most \(r\) variables. If the form \(B\) passes into \(B'\) by the substitutions \Go{en-q-F18-15-2}{(2.)}, then \(A'\) is transformed into \(B'\) by the substitution \Go{en-q-F18-15-3}{(3.)} composed of \Go{en-q-F18-15-1}{(1.)} and \Go{en-q-F18-15-2}{(2.)}. But since the congruences \Go{en-q-F18-15-3}{(3.)} contain at most \(r\) of the variables \(x''_\varkappa\) \([y''_\lambda]\) that occur in the congruences \Go{en-q-F18-15-2}{(2.)}, the form \(B'\) depends on at most \(r+r\) variables, and hence its rank is not greater than \(r\). Since the determinants of the substitutions \Go{en-q-F18-15-2}{(2.)} are relatively prime to \(k\), the forms \(B\) and \(B'\) are equivalent and so have the same rank. From this it follows:

II. \emph{If \(B\) is contained in \(A\) \(\pmod{k}\), then the rank of \(B\) \(\pmod{k}\) is not greater than the rank of \(A\).}

If \(h\) is a divisor of \(k\), then \(B\) is also contained in \(A\) \(\pmod{h}\), and therefore the rank of \(B\) \(\pmod{h}\) is not greater than the rank of \(A\) \(\pmod{h}\). I will show (\Go{en-F18-s17}{§ 17}) that conversely the following theorem holds as well:

\NFolio{F18}{102}III. \emph{For \(B\) to be contained in \(A\) \(\pmod{k}\), it is necessary and sufficient that with respect to every divisor of \(k\) the rank of \(B\) be not greater than the rank of \(A\).}

IV. \emph{For two forms to be equivalent \(\pmod{k}\), it is necessary and sufficient that they have the same rank with respect to every divisor of \(k\).}

I will even prove that this condition need not be satisfied for all divisors of \(k\), but only for certain divisors of \(k\), which I will call the invariants of \(A\) \(\pmod{k}\). These theorems show what significance the concept of the rank with respect to a modulus has for the theory of bilinear forms. They follow immediately from the theorem that if
\[G = g_1x_1y_1+\cdots+g_rx_ry_r\]
is any reduced form equivalent to the form \(A\) \(\pmod{k}\), then the number \(r\) is equal to the rank of \(A\). The proof of this theorem (\Go{en-F18-s17}{§ 17}) rests on the following investigation.

\Head{\SecMark{F18-s16}{§ 16. The number of residues of a system of linear forms with respect to a modulus}§ 16. The number of residues of a system of linear forms with respect to a modulus.}
Two systems of \(n\) numbers each, \(a_1,\penalty300  a_2,\penalty300  \ldots a_n\) and \(b_1,\penalty300  b_2,\penalty300  \ldots b_n\), are called congruent \(\pmod{k}\) if simultaneously \(a_1 \equiv b_1\), \(a_2 \equiv b_2\), \(\ldots\) \(a_n \equiv b_n\). If \(A = \sum a_{\alpha\beta}x_\alpha y_\beta\), then I denote the number of systems of values, incongruent \(\pmod{k}\), that the \(m\) linear forms\FA{q-F18-16-1}
\[\frac{\partial A}{\partial x_\alpha} = A_\alpha = a_{\alpha1}y_1+a_{\alpha2}y_2+\cdots+a_{\alpha n}y_n\tag{1.}\]
can represent by \((A, k)\). If \(A\) passes by the substitutions\FA{q-F18-16-2}
\[\begin{aligned} x_\alpha &\equiv p_{1\alpha}x'_1+p_{2\alpha}x'_2+\cdots+p_{r\alpha}x'_r, \\ y_\beta &\equiv q_{\beta1}y'_1+q_{\beta2}y'_2+\cdots+q_{\beta s}y'_s \pmod{k}\end{aligned} \tag{2.}\]
into \(B = \sum b_{\gamma\delta}x'_\gamma y'_\delta\), and if one sets
\[\frac{\partial B}{\partial x'_\gamma} = B_\gamma = b_{\gamma1}y'_1+b_{\gamma2}y'_2+\cdots+b_{\gamma s}y'_s,\]
then by virtue of the congruences \Go{en-q-F18-16-2}{(2.)}\FA{q-F18-16-3}
\[B_\gamma \equiv p_{\gamma1}A_1+p_{\gamma2}A_2+\cdots+p_{\gamma m}A_m. \tag{3.}\]
Now if \(b_1,\penalty300  b_2,\penalty300  \ldots b_r\) are any \(r\) numbers that are represented by the \(r\) forms \(B_\gamma\) \(\pmod{k}\), then there are numbers \(y'_1,\penalty300  y'_2,\penalty300  \ldots y'_s\) that satisfy the congruences
\[b_{\gamma1}y'_1+b_{\gamma2}y'_2+\cdots+b_{\gamma s}y'_s \equiv b_\gamma \qquad (\gamma = 1, 2, \ldots r).\]
\NFolio{F18}{103}To each of these systems of values there corresponds, by the formulas \Go{en-q-F18-16-2}{(2.)}, a definite system of values \(y_1\), \(y_2\), \(\ldots\) \(y_n\), and hence, by the formulas \Go{en-q-F18-16-1}{(1.)}, a system of values \(A_1 \equiv a_1\), \(A_2 \equiv a_2\), \(\ldots\) \(A_m \equiv a_m\). To each system of values that is represented by the forms \(B_\gamma\) there thus correspond one or more systems of values that are represented by the forms \(A_\alpha\) (but not conversely). If \(b_\gamma\) and \(b'_\gamma\) are two different systems of residues of the linear forms \(B_\gamma\), if \(a_\alpha\) is a system of residues of the forms \(A_\alpha\) that corresponds to the system \(b_\gamma\), and \(a'_\alpha\) one of those that correspond to the system \(b'_\gamma\), then the two systems of \(m\) numbers each, \(a_\alpha\) and \(a'_\alpha\), cannot be congruent. For otherwise the relations \Go{en-q-F18-16-3}{(3.)} would give
\[b_\gamma \equiv p_{\gamma 1} a_1 + \cdots + p_{\gamma m} a_m \equiv p_{\gamma 1} a'_1 + \cdots + p_{\gamma m} a'_m \equiv b'_\gamma.\]
Hence the number of incongruent systems of values that can be represented by the forms \(B_\gamma\) is \((B,\penalty300  k) \leq (A,\penalty300  k)\). It can be shown that even the following theorem holds:

I. \emph{If \(B \pmod{k}\) is contained in \(A\), then \((A, k)\) is divisible by \((B, k)\).}

If \(A\) and \(B\) contain each other, then not only is \((B,\penalty300  k) \leq (A,\penalty300  k)\), but also \((A,\penalty300  k) \leq (B,\penalty300  k)\).

II. \emph{If \(A\) and \(B \pmod{k}\) are equivalent, then \((A,\penalty300  k) = (B,\penalty300  k)\).}

So if \(h\) is a divisor of \(k\), then also \((A,\penalty300  h) = (B,\penalty300  h)\). I will prove that conversely the following theorem holds as well:

III. \emph{For \(A\) and \(B \pmod{k}\) to be equivalent, it is necessary and sufficient that for every divisor \(h\) of \(k\) the number \((A,\penalty300  h) = (B,\penalty300  h)\).}

If \(G = \sum g_\varrho x_\varrho y_\varrho\) is a reduced form to which \(A\) is equivalent, then \((A,\penalty300  k) = (G,\penalty300  k)\). Since \(G\) is symmetric, the forms \(\frac{\partial G}{\partial x_\varrho}\) differ from the forms \(\frac{\partial G}{\partial y_\varrho}\) only in the notation for the variables, and hence the former represent just as many systems of numbers incongruent \(\pmod{k}\) as the latter. From this it follows:

IV. \emph{The number of systems of numbers, incongruent \(\pmod{k}\), that the \(m\) forms}
\[a_{\alpha 1} y_1 + a_{\alpha 2} y_2 + \cdots + a_{\alpha n} y_n \qquad (\alpha = 1, 2, \ldots m)\]
\emph{can represent is just as great as the number of systems of numbers, incongruent \(\pmod{k}\), that the \(n\) forms}
\[a_{1\beta} x_1 + a_{2\beta} x_2 + \cdots + a_{m\beta} x_m \qquad (\beta = 1, 2, \ldots n)\]
\emph{can represent.}

\NFolio{F18}{104}Since \(k\) is divisible by \(g_\varrho\), the number of systems of numbers, incongruent \(\pmod{k}\), that the \(r\) forms \(\frac{\partial G}{\partial x_\varrho} = g_\varrho y_\varrho\) can represent is equal to
\[(G, k) = \frac{k}{g_1} \frac{k}{g_2} \cdots \frac{k}{g_r},\]
and consequently also
\[(A, k) = \Pi\left(\frac{k}{g_\varrho}\right).\]
If, more generally, \(h\) is a divisor of \(k\), and if \(p_\varrho\) is the greatest common divisor of \(h\) and \(g_\varrho\), then
\[(G, h) = \frac{h}{p_1} \frac{h}{p_2} \cdots \frac{h}{p_r},\]
and consequently, since \(A\) and \(G\) are also equivalent \(\pmod{h}\),
\[(A, h) = \Pi\left(\frac{h}{p_\varrho}\right).\]

\Head{\SecMark{F18-s17}{§ 17. Containment and equivalence k}§ 17. Containment and equivalence \(\pmod{k}\).}
Let \(s\) be the rank of the form \(A \pmod{k}\), let \(C\) be a form in \(s+s\) variables equivalent to the form \(A\), and let
\[G = g_1 x_1 y_1 + g_2 x_2 y_2 + \cdots + g_r x_r y_r\]
be a reduced form of \(A\), and so also of \(C\). If \(h\) is a divisor of \(k\), then a system of values \(c_1\), \(c_2\), \(\ldots\) \(c_s\) that the \(s\) linear forms \(C_\sigma = \frac{\partial C}{\partial x_\sigma}\) can represent \(\pmod{k}\) can also be represented by them \(\pmod{h}\). To one residue \(\pmod{h}\) there correspond \(\frac{k}{h}\) residues that are different \(\pmod{k}\). To one system of residues \(c_1\), \(c_2\), \(\ldots\) \(c_s \pmod{h}\) there correspond, therefore, \(\left(\frac{k}{h}\right)^s\) systems of residues that are different \(\pmod{k}\). Consequently, to a system of values \(c_1\), \(c_2\), \(\ldots\) \(c_s\) that the forms \(C_\sigma \pmod{h}\) represent there can correspond at most \(\left(\frac{k}{h}\right)^s\) systems of values, different \(\pmod{k}\), that these forms represent \(\pmod{k}\), and hence
\[\frac{(C, k)}{(C, h)} \leq \left(\frac{k}{h}\right)^s.\]
If \(h = g_r\), then
\[(C, k) = \Pi\left(\frac{k}{g_\varrho}\right), \quad (C, h) = \Pi\left(\frac{h}{g_\varrho}\right),\]
and consequently
\[\frac{(C, k)}{(C, h)} = \left(\frac{k}{h}\right)^r.\]
\NFolio{F18}{105}From this we see that \(r \leq s\). But since \(s\) is the rank of \(A\), and so also of \(G\), and since \(G\) depends on \(r+r\) variables, \(s \leq r\). Hence \(r = s\), and consequently the number \(r\) has the same value for every reduced form of \(A\). From these considerations it follows:

I. \emph{The rank \(r\) of a form \(A \pmod{k}\) is determined by the fact that there are divisors \(h\) of \(k\) that are smaller than \(k\) and for which}
\[\frac{(A, k)}{(A, h)} = \left(\frac{k}{h}\right)^r,\]
\emph{but no divisor \(h\) of \(k\) for which}
\[\frac{(A, k)}{(A, h)} > \left(\frac{k}{h}\right)^r.\]

If \(h\) is a divisor of \(k\), if \(p_\varrho\) is the greatest common divisor of \(h\) and \(g_\varrho\), and if \(y \equiv q_\varrho\) is a root of the congruence \(g_\varrho y \equiv p_\varrho \pmod{h}\), then \(G\) passes by the substitution \(x_\varrho \equiv x'_\varrho\), \(y_\varrho \equiv q_\varrho y'_\varrho \pmod{h}\) into
\[Q \equiv p_1 x'_1 y'_1 + \cdots + p_r x'_r y'_r \pmod{h}.\]
Since conversely \(Q\) is transformed into \(G\) by the substitution
\[x'_\varrho \equiv x_\varrho, \quad y'_\varrho \equiv \frac{g_\varrho}{p_\varrho} y_\varrho,\]
\(G\) and \(Q \pmod{h}\) are equivalent. Since \(g_\varrho\) is divisible by \(g_{\varrho-1}\), \(p_\varrho\) is also divisible by \(p_{\varrho-1}\). Since, furthermore, \(h\) is divisible by \(p_\varrho\), it must also be the case, if \(p_{s+1} = h\), that
\[p_{s+2} = p_{s+3} = \cdots = p_r = h.\]
Now if \(p_s < h\), then \(Q\) (if one drops the primes on the new variables) is congruent to the form
\[P = p_1 x_1 y_1 + p_2 x_2 y_2 + \cdots + p_s x_s y_s \pmod{h}.\]
But this form, because \(p_\varrho\) is divisible by \(p_{\varrho-1}\) and \(h\) by \(p_s\), and because \(h > p_s\), is a reduced form of \(A \pmod{h}\). The number \(s\) is consequently the rank of \(A \pmod{h}\), and so has the same value for every reduced form of \(A \pmod{h}\). It is determined by the fact that \(g_{s+1}\) is divisible by \(h\), but \(g_s\) is not. The rank of \(A \pmod{h}\) is thus \(\geq \varrho\) if \(g_\varrho\) is not divisible by \(h\), and \(< \varrho\) if \(g_\varrho\) is divisible by \(h\); and conversely, if the rank of \(A \pmod{h} < \varrho\), then \(g_\varrho\), \(g_{\varrho+1}\), \(\ldots\) are divisible by \(h\), and if it is \(\geq \varrho\), then \(g_\varrho\), \(g_{\varrho-1}\), \(\ldots\) are not divisible by \(h\).

Let \(A' \pmod{k}\) be contained in \(A\), and let
\[G' = g'_1 x'_1 y'_1 + g'_2 x'_2 y'_2 + \cdots + g'_s x'_s y'_s\]
\NFolio{F18}{106}be a reduced form of \(A'\). If \(h\) is a divisor of \(k\), then \(G' \pmod{h}\) is contained in \(G\), and consequently, by Theorem II, \Go{en-F18-s15}{§ 15}, the rank of \(G' \pmod{h}\) is not greater than the rank of \(G\). If \(h = g_\varrho\), then the rank of \(A \pmod{h} < \varrho\), and hence also the rank of \(A' \pmod{h} < \varrho\). But from this it follows that \(g'_\varrho\) is divisible by \(h = g_\varrho\). If conversely \(g'_\varrho\) is divisible by \(g_\varrho\), then \(G\) passes by the substitutions\FA{q-F18-17-1}
\[\begin{gathered} x_\varrho \equiv x'_\varrho \quad (\varrho = 1, 2, \ldots r) \pmod{k}, \\ y_\sigma \equiv \frac{g'_\sigma}{g_\sigma} y'_\sigma \quad (\sigma = 1, 2, \ldots s), \quad y_\tau \equiv 0 \ldotp y'_\tau \quad (\tau = s+1, \ldots r)\end{gathered} \tag{1.}\]
into \(G'\), and consequently \(A'\) is contained in \(A\).

If in particular \(A = A'\), so that \(G\) and \(G'\) are two reduced forms of \(A\), then \(r = s\), and not only is \(g'_\varrho\) divisible by \(g_\varrho\), but also \(g_\varrho\) by \(g'_\varrho\), and hence \(g_\varrho = g'_\varrho\). So there is only one reduced form in each class; in other words, a class is completely characterized by the coefficients of the reduced form that represents it. For this reason \(g_\varrho\) will be called the \(\varrho\)\textsuperscript{th} \emph{invariant of \(A \pmod{k}\)}. I stipulate that, if \(\varrho > r\), \(g_\varrho = k\).

The discussion above yields, first of all, Theorems III and IV, \Go{en-F18-s15}{§ 15}, and I and III, \Go{en-F18-s16}{§ 16}. It also follows from it:

II. \emph{For a form \(B \pmod{k}\) to be contained in \(A\), it is necessary and sufficient that the \(\varrho\)\textsuperscript{th} invariant of \(B \pmod{k}\) be divisible by the \(\varrho\)\textsuperscript{th} invariant of \(A \pmod{k}\).}

III. \emph{For two forms to be equivalent \(\pmod{k}\), it is necessary and sufficient that the invariants of the one \(\pmod{k}\) be equal, in order, to the invariants of the other.}

IV. \emph{If \(g_\varrho\) is the \(\varrho\)\textsuperscript{th} invariant of \(A \pmod{k}\), and if \(h\) is a divisor of \(g_{s+1}\) that does not divide \(g_s\), then \(s\) is the rank of \(A \pmod{h}\).}

The last theorem has this consequence:

V. \emph{Let \(g_\varrho\) be the \(\varrho\)\textsuperscript{th} invariant of \(A \pmod{k}\), let \(h\) run in order through all divisors of \(k\) from the greatest to the smallest, and let \(r_h\) be the rank of \(A \pmod{h}\). If in the sequence \(r_h\) \((h = k, \ldots 1)\) the number \(r_g\) is not smaller than all the numbers that precede it, then none of the invariants \(g_\varrho\) is equal to \(g\); but if \(r_g\) is smaller by \(\mu\) than the smallest of the preceding numbers, then exactly \(\mu\) of the invariants \(g_\varrho\) are equal to \(g\).}

By \Go{en-F18-s14}{§ 14} the form \(A\) can be transformed into its reduced form \(G\) by substitutions whose determinants are relatively prime to \(k\), \NFolio{F18}{107}and by the inverse substitutions, whose determinants are likewise relatively prime to \(k\), \(G\) passes into \(A\). Now if \(A\) and \(B\) are two equivalent forms, and if one regards them as depending on equally many variables \(x_\alpha\) and equally many variables \(y_\beta\), then one can transform \(A\) into \(G\) and \(G\) into \(B\), and consequently also \(A\) into \(B\), by substitutions whose determinants are relatively prime to \(k\).

VI. \emph{If two forms are equivalent \(\pmod{k}\), they can be transformed into each other by substitutions whose determinants are relatively prime to \(k\).}

\Head{\SecMark{F18-s18}{§ 18. Adjoint systems of linear forms with respect to a modulus}§ 18. Adjoint systems of linear forms with respect to a modulus.}
Let \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) be a bilinear form, and let\FA{q-F18-18-1}
\[y_1 \equiv b_{1\beta}, \quad y_2 \equiv b_{2\beta}, \quad \ldots \quad y_n \equiv b_{n\beta} \pmod{k} \qquad (\beta = 1, 2, 3, \ldots)\tag{1.}\]
be several solutions of the \(m\) homogeneous linear congruences\FA{q-F18-18-2}
\[A_\mu = a_{\mu 1} y_1 + a_{\mu 2} y_2 + \cdots + a_{\mu n} y_n \equiv 0 \pmod{k} \qquad (\mu = 1, 2, \ldots m). \tag{2.}\]
Let \(h_1\), \(h_2\), \(\ldots\) \(h_n\) be the invariants of the form \(B = \sum b_{\alpha\beta} x_\alpha y_\beta\), so that \(h_\nu = k\) if \(\nu\) is greater than the rank of \(B\). Then by substitutions
\[x'_\nu \equiv \sum\limits_{\alpha} r_{\alpha\nu} x_\alpha, \quad y_\beta \equiv \sum\limits_{\nu} q_{\beta\nu} y'_\nu,\]
whose determinants are relatively prime to \(k\), \(B\) can be transformed into the form
\[H = \sum h_\nu x'_\nu y'_\nu\]
congruent to the reduced form, so that
\[\sum\limits_{\beta} b_{\alpha\beta} q_{\beta\nu} \equiv r_{\alpha\nu} h_\nu.\]
Now since by hypothesis
\[\sum\limits_{\alpha} a_{\mu\alpha} b_{\alpha\beta} \equiv 0,\]
it follows that also
\[0 \equiv \sum\limits_{\alpha,\beta} a_{\mu\alpha} b_{\alpha\beta} q_{\beta\nu} \equiv \sum\limits_{\alpha} a_{\mu\alpha} r_{\alpha\nu} h_\nu,\]
or, if one sets
\[\sum\limits_{\alpha} a_{\mu\alpha} r_{\alpha\nu} \equiv a'_{\mu\nu},\]
that
\[a'_{\mu\nu} h_\nu \equiv 0 \pmod{k}.\]

Since \(k\) is divisible by \(h_\nu\), we therefore have
\[a'_{\mu\nu} = \frac{k}{h_\nu} t_{\mu\nu},\]
\NFolio{F18}{108}where the quantities \(t_{\mu\nu}\) are integers. Hence the form
\[G' = \sum \frac{k}{h_\nu} x_\nu y_\nu\]
passes by the substitutions
\[x_\nu \equiv \sum\limits_{\mu} t_{\mu\nu} x'_\mu, \quad y_\nu \equiv y'_\nu\]
into
\[A' \equiv \sum t_{\mu\nu} \frac{k}{h_\nu} x'_\mu y'_\nu \equiv \sum a'_{\mu\nu} x'_\mu y'_\nu.\]
But this form arises from the form \(A = \sum a_{\mu\beta} x_\mu y_\beta\) by the substitutions
\[x_\mu \equiv x'_\mu, \quad y_\beta \equiv \sum\limits_{\nu} r_{\beta\nu} y'_\nu,\]
whose determinants are relatively prime to \(k\), and so it is equivalent to \(A\). Since \(\frac{k}{h_\nu}\) is divisible by \(\frac{k}{h_{\nu+1}}\), \(G'\) is a reduced form if one omits the terms with the coefficients \(k\), and consequently \(\frac{k}{h_{n-\nu+1}}\) is the \(\nu\)\textsuperscript{th} invariant of \(G'\). Let \(g_1\), \(g_2\), \(\ldots\) \(g_n\) be the invariants of \(A\), so that \(g_\nu = k\) if \(\nu\) is greater than the rank of \(A\). Since \(A'\), and so also \(A\), is contained in \(G'\), it follows by Theorem II, \Go{en-F18-s17}{§ 17} that \(g_\nu\) is divisible by \(\frac{k}{h_{n-\nu+1}}\), or \(g_\nu h_{n-\nu+1}\) by \(k\).

I. \emph{If \(g_1\), \(g_2\), \(\ldots\) \(g_n\) are the invariants \(\pmod{k}\) of the system of coefficients}
\[a_{\alpha 1}, \quad a_{\alpha 2}, \quad \ldots \quad a_{\alpha n} \qquad (\alpha = 1, 2, 3, \ldots)\]
\emph{and \(h_1\), \(h_2\), \(\ldots\) \(h_n\) those of the system of coefficients}
\[b_{1\beta}, \quad b_{2\beta}, \quad \ldots \quad b_{n\beta} \qquad (\beta = 1, 2, 3, \ldots),\]
\emph{and if}
\[a_{\alpha 1} b_{1\beta} + a_{\alpha 2} b_{2\beta} + \cdots + a_{\alpha n} b_{n\beta} \equiv 0 \pmod{k}\]
\emph{then \(g_\nu h_{n-\nu+1}\) is divisible by \(k\).}

If the values \Go{en-q-F18-18-1}{(1.)} satisfy the homogeneous linear congruences \Go{en-q-F18-18-2}{(2.)}, then these are also satisfied by all values that the linear forms\FA{q-F18-18-3}
\[y_1 \equiv \sum b_{1\beta} z_\beta, \quad y_2 \equiv \sum b_{2\beta} z_\beta, \quad \ldots \quad y_n \equiv \sum b_{n\beta} z_\beta\tag{3.}\]
can take. If these forms represent all the solutions of the congruences \Go{en-q-F18-18-2}{(2.)} that are incongruent \(\pmod{k}\), then the system of solutions \Go{en-q-F18-18-1}{(1.)} is called a \emph{fundamental system}, and the linear forms
\[B_\beta = b_{1\beta} x_1 + b_{2\beta} x_2 + \cdots + b_{n\beta} x_n\]
are called \emph{adjoint \(\pmod{k}\)} to the forms \(A_\alpha\). The number \NFolio{F18}{109}of incongruent solutions of the congruences \Go{en-q-F18-18-2}{(2.)} is (\Go{en-F16-s11}{§ 11}, VIII) equal to \(\Pi g_\nu\), and the number of incongruent residues of the forms \Go{en-q-F18-18-3}{(3.)} is equal to \(\Pi \frac{k}{h_\nu}\). For the solutions \Go{en-q-F18-18-1}{(1.)} to form a fundamental system, it is thus (\Go{en-F16-s11}{§ 11}) necessary and sufficient that \(\Pi g_\nu = \Pi \frac{k}{h_\nu}\), or
\[(g_1 h_n)(g_2 h_{n-1}) \ldots (g_n h_1) = k^n.\]
But since \(g_\nu h_{n-\nu+1}\) is divisible by \(k\), and so \(\geq k\), this equation can hold only if for all values of \(\nu\) we have \(g_\nu h_{n-\nu+1} = k\).

II. \emph{If \(g_1\), \(g_2\), \(\ldots\) \(g_n\) are the invariants of a system of linear forms in \(n\) variables \(\pmod{k}\), then \(\frac{k}{g_1}\), \(\frac{k}{g_2}\), \(\cdots\) \(\frac{k}{g_n}\) are the invariants of the forms adjoint to them \(\pmod{k}\).}

The discussion above easily shows that the smallest number of solutions from which all the others can be composed is equal to the rank of \(B\). If \(g_s = 1\) and \(g_{s+1} > 1\), so that \(\frac{k}{g_s} = k\) and \(\frac{k}{g_{s+1}} < k\), then the rank of \(B\) is equal to \(n - s\). With the help of Theorem II, \Go{en-F18-s19}{§ 19}, this gives:

III. \emph{If in a system of homogeneous linear congruences \(\pmod{k}\) between \(n\) unknowns the determinants of order \((s+1)\) and the modulus have a divisor in common, but those of order \(s\) do not, then the congruences have a fundamental system of \(n - s\) solutions, but no fundamental system of fewer than \(n - s\) solutions.}

\Head{\SecMark{F18-s19}{§ 19. The relations between the invariants k and the elementary divisors}§ 19. The relations between the invariants \(\pmod{k}\) and the elementary divisors.}
If \(d_\lambda\) is the greatest common divisor of the determinants of order \(\lambda\) of the form \(A\) of rank \(l\) (\Go{en-F16-s1}{§ 1}), and if \(\frac{d_\lambda}{d_{\lambda-1}} = e_\lambda\) is the \(\lambda\)\textsuperscript{th} elementary divisor of \(A\) (so that \(e_\lambda = 0\) if \(\lambda > l\)), then \(A\) can be transformed by unimodular substitutions into the normal form
\[F = e_1 x_1 y_1 + e_2 x_2 y_2 + \cdots + e_l x_l y_l.\]
If \(e_{r+1}\) is divisible by \(k\), but \(e_r\) is not, and if \(g_\varrho\) is the greatest common divisor of \(k\) and \(e_\varrho\), then in the same way in which the equivalence of the forms \(G\) and \(P\) was proved in \Go{en-F18-s17}{§ 17} it turns out that \(F\) is equivalent to the form
\[G = g_1 x_1 y_1 + g_2 x_2 y_2 + \cdots + g_r x_r y_r \pmod{k}.\]
But this form, because \(g_\varrho\) is divisible by \(g_{\varrho-1}\) and \(k\) by \(g_r\), \NFolio{F18}{110}and because \(k > g_r\), is the reduced form of \(F\), and so also of \(A\) \(\pmod{k}\), and hence \(r\) is the rank and \(g_\varrho\) the \(\varrho\)\textsuperscript{th} invariant of \(A\) \(\pmod{k}\). From this it follows:

I. \emph{If the \((r+1)\)\textsuperscript{th} elementary divisor of a form is divisible by \(k\), but the \(r\)\textsuperscript{th} is not, then \(r\) is the rank of the form \(\pmod{k}\).}

II. \emph{The \(\varrho\)\textsuperscript{th} invariant of a form \(\pmod{k}\) is the greatest common divisor of \(k\) and the \(\varrho\)\textsuperscript{th} elementary divisor of the form.}

If \(A' = A + kU\) is a form congruent to the form \(A\), and if \(e'_\varrho\) is the \(\varrho\)\textsuperscript{th} elementary divisor of \(A'\), then \(g_\varrho\) is consequently also the greatest common divisor of \(k\) and \(e'_\varrho\), and therefore \(g_\varrho\) divides the \(\varrho\)\textsuperscript{th} elementary divisors of all forms congruent to \(A\). Since \(\frac{e_\lambda}{g_\lambda}\) and \(\frac{k}{g_\lambda}\) are relatively prime, one can determine a number \(v_\lambda\) such that \(\frac{e_\lambda + k v_\lambda}{g_\lambda}\) is relatively prime to \(e_l\). If the unimodular substitutions that transform \(F\) into \(A\) carry the form
\[V = v_1 x_1 y_1 + v_2 x_2 y_2 + \cdots + v_l x_l y_l\]
into \(U\), then the form \(A + kU = A'\) is equivalent to the form \(F + kV\), and therefore the \(l\) numbers \(e_\lambda + k v_\lambda\) form a system of composite elementary divisors of \(A'\) (\Go{en-F16-s6}{§ 6}). By the rule for calculating the normal elementary divisors from such a system, this shows that the \(\lambda\)\textsuperscript{th} elementary divisor \(e'_\lambda\) of \(A'\) is the product of \(g_\lambda\) and a number that is relatively prime to \(e_l\), and so also to \(e_\lambda\). Therefore \(g_\lambda\) is the greatest common divisor of \(e_\lambda\) and \(e'_\lambda\).

III. \emph{The \(\varrho\)\textsuperscript{th} invariant of a form \(A\) \(\pmod{k}\) is the greatest common divisor of the \(\varrho\)\textsuperscript{th} elementary divisors of all forms congruent to \(A\) \(\pmod{k}\).}

That is why I have also called the number \(g_\varrho\) the \emph{\(\varrho\)\textsuperscript{th} elementary divisor \(\pmod{k}\)} of \(A\). In \Go{en-F16-s11}{§ 11} I started from the following definition:

IV. \emph{The greatest common divisor \(\pmod{k}\) of the determinants of order \(\lambda\) of a form \(A\) is the greatest common divisor of the determinants of order \(\lambda\) of all forms congruent to \(A\) \(\pmod{k}\).}

From this I derived the theorem:

V. \emph{The greatest common divisor \(h_\lambda\) of the determinants of order \(\lambda\) of \(A\) \(\pmod{k}\) is the greatest common divisor of the numbers}\FA{q-F18-19-1}
\[d_\lambda, \quad d_{\lambda-1} k, \quad d_{\lambda-2} k^2, \quad \ldots \quad k^\lambda. \tag{1.}\]

Hence \(h_\lambda\) is also the greatest common divisor of the numbers\FA{q-F18-19-2}
\[k d_{\lambda-1}, \quad k d_{\lambda-2} k, \quad k d_{\lambda-3} k^2, \quad \ldots \quad k d_1 k^{\lambda-2}, \quad k k^{\lambda-1}, \tag{2.}\]
\[\FA{q-F18-19-3}\mathopen{}e_\lambda d_{\lambda-1}, \quad e_\lambda d_{\lambda-2} k, \quad e_\lambda d_{\lambda-3} k^2, \quad \ldots \quad e_\lambda d_1 k^{\lambda-2}, \quad e_\lambda k^{\lambda-1}. \tag{3.}\]
\NFolio{F18}{111}For the numbers \Go{en-q-F18-19-2}{(2.)} and the first of the numbers \Go{en-q-F18-19-3}{(3.)} are together the numbers \Go{en-q-F18-19-1}{(1.)}, and each of the remaining numbers \Go{en-q-F18-19-3}{(3.)}, \(e_\lambda d_{\lambda-\varrho}k^{\varrho-1}\), is a multiple of one of the numbers \Go{en-q-F18-19-2}{(2.)}, \(d_{\lambda-\varrho+1}k^{\varrho-1}=e_{\lambda-\varrho+1}d_{\lambda-\varrho}k^{\varrho-1}\), because \(e_\lambda\) is divisible by \(e_{\lambda-\varrho+1}\). The greatest common divisor of the numbers \Go{en-q-F18-19-2}{(2.)} is \(kh_{\lambda-1}\), that of the numbers \Go{en-q-F18-19-3}{(3.)} is \(e_\lambda h_{\lambda-1}\), that of \(k\) and \(e_\lambda\) is \(g_\lambda\), and so that of the numbers \Go{en-q-F18-19-2}{(2.)} and \Go{en-q-F18-19-3}{(3.)} is \(h_\lambda=g_\lambda h_{\lambda-1}\). From this it follows:

VI. \emph{If, \(\pmod{k}\), \(g_\lambda\) is the \(\lambda\)\textsuperscript{th} elementary divisor and \(h_\lambda\) the greatest common divisor of the determinants of order \(\lambda\) of a form, then}
\[g_\lambda=\frac{h_\lambda}{h_{\lambda-1}},\quad h_\lambda=g_1g_2\ldots g_\lambda.\]

\Head{\SecMark{F18-s20}{§ 20. Transformation by unimodular substitutions}§ 20. Transformation by unimodular substitutions.}
I. \emph{If the \(n\) numbers \(a_1\), \(a_2\), \(\ldots\) \(a_n\) and the modulus \(k\) have no divisor in common, and if \(n>1\), then one can find \(n\) numbers congruent to them \(\pmod{k}\) that have no divisor in common among themselves.}

In \Go{en-F16-s4}{§ 4} I proved that if the \(2n\) numbers \(a_\alpha\), \(b_\alpha\) have no divisor in common, and if the determinants \(a_\alpha b_\beta-a_\beta b_\alpha\) do not all vanish, one can determine a number \(x\) such that the \(n\) numbers \(a_\alpha+b_\alpha x\) have no divisor in common. So if the \(n\) numbers \(a_\alpha\) are not all equal to one another, one can choose \(x\) such that the \(n\) numbers \(a_\alpha+kx\) have no divisor in common. But if they are all equal, first replace them by \(n\) numbers congruent to them \(\pmod{k}\) that are not all equal.

I remark in passing that the theorem just used can be generalized as follows:

II. \emph{If in a system of nonhomogeneous linear functions the determinants of order two do not all vanish, then one can give the variables such values that the values of the functions have no greater divisor in common than their coefficients do.}

The transformation carried out in \Go{en-F18-s14}{§ 14} rests on the fact that one can determine \(m\) numbers \(p_\alpha\) that have no divisor in common with \(k\), and \(n\) numbers \(q_\beta\) that have no divisor in common with \(k\), such that \(\sum a_{\alpha\beta}p_\alpha q_\beta\equiv f\) \(\pmod{k}\), where \(f\) is the greatest common divisor of \(k\) and the coefficients \(a_{\alpha\beta}\). Here, if \(m=1\), one can set \(p_1=1\). Now if \(m\geq 1\) and \(n>1\), then by Theorem I one can assume that the \(m\) numbers \(p_\alpha\) by themselves have no common divisor, and likewise the \(n\) numbers \(q_\beta\). \NFolio{F18}{112}But if \(m=n=1\), one can choose \(p_1=1\) and \(q_1\) relatively prime to \(k\). The number \(q_1\) is found from the congruence \(\frac{a_{11}}{f}y\equiv 1\pmod{\frac{k}{f}}\), and so it is determined only \(\pmod{\frac{k}{f}}\).

But if the \(m\) numbers \(p_{1\alpha}\) used in \Go{en-F18-s14}{§ 14} have no divisor in common, then one can choose the determinant of order \(m\) constructed there, \(|p_{\gamma\alpha}|\), not only \(\equiv 1\) but, by Theorem I, \Go{en-F16-s2}{§ 2}, even \(=\pm 1\), and consequently carry out the whole transformation in \Go{en-F18-s14}{§ 14} by means of unimodular substitutions, except when one comes at some point to a form \(A_\varrho\) in \(1+1\) variables. But since \(A_\varrho\) has to be regarded as depending on \((m-\varrho)+(n-\varrho)\) variables, this can happen only at the last step, and even then only if \(m=n=r\), that is, if the \(n\)\textsuperscript{th} elementary divisor of \(A\) is not divisible by \(k\). Then one can make only one of the two substitutions unimodular. If in this case too one applies only unimodular substitutions, then \(A\) passes into a form \(H+kV\) congruent to the form
\[H=g_1x_1y_1+\cdots+g_{n-1}x_{n-1}y_{n-1}+g_ngx_ny_n\pmod{k},\]
where \(g_\nu\) is the \(\nu\)\textsuperscript{th} invariant of \(A\) \(\pmod{k}\). The number \(g\) is determined not \(\pmod{k}\), but only \(\pmod{\frac{k}{g_n}}\). If the determinant (of order \(n\)) of \(A\) is equal to \(a\), then that of \(H+kV\) is also equal to \(a\), because this form arises from \(A\) by unimodular substitutions. If one expands the determinant of \(H+kV\) in ascending powers of \(k\), the initial term is \(g_1g_2\ldots g_ng\), and all the following terms, because \(k\) is divisible by \(g_n\) and \(g_\nu\) by \(g_{\nu-1}\), are divisible by \(g_1g_2\ldots g_{n-1}k\). Hence \(a\equiv g_1g_2\ldots g_ng\) \(\pmod{g_1g_2\ldots g_{n-1}k}\) or
\[g\equiv\frac{a}{g_1\ldots g_{n-1}g_n}\pmod{\frac{k}{g_n}}.\]
This gives the theorems:

III. \emph{If two bilinear forms are equivalent \(\pmod{k}\), then the one can be transformed by unimodular substitutions into a form congruent to the other, except when in them the number of variables of each set is equal to the rank.}

IV. \emph{If in two bilinear forms equivalent \(\pmod{k}\) the number of variables of each set is equal to the rank \(n\), and if \(h\) is the greatest common divisor of their determinants of order \((n-1)\) \(\pmod{k}\), then for it to be possible to transform the one by unimodular substitutions} \emph{into a form \NFolio{F18}{113}congruent to the other, it is necessary and sufficient that their determinants of order \(n\) be congruent \(\pmod{hk}\).}

It also turns out that if \(A\) and \(B\) are equivalent \(\pmod{k}\), \(A\) can always be transformed into a form congruent to the form \(B\) by two substitutions one of which is unimodular. This theorem can be generalized (cf. \Go{en-F18-s17}{§ 17} \Go{en-q-F18-17-1}{(1.)}) as follows:

V. \emph{If \(B\) is contained in \(A\) \(\pmod{k}\), then \(A\) can be transformed into a form congruent to the form \(B\) by two substitutions one of which is unimodular.}

Theorem IV has an analogue in the theory of absolute equivalence as well. For while two equivalent forms can in general be transformed into each other by two substitutions whose determinants are equal to \(+1\) or \(-1\) as one pleases, in the case where in both forms the number of variables of each set is equal to the rank, the product of the two determinants of the substitutions must be equal to the quotient of the determinants of the two forms.

If \(A=\sum a_{\alpha\beta}x_\alpha y_\beta\) is a form in \(n+n\) variables whose determinant \(|a_{\alpha\beta}|\equiv 1\) \(\pmod{k}\), then its invariants \(g_\nu\) \(\pmod{k}\) are all \(1\), and likewise the number \(g=1\). Therefore \(A\) can be transformed by unimodular substitutions into \(H+kV\), where \(H=x_1y_1+\cdots+x_ny_n\). If by the inverse substitutions, which are likewise unimodular, \(-V\) passes into \(U\), then the same substitutions transform \(H\) into \(A+kU\), and consequently the determinant \(|a_{\alpha\beta}+ku_{\alpha\beta}|=1\), because it is composed of three unimodular determinants.

VI. \emph{If a determinant is congruent to \(1\) \(\pmod{k}\), then one can construct a unimodular determinant whose elements are congruent \(\pmod{k}\), in order, to those of the given determinant.}

\Head{\SecMark{F18-s21}{§ 21. Containment of one form in another}§ 21. Containment of one form in another.}
If the form \(A=\sum a_{\alpha\beta}x_\alpha y_\beta\) passes by the substitutions
\[x_\alpha=\sum\limits_{\gamma}p_{\gamma\alpha}x'_\gamma,\quad y_\beta=\sum\limits_{\delta}q_{\beta\delta}y'_\delta\]
into \(A'=\sum a'_{\gamma\delta}x'_\gamma y'_\delta\), then \(A'\) is said to be (absolutely) contained in \(A\). Two forms that contain each other are called equivalent. In a class of equivalent forms, those that contain the fewest variables contain equally many of each set. If their number is \NFolio{F18}{114}equal to \(l+l\), then \(l\) is called the rank of the class, and also the rank of each form of the class. The rank \(l\) of a form \(A\) is determined by the fact that its determinants of order \((l+1)\) all vanish, but those of order \(l\) do not all vanish. If \(A'\) is contained in \(A\), then (\Go{en-F16-s1}{§ 1}) the rank \(l'\) of \(A'\) is not greater than the rank \(l\) of \(A\); and since \(A'\) is then also contained in \(A\) with respect to every modulus \(k\), by Theorem II, \Go{en-F18-s15}{§ 15}, the rank of \(A'\) \(\pmod{k}\) is not greater than that of \(A\) either. If \(e_\lambda\) and \(e'_\lambda\) are the \(\lambda\)\textsuperscript{th} elementary divisors, so that
\[F = \sum e_\lambda x_\lambda y_\lambda \quad \text{and} \quad F' = \sum e'_\lambda x'_\lambda y'_\lambda\]
are the normal forms of \(A\) and \(A'\), then by Theorem I, \Go{en-F18-s19}{§ 19} the rank of \(A\) \(\pmod{e_\lambda}\) is smaller than \(\lambda\), hence so is that of \(A'\), and consequently, by the same theorem, \(e'_\lambda\) is divisible by \(e_\lambda\). If conversely \(l' \leq l\) and \(e'_\lambda\) is divisible by \(e_\lambda\), then \(F\) passes by the substitutions\FA{q-F18-21-1}
\[\begin{gathered} x_\lambda = x'_\lambda \quad (\lambda = 1, 2, \ldots l), \\ y_\mu = \frac{e'_\mu}{e_\mu} y'_\mu \quad (\mu = 1, 2, \ldots l'), \qquad y_\nu = 0 \ldotp y'_\nu \quad (\nu = l'+1, \ldots l)\end{gathered} \tag{1.}\]
into \(F'\). This gives the theorem (a special case of it is given by Mr. \emph{Stephen Smith}, Phil. Trans. vol. 151, p. 320; Proc. of the Lond. math. soc., 1873 vol. IV, p. 244.):

I. \emph{For a bilinear form \(B\) to be contained in another, \(A\), it is necessary and sufficient that the rank of \(B\) be not greater than the rank of \(A\), and that the \(\lambda\)\textsuperscript{th} elementary divisor of \(B\) be divisible by the \(\lambda\)\textsuperscript{th} elementary divisor of \(A\).}

Since one can transform \(A\) into \(F\) and \(F'\) into \(A'\) by unimodular substitutions (\Go{en-F16-s5}{§ 5}), the equations \Go{en-q-F18-21-1}{(1.)} give the theorem:

II. \emph{If \(B\) is contained in \(A\), then \(A\) can be transformed into \(B\) by two substitutions one of which is unimodular.}

From Theorems II, \Go{en-F18-s17}{§ 17} and II, \Go{en-F18-s19}{§ 19} it also follows:

III. \emph{If the rank \(l\) of the form \(B\) is not greater than that of \(A\), if the \(l\)\textsuperscript{th} elementary divisor \(k\) of \(B\) is divisible by the \(l\)\textsuperscript{th} elementary divisor of \(A\), and if \(B\) is contained in \(A\) \(\pmod{k}\), then \(B\) is also absolutely contained in \(A\).}

If \(A\) and \(B\) are two bilinear forms, I have called the form
\[P = \sum \frac{\partial A}{\partial y_\varkappa} \frac{\partial B}{\partial x_\varkappa}\]
composed of \(A\) and \(B\) (this Journal vol. 84 p. 2). It is obtained from \(A\) \([B]\) by leaving the variables \(x_\alpha\) \([y_\beta]\) unchanged \NFolio{F18}{115}and replacing the variables \(y_\beta\) \([x_\alpha]\) by \(\frac{\partial B}{\partial x_\beta}\) \(\left[\frac{\partial A}{\partial y_\alpha}\right]\), and so it is contained in \(A\) as well as in \(B\). So if \(e_\lambda\), \(e'_\lambda\), \(e''_\lambda\) are the \(\lambda\)\textsuperscript{th} elementary divisors of \(P\), \(A\), \(B\), then \(e_\lambda\) is divisible by \(e'_\lambda\) as well as by \(e''_\lambda\). Furthermore, every determinant of order \(\lambda\) of \(P\) is a sum of products, each of one determinant of order \(\lambda\) of \(A\) and one of \(B\). So if \(d_\lambda\), \(d'_\lambda\), \(d''_\lambda\) are the greatest common divisors of the determinants of order \(\lambda\) of \(P\), \(A\), \(B\), then \(d_\lambda\) is divisible by \(d'_\lambda d''_\lambda\). From this it follows:

IV. \emph{The greatest common divisor of the determinants of order \(\lambda\) of a form composed of several forms is divisible by the product of the greatest common divisors of the determinants of order \(\lambda\) of these forms; and the \(\lambda\)\textsuperscript{th} elementary divisor of the former is divisible by the least common multiple of the \(\lambda\)\textsuperscript{th} elementary divisors of the latter.}

If \(f\) is a particular minor of order \(\lambda\) of \(A\), then the form \(B\) in \(\lambda+\lambda\) variables whose determinant is \(f\) is obtained from \(A\) by leaving \(\lambda\) variables of each set unchanged and setting the others equal to \(0\), and hence \(B\) is contained in \(A\). So if \(g\) is the greatest common divisor of the determinants of order \((\lambda-1)\) of \(B\), then by Theorem I the \(\lambda\)\textsuperscript{th} elementary divisor \(\frac{f}{g}\) of \(B\) is divisible by the \(\lambda\)\textsuperscript{th} elementary divisor \(e_\lambda\) of \(A\). If the minors of order \(\lambda\) of \(A\), in any sequence, are equal (in absolute value) to \(f_1\), \(f_2\), \(f_3\), \(\ldots\), if \(g_\alpha\) is the greatest common divisor of the minors of order \((\lambda-1)\) of \(f_\alpha\), and \(\frac{f_\alpha}{g_\alpha} = h_\alpha\), then accordingly the numbers \(h_1\), \(h_2\), \(h_3\), \(\ldots\), all of them, and hence also their greatest common divisor \(h\), are divisible by \(e_\lambda\).

If \(d_\lambda\) and \(d_{\lambda-1}\) are the greatest common divisors of the determinants of orders \(\lambda\) and \((\lambda-1)\) of \(A\), then \(g_\alpha\) is divisible by \(d_{\lambda-1}\), and consequently \(\frac{f_\alpha}{d_{\lambda-1}}\) by \(\frac{f_\alpha}{g_\alpha} = h_\alpha\), and so also by \(h\). Hence \(h\) also divides the greatest common divisor of all the numbers \(\frac{f_\alpha}{d_{\lambda-1}}\), which is \(\frac{d_\lambda}{d_{\lambda-1}} = e_\lambda\). Since \(e_\lambda\) is accordingly divisible by \(h\), and \(h\) by \(e_\lambda\), \(h = e_\lambda\). (\emph{Stephen Smith}, Phil. Trans. vol. 151, p. 318; Proc. of the Lond. math. soc. 1873, vol. IV, p. 237.)

V. \emph{If one divides each determinant of order \(\lambda\) of a form by the greatest common divisor of its first minors, then the greatest common divisor of all these quotients is equal to the \(\lambda\)\textsuperscript{th} elementary divisor of the form.}

\NFolio{F18}{116}If a prime number \(p\) is contained in \(d_\lambda\), \(d_{\lambda-1}\), \(f_\alpha\), \(g_\alpha\) to the degrees \(\delta\), \(\delta'\), \(\delta+\varkappa\), \(\delta'+\varkappa'\), then it is contained in \(e_\lambda\) and \(h_\alpha\) to the degrees \(\delta-\delta'\) and \(\delta-\delta'+\varkappa-\varkappa'\). Since \(h_\alpha\) is divisible by \(e_\lambda\), consequently \(\varkappa \geq \varkappa'\). Since \(\varkappa\) and \(\varkappa'\) are not negative, it must therefore be that if \(\varkappa = 0\), then also \(\varkappa' = 0\). Repeated application of this theorem gives (\emph{Stephen Smith} loc. cit.)

VI. \emph{If \(f\) is a minor of order \(\lambda\) of a form \(A\) that contains the prime number \(p\) to no higher power than all the minors of order \(\lambda\) of \(A\) do, then among the minors of order \(\mu\) of \(f\) there are also some that contain \(p\) to no higher power than all the minors of order \(\mu\) of \(A\) do.}

The theorems developed here can be carried over, with slight modifications (which concern in particular the expression \((A, k)\)), to the case where the coefficients \(a_{\alpha\beta}\) of \(A\) are not integers but polynomials in a parameter \(s\). The last theorem then easily yields the results that Mr. \emph{Stickelberger} found in his paper \emph{Ueber Schaaren von bilinearen und quadratischen Formen} \textup{[On Pencils of Bilinear and Quadratic Forms]}, this Journal vol. 86, p. 20.

Zurich, January 1879.

\UnitStart{F19}{1}{1880b. Addition and Multiplication of Elliptic Functions}{1}
\Source{With Ludwig Stickelberger. \emph{Journal für die reine und angewandte Mathematik} 88 (1880), pp.~146–184}
\NFolio{F19}{146}\ChapTitle{On the Addition and Multiplication of Elliptic Functions}
\Center{(By Messrs. \emph{Frobenius} and \emph{Stickelberger} in Zurich.)}
\ShortRule
\emph{Jacobi} (this Journal vol. 7, p. 41) expanded the square root of a polynomial of degree four into a continued fraction with the help of the multiplication of elliptic functions, after \emph{Abel} (this Journal vol. 1, p. 185) had already drawn attention to the connection between this continued fraction expansion and elliptic integrals. The formulas that \emph{Jacobi} gave without proof were derived by Mr. \emph{Borchardt} from \emph{Abel}'s theorem and extended to the continued fraction expansion of the square root of an arbitrary polynomial (this Journal vol. 48, p. 69). On the other hand, \emph{Jacobi} also gave general formulas for converting a power series into a continued fraction (this Journal vol. 15, p. 119--124; vol. 30, p. 148--156; cf. also \emph{Joachimsthal}, this Journal vol. 48, p. 397). So to get the formulas for the multiplication of elliptic functions, we simply brought together these algebraic expressions and the transcendental ones for the elements of the continued fraction expansion of the square root of a polynomial of degree four. In this way we find the multiplication formulas both in the form given by Mr. \emph{Brioschi} (Compt. Rend. t. 59, p. 770) and in the substantially different form in which Mr. \emph{Kiepert} (this Journal vol. 76, p. 21) derived them.

A close examination of the case in which the continued fraction is periodic led us to a remarkable connection between its convergents and the inverse transformation of elliptic functions. As is well known, the function\Fn{For Mr. \emph{Weierstrass}'s notation used below, cf. \emph{Kiepert}, this Journal vol. 76, p. 22.} \(\wp(u) = \wp(u; \omega, \omega')\) can be expressed rationally in terms of the function \(\bar{\wp}(u) = \wp(u; \omega, n\omega')\), \NFolio{F19}{147}and conversely \(\bar{\wp}(u)\) is an algebraic function of \(\wp(u)\) expressible by radicals. Mr. \emph{Kiepert}'s representation of this function (this Journal vol. 76, p. 40) suffers from the same drawback that \emph{Gauss} (Werke II, p. 249) criticized in \emph{Lagrange}'s account of Gauss's method for solving cyclotomic equations. Mr. \emph{Kiepert} finds the expression for \(\bar{\wp}(u)\) in terms of \(\wp(u)\) by differentiating an equation of the form
\[n\frac{\sigma'}{\sigma}(u; \omega, n\omega') = \frac{\sigma'}{\sigma}(u; \omega, \omega')+cu+R_1+R_2+\cdots+R_{n-1},\]
where \(c\) is a constant and \(R_\nu^n\) is a polynomial in \(\wp(u)\) and \(\wp'(u)\), for which he derives a very elegant expression in determinant form. But those \(n\)\textsuperscript{th} roots can all be expressed rationally in terms of one of them, say \(R_{n-1} = R\), as \emph{Jacobi} (this Journal vol. 4, p. 191) had already indicated and Mr. \emph{Sylow} (Forhandlingar i Vid. Selsk. i Christiania, 1864, p. 80) worked out in more detail. If we set
\[R_\nu R^\nu = V_\nu = T_\nu-\frac{1}{2}\wp'(u)U_\nu, \quad R_{n-1}^n = V_{n-1},\]
then \(T_\nu\) and \(U_\nu\) are polynomials in \(\wp(u)\), and \(\frac{T_\nu}{U_\nu}\) is the \(\nu\)\textsuperscript{th} convergent of the continued fraction into which we can convert the series obtained by expanding \(\frac{1}{2}\wp'(u)\) in powers of \(\wp(u)-\wp\left(\frac{2\omega}{n}\right)\).

For the purpose the continued fraction serves here, it makes no difference whether it converges or not; it serves only to collect all its convergents in symbolic form (cf. \emph{Abel}, loc. cit. p. 198). The \(n\)\textsuperscript{th} convergent of the continued fraction that \emph{Abel} and \emph{Jacobi} developed for the square root of a polynomial of degree four in \(x\) can be defined a priori by requiring its expansion in descending powers of \(x\) to agree in the first \(2n+1\) terms with the corresponding expansion of the root. So this continued fraction gives no convergent whose expansion agrees with that of the root in exactly \(2n\) terms. By recasting it to give both kinds of convergents, we also achieved a considerable simplification in form. To pass from one complete quotient \(q\) to the next, \(q'\), \emph{Abel} sets \(q = v+\frac{1}{q'}\), where \(q'\) becomes infinite at \(x = \infty\), \NFolio{F19}{148}so that \(v\) is the sum of the terms in the expansion of \(q\) in descending powers of \(x\) that contain positive powers of \(x\), including the constant term. We, however, take for \(v\) only the term in the expansion of \(q\) that contains the highest nonnegative power of \(x\) (thus zero if \(q\) vanishes at \(x = \infty\)). In general, Abel's \(v\) is of the form \(ax+b\), while ours is alternately of the form \(ax\) or \(b\).

The addition formulas for elliptic functions can also be derived by a method like the one used for the multiplication formulas: instead of the continued fraction for \(y = \frac{1}{2}\wp'(u)\), that is, instead of the rational functions whose expansions agree as closely as possible with the expansion of \(y\), we consider rational functions that agree with \(y\) at as many distinct given values as possible.

\Head{\SecMark{F19-s1}{§ 1. Conversion of a Power Series into a Continued Fraction}§ 1.}
\Head{Conversion of a Power Series into a Continued Fraction.}
If \(y = a_0+a_1x+a_2x^2+\cdots\) is a series arranged in ascending powers of \(x\), we can in general find a rational function \(\frac{T}{U}\) whose numerator has degree \(m\) and whose denominator has degree \((n-1)\), and whose expansion in ascending powers of \(x\) agrees with \(y\) through the \((m+n-1)\)\textsuperscript{th} power, so that the series expansion of \(\frac{T}{U}-y = \frac{V}{U}\) begins with \(x^{m+n}\); and it is easy to see that at most one fraction can satisfy these conditions. If\FA{q-F19-1-1}
\[T = t_0+t_1x+\cdots+t_mx^m, \quad U = u_0+u_1x+\cdots+u_{n-1}x^{n-1}, \tag{1.}\]
then the hypothesis
\[\begin{gathered} t_0+t_1x+\cdots+t_mx^m \\ = (a_0+a_1x+\cdots+a_{m+n-1}x^{m+n-1}+a'_{m+n}x^{m+n}+\cdots)(u_0+u_1x+\cdots+u_{n-1}x^{n-1})\end{gathered}\]
gives the equations\FA{q-F19-1-2}
\[t_\mu = a_0u_\mu+a_1u_{\mu-1}+\cdots+a_\mu u_0 \qquad (\mu = 0, 1, \ldots m), \tag{2.}\]
\[\FA{q-F19-1-3}\mathopen{}0 = a_0u_\nu+a_1u_{\nu-1}+\cdots+a_\nu u_0 \qquad (\nu = m+1, \ldots m+n-1), \tag{3.}\]
in which we are to set \(u_\lambda = 0\) if \(\lambda > n-1\). These \(m+n\) homogeneous linear equations in the \(m+n+1\) coefficients to be determined can always be satisfied by values of the unknowns that are \NFolio{F19}{149}not all zero. For particular values of the coefficients \(a_\alpha\), the fraction \(\frac{T}{U}\) so found may be reducible, or the coefficients \(t_m\) or \(u_{n-1}\) may be zero. But the quantities \(u_\nu\) cannot all be zero, since by equations \Go{en-q-F19-1-2}{(2.)} the quantities \(t_\mu\) would then all vanish as well.

We denote the functions \(T\) and \(U\) by \(T_{2n}\) and \(U_{2n}\) when \(m = n\), and by \(T_{2n+1}\) and \(U_{2n+1}\) when \(m = n+1\). Equations \Go{en-q-F19-1-1}{(1.)}, \Go{en-q-F19-1-2}{(2.)}, and \Go{en-q-F19-1-3}{(3.)} give\FA{q-F19-1-4}
\[\left\{\begin{aligned} (-1)^nc_{2n}U_{2n} &=
, \end{aligned}\right. \tag{4.}\]
where \(c_{2n}\) and \(c_{2n+1}\) are undetermined constants. We choose them so that the coefficient of \(x^{n-1}\) in \(U_{2n}\) and the coefficient of \(x^{n+1}\) in \(T_{2n+1}\) are both 1. We therefore set\FA{q-F19-1-5}
\[(-1)^nc_{2n} = %
, \tag{5.}\]
and to make this choice possible we assume that all the determinants \Go{en-q-F19-1-5}{(5.)} that enter the calculation are nonzero. Since by formulas \Go{en-q-F19-1-4}{(4.)}\FA{q-F19-1-6}
\[U_n(0) = -\frac{c_{n-1}}{c_n},\tag{6.}\]
\(U_n\) cannot then vanish at \(x = 0\). If we further set
\[T_n-yU_n = V_n, \tag{7.}\]
\NFolio{F19}{150}formulas \Go{en-q-F19-1-4}{(4.)} give the equations\FA{q-F19-1-8}
\[\left\{\begin{aligned} (-1)^{n+1}c_{2n}V_{2n} &= %
. \end{aligned}\right. \tag{8.}\]
Thus the expansion of \(V_n\) begins with \((-1)^n\frac{c_{n+1}}{c_n}x^n\). Finally, if
\[(-1)^nb_{2n} = %
, \tag{9.}\]
the coefficient of \(x^n\) in \(T_{2n}\) is \(\frac{b_{2n}}{c_{2n}}\), and the coefficient of \(x^{n-1}\) in \(U_{2n+1}\) is \(\frac{b_{2n+1}}{c_{2n+1}}\). In particular,
\[\begin{gathered} \begin{array}{lll} U_1 = 0, & U_2 = 1, & U_3 = \frac{1}{a_2}, \\ T_1 = x, & T_2 = a_0+a_1x, & T_3 = \frac{a_0+a_1x+a_2x^2}{a_2}, \\ V_1 = x, & V_2 = -a_2x^2-a_3x^3-\cdots, & V_3 = -\frac{a_3x^3+a_4x^4+\cdots}{a_2}, \end{array} \\ \begin{array}{llll} c_1 = 1, & c_2 = -1, & c_3 = a_2, & c_4 = a_3, \\ b_1 = 0, & b_2 = -a_1, & b_3 = 1, & b_5 = a_4. \end{array} \end{gathered}\]

The two equations \(T_n-yU_n = V_n\), \(T_{n+1}-yU_{n+1} = V_{n+1}\) give \(T_nU_{n+1}-T_{n+1}U_n = V_nU_{n+1}-V_{n+1}U_n\). The expansion of the left-hand side in ascending powers of \(x\) ends with the term \((-1)^{n+1}x^n\), while that of the right-hand side begins with \((-1)^{n+1}x^n\). Consequently,\FA{q-F19-1-10}
\[T_nU_{n+1}-T_{n+1}U_n = (-1)^{n+1}x^n. \tag{10.}\]
\NFolio{F19}{151}Thus the greatest common divisor of \(T_n\) and \(U_n\) can only be a power of \(x\), so since \(U_n\) does not vanish at \(x = 0\), the fraction \(\frac{T_n}{U_n}\) is irreducible. Equation \Go{en-q-F19-1-10}{(10.)} and the analogous equation \(T_{n-1}U_n-T_nU_{n-1} = (-1)^nx^{n-1}\) give \(T_n(U_{n+1}-xU_{n-1}) = U_n(T_{n+1}-xT_{n-1})\). The left-hand side is therefore divisible by \(U_n\), and since \(T_n\) and \(U_n\) are relatively prime, \(U_{n+1}-xU_{n-1}\) is divisible by \(U_n\). Since the former function has degree no greater than the latter, their quotient is a constant, which we will denote by \(k_n\). Thus\FA{q-F19-1-11}
\[T_{n+1} = k_nT_n+xT_{n-1}, \tag{11.}\]
\[\FA{q-F19-1-12}\mathopen{}U_{n+1} = k_nU_n+xU_{n-1}, \tag{12.}\]
\[\FA{q-F19-1-13}\mathopen{}V_{n+1} = k_nV_n+xV_{n-1}. \tag{13.}\]

Setting \(x = 0\) in formula \Go{en-q-F19-1-12}{(12.)} gives, by equation \Go{en-q-F19-1-6}{(6.)},\FA{q-F19-1-14}
\[k_n = \frac{c_n^2}{c_{n-1}c_{n+1}}, \quad k_1 = a_1, \quad k_2 = \frac{1}{a_2}. \tag{14.}\]
Comparing the coefficients of the highest powers of \(x\) in formula \Go{en-q-F19-1-11}{(11.)} when \(n\) is odd, and in formula \Go{en-q-F19-1-12}{(12.)} when \(n\) is even, we find\FA{q-F19-1-15}
\[k_n = \frac{b_{n+1}}{c_{n+1}}-\frac{b_{n-1}}{c_{n-1}}, \quad k_1 = \frac{b_2}{c_2}, \quad k_2 = \frac{b_3}{c_3}, \tag{15.}\]
and hence\FA{q-F19-1-16}
\[\frac{b_{n+1}}{c_{n+1}} = k_n+k_{n-2}+k_{n-4}+\cdots, \tag{16.}\]
where the series ends with \(k_2\) or \(k_1\), according as \(n\) is even or odd. Comparing the two values of \(k_n\) gives the familiar determinant relation\FA{q-F19-1-17}
\[b_{n+1}c_{n-1}-b_{n-1}c_{n+1} = c_n^2. \tag{17.}\]

If we set\FA{q-F19-1-18}
\[W_n = -\frac{V_{n+1}}{V_n}, \quad W_1 = \frac{y-a_0-a_1x}{x}, \tag{18.}\]
formula \Go{en-q-F19-1-13}{(13.)} gives\FA{q-F19-1-19}
\[W_{n-1} = \frac{x}{k_n+W_n}, \tag{19.}\]
and hence the continued fraction expansion
\[\frac{y-a_0}{x} = k_1+\cfrac{x}{k_2+\cfrac{x}{k_3+\ddots+\cfrac{x}{k_n+W_n}}}. \tag{20.}\]
\NFolio{F19}{152}By recursion formulas \Go{en-q-F19-1-11}{(11.)} and \Go{en-q-F19-1-12}{(12.)}, the \(n\)\textsuperscript{th} convergent of the continued fraction derived for \(y\) is
\[\frac{T_n}{U_n} = a_0+a_1x+\cfrac{x^2}{k_2+\cfrac{x}{k_3+\ddots+\cfrac{x}{k_{n-1}}}}. \tag{21.}\]

For the application we have in mind, it is important to consider a special case in which the quantities \(c_n\) are not all nonzero. Let the coefficients \(a_n\) be functions of a variable, and let that variable approach a value at which \(c_m\) vanishes but \(c_{m-1}\) and \(c_{m+1}\) do not, and at which all the quantities \(a_n\) that enter into the calculation remain finite. Relations \Go{en-q-F19-1-17}{(17.)} give
\[b_{m+2}c_m-b_mc_{m+2} = c_{m+1}^2, \quad b_mc_{m-2}-b_{m-2}c_m = c_{m-1}^2,\]
and since \(c_m = 0\), they give\FA{q-F19-1-22}
\[-b_mc_{m+2} = c_{m+1}^2, \quad b_mc_{m-2} = c_{m-1}^2; \tag{22.}\]
under this assumption \(c_{m+2}\) and \(c_{m-2}\) are therefore nonzero as well. Since the functions \(T_m\), \(U_m\), \(V_m\) are fractions with denominator \(c_m\), we consider their numerators \((c_mT_m)\), \((c_mU_m)\), \((c_mV_m)\) instead. Formulas \Go{en-q-F19-1-13}{(13.)} and \Go{en-q-F19-1-14}{(14.)} give
\[(c_mV_m) = \frac{c_{m-1}^2}{c_{m-2}}V_{m-1}+c_mxV_{m-2}, \quad V_{m+1} = \frac{c_m}{c_{m-1}c_{m+1}}(c_mV_m)+xV_{m-1},\]
so for \(c_m = 0\) we have by \Go{en-q-F19-1-22}{(22.)}\FA{q-F19-1-23}
\[\left\{\begin{aligned} (c_mV_m) &= b_mV_{m-1}, \quad V_{m+1} = xV_{m-1}, \\ (c_mU_m) &= b_mU_{m-1}, \quad U_{m+1} = xU_{m-1}, \\ (c_mT_m) &= b_mT_{m-1}, \quad T_{m+1} = xT_{m-1},\end{aligned}\right. \tag{23.}\]
and hence
\[\frac{T_{m-1}}{U_{m-1}} = \frac{(c_mT_m)}{(c_mU_m)} = \frac{T_{m+1}}{U_{m+1}}, \tag{24.}\]
\[\FA{q-F19-1-25}\mathopen{}T_{m-1}U_{m+2}-T_{m+2}U_{m-1} = (-1)^mx^m, \tag{25.}\]
\[V_{m+3} = k_{m+2}V_{m+2}+x^2V_{m-1}. \tag{26.}\]
Formula \Go{en-q-F19-1-23}{(23.)} shows that \((c_mV_m)\) is not identically zero. Using the relations
\[U_{m-1}(0) = -\frac{c_{m-2}}{c_{m-1}}, \quad U_{m+2}(0) = -\frac{c_{m+1}}{c_{m+2}},\]
\NFolio{F19}{153}we conclude from formula \Go{en-q-F19-1-25}{(25.)}, just as above, that the fractions \(\frac{T_{m-1}}{U_{m-1}}\) and \(\frac{T_{m+2}}{U_{m+2}}\) are irreducible.

If we set \(n\) in formula \Go{en-q-F19-1-13}{(13.)} successively equal to \(m-1\), \(m\), and \(m+1\) and eliminate \(V_m\) and \(V_{m+1}\) from the three equations, we get
\[V_{m+2} = (k_{m-1}k_mk_{m+1}+(k_{m-1}+k_{m+1})x)V_{m-1}+(k_mk_{m+1}+x)xV_{m-2},\]
or by \Go{en-q-F19-1-14}{(14.)} and \Go{en-q-F19-1-15}{(15.)},
\[V_{m+2} = \left(\frac{c_{m-1}c_{m+1}}{c_{m-2}c_{m+2}}+\left(\frac{b_{m+2}}{c_{m+2}}-\frac{b_{m-2}}{c_{m-2}}\right)x\right)V_{m-1}+\left(\frac{c_mc_{m+1}}{c_{m-1}c_{m+2}}+x\right)xV_{m-2}.\]
Setting
\[\frac{c_{m-1}c_{m+1}}{c_{m-2}c_{m+2}} = k'_{m-1}, \quad \frac{b_{m+2}}{c_{m+2}}-\frac{b_{m-2}}{c_{m-2}} = k'_{m+1}, \tag{27.}\]
we have for \(c_m = 0\)\FA{q-F19-1-28}
\[V_{m+2} = (k'_{m-1}+k'_{m+1}x)V_{m-1}+x^2V_{m-2},\tag{28.}\]
and hence
\[W_{m-2} = \frac{x^2}{k'_{m-1}+k'_{m+1}x+xW_{m+1}} = \frac{x^2}{k'_{m-1}+k'_{m+1}x+\cfrac{x^2}{k_{m+2}+W_{m+2}}}. \tag{29.}\]
Formulas \Go{en-q-F19-1-23}{(23.)} and \Go{en-q-F19-1-28}{(28.)} give the equation
\[k'_{m-1}V_{m-1}+x^2V_{m-2} = V_{m+2}-k'_{m+1}V_{m+1}.\]
If we denote the common value of the two expressions by
\[V'_m = T'_m-yU'_m, \tag{30.}\]
then, since \(k_m = 0\), we have
\[V'_m = k'_{m-1}V_{m-1}+x^2V_{m-2}, \quad V_{m+1} = k_mV'_m+xV_{m-1}, \quad V_{m+2} = k'_{m+1}V_{m+1}+V'_m, \tag{31.}\]
\[T_{m-1}U'_m-T'_mU_{m-1} = (-1)^mx^m, \quad T'_mU_{m+1}-T_{m+1}U'_m = (-1)^{m+1}x^{m+1}. \tag{32.}\]
So if we set
\[W'_{m-1} = -\frac{V'_m}{V_{m-1}}, \quad W'_m = -\frac{V_{m+1}}{V'_m}, \tag{33.}\]
we have
\[W_{m-2} = \frac{x^2}{k'_{m-1}+W'_{m-1}}, \quad W'_{m-1} = \frac{x}{k_m+W'_m}, \quad W'_m = \frac{1}{k'_{m+1}+W_{m+1}}, \tag{34.}\]
\[W_{m-2} = \cfrac{x^2}{k'_{m-1}+\cfrac{x}{k_m+\cfrac{1}{k'_{m+1}+W_{m+1}}}}. \tag{35.}\]

\NFolio{F19}{154}\Head{\SecMark{F19-s2}{§ 2. Lemmas from the Theory of Elliptic Functions}§ 2.}
\Head{Lemmas from the Theory of Elliptic Functions.}
By an \emph{elliptic function} we mean any doubly periodic function that has the character of a rational function at every finite point (cf. this Journal vol. 83, p. 177). The most important forms in which any elliptic function \(\varphi(u)\) can be expressed are the following:

1. If \(\varphi(u)\) vanishes at \(u = v_1, \ldots v_n\) and the congruent values, and becomes infinite at \(u = u_1, \ldots u_m\) (each value counted as many times as its order indicates), then \(m = n > 1\) and \(\sum u_\alpha-\sum v_\alpha\) is equal to a period. We can therefore replace the \(2n\) quantities \(u_\alpha\) and \(v_\alpha\) by congruent ones so that\FA{q-F19-2-1}
\[u_1+u_2+\cdots+u_n = v_1+v_2+\cdots+v_n.\tag{1.}\]
Then\FA{q-F19-2-2}
\[\varphi(u) = C\frac{\sigma(u-v_1)\sigma(u-v_2)\ldots\sigma(u-v_n)}{\sigma(u-u_1)\sigma(u-u_2)\ldots\sigma(u-u_n)}, \tag{2.}\]
where \(C\) is a constant (\emph{Hermite}, this Journal vol. 32, p. 289). For example,\FA{q-F19-2-3}
\[\wp(u)-\wp(v) = \frac{\sigma(v+u)\sigma(v-u)}{\sigma(u)^2\sigma(v)^2}. \tag{3.}\]
The number \(n\) is called the \emph{degree} of the elliptic function \(\varphi(u)\).

2. Suppose that \(\alpha\) of the quantities \(u_1, \ldots u_n\) are congruent to \(a\), \(\beta\) of them to \(b\), and so on, and that in the expansions of \(\varphi(u)\) in powers of \(u-a\), \(u-b\), \(\ldots\), the sums of the terms with negative powers are
\[\begin{gathered} A\frac{1}{u-a}-A_0D\frac{1}{u-a}-\cdots-A_{\alpha-2}D^{\alpha-1}\frac{1}{u-a}, \\ B\frac{1}{u-b}-B_0D\frac{1}{u-b}-\cdots-B_{\beta-2}D^{\beta-1}\frac{1}{u-b}, \quad \ldots.\end{gathered}\]
Then\FA{q-F19-2-4}
\[A+B+C+\cdots = 0\tag{4.}\]
and\FA{q-F19-2-5}
\[\left\{\begin{aligned} \varphi(u) = H&+A\frac{\sigma'}{\sigma}(u-a)+A_0\wp(u-a)+\cdots+A_{\alpha-2}\wp^{(\alpha-2)}(u-a) \\ &+B\frac{\sigma'}{\sigma}(u-b)+B_0\wp(u-b)+\cdots+B_{\beta-2}\wp^{(\beta-2)}(u-b)+\cdots, \end{aligned}\right. \tag{5.}\]
where \(H\) is a constant. If the \(n\) values \(u_1, \ldots u_n\) are all incongruent, the coefficient of \(\frac{1}{u-u_1}\) in the expansion of \(\varphi(u)\) is \(C\frac{\sigma(u_1-v_1)\ldots\sigma(u_1-v_n)}{\sigma(u_1-u_2)\ldots\sigma(u_1-u_n)}\), or, if we set
\[f(u) = \sigma(u-u_1)\ldots\sigma(u-u_n), \quad g(u) = \sigma(u-v_1)\ldots\sigma(u-v_n),\]
\NFolio{F19}{155}it is \(C\frac{g(u_1)}{f'(u_1)}\). It therefore follows from formula \Go{en-q-F19-2-4}{(4.)} that under hypothesis \Go{en-q-F19-2-1}{(1.)} the relation
\[\frac{g(u_1)}{f'(u_1)}+\frac{g(u_2)}{f'(u_2)}+\cdots+\frac{g(u_n)}{f'(u_n)} = 0\tag{6.}\]
holds. For example, for \(n = 3\) we have\FA{q-F19-2-7}
\[\left\{\begin{gathered} \sigma(u+v)\sigma(u-v)\sigma(v'+v'')\sigma(v'-v'') \\ +\sigma(u+v')\sigma(u-v')\sigma(v''+v)\sigma(v''-v)+\sigma(u+v'')\sigma(u-v'')\sigma(v+v')\sigma(v-v') = 0. \end{gathered}\right. \tag{7.}\]

If \(u_1, \ldots u_n\) are all zero, so that \(\varphi(u)\) becomes infinite to order \(n\) only at \(u = 0\), equations \Go{en-q-F19-2-4}{(4.)} and \Go{en-q-F19-2-5}{(5.)} give
\[\varphi(u) = H+A_0\wp(u)+A_1\wp'(u)+\cdots+A_{n-2}\wp^{(n-2)}(u). \tag{8.}\]
We can therefore express the powers of \(\wp(u)\) linearly in terms of its even derivatives and, by solving these linear equations, express \(\wp^{(2n-2)}(u)\) (and by differentiation also \(\frac{\wp^{(2n-1)}(u)}{\wp'(u)}\)) as polynomials of degree \(n\) in \(\wp(u)\). Thus \(\varphi(u)\) too is a polynomial in \(\wp(u)\) and \(\wp'(u)\).

3. Every elliptic function \(\varphi(u)\) can be expressed as a rational function of \(\wp(u)\) and \(\wp'(u)\), and if it is even, as a rational function of \(\wp(u)\) alone. Indeed, by equation \Go{en-q-F19-2-2}{(2.)}, \(\frac{\varphi(u)}{C}\) is the quotient of the two elliptic functions
\[\frac{\sigma(u-v_1)\ldots\sigma(u-v_n)\sigma(u+v_1+\cdots+v_n)}{\sigma(u)^{n+1}}, \quad \frac{\sigma(u-u_1)\ldots\sigma(u-u_n)\sigma(u+u_1+\cdots+u_n)}{\sigma(u)^{n+1}},\]
which become infinite only at \(u = 0\) and can therefore, as we have just shown, be expressed as polynomials in \(\wp(u)\) and \(\wp'(u)\). The same result follows from formula \Go{en-q-F19-2-5}{(5.)} with the help of the addition theorems for the functions \(\frac{\sigma'}{\sigma}(u)\), \(\wp(u)\), and \(\wp'(u)\), which can be summed up in the following theorem: If \(u+v+w = 0\), then\FA{q-F19-2-9}
\[\left\{\begin{gathered} \frac{\sigma'}{\sigma}(u)+\frac{\sigma'}{\sigma}(v)+\frac{\sigma'}{\sigma}(w) = \sqrt{\wp(u)+\wp(v)+\wp(w)} \\ = -\frac{1}{2}\frac{\wp'(v)-\wp'(w)}{\wp(v)-\wp(w)} = -\frac{1}{2}\frac{\wp'(w)-\wp'(u)}{\wp(w)-\wp(u)} = -\frac{1}{2}\frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}. \end{gathered}\right. \tag{9.}\]

We now turn to the particular function\FA{q-F19-2-10}
\[P(u, v, w) = \frac{\sigma'}{\sigma}(u)+\frac{\sigma'}{\sigma}(v)+\frac{\sigma'}{\sigma}(w)-\frac{\sigma'}{\sigma}(u+v+w), \tag{10.}\]
which is an elliptic function of degree two in each of the arguments \(u\), \(v\), \(w\), \NFolio{F19}{156}and changes sign when \(u\), \(v\), \(w\) all change sign. If we set
\[u+v+w+s = 0, \tag{11.}\]
then\FA{q-F19-2-12}
\[P(u, v, w) = \frac{\sigma'}{\sigma}(u)+\frac{\sigma'}{\sigma}(v)+\frac{\sigma'}{\sigma}(w)+\frac{\sigma'}{\sigma}(s), \tag{12.}\]
so it is unchanged if the three variables \(u\), \(v\), \(w\) are replaced by any three of the four variables \(u\), \(v\), \(w\), \(s\); we will therefore sometimes denote it by \(P(u,\penalty300  v,\penalty300  w,\penalty300  s)\) as well. As a function of \(u\), \(P\) becomes infinite to the first order only at \(u = 0\) and \(u = -v-w\), and, as is easy to see, vanishes at \(u = -v\) and \(u = -w\), and at no other value, since it becomes infinite at only two values. Finally, since the expansion of \(P\) in powers of \(u\) begins with the term \(\frac{1}{u}\), formula \Go{en-q-F19-2-2}{(2.)} gives (cf. \emph{Jacobi}, this Journal vol. 15, p. 204; \emph{Hermite}, Compt. rend. tom. 85, p. 731; \emph{Enneper}, Götting. Nachr. 1878, p. 550; \emph{Halphen}, Compt. rend. tom. 88, p. 416; cf. also this Journal vol. 83, p. 177)\FA{q-F19-2-13}
\[P(u, v, w) = \frac{\sigma(v+w)\sigma(w+u)\sigma(u+v)}{\sigma(u)\sigma(v)\sigma(w)\sigma(u+v+w)}. \tag{13.}\]
From equation \Go{en-q-F19-2-10}{(10.)} it follows that
\[\frac{dP(u, v, w)}{du} = \wp(u+v+w)-\wp(u),\]
and hence
\[P(u, v, w) = \int\limits_{-v}^{u}(\wp(u+v+w)-\wp(u))du = \int\limits_{-w}^{u}(\wp(u+v+w)-\wp(u))du.\]
If we subtract the equation
\[0 = \frac{\sigma'}{\sigma}(u+v)+\frac{\sigma'}{\sigma}(w+s)\]
from formula \Go{en-q-F19-2-12}{(12.)}, then by the formula\FA{q-F19-2-14}
\[\frac{\sigma'}{\sigma}(u+v) = \frac{\sigma'}{\sigma}(u)+\frac{\sigma'}{\sigma}(v)+\frac{1}{2}\frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)} \tag{14.}\]
contained in \Go{en-q-F19-2-9}{(9.)} we get
\[\left\{\begin{gathered} -2P(u, v, w) = \frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}+\frac{\wp'(w)-\wp'(s)}{\wp(w)-\wp(s)} \\ = \frac{\wp'(u)-\wp'(w)}{\wp(u)-\wp(w)}+\frac{\wp'(v)-\wp'(s)}{\wp(v)-\wp(s)} = \frac{\wp'(u)-\wp'(s)}{\wp(u)-\wp(s)}+\frac{\wp'(v)-\wp'(w)}{\wp(v)-\wp(w)}. \end{gathered}\right. \tag{15.}\]
As a function of \(u\), the expression \(\frac{1}{P}\) becomes infinite to the first order at \(u = -v\) \NFolio{F19}{157}and \(u = -w\), and the coefficient of \(\frac{1}{u+v}\) in the expansion in powers of \(u+v\) is, by formulas \Go{en-q-F19-2-3}{(3.)} and \Go{en-q-F19-2-13}{(13.)}, equal to \(\frac{1}{\wp(w)-\wp(v)}\). Hence
\[\frac{1}{P} = \frac{1}{\wp(w)-\wp(v)}\left(\frac{\sigma'}{\sigma}(u+v)-\frac{\sigma'}{\sigma}(u+w)\right)+H,\]
where \(H\) is independent of \(u\). Since \(\frac{1}{P}\) vanishes at \(u = 0\), we have
\[-H = \frac{1}{\wp(w)-\wp(v)}\left(\frac{\sigma'}{\sigma}(v)-\frac{\sigma'}{\sigma}(w)\right),\]
and consequently, with the help of formula \Go{en-q-F19-2-14}{(14.)}, we get
\[-\frac{2}{P} = \frac{1}{\wp(v)-\wp(w)}\left(\frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}-\frac{\wp'(u)-\wp'(w)}{\wp(u)-\wp(w)}\right), \tag{16.}\]
\[\left\{\begin{gathered} -\frac{2}{P} = \frac{\wp'(u)}{(\wp(u)-\wp(v))(\wp(u)-\wp(w))} \\ +\frac{\wp'(v)}{(\wp(v)-\wp(w))(\wp(v)-\wp(u))}+\frac{\wp'(w)}{(\wp(w)-\wp(u))(\wp(w)-\wp(v))}. \end{gathered}\right. \tag{17.}\]
This representation gives three others, by replacing the variables \(u\), \(v\), \(w\) by any three of the four quantities \(u\), \(v\), \(w\), \(s\).

Having expressed the function \(P\) in several ways, we now turn to the relations that hold among several functions \(P\) with different arguments. From formula \Go{en-q-F19-2-12}{(12.)}, when
\[u+u' = v+v' = w+w',\]
we get the equation\FA{q-F19-2-18}
\[P(v, v', -w, -w')+P(w, w', -u, -u')+P(u, u', -v, -v') = 0. \tag{18.}\]
More generally, if
\[t+t' = u+u' = v+v' = w+w',\]
the relation\FA{q-F19-2-19}
\[\left\{\begin{gathered} P(t, t', -u, -u')P(v, v', -w, -w')+P(t, t', -v, -v')P(w, w', -u, -u') \\ +P(t, t', -w, -w')P(u, u', -v, -v') = 0 \end{gathered}\right. \tag{19.}\]
holds. For if we let only \(t\) and \(t' = a-t\) vary in the expression on the left, and hold all other quantities, and with them \(a\), fixed, it represents an elliptic function of \(t\) that can become infinite to the first order only at \(t = 0\) and \(t = a\), that is, \(t' = 0\). But by formula \Go{en-q-F19-2-18}{(18.)} the coefficient of \(\frac{1}{t}\) \(\left(\text{or }\frac{1}{t'}\right)\) \NFolio{F19}{158}in the expansion in powers of \(t\) (or \(t'\)) is zero, and since an elliptic function that does not become infinite reduces to a constant, the expression in question is independent of \(t\). Moreover, as is easy to see, it vanishes at \(t = u\), so it is identically zero. The same result can also be derived from relation \Go{en-q-F19-2-7}{(7.)}.

Formulas \Go{en-q-F19-2-3}{(3.)} and \Go{en-q-F19-2-13}{(13.)} also give the relations\FA{q-F19-2-20}
\[P(u, v, w)P(u, -v, v+w) = \wp(u)-\wp(v), \tag{20.}\]
\[\FA{q-F19-2-21}\mathopen{}\frac{P(u, v+w, v-w)}{P(u, v, v)} = \frac{\wp(u+v)-\wp(w)}{\wp(v)-\wp(w)}. \tag{21.}\]
Finally, by combining equations \Go{en-q-F19-2-18}{(18.)} and \Go{en-q-F19-2-20}{(20.)}, we get
\[P(u, a, b)-P(v, a, b) = \frac{\wp(u)-\wp(v)}{P(u, v, a+b)}. \tag{22.}\]

\Head{\SecMark{F19-s3}{§ 3. The Multiplication of Elliptic Functions}§ 3.}
\Head{The Multiplication of Elliptic Functions.}
If \(y\) is the series obtained by expanding the function \(\frac{1}{2}\sqrt{4s^3-g_2s-g_3}\) in powers of \(s-s_0 = x\), the expression \(V_n\) defined in \Go{en-F19-s1}{§ 1} can be given a priori with the help of the theory of elliptic functions. Here \(s_0\) denotes a constant value at which the square root is not zero, and the series \(y\) is uniquely defined once we specify its initial term \(a_0\), that is, the sign of the square root at \(s = s_0\). If we set
\[\begin{gathered} s = \wp(u), \quad \sqrt{4s^3-g_2s-g_3} = \wp'(u), \\ s_0 = \wp(v), \quad \sqrt{4s_0^3-g_2s_0-g_3} = \wp'(v), \\ x = \wp(u)-\wp(v), \quad y = \frac{1}{2}\wp'(u), \end{gathered}\]
so that
\[a_n = \frac{1}{2}\cdot\frac{1}{n!}\frac{d^n\wp'(v)}{d\wp(v)^n}, \tag{1.}\]
then for small values of \(x\) the quantity \(u\) is close to \(v\) (and not to \(-v\)).

We will show below that in this case the determinants \Go{en-q-F19-1-5}{(5.)}, \Go{en-F19-s1}{§ 1}, do not vanish identically, and so for now we restrict \(s_0\) to values for which none of the quantities \(c_n\) involved is zero.

Under these hypotheses, \(V_n = T_n-\frac{1}{2}\wp'(u)U_n\) is a polynomial in \(\wp(u)\) and \(\wp'(u)\) whose expansion in ascending \NFolio{F19}{159}powers of \(u\) begins with \(+\frac{1}{u^{n+1}}\), by our choice of coefficients for the highest powers of \(x\) in \(T_n\) and \(U_n\). Since \(V_n\) thus becomes infinite to order \((n+1)\) only at \(u = 0\) (and at the congruent values), it also vanishes at exactly \(n+1\) incongruent values whose sum is zero. If \(u\) is close enough to \(v\), the expansion of \(V_n\) in powers of \(\wp(u)-\wp(v)\) begins with the \(n\)\textsuperscript{th} power. Thus \(n\) of these values are equal to \(v\), and so the \((n+1)\)\textsuperscript{st} is \(-nv\). By \Go{en-F19-s2}{§ 2}, \Go{en-F19-s1}{1}, we therefore have\FA{q-F19-3-2}
\[V_n(u) = \frac{\sigma(v-u)^n\sigma(u+nv)}{\sigma(u)^{n+1}\sigma(v)^n\sigma(nv)},\tag{2.}\]
and hence
\[V_n(-u) = (-1)^n\frac{\sigma(v+u)^n\sigma(u-nv)}{\sigma(u)^{n+1}\sigma(v)^n\sigma(nv)}, \tag{3.}\]
\[\FA{q-F19-3-4}\mathopen{}V_n(u)V_n(-u) = (\wp(v)-\wp(u))^n(\wp(nv)-\wp(u)). \tag{4.}\]
Since \(\wp(u)\) is even and \(\wp'(u)\) is odd, we have
\[V_n(u) = T_n-\frac{1}{2}\wp'(u)U_n, \quad V_n(-u) = T_n+\frac{1}{2}\wp'(u)U_n, \tag{5.}\]
\[\FA{q-F19-3-6}\mathopen{}T_n = \frac{1}{2}(V_n(u)+V_n(-u)), \quad U_n = \frac{1}{\wp'(u)}(V_n(-u)-V_n(u)). \tag{6.}\]
Further, by equation \Go{en-q-F19-1-18}{(18.)}, \Go{en-F19-s1}{§ 1},
\[W_n = \frac{\sigma(u-v)\sigma(u+(n+1)v)\sigma(nv)}{\sigma(u)\sigma(u+nv)\sigma(v)\sigma(n+1)v}, \tag{7.}\]
and so by \Go{en-F19-s2}{§ 2},\FA{q-F19-3-8}
\[\left\{\begin{aligned} W_n &= -P(u, -v, (n+1)v) = -\frac{\wp(u)-\wp(v)}{P(u, v, nv)} \\ &= \frac{\sigma'}{\sigma}(u+nv)-\frac{\sigma'}{\sigma}(u)-\frac{\sigma'}{\sigma}(n+1)v+\frac{\sigma'}{\sigma}(v) \\ &= \int\limits_{v}^{u}(\wp(u)-\wp(u+nv))du \\ &= \frac{1}{2}\frac{\wp'(u)-\wp'(nv)}{\wp(u)-\wp(nv)}-\frac{1}{2}\frac{\wp'(v)-\wp'(nv)}{\wp(v)-\wp(nv)}, \\ W_1 &= \frac{1}{2}\frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}-\frac{1}{2}\frac{\wp''(v)}{\wp'(v)}. \end{aligned}\right. \tag{8.}\]
By formula \Go{en-q-F19-1-19}{(19.)}, \Go{en-F19-s1}{§ 1},
\[k_n+W_n(u) = \frac{\wp(u)-\wp(v)}{W_{n-1}(u)}, \tag{9.}\]
where \(k_n\) is a constant. At \(u = \pm v\) this gives
\[k_n = -W_n(-v) = \frac{\wp'(v)}{W'_{n-1}(v)}, \tag{10.}\]
\NFolio{F19}{160}and thus\FA{q-F19-3-11}
\[\left\{\begin{aligned} k_n &= -P(v, v, (n-1)v) = -\frac{\sigma(nv)^2\sigma(2v)}{\sigma(n-1)v\,\sigma(n+1)v\,\sigma(v)^2} \\ &= \frac{\sigma'}{\sigma}(n+1)v-\frac{\sigma'}{\sigma}(n-1)v-2\frac{\sigma'}{\sigma}(v) = \frac{\wp'(v)}{\wp(v)-\wp(nv)}, \\ k_1 &= \frac{\sigma'}{\sigma}(2v)-2\frac{\sigma'}{\sigma}(v) = \frac{1}{2}\frac{\wp''(v)}{\wp'(v)}. \end{aligned}\right. \tag{11.}\]
Since
\[\wp'(v) = -\frac{\sigma(2v)}{\sigma(v)^4},\tag{12.}\]
if we set
\[\varphi_n(v) = \frac{\sigma(nv)}{\sigma(v)^{n^2}},\tag{13.}\]
we have
\[k_n = \frac{\wp'(v)\varphi_n(v)^2}{\varphi_{n-1}(v)\varphi_{n+1}(v)}. \tag{14.}\]
Comparing this with formula \Go{en-q-F19-1-14}{(14.)}, \Go{en-F19-s1}{§ 1}, we see that equation\FA{q-F19-3-15}
\[c_n = \frac{\varphi_n(v)}{\wp'(v)^{\frac{n(n-1)}{2}}}\tag{15.}\]
holds for the value \(n\) of the index if it holds for all smaller values of the index, and thus holds in general, since \(c_1 = 1\), \(c_2 = -1\), \(\varphi_1 = 1\), \(\varphi_2 = -\wp'(v)\). By formula \Go{en-q-F19-3-11}{(11.)},
\[k_n+k_{n-2}+k_{n-4}+\cdots = \frac{\sigma'}{\sigma}(n+1)v-(n+1)\frac{\sigma'}{\sigma}v.\]

Comparing this formula with \Go{en-q-F19-1-16}{(16.)}, \Go{en-F19-s1}{§ 1}, gives
\[\frac{b_n}{c_n} = \frac{\sigma'}{\sigma}(nv)-n\frac{\sigma'}{\sigma}(v), \quad b_n = \frac{\varphi_n(v)}{\wp'(v)^{\frac{n(n-1)}{2}}}\left(\frac{\sigma'}{\sigma}(nv)-n\frac{\sigma'}{\sigma}(v)\right). \tag{16.}\]
Substituting the values of \(b_n\) and \(c_n\) thus gives the following equations: (cf. \emph{Jacobi}, this Journal vol. 4, p. 187; \emph{Abel}, Oeuvr. tom. II, p. 144; \emph{Cayley}, Phil. Trans. vol. 151, p. 225; \emph{Brioschi}, Rendiconti d. Ist. Lombardo, 1864, p. 344; Compt. rend. tom. 59, p. 770)
\[\frac{\sigma(2n+1)u}{\sigma(u)^{(2n+1)^2}} = \left|\frac{1}{2}\frac{\wp'(u)^{2\alpha+2\beta-1}}{(\alpha+\beta)!}\frac{d^{\alpha+\beta}\wp'(u)}{d\wp(u)^{\alpha+\beta}}\right| \qquad (\alpha, \beta = 1, \ldots n), \tag{17.}\]
\[(-1)^n\frac{\sigma(2nu)}{\sigma(u)^{4n^2}\wp'(u)} = \left|\frac{1}{2}\frac{\wp'(u)^{2\alpha+2\beta+1}}{(\alpha+\beta+1)!}\frac{d^{\alpha+\beta+1}\wp'(u)}{d\wp(u)^{\alpha+\beta+1}}\right| \qquad (\alpha, \beta = 1, \ldots n-1), \tag{18.}\]
\[\left\{\begin{aligned} &\frac{\sigma(2n+1)u}{\sigma(u)^{(2n+1)^2}\wp'(u)^3}\left(\frac{\sigma'}{\sigma}(2n+1)u-(2n+1)\frac{\sigma'}{\sigma}(u)\right) \\ &= \left|\frac{1}{2}\frac{\wp'(u)^{2\alpha+2\beta-1}}{(\alpha+\beta)!}\frac{d^{\alpha+\beta}\wp'(u)}{d\wp(u)^{\alpha+\beta}}\right| \qquad (\alpha, \beta = 2, \ldots n), \end{aligned}\right. \tag{19.}\]\NFolio{F19}{161}\FA{q-F19-3-20}
\[\left\{\begin{aligned} &(-1)^n\frac{\sigma(2nu)}{\sigma(u)^{4n^2}}\left(\frac{\sigma'}{\sigma}(2nu)-2n\frac{\sigma'}{\sigma}(u)\right) \\ &= \left|\frac{1}{2}\frac{\wp'(u)^{2\alpha+2\beta-3}}{(\alpha+\beta-1)!}\frac{d^{\alpha+\beta-1}\wp'(u)}{d\wp(u)^{\alpha+\beta-1}}\right| \qquad (\alpha, \beta = 1, \ldots n). \end{aligned}\right. \tag{20.}\]
Special cases of these formulas are
\[\begin{gathered} \frac{\sigma(3u)}{\sigma(u)^9} = \frac{\wp'(u)^3}{4}\frac{d^2\wp'(u)}{d\wp(u)^2}, \quad \frac{\sigma(4u)}{\sigma(u)^{16}} = \frac{\wp'(u)^6}{12}\frac{d^3\wp'(u)}{d\wp(u)^3}, \\ \frac{\sigma(3u)}{\sigma(u)^9}\left(\frac{\sigma'}{\sigma}(3u)-3\frac{\sigma'}{\sigma}(u)\right) = \wp'(u)^3, \\ \frac{\sigma(5u)}{\sigma(u)^{25}}\left(\frac{\sigma'}{\sigma}(5u)-5\frac{\sigma'}{\sigma}(u)\right) = \frac{\wp'(u)^{10}}{48}\frac{d^4\wp'(u)}{d\wp(u)^4}. \end{gathered}\]

It remains to show that the determinants \Go{en-q-F19-1-5}{(5.)}, \Go{en-F19-s1}{§ 1}, do not vanish identically. We can do this as follows. If \(f_\varkappa(x)\) is a polynomial of degree \(\varkappa\) in \(x\), in which \(x^\varkappa\) has coefficient \(h_\varkappa\), then the determinant of order \(n\) is
\[|f_\varkappa(x_\lambda)| = \prod h_\varkappa\ldotp\prod(x_\alpha-x_\beta), \qquad (\varkappa, \lambda = 0, 1, \ldots n-1),\]
where the second product extends over all pairs of numbers from 0 to \(n-1\) for which \(\alpha > \beta\). If we set
\[f_\varkappa(x) = \binom{x}{m+\varkappa}:\binom{x}{m}\]
in this formula, where
\[\binom{x}{m} = \frac{x(x-1)\ldots(x-m+1)}{1\ldotp 2\ldots m},\]
we get
\[\left|\binom{x_\lambda}{m+\varkappa}\right| = \prod\binom{x_\lambda}{m}\ldotp\prod\frac{x_\alpha-x_\beta}{m+\alpha-\beta}.\]
In particular, if
\[x_\lambda = x+\lambda,\]
this becomes
\[\left|\binom{x+\lambda}{m+\varkappa}\right| = \prod\binom{x+\lambda}{m}\ldotp\prod\frac{\alpha-\beta}{m+\alpha-\beta}.\]
Introducing the notation
\[\Delta f(x) = f(x+1)-f(x),\]
we can, in the familiar way, put the left-hand side of this equation in the form \(\left|\Delta^\lambda\binom{x}{m+\varkappa}\right|\); and since
\[\Delta\binom{x}{m} = \binom{x}{m-1},\]
it follows that
\[\left|\binom{x}{m+\varkappa-\lambda}\right| = \prod\binom{x+\lambda}{m}\prod\frac{\alpha-\beta}{m+\alpha-\beta}.\]
\NFolio{F19}{162}Finally, if we replace \(m\) by \(m+n-1\) and then reorder the columns of the determinant so that the last becomes the first, the next to last the second, and so on, we get\FA{q-F19-3-21}
\[\left|\binom{x}{m+\varkappa+\lambda}\right| = (-1)^{\frac{n(n-1)}{2}}\prod\binom{x+\lambda}{m+n-1}\ldotp\prod\frac{\alpha-\beta}{m+n-1+\alpha-\beta}; \tag{21.}\]
thus this determinant vanishes for the integer values of \(x\) from \(-(n-1)\) through \(+(m+n-2)\), and is nonzero for all other values of \(x\).

Now if we set \(\wp(v)=s\), the expansion of the expression \(\frac{1}{2}\wp'(v)=\sqrt{s^3-\frac{1}{4}g_2s-\frac{1}{4}g_3}\) in descending powers of \(s\) begins with \(s^{\frac{3}{2}}\), that of
\[\frac{1}{\mu!}\frac{d^{\mu}\wp'(v)}{2d\wp(v)^{\mu}} \quad\text{with}\quad \binom{\frac{3}{2}}{\mu}s^{\frac{3}{2}-\mu},\]
and hence, for example, that of the determinant
\[c_{2n+1}=|a_{\varkappa+\lambda+2}|=\left|\frac{1}{(\varkappa+\lambda+2)!}\frac{d^{\varkappa+\lambda+2}\wp'(v)}{2d\wp(v)^{\varkappa+\lambda+2}}\right| \quad\text{with}\quad \left|\binom{\frac{3}{2}}{\varkappa+\lambda+2}\right|s^{-\frac{n}{2}-n(n-1)}.\]
The coefficient of this term is therefore equal to the determinant \Go{en-q-F19-3-21}{(21.)} for \(x=\frac{3}{2}\), \(m=2\), and is consequently nonzero.

\Head{\SecMark{F19-s4}{§ 4. On the Convergents of the Continued Fraction for the Function '(u)}§ 4.}
\Head{On the Convergents of the Continued Fraction for the Function \(\wp'(u)\).}
Following \emph{Jacobi} (this Journal vol. 30, p. 150), we can recast the determinants derived in \Go{en-F19-s1}{§ 1} for the functions \(V_n\), \(T_n\), \(U_n\) in the following elegant way. If we set
\[R_0=\frac{1}{2}\frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)},\quad P_0=\frac{1}{2}\frac{\wp'(v)}{\wp(u)-\wp(v)},\quad Q_0=\frac{1}{2}\wp'(v)(\wp(u)-\wp(v)), \tag{1.}\]
\[R_n=\frac{1}{n!}\frac{d^nR_0}{d\wp(v)^n},\quad P_n=\frac{1}{n!}\frac{d^nP_0}{d\wp(v)^n},\quad Q_n=\frac{1}{n!}\frac{d^nQ_0}{d\wp(v)^n}, \tag{2.}\]
then differentiating the equations
\[\frac{1}{2}\wp'(v)=\frac{1}{2}\wp'(u)-(\wp(u)-\wp(v))R_0,\quad \frac{1}{2}\wp'(v)=(\wp(u)-\wp(v))P_0,\quad \frac{1}{2}\wp'(v)(\wp(u)-\wp(v))=Q_0\]
\(n\) times with respect to \(\wp(v)\) gives the relations
\[\left\{\begin{aligned} a_n&=R_{n-1}-(\wp(u)-\wp(v))R_n, & a_0&=\frac{1}{2}\wp'(u)-(\wp(u)-\wp(v))R_0,\\ a_n&=(\wp(u)-\wp(v))P_n-P_{n-1}, & a_0&=(\wp(u)-\wp(v))P_0,\\ a_n&(\wp(u)-\wp(v))-a_{n-1}=Q_n, & a_0&(\wp(u)-\wp(v))=Q_0. \end{aligned}\right. \tag{3.}\]
\NFolio{F19}{163}If we again set \(\wp(u)-\wp(v)=x\), it follows that
\[a_0+a_1x+\cdots+a_nx^n-\frac{1}{2}\wp'(u) = -x^{n+1}R_n, \tag{4.}\]
\[a_0+a_1x+\cdots+a_nx^n = x^{n+1}P_n. \tag{5.}\]
Substituting the expressions \(R_n\), \(P_n\), \(Q_n\) into the determinants \Go{en-q-F19-1-4}{(4.)} and \Go{en-q-F19-1-8}{(8.)}, \Go{en-F19-s1}{§ 1}, we thus get the formulas:
\[(-1)^{n-1}\frac{c_{2n}V_{2n}}{x^{n+1}}=\begin{vmatrix} R_1 & a_2 & \ldots & a_n\\ \dots & \dots & \dots & \dots\\ R_n & a_{n+1} & \ldots & a_{2n-1} \end{vmatrix},\quad -\frac{c_{2n+1}V_{2n+1}}{x^{n+2}}=\begin{vmatrix} R_2 & a_3 & \ldots & a_{n+1}\\ \dots & \dots & \dots & \dots\\ R_{n+1} & a_{n+2} & \ldots & a_{2n} \end{vmatrix}, \tag{6.}\]
\[\FA{q-F19-4-7}\mathopen{}\frac{c_{2n}V_{2n}}{x^{2n}}=\begin{vmatrix} R_1 & \ldots & R_n\\ \dots & \dots & \dots\\ R_n & \ldots & R_{2n-1} \end{vmatrix},\quad (-1)^n\frac{c_{2n+1}V_{2n+1}}{x^{2n+1}}=\begin{vmatrix} R_2 & \ldots & R_{n+1}\\ \dots & \dots & \dots\\ R_{n+1} & \ldots & R_{2n} \end{vmatrix}, \tag{7.}\]
\[(-1)^n\frac{c_{2n}T_{2n}}{x^{n+1}}=\begin{vmatrix} P_1 & a_2 & \ldots & a_n\\ \dots & \dots & \dots & \dots\\ P_n & a_{n+1} & \ldots & a_{2n-1} \end{vmatrix},\quad \frac{c_{2n+1}T_{2n+1}}{x^{n+2}}=\begin{vmatrix} P_2 & a_3 & \ldots & a_{n+1}\\ \dots & \dots & \dots & \dots\\ P_{n+1} & a_{n+2} & \ldots & a_{2n} \end{vmatrix}, \tag{8.}\]
\[(-1)^n\frac{c_{2n}T_{2n}}{x^{2n}}=\begin{vmatrix} P_1 & \ldots & P_n\\ \dots & \dots & \dots\\ P_n & \ldots & P_{2n-1} \end{vmatrix},\quad \frac{c_{2n+1}T_{2n+1}}{x^{2n+1}}=\begin{vmatrix} P_2 & \ldots & P_{n+1}\\ \dots & \dots & \dots\\ P_{n+1} & \ldots & P_{2n} \end{vmatrix}, \tag{9.}\]
\[(-1)^nc_{2n}U_{2n}=\begin{vmatrix} Q_3 & \ldots & Q_{n+1}\\ \dots & \dots & \dots\\ Q_{n+1} & \ldots & Q_{2n-1} \end{vmatrix},\quad c_{2n+1}U_{2n+1}=\begin{vmatrix} Q_4 & \ldots & Q_{n+2}\\ \dots & \dots & \dots\\ Q_{n+2} & \ldots & Q_{2n} \end{vmatrix}. \tag{10.}\]
Mr. \emph{Brioschi} (Comptes Rendus t. 59, p. 771) has already noted that the determinants \Go{en-q-F19-4-7}{(7.)} vanish at \(u=-2nv\) and \(u=-(2n+1)v\), respectively.

We arrive at another representation of the function \(V_n\) in determinant form as follows. Since \(V_n\) is an elliptic function that becomes infinite to order \((n+1)\) only at \(u=0\) and the congruent values, by \Go{en-F19-s2}{§ 2}, \Go{en-F19-s2}{2}, we can put it in the form
\[V_n = H+A_0\wp(u)+A_1\wp'(u)+\cdots+A_{n-1}\wp^{(n-1)}(u).\]
Because it vanishes at \(u=v\), we have
\[0 = H+A_0\wp(v)+A_1\wp'(v)+\cdots+A_{n-1}\wp^{(n-1)}(v),\]
and consequently
\[V_n = A_0(\wp(u)-\wp(v))+A_1(\wp'(u)-\wp'(v))+\cdots+A_{n-1}(\wp^{(n-1)}(u)-\wp^{(n-1)}(v)).\]
Moreover, since \(V_n\) becomes infinitesimal of order \(n\) when \(u-v\) is infinitesimal, we have
\[0=A_0\wp^{(\nu)}(v)+A_1\wp^{(\nu+1)}(v)+\cdots+A_{n-1}\wp^{(\nu+n-1)}(v) \qquad (\nu=1, 2, \ldots n-1).\]
\NFolio{F19}{164}Finally, since the expansion of \(V_n\) in ascending powers of \(u\) begins with \(\frac{1}{u^{n+1}}\), we have
\[A_{n-1} = \frac{(-1)^{n-1}}{n!}.\]
These equations give
\[\left\{\begin{gathered} n!\,\frac{\sigma(v-u)^n\sigma(u+nv)}{\sigma(u)^{n+1}\sigma(v)^n\sigma(nv)}\\ =\begin{vmatrix} \wp(u)-\wp(v) & \wp'(v) & \ldots & \wp^{(n-1)}(v)\\ \wp'(u)-\wp'(v) & \wp''(v) & \ldots & \wp^{(n)}(v)\\ \dots & \dots & \dots & \dots\\ \wp^{(n-1)}(u)-\wp^{(n-1)}(v) & \wp^{(n)}(v) & \ldots & \wp^{(2n-2)}(v) \end{vmatrix}:\begin{vmatrix} \wp'(v) & \ldots & \wp^{(n-1)}(v)\\ \dots & \dots & \dots\\ \wp^{(n-1)}(v) & \ldots & \wp^{(2n-3)}(v) \end{vmatrix}. \end{gathered}\right. \tag{11.}\]
Mr. \emph{Kiepert} (this Journal vol. 76, p. 35) gave this formula for the case in which \(v\) is the \((n+1)\)\textsuperscript{st} part of a period.

Expanding both sides of this equation in powers of \(u-v\) and comparing the coefficients of \((u-v)^n\), we get
\[-(n!)^2\frac{\sigma(n+1)v}{\sigma(v)^{(n+1)^2}}:\frac{\sigma(nv)}{\sigma(v)^{n^2}}=\begin{vmatrix} \wp'(v) & \ldots & \wp^{(n)}(v)\\ \dots & \dots & \dots\\ \wp^{(n)}(v) & \ldots & \wp^{(2n-1)}(v) \end{vmatrix}:\begin{vmatrix} \wp'(v) & \ldots & \wp^{(n-1)}(v)\\ \dots & \dots & \dots\\ \wp^{(n-1)}(v) & \ldots & \wp^{(2n-3)}(v) \end{vmatrix}.\]
If we set \(n\) in this formula successively equal to \(1,\penalty300  2,\penalty300  \ldots n-1\), and multiply the resulting equations together, we get (\emph{Kiepert}, loc. cit. p. 31; cf. this Journal vol. 83, p. 179)
\[(-1)^{n-1}(1!\,2!\ldots(n-1)!)^2\frac{\sigma(nu)}{\sigma(u)^{n^2}} = \begin{vmatrix} \wp'(u) & \ldots & \wp^{(n-1)}(u)\\ \dots & \dots & \dots\\ \wp^{(n-1)}(u) & \ldots & \wp^{(2n-3)}(u) \end{vmatrix}. \tag{12.}\]

There are many relations among the convergents of the continued fraction developed for \(\wp'(u)\); we will collect the main ones here. To that end, it is convenient to set
\[V_n = \frac{\sigma(v-u)^n\sigma(u+nv)}{\sigma(u)^{n+1}\sigma(v)^n\sigma(nv)}\tag{13.}\]
also for negative values of \(n\). This definition immediately gives the relations
\[V_{-n-1}(u)=\frac{\varphi_n(v)}{\varphi_{n+1}(v)}V_n(v-u), \tag{14.}\]
\[\FA{q-F19-4-15}\mathopen{}V_n(u)V_{-n}(u) = \wp(u)-\wp(nv). \tag{15.}\]
Thus by formula \Go{en-q-F19-3-4}{(4.)}, \Go{en-F19-s3}{§ 3}, we have\FA{q-F19-4-16}
\[V_n(-u) = -(\wp(v)-\wp(u))^nV_{-n}(u). \tag{16.}\]
\NFolio{F19}{165}Using the notation we introduced in \Go{en-F19-s2}{§ 2}, we also get the formula\FA{q-F19-4-17}
\[\frac{V_mV_n}{V_{m+n}} = P(u, mv, nv). \tag{17.}\]
Since \(V_{-1}=1\) and \(V_1=\wp(u)-\wp(v)\), this gives for \(m=\pm 1\)
\[\frac{V_{n+1}}{V_n}=P(u, -v, (n+1)v)=\frac{\wp(u)-\wp(v)}{P(u, v, nv)},\]
and hence
\[V_n = (\wp(u)-\wp(v))P(u, -v, 2v)P(u, -v, 3v)\ldots P(u, -v, nv), \tag{18.}\]
\[\frac{(\wp(u)-\wp(v))^n}{V_n} = P(u, v, v)P(u, v, 2v)\ldots P(u, v, (n-1)v). \tag{19.}\]

If
\[a+a'=b+b'=c+c'=n,\]
formulas \Go{en-q-F19-2-18}{(18.)} and \Go{en-q-F19-2-19}{(19.)}, \Go{en-F19-s2}{§ 2}, give
\[\left\{\begin{gathered} P(bv, b'v, -cv, -c'v)V_aV_{a'}+P(cv, c'v, -av, -a'v)V_bV_{b'}\\ +P(av, a'v, -bv, -b'v)V_cV_{c'} = 0, \end{gathered}\right. \tag{20.}\]
\[V_aV_{a'}-V_bV_{b'} = P(av, a'v, -bv, -b'v)V_n. \tag{21.}\]
If in the last formula we replace \(n\) by \(n+m\), then for \(a=m\), \(a'=n\), \(b=m+n+1\), \(b'=-1\) it becomes\FA{q-F19-4-22}
\[V_mV_n = P(v, mv, nv)V_{m+n}+V_{m+n+1}.\tag{22.}\]
Thus the product of any two functions \(V_n\) with positive indices can be expressed as a linear combination of such quantities with constant coefficients\Fn{Since the function \(V_n(u)\) becomes infinite only at \(u=0\) and its expansion in powers of \(u\) begins with the term \(\frac{1}{u^{n+1}}\), any elliptic function \(\varphi(u)\) that becomes infinite to order \(\nu\) only at \(u=0\) can be put in the form
\[\varphi(u) = A_0+A_1V_1(u)+\cdots+A_{\nu-1}V_{\nu-1}(u).\]
If \(u\) traverses a sufficiently small circle about the origin, then for positive values of \(m\) and \(n\) we have
\[\int V_n(u)V_{-n-1}(u)du=2i\pi,\quad \int V_m(u)V_{-n-1}(u)du=0,\quad (m\gtrless n),\]
and hence
\[2i\pi A_n=\int\varphi(u)V_{-n-1}(u)du,\quad A_0=\varphi(v).\]
}. In particular, for \(m=1\) we get the recursion formula (cf. \Go{en-F19-s1}{§ 1}, \Go{en-q-F19-1-13}{(13.)})
\[V_{n+1} = -P(v, v, (n-1)v)V_n+(\wp(u)-\wp(v))V_{n-1}. \tag{23.}\]
\NFolio{F19}{166}Replacing \(n\) by \(-n\) in formula \Go{en-q-F19-4-22}{(22.)} and using \Go{en-q-F19-4-16}{(16.)}, we get
\[-V_m(u)V_n(-u) = (\wp(v)-\wp(u))^n(P(v, mv, -nv)V_{m-n}+V_{m-n+1}), \tag{24.}\]
\[2V_{n+1}(u)V_n(-u)=(\wp(v)-\wp(u))^n\left(\wp'(u)-\wp'(v)-\frac{\wp'(v)-\wp'(nv)}{\wp(v)-\wp(nv)}(\wp(u)-\wp(v))\right). \tag{25.}\]
Now
\[V_n(u)=T_n-\frac{1}{2}\wp'(u)U_n,\quad V_n(-u)=T_n+\frac{1}{2}\wp'(u)U_n;\]
the two preceding equations therefore split into the following four:
\[\frac{1}{4}\wp'(u)^2U_mU_n-T_mT_n = (\wp(v)-\wp(u))^n(P(v, mv, -nv)T_{m-n}+T_{m-n+1}), \tag{26.}\]
\[\FA{q-F19-4-27}\mathopen{}T_mU_n-U_mT_n = (\wp(v)-\wp(u))^n(P(v, mv, -nv)U_{m-n}+U_{m-n+1}), \tag{27.}\]
\[\left\{\begin{gathered} 2\left(\frac{1}{4}\wp'(u)^2U_nU_{n+1}-T_nT_{n+1}\right)\\ = (\wp(v)-\wp(u))^n\left(\wp'(v)+\frac{\wp'(v)-\wp'(nv)}{\wp(v)-\wp(nv)}(\wp(u)-\wp(v))\right), \end{gathered}\right. \tag{28.}\]
\[U_nT_{n+1}-U_{n+1}T_n = (\wp(v)-\wp(u))^n. \tag{29.}\]
Equation \Go{en-q-F19-4-27}{(27.)} gives
\[\frac{U_{m-n+1}+P(v, mv, -nv)U_{m-n}}{U_{m-n}+P(v, mv, -(n+1)v)U_{m-n-1}} = k_{n+1}+\cfrac{x}{k_{n+2}+\ddots+\cfrac{x}{k_{m-1}}}. \tag{30.}\]
From formulas \Go{en-q-F19-2-21}{(21.)}, \Go{en-F19-s2}{§ 2}, and \Go{en-q-F19-4-17}{(17.)} we get
\[\frac{V_{m+n}V_{m-n}}{V_m^2}=\frac{\wp(u+mv)-\wp(nv)}{\wp(mv)-\wp(nv)},\quad \frac{V_{2n}}{V_n^2}=\frac{\wp(u+nv)-\wp(nv)}{\wp'(nv)}. \tag{31.}\]
For example, for \(m=1\) and \(m=-1\) we have
\[V_{1+n}V_{1-n}=(\wp(u)-\wp(v))^2\frac{\wp(u+v)-\wp(nv)}{\wp(v)-\wp(nv)},\quad V_{n-1}V_{-n-1}=\frac{\wp(u-v)-\wp(nv)}{\wp(v)-\wp(nv)},\]
and so by equation \Go{en-q-F19-4-15}{(15.)},
\[\left\{\begin{aligned} \frac{V_{n+1}}{V_{n-1}} &= (\wp(u)-\wp(v))^2\frac{\wp(u+v)-\wp(nv)}{(\wp(u)-\wp(n-1)v)(\wp(v)-\wp(nv))}\\ &= \frac{(\wp(u)-\wp(n+1)v)(\wp(v)-\wp(nv))}{\wp(u-v)-\wp(nv)}. \end{aligned}\right. \tag{32.}\]
These recursion formulas give the representations (cf. \emph{Jacobi}, this Journal vol. 4, p. 190; \emph{Hermite}, this Journal vol. 32, p. 287)
\[\left\{\begin{aligned} V_{2n} &= (\wp(u)-\wp(v))^{2n}\frac{\wp(u+v)-\wp(v)}{\wp'(v)}\prod\limits_{1}^{n-1}\frac{\wp(u+v)-\wp(2\lambda+1)v}{(\wp(v)-\wp(2\lambda+1)v)(\wp(u)-\wp(2\lambda v))}\\ &= -\frac{(\wp(u)-\wp(2v))\wp'(v)}{\wp(u-v)-\wp(v)}\prod\limits_{2}^{n}\frac{(\wp(u)-\wp(2\lambda v))(\wp(v)-\wp(2\lambda-1)v)}{\wp(u-v)-\wp(2\lambda-1)v},\\ V_{2n+1} &= (\wp(u)-\wp(v))^{2n+1}\prod\limits_{1}^{n}\frac{\wp(u+v)-\wp(2\lambda v)}{(\wp(v)-\wp(2\lambda v))(\wp(u)-\wp(2\lambda-1)v)}\\ &= (\wp(u)-\wp(v))\prod\limits_{1}^{n}\frac{(\wp(u)-\wp(2\lambda+1)v)(\wp(v)-\wp(2\lambda v))}{\wp(u-v)-\wp(2\lambda v)}. \end{aligned}\right. \tag{33.}\]

\NFolio{F19}{167}\Head{\SecMark{F19-s5}{§ 5. On the Case in Which the Continued Fraction Becomes Periodic}§ 5.}
\Head{On the Case in Which the Continued Fraction Becomes Periodic.}
We now turn to the changes that the continued fraction expansion derived in \Go{en-F19-s3}{§ 3},\FA{q-F19-5-1}
\[\frac{1}{2}\frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}=\frac{1}{2}\frac{\wp''(v)}{\wp'(v)}+\cfrac{\wp(u)-\wp(v)}{\cfrac{\wp'(v)}{\wp(v)-\wp(2v)}+\cfrac{\wp(u)-\wp(v)}{\cfrac{\wp'(v)}{\wp(v)-\wp(3v)}+\ddots+\cfrac{\wp(u)-\wp(v)}{\cfrac{\wp'(v)}{\wp(v)-\wp(\lambda v)}+W_{\lambda}}}},\tag{1.}\]
undergoes when the quantities \(c_{\mu}\) are not all nonzero. By formula \Go{en-q-F19-3-15}{(15.)}, \Go{en-F19-s3}{§ 3}, \(c_m\) can be zero only if \(mv\) is a period, that is, equal to \(2\alpha\omega+2\beta\omega'\), where \(2\omega\) and \(2\omega'\) are two fundamental periods of \(\wp(u)\), and \(\alpha\) and \(\beta\) are integers. If\FA{q-F19-5-2}
\[v = \frac{2\omega}{n}\tag{2.}\]
is exactly an \(n\)\textsuperscript{th} part of a period\Fn{A quantity \(v\) is called an \emph{exact} \(n\)\textsuperscript{th} part of a period if no multiple of it smaller than the \(n\)-fold multiple is equal to a period. If we call a period a fundamental period when no fraction of it is equal to a period, then every exact \(n\)\textsuperscript{th} part of a period is congruent to the \(n\)\textsuperscript{th} part of a fundamental period \(2\omega\), as follows easily from the theorem: If the numbers \(a\), \(b\), \(n\) have no common divisor, there are two numbers congruent to \(a\), \(b \pmod{n}\) that themselves have no common divisor. (Cf. p. 111 of this volume.)}, then \(c_m\) is zero if and only if \(m\) is divisible by \(n\), and in that case \(c_{m-1}\) and \(c_{m+1}\) are nonzero. In this case, by formula \Go{en-q-F19-3-8}{(8.)}, \Go{en-F19-s3}{§ 3}, \(W_{\lambda}=W_{\mu}\) if \(\lambda\equiv\mu \pmod{n}\), and by formula \Go{en-q-F19-3-11}{(11.)}, \Go{en-F19-s3}{§ 3}, \(k_{\lambda}=k_{\mu}\) if \(\lambda\equiv\pm\mu \pmod{n}\). The relation derived in \Go{en-F19-s1}{§ 1} for \(c_m=0\) between \(W_{m-2}\) and \(W_{m+1}=W_1\) can be found here more simply, as follows. Since
\[\begin{aligned} W_1(u)&=\frac{1}{2}\frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}-\frac{1}{2}\frac{\wp''(v)}{\wp'(v)} &&=\frac{\sigma(u-v)\sigma(u+2v)}{\sigma(u)\sigma(u+v)\sigma(2v)},\\ W_{m-2}(u)&=\frac{\sigma(u-v)\sigma(u+(m-1)v)\sigma(m-2)v}{\sigma(u)\sigma(v)\sigma(u+(m-2)v)\sigma(m-1)v} &&=\frac{\sigma(u-v)^2\sigma(2v)}{\sigma(u)\sigma(v)^2\sigma(u-2v)},\end{aligned}\]
we have\FA{q-F19-5-3}
\[W_1(-u)W_{m-2}(u)=\frac{\sigma(u+v)\sigma(u-v)}{\sigma(u)^2\sigma(v)^2}=\wp(v)-\wp(u)=-x. \tag{3.}\]
\NFolio{F19}{168}If we now set
\[k = \frac{1}{2}\frac{\wp'(v)}{\wp(u)-\wp(v)}+\frac{1}{2}\frac{\wp''(v)}{\wp'(v)}, \tag{4.}\]
then
\[k+W_1(u) = \frac{1}{2}\frac{\wp'(u)}{\wp(u)-\wp(v)}.\]
Replacing \(u\) here by \(-u\) and adding the new formula to the original one, we get
\[2k+W_1(u)+W_1(-u) = 0,\]
and therefore by \Go{en-q-F19-5-3}{(3.)},
\[W_{m-2} = \frac{x}{2k+W_{m+1}}, \tag{5.}\]
so that\FA{q-F19-5-6}
\[\frac{1}{2}\frac{\wp'(u)}{\wp(u)-\wp(v)} = k+\cfrac{x}{k_2+\ddots+\cfrac{x}{k_{n-2}+\cfrac{x}{2k+\cfrac{x}{k_2+\cdots}}}},\tag{6.}\]
or
\[\frac{1}{2}\frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}=\frac{1}{2}k'_1+\cfrac{x}{k_2+\ddots+\cfrac{x}{k_{n-2}+\cfrac{x^2}{k'_{n-1}+\cfrac{x}{k_n+\cfrac{1}{k'_{n+1}+\cfrac{x}{k_{n+2}+\cdots}}}}}}, \tag{7.}\]
if, when \(m\) is divisible by \(n\), we set
\[k'_{m-1}=\wp'(v),\quad k_m=0,\quad k'_{m+1}=\frac{\wp''(v)}{\wp'(v)}.\tag{8.}\]
In particular, for \(n=3\),
\[\frac{1}{2}\frac{\wp'(u)}{\wp(u)-\wp(v)}=k+\cfrac{x}{2k+\cfrac{x}{2k+\cdots}}=\sqrt{k^2+x}.\]
With the help of formula
\[\sigma(u+2\alpha\omega+2\beta\omega') = (-1)^{\alpha\beta+\alpha+\beta}e^{2(\alpha\eta+\beta\eta')(u+\alpha\omega+\beta\omega')}\sigma(u),\tag{9.}\]
equation \Go{en-q-F19-3-2}{(2.)}, \Go{en-F19-s3}{§ 3}, gives, under hypothesis \Go{en-q-F19-5-2}{(2.)},\FA{q-F19-5-10}
\[V_{n-1}=\left(\frac{\sigma(v-u)}{\sigma(u)\sigma(v)}e^{\frac{2\eta u}{n}}\right)^n,\quad V_{\mu n+\nu} = V_{n-1}^{\mu}V_{\nu}. \tag{10.}\]
For the continued fraction \Go{en-q-F19-5-1}{(1.)} to converge, it is necessary and sufficient that \(\frac{T_{\lambda}}{U_{\lambda}}-y=\frac{V_{\lambda}}{U_{\lambda}}\) or, by formula \Go{en-q-F19-3-6}{(6.)}, \Go{en-F19-s3}{§ 3}, \(\frac{V_{\lambda}(u)}{V_{\lambda}(-u)-V_{\lambda}(u)}\) \NFolio{F19}{169}tend to zero as \(\lambda\) increases, or that
\[\lim\frac{V_{\lambda}(u)}{V_{\lambda}(-u)}=0 \quad\text{or}\quad \lim\left(\frac{\sigma(v-u)}{\sigma(v+u)}\right)^{\lambda}\frac{\sigma(\lambda v+u)}{\sigma(\lambda v-u)}=0.\]
Under hypothesis \Go{en-q-F19-5-2}{(2.)}, formula \Go{en-q-F19-5-10}{(10.)} reduces this condition to the requirement that\FA{q-F19-5-11}
\[\frac{V_{n-1}(u)}{V_{n-1}(-u)} = \frac{T_{n-1}-\frac{1}{2}\wp'(u)U_{n-1}}{T_{n-1}+\frac{1}{2}\wp'(u)U_{n-1}}\tag{11.}\]
be less than 1 in absolute value. If this quotient is greater than 1 for a particular value \(u=u'\), it is less than 1 for \(u=-u'\). Now since the elements of the continued fraction obtained for \(\wp'(u)\) depend only on \(s=\wp(u)\), and since \(\wp(u)\) is even and \(\wp'(u)\) is odd, it follows that the continued fraction \Go{en-q-F19-5-6}{(6.)} converges for all values of \(s\) for which the absolute value of quotient \Go{en-q-F19-5-11}{(11.)} is not equal to 1, and that it equals whichever of the two values of the square root\FA{q-F19-5-12}
\[\frac{1}{2}\wp'(u)=\frac{1}{2}\sqrt{4s^3-g_2s-g_3}=\sqrt{(s-e_1)(s-e_2)(s-e_3)} \tag{12.}\]
is closer to the particular convergent \(\frac{T_{n-1}}{U_{n-1}}\) than the other. Since the expression \Go{en-q-F19-5-11}{(11.)} is a rational function of \(s\) and the square root \Go{en-q-F19-5-12}{(12.)}, the values for which its absolute value is 1 form a branch of an algebraic curve on which the points \(e_1\), \(e_2\), \(e_3\), and the point at infinity lie.

\Head{\SecMark{F19-s6}{§ 6. The Inverse Transformation of Elliptic Functions}§ 6.}
\Head{The Inverse Transformation of Elliptic Functions.}
\emph{Jacobi}'s famous formula for the inverse transformation of degree \(n\) of elliptic functions (this Journal vol. 4, p. 190) was derived by Mr. \emph{Hermite} (this Journal vol. 32, p. 287) and more recently by Mr. \emph{Kiepert} (this Journal vol. 76, p. 40). We briefly reproduce the latter derivation here, but to make the constants easier to determine, instead of the function \(\frac{\sigma'}{\sigma}(u)\) we start from the function
\[\psi(u)=\psi(u;\,\omega, \omega')=\frac{\sigma'}{\sigma}(u;\,\omega, \omega')-\frac{\eta'u}{\omega'}.\tag{1.}\]
It becomes infinite to the first order only at the values \(w=2\alpha\omega+2\beta\omega'\), and its expansion in powers \NFolio{F19}{170}of \(u-w\) begins with \(\frac{1}{u-w}\). Unlike \(\frac{\sigma'}{\sigma}(u)\), it is not symmetric in \(\omega\) and \(\omega'\), but has period \(2\omega'\),\FA{q-F19-6-2}
\[\psi(u+2\omega') = \psi(u). \tag{2.}\]
If we also set
\[R_{\nu}(u)=\frac{\sigma\left(u+\frac{2\nu\omega}{n}\right)}{\sigma(u)\sigma\left(\frac{2\nu\omega}{n}\right)}e^{-\frac{2\nu\eta u}{n}}, \qquad (\nu=1, 2, \ldots n-1), \tag{3.}\]
then
\[R_{\nu}(u+2\omega)=R_{\nu}(u),\quad R_{\nu}(u+2\omega')=\varrho^{-\nu}R_{\nu}(u),\quad \varrho=e^{\frac{2\pi i}{n}}. \tag{4.}\]
Thus the function \(R_{\nu}(u)\) has periods \(2\omega\) and \(2n\omega'\); it becomes infinite to the first order only at the \(n\) values
\[u=2\mu\omega' \qquad (\mu=0, 1, \ldots n-1)\tag{5.}\]
and those congruent to them \(\pmod{2\omega, 2n\omega'}\). If we therefore set
\[\bar{\wp}(u)=\wp(u;\,\omega, n\omega'),\quad \frac{\overline{\sigma'}}{\sigma}(u)=\frac{\sigma'}{\sigma}(u;\,\omega, n\omega'),\quad \bar{\psi}(u)=\psi(u;\,\omega, n\omega'), \tag{6.}\]
then by \Go{en-F19-s2}{§ 2}, \Go{en-F19-s2}{2},
\[R_{\nu}(u)=A+\sum A_{\mu}\frac{\overline{\sigma'}}{\sigma}(u-2\mu\omega'),\quad \sum A_{\mu}=0,\]
and hence
\[R_{\nu}(u) = B+\sum A_{\mu}\bar{\psi}(u-2\mu\omega'),\]
where by formula \Go{en-q-F19-6-2}{(2.)} \(\mu\) can run through any complete residue system \(\pmod{n}\) instead of the numbers \(0,\penalty300  1,\penalty300  \ldots n-1\). Comparing the coefficients of \(\frac{1}{u}\) gives \(A_0=1\). If we now increase \(u\) by \(2\omega'\), we get
\[\varrho^{-\nu}(B+\sum A_{\mu}\bar{\psi}(u-2\mu\omega'))=B+\sum A_{\mu}\bar{\psi}(u+2\omega'-2\mu\omega')=B+\sum A_{\mu+1}\bar{\psi}(u-2\mu\omega'),\]
and thus
\[B=0,\quad A_{\mu+1}=\varrho^{-\nu}A_{\mu},\]
and hence\FA{q-F19-6-7}
\[R_{\nu}(u) = \sum\limits_{\mu}\varrho^{-\mu\nu}\bar{\psi}(u-2\mu\omega'). \tag{7.}\]
In the same way we find the relation
\[\wp(u) = -C+\sum\bar{\wp}(u-2\mu\omega'),\]
and from it by integration
\[\frac{\sigma'}{\sigma}(u) = Cu+D+\sum\frac{\overline{\sigma'}}{\sigma}(u-2\mu\omega').\]
\NFolio{F19}{171}It follows that
\[\psi(u) = Au+B+\sum\bar{\psi}(u-2\mu\omega').\]
By the relation
\[\bar{\psi}(-u-2\mu\omega')=-\bar{\psi}(u+2\mu\omega')=-\bar{\psi}(u-2(n-\mu)\omega'),\]
the sum in this formula changes sign when \(u\) is replaced by \(-u\), and since the same is true of \(\psi(u)\) and \(u\), we must have \(B=0\). Further, since \(\psi(u)\) and \(\bar{\psi}(u)\) have period \(2n\omega'\), we find by increasing \(u\) by \(2n\omega'\) that \(A=0\) as well. Thus\FA{q-F19-6-8}
\[\psi(u) = \sum\bar{\psi}(u-2\mu\omega'). \tag{8.}\]
Solving the \(n\) equations \Go{en-q-F19-6-7}{(7.)} and \Go{en-q-F19-6-8}{(8.)} now gives the formula we seek\FA{q-F19-6-9}
\[n\bar{\psi}(u-2\mu\omega') = \psi(u)+\sum\limits_{\nu}\varrho^{\mu\nu}R_{\nu}(u). \tag{9.}\]
If we set
\[v = \frac{2\omega}{n}, \tag{10.}\]
then by equation \Go{en-q-F19-5-10}{(10.)}, \Go{en-F19-s5}{§ 5}, we have
\[R=R_{n-1}(u)=\frac{\sigma(v-u)}{\sigma(u)\sigma(v)}e^{\frac{2\eta u}{n}}, \tag{11.}\]
and hence the formula
\[\left\{\begin{aligned} V_{n-1}&=R^n, & V_{\nu}&=R_{\nu}R^{\nu},\\ R&=V_{n-1}^{\frac{1}{n}}, & R_{\nu}&=V_{\nu}R^{-\nu}. \end{aligned}\right. \tag{12.}\]
Accordingly,
\[n\bar{\psi}(u-2\mu\omega') = \psi(u)+\sum\limits_{\nu}\varrho^{\mu\nu}V_{\nu}R^{-\nu}, \tag{13.}\]
where \(V_{\nu}=T_{\nu}-\frac{1}{2}\wp'(u)U_{\nu}\) is a polynomial in \(\wp(u)=s\) and \(\wp'(u)=\sqrt{4s^3-g_2s-g_3}\), and \(R\) is the \(n\)\textsuperscript{th} root of a polynomial in these quantities. Instead of expressing the various \(n\)\textsuperscript{th} roots \(R_{\nu}\) that occur in formula \Go{en-q-F19-6-9}{(9.)} rationally in terms of one of them, we can also define the \(n-1\) functions \(R_{\nu}\) simultaneously in the neighborhood of \(s=\infty\). Indeed, \(R_{\nu}^n=S_{\nu}\) is a polynomial in \(s\) and \(\sqrt{4s^3-g_2s-g_3}\) whose expansion in descending powers of \(t=-\frac{\sqrt{4s^3-g_2s-g_3}}{2s}\) begins with \(t^n\); the expansion of \(S_{\nu}^{\frac{1}{n}}\) therefore begins with \(\varrho_{\nu}t\), where \(\varrho_{\nu}\) is an \(n\)\textsuperscript{th} root of unity. Now for the expression \(\sum S_{\nu}^{\frac{1}{n}}\) to equal one of the \(n\) values \(n\bar{\psi}(u-2\mu\omega')-\psi(u)\), we must have \(\varrho_{\nu}=\varrho_1^{\nu}\).

\NFolio{F19}{172}The relations derived in \Go{en-F19-s4}{§ 4} among the functions \(V_{\nu}\) give just as many relations among the roots \(R_{\nu}\):
\[R_{\nu}(u)R_{\nu}(-u)=\wp(\nu v)-\wp(u),\quad R_{\nu}(u)R_{n-\nu}(u)=\wp(u)-\wp(\nu v), \tag{14.}\]
\[R_{\nu}(-u) = -R_{n-\nu}(u), \tag{15.}\]
\[\frac{R_{\alpha}R_{\beta}}{R_{\alpha+\beta}} = P(u, \alpha v, \beta v), \tag{16.}\]
\[\FA{q-F19-6-17}\mathopen{}R_{\alpha}R_{\beta} = P(v, \alpha v, \beta v)R_{\alpha+\beta}+RR_{\alpha+\beta+1}, \tag{17.}\]
\[\FA{q-F19-6-18}\mathopen{}R_{\alpha}R_{\beta} = \left(\frac{\sigma'}{\sigma}(\alpha v)-\frac{2\alpha\eta}{n}+\frac{\sigma'}{\sigma}(\beta v)-\frac{2\beta\eta}{n}\right)R_{\alpha+\beta}-\frac{dR_{\alpha+\beta}}{du}, \tag{18.}\]
\[RR_{\alpha+1} = \left(\frac{\sigma'}{\sigma}(\alpha+1)v-\frac{\sigma'}{\sigma}(v)-\frac{2\alpha\eta}{n}\right)R_{\alpha}-\frac{dR_{\alpha}}{du}. \tag{19.}\]
Formula \Go{en-q-F19-6-17}{(17.)} fails when \(\alpha+\beta=n\) or \(n-1\), and formula \Go{en-q-F19-6-18}{(18.)} only when \(\alpha+\beta=n\). Finally, if
\[\alpha+\alpha'=\beta+\beta'=\gamma+\gamma'=\nu,\]
then
\[\left\{\begin{gathered} P(\beta v, \beta'v, -\gamma v, -\gamma'v)R_{\alpha}R_{\alpha'}+P(\gamma v, \gamma'v, -\alpha v, -\alpha'v)R_{\beta}R_{\beta'}\\ +P(\alpha v, \alpha'v, -\beta v, -\beta'v)R_{\gamma}R_{\gamma'}=0, \end{gathered}\right. \tag{20.}\]
\[R_{\alpha}R_{\alpha'}-R_{\beta}R_{\beta'} = P(\alpha v, \alpha'v, -\beta v, -\beta'v)R_{\nu}. \tag{21.}\]

\Head{\SecMark{F19-s7}{§ 7. Transforming the Continued Fraction Expansion by Introducing New Variables}§ 7.}
\Head{Transforming the Continued Fraction Expansion by Introducing New Variables.}
The variables \(s=\wp(u)\) and \(t=\wp'(u)\) satisfy the equation \(t^2=4s^3-g_2s-g_3\). As is well known, for two quantities \(x\), \(y\) related by an algebraic equation \(f(x, y)=0\) to be expressible rationally in terms of \(s\), \(t\) (with a suitable choice of the invariants \(g_2\) and \(g_3\)), and conversely for \(s\), \(t\) to be expressible rationally in terms of \(x\), \(y\), it is necessary and sufficient that the genus of the equation \(f(x, y)=0\) be one. If this condition is met, we can form a rational function \(H(x,\penalty300  y;\,x',\penalty300  y')\) of \(x\), \(y\) that becomes infinite to the first order only at two pairs of values \(x'\), \(y'\) and \(x_0\), \(y_0\) (of these pairs of values we will take \(x_0\), \(y_0\) to be constant, but \(x'\), \(y'\) to be variable)\Fn{The theorems used below are taken from Mr. \emph{Weierstrass}'s lectures on \emph{Abel}ian functions.}. If we add that this function vanishes at the pair of values \(a\), \(b\), and that its expansion in ascending powers of \(x-x'\) is to begin with \(\frac{1}{x'-x}\), then these conditions determine it completely, \NFolio{F19}{173}so it is rational in \(x'\), \(y'\) as well. If \(t\) is a rational function of \(x\), \(y\) that becomes infinitesimal to the first order in the neighborhood of the pair of values \(x_0\), \(y_0\), we can expand \(x\) and \(y\), and thus any rational function of \(x\), \(y\), in series in ascending powers of \(t\) that contain only integer powers. If the expansion of \(H(x,\penalty300  y;\,x',\penalty300  y')\) begins with \(H(x', y')t^{-1}\), it can be shown that\FA{q-F19-7-1}
\[u=\int_{(x_0, y_0)}^{(x, y)}H(x, y)dx\tag{1.}\]
is the integral of the first kind, and that its expansion in powers of \(t\) begins with \(t\) itself. If we take this quantity \(u\) as the argument of the elliptic function \(\wp(u,\penalty300  g_2,\penalty300  g_3)\), there is just one way to choose its invariants \(g_2\) and \(g_3\) so that \(x\), \(y\) can be expressed rationally in terms of \(s\), \(t\), and the latter rationally in terms of \(x\), \(y\).

Under this correspondence, let the values
\[u,\quad u',\quad v,\quad 0,\quad -nv\]
correspond to the pairs of values
\[x, y,\quad x', y',\quad a, b,\quad x_0, y_0,\quad x_n, y_n.\]
Then \(x_n\), \(y_n\) can be expressed rationally in terms of \(\wp(nv)\), \(\wp'(nv)\), which can be expressed rationally in terms of \(\wp(v)\), \(\wp'(v)\), and these in turn rationally in terms of \(a\), \(b\). Thus \(x_n\), \(y_n\) are rational functions of \(a\), \(b\) (and \(x_0\), \(y_0\)). Further, \(H(x,\penalty300  y;\,x',\penalty300  y')\) becomes an elliptic function whose characteristic properties give the expression\FA{q-F19-7-2}
\[\frac{H(x, y;\,x', y')}{H(x', y')}=\frac{\sigma'}{\sigma}(u)-\frac{\sigma'}{\sigma}(u-u')-\frac{\sigma'}{\sigma}v+\frac{\sigma'}{\sigma}(v-u')=P(u, -v, v-u').\tag{2.}\]
Accordingly, formula \Go{en-q-F19-3-8}{(8.)}, \Go{en-F19-s3}{§ 3}, gives\FA{q-F19-7-3}
\[W_n = -\frac{H(x, y;\,x_n, y_n)}{H(x_n, y_n)}, \tag{3.}\]
and hence by equation \Go{en-q-F19-3-11}{(11.)}, \Go{en-F19-s3}{§ 3},
\[k_n=\frac{H(x_1, y_1;\,x_n, y_n)}{H(x_n, y_n)},\quad k_1=\left[\frac{H(x, y;\,x_1, y_1)}{H(x_1, y_1)}\right]_{u_0}. \tag{4.}\]

In the expansion of the right-hand side of equation \Go{en-q-F19-7-2}{(2.)} in powers of \(u'\), the coefficient of \(u'\) is \(-(\wp(u)-\wp(v))=-V_1\); so expanding the left-hand side in powers of \(u'\) with the help of equation \Go{en-q-F19-7-1}{(1.)} expresses \(V_1\) rationally in terms of \(x\), \(y\). For example, if the pair of values \(x_0\), \(y_0\) is nonsingular \NFolio{F19}{174}and \(H'(x,\penalty300  y;\,x',\penalty300  y')\) denotes the derivative of \(H(x,\penalty300  y;\,x',\penalty300  y')\) with respect to \(x'\), then
\[V_1=\wp(u)-\wp(v)=-\frac{H'(x, y;\,x_0, y_0)}{H(x_0, y_0)^2}. \tag{5.}\]
Once \(V_1\) is known, formula \Go{en-q-F19-7-3}{(3.)} gives the expression
\[V_n = V_1\prod\limits_{1}^{n-1}{}_{\nu}\frac{H(x, y;\,x_{\nu}, y_{\nu})}{H(x_{\nu}, y_{\nu})} \tag{6.}\]
for \(V_n\).

We now apply the preceding developments to the case in which the equation between \(x\) and \(y\) has the form
\[y^2=Ax^4+4Bx^3+6Cx^2+4Dx+E=F(x).\]
Then
\[H(x, y;\,x', y') = -\frac{1}{2y'}\left(\frac{y+y'}{x-x'}-\frac{y+y_0}{x-x_0}-\frac{b+y'}{a-x'}+\frac{b+y_0}{a-x_0}\right). \tag{7.}\]
With \(t=\frac{2(x-x_0)}{y+y_0}\), we get \(H(x', y')=\frac{1}{y'}\) and hence
\[u = \int_{(x_0, y_0)}^{(x, y)}\frac{dx}{y}. \tag{8.}\]
The invariants of this integral are
\[g_2=AE-4BD+3C^2,\quad g_3=ACE+2BCD-AD^2-C^3-EB^2. \tag{9.}\]
So in this case, assuming for the moment that \(x_0\) is not a root of the equation \(F(x)=0\), the general formulas above give
\[\left\{\begin{aligned} W_n &= \frac{1}{2}\left(\frac{y+y_n}{x-x_n}-\frac{y+y_0}{x-x_0}-\frac{b+y_n}{a-x_n}+\frac{b+y_0}{a-x_0}\right),\\ k_n &= -\frac{1}{2}\left(\frac{y_1+y_n}{x_1-x_n}-\frac{y_1+y_0}{x_1-x_0}-\frac{b+y_n}{a-x_n}+\frac{b+y_0}{a-x_0}\right),\\ k_1 &= -\frac{1}{2}\left(\qquad -\frac{y_1+y_0}{x_1-x_0}-\frac{b+y_1}{a-x_1}+\frac{b+y_0}{a-x_0}\right),\\ \wp(u)-\wp(v) &= \frac{1}{2}y_0\left(\frac{y+y_0}{(x-x_0)^2}-\frac{b+y_0}{(a-x_0)^2}\right)+\frac{1}{4}F'(x_0)\left(\frac{1}{x-x_0}-\frac{1}{a-x_0}\right). \end{aligned}\right. \tag{10.}\]
If, however, \(x_0\) is a root of the equation \(F(x)=0\), then \(x\) is even and \(y\) is odd as functions of \(u\); consequently \(x_1=a\), \(y_1=-b\), and therefore
\[\left\{\begin{aligned} W_n &= \frac{1}{2}\left(\frac{y+y_n}{x-x_n}-\frac{y}{x-x_0}-\frac{b+y_n}{a-x_n}+\frac{b}{a-x_0}\right),\\ W_1 &= \frac{1}{2}\left(\frac{y-b}{x-a}-\frac{y}{x-x_0}-\frac{db}{da}+\frac{b}{a-x_0}\right),\\ k_n &= \frac{b}{a-x_n}-\frac{b}{a-x_0},\quad k_1 = \frac{1}{2}\frac{db}{da}-\frac{b}{a-x_0},\\ \wp(u)-\wp(v) &= \frac{1}{4}F'(x_0)\left(\frac{1}{x-x_0}-\frac{1}{a-x_0}\right). \end{aligned}\right. \tag{11.}\]
\NFolio{F19}{175}Expanding \(b\) in descending powers of \(a\),
\[b = \sqrt{A}\,a^2+\frac{2B}{\sqrt{A}}a+\cdots,\]
and then letting \(a\) become infinite, we get
\[\left\{\begin{aligned} W_n &= \frac{1}{2}\left(\frac{y+y_n}{x-x_n}-\frac{y}{x-x_0}-\sqrt{A}(x_n-x_0)\right),\\ W_1 &= \frac{1}{2}\left(\sqrt{A}(x+x_0)+\frac{2B}{\sqrt{A}}-\frac{y}{x-x_0}\right),\\ k_n &= \sqrt{A}(x_n-x_0),\quad k_1 = -\frac{B}{\sqrt{A}}-\sqrt{A}\,x_0,\\ \wp(u)-\wp(v) &= \frac{1}{4}\frac{F'(x_0)}{x-x_0}. \end{aligned}\right. \tag{12.}\]

In the particular case \(\sqrt{A}=1\), \(D=1\), \(E=0\), \(x_0=0\), we get the continued fraction expansion
\[\frac{1}{2x}\sqrt{x^4+4Bx^3+6Cx^2+4x} = \frac{1}{2}x+B-\cfrac{1:x}{k_2+\cfrac{1:x}{k_3+\ddots+\cfrac{1:x}{k_n+W_n}}}, \tag{13.}\]
in which \(k_n=x_n\) is determined by the equation
\[\int_0^{k_n}\frac{dx}{y} = n\int_0^{\infty}\frac{dx}{y}.\tag{14.}\]
If \(V_n\) is the \(n\)\textsuperscript{th} remainder of this continued fraction, then
\[xV_{n+1} = k_nxV_n+V_{n-1}.\]
If we set \(n\) in this relation successively equal to \(n+1\), \(n\), \(n-1\), and eliminate \(V_{n+1}\) and \(V_{n-1}\) from the three equations, we get (cf. \emph{Möbius}, this Journal vol. 6, p. 228)
\[k_{n-1}x^2V_{n+2} = (k_{n-1}k_nk_{n+1}x+k_{n-1}+k_{n+1})xV_n-k_{n+1}V_{n-2},\]
or
\[x\frac{V_n}{V_{n-2}} = \cfrac{k_{n+1}}{(k_{n-1}k_nk_{n+1}x+k_{n-1}+k_{n+1})-k_{n-1}x\cfrac{V_{n+2}}{V_n}}.\]
Further,
\[x\frac{V_3}{V_1}=k_2x\frac{V_2}{V_1}+1=k_2\left(\frac{1}{2}y-\frac{1}{2}x^2-Bx+\frac{1}{k_2}\right),\]
and, as is easy to see from the series expansion of \(y\),
\[\frac{1}{k_2} = B^2-\frac{3}{2}C.\]
\NFolio{F19}{176}Thus
\[\left\{\begin{gathered} \sqrt{x^4+4Bx^3+6Cx^2+4x}-(x^2+2Bx+3C-2B^2)\\ =\cfrac{2k_4:k_2}{(k_2k_3k_4x+k_2+k_4)-\cfrac{k_2k_6}{k_4k_5k_6x+k_4+k_6-\cfrac{k_4k_8}{k_6k_7k_8x+k_6+k_8-\ddots}}}\\ \ddots-\cfrac{k_{2n-4}k_{2n}}{k_{2n-2}k_{2n-1}k_{2n}x+k_{2n-2}+k_{2n}-k_{2n-2}x\cfrac{V_{2n+1}}{V_{2n-1}}}, \end{gathered}\right. \tag{15.}\]
where
\[x\frac{V_{2n+1}}{V_{2n-1}}=-k_{2n}xW_{2n-1}+1=1-\frac{1}{2}k_{2n}\left(\frac{k_{2n-1}y}{x-k_{2n-1}}-k_{2n-1}x+\frac{y_{2n-1}x}{x-k_{2n-1}}\right).\]
This is the continued fraction that \emph{Jacobi} gave in this Journal, vol. 7, p. 41.

\Head{\SecMark{F19-s8}{§ 8. On Interpolation by Rational Functions}§ 8.}
\Head{On Interpolation by Rational Functions.}
If \(y\) is a function of the variable \(x\) and \(y_{\lambda}\) is its value at \(x=x_{\lambda}\), then in general we can find one, but never more than one, rational function
\[\frac{T}{U} = \frac{t_0+t_1x+\cdots+t_mx^m}{u_0+u_1x+\cdots+u_{n-1}x^{n-1}}\tag{1.}\]
whose numerator has degree \(m\) and whose denominator has degree \((n-1)\), and which at \(x=x_1,\penalty300  x_2,\penalty300  \ldots x_{m+n}\) takes the values \(y_1,\penalty300  y_2,\penalty300  \ldots y_{m+n}\) in that order. The \(m+n\) homogeneous linear equations\FA{q-F19-8-2}
\[t_0+t_1x_{\lambda}+\cdots+t_mx_{\lambda}^m=y_{\lambda}(u_0+u_1x_{\lambda}+\cdots+u_{n-1}x_{\lambda}^{n-1}) \qquad (\lambda=1, 2, \ldots m+n) \tag{2.}\]
serve to determine the \(m+n+1\) coefficients of \(T\) and \(U\). If \(y\) is not a rational function of \(x\), all determinants of every order in this system of equations are nonzero for indeterminate values of the quantities \(x_{\lambda}\). For if \(D\) were a vanishing determinant of lowest order, expanding \(D\) along a row would give an equation of the form\FA{q-F19-8-3}
\[A_{\alpha}x_{\lambda}^{\alpha}+\cdots+A_{\beta}x_{\lambda}^{\beta} = 0\tag{3.}\]
or of the form\FA{q-F19-8-4}
\[A_{\alpha}x_{\lambda}^{\alpha}+\cdots+A_{\beta}x_{\lambda}^{\beta} = y_{\lambda}(B_{\gamma}x_{\lambda}^{\gamma}+\cdots+B_{\delta}x_{\lambda}^{\delta}). \tag{4.}\]
In this equation \(A_{\alpha}\ldots A_{\beta}\), \(B_{\gamma}\ldots B_{\delta}\) are determinants of lower order than \(D\), and hence nonzero. Since they are also independent of \(x_{\lambda}\), we can give the variables occurring in them \NFolio{F19}{177}particular values for which none of those coefficients vanishes, without restricting the variability of \(x_{\lambda}\). Equation \Go{en-q-F19-8-3}{(3.)} could then hold only for particular values of \(x_{\lambda}\), and equation \Go{en-q-F19-8-4}{(4.)} could hold for all values of \(x_{\lambda}\) only if \(y\) were a rational function of \(x\). --- Further, \(U\) cannot vanish at \(x=x_{\lambda}\). For otherwise, by equations \Go{en-q-F19-8-2}{(2.)}, \(T\) would be zero at the same value, so that one of these \(m+n\) equations would split into two. We would then have \(m+n+1\) equations in as many unknowns, and the determinant of these equations would have to vanish. But just as before, we can show that this can happen for arbitrary values of the quantities \(x_{\lambda}\) only if \(y\) is a rational function of \(x\).

We denote the functions \(T\), \(U\) by \(T_{2n}\), \(U_{2n}\) when \(m=n\), and by \(T_{2n+1}\), \(U_{2n+1}\) when \(m=n+1\). The polynomials \(T\), \(U\) are determined exactly up to a constant factor; we choose it so that the coefficient of \(x^{n-1}\) in \(U_{2n}\) and the coefficient of \(x^{n+1}\) in \(T_{2n+1}\) are both 1. We denote the coefficient of \(x^n\) in \(T_{2n}\) by \(\frac{b_{2n}}{c_{2n}}\) and that of \(x^{n-1}\) in \(U_{2n+1}\) by \(\frac{b_{2n+1}}{c_{2n+1}}\). In particular, we set
\[U_1=0,\quad U_2=1,\quad T_1=x-x_1,\quad T_2=\frac{(x-x_1)y_2-(x-x_2)y_1}{x_2-x_1}. \tag{5.}\]
By the choices we have made,
\[T_n-yU_n = V_n\tag{6.}\]
vanishes at \(x=x_1,\penalty300  x_2,\penalty300  \ldots x_n\), and hence
\[T_nU_{n+1}-T_{n+1}U_n = V_nU_{n+1}-V_{n+1}U_n\]
also vanishes at those values. But since this expression is a polynomial of degree \(n\) in \(x\) in which \(x^n\) has coefficient \((-1)^{n+1}\), we have
\[T_nU_{n+1}-T_{n+1}U_n = (-1)^{n+1}(x-x_1)(x-x_2)\ldots(x-x_n), \tag{7.}\]
and consequently, since \(U_n\) does not vanish at \(x=x_{\lambda}\), \(T_n\) and \(U_n\) have no factor in common. From the last formula and the analogous equation
\[T_{n-1}U_n-T_nU_{n-1} = (-1)^n(x-x_1)(x-x_2)\ldots(x-x_{n-1})\]
it follows that
\[T_n(U_{n+1}-(x-x_n)U_{n-1}) = U_n(T_{n+1}-(x-x_n)T_{n-1}).\]
\NFolio{F19}{178}This gives, as in \Go{en-F19-s1}{§ 1}, the recursion formulas:\FA{q-F19-8-8}
\[\left\{\begin{aligned} T_{n+1} &= k_nT_n+(x-x_n)T_{n-1},\\ U_{n+1} &= k_nU_n+(x-x_n)U_{n-1},\\ V_{n+1} &= k_nV_n+(x-x_n)V_{n-1}. \end{aligned}\right. \qquad (n=2, 3, \ldots).\tag{8.}\]
Setting \(x=x_n\) in the second formula \Go{en-q-F19-8-8}{(8.)} gives\FA{q-F19-8-9}
\[k_n=\frac{U_{n+1}(x_n)}{U_n(x_n)},\quad k_1=\frac{y_2-y_1}{x_2-x_1}. \tag{9.}\]
If we compare the coefficients of the highest powers of \(x\) in the second formula \Go{en-q-F19-8-8}{(8.)} when \(n\) is even, and in the first when \(n\) is odd, we get\FA{q-F19-8-10}
\[k_n=\frac{b_{n+1}}{c_{n+1}}-\frac{b_{n-1}}{c_{n-1}},\quad k_1=\frac{b_2}{c_2},\quad k_2=\frac{b_3}{c_3}, \tag{10.}\]
and hence\FA{q-F19-8-11}
\[\frac{b_{n+1}}{c_{n+1}} = k_n+k_{n-2}+k_{n-4}+\cdots. \tag{11.}\]

If we set
\[W_n=-\frac{V_{n+1}}{V_n},\quad W_1=\frac{y-y_1}{x-x_1}-k_1, \tag{12.}\]
the third formula \Go{en-q-F19-8-8}{(8.)} gives
\[W_{n-1} = \frac{x-x_n}{k_n+W_n}, \tag{13.}\]
\[\frac{y-y_1}{x-x_1} = k_1+\cfrac{x-x_2}{k_2+\cfrac{x-x_3}{k_3+\ddots+\cfrac{x-x_n}{k_n+W_n}}}. \tag{14.}\]

According to \emph{Cauchy}, the rational function defined at the beginning of this section is equal to
\[\frac{T}{U} = \frac{\sum y_1\cdots y_n\frac{(x-x_{n+1})\ldots(x-x_{n+m})}{[x_1, \ldots x_n, -x_{n+1}, \ldots x_{n+m}]}}{\sum y_1\cdots y_{n-1}\frac{(x_1-x)\ldots(x_{n-1}-x)}{[x_1, \ldots x_{n-1}, -x_n, \ldots x_{n+m}]}}, \tag{15.}\]
where for brevity we use \([a_1,\penalty300  \ldots a_r,\penalty300  -b_1,\penalty300  \ldots b_s]\) to denote the product of all the differences \(a_{\varrho}-b_{\sigma}\). With the choices made above, we therefore have:
\[(-1)^{\frac{n(n-1)}{2}}c_{2n}U_{2n} = \sum y_1\cdots y_{n-1}\frac{(x_1-x)\ldots(x_{n-1}-x)}{[x_1, \ldots x_{n-1}, -x_n, \ldots x_{2n}]}, \tag{16.}\]
\[(-1)^{\frac{n(n-1)}{2}}c_{2n}T_{2n} = \sum y_1\cdots y_n\frac{(x-x_{n+1})\ldots(x-x_{2n})}{[x_1, \ldots x_n, -x_{n+1}, \ldots x_{2n}]}, \tag{17.}\]
\[(-1)^{\frac{n(n+1)}{2}}c_{2n+1}U_{2n+1} = \sum y_1\cdots y_{n-1}\frac{(x_1-x)\ldots(x_{n-1}-x)}{[x_1, \ldots x_{n-1}, -x_n, \ldots x_{2n+1}]}, \tag{18.}\]
\[(-1)^{\frac{n(n+1)}{2}}c_{2n+1}T_{2n+1} = \sum y_1\cdots y_n\frac{(x-x_{n+1})\ldots(x-x_{2n+1})}{[x_1, \ldots x_n, -x_{n+1}, \ldots x_{2n+1}]}, \tag{19.}\]\NFolio{F19}{179}
\[(-1)^{\frac{(n-1)(n-2)}{2}}c_{2n} = \sum\frac{y_1\cdots y_{n-1}}{[x_1, \ldots x_{n-1}, -x_n, \ldots x_{2n}]}, \tag{20.}\]
\[(-1)^{\frac{n(n+1)}{2}}c_{2n+1} = \sum\frac{y_1\cdots y_n}{[x_1, \ldots x_n, -x_{n+1}, \ldots x_{2n+1}]}, \tag{21.}\]
\[(-1)^{\frac{n(n-1)}{2}}b_{2n} = \sum\frac{y_1\cdots y_n}{[x_1, \ldots x_n, -x_{n+1}, \ldots x_{2n}]}, \tag{22.}\]
\[\FA{q-F19-8-23}\mathopen{}(-1)^{\frac{(n+1)(n+2)}{2}}b_{2n+1} = \sum\frac{y_1\cdots y_{n-1}}{[x_1, \ldots x_{n-1}, -x_n, \ldots x_{2n+1}]}. \tag{23.}\]
Thus
\[U_n(x_n)=(-1)^n\frac{c_{n-1}}{c_n},\quad U_n(x_{n-1})=(-1)^n\frac{c'_{n-1}}{c_n}, \tag{24.}\]
where \(c'_{n-1}\) is obtained from \(c_{n-1}\) by replacing the pair of values \(x_{n-1}\), \(y_{n-1}\) by \(x_n\), \(y_n\). By formula \Go{en-q-F19-8-9}{(9.)}, then,\FA{q-F19-8-25}
\[k_n = -\frac{c_nc'_n}{c_{n-1}c_{n+1}}. \tag{25.}\]
Comparing this expression with \Go{en-q-F19-8-10}{(10.)} gives the relation
\[b_{n-1}c_{n+1}-b_{n+1}c_{n-1} = c_nc'_n. \tag{26.}\]

\Head{\SecMark{F19-s9}{§ 9. The General Addition Theorems for Elliptic Functions}§ 9.}
\Head{The General Addition Theorems for Elliptic Functions.}
We now apply the formulas we have derived to the case in which
\[x=\wp(u),\quad y=\frac{1}{2}\wp'(u),\quad x_{\alpha}=\wp(u_{\alpha}),\quad y_{\alpha}=\frac{1}{2}\wp'(u_{\alpha}).\tag{1.}\]
Then (cf. \Go{en-F19-s3}{§ 3}) \(V_n\) is an elliptic function of \(u\) that becomes infinite to order \((n+1)\) only at \(u=0\) (and at the congruent values), and whose expansion in ascending powers of \(u\) begins with \(\frac{1}{u^{n+1}}\). It follows that \(V_n\) must also vanish at exactly \(n+1\) incongruent values whose sum is zero; \(n\) of these are \(u_1,\penalty300  u_2,\penalty300  \ldots u_n\), so the \((n+1)\)\textsuperscript{st} is \(-(u_1+u_2+\cdots+u_n)\). Hence
\[V_n(u) = \frac{\sigma(u_1-u)\sigma(u_2-u)\ldots\sigma(u_n-u)\sigma(u+u_1+\cdots+u_n)}{\sigma(u)^{n+1}\sigma(u_1)\sigma(u_2)\ldots\sigma(u_n)\sigma(u_1+u_2+\cdots+u_n)}, \tag{2.}\]
\[V_n(-u) = (-1)^n\frac{\sigma(u_1+u)\sigma(u_2+u)\ldots\sigma(u_n+u)\sigma(u-u_1-\cdots-u_n)}{\sigma(u)^{n+1}\sigma(u_1)\sigma(u_2)\ldots\sigma(u_n)\sigma(u_1+u_2+\cdots+u_n)}, \tag{3.}\]
\[V_n(u)V_n(-u)=(\wp(u_1)-\wp(u))(\wp(u_2)-\wp(u))\ldots(\wp(u_1+\cdots+u_n)-\wp(u)), \tag{4.}\]
\[T_n=\frac{1}{2}(V_n(u)+V_n(-u)),\quad U_n=\frac{1}{\wp'(u)}(V_n(-u)-V_n(u)). \tag{5.}\]
\NFolio{F19}{180}Further,
\[\left\{\begin{aligned} W_n=-\frac{V_{n+1}}{V_n}&=-P(u, -u_{n+1}, u_1+u_2+\cdots+u_{n+1})\\ &=-\frac{\wp(u)-\wp(u_{n+1})}{P(u, u_{n+1}, u_1+u_2+\cdots+u_n)}. \end{aligned}\right. \tag{6.}\]

Formula
\[k_n+W_n(u) = \frac{\wp(u)-\wp(u_n)}{W_{n-1}(u)}\]
further gives
\[k_n=-W_n(-u_n)=-P(u_n, u_{n+1}, u_1+u_2+\cdots+u_{n-1}), \tag{7.}\]
\[k_1=\frac{1}{2}\frac{\wp'(u_1)-\wp'(u_2)}{\wp(u_1)-\wp(u_2)}=\frac{\sigma'}{\sigma}(u_1+u_2)-\frac{\sigma'}{\sigma}(u_1)-\frac{\sigma'}{\sigma}(u_2). \tag{8.}\]
If we set
\[\varphi(u_1, u_2, \ldots u_n)=\frac{\sigma(u_1+u_2+\cdots+u_n)\prod\sigma(u_{\alpha})^{n-2}}{\prod\sigma(u_{\alpha}+u_{\beta})},\quad \varphi(u_1)=1,\quad \varphi(u_1, u_2)=1, \tag{9.}\]
where the product in the denominator extends over all combinations of two distinct numbers from \(1,\penalty300  2,\penalty300  \ldots n\), then
\[k_n = -\frac{\varphi(u_1\ldots u_{n-1}, u_n)\varphi(u_1\ldots u_{n-1}, u_{n+1})}{\varphi(u_1\ldots u_{n-1})\varphi(u_1\ldots u_{n-1}, u_n, u_{n+1})}. \tag{10.}\]
Now suppose that for a particular value of \(n\) we have\FA{q-F19-9-11}
\[c_n = \varphi(u_1, u_2, \ldots u_n)\tag{11.}\]
and
\[c_{n-1} = \varphi(u_1, u_2, \ldots u_{n-1}).\]
Since \(c'_n\) is obtained from \(c_n\) by replacing the pair of values \(x_n\), \(y_n\) by \(x_{n+1}\), \(y_{n+1}\), and thus \(u_n\) by \(u_{n+1}\), we then also have
\[c'_n = \varphi(u_1\ldots u_{n-1}, u_{n+1}),\]
and formula \Go{en-q-F19-8-25}{(25.)}, \Go{en-F19-s8}{§ 8}, shows that we also have
\[c_{n+1} = \varphi(u_1, u_2, \ldots u_{n+1}).\]
Now since \(c_1=\varphi(u_1)=1\), \(c_2=\varphi(u_1, u_2)=1\), formula \Go{en-q-F19-9-11}{(11.)} holds in general. From the equation
\[k_n=\frac{\sigma'}{\sigma}(u_1+u_2+\cdots+u_{n+1})-\frac{\sigma'}{\sigma}(u_1+\cdots+u_{n-1})-\frac{\sigma'}{\sigma}(u_n)-\frac{\sigma'}{\sigma}(u_{n+1})\]
it follows that
\[k_n+k_{n-2}+k_{n-4}+\cdots = \frac{\sigma'}{\sigma}(u_1+\cdots+u_{n+1})-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_{n+1}),\]
\NFolio{F19}{181}and by comparing this formula with \Go{en-q-F19-8-11}{(11.)}, \Go{en-F19-s8}{§ 8}, we thus find
\[\frac{b_n}{c_n} = \frac{\sigma'}{\sigma}(u_1+\cdots+u_n)-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_n). \tag{12.}\]
Equations (20.)---\Go{en-q-F19-8-23}{(23.)}, \Go{en-F19-s8}{§ 8}, therefore give
\[\left\{\begin{gathered} (-1)^{\frac{(n-1)(n-2)}{2}}2^{n-1}\frac{\prod\sigma(u_{\alpha})^{2n-2}\sigma(u_1+\cdots+u_{2n})}{\prod\sigma(u_{\alpha}+u_{\beta})}\\ = \sum\frac{\wp'(u_1)\ldots\wp'(u_{n-1})}{[\wp(u_1), \ldots\wp(u_{n-1}), -\wp(u_n), \ldots\wp(u_{2n})]}, \end{gathered}\right. \tag{13.}\]
\[\left\{\begin{gathered} (-1)^{\frac{n(n+1)}{2}}2^n\frac{\prod\sigma(u_{\alpha})^{2n-1}\sigma(u_1+\cdots+u_{2n+1})}{\prod\sigma(u_{\alpha}+u_{\beta})}\\ = \sum\frac{\wp'(u_1)\ldots\wp'(u_n)}{[\wp(u_1), \ldots\wp(u_n), -\wp(u_{n+1}), \ldots\wp(u_{2n+1})]}, \end{gathered}\right. \tag{14.}\]
\[\left\{\begin{gathered} (-1)^{\frac{n(n-1)}{2}}2^n\frac{\prod\sigma(u_{\alpha})^{2n-2}\sigma(u_1+\cdots+u_{2n})}{\prod\sigma(u_{\alpha}+u_{\beta})}\left(\frac{\sigma'}{\sigma}(u_1+\cdots+u_{2n})\right.\\ \left.-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_{2n})\right) = \sum\frac{\wp'(u_1)\ldots\wp'(u_n)}{[\wp(u_1), \ldots\wp(u_n), -\wp(u_{n+1}), \ldots\wp(u_{2n})]}, \end{gathered}\right. \tag{15.}\]
\[\left\{\begin{gathered} (-1)^{\frac{(n+1)(n+2)}{2}}2^{n-1}\frac{\prod\sigma(u_{\alpha})^{2n-1}\sigma(u_1+\cdots+u_{2n+1})}{\prod\sigma(u_{\alpha}+u_{\beta})}\left(\frac{\sigma'}{\sigma}(u_1+\cdots+u_{2n+1})\right.\\ \left.-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_{2n+1})\right) = \sum\frac{\wp'(u_1)\ldots\wp'(u_{n-1})}{[\wp(u_1), \ldots\wp(u_{n-1}), -\wp(u_n), \ldots\wp(u_{2n+1})]}. \end{gathered}\right. \tag{16.}\]

Special cases of these formulas are (cf. \emph{Abel}, Oeuvres publ. par \emph{Holmboe}, t. II, p. 132, 133)
\[\begin{gathered} -2\frac{\sigma(u_1+u_2+u_3)\sigma(u_1)\sigma(u_2)\sigma(u_3)}{\sigma(u_2+u_3)\sigma(u_3+u_1)\sigma(u_1+u_2)} = \frac{\wp'(u_1)}{(\wp(u_1)-\wp(u_2))(\wp(u_1)-\wp(u_3))}\\ +\frac{\wp'(u_2)}{(\wp(u_2)-\wp(u_3))(\wp(u_2)-\wp(u_1))}+\frac{\wp'(u_3)}{(\wp(u_3)-\wp(u_1))(\wp(u_3)-\wp(u_2))},\\ 2\frac{\sigma(u_1+u_2+u_3+u_4)\sigma(u_1)^2\sigma(u_2)^2\sigma(u_3)^2\sigma(u_4)^2}{\sigma(u_1+u_2)\sigma(u_1+u_3)\ldots\sigma(u_3+u_4)}\\ = \frac{\wp'(u_1)}{(\wp(u_1)-\wp(u_2))(\wp(u_1)-\wp(u_3))(\wp(u_1)-\wp(u_4))}+\cdots\\ \cdots+\frac{\wp'(u_4)}{(\wp(u_4)-\wp(u_1))(\wp(u_4)-\wp(u_2))(\wp(u_4)-\wp(u_3))},\\ 2\frac{\sigma(u_1+\cdots+u_5)\sigma(u_1)^3\ldots\sigma(u_5)^3}{\sigma(u_1+u_2)\sigma(u_1+u_3)\ldots\sigma(u_4+u_5)}\left(\frac{\sigma'}{\sigma}(u_1+\cdots+u_5)-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_5)\right)\\ = \frac{\wp'(u_1)}{(\wp(u_1)-\wp(u_2))\ldots(\wp(u_1)-\wp(u_5))}+\cdots+\frac{\wp'(u_5)}{(\wp(u_5)-\wp(u_1))\ldots(\wp(u_5)-\wp(u_4))}. \end{gathered}\]

\NFolio{F19}{182}\Head{\SecMark{F19-s10}{§ 10. Other Forms of the Addition Theorem}§ 10.}
\Head{Other Forms of the Addition Theorem.}
For the rational function \(\frac{T}{U}\) defined in \Go{en-F19-s8}{§ 8}, \emph{Jacobi} (this Journal vol. 30, p. 127) gave several very elegant representations in determinant form. By carrying out the same calculations as we have just done with \emph{Cauchy}'s interpolation formula, we can get just as many forms of the addition theorem for elliptic functions from those representations. We prefer, however, to derive these formulas directly by a different route.

Mr. \emph{Hermite} (this Journal vol. 82, p. 343; cf. this Journal vol. 83, p. 179) gave the formula\FA{q-F19-10-1}
\[|1, \wp(u_{\alpha}), \wp'(u_{\alpha}), \ldots\wp^{(n-2)}(u_{\alpha})|=\frac{(-1)^{n-1}\prod(\alpha-\beta)\prod\sigma(u_{\alpha}-u_{\beta})\sigma(u_1+\cdots+u_n)}{\prod\sigma(u_{\alpha})^n}. \tag{1.}\]
The determinant on the left is formed from the single row shown by setting \(\alpha\) equal to \(1,\penalty300  2,\penalty300  \ldots n\) in turn. The products in the numerator on the right extend over all pairs of numbers from 1 to \(n\) for which \(\alpha>\beta\). If we replace \(u_1, \ldots u_n\) in this formula by \(u_1+v, \ldots u_n+v\) in that order, then differentiate with respect to \(v\) and set \(v=0\) in the resulting equation, we get\FA{q-F19-10-2}
\[\left\{\begin{aligned} &|1, \wp(u_{\alpha}), \wp'(u_{\alpha}), \ldots\wp^{(n-3)}(u_{\alpha}), \wp^{(n-1)}(u_{\alpha})|\\ &= \frac{(-1)^{n-1}n\prod(\alpha-\beta)\prod\sigma(u_{\alpha}-u_{\beta})\sigma(u_1+\cdots+u_n)}{\prod\sigma(u_{\alpha})^n}\\ &\times\left(\frac{\sigma'}{\sigma}(u_1+\cdots+u_n)-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_n)\right). \end{aligned}\right. \tag{2.}\]
Now \(\wp^{(2n)}(u)\) is a polynomial of degree \((n+1)\) in \(x=\wp(u)\), in which the coefficient of \(x^{n+1}\) is \((2n+1)!\) (since the expansion of \(\wp(u)\) begins with \(\frac{1}{u^2}\)); and \(\frac{\wp^{(2n+1)}(u)}{\wp'(u)}\) is a polynomial of degree \(n\) in \(x\), in which \(x^n\) has coefficient \(\frac{(2n+2)!}{2}\). Replacing the derivatives of \(\wp(u)\) in determinants \Go{en-q-F19-10-1}{(1.)} and \Go{en-q-F19-10-2}{(2.)} by these expressions gives the following formulas, which can also be derived easily and directly from \emph{Abel}'s theorem:\FA{q-F19-10-3}
\[\left\{\begin{gathered} |1, \wp(u_{\alpha}), \ldots\wp(u_{\alpha})^n, \wp'(u_{\alpha}), \wp(u_{\alpha})\wp'(u_{\alpha}), \ldots\wp(u_{\alpha})^{n-2}\wp'(u_{\alpha})|\\ = (-1)^{\frac{(n+1)(n+2)}{2}}2^{n-1}\frac{\prod\sigma(u_{\alpha}-u_{\beta})\sigma(u_1+\cdots+u_{2n})}{\prod\sigma(u_{\alpha})^{2n}}, \end{gathered}\right. \tag{3.}\]\NFolio{F19}{183}
\[\left\{\begin{gathered} |1, \wp(u_{\alpha}), \ldots\wp(u_{\alpha})^n, \wp'(u_{\alpha}), \wp(u_{\alpha})\wp'(u_{\alpha}), \ldots\wp(u_{\alpha})^{n-1}\wp'(u_{\alpha})|\\ = (-1)^{\frac{n(n-1)}{2}}2^n\frac{\prod\sigma(u_{\alpha}-u_{\beta})\sigma(u_1+\cdots+u_{2n+1})}{\prod\sigma(u_{\alpha})^{2n+1}}, \end{gathered}\right. \tag{4.}\]
\[\left\{\begin{gathered} |1, \wp(u_{\alpha}), \ldots\wp(u_{\alpha})^{n-1}, \wp'(u_{\alpha}), \wp(u_{\alpha})\wp'(u_{\alpha}), \ldots\wp(u_{\alpha})^{n-1}\wp'(u_{\alpha})|\\ = (-1)^{\frac{n(n+1)}{2}}2^n\frac{\prod\sigma(u_{\alpha}-u_{\beta})\sigma(u_1+\cdots+u_{2n})}{\prod\sigma(u_{\alpha})^{2n}}\\ \times\left(\frac{\sigma'}{\sigma}(u_1+\cdots+u_{2n})-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_{2n})\right), \end{gathered}\right. \tag{5.}\]
\[\FA{q-F19-10-6}\mathopen{}\left\{\begin{gathered} |1, \wp(u_{\alpha}), \ldots\wp(u_{\alpha})^{n+1}, \wp'(u_{\alpha}), \wp(u_{\alpha})\wp'(u_{\alpha}), \ldots\wp(u_{\alpha})^{n-2}\wp'(u_{\alpha})|\\ = (-1)^{\frac{(n-1)(n-2)}{2}}2^{n-1}\frac{\prod\sigma(u_{\alpha}-u_{\beta})\sigma(u_1+\cdots+u_{2n+1})}{\prod\sigma(u_{\alpha})^{2n+1}}\\ \times\left(\frac{\sigma'}{\sigma}(u_1+\cdots+u_{2n+1})-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_{2n+1})\right). \end{gathered}\right. \tag{6.}\]

We multiply the determinant \Go{en-q-F19-10-3}{(3.)} by the determinant of order \(2n\)
\[\left|\frac{x_{\alpha}^{\beta-1}}{(x_{\alpha}-x_1)\ldots(x_{\alpha}-x_{2n})}\right|=\frac{(-1)^n}{\prod(x_{\alpha}-x_{\beta})}=\frac{\prod(\sigma u_{\alpha})^{4n-2}}{\prod\sigma(u_{\alpha}+u_{\beta})\sigma(u_{\alpha}-u_{\beta})}\]
and proceed similarly with the determinants that follow. With the help of \emph{Euler}'s formulas, we thus get the equations:\FA{q-F19-10-7}
\[\left\{\begin{gathered} \left|\frac{\wp(u_1)^{\varkappa+\lambda}\wp'(u_1)}{(\wp(u_1)-\wp(u_2))\ldots(\wp(u_1)-\wp(u_{2n}))}+\cdots+\frac{\wp(u_{2n})^{\varkappa+\lambda}\wp'(u_{2n})}{(\wp(u_{2n})-\wp(u_1))\ldots(\wp(u_{2n})-\wp(u_{2n-1}))}\right|\\ (\varkappa, \lambda=0, 1, \ldots n-2)\\ = 2^{n-1}\frac{\prod\sigma(u_{\alpha})^{2n-2}\sigma(u_1+\cdots+u_{2n})}{\prod\sigma(u_{\alpha}+u_{\beta})}, \end{gathered}\right. \tag{7.}\]
\[\left\{\begin{gathered} \left|\frac{\wp(u_1)^{\varkappa+\lambda}\wp'(u_1)}{(\wp(u_1)-\wp(u_2))\ldots(\wp(u_1)-\wp(u_{2n+1}))}+\cdots+\frac{\wp(u_{2n+1})^{\varkappa+\lambda}\wp'(u_{2n+1})}{(\wp(u_{2n+1})-\wp(u_1))\ldots(\wp(u_{2n+1})-\wp(u_{2n}))}\right|\\ (\varkappa, \lambda=0, 1, \ldots n-1)\\ = (-1)^n2^n\frac{\prod(\sigma u_{\alpha})^{2n-1}\sigma(u_1+\cdots+u_{2n+1})}{\prod\sigma(u_{\alpha}+u_{\beta})}, \end{gathered}\right. \tag{8.}\]
\[\left\{\begin{gathered} \left|\frac{\wp(u_1)^{\varkappa+\lambda}\wp'(u_1)}{(\wp(u_1)-\wp(u_2))\ldots(\wp(u_1)-\wp(u_{2n}))}+\cdots+\frac{\wp(u_{2n})^{\varkappa+\lambda}\wp'(u_{2n})}{(\wp(u_{2n})-\wp(u_1))\ldots(\wp(u_{2n})-\wp(u_{2n-1}))}\right|\\ (\varkappa, \lambda=0, 1, \ldots n-1)\\ = 2^n\frac{\prod\sigma(u_{\alpha})^{2n-2}\sigma(u_1+\cdots+u_{2n})}{\prod\sigma(u_{\alpha}+u_{\beta})}\\ \times\left(\frac{\sigma'}{\sigma}(u_1+\cdots+u_{2n})-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_{2n})\right), \end{gathered}\right. \tag{9.}\]\NFolio{F19}{184}\FA{q-F19-10-10}
\[\left\{\begin{gathered} \left|\frac{\wp(u_1)^{\varkappa+\lambda}\wp'(u_1)}{(\wp(u_1)-\wp(u_2))\ldots(\wp(u_1)-\wp(u_{2n+1}))}+\cdots+\frac{\wp(u_{2n+1})^{\varkappa+\lambda}\wp'(u_{2n+1})}{(\wp(u_{2n+1})-\wp(u_1))\ldots(\wp(u_{2n+1})-\wp(u_{2n}))}\right|\\ (\varkappa, \lambda=0, 1, \ldots n-2)\\ = (-1)^n2^{n-1}\frac{\prod\sigma(u_{\alpha})^{2n-1}\sigma(u_1+\cdots+u_{2n+1})}{\prod\sigma(u_{\alpha}+u_{\beta})}\\ \times\left(\frac{\sigma'}{\sigma}(u_1+\cdots+u_{2n+1})-\frac{\sigma'}{\sigma}(u_1)-\cdots-\frac{\sigma'}{\sigma}(u_{2n+1})\right). \end{gathered}\right. \tag{10.}\]

From these addition formulas we can in turn derive the multiplication formulas (17.)---\Go{en-q-F19-3-20}{(20.)}, \Go{en-F19-s3}{§ 3}. To do this, before letting the variables \(u_{\alpha}\) all become equal to \(u\), we must either recast determinants \Go{en-q-F19-10-7}{(7.)}---\Go{en-q-F19-10-10}{(10.)} in the way \emph{Jacobi} (this Journal vol. 30, p. 133) did, or (\emph{Cayley}, Phil. Trans., vol. 151, p. 230) expand the elements of the \(\alpha\)\textsuperscript{th} row in \Go{en-q-F19-10-3}{(3.)}---\Go{en-q-F19-10-6}{(6.)} in powers of \(\wp(u_{\alpha})-\wp(u)\) and then divide the determinants by the product of the differences of the quantities \(\wp(u_{\alpha})\).

Zurich, March 1879.

\UnitStart{F20}{1}{1880c. Transformation of Theta Functions}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 89 (1880), pp.~40–46}
\NFolio{F20}{40}\ChapTitle{On the Theory of the Transformation of Theta Functions}
\Center{(By Mr. \emph{Frobenius} in Zurich.)}
\ShortRule
The theory of the transformation of theta functions of \(\varrho\) variables leads to linear substitutions with integer coefficients\FA{q-F20-0-1}
\[x_{\alpha}=a_{\alpha 1}x'_1+a_{\alpha 2}x'_2+\cdots+a_{\alpha,2\varrho}x'_{2\varrho} \qquad (\alpha=1, 2, \ldots 2\varrho) \tag{1.}\]
that transform the alternating bilinear form with determinant 1,
\[J=\sum\limits_{\nu}{}_1^{\varrho}(x_{\nu}y_{\varrho+\nu}-x_{\varrho+\nu}y_{\nu})=\sum i_{\alpha\beta}x_{\alpha}y_{\beta},\tag{2.}\]
into itself multiplied by an integer \(n\). (\emph{Kronecker}, this Journal vol. 68, p. 273; \emph{Weber}, Annali di Mat. Ser. II\textsuperscript{\emph{a}}, tom. IX p. 126, cited below as \emph{W}.) For brevity I will say that such a substitution \Go{en-q-F20-0-1}{(1.)}, or the system of its coefficients \(a_{\alpha\beta}\), or the bilinear form \(A=\sum a_{\alpha\beta}x_{\alpha}y_{\beta}\), is of type \([n, \varrho]\). If we use the symbolic notation for the composition of systems that I used in my paper \emph{\Go{en-F12}{Ueber lineare Substitutionen und bilineare Formen}} (this Journal vol. 84, p. 1; cf. also \emph{Laguerre}, Journ. de l'école polyt. tome 25, cah. 42, p. 215), then the form \(A\) is defined by the equation\FA{q-F20-0-3}
\[A'JA = nJ,\tag{3.}\]
where \(A'\) is the conjugate form of \(A\). This equation comprises the system of \(\varrho(2\varrho-1)\) equations
\[\sum\limits_{\nu}{}_1^{\varrho}(a_{\nu\alpha}a_{\varrho+\nu,\beta}-a_{\varrho+\nu,\alpha}a_{\nu\beta})=ni_{\alpha\beta} \qquad (\alpha, \beta=1, 2, \ldots 2\varrho), \tag{3*.}\]
where \(i_{\alpha\beta}\) is \(+1\) or \(-1\) if \(\beta-\alpha\) is \(+\varrho\) or \(-\varrho\), and \(i_{\alpha\beta}=0\) if \(\beta-\alpha\) is not divisible by \(\varrho\). If \(B\) is a form of type \([m, \varrho]\), so that \(B'JB=mJ\), then \(B'(A'JA)B=B'nJB=mnJ\), or, since \(B'A'=(AB)'\), \((AB)'J(AB)=mnJ\), and hence \(AB\) is of type \([mn, \varrho]\). (\emph{W}. § 2.) Thus if \(P\) and \(Q\) are of type \([1, \varrho]\), \NFolio{F20}{41}then \(PAQ\), like \(A\), is of type \([n, \varrho]\). If \(E=\sum\limits_{\alpha}{}_1^{2\varrho}x_{\alpha}y_{\alpha}\), then\FA{q-F20-0-4}
\[J^2=-E,\quad J^4=E,\quad J^3=J^{-1}=-J=J'. \tag{4.}\]
Taking the reciprocal forms on both sides of equation \Go{en-q-F20-0-3}{(3.)} therefore gives \(A^{-1}JA'^{-1}=\frac{1}{n}J\), so that \(nA(A^{-1}JA'^{-1})A'=AJA'\), or
\[AJA' = nJ. \tag{5.}\]
This equation comprises the system of \(\varrho(2\varrho-1)\) equations (\emph{W}. § 1, (8.))
\[\sum\limits_{\nu}{}_1^{\varrho}(a_{\alpha\nu}a_{\beta,\varrho+\nu}-a_{\alpha,\varrho+\nu}a_{\beta\nu}) = ni_{\alpha\beta}. \tag{5*.}\]
An alternating form \(J\) with nonzero determinant has a \emph{skew invariant}, the \emph{Pfaffian} function, which is multiplied by the determinant of the substitution when the form is transformed and is a homogeneous function of degree \(\varrho\) in the coefficients of \(J\). (Cf. this Journal vol. 86, p. 50.) Thus if the skew invariant of \(J\) is \(\varepsilon\) (\(=\pm 1\)), that of \(nJ\) is \(n^{\varrho}\varepsilon\), and hence\Fn{Accordingly, in \emph{Clebsch} and \emph{Gordan}'s \emph{Theorie der Abelschen Functionen} \textup{[Theory of Abelian Functions]}, the quantity denoted by \(\varepsilon\) on page 302 is always equal to \(+1\). Cf. \emph{Weber}, Zeitschrift für Math. und Phys. Jahrg. 24, p. 96.} the determinant of \(A\) is \(n^{\varrho}\). (\emph{W}. p. 128.)

In constructing integral systems \(A\) whose coefficients satisfy equations \Go{en-q-F20-0-4}{(4.)}, I have so far found no method other than Mr. \emph{Kronecker}'s, which is based on reducing arbitrary systems to certain elementary ones. Mr. \emph{Weber} also used this method throughout his paper. In my \emph{\Go{en-F16}{Theorie der linearen Formen mit ganzen Coefficienten}} (this Journal vol. 86, p. 146), I used the method given by \emph{Gauss} (D. A. § 279) to find unimodular determinants. Its principle is to determine two reciprocal determinants simultaneously, step by step. The purpose of this paper is to show that this method carries over without the slightest change to the construction of the special determinants defined above.

\Head{\SecMark{F20-s1}{§ 1. Construction of Substitutions of Type [1, ρ]}§ 1.}
\Head{Construction of Substitutions of Type \([1, \varrho]\).}
\emph{If \(\sigma<\varrho\), if \(\alpha\), \(\beta\) range from 1 to \(2\varrho\) and \(\varkappa\), \(\lambda\) from 1 to \(\sigma\) and from \(\varrho+1\) to \(\varrho+\sigma\), and if \(a_{\varkappa\beta}\) are any \(2\sigma\) rows of \(2\varrho\) numbers \NFolio{F20}{42}each,} \emph{satisfying the relations}\FA{q-F20-1-6}
\[\sum\limits_{\nu}{}_1^{\varrho}(a_{\varkappa\nu}a_{\lambda,\varrho+\nu}-a_{\varkappa,\varrho+\nu}a_{\lambda\nu}) = i_{\varkappa\lambda},\tag{6.}\]
\emph{then we can find \(2(\varrho-\sigma)\) rows of \(2\varrho\) numbers each,}
\[a_{\gamma\beta} \qquad (\gamma=\sigma+1, \ldots\varrho;\;\varrho+\sigma+1, \ldots 2\varrho),\]
\emph{which, together with the given elements, form a system \(a_{\alpha\beta}\) of type \([1, \varrho]\).}

Since \(2\sigma<2\varrho\), there are \(2\varrho\) integers \(a_{\beta}\) \emph{with no common divisor} that satisfy the \(2\sigma\) homogeneous linear equations\FA{q-F20-1-7}
\[\sum\limits_{\nu}{}_1^{\varrho}(a_{\varkappa\nu}a_{\varrho+\nu}-a_{\varkappa,\varrho+\nu}a_{\nu}) = 0.\tag{7.}\]
Next choose \(2\varrho\) numbers \(b_{\beta}\) so that\FA{q-F20-1-8}
\[\sum\limits_{\nu}(a_{\nu}b_{\varrho+\nu}-a_{\varrho+\nu}b_{\nu}) = 1,\tag{8.}\]
and let
\[\sum\limits_{\nu}(a_{\varkappa\nu}b_{\varrho+\nu}-a_{\varkappa,\varrho+\nu}b_{\nu}) = h_{\varkappa}.\]
If we now set
\[a_{\sigma+1,\beta}=a_{\beta},\quad a_{\varrho+\sigma+1,\beta}=b_{\beta}-\sum\limits_{\mu}{}_1^{\sigma}(h_{\mu}a_{\varrho+\mu,\beta}-h_{\varrho+\mu}a_{\mu\beta}),\]
then
\[\begin{aligned} &\sum\limits_{\nu}{}_1^{\varrho}(a_{\varkappa\nu}a_{\sigma+1,\varrho+\nu}-a_{\varkappa,\varrho+\nu}a_{\sigma+1,\nu})=0=i_{\varkappa,\sigma+1},\\ &\sum\limits_{\nu}(a_{\varkappa\nu}a_{\varrho+\sigma+1,\varrho+\nu}-a_{\varkappa,\varrho+\nu}a_{\varrho+\sigma+1,\nu}) = \sum\limits_{\nu}(a_{\varkappa\nu}b_{\varrho+\nu}-a_{\varkappa,\varrho+\nu}b_{\nu})\\ &\qquad -\sum\limits_{\mu}h_{\mu}(\sum\limits_{\nu}a_{\varkappa\nu}a_{\varrho+\mu,\varrho+\nu}-a_{\varkappa,\varrho+\nu}a_{\varrho+\mu,\nu})+\sum\limits_{\mu}h_{\varrho+\mu}(\sum\limits_{\nu}a_{\varkappa\nu}a_{\mu,\varrho+\nu}-a_{\varkappa,\varrho+\nu}a_{\mu\nu})\\ &\qquad =h_{\varkappa}-\sum\limits_{\mu}h_{\mu}i_{\varkappa,\varrho+\mu}+\sum\limits_{\mu}h_{\varrho+\mu}i_{\varkappa\mu}=0=i_{\varkappa,\varrho+\sigma+1},\\ &\sum\limits_{\nu}(a_{\sigma+1,\nu}a_{\varrho+\sigma+1,\varrho+\nu}-a_{\sigma+1,\varrho+\nu}a_{\varrho+\sigma+1,\nu})=1-\sum\limits_{\mu}h_{\mu}i_{\sigma+1,\varrho+\mu}+\sum\limits_{\mu}h_{\varrho+\mu}i_{\sigma+1,\mu}=1=i_{\sigma+1,\varrho+\sigma+1}. \end{aligned}\]

Thus 2 new rows of \(2\varrho\) numbers each have been added to the \(2\sigma\) given rows in such a way that equations \Go{en-q-F20-1-6}{(6.)} hold for
\[\varkappa, \lambda = 1, \ldots\sigma+1;\quad \varrho+1, \ldots\varrho+\sigma+1.\]
If \(\sigma+1<\varrho\), we can add a \((\sigma+2)\)\textsuperscript{nd} and a \((\varrho+\sigma+2)\)\textsuperscript{nd} row in the same way, and so on until we have \(2\varrho\) rows of \(2\varrho\) numbers each satisfying equations \Go{en-q-F20-1-6}{(6.)} for \(\varkappa,\penalty300  \lambda=1,\penalty300  2,\penalty300  \ldots 2\varrho\).

For example, if \(a_{\alpha}\), \(b_{\alpha}\) are \(4\varrho\) numbers satisfying the equation
\[\sum(a_{\nu}b_{\varrho+\nu}-a_{\varrho+\nu}b_{\nu}) = 1,\]
we can give a determinant of type \([1, \varrho]\) whose first row consists of the elements \(a_{\alpha}\) and whose \((\varrho+1)\)\textsuperscript{st} row consists of the elements \(b_{\alpha}\).

\NFolio{F20}{43}If we call the \(\nu\)\textsuperscript{th} and \((\varrho+\nu)\)\textsuperscript{th} rows of the system \(a_{\alpha\beta}\) a pair of rows, then in applying the method above it makes no difference in what order we determine the individual pairs or the two rows of a pair, but the two rows of a pair must be found one immediately after the other. The proof above shows that eliminating the last \(\varrho-\sigma\) pairs from equations \Go{en-q-F20-1-6}{(6.)} for \(\varkappa,\penalty300  \lambda=1,\penalty300  2,\penalty300  \ldots 2\varrho\) gives no conditions on the first \(\sigma\) pairs other than relations \Go{en-q-F20-1-6}{(6.)} for \(\varkappa,\penalty300  \lambda=1,\penalty300  \ldots\sigma;\;\varrho+1,\penalty300  \ldots\varrho+\sigma\). (Cf. the analogous discussion, this Journal vol. 82, p. 294 and 297.) But eliminating the last \(\varrho-\sigma-1\) pairs and one row of the \((\sigma+1)\)\textsuperscript{st} pair gives the further condition that the elements of the other row have no common divisor. If we wanted to determine the rows of the system \(a_{\alpha\beta}\) in a different order, and began, for example, by finding the first two rows, it would not be enough for the elements of each row to have no common divisor and to satisfy the equation
\[\sum(a_{1,\nu}a_{2,\varrho+\nu}-a_{1,\varrho+\nu}a_{2\nu}) = 0;\]
the determinants of order two formed from the elements of the two rows would also have to have no common divisor. Thus besides equations of the form \Go{en-q-F20-1-7}{(7.)} or \Go{en-q-F20-1-8}{(8.)} we would have to solve systems of linear congruences (vol. 86, p. 186 and 200).

\Head{\SecMark{F20-s2}{§ 2. Construction of Substitutions of Type [n, ρ]}§ 2.}
\Head{Construction of Substitutions of Type \([n, \varrho]\).}
We can give the variables \(x_1, \ldots x_{2\varrho}\); \(y_1, \ldots y_{2\varrho}\) of the bilinear form
\[A = \sum a_{\alpha\beta}x_{\alpha}y_{\beta},\]
whose coefficients have greatest common divisor \(f_1\), values \(x_{\alpha}=p_{1\alpha}\), \(y_{\beta}=q_{\beta 1}\) such that \(A=f_1\), and hence
\[\sum\frac{a_{\alpha\beta}}{f_1}p_{1\alpha}q_{\beta 1} = 1.\]
If we then set
\[\sum\limits_{\beta}\frac{a_{\alpha\beta}}{f_1}q_{\beta 1}=p_{\varrho+1,\alpha+\varrho} \text{ or } -p_{\varrho+1,\alpha-\varrho},\quad \sum\limits_{\alpha}\frac{a_{\alpha\beta}}{f_1}p_{1\alpha}=q_{\beta+\varrho,\varrho+1} \text{ or } -q_{\beta-\varrho,\varrho+1},\]
according as \(\alpha\) (\(\beta\)) is \(\leq\varrho\) or \(>\varrho\), then
\[\sum\limits_{\nu}{}_1^{\varrho}(p_{1\nu}p_{\varrho+1,\varrho+\nu}-p_{1,\varrho+\nu}p_{\varrho+1,\nu})=1,\quad \sum\limits_{\nu}{}_1^{\varrho}(q_{\nu 1}q_{\varrho+\nu,\varrho+1}-q_{\varrho+\nu,1}q_{\nu,\varrho+1})=1.\]
Thus we can construct two systems \(p_{\alpha\beta}\) and \(q_{\alpha\beta}\) of type \([1, \varrho]\). \NFolio{F20}{44}Then if
\[P=\sum p_{\alpha\beta}x_{\alpha}y_{\beta},\quad Q=\sum q_{\alpha\beta}x_{\alpha}y_{\beta}\]
and
\[\sum a_{\alpha\beta}\frac{\partial P}{\partial y_{\alpha}}\frac{\partial Q}{\partial x_{\beta}}=\sum b_{\gamma\delta}x_{\gamma}y_{\delta}=B,\]
we have
\[\begin{aligned} b_{\gamma 1}&=\sum\limits_{\alpha,\beta}a_{\alpha\beta}p_{\gamma\alpha}q_{\beta 1}=f_1\sum\limits_{\nu}(p_{\gamma\nu}p_{\varrho+1,\varrho+\nu}-p_{\gamma,\varrho+\nu}p_{\varrho+1,\nu})=i_{\gamma,\varrho+1}f_1,\\ b_{1\delta}&=\sum\limits_{\alpha,\beta}a_{\alpha\beta}p_{1\alpha}q_{\beta\delta}=f_1\sum\limits_{\nu}(q_{\varrho+\nu,\varrho+1}q_{\nu\delta}-q_{\nu,\varrho+1}q_{\varrho+\nu,\delta})=i_{\delta,\varrho+1}f_1. \end{aligned}\]
Thus \(b_{11}=f_1\), while all the other elements of the first row and column of the system \(b_{\alpha\beta}\) vanish. If the system \(A\) is of type \([n, \varrho]\), then \(B\) is of the same type. By the relations
\[\sum\limits_{\nu}b_{1\nu}b_{\alpha,\varrho+\nu}-b_{1,\varrho+\nu}b_{\alpha\nu}=ni_{1\alpha},\quad \sum\limits_{\nu}b_{\nu 1}b_{\varrho+\nu,\beta}-b_{\varrho+\nu,1}b_{\nu\beta}=ni_{1\beta},\]
all elements of the \((\varrho+1)\)\textsuperscript{st} row and column of the system \(b_{\alpha\beta}\) except \(b_{\varrho+1,\varrho+1}\) are then zero, and \(b_{\varrho+1,\varrho+1}=\frac{n}{f_1}\). Hence
\[B = f_1x_1y_1+\frac{n}{f_1}x_{\varrho+1}y_{\varrho+1}+f_1A_1,\]
where \(f_1A_1\) is a form of type \([n, \varrho-1]\). If the greatest common divisor of the coefficients of \(f_1A_1\) is \(f_1f_2\), we can transform \(f_1A_1\) in the same way into
\[f_1f_2x_2y_2+\frac{n}{f_1f_2}x_{\varrho+2}y_{\varrho+2}+f_1f_2A_2.\]
We can treat each of the two substitutions of type \([1, \varrho-1]\) used in doing this as a substitution of type \([1, \varrho]\) by writing it in the form
\[x_1=x'_1,\quad x_{\varrho+1}=x'_{\varrho+1},\quad x_2=0\ldotp x'_1+0\ldotp x'_{\varrho+1}+r_{22}x'_2+\cdots+r_{2,2\varrho}x'_{2\varrho},\quad \text{and so on}.\]
If we set\FA{q-F20-2-9}
\[f_1f_2\ldots f_{\nu}=e_{\nu},\quad \frac{n}{f_1f_2\ldots f_{\nu}}=e_{2\varrho-\nu+1},\tag{9.}\]
repeated application of this procedure transforms the form \(A\) into the \emph{normal form}
\[F = e_1x_1y_1+\cdots+e_{\varrho}x_{\varrho}y_{\varrho}+e_{2\varrho}x_{\varrho+1}y_{\varrho+1}+\cdots+e_{\varrho+1}x_{2\varrho}y_{2\varrho}\]
\Fn{It follows that every transformation of theta functions can be composed of transformations whose degree is a prime number (\emph{W}. p. 13 and 29).}. The last step consists in transforming a form \(e_{\varrho-1}A_{\varrho-1}\) of type \([n, 1]\) into \(e_{\varrho}x_{\varrho}y_{\varrho}+e_{\varrho+1}x_{2\varrho}y_{2\varrho}\), where \(e_{\varrho}=e_{\varrho-1}f_{\varrho}\) is the greatest common divisor of the coefficients of \(e_{\varrho-1}A_{\varrho-1}\). Since this \NFolio{F20}{45}divisor is unchanged by the transformation, \(e_{\varrho+1}\) is divisible by \(e_{\varrho}\). By equations \Go{en-q-F20-2-9}{(9.)}, each of the numbers \(e_1,\penalty300  e_2,\penalty300  \ldots e_{2\varrho}\) is therefore divisible by the preceding one, so \(e_{\alpha}\) is the \(\alpha\)\textsuperscript{th} elementary divisor of the determinant of \(A\), or the \(\alpha\)\textsuperscript{th} invariant of the form \(A\) (vol. 86, p. 159). Thus the greatest common divisor of the determinants of order \(\alpha\) of \(A\) is
\[d_{\alpha} = e_1e_2\ldots e_{\alpha},\]
and the relations\FA{q-F20-2-10}
\[e_{\alpha}e_{2\varrho-\alpha+1}=n,\quad \frac{d_{2\varrho-\alpha}}{d_{\alpha}}=n^{\varrho-\alpha} \tag{10.}\]
hold. If we call two forms with the same invariants \emph{equivalent}, then of two equivalent forms of type \([n, \varrho]\) each can be transformed into the same normal form \(F\), and hence each into the other, by substitutions of type \([1, \varrho]\). For example, if \(h_1,\penalty300  h_2,\penalty300  \ldots h_{2\varrho}\) form any system of composite elementary divisors of \(A\) (vol. 86, p. 162) satisfying the relations \(h_{\alpha}h_{2\varrho-\alpha+1}=n\), then \(A\) can be transformed by substitutions of type \([1, \varrho]\) into \(H=\sum h_{\alpha}x_{\alpha}y_{\alpha}\) (\emph{W}. p. 138 and 140).

If \(K\) is any alternating form in \(2\varrho\) pairs of variables with determinant 1, then \(J\) and \(K\) can be transformed into one another by cogredient unimodular substitutions (vol. 86, p. 167), or we can find a form \(G\) with determinant \(\pm 1\) satisfying the equation
\[G'KG=J,\quad G'^{-1}JG^{-1}=K.\]
Now if \(C\) satisfies the equation
\[C'KC = nK,\]
then\FA{q-F20-2-11}
\[G^{-1}CG = A\tag{11.}\]
satisfies the condition
\[A'JA = nJ,\]
and is therefore of type \([n, \varrho]\). Since by equation \Go{en-q-F20-2-11}{(11.)} \(C\) is transformed into \(A\) by two unimodular substitutions, \(A\) and \(C\) have the same invariants (vol. 86, p. 149). If \(D\) is a form equivalent to \(C\) that also satisfies the equation
\[D'KD = nK,\]
then
\[G^{-1}DG = B\]
\NFolio{F20}{46}satisfies the condition
\[B'JB = nJ.\]
Hence \(A\) and \(B\) are two equivalent forms of type \([n, \varrho]\), so we can find two substitutions \(P\), \(Q\) satisfying the relations
\[PAQ=B,\quad P'JP=J,\quad Q'JQ=J.\]
Therefore the two unimodular substitutions
\[GPG^{-1}=R,\quad GQG^{-1}=S\]
satisfy the equations
\[RCS=D,\quad R'KR=K,\quad S'KS=K.\]
We thus get the theorem:

\emph{From a substitution that transforms an alternating bilinear form with determinant 1 into \(n\) times itself, we get all equivalent substitutions by composing it with any two substitutions that transform the form into itself.}

Formula \Go{en-q-F20-2-10}{(10.)} can easily be proved directly. If \(G\) and \(H\) are any two (integral) unimodular forms in \(\nu\) pairs of variables \(x_1\), \(y_1\), \(\ldots\) \(x_{\nu}\), \(y_{\nu}\), and \(P\) and \(Q\) are two substitutions that transform \(G\) into \(nH\), so that they satisfy the equation
\[QGP = nH,\]
then
\[nP^{-1} = H^{-1}QG.\]
Thus the elements of the system \(nP^{-1}\) are integers, and since \(H^{-1}\) and \(G\) are unimodular, this system is equivalent to the system \(Q\). But if \(e_{\alpha}\) is the \(\alpha\)\textsuperscript{th} invariant of \(P\), then \(\frac{n}{e_{\nu-\alpha+1}}\) is that of \(nP^{-1}\) (vol. 86, p. 161), and hence also that of \(Q\). If \(Q=P'\), then \(e_{\alpha}e_{\nu-\alpha+1}=n\). It follows:

\emph{If two substitutions transform a unimodular bilinear form in \(\nu\) pairs of variables into \(n\) times another unimodular form, then the product of the \(\alpha\)\textsuperscript{th} invariant of the one and the \((\nu-\alpha+1)\)\textsuperscript{th} invariant of the other is \(n\).}

Zurich, May 1879.

\UnitStart{F21}{1}{1880d. The Addition Theorem for Theta Functions}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 89 (1880), pp.~185–220}
\NFolio{F21}{185}\ChapTitle{On the Addition Theorem for Theta Functions of Several Variables}
\Center{(By Mr. \emph{G. Frobenius} in Zurich.)}
\ShortRule
In his paper Ueber die Transformationstheorie der Thetafunctionen \textup{[On the Transformation Theory of Theta Functions]} (Annali di Mat. Ser. II\textsuperscript{a}, tomo IX), Mr. \emph{Weber} shows that the transformed theta functions of \(\varrho\) variables can be represented as polynomials of the \(k\)\textsuperscript{th} degree in the \(2^{2\varrho}\) original theta functions, where \(k\) denotes the degree of the transformation. In the special case \(\varrho=2\), however, Mr. \emph{Hermite} (Compt. Rend. tom. 40, p. 485) succeeded in giving this theorem a much more precise form. If \(\vartheta_0\), \(\vartheta_1\), \(\vartheta_2\), \(\vartheta_3\) are four theta functions linked by \emph{Göpel}'s biquadratic relation, and \(\Theta_0\), \(\Theta_1\), \(\Theta_2\), \(\Theta_3\) are the transformed functions with the same characteristics, he proves that the four functions \(\Theta_{\alpha}\) can be represented as polynomials of the \(k\)\textsuperscript{th} degree in the four functions \(\vartheta_{\alpha}\). Since this theorem, like the analogous theorem on multiplication, is one of the most important results of \emph{Hermite}'s theory, I took up the question of whether a similar theorem holds for theta functions of more than two variables. \emph{Hermite}'s proof rests first on the agreement of two integers \(\left(\frac{k^2+1}{2}\right)\) found in quite different ways, and second on the existence of \emph{Göpel}'s relation. Generalizing this method of proof seemed to me to present great difficulties, so I tried to reach my goal by another route, and succeeded with the help of an \emph{addition theorem} analogous to \emph{Hermite}'s theorem above (\Go{en-F21-s3}{§ 3}). In \Go{en-F21-s2}{§ 2} I define a \emph{Göpel} system as a system of \(2^{\varrho}=r\) characteristics and the corresponding functions \(\vartheta_{\alpha}(u)\) (\(\alpha=0,\penalty300  1,\penalty300  \ldots r-1\)). In \Go{en-F21-s3}{§ 3} I then show that each of the \(r\) products \(\vartheta_{\varkappa}(u+v)\vartheta_{\lambda}(u+w)\) can be expressed rationally in terms of the quantities \(\vartheta_{\alpha}(u+v+w)\), \(\vartheta_{\alpha}(v+w)\), \(\vartheta_{\alpha}(u)\), \(\vartheta_{\alpha}(v)\), \(\vartheta_{\alpha}(w)\), \(\vartheta_{\alpha}(0)\) (formula (7.)). If we now use the addition theorem \NFolio{F21}{186}developed here in Mr. \emph{Weber}'s derivation (p. 155) in place of the one he used, it follows that each of the \(r\) transformed functions \(\Theta_{\varkappa}\) can be represented as a polynomial of the \(k\)\textsuperscript{th} degree in the \(r\) functions \(\vartheta_{\alpha}\). The analogous theorem on multiplication also follows from our addition theorem (\Go{en-F21-s3}{§ 3}, \Go{en-q-F21-3-10}{(10.)}), without having to compose two supplementary transformations to get the multiplication.

In the second part of this paper (\Go{en-F21-s5}{§§ 5}, 6) I take up the formula that Mr. \emph{Stahl} (this Journal, vol. 88, p. 117) developed in connection with the work of Mr. \emph{Weber} (Theorie der \emph{Abel}schen Functionen vom Geschlecht 3 \textup{[Theory of Abelian Functions of Genus 3]}) and Mr. \emph{Noether} (Math. Ann. vol. 14, p. 248) and called the addition theorem for theta functions. To arrive at this formula, he first set up a system of \(2^{\varrho}+1\) theta functions of the second order, between which, by \emph{Hermite}'s principles, there must be a linear equation with constant coefficients. He then found the linear equations that serve to determine these coefficients. But he did not go into how to solve these equations, and his investigation is not even quite complete: he did not show that those equations can be solved in every case, that is, that their determinant is nonzero. A closer examination of this determinant of order \(r=2^{\varrho-3}\) showed me that it decomposes into \(r\) factors, which are homogeneous linear functions of \(r\) theta functions whose coefficients do not vanish when the moduli are allowed to vary without restriction. Since there is no linear relation with constant coefficients among the theta functions, it follows that those equations can always be solved; and from the form of their determinant I concluded that it must be possible to solve them in a simple way without using the theory of determinants.\Fn{While this paper was in press, Mr. \emph{Noether}'s paper \emph{Zur Theorie der Thetafunctionen von beliebig vielen Argumenten} \textup{[On the Theory of Theta Functions of Arbitrarily Many Arguments]} (Math. Ann. vol. 16, p. 270) appeared, in which the same investigation is carried out using the theory of determinants.}

Mr. \emph{Stahl} based his investigations on a certain system of \(2\varrho+1\) characteristics whose properties he studied more closely in a later paper (this Journal, vol. 88, p. 273), and which \emph{Riemann} (\emph{Prym}, Zur Theorie der Functionen in einer zweiblättrigen Fläche \NFolio{F21}{187}\textup{[On the Theory of Functions on a Two-Sheeted Surface]}, Denkschriften der schweiz. naturforschenden Ges., vol. 22) and Mr. \emph{Weierstrass} (\emph{Königsberger}, this Journal, vol. 64, p. 20) had come upon in their investigations of hyperelliptic functions. The half-periods corresponding to these characteristics are in fact the values of the hyperelliptic integrals from one branch point to the other \(2\varrho+1\). But this system of \(2\varrho+1\) characteristics is, as the study of the special cases \(\varrho=1,\penalty300  2,\penalty300  3,\penalty300  4\) has shown, a special case of a system of \(2\varrho+2\) characteristics, one of which is zero. Since taking that system of \(2\varrho+1\) characteristics as a starting point detracts from the symmetry of the presentation, I have also taken up the study of such systems of characteristics afresh (\Go{en-F21-s5}{§ 5}). The property by which Mr. \emph{Stahl} defines the system of \(2\varrho+1\) characteristics, namely that any two of them satisfy the relation \(|A, B|\equiv 1\) (cf. the definitions in \Go{en-F21-s1}{§ 1}), is not an essential property. I consider essential those properties of systems of characteristics on which the relations among the theta functions depend. But these relations still hold if we apply a transformation of the first order to the theta functions, and if we increase their arguments by half-periods, that is, increase all their characteristics by a fixed characteristic. The following conditions are necessary and sufficient for a system of characteristics \(A,\penalty300  A_1,\penalty300  A_2,\penalty300  \ldots\) to be carried by a transformation of the first order into another system of characteristics \(B,\penalty300  B_1,\penalty300  B_2,\penalty300  \ldots\): 1) \((A_{\alpha})=(B_{\alpha})\) (\(\alpha=0,\penalty300  1,\penalty300  2,\penalty300  \ldots\)), 2) \((AA_{\alpha}A_{\beta})=(BB_{\alpha}B_{\beta})\) (\(\alpha,\penalty300  \beta=1,\penalty300  2,\penalty300  3,\penalty300  \ldots\)). 3) If the sum of an even number of the characteristics \(A_{\alpha}\) is zero, the sum of the corresponding characteristics \(B_{\alpha}\) must also vanish, and conversely. — But for it to be possible to choose a characteristic \(C\) such that \(A,\penalty300  A_1,\penalty300  A_2,\penalty300  \ldots\) are carried by a transformation of the first order into \(CB,\penalty300  CB_1,\penalty300  CB_2,\penalty300  \ldots\), the only further conditions necessary and sufficient, besides conditions 3), are certain combinations of conditions 1) and 2), namely \((A,\penalty300  A_{\alpha},\penalty300  A_{\beta})=(B,\penalty300  B_{\alpha},\penalty300  B_{\beta})\). With these theorems and the preceding considerations we can conclude that the relations among several functions \(\vartheta[A_{\alpha}](u)\) depend solely on which values (\(\pm 1\)) the expressions \((A,\penalty300  A_{\alpha},\penalty300  A_{\beta})\) take, and on whether or not the sum of an even number of the characteristics \(A_{\alpha}\) vanishes. Only these properties of a system of characteristics are \NFolio{F21}{188}therefore essential. I intend to return shortly to the proofs of the theorems stated here. But I thought I should state them here already to make the investigations that follow easier to understand.

\Head{\SecMark{F21-s1}{§ 1. Definitions}§ 1.}
\Head{Definitions.}
A \emph{characteristic} is a system of \(2\varrho\) integers\FA{q-F21-1-1}
\[A =
, \tag{1.}\]
arranged in two rows and \(\varrho\) columns. A characteristic \(A\) is called \emph{even} or \emph{odd} according as the expression
\[|A| = \mu_1\nu_1+\mu_2\nu_2+\cdots+\mu_{\varrho}\nu_{\varrho}\]
is even or odd. Two characteristics are called \emph{equal} if their corresponding numbers are equal, and \emph{congruent} if those numbers are congruent mod. 2. Throughout what follows, the modulus 2 is understood in all congruences for which no modulus is specified. If\FA{q-F21-1-2}
\[B = %
 \tag{2.}\]
is a second characteristic, then the characteristic
\[%
\]
is called the \emph{sum} of \(A\) and \(B\) and is denoted by \(AB=BA\) or by \(A+B\)\Fn{All the characteristics distinct mod. 2 form a primary \emph{group} of commuting elements, of order \(2^{2\varrho}\) and rank \(2\varrho\), all of whose elements satisfy the equation \(XX=O\). (Cf. this Journal, vol. 86, p. 217.)}. If we set
\[%
+\cdots.\]
If we further set
\[%
=|A, B|=-|B, A|\equiv|B, A|,\]
then \(|A, A|=0\) and we have
\[|A, B|\equiv|A|+|B|+|AB|, \tag{3.}\]
\[|AB\ldots, A'B'\ldots| = |A, A'|+|A, B'|+\cdots+|B, A'|+|B, B'|+\cdots, \tag{4.}\]
and
\[|ABC\ldots| \equiv |A|+|B|+|C|+\cdots+|A, B|+|A, C|+|B, C|+\cdots. \tag{5.}\]

\NFolio{F21}{189}If \(A\) or \(B\) is congruent to
\[O = %
,\]
then \(|A, B|\equiv 0\).

Finally, if we set
\[\left\{\begin{aligned} &|A, B, C|=|B, C|+|C, A|+|A, B|\equiv|AB, AC|\\ &\equiv|A|+|B|+|C|+|ABC|\equiv|BC|+|CA|+|AB|, \end{aligned}\right. \tag{6.}\]
then\FA{q-F21-1-7}
\[|A, B, C| \equiv |KA, KB, KC|, \tag{7.}\]
and\FA{q-F21-1-8}
\[|B, C, D|+|C, D, A|+|D, A, B|+|A, B, C| \equiv 0. \tag{8.}\]
We also have
\[|AA_1\ldots A_{2\lambda}| \equiv \sum|A_{\gamma}|+\sum|A_{\alpha}, A_{\beta}| \equiv \sum|A_{\gamma}|+\sum(|A, A_{\alpha}|+|A, A_{\beta}|+|A_{\alpha}, A_{\beta}|),\]
and hence\FA{q-F21-1-9}
\[|AA_1\ldots A_{2\lambda}| \equiv \sum|A_{\gamma}|+\sum|A, A_{\alpha}, A_{\beta}|, \tag{9.}\]
where \(\alpha\), \(\beta\) run through all pairs of the numbers from 1 to \(2\lambda\).

Several characteristics are called \emph{independent} if none of the sums of any number of them is congruent to \(O\), and \emph{essentially independent} if none of the sums of an \emph{even} number of them is so congruent. If \(A,\penalty300  B,\penalty300  C,\penalty300  \ldots\) are essentially independent, then so are \(KA,\penalty300  KB,\penalty300  KC,\penalty300  \ldots\). If we form the sums of any number of several characteristics \(A,\penalty300  B,\penalty300  C,\penalty300  \ldots\), namely \(O,\penalty300  A,\penalty300  B,\penalty300  \ldots AB,\penalty300  AC,\penalty300  \ldots ABC\ldots\), these are called the \emph{combinations} of the given characteristics; but if we form only the sums of an \emph{odd} number, these are called their \emph{essential combinations}. An essential combination of essential combinations is itself an essential combination of the given characteristics. The combinations of \(\lambda\) independent characteristics are \(2^{\lambda}\) distinct characteristics, and the essential combinations of \(\lambda\) essentially independent characteristics are \(2^{\lambda-1}\) distinct characteristics. Among all the \(2^{2\varrho}\) characteristics there are therefore \(2\varrho\) independent and \(2\varrho+1\) essentially independent ones. There are at least \(\varkappa\) relations among \(2\varrho+\varkappa\) characteristics. Among several essentially independent characteristics there can be at most one relation. For if two sums of an odd number were congruent to \(O\), then a sum of an even number would also be congruent to \(O\).

If the values of the expressions \(|A_{\alpha}|\) and \(|AA_{\alpha}A_{\beta}|\) are given for a system of characteristics \(A,\penalty300  A_1,\penalty300  A_2,\penalty300  \ldots\), then \NFolio{F21}{190}they also determine the value of \(|P|\) for every essential combination \(P\) and the value of \(|P,\penalty300  Q,\penalty300  R|\) for any three essential combinations \(P,\penalty300  Q,\penalty300  R\). For first we have
\[|A, A_{\alpha}, A_{\beta}| \equiv |A|+|A_{\alpha}|+|A_{\beta}|+|AA_{\alpha}A_{\beta}|.\]
From this, formula \Go{en-q-F21-1-9}{(9.)} gives \(|P|\), and likewise \(|Q|\), \(|R|\), and \(|PQR|\), since \(PQR\) is also an essential combination of \(A,\penalty300  A_1,\penalty300  A_2,\penalty300  \ldots\). Then \(|P,\penalty300  Q,\penalty300  R|\equiv|P|+|Q|+|R|+|PQR|\).

In what follows I will treat questions about the number of characteristics that satisfy given conditions by the same general method throughout. To illustrate it, I will derive a few familiar theorems here.

I. \emph{If}
\[u_{\alpha} = a_{\alpha 1}x_1+a_{\alpha 2}x_2+\cdots+a_{\alpha\varrho}x_{\varrho} \qquad (\alpha=1, 2, \ldots\sigma)\]
\emph{are \(\sigma \pmod{2}\)-independent linear forms in the \(\varrho\) variables \(x_1,\penalty300  x_2,\penalty300  \ldots x_{\varrho}\), and if \(c_1,\penalty300  c_2,\penalty300  \ldots c_{\sigma}\) are arbitrary numbers, then the \(\sigma\) congruences \(u_{\alpha}\equiv c_{\alpha}\) have \(2^{\varrho-\sigma}\) distinct solutions.}

If \(\varphi\) is the number of their solutions, then
\[2^{\sigma}\varphi = \sum(1+(-1)^{u_1+c_1})(1+(-1)^{u_2+c_2})\ldots(1+(-1)^{u_{\sigma}+c_{\sigma}}),\]
provided each of the summation indices \(x_1,\penalty300  x_2,\penalty300  \ldots x_{\varrho}\) takes the values 0 and 1. For if a system of values does not satisfy all the congruences \(u_{\alpha}\equiv c_{\alpha}\), the corresponding term of the sum is 0; if it does satisfy them all, that term is \(2^{\sigma}\). If we multiply out the right-hand side, the first term is \(\sum 1=2^{\varrho}\), while any other term is
\[\sum(-1)^{u_1+c_1+\cdots+u_{\lambda}+c_{\lambda}} = (-1)^{c_1+\cdots+c_{\lambda}}\sum(-1)^{a_1x_1+\cdots+a_{\varrho}x_{\varrho}},\]
if we set \(u_1+\cdots+u_{\lambda}=a_1x_1+\cdots+a_{\varrho}x_{\varrho}\). Since \(u_1,\penalty300  u_2,\penalty300  \ldots u_{\sigma} \pmod{2}\) are independent, \(a_1, \ldots a_{\varrho}\) are not all even. But the latter sum is equal to \((\sum(-1)^{a_1x_1})\ldots(\sum(-1)^{a_{\varrho}x_{\varrho}})\), and if \(a_1\) is odd, then \(\sum(-1)^{a_1x_1}=0\). Hence \(2^{\sigma}\varphi=2^{\varrho}\).

In what follows I use the notation
\[\binom{B}{A}=(-1)^{\begin{vmatrix} B\\ A \end{vmatrix}},\quad (A)=(-1)^{|A|},\quad (A, B)=(-1)^{|A, B|},\quad (A, B, C)=(-1)^{|A, B, C|}.\]
I call the number \(\varepsilon=(A)\), which is \(+1\) or \(-1\) according as \(A\) is even or odd, the \emph{character} of \(A\).

\NFolio{F21}{191}II. \emph{If \(R\) runs through all characteristics, then}
\[\sum(R)=2^{\varrho},\quad \sum(KR)=2^{\varrho}, \tag{10.}\]
\emph{and if \(A\) differs from \(O\),}\FA{q-F21-1-11}
\[\sum(A, R)=0,\quad \sum(O, R)=2^{2\varrho}. \tag{11.}\]

Indeed, if each of the letters \(\mu_1, \ldots\mu_{\varrho}\), \(\nu_1, \ldots\nu_{\varrho}\) takes the values 0 and 1, then
\[\sum(R)=\sum(-1)^{\mu_1\nu_1+\cdots+\mu_{\varrho}\nu_{\varrho}}=(\sum(-1)^{\mu_1\nu_1})\ldots(\sum(-1)^{\mu_{\varrho}\nu_{\varrho}})=2^{\varrho}.\]
If \(K\) is a given characteristic, then as \(R\) runs through all characteristics, so does \(KR\), only in a different order, and consequently \(\sum(KR)=\sum(R)=2^{\varrho}\). Next, \((O, R)=1\), and hence \(\sum(O, R)=2^{2\varrho}\). Finally, by I. there are \(2^{2\varrho-1}\) characteristics for which \((A, R)=1\), and just as many for which \((A, R)=-1\), and hence \(\sum(A, R)=0\).

If \(\varphi(\varepsilon)\) is the number of characteristics of character \(\varepsilon\), then \(\varphi(1)+\varphi(-1)=2^{2\varrho}\) and \(\varphi(1)-\varphi(-1)=\sum(R)=2^{\varrho}\), so
\[\varphi(\varepsilon) = 2^{\varrho-1}(2^{\varrho}+\varepsilon). \tag{12.}\]

If \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \ldots\varepsilon_{\nu}\) are given characters (that is, equal to \(\pm 1\)), and if \(\varphi\) is the number of solutions of the congruences
\[(X_1)=\varepsilon_1,\quad (X_2)=\varepsilon_2,\quad \ldots\quad (X_{\nu})=\varepsilon_{\nu},\quad X_1X_2\ldots X_{\nu}\equiv A,\]
then by \Go{en-q-F21-1-11}{(11.)}
\[2^{2\varrho+\nu}\varphi = \sum(R, AR_1R_2\ldots R_{\nu})(1+\varepsilon_1(R_1))(1+\varepsilon_2(R_2))\ldots(1+\varepsilon_{\nu}(R_{\nu})),\]
where \(R,\penalty300  R_1,\penalty300  \ldots R_{\nu}\) run through all characteristics independently of one another. Equivalently,
\[2^{2\varrho+\nu}\varphi = \sum\limits_{R}(R, A)[\sum\limits_{R_1}(R, R_1)(1+\varepsilon_1(R_1))]\ldots[\sum(R, R_{\nu})(1+\varepsilon_{\nu}(R_{\nu}))].\]

If \(R=O\), then
\[\sum(O, R_1)(1+\varepsilon_1(R_1))=2^{2\varrho}+\varepsilon_12^{\varrho}=2^{\varrho}(2^{\varrho}+\varepsilon_1).\]
The corresponding part of the sum is therefore \(2^{\varrho\nu}(2^{\varrho}+\varepsilon_1)\ldots(2^{\varrho}+\varepsilon_{\nu})\). If \(R\) differs from \(O\), then
\[\sum\limits_{R_1}(R, R_1)(1+\varepsilon_1(R_1))=\varepsilon_1(R)\sum(RR_1)=\varepsilon_1(R)2^{\varrho}.\]
The corresponding part of the sum is therefore \(2^{\varrho\nu}\varepsilon_1\varepsilon_2\ldots\varepsilon_{\nu}\) multiplied by \(\sum(R)^{\nu}(R, A)\), where \(R\) runs through all characteristics except \(O\), or multiplied by
\[\sum(R)^{\nu}(R, A)-1 = \psi-1,\]
where \(R\) runs through all characteristics. If \(\nu\) is odd, then
\[\psi=\sum(R)(R, A)=(A)\sum(AR)=(A)2^{\varrho}.\]
\NFolio{F21}{192}If \(\nu\) is even, then \(\psi=\sum(R, A)\). Thus
\[\varphi = 2^{\varrho\nu-2\varrho-\nu}[(2^{\varrho}+\varepsilon_1)(2^{\varrho}+\varepsilon_2)\ldots(2^{\varrho}+\varepsilon_{\nu})+\varepsilon_1\varepsilon_2\ldots\varepsilon_{\nu}(\psi-1)], \tag{13.}\]
where \(\psi=(A)2^{\varrho}\) if \(\nu\) is odd, \(\psi=0\) if \(\nu\) is even and \(A\) differs from \(O\), and \(\psi=2^{2\varrho}\) if \(\nu\) is even and \(A=O\). This formula also counts all decompositions of \(A\) into \(\nu\) characteristics in which several of the characteristics \(X_1,\penalty300  X_2,\penalty300  \ldots X_{\nu}\) are congruent to one another, and it counts as distinct those in which the summands differ only in order. For example, the number of decompositions of a characteristic distinct from \(O\) into two of characters \(\varepsilon\) and \(\varepsilon'\) is \(2^{\varrho-2}(2^{\varrho}+\varepsilon+\varepsilon')\), so the number of decompositions into one even and one odd characteristic is \(2^{2\varrho-2}\), and the number of decompositions into two of character \(\varepsilon\) is \(2^{\varrho-2}(2^{\varrho-1}+\varepsilon)(=\frac{1}{2}\varphi)\). Much as above, we find that the number of decompositions of a given characteristic of character \(\varepsilon\) into three distinct characteristics of characters \(\alpha\), \(\beta\), \(\gamma\) is
\[\frac{(2^{\varrho}-\varepsilon)(2^{\varrho}+\varepsilon+\alpha+\beta+\gamma)(2^{\varrho}+\varepsilon+\alpha\beta\gamma)(2^{\varrho}-\varepsilon-\alpha\beta\gamma)}{\pm 16(\alpha+\beta+\gamma)},\]
or, if we set \(\alpha\beta\gamma+\alpha+\beta+\gamma=4\delta\), where \(\delta\) is an integer,
\[\frac{(2^{\varrho}-\varepsilon)(2^{\varrho}-\varepsilon-\alpha\beta\gamma)(2^{\varrho-1}+\delta)(2^{\varrho-1}+\delta+\varepsilon)}{\pm 4(\alpha+\beta+\gamma)}.\]

To each characteristic \Go{en-q-F21-1-1}{(1.)} there corresponds a system of simultaneous half-periods
\[\frac{1}{2}\mu_1+\frac{1}{2}\sum\tau_{1\beta}\nu_{\beta},\quad \ldots\quad \frac{1}{2}\mu_{\varrho}+\frac{1}{2}\sum\tau_{\varrho\beta}\nu_{\beta},\]
which in what follows is likewise denoted by \(A\), and a theta function of the \(\varrho\) variables \(v_1,\penalty300  v_2,\penalty300  \ldots v_{\varrho}\),
\[\vartheta[A](v) = \sum e^{2i\pi\sum(v_{\alpha}+\frac{1}{2}\mu_{\alpha})(n_{\alpha}+\frac{1}{2}\nu_{\alpha})+i\pi\sum\tau_{\alpha\beta}(n_{\alpha}+\frac{1}{2}\nu_{\alpha})(n_{\beta}+\frac{1}{2}\nu_{\beta})}.\]
If \Go{en-q-F21-1-2}{(2.)} is a second characteristic, then
\[\begin{aligned} &\vartheta[ABB](v) = \binom{A}{B}\vartheta[A](v),\\ &\vartheta[A](v+B) = e^{-\frac{i\pi}{2}\sum\nu'_{\alpha}(\mu_{\alpha}+\mu'_{\alpha})-i\pi\sum\nu'_{\alpha}v_{\alpha}-\frac{i\pi}{4}\sum\tau_{\alpha\beta}\nu'_{\alpha}\nu'_{\beta}}\vartheta[AB](v),\\ &\vartheta[A](v+2B) = (A, B)e^{-2i\pi\sum\nu'_{\alpha}v_{\alpha}-i\pi\sum\tau_{\alpha\beta}\nu'_{\alpha}\nu'_{\beta}}\vartheta[A](v),\\ &\vartheta[A](v+C):\vartheta[B](v+C) = e^{-\frac{i\pi}{2}\begin{vmatrix} C\\ A \end{vmatrix}}\vartheta[AC](v):e^{-\frac{i\pi}{2}\begin{vmatrix} C\\ B \end{vmatrix}}\vartheta[BC](v),\\ &\vartheta[A](v+2C):\vartheta[B](v+2C) = (A, C)\vartheta[A](v):(B, C)\vartheta[B](v). \end{aligned}\]
\NFolio{F21}{193}For a product of the form \(\vartheta[A](u)\vartheta[A](v)\vartheta[A](w)\) I will write simply \(\vartheta[A](u)(v)(w)\). In this notation, the formula used most often in what follows will be
\[\vartheta[A](u+C)(v+C):\vartheta[B](u+C)(v+C)=\binom{C}{A}\vartheta[AC](u)(v):\binom{C}{B}\vartheta[BC](u)(v).\]
If \(\vartheta(v)\) is any one of the \(2^{2\varrho}\) functions \(\vartheta[A](v)\) and \(h_1,\penalty300  h_2,\penalty300  \ldots h_{\varrho}\) are arbitrary quantities, I denote \(\sum\frac{\partial\vartheta}{\partial v_{\mu}}h_{\mu}\) by \(\vartheta'(v)\) and \(\sum\frac{\partial^2\vartheta}{\partial v_{\mu}\partial v_{\nu}}h_{\mu}h_{\nu}\) by \(\vartheta''(v)\).

\Head{\SecMark{F21-s2}{§ 2. Göpel Systems of Characteristics}§ 2.}
\Head{\emph{Göpel} Systems of Characteristics.}
We set ourselves the problem of determining, in the most general way, a system of characteristics \(A,\penalty300  A_1,\penalty300  A_2,\penalty300  \ldots\) in which any three satisfy the relation\FA{q-F21-2-1}
\[|A_{\alpha}, A_{\beta}, A_{\gamma}| \equiv 0.\tag{1.}\]
These conditions are not independent of one another. By formula \Go{en-q-F21-1-8}{(8.)}, \Go{en-F21-s1}{§ 1}, they are all satisfied if any two of the given characteristics satisfy the condition \(|A,\penalty300  A_{\alpha},\penalty300  A_{\beta}|\equiv 0\), or, if we set
\[AA_{\alpha} \equiv P_{\alpha}, \tag{2.}\]
so that in particular \(P\equiv O\), if any two of the characteristics \(P_1,\penalty300  P_2,\penalty300  P_3,\penalty300  \ldots\) satisfy the condition\FA{q-F21-2-3}
\[|P_{\alpha}, P_{\beta}| \equiv 0. \tag{3.}\]
But the congruence \(|P_1, P_2P_3|\equiv 0\) follows from the congruences \(|P_1, P_2|\equiv 0\) and \(|P_1, P_3|\equiv 0\). So if among the characteristics \(P_{\alpha}\) there are, say, \(P_1,\penalty300  P_2,\penalty300  \ldots P_{\mu}\) that are independent, and all the others are combinations of them, it is enough that relation \Go{en-q-F21-2-3}{(3.)} hold for all pairs \(\alpha\), \(\beta\) of the numbers from 1 to \(\mu\).

If \(P_1,\penalty300  P_2,\penalty300  \ldots P_{\lambda}\) are any \(\lambda\) independent characteristics that stand pairwise in relation \Go{en-q-F21-2-3}{(3.)}, then the \(\lambda\) independent linear congruences \(|P_1,\penalty300  X|\equiv 0,\penalty300  \ldots |P_{\lambda},\penalty300  X|\equiv 0\) in \(2\varrho\) unknowns have \(2^{2\varrho-\lambda}\) solutions. Among them are the \(2^{\lambda}\) combinations of the given \(\lambda\) characteristics. So those congruences have \(2^{2\varrho-\lambda}-2^{\lambda}=2^{\lambda}(2^{2(\varrho-\lambda)}-1)\) solutions independent of \(P_1,\penalty300  P_2,\penalty300  \ldots P_{\lambda}\). This number is positive if \(\lambda<\varrho\), but 0 if \(\lambda=\varrho\). The \NFolio{F21}{194}number denoted above by \(\mu\) may therefore be \(=\varrho\), but not \(>\varrho\). If \(\mu=\varrho\), the system consisting of the \(\varrho+1\) essentially independent characteristics \(A,\penalty300  A_1,\penalty300  \ldots A_{\varrho}\) and their essential combinations is called a \emph{Göpel system}, and \(A,\penalty300  A_1,\penalty300  \ldots A_{\varrho}\) is called a \emph{basis} of this system. To find such a basis, choose \(A\) arbitrarily, which can be done in \(2^{2\varrho}\) ways; then choose \(A_1\) distinct from \(A\) (or \(P_1\) distinct from \(O\)), which can be done in \(2^{2\varrho}-1\) ways; then choose for \(A_2\) a solution of the congruence \(|A,\penalty300  A_1,\penalty300  A_2|\equiv 0\) distinct from \(A\) and \(A_1\), which can be done in \(2^{2\varrho-1}-2\) ways; and so on. In general, once \(A,\penalty300  A_1,\penalty300  \ldots A_{\lambda}\) have been determined, we can choose \(A_{\lambda+1}\) in \(2^{\lambda}(2^{2(\varrho-\lambda)}-1)\) ways, so \(A_{\varrho}\) can be chosen in \(2^{\varrho+1}-2^{\varrho-1}\) ways. If \(A_{\varrho+1},\penalty300  A_{\varrho+2},\penalty300  \ldots A_{r-1}\), where we set
\[r = 2^{\varrho},\tag{4.}\]
are then the essential combinations of those characteristics, \(A,\penalty300  A_1,\penalty300  \ldots A_{r-1}\) form a \emph{Göpel} system. We can also get the same system by adding the characteristic \(A\) to every combination of \(P_1,\penalty300  P_2,\penalty300  \ldots P_{\varrho}\).

Conversely, if a \emph{Göpel} system of \(r\) characteristics \(A,\penalty300  A_1,\penalty300  \ldots A_{r-1}\) is given, there are, as shown above, no more than \(\varrho+1\) essentially independent characteristics among them, but no fewer either, since the number of essential combinations of \(\mu+1\) such characteristics is \(2^{\mu}\). To find a basis \(A,\penalty300  A_1,\penalty300  \ldots A_{\varrho}\) of the given system in the most general way, take any three characteristics of the system for \(A,\penalty300  A_1,\penalty300  A_2\), so that \(A\) can be chosen in \(r\) ways, then \(A_1\) in \(r-1\) ways, then \(A_2\) in \(r-2\) ways. Next, since the characteristic \(A_3\) must be distinct from \(A,\penalty300  A_1,\penalty300  A_2\) and \(AA_1A_2\), it can be chosen in \(r-4\) ways; and so on. In general, \(A_{\lambda+1}\) must not be an essential combination of the \(\lambda+1\) essentially independent characteristics \(A,\penalty300  A_1,\penalty300  \ldots A_{\lambda}\), so it can be chosen in \(r-2^{\lambda}=2^{\lambda}(2^{\varrho-\lambda}-1)\) ways. It follows that the number of \emph{Göpel} systems is
\[\frac{2^{2\varrho}(2^{2\varrho}-1)(2^{2\varrho-2}-1)(2^{2\varrho-4}-1)\ldots(2^2-1)2^{\frac{\varrho(\varrho-1)}{2}}}{2^{\varrho}(2^{\varrho}-1)(2^{\varrho-1}-1)(2^{\varrho-2}-1)\ldots(2-1)2^{\frac{\varrho(\varrho-1)}{2}}},\]
or\FA{q-F21-2-5}
\[2^{\varrho}(2^{\varrho}+1)(2^{\varrho-1}+1)\ldots(2^2+1)(2+1).\tag{5.}\]

\NFolio{F21}{195}We turn now to the question of which characters the characteristics of a \emph{Göpel} system can have. Let \(A,\penalty300  A_1,\penalty300  \ldots A_{\lambda}\) be \(\lambda+1\) essentially independent characteristics of such a system. Let \(AA_{\alpha}=P_{\alpha}\), let \(\varepsilon=\pm 1\) be a given character, and let \(\psi(\varepsilon)\) be the number of characteristics \(A_{\lambda+1}=AX\) that satisfy the equations\FA{q-F21-2-6}
\[(P_1, X)=1,\quad \ldots\quad (P_{\lambda}, X)=1,\quad (AX)=\varepsilon.\tag{6.}\]
Then
\[\psi(1)+\psi(-1) = 2^{2\varrho-\lambda}\]
and
\[2^{\lambda}(\psi(1)-\psi(-1)) = \sum(AR)(1+(P_1, R))(1+(P_2, R))\ldots(1+(P_{\lambda}, R)),\]
where the sum extends over all characteristics \(R\). Multiplying out the right-hand side, we get only terms of the form
\[\sum(AR)(P_1, R)\ldots(P_{\varkappa}, R)=(A)(AP_1\ldots P_{\varkappa})\sum(AP_1\ldots P_{\varkappa}R)=(A)(AP_1\ldots P_{\varkappa})2^{\varrho}.\]
We also have
\[(A)(AP_1\ldots P_{\varkappa})=(A)^{\varkappa}(AP_1)\ldots(AP_{\varkappa})=(A)^{\varkappa}(A_1)\ldots(A_{\varkappa}),\]
so this is \((A_1)\ldots(A_{\varkappa})\) if \(\varkappa\) is even, and \((A)(A_1)\ldots(A_{\varkappa})\) if \(\varkappa\) is odd, in both cases the product of an even number of the characters \((A),\penalty300  (A_1),\penalty300  \ldots (A_{\lambda})\). But twice the sum of all products of an even number of these characters is
\[(1+(A))(1+(A_1))\ldots(1+(A_{\lambda}))+(1-(A))(1-(A_1))\ldots(1-(A_{\lambda})).\]
This expression is \(2^{\lambda+1}\) if \(A,\penalty300  A_1,\penalty300  \ldots A_{\lambda}\) all have the same character, but 0 if they do not. So if \(\delta=(A)\) when \(A,\penalty300  A_1,\penalty300  \ldots A_{\lambda}\) all have the same character, and \(\delta=0\) otherwise, the derivation above shows that
\[\psi(1)-\psi(-1) = 2^{\varrho}\delta^2.\]
Hence
\[\psi(\varepsilon) = 2^{2\varrho-\lambda-1}+\varepsilon\delta^22^{\varrho-1}. \tag{7.}\]

If \(V\) runs through all essential combinations of \(A,\penalty300  A_1,\penalty300  \ldots A_{\lambda}\), and \(\chi(\varepsilon)\) is the number of these whose character is \(\varepsilon\), then \(\chi(1)-\chi(-1)=\sum(V)\). Now equations \Go{en-q-F21-2-1}{(1.)} give
\[(V)=(A_{\alpha}A_{\beta}A_{\gamma}\ldots)=(A_{\alpha})(A_{\beta})(A_{\gamma})\ldots\]
if the number of characteristics \(A_{\alpha},\penalty300  A_{\beta},\penalty300  A_{\gamma},\penalty300  \ldots\) is odd. \NFolio{F21}{196}Hence
\[2\sum(V) = (1+(A))(1+(A_1))\ldots(1+(A_{\lambda}))-(1-(A))(1-(A_1))\ldots(1-(A_{\lambda})),\]
and consequently \(\chi(1)-\chi(-1)=2^{\lambda}\delta\). Since also \(\chi(1)+\chi(-1)=2^{\lambda}\), we have\FA{q-F21-2-8}
\[\chi(\varepsilon) = 2^{\lambda-1}(1+\varepsilon\delta). \tag{8.}\]
So if we write \(\varphi(\varepsilon)=\psi(\varepsilon)-\chi(\varepsilon)\) for the number of solutions of equations \Go{en-q-F21-2-6}{(6.)} that are essentially independent of \(A,\penalty300  A_1,\penalty300  \ldots A_{\lambda}\), then
\[\varphi(\varepsilon) = 2^{2\varrho-\lambda-1}+\varepsilon\delta^22^{\varrho-1}-2^{\lambda-1}-2^{\lambda-1}\varepsilon\delta.\]
Thus if the given characteristics do not all have the same character, then
\[\varphi(\varepsilon) = 2^{\lambda-1}(2^{\varrho-\lambda}+1)(2^{\varrho-\lambda}-1), \tag{9.}\]
which is independent of \(\varepsilon\) and positive as long as \(\lambda<\varrho\). But if they all have the same character \(\delta(=\pm 1)\), then
\[\varphi(\varepsilon) = 2^{\lambda-1}(2^{\varrho-\lambda}-\delta)(2^{\varrho-\lambda}+\delta+\varepsilon). \tag{10.}\]
As long as \(\lambda<\varrho\), this expression is positive except when \(\delta=\varepsilon=-1\) and \(\lambda=\varrho-1\). It follows:

I. \emph{The \(\varrho+1\) characteristics in a basis of a Göpel system cannot all be odd, but can otherwise have arbitrary characters.}

Thus if \(\lambda=\varrho\), \(\delta\) cannot be \(-1\). If \(\delta=0\), then \(\chi(\varepsilon)=2^{\varrho-1}\); if \(\delta=1\), then \(\chi(1)=2^{\varrho}\), \(\chi(-1)=0\). The characteristics of a \emph{Göpel} system are therefore either all even, or half even and half odd, according as the characteristics of the basis are all even or some are odd. In the latter case, we can always choose as a basis a system of \(\varrho\) even characteristics and one odd one. For if \(A_1,\penalty300  A_2,\penalty300  \ldots A_{\lambda}\) are \(\lambda\) essentially independent even characteristics of the system, the number of their essential combinations, all of which are even by \Go{en-q-F21-2-8}{(8.)}, is \(2^{\lambda-1}\), hence \(<2^{\varrho-1}\) if \(\lambda<\varrho\). So there are still even characteristics in the system that are essentially independent of these. Now if in the basis of a \emph{Göpel} system \(A_1,\penalty300  A_2,\penalty300  \ldots A_{\varrho}\) are even and \(A\) is odd, the sums of an odd number of the characteristics \(A_1,\penalty300  A_2,\penalty300  \ldots A_{\varrho}\) are the \(2^{\varrho-1}\) even characteristics of the system, and the sums of an even number, increased by \(A\), are its \(2^{\varrho-1}\) odd characteristics\Fn{From the theorem mentioned in the introduction, it follows that a transformation of the first order can carry not only any \emph{Göpel} system whose characteristics are all even into any other of the same kind (in fact, in \((2^{\varrho}-1)(2^{\varrho-1}-1)\ldots(2^2-1)2^{\varrho\varrho}\) ways), but also any \emph{Göpel} system whose characteristics are partly even and partly odd into any other of the same kind (in fact, in \((2^{\varrho-1}-1)(2^{\varrho-2}-1)\ldots(2^2-1)2^{\varrho\varrho}\) ways).}.

\NFolio{F21}{197}If \(A,\penalty300  A_1,\penalty300  \ldots A_{r-1}\) form a \emph{Göpel} system and \(C\) is an arbitrary characteristic, then by formula \Go{en-q-F21-1-7}{(7.)}, \Go{en-F21-s1}{§ 1}, \(CA,\penalty300  CA_1,\penalty300  \ldots CA_{r-1}\) also form a \emph{Göpel} system. I call the collection of all systems we get from one system in this way, by taking every characteristic for \(C\), a \emph{complex of Göpel systems}. If \(AA_{\alpha}=P_{\alpha}\), then \(P,\penalty300  P_1,\penalty300  \ldots P_{r-1}\) is also a system in the complex. Its characteristics form a \emph{group}, that is, the sum of any two is again among them. The characteristics \(P_{\alpha},\penalty300  P_{\alpha}P_1,\penalty300  P_{\alpha}P_2,\penalty300  \ldots P_{\alpha}P_{r-1}\) therefore differ from \(P,\penalty300  P_1,\penalty300  P_2,\penalty300  \ldots P_{r-1}\) only in their order. Since this group of order \(r\) is a subgroup of the group of order \(r^2\) formed by all the characteristics, by \emph{Lagrange}'s fundamental theorem of group theory (cf. this Journal, vol. 86, p. 224) we can choose \(\frac{r^2}{r}=r\) characteristics \(B,\penalty300  B_1,\penalty300  \ldots B_{r-1}\) such that\FA{q-F21-2-11}
\[B_{\alpha},\quad B_{\alpha}P_1,\quad B_{\alpha}P_2,\quad \ldots\quad B_{\alpha}P_{r-1}, \qquad (\alpha=0, 1, \ldots r-1)\tag{11.}\]
give all the \(2^{2\varrho}\) characteristics. Hence the number of \emph{Göpel} systems in a complex is \(2^{\varrho}\), so by \Go{en-q-F21-2-5}{(5.)} the number of complexes is
\[(2^{\varrho}+1)(2^{\varrho-1}+1)\ldots(2^2+1)(2+1), \tag{12.}\]
and each characteristic occurs in one and only one system of a complex. Since every \emph{group} must contain the characteristic \(O\), it follows that \(P,\penalty300  P_1,\penalty300  \ldots P_{r-1}\) is the only system of the complex considered above whose characteristics form a group.

Let \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \ldots\varepsilon_{\varrho}\) be given characters (that is, equal to \(\pm 1\)). If \(A,\penalty300  A_1,\penalty300  \ldots A_{\varrho}\) form a basis of the \emph{Göpel} system under consideration, then \(P_1,\penalty300  P_2,\penalty300  \ldots P_{\varrho}\) are independent, and hence the linear congruences\FA{q-F21-2-13}
\[(P_1, X)=\varepsilon_1,\quad (P_2, X)=\varepsilon_2,\quad \ldots\quad (P_{\varrho}, X)=\varepsilon_{\varrho}\tag{13.}\]
have \(2^{\varrho}\) solutions. These are found from any one of them by adding to it the \(2^{\varrho}\) solutions of the \(\varrho\) congruences \((P_{\lambda}, X)=1\). But the \(r\) characteristics \(P,\penalty300  P_1,\penalty300  \ldots P_{r-1}\) satisfy these congruences. Thus equations \Go{en-q-F21-2-13}{(13.)} are satisfied by all the characteristics of a particular system of the complex \Go{en-q-F21-2-11}{(11.)}, and consequently each system of this complex is characterized by \(\varrho\) definite characters \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \ldots\varepsilon_{\varrho}\). Of particular interest is the system for which \(\varepsilon_{\lambda}=(P_{\lambda})\), whose characteristics therefore satisfy the congruences \(|P_{\lambda}, X|\equiv|P_{\lambda}|\). \NFolio{F21}{198}Since these are equivalent to \((P_{\lambda}X)=(X)\), the characteristics of this system all have the same character, and by Theorem I. they are therefore all even. Since there is no more than one system in the complex satisfying the equations \((P_{\lambda}, X)=(P_{\lambda})\), it follows:

II. \emph{Among the \(2^{\varrho}\) Göpel systems of a complex, there is one whose characteristics are all even, and \(2^{\varrho}-1\) whose characteristics are half even and half odd.}

Consequently, the number of \emph{Göpel} systems consisting entirely of even characteristics is
\[(2^{\varrho}+1)(2^{\varrho-1}+1)\ldots(2^2+1)(2+1), \tag{14.}\]
and the number of those whose characteristics are half even and half odd is
\[(2^{\varrho}-1)(2^{\varrho}+1)(2^{\varrho-1}+1)\ldots(2^2+1)(2+1). \tag{15.}\]

Any two of the characteristics \(P,\penalty300  P_1,\penalty300  \ldots P_{r-1}\) satisfy the relation
\[\binom{P_{\alpha}}{P_{\beta}} = \binom{P_{\beta}}{P_{\alpha}}. \tag{16.}\]
In what follows we will write the fourth root of unity \(\sqrt{(P_{\alpha})}\) simply as \(\sqrt{P_{\alpha}}\) and stipulate the signs of these \(r\) roots as follows. Let \(\sqrt{P}=1\), and let \(\sqrt{P_1},\penalty300  \sqrt{P_2},\penalty300  \ldots\sqrt{P_{\varrho}}\) be chosen arbitrarily, which can be done in \(r\) ways. If \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots\) are numbers from 1 to \(\varrho\), then let
\[\sqrt{P_{\alpha}P_{\beta}P_{\gamma}\cdots} = \sqrt{P_{\alpha}}\sqrt{P_{\beta}}\sqrt{P_{\gamma}}\cdots\binom{P_{\alpha}}{P_{\beta}}\binom{P_{\alpha}}{P_{\gamma}}\binom{P_{\beta}}{P_{\gamma}}\cdots,\]
so that, for example,
\[\begin{gathered} \sqrt{P_{\alpha}P_{\beta}}=\sqrt{P_{\alpha}}\sqrt{P_{\beta}}\binom{P_{\alpha}}{P_{\beta}}=\sqrt{P_{\alpha}}\sqrt{P_{\beta}}\binom{P_{\beta}}{P_{\alpha}},\\ 1=\sqrt{P}=\sqrt{P_{\alpha}P_{\alpha}}=\sqrt{P_{\alpha}}\sqrt{P_{\alpha}}\binom{P_{\alpha}}{P_{\alpha}},\\ \sqrt{P_{\alpha}}=\sqrt{P_{\alpha}P_{\beta}P_{\beta}}=\sqrt{P_{\alpha}}\sqrt{P_{\beta}}\sqrt{P_{\beta}}\binom{P_{\alpha}}{P_{\beta}}\binom{P_{\alpha}}{P_{\beta}}\binom{P_{\beta}}{P_{\beta}}. \end{gathered}\]
It follows that in general, if \(\alpha\), \(\beta\) denote any two of the numbers from 0 to \(r-1\), then\FA{q-F21-2-17}
\[\sqrt{P_{\alpha}P_{\beta}} = \sqrt{P_{\alpha}}\sqrt{P_{\beta}}\binom{P_{\beta}}{P_{\alpha}},\tag{17.}\]
so the prescribed relation among the signs of the roots \(\sqrt{P_{\alpha}}\) does not depend on the choice of basis. For if \(P_{\alpha}\equiv P_{\varkappa}P_{\lambda}\ldots\), \(P_{\beta}\equiv P_{\xi}P_{\eta}\ldots\), where \(\varkappa,\penalty300  \lambda,\penalty300  \ldots,\penalty300  \xi,\penalty300  \eta,\penalty300  \ldots\) are numbers from 1 to \(\varrho\), \NFolio{F21}{199}then
\[\begin{gathered} \sqrt{P_{\alpha}P_{\beta}}=\left[\sqrt{P_{\varkappa}}\sqrt{P_{\lambda}}\cdots\binom{P_{\lambda}}{P_{\varkappa}}\cdots\right]\left[\sqrt{P_{\xi}}\sqrt{P_{\eta}}\cdots\binom{P_{\eta}}{P_{\xi}}\cdots\right]\binom{P_{\xi}}{P_{\varkappa}}\binom{P_{\xi}}{P_{\lambda}}\binom{P_{\eta}}{P_{\varkappa}}\binom{P_{\eta}}{P_{\lambda}}\cdots\\ =\sqrt{P_{\alpha}}\sqrt{P_{\beta}}\binom{P_{\beta}}{P_{\alpha}}. \end{gathered}\]
I will also write \(\sqrt{AA_{\alpha}}\) for \(\sqrt{P_{\alpha}}\).

\Head{\SecMark{F21-s3}{§ 3. The Addition Theorem}§ 3.}
\Head{The Addition Theorem.}
Any \(2^{\varrho}+1\) theta functions of the second order in the variables \(u_1,\penalty300  u_2,\penalty300  \ldots u_{\varrho}\) that are multiplied by the same exponential factors when the arguments are increased by simultaneous half-periods satisfy a homogeneous linear equation. So if \(A,\penalty300  A_1,\penalty300  \ldots A_{r-1}\) is a \emph{Göpel} system and \(AA_{\alpha}=P_{\alpha}\), it must be possible to choose constants \(c\), \(c_{\alpha}\), not all zero, such that
\[c\vartheta[A](u+v)(u-v) = \sum c_{\alpha}\vartheta[AP_{\alpha}](u+b)(u-b).\tag{\(\alpha\).}\]
Setting \(u=a+P_{\beta}\) gives the relation for determining the constants:
\[c\vartheta[AP_{\beta}](a+v)(a-v) = \sum\limits_{\alpha}c_{\alpha}\binom{P_{\beta}}{P_{\alpha}}\vartheta[AP_{\alpha}P_{\beta}](a+b)(a-b). \tag{\(\beta\).}\]
If we multiply by \(\sqrt{P_{\beta}}\) and sum over \(\beta\) from 0 to \(r-1\), we find
\[c\sum\limits_{\beta}\sqrt{P_{\beta}}\vartheta[AP_{\beta}](a+v)(a-v) = \sum\limits_{\alpha,\beta}c_{\alpha}\binom{P_{\beta}}{P_{\alpha}}\sqrt{P_{\beta}}\vartheta[AP_{\alpha}P_{\beta}](a+b)(a-b).\]
In the double sum on the right-hand side I introduce a new summation index \(\gamma\) in place of \(\beta\) by setting \(P_{\beta}=P_{\alpha}P_{\gamma}\). Then, for a fixed value of \(\alpha\), as the index \(\beta\) runs through the numbers from 0 to \(r-1\), the index \(\gamma\) runs through the same numbers, only in a different order. Under this substitution, then, by \Go{en-q-F21-2-17}{(17.)}, \Go{en-F21-s2}{§ 2}, the double sum becomes
\[\begin{aligned} &\sum\limits_{\alpha,\gamma}c_{\alpha}\binom{P_{\alpha}P_{\gamma}}{P_{\alpha}}\sqrt{P_{\alpha}P_{\gamma}}\vartheta[AP_{\gamma}](a+b)(a-b)\\ &= \sum\limits_{\alpha,\gamma}c_{\alpha}(P_{\alpha})\sqrt{P_{\alpha}}\sqrt{P_{\gamma}}\vartheta[AP_{\gamma}](a+b)(a-b)\\ &= \left(\sum\limits_{\alpha}\frac{c_{\alpha}}{\sqrt{P_{\alpha}}}\right)(\sum\limits_{\gamma}\sqrt{P_{\gamma}}\vartheta[AP_{\gamma}](a+b)(a-b)). \end{aligned}\]
The expression \(\sum\sqrt{P_{\gamma}}\vartheta[AP_{\gamma}](a+b)(a-b)\) is nonzero for general values of the arguments \(a\), \(b\). For if we set \(a+b=x\), \(a-b=y\), and give the variables \(y\) values for which the \(r\) functions \(\vartheta[AP_{\gamma}](y)\) \NFolio{F21}{200}do not all vanish, then \(\sum\sqrt{P_{\gamma}}\vartheta[AP_{\gamma}](x)(y)\) is not zero for all values of the variables \(x\), since there are no linear relations among the theta functions\Fn{Indeed, if \(\sum k_R\vartheta[R](u)=0\), then increasing \(u\) by \(2S\) gives
\[\sum k_R(R, S)\vartheta[R](u)=0 \quad\text{or}\quad \sum k_R(AR, S)\vartheta[R](u)=0;\]
summing over all characteristics \(S\) gives \(k_A2^{2\varrho}\vartheta[A](u)=0\), so \(k_A=0\).}. We can therefore divide by that expression and get
\[\sum\frac{c_{\beta}}{\sqrt{P_{\beta}}} = c\frac{\sum\sqrt{P_{\beta}}\vartheta[AP_{\beta}](a+v)(a-v)}{\sum\sqrt{P_{\gamma}}\vartheta[AP_{\gamma}](a+b)(a-b)}. \tag{\(\gamma\).}\]
Since the ratios of the quantities \(c_{\beta}\) are independent of \(a\), this gives the relation\Fn{A transformation of the second order turns it into an identity of the form \((\varphi(u)\psi(v))(\varphi(a)\psi(b))=(\varphi(u)\psi(b))(\varphi(a)\psi(v))\).}\FA{q-F21-3-1}
\[\left\{\begin{aligned} &(\sum\sqrt{AA_{\alpha}}\vartheta[A_{\alpha}](u+v)(u-v))(\sum\sqrt{AA_{\alpha}}\vartheta[A_{\alpha}](a+b)(a-b))\\ &= (\sum\sqrt{AA_{\alpha}}\vartheta[A_{\alpha}](u+b)(u-b))(\sum\sqrt{AA_{\alpha}}\vartheta[A_{\alpha}](a+v)(a-v)). \end{aligned}\right. \tag{1.}\]

If we multiply equation (\(\gamma\).) by \(\sqrt{P_{\alpha}}\), the coefficient of \(c_{\alpha}\) on the left-hand side is 1. Because we can give the roots \(\sqrt{P_1}, \ldots\sqrt{P_{\varrho}}\) arbitrary signs, the resulting equation represents \(r\) distinct equations. If we add them together, on the left-hand side \(c_{\alpha}\) has coefficient \(r\), whereas \(c_{\beta}\) has coefficient \(\mathrm{S}\frac{\sqrt{P_{\alpha}}}{\sqrt{P_{\beta}}}\), where the summation index \(\mathrm{S}\) refers to the different signs we can give the roots. But this expression equals \(\binom{P_{\alpha}P_{\beta}}{P_{\beta}}\mathrm{S}\sqrt{P_{\alpha}P_{\beta}}=0\), since each root (except \(\sqrt{P}=1\)) receives the positive sign as often as the negative sign. Thus we find
\[rc_{\alpha} = c\,\mathrm{S}\sqrt{P_{\alpha}}\frac{\sum\sqrt{P_{\beta}}\vartheta[AP_{\beta}](a+v)(a-v)}{\sum\sqrt{P_{\gamma}}\vartheta[AP_{\gamma}](a+b)(a-b)}.\]
Hence \(c\) is nonzero, since otherwise the coefficients \(c_{\alpha}\) would all be zero. Substituting the expression found for \(c_{\alpha}\) into (\(\alpha\).), we find\Fn{Since each term of the sum \(\mathrm{S}\) is independent of \(a\) and \(b\), we can also give these arguments different values in different terms of that sum.}\FA{q-F21-3-2}
\[\left\{\begin{gathered} 2^{\varrho}\vartheta[A](u+v)(u-v)\\ = \mathrm{S}\frac{\sum\sqrt{AA_{\alpha}}\sqrt{AA_{\beta}}\vartheta[A_{\alpha}](u+b)(u-b)\vartheta[A_{\beta}](a+v)(a-v)}{\sum\sqrt{AA_{\gamma}}\vartheta[A_{\gamma}](a+b)(a-b)}. \end{gathered}\right. \tag{2.}\]
\NFolio{F21}{201}Increasing \(u\) by \(P_\varkappa\) gives
\[r\vartheta[A_\varkappa](u+v)(u-v) = \mathrm{S}\frac{\sum\sqrt{P_\alpha}\sqrt{P_\beta}\binom{P_\varkappa}{P_\alpha}\vartheta[AP_\alpha P_\varkappa](u+b)(u-b)\vartheta[A_\beta](a+v)(a-v)}{\sum\sqrt{P_\gamma}\vartheta[A_\gamma](a+b)(a-b)}.\]
If we replace \(P_\alpha\) on the right-hand side by \(P_\alpha P_\varkappa\), we get\FA{q-F21-3-3}
\[\left\{\begin{aligned}&2^\varrho\vartheta[A_\varkappa](u+v)(u-v)\\ &= \mathrm{S}\frac{1}{\sqrt{AA_\varkappa}}\frac{\sum\sqrt{AA_\alpha}\sqrt{AA_\beta}\vartheta[A_\alpha](u+b)(u-b)\vartheta[A_\beta](a+v)(a-v)}{\sum\sqrt{AA_\gamma}\vartheta[A_\gamma](a+b)(a-b)}.\end{aligned}\right.\tag{3.}\]
In relation \Go{en-q-F21-3-1}{(1.)},
\[\begin{aligned}&\sum\sqrt{P_\alpha}\sqrt{P_\beta}\vartheta[A_\alpha](u+v)(u-v)\vartheta[A_\beta](a+b)(a-b)\\ &= \sum\sqrt{P_\alpha}\sqrt{P_\beta}\vartheta[A_\alpha](u+b)(u-b)\vartheta[A_\beta](a+v)(a-v),\end{aligned}\]
give the roots all their possible values and add the \(r\) equations thus obtained. Since \(\mathrm{S}\sqrt{P_\alpha}\sqrt{P_\beta} = r(P_\alpha)\) or 0 according as \(\alpha\) and \(\beta\) are equal or distinct, this gives\FA{q-F21-3-4}
\[\left\{\begin{aligned}&\sum(AA_\alpha)\vartheta[A_\alpha](u+v)(u-v)(a+b)(a-b)\\ &= \sum(AA_\alpha)\vartheta[A_\alpha](u+b)(u-b)(a+v)(a-v).\end{aligned}\right.\tag{4.}\]
Let the characteristics \(B\), \(B_1\), \(\ldots\) \(B_{r-1}\) have the same meaning as in \Go{en-F21-s2}{§ 2} \Go{en-q-F21-2-11}{(11.)}, so that \(A_\alpha B_\beta\), and hence also \(AA_\alpha B_\beta \equiv P_\alpha B_\beta\), give all the \(r^2\) characteristics. Increasing \(u\) and \(b\) by \(B_\beta\) gives
\[\begin{aligned}&\sum\limits_\alpha(P_\alpha B_\beta)\vartheta[A_\alpha B_\beta](u+v)(u-v)(a+b)(a-b)\\ &= \sum\limits_\gamma(P_\gamma)(P_\gamma, B_\beta)\vartheta[A_\gamma](u+b)(u-b)(a+v)(a-v).\end{aligned}\]
Since \((P_\alpha, P_\beta) = 1\), we have \(\sum\limits_\alpha(P_\gamma, P_\alpha) = r\) and hence
\[r\sum\limits_\beta(P_\gamma, B_\beta) = \sum\limits_{\alpha,\beta}(P_\gamma, P_\alpha)(P_\gamma, B_\beta) = \sum\limits_{\alpha,\beta}(P_\gamma, P_\alpha B_\beta) = \sum(P_\gamma, R),\]
where \(R\) runs through all characteristics. But this sum is \(r^2\) or 0 according as \(\gamma = 0\) or differs from 0. If we therefore sum the equation above over \(\beta\) from 0 to \(r-1\), we find
\[\begin{aligned}&r\vartheta[A](u+b)(u-b)(a+v)(a-v)\\ &= \sum\limits_{\alpha,\beta}(P_\alpha B_\beta)\vartheta[AP_\alpha B_\beta](u+v)(u-v)(a+b)(a-b),\end{aligned}\]
or\FA{q-F21-3-5}
\[2^\varrho\vartheta[A](u+b)(u-b)(a+v)(a-v) = \sum(AR)\vartheta[R](u+v)(u-v)(a+b)(a-b),\tag{5.}\]
\NFolio{F21}{202}where \(R\) runs through all characteristics. Interchanging \(a\) and \(b\) gives
\[2^\varrho\vartheta[A](u+a)(u-a)(b+v)(b-v) = \sum(AR)(R)\vartheta[R](u+v)(u-v)(a+b)(a-b).\]
According as we add or subtract these two equations, all the terms on the right-hand side in which \(R\) is odd or even cancel. We therefore get\FA{q-F21-3-6}
\[\left\{\begin{aligned}&2^{\varrho-1}[\vartheta[A](u+a)(u-a)(v+b)(v-b)+\varepsilon\vartheta[A](u+b)(u-b)(v+a)(v-a)]\\ &= \sum(A, R_\varepsilon)\vartheta[R_\varepsilon](u+v)(u-v)(a+b)(a-b),\end{aligned}\right.\tag{6.}\]
where \(R_\varepsilon\) runs through all characteristics of character \(\varepsilon(= \pm 1)\)\Fn{For \(\varrho = 1\), formula \Go{en-q-F21-3-4}{(4.)} is identical to the one \emph{Jacobi} (this Journal, vol. 32, p. 177) made the basis of his derivation of the addition theorems. For \(\varrho = 1\), Mr. \emph{Weierstrass} (in his lectures) and Mr. \emph{Briot} and Mr. \emph{Bouquet} start from formula \Go{en-q-F21-3-6}{(6.)}.}.

Relations \Go{en-q-F21-3-1}{(1.)} to \Go{en-q-F21-3-6}{(6.)} can be put in other forms by introducing new variables and by specialization. The most important substitutions are listed in the following table:

\FitTab{\begin{tabular}{c|c|c|c|c|c|c|c|c} \hline & \(u+v\) & \(u-v\) & \(a+b\) & \(a-b\) & \(u+b\) & \(u-b\) & \(a+v\) & \(a-v\) \\ \hline I & \(u+v+w\) & \(u-v\) & \(a+b+w\) & \(a-b\) & \(u+b+w\) & \(u-b\) & \(a+v+w\) & \(a-v\) \\ II & \(w\) & \(x\) & \(y\) & \(-z\) & \(\frac{w+x+y+z}{2}\) & \(\frac{w+x-y-z}{2}\) & \(\frac{w-x+y-z}{2}\) & \(-\frac{w-x-y+z}{2}\) \\ III & \(u+v\) & \(u+w\) & \(v+w\) & \(0\) & \(u+v+w\) & \(u\) & \(v\) & \(w\) \\ IV & \(u+v+w\) & \(u\) & \(v\) & \(w\) & \(u+v\) & \(u+w\) & \(v+w\) & \(0\) \end{tabular}}

The formulas so obtained can be generalized further by increasing each of the variables in them by a half-period. If, for example, we make substitution III. in formula \Go{en-q-F21-3-2}{(2.)} and then increase \(v\) by \(P_\varkappa\) and \(w\) by \(P_\lambda\), we get
\[\left\{\begin{aligned}&2^\varrho\vartheta[A_\varkappa](u+v)\vartheta[A_\lambda](u+w)\\ &= \mathrm{S}\frac{\sum\sqrt{P_\alpha}\sqrt{P_\beta}i^{-\begin{vmatrix}P_\varkappa & P_\lambda\\ P_\alpha & P_\beta\end{vmatrix}}\vartheta[A_\alpha](u)\vartheta[A_\alpha P_\varkappa P_\lambda](u+v+w)\vartheta[A_\beta P_\varkappa](v)\vartheta[A_\beta P_\lambda](w)}{\sum\sqrt{P_\gamma}i^{-\begin{vmatrix}P_\varkappa P_\lambda\\ P_\gamma\end{vmatrix}}\vartheta[A_\gamma]\vartheta[A_\gamma P_\varkappa P_\lambda](v+w)}.\end{aligned}\right.\tag{7.}\]

Setting \(a = b = 0\) in formulas \Go{en-q-F21-3-1}{(1.)}, \Go{en-q-F21-3-3}{(3.)}, \Go{en-q-F21-3-4}{(4.)}, and \Go{en-q-F21-3-5}{(5.)}, we get\FA{q-F21-3-8}
\[\left\{\begin{aligned}&(\sum\sqrt{AA_\alpha}\vartheta^2[A_\alpha])(\sum\sqrt{AA_\alpha}\vartheta[A_\alpha](u+v)(u-v))\\ &= (\sum\sqrt{AA_\alpha}\vartheta^2[A_\alpha](u))(\sum\sqrt{AA_\alpha}(A_\alpha)\vartheta^2[A_\alpha](v)),\end{aligned}\right.\tag{8.}\]\NFolio{F21}{203}
\[\sum(A, A_\alpha)\vartheta^2[A_\alpha]\vartheta[A_\alpha](u+v)(u-v) = \sum(A, A_\alpha)\vartheta^2[A_\alpha](u)\vartheta^2[A_\alpha](v),\tag{9.}\]
\[\FA{q-F21-3-10}\mathopen{}2^\varrho\vartheta[A_\varkappa](u+v)(u-v) = \mathrm{S}\frac{1}{\sqrt{AA_\varkappa}}\frac{\sum\sqrt{AA_\alpha}\sqrt{AA_\beta}(A_\beta)\vartheta^2[A_\alpha](u)\vartheta^2[A_\beta](v)}{\sum\sqrt{AA_\gamma}\vartheta^2[A_\gamma]},\tag{10.}\]
and\FA{q-F21-3-11}
\[2^\varrho\vartheta^2[A](u)\vartheta^2[A](v) = \sum(A, S)\vartheta^2[S]\vartheta[S](u+v)(u-v),\tag{11.}\]
where \(S\) runs through all even characteristics.

If we set \(a = v = 0\) (and \(b = v\)) in \Go{en-q-F21-3-3}{(3.)}, \Go{en-q-F21-3-5}{(5.)}, and \Go{en-q-F21-3-6}{(6.)}, we find
\[2^\varrho\vartheta^2[A_\varkappa](u) = \mathrm{S}\frac{1}{\sqrt{AA_\varkappa}}\frac{\sum\sqrt{AA_\alpha}\sqrt{AA_\beta}\vartheta[A_\alpha](u+v)(u-v)\vartheta^2[A_\beta]}{\sum\sqrt{AA_\gamma}(A_\gamma)\vartheta^2[A_\gamma](v)},\tag{12.}\]
\[2^\varrho\vartheta^2[A]\vartheta[A](u+v)(u-v) = \sum(AR)\vartheta^2[R](u)\vartheta^2[R](v),\tag{13.}\]
and
\[\left\{\begin{aligned}&2^{\varrho-1}(\vartheta^2[A]\vartheta[A](u+v)(u-v)+\varepsilon(A)\vartheta^2[A](u)\vartheta^2[A](v))\\ &= \sum(A, R_\varepsilon)\vartheta^2[R_\varepsilon](u)\vartheta^2[R_\varepsilon](v).\end{aligned}\right.\tag{14.}\]
We can specialize all these forms further by setting \(u = v\)\Fn{For \(\varrho = 2\), for example, formula \Go{en-q-F21-3-11}{(11.)} then takes the place of the table given by Mr. \emph{Rohn}, Math. Ann. vol. 15, p. 336.}.

\Head{\SecMark{F21-s4}{§ 4. Consequences of the Addition Theorem}§ 4. Consequences of the Addition Theorem.}
If \(B\) is an arbitrary characteristic and we increase \(v\) by \(AB\) in formula \Go{en-q-F21-3-10}{(10.)}, \Go{en-F21-s3}{§ 3} (for \(\varkappa = 0\)), we get
\[2^\varrho\vartheta[B](u+v)(u-v) = \mathrm{S}\frac{\sum\sqrt{P_\alpha}\sqrt{P_\beta}\binom{B}{BP_\beta}\binom{P_\beta}{AP_\beta}\vartheta^2[AP_\alpha](u)\vartheta^2[BP_\beta](v)}{\sum\sqrt{P_\gamma}\vartheta^2[AP_\gamma]}.\tag{1.}\]
For \(v = 0\) it follows that the squares of all \(2^{2\varrho}\) theta functions can be expressed linearly in terms of the squares of the \(2^\varrho\) functions \(\vartheta[A_\alpha](u)\). Solving equations (\(\beta\).), \Go{en-F21-s3}{§ 3}, also shows that there is no linear relation among the \(r\) functions \(\vartheta[A_\alpha](u)(u+w)\) whose coefficients are independent of \(u\). From this it follows easily that there are no \emph{quadratic} equations among the \(r\) functions \(\vartheta[A_\alpha](u)\) unless their moduli of periodicity satisfy special conditions. On the other hand, if \(\varrho > 1\), there are \emph{biquadratic} relations among them. For simplicity, I assume in deriving these relations that the characteristics \(A\), \(A_1\), \(\ldots\) \(A_{r-1}\) are all even, and will therefore replace the letter \(A\) throughout by \(G\).

Let \(G\), \(G'\), \(G''\) be any three of the \(r\) characteristics \(G\), \(G_1\), \(\ldots\) \(G_{r-1}\) \NFolio{F21}{204}and let \(G''' \equiv GG'G''\), so that
\[GG'G''G''' = 2H.\tag{2.}\]
If we set \(GG_\alpha \equiv P_\alpha\), \(GG^{(\varkappa)} \equiv P^{(\varkappa)}\), then \(P(\equiv O)\), \(P'\), \(P''\), \(P'''\) form a subgroup of order four in the group of \(r\)\textsuperscript{th} order \(P\), \(P_1\), \(\ldots\) \(P_{r-1}\). Hence we can choose
\[\frac{r}{4} = s\]
characteristics of this group, \(P\), \(P_1\), \(\ldots\) \(P_{s-1}\), so that the sums
\[P^{(\varkappa)}P_\lambda,\qquad (\varkappa = 0, 1, 2, 3;\ \lambda = 0, 1, \ldots s-1)\]
give all \(r\) characteristics of that group, and thus \(G^{(\varkappa)}P_\lambda\) give the \(r\) characteristics \(G\), \(G_1\), \(\ldots\) \(G_{r-1}\). If we make substitution I in formula \Go{en-q-F21-3-4}{(4.)}, \Go{en-F21-s3}{§ 3}, and then set \(a = b = 0\), we get
\[\sum(P_\alpha)\vartheta[GP_\alpha](0)(w)(u-v)(u+v+w) = \sum(P_\alpha)\vartheta[GP_\alpha](u)(u+w)(v)(v+w).\]
If we now set \(w = P'\), \(v = u+P''\), the terms on the right-hand side fall into groups of four equal terms, and we get
\[\sum\limits_\lambda\binom{HP_\lambda}{P_\lambda}(\prod\limits_\varkappa\vartheta[G^{(\varkappa)}P_\lambda])\left(\sum\limits_\varkappa\frac{\vartheta[G^{(\varkappa)}P_\lambda](2u)}{\vartheta[G^{(\varkappa)}P_\lambda]}\right) = 4\sum\limits_\lambda\binom{HP_\lambda}{P_\lambda}(\prod\limits_\varkappa\vartheta[G^{(\varkappa)}P_\lambda](u)).\]

If we further set \(u = v\) in formula \Go{en-q-F21-3-10}{(10.)}, \Go{en-F21-s3}{§ 3}, we find
\[2^\varrho\vartheta[G^{(\varkappa)}P_\lambda](0)(2u) = \mathrm{S}\frac{1}{\sqrt{P^{(\varkappa)}P_\lambda}}\frac{(\sum\sqrt{P_\alpha}\vartheta^2[GP_\alpha](u))^2}{\sum\sqrt{P_\alpha}\vartheta^2[GP_\alpha]}.\]
Combining these two formulas gives
\[\left\{\begin{aligned}&2^{\varrho+2}\sum\limits_\lambda\binom{HP_\lambda}{P_\lambda}(\prod\limits_\varkappa\vartheta[G^{(\varkappa)}P_\lambda](u))\\ &= \mathrm{S}\sum\limits_\lambda\left\{\binom{HP_\lambda}{P_\lambda}(\prod\limits_\varkappa\vartheta[G^{(\varkappa)}P_\lambda])\left(\sum\limits_\varkappa\frac{1}{\sqrt{P^{(\varkappa)}P_\lambda}\vartheta^2[G^{(\varkappa)}P_\lambda]}\right)\right\}\frac{(\sum\sqrt{P_\alpha}\vartheta^2[GP_\alpha](u))^2}{\sum\sqrt{P_\alpha}\vartheta^2[GP_\alpha]},\end{aligned}\right.\tag{3.}\]
where \(\alpha\) runs from 0 to \(r-1\), \(\lambda\) from 0 to \(s-1\), and \(\varkappa\) from 0 to 3.

For example, if \(\varrho = 2\) and \(G\), \(G_1\), \(G_2\), \(G_3\) form any \emph{Göpel} system of four even characteristics, then\FA{q-F21-4-4}
\[\sum\frac{\vartheta[G_\varkappa](2u)}{\vartheta[G_\varkappa]} = 4\prod\frac{\vartheta[G_\varkappa](u)}{\vartheta[G_\varkappa]},\tag{4.}\]
\[4\vartheta[G_\varkappa](0)(2u) = \mathrm{S}\frac{1}{\sqrt{P_\varkappa}}\frac{(\sum\sqrt{P_\alpha}\vartheta^2[G_\alpha](u))^2}{\sum\sqrt{P_\alpha}\vartheta^2[G_\alpha]},\tag{5.}\]
and
\[\mathrm{S}\left(\sum\frac{1}{\sqrt{P_\varkappa}\vartheta^2[G_\varkappa]}\right)\frac{(\sum\sqrt{P_\varkappa}\vartheta^2[G_\varkappa](u))^2}{\sum\sqrt{P_\varkappa}\vartheta^2[G_\varkappa]} = 16\prod\frac{\vartheta[G_\varkappa](u)}{\vartheta[G_\varkappa]}.\tag{6.}\]
\NFolio{F21}{205}If we make the assignments\Fn{These general formulas take the place of the table given by Mr. \emph{Borchardt}, this Journal, vol. 83, p. 240.}
\[\left\{\begin{array}{rlllll}\varkappa &= & 0, & 1, & 2, & 3\\ \sqrt[4]{P_\varkappa}\vartheta[G_\varkappa](u) &= & w, & x, & y, & z,\\ \sqrt[4]{P_\varkappa}\vartheta[G_\varkappa] &= & w_0, & x_0, & y_0, & z_0,\end{array}\right.\tag{7.}\]
where \(\sqrt[4]{P_\varkappa}\) is either of the two square roots of \(\sqrt{P_\varkappa}\), and \(\sqrt{P_1}\), \(\sqrt{P_2}\) are arbitrary roots of \((P_1)\) and \((P_2)\), it follows that
\[\sum\left(\frac{1}{w_0^2}+\frac{1}{\varepsilon x_0^2}+\frac{1}{\varepsilon'y_0^2}+\frac{1}{\varepsilon\varepsilon'z_0^2}\right)\frac{(w^2+\varepsilon x^2+\varepsilon'y^2+\varepsilon\varepsilon'z^2)^2}{(w_0^2+\varepsilon x_0^2+\varepsilon'y_0^2+\varepsilon\varepsilon'z_0^2)} = 16\frac{w\ x\ y\ z}{w_0x_0y_0z_0},\tag{8.}\]
where the sum extends over the values \(\pm 1\) of the letters \(\varepsilon\) and \(\varepsilon'\).

This equation, as Mr. \emph{Borchardt} has shown, can be put in the form\Fn{If we replace \(\tau\) by \(2\tau\) in formula \Go{en-q-F21-4-4}{(4.)} and then square both sides, it becomes identical with \Go{en-q-F21-4-9}{(9.)}.}\FA{q-F21-4-9}
\[\left(\sum\frac{w^2+\varepsilon x^2+\varepsilon'y^2+\varepsilon\varepsilon'z^2}{w_0^2+\varepsilon x_0^2+\varepsilon'y_0^2+\varepsilon\varepsilon'z_0^2}\right)^2 = 16\prod\frac{w_0w+\varepsilon x_0x+\varepsilon'y_0y+\varepsilon\varepsilon'z_0z}{w_0^2+\varepsilon x_0^2+\varepsilon'y_0^2+\varepsilon\varepsilon'z_0^2},\tag{9.}\]
or, in determinant form,
\[\begin{vmatrix}w^2 & x^2 & y^2 & z^2\\ x_0^2 & w_0^2 & z_0^2 & y_0^2\\ y_0^2 & z_0^2 & w_0^2 & x_0^2\\ z_0^2 & y_0^2 & x_0^2 & w_0^2\end{vmatrix}^2 = \begin{vmatrix}w_0w & x_0x & y_0y & z_0z\\ x_0x & w_0w & z_0z & y_0y\\ y_0y & z_0z & w_0w & x_0x\\ z_0z & y_0y & x_0x & w_0w\end{vmatrix}\begin{vmatrix}w_0^2 & x_0^2 & y_0^2 & z_0^2\\ x_0^2 & w_0^2 & z_0^2 & y_0^2\\ y_0^2 & z_0^2 & w_0^2 & x_0^2\\ z_0^2 & y_0^2 & x_0^2 & w_0^2\end{vmatrix}.\tag{10.}\]
Thus
\[\left(\mathrm{S}\frac{\sum\sqrt{P_\varkappa}\vartheta^2[G_\varkappa](u)}{\sum\sqrt{P_\varkappa}\vartheta^2[G_\varkappa]}\right)^2 = 16\mathrm{P}\frac{\sum\sqrt{P_\varkappa}\vartheta[G_\varkappa](0)(u)}{\sum\sqrt{P_\varkappa}\vartheta^2[G_\varkappa]},\tag{11.}\]
where the product extends over the different values of the square roots \(\sqrt{P_\varkappa}\). We see that each factor of this product is the square of a single-valued function by setting \(u = v\) in formula \Go{en-q-F21-3-8}{(8.)} \Go{en-F21-s3}{§ 3}. Combining the two formulas gives the relation
\[\mathrm{S}\frac{\sum\sqrt{P_\varkappa}\vartheta^2[G_\varkappa](2u)}{\sum\sqrt{P_\varkappa}\vartheta^2[G_\varkappa]} = 4\mathrm{P}\frac{\sum\sqrt{P_\varkappa}\vartheta^2[G_\varkappa](u)}{\sum\sqrt{P_\varkappa}\vartheta^2[G_\varkappa]}.\tag{12.}\]

I turn now to relations among the derivatives of the theta functions. If we differentiate formula \Go{en-q-F21-3-2}{(2.)}, \Go{en-F21-s3}{§ 3}, twice with respect to \(v\) and then set \(v = 0\) (and \(b = 0\)), we \NFolio{F21}{206}find
\[\left\{\begin{aligned}&2^\varrho(\vartheta[A](u)\vartheta''[A](u)-\vartheta'[A](u)\vartheta'[A](u))\\ &= \mathrm{S}\frac{\sum\sqrt{AA_\alpha}\sqrt{AA_\beta}\vartheta^2[A_\alpha](u)(\vartheta[A_\beta](a)\vartheta''[A_\beta](a)-\vartheta'[A_\beta](a)\vartheta'[A_\beta](a))}{\sum\sqrt{AA_\gamma}\vartheta^2[A_\gamma](a)}.\end{aligned}\right.\tag{13.}\]

Make substitution I. in formula \Go{en-q-F21-3-2}{(2.)}, \Go{en-F21-s3}{§ 3}, then set \(w = P_\varkappa\) and increase \(u\) and \(b\) by \(AB\), where \(B\) is an arbitrary characteristic. This gives\FA{q-F21-4-14}
\[\left\{\begin{aligned}&2^\varrho\binom{ABP_\varkappa}{AB}\vartheta[B](u-v)\vartheta[BP_\varkappa](u+v)\\ &= \mathrm{S}\frac{\sum\sqrt{P_\alpha}\sqrt{P_\beta}\sqrt{\begin{matrix}P_\varkappa\\ P_\alpha\end{matrix}}\sqrt{\begin{matrix}P_\varkappa\\ P_\beta\end{matrix}}(AB, P_\alpha)\vartheta[AP_\alpha](u-b)\vartheta[AP_\alpha P_\varkappa](u+b)\vartheta[AP_\beta](a-v)\vartheta[AP_\beta P_\varkappa](a+v)}{\sum\sqrt{P_\gamma}\sqrt{\begin{matrix}P_\varkappa\\ P_\gamma\end{matrix}}\binom{P_\gamma}{AB}\vartheta[BP_\gamma](a-b)\vartheta[BP_\gamma P_\varkappa](a+b)},\end{aligned}\right.\tag{14.}\]
where for brevity we have set
\[\sqrt{\begin{matrix}P_\beta\\ P_\alpha\end{matrix}} = i^{-\begin{vmatrix}P_\beta\\ P_\alpha\end{vmatrix}}.\]
I note the following about the sums in this formula: If we set
\[\varphi(v) = \sum\limits_\beta\sqrt{P_\beta}\sqrt{\begin{matrix}P_\varkappa\\ P_\beta\end{matrix}}\vartheta[AP_\beta](a-v)\vartheta[AP_\beta P_\varkappa](a+v),\]
then
\[\varphi(-v) = \sum\limits_\beta\sqrt{P_\beta}\sqrt{\begin{matrix}P_\varkappa\\ P_\beta\end{matrix}}\vartheta[AP_\beta P_\varkappa](a-v)\vartheta[AP_\beta](a+v),\]
or, on setting \(P_\beta = P_\varkappa P_\gamma\),
\[\varphi(-v) = \binom{A}{P_\varkappa}\sqrt{P_\varkappa}i^{-|P_\varkappa|}\sum\limits_\gamma\sqrt{P_\gamma}\sqrt{\begin{matrix}P_\varkappa\\ P_\gamma\end{matrix}}\vartheta[AP_\gamma](a-v)\vartheta[AP_\gamma P_\varkappa](a+v),\]
so that
\[\varphi(-v) = \binom{A}{P_\varkappa}\sqrt{P_\varkappa}i^{-|P_\varkappa|}\varphi(v).\]
Thus the function \(\varphi(v)\) is even or odd according as
\[\sqrt{P_\varkappa} = \binom{A}{P_\varkappa}i^{|P_\varkappa|}\quad\text{or}\quad\sqrt{P_\varkappa} = -\binom{A}{P_\varkappa}i^{|P_\varkappa|}.\]
If we further set
\[\psi(b) = \sum\limits_\gamma\sqrt{P_\gamma}\sqrt{\begin{matrix}P_\varkappa\\ P_\gamma\end{matrix}}\binom{P_\gamma}{AB}\vartheta[BP_\gamma](a-b)\vartheta[BP_\gamma P_\varkappa](a+b),\]
we find in the same way that
\[\psi(-b) = \binom{P_\varkappa}{A}(B, P_\varkappa)\sqrt{P_\varkappa}i^{-|P_\varkappa|}\psi(b).\]
\NFolio{F21}{207}Now if we differentiate formula \Go{en-q-F21-4-14}{(14.)} with respect to \(v\) and then set \(v = 0\), we replace on the left-hand side
\[\vartheta[B](u-v)\vartheta[BP_\varkappa](u+v)\quad\text{by}\quad\vartheta[B](u)\vartheta'[BP_\varkappa](u)-\vartheta'[B](u)\vartheta[BP_\varkappa](u),\]
and on the right-hand side
\[\vartheta[AP_\beta](a-v)\vartheta[AP_\beta P_\varkappa](a+v)\]
by
\[\vartheta[AP_\beta](a)\vartheta'[AP_\beta P_\varkappa](a)-\vartheta'[AP_\beta](a)\vartheta[AP_\beta P_\varkappa](a).\]
By the properties of the function \(\varphi(v)\), half the terms of the sum \(\mathrm{S}\) vanish in the resulting formula, and only the terms in which\FA{q-F21-4-15}
\[\sqrt{P_\varkappa} = -\binom{A}{P_\varkappa}i^{|P_\varkappa|}\tag{15.}\]
remain. So for these terms
\[\psi(-b) = -(AB, P_\varkappa)\psi(b).\]
I now assume that the characteristic \(B\) satisfies the condition \((AB, P_\varkappa) = -1\) or
\[(A, A_\varkappa, B) = -1.\tag{16.}\]
Then if we set \(b = 0\) in the formula just indicated, we get the relation
\[\Shrink{0.963}{\left\{\begin{aligned}&2^\varrho\binom{ABP_\varkappa}{AB}(\vartheta[B](u)\vartheta'[BP_\varkappa](u)-\vartheta'[B](u)\vartheta[BP_\varkappa](u))\\ &= \mathrm{S}'\frac{\sum\sqrt{P_\alpha}\sqrt{P_\beta}\sqrt{\begin{matrix}P_\varkappa\\ P_\alpha\end{matrix}}\sqrt{\begin{matrix}P_\varkappa\\ P_\beta\end{matrix}}(AB, P_\alpha)\vartheta[A_\alpha](u)\vartheta[A_\alpha P_\varkappa](u)(\vartheta[A_\beta](a)\vartheta'[A_\beta P_\varkappa](a)-\vartheta'[A_\beta](a)\vartheta[A_\beta P_\varkappa](a))}{\sum\sqrt{P_\gamma}\sqrt{\begin{matrix}P_\varkappa\\ P_\gamma\end{matrix}}\binom{P_\gamma}{AB}\vartheta[BP_\gamma](a)\vartheta[BP_\gamma P_\varkappa](a)},\end{aligned}\right.}\tag{17.}\]
where the sum \(\mathrm{S}'\) extends only over the \(\frac{1}{2}r\) terms for which condition \Go{en-q-F21-4-15}{(15.)} holds. Each term of this sum is itself independent of \(a\).

By differentiating repeatedly with respect to \(v\), we likewise find the representation, mentioned by \emph{Göpel} (this Journal, vol. 35, p. 298), of the expression \(X\partial^nY-n_1\partial X\partial^{n-1}Y+n_2\partial^2X\partial^{n-2}Y-n_3\partial^3X\partial^{n-3}Y+\cdots\) as a function of degree two in the \(r\) quantities \(\vartheta[A_\alpha](u)\).

\NFolio{F21}{208}\Head{\SecMark{F21-s5}{§ 5. Fundamental Systems of Characteristics}§ 5. Fundamental Systems of Characteristics.}
For the relation\FA{q-F21-5-1}
\[|A_\alpha, A_\beta, A_\gamma| \equiv 1\tag{1.}\]
to hold among any three of the characteristics \(A\), \(A_1\), \(A_2\), \(\ldots\), it is necessary and sufficient, by formula \Go{en-q-F21-1-8}{(8.)}, \Go{en-F21-s1}{§ 1}, that any two of them satisfy the relation \(|A,\penalty300  A_\alpha,\penalty300  A_\beta| \equiv 1\), or, if we set
\[AA_\alpha = B_\alpha,\tag{2.}\]
the relation\FA{q-F21-5-3}
\[|B_\alpha, B_\beta| \equiv 1.\tag{3.}\]
If \(C\) is an arbitrary characteristic, then by \Go{en-q-F21-1-7}{(7.)}, \Go{en-F21-s1}{§ 1}, \(CA\), \(CA_1\), \(CA_2\), \(\ldots\) have the same property, and in particular, for \(C = A\), so do the characteristics \(O\), \(B_1\), \(B_2\), \(\ldots\).

I. \emph{If any three characteristics of a system satisfy relation} \Go{en-q-F21-5-1}{(1.)}, \emph{then the sum of an even number of them differs from \(O\), with the possible exception of the sum of them all when the system consists of an even number of characteristics.}

For
\[|AA_1\ldots A_{2\lambda-1}, AA_{2\lambda}| \equiv |B_1\ldots B_{2\lambda-1}, B_{2\lambda}| \equiv |B_1, B_{2\lambda}|+\cdots+|B_{2\lambda-1}, B_{2\lambda}| \equiv 1,\]
and consequently \(AA_1\ldots A_{2\lambda-1}\) cannot equal \(O\). It follows that the characteristics of such a system are all distinct.

II. \emph{If any two of \(\mu\) characteristics satisfy relation} \Go{en-q-F21-5-3}{(3.)}, \emph{then they are independent if \(\mu\) is even; if \(\mu\) is odd, either they are independent or their sum is zero while any \(\mu-1\) of them are independent.}

For any three of the characteristics \(O\), \(B_1\), \(\ldots\) \(B_\mu\) satisfy relation \Go{en-q-F21-5-1}{(1.)}, and the sum of an odd number of the characteristics \(B_1\), \(B_2\), \(\ldots\) \(B_\mu\) is the sum of an even number of the characteristics \(O\), \(B_1\), \(\ldots\) \(B_\mu\), including \(O\).

III. \emph{If any three characteristics of a system satisfy relation} \Go{en-q-F21-5-1}{(1.)}, \emph{and the system has an odd number of characteristics, then their sum and any two of the given characteristics satisfy the same relation.}

For if \(A_{2\lambda+1} = AA_1\ldots A_{2\lambda}\), then
\[B_{2\lambda+1} \equiv B_1\ldots B_{2\lambda}\text{ and }|B_\alpha, B_{2\lambda+1}| = |B_\alpha, B_1|+\cdots+|B_\alpha, B_\alpha|+\cdots+|B_\alpha, B_{2\lambda}| \equiv 1.\]

\NFolio{F21}{209}If any three of the characteristics \(A\), \(A_1\), \(\ldots\) \(A_\mu\) satisfy relation \Go{en-q-F21-5-1}{(1.)}, then \(AA_1\), \(\ldots\) \(AA_{\mu-1}\) are independent by II., and consequently, since there can be only \(2\varrho\) independent characteristics, we must have \(\mu-1 \leq 2\varrho\). A system of \(2\varrho+2\) characteristics \(A\), \(A_1\), \(\ldots\) \(A_{2\varrho+1}\) satisfying relations \Go{en-q-F21-5-1}{(1.)} is called a \emph{fundamental system}. Since there is at least one relation among \(2\varrho+1\) characteristics, \(AA_1\), \(\ldots\) \(AA_{2\varrho+1}\) cannot be independent. So by Theorem II. their sum must be \(O\).

IV. \emph{The sum of the \(2\varrho+2\) characteristics of a fundamental system is congruent to \(O\).}

Since there are at least two relations among \(2\varrho+2\) characteristics, and the sum of an even number of the characteristics \(A_\alpha\), other than the sum of them all, differs from \(O\), there must be a relation of the form \(AA_1\ldots A_{2\lambda} \equiv O\). Then \(A_{2\lambda+1}A_{2\lambda+2}\ldots A_{2\varrho+1} \equiv O\) as well. But no other sum of an odd number can vanish, since then a sum of an even number would vanish too. So any \(2\varrho+1\) of the \(2\varrho+2\) characteristics of a fundamental system include \(2\varrho\) independent ones, and any \(2\varrho+1\) such characteristics are essentially independent.

Using Theorems II. and III., we can determine the characteristics of a fundamental system one at a time. Choose \(A\) arbitrarily, which can be done in \(2^{2\varrho}\) ways, and then choose \(A_1\) distinct from \(A\), which can be done in \(2^{2\varrho}-1\) ways. Setting \(AA_\alpha = B_\alpha\), we can choose for \(B_2\) any of the \(2^{2\varrho-1}\) solutions of the congruence \(|B_1, X| \equiv 1\). Then \(B_3\) must satisfy the two congruences \(|B_1, X| \equiv 1\) and \(|B_2, X| \equiv 1\), which are independent, since by Theorem II. there is no relation between \(B_1\) and \(B_2\), and so have \(2^{2\varrho-2}\) solutions. One of these is \(B_1B_2\). This solution must be excluded if \(\varrho > 1\), so \(2^{2\varrho-2}-1\) values are admissible for \(B_3\). Then, by Theorem II., \(B_1\), \(B_2\), \(B_3\) are independent, and consequently the congruences \(|B_1, X| \equiv 1\), \(|B_2, X| \equiv 1\), \(|B_3, X| \equiv 1\) have \(2^{2\varrho-3}\) solutions, any of which can be chosen for \(B_4\). Then for \(B_5\) we can take any of the \(2^{2\varrho-4}\) solutions of the four independent congruences \(|B_1, X| \equiv 1\), \(\ldots\) \(|B_4, X| \equiv 1\), except for \(B_1B_2B_3B_4\) if \(\varrho > 2\), and so on. The first consequence is this:

V. \emph{If any three of \(\mu\) characteristics satisfy the relation \(|A,\penalty300  B,\penalty300  C| \equiv 1\), and if their sum does not vanish when \(\mu\) is even, then they can be completed to a fundamental system.}

\NFolio{F21}{210}It follows further that the number of fundamental systems is
\[\frac{2^{2\varrho}(2^{2\varrho}-1)2^{2\varrho-1}(2^{2\varrho-2}-1)2^{2\varrho-3}(2^{2\varrho-4}-1)\ldots2^3(2^2-1)2}{1\ldotp2\ldotp3\ldotp4\ldots2\varrho+2},\]
or\FA{q-F21-5-4}
\[2^{2\varrho}\frac{(2^{2\varrho}-1)(2^{2\varrho-2}-1)\ldots(2^2-1)2^{\varrho\varrho}}{1\ldotp2\ldotp3\ldots2\varrho+2}.\tag{4.}\]
A fundamental system is completely determined by \(2\varrho-1\) of its characteristics. A set of \(2\varrho-2\) characteristics linked by relations \Go{en-q-F21-5-1}{(1.)}, whose sum does not vanish, can be completed to a fundamental system in two ways; \(2\varrho-3\) can be completed in six ways. Two fundamental systems that have \(2\varrho-3\) characteristics in common always have a \((2\varrho-2)\)\textsuperscript{nd} characteristic in common as well. A set of \(2\varrho+2-\lambda\) characteristics linked by relations \Go{en-q-F21-5-1}{(1.)}, whose sum does not vanish if \(\lambda\) is even, can be completed to a fundamental system in
\[\frac{1\ldotp2\ldotp(2^2-1)2^3(2^4-1)\ldots(2^{\lambda-1}-\delta)}{1\ldotp2\ldotp3\ldotp4\ldotp5\ldots\lambda}\tag{5.}\]
ways, where \(\delta = 0\) or 1 according as \(\lambda\) is even or odd. For example, if \(A = O\), then \(B_1\), \(B_2\), \(\ldots\) \(B_{2\varrho+1}\) can be chosen in
\[\frac{(2^{2\varrho}-1)(2^{2\varrho-2}-1)\ldots(2^2-1)2^{\varrho\varrho}}{1\ldotp2\ldotp3\ldots2\varrho+1}\]
ways so that any two satisfy relation \Go{en-q-F21-5-3}{(3.)}.

The following consideration shows how to derive all the other fundamental systems from one of them: If \(A\), \(A_1\), \(\ldots\) \(A_{2\varrho+1}\) form a fundamental system, and if we denote by \(\sum\limits_\mu A\) a sum of \(\mu\) distinct characteristics among these \(2\varrho+2\), every characteristic can be represented in the form \(\sum\limits_\mu A\) in four ways, where \(\mu = 0,\penalty300  1,\penalty300  \ldots 2\varrho+2\). If \(AA_\alpha = B_\alpha\) \((\alpha = 1,\penalty300  2,\penalty300  \ldots 2\varrho+1)\), every characteristic can be put in the form \(\sum\limits_\mu B\) in two ways, where \(\mu = 0,\penalty300  1,\penalty300  \ldots 2\varrho+1\). One of the two representations contains \(B_1\), the other does not. So we can assume any solution of the congruences \(|B_1, X| \equiv 1\), \(|B_2, X| \equiv 1\), \(\ldots\) \(|B_\lambda, X| \equiv 1\) to be of the form \(X \equiv \sum\limits_\mu B = B_\alpha B_\beta B_\gamma\ldots\), where none of the indices \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots\) is 1. Since \(|B_1,\penalty300  B_\alpha B_\beta B_\gamma\ldots| = |B_1,\penalty300  B_\alpha|+|B_1,\penalty300  B_\beta|+|B_1,\penalty300  B_\gamma|+\cdots \equiv \mu\), \(\mu\) must be odd. Since \(|B_2,\penalty300  B_\alpha B_\beta\ldots| = |B_2,\penalty300  B_\alpha|+|B_2,\penalty300  B_\beta|+\cdots \equiv \mu-1\) or \(\mu\) according as one of the indices \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) is 2 or not, \NFolio{F21}{211}it follows further that none of the indices \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) can equal 2 or 3, and so on up to \(\lambda\). Thus the essential combinations of the characteristics \(B_{\lambda+1}\), \(B_{\lambda+2}\), \(\ldots\) \(B_{2\varrho+1}\) are all the solutions of those congruences. For \(A_{\lambda+1}\) we can therefore choose any essential combination of \(A_{\lambda+1}\), \(A_{\lambda+2}\), \(\ldots\) \(A_{2\varrho+1}\), except for the sum of them all when \(\lambda\) is even. From this the following theorem is easy to derive.

VI. \emph{If \(A\), \(B\), \(C\), \(D\) are four characteristics of a fundamental system, \(S\) is their sum, and we replace these four by \(SA\), \(SB\), \(SC\), \(SD\), leaving the others unchanged, we again get a fundamental system. By repeating this operation we can get all the others from a single fundamental system.}

To carry a given fundamental system into a particular other one in this way, we need only work with the characteristics that do not occur in both systems. More generally, if \(A_1\), \(A_2\), \(\ldots\) \(A_{2\lambda}\) are any \(2\lambda\) characteristics of a fundamental system, \(S\) is their sum, and we replace these \(2\lambda\) by \(SA_1\), \(SA_2\), \(\ldots\) \(SA_{2\lambda}\), leaving the others unchanged, we again get a fundamental system. (If the sum of all the odd characteristics is \(K\) in the old system and \(K'\) in the new one, then \(K' \equiv K+(\lambda-1)S\).)

If among the \(2\lambda+1\) characteristics \(A\), \(A_1\), \(\ldots\) \(A_{2\lambda}\) of a fundamental system there are \(\varkappa\) odd and \(\varkappa'\) even ones, then by formula \Go{en-q-F21-1-9}{(9.)}, \Go{en-F21-s1}{§ 1},
\[|AA_1\ldots A_{2\lambda}| \equiv \sum|A_\gamma|+\sum|A, A_\alpha, A_\beta| \equiv \varkappa+\frac{2\lambda(2\lambda-1)}{2},\]
and thus, since \(\varkappa+\varkappa' = 2\lambda+1\),
\[|AA_1\ldots A_{2\lambda}| \equiv \varkappa-\lambda \equiv \frac{\varkappa-\varkappa'+1}{2}.\tag{\(\alpha\).}\]
If there are \(\nu\) odd characteristics among the \(2\varrho+2\) characteristics \(A\), \(A_1\), \(\ldots\) \(A_{2\varrho+1}\), and \(K\) is their sum (or the sum of the \(2\varrho+2-\nu\) even ones), then \(KAA_1\ldots A_\lambda\) is a sum of \(\nu+\lambda+1\) characteristics, and so if \(\lambda \equiv \nu\) it is the sum of an odd number of distinct characteristics. If there are \(\varkappa\) odd and \(\varkappa'\) even characteristics among \(A\), \(A_1\), \(\ldots\) \(A_\lambda\), then \(KAA_1\ldots A_\lambda\) is congruent to a sum of \(\nu-\varkappa\) odd and \(\varkappa'\) even characteristics \(A_\alpha\), and consequently
\[|KAA_1\ldots A_\lambda| \equiv \frac{(\nu-\varkappa)-\varkappa'+1}{2} = \frac{\nu-\lambda}{2}\qquad(\lambda \equiv \nu).\]
\NFolio{F21}{212}To use this formula we must know the residue of \(\nu \pmod{4}\). The number of all characteristics is \(2^{2\varrho}\), and the number of essential combinations of the given \(2\varrho+2\) characteristics is \(2\ldotp2^{2\varrho}\). Since no characteristic occurs among them more than twice, every characteristic can be represented in two ways as an essential combination of the characteristics \(A_\alpha\). So if \(V\) runs through all these combinations, then \(\sum(V) = 2^{\varrho+1}\). If \(V = AA_1\ldots A_{2\lambda}\), then, as shown above, \((V) = (A)(A_1)\ldots(A_{2\lambda})(-1)^\lambda\), and hence
\[\begin{aligned}2i\sum(V) &= (1+i(A))(1+i(A_1))\ldots(1+i(A_{2\varrho+1}))-(1-i(A))(1-i(A_1)))\ldots(1-i(A_{2\varrho+1}))\\ &= (1-i)^\nu(1+i)^{2\varrho+2-\nu}-(1+i)^\nu(1-i)^{2\varrho+2-\nu} = 2^{\varrho+1}i^{\varrho-\nu+1}(1+(-1)^{\varrho-\nu}),\end{aligned}\]
so \(2 = i^{\varrho-\nu}(1+(-1)^{\varrho-\nu})\) and consequently\FA{q-F21-5-6}
\[\nu \equiv \varrho \pmod{4}.\tag{6.}\]

Accordingly,\FA{q-F21-5-7}
\[|KAA_1\ldots A_\lambda| \equiv \frac{\varrho-\lambda}{2},\qquad(\lambda \equiv \varrho).\tag{7.}\]
If \(\mu\) runs only through those numbers \(0,\penalty300  1,\penalty300  \ldots 2\varrho+2\) that are congruent to \(\varrho+1\), then \(\sum\limits_\mu A\), and likewise \(K+\sum\limits_\mu A\), represents every characteristic twice. If we keep only half of these forms, the expressions
\[K+\sum\limits_{\varrho-1}A,\quad K+\sum\limits_{\varrho-5}A,\quad K+\sum\limits_{\varrho-9}A,\quad\ldots\]
represent the
\[\binom{2\varrho+2}{\varrho-1}+\binom{2\varrho+2}{\varrho-5}+\binom{2\varrho+2}{\varrho-9}+\cdots = 2^{\varrho-1}(2^\varrho-1)\]
odd characteristics, and the expressions
\[K+\sum\limits_{\varrho+1}A,\quad K+\sum\limits_{\varrho-3}A,\quad K+\sum\limits_{\varrho-7}A,\quad\ldots,\]
if we leave out half of those of the first kind, represent the
\[\frac{1}{2}\binom{2\varrho+2}{\varrho+1}+\binom{2\varrho+2}{\varrho-3}+\binom{2\varrho+2}{\varrho-7}+\cdots = 2^{\varrho-1}(2^\varrho+1)\]
even characteristics.

The characteristic \(K\) can be defined by a system of \(2\varrho\) independent congruences. If \(\varrho\) is even, the characteristics \(KA_\alpha\) all have the same character, so \(|KA_\alpha| \equiv |KA|\), or\FA{q-F21-5-8}
\[|K, AA_\alpha| \equiv |A|+|A_\alpha|,\quad(\varrho \equiv 0),\quad(\alpha = 1, 2, \ldots 2\varrho).\tag{8.}\]
\NFolio{F21}{213}But if \(\varrho\) is odd, the characteristics \(KA_{2\varrho+1}A_\alpha\) \((\alpha < 2\varrho+1)\) all have the same character, so\FA{q-F21-5-9}
\[|K, AA_\alpha| \equiv |AA_\alpha|+1,\quad(\varrho \equiv 1),\quad(\alpha = 1, 2, \ldots 2\varrho).\tag{9.}\]
Since the \(2\varrho\) characteristics \(AA_\alpha\) are independent, there is no more than one characteristic \(K\) satisfying these conditions, and it must therefore be congruent to the sum of all the odd characteristics of the given fundamental system.

If \(C\) is an arbitrary characteristic, then by formula \Go{en-q-F21-1-7}{(7.)}, \Go{en-F21-s1}{§ 1}, \(CA\), \(CA_1\), \(\ldots\) \(CA_{2\varrho+1}\) likewise form a fundamental system, and one distinct from \(A\), \(A_1\), \(\ldots\) \(A_{2\varrho+1}\) if \(C\) differs from \(O\) and \(\varrho > 1\). For if \(CA \equiv A_1\) (and therefore \(CA_1 \equiv A\)) and \(CA_2 \equiv A_3\), then \(AA_1A_2A_3 \equiv O\). I call the \(2^{2\varrho}\) fundamental systems we get from one system by adding to its elements each of the \(2^{2\varrho}\) characteristics \(C\) in turn a \emph{complex} of fundamental systems. By \Go{en-q-F21-5-4}{(4.)}, the number of these complexes is\FA{q-F21-5-10}
\[\frac{(2^{2\varrho}-1)(2^{2\varrho-2}-1)\ldots(2^2-1)2^{\varrho\varrho}}{1\ldotp2\ldotp3\ldots2\varrho+2}.\tag{10.}\]
From congruences \Go{en-q-F21-5-8}{(8.)} it follows that
\[|CK, CACA_\alpha| \equiv |CA|+|CA_\alpha|,\]
and from congruences \Go{en-q-F21-5-9}{(9.)} that
\[|K, CACA_\alpha| \equiv |CACA_\alpha|+1.\]
The sum of all the odd characteristics of the fundamental system \(CA\), \(CA_1\), \(\ldots\) \(CA_{2\varrho+1}\) is therefore \(CK\) if \(\varrho\) is even, and \(K\) if \(\varrho\) is odd.

If \(\nu\) runs only through those numbers \(0,\penalty300  1,\penalty300  \ldots 2\varrho+2\) that satisfy the congruence \(\nu \equiv \varrho \pmod{4}\), then the expression \(K+\sum\limits_\nu A\) represents every characteristic, and each only once, as can easily be seen from the equation
\[\binom{2\varrho+2}{\varrho}+\binom{2\varrho+2}{\varrho+4}+\binom{2\varrho+2}{\varrho+8}+\cdots+\binom{2\varrho+2}{\varrho-4}+\binom{2\varrho+2}{\varrho-8}+\cdots = 2^{2\varrho}.\]
If
\[C = KAA_1\ldots A_{\nu-1}\]
and \(\nu \equiv \varrho \pmod{4}\), then by formula \Go{en-q-F21-5-7}{(7.)}
\[|CA_\alpha| \equiv 1,\quad(\alpha = 0, 1, \ldots \nu-1),\quad|CA_\beta| \equiv 0,\quad(\beta = \nu, \nu+1, \ldots 2\varrho+1).\]
So exactly \(\nu\) of the \(2\varrho+2\) characteristics \NFolio{F21}{214}\(CA_\gamma\) are odd. Thus if \(\nu\) is any number that is \(\leq 2\varrho+2\) and \(\equiv \varrho \pmod{4}\), then \(C\) can be chosen in \(\binom{2\varrho+2}{\nu}\) ways so that exactly \(\nu\) of the \(2\varrho+2\) characteristics \(CA_\gamma\) are odd. The number of fundamental systems that contain \(\nu\) odd and \(2\varrho+2-\nu\) even characteristics is therefore found by multiplying the number \Go{en-q-F21-5-10}{(10.)} of complexes by \(\binom{2\varrho+2}{\nu}\).

VII. \emph{In every fundamental system, the number of odd characteristics satisfies \(\nu \equiv \varrho \pmod{4}\). If \(\nu\) \((\leq 2\varrho+2)\) satisfies this condition, there are}
\[\frac{(2^{2\varrho}-1)(2^{2\varrho-2}-1)\ldots(2^2-1)2^{\varrho\varrho}}{1\ldotp2\ldotp3\ldots\nu\ldotp1\ldotp2\ldotp3\ldots2\varrho+2-\nu}\tag{11.}\]
\emph{fundamental systems containing exactly \(\nu\) odd characteristics}\Fn{If we count two fundamental systems, each containing exactly \(\nu\) odd characteristics, as distinct even when they differ only in the order of the \(\nu\) odd and the \(2\varrho+2-\nu\) even characteristics, then the number of distinct systems of this kind is\FA{q-F21-5-12}
\[(2^{2\varrho}-1)(2^{2\varrho-2}-1)\ldots(2^2-1)2^{\varrho\varrho}.\tag{12.}\]
It is easy to see \emph{a priori} that this number must be independent of \(\nu\). For since a transformation of the first order can carry a fundamental system with \(\nu\) odd characteristics into any other of the same kind, and can do so in only one way, the number \Go{en-q-F21-5-12}{(12.)} must equal the number of transformations of the first order that are distinct (mod. 2).}, \emph{and in every complex of fundamental systems there are \(\binom{2\varrho+2}{\nu}\) such systems.}

In particular, if \(\varrho\) is even, we can choose \(C\) in only one way (namely \(C = K\)) so that the \(2\varrho+2\) characteristics \(CA_\gamma\) are all even or all odd, according as \(\varrho \equiv 0\) or \(2 \pmod{4}\); if \(\varrho\) is odd, we can choose \(C\) in \(2\varrho+2\) ways so that among the characteristics \(CA_\gamma\) there are \(2\varrho+1\) even or \(2\varrho+1\) odd ones, according as \(\varrho \equiv 1\) or \(3 \pmod{4}\).

In the construction of a fundamental system set out above, we determined the individual characteristics one at a time without taking their characters into account. The following investigation supplements that derivation:

Let \(A\), \(A_1\), \(\ldots\) \(A_{\lambda-1}\) be \(\lambda\) characteristics satisfying relations \Go{en-q-F21-5-1}{(1.)}, whose sum, if \(\lambda\) is even, does not \NFolio{F21}{215}vanish. Let \(AA_\alpha = B_\alpha\), let \(\varepsilon\) be a given character, and let \(\varphi(\varepsilon)\) be the number of characteristics \(A_\lambda = AX\) that satisfy the equations
\[(B_\alpha, X) = -1,\quad(AX) = \varepsilon,\qquad(\alpha = 1, 2, \ldots \lambda-1).\]
Then
\[\varphi(1)+\varphi(-1) = 2^{2\varrho-\lambda+1}\]
and
\[2^{\lambda-1}(\varphi(1)-\varphi(-1)) = \sum(AR)(1-(B_1, R))(1-(B_2, R))\ldots(1-(B_{\lambda-1}, R)),\]
where \(R\) runs through all characteristics. Multiplying out, we find that any term of the product is
\[\begin{aligned}(-1)^\xi\sum(AR)(B_\alpha, R)(B_\beta, R)\cdots &= (-1)^\xi(A)(AB_\alpha B_\beta\ldots)\sum(AB_\alpha B_\beta\ldots R)\\ &= (-1)^\xi(A)(AB_\alpha B_\beta\ldots)2^\varrho,\end{aligned}\]
where \(\xi\) denotes the number of characteristics \(B_\alpha\), \(B_\beta\), \(\ldots\). But by relations \Go{en-q-F21-5-1}{(1.)}
\[(-1)^\xi(A)(AB_\alpha B_\beta\ldots) = (-1)^{\frac{\xi(\xi+1)}{2}}(A)^\xi(A_\alpha)(A_\beta)\ldots,\]
so if \(\xi\) is even this is \((-1)^{\frac{\xi}{2}}(A_\alpha)(A_\beta)\ldots\), and if \(\xi\) is odd,
\[(-1)^{\frac{\xi+1}{2}}(A)(A_\alpha)(A_\beta)\ldots:\]
in both cases, the product of an even number \((2\eta)\) of the characters \((A)\), \((A_1)\), \(\ldots\) \((A_{\lambda-1})\), multiplied by \((-1)^\eta\). But twice the sum of all these products is
\[\begin{aligned}&2\sum(-1)^\eta(A_\alpha)(A_\beta)\ldots\\ &= (1+i(A))(1+i(A_1))\ldots(1+i(A_{\lambda-1}))+(1-i(A))(1-i(A_1))\ldots(1-i(A_{\lambda-1})).\end{aligned}\]
If among the characteristics \(A\), \(A_1\), \(\ldots\) \(A_{\lambda-1}\) there are \(\varkappa\) odd and \(\lambda-\varkappa\) even ones, then this number equals
\[(1-i)^\varkappa(1+i)^{\lambda-\varkappa}+(1+i)^\varkappa(1-i)^{\lambda-\varkappa} = (1-i)^\lambda(i^\varkappa+i^{\lambda-\varkappa}).\]
Hence
\[\varphi(1)-\varphi(-1) = 2^{\varrho-\lambda}(1-i)^\lambda(i^\varkappa+i^{\lambda-\varkappa}),\]
and so\Fn{This formula covers a large part of the results that Mr. \emph{Weber} and Mr. \emph{Noether} developed for \(\varrho = 3\) and 4. It can also be found by completing \(A\), \(A_1\), \(\ldots\) \(A_{\lambda-1}\) in some particular way to a complete system \(A_\lambda\), \(A_{\lambda+1}\), \(\ldots\) \(A_{2\varrho+1}\). The solutions of equations \((A,\penalty300  A_\alpha,\penalty300  X) = -1\) \((\alpha = 1,\penalty300  2,\penalty300  \ldots \lambda-1)\) are then the essential combinations of the characteristics \(A_\lambda\), \(A_{\lambda+1}\), \(\ldots\) \(A_{2\varrho+1}\), and we can use formula (\(\alpha\).) to count how many of them are even or odd. A third method, more laborious, rests on simultaneously reducing the linear forms \(|B_\alpha, X|\) and the bilinear form \(|AX|\). Mr. \emph{Camille Jordan} used this method in analogous questions.}\NFolio{F21}{216}
\[\varphi(\varepsilon) = 2^{2\varrho-\lambda}+\varepsilon2^{\varrho-\lambda-1}(1-i)^\lambda(i^\varkappa+i^{\lambda-\varkappa}).\tag{13.}\]
If \(\lambda = 2\mu\) and \(\varkappa-\mu\) is odd, then
\[\varphi(\varepsilon) = 2^{\varrho-\mu}2^{\varrho-\mu}.\]
If \(\lambda = 2\mu\) and \(\varkappa-\mu\) is even, then
\[\varphi(\varepsilon) = 2^{\varrho-\mu}(2^{\varrho-\mu}+\varepsilon(-1)^{\frac{\varkappa-\mu}{2}}).\]
For \(\lambda = 0\), this number must be halved. If \(\lambda = 2\mu+1\), then
\[\varphi(\varepsilon) = 2^{\varrho-\mu-1}(2^{\varrho-\mu}+\varepsilon(-1)^{\frac{(\varkappa-\mu)(\varkappa-\mu-1)}{2}}).\]
In this case \((AA_1\ldots A_{\lambda-1}) = (-1)^{\varkappa-\mu}\). So if \(\varepsilon = (-1)^{\varkappa-\mu}\), then \(X = A_1\ldots A_{\lambda-1}\) satisfies the equations above. But this solution must be excluded if \(\lambda < 2\varrho+1\), so the number of admissible values for \(A_\lambda\) is only
\[\varphi(\varepsilon)-1 = (2^{\varrho-\mu}-(-1)^{\frac{(\varkappa-\mu)(\varkappa-\mu+1)}{2}})(2^{\varrho-\mu-1}+(-1)^{\frac{(\varkappa-\mu)(\varkappa-\mu+1)}{2}}).\]

The number \(\varphi(\varepsilon)\) is positive in general. By going through the cases in which it vanishes, we find that we can choose the characteristics of a fundamental system one at a time with prescribed characters if and only if the number \(\nu\) of odd characteristics satisfies condition \Go{en-q-F21-5-6}{(6.)}.

\Head{\SecMark{F21-s6}{§ 6. The Addition Theorem}§ 6. The Addition Theorem.}
Let a fundamental system of \(2\varrho+2\) characteristics \(A_1\), \(A_2\), \(\ldots\) \(A_{\varrho-3}\), \(B_1\), \(B_2\), \(\ldots\) \(B_{\varrho-3}\), \(H\), \(H_1\), \(\ldots\) \(H_7\) be given. Let \(P = O\), \(P_\nu = A_\nu B_\nu\) \((\nu = 1,\penalty300  2,\penalty300  \ldots \varrho-3)\),
\[r = 2^{\varrho-3},\tag{1.}\]
and let \(P_{\varrho-2}\), \(P_{\varrho-1}\), \(\ldots\) \(P_{r-1}\) be the combinations of these \(\varrho-3\) characteristics. Then \(P\), \(P_1\), \(\ldots\) \(P_{r-1}\) are distinct and form a group. We also have
\[|P_1, P_2| = |A_1B_1, A_2B_2| \equiv |A_1B_1, A_1A_2|+|A_1B_1, A_1B_2| \equiv 0,\]
and so
\[|P_1, P_2P_3| \equiv |P_1, P_2|+|P_1, P_3| \equiv 0,\]
as well. Thus any two of the \(r\) characteristics \(P_\alpha\) satisfy the relation\FA{q-F21-6-2}
\[|P_\alpha, P_\beta| \equiv 0,\quad\binom{P_\alpha}{P_\beta} = \binom{P_\beta}{P_\alpha}.\tag{2.}\]
\NFolio{F21}{217}In the same way we see that \(|H_\lambda H_\mu, P_\alpha| \equiv 0\), or
\[|H_\lambda, P_\alpha| \equiv |H_\mu, P_\alpha|.\tag{3.}\]
So the number \((H_\lambda, P_\alpha)\) is independent of \(\lambda\) and will therefore be denoted by \((H, P_\alpha)\) in what follows. I define the symbol \(\sqrt{P_\alpha}\) much as in \Go{en-F21-s2}{§ 2}: I choose \(\sqrt{P} = 1\) and choose \(\sqrt{P_1}\), \(\ldots\) \(\sqrt{P_{\varrho-3}}\) arbitrarily, which can be done in \(2^{\varrho-3} = r\) ways, and choose the remaining signs so that for all pairs \(\alpha\), \(\beta\) of the numbers from 0 to \(r-1\) we have
\[\sqrt{P_\alpha P_\beta} = \sqrt{P_\alpha}\sqrt{P_\beta}\binom{P_\beta}{P_\alpha}.\tag{4.}\]
Let \(K\) be the sum of all the odd characteristics of the given fundamental system, and let
\[G = KA_1A_2\ldots A_{\varrho-3}.\tag{5.}\]
Then \(GP_1 \equiv KB_1A_2\ldots A_{\varrho-3}\), \(GP_1P_2 \equiv KB_1B_2A_3\ldots A_{\varrho-3}\), and so on, so the characteristics \(GP_\alpha\) are all sums of \(\varrho-3\) characteristics of the fundamental system, increased by \(K\), and by \Go{en-q-F21-5-7}{(7.)}, \Go{en-F21-s5}{§ 5}, are therefore all even. Consequently \(GP_\alpha H_\lambda H_\lambda \equiv GP_\alpha\) is also even, whereas if \(\lambda\) differs from \(\mu\), \(GP_\alpha H_\lambda H_\mu\) is a sum of \(\varrho-1\) characteristics of the fundamental system, increased by \(K\), and is therefore odd.

We now see, as in \Go{en-F21-s3}{§ 3}, that it is possible to choose \(2^\varrho+1\) quantities \(a\) and \(b_{\lambda\alpha}\) \((\alpha = 0,\penalty300  1,\penalty300  \ldots r-1;\ \lambda = 0,\penalty300  1,\penalty300  \ldots 7)\), independent of \(u\) and not all zero, such that
\[a\vartheta[G](u-v)(u+v+w) = \sum\limits_{\lambda,\alpha}b_{\lambda\alpha}\vartheta[GH_\lambda P_\alpha](u)(u+w).\]
Substituting \(u = H_\mu P_\beta\) gives the equations for determining the constants:
\[a\binom{H_\mu}{P_\beta}\vartheta[GH_\mu P_\beta](v)(v+w) = \sum\limits_\alpha b_{\mu\alpha}(G, H_\mu)\binom{H_\mu}{P_\alpha}\binom{P_\beta}{P_\alpha}\vartheta[GP_\alpha P_\beta](0)(w).\]
If we set
\[b_{\lambda\alpha} = (G, H_\lambda)\binom{H_\lambda}{P_\alpha}a_{\lambda\alpha},\]
then
\[a\vartheta[G](u-v)(u+v+w) = \sum\limits_{\lambda,\alpha}a_{\lambda\alpha}(G, H_\lambda)\binom{H_\lambda}{P_\alpha}\vartheta[GH_\lambda P_\alpha](u)(u+w),\tag{\(\alpha\).}\]
where, for a given value of \(\lambda\), the ratios of the \(r+1\) coefficients \(a\), \(a_{\lambda\alpha}\) satisfy the \(r\) homogeneous linear equations
\[a\binom{H_\lambda}{P_\beta}\vartheta[GH_\lambda P_\beta](v)(v+w) = \sum\limits_\alpha a_{\lambda\alpha}\binom{P_\beta}{P_\alpha}\vartheta[GP_\alpha P_\beta](0)(w)\]
\NFolio{F21}{218}\Fn{Mr. \emph{Stahl} observes (this Journal, vol. 88, p. 127) that in the system of equations for the quantities \(b_{\lambda\alpha}\) the coefficient of \(b_{\lambda\alpha}\) in the \(\beta\)\textsuperscript{th} equation and that of \(b_{\lambda\beta}\) in the \(\alpha\)\textsuperscript{th} equation are equal up to sign. By formula \Go{en-q-F21-6-2}{(2.)}, our substitution of the quantities \(a_{\lambda\alpha}\) for the quantities \(b_{\lambda\alpha}\) has turned this system of equations into a symmetric one.}. If we multiply by \(\sqrt{P_\beta}\) and sum over \(\beta\) from 0 to \(r-1\), we get, as in \Go{en-F21-s3}{§ 3},
\[\begin{aligned}a\sum\limits_\beta\binom{H_\lambda}{P_\beta}\sqrt{P_\beta}\vartheta[GH_\lambda P_\beta](v)(v+w) &= \sum\limits_{\alpha,\beta}a_{\lambda\alpha}\binom{P_\beta}{P_\alpha}\sqrt{P_\beta}\vartheta[GP_\alpha P_\beta](0)(w)\\ &= \left(\sum\limits_\alpha\frac{a_{\lambda\alpha}}{\sqrt{P_\alpha}}\right)(\sum\limits_\gamma\sqrt{P_\gamma}\vartheta[GP_\gamma](0)(w)),\end{aligned}\]
and so
\[\sum\limits_\alpha\frac{a_{\lambda\alpha}}{\sqrt{P_\alpha}} = a\frac{\sum\limits_\beta\binom{H_\lambda}{P_\beta}\sqrt{P_\beta}\vartheta[GH_\lambda P_\beta](v)(v+w)}{\sum\limits_\gamma\sqrt{P_\gamma}\vartheta[GP_\gamma](0)(w)}.\tag{\(\beta\).}\]
Let us first draw a consequence from this formula. If we increase \(u\) by \(P_\varkappa\) in equation (\(\alpha\).), we get
\[a\vartheta[GP_\varkappa](u-v)(u+v+w) = \sum\limits_{\lambda,\alpha}a_{\lambda\alpha}(G, H_\lambda)\binom{H_\lambda}{P_\alpha}\binom{P_\varkappa}{H_\lambda P_\alpha}\vartheta[GH_\lambda P_\alpha P_\varkappa](u)(u+w).\]
Multiplying by \(\sqrt{P_\varkappa}\) and by
\[(H, P_\varkappa) = (H_\lambda, P_\varkappa) = \binom{H_\lambda}{P_\varkappa}\binom{P_\varkappa}{H_\lambda}\]
and summing over \(\varkappa\) from 0 to \(r-1\), we find
\[\begin{aligned}&a\sum\limits_\varkappa(H, P_\varkappa)\sqrt{P_\varkappa}\vartheta[GP_\varkappa](u-v)(u+v+w)\\ &= \sum\limits_{\lambda,\alpha,\varkappa}a_{\lambda\alpha}(G, H_\lambda)\binom{H_\lambda}{P_\alpha P_\varkappa}\binom{P_\varkappa}{P_\alpha}\sqrt{P_\varkappa}\vartheta[GH_\lambda P_\alpha P_\varkappa](u)(u+w).\end{aligned}\]
If we replace \(P_\varkappa\) on the right-hand side of this equation by \(P_\varkappa P_\alpha\) (cf. \Go{en-F21-s3}{§ 3}), it becomes
\[\begin{aligned}&\sum a_{\lambda\alpha}(G, H_\lambda)\binom{H_\lambda}{P_\varkappa}(P_\alpha)\sqrt{P_\varkappa}\sqrt{P_\alpha}\vartheta[GH_\lambda P_\varkappa](u)(u+w)\\ &= \sum\limits_\lambda(G, H_\lambda)\left[\sum\limits_\alpha\frac{a_{\lambda\alpha}}{\sqrt{P_\alpha}}\right]\left[\sum\limits_\varkappa\binom{H_\lambda}{P_\varkappa}\sqrt{P_\varkappa}\vartheta[GH_\lambda P_\varkappa](u)(u+w)\right].\end{aligned}\]

Substituting the value from equation (\(\beta\).) for \(\sum\frac{a_{\lambda\alpha}}{\sqrt{P_\alpha}}\), we find\FA{q-F21-6-6}
\[\left\{\begin{aligned}&[\sum\limits_\alpha(H, P_\alpha)\sqrt{P_\alpha}\vartheta[GP_\alpha](u-v)(u+v+w)][\sum\limits_\beta\sqrt{P_\beta}\vartheta[GP_\beta](0)(w)]\\ &= \sum\limits_\lambda(G, H_\lambda)\left[\sum\limits_\alpha\binom{H_\lambda}{P_\alpha}\sqrt{P_\alpha}\vartheta[GH_\lambda P_\alpha](u)(u+w)\right]\left[\sum\limits_\beta\binom{H_\lambda}{P_\beta}\sqrt{P_\beta}\vartheta[GH_\lambda P_\beta](v)(v+w)\right].\end{aligned}\right.\tag{6.}\]

\NFolio{F21}{219}As in \Go{en-F21-s3}{§ 3}, equation (\(\beta\).) also gives
\[ra_{\lambda\alpha} = a\mathrm{S}\sqrt{P_\alpha}\frac{\sum\limits_\beta\binom{H_\lambda}{P_\beta}\sqrt{P_\beta}\vartheta[GH_\lambda P_\beta](v)(v+w)}{\sum\limits_\gamma\sqrt{P_\gamma}\vartheta[GP_\gamma](0)(w)},\]
where the summation index \(\mathrm{S}\) refers to the \(r\) different choices of signs for the roots \(\sqrt{P_1}\), \(\ldots\) \(\sqrt{P_{\varrho-3}}\). Thus we get
\[\left\{\begin{aligned}&2^{\varrho-3}\vartheta[G](u-v)(u+v+w)\\ &= \mathrm{S}\frac{\sum\limits_{\lambda,\alpha,\beta}(G, H_\lambda)\binom{H_\lambda}{P_\alpha P_\beta}\sqrt{P_\alpha}\sqrt{P_\beta}\vartheta[GH_\lambda P_\alpha](u)(u+w)\vartheta[GH_\lambda P_\beta](v)(v+w)}{\sum\limits_\gamma\sqrt{P_\gamma}\vartheta[GP_\gamma](0)(w)}.\end{aligned}\right.\tag{7.}\]

If we increase \(u\) by \(P_\varkappa\), we find, as in \Go{en-F21-s3}{§ 3},\FA{q-F21-6-8}
\[\left\{\begin{aligned}&2^{\varrho-3}(H, P_\varkappa)\vartheta[GP_\varkappa](u-v)(u+v+w)\\ &= \mathrm{S}\frac{1}{\sqrt{P_\varkappa}}\frac{\sum\limits_{\lambda,\alpha,\beta}(G, H_\lambda)\binom{H_\lambda}{P_\alpha P_\beta}\sqrt{P_\alpha}\sqrt{P_\beta}\vartheta[GH_\lambda P_\alpha](u)(u+w)\vartheta[GH_\lambda P_\beta](v)(v+w)}{\sum\limits_\gamma\sqrt{P_\gamma}\vartheta[GP_\gamma](0)(w)}.\end{aligned}\right.\tag{8.}\]

If we multiply both sides by \((P_\varkappa)\vartheta[GP_\varkappa](0)(w)\) and sum over \(\varkappa\) from 0 to \(r-1\), then in each term of the sum \(\mathrm{S}\) the denominator \(\sum\sqrt{P_\gamma}\vartheta[GP_\gamma](0)(w)\) cancels against the new factor in the numerator. Moreover, since \(\mathrm{S}\sqrt{P_\alpha}\sqrt{P_\beta} = 0\) if \(\alpha\) differs from \(\beta\), whereas \(\mathrm{S}\sqrt{P_\alpha}\sqrt{P_\alpha} = r(P_\alpha)\), we get the equation\FA{q-F21-6-9}
\[\left\{\begin{aligned}&\sum\limits_\alpha(H, P_\alpha)(P_\alpha)\vartheta[GP_\alpha](0)(w)(u-v)(u+v+w)\\ &= \sum\limits_{\lambda,\alpha}(G, H_\lambda)(P_\alpha)\vartheta[GH_\lambda P_\alpha](u)(u+w)(v)(v+w).\end{aligned}\right.\tag{9.}\]
The three equations \Go{en-q-F21-6-6}{(6.)}, \Go{en-q-F21-6-8}{(8.)}, and \Go{en-q-F21-6-9}{(9.)} are essentially identical; it is easy to derive the other two from any one of them. If we replace \(v\) and \(w\) by \(-v\) and \(v+w\), relation \Go{en-q-F21-6-9}{(9.)} takes the form\FA{q-F21-6-10}
\[\left\{\begin{aligned}&\sum\limits_\alpha(H, P_\alpha)(P_\alpha)\vartheta[GP_\alpha](0)(v+w)(w+u)(u+v)\\ &= \sum\limits_{\lambda,\alpha}(H_\lambda P_\alpha)\vartheta[GH_\lambda P_\alpha](u)(v)(w)(u+v+w).\end{aligned}\right.\tag{10.}\]

If, for example, for \(\varrho = 4\) the characteristics \(A\), \(B\), \(H\), \(H_1\), \(\ldots\) \(H_7\) form a fundamental system, and if \(K\) is the sum of its odd characteristics, then\FA{q-F21-6-11}
\[\left\{\begin{aligned}&\vartheta[KA](0)(v+w)(w+u)(u+v)-(AB)\vartheta[KB](0)(v+w)(w+u)(u+v)\\ &= \sum\limits_\lambda(AH_\lambda)\vartheta[KH_\lambda](u)(v)(w)(u+v+w)+(BH_\lambda)\vartheta[KABH_\lambda](u)(v)(w)(u+v+w),\end{aligned}\right.\tag{11.}\]
\NFolio{F21}{220}or, if we increase each of the three arguments \(u\), \(v\), \(w\) by \(A\),
\[\left\{\begin{aligned}&(A)\vartheta[KA](0)(v+w)(w+u)(u+v)-(B)\vartheta[KB](0)(v+w)(w+u)(u+v)\\ &= \sum\limits_\lambda(H_\lambda)[(A)\vartheta[KAH_\lambda](u)(v)(w)(u+v+w)-(B)\vartheta[KBH_\lambda](u)(v)(w)(u+v+w)].\end{aligned}\right.\tag{12.}\]

The characteristics \(KA\), \(KB\), \(KH_\lambda\) are even, and the characteristics \(KABH_\lambda\) are odd. If we therefore set \(w = 0\) and \(B = H_8\) in \Go{en-q-F21-6-11}{(11.)}, we get
\[\vartheta[KA](0)(u)(v)(u+v) = \sum\limits_\lambda{}_0^8(AH_\lambda)\vartheta[KH_\lambda](0)(u)(v)(u+v),\]
or, put another way:

\emph{If \(G\), \(G_1\), \(\ldots\) \(G_9\) form a fundamental system of ten even characteristics, then}
\[\sum\limits_\lambda{}_0^9[G, G_\lambda]\vartheta[G_\lambda](0)(u)(v)(u+v) = 0.\tag{13.}\]

Here, if \(\lambda\) differs from 0, \([G,\penalty300  G_\lambda] = (G,\penalty300  G_\lambda)\), whereas \([G, G] = -1\); that is, \([G_\beta,\penalty300  G_\gamma][G_\gamma,\penalty300  G_\alpha][G_\alpha,\penalty300  G_\beta] = -1\) even if \(\alpha\), \(\beta\), \(\gamma\) are not all distinct.

If we set \(v = 0\), we find
\[\sum\limits_\lambda{}_0^9[G, G_\lambda]\vartheta^2[G_\lambda](0)(u) = 0.\tag{14.}\]
But if we set \(v = H = GG_1\ldots G_5\), we get (\emph{Noether}, loc. cit., p. 290)
\[\sum\limits_\lambda{}_0^5\binom{G_\lambda}{H}\vartheta[G_\lambda](0)(u)\vartheta[HG_\lambda](0)(u) = 0.\tag{15.}\]
For \(HG_\lambda\) is even if \(\lambda = 0,\penalty300  1,\penalty300  \ldots 5\), and odd if \(\lambda = 6,\penalty300  7,\penalty300  8,\penalty300  9\).

In this formula \(G\), \(G_1\), \(\ldots\) \(G_5\) are any six even characteristics such that the sum of any three is odd and their sum \(H\) differs from \(O\).

Apart from the system of characteristics treated here, there are two others for which similar formulas can be developed. For the first, if \(A_1\), \(\ldots\) \(A_{\varrho-2}\), \(B_1\), \(\ldots\) \(B_{\varrho-2}\), \(H\), \(H_1\), \(H_2\), \(L\), \(M\), \(N\) form a fundamental system, set \(G = KLMNA_1\ldots A_{\varrho-2}\), \(H_3 = HH_1H_2\), \(P_\nu = A_\nu B_\nu\); for the other, if \(A_1\), \(\ldots\) \(A_{\varrho-1}\), \(B_1\), \(\ldots\) \(B_{\varrho-1}\), \(H\), \(H_1\), \(L\), \(M\) form a fundamental system, set \(G = KLMA_1\ldots A_{\varrho-1}\), \(P_\nu = A_\nu B_\nu\). Formulas \Go{en-q-F21-6-6}{(6.)} to \Go{en-q-F21-6-10}{(10.)} hold for the first system when \(\lambda\) runs from 0 to 3 and \(\alpha\), \(\beta\) from 0 to \(2^{\varrho-2}-1\), and for the second when \(\lambda\) runs from 0 to 1 and \(\alpha\), \(\beta\) from 0 to \(2^{\varrho-1}-1\).

Zurich, February 1880.

\UnitStart{F22}{1}{1880e. Leibniz's Series}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 89 (1880), pp.~262–264}
\NFolio{F22}{262}\ChapTitle{On Leibniz's Series}
\Center{(By Mr. \emph{G. Frobenius} in Zurich.)}
\ShortRule
From the series expansion
\[1-x+x^2-x^3+x^4-\cdots = \frac{1}{1+x}\]
one infers the equation (cf. \emph{Raabe,} this Journal vol. 15, p. 356)
\[1-1+1-1+1-\cdots = \frac{1}{2}.\]
As is well known, \emph{Leibniz (Epistola ad Christ. Wolfium circa scientiam infiniti \textup{[Letter to Christian Wolff on the Science of the Infinite]}; acta erud. Lips. suppl. tom. V)} tried to explain the paradox in it as follows: The sum of the first \(n\) terms of this series is equal to \(0\) or \(1\), according as \(n\) is even or odd. Since it is hence just as probable that the sum of the infinite series is \(0\) as that it is \(1\), its value is equal to the arithmetic mean of \(0\) and \(1\) \emph{(cum ratio nulla sit pro paritate magis aut imparitate adeoque pro prodeunte \(0\) magis quam pro \(1\), fit admirabili naturae ingenio, ut transitu a finito ad infinitum simul fiat transitus a disjunctivo (iam cessante) ad unum (quod superest) positivum, inter disiunctiva medium)} [since there is no more reason for even than for odd, and so for 0 to come out rather than 1, it happens by an admirable device of nature that in the passage from the finite to the infinite there is at the same time a passage from the disjunctive (which now ceases) to the one positive value (which remains), the mean between the alternatives]. \emph{Leibniz} thus asserts, though without proof \emph{(hoc argumentandi genus, etsi Metaphysicum magis quam Mathematicum videatur, tamen firmum est)} [this kind of argument, although it may seem more metaphysical than mathematical, is nevertheless sound], the following theorem, a generalization of a well-known theorem of \emph{Abel} (this Journal vol. 1, p. 314):

\emph{If \(s_n=a_0+a_1+\cdots+a_n\), and if \(\frac{s_0+s_1+\cdots+s_{n-1}}{n}\) approaches a definite finite limit \(M\) as \(n\) increases, then the series \(a_0+a_1x+a_2x^2+\cdots\) is convergent for the values of \(x\) between \(-1\) and \(+1\), and the function it represents approaches the value \(M\) as its limit when \(x\), constantly increasing, converges to \(1\).}

The symbols used here all denote real quantities. The hypothesis made in the theorem has the following meaning: If \(\varepsilon\) is an arbitrarily small (positive) quantity different from zero, then one can choose \(n\) so \NFolio{F22}{263}large that the expressions
\[\frac{s_0+s_1+\cdots+s_{n+k-1}}{n+k}-M=\varepsilon_k \qquad (k=0,\ 1,\ 2,\ \ldots)\]
are all smaller than \(\varepsilon\) in absolute value. Since consequently
\[s_{n+k}=M+(n+k+1)\varepsilon_{k+1}-(n+k)\varepsilon_k \qquad (k=0,\ 1,\ 2,\ \ldots),\]
\[\FA{q-F22-0-1}\mathopen{}a_{n+k}=(n+k+1)\varepsilon_{k+1}-2(n+k)\varepsilon_k+(n+k-1)\varepsilon_{k-1} \qquad (k=1,\ 2,\ \ldots),\tag{1.}\]
and hence \(a_{n+k}<4\varepsilon(n+k)\), the series \(a_0+a_1x+a_2x^2+\cdots\) is convergent for the values of \(x\) between \(-1\) and \(+1\). If for the values of \(x\) between \(0\) and \(1\), the upper limit excluded, one sets
\[F(x)=a_0+a_1x+a_2x^2+\cdots=\lim(a_0+a_1x+\cdots+a_{n+k}x^{n+k}), \qquad (k=\infty), \tag{2.}\]
then with the help of the relations \Go{en-q-F22-0-1}{(1.)} and
\[s_n=a_0+a_1+\cdots+a_n=M+(n+1)\varepsilon_1-n\varepsilon_0\]
one gets the equation
\[\begin{gathered} F(x)=\lim\{M+(n+1)\varepsilon_1-n\varepsilon_0-a_0-a_1-\cdots-a_n+a_0+a_1x+\cdots+a_nx^n \\ +((n+2)\varepsilon_2-2(n+1)\varepsilon_1+n\varepsilon_0)x^{n+1}+((n+3)\varepsilon_3-2(n+2)\varepsilon_2+(n+1)\varepsilon_1)x^{n+2}+\cdots \\ \cdots+((n+k+1)\varepsilon_{k+1}-2(n+k)\varepsilon_k+(n+k-1)\varepsilon_{k-1})x^{n+k}\}, \end{gathered}\]
or, if one sets
\[G(x)=a_1x+\cdots+a_nx^n-a_1-\cdots-a_n-n\varepsilon_0(1-x^{n+1})+(n+1)\varepsilon_1(1-x^n),\tag{3.}\]
\[\begin{gathered} F(x)=M+G(x)+\lim\{(n+1)\varepsilon_1(x^n-2x^{n+1}+x^{n+2}) \\ +(n+2)\varepsilon_2(x^{n+1}-2x^{n+2}+x^{n+3})+\cdots+(n+k)\varepsilon_k(x^{n+k-1}-2x^{n+k}+x^{n+k+1})\} \\ +\lim\{(n+k+1)\varepsilon_{k+1}x^{n+k}-(n+k)\varepsilon_kx^{n+k+1}\}. \end{gathered}\]
Since \(x<1\), the last part approaches the limit \(0\) as \(k\) increases, and hence, if one sets
\[R=(1-x)^2((n+1)\varepsilon_1x^n+(n+2)\varepsilon_2x^{n+1}+(n+3)\varepsilon_3x^{n+2}+\cdots),\tag{4.}\]
\[\FA{q-F22-0-5}\mathopen{}F(x)=M+G(x)+R. \tag{5.}\]
Since the quantities \(\varepsilon_k\) are all smaller than \(\varepsilon\), we have in absolute value
\[\begin{aligned} R &< \varepsilon(1-x)^2((n+1)x^n+(n+2)x^{n+1}+\cdots) \\ &< \varepsilon(1-x)^2(1+2x+3x^2+\cdots+(n+1)x^n+(n+2)x^{n+1}+\cdots)=\varepsilon, \end{aligned}\]
and so\FA{q-F22-0-6}
\[R<\varepsilon. \tag{6.}\]
\NFolio{F22}{264}Since the polynomial \(G(x)\) vanishes for \(x=1\), it approaches the limit \(0\) continuously when \(x\) converges to \(1\). Combined with this remark, the relations \Go{en-q-F22-0-5}{(5.)} and \Go{en-q-F22-0-6}{(6.)} show that \(F(x)\) approaches the limit \(M\) when \(x\) converges to \(1\). For this assertion has the following meaning: If \(\beta\) is an arbitrarily given (positive) quantity different from zero, then one can determine a quantity \(\alpha\) such that for all values of \(x\) that differ from \(1\) by less than \(\alpha\) (\(1\) itself excluded), \(F(x)\) differs from \(M\) by less than \(\beta\). To see this, split \(\beta\) into two positive parts \(\delta\) and \(\varepsilon\), different from zero. For the value \(\varepsilon\), find the (finite) integer \(n\) in the way indicated above. Now determine \(\alpha\) such that for all values of \(x\) that differ from \(1\) by less than \(\alpha\), the polynomial \(G(x)\) of degree \((n+1)\) (which converges continuously to zero) is \(<\delta\) in absolute value. Then \(F(x)-M=G(x)+R<\delta+\varepsilon=\beta\). The theorem proved in this way can also be stated as follows:

\emph{If \(s_n\) is a quantity depending on \(n\), and if \(\frac{s_0+s_1+\cdots+s_{n-1}}{n}\) approaches a definite finite limit as \(n\) increases, then}
\[(1-x)(s_0+s_1x+s_2x^2+\cdots)\]
\emph{when \(x\), constantly increasing, converges to \(1\), approaches the same limit.}

Zurich, October 1879.

\UnitStart{F23}{1}{1881. Convergents of Power Series}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 90 (1881), pp.~1–17}
\NFolio{F23}{1}\ChapTitle{On Relations between the Convergents of Power Series}
\Center{(By Mr. \emph{G. Frobenius} in Zurich.)}
\ShortRule
The problem of finding a rational function whose numerator and denominator have prescribed degrees, and which agrees with a given function at as many as possible of a set of given values of the variable, was first solved by \emph{Cauchy} (Analyse alg. p. 528) and later treated in more detail by \emph{Jacobi} (this Journal, vol. 30, p. 127), who showed how to express the numerator and denominator in determinant form in a great many ways. He did not, however, go into the relations between several such fractions whose numerators and denominators have different degrees. I will briefly bring together the most important relations of this kind, but for simplicity I will confine myself to the case in which the given values of the variable all coincide. (\emph{Jacobi}, loc. cit. p. 149; cf. also \emph{Kronecker}, Monatsber. d. Berliner Ak. 1878, p. 97.)

\Head{\SecMark{F23-s1}{§ 1. On the convergents of power series}§ 1.}
\Head{On the convergents of power series.}
Given a series in ascending powers of the variable \(x\),\FA{q-F23-1-1}
\[y = a_0+a_1x+a_2x^2+\cdots\tag{1.}\]
we can determine two polynomials that do not vanish identically and whose degrees do not exceed \(\alpha\) and \(\beta\),
\[T = t_0+t_1x+\cdots+t_\alpha x^\alpha, \quad U = u_0+u_1x+\cdots+u_\beta x^\beta,\]
so that the expansion of\FA{q-F23-1-2}
\[yU-T = V\tag{2.}\]
does not begin until the \((\alpha+\beta+1)\)\textsuperscript{th} power of \(x\). For the stated requirement gives us the equations\NFolio{F23}{2}\FA{q-F23-1-3}
\[0 = a_{\nu+\alpha}u_0+a_{\nu+\alpha-1}u_1+\cdots+a_{\nu+\alpha-\beta}u_\beta \qquad (\nu = 1, 2, \ldots \beta), \tag{3.}\]
for the coefficients of \(U\), with \(a_{-1} = a_{-2} = \cdots = 0\) here, as throughout what follows. And these \(\beta\) homogeneous linear equations in \(\beta+1\) unknowns can always be satisfied by values of the unknowns that are not all zero. The coefficients of \(T\) are then
\[t_\mu = a_\mu u_0+a_{\mu-1}u_1+\cdots+a_0u_\mu \qquad (\mu = 0, 1, \ldots \alpha).\]

If the determinants of the \(\beta\)\textsuperscript{th} order that can be formed from the coefficients of equations \Go{en-q-F23-1-3}{(3.)} do not all vanish, then the relations just derived completely determine the ratios of the quantities \(u_\nu\), and hence the functions \(T\), \(U\), \(V\) up to a constant factor. If, however, these determinants all vanish, then the conditions are satisfied by all linear combinations of several independent functions \(U\), each of which has a corresponding function \(T\) and a corresponding function \(V\). But whichever of these functions \(U\) we choose, the ratios \(T:U:V\) are always the same. For from two equations of the form \Go{en-q-F23-1-2}{(2.)}, \(Uy-T = V\) and \(U'y-T' = V'\), it follows that \(TU'-T'U = UV'-U'V\). Since the expansion of the left-hand side in ascending powers of \(x\) ends with the \((\alpha+\beta)\)\textsuperscript{th} power, while that of the right-hand side begins with the \((\alpha+\beta+1)\)\textsuperscript{th}, both sides are zero, and hence \(T:U:V = T':U':V'\).

We now set
\[c_{\alpha\beta} = \begin{vmatrix} a_{\alpha-\beta+1} & a_{\alpha-\beta+2} & \ldots & a_\alpha \\ a_{\alpha-\beta+2} & a_{\alpha-\beta+3} & \ldots & a_{\alpha+1} \\ \dots & \dots & \dots & \dots \\ a_\alpha & a_{\alpha+1} & \ldots & a_{\alpha+\beta-1} \end{vmatrix}, \tag{4.}\]
\[\FA{q-F23-1-5}\mathopen{}T_{\alpha\beta} = \begin{vmatrix} a_{\alpha-\beta+1} & a_{\alpha-\beta+2} & \ldots & a_\alpha & a_{\alpha-\beta}x^\alpha+a_{\alpha-\beta-1}x^{\alpha-1}+\cdots \\ a_{\alpha-\beta+2} & a_{\alpha-\beta+3} & \ldots & a_{\alpha+1} & a_{\alpha-\beta+1}x^\alpha+a_{\alpha-\beta}x^{\alpha-1}+\cdots \\ \dots & \dots & \dots & \dots & \dots \\ a_{\alpha+1} & a_{\alpha+2} & \ldots & a_{\alpha+\beta} & a_\alpha x^\alpha+a_{\alpha-1}x^{\alpha-1}+\cdots \end{vmatrix}, \tag{5.}\]
\[\FA{q-F23-1-6}\mathopen{}U_{\alpha\beta} = \begin{vmatrix} a_{\alpha-\beta+1} & a_{\alpha-\beta+2} & \ldots & a_\alpha & x^\beta \\ a_{\alpha-\beta+2} & a_{\alpha-\beta+3} & \ldots & a_{\alpha+1} & x^{\beta-1} \\ \dots & \dots & \dots & \dots & \dots \\ a_{\alpha+1} & a_{\alpha+2} & \ldots & a_{\alpha+\beta} & 1 \end{vmatrix}, \tag{6.}\]\NFolio{F23}{3}\FA{q-F23-1-7}
\[V_{\alpha\beta} = \begin{vmatrix} a_{\alpha-\beta+1} & a_{\alpha-\beta+2} & \ldots & a_\alpha & a_{\alpha+1}x^{\alpha+\beta+1}+a_{\alpha+2}x^{\alpha+\beta+2}+\cdots \\ a_{\alpha-\beta+2} & a_{\alpha-\beta+3} & \ldots & a_{\alpha+1} & a_{\alpha+2}x^{\alpha+\beta+1}+a_{\alpha+3}x^{\alpha+\beta+2}+\cdots \\ \dots & \dots & \dots & \dots & \dots \\ a_{\alpha+1} & a_{\alpha+2} & \ldots & a_{\alpha+\beta} & a_{\alpha+\beta+1}x^{\alpha+\beta+1}+a_{\alpha+\beta+2}x^{\alpha+\beta+2}+\cdots \end{vmatrix}, \tag{7.}\]
and hence, in particular,\FA{q-F23-1-8}
\[\left\{\begin{aligned} & T_{\alpha 0} = a_\alpha x^\alpha+a_{\alpha-1}x^{\alpha-1}+\cdots+a_0, \quad V_{\alpha 0} = a_{\alpha+1}x^{\alpha+1}+a_{\alpha+2}x^{\alpha+2}+\cdots, \\ & U_{\alpha 0} = 1, \quad U_{\alpha 1} = a_\alpha-a_{\alpha+1}x, \\ & c_{\alpha 0} = 1, \quad c_{\alpha 1} = a_\alpha, \quad c_{0\beta} = (-1)^{\frac{\beta(\beta-1)}{2}}a_0^\beta, \quad T_{0\beta} = (-1)^{\frac{\beta(\beta-1)}{2}}a_0^{\beta+1}. \end{aligned}\right. \tag{8.}\]
Then the functions \(T = T_{\alpha\beta}\), \(U = U_{\alpha\beta}\), \(V = V_{\alpha\beta}\), provided they do not vanish identically, meet the requirements stated above. If, further, \(c_{\alpha\beta}\) is nonzero, then those conditions determine them completely up to a constant factor\Fn{The same holds if \(c_{\alpha+1,\beta+1}\) is nonzero. For the \(\beta+1\) determinants of the \(\beta\)\textsuperscript{th} order that can be formed from the coefficients of equations \Go{en-q-F23-1-3}{(3.)} are the minors corresponding to the elements of the last row of the determinant \(c_{\alpha+1,\beta+1}\) of the \((\beta+1)\)\textsuperscript{th} order.}. Since at \(x = 0\) we have\FA{q-F23-1-9}
\[U_{\alpha\beta}(0) = c_{\alpha\beta}, \quad T_{\alpha\beta}(0) = a_0c_{\alpha\beta},\tag{9.}\]
if \(c_{\alpha\beta} = 0\), we can cancel \(x\) from the fraction \(T_{\alpha\beta}:U_{\alpha\beta}\). But if \(c_{\alpha\beta}\) is nonzero, we cannot cancel \(x\) or any polynomial \(u\) that does not vanish at \(x = 0\). For otherwise we would have \(\frac{U_{\alpha\beta}}{u}y-\frac{T_{\alpha\beta}}{u} = \frac{V_{\alpha\beta}}{u}\), and the expansion of \(\frac{V_{\alpha\beta}}{u}\) in ascending powers of \(x\) would begin with \(x^{\alpha+\beta+1}\). Thus the polynomials \(\frac{T_{\alpha\beta}}{u}\) and \(\frac{U_{\alpha\beta}}{u}\) would satisfy the conditions above, and so would \(\frac{T_{\alpha\beta}}{u}v\) and \(\frac{U_{\alpha\beta}}{u}v\) if \(v\) were an arbitrary polynomial of the same degree as \(u\). It would therefore be possible to satisfy equations \Go{en-q-F23-1-3}{(3.)} in several different ways, so that \(c_{\alpha\beta} = 0\) would have to hold.

\emph{For the fraction \(T_{\alpha\beta}:U_{\alpha\beta}\) to be irreducible, it is necessary and sufficient that \(c_{\alpha\beta}\) be nonzero.}

Since my main purpose is to develop a system of identities, I assume that the determinants \(c_{\alpha\beta}\) are nonzero for all values of the indices \(\alpha\) and \(\beta\) under consideration. The \NFolio{F23}{4}identities found in this way then hold generally, provided no denominator occurring in them vanishes. It is also important for what follows that the coefficient of
\[\begin{array}{lcccc} x^{\alpha} & \text{in} & T_{\alpha\beta} & \text{is} & (-1)^{\beta}c_{\alpha,\beta+1}, \\ x^{\beta} & \text{in} & U_{\alpha\beta} & \text{is} & (-1)^{\beta}c_{\alpha+1,\beta}, \\ x^{\alpha+\beta+1} & \text{in} & V_{\alpha\beta} & \text{is} & c_{\alpha+1,\beta+1}.\end{array}\]

\Head{\SecMark{F23-s2}{§ 2. Algebraic relations between the numerators, denominators, and remainders of the convergents}§ 2. Algebraic relations between the numerators, denominators, and remainders of the convergents.}
If we set
\[\begin{gathered} c_{\alpha+1,\beta}T_{\alpha-1,\beta}-c_{\alpha,\beta+1}T_{\alpha,\beta-1}=T,\quad c_{\alpha+1,\beta}U_{\alpha-1,\beta}-c_{\alpha,\beta+1}U_{\alpha,\beta-1}=U, \\ c_{\alpha+1,\beta}V_{\alpha-1,\beta}-c_{\alpha,\beta+1}V_{\alpha,\beta-1}=V, \end{gathered}\]
then \(Uy-T=V\), the polynomials \(T\) and \(U\) have degrees \(\alpha\) and \(\beta\), and the expansion of \(V\) begins with
\[(c_{\alpha+1,\beta}c_{\alpha,\beta+1}-c_{\alpha,\beta+1}c_{\alpha+1,\beta})x^{\alpha+\beta}+\cdots,\]
that is, only with the \((\alpha+\beta+1)\)\textsuperscript{th} power of \(x\). Hence \(T=hT_{\alpha\beta}\), \(U=hU_{\alpha\beta}\), \(V=hV_{\alpha\beta}\), where \(h\) is a constant. Comparing the coefficients of \(x^{\alpha}\) in the first of these three equations, we find \(h=c_{\alpha\beta}\). This gives the relation
\[c_{\alpha+1,\beta}T_{\alpha-1,\beta}-c_{\alpha,\beta+1}T_{\alpha,\beta-1}=c_{\alpha\beta}T_{\alpha\beta}\]
together with the two analogous relations found by replacing \(T\) in the one just written by \(U\) or \(V\). We will derive several more relations that hold in the same way for the functions \(T\), \(U\), \(V\), and for brevity we will therefore use the letter \(S\) to stand for any of \(T\), \(U\), and \(V\). In place of the three formulas just derived, then, we write the single equation\FA{q-F23-2-1}
\[c_{\alpha+1,\beta}S_{\alpha-1,\beta}-c_{\alpha,\beta+1}S_{\alpha,\beta-1}=c_{\alpha\beta}S_{\alpha\beta}.\tag{1.}\]
If we put \(S=U\) and \(x=0\) in it, we find the relation\FA{q-F23-2-2}
\[c_{\alpha+1,\beta}c_{\alpha-1,\beta}-c_{\alpha,\beta+1}c_{\alpha,\beta-1}=c_{\alpha\beta}^2.\tag{2.}\]

If we further set
\[c_{\alpha,\beta+1}S_{\alpha+1,\beta}-c_{\alpha+1,\beta}S_{\alpha,\beta+1}=xS\]
(where on the right we are to put \(T\), \(U\), or \(V\), according to which of these letters occurs on the left), then by formula \Go{en-q-F23-1-9}{(9.)}, \NFolio{F23}{5}\Go{en-F23-s1}{§ 1}, \(T\) and \(U\) are \emph{polynomials} of the \(\alpha\)\textsuperscript{th} and \(\beta\)\textsuperscript{th} degrees, and the expansion of \(V=yU-T\) begins with the \((\alpha+\beta+1)\)\textsuperscript{th} power of \(x\). Hence \(S=hS_{\alpha\beta}\). Setting \(S=U\) and comparing the coefficients of \(x^{\beta+1}\), we find \(h=c_{\alpha+1,\beta+1}\). In this way we arrive at the first (and in much the same way at the last two) of the following three equations:
\[c_{\alpha,\beta+1}S_{\alpha+1,\beta}-c_{\alpha+1,\beta}S_{\alpha,\beta+1}=c_{\alpha+1,\beta+1}xS_{\alpha\beta},\tag{3.}\]
\[\FA{q-F23-2-4}\mathopen{}c_{\alpha+1,\beta}S_{\alpha\beta}-c_{\alpha\beta}S_{\alpha+1,\beta}=c_{\alpha+1,\beta+1}xS_{\alpha,\beta-1},\tag{4.}\]
\[\FA{q-F23-2-5}\mathopen{}c_{\alpha,\beta+1}S_{\alpha\beta}-c_{\alpha\beta}S_{\alpha,\beta+1}=c_{\alpha+1,\beta+1}xS_{\alpha-1,\beta}.\tag{5.}\]

Of the relations that follow by combining these equations, I mention only the following:
\[c_{\alpha\beta}c_{\alpha,\beta+1}S_{\alpha+1,\beta}-(c_{\alpha,\beta+1}c_{\alpha+1,\beta}+c_{\alpha\beta}c_{\alpha+1,\beta+1}x)S_{\alpha\beta}+c_{\alpha+1,\beta}c_{\alpha+1,\beta+1}xS_{\alpha-1,\beta}=0,\tag{6.}\]
\[c_{\alpha\beta}c_{\alpha+1,\beta}S_{\alpha,\beta+1}-(c_{\alpha,\beta+1}c_{\alpha+1,\beta}-c_{\alpha\beta}c_{\alpha+1,\beta+1}x)S_{\alpha\beta}+c_{\alpha,\beta+1}c_{\alpha+1,\beta+1}xS_{\alpha,\beta-1}=0,\tag{7.}\]
\[\left\{\begin{aligned} & c_{\alpha\beta}^2S_{\alpha+1,\beta+1}-(c_{\alpha\beta}c_{\alpha+1,\beta+1}+(c_{\alpha+1,\beta+2}c_{\alpha,\beta-1}-c_{\alpha+2,\beta+1}c_{\alpha-1,\beta})x)S_{\alpha\beta} \\ & \qquad\qquad +c_{\alpha+1,\beta+1}^2x^2S_{\alpha-1,\beta-1}=0. \end{aligned}\right.\tag{8.}\]

Multiplying formula \Go{en-q-F23-2-4}{(4.)} by \(S_{\alpha-1,\beta}\) and formula \Go{en-q-F23-2-5}{(5.)} by \(S_{\alpha,\beta-1}\) and subtracting one from the other, we find, using equation \Go{en-q-F23-2-1}{(1.)},\FA{q-F23-2-9}
\[S_{\alpha+1,\beta}S_{\alpha-1,\beta}-S_{\alpha,\beta+1}S_{\alpha,\beta-1}=S_{\alpha\beta}^2.\tag{9.}\]
If we now put \(S=U\) and multiply by \(y\), then together with relation \Go{en-q-F23-1-2}{(2.)}, \Go{en-F23-s1}{§ 1}, this gives the equation
\[\begin{gathered} T_{\alpha+1,\beta}U_{\alpha-1,\beta}-U_{\alpha,\beta+1}T_{\alpha,\beta-1}-T_{\alpha\beta}U_{\alpha\beta}= \\ -V_{\alpha+1,\beta}U_{\alpha-1,\beta}+U_{\alpha,\beta+1}V_{\alpha,\beta-1}+V_{\alpha\beta}U_{\alpha\beta}. \end{gathered}\]
The expansion on the left ends with the \((\alpha+\beta)\)\textsuperscript{th} power of \(x\), while that on the right begins with \(c_{\alpha,\beta+1}c_{\alpha+1,\beta}x^{\alpha+\beta}\). This gives the first of the following four equations:
\[T_{\alpha+1,\beta}U_{\alpha-1,\beta}-T_{\alpha,\beta-1}U_{\alpha,\beta+1}=T_{\alpha\beta}U_{\alpha\beta}+c_{\alpha,\beta+1}c_{\alpha+1,\beta}x^{\alpha+\beta},\tag{10.}\]
\[T_{\alpha-1,\beta}U_{\alpha+1,\beta}-T_{\alpha,\beta+1}U_{\alpha,\beta-1}=T_{\alpha\beta}U_{\alpha\beta}-c_{\alpha,\beta+1}c_{\alpha+1,\beta}x^{\alpha+\beta},\tag{11.}\]
\[T_{\alpha+1,\beta}U_{\alpha-1,\beta}-T_{\alpha,\beta+1}U_{\alpha,\beta-1}=T_{\alpha\beta}U_{\alpha\beta}+c_{\alpha\beta}c_{\alpha+1,\beta+1}x^{\alpha+\beta+1},\tag{12.}\]
\[T_{\alpha-1,\beta}U_{\alpha+1,\beta}-T_{\alpha,\beta-1}U_{\alpha,\beta+1}=T_{\alpha\beta}U_{\alpha\beta}-c_{\alpha\beta}c_{\alpha+1,\beta+1}x^{\alpha+\beta+1}.\tag{13.}\]

Eliminating \(y\) from the two relations
\[yU_{\alpha\beta}-T_{\alpha\beta}=V_{\alpha\beta},\quad yU_{\alpha+1,\beta}-T_{\alpha+1,\beta}=V_{\alpha+1,\beta},\]
we find
\[T_{\alpha+1,\beta}U_{\alpha\beta}-T_{\alpha\beta}U_{\alpha+1,\beta}=U_{\alpha+1,\beta}V_{\alpha\beta}-U_{\alpha\beta}V_{\alpha+1,\beta}.\]
\NFolio{F23}{6}The expansion on the left ends with the \((\alpha+\beta+1)\)\textsuperscript{th} power of \(x\), while that on the right begins with \(c_{\alpha+1,\beta}c_{\alpha+1,\beta+1}x^{\alpha+\beta+1}\). In this way we arrive at the first of the following six equations:
\[T_{\alpha+1,\beta}U_{\alpha\beta}-T_{\alpha\beta}U_{\alpha+1,\beta}=c_{\alpha+1,\beta}c_{\alpha+1,\beta+1}x^{\alpha+\beta+1},\tag{14.}\]
\[T_{\alpha,\beta+1}U_{\alpha\beta}-T_{\alpha\beta}U_{\alpha,\beta+1}=c_{\alpha,\beta+1}c_{\alpha+1,\beta+1}x^{\alpha+\beta+1},\tag{15.}\]
\[\FA{q-F23-2-16}\mathopen{}T_{\alpha+1,\beta+1}U_{\alpha\beta}-T_{\alpha\beta}U_{\alpha+1,\beta+1}=c_{\alpha+1,\beta+1}^2x^{\alpha+\beta+1},\tag{16.}\]
\[T_{\alpha,\beta+1}U_{\alpha+1,\beta}-T_{\alpha+1,\beta}U_{\alpha,\beta+1}=c_{\alpha+1,\beta+1}^2x^{\alpha+\beta+2},\tag{17.}\]
\[T_{\alpha+1,\beta}U_{\alpha-1,\beta}-T_{\alpha-1,\beta}U_{\alpha+1,\beta}=c_{\alpha,\beta+1}c_{\alpha+1,\beta}x^{\alpha+\beta}+c_{\alpha\beta}c_{\alpha+1,\beta+1}x^{\alpha+\beta+1},\tag{18.}\]
\[T_{\alpha,\beta+1}U_{\alpha,\beta-1}-T_{\alpha,\beta-1}U_{\alpha,\beta+1}=c_{\alpha,\beta+1}c_{\alpha+1,\beta}x^{\alpha+\beta}-c_{\alpha\beta}c_{\alpha+1,\beta+1}x^{\alpha+\beta+1}.\tag{19.}\]

Equation \Go{en-q-F23-2-16}{(16.)} gives a new proof of the theorem derived in \Go{en-F23-s1}{§ 1}.

\Head{\SecMark{F23-s3}{§ 3. On the convergents of the Taylor series}§ 3. On the convergents of the \emph{Taylor} series.}
Let \(y=f(s)\) be a function of the variable \(s\), let \(t\) be an indeterminate constant on which \(y\) does not depend, and let series \Go{en-q-F23-1-1}{(1.)}, \Go{en-F23-s1}{§ 1}, be the expansion of \(y\) in powers of \(x=s-t\), so that
\[a_n=\frac{f^n(t)}{\Pi(n)}.\tag{1.}\]
If the operator \(D\) denotes differentiation with respect to the parameter \(t\), then from the relation
\[yU_{\alpha\beta}-T_{\alpha\beta}=V_{\alpha\beta}\tag{2.}\]
we get the equation
\[yD\frac{U_{\alpha\beta}}{c_{\alpha+1,\beta}}-D\frac{T_{\alpha\beta}}{c_{\alpha+1,\beta}}=D\frac{V_{\alpha\beta}}{c_{\alpha+1,\beta}}.\]
Since the coefficient of \(x^{\beta}\) in \(U_{\alpha\beta}\) is \((-1)^{\beta}c_{\alpha+1,\beta}\), \(D\frac{U_{\alpha\beta}}{c_{\alpha+1,\beta}}\) is a polynomial of the \((\beta-1)\)\textsuperscript{th} degree in \(x\). Further, \(D\frac{T_{\alpha\beta}}{c_{\alpha+1,\beta}}\) is a polynomial of the \(\alpha\)\textsuperscript{th} degree, and the expansion of \(D\frac{V_{\alpha\beta}}{c_{\alpha+1,\beta}}\) begins with the \((\alpha+\beta)\)\textsuperscript{th} power of \(x\). Hence \(D\frac{S_{\alpha\beta}}{c_{\alpha+1,\beta}}=hS_{\alpha,\beta-1}\), where \(h\) is independent of \(s\). Setting \(S=V\) and comparing the coefficients of the leading terms, we find \(h=-(\alpha+\beta+1)\frac{c_{\alpha+1,\beta+1}}{c_{\alpha+1,\beta}^2}\). \NFolio{F23}{7}This gives the first\Fn{As is easy to prove directly using the note in \Go{en-F23-s1}{§ 1}, the only condition required for this formula to hold is that \(c_{\alpha+1,\beta}\) be nonzero.} of the four formulas\FA{q-F23-3-3}
\[c^2_{\alpha+1,\beta}D\frac{S_{\alpha\beta}}{c_{\alpha+1,\beta}} = -(\alpha+\beta+1)c_{\alpha+1,\beta+1}S_{\alpha,\beta-1}, \tag{3.}\]
\[c^2_{\alpha,\beta+1}D\frac{S_{\alpha\beta}}{c_{\alpha,\beta+1}} = -(\alpha+\beta+1)c_{\alpha+1,\beta+1}S_{\alpha-1,\beta}, \tag{4.}\]
\[\FA{q-F23-3-5}\mathopen{}c^2_{\alpha+1,\beta}D\frac{S_{\alpha\beta}}{c_{\alpha+1,\beta}x^{\alpha+\beta+1}} = (\alpha+\beta+1)c_{\alpha\beta}\frac{S_{\alpha+1,\beta}}{x^{\alpha+\beta+2}}, \tag{5.}\]
\[\FA{q-F23-3-6}\mathopen{}c^2_{\alpha,\beta+1}D\frac{S_{\alpha\beta}}{c_{\alpha,\beta+1}x^{\alpha+\beta+1}} = (\alpha+\beta+1)c_{\alpha\beta}\frac{S_{\alpha,\beta+1}}{x^{\alpha+\beta+2}}. \tag{6.}\]
Putting \(\alpha=0\) in formula \Go{en-q-F23-3-6}{(6.)} gives
\[D\frac{S_{0\beta}}{a_0^{\beta+1}x^{\beta+1}} = (-1)^{\beta}(\beta+1)\frac{S_{0,\beta+1}}{a_0^{\beta+2}x^{\beta+2}}\]
and hence
\[\frac{S_{0\beta}}{a_0^{\beta+1}x^{\beta+1}} = \frac{(-1)^{\frac{\beta(\beta-1)}{2}}}{\Pi(\beta)}D^{\beta}\frac{S_{00}}{a_0x}. \tag{7.}\]
Putting \(\beta=0\) in formula \Go{en-q-F23-3-5}{(5.)} gives
\[D\frac{S_{\alpha0}}{x^{\alpha+1}} = (\alpha+1)\frac{S_{\alpha+1,0}}{x^{\alpha+2}}\]
and hence\FA{q-F23-3-8}
\[\frac{S_{\alpha0}}{x^{\alpha+1}} = \frac{1}{\Pi(\alpha)}D^{\alpha}\frac{S_{00}}{x}. \tag{8.}\]
Finally, from the formula \(U_{\alpha1}=a_{\alpha}-a_{\alpha+1}x\) we get
\[DU_{\alpha1}=(\alpha+2)U_{\alpha+1,1}, \quad D(a_0x)=-U_{01}\]
and hence\FA{q-F23-3-9}
\[U_{\alpha1} = \frac{-1}{\Pi(\alpha+1)}D^{\alpha+1}(a_0x). \tag{9.}\]

Before applying these relations (cf. \emph{Jacobi}, loc. cit. pp. 149--156), I make the following remarks. With the help of equations \Go{en-q-F23-1-8}{(8.)}, \Go{en-F23-s1}{§ 1}, the three formulas \Go{en-q-F23-1-5}{(5.)}, \Go{en-q-F23-1-6}{(6.)}, \Go{en-q-F23-1-7}{(7.)}, \Go{en-F23-s1}{§ 1}, can be combined into one:\FA{q-F23-3-10}
\[(-1)^{\beta}S_{\alpha\beta} =
. \tag{10.}\]
If we put \(S=V\) and\FA{q-F23-3-11}
\[a_n = \frac{V_{n-1,0}-V_{n0}}{x^n} \tag{11.}\]
\NFolio{F23}{8}in it, a few easy reductions give
\[x^{\alpha\beta}V_{\alpha\beta} = %
. \tag{12.}\]
In the same way we find
\[(-1)^{\beta}x^{\alpha\beta}T_{\alpha\beta} = %
. \tag{13.}\]
Finally, if in the determinant for \(U_{\alpha\beta}\) we multiply each row by \(x\) and subtract it from the preceding row, we find\Fn{For these formulas to remain generally valid, we must set \(V_{n0}=y\), \(T_{n0}=0\), \(U_{-1,1}=-a_0x\), \(U_{n1}=0\) for negative values of \(n\).}
\[U_{\alpha\beta} = %
. \tag{14.}\]
Using formulas \Go{en-q-F23-3-8}{(8.)} and \Go{en-q-F23-3-9}{(9.)} and setting
\[V=\frac{f(s)-f(t)}{s-t}, \quad T=\frac{f(t)}{s-t}, \quad U=f(t)(s-t),\tag{15.}\]
we get from these relations\Fn{For negative values of \(n\), \(\frac{D^nT}{\Pi(n)}\) and \(\frac{D^nU}{\Pi(n)}\) are to be replaced by \(0\), but \(\frac{D^nV}{\Pi(n)}\) by \(\frac{y}{x^{n+1}}\).}\FA{q-F23-3-16}
\[\frac{V_{\alpha\beta}}{x^{\alpha+\beta+1}} = %
. \tag{18.}\]
\NFolio{F23}{9}If we set
\[c'_{\alpha\beta} = %
, \tag{19.}\]
then
\[U_{\alpha\beta}=c_{\alpha\beta}-c'_{\alpha\beta}x+\cdots, \quad V_{\alpha\beta}=c_{\alpha+1,\beta+1}x^{\alpha+\beta+1}+c'_{\alpha+1,\beta+1}x^{\alpha+\beta+2}+\cdots. \tag{20.}\]
So if we compare the coefficients of \(x^{-\alpha-\beta-1}\) in formula \Go{en-q-F23-3-6}{(6.)} with \(S=U\), we find
\[\frac{Dc_{\alpha\beta}-(\alpha+\beta)c'_{\alpha\beta}}{c_{\alpha\beta}} = \frac{Dc_{\alpha,\beta+1}-(\alpha+\beta+1)c'_{\alpha,\beta+1}}{c_{\alpha,\beta+1}}.\]
The expression on the left is thus independent of \(\beta\) and so equals
\[\frac{Dc_{\alpha1}-(\alpha+1)c'_{\alpha1}}{c_{\alpha1}} = \frac{Da_{\alpha}-(\alpha+1)a_{\alpha+1}}{a_{\alpha}} = 0.\]
Accordingly,\FA{q-F23-3-21}
\[Dc_{\alpha\beta} = (\alpha+\beta)c'_{\alpha\beta}. \tag{21.}\]
Using this relation and comparing coefficients in equations \Go{en-q-F23-3-3}{(3.)} to \Go{en-q-F23-3-6}{(6.)}, we find the formulas\FA{q-F23-3-22}
\[c_{\alpha+1,\beta}Dc_{\alpha,\beta+1}-c_{\alpha,\beta+1}Dc_{\alpha+1,\beta} = (\alpha+\beta+1)c_{\alpha\beta}c_{\alpha+1,\beta+1}, \tag{22.}\]
\[c_{\alpha\beta}D\frac{c_{\alpha+1,\beta}}{\alpha+\beta+1}-c_{\alpha+1,\beta}D\frac{c_{\alpha\beta}}{\alpha+\beta} = c_{\alpha,\beta-1}c_{\alpha+1,\beta+1}, \tag{23.}\]
\[c_{\alpha\beta}D\frac{c_{\alpha,\beta+1}}{\alpha+\beta+1}-c_{\alpha,\beta+1}D\frac{c_{\alpha\beta}}{\alpha+\beta} = c_{\alpha-1,\beta}c_{\alpha+1,\beta+1}, \tag{24.}\]
\[c_{\alpha-1,\beta}Dc_{\alpha+1,\beta}-c_{\alpha,\beta-1}Dc_{\alpha,\beta+1} = \frac{\alpha+\beta+1}{\alpha+\beta}c_{\alpha\beta}Dc_{\alpha\beta}, \tag{25.}\]
\[\FA{q-F23-3-26}\mathopen{}c_{\alpha+1,\beta}Dc_{\alpha-1,\beta}-c_{\alpha,\beta+1}Dc_{\alpha,\beta-1} = \frac{\alpha+\beta-1}{\alpha+\beta}c_{\alpha\beta}Dc_{\alpha\beta}. \tag{26.}\]

With the help of formulas \Go{en-q-F23-3-16}{(16.)}, \Go{en-q-F23-3-17}{(17.)}, \Go{en-q-F23-3-18}{(18.)}, all relations between the quantities \(c_{\alpha\beta}\) and their derivatives can be transferred to the functions \(S_{\alpha\beta}\). (Cf. formulas \Go{en-q-F23-2-2}{(2.)} and \Go{en-q-F23-2-9}{(9.)}, \Go{en-F23-s2}{§ 2}.) Thus, using the theorem expressed in formula \Go{en-q-F23-3-21}{(21.)}, we get from equation \Go{en-q-F23-3-16}{(16.)} by differentiation
\[\frac{DV_{\alpha\beta}}{(\alpha+\beta+1)x^{\alpha+\beta+1}}+\frac{V_{\alpha\beta}}{x^{\alpha+\beta+2}} = \begin{vmatrix} \frac{D^{\alpha-\beta}V}{\Pi(\alpha-\beta)} & \ldots & \frac{D^{\alpha-1}V}{\Pi(\alpha-1)} & \frac{D^{\alpha+1}V}{\Pi(\alpha+1)} \\ \dots & \dots & \dots & \dots \\ \frac{D^{\alpha}V}{\Pi(\alpha)} & \ldots & \frac{D^{\alpha+\beta-1}V}{\Pi(\alpha+\beta-1)} & \frac{D^{\alpha+\beta+1}V}{\Pi(\alpha+\beta+1)} \end{vmatrix}.\]
\NFolio{F23}{10}With the help of formulas \Go{en-q-F23-3-8}{(8.)} and \Go{en-q-F23-3-11}{(11.)}, a few easy reductions give
\[\frac{DV_{\alpha\beta}}{(\alpha+\beta+1)x^{\alpha+\beta+1}}+\frac{V_{\alpha\beta}}{x^{\alpha+\beta+2}} = \frac{V_{\alpha\beta}+xV'_{\alpha\beta}}{x^{\alpha+\beta+2}},\]
provided we set
\[(-1)^{\beta}S'_{\alpha\beta} = \begin{vmatrix} x^{\beta}\quad S_{\alpha-\beta,0} & a_{\alpha-\beta+1} & \ldots & a_{\alpha-1} & a_{\alpha+1} \\ x^{\beta-1}S_{\alpha-\beta+1,0} & a_{\alpha-\beta+2} & \ldots & a_{\alpha} & a_{\alpha+2} \\ \dots & \dots & \dots & \dots & \dots \\ S_{\alpha0} & a_{\alpha+1} & \ldots & a_{\alpha+\beta-1} & a_{\alpha+\beta+1}\end{vmatrix}. \tag{27.}\]
This gives the relation\FA{q-F23-3-28}
\[DS_{\alpha\beta} = (\alpha+\beta+1)S'_{\alpha\beta} \tag{28.}\]
first for \(S=V\). Since it must be an identity in \(y\) when we put \(V_{\alpha\beta}=yU_{\alpha\beta}-T_{\alpha\beta}\) and \(V'_{\alpha\beta}=yU'_{\alpha\beta}-T'_{\alpha\beta}\), it is also correct for \(S=T\) or \(U\).

Likewise, formulas \Go{en-q-F23-3-22}{(22.)} to \Go{en-q-F23-3-26}{(26.)} remain valid if throughout them we replace \(c\) by \(S\) and \(\alpha+\beta\) by \(\alpha+\beta+1\).

The theorems on determinants expressed in formulas \Go{en-q-F23-3-21}{(21.)} and \Go{en-q-F23-3-28}{(28.)} are easy to prove directly. We confine ourselves to the second equation with \(S=T\). If we set
\[a_{\varkappa0}=x^{\beta-\varkappa}T_{\alpha-\beta+\varkappa,0}, \quad a_{\varkappa\lambda}=a_{\alpha-\beta+\varkappa+\lambda}, \qquad (\varkappa=0, 1, \ldots \beta; \; \lambda=1, \ldots \beta),\]
then by \Go{en-q-F23-3-10}{(10.)}, \((-1)^{\beta}T_{\alpha\beta}\) is the determinant of the \((\beta+1)\)\textsuperscript{th} order formed from these elements. Denoting the coefficient of \(a_{\mu\nu}\) in this determinant by \(A_{\mu\nu}\), we have
\[(-1)^{\beta}DT_{\alpha\beta} = \sum\limits_{\mu,\nu}A_{\mu\nu}Da_{\mu\nu}.\]
But now
\[\begin{aligned} Da_{\varkappa\lambda} &= (\alpha-\beta+\varkappa+\lambda+1)a_{\alpha-\beta+\varkappa+\lambda+1} = (\varkappa-\beta)a_{\varkappa+1,\lambda}+(\alpha+\lambda+1)a_{\varkappa,\lambda+1}, \\ Da_{\varkappa0} &= (\varkappa-\beta)a_{\varkappa+1,0}+(\alpha+1)x^{\alpha}a_{\varkappa1}\end{aligned}\]
and hence
\[\begin{aligned} (-1)^{\beta}DT_{\alpha\beta} = {} & \sum\limits_{\varkappa}{}_0^{\beta}(\varkappa-\beta)\sum\limits_{\lambda}{}_0^{\beta}A_{\varkappa\lambda}a_{\varkappa+1,\lambda}+(\alpha+1)x^{\alpha}\sum\limits_{\varkappa}{}_0^{\beta}A_{\varkappa0}a_{\varkappa1} \\ & +\sum\limits_{\lambda}{}_1^{\beta}(\alpha+\lambda+1)\sum\limits_{\varkappa}{}_0^{\beta}A_{\varkappa\lambda}a_{\varkappa,\lambda+1}. \end{aligned}\]
The first two parts of this expression are zero; the third is equal to
\[(\alpha+\beta+1)\sum\limits_{\varkappa}A_{\varkappa\beta}a_{\varkappa,\beta+1} = (-1)^{\beta}(\alpha+\beta+1)T'_{\alpha\beta}.\]

\NFolio{F23}{11}\Head{\SecMark{F23-s4}{§ 4. Integration of the differential equation cαβ=0}§ 4. Integration of the differential equation \(c_{\alpha\beta}=0\).}
The proofs of the identities developed in the preceding section rest on the assumption that the quantities \(c_{\alpha\beta}\) are nonzero. I will now show that the function of the variable \(t\) denoted by \(c_{\alpha\beta}\) cannot vanish identically unless \(y\) is a rational function of \(s\); in other words, that the general solution \(f(t)\) of the differential equation \(c_{\alpha\beta}=0\) of the \((\alpha+\beta-1)\)\textsuperscript{th} order is a rational function whose numerator is of the \((\alpha-1)\)\textsuperscript{th} degree and whose denominator is of the \((\beta-1)\)\textsuperscript{th} degree. Every solution can be found from it by assigning particular values to the \(\alpha+\beta-1\) arbitrary coefficients of this function, so that the differential equation has no singular solutions proper. Let
\[y_n=\frac{1}{\Pi(n)}\,\frac{d^n y}{ds^n}\quad\text{or}\quad y_n=0\]
according as \(n\) is positive or negative, let
\[y_{\alpha\beta}=\begin{vmatrix} y_{\alpha-\beta+1} & \ldots & y_{\alpha} \\ \dots & \dots & \dots \\ y_{\alpha} & \ldots & y_{\alpha+\beta-1} \end{vmatrix},\]
and let \(y=f(s)\) be any function satisfying the differential equation \(y_{\alpha\beta}=0\). I assume first that \(y\) does not satisfy the differential equation \(y_{\alpha,\beta-1}=0\). We may do this because the latter differential equation is only of the \((\alpha+\beta-2)\)\textsuperscript{th} order and so cannot be a consequence of the differential equation \(y_{\alpha\beta}=0\) of the \((\alpha+\beta-1)\)\textsuperscript{th} order.

By the fundamental theorem of the theory of differential equations, there are particular values \(c\) of \(s\) in whose neighborhood \(y\) can be expanded in a convergent series in positive integral powers of \(s-c\). If \(t\) is any value in the interior (not on the boundary) of the region of convergence of this series, then \(y\) can also be expanded in positive integral powers of \(x=s-t\). Now, since \(y_{\alpha,\beta-1}\) is not identically zero, we can choose \(t\) so that this expression does not vanish at \(s=t\), and thus \(c_{\alpha,\beta-1}\) is nonzero. Under this hypothesis, by formula \Go{en-q-F23-3-3}{(3.)}, \Go{en-F23-s3}{§ 3}, we have the relation
\[c_{\alpha,\beta-1}^2\,D\,\frac{V_{\alpha-1,\beta-1}}{c_{\alpha,\beta-1}}=-(\alpha+\beta-1)c_{\alpha\beta}V_{\alpha-1,\beta-2},\]
\NFolio{F23}{12}so that, since \(c_{\alpha\beta}=0\), we have \(D\,\frac{V_{\alpha-1,\beta-1}}{c_{\alpha,\beta-1}}=0\). Hence \(\frac{V_{\alpha-1,\beta-1}}{c_{\alpha,\beta-1}}\) is a function of \(s\) independent of \(t\). Since its expansion in powers of \(s-t\) does not begin until the \((\alpha+\beta-1)\)\textsuperscript{th} power, it vanishes at \(s=t\), and consequently, since it is independent of \(t\), it vanishes identically. By equation \Go{en-q-F23-1-2}{(2.)}, \Go{en-F23-s1}{§ 1}, we therefore have\Fn{\(U_{\alpha-1,\beta-1}\) is not identically zero, because the coefficient of \(x^{\beta-1}\) is \((-1)^{\beta-1}c_{\alpha,\beta-1}\). The denominator is therefore of exactly the \((\beta-1)\)\textsuperscript{th} degree, while the numerator can be of lower degree than the \((\alpha-1)\)\textsuperscript{th}.}
\[y=\frac{T_{\alpha-1,\beta-1}}{U_{\alpha-1,\beta-1}}.\]
If, however, \(y_{\alpha,\beta-1}\) also vanishes for \(y=f(s)\), but \(y_{\alpha,\beta-2}\) is nonzero, it follows in the same way that
\[y=\frac{T_{\alpha-1,\beta-2}}{U_{\alpha-1,\beta-2}},\]
and so on. If finally
\[y_{\alpha 1}=\frac{1}{\Pi(\alpha)}\,\frac{d^{\alpha}y}{ds^{\alpha}}=0,\]
then \(y\) is a polynomial of at most the \((\alpha-1)\)\textsuperscript{th} degree. In every case, then, \(y\) is a rational function whose numerator is of lower degree than the \(\alpha\)\textsuperscript{th} and whose denominator is of lower degree than the \(\beta\)\textsuperscript{th}.

Conversely, every such function \(y=\frac{T}{U}\) satisfies the differential equation \(y_{\alpha\beta}=0\) (\emph{Jacobi}, loc. cit. p. 153). For if \(t\) is an indeterminate value of \(s\) at which \(U\) does not vanish, and if the expansions in powers of \(x=s-t\) are
\[U=u_0+u_1x+\cdots+u_{\beta-1}x^{\beta-1},\quad y=a_0+a_1x+a_2x^2+\cdots,\]
then the relation \(yU-T=0\) gives the \(\beta\) equations
\[u_{\beta-1}a_{\nu+\alpha-\beta}+u_{\beta-2}a_{\nu+\alpha-\beta+1}+\cdots+u_0a_{\nu+\alpha-1}=0\qquad(\nu=1,\,2,\,\ldots\,\beta).\]
Thus the determinant of these equations is \(c_{\alpha\beta}=0\), or, on replacing \(t\) by \(s\), \(y_{\alpha\beta}=0\). More generally, we have the following theorem:

\emph{Let \(a_n=\frac{f^n(t)}{\Pi(n)}\) or zero, according as \(n\) is positive or negative. If in the system of elements}\FA{q-F23-4-1}
\[\left\{\begin{array}{llll} a_{\varkappa} & a_{\varkappa+1} & a_{\varkappa+2} & \ldots \\ a_{\varkappa+1} & a_{\varkappa+2} & a_{\varkappa+3} & \ldots \\ a_{\varkappa+2} & a_{\varkappa+3} & a_{\varkappa+4} & \ldots \\ \dots & \dots & \dots & \dots\end{array}\right.\tag{1.}\]
\NFolio{F23}{13}\emph{the determinant formed from the first \(\lambda\,(>0)\) rows and columns is identically zero, and if, when \(\varkappa\) is negative, \(\lambda>-\varkappa\), then all determinants of the \(\lambda\)\textsuperscript{th} and higher orders in this system vanish.}

If \(\lambda=-\varkappa+1\), then that determinant is \(D=(-1)^{\frac{\lambda(\lambda-1)}{2}}a_0^{\lambda}\). So if \(D=0\), then \(a_0=0\) and consequently \(a_n=0\) as well. We therefore assume that \(\lambda>-\varkappa+1\). From the assumption \(D=0\) it follows that \(y=f(s)\) is a rational function whose numerator \(T\) is of the \((\varkappa+\lambda-2)\)\textsuperscript{th} degree and whose denominator \(U\) is of the \((\lambda-1)\)\textsuperscript{th} degree. Let \(\beta\) be a sufficiently large number, and let \(\alpha=\beta+\varkappa-1\) \((\geq 0)\). If we now seek two polynomials \(T'\) and \(U'\) of the \(\alpha\)\textsuperscript{th} and \(\beta\)\textsuperscript{th} degrees such that the expansion of \(yU'-T'\) in powers of \(x=s-t\) begins with the \((\alpha+\beta+1)\)\textsuperscript{th} power, then for the coefficients of \(U'\) we get equations \Go{en-q-F23-1-3}{(3.)}, \Go{en-F23-s1}{§ 1}. But the stated condition is satisfied by the functions \(T'=TH\), \(U'=UH\), where \(H=h_0+h_1x+\cdots+h_{\beta-\lambda+1}x^{\beta-\lambda+1}\) \((\beta-\lambda+1\geq 0)\) is an arbitrary polynomial of the \((\beta-\lambda+1)\)\textsuperscript{th} degree. Hence the solutions of those linear equations in \(\beta+1\) unknowns contain \(\beta-\lambda+2\) arbitrary constants, which, as is easy to see, are independent. So all determinants in the system of coefficients of the equations whose order is higher than \((\beta+1)-(\beta-\lambda+2)=\lambda-1\) must vanish. In this system the first coefficient is \(a_{\alpha-\beta+1}=a_{\varkappa}\) and the last is \(a_{\alpha+\beta}=a_{2\beta+\varkappa-1}\). Thus, by choosing \(\beta\) large enough, we can ensure that any given determinant of the \(\lambda\)\textsuperscript{th} order in system \Go{en-q-F23-4-1}{(1.)} belongs to the system of equations under consideration.

\Head{\SecMark{F23-s5}{§ 5. Expansion of power series into continued fractions}§ 5. Expansion of power series into continued fractions.}
We now set
\[c_{2n}=c_{n,n},\quad c_{2n+1}=c_{n+1,n},\quad b_{2n}=c_{n+1,n-1},\quad b_{2n+1}=c_{n,n+1},\]
so that
\[\begin{aligned} c_{2n}&=\begin{vmatrix} a_1 & \ldots & a_n \\ \dots & \dots & \dots \\ a_n & \ldots & a_{2n-1} \end{vmatrix}, & c_{2n+1}&=\begin{vmatrix} a_2 & \ldots & a_{n+1} \\ \dots & \dots & \dots \\ a_{n+1} & \ldots & a_{2n} \end{vmatrix}, \\ b_{2n}&=\begin{vmatrix} a_3 & \ldots & a_{n+1} \\ \dots & \dots & \dots \\ a_{n+1} & \ldots & a_{2n-1} \end{vmatrix}, & b_{2n+1}&=\begin{vmatrix} a_0 & \ldots & a_n \\ \dots & \dots & \dots \\ a_n & \ldots & a_{2n} \end{vmatrix}. \end{aligned}\]
\NFolio{F23}{14}By formula \Go{en-q-F23-2-2}{(2.)}, \Go{en-F23-s2}{§ 2}, these determinants satisfy the relation
\[b_{n+1}c_{n-1}-b_{n-1}c_{n+1} = (-1)^{n+1}c_n^2. \tag{1.}\]
We further set
\[\begin{aligned} T_{2n} &= (-1)^{n+1}\frac{T_{n,n-1}}{c_{2n}} = x^n+\cdots, \\ U_{2n} &= (-1)^{n+1}\frac{U_{n,n-1}}{c_{2n}} = \frac{b_{2n}}{c_{2n}}x^{n-1}+\cdots+(-1)^n\frac{c'_{2n-1}}{c_{2n}}x+(-1)^{n+1}\frac{c_{2n-1}}{c_{2n}}, \\ V_{2n} &= (-1)^{n+1}\frac{V_{n,n-1}}{c_{2n}} = (-1)^{n+1}\frac{c_{2n+1}}{c_{2n}}x^{2n}+(-1)^{n+1}\frac{c'_{2n+1}}{c_{2n}}x^{2n+1}+\cdots, \\ T_{2n+1} &= (-1)^n\frac{T_{nn}}{c_{2n+1}} = \frac{b_{2n+1}}{c_{2n+1}}x^n+\cdots, \\ U_{2n+1} &= (-1)^n\frac{U_{nn}}{c_{2n+1}} = x^n+\cdots+(-1)^{n-1}\frac{c'_{2n}}{c_{2n+1}}x+(-1)^n\frac{c_{2n}}{c_{2n+1}}, \\ V_{2n+1} &= (-1)^n\frac{V_{nn}}{c_{2n+1}} = (-1)^n\frac{c_{2n+2}}{c_{2n+1}}x^{2n+1}+(-1)^n\frac{c'_{2n+2}}{c_{2n+1}}x^{2n+2}+\cdots. \end{aligned}\]

Provided \(c_n\) is nonzero, the functions \(T_n\), \(U_n\), \(V_n\) are completely defined by the following properties: 1) They satisfy the equation
\[yU_n-T_n = V_n. \tag{2.}\]
2) The expansion of \(V_n\) in ascending powers of \(x\) begins with the \(n\)\textsuperscript{th} power. 3) \(T_n\) is a polynomial of degree \(\frac{n}{2}\) or \(\frac{n-1}{2}\), and \(U_n\) one of degree \(\frac{n-2}{2}\) or \(\frac{n-1}{2}\), according as \(n\) is even or odd. 4) The coefficient of the highest power of \(x\) is 1 in \(T_n\) if \(n\) is even, and in \(U_n\) if \(n\) is odd.

If \(c_n\) does not vanish, the fraction \(\frac{T_n}{U_n}\) can be reduced only by canceling a power of \(x\); if \(c_n\) and \(c_{n-1}\) are nonzero, it is irreducible. Further,
\[T_nU_{n+1}-T_{n+1}U_n = (-x)^n, \tag{3.}\]
and if we set\FA{q-F23-5-4}
\[k_n = \frac{b_{n+1}}{c_{n+1}}-\frac{b_{n-1}}{c_{n-1}} = (-1)^{n+1}\frac{c_n^2}{c_{n-1}c_{n+1}},\tag{4.}\]
then
\[S_{n+1} = k_nS_n+xS_{n-1}. \tag{5.}\]

\NFolio{F23}{15}In particular,
\[\begin{array}{lll} c_0 = 1, & c_1 = 1, & c_2 = a_1, \quad \ldots \\ b_0 = 0, & b_1 = a_0, & b_2 = 1, \quad \ldots \\ k_0 = a_0, & k_1 = \frac{1}{a_1}, & k_2 = -\frac{a_1^2}{a_2}, \quad \ldots \\ T_0 = 1, & T_1 = a_0, & T_2 = \frac{a_0+a_1x}{a_1}, \quad \ldots \\ U_0 = 0, & U_1 = 1, & U_2 = \frac{1}{a_1}, \quad \ldots \\ V_0 = -1, & V_1 = a_1x+a_2x^2+\cdots, & V_2 = \frac{a_2x^2+a_3x^3+\cdots}{a_1}, \quad \ldots.\end{array}\]

If we set
\[W_n = -\frac{V_{n+1}}{V_n}, \tag{6.}\]
then
\[W_{n-1} = \frac{x}{k_n+W_n}, \tag{7.}\]
and consequently, since \(W_0 = y-a_0 = y-k_0\),
\[\begin{aligned} y &= k_0+\frac{x}{k_1+\frac{x}{k_2+\ddots+\frac{x}{k_n+W_n}}}, \\ \frac{T_n}{U_n} &= k_0+\frac{x}{k_1+\frac{x}{k_2+\ddots+\frac{x}{k_{n-1}}}}. \end{aligned} \tag{8.}\]

We now return to the assumptions made in \Go{en-F23-s3}{§ 3}. Formulas \Go{en-q-F23-3-3}{(3.)} to \Go{en-q-F23-3-6}{(6.)}, \Go{en-F23-s3}{§ 3}, then give\FA{q-F23-5-9}
\[DS_n = \frac{n}{k_n}S_{n-1}, \quad D\frac{S_n}{x^n} = \frac{n}{k_n}\frac{S_{n+1}}{x^{n+1}}. \tag{9.}\]
Repeatedly applying the last formula gives the relations\FA{q-F23-5-10}
\[\Pi(n-1)\frac{T_n}{x^n} = k_{n-1}Dk_{n-2}D\ldots Dk_1D\frac{k_0}{x}, \tag{10.}\]
\[\FA{q-F23-5-11}\mathopen{}\Pi(n-1)\frac{U_n}{x^n} = k_{n-1}Dk_{n-2}D\ldots Dk_1D\frac{1}{x}, \tag{11.}\]
\[\Pi(n-1)\frac{V_n}{x^n} = k_{n-1}Dk_{n-2}D\ldots Dk_1D\frac{f(s)-f(t)}{s-t}, \tag{12.}\]
\NFolio{F23}{16}and repeatedly applying the first gives
\[V_n = -\Pi(n)\int_s^t\frac{dt}{k_n}\int_s^t\frac{dt}{k_{n-1}}\cdots\int_s^t\frac{dt}{k_1}.\]

Comparing the coefficients of the highest powers of \(x\) in the formulas
\[DU_{2n} = \frac{2n}{k_{2n}}U_{2n-1}, \quad DT_{2n+1} = \frac{2n+1}{k_{2n+1}}T_{2n}\]
gives
\[D\frac{b_n}{c_n} = \frac{n}{k_n}, \quad b_nDc_n-c_nDb_n = (-1)^nnc_{n-1}c_{n+1}. \tag{13.}\]
From this equation and relation \Go{en-q-F23-5-4}{(4.)} we get the further formula
\[Dk_n = \frac{n+1}{k_{n+1}}-\frac{n-1}{k_{n-1}}, \quad Dk_0 = \frac{1}{k_1}, \quad Dk_1 = \frac{2}{k_2}, \quad \ldots,\tag{14.}\]
which allows us to compute the quantities \(k_n\) in succession. In much the same way we find the equations
\[c_nD\frac{c_{n+1}}{n+1}-c_{n+1}D\frac{c_n}{n} = c_{n-1}c_{n+2}, \tag{15.}\]
\[c_{n-1}Db_{n+1}-b_{n-1}Dc_{n+1} = (-1)^{n+1}\frac{n+1}{n}c_nDc_n, \tag{16.}\]
\[b_{n+1}Dc_{n-1}-c_{n+1}Db_{n-1} = (-1)^{n+1}\frac{n-1}{n}c_nDc_n. \tag{17.}\]

In closing I mention another representation of the functions \(T_n\), \(U_n\), which is in a sense reciprocal to the representation \Go{en-q-F23-5-10}{(10.)}, \Go{en-q-F23-5-11}{(11.)}. Let \(h_n\) be what the function \(k_n\) of the variable \(t\) becomes when we replace \(t\) by \(s\). If we expand a function \(g\) of the variables \(s\) and \(t\) in ascending powers of \(s-t\), in a series whose coefficients are functions of \(t\), let \([g]\) denote the sum of the terms with negative powers of \(s-t\) in this series. Finally, if \(D\) denotes differentiation with respect to \(s\), then
\[\Pi(n-1)\frac{T_n}{(t-s)^n} = \left[hDh_1Dh_2\ldots Dh_{n-2}D\frac{h_{n-1}}{t-s}\right], \tag{18.}\]
\[\FA{q-F23-5-19}\mathopen{}\Pi(n-1)\frac{U_n}{(t-s)^n} = \left[\quad Dh_1Dh_2\ldots Dh_{n-2}D\frac{h_{n-1}}{t-s}\right]. \tag{19.}\]

Since the constant term in the expansion of \(h_n\) is \(k_n\), we have
\[\left[\frac{k_n}{(t-s)^2}-D\frac{h_n}{t-s}\right] = 0,\]
\NFolio{F23}{17}and since only positive powers of \(s-t\) occur in the expansions of \(h_1\), \(h_2\), \(\ldots\) if \(c_1\), \(c_2\), \(c_3\), \(\ldots\) are nonzero, and since differentiating series that contain only positive powers of \(s-t\) again gives series of that kind, we have
\[\left[Dh_1Dh_2\ldots Dh_{n-1}\left(\frac{k_n}{(t-s)^2}-D\frac{h_n}{t-s}\right)\right] = 0\]
or
\[k_n\left[Dh_1Dh_2\ldots D\frac{h_{n-1}}{(t-s)^2}\right] = \left[Dh_1Dh_2\ldots Dh_{n-1}D\frac{h_n}{t-s}\right].\]
Now assume that formula \Go{en-q-F23-5-19}{(19.)} holds when the index of \(U\) is \(n\). Then by \Go{en-q-F23-5-9}{(9.)} the left-hand side of the last equation is equal to
\[-\Pi(n-1)k_n\frac{d}{dt}\frac{U_n}{(t-s)^n} = \Pi(n)\frac{U_{n+1}}{(t-s)^{n+1}}.\]
Hence formula \Go{en-q-F23-5-19}{(19.)} also holds when the index of \(U\) is \(n+1\). Since it is correct for \(n = 2\), as is easy to see, it is now proved in general. Thus in the expansions of the expressions
\[\begin{array}{ll} hDh_1\ldots Dh_{2n}\quad D\frac{h_{2n+1}}{t-s}, & hDh_1\ldots Dh_{2n-1}D\frac{h_{2n}}{t-s}, \\ \quad Dh_1\ldots Dh_{2n-2}D\frac{h_{2n-1}}{t-s}, & \quad Dh_1\ldots Dh_{2n-1}D\frac{h_{2n}}{t-s}\end{array}\]
the coefficients of \(\frac{1}{x}\), \(\frac{1}{x^2}\), \(\cdots\) \(\frac{1}{x^n}\) are zero.

Zurich, October 1879.

\UnitStart{F24}{1}{1882a. Differentiation of Elliptic Functions}{1}
\Source{With Ludwig Stickelberger. \emph{Journal für die reine und angewandte Mathematik} 92 (1882), pp.~311–327}
\NFolio{F24}{311}\ChapTitle{On the Differentiation of Elliptic Functions with Respect to the Periods and Invariants}
\Center{(By Mr. \emph{Frobenius} in Zurich and Mr. \emph{Stickelberger} in Freiburg im Breisgau.)}
\ShortRule
In what follows we consider elliptic functions in which, besides the argument \(u\), the periods \(2\omega\) and \(2\omega'\) can also vary independently, subject only to the restriction that they may become neither infinitely large nor infinitely small, and that their ratio must not pass through real values. The corresponding invariants \(g_2\) and \(g_3\) are then also independent variables, which may take all finite values for which the discriminant \(g_2^3-27g_3^2\) is nonzero. From the periods we find the invariants by the equations
\[g_2 = 60\sideset{}{'}\sum\frac{1}{(2\nu\omega+2\nu'\omega')^4},\quad g_3 = 140\sideset{}{'}\sum\frac{1}{(2\nu\omega+2\nu'\omega')^6},\tag{1.}\]
where the summation indices \(\nu\), \(\nu'\) run through all pairs of integers from \(-\infty\) to \(+\infty\) except the pair 0, 0; or, if we set
\[\tau = \frac{\omega'}{\omega},\quad h = e^{i\pi\tau}\tag{2.}\]
and assume that the ordinate of the complex quantity \(\tau\) is positive, by the equations
\[\left(\frac{\omega}{\pi}\right)^4 12g_2 = 1+240\sum\nolimits_1^\infty\frac{\lambda^3h^{2\lambda}}{1-h^{2\lambda}},\quad\left(\frac{\omega}{\pi}\right)^6 216g_3 = 1-504\sum\nolimits_1^\infty\frac{\lambda^5h^{2\lambda}}{1-h^{2\lambda}}.\tag{3.}\]

To find the partial differential equations satisfied by an elliptic function considered as a function of three variables, we first take it as a function of \(u\), \(\omega\), \(\omega'\), and then transform the resulting differential equations by introducing the variables \(g_2\), \(g_3\) in place of \(\omega\), \(\omega'\). We follow this with a collection of the differential \NFolio{F24}{312}equations connecting the periods, the invariants, the periods of integrals of the second kind, and the invariants as changed by a linear transformation of the periods.

\Head{\SecMark{F24-s1}{§ 1. The Periods 2ω, 2ω' as Independent Variables}§ 1. The Periods \(2\omega\), \(2\omega'\) as Independent Variables.}
If \(\varphi(u)\) is an elliptic function with periods \(2\omega\) and \(2\omega'\), and \(\alpha\) and \(\beta\) are two integers, then
\[\varphi(u+2\alpha\omega+2\beta\omega') = \varphi(u).\]
If we set
\[\frac{\partial\varphi}{\partial\omega} = \varphi_1(u, \omega, \omega'),\quad\frac{\partial\varphi}{\partial\omega'} = \varphi_2(u, \omega, \omega'),\quad\frac{\partial\varphi}{\partial u} = \varphi'(u, \omega, \omega'),\]
differentiation of that equation with respect to \(\omega\), \(\omega'\) and \(u\) gives the relations
\[\begin{aligned}\varphi_1(u+2\alpha\omega+2\beta\omega')+2\alpha\varphi'(u+2\alpha\omega+2\beta\omega') &= \varphi_1(u),\\ \varphi_2(u+2\alpha\omega+2\beta\omega')+2\beta\varphi'(u+2\alpha\omega+2\beta\omega') &= \varphi_2(u),\\ \varphi'(u+2\alpha\omega+2\beta\omega') &= \varphi'(u).\end{aligned}\]
Multiplying these equations in turn by \(\omega\), \(\omega'\) and \(u\), and adding them, we get
\[\begin{aligned}&\omega\varphi_1(u+2\alpha\omega+2\beta\omega')+\omega'\varphi_2(u+2\alpha\omega+2\beta\omega')+(u+2\alpha\omega+2\beta\omega')\varphi'(u+2\alpha\omega+2\beta\omega')\\ &= \omega\varphi_1(u)+\omega'\varphi_2(u)+u\varphi'(u).\end{aligned}\]
If we set
\[\mathrm{r}(u) = \frac{\sigma'(u)}{\sigma(u)},\tag{4.}\]
multiply those equations by
\[\eta = \mathrm{r}(\omega),\quad\eta' = \mathrm{r}(\omega')\quad\text{and}\quad\mathrm{r}(u),\]
and add them, then, using the formula
\[\mathrm{r}(u+2\alpha\omega+2\beta\omega') = \mathrm{r}(u)+2\alpha\eta+2\beta\eta',\]
we get the equation
\[\begin{aligned}&\eta\varphi_1(u+2\alpha\omega+2\beta\omega')+\eta'\varphi_2(u+2\alpha\omega+2\beta\omega')+\mathrm{r}(u+2\alpha\omega+2\beta\omega')\varphi'(u+2\alpha\omega+2\beta\omega')\\ &= \eta\varphi_1(u)+\eta'\varphi_2(u)+\mathrm{r}(u)\varphi'(u).\end{aligned}\]
This gives the theorem:

I. \emph{If \(\varphi(u,\penalty300  \omega,\penalty300  \omega')\) is an elliptic function with periods \(2\omega\) and \(2\omega'\), then}\NFolio{F24}{313}\FA{q-F24-1-5}
\[\omega\frac{\partial\varphi}{\partial\omega}+\omega'\frac{\partial\varphi}{\partial\omega'}+u\frac{\partial\varphi}{\partial u} = f(u),\tag{5.}\]
\[\FA{q-F24-1-6}\mathopen{}\eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'}+\mathrm{r}(u)\frac{\partial\varphi}{\partial u} = g(u)\tag{6.}\]
\emph{are elliptic functions with the same periods.}

If we regard the derivatives \(\frac{\partial\varphi}{\partial\omega}\) and \(\frac{\partial\varphi}{\partial\omega'}\) in equations \Go{en-q-F24-1-5}{(5.)} and \Go{en-q-F24-1-6}{(6.)} as unknowns, their determinant is\FA{q-F24-1-7}
\[\eta\omega'-\eta'\omega = +\frac{i\pi}{2},\tag{7.}\]
provided that, as we will always do in what follows, we assume the ordinate of \(\tau = \frac{\omega'}{\omega}\) to be positive. Solving those equations thus gives
\[\begin{aligned}\frac{i\pi}{2}\frac{\partial\varphi}{\partial\omega} &= \omega'g(u)-\eta'f(u)+(\eta'u-\omega'\mathrm{r}(u))\varphi'(u),\\ -\frac{i\pi}{2}\frac{\partial\varphi}{\partial\omega'} &= \omega g(u)-\eta f(u)+(\eta u-\omega\mathrm{r}(u))\varphi'(u).\end{aligned}\]

As for finding the functions \(f(u)\) and \(g(u)\), apart from possibly \(u = 0\) they can become infinite only at the same values as \(\varphi(u)\) itself. If \(u_0\) is one of these values, the coefficients of the negative powers in the expansions of \(f(u)\) and \(g(u)\) in powers of \(u-u_0\) are easy to calculate from the corresponding expansion of \(\varphi(u)\). By a well-known theorem (this Journal, vol. 88, p. 154), these coefficients completely determine an elliptic function up to an additive constant.

The same argument that proved Theorem I above also gives the following, more general theorem:

II. \emph{If the function \(\varphi(u,\penalty300  \omega,\penalty300  \omega')\) satisfies the equations}
\[\varphi(u+2\omega) = m\varphi(u),\quad\varphi(u+2\omega') = m'\varphi(u),\tag{8.}\]
\emph{where \(m\) and \(m'\) are two quantities independent of \(u\), \(\omega\), \(\omega'\), then the functions}
\[\omega\frac{\partial\varphi}{\partial\omega}+\omega'\frac{\partial\varphi}{\partial\omega'}+u\frac{\partial\varphi}{\partial u},\quad\eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'}+\mathrm{r}(u)\frac{\partial\varphi}{\partial u}\]
\emph{satisfy the same equations.}

\Head{\SecMark{F24-s2}{§ 2. The Invariants g2, g3}§ 2. The Invariants \(g_2\), \(g_3\).}
We will now apply the theorem just proved to the case in which the function denoted by \(\varphi(u)\) is \(\wp(u)\). This \NFolio{F24}{314}function becomes infinite only at \(u = 0\) (and the congruent values), to the second order, and its expansion in powers of \(u\) begins with
\[\wp(u) = \frac{1}{u^2}+\frac{g_2}{20}u^2+\frac{g_3}{28}u^4+\frac{g_2^2}{1200}u^6+\cdots.\tag{9.}\]
In this case, therefore, the function \(f(u)\) becomes infinite only at \(u = 0\), to the second order, and its expansion begins with \(-\frac{2}{u^2}+au^2+\cdots\). It is thus equal to \(-2\wp(u)\). Since \(\mathrm{r}(u)\) likewise becomes infinite only at \(u = 0\), and its expansion in powers of \(u\) begins with
\[\mathrm{r}(u) = \frac{1}{u}-\frac{g_2}{60}u^3-\frac{g_3}{140}u^5-\frac{g_2^2}{8400}u^7-\cdots,\tag{10.}\]
the function \(g(u)\) becomes infinite only at \(u = 0\), to the fourth order, and its expansion begins with
\[-\frac{2}{u^4}+\frac{2}{15}g_2+bu^2+\cdots.\]
It is therefore equal to
\[-\frac{1}{3}\wp''(u)+\frac{1}{6}g_2 = -2\wp(u)^2+\frac{1}{3}g_2.\]
Hence\FA{q-F24-2-11}
\[\left\{\begin{aligned}\omega\frac{\partial\wp}{\partial\omega}+\omega'\frac{\partial\wp}{\partial\omega'}+u\frac{\partial\wp}{\partial u} &= -2\wp,\\ \eta\frac{\partial\wp}{\partial\omega}+\eta'\frac{\partial\wp}{\partial\omega'}+\mathrm{r}(u)\frac{\partial\wp}{\partial u} &= -2\wp^2+\frac{1}{3}g_2.\end{aligned}\right.\tag{11.}\]
The first of these two formulas also follows easily from the fact that
\[\wp(u) = \frac{1}{u^2}+\sideset{}{'}\sum\left(\frac{1}{(u+2\nu\omega+2\nu'\omega')^2}-\frac{1}{(2\nu\omega+2\nu'\omega')^2}\right)\]
is a homogeneous function of the \((-2)\)\textsuperscript{nd} degree in \(u\), \(\omega\), \(\omega'\).

Expanding both sides of equations \Go{en-q-F24-2-11}{(11.)} in powers of \(u\) and comparing the coefficients of the first few terms gives the relations\FA{q-F24-2-12}
\[\left\{\begin{aligned}&\omega\frac{\partial g_2}{\partial\omega}+\omega'\frac{\partial g_2}{\partial\omega'} = -4g_2,\quad\omega\frac{\partial g_3}{\partial\omega}+\omega'\frac{\partial g_3}{\partial\omega'} = -6g_3,\\ &\eta\frac{\partial g_2}{\partial\omega}+\eta'\frac{\partial g_2}{\partial\omega'} = -6g_3,\quad\eta\frac{\partial g_3}{\partial\omega}+\eta'\frac{\partial g_3}{\partial\omega'} = -\frac{g_2^2}{3}.\end{aligned}\right.\tag{12.}\]
Thus if \(\varphi(\omega, \omega')\) is an arbitrary function of \(\omega\) and \(\omega'\), then\FA{q-F24-2-13}
\[\left\{\begin{aligned}\omega\frac{\partial\varphi}{\partial\omega}+\omega'\frac{\partial\varphi}{\partial\omega'} &= -\left(4g_2\frac{\partial\varphi}{\partial g_2}+6g_3\frac{\partial\varphi}{\partial g_3}\right),\\ \eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'} &= -\frac{1}{3}\left(18g_3\frac{\partial\varphi}{\partial g_2}+g_2^2\frac{\partial\varphi}{\partial g_3}\right).\end{aligned}\right.\tag{13.}\]

\NFolio{F24}{315}Theorem I therefore gives:

III. \emph{If \(\varphi(u,\penalty300  g_2,\penalty300  g_3)\) is an elliptic function with invariants \(g_2\), \(g_3\), then}
\[\left\{\begin{aligned}&4g_2\frac{\partial\varphi}{\partial g_2}+6g_3\frac{\partial\varphi}{\partial g_3}-u\frac{\partial\varphi}{\partial u},\\ &18g_3\frac{\partial\varphi}{\partial g_2}+g_2^2\frac{\partial\varphi}{\partial g_3}-3\mathrm{r}(u)\frac{\partial\varphi}{\partial u}\end{aligned}\right.\tag{14.}\]
\emph{are elliptic functions with the same invariants.}

Taking for \(\varphi\) in formulas \Go{en-q-F24-2-13}{(13.)} the discriminant and the absolute invariant
\[g_6 = g_2^3-27g_3^2,\quad g = \frac{g_2^3}{g_6},\tag{15.}\]
we find\FA{q-F24-2-16}
\[\left\{\begin{aligned}&\omega\frac{\partial g_6}{\partial\omega}+\omega'\frac{\partial g_6}{\partial\omega'} = -12g_6,\quad\omega\frac{\partial g}{\partial\omega}+\omega'\frac{\partial g}{\partial\omega'} = 0,\\ &\eta\frac{\partial g_6}{\partial\omega}+\eta'\frac{\partial g_6}{\partial\omega'} = 0,\quad\eta\frac{\partial g}{\partial\omega}+\eta'\frac{\partial g}{\partial\omega'} = -18\frac{g_2^2g_3}{g_6}.\end{aligned}\right.\tag{16.}\]

If we further set
\[\varpi = \mu\omega+\mu'\omega',\quad\tilde{\eta} = \mu\eta+\mu'\eta',\]
where \(\mu\) and \(\mu'\) are two arbitrary constants, and take the quantity \(\varpi\) for \(\varphi\) in formulas \Go{en-q-F24-2-13}{(13.)}, we find\FA{q-F24-2-17}
\[4g_2\frac{\partial\varpi}{\partial g_2}+6g_3\frac{\partial\varpi}{\partial g_3} = -\varpi,\quad18g_3\frac{\partial\varpi}{\partial g_2}+g_2^2\frac{\partial\varpi}{\partial g_3} = -3\tilde{\eta}.\tag{17.}\]

From formulas \Go{en-q-F24-2-12}{(12.)} we have
\[\begin{vmatrix}\eta\frac{\partial g_2}{\partial\omega}+\eta'\frac{\partial g_2}{\partial\omega'} & \eta\frac{\partial g_3}{\partial\omega}+\eta'\frac{\partial g_3}{\partial\omega'}\\ \omega\frac{\partial g_2}{\partial\omega}+\omega'\frac{\partial g_2}{\partial\omega'} & \omega\frac{\partial g_3}{\partial\omega}+\omega'\frac{\partial g_3}{\partial\omega'}\end{vmatrix} = \begin{vmatrix}6g_3 & \frac{g_2^2}{3}\\ 4g_2 & 6g_3\end{vmatrix}.\]
Applying the multiplication theorem for determinants to the left side and using the customary notation for Jacobian determinants gives\FA{q-F24-2-18}
\[\frac{\partial(g_2, g_3)}{\partial(\omega, \omega')} = -\frac{8}{3\pi i}g_6,\quad\frac{\partial(\omega, \omega')}{\partial(g_2, g_3)} = -\frac{3\pi i}{8}\frac{1}{g_6}.\tag{18.}\]
Solving equations \Go{en-q-F24-2-12}{(12.)}, \Go{en-q-F24-2-16}{(16.)} and \Go{en-q-F24-2-17}{(17.)} gives the formulas\Fn{Formula \Go{en-q-F24-2-20}{(20.)} and formula \Go{en-q-F24-3-31}{(31.)} in the following section were found by a different method by Mr. \emph{Bruns, Ueber die Perioden der elliptischen Integrale erster und zweiter Gattung} \textup{[On the Periods of Elliptic Integrals of the First and Second Kinds]}. Dorpat 1875.}\NFolio{F24}{316}
\[\left\{\begin{aligned}\frac{3\pi i}{2}\frac{\partial g_2}{\partial\omega} &= 12g_2\eta'-18g_3\omega', & \frac{3\pi i}{2}\frac{\partial g_3}{\partial\omega} &= 18g_3\eta'-g_2^2\omega',\\ -\frac{3\pi i}{2}\frac{\partial g_2}{\partial\omega'} &= 12g_2\eta-18g_3\omega, & -\frac{3\pi i}{2}\frac{\partial g_3}{\partial\omega'} &= 18g_3\eta-g_2^2\omega,\end{aligned}\right.\tag{19.}\]
\[\FA{q-F24-2-20}\mathopen{}4g_6\frac{\partial\varpi}{\partial g_2} = 18g_3\tilde{\eta}-g_2^2\varpi,\quad4g_6\frac{\partial\varpi}{\partial g_3} = -12g_2\tilde{\eta}+18g_3\varpi,\tag{20.}\]
\[\FA{q-F24-2-21}\mathopen{}\left\{\begin{aligned}\frac{i\pi}{24}\frac{\partial\log(g_6)}{\partial\omega} &= \eta', & \frac{i\pi}{24}\frac{\partial\log(g_6)}{\partial\omega'} &= -\eta,\\ \frac{i\pi}{36}\frac{\partial g}{\partial\omega} &= -\frac{g_2^2g_3}{g_6}\omega', & \frac{i\pi}{36}\frac{\partial g}{\partial\omega'} &= \frac{g_2^2g_3}{g_6}\omega.\end{aligned}\right.\tag{21.}\]
Together with equation \Go{en-q-F24-1-7}{(7.)}, these give\FA{q-F24-2-22}
\[\frac{i\pi}{24}d\log(g_6) = \eta'd\omega-\eta d\omega' = \omega'd\eta-\omega d\eta'.\tag{22.}\]
Incidentally, these formulas also give
\[\frac{\partial\eta}{\partial\omega}+\frac{\partial\eta'}{\partial\omega'} = 0,\quad\frac{\partial\omega}{\partial\eta}+\frac{\partial\omega'}{\partial\eta'} = 0.\tag{23.}\]

To illustrate Theorem II with an example as well, we will derive the partial differential equation satisfied by the function
\[\mathrm{q}(u) = \frac{\sigma(\mu\omega+\mu'\omega'-u)}{\sigma(\mu\omega+\mu'\omega')\sigma(u)}e^{(\mu\eta+\mu'\eta')u},\tag{24.}\]
provided that \(\mu\) and \(\mu'\) are two quantities independent of \(\omega\) and \(\omega'\) and that \(\mu\omega+\mu'\omega'\) is not a full period. This function satisfies the equations
\[\mathrm{q}(u+2\omega) = e^{-i\pi\mu'}\mathrm{q}(u),\quad\mathrm{q}(u+2\omega') = e^{i\pi\mu}\mathrm{q}(u),\tag{25.}\]
becomes infinite only at \(u = 0\) (and the congruent values), and its expansion in powers of \(u\) begins with
\[\mathrm{q}(u) = \frac{1}{u}-r-\frac{1}{2}(s-r^2)u+\cdots,\]
where we have set\FA{q-F24-2-26}
\[r = \mathrm{r}(\mu\omega+\mu'\omega')-(\mu\eta+\mu'\eta'),\quad s = \wp(\mu\omega+\mu'\omega').\tag{26.}\]
By Theorem II, therefore, the function
\[\eta\frac{\partial\mathrm{q}}{\partial\omega}+\eta'\frac{\partial\mathrm{q}}{\partial\omega'}+\mathrm{r}(u)\frac{\partial\mathrm{q}}{\partial u}\]
satisfies the same equations. It too becomes infinite only at \(u = 0\), and its expansion in powers of \(u\) begins with
\[-\frac{1}{u^3}-\frac{1}{2}(s-r^2)\frac{1}{u}+\cdots.\]
\NFolio{F24}{317}Hence by a well-known theorem of \emph{Hermite} (Compt. Rend. vol. 85, p. 693),
\[\eta\frac{\partial\mathrm{q}(u)}{\partial\omega}+\eta'\frac{\partial\mathrm{q}(u)}{\partial\omega'}+\mathrm{r}(u)\frac{\partial\mathrm{q}(u)}{\partial u} = -\frac{1}{2}(\mathrm{q}''(u)+(s-r^2)\mathrm{q}(u)),\]
or by formula \Go{en-q-F24-2-13}{(13.)},
\[18g_3\frac{\partial\mathrm{q}(u)}{\partial g_2}+g_2^2\frac{\partial\mathrm{q}(u)}{\partial g_3} = \frac{3}{2}(\mathrm{q}''(u)+2\mathrm{r}(u)\mathrm{q}'(u)+(s-r^2)\mathrm{q}(u)).\tag{27.}\]

\Head{\SecMark{F24-s3}{§ 3. The Periods 2η, 2η'}§ 3. The Periods \(2\eta\), \(2\eta'\).}
Formulas \Go{en-q-F24-2-11}{(11.)} and \Go{en-q-F24-2-13}{(13.)} give\Fn{The way Mr. \emph{Weierstrass} derives these differential equations in his lectures is set out by Mr. \emph{Simon} in this Journal, vol. 81, p. 311. Cf. \emph{Weierstrass}, this Journal, vol. 52, p. 352.}\FA{q-F24-3-28}
\[18g_3\frac{\partial\wp(u)}{\partial g_2}+g_2^2\frac{\partial\wp(u)}{\partial g_3} = 3\mathrm{r}(u)\wp'(u)+6\wp(u)^2-g_2.\tag{28.}\]
Since \(\wp(u) = -\mathrm{r}'(u)\), \(\wp''(u) = 6\wp(u)^2-\frac{1}{2}g_2\), the right side is equal to
\[-3(\mathrm{r}\mathrm{r}''+\mathrm{r}'^2)+\frac{3}{2}\wp''-\frac{1}{4}g_2.\]
Integrating the above equation therefore gives\FA{q-F24-3-29}
\[18g_3\frac{\partial\mathrm{r}(u)}{\partial g_2}+g_2^2\frac{\partial\mathrm{r}(u)}{\partial g_3} = -3\mathrm{r}(u)\wp(u)-\frac{3}{2}\wp'(u)+\frac{1}{4}g_2u.\tag{29.}\]
Integrating once more gives
\[18g_3\frac{\partial\log\sigma(u)}{\partial g_2}+g_2^2\frac{\partial\log\sigma(u)}{\partial g_3} = \frac{3}{2}\mathrm{r}(u)^2-\frac{3}{2}\wp(u)+\frac{1}{8}g_2u^2,\]
or\FA{q-F24-3-30}
\[18g_3\frac{\partial\sigma(u)}{\partial g_2}+g_2^2\frac{\partial\sigma(u)}{\partial g_3} = \frac{3}{2}\sigma''(u)+\frac{1}{8}g_2u^2\sigma(u).\tag{30.}\]
If we set
\[\frac{\partial\mathrm{r}}{\partial\omega} = \mathrm{r}_1(u, \omega, \omega'),\quad\frac{\partial\mathrm{r}}{\partial\omega'} = \mathrm{r}_2(u, \omega, \omega'),\]
then by formulas \Go{en-q-F24-2-13}{(13.)}, \Go{en-q-F24-3-29}{(29.)},
\[\eta\mathrm{r}_1(u)+\eta'\mathrm{r}_2(u)+\mathrm{r}(u)\mathrm{r}'(u) = \frac{1}{2}\wp'(u)-\frac{1}{12}g_2u.\]
At \(u = \omega\), since \(\wp'(\omega) = 0\), \(\mathrm{r}(\omega) = \eta\), this gives
\[\eta(\mathrm{r}_1(\omega)+\mathrm{r}'(\omega))+\eta'\mathrm{r}_2(\omega) = -\frac{1}{12}g_2\omega,\]
or
\[\eta\frac{\partial\eta}{\partial\omega}+\eta'\frac{\partial\eta}{\partial\omega'} = -\frac{1}{12}g_2\omega.\]
\NFolio{F24}{318}This equation and its counterpart for \(\eta'\) give the second of the formulas\FA{q-F24-3-31}
\[\left\{\begin{aligned}\omega\frac{\partial\tilde{\eta}}{\partial\omega}+\omega'\frac{\partial\tilde{\eta}}{\partial\omega'} &= -\tilde{\eta}, & 4g_2\frac{\partial\tilde{\eta}}{\partial g_2}+6g_3\frac{\partial\tilde{\eta}}{\partial g_3} &= \tilde{\eta},\\ \eta\frac{\partial\tilde{\eta}}{\partial\omega}+\eta'\frac{\partial\tilde{\eta}}{\partial\omega'} &= -\frac{1}{12}g_2\varpi, & 18g_3\frac{\partial\tilde{\eta}}{\partial g_2}+g_2^2\frac{\partial\tilde{\eta}}{\partial g_3} &= \frac{1}{4}g_2\varpi.\end{aligned}\right.\tag{31.}\]
Hence
\[\begin{vmatrix}\eta\frac{\partial\eta}{\partial\omega}+\eta'\frac{\partial\eta}{\partial\omega'} & \eta\frac{\partial\eta'}{\partial\omega}+\eta'\frac{\partial\eta'}{\partial\omega'}\\ \omega\frac{\partial\eta}{\partial\omega}+\omega'\frac{\partial\eta}{\partial\omega'} & \omega\frac{\partial\eta'}{\partial\omega}+\omega'\frac{\partial\eta'}{\partial\omega'}\end{vmatrix} = \begin{vmatrix}\frac{1}{12}g_2\omega & \frac{1}{12}g_2\omega'\\ \eta & \eta'\end{vmatrix},\]
or by \Go{en-q-F24-1-7}{(7.)},\FA{q-F24-3-32}
\[\frac{\partial(\eta, \eta')}{\partial(\omega, \omega')} = -\frac{1}{12}g_2,\quad\frac{\partial(\omega, \omega')}{\partial(\eta, \eta')} = -\frac{12}{g_2},\quad\frac{\partial(\eta, \eta')}{\partial(g_2, g_3)} = \frac{i\pi}{32}\frac{g_2}{g_6}.\tag{32.}\]
Together with equations \Go{en-q-F24-2-21}{(21.)}, this gives (cf. \emph{Klein}, Math. Ann. vol. XV, p. 86)
\[\frac{\partial^2\log g_6}{\partial\omega^2}\frac{\partial^2\log g_6}{\partial\omega'^2}-\left(\frac{\partial^2\log g_6}{\partial\omega\partial\omega'}\right)^2 = \frac{48}{\pi^2}g_2.\tag{33.}\]

If \(\varphi(\omega, \omega')\) is a function of \(\omega\) and \(\omega'\), then \Go{en-q-F24-2-21}{(21.)} gives
\[\eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'} = \frac{i\pi}{24}\frac{\partial(\log g_6, \varphi)}{\partial(\omega, \omega')} = \frac{i\pi}{24}\frac{\partial(\log g_6, \varphi)}{\partial(\eta, \eta')}\frac{\partial(\eta, \eta')}{\partial(\omega, \omega')},\]
so by \Go{en-q-F24-2-22}{(22.)} and \Go{en-q-F24-3-32}{(32.)},
\[\eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'} = -\frac{1}{12}g_2\left(\omega\frac{\partial\varphi}{\partial\eta}+\omega'\frac{\partial\varphi}{\partial\eta'}\right),\tag{34.}\]
and consequently by \Go{en-q-F24-2-13}{(13.)},
\[\omega\frac{\partial\varphi}{\partial\eta}+\omega'\frac{\partial\varphi}{\partial\eta'} = \frac{4}{g_2}\left(18g_3\frac{\partial\varphi}{\partial g_2}+g_2^2\frac{\partial\varphi}{\partial g_3}\right).\tag{35.}\]
Taking the invariants \(g_2\) and \(g_3\) for \(\varphi\) gives the second row of the formulas
\[\left\{\begin{aligned}\eta\frac{\partial g_2}{\partial\eta}+\eta'\frac{\partial g_2}{\partial\eta'} &= 4g_2, & \eta\frac{\partial g_3}{\partial\eta}+\eta'\frac{\partial g_3}{\partial\eta'} &= 6g_3,\\ \omega\frac{\partial g_2}{\partial\eta}+\omega'\frac{\partial g_2}{\partial\eta'} &= 72\frac{g_3}{g_2}, & \omega\frac{\partial g_3}{\partial\eta}+\omega'\frac{\partial g_3}{\partial\eta'} &= 4g_2.\end{aligned}\right.\tag{36.}\]
If we calculate the values of \(\frac{\partial\tilde{\eta}}{\partial g_2}\) and \(\frac{\partial\tilde{\eta}}{\partial g_3}\) from formulas \Go{en-q-F24-3-31}{(31.)} and use relations \Go{en-q-F24-2-20}{(20.)}, we find the equations
\[\frac{\partial\tilde{\eta}}{\partial g_3}+\frac{\partial\varpi}{\partial g_2} = 0,\quad12\frac{\partial\tilde{\eta}}{\partial g_2}+g_2\frac{\partial\varpi}{\partial g_3} = 0.\tag{37.}\]
\NFolio{F24}{319}Eliminating \(\tilde{\eta}\) or \(\varpi\) then gives the second-order differential equations (cf. \emph{Borchardt}, this Journal, vol. 58, p. 134)
\[\left\{\begin{aligned}&12\frac{\partial^2\varpi}{\partial g_2^2}-g_2\frac{\partial^2\varpi}{\partial g_3^2} = 0,\\ &12\frac{\partial^2\tilde{\eta}}{\partial g_2^2}-g_2\frac{\partial^2\tilde{\eta}}{\partial g_3^2}-\frac{12}{g_2}\frac{\partial\tilde{\eta}}{\partial g_2} = 0.\end{aligned}\right.\tag{38.}\]
The easiest way to reach these formulas is to start from the representation of \(\omega\) and \(\eta\) by integrals over closed paths
\[2\omega = \int\frac{ds}{\sqrt{4s^3-g_2s-g_3}},\quad2\eta = -\int\frac{s\,ds}{\sqrt{4s^3-g_2s-g_3}}.\tag{39.}\]

Let \(D\) be the operator symbol defined by the equations\FA{q-F24-3-40}
\[\left\{\begin{aligned}D\varphi &= 18g_3\frac{\partial\varphi}{\partial g_2}+g_2^2\frac{\partial\varphi}{\partial g_3} = \frac{1}{3}\frac{\partial(g_6, \varphi)}{\partial(g_2, g_3)}\\ &= -3\left(\eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'}\right) = -\frac{i\pi}{8}\frac{\partial(\log g_6, \varphi)}{\partial(\omega, \omega')}.\end{aligned}\right.\tag{40.}\]
If we set \(u = \mu\omega+\mu'\omega'\) in equations \Go{en-q-F24-3-28}{(28.)}, \Go{en-q-F24-3-29}{(29.)}, \Go{en-q-F24-3-30}{(30.)}, where \(\mu\), \(\mu'\) are independent of \(\omega\), \(\omega'\), and use the abbreviations
\[q = \sigma(\mu\omega+\mu'\omega')e^{-\frac{1}{2}(\mu\omega+\mu'\omega')(\mu\eta+\mu'\eta')},\quad t = \wp'(\mu\omega+\mu'\omega')\tag{41.}\]
in addition to the notation \Go{en-q-F24-2-26}{(26.)}, we find the formulas
\[\left\{\begin{aligned}D\log q &= \frac{3}{2}r^2-\frac{3}{2}s, & Dr &= -3rs-\frac{3}{2}t,\\ Ds &= 3rt+6s^2-g_2, & Dt &= 3r(6s^2-\frac{1}{2}g_2)+9st.\end{aligned}\right.\tag{42.}\]

\Head{\SecMark{F24-s4}{§ 4. The Ratio of the Periods and the Absolute Invariant}§ 4. The Ratio of the Periods and the Absolute Invariant.}
If \(\varphi(\omega, \omega')\) is a homogeneous function of degree zero in \(\omega\) and \(\omega'\), and hence a function of the single variable \(\tau = \frac{\omega'}{\omega}\), then
\[\eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'} = -\frac{d\varphi}{d\tau}\frac{\eta\omega'-\eta'\omega}{\omega^2} = \frac{\pi^2}{2\omega^2}\frac{d\varphi}{di\pi\tau}.\tag{\(\alpha\).}\]
For example, by formula \Go{en-q-F24-2-16}{(16.)},
\[\frac{dg}{di\pi\tau} = -\frac{36\omega^2}{\pi^2}\frac{g_2^2g_3}{g_6}.\tag{43.}\]
Therefore\FA{q-F24-4-44}
\[18g_3\frac{\partial\varphi}{\partial g_2}+g_2^2\frac{\partial\varphi}{\partial g_3} = 54\frac{g_2^2g_3}{g_6}\frac{d\varphi}{dg}.\tag{44.}\]

\NFolio{F24}{320}The function
\[f = g_6^{\frac{1}{12}}\tag{45.}\]
is a single-valued homogeneous function of the \((-1)\)\textsuperscript{st} degree in \(\omega\) and \(\omega'\) and, by \Go{en-q-F24-2-16}{(16.)}, satisfies the equation\FA{q-F24-4-46}
\[\eta\frac{\partial f}{\partial\omega}+\eta'\frac{\partial f}{\partial\omega'} = 0.\tag{46.}\]
Thus if \(\varphi\) is a homogeneous function of the \(\nu\)\textsuperscript{th} degree in \(\omega\) and \(\omega'\), then
\[f^\nu\left(\eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'}\right) = \eta\frac{\partial(\varphi f^\nu)}{\partial\omega}+\eta'\frac{\partial(\varphi f^\nu)}{\partial\omega'} = \frac{\pi^2}{2\omega^2}\frac{d(\varphi f^\nu)}{di\pi\tau}.\tag{\(\beta\).}\]

Taking \(\varphi = \frac{1}{\omega}\) in this formula and setting\FA{q-F24-4-47}
\[\psi(\tau) = \frac{\pi}{\omega f},\tag{47.}\]
we find\FA{q-F24-4-48}
\[\frac{\eta\omega}{\pi^2} = -\frac{1}{2}\frac{d\log\psi(\tau)}{d(i\pi\tau)},\quad\frac{\eta}{\pi f} = -\frac{1}{2}\frac{d\psi(\tau)}{di\pi\tau}.\tag{48.}\]
For simplicity, in the remaining formulas of this section we will assume \(f = 1\), so that \(\omega\), \(\eta\), \(g_2\), \(g_3\) now stand for the expressions we have so far denoted by \(\omega f\), \(\eta f^{-1}\), \(g_2f^{-4}\), \(g_3f^{-6}\). They are thus functions of \(\tau\) or \(g\). The equation \(f = 1\) does allow a function of \(\omega\) and \(\omega'\) or of \(g_2\) and \(g_3\) to be written in different forms. But by relation \Go{en-q-F24-4-46}{(46.)}, the expression
\[\eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'}\quad\text{or}\quad18g_3\frac{\partial\varphi}{\partial g_2}+g_2^2\frac{\partial\varphi}{\partial g_3}\]
is independent of how \(\varphi\) is expressed in terms of \(\omega\), \(\omega'\) or \(g_2\), \(g_3\).

If we set \(\varphi = \varpi\) or \(\tilde{\eta}\) in formula \Go{en-q-F24-4-44}{(44.)}, then by \Go{en-q-F24-2-17}{(17.)} and \Go{en-q-F24-3-31}{(31.)} we find
\[18g_2^2g_3\frac{d\varpi}{dg} = -\tilde{\eta},\quad216g_2g_3\frac{d\tilde{\eta}}{dg} = \varpi.\tag{49.}\]
Eliminating \(\tilde{\eta}\) or \(\varpi\) gives (cf. \emph{Bruns}, loc. cit. p. 5; \emph{Dedekind}, this Journal, vol. 83, p. 280)
\[\left\{\begin{aligned}6g(g-1)\frac{d^2\varpi}{dg^2}+(7g-4)\frac{d\varpi}{dg}+\frac{1}{24}\varpi &= 0,\\ 6g(g-1)\frac{d^2\tilde{\eta}}{dg^2}+(5g-2)\frac{d\tilde{\eta}}{dg}+\frac{1}{24}\tilde{\eta} &= 0.\end{aligned}\right.\tag{50.}\]
Taking \(\varphi = g_2\) or \(g_3\) in formula (\(\beta\).) gives, by \Go{en-q-F24-2-12}{(12.)},
\[\psi(\tau)^2\frac{dg_2}{di\pi\tau} = -12g_3,\quad\psi(\tau)^2\frac{dg_3}{di\pi\tau} = -\frac{2}{3}g_2^2.\tag{51.}\]
\NFolio{F24}{321}If we further take \(\varphi = \eta\), then by \Go{en-q-F24-3-31}{(31.)} we find
\[\frac{\pi^2}{2\omega^2}\frac{d\eta}{di\pi\tau} = \eta\frac{\partial\eta}{\partial\omega}+\eta'\frac{\partial\eta}{\partial\omega'} = -\frac{g_2}{12}\omega.\]
Hence
\[\frac{g_2}{12} = -\frac{\pi^2}{2\omega^3}\frac{d\eta}{d(i\pi\tau)},\]
or, on substituting for \(\omega\) and \(\eta\omega\) their values from \Go{en-q-F24-4-47}{(47.)} and \Go{en-q-F24-4-48}{(48.)},\FA{q-F24-4-52}
\[\frac{1}{3}g_2 = \psi(\tau)^3\frac{d^2\psi(\tau)}{(di\pi\tau)^2}.\tag{52.}\]
Finally, taking in turn \(\varphi = g_2\), \(g_3\), \(g_2^2\), \(g_2g_3\), and so on, and making similar rearrangements, we find\FA{q-F24-4-53}
\[\left\{\begin{aligned}4g_3 &= -\frac{1}{2}\psi(\tau)^4\frac{d^3(\psi(\tau)^2)}{(di\pi\tau)^3},\\ 3g_2^2 &= \frac{1}{3}\psi(\tau)^5\frac{d^4(\psi(\tau)^3)}{(di\pi\tau)^4},\\ \frac{1}{3}\cdot2^8g_2g_3 &= -\frac{1}{4}\psi(\tau)^6\frac{d^5(\psi(\tau)^4)}{(di\pi\tau)^5},\\ \frac{647}{9}g_2^3+32\ldotp37g_3^2 &= \frac{1}{5}\psi(\tau)^7\frac{d^6(\psi(\tau)^5)}{(di\pi\tau)^6},\\ 2^6\ldotp3^4g_2^2g_3 &= -\frac{1}{6}\psi(\tau)^8\frac{d^7(\psi(\tau)^6)}{(di\pi\tau)^7}.\end{aligned}\right.\tag{53.}\]
In general we find that
\[\psi_n = \frac{(-1)^n}{n-1}\psi(\tau)^{n+1}\frac{d^n(\psi(\tau)^{n-1})}{(di\pi\tau)^n} = (-1)^n\psi(\tau)^{n+1}\frac{d^{n-1}(\psi(\tau)^{n-2}\psi'(\tau))}{i\pi(di\pi\tau)^{n-1}}\]
is a polynomial in \(\frac{g_2}{3}\) and \(4g_3\) with positive integer coefficients, using the recursion formula
\[2\psi_n = -2\psi^2\frac{d\psi_{n-1}}{di\pi\tau}+\binom{n}{2}\psi_2\psi_{n-2}+\binom{n}{3}\psi_3\psi_{n-3}+\cdots+\binom{n}{2}\psi_{n-2}\psi_2,\tag{54.}\]
which follows easily from \emph{Lagrange}'s inversion formula\Fn{More generally, if \(u\) and \(v\) are two functions of \(x\), this formula gives the identities
\[\begin{aligned}\sum\limits_\lambda{}_0^n\binom{n}{\lambda}\frac{1}{\lambda+1}D_x^\lambda(u^{\lambda+1})D_x^{n-\lambda}(u^{-\lambda-1}v) &= D_x^n(v),\\ \sum\limits_\lambda{}_0^n(-1)^\lambda\binom{n}{\lambda}\frac{1}{\lambda+1}u^{-\lambda-1}D_x^{n-\lambda}(vD_x^\lambda u^{\lambda+1}) &= D_x^n(v).\end{aligned}\]
}. In this equation,
\[-\psi^2\frac{d\psi_{n-1}}{di\pi\tau} = +\frac{2}{3}\left(18g_3\frac{\partial\psi_{n-1}}{\partial g_2}+g_2^2\frac{\partial\psi_{n-1}}{\partial g_3}\right).\]
\NFolio{F24}{322}Relations \Go{en-q-F24-4-52}{(52.)} and \Go{en-q-F24-4-53}{(53.)} give the third-order differential equation for \(\psi(\tau)\) (cf. \emph{Jacobi}, this Journal, vol. 36, p. 103)\FA{q-F24-4-55}
\[\left[3\psi(\tau)^3\frac{d^2\psi(\tau)}{(di\pi\tau)^2}\right]^3-27\left[\frac{1}{8}\psi(\tau)^4\frac{d^3(\psi(\tau)^2)}{(di\pi\tau)^3}\right]^2 = 1.\tag{55.}\]

\Head{\SecMark{F24-s5}{§ 5. Transformation of the Periods}§ 5. Transformation of the Periods.}
In place of the independent variables \(\omega\), \(\omega'\) we introduce two new variables \(\Omega\), \(\Omega'\) by the linear substitutions\FA{q-F24-5-56}
\[\left\{\begin{aligned}\omega &= a\Omega+b\Omega',\\ \omega' &= c\Omega+d\Omega',\end{aligned}\right.\tag{56.}\]
whose determinant we take to be
\[ad-bc = 1,\tag{57.}\]
leaving their coefficients otherwise arbitrary. We denote by
\[\Eta,\quad\Eta',\quad\Tau,\quad G_2,\quad G_3,\quad G_6,\quad F,\quad G\]
the expressions formed from \(\Omega\), \(\Omega'\) in the same way as
\[\eta,\quad\eta',\quad\tau,\quad g_2,\quad g_3,\quad g_6,\quad f,\quad g\]
are formed from \(\omega\), \(\omega'\). The equation\Fn{Of course we exclude the case in which there are no pairs of corresponding values \(\tau\) and \(\Tau\) with positive ordinates, as happens, for example, when \(a\), \(b\), \(c\), \(d\) are purely imaginary.}
\[\Eta\Omega'-\Eta'\Omega = \frac{i\pi}{2}\]
becomes, under substitution \Go{en-q-F24-5-56}{(56.)},
\[(a\Eta+b\Eta')\omega'-(c\Eta+d\Eta')\omega = \frac{i\pi}{2}.\]
Comparing this with relation \Go{en-q-F24-1-7}{(7.)} shows that the quantity \(G_1\) defined by the first of the two equations
\[\left\{\begin{aligned}a\Eta+b\Eta' &= \eta+G_1\omega,\\ c\Eta+d\Eta' &= \eta'+G_1\omega'\end{aligned}\right.\tag{58.}\]
also satisfies the second. Thus if \(\varphi\) is a function of \(\omega\) and \(\omega'\) and hence also of \(\Omega\) and \(\Omega'\), then\FA{q-F24-5-59}
\[\Eta\frac{\partial\varphi}{\partial\Omega}+\Eta'\frac{\partial\varphi}{\partial\Omega'} = \eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'}+G_1\left(\omega\frac{\partial\varphi}{\partial\omega}+\omega'\frac{\partial\varphi}{\partial\omega'}\right);\tag{59.}\]
\NFolio{F24}{323}in particular, if \(\varphi\) is a homogeneous function of the \(\nu\)\textsuperscript{th} degree,
\[\Eta\frac{\partial\varphi}{\partial\Omega}+\Eta'\frac{\partial\varphi}{\partial\Omega'} = \eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'}+\nu G_1\varphi,\]
or by \Go{en-q-F24-2-13}{(13.)},
\[18G_3\frac{\partial\varphi}{\partial G_2}+G_2^2\frac{\partial\varphi}{\partial G_3} = 18g_3\frac{\partial\varphi}{\partial g_2}+g_2^2\frac{\partial\varphi}{\partial g_3}-3\nu G_1\varphi.\tag{60.}\]
If in equation \Go{en-q-F24-5-59}{(59.)} we take for \(\varphi\) on the left side \(a\Eta+b\Eta'\) and on the right side \(\eta+G_1\omega\), then by \Go{en-q-F24-3-31}{(31.)} and \Go{en-q-F24-3-40}{(40.)} we find\FA{q-F24-5-61}
\[G_2-g_2 = 12G_1^2+4DG_1.\tag{61.}\]
Taking \(\varphi = G_2\), \(G_3\), \(G_6\) in the same equation gives\FA{q-F24-5-62}
\[18G_3 = 12G_1G_2+DG_2,\tag{62.}\]
\[DG_3 = G_2^2-18G_1G_3,\tag{63.}\]
\[\FA{q-F24-5-64}\mathopen{}DG_6 = -36G_1G_6,\quad G_1 = -\frac{1}{36}D\log(G_6).\tag{64.}\]
Elimination then gives
\[9(G_3-g_3) = 6G_1g_2+72G_1^3+36G_1DG_1+2D^2G_1,\tag{65.}\]
\[D^3G_1+36G_1D^2G_1-54(DG_1)^2-33g_2DG_1+135g_3G_1-54g_2G_1^2 = 0.\tag{66.}\]

Equation \Go{en-q-F24-5-64}{(64.)} gives the relation\FA{q-F24-5-67}
\[G_1 = -\frac{1}{3}\frac{DF}{F},\tag{67.}\]
which can be split into the two equations
\[\left\{\begin{aligned}-\frac{i\pi}{2}\frac{\partial\log F}{\partial\omega'} &= \eta+G_1\omega = a\Eta+b\Eta',\\ \frac{i\pi}{2}\frac{\partial\log F}{\partial\omega} &= \eta'+G_1\omega' = c\Eta+d\Eta'.\end{aligned}\right.\tag{68.}\]
Substituting expression \Go{en-q-F24-5-67}{(67.)} in \Go{en-q-F24-5-61}{(61.)} and \Go{en-q-F24-5-62}{(62.)} gives the elegant formulas
\[G_2-g_2 = \frac{4}{3}FD^2(F^{-1}),\tag{69.}\]
\[G_3-g_3 = \frac{1}{27}F^2D^3(F^{-2})-\frac{2}{9}g_2\frac{DF}{F},\tag{70.}\]
and from them the third-order differential equation for \(F\)
\[[3g_2+4FD^2(F^{-1})]^3-[27g_3-6g_2D\log F+F^2D^3(F^{-2})]^2 = 27F^{12}.\tag{71.}\]

With the help of formulas \Go{en-q-F24-2-18}{(18.)} and \Go{en-q-F24-5-56}{(56.)}, the equation
\[\frac{\partial(G_2, G_3)}{\partial(g_2, g_3)} = \frac{\partial(G_2, G_3)}{\partial(\Omega, \Omega')}\frac{\partial(\Omega, \Omega')}{\partial(\omega, \omega')}\frac{\partial(\omega, \omega')}{\partial(g_2, g_3)}\]
gives the relation
\[\frac{\partial(G_2, G_3)}{\partial(g_2, g_3)} = \frac{G_6}{g_6}.\tag{72.}\]

\NFolio{F24}{324}If \(y\) is a function of the variable \(x\), if \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are constants, and if \(\alpha\delta-\beta\gamma\) is nonzero, then
\[(\alpha\delta-\beta\gamma)^n\frac{d^ny}{\left(d\frac{\gamma+\delta x}{\alpha+\beta x}\right)^n} = (\alpha+\beta x)^{n+1}\frac{d^n(\alpha+\beta x)^{n-1}y}{dx^n}.\tag{73.}\]
With this identity we can express the derivatives with respect to \(\Tau\) in terms of derivatives with respect to \(\tau\) in the formulas that result when we replace \(\omega\), \(\omega'\) by \(\Omega\), \(\Omega'\) in \Go{en-q-F24-4-52}{(52.)}, \Go{en-q-F24-4-53}{(53.)}. If we set
\[\Psi(\tau) = \frac{\pi}{\omega F} = (d-b\tau)\psi\left(\frac{-c+a\tau}{d-b\tau}\right),\tag{74.}\]
we thus find the equations\FA{q-F24-5-75}
\[\left\{\begin{aligned}\frac{1}{3}\frac{G_2}{F^4} &= \Psi(\tau)^3\frac{d^2\Psi(\tau)}{(di\pi\tau)^2},\\ 4\frac{G_3}{F^6} &= -\frac{1}{2}\Psi(\tau)^4\frac{d^3(\Psi(\tau)^2)}{(di\pi\tau)^3},\\ 3\frac{G_2^2}{F^8} &= \frac{1}{3}\Psi(\tau)^5\frac{d^4(\Psi(\tau)^3)}{(di\pi\tau)^4},\\ \frac{2^8}{3}\frac{G_2G_3}{F^{10}} &= -\frac{1}{4}\Psi(\tau)^6\frac{d^5(\Psi(\tau)^4)}{(di\pi\tau)^5},\quad\text{and so on}.\end{aligned}\right.\tag{75.}\]
These relations, as well as the relation corresponding to equation \Go{en-q-F24-4-48}{(48.)}
\[\frac{a\Eta+b\Eta'}{\pi F} = -\frac{1}{2}\frac{d\Psi(\tau)}{di\pi\tau},\tag{76.}\]
can be derived directly by noting that if \(\varphi\) is a homogeneous function of degree zero in \(\omega\) and \(\omega'\), then by \Go{en-q-F24-5-59}{(59.)},\FA{q-F24-5-77}
\[\eta\frac{\partial\varphi}{\partial\omega}+\eta'\frac{\partial\varphi}{\partial\omega'} = \Eta\frac{\partial\varphi}{\partial\Omega}+\Eta'\frac{\partial\varphi}{\partial\Omega'}.\tag{77.}\]
Incidentally, the first two equations \Go{en-q-F24-5-75}{(75.)} show that the function \(\Psi(\tau)\), which contains three arbitrary constants, is the general integral of differential equation \Go{en-q-F24-4-55}{(55.)}.

From formulas \Go{en-q-F24-4-44}{(44.)} and \Go{en-q-F24-5-77}{(77.)} we have, if \(\varphi\) is a function of \(\tau\) or \(g\), the relation\FA{q-F24-5-78}
\[D\varphi = 54\frac{g_2^2g_3}{g_6}\frac{d\varphi}{dg} = 54\frac{G_2^2G_3}{G_6}\frac{d\varphi}{dG}.\tag{78.}\]
Taking \(\varphi = G\) in this relation gives
\[DG = \frac{54G_2^2G_3}{G_6},\quad\frac{dG}{dg} = \frac{g_6G_2^2G_3}{g_2^2g_3G_6},\tag{79.}\]
\NFolio{F24}{325}and hence
\[G_2 = \frac{(DG)^2}{2^23^3G(G-1)},\quad\frac{G_2}{g_2} = \frac{g(g-1)}{G(G-1)}\left(\frac{dG}{dg}\right)^2,\tag{80.}\]
\[G_3 = \frac{(DG)^3}{2^33^6G^2(G-1)},\quad\frac{G_3}{g_3} = \frac{g^2(g-1)}{G^2(G-1)}\left(\frac{dG}{dg}\right)^3,\tag{81.}\]
\[F^2 = \frac{DG}{6\sqrt{3}G^{\frac{2}{3}}(G-1)^{\frac{1}{2}}},\quad\frac{F^2}{f^2} = \frac{g^{\frac{2}{3}}(g-1)^{\frac{1}{2}}}{G^{\frac{2}{3}}(G-1)^{\frac{1}{2}}}\frac{dG}{dg}.\tag{82.}\]
If we set, for short,
\[r = 6\sqrt{3}g^{\frac{2}{3}}(g-1)^{\frac{1}{2}},\quad R = 6\sqrt{3}G^{\frac{2}{3}}(G-1)^{\frac{1}{2}},\]
then by \Go{en-q-F24-5-78}{(78.)},
\[D\varphi = f^2r\frac{d\varphi}{dg} = F^2R\frac{d\varphi}{dG},\]
so if we choose an arbitrary function of \(g\) as the independent variable,
\[\frac{F^2}{f^2} = \frac{dG}{R}:\frac{dg}{r}.\]
Since \(D\varphi = 0\) when \(\varphi\) is a function of \(f\), formula \Go{en-q-F24-5-67}{(67.)} gives
\[\begin{aligned}G_1 &= -\frac{1}{6}D\log\left(\frac{F^2}{f^2}\right) = \frac{1}{6}\left(D\left(\log\frac{dg}{r}\right)-D\left(\log\frac{dG}{R}\right)\right)\\ &= \frac{1}{6}\left(f^2r\frac{d}{dg}\left(\log\frac{dg}{r}\right)-F^2R\frac{d}{dG}\left(\log\frac{dG}{R}\right)\right),\end{aligned}\]
or, if we set
\[p = r\frac{d^2g}{dg^2}-\frac{dr}{dg},\quad P = R\frac{d^2G}{dG^2}-\frac{dR}{dG},\]
\[6G_1 = -D\log\frac{F^2}{f^2} = f^2p-F^2P.\]
Consequently
\[\begin{aligned}6DG_1 &= f^2Dp-F^2DP-PF^2D\log\left(\frac{F^2}{f^2}\right)\\ &= f^2Dp-F^2DP+PF^2(f^2p-F^2P).\end{aligned}\]
Substituting these expressions for \(G_1\) and \(DG_1\) in formula \Go{en-q-F24-5-61}{(61.)} and simplifying a little gives
\[3g_2+2f^2Dp+f^4p^2 = 3G_2+2F^2DP+F^4P^2,\]
or, since
\[g_2 = \frac{f^4r^2}{3\ldotp36g(g-1)},\]
\[f^4r^2\left(\frac{1}{36g(g-1)}+\frac{p^2}{r^2}+\frac{2}{r}\frac{dp}{dg}\right) = F^4R^2\left(\frac{1}{36G(G-1)}+\frac{P^2}{R^2}+\frac{2}{R}\frac{dP}{dG}\right).\]
\NFolio{F24}{326}If we therefore set
\[\begin{aligned}[][g] &= \frac{1}{36g(g-1)}+\frac{p^2}{r^2}+\frac{2}{r}\frac{dp}{dg}\\ &= \frac{1}{36g(g-1)}+\left(\frac{d\log dg}{dg}\right)^2+2\frac{d^2\log dg}{dg^2}-\left(\frac{d\log r}{dg}\right)^2-2\frac{d^2\log r}{dg^2}\\ &= 2\frac{d^3g}{dg^3}-3\left(\frac{d^2g}{dg^2}\right)^2+\frac{8}{9g^2}-\frac{23}{36g(g-1)}+\frac{3}{4(g-1)^2},\end{aligned}\]
then the relation
\[f^4r^2:F^4R^2 = dg^2:dG^2\]
gives the third-order differential equation (\emph{Dedekind}, this Journal, vol. 83, p. 280)
\[[g]dg^2 = [G]dG^2.\tag{83.}\]

If the ratios of the constants \(a\), \(b\), \(c\), \(d\) are rational, then \(G_1\) (or \(F\) or \(G\)) is a root of an algebraic equation whose coefficients are rational functions of \(g_2\), \(g_3\) (or of \(g_2\), \(g_3\), \(f\) or of \(g\)). Using this equation we can express \(DG_1\) and \(D^2G_1\), and consequently, with the help of formulas \Go{en-q-F24-5-61}{(61.)}, \Go{en-q-F24-5-62}{(62.)}, the quantities \(G_2\) and \(G_3\), rationally in terms of \(G_1\), \(g_2\), \(g_3\).

By formula \Go{en-q-F24-3-30}{(30.)}, the function
\[\bar{\sigma}(u) = \sigma(u, \Omega, \Omega')\]
satisfies the differential equation
\[18G_3\frac{\partial\bar{\sigma}(u)}{\partial G_2}+G_2^2\frac{\partial\bar{\sigma}(u)}{\partial G_3} = \frac{3}{2}\bar{\sigma}''(u)+\frac{1}{8}G_2u^2\bar{\sigma}(u).\]
By \Go{en-q-F24-5-59}{(59.)}, this gives the relation
\[D\bar{\sigma}(u) = \frac{3}{2}\bar{\sigma}''(u)-3G_1u\bar{\sigma}'(u)+\frac{1}{8}G_2u^2\bar{\sigma}(u)+3G_1\bar{\sigma}(u),\]
which the substitution
\[\bar{\sigma}(u) = e^{\frac{1}{2}G_1u^2}\varphi(u)\]
turns into
\[D\varphi(u) = \frac{3}{2}\varphi''(u)+\frac{9}{2}G_1\varphi(u)+\frac{1}{8}g_2u^2\varphi(u).\]
We now make the special assumption that
\[a = \frac{\alpha}{\sqrt{n}},\quad b = \frac{\beta}{\sqrt{n}},\quad c = \frac{\gamma}{\sqrt{n}},\quad d = \frac{\delta}{\sqrt{n}},\]
so that
\[\alpha\delta-\beta\gamma = n,\tag{84.}\]
where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are integers and \(n\) is a positive integer. For this case we will change the notation introduced above by writing, in place of
\[\Omega,\quad\Omega',\quad u,\quad\varphi(u),\quad G_1,\quad G_2,\quad G_3,\]\NFolio{F24}{327}
\[\sqrt{n}\Omega,\quad\sqrt{n}\Omega',\quad\sqrt{n}u,\quad\sqrt{n}\varphi(u),\quad\frac{1}{n}G_1,\quad\frac{1}{n^2}G_2,\quad\frac{1}{n^3}G_3\]
throughout. Then
\[nD\varphi(u) = \frac{3}{2}\varphi''(u)+\frac{9}{2}G_1\varphi(u)+\frac{1}{8}n^2g_2u^2\varphi(u),\]
or, if we set
\[\varphi(u) = \sigma(u)^n\chi(u),\]
\[nD\chi(u) = \frac{3}{2}\chi''(u)+3n\frac{\sigma'(u)}{\sigma(u)}\chi'(u)+\frac{3}{2}n(n-1)\frac{\sigma'(u)^2-\sigma(u)\sigma''(u)}{\sigma(u)^2}\chi(u)+\frac{9}{2}G_1\chi(u).\]
If we now introduce the quantity \(s = \wp(u,\penalty300  \omega,\penalty300  \omega')\) in place of \(u\) as the independent variable, so that \(\chi(u,\penalty300  \omega,\penalty300  \omega')\) becomes \(B(s,\penalty300  g_2,\penalty300  g_3)\), we find (\emph{Kiepert}, this Journal, vol. 88, p. 209):
\[\left\{\begin{aligned}&4nDB = 6(4s^3-g_2s-g_3)\frac{\partial^2B}{\partial s^2}\\ &-(12(2n-3)s^2-(4n-3)g_2)\frac{\partial B}{\partial s}+6(n(n-1)s+3G_1)B.\end{aligned}\right.\tag{85.}\]
If \(n = 2m+1\) is odd, then, as is well known, \(B\) is a polynomial of the \(m\)\textsuperscript{th} degree in \(s\)
\[B = s^m+B_1s^{m-1}+B_2s^{m-2}+\cdots+B_m.\]
The differential equation just derived gives the recursion formula connecting the coefficients of this function
\[\left\{\begin{aligned}&6(2\mu+2)(2\mu+3)B_{\mu+1} = 4nDB_\mu-18G_1B_\mu\\ &-\frac{1}{2}(n-2\mu+1)(n+6\mu)g_2B_{\mu-1}+\frac{3}{2}(n-2\mu+1)(n-2\mu+3)g_3B_{\mu-2}.\end{aligned}\right.\tag{86.}\]
In particular, the formulas
\[G_2-n^2g_2 = 12G_1^2+4nDG_1,\quad18G_3 = 12G_1G_2+nDG_2,\]
which take the place of \Go{en-q-F24-5-61}{(61.)}, \Go{en-q-F24-5-62}{(62.)}, give the values
\[\begin{aligned}&2B_1 = -G_1,\quad240B_2 = 30G_1^2-G_2-(5n-6)g_2,\\ &3360B_3 = -70G_1^3+7G_1G_2+7(5n-18)G_1g_2-4G_3-4(14n-15)g_3.\end{aligned}\]

Zurich, April 1881.

\UnitStart{F25}{1}{1882b. Elliptic Functions of the Second Kind}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 93 (1882), pp.~53–68}
\NFolio{F25}{53}\ChapTitle{On Elliptic Functions of the Second Kind}
\Center{(By Mr. \emph{G. Frobenius} in Zurich)}
\ShortRule
Following Mr. \emph{Hermite}, we call any function that has the character of a rational function at every finite point and whose logarithmic derivative is doubly periodic an \emph{elliptic function of the second kind}. (Comptes Rendus, vol. 85). If \(2\omega\) and \(2\omega'\) are the periods of \(\frac{\varphi'(u)}{\varphi(u)}\), then
\[\varphi(u+2\omega) = m\varphi(u),\quad\varphi(u+2\omega') = m'\varphi(u),\tag{1.}\]
where \(m\) and \(m'\) are two constants called the \emph{multipliers} of \(\varphi(u)\). It is convenient to introduce in their place two other constants \(\mu\) and \(\mu'\), which I define by the equations
\[m = e^{-2\pi i\mu'},\quad m' = e^{2\pi i\mu}\tag{2.}\]
and call the \emph{parameters} of \(\varphi(u)\) (corresponding to the periods \(2\omega\) and \(2\omega'\)). They may be increased or decreased by arbitrary integers without changing their meaning.

If \(\nu\) and \(\nu'\) are two integers, then\FA{q-F25-0-3}
\[\varphi(u+2\nu\omega+2\nu'\omega') = e^{2\pi i(\mu\nu'-\mu'\nu)}\varphi(u).\tag{3.}\]
Thus if
\[\begin{aligned}\omega_1 &= \alpha\omega+\beta\omega', & \varepsilon\mu &= \alpha\mu_1+\gamma\mu'_1,\\ \omega'_1 &= \gamma\omega+\delta\omega', & \varepsilon\mu' &= \beta\mu_1+\delta\mu'_1,\end{aligned}\]
where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are four integers and the determinant \(\varepsilon = \alpha\delta-\beta\gamma\) is nonzero, then \(\mu_1\), \(\mu'_1\) are the parameters corresponding to the periods \(2\omega_1\), \(2\omega'_1\).

If \(\mu\), \(\mu'\) are both zero, then \(\varphi(u)\) is an elliptic function of the first kind. In the theory of elliptic functions of the second kind, however, it is not only this case that must be treated as exceptional, but more generally the case where \(2\mu\omega+2\mu'\omega'\) is a period, so that two integers \(\nu\), \(\nu'\) can be chosen with \(\mu\omega+\mu'\omega' = \nu\omega+\nu'\omega'\). (Cf. \emph{Mittag-Leffler}, \NFolio{F25}{54}Comptes Rendus vol. 90, p. 177.) For under this assumption, if we set
\[\frac{a}{i\pi} = -\frac{\mu'-\nu'}{\omega} = \frac{\mu-\nu}{\omega'},\]
then \(\varphi(u) = e^{au}\psi(u)\), where \(\psi(u)\) is a doubly periodic function. I leave this case, which is of little interest, entirely out of account here. Whenever several elliptic functions of the second kind are considered together in what follows, I always assume, unless the contrary is expressly stated, that they have not only the same periods but also the same parameters.

\Head{\SecMark{F25-s1}{§ 1. General Properties}§ 1. General Properties.}
The \emph{Weierstrass} function \(\sigma(u)\) satisfies the equation\FA{q-F25-1-4}
\[\sigma(u+2\nu\omega+2\nu'\omega') = (-1)^{\nu\nu'+\nu+\nu'}e^{2(\nu\eta+\nu'\eta')(u+\nu\omega+\nu'\omega')}\sigma(u),\tag{4.}\]
where \(\nu\), \(\nu'\) are two integers. The constants entering this formula satisfy the relation\FA{q-F25-1-5}
\[\eta\omega'-\eta'\omega = +\frac{i\pi}{2}\tag{5.}\]
or \(-\frac{i\pi}{2}\), according as the ordinate of the complex quantity \(\tau = \frac{\omega'}{\omega}\) is positive or negative. If \(2\omega\), \(2\omega'\) are chosen so that this ordinate is positive, then the function\FA{q-F25-1-6}
\[\mathrm{q}(u) = \frac{\sigma(2\mu\omega+2\mu'\omega'-u)}{\sigma(2\mu\omega+2\mu'\omega')\sigma(u)}e^{(2\mu\eta+2\mu'\eta')u}\tag{6.}\]
satisfies condition \Go{en-q-F25-0-3}{(3.)} and is therefore an elliptic function of the second kind with parameters \(\mu\), \(\mu'\). With its help the theory of elliptic functions of the second kind can be reduced entirely to that of functions of the first kind.

The function \(\mathrm{q}(u)\), which remains unchanged if \(\mu\), \(\mu'\) change by integers, becomes infinite to the first order only at the value 0 (and the congruent values), and its expansion in powers of \(u\) begins with \(\frac{1}{u}\); it vanishes only at the value \(k = 2\mu\omega+2\mu'\omega'\).

Since the quotient of any two elliptic functions of the second kind is doubly periodic, every such function is \(\varphi(u) = \mathrm{q}(u)\psi(u)\), where \(\psi(u)\) is an elliptic function of the first kind. If \(\varphi(u)\) becomes \NFolio{F25}{55}infinite at no value, then \(\psi(u)\) can become infinite only at \(u = k\), to the first order. But an elliptic function \(\psi(u)\) that becomes infinite at no more than one value is a constant. Since, further, \(\psi(u) = 0\) at \(u = 0\), it follows that \(\psi(u)\) vanishes identically.

I. \emph{An elliptic function of the second kind that becomes infinite at no value vanishes identically.}

Since the function \(\varphi(u)\) has the character of a rational function at every finite point, it can become infinite at only a finite number of incongruent values \(b_1\), \(b_2\), \(\ldots\) \(b_n\), and can vanish at only a finite number of values \(a_1\), \(a_2\), \(\ldots\) \(a_m\). The elliptic function \(\psi(u)\) then becomes infinite at the \(n+1\) values \(b_1\), \(b_2\), \(\ldots\) \(b_n\), \(k\), and is zero at the \(m+1\) values \(a_1\), \(a_2\), \(\ldots\) \(a_m\), 0. But a doubly periodic function is zero at as many values as it is infinite, if each value is counted as many times as its order indicates, and the sum of the values at which it vanishes is congruent to the sum of the values at which it becomes infinite. It follows that:

II. \emph{An elliptic function of the second kind is zero at as many incongruent values as it is infinite.}

III. \emph{If \(a_1\), \(a_2\), \(\ldots\) \(a_n\) are the incongruent values at which an elliptic function of the second kind vanishes, and \(b_1\), \(b_2\), \(\ldots\) \(b_n\) are the values at which it becomes infinite, then}\FA{q-F25-1-7}
\[\sum a-\sum b \equiv 2\mu\omega+2\mu'\omega'.\tag{7.}\]

By suitably changing the quantities \(a\), \(b\) by periods or the parameters \(\mu\), \(\mu'\) by integers, we can always arrange that
\[\sum a-\sum b = 2\mu\omega+2\mu'\omega'.\]
The last two theorems can also be found directly by calculating the integral \(\int(u-c)\frac{\varphi'(u)}{\varphi(u)}du\) taken over the boundary of a period parallelogram, where \(c\) is an undetermined constant. Thus, while an elliptic function of the first kind takes every arbitrary value equally often within a period parallelogram, for elliptic functions of the second kind this holds in general only for the values 0 and \(\infty\). Let us call the number \(n\) the \emph{order} of the function \(\varphi(u)\). If
\[\sum a-\sum b = 2(\mu+\nu)\omega+2(\mu'+\nu')\omega',\tag{8.}\]
where \(\nu\), \(\nu'\) are integers, \NFolio{F25}{56}then\FA{q-F25-1-9}
\[\varphi(u) = C\frac{\sigma(u-a_1)\sigma(u-a_2)\ldots\sigma(u-a_n)}{\sigma(u-b_1)\sigma(u-b_2)\ldots\sigma(u-b_n)}e^{2((\mu+\nu)\eta+(\mu'+\nu')\eta')u},\tag{9.}\]
where \(C\) is a constant. For by formula \Go{en-q-F25-1-4}{(4.)}, the quantity \(C\) defined by equation \Go{en-q-F25-1-9}{(9.)} is a doubly periodic function of \(u\) that becomes infinite at no value.

Suppose the elliptic function of the second kind \(\varphi(u)\) becomes infinite at \(u = a\) to the \(\alpha\)\textsuperscript{th} order, at \(u = b\) to the \(\beta\)\textsuperscript{th} order, and so on, and suppose that in its expansions in the neighborhoods of the points in question, the terms containing negative powers of the increment of the argument are as follows:
\[\begin{aligned}&A(u-a)^{-1}+A_1D(u-a)^{-1}+A_2D^2(u-a)^{-1}+\cdots+A_{\alpha-1}D^{\alpha-1}(u-a)^{-1},\\ &B(u-b)^{-1}+B_1D(u-b)^{-1}+B_2D^2(u-b)^{-1}+\cdots+B_{\beta-1}D^{\beta-1}(u-b)^{-1},\end{aligned}\]
and so on. Then\FA{q-F25-1-10}
\[\left\{\begin{aligned}\varphi(u) &= A\mathrm{q}(u-a)+A_1\mathrm{q}'(u-a)+A_2\mathrm{q}''(u-a)+\cdots+A_{\alpha-1}\mathrm{q}^{(\alpha-1)}(u-a)\\ &+B\mathrm{q}(u-b)+B_1\mathrm{q}'(u-b)+B_2\mathrm{q}''(u-b)+\cdots+B_{\beta-1}\mathrm{q}^{(\beta-1)}(u-b)\\ &+\cdots.\end{aligned}\right.\tag{10.}\]
For the difference between the right and left sides of this equation is an elliptic function of the second kind that becomes infinite at no value, so by Theorem I it is identically zero. Mr. \emph{Hermite} (loc. cit. p. 693) found this formula by considering the integral \(\int\mathrm{q}(u-v)\varphi(v)dv\) taken over the boundary of a period parallelogram.

\Head{\SecMark{F25-s2}{§ 2. Addition and Multiplication}§ 2. Addition and Multiplication.}
Let \(u_1\), \(v_1\), \(\ldots\) \(u_n\), \(v_n\) be \(2n\) independent variables, and let
\[Q = |\mathrm{q}(u_\alpha+v_\beta)|.\]
If we first hold all the quantities in this expression except \(u_1\) constant, it is an elliptic function of the second kind in \(u_1\) which becomes infinite only at the \(n\) values \(-v_1\), \(-v_2\), \(\ldots\) \(-v_n\), and thus also vanishes at exactly \(n\) values. Of these, \(n-1\) are \(u_2\), \(u_3\), \(\ldots\) \(u_n\). By \Go{en-q-F25-1-7}{(7.)}, the \(n\)\textsuperscript{th} value is therefore \(k-u_2-\cdots-u_n-v_1-v_2-\cdots-v_n\). By \Go{en-q-F25-1-9}{(9.)}, the determinant \(Q\) is consequently equal, up to a factor independent of \(u_1\), to
\[\mathrm{q}(u_1+v_1+\cdots+u_n+v_n)\sigma(u_1+v_1+\cdots+u_n+v_n)\frac{\sigma(u_1-u_2)\ldots\sigma(u_1-u_n)}{\sigma(u_1+v_1)\ldots\sigma(u_1+v_n)}.\]
\NFolio{F25}{57}Examining in the same way how it depends on \(u_2,\penalty300  \ldots u_n,\penalty300  v_1,\penalty300  \ldots v_n\), we find, up to a constant factor,\FA{q-F25-2-11}
\[\left\{\begin{gathered} |\mathrm{q}(u_\alpha+v_\beta)| \\ = \mathrm{q}(u_1+v_1+\cdots+u_n+v_n)\,\sigma(u_1+v_1+\cdots+u_n+v_n)\,\frac{\Pi\sigma(u_\alpha-u_\beta)\,\Pi\sigma(v_\alpha-v_\beta)}{\Pi\sigma(u_\alpha+v_\beta)}. \end{gathered}\right. \tag{11.}\]
In the denominator on the right side, \(\alpha\) and \(\beta\) run independently through the numbers from 1 to \(n\); in the numerator they run only through pairs of numbers for which \(\alpha > \beta\). That the constant factor in equation \Go{en-q-F25-2-11}{(11.)} is correct is immediately clear for \(n = 1\), and in general follows by passing from \(n-1\) to \(n\). Indeed, if we multiply the elements of the last row of \(Q\) by \(u_n+v_n\) and then set \(u_n = -v_n\), they all vanish except the last, which becomes 1. Thus \(Q\) reduces to the analogous expression formed from the \(n-1\) pairs of arguments \(u_1,\penalty300  v_1,\penalty300  \ldots u_{n-1},\penalty300  v_{n-1}\). Since the same holds for the right side of equation \Go{en-q-F25-2-11}{(11.)}, it is proved in general.

If we set
\[2\mu\eta+2\mu'\eta' = 0 \quad \text{and} \quad 2\mu\omega+2\mu'\omega' = -w\]
in the formula just derived, we find\FA{q-F25-2-12}
\[\left|\frac{\sigma(u_\alpha+v_\beta+w)}{\sigma(u_\alpha+v_\beta)}\right| = \sigma(w)^{n-1}\sigma(u_1+v_1+\cdots+u_n+v_n+w)\,\frac{\Pi\sigma(u_\alpha-u_\beta)\,\Pi\sigma(v_\alpha-v_\beta)}{\Pi\sigma(u_\alpha+v_\beta)}. \tag{12.}\]
The determinant \(R\) on the left side is equal to
\[-\begin{vmatrix} -1 & 1 & \ldots & 1 \\ 0 & \frac{\sigma(u_1+v_1+w)}{\sigma(u_1+v_1)} & \ldots & \frac{\sigma(u_1+v_n+w)}{\sigma(u_1+v_n)} \\ \dots & \dots & \dots & \dots \\ 0 & \frac{\sigma(u_n+v_1+w)}{\sigma(u_n+v_1)} & \ldots & \frac{\sigma(u_n+v_n+w)}{\sigma(u_n+v_n)} \end{vmatrix}.\]
Setting, for short,
\[\mathrm{r}(u) = \frac{\sigma'(u)}{\sigma(u)},\tag{13.}\]
we expand each element in powers of \(w\) by the formula
\[\frac{\sigma(u+v+w)}{\sigma(u+v)} = 1+\mathrm{r}(u+v)w+\cdots,\]
then subtract the first row of the determinant from each of the following rows, divide the elements in the second through the \((n+1)\)\textsuperscript{st} rows by \(w\), and multiply those in the first column by \(w\). This \NFolio{F25}{58}gives
\[R = -w^{n-1}\begin{vmatrix} -w & 1 & \ldots & 1 \\ 1 & \mathrm{r}(u_1+v_1)+\cdots & \ldots & \mathrm{r}(u_1+v_n)+\cdots \\ \dots & \dots & \dots & \dots \\ 1 & \mathrm{r}(u_n+v_1)+\cdots & \ldots & \mathrm{r}(u_n+v_n)+\cdots \end{vmatrix}.\]
Comparing the coefficients of \(w^{n-1}\) on both sides of formula \Go{en-q-F25-2-12}{(12.)} therefore gives the relation
\[\left\{\begin{gathered} \begin{vmatrix} 0 & 1 & \ldots & 1 \\ 1 & \mathrm{r}(u_1+v_1) & \ldots & \mathrm{r}(u_1+v_n) \\ \dots & \dots & \dots & \dots \\ 1 & \mathrm{r}(u_n+v_1) & \ldots & \mathrm{r}(u_n+v_n) \end{vmatrix} \\ = -\sigma(u_1+v_1+\cdots+u_n+v_n)\,\frac{\Pi\sigma(u_\alpha-u_\beta)\,\Pi\sigma(v_\alpha-v_\beta)}{\Pi\sigma(u_\alpha+v_\beta)}, \end{gathered}\right. \tag{14.}\]
which Mr. \emph{Stickelberger} and I derived directly in a short note in this Journal, vol. 83, p. 175. There we derived two more formulas from this one by a suitable passage to the limit, first letting the quantities \(v_1, \ldots v_n\) all become zero, and then letting the quantities \(u_1, \ldots u_n\) all become equal to one another. In the same way equation \Go{en-q-F25-2-11}{(11.)} gives the relations
\[\left\{\begin{gathered} |\mathrm{q}(u_\alpha), \quad \mathrm{q}'(u_\alpha), \quad \ldots \quad \mathrm{q}^{(n-1)}(u_\alpha)| \\ = \mathrm{q}(u_1+\cdots+u_n)\,\sigma(u_1+\cdots+u_n)\,\frac{\Pi(\alpha-\beta)\,\Pi\sigma(u_\alpha-u_\beta)}{\Pi\sigma(u_\alpha)^n}, \end{gathered}\right. \tag{15.}\]
\[\begin{vmatrix} \mathrm{q}(u) & \mathrm{q}'(u) & \ldots & \mathrm{q}^{(n-1)}(u) \\ \mathrm{q}'(u) & \mathrm{q}''(u) & \ldots & \mathrm{q}^{(n)}(u) \\ \dots & \dots & \dots & \dots \\ \mathrm{q}^{(n-1)}(u) & \mathrm{q}^{(n)}(u) & \ldots & \mathrm{q}^{(2n-2)}(u) \end{vmatrix} = \mathrm{q}(nu)\,\frac{\sigma(nu)}{\sigma(u)^{n^2}}\,\Pi(\alpha-\beta)^2. \tag{16.}\]

\Head{\SecMark{F25-s3}{§ 3. Multiplication and Division}§ 3.}
\Head{Multiplication and Division.}
In the following developments I assume that \(2\mu\eta+2\mu'\eta' = 0\). If we further set \(2\mu\omega+2\mu'\omega' = -v\), then
\[\mathrm{q}(u, v) = \frac{\sigma(u+v)}{\sigma(u)\sigma(v)}\tag{17.}\]
is an elliptic function of the second kind with parameters
\[\mu = \frac{\eta' v}{i\pi}, \quad \mu' = -\frac{\eta v}{i\pi},\]
\NFolio{F25}{59}and it remains unchanged when the argument \(u\) and the parameter \(v\) are interchanged. If \(n\) is a positive integer, then \(\mathrm{q}(u, nv)\) and \(\mathrm{q}(nu, v)\) are consequently elliptic functions of the second kind with periods \(2\omega\), \(2\omega'\) and parameters \(n\mu\), \(n\mu'\). The first is a function of the first order and becomes infinite only at \(u = 0\). The other is a function of order \(n^2\) and, if we set
\[\omega_{\alpha\beta} = \frac{2\alpha\omega+2\beta\omega'}{n}, \quad \eta_{\alpha\beta} = \frac{2\alpha\eta+2\beta\eta'}{n},\tag{18.}\]
becomes infinite to the first order at the values \(u = -\omega_{\varkappa\lambda}\), where each of the two numbers \(\varkappa\), \(\lambda\) runs through a complete residue system \(\pmod{n}\). By formula \Go{en-q-F25-1-10}{(10.)}, therefore,
\[n\mathrm{q}(nu, v) = \sum\limits_{\varkappa,\lambda} C_{\varkappa\lambda}\mathrm{q}(u+\omega_{\varkappa\lambda}, nv).\]
Expanding in powers of \(u+\omega_{\alpha\beta}\) and comparing the coefficients of \((u+\omega_{\alpha\beta})^{-1}\), we find that \(C_{\alpha\beta} = e^{-(2\alpha\eta+2\beta\eta')v}\). Hence
\[\frac{n\sigma(nu+v)}{\sigma(nu)\sigma(v)} = \sum\limits_{\varkappa,\lambda} \frac{\sigma(nv+u+\omega_{\varkappa\lambda})}{\sigma(nv)\sigma(u+\omega_{\varkappa\lambda})}e^{-\eta_{\varkappa\lambda}nv}. \tag{19.}\]
Replacing \(v\) by \(v+\omega_{\alpha\beta}\) gives, more generally,\FA{q-F25-3-20}
\[\frac{n\sigma(nu+v+\omega_{\alpha\beta})}{\sigma(nu)\sigma(v+\omega_{\alpha\beta})}e^{-\eta_{\alpha\beta}nu} = \sum\limits_{\varkappa,\lambda} \varrho^{\alpha\lambda-\beta\varkappa}\frac{\sigma(nv+u+\omega_{\varkappa\lambda})}{\sigma(nv)\sigma(u+\omega_{\varkappa\lambda})}e^{-\eta_{\varkappa\lambda}nv}, \tag{20.}\]
where\FA{q-F25-3-21}
\[\varrho = e^{\frac{2\pi i}{n}}.\tag{21.}\]
If we compare the constant terms in the expansions of both sides of this equation in powers of \(v\), we find, if \(\alpha\) and \(\beta\) are both zero,\FA{q-F25-3-22}
\[n\mathrm{r}(nu) = \sum\limits_{\varkappa,\lambda}(\mathrm{r}(u+\omega_{\varkappa\lambda})-\eta_{\varkappa\lambda}), \tag{22.}\]
but if \(\alpha\) and \(\beta\) are not both zero,\FA{q-F25-3-23}
\[\frac{n\sigma(\omega_{\alpha\beta}+nu)}{\sigma(\omega_{\alpha\beta})\sigma(nu)}e^{-\eta_{\alpha\beta}nu} = \sum\limits_{\varkappa,\lambda} \varrho^{\alpha\lambda-\beta\varkappa}(\mathrm{r}(u+\omega_{\varkappa\lambda})-\eta_{\varkappa\lambda}). \tag{23.}\]
If we further compare the constant terms in the expansions in powers of \(u\), we find (on replacing \(v\) by \(u\))\FA{q-F25-3-24}
\[n(\mathrm{r}(u+\omega_{\alpha\beta})-\eta_{\alpha\beta}) = \mathrm{r}(nu)+\sideset{}{'}\sum\limits_{\varkappa,\lambda} \varrho^{\alpha\lambda-\beta\varkappa}\frac{\sigma(\omega_{\varkappa\lambda}+nu)}{\sigma(\omega_{\varkappa\lambda})\sigma(nu)}e^{-\eta_{\varkappa\lambda}nu}, \tag{24.}\]
where the prime on the summation sign indicates that the pair of values \(\varkappa,\penalty300  \lambda = 0,\penalty300  0\) is to be excluded. To derive these formulas, which \NFolio{F25}{60}on differentiation with respect to \(u\) give \emph{Jacobi}'s formulas for solving the division equations, directly from the theory of elliptic functions, one must apply \emph{Hermite}'s theorem (cf., for example, this Journal, vol. 88, p. 154, formula \Go{en-q-F25-1-5}{(5.)}) to the doubly periodic functions
\[\mathrm{r}(nu)-n\mathrm{r}(u), \quad \frac{\sigma(\omega_{\alpha\beta}+nu)}{\sigma(\omega_{\alpha\beta})\sigma(nu)}e^{-\eta_{\alpha\beta}nu}.\]
This gives first the \(n^2\) equations \Go{en-q-F25-3-22}{(22.)} and \Go{en-q-F25-3-23}{(23.)}, and then, by \emph{solving} them, the \(n^2\) equations \Go{en-q-F25-3-24}{(24.)}. The route taken here avoids solving such linear equations, since the \(n^2\) relations \Go{en-q-F25-3-20}{(20.)} have the peculiar property that the solved equations follow from the original ones on interchanging the two variables \(u\) and \(v\).

If we now set\FA{q-F25-3-25}
\[\left\{\begin{array}{lll} r_{\alpha\beta} = \mathrm{r}(\omega_{\alpha\beta})-\eta_{\alpha\beta}, & s_{\alpha\beta} = \wp(\omega_{\alpha\beta}), & t_{\alpha\beta} = \wp'(\omega_{\alpha\beta}), \\ r_{00} = 0, & s_{00} = 0, & t_{00} = 0, \end{array}\right. \tag{25.}\]
then expanding equations \Go{en-q-F25-3-22}{(22.)} and \Go{en-q-F25-3-23}{(23.)} in powers of \(u\) and comparing the coefficients of the first few terms gives the relations\FA{q-F25-3-26}
\[nr_{\alpha\beta} = \sum\limits_{\varkappa,\lambda} \varrho^{\alpha\lambda-\beta\varkappa}r_{\varkappa\lambda}, \tag{26.}\]
\[\FA{q-F25-3-27}\mathopen{}\frac{1}{2}n^2(s_{\alpha\beta}-r^2_{\alpha\beta}) = \sum\limits_{\varkappa,\lambda} \varrho^{\alpha\lambda-\beta\varkappa}s_{\varkappa\lambda}, \tag{27.}\]
\[\frac{1}{3}n^3(t_{\alpha\beta}+3s_{\alpha\beta}r_{\alpha\beta}-r^3_{\alpha\beta}) = \sum\limits_{\varkappa,\lambda} \varrho^{\alpha\lambda-\beta\varkappa}t_{\varkappa\lambda}. \tag{28.}\]
The expressions \Go{en-q-F25-3-25}{(25.)} remain unchanged when \(\alpha\), \(\beta\) are replaced by congruent numbers \(\pmod{n}\). Further,
\[r_{-\alpha,-\beta} = -r_{\alpha\beta}, \quad s_{-\alpha,-\beta} = s_{\alpha\beta}, \quad t_{-\alpha,-\beta} = -t_{\alpha\beta}. \tag{29.}\]
Thus if \(n = 2k\) is even, then \(r_{00} = r_{0k} = r_{k0} = r_{kk} = 0\). Apart from this exception, however, the quantities \(r_{\alpha\beta}\) are \(n^2\) \emph{distinct} functions of the two variables \(\omega\), \(\omega'\). For if \(h = e^{i\pi\tau}\), then
\[\frac{\omega}{\pi}\mathrm{r}(u) = \frac{\eta u}{\pi}+\frac{1}{2}\cot\left(\frac{\pi u}{2\omega}\right)+2\sum_{\nu}{}_1^\infty \frac{h^{2\nu}}{1-h^{2\nu}}\sin\left(\frac{\nu\pi u}{\omega}\right). \tag{30.}\]
This series\Fn{It follows by comparing coefficients in the series
\[\frac{2\omega}{\pi}\frac{\sigma(u+v)}{\sigma(u)\sigma(v)}e^{-\frac{\eta}{\omega}uv} = \cot\left(\frac{\pi u}{2\omega}\right)+\cot\left(\frac{\pi v}{2\omega}\right)+4\sum_{\varkappa,\lambda}{}_1^\infty h^{2\varkappa\lambda}\sin\frac{\pi}{\omega}(\varkappa u+\lambda v).\]
(Cf. the paper by Mr. \emph{Kronecker} that appeared while this paper was in press, \Go{en-F11}{Zur Theorie der elliptischen Functionen}, Berliner Monatsber. 1881, p. 1165.)} converges if \(u\) lies in the strip of the plane of construction \NFolio{F25}{61}bounded by the two lines through the points \(2\omega'\) and \(-2\omega'\) parallel to the line joining the points 0 and \(\omega\).

Thus if we choose one of the numbers \(0,\penalty300  1,\penalty300  \ldots n-1\) for \(\beta\), we may set \(u = \omega_{\alpha\beta}\). Expanding the resulting series in powers of \(h^{\frac{2}{n}} = x\) gives
\[\frac{i\omega}{\pi}r_{\alpha\beta} = \sum_{\nu}{}_0^\infty c_\nu x^\nu.\]
Here
\[c_0 = \frac{1}{2}\frac{1+\varrho^\alpha}{1-\varrho^\alpha} \quad \text{or} \quad \frac{1}{2}-\frac{\beta}{n}\]
according as \(\beta = 0\) or is nonzero, and if \(\nu > 0\), then
\[c_\nu = \sum\limits_{\delta} \varrho^{\frac{\alpha\nu}{\delta}}-\sum\limits_{\varepsilon} \varrho^{-\frac{\alpha\nu}{\varepsilon}},\]
where \(\delta\) runs through the (positive) divisors of \(\nu\) that are \(\equiv \beta \pmod{n}\), and \(\varepsilon\) through those that are \(\equiv -\beta\). Thus the first terms of the expansion of \(\frac{i\omega}{\pi}r_{\alpha\beta}\) are, if \(\beta = 0\) and \(\alpha\) is nonzero,
\[\frac{1}{2}\frac{1+\varrho^\alpha}{1-\varrho^\alpha}+\cdots;\]
if \(\beta = \frac{n}{2}\) (so \(n\) is even),
\[(\varrho^\alpha-\varrho^{-\alpha})x^{\frac{n}{2}}+\cdots;\]
and if \(\beta\) is one of the numbers \(1,\penalty300  2,\penalty300  \ldots n-1\) other than \(\frac{n}{2}\),
\[\left(\frac{1}{2}-\frac{\beta}{n}\right)+\varrho^\alpha x^\beta-\varrho^{-\alpha}x^{n-\beta}+\cdots.\]
Hence the differences between the \(n^2\) quantities \(r_{\alpha\beta}\) cannot vanish identically except when \(n\) is even and \(\alpha\), \(\beta\) are zero or \(\frac{n}{2}\).

Further,\FA{q-F25-3-31}
\[r_{\alpha\beta} = t_{\alpha\beta}f(s_{\alpha\beta}), \quad r^2_{\alpha\beta} = g(s_{\alpha\beta}), \tag{31.}\]
where \(f(s)\) and \(g(s)\) are rational functions of \(s\) and of \(g_2\) and \(g_3\), with rational numerical coefficients, and are independent of \(\alpha\), \(\beta\). For if we set
\[\frac{\sigma(n-1)u}{\sigma(u)^{(n-1)^2}} = \varphi(u),\]
then
\[\frac{\varphi'}{\varphi}(\omega_{\alpha\beta}) = -n(n-1)r_{\alpha\beta}, \quad \frac{\varphi''}{\varphi}(\omega_{\alpha\beta}) = n^2(n-1)^2r^2_{\alpha\beta}.\]
\NFolio{F25}{62}But we have (cf. \emph{Kiepert}, this Journal, vol. 76, p. 31)
\[\varphi(u) = \wp'(u)^\varepsilon G(\wp(u)),\]
where \(\varepsilon = 0\) or 1 according as \(n\) is even or odd, and \(G(s)\) is a polynomial in \(s\), \(g_2\), \(g_3\), and hence
\[\frac{\varphi'(u)}{\varphi(u)} = \wp'(u)\left(\frac{\varepsilon\wp''(u)}{\wp'(u)^2}+\frac{G'(\wp(u))}{G(\wp(u))}\right), \quad \frac{\varphi''(u)}{\varphi(u)} = 12\varepsilon\wp(u)+(2\varepsilon+1)\wp''(u)\frac{G'(\wp(u))}{G(\wp(u))}+\wp'(u)^2\frac{G''(\wp(u))}{G(\wp(u))}.\]

If \(\omega_{\alpha\beta}\) is a primitive \(n\)\textsuperscript{th} part of a period, then \(s_{\alpha\beta}\) satisfies an irreducible equation of degree
\[m = \frac{1}{2}n^2\Pi\left(1-\frac{1}{p^2}\right),\]
where \(p\) runs through the distinct prime numbers dividing \(n\). The coefficient of the highest power is 1, and the other coefficients are \emph{polynomials} in \(g_2\) and \(g_3\). Now since the quantities \(r^2_{\alpha\beta}\) are rational functions of the quantities \(s_{\alpha\beta}\) and are, moreover, distinct from one another, they too satisfy an irreducible equation of the \(m\)\textsuperscript{th} degree whose coefficients are rational functions of \(g_2\) and \(g_3\) with rational numerical coefficients. The quantities \(s_{\alpha\beta}\) and \(\frac{t_{\alpha\beta}}{r_{\alpha\beta}}\) can also be expressed rationally in terms of the quantities \(r^2_{\alpha\beta}\). By a well-known algebraic principle, equation \Go{en-q-F25-3-27}{(27.)} further shows that the coefficients of the equation for \(r^2_{\alpha\beta}\), if its leading coefficient is taken to be 1, are likewise \emph{polynomials} in \(g_2\) and \(g_3\).

\Head{\SecMark{F25-s4}{§ 4. Transformation}§ 4.}
\Head{Transformation.}
If we take the quantities \(u\), \(\omega\), \(\omega'\), \(\mu\), \(\mu'\) in the function \(\mathrm{q}(u)\) defined by formula \Go{en-q-F25-1-6}{(6.)} as independent variables, and set
\[\begin{gathered} \mathrm{q}(u) = \mathrm{q}(u, \omega, \omega', \mu, \mu'), \quad \sigma(u) = \sigma(u, \omega, \omega'), \quad \eta = \eta(\omega, \omega'), \quad \eta' = \eta'(\omega, \omega'), \\ \bar{\mathrm{q}}(u) = \mathrm{q}\left(u, \frac{\omega}{n}, \omega', \mu, \frac{\mu'}{n}\right), \quad \bar{\sigma}(u) = \sigma\left(u, \frac{\omega}{n}, \omega'\right), \quad \bar{\eta} = \eta\left(\frac{\omega}{n}, \omega'\right), \quad \bar{\eta}' = \eta'\left(\frac{\omega}{n}, \omega'\right), \end{gathered}\]
then
\[\eta\omega'-\eta'\omega = \bar{\eta}\omega'-\bar{\eta}'\frac{\omega}{n} = \frac{i\pi}{2},\]
and so the quantity \(G_1\) defined by the first of the two equations\FA{q-F25-4-32}
\[\bar{\eta} = \eta+G_1\frac{\omega}{n}, \quad \bar{\eta}' = n\eta'+G_1\omega'\tag{32.}\]
\NFolio{F25}{63}also satisfies the other. Since, further,
\[\bar{\mathrm{q}}\left(u+\frac{2\omega}{n}\right) = e^{-\frac{2\pi i\mu'}{n}}\bar{\mathrm{q}}(u),\]
we have
\[\bar{\mathrm{q}}(u+2\omega) = e^{-2\pi i\mu'}\bar{\mathrm{q}}(u), \quad \bar{\mathrm{q}}(u+2\omega') = e^{2\pi i\mu}\bar{\mathrm{q}}(u).\]
Thus if we take \(2\omega\), \(2\omega'\) as the periods of \(\bar{\mathrm{q}}(u)\), then \(\mu\), \(\mu'\) are the corresponding parameters. On this assumption, however, the function \(\bar{\mathrm{q}}(u)\) is no longer of the first order but of the \(n\)\textsuperscript{th} order, and becomes infinite to the first order at the \(n\) values \(u = -\frac{2\lambda\omega}{n}\), where \(\lambda\) runs through a complete residue system \(\pmod{n}\). By formula \Go{en-q-F25-1-10}{(10.)}, therefore,
\[\bar{\mathrm{q}}(u) = \sum\limits_{\lambda} C_\lambda\mathrm{q}\left(u+\frac{2\lambda\omega}{n}\right).\]
Expanding in powers of \(u+\frac{2\alpha\omega}{n}\) and comparing the coefficients of \(\left(u+\frac{2\alpha\omega}{n}\right)^{-1}\), we find that \(C_\alpha = e^{\frac{2\pi i\mu'\alpha}{n}}\), so
\[\bar{\mathrm{q}}(u) = \sum\limits_{\lambda} e^{\frac{2\pi i\mu'\lambda}{n}}\mathrm{q}\left(u+\frac{2\lambda\omega}{n}\right).\]
If, in particular,
\[2\mu\eta+2\mu'\eta' = 0, \quad 2\mu\omega+2\mu'\omega' = -nv,\]
then by \Go{en-q-F25-4-32}{(32.)},
\[2\mu\bar{\eta}+2\frac{\mu'}{n}\bar{\eta}' = -G_1v,\]
and hence
\[\frac{\bar{\sigma}(u+v)}{\bar{\sigma}(u)\bar{\sigma}(v)}e^{-G_1uv} = \sum\limits_{\lambda} \frac{\sigma\left(nv+u+\frac{2\lambda\omega}{n}\right)}{\sigma(nv)\sigma\left(u+\frac{2\lambda\omega}{n}\right)}e^{-2\lambda\eta v}. \tag{33.}\]
Increasing \(u\) by \(\frac{2\alpha\omega'}{n}\) and \(v\) by \(\frac{2\beta\omega'}{n}\) gives\FA{q-F25-4-34}
\[\left\{\begin{gathered} \frac{\bar{\sigma}\left(u+v+\frac{2(\alpha+\beta)\omega'}{n}\right)}{\bar{\sigma}\left(u+\frac{2\alpha\omega'}{n}\right)\bar{\sigma}\left(v+\frac{2\beta\omega'}{n}\right)}e^{-G_1uv-\frac{2\bar{\eta}'}{n}\left(\beta u+\alpha v+\frac{2\alpha\beta\omega'}{n}\right)} \\ = \sum\limits_{\lambda} \varrho^{-\lambda\beta}\frac{\sigma(nv+u+\omega_{\lambda\alpha})}{\sigma(nv)\sigma(u+\omega_{\lambda\alpha})}e^{-\eta_{\lambda\alpha}nv}. \end{gathered}\right. \tag{34.}\]
\NFolio{F25}{64}Comparing the constant terms in the expansions of both sides of this equation in powers of \(v\), we find (cf. \emph{Kiepert}, this Journal, vol. 76, p. 37), if \(\beta = 0\),
\[\bar{\mathrm{r}}\left(u+\frac{2\alpha\omega'}{n}\right)-G_1u-\frac{2\alpha\bar{\eta}'}{n} = \sum\limits_{\lambda}(\mathrm{r}(u+\omega_{\lambda\alpha})-\eta_{\lambda\alpha}), \tag{35.}\]
but if \(\beta\) is nonzero,
\[\frac{\bar{\sigma}\left(u+\frac{2(\alpha+\beta)\omega'}{n}\right)}{\bar{\sigma}\left(u+\frac{2\alpha\omega'}{n}\right)\bar{\sigma}\left(\frac{2\beta\omega'}{n}\right)}e^{-\frac{2\beta\bar{\eta}'}{n}\left(u+\frac{2\alpha\omega'}{n}\right)} = \sum\limits_{\lambda} \varrho^{-\lambda\beta}(\mathrm{r}(u+\omega_{\lambda\alpha})-\eta_{\lambda\alpha}). \tag{36.}\]
If we further compare the constant terms in the expansions in powers of \(u\), we find (on replacing \(v\) by \(u\) and interchanging \(\beta\) and \(\alpha\)), if \(\beta = 0\),\FA{q-F25-4-37}
\[\bar{\mathrm{r}}\left(u+\frac{2\alpha\omega'}{n}\right)-G_1u-\frac{2\alpha\bar{\eta}'}{n} = \mathrm{r}(nu)+\sideset{}{'}\sum\limits_{\lambda} \varrho^{-\lambda\alpha}\frac{\sigma(nu+\omega_{\lambda0})}{\sigma(nu)\sigma(\omega_{\lambda0})}e^{-\eta_{\lambda0}nu}, \tag{37.}\]
but if \(\beta\) is nonzero,
\[\frac{\bar{\sigma}\left(u+\frac{2(\alpha+\beta)\omega'}{n}\right)}{\bar{\sigma}\left(u+\frac{2\alpha\omega'}{n}\right)\bar{\sigma}\left(\frac{2\beta\omega'}{n}\right)}e^{-\frac{2\beta\bar{\eta}'}{n}\left(u+\frac{2\alpha\omega'}{n}\right)} = \sum\limits_{\lambda} \varrho^{-\lambda\alpha}\frac{\sigma(nu+\omega_{\lambda\beta})}{\sigma(nu)\sigma(\omega_{\lambda\beta})}e^{-\eta_{\lambda\beta}nu}. \tag{38.}\]
The prime on the summation sign in formula \Go{en-q-F25-4-37}{(37.)} indicates that the value \(\lambda = 0\) is to be excluded. Expanding these equations in powers of \(u\) and comparing the constant terms gives, if \(\alpha\) and \(\beta\) are nonzero,
\[\left\{\begin{gathered} \frac{\bar{\sigma}\left(\frac{2(\alpha+\beta)\omega'}{n}\right)}{\bar{\sigma}\left(\frac{2\alpha\omega'}{n}\right)\bar{\sigma}\left(\frac{2\beta\omega'}{n}\right)}e^{-\frac{2\alpha\omega'}{n}\frac{2\beta\bar{\eta}'}{n}} = \sum\limits_{\lambda} \varrho^{-\lambda\alpha}r_{\lambda\beta} = \sum\limits_{\lambda} \varrho^{-\lambda\beta}r_{\lambda\alpha}, \\ \bar{\mathrm{r}}\left(\frac{2\alpha\omega'}{n}\right)-\frac{2\alpha\bar{\eta}'}{n} = \sum\limits_{\lambda} \varrho^{-\lambda\alpha}r_{\lambda0} = \sum\limits_{\lambda} r_{\lambda\alpha}, \end{gathered}\right. \tag{39.}\]
or, if we replace \(\beta\) by \(-\beta\),\FA{q-F25-4-40}
\[\frac{\bar{\sigma}\left(\frac{2(\alpha-\beta)\omega'}{n}\right)}{\bar{\sigma}\left(\frac{2\alpha\omega'}{n}\right)\bar{\sigma}\left(\frac{2\beta\omega'}{n}\right)}e^{\frac{2\alpha\omega'}{n}\frac{2\beta\bar{\eta}'}{n}} = \sum\limits_{\lambda} \varrho^{\lambda\alpha}r_{\lambda\beta} = -\sum\limits_{\lambda} \varrho^{\lambda\beta}r_{\lambda\alpha}. \tag{40.}\]
\NFolio{F25}{65}Comparing the coefficients of \(u\) in those expansions and suitably combining the resulting formulas gives the equations
\[\left\{\begin{gathered} 2\frac{\bar{\sigma}\left(\frac{2(\alpha+\beta)\omega'}{n}\right)}{\bar{\sigma}\left(\frac{2\alpha\omega'}{n}\right)\bar{\sigma}\left(\frac{2\beta\omega'}{n}\right)}e^{-\frac{2\alpha\omega'}{n}\frac{2\beta\bar{\eta}'}{n}}\left(2\bar{\mathrm{r}}\left(\frac{2(\alpha+\beta)\omega'}{n}\right)\right. \\ \left. -\bar{\mathrm{r}}\left(\frac{2\alpha\omega'}{n}\right)-\bar{\mathrm{r}}\left(\frac{2\beta\omega'}{n}\right)-\frac{2(\alpha+\beta)\bar{\eta}'}{n}\right) \\ = \sum \varrho^{-\lambda\beta}(nr^2_{\lambda\alpha}-(n+2)s_{\lambda\alpha}) = \sum \varrho^{-\lambda\alpha}(nr^2_{\lambda\beta}-(n+2)s_{\lambda\beta}), \end{gathered}\right. \tag{41.}\]
\[\FA{q-F25-4-42}\mathopen{}\left\{\begin{gathered} 2\frac{\bar{\sigma}\left(\frac{2(\alpha+\beta)\omega'}{n}\right)}{\bar{\sigma}\left(\frac{2\alpha\omega'}{n}\right)\bar{\sigma}\left(\frac{2\beta\omega'}{n}\right)}e^{-\frac{2\alpha\omega'}{n}\frac{2\beta\bar{\eta}'}{n}}\left(\bar{\mathrm{r}}\left(\frac{2\alpha\omega'}{n}\right)-\bar{\mathrm{r}}\left(\frac{2\beta\omega'}{n}\right)-\frac{2(\alpha-\beta)\bar{\eta}'}{n}\right) \\ = \sum \varrho^{-\lambda\beta}(nr^2_{\lambda\alpha}-(n-2)s_{\lambda\alpha}) = -\sum \varrho^{-\lambda\alpha}(nr^2_{\lambda\beta}-(n-2)s_{\lambda\beta}), \end{gathered}\right. \tag{42.}\]
\[\left\{\begin{gathered} \left(\bar{\mathrm{r}}\left(\frac{2\alpha\omega'}{n}\right)-\frac{2\alpha\bar{\eta}'}{n}\right)^2-3\bar{\wp}\left(\frac{2\alpha\omega'}{n}\right)-2G_1 \\ = \sum(nr^2_{\lambda\alpha}-(n+2)s_{\lambda\alpha}) = \sum \varrho^{-\lambda\alpha}(nr^2_{\lambda0}-(n+2)s_{\lambda0}), \end{gathered}\right. \tag{43.}\]
\[\left\{\begin{gathered} \left(\bar{\mathrm{r}}\left(\frac{2\alpha\omega'}{n}\right)-\frac{2\alpha\bar{\eta}'}{n}\right)^2+\bar{\wp}\left(\frac{2\alpha\omega'}{n}\right)+2G_1 \\ = \sum(nr^2_{\lambda\alpha}-(n-2)s_{\lambda\alpha}) = -\sum \varrho^{-\lambda\alpha}(nr^2_{\lambda0}-(n-2)s_{\lambda0}), \end{gathered}\right. \tag{44.}\]
\[\bar{\wp}\left(\frac{2\alpha\omega'}{n}\right)-\left(\bar{\mathrm{r}}\left(\frac{2\alpha\omega'}{n}\right)-\frac{2\alpha\bar{\eta}'}{n}\right)^2 = 2\sum \varrho^{-\lambda\alpha}s_{\lambda0} = n\sum(s_{\lambda\alpha}-r^2_{\lambda\alpha}), \tag{45.}\]
\[\bar{\wp}\left(\frac{2\alpha\omega'}{n}\right)+G_1 = \sum s_{\lambda\alpha} = \frac{n}{2}\sum \varrho^{-\lambda\alpha}(s_{\lambda0}-r^2_{\lambda0}), \tag{46.}\]
\[\frac{e^{\frac{2\alpha\omega'}{n}\frac{2\alpha\bar{\eta}'}{n}}}{\bar{\sigma}\left(\frac{2\alpha\omega'}{n}\right)^2} = \sum \varrho^{\lambda\alpha}s_{\lambda\alpha} = \frac{n}{n-2}\sum \varrho^{\lambda\alpha}r^2_{\lambda\alpha}, \tag{47.}\]
\[G_1 = \sum s_{\lambda0} = \frac{n}{n-2}\sum r^2_{\lambda0}. \tag{48.}\]

By formula \Go{en-q-F25-4-40}{(40.)}, if we set \(r_{\lambda1} = r_\lambda\), the polynomial \(f(x) = \sum_{\lambda}{}_0^{n-1} r_\lambda x^\lambda\) vanishes at \(x = \varrho\), but not at \(x = \varrho^\alpha\) if \(\alpha\) is different from 1 and 0. Thus if \(g(x) = \frac{x^n-1}{x-1}\), the equations \(f(x) = 0\) and \(g(x) = 0\) have only the root \(x = \varrho\) in common. The greatest common divisor of \(f(x)\) and \(g(x)\) is therefore a polynomial of the first degree \(x-R(r_0,\penalty300  r_1,\penalty300  \ldots r_{n-1})\), where \(R\) denotes a rational function \NFolio{F25}{66}with rational numerical coefficients, and hence
\[\varrho = R(r_0, r_1, \ldots r_{n-1}). \tag{49.}\]
The \(n\)\textsuperscript{th} roots of unity can therefore be represented as rational functions of the \(n\) quantities \(r_\lambda\) and consequently, by \Go{en-q-F25-3-31}{(31.)}, of the \(2n\) quantities \(s_{\lambda1}\), \(t_{\lambda1}\) as well (\emph{Sylow}, Forhandlinger etc. Christiania, 1871, p. 419; \emph{Kronecker}, Berliner Monatsber. 1875, p. 501), and this representation remains possible whatever particular finite values the invariants \(g_2\), \(g_3\) may have. If we set
\[\begin{vmatrix} 1 & x & x^2 & \ldots & x^{n-1} \\ 1 & 1 & 1 & \ldots & 1 \\ r_0 & r_1 & r_2 & \ldots & r_{n-1} \\ r_1 & r_2 & r_3 & \ldots & r_n \\ \dots & \dots & \dots & \dots & \dots \\ r_{n-3} & r_{n-2} & r_{n-1} & \ldots & r_{2n-4} \end{vmatrix} = \sum R_\lambda x^\lambda,\]
then
\[1 : \varrho : \varrho^2 : \ldots : \varrho^{n-1} = R_0 : R_1 : R_2 : \ldots : R_{n-1}. \tag{50.}\]

By contrast, according to formula \Go{en-q-F25-4-42}{(42.)}, the function
\[\sum(nr^2_{\lambda1}-(n-2)s_{\lambda1})x^\lambda\]
vanishes both at \(x = \varrho\) and at \(x = \varrho^{-1}\), but (apart from particular values of the invariants) not at \(x = \varrho^\alpha\) if \(\alpha\) is different from 1, \(-1\), 0. Therefore \(\varrho+\varrho^{-1}\) can be expressed rationally in terms of the \(n\) quantities \(s_{\lambda1}\).

From the formulas derived for transformation we can recover the formulas established in \Go{en-F25-s3}{§ 3} for multiplication and division, either by composing two supplementary transformations or, much more simply, by noting that the left side of relation \Go{en-q-F25-4-34}{(34.)} remains unchanged when we interchange \(u\) and \(v\) and \(\alpha\) and \(\beta\). This leads directly to the equation
\[\sum \varrho^{-\lambda\beta}\frac{\sigma(nv+u+\omega_{\lambda\alpha})}{\sigma(nv)\sigma(u+\omega_{\lambda\alpha})}e^{-\eta_{\lambda\alpha}nv} = \sum \varrho^{-\lambda\alpha}\frac{\sigma(nu+v+\omega_{\lambda\beta})}{\sigma(nu)\sigma(v+\omega_{\lambda\beta})}e^{-\eta_{\lambda\beta}nu}, \tag{51.}\]
from which formula \Go{en-q-F25-3-20}{(20.)} follows by setting \(\alpha = 0,\penalty300  1,\penalty300  \ldots n-1\) and solving the resulting equations. In particular, for \(v = u\),
\[\sum \varrho^{-\lambda\beta}\frac{\sigma((n+1)u+\omega_{\lambda\alpha})}{\sigma(u+\omega_{\lambda\alpha})}e^{-\eta_{\lambda\alpha}nu} = \sum \varrho^{-\lambda\alpha}\frac{\sigma((n+1)u+\omega_{\lambda\beta})}{\sigma(u+\omega_{\lambda\beta})}e^{-\eta_{\lambda\beta}nu},\tag{52.}\]
and for \(v = -u\) on replacing \(\beta\) by \(-\beta\),\NFolio{F25}{67}
\[\sum \varrho^{\lambda\beta}\frac{\sigma((n-1)u-\omega_{\lambda\alpha})}{\sigma(u+\omega_{\lambda\alpha})}e^{\eta_{\lambda\alpha}nu} = -\sum \varrho^{\lambda\alpha}\frac{\sigma((n-1)u-\omega_{\lambda\beta})}{\sigma(u+\omega_{\lambda\beta})}e^{\eta_{\lambda\beta}nu}, \tag{53.}\]
so for \(\alpha = \beta\),
\[\sum \varrho^{\lambda\alpha}\frac{\sigma((n-1)u-\omega_{\lambda\alpha})}{\sigma(u+\omega_{\lambda\alpha})}e^{\eta_{\lambda\alpha}nu} = 0. \tag{54.}\]
Expanding these equations in powers of \(u\) recovers some of the equations already derived above and in \Go{en-F25-s3}{§ 3}, in particular the relations (\emph{Abel}, Précis etc. Introd. 6; \emph{Sylow}, Forhandlinger etc. Christiania 1864, p. 68; \emph{Kronecker}, loc. cit.)\FA{q-F25-4-55}
\[\sum \varrho^{-\lambda\beta}r_{\lambda\alpha} = \sum \varrho^{-\lambda\alpha}r_{\lambda\beta}, \tag{55.}\]
\[\FA{q-F25-4-56}\mathopen{}\sum \varrho^{\lambda\beta}r_{\lambda\alpha} = -\sum \varrho^{\lambda\alpha}r_{\lambda\beta}, \tag{56.}\]
\[\sum \varrho^{\lambda\alpha}r_{\lambda\alpha} = 0. \tag{57.}\]
Formulas \Go{en-q-F25-4-56}{(56.)} follow from equations \Go{en-q-F25-4-55}{(55.)} by replacing \(\beta\) by \(-\beta\) and, on the right side, \(\lambda\) by \(-\lambda\). If
\[\sum \varrho^{\lambda\beta}r_{\lambda\alpha} = v_{\alpha\beta}, \quad \text{hence} \quad \sum \varrho^{-\alpha\lambda}v_{\beta\lambda} = nr_{\alpha\beta},\]
then
\[v_{\alpha\beta} = -v_{\beta\alpha}, \quad v_{-\alpha,-\beta} = -v_{\alpha\beta}.\]
An easy count shows that the number of these equations is \(\frac{3n^2+\varepsilon}{4}\), where \(\varepsilon = 1\) or 4 according as \(n\) is odd or even. Hence the number of relations \Go{en-q-F25-4-56}{(56.)}, taken together with the equations\FA{q-F25-4-58}
\[r_{-\alpha,-\beta} = -r_{\alpha\beta}, \tag{58.}\]
is just as large. But the number of the latter is \(\frac{n^2+\varepsilon}{2}\). Thus there are \(\frac{n^2-\varepsilon}{4}\) independent relations \Go{en-q-F25-4-56}{(56.)} that cannot be derived from one another by means of equations \Go{en-q-F25-4-58}{(58.)}.

If in formulas \Go{en-q-F25-4-56}{(56.)} we replace \(\omega\), \(\omega'\) by \(-\omega'\), \(\omega\) (and \(\lambda\) by \(-\lambda\)), we find\FA{q-F25-4-59}
\[\sum \varrho^{-\beta\lambda}r_{\alpha\lambda} = -\sum \varrho^{-\alpha\lambda}r_{\beta\lambda}, \tag{59.}\]
since \(\mathrm{r}(u,\penalty300  \omega,\penalty300  \omega') = \mathrm{r}(u,\penalty300  -\omega',\penalty300  \omega)\). But these formulas are linear combinations of equations \Go{en-q-F25-4-56}{(56.)}, as we can easily see by first solving those equations for a quantity \(r_{\alpha\beta}\) to get relations \Go{en-q-F25-3-26}{(26.)}, from which formulas \Go{en-q-F25-4-59}{(59.)} follow at once.

\NFolio{F25}{68}The relations derived here between the elliptic functions and the root of unity \(\varrho\) rest on the assumption that the ordinate of the quantity \(\tau\) is positive. If it is negative, then \(\varrho\) must be replaced throughout by \(\varrho^{-1}\). Thus those formulas remain valid for all nonreal values of \(\tau\) if \(\varrho\) is defined, instead of by equation \Go{en-q-F25-3-21}{(21.)}, by
\[\varrho = e^{\frac{4(\eta\omega'-\eta'\omega)}{n}}.\tag{60.}\]

Zurich, July 1881.

\UnitStart{F26}{1}{1883. Principal Transformation of Theta Functions}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 95 (1883), pp.~264–296}
\NFolio{F26}{264}\ChapTitle{On the Principal Transformation of Theta Functions of Several Variables}
\Center{(By Mr. \emph{G. Frobenius} in Zurich.)}
\ShortRule
In a paper published in the October 1866 report of the Berlin Academy and later reprinted in volume 68 of this Journal, Mr. \emph{Kronecker} considered the problem of “finding the conditions under which the parameters of the theta functions denoted by Mr. \emph{Weierstrass} by \(\tau_{\alpha\beta}\) become equal to the transformed parameters \(\bar{\tau}_{\alpha\beta}\).” With the help of a remarkable relation he found between transformations of theta functions and “congruent transformations of bilinear forms,” he succeeded in the paper cited in expressing the parameters \(\tau_{\alpha\beta}\) in terms of \(\varrho\) roots of an equation of the \(2\varrho\)\textsuperscript{th} degree, restricting himself at first to the case in which this equation has all its roots distinct. After developing the solution of the problem, he points out that not all the resulting values of the parameters \(\tau_{\alpha\beta}\) meet the conditions necessary for convergence of the theta series. He points out further that when the equation has equal roots, the quantities \(\tau\) remain partly undetermined; that is, in this case there are certain functions of one or more variables which solve the problem when substituted for \(\tau_{\alpha\beta}\). Taking up these remarks, Mr. \emph{Weber} (Annali di Mat. Ser. II, vol. 9, p. 140) showed that if the characteristic equation of the given transformation has only simple roots, at most one system of singular parameters can correspond to it that also meets the convergence condition of the theta series. But, Mr. \emph{Weber} goes on, “as examples show, such a system of quantities does not always exist.” I therefore set myself the problem of finding the necessary and sufficient conditions that a transformation must satisfy if, for certain values of the parameters \(\tau_{\alpha\beta}\), it is to be a \emph{“principal transformation,”} that is, a transformation \NFolio{F26}{265}in which the transformed parameters \(\bar{\tau}_{\alpha\beta}\) become equal to the original \(\tau_{\alpha\beta}\). The solution follows almost immediately from a remarkable rearrangement of the relations between the original and transformed parameters, which Mr. \emph{Hermite} had already given for the case of two variables (Compt. Rend. vol. 40, p. 785) and Mr. \emph{Laguerre} carried out in general (Sur le calcul des systèmes linéaires \textup{[On the Calculus of Linear Systems]}, Journ. de l'éc. pol. cah. 42, p. 215).

After giving some lemmas from the algebra of bilinear forms and the theory of theta functions in \Go{en-F26-s1}{§§ 1} and \Go{en-F26-s2}{2}, I develop the characteristic properties of a \emph{principal} transformation in \Go{en-F26-s3}{§ 3}, and then show in \Go{en-F26-s4}{§§ 4} and \Go{en-F26-s5}{5} how, for a transformation satisfying the conditions found, to find all systems of parameters that become equal to the transformed ones. In the following sections I merely develop the preceding argument further, and finally illustrate the theory with a few simple examples.

\Head{\SecMark{F26-s1}{§ 1}§ 1.}
If \(c_{\alpha\beta}\) and \(c_{\beta\alpha}\) are complex conjugate quantities and \(c_{\alpha\alpha}\) is real, the bilinear form
\[C = \sum_{\alpha,\beta}{}_1^n c_{\alpha\beta}x_\alpha y_\beta\]
can be treated in much the same way as a quadratic form with real coefficients. (\emph{Hermite}, this Journal, vol. 53, p. 183; \emph{Christoffel}, this Journal, vol. 63, p. 255.) If \(x_\alpha\) and \(y_\alpha\) are complex conjugate quantities, the value of the form is real. Under substitutions
\[x_\alpha = \sum\limits_{\varkappa} a_{\alpha\varkappa}x'_\varkappa, \quad y_\beta = \sum\limits_{\lambda} b_{\beta\lambda}y'_\lambda,\]
in which \(a_{\alpha\beta}\) and \(b_{\alpha\beta}\) are complex conjugates, \(C\) becomes a form in the new variables in which conjugate coefficients are again complex conjugate quantities. If, when the substitution determinants are nonzero, we call this form \emph{equivalent} to the form \(C\), then \(C\) is equivalent to a form of the shape
\[G = \sum_{\alpha}{}_1^q x_\alpha y_\alpha-\sum_{\alpha}{}_{q+1}^r x_\alpha y_\alpha.\]
There are infinitely many ways to transform \(C\) into this normal form. But however we do it, \NFolio{F26}{266}the two numbers \(q\) and \(r\) always have the same values. The number \(r\) is the \emph{rank}\Fn{If all the determinants of the \((r+1)\)\textsuperscript{st} order in a system vanish but not all those of the \(r\)\textsuperscript{th} order are zero, I call \(r\) the rank of the system.} of the system of coefficients of \(C\), which I likewise denote by \(C\); the number \(q\) is called the \emph{index of inertia} of \(C\). For two forms to be equivalent, it is necessary and sufficient that they have the same rank and index of inertia. Thus \(q\) and \(r\) are the only invariants of such a class of forms.

In what follows I use the symbolic methods for composing linear systems that I developed in my paper \emph{\Go{en-F12}{Ueber lineare Substitutionen und bilineare Formen}} (this Journal, vol. 84, p. 1), which I will cite as L. If \(A\) is any form or system, I denote by \(A_0\) the form or system obtained from \(A\) by replacing each coefficient by its complex conjugate value. Likewise, if \(m\) is any quantity, I denote its complex conjugate by \(m_0\) or \(m^{(0)}\). The form \(C\) considered above is then defined by the equation \(C_0 = C'\) or \(C'_0 = C\), that is, the complex conjugate form is also the conjugate form; and a substitution with system of coefficients \(R\), together with its complex conjugate, takes \(C\) to the form \(R'_0CR\). If \(R'_0CR = G\) is the normal form, whose coefficients are real, then interchanging \(i\) and \(-i\) gives \(R'C_0R_0 = G\). Thus \(C\) and \(C_0\) are both equivalent to the form \(G\), and hence to one another. If \(r = n\), so the determinant of \(C\) is nonzero, then \(C^{-1} = C_0'^{(-1)}C'_0C^{-1}\), so \(C^{-1}\) and \(C'_0 = C\) are equivalent. Thus \(C^{-1}\) has the same index of inertia as \(C\). A form that cannot vanish for complex conjugate values of the corresponding variables unless all the variables are zero is called a \emph{definite form}, a \emph{positive} form if it is always positive, and a \emph{negative} form if it is always negative. For \(C\) to be a positive form, it is necessary and sufficient that \(q = r = n\). It can then be transformed into
\[E = \sum_{\alpha}{}_1^n x_\alpha y_\alpha,\]
and the reciprocal form \(C^{-1}\) is also a positive form. If \(c_{\alpha\beta} = c_{\beta\alpha}\) is real, and \(\sum c_{\alpha\beta}z_\alpha z_\beta\) is a positive quadratic form in real variables, then \(\sum c_{\alpha\beta}x_\alpha y_\beta\) is also a positive form in the above sense. If \(c_{\alpha\beta} = -c_{\beta\alpha}\) is purely imaginary, so that \(c_{\alpha\alpha} = 0\), then the rank \(r\) is even and \(2q = r\). For since the two forms \(C\) and \(C_0 = -C\) \NFolio{F26}{267}are equivalent, the normal form \(G\) of \(C\) is also equivalent to \(-G\). Both therefore have the same index of inertia \(q = r-q\).

Of particular importance are the complex conjugate substitutions that transform the form \(E\) into itself, and thus satisfy the equation \(R'_0ER = E\) or
\[R'_0R = E.\tag{1.}\]
If \(R\) is real, it is an orthogonal substitution. For such a substitution I showed (L. \Go{en-F12-s12}{§ 12}) that the roots of its characteristic equation all have absolute value 1 and that its characteristic determinant decomposes entirely into linear elementary divisors. (Cf. \emph{Stickelberger}, Ueber reelle orthogonale Substitutionen \textup{[On Real Orthogonal Substitutions]}, Programm der polyt. Schule Zürich, 1877.) But the proof given there carries over without the slightest change to the more general system \(R\) considered here, so we see that the characteristic function of \(R\) has the same properties as that of a real orthogonal substitution. If, more generally, \(C\) is a positive form, it can be transformed into \(E\), so we can find a system \(K\) satisfying the equation \(C = K'_0EK = K'_0K\). If \(S\) is a substitution that transforms \(C\) into itself, so that \(S'_0CS = C\), then \(S'_0K'_0KS = K'_0K\), or, if we set \(KSK^{-1} = R\), so that \(K_0'^{(-1)}S'_0K'_0 = R'_0\), we have \(R'_0R = E\). Since \(R\) and \(S\) are similar, their characteristic determinants agree in their elementary divisors. This gives the theorem fundamental to the following investigation:

I. \emph{If a substitution together with its complex conjugate transforms a positive form into itself, and the conjugate coefficients of the form are complex conjugate quantities, then the characteristic determinant of the substitution decomposes entirely into linear elementary divisors and vanishes only at values of absolute value 1.}

To finish, I will prove one more lemma on pencils of bilinear forms, which I use in what follows (cf. \emph{Stickelberger}, loc. cit. § 7):

II. \emph{Suppose the determinant of the pencil of forms}
\[A+rB = \sum_{\varkappa,\lambda}{}_1^n(a_{\varkappa\lambda}+rb_{\varkappa\lambda})x_\varkappa y_\lambda\]
\emph{vanishes at \(r = 0\) to exactly the \(m\)\textsuperscript{th} order, and all the elementary divisors corresponding to this root are of the first degree. Suppose further that}
\[x_{\alpha1}, \ldots x_{\alpha n} \quad \text{\emph{and}} \quad y_{\alpha1}, \ldots y_{\alpha n} \qquad (\alpha = 1, 2, \ldots m)\]
\emph{are \(m\) independent solutions of the two systems of linear equations}\NFolio{F26}{268}
\[\frac{\partial A}{\partial y_\lambda} = 0 \quad \text{\emph{and}} \quad \frac{\partial A}{\partial x_\lambda} = 0, \qquad (\lambda = 1, 2, \ldots n)\]
\emph{and that}
\[B_{\alpha\beta} = \sum\limits_{\varkappa,\lambda} b_{\varkappa\lambda}x_{\alpha\varkappa}y_{\beta\lambda}.\]
\emph{Then the \(m\)\textsuperscript{th}-order determinant \(|B_{\alpha\beta}|\) is nonzero.}

In the proof I will restrict myself to the only case I need in what follows, in which the \(n\)\textsuperscript{th}-order determinant \(|A+rB|\) does not vanish identically. By the hypothesis on its elementary divisors that vanish at \(r = 0\), the rank of \(A\) is \(n-m\), so each of the two systems of equations above has exactly \(m\) independent solutions. Now choose the quantities \(x_{\alpha\lambda}\) and \(y_{\alpha\lambda}\) for \(\alpha = m+1, \ldots n\) so that the \(n\)\textsuperscript{th}-order determinants \(|x_{\varkappa\lambda}|\) and \(|y_{\varkappa\lambda}|\) do not vanish, and use the substitutions
\[x_\varkappa = \sum_{\mu}{}_1^n x_{\mu\varkappa}X_\mu, \quad y_\lambda = \sum_{\nu}{}_1^n y_{\nu\lambda}Y_\nu\]
to transform \(A+rB\) into \(\sum\limits_{\mu,\nu}(A_{\mu\nu}+rB_{\mu\nu})X_\mu Y_\nu\). Then
\[A_{\mu\nu} = \sum\limits_{\varkappa,\lambda} a_{\varkappa\lambda}x_{\mu\varkappa}y_{\nu\lambda} = \sum\limits_{\varkappa} x_{\mu\varkappa}(\sum\limits_{\lambda} a_{\varkappa\lambda}y_{\nu\lambda}) = \sum\limits_{\lambda} y_{\nu\lambda}(\sum\limits_{\varkappa} a_{\varkappa\lambda}x_{\mu\varkappa}),\]
so \(A_{\mu\nu} = 0\) if either of the two numbers \(\mu\) or \(\nu \leq m\). Thus all elements of the first \(m\) columns of the determinant \(|A_{\mu\nu}+rB_{\mu\nu}|\) contain the factor \(r\), the determinant itself contains the factor \(r^m\), and at \(r = 0\) the other factor reduces to the product of the two determinants \(|B_{\alpha\beta}| \ldotp |A_{\gamma\delta}|\) \((\alpha,\penalty300  \beta = 1,\penalty300  \ldots m; \gamma,\penalty300  \delta = m+1,\penalty300  \ldots n)\). But the determinant of the transformed pencil of forms is equal to the product of the two substitution determinants times the determinant of the original pencil. In the latter, since it vanishes at \(r = 0\) to exactly the \(m\)\textsuperscript{th} order, the coefficient of \(r^m\) is nonzero, and hence the determinant \(|B_{\alpha\beta}|\) cannot vanish.

\Head{\SecMark{F26-s2}{§ 2}§ 2.}
If \(G(u_1,\penalty300  \ldots u_\varrho,\penalty300  n_1,\penalty300  \ldots n_\varrho)\) is a polynomial of degree two in \(2\varrho\) variables, and if we substitute for \(n_1, \ldots n_\varrho\) all systems of integers from \(-\infty\) to \(+\infty\), then
\[\Theta(u_1, \ldots u_\varrho) = \sum e^{G(u_1, \ldots u_\varrho, n_1, \ldots n_\varrho)}\]
is the most general theta function of \(\varrho\) variables. (Cf. \emph{Schottky}, Abriss einer Theorie der \emph{Abel}schen Functionen von drei Variabeln \textup{[Outline of a Theory of Abelian Functions of Three Variables]}.) For the series to converge, it is necessary and sufficient that, if
\[G = i\pi\sum\limits_{\alpha,\beta} \tau_{\alpha\beta}n_\alpha n_\beta+i\pi\sum\limits_{\alpha,\beta} \sigma_{\alpha\beta}n_\alpha u_\beta+\cdots\]
\NFolio{F26}{269}and \(\tau_{\alpha\beta} = \varphi_{\alpha\beta}+i\psi_{\alpha\beta}\), the form \(\Psi = \sum \psi_{\alpha\beta}n_\alpha n_\beta\) be a positive form\Fn{By a theorem of Mr. \emph{Weierstrass} (Berliner Monatsberichte 1858), the determinant \(|\varphi_{\alpha\beta}+r\psi_{\alpha\beta}|\) vanishes only at real values of \(r\), so it is nonzero at \(r = i\).}. If, further, the \(\varrho\)\textsuperscript{th}-order determinant \(|\sigma_{\alpha\beta}| = 0\), then, apart from an exponential factor \(e^{g(u_1, \ldots u_\varrho)}\), the function comes from a more general theta function by substituting for its variables linear functions of \(\varrho\) other variables with vanishing determinant. I therefore assume that this determinant is nonzero. The \(2\varrho\) systems of simultaneous half-periods \(\omega_{1\beta}, \ldots \omega_{\varrho\beta}\) \((\beta = 1, \ldots 2\varrho)\) of the function \(\Theta\), corresponding to the variables \(u_1, \ldots u_\varrho\), are to be calculated from the linear equations\FA{q-F26-2-1}
\[\sum\limits_{\lambda} \sigma_{\alpha\lambda}\omega_{\lambda\beta} = \varepsilon_{\alpha\beta}, \qquad (\alpha, \beta = 1, \ldots \varrho)\tag{1.}\]
\[\FA{q-F26-2-2}\mathopen{}\sum\limits_{\lambda} \omega_{\alpha\lambda}\tau_{\lambda\beta} = \omega_{\alpha,\varrho+\beta},\tag{2.}\]
where \(\varepsilon_{\alpha\beta} = 1\) or 0 according as \(\alpha\) and \(\beta\) are equal or different. From the equations
\[\tau_{\alpha\beta} = \tau_{\beta\alpha}\tag{3.}\]
we find the relations between these periods\FA{q-F26-2-4}
\[\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega_{\beta\lambda}) = 0. \tag{4.}\]
Since \(|\sigma_{\alpha\beta}|\) is nonzero, by \Go{en-q-F26-2-1}{(1.)} so is \(|\omega_{\alpha\beta}|\). To express the convergence condition of the theta series in terms of the periods, I set
\[\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega^{(0)}_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\beta\lambda}) = -2ic_{\alpha\beta}, \tag{5.}\]
so that \(c^{(0)}_{\alpha\beta} = c_{\beta\alpha}\). If \(x_1, \ldots x_\varrho\) are complex variables and
\[\omega_\lambda = \sum\limits_{\alpha} x_\alpha\omega_{\alpha\lambda},\]
then by \Go{en-q-F26-2-2}{(2.)},
\[\omega_{\varrho+\lambda} = \sum\limits_{\varkappa} \omega_\varkappa\tau_{\varkappa\lambda}, \quad \omega^{(0)}_{\varrho+\lambda} = \sum\limits_{\varkappa} \omega^{(0)}_\varkappa\tau^{(0)}_{\varkappa\lambda},\]
and hence
\[\begin{gathered} -2i\sum\limits_{\alpha,\beta} c_{\alpha\beta}x_\alpha x^{(0)}_\beta = \sum\limits_{\lambda}(\omega_\lambda\omega^{(0)}_{\varrho+\lambda}-\omega_{\varrho+\lambda}\omega^{(0)}_\lambda) = \sum\limits_{\varkappa,\lambda}(\omega_\lambda\omega^{(0)}_\varkappa\tau^{(0)}_{\varkappa\lambda}-\omega^{(0)}_\lambda\omega_\varkappa\tau_{\varkappa\lambda}) \\ = \sum\limits_{\varkappa,\lambda}(\tau^{(0)}_{\varkappa\lambda}-\tau_{\varkappa\lambda})\omega_\varkappa\omega^{(0)}_\lambda, \end{gathered}\]
so\FA{q-F26-2-6}
\[\sum\limits_{\alpha,\beta} c_{\alpha\beta}x_\alpha x^{(0)}_\beta = \sum\limits_{\varkappa,\lambda} \psi_{\varkappa\lambda}\omega_\varkappa\omega^{(0)}_\lambda. \tag{6.}\]
Thus the form \(C = \sum c_{\alpha\beta}x_\alpha y_\beta\), in which \(c_{\alpha\beta}\) and \(c_{\beta\alpha}\) are complex conjugate quantities, is a positive form.

\NFolio{F26}{270}Conversely, if a system of \(2\varrho^2\) quantities \(\omega_{\alpha\beta}\) is given that satisfies equations \Go{en-q-F26-2-4}{(4.)} and for which \(C\) is a positive form, we can form a convergent theta series having these quantities as half-periods. First, the \(\varrho\)\textsuperscript{th}-order determinant \(|\omega_{\alpha\beta}|\) is nonzero. Otherwise we could assign values to the variables \(x_\alpha\), not all zero, for which the \(\varrho\) linear functions \(\omega_\lambda\) \((\lambda = 1, \ldots \varrho)\) were all zero. But then \(\omega^{(0)}_\lambda = 0\) as well, and consequently
\[C = \frac{i}{2}\sum\limits_{\lambda}(\omega_\lambda\omega^{(0)}_{\varrho+\lambda}-\omega_{\varrho+\lambda}\omega^{(0)}_\lambda)\]
would vanish, contrary to the hypothesis. We can therefore calculate the quantities \(\sigma_{\alpha\beta}\) and \(\tau_{\alpha\beta}\) from equations \Go{en-q-F26-2-1}{(1.)} and \Go{en-q-F26-2-2}{(2.)}. Substituting for \(\omega_{\alpha,\varrho+\lambda}\) in \Go{en-q-F26-2-4}{(4.)} its value from \Go{en-q-F26-2-2}{(2.)} then gives
\[\sum\limits_{\varkappa,\lambda} \omega_{\alpha\varkappa}\omega_{\beta\lambda}(\tau_{\lambda\varkappa}-\tau_{\varkappa\lambda}) = 0,\]
and hence, since \(|\omega_{\alpha\beta}|\) is nonzero, \(\tau_{\lambda\varkappa} = \tau_{\varkappa\lambda}\). Further, since \(\omega_1, \ldots \omega_\varrho\) are \(\varrho\) independent variables, by \Go{en-q-F26-2-6}{(6.)} the bilinear form \(\sum \psi_{\varkappa\lambda}\omega_\varkappa\omega^{(0)}_\lambda\) in complex conjugate variables is a positive form, and so is the quadratic form \(\sum \psi_{\varkappa\lambda}n_\varkappa n_\lambda\) in real variables. The necessary and sufficient condition for convergence of the theta series is therefore that \(C\) be a positive form. In this form, which is particularly convenient for the theory of transformations, the condition was already given by \emph{Riemann} (\emph{Abel}sche Functionen § 21). (Cf. also \emph{Schläfli}, this Journal, vol. 76, p. 155, and the theorem of Mr. \emph{Weierstrass} cited in this Journal, vol. 94, p. 9.) By complex conjugate substitutions the form \(C\) can be transformed into \(E = \sum x_\alpha y_\alpha\), in which \(c_{\alpha\beta} = \varepsilon_{\alpha\beta}\). But a linear transformation of the variables \(x_\alpha\) can be replaced by the contragredient transformation of the variables \(u_\alpha\). Since such a transformation takes a theta function to another theta function, we have the theorem:

III. \emph{The variables of a theta function can be chosen so that its periods satisfy not only equations} \Go{en-q-F26-2-4}{(4.)}, \emph{but also the relations}
\[\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega^{(0)}_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\beta\lambda}) = -2i\varepsilon_{\alpha\beta}.\tag{7.}\]

\Head{\SecMark{F26-s3}{§ 3}§ 3.}
The relations between the parameters \(\tau_{\alpha\beta}\) and \(\bar{\tau}_{\alpha\beta}\) of two theta functions, the second of which comes from the first by a transformation of the \(n\)\textsuperscript{th} order, follow by eliminating the \(\varrho^2\) quantities \(\mu_{\alpha\beta}\) from \NFolio{F26}{271}the equations\FA{q-F26-3-1}
\[a_{\alpha\beta}+\sum\limits_{\lambda} \tau_{\alpha\lambda}a_{\varrho+\lambda,\beta} = \mu_{\alpha\beta}, \quad a_{\alpha,\varrho+\beta}+\sum\limits_{\lambda} \tau_{\alpha\lambda}a_{\varrho+\lambda,\varrho+\beta} = \sum\limits_{\lambda} \mu_{\alpha\lambda}\bar{\tau}_{\lambda\beta}. \tag{1.}\]
The integers \(a_{\alpha\beta}\) entering these relations satisfy\FA{q-F26-3-2}
\[\sum\limits_{\lambda}(a_{\lambda\alpha}a_{\varrho+\lambda,\beta}-a_{\varrho+\lambda,\alpha}a_{\lambda\beta}) = ni_{\alpha\beta}, \quad \sum\limits_{\lambda}(a_{\alpha\lambda}a_{\beta,\varrho+\lambda}-a_{\alpha,\varrho+\lambda}a_{\beta\lambda}) = ni_{\alpha\beta}, \tag{2.}\]
where \(i_{\alpha\beta} = +1\) or \(-1\) according as \(\beta-\alpha = +\varrho\) or \(-\varrho\), and in every other case \(i_{\alpha\beta} = 0\). If \(J\) is the system of the \(4\varrho^2\) quantities \(i_{\alpha\beta}\), then (cf. this Journal, vol. 89, p. 40)
\[J^2 = -E, \quad J^{-1} = J' = -J. \tag{3.}\]
If \(A\) is the system of the \(4\varrho^2\) numbers \(a_{\alpha\beta}\), I call the transformation that takes the parameters \(\tau_{\alpha\beta}\) to \(\bar{\tau}_{\alpha\beta}\) the transformation \(A\) for short. Formulas \Go{en-q-F26-3-2}{(2.)} can then be combined into\FA{q-F26-3-4}
\[A'JA = nJ, \quad AJA' = nJ.\tag{4.}\]

Now let, in self-explanatory notation (cf. \emph{Laguerre}, loc. cit.),
\[A = \begin{pmatrix} \Alpha & \Beta \\ \Gamma & \Delta \end{pmatrix}, \quad E = \begin{pmatrix} \Epsilon & 0 \\ 0 & \Epsilon \end{pmatrix}, \quad J = \begin{pmatrix} 0 & \Epsilon \\ -\Epsilon & 0 \end{pmatrix},\]
where the capital Greek letters denote systems of \(\varrho^2\) quantities: \(\Epsilon\) denotes the quantities \(\varepsilon_{\alpha\beta}\), which are 1 or 0 according as \(\alpha = \beta\) or not; \(\Alpha\) the quantities \(a_{\alpha\beta}\) \((\alpha,\penalty300  \beta = 1,\penalty300  2,\penalty300  \ldots \varrho)\); \(\Beta\) the quantities \(a_{\alpha,\varrho+\beta}\); and so on, while 0 is a system of \(\varrho^2\) vanishing elements. I call the systems \(\Alpha\), \(\Beta\), \(\Gamma\), \(\Delta\), in that order, the first, second, third, and fourth quadrants of the system \(A\). Since
\[A' =
,\]
the relations\FA{q-F26-3-5}
\[\left\{\begin{array}{ll} \Alpha'\Gamma-\Gamma'\Alpha = 0, & \Alpha\Beta'-\Beta\Alpha' = 0, \\ \Beta'\Delta-\Delta'\Beta = 0, & \Gamma\Delta'-\Delta\Gamma' = 0, \\ \Alpha'\Delta-\Gamma'\Beta = n\Epsilon, & \Alpha\Delta'-\Beta\Gamma' = n\Epsilon, \\ \Delta'\Alpha-\Beta'\Gamma = n\Epsilon, & \Delta\Alpha'-\Gamma\Beta' = n\Epsilon \end{array}\right. \tag{5.}\]
follow from \Go{en-q-F26-3-4}{(4.)}. If \(\Mu\), \(\Tau\) and \(\bar{\Tau}\) are the systems of the quantities \(\mu_{\alpha\beta}\), \(\tau_{\alpha\beta}\) and \(\bar{\tau}_{\alpha\beta}\), then by equations \Go{en-q-F26-3-1}{(1.)},\FA{q-F26-3-6}
\[\Alpha+\Tau\Gamma = \Mu, \quad \Beta+\Tau\Delta = \Mu\bar{\Tau}. \tag{6.}\]
\NFolio{F26}{272}Interchanging \(i\) and \(-i\) gives
\[\Alpha+\Tau_0\Gamma = \Mu_0, \quad \Beta+\Tau_0\Delta = \Mu_0\bar{\Tau}_0,\]
and hence
\[%
,\]
or, if we set
\[P = %
,\]
\[\FA{q-F26-3-7}\mathopen{}PA = M\bar{P}. \tag{7.}\]
If \(M\) is a (decomposable) system in which the second and third quadrants vanish, this equation completely replaces relations \Go{en-q-F26-3-1}{(1.)} between the parameters \(\tau_{\alpha\beta}\) and \(\bar{\tau}_{\alpha\beta}\). If
\[\Tau = \Phi+i\Psi,\]
then
\[%
,\]
so, since \(\Psi\) is a positive form, the determinant of \(P\) cannot vanish. By \Go{en-q-F26-3-7}{(7.)}, therefore, the determinant of \(M\), and hence that of \(\Mu\), is nonzero. From equations \Go{en-q-F26-3-6}{(6.)} and the relations\FA{q-F26-3-8}
\[\Delta'-\bar{\Tau}\Gamma' = n\Mu^{-1}, \quad -\Beta'+\bar{\Tau}\Alpha' = n\Mu^{-1}\Tau, \tag{8.}\]
which follow from them with the help of formulas \Go{en-q-F26-3-5}{(5.)}, it follows that each of the two systems of parameters \(\tau_{\alpha\beta}\) and \(\bar{\tau}_{\alpha\beta}\) can be expressed rationally in terms of the other.

By passing from \Go{en-q-F26-3-6}{(6.)} to the conjugate and complex conjugate systems, we find, since the system \(\Tau\) is symmetric,
\[\Alpha'+\Gamma'\Tau_0 = \Mu'_0, \quad \Beta'+\Delta'\Tau_0 = \bar{\Tau}_0\Mu'_0,\]
and hence
\[\begin{aligned} \Mu(\bar{\Tau}-\bar{\Tau}_0)\Mu'_0 &= (\Mu\bar{\Tau})\Mu'_0-\Mu(\bar{\Tau}_0\Mu'_0) = (\Beta+\Tau\Delta)(\Alpha'+\Gamma'\Tau_0)-(\Alpha+\Tau\Gamma)(\Beta'+\Delta'\Tau_0) \\ &= (\Beta\Alpha'-\Alpha\Beta')+\Tau(\Delta\Alpha'-\Gamma\Beta')+(\Beta\Gamma'-\Alpha\Delta')\Tau_0+\Tau(\Delta\Gamma'-\Gamma\Delta')\Tau_0 = n(\Tau-\Tau_0),\end{aligned}\]
or\FA{q-F26-3-9}
\[\Mu\bar{\Psi}\Mu'_0 = n\Psi. \tag{9.}\]

If the parameters \(\tau_{\alpha\beta}\) have particular values such that \(\tau_{\alpha\beta} = \bar{\tau}_{\alpha\beta}\), the transformation \(A\) is called a \emph{principal transformation}\Fn{Cf. p. 264 above} and \(\Tau\) a \emph{singular system of parameters.}

\NFolio{F26}{273}In this case, by equation
\[\Mu\Psi\Mu'_0 = n\Psi,\tag{10.}\]
the substitution \(\frac{1}{\sqrt{n}}\Mu\) and its complex conjugate transform the positive form \(\Psi\) into itself. Hence by Theorem I the determinant \(|\Mu-r\Epsilon|\) decomposes entirely into linear elementary divisors and vanishes only at values whose absolute value is \(\sqrt{n}\). The same holds for the complex conjugate function \(|\Mu_0-r\Epsilon|\), and hence also for the determinant of the system
\[M-rE = \begin{pmatrix} \Mu-r\Epsilon & 0 \\ 0 & \Mu_0-r\Epsilon \end{pmatrix},\]
since the elementary divisors of a decomposable determinant are those of its individual parts taken together (L. \Go{en-F12-s6}{§ 6}, \Go{en-F12-s2}{2}; cf. also this Journal, vol. 86, p. 164). But by \Go{en-q-F26-3-7}{(7.)}, if \(\Tau = \bar{\Tau}\) and hence \(P = \bar{P}\), then\FA{q-F26-3-11}
\[A-rE = P^{-1}(M-rE)P. \tag{11.}\]
Thus the systems \(A\) and \(M\) are similar, and consequently the determinant
\[\varphi(r) = |A-rE|\tag{12.}\]
has the same elementary divisors as \(|M-rE|\). It follows that:

IV. \emph{If a transformation becomes a principal transformation for a given system of values of the parameters, its characteristic determinant decomposes entirely into linear elementary divisors and vanishes only at values whose absolute value is the square root of the degree of the transformation.}

Thus if the equation \(\varphi(r) = 0\) has real roots, they must be equal to \(\pm\sqrt{n}\). If, further, \(m\) is a complex root, then, since the coefficients of \(\varphi(r)\) are real, \(m_0 = \frac{n}{m}\) is the complex conjugate root. The product of these two roots is the positive number \(n\). The product of all the roots of the equation \(\varphi(r) = 0\) is \(|A| = n^\varrho\) (this Journal, vol. 89, p. 41), and is thus positive; hence the product of its negative real roots is also positive. Consequently the multiplicity of the root \(-\sqrt{n}\) is even, and since the degree of \(\varphi(r)\) is \(2\varrho\), and hence even, the multiplicity of the root \(+\sqrt{n}\) must be even as well. Thus if the roots of the equation \(\varphi(r) = 0\) are all distinct, none of them can be real.

\NFolio{F26}{274}\Head{\SecMark{F26-s4}{§ 4}§ 4.}
Before going on to show that the conditions we found necessary for a principal transformation are also sufficient, I want to examine more closely the relation between the two systems \(A\) and \(\Tau\) determined by the equations\FA{q-F26-4-1}
\[a_{\alpha\beta}+\sum\limits_{\lambda} \tau_{\alpha\lambda}a_{\varrho+\lambda,\beta} = \mu_{\alpha\beta}, \quad a_{\alpha,\varrho+\beta}+\sum\limits_{\lambda} \tau_{\alpha\lambda}a_{\varrho+\lambda,\varrho+\beta} = \sum\limits_{\lambda} \mu_{\alpha\lambda}\tau_{\lambda\beta}.\tag{1.}\]
Let \(m\) and \(m'\) be two roots (distinct or equal) of the equation \(\varphi(r) = 0\), and let \(\omega_\lambda\) and \(\omega'_\lambda\) \((\lambda = 1,\penalty300  2,\penalty300  \ldots 2\varrho)\) be solutions of the two systems of linear equations\FA{q-F26-4-2}
\[\sum_{\lambda}{}_1^{2\varrho} \omega_\lambda a_{\lambda\beta} = m\omega_\beta \qquad (\beta = 1, 2, \ldots 2\varrho)\tag{2.}\]
and
\[\sum_{\lambda}{}_1^{2\varrho} \omega'_\lambda a_{\lambda\beta} = m'\omega'_\beta.\]
Then
\[\begin{gathered} mm'\sum\limits_{\beta}(\omega_\beta\omega'_{\varrho+\beta}-\omega_{\varrho+\beta}\omega'_\beta) = \sum_{\lambda,\mu}{}_1^{2\varrho} \omega_\lambda\omega'_\mu(\sum\limits_{\beta} a_{\lambda\beta}a_{\mu,\varrho+\beta}-a_{\lambda,\varrho+\beta}a_{\mu\beta}) \\ = n\sum\limits_{\lambda}(\omega_\lambda\omega'_{\varrho+\lambda}-\omega_{\varrho+\lambda}\omega'_\lambda), \end{gathered}\]
and therefore either \(mm' = n\) or
\[\sum\limits_{\lambda}(\omega_\lambda\omega'_{\varrho+\lambda}-\omega_{\varrho+\lambda}\omega'_\lambda) = 0 \qquad (mm' \neq n). \tag{3.}\]
Since by \Go{en-q-F26-4-2}{(2.)} we also have \(\sum\limits_{\lambda} \omega^{(0)}_\lambda a_{\lambda\beta} = m_0\omega^{(0)}_\beta\), and since \(mm_0 = n\), it follows that\FA{q-F26-4-3s}
\[\sum\limits_{\lambda}(\omega^{(0)}_\lambda\omega'_{\varrho+\lambda}-\omega^{(0)}_{\varrho+\lambda}\omega'_\lambda) = 0 \qquad (m' \neq m). \tag{3*.}\]
Further,
\[m\sum\limits_{\beta}(a_{\alpha\beta}\omega_{\varrho+\beta}-a_{\alpha,\varrho+\beta}\omega_\beta) = \sum_{\lambda}{}_1^{2\varrho} \omega_\lambda(\sum_{\beta}{}_1^{\varrho} a_{\alpha\beta}a_{\lambda,\varrho+\beta}-a_{\alpha,\varrho+\beta}a_{\lambda\beta}),\]
which is \(n\omega_{\varrho+\alpha}\) if \(\alpha \leq \varrho\), and \(-n\omega_{\alpha-\varrho}\) if \(\alpha > \varrho\). Thus, since \(mm_0 = n\),
\[\sum\limits_{\lambda}(a_{\alpha\lambda}\omega_{\varrho+\lambda}-a_{\alpha,\varrho+\lambda}\omega_\lambda) = m_0\omega_{\varrho+\alpha}, \quad \sum\limits_{\lambda}(a_{\varrho+\alpha,\lambda}\omega_{\varrho+\lambda}-a_{\varrho+\alpha,\varrho+\lambda}\omega_\lambda) = -m_0\omega_\alpha. \tag{4.}\]
If we therefore multiply equations \Go{en-q-F26-4-1}{(1.)} by \(\omega_{\varrho+\beta}\) and \(-\omega_\beta\) and add them, we find
\[m_0(\omega_{\varrho+\alpha}-\sum\limits_{\lambda} \omega_\lambda\tau_{\alpha\lambda}) = \sum\limits_{\beta} \mu_{\alpha\beta}\omega_{\varrho+\beta}-\sum\limits_{\beta,\lambda} \omega_\beta\tau_{\lambda\beta}\mu_{\alpha\lambda},\]
or, on interchanging \(\beta\) and \(\lambda\) in the last sum and setting\FA{q-F26-4-5}
\[\sum\limits_{\lambda} \omega_\lambda\tau_{\lambda\beta}-\omega_{\varrho+\beta} = w_\beta,\tag{5.}\]
\NFolio{F26}{275}we have\FA{q-F26-4-6}
\[m_0w_\alpha = \sum\limits_{\beta} \mu_{\alpha\beta}w_\beta. \tag{6.}\]
Now let \(m\) be a root of multiplicity \(\xi\) of the equation \(|\Mu-r\Epsilon| = 0\) and a root of multiplicity \(\eta\) of the equation \(|\Mu_0-r\Epsilon| = 0\), and hence, by formula \Go{en-q-F26-3-11}{(11.)} of \Go{en-F26-s3}{§ 3}, a root of multiplicity \(\xi+\eta = \zeta\) of the equation \(|A-rE| = 0\). Since the elementary divisors of these determinants are all linear, the rank of the system \(A-mE\) is \(2\varrho-\zeta\), and the rank of \(\Mu-m_0\Epsilon\) is the same as that of \(\Mu_0-m\Epsilon\), namely \(\varrho-\eta\). Thus equations \Go{en-q-F26-4-2}{(2.)} have \(\zeta\) linearly independent solutions \(\omega_\lambda\) \((\lambda = 1, \ldots 2\varrho)\), and formulas \Go{en-q-F26-4-5}{(5.)} give just as many solutions \(w_\beta\) \((\beta = 1, \ldots \varrho)\) of equations \Go{en-q-F26-4-6}{(6.)} from them. But since the latter have only \(\eta\) linearly independent solutions, at least \(\xi\) linear relations must hold among the \(\xi+\eta\) systems of \(\varrho\) quantities \(w_\beta\) so found. Since we can replace the \(\zeta\) solutions \(\omega_\lambda\) by any \(\zeta\) independent linear combinations of them, we can choose them so that \(\xi\) of the corresponding systems of \(\varrho\) quantities \(w_\beta\) vanish. If, then, we call those solutions \(\omega_\lambda\) of the linear equations \Go{en-q-F26-4-2}{(2.)} for which \(w_\beta = 0\), or\FA{q-F26-4-7}
\[\sum\limits_{\lambda} \omega_\lambda\tau_{\lambda\beta} = \omega_{\varrho+\beta},\tag{7.}\]
solutions of the first kind, at least \(\xi\) such solutions correspond to the root \(m\).

The solutions of the first kind have certain properties independent of the values of the parameters \(\tau_{\alpha\beta}\). If \(\omega_\lambda\) and \(\omega'_\lambda\) are two such solutions, whether they correspond to the same root or to different roots of the equation \(\varphi(r) = 0\), then \(\sum\limits_{\lambda} \omega'_\lambda\tau_{\lambda\beta} = \omega'_{\varrho+\beta}\) as well, and hence
\[\sum\limits_{\varkappa}(\omega_\varkappa\omega'_{\varrho+\varkappa}-\omega_{\varrho+\varkappa}\omega'_\varkappa) = \sum\limits_{\varkappa,\lambda}(\omega_\varkappa\omega'_\lambda\tau_{\lambda\varkappa}-\omega'_\varkappa\omega_\lambda\tau_{\lambda\varkappa}),\]
so, since \(\tau_{\varkappa\lambda} = \tau_{\lambda\varkappa}\),\FA{q-F26-4-8}
\[\sum\limits_{\lambda}(\omega_\lambda\omega'_{\varrho+\lambda}-\omega_{\varrho+\lambda}\omega'_\lambda) = 0. \tag{8.}\]
Further, if \(\omega_\lambda\) is a solution of the first kind, then \Go{en-q-F26-4-7}{(7.)} and the complex conjugate equation \(\sum \omega^{(0)}_\lambda\tau^{(0)}_{\lambda\beta} = \omega^{(0)}_{\varrho+\beta}\) give
\[\begin{gathered} \sum\limits_{\varkappa}(\omega_\varkappa\omega^{(0)}_{\varrho+\varkappa}-\omega_{\varrho+\varkappa}\omega^{(0)}_\varkappa) = \sum\limits_{\varkappa,\lambda}(\omega_\varkappa\omega^{(0)}_\lambda\tau^{(0)}_{\lambda\varkappa}-\omega^{(0)}_\varkappa\omega_\lambda\tau_{\lambda\varkappa}) \\ = \sum(\tau^{(0)}_{\varkappa\lambda}-\tau_{\varkappa\lambda})\omega_\varkappa\omega^{(0)}_\lambda = -2i\sum \psi_{\varkappa\lambda}\omega_\varkappa\omega^{(0)}_\lambda. \end{gathered}\]
Hence\FA{q-F26-4-9}
\[\frac{i}{2}\sum\limits_{\lambda}(\omega_\lambda\omega^{(0)}_{\varrho+\lambda}-\omega_{\varrho+\lambda}\omega^{(0)}_\lambda)\tag{9.}\]
\NFolio{F26}{276}is never negative and can vanish only if the quantities \(\omega_\varkappa\) \((\varkappa = 1, \ldots \varrho)\), and thus by \Go{en-q-F26-4-7}{(7.)} the quantities \(\omega_{\varrho+\varkappa}\) as well, all vanish. I will now distinguish the different solutions of equations \Go{en-q-F26-4-2}{(2.)} by adding a first index. Suppose that\FA{q-F26-4-10}
\[\omega_{\alpha\lambda} \qquad (\alpha = 1, 2, \ldots \xi; \lambda = 1, 2, \ldots 2\varrho)\tag{10.}\]
are \(\xi\) independent solutions of the first kind corresponding to the root \(m\), and let
\[\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega^{(0)}_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\beta\lambda}) = -2ic_{\alpha\beta},\]
so that \(c^{(0)}_{\alpha\beta} = c_{\beta\alpha}\). If, further, \(x_1, \ldots x_\xi\) are complex variables and
\[\sum_{\alpha}{}_1^\xi x_\alpha\omega_{\alpha\lambda} = \omega_\lambda,\]
then
\[\sum\limits_{\lambda}(\omega_\lambda\omega^{(0)}_{\varrho+\lambda}-\omega_{\varrho+\lambda}\omega^{(0)}_\lambda) = -2i\sum_{\alpha,\beta}{}_1^\xi c_{\alpha\beta}x_\alpha x^{(0)}_\beta = -2iX.\]
Thus the form \(X\) is never negative and vanishes only if the \(2\varrho\) quantities \(\omega_\lambda\) all vanish, and hence, since the \(\xi\) solutions \Go{en-q-F26-4-10}{(10.)} are independent, only if the variables \(x_\alpha\) are all zero. Thus \(X\) is a positive form of rank \(\xi\).

The quantity \(m_0\) (which equals \(m\) if \(m\) is real) is a root of multiplicity \(\eta\) of the equation \(|\Mu-r\Epsilon| = 0\). Consequently there are at least \(\eta\) solutions of the first kind corresponding to the root \(m_0\), that is, solutions of the equations
\[\sum\limits_{\lambda} \omega^{(0)}_\lambda a_{\lambda\beta} = m_0\omega^{(0)}_\beta\]
that also satisfy the conditions
\[\sum\limits_{\lambda} \omega^{(0)}_\lambda\tau_{\lambda\beta} = \omega^{(0)}_{\varrho+\beta}.\]
The complex conjugate quantities are therefore solutions of equations \Go{en-q-F26-4-2}{(2.)} for which
\[\sum\limits_{\lambda} \omega_\lambda\tau^{(0)}_{\lambda\beta} = \omega_{\varrho+\beta}.\tag{11.}\]
Let us call these solutions of the second kind. Any two of them satisfy relation \Go{en-q-F26-4-8}{(8.)}. The expression \Go{en-q-F26-4-9}{(9.)} is negative for each such solution and is zero only if the \(2\varrho\) quantities \(\omega_\lambda\) all vanish; for a linear combination of \(\eta\) such solutions with variable coefficients it is a negative form \(-Y\) in \(\eta\) pairs of variables.

The solutions of the first and second kinds are linearly independent of one another. Otherwise a linear combination of solutions of the first \NFolio{F26}{277}kind would equal one of solutions of the second kind. But a linear combination of solutions of the first kind is again a solution of the first kind, and the same holds for the second kind. There would therefore be a solution of both the first and the second kind. This is impossible, however, since the expression \Go{en-q-F26-4-9}{(9.)} is positive for solutions of the first kind, negative for those of the second kind, and nonzero in either case. Now since \(\xi+\eta = \zeta\), there are consequently no more than \(\xi\) \((\eta)\) solutions of the first (second) kind, and together they are \(\zeta\) linearly independent solutions of equations \Go{en-q-F26-4-2}{(2.)}.

To determine the solutions of the first (or second) kind we must know not only the transformation \(A\) but also the system of parameters \(\Tau\). If only \(A\) is given, there are sometimes several systems \(\Tau\) satisfying equations \Go{en-q-F26-4-1}{(1.)}, and for two different \(\Tau\) the systems of solutions of the first kind corresponding to a root \(m\) can turn out to be different. But how the number \(\zeta\) splits into the two summands \(\xi\) and \(\eta\) is, as I will now show, independent of \(\Tau\) and determined by \(A\) alone. For if \(\omega'_\lambda\) is a solution of the first kind and \(\omega_\lambda\) one of the second kind, the equations
\[\sum\limits_{\lambda} \omega'_\lambda\tau_{\lambda\beta} = \omega'_{\varrho+\beta} \quad \text{and} \quad \sum\limits_{\lambda} \omega^{(0)}_\lambda\tau_{\lambda\beta} = \omega^{(0)}_{\varrho+\beta}\]
give the relation
\[\sum\limits_{\lambda}(\omega'_\lambda\omega^{(0)}_{\varrho+\lambda}-\omega'_{\varrho+\lambda}\omega^{(0)}_\lambda) = 0. \tag{12.}\]
Thus if \(\omega_{\alpha\lambda}\) \((\lambda = 1, \ldots 2\varrho)\) are, for \(\alpha = 1, \ldots \xi\), the solutions of the first kind and, for \(\alpha = \xi+1, \ldots \zeta\), those of the second kind corresponding to the root \(m\), then
\[\sum\limits_{\lambda} \omega_{\alpha\lambda}\omega^{(0)}_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\beta\lambda} = 0,\]
if, of the two numbers \(\alpha\) and \(\beta\), one is \(\leq\) and the other \(> \xi\). Thus if \(x_1, \ldots x_\zeta\) are variables and
\[\omega_\lambda = \sum_{\alpha}{}_1^\zeta x_\alpha\omega_{\alpha\lambda},\]
then
\[\frac{i}{2}\sum\limits_{\lambda}(\omega_\lambda\omega^{(0)}_{\varrho+\lambda}-\omega_{\varrho+\lambda}\omega^{(0)}_\lambda) = X-Y,\]
where \(X\) and \(Y\) are positive forms in the pairs of variables \(x_\alpha\), \(x^{(0)}_\alpha\), and \(X\) depends only on the first \(\xi\), \(Y\) only on the last \(\eta\). This is a form of rank \(\zeta\) and index of inertia \(\xi\). But if \(\omega'_{\alpha\lambda}\) \((\alpha = 1,\penalty300  \ldots \zeta; \lambda = 1,\penalty300  \ldots 2\varrho)\) is any system of \(\zeta\) independent solutions of equations \Go{en-q-F26-4-2}{(2.)}, the analogous expression is a bilinear form
\[Z = \sum_{\alpha,\beta}{}_1^\zeta c_{\alpha\beta}x_\alpha x^{(0)}_\beta,\]
\NFolio{F26}{278}where \(c^{(0)}_{\alpha\beta} = c_{\beta\alpha}\). Since the \(\zeta\) solutions \(\omega'_{\alpha\lambda}\) are linear combinations of the \(\zeta\) solutions \(\omega_{\alpha\lambda}\), this form is equivalent to \(X-Y\) and therefore has the same rank \(\zeta\) and index of inertia \(\xi\). Thus the numbers \(\xi\) and \(\eta = \zeta-\xi\) are defined by \(A\) alone, without the help of \(\Tau\).

If we take any \(\xi\) independent linear combinations in place of the \(\xi\) solutions of the first kind \Go{en-q-F26-4-10}{(10.)}, we get in place of the form \(X\) an arbitrary equivalent form. Since \(X\) is a positive form of rank \(\xi\), we can therefore choose these solutions so that \(X = \sum_{\alpha}{}_1^\xi x_\alpha x^{(0)}_\alpha\), or so that they satisfy the conditions\FA{q-F26-4-13}
\[\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega^{(0)}_{\alpha,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\alpha\lambda}) = -2i, \tag{13.}\]
\[\FA{q-F26-4-14}\mathopen{}\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega^{(0)}_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\beta\lambda}) = 0.\tag{14.}\]
If, then, \(\omega_{\alpha\lambda}\) \((\alpha = 1,\penalty300  2,\penalty300  \ldots \varrho; \lambda = 1,\penalty300  2,\penalty300  \ldots 2\varrho)\) are all the \(\sum(\xi) = \varrho\) solutions of the first kind corresponding to the distinct roots of the equation \(\varphi(r) = 0\), then by \Go{en-q-F26-4-3s}{(3*.)} and the choice just made, any two of them satisfy equation \Go{en-q-F26-4-14}{(14.)} and each individually satisfies equation \Go{en-q-F26-4-13}{(13.)}.

\Head{\SecMark{F26-s5}{§ 5}§ 5.}
If the characteristic determinant \(\varphi(r)\) of a transformation \(A\) decomposes entirely into linear elementary divisors and vanishes only at values of absolute value \(\sqrt{n}\), it is now easy to show that there are always systems of parameters \(\Tau\) for which it becomes a principal transformation, and to see how to find all these systems. If \(m\) is a root of multiplicity \(\zeta\) of the equation \(\varphi(r) = 0\), then the equations
\[\sum_{\lambda}{}_1^{2\varrho} x_\lambda a_{\lambda\beta} = mx_\beta \qquad (\beta = 1, 2, \ldots 2\varrho)\]
have \(\zeta\) linearly independent solutions\FA{q-F26-5-1}
\[\omega_{\alpha1}, \ldots \omega_{\alpha\varrho}, \omega_{\alpha,\varrho+1}, \ldots \omega_{\alpha,2\varrho} \qquad (\alpha = 1, 2, \ldots \zeta). \tag{1.}\]

Since relations \Go{en-q-F26-5-4}{(4.)} follow from equations \Go{en-q-F26-4-2}{(2.)} of \Go{en-F26-s4}{§ 4},
\[\omega^{(0)}_{\alpha,\varrho+1}, \ldots \omega^{(0)}_{\alpha,2\varrho}, -\omega^{(0)}_{\alpha1}, \ldots -\omega^{(0)}_{\alpha\varrho} \qquad (\alpha = 1, 2, \ldots \zeta)\]
are \(\zeta\) linearly independent solutions of the equations
\[\sum_{\lambda}{}_1^{2\varrho} a_{\alpha\lambda}y_\lambda = my_\alpha \qquad (\alpha = 1, 2, \ldots 2\varrho).\]
\NFolio{F26}{279}If we therefore set
\[\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega^{(0)}_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\beta\lambda}) = -2ic_{\alpha\beta},\]
then by Theorem II the determinant of the bilinear form
\[Z = \sum_{\alpha,\beta}{}_1^\zeta c_{\alpha\beta}x_\alpha y_\beta\]
is nonzero. If we take any \(\zeta\) independent linear combinations in place of the solutions \Go{en-q-F26-5-1}{(1.)}, we get in place of the form \(Z\) an arbitrary equivalent form. Thus to a root \(m\) of multiplicity \(\zeta\) of the equation \(\varphi(r) = 0\) there corresponds a bilinear form \(Z\) of rank \(\zeta\), or rather a class of such forms. I now divide the \(2\varrho\) roots of the equation \(\varphi(r) = 0\) into two groups of \(\varrho\) roots each, which I call roots of the first and second kinds. Namely, if \(\xi\) is the index of inertia of the form \(Z\) corresponding to a root \(m\), I count it \(\xi\) times as a root of the first kind and \(\zeta-\xi = \eta\) times as one of the second kind. If \(m\) is real, we can choose the solutions \Go{en-q-F26-5-1}{(1.)} to be real. Then \(c_{\alpha\beta} = -c_{\beta\alpha}\) is purely imaginary, and hence by \Go{en-F26-s1}{§ 1}, \(\zeta = 2\xi\). Thus \(m\) is counted as often among the roots of the first kind as among those of the second. But if \(m\) is not real, the values \(\omega^{(0)}_{\alpha\lambda}\) complex conjugate to the solutions \Go{en-q-F26-5-1}{(1.)} form \(\zeta\) solutions of the equations
\[\sum x_\lambda a_{\lambda\alpha} = m_0x_\alpha.\]
Consequently the root \(m_0\) corresponds to the form
\[-\sum c^{(0)}_{\alpha\beta}x_\alpha y_\beta = -\sum c_{\beta\alpha}x_\alpha y_\beta,\]
whose index of inertia is \(\eta\). Hence \(\xi+\eta = \zeta\) roots of the first kind and just as many of the second kind are equal to \(m\) or \(m_0\). By this rule for dividing the roots we therefore get \(\varrho\) roots of the first kind and \(\varrho\) of the second, and if \(m_1, \ldots m_\varrho\) are those of the first kind, the complex conjugate quantities \(m^{(0)}_1, \ldots m^{(0)}_\varrho\) are those of the second.

I now choose the solutions \Go{en-q-F26-5-1}{(1.)} so that the form corresponding to the root \(m\) becomes
\[Z = \sum_{\alpha}{}_1^\xi x_\alpha y_\alpha-\sum_{\alpha}{}_1^\eta x_{\xi+\alpha}y_{\xi+\alpha},\]
and so that the solutions belonging to the roots \(m\) and \(m_0\) have complex conjugate values. If, then, \(\omega_{\alpha\lambda}\) \((\alpha = 1,\penalty300  2,\penalty300  \ldots 2\varrho; \lambda = 1,\penalty300  2,\penalty300  \ldots 2\varrho)\) are the solutions corresponding to all the roots, then by formula \Go{en-q-F26-4-3s}{(3*.)} of \Go{en-F26-s4}{§ 4} and the choice just made for \(Z\), for any two distinct solutions we have
\[\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega^{(0)}_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\beta\lambda}) = 0,\tag{2.}\]
\NFolio{F26}{280}and for each individual solution
\[\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega^{(0)}_{\alpha,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\alpha\lambda}) = \mp 2i.\]
If we call such a solution of the first kind when the upper sign holds and of the second kind when the lower sign holds, then among the solutions corresponding to a root \(m\) there are \(\xi\) of the first kind and \(\eta\) of the second. We can therefore assign a solution of the first kind to each root of the first kind, and the complex conjugate solution of the second kind to the complex conjugate root of the second kind.

If the solution \(\omega_{\alpha\lambda}\) \((\alpha = 1, \ldots \varrho)\) corresponds to the root \(m_\alpha\) of the first kind, the relations\FA{q-F26-5-3}
\[\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega_{\beta\lambda}) = 0, \tag{3.}\]
\[\FA{q-F26-5-4}\mathopen{}\sum\limits_{\lambda}(\omega_{\alpha\lambda}\omega^{(0)}_{\beta,\varrho+\lambda}-\omega_{\alpha,\varrho+\lambda}\omega^{(0)}_{\beta\lambda}) = -2i\varepsilon_{\alpha\beta}\tag{4.}\]
\[\FA{q-F26-5-5}\mathopen{}\sum_{\lambda}{}_1^{2\varrho} \omega_{\alpha\lambda}a_{\lambda\beta} = m_\alpha\omega_{\alpha\beta} \qquad (\beta = 1, \ldots 2\varrho) \tag{5.}\]
therefore hold. By \Go{en-F26-s2}{§ 2}, the \(\varrho\)\textsuperscript{th}-order determinant \(|\omega_{\alpha\beta}|\) is consequently nonzero, and if we calculate the unknowns \(\tau_{\alpha\beta}\) from the equations\FA{q-F26-5-6}
\[\sum\limits_{\lambda} \omega_{\alpha\lambda}\tau_{\lambda\beta} = \omega_{\alpha,\varrho+\beta},\tag{6.}\]
then \(\tau_{\alpha\beta} = \tau_{\beta\alpha}\) and the imaginary part of \(\sum\limits_{\alpha,\beta} \tau_{\alpha\beta}n_\alpha n_\beta\) is a positive form. If in equations \Go{en-q-F26-5-5}{(5.)} we substitute for the quantities \(\omega_{\alpha,\varrho+\beta}\) their values from \Go{en-q-F26-5-6}{(6.)}, we find
\[\sum\limits_{\lambda} \omega_{\alpha\lambda}(a_{\lambda\beta}+\sum\limits_{\varkappa} \tau_{\lambda\varkappa}a_{\varrho+\varkappa,\beta}) = m_\alpha\omega_{\alpha\beta}, \quad \sum\limits_{\lambda} \omega_{\alpha\lambda}(a_{\lambda,\varrho+\beta}+\sum\limits_{\varkappa} \tau_{\lambda\varkappa}a_{\varrho+\varkappa,\varrho+\beta}) = m_\alpha\sum \omega_{\alpha\lambda}\tau_{\lambda\beta},\]
or, if we set
\[a_{\alpha\beta}+\sum\limits_{\lambda} \tau_{\alpha\lambda}a_{\varrho+\lambda,\beta} = \mu_{\alpha\beta}, \quad a_{\alpha,\varrho+\beta}+\sum\limits_{\lambda} \tau_{\alpha\lambda}a_{\varrho+\lambda,\varrho+\beta} = \mu'_{\alpha\beta},\]
\[\FA{q-F26-5-7}\mathopen{}\sum\limits_{\lambda} \omega_{\alpha\lambda}\mu_{\lambda\beta} = m_\alpha\omega_{\alpha\beta}, \tag{7.}\]
\[\sum\limits_{\lambda} \omega_{\alpha\lambda}\mu'_{\lambda\beta} = \sum\limits_{\lambda} m_\alpha\omega_{\alpha\lambda}\tau_{\lambda\beta} = \sum\limits_{\varkappa,\lambda} \omega_{\alpha\varkappa}\mu_{\varkappa\lambda}\tau_{\lambda\beta},\]
or
\[\sum\limits_{\lambda} \omega_{\alpha\lambda}(\mu'_{\lambda\beta}-\sum\limits_{\varkappa} \mu_{\lambda\varkappa}\tau_{\varkappa\beta}) = 0,\]
so, since the determinant \(|\omega_{\alpha\beta}|\) is nonzero,
\[\mu'_{\alpha\beta} = \sum\limits_{\lambda} \mu_{\alpha\lambda}\tau_{\lambda\beta}.\]
This proves the existence \NFolio{F26}{281}of a system of parameters \(\tau_{\alpha\beta} = \tau_{\beta\alpha}\) satisfying equations \Go{en-q-F26-4-1}{(1.)} of \Go{en-F26-s4}{§ 4} and the convergence condition of the theta series. From equations \Go{en-q-F26-5-7}{(7.)} we have
\[\sum\limits_{\lambda} \omega_{\alpha\lambda}(\mu_{\lambda\beta}-r\varepsilon_{\lambda\beta}) = (m_\alpha-r)\omega_{\alpha\beta},\]
and hence
\[|\omega_{\alpha\beta}||\mu_{\alpha\beta}-r\varepsilon_{\alpha\beta}| = |\omega_{\alpha\beta}|\Pi(m_\alpha-r).\]
Thus \(m_1, \ldots m_\varrho\) are the roots of the equation \(|\Mu-r\Epsilon| = 0\), and \(m^{(0)}_1, \ldots m^{(0)}_\varrho\) are those of the equation \(|\Mu_0-r\Epsilon| = 0\). Comparing the rule just derived for finding the parameters \(\tau_{\alpha\beta}\) with the analysis in the preceding section shows that the procedure given finds \emph{all} systems \(\Tau\) for which \(A\) is a principal transformation. Thus if \(A\) is a transformation satisfying the conditions stated at the outset, we have the theorem:

V. \emph{If to each root \(m\) of the characteristic equation of \(A\) there corresponds a definite (positive or negative) form \(Z\), there is one and only one system \(\Tau\) for which \(A\) is a principal transformation; otherwise there are countless systems \(\Tau\). In the first case the parameters \(\tau_{\alpha\beta}\) are algebraic numbers; in the other they can be represented as rational functions of independent variables with algebraic numerical coefficients.}

The variation of these variables must, however, be restricted by certain inequalities so that \(\Psi\) is a positive form. In the first case the equation \(\varphi(r) = 0\) has no real root, since to every such root there corresponds an indefinite form \(Z\). This case always occurs when the roots of the equation \(\varphi(r) = 0\) are all distinct.

Equations \Go{en-q-F26-5-3}{(3.)} and \Go{en-q-F26-5-4}{(4.)} show that the quantities \(\omega_{\alpha\beta}\) \((\alpha = 1,\penalty300  \ldots \varrho; \beta = 1,\penalty300  \ldots 2\varrho)\) can be taken as periods of a theta function \(\Theta(u_1, \ldots u_\varrho)\) with parameters \(\tau_{\alpha\beta}\). If we set
\[\omega_{\alpha\beta} = m_\alpha\bar{\omega}_{\alpha\beta},\]
then by \Go{en-q-F26-5-5}{(5.)},\FA{q-F26-5-8}
\[\sum\limits_{\lambda} \bar{\omega}_{\alpha\lambda}a_{\lambda\beta} = \omega_{\alpha\beta}. \tag{8.}\]
Thus if
\[\Theta(m_1u_1, \ldots m_\varrho u_\varrho) = \bar{\Theta}(u_1, \ldots u_\varrho),\]
the latter function has periods \(\bar{\omega}_{\alpha\beta}\) and, by formulas \Go{en-q-F26-5-8}{(8.)}, is therefore a transform of the \(n\)\textsuperscript{th} order of the function \(\Theta\). This is why the transformation \(A\) is called a principal transformation and \(m_1, \ldots m_\varrho\) the multipliers.

\NFolio{F26}{282}VI. \emph{In a principal transformation the multipliers and their complex conjugates are the \(2\varrho\) roots of an equation of the \((2\varrho)\)\textsuperscript{th} degree whose coefficients are integers, the coefficient of the \((2\varrho)\)\textsuperscript{th} power being 1 and the constant term \(n^\varrho\).} \emph{All the multipliers have the same absolute value} \(\sqrt{n}\).

In the case \(n = 1\) this has a remarkable consequence. Mr. \emph{Kronecker} (this Journal, vol. 53, p. 173) showed that if the roots of an equation with integer coefficients whose leading coefficient is 1 all have absolute value 1, they must all be roots of unity. It follows that:

VII. \emph{In a principal transformation that is a transformation of the first order, the multipliers are all roots of unity.}

If for a system of parameters \(\Tau\) both transformations \(A\) and \(B\) are principal, then by formula \Go{en-q-F26-3-11}{(11.)} of \Go{en-F26-s3}{§ 3},
\[A = P^{-1}MP, \quad B = P^{-1}NP,\]
and hence
\[AB = P^{-1}MPP^{-1}NP = P^{-1}(MN)P.\]
Since \(MN\) is decomposable in the same way as \(M\) and \(N\) (cf. L. \Go{en-F12-s5}{§ 5}, III), \(AB\) is likewise a principal transformation. Consequently all transformations that are principal for a given \(\Tau\) form a \emph{group}. In particular, if \(h\) is an integer, \(A^h\) and \(hA\) are such transformations. Since, further,
\[nA^{-1} = P^{-1}(nM^{-1})P,\]
the transformation supplementary to \(A\),
\[nA^{-1} = J^{-1}A'J,\]
is also a principal transformation (cf. \Go{en-q-F26-3-8}{(8.)}, \Go{en-F26-s3}{§ 3}).

VIII. \emph{The multipliers that correspond to the supplementary transformation are the complex conjugates of those that correspond to the original transformation.}

If \(C\) is a transformation of the \(k\)\textsuperscript{th} order taking \(\Tau\) to \(\bar{\Tau}\), then by \Go{en-q-F26-3-7}{(7.)} of \Go{en-F26-s3}{§ 3},
\[PC = N\bar{P}, \quad C^{-1}P^{-1} = \bar{P}^{-1}N^{-1},\]
where the second and third quadrants of the system \(N\) vanish. Now if
\[A = P^{-1}MP,\]
\NFolio{F26}{283}then
\[C^{-1}AC = C^{-1}P^{-1}MPC = \bar{P}^{-1}N^{-1}MN\bar{P},\]
so if we set
\[kC^{-1}AC = \bar{A}, \quad kN^{-1}MN = \bar{M},\]
we have
\[\bar{A} = \bar{P}^{-1}\bar{M}\bar{P}.\]
Thus \(\bar{A}\) is a principal transformation for the system of parameters \(\bar{\Tau}\). (Cf. \emph{Kronecker}, loc. cit. p. 281.) Since \(C'JC = kJ\), we have at the same time
\[C^{-1}(kA)C = \bar{A} \quad \text{and} \quad C'(JA)C = (J\bar{A}),\]
so not only are the systems \(kA\) and \(\bar{A}\) \emph{similar}, but the systems \(JA\) and \(J\bar{A}\) are also \emph{congruent}. If we regard two systems of parameters as \emph{equivalent} when they can be transformed into one another by a transformation of the \emph{first} order, then we must regard two transformations \(A\) and \(\bar{A}\) as \emph{equivalent} if the relation
\[C^{-1}AC = \bar{A}, \quad C'(JA)C = J\bar{A}\]
holds between them, where \(C\) is a transformation of the first order. Since the multipliers are the roots of the equation \(|\Mu-r\Epsilon| = 0\), it follows from the relation
\[N^{-1}MN = \bar{M}, \quad \Nu^{-1}\Mu\Nu = \bar{\Mu}\]
that the same multipliers correspond to two equivalent transformations. Thus the two systems \(A\) and \(\bar{A}\) not only have the same characteristic function \(\varphi(r)\), but in both systems every multiple root \(m\) of the equation \(\varphi(r) = 0\) also has the same corresponding index of inertia \(\xi\). (Cf. \Go{en-F26-s8}{§ 8}.)

\Head{\SecMark{F26-s6}{§ 6}§ 6.}
Since Theorem I is the foundation of the whole development that follows, I will give a second proof of it here. If \(R = P+Qi\), the equation
\[R'_0R = E, \quad (P'-iQ')(P+iQ) = E\]
splits into the two equations
\[P'P+Q'Q = E, \quad P'Q-Q'P = 0.\]
Thus if
\[W = \begin{pmatrix} P & -Q \\ Q & P \end{pmatrix}, \quad W' = \begin{pmatrix} P' & Q' \\ -Q' & P' \end{pmatrix},\]
\NFolio{F26}{284}then
\[W'W = \begin{pmatrix} P'P+Q'Q & -P'Q+Q'P \\ -Q'P+P'Q & Q'Q+P'P \end{pmatrix} = \begin{pmatrix} E & 0 \\ 0 & E \end{pmatrix},\]
so \(W\) is a real orthogonal system. If, further,
\[U = \begin{pmatrix} E & iE \\ iE & E \end{pmatrix},\]
then by the formula
\[\begin{pmatrix} E & iE \\ iE & E \end{pmatrix}\begin{pmatrix} E & -iE \\ -iE & E \end{pmatrix} = \begin{pmatrix} 2E & 0 \\ 0 & 2E\end{pmatrix}\]
the determinant of \(U\) is nonzero, and we have
\[\begin{pmatrix} E & iE \\ iE & E \end{pmatrix}\begin{pmatrix} P & -Q \\ Q & P \end{pmatrix} = \begin{pmatrix} P+iQ & (P+iQ)i \\ (P-iQ)i & P-iQ \end{pmatrix} = \begin{pmatrix} P+iQ & 0 \\ 0 & P-iQ \end{pmatrix}\begin{pmatrix} E & iE \\ iE & E\end{pmatrix},\]
or
\[UWU^{-1} = \begin{pmatrix} R & 0 \\ 0 & R_0 \end{pmatrix} = V.\]
Since the systems \(V\) and \(W\) are similar, their characteristic functions agree in their elementary divisors, and since \(V\) is decomposable, the elementary divisors of its characteristic determinant are those of the characteristic determinants of \(R\) and \(R_0\) taken together. Thus \(|R-rE|\) has the same properties as the characteristic function of a real orthogonal substitution.

From this we found in \Go{en-F26-s3}{§ 3} that the roots of the equation of the \((2\varrho)\)\textsuperscript{th} degree \(\varphi(r) = |A-rE| = 0\) must all have absolute value \(\sqrt{n}\). For this to be the case, it is necessary and sufficient that the roots of the equation of the \(\varrho\)\textsuperscript{th} degree \(\chi(s) = 0\), into which \(\varphi(r)\) is transformed by the substitution \(r+\frac{n}{r} = s\), all be real and lie between \(+2\sqrt{n}\) and \(-2\sqrt{n}\), inclusive. By L. \Go{en-F12-s3}{§ 3}, \(s\) satisfies the equation \(|A+nA^{-1}-sE| = 0\), and since \((A+nA^{-1}-sE)J = AJ-J'A'-sJ\) and the determinant of this alternating form is a square, \(\chi(s)\) is its \emph{Pfaff}ian function:
\[\chi(s) = |AJ+JA'-sJ|^{\frac{1}{2}}.\]

\Head{\SecMark{F26-s7}{§ 7}§ 7.}
The relations given in \Go{en-F26-s3}{§ 3} between the parameters \(\Tau\) and \(\bar{\Tau}\) can be recast in various ways. I will bring together the most important ones here. \NFolio{F26}{285}If we set
\[F = \begin{pmatrix} \Psi & 0 \\ 0 & \Psi \end{pmatrix},\]
it follows from formula \Go{en-q-F26-3-9}{(9.)} of \Go{en-F26-s3}{§ 3} and its complex conjugate that\FA{q-F26-7-1}
\[M\bar{F}M'_0 = nF, \tag{1.}\]
and hence
\[M'_0F^{-1}M = n\bar{F}^{-1}, \quad \bar{P}'_0M'_0F^{-1}M\bar{P} = n\bar{P}'_0\bar{F}^{-1}\bar{P}.\]
Now by \Go{en-q-F26-3-7}{(7.)} of \Go{en-F26-s3}{§ 3},
\[PA = M\bar{P}, \quad A'P'_0 = \bar{P}'_0M'_0,\]
so that
\[A'P'_0F^{-1}PA = n\bar{P}'_0\bar{F}^{-1}\bar{P},\]
or, if we set\FA{q-F26-7-2}
\[P'_0F^{-1}P = 2H\tag{2.}\]
(cf. L. \Go{en-F12-s8}{§ 8}, III.),\FA{q-F26-7-3}
\[A'HA = n\bar{H}. \tag{3.}\]
Since \(F\) is a positive form, so by \Go{en-F26-s1}{§ 1} is \(F^{-1}\), and hence so is the form \(H\), which by \Go{en-q-F26-7-2}{(2.)} is equivalent to it. If \(\bar{\Tau} = \Tau\), the substitution \(\frac{1}{\sqrt{n}}A\) therefore transforms the positive form \(H\) into itself, and this gives Theorem IV once again. Composing the three systems on the left side of equation \Go{en-q-F26-7-2}{(2.)} gives\FA{q-F26-7-4}
\[H = \begin{pmatrix} \Psi^{-1} & \Psi^{-1}\Phi \\ \Phi\Psi^{-1} & \Phi\Psi^{-1}\Phi+\Psi \end{pmatrix}. \tag{4.}\]
Thus \(H\) is real and is therefore the system of coefficients of a positive quadratic form. Since, conversely, the equations \Go{en-q-F26-3-1}{(1.)} of \Go{en-F26-s3}{§ 3} can be derived from formula \Go{en-q-F26-7-3}{(3.)} (cf. the remark on formula \Go{en-q-F26-7-15}{(15.)}), that formula does no more than recast the transformation relations. As I mentioned in the introduction, we owe the introduction of the function \(H\), which is extraordinarily important for the theory of transformations, to Mr. \emph{Hermite}.

We can also arrive at the same equations by the following route. By \Go{en-q-F26-3-6}{(6.)} of \Go{en-F26-s3}{§ 3},
\[
,\]
and on passing to the conjugate and complex conjugate systems we find that
\[%
.\]
\NFolio{F26}{286}If we set\FA{q-F26-7-5}
\[G = %
,\]
and since by \Go{en-q-F26-3-9}{(9.)} of \Go{en-F26-s3}{§ 3}
\[\Mu'_0\Psi^{-1}\Mu = n\bar{\Psi}^{-1},\]
it follows that
\[A'GA = n\bar{G}. \tag{6.}\]
Composing the three systems on the right side of equation \Go{en-q-F26-7-5}{(5.)} gives
\[G = %
, \tag{7.}\]
so that by \Go{en-q-F26-7-4}{(4.)}\FA{q-F26-7-8}
\[G = H+iJ. \tag{8.}\]
By formula \Go{en-q-F26-7-5}{(5.)}, \(G\) is formed from the positive form \(F^{-1}\) by complex conjugate substitutions with vanishing determinants. Thus \(G_0 = G'\), so \(H = H'\), as expression \Go{en-q-F26-7-4}{(4.)} also shows, and hence\FA{q-F26-7-9}
\[G' = G_0 = H-iJ. \tag{9.}\]
Now by \Go{en-q-F26-7-5}{(5.)},
\[G' = %
,\]
so \(G'JG\) is composed of seven systems, of which the middle three give
\[%
.\]
Consequently\FA{q-F26-7-10}
\[G'JG = 0,\tag{10.}\]
and hence by \Go{en-q-F26-7-8}{(8.)} and \Go{en-q-F26-7-9}{(9.)},\FA{q-F26-7-11}
\[HJH = J. \tag{11.}\]
By \Go{en-q-F26-7-5}{(5.)}, the bilinear form \(G\), and consequently also \(2H = G+G'\), can never be negative for complex conjugate values of corresponding variables. Moreover, by \Go{en-q-F26-7-11}{(11.)} the determinant of the form \(H\) does not vanish, so it is a positive form.

Formula \Go{en-q-F26-7-10}{(10.)} and its consequences can also be reached as follows. In the determinant \(|G|\), all minors of the \((\varrho+1)\)\textsuperscript{st} order vanish by \Go{en-q-F26-7-5}{(5.)}. The \NFolio{F26}{287}function \(|H+rJ|\) of the variable \(r\), in which the coefficient of \(r^{2\varrho}\) is 1, therefore vanishes at \(r = \pm i\) to at least the \(\varrho\)\textsuperscript{th} order, and since it is only of the \((2\varrho)\)\textsuperscript{th} degree, it cannot vanish to any higher order there. Consequently\FA{q-F26-7-12}
\[|H+rJ| = (r^2+1)^\varrho, \tag{12.}\]
so \(|H| = 1\) and is nonzero; and since all minors of the \((\varrho+1)\)\textsuperscript{st} order of \(G\) vanish, determinant \Go{en-q-F26-7-12}{(12.)} decomposes into elementary divisors that are all linear. Since \((H+rJ)J = HJ-rE\), the characteristic determinant \(|HJ-rE|\) of \(HJ\) has the same properties, and hence (L. \Go{en-F12-s3}{§ 3})
\[(HJ)^2 = -E \quad \text{or} \quad HJH = J \quad \text{and} \quad (H-iJ)J(H+iJ) = 0.\]

Finally, the system of formulas just developed can also be derived by the following method. For a change I will use, in place of the system \(P\) formed from the periods and their complex conjugates, the system
\[Q = \begin{pmatrix} \Epsilon & \Phi \\ 0 & \Psi\end{pmatrix}, \tag{13.}\]
formed from the real and imaginary parts of the periods (cf. \emph{Laguerre}, loc. cit. VII.). If \(\Mu = \Kappa+\Lambda i\), relations \Go{en-q-F26-3-6}{(6.)} of \Go{en-F26-s3}{§ 3} split into
\[\begin{array}{ll} \Alpha+\Phi\Gamma = \Kappa, & \Beta+\Phi\Delta = \Kappa\bar{\Phi}-\Lambda\bar{\Psi}, \\ \Psi\Gamma = \Lambda, & \Psi\Delta = \Lambda\bar{\Phi}+\Kappa\bar{\Psi}. \end{array}\]
Hence
\[\begin{pmatrix} \Epsilon & \Phi \\ 0 & \Psi \end{pmatrix}\begin{pmatrix} \Alpha & \Beta \\ \Gamma & \Delta \end{pmatrix} = \begin{pmatrix} \Kappa & \Kappa\bar{\Phi}-\Lambda\bar{\Psi} \\ \Lambda & \Lambda\bar{\Phi}+\Kappa\bar{\Psi} \end{pmatrix} = \begin{pmatrix} \Kappa & -\Lambda \\ \Lambda & \Kappa \end{pmatrix}\begin{pmatrix} \Epsilon & \bar{\Phi} \\ 0 & \bar{\Psi} \end{pmatrix},\]
or, if we set
\[K = \begin{pmatrix} \Kappa & -\Lambda \\ \Lambda & \Kappa\end{pmatrix},\]
\[\FA{q-F26-7-14}\mathopen{}QA = K\bar{Q}. \tag{14.}\]
If
\[V = \begin{pmatrix} \Chi & \Upsilon \\ \Xi & \Eta\end{pmatrix}\]
is any system of elements, then
\[J^{-1}VJ = \begin{pmatrix} \Eta & -\Xi \\ -\Upsilon & \Chi \end{pmatrix}.\]
It is thus formed from \(V\) by interchanging the first quadrant with the fourth and the second with the third, and reversing \NFolio{F26}{288}the signs of the latter two. Hence\FA{q-F26-7-15}
\[J^{-1}KJ = K, \quad JK = KJ, \tag{15.}\]
and, when \(\Kappa\) and \(\Lambda\) are arbitrary, \(K\) is also the most general real system that commutes with \(J\). The two equations \Go{en-q-F26-7-14}{(14.)} and \Go{en-q-F26-7-15}{(15.)} thus completely replace the transformation conditions \Go{en-q-F26-3-6}{(6.)} of \Go{en-F26-s3}{§ 3}. We will now use them and the relation \(AJA' = nJ\) to eliminate first \(Q\) and then \(K\). By \Go{en-q-F26-7-14}{(14.)},
\[\begin{gathered} A = Q^{-1}K\bar{Q}, \quad A' = \bar{Q}'K'Q'^{(-1)}, \\ nJ = AJA' = Q^{-1}K\bar{Q}J\bar{Q}'K'Q'^{(-1)}, \\ nQJQ' = K\bar{Q}J\bar{Q}'K', \end{gathered}\]
so if we multiply by \(J^{-1}\) and set \(J^{-1}K = KJ^{-1}\), we get
\[nJ^{-1}QJQ' = K(J^{-1}\bar{Q}J\bar{Q}')K'.\]
Now
\[(J^{-1}QJ)Q' = \begin{pmatrix} \Psi & 0 \\ -\Phi & \Epsilon \end{pmatrix}\begin{pmatrix} \Epsilon & 0 \\ \Phi & \Psi \end{pmatrix} = \begin{pmatrix} \Psi & 0 \\ 0 & \Psi \end{pmatrix},\]
so\FA{q-F26-7-16}
\[J^{-1}QJQ' = F,\tag{16.}\]
and therefore
\[K\bar{F}K' = nF. \tag{17.}\]
From this relation, which is essentially identical with \Go{en-q-F26-7-1}{(1.)}, formula \Go{en-q-F26-3-9}{(9.)} of \Go{en-F26-s3}{§ 3} follows easily. From the same relation we now get, as above,
\[K'F^{-1}K = n\bar{F}^{-1}, \quad (\bar{Q}'K')F^{-1}(K\bar{Q}) = n\bar{Q}'\bar{F}^{-1}\bar{Q},\]
and so by \Go{en-q-F26-7-14}{(14.)},
\[(A'Q')F^{-1}(QA) = n\bar{Q}'\bar{F}^{-1}\bar{Q}.\]
If we set\FA{q-F26-7-18}
\[H = Q'F^{-1}Q,\tag{18.}\]
then\FA{q-F26-7-19}
\[A'HA = n\bar{H}. \tag{19.}\]
Conversely, by following this chain of equations backward, we get formulas \Go{en-q-F26-7-14}{(14.)} from \Go{en-q-F26-7-19}{(19.)}. From \Go{en-q-F26-7-16}{(16.)} and \Go{en-q-F26-7-18}{(18.)} it follows that
\[H = J^{-1}Q^{-1}JQ,\tag{20.}\]
and hence
\[HJH = J^{-1}Q^{-1}JQJJ^{-1}Q^{-1}JQ = J.\]

Given the system of parameters \(\Tau\), we can find all transformations \(A\) that are principal transformations for it by computing \NFolio{F26}{289}the system \(G\) from \(\Tau\) and then seeking all integral cogredient substitutions that transform \(G\) into itself multiplied by a positive integer. For separating the real and imaginary parts of \(A'GA = nG\) gives the equations
\[A'HA = nH, \quad A'JA = nJ,\]
the first of which replaces the transformations \Go{en-q-F26-3-6}{(6.)} of \Go{en-F26-s3}{§ 3}, while the other characterizes the system \(A\).

\Head{\SecMark{F26-s8}{§ 8}§ 8.}
To decompose the characteristic function \(\varphi(r) = |rE-A|\) into the two factors \(|r\Epsilon-\Mu| \ldotp |r\Epsilon-\Mu_0|\), I assigned in \Go{en-F26-s4}{§ 4} to each root \(m\) of multiplicity \(\zeta\) of the equation \(\varphi(r) = 0\) a bilinear form \(Z = Z'_0\) of rank \(\zeta\) and index of inertia \(\xi\). I now want to examine this form \(Z\) more closely. Since the elementary divisors of \(rE-A\) are all of the first degree, expansion in ascending powers of \(r-m\) gives\FA{q-F26-8-1}
\[(rE-A)^{-1} = \frac{U}{r-m}+\cdots. \tag{1.}\]
I showed in L. \Go{en-F12-s13}{§ 13} that the residue \(U\) is a form of rank \(\zeta\) and satisfies the equation\FA{q-F26-8-2}
\[U^2 = U.\tag{2.}\]
This formula follows directly from the identity
\[(rE-A)^{-1}-(sE-A)^{-1} = (s-r)(rE-A)^{-1}(sE-A)^{-1}.\]
Multiplying equation \Go{en-q-F26-8-1}{(1.)} by \(rE-A = (r-m)E+mE-A\) and comparing coefficients gives\FA{q-F26-8-3}
\[AU = UA = mU. \tag{3.}\]
I now let \(r\) vary only along the part of the circumference of the circle of radius \(\sqrt{n}\) about the origin that lies within the circle of convergence of series \Go{en-q-F26-8-1}{(1.)}. Changing the sign of \(i\) in that expansion then gives
\[\left(\frac{n}{r}E-A\right)^{-1} = \frac{U_0}{\frac{n}{r}-\frac{n}{m}}+\cdots, \quad (rE-nA^{-1})^{-1} = \frac{U_0Am}{n(r-m)}+\cdots,\]
and since by \Go{en-q-F26-8-3}{(3.)} \(U_0A = m_0U_0\),
\[\begin{gathered} (rE-nA^{-1})^{-1} = \frac{U_0}{r-m}+\cdots, \\ J^{-1}(rE-nA^{-1})^{-1}J = (rE-nJ^{-1}A^{-1}J)^{-1} = (rE-A')^{-1} = \frac{J^{-1}U_0J}{r-m}+\cdots. \end{gathered}\]
\NFolio{F26}{290}Thus
\[(rE-A)^{-1} = \frac{J^{-1}U'_0J}{r-m}+\cdots,\]
and comparison with \Go{en-q-F26-8-1}{(1.)} gives\FA{q-F26-8-4}
\[J^{-1}U'_0J = U, \quad JU = U'_0J, \quad UJ = JU'_0. \tag{4.}\]
By \Go{en-q-F26-8-3}{(3.)}, the elements of each row of the system \(U\), when substituted for \(\omega_1, \ldots \omega_{2\varrho}\), satisfy equations \Go{en-q-F26-4-2}{(2.)} of \Go{en-F26-s4}{§ 4}. Since the rank of \(U\) is \(\zeta\), we get a complete system of independent solutions of those equations from \(\zeta\) suitably chosen rows of \(U\). It follows that the form denoted in \Go{en-F26-s4}{§ 4} by \(-2i\sum c_{\alpha\beta}x_\alpha y_\beta\) is equivalent to the form \(UJU'_0\). By \Go{en-q-F26-8-4}{(4.)} the latter is equal to \(UUJ\), and by \Go{en-q-F26-8-2}{(2.)} it is equal to \(UJ\). Since the determinant of \(J\) does not vanish, the rank of \(UJ\) is the same as that of \(U\), namely \(\zeta\). This gives a new proof of the case of Theorem II used in \Go{en-F26-s5}{§ 5}. We may therefore set\FA{q-F26-8-5}
\[Z = iUJ = iJU'_0,\tag{5.}\]
and \(\xi\) is the index of inertia of this form of rank \(\zeta\). It follows from a theorem on determinants that I derived in this Journal, vol. 82, p. 241, II, that at least one principal minor of the \(\zeta\)\textsuperscript{th} order of \(Z\) does not vanish. For \(Z\) we may now also take the form in \(\zeta\) pairs of variables whose coefficients are the elements of this principal minor, and which is formed from the above form \(Z\) in \(2\varrho\) pairs of variables by setting certain \(2\varrho-\zeta\) of those pairs equal to zero.

By L. p. 12, the form \Go{en-q-F26-8-5}{(5.)} is, apart from a positive factor,
\[Z = iD_r^{\zeta-1}\begin{vmatrix} 0 & x_1 & \ldots & x_\varrho & x_{\varrho+1} & \ldots & x_{2\varrho} \\ y_{\varrho+1} & a_{11}-r & \ldots & a_{1\varrho} & a_{1,\varrho+1} & \ldots & a_{1,2\varrho} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ y_{2\varrho} & a_{\varrho1} & \ldots & a_{\varrho\varrho}-r & a_{\varrho,\varrho+1} & \ldots & a_{\varrho,2\varrho} \\ -y_1 & a_{\varrho+1,1} & \ldots & a_{\varrho+1,\varrho} & a_{\varrho+1,\varrho+1}-r & \ldots & a_{\varrho+1,2\varrho} \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ -y_\varrho & a_{2\varrho,1} & \ldots & a_{2\varrho,\varrho} & a_{2\varrho,\varrho+1} & \ldots & a_{2\varrho,2\varrho}-r \end{vmatrix} : D^\zeta\varphi(r)\]
at \(r = m\). If \(\psi(r)\) is the product of the distinct linear factors of \(\varphi(r)\), then \(\psi(A) = 0\) is the equation of lowest degree that \(A\) satisfies (L. \Go{en-F12-s3}{§ 3}). If
\[\frac{\psi(r)-\psi(s)}{r-s} = \psi(r, s) = \psi(s, r),\]
then
\[(rE-A)^{-1} = \frac{\psi(A, r)}{\psi(r)},\]
\NFolio{F26}{291}and hence
\[U = \frac{\psi(A, m)}{\psi'(m)}.\]
Since \(\psi'(m)\psi'(m_0)\) is positive, we may therefore also set\FA{q-F26-8-6}
\[Z = i\psi'(m_0)\psi(A, m)J = i\psi'(m)J\psi(A', m_0).\tag{6.}\]

There is one more point to make about the number \(\xi\). Let \(A\) and \(B\) be two \emph{arbitrary} real systems satisfying the equations \(A'JA = J\) and \(B'JB = J\) whose characteristic determinants decompose into elementary divisors that are all linear. For them to be \emph{similar} (L. \Go{en-F12-s7}{§ 7}), it is then necessary and sufficient that they have the same characteristic function \(\varphi(r)\). If this condition is met, then among the countless transformations of \(A\) into \(B\), that is, the systems satisfying the equation \(Q^{-1}AQ = B\), there are always some that also satisfy the condition\FA{q-F26-8-7}
\[Q'JQ = J.\tag{7.}\]
We can also always transform \(A\) into \(B\) by real transformations \(Q\), but not always by ones that are both real and satisfy the additional condition \Go{en-q-F26-8-7}{(7.)}. For that to be possible, each root \(m\) of the equation \(\varphi(r) = 0\) must have the same index of inertia \(\xi\) in \(A\) and \(B\). In this sense the numbers \(\xi\) are invariants of the system \(A\).

\Head{\SecMark{F26-s9}{§ 9}§ 9.}
To conclude, I will illustrate the general theory just developed with a few particular examples. I will first examine the case in which the multipliers are all equal. Apart from ordinary multiplication by a rational integer, this case occurs only when the equation \(\varphi(r) = 0\) has two complex roots of multiplicity \(\varrho\), and a positive form \(Z\) corresponds to one of them \((m)\) and hence a negative form to the other \((m_0)\). If \(2m = p+qi\), the function introduced in \Go{en-F26-s8}{§ 8} is\FA{q-F26-9-1}
\[\psi(r) = r^2-pr+n,\tag{1.}\]
and hence by formula \Go{en-q-F26-8-6}{(6.)} of \Go{en-F26-s8}{§ 8},
\[Z = q(A-m_0E)J = q\begin{pmatrix} -\Beta & \Alpha-m_0\Epsilon \\ -\Delta+m_0\Epsilon & \Gamma \end{pmatrix}.\]
From the equation \(Z = Z'_0\) it follows that\FA{q-F26-9-2}
\[\Beta = \Beta', \quad \Gamma = \Gamma', \quad \Alpha+\Delta' = p\Epsilon. \tag{2.}\]
\NFolio{F26}{292}The same relations follow from the equation
\[A^2-pA+nE = 0,\]
which \(A\) satisfies (L. \Go{en-F12-s3}{§ 3}). Composing it with \(JA'\) gives, by \Go{en-q-F26-3-4}{(4.)} of \Go{en-F26-s3}{§ 3},
\[AJ+JA' = pJ,\]
and from this we get formulas \Go{en-q-F26-9-2}{(2.)}. The characteristic function of \(\Mu\) decomposes into \(\varrho\) linear elementary divisors \(r-m\). Hence (L. \Go{en-F12-s3}{§ 3}, p. 12) \(\Mu = m\Epsilon\), and so by \Go{en-q-F26-3-6}{(6.)} of \Go{en-F26-s3}{§ 3},
\[\Alpha+\Tau\Gamma = m\Epsilon, \quad \Beta+\Tau\Delta = m\Tau,\]
or
\[\Tau\Gamma = m\Epsilon-\Alpha, \quad \Beta = \Tau(m\Epsilon-\Delta).\]
From these equations and their complex conjugates we get
\[(\Tau-\Tau_0)\Gamma = (m-m_0)\Epsilon, \quad (\Tau^{-1}-\Tau_0^{-1})\Beta = \Tau^{-1}(\Tau_0-\Tau)\Tau_0^{-1}\Beta = (m-m_0)\Epsilon.\]
Consequently the determinants of \(\Beta\) and \(\Gamma\), and therefore also those of \(m\Epsilon-\Alpha\) and \(m\Epsilon-\Delta\), are nonzero, and\FA{q-F26-9-3}
\[\Tau = (m\Epsilon-\Alpha)\Gamma^{-1} = \Beta(m\Epsilon-\Delta)^{-1} = \Gamma^{-1}(\Delta-m_0\Epsilon) = (\Alpha-m_0\Epsilon)^{-1}\Beta. \tag{3.}\]
Thus, in agreement with Theorem V, the system \(\Tau\) is completely determined even though the equation \(\varphi(r) = 0\) has two roots of multiplicity \(\varrho\). In addition to equations \Go{en-q-F26-9-2}{(2.)}, the necessary and sufficient condition for the case just treated is that \(\Beta\) be a definite form. The root \(m\) must then be chosen so that \(q\Beta\) is a negative form.

\emph{Second}, I consider the case \(\varrho = 2\) and
\[A = \left\{\begin{array}{cccc} p & 0 & a & b \\ 0 & p & b & c \\ -\frac{c}{k} & \frac{b}{k} & 0 & 0 \\ \frac{b}{k} & -\frac{a}{k} & 0 & 0 \end{array}\right\},\]
where \(k\) is a common divisor of \(a\), \(b\), \(c\), and where also \(p^2 < 4n\) and, by \Go{en-q-F26-3-2}{(2.)} of \Go{en-F26-s3}{§ 3},\FA{q-F26-9-4}
\[ac-b^2 = kn.\tag{4.}\]
If \(k\) is positive, \(\Beta\) is a definite form, and so, as just shown, for the root of the equation \(\varphi(r) = 0\) for which \NFolio{F26}{293}the ordinate of \(am\) is negative, \(\xi = 2\), while for the other \(\xi = 0\). But if \(k\) is negative, \(\Beta\) is an indefinite form, and hence for both roots \(\xi = 1\). Since in this example
\[\Gamma = -n\Beta^{-1}, \quad \Alpha = p\Epsilon, \quad \Delta = 0,\]
formulas \Go{en-q-F26-3-6}{(6.)} of \Go{en-F26-s3}{§ 3} reduce to\FA{q-F26-9-5}
\[n\Tau\Beta^{-1}\Tau-p\Tau+\Beta = 0,\tag{5.}\]
or, on multiplying by \(\Tau^{-1}\Beta\Tau^{-1}\), to
\[n\Epsilon-p(\Beta\Tau^{-1})+(\Beta\Tau^{-1})^2 = 0,\]
so that by \Go{en-q-F26-9-1}{(1.)},\FA{q-F26-9-6}
\[\psi(\Beta\Tau^{-1}) = 0. \tag{6.}\]
If this is not the equation of lowest degree that \(\Beta\Tau^{-1}\) satisfies, then that equation is (L. \Go{en-F12-s3}{§ 3}) \(\chi(\Beta\Tau^{-1}) = 0\), where \(\chi(r)\) is a divisor of \(\psi(r)\), say \(\chi(r) = r-m\). Thus, in agreement with formulas \Go{en-q-F26-9-3}{(3.)},
\[m\Tau = \Beta, \tag{7.}\]
so \(\Beta\) is a definite form and \(k\) is positive. If, on the other hand, \Go{en-q-F26-9-6}{(6.)} is the equation of lowest degree for \(\Beta\Tau^{-1}\), then \(|\Beta\Tau^{-1}-r\Epsilon| = \psi(r)\), so by \Go{en-q-F26-9-4}{(4.)},
\[|r\Tau-\Beta| = k\psi(r),\tag{8.}\]
or\FA{q-F26-9-9}
\[\tau_{11}c-2\tau_{12}b+\tau_{22}a = kp, \quad \tau_{11}\tau_{22}-\tau_{12}^2 = k. \tag{9.}\]
Following this chain of equations backward shows that equation \Go{en-q-F26-9-5}{(5.)} also follows from formulas \Go{en-q-F26-9-9}{(9.)}. If we set
\[\frac{m\tau_{12}-b}{m\tau_{11}-a} = -\lambda,\]
then solving equations \Go{en-q-F26-9-9}{(9.)} gives, with
\[f(\lambda) = a\lambda^2+2b\lambda+c,\tag{10.}\]
\[\tau_{11} = \frac{a}{m}+\frac{k(m-m_0)}{f(\lambda)}, \quad \tau_{12} = \frac{b}{m}-\frac{k(m-m_0)}{f(\lambda)}\lambda, \quad \tau_{22} = \frac{c}{m}+\frac{k(m-m_0)}{f(\lambda)}\lambda^2, \tag{11.}\]
or, if \(\varkappa\) is a real variable,
\[\tau_{11}\varkappa^2+2\tau_{12}\varkappa+\tau_{22} = \frac{f(\varkappa)}{m}+\frac{k(m-m_0)}{f(\lambda)}(\varkappa-\lambda)^2.\]
Subtracting the complex conjugate equation shows that if \(2m = p+qi\), then for all values of \(\varkappa\) we must have\FA{q-F26-9-12}
\[q\left[-\frac{f(\varkappa)}{n}+\frac{k\{(\varkappa-\lambda)^2f(\lambda_0)+(\varkappa-\lambda_0)^2f(\lambda)\}}{f(\lambda)f(\lambda_0)}\right] > 0.\tag{12.}\]
\NFolio{F26}{294}If
\[f(\varkappa, \lambda) = a\varkappa\lambda+b(\varkappa+\lambda)+c,\]
the expression in brackets is equal to
\[knf(\lambda_0)(\varkappa-\lambda)^2-f(\lambda)f(\varkappa, \lambda_0)^2.\]
Hence the determinant \((B^2-AC)\) of this quadratic function of \(\varkappa\) is
\[f(\lambda, \lambda_0)^2f(\lambda)f(\lambda_0)kn,\]
which is negative if \(k\) is negative. But the same expression is also equal to
\[f(\lambda, \lambda_0)[2nk(\varkappa-\lambda)(\varkappa-\lambda_0)-f(\varkappa)f(\lambda, \lambda_0)].\]
Since \(k\) is negative, the roots of the equation \(f(\varkappa) = 0\) are real. At such a root, however, the expression in brackets is negative. It is therefore a negative form in \(\varkappa\), and inequality \Go{en-q-F26-9-12}{(12.)} is satisfied for all values of \(\varkappa\) if
\[qf(\lambda, \lambda_0) < 0.\tag{13.}\]
Thus \(\lambda\) must lie inside or outside the circle of radius \(\frac{\sqrt{-kn}}{a}\) centered at the point \(\frac{-b}{a}\), according as \(aq\) is positive or negative. We can therefore take either of the two roots of the equation \(\varphi(r) = 0\) for \(m\). But the restriction on how \(\lambda\) can vary depends on the choice of \(m\).

\emph{Third}, I consider the case in which the multipliers are all real and hence equal to \(\pm\sqrt{n}\). Then \(A\) satisfies the equation \(A^2 = nE\), or\FA{q-F26-9-14}
\[AJ = JA' = -J'A' = -(AJ)'. \tag{14.}\]
Thus \(AJ\) is an alternating form, so its determinant \(n^\varrho\) is a square. Hence either \(\varrho\) is even or \(n\) is a square. Equation \Go{en-q-F26-9-14}{(14.)} splits into
\[\Beta = -\Beta', \quad \Gamma = -\Gamma', \quad \Alpha' = \Delta. \tag{15.}\]
If, for example,
\[A = \left\{\begin{array}{cccc} b & a & 0 & 0 \\ -c & -b & 0 & 0 \\ 0 & 0 & b & -c \\ 0 & 0 & a & -b \end{array}\right\},\]
so that
\[b^2-ac = n, \tag{16.}\]
then equations \Go{en-q-F26-3-6}{(6.)} of \Go{en-F26-s3}{§ 3} reduce to \(\Alpha\Tau = \Tau\Alpha'\), and hence the quantities \(\tau_{\alpha\beta}\) are subject only \NFolio{F26}{295}to the condition
\[a\tau_{22}+2b\tau_{12}+c\tau_{11} = 0.\tag{17.}\]
If \(\alpha\) and \(\beta\) are the two (real) roots of the equation \(a\lambda^2+2b\lambda+c = 0\), we may therefore set
\[\tau_{11} = \varkappa+\lambda, \quad \tau_{12} = \alpha\varkappa+\beta\lambda, \quad \tau_{22} = \alpha^2\varkappa+\beta^2\lambda. \tag{18.}\]
For \(\Psi\) to be positive, it is necessary and sufficient that the ordinates of the complex variables \(\varkappa\) and \(\lambda\) be positive.

\emph{Finally}, I will examine the transformation
\[A = \left\{\begin{array}{cccccccc} -a & 1 & 0 & 0 & 0 & 0 & 0 & 0 \\ -b & 0 & 1 & 0 & 0 & 0 & 0 & 0 \\ -c & 0 & 0 & 1 & 0 & 0 & 0 & 0 \\ -d & 0 & 0 & 0 & 1 & a & b & c \\ 0 & 0 & 0 & 0 & 0 & n & 0 & 0 \\ 0 & 0 & 0 & 0 & 0 & 0 & n & 0 \\ 0 & 0 & 0 & 0 & 0 & 0 & 0 & n \\ -n & 0 & 0 & 0 & 0 & 0 & 0 & 0.\end{array}\right\}\]
Equations \Go{en-q-F26-4-2}{(2.)} of \Go{en-F26-s4}{§ 4} are in this case\FA{q-F26-9-19}
\[\left\{\begin{gathered} a\omega_1+b\omega_2+c\omega_3+d\omega_4+n\omega_8+m\omega_1 = 0, \\ \omega_1 = m\omega_2, \quad \omega_2 = m\omega_3, \quad \omega_3 = m\omega_4, \quad \omega_4 = m\omega_5, \\ a\omega_4+n\omega_5 = m\omega_6, \quad b\omega_4+n\omega_6 = m\omega_7, \quad c\omega_4+n\omega_7 = m\omega_8. \end{gathered}\right. \tag{19.}\]
Hence
\[\begin{gathered} \omega_1 = m^4, \quad \omega_2 = m^3, \quad \omega_3 = m^2, \quad \omega_4 = m, \quad \omega_5 = 1, \\ \omega_6 = m_0+a, \quad \omega_7 = m_0^2+am_0+b, \quad \omega_8 = m_0^3+am_0^2+bm_0+c,\end{gathered}\]
and, if we set
\[\varphi(r) = r^8+ar^7+br^6+cr^5+dr^4+cnr^3+bn^2r^2+an^3r+n^4,\]
then \(\varphi(m) = 0\). If \(m\) is a multiple root of this equation, then, since equations \Go{en-q-F26-9-19}{(19.)} admit only one solution, the corresponding elementary divisors are not all of the first degree. I therefore assume that the roots of this equation are all simple and have absolute value \(\sqrt{n}\). Now
\[\sum_{\lambda}{}_1^4(\omega_\lambda\omega^{(0)}_{4+\lambda}-\omega_{4+\lambda}\omega^{(0)}_\lambda) = 4m^4+3am^3+2bm^2+cm-c\frac{n}{m}-2b\frac{n^2}{m^2}-3a\frac{n^3}{m^3}-\frac{4n^4}{m^4}.\]
Adding \(m^{-4}\varphi(m) = 0\) to it makes this expression equal to \(D_r(r^{-3}\varphi(r))\) at \(r = m\). Thus \(m\) must be chosen so that \(im^{-3}\varphi'(m)\) is \NFolio{F26}{296}positive, as it always is for one of the two roots in a complex conjugate pair. Let these roots of the first kind be \(m_\alpha\) \((\alpha = 1,\penalty300  2,\penalty300  3,\penalty300  4)\). To determine the parameters \(\tau_{\alpha\beta}\) we then get the equations\FA{q-F26-9-20}
\[\left\{\begin{aligned} m^4\tau_{11}+m^3\tau_{21}+m^2\tau_{31}+m\tau_{41} &= 1, \\ m^4\tau_{12}+m^3\tau_{22}+m^2\tau_{32}+m\tau_{42} &= m_0+a, \\ m^4\tau_{13}+m^3\tau_{23}+m^2\tau_{33}+m\tau_{43} &= m_0^2+am_0+b, \\ m^4\tau_{14}+m^3\tau_{24}+m^2\tau_{34}+m\tau_{44} &= m_0^3+am_0^2+bm_0+c\end{aligned}\right. \tag{20.}\]
for \(m = m_\alpha\). By the first of these, we have the identity
\[(1-\tau_{11}x^4-\tau_{21}x^3-\tau_{31}x^2-\tau_{41}x) = \Pi\left(1-\frac{x}{m_\alpha}\right),\]
so that, if we set\FA{q-F26-9-21}
\[p = -\frac{1}{\Pi(m_\alpha)}, \quad q = \frac{\sum(m_\alpha)}{\Pi(m_\alpha)}, \quad r = -\sum\frac{1}{m_\alpha m_\beta}, \quad s = \sum\frac{1}{m_\alpha},\tag{21.}\]
then
\[\tau_{11} = p, \quad \tau_{21} = q, \quad \tau_{31} = r, \quad \tau_{41} = s.\]
If we use the equation \(1-pm^4-qm^3-rm^2-sm = 0\) to reduce the remaining equations \Go{en-q-F26-9-20}{(20.)}, in which \(m_0 = \frac{n}{m}\), to the third degree, then all their coefficients must vanish, and in this way all the quantities \(\tau_{\alpha\beta}\) are expressed in terms of the four quantities \Go{en-q-F26-9-21}{(21.)}. If \(n_1, \ldots n_4\) are variables, these expressions can be brought together in the identity
\[\left\{\begin{aligned} p\sum \tau_{\varkappa\lambda}n_\varkappa n_\lambda = {}& (pn_1+qn_2+rn_3+sn_4)^2+n(pn_2+qn_3+rn_4)^2 \\ & +n^2(pn_3+qn_4)^2+n^3(pn_4)^2,\end{aligned}\right. \tag{22.}\]
and between the coefficients of \(\varphi(r)\) and the quantities \Go{en-q-F26-9-21}{(21.)} we get the equations
\[\begin{aligned} ap &= q-nps, \\ bp &= r-nqs-n^2pr, \\ cp &= s-nrs-n^2qr-n^3pq, \\ dp &= -1-ns^2-n^2r^2-n^3q^2-n^4p^2, \end{aligned}\]
which are also easily derived from the formula
\[(px^4+qx^3+rx^2+sx-1)(x^4-snx^3-rn^2x^2-qn^3x-pn^4) = p\varphi(x).\]

Zurich, January 1883.

\UnitStart{F27}{1}{1884a. Groups of Theta Characteristics}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 96 (1884), pp.~81–99}
\NFolio{F27}{81}\ChapTitle{On Groups of Theta Characteristics}
\Center{(By Mr. \emph{G. Frobenius} in Zurich.)}
\ShortRule
Among the theta functions of the \(k^{\mathrm{th}}\) degree in \(\varrho\) variables that are multiplied by the same exponential factors when the arguments are increased by simultaneous periods, exactly \(k^{\varrho}\) are linearly independent. Among them are also functions that already have the \(k^{\mathrm{th}}\) part of some of the original periods as periods. The number of linearly independent functions among these is less than \(k^{\varrho}\) and becomes 1 for the functions that are theta functions of the first degree with the smaller periods, and thus arise from the theta functions of the first degree with the given periods by a transformation of the \(k^{\mathrm{th}}\) degree.

In the following paper I confine myself (\Go{en-F27-s4}{§§ 4} and 5) to theta functions of the \emph{second} degree whose second logarithmic differential remains unchanged when the argument is increased by certain \emph{half} periods, after first studying, by way of preparation (\Go{en-F27-s1}{§§ 1}--3), the \emph{groups} formed from the theta characteristics. With the help of these functions we gain a clearer insight into the nature of the formulas that Mr. \emph{Stahl} (this Journal, vol. 88), Mr. \emph{Noether} (Math. Ann. vol. 16), and Mr. \emph{Prym} (Untersuchungen über die \emph{Riemann}sche Thetaformel \textup{[Investigations on Riemann's Theta Formula]}, Leipzig 1882) found by other means. I use the same notation as in my paper “\Go{en-F21}{Ueber das Additionstheorem der Thetafunctionen mehrerer Variabeln}” (this Journal, vol. 89), which for brevity I will cite as \emph{T.}

\Head{\SecMark{F27-s1}{§ 1}§ 1.}
In the following investigation two characteristics are always called equal if they are congruent mod. 2. All combinations of \(\gamma\) independent characteristics \(R_1\), \(R_2\), \(\ldots\) \(R_\gamma\), together with \(O\), form a \emph{group} \(\mathfrak{R}\) of \(c = 2^\gamma\) characteristics. The number \(\gamma\) is called the \emph{rank}, \NFolio{F27}{82}and the number \(c\) the \emph{order}, of the group (this Journal, vol. 86, p. 219). The system of the \(\gamma\) characteristics \(R_\lambda\), or any other system of \(\gamma\) independent characteristics of the group, is called a \emph{basis} of \(\mathfrak{R}\). More generally, I call the \(2^\gamma\) essential combinations of \(\gamma+1\) essentially independent characteristics \(C\), \(C_1\), \(\ldots\) \(C_\gamma\) a \emph{complete system} \(\mathfrak{C}\) of rank \(\gamma\) and order \(c\), and any \(\gamma+1\) essentially independent characteristics of that system a basis of \(\mathfrak{C}\). (Cf. \emph{Prym}, loc. cit. p. 86.) For a complete system to be a group it is necessary and sufficient that it contain the characteristic \(O\). If we add a fixed characteristic \(H\) to all the characteristics of a complete system, we get another complete system, which I denote by \(H\mathfrak{C}\). The \(2^{2\varrho-\gamma}\) distinct complete systems that can be formed from one in this way make up a complex of complete systems. Among these there is just one group. It is formed by choosing for \(H\) any characteristic contained in \(\mathfrak{C}\), and consists of all sums of an even number of the basis characteristics \(C\), \(C_1\), \(\ldots\) \(C_\gamma\). It will be called the group corresponding to the complete system \(\mathfrak{C}\).

Two characteristics \(A\) and \(B\) are called \emph{syzygetic} or \emph{azygetic} according as \(|A, B| \equiv 0\) or 1. To get a clearer idea of the relations among the characteristics of a group \(\mathfrak{R}\), we first ask whether \(\mathfrak{R}\) contains, besides \(O\), any other characteristics \(P\) that are syzygetic with all the characteristics \(R_0\), \(R_1\), \(\ldots\) \(R_{c-1}\) of \(\mathfrak{R}\) and thus satisfy the \(c\) congruences\FA{q-F27-1-1}
\[|P, R_\lambda| \equiv 0 \qquad (\lambda = 0, 1, \ldots c-1).\tag{1.}\]
For this it suffices that \(P\) satisfy the \(\gamma\) independent congruences
\[|P, R_\varkappa| \equiv 0 \qquad (\varkappa = 1, 2, \ldots \gamma).\]
If \(P\) and \(P'\) are two characteristics satisfying them, then \(PP'\) satisfies them too. Thus all the characteristics \(P\) form a group \(\mathfrak{P}\), which I call the \emph{syzygetic subgroup} of \(\mathfrak{R}\). If \(P_0\), \(P_1\), \(\ldots\) \(P_{a-1}\) are its \(a = 2^\alpha\) characteristics, then by \Go{en-q-F27-1-1}{(1.)} any two of them satisfy the relation\FA{q-F27-1-2}
\[|P_\varkappa, P_\lambda| \equiv 0. \tag{2.}\]
Two characteristics \(A\) and \(B\) are called \emph{equivalent} mod. \(\mathfrak{P}\) if \(AB\) is contained in \(\mathfrak{P}\). If \(A\), \(A'\), \(B\), \(B'\) are four characteristics of \(\mathfrak{R}\), and if \(A \equiv A'\) and \(B \equiv B' \pmod{\mathfrak{P}}\), then by \Go{en-q-F27-1-1}{(1.)} \NFolio{F27}{83}and \Go{en-q-F27-1-2}{(2.)},
\[|A, B| \equiv |A', B'|.\]

If \(a < c\), then \(\mathfrak{R}\) contains at least two azygetic characteristics \(Q_1\) and \(Q_2\). If \(P\) is any characteristic of \(\mathfrak{P}\), then \(PQ_1Q_2\) is azygetic with both \(Q_1\) and \(Q_2\). Now ask whether \(\mathfrak{R}\) contains a characteristic \(Q_3\) that is azygetic with \(Q_1\) and \(Q_2\) and is not equivalent to \(Q_1Q_2 \pmod{\mathfrak{P}}\); then whether it contains a characteristic \(Q_4\) that is azygetic with \(Q_1\), \(Q_2\), and \(Q_3\); then a characteristic \(Q_5\) that is azygetic with \(Q_1\), \(Q_2\), \(Q_3\), and \(Q_4\) and is not equivalent to their sum mod. \(\mathfrak{P}\); and so on. If we carry this procedure as far as possible, we get \(\beta\) characteristics \(Q_1\), \(Q_2\), \(\ldots\) \(Q_\beta\) of the group \(\mathfrak{R}\) with the following properties: I. Any two of them are azygetic,\FA{q-F27-1-3}
\[|Q_\lambda, Q_\mu| \equiv 1 \qquad (\lambda \lessgtr \mu). \tag{3.}\]
II. \(Q_1Q_2 \ldots Q_{2\lambda+1}\) is not contained in \(\mathfrak{P}\). III. There is no characteristic in \(\mathfrak{R}\) azygetic with \(Q_1\), \(\ldots\) \(Q_\beta\), except
\[Q = Q_1Q_2 \ldots Q_\beta,\]
if \(\beta\) is even.

These characteristics are independent \(\pmod{\mathfrak{P}}\), that is, no combination of them is contained in \(\mathfrak{P}\). For let \(R\) be a combination of \(\varkappa\) of them, and first suppose \(\varkappa < \beta\). If \(Q_\lambda\) is among those \(\varkappa\) characteristics but \(Q_\mu\) is not, then \(|R, Q_\lambda| \equiv \varkappa-1\) and \(|R, Q_\mu| \equiv \varkappa\), so \(|R, Q_\lambda Q_\mu| \equiv 1\), and hence \(R\) is not contained in \(\mathfrak{P}\). Nor is \(R = Q_1Q_2 \ldots Q_\beta\) contained in \(\mathfrak{P}\): if \(\beta\) is odd, this follows from property II., and if \(\beta\) is even, from the congruence \(|R, Q_1| \equiv 1\).

If there is a characteristic \(R\) in \(\mathfrak{R}\) that cannot be formed from \(Q_1\), \(Q_2\), \(\ldots\) \(Q_\beta\) and the characteristics of \(\mathfrak{P}\), suppose, for example, that
\[|R, Q_1| \equiv 0, \ldots \quad |R, Q_\varkappa| \equiv 0, \quad |R, Q_{\varkappa+1}| \equiv 1, \ldots \quad |R, Q_\beta| \equiv 1.\]
Then \(S = RQ_1 \ldots Q_\varkappa\) and \(T = RQ_{\varkappa+1} \ldots Q_\beta\) satisfy the congruences
\[|S, Q_\lambda| \equiv \varkappa-1, \quad |T, Q_\lambda| \equiv \beta-\varkappa \qquad (\lambda = 1, 2, \ldots \beta).\]
By property III., \(\varkappa-1\) and \(\beta-\varkappa\) must therefore be even, so \(\beta\) is odd. Any such characteristic \(R\) can therefore be changed by adding some of the characteristics \(Q_\lambda\) to it so that it satisfies the congruences\FA{q-F27-1-4}
\[|R, Q_\lambda| \equiv 0 \qquad (\lambda = 1, 2, \ldots \beta).\tag{4.}\]
If \(P_1\), \(\ldots\) \(P_\alpha\) form a basis of \(\mathfrak{P}\), we can therefore \NFolio{F27}{84}choose a number of characteristics \(R_1\), \(\ldots\) \(R_\delta\) satisfying equations \Go{en-q-F27-1-4}{(4.)} so that, together with \(P_1\), \(\ldots\) \(P_\alpha\), \(Q_1\), \(\ldots\) \(Q_\beta\), they form a basis of \(\mathfrak{R}\). The characteristic \(Q = Q_1 \ldots Q_\beta\) then satisfies, by \Go{en-q-F27-1-1}{(1.)}, the congruences
\[|Q, P_\lambda| \equiv 0, \qquad (\lambda = 1, 2, \ldots \alpha);\]
by \Go{en-q-F27-1-4}{(4.)}, the congruences
\[|Q, R_\lambda| \equiv 0, \qquad (\lambda = 1, 2, \ldots \delta);\]
and, since \(\beta\) is odd, by \Go{en-q-F27-1-3}{(3.)}, the congruences
\[|Q, Q_\lambda| \equiv 0 \qquad (\lambda = 1, 2, \ldots \beta).\]
It therefore also satisfies the congruences \(|Q, R| \equiv 0\), where \(R\) is any characteristic of \(\mathfrak{R}\). Thus \(Q\) is contained in the group \(\mathfrak{P}\), contrary to property II. Consequently \(\delta = 0\), and \(P_1\), \(\ldots\) \(P_\alpha\), \(Q_1\), \(\ldots\) \(Q_\beta\) form a basis of \(\mathfrak{R}\). Moreover, \(\beta\) must be even, since otherwise \(Q\) would be syzygetic with all the characteristics of a basis of \(\mathfrak{R}\) and would therefore be contained in \(\mathfrak{P}\). This gives the theorem:

I. \emph{The difference between the rank of a group and that of its syzygetic subgroup is always an even number.}

I will therefore replace \(\beta\) by \(2\beta\). Every group thus has a basis whose characteristics satisfy the congruences\FA{q-F27-1-5}
\[|P_\varkappa, P_\lambda| \equiv 0, \quad |P_\varkappa, Q_\lambda| \equiv 0, \quad |Q_\varkappa, Q_\lambda| \equiv 1,\tag{5.}\]
and I will call it a \emph{normal basis}. If, for example, \(\mathfrak{R}\) is the group formed from all \(2^{2\varrho}\) characteristics, then by \emph{T.} p. 191, \(\mathfrak{P}\) consists only of the characteristic \(O\). There are therefore \(2\varrho\) independent characteristics any two of which are azygetic.

Since the \(\alpha+2\beta\) characteristics\FA{q-F27-1-6}
\[P_1, \ldots P_\alpha, \quad Q_1, \ldots Q_{2\beta}\tag{6.}\]
are independent, we can find a characteristic \(X = Q_{2\beta+1}\) satisfying the congruences
\[|P_1, X| \equiv 1, \quad |P_\varkappa, X| \equiv 0, \quad |Q_\lambda, X| \equiv 1 \qquad (\varkappa = 2, \ldots \alpha; \lambda = 1, \ldots 2\beta).\]
Then \(Q_{2\beta+1}P_1 = Q_{2\beta+2}\) satisfies the same congruences, and the \(\alpha+2\beta+1\) characteristics \(P_2\), \(\ldots\) \(P_\alpha\); \(Q_1\), \(\ldots\) \(Q_{2\beta+2}\) are independent. For if there were a relation among them, \(Q_{2\beta+1}\) and \(Q_{2\beta+2}\) could not both be absent from it, since the characteristics \Go{en-q-F27-1-6}{(6.)} are independent; and for the same reason they could not both occur in it, since \(Q_{2\beta+1}Q_{2\beta+2} = P_1\). But if only one of them occurred, it would be a combination \NFolio{F27}{85}of the characteristics \Go{en-q-F27-1-6}{(6.)} and hence, like all those combinations, syzygetic with \(P_1\), contrary to the hypothesis.

In the same way we can split \(P_2\) into a sum of two azygetic characteristics \(Q_{2\beta+3}\) and \(Q_{2\beta+4}\) that satisfy the congruences
\[|P_2, X| \equiv 1, \quad |P_\varkappa, X| \equiv 0, \quad |Q_\lambda, X| \equiv 1 \qquad (\varkappa = 3, \ldots \alpha; \lambda = 1, \ldots 2\beta+2).\]
Continuing in this way gives the theorem:

II. \emph{Every group has a basis}
\[Q_1, Q_2, \ldots Q_{2\beta}, \quad P_1 = Q_{2\beta+1}Q_{2\beta+2}, \quad P_2 = Q_{2\beta+3}Q_{2\beta+4}, \ldots P_\alpha = Q_{2\beta+2\alpha-1}Q_{2\beta+2\alpha},\]
\emph{where \(Q_1\), \(\ldots\) \(Q_{2\beta+2\alpha}\) are independent characteristics any two of which are azygetic.}

Three characteristics \(A\), \(B\), \(C\) are called syzygetic or azygetic according as \(|A,\penalty300  B,\penalty300  C| \equiv 0\) or 1. Suppose the characteristics of two systems \(A\), \(A_1\), \(A_2\), \(\ldots\) and \(B\), \(B_1\), \(B_2\), \(\ldots\) correspond in pairs (\(A_\alpha\) and \(B_\alpha\)), that for any three pairs of corresponding characteristics
\[|A_\alpha, A_\beta, A_\gamma| \equiv |B_\alpha, B_\beta, B_\gamma|,\]
and that the essential relations among the characteristics of one system are the same as those among the characteristics of the other. The two systems are then called \emph{equivalent} (\emph{T.}, introduction). Since \(|O,\penalty300  A,\penalty300  B| = |A,\penalty300  B|\), if the characteristics \(O\) and \(O\) correspond in the two systems, the first condition reduces to the congruences \(|A_\alpha,\penalty300  A_\beta| \equiv |B_\alpha,\penalty300  B_\beta|\) between the independent characteristics of the two systems. Now let \(A_\lambda\) be the characteristic in which \(\mu_\lambda = 1\), \(\nu_\lambda = 0\), and \(B_\lambda\) the one in which \(\mu_\lambda = 0\), \(\nu_\lambda = 1\), all the other numbers \(\mu_\varkappa\) and \(\nu_\varkappa\) being zero in both cases. If we then set
\[Q_1 = B_1, \quad Q_2 = A_1B_1, \quad Q_3 = A_1B_2, \quad Q_4 = A_1A_2B_2,\]
and in general
\[Q_{2\lambda-1} = A_1 \ldots A_{\lambda-1}B_\lambda, \quad Q_{2\lambda} = A_1 \ldots A_\lambda B_\lambda, \qquad (\lambda = 1, 2, \ldots \beta),\]
and further
\[P_1 = A_{\beta+1}, \ldots P_\alpha = A_{\beta+\alpha},\]
then these characteristics satisfy relations \Go{en-q-F27-1-5}{(5.)}. Forming the group with these characteristics as its basis gives the theorem:

III. \emph{For every group of characteristics there is an equivalent group in which \(O\) again corresponds to the characteristic \(O\), and which consists of all characteristics in which \(\mu_1\), \(\ldots\) \(\mu_{\alpha+\beta}\), \(\nu_1\), \(\ldots\) \(\nu_\beta\) take the values 0 and 1, while \(\mu_{\alpha+\beta+1}\), \(\ldots\) \(\mu_\varrho\), \(\nu_{\beta+1}\), \(\ldots\) \(\nu_\varrho\) are zero.}

\NFolio{F27}{86}\Head{\SecMark{F27-s2}{§ 2}§ 2.}
Since \(P_1\), \(\ldots\) \(P_\alpha\), \(Q_1\), \(\ldots\) \(Q_{2\beta}\) are independent, the \(\alpha+2\beta\) congruences
\[|X, P_\varkappa| \equiv 0, \quad |X, Q_\lambda| \equiv 0\]
have \(2^{2\varrho-\alpha-2\beta}\) different solutions. These include the \(2^\alpha\) characteristics of \(\mathfrak{P}\), so \(2^{2\varrho-\alpha-2\beta} \geq 2^\alpha\), or
\[\alpha+\beta \leq \varrho. \tag{1.}\]
If we add an arbitrary characteristic \(A\) to all the characteristics of \(\mathfrak{R}\), we get the complete system \(\mathfrak{A} = A\mathfrak{R}\). If \(g\) is the number of its even characteristics and \(h\) the number of its odd ones, then \(g+h = 2^{\alpha+2\beta}\) and \(g-h = \sum(W)\), where \(W\) runs through all the characteristics of \(\mathfrak{A}\). If \(AQ_\lambda = A_\lambda\), each such characteristic \(W\) is the product of an essential combination \(V\) of the characteristics \(A\), \(A_1\), \(\ldots\) \(A_{2\beta}\) and any combination \(U\) of the characteristics of \(\mathfrak{P}\). Since \(AV\) is contained in \(\mathfrak{R}\), by \Go{en-q-F27-1-1}{(1.)} of \Go{en-F27-s1}{§ 1} we have
\[|U, AV| \equiv 0,\]
so
\[(W) = (UV) = (U)(V)(U, V) = (U)(U, A)(V),\]
and consequently
\[\sum(W) = (\sum(U)(U, A))(\sum(V)).\]
But now
\[\sum(U)(U, A) = (1+(P_1)(P_1, A)) \ldots (1+(P_\alpha)(P_\alpha, A)) = 2^\alpha\varepsilon,\]
where \(\varepsilon = 1\) if for \(\lambda = 1\), 2, \(\ldots\) \(\alpha\) we have \((P_\lambda) = (P_\lambda, A)\) or \((AP_\lambda) = (A)\), while \(\varepsilon = 0\) if this is not the case. Moreover, since by \Go{en-q-F27-1-3}{(3.)} of \Go{en-F27-s1}{§ 1} any three of the characteristics \(A\), \(A_1\), \(\ldots\) \(A_{2\beta}\) are azygetic, we have by \emph{T.} p. 212,
\[(AA_1 \ldots A_{2\lambda}) = (A)(A_1) \ldots (A_{2\lambda})(-1)^\lambda,\]
and hence
\[2i\sum(V) = (1+i(A))(1+i(A_1)) \ldots (1+i(A_{2\beta}))-(1-i(A))(1-i(A_1)) \ldots (1-i(A_{2\beta}));\]
or, if \(\nu\) of the characteristics \(A_\lambda\) are odd, this is equal to
\[(1-i)^\nu(1+i)^{2\beta+1-\nu}-(1+i)^\nu(1-i)^{2\beta+1-\nu},\]
so that
\[\sum(V) = (-1)^{\frac{(\beta-\nu)(\beta-\nu-1)}{2}}2^\beta.\]
Consequently\NFolio{F27}{87}
\[g-h = \varepsilon(-1)^{\frac{(\beta-\nu)(\beta-\nu-1)}{2}}2^{\alpha+\beta}. \tag{2.}\]
In this formula \(\varepsilon = 1\) if all characteristics of the system \(\mathfrak{A}\) equivalent mod. \(\mathfrak{P}\) to \emph{any} one of them have the same character, and otherwise \(\varepsilon = 0\).

Let \(\gamma = \alpha+2\beta\), let \(B\), \(B_1\), \(\ldots\) \(B_\gamma\) be any basis of \(\mathfrak{A}\), and let \(f\) be the number of solutions of the congruences\FA{q-F27-2-3}
\[(XB_\lambda) = (B_\lambda). \qquad (\lambda = 0, 1, \ldots \gamma).\tag{3.}\]
Then
\[2^{\gamma+1}f = \sum\limits_{R}(1+(B)(RB))(1+(B_1)(RB_1)) \ldots (1+(B_\gamma)(RB_\gamma)),\]
where \(R\) runs through all characteristics. On expanding the product we have first \(\sum 1 = 2^{2\varrho}\), and further
\[\sum\limits_{R}(B_\varkappa)(RB_\varkappa)(B_\lambda)(RB_\lambda)(B_\mu)(RB_\mu) \ldots = \sum(R)^\xi(R, B_\varkappa B_\lambda B_\mu \ldots),\]
where \(\xi\) denotes the number of characteristics \(B_\varkappa\), \(B_\lambda\), \(B_\mu\) \(\ldots\). If \(\xi\) is even, then \(B_\varkappa B_\lambda B_\mu \ldots\) is not equal to \(O\), and hence the sum is zero. If \(\xi\) is odd, it is equal to
\[(B_\varkappa B_\lambda B_\mu \ldots)\sum\limits_{R}(RB_\varkappa B_\lambda B_\mu \ldots) = (B_\varkappa B_\lambda B_\mu \ldots)2^\varrho.\]
Therefore
\[2^{\gamma+1}f = 2^{2\varrho}+2^\varrho\sum(W),\]
where \(W\) runs through all essential combinations of \(B\), \(B_1\), \(\ldots\) \(B_\gamma\), that is, all characteristics of \(\mathfrak{A}\), or
\[2^{\alpha+2\beta+1}f = 2^{2\varrho}+2^{\varrho+\alpha+\beta}\varepsilon(-1)^{\frac{(\beta-\nu)(\beta-\nu-1)}{2}}.\]
If \(\varepsilon = 1\) and \(\alpha+\beta = \varrho\), then
\[f = 2^{\varrho-\beta-1}(1+(-1)^{\frac{(\beta-\nu)(\beta-\nu-1)}{2}}).\]
Since the characteristic \(X = O\) always satisfies equations \Go{en-q-F27-2-3}{(3.)}, \(f \geq 1\). Thus in this case \((\beta-\nu)(\beta-\nu-1)\) must be divisible by 4, and consequently \(g-h = +2^\varrho\). This gives the following theorem, which is important for the theory of linear transformation:

IV. \emph{If \(g\) is the number of even characteristics and \(h\) the number of odd characteristics of a complete system, then \(g-h\) lies between the bounds \(+2^\varrho\) and \(-2^{\varrho-1}\) and is always a power of 2 multiplied by 1, 0, or \(-1\), with exponent equal to half the sum of the rank of the group corresponding to the system and the rank of its syzygetic subgroup.}

\NFolio{F27}{88}I showed in \emph{T.} p. 196 that the \(2^\varrho\) characteristics of a \emph{Göpel} system are either all even, or half even and half odd. In the latter case the odd characteristics by themselves form a complete system in which \(g = 0\), \(h = 2^{\varrho-1}\), and hence \(g-h = -2^{\varrho-1}\). In the former case, for the system as a whole, \(g = 2^\varrho\), \(h = 0\), and hence \(g-h = +2^\varrho\). The two bounds found above for \(g-h\) are therefore exact. Since
\[2^{\gamma+1}f = 2^{2\varrho}+2^\varrho(g-h),\]
the number of solutions of congruences \Go{en-q-F27-2-3}{(3.)} lies between \(2^{2\varrho-\gamma}\) and \(2^{2\varrho-\gamma-2}\).

\Head{\SecMark{F27-s3}{§ 3}§ 3.}
Let a group \(\mathfrak{P}\) of \(n = 2^\nu\) characteristics \(P_0\), \(P_1\), \(\ldots\) \(P_{n-1}\) be given, any two of them syzygetic. We then find all characteristics that are syzygetic with every characteristic of \(\mathfrak{P}\). If \(P_1\), \(\ldots\) \(P_\nu\) form a basis of \(\mathfrak{P}\), it is necessary and sufficient that such a characteristic satisfy the \(\nu\) independent congruences
\[|Y, P_\lambda| \equiv 0 \qquad (\lambda = 1, 2, \ldots \nu).\]
There are therefore \(2^{2\varrho-\nu}\) of them, and they form a group of which \(\mathfrak{P}\) is a subgroup. Thus if we do not count two solutions as distinct when they are equivalent mod. \(\mathfrak{P}\), the number of distinct solutions is \(2^{2\varrho-2\nu}\), or, if we set
\[\varrho = \nu+\sigma,\tag{1.}\]
\(2^{2\sigma}\). If \(Q\) and \(R\) are two of these solutions, and
\[Q' \equiv Q, \quad R' \equiv R \pmod{\mathfrak{P}},\]
then
\[|Q, R| \equiv |Q', R'|.\]

If we add a characteristic \(A\) to all \(2^{2\sigma}\) solutions, we get a complete system \(\mathfrak{A}\) whose characteristics satisfy the congruences
\[(X, P_\lambda) = (A, P_\lambda) \qquad (\lambda = 0, 1, \ldots n-1).\tag{2.}\]
If \(B\), \(C\), \(D\) are any three of them and \(B'\), \(C'\), \(D'\) are equivalent to them mod. \(\mathfrak{P}\), then
\[|B, C, D| \equiv |B', C', D'|.\]
If we set \((A, P_\lambda) = \varepsilon_\lambda\), \NFolio{F27}{89}then\FA{q-F27-3-3}
\[\varepsilon_\gamma = \varepsilon_\alpha\varepsilon_\beta, \quad \text{if} \quad P_\gamma = P_\alpha P_\beta.\tag{3.}\]
On the other hand, \(\varepsilon_1\), \(\ldots\) \(\varepsilon_\nu\) can be taken arbitrarily equal to \(+1\) or \(-1\). For we can always choose \(A\) to satisfy the \(\nu\) independent congruences
\[(A, P_\lambda) = \varepsilon_\lambda \qquad (\lambda = 1, 2, \ldots \nu).\]
The complete system \(\mathfrak{A}\) then consists of all solutions of the congruences
\[(X, P_\lambda) = \varepsilon_\lambda \qquad (\lambda = 0, 1, \ldots n-1).\tag{4.}\]
Among the complete systems formed in this way, the one in which \(\varepsilon_\lambda = (P_\lambda)\) is especially noteworthy. Since \((P_\alpha, P_\beta) = +1\), and hence \((P_\alpha P_\beta) = (P_\alpha)(P_\beta)\), this assumption is compatible with relations \Go{en-q-F27-3-3}{(3.)}. From the equations
\[(X, P_\lambda) = (P_\lambda) \quad \text{or} \quad (XP_\lambda) = (X)\]
it follows that all characteristics of this system \(\mathfrak{A}\) equivalent mod. \(\mathfrak{P}\) to one of them have the same character.

If among the characteristics of such a system \(\mathfrak{A}\) that are distinct mod. \(\mathfrak{P}\) there are \(g\) even and \(h\) odd, then \(g+h = 2^{2\sigma}\) and
\[2^{2\nu}(g-h) = \sum\limits_{R}(R)(1+(R, P_1)(P_1)) \ldots (1+(R, P_\nu)(P_\nu)),\]
where \(R\) runs through all characteristics. Any term in the expanded product has the form
\[(R)(R, P_\alpha)(P_\alpha)(R, P_\beta)(P_\beta)(R, P_\gamma)(P_\gamma) \ldots = (RP_\alpha P_\beta P_\gamma \ldots).\]
Since
\[\sum\limits_{R}(RP_\alpha P_\beta P_\gamma \ldots) = 2^\varrho\]
and there are \(2^\nu\) terms in the expanded product, it follows that
\[2^{2\nu}(g-h) = 2^{\varrho+\nu},\]
or
\[g-h = 2^\sigma, \tag{5.}\]
so
\[g = 2^{\sigma-1}(2^\sigma+1), \quad h = 2^{\sigma-1}(2^\sigma-1). \tag{6.}\]
These are also the numbers of even and odd characteristics with \(\sigma\) entries in each row.

Thus if \(S\) runs through the characteristics of \(\mathfrak{A}\) that are distinct mod. \(\mathfrak{P}\), then\FA{q-F27-3-7}
\[\sum(S) = 2^\sigma. \tag{7.}\]
\NFolio{F27}{90}Let \(P\) also run through the characteristics of \(\mathfrak{P}\) and let
\[f = \sum\limits_{P, S}(H, PS),\]
where \(H\) is any characteristic. Then
\[2^\nu f = \sum\limits_{R}(H, R)(1+(R, P_1)(P_1)) \ldots (1+(R, P_\nu)(P_\nu)).\]
Any term of the expanded product is
\[(R, HP_\alpha P_\beta P_\gamma \ldots)(P_\alpha)(P_\beta)(P_\gamma) \ldots.\]
But now
\[(P_\alpha)(P_\beta)(P_\gamma) \ldots = (P_\alpha P_\beta P_\gamma \ldots),\]
and
\[\sum(R, HP_\alpha P_\beta P_\gamma \ldots) = 2^{2\varrho},\]
if
\[H = P_\alpha P_\beta P_\gamma \ldots,\]
and is otherwise zero. Hence \(f = 0\) if \(H\) is not contained in \(\mathfrak{P}\), but otherwise \(f = 2^{2\varrho-\nu}(H)\). If \(H\) belongs to the group corresponding to the system \(\mathfrak{A}\), so that \(H \pmod{\mathfrak{P}}\) is equivalent to the sum of an even number of characteristics of \(\mathfrak{A}\), then \((H, P) = 1\). Thus, if \(H\) is not contained in \(\mathfrak{P}\),\FA{q-F27-3-8}
\[\sum\limits_{S}(H, S) = 0, \quad \sum\limits_{S}(P, S) = 2^{2\sigma}(P). \tag{8.}\]

If the group \(\mathfrak{P}\) consists only of the characteristic \(O\), formulas \Go{en-q-F27-3-7}{(7.)} and \Go{en-q-F27-3-8}{(8.)} become formulas \Go{en-q-F27-6-10}{(10.)} and (11.) of \emph{T.} p. 191. But all the properties of systems of characteristics developed there were derived from these two theorems, so they carry over to the characteristics of \(\mathfrak{A}\) considered mod. \(\mathfrak{P}\). In particular, \(\mathfrak{A}\) contains \emph{fundamental systems} of \(2\sigma+2\) characteristics whose sum is \(O\) (that is, is contained in \(\mathfrak{P}\)), and any three of which are azygetic. The theorems developed in \emph{T.} \Go{en-F21-s5}{§ 5} apply to the number of these systems when the characters are prescribed.

For \(\sigma = 1\), the \(2^{2\sigma} = 4\) characteristics of \(\mathfrak{A}\), of which 1 is odd and 3 are even, form a fundamental system. For \(\sigma = 2\), the 6 odd characteristics among the 16 characteristics of \(\mathfrak{A}\) form a fundamental system, that is, the sum of any three of them is even. For \(\sigma = 3\), a fundamental system \(A\), \(A_1\), \(\ldots\) \(A_7\) contains either 3 or 7 odd characteristics. The sum \(G\) of these odd characteristics is even, whereas if \(\alpha\) and \(\beta\) are distinct, the 28 characteristics \(GA_\alpha A_\beta\) are all odd.

\NFolio{F27}{91}\Head{\SecMark{F27-s4}{§ 4}§ 4.}
V. \emph{If \(\varphi(u)\) is a theta function of the second degree that changes in the same way as \(\vartheta^2[A](u)\) when the argument is increased by whole periods, but also has the half periods \(P\) and \(Q\) as periods, then the corresponding characteristics are syzygetic.}

By a period of a theta function I mean here a system of quantities that is a period (in the ordinary sense) of the second logarithmic differential. By hypothesis, if
\[P = \begin{pmatrix} \nu_1 \ldots \nu_\varrho \\ \mu_1 \ldots \mu_\varrho \end{pmatrix}, \quad Q = \begin{pmatrix} \nu'_1 \ldots \nu'_\varrho \\ \mu'_1 \ldots \mu'_\varrho\end{pmatrix},\]
then
\[\begin{aligned} \varphi(u+2P) &= e^{-4\pi i\sum\nu_\alpha u_\alpha-2\pi i\sum\tau_{\alpha\beta}\nu_\alpha\nu_\beta}\varphi(u), \\ \varphi(u+P) &= ce^{\sum a_\alpha u_\alpha}\varphi(u), \end{aligned}\]
where \(c\), \(a_\alpha\) are constants. Replacing \(u\) in the last equation by \(u+P\) gives
\[\varphi(u+2P) = c^2e^{2\sum a_\alpha u_\alpha+\frac{1}{2}\sum a_\alpha\mu_\alpha+\frac{1}{2}\sum\tau_{\alpha\beta}a_\alpha\nu_\beta}\varphi(u),\]
and therefore
\[a_\alpha = -2\pi i\nu_\alpha, \quad c = \sqrt{P}e^{-\frac{i\pi}{2}\sum\tau_{\alpha\beta}\nu_\alpha\nu_\beta},\]
where \(\sqrt{P}\) means either of the two square roots of \((P)\). Thus
\[\begin{aligned} \varphi(u+P) &= \sqrt{P}e^{-2\pi i\sum\nu_\alpha u_\alpha-\frac{i\pi}{2}\sum\tau_{\alpha\beta}\nu_\alpha\nu_\beta}\varphi(u), \\ \varphi(u+Q) &= \sqrt{Q}e^{-2\pi i\sum\nu'_\alpha u_\alpha-\frac{i\pi}{2}\sum\tau_{\alpha\beta}\nu'_\alpha\nu'_\beta}\varphi(u), \\ \varphi(u+PQ) &= \sqrt{PQ}e^{-2\pi i\sum(\nu_\alpha+\nu'_\alpha)u_\alpha-\frac{i\pi}{2}\sum\tau_{\alpha\beta}(\nu_\alpha+\nu'_\alpha)(\nu_\beta+\nu'_\beta)}\varphi(u). \end{aligned}\]
Increasing \(u\) by \(Q\) in the first equation gives
\[\varphi(u+PQ) = \binom{P}{Q}\sqrt{P}\sqrt{Q}e^{-2\pi i\sum(\nu_\alpha+\nu'_\alpha)u_\alpha-\frac{i\pi}{2}\sum\tau_{\alpha\beta}(\nu_\alpha+\nu'_\alpha)(\nu_\beta+\nu'_\beta)}\varphi(u).\]
By interchanging \(P\) and \(Q\) we deduce that
\[\binom{P}{Q} = \binom{Q}{P} \quad \text{or} \quad (P, Q) = +1.\]
Moreover, from the last two equations it \NFolio{F27}{92}follows that
\[\sqrt{PQ} = \sqrt{P}\sqrt{Q}\binom{P}{Q}.\]
Squaring this equation gives \((PQ) = (P)(Q)\) or \((P, Q) = 1\)\Fn{If \(P\) and \(Q\) are azygetic, a theta function that is to have \(P\) and \(Q\) as periods must be of at least the fourth degree.}.

Thus if a theta function of the second degree has certain half periods as periods, the corresponding characteristics form a group any two of whose elements are syzygetic. If \(\mathfrak{P}\) is a group of the same kind as in the preceding section, then by \(\sqrt{P_\alpha}\) (\(\alpha = 1,\penalty300  2,\penalty300  \ldots \nu\)) I mean either of the two roots of \((P_\alpha)\), and by
\[\sqrt{P_\alpha P_\beta P_\gamma \ldots} \quad \text{the expression} \quad \sqrt{P_\alpha}\sqrt{P_\beta}\sqrt{P_\gamma} \ldots \binom{P_\alpha}{P_\beta}\binom{P_\alpha}{P_\gamma}\binom{P_\beta}{P_\gamma} \cdots.\]
By \emph{T.} p. 198, if \(\alpha\) and \(\beta\) denote any two of the indices from 0 to \(n-1\), then\FA{q-F27-4-1}
\[\sqrt{P_\alpha P_\beta} = \sqrt{P_\alpha}\sqrt{P_\beta}\binom{P_\alpha}{P_\beta}. \tag{1.}\]
In particular, if \(P_0 = O\), then \(\sqrt{P_0} = +1\). If \(\sqrt{P_\lambda}\) (\(\lambda = 0,\penalty300  1,\penalty300  \ldots n-1\)) is a system of roots satisfying conditions \Go{en-q-F27-4-1}{(1.)} and \(\varepsilon_\lambda = \pm 1\), then \(\varepsilon_\lambda\sqrt{P_\lambda}\) also satisfies those conditions provided that
\[\varepsilon_\alpha\varepsilon_\beta = \varepsilon_\gamma, \quad \text{if} \quad P_\alpha P_\beta = P_\gamma. \tag{2.}\]
Thus if \(A\) is any characteristic, we may set \(\varepsilon_\lambda\) equal to \((A, P_\lambda)\) or \(\binom{P_\lambda}{A}\) or \((P_\lambda)\). For brevity I denote the product \(\vartheta[A](u+v)\vartheta[A](u-v)\) (\emph{T.} p. 193) by \(\vartheta[A](u+v)(u-v)\), or more briefly still by \(\vartheta[A](u, v)\). I now consider the sum
\[\sum\limits_{\lambda}\binom{P_\lambda}{A}\sqrt{P_\lambda}\vartheta[AP_\lambda](u, v) = \varphi[A](u, v). \tag{3.}\]
It is a theta function of the second degree in \(u\) (and in \(v\)). If
\[P_\varkappa = \begin{pmatrix} \nu_1 \ldots \nu_\varrho \\ \mu_1 \ldots \mu_\varrho \end{pmatrix},\]
and we increase \(u\) by the corresponding half period (\emph{T.} p. 192), we get
\[\varphi[A](u+P_\varkappa, v) = \chi_\varkappa\sum\limits_{\lambda}\binom{P_\lambda}{A}\binom{P_\varkappa}{P_\lambda A}\sqrt{P_\lambda}\vartheta[AP_\lambda P_\varkappa](u, v),\]
\NFolio{F27}{93}where
\[\chi_\varkappa = e^{-i\pi\sum\mu_\alpha\nu_\alpha-2\pi i\sum\nu_\alpha u_\alpha-\frac{i\pi}{2}\sum\tau_{\alpha\beta}\nu_\alpha\nu_\beta},\]
so that it depends only on \(u\) and \(P_\varkappa\), not on \(v\), \(A\), the group \(\mathfrak{P}\), or the signs of the \(\sqrt{P_\lambda}\). If we replace \(P_\lambda\) in the last sum by \(P_\lambda P_\varkappa\), then since \(\mathfrak{P}\) is a group, only the order of the terms changes, and we get
\[\chi_\varkappa\sum\limits_{\lambda}\binom{P_\lambda}{A}\binom{P_\varkappa}{P_\varkappa P_\lambda}\sqrt{P_\varkappa P_\lambda}\vartheta[AP_\lambda](u, v),\]
or by \Go{en-q-F27-4-1}{(1.)},
\[\chi_\varkappa(P_\varkappa)\sqrt{P_\varkappa}\sum\limits_{\lambda}\binom{P_\lambda}{A}\sqrt{P_\lambda}\vartheta[AP_\lambda](u, v).\]
Thus
\[\varphi[A](u+P_\varkappa, v) = \chi_\varkappa(P_\varkappa)\sqrt{P_\varkappa}\varphi[A](u, v). \tag{4.}\]
Now let \(\varphi(u)\) be any theta function of the second degree in \(u\) that changes, when \(u\) is increased by whole periods, in such a way that \(\varphi(u) : \vartheta^2[A](u)\) remains unchanged, and also, when it is increased by the half periods of the group \(\mathfrak{P}\), in such a way that \(\varphi(u) : \varphi[A](u, v)\) is transformed into itself. It therefore satisfies the equations
\[\varphi(u+P_\varkappa) = \chi_\varkappa(P_\varkappa)\sqrt{P_\varkappa}\varphi(u) \qquad (\varkappa = 0, 1, \ldots n-1).\]

To the \(\nu\) independent characteristics \(P_1\), \(\ldots\) \(P_\nu\) we can add \(\varrho-\nu = \sigma\) independent characteristics \(Q_1\), \(\ldots\) \(Q_\sigma\) chosen so that any two of these \(\varrho\) characteristics are syzygetic (\emph{T.} \Go{en-F21-s2}{§ 2}.). If \(Q_0\), \(Q_1\) \(\ldots\) \(Q_{s-1}\) are then the \(s = 2^\sigma\) combinations of \(Q_1 \ldots Q_\sigma\), the \(2^\varrho\) characteristics \(P_\alpha Q_\beta\) (\(\alpha = 0,\penalty300  1,\penalty300  \ldots n-1; \beta = 0,\penalty300  1,\penalty300  \ldots s-1\)) form a \emph{Göpel} group. The \(2^\varrho\) functions \(\vartheta[P_\alpha Q_\beta](u, v)\) are therefore linearly independent, so \(\varphi(u)\) can be expressed as a linear combination of them,
\[\varphi(u) = \sum\limits_{\alpha, \beta}c_{\alpha\beta}\vartheta[P_\alpha Q_\beta](u, v),\]
where the coefficients \(c_{\alpha\beta}\) are independent of \(u\). Increasing \(u\) by \(P_\varkappa\) gives
\[\varphi(u) = \sum\limits_{\alpha, \beta}c_{\alpha\beta}\binom{P_\varkappa}{P_\alpha Q_\beta}\sqrt{P_\varkappa}\vartheta[P_\alpha P_\varkappa Q_\beta](u, v),\]
and adding all these equations gives
\[s\varphi(u) = \sum\limits_{\alpha, \beta, \varkappa}c_{\alpha\beta}\binom{P_\varkappa}{P_\alpha Q_\beta}\sqrt{P_\varkappa}\vartheta[P_\alpha P_\varkappa Q_\beta](u, v).\]
Replacing \(P_\varkappa\) by \(P_\varkappa P_\alpha\), we \NFolio{F27}{94}find
\[s\varphi(u) = \sum\limits_{\alpha, \beta, \varkappa}c_{\alpha\beta}\binom{P_\alpha P_\varkappa}{Q_\beta}(P_\alpha)\sqrt{P_\alpha}\sqrt{P_\varkappa}\vartheta[P_\varkappa Q_\beta](u, v),\]
or, if we set
\[\sum\limits_{\alpha}c_{\alpha\beta}\binom{P_\alpha}{P_\alpha Q_\beta}\sqrt{P_\alpha} = sC_\beta,\]
\[\varphi(u) = \sum\limits_{\beta}C_\beta\left(\sum\limits_{\varkappa}\binom{P_\varkappa}{Q_\beta}\sqrt{P_\varkappa}\vartheta[Q_\beta P_\varkappa](u, v)\right),\]
or
\[\varphi(u) = \sum\limits_{\beta}C_\beta\varphi[Q_\beta](u, v).\]
The \(s\) functions \(\varphi[Q_\beta](u, v)\) of the variable \(u\) are independent of one another. For a linear equation among them would be one among the \(2^\varrho\) functions \(\vartheta[P_\alpha Q_\beta](u, v)\). Thus all functions \(\varphi(u)\) with the properties given above can be expressed as linear combinations of \(s\) independent ones among them, and consequently there is a linear equation with constant coefficients among any \(s+1\) of these functions.

\Head{\SecMark{F27-s5}{§ 5}§ 5.}
If \(\mathfrak{R}\) is any group of \(m = 2^\mu\) characteristics \(R_0\), \(R_1\), \(R_2\), \(\ldots\), then the \(2^{2\varrho-\mu}\) solutions \(S_0\), \(S_1\), \(S_2\), \(\ldots\) of the \(m\) congruences
\[|R_\varkappa, X| \equiv 0\]
also form a group \(\mathfrak{S}\), which is called the \emph{adjoint group} of \(\mathfrak{R}\) (\emph{Prym}, loc. cit. p. 87). The characteristics common to the groups \(\mathfrak{R}\) and \(\mathfrak{S}\) form the syzygetic subgroup of \(\mathfrak{R}\) as well as of \(\mathfrak{S}\). If \(A\) and \(B\) are two arbitrary characteristics, then \(\mathfrak{A} = A\mathfrak{R}\) and \(\mathfrak{B} = B\mathfrak{S}\) are called \emph{adjoint complete systems}. They are characterized by the fact that any sum of an even number of the characteristics \(A\), \(A_1\), \(A_2\), \(\ldots\) of \(\mathfrak{A}\) is syzygetic with any sum of an even number of the characteristics \(B\), \(B_1\), \(B_2\), \(\ldots\) of \(\mathfrak{B}\), so that in particular
\[|A_\alpha A_\beta, B_\gamma B_\delta| \equiv 0,\]
and by the fact that their ranks add up to \(2\varrho\). For two such complete systems Mr. \emph{Prym} (loc. cit. p. 87) derived the relation\FA{q-F27-5-1}
\[\left\{ \begin{aligned} & 2^{\varrho-\mu}\sum(BA_\lambda)\vartheta[A_\lambda](u, v)\vartheta[A_\lambda](u', v') \\ = {} & (AB)\sum(AB_\lambda)\vartheta[B_\lambda](u, v')\vartheta[B_\lambda](u', v). \end{aligned} \right. \tag{1.}\]
\NFolio{F27}{95}If \(\mathfrak{P}\) is a subgroup of \(\mathfrak{R}\) whose \(n = 2^\nu\) characteristics \(P_0\), \(P_1\), \(\ldots\) \(P_{n-1}\) are syzygetic with every characteristic of \(\mathfrak{R}\), then \(\mathfrak{P}\) is also a subgroup of \(\mathfrak{S}\) with the same property. If we also choose \(A\) and \(B\) so that
\[|AB, P_\lambda| \equiv 0 \qquad (\lambda = 0, 1, \ldots n-1),\]
then for any two characteristics from \(\mathfrak{A}\) and \(\mathfrak{B}\) we also have\FA{q-F27-5-2}
\[|A_\alpha, P_\lambda| \equiv |B_\beta, P_\lambda|. \tag{2.}\]
If \(A_\alpha\) (\(\alpha = 0,\penalty300  1,\penalty300  \ldots 2^{\mu-\nu}-1\)) and \(B_\alpha\) (\(\alpha = 0,\penalty300  1,\penalty300  \ldots 2^{2\varrho-\mu-\nu}-1\)) run only through the characteristics distinct mod. \(\mathfrak{P}\) in \(\mathfrak{A}\) and \(\mathfrak{B}\), then \(A_\alpha P_\lambda\) and \(B_\alpha P_\lambda\) run through all the characteristics of those two systems, and formula \Go{en-q-F27-5-1}{(1.)} now reads
\[\begin{aligned} & 2^{\varrho-\mu}\sum\limits_{\alpha, \lambda}(BA_\alpha P_\lambda)\vartheta[A_\alpha P_\lambda](u, v)\vartheta[A_\alpha P_\lambda](u', v') \\ = {} & (AB)\sum\limits_{\alpha, \lambda}(AB_\alpha P_\lambda)\vartheta[B_\alpha P_\lambda](u, v')\vartheta[B_\alpha P_\lambda](u', v). \end{aligned}\]
Increasing \(u'\) by \(P_\varkappa\) gives
\[\begin{aligned} & 2^{\varrho-\mu}\sum\limits_{\alpha, \lambda}(BA_\alpha P_\lambda)\binom{P_\varkappa}{A_\alpha P_\lambda}\vartheta[A_\alpha P_\lambda](u, v)\vartheta[A_\alpha P_\lambda P_\varkappa](u', v') \\ = {} & (AB)\sum\limits_{\alpha, \lambda}(AB_\alpha P_\lambda)\binom{P_\varkappa}{B_\alpha P_\lambda}\vartheta[B_\alpha P_\lambda](u, v')\vartheta[B_\alpha P_\lambda P_\varkappa](u', v). \end{aligned}\]
If we multiply this equation by \(\sqrt{P_\varkappa}\), sum over \(\varkappa\) from 0 to \(n-1\), and then replace \(P_\varkappa\) by \(P_\varkappa P_\lambda\), we find
\[\begin{aligned} & 2^{\varrho-\mu}\sum\limits_{\alpha}(BA_\alpha)\left[\sum\limits_{\lambda}(BA_\alpha, P_\lambda)\binom{P_\lambda}{A_\alpha}\sqrt{P_\lambda}\vartheta[A_\alpha P_\lambda](u, v)\right]\left[\sum\limits_{\varkappa}\binom{P_\varkappa}{A_\alpha}\sqrt{P_\varkappa}\vartheta[A_\alpha P_\varkappa](u', v')\right] \\ = {} & (AB)\sum\limits_{\alpha}(AB_\alpha)\left[\sum\limits_{\lambda}(AB_\alpha, P_\lambda)\binom{P_\lambda}{B_\alpha}\sqrt{P_\lambda}\vartheta[B_\alpha P_\lambda](u, v')\right]\left[\sum\limits_{\varkappa}\binom{P_\varkappa}{B_\alpha}\sqrt{P_\varkappa}\vartheta[B_\alpha P_\varkappa](u', v)\right]. \end{aligned}\]

By \Go{en-q-F27-5-2}{(2.)}, \((BA_\alpha, P_\lambda) = +1\) and \((AB_\alpha, P_\lambda) = +1\). I also replace \(\mu\) by \(\mu+\nu\), so that from now on \(\mu\) denotes only the number of characteristics of \(\mathfrak{R}\) that are independent mod. \(\mathfrak{P}\). Then\FA{q-F27-5-3}
\[\left\{ \begin{aligned} & 2^{\sigma-\mu}\sum\limits_{\alpha}(BA_\alpha)\varphi[A_\alpha](u, v)\varphi[A_\alpha](u', v') \\ = {} & (AB)\sum\limits_{\alpha}(AB_\alpha)\varphi[B_\alpha](u, v')\varphi[B_\alpha](u', v). \end{aligned} \right. \tag{3.}\]
In particular, for \(\mu = 0\) (and with a change of notation) we get\FA{q-F27-5-4}
\[2^\sigma\varphi[A](u, v)\varphi[A](u', v') = \sum\limits_{\alpha}(AA_\alpha)\varphi[A_\alpha](u, v')\varphi[A_\alpha](u', v). \tag{4.}\]
Here \(A\) denotes any characteristic, and \(A_\alpha\) runs through \NFolio{F27}{96}the system of \(2^{2\sigma}\) characteristics distinct mod. \(\mathfrak{P}\) that satisfy the congruences \(|A_\alpha,\penalty300  P_\lambda| \equiv |A,\penalty300  P_\lambda|\) for all values of \(\alpha\) and \(\lambda\), a system, then, of the kind studied in \Go{en-F27-s3}{§ 3}. For \(\sigma = \varrho\), this formula becomes the one Mr. \emph{Prym} called \emph{Riemann}'s \emph{theta formula}. Much as all the theta relations can be derived from that formula, formula \Go{en-q-F27-5-4}{(4.)} can be used to find the relations among the functions \(\varphi[A_\alpha](u, v)\), and it turns out that these are similar in kind to the relations among theta functions of \(\sigma\) variables.

\Head{\SecMark{F27-s6}{§ 6}§ 6.}
For \(\sigma = 0\), the group \(\mathfrak{P}\) of the \(2^\varrho\) characteristics \(P_\lambda\) is a \emph{Göpel} group. If we set
\[\sum\sqrt{P_\lambda}\vartheta[AP_\lambda](u, v) = \varphi(u, v),\]
then by \Go{en-F27-s4}{§ 4} there is a linear relation \(\varphi(u,\penalty300  v) = c\varphi(u,\penalty300  v')\) between \(\varphi(u, v)\) and \(\varphi(u, v')\), where \(c\) is independent of \(u\), and hence (cf. \emph{T.} p. 200)
\[\varphi(u, v)\varphi(u', v') = \varphi(u, v')\varphi(u', v). \tag{1.}\]

For \(\sigma = 1\), we can always choose for the group \(\mathfrak{P}\) of the \(2^{\varrho-1} = n\) characteristics \(P_\lambda\), by \Go{en-F27-s3}{§ 3}, a characteristic \(A\), and only one mod. \(\mathfrak{P}\), such that the \(n\) characteristics \(AP_\lambda\) are all odd (cf. \emph{T.} p. 196). Then if we set
\[\varphi(u, v) = \sum\sqrt{P_\lambda}\vartheta[AP_\lambda](u, v) = -\varphi(v, u),\]
there is by \Go{en-F27-s4}{§ 4} a linear relation among the three functions \(\varphi(u, v)\), \(\varphi(u, v')\), and \(\varphi(u, v'')\) whose coefficients are independent of \(u\). We find their ratios by setting \(u = v\), \(v'\), \(v''\) in turn, and so get the formula\FA{q-F27-6-2}
\[\varphi(u, v)\varphi(v', v'')+\varphi(u, v')\varphi(v'', v)+\varphi(u, v'')\varphi(v, v') = 0. \tag{2.}\]

If we give the \(\sqrt{P_\lambda}\) all possible values in this equation and sum the relations so formed, we find, by \emph{T.} p. 200,
\[\left\{ \begin{aligned} \sum\limits_{\lambda}(P_\lambda)[& \vartheta[AP_\lambda](u+v)(u-v)(v'+v'')(v'-v'') \\ {}+{} & \vartheta[AP_\lambda](u+v')(u-v')(v''+v)(v''-v) \\ {}+{} & \vartheta[AP_\lambda](u+v'')(u-v'')(v+v')(v-v')] = 0. \end{aligned} \right. \tag{3.}\]

For \(\sigma = 2\), there are six odd characteristics \(A_1\), \(\ldots\) \(A_6\) distinct mod. \(\mathfrak{P}\), for each of which the \(n = 2^{\varrho-2}\) equivalent characteristics \NFolio{F27}{97}\(A_\alpha P_\lambda\) are also all odd (\Go{en-F27-s3}{§ 3}). The sum of any three distinct ones is even, and the sum of all six is equivalent to \(O\). If\FA{q-F27-6-4}
\[A = A_1A_2A_3 \equiv A_4A_5A_6, \tag{4.}\]
then \(AP_\lambda\), \(A_1P_\lambda\), \(A_2P_\lambda\), \(A_3P_\lambda\) form a complete system of rank \(\varrho\), and \(AP_\lambda\), \(A_4P_\lambda\), \(A_5P_\lambda\), \(A_6P_\lambda\) form an adjoint system. Therefore, by formula \Go{en-q-F27-5-3}{(3.)} of \Go{en-F27-s5}{§ 5},
\[\begin{aligned} & \sideset{}{_0^3}\sum\limits_{\alpha}(AA_\alpha)\varphi[A_\alpha](u, v)\varphi[A_\alpha](u', v') \\ = {} & \varphi[A](u, v')\varphi[A](u', v)+\sideset{}{_4^6}\sum\limits_{\alpha}(AA_\alpha)\varphi[A_\alpha](u, v')\varphi[A_\alpha](u', v). \end{aligned}\]
If we set \(v = u'\), the functions \(\varphi[A_\alpha](u', v)\) (\(\alpha = 4,\penalty300  5,\penalty300  6\)) vanish, and we get (with a change of notation)\FA{q-F27-6-5}
\[\varphi[A](w, w)\varphi[A](u, v) = \sideset{}{_0^3}\sum\limits_{\alpha}(A, A_\alpha)\varphi[A_\alpha](u, w)\varphi[A_\alpha](v, w). \tag{5.}\]
To construct a system of characteristics of the kind assumed here, take an arbitrary fundamental system of \(2\varrho+2\) characteristics \(H_1\), \(\ldots\) \(H_6\), \(R_1\), \(\ldots\) \(R_{\varrho-2}\), \(S_1\), \(\ldots\) \(S_{\varrho-2}\) and denote the sum of all its odd characteristics by \(K\). If \(R_\lambda S_\lambda = P_\lambda\), form the group \(\mathfrak{P}\) with basis \(P_1\), \(\ldots\) \(P_{\varrho-2}\). If we then set \(KR_1 \ldots R_{\varrho-2} = G\), the \(GH_\alpha = A_\alpha\) are six odd characteristics, and the sums of any three of them, which I will call \(A_7\), \(A_8\), \(\ldots\) \(A_{16}\), are the ten corresponding even characteristics.

For \(\varrho = 2\), formula \Go{en-q-F27-6-5}{(5.)} becomes \emph{Weierstrass}'s well-known addition theorem for hyperelliptic functions (\emph{Königsberger}, this Journal, vol. 64, p. 27). If we choose in it the other three odd characteristics \(A_4\), \(A_5\), \(A_6\) in place of \(A_1\), \(A_2\), \(A_3\), then by \Go{en-q-F27-6-4}{(4.)} the characteristic \(A\) remains unchanged. We can therefore eliminate the difference
\[\varphi[A](w, w)\varphi[A](u, v)-\varphi[A](u, w)\varphi[A](v, w)\]
from the two formulas and get
\[\sideset{}{_1^3}\sum\limits_{\alpha}(A, A_\alpha)\varphi[A_\alpha](u, w)\varphi[A_\alpha](v, w) = \sideset{}{_4^6}\sum\limits_{\alpha}(A, A_\alpha)\varphi[A_\alpha](u, w)\varphi[A_\alpha](v, w).\]
From the equation
\[(A_\alpha, A_\beta, A_\gamma) = (A_\alpha, A_\beta)(A_\alpha, A_\gamma)(A_\beta, A_\gamma) = -1\]
it follows that
\[(A, A_2) = -(A, A_1)(A_1, A_2), \quad (A, A_4) = (A, A_1)(A_1, A_4).\]
We can thus put the formula above \NFolio{F27}{98}in the form\FA{q-F27-6-6}
\[\sideset{}{_1^6}\sum\limits_{\alpha}\varepsilon_\alpha\varphi[A_\alpha](u, w)\varphi[A_\alpha](v, w) = 0,\tag{6.}\]
where the ratios of the quantities \(\varepsilon_\alpha\) are determined by the equations
\[\varepsilon_\alpha^2 = 1, \quad \varepsilon_\alpha\varepsilon_\beta = -(A_\alpha A_\beta) \qquad (\alpha \neq \beta).\tag{7.}\]
This relation follows even more simply from formula \Go{en-q-F27-5-4}{(4.)} of \Go{en-F27-s5}{§ 5},
\[4\varphi[A_1](u, v)\varphi[A_1](u', v') = \sideset{}{_1^{16}}\sum\limits_{\alpha}(A_1A_\alpha)\varphi[A_\alpha](u, v')\varphi[A_\alpha](u', v).\]
If we interchange \(u'\) and \(v\) and subtract the new equation from the original one, the ten terms on the right in which \(A_\alpha\) is even cancel, and we get
\[\begin{aligned} & 2(\varphi[A_1](u, v)\varphi[A_1](u', v')-\varphi[A_1](u, u')\varphi[A_1](v, v')) \\ = {} & \sideset{}{_1^6}\sum\limits_{\alpha}(A_1A_\alpha)\varphi[A_\alpha](u, v')\varphi[A_\alpha](u', v). \end{aligned}\]
Setting \(v = v'\) here gives formula \Go{en-q-F27-6-6}{(6.)}. If we give the \(\sqrt{P_\lambda}\) all possible values and sum the resulting equations, we get the formula derived by Mr. \emph{Prym} (loc. cit. p. 106),
\[\sideset{}{_1^6}\sum\limits_{\alpha}\sideset{}{_0^{n-1}}\sum\limits_{\lambda}(\varepsilon_\alpha)(P_\lambda)\vartheta[A_\alpha P_\lambda](u, w)\vartheta[A_\alpha P_\lambda](v, w) = 0. \tag{8.}\]

For \(\sigma = 3\), \(\mathfrak{P}\) consists of \(2^{\varrho-3} = n\) characteristics. As at the end of \Go{en-F27-s3}{§ 3}, let \(A\), \(A_1\), \(\ldots\) \(A_7\) be a fundamental system of eight characteristics, and let \(G\) be the sum of all the odd ones among them. By \Go{en-F27-s4}{§ 4}, there is a linear relation among the nine functions \(\varphi[G](u, v)\), \(\varphi[A_\alpha](u, w)\),
\[c\varphi[G](u, v) = \sideset{}{_0^7}\sum\limits_{\alpha}c_\alpha\varphi[A_\alpha](u, w).\]
If we set \(u = w+GA_\beta\), all but one term on the right vanish, and taking into account the relations \((A_\beta, P_\lambda) = (P_\lambda)\) and \((G, P_\lambda) = (P_\lambda)\), we get
\[c(G, A_\beta)\varphi[A_\beta](v, w) = c_\beta\varphi[G](w, w),\]
and hence (\emph{T.} p. 218, \Go{en-q-F27-6-6}{(6.)})\FA{q-F27-6-9}
\[\varphi[G](w, w)\varphi[G](u, v) = \sum\limits_{\alpha}(G, A_\alpha)\varphi[A_\alpha](u, w)\varphi[A_\alpha](v, w). \tag{9.}\]
Summing again over all values of the \(\sqrt{P_\lambda}\) gives (\emph{T.} p. 219, \Go{en-q-F27-6-9}{(9.)})\FA{q-F27-6-10}
\[\left\{ \begin{aligned} & \sum\limits_{\lambda}(P_\lambda)\vartheta[GP_\lambda](0)(2w)(u+v)(u-v) \\ = {} & \sum\limits_{\alpha, \lambda}(G, A_\alpha)(P_\lambda)\vartheta[A_\alpha P_\lambda](u+w)(u-w)(v+w)(v-w). \end{aligned} \right. \tag{10.}\]
To form the system of characteristics just considered, \NFolio{F27}{99}take (cf. \emph{Stahl}, this Journal, vol. 88) a fundamental system \(R_1\), \(\ldots\) \(R_{\varrho-3}\), \(S_1\), \(\ldots\) \(S_{\varrho-3}\), \(H_0\), \(H_1\), \(\ldots\) \(H_7\) in which \(K\) is the sum of all the odd characteristics, set \(R_\lambda S_\lambda = P_\lambda\), and choose \(P_1\), \(\ldots\) \(P_{\varrho-3}\) as a basis of the group \(\mathfrak{P}\). If then
\[KR_1 \ldots R_{\varrho-3} = G, \quad GH_0H_\lambda = A_\lambda,\]
the characteristics \(GP_\lambda\) are all even, the characteristics \(GA_\alpha A_\beta P_\lambda\) (\(\alpha \neq \beta\)) are all odd, and
\[(A_\alpha, P_\lambda) = (P_\lambda),\]
so all the conditions required above are satisfied.

Zurich, April 1883.

\UnitStart{F28}{1}{1884b. Theta Functions of Several Variables}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 96 (1884), pp.~100–122}
\NFolio{F28}{100}\ChapTitle{On Theta Functions of Several Variables}
\Center{(By Mr. \emph{G. Frobenius} in Zurich.)}
\ShortRule
As in my papers \emph{\Go{en-F21}{Ueber das Additionstheorem der Thetafunctionen mehrerer Variabeln}} (this Journal, vol. 89) and \emph{\Go{en-F27}{Ueber Gruppen von Thetacharakteristiken}} (this volume, p. 81), which for brevity I will cite below as \emph{T.} and \emph{U.}, I denote the system of the \(\varrho\) variables \(v^{(1)}\), \(v^{(2)}\), \(\ldots\) \(v^{(\varrho)}\) of a theta function by a single letter \(v\) and the system of half periods
\[\frac{1}{2}\mu_1+\frac{1}{2}\sum\limits_{\beta}\tau_{1\beta}\nu_\beta, \quad \frac{1}{2}\mu_2+\frac{1}{2}\sum\limits_{\beta}\tau_{2\beta}\nu_\beta, \quad \ldots \quad \frac{1}{2}\mu_\varrho+\frac{1}{2}\sum\limits_{\beta}\tau_{\varrho\beta}\nu_\beta\]
by a single letter \(R\). I also denote the characteristic corresponding to this system by
\[R = \begin{pmatrix} \nu_1 & \nu_2 & \ldots & \nu_\varrho \\ \mu_1 & \mu_2 & \ldots & \mu_\varrho \end{pmatrix},\]
so that
\[\vartheta[R](v) = \sum e^{2\pi i\sum(v^{(\alpha)}+\frac{1}{2}\mu_\alpha)(n_\alpha+\frac{1}{2}\nu_\alpha)+i\pi\sum\tau_{\alpha\beta}(n_\alpha+\frac{1}{2}\nu_\alpha)(n_\beta+\frac{1}{2}\nu_\beta)}.\]
If \(r = 2^\varrho\), if \(A\), \(B\), \(C\), \(\ldots\) are the \(r^2\) distinct characteristics, \(x_A\), \(x_B\), \(x_C\), \(\ldots\) the same number of parameters, and \(u_0\), \(\ldots\) \(u_{r-1}\), \(v_0\), \(\ldots\) \(v_{r-1}\) are \(2r\) independent systems of variables, then the determinant of the \(r^{\mathrm{th}}\) order
\[|\sum\limits_{R}x_R\vartheta[R](u_\alpha+v_\beta)\vartheta[R](u_\alpha-v_\beta)| \qquad (\alpha, \beta = 0, 1, \ldots r-1),\]
where \(R\) runs through all \(r^2\) characteristics, decomposes into two factors, one of which depends only on the variables \(u_\alpha\) and \(v_\beta\), and the other only on the variables \(x_R\). The latter is a homogeneous polynomial of the \(r^{\mathrm{th}}\) degree with integer coefficients in \(r^2\) variables \(x_R\), whose properties are most closely related to those of the characteristics. The study of this function is the main subject of the following paper.

\Head{\SecMark{F28-s1}{§ 1}§ 1.}
The number of linearly independent theta functions of the second degree in \(\varrho\) variables that are multiplied by the same exponential \NFolio{F28}{101}factors when their arguments are increased by simultaneous periods is
\[r = 2^\varrho. \tag{1.}\]
If, taking \(\vartheta(u)\) to be any one of the \(r^2\) theta functions of the first degree, we set
\[\vartheta(u+v)\vartheta(u-v) = \vartheta(u, v),\]
then whenever \(m > r\) there is at least one relation \(\sum c_\beta\vartheta(u, v_\beta) = 0\) among the \(m\) functions
\[\vartheta(u, v_\beta) \qquad (\beta = 0, 1, \ldots m-1)\]
whose coefficients \(c_\beta\) are independent of \(u\). Substituting for \(u\) in this relation the \(m\) systems of values \(u_0\), \(u_1\), \(\ldots\) \(u_{m-1}\) in turn gives \(m\) equations, from which we get, for the determinant of the \(m^{\mathrm{th}}\) order,\FA{q-F28-1-2}
\[|\vartheta(u_\alpha, v_\beta)| = 0 \qquad (\alpha, \beta = 0, 1, \ldots m-1; m > r).\tag{2.}\]
If \(\vartheta(u)\) is an odd function, then \(\vartheta(u,\penalty300  v) = -\vartheta(v,\penalty300  u)\). Consequently determinant \Go{en-q-F28-1-2}{(2.)} is alternating for \(u_\alpha = v_\alpha\), and if \(m\) is even it is therefore the square of a \emph{Pfaff}ian function. When \(t_{\alpha\beta} = -t_{\beta\alpha}\) and \(t_{\alpha\alpha} = 0\), I use \(|t_{\alpha\beta}|^{\frac{1}{2}}\) for that square root of the determinant of even order \(|t_{\alpha\beta}|\) in whose expansion the term \(t_{12}t_{34} \ldots t_{m-1,m}\) has coefficient \(+1\). Then
\[|\vartheta(u_\alpha, u_\beta)|^{\frac{1}{2}} = 0. \tag{3.}\]
This formula was given for the case \(m = r+2\) by Mr. \emph{Weierstrass} (Sitzungsber. d. Berl. Akad. 1882, p. 505).

The determinant of the \(r^{\mathrm{th}}\) order\FA{q-F28-1-4}
\[|\vartheta[A](u_\alpha, v_\beta)| \qquad (\alpha, \beta = 0, 1, \ldots r-1)\tag{4.}\]
is nonzero for indeterminate values of the \(2r\) systems of variables \(u_\alpha\), \(v_\beta\). To show this, I take \(r\) characteristics \(P_0\), \(P_1\), \(\ldots\) \(P_{r-1}\) forming a \emph{Göpel} group \(\mathfrak{P}\) (\emph{T.} \Go{en-F21-s2}{§ 2}), and set in that determinant
\[u_\alpha = u+P_\alpha, \quad v_\beta = v+P_\beta.\]
Then, apart from a nonvanishing exponential factor, it becomes\FA{q-F28-1-5}
\[\left|\binom{P_\alpha P_\beta}{P_\beta}\vartheta[AP_\alpha P_\beta](u, v)\right|.\tag{5.}\]
I define the roots \(\sqrt{P_\lambda}\) of the characters \((P_\lambda)\) in the same way as in \emph{T.} \Go{en-F21-s2}{§ 2}, p. 198, so that\FA{q-F28-1-6}
\[\sqrt{P_\alpha P_\beta} = \sqrt{P_\alpha}\sqrt{P_\beta}\binom{P_\alpha}{P_\beta}.\tag{6.}\]
If \(\varepsilon_\lambda = \pm 1\) (\(\lambda = 0,\penalty300  1,\penalty300  \ldots r-1\)) \NFolio{F28}{102}and
\[\varepsilon_\gamma = \varepsilon_\alpha\varepsilon_\beta, \quad \text{if} \quad P_\gamma = P_\alpha P_\beta,\tag{7.}\]
then \(\varepsilon_\lambda\sqrt{P_\lambda}\) represents all \(r\) systems of roots satisfying those conditions, provided \(\sqrt{P_\lambda}\) is one of them. But there are always \(r\) characteristics satisfying the \(r\) conditions \((P_\lambda, X) = \varepsilon_\lambda\), only \(\varrho\) of which are independent. They are formed from any one of them by adding all the characteristics of \(\mathfrak{P}\), or in other words they are equivalent to one another \(\pmod{\mathfrak{P}}\) (\emph{U.} \Go{en-F27-s1}{§ 1}). If \(Q_0\), \(Q_1\), \(\ldots\) \(Q_{r-1}\) are the \(r\) characteristics distinct \(\pmod{\mathfrak{P}}\), then
\[P_\lambda^{(\varkappa)} = (Q_\varkappa, P_\lambda)\sqrt{P_\lambda} \qquad (\lambda = 0, 1, \ldots r-1)\tag{8.}\]
represents, for the different values of \(\varkappa\), all \(r\) systems of roots. Since by \emph{T.} p. 201,
\[\sum\limits_{\alpha}(Q_\alpha, P_\varkappa P_\lambda) = r \quad \text{or} \quad 0\tag{9.}\]
according as \(P_\varkappa = P_\lambda\) or not, the determinant of the \(r^{\mathrm{th}}\) order \(|P_\lambda^{(\varkappa)}|\) is nonzero.

If we compose determinant \Go{en-q-F28-1-5}{(5.)} with it, we get the determinant of the \(r^{\mathrm{th}}\) order formed from the elements
\[\sum\binom{P_\lambda P_\beta}{P_\beta}P_\lambda^{(\alpha)}\vartheta[AP_\lambda P_\beta](u, v).\]
If we replace (cf. \emph{T.} p. 199) \(P_\lambda\) in this sum by \(P_\lambda P_\beta\), we find
\[P_\beta^{(\alpha)}\sum\limits_{\lambda}P_\lambda^{(\alpha)}\vartheta[AP_\lambda](u, v).\]
Hence that determinant is equal to
\[|P_\beta^{(\alpha)}| \ldotp \prod\limits_{\alpha}(\sum\limits_{\lambda}P_\lambda^{(\alpha)}\vartheta[AP_\lambda](u, v)),\]
and if, as in \emph{T.} p. 205, we denote by \(\mathrm{P}\) a product taken over the \(r\) different systems of values of the roots \(\sqrt{P_\lambda}\), it follows that\FA{q-F28-1-10}
\[\left|\binom{P_\alpha P_\beta}{P_\beta}\vartheta[AP_\alpha P_\beta](u, v)\right| = \mathrm{P}(\sum\limits_{\lambda}\sqrt{P_\lambda}\vartheta[AP_\lambda](u, v)). \tag{10.}\]
Now, since there is no relation among the \(r^2\) theta functions of the first degree,
\[\sum\sqrt{P_\lambda}\vartheta[AP_\lambda](u, v)\]
is nonzero for indeterminate values \(u\), \(v\) (\emph{T.} p. 199), even when the parameters \(\tau_{\alpha\beta}\) have any fixed \emph{finite} values. Furthermore, even for \(u = v\) the expression
\[\sum\sqrt{P_\lambda}\vartheta[AP_\lambda](u, u)\]
\NFolio{F28}{103}is nonzero, since the quantities \(\vartheta[AP_\lambda](0)\) cannot all vanish (for indeterminate values of the parameters \(\tau_{\alpha\beta}\)) (\emph{T.} p. 196). It follows that not only determinant \Go{en-q-F28-1-4}{(4.)} but also the more special determinants
\[|\vartheta[A](u_\alpha, u_\beta)| \quad \text{and} \quad |\vartheta[AP_\alpha](u, v_\beta)|\]
are nonzero.

Consequently the \(r\) functions \(\vartheta[A](u, v_\beta)\) of the variable \(u\) are independent of one another for arbitrary values of the constants \(v\), \(v_1\), \(\ldots\) \(v_{r-1}\), and so any other theta function of the second degree \(\varphi(u)\) can be put in the form
\[\varphi(u) = \sum c_\beta\vartheta[A](u, v_\beta).\]
If it is to vanish at the values \(u = u_1\), \(u_2\), \(\ldots\) \(u_{r-1}\), then we must have
\[\sum\limits_{\beta}c_\beta\vartheta[A](u_\alpha, v_\beta) = 0,\]
and hence
\[\varphi(u) = c|\vartheta[A](u_\alpha, v_\beta)|,\]
where \(c\) is independent of \(u\). If \(C\) is an odd characteristic, then the \emph{Pfaff}ian function
\[|\vartheta[C](u_\alpha, u_\beta)|^{\frac{1}{2}}\]
is a function of this kind. Hence the quotient
\[|\vartheta[C](u_\alpha, v_\beta)| : |\vartheta[C](u_\alpha, u_\beta)|^{\frac{1}{2}}\]
is independent of \(u\). But it follows in the same way that it is also independent of \(u_1\), \(u_2\), \(\ldots\) \(u_{r-1}\). To determine it, we may therefore set \(u = v\), \(\ldots\) \(u_{r-1} = v_{r-1}\), and so get the formula
\[|\vartheta[C](u_\alpha, v_\beta)| = |\vartheta[C](u_\alpha, u_\beta)|^{\frac{1}{2}} \ldotp |\vartheta[C](v_\alpha, v_\beta)|^{\frac{1}{2}}. \tag{11.}\]

If we increase all the arguments \(u_\alpha\) by the same half period \(AC\), we get
\[|\vartheta[A](u_\alpha, v_\beta)| = (A, C)^{\frac{r}{2}}|\vartheta[C](u_\alpha, u_\beta)|^{\frac{1}{2}} \ldotp |\vartheta[C](v_\alpha, v_\beta)|^{\frac{1}{2}}.\]
Hence if \(\varrho > 1\),\FA{q-F28-1-12}
\[|\vartheta[A](u_\alpha, v_\beta)| = |\vartheta[B](u_\alpha, v_\beta)| \qquad (\varrho > 1)\tag{12.}\]
has the same value for all characteristics. For \(\varrho = 1\), on the other hand, applying the formula above twice gives\FA{q-F28-1-13}
\[|\vartheta[A](u_\alpha, v_\beta)| = -(AB)|\vartheta[B](u_\alpha, v_\beta)| \qquad (\varrho = 1),\tag{13.}\]
provided that \(A\) and \(B\) are distinct. A further consequence of relations \Go{en-q-F28-1-10}{(10.)} and \Go{en-q-F28-1-12}{(12.)} is that \NFolio{F28}{104}the expression
\[\mathrm{P}(\sum\limits_{\lambda}\sqrt{P_\lambda}\vartheta[AP_\lambda](u, v)) = \mathrm{P}(\sum\limits_{\lambda}\sqrt{P_\lambda}\vartheta[BP_\lambda](u, v))\tag{14.}\]
is independent of the characteristic \(A\).

\Head{\SecMark{F28-s2}{§ 2}§ 2.}
If \(A\), \(B\), \(C\), \(\ldots\) is a given system of characteristics, \(R\) is any one of them, and \(x_A\), \(x_B\), \(x_C\), \(\ldots\) are independent variables, then as above we find for the determinant
\[|\sum\limits_{R}x_R\vartheta[R](u_\alpha, v_\beta)| = 0\tag{1.}\]
if its order is \(> r\). On the other hand, the determinant of the \(r^{\mathrm{th}}\) order\FA{q-F28-2-2}
\[|\sum\limits_{R}x_R\vartheta[R](u_\alpha, v_\beta)| \qquad (\alpha, \beta = 0, 1, \ldots r-1)\tag{2.}\]
is a theta function of the second degree in \(u\) that vanishes for \(u = u_1\), \(u_2\), \(\ldots\) \(u_{r-1}\). Hence the quotient
\[|\sum x_R\vartheta[R](u_\alpha, v_\beta)| : |\vartheta[A](u_\alpha, v_\beta)|\]
is independent of \(u\), and likewise of \(u_1\), \(\ldots\) \(u_{r-1}\), \(v\), \(v_1\), \(\ldots\) \(v_{r-1}\). Thus expression \Go{en-q-F28-2-2}{(2.)} decomposes into three factors, of which one contains only the variables \(u_\alpha\), another only the variables \(v_\beta\), and the third only the variables \(x_R\). I denote the last by \(F(x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \ldots)\), or simply by \(F[x_R]\). If \(R\) runs through all \(r^2\) characteristics, \(F\) is a homogeneous polynomial of the \(r^{\mathrm{th}}\) degree in \(r^2\) variables \(x_R\), and from this general form we get all the special functions \(F\) by setting some of the variables equal to zero.

Since the function\FA{q-F28-2-3}
\[F[x_R] = |\sum\limits_{R}x_R\vartheta[R](u_\alpha, v_\beta)| : |\vartheta[A](u_\alpha, v_\beta)|\tag{3.}\]
is independent of the variables \(u_\alpha\) and \(v_\beta\), we may interchange \(u_\alpha\) and \(v_\alpha\) (\(\alpha = 0,\penalty300  1,\penalty300  \ldots r-1\)). If we also interchange the rows and columns in the determinants, we find, since
\[\vartheta[R](v, u) = (R)\vartheta[R](u, v),\]
that
\[F[x_R] = F[(R)x_R]. \tag{4.}\]
Thus if \(kx_Ax_Bx_C \ldots\) is any term of \(F\), then
\[(A)(B)(C) \ldots = 1\]
must hold. Increasing all the variables \(u_\alpha\), \(v_\beta\) in \Go{en-q-F28-2-3}{(3.)} by the half period \(L\) \NFolio{F28}{105}gives
\[F[x_R] = |\sum x_R(L, R)\vartheta[R](u_\alpha, v_\beta)| : |\vartheta[A](u_\alpha, v_\beta)|,\]
and hence
\[F[x_R] = F[(L, R)x_R].\]
Thus if \(kx_Ax_Bx_C \ldots\) is any term of \(F\), then \((L, ABC \ldots) = 1\). But this equation can hold for every characteristic \(L\) (\emph{T.} p. 191) only if \(ABC \ldots = O\).

I. \emph{In every term of \(F[x_R]\), the sum of the characteristics that serve as indices of the variables is equal to \(O\), and the product of their characters is equal to \(+1\).}

If, therefore, \(\varepsilon_A\varepsilon_B\varepsilon_C \ldots = 1\) whenever \(ABC \ldots = O\), then
\[F[x_R] = F[\varepsilon_Rx_R].\]
These conditions are satisfied by \(\varepsilon_R = \binom{L}{R}\) or \(\binom{R}{L}\). For \(\varrho = 1\), \(F\) is a quadratic function of four variables \(x_A\), \(x_B\), \(x_C\), \(x_D\), which by the last theorem cannot contain the products \(x_Rx_S\). The square terms \(x_R^2\) follow from formula \Go{en-q-F28-1-13}{(13.)} of \Go{en-F28-s1}{§ 1}, and hence
\[F[x_R] = x_A^2-(AB)x_B^2-(AC)x_C^2-(AD)x_D^2 \qquad (\varrho = 1). \tag{5.}\]
In this case the sign of the function \(F\) defined by equation \Go{en-q-F28-2-3}{(3.)} depends on the choice of the characteristic \(A\). But if \(\varrho > 1\), as will always be assumed from now on, then by formula \Go{en-q-F28-1-12}{(12.)} of \Go{en-F28-s1}{§ 1}, \(F\) is also independent of the choice of \(A\).

If we increase all the variables \(u_\alpha\) in equation \Go{en-q-F28-2-3}{(3.)} by the same half period \(A\), we get
\[F[x_R] = \left|\sum x_R\binom{A}{R}\vartheta[AR](u_\alpha, v_\beta)\right| : \left|\vartheta[O](u_\alpha, v_\beta)\right|.\]
Thus by formula \Go{en-q-F28-1-12}{(12.)} of \Go{en-F28-s1}{§ 1}, and since \(F\) remains unchanged when we replace \(x_R\) by \(\binom{A}{R}x_R\),
\[F[x_R] = |\sum x_{AR}\vartheta[R](u_\alpha, v_\beta)| : |\vartheta[A](u_\alpha, v_\beta)|,\]
and consequently\FA{q-F28-2-6}
\[F[x_R] = F[x_{AR}]. \tag{6.}\]

\Head{\SecMark{F28-s3}{§ 3}§ 3.}
We first consider the case in which \(R\) runs not through all \(r^2\) characteristics, but only through a \emph{complete system} \(\mathfrak{A}\) (\emph{U.} \Go{en-F27-s1}{§ 1}) of \(r\) characteristics \(A\), \(A_1\), \(\ldots\) \(A_{r-1}\). If \(AA_\lambda = Q_\lambda\) and we set \(v_\beta = v+Q_\beta\) in the equation
\[F[x_R] = |\sum\limits_{\lambda}x_{A_\lambda}\vartheta[A_\lambda](u_\alpha, v_\beta)| : |\vartheta[A](u_\alpha, v_\beta)|,\tag{1.}\]
\NFolio{F28}{106}we get
\[F = \left|\sum\limits_{\lambda}\binom{Q_\lambda}{Q_\beta}x_{AQ_\lambda}\vartheta[AQ_\lambda Q_\beta](u_\alpha, v)\right| : \left|\vartheta[A_\beta](u_\alpha, v)\right|.\]
It can be shown, though I will not go into it here, that there is no linear equation with constant coefficients among the \(r\) functions \(\vartheta[A_\beta](u, v)\) (\(\beta = 0,\penalty300  1,\penalty300  \ldots r-1\)) of the variable \(v\) (for indeterminate values of the parameters \(\tau_{\alpha\beta}\)), so that the determinant \(|\vartheta[A_\beta](u_\alpha, v)|\) is nonzero. I gave the proof above for the case that \(\mathfrak{A}\) is a \emph{Göpel} system, which is the one I chiefly need below.

The \(r\) characteristics \(Q_\lambda\) form a \emph{group}. So if we replace \(Q_\lambda\) by \(Q_\lambda Q_\beta\) in the determinant that forms the numerator of \(F\), this changes only the order of the terms in each sum. That determinant is therefore equal to
\[\left|\sum\limits_{\lambda}\binom{Q_\lambda Q_\beta}{Q_\beta}x_{AQ_\lambda Q_\beta}\vartheta[AQ_\lambda](u_\alpha, v)\right| = \left|\binom{Q_\alpha Q_\beta}{Q_\beta}x_{AQ_\alpha Q_\beta}\right|\left|\vartheta[A_\beta](u_\alpha, v)\right|,\]
and consequently\FA{q-F28-3-2}
\[F[x_R] = \left|\binom{Q_\alpha Q_\beta}{Q_\beta}x_{AQ_\alpha Q_\beta}\right|. \tag{2.}\]
In the special case in which the characteristics \(Q_\lambda = P_\lambda\) form a \emph{Göpel} group, composing the determinant \(|P_\beta^{(\alpha)}|\) defined in \Go{en-F28-s1}{§ 1} with \Go{en-q-F28-3-2}{(2.)} gives a determinant whose elements are equal to
\[\sum\limits_{\lambda}P_\lambda^{(\alpha)}\binom{P_\lambda P_\beta}{P_\beta}x_{AP_\lambda P_\beta},\]
or, on replacing \(P_\lambda\) by \(P_\lambda P_\beta\), to
\[P_\beta^{(\alpha)}\sum\limits_{\lambda}P_\lambda^{(\alpha)}x_{AP_\lambda}.\]
Hence\FA{q-F28-3-3}
\[F[x_R] = \mathrm{P}(\sum\limits_{\lambda}\sqrt{P_\lambda}x_{A_\lambda}). \tag{3.}\]
Setting some of the variables equal to zero shows that \(F[x_R]\) always decomposes into linear factors if every three of the characteristics through which \(R\) runs are syzygetic (\emph{U.} \Go{en-F27-s1}{§ 1}).

If we set all the variables equal to zero except the two indexed by \(A\) and \(AP = B\), we get\FA{q-F28-3-4}
\[F(x_A, x_B) = (x_A^2-(AB)x_B^2)^{\frac{r}{2}}. \tag{4.}\]
In this formula \(A\) and \(B\) are two entirely arbitrary (distinct) characteristics. For \(v_\alpha = u_\alpha\) we \NFolio{F28}{107}thus have
\[|x\vartheta[A](u_\alpha, u_\beta)+y\vartheta[B](u_\alpha, u_\beta)| = (x^2-(AB)y^2)^{\frac{r}{2}}|\vartheta[A](u_\alpha, u_\beta)|.\]
If \(A\) and \(B\) are both odd, the determinants on the two sides of this equation are alternating, so taking the square root gives
\[|x\vartheta[A](u_\alpha, u_\beta)+y\vartheta[B](u_\alpha, u_\beta)|^{\frac{1}{2}} = (x^2-(AB)y^2)^{\frac{r}{4}}|\vartheta[A](u_\alpha, u_\beta)|^{\frac{1}{2}}.\]
We determine the sign by comparing the coefficients of \(x^{\frac{r}{2}}\). By comparing the coefficients of \(y^{\frac{r}{2}}\), we find that if \(\varrho > 2\), the \emph{Pfaff}ian function\FA{q-F28-3-5}
\[|\vartheta[A](u_\alpha, u_\beta)|^{\frac{1}{2}} = |\vartheta[B](u_\alpha, u_\beta)|^{\frac{1}{2}} \qquad (\varrho > 2)\tag{5.}\]
has the same value for all odd characteristics. On the other hand,
\[|\vartheta[A](u_\alpha, u_\beta)|^{\frac{1}{2}} = -(AB)|\vartheta[B](u_\alpha, u_\beta)|^{\frac{1}{2}} \qquad (\varrho = 2),\tag{6.}\]
or, put another way:

II. \emph{If \(A_\alpha\) (\(\alpha = 0,\penalty300  1,\penalty300  \ldots 5\)) are the six odd characteristics for \(\varrho = 2\), we can determine the ratios of the six numbers \(\varepsilon_\alpha\) so that}
\[\varepsilon_\alpha^2 = 1, \quad \varepsilon_\alpha\varepsilon_\beta = -(A_\alpha A_\beta) \qquad (\alpha \neq \beta).\]
\emph{Then the expression}
\[\begin{aligned} \varepsilon_\alpha(& \vartheta[A_\alpha](u+u')(u-u')(u''+u''')(u''-u''') \\ {}+{} & \vartheta[A_\alpha](u+u'')(u-u'')(u'''+u')(u'''-u') \\ {}+{} & \vartheta[A_\alpha](u+u''')(u-u''')(u'+u'')(u'-u''))\end{aligned}\]
\emph{has the same value for all six odd characteristics.}

If for \(\varrho = 2\) the characteristic \(R\) runs through all characteristics, then in the function \(F[x_R]\) the term \(x_R^4\) has coefficient 1 by \Go{en-q-F28-1-12}{(12.)} of \Go{en-F28-s1}{§ 1}, the term \(x_R^2x_S^2\), if \(R\) and \(S\) are distinct, has coefficient \(-2(RS)\) by \Go{en-q-F28-3-4}{(4.)}, and the term \(x_Rx_Sx_Tx_{RST}\), if \(R\), \(S\), \(T\) are three distinct syzygetic characteristics, has by \Go{en-q-F28-3-3}{(3.)} the coefficient
\[8\binom{R}{S}\binom{S}{T}\binom{T}{R}(RST).\]
But by Theorem I., the only terms that occur in \(F\) are of one of the three forms \(x_R^4\), \(x_R^2x_S^2\), and \(x_Rx_Sx_Tx_{RST}\), and in the last form
\[(R)(S)(T)(RST) = 1 \quad \text{or} \quad (R, S, T) = +1,\]
that is, \(R\), \(S\), \(T\) are syzygetic. Hence\FA{q-F28-3-7}
\[F[x_R] = \sum x_R^4-2\sum(RS)x_R^2x_S^2+8\sum\binom{R}{S}\binom{S}{T}\binom{T}{R}(RST)x_Rx_Sx_Tx_{RST} \qquad (\varrho = 2). \tag{7.}\]

\NFolio{F28}{108}\Head{\SecMark{F28-s4}{§ 4}§ 4.}
If \(R\) runs through all \(r^2\) characteristics, then up to a factor independent of the variables \(x_R\), \(F[x_R]\) equals the determinant of the \(r^{\mathrm{th}}\) order
\[|\sum\limits_{R}x_R\vartheta[R](u_\xi, v_\eta)| \qquad (\xi, \eta = 0, 1, \ldots r-1).\]
That factor must be chosen so that the coefficient of \(x_O^r\) in \(F\) is 1. If \(P_0\), \(P_1\), \(\ldots\) \(P_{r-1}\) form a \emph{Göpel} group \(\mathfrak{P}\) and \(Q_0\), \(Q_1\), \(\ldots\) \(Q_{r-1}\) are \(r\) characteristics distinct \(\pmod{\mathfrak{P}}\), then every characteristic \(R\) can be put in the form \(P_\lambda Q_\gamma\) (\(\lambda,\penalty300  \gamma = 0,\penalty300  1,\penalty300  \ldots r-1\)), and in just one way. Thus
\[\sum\limits_{R}x_R\vartheta[R](u, v) = \sum\limits_{\lambda, \gamma}x_{P_\lambda Q_\gamma}\vartheta[P_\lambda Q_\gamma](u, v).\]
Now\FA{q-F28-4-1}
\[\sum\limits_{\alpha}(Q_\alpha, P_\varkappa P_\lambda) = r \quad \text{or} \quad 0, \tag{1.}\]
according as \(\varkappa = \lambda\) or not (\emph{T.} p. 201), and consequently
\[r\sum\limits_{\lambda, \gamma}x_{P_\lambda Q_\gamma}\vartheta[P_\lambda Q_\gamma](u, v) = \sum\limits_{\varkappa, \lambda, \gamma}x_{P_\lambda Q_\gamma}\vartheta[P_\varkappa Q_\gamma](u, v)\left(\sum\limits_{\alpha}(Q_\alpha, P_\varkappa P_\lambda)\binom{P_\varkappa P_\lambda}{Q_\gamma}(P_\lambda)\sqrt{P_\varkappa}\sqrt{P_\lambda}\right).\]
The sum \(Q_\gamma Q_\alpha\) can be put in the form \(Q_\beta P'_\beta\), where \(P'_\beta\) is contained in the group \(\mathfrak{P}\), and when we give the index \(\gamma\) the values from 0 to \(r-1\) (for a fixed value of \(\alpha\)), \(\beta\) runs through the same values, only in a different order. \(P'_0\), \(P'_1\), \(\ldots\) \(P'_{r-1}\) are some \(r\) characteristics, distinct or equal, from the group \(\mathfrak{P}\). I now use \(\beta\) as a new summation index in place of \(\gamma\) in the sum above, setting \(Q_\gamma = Q_\alpha Q_\beta P'_\beta\). The sum then becomes
\[\sum\limits_{\varkappa, \lambda, \alpha, \beta}\binom{Q_\alpha}{P_\varkappa P_\lambda}\binom{P_\varkappa P_\lambda}{Q_\beta P'_\beta}(P_\lambda)\sqrt{P_\varkappa}\sqrt{P_\lambda}x_{P_\lambda P'_\beta Q_\alpha Q_\beta}\vartheta[P_\varkappa P'_\beta Q_\alpha Q_\beta](u, v),\]
or, if we replace \(P_\varkappa\) by \(P_\varkappa P'_\beta\) and \(P_\lambda\) by \(P_\lambda P'_\beta\),
\[\sum\limits_{\varkappa, \lambda, \alpha, \beta}\binom{Q_\alpha}{P_\varkappa P_\lambda}\binom{P_\varkappa P_\lambda}{Q_\beta}(P_\lambda)\sqrt{P_\varkappa}\sqrt{P_\lambda}x_{P_\lambda Q_\alpha Q_\beta}\vartheta[P_\varkappa Q_\alpha Q_\beta](u, v).\]

If we therefore set
\[\binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\lambda}\binom{Q_\alpha}{P_\lambda}\binom{P_\lambda}{Q_\beta}(P_\lambda)\sqrt{P_\lambda}x_{P_\lambda Q_\alpha Q_\beta} = X_{\alpha\beta},\]
then
\[\sum\limits_{R}x_R\vartheta[R](u, v) = \sum\limits_{\alpha, \beta}X_{\alpha\beta}\left(\sum\limits_{\varkappa}\binom{Q_\alpha}{P_\varkappa}\binom{P_\varkappa Q_\alpha Q_\beta}{Q_\beta}\sqrt{P_\varkappa}\vartheta[P_\varkappa Q_\alpha Q_\beta](u, v)\right).\]
But now (\emph{T.} \NFolio{F28}{109}p. 200)\FA{q-F28-4-2}
\[\left\{ \begin{aligned} & (\sum\sqrt{P_\varkappa}\vartheta[P_\varkappa](u, v))(\sum\sqrt{P_\varkappa}\vartheta[P_\varkappa](a, b)) \\ = {} & (\sum\sqrt{P_\varkappa}\vartheta[P_\varkappa](u, b))(\sum\sqrt{P_\varkappa}\vartheta[P_\varkappa](a, v)). \end{aligned} \right. \tag{2.}\]
Increasing \(u\) by \(Q_\alpha\) and \(v\) by \(Q_\beta\) in this equation gives
\[\left\{ \begin{aligned} & \left(\sum\limits_{\varkappa}\binom{Q_\alpha}{P_\varkappa}\binom{P_\varkappa Q_\alpha Q_\beta}{Q_\beta}\sqrt{P_\varkappa}\vartheta[P_\varkappa Q_\alpha Q_\beta](u, v)\right)(\sum\limits_{\varkappa}\sqrt{P_\varkappa}\vartheta[P_\varkappa](a, b)) \\ = {} & \left(\sum\limits_{\varkappa}\binom{Q_\alpha}{P_\varkappa}\sqrt{P_\varkappa}\vartheta[P_\varkappa Q_\alpha](u, b)\right)\left(\sum\limits_{\varkappa}\binom{P_\varkappa Q_\beta}{Q_\beta}\sqrt{P_\varkappa}\vartheta[P_\varkappa Q_\beta](a, v)\right), \end{aligned} \right. \tag{3.}\]
and consequently
\[\begin{aligned} & (\sum\sqrt{P_\varkappa}\vartheta[P_\varkappa](a, b))(\sum\limits_{R}x_R\vartheta[R](u_\xi, v_\eta)) \\ = {} & \sum\limits_{\alpha, \beta}\left(\sum\limits_{\varkappa}\binom{Q_\alpha}{P_\varkappa}\sqrt{P_\varkappa}\vartheta[P_\varkappa Q_\alpha](u_\xi, b)\right)X_{\alpha\beta}\left(\sum\limits_{\varkappa}\binom{P_\varkappa Q_\beta}{Q_\beta}\sqrt{P_\varkappa}\vartheta[P_\varkappa Q_\beta](a, v_\eta)\right), \end{aligned}\]
so by the multiplication theorem for determinants,
\[\begin{aligned} & (\sum\sqrt{P_\varkappa}\vartheta[P_\varkappa](a, b))^r|\sum\limits_{R}x_R\vartheta[R](u_\xi, v_\eta)| \\ = {} & \left|\sum\limits_{\varkappa}\binom{Q_\alpha}{P_\varkappa}\sqrt{P_\varkappa}\vartheta[P_\varkappa Q_\alpha](u_\beta, b)\right| \ldotp \left|X_{\alpha\beta}\right| \ldotp \left|\sum\limits_{\varkappa}\binom{P_\varkappa Q_\beta}{Q_\beta}\sqrt{P_\varkappa}\vartheta[P_\varkappa Q_\beta](a, v_\alpha)\right|. \end{aligned}\]
Hence, up to a constant factor, \(F = |X_{\alpha\beta}|\). If \(P_0 = O\), then \(P_\lambda Q_\alpha Q_\beta\) is equal to \(O\) if and only if \(\lambda = 0\) and \(\alpha = \beta\). The last equation is therefore exact, since \(x_O^r = \prod\limits_{\alpha}x_{P_0Q_\alpha Q_\alpha}\) occurs in the determinant with factor 1. In the formula we have found, we can give the roots \(\sqrt{P_\lambda}\) any values satisfying conditions \Go{en-q-F28-1-6}{(6.)} of \Go{en-F28-s1}{§ 1}, for example by replacing \(\sqrt{P_\lambda}\) by \((P_\lambda)\sqrt{P_\lambda}\). Thus, by equation \Go{en-q-F28-2-6}{(6.)} of \Go{en-F28-s2}{§ 2}, if \(A\) is any characteristic,\FA{q-F28-4-4}
\[F[x_R] = \left|\binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\lambda}\binom{Q_\alpha}{P_\lambda}\binom{P_\lambda}{Q_\beta}\sqrt{P_\lambda}x_{AP_\lambda Q_\alpha Q_\beta}\right| \qquad (\alpha, \beta = 0, 1, \ldots r-1). \tag{4.}\]

The coefficients of this function are polynomials with integer coefficients in \(\sqrt{P_1}\), \(\ldots\) \(\sqrt{P_\varrho}\) that remain unchanged when the signs of these roots are reversed, and are therefore integers. We reach the same result by taking \(P_0\), \(P_1\), \(\ldots\) \(P_{r-1}\) to be even, for example by choosing all the characteristics in which \(\mu_1\), \(\ldots\) \(\mu_\varrho\) vanish. Thus the coefficients of \(F\) are also independent of the parameters \(\tau_{\alpha\beta}\) (as can also be shown easily and directly using the second-order partial differential equations that the theta function satisfies). In particular, \(F\) remains unchanged if we replace the parameters \(\tau_{\alpha\beta}\) by other \NFolio{F28}{110}parameters \(\bar{\tau}_{\alpha\beta}\) that arise from them by a linear transformation. Combining this result with formula \Go{en-q-F28-2-6}{(6.)} of \Go{en-F28-s2}{§ 2} gives, by \emph{T.} p. 187 and \emph{U.} \Go{en-F27-s1}{§ 1}, the theorem:

III. \emph{If \(R\) runs through all \(r^2\) characteristics in the order \(R_0\), \(R_1\), \(R_2\), \(\ldots\) and \(S\) through the same characteristics in the order \(S_0\), \(S_1\), \(S_2\), \(\ldots\), and if these two systems of characteristics are equivalent when \(R_\alpha\) and \(S_\alpha\) are taken to correspond, then \(F[x_S] = F[\varepsilon_Rx_R]\), where \(\varepsilon_R\) is a fourth root of unity.}

By formula \Go{en-q-F28-4-4}{(4.)}, \(F = |X_{\alpha\beta}|\) if we set
\[X_{\alpha\beta} = \binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\lambda}\binom{Q_\alpha}{P_\lambda}\binom{P_\lambda}{Q_\beta}\sqrt{P_\lambda}x_{P_\lambda Q_\alpha Q_\beta}.\]
I will assume that the characteristics \(Q_\gamma\) form a group not only mod. \(\mathfrak{P}\) but also in their own right. If \(P_1\), \(\ldots\) \(P_\varrho\) is a basis of \(\mathfrak{P}\), and we choose \(Q_1\), \(\ldots\) \(Q_\varrho\) so that together with \(P_1\), \(\ldots\) \(P_\varrho\) they are \(2\varrho\) independent characteristics, then the combinations \(Q_0\), \(Q_1\), \(\ldots\) \(Q_{r-1}\) of those \(\varrho\) characteristics form a group of the required kind. Now let \(\mu\) and \(\nu\) be two fixed indices from 0 to \(r-1\). If we multiply the equation above by \(\binom{Q_\alpha Q_\beta}{Q_\beta}(Q_\alpha, P_\mu)\), then give the indices \(\alpha\), \(\beta\) all values satisfying the condition \(Q_\alpha Q_\beta = Q_\nu\), and add the \(r\) equations so formed, we find
\[\sum\binom{Q_\nu}{Q_\beta}(Q_\alpha, P_\mu)X_{\alpha\beta} = \sum\limits_{\lambda}\binom{P_\lambda}{Q_\nu}\sqrt{P_\lambda}x_{P_\lambda Q_\nu}(\sum\limits_{\alpha}(Q_\alpha, P_\lambda P_\mu)),\]
or by \Go{en-q-F28-4-1}{(1.)},
\[r\binom{P_\mu}{Q_\nu}\sqrt{P_\mu}x_{P_\mu Q_\nu} = \sum\binom{Q_\nu}{Q_\beta}(Q_\alpha, P_\mu)X_{\alpha\beta}.\]
Thus the variables \(x_R\) and \(X_{\alpha\beta}\) can be expressed linearly in terms of one another. Now, since the determinant \(|X_{\alpha\beta}|\) is indecomposable when its elements are independent variables, the function \(F[x_R]\) of the \(r^2\) variables \(x_R\) cannot be decomposed into factors either.

If \(R\) runs through only the odd characteristics and we set \(v_\alpha = u_\alpha\) in formula \Go{en-q-F28-2-3}{(3.)} of \Go{en-F28-s2}{§ 2}, we get
\[F[x_R] = |\sum\limits_{R}x_R\vartheta[R](u_\alpha, u_\beta)| : |\vartheta[C](u_\alpha, u_\beta)|.\]
If \(C\) is also odd, the numerator and denominator are alternating determinants, \NFolio{F28}{111}and hence
\[\sqrt{F[x_R]} = |\sum\limits_{R}x_R\vartheta[R](u_\alpha, u_\beta)|^{\frac{1}{2}} : |\vartheta[C](u_\alpha, u_\beta)|^{\frac{1}{2}}\tag{5.}\]
is a rational function of the variables \(x_R\), which I will denote by \(H[x_R]\). More generally, \(F[x_R]\) is the square of a rational function if there is a characteristic \(A\) for which the characteristics \(AR\) are all odd. For \(\varrho = 2\), using the notation of Theorem II., we get from \Go{en-q-F28-3-7}{(7.)} of \Go{en-F28-s3}{§ 3}
\[H[x_R] = \sum\varepsilon_Rx_R^2 = \pm(x_A^2-(AA_1)x_{A_1}^2-\cdots-(AA_5)x_{A_5}^2) \qquad (\varrho = 2), \tag{6.}\]
and the same formula holds if \(A\), \(A_1\), \(\ldots\) \(A_5\) form any fundamental system (\emph{T.} p. 209). If \(\varrho > 2\), then by \Go{en-q-F28-3-5}{(5.)} of \Go{en-F28-s3}{§ 3}, \(|\vartheta[C](u_\alpha, u_\beta)|^{\frac{1}{2}}\) has the same value for all odd characteristics, so we can fix the sign of \(H\) by stipulating that \(x_R^{\frac{r}{2}}\) has coefficient \(+1\) in this function. Increasing all the \(u_\alpha\) by the same half period \(L\), we find, as in \Go{en-F28-s2}{§ 2}, that if \(kx_Ax_Bx_C \ldots\) is any term of \(H\), then \(ABC \ldots = O\) must hold. For \(\varrho = 3\), therefore, \(H\) can contain only terms of one of the three forms \(x_R^4\), \(x_R^2x_S^2\), and \(x_Rx_Sx_Tx_{RST}\), and since \(R\), \(S\), \(T\), and \(RST\) are odd, in the last case \(R\), \(S\), \(T\) must be three syzygetic characteristics. The coefficients of these terms follow from formula \Go{en-q-F28-3-3}{(3.)} of \Go{en-F28-s3}{§ 3}, and hence
\[H[x_R] = \sum x_R^4-2\sum(RS)x_R^2x_S^2+8\sum\binom{R}{S}\binom{S}{T}\binom{T}{R}(RST)x_Rx_Sx_Tx_{RST} \qquad (\varrho = 3). \tag{7.}\]

To determine \(H\) in general, I set \(x_R = 0\) in formula \Go{en-q-F28-4-4}{(4.)} if \(R\) is even. I also choose \(A\) so that the characteristics \(AP_\lambda\) are all even (\emph{T.} p. 198). If then
\[X_{\alpha\beta} = \binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\lambda}\binom{Q_\alpha}{AP_\lambda}\binom{AP_\lambda}{Q_\beta}\sqrt{P_\lambda}x_{AP_\lambda Q_\alpha Q_\beta},\]
we have
\[X_{\beta\alpha} = \binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\lambda}\binom{Q_\alpha}{AP_\lambda}\binom{AP_\lambda}{Q_\beta}(AP_\lambda Q_\alpha Q_\beta)\sqrt{P_\lambda}x_{AP_\lambda Q_\alpha Q_\beta}.\]
Now if \(x_{AP_\lambda Q_\alpha Q_\beta}\) is nonzero, then \((AP_\lambda Q_\alpha Q_\beta) = -1\), and hence \(X_{\beta\alpha} = -X_{\alpha\beta}\). Consequently the determinant \(|X_{\alpha\beta}|\) is alternating, and
\[\sqrt{\prod(A, Q_\alpha)}H[x_R] = \left|\binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\lambda}\binom{Q_\alpha}{AP_\lambda}\binom{AP_\lambda}{Q_\beta}\sqrt{P_\lambda}x_{AP_\lambda Q_\alpha Q_\beta}\right|^{\frac{1}{2}}. \tag{8.}\]

\NFolio{F28}{112}\Head{\SecMark{F28-s5}{§ 5}§ 5.}
If
\[\begin{aligned} X_{\alpha\beta} &= \binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\varkappa}\binom{Q_\alpha}{P_\varkappa}\binom{P_\varkappa}{Q_\beta}(P_\varkappa)\sqrt{P_\varkappa}x_{P_\varkappa Q_\alpha Q_\beta}, \\ Y_{\alpha\beta} &= \binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\lambda}\binom{Q_\alpha}{P_\lambda}\binom{P_\lambda}{Q_\beta}\sqrt{P_\lambda}y_{P_\lambda Q_\alpha Q_\beta}, \end{aligned}\]
then
\[F[x_R] = |X_{\alpha\beta}|, \quad F[y_R] = |Y_{\alpha\beta}|.\]
Therefore
\[F[x_R] \ldotp F[y_R] = |Z_{\alpha\beta}|,\]
if we set
\[Z_{\alpha\beta} = \sum\limits_{\gamma}X_{\gamma\alpha}Y_{\gamma\beta} = \sum\limits_{\varkappa, \lambda, \gamma}\binom{Q_\gamma}{Q_\alpha Q_\beta P_\varkappa P_\lambda}\binom{Q_\alpha P_\varkappa}{Q_\alpha}\binom{Q_\beta P_\lambda}{Q_\beta}(P_\varkappa)\sqrt{P_\varkappa}\sqrt{P_\lambda}x_{P_\varkappa Q_\gamma Q_\alpha}y_{P_\lambda Q_\gamma Q_\beta}.\]
If we replace \(P_\lambda\) by \(P_\lambda P_\varkappa\), we get
\[Z_{\alpha\beta} = \sum\limits_{\varkappa, \lambda, \gamma}\binom{Q_\gamma}{Q_\alpha Q_\beta P_\lambda}\binom{Q_\alpha P_\varkappa}{Q_\alpha}\binom{Q_\beta P_\lambda P_\varkappa}{Q_\beta}\binom{P_\varkappa}{P_\lambda}\sqrt{P_\lambda}x_{P_\varkappa Q_\gamma Q_\alpha}y_{P_\varkappa P_\lambda Q_\gamma Q_\beta}.\]
If we further replace, as in \Go{en-F28-s4}{§ 4}, \(Q_\gamma\) by \(Q_\gamma Q_\alpha P'_\gamma\) and then \(P_\varkappa\) by \(P_\varkappa P'_\gamma\), we find
\[Z_{\alpha\beta} = \binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\lambda}\binom{Q_\alpha}{P_\lambda}\binom{P_\lambda}{Q_\beta}\sqrt{P_\lambda}z_{P_\lambda Q_\alpha Q_\beta},\]
where
\[z_{P_\lambda Q_\alpha Q_\beta} = \sum\limits_{\varkappa, \gamma}\binom{P_\varkappa Q_\gamma}{P_\lambda Q_\alpha Q_\beta}x_{P_\varkappa Q_\gamma}y_{P_\varkappa Q_\gamma P_\lambda Q_\alpha Q_\beta}.\]
From this it follows:

IV. \emph{If}
\[z_S = \sum\limits_{R}\binom{R}{S}x_Ry_{RS}, \tag{1.}\]
\emph{then}\FA{q-F28-5-2}
\[F[z_R] = F[x_R] \ldotp F[y_R]. \tag{2.}\]

If in particular \(x_R = y_R\), then
\[z_S = \sum\limits_{R}\binom{R}{S}x_Rx_{RS}.\]
Replacing \(R\) by \(RS\) and adding the new equation to the original one gives
\[2z_S = (1+(S))\sum\limits_{R}\binom{R}{S}x_Rx_{RS},\]
so \(z_S = 0\) if \(S\) is odd. Thus if \(S\) runs through only the even characteristics but \(R\) runs through all characteristics, \NFolio{F28}{113}then\FA{q-F28-5-3}
\[F[z_S] = F[x_R]^2, \quad \text{if} \quad z_S = \sum\limits_{R}\binom{R}{S}x_Rx_{RS}.\tag{3.}\]
If we know \(F[x_S]\), we can therefore use this formula to find the general function \(F[x_R]\).

Formulas \Go{en-q-F28-5-2}{(2.)} and \Go{en-q-F28-5-3}{(3.)} remain valid even if \(R\) and \(S\) run through only the characteristics of a given group \(\mathfrak{R}\). To see this, we need only set \(x_R\) and \(y_R\) equal to zero when \(R\) does not belong to the group \(\mathfrak{R}\) and bear in mind that if \(S\) is a characteristic of \(\mathfrak{R}\), then \(S\mathfrak{R} = \mathfrak{R}\), whereas if \(S\) is not contained in \(\mathfrak{R}\), the system \(S\mathfrak{R}\) has no characteristic in common with the group \(\mathfrak{R}\).

\Head{\SecMark{F28-s6}{§ 6}§ 6.}
Let a system \(\mathfrak{A}\) of characteristics \(A\), \(B\), \(C\), \(\ldots\) be given, any three of which are azygetic and thus satisfy the condition
\[(A, B, C) = (AB)(AC)(BC) = -1\]
(\emph{T.} p. 189; \emph{U.} \Go{en-F27-s1}{§ 1}). If \(\varepsilon_A = \pm 1\), and if, when \(B\) is distinct from \(A\), \(\varepsilon_B = -(AB)\varepsilon_A\), then \(\varepsilon_B\varepsilon_C = (AB)(AC) = -(BC)\). Thus in general, if \(A\) and \(B\) are any two distinct characteristics of \(\mathfrak{A}\),\FA{q-F28-6-1}
\[\varepsilon_A\varepsilon_A = 1, \quad \varepsilon_A\varepsilon_B = -(AB). \tag{1.}\]
If \(R\) does not belong to the system \(\mathfrak{A}\), let \(\varepsilon_R = 0\). To compute \(F(x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \ldots)\), I set \(x_R = 0\) in the formula
\[F[x_R] = \left|\binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\varkappa}\binom{Q_\alpha}{P_\varkappa}\binom{P_\varkappa}{Q_\beta}(P_\varkappa)\sqrt{P_\varkappa}x_{P_\varkappa Q_\alpha Q_\beta}\right|\]
if \(R\) is not contained in \(\mathfrak{A}\)\Fn{Giving \(\varkappa\) three distinct values in the expression \(P_\varkappa Q_\alpha Q_\beta\) gives three syzygetic characteristics. Hence no element of the determinant above consists of more than two terms, and, given \(A\), \(B\), \(C\), \(\ldots\), we can always choose the characteristics \(P_\lambda\) and \(Q_\gamma\) so that each element that does not vanish contains only one of the variables \(x_A\), \(x_B\), \(x_C\), \(\ldots\)\Rem{5}.}. Multiplying \(F\) by
\[G = \left|\binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\lambda}\binom{Q_\alpha}{P_\lambda}\binom{P_\lambda}{Q_\beta}\sqrt{P_\lambda}\varepsilon_{P_\lambda Q_\alpha Q_\beta}x_{P_\lambda Q_\alpha Q_\beta}\right|\]
gives \(F \ldotp G = |Z_{\alpha\beta}|\), where
\[Z_{\alpha\beta} = \sum\limits_{\varkappa, \lambda, \gamma}\binom{Q_\gamma}{Q_\alpha Q_\beta P_\varkappa P_\lambda}\binom{Q_\alpha P_\varkappa}{Q_\alpha}\binom{Q_\beta P_\lambda}{Q_\beta}(P_\varkappa)\sqrt{P_\varkappa}\sqrt{P_\lambda}\varepsilon_{P_\lambda Q_\gamma Q_\beta}x_{P_\varkappa Q_\gamma Q_\alpha}x_{P_\lambda Q_\gamma Q_\beta}.\]
\NFolio{F28}{114}As in \Go{en-F28-s4}{§ 4}, I assume that the characteristics \(Q_\gamma\) form a group on their own. If we then replace \(Q_\gamma\) by \(Q_\gamma Q_\alpha Q_\beta\), interchange \(\varkappa\) and \(\lambda\), and add the resulting expression for \(Z_{\alpha\beta}\) to the original one, we get
\[\Shrink{0.945}{\begin{aligned} 2Z_{\alpha\beta} = {} & \sum\limits_{\varkappa, \lambda, \gamma}\binom{Q_\gamma}{Q_\alpha Q_\beta P_\varkappa P_\lambda}\binom{Q_\alpha P_\varkappa}{Q_\alpha}\binom{Q_\beta P_\lambda}{Q_\beta}(P_\varkappa)\sqrt{P_\varkappa}\sqrt{P_\lambda}\varepsilon_{P_\lambda Q_\gamma Q_\beta}x_{P_\varkappa Q_\gamma Q_\alpha}x_{P_\lambda Q_\gamma Q_\beta} \\ & \cdot[1+(Q_\alpha Q_\beta P_\varkappa P_\lambda)\varepsilon_{P_\varkappa Q_\gamma Q_\alpha}\varepsilon_{P_\lambda Q_\gamma Q_\beta}]. \end{aligned}}\]
If either of the two characteristics \(P_\varkappa Q_\gamma Q_\alpha\) and \(P_\lambda Q_\gamma Q_\beta\) is not contained in \(\mathfrak{A}\), then \(x_{P_\varkappa Q_\gamma Q_\alpha}x_{P_\lambda Q_\gamma Q_\beta} = 0\). If, however, both belong to the system \(\mathfrak{A}\), then by \Go{en-q-F28-6-1}{(1.)}, \(1+(Q_\alpha Q_\beta P_\varkappa P_\lambda)\varepsilon_{P_\varkappa Q_\gamma Q_\alpha}\penalty200 \varepsilon_{P_\lambda Q_\gamma Q_\beta}\) has the value zero if they are distinct and the value 2 if they are equal. The latter case occurs only when \(\alpha = \beta\) and \(\varkappa = \lambda\). Thus if \(\alpha\) is distinct from \(\beta\), then \(Z_{\alpha\beta} = 0\). But if \(\alpha = \beta\), the only terms that remain in the sum \(2Z_{\alpha\alpha}\) are those in which \(\varkappa = \lambda\), and hence
\[Z_{\alpha\alpha} = \sum\limits_{R}\varepsilon_Rx_R^2 = Z.\]
Consequently \(FG = Z^r\), and therefore, since \(Z\) cannot be decomposed into factors and \(x_A^r\) has coefficient 1 in \(F\),
\[F[x_R] = (\sum\limits_{R}\varepsilon_Rx_R^2)^{\frac{r}{2}},\tag{2.}\]
or
\[F(x_A, x_B, x_C, \ldots) = (x_A^2-(AB)x_B^2-(AC)x_C^2-\cdots)^{\frac{r}{2}}. \tag{3.}\]
Conversely, if for some system \(\mathfrak{A}\) of characteristics \(F\) is a power of a quadratic function,
\[F = (\sum k_{AB}x_Ax_B)^{\frac{r}{2}},\]
then setting all but two variables equal to zero gives
\[F(x_A, x_B) = (k_{AA}x_A^2+k_{BB}x_B^2+2k_{AB}x_Ax_B)^{\frac{r}{2}},\]
so by \Go{en-q-F28-3-4}{(4.)} of \Go{en-F28-s3}{§ 3},
\[k_{AB} = 0 \quad \text{and} \quad k_{BB} = -(AB)k_{AA}.\]
If \(C\) is a third characteristic of \(\mathfrak{A}\), likewise
\[k_{CC} = -(BC)k_{BB} \quad \text{and} \quad k_{AA} = -(CA)k_{CC},\]
and hence
\[(BC)(CA)(AB) = -1.\]
Thus any three characteristics of \(\mathfrak{A}\) are azygetic.

\NFolio{F28}{115}If, on the other hand, \(F\) decomposes into linear factors for a system \(\mathfrak{A}\) of characteristics \(A\), \(B\), \(C\), \(\ldots\), then the function of three variables \(F(x_A,\penalty300  x_B,\penalty300  x_C)\) is also a product of linear factors. Hence \(A\), \(B\), \(C\) cannot be azygetic, since \(x_A^2-(AB)x_B^2-(AC)x_C^2\) is indecomposable. Together with formula \Go{en-q-F28-3-3}{(3.)} of \Go{en-F28-s3}{§ 3} this gives:

V. \emph{For \(F[x_R]\) to decompose into linear factors for a system of characteristics, it is necessary and sufficient that any three of the given characteristics be syzygetic.}

\emph{For \(F[x_R]\) to be a power of a quadratic function for a system of characteristics, it is necessary and sufficient that any three of the given characteristics be azygetic.}

\Head{\SecMark{F28-s7}{§ 7}§ 7.}
To study the function \(F\) further, we need to generalize the theory developed so far. If \(P_0\), \(P_1\), \(\ldots\) \(P_{n-1}\) form a group \(\mathfrak{P}\) of \(n = 2^\nu\) characteristics, any two of them syzygetic, and the roots \(\sqrt{P_\varkappa}\) are chosen in the same way as in \Go{en-F28-s1}{§ 1}, then (\emph{U.} \Go{en-F27-s4}{§ 4}) the function\FA{q-F28-7-1}
\[\varphi[A](u, v) = \sum\limits_{\varkappa}\binom{P_\varkappa}{A}\sqrt{P_\varkappa}\vartheta[AP_\varkappa](u, v)\tag{1.}\]
has the properties
\[\varphi[A](u+P_\lambda, v) = \chi_\lambda(u)(P_\lambda)\sqrt{P_\lambda}\varphi[A](u, v), \tag{2.}\]
and\FA{q-F28-7-3}
\[\varphi[A](u, v+P_\lambda) = \chi_\lambda(v)(A, P_\lambda)\sqrt{P_\lambda}\varphi[A](u, v), \tag{3.}\]
where
\[\chi_\lambda(u) = e^{-i\pi\sum\mu_\alpha\nu_\alpha-2\pi i\sum\nu_\alpha u_\alpha-\frac{i\pi}{2}\sum\tau_{\alpha\beta}\nu_\alpha\nu_\beta}\]
if
\[P_\lambda = \begin{pmatrix} \nu_1 \ldots \nu_\varrho \\ \mu_1 \ldots \mu_\varrho\end{pmatrix}.\]
If we set
\[\nu+\sigma = \varrho, \quad 2^\sigma = s, \tag{4.}\]
then there is a linear relation among any \(s+1\) theta functions of the second degree in \(u\) that change in the same way as \(\varphi[A](u, v)\) when the argument is increased by the half periods of the group \(\mathfrak{P}\). From this it \NFolio{F28}{116}follows, as in \Go{en-F28-s1}{§ 1}, that
\[|\varphi[A](u_\xi, v_\eta)| = 0 \qquad (\xi, \eta = 0, 1, \ldots m-1; m > s). \tag{5.}\]
If, however, \(m = s\), we can show as in \Go{en-F28-s1}{§ 1} that the determinant \(|\varphi[A](u_\xi, v_\eta)|\) is nonzero. If \(\sigma > 0\), we can choose (\emph{U.} \Go{en-F27-s3}{§ 3}) the characteristic \(C\) so that the \(n\) characteristics \(CP_\varkappa\) are all odd. We then get, as in \Go{en-F28-s1}{§ 1}, the formula
\[|\varphi[C](u_\xi, v_\eta)| = |\varphi[C](u_\xi, u_\eta)|^{\frac{1}{2}} \ldotp |\varphi[C](v_\xi, v_\eta)|^{\frac{1}{2}} \qquad (\xi, \eta = 0, 1, \ldots s-1). \tag{6.}\]
Increasing all the variables \(u_\xi\) by \(AC\) and replacing \(\sqrt{P_\varkappa}\) by \((AC, P_\varkappa)\sqrt{P_\varkappa}\) shows that the determinant of the \(s^{\mathrm{th}}\) order \(|\varphi[A](u_\xi, v_\eta)|\) decomposes into the product of a function of the variables \(u_\xi\) and a function of the variables \(v_\eta\). By formula \Go{en-q-F28-4-2}{(2.)} of \Go{en-F28-s4}{§ 4}, this theorem also holds for \(\sigma = 0\).

Let \(A\), \(B\), \(C\), \(\ldots\) be several characteristics, any two of which satisfy the conditions\FA{q-F28-7-7}
\[(A, P_\varkappa) = (B, P_\varkappa) \qquad (\varkappa = 0, 1, \ldots n-1).\tag{7.}\]
If \(R\) is any one of these characteristics, the quotient\FA{q-F28-7-8}
\[G[z_R] = |\sum\limits_{R}z_R\varphi[R](u_\xi, v_\eta)| : |\varphi[A](u_\xi, v_\eta)|\tag{8.}\]
is a polynomial of the \(s^{\mathrm{th}}\) degree in the variables \(z_A\), \(z_B\), \(z_C\), \(\ldots\) that is independent of the variables \(u_\xi\) and \(v_\eta\). (By formula \Go{en-q-F28-7-3}{(3.)}, conditions \Go{en-q-F28-7-7}{(7.)} are necessary. If they are not satisfied, that quotient is independent of the variables \(u_\xi\) alone, and not of the variables \(v_\eta\).)

If \(P_1\), \(\ldots\) \(P_\nu\) form a basis of \(\mathfrak{P}\), we can choose \(\sigma\) characteristics \(R_1\), \(\ldots\) \(R_\sigma\) so that together with the former they make up \(\nu+\sigma = \varrho\) independent characteristics, any two of which are syzygetic (\emph{T.} p. 193). If \(R_0\), \(R_1\), \(\ldots\) \(R_{s-1}\) are then the \(s\) combinations of \(R_1\), \(\ldots\) \(R_\sigma\), the \(r = ns\) characteristics \(P_\varkappa R_\lambda\) form a \emph{Göpel} group. If \(A\) is any characteristic, \(R\) in \Go{en-q-F28-7-8}{(8.)} runs through the characteristics \(AR_\lambda\) (which satisfy conditions \Go{en-q-F28-7-7}{(7.)}), and we set \(u_\xi = u+R_\xi\) in that formula, we get, as in \Go{en-F28-s3}{§ 3},
\[\begin{aligned} G &= \left|\sum\limits_{\lambda}\binom{R_\xi}{R_\lambda}z_{AR_\lambda}\varphi[AR_\lambda R_\xi](u, v_\eta)\right| : |\varphi[AR_\xi](u, v_\eta)| \\ &= \left|\sum\limits_{\lambda}\binom{R_\xi}{R_\lambda R_\xi}z_{AR_\lambda R_\xi}\varphi[AR_\lambda](u, v_\eta)\right| : |\varphi[AR_\xi](u, v_\eta)|, \end{aligned}\]
so
\[G[z_R] = \left|\binom{R_\alpha}{R_\alpha R_\beta}z_{AR_\alpha R_\beta}\right| = \mathrm{P}(\sum\limits_{\lambda}\sqrt{R_\lambda}z_{AR_\lambda}). \tag{9.}\]
\NFolio{F28}{117}Consequently, if we set all but two of the variables \(z_R\) equal to zero,
\[G(z_A, z_B) = (z_A^2-(AB)z_B^2)^{\frac{s}{2}}. \tag{10.}\]
In this formula \(A\) and \(B\) are any two characteristics satisfying conditions \Go{en-q-F28-7-7}{(7.)} whose sum is not contained in \(\mathfrak{P}\). Comparing the coefficients of \(z_B^s\) in this formula gives
\[|\varphi[A](u_\xi, v_\eta)| = |\varphi[B](u_\xi, v_\eta)| \qquad (\sigma > 1), \tag{11.}\]
but
\[|\varphi[A](u_\xi, v_\eta)| = -(AB)|\varphi[B](u_\xi, v_\eta)| \qquad (\sigma = 1). \tag{12.}\]

The \(n\) congruences\FA{q-F28-7-13}
\[|U, P_\varkappa| \equiv 0 \qquad (\varkappa = 0, 1, \ldots n-1), \tag{13.}\]
of which \(\nu\) are independent, have \(2^{2\varrho-\nu}\) solutions. These form a group \(\mathfrak{U}\), and \(2\varrho-\nu\) of them are independent. They include the \(\varrho\) characteristics \(P_1\), \(\ldots\) \(P_\nu\), \(R_1\), \(\ldots\) \(R_\sigma\), so there are another \(\varrho-\nu = \sigma\) solutions \(S_1\), \(\ldots\) \(S_\sigma\) that are independent of one another and of the former ones. If \(S_0\), \(S_1\), \(\ldots\) \(S_{s-1}\) are then the combinations of \(S_1\), \(\ldots\) \(S_\sigma\), each increased by an arbitrary one of the characteristics \(R_\lambda\), the expression
\[U = S_\alpha P_\varkappa R_\lambda \qquad (\alpha, \lambda = 0, 1, \ldots s-1; \varkappa = 0, 1, \ldots n-1)\]
represents all solutions of congruences \Go{en-q-F28-7-13}{(13.)}, and the \(s^2\) characteristics \(S_\alpha R_\lambda\) form a group \(\mathfrak{V}\). If \(V\) runs through this group, we are to determine the quotient of the two determinants of the \(s^{\mathrm{th}}\) order
\[G[z_V] = |\sum z_V\varphi[V](u_\xi, v_\eta)| : |\varphi[O](u_\xi, v_\eta)|.\tag{14.}\]
For this purpose I first compute the sum
\[f = \sum\limits_{\alpha}(S_\alpha, R_\lambda).\]
Since \((P_\beta R_\gamma, R_\lambda) = 1\), we have
\[rf = \sum\limits_{\alpha, \beta, \gamma}(S_\alpha P_\beta R_\gamma, R_\lambda) = \sum\limits_{U}(U, R_\lambda),\]
where \(U\) runs through all solutions of congruences \Go{en-q-F28-7-13}{(13.)}. Hence
\[rnf = \sum\limits_{T}(T, R_\lambda)(1+(T, P_1)) \ldots (1+(T, P_\nu)),\]
where \(T\) runs through all \(r^2\) characteristics. Expanding the product gives for any one of the partial sums
\[\sum\limits_{T}(T, R_\lambda P_\alpha P_\beta P_\gamma \ldots) = 0,\]
\NFolio{F28}{118}except when \(R_\lambda P_\alpha P_\beta P_\gamma \ldots = O\), in which case that sum equals \(r^2\). This happens only when \(R_\lambda = O\), since \(R_1\), \(\ldots\) \(R_\sigma\), \(P_1\), \(\ldots\) \(P_\nu\) are independent of one another and \(R_\lambda\) is a combination of \(R_1\), \(\ldots\) \(R_\sigma\). Thus in general \(f = 0\), but if \(R_\lambda = O\), then \(f = s\). Since the characteristics \(R_0\), \(R_1\), \(\ldots\) \(R_{s-1}\) form a group, it follows that\FA{q-F28-7-15}
\[\sum\limits_{\alpha}(S_\alpha, R_\varkappa R_\lambda) = s \quad \text{or} \quad 0 \tag{15.}\]
according as \(\varkappa = \lambda\) or not.

Furthermore, since the \(r\) characteristics \(P_\varkappa R_\lambda\) form a \emph{Göpel} group, we have by \Go{en-q-F28-4-2}{(2.)} of \Go{en-F28-s4}{§ 4},
\[\begin{aligned} & \left(\sum\limits_{\varkappa, \lambda}\binom{P_\varkappa}{R_\lambda}\sqrt{P_\varkappa}\sqrt{R_\lambda}\vartheta[P_\varkappa R_\lambda](u, v)\right)\left(\sum\limits_{\varkappa, \lambda}\binom{P_\varkappa}{R_\lambda}\sqrt{P_\varkappa}\sqrt{R_\lambda}\vartheta[P_\varkappa R_\lambda](a, b)\right) \\ = {} & \left(\sum\limits_{\varkappa, \lambda}\binom{P_\varkappa}{R_\lambda}\sqrt{P_\varkappa}\sqrt{R_\lambda}\vartheta[P_\varkappa R_\lambda](u, b)\right)\left(\sum\limits_{\varkappa, \lambda}\binom{P_\varkappa}{R_\lambda}\sqrt{P_\varkappa}\sqrt{R_\lambda}\vartheta[P_\varkappa R_\lambda](a, v)\right). \end{aligned}\]
Increasing \(u\) by \(S_\alpha\) and \(v\) by \(S_\beta\) gives
\[\Shrink{0.962}{\begin{aligned} & \left(\sum\limits_{\varkappa, \lambda}\binom{P_\varkappa}{R_\lambda}\binom{S_\alpha}{P_\varkappa R_\lambda}\binom{P_\varkappa R_\lambda S_\alpha S_\beta}{S_\beta}\sqrt{P_\varkappa}\sqrt{R_\lambda}\vartheta[P_\varkappa R_\lambda S_\alpha S_\beta](u, v)\right)\left(\sum\limits_{\varkappa, \lambda}\binom{P_\varkappa}{R_\lambda}\sqrt{P_\varkappa}\sqrt{R_\lambda}\vartheta[P_\varkappa R_\lambda](a, b)\right) \\ = {} & \left(\sum\limits_{\varkappa, \lambda}\binom{P_\varkappa}{R_\lambda}\binom{S_\alpha}{P_\varkappa R_\lambda}\sqrt{P_\varkappa}\sqrt{R_\lambda}\vartheta[P_\varkappa R_\lambda S_\alpha](u, b)\right)\left(\sum\limits_{\varkappa, \lambda}\binom{P_\varkappa}{R_\lambda}\binom{P_\varkappa R_\lambda S_\beta}{S_\beta}\sqrt{P_\varkappa}\sqrt{R_\lambda}\vartheta[P_\varkappa R_\lambda S_\beta](a, v)\right),\end{aligned}}\]
and hence\FA{q-F28-7-16}
\[\left\{ \begin{aligned} & \left(\sum\binom{S_\alpha}{R_\lambda}\binom{R_\lambda S_\alpha S_\beta}{S_\beta}\sqrt{R_\lambda}\varphi[R_\lambda S_\alpha S_\beta](u, v)\right)\left(\sum\sqrt{R_\lambda}\varphi[R_\lambda](a, b)\right) \\ = {} & \left(\sum\binom{S_\alpha}{R_\lambda}\sqrt{R_\lambda}\varphi[R_\lambda S_\alpha](u, b)\right)\left(\sum\binom{R_\lambda S_\beta}{S_\beta}\sqrt{R_\lambda}\varphi[R_\lambda S_\beta](a, v)\right). \end{aligned} \right. \tag{16.}\]
Much as formula \Go{en-q-F28-4-4}{(4.)} in \Go{en-F28-s4}{§ 4} was derived from equations \Go{en-q-F28-7-1}{(1.)} and \Go{en-q-F28-7-3}{(3.)}, we can derive here from equations \Go{en-q-F28-7-15}{(15.)} and \Go{en-q-F28-7-16}{(16.)} the relation
\[G[z_V] = \left|\binom{S_\alpha S_\beta}{S_\beta}\sum\limits_{\lambda}\binom{S_\alpha}{R_\lambda}\binom{R_\lambda}{S_\beta}\sqrt{R_\lambda}z_{R_\lambda S_\alpha S_\beta}\right|. \tag{17.}\]
This expression does not depend on the signs of the roots \(\sqrt{R_\lambda}\). What is especially noteworthy, however, is that it is also independent of the signs of the roots \(\sqrt{P_\varkappa}\). This would not be the case if \(S_0\), \(S_1\), \(\ldots\) \(S_{s-1}\) had merely been chosen in some way so that the expression \(S_\alpha P_\varkappa R_\lambda\) represents all solutions of congruences \Go{en-q-F28-7-13}{(13.)}. It holds only because the characteristics \(S_\alpha R_\varkappa\) form a group in their own right (and not merely mod. \(\mathfrak{P}\)).

Let \(A\) be any characteristic and let \(S\) run through \NFolio{F28}{119}the characteristics \(AS_\alpha R_\varkappa\), that is, a system of solutions, distinct \(\pmod{\mathfrak{P}}\), of the congruences
\[(S, P_\varkappa) = (A, P_\varkappa) \qquad (\varkappa = 0, 1, \ldots n-1), \tag{18.}\]
chosen so as to form a complete system. If in the formula
\[|\sum\limits_{V}z_V\varphi[V](u_\xi, v_\eta)| = \left|\binom{S_\alpha S_\beta}{S_\beta}\sum\limits_{\lambda}\binom{S_\alpha}{R_\lambda}\binom{R_\lambda}{S_\beta}\sqrt{R_\lambda}z_{R_\lambda S_\alpha S_\beta}\right| \ldotp |\varphi[O](u_\xi, v_\eta)|\]
we then increase all the variables \(u_\xi\) by \(A\) and replace \(\sqrt{P_\varkappa}\) by \((A, P_\varkappa)\sqrt{P_\varkappa}\), \(\sqrt{R_\lambda}\) by \(\binom{A}{R_\lambda}\sqrt{R_\lambda}\), and \(z_V\) by \(\binom{A}{V}z_{AV}\), we get
\[|\sum\limits_{V}z_{AV}\varphi[AV](u_\xi, v_\eta)| = \left|\binom{S_\alpha S_\beta}{S_\beta}\sum\limits_{\lambda}\binom{S_\alpha}{R_\lambda}\binom{R_\lambda}{S_\beta}\sqrt{R_\lambda}z_{AR_\lambda S_\alpha S_\beta}\right| \ldotp |\varphi[A](u_\xi, v_\eta)|,\]
and hence, since \(AV = S\),
\[G[z_S] = \left|\binom{S_\alpha S_\beta}{S_\beta}\sum\limits_{\lambda}\binom{S_\alpha}{R_\lambda}\binom{R_\lambda}{S_\beta}\sqrt{R_\lambda}z_{AR_\lambda S_\alpha S_\beta}\right|. \tag{19.}\]

\Head{\SecMark{F28-s8}{§ 8}§ 8.}
If in formula \Go{en-q-F28-4-4}{(4.)} of \Go{en-F28-s4}{§ 4} we take as the \(r\) characteristics \(P_\mu\) (\(\mu = 0,\penalty300  1,\penalty300  \ldots r-1\)) the \(ns = r\) characteristics \(P_\varkappa R_\lambda\) (\(\varkappa = 0,\penalty300  1,\penalty300  \ldots n-1; \lambda = 0,\penalty300  1,\penalty300  \ldots s-1\)) defined in the preceding section, and replace \(\sqrt{P_\varkappa}\) by \(\binom{P_\varkappa}{A}\sqrt{P_\varkappa}\), we get
\[F[x_R] = \left|\binom{Q_\alpha Q_\beta}{Q_\beta}\sum\limits_{\varkappa, \lambda}\binom{Q_\alpha}{P_\varkappa R_\lambda}\binom{P_\varkappa R_\lambda}{Q_\beta}\binom{P_\varkappa}{AR_\lambda}\sqrt{P_\varkappa}\sqrt{R_\lambda}x_{AP_\varkappa R_\lambda Q_\alpha Q_\beta}\right| \qquad (\alpha, \beta = 0, 1, \ldots r-1).\]

If we choose the characteristics \(S_\alpha\) as in the preceding section, then the \(ns^2\) distinct characteristics \(U = S_\alpha P_\varkappa R_\lambda\) (\(\alpha,\penalty300  \lambda = 0,\penalty300  1,\penalty300  \ldots s-1; \varkappa = 0,\penalty300  1,\penalty300  \ldots n-1\)) form a group \(\mathfrak{U}\). If \(T_\gamma\) (\(\gamma = 0,\penalty300  1,\penalty300  \ldots n-1\)) are \(n = r^2 : ns^2\) characteristics distinct \(\pmod{\mathfrak{U}}\), then the expression \(S_\alpha T_\gamma P_\varkappa R_\lambda\) represents all \(r^2\) characteristics, so we may choose as the \(r\) characteristics \(Q_\alpha\) (\(\alpha = 0,\penalty300  1,\penalty300  \ldots r-1\)) the \(sn\) characteristics \(S_\alpha T_\gamma\) (\(\alpha = 0,\penalty300  1,\penalty300  \ldots s-1; \gamma = 0,\penalty300  1,\penalty300  \ldots n-1\)). Consequently
\[F[x_R] = \left|\binom{S_\alpha S_\beta T_\gamma T_\delta}{S_\beta T_\delta}\sum\limits_{\varkappa, \lambda}\binom{S_\alpha T_\gamma}{P_\varkappa R_\lambda}\binom{P_\varkappa R_\lambda}{S_\beta T_\delta}\binom{P_\varkappa}{AR_\lambda}\sqrt{P_\varkappa}\sqrt{R_\lambda}x_{AP_\varkappa R_\lambda S_\alpha S_\beta T_\gamma T_\delta}\right|.\]
The rows of this determinant are formed by giving \(\alpha\) the values from 0 to \(s-1\) and \(\gamma\) those from 0 to \(n-1\), and the columns by giving \(\beta\) the values from 0 to \(s-1\) and \(\delta\) those from 0 to \(n-1\).

\NFolio{F28}{120}I will now compute \(F\) for the case in which \(R\) runs not through all \(r^2\) characteristics but only through the \(ns^2\) solutions of the congruences\FA{q-F28-8-1}
\[(R, P_\varkappa) = (A, P_\varkappa) \qquad (\varkappa = 0, 1, \ldots n-1). \tag{1.}\]
For this purpose I set \(x_{AU} = 0\) if \(U\) does not satisfy the congruences \((U, P_\varkappa) = 1\) and so cannot be put in the form \(U = S_\alpha P_\varkappa R_\lambda\). Since the characteristics \(T_\gamma\) are distinct \(\pmod{\mathfrak{U}}\), \(T_\gamma T_\delta\) is contained in \(\mathfrak{U}\) only if \(\gamma = \delta\). Hence \(x_{AP_\varkappa R_\lambda S_\alpha S_\beta T_\gamma T_\delta} = 0\), except when \(\gamma = \delta\). Consequently the determinant of the \(r^{\mathrm{th}}\) order above is a product of \(n\) determinants of the \(s^{\mathrm{th}}\) order, the \(\gamma^{\mathrm{th}}\) of which is
\[G_\gamma = \left|\binom{S_\alpha S_\beta}{S_\beta T_\gamma}\sum\limits_{\varkappa, \lambda}\binom{S_\alpha T_\gamma}{P_\varkappa R_\lambda}\binom{P_\varkappa R_\lambda}{S_\beta T_\gamma}\binom{P_\varkappa}{AR_\lambda}\sqrt{P_\varkappa}\sqrt{R_\lambda}x_{AP_\varkappa R_\lambda S_\alpha S_\beta}\right| \qquad (\alpha, \beta = 0, 1, \ldots s-1).\]
We can take the factor \(\binom{S_\alpha}{T_\gamma}\) out of the elements of the \(\alpha^{\mathrm{th}}\) row, and the factor \(\binom{S_\beta}{T_\gamma}\) out of those of the \(\beta^{\mathrm{th}}\) column. Furthermore, since \((P_\varkappa, S_\alpha) = 1\) and hence \(\binom{S_\alpha}{P_\varkappa} = \binom{P_\varkappa}{S_\alpha}\), we have
\[G_\gamma = \left|\binom{S_\alpha S_\beta}{S_\beta}\sum\limits_{\varkappa, \lambda}\binom{P_\varkappa}{AS_\alpha S_\beta R_\lambda}(P_\varkappa, T_\gamma)\sqrt{P_\varkappa}\binom{S_\alpha}{R_\lambda}\binom{R_\lambda}{S_\beta}(R_\lambda, T_\gamma)\sqrt{R_\lambda}x_{AP_\varkappa R_\lambda S_\alpha S_\beta}\right|.\]
Thus if, for any of the characteristics \(AS_\alpha R_\lambda\) of the complete system \(A\mathfrak{V}\), denoted by \(S\), we set
\[z_S^{(\gamma)} = \sum\limits_{\varkappa}\binom{P_\varkappa}{S}(P_\varkappa, T_\gamma)\sqrt{P_\varkappa}x_{SP_\varkappa},\]
then
\[G_\gamma = \left|\binom{S_\alpha S_\beta}{S_\beta}\sum\limits_{\lambda}\binom{S_\alpha}{R_\lambda}\binom{R_\lambda}{S_\beta}(R_\lambda, T_\gamma)\sqrt{R_\lambda}z_{AR_\lambda S_\alpha S_\beta}^{(\gamma)}\right|.\]
I now set, as in the preceding section,
\[G[z_S] = \left|\binom{S_\alpha S_\beta}{S_\beta}\sum\limits_{\lambda}\binom{S_\alpha}{R_\lambda}\binom{R_\lambda}{S_\beta}\sqrt{R_\lambda}z_{AR_\lambda S_\alpha S_\beta}\right|.\]
Since this expression is independent of the choice of the roots \(\sqrt{R_\lambda}\), we may replace \(\sqrt{R_\lambda}\) by \((R_\lambda, T_\gamma)\sqrt{R_\lambda}\), and hence
\[G_\gamma = G[z_S^{(\gamma)}].\]
If \(\sqrt{P_\varkappa}\) is a system of roots satisfying the conditions \Go{en-q-F28-1-6}{(6.)} of \Go{en-F28-s1}{§ 1}, then \((P_\varkappa, W)\sqrt{P_\varkappa}\) represents every such system as \(W\) runs through all the characteristics. Now every characteristic \(W\) can be put in the form \(S_\alpha T_\gamma P_\mu R_\lambda\), and \((P_\varkappa, S_\alpha P_\mu R_\lambda) = 1\), so
\[(T_\gamma, P_\varkappa)\sqrt{P_\varkappa} = P_\varkappa^{(\gamma)}\tag{2.}\]
\NFolio{F28}{121}also represents every system of roots, and represents each only once, since the number \(n\) of characteristics \(T_\gamma\) is equal to the number of distinct systems of roots \(\sqrt{P_\varkappa}\). Thus if
\[z_S^{(\gamma)} = \sum\limits_{\varkappa}\binom{P_\varkappa}{S}P_\varkappa^{(\gamma)}x_{SP_\varkappa}, \tag{3.}\]
then
\[F[x_R] = \prod\limits_{\gamma}G[z_S^{(\gamma)}],\tag{4.}\]
or\FA{q-F28-8-5}
\[F[x_R] = \mathrm{P}G\left[\sum\limits_{\varkappa}\binom{P_\varkappa}{S}\sqrt{P_\varkappa}x_{SP_\varkappa}\right], \tag{5.}\]
where \(R\) runs through all solutions of congruences \Go{en-q-F28-8-1}{(1.)} and \(S\) through only those distinct \(\pmod{\mathfrak{P}}\), chosen, however, so as to form a complete system.

We assumed above that the group \(\mathfrak{P}\) was given and found the complete system \(A\mathfrak{U}\) corresponding to it. Now, conversely, let any system of characteristics be given, and let the problem be to see whether the corresponding function \(F[x_R]\) can be decomposed into factors by means of formula \Go{en-q-F28-8-5}{(5.)}. Extend the given system to a complete system by adding all essential combinations of its characteristics, and form the corresponding group \(\mathfrak{H}\). (\emph{U.} \Go{en-F27-s1}{§ 1}.) If \(\gamma\) is the rank and \(H_1\), \(\ldots\) \(H_\gamma\) is a basis of \(\mathfrak{H}\), what we need is to find characteristics \(P_1\), \(\ldots\) \(P_\nu\) that are independent of one another and syzygetic with one another and with all characteristics of \(\mathfrak{H}\). If \(\alpha\) is the rank of the syzygetic subgroup of \(\mathfrak{H}\) (\emph{U.} \Go{en-F27-s1}{§ 1}) and \(P_1\), \(\ldots\) \(P_\alpha\) is a basis of it, then to begin with these characteristics satisfy the stated condition. Moreover, the \(\gamma\) independent congruences
\[|X, H_\lambda| \equiv 0 \qquad (\lambda = 1, 2, \ldots \gamma)\]
have \(2^{2\varrho-\gamma}\) solutions, which include the \(2^\alpha\) combinations of \(P_1\), \(\ldots\) \(P_\alpha\). If \(2\varrho-\gamma-\alpha > 0\), let \(P_{\alpha+1}\) be any one of the \(2^{2\varrho-\gamma}-2^\alpha\) remaining solutions. Then the \(\gamma+1\) congruences
\[|X, H_\lambda| \equiv 0, \quad |X, P_{\alpha+1}| \equiv 0\]
are independent and therefore have \(2^{2\varrho-\gamma-1}\) solutions, which include the \(2^{\alpha+1}\) combinations of \(P_1\), \(\ldots\) \(P_\alpha\), \(P_{\alpha+1}\). Thus if \(2\varrho-\gamma-\alpha > 2\), they have another \(2^{2\varrho-\gamma-1}-2^{\alpha+1}\) solutions, any one of which can be chosen for \(P_{\alpha+2}\). If we continue in this way, then since by \emph{U.} \Go{en-F27-s1}{§ 1}, I the number \(\alpha+\gamma\) is even, we get \(\nu = \alpha+\frac{1}{2}(2\varrho-\gamma-\alpha)\) characteristics \(P_1\), \(\ldots\) \(P_\nu\) satisfying \NFolio{F28}{122}all the conditions. From this we see the following: Let \(R\) run through a system of characteristics among which there are \(\gamma+1\) essentially independent ones. Let \(\alpha\) be the rank of the syzygetic subgroup of the group formed from all sums of an even number of the given characteristics. Then \(F[x_R]\) is the \(2^{\varrho-\frac{1}{2}(\gamma+\alpha)}\)th power of a function that decomposes into \(2^\alpha\) factors of the same degree\Fn{In the preceding volume of this Journal I published a paper, “\emph{\Go{en-F26}{Ueber die principale Transformation der Thetafunctionen mehrerer Variabeln}}.” I take this opportunity to draw attention, after the fact, to a paper by Mr. \emph{Wiltheiss}, “\emph{Ueber die complexe Multiplication hyperelliptischer Functionen zweier Argumente},” \textup{[On the Complex Multiplication of Hyperelliptic Functions of Two Arguments]} which appeared in volume 21 of the Mathematische Annalen while my paper was in press, and in which some of the results I derived there for an arbitrary number of variables are obtained by direct calculation for the case of two variables. The author overlooked, however, that in all cases the absolute values of \(M_1\) and \(M_2\) must be equal to \(\sqrt{\varkappa}\).}.

Zurich, May 1883.

\UnitStart{F29}{1}{1884c. Theory of Jacobian Functions}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 97 (1884), pp.~16–48}
\ChapTitle{On the Foundations of the Theory of Jacobian Functions}
\NFolio{F29}{16}If a single-valued analytic function \(\varphi(u_1, \ldots u_\varrho)\) of \(\varrho\) variables satisfies an equation
\[\varphi(u_1+a_1, \ldots u_\varrho+a_\varrho) = e^{2\pi i(b+\sum b_\lambda u_\lambda)} \varphi(u_1, \ldots u_\varrho),\]
in which \(a_1,\penalty300  \ldots a_\varrho,\penalty300  b,\penalty300  b_1,\penalty300  \ldots b_\varrho\) are constants, I call the system of quantities \(a_1, \ldots a_\varrho\) a \emph{period} of the function \(\varphi\), or a \emph{period of the first kind,} the system of quantities \(b_1, \ldots b_\varrho\) its corresponding \emph{period of the second kind,} and the constant \(c\) defined by the equation \(b = c+\frac{1}{2}\sum a_\lambda b_\lambda\) (following Mr. \emph{Weierstrass}) the \emph{parameter} corresponding to that period. If \(g(u_1, \ldots u_\varrho)\) is a polynomial of degree two, then the function \(e^{g(u_1, \ldots u_\varrho)}\), which I call a \emph{Jacobian function of order zero,} satisfies an equation of the stated form for arbitrary values of \(a_1, \ldots a_\varrho\). If the function \(\varphi\) has infinitesimal, nonzero periods, that is, periods for which the moduli of \(a_1, \ldots a_\varrho\) all lie below an arbitrarily chosen bound, then by a well-known theorem of \emph{Riemann} (this Journal, vol. 71, p. 197) the second partial derivatives of \(\log\varphi\) can be expressed in terms of fewer than \(\varrho\) linear combinations of the variables \(u_1, \ldots u_\varrho\); and by an extension Mr. \emph{Weierstrass} gave to that theorem (Berliner Monatsberichte 1876), they can all be expressed in terms of the same combinations. Hence \(\varphi\) is the product of a \emph{Jacobi}an function of order zero in \(u_1, \ldots u_\varrho\) and a function that a linear substitution can transform into a function of fewer than \(\varrho\) variables. Conversely, a function of this kind always has infinitesimal periods. I exclude this case from the investigation that follows.

\NFolio{F29}{17}Several periods are called \emph{independent} if none of them can be formed from the others by multiplying them by rational numbers (integral or fractional) and adding. If among several homogeneous linear functions of \(n\) variables with real coefficients there are not \(n\) (algebraically) independent ones, then we can assign integer values to the variables so that the values of the functions all lie below a prescribed bound in absolute value. If, in addition, these functions cannot all vanish at integer values of the variables, then they can become infinitesimal at such values. This gives the theorem:

I. \emph{If}
\[a_{1\alpha}, \ldots a_{\varrho\alpha} \qquad (\alpha = 1, \ldots \sigma)\]
\emph{are \(\sigma\) independent periods of a function that has no infinitesimal periods, and if}
\[a_{\lambda\alpha} = a'_{\lambda\alpha}+ia''_{\lambda\alpha}, \quad a^{(0)}_{\lambda\alpha} = a'_{\lambda\alpha}-ia''_{\lambda\alpha},\]
\emph{then in the system of \(\sigma\) rows and \(2\varrho\) columns}
\[a'_{1\alpha}, \ldots a'_{\varrho\alpha}, \quad a''_{1\alpha}, \ldots a''_{\varrho\alpha}\]
\emph{and consequently also in the system}
\[a_{1\alpha}, \ldots a_{\varrho\alpha}, \quad a^{(0)}_{1\alpha}, \ldots a^{(0)}_{\varrho\alpha}\]
\emph{the determinants of the \(\sigma\)\textsuperscript{th} order cannot all vanish.}

Hence we must have
\[\sigma \leq 2\varrho.\]
A function of \(\varrho\) variables that is holomorphic at every finite point and has exactly \(2\varrho\) independent periods I call a \emph{Jacobi}an function \emph{of rank \(\varrho\).} Such a function cannot have infinitesimal periods. For otherwise, by Mr. \emph{Weierstrass}'s investigations, we could determine a system of quantities \(r_1, \ldots r_\varrho\) such that \(a_1 = r_1 z, \ldots a_\varrho = r_\varrho z\) would be a period of the function for arbitrary values of \(z\), and the function would therefore have arbitrarily many independent periods.

\Head{\SecMark{F29-s1}{§ 1. Equations between the periods}§ 1.}
\Head{Equations between the periods.}
I abbreviate the function \(e^{2\pi iz}\) as \(E[z]\). In what follows I consider functions of \(\varrho\) variables that are holomorphic at every finite point, have no infinitesimal periods, and have \(\sigma\) (\(\leq 2\varrho\)) \NFolio{F29}{18}independent periods, so that they satisfy \(\sigma\) equations of the form\FA{q-F29-1-1}
\[\varphi(u_1+a_{1\alpha}, \ldots u_\varrho+a_{\varrho\alpha}) = E[c_\alpha+\sum\limits_{\lambda} b_{\lambda\alpha}(u_\lambda+\frac{1}{2}a_{\lambda\alpha})]\varphi(u_1, \ldots u_\varrho) \qquad (\alpha = 1, 2, \ldots \sigma).\tag{1.}\]
The question is what conditions the constants
\[a_{\lambda\alpha}, \quad b_{\lambda\alpha}, \quad c_\alpha \qquad (\lambda = 1, \ldots \varrho; \; \alpha = 1, \ldots \sigma)\]
must satisfy if there are to be functions meeting the requirements above. If
\[\begin{aligned} \varphi(u_1+a_1, \ldots u_\varrho+a_\varrho) &= E[c+\sum b_\lambda(u_\lambda+\frac{1}{2}a_\lambda)]\varphi(u_1, \ldots u_\varrho), \\ \varphi(u_1+a'_1, \ldots u_\varrho+a'_\varrho) &= E[c'+\sum b'_\lambda(u_\lambda+\frac{1}{2}a'_\lambda)]\varphi(u_1, \ldots u_\varrho), \end{aligned}\]
then by increasing \(u_1, \ldots u_\varrho\) in the second equation by \(a_1, \ldots a_\varrho\) and then using the first equation, we find\FA{q-F29-1-2}
\[\left\{ \begin{gathered} \varphi(u_1+a_1+a'_1, \ldots u_\varrho+a_\varrho+a'_\varrho) \\ = E[c+c'+\sum(b_\lambda+b'_\lambda)(u_\lambda+\frac{1}{2}(a_\lambda+a'_\lambda))]E[\frac{1}{2}\sum(a_\lambda b'_\lambda-a'_\lambda b_\lambda)]\varphi(u_1, \ldots u_\varrho). \end{gathered} \right. \tag{2.}\]
Interchanging \(a_1, \ldots a_\varrho\) with \(a'_1, \ldots a'_\varrho\) now shows that\FA{q-F29-1-3}
\[\sum\limits_{\lambda}(a_\lambda b'_\lambda-a'_\lambda b_\lambda) = k\tag{3.}\]
is an integer. Accordingly, the \(\sigma^2\) quantities
\[\sum\limits_{\lambda}(a_{\lambda\alpha}b_{\lambda\beta}-a_{\lambda\beta}b_{\lambda\alpha}) = k_{\alpha\beta} \qquad (\alpha, \beta = 1, \ldots \sigma)\tag{\(A.\)}\]
are integers satisfying the relations
\[k_{\alpha\beta} = -k_{\beta\alpha}, \quad k_{\alpha\alpha} = 0.\tag{4.}\]

Equation \Go{en-q-F29-1-2}{(2.)} readily gives the following general formula: If \(n_1, \ldots n_\sigma\) are integers and
\[a_\lambda = \sum\limits_{\alpha} n_\alpha a_{\lambda\alpha}, \quad b_\lambda = \sum\limits_{\alpha} n_\alpha b_{\lambda\alpha}, \tag{5.}\]
then\FA{q-F29-1-6}
\[\varphi(u_1+a_1, \ldots u_\varrho+a_\varrho) = E[c+\sum\limits_{\lambda} b_\lambda(u_\lambda+\frac{1}{2}a_\lambda)]\varphi(u_1, \ldots u_\varrho), \tag{6.}\]
where
\[c = \sum\limits_{\alpha} n_\alpha c_\alpha+\frac{1}{2}\sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta}n_\alpha n_\beta.\tag{7.}\]
The prime on the summation sign indicates that we sum only over pairs of values for which \(\alpha < \beta\).

\NFolio{F29}{19}\Head{\SecMark{F29-s2}{§ 2. Inequality conditions for the periods}§ 2. Inequality conditions for the periods.}
If \(v_1, \ldots v_\varrho\) are constants, then the function
\[\varphi(v_1+u_1, \ldots v_\varrho+u_\varrho) = \psi(u_1, \ldots u_\varrho)\]
has the same periods as \(\varphi(u_1, \ldots u_\varrho)\), but has the parameters
\[w_\alpha = c_\alpha+\sum\limits_{\lambda} b_{\lambda\alpha}v_\lambda.\]
If \(\xi_1, \ldots \xi_\sigma\) are real variables and
\[r_\lambda = \sum\limits_{\alpha} a_{\lambda\alpha}\xi_\alpha, \quad s_\lambda = \sum\limits_{\alpha} b_{\lambda\alpha}\xi_\alpha\]
and
\[E[-\frac{1}{2}\sum r_\lambda s_\lambda-\sum w_\alpha\xi_\alpha]\psi(r_1, \ldots r_\varrho) = L(\xi_1, \ldots \xi_\sigma),\]
then
\[L(\xi_1, \ldots \xi_\gamma+1, \ldots \xi_\sigma) = E[\frac{1}{2}\sum\limits_{\alpha} k_{\alpha\gamma}\xi_\alpha]L(\xi_1, \ldots \xi_\gamma, \ldots \xi_\sigma).\]
The absolute value of the first factor on the right is 1. Further, because \(\varphi\) is \emph{holomorphic} at every finite point, the values that \(L(\xi_1, \ldots \xi_\sigma)\) takes as each of the \(\sigma\) variables \(\xi_\alpha\) varies between 0 and 1 all lie below a finite bound \(G\) in absolute value. But the absolute value of that function remains unchanged when one of these variables is increased by 1, so the absolute value of \(L\) lies below the same bound for all real values of the variables \(\xi_\alpha\).

I now consider first the case in which the \(\varrho\) linear equations\FA{q-F29-2-1}
\[\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha = 0\tag{1.}\]
can be satisfied by values of the \(\sigma\) unknowns \(x_\alpha\) that do not all vanish. If \(z\) is any complex quantity, let \(z^{(0)}\) be its complex conjugate. Then the \(\varrho\) quantities\FA{q-F29-2-2}
\[\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha^{(0)} = r_\lambda\tag{2.}\]
cannot all vanish. For otherwise we would have
\[\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha = 0, \quad \sum\limits_{\alpha} a_{\lambda\alpha}^{(0)}x_\alpha = 0,\]
and consequently the quantities \(x_\alpha\) would all have to vanish, since by Theorem I the determinants of the \(\sigma\)\textsuperscript{th} order formed from the coefficients of these \(2\varrho\) equations are not all zero. Now if we set \(x_\alpha+x_\alpha^{(0)} = \xi_\alpha\), it follows from equations \Go{en-q-F29-2-1}{(1.)} and \Go{en-q-F29-2-2}{(2.)} that
\[\sum\limits_{\alpha} a_{\lambda\alpha}\xi_\alpha = r_\lambda,\]
and consequently
\[\psi(r_1, \ldots r_\varrho) = E[\frac{1}{2}\sum r_\lambda s_\lambda+\sum w_\alpha\xi_\alpha]L,\]
\NFolio{F29}{20}where the absolute value of \(L\) is less than a quantity \(G\) independent of the choice of solution \(x_\alpha\). By equations \Go{en-q-F29-2-1}{(1.)},
\[\begin{aligned} &\sum\limits_{\lambda} r_\lambda s_\lambda = \sum\limits_{\alpha,\beta,\lambda} a_{\lambda\alpha}b_{\lambda\beta}(x_\alpha+x_\alpha^{(0)})(x_\beta+x_\beta^{(0)}) = \sum a_{\lambda\alpha}b_{\lambda\beta}x_\alpha^{(0)}(x_\beta+x_\beta^{(0)}) \\ &= \sum(a_{\lambda\alpha}b_{\lambda\beta}-a_{\lambda\beta}b_{\lambda\alpha})x_\alpha^{(0)}x_\beta+\sum a_{\lambda\alpha}b_{\lambda\beta}x_\alpha^{(0)}x_\beta^{(0)} = \sum k_{\alpha\beta}x_\alpha^{(0)}x_\beta+\sum a_{\lambda\alpha}b_{\lambda\beta}x_\alpha^{(0)}x_\beta^{(0)}. \end{aligned}\]
Thus if we set
\[\begin{gathered} \frac{1}{2}\sum a_{\lambda\alpha}b_{\lambda\beta}x_\alpha^{(0)}x_\beta^{(0)} = s, \quad \sum(w_\alpha-w_\alpha^{(0)})x_\alpha^{(0)} = w, \\ i\pi\sum k_{\alpha\beta}x_\alpha^{(0)}x_\beta = p, \quad E[\sum(w_\alpha x_\alpha+w_\alpha^{(0)}x_\alpha^{(0)})]L = K, \end{gathered}\]
then \(p\) is a real quantity, and we have
\[E[-s-w]\psi(r_1, \ldots r_\varrho) = e^pK.\]
Since the absolute value of the first factor of \(K\) is 1, we also have \(K<G\).

If \(z\) is a complex variable and the quantities \(x_\alpha\) satisfy conditions \Go{en-q-F29-2-1}{(1.)}, then so do the quantities \(x_\alpha z^{(0)}\). Now if we replace \(x_\alpha\) by \(x_\alpha z^{(0)}\), then \(r_\lambda\), \(s\), \(w\), \(p\) become \(r_\lambda z\), \(sz^2\), \(wz\), \(pzz^{(0)}\). So if
\[\chi(z) = E[-sz^2-wz]\psi(r_1z, \ldots r_\varrho z),\]
then\FA{q-F29-2-3}
\[\chi(z) = e^{pzz^{(0)}}M, \tag{3.}\]
where the absolute value of \(M\) is less than a quantity \(G\) independent of \(z\).

We can always choose the quantities \(v_1, \ldots v_\varrho\) so that \(\chi(z)\) is not independent of \(z\). For otherwise, for all values of these quantities, we would have \(\chi(z) = \chi(0)\), or
\[E[-sz^2]\frac{\varphi(v_1+r_1z, \ldots v_\varrho+r_\varrho z)}{\varphi(v_1, \ldots v_\varrho)} = E[zw].\]
The left-hand side of this equation is a function of the \(\varrho\) complex variables \(v_\lambda\) that is meromorphic at every finite point. On the right, \(w\) is a linear function of the variables \(v_\lambda\) and \(v_\lambda^{(0)}\). It would therefore follow from this equation, first of all, that \(w\) does not contain the quantities \(v_\lambda^{(0)}\), but is a linear function of the variables \(v_\lambda\) alone, \(w = t+\sum s_\lambda v_\lambda\). But then, by the equation
\[\varphi(v_1+r_1z, \ldots v_\varrho+r_\varrho z) = E[tz+sz^2+z\sum s_\lambda v_\lambda]\varphi(v_1, \ldots v_\varrho),\]
the function \(\varphi\) would have the period \(r_\lambda z\) and so, since \(r_1, \ldots r_\varrho\) do not all vanish and \(z\) is arbitrary, would have infinitesimal periods, contrary to the hypothesis.

By a well-known theorem of function theory, a function that is holomorphic at every finite point and is not constant cannot \NFolio{F29}{21}lie below a fixed finite bound in absolute value for all finite values of the variable\Fn{In his lectures Mr. \emph{Weierstrass} used this theorem in a similar way to derive the conditions for convergence of the theta series.}. With its help, equation \Go{en-q-F29-2-3}{(3.)} shows that \(p\) is positive. For if \(p\) were negative or zero, then, since \(zz^{(0)}\) is positive, the absolute value of the function \(\chi(z)\) would lie below the bound \(G\) for all finite values of \(z\). It follows that:

\emph{B. If the \(\sigma\) complex variables \(x_\alpha\) satisfy the \(\varrho\) linear equations}\FA{q-F29-2-1b}
\[\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha = 0 \qquad (\lambda = 1, \ldots \varrho) \tag{1.}\]
\emph{then the expression}\FA{q-F29-2-4}
\[i\sum\limits_{\alpha,\beta} k_{\alpha\beta}x_\alpha^{(0)}x_\beta\tag{4.}\]
\emph{is always positive and vanishes only when those variables are all zero.}

In the case excluded above, namely, when equations \Go{en-q-F29-2-1b}{(1.)} can be satisfied only by the values \(x_\alpha = 0\), this theorem is self-evident.

With a slight change, the argument above can also be applied to the case in which the periods \(a_{\lambda\alpha}\) are not independent, and it leads to the more general result:

\emph{B*. If the \(\sigma\) complex variables \(x_\alpha\) satisfy the \(\varrho\) linear equations}
\[\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha = 0 \qquad (\lambda = 1, \ldots \varrho)\]
\emph{then the expression \(i\sum k_{\alpha\beta}x_\alpha^{(0)}x_\beta\) is always positive and vanishes only for values of those variables that also satisfy the \(\varrho\) linear equations}
\[\sum\limits_{\alpha} a_{\lambda\alpha}^{(0)}x_\alpha = 0.\]

The common solutions of these \(2\varrho\) linear equations are, as is easy to see, linear combinations of the rational solutions of equations \Go{en-q-F29-2-1b}{(1.)}.

\Head{\SecMark{F29-s3}{§ 3. Consequences of conditions A. and B}§ 3. Consequences of conditions \emph{A.} and \emph{B.}}
For the quantities \(a_{\lambda\alpha}\), \(b_{\lambda\alpha}\) to be periods of a function \(\varphi(u_1, \ldots u_\varrho)\), they must satisfy equations \emph{A.} and inequalities \emph{B.} The property stated in Theorem I is already contained in these conditions. Since\FA{q-F29-3-1}
\[i\sum\limits_{\alpha,\beta} k_{\alpha\beta}x_\alpha^{(0)}x_\beta = i\sum\limits_{\lambda}[(\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha^{(0)})(\sum\limits_{\beta} b_{\lambda\beta}x_\beta)-(\sum\limits_{\beta} a_{\lambda\beta}x_\beta)(\sum\limits_{\alpha} b_{\lambda\alpha}x_\alpha^{(0)})]\tag{1.}\]
\NFolio{F29}{22}under the conditions\FA{q-F29-3-2}
\[\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha = 0\tag{2.}\]
the expression becomes\FA{q-F29-3-3}
\[i\sum\limits_{\alpha,\beta} k_{\alpha\beta}x_\alpha^{(0)}x_\beta = i\sum\limits_{\lambda}(\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha^{(0)})(\sum\limits_{\beta} b_{\lambda\beta}x_\beta). \tag{3.}\]
Now if in the system
\[a_{1\alpha}, \ldots a_{\varrho\alpha}, a_{1\alpha}^{(0)}, \ldots a_{\varrho\alpha}^{(0)} \qquad (\alpha = 1, \ldots \sigma)\tag{4.}\]
the determinants of the \(\sigma\)\textsuperscript{th} order were all zero, we could find \(\sigma\) quantities \(x_\alpha\) not all zero that satisfy the \(2\varrho\) equations
\[\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha = 0, \quad \sum\limits_{\alpha} a_{\lambda\alpha}^{(0)}x_\alpha = 0.\]
Then we would also have \(\sum\limits_{\alpha} a_{\lambda\alpha}x_\alpha^{(0)} = 0\), so that expression \Go{en-q-F29-3-3}{(3.)} would vanish. But this contradicts Theorem \emph{B.} It follows further that \(\sigma\) periods satisfying inequalities \emph{B.} must be independent.

I now develop some further theorems that follow from conditions \emph{A.} and \emph{B.}:

II. \emph{In the system of \(\sigma\) rows and \(2\varrho\) columns}
\[a_{1\alpha}, \ldots a_{\varrho\alpha}, b_{1\alpha}, \ldots b_{\varrho\alpha} \qquad (\alpha = 1, \ldots \sigma)\tag{5.}\]
\emph{the determinants of the \(\sigma\)\textsuperscript{th} order are not all zero.}

For otherwise we could satisfy the \(2\varrho\) linear equations
\[\sum\limits_{\beta} a_{\lambda\beta}x_\beta = 0, \quad \sum\limits_{\beta} b_{\lambda\beta}x_\beta = 0\]
by \(\sigma\) quantities \(x_\beta\) that are not all zero, and expression \Go{en-q-F29-3-1}{(1.)} would therefore vanish.

With the help of this theorem it is easy to see why no conditions arise for the parameters \(c_\alpha\). For if \(g_\lambda\), \(h_\lambda\) are constants, the function \(E[\sum g_\lambda u_\lambda]\varphi(h_1+u_1, \ldots h_\varrho+u_\varrho)\) has the same periods as \(\varphi\), but has the parameters \(c'_\alpha = c_\alpha+\sum\limits_{\lambda}(a_{\lambda\alpha}g_\lambda+b_{\lambda\alpha}h_\lambda)\). By Theorem II we can therefore assign values to the quantities \(g_\lambda\), \(h_\lambda\) such that the parameters \(c'_\alpha\) take any prescribed values.

III. \emph{If the rank}\Fn{Cf. this Journal, vol. 86, p. 148.} \emph{of the system}
\[a_{\lambda\alpha} \qquad (\lambda = 1, \ldots \varrho; \alpha = 1, \ldots \sigma)\]
\emph{is \(\nu\), and that of the alternating system}
\[k_{\alpha\beta} \qquad (\alpha, \beta = 1, \ldots \sigma)\]
\emph{is \(2\varkappa\), then}
\[\varkappa+\nu \geq \sigma. \tag{6.}\]

\NFolio{F29}{23}The linear forms
\[P_\lambda = \sum\limits_{\alpha} a_{\lambda\alpha} p_\alpha, \quad Q_\lambda = \sum\limits_{\alpha} a^{(0)}_{\lambda\alpha} q_\alpha, \quad R_\beta = \sum\limits_{\alpha} k_{\alpha\beta} r_\alpha, \quad S_\beta = p_\beta + q_\beta + r_\beta\]
cannot all vanish unless the variables \(p_\alpha\), \(q_\alpha\), \(r_\alpha\) are all zero. For since
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta} p_\alpha q^{(0)}_\beta = \sum\limits_{\lambda} [(\sum\limits_{\alpha} a_{\lambda\alpha} p_\alpha)(\sum\limits_{\beta} b_{\lambda\beta} q^{(0)}_\beta) - (\sum\limits_{\beta} a_{\lambda\beta} q^{(0)}_\beta)(\sum\limits_{\alpha} b_{\lambda\alpha} p_\alpha)],\]
if \(P_\lambda = 0\) and \(Q^{(0)}_\lambda = 0\), then also
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta} p_\alpha q^{(0)}_\beta = 0.\]
So if we multiply the equation
\[\sum\limits_{\alpha} k_{\alpha\beta} (p_\alpha + q_\alpha) = 0\]
that follows from \(R_\beta = 0\) and \(S_\beta = 0\) by \(q^{(0)}_\beta\) and sum over \(\beta\), we get
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta} q_\alpha q^{(0)}_\beta = 0.\]

But from this relation and the equations \(Q^{(0)}_\lambda = 0\) it follows by \emph{B.} that the quantities \(q_\alpha\) all vanish. We prove in the same way that the quantities \(p_\alpha\) are all zero as well. By the equations \(S_\alpha = 0\), the quantities \(r_\alpha\) therefore vanish too.

Hence the number of independent forms among those linear forms equals the number of variables, \(3\sigma\). By hypothesis, there are \(\nu\) independent forms among the \(P_\lambda\) and as many among the \(Q_\lambda\), and \(2\varkappa\) among the \(R_\beta\) (I showed in this Journal, vol. 82, p. 242, that the rank of an alternating system is always even); further, the \(\sigma\) forms \(S_\beta\) are independent of one another. Hence
\[2\nu + 2\varkappa + \sigma \geq 3\sigma \quad \text{or} \quad \varkappa + \nu \geq \sigma.\]

Since \(\nu \leq \varrho\) and \(2\varkappa \leq \sigma\), it follows that
\[\varkappa \geq (\sigma - \varrho), \qquad \nu \geq \frac{1}{2}\sigma. \tag{7.}\]

IV. \emph{In the system \(k_{\alpha\beta}\) the determinants of the \(2(\sigma - \varrho)\)\textsuperscript{th} order are not all zero. In the system \(a_{\lambda\alpha}\) the determinants of order \(\frac{1}{2}\sigma\) or \(\frac{1}{2}(\sigma + 1)\) are not all zero.}

It will turn out that the numbers \(k_{\alpha\beta}\), considered on their own, are subject to no further restriction.

If \(\varkappa = 0\), then \(\nu \geq \sigma\). But since the system \(a_{\lambda\alpha}\) consists of only \(\sigma\) columns, we cannot have \(\nu > \sigma\). Hence \(\nu = \sigma\), and consequently \(\sigma \leq \varrho\).

V. \emph{If the numbers \(k_{\alpha\beta}\) are all zero for a function with \(\sigma\) independent periods, then in the system}
\[a_{\lambda\alpha} \qquad (\lambda = 1, \ldots \varrho;\ \alpha = 1, \ldots \sigma)\]
\emph{the determinants of the \(\sigma\)\textsuperscript{th} order cannot all vanish, and hence \(\sigma \leq \varrho\).}

\NFolio{F29}{24}This is also easy to see directly. For if \(\nu < \sigma\), we could find \(\sigma\) quantities \(x_\alpha\) that are not all zero and satisfy equations \Go{en-q-F29-3-2}{(2.)}. For these, expression \Go{en-q-F29-3-1}{(1.)} would therefore have to have a nonzero positive value, whereas it is zero by hypothesis. Further, since the system \(a_{\lambda\alpha}\) consists of only \(\varrho\) rows, a determinant of the \(\sigma\)\textsuperscript{th} order formed from its elements can be nonzero only if \(\sigma \leq \varrho\). In particular, for \(\sigma = \varrho\) it follows that the determinant \(|a_{\lambda\alpha}|\) of the \(\varrho\)\textsuperscript{th} order is nonzero. A corollary of the preceding theorem is the following, in which the word period is taken in its ordinary sense (\(\varphi(u_1 + a_1,\penalty300  \ldots u_\varrho + a_\varrho) = \varphi(u_1,\penalty300  \ldots u_\varrho)\)):

VI. \emph{A function of \(\varrho\) variables that is holomorphic at every finite point and has no infinitesimal periods cannot have more than \(\varrho\) independent periods, and in any system of \(\sigma\) independent periods of such a function, the determinants of the \(\sigma\)\textsuperscript{th} order are not all zero.}

\Head{\SecMark{F29-s4}{§ 4. Construction of systems of periods}§ 4. Construction of systems of periods.}
I now go on to show how to find all systems of quantities\FA{q-F29-4-1}
\[a_{\lambda\alpha}, \quad b_{\lambda\alpha} \qquad (\lambda = 1, \ldots \varrho;\ \alpha = 1, \ldots \sigma)\tag{1.}\]
that satisfy conditions \emph{A.} and \emph{B.}

Let \Go{en-q-F29-4-1}{(1.)} be a given system of this kind. If \(\sigma < 2\varrho\), let \(k_{\alpha,\sigma+1}\) \((\alpha = 1, \ldots \sigma)\) be \(\sigma\) integers subject only to the restriction that in the alternating system \(k_{\gamma\delta}\) \((\gamma,\penalty300  \delta = 1,\penalty300  \ldots \sigma + 1)\) the determinants of the \(2(\sigma + 1 - \varrho)\)\textsuperscript{th} order do not all vanish. (Cf. Theorem IV.) Then, as I will now show, we can always find \(2\varrho\) quantities \(a_{\lambda,\sigma+1}\), \(b_{\lambda,\sigma+1}\) that satisfy equations\FA{q-F29-4-2}
\[\sum\limits_{\lambda} (a_{\lambda\alpha} b_{\lambda,\sigma+1} - a_{\lambda,\sigma+1} b_{\lambda\alpha}) = k_{\alpha,\sigma+1}\tag{2.}\]
and satisfy inequalities \emph{B.} when we replace \(\sigma\) in them by \(\sigma + 1\).

First, the numbers \(k_{\alpha,\sigma+1}\) can always be chosen as required above. For since the rank \(\tau\) of the alternating system \(k_{\alpha\beta}\) \((\alpha,\penalty300  \beta = 1,\penalty300  \ldots \sigma)\) is always even, if it is \(> 2(\sigma - \varrho)\), it is at least \(2(\sigma + 1 - \varrho)\), and so we can choose those \(\sigma\) numbers quite arbitrarily. But if \(\tau = 2(\sigma - \varrho)\), then the \emph{principal minors} \NFolio{F29}{25}of the \(\tau\)\textsuperscript{th} order in that system cannot all vanish (this Journal, vol. 82, p. 242). Suppose, for example, that \(|k_{\alpha\beta}|\) \((\alpha,\penalty300  \beta = 1,\penalty300  \ldots \tau)\) is nonzero. If we now set \(k_{\sigma,\sigma+1} = 1\) and otherwise \(k_{\alpha,\sigma+1} = 0\), then the determinant of the \((\tau + 2)\)\textsuperscript{th} order
\[\begin{vmatrix} k_{11} & \ldots & k_{1\tau} & k_{1\sigma} & k_{1,\sigma+1} \\ \dots & \dots & \dots & \dots & \dots \\ k_{\tau 1} & \ldots & k_{\tau\tau} & k_{\tau\sigma} & k_{\tau,\sigma+1} \\ k_{\sigma 1} & \ldots & k_{\sigma\tau} & k_{\sigma\sigma} & k_{\sigma,\sigma+1} \\ k_{\sigma+1,1} & \ldots & k_{\sigma+1,\tau} & k_{\sigma+1,\sigma} & k_{\sigma+1,\sigma+1} \end{vmatrix} = \begin{vmatrix} k_{11} & \ldots & k_{1\tau} & k_{1\sigma} & 0 \\ \dots & \dots & \dots & \dots & \dots \\ k_{\tau 1} & \ldots & k_{\tau\tau} & k_{\tau\sigma} & 0 \\ k_{\sigma 1} & \ldots & k_{\sigma\tau} & k_{\sigma\sigma} & 1 \\ 0 & \ldots & 0 & -1 & 0 \end{vmatrix} = \begin{vmatrix} k_{11} & \ldots & k_{1\tau} \\ \dots & \dots & \dots \\ k_{\tau 1} & \ldots & k_{\tau\tau}\end{vmatrix}\]
is nonzero.

In what follows let the index \(\lambda\) range from 1 to \(\varrho\), the indices \(\alpha\), \(\beta\) from 1 to \(\sigma\), and the indices \(\gamma\), \(\delta\) from 1 to \(\sigma + 1\). Further, let \(\nu\) be the rank of the system \(a_{\lambda\alpha}\) and \(2\varkappa\) that of the system \(k_{\gamma\delta}\). I will develop two methods for determining the quantities \(a_{\lambda,\sigma+1}\), \(b_{\lambda,\sigma+1}\), the first of which always applies if \(\nu < \varrho\), the second if \(\varkappa > \sigma - \nu\). If \(\nu = \varrho\), then by the stipulation I made about the numbers \(k_{\alpha,\sigma+1}\), we have \(\varkappa > \sigma - \nu\), so in this case the second method always applies, and only the second. If \(\nu < \varrho\) and \(\varkappa > \sigma - \nu\), both methods can be used; but if \(\nu < \varrho\) and \(\varkappa = \sigma - \nu\), only the first. (By Theorem III we cannot have \(\varkappa < \sigma - \nu\).)

I. If \(\nu < \varrho\), we can find a solution of equations \Go{en-q-F29-4-2}{(2.)} for which the rank of the system \(a_{\lambda\gamma}\) is \(\nu + 1\). For that rank to be \(\nu\), it is necessary and sufficient that every solution of the \(\sigma\) equations\FA{q-F29-4-3}
\[\sum\limits_{\lambda} a_{\lambda\alpha} w_\lambda = 0\tag{3.}\]
also satisfy the equation \(\sum\limits_{\lambda} a_{\lambda,\sigma+1} w_\lambda = 0\). If this were the case for every solution \(a_{\lambda,\sigma+1}\), \(b_{\lambda,\sigma+1}\) of equations \Go{en-q-F29-4-2}{(2.)}, which are independent by Theorem II, then, if \(w_\lambda = b_\lambda\) were any solution of equations \Go{en-q-F29-4-3}{(3.)}, the equation \(W \equiv \sum\limits_{\lambda} b_\lambda u_\lambda = 0\) would be a consequence of the equations
\[W_\alpha \equiv \sum\limits_{\lambda} (b_{\lambda\alpha} u_\lambda - a_{\lambda\alpha} v_\lambda) + k_{\alpha,\sigma+1} = 0,\]
and so \(W\) would be a linear combination of the functions \(W_\alpha\),
\[W \equiv \sum p_\beta W_\beta,\]
and we would therefore have\FA{q-F29-4-4}
\[\sum\limits_{\beta} a_{\lambda\beta} p_\beta = 0, \tag{4.}\]
\[\FA{q-F29-4-5}\mathopen{}\sum\limits_{\beta} b_{\lambda\beta} p_\beta = b_\lambda. \tag{5.}\]
\NFolio{F29}{26}Hence we would have
\[\sum\limits_{\beta} k_{\alpha\beta} p_\beta = \sum\limits_{\lambda} [a_{\lambda\alpha} (\sum\limits_{\beta} b_{\lambda\beta} p_\beta) - b_{\lambda\alpha} (\sum\limits_{\beta} a_{\lambda\beta} p_\beta)] = \sum\limits_{\lambda} a_{\lambda\alpha} b_\lambda = 0\]
and thus also\FA{q-F29-4-6}
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta} p^{(0)}_\alpha p_\beta = 0. \tag{6.}\]
But by Theorem \emph{B.}, equations \Go{en-q-F29-4-4}{(4.)} and \Go{en-q-F29-4-6}{(6.)} can hold only if the quantities \(p_\beta\) all vanish. Then by \Go{en-q-F29-4-5}{(5.)} the quantities \(b_\lambda\) would all be zero as well. But if \(\nu < \varrho\), equations \Go{en-q-F29-4-3}{(3.)} can be satisfied by values that do not all vanish.

Now if the rank of the system \(a_{\lambda\gamma}\) is greater by 1 than that of the system \(a_{\lambda\alpha}\), then in every solution of equations\FA{q-F29-4-7}
\[\sum\limits_{\gamma} a_{\lambda\gamma} x_\gamma = 0\tag{7.}\]
we have \(x_{\sigma+1} = 0\). Since by hypothesis the expression \(i \sum\limits_{\alpha,\beta} k_{\alpha\beta} x^{(0)}_\alpha x_\beta\) is positive for every solution of the equations \(\sum\limits_{\alpha} a_{\lambda\alpha} x_\alpha = 0\), the expression\FA{q-F29-4-8}
\[i \sum\limits_{\gamma,\delta} k_{\gamma\delta} x^{(0)}_\gamma x_\delta\tag{8.}\]
is also positive for every solution of equations \Go{en-q-F29-4-7}{(7.)}.

II. If \(\varkappa > \sigma - \nu\), we can find a solution of the \(2\sigma\) equations\FA{q-F29-4-9}
\[\sum\limits_{\gamma} k_{\alpha\gamma} x_\gamma + \sum\limits_{\lambda} a_{\lambda\alpha} y_\lambda = 0, \quad \sum\limits_{\gamma} k_{\alpha\gamma} x_\gamma + \sum\limits_{\lambda} a^{(0)}_{\lambda\alpha} z_\lambda = 0\tag{9.}\]
in which \(x_{\sigma+1} = -1\) and for which expression \Go{en-q-F29-4-8}{(8.)} is positive.

1. The \(2\sigma\) linear forms
\[Y_\alpha \equiv \sum\limits_{\beta} k_{\alpha\beta} x_\beta + \sum\limits_{\lambda} a_{\lambda\alpha} y_\lambda, \quad Z_\alpha \equiv \sum\limits_{\beta} k_{\alpha\beta} x_\beta + \sum\limits_{\lambda} a^{(0)}_{\lambda\alpha} z_\lambda\]
in the \(\sigma + 2\varrho\) variables \(x_\beta\), \(y_\lambda\), \(z_\lambda\) are independent. For if \(\sum\limits_{\alpha} (p_\alpha Y_\alpha + q_\alpha Z_\alpha) \equiv 0\), then
\[\sum\limits_{\alpha} k_{\alpha\beta} (p_\alpha + q_\alpha) = 0, \quad \sum\limits_{\alpha} a_{\lambda\alpha} p_\alpha = 0, \quad \sum\limits_{\alpha} a^{(0)}_{\lambda\alpha} q_\alpha = 0.\]
By the proof of Theorem III, \Go{en-F29-s3}{§ 3}, it follows that the quantities \(p_\alpha\), \(q_\alpha\) all vanish. Therefore the \(2\sigma\) equations \Go{en-q-F29-4-9}{(9.)} are independent and have solutions in which \(x_{\sigma+1}\) is nonzero.

2. Expression \Go{en-q-F29-4-8}{(8.)} cannot vanish for every solution of equations \Go{en-q-F29-4-9}{(9.)}. For suppose it did, and let \(x_\gamma\), \(y_\lambda\), \(z_\lambda\) and \(u_\gamma\), \(v_\lambda\), \(w_\lambda\) be two solutions, so that
\[V_\alpha \equiv \sum\limits_{\gamma} k_{\alpha\gamma} u_\gamma + \sum\limits_{\lambda} a_{\lambda\alpha} v_\lambda = 0, \quad W_\alpha \equiv \sum\limits_{\gamma} k_{\alpha\gamma} u_\gamma + \sum\limits_{\lambda} a^{(0)}_{\lambda\alpha} w_\lambda = 0.\]
Then if \(r\) is an arbitrary quantity, \(x_\gamma + r u_\gamma\), \(y_\lambda + r v_\lambda\), \(z_\lambda + r w_\lambda\) \NFolio{F29}{27}is also a solution. By the hypothesis we are making, therefore,
\[\sum\limits_{\gamma,\delta} k_{\delta\gamma}(x^{(0)}_\delta+r^{(0)}u^{(0)}_\delta)(x_\gamma+ru_\gamma) = 0\]
and so also
\[U \equiv \sum\limits_{\gamma,\delta} k_{\delta\gamma}x^{(0)}_\delta u_\gamma = 0.\]
Thus, for a fixed solution \(x_\gamma\), \(y_\lambda\), \(z_\lambda\) of equations \Go{en-q-F29-4-9}{(9.)}, the linear function \(U\) of the variables \(u_\gamma\), \(v_\lambda\), \(w_\lambda\) vanishes for all values for which the \(2\sigma\) linear functions \(V_\alpha\), \(W_\alpha\) are zero. Hence \(U\) is a linear combination of these functions,
\[U \equiv \sum(p_\alpha V_\alpha+q_\alpha W_\alpha).\]
So for every solution \(x_\gamma\), \(y_\lambda\), \(z_\lambda\) of equations \Go{en-q-F29-4-9}{(9.)} we can determine \(2\sigma\) quantities \(p_\alpha\), \(q_\alpha\) such that the equations\FA{q-F29-4-10}
\[\sum\limits_{\delta} k_{\delta\gamma}x^{(0)}_\delta = \sum\limits_{\alpha} k_{\alpha\gamma}(p_\alpha+q_\alpha), \tag{10.}\]
\[\sum\limits_{\alpha} a_{\lambda\alpha}p_\alpha = 0, \tag{11.}\]
\[\FA{q-F29-4-12}\mathopen{}\sum\limits_{\alpha} a^{(0)}_{\lambda\alpha}q_\alpha = 0 \quad \text{or} \quad \sum\limits_{\alpha} a_{\lambda\alpha}q^{(0)}_\alpha = 0 \tag{12.}\]
hold.

Multiplying the second equation \Go{en-q-F29-4-9}{(9.)} by \(q_\alpha\) and summing over \(\alpha\), we find by relations \Go{en-q-F29-4-12}{(12.)} that
\[\sum\limits_{\alpha,\gamma} k_{\alpha\gamma}x_\gamma q_\alpha = 0 \quad \text{or} \quad \sum\limits_{\beta,\delta} k_{\delta\beta}x^{(0)}_\delta q^{(0)}_\beta = 0.\]

Further, just as in the proof of Theorem III, \Go{en-F29-s3}{§ 3}, equations (11.) and (12.) give
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta}p_\alpha q^{(0)}_\beta = 0.\]
So if we take the first \(\sigma\) equations \Go{en-q-F29-4-10}{(10.)},
\[\sum\limits_{\delta} k_{\delta\beta}x^{(0)}_\delta = \sum\limits_{\alpha} k_{\alpha\beta}(p_\alpha+q_\alpha)\]
multiply the \(\beta\)\textsuperscript{th} by \(q^{(0)}_\beta\) and add, we get
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta}q_\alpha q^{(0)}_\beta = 0.\]
It follows, as above, that the quantities \(q_\alpha\) all vanish. We show in the same way that the quantities \(p_\alpha\) all vanish. Consequently equations \Go{en-q-F29-4-10}{(10.)} reduce to \(\sum\limits_{\delta} k_{\delta\gamma}x^{(0)}_\delta = 0\), or\FA{q-F29-4-13}
\[\sum\limits_{\gamma} k_{\delta\gamma}x_\gamma = 0, \tag{13.}\]
and hence by \Go{en-q-F29-4-9}{(9.)} we also have\FA{q-F29-4-14}
\[\sum\limits_{\lambda} a_{\lambda\alpha}y_\lambda = 0, \quad \sum\limits_{\lambda} a^{(0)}_{\lambda\alpha}z_\lambda = 0. \tag{14.}\]
\NFolio{F29}{28}Among equations \Go{en-q-F29-4-13}{(13.)} and \Go{en-q-F29-4-14}{(14.)} there are \(2\varkappa+2\nu\) independent ones. Since these are consequences of the \(2\sigma\) independent equations \Go{en-q-F29-4-9}{(9.)}, we have \(2\varkappa+2\nu \leq 2\sigma\), or \(\varkappa \leq \sigma-\nu\), contrary to the hypothesis made above.

3. By 1., equations \Go{en-q-F29-4-9}{(9.)} have solutions\FA{q-F29-4-15}
\[x_\gamma = a_\gamma, \quad y_\lambda = b_\lambda, \quad z_\lambda = c_\lambda, \tag{15.}\]
in which \(a_{\sigma+1}\) is nonzero, and by 2. they have solutions \(x_\gamma = A_\gamma\), \(y_\lambda = B_\lambda\), \(z_\lambda = C_\lambda\) for which expression \Go{en-q-F29-4-8}{(8.)} does not vanish. They also have solutions that combine both properties. For if neither of the two above has both properties and \(r\) is an indeterminate quantity, then, as is easy to see, the solution
\[x_\gamma = a_\gamma+rA_\gamma, \quad y_\lambda = b_\lambda+rB_\lambda, \quad z_\lambda = c_\lambda+rC_\lambda\]
has them both. Now let us assume that solution \Go{en-q-F29-4-15}{(15.)} meets the two requirements; then if \(s\) is any nonzero quantity, the solution \(x_\gamma = sa_\gamma\), \(y_\lambda = sb_\lambda\), \(z_\lambda = sc_\lambda\) meets them too. We can therefore assume further that \(a_{\sigma+1} = -1\). But if\FA{q-F29-4-16}
\[\sum\limits_{\gamma} k_{\alpha\gamma}a_\gamma + \sum\limits_{\lambda} a_{\lambda\alpha}b_\lambda = 0, \quad \sum\limits_{\gamma} k_{\alpha\gamma}a_\gamma + \sum\limits_{\lambda} a^{(0)}_{\lambda\alpha}c_\lambda = 0, \tag{16.}\]
then also
\[\sum\limits_{\gamma} k_{\alpha\gamma}a^{(0)}_\gamma + \sum\limits_{\lambda} a_{\lambda\alpha}c^{(0)}_\lambda = 0, \quad \sum\limits_{\gamma} k_{\alpha\gamma}a^{(0)}_\gamma + \sum\limits_{\lambda} a^{(0)}_{\lambda\alpha}b^{(0)}_\lambda = 0;\]
thus \(x_\gamma = a^{(0)}_\gamma\), \(y_\lambda = c^{(0)}_\lambda\), \(z_\lambda = b^{(0)}_\lambda\) is also a solution of equations \Go{en-q-F29-4-9}{(9.)} with the same properties as solution \Go{en-q-F29-4-15}{(15.)}. Now since \(k_{\gamma\delta} = -k_{\delta\gamma}\), we have \(i\sum\limits_{\gamma,\delta} k_{\gamma\delta}a^{(0)}_\gamma a_\delta = -i\sum\limits_{\gamma,\delta} k_{\gamma\delta}a_\gamma a^{(0)}_\delta\), and so expression \Go{en-q-F29-4-8}{(8.)} is positive for one of those two solutions.

4. This proves the existence of a system of quantities \Go{en-q-F29-4-15}{(15.)} that satisfy equations \Go{en-q-F29-4-16}{(16.)}, for which \(a_{\sigma+1} = -1\), and for which \(i\sum\limits_{\gamma,\delta} k_{\gamma\delta}a^{(0)}_\gamma a_\delta\) is positive. I now set\FA{q-F29-4-17}
\[a_{\lambda,\sigma+1} = \sum\limits_{\beta} a_{\lambda\beta}a_\beta, \quad b_{\lambda,\sigma+1} = \sum\limits_{\beta} b_{\lambda\beta}a_\beta+b_\lambda. \tag{17.}\]

Then
\[\sum\limits_{\lambda}(a_{\lambda\alpha}b_{\lambda,\sigma+1}-b_{\lambda\alpha}a_{\lambda,\sigma+1}) = \sum\limits_{\lambda,\beta}[a_{\lambda\alpha}(b_{\lambda\beta}a_\beta+b_\lambda)-b_{\lambda\alpha}a_{\lambda\beta}a_\beta] = \sum\limits_{\beta} k_{\alpha\beta}a_\beta+\sum\limits_{\lambda} a_{\lambda\alpha}b_\lambda,\]
so by the first equation \Go{en-q-F29-4-16}{(16.)},
\[\sum\limits_{\lambda}(a_{\lambda\alpha}b_{\lambda,\sigma+1}-b_{\lambda\alpha}a_{\lambda,\sigma+1}) = k_{\alpha,\sigma+1}.\]

Further, expression \Go{en-q-F29-4-8}{(8.)} is positive for all solutions of equations \Go{en-q-F29-4-7}{(7.)}. This holds by hypothesis for the solutions in which \(x_{\sigma+1} = 0\). Further, expression \Go{en-q-F29-4-8}{(8.)} will be positive for all solutions \NFolio{F29}{29}in which \(x_{\sigma+1}\) is nonzero if it is positive for those in which \(x_{\sigma+1} = -1\). By equations \Go{en-q-F29-4-17}{(17.)}, one such solution is \(x_\gamma = a_\gamma\), since \(a_{\sigma+1} = -1\). The most general solution of this kind is therefore \(x_\gamma = a_\gamma+u_\gamma\), with \(u_{\sigma+1} = 0\) and \(u_\alpha\) any solution of equations \(\sum\limits_{\alpha} a_{\lambda\alpha}u_\alpha = 0\). But for such values of \(u_\alpha\) the expression \(i\sum\limits_{\alpha,\beta} k_{\alpha\beta}u^{(0)}_\alpha u_\beta\), or, since \(u_{\sigma+1} = 0\), \(i\sum\limits_{\gamma,\delta} k_{\gamma\delta}u^{(0)}_\gamma u_\delta\), is positive. If we multiply the second equation \Go{en-q-F29-4-16}{(16.)} by \(u^{(0)}_\alpha\) and sum over \(\alpha\), we find \(\sum\limits_{\alpha,\gamma} k_{\alpha\gamma}a_\gamma u^{(0)}_\alpha = 0\), and so, since \(u_{\sigma+1} = 0\), we have
\[\sum\limits_{\gamma,\delta} k_{\gamma\delta}u^{(0)}_\gamma a_\delta = 0 \quad \text{and} \quad \sum\limits_{\gamma,\delta} k_{\gamma\delta}a^{(0)}_\gamma u_\delta = 0\]
and hence
\[i\sum\limits_{\gamma,\delta} k_{\gamma\delta}x^{(0)}_\gamma x_\delta = i\sum k_{\gamma\delta}(a^{(0)}_\gamma+u^{(0)}_\gamma)(a_\delta+u_\delta) = i\sum k_{\gamma\delta}a^{(0)}_\gamma a_\delta+i\sum k_{\gamma\delta}u^{(0)}_\gamma u_\delta.\]

As the sum of two positive quantities, the first of which is nonzero, this expression is therefore positive and nonzero.

While the system of \(\sigma+1\) periods \(a_{\lambda\gamma}\) that completes the system of \(\sigma\) periods \(a_{\lambda\alpha}\) has rank \(\nu+1\) when we use method I, it has rank \(\nu\) by \Go{en-q-F29-4-17}{(17.)} when we use method II. By repeatedly using the rules just developed, we can complete any given system of quantities \Go{en-q-F29-4-1}{(1.)} that satisfies conditions \emph{A.} and \emph{B.} to a system of \(2\varrho\) periods\FA{q-F29-4-18}
\[a_{\lambda\alpha}, \quad b_{\lambda\alpha} \qquad (\lambda = 1, \ldots \varrho; \; \alpha = 1, \ldots 2\varrho)\tag{18.}\]
that satisfies these conditions when \(\sigma\) is replaced in them by \(2\varrho\). And, as the analysis of the problem shows, in this way we get all systems of quantities with the required properties.

\Head{\SecMark{F29-s5}{§ 5. The bilinear form kαβxαx'β}§ 5. The bilinear form \(\sum k_{\alpha\beta}x_\alpha x'_\beta\).}
If the function \(\varphi(u_1, \ldots u_\varrho)\) satisfies conditions \Go{en-q-F29-1-1}{(1.)}, \Go{en-F29-s1}{§ 1}, if \(s_{\varkappa\lambda} = s_{\lambda\varkappa}\), \(r_\lambda\) and \(q\) are constants, and if
\[E[-\frac{1}{2}\sum\limits_{\varkappa,\lambda} s_{\varkappa\lambda}u_\varkappa u_\lambda-\sum\limits_{\lambda} r_\lambda u_\lambda-q]\varphi(u_1, \ldots u_\varrho) = \psi(u_1, \ldots u_\varrho),\]
then
\[\psi(u_1+a_{1\alpha}, \ldots u_\varrho+a_{\varrho\alpha}) = E[c'_\alpha+\sum\limits_{\lambda} b'_{\lambda\alpha}(u_\lambda+\frac{1}{2}a_{\lambda\alpha})]\psi(u_1, \ldots u_\varrho),\]
where
\[b'_{\lambda\alpha} = b_{\lambda\alpha}-\sum\limits_{\varkappa} s_{\lambda\varkappa}a_{\varkappa\alpha}, \quad c'_\alpha = c_\alpha-\sum\limits_{\lambda} r_\lambda a_{\lambda\alpha}.\tag{1.}\]
\NFolio{F29}{30}Hence
\[k'_{\alpha\beta} = \sum\limits_{\lambda}(a_{\lambda\alpha}b'_{\lambda\beta}-a_{\lambda\beta}b'_{\lambda\alpha}) = \sum\limits_{\lambda}(a_{\lambda\alpha}b_{\lambda\beta}-a_{\lambda\beta}b_{\lambda\alpha})-\sum\limits_{\varkappa,\lambda}s_{\lambda\varkappa}a_{\lambda\alpha}a_{\varkappa\beta}+\sum\limits_{\varkappa,\lambda}s_{\lambda\varkappa}a_{\varkappa\alpha}a_{\lambda\beta} = k_{\alpha\beta},\]
since the last two sums are equal\Fn{More generally, if two functions have the same periods of the first kind, then their product has the same periods too. The bilinear form associated with this function is the sum of those associated with the two given functions. The result above follows once we note that the bilinear form associated with a \emph{Jacobi}an function of order zero vanishes identically.}.

Second, if \(\varphi(u_1, \ldots u_\varrho)\) is transformed into \(\psi(v_1, \ldots v_\varrho)\) by a linear substitution
\[u_\varkappa = h_\varkappa+\sum\limits_{\lambda}h_{\varkappa\lambda}v_\lambda,\]
whose determinant \(|h_{\varkappa\lambda}|\) of the \(\varrho\)\textsuperscript{th} order is nonzero, then equations \Go{en-q-F29-1-1}{(1.)}, \Go{en-F29-s1}{§ 1}, give
\[\psi(v_1+a'_{1\alpha}, \ldots v_\varrho+a'_{\varrho\alpha}) = E[c'_\alpha+\sum\limits_{\lambda}b'_{\lambda\alpha}(v_\lambda+\frac{1}{2}a'_{\lambda\alpha})]\psi(v_1, \ldots v_\varrho),\]
provided that
\[a_{\varkappa\alpha} = \sum\limits_{\lambda}h_{\varkappa\lambda}a'_{\lambda\alpha}, \quad b'_{\varkappa\alpha} = \sum\limits_{\lambda}h_{\lambda\varkappa}b_{\lambda\alpha}, \quad c'_\alpha = c_\alpha+\sum\limits_{\lambda}h_\lambda b_{\lambda\alpha}. \tag{2.}\]
Hence
\[k'_{\alpha\beta} = \sum\limits_{\varkappa}(a'_{\varkappa\alpha}b'_{\varkappa\beta}-a'_{\varkappa\beta}b'_{\varkappa\alpha}) = \sum\limits_{\varkappa,\lambda}(a'_{\varkappa\alpha}h_{\lambda\varkappa}b_{\lambda\beta}-a'_{\varkappa\beta}h_{\lambda\varkappa}b_{\lambda\alpha}) = \sum\limits_{\lambda}(a_{\lambda\alpha}b_{\lambda\beta}-a_{\lambda\beta}b_{\lambda\alpha}) = k_{\alpha\beta}.\]

Thus the two transformations just carried out leave the numbers \(k_{\alpha\beta}\) unchanged, and consequently also the form \(\sum\limits_{\alpha,\beta}k_{\alpha\beta}x_\alpha x'_\beta\), which I call the \emph{alternating bilinear form associated with} the function \(\varphi\).

If \(g_{\alpha\beta}\) are \(\sigma^2\) integers and
\[a'_{\lambda\alpha} = \sum\limits_{\gamma}a_{\lambda\gamma}g_{\gamma\alpha},\]
then \(a'_{\lambda\alpha}\) are also \(\sigma\) periods of the function \(\varphi\), and by formula \Go{en-q-F29-1-6}{(6.)}, \Go{en-F29-s1}{§ 1}, their corresponding periods of the second kind are
\[b'_{\lambda\alpha} = \sum\limits_{\gamma}b_{\lambda\gamma}g_{\gamma\alpha}.\]
The integers \(k'_{\alpha\beta}\) associated with these periods are
\[\begin{aligned} k'_{\alpha\beta} &= \sum\limits_{\lambda}(a'_{\lambda\alpha}b'_{\lambda\beta}-a'_{\lambda\beta}b'_{\lambda\alpha}) = \sum\limits_{\lambda,\gamma,\delta}(a_{\lambda\gamma}g_{\gamma\alpha}b_{\lambda\delta}g_{\delta\beta}-a_{\lambda\delta}g_{\delta\beta}b_{\lambda\gamma}g_{\gamma\alpha}) \\ &= \sum\limits_{\gamma,\delta}g_{\gamma\alpha}g_{\delta\beta}(\sum\limits_{\lambda}a_{\lambda\gamma}b_{\lambda\delta}-a_{\lambda\delta}b_{\lambda\gamma}) = \sum\limits_{\gamma,\delta}k_{\gamma\delta}g_{\gamma\alpha}g_{\delta\beta}. \end{aligned}\]

So if
\[x_\gamma = \sum\limits_{\alpha}g_{\gamma\alpha}y_\alpha, \quad x'_\gamma = \sum\limits_{\alpha}g_{\gamma\alpha}y'_\alpha,\]
then
\[\sum\limits_{\alpha,\beta}k'_{\alpha\beta}y_\alpha y'_\beta = \sum\limits_{\gamma,\delta}k_{\gamma\delta}x_\gamma x'_\delta.\]
Hence the bilinear form \(\sum k'_{\alpha\beta}y_\alpha y'_\beta\) is contained in the form \(\sum k_{\alpha\beta}x_\alpha x'_\beta\). (Cf. this \NFolio{F29}{31}Journal, vol. 86, p. 165; vol. 88, p. 114.) If in particular the determinant of the \(\sigma\)\textsuperscript{th} order \(|g_{\alpha\beta}| = \pm 1\), so that not only can the periods \(a'_{\lambda\alpha}\) be formed from the periods \(a_{\lambda\alpha}\), but these in turn can be formed from the former, then the two bilinear forms are equivalent. Therefore, as long as the periods of the function \(\varphi\) have not been chosen in a definite way, what is associated with it is not a particular alternating form but a whole \emph{class of equivalent forms}, and we can choose the periods so that any prescribed form in this class is associated with the function \(\varphi\).

\Head{\SecMark{F29-s6}{§ 6. Jacobian functions of rank ρ}§ 6. \emph{Jacobi}an functions of rank \(\varrho\).}
I now turn to a closer investigation of the \emph{Jacobi}an functions that have \(\sigma = 2\varrho\) independent periods. If we put \(b_{\lambda\alpha} = a_{\varrho+\lambda,\alpha}\), then relations \(A\). say that the alternating bilinear form \(\sum\limits_{\lambda}{}_{1}^{\varrho}(y_\lambda y'_{\varrho+\lambda}-y_{\varrho+\lambda}y'_\lambda)\) is transformed into the form \(\sum\limits_{\alpha,\beta}k_{\alpha\beta}x_\alpha x'_\beta\) by the cogredient substitutions\FA{q-F29-6-1}
\[y_\gamma = \sum\limits_{\alpha}a_{\gamma\alpha}x_\alpha, \quad y'_\gamma = \sum\limits_{\alpha}a_{\gamma\alpha}x'_\alpha \qquad (\gamma = 1, \ldots 2\varrho).\tag{1.}\]
Hence (this Journal, vol. 86, p. 50) the \emph{Pfaff}ian function of the latter, which I denote by \(|k_{\alpha\beta}|^{\frac{1}{2}}\), is the \emph{Pfaff}ian function of the former, which is \(+1\), multiplied by the determinant of the substitution, so that\FA{q-F29-6-2}
\[|a_{\alpha\beta}| = |k_{\alpha\beta}|^{\frac{1}{2}} = \pm l, \tag{2.}\]
where \(l\) is a nonzero positive integer.

VII. \emph{The determinant of the \(2\varrho\)\textsuperscript{th} order formed from the periods of the first and second kinds of a Jacobian function is always a nonzero integer, whose absolute value is called the order of the Jacobian function.}

VIII. \emph{The determinant of the alternating bilinear form associated with a Jacobian function equals the square of the order of the function.}

For \emph{Jacobi}an functions, conditions \(A\). and \(B\). can be put in another form, which I now proceed to develop (cf. the quotation from Mr. \emph{Weierstrass}'s investigations, this Journal, vol. 94, p. 9). In the determinant \(|k_{\alpha\beta}|\) let\FA{q-F29-6-3}
\[l_{\alpha\beta} = -l_{\beta\alpha}\tag{3.}\]
be the minor corresponding to the element \(k_{\alpha\beta}\). Then \NFolio{F29}{32}if
\[X_\alpha = \sum\limits_{\beta}k_{\alpha\beta}x_\beta, \quad X'_\alpha = \sum\limits_{\beta}k_{\alpha\beta}x'_\beta,\]
we have
\[l^2x_\beta = \sum\limits_{\alpha}l_{\alpha\beta}X_\alpha,\]
and hence by \Go{en-q-F29-6-1}{(1.)},
\[\sum\limits_{\lambda}(y_\lambda y'_{\varrho+\lambda}-y_{\varrho+\lambda}y'_\lambda) = \sum\limits_{\alpha,\beta}k_{\beta\alpha}x_\beta x'_\alpha = \sum\limits_{\beta}x_\beta X'_\beta = \frac{1}{l^2}\sum\limits_{\alpha,\beta}l_{\alpha\beta}X_\alpha X'_\beta.\]
But now
\[X_\alpha = \sum\limits_{\lambda,\beta}(a_{\lambda\alpha}a_{\varrho+\lambda,\beta}-a_{\lambda\beta}a_{\varrho+\lambda,\alpha})x_\beta = \sum\limits_{\lambda}(a_{\lambda\alpha}y_{\varrho+\lambda}-a_{\varrho+\lambda,\alpha}y_\lambda).\]
The function \(\sum\limits_{\alpha,\beta}l_{\alpha\beta}X_\alpha X'_\beta\) is therefore transformed by the substitutions
\[X_\alpha = \sum\limits_{\lambda}(a_{\lambda\alpha}y_{\varrho+\lambda}-b_{\lambda\alpha}y_\lambda), \quad X'_\alpha = \sum\limits_{\lambda}(a_{\lambda\alpha}y'_{\varrho+\lambda}-b_{\lambda\alpha}y'_\lambda)\]
into \(l^2\sum\limits_{\lambda}(y_\lambda y'_{\varrho+\lambda}-y_{\varrho+\lambda}y'_\lambda)\), and so
\[\left\{\begin{gathered} \sum\limits_{\alpha,\beta}l_{\alpha\beta}a_{\varkappa\alpha}a_{\lambda\beta} = 0, \quad \sum\limits_{\alpha,\beta}l_{\alpha\beta}b_{\varkappa\alpha}b_{\lambda\beta} = 0, \\ \sum\limits_{\alpha,\beta}l_{\alpha\beta}a_{\lambda\alpha}b_{\lambda\beta} = l^2, \quad \sum\limits_{\alpha,\beta}l_{\alpha\beta}a_{\varkappa\alpha}b_{\lambda\beta} = 0, \\ |l_{\alpha\beta}| = l^{4\varrho-2}. \end{gathered}\right. \qquad (\varkappa \neq \lambda).\tag{\(A'\).}\]

By Theorem \(B\)., the expression \(i\sum\limits_{\lambda}(\sum\limits_{\alpha}a_{\lambda\alpha}z^{(0)}_\alpha)(\sum\limits_{\beta}b_{\lambda\beta}z_\beta)\) is positive when the \(2\varrho\) variables \(z_\alpha\) satisfy the \(\varrho\) equations \(\sum\limits_{\alpha}a_{\lambda\alpha}z_\alpha = 0\). Now if \(x_\lambda\) \((\lambda = 1, \ldots \varrho)\) are \(\varrho\) independent variables, then, since the determinant \(l\) is nonzero, we can always determine the \(2\varrho\) quantities \(z_\alpha\) so that they satisfy the equations
\[\sum\limits_{\alpha}a_{\lambda\alpha}z_\alpha = 0, \quad \sum\limits_{\alpha}b_{\lambda\alpha}z_\alpha = x_\lambda.\]
If we now set \(A_\alpha = \sum\limits_{\lambda}a_{\lambda\alpha}x_\lambda\), then
\[A_\alpha = \sum\limits_{\lambda,\beta}a_{\lambda\alpha}b_{\lambda\beta}z_\beta = \sum\limits_{\lambda,\beta}(a_{\lambda\alpha}b_{\lambda\beta}-a_{\lambda\beta}b_{\lambda\alpha})z_\beta = \sum\limits_{\beta}k_{\alpha\beta}z_\beta\]
and hence
\[l^2z_\beta = \sum\limits_{\alpha}l_{\alpha\beta}A_\alpha, \quad l^2z^{(0)}_\beta = \sum\limits_{\alpha}l_{\alpha\beta}A^{(0)}_\alpha.\]
Therefore the expression
\[i\sum\limits_{\lambda}(\sum\limits_{\beta}a_{\lambda\beta}z^{(0)}_\beta)(\sum\limits_{\alpha}b_{\lambda\alpha}z_\alpha) = i\sum\limits_{\lambda,\beta}a_{\lambda\beta}z^{(0)}_\beta x_\lambda = i\sum\limits_{\beta}A_\beta z^{(0)}_\beta = \frac{i}{l^2}\sum\limits_{\alpha,\beta}l_{\alpha\beta}A^{(0)}_\alpha A_\beta\]
is positive for all values of the variables \(x_\lambda\) and vanishes only when those variables are all zero. (Cf. this Journal, vol. 95, p. 266.)

\(B'\). \emph{If}
\[A_\alpha = \sum\limits_{\lambda}a_{\lambda\alpha}x_\lambda\tag{4.}\]
\NFolio{F29}{33}\emph{then the expression}\FA{q-F29-6-5}
\[i\sum\limits_{\alpha,\beta}l_{\alpha\beta}A^{(0)}_\alpha A_\beta = \sum\limits_{\varkappa,\lambda}(i\sum\limits_{\alpha,\beta}l_{\alpha\beta}a^{(0)}_{\varkappa\alpha}a_{\lambda\beta})x^{(0)}_\varkappa x_\lambda\tag{5.}\]
\emph{is a positive form in the \(\varrho\) pairs of complex conjugate variables \(x_\lambda\), \(x^{(0)}_\lambda\).}

If \(i\sum\limits_{\alpha,\beta}l_{\alpha\beta}a^{(0)}_{\varkappa\alpha}a_{\lambda\beta} = C_{\varkappa\lambda}\), then in the form \(\sum\limits_{\varkappa,\lambda}C_{\varkappa\lambda}x^{(0)}_\varkappa x_\lambda\) the conjugate coefficients \(C_{\varkappa\lambda}\) and \(C_{\lambda\varkappa}\) are complex conjugates.

Theorems \(A'\). and \(B'\). are entirely equivalent to Theorems \(A\). and \(B\). For by \Go{en-q-F29-6-3}{(3.)}, \(\sum\limits_{\alpha,\beta}l_{\alpha\beta}A_\alpha A_\beta = 0\), so \(\sum\limits_{\alpha,\beta}l_{\alpha\beta}A^{(0)}_\alpha A_\beta = \sum\limits_{\alpha,\beta}l_{\alpha\beta}(A_\alpha+A^{(0)}_\alpha)A_\beta\). By \(B'\)., then, the \(2\varrho\) expressions \(\sum\limits_{\alpha}l_{\alpha\beta}(A_\alpha+A^{(0)}_\alpha)\) can vanish only if the variables \(x_\lambda = 0\). Thus if \(a_{\lambda\alpha} = p_{\lambda\alpha}+ip_{\varrho+\lambda,\alpha}\), \(x_\lambda = \xi_\lambda-i\xi_{\varrho+\lambda}\), it follows from the \(2\varrho\) equations \(\sum\limits_{\alpha}l_{\alpha\beta}(\sum\limits_{\gamma}p_{\gamma\alpha}\xi_\gamma) = 0\) that the \(2\varrho\) variables \(\xi_\gamma\) vanish, and hence the determinants \(|p_{\alpha\beta}|\) and \(|l_{\alpha\beta}|\) are nonzero. Further, by equations \(A'\)., the product of the determinant \(|l_{\alpha\beta}| = l^{4\varrho-2}\) and the square of the determinant \(|a_{\alpha\beta}|\) of the \(2\varrho\)\textsuperscript{th} order is equal to \(l^{4\varrho}\), so the determinant \(|a_{\alpha\beta}|\) cannot vanish either. We now need only go through the steps of this section in reverse order to recover conditions \(A\). and \(B\). from conditions \(A'\). and \(B'\).

We can choose the periods \(a_{\lambda\alpha}\) so that any form equivalent to \(\sum k_{\alpha\beta}x_\alpha x'_\beta\) takes its place. Now in every class there is a form of the shape (this Journal, vol. 86, p. 167)\FA{q-F29-6-6}
\[\sum\limits_{\lambda}k_\lambda(x_\lambda x'_{\varrho+\lambda}-x_{\varrho+\lambda}x'_\lambda), \tag{6.}\]
where
\[l = \pm k_1k_2 \ldots k_\varrho.\tag{7.}\]
The powers of the various prime factors into which the numbers \(k_\lambda\) can be decomposed are completely determined and may be called the \emph{simple elementary divisors of the order \(l\)}. The \(\varrho\) quantities \(k_\lambda\) are called a \emph{system of composite elementary divisors}, or simply \emph{elementary divisors of \(l\)}\Fn{A theta function of the \(k\)\textsuperscript{th} degree is a \emph{Jacobi}an function whose order \(k^\varrho\) decomposes into \(\varrho\) equal elementary divisors \(k\).}. They can be chosen, and in only one way, so that each divides the next\Fn{If \(l_\varrho = |k_{\alpha\beta}|^{\frac{1}{2}}\), if \(l_{\varrho-1}\) is the greatest common divisor of the first partial derivatives of this \emph{Pfaff}ian function with respect to the individual elements \(k_{\alpha\beta}\), if \(l_{\varrho-2}\) is the greatest common divisor of its second derivatives, and so on, then \(k_\varrho = \frac{l_\varrho}{l_{\varrho-1}}\), \(k_{\varrho-1} = \frac{l_{\varrho-1}}{l_{\varrho-2}}\), and so on. I call the number \(k_\lambda\) so defined the \(\lambda\)\textsuperscript{th} \emph{invariant} of the form \(\sum k_{\alpha\beta}x_\alpha x'_\beta\).}.

\NFolio{F29}{34}The periods with which form \Go{en-q-F29-6-6}{(6.)} is associated satisfy the relations
\[\sum\limits_{\lambda}(a_{\lambda\gamma}b_{\lambda,\varrho+\gamma}-a_{\lambda,\varrho+\gamma}b_{\lambda\gamma})=k_\gamma,\quad \sum\limits_{\lambda}(a_{\lambda\alpha}b_{\lambda\beta}-a_{\lambda\beta}b_{\lambda\alpha})=0\qquad(\alpha-\beta\neq\pm\varrho). \tag{A.}\]
I call such a system of periods a \emph{normal} one. Since for this system
\[l_{\gamma,\varrho+\gamma}=\frac{l^2}{k_\gamma},\quad l_{\alpha\beta}=0\qquad(\alpha-\beta\neq\pm\varrho),\]
we have further
\[\left\{\begin{aligned}&\sum\limits_{\gamma}\frac{1}{k_\gamma}(a_{\varkappa\gamma}a_{\lambda,\varrho+\gamma}-a_{\varkappa,\varrho+\gamma}a_{\lambda\gamma})=0,\quad \sum\limits_{\gamma}\frac{1}{k_\gamma}(b_{\varkappa\gamma}b_{\lambda,\varrho+\gamma}-b_{\varkappa,\varrho+\gamma}b_{\lambda\gamma})=0,\\ &\sum\limits_{\gamma}\frac{1}{k_\gamma}(a_{\lambda\gamma}b_{\lambda,\varrho+\gamma}-a_{\lambda,\varrho+\gamma}b_{\lambda\gamma})=1,\quad \sum\limits_{\gamma}\frac{1}{k_\gamma}(a_{\varkappa\gamma}b_{\lambda,\varrho+\gamma}-a_{\varkappa,\varrho+\gamma}b_{\lambda\gamma})=0\qquad(\varkappa\neq\lambda).\end{aligned}\right. \tag{A'.}\]

Finally, if \(A_\alpha\) has the same meaning as above, the expression
\[i\sum\limits_{\gamma}\frac{1}{k_\gamma}(A^{(0)}_\gamma A_{\varrho+\gamma}-A^{(0)}_{\varrho+\gamma}A_\gamma)\tag{B'.}\]
is a positive form. By Theorem V it follows from \(A'\). that the determinant \(|a_{\varkappa\lambda}|\) of the \(\varrho\)\textsuperscript{th} order \((\varkappa,\penalty300  \lambda=1,\penalty300  \ldots \varrho)\) is nonzero, and so is every determinant \(|a_{\lambda\alpha}|\) of the \(\varrho\)\textsuperscript{th} order when \(\alpha\) runs through any \(\varrho\) of the numbers \(1,\penalty300  2,\penalty300  \ldots 2\varrho\) no two of which differ by \(\varrho\). The same consequence can also be derived easily from conditions \(B'\).

\Head{\SecMark{F29-s7}{§ 7. The inequalities B. and B'}§ 7. The inequalities \(B\). and \(B'\).}
There are various ways to give \(\varrho\) inequalities that are necessary and sufficient for the form \Go{en-q-F29-2-4}{(4.)}, \Go{en-F29-s2}{§ 2}, under conditions \Go{en-q-F29-2-1}{(1.)}, \Go{en-F29-s2}{§ 2}, or the form \Go{en-q-F29-6-5}{(5.)}, \Go{en-F29-s6}{§ 6}, to be positive. The following criterion is particularly simple:

IX. \emph{If}
\[L_\lambda=i^{-\lambda}|a_{1\alpha}, \ldots a_{\varrho\alpha},\quad a^{(0)}_{1\alpha}, \ldots a^{(0)}_{\lambda\alpha},\quad b_{\lambda+1,\alpha}, \ldots b_{\varrho\alpha}|\]
\emph{then it is necessary and sufficient that the \(\varrho+1\) real quantities \(L_0,\penalty300  L_1,\penalty300  \ldots L_\varrho\) be nonzero and have the same sign.}

If \(\mu\) is one of the numbers from 1 to \(\varrho\), then expression \Go{en-q-F29-2-4}{(4.)}, \Go{en-F29-s2}{§ 2}, must be positive for the solutions of the \(2\varrho-1\) equations\FA{q-F29-7-1}
\[\sum\limits_{\alpha}a_{\lambda\alpha}x_\alpha=0\;(\lambda=1, \ldots \varrho),\quad \sum\limits_{\alpha}a^{(0)}_{\lambda\alpha}x_\alpha=0\;(\lambda=1, \ldots \mu-1),\quad \sum\limits_{\alpha}b_{\lambda\alpha}x_\alpha=0\;(\lambda=\mu+1, \ldots \varrho).\tag{1.}\]
Since in this case it reduces \NFolio{F29}{35}to \(i(\sum\limits_{\alpha}a_{\mu\alpha}x^{(0)}_\alpha)(\sum\limits_{\beta}b_{\mu\beta}x_\beta)\), it follows that, if we set\FA{q-F29-7-2}
\[-i\sum\limits_{\alpha}a^{(0)}_{\mu\alpha}x_\alpha=p^{(0)},\quad \sum\limits_{\alpha}b_{\mu\alpha}x_\alpha=q,\tag{2.}\]
\(pq\) is positive, so \(p\) and \(q\) are nonzero. Hence neither of the two determinants \(L_\mu\) and \(L_{\mu-1}\) can vanish, because otherwise we would also have \(p^{(0)}=0\) or \(q=0\) for every solution of equations \Go{en-q-F29-7-1}{(1.)}. From \Go{en-q-F29-7-1}{(1.)} and \Go{en-q-F29-7-2}{(2.)} we get\FA{q-F29-7-3}
\[L_\mu q=L_{\mu-1}p^{(0)}, \tag{3.}\]
and so
\[\frac{L_\mu}{L_{\mu-1}}=\frac{p^{(0)}}{q}=\frac{pp^{(0)}}{pq}\]
is real and positive. Since \(L_0=\varepsilon l\) is real by \Go{en-q-F29-6-2}{(2.)}, \Go{en-F29-s6}{§ 6}, \(L_1, \ldots L_\varrho\) are also real and nonzero and have the sign \(\varepsilon\). The same properties hold for all determinants formed from
\[|a_{1\alpha}, \ldots a_{\varrho\alpha},\quad b_{1\alpha}, \ldots b_{\varrho\alpha}|=\varepsilon l\]
by replacing any of its last \(\varrho\) columns by the corresponding columns of the determinant
\[|a_{1\alpha}, \ldots a_{\varrho\alpha},\quad -ia^{(0)}_{1\alpha}, \ldots -ia^{(0)}_{\varrho\alpha}|,\]
that is, for all coefficients of the function\FA{q-F29-7-4}
\[|a_{1\alpha}, \ldots a_{\varrho\alpha},\quad b_{1\alpha}-ia^{(0)}_{1\alpha}u_1, \ldots b_{\varrho\alpha}-ia^{(0)}_{\varrho\alpha}u_\varrho|. \tag{4.}\]
Thus the conditions given in the theorem above are necessary.

I now assume they are satisfied. Since \(L_\mu\) is nonzero, equations \Go{en-q-F29-7-1}{(1.)} have only one solution apart from a constant factor, which I denote by \(x_\alpha=x_{\alpha\mu}\). Then\FA{q-F29-7-5}
\[\sum\limits_{\alpha}a_{\lambda\alpha}x_{\alpha\mu}=0\;(\lambda, \mu=1, \ldots \varrho),\quad \sum\limits_{\alpha}a_{\lambda\alpha}x^{(0)}_{\alpha\mu}=0\;(\lambda<\mu),\quad \sum\limits_{\alpha}b_{\lambda\alpha}x_{\alpha\mu}=0\;(\lambda>\mu). \tag{5.}\]
Since \(L_\lambda\) and \(L_{\lambda-1}\) do not vanish,
\[i\sum\limits_{\alpha}a_{\lambda\alpha}x^{(0)}_{\alpha\lambda}=p_\lambda,\quad \sum\limits_{\alpha}b_{\lambda\alpha}x_{\alpha\lambda}=q_\lambda\]
are nonzero too, and since \(L_\lambda\) and \(L_{\lambda-1}\) have the same sign, \(p_\lambda q_\lambda\) is positive by \Go{en-q-F29-7-3}{(3.)}.

The \(\varrho\) solutions \(x_{\alpha\mu}\) of equations \Go{en-q-F29-2-1}{(1.)}, \Go{en-F29-s2}{§ 2}, are independent. For if \(\sum\limits_{\mu}g_\mu x_{\alpha\mu}=0\), then by adding the \(\varrho-1\) equations \(g_\mu\sum\limits_{\alpha}a^{(0)}_{1\alpha}x_{\alpha\mu}=0\) \((\mu=2, \ldots \varrho)\) we get the equation \(g_1p^{(0)}_1=0\) and hence \(g_1=0\). In the same way we show that \(g_2, \ldots g_\varrho\) vanish in turn.

\NFolio{F29}{36}Since \(L_0\) is nonzero, the \(\varrho\) equations \Go{en-q-F29-2-1}{(1.)}, \Go{en-F29-s2}{§ 2}, are independent and so have no more than \(\varrho\) independent solutions. Thus if \(z_1, \ldots z_\varrho\) are variables, their most general solution is \(x_\alpha=\sum\limits_{\mu}x_{\alpha\mu}z_\mu\), and consequently
\[i\sum k_{\alpha\beta}x^{(0)}_\alpha x_\beta=i\sum k_{\alpha\beta}x^{(0)}_{\alpha\mu}z^{(0)}_\mu x_{\beta\nu}z_\nu,\]
or, if we set
\[i\sum\limits_{\alpha,\beta}k_{\alpha\beta}x^{(0)}_{\alpha\mu}x_{\beta\nu}=h_{\mu\nu},\]
\[i\sum\limits_{\alpha,\beta}k_{\alpha\beta}x^{(0)}_\alpha x_\beta=\sum\limits_{\mu,\nu}h_{\mu\nu}z^{(0)}_\mu z_\nu.\]
If \(\mu>\nu\), then
\[h_{\mu\nu}=i\sum\limits_{\lambda,\alpha,\beta}(a_{\lambda\alpha}b_{\lambda\beta}-a_{\lambda\beta}b_{\lambda\alpha})x^{(0)}_{\alpha\mu}x_{\beta\nu}=i\sum\limits_{\lambda}(\sum\limits_{\alpha}a_{\lambda\alpha}x^{(0)}_{\alpha\mu})(\sum\limits_{\beta}b_{\lambda\beta}x_{\beta\nu})=0,\]
since by \Go{en-q-F29-7-5}{(5.)} at least one of the two factors vanishes in each term of the sum (over \(\lambda\)). If \(\mu<\nu\), then \(h_{\mu\nu}=h^{(0)}_{\nu\mu}=0\). Further,
\[h_{\mu\mu}=i\sum\limits_{\lambda}(\sum\limits_{\alpha}a_{\lambda\alpha}x^{(0)}_{\alpha\mu})(\sum\limits_{\beta}b_{\lambda\beta}x_{\beta\mu})=i(\sum\limits_{\alpha}a_{\mu\alpha}x^{(0)}_{\alpha\mu})(\sum\limits_{\beta}b_{\mu\beta}x_{\beta\mu})=p_\mu q_\mu,\]
and consequently
\[i\sum\limits_{\alpha,\beta}k_{\alpha\beta}x^{(0)}_\alpha x_\beta=\sum\limits_{\lambda}p_\lambda q_\lambda z^{(0)}_\lambda z_\lambda\]
is a positive form in the pairs of variables \(z_\lambda, z^{(0)}_\lambda\).

Multiplying determinant \Go{en-q-F29-7-4}{(4.)} by
\[|b_{1\alpha}, \ldots b_{\varrho\alpha},\quad -a_{1\alpha}, \ldots -a_{\varrho\alpha}|=\varepsilon l,\]
we get\FA{q-F29-7-6}
\[|k_{\alpha\beta}+i\sum\limits_{\lambda}a^{(0)}_{\lambda\alpha}a_{\lambda\beta}u_\lambda|\tag{6.}\]
or, if we put \(u_\lambda=\frac{1}{v_\lambda}\),\FA{q-F29-7-7}
\[i^{-\varrho}\begin{vmatrix}k_{11}&\ldots&k_{1,2\varrho}&a_{11}&\ldots&a_{\varrho1}\\ \dots&\dots&\dots&\dots&\dots&\dots\\ k_{2\varrho,1}&\ldots&k_{2\varrho,2\varrho}&a_{1,2\varrho}&\ldots&a_{\varrho,2\varrho}\\ a^{(0)}_{11}&\ldots&a^{(0)}_{1,2\varrho}&iv_1&\ldots&0\\ \dots&\dots&\dots&\dots&\dots&\dots\\ a^{(0)}_{\varrho1}&\ldots&a^{(0)}_{\varrho,2\varrho}&0&\ldots&iv_\varrho\end{vmatrix}. \tag{7.}\]
All coefficients of function \Go{en-q-F29-7-6}{(6.)} or \Go{en-q-F29-7-7}{(7.)} are therefore positive, and for this it is necessary and sufficient that for \(\lambda=1, \ldots \varrho\) the determinant\FA{q-F29-7-8}
\[i^{-\lambda}\begin{vmatrix}k_{11}&\ldots&k_{1,2\varrho}&a_{11}&\ldots&a_{\lambda1}\\ \dots&\dots&\dots&\dots&\dots&\dots\\ k_{2\varrho,1}&\ldots&k_{2\varrho,2\varrho}&a_{1,2\varrho}&\ldots&a_{\lambda,2\varrho}\\ a^{(0)}_{11}&\ldots&a^{(0)}_{1,2\varrho}&0&\ldots&0\\ \dots&\dots&\dots&\dots&\dots&\dots\\ a^{(0)}_{\lambda1}&\ldots&a^{(0)}_{\lambda,2\varrho}&0&\ldots&0\end{vmatrix} \tag{8.}\]
\NFolio{F29}{37}be positive. If, as in \Go{en-F29-s6}{§ 6},
\[C_{\mu\nu}=i\sum\limits_{\alpha,\beta}l_{\alpha\beta}a^{(0)}_{\mu\alpha}a_{\nu\beta},\]
then expression \Go{en-q-F29-7-8}{(8.)} is equal to
\[\frac{1}{l^{2\lambda-2}}|C_{\mu\nu}|\qquad(\mu, \nu=1, \ldots \lambda)\]
and expression \Go{en-q-F29-7-7}{(7.)} to
\[\frac{1}{l^{2\varrho-2}}|C_{\mu\nu}+l^2v_\nu e_{\mu\nu}|\qquad(\mu, \nu=1, \ldots \varrho),\]
where \(e_{\mu\nu}=1\) or \(0\), according as \(\mu\) and \(\nu\) are equal or different. (Cf. this Journal, vol. 86, p. 54.)

\Head{\SecMark{F29-s8}{§ 8. Determining functions with prescribed periods}§ 8. Determining functions with prescribed periods.}
For an alternating bilinear form \(\sum k_{\alpha\beta}x_\alpha x'_\beta\) to be contained in another, \(\sum k'_{\alpha\beta}X_\alpha X'_\beta\), it is necessary and sufficient that each invariant of the first be divisible by the corresponding invariant of the second (this Journal, vol. 86, p. 165; vol. 88, p. 114). Hence every form \(\sum k_{\alpha\beta}x_\alpha x'_\beta\) is contained in the form \(\sum(X_\lambda X'_{\varrho+\lambda}-X_{\varrho+\lambda}X'_\lambda)\), whose invariants are 1. If \(X_\alpha=\sum\limits_{\beta}g_{\alpha\beta}x_\beta\), \(X'_\alpha=\sum\limits_{\beta}g_{\alpha\beta}x'_\beta\) are the substitutions\Fn{If the system of periods \(a_{\lambda\alpha}\) is normal, we can set \(g_{\lambda\lambda}=k_\lambda\), \(g_{\varrho+\lambda,\varrho+\lambda}=1\) and, when \(\alpha\) differs from \(\beta\), \(g_{\alpha\beta}=0\).} that transform the latter form into the former, then\FA{q-F29-8-1}
\[k_{\alpha\beta}=\sum\limits_{\lambda}(g_{\lambda\alpha}g_{\varrho+\lambda,\beta}-g_{\lambda\beta}g_{\varrho+\lambda,\alpha}), \tag{1.}\]
and the determinant of the substitution is
\[|g_{\alpha\beta}|=|k_{\alpha\beta}|^{\frac{1}{2}}=\pm l. \tag{2.}\]
If \(G\) is the system of \(2\varrho\) linear forms
\[X_\alpha=\sum\limits_{\beta}g_{\alpha\beta}x_\beta, \tag{3.}\]
then the system of \(2\varrho\) integers \(X_\alpha\) is called \emph{congruent} to \(0\pmod{G}\) if the corresponding quantities \(x_\beta\) are integers. Further, two systems of \(2\varrho\) numbers each, \(Y_\alpha\) and \(Z_\alpha\), are called congruent \(\pmod{G}\) if the system \(Y_\alpha-Z_\alpha=X_\alpha\) is congruent to \(0\). The number of incongruent systems of numbers \(\pmod{G}\) is \(l\). (This Journal, vol. 86, p. 175.)

If we set\FA{q-F29-8-4}
\[a_{\lambda\alpha}=\sum\limits_{\gamma}A_{\lambda\gamma}g_{\gamma\alpha},\quad b_{\lambda\alpha}=\sum\limits_{\gamma}B_{\lambda\gamma}g_{\gamma\alpha},\quad c_\alpha=\sum\limits_{\gamma}C_\gamma g_{\gamma\alpha}+\frac{1}{2}\sum\limits_{\varkappa}g_{\varkappa\alpha}g_{\varrho+\varkappa,\alpha}, \tag{4.}\]
\NFolio{F29}{38}then\FA{q-F29-8-5}
\[\sum\limits_{\alpha} a_{\lambda\alpha}x_{\alpha} = \sum\limits_{\alpha} A_{\lambda\alpha}X_{\alpha}, \quad \sum\limits_{\alpha} b_{\lambda\alpha}x_{\alpha} = \sum\limits_{\alpha} B_{\lambda\alpha}X_{\alpha}\tag{5.}\]
and hence
\[\begin{aligned} \sum\limits_{\alpha,\beta} k_{\alpha\beta}x_{\alpha}x'_{\beta} &= \sum\limits_{\lambda}((\sum\limits_{\alpha} a_{\lambda\alpha}x_{\alpha})(\sum\limits_{\beta} b_{\lambda\beta}x'_{\beta}) - (\sum\limits_{\beta} a_{\lambda\beta}x'_{\beta})(\sum\limits_{\alpha} b_{\lambda\alpha}x_{\alpha})) \\ &= \sum\limits_{\lambda}((\sum\limits_{\alpha} A_{\lambda\alpha}X_{\alpha})(\sum\limits_{\beta} B_{\lambda\beta}X'_{\beta}) - (\sum\limits_{\beta} A_{\lambda\beta}X'_{\beta})(\sum\limits_{\alpha} B_{\lambda\alpha}X_{\alpha})) \\ &= \sum\limits_{\lambda,\alpha,\beta}(A_{\lambda\alpha}B_{\lambda\beta} - A_{\lambda\beta}B_{\lambda\alpha})X_{\alpha}X'_{\beta}. \end{aligned}\]
But by hypothesis\FA{q-F29-8-6}
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta}x_{\alpha}x'_{\beta} = \sum\limits_{\lambda}(X_{\lambda}X'_{\varrho+\lambda} - X_{\varrho+\lambda}X'_{\lambda}) = \sum\limits_{\alpha,\beta} i_{\alpha\beta}X_{\alpha}X'_{\beta}, \tag{6.}\]
where \(i_{\lambda,\varrho+\lambda} = 1\), \(i_{\varrho+\lambda,\lambda} = -1\), and \(i_{\alpha\beta} = 0\) if \(\alpha-\beta\) is not equal to \(\pm\varrho\). Hence\FA{q-F29-8-7}
\[\sum\limits_{\lambda}(A_{\lambda\alpha}B_{\lambda\beta} - A_{\lambda\beta}B_{\lambda\alpha}) = i_{\alpha\beta}, \tag{7.}\]
or, if \(p_{\alpha}\), \(p'_{\alpha}\) are integers and we set
\[\begin{aligned} A_{\lambda} &= \sum\limits_{\alpha} A_{\lambda\alpha}p_{\alpha}, & B_{\lambda} &= \sum\limits_{\alpha} B_{\lambda\alpha}p_{\alpha}, & C &= \sum\limits_{\alpha} C_{\alpha}p_{\alpha} + \frac{1}{2}\sum\limits_{\varkappa} p_{\varkappa}p_{\varrho+\varkappa}, \\ A'_{\lambda} &= \sum\limits_{\alpha} A_{\lambda\alpha}p'_{\alpha}, & B'_{\lambda} &= \sum\limits_{\alpha} B_{\lambda\alpha}p'_{\alpha}, & C' &= \sum\limits_{\alpha} C_{\alpha}p'_{\alpha} + \frac{1}{2}\sum\limits_{\varkappa} p'_{\varkappa}p'_{\varrho+\varkappa},\end{aligned}\]
then\FA{q-F29-8-8}
\[\sum(A_{\lambda}B'_{\lambda} - B_{\lambda}A'_{\lambda}) = \sum(p_{\varkappa}p'_{\varrho+\varkappa} - p_{\varrho+\varkappa}p'_{\varkappa}). \tag{8.}\]
Since the form \(i\sum\limits_{\alpha,\beta} k_{\alpha\beta}x^{(0)}_{\alpha}x_{\beta}\) is positive under the conditions \(\sum\limits_{\alpha} a_{\lambda\alpha}x_{\alpha} = 0\), by \Go{en-q-F29-8-5}{(5.)} and \Go{en-q-F29-8-6}{(6.)} the form \(i\sum\limits_{\lambda}(X^{(0)}_{\lambda}X_{\varrho+\lambda} - X^{(0)}_{\varrho+\lambda}X_{\lambda})\) is also positive under the conditions \(\sum\limits_{\alpha} A_{\lambda\alpha}X_{\alpha} = 0\). In the same way that Theorems \(A'\). and \(B'\). were derived from Theorems \(A\). and \(B\). in \Go{en-F29-s6}{§ 6}, it follows that\FA{q-F29-8-9}
\[i\sum\limits_{\varkappa,\lambda,\nu}(A^{(0)}_{\varkappa\nu}A_{\lambda,\varrho+\nu} - A^{(0)}_{\varkappa,\varrho+\nu}A_{\lambda\nu})x^{(0)}_{\varkappa}x_{\lambda}\tag{9.}\]
is a positive form in the \(\varrho\) pairs of variables \(x_{\lambda}\), \(x^{(0)}_{\lambda}\). But with the help of the transformations developed in \Go{en-F29-s5}{§ 5} and the theory of theta series, it is well known that one can show that there is always one, and, apart from a constant factor, only one \emph{Jacobi}an function (of order one) that has the quantities \(A_{\lambda\alpha}\), \(B_{\lambda\alpha}\) satisfying conditions \Go{en-q-F29-8-7}{(7.)} and \Go{en-q-F29-8-9}{(9.)} as its periods of the first and second kinds, and has arbitrarily prescribed parameters \(C_{\alpha}\). I denote it by \(\Theta(u_1,\penalty300  \ldots u_{\varrho}; C_1,\penalty300  \ldots C_{2\varrho})\), or more simply by \(\Theta(u_{\lambda}, C_{\alpha})\).

If we write the function \(\varphi(u_1, \ldots u_{\varrho})\) briefly as \(\varphi(u_{\lambda})\) and set\Fn{The argument that follows is modeled on Mr. \emph{Weierstrass}'s investigations of theta functions, which Mr. \emph{Schottky} presents in his book \emph{Abriss einer Theorie der Abelschen Functionen von drei Variabeln} \textup{[Outline of a Theory of Abelian Functions of Three Variables]}.}\NFolio{F29}{39}
\[\varphi(u_{\lambda}+A_{\lambda})E[-C-\sum B_{\lambda}(u_{\lambda}+\frac{1}{2}A_{\lambda})] = \varphi(u_1, \ldots u_{\varrho}; p_1, \ldots p_{2\varrho}) = \varphi(u_{\lambda}, p_{\alpha}),\]
then with the help of equation \Go{en-q-F29-8-8}{(8.)} we find\FA{q-F29-8-10}
\[\varphi(u_{\lambda}+A_{\lambda}, p'_{\alpha}) = E[C+\sum B_{\lambda}(u_{\lambda}+\frac{1}{2}A_{\lambda})]\varphi(u_{\lambda}, p_{\alpha}+p'_{\alpha}). \tag{10.}\]
If the system of numbers satisfies \(p_{\alpha} \equiv 0 \pmod{G}\), so that
\[p_{\alpha} = \sum\limits_{\beta} g_{\alpha\beta}n_{\beta},\]
then, on setting
\[a_{\lambda} = \sum\limits_{\alpha} a_{\lambda\alpha}n_{\alpha}, \quad b_{\lambda} = \sum\limits_{\alpha} b_{\lambda\alpha}n_{\alpha}, \quad c = \sum\limits_{\alpha} c_{\alpha}n_{\alpha} + \frac{1}{2}\sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta}n_{\alpha}n_{\beta},\tag{11.}\]
we have\FA{q-F29-8-12}
\[A_{\lambda} = a_{\lambda}, \quad B_{\lambda} = b_{\lambda}, \quad C = c+g, \tag{12.}\]
where
\[2g = \sum\limits_{\lambda} p_{\lambda}p_{\varrho+\lambda} - \sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta}n_{\alpha}n_{\beta} - \sum\limits_{\lambda,\alpha} g_{\lambda\alpha}g_{\varrho+\lambda,\alpha}n_{\alpha}.\]
By \Go{en-q-F29-8-1}{(1.)},
\[\begin{aligned} \sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta}n_{\alpha}n_{\beta} &= \sum\limits_{\lambda}\sideset{}{'}\sum\limits_{\alpha,\beta}(g_{\lambda\alpha}g_{\varrho+\lambda,\beta} - g_{\varrho+\lambda,\alpha}g_{\lambda\beta})n_{\alpha}n_{\beta} \\ &\equiv \sum\limits_{\lambda}\sideset{}{'}\sum\limits_{\alpha,\beta}(g_{\lambda\alpha}g_{\varrho+\lambda,\beta} + g_{\varrho+\lambda,\alpha}g_{\lambda\beta})n_{\alpha}n_{\beta} \pmod{2},\end{aligned}\]
and hence
\[\begin{gathered} \sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta}n_{\alpha}n_{\beta} + \sum\limits_{\lambda,\alpha} g_{\lambda\alpha}g_{\varrho+\lambda,\alpha}n_{\alpha} \\ \equiv \sum\limits_{\lambda}(\sum\limits_{\alpha<\beta} g_{\lambda\alpha}g_{\varrho+\lambda,\beta}n_{\alpha}n_{\beta} + \sum\limits_{\alpha>\beta} g_{\lambda\alpha}g_{\varrho+\lambda,\beta}n_{\alpha}n_{\beta} + \sum\limits_{\alpha} g_{\lambda\alpha}g_{\varrho+\lambda,\alpha}n_{\alpha}^2) \\ = \sum\limits_{\lambda}\sum\limits_{\alpha,\beta} g_{\lambda\alpha}g_{\varrho+\lambda,\beta}n_{\alpha}n_{\beta} = \sum\limits_{\lambda} p_{\lambda}p_{\varrho+\lambda}, \end{gathered}\]
so that \(g\) is an integer. Now by equation \Go{en-q-F29-1-6}{(6.)}, \Go{en-F29-s1}{§ 1},
\[\begin{gathered} \varphi(u_{\lambda}+a_{\lambda}, p'_{\alpha}) = \varphi(u_{\lambda}+A'_{\lambda}+a_{\lambda})E[-C'-\sum B'_{\lambda}(u_{\lambda}+a_{\lambda}+\frac{1}{2}A'_{\lambda})] \\ = \varphi(u_{\lambda}+A'_{\lambda})E[c+\sum b_{\lambda}(u_{\lambda}+A'_{\lambda}+\frac{1}{2}a_{\lambda})-C'-\sum B'_{\lambda}(u_{\lambda}+a_{\lambda}+\frac{1}{2}A'_{\lambda})]\end{gathered}\]
and since
\[\sum(a_{\lambda}B'_{\lambda} - b_{\lambda}A'_{\lambda}) = \sum(A_{\lambda}B'_{\lambda} - B_{\lambda}A'_{\lambda})\]
is an integer, we therefore have\FA{q-F29-8-13}
\[\varphi(u_{\lambda}+a_{\lambda}, p'_{\alpha}) = E[c+\sum b_{\lambda}(u_{\lambda}+\frac{1}{2}a_{\lambda})]\varphi(u_{\lambda}, p'_{\alpha}). \tag{13.}\]
Thus if we call two \emph{Jacobi}an functions with the same periods and parameters \emph{like-changing} (with respect to the system of periods under consideration), then the functions \(\varphi(u_{\lambda}, p_{\alpha})\) and \(\varphi(u_{\lambda})\) are like-changing. From equations \Go{en-q-F29-8-10}{(10.)}, \Go{en-q-F29-8-12}{(12.)}, and \Go{en-q-F29-8-13}{(13.)} it follows that \(\varphi(u_{\lambda},\penalty300  p_{\alpha}+p'_{\alpha}) = \varphi(u_{\lambda},\penalty300  p'_{\alpha})\) if \(p_{\alpha} \equiv 0 \pmod{G}\). The function \(\varphi(u_{\lambda}, p_{\alpha})\) therefore remains unchanged when the numbers \(p_{\alpha}\) are replaced by numbers congruent to them \(\pmod{G}\).

Now let \(n_{\beta}\) be integers, let \(N_{\alpha}\) be the rational numbers determined by equations
\[n_{\beta} = \sum\limits_{\alpha} g_{\alpha\beta}N_{\alpha},\]
\NFolio{F29}{40}and let
\[\sum\limits_{p_1, \ldots p_{2\varrho}} E[-\sum\limits_{\alpha} p_{\alpha}N_{\alpha}]\varphi(u_{\lambda}, p_{\alpha}) = \psi(u_{\lambda}),\]
where the system of numbers \(p_{\alpha}\) runs through any complete residue system \(\pmod{G}\). Then by \Go{en-q-F29-8-10}{(10.)},
\[\psi(u_{\lambda}+A'_{\lambda}) = E[C'+\sum B'_{\lambda}(u_{\lambda}+\frac{1}{2}A'_{\lambda})]\sum E[-\sum\limits_{\alpha} p_{\alpha}N_{\alpha}]\varphi(u_{\lambda}, p_{\alpha}+p'_{\alpha}),\]
so that, on replacing \(p_{\alpha}\) by \(p_{\alpha}-p'_{\alpha}\),
\[\psi(u_{\lambda}+A'_{\lambda}) = E[C'+\sum N_{\alpha}p'_{\alpha}+\sum B'_{\lambda}(u_{\lambda}+\frac{1}{2}A'_{\lambda})]\psi(u_{\lambda}).\]
Thus if \(p'_{\alpha} = 1\) and, when \(\beta\) differs from \(\alpha\), \(p'_{\beta} = 0\), then\FA{q-F29-8-14}
\[\psi(u_{\lambda}+A_{\lambda\alpha}) = E[C_{\alpha}+N_{\alpha}+\sum\limits_{\lambda} B_{\lambda\alpha}(u_{\lambda}+\frac{1}{2}A_{\lambda\alpha})]\psi(u_{\lambda}),\tag{14.}\]
and therefore by the theorem mentioned above, \(\psi(u_{\lambda}) = l \ldotp L_{n_1, \ldots n_{2\varrho}}\Theta(u_{\lambda},\penalty300  C_{\alpha}+N_{\alpha})\), where \(L_{n_1, \ldots n_{2\varrho}}\) is a constant.

If \(G'\) is the system of \(2\varrho\) linear forms \(\sum\limits_{\alpha} g_{\alpha\beta}x_{\alpha}\), then when \(n_{\beta} \equiv 0 \pmod{G'}\), the quantities \(N_{\alpha}\) are integers, so \(E[-\sum p_{\alpha}N_{\alpha}] = 1\). Thus if \(n_{\beta}\) is any system of numbers, \(E[-\sum p_{\alpha}N_{\alpha}]\) remains unchanged when that system is replaced by one congruent to it \(\pmod{G'}\). I now substitute in the equation\FA{q-F29-8-15}
\[\sum\limits_{p_1, \ldots p_{2\varrho}} E[-\sum\limits_{\alpha} p_{\alpha}N_{\alpha}]\varphi(u_{\lambda}, p_{\alpha}) = l \ldotp L_{n_1, \ldots n_{2\varrho}}\Theta(u_{\lambda}, C_{\alpha}+N_{\alpha})\tag{15.}\]
the various systems of numbers of any complete residue system \(\pmod{G'}\) for \(n_{\beta}\) and add the \(l\) equations so found. If \(P_{\beta}\) are the rational numbers determined by equations
\[p_{\alpha} = \sum\limits_{\beta} g_{\alpha\beta}P_{\beta},\]
then
\[\sum p_{\alpha}N_{\alpha} = \sum P_{\beta}n_{\beta}.\]
If \(p_{\alpha} \equiv 0 \pmod{G}\), the quantities \(P_{\beta}\) are integers, so \(\sum p_{\alpha}N_{\alpha}\) is an integer and therefore \(\sum\limits_{n_1, \ldots n_{2\varrho}} E[-\sum p_{\alpha}N_{\alpha}] = l\). But if \(p_{\alpha} \equiv 0 \pmod{G}\) does not hold, the numbers \(P_{\beta}\) are not all integers. If \(P_{\gamma}\) is not an integer and in the sum \(\sum\limits_{n_1, \ldots n_{2\varrho}} E[-\sum P_{\beta}n_{\beta}] = s\) we replace \(n_{\gamma}\) by \(n_{\gamma}-1\), we get \(s = E[P_{\gamma}]s\), and hence \(s = 0\).

Adding the \(l\) equations \Go{en-q-F29-8-15}{(15.)} therefore gives\FA{q-F29-8-16}
\[\varphi(u_1, \ldots u_{\varrho}) = \sum\limits_{n_1, \ldots n_{2\varrho}} L_{n_1, \ldots n_{2\varrho}}\Theta(u_{\lambda}, C_{\alpha}+N_{\alpha}). \tag{16.}\]

The function \(\Theta(u_{\lambda}, C_{\alpha}+N_{\alpha})\) is a \emph{Jacobi}an function of order one with the periods \(A_{\lambda\alpha}\), \(B_{\lambda\alpha}\) and the parameters \(C_{\alpha}+N_{\alpha}\), but \NFolio{F29}{41}a \emph{Jacobi}an function of the \(l\)\textsuperscript{th} order with the periods \(a_{\lambda\alpha}\), \(b_{\lambda\alpha}\) and the parameters \(c_\alpha\). The \(l\) functions \(\Theta(u_\lambda, C_\alpha+N_\alpha)\) are linearly independent, as we see from the argument above by choosing for \(\varphi(u_1, \ldots u_\varrho)\) a function that is identically zero. We therefore have the theorems:

X. \emph{The number of linearly independent like-changing Jacobian functions equals their order.}

XI. \emph{Among any \(l+1\) like-changing Jacobian functions of the \(l\)\textsuperscript{th} order there is a homogeneous linear relation with constant coefficients.}

A homogeneous polynomial of the \(n\)\textsuperscript{th} degree in any \(r\) functions like-changing with \(\varphi\) is, by formula \Go{en-q-F29-6-2}{(2.)}, \Go{en-F29-s6}{§ 6}, a \emph{Jacobi}an function of order \(l n^\varrho\). The number of terms in such a polynomial is \(\binom{n+r-1}{r-1}\). If this number is greater than \(l n^\varrho\), that is, if
\[\left(1+\frac{1}{n}\right)\left(1+\frac{2}{n}\right)\cdots\left(1+\frac{r-1}{n}\right) > (r-1)!\, l n^{\varrho+1-r},\]
then by Theorem XI we can assign values to the coefficients of the function so that it vanishes identically. As \(n\) increases, the left-hand side of that inequality approaches the limit 1, while the right-hand side, if \(r > \varrho+1\), approaches the limit 0. So under this condition we can always choose \(n\) large enough for the inequality to hold. This gives the theorem stated by Mr. \emph{Weierstrass} (Berliner Monatsberichte 1869):

XII. \emph{Among any \(\varrho+2\) like-changing Jacobian functions of rank \(\varrho\) there is a homogeneous algebraic equation.}

The arguments above, together with those of \Go{en-F29-s4}{§ 4}, show that conditions \emph{A.} and \emph{B.} are not only necessary but also sufficient for the existence of a function satisfying the \(\sigma\) equations \Go{en-q-F29-1-1}{(1.)}, \Go{en-F29-s1}{§ 1}. For first we complete the system of \(\sigma\) periods \Go{en-q-F29-4-1}{(1.)}, \Go{en-F29-s4}{§ 4}, to a system of \(2\varrho\) periods \Go{en-q-F29-4-18}{(18.)}, \Go{en-F29-s4}{§ 4}, according to the rules developed there. Then, as shown above, there is a function \(\varphi\) that satisfies equations \Go{en-q-F29-1-1}{(1.)}, \Go{en-F29-s1}{§ 1}, not only for \(\alpha = 1, \ldots \sigma\) but even for \(\alpha = 1, \ldots 2\varrho\). If we complete the \(\sigma\) given periods in several different ways to \(2\varrho\) periods, and the \(\sigma\) given parameters to \(2\varrho\) parameters, and each time form functions \(\varphi\) with these \(2\varrho\) periods and parameters, then a linear combination of them with constant coefficients also satisfies equations \Go{en-q-F29-1-1}{(1.)}, \Go{en-F29-s1}{§ 1}. More generally, we can satisfy them by treating the quantities \(a_{\lambda\alpha}\), \(b_{\lambda\alpha}\), \(c_\alpha\) in the function \(\varphi(u_1, \ldots u_\varrho)\) \NFolio{F29}{42}as constants for \(\alpha = 1, \ldots \sigma\), but as variables for \(\alpha = \sigma+1, \ldots 2\varrho\), whose variation is restricted by conditions \emph{A.} and \emph{B.}, and integrating the product of \(\varphi\) and an arbitrary function of these variables between limits within which conditions \emph{A.} and \emph{B.} never cease to hold.

\Head{\SecMark{F29-s9}{§ 9. Primitive periods}§ 9. Primitive periods.}
To complete the result of the preceding section, we still have to show that among the functions like-changing with \(\varphi\) there are some for which the \(2\varrho\) periods \(a_{\lambda\alpha}\) are primitive. If \(\varphi\) has a period that is not an integral linear combination of the periods \(a_{\lambda\alpha}\), it must still be a combination of them with rational coefficients, because \(\varphi\) cannot have more than \(2\varrho\) independent periods. Let\FA{q-F29-9-1}
\[a_\lambda = \frac{1}{n}\sum\limits_{\alpha} n_\alpha a_{\lambda\alpha}\tag{1.}\]
be such a period, where \(n\), \(n_1\), \(\ldots\) \(n_{2\varrho}\) have no common divisor greater than one. From the equation\FA{q-F29-9-2}
\[\varphi(u_1+a_1, \ldots u_\varrho+a_\varrho) = E[c+\sum b_\lambda(u_\lambda+\frac{1}{2}a_\lambda)]\varphi(u_1, \ldots u_\varrho)\tag{2.}\]
it follows that
\[\varphi(u_1+na_1, \ldots u_\varrho+na_\varrho) = E[nc+\sum nb_\lambda(u_\lambda+\frac{1}{2}na_\lambda)]\varphi(u_1, \ldots u_\varrho).\]
Now since, on the other hand, formula \Go{en-q-F29-1-6}{(6.)}, \Go{en-F29-s1}{§ 1}, gives
\[\varphi(u_1+na_1, \ldots u_\varrho+na_\varrho) = E[C+\sum\limits_{\lambda}(\sum\limits_{\alpha} n_\alpha b_{\lambda\alpha})(u_\lambda+\frac{1}{2}\sum\limits_{\alpha} n_\alpha a_{\lambda\alpha})]\varphi(u_1, \ldots u_\varrho),\]
we have\FA{q-F29-9-3}
\[b_\lambda = \frac{1}{n}\sum\limits_{\alpha} n_\alpha b_{\lambda\alpha}, \quad c = \frac{1}{n}(C+g), \tag{3.}\]
where \(g\) is an integer. By formula \Go{en-q-F29-1-3}{(3.)}, \Go{en-F29-s1}{§ 1}, the expressions
\[\sum\limits_{\lambda}(a_{\lambda\alpha}b_\lambda-b_{\lambda\alpha}a_\lambda) = g_\alpha\]
must be integers. But now
\[ng_\alpha = \sum\limits_{\lambda,\beta}(a_{\lambda\alpha}n_\beta b_{\lambda\beta}-b_{\lambda\alpha}n_\beta a_{\lambda\beta}) = \sum\limits_{\beta} k_{\alpha\beta}n_\beta\]
and hence, if \(\frac{l^2}{k}\) is the greatest common divisor of the numbers \(l_{\alpha\beta} = \frac{l^2}{k}l'_{\alpha\beta}\) (so that \(k\) is the least common multiple of the elementary divisors \(k_1, \ldots k_\varrho\)), then
\[kn_\beta = n\sum\limits_{\alpha} l'_{\alpha\beta}g_\alpha.\]
\NFolio{F29}{43}Thus the numbers \(kn\), \(kn_1\), \(\ldots\) \(kn_{2\varrho}\) are all divisible by \(n\), and therefore so is \(k\).

XIII. \emph{If, besides the \(2\varrho\) periods \(a_{\lambda\alpha}\), the function \(\varphi(u_1, \ldots u_\varrho)\) has a period whose \(n\)-fold multiple is the first that can be formed from the given periods, then \(n\) is a divisor of \(k\).}

If \(l = 1\), then \(k = 1\) as well, and consequently the \(2\varrho\) periods of a \emph{Jacobi}an function of order one are always primitive.

We can assume that the number \(g\) in equation \Go{en-q-F29-9-3}{(3.)} and the numbers \(n_\alpha\) in equation \Go{en-q-F29-9-1}{(1.)} are all positive and less than \(n\), and that the latter do not all vanish. The constants \(a_\lambda\), \(b_\lambda\), \(c\) that enter equation \Go{en-q-F29-9-2}{(2.)} can then take only finitely many different values. If \(\varphi_\lambda\) \((\lambda = 1, \ldots l)\) are \(l\) independent functions like-changing with \(\varphi\), substitute \(\sum x_\lambda\varphi_\lambda\) for \(\varphi\) in the difference
\[\varphi(u_1+a_1, \ldots u_\varrho+a_\varrho)-E[c+\sum\limits_{\lambda} b_\lambda(u_\lambda+\frac{1}{2}a_\lambda)]\varphi(u_1, \ldots u_\varrho),\]
give the constants \(a_\lambda\), \(b_\lambda\), \(c\) the values just specified, and multiply the functions so formed. Now if the periods \(a_{\lambda\alpha}\) were primitive for none of the functions \(\varphi\), one of the factors of this product would have to vanish for every system of values of the \(l+\varrho\) variables \(x_\lambda\), \(u_\varkappa\). But a product of several analytic functions cannot vanish for all values of the variables unless one of its factors vanishes identically. So among the periods \(a_\lambda\) there would have to be one for which equation \Go{en-q-F29-9-2}{(2.)} held for every function \(\varphi\). If, say, \(n_1\) is nonzero in expression \Go{en-q-F29-9-1}{(1.)} for this period \(a_\lambda\), then \(a_\lambda\), \(a_{\lambda 2}\), \(\ldots\) \(a_{\lambda,2\varrho}\) are \(2\varrho\) independent periods of the \(l\) independent functions \(\varphi_1, \ldots \varphi_l\). The determinant formed from them and the corresponding periods of the second kind is \(l' = l\frac{n_1}{n}\), so \(l' < l\). But this contradicts Theorem X, by which the number of independent functions with those periods cannot exceed \(l'\).

I add the following remark. If a function \(\varphi\) has two periods
\[a_\lambda = \frac{1}{n}\sum\limits_{\alpha} n_\alpha a_{\lambda\alpha}, \quad a'_\lambda = \frac{1}{n'}\sum\limits_{\alpha} n'_\alpha a_{\lambda\alpha}\]
that cannot be formed from the periods \(a_{\lambda\alpha}\) with integer coefficients, then their corresponding periods of the second kind are
\[b_\lambda = \frac{1}{n}\sum\limits_{\alpha} n_\alpha b_{\lambda\alpha}, \quad b'_\lambda = \frac{1}{n'}\sum\limits_{\alpha} n'_\alpha b_{\lambda\alpha}.\]
\NFolio{F29}{44}Now by formula \Go{en-q-F29-1-3}{(3.)}, \Go{en-F29-s1}{§ 1}, the expression
\[\sum\limits_{\lambda}(a_\lambda b'_\lambda-a'_\lambda b_\lambda) = \frac{1}{nn'}\sum\limits_{\lambda,\alpha,\beta}(n_\alpha a_{\lambda\alpha}n'_\beta b_{\lambda\beta}-n'_\beta a_{\lambda\beta}n_\alpha b_{\lambda\alpha}) = \frac{1}{nn'}\sum\limits_{\alpha,\beta} k_{\alpha\beta}n_\alpha n'_\beta\]
must be an integer, so \(\sum\limits_{\alpha,\beta} k_{\alpha\beta}n_\alpha n'_\beta\) must be divisible by \(nn'\). (Cf. this Journal, vol. 96, p. 91.)

\Head{\SecMark{F29-s10}{§ 10. Even and odd functions}§ 10. Even and odd functions.}
If in equation \Go{en-q-F29-1-1}{(1.)}, \Go{en-F29-s1}{§ 1}, we replace \(u_\lambda\) by \(-u_\lambda-a_{\lambda\alpha}\), we get
\[\varphi(-u_1-a_{1\alpha}, \ldots -u_\varrho-a_{\varrho\alpha}) = E[-c_\alpha+\sum\limits_{\lambda} b_{\lambda\alpha}(u_\lambda+\frac{1}{2}a_{\lambda\alpha})]\varphi(-u_1, \ldots -u_\varrho).\]
Thus for \(\varphi\) to be an even or odd function we must have\FA{q-F29-10-1}
\[2c_\alpha = h_\alpha\tag{1.}\]
where the quantities \(h_\alpha\) are integers. If this condition is satisfied, then \(\varphi(-u_1, \ldots -u_\varrho)\) is like-changing with \(\varphi(u_1, \ldots u_\varrho)\).

Among the functions under consideration there are \(l\) independent ones \(\varphi_\lambda(u_1, \ldots u_\varrho)\) \((\lambda = 1, \ldots l)\). Every other can be formed from them by a linear combination, and hence also from the \(2l\) even and odd functions like-changing with \(\varphi\),
\[\varphi_\lambda(u_1, \ldots u_\varrho)+\varphi_\lambda(-u_1, \ldots -u_\varrho) \quad \text{and} \quad \varphi_\lambda(u_1, \ldots u_\varrho)-\varphi_\lambda(-u_1, \ldots -u_\varrho).\]
Thus if among the \(l\) even functions there are \(g\) independent ones and among the \(l\) odd functions there are \(h\), then \(g+h \geq l\); and because there can be no linear relation between the \(g\) even and \(h\) odd functions, we also have \(g+h \leq l\), so \(g+h = l\). Thus if we set \(g-h = m\), then
\[g = \frac{1}{2}(l+m) \quad \text{and} \quad h = \frac{1}{2}(l-m).\]

Equations \Go{en-q-F29-8-14}{(14.)}, \Go{en-F29-s8}{§ 8}, determine the function \(\Theta(u_\lambda, C_\alpha+N_\alpha)\) exactly up to a constant factor. If
\[n'_\beta = -n_\beta-h_\beta+\sum\limits_{\lambda} g_{\lambda\beta}g_{\varrho+\lambda,\beta} = \sum\limits_{\alpha} g_{\alpha\beta}N'_\alpha,\]
then under hypothesis \Go{en-q-F29-10-1}{(1.)} the function \(\Theta(u_\lambda, C_\alpha+N'_\alpha)\) satisfies the same conditions as the function \(\Theta(-u_\lambda, C_\alpha+N_\alpha)\). We can therefore choose the constant factor in one of these two functions arbitrarily, and in the other so that
\[\Theta(u_\lambda, C_\alpha+N'_\alpha) = \Theta(-u_\lambda, C_\alpha+N_\alpha).\]
This is impossible only when \NFolio{F29}{45}the differences \(N_\alpha-N'_\alpha=x_\alpha\) between the parameters of these two functions are integers. Since
\[\sum\limits_{\alpha}g_{\alpha\beta}(N_\alpha-N'_\alpha)=n_\beta-n'_\beta=2n_\beta+2c_\beta-\sum\limits_{\lambda}g_{\lambda\beta}g_{\varrho+\lambda,\beta},\]
in this case we have, by \Go{en-q-F29-8-4}{(4.)}, \Go{en-F29-s8}{§ 8},
\[\sum\limits_{\alpha}g_{\alpha\beta}x_\alpha=2\sum\limits_{\alpha}g_{\alpha\beta}(N_\alpha+C_\alpha),\]
and so twice the parameters of the function \(\Theta(u_\lambda, C_\alpha+N_\alpha)\), namely\FA{q-F29-10-2}
\[2(C_\alpha+N_\alpha)=x_\alpha,\tag{2.}\]
are integers. As is well known, under that condition the function is even or odd according as \(\sum x_\lambda x_{\varrho+\lambda}\) is even or odd. If among these functions \(g'\) are even and \(h'\) odd, then, as follows easily from formula \Go{en-q-F29-8-16}{(16.)}, \Go{en-F29-s8}{§ 8}, the \(g'\) \([h']\) even [odd] functions \(\Theta(u_\lambda, C_\alpha+N_\alpha)\) whose parameters satisfy conditions \Go{en-q-F29-10-2}{(2.)}, together with the functions \(\Theta(u_\lambda,\penalty300  C_\alpha+N_\alpha)+\Theta(u_\lambda,\penalty300  C_\alpha+N'_\alpha)\) \([\Theta(u_\lambda,\penalty300  C_\alpha+N_\alpha)-\Theta(u_\lambda,\penalty300  C_\alpha+N'_\alpha)]\) whose parameters do not satisfy them, are the \(g\) \([h]\) even [odd] functions, and consequently \(m=g-h=g'-h'\).

The numbers \(n_\alpha\) and \(x_\alpha\) satisfy the relations
\[\sum\limits_{\alpha}g_{\alpha\beta}x_\alpha=2n_\beta+h_\beta-\sum\limits_{\lambda}g_{\lambda\beta}g_{\varrho+\lambda,\beta}.\]
If the numbers \(y_\alpha\) correspond to \(m_\alpha\) in the same way, so that
\[\sum\limits_{\alpha}g_{\alpha\beta}y_\alpha=2m_\beta+h_\beta-\sum\limits_{\lambda}g_{\lambda\beta}g_{\varrho+\lambda,\beta},\]
then
\[\sum\limits_{\alpha}g_{\alpha\beta}(x_\alpha-y_\alpha)=2(n_\beta-m_\beta).\]
The systems of numbers \(m_\beta\) and \(n_\beta\) are therefore congruent \(\pmod{G'}\) or not according as the differences \(x_\alpha-y_\alpha\) are all even or not. Thus we find all incongruent systems of numbers \(n_\alpha\) \(\pmod{G'}\) to which integer values of the quantities \(x_\alpha\) correspond by finding all incongruent systems of numbers \(x_\alpha\) \(\pmod{2}\) that satisfy the congruences\FA{q-F29-10-3}
\[\sum\limits_{\gamma}g_{\gamma\alpha}x_\gamma+\sum\limits_{\lambda}g_{\lambda\alpha}g_{\varrho+\lambda,\alpha}+h_\alpha\equiv 0\pmod{2}.\tag{3.}\]
Then \(m\) is the difference between the number of their solutions for which the expression \(\sum x_\lambda x_{\varrho+\lambda}\) is even and the number for which it is odd. If we denote the left-hand side of congruence \Go{en-q-F29-10-3}{(3.)} by \(v_\alpha\), then \(2^{2\varrho}m\) is consequently equal to the difference between the number of systems of values of the \(4\varrho\) quantities \(x_\gamma\), \(n_\alpha\) for which the expression\FA{q-F29-10-4}
\[\sum\limits_{\lambda}x_\lambda x_{\varrho+\lambda}+\sum\limits_{\alpha}n_\alpha v_\alpha\tag{4.}\]
\NFolio{F29}{46}is even and the number for which it is odd. For if, for a particular system of values \(x_\gamma\), one of the functions \(v_\alpha\), say \(v_\beta\), is odd, then \(n_\beta v_\beta\) is even or odd according as \(n_\beta\) is even or odd, and so the part of that difference corresponding to this system of values \(x_\gamma\) and arbitrary \(n_\alpha\) is zero. But if for a system of values \(x_\gamma\) the functions \(v_\alpha\) are all even, then expression \Go{en-q-F29-10-4}{(4.)} is congruent to \(\sum x_\lambda x_{\varrho+\lambda}\). The difference between the numbers of systems of values \(x_\gamma\) satisfying the congruences \(v_\alpha\equiv 0\) for which this expression is even or odd is \(m\), and since each of these systems of values can be combined with each of the \(2^{2\varrho}\) systems of values \(n_\alpha\), that difference for expression \Go{en-q-F29-10-4}{(4.)} is \(2^{2\varrho}m\). This expression is congruent \(\pmod{2}\) to
\[\sum\limits_{\lambda}x_\lambda x_{\varrho+\lambda}+\sum\limits_{\lambda,\alpha}(g_{\lambda\alpha}x_\lambda n_\alpha+g_{\varrho+\lambda,\alpha}x_{\varrho+\lambda}n_\alpha+g_{\lambda\alpha}g_{\varrho+\lambda,\alpha}n_\alpha^2)+\sum\limits_{\alpha}h_\alpha n_\alpha\]
and so the substitutions
\[x_\lambda=z_\lambda+\sum\limits_{\alpha}g_{\varrho+\lambda,\alpha}n_\alpha,\quad x_{\varrho+\lambda}=z_{\varrho+\lambda}+\sum\limits_{\alpha}g_{\lambda\alpha}n_\alpha\]
transform it into the expression
\[\sum\limits_{\lambda}z_\lambda z_{\varrho+\lambda}+\sideset{}{'}\sum\limits_{\alpha,\beta}\sum\limits_{\lambda}(g_{\lambda\alpha}g_{\varrho+\lambda,\beta}+g_{\lambda\beta}g_{\varrho+\lambda,\alpha})n_\alpha n_\beta+\sum\limits_{\alpha}h_\alpha n_\alpha\]
which, by formula \Go{en-q-F29-8-1}{(1.)}, \Go{en-F29-s8}{§ 8}, is congruent to
\[\sum\limits_{\lambda}z_\lambda z_{\varrho+\lambda}+\sideset{}{'}\sum\limits_{\alpha,\beta}k_{\alpha\beta}n_\alpha n_\beta+\sum\limits_{\alpha}h_\alpha n_\alpha.\]
Hence
\[\begin{aligned}2^{2\varrho}m&=\sum\limits_{z_1,\ldots z_{2\varrho},n_1,\ldots n_{2\varrho}}(-1)^{\sum\limits_{\lambda}z_\lambda z_{\varrho+\lambda}+\sideset{}{'}\sum\limits_{\alpha,\beta}k_{\alpha\beta}n_\alpha n_\beta+\sum\limits_{\alpha}h_\alpha n_\alpha}\\&=\left(\sum\limits_{z_1,\ldots z_{2\varrho}}(-1)^{\sum\limits_{\lambda}z_\lambda z_{\varrho+\lambda}}\right)\left(\sum\limits_{n_1,\ldots n_{2\varrho}}(-1)^{\sideset{}{'}\sum\limits_{\alpha,\beta}k_{\alpha\beta}n_\alpha n_\beta+\sum\limits_{\alpha}h_\alpha n_\alpha}\right),\end{aligned}\]
where each of the numbers \(z_1, \ldots z_{2\varrho}\), \(n_1, \ldots n_{2\varrho}\) is to be assigned the values 0 and 1. Now since
\[\sum\limits_{z_1,\ldots z_{2\varrho}}(-1)^{\sum\limits_{\lambda}z_\lambda z_{\varrho+\lambda}}=\prod\limits_{\lambda}\left(\sum\limits_{z_\lambda,z_{\varrho+\lambda}}(-1)^{z_\lambda z_{\varrho+\lambda}}\right)=2^\varrho,\]
we therefore have\Fn{If the expressions
\[\sum z_\lambda z_{\varrho+\lambda},\ \sideset{}{'}\sum k_{\alpha\beta}n_\alpha n_\beta+\sum h_\alpha n_\alpha\text{ and }\sum z_\lambda z_{\varrho+\lambda}+\sideset{}{'}\sum k_{\alpha\beta}n_\alpha n_\beta+\sum h_\alpha n_\alpha\]
are even for \(r\), \(s\), \(t\) systems of values and odd for \(u\), \(v\), \(w\), then \(t=rs+uv\), \(w=rv+su\), and hence \(t-w=(r-u)(s-v)\). If the \(\varrho\) numbers \(z_{\varrho+\lambda}\) are not all even, then the congruence \(\sum z_{\varrho+\lambda}z_\lambda\equiv 0\) in the \(\varrho\) unknowns \(z_\lambda\) has as many solutions as the congruence \(\sum z_{\varrho+\lambda}z_\lambda\equiv 1\). But if the \(\varrho\) numbers \(z_{\varrho+\lambda}\) are all even, then the former congruence has \(2^\varrho\) solutions and the latter has none, so \(r-u=2^\varrho\).}\FA{q-F29-10-5}
\[2^\varrho m=\sum\limits_{n_1,\ldots n_{2\varrho}}(-1)^{\sideset{}{'}\sum\limits_{\alpha,\beta}k_{\alpha\beta}n_\alpha n_\beta+\sum\limits_{\alpha}h_\alpha n_\alpha}.\tag{5.}\]
\NFolio{F29}{47}If the system of periods is normal, then\FA{q-F29-10-6}
\[2^\varrho m=\sum\limits_{n_1,\ldots n_{2\varrho}}(-1)^{\sum\limits_{\lambda}(k_\lambda n_\lambda n_{\varrho+\lambda}+h_\lambda n_\lambda+h_{\varrho+\lambda}n_{\varrho+\lambda})},\tag{6.}\]
and thus
\[2^\varrho m=\prod\limits_{\lambda}\left(\sum\limits_{n_\lambda,n_{\varrho+\lambda}}(-1)^{(k_\lambda n_\lambda n_{\varrho+\lambda}+h_\lambda n_\lambda+h_{\varrho+\lambda}n_{\varrho+\lambda})}\right).\]
If \(k_\lambda\) is even, then the \(\lambda\)\textsuperscript{th} factor of the product is equal to
\[\left(\sum\limits_{n_\lambda}(-1)^{h_\lambda n_\lambda}\right)\left(\sum\limits_{n_{\varrho+\lambda}}(-1)^{h_{\varrho+\lambda}n_{\varrho+\lambda}}\right).\]
So if the numbers \(h_\lambda\) and \(h_{\varrho+\lambda}\) are both even, it is equal to \(4=(-1)^{h_\lambda h_{\varrho+\lambda}}4\). But if even one of the two numbers \(h_\lambda\), \(h_{\varrho+\lambda}\) is odd, it is zero. If, on the other hand, \(k_\lambda\) is odd, then that factor is equal to
\[(-1)^{h_\lambda h_{\varrho+\lambda}}\sum\limits_{n_\lambda,n_{\varrho+\lambda}}(-1)^{(n_\lambda+h_{\varrho+\lambda})(n_{\varrho+\lambda}+h_\lambda)}=(-1)^{h_\lambda h_{\varrho+\lambda}}2.\]

Consequently, if for even a single even \(k_\lambda\) the corresponding numbers \(h_\lambda\), \(h_{\varrho+\lambda}\) are not both even, then \(m=0\). But if, for every index \(\lambda\) for which \(k_\lambda\) is even, \(h_\lambda\) and \(h_{\varrho+\lambda}\) are also even, and if \(\sigma\) of the numbers \(k_\lambda\) are odd and \(\varrho-\sigma\) are even, then
\[2^\varrho m=(-1)^{\sum h_\lambda h_{\varrho+\lambda}}2^{\sigma+2(\varrho-\sigma)}\]
or
\[m=(-1)^{\sum\limits_{\lambda}h_\lambda h_{\varrho+\lambda}}2^{\varrho-\sigma}.\tag{7.}\]
The more general formula \Go{en-q-F29-10-5}{(5.)} can be derived from equation \Go{en-q-F29-10-6}{(6.)} as follows. By \Go{en-q-F29-1-6}{(6.)}, \Go{en-F29-s1}{§ 1},
\[\varphi(u_1+a_1, \ldots u_\varrho+a_\varrho)=(-1)^{\sideset{}{'}\sum\limits_{\alpha,\beta}k_{\alpha\beta}n_\alpha n_\beta+\sum\limits_{\alpha}h_\alpha n_\alpha}E[\sum b_\lambda(u_\lambda+\frac{1}{2}a_\lambda)]\varphi(u_1, \ldots u_\varrho),\]
and so formula \Go{en-q-F29-10-5}{(5.)} is equivalent to\FA{q-F29-10-8}
\[2^\varrho m\varphi(u_1, \ldots u_\varrho)=\sum E[-\sum b_\lambda(u_\lambda+\frac{1}{2}a_\lambda)]\varphi(u_1+a_1, \ldots u_\varrho+a_\varrho).\tag{8.}\]
Here each of the numbers \(n_\alpha\) runs through a complete residue system \(\pmod{2}\), and hence \(\frac{1}{2}a_\lambda\), \(\frac{1}{2}b_\lambda\) run through a complete system of incongruent half-periods. Consequently the sum \Go{en-q-F29-10-8}{(8.)}, and therefore also the sum \Go{en-q-F29-10-5}{(5.)}, is independent of the choice of system of periods. Thus if equation \Go{en-q-F29-10-5}{(5.)} holds for a normal system of periods, it follows that it holds generally.

By this formula, \(2^\varrho m\) is the difference between the number of solutions of the congruences \(\sideset{}{'}\sum k_{\alpha\beta}n_\alpha n_\beta+\sum h_\alpha n_\alpha\equiv 0\) and the number \NFolio{F29}{48}of solutions of the congruences \(\sideset{}{'}\sum k_{\alpha\beta}n_\alpha n_\beta+\sum h_\alpha n_\alpha\equiv 1\pmod{2}\). With the help of Mr. \emph{Camille Jordan}'s investigations on the reduction of quadratic congruences (Journal de \emph{Liouville} Sér. 2, tom. 17, p. 368) and \emph{H. J. Stephen Smith}'s theorems on the arithmetical invariants of the genera of quadratic forms (Proc. of the royal soc. of London, vol. XVI, p. 197), we can determine these numbers and so arrive at the following result: If
\[r_{\alpha\alpha}=2h_\alpha,\quad r_{\alpha\beta}=r_{\beta\alpha}=k_{\alpha\beta}\qquad(\alpha<\beta),\]
and in the symmetric system
\[r_{\alpha\beta}\qquad(\alpha,\beta=1,\ldots 2\varrho)\]
the determinants of the \((\tau+1)\)\textsuperscript{th} order are all even but those of the \(\tau\)\textsuperscript{th} order are not all even, then \(\tau\) is an even number \(2\sigma\), and among the odd determinants of the \((2\sigma)\)\textsuperscript{th} order there are principal minors. These are all congruent to \((-1)^\sigma\pmod{4}\). Let \(2t\) be the greatest common divisor of the principal minors of the \((2\sigma+1)\)\textsuperscript{th} order of the system \(r_{\alpha\beta}\). Then if \(t\) is even, the odd principal minors of the \(2\sigma\)\textsuperscript{th} order are all congruent to one another \(\pmod{8}\). If \(s\) is any one of them (and if \(s=1\) for \(\sigma=0\)), then
\[m=(-1)^{\frac{s^2-1}{8}}2^{\varrho-\sigma}\quad\text{or}\quad 0\tag{9.}\]
according as \(t\) is even or odd.

Zurich, December 1883.

\ShortRule
\Center{Printed and published by Georg Reimer in Berlin.}
\UnitStart{F30}{1}{1884d. Theory of Jacobian Functions. Paper 2}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 97 (1884), pp.~188–223}
\NFolio{F30}{188}\ChapTitle{On the Foundations of the Theory of Jacobian Functions}
\Center{(By Mr. \emph{G. Frobenius} in Zurich.)}
\Head{\SecMark{F30-h2661}{Paper 2}Paper 2.}
\ShortRule
In the first part of this work, which I will cite below as \emph{J. F.}, I determined the equations and inequalities that are necessary and sufficient for \(4\varrho^2\) quantities to be the periods of the first and second kinds of a \emph{Jacobi}an function of rank \(\varrho\). To find the inequality conditions, I derived another function from the given one by introducing new variables \(x_\alpha\) and multiplying by a \emph{Jacobi}an function of order zero. The norm of the new function is left unchanged when any one of the quantities \(x_\alpha\) is increased by 1. This led me to expand that norm in an infinite series in powers of the variables \(E[x_\alpha]\). In doing so I arrived at a remarkable representation of \emph{Jacobi}an functions, first developed by Mr. \emph{Kronecker} in his famous investigations on the complex multiplication of elliptic functions (\Go{en-F11}{Zur Theorie der elliptischen Functionen}, Sitzungsberichte der Berliner Akademie, April 1883, III. (\(C_0\))). In the usual representation of a \emph{Jacobi}an function of rank \(\varrho\) by a \(\varrho\)-fold infinite series whose terms are \emph{Jacobi}an functions of order zero, the \(2\varrho\) periods enter unsymmetrically: increasing the variables by any of \(\varrho\) of the periods leaves each term of the series unchanged (apart from a common exponential factor), whereas increasing them by one of the other \(\varrho\) takes the different terms of the series into one another. Since the numbers \(k_{\alpha\beta}\) all vanish for a \emph{Jacobi}an function of order zero, to get this series expansion we must first derive from the given system of periods one for which \(k_{\alpha\beta} = 0\) when both indices are \(\leq \varrho\). The \NFolio{F30}{189}representation of such a function used here, on the other hand, is by a \(2\varrho\)-fold infinite series (\Go{en-F30-s2}{§ 2}--6) that is symmetric in all the periods and, what is especially noteworthy, requires no arithmetical transformations at all. With its help, then, we can derive the theorem that the number of linearly independent like-changing \emph{Jacobi}an functions equals the \emph{square root} of the determinant \(|k_{\alpha\beta}|\) (\Go{en-F30-s7}{§ 7}), and the formulas for the numbers of linearly independent functions that are even or odd (\Go{en-F30-s8}{§§ 8}, 9), with scarcely any help from the theory of linear and alternating bilinear forms with integer coefficients. The only thing we cannot do without is an arithmetical theorem on comparing two periodic regions, one of which forms part of the other. For completeness I have given an \emph{analytic} proof of it (\Go{en-F30-s1}{§ 1}), based on \emph{Dirichlet's} principles (this Journal vol. 19, p. 329) and worked out following his suggestions (this Journal vol. 40, p. 216).

In closing (\Go{en-F30-s10}{§§ 10}, 11) I derive a formula that generalizes the relation Mr. \emph{Prym} called \emph{Riemann}'s \emph{theta formula}.

\Head{\SecMark{F30-s1}{§ 1. The Number of Systems of Numbers Incongruent with Respect to a System of Moduli}§ 1. The Number of Systems of Numbers Incongruent with Respect to a System of Moduli.}
If the \(\sigma^2\) integers \(k_{\alpha\beta}(\alpha,\penalty300  \beta = 1,\penalty300  \ldots \sigma)\) form a nonzero determinant of order \(\sigma\), there are only finitely many systems of rational numbers \(r_\alpha\) that satisfy the inequalities\FA{q-F30-1-1}
\[0 \leq r_\alpha < 1\tag{1.}\]
and for which the \(\sigma\) expressions\FA{q-F30-1-2}
\[\sum\limits_\alpha k_{\alpha\beta} r_\alpha = m_\beta\tag{2.}\]
are integers. For the inequalities \Go{en-q-F30-1-1}{(1.)} put the numbers \(m_\beta\) between certain finite bounds depending on the numbers \(k_{\alpha\beta}\), and between those bounds there are only finitely many systems of integers \(m_\beta\). To each of these there corresponds only one system of numbers \(r_\alpha\) satisfying equations \Go{en-q-F30-1-2}{(2.)}, and hence at most one such system that also satisfies conditions \Go{en-q-F30-1-1}{(1.)}. If \(t\) is the number of those systems of quantities \(r_\alpha\), if \(n_1, \ldots n_\sigma\) are integers, and if \(n_\alpha + r_\alpha = r'_\alpha\), then \(n_\alpha \leq r'_\alpha < n_\alpha + 1\) \NFolio{F30}{190}and the \(\sigma\) expressions \(\sum\limits_\alpha k_{\alpha\beta} r'_\alpha\) are integers. At the same time, the \(t\) systems of quantities \(r'_\alpha\) are the only ones that satisfy these conditions. Thus if \(g\) is a positive integer, the number of systems of quantities \(r_\alpha\) that satisfy the inequalities \(0 \leq r_\alpha < g\) and for which the expressions \Go{en-q-F30-1-2}{(2.)} are integers is \(T = tg^\sigma\). Put \(r_\alpha = gx_\alpha\), \(m_\beta = gy_\beta\). Then\FA{q-F30-1-3}
\[\sum\limits_\alpha k_{\alpha\beta} x_\alpha = y_\beta, \tag{3.}\]
and \(T\) is the number of systems of quantities \(x_\alpha\) satisfying the conditions
\[0 \leq x_\alpha < 1\tag{4.}\]
for which the expressions \(gy_\beta\) are integers. Hence, as \(g\) increases beyond all bounds,
\[t = \lim \frac{T}{g^\sigma} = \int \ldots \int dy_1 \ldots dy_\sigma,\]
where the limits of the \(\sigma\)-fold integral are to be chosen so that the quantities \(x_\alpha\) corresponding to the quantities \(y_\beta\) by equations \Go{en-q-F30-1-3}{(3.)} range from 0 to 1. If, then, we take the quantities \(x_\alpha\) as the variables of integration and write \(k\) for the absolute value of the functional determinant \(\left|\frac{\partial y_\alpha}{\partial x_\beta}\right| = |k_{\alpha\beta}|\), we have
\[t = \int_0^1 \ldots \int_0^1 k dx_1 \ldots dx_\sigma = k.\]
Thus the number of systems of quantities \(r_\alpha\) for which the expressions \Go{en-q-F30-1-2}{(2.)} are integers, counted under the inequalities \Go{en-q-F30-1-1}{(1.)} or, more generally, counted as distinct mod. 1, is equal to the absolute value of the determinant \(|k_{\alpha\beta}|\).

\Head{\SecMark{F30-s2}{§ 2. The Inequality Conditions for the Periods}§ 2. The Inequality Conditions for the Periods.}
I assume that the quantities
\[a_{\alpha\beta}, \quad b_{\alpha\beta} \qquad (\alpha, \beta = 1, \ldots 2\varrho)\]
satisfy the following conditions:

\emph{A.} With \(\lambda\) ranging from 1 to \(\varrho\), we have\FA{q-F30-2-1}
\[\sum\limits_\lambda (a_{\lambda\alpha} b_{\lambda\beta} - b_{\lambda\alpha} a_{\lambda\beta}) = k_{\alpha\beta}\tag{1.}\]
and\FA{q-F30-2-2}
\[\sum\limits_\lambda (a_{\varrho+\lambda,\alpha} b_{\varrho+\lambda,\beta} - b_{\varrho+\lambda,\alpha} a_{\varrho+\lambda,\beta}) = -k_{\alpha\beta}, \tag{2.}\]
where the quantities \(k_{\alpha\beta}\) are integers (\emph{J. F.} \Go{en-F29-s1}{§ 1}).

\NFolio{F30}{191}\emph{B.} The expression\FA{q-F30-2-3}
\[i\sum\limits_{\alpha,\beta} k_{\alpha\beta} x_\alpha x_\beta^{(0)}\tag{3.}\]
is a negative form under the conditions\FA{q-F30-2-4}
\[\sum\limits_\alpha a_{\lambda\alpha} x_\alpha = 0\tag{4.}\]
(that is, it vanishes only when all the variables are zero and is always negative otherwise), and a positive form under the conditions\FA{q-F30-2-5}
\[\sum\limits_\alpha a_{\varrho+\lambda,\alpha} x_\alpha = 0\tag{5.}\]
(\emph{J. F.} \Go{en-F29-s2}{§ 2}).

If the quantities \(x_\alpha\) satisfy both equations \Go{en-q-F30-2-4}{(4.)} and equations \Go{en-q-F30-2-5}{(5.)}, then the form \Go{en-q-F30-2-3}{(3.)} is both negative and positive, hence zero, and consequently the quantities \(x_\alpha\) are all zero. Thus the \(2\varrho\) equations \Go{en-q-F30-2-4}{(4.)} and \Go{en-q-F30-2-5}{(5.)} are satisfied only when the \(2\varrho\) unknowns \(x_\alpha\) vanish, so the determinant of order \(2\varrho\) formed from their coefficients,\FA{q-F30-2-6}
\[|a_{\alpha\beta}| \tag{6.} \qquad (\alpha, \beta = 1, \ldots 2\varrho),\]
is nonzero. Consequently there is always one and only one system of quantities \(c_{\alpha\beta}\) satisfying the equations\FA{q-F30-2-7}
\[b_{\alpha\beta} = \sum\limits_\gamma c_{\alpha\gamma} a_{\gamma\beta} = \sum\limits_\lambda (c_{\alpha\lambda} a_{\lambda\beta} + c_{\alpha,\varrho+\lambda} a_{\varrho+\lambda,\beta}),\tag{7.}\]
where \(\gamma\) ranges from 1 to \(2\varrho\). Equations \Go{en-q-F30-2-1}{(1.)} and \Go{en-q-F30-2-2}{(2.)} give\Fn{That the determinant \Go{en-q-F30-2-6}{(6.)} is nonzero under hypotheses \Go{en-q-F30-2-8}{(8.)} also follows from \emph{J. F.} Theorem V.}\FA{q-F30-2-8}
\[\sum\limits_\gamma (a_{\gamma\alpha} b_{\gamma\beta} - b_{\gamma\alpha} a_{\gamma\beta}) = 0. \tag{8.}\]

Hence \(\sum\limits_{\gamma,\delta} a_{\gamma\alpha} c_{\gamma\delta} a_{\delta\beta} - \sum\limits_{\gamma,\delta} c_{\gamma\delta} a_{\delta\alpha} a_{\gamma\beta} = 0\), or, if we interchange \(\gamma\) and \(\delta\) in the second sum, \(\sum\limits_{\gamma,\delta} a_{\gamma\alpha} a_{\delta\beta} (c_{\gamma\delta} - c_{\delta\gamma}) = 0\), and therefore, since the determinant \Go{en-q-F30-2-6}{(6.)} is nonzero,\FA{q-F30-2-9}
\[c_{\alpha\beta} = c_{\beta\alpha}. \tag{9.}\]

Under the \(2\varrho\) conditions
\[\sum\limits_\alpha a_{\lambda\alpha} y_\alpha = 0, \quad \sum\limits_\alpha a_{\varrho+\lambda,\alpha} z_\alpha = 0,\]
the expression
\[i\sum\limits_{\alpha,\beta} k_{\alpha\beta} z_\alpha z_\beta^{(0)} - i\sum\limits_{\alpha,\beta} k_{\alpha\beta} y_\alpha y_\beta^{(0)}\]
is a positive form, since each of the two summands is itself \NFolio{F30}{192}a positive form. If we put \(y_\alpha = z_\alpha - x_\alpha\), it follows that the form
\[i\sum\limits_{\alpha,\beta} k_{\alpha\beta} (z_\alpha x_\beta^{(0)} - z_\alpha^{(0)} x_\beta - x_\alpha x_\beta^{(0)}),\]
which is the imaginary part of the form
\[-\sum\limits_{\alpha,\beta} k_{\alpha\beta} (z_\alpha x_\beta^{(0)} - \tfrac{1}{2} x_\alpha x_\beta^{(0)}),\]
is positive under the conditions
\[\sum\limits_\alpha a_{\lambda\alpha} z_\alpha = \sum a_{\lambda\alpha} x_\alpha, \quad \sum a_{\varrho+\lambda,\alpha} z_\alpha = 0.\]
Because the determinant \Go{en-q-F30-2-6}{(6.)} is nonzero, these equations do not restrict the values the quantities \(x_\alpha\) can take. But now
\[\begin{aligned} k_{\alpha\beta} = \sum\limits_\varkappa (a_{\varkappa\alpha} b_{\varkappa\beta} - b_{\varkappa\alpha} a_{\varkappa\beta}) &= \sum\limits_{\varkappa,\lambda} a_{\varkappa\alpha} c_{\varkappa\lambda} a_{\lambda\beta} + \sum\limits_{\varkappa,\lambda} a_{\varkappa\alpha} c_{\varkappa,\varrho+\lambda} a_{\varrho+\lambda,\beta} \\ &\quad - \sum\limits_{\varkappa,\lambda} c_{\varkappa\lambda} a_{\lambda\alpha} a_{\varkappa\beta} - \sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} a_{\varrho+\lambda,\alpha} a_{\varkappa\beta}, \end{aligned}\]
or, since by \Go{en-q-F30-2-9}{(9.)} the first sum equals the third,\FA{q-F30-2-10}
\[k_{\alpha\beta} = \sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} (a_{\varkappa\alpha} a_{\varrho+\lambda,\beta} - a_{\varkappa\beta} a_{\varrho+\lambda,\alpha}), \tag{10.}\]
and hence
\[\sum\limits_\alpha k_{\alpha\beta} z_\alpha = \sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} (a_{\varrho+\lambda,\beta} \sum\limits_\alpha a_{\varkappa\alpha} z_\alpha - a_{\varkappa\beta} \sum\limits_\alpha a_{\varrho+\lambda,\alpha} z_\alpha) = \sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} a_{\varrho+\lambda,\beta} \sum\limits_\alpha a_{\varkappa\alpha} x_\alpha.\]
Consequently the imaginary part of the expression
\[-\sum\limits_{\alpha,\beta} (\sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} a_{\varkappa\alpha} a_{\varrho+\lambda,\beta} - \tfrac{1}{2} k_{\alpha\beta}) x_\alpha x_\beta^{(0)} = \sum t_{\alpha\beta} x_\alpha x_\beta^{(0)}\]
is a positive form. Since \(t_{\alpha\beta} = t_{\beta\alpha}\) by equation \Go{en-q-F30-2-10}{(10.)}, if we put \(t_{\alpha\beta} = r_{\alpha\beta} + is_{\alpha\beta}\), we also have \(s_{\alpha\beta} = s_{\beta\alpha}\). If \(x_\alpha = \xi_\alpha + i\eta_\alpha\), then
\[\sum\limits_{\alpha,\beta} s_{\alpha\beta} x_\alpha x_\beta^{(0)} = \sum s_{\alpha\beta} (\xi_\alpha + i\eta_\alpha)(\xi_\beta - i\eta_\beta) = \sum s_{\alpha\beta} \xi_\alpha \xi_\beta + \sum s_{\alpha\beta} \eta_\alpha \eta_\beta.\]
So for this form to be positive for complex conjugate values of the corresponding variables, it is enough that the real quadratic form \(\sum s_{\alpha\beta} n_\alpha n_\beta\) in the real variables \(n_\alpha\) be positive. Thus requirement \emph{B.} is equivalent to the condition that the imaginary part of the expression
\[-\sum\limits_{\alpha,\beta} (\sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} a_{\varkappa\alpha} a_{\varrho+\lambda,\beta} - \tfrac{1}{2} k_{\alpha\beta}) n_\alpha n_\beta,\]
or, if we put
\[\sum\limits_\alpha a_{\gamma\alpha} n_\alpha = a_\gamma, \quad \sum\limits_\alpha b_{\gamma\alpha} n_\alpha = b_\gamma,\tag{11.}\]
of the expression
\[-\sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} a_\varkappa a_{\varrho+\lambda},\]
is a positive form. Equations \NFolio{F30}{193}\Go{en-q-F30-2-7}{(7.)} give\FA{q-F30-2-12}
\[b_\gamma = \sum\limits_\alpha c_{\gamma\alpha} a_\alpha = \sum\limits_\lambda (c_{\gamma\lambda} a_\lambda + c_{\gamma,\varrho+\lambda} a_{\varrho+\lambda}). \tag{12.}\]
Hence the imaginary part of the expression\FA{q-F30-2-13}
\[-\sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} a_\varkappa a_{\varrho+\lambda} = \sum\limits_{\varkappa,\lambda} c_{\varkappa\lambda} a_\varkappa a_\lambda - \sum\limits_\lambda a_\lambda b_\lambda = \sum\limits_{\varkappa,\lambda} c_{\varrho+\varkappa,\varrho+\lambda} a_{\varrho+\varkappa} a_{\varrho+\lambda} - \sum\limits_\lambda a_{\varrho+\lambda} b_{\varrho+\lambda}\tag{13.}\]
is a positive form in the real variables \(n_\alpha\).

If the quadratic form \(2i\sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} u_\varkappa u_{\varrho+\lambda}\) in the \(2\varrho\) variables \(u_\alpha\), whose determinant is \(|c_{\varkappa,\varrho+\lambda}|^2\), is transformed by the substitution
\[u_\gamma = \sum\limits_\alpha a_{\gamma\alpha} x_\alpha\tag{14.}\]
into \(f(x_1, \ldots x_{2\varrho})\), then for real values of the variables \(x_\alpha\) the real part of \(f\) is a positive form. The determinant of the quadratic form \(f\) is \(D = |c_{\varkappa,\varrho+\lambda}|^2 |a_{\alpha\beta}|^2\). But by formula \Go{en-q-F30-2-7}{(7.)}, the composition of the two determinants
\[\begin{vmatrix} 1 & \ldots & 0 & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & 1 & 0 & \ldots & 0 \\ c_{11} & \ldots & c_{1\varrho} & c_{1,\varrho+1} & \ldots & c_{1,2\varrho} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ c_{\varrho 1} & \ldots & c_{\varrho\varrho} & c_{\varrho,\varrho+1} & \ldots & c_{\varrho,2\varrho} \end{vmatrix} \begin{vmatrix} a_{11} & \ldots & a_{1\varrho} & a_{1,\varrho+1} & \ldots & a_{1,2\varrho} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho 1} & \ldots & a_{\varrho\varrho} & a_{\varrho,\varrho+1} & \ldots & a_{\varrho,2\varrho} \\ a_{\varrho+1,1} & \ldots & a_{\varrho+1,\varrho} & a_{\varrho+1,\varrho+1} & \ldots & a_{\varrho+1,2\varrho} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{2\varrho,1} & \ldots & a_{2\varrho,\varrho} & a_{2\varrho,\varrho+1} & \ldots & a_{2\varrho,2\varrho}\end{vmatrix}\]
gives the determinant
\[\begin{vmatrix} a_{11} & \ldots & a_{1,2\varrho} \\ \dots & \dots & \dots \\ a_{\varrho 1} & \ldots & a_{\varrho,2\varrho} \\ b_{11} & \ldots & b_{1,2\varrho} \\ \dots & \dots & \dots \\ b_{\varrho 1} & \ldots & b_{\varrho,2\varrho} \end{vmatrix} = \pm l,\]
so \(D = l^2\). The same result can also be reached as follows. Put
\[u_\gamma = \sum a_{\gamma\alpha} x_\alpha, \quad u'_\gamma = \sum a_{\gamma\alpha} x'_\alpha.\]
Then by equation \Go{en-q-F30-2-10}{(10.)},
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta} x_\alpha x'_\beta = \sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} (u_\varkappa u'_{\varrho+\lambda} - u_{\varrho+\lambda} u'_\varkappa). \tag{15.}\]
Consequently the determinant of the latter bilinear form, multiplied by the square of the determinant of the substitution, equals the determinant of the former form:
\[|c_{\varkappa,\varrho+\lambda}|^2 |a_{\alpha\beta}|^2 = |k_{\alpha\beta}| = l^2.\]

\NFolio{F30}{194}Of particular importance for the investigation that follows is the \emph{Jacobi}an function of order zero
\[E[\tfrac{1}{2} \sum\limits_{\alpha,\beta} c_{\alpha\beta} u_\alpha u_\beta] = F(u_1, \ldots u_\varrho, u_{\varrho+1}, \ldots u_{2\varrho}), \tag{16.}\]
which I will also denote briefly by \(F(u_\lambda, u_{\varrho+\lambda})\). If \(r_1, \ldots r_{2\varrho}\) are arbitrary quantities and we put\FA{q-F30-2-17}
\[A_\gamma = \sum\limits_\alpha a_{\gamma\alpha} r_\alpha, \quad B_\gamma = \sum\limits_\alpha b_{\gamma\alpha} r_\alpha, \tag{17.}\]
then by equation \Go{en-q-F30-2-12}{(12.)},\FA{q-F30-2-18}
\[F(u_\lambda + A_\lambda, u_{\varrho+\lambda} + A_{\varrho+\lambda}) = F(u_\lambda, u_{\varrho+\lambda}) E[\sum\limits_\gamma B_\gamma (u_\gamma + \tfrac{1}{2} A_\gamma)]. \tag{18.}\]
I denote the system of \(2\varrho\) quantities \(r_\alpha\) by \(R\) and put
\[\left\{ \begin{aligned} F[R](u_\lambda, u_{\varrho+\lambda}) &= F(u_\lambda + A_\lambda, u_{\varrho+\lambda}) E[-\sum\limits_\lambda B_\lambda (u_\lambda + \tfrac{1}{2} A_\lambda)] \\ &= F(u_\lambda, u_{\varrho+\lambda} - A_{\varrho+\lambda}) E[\sum\limits_\lambda B_{\varrho+\lambda} (u_{\varrho+\lambda} - \tfrac{1}{2} A_{\varrho+\lambda})]. \end{aligned} \right. \tag{19.}\]
If \(S\) is the system of \(2\varrho\) quantities \(s_\alpha\), and if\FA{q-F30-2-20}
\[A'_\gamma = \sum\limits_\alpha a_{\gamma\alpha} s_\alpha, \quad B'_\gamma = \sum\limits_\alpha b_{\gamma\alpha} s_\alpha, \tag{20.}\]
then by equation \Go{en-q-F30-2-8}{(8.)},
\[\sum\limits_\gamma (A_\gamma B'_\gamma - B_\gamma A'_\gamma) = 0. \tag{21.}\]
In what follows I use the notation (cf. this Journal vol. 89, p. 190)
\[|R, S| = \sum\limits_\lambda (A_\lambda B'_\lambda - B_\lambda A'_\lambda) = -\sum\limits_\lambda (A_{\varrho+\lambda} B'_{\varrho+\lambda} - B_{\varrho+\lambda} A'_{\varrho+\lambda}) = \sum\limits_{\alpha,\beta} k_{\alpha\beta} r_\alpha s_\beta, \tag{22.}\]
\[\FA{q-F30-2-23}\mathopen{}[R, S] = E[\tfrac{1}{2} |R, S|], \quad (R, S) = E[|R, S|] = [R, S]^2, \tag{23.}\]
so that
\[1 : [R, S] = [S, R] = [R, -S] = [-R, S].\tag{24.}\]
Then (cf. the derivations of Mr. \emph{Weierstrass} that Mr. \emph{Schottky} gives in Abriss einer Theorie der \emph{Abel}schen Functionen von drei Variabeln \textup{[Outline of a Theory of Abelian Functions of Three Variables]}, \Go{en-F30-s1}{§ 1}) we have\FA{q-F30-2-25}
\[\left\{ \begin{aligned} F[R+S](u_\lambda, u_{\varrho+\lambda}) &= [S, R] F[R](u_\lambda + A'_\lambda, u_{\varrho+\lambda}) E[-\sum\limits_\lambda B'_\lambda (u_\lambda + \tfrac{1}{2} A'_\lambda)] \\ &= [R, S] F[R](u_\lambda, u_{\varrho+\lambda} - A'_{\varrho+\lambda}) E[\sum\limits_\lambda B'_{\varrho+\lambda} (u_{\varrho+\lambda} - \tfrac{1}{2} A'_{\varrho+\lambda})]\end{aligned} \right. \tag{25.}\]
and\FA{q-F30-2-26}
\[F[R](u_\lambda + A'_\lambda, u_{\varrho+\lambda} + A'_{\varrho+\lambda}) = (R, S) F[R](u_\lambda, u_{\varrho+\lambda}) E[\sum\limits_\gamma B'_\gamma (u_\gamma + \tfrac{1}{2} A'_\gamma)]. \tag{26.}\]

\NFolio{F30}{195}\Head{\SecMark{F30-s3}{§ 3. Complex Conjugate Jacobian Functions}§ 3. Complex Conjugate \emph{Jacobi}an Functions.}
If the quantities \(a_{\lambda\alpha}\), \(b_{\lambda\alpha}(\lambda = 1,\penalty300  \ldots \varrho; \alpha = 1,\penalty300  \ldots 2\varrho)\) are the \(2\varrho\) periods of a \emph{Jacobi}an function \(\varphi(u_1, \ldots u_\varrho)\), the hypotheses above are satisfied if we put\FA{q-F30-3-1}
\[a_{\varrho+\lambda,\alpha} = a_{\lambda\alpha}^{(0)}, \quad b_{\varrho+\lambda,\alpha} = -b_{\lambda\alpha}^{(0)}\tag{1.}\]
\Fn{The same hypotheses can also be satisfied as follows. Since the two alternating bilinear forms \(\sum k_{\alpha\beta} x_\alpha x'_\beta\) and \(-\sum k_{\alpha\beta} y_\alpha y'_\beta\) have the same invariants, they are equivalent (this Journal vol. 86, p. 165), so there are cogredient unimodular substitutions
\[x_\gamma = \sum\limits_\alpha g_{\gamma\alpha} y_\alpha, \quad x'_\gamma = \sum\limits_\alpha g_{\gamma\alpha} y'_\alpha\]
that take the first into the second. The quantities
\[a_{\varrho+\lambda,\alpha} = \sum\limits_\gamma a_{\lambda\gamma} g_{\gamma\alpha}, \quad b_{\varrho+\lambda,\alpha} = \sum\limits_\gamma b_{\lambda\gamma} g_{\gamma\alpha}\]
then satisfy the conditions above. A function \(\varphi\) with periods \(a_{\lambda\alpha}\), \(b_{\lambda\alpha}\) also has the quantities \(a_{\varrho+\lambda,\alpha}\), \(b_{\varrho+\lambda,\alpha}\) as periods. If
\[\sum k_{\alpha\beta} x_\alpha x'_\beta = \sum k_\lambda (x_\lambda x'_{\varrho+\lambda} - x_{\varrho+\lambda} x'_\lambda)\]
is the normal form, the substitutions
\[x_\lambda = -y_\lambda, \quad x_{\varrho+\lambda} = y_{\varrho+\lambda}\]
and the cogredient ones take it into \(-\sum k_{\alpha\beta} y_\alpha y'_\beta\).}. Then by \Go{en-q-F30-2-7}{(7.)} and \Go{en-q-F30-2-9}{(9.)} \Go{en-F30-s2}{§ 2},\FA{q-F30-3-2}
\[c_{\varkappa\lambda}^{(0)} = -c_{\varrho+\varkappa,\varrho+\lambda}, \quad c_{\varkappa,\varrho+\lambda}^{(0)} = -c_{\lambda,\varrho+\varkappa}. \tag{2.}\]
In this case the inequality \Go{en-q-F30-2-13}{(13.)} \Go{en-F30-s2}{§ 2} can be put in another form, which I will derive directly here. Under the conditions
\[\sum\limits_\beta a_{\varrho+\varkappa,\beta} x_\beta = 0 \quad \text{or} \quad \sum\limits_\beta a_{\varkappa\beta} x_\beta^{(0)} = 0\]
the form
\[i\sum\limits_{\alpha,\beta} k_{\alpha\beta} x_\alpha x_\beta^{(0)} = i\sum\limits_{\varkappa,\alpha,\beta} a_{\varkappa\alpha} b_{\varkappa\beta} x_\alpha x_\beta^{(0)}\]
is positive. By formula \Go{en-q-F30-2-7}{(7.)} \Go{en-F30-s2}{§ 2}, however, this form equals
\[i\sum\limits_{\varkappa,\alpha} a_{\varkappa\alpha} (\sum\limits_{\lambda,\beta} c_{\varkappa\lambda} a_{\lambda\beta} + c_{\varkappa,\varrho+\lambda} a_{\varrho+\lambda,\beta}) x_\alpha x_\beta^{(0)} = i\sum\limits_{\varkappa,\lambda,\alpha,\beta} c_{\varkappa,\varrho+\lambda} a_{\varkappa\alpha} a_{\lambda\beta}^{(0)} x_\alpha x_\beta^{(0)}.\]
If \(u_1, \ldots u_\varrho\) are complex variables, then since the determinant \Go{en-q-F30-2-6}{(6.)} \Go{en-F30-s2}{§ 2} is nonzero we can always find \(2\varrho\) quantities \(x_\alpha\) satisfying the equations
\[\sum\limits_\alpha a_{\lambda\alpha} x_\alpha = u_\lambda, \quad \sum\limits_\alpha a_{\lambda\alpha}^{(0)} x_\alpha = 0.\]
Hence the expression\FA{q-F30-3-3}
\[i\sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} u_\varkappa u_\lambda^{(0)}, \tag{3.}\]
\NFolio{F30}{196}in which the conjugate coefficients \(ic_{\varkappa,\varrho+\lambda}\) and \(ic_{\lambda,\varrho+\varkappa}\) are complex conjugate quantities, is a positive form.

If, then, in the determinant \(|ic_{\varkappa,\varrho+\lambda}|\) the coefficient of \(ic_{\varkappa,\varrho+\lambda}\) divided by the whole determinant is \(C_{\lambda\varkappa} : l^2\), the reciprocal form \(\sum C_{\varkappa\lambda} z_\varkappa^{(0)} z_\lambda\) is also positive (this Journal vol. 95, p. 266). The quantities \(C_{\varkappa\lambda}\) can be calculated as follows. Put\FA{q-F30-3-4}
\[\sum\limits_\alpha k_{\alpha\beta} x_\alpha = y_\beta, \quad \sum\limits_\alpha a_{\gamma\alpha} x_\alpha = u_\gamma. \tag{4.}\]
Then by formula \Go{en-q-F30-2-10}{(10.)} \Go{en-F30-s2}{§ 2},
\[y_\beta = \sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} (u_\varkappa a_{\varrho+\lambda,\beta} - u_{\varrho+\lambda} a_{\varkappa\beta}),\]
or, if we put\FA{q-F30-3-5}
\[\sum\limits_\varkappa c_{\varkappa,\varrho+\lambda} u_\varkappa = v_{\varrho+\lambda}, \quad \sum\limits_\lambda c_{\varkappa,\varrho+\lambda} u_{\varrho+\lambda} = -v_\varkappa,\tag{5.}\]
we have \(y_\beta = \sum\limits_\delta a_{\delta\beta} v_\delta\). Now if solving equations \Go{en-q-F30-3-4}{(4.)} gives
\[l^2 x_\alpha = \sum\limits_\beta l_{\alpha\beta} y_\beta,\]
then
\[l^2 u_\gamma = \sum\limits_{\alpha,\beta,\delta} a_{\gamma\alpha} l_{\alpha\beta} a_{\delta\beta} v_\delta.\]

But from equations \Go{en-q-F30-3-5}{(5.)} we get
\[l^2 u_\lambda = i\sum\limits_\varkappa C_{\varkappa\lambda} v_{\varrho+\varkappa},\]
and so
\[C_{\varkappa\lambda} = -i\sum\limits_{\alpha,\beta} l_{\alpha\beta} a_{\lambda\alpha} a_{\varkappa\beta}^{(0)} = i\sum\limits_{\alpha,\beta} l_{\alpha\beta} a_{\varkappa\alpha}^{(0)} a_{\lambda\beta}. \tag{6.}\]
The form \Go{en-q-F30-3-3}{(3.)} is thus the reciprocal of the form \(\sum C_{\varkappa\lambda} z_\varkappa^{(0)} z_\lambda\), which was already shown to be positive in \emph{J. F.} \Go{en-F29-s6}{§ 6}.

Since a \emph{Jacobi}an function of rank \(\varrho\) can have no more than \(2\varrho\) independent periods, all the periods of \(\varphi\) and their complex conjugates can be expressed in the form \Go{en-q-F30-2-17}{(17.)}, \Go{en-F30-s2}{§ 2}, with the quantities \(r_\alpha\) rational numbers. But from equation \Go{en-q-F30-2-7}{(7.)} \Go{en-F30-s2}{§ 2} we have
\[B_\alpha = \sum\limits_\gamma c_{\alpha\gamma} A_\gamma = \sum\limits_\lambda (c_{\alpha\lambda} A_\lambda + c_{\alpha,\varrho+\lambda} A_{\varrho+\lambda}). \tag{7.}\]
If here we successively substitute any \(2\varrho\) independent periods for \(A_\lambda\), \(B_\lambda\) and the complex conjugate quantities for \(A_{\varrho+\lambda}\), \(-B_{\varrho+\lambda}\), the \(2\varrho\) equations so obtained can also be used to determine the quantities \(c_{\alpha\beta}\). These quantities therefore do not depend on how the periods of \(\varphi\) are expressed in terms of primitive periods. To calculate them we do not need to know the primitive periods of \(\varphi\), only some system of \(2\varrho\) independent periods.

\NFolio{F30}{197}If the quantities \(s_{\varkappa\lambda} = s_{\lambda\varkappa}\) are constants, then \(E[-\frac{1}{2} \sum s_{\varkappa\lambda} u_\varkappa u_\lambda] \varphi(u_1, \ldots u_\varrho)\) is a \emph{Jacobi}an function with the same periods of the first kind as \(\varphi\) and with periods of the second kind
\[b'_{\lambda\alpha} = b_{\lambda\alpha} - \sum\limits_\varkappa s_{\lambda\varkappa} a_{\varkappa\alpha}.\]
If, then,
\[s_{\varrho+\varkappa,\varrho+\lambda} = -s_{\varkappa\lambda}^{(0)}, \quad s_{\varkappa,\varrho+\lambda} = s_{\varrho+\lambda,\varkappa} = 0, \quad b'_{\varrho+\lambda,\alpha} = -b_{\lambda\alpha}^{\prime(0)},\]
we have
\[b'_{\alpha\beta} = b_{\alpha\beta} - \sum\limits_\gamma s_{\alpha\gamma} a_{\gamma\beta}.\]
So if we put
\[b'_{\alpha\beta} = \sum\limits_\gamma c'_{\alpha\gamma} a_{\gamma\beta},\]
then
\[\sum c'_{\alpha\gamma} a_{\gamma\beta} = \sum\limits_\gamma (c_{\alpha\gamma} - s_{\alpha\gamma}) a_{\gamma\beta},\]
hence \(c'_{\alpha\gamma} = c_{\alpha\gamma} - s_{\alpha\gamma}\) and thus
\[c'_{\varkappa,\varrho+\lambda} = c_{\varkappa,\varrho+\lambda}, \quad c'_{\varkappa\lambda} = c_{\varkappa\lambda} - s_{\varkappa\lambda}. \tag{8.}\]
If, therefore, \(s_{\varkappa\lambda} = c_{\varkappa\lambda}\), then \(c'_{\varkappa\lambda} = 0\) and by \Go{en-q-F30-3-2}{(2.)} also \(c'_{\varrho+\varkappa,\varrho+\lambda} = 0\).

If the function \(\varphi\) is transformed by the substitution\FA{q-F30-3-9}
\[u_\varkappa = \sum h_{\varkappa\lambda} v_\lambda\tag{9.}\]
with nonzero determinant into a function of the variables \(v_\lambda\), its periods are determined by the equations
\[a_{\varkappa\alpha} = \sum\limits_\lambda h_{\varkappa\lambda} a'_{\lambda\alpha}, \quad b'_{\varkappa\alpha} = \sum\limits_\lambda h_{\lambda\varkappa} b_{\lambda\alpha}\]
(\emph{J. F.} \Go{en-F29-s5}{§ 5}). Thus if
\[h_{\varrho+\varkappa,\varrho+\lambda} = h_{\varkappa\lambda}^{(0)}, \quad h_{\varkappa,\varrho+\lambda} = h_{\varrho+\lambda,\varkappa} = 0, \quad a'_{\varrho+\lambda,\alpha} = a_{\lambda\alpha}^{\prime(0)}, \quad b'_{\varrho+\lambda,\alpha} = -b_{\lambda\alpha}^{\prime(0)},\]
then
\[a_{\alpha\beta} = \sum\limits_\gamma h_{\alpha\gamma} a'_{\gamma\beta}, \quad b'_{\alpha\beta} = \sum\limits_\gamma h_{\gamma\alpha} b_{\gamma\beta}.\]
Now if the quadratic form \(\sum c_{\alpha\beta} x_\alpha x_\beta\) is transformed by the substitution
\[x_\alpha = \sum\limits_\beta h_{\alpha\beta} y_\beta \quad \text{into} \quad \sum c'_{\gamma\delta} y_\gamma y_\delta,\]
then
\[c'_{\gamma\delta} = \sum\limits_{\alpha,\beta} c_{\alpha\beta} h_{\alpha\gamma} h_{\beta\delta}\]
and therefore
\[\sum\limits_\delta c'_{\gamma\delta} a'_{\delta\varepsilon} = \sum\limits_{\alpha,\beta,\delta} c_{\alpha\beta} h_{\alpha\gamma} h_{\beta\delta} a'_{\delta\varepsilon} = \sum\limits_{\alpha,\beta} c_{\alpha\beta} h_{\alpha\gamma} a_{\beta\varepsilon} = \sum\limits_\alpha h_{\alpha\gamma} b_{\alpha\varepsilon} = b'_{\gamma\varepsilon},\]
so that
\[\sum\limits_\gamma c'_{\alpha\gamma} a'_{\gamma\beta} = b'_{\alpha\beta}.\]
\NFolio{F30}{198}In particular, the form \(\sum c_{\varkappa\lambda} u_\varkappa u_\lambda\) is transformed by substitution \Go{en-q-F30-3-9}{(9.)} into \(\sum c'_{\varkappa\lambda} v_\varkappa v_\lambda\), and the form \(i\sum c_{\varkappa,\varrho+\lambda} u_\varkappa u_\lambda^{(0)}\) by that substitution and its complex conjugate into \(i\sum c'_{\varkappa,\varrho+\lambda} v_\varkappa v_\lambda^{(0)}\). But a positive form \Go{en-q-F30-3-3}{(3.)} whose conjugate coefficients are complex conjugate quantities can be transformed by complex conjugate substitutions into \(\sum v_\lambda v_\lambda^{(0)}\). We can therefore choose the quantities \(h_{\varkappa\lambda}\) so that \(ic'_{\lambda,\varrho+\lambda} = 1\) and otherwise \(c'_{\varkappa,\varrho+\lambda} = 0\). If we also multiply \(\varphi\) by a \emph{Jacobi}an function of order zero, we can make \(c_{\alpha\beta} = 0\) whenever \(\beta - \alpha\) is not \(\pm\varrho\), and make \(c_{\lambda,\varrho+\lambda} = c_{\varrho+\lambda,\lambda} = -i\). This leads to the following theorem (cf. this Journal vol. 95, p. 270; also \emph{J. F.} \Go{en-F29-s7}{§ 7}):

I. \emph{By a linear transformation of the variables and multiplication by a Jacobian function of order zero, any Jacobian function can be transformed into one in which the periods of the first and second kinds are related by}
\[b_{\lambda\alpha} = -ia_{\lambda\alpha}^{(0)}.\tag{10.}\]

In this case
\[F(u_\lambda, u_{\varrho+\lambda}) = e^{2\pi\sum u_\lambda u_{\varrho+\lambda}}\tag{11.}\]
and
\[F[R](u_\lambda, u_{\varrho+\lambda}) = e^{2\pi\sum (u_\lambda u_{\varrho+\lambda} + A_\lambda u_{\varrho+\lambda} - A_\lambda^{(0)} u_\lambda - \frac{1}{2} A_\lambda A_\lambda^{(0)})}. \tag{12.}\]

\Head{\SecMark{F30-s4}{§ 4. Expansion of Jacobian Functions in Series}§ 4. Expansion of \emph{Jacobi}an Functions in Series.}
Let the \emph{Jacobi}an function \(\varphi(u_1, \ldots u_\varrho)\), or briefly \(\varphi(u_\lambda)\), satisfy the \(2\varrho\) equations\FA{q-F30-4-1}
\[\varphi(u_\lambda + a_{\lambda\alpha}) = \varphi(u_\lambda) E[\sum\limits_\lambda b_{\lambda\alpha} (u_\lambda + \tfrac{1}{2} a_{\lambda\alpha}) + c_\alpha], \tag{1.}\]
and let the \emph{Jacobi}an function \(\psi(u_{\varrho+1}, \ldots u_{2\varrho}) = \psi(u_{\varrho+\lambda})\) satisfy the \(2\varrho\) equations\FA{q-F30-4-2}
\[\psi(u_{\varrho+\lambda} + a_{\varrho+\lambda,\alpha}) = \psi(u_{\varrho+\lambda}) E[\sum\limits_\lambda b_{\varrho+\lambda,\alpha} (u_{\varrho+\lambda} + \tfrac{1}{2} a_{\varrho+\lambda,\alpha}) - c_\alpha]. \tag{2.}\]
Let \(n_1, \ldots n_{2\varrho}\) be integers and let
\[a_\gamma = \sum\limits_\alpha a_{\gamma\alpha} n_\alpha, \quad b_\gamma = \sum\limits_\alpha b_{\gamma\alpha} n_\alpha, \quad c = \sum\limits_\alpha c_\alpha n_\alpha + \tfrac{1}{2} \sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta} n_\alpha n_\beta. \tag{3.}\]
If, then, \(\Phi(u_1,\penalty300  \ldots u_\varrho,\penalty300  u_{\varrho+1},\penalty300  \ldots u_{2\varrho}) = \Phi(u_\lambda,\penalty300  u_{\varrho+\lambda})\) is a \emph{Jacobi}an function\Fn{The bilinear form corresponding to this function is
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta} (x_\alpha x'_\beta - x_{2\varrho+\alpha} x'_{2\varrho+\beta}).\]
Let \(g_{\alpha\beta}\) be integers satisfying the condition \(g_{\alpha\beta} - g_{\beta\alpha} = k_{\alpha\beta}\); for example, let \(g_{\alpha\beta} = k_{\alpha\beta}\) if \(\alpha < \beta\) and \(g_{\alpha\beta} = 0\) if \(\alpha > \beta\). Then the substitution
\[X_\alpha = x_\alpha + x_{2\varrho+\alpha}, \quad X_{2\varrho+\alpha} = \sum\limits_\beta (g_{\alpha\beta} x_\beta + g_{\beta\alpha} x_{2\varrho+\beta})\]
takes that form into the normal form
\[\sum\limits_\alpha (X_\alpha X'_{2\varrho+\alpha} - X_{2\varrho+\alpha} X'_\alpha).\]
This is what accounts for the simplification gained by introducing the function \(\Phi\) of rank \(2\varrho\).} \NFolio{F30}{199}of the \(2\varrho\) variables \(u_\gamma\), like-changing with the product \(\varphi(u_\lambda) \psi(u_{\varrho+\lambda})\), we have\FA{q-F30-4-4}
\[\Phi(u_\lambda + a_\lambda, u_{\varrho+\lambda}) = \Phi(u_\lambda, u_{\varrho+\lambda}) E[\sum b_\lambda (u_\lambda + \tfrac{1}{2} a_\lambda) + c], \tag{4.}\]
\[\FA{q-F30-4-5}\mathopen{}\Phi(u_\lambda, u_{\varrho+\lambda} + a_{\varrho+\lambda}) = \Phi(u_\lambda, u_{\varrho+\lambda}) E[\sum b_{\varrho+\lambda} (u_{\varrho+\lambda} + \tfrac{1}{2} a_{\varrho+\lambda}) - c],\tag{5.}\]
and consequently
\[\Phi(u_\lambda + a_\lambda, u_{\varrho+\lambda} + a_{\varrho+\lambda}) = \Phi(u_\lambda, u_{\varrho+\lambda}) E[\sum b_\gamma (u_\gamma + \tfrac{1}{2} a_\gamma)]. \tag{6.}\]
If we make hypotheses \emph{A.} and \emph{B.} § 2 about the periods \(a_{\alpha\beta}\), \(b_{\alpha\beta}\), then by formula \Go{en-q-F30-2-18}{(18.)} \Go{en-F30-s2}{§ 2},
\[\frac{\Phi(u_\lambda + a_\lambda, u_{\varrho+\lambda} + a_{\varrho+\lambda})}{F(u_\lambda + a_\lambda, u_{\varrho+\lambda} + a_{\varrho+\lambda})} = \frac{\Phi(u_\lambda, u_{\varrho+\lambda})}{F(u_\lambda, u_{\varrho+\lambda})} = \Phi(u_\lambda, u_{\varrho+\lambda}) E[-\tfrac{1}{2} \sum c_{\alpha\beta} u_\alpha u_\beta].\]
Thus if this quotient becomes \(G(x_1, \ldots x_{2\varrho}) = G(x_\alpha)\) under the substitution\FA{q-F30-4-7}
\[u_\gamma = \sum\limits_\alpha a_{\gamma\alpha} x_\alpha,\tag{7.}\]
then \(G(x_\alpha + n_\alpha) = G(x_\alpha)\). Hence \(G\) is a single-valued function of the \(2\varrho\) variables \(E[x_\alpha]\), holomorphic for all systems of values in which none of these quantities is zero or infinite. It can therefore be expanded in an everywhere convergent series in positive and negative powers of these variables:\FA{q-F30-4-8}
\[G(x_\alpha) = \sum K_{m_1 \ldots m_{2\varrho}} E[\sum m_\beta x_\beta], \tag{8.}\]
where each of the \(2\varrho\) summation indices \(m_\beta\) ranges from \(-\infty\) to \(+\infty\). Each system of numbers \(m_\beta\) can be put in the form
\[m_\beta = \sum\limits_\alpha k_{\alpha\beta} (r_\alpha + n_\alpha),\tag{9.}\]
and in only one way, where \(r_1, \ldots r_{2\varrho}\) run through a fixed system of fractions distinct (mod. 1) for which the \(2\varrho\) expressions \(\sum\limits_\alpha k_{\alpha\beta} r_\alpha\) are integers, \NFolio{F30}{200}and where the \(2\varrho\) quantities \(n_\alpha\) are integers ranging from \(-\infty\) to \(+\infty\). If \(R\) is the system of fractions \(r_\alpha\) and \(N\) the system of integers \(n_\alpha\), then
\[|R, N| = \sum\limits_{\alpha,\beta} k_{\alpha\beta} r_\alpha n_\beta\]
is an integer whatever the system \(N\) may be; that is, for every system \(N\),\FA{q-F30-4-10}
\[(R, N) = 1, \quad [R, N] = [N, R]. \tag{10.}\]
By \Go{en-F30-s1}{§ 1}, the number of systems of numbers \(R\) distinct (mod. 1) is \(|k_{\alpha\beta}| = l^2\). Now
\[\begin{aligned} \sum\limits_\beta k_{\alpha\beta} x_\beta &= \sum\limits_{\lambda,\beta} (a_{\lambda\alpha} b_{\lambda\beta} - b_{\lambda\alpha} a_{\lambda\beta}) x_\beta = \sum\limits_{\lambda,\beta,\gamma} a_{\lambda\alpha} c_{\lambda\gamma} a_{\gamma\beta} x_\beta - \sum\limits_{\lambda,\beta} b_{\lambda\alpha} a_{\lambda\beta} x_\beta \\ &= \sum\limits_{\lambda,\gamma} a_{\lambda\alpha} c_{\lambda\gamma} u_\gamma - \sum\limits_\lambda b_{\lambda\alpha} u_\lambda. \end{aligned}\]
So if we put
\[A_\gamma = \sum\limits_\alpha a_{\gamma\alpha} r_\alpha, \quad B_\gamma = \sum\limits_\alpha b_{\gamma\alpha} r_\alpha, \tag{11.}\]
then
\[\sum\limits_\beta m_\beta x_\beta = \sum\limits_{\alpha,\beta} k_{\alpha\beta} (r_\alpha + n_\alpha) x_\beta = \sum\limits_{\lambda,\alpha} c_{\lambda\alpha} (A_\lambda + a_\lambda) u_\alpha - \sum\limits_\lambda (B_\lambda + b_\lambda) u_\lambda.\]
Further,
\[\begin{gathered} E[\tfrac{1}{2} \sum c_{\alpha\beta} u_\alpha u_\beta + \sum c_{\lambda\alpha} (A_\lambda + a_\lambda) u_\alpha + \tfrac{1}{2} \sum c_{\varkappa\lambda} (A_\varkappa + a_\varkappa)(A_\lambda + a_\lambda)] \\ = F(u_\lambda + A_\lambda + a_\lambda, u_{\varrho+\lambda}) = F[R+N](u_\lambda, u_{\varrho+\lambda}) E[\sum (B_\lambda + b_\lambda)(u_\lambda + \tfrac{1}{2} A_\lambda + \tfrac{1}{2} a_\lambda)]. \end{gathered}\]
Thus if we put\FA{q-F30-4-12}
\[K_{m_1 \ldots m_{2\varrho}} = L_{R+N} E[\tfrac{1}{2} \sum\limits_{\varkappa,\lambda} c_{\varkappa\lambda} (A_\varkappa + a_\varkappa)(A_\lambda + a_\lambda) - \tfrac{1}{2} \sum\limits_\lambda (A_\lambda + a_\lambda)(B_\lambda + b_\lambda)], \tag{12.}\]
then
\[\Phi(u_\lambda, u_{\varrho+\lambda}) = \sum\limits_R \sum\limits_N L_{R+N} F[R+N](u_\lambda, u_{\varrho+\lambda}).\]
Let \(N'\) be the system of \(2\varrho\) integers \(n'_\alpha\), and let
\[a'_\gamma = \sum\limits_\alpha a_{\gamma\alpha} n'_\alpha, \quad b'_\gamma = \sum\limits_\alpha b_{\gamma\alpha} n'_\alpha, \quad c' = \sum\limits_\alpha c_\alpha n'_\alpha + \tfrac{1}{2} \sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta} n'_\alpha n'_\beta. \tag{13.}\]
If we increase \(u_\lambda\) by \(a'_\lambda\) in the preceding equation, formula \Go{en-q-F30-2-25}{(25.)} \Go{en-F30-s2}{§ 2} gives
\[\Phi(u_\lambda + a'_\lambda, u_{\varrho+\lambda}) = E[\sum b'_\lambda (u_\lambda + \tfrac{1}{2} a'_\lambda)] \sum\limits_R \sum\limits_N L_{R+N} [R+N, N'] F[R+N+N'](u_\lambda, u_{\varrho+\lambda}),\]
or, on replacing \(N\) by \(N-N'\),
\[\Phi(u_\lambda + a'_\lambda, u_{\varrho+\lambda}) = E[\sum b'_\lambda (u_\lambda + \tfrac{1}{2} a'_\lambda)] \sum\limits_R \sum\limits_N L_{R+N-N'} [R+N, N'] F[R+N](u_\lambda, u_{\varrho+\lambda}).\]
But by equation \Go{en-q-F30-4-4}{(4.)},
\[\Phi(u_\lambda + a'_\lambda, u_{\varrho+\lambda}) = E[\sum b'_\lambda (u_\lambda + \tfrac{1}{2} a'_\lambda) + c'] \sum\limits_R \sum\limits_N L_{R+N} F[R+N](u_\lambda, u_{\varrho+\lambda}).\]
\NFolio{F30}{201}If, then, we put\FA{q-F30-4-14}
\[[N] = E[c] = E[\sum\limits_\alpha c_\alpha n_\alpha + \tfrac{1}{2} \sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta} n_\alpha n_\beta], \tag{14.}\]
it follows, because a series expansion of the form \Go{en-q-F30-4-8}{(8.)} is possible in only one way, that \(L_{R+N-N'}[R+N, N'] = L_{R+N}[N']\), so for \(N' = N\),\FA{q-F30-4-15}
\[L_{R+N} = [R, N][-N] L_R. \tag{15.}\]
Thus if we put
\[\Psi(u_\lambda, u_{\varrho+\lambda}) = \sum\limits_N [-N] F[N](u_\lambda, u_{\varrho+\lambda})\tag{16.}\]
and, more generally,\FA{q-F30-4-17}
\[\Psi[R](u_\lambda, u_{\varrho+\lambda}) = \sum\limits_N [R, N][-N] F[R+N](u_\lambda, u_{\varrho+\lambda}), \tag{17.}\]
then\FA{q-F30-4-18}
\[\Phi(u_\lambda, u_{\varrho+\lambda}) = \sum\limits_R L_R \Psi[R](u_\lambda, u_{\varrho+\lambda}). \tag{18.}\]

The logarithm of the general term of the series \Go{en-q-F30-4-17}{(17.)} is a function of degree two in the summation indices \(n_\alpha\), which range from \(-\infty\) to \(+\infty\). The quadratic part of this function is \(i\pi(\sum c_{\varkappa\lambda} a_\varkappa a_\lambda - \sum a_\lambda b_\lambda)\). Since by \Go{en-q-F30-2-13}{(13.)} \Go{en-F30-s2}{§ 2} the real part of this expression is a negative form in the real variables \(n_\alpha\), the series converges for all finite values of the quantities \(u_\alpha\) and represents a function of these variables holomorphic at every finite point.

If \(f(u_1, \ldots u_\varrho) = f(u_\lambda)\) is any function of \(u_1, \ldots u_\varrho\), then the series
\[\sum\limits_N f(u_1 + a_1, \ldots u_\varrho + a_\varrho) = g(u_1, \ldots u_\varrho), \tag{19.}\]
if it converges, clearly satisfies the conditions
\[g(u_1 + a_1, \ldots u_\varrho + a_\varrho) = g(u_1, \ldots u_\varrho).\]
Hence if \(\varphi(u_\lambda)\) is a function satisfying equations \Go{en-q-F30-4-1}{(1.)}, the product \(\Phi(u_\lambda) = g(u_\lambda) \varphi(u_\lambda)\) satisfies the same equations. If we put \(f(u_\lambda) = F(u_\lambda) : \varphi(u_\lambda)\), where \(F(u_\lambda)\) is any function of \(u_1, \ldots u_\varrho\), then
\[\Phi(u_\lambda) = \sum \frac{F(u_\lambda + a_\lambda)}{\varphi(u_\lambda + a_\lambda)} \varphi(u_\lambda),\]
so by \Go{en-q-F30-4-4}{(4.)},\FA{q-F30-4-20}
\[\Phi(u_1, \ldots u_\varrho) = \sum\limits_N F(u_1 + a_1, \ldots u_\varrho + a_\varrho) E[-\sum b_\lambda (u_\lambda + \tfrac{1}{2} a_\lambda) - c]. \tag{20.}\]
This assumes that a function satisfying equations \Go{en-q-F30-4-1}{(1.)} exists. But it is easy to show that the series \Go{en-q-F30-4-20}{(20.)} \NFolio{F30}{202}always satisfies conditions \Go{en-q-F30-4-1}{(1.)} if it converges. First,
\[\sideset{}{'}\sum k_{\alpha\beta} (n_\alpha + n'_\alpha)(n_\beta + n'_\beta) = \sideset{}{'}\sum k_{\alpha\beta} (n_\alpha n_\beta + n'_\alpha n'_\beta) + \sideset{}{'}\sum k_{\alpha\beta} (n_\alpha n'_\beta - n_\beta n'_\alpha) + 2\sideset{}{'}\sum k_{\alpha\beta} n_\beta n'_\alpha.\]
But the second of these sums is equal to \(\sum\limits_{\alpha,\beta} k_{\alpha\beta} n_\alpha n'_\beta\), giving the relation\FA{q-F30-4-21}
\[[N+N'] = [N][N'][N, N']. \tag{21.}\]
Thus if we increase \(u_\lambda\) by \(a'_\lambda\) in the series \Go{en-q-F30-4-20}{(20.)} and replace \(N\) by \(N-N'\), we get
\[\Phi(u_\lambda + a'_\lambda) = E[\sum b'_\lambda (u_\lambda + \tfrac{1}{2} a'_\lambda) + c'] \sum\limits_N [N, N'] E[\tfrac{1}{2} \sum (a_\lambda b'_\lambda - b_\lambda a'_\lambda)] f(u_\lambda + a_\lambda),\]
and hence by formula \Go{en-q-F30-2-23}{(23.)} \Go{en-F30-s2}{§ 2},
\[\Phi(u_\lambda + a'_\lambda) = E[\sum b'_\lambda (u_\lambda + \tfrac{1}{2} a'_\lambda) + c'] \Phi(u_\lambda).\]

But the relations \Go{en-q-F30-2-25}{(25.)} \Go{en-F30-s2}{§ 2} allow us to put the series \Go{en-q-F30-4-17}{(17.)} in the form
\[\Psi[R](u_\lambda, u_{\varrho+\lambda}) = \sum\limits_N F[R](u_\lambda + a_\lambda, u_{\varrho+\lambda}) E[-\sum b_\lambda (u_\lambda + \tfrac{1}{2} a_\lambda) - c]\tag{22.}\]
or in the form
\[\Psi[R](u_\lambda, u_{\varrho+\lambda}) = \sum\limits_N F[R](u_\lambda, u_{\varrho+\lambda} - a_{\varrho+\lambda}) E[\sum b_{\varrho+\lambda} (u_{\varrho+\lambda} - \tfrac{1}{2} a_{\varrho+\lambda}) - c].\tag{23.}\]
Comparing these series with the series \Go{en-q-F30-4-20}{(20.)} shows that \(\Psi[R](u_\lambda, u_{\varrho+\lambda})\) satisfies equations \Go{en-q-F30-4-1}{(1.)} as well as equations \Go{en-q-F30-4-2}{(2.)}. Thus for arbitrary values of the constants \(L_R\), the expression \Go{en-q-F30-4-18}{(18.)} represents a \emph{Jacobi}an function like-changing with the product \(\varphi(u_\lambda) \psi(u_{\varrho+\lambda})\).

\Head{\SecMark{F30-s5}{§ 5. Characteristics}§ 5. Characteristics.}
I call a system \(R\) of \(2\varrho\) numbers \(r_\alpha\) for which the \(2\varrho\) expressions \(\sum\limits_\alpha k_{\alpha\beta} r_\alpha\) are integers a \emph{characteristic}. I call the system of quantities \Go{en-q-F30-2-17}{(17.)} \Go{en-F30-s2}{§ 2} corresponding to a characteristic \(R\), which I likewise denote by \(R\), a \emph{period}: an integral period if the quantities \(r_\alpha\) are integers, a fractional period if they are fractions. All the integral periods together form a \emph{group} \(\mathfrak{O}\); that is, if \(N\) and \(N'\) are any two of them, then \(N+N'\) is among them too. Two characteristics or periods are called \emph{congruent} mod. \(\mathfrak{O}\) if their difference is in \(\mathfrak{O}\). I call \(R\) and \(S\) \emph{syzygetic} if
\[(R, S) = 1, \quad [R, S] = [S, R].\tag{1.}\]
By equation \Go{en-q-F30-4-10}{(10.)} \Go{en-F30-s4}{§ 4}, the periods corresponding to the characteristics \NFolio{F30}{203}are syzygetic with all the periods of \(\mathfrak{O}\). If we count two characteristics as distinct only when they are incongruent mod. \(\mathfrak{O}\), the characteristics form a group of \(l^2\) elements, which I denote by \(\mathfrak{R}\). I denote by \(O\) the characteristic in which the numbers \(r_\alpha\) are all zero. In the group \(\mathfrak{R}\) there is a characteristic contained in \(\mathfrak{O}\), or \(\equiv O \pmod{\mathfrak{O}}\), which is consequently syzygetic with all the characteristics of \(\mathfrak{R}\). If \(R\) is a characteristic of the group \(\mathfrak{R}\) distinct from \(O\), at least one of the numbers \(r_\alpha\), say \(r_1\), must be a fraction. If the numbers \(s_\beta\) then satisfy the equations
\[\sum\limits_\beta k_{1\beta} s_\beta = 1, \quad \sum\limits_\beta k_{\alpha\beta} s_\beta = 0 \qquad (\alpha > 1),\]
we have
\[|R, S| = \sum\limits_{\alpha,\beta} k_{\alpha\beta} r_\alpha s_\beta = r_1,\]
which is therefore not an integer. So a characteristic \(R\) of the group \(\mathfrak{R}\) that is not \(\equiv O \pmod{\mathfrak{O}}\) cannot be syzygetic with all the characteristics of \(\mathfrak{R}\). I call the smallest number \(n\) for which \(nR\) lies in \(\mathfrak{O}\) (the least common denominator of the fractions \(r_\alpha\)) the \emph{index} to which \(R\) belongs (with respect to \(\mathfrak{O}\)). By equation \Go{en-q-F30-4-10}{(10.)} \Go{en-F30-s4}{§ 4}, the expression \((R, S)\) does not change in value if \(R\) and \(S\) are replaced by congruent characteristics mod. \(\mathfrak{O}\). Now since \(\mathfrak{R}\) is a group, the sum \(s = \sum\limits_R (R, S)\) is left unchanged if \(R\) is replaced by \(R+T\), where \(T\) is any fixed characteristic of \(\mathfrak{R}\), so \(s = s(T, S)\). If it is not the case that \(S \equiv O\), we can choose \(T\) so that \((T, S) = 1\) does not hold, and hence \(s = 0\). But if \(S = O\), then \(s = l^2\). This gives the relations\FA{q-F30-5-2}
\[\left\{ \begin{aligned} \sum\limits_R (R, S) &= 0, & \sum\limits_R (R, O) &= l^2, \\ \sum\limits_R (S, R) &= 0. & \sum\limits_R (O, R) &= l^2. \end{aligned} \right. \tag{2.}\]

Since I will use the same argument repeatedly in what follows, I want to state in general the hypotheses on which it rests. Let \(\mathfrak{A}\) be a group and \(\mathfrak{B}\) a subgroup of it. Let the number \(k\) of distinct elements of \(\mathfrak{A}\) mod. \(\mathfrak{B}\) be finite. For any element \(R\) of \(\mathfrak{A}\), let \(\chi(R)\) be a quantity depending on \(R\) that is left unchanged when \(R\) is replaced by an equivalent element mod. \(\mathfrak{B}\), and let \(s = \sum \chi(R)\), where \(R\) runs through a complete system of \(k\) distinct elements of \(\mathfrak{A}\) (mod. \(\mathfrak{B}\)). If \(S\) is any \NFolio{F30}{204}fixed element of \(\mathfrak{A}\), then we also have \(s = \sum\limits_R \chi(R+S)\). If in particular \(\chi(R+S) = \chi(R)\chi(S)\), then \(s = s\chi(S)\), and hence \(s = 0\) unless the function satisfies \(\chi(S) = 1\) for every element of \(\mathfrak{A}\). In that case, however, \(s = k\) (cf. \emph{Weber}, Math. Ann. vol. 20, p. 308).

\Head{\SecMark{F30-s6}{§ 6. The Functions [R](uλ, uρ+λ)}§ 6. The Functions \(\Psi[R](u_\lambda, u_{\varrho+\lambda})\).}
By formula \Go{en-q-F30-2-25}{(25.)} \Go{en-F30-s2}{§ 2},
\[\begin{aligned} F[R+N](u_\lambda, u_{\varrho+\lambda}) &= [R, N] F[N](u_\lambda + A_\lambda, u_{\varrho+\lambda}) E[-\sum B_\lambda (u_\lambda + \tfrac{1}{2} A_\lambda)] \\ &= [N, R] F[N](u_\lambda, u_{\varrho+\lambda} - A_{\varrho+\lambda}) E[\sum B_{\varrho+\lambda} (u_{\varrho+\lambda} - \tfrac{1}{2} A_{\varrho+\lambda})]. \end{aligned}\]
Thus in view of relation \Go{en-q-F30-4-10}{(10.)} \Go{en-F30-s4}{§ 4}, equation \Go{en-q-F30-4-17}{(17.)} \Go{en-F30-s4}{§ 4} gives\FA{q-F30-6-1}
\[\left\{ \begin{aligned} \Psi[R](u_\lambda, u_{\varrho+\lambda}) &= \Psi(u_\lambda + A_\lambda, u_{\varrho+\lambda}) E[-\sum B_\lambda (u_\lambda + \tfrac{1}{2} A_\lambda)] \\ &= \Psi(u_\lambda, u_{\varrho+\lambda} - A_{\varrho+\lambda}) E[\sum B_{\varrho+\lambda} (u_{\varrho+\lambda} - \tfrac{1}{2} A_{\varrho+\lambda})]. \end{aligned} \right. \tag{1.}\]
If \(S\) is the period \Go{en-q-F30-2-20}{(20.)} \Go{en-F30-s2}{§ 2}, it follows that\FA{q-F30-6-2}
\[\Psi[R](u_\lambda + A'_\lambda, u_{\varrho+\lambda}) = [R, S] \Psi[R+S](u_\lambda, u_{\varrho+\lambda}) E[\sum B'_\lambda (u_\lambda + \tfrac{1}{2} A'_\lambda)], \tag{2.}\]
\[\FA{q-F30-6-3}\mathopen{}\Psi[R](u_\lambda, u_{\varrho+\lambda} + A'_{\varrho+\lambda}) = [R, S] \Psi[R-S](u_\lambda, u_{\varrho+\lambda}) E[\sum B'_{\varrho+\lambda} (u_{\varrho+\lambda} + \tfrac{1}{2} A'_{\varrho+\lambda})], \tag{3.}\]
and by combining these two equations, or directly from formula \Go{en-q-F30-2-26}{(26.)} \Go{en-F30-s2}{§ 2},\FA{q-F30-6-4}
\[\Psi[R](u_\lambda + A'_\lambda, u_{\varrho+\lambda} + A'_{\varrho+\lambda}) = (R, S) \Psi[R](u_\lambda, u_{\varrho+\lambda}) E[\sum B'_\gamma (u_\gamma + \tfrac{1}{2} A'_\gamma)]. \tag{4.}\]
If specifically \(S\) is an integral period \(N\), then by \Go{en-q-F30-4-4}{(4.)} \Go{en-F30-s4}{§ 4} and \Go{en-q-F30-6-2}{(2.)},\FA{q-F30-6-5}
\[\Psi[R+N](u_\lambda, u_{\varrho+\lambda}) = [R, N][N] \Psi[R](u_\lambda, u_{\varrho+\lambda}). \tag{5.}\]
So if we define the ratio \(L_{R+N} : L_R\) by equation \Go{en-q-F30-4-15}{(15.)} \Go{en-F30-s4}{§ 4}, then\FA{q-F30-6-6}
\[L_{R+N} \Psi[R+N](u_\lambda, u_{\varrho+\lambda}) = L_R \Psi[R](u_\lambda, u_{\varrho+\lambda}). \tag{6.}\]

Equations \Go{en-q-F30-6-4}{(4.)}, together with equations \Go{en-q-F30-4-4}{(4.)} and \Go{en-q-F30-4-5}{(5.)} \Go{en-F30-s4}{§ 4}, determine the \emph{Jacobi}an function \(\Psi[R](u_\lambda, u_{\varrho+\lambda})\) uniquely up to a constant factor. For if \(\Phi(u_\lambda, u_{\varrho+\lambda})\) is a function satisfying these equations, we can first put it in the form
\[\Phi(u_\lambda, u_{\varrho+\lambda}) = \sum\limits_T L_T \Psi[T](u_\lambda, u_{\varrho+\lambda})\]
by formula \Go{en-q-F30-4-18}{(18.)} \Go{en-F30-s4}{§ 4}. From this, by formula \Go{en-q-F30-6-4}{(4.)}, we get
\[\Phi(u_\lambda + A'_\lambda, u_{\varrho+\lambda} + A'_{\varrho+\lambda}) = E[\sum B'_\gamma (u_\gamma + \tfrac{1}{2} A'_\gamma)] \sum\limits_T L_T (T, S) \Psi[T](u_\lambda, u_{\varrho+\lambda}),\]
\NFolio{F30}{205}and consequently, if \(\Phi\) satisfies equations \Go{en-q-F30-6-4}{(4.)},
\[\Phi(u_\lambda, u_{\varrho+\lambda}) = \sum\limits_T L_T (T-R, S) \Psi[T](u_\lambda, u_{\varrho+\lambda}).\]
If we take all \(l^2\) characteristics for \(S\) and add the resulting equations, then by formula \Go{en-q-F30-5-2}{(2.)} \Go{en-F30-s5}{§ 5}, \(\sum\limits_S (T-R, S) = 0\) except when \(T = R\), and hence the function is given by \(\Phi(u_\lambda,\penalty300  u_{\varrho+\lambda}) = L_R \Psi[R](u_\lambda,\penalty300  u_{\varrho+\lambda})\). It therefore differs from \(\Psi[R]\) only by a constant factor.

To determine completely a function \(\Phi\) represented by formula \Go{en-q-F30-4-18}{(18.)} \Go{en-F30-s4}{§ 4}, we must be given not only the periods \(a_{\gamma\alpha}\), \(b_{\gamma\alpha}\) and the parameters \(c_\alpha\) but also the values of the \(l^2\) constants \(L_R\). These can be represented as \(2\varrho\)-fold integrals. Indeed, from equation \Go{en-q-F30-4-8}{(8.)} \Go{en-F30-s4}{§ 4} we have\FA{q-F30-6-7}
\[K_{m_1 \ldots m_{2\varrho}} = \int_0^1 \ldots \int_0^1 G(x_\alpha) E[-\sum m_\beta x_\beta] dx_1 \ldots dx_{2\varrho}. \tag{7.}\]
Formula \Go{en-q-F30-4-12}{(12.)} \Go{en-F30-s4}{§ 4} gives from this\FA{q-F30-6-8}
\[L_R = \int_0^1 \ldots \int_0^1 \frac{\Phi(u_\lambda, u_{\varrho+\lambda})}{F[R](u_\lambda, u_{\varrho+\lambda})} dx_1 \ldots dx_{2\varrho}, \tag{8.}\]
where the quantities \(u_\alpha\) are to be expressed in terms of the variables \(x_\alpha\) by equations \Go{en-q-F30-4-7}{(7.)} \Go{en-F30-s4}{§ 4}. For example,\FA{q-F30-6-9}
\[\int_0^1 \ldots \int_0^1 \frac{\Psi(u_\lambda, u_{\varrho+\lambda})}{F(u_\lambda, u_{\varrho+\lambda})} dx_1 \ldots dx_{2\varrho} = 1. \tag{9.}\]
If \(k_1, \ldots k_{2\varrho}\) are constant quantities and we replace \(x_\alpha\) by \(x_\alpha + k_\alpha\) in equation \Go{en-q-F30-4-8}{(8.)} \Go{en-F30-s4}{§ 4}, we see that the integral \Go{en-q-F30-6-7}{(7.)} does not change in value when each of the variables of integration \(x_\alpha\) is increased by a constant. Thus the integral \Go{en-q-F30-6-9}{(9.)} too is left unchanged if we add an arbitrary constant to each of the variables \(u_\alpha\).

To express the function \(\Psi(u_\lambda, u_{\varrho+\lambda})\) in terms of the variables \(x_\alpha\), first determine the constants \(p_{\alpha\beta}\) from the equations
\[\sum\limits_\gamma a_{\lambda\gamma} p_{\gamma\alpha} = a_{\lambda\alpha}, \quad \sum\limits_\gamma a_{\varrho+\lambda,\gamma} p_{\gamma\alpha} = 0,\]
or, if we put \(\sum\limits_\alpha p_{\gamma\alpha} n_\alpha = p_\gamma\),
\[\sum\limits_\gamma a_{\lambda\gamma} p_\gamma = a_\lambda, \quad \sum\limits_\gamma a_{\varrho+\lambda,\gamma} p_\gamma = 0. \tag{10.}\]
Then formula \Go{en-q-F30-2-10}{(10.)} \Go{en-F30-s2}{§ 2} gives
\[\sum\limits_\beta k_{\alpha\beta} p_\beta = \sum\limits_{\varkappa,\lambda,\beta} c_{\varkappa,\varrho+\lambda} (a_{\varkappa\alpha} a_{\varrho+\lambda,\beta} - a_{\varkappa\beta} a_{\varrho+\lambda,\alpha}) p_\beta = -\sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} a_\varkappa a_{\varrho+\lambda,\alpha},\]
\NFolio{F30}{206}and hence
\[\sum\limits_{\alpha,\beta} k_{\alpha\beta} n_\alpha p_\beta = -\sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} a_\varkappa a_{\varrho+\lambda} = \sum\limits_{\varkappa,\lambda} c_{\varkappa\lambda} a_\varkappa a_\lambda - \sum\limits_\lambda a_\lambda b_\lambda.\]
By formula \Go{en-q-F30-4-12}{(12.)} \Go{en-F30-s4}{§ 4}, then, for \(R = O\),
\[K_{m_1 \ldots m_{2\varrho}} = L_N E[\tfrac{1}{2} \sum k_{\alpha\beta} n_\alpha p_\beta], \quad L_N = [-N] L_O.\]
Substituting this value in equation \Go{en-q-F30-4-8}{(8.)} \Go{en-F30-s4}{§ 4} gives
\[\frac{\Psi(u_\lambda, u_{\varrho+\lambda})}{F(u_\lambda, u_{\varrho+\lambda})} = \sum\limits_N [-N] E[\sum\limits_{\alpha,\beta} k_{\alpha\beta} n_\alpha (x_\beta + \tfrac{1}{2} p_\beta)], \tag{11.}\]
where
\[F(u_\lambda, u_{\varrho+\lambda}) = E[\tfrac{1}{2} \sum\limits_{\alpha,\beta,\gamma} a_{\gamma\alpha} b_{\gamma\beta} x_\alpha x_\beta] = E[\tfrac{1}{2} \sum\limits_{\alpha,\beta} b_{\alpha\beta} u_\alpha x_\beta].\tag{12.}\]

\Head{\SecMark{F30-s7}{§ 7. The Number of Linearly Independent Like-Changing Jacobian Functions}§ 7. The Number of Linearly Independent Like-Changing \emph{Jacobi}an Functions.}
As \(R\) runs through the \(l^2\) characteristics, the expression \Go{en-q-F30-4-17}{(17.)} \Go{en-F30-s4}{§ 4} represents \(l^2\) functions that are independent of one another. For on dividing them by \(F(u_\lambda, u_{\varrho+\lambda})\), we get power series in the variables \(E[x_\alpha]\), no two of which have a system of exponents in common. There are therefore \(l^2\), and by formula \Go{en-q-F30-4-18}{(18.)} \Go{en-F30-s4}{§ 4} no more than \(l^2\), linearly independent \emph{Jacobi}an functions satisfying equations \Go{en-q-F30-4-4}{(4.)} and \Go{en-q-F30-4-5}{(5.)} \Go{en-F30-s4}{§ 4}.

If in one of these functions \(\Phi(u_\lambda, u_{\varrho+\lambda})\) we give the variables \(u_{\varrho+\lambda}\) [or \(u_\lambda\)] fixed values for which it does not vanish, it represents a function \(\varphi(u_\lambda)\) [or \(\psi(u_{\varrho+\lambda})\)] satisfying conditions \Go{en-q-F30-6-1}{(1.)} [or \Go{en-q-F30-6-2}{(2.)}] \Go{en-F30-s4}{§ 4}. Thus there are functions \(\varphi\) and \(\psi\) satisfying those equations. If \(\varphi\) is any one of the former functions and \(\psi\) a fixed one of the latter, the product \(\varphi\psi\) can be represented in the form \Go{en-q-F30-4-18}{(18.)} \Go{en-F30-s4}{§ 4}. From this representation we see, by treating the quantities \(u_{\varrho+\lambda}\) as constants, that there are only finitely many linearly independent \emph{Jacobi}an functions \(\varphi(u_\lambda)\), \(\varphi_1, \ldots \varphi_n\), from which all the others can be formed by linear combination. Let the quantities \(a_{\varrho+\lambda,\alpha}\), \(b_{\varrho+\lambda,\alpha}\) now be defined by equations \Go{en-q-F30-3-1}{(1.)} \Go{en-F30-s3}{§ 3}. If we then expand \(\varphi(u_\lambda)\) in powers of \(u_1, \ldots u_\varrho\) and replace each coefficient by its complex conjugate, we get a function \(\varphi_0(u_\lambda)\) that satisfies the equations
\[\varphi_0(u_\lambda + a_{\varrho+\lambda}) = E[\sum b_{\varrho+\lambda} (u_\lambda + \tfrac{1}{2} a_{\varrho+\lambda}) - c^{(0)}] \varphi_0(u_\lambda).\]
\NFolio{F30}{207}If we put
\[E[\sum h_\lambda u_{\varrho+\lambda}] \varphi_0(g_\lambda + u_{\varrho+\lambda}) = \psi(u_{\varrho+\lambda}),\]
we can choose the constants \(g_\lambda\), \(h_\lambda\) so that the parameters of this function, which has the same periods of the first and second kinds as \(\varphi_0\), take any prescribed values, for example values for which \(\psi\) satisfies equations \Go{en-q-F30-4-2}{(2.)} \Go{en-F30-s4}{§ 4} (\emph{J. F.} \Go{en-F29-s3}{§ 3}). If in this way the \(n\) functions \(\varphi_\mu(u_\lambda)\) \((\mu = 1, \ldots n)\) give rise to the \(n\) functions \(\psi_\mu(u_{\varrho+\lambda})\), the latter are independent of one another, and every other function \(\psi\) like-changing with them is a linear combination of them.

Now let \(\Phi(u_\lambda, u_{\varrho+\lambda})\) be any function satisfying equations \Go{en-q-F30-4-4}{(4.)} and \Go{en-q-F30-4-5}{(5.)} \Go{en-F30-s4}{§ 4}. If we treat the quantities \(u_{\varrho+\lambda}\) as constants, this function is like-changing with \(\varphi(u_\lambda)\) and can therefore be put in the form \(\Phi(u_\lambda, u_{\varrho+\lambda}) = \sum L_\mu \varphi_\mu(u_\lambda)\), where the coefficients \(L_\mu\) are independent of the variables \(u_\lambda\). From this equation, by assigning \(n\) \emph{arbitrary} systems of values to the variables \(u_\lambda\), we get \(n\) equations in the unknowns \(L_\mu\), whose determinant does not vanish because the functions \(\varphi_\mu(u_\lambda)\) are linearly independent. Solving these equations shows that the quantities \(L_\mu\) are \emph{Jacobi}an functions of the variables \(u_{\varrho+\lambda}\) like-changing with \(\psi\). Thus each of these coefficients can be put in the form
\[L_\mu = \sum\limits_\nu L_{\mu\nu} \psi_\nu(u_{\varrho+\lambda}),\]
and consequently
\[\Phi(u_\lambda, u_{\varrho+\lambda}) = \sum\limits_{\mu,\nu} L_{\mu\nu} \varphi_\mu(u_\lambda) \psi_\nu(u_{\varrho+\lambda}).\]
The number of linearly independent functions like-changing with the product \(\varphi \ldotp \psi\) is therefore \(n^2\). But as shown above, this number is \(l^2\), so \(n = l\). This gives another proof of the theorem in \emph{J. F.} \Go{en-F29-s8}{§ 8}.

\Head{\SecMark{F30-s8}{§ 8. Even and Odd Functions}§ 8. Even and Odd Functions.}
For the \emph{Jacobi}an function \(\varphi(u_\lambda)\) to be even or odd, the \(2\varrho\) quantities\FA{q-F30-8-1}
\[2c_\alpha = h_\alpha\tag{1.}\]
must be integers. If this condition is satisfied, and if \(g\) is the number of linearly independent even functions like-changing with \(\varphi\) and \(h\) the number \NFolio{F30}{208}of linearly independent odd ones, then\FA{q-F30-8-2}
\[g + h = l. \tag{2.}\]
If \(\varphi_\mu(u_\lambda)\) \((\mu = 1, \ldots l)\) are any \(l\) independent functions like-changing with \(\varphi\), then exactly \(g\) of the functions \(\varphi_\mu(u_\lambda) + \varphi_\mu(-u_\lambda)\) and exactly \(h\) of the functions \(\varphi_\mu(u_\lambda) - \varphi_\mu(-u_\lambda)\) are independent (\emph{J. F.} \Go{en-F29-s10}{§ 10}). Multiplying each of these functions by \(l\) independent functions \(\psi_\nu(u_{\varrho+\lambda})\) satisfying conditions \Go{en-q-F30-4-2}{(2.)} \Go{en-F30-s4}{§ 4}, we see that exactly \(gl\) of the \(l^2\) functions \(\Psi[R](u_\lambda,\penalty300  u_{\varrho+\lambda}) + \Psi[R](-u_\lambda,\penalty300  u_{\varrho+\lambda})\) and exactly \(hl\) of the \(l^2\) functions \(\Psi[R](u_\lambda,\penalty300  u_{\varrho+\lambda}) - \Psi[R](-u_\lambda,\penalty300  u_{\varrho+\lambda})\) are linearly independent.

Under conditions \Go{en-q-F30-8-1}{(1.)}, the function \(\Psi(-u_\lambda, u_{\varrho+\lambda})\) is like-changing with \(\Psi(u_\lambda, u_{\varrho+\lambda})\), so the coefficients \(m_R\) can be chosen so that\FA{q-F30-8-3}
\[l\Psi(-u_\lambda, u_{\varrho+\lambda}) = \sum\limits_R m_R \Psi[R](u_\lambda, u_{\varrho+\lambda}),\tag{3.}\]
where \(R\) runs through the \(l^2\) elements of the group \(\mathfrak{R}\). To define \(m_R\) for all characteristics, I stipulate that the product \(m_R \Psi[R](u_\lambda, u_{\varrho+\lambda})\) is to be left unchanged if \(R\) is replaced by a congruent characteristic mod. \(\mathfrak{O}\). Thus, since \([-N] = [N]\), I put\FA{q-F30-8-4}
\[m_{R+N} = [R, N][N] m_R. \tag{4.}\]
If \(S\) is then a fixed characteristic, \(R-S\) runs through the group \(\mathfrak{R}\) along with \(R\), and hence we also have
\[l\Psi(-u_\lambda, u_{\varrho+\lambda}) = \sum\limits_R m_{R-S} \Psi[R-S](u_\lambda, u_{\varrho+\lambda}).\]
Decreasing \(u_{\varrho+\lambda}\) by \(A'_{\varrho+\lambda}\), we get by equation \Go{en-q-F30-6-3}{(3.)} \Go{en-F30-s6}{§ 6},\FA{q-F30-8-5}
\[l\Psi[S](-u_\lambda, u_{\varrho+\lambda}) = \sum\limits_R m_{R-S} [S, R] \Psi[R](u_\lambda, u_{\varrho+\lambda}). \tag{5.}\]
In this sum too, each term is left unchanged if \(R\) is replaced by a congruent characteristic. Let \(e_{RS} = 0\) if \(R\) and \(S\) are distinct (mod. \(\mathfrak{O}\)), but put
\[e_{R,R+N} = [R, N][N], \tag{6.}\]
so in particular \(e_{RR} = 1\). Then
\[l(\Psi[S](u_\lambda, u_{\varrho+\lambda}) + \Psi[S](-u_\lambda, u_{\varrho+\lambda})) = \sum\limits_R (m_{R-S} [S, R] + le_{RS}) \Psi[R](u_\lambda, u_{\varrho+\lambda}).\]
As \(S\) runs through the group \(\mathfrak{R}\), exactly \(lg\) of these \(l^2\) functions are linearly independent, as shown above. Consequently the rank (cf. this Journal vol. 86, p. 148) of the system
\[m_{R-S} [S, R] + le_{RS},\]
\NFolio{F30}{209}where both \(R\) and \(S\) run through the group \(\mathfrak{R}\), is \(lg\). Thus the determinant \(|m_{R-S}[S, R] + xe_{RS}|\) vanishes at \(x = l\) to order at least \(l^2 - lg = lh\). In the same way, however, we see that it vanishes at \(x = -l\) to order at least \(lg\). Since it cannot vanish for more than \(l^2 = lg + lh\) values, we therefore have
\[|m_{R-S}[S, R] + xe_{RS}| = (x+l)^{lg} (x-l)^{lh}. \tag{7.}\]
Comparing the coefficients of \(x^{l^2-1}\) in this relation, we find, if we denote \(m_O\) briefly by \(m\), that \(l^2(g-h) = \sum m_{R-R} = l^2 m\), or\FA{q-F30-8-8}
\[m = g - h. \tag{8.}\]
By equation \Go{en-q-F30-6-8}{(8.)} \Go{en-F30-s6}{§ 6},\FA{q-F30-8-9}
\[\frac{m}{l} = \int_0^1 \ldots \int_0^1 \frac{\Psi(-u_\lambda, u_{\varrho+\lambda})}{F(u_\lambda, u_{\varrho+\lambda})} dx_1 \ldots dx_{2\varrho}, \tag{9.}\]
where
\[\Psi(-u_\lambda, u_{\varrho+\lambda}) = \sum [N] F[N](-u_\lambda, u_{\varrho+\lambda}).\]
But
\[\begin{gathered} F[N](-u_\lambda, u_{\varrho+\lambda}) : F(u_\lambda, u_{\varrho+\lambda}) \\ = E[-2\sum c_{\varkappa,\varrho+\lambda} u_\varkappa u_{\varrho+\lambda} + \sum c_{\varkappa,\varrho+\lambda} a_\varkappa u_{\varrho+\lambda} + \sum c_{\varkappa\lambda} (-u_\varkappa + \tfrac{1}{2} a_\varkappa) a_\lambda - \sum b_\varkappa (-u_\varkappa + \tfrac{1}{2} a_\varkappa)],\end{gathered}\]
so by equation \Go{en-q-F30-2-12}{(12.)} \Go{en-F30-s2}{§ 2},
\[\frac{\Psi(-u_\lambda, u_{\varrho+\lambda})}{F(u_\lambda, u_{\varrho+\lambda})} = \sum\limits_N [N] E[-2\sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} (u_\varkappa - \tfrac{1}{2} a_\varkappa)(u_{\varrho+\lambda} - \tfrac{1}{2} a_{\varrho+\lambda})].\]
If the quadratic form \(2i\sum c_{\varkappa,\varrho+\lambda} u_\varkappa u_{\varrho+\lambda}\) is transformed by substitution \Go{en-q-F30-4-7}{(7.)} \Go{en-F30-s4}{§ 4} into \(f(x_1, \ldots x_{2\varrho}) = f(x_\alpha)\), then
\[2i\sum c_{\varkappa,\varrho+\lambda} (u_\varkappa - \tfrac{1}{2} a_\varkappa)(u_{\varrho+\lambda} - \tfrac{1}{2} a_{\varrho+\lambda}) = f(x_\alpha - \tfrac{1}{2} n_\alpha),\]
and hence (if we replace \(N\) by \(N'\))
\[\frac{\Psi(-u_\lambda, u_{\varrho+\lambda})}{F(u_\lambda, u_{\varrho+\lambda})} = \sum\limits_{N'} [N'] e^{-\pi 2f(x_\alpha - \frac{1}{2} n'_\alpha)}.\]
In this sum I put \(n'_\alpha = n_\alpha + 2m_\alpha\), where each of the numbers \(n_\alpha\) runs through a complete residue system (mod. 2) and each of the numbers \(m_\alpha\) ranges from \(-\infty\) to \(+\infty\). This gives
\[\frac{\Psi(-u_\lambda, u_{\varrho+\lambda})}{F(u_\lambda, u_{\varrho+\lambda})} = \sum\limits_N [N] (\sum\limits_M e^{-2\pi f(x_\alpha - \frac{1}{2} n_\alpha - m_\alpha)}).\]
But now (\emph{Hermite}, \emph{Liouv.} Journ. 1858, p. 34; \emph{Weber}, this Journal vol. 74, \NFolio{F30}{210}p. 67)
\[\begin{aligned} & \int_0^1 \ldots \int_0^1 \sum\limits_M e^{-\pi 2f(x_\alpha - \frac{1}{2} n_\alpha - m_\alpha)} dx_1 \ldots dx_{2\varrho} \\ &= \int_{-\infty}^{+\infty} \ldots \int_{-\infty}^{+\infty} e^{-\pi 2f(x_\alpha - \frac{1}{2} n_\alpha)} dx_1 \ldots dx_{2\varrho} \\ &= \int_{-\infty}^{+\infty} \ldots \int_{-\infty}^{+\infty} e^{-\pi 2f(x_\alpha)} dx_1 \ldots dx_{2\varrho} = \frac{1}{\sqrt{D}}, \end{aligned}\]
where \(D\) is the determinant of the quadratic form \(2f(x_\alpha)\), whose real part is a positive form for real values of the variables. Since by formula \Go{en-q-F30-8-8}{(8.)} \(m\) is independent of the choice of periods \(a_{\varrho+\lambda,\alpha}\), we may make hypothesis \Go{en-q-F30-3-1}{(1.)} \Go{en-F30-s3}{§ 3} about them. But then in the form \(2i\sum c_{\varkappa,\varrho+\lambda} u_\varkappa u_{\varrho+\lambda}\) the coefficients \(ic_{\varkappa,\varrho+\lambda}\) and \(ic_{\lambda,\varrho+\varkappa}\) are complex conjugate quantities. Thus if we substitute the complex conjugate quantities \(\sum\limits_\alpha a_{\lambda\alpha} x_\alpha\) and \(\sum\limits_\alpha a_{\varrho+\lambda,\alpha} x_\alpha\) for the variables \(u_\lambda\) and \(u_{\varrho+\lambda}\), we get a real expression \(f(x_\alpha)\). Every element of the last integral is therefore positive, and consequently \(\sqrt{D}\) is a positive quantity. Now since it was shown in \Go{en-F30-s2}{§ 2} that \(D = 2^{2\varrho} l^2\), it follows that\FA{q-F30-8-10}
\[2^\varrho m = \sum [N] = \sum\limits_{n_1 \ldots n_{2\varrho}} (-1)^{\sum\limits_\alpha h_\alpha n_\alpha + \sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta} n_\alpha n_\beta}, \tag{10.}\]
where each of the numbers \(n_\alpha\) is to be given the values 0 and 1. The characteristics of \(\mathfrak{O}\), if we do not count those congruent mod. \(2\mathfrak{O}\) as distinct, form a group of \(2^{2\varrho}\) elements, which I will denote by \(\mathfrak{M}\). In the sum above, \(N\) runs through the characteristics of this group.

From equation \Go{en-q-F30-6-9}{(9.)} \Go{en-F30-s6}{§ 6} and from equations \Go{en-q-F30-8-2}{(2.)} and \Go{en-q-F30-8-9}{(9.)} we get the remarkable formulas
\[\left\{ \begin{aligned} \frac{2g}{l} &= \int_0^1 \ldots \int_0^1 \frac{\Psi(u_\lambda, u_{\varrho+\lambda}) + \Psi(-u_\lambda, u_{\varrho+\lambda})}{F(u_\lambda, u_{\varrho+\lambda})} dx_1 \ldots dx_{2\varrho}, \\ \frac{2h}{l} &= \int_0^1 \ldots \int_0^1 \frac{\Psi(u_\lambda, u_{\varrho+\lambda}) - \Psi(-u_\lambda, u_{\varrho+\lambda})}{F(u_\lambda, u_{\varrho+\lambda})} dx_1 \ldots dx_{2\varrho}. \end{aligned} \right. \tag{11.}\]

All the numbers \(m_R\) that enter formula \Go{en-q-F30-8-4}{(4.)} can be determined much as above. But their meaning is easier to see in the following way. Every function \(\varphi(u_\lambda)\) satisfying equations \Go{en-q-F30-4-1}{(1.)} \Go{en-F30-s4}{§ 4} can be represented (and for \(l > 1\) in several ways) in the form
\[\varphi(u_\lambda) = \sum\limits_S L_S \Psi[S](u_\lambda, u_{\varrho+\lambda}),\]
\NFolio{F30}{211}where \(S\) runs through the \(l^2\) characteristics distinct (mod. \(\mathfrak{O}\)) and \(L_S\) is independent of the variables \(u_\lambda\). If we now put
\[\varphi[R](u_\lambda) = \varphi(u_\lambda + A_\lambda) E[-\sum B_\lambda (u_\lambda + \tfrac{1}{2} A_\lambda)], \tag{12.}\]
then, just as equations \Go{en-q-F30-6-2}{(2.)} and \Go{en-q-F30-6-5}{(5.)} \Go{en-F30-s6}{§ 6} were derived from equations \Go{en-q-F30-6-1}{(1.)} \Go{en-F30-s6}{§ 6}, we get the relations
\[\varphi[R](u_\lambda + A'_\lambda) = [R, S] \varphi[R+S](u_\lambda) E[\sum B'_\lambda (u_\lambda + \tfrac{1}{2} A'_\lambda)], \tag{13.}\]
\[\FA{q-F30-8-14}\mathopen{}\varphi[R+N](u_\lambda) = [R, N][N] \varphi[R](u_\lambda). \tag{14.}\]
Thus if we increase \(u_\lambda\) by \(A_\lambda\) in the equation above, we get
\[\varphi[R](u_\lambda) = \sum\limits_S L_S [S, R] \Psi[R+S](u_\lambda, u_{\varrho+\lambda}).\]
Replacing \(R\) by \(R+S\) in the sum \Go{en-q-F30-8-5}{(5.)}, we find
\[l\Psi[S](-u_\lambda, u_{\varrho+\lambda}) = \sum\limits_R m_R [S, R] \Psi[R+S](u_\lambda, u_{\varrho+\lambda}).\]
Multiplying this equation by \(L_S\) and summing over \(S\) gives\FA{q-F30-8-15}
\[l\varphi(-u_\lambda) = \sum\limits_R m_R \varphi[R](u_\lambda). \tag{15.}\]
The numbers \(m_R\) can thus be defined by requiring relation \Go{en-q-F30-8-15}{(15.)} to hold for every function satisfying equations \Go{en-q-F30-4-1}{(1.)} \Go{en-F30-s4}{§ 4}. Now put
\[\varphi(u_\lambda + \tfrac{1}{2} A_\lambda) E[-\tfrac{1}{2} \sum B_\lambda u_\lambda] = \chi(u_\lambda).\]
Then
\[\chi(u_\lambda + a_\lambda) = [N, R] E[\sum b_\lambda (u_\lambda + \tfrac{1}{2} a_\lambda) + c] \chi(u_\lambda).\]
This relation differs from equation \Go{en-q-F30-4-4}{(4.)} \Go{en-F30-s4}{§ 4} only in that the parameters \(c_\alpha\) have been replaced by the quantities \(c_\alpha + \frac{1}{2} \sum\limits_\beta k_{\alpha\beta} r_\beta\), which are likewise halves of integers. Further,
\[\chi[S](u_\lambda) = [R, S] \varphi[S](u_\lambda + \tfrac{1}{2} A_\lambda) E[-\tfrac{1}{2} \sum B_\lambda u_\lambda].\]
Now if in the equation
\[l\varphi(-u_\lambda) = \sum\limits_S m_{R+S} \varphi[R+S](u_\lambda),\]
which follows from \Go{en-q-F30-8-3}{(3.)}, we decrease the variables \(u_\lambda\) by \(\frac{1}{2} A_\lambda\), we get
\[\begin{aligned} l\varphi(-u_\lambda + \tfrac{1}{2} A_\lambda) &= \sum\limits_S m_{R+S} \varphi[R+S](u_\lambda + \tfrac{1}{2} A_\lambda - A_\lambda) \\ &= E[-\sum B_\lambda u_\lambda] \sum\limits_S m_{R+S} [R, S]\varphi[S](u_\lambda + \tfrac{1}{2} A_\lambda),\end{aligned}\]
and hence
\[l\chi(-u_\lambda) = \sum\limits_S m_{R+S} \chi[S](u_\lambda). \tag{16.}\]

\NFolio{F30}{212}Thus \(m_R\) has the same meaning for the functions \(\chi(u_\lambda)\) as \(m\) for the functions \(\varphi(u_\lambda)\), and so\FA{q-F30-8-17}
\[2^\varrho m_R = \sum\limits_N [R, N][N] = \sum\limits_{n_1 \ldots n_{2\varrho}} (-1)^{\sum\limits_\alpha h_\alpha n_\alpha + \sum\limits_{\alpha,\beta} k_{\alpha\beta} r_\alpha n_\beta + \sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta} n_\alpha n_\beta}. \tag{17.}\]

Equations \Go{en-q-F30-8-15}{(15.)} and \Go{en-q-F30-8-17}{(17.)} give
\[2^\varrho l\varphi(-u_\lambda) = \sum\limits_{R,N} [R, N][N] \varphi[R](u_\lambda),\]
and by equation \Go{en-q-F30-8-14}{(14.)}, then,
\[2^\varrho l\varphi(-u_\lambda) = \sum\limits_{R,N} \varphi[R+N](u_\lambda).\]
This leads to the remarkable theorem\Fn{As is easy to show, the function \(\Phi(u_\lambda,\penalty300  u_{\varrho+\lambda}) = \sum\limits_P \Psi[P](-u_\lambda,\penalty300  u_{\varrho+\lambda})\) satisfies equations \Go{en-q-F30-4-4}{(4.)} and \Go{en-q-F30-4-5}{(5.)} \Go{en-F30-s4}{§ 4} and \Go{en-q-F30-6-4}{(4.)} \Go{en-F30-s6}{§ 6} (for \(R = O\)), so by \Go{en-F30-s6}{§ 6} it can differ from \(\Psi(u_\lambda, u_{\varrho+\lambda})\) only by a constant factor \(L\). If we increase \(u_\lambda\) by \(A_\lambda\) in the resulting equation, take for \(R\) all the characteristics distinct mod. \(2\mathfrak{O}\), and add the equations so obtained, we get \(L^2 = 2^{2\varrho} l^2\). In this way, then, the numbers \(m_R\) can be determined only up to a common sign.}:

II. \emph{If \(P\) runs through all systems of numbers \(p_\alpha\) distinct mod. 2 for which the \(2\varrho\) expressions \(\sum\limits_\alpha k_{\alpha\beta} p_\alpha\) are integers, then}
\[2^\varrho l\varphi(-u_\lambda) = \sum\limits_P \varphi[P](u_\lambda). \tag{18.}\]

\emph{Remark:} In deriving formula \Go{en-q-F30-8-10}{(10.)}, the main point is to determine the sign of \(\sqrt{D}\). I will therefore show how to do this directly, without making a special hypothesis about the quantities \(a_{\varrho+\lambda,\alpha}\). If \(f(x_1, \ldots x_\sigma)\) is a quadratic form with complex coefficients but real variables, whose real part is a positive form, then
\[\int_{-\infty}^{+\infty} \ldots \int_{-\infty}^{+\infty} e^{-\pi f(x_1, \ldots x_\sigma)} dx_1 \ldots dx_\sigma = \frac{1}{\sqrt{D}}, \tag{19.}\]
where \(D\) is the determinant of \(f\). Under the assumption made about \(f\), this function can be changed by a real substitution into a form containing only the squares of the variables (\emph{Weierstrass}, Berliner Monatsber. 1858). With the help of this transformation we can determine the sign of \(\sqrt{D}\) as follows (as Mr. \emph{Weierstrass} has shown in his lectures). If \(f_0\) is the complex conjugate of \(f\), the determinant of the pencil of forms \(f - sf_0\) vanishes only for \NFolio{F30}{213}values of \(s\) of absolute value 1, and not for \(s = -1\). If \(s\) runs through these \(\sigma\) values, and if we denote the \emph{phase} \(\varphi\) of a complex quantity \(s = \varrho e^{i\varphi}\) by \(Ph(s)\), then\FA{q-F30-8-20}
\[Ph(\sqrt{D}) = \tfrac{1}{4} \sum Ph(s), \tag{20.}\]
provided\FA{q-F30-8-21}
\[-\pi < Ph(s) < \pi.\tag{21.}\]

Now if \(y_\alpha\) are the linear functions of the independent variables \(x_\alpha\) determined by the \(2\varrho\) linear equations
\[\sum\limits_\alpha a_{\lambda\alpha} y_\alpha = -\sum\limits_\alpha a_{\lambda\alpha} x_\alpha, \quad \sum\limits_\alpha a_{\varrho+\lambda,\alpha} y_\alpha = \sum\limits_\alpha a_{\varrho+\lambda,\alpha} x_\alpha,\]
then by equation \Go{en-q-F30-2-10}{(10.)} \Go{en-F30-s2}{§ 2},
\[\begin{aligned} \sum\limits_\beta k_{\alpha\beta} x_\beta &= \sum\limits_{\varkappa,\lambda,\beta} c_{\varkappa,\varrho+\lambda} (a_{\varkappa\alpha} a_{\varrho+\lambda,\beta} - a_{\varkappa\beta} a_{\varrho+\lambda,\alpha}) x_\beta \\ &= \sum c_{\varkappa,\varrho+\lambda} (a_{\varkappa\alpha} a_{\varrho+\lambda,\beta} + a_{\varkappa\beta} a_{\varrho+\lambda,\alpha}) y_\beta, \end{aligned}\]
or, if we put, as in \Go{en-F30-s2}{§ 2},
\[-\tfrac{1}{2} \sum\limits_{\varkappa,\lambda} c_{\varkappa,\varrho+\lambda} (a_{\varkappa\alpha} a_{\varrho+\lambda,\beta} + a_{\varkappa\beta} a_{\varrho+\lambda,\alpha}) = t_{\alpha\beta} = t_{\beta\alpha},\tag{22.}\]
then
\[\sum\limits_\beta k_{\alpha\beta} x_\beta = -2\sum\limits_\gamma t_{\alpha\gamma} y_\gamma.\]
Similarly,
\[\sum\limits_\gamma k_{\gamma\delta} y_\gamma = 2\sum\limits_\beta t_{\beta\delta} x_\beta.\]
Eliminating the variables \(y_\gamma\) from these equations gives
\[l^2 \sum\limits_\beta k_{\alpha\beta} x_\beta = -4\sum\limits_{\beta,\gamma,\delta} l_{\gamma\delta} t_{\alpha\gamma} t_{\beta\delta} x_\beta,\]
and hence\Fn{This equation shows that the system of parameters \(t_{\alpha\beta}\) is a \emph{singular} one (cf. this Journal vol. 95, p. 272). Indeed, the transformation that takes \(\Phi(u_\lambda, u_{\varrho+\lambda})\) into \(\Phi(-u_\lambda, u_{\varrho+\lambda})\) is a \emph{principal} one.}
\[l^2 k_{\alpha\beta} = -4\sum\limits_{\gamma,\delta} l_{\gamma\delta} t_{\alpha\gamma} t_{\beta\delta}. \tag{23.}\]
It follows that
\[\sum\limits_{\gamma,\delta} l_{\gamma\delta} t_{\alpha\gamma} t_{\beta\delta} = \sum\limits_{\gamma,\delta} l_{\gamma\delta} t_{\alpha\gamma}^{(0)} t_{\beta\delta}^{(0)},\]
and hence
\[\sum\limits_{\gamma,\delta} l_{\gamma\delta} (t_{\alpha\gamma} + st_{\alpha\gamma}^{(0)}) t_{\beta\delta} = \sum\limits_{\gamma,\delta} l_{\gamma\delta} t_{\alpha\gamma}^{(0)} (t_{\beta\delta}^{(0)} + st_{\beta\delta}).\]
Thus
\[|t_{\alpha\beta}| \, |t_{\alpha\beta} + st_{\alpha\beta}^{(0)}| = |t_{\alpha\beta}^{(0)}| \, |t_{\alpha\beta}^{(0)} + st_{\alpha\beta}|\]
\NFolio{F30}{214}is a reciprocal function\Fn{If \(t_{\alpha\beta} = r_{\alpha\beta} + is_{\alpha\beta}\), then \(|r_{\alpha\beta} + ts_{\alpha\beta}|\) is an even function of \(t\).} of \(s\) (with real coefficients). If we now put \(f(x_1, \ldots x_{2\varrho}) = -2i\sum t_{\alpha\beta} x_\alpha x_\beta\), this function, which does not vanish for \(s = -1\), is equal, up to a constant factor, to the determinant of the pencil of forms \(f - sf_0\). The values other than 1 for which this determinant vanishes are therefore reciprocal in pairs. But under hypothesis \Go{en-q-F30-8-21}{(21.)}, \(Ph(s) + Ph\left(\frac{1}{s}\right) = 0\) and \(Ph(1) = 0\), so by equation \Go{en-q-F30-8-20}{(20.)} we also have \(Ph(\sqrt{D}) = 0\), and hence \(\sqrt{D}\) is positive.

\Head{\SecMark{F30-s9}{§ 9. On the Numbers mR}§ 9. On the Numbers \(m_R\).}
I want to complete the developments of the preceding section with a few arithmetical observations about the numbers \(m_R\). By equation \Go{en-q-F30-8-3}{(3.)} \Go{en-F30-s8}{§ 8},
\[l\Psi(-u_\lambda, u_{\varrho+\lambda}) = \sum\limits_R m_{R+S} \Psi[R+S](u_\lambda, u_{\varrho+\lambda}).\]
Decreasing \(u_\lambda\) by \(A'_\lambda\), we get\FA{q-F30-9-1}
\[l\Psi[S](-u_\lambda, u_{\varrho+\lambda}) = \sum\limits_R m_{R+S} [S, R] \Psi[R](u_\lambda, u_{\varrho+\lambda}),\tag{1.}\]
and by comparison with formula \Go{en-q-F30-8-5}{(5.)} \Go{en-F30-s8}{§ 8}, \(m_{R+S} = m_{R-S}\), or\FA{q-F30-9-1s}
\[m_{R+2U} = m_R, \tag{1*.}\]
as can also be seen directly from expression \Go{en-q-F30-8-17}{(17.)} \Go{en-F30-s8}{§ 8}. With equation \Go{en-q-F30-8-4}{(4.)} \Go{en-F30-s8}{§ 8} we get more generally\FA{q-F30-9-2}
\[m_{R+2U+N} = [R, N][N] m_R. \tag{2.}\]
In formula \Go{en-q-F30-9-1s}{(1*.)} I choose for \(U\) a characteristic for which \(2U = M\) belongs to \(\mathfrak{O}\). By equation \Go{en-q-F30-4-10}{(10.)} \Go{en-F30-s4}{§ 4} we then have\FA{q-F30-9-3}
\[[M, N] = 1 \quad \text{\emph{for every} } N \text{ \emph{in} } \mathfrak{O}, \tag{3.}\]
that is, the numbers \(m_\alpha\) satisfy the \(2\varrho\) congruences
\[\sum\limits_\alpha k_{\alpha\beta} m_\alpha \equiv 0 \pmod{2}. \tag{4.}\]
Then by formula \Go{en-q-F30-9-1s}{(1*.)}, \(m_{R+M} = m_R\), and by formula \Go{en-q-F30-8-4}{(4.)} \Go{en-F30-s8}{§ 8},
\[m_{R+M} = [R, M][M] m_R.\]
Thus unless\FA{q-F30-9-5}
\[[R, M] = [M] \quad \text{\emph{for every solution} } M \text{ \emph{of equations} (3.)} \tag{5.}\]
\NFolio{F30}{215}holds, \(m_R = 0\). By relation \Go{en-q-F30-8-3}{(3.)} \Go{en-F30-s8}{§ 8}, the numbers \(m_R\) cannot all be zero. If \(m_S\) is nonzero, then \(S\) satisfies equations \Go{en-q-F30-9-5}{(5.)}. If \(R\) is any characteristic satisfying them and we put \(R - S = T\), then\FA{q-F30-9-6}
\[[T, M] = 1 \quad \text{\emph{for every solution} } M \text{ \emph{of equations} (3.)}. \tag{6.}\]
For equation \Go{en-q-F30-9-3}{(3.)} to hold for every element \(N\) of the group \(\mathfrak{O}\), and equations \Go{en-q-F30-9-5}{(5.)} and \Go{en-q-F30-9-6}{(6.)} for every solution \(M\) of equations \Go{en-q-F30-9-3}{(3.)}, it is enough that these relations hold for all incongruent elements \(N\) or \(M\) mod. \(2\mathfrak{O}\), that is, for the characteristics of the group denoted by \(\mathfrak{M}\) in \Go{en-F30-s8}{§ 8}. Let \(t\) be the number of incongruent solutions \(M\) mod. \(2\mathfrak{O}\) of the congruences \Go{en-q-F30-9-3}{(3.)}. Since \(M = O\) satisfies them, \(t \geq 1\).

Now let \(T\) be a fixed characteristic satisfying the \(t\) equations \Go{en-q-F30-9-6}{(6.)}, for example \(T = O\). I then consider the sum
\[\sum\limits_{M,N} [T-N, M] = \sum\limits_M ([T, M] \sum\limits_N [N, M]),\]
where both \(M\) and \(N\) run through the \(2^{2\varrho}\) elements of the group \(\mathfrak{M}\). By the argument at the end of \Go{en-F30-s5}{§ 5}, \(\sum\limits_N [N, M] = 0\) if \(M\) does not satisfy equations \Go{en-q-F30-9-3}{(3.)}. But if \(M\) satisfies these conditions, then
\[\sum\limits_N [N, M] = 2^{2\varrho},\]
and at the same time \([T, M] = 1\) by hypothesis. Hence\FA{q-F30-9-7}
\[\sum\limits_{M,N} [T-N, M] = 2^{2\varrho} t. \tag{7.}\]
For a fixed \(N\), however, by \Go{en-F30-s5}{§ 5} we have \(\sum\limits_M [T-N, M] = 0\) unless \([T-N, M] = 1\) for every element \(M\) of the group \(\mathfrak{M}\). Since the sum \Go{en-q-F30-9-7}{(7.)} is nonzero, there are consequently characteristics \(N\) such that for every \(M\) in \(\mathfrak{M}\), and hence for every \(M\) in \(\mathfrak{O}\), we have \([T-N, M] = 1\) or \((\frac{1}{2}T - \frac{1}{2}N, M) = 1\). Thus \(\frac{1}{2}T - \frac{1}{2}N = U\) is an element of the group \(\mathfrak{R}\), or \(T = 2U + N\), so \(R = S + 2U + N\). By formula \Go{en-q-F30-9-2}{(2.)}, then, \(m_R\) is nonzero and differs from \(m_S\) only in sign. On the other hand,\FA{q-F30-9-8}
\[m_R = 0, \quad \text{\emph{unless} } R = S + 2U + N.\tag{8.}\]
This gives the theorem:

III. \emph{The number \(m\) is nonzero if and only if every solution of the \(2\varrho\) congruences}
\[\sum\limits_\beta k_{\alpha\beta} x_\beta \equiv 0 \pmod{2}\]
\NFolio{F30}{216}\emph{also satisfies}
\[\sum\limits_\alpha h_\alpha x_\alpha + \sideset{}{'}\sum\limits_{\alpha,\beta} k_{\alpha\beta} x_\alpha x_\beta \equiv 0.\]
\emph{If \(h_\alpha\) is a fixed system of numbers satisfying these conditions, the most general system satisfying them is}
\[h'_\alpha \equiv h_\alpha + \sum\limits_\beta k_{\alpha\beta} n_\beta \pmod{2},\]
\emph{where \(n_1, \ldots n_{2\varrho}\) are arbitrary integers, and the corresponding number is}
\[m' = m(-1)^{\sum h_\alpha n_\alpha + \sideset{}{'}\sum k_{\alpha\beta} n_\alpha n_\beta}.\]

We can also reach the same results as follows. If in the \(l^2\) equations \Go{en-q-F30-9-1}{(1.)} we replace \(u_\lambda\) by \(-u_\lambda\) and eliminate the functions \(\Psi[R](-u_\lambda, u_{\varrho+\lambda})\) from the new equations and the original ones, the independence of the functions \(\Psi[R](u_\lambda, u_{\varrho+\lambda})\) gives the relations
\[\sum\limits_R [R, S-T] m_{R+S} m_{R+T} = l^2 e_{ST}. \tag{9.}\]
Thus if \(T = O\) and \(S\) is replaced by \(2U-T\), then by equation \Go{en-q-F30-9-1}{(1.)},
\[\sum\limits_R (R, U)[T, R] m_R m_{R+T} = l^2 e_{O,2U-T}.\]
Multiplying by \((U, S)\) and summing over all elements \(U\) of the group \(\mathfrak{R}\), we find by formula \Go{en-q-F30-5-2}{(2.)} \Go{en-F30-s5}{§ 5},\FA{q-F30-9-10}
\[[T, S] m_S m_{S+T} = \sum\limits_U (U, S) e_{O,2U-T}. \tag{10.}\]
If there is no characteristic satisfying the condition \(2U \equiv T \pmod{\mathfrak{O}}\) or \(T = 2U + N\), then for every characteristic \(U\) we have \(e_{O,2U-T} = 0\), and hence \(m_S m_{S+T} = 0\). Thus if \(m_S\) is nonzero, formula \Go{en-q-F30-9-8}{(8.)} follows.

For \(T = O\) it follows from equation \Go{en-q-F30-9-10}{(10.)} that \(m_R^2 = \sum\limits_U (U,\penalty300  R) e_{O,2U}\). Now \(e_{O,2U} = [M]\) if \(2U = M\) belongs to the group \(\mathfrak{O}\), whereas \(e_{O,2U} = 0\) if it does not, and hence\FA{q-F30-9-11}
\[m_R^2 = \sum\limits_M [R, M][M], \tag{11.}\]
where \(M\) runs through the \(t\) distinct (mod. \(2\mathfrak{O}\)) solutions of equations \Go{en-q-F30-9-3}{(3.)}. If we put \([R, M][M] = \chi(M)\), then by equations \Go{en-q-F30-4-21}{(21.)} \Go{en-F30-s4}{§ 4} and \Go{en-q-F30-9-3}{(3.)}, \(\chi(M+M') = \chi(M)\chi(M')\). The sum \Go{en-q-F30-9-11}{(11.)} therefore vanishes if \(R\) does not satisfy equations \Go{en-q-F30-9-5}{(5.)}. If it does, \NFolio{F30}{217}however, then
\[m_R^2 = t, \tag{12.}\]
so it is nonzero. This proves Theorem III again\Fn{The number \(t\) is the number of incongruent solutions (mod. 2) of the \(2\varrho\) congruences \(\sum\limits_\beta k_{\alpha\beta} n_\beta \equiv 0 \pmod{2}\). If, then, \(\tau\) of these congruences are independent, or in the system \(k_{\alpha\beta}\) all the determinants of order \((\tau+1)\) are even but not all those of order \(\tau\), then \(t = 2^{2\varrho-\tau}\). Since \(t = m_R^2\) is a square, \(\tau\) is an even number \(2\sigma\), so \(m_R = \pm 2^{\varrho-\sigma}\).}.

Now I consider the sum \(\sum\limits_{M,N} [R,\penalty300  M][M][M,\penalty300  N]\), where both \(M\) and \(N\) run through the \(2^{2\varrho}\) elements of the group \(\mathfrak{M}\). Since \(\sum\limits_N [M, N]\) is nonzero, and equal to \(2^{2\varrho}\), only when \(M\) satisfies equations \Go{en-q-F30-9-3}{(3.)}, equation \Go{en-q-F30-9-11}{(11.)} gives
\[2^{2\varrho} m_R^2 = \sum\limits_{M,N} [R, M][M][M, N],\]
or, if we replace \(M\) by \(M+N\),
\[2^{2\varrho} m_R^2 = \sum\limits_{M,N} [R, M][M][R, N][N] = (\sum\limits_N [R, N][N])^2.\]
Formulas \Go{en-q-F30-9-8}{(8.)}, \Go{en-q-F30-9-2}{(2.)} and \Go{en-q-F30-9-11}{(11.)} determine the numbers \(m_R\) uniquely up to a common sign.

From equation \Go{en-q-F30-8-15}{(15.)} \Go{en-F30-s8}{§ 8} we get
\[l\varphi[S](-u_\lambda) = \sum\limits_R m_{R+S} [S, R] \varphi[R](u_\lambda).\]
Hence
\[l\varphi[2R+S](-u_\lambda) = \sum\limits_T m_{2R+S+T} [2R+S, T] \varphi[T](u_\lambda),\]
so by equation \Go{en-q-F30-9-1}{(1.)},
\[l\varphi[2R+S](u_\lambda) = \sum\limits_T m_{S+T} (R, T)[S, T] \varphi[T](-u_\lambda).\]
Summing over \(R\), we therefore get
\[lm_S \varphi(-u_\lambda) = \sum\limits_R \varphi[2R+S](u_\lambda). \tag{13.}\]

\Head{\SecMark{F30-s10}{§ 10. Adjoint Groups. Syzygetic Groups}§ 10. Adjoint Groups. Syzygetic Groups.}
In the investigation that follows, two characteristics are counted as distinct only if they are incongruent (mod. \(\mathfrak{O}\)). If \(\mathfrak{P}\) is a subgroup of \(\mathfrak{R}\), then the order \(p\) of \(\mathfrak{P}\) (the number of characteristics of \(\mathfrak{P}\)) is a divisor of the order of \(\mathfrak{R}\), \(l^2 = pq\). If \(P\) runs through the \(p\) characteristics of \(\mathfrak{P}\) and \(Q\) through a complete system of distinct characteristics of \(\mathfrak{R}\) (mod. \(\mathfrak{P}\)), \NFolio{F30}{218}of which there are \(q\), then \(P+Q\) runs through the characteristics of \(\mathfrak{R}\). Among the characteristics \(Q\), one and only one belongs to \(\mathfrak{P}\), or is \(\equiv O \pmod{\mathfrak{P}}\). All the characteristics \(P'\) that are syzygetic with every characteristic of \(\mathfrak{P}\), and thus satisfy the equations\FA{q-F30-10-1}
\[(P, P') = 1,\tag{1.}\]
form a group \(\mathfrak{P}'\), which I call \emph{adjoint} to the group \(\mathfrak{P}\). (Cf. this Journal vol. 96, p. 94.) Let \(p'\) be the order of \(\mathfrak{P}'\), let \(l^2 = p'q'\), and let \(Q'\) run through a complete system of \(q'\) distinct characteristics of \(\mathfrak{R}\) (mod. \(\mathfrak{P}'\)).

The argument developed at the end of \Go{en-F30-s5}{§ 5} gives\FA{q-F30-10-2}
\[\sum\limits_{P'} (P', Q) = 0, \quad \sum\limits_{P'} (P', O) = p', \tag{2.}\]
provided \(Q\) is not \(\equiv O \pmod{\mathfrak{P}}\). Also, since every characteristic can be put in the form \(R = P+Q\) in only one way, equation \Go{en-q-F30-5-2}{(2.)} \Go{en-F30-s5}{§ 5} gives \(\sum\limits_{P,Q} (P',\penalty300  P+Q) = 0\) if \(P'\) is distinct from \(O\). But this sum is equal to the product \((\sum\limits_P (P',\penalty300  P))(\sum\limits_Q (P',\penalty300  Q))\), and since by \Go{en-q-F30-10-1}{(1.)} the first factor is nonzero,
\[\sum\limits_Q (P', Q) = 0, \quad \sum\limits_Q (O, Q) = q. \tag{3.}\]
Thus if \(P'_0\) is one fixed characteristic \(P'\) and \(Q_0\) one fixed characteristic \(Q\), then
\[\begin{gathered} \sum\limits_{Q,P'} (P'_0, Q)(Q, P')(P', Q_0) = \sum\limits_Q ((P'_0, Q) \sum\limits_{P'} (P', Q_0 - Q)) \\ = p'(P'_0, Q_0) = \sum\limits_{P'} ((P', Q_0) \sum\limits_Q (P'_0 - P', Q)) = q(P'_0, Q_0), \end{gathered}\]
so \(p' = q\) and hence, since \(l^2 = pq = p'q'\),\FA{q-F30-10-4}
\[l^2 = pp'. \tag{4.}\]
This relation, together with the equation \((P', P) = 1\) that follows from \Go{en-q-F30-10-1}{(1.)}, shows that the adjoint group of \(\mathfrak{P}'\) contains all the characteristics of \(\mathfrak{P}\) and no others. Each of the two groups \(\mathfrak{P}\) and \(\mathfrak{P}'\) is thus the adjoint of the other.

A group \(\mathfrak{P}\) that is self-adjoint is called a \emph{syzygetic} group. The order of such a group is \(l\) by \Go{en-q-F30-10-4}{(4.)}. Any two of the characteristics \(P_1, \ldots P_l\) of the group \(\mathfrak{P}\) are syzygetic,
\[(P_\alpha, P_\beta) = 1, \quad [P_\alpha, P_\beta] = [P_\beta, P_\alpha], \tag{5.}\]
and every characteristic syzygetic with all the characteristics of \(\mathfrak{P}\) \NFolio{F30}{219}belongs to \(\mathfrak{P}\). To construct such a group, take an \emph{arbitrary} characteristic \(P_1\), then find a characteristic \(P_2\) distinct from \(P_1\) that satisfies the equation \((P_1, P_2) = 1\), then a characteristic \(P_3\) distinct from \(P_1\) and \(P_2\) that satisfies the two equations \((P_1, P_3) = 1\) and \((P_2, P_3) = 1\), and so on. By equation \Go{en-q-F30-10-4}{(4.)} it must always be possible to meet these requirements until \(l\) characteristics have been found. If \(Q\) runs through a complete system of distinct characteristics (mod. \(\mathfrak{P}\)), then
\[\left\{ \begin{aligned} \sum\limits_Q (P, Q) &= 0, & \sum\limits_Q (O, Q) &= l, \\ \sum\limits_P (P, Q) &= 0, & \sum\limits_P (P, O) &= l. \end{aligned} \right. \tag{6.}\]

Let the elements \(P_1, \ldots P_\nu\) form a basis of the group \(\mathfrak{P}\) and be independent of one another (this Journal vol. 86, p. 220). Thus every characteristic of \(\mathfrak{P}\) can be put in the form
\[P = m_1 P_1 + \cdots + m_\nu P_\nu,\]
where \(m_\lambda\) ranges from 0 to \(n_\lambda - 1\) if \(n_\lambda\) is the index to which \(P_\lambda\) belongs, and the expression \(P\) belongs to \(\mathfrak{O}\) only if \(m_\lambda\) is divisible by \(n_\lambda\) for \(\lambda = 1, \ldots \nu\). Since \(n_\lambda P_\lambda\) is a characteristic of \(\mathfrak{O}\), the symbol \([n_\lambda P_\lambda]\) is defined by equation \Go{en-q-F30-4-14}{(14.)} \Go{en-F30-s4}{§ 4}. By the symbol \([P_\lambda]\) I mean any root of the equation\FA{q-F30-10-7}
\[[P_\lambda]^{n_\lambda} = [n_\lambda P_\lambda] \qquad (\lambda = 1, \ldots \nu). \tag{7.}\]
Next let \(P_\alpha + P_\beta + P_\gamma + \cdots\) be any element of \(\mathfrak{P}\), where \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots\) are indices from 1 to \(\nu\), which may be equal or distinct, and \(P_\lambda\) occurs no more than \((n_\lambda - 1)\) times. Then I put\FA{q-F30-10-8}
\[[P_\alpha + P_\beta + P_\gamma + \cdots] = [P_\alpha][P_\beta][P_\gamma] \ldots [P_\alpha, P_\beta][P_\alpha, P_\gamma][P_\beta, P_\gamma] \ldots. \tag{8.}\]
Finally, if \(P+N\) is a characteristic that is \(\equiv P \pmod{\mathfrak{O}}\), let\FA{q-F30-10-9}
\[[P+N] = [P][N][P, N]. \tag{9.}\]
From relations \Go{en-q-F30-10-7}{(7.)}, \Go{en-q-F30-10-8}{(8.)} and \Go{en-q-F30-10-9}{(9.)} it follows that formula \Go{en-q-F30-10-8}{(8.)} remains valid even if the characteristic \(P_\lambda\) occurs more than \(n_\lambda\) times in the sum \(P_\alpha + P_\beta + P_\gamma + \cdots\). So if \(P = P_\alpha + P_\beta + \cdots\) and \(P' = P_\varkappa + P_\lambda + \cdots\) are any two characteristics of \(\mathfrak{P}\), then
\[\begin{gathered} [P+P'] \\ = [P_\alpha][P_\beta] \ldots [P_\alpha, P_\beta] \ldots [P_\varkappa][P_\lambda] \ldots [P_\varkappa, P_\lambda] \ldots [P_\alpha, P_\varkappa][P_\alpha, P_\lambda] \ldots [P_\beta, P_\varkappa][P_\beta, P_\lambda] \ldots \\ = [P][P'][P, P'], \end{gathered}\]
\NFolio{F30}{220}and by \Go{en-q-F30-4-21}{(21.)} \Go{en-F30-s4}{§ 4} and \Go{en-q-F30-10-9}{(9.)} this formula remains valid even when \(P\) and \(P'\) are replaced by congruent characteristics (mod. \(\mathfrak{O}\)). Thus quite generally (cf. this Journal vol. 89, p. 198),\FA{q-F30-10-10}
\[[P+P'] = [P][P'][P, P'], \tag{10.}\]
and consequently the definition of the symbol \([P]\) is independent of the choice of basis of the group \(\mathfrak{P}\).

If \(Q\) is a fixed characteristic, formulas \Go{en-q-F30-4-14}{(14.)} \Go{en-F30-s4}{§ 4} and \Go{en-q-F30-10-10}{(10.)} still hold if \([P]\) is replaced by \((P, Q)[P]\). Letting \(Q\) run through a complete system of distinct elements of \(\mathfrak{R}\) (mod. \(\mathfrak{P}\)) gives each of the \(l\) systems of expressions \([P]\) that satisfy the conditions laid down above.

Finally, note that by formula \Go{en-q-F30-8-14}{(14.)} \Go{en-F30-s8}{§ 8} and formula \Go{en-q-F30-10-9}{(9.)} the product \([-P] \varphi[P](u_\lambda)\) is left unchanged if \(P\) is replaced by a congruent characteristic (mod. \(\mathfrak{O}\)).

\Head{\SecMark{F30-s11}{§ 11. Relations Between the Functions [R](u, v)}§ 11. Relations Between the Functions \(\Psi[R](u, v)\).}
I will now denote the variables I have so far called \(u_{\varrho+\lambda}\) by \(v_\lambda\). If \(u\) is the system of \(\varrho\) variables \(u_\lambda\) and \(v\) that of the \(\varrho\) variables \(v_\lambda\), I abbreviate \(\Psi[R](u_\lambda, v_\lambda)\) to \(\Psi[R](u, v)\). Also, if \(S\) is the period \Go{en-q-F30-2-20}{(20.)} \Go{en-F30-s2}{§ 2}, I put
\[\Psi[R](u+S, v) = \Psi[R](u_\lambda + A'_\lambda, v_\lambda)\]
and
\[\Psi[R](u, v+S) = \Psi[R](u_\lambda, v_\lambda + A'_{\varrho+\lambda}).\]
Let \(u'\) and \(v'\) be the systems of variables \(u'_\lambda\) and \(v'_\lambda\). If \(P\) runs through the \(l\) characteristics of a syzygetic group \(\mathfrak{P}\), and we regard \(v\) and \(v'\) as constants, then \(\Psi(u, v')\) and the \(l\) functions \(\Psi[P](u, v)\) together make \(l+1\) functions of \(u\) satisfying equations \Go{en-q-F30-4-1}{(1.)} \Go{en-F30-s4}{§ 4}. Hence there is a linear relation among them:
\[L\Psi(u, v') = \sum\limits_P L_P \Psi[P](u, v).\]
If we increase \(u\) by \(P'\), formula \Go{en-q-F30-6-2}{(2.)} \Go{en-F30-s6}{§ 6} gives
\[L\Psi[P'](u, v') = \sum\limits_P L_P [P, P'] \Psi[P+P'](u, v),\]
or by equation \Go{en-q-F30-10-10}{(10.)} \Go{en-F30-s10}{§ 10},
\[L[-P'] \Psi[P'](u, v') = \sum\limits_P [P] L_P [-P-P'] \Psi[P+P'](u, v),\]
\NFolio{F30}{221}and hence
\[L\sum\limits_{P'} [-P'] \Psi[P'](u, v') = \sum\limits_{P,P'} [P] L_P [-P-P'] \Psi[P+P'](u, v).\]
The product \([-P] \Psi[P](u, v)\) does not change when \(P\) is replaced by a congruent characteristic (mod. \(\mathfrak{O}\)), and the characteristics \(P\) form a group, so the last sum is left unchanged if we replace \(P'\) by \(P'-P\). This gives
\[L\sum\limits_P [-P] \Psi[P](u, v') = (\sum\limits_P [P] L_P)(\sum\limits_P [-P] \Psi[P](u, v)).\]
Since there is no linear relation among the \(l^2\) functions \(\Psi[R](u, v)\) with coefficients independent of \(u\) and \(v\), the sum \(\sum [-P] \Psi[P](u, v)\) is not zero for indeterminate values of \(u\) and \(v\). Now if \(L = 0\), we would also have \(\sum [P] L_P = 0\). But in the calculation above we can replace \([P]\) throughout by \([P](P, Q)\). If we then multiply by \((Q, P')\), where \(P'\) is a characteristic of \(\mathfrak{P}\), we would therefore have
\[\sum\limits_P [P](P-P', Q) L_P = 0.\]
Taking for \(Q\) all the distinct characteristics (mod. \(\mathfrak{P}\)) and adding the \(l\) equations so obtained, we get by equation \Go{en-q-F30-5-2}{(2.)} \Go{en-F30-s5}{§ 5}, \(L_{P'} = 0\). But the \(l+1\) constants \(L\) and \(L_P\) cannot all vanish. It follows from the formula we derived that the quotient
\[\sum [-P] \Psi[P](u, v') : \sum [-P] \Psi[P](u, v)\]
is independent of \(u\). (Cf. this Journal vol. 89, p. 200.) Hence\Fn{By \Go{en-q-F30-4-17}{(17.)} \Go{en-F30-s4}{§ 4} and \Go{en-q-F30-10-9}{(9.)} \Go{en-F30-s10}{§ 10}, \(\sum\limits_P [-P] \Psi[P](u,\penalty300  v) = \sum\limits_{P,N} [-P-N] F[P+N](u,\penalty300  v)\).}
\[\left\{ \begin{aligned} & (\sum [-P] \Psi[P](u, v))(\sum [-P] \Psi[P](u', v')) \\ &= (\sum [-P] \Psi[P](u, v'))(\sum [-P] \Psi[P](u', v)). \end{aligned} \right. \tag{1.}\]
If we replace \([P]\) by \([P](P, Q)\) and carry out the multiplication, we get
\[\begin{aligned} & \sum\limits_{P,P'} (Q, P+P')[-P][-P'] \Psi[P](u, v) \Psi[P'](u', v') \\ &= \sum\limits_{P,P'} (Q, P+P')[-P][-P'] \Psi[P](u, v') \Psi[P'](u', v). \end{aligned}\]
Summing over \(Q\) leaves only the terms in which \(P' = -P\), and consequently gives\FA{q-F30-11-2}
\[\sum \Psi[P](u, v) \Psi[-P](u', v') = \sum \Psi[P](u, v') \Psi[-P](u', v). \tag{2.}\]
Increasing \(u\) and \(v'\) by \(Q\), we \NFolio{F30}{222}get
\[\sum\limits_P \Psi[P+Q](u, v) \Psi[-P-Q](u', v') = \sum\limits_P (P, Q) \Psi[P](u, v') \Psi[-P](u', v).\]
Multiplying by \((Q, P')\) and summing over \(Q\), we find
\[\sum\limits_{P,Q} (P+Q, P') \Psi[P+Q](u, v) \Psi[-P-Q](u', v') = l\Psi[P'](u, v') \Psi[-P'](u', v).\]
Here \(P+Q\) runs through all the elements \(R\) of the group \(\mathfrak{R}\), and \(P'\) is any characteristic, which I will denote by \(S\). Thus\FA{q-F30-11-3}
\[l\Psi[S](u, v') \Psi[-S](u', v) = \sum\limits_R (R, S) \Psi[R](u, v) \Psi[-R](u', v'). \tag{3.}\]
This relation generalizes the formula Mr. \emph{Prym} called \emph{Riemann}'s \emph{theta formula}\Fn{Mr. \emph{Prym} generalized this formula in another direction in his paper \emph{Ableitung einer allgemeinen Thetaformel} \textup{[Derivation of a General Theta Formula]}, \emph{Acta Math.} 3.}. We can also reach it directly, since \(\Psi[S](u,\penalty300  v') \Psi[-S](u',\penalty300  v)\), when \(u'\) and \(v'\) are treated as constants, is a \emph{Jacobi}an function like-changing with \(\varphi(u)\psi(v)\) and so can be expressed linearly in terms of the \(l^2\) functions \(\Psi[R](u, v)\). If we replace \(R\) by \(R+S\) in the last sum and then increase \(u'\) by \(S+T\), we get\FA{q-F30-11-4}
\[l\Psi[S](u, v') \Psi[T](u', v) = \sum\limits_R [R, S-T] \Psi[R+S](u, v) \Psi[-R+T](u', v'). \tag{4.}\]
With this formula we can settle the following question. Every \emph{Jacobi}an function \(\Phi(u, v)\) like-changing with the product \(\varphi(u)\psi(v)\) can be represented in the form \Go{en-q-F30-4-18}{(18.)} \Go{en-F30-s4}{§ 4}. But if \(l > 1\), not every expression of this form is the product of a function of \(u\) and a function of \(v\). For this to be the case, it is clearly necessary and sufficient that
\[\Phi(u, v) \Phi(u', v') = \Phi(u, v') \Phi(u', v),\]
or
\[\sum\limits_{S,T} L_S L_T \Psi[S](u, v) \Psi[T](u', v') = \sum\limits_{S,T} L_S L_T \Psi[S](u, v') \Psi[T](u', v),\]
hold, and thus by formula \Go{en-q-F30-11-4}{(4.)} that
\[\begin{aligned} & l\sum\limits_{S,T} L_S L_T \Psi[S](u, v) \Psi[T](u', v') \\ &= \sum\limits_{R,S,T} L_S L_T [R, S-T] \Psi[R+S](u, v) \Psi[-R+T](u', v') \end{aligned}\]
hold. If we replace \(S\) by \(S-R\) and \(T\) by \(T+R\) in the last sum, we get, provided we make the assumption \Go{en-q-F30-4-15}{(15.)} \Go{en-F30-s4}{§ 4} or \Go{en-q-F30-6-6}{(6.)} \Go{en-F30-s6}{§ 6} about the quantities \(L_R\),
\[\sum\limits_{S,T} \Psi[S](u, v) \Psi[T](u', v')(\sum\limits_R [R, S-T] L_{S-R} L_{T+R}).\]
\NFolio{F30}{223}By the independence of the functions \(\Psi[R](u, v)\) this gives
\[lL_S L_T = \sum\limits_R [R, S-T] L_{S-R} L_{T+R}. \tag{5.}\]

Of the consequences that can be drawn from formula \Go{en-q-F30-11-3}{(3.)}, I will mention one more here.

Let \(\mathfrak{P}\) and \(\mathfrak{P}'\) be two adjoint groups of characteristics, and let \(p\) and \(p'\) be their orders, so that
\[\sqrt{p} \sqrt{p'} = l.\tag{6.}\]
Let \(P\) be an element of \(\mathfrak{P}\) and \(P'\) an element of \(\mathfrak{P}'\). If \(Q\) runs through a complete system of distinct characteristics (mod. \(\mathfrak{P}\)), then \(R = P+Q\) represents all the elements of \(\mathfrak{R}\), and hence by formula \Go{en-q-F30-11-3}{(3.)},
\[l\Psi[P'](u, v') \Psi[-P'](u', v) = \sum\limits_{P,Q} (Q, P') \Psi[P+Q](u, v) \Psi[-P-Q](u', v').\]
Summing over \(P'\) and using equation \Go{en-q-F30-10-2}{(2.)} \Go{en-F30-s10}{§ 10}, we get (cf. \emph{Prym}, Untersuchungen über die \emph{Riemann}sche Thetaformel \textup{[Investigations on Riemann's Theta Formula]}, Leipzig 1882)
\[\frac{1}{\sqrt{p}} \sum\limits_P \Psi[P](u, v) \Psi[-P](u', v') = \frac{1}{\sqrt{p'}} \sum\limits_{P'} \Psi[P'](u, v') \Psi[-P'](u', v), \tag{7.}\]
a generalization of formula \Go{en-q-F30-11-2}{(2.)}.

Zurich, February 1884.

\UnitStart{F31}{1}{1885. Constant Factors of Theta Series}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 98 (1885), pp.~244–263}
\NFolio{F31}{244}\ChapTitle{On the Constant Factors of Theta Series}
\Center{(By Mr. \emph{G. Frobenius} in Zurich.)}
\ShortRule
In the \emph{Fundamenta nova}, \emph{Jacobi} defines the theta functions by infinite products, deduces their periodicity properties from this representation, and uses those properties to expand them in infinite series. In this way he gets the coefficients only up to a common factor. But finding this factor takes a special device. (Determinatio ipsius \(A\) artificia particularia poscit [the determination of \(A\) itself requires special devices]. § 63.) He forms an expression that does not change when \(q\) is replaced by \(q^2\), and concludes from this that it is independent of \(q\). \emph{Jacobi} encounters a similar difficulty in the lecture in which he derived the theory of elliptic functions from the theory of theta series (Ges. Werke, vol. I, p. 516), and gets around it there by forming an expression that remains unchanged in passing from \(q\) to \(q^4\). If we set\FA{q-F31-0-1}
\[\vartheta\begin{bmatrix} \nu \\ \mu \end{bmatrix}(v) = \sum\limits_n e^{2\pi i(v + \frac{1}{2}\mu)(n + \frac{1}{2}\nu) + i\pi\tau(n + \frac{1}{2}\nu)^2}\tag{1.}\]
and then, following the notation of Mr. \emph{Weierstrass}, which differs from \emph{Jacobi}'s,
\[\vartheta_0 = \vartheta\begin{bmatrix} 1 \\ -1 \end{bmatrix}, \quad \vartheta_1 = \vartheta\begin{bmatrix} 1 \\ 0 \end{bmatrix}, \quad \vartheta_2 = \vartheta\begin{bmatrix} 0 \\ 0 \end{bmatrix}, \quad \vartheta_3 = \vartheta\begin{bmatrix} 0 \\ 1 \end{bmatrix}, \tag{2.}\]
we can determine those constants from the formula\FA{q-F31-0-3}
\[\vartheta'_0 = \pi\vartheta_1 \vartheta_2 \vartheta_3, \tag{3.}\]
where for short we set \(\vartheta_1 = \vartheta_1(0)\). Thus this formula does not follow merely from the fact that the theta functions are holomorphic at every finite point and satisfy the equations\FA{q-F31-0-4}
\[\vartheta\begin{bmatrix} \nu \\ \mu \end{bmatrix}(v+1) = (-1)^\nu \vartheta\begin{bmatrix} \nu \\ \mu \end{bmatrix}(v), \quad \vartheta\begin{bmatrix} \nu \\ \mu \end{bmatrix}(v+\tau) = (-1)^\mu e^{-i\pi(2v+\tau)} \vartheta\begin{bmatrix} \nu \\ \mu \end{bmatrix}(v),\tag{4.}\]
\NFolio{F31}{245}but from the particular series form \Go{en-q-F31-0-1}{(1.)}, and it serves to determine the factor independent of \(v\) that the former definition leaves undetermined.

If, for any characteristic, we set
\[\frac{\partial^2 \vartheta(v)}{\partial v^2} - 4\pi i \frac{\partial \vartheta(v)}{\partial \tau} = \Theta(v),\]
equations \Go{en-q-F31-0-4}{(4.)} show that this function has the same properties as \(\vartheta(v)\). It can therefore differ from it only by a factor independent of \(v\), and so
\[\frac{\partial^2 \vartheta(v)}{\partial v^2} - 4\pi i \frac{\partial \vartheta(v)}{\partial \tau} = c\vartheta(v).\]
For the particular function defined by the series \Go{en-q-F31-0-1}{(1.)}, it is well known that \(c = 0\). Thus if we add to conditions \Go{en-q-F31-0-4}{(4.)} the partial differential equation\FA{q-F31-0-5}
\[\frac{\partial^2 \vartheta}{\partial v^2} - 4\pi i \frac{\partial \vartheta}{\partial \tau} = 0, \tag{5.}\]
the theta function is determined up to a numerical factor. (Cf. \emph{Clebsch} and \emph{Gordan}, \emph{Abel}sche Functionen \textup{[Abelian Functions]} § 90.) So instead of using the series \Go{en-q-F31-0-1}{(1.)} to prove equation \Go{en-q-F31-0-3}{(3.)}, as \emph{Jacobi} does, we can also use the partial differential equation \Go{en-q-F31-0-5}{(5.)}. This is the route that Mr. \emph{Weierstrass} first took in his lectures on elliptic functions, and that I will take here. After giving in \Go{en-F31-s1}{§ 1} two proofs of this formula that differ only slightly from Mr. \emph{Weierstrass}'s derivation, I use the same method in the following sections to prove the analogous formulas for theta functions of two and three variables and, more generally, for hyperelliptic theta functions. I use the notation I developed in my paper \emph{\Go{en-F21}{Ueber das Additionstheorem der Thetafunctionen mehrerer Variabeln}} (this Journal, vol. 89). I will cite it below as \emph{T.} If
\[A = \begin{pmatrix} \nu_1 \ldots \nu_\varrho \\ \mu_1 \ldots \mu_\varrho \end{pmatrix}, \quad B = \begin{pmatrix} \nu'_1 \ldots \nu'_\varrho \\ \mu'_1 \ldots \mu'_\varrho\end{pmatrix}\]
are two characteristics, then the function\FA{q-F31-0-6}
\[\vartheta[A](v) = \sum\limits_{n_1, \ldots n_\varrho} e^{2\pi i \sum\limits_\alpha (v^{(\alpha)} + \frac{1}{2}\mu_\alpha)(n_\alpha + \frac{1}{2}\nu_\alpha) + i\pi \sum\limits_{\alpha,\beta} \tau_{\alpha\beta} (n_\alpha + \frac{1}{2}\nu_\alpha)(n_\beta + \frac{1}{2}\nu_\beta)}\tag{6.}\]
is determined up to a factor independent of \(v\) by the requirements that it be holomorphic \NFolio{F31}{246}at every finite point and that, for every characteristic \(B\), it satisfy the equation\FA{q-F31-0-7}
\[\vartheta[A](v+2B) = (A, B) e^{-2\pi i \sum\limits_\alpha \nu'_\alpha v^{(\alpha)} - i\pi \sum\limits_{\alpha,\beta} \tau_{\alpha\beta} \nu'_\alpha \nu'_\beta} \vartheta[A](v).\tag{7.}\]
If we set
\[D_\alpha \vartheta(v) = \frac{\partial \vartheta(v)}{\partial v^{(\alpha)}},\]
the series \Go{en-q-F31-0-6}{(6.)} satisfies the partial differential equations
\[D_\alpha^2 \vartheta - 4\pi i \frac{\partial \vartheta}{\partial \tau_{\alpha\alpha}} = 0, \quad D_\alpha D_\beta \vartheta - 2\pi i \frac{\partial \vartheta}{\partial \tau_{\alpha\beta}} = 0, \tag{8.}\]
whereas from relations \Go{en-q-F31-0-7}{(7.)} all we can conclude is that the expressions on the left sides of these equations satisfy the same relations.

If \(\nu \equiv \varrho \pmod{4}\) and \(\nu \leq 2\varrho + 2\), there are fundamental systems of \(2\varrho + 2\) characteristics containing \(\nu\) odd and \(2\varrho + 2 - \nu\) even characteristics (\emph{T.} \Go{en-F21-s5}{§ 5}). In particular, there are therefore fundamental systems of \(\varrho\) odd and \(\varrho + 2\) even characteristics. If \(\varrho < 4\), the \(\varrho\) odd characteristics completely determine the corresponding \(\varrho + 2\) even ones, and the \(\varrho + 2\) even ones completely determine the corresponding \(\varrho\) odd ones, whereas this is no longer true for \(\varrho > 3\). For example, for \(\varrho = 4\) the six even characteristics do determine the four odd ones, but the four odd ones can be completed to a fundamental system by six even ones in two ways. Now if \(A_1, \ldots A_\varrho\) are the \(\varrho\) odd and \(B_1, \ldots B_{\varrho+2}\) the \(\varrho + 2\) even characteristics of a fundamental system, then for \(\varrho = 1,\penalty300  2,\penalty300  3\) we have the relation\FA{q-F31-0-9}
\[|D_\beta \vartheta[A_\alpha]| = \pm \pi^\varrho \prod\limits_\gamma \vartheta[B_\gamma] \qquad (\alpha, \beta = 1, \ldots \varrho; \gamma = 1, \ldots \varrho + 2). \tag{9.}\]
The same relation holds for any value of \(\varrho\), provided the fundamental system is a particular one and the parameters \(\tau_{\alpha\beta}\) satisfy the conditions specific to hyperelliptic functions.

For \(\varrho = 2\), Mr. \emph{Rosenhain} stated this relation without proof (Mém. Sav. Etrang. XI.), and his remarks suggest that he proved it by generalizing \emph{Jacobi}'s procedure mentioned above. (Cf. \emph{Weber}, this Journal, vol. 84, p. 338.) For \(\varrho = 3\), the formula Mr. \emph{Weber} found for the ratio of two determinants of the form \Go{en-q-F31-0-9}{(9.)} gave reason to expect a similar equation. \NFolio{F31}{247}(\emph{Theorie der Abelschen Functionen vom Geschlecht 3 \textup{[Theory of Abelian Functions of Genus 3]};} p. 42.) For hyperelliptic theta functions, Mr. \emph{Thomae} (this Journal, vol. 71, p. 218) derived the relation above from the theory of hyperelliptic integrals.

\Head{\SecMark{F31-s1}{§ 1. ρ= 1}§ 1. \(\varrho = 1\).}
For \(\varrho = 1\), it is well known that
\[\vartheta_1(v) \vartheta'_0(v) - \vartheta_0(v) \vartheta'_1(v) = c\vartheta_2(v) \vartheta_3(v), \tag{1.}\]
where \(c\) is a constant. If we expand both sides of this equation in powers of \(v\), comparing the leading terms gives
\[\vartheta_1 \vartheta'_0 = c\vartheta_2 \vartheta_3,\]
and comparing the second-order terms gives
\[\vartheta_1 \vartheta'''_0 + \vartheta''_1 \vartheta'_0 - 2\vartheta'_0 \vartheta''_1 = c(\vartheta_2 \vartheta''_3 + \vartheta''_2 \vartheta_3).\]
Eliminating \(c\) then gives\FA{q-F31-1-2}
\[\frac{\vartheta'''_0}{\vartheta'_0} = \sum\limits_\gamma \frac{\vartheta''_\gamma}{\vartheta_\gamma} \qquad (\gamma = 1, 2, 3). \tag{2.}\]
By the partial differential equation (5.) of the introduction, it follows that
\[\frac{d\log\vartheta'_0}{d\tau} = \sum\limits_\gamma \frac{d\log\vartheta_\gamma}{d\tau},\]
and hence
\[\vartheta'_0 = \varepsilon\pi \prod \vartheta_\gamma, \tag{3.}\]
where \(\varepsilon\) is a numerical constant. Expanding in powers of \(e^{i\pi\tau}\) and comparing the leading terms, we find \(\varepsilon = 1\). We can also reach equation \Go{en-q-F31-1-2}{(2.)} by starting from the formula
\[\vartheta_0(2v) = c\vartheta_0(v) \vartheta_1(v) \vartheta_2(v) \vartheta_3(v)\tag{4.}\]
and comparing the first- and third-order terms in the expansions of the two sides.

\Head{\SecMark{F31-s2}{§ 2. ρ= 2}§ 2. \(\varrho = 2\).}
Let \(A,\penalty300  A_1,\penalty300  \ldots A_{a-1}\) be a system of \(\alpha + 1\) essentially independent characteristics together with all their essential combinations, where \(a = 2^\alpha\). Then there is a second system of \(\beta + 1\) essentially \NFolio{F31}{248}independent characteristics together with all their essential combinations \(B,\penalty300  B_1,\penalty300  \ldots B_{b-1}\), where \(b = 2^\beta\) and \(\alpha + \beta = 2\varrho\), such that for any two characteristics of the first system and any two of the other we have the relation\FA{q-F31-2-1}
\[(A_\varkappa A_\lambda, B_\mu B_\nu) = +1.\tag{1.}\]
I have called two such complete systems \emph{adjoint} (this Journal, vol. 96, p. 94). A formula of Mr. \emph{Prym} (Untersuchungen über die \emph{Riemann}sche Thetaformel \textup{[Investigations on Riemann's Theta Formula]}, Leipzig 1882; p. 87) then gives\FA{q-F31-2-2}
\[\left\{ \begin{aligned} & 2^{\varrho-\alpha} \sum (BA_\lambda) \vartheta[A_\lambda](u+v)(u-v)(u'+v')(u'-v') \\ &= (AB) \sum (AB_\lambda) \vartheta[B_\lambda](u+v')(u-v')(u'+v)(u'-v). \end{aligned} \right. \tag{2.}\]
In particular, if \(\alpha = \beta = \varrho\), it follows that\FA{q-F31-2-3}
\[\left\{ \begin{aligned} & \sum (BA_\lambda) \vartheta[A_\lambda](u+v)(u-v)(u'+v')(u'-v') \\ &= (AB) \sum (AB_\lambda) \vartheta[B_\lambda](u+v')(u-v')(u'+v)(u'-v). \end{aligned} \right. \tag{3.}\]
Now let \(v_\alpha\) \((\alpha = 0,\penalty300  1,\penalty300  \ldots 2^\varrho - 1)\) be \(2^\varrho\) systems of variables. If we then set
\[u' = u, \quad v = v_\alpha, \quad v' = v_\beta\]
in that formula and use the abbreviation
\[\vartheta(u, v) = \vartheta(u+v) \vartheta(u-v),\]
we get
\[\sum\limits_\lambda (BA_\lambda) \vartheta[A_\lambda](u, v_\alpha) \vartheta[A_\lambda](u, v_\beta) = (AB) \sum\limits_\lambda (AB_\lambda) \vartheta[B_\lambda](u, v_\alpha) \vartheta[B_\lambda](u, v_\beta).\]
Now the determinant of order \(2^\varrho\)
\[|\sum\limits_\lambda (BA_\lambda) \vartheta[A_\lambda](u, v_\alpha) \vartheta[A_\lambda](u, v_\beta)| \qquad (\alpha, \beta = 0, 1, \ldots 2^\varrho - 1)\]
is the product of the two determinants
\[|\vartheta[A_\lambda](u, v_\alpha)| |(BA_\lambda) \vartheta[A_\lambda](u, v_\beta)|,\]
so
\[\prod (BA_\lambda) \ldotp |\vartheta[A_\alpha](u, v_\beta)|^2 = \prod (AB_\lambda) \ldotp |\vartheta[B_\alpha](u, v_\beta)|^2.\]
From the theorem I proved on the number of odd characteristics in a complete system (this Journal, vol. 96, p. 87, formula \Go{en-q-F31-2-2}{(2.)}), it is easy to see that in every case \(\prod (BA_\lambda) = \prod (AB_\lambda)\). (The same result follows from the last formula itself if we take the parameters \(\tau_{\alpha\beta}\) to be purely imaginary and all the variables to be real, since the values of the theta functions are then all real.) Hence\FA{q-F31-2-4}
\[|\vartheta[A_\alpha](u, v_\beta)| = \pm |\vartheta[B_\alpha](u, v_\beta)| \qquad (\alpha, \beta = 0, 1, \ldots 2^\varrho - 1). \tag{4.}\]
\NFolio{F31}{249}For \(\varrho = 2\), let \(A_1,\penalty300  A_2,\penalty300  A_3,\penalty300  B_1,\penalty300  B_2,\penalty300  B_3\) be the six odd characteristics, and let \(A = A_1 A_2 A_3 \equiv B_1 B_2 B_3 = B\). Then conditions \Go{en-q-F31-2-1}{(1.)} are satisfied, and so formula \Go{en-q-F31-2-4}{(4.)} holds. If we set \(v_4 = u\) in it, the elements of the last column in both determinants vanish except for one, which becomes \(\vartheta[A](0)(2u) = \vartheta[B](0)(2u)\), and so
\[|\vartheta[A_\alpha](u, v_\beta)| = \pm |\vartheta[B_\alpha](u, v_\beta)| \qquad (\alpha, \beta = 1, 2, 3).\]
Increasing \(u\) by an arbitrary half-period thus gives the theorem:

\emph{If the six characteristics \(A,\penalty300  A_1,\penalty300  A_2,\penalty300  B,\penalty300  B_1,\penalty300  B_2\) form a fundamental system, then}\FA{q-F31-2-5}
\[|\vartheta[A_\alpha](u, v_\beta)| = \pm |\vartheta[B_\alpha](u, v_\beta)| \qquad (\alpha, \beta = 0, 1, 2). \tag{5.}\]

If the six characteristics of a fundamental system are not all odd, four of them are even and two odd. Let \(B_1, B_2\) be odd and \(B,\penalty300  A,\penalty300  A_1,\penalty300  A_2\) even. If we then expand both sides of equation \Go{en-q-F31-2-5}{(5.)} in powers of \(v-u,\penalty300  v_1-u,\penalty300  v_2-u\) and compare the coefficients \Fn{The letter \(u\) denotes the system of the two variables \(u', u''\).} of \((v'_1 - u')(v''_2 - u'')\), we get
\[\prod \vartheta[A_\alpha] \ldotp |D_\beta \vartheta[A_\alpha](u)| = \pm \vartheta[B] \ldotp [B_1, B_2] \ldotp \prod \vartheta[B_\alpha](u) \qquad (\alpha, \beta = 0, 1, 2),\]
where we have set \(D_0 \vartheta(u) = \vartheta(u)\) and
\[[B_1, B_2] = |D_\beta \vartheta[B_\alpha]| \qquad (\alpha, \beta = 1, 2).\]
I will call the determinant of order three \(|D_\beta \vartheta[A_\alpha](u)|\) the \emph{determinant of the three functions} \(\vartheta[A_\alpha](u)\). Dividing it by \((\vartheta[A](u))^3\) gives, as is well known, the Jacobian determinant of the two quotients \(\frac{\vartheta[A_1](u)}{\vartheta[A](u)}\) and \(\frac{\vartheta[A_2](u)}{\vartheta[A](u)}\). If we increase \(u\) by any half-period in the formula above, we get the theorem:

\emph{The determinant of three theta functions of a fundamental system is equal, up to a constant factor, to the product of the other three.}

In the formula\FA{q-F31-2-6}
\[|\vartheta[A_\alpha](u), \quad D_1 \vartheta[A_\alpha](u), \quad D_2 \vartheta[A_\alpha](u)| = c \prod \vartheta[B_\alpha](u) \qquad (\alpha = 0, 1, 2),\tag{6.}\]
let \(A_1, A_2\) now be odd and \(A,\penalty300  B,\penalty300  B_1,\penalty300  B_2\) even. Setting \(u = 0\) in it gives
\[\vartheta[A] \ldotp [A_1, A_2] = c \prod \vartheta[B_\alpha].\]
\NFolio{F31}{250}I now expand both sides of the formula in powers of \(u\) (that is, of \(u'\) and \(u''\)), and write for short
\[D\vartheta = u' D_1 \vartheta + u'' D_2 \vartheta, \quad D^2 \vartheta = u'^2 D_1^2 \vartheta + 2u'u'' D_1 D_2 \vartheta + u''^2 D_2^2 \vartheta.\]
Discarding terms of order higher than two gives
\[\begin{gathered} \\ = c \prod (\vartheta[B_\alpha] + \tfrac{1}{2} D^2 \vartheta[B_\alpha] + \cdots). \end{gathered}\]
In the determinant on the left, I subtract the elements of the second and third columns, multiplied by \(u'\) and \(u''\), from those of the first. Then, for example, the second element of the first column becomes, if we discard terms of order higher than two,
\[D\vartheta[A_1] - u' D_1 \vartheta[A_1] - u'' D_2 \vartheta[A_1] = 0.\]
So the determinant is equal to
\[\begin{gathered} (\vartheta[A] - \tfrac{1}{2} D^2 \vartheta[A] + \cdots) \\ \times %
. \end{gathered}\]
Comparing the second-order terms in the formula above now gives
\[\begin{gathered} \vartheta[A] \left\{ %
 \right\} \\ - D^2 \vartheta[A] \ldotp [A_1, A_2] = c(\vartheta[B_1] \vartheta[B_2] D^2 \vartheta[B] + \vartheta[B_2] \vartheta[B] D^2 \vartheta[B_1] \\ + \vartheta[B] \vartheta[B_1] D^2 \vartheta[B_2]), \end{gathered}\]
or, if we substitute the value of \(c\) and replace the symbols \(A, B\) by \(B_3, B_4\),
\[\begin{gathered} \left\{ %
 \\ = \sum\limits_\gamma{}_1^4 \frac{D^2 \vartheta[B_\gamma]}{\vartheta[B_\gamma]}. \end{gathered}\]
Both sides of this equation are quadratic functions of \(u'\) and \(u''\). Since their coefficients agree term by term, the equation still holds if we replace \(u'^2,\penalty300  u'u'',\penalty300  u''^2\) by any other quantities, for \NFolio{F31}{251}example by \(d\tau_{11},\penalty300  d\tau_{12},\penalty300  d\tau_{22}\). By the differential equations (8.) of the introduction, we then get
\[d\log[A_1, A_2] = \sum\limits_\gamma d\log\vartheta[B_\gamma],\]
where we have set
\[d\vartheta = \frac{\partial \vartheta}{\partial \tau_{11}} d\tau_{11} + \frac{\partial \vartheta}{\partial \tau_{12}} d\tau_{12} + \frac{\partial \vartheta}{\partial \tau_{22}} d\tau_{22}.\]
Integrating this equation gives
\[[A_1, A_2] = \varepsilon\pi^2 \prod \vartheta[B_\gamma], \tag{7.}\]
where \(\varepsilon\) is independent of the parameters \(\tau_{\alpha\beta}\).

\Head{\SecMark{F31-s3}{§ 3. Hyperelliptic functions}§ 3. Hyperelliptic functions.}
Let \(A,\penalty300  A_1,\penalty300  \ldots A_{2\varrho+1}\) be a fundamental system of \(2\varrho + 2\) characteristics, \(K\) the sum of all its odd characteristics, and \(C_\nu\) the sum of any \(\nu\) of those characteristics. Then \(KC_\nu\) is even if \(\nu \equiv \varrho + 1 \pmod{4}\), but odd if \(\nu \equiv \varrho - 1\). If we take for \(\nu\) only numbers that are \(\equiv \varrho + 1 \pmod{2}\), we can give the parameters \(\tau_{\alpha\beta}\) values such that \(\vartheta[KC_\nu] = 0\) whenever \(\nu\) is different from \(\varrho + 1\), but the quantities \(\vartheta[KC_{\varrho+1}]\) are all nonzero.

I will now denote the \(2\varrho + 2\) characteristics of the given fundamental system by \(A,\penalty300  A_1,\penalty300  \ldots A_\varrho,\penalty300  B,\penalty300  B_1,\penalty300  \ldots B_\varrho\). If then
\[G = KAA_1 \ldots A_\varrho \equiv KBB_1 \ldots B_\varrho, \tag{1.}\]
\(\vartheta[G]\) is not zero. If \(r = 2^\varrho\), and if \(A_{\varrho+1}, \ldots A_{r-1}\) are the essential combinations of the characteristics \(A,\penalty300  A_1,\penalty300  \ldots A_\varrho\) and \(B_{\varrho+1}, \ldots B_{r-1}\) those of the characteristics \(B,\penalty300  B_1,\penalty300  \ldots B_\varrho\), then the two complete systems \(GBA_\lambda\) and \(GBB_\lambda\) \((\lambda = 0,\penalty300  1,\penalty300  \ldots r-1)\) are adjoint, and so by formula \Go{en-q-F31-2-3}{(3.)} of \Go{en-F31-s2}{§ 2} we have
\[\begin{aligned} & \sum (BA_\lambda) \vartheta[GBA_\lambda](u+v)(u-v)(u'+v')(u'-v') \\ &= (AB) \sum (AB_\lambda) \vartheta[GBB_\lambda](u+v')(u-v')(u'+v)(u'-v). \end{aligned}\]
Since \(\vartheta[GBB_\lambda] = 0\) when \(\lambda\) is different from 0, setting \(v' = u\) gives
\[\sum (BA_\lambda) \vartheta[GBA_\lambda](u+v)(u-v)(u'+u)(u'-u) = \vartheta[G](0)(2u)(u'+v)(u'-v).\]
Since, further, \(\vartheta[GBA_\lambda] = 0\) when \(\lambda > \varrho\), setting \NFolio{F31}{252}\(u' = u\) gives
\[\vartheta[G](0)(2u)(u+v)(u-v) = \sum\limits_{\alpha}(BA_{\alpha})\vartheta[GBA_{\alpha}](0)(2u)(u+v)(u-v),\]
where \(\alpha\) runs from 0 to \(\varrho\). In this formula I substitute for \(v\), in turn, \(\varrho+1\) different systems of values \(v\), \(v_1\), \(\ldots\) \(v_{\varrho}\). From the \(\varrho+1\) equations this gives, it follows that
\[\begin{aligned} &|\vartheta[GBA](u, v_{\beta}), \ldots \vartheta[GBA_{\varrho-1}](u, v_{\beta}), \quad \vartheta[GBA_{\varrho}](u, v_{\beta})| : \vartheta[G](0)(2u) \\ = \pm &|\vartheta[GBA](u, v_{\beta}), \ldots \vartheta[GBA_{\varrho-1}](u, v_{\beta}), \quad \vartheta[G](u, v_{\beta})| : \vartheta[GBA_{\varrho}](0)(2u), \end{aligned}\]
or, on increasing \(u\) by \(GB\),
\[\begin{aligned} &|\vartheta[A](u, v_{\beta}), \ldots \vartheta[A_{\varrho-1}](u, v_{\beta}), \vartheta[A_{\varrho}](u, v_{\beta})| : \vartheta[KA \ldots A_{\varrho-1}A_{\varrho}](0)(2u) \\ = \pm &|\vartheta[A](u, v_{\beta}), \ldots \vartheta[A_{\varrho-1}](u, v_{\beta}), \vartheta[B](u, v_{\beta})| : \vartheta[KA \ldots A_{\varrho-1}B](0)(2u). \end{aligned}\]
Applying this formula repeatedly, we find that the quotient
\[|\vartheta[A](u, v_{\beta}), \ldots \vartheta[A_{\varrho}](u, v_{\beta})| : \vartheta[KA \ldots A_{\varrho}](0)(2u)\]
remains unchanged apart from its sign if we replace \(A\), \(A_1\), \(\ldots\) \(A_{\varrho}\) by any \(\varrho+1\) other characteristics of the given fundamental system. Hence
\[\begin{aligned} &|\vartheta[A](u, v_{\beta}), \ldots \vartheta[A_{\varrho}](u, v_{\beta})| : \vartheta[KAA_1 \ldots A_{\varrho}](0)(2u) \\ = \pm &|\vartheta[B](u, v_{\beta}), \ldots \vartheta[B_{\varrho}](u, v_{\beta})| : \vartheta[KBB_1 \ldots B_{\varrho}](0)(2u),\end{aligned}\]
or, since \(AA_1 \ldots A_{\varrho} \equiv BB_1 \ldots B_{\varrho}\),\FA{q-F31-3-2}
\[|\vartheta[A_{\alpha}](u, v_{\beta})| = \pm|\vartheta[B_{\alpha}](u, v_{\beta})| \qquad (\alpha, \beta = 0, 1, \ldots \varrho). \tag{2.}\]
We can also reach this equation as follows. By formula \Go{en-q-F31-2-4}{(4.)} of \Go{en-F31-s2}{§ 2},
\[|\vartheta[GA_{\varkappa}](u, v_{\lambda})| = \pm|\vartheta[GB_{\varkappa}](u, v_{\lambda})| \qquad (\varkappa, \lambda = 0, 1, \ldots r-1).\]
If we set \(v_{\varrho+1} = u+A_{\varrho+1}\), \(\ldots\) \(v_{r-1} = u+A_{r-1}\) in this equation, we get
\[\begin{gathered} (\vartheta[G](0)(2u))^{r-\varrho-1}|\vartheta[GA_{\alpha}](u, v_{\beta})| = \pm\left|\binom{BB_{\lambda}}{AA_{\varkappa}}\vartheta[GA_{\varkappa}B_{\lambda}](0)(2u)\right| \ldotp |\vartheta[GB_{\alpha}](u, v_{\beta})| \\ (\alpha, \beta = 0, 1, \ldots \varrho; \varkappa, \lambda = \varrho+1, \ldots r-1). \end{gathered}\]
If instead we set \(v_{\varrho+1} = u+B_{\varrho+1}\), \(\ldots\) \(v_{r-1} = u+B_{r-1}\), we get
\[\left|\binom{AA_{\varkappa}}{BB_{\lambda}}\vartheta[GA_{\varkappa}B_{\lambda}](0)(2u)\right| \ldotp |\vartheta[GA_{\alpha}](u, v_{\beta})| = \pm(\vartheta[G](0)(2u))^{r-\varrho-1}|\vartheta[GB_{\alpha}](u, v_{\beta})|.\]
But now
\[\binom{AA_{\varkappa}}{BB_{\lambda}}\binom{BB_{\lambda}}{AA_{\varkappa}} = (AA_{\varkappa}, BB_{\lambda}) = 1, \quad \text{so} \quad \binom{AA_{\varkappa}}{BB_{\lambda}} = \binom{BB_{\lambda}}{AA_{\varkappa}},\]
\NFolio{F31}{253}and consequently
\[|\vartheta[GA_{\alpha}](u, v_{\beta})| = \pm|\vartheta[GB_{\alpha}](u, v_{\beta})|.\]
Increasing \(u\) by \(G\) then gives formula \Go{en-q-F31-3-2}{(2.)}.

If in this equation we increase \(u\) by \(H = KB_1 \ldots B_{\varrho}\), the characteristics \(HB\), \(HA\), \(\ldots\) \(HA_{\varrho}\) become even, while \(HB_1\), \(\ldots\) \(HB_{\varrho}\) become odd. From the formula
\[|\vartheta[HA_{\alpha}](u, v_{\beta})| = \pm|\vartheta[HB_{\alpha}](u, v_{\beta})|\]
we then get, just as in \Go{en-F31-s2}{§ 2}, the relation
\[\prod\vartheta[HA_{\alpha}] \ldotp |D_{\beta}\vartheta[HA_{\alpha}](u)| = \vartheta[HB] \ldotp [HB_1, \ldots HB_{\varrho}]\prod\vartheta[HB_{\alpha}](u),\]
or, on increasing \(u\) by \(H\),\FA{q-F31-3-3}
\[|D_{\beta}\vartheta[A_{\alpha}](u)| = c\prod\vartheta[B_{\alpha}](u). \tag{3.}\]
I now assume that \(A_1\), \(\ldots\) \(A_{\varrho}\) are odd, but \(A\), \(B\), \(B_1\), \(\ldots\) \(B_{\varrho}\) are even. If this is not the case in the original fundamental system, we can make it so by increasing all the characteristics by \(KA_1 \ldots A_{\varrho}\). (The conditions of the hyperelliptic case remain unchanged if all the characteristics of the given fundamental system are increased by the same characteristic, that is, if this fundamental system is replaced by any other of the same \emph{complex}.) Setting \(u = 0\) in formula \Go{en-q-F31-3-3}{(3.)} then gives
\[\vartheta[A] \ldotp [A_1, \ldots A_{\varrho}] = c\prod\vartheta[B_{\alpha}].\]
If we further expand both sides in powers of \(u\) and compare the second-order terms, we find, as in \Go{en-F31-s2}{§ 2},
\[\begin{gathered} \begin{array}{rrrcr} & |D^2D_{\alpha}\vartheta[A_1], & D_{\alpha}\vartheta[A_2], & \ldots & D_{\alpha}\vartheta[A_{\varrho}]| \\ +| & D_{\alpha}\vartheta[A_1], & D^2D_{\alpha}\vartheta[A_2], & \ldots & D_{\alpha}\vartheta[A_{\varrho}]| \\ + & \dots & \dots & \dots & \dots \\ +| & D_{\alpha}\vartheta[A_1], & D_{\alpha}\vartheta[A_2], & \ldots & D^2D_{\alpha}\vartheta[A_{\varrho}]| \end{array} \\ = [A_1, A_2, \ldots A_{\varrho}]\sum\limits_{\gamma}{}_1^{\varrho+2}\frac{D^2\vartheta[B_{\gamma}]}{\vartheta[B_{\gamma}]}, \end{gathered}\]
where \(A\), \(B\) have been replaced by \(B_{\varrho+1}\), \(B_{\varrho+2}\). In this equation substitute the differential \(d\tau_{\alpha\beta}\) for \(u^{(\alpha)}u^{(\beta)}\). If the quantities \(\tau_{\alpha\beta}\) are independent variables (whose variation is restricted only by the conditions for convergence of the theta series), then
\[\sum\frac{D^2\vartheta[B_{\gamma}]}{\vartheta[B_{\gamma}]} = 4\pi i d\log\prod\vartheta[B_{\gamma}].\]
\NFolio{F31}{254}This equation continues to hold if the variation of the quantities \(\tau_{\alpha\beta}\) is restricted by any relations, so the formula above gives the relation
\[d\log[A_1, \ldots A_{\varrho}] = d\log\prod\vartheta[B_{\gamma}],\]
and from it by integration
\[[A_1, \ldots A_{\varrho}] = \varepsilon\pi^{\varrho}\prod\vartheta[B_{\gamma}], \tag{4.}\]
where \(\varepsilon\) is a numerical constant.

\Head{\SecMark{F31-s4}{§ 4}§ 4.}
\Center{\(\varrho = 3\).}
\emph{If the three odd characteristics \(A_1\), \(A_2\), \(A_3\) and the five even characteristics \(B_1\), \(\ldots\) \(B_5\) form a fundamental system, and if}
\[A = \sum A_{\alpha} \equiv \sum B_{\gamma},\]
\emph{then}\FA{q-F31-4-1}
\[|D_{\beta}\vartheta[A_{\alpha}](u)| : c = \sum\frac{\vartheta[B_{\gamma}](2u)}{\vartheta[B_{\gamma}]} - \frac{\vartheta[A](2u)}{\vartheta[A]} \qquad (\alpha, \beta = 0, \ldots 3; \quad \gamma = 1, \ldots 5), \tag{1.}\]
\emph{where}
\[c = \frac{1}{4}\vartheta[A] \ldotp [A_1, A_2, A_3]\]
\emph{is a constant.}

The determinant on the left side of equation \Go{en-q-F31-4-1}{(1.)}, which I will denote by \(\varphi(u)\), is a theta function of degree four. When its argument is increased by whole periods, it changes in the same way as \(\vartheta[G](2u)\), with \(G\) any characteristic. The \(4^{\varrho}\) like-changing functions \(\vartheta[G](2u)\) that we get by letting \(G\) run through all the characteristics are independent of one another (\emph{T}. p. 200). Since there are no more than \(4^{\varrho}\) such functions, \(\varphi(u)\) must be a linear combination of them:
\[\varphi(u) = \sum\limits_{G}c_G\vartheta[G](2u).\]
Since \(\varphi(u)\) is even, \(G\) need only run through the 36 even characteristics
\[A, \quad B_{\gamma}, \quad A_{\alpha}B_{\gamma}B_{\delta},\]
where \(\alpha\) runs from 1 to 3 and \(\gamma\), \(\delta\) denote two distinct indices from 1 to 5. If in that equation we increase \(u\) by \(A_{\alpha}A_{\beta}\), where \(\alpha\), \(\beta\) are two distinct indices from 1, 2, 3, \NFolio{F31}{255}we get
\[-\varphi(u) = \sum\limits_{G}c_G(G, A_{\alpha}, A_{\beta})\vartheta[G](2u),\]
and so we must have \((G,\penalty300  A_{\alpha},\penalty300  A_{\beta}) = -1\). But since \((A_{\alpha}B_{\gamma}B_{\delta},\penalty300  A_{\alpha},\penalty300  A_{\beta}) = +1\), \(G\) can only be one of the six characteristics \(A\), \(B_{\gamma}\), and consequently
\[\varphi(u) = -c\frac{\vartheta[A](2u)}{\vartheta[A]} + \sum\limits_{\gamma}c_{\gamma}\frac{\vartheta[B_{\gamma}](2u)}{\vartheta[B_{\gamma}]}.\]
If we set \(u = B_1B_2\), the determinant vanishes because the three characteristics \(A_{\alpha}B_1B_2\) (\(\alpha = 1,\penalty300  2,\penalty300  3\)) are even. Further, since \((A,\penalty300  B_1B_2) = -(B_1,\penalty300  B_2)\) and \((B_{\gamma},\penalty300  B_1B_2) = -(B_1,\penalty300  B_2)\) if \(\gamma\) is different from 1 and 2, but the latter is equal to \(+(B_1, B_2)\) if \(\gamma = 1\) or 2, we get
\[c + c_1 + c_2 = c_3 + c_4 + c_5.\]
Similarly
\[c + c_1 + c_3 = c_2 + c_4 + c_5,\]
and hence \(c_2 = c_3\) and in general \(c_{\gamma} = c_{\delta}\), so also \(c = c_{\gamma}\). This gives formula \Go{en-q-F31-4-1}{(1.)} and, on setting \(u = 0\) in it, the constant \(c\).

I now expand both sides of equation \Go{en-q-F31-4-1}{(1.)} in powers of \(u\) and compare the second-order terms. Just as in \Go{en-F31-s2}{§ 2}, we find
\[\begin{gathered} \begin{array}{rrrr} \Big\{ & |D^2D_{\alpha}\vartheta[A_1] & D_{\alpha}\vartheta[A_2] & D_{\alpha}\vartheta[A_3]| \\ +| & D_{\alpha}\vartheta[A_1] & D^2D_{\alpha}\vartheta[A_2] & D_{\alpha}\vartheta[A_3]| \\ +| & D_{\alpha}\vartheta[A_1] & D_{\alpha}\vartheta[A_2] & D^2D_{\alpha}\vartheta[A_3]| \end{array} \\ -\frac{D^2\vartheta[A]}{\vartheta[A]} \cdot [A_1, A_2, A_3]\Big\} : [A_1, A_2, A_3] = -\frac{D^2\vartheta[A]}{\vartheta[A]} + \sum\frac{D^2\vartheta[B_{\gamma}]}{\vartheta[B_{\gamma}]},\end{gathered}\]
and hence
\[d\log[A_1, A_2, A_3] = \sum d\log\vartheta[B_{\gamma}],\]
so\FA{q-F31-4-2}
\[[A_1, A_2, A_3] = \varepsilon\pi^3\prod\vartheta[B_{\gamma}]. \tag{2.}\]

In formula \Go{en-q-F31-4-1}{(1.)}, \(A_1\), \(A_2\), \(A_3\) are any three odd characteristics whose sum \(A_0\) is even. For three odd characteristics whose sum is odd, the following theorem, analogous to the one above, holds:

\emph{If \(A_0\), \(A_1\), \(A_2\), \(A_3\) are four odd characteristics whose sum is zero, then}\NFolio{F31}{256}
\[\left\{ \begin{aligned} &\begin{vmatrix} \vartheta[A_0](u) & \vartheta[A_1](u) & \vartheta[A_2](u) & \vartheta[A_3](u) \\ D_1\vartheta[A_0](u) & D_1\vartheta[A_1](u) & D_1\vartheta[A_2](u) & D_1\vartheta[A_3](u) \\ D_2\vartheta[A_0](u) & D_2\vartheta[A_1](u) & D_2\vartheta[A_2](u) & D_2\vartheta[A_3](u) \\ D_3\vartheta[A_0](u) & D_3\vartheta[A_1](u) & D_3\vartheta[A_2](u) & D_3\vartheta[A_3](u) \end{vmatrix} \\ = &\begin{vmatrix} \vartheta[A_0](2u) & \vartheta[A_1](2u) & \vartheta[A_2](2u) & \vartheta[A_3](2u) \\ D_1\vartheta[A_0] & D_1\vartheta[A_1] & D_1\vartheta[A_2] & D_1\vartheta[A_3] \\ D_2\vartheta[A_0] & D_2\vartheta[A_1] & D_2\vartheta[A_2] & D_2\vartheta[A_3] \\ D_3\vartheta[A_0] & D_3\vartheta[A_1] & D_3\vartheta[A_2] & D_3\vartheta[A_3] \end{vmatrix}. \end{aligned} \right. \tag{3.}\]

\Head{\SecMark{F31-s5}{§ 5}§ 5.}
\Center{\(\varrho = 3\).}
I will give another proof of the formula just derived, \Go{en-q-F31-4-2}{(2.)} of \Go{en-F31-s4}{§ 4}. It is much more complicated, to be sure, but it is more closely analogous to the preceding developments. If the eight characteristics \(A_{\alpha}\), \(B_{\alpha}\) (\(\alpha = 0, \ldots 3\)) form a fundamental system and
\[P = \sum B_{\alpha} \equiv \sum A_{\alpha},\]
then the characteristics \(A_{\alpha}P\) are the essential combinations of the \(A_{\alpha}\), and the characteristics \(B_{\alpha}P\) those of the \(B_{\alpha}\). We can therefore set \(A_{4+\alpha} = A_{\alpha}P\) and \(B_{4+\alpha} = B_{\alpha}P\) in formula \Go{en-q-F31-2-4}{(4.)} of \Go{en-F31-s2}{§ 2}. Let \(K\) be the sum of the odd characteristics of the fundamental system under consideration. If we set \(v_{4+\beta} = u + KA_{\beta}\) in that formula, \(\vartheta[B_{\alpha}](u, v_{4+\beta})\) (\(\alpha,\penalty300  \beta = 0,\penalty300  \ldots 3\)) vanishes, and the determinant on the right therefore splits into the product of two determinants of order four. Further,
\[\vartheta[A_{\alpha}](u, v_{4+\beta}) \quad \text{and} \quad \vartheta[A_{\alpha}P](u, v_{4+\beta})\]
vanish when \(\alpha\) is different from \(\beta\). Hence
\[\begin{gathered} \begin{vmatrix} \vartheta[A](u, v) & \ldots & \vartheta[A_3](u, v) & \vartheta[AP](u, v) & \ldots & \vartheta[A_3P](u, v) \\ \dots & \dots & \dots & \dots & \dots & \dots \\ \vartheta[A](u, v_3) & \ldots & \vartheta[A_3](u, v_3) & \vartheta[AP](u, v_3) & \ldots & \vartheta[A_3P](u, v_3) \\ \vartheta[K](u, u) & \ldots & 0 & \binom{P}{KA}\vartheta[KP](u, u) & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \ldots & \vartheta[K](u, u) & 0 & \ldots & \binom{P}{KA_3}\vartheta[KP](u, u) \end{vmatrix} \\ = \pm|\vartheta[B_{\alpha}](u, v_{\beta})| \cdot \left|\binom{A_{\alpha}}{B_{\beta}}\vartheta[KPA_{\alpha}B_{\beta}](u, u)\right|. \end{gathered}\]
\NFolio{F31}{257}The left side is easily converted into a determinant of order four, giving
\[\begin{gathered} \left|\vartheta[KP](u, u)\vartheta[A_{\alpha}](u, v_{\beta}) - \binom{P}{KA_{\alpha}}\vartheta[K](u, u)\vartheta[A_{\alpha}P](u, v_{\beta})\right| \\ = \pm|\vartheta[B_{\alpha}](u, v_{\beta})| \ldotp \left|\binom{A_{\alpha}}{B_{\beta}}\vartheta[KPA_{\alpha}B_{\beta}](u, u)\right|. \end{gathered}\]
If we set \(v_{\beta} = u + KPA_{\beta}\), the elements off the diagonal in the determinant on the left vanish, and so we find
\[(\vartheta^2[K](u, u) - (P)\vartheta^2[KP](u, u))^4 = +\left|\binom{A_{\alpha}}{B_{\beta}}\vartheta[KPA_{\alpha}B_{\beta}](u, u)\right|^2.\]
We determine the sign by taking the variables to be real and the parameters purely imaginary. The last two formulas give\FA{q-F31-5-1}
\[\left\{ \begin{aligned} &\left|\vartheta[KP](u, u)\vartheta[A_{\alpha}](u, v_{\beta}) - \binom{P}{KA_{\alpha}}\vartheta[K](u, u)\vartheta[A_{\alpha}P](u, v_{\beta})\right| \\ &\quad = \varepsilon(\vartheta^2[K](u, u) - (P)\vartheta^2[KP](u, u))^2|\vartheta[B_{\alpha}](u, v_{\beta})|, \end{aligned} \right. \tag{1.}\]
where \(\varepsilon = \pm 1\). Increasing \(u\) by \(P\) then gives\FA{q-F31-5-2}
\[\left\{ \begin{aligned} &\left|\vartheta[K](u, u)\vartheta[A_{\alpha}](u, v_{\beta}) - \binom{P}{KA_{\alpha}P}\vartheta[KP](u, u)\vartheta[A_{\alpha}P](u, v_{\beta})\right| \\ &\quad = \varepsilon(P)(\vartheta^2[K](u, u) - (P)\vartheta^2[KP](u, u))^2|\vartheta[B_{\alpha}P](u, v_{\beta})|. \end{aligned} \right. \tag{2.}\]

If \(R\) and \(RP\) are two distinct odd characteristics, if \(\sqrt{P}\) is either square root of \((P)\), and if we set
\[\varphi(u, v) = \varphi[R](u, v) = \vartheta[R](u, v) + \binom{P}{R}\sqrt{P}\,\vartheta[RP](u, v),\]
then, as I showed in this Journal, vol. 96, p. 116 (formula \Go{en-q-F31-5-6}{(6.)}), we have
\[|\varphi(u_{\alpha}, v_{\beta})| = |\varphi(u_{\alpha}, u_{\beta})|^{\frac{1}{2}}|\varphi(v_{\alpha}, v_{\beta})|^{\frac{1}{2}} \qquad (\alpha, \beta = 0, \ldots 3).\]
If in this equation we set \(u_{\alpha} = u + RA_{\alpha}\), where \(A_{\alpha}\) (\(\alpha = 0, \ldots 3\)) are any four distinct characteristics, we get
\[\begin{gathered} |\vartheta[A_{\alpha}](u, v_{\beta}) + \binom{A_{\alpha}P}{P}\sqrt{P}\,\vartheta[A_{\alpha}P](u, v_{\beta})| = \binom{R}{P}\prod(A_{\alpha}) \\ \left|\vartheta[RA_{\alpha}A_{\beta}](u, u) + \binom{P}{RA_{\alpha}A_{\beta}}(A_{\alpha}, P)(P)\sqrt{P}\,\vartheta[RA_{\alpha}A_{\beta}P](u, u)\right|^{\frac{1}{2}}|\varphi(v_{\alpha}, v_{\beta})|^{\frac{1}{2}}. \end{gathered}\]
Now if \(A\), \(\ldots\) \(A_3\) are four characteristics of a fundamental system and \(P\) is their sum, then
\[(A_{\alpha}, P) = -(P)\prod(A_{\alpha})\]
has the same value for all four characteristics. \NFolio{F31}{258}Replacing \(\sqrt{P}\) by \((A, P)(P)\sqrt{P}\) in the formula just derived, we get
\[|\varphi[A_{\alpha}](u, v_{\beta})| = \pm\left|(R, A_{\alpha})\binom{A_{\alpha}}{A_{\alpha}A_{\beta}}\varphi[RA_{\alpha}A_{\beta}](u, u)\right|^{\frac{1}{2}}|\psi(v_{\alpha}, v_{\beta})|^{\frac{1}{2}},\]
where
\[\psi(u, v) = \vartheta[R](u, v) + \binom{P}{RP}(A, P)\sqrt{P}\,\vartheta[RP](u, v).\]
If we set
\[\varphi_{\alpha\beta} = -\varphi_{\beta\alpha} = (R, A_{\alpha})\binom{A_{\alpha}}{A_{\alpha}A_{\beta}}\varphi[RA_{\alpha}A_{\beta}](u, u)\]
and choose \(R = KAA_1\), all the quantities \(\varphi_{\alpha\beta}\) vanish except for \(\varphi_{01}\) and \(\varphi_{23}\), and so
\[|\varphi_{\alpha\beta}|^{\frac{1}{2}} = \varphi_{01}\varphi_{23} = \pm\varphi[K](u, u)\varphi[KP](u, u).\]
Let us also set
\[\begin{aligned} |\psi(v_{\alpha}, v_{\beta})|^{\frac{1}{2}} &= \psi(v, v_1)\psi(v_2, v_3) + \psi(v, v_2)\psi(v_3, v_1) + \psi(v, v_3)\psi(v_1, v_2) \\ &= \Phi + \Psi\sqrt{P}, \end{aligned}\]
where \(\Phi\) and \(\Psi\) are independent of \(\sqrt{P}\), so that
\[\left\{ \begin{aligned} &\Phi = \vartheta[R](v+v_1)(v-v_1)(v_2+v_3)(v_2-v_3) + \vartheta[R](v+v_2)(v-v_2)(v_3+v_1)(v_3-v_1) \\ &+ \vartheta[R](v+v_3)(v-v_3)(v_1+v_2)(v_1-v_2) + (P)(\vartheta[RP](v+v_1)(v-v_1)(v_2+v_3)(v_2-v_3) \\ &+ \vartheta[RP](v+v_2)(v-v_2)(v_3+v_1)(v_3-v_1) + \vartheta[RP](v+v_3)(v-v_3)(v_1+v_2)(v_1-v_2)). \end{aligned} \right. \tag{3.}\]
Then
\[\left\{ \begin{aligned} |\varphi[A_{\alpha}](u, v_{\beta})| = \varepsilon'(\Phi + \Psi\sqrt{P})&\left(\vartheta[K](u, u) + \binom{P}{K}\sqrt{P}\,\vartheta[KP](u, u)\right) \\ \cdot &\left(\vartheta[KP](u, u) + \binom{P}{KP}\sqrt{P}\,\vartheta[K](u, u)\right), \end{aligned} \right. \tag{4.}\]
where \(\varepsilon' = \pm 1\).

The polynomial of degree four in the variable \(r\)
\[\begin{gathered} \varepsilon'\left|\vartheta[A_{\alpha}](u, v_{\beta}) + \binom{P}{A_{\alpha}}r\vartheta[A_{\alpha}P](u, v_{\beta})\right| \\ -(\Phi + \Psi r)\left(\vartheta[K](u, u) + \binom{P}{K}r\vartheta[KP](u, u)\right)\left(\vartheta[KP](u, u) + \binom{P}{KP}r\vartheta[K](u, u)\right)\end{gathered}\]
therefore vanishes for \(r = \pm\sqrt{P}\), and so is divisible by \(1 - (P)r^2\), hence is equal to
\[(1 - (P)r^2)(\Lambda + Mr + Nr^2).\]
Comparing the constant terms and the coefficients of \(r^4\) gives
\[\begin{aligned} \Lambda &= \varepsilon'|\vartheta[A_{\alpha}](u, v_{\beta})| - \Phi\vartheta[K](u, u)\vartheta[KP](u, u), \\ N &= -\varepsilon'|\vartheta[A_{\alpha}P](u, v_{\beta})|. \end{aligned}\]
\NFolio{F31}{259}If we further set
\[r = -\binom{P}{K}\frac{\vartheta[K](u, u)}{\vartheta[KP](u, u)},\]
formula \Go{en-q-F31-5-1}{(1.)} gives
\[\begin{gathered} \varepsilon\varepsilon'(\vartheta^2[K](u, u) - (P)\vartheta^2[KP](u, u))|\vartheta[B_{\alpha}](u, v_{\beta})| \\ = -(P)\left(\Lambda\vartheta^2[KP](u, u) - M\binom{P}{K}\vartheta[KP](u, u)\vartheta[K](u, u) + N\vartheta^2[K](u, u)\right). \end{gathered}\]
But if we set
\[r = -\binom{P}{KP}\frac{\vartheta[KP](u, u)}{\vartheta[K](u, u)},\]
formula \Go{en-q-F31-5-2}{(2.)} gives
\[\begin{gathered} \varepsilon\varepsilon'(P)(\vartheta^2[K](u, u) - (P)\vartheta^2[KP](u, u))|\vartheta[B_{\alpha}P](u, v_{\beta})| \\ = \Lambda\vartheta^2[K](u, u) - M\binom{P}{KP}\vartheta[K](u, u)\vartheta[KP](u, u) + N\vartheta^2[KP](u, u). \end{gathered}\]
Adding these two equations gives
\[\varepsilon\varepsilon'|\vartheta[B_{\alpha}](u, v_{\beta})| + \varepsilon\varepsilon'(P)|\vartheta[B_{\alpha}P](u, v_{\beta})| = \Lambda - (P)N.\]
If we substitute the expressions found above for \(\Lambda\) and \(N\) and replace \(\varepsilon\) and \(\varepsilon'\) by \(-\varepsilon\varepsilon'\) and \(\varepsilon\), we get\FA{q-F31-5-5}
\[\left\{ \begin{aligned} &\varepsilon|\vartheta[A_{\alpha}](u, v_{\beta})| + \varepsilon(P)|\vartheta[A_{\alpha}P](u, v_{\beta})| \\ &+ \varepsilon'|\vartheta[B_{\alpha}](u, v_{\beta})| + \varepsilon'(P)|\vartheta[B_{\alpha}P](u, v_{\beta})| \\ &= \vartheta[K](u, u)\vartheta[KP](u, u) \ldotp \Phi. \end{aligned} \right. \tag{5.}\]
If \(\vartheta\) is an odd function and we expand the expression
\[\begin{gathered} \vartheta(v+v_1)(v-v_1)(v_2+v_3)(v_2-v_3) + \vartheta(v+v_2)(v-v_2)(v_3+v_1)(v_3-v_1) \\ + \vartheta(v+v_3)(v-v_3)(v_1+v_2)(v_1-v_2)\end{gathered}\]
in powers of \(v-u\), \(v_1-u\), \(v_2-u\), \(v_3-u\), then the coefficient of \((v'_1-u')(v''_2-u'')(v'''_3-u''')\) is \(\vartheta(2u)\) times
\[\begin{gathered} D_1\vartheta \ldotp (D_2\vartheta(2u) \ldotp D_3\vartheta - D_3\vartheta(2u) \ldotp D_2\vartheta) + D_2\vartheta \ldotp (D_3\vartheta(2u) \ldotp D_1\vartheta - D_1\vartheta(2u) \ldotp D_3\vartheta) \\ + D_3\vartheta \ldotp (D_1\vartheta(2u) \ldotp D_2\vartheta - D_2\vartheta(2u) \ldotp D_1\vartheta) = 0. \end{gathered}\]
I now assume that, of the eight characteristics \(A_{\alpha}\), \(B_{\alpha}\), the characteristics \(B_1\), \(B_2\), \(B_3\) are odd and \(B\), \(A\), \(\ldots\) \(A_3\) even. Then \(BP\) is even, while \(B_1P\), \(B_2P\), \(B_3P\), \(AP\), \(\ldots\) \(A_3P\) are odd. Comparing the coefficients of \((v'_1-u')(v''_2-u'')(v'''_3-u''')\) in the expansions of both sides of equation \Go{en-q-F31-5-5}{(5.)} and replacing \(2u\) by \(u\), we get
\[\begin{gathered} \varepsilon\prod\vartheta[A_{\alpha}]|D_{\beta}\vartheta[A_{\alpha}](u)| \\ = \varepsilon'\vartheta[B] \ldotp [B_1, B_2, B_3]\prod\vartheta[B_{\alpha}](u) + \varepsilon'(P)\vartheta[BP][B_1P, B_2P, B_3P]\prod\vartheta[B_{\alpha}P](u). \end{gathered}\]
\NFolio{F31}{260}Increasing \(u\) by an arbitrary half-period, we see that whenever the eight characteristics \(A_{\alpha}\), \(B_{\alpha}\) form a fundamental system, there is an equation of the form\FA{q-F31-5-6}
\[|D_{\beta}\vartheta[A_{\alpha}](u)| = a\prod\vartheta[B_{\alpha}](u) + b\prod\vartheta[B_{\alpha}P](u),\tag{6.}\]
in which \(a\) and \(b\) are constants. The four characteristics \(A_{\alpha}\) can be completed to a fundamental system in two ways, by the \(B_{\alpha}\) or by the \(B_{\alpha}P\). (\emph{T}. p. 211, Theorem VI.) Thus formula \Go{en-q-F31-5-6}{(6.)} for \(\varrho = 3\) is the analogue of formula \Go{en-q-F31-2-6}{(6.)} of \Go{en-F31-s2}{§ 2}, which holds for \(\varrho = 2\).

I now assume that \(A_1\), \(A_2\), \(A_3\) are odd and \(A\), \(B\), \(\ldots\) \(B_3\) even. Then the four characteristics \(B_{\alpha}P\) are odd, so the expansion of the product \(\prod\vartheta[B_{\alpha}P](u)\) begins with terms of order four. Comparing the constant and second-order terms in the expansions of the two sides of equation \Go{en-q-F31-5-6}{(6.)}, we therefore get, as in \Go{en-F31-s2}{§ 2},\FA{q-F31-5-7}
\[[A_1, A_2, A_3] = \varepsilon\pi^3\prod\vartheta[B_{\gamma}] \qquad (\gamma = 1, \ldots 5), \tag{7.}\]
where \(A\), \(B\) have been replaced by \(B_4\), \(B_5\).

To finish, I will also determine the constants \(a\) and \(b\) in formula \Go{en-q-F31-5-6}{(6.)}. If \(A_{\alpha}\), \(B_{\alpha}\) are again any fundamental system and \(K\) is the sum of its odd characteristics, then by setting \(u\) first equal to \(KA\) and then equal to \(KAP\) in \Go{en-q-F31-5-6}{(6.)} we get
\[\frac{b}{a} = \binom{P}{A}\frac{\vartheta[K][KAA_1, KAA_2, KAA_3]}{\vartheta[KP][KAA_1P, KAA_2P, KAA_3P]}.\]
The three odd characteristics \(KPAA_{\varkappa}\) (\(\varkappa = 1,\penalty300  2,\penalty300  3\)), whose sum is congruent to \(K\), form a fundamental system together with the five even characteristics \(KP\), \(KPAB_{\alpha}\). By formula \Go{en-q-F31-4-1}{(1.)} of \Go{en-F31-s4}{§ 4}, then,
\[\begin{gathered} |D_{\alpha}\vartheta[K](u), \quad D_{\alpha}\vartheta[KPAA_1](u), \quad D_{\alpha}\vartheta[KPAA_2](u), \quad D_{\alpha}\vartheta[KPAA_3](u)| : k \\ = \frac{\vartheta[KP](2u)}{\vartheta[KP]} - \frac{\vartheta[K](2u)}{\vartheta[K]} + \sum\limits_{\alpha}\frac{\vartheta[KPAB_{\alpha}](2u)}{\vartheta[KPAB_{\alpha}]}. \end{gathered}\]
Increasing \(u\) by \(P\) in this equation gives
\[\begin{gathered} \binom{P}{A}\binom{K}{P}|D_{\alpha}\vartheta[KP](u), \quad D_{\alpha}\vartheta[KAA_1](u), \quad D_{\alpha}\vartheta[KAA_2](u), \quad D_{\alpha}\vartheta[KAA_3](u)| : k \\ = \frac{\vartheta[KP](2u)}{\vartheta[KP]} - \frac{\vartheta[K](2u)}{\vartheta[K]} - \sum\limits_{\alpha}\frac{\vartheta[KPAB_{\alpha}](2u)}{\vartheta[KPAB_{\alpha}]}. \end{gathered}\]
\NFolio{F31}{261}Adding these equations and then setting \(u = 0\), we find
\[\vartheta[K][KPAA_1, KPAA_2, KPAA_3] + \binom{P}{A}\binom{K}{P}\vartheta[KP][KAA_1, KAA_2, KAA_3] = 0.\]
We can state this formula in different notation as follows:

\emph{If a nonzero characteristic \(P\) is written in three different ways as a sum of two odd characteristics,}\Fn{\emph{Riemann} had already pointed out (Ges. Werke, p. 468) that (for \(\varrho = 3\)) \(ABC\) is then always even.} \emph{\(A+PA\), \(B+PB\), \(C+PC\), then}
\[\frac{[AP, BP, CP]}{[A, B, C]} = -\binom{P}{ABCP}\frac{\vartheta[ABC]}{\vartheta[ABCP]}.\]
Hence
\[\frac{b}{a} = -\binom{K}{P}\frac{\vartheta^2[K]}{\vartheta^2[KP]},\]
and consequently
\[|D_{\beta}\vartheta[A_{\alpha}](u)| = \varepsilon\pi^3\left(\vartheta^2[KP]\prod\vartheta[B_{\alpha}](u) - \binom{K}{P}\vartheta^2[K]\prod\vartheta[B_{\alpha}P](u)\right). \tag{8.}\]
Formula \Go{en-q-F31-5-7}{(7.)} then gives \(\varepsilon = \pm 1\).

\Head{\SecMark{F31-s6}{§ 6}§ 6.}
\Center{\(\varrho = 4\).}
I close with a few remarks on the case \(\varrho = 4\). Let \(A_1\), \(\ldots\) \(A_5\), \(B_1\), \(\ldots\) \(B_5\) be a fundamental system of ten even characteristics, and let \(A\), \(A_6\), \(\ldots\) \(A_{15}\) be the essential combinations of the \(A_{\alpha}\), and \(B\), \(B_6\), \(\ldots\) \(B_{15}\) those of the \(B_{\alpha}\). In particular, \(A = A_1 \ldots A_5\) and \(B = B_1 \ldots B_5\), so \(A \equiv B\). Then \(A\) and \(B\) are even, whereas \(A_6\), \(\ldots\) \(A_{15}\), \(B_6\), \(\ldots\) \(B_{15}\) are odd. By formula \Go{en-q-F31-2-3}{(3.)} of \Go{en-F31-s2}{§ 2},
\[\begin{aligned} &\sum(AA_{\lambda})\vartheta[A_{\lambda}](u+v)(u-v)(u'+v')(u'-v') \\ = &\sum(AB_{\lambda})\vartheta[B_{\lambda}](u+v')(u-v')(u'+v)(u'-v), \end{aligned}\]
where \(\lambda\) runs from 0 to 15. If we set \(u' = v' = u\), it follows that
\[\sum(AA_{\lambda})\vartheta[A_{\lambda}](0)(2u)(u+v)(u-v) = \sum(AB_{\lambda})\vartheta[B_{\lambda}](0)(2u)(u+v)(u-v),\]
where \(\lambda\) runs only from 0 to 5. But the terms for \(\lambda = 0\) agree on both sides, so \(\lambda\) need only run from 1 to 5. Setting \(v = u + AB_1\) \NFolio{F31}{262}in this formula gives
\[\sum\binom{A_{\lambda}}{A}\binom{B_1}{A_{\lambda}}\vartheta[A_{\lambda}](0)(u)\vartheta[A_{\lambda}AB_1](0)(u) = \binom{B_1}{A}\vartheta[B_1](0)(u)\vartheta[A](0)(u).\]
Now, in different notation, let \(A_1\), \(\ldots\) \(A_4\), \(B_1\), \(\ldots\) \(B_6\) be a fundamental system of four odd and six even characteristics, and let
\[P = \sum B_{\gamma} \equiv \sum A_{\alpha}.\]
Then
\[A_{\alpha}B_1B_2, \quad B_1, \quad B_2, \quad B_3P, \ldots B_6P\]
form a fundamental system of ten even characteristics. Therefore in the formula above we can replace
\[A_{\alpha}, \quad A_5, \quad B_1, \quad A\]
by
\[A_{\alpha}B_1B_2, \quad B_3P, \quad B_2, \quad B_3.\]
We then find
\[\begin{gathered} \sum\binom{A_{\alpha}B_1}{B_3}\binom{B_2}{B_1A_{\alpha}}\vartheta[A_{\alpha}B_1B_2](0)(u)\vartheta[A_{\alpha}B_1B_3](0)(u) \\ -\vartheta[B_2](0)(u)\vartheta[B_3](0)(u) + \binom{B_2}{P}\binom{P}{B_3}\vartheta[B_2P](0)(u)\vartheta[B_3P](0)(u) = 0. \end{gathered}\]
Increasing \(u\) by \(B_1B_3\) now gives
\[\begin{aligned} &\sum\binom{B_1B_2B_3}{A_{\alpha}}\vartheta[A_{\alpha}B_1B_2]\vartheta[A_{\alpha}B_1B_3]\vartheta[A_{\alpha}B_2B_3](u)\vartheta[A_{\alpha}](u) \\ &\quad -\vartheta[B_2]\vartheta[B_3]\vartheta[B_1](u)\vartheta[B_1B_2B_3](u) \\ &\quad -(P)\vartheta[B_2P]\vartheta[B_3P]\vartheta[B_1P](u)\vartheta[B_4B_5B_6](u) = 0. \end{aligned}\]
Comparing the first-order terms therefore gives
\[\begin{gathered} \sum\limits_{\alpha}\binom{B_1B_2B_3}{A_{\alpha}}\vartheta[A_{\alpha}B_2B_3]\vartheta[A_{\alpha}B_3B_1]\vartheta[A_{\alpha}B_1B_2]D_{\beta}\vartheta[A_{\alpha}] \\ -\vartheta[B_1]\vartheta[B_2]\vartheta[B_3]D_{\beta}\vartheta[B_1B_2B_3] - (P)\vartheta[B_1P]\vartheta[B_2P]\vartheta[B_3P]D_{\beta}\vartheta[B_4B_5B_6] = 0. \end{gathered}\]
Similarly
\[\begin{gathered} \sum\limits_{\alpha}\binom{B_4B_5B_6}{A_{\alpha}}\vartheta[A_{\alpha}B_5B_6]\vartheta[A_{\alpha}B_6B_4]\vartheta[A_{\alpha}B_4B_5]D_{\beta}\vartheta[A_{\alpha}] \\ -(P)\vartheta[B_4P]\vartheta[B_5P]\vartheta[B_6P]D_{\beta}\vartheta[B_1B_2B_3] - \vartheta[B_4]\vartheta[B_5]\vartheta[B_6]D_{\beta}\vartheta[B_4B_5B_6] = 0. \end{gathered}\]
These equations give two different solutions of the four linear equations
\[\sum\limits_{\alpha}D_{\beta}\vartheta[A_{\alpha}] \ldotp x_{\alpha} + D_{\beta}\vartheta[B_1B_2B_3] \ldotp x_5 + D_{\beta}\vartheta[B_4B_5B_6] \ldotp x_6 = 0 \qquad (\beta = 1, \ldots 4)\]
in the six unknowns \(x_1\), \(\ldots\) \(x_6\). As is well known, the determinants of order four formed from the coefficients of the equations stand in the same \NFolio{F31}{263}ratios as the determinants of order two formed from the elements of the solutions (this Journal, vol. 82, p. 237). The two equations above therefore imply that
\[[A_1, A_2, A_3, A_4] = \varepsilon\pi^4(\prod\vartheta[B_{\gamma}] - \prod\vartheta[B_{\gamma}P]),\tag{1.}\]
where \(\varepsilon\) is a factor of proportionality that remains unchanged, apart from its sign, if \(A_1\), \(\ldots\) \(A_4\) are replaced by any other four of the six characteristics \(A_1\), \(\ldots\) \(A_4\), \(B_1B_2B_3\), \(B_4B_5B_6\) and, each time, the \(B_{\gamma}\) are taken to be six even characteristics that complete the chosen four odd characteristics to a fundamental system. Applying this formula repeatedly, we find that \(\varepsilon^2\) has the same value for every fundamental system of four odd characteristics \(A_{\alpha}\) and six even ones \(B_{\gamma}\). It is therefore natural to conjecture that \(\varepsilon\) is independent of the parameters \(\tau_{\alpha\beta}\). So far, however, I have not managed to find a proof.

Zurich, June 1884.

\UnitStart{F32}{1}{1886. The 28 Bitangents}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 99 (1886), pp.~275–314}
\NFolio{F32}{275}\ChapTitle{On the Relations among the 28 Bitangents of a Plane Curve of Order Four}
\Center{(By Mr. \emph{G. Frobenius} in Zurich.)}
\ShortRule
\emph{Hesse} (this Journal, vol. 49) found the relations among the 28 bitangents of a plane curve of order four in the following way. The set of all surfaces of degree two that pass through seven given points \(P_0\), \(\ldots\) \(P_6\) and an eighth point \(P_7\) determined by them is represented analytically by an equation \(G(x',\penalty300  x'',\penalty300  x'''; y^{(0)},\penalty300  y',\penalty300  y'',\penalty300  y''') = 0\) whose left side is a homogeneous function, quadratic in the coordinates \(y^{(\nu)}\) and linear in the parameters \(x^{(\mu)}\). The parameters of those surfaces in the net that degenerate into cones satisfy an equation of degree four \(F(x',\penalty300  x'',\penalty300  x''') = 0\). If we take the parameters as the coordinates of a point in a plane, this equation represents a curve of order four \(F_4\). The vertices of the cones in the net of surfaces form a space curve of order six whose points correspond uniquely, in the way just described, to the points of \(F_4\). Each of the 28 lines joining two of the base points, \(P_{\alpha}\) and \(P_{\beta}\), meets the space curve in two points. The corresponding points of \(F_4\) are the points of contact of a bitangent.

\emph{Hesse} established the relation between the points of the plane curve of order four and those of the space curve of order six by purely analytic means. He made the geometric interpretation of this relation harder for himself by taking both the quantities \(x^{(\mu)}\) and the quantities \(y^{(\nu)}\) as point coordinates. If we take the \(y^{(\nu)}\) as point coordinates and the \(x^{(\mu)}\) as line coordinates (or the \(y^{(\nu)}\) as plane coordinates and the \(x^{(\mu)}\) as point coordinates), we arrive at the purely geometric description given by Mr. \emph{Sturm} (this Journal, vol. 70, p. 229), or at its reciprocal: The set of all \NFolio{F32}{276}surfaces of the second class that touch seven given planes \(E_0\), \(\ldots\) \(E_6\) and an eighth plane \(E_7\) determined by them is called a \emph{net of surfaces}. Those surfaces of the net that degenerate into conics touch each of the eight base planes at the points of a curve of order four, for example \(E_0\) at the points of \(F_4\). The planes of these conics envelop a developable surface of the sixth class \(F_6\). To each tangent plane of \(F_6\) I assign the point of \(F_4\) at which the conic lying in it touches the plane \(E_0\). The points of \(F_4\) and the planes of \(F_6\) are then in one-to-one correspondence. Through the line \(G_{\alpha\beta}\) in which the planes \(E_{\alpha}\) and \(E_{\beta}\) meet, there pass two tangent planes of \(F_6\). The corresponding points of \(F_4\) are the points of contact of a bitangent \(G^{(0)}_{\alpha\beta}\). The common tangent planes of the two conics lying in those two tangent planes envelop a developable of the fourth class, which splits into the pencil of planes with axis \(G_{\alpha\beta}\) and a developable \(D_{\alpha\beta}\) of the third class. The bitangent \(G^{(0)}_{\alpha\beta}\) is therefore the line along which the developable (\(G_{\alpha\beta}\), \(D_{\alpha\beta}\)) touches \(E_0\). Hence \(G^{(0)}_{0\alpha} = G_{0\alpha}\) is the line of intersection of \(E_0\) and \(E_{\alpha}\), and \(G^{(0)}_{\alpha\beta}\) (\(\alpha,\penalty300  \beta = 1,\penalty300  \ldots 7\)) is the line along which the developable \(D_{\alpha\beta}\) of the third class touches the plane \(E_0\). The common tangent planes of any two surfaces of the net envelop a developable of the fourth class, which is touched by a one-parameter family of surfaces of the net, the \emph{range of surfaces} determined by those two. Each such range of surfaces contains four conics. The only developables of the fourth class in the net that split are the 28 developables (\(G_{\alpha\beta}\), \(D_{\alpha\beta}\)). (\emph{Sturm}, loc. cit., p. 224.)

Now that \emph{Hesse}'s description has been modified in this way and made accessible to geometric intuition, it is easy to see how it relates to the investigations of \emph{Aronhold} (Berliner Monatsber. 1864, p. 499): Any plane \(E\) cuts a developable of the fourth class in this net in a curve \(K\) of the fourth class that touches the eight lines in which \(E\) meets the eight base planes \(E_{\alpha}\). If \(E\) is a tangent plane of the developable, then \(K\) reduces to a curve of the third class. If, finally, \(E\) is one of the eight base planes, say \(E_0\), the curve \(K\) of the third class has only seven fixed tangents left, namely the lines \(G_{0\alpha}\). Among the tangents of \(K\), the line \(T\) along which the developable in question touches \(E_0\) is \NFolio{F32}{277}of particular interest. If we put the line \(T\) and the curve \(K\) in correspondence, then to each line \(T\) of the plane \(E_0\) there corresponds a curve \(K\) of the third class that touches the seven fixed lines \(G_{0\alpha}\) and the line \(T\), and to each curve of the third class in the net of curves with the seven base tangents \(G_{0\alpha}\) there corresponds a particular one of its tangents \(T\). Among the curves of this net there are 21 that split into the point at which two of the seven base tangents \(G_{0\alpha}\) and \(G_{0\beta}\) meet and the conic that touches the other five. They are the sections of the split developables (\(G_{\alpha\beta}\), \(D_{\alpha\beta}\)) by the plane \(E_0\). The 21 lines \(T\) corresponding to these split curves \(K\) are the 21 bitangents of the curve \(F_4\) determined by the seven given bitangents \(G_{0\alpha}\). \emph{Thus Aronhold's figure is the section of the Hesse-Sturm figure by one of its eight base planes.}

But as Mr. \emph{Godt} first observed (\emph{Doctoral dissertation: Ueber den Connex erster Ordnung und zweiter Klasse \textup{[On the Connex of Order One and Class Two]}, Göttingen 1873, cf. Clebsch-Lindemann, Vorlesungen über Geometrie \textup{[Lectures on Geometry]}, part 7, section VII}), \emph{Aronhold}'s theory can be simplified by basing it on the following theorem:

I. \emph{If seven straight lines are given in a plane, then through each point there passes one and only one pair of straight lines that, together with the seven given lines, form the common tangents to two curves of the third class.}

\emph{Aronhold} starts from the fact that, given seven lines, any eighth line determines a range of curves of the third class that share a ninth tangent as well. He calls these two tangents the \emph{last pair of tangents} of the range, and their point of intersection its \emph{vertex}. He defines the line \(T\) corresponding to a curve \(K\) of the net as the locus of the vertices of the last pairs of tangents that touch the curve \(K\). But he does not mention that each point of the plane is the vertex of only \emph{one} such pair of tangents, and throughout his geometric and analytic developments he uses only the correspondence between the lines \(T\) and the curves \(K\), not the simpler correspondence between the last pairs of tangents and their vertices. Now the geometric theorems we reach in this way go little beyond \emph{Aronhold}'s results, but, as I will show below, this change makes the analytic \NFolio{F32}{278}developments far simpler and more symmetric. Before I turn to that, however, I will explain how to simplify the \emph{Hesse-Sturm} description in much the same way as Mr. \emph{Godt} simplified \emph{Aronhold}'s theory.

\Head{\SecMark{F32-s1}{§ 1. Geometric derivation of the relations among the 28 bitangents}§ 1.}
\Head{Geometric derivation of the relations among the 28 bitangents.}
Call the eight points\Fn{Eight such points are always the points of intersection of three surfaces of degree two, as we see by considering the polar figure of the net with respect to that surface.} \(P_0\), \(\ldots\) \(P_7\) at which a particular surface of the second class in a net touches the eight base planes \(E_0\), \(\ldots\) \(E_7\) \emph{corresponding} points. Then any two of the eight planes are related by a collineation, so that the points of a line in one base plane correspond to the points of a line in every other base plane. In particular, the line \(G_{\alpha\beta}\) in the plane \(E_{\alpha}\), along which \(E_{\alpha}\) is cut by \(E_{\beta}\), corresponds to the same line in the plane \(E_{\beta}\). The 28 lines \(G^{(0)}_{\alpha\beta}\) in the plane \(E_0\) that correspond to the 28 lines of intersection \(G_{\alpha\beta}\) are the 28 bitangents of the curve of order four \(C_0\), which is already completely determined by the condition that it have the seven lines \(G_{01}\), \(\ldots\) \(G_{07}\) as seven bitangents of which any three are \emph{azygetic}. (I call three bitangents \emph{azygetic} if their six points of contact do not lie on a conic. Cf. this Journal, vol. 96, p. 85.) Since the points of the line \(G_{\alpha\beta}\) in the plane \(E_{\alpha}\) correspond projectively to the points of the same line in the plane \(E_{\beta}\), there are two points on it, \(P_{\alpha\beta}\) and \(Q_{\alpha\beta}\), that correspond to themselves. The points corresponding to them in the plane \(E_0\) are the points of contact of the bitangent \(G^{(0)}_{\alpha\beta}\) with the curve of order four \(C_0\).

These theorems are easy to prove geometrically. Nine tangent planes determine a surface of the second class. If three of them coincide, we get the theorem:

II. \emph{A surface of the second class is in general completely determined if we are given seven of its tangent planes and the point at which it touches one of them.}

A surface of a net with the eight base planes \(E_0\), \(\ldots\) \(E_7\) is therefore completely determined by the condition that it touch the plane \(E_0\) at an arbitrarily chosen point \(P_0\) of that plane. Thus any one \NFolio{F32}{279}of the eight points \(P_{\alpha}\) at which a surface of the net touches the eight planes \(E_{\alpha}\) uniquely determines the others.

A net of surfaces contains infinitely many ranges of surfaces. The common tangent planes of the surfaces of a range envelop a developable of the fourth class. The surfaces of the range touch each of these planes \(E\) at the points of a line, namely the line along which \(E\) touches the developable. In particular, the surfaces of a range contained in the net therefore touch each of the eight base planes \(E_{\alpha}\) at the points of a line. Conversely, all the surfaces of the net that touch \(E_{\alpha}\) at the points of a line form a range, since two of its points determine the line and two of its surfaces determine the range. Consequently, the surfaces of the net that touch one of the eight base planes at the points of a line touch every other base plane at the points of a line as well. Thus if the point \(P_{\alpha}\) traces a line in the plane \(E_{\alpha}\), the corresponding point \(P_{\beta}\) traces a line in the plane \(E_{\beta}\). The way we have defined the correspondence of their points therefore relates the eight base planes by collineations. (Cf. \emph{Reye}, \emph{Geom. d. Lage} \textup{[Geometry of Position]}, 2nd \emph{ed., part II}, p. 230.)

If a surface of the net touches the plane \(E_{\alpha}\) at a point \(P_{\alpha}\) on the line \(G_{\alpha\beta}\), then three tangent planes to the surface pass through this line: the plane \(E_{\beta}\) and the plane \(E_{\alpha}\), counted twice. Hence the line \(G_{\alpha\beta}\) lies on the surface, and every plane through \(G_{\alpha\beta}\) touches the surface at a point of \(G_{\alpha\beta}\). In particular, the point \(P_{\beta}\) at which the surface touches the plane \(E_{\beta}\) therefore lies on the line \(G_{\alpha\beta}\). In the two projectively related ranges of points, which thus lie on the same carrier \(G_{\alpha\beta}\), let \(P_{\alpha\beta}\) and \(Q_{\alpha\beta}\) be the points that correspond to themselves. The surface of the net that touches the plane \(E_{\alpha}\) at \(P_{\alpha\beta}\) then also touches the plane \(E_{\beta}\) at the same point. But a surface of the second class that has two distinct tangent planes at a point \(P_{\alpha\beta}\) is a conic that touches the line of intersection \(G_{\alpha\beta}\) of the two planes. Conversely, if a conic that is a surface of the second class of the given net touches the plane \(E_{\alpha}\) at a point \(P_{\alpha}\) on the line \(G_{\alpha\beta}\), then it also touches the plane \(E_{\beta}\) at that point. For if it touched it at another point \(P_{\beta}\), it would have three points in common with the plane \(E_{\beta}\), namely \NFolio{F32}{280}the point \(P_{\alpha}\) and the point \(P_{\beta}\) counted twice, and so would have to lie entirely in \(E_{\beta}\). In general, however, no conic of the net lies in this plane. It would have to touch the seven base planes \(E_{\lambda}\) distinct from \(E_{\beta}\), and thus have the seven lines \(G_{\lambda\beta}\) as tangents. But since seven of the eight planes can be chosen arbitrarily, in general six of the lines \(G_{\lambda\beta}\) do not touch a conic.

If \(G_{\alpha}\) is any line in the plane \(E_{\alpha}\), the surfaces of the net that touch \(E_{\alpha}\) at the points of \(G_{\alpha}\) form a range. There are four conics in it, so there are four points on \(G_{\alpha}\) at which conics of the net touch \(G_{\alpha}\). The points of contact of all the conics of the net with the plane \(E_{\alpha}\) therefore form a curve of order four \(C_{\alpha}\). By the preceding argument, it has the seven lines \(G_{\alpha\lambda}\) as bitangents, and \(G_{\alpha\lambda}\) touches it at the points \(P_{\alpha\lambda}\) and \(Q_{\alpha\lambda}\).

Since the eight curves \(C_{\alpha}\) are projectively related, every bitangent of the curve \(C_{\alpha}\) corresponds to a bitangent of the curve \(C_{\beta}\). In particular, the two curves \(C_{\alpha}\) and \(C_{\beta}\) have the bitangent \(G_{\alpha\beta}\) in common, and it touches them at the same points \(P_{\alpha\beta}\) and \(Q_{\alpha\beta}\). If the line \(G_{\alpha\beta}\) in the plane \(E_{\alpha}\) (or \(E_{\beta}\)) corresponds to the line \(G^{(\gamma)}_{\alpha\beta}\) in the plane \(E_{\gamma}\), then the seven lines \(G_{0\alpha}\) (\(\alpha = 1, \ldots 7\)) and the 21 lines \(G^{(0)}_{\alpha\beta}\) (\(\alpha,\penalty300  \beta = 1,\penalty300  \ldots 7\)) are the 28 bitangents of the curve \(C_0\). We can also state this result as follows:

III. \emph{All surfaces of the net that contain the line \(G_{\alpha\beta}\) touch the plane \(E_{\gamma}\) at the points of the bitangent \(G^{(\gamma)}_{\alpha\beta}\).}

A surface of the net that passes through the point of intersection \(P_{\alpha\beta\gamma}\) of the three planes \(E_{\alpha}\), \(E_{\beta}\), \(E_{\gamma}\) must contain one of the three lines \(G_{\beta\gamma}\), \(G_{\gamma\alpha}\), \(G_{\alpha\beta}\). For the tangent cone drawn from \(P_{\alpha\beta\gamma}\) to the surface splits into two pencils of planes whose axes are the two lines on the surface through that point. Since \(E_{\alpha}\), \(E_{\beta}\), \(E_{\gamma}\) are tangent planes to this cone, two of these planes, say \(E_{\alpha}\) and \(E_{\beta}\), belong to one of the two pencils of planes (and the third to the other). Thus their line of intersection \(G_{\alpha\beta}\) is a line on the surface. This gives:

IV. \emph{All surfaces of the net that pass through the point of intersection of the base planes \(E_{\alpha}\), \(E_{\beta}\), \(E_{\gamma}\) touch the plane \(E_{\lambda}\) at the points of the three bitangents \(G^{(\lambda)}_{\beta\gamma}\), \(G^{(\lambda)}_{\gamma\alpha}\), \(G^{(\lambda)}_{\alpha\beta}\).}

\NFolio{F32}{281}More generally, if \(P\) is an arbitrary point of space, the points at which the surfaces of the net through \(P\) touch the plane \(E_0\) form a curve of order three that touches the curve \(C_0\) at six points not lying on a conic. And the twelve points of contact of two such contact curves of order three, corresponding to the points \(P\) and \(Q\), lie on a curve of order three, the locus of the points of contact of those surfaces of the net for which \(P\) and \(Q\) are harmonic poles\Fn{If the surface is a conic, the condition that \(P\) and \(Q\) be harmonic poles reduces to the condition that one of the two points lie in the plane of the conic. The planes of six conics pass through \(P\), and likewise through \(Q\). The points \(P\) and \(Q\) are harmonic poles with respect to these twelve surfaces that degenerate into conics.}. For the curve of order three corresponding to a point \(P\) to have a double point, it is necessary and sufficient that \(P\) lie either in one of the eight base planes or on a certain surface of order eight, the singularity surface of the line complex of degree three formed by the lines of all the surfaces of the net\Fn{According to a statement of \emph{Cayley} (\emph{Salmon}, Geom. of three dim. ed. 3, p. 188, note), the discriminant of the function denoted by \(H(x, y)\) in \Go{en-F32-s7}{§ 7}, of degree three in \(x'\), \(x''\), \(x'''\), is equal to \(AB^2\), where \(A\) and \(B\) are polynomials of degree eight in \(y^{(0)}\), \(y'\), \(y''\), \(y'''\), and \(A = 0\) is the product of the equations of the eight base planes, while \(B = 0\) is the equation of the singularity surface mentioned above.}. To a point \(P\) in the plane \(E_0\) there corresponds a contact curve of order three that has \(P\) as a double point. If \(P\) and \(Q\) are two points of the plane \(E_0\), the twelve points of contact of the two curves of order three corresponding to them lie on a curve of order three that also passes through the two points \(P\) and \(Q\). If we draw an arbitrary curve of order three through the six points of contact of one of these special contact curves of order three (corresponding to a point in the plane \(E_0\)) and through its double point, it meets the curve \(C_0\) at six further points, at which that curve is again touched by a particular contact curve of this special system.

Whereas in \emph{Hesse}'s theory all possible contact curves of order three (of one of the 36 systems) occur (in one-to-one correspondence with the points of space), Mr. \emph{Godt}'s description uses only the special contact curves just mentioned (the ones corresponding to the points of the plane \(E_0\)). By Theorem I, \NFolio{F32}{282}to each point \(P\) of the plane \(E_0\) there corresponds a pair of straight lines that meet at \(P\). They are the lines of intersection of \(E_0\) with the surface of the net that touches \(E_0\) at \(P\). Hence Theorem II plays the same part in the description above as Theorem I does in Mr. \emph{Godt}'s theory, and this description stands in the same relation to Mr. \emph{Godt}'s as the Hesse-Sturm theory does to \emph{Aronhold}'s.

\Head{\SecMark{F32-s2}{§ 2. On the last pair of tangents whose vertex is a given point}§ 2.}
\Head{On the last pair of tangents whose vertex is a given point.}
With respect to a given coordinate triangle, I denote the coordinates of a point \(x\) by \(x'\), \(x''\), \(x'''\) and those of a line \(u\) by \(u'\), \(u''\), \(u'''\). Suppose seven (projectively independent) straight lines are given, the \(\lambda\)\textsuperscript{th} of which, \(a_{\lambda}\), has coordinates \(a'_{\lambda}\), \(a''_{\lambda}\), \(a'''_{\lambda}\). I define seven constants \(g_1\), \(\ldots\) \(g_7\) by the identity
\[|r_{\lambda}, a'^2_{\lambda}, a''^2_{\lambda}, a'''^2_{\lambda}, a''_{\lambda}a'''_{\lambda}, a'''_{\lambda}a'_{\lambda}, a'_{\lambda}a''_{\lambda}| = \sum g_{\lambda}r_{\lambda},\]
in which \(r_1\), \(\ldots\) \(r_7\) are arbitrary quantities, and the left side denotes the determinant of order seven whose rows we get from the one written down by setting \(\lambda = 1,\penalty300  2,\penalty300  \ldots 7\). If we write \(f(a)\) for a homogeneous function \(f(a',\penalty300  a'',\penalty300  a''')\) of the variables \(a'\), \(a''\), \(a'''\), the ratios of the quantities \(g_{\lambda}\) are completely determined by the condition that for \emph{every} homogeneous function \(f_2(a)\) of degree two, the equation\FA{q-F32-2-1}
\[\sum g_{\lambda}f_2(a_{\lambda}) = 0\tag{1.}\]
holds. In what follows I denote the determinant formed from the coordinates of three lines \(a\), \(b\), \(c\) as follows:
\[(a, b, c) = \begin{vmatrix} a' & a'' & a''' \\ b' & b'' & b''' \\ c' & c'' & c''' \end{vmatrix}.\]
If we then set
\[f_{\alpha\beta\gamma} = (a_{\alpha}, a_{\beta}, a_{\gamma}),\]
we have\FA{q-F32-2-2}
\[\varepsilon g_{\lambda} = f_{\alpha\beta\gamma}f_{\alpha\beta'\gamma'}f_{\alpha'\beta\gamma'}f_{\alpha'\beta'\gamma} - f_{\alpha'\beta'\gamma'}f_{\alpha'\beta\gamma}f_{\alpha\beta'\gamma}f_{\alpha\beta\gamma'}, \tag{2.}\]
where \(\varepsilon = +1\) or \(-1\) according as \(\alpha,\penalty300  \alpha',\penalty300  \beta,\penalty300  \beta',\penalty300  \gamma,\penalty300  \gamma',\penalty300  \lambda\) is an even or an odd permutation of the numbers 1, 2, \(\ldots\) 7.

If \(a_8\) and \(a_9\) are two further straight lines, then the necessary and sufficient condition for there to be infinitely many curves \NFolio{F32}{283}of the third class having the nine lines \(a_{\nu}\) as tangents is that it be possible to choose nine quantities \(k_{\nu}\) so that for \emph{every} homogeneous function \(f_3(a)\) of degree three, the equation\FA{q-F32-2-3}
\[\sum k_{\nu}f_3(a_{\nu}) = 0 \qquad (\nu = 1, \ldots 9)\tag{3.}\]
holds. If in this equation we set \(f_3(a) = (x'a' + x''a'' + x'''a''')f_2(a)\), where \(f_2(a)\) is a function of degree two and\FA{q-F32-2-4}
\[x' = a''_8a'''_9 - a'''_8a''_9, \quad x'' = a'''_8a'_9 - a'_8a'''_9, \quad x''' = a'_8a''_9 - a''_8a'_9\tag{4.}\]
are the coordinates of the point of intersection of the lines \(a_8\) and \(a_9\), we get
\[\sum\nolimits_1^7 k_{\lambda}x_{\lambda}f_2(a_{\lambda}) = 0,\]
where
\[a'_{\lambda}x' + a''_{\lambda}x'' + a'''_{\lambda}x''' = x_{\lambda}.\tag{5.}\]
Equation \Go{en-q-F32-2-1}{(1.)} thus shows that the seven quantities \(k_{\lambda}x_{\lambda}\) are in the same ratios as the quantities \(g_{\lambda}\). I therefore set
\[k_{\lambda} = -\frac{g_{\lambda}}{x_{\lambda}} \qquad (\lambda = 1, \ldots 7).\]
If \(y'\), \(y''\), \(y'''\) are the coordinates of an arbitrary point \(y\), if
\[a'_{\lambda}y' + a''_{\lambda}y'' + a'''_{\lambda}y''' = y_{\lambda}, \tag{6.}\]
and if in equation \Go{en-q-F32-2-3}{(3.)} we set \(f_3(a) = (y'a' + y''a'' + y'''a''')f_2(a)\), we get\FA{q-F32-2-7}
\[\sum\frac{g_{\lambda}y_{\lambda}}{x_{\lambda}}f_2(a_{\lambda}) = k_8y_8f_2(a_8) + k_9y_9f_2(a_9). \tag{7.}\]
Let \(h(y',\penalty300  y'',\penalty300  y''')\) be an arbitrary homogeneous function of degree two, and let
\[h_{\varkappa\lambda} = h_{\lambda\varkappa} = h(a''_{\varkappa}a'''_{\lambda} - a'''_{\varkappa}a''_{\lambda}, a'''_{\varkappa}a'_{\lambda} - a'_{\varkappa}a'''_{\lambda}, a'_{\varkappa}a''_{\lambda} - a''_{\varkappa}a'_{\lambda}). \tag{8.}\]
Then by equation \Go{en-q-F32-2-7}{(7.)} we have
\[\sum\limits_{\lambda}h_{\varkappa\lambda}\frac{g_{\lambda}y_{\lambda}}{x_{\lambda}} = k_8y_8h_{\varkappa 8} + k_9y_9h_{\varkappa 9},\]
and hence
\[\sum\limits_{\varkappa,\lambda}h_{\varkappa\lambda}\frac{g_{\varkappa}y_{\varkappa}}{x_{\varkappa}}\frac{g_{\lambda}y_{\lambda}}{x_{\lambda}} = k_8y_8\sum\limits_{\varkappa}\frac{g_{\varkappa}y_{\varkappa}}{x_{\varkappa}}h_{\varkappa 8} + k_9y_9\sum\limits_{\varkappa}\frac{g_{\varkappa}y_{\varkappa}}{x_{\varkappa}}h_{\varkappa 9}.\]
But by the same equation, since \(h_{88} = h_{99} = 0\) and, by \Go{en-q-F32-2-4}{(4.)}, \(h_{89} = h(x)\), we have
\[\sum\limits_{\varkappa}\frac{g_{\varkappa}y_{\varkappa}}{x_{\varkappa}}h_{\varkappa 8} = k_9y_9h(x), \quad \sum\limits_{\varkappa}\frac{g_{\varkappa}y_{\varkappa}}{x_{\varkappa}}h_{\varkappa 9} = k_8y_8h(x),\]
and consequently
\[\sum\limits_{\varkappa,\lambda}h_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}y_{\varkappa}y_{\lambda}}{x_{\varkappa}x_{\lambda}} = 2k_8k_9y_8y_9h(x).\]
\NFolio{F32}{284}Thus if we set\FA{q-F32-2-9}
\[\sum\limits_{\varkappa,\lambda}{}_1^7 h_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}y_{\varkappa}y_{\lambda}}{x_{\varkappa}x_{\lambda}} = -\frac{2L(x, y)h(x)}{\prod(x_{\lambda})}, \tag{9.}\]
the homogeneous polynomial \(L(x, y)\) of degree two in the variables \(y'\), \(y''\), \(y'''\) is equal to \(y_8y_9\) up to a constant factor, and \(L(x, y) = 0\) is the equation of the two lines through the point \(x\) that, together with the lines \(a_1\), \(\ldots\) \(a_7\), are the common tangents to two curves of the third class.

\Head{\SecMark{F32-s3}{§ 3. Every point is the vertex of a last pair of tangents}§ 3.}
\Head{Every point is the vertex of a last pair of tangents.}
If \(L(x, y)\), as a function of the coordinates of the two \emph{arbitrary} points \(x\) and \(y\), is now defined by formula \Go{en-q-F32-2-9}{(9.)} of \Go{en-F32-s2}{§ 2}, then conversely we must show that, for an arbitrary given point \(x\), the equation \(L(x, y) = 0\) represents two straight lines that meet at \(x\) and, together with the given lines \(a_1\), \(\ldots\) \(a_7\), form the common tangents to two curves of the third class. I first claim that \(L(x, y)\) is independent of the choice of \(h(x)\) and that it is a \emph{polynomial} of degree three in the coordinates of \(x\). To prove this I take for \(h(x)\) the product of two linear functions\FA{q-F32-3-1}
\[\sum\limits_{\nu}{}_1^3 a^{(\nu)}x^{(\nu)} = f(x), \quad \sum\limits_{\nu}{}_1^3 b^{(\nu)}x^{(\nu)} = g(x). \tag{1.}\]
If we set\FA{q-F32-3-2}
\[f_{\varkappa\lambda} = (a, a_{\varkappa}, a_{\lambda}), \quad g_{\varkappa\lambda} = (b, a_{\varkappa}, a_{\lambda}), \tag{2.}\]
I will first show that the expression
\[(\prod\limits_{\lambda}x_{\lambda})\sum\limits_{\varkappa,\lambda}f_{\varkappa\lambda}g_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}y_{\varkappa}y_{\lambda}}{x_{\varkappa}x_{\lambda}} = M\]
is divisible by \(f(x)\) as a function of the quantities \(a\) and \(x\). If \(z\) and \(t\) are arbitrary points, and we set
\[\sum\limits_{\nu}a^{(\nu)}_{\lambda}z^{(\nu)} = z_{\lambda}, \quad \sum\limits_{\nu}a^{(\nu)}_{\lambda}t^{(\nu)} = t_{\lambda},\]
then
\[\begin{gathered} \begin{vmatrix} a' & a'' & a''' \\ a'_{\varkappa} & a''_{\varkappa} & a'''_{\varkappa} \\ a'_{\lambda} & a''_{\lambda} & a'''_{\lambda} \end{vmatrix} \begin{vmatrix} x' & x'' & x''' \\ z' & z'' & z''' \\ t' & t'' & t''' \end{vmatrix} = \begin{vmatrix} f(x) & x_{\varkappa} & x_{\lambda} \\ f(z) & z_{\varkappa} & z_{\lambda} \\ f(t) & t_{\varkappa} & t_{\lambda} \end{vmatrix} \\ = f(x)(z_{\varkappa}t_{\lambda} - z_{\lambda}t_{\varkappa}) + x_{\varkappa}(z_{\lambda}f(t) - t_{\lambda}f(z)) + x_{\lambda}(t_{\varkappa}f(z) - z_{\varkappa}f(t)), \end{gathered}\]
\NFolio{F32}{285}and hence
\[\begin{aligned} \frac{(x, z, t)M}{\prod(x_{\lambda})} = f(x)&\sum\limits_{\varkappa,\lambda}(z_{\varkappa}t_{\lambda} - z_{\lambda}t_{\varkappa})g_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}y_{\varkappa}y_{\lambda}}{x_{\varkappa}x_{\lambda}} \\ + &\sum\limits_{\lambda}\frac{g_{\lambda}y_{\lambda}}{x_{\lambda}}(z_{\lambda}f(t) - t_{\lambda}f(z))(\sum\limits_{\varkappa}g_{\varkappa}g_{\varkappa\lambda}y_{\varkappa}) \\ + &\sum\limits_{\varkappa}\frac{g_{\varkappa}y_{\varkappa}}{x_{\varkappa}}(t_{\varkappa}f(z) - z_{\varkappa}f(t))(\sum\limits_{\lambda}g_{\lambda}g_{\varkappa\lambda}y_{\lambda}). \end{aligned}\]
But the second and third terms on the right side of this equation vanish because, by formula \Go{en-q-F32-2-1}{(1.)} of \Go{en-F32-s2}{§ 2},
\[\sum\limits_{\varkappa}g_{\varkappa}g_{\varkappa\lambda}y_{\varkappa} = 0, \quad \sum\limits_{\lambda}g_{\lambda}g_{\varkappa\lambda}y_{\lambda} = 0,\]
so the equation shows that \(M\) is divisible by \(f(x)\). Likewise, \(M\) is divisible by \(g(x)\). If, then, we set\FA{q-F32-3-3}
\[(\prod\limits_{\lambda}x_{\lambda})\sum\limits_{\varkappa,\lambda}f_{\varkappa\lambda}g_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}y_{\varkappa}y_{\lambda}}{x_{\varkappa}x_{\lambda}} = -2L(x, y)f(x)g(x), \tag{3.}\]
\(L\) is a \emph{polynomial} of degree three in \(x'\), \(x''\), \(x'''\) and is independent of the indeterminates \(a'\), \(a''\), \(a'''\), \(b'\), \(b''\), \(b'''\). Expanding in these last quantities thus splits equation \Go{en-q-F32-3-3}{(3.)} into six equations. If we multiply these by arbitrary constants and add them, we get equation \Go{en-q-F32-2-9}{(9.)} of \Go{en-F32-s2}{§ 2}. As a function of the coordinates of each of the seven given lines, \(L(x, y)\) is a polynomial of degree five.

The symmetric bilinear function
\[\sum\limits_{\varkappa,\lambda}h_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}y_{\varkappa}z_{\lambda}}{x_{\varkappa}x_{\lambda}} = -\frac{2L(x; y, z)h(x)}{\prod(x_{\lambda})}\tag{4.}\]
of the two variable points \(y\) and \(z\) becomes, for \(y = x\),
\[\sum\limits_{\lambda}\frac{g_{\lambda}z_{\lambda}}{x_{\lambda}}(\sum\limits_{\varkappa}g_{\varkappa}h_{\varkappa\lambda}),\]
and this expression vanishes because, by \Go{en-q-F32-2-1}{(1.)} of \Go{en-F32-s2}{§ 2}, \(\sum\limits_{\varkappa}g_{\varkappa}h_{\varkappa\lambda} = 0\). Thus the quadratic function \(L(x, y)\) of the point \(y\) defined by equation \Go{en-q-F32-2-9}{(9.)} of \Go{en-F32-s2}{§ 2} vanishes to second order for \(y = x\). Hence \(L\) is a polynomial of degree two in the determinants\FA{q-F32-3-5}
\[x''y''' - x'''y'' = tu', \quad x'''y' - x'y''' = tu'', \quad x'y'' - x''y' = tu''', \tag{5.}\]
with coefficients that are linear functions of \(x\):
\[L(x, y) = t^2(V'x' + V''x'' + V'''x'''),\]
\NFolio{F32}{286}where \(V'\), \(V''\), \(V'''\) are quadratic functions of \(u\). They are not completely determined, but may be replaced by \(V' + wu'\), \(V'' + wu''\), \(V''' + wu'''\), where \(w\) is an arbitrary linear function of \(u\). By contrast,
\[X' = u''V''' - u'''V'', \quad X'' = u'''V' - u'V''', \quad X''' = u'V'' - u''V'\]
are completely determined cubic functions of \(u\), and are related by the identity\FA{q-F32-3-6}
\[u'X' + u''X'' + u'''X''' = 0.\tag{6.}\]
To satisfy equations \Go{en-q-F32-3-5}{(5.)} we set\FA{q-F32-3-7}
\[x' = a''u''' - a'''u'', \quad x'' = a'''u' - a'u''', \quad x''' = a'u'' - a''u', \tag{7.}\]
and\FA{q-F32-3-8}
\[y' = b''u''' - b'''u'', \quad y'' = b'''u' - b'u''', \quad y''' = b'u'' - b''u',\tag{8.}\]
where \(a\) and \(b\) are arbitrary quantities, and denote the determinant \((a,\penalty300  b,\penalty300  u)\) by \(t\). Hence\FA{q-F32-3-9}
\[L(a''u''' - a'''u'', \ldots; b''u''' - b'''u'', \ldots) = (a, b, u)^2(a'X' + a''X'' + a'''X'''). \tag{9.}\]
By formula \Go{en-q-F32-2-9}{(9.)} of \Go{en-F32-s2}{§ 2}, \(L(x, y)\) vanishes when \(x_{\lambda} = y_{\lambda} = 0\). Thus each of the seven values \(u = a_{\lambda}\) satisfies the equation\FA{q-F32-3-10}
\[a'X' + a''X'' + a'''X''' = 0.\tag{10.}\]
By identity \Go{en-q-F32-3-6}{(6.)}, \(u = a\) satisfies it too.

The three functions \(X'\), \(X''\), \(X'''\) are linearly independent. Otherwise we could choose \(a\) so that equation \Go{en-q-F32-3-10}{(10.)} held for all values of \(u\). Then, by equation \Go{en-q-F32-3-9}{(9.)}, \(L(x, y) = 0\) for arbitrary \(y\) whenever \(x\) satisfies the equation \(f(x) = \sum a^{(\nu)}x^{(\nu)} = 0\). Thus \(L(x, y)\) would be divisible by \(f(x)\). Now since \(L(x, y)\) vanishes to second order for \(y = x\), the quotient would have to be expressible as a polynomial of degree two in the determinants \Go{en-q-F32-3-5}{(5.)}, and would therefore equal \(t^2V\), where \(V\) is a quadratic function of \(u\). Thus we would have \(V^{(\nu)} = a^{(\nu)}V\), and so \(X' = (a'''u'' - a''u''')V, \ldots\). Now the three functions \(X^{(\nu)}\) vanish for the seven values \(u = a_{\lambda}\), so the conic \(V = 0\) would have to touch at least six of the lines \(a_{\lambda}\) (since \(a\) might coincide with one of the lines \(a_{\lambda}\)). But I have assumed that the seven given lines are projectively independent.

Now if \(x\) is an arbitrary point, the equation \(L(x, y) = 0\) represents two straight lines, which I will call the pair of lines corresponding to the point \(x\). \NFolio{F32}{287}If \(u\) is one of them (thus the line joining the fixed point \(x\) to the variable point \(y\)), and \(a\) is any line through \(x\) and \(b\) any line through \(y\), then we can put \(x\) and \(y\) in the forms \Go{en-q-F32-3-7}{(7.)} and \Go{en-q-F32-3-8}{(8.)}, and hence equation \(L(x, y) = 0\) implies equation \Go{en-q-F32-3-10}{(10.)}. Thus each of the two lines represented by the equation \(L(x, y) = 0\) touches all the curves of the third class represented by \Go{en-q-F32-3-10}{(10.)} as \(a\) runs through all lines through \(x\). Since all these curves also touch the seven given lines, we have shown that, for an arbitrary value of \(x\), the equation \(L(x, y) = 0\) represents two straight lines that, together with the seven given lines, touch infinitely many curves of the third class.

If in the identity \Go{en-q-F32-3-9}{(9.)}, or
\[L(a''u''' - a'''u'', \ldots; b''u''' - b'''u'', \ldots) = (a, b, u)^2(a, u, V),\]
we substitute the functions \(V'\), \(V''\), \(V'''\) for the arbitrary quantities \(a'\), \(a''\), \(a'''\), we get
\[L(X; b''u''' - b'''u'', \ldots) = 0.\]
Thus the function \(L(X, y)\) vanishes whenever \(\sum u^{(\nu)}y^{(\nu)} = 0\), and so is divisible by \(\sum u^{(\nu)}y^{(\nu)}\):\FA{q-F32-3-11}
\[L(X, y) = g_0(u'y' + u''y'' + u'''y''')(U'y' + U''y'' + U'''y'''), \tag{11.}\]
where \(g_0\) is a constant and \(U'\), \(U''\), \(U'''\) are polynomials of degree eight in \(u\). Thus if \(u\) is one of the two lines represented by the equation \(L(x, y) = 0\), the coordinates of the other, \(U\), can be expressed as polynomials of degree eight in the coordinates of the first. (\emph{Geiser}, this Journal, vol. 67, p. 80.) By equation \Go{en-q-F32-3-11}{(11.)}, the point \(x\) where the one line \(u\) is met by the other is determined by the formula
\[\frac{x'}{X'} = \frac{x''}{X''} = \frac{x'''}{X'''}.\]
The two lines \(u\) and \(U\) corresponding to the point \(x\) are the two solutions, distinct from \(a_1\), \(\ldots\) \(a_7\), of the equations
\[\frac{X'}{x'} = \frac{X''}{x''} = \frac{X'''}{x'''}.\]
When not only their ratios are in question, the coordinates of the point of intersection of the two lines \(a_{\alpha}\) and \(a_{\beta}\) are to mean the determinants\NFolio{F32}{288}\FA{q-F32-3-12}
\[a''_{\alpha}a'''_{\beta} - a'''_{\alpha}a''_{\beta}, \quad a'''_{\alpha}a'_{\beta} - a'_{\alpha}a'''_{\beta}, \quad a'_{\alpha}a''_{\beta} - a''_{\alpha}a'_{\beta},\tag{12.}\]
which change sign if we interchange \(\alpha\) and \(\beta\). If we substitute these values for \(x'\), \(x''\), \(x'''\) in \(L(x, y)\), we get, by \Go{en-q-F32-2-9}{(9.)} of \Go{en-F32-s2}{§ 2},\FA{q-F32-3-13}
\[L(x, y) = [\alpha, \beta, \alpha\beta]y_{\alpha}y_{\beta}, \tag{13.}\]
provided we set, for short,
\[[\alpha, \beta, \alpha\beta] = -g_{\alpha}g_{\beta}\sideset{}{'}\prod\limits_{\lambda}(f_{\alpha\beta\lambda}),\tag{14.}\]
where \(\lambda\) runs through the five indices other than \(\alpha\) and \(\beta\).

Since \(L(x, y)\) vanishes to second order for \(y = x\), we have\FA{q-F32-3-15}
\[L(x; y, z)^2 - L(x, y)L(x, z) = \frac{1}{4}(x, y, z)^2F(x), \tag{15.}\]
where \(F(x)\) is a polynomial of degree four in \(x\). At the point of intersection \Go{en-q-F32-3-12}{(12.)} of the two lines \(a_{\alpha}\) and \(a_{\beta}\), its value, by \Go{en-q-F32-3-13}{(13.)}, is\FA{q-F32-3-16}
\[[\alpha, \beta, \alpha\beta]^2. \tag{16.}\]
Using notation \Go{en-q-F32-3-1}{(1.)} and \Go{en-q-F32-3-2}{(2.)}, then, the expression
\[V = F(x)f(x) + \frac{1}{2}\prod\limits_{\lambda}(x_{\lambda})\left(\sum\limits_{\varkappa,\lambda}f_{\varkappa\lambda}[\varkappa, \lambda, \varkappa\lambda]\frac{g_{\varkappa}g_{\lambda}}{x_{\varkappa}x_{\lambda}}\right)\]
has value zero at the point of intersection of \(a_{\alpha}\) and \(a_{\beta}\). Hence the curve of degree five \(V = 0\) has in common with the line \(a_1\) the six points at which that line is met by the lines \(a_2\), \(\ldots\) \(a_7\), and so \(V\) is divisible by \(x_1\), and likewise by \(x_2\), \(\ldots\) \(x_7\). But the function \(V\) is only of degree five, so it vanishes identically, and hence\FA{q-F32-3-17}
\[-\frac{2f(x)F(x)}{\prod\limits_{\lambda}(x_{\lambda})} = \sum\limits_{\varkappa,\lambda}f_{\varkappa\lambda}[\varkappa, \lambda, \varkappa\lambda]\frac{g_{\varkappa}g_{\lambda}}{x_{\varkappa}x_{\lambda}}. \tag{17.}\]
Thus the coefficients of \(F(x)\) are polynomials with integer coefficients in the coordinates of the seven given lines, of degree ten in the coordinates of each individual line.

\Head{\SecMark{F32-s4}{§ 4. Analytic representation of the 28 bitangents in terms of seven of them}§ 4.}
\Head{Analytic representation of the 28 bitangents in terms of seven of them.}
Equation \Go{en-q-F32-2-9}{(9.)} of \Go{en-F32-s2}{§ 2} shows that \(L(x, y)\) is divisible by \(x_{\alpha}\) if \(y\) satisfies the condition \(y_{\alpha} = 0\). Thus if \(y\) is the point of intersection of the two lines \(y_{\alpha} = 0\) and \(y_{\beta} = 0\), then \(L\) is divisible by \(x_{\alpha} \ldotp x_{\beta}\). The quotient is a linear function of \(x\), which I \NFolio{F32}{289}denote by
\[x_{\alpha\beta} = x_{\beta\alpha} = a'_{\alpha\beta}x' + a''_{\alpha\beta}x'' + a'''_{\alpha\beta}x'''.\tag{1.}\]
It is defined by the equation\FA{q-F32-4-2}
\[L(x; a''_{\alpha}a'''_{\beta} - a'''_{\alpha}a''_{\beta}, \ldots) = x_{\alpha}x_{\beta}x_{\alpha\beta}\tag{2.}\]
\Fn{The sign of \(x_{\alpha\beta}\) is chosen to fit equations \Go{en-q-F32-10-15}{(15.)} and \Go{en-q-F32-10-16}{(16.)} of \Go{en-F32-s10}{§ 10}, and that of \(L(x, y)\) to fit equation \Go{en-q-F32-8-16}{(16.)} of \Go{en-F32-s8}{§ 8}.}. So that this equation remains valid for \(\alpha = \beta\) as well, I set \(x_{\alpha\alpha} = 0\). By formula \Go{en-q-F32-2-9}{(9.)} of \Go{en-F32-s2}{§ 2}, we have
\[\frac{-2x_{67}h(x)}{\prod\limits_{\lambda}{}_1^5(x_{\lambda})} = \sum\limits_{\varkappa,\lambda}{}_1^5 h_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}f_{\varkappa 67}f_{\lambda 67}}{x_{\varkappa}x_{\lambda}}. \tag{3.}\]
For example, if we give up symmetry and set \(h(x) = x_4x_5\), we get\Fn{In his paper \emph{Abriss einer Theorie der Abelschen Functionen von drei Variabeln} \textup{[Outline of a Theory of Abelian Functions of Three Variables]}, Mr. \emph{Schottky} (p. 45) proves that there exists a theta function of degree three
\[\xi^2L_{11} + 2\xi\eta L_{12} + 2\xi\zeta L_{13} + \eta^2L_{22} + 2\eta\zeta L_{23} + \zeta^2L_{33}\]
that for
\[\xi = b_{\varkappa}c_{\lambda} - c_{\varkappa}b_{\lambda}, \quad \eta = c_{\varkappa}a_{\lambda} - a_{\varkappa}c_{\lambda}, \quad \zeta = a_{\varkappa}b_{\lambda} - b_{\varkappa}a_{\lambda}\]
is equal to \(\sigma_{\varkappa}\sigma_{\lambda}\sigma_{\varkappa\lambda}\). If we replace his symbols \(\xi\), \(\eta\), \(\zeta\); \(u\), \(u'\), \(u''\); \(a_{\lambda}\), \(b_{\lambda}\), \(c_{\lambda}\) by \(y'\), \(y''\), \(y'''\); \(x'\), \(x''\), \(x'''\), \(a'_{\lambda}\), \(a''_{\lambda}\), \(a'''_{\lambda}\), formula \Go{en-q-F32-4-2}{(2.)} shows that \(L(x, y)\) is the sum of the third-order terms in the expansion of that theta function in powers of \(u\), \(u'\), \(u''\). Formula \Go{en-q-F32-4-4}{(4.)} is identical to equation (81.), derived by Mr. \emph{Schottky} on p. 35.}\FA{q-F32-4-4}
\[-x_{67} = g_2g_3f_{234}f_{235}f_{267}f_{367}x_1 + g_3g_1f_{314}f_{315}f_{367}f_{167}x_2 + g_1g_2f_{124}f_{125}f_{167}f_{267}x_3. \tag{4.}\]
Hence the coefficients of \(a_{\alpha\beta}\) are polynomials with integer coefficients in the coordinates of the seven given lines, of degree six in the coordinates of \(a_{\alpha}\) (and of \(a_{\beta}\)) and of degree five in the coordinates of each of the other five lines.

With the help of the linear functions \(x_{\alpha\beta}\), we can express the function \(L(x, y)\) in a very simple way, though not a symmetric one. (Cf. \emph{Godt}, \emph{Lindemann} loc. cit., p. 1011.) Since it vanishes to second order for \(y = x\), it can be expressed as a polynomial of degree two in the determinants
\[x_{\beta}y_{\gamma} - x_{\gamma}y_{\beta} = U_{\alpha}, \quad x_{\gamma}y_{\alpha} - x_{\alpha}y_{\gamma} = U_{\beta}, \quad x_{\alpha}y_{\beta} - x_{\beta}y_{\alpha} = U_{\gamma}:\]
\[f^2_{\alpha\beta\gamma}L(x, y) = \sum\limits_{\mu,\nu}X_{\mu\nu}U_{\mu}U_{\nu} \qquad (\mu, \nu = \alpha, \beta, \gamma),\]
whose coefficients \(X_{\mu\nu}\) are linear functions of \(x\). Setting \(y_{\alpha} = y_{\beta} = 0\) \NFolio{F32}{290}gives
\[x_{\alpha}x_{\beta}x_{\alpha\beta} = X_{\alpha\alpha}x^2_{\beta} + X_{\beta\beta}x^2_{\alpha} - 2X_{\alpha\beta}x_{\beta}x_{\alpha}.\]
Thus \(X_{\alpha\alpha}\) is divisible by \(x_{\alpha}\), \(X_{\alpha\alpha} = k_{\alpha}x_{\alpha}\), where \(k_{\alpha}\) is a constant. Similarly \(X_{\beta\beta} = k_{\beta}x_{\beta}\), \(X_{\gamma\gamma} = k_{\gamma}x_{\gamma}\), and so \(2X_{\alpha\beta} = k_{\alpha}x_{\beta} + k_{\beta}x_{\alpha} - x_{\alpha\beta}\). Hence
\[f^2_{\alpha\beta\gamma}L(x, y) = -(x_{\beta\gamma}U_{\beta}U_{\gamma} + x_{\gamma\alpha}U_{\gamma}U_{\alpha} + x_{\alpha\beta}U_{\alpha}U_{\beta}) + (\sum k_{\mu}U_{\mu})(\sum x_{\nu}U_{\nu}),\]
so, since \(\sum x_{\nu}U_{\nu} = 0\),\FA{q-F32-4-5}
\[\left\{ \begin{gathered} f^2_{\alpha\beta\gamma}L(x, y) = x_{\beta\gamma}(x_{\alpha}y_{\beta} - x_{\beta}y_{\alpha})(x_{\alpha}y_{\gamma} - x_{\gamma}y_{\alpha}) \\ + x_{\gamma\alpha}(x_{\beta}y_{\gamma} - x_{\gamma}y_{\beta})(x_{\beta}y_{\alpha} - x_{\alpha}y_{\beta}) + x_{\alpha\beta}(x_{\gamma}y_{\alpha} - x_{\alpha}y_{\gamma})(x_{\gamma}y_{\beta} - x_{\beta}y_{\gamma}). \end{gathered} \right. \tag{5.}\]
Substituting this expression in equation \Go{en-q-F32-3-15}{(15.)} of \Go{en-F32-s3}{§ 3}, we get\FA{q-F32-4-6}
\[\left\{ \begin{gathered} f^2_{\alpha\beta\gamma}F(x) = x^2_{\alpha}x^2_{\beta\gamma} + x^2_{\beta}x^2_{\gamma\alpha} + x^2_{\gamma}x^2_{\alpha\beta} - 2x_{\alpha\beta}x_{\alpha\gamma}x_{\beta}x_{\gamma} - 2x_{\beta\gamma}x_{\beta\alpha}x_{\gamma}x_{\alpha} \\ - 2x_{\gamma\alpha}x_{\gamma\beta}x_{\alpha}x_{\beta} = N(\sqrt{x_{\alpha}x_{\beta\gamma}} + \sqrt{x_{\beta}x_{\gamma\alpha}} + \sqrt{x_{\gamma}x_{\alpha\beta}}), \end{gathered} \right. \tag{6.}\]
where \(N\) denotes the norm. Thus the 21 lines \(a_{\alpha\beta}\) together with the seven lines \(a_{\alpha}\) are the 28 bitangents of the curve of order four \(F(x) = 0\). By formula \Go{en-q-F32-3-17}{(17.)} of \Go{en-F32-s3}{§ 3}, it is uniquely determined by the seven bitangents \(a_{\alpha}\), which can be chosen arbitrarily.

We can express the function \(L(x, y)\) symmetrically in terms of the functions \(x_{\alpha\beta}\) as follows. If \(k(y)\) is an arbitrary polynomial of degree three in \(y\), and \(k_{\alpha\beta}\) is its value at the point \Go{en-q-F32-3-12}{(12.)} of \Go{en-F32-s3}{§ 3}, then
\[\frac{-2L(x, y)k(y)}{\prod\limits_{\lambda}(y_{\lambda})} = \sum\limits_{\varkappa,\lambda}k_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}x_{\varkappa}x_{\lambda}x_{\varkappa\lambda}}{[\varkappa, \lambda, \varkappa\lambda]y_{\varkappa}y_{\lambda}}. \tag{7.}\]
For if we multiply the difference between the left and right sides by \(\prod(y_{\lambda})\), we get a polynomial of degree five in \(y\) that, by \Go{en-q-F32-4-2}{(2.)}, vanishes for \(y_{\alpha} = y_{\beta} = 0\) and thus vanishes identically. (Cf. the proof of formula \Go{en-q-F32-3-17}{(17.)} in \Go{en-F32-s3}{§ 3}.)

\Head{\SecMark{F32-s5}{§ 5. The determinant of three azygetic bitangents}§ 5.}
\Head{The determinant of three azygetic bitangents.}
For the sake of symmetry I also write \(x_{\alpha 0} = x_{0\alpha}\) for \(x_{\alpha}\) (\(x_{00} = 0\)). I then call three different bitangents \(a_{\varkappa\lambda}\), \(a_{\mu\nu}\), \(a_{\varrho\sigma}\) \emph{syzygetic} if the number of those indices 0, 1, 2, \(\ldots\) 7 that occur an odd number of times among the indices \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\), \(\varrho\), \(\sigma\) is equal to 0 or 4, and \emph{azygetic} if it is equal to 2 or 6. The determinant\FA{q-F32-5-1}
\[(a_{\varkappa\lambda}, a_{\mu\nu}, a_{\varrho\sigma}) = [\varkappa\lambda, \mu\nu, \varrho\sigma]\tag{1.}\]
\NFolio{F32}{291}can then, if the three bitangents considered are azygetic, be represented as a product of the determinants \(f_{\alpha\beta\gamma}\) of order three and the determinants \(g_{\alpha}\) of order six; but if they are syzygetic, it cannot be represented in this way, but only as a sum of two such products.

From formula \Go{en-q-F32-4-4}{(4.)} \Go{en-F32-s4}{§ 4} it follows that\FA{q-F32-5-2}
\[[1, 2, 67] = -g_1g_2f_{167}f_{267}f_{123}f_{124}f_{125}. \tag{2.}\]
By means of formula \Go{en-q-F32-4-4}{(4.)} \Go{en-F32-s4}{§ 4} all bitangents can be expressed by three among them, and in this way all the determinants \Go{en-q-F32-5-1}{(1.)} can be computed. If, for example, we express \(x_{12}\), \(x_{13}\), \(x_4\) by \(x_4\), \(x_5\), \(x_6\), or, what comes to the same thing, if we use the identity
\[[4, 12, 13][4, 5, 6] = [4, 12, 5][4, 13, 6] - [4, 12, 6][4, 13, 5]\]
and insert for the determinants on the right-hand side their values from formula \Go{en-q-F32-5-2}{(2.)}, we get
\[[12, 13, 4] = g^2_4g_5g_6f_{412}f_{413}f_{467}f_{475}f_{456}(-f_{135}f_{126}f_{436}f_{425} + f_{426}f_{435}f_{125}f_{136}),\]
or, because the expression in parentheses is equal to \(g_7\) by formula \Go{en-q-F32-2-2}{(2.)} \Go{en-F32-s2}{§ 2},\FA{q-F32-5-3}
\[[12, 13, 4] = \varepsilon g^2_4g_5g_6g_7f_{412}f_{413}f_{467}f_{475}f_{456}. \tag{3.}\]
The factor \(\varepsilon\) is equal to \(+1\), and it has been added (here and in what follows) only because it turns into \(-1\) when the indices 1, 2, \(\ldots\) 7 are replaced by an odd permutation of them.

Next, by means of the identity
\[[12, 13, 23][12, 5, 6] = [12, 13, 5][12, 23, 6] - [12, 13, 6][12, 23, 5],\]
we find, on inserting for the determinants on the right-hand side their values from formula \Go{en-q-F32-5-3}{(3.)},
\[[23, 31, 12]f_{356} = -g^2_4g^2_5g^2_6g^2_7f_{567}f_{467}f_{457}f_{456}(f_{315}f_{326} - f_{316}f_{325}),\]
and so, because the expression in parentheses is equal to \(f_{312}f_{356}\),\FA{q-F32-5-4}
\[[23, 31, 12] = -g^2_4g^2_5g^2_6g^2_7f_{123}f_{567}f_{467}f_{457}f_{456}. \tag{4.}\]
Finally, the identity
\[[12, 13, 14][12, 5, 6] = [12, 13, 5][12, 14, 6] - [12, 13, 6][12, 14, 5]\]
yields the formula
\[[12, 13, 14] = g_3g_4g^2_5g^2_6g^2_7f_{567}(-f_{135}f_{146}f_{736}f_{745} + f_{746}f_{735}f_{145}f_{136}),\]
and so, because the expression in parentheses is equal to \(g_2\),\FA{q-F32-5-5}
\[[12, 13, 14] = \varepsilon g_2g_3g_4g^2_5g^2_6g^2_7f_{567}. \tag{5.}\]

\NFolio{F32}{292}The remaining determinants can be found along this path only by rather complicated transformations. I therefore take a different path in computing them. If in formula \Go{en-q-F32-4-2}{(2.)} \Go{en-F32-s4}{§ 4} we use the representation \Go{en-q-F32-4-5}{(5.)} \Go{en-F32-s4}{§ 4} of the function \(L(x, y)\), we get
\[\begin{gathered} x_{23}(x_1f_{2\alpha\beta} - x_2f_{1\alpha\beta})(x_1f_{3\alpha\beta} - x_3f_{1\alpha\beta}) + x_{31}(x_2f_{3\alpha\beta} - x_3f_{2\alpha\beta})(x_2f_{1\alpha\beta} - x_1f_{2\alpha\beta}) \\ + x_{12}(x_3f_{1\alpha\beta} - x_1f_{3\alpha\beta})(x_3f_{2\alpha\beta} - x_2f_{3\alpha\beta}) = f^2_{123}x_{\alpha}x_{\beta}x_{\alpha\beta}, \end{gathered}\]
and so, because
\[x_1f_{2\alpha\beta} - x_2f_{1\alpha\beta} = -x_{\alpha}f_{12\beta} + x_{\beta}f_{12\alpha}\]
we have
\[\begin{gathered} x_{23}(x_{\alpha}f_{12\beta} - x_{\beta}f_{12\alpha})(x_{\alpha}f_{13\beta} - x_{\beta}f_{13\alpha}) + x_{31}(x_{\alpha}f_{23\beta} - x_{\beta}f_{23\alpha})(x_{\alpha}f_{21\beta} - x_{\beta}f_{21\alpha}) \\ + x_{12}(x_{\alpha}f_{31\beta} - x_{\beta}f_{31\alpha})(x_{\alpha}f_{32\beta} - x_{\beta}f_{32\alpha}) = f^2_{123}x_{\alpha}x_{\beta}x_{\alpha\beta}. \end{gathered}\]
From this it follows that the expression\FA{q-F32-5-6}
\[x_{23}f_{31\alpha}f_{12\alpha} + x_{31}f_{12\alpha}f_{23\alpha} + x_{12}f_{23\alpha}f_{31\alpha} = x_{\alpha}f_{123}f_{123\alpha}\tag{6.}\]
is divisible by \(x_{\alpha}\), and hence that \(f_{123\alpha}\) is a constant, which vanishes for \(\alpha = 1,\penalty300  2,\penalty300  3\). If we set \(x_{12} = x_{13} = 0\), we get
\[[23, 31, 12]f_{31\alpha}f_{12\alpha} = [\alpha, 31, 12]f_{123}f_{123\alpha}\]
and therefore, by \Go{en-q-F32-5-3}{(3.)} and \Go{en-q-F32-5-4}{(4.)},
\[\begin{aligned} f_{1234} &= g_5g_6g_7f_{567}, & f_{1235} &= -g_4g_6g_7f_{467}, \\ f_{1236} &= g_4g_5g_7f_{457}, & f_{1237} &= -g_4g_5g_6f_{456}. \end{aligned}\]
Hence, for example, for \(\alpha = 4\) [cf. \emph{Riemann}, \emph{Ges. Werke}, p. 465, formulas \Go{en-q-F32-5-17}{(17.)} and \Go{en-q-F32-5-18}{(18.)}]
\[\frac{x_{23}}{f_{234}} + \frac{x_{31}}{f_{314}} + \frac{x_{12}}{f_{124}} = \frac{g_5g_6g_7f_{567}f_{123}}{f_{234}f_{314}f_{124}}x_4. \tag{7.}\]
If we insert the expression \Go{en-q-F32-5-6}{(6.)} found for \(x_{\alpha}\), and the analogous one for \(x_{\beta}\), into the formula above, we get\FA{q-F32-5-8}
\[\left\{ \begin{gathered} x_{23}(f_{31\alpha}f_{12\beta} + f_{31\beta}f_{12\alpha}) + x_{31}(f_{12\alpha}f_{23\beta} + f_{12\beta}f_{23\alpha}) + x_{12}(f_{23\alpha}f_{31\beta} + f_{23\beta}f_{31\alpha}) \\ = f_{123}(f_{123\alpha}x_{\beta} + f_{123\beta}x_{\alpha}) + f^2_{123}x_{\alpha\beta}. \end{gathered} \right. \tag{8.}\]
For example, for \(\alpha = 1\), \(\beta = 4\) we have\FA{q-F32-5-9}
\[f_{1234}x_1 + f_{134}x_{12} + f_{142}x_{13} + f_{123}x_{14} = 0,\tag{9.}\]
and for \(\alpha = 3\), \(\beta = 4\)
\[f_{314}x_{23} + f_{234}x_{31} = f_{123}x_{34} + f_{1234}x_3.\]
But now, by \Go{en-q-F32-5-6}{(6.)},
\[(f_{314}x_{23} + f_{234}x_{31})f_{124} = f_{341}f_{342}x_{12} + f_{123}f_{1234}x_4.\]
\NFolio{F32}{293}Hence\FA{q-F32-5-10}
\[f_{341}f_{342}x_{12} - f_{123}f_{124}x_{34} = f_{1234}(f_{124}x_3 - f_{123}x_4) = f_{1234}(f_{134}x_2 - f_{234}x_1) \tag{10.}\]
(cf. \emph{Aronhold} loc. cit. p. 505.) If in formula \Go{en-q-F32-5-8}{(8.)} we insert for \(x_{\alpha}\) and \(x_{\beta}\) their expressions from \Go{en-q-F32-5-6}{(6.)}, we get
\[\begin{aligned} -f^2_{123}f_{123\alpha}f_{123\beta}x_{\alpha\beta} = &\ x_{23}(f_{31\alpha}f_{123\beta} - f_{31\beta}f_{123\alpha})(f_{12\alpha}f_{123\beta} - f_{12\beta}f_{123\alpha}) \\ &+ x_{31}(f_{12\alpha}f_{123\beta} - f_{12\beta}f_{123\alpha})(f_{23\alpha}f_{123\beta} - f_{23\beta}f_{123\alpha}) \\ &+ x_{12}(f_{23\alpha}f_{123\beta} - f_{23\beta}f_{123\alpha})(f_{31\alpha}f_{123\beta} - f_{31\beta}f_{123\alpha}). \end{aligned}\]
But now, for \(\alpha = 4\), \(\beta = 5\),
\[f_{124}f_{1235} - f_{125}f_{1234} = -(f_{124}f_{467}g_4 + f_{125}f_{567}g_5)g_6g_7.\]
Furthermore, by formula \Go{en-q-F32-2-1}{(1.)} \Go{en-F32-s2}{§ 2}, \(\sum\limits_{\lambda}{}_1^7 g_{\lambda}f_{12\lambda}f_{\lambda 67} = 0\), or
\[g_3f_{123}f_{367} + g_4f_{124}f_{467} + g_5f_{125}f_{567} = 0,\]
and so
\[f_{124}f_{1235} - f_{125}f_{1234} = g_3g_6g_7f_{123}f_{367}.\]
Consequently\FA{q-F32-5-11}
\[\frac{g_4g_5f_{467}f_{567}}{g_1g_2g_3f_{167}f_{267}f_{367}}x_{45} = \frac{x_{23}}{g_1f_{167}} + \frac{x_{31}}{g_2f_{267}} + \frac{x_{12}}{g_3f_{367}}. \tag{11.}\]
If we now set \(x_1 = x_2 = 0\) in formula \Go{en-q-F32-5-10}{(10.)}, we get
\[[12, 1, 2]f_{341}f_{342} = [34, 1, 2]f_{123}f_{124},\]
and so, by \Go{en-q-F32-5-2}{(2.)},\FA{q-F32-5-12}
\[[12, 1, 2] = -g_1g_2f_{123}f_{124}f_{125}f_{126}f_{127}. \tag{12.}\]
This relation can also be reached by inserting the representation \Go{en-q-F32-4-5}{(5.)} \Go{en-F32-s4}{§ 4} derived for \(L(x, y)\) into formula \Go{en-q-F32-3-13}{(13.)} \Go{en-F32-s3}{§ 3}.

If, further, we set \(x_1 = x_{12} = 0\) in formula \Go{en-q-F32-5-10}{(10.)}, we get
\[[34, 1, 12]f_{123}f_{124} = -f_{134}f_{1234}[2, 1, 12],\]
and so, by \Go{en-q-F32-5-12}{(12.)},
\[[1, 12, 34] = -\varepsilon g_1g_2g_5g_6g_7f_{134}f_{567}f_{125}f_{126}f_{127}. \tag{13.}\]

If we set \(x_{12} = x_{13} = 0\) in formula \Go{en-q-F32-5-9}{(9.)}, the result is
\[f_{1234}[1, 12, 13] = -f_{123}[14, 12, 13],\]
and so, by \Go{en-q-F32-5-5}{(5.)},
\[[1, 12, 13] = -g_2g_3g_4g_5g_6g_7f_{123}. \tag{14.}\]

If, finally, we set \(x_{12} = x_{13} = 0\) in formula \Go{en-q-F32-5-11}{(11.)}, the result is
\[[45, 12, 13]g_4g_5f_{467}f_{567} = [23, 12, 13]g_2g_3f_{267}f_{367},\]
\NFolio{F32}{294}and therefore, by \Go{en-q-F32-5-4}{(4.)},
\[[12, 13, 45] = g_2g_3g_4g_5g^2_6g^2_7f_{123}f_{456}f_{457}f_{267}f_{367}. \tag{15.}\]

The formulas we have derived can be reduced to a smaller number by introducing the following abbreviation. Let \(f_{0\alpha\beta\gamma} = f_{\alpha\beta\gamma}\). This expression changes sign when two of the last three indices are interchanged. I stipulate that it is also to change sign when the index 0 is interchanged with one of the last three indices, so that, for example, \(f_{\alpha\beta\gamma 0} = -f_{\alpha\beta\gamma}\). Further, let\FA{q-F32-5-16}
\[f_{\alpha\beta\gamma\delta} = \varepsilon g_{\lambda}g_{\mu}g_{\nu}f_{\lambda\mu\nu}, \tag{16.}\]
where \(\varepsilon = +1\) or \(-1\) according as \(\alpha\beta\gamma\delta\lambda\mu\nu\) (or \(\lambda\mu\nu\alpha\beta\gamma\delta\)) is an even or odd permutation of the seven indices 1, 2, \(\ldots\) 7. Then \(f_{\alpha\beta\gamma\delta}\), too, changes sign when any two of the indices are interchanged. If we set\FA{q-F32-5-17}
\[g_0 = \prod\limits_{\lambda}{}_1^7(g_{\lambda}), \quad \sqrt{g_0} = \prod\limits_{\lambda}{}_1^7(\sqrt{g_{\lambda}}), \tag{17.}\]
we can bring equation \Go{en-q-F32-5-16}{(16.)} into the symmetric form
\[\sqrt{g_{\alpha}}\sqrt{g_{\beta}}\sqrt{g_{\gamma}}\sqrt{g_{\delta}}f_{\alpha\beta\gamma\delta} = \varepsilon\sqrt{g_{\varkappa}}\sqrt{g_{\lambda}}\sqrt{g_{\mu}}\sqrt{g_{\nu}}f_{\varkappa\lambda\mu\nu},\]
where \(\varepsilon = +1\) or \(-1\) according as \(\alpha\beta\gamma\delta\varkappa\lambda\mu\nu\) (or \(\varkappa\lambda\mu\nu\alpha\beta\gamma\delta\)) is an even or odd permutation of the eight indices 0, 1, \(\ldots\) 7.

With this notation the formulas derived above can be replaced by the following three:\FA{q-F32-5-18}
\[g_{\alpha}[\alpha\beta, \alpha\gamma, \alpha\delta] = g_0f_{\alpha\beta\gamma\delta}, \tag{18.}\]
\[\FA{q-F32-5-19}\mathopen{}g_0[\beta\gamma, \gamma\alpha, \alpha\beta] = g_{\alpha}g_{\beta}g_{\gamma}\sideset{}{'}\prod\limits_{\lambda}(f_{\alpha\beta\gamma\lambda}), \tag{19.}\]
\[g_0[\alpha\beta, \varkappa\lambda, \varkappa\mu] = -g_{\varkappa}g_{\lambda}g_{\mu}f_{\varkappa\lambda\alpha\beta}f_{\varkappa\mu\alpha\beta}f_{\varkappa\lambda\mu\varrho}f_{\varkappa\lambda\mu\sigma}f_{\varkappa\lambda\mu\tau}. \tag{20.}\]
Note here that
\[g_0 = \prod\limits_{\lambda}{}_0^7\sqrt{g_{\lambda}}.\]

\Head{\SecMark{F32-s6}{§ 6. The determinant of three syzygetic bitangents}§ 6.}
\Head{The determinant of three syzygetic bitangents.}
I now turn to the case where the three bitangents considered are syzygetic. From the identity
\[[12, 23, 3][12, 4, 5] = [12, 23, 4][12, 3, 5] - [12, 23, 5][12, 3, 4]\]
we \NFolio{F32}{295}get
\[[12, 23, 3] = g_3g_4g_5g_6g_7f_{123}(-f_{423}f_{467}f_{537}f_{563} + f_{567}f_{523}f_{463}f_{437}).\]
Since
\[g_1 = -f_{423}f_{467}f_{527}f_{563} + f_{567}f_{523}f_{463}f_{427}\]
the expression in parentheses is equal to
\[\frac{\partial g_1}{\partial a'_2}a'_3 + \frac{\partial g_1}{\partial a''_2}a''_3 + \frac{\partial g_1}{\partial a'''_2}a'''_3,\]
for which I will write \(\left(\frac{\partial g_1}{\partial a_2}a_3\right)\) for short. Accordingly
\[[12, 23, 3] = g_3g_4g_5g_6g_7f_{123}\left(\frac{\partial g_1}{\partial a_2}a_3\right). \tag{1.}\]
Between the combinations of the derivatives of the expressions \(g_{\lambda}\) that appear here there is a remarkable relation. From equation \Go{en-q-F32-2-1}{(1.)} \Go{en-F32-s2}{§ 2} it follows that
\[\sum\limits_{\lambda}\left(a_{\alpha}\frac{\partial g_{\lambda}}{\partial a_{\beta}}\right)f_2(a_{\lambda}) + g_{\beta}\left(a_{\alpha}\frac{\partial f_2(a_{\beta})}{\partial a_{\beta}}\right) = 0.\]
If we multiply this equation by \(g_{\alpha}\), then interchange \(\alpha\) and \(\beta\), and subtract the new equation from the original one, we get
\[\sum\limits_{\lambda}\left(g_{\alpha}\left(a_{\alpha}\frac{\partial g_{\lambda}}{\partial a_{\beta}}\right) - g_{\beta}\left(a_{\beta}\frac{\partial g_{\lambda}}{\partial a_{\alpha}}\right)\right)f_2(a_{\lambda}) = 0.\]
But since the ratios of the quantities \(g_{\lambda}\) are completely determined by equation \Go{en-q-F32-2-1}{(1.)} \Go{en-F32-s2}{§ 2}, it follows that the quotient
\[\frac{1}{g_{\lambda}}\left(g_{\alpha}\left(a_{\alpha}\frac{\partial g_{\lambda}}{\partial a_{\beta}}\right) - g_{\beta}\left(a_{\beta}\frac{\partial g_{\lambda}}{\partial a_{\alpha}}\right)\right)\]
has the same value for all values of \(\lambda\). If we set \(\lambda = \alpha,\penalty300  \beta,\penalty300  \gamma\), we get
\[\frac{1}{g_{\gamma}}\left(g_{\alpha}\left(a_{\alpha}\frac{\partial g_{\gamma}}{\partial a_{\beta}}\right) - g_{\beta}\left(a_{\beta}\frac{\partial g_{\gamma}}{\partial a_{\alpha}}\right)\right) = \left(a_{\alpha}\frac{\partial g_{\alpha}}{\partial a_{\beta}}\right) = -\left(a_{\beta}\frac{\partial g_{\beta}}{\partial a_{\alpha}}\right). \tag{2.}\]
Furthermore
\[[12, 23, 34][12, 4, 45] = [12, 23, 4][12, 34, 45] - [12, 23, 45][12, 34, 4],\]
and therefore
\[[12, 23, 34] = -g_1g_4g^2_5g^2_6g^2_7f_{567}(f_{125}f_{346}f_{167}f_{457} - f_{126}f_{345}f_{467}f_{157}). \tag{3.}\]
In the same way there follows from the identity
\[[3, 2, 12][3, 4, 5] = [3, 2, 4][3, 12, 5] - [3, 2, 5][3, 12, 4]\]
the equation
\[[12, 2, 3] = -g_3f_{123}(g_4f_{436}f_{437}f_{412}f_{523} + g_5f_{536}f_{537}f_{512}f_{423}), \tag{4.}\]
\NFolio{F32}{296}and from the identity
\[[12, 34, 56][12, 1, 2] = [12, 34, 1][12, 56, 2] - [12, 34, 2][12, 56, 1]\]
the equation
\[[12, 34, 56] = -g_1g_2g_3g_4g_5g_6g^2_7f_{127}f_{347}f_{567}(f_{134}f_{256} - f_{234}f_{156}), \tag{5.}\]
where it should be noted that
\[\begin{gathered} f_{134}f_{256} - f_{234}f_{156} = f_{356}f_{412} - f_{456}f_{312} = f_{512}f_{634} - f_{612}f_{534} \\ = \begin{vmatrix} a''_1a'''_2 - a'''_1a''_2 & a''_3a'''_4 - a'''_3a''_4 & a''_5a'''_6 - a'''_5a''_6 \\ a'''_1a'_2 - a'_1a'''_2 & a'''_3a'_4 - a'_3a'''_4 & a'''_5a'_6 - a'_5a'''_6 \\ a'_1a''_2 - a''_1a'_2 & a'_3a''_4 - a''_3a'_4 & a'_5a''_6 - a''_5a'_6 \end{vmatrix}. \end{gathered}\]
Finally
\[[12, 34, 5][12, 16, 26] = [12, 34, 16][12, 5, 26] - [12, 34, 26][12, 5, 16],\]
and therefore
\[[12, 34, 5] = \varepsilon \ldotp g^2_5g_6g_7f_{125}f_{345}f_{567}(g_1f_{156}f_{157} + g_2f_{256}f_{257}). \tag{6.}\]

\Head{\SecMark{F32-s7}{§ 7. The net of surfaces of the second class}§ 7.}
\Head{The net of surfaces of the second class.}
The three independent linear equations
\[\sum\limits_{\lambda}{}_1^7 g_{\lambda}a^{(\mu)}_{\lambda}u_{\lambda} = 0 \qquad (\mu = 1, 2, 3)\]
in the seven unknowns \(u_1\), \(\ldots\) \(u_7\) have four independent solutions. According to formula \Go{en-q-F32-2-1}{(1.)} \Go{en-F32-s2}{§ 2},
\[u_1 = a^{(\nu)}_1, \quad \ldots \quad u_7 = a^{(\nu)}_7 \qquad (\nu = 1, 2, 3)\]
are three of them. Those equations therefore have a fourth solution as well, independent of these. Let one such solution be
\[u_1 = a^{(0)}_1, \quad \ldots \quad u_7 = a^{(0)}_7.\]
Then \(\sum g_{\lambda}a^{(0)2}_{\lambda}\) is different from zero. For otherwise the four independent equations
\[\sum\limits_{\lambda}{}_1^7 g_{\lambda}a^{(\mu)}_{\lambda}u_{\lambda} = 0 \qquad (\mu = 0, 1, 2, 3)\]
would have four independent solutions \(u_{\lambda} = a^{(\nu)}_{\lambda}\) (\(\nu = 0,\penalty300  1,\penalty300  2,\penalty300  3\)), which is not possible. The quantities \(a^{(0)}_{\lambda}\) can be replaced by \(\sum\limits_{\nu}{}_0^3 k^{(\nu)}a^{(\nu)}_{\lambda}\), where \(k\), \(k'\), \(k''\), \(k'''\) are arbitrary constants, of which \(k\) is different from zero. I choose \(k^2\) so that
\[\sum\limits_{\lambda}{}_1^7 g_{\lambda}a^{(0)2}_{\lambda} = -g_0.\]
\NFolio{F32}{297}If we also set\FA{q-F32-7-1}
\[a'_0 = a''_0 = a'''_0 = 0, \quad a^{(0)}_0 = 1, \tag{1.}\]
then\FA{q-F32-7-2}
\[\sum\limits_{\lambda}{}_0^7 g_{\lambda}a^{(\mu)}_{\lambda}a^{(\nu)}_{\lambda} = 0 \qquad (\mu, \nu = 0, 1, 2, 3). \tag{2.}\]
Since so far only \(k^2\) is determined, we are still free (apart from the unrestricted choice of the constants \(k'\), \(k''\), \(k'''\)) to choose the common sign of the seven quantities \(a^{(0)}_1\), \(\ldots\) \(a^{(0)}_7\) as we like.

The four independent equations\FA{q-F32-7-3}
\[\sum\limits_{\lambda}{}_0^7 g_{\lambda}a^{(\mu)}_{\lambda}u_{\lambda} = 0 \qquad (\mu = 0, 1, 2, 3)\tag{3.}\]
in the eight unknowns \(u_0\), \(u_1\), \(\ldots\) \(u_7\) have the four independent solutions\FA{q-F32-7-4}
\[u_0 = a^{(\nu)}_0, \ldots u_7 = a^{(\nu)}_7 \qquad (\nu = 0, 1, 2, 3). \tag{4.}\]
Therefore the determinants of order four formed from the coefficients of the equations are to one another as the complementary determinants of order four from the elements of the solutions. If, then, we set
\[f_{\alpha\beta\gamma\delta} = (a_{\alpha}, a_{\beta}, a_{\gamma}, a_{\delta}),\]
we have, when \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\) is an even permutation of the indices 0, 1, \(\ldots\) 7,\FA{q-F32-7-5}
\[g_0f_{\varkappa\lambda\mu\nu} = \varepsilon g_{\alpha}g_{\beta}g_{\gamma}g_{\delta}f_{\alpha\beta\gamma\delta}, \tag{5.}\]
where \(\varepsilon\) has the same value for all (proper) permutations. Hence we also have
\[g_0f_{\alpha\beta\gamma\delta} = \varepsilon g_{\varkappa}g_{\lambda}g_{\mu}g_{\nu}f_{\varkappa\lambda\mu\nu},\]
and consequently, since \(g^2_0 = \prod\limits_{\lambda}{}_0^7(g_{\lambda})\), \(\varepsilon^2 = 1\). Since \(\varepsilon\) changes sign together with \(k\), we can choose \(k\) so that \(\varepsilon = +1\). By equation \Go{en-q-F32-7-1}{(1.)} \(f_{0\alpha\beta\gamma} = f_{\alpha\beta\gamma}\), and it follows that
\[f_{\alpha\beta\gamma\delta} = \varepsilon g_{\varkappa}g_{\lambda}g_{\mu}f_{\varkappa\lambda\mu},\]
where \(\varepsilon = +1\) or \(-1\) according as \(\alpha\beta\gamma\delta\varkappa\lambda\mu\) is an even or odd permutation of the indices 1, 2, \(\ldots\) 7.

If in formula \Go{en-q-F32-2-3}{(3.)} \Go{en-F32-s2}{§ 2} we choose for \(f_3(u)\) the product
\[(\sum y^{(\nu)}u^{(\nu)})L(x; a''u''' - a'''u'', \ldots),\]
where \(x\) and \(y\) are two arbitrary points and \(a\) is an arbitrary line, then \(f_3(a_8)\) and \(f_3(a_9)\) vanish, because \(L(x, y)\), as a function of \(y\), is equal to \(y_8y_9\), and so is zero when a point of the line \(a_8\) or \(a_9\) is taken for \(y\). According to formula \Go{en-q-F32-2-7}{(7.)} \Go{en-F32-s2}{§ 2} we therefore get
\[\sum\limits_{\lambda}{}_1^7\frac{g_{\lambda}}{x_{\lambda}}y_{\lambda}L(x; a''a'''_{\lambda} - a'''a''_{\lambda}, \ldots) = 0.\]
\NFolio{F32}{298}If we set \(a = a_{\varkappa}\), it follows from this by \Go{en-q-F32-4-2}{(2.)} \Go{en-F32-s4}{§ 4} that
\[\sum\limits_{\lambda}{}_1^7 g_{\lambda}x_{\varkappa\lambda}y_{\lambda} = 0.\]
Because of the relation \Go{en-q-F32-2-1}{(1.)} \Go{en-F32-s2}{§ 2} this equation, in which \(x\) and \(y\) are two arbitrary points, also holds for \(\varkappa = 0\). It breaks up into the three equations
\[\sum\limits_{\lambda}{}_1^7 g_{\lambda}x_{\varkappa\lambda}a^{(\nu)}_{\lambda} = 0 \qquad (\nu = 1, 2, 3).\]
Since \(f_{\lambda 567}\) is a linear function of \(a^{(0)}_{\lambda}\), \(a'_{\lambda}\), \(a''_{\lambda}\), \(a'''_{\lambda}\) in which \(a^{(0)}_{\lambda}\) has the coefficient \(f_{567}\), we therefore have
\[\sum\limits_{\lambda}{}_1^7 g_{\lambda}x_{\varkappa\lambda}f_{\lambda 567} = f_{567}\sum\limits_{\lambda}{}_1^7 g_{\lambda}x_{\varkappa\lambda}a^{(0)}_{\lambda}.\]
But for \(\varkappa = 1\) the left-hand side is equal to
\[g_1g_2g_3g_4(x_{12}f_{134} + x_{13}f_{142} + x_{14}f_{123})\]
or, by \Go{en-q-F32-5-9}{(9.)} \Go{en-F32-s5}{§ 5}, equal to \(-g_0f_{567}x_1\). Hence \(\sum\limits_{\lambda}{}_1^7 g_{\lambda}x_{1\lambda}a^{(0)}_{\lambda} = -g_0x_{10}\), and in general
\[\sum\limits_{\lambda}{}_0^7 g_{\lambda}x_{\varkappa\lambda}a^{(0)}_{\lambda} = 0.\]
By equation \Go{en-q-F32-7-1}{(1.)}, then,\FA{q-F32-7-6}
\[\sum\limits_{\lambda}{}_0^7 g_{\lambda}x_{\varkappa\lambda}a^{(\mu)}_{\lambda} = 0 \qquad (\mu = 0, 1, 2, 3). \tag{6.}\]
The quantities \(x_{\varkappa\lambda}\) thus satisfy the four equations \Go{en-q-F32-7-3}{(3.)} and can therefore be composed linearly from the four solutions \Go{en-q-F32-7-4}{(4.)} of these equations. Accordingly, for every index \(\varkappa\) there are four completely determined quantities \(x^{(\nu)}_{\varkappa}\), independent of \(\lambda\), which satisfy the equations\FA{q-F32-7-7}
\[x_{\varkappa\lambda} = \sum\limits_{\nu}{}_0^3 x^{(\nu)}_{\varkappa}a^{(\nu)}_{\lambda} \qquad (\varkappa, \lambda = 0, 1, \ldots 7).\tag{7.}\]
If we insert these expressions into the equations \Go{en-q-F32-7-6}{(6.)}, that is, \(\sum\limits_{\varkappa}g_{\varkappa}a^{(\mu)}_{\varkappa}x_{\varkappa\lambda} = 0\), we get
\[\sum\limits_{\nu}{}_0^3 a^{(\nu)}_{\lambda}(\sum\limits_{\varkappa}{}_0^7 g_{\varkappa}a^{(\mu)}_{\varkappa}x^{(\nu)}_{\varkappa}) = 0.\]
Since this equation holds for \(\lambda = 0,\penalty300  1,\penalty300  \ldots 7\), we have
\[\sum\limits_{\varkappa}{}_0^7 g_{\varkappa}a^{(\mu)}_{\varkappa}x^{(\nu)}_{\varkappa} = 0 \qquad (\mu, \nu = 0, 1, 2, 3).\]
Therefore \(x^{(\nu)}_{\varkappa}\) can be composed linearly from the four solutions \Go{en-q-F32-7-4}{(4.)} of the equations \Go{en-q-F32-7-3}{(3.)},\FA{q-F32-7-8}
\[x^{(\nu)}_{\varkappa} = \sum\limits_{\mu}{}_0^3 x^{\mu,\nu}a^{(\mu)}_{\varkappa}. \tag{8.}\]
If we insert this into equation \Go{en-q-F32-7-7}{(7.)}, \NFolio{F32}{299}we find\FA{q-F32-7-9}
\[x_{\varkappa\lambda} = \sum\limits_{\mu,\nu}{}_0^3 x^{\mu,\nu}a^{(\mu)}_{\varkappa}a^{(\nu)}_{\lambda}. \tag{9.}\]
Since the quantities \(x^{\mu,\nu}\) are completely determined, and since \(x_{\varkappa\lambda} = x_{\lambda\varkappa}\), we also have
\[x^{\mu,\nu} = x^{\nu,\mu}.\]
For \(\varkappa = 0\) it follows from the equations \Go{en-q-F32-7-7}{(7.)} that \(x^{(\nu)}_0 = x^{(\nu)}\), and therefore from the equations \Go{en-q-F32-7-8}{(8.)} that \(x^{0,\nu} = x^{\nu,0} = x^{(\nu)}\), \(x^{0,0} = 0\). If, as is permitted, we replace the quantities \(a^{(0)}_{\lambda}\) by \(a^{(0)}_{\lambda} + \sum\limits_{\nu}{}_1^3 k^{(\nu)}a^{(\nu)}_{\lambda}\), where \(k'\), \(k''\), \(k'''\) are arbitrary constants, then \(x^{\mu,\nu}\) turns into \(x^{\mu,\nu} - k^{(\mu)}x^{(\nu)} - k^{(\nu)}x^{(\mu)}\) (\(\mu,\penalty300  \nu = 1,\penalty300  2,\penalty300  3\)), while \(x^{0,\nu}(= x^{(\nu)})\) remains unchanged. From the formulas \Go{en-q-F32-7-2}{(2.)} and \Go{en-q-F32-7-9}{(9.)} we obtain the equation\FA{q-F32-7-10}
\[\sum\limits_{\lambda}{}_0^7 g_{\lambda}x_{\alpha\lambda}y_{\beta\lambda} = 0 \qquad (\alpha, \beta = 0, 1, \ldots 7)\tag{10.}\]
and in particular
\[\sum\limits_{\lambda}{}_0^7 g_{\lambda}x_{\alpha\lambda}x_{\beta\lambda} = 0. \tag{11.}\]
I was originally led to these identities by investigations on the theta functions of three variables. The theta relations (of degree two) from which they arise are not yet contained in the existing accounts of that theory.

If \(u^{(0)}\), \(u'\), \(u''\), \(u'''\) and \(v^{(0)}\), \(v'\), \(v''\), \(v'''\) are indeterminate quantities, and if we set
\[\sum\limits_{\mu,\nu}{}_0^3 x^{\mu,\nu}u^{(\mu)}u^{(\nu)} = G(x, u), \quad \sum\limits_{\mu,\nu}x^{\mu,\nu}u^{(\mu)}v^{(\nu)} = G(x; u, v),\]
then\FA{q-F32-7-12}
\[x_{\varkappa\lambda} = G(x; a_{\varkappa}, a_{\lambda}). \tag{12.}\]
Since \(x_{\lambda\lambda} = 0\), we have \(G(x, a_{\lambda}) = 0\). But by these conditions, together with the equations \(x^{0,\nu} = x^{(\nu)}\), the function \(G(x, u)\) is completely determined. If \(r_1\), \(\ldots\) \(r_7\) are indeterminate quantities, then
\[\begin{gathered} \begin{vmatrix} u'^2 & u''^2 & u'''^2 & u''u''' & u'''u' & u'u'' & u^{(0)}(u'x' + u''x'' + u'''x''') & 0 \\ a'^2_1 & a''^2_1 & a'''^2_1 & a''_1a'''_1 & a'''_1a'_1 & a'_1a''_1 & a^{(0)}_1x_1 & r_1 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a'^2_7 & a''^2_7 & a'''^2_7 & a''_7a'''_7 & a'''_7a'_7 & a'_7a''_7 & a^{(0)}_7x_7 & r_7 \end{vmatrix} \\ = \frac{1}{2}(g_1r_1 + \cdots + g_7r_7)G(x, u). \end{gathered}\]
If we regard \(a^{(0)}_{\lambda}\), \(a'_{\lambda}\), \(a''_{\lambda}\), \(a'''_{\lambda}\) as the coordinates of a plane \(E_{\lambda}\), then according to the formulas \Go{en-q-F32-7-2}{(2.)} the eight planes \(E_{\lambda}\) are the common tangent planes of all the surfaces of the second class of a net, and \(G(x, u) = 0\) is the equation of that surface of the net which touches the plane \(E_0\) at the point \(x'\), \(x''\), \(x'''\). Formula\Fn{This remarkable representation of the bitangents is already found in \emph{Hesse} loc. cit. p. 298, formula (46.).} \Go{en-q-F32-7-12}{(12.)} contains Theorem III \Go{en-F32-s1}{§ 1}.

\NFolio{F32}{300}If \(\mu\) and \(\nu\) run from 0 to 3, then by formula \Go{en-q-F32-7-9}{(9.)} the determinant of order four is \(|x_{\mu\nu}| = |x^{\mu,\nu}||a^{(\nu)}_{\mu}|^2\), or, because \(|a^{(\nu)}_{\mu}| = f_{123}\) and, by \Go{en-q-F32-4-6}{(6.)} \Go{en-F32-s4}{§ 4}, \(|x_{\mu\nu}| = f^2_{123}F(x)\),
\[|x^{\mu,\nu}| = F(x). \tag{13.}\]
From formula \Go{en-q-F32-7-12}{(12.)} it therefore follows that, if \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are four different indices from 0 to 7, and likewise \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\), the determinant is\FA{q-F32-7-14}
\[\begin{vmatrix} x_{\alpha\varkappa} & x_{\alpha\lambda} & x_{\alpha\mu} & x_{\alpha\nu} \\ x_{\beta\varkappa} & x_{\beta\lambda} & x_{\beta\mu} & x_{\beta\nu} \\ x_{\gamma\varkappa} & x_{\gamma\lambda} & x_{\gamma\mu} & x_{\gamma\nu} \\ x_{\delta\varkappa} & x_{\delta\lambda} & x_{\delta\mu} & x_{\delta\nu} \end{vmatrix} = f_{\alpha\beta\gamma\delta}f_{\varkappa\lambda\mu\nu}F(x).\tag{14.}\]
This shows that the rank of the system
\[x_{\alpha\beta} \qquad (\alpha, \beta = 0, 1, \ldots 7), \tag{15.}\]
if \(x\) does not lie on the curve \(F(x) = 0\), is equal to four, but if \(x\) is a point of the curve, equal to three. If we set \((u,\penalty300  a_{\alpha},\penalty300  a_{\beta},\penalty300  a_{\gamma}) = u_{\alpha\beta\gamma}\), then
\[f_{\alpha\beta\gamma\delta}u^{(\nu)} = a^{(\nu)}_{\alpha}u_{\beta\gamma\delta} - a^{(\nu)}_{\beta}u_{\alpha\gamma\delta} + a^{(\nu)}_{\gamma}u_{\alpha\beta\delta} - a^{(\nu)}_{\delta}u_{\alpha\beta\gamma} \qquad (\nu = 0, 1, 2, 3),\]
and therefore it follows from \Go{en-q-F32-7-12}{(12.)} that
\[f_{\alpha\beta\gamma\delta}f_{\varkappa\lambda\mu\nu}G(x; u, v) = x_{\alpha\varkappa}u_{\beta\gamma\delta}v_{\lambda\mu\nu} - x_{\alpha\lambda}u_{\beta\gamma\delta}v_{\varkappa\mu\nu} + \cdots + x_{\delta\nu}u_{\alpha\beta\gamma}v_{\varkappa\lambda\mu}. \tag{16.}\]
For example, if \((u,\penalty300  a_{\alpha},\penalty300  a_{\beta}) = u_{\alpha\beta} = -u_{0\alpha\beta}\), we have
\[\left\{ \begin{aligned} f^2_{\alpha\beta\gamma}G(x, u) = &\ u_{\alpha\beta\gamma}(x_{\alpha}u_{\beta\gamma} + x_{\beta}u_{\gamma\alpha} + x_{\gamma}u_{\alpha\beta}) \\ &+ x_{\beta\gamma}u_{\gamma\alpha}u_{\alpha\beta} + x_{\gamma\alpha}u_{\alpha\beta}u_{\beta\gamma} + x_{\alpha\beta}u_{\beta\gamma}u_{\gamma\alpha}. \end{aligned} \right. \tag{17.}\]
If we set
\[\eta_{\lambda} = a^{(0)}_{\lambda}y^{(0)} + a'_{\lambda}y' + a''_{\lambda}y'' + a'''_{\lambda}y''', \quad \eta_0 = y^{(0)},\]
and further\FA{q-F32-7-18}
\[ = -2H(x, y), \tag{18.}\]
then multiplying this determinant by the determinant
\[%
 = f_{\alpha\beta\gamma\delta}\]
\NFolio{F32}{301}and by the determinant \(f_{\varkappa\lambda\mu\nu}\) gives the equation
\[%
 = -2f_{\alpha\beta\gamma\delta}f_{\varkappa\lambda\mu\nu}H(x, y). \tag{19.}\]
If we set \(\alpha = \varkappa\), \(\beta = \lambda\), \(\gamma = \mu\), \(\delta = \nu\) and then \(\eta_{\alpha} = \eta_{\beta} = \eta_{\gamma} = 0\), we see that for\FA{q-F32-7-20s}
\[y^{(0)} = %
 \quad \text{and so on}\tag{20*.}\]
the function \(H(x, y)\) has the value\FA{q-F32-7-20}
\[H(x, y) = x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}.\tag{20.}\]
So if we set \(y^{(0)} = 0\), \(H(x, y)\) becomes a quadratic function of \(y'\), \(y''\), \(y'''\) which for \(y_{\alpha} = y_{\beta} = 0\) becomes equal to \(x_{\alpha}x_{\beta}x_{\alpha\beta}\) and must therefore be identical with \(L(x, y)\). Indeed, by expanding the determinant
\[%
 = -2f^2_{\alpha\beta\gamma}L(x, y)\tag{21.}\]
we get the representation \Go{en-q-F32-4-5}{(5.)} \Go{en-F32-s4}{§ 4}.

If we set \(y^{(0)} = 0\) in equation \Go{en-q-F32-7-18}{(18.)}, we find
\[%
 = -2L(x, y)\tag{22.}\]
or\FA{q-F32-7-23}
\[-2L(x, y) = x^{1,1}(x''y''' - x'''y'')^2 + 2x^{1,2}(x''y''' - x'''y'')(x'''y' - x'y''') + \cdots. \tag{23.}\]
I have already remarked above that \(L(x, y)\) can be represented as a polynomial \NFolio{F32}{302}of degree two in the determinants \(x''y''' - x'''y''\), \(x'''y' - x'y'''\), \(x'y'' - x''y'\) whose coefficients are linear functions of \(x\). These are not completely determined; rather, \(x^{\mu,\nu}\) can be replaced by \(x^{\mu,\nu} - k^{(\mu)}x^{(\nu)} - k^{(\nu)}x^{(\mu)}\) without any change in the expression. But the expressions \(x^{\mu,\nu}\) change in the same way when, instead of the seven quantities \(a^{(0)}_{\lambda}\), another solution is chosen of the equations by which they are defined in \Go{en-F32-s7}{§ 7}. So if \(L(x, y)\) is brought into the form \Go{en-q-F32-7-23}{(23.)} in any way whatever, one always gets suitable expressions for the functions \(x^{\mu,\nu}\).

To close this section I will also show how a symmetric representation of the function \(F(x)\) can be obtained from the formulas \Go{en-q-F32-3-16}{(16.)} \Go{en-F32-s3}{§ 3} and \Go{en-q-F32-7-2}{(2.)}. If we use the notation \Go{en-q-F32-3-2}{(2.)} \Go{en-F32-s3}{§ 3}, then
\[(\prod\limits_{\lambda}{}_1^7(x_{\lambda}))\sum\limits_{\varkappa,\lambda}{}_1^7 f_{\varkappa\lambda}g_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}y_{\varkappa\lambda}}{x_{\varkappa}x_{\lambda}} = M\]
is a polynomial of degree five in \(x\) which is divisible by \(f(x)g(x)\). For if we multiply it by \((x,\penalty300  z,\penalty300  t)\), we get, as in \Go{en-F32-s3}{§ 3},
\[\begin{aligned} \frac{(x, z, t)M}{\prod(x_{\lambda})} = f(x)&\sum\limits_{\varkappa,\lambda}(z_{\varkappa}t_{\lambda} - z_{\lambda}t_{\varkappa})\frac{g_{\varkappa\lambda}g_{\varkappa}g_{\lambda}y_{\varkappa\lambda}}{x_{\varkappa}x_{\lambda}} \\ + &\sum\limits_{\lambda}\frac{g_{\lambda}}{x_{\lambda}}(z_{\lambda}f(t) - t_{\lambda}f(z))(\sum\limits_{\varkappa}g_{\varkappa}g_{\varkappa\lambda}y_{\varkappa\lambda}) \\ + &\sum\limits_{\varkappa}\frac{g_{\varkappa}}{x_{\varkappa}}(t_{\varkappa}f(z) - z_{\varkappa}f(t))(\sum\limits_{\lambda}g_{\lambda}g_{\varkappa\lambda}y_{\varkappa\lambda}). \end{aligned}\]

But now
\[\sum\limits_{\lambda}g_{\lambda}g_{\varkappa\lambda}y_{\varkappa\lambda} = \sum\limits_{\lambda}{}_1^7 g_{\lambda}g_{\varkappa\lambda}G(y, a_{\varkappa}, a_{\lambda}).\]
In every term of this sum \(g_{\lambda}\) is multiplied by a function of degree two of \(a^{(0)}_{\lambda}\), \(a'_{\lambda}\), \(a''_{\lambda}\), \(a'''_{\lambda}\) in which \(a^{(0)2}_{\lambda}\) does not occur, and therefore the sum vanishes according to the equations \Go{en-q-F32-7-2}{(2.)}. Consequently \(M\) is divisible by \(f(x)\), and from this we conclude, as in \Go{en-F32-s3}{§ 3}, that
\[\sum\limits_{\varkappa,\lambda}h_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}y_{\varkappa\lambda}}{x_{\varkappa}x_{\lambda}} = -\frac{2M(x, y)h(x)}{\prod(x_{\lambda})},\]
where \(M(x, y)\) is a polynomial of degree three in \(x\) and of degree one in \(y\). For \(y = x\) it turns into a function of degree four of \(x\) which, as its representation shows, has the value \([\alpha,\penalty300  \beta,\penalty300  \alpha\beta]^2\) for \(x_{\alpha} = x_{\beta} = 0\) and must therefore, by \Go{en-F32-s3}{§ 3}, be identical with \(F(x)\). It follows that
\[\sum\limits_{\varkappa,\lambda}{}_1^7 h_{\varkappa\lambda}\frac{g_{\varkappa}g_{\lambda}x_{\varkappa\lambda}}{x_{\varkappa}x_{\lambda}} = -\frac{2F(x)h(x)}{\prod(x_{\lambda})}. \tag{24.}\]

\NFolio{F32}{303}\Head{\SecMark{F32-s8}{§ 8. The root functions of orders two and three}§ 8.}
\Head{The root functions of orders two and three.}
If \(a_{\alpha\beta} = a_{\beta\alpha}\) (\(\alpha,\penalty300  \beta = 1,\penalty300  2,\penalty300  \ldots n\)) are any quantities that form a symmetric system of rank three, and if \(u_1\), \(\ldots\) \(u_n\) are variables, then the quadratic form \(\sum a_{\alpha\beta}u_{\alpha}u_{\beta}\) can be transformed by linear substitutions into \(2pq - 2r^2\), where \(p\), \(q\), \(r\) are linear functions of \(u_1\), \(\ldots\) \(u_n\), say
\[p = \sum p^2_{\lambda}u_{\lambda}, \quad q = \sum q^2_{\lambda}u_{\lambda}, \quad r = \sum r_{\lambda}u_{\lambda}.\]
Accordingly \(a_{\alpha\beta} = p^2_{\alpha}q^2_{\beta} + p^2_{\beta}q^2_{\alpha} - 2r_{\alpha}r_{\beta}\). If we now assume further that \(a_{\alpha\alpha} = 0\), then \(p^2_{\alpha}q^2_{\alpha} = r^2_{\alpha}\). If the signs of the \(n\) quantities \(p_{\alpha}\) are chosen arbitrarily, those of the quantities \(q_{\alpha}\) can therefore be chosen so that \(r_{\alpha} = p_{\alpha}q_{\alpha}\). Thus \(2n\) quantities \(p_{\alpha}\), \(q_{\alpha}\) can be determined so that
\[a_{\alpha\beta} = (p_{\alpha}q_{\beta} - p_{\beta}q_{\alpha})^2.\]
If we now set \(\sqrt{a_{\alpha\beta}} = p_{\alpha}q_{\beta} - p_{\beta}q_{\alpha}\), then \(\sqrt{a_{\beta\alpha}} = -\sqrt{a_{\alpha\beta}}\), and in the alternating system \(\sqrt{a_{\alpha\beta}}\) all determinants of order three vanish.

If \(x\) is a point on the curve \(F(x) = 0\), as will be assumed in what follows, then by \Go{en-F32-s7}{§ 7} all determinants of order four vanish in the system
\[x_{\alpha\beta} \qquad (\alpha, \beta = 0, 1, \ldots 7),\]
and the rank of this system is equal to three. Therefore the signs of the roots\FA{q-F32-8-1}
\[\sqrt{x_{\alpha\beta}} \qquad (\alpha, \beta = 0, 1, \ldots 7)\tag{1.}\]
can be chosen so that their system becomes alternating and of rank two, and hence so that the relations
\[\sqrt{x_{\beta\alpha}} = -\sqrt{x_{\alpha\beta}}, \quad \sqrt{x_{\alpha\beta}}\sqrt{x_{\gamma\delta}} + \sqrt{x_{\alpha\gamma}}\sqrt{x_{\delta\beta}} + \sqrt{x_{\alpha\delta}}\sqrt{x_{\beta\gamma}} = 0\tag{2.}\]
hold between these roots. These equations, which give the connection between the roots, remain unchanged if we reverse the signs in a row and the corresponding column of the system \Go{en-q-F32-8-1}{(1.)}, or if we give all its elements the opposite sign. Therefore the signs of the roots \(\sqrt{x_{01}}\), \(\ldots\) \(\sqrt{x_{07}}\) and \(\sqrt{x_{12}}\) can be taken arbitrarily. But by these all the other signs are determined, according to the formulas\FA{q-F32-8-3}
\[x_{12}x_{\beta} + x_{1\beta}x_2 - x_{2\beta}x_1 = 2\sqrt{x_{02}}\sqrt{x_{12}}\sqrt{x_{0\beta}}\sqrt{x_{1\beta}}, \quad \sqrt{x_{01}}\sqrt{x_{\alpha\beta}} = \sqrt{x_{0\alpha}}\sqrt{x_{1\beta}} - \sqrt{x_{0\beta}}\sqrt{x_{1\alpha}}. \tag{3.}\]

By what was developed above, 16 quantities \(p_{\alpha}\), \(p'_{\alpha}\) can be \NFolio{F32}{304}determined so that
\[\sqrt{x_{\alpha\beta}} = p_{\alpha}p'_{\beta} - p_{\beta}p'_{\alpha}.\tag{4.}\]
For example, we can set
\[p_{\alpha} = \frac{\sqrt{x_{0\alpha}}}{\sqrt{x_{01}}}, \quad p'_{\alpha} = \sqrt{x_{1\alpha}},\]
where \(\sqrt{x_{1\alpha}}\) is defined by equation \Go{en-q-F32-8-3}{(3.)}.

If \(y\) is likewise a point on the curve of order four, and if we determine the quantities \(q_{\alpha}\), \(q'_{\alpha}\) so that \(\sqrt{y_{\alpha\beta}} = q_{\alpha}q'_{\beta} - q_{\beta}q'_{\alpha}\), then by equation \Go{en-q-F32-7-10}{(10.)} \Go{en-F32-s7}{§ 7}
\[\sum\limits_{\lambda}{}_0^7 g_{\lambda}(p_{\alpha}p'_{\lambda} - p_{\lambda}p'_{\alpha})^2(q_{\beta}q'_{\lambda} - q_{\lambda}q'_{\beta})^2 = 0.\]
Since this equation holds for all pairs of values \(\alpha,\penalty300  \beta = 0,\penalty300  1,\penalty300  \ldots 7\), it must also be true, if \(f(p,\penalty300  p'; q,\penalty300  q')\) is an arbitrary homogeneous quadratic function of \(p\), \(p'\) on the one hand and of \(q\), \(q'\) on the other, that\FA{q-F32-8-5}
\[\sum g_{\lambda}f(p_{\lambda}, p'_{\lambda}; q_{\lambda}, q'_{\lambda}) = 0,\tag{5.}\]
and it follows that for every homogeneous function of degree four
\[\sum g_{\lambda}f_4(p_{\lambda}, p'_{\lambda}) = 0. \tag{6.}\]
If we take
\[f(p, p'; q, q') = (p_{\alpha}p' - pp'_{\alpha})(p_{\beta}p' - pp'_{\beta})(q_{\gamma}q' - qq'_{\gamma})(q_{\delta}q' - qq'_{\delta}),\]
where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are any four of the indices 0, 1, \(\ldots\) 7, equal or different, we get\FA{q-F32-8-7}
\[\sum\limits_{\lambda}g_{\lambda}\sqrt{x_{\alpha\lambda}}\sqrt{x_{\beta\lambda}}\sqrt{y_{\gamma\lambda}}\sqrt{y_{\delta\lambda}} = 0. \tag{7.}\]
This formula can be seen as a generalization of equation \Go{en-q-F32-7-10}{(10.)} \Go{en-F32-s7}{§ 7}. For if \(\alpha = \beta\) and \(\gamma = \delta\), it turns into \(\sum g_{\lambda}x_{\alpha\lambda}y_{\gamma\lambda} = 0\), and this equation must be an identity in \(x\) (and likewise in \(y\)), because it holds for all points of the curve \(F(x) = 0\) and is only of degree one.

If the indices \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are different, the sum \Go{en-q-F32-8-7}{(7.)} consists of only four terms. If we take for \(y\) a point of contact of the bitangent \(y_{\gamma\varepsilon} = 0\), we see that there is a linear equation between any three of the products
\[\sqrt{x_{\alpha\lambda}}\sqrt{x_{\beta\lambda}},\]
where \(\lambda\) runs through the six of the indices 0, 1, \(\ldots\) 7 that are different from \(\alpha\) and \(\beta\). These equations can be obtained in the following way: By formula \Go{en-q-F32-7-6}{(6.)} \Go{en-F32-s7}{§ 7}
\[\sum\limits_{\lambda}g_{\lambda}a^{(\nu)}_{\lambda}x_{\alpha\lambda} = 0 \qquad (\nu = 0, 1, 2, 3),\]
\NFolio{F32}{305}and so
\[\sum\limits_{\lambda}g_{\lambda}a^{(\nu)}_{\lambda}(p_{\alpha}p'_{\lambda} - p_{\lambda}p'_{\alpha})^2 = 0,\]
and therefore, if \(f_2(p, p')\) is an arbitrary quadratic function,
\[\sum\limits_{\lambda}g_{\lambda}a^{(\nu)}_{\lambda}f_2(p_{\lambda}, p'_{\lambda}) = 0.\]
Consequently\FA{q-F32-8-8}
\[\sum\limits_{\lambda}g_{\lambda}a^{(\nu)}_{\lambda}\sqrt{x_{\alpha\lambda}}\sqrt{x_{\beta\lambda}} = 0. \tag{8.}\]
By combining these equations we find
\[\sum\limits_{\lambda}g_{\lambda}f_{\lambda\varrho\sigma\tau}\sqrt{x_{\alpha\lambda}}\sqrt{x_{\beta\lambda}} = 0,\]
where \(\lambda\) runs only through the three indices different from \(\alpha\), \(\beta\), \(\varrho\), \(\sigma\), \(\tau\). Let these be \(\gamma\), \(\delta\), \(\varepsilon\). By formula \Go{en-q-F32-7-5}{(5.)} \Go{en-F32-s7}{§ 7} the equation we have obtained can also be written in this way:
\[f_{\alpha\beta\delta\varepsilon}\sqrt{x_{\alpha\gamma}}\sqrt{x_{\beta\gamma}} + f_{\alpha\beta\varepsilon\gamma}\sqrt{x_{\alpha\delta}}\sqrt{x_{\beta\delta}} + f_{\alpha\beta\gamma\delta}\sqrt{x_{\alpha\varepsilon}}\sqrt{x_{\beta\varepsilon}} = 0,\]
or, in other letters,\FA{q-F32-8-9}
\[f_{\varkappa\lambda\beta\gamma}\sqrt{x_{\varkappa\alpha}}\sqrt{x_{\lambda\alpha}} + f_{\varkappa\lambda\gamma\alpha}\sqrt{x_{\varkappa\beta}}\sqrt{x_{\lambda\beta}} + f_{\varkappa\lambda\alpha\beta}\sqrt{x_{\varkappa\gamma}}\sqrt{x_{\lambda\gamma}} = 0. \tag{9.}\]

If \(x\) is an arbitrary point, then by \Go{en-q-F32-7-14}{(14.)} \Go{en-F32-s7}{§ 7}\FA{q-F32-8-10}
\[f^2_{\alpha\beta\gamma\delta}F(x) = N(\sqrt{x_{\alpha\beta}x_{\gamma\delta}} + \sqrt{x_{\alpha\gamma}x_{\delta\beta}} + \sqrt{x_{\alpha\delta}x_{\beta\gamma}}). \tag{10.}\]
At the point of intersection (cf. \Go{en-q-F32-3-12}{(12.)} \Go{en-F32-s3}{§ 3}) of the bitangents \(x_{\alpha\gamma} = 0\) and \(x_{\beta\gamma} = 0\) we therefore have, by \Go{en-q-F32-5-18}{(18.)} and \Go{en-q-F32-5-19}{(19.)}, \Go{en-F32-s5}{§ 5},
\[F(x) = (g_{\alpha}g_{\beta}\sideset{}{'}\prod\limits_{\lambda}f_{\alpha\beta\gamma\lambda})^2.\]
The norm of the left-hand side of equation \Go{en-q-F32-8-9}{(9.)} is a polynomial of degree four which vanishes for all points of the curve \(F(x) = 0\) and can therefore differ from \(F(x)\) only by a constant factor. We find this factor by setting \(x_{\varkappa\alpha} = x_{\varkappa\beta} = 0\), and so get the formula\FA{q-F32-8-11}
\[(f_{\varkappa\lambda\beta\gamma}f_{\varkappa\lambda\gamma\alpha}f_{\varkappa\lambda\alpha\beta})^2F(x) = N(f_{\varkappa\lambda\beta\gamma}\sqrt{x_{\varkappa\alpha}x_{\lambda\alpha}} + f_{\varkappa\lambda\gamma\alpha}\sqrt{x_{\varkappa\beta}x_{\lambda\beta}} + f_{\varkappa\lambda\alpha\beta}\sqrt{x_{\varkappa\gamma}x_{\lambda\gamma}}). \tag{11.}\]
From this we also obtain the value of \(F(x)\) at the point of intersection of the two bitangents \(x_{\varkappa\alpha} = 0\) and \(x_{\lambda\beta} = 0\). Accordingly the function \(F(x)\) has the following values at the points of intersection of the bitangents:\FA{q-F32-8-12}
\[\left\{ \begin{aligned} a_1, a_2 &: (g_1g_2f_{123}f_{124}f_{125}f_{126}f_{127})^2, \\ a_1, a_{12} &: (g_0g_2f_{123}f_{124}f_{125}f_{126}f_{127})^2, \\ a_{12}, a_{13} &: (g_2g_3g^3_4g^3_5g^3_6g^3_7f_{123}f_{567}f_{467}f_{457}f_{456})^2, \\ a_1, a_{23} &: (g^3_1g_4g_5g_6g_7f^3_{123}f_{145}f_{146}f_{147}f_{156}f_{157}f_{167})^2, \\ a_{12}, a_{34} &: (g_0g^2_5g^2_6g^2_7f^3_{567}f_{125}f_{126}f_{127}f_{345}f_{346}f_{347})^2. \end{aligned} \right. \tag{12.}\]

\NFolio{F32}{306}If we write equation \Go{en-q-F32-8-8}{(8.)} in the form
\[\sum\limits_{\lambda}g_{\lambda}a^{(\nu)}_{\lambda}\sqrt{x_{\lambda\alpha}}\sqrt{x_{\alpha\beta}}\sqrt{x_{\beta\lambda}} = 0,\]
we can draw conclusions from it similar to those from equation \Go{en-q-F32-7-6}{(6.)} \Go{en-F32-s7}{§ 7}. Thus four quantities \(u^{(0)}\), \(u'\), \(u''\), \(u'''\) can be determined so that\FA{q-F32-8-13}
\[\sqrt{x_{\beta\gamma}}\sqrt{x_{\gamma\alpha}}\sqrt{x_{\alpha\beta}} = (u, a_{\alpha}, a_{\beta}, a_{\gamma}) = u_{\alpha\beta\gamma} \qquad (\alpha, \beta, \gamma = 0, 1, \ldots 7).\tag{13.}\]
To see the geometric meaning of the plane \(u\) that is assigned in this way to a point \(x\) on the curve \(F(x) = 0\), I square the equation we have obtained. It then shows that the quadratic function \((\sum\limits_{\nu}u^{(\nu)}y^{(\nu)})^2\) of the variables \(y^{(0)}\), \(y'\), \(y''\), \(y'''\) has the value \(x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}\) at the point of intersection \Go{en-q-F32-7-20s}{(20*.)} \Go{en-F32-s7}{§ 7} of the three planes \(\eta_{\alpha} = 0\), \(\eta_{\beta} = 0\), \(\eta_{\gamma} = 0\). But this more than determines it. Since the function \(H(x, y)\) has the very same property by \Go{en-q-F32-7-20}{(20.)} \Go{en-F32-s7}{§ 7}, we have
\[H(x, y) = (\sum\limits_{\nu}u^{(\nu)}y^{(\nu)})^2.\]
In \Go{en-F32-s7}{§ 7} I assigned to every point \(x\) of the plane \(E_0\) a definite surface of degree two \(G(x, u) = 0\) or \(H(x, y) = 0\). If \(x\) lies on the curve \(F(x) = 0\), the surface \(G(x, u) = 0\) becomes a conic, and \(\sqrt{H(x, y)} = 0\) is the equation of its plane. But the coordinates of the plane \(u\) in which the conic \(G(x, u) = 0\) lies satisfy the equations \(\frac{\partial G}{\partial u^{(\mu)}} = 0\) or\FA{q-F32-8-14}
\[\sum\limits_{\nu}{}_0^3 x^{\mu,\nu}u^{(\nu)} = 0 \qquad (\mu = 0, 1, 2, 3), \tag{14.}\]
the first of which says that the plane \(u\) passes through the point \(x\) corresponding to it, and which can also be replaced by the equations
\[x_{\lambda\alpha}u_{\beta\gamma\delta} - x_{\lambda\beta}u_{\alpha\gamma\delta} + x_{\lambda\gamma}u_{\alpha\beta\delta} - x_{\lambda\delta}u_{\alpha\beta\gamma} = 0.\tag{15.}\]
Since they are linear in \(x\) and in \(u\), they allow the systems of variables \(x\) and \(u\) to be expressed rationally by each other. If we regard \(x\) as given, then because of the condition \(F(x) = 0\) the fourth of the equations \Go{en-q-F32-8-14}{(14.)} is a consequence of the first three. If we regard \(u\) as given and arrange the equations according to \(x'\), \(x''\), \(x'''\), then, since these coordinates are not all zero, the third and fourth equations are a consequence of the first two; in other words, the four determinants of order three formed from the system of their coefficients vanish. This gives the conditions \NFolio{F32}{307}that restrict the variability of \(u\). Geometrically they say that the plane \(u\) envelops a developable surface of the sixth class.

Since the function \(\sqrt{H(x, y)} = \sum u^{(\nu)}y^{(\nu)}\) is equal to \(\sqrt{x_{\beta\gamma}}\sqrt{x_{\gamma\alpha}}\sqrt{x_{\alpha\beta}}\) at the point \(\eta_\alpha = \eta_\beta = \eta_\gamma = 0\), we have (cf. \emph{Weber, Theorie der Abelschen Functionen vom Geschlecht} 3, p. 120, formula \Go{en-q-F32-8-5}{(5.)}), if \(x\) lies on the curve \(F(x) = 0\) but \(y\) is an arbitrary point of space,\FA{q-F32-8-16}
\[\left\{\begin{aligned} f_{\alpha\beta\gamma\delta}\sqrt{H(x, y)} = {} & \eta_\alpha\sqrt{x_{\gamma\delta}}\sqrt{x_{\delta\beta}}\sqrt{x_{\beta\gamma}} - \eta_\beta\sqrt{x_{\delta\alpha}}\sqrt{x_{\alpha\gamma}}\sqrt{x_{\gamma\delta}} \\ & + \eta_\gamma\sqrt{x_{\alpha\beta}}\sqrt{x_{\beta\delta}}\sqrt{x_{\delta\alpha}} - \eta_\delta\sqrt{x_{\beta\gamma}}\sqrt{x_{\gamma\alpha}}\sqrt{x_{\alpha\beta}},\end{aligned}\right. \tag{16.}\]
and in particular, if we set \(\delta = 0\) and \(y^{(0)} = 0\),
\[f_{\alpha\beta\gamma}\sqrt{L(x, y)} = y_\alpha\sqrt{x_{\beta\gamma}}\sqrt{x_{0\beta}}\sqrt{x_{0\gamma}} + y_\beta\sqrt{x_{\gamma\alpha}}\sqrt{x_{0\gamma}}\sqrt{x_{0\alpha}} + y_\gamma\sqrt{x_{\alpha\beta}}\sqrt{x_{0\alpha}}\sqrt{x_{0\beta}}. \tag{17.}\]
Besides the formulas \Go{en-q-F32-8-3}{(3.)} and those derived from them there is yet another rational equation between the roots \Go{en-q-F32-8-1}{(1.)}, by which, once the seven roots \(\sqrt{x_{0\alpha}}\) have been chosen arbitrarily, the sign of \(\sqrt{x_{12}}\) is determined as well. But before I can go on to derive this relation, I must develop some auxiliary formulas from the theory of conics.

\Head{\SecMark{F32-s9}{§ 9. Determination of a conic by five of its tangents}§ 9. Determination of a conic by five of its tangents.}
If, as in \Go{en-F32-s7}{§ 7}, we set
\[(u, a_\alpha, a_\beta) = u_{\alpha\beta} \qquad (\alpha, \beta = 1, 2, \ldots 5),\]
then by \Go{en-q-F32-2-2}{(2.)} \Go{en-F32-s2}{§ 2} the expression
\[T(u) = 2f_{\alpha\beta\varepsilon}f_{\gamma\delta\varepsilon}u_{\alpha\gamma}u_{\delta\beta} - 2f_{\alpha\gamma\varepsilon}f_{\delta\beta\varepsilon}u_{\alpha\beta}u_{\gamma\delta}\tag{1.}\]
has the same value for all even permutations \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) of the numbers \(1,\penalty300  2,\penalty300  \ldots 5\) (and for \(u = a_6\) it is equal to \(-2g_7\), for \(u = a_7\) equal to \(2g_6\)). The equation \(T(u) = 0\) represents the curve of the second class determined by the five tangents \(a_1,\penalty300  a_2,\penalty300  \ldots a_5\). If
\[T(u, v) = f_{\alpha\beta\varepsilon}f_{\gamma\delta\varepsilon}(u_{\alpha\gamma}v_{\delta\beta} + u_{\delta\beta}v_{\alpha\gamma}) - f_{\alpha\gamma\varepsilon}f_{\delta\beta\varepsilon}(u_{\alpha\beta}v_{\gamma\delta} + u_{\gamma\delta}v_{\alpha\beta})\tag{2.}\]
is the polar of \(T(u)\), then\FA{q-F32-9-3}
\[T(a_\alpha, a_\beta) = f_{\alpha\beta\gamma}f_{\alpha\beta\delta}f_{\alpha\beta\varepsilon}f_{\gamma\delta\varepsilon} = t_{\alpha\beta} = t_{\beta\alpha}, \tag{3.}\]
where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) is an even permutation of the numbers \(1,\penalty300  2,\penalty300  \ldots 5\). The equation of the point of contact of the tangent \(a_\alpha\) with \NFolio{F32}{308}the curve \(T(u) = 0\) is \(T(a_\alpha, u) = 0\). If \(x\) is the point of contact, and if we set
\[T(a_\alpha, u) = \sum x^{(\nu)}u^{(\nu)},\]
we get for \(u = a_\beta\) the equation \(t_{\alpha\beta} = x_\beta\). The coordinates of the point of contact of the tangent \(a_\alpha\) thus satisfy the equations
\[x_1 : x_2 : \ldots : x_5 = t_{\alpha 1} : t_{\alpha 2} : \ldots : t_{\alpha 5}.\]
If we set
\[x' = u''v''' - u'''v'', \quad x'' = u'''v' - u'v''', \quad x''' = u'v'' - u''v',\]
then\FA{q-F32-9-4}
\[T(u, v)^2 - T(u)T(v) = S(x)\tag{4.}\]
becomes a quadratic function of \(x\), and \(S(x) = 0\) is the equation of the conic \(T(u) = 0\) in point coordinates. By \Go{en-q-F32-9-3}{(3.)} and \Go{en-q-F32-9-4}{(4.)}, at the point of intersection \Go{en-q-F32-3-12}{(12.)} \Go{en-F32-s3}{§ 3} of the two lines \(a_\alpha\) and \(a_\beta\) we have
\[S(x) = t_{\alpha\beta}^2. \tag{5.}\]
If, therefore, \(f(x)\) and \(f_{\varkappa\lambda}\) have the same meaning as in \Go{en-F32-s3}{§ 3}, then in the way in which formula (17.) was obtained there we find the equation
\[S(x)f(x) = \sideset{}{'}\sum f_{\alpha\beta}t_{\alpha\beta}f_{\gamma\delta\varepsilon}x_\gamma x_\delta x_\varepsilon \tag{6.}\]
\(\gamma\), \(\delta\), \(\varepsilon\) run through the ten different triples of the numbers from 1 to 5, and \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) is each time an even permutation of these numbers. If we set \(f(x) = x_5\), we get
\[\left\{\begin{aligned} S(x) = {} & f_{125}f_{345}(t_{12}x_3x_4 + t_{34}x_1x_2) \\ & + f_{135}f_{425}(t_{13}x_4x_2 + t_{42}x_1x_3) \\ & + f_{145}f_{235}(t_{14}x_2x_3 + t_{23}x_1x_4). \end{aligned}\right. \tag{7.}\]
The formulas above for the functions \(S\) and \(T\) are sufficient for what follows. Because of the many analogies between the theory of these expressions and the theory developed here, I mention the following theorems as well: The function \(T\) can be brought\Rem{6} into the form
\[f_{\alpha\beta\gamma}^2T(u) = t_{\beta\gamma}u_{\gamma\alpha}u_{\alpha\beta} + t_{\gamma\alpha}u_{\alpha\beta}u_{\beta\gamma} + t_{\alpha\beta}u_{\beta\gamma}u_{\gamma\alpha},\tag{8.}\]
and the function \(S\) into the form
\[f_{\alpha\beta\gamma}^2S(x) = N(\sqrt{t_{\beta\gamma}x_\alpha} + \sqrt{t_{\gamma\alpha}x_\beta} + \sqrt{t_{\alpha\beta}x_\gamma}). \tag{9.}\]
If we set \(t_{\alpha\alpha} = 0\) and \(t_{0\alpha} = t_{\alpha 0} = x_\alpha\), then quantities \(p_\alpha\), \(q_\alpha\) \((\alpha = 0,\penalty300  1,\penalty300  \ldots 5)\) can be determined so that
\[\sqrt{t_{\alpha\beta}} = p_\alpha q_\beta - p_\beta q_\alpha = -\sqrt{t_{\beta\alpha}},\tag{10.}\]
\NFolio{F32}{309}provided that \(x\) is a point on the conic \(S(x) = 0\). Accordingly
\[\sqrt{t_{\alpha\beta}}\sqrt{t_{\gamma\delta}} + \sqrt{t_{\alpha\gamma}}\sqrt{t_{\delta\beta}} + \sqrt{t_{\alpha\delta}}\sqrt{t_{\beta\gamma}} = 0. \tag{11.}\]
The rank of the system \(\sqrt{t_{\alpha\beta}}\) is equal to 2, that of the system \(t_{\alpha\beta}\) equal to 3, that of the system \(\sqrt{t_{\alpha\beta}}^3\) equal to 4. Finally, the determinant of order five is
\[|t_{\alpha\beta}^2| = 96\,\Pi(t_{\alpha\beta}) \qquad (\alpha, \beta = 1, \ldots 5).\]
If \(g_\lambda\) and \(h_\lambda\) are arbitrary constants, then
\[\begin{vmatrix} 0 & 0 & 0 & g_1 & \ldots & g_5 \\ 0 & 0 & 0 & h_1 & \ldots & h_5 \\ 0 & 0 & 0 & x_1 & \ldots & x_5 \\ g_1 & h_1 & x_1 & t_{11} & \ldots & t_{15} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ g_5 & h_5 & x_5 & t_{51} & \ldots & t_{55} \end{vmatrix} = (g, h, a', a'', a''')^2S(x).\]
If we set
\[\sideset{}{'}\sum f_{\alpha\beta\gamma}f_{\delta\varepsilon}x_\alpha x_\beta x_\gamma y_\delta y_\varepsilon = f(x)L(x, y),\]
then \(L(x,\penalty300  y) = L(y,\penalty300  x)\) is a \emph{polynomial} in \(x\), and \(L(x, y) = 0\) is the condition for the line joining the two points \(x\), \(y\) to touch the conic \(S(x) = 0\). The relations between the roots can also be defined as follows: If we set
\[f_{123}f_{124}f_{125}f_{134}f_{135}f_{145}f_{234}f_{235}f_{245}f_{345} = t,\]
then
\[t_{\beta\gamma}t_{\gamma\alpha}t_{\alpha\beta} = f_{\alpha\beta\gamma}^2t, \quad t_{\alpha\beta}t_{\alpha\gamma}t_{\alpha\delta}t_{\gamma\delta}t_{\delta\beta}t_{\beta\gamma} = t^2f_{\beta\gamma\delta}f_{\alpha\gamma\delta}f_{\alpha\beta\delta}f_{\alpha\beta\gamma}.\]
From these equations it follows that the roots of the quantities
\[t_{\alpha\beta} \qquad (\alpha, \beta = 1, \ldots 5)\]
can be chosen so that
\[\sqrt{t_{\beta\gamma}}\sqrt{t_{\gamma\alpha}}\sqrt{t_{\alpha\beta}} = f_{\alpha\beta\gamma}\sqrt{t},\]
where \(\sqrt{t}\) denotes either one of the two roots of \(t\).

\Head{\SecMark{F32-s10}{§ 10. Second definition of the root functions}§ 10. Second definition of the root functions.}
The expression \(T\) changes sign when the indices \(1,\penalty300  2,\penalty300  \ldots 5\) are replaced by an odd permutation of them, while \NFolio{F32}{310}the expression \(S\) remains unchanged under all interchanges of the indices. I now denote these expressions by \(T_{67} = -T_{76}\) and \(S_{67} = S_{76}\). If \(T_{67} = \sum\limits_{\mu,\nu} k_{\mu\nu}u^{(\mu)}u^{(\nu)}\), and if the function defined in \Go{en-F32-s2}{§ 2} is
\[L(x, y) = \sum\limits_{\mu,\nu} L_{\mu\nu}y^{(\mu)}y^{(\nu)} = (\sum U^{(\nu)}y^{(\nu)})(\sum V^{(\nu)}y^{(\nu)}),\]
then I set\FA{q-F32-10-1}
\[\sum\limits_{\mu,\nu} k_{\mu\nu}U^{(\mu)}V^{(\nu)} = \sum k_{\mu\nu}L_{\mu\nu} = R_{67} = -R_{76}. \tag{1.}\]
By the equation \(L(x, y) = 0\) there corresponds to every point \(x\) a pair of lines \(U\), \(V\) whose vertex is \(x\). The curve of degree three \(R_{67}(x) = 0\) is the locus of the points whose corresponding pairs of lines are harmonic polars with respect to the conic \(T_{67}(u) = 0\). In a similar way, if \(\alpha\), \(\beta\) are any two of the indices \(1,\penalty300  2,\penalty300  \ldots 7\), I define the expressions
\[R_{\alpha\beta} = -R_{\beta\alpha}, \quad S_{\alpha\beta} = S_{\beta\alpha}, \quad T_{\alpha\beta} = -T_{\beta\alpha}. \tag{2.}\]
The quantities \(k_{\mu\nu}\) are quadratic functions of \(a_5\), \(k_{\mu\nu} = \sum\limits_{\varrho,\sigma} k_{\mu\nu,\varrho\sigma}a_5^{(\varrho)}a_5^{(\sigma)}\), which vanish when \(a_5 = a_1,\penalty300  a_2,\penalty300  a_3,\penalty300  a_4\). If we insert this expression into formula \Go{en-q-F32-10-1}{(1.)}, we get \(R_{67} = \sum\limits_{\varrho,\sigma} K_{\varrho\sigma}a_5^{(\varrho)}a_5^{(\sigma)}\), where
\[K_{\varrho\sigma} = \sum\limits_{\mu,\nu} L_{\mu\nu}k_{\mu\nu,\varrho\sigma}.\]
Likewise
\[-R_{57} = \sum\limits_{\varrho,\sigma} K_{\varrho\sigma}a_6^{(\varrho)}a_6^{(\sigma)}, \quad -R_{65} = \sum\limits_{\varrho,\sigma} K_{\varrho\sigma}a_7^{(\varrho)}a_7^{(\sigma)},\]
whereas for \(\lambda = 1,\penalty300  2,\penalty300  3,\penalty300  4\) we have \(\sum\limits_{\varrho,\sigma} K_{\varrho\sigma}a_\lambda^{(\varrho)}a_\lambda^{(\sigma)} = 0\). But now, by \Go{en-q-F32-2-1}{(1.)} \Go{en-F32-s2}{§ 2}, \(\sum\limits_\lambda{}_1^7\, g_\lambda \sum\limits_{\varrho,\sigma} K_{\varrho\sigma}a_\lambda^{(\varrho)}a_\lambda^{(\sigma)} = 0\), and therefore \(g_5R_{67} + g_6R_{75} + g_7R_{56} = 0\), and in general\FA{q-F32-10-3}
\[g_\alpha R_{\beta\gamma} + g_\beta R_{\gamma\alpha} + g_\gamma R_{\alpha\beta} = 0, \tag{3.}\]
and hence also\FA{q-F32-10-4}
\[R_{\alpha\beta}R_{\gamma\delta} + R_{\alpha\gamma}R_{\delta\beta} + R_{\alpha\delta}R_{\beta\gamma} = 0. \tag{4.}\]
At the points of intersection of the lines \(a_\alpha\) and \(a_\beta\) we have \(L(x,\penalty300  y) = [\alpha,\penalty300  \beta,\penalty300  \alpha\beta]y_\alpha y_\beta\). If we replace \(y^{(\mu)}y^{(\nu)}\) in this by \(k_{\mu\nu}\), we see by formula \Go{en-q-F32-9-3}{(3.)} \Go{en-F32-s9}{§ 9} that at this point\FA{q-F32-10-5}
\[R_{67} = [\alpha, \beta, \alpha\beta]t_{\alpha\beta} \qquad (\alpha, \beta = 1, 2, \ldots 5).\tag{5.}\]
By an argument already used several times, therefore,
\[R_{67}(x) = \sideset{}{'}\sum f_{\alpha\beta\gamma}[\delta, \varepsilon, \delta\varepsilon]x_\alpha x_\beta x_\gamma, \tag{6.}\]
where \(\alpha\), \(\beta\), \(\gamma\) run through all triples of the numbers 1, 2, 3, 4, 5 and \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) is an even permutation of these numbers. If in equation \Go{en-q-F32-4-5}{(5.)} \Go{en-F32-s4}{§ 4} we replace \(y^{(\mu)}y^{(\nu)}\) by \(k_{\mu\nu}\), we \NFolio{F32}{311}find
\[\left\{\begin{aligned} f_{123}^2R_{67} = {} & t_{23}x_1(x_1x_{23} - x_2x_{31} - x_3x_{12}) \\ & + t_{31}x_2(x_2x_{31} - x_3x_{12} - x_1x_{23}) \\ & + t_{12}x_3(x_3x_{12} - x_1x_{23} - x_2x_{31}). \end{aligned}\right. \tag{7.}\]
To arrive at another representation of \(R_{67}\), I consider the function
\[\sideset{}{'}\sum f_{\alpha\beta\gamma}f_{\delta\varepsilon}x_\alpha x_\beta x_\gamma x_{\delta\varepsilon} - R_{67}(x)f(x) = V,\]
which by \Go{en-q-F32-10-5}{(5.)} vanishes at the point \(x_\delta = x_\varepsilon = 0\) \((\delta,\penalty300  \varepsilon = 1,\penalty300  2,\penalty300  \ldots 5)\). But \(V\) also vanishes at the point \(x_\alpha = f = 0\). For if, for example, \(\alpha = 5\), then for \(x_5 = f = 0\) the expression is \(V = \sideset{}{'}\sum f_{\alpha\beta\gamma}f_{\delta\varepsilon}x_\alpha x_\beta x_\gamma x_{\delta\varepsilon}\), where none of \(\alpha\), \(\beta\), \(\gamma\) may be equal to 5. Hence one of the two indices \(\delta\), \(\varepsilon\) is equal to 5, and it follows that \(V = \sum f_{\alpha\beta\gamma}f_{\delta 5}x_\alpha x_\beta x_\gamma x_{\delta 5}\), where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) is an even permutation of the indices 1, 2, 3, 4. But now we have identically \(x_5f_{\gamma\delta} + x_\gamma f_{\delta 5} + x_\delta f_{5\gamma} = f_{5\gamma\delta}f\), and consequently, if \(x_5 = f = 0\), \(\frac{f_{\delta 5}}{x_\delta} = \frac{f_{\gamma 5}}{x_\gamma}\) or \(f_{\delta 5} = kx_\delta\), where \(k\) has the same value for \(\delta = 1,\penalty300  2,\penalty300  3,\penalty300  4\). Hence \(V = kx_1x_2x_3x_4\sum f_{\alpha\beta\gamma}x_{\delta 5}\). But by \Go{en-q-F32-7-9}{(9.)} \Go{en-F32-s7}{§ 7} \(\sum f_{\alpha\beta\gamma}x_{\delta 5} = f_{1234}x_5\), and it follows, since \(x_5 = 0\), that \(V = 0\). The function \(V\) of degree four thus vanishes at the points of intersection of any two of the six lines \(x_1 = 0, \ldots x_5 = 0\), \(f = 0\), and is therefore identically zero. Accordingly
\[R_{67}(x)f(x) = \sideset{}{'}\sum f_{\alpha\beta\gamma}f_{\delta\varepsilon}x_\alpha x_\beta x_\gamma x_{\delta\varepsilon},\tag{8.}\]
and, for example, for \(f(x) = x_5\)\FA{q-F32-10-9}
\[\left\{\begin{aligned} R_{67}(x) = {} & f_{512}f_{534}(x_1x_2x_{34} + x_3x_4x_{12}) \\ & + f_{513}f_{542}(x_1x_3x_{42} + x_4x_2x_{13}) \\ & + f_{514}f_{523}(x_1x_4x_{23} + x_2x_3x_{14}). \end{aligned}\right. \tag{9.}\]

If we now set\FA{q-F32-10-10}
\[P = (\sum\limits_{\mu,\nu} k_{\mu\nu}U^{(\mu)}U^{(\nu)})(\sum\limits_{\mu,\nu} k_{\mu\nu}V^{(\mu)}V^{(\nu)}), \tag{10.}\]
then
\[\begin{gathered} P = \sum\limits_{\varkappa,\lambda,\mu,\nu} k_{\varkappa\lambda}k_{\mu\nu}U^{(\varkappa)}U^{(\lambda)}V^{(\mu)}V^{(\nu)} \\ = \frac{1}{2}\sum k_{\varkappa\lambda}k_{\mu\nu}(U^{(\varkappa)}V^{(\mu)} + U^{(\mu)}V^{(\varkappa)})(U^{(\lambda)}V^{(\nu)} + U^{(\nu)}V^{(\lambda)}) \\ - (\sum k_{\varkappa\lambda}U^{(\varkappa)}V^{(\lambda)})(\sum k_{\mu\nu}U^{(\mu)}V^{(\nu)})\end{gathered}\]
or
\[P = 2\sum k_{\varkappa\lambda}k_{\mu\nu}L_{\varkappa\mu}L_{\lambda\nu} - (\sum k_{\varkappa\lambda}L_{\varkappa\lambda})^2. \tag{11.}\]

\NFolio{F32}{312}If \(x_\alpha = 0\) \((\alpha = 1,\penalty300  2,\penalty300  \ldots 5)\), then \(L(x, y)\) is divisible by \(y_\alpha\). The coordinates \(U^{(\nu)}\) are therefore in the same ratio as the quantities \(a_\alpha^{(\nu)}\), and consequently \(P = 0\). If, further, \(x\) is a point on the line \(x_{67} = 0\), then by formula \Go{en-q-F32-4-2}{(2.)} \Go{en-F32-s4}{§ 4} the line \(U\) passes through the point \(y_6 = y_7 = 0\), and so touches that curve of the third class with the tangents \(a_1, \ldots a_7\) which consists of this point and the conic \(T_{67} = 0\). By the meaning of \(L(x, y)\) the line \(V\) must therefore touch this curve too, and since in general it does not coincide with \(U\), it must be a tangent of the conic \(T_{67} = 0\). Thus \(\sum k_{\mu\nu}V^{(\mu)}V^{(\nu)} = 0\) and consequently \(P = 0\) here too. Since \(P\) is a polynomial of degree six in \(x\) and vanishes for the points of the lines
\[x_1 = 0, \quad \ldots \quad x_5 = 0, \quad x_{67} = 0\]
we have \(P = kx_1x_2x_3x_4x_5x_{67}\), where \(k\) is a constant. At the point \(x_6 = x_7 = 0\), therefore, \(P = -\frac{k}{g_6g_7}[6,\penalty300  7,\penalty300  67]^2\). But at this point \(L(x,\penalty300  y) = [6,\penalty300  7,\penalty300  67]y_6y_7\). Furthermore
\[\sum k_{\mu\nu}a_6^{(\mu)}a_6^{(\nu)} = -2g_7, \quad \sum k_{\mu\nu}a_7^{(\mu)}a_7^{(\nu)} = 2g_6\]
and therefore, by \Go{en-q-F32-10-10}{(10.)}, \(P = -4g_6g_7[6,\penalty300  7,\penalty300  67]^2\). It follows that \(k = 4g_6^2g_7^2\), and consequently
\[P = 4g_6^2g_7^2x_1x_2x_3x_4x_5x_{67}.\]
But now
\[L(x; y, z)^2 - L(x, y)L(x, z) = \frac{1}{4}(x, y, z)^2F(x)\]
or
\[2\sum L_{\varkappa\mu}y^{(\varkappa)}z^{(\mu)}L_{\lambda\nu}y^{(\lambda)}z^{(\nu)} - 2(\sum L_{\mu\nu}y^{(\mu)}y^{(\nu)})(\sum L_{\mu\nu}z^{(\mu)}z^{(\nu)}) = \frac{1}{2}(x, y, z)^2F(x).\]
If in this equation we replace \(y^{(\mu)}y^{(\nu)}\) by \(k_{\mu\nu}\) and \(z^{(\mu)}z^{(\nu)}\) likewise by \(k_{\mu\nu}\), we get
\[2\sum L_{\varkappa\mu}L_{\lambda\nu}k_{\varkappa\lambda}k_{\mu\nu} - 2(\sum k_{\mu\nu}L_{\mu\nu})^2 = -S_{67}(x)F(x)\]
or \Fn{The formulas \Go{en-q-F32-4-2}{(2.)} \Go{en-F32-s4}{§ 4} and \Go{en-q-F32-10-12}{(12.)} indicate two different ways of obtaining the bitangent \(a_{\alpha\beta}\) by means of the function \(L(x, y)\). By the first formula, the vertices of the last pairs of tangents that pass through the point of intersection of the lines \(a_\alpha\) and \(a_\beta\) lie on the line \(a_{\alpha\beta}\), unless they lie on \(a_\alpha\) or \(a_\beta\). By the other, the vertices of the last pairs of tangents that touch the conic \(S_{\alpha\beta} = 0\) lie on the line \(a_{\alpha\beta}\), unless they lie on one of the five of the seven lines \(a_1, \ldots a_7\) that are different from \(a_\alpha\) and \(a_\beta\). These two results are easily derived from each other. For if one of the two last tangents passes through the point of intersection of \(a_\alpha\) and \(a_\beta\), the other touches the conic \(S_{\alpha\beta} = 0\), and conversely.}\FA{q-F32-10-12}
\[(R_{67}(x))^2 - 4g_6^2g_7^2x_1x_2x_3x_4x_5x_{67} = S_{67}(x)F(x). \tag{12.}\]
\NFolio{F32}{313}That the constant factor of \(S_{67}\) is chosen just as in \Go{en-F32-s9}{§ 9} is seen by setting \(x_1 = x_2 = 0\). From this formula we obtain the theorem:

\emph{The points of contact of five bitangents of a curve of order four, any three of which are azygetic, lie on a curve of order three, on which there also lie the points of contact of a certain sixth bitangent. Six such bitangents touch a conic at six points, which likewise lie on that curve of order three.}

\emph{The six bitangents \(a_1, \ldots a_5\), \(a_{67}\) touch a conic. The locus of the vertices of those last pairs of tangents (belonging to the seven base tangents \(a_1, \ldots a_7\)) that are pairs of harmonic polars with respect to this conic is a curve of order three, on which lie the 18 points of contact of those six bitangents with the conic and with the curve of order four.}

Now if \(x\) is a point on the curve \(F(x) = 0\), I understand by \(\sqrt{x_{0\alpha}} = -\sqrt{x_{\alpha 0}}\) either one of the two square roots of \(x_\alpha\), and then by \(\sqrt{x_{\alpha\beta}}\) the one that is determined by the equation\FA{q-F32-10-13}
\[2g_\alpha g_\beta\frac{\sqrt{x_{\alpha\beta}}}{\sqrt{x_{0\alpha}}\sqrt{x_{0\beta}}} = \frac{R_{\alpha\beta}(x)}{\prod\limits_\lambda{}_1^7\sqrt{x_{0\lambda}}}.\tag{13.}\]
By formulas \Go{en-q-F32-10-3}{(3.)} and \Go{en-q-F32-10-4}{(4.)} we then have
\[\sqrt{x_{\alpha\beta}}\sqrt{x_{\gamma\delta}} + \sqrt{x_{\alpha\gamma}}\sqrt{x_{\delta\beta}} + \sqrt{x_{\alpha\delta}}\sqrt{x_{\beta\gamma}} = 0, \tag{14.}\]
and it follows that the roots are chosen in the very same way as in \Go{en-F32-s8}{§ 8}. But to the conditions laid down there one more has been added, and with its help a new relation of degree two between the root functions will now be derived.

From formula \Go{en-q-F32-10-9}{(9.)} and the equation
\[f_{512}f_{534} + f_{513}f_{542} + f_{514}f_{523} = 0\]
it follows that
\[\begin{aligned} R_{67} = {} & f_{512}f_{534}(x_1(x_2x_{34} - x_4x_{23}) + x_3(x_4x_{12} - x_2x_{41})) \\ & + f_{513}f_{542}(x_1(x_3x_{24} - x_4x_{23}) + x_2(x_4x_{13} - x_3x_{41})). \end{aligned}\]
But now, because \(x\) lies on the curve \(F(x) = 0\),
\[\begin{aligned} x_2x_{34} - x_4x_{23} & = (\sqrt{x_{02}}\sqrt{x_{34}} + \sqrt{x_{04}}\sqrt{x_{23}})(\sqrt{x_{02}}\sqrt{x_{34}} - \sqrt{x_{04}}\sqrt{x_{23}}) \\ & = \sqrt{x_{03}}\sqrt{x_{24}}(\sqrt{x_{02}}\sqrt{x_{34}} - \sqrt{x_{04}}\sqrt{x_{23}})\end{aligned}\]
and
\[x_4x_{12} - x_2x_{41} = -\sqrt{x_{01}}\sqrt{x_{24}}(\sqrt{x_{04}}\sqrt{x_{12}} - \sqrt{x_{02}}\sqrt{x_{41}}),\]
\NFolio{F32}{314}and therefore
\[\begin{aligned} & x_1(x_2x_{34} - x_4x_{23}) + x_3(x_4x_{12} - x_2x_{41}) \\ & = \sqrt{x_{01}}\sqrt{x_{03}}\sqrt{x_{24}}(\sqrt{x_{02}}(\sqrt{x_{01}}\sqrt{x_{34}} + \sqrt{x_{03}}\sqrt{x_{41}}) - \sqrt{x_{04}}(\sqrt{x_{01}}\sqrt{x_{23}} + \sqrt{x_{03}}\sqrt{x_{12}})) \\ & = -2\sqrt{x_{01}}\sqrt{x_{02}}\sqrt{x_{03}}\sqrt{x_{04}}\sqrt{x_{13}}\sqrt{x_{24}}. \end{aligned}\]
Likewise
\[x_1(x_3x_{24} - x_4x_{23}) + x_2(x_4x_{13} - x_3x_{41}) = -2\sqrt{x_{01}}\sqrt{x_{02}}\sqrt{x_{03}}\sqrt{x_{04}}\sqrt{x_{12}}\sqrt{x_{34}},\]
and it follows that
\[R_{67} = 2\sqrt{x_{01}}\sqrt{x_{02}}\sqrt{x_{03}}\sqrt{x_{04}}(f_{512}f_{534}\sqrt{x_{13}}\sqrt{x_{42}} - f_{513}f_{542}\sqrt{x_{12}}\sqrt{x_{34}}),\]
and so, by \Go{en-q-F32-10-13}{(13.)},\FA{q-F32-10-15}
\[\varepsilon g_6g_7\sqrt{x_{05}}\sqrt{x_{67}} = f_{512}f_{534}\sqrt{x_{13}}\sqrt{x_{42}} - f_{513}f_{542}\sqrt{x_{12}}\sqrt{x_{34}}, \tag{15.}\]
where \(\varepsilon\) has the same meaning as in formula \Go{en-q-F32-5-3}{(3.)} \Go{en-F32-s5}{§ 5}.

If we interchange 5 with 6, we get
\[\varepsilon g_5g_7\sqrt{x_{06}}\sqrt{x_{75}} = f_{612}f_{634}\sqrt{x_{13}}\sqrt{x_{42}} - f_{613}f_{642}\sqrt{x_{12}}\sqrt{x_{34}}.\]
If we eliminate \(\sqrt{x_{13}}\sqrt{x_{42}}\), we find, since
\[f_{513}f_{542}f_{612}f_{634} - f_{613}f_{642}f_{512}f_{534} = \varepsilon g_7,\]
that
\[g_5f_{512}f_{534}\sqrt{x_{06}}\sqrt{x_{75}} - g_6f_{612}f_{634}\sqrt{x_{05}}\sqrt{x_{67}} = \sqrt{x_{12}}\sqrt{x_{34}}\]
or, in other letters,\FA{q-F32-10-16}
\[g_1f_{145}f_{167}\sqrt{x_{02}}\sqrt{x_{31}} - g_2f_{245}f_{267}\sqrt{x_{01}}\sqrt{x_{23}} = \sqrt{x_{45}}\sqrt{x_{67}}. \tag{16.}\]

From the equations \Go{en-q-F32-8-12}{(12.)} \Go{en-F32-s8}{§ 8} and \Go{en-q-F32-10-15}{(15.)}, \Go{en-q-F32-10-16}{(16.)} it follows that\FA{q-F32-10-17}
\[\left\{\begin{gathered} (g_5g_6g_7f_{567}f_{512}f_{534}f_{513}f_{542})^2F(x) \\ = N(f_{512}f_{534}\sqrt{x_{13}x_{42}} - f_{513}f_{542}\sqrt{x_{12}x_{34}} - g_6g_7\sqrt{x_{05}x_{67}})\end{gathered}\right. \tag{17.}\]
and\FA{q-F32-10-18}
\[\left\{\begin{gathered} (g_1g_2f_{123}f_{145}f_{167}f_{245}f_{267})^2F(x) \\ = N(g_1f_{145}f_{167}\sqrt{x_{02}x_{31}} - g_2f_{245}f_{267}\sqrt{x_{01}x_{23}} - \sqrt{x_{45}x_{67}}). \end{gathered}\right. \tag{18.}\]

The formulas that arise from \Go{en-q-F32-8-10}{(10.)} and \Go{en-q-F32-8-11}{(11.)} \Go{en-F32-s8}{§ 8} and \Go{en-q-F32-10-17}{(17.)} and \Go{en-q-F32-10-18}{(18.)} by interchanging the indices (cf. \emph{Schottky}, loc. cit. p. 64) contain all possible representations of \(F(x)\) as the norm of a root function of order two.

Zürich, May 1885.

\UnitStart{F33}{1}{1887a. A New Proof of Sylow's Theorem}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 100 (1887), pp.~179–181}
\NFolio{F33}{179}\ChapTitle{A New Proof of Sylow's Theorem}
\Center{(By Mr. \emph{G. Frobenius} in Zurich.)}
\ShortRule
\emph{Cauchy}'s theorem that every group whose order is divisible by a prime number \(p\) contains elements of order \(p\) (Exerc. d'analyse et de phys. math. vol. III, p. 250) was generalized by Mr. \emph{Sylow}: a group whose order is divisible by the \(\nu\)\textsuperscript{th} power of a prime number \(p\) always contains a subgroup of order \(p^{\nu}\) (Math. Ann. vol. 5). For the symmetric group, whose elements are all the \(n!\) substitutions of \(n\) symbols, \emph{Cauchy} had already proved this theorem by constructing the subgroup directly, and from this lemma he had deduced that his theorem holds for an arbitrary finite group. The fact that Mr. \emph{Sylow} takes \emph{Cauchy}'s theorem as known in his deduction led Mr. \emph{Netto} to develop another proof of \emph{Sylow}'s theorem, starting directly from \emph{Cauchy}'s lemma (Math. Ann. vol. 13; \emph{Grunert}'s Archiv, vol. 62). But since the symmetric group, which is brought into all these proofs, has nothing whatever to do with the content of \emph{Sylow}'s theorem, I tried to find a new derivation that did not use \emph{Cauchy}'s lemma. I succeeded with the help of the method Mr. \emph{Sylow} (loc. cit., p. 588) used to investigate the structure of groups whose order is a power of a prime number.

The elements of every finite group can be viewed as substitutions (this Journal vol. 86, p. 230). But it is precisely in view of the theorem to be proved that I will not take this view as my starting point here. Suppose we are given several \emph{elements} with the following properties (cf. \emph{Kronecker}, Berl. Monatsber. 1870, p. 882; \emph{Weber}, Math. Ann. vol. 20, p. 302):

I. Any two elements \(A\) and \(B\), in the order given, determine a \emph{unique} third element, denoted by \(AB\).

\NFolio{F33}{180}II. Either of the two equations \(AC = BC\) or \(CA = CB\) implies \(A = B\).

III. The operation that gives \(AB\) from \(A\) and \(B\) obeys the \emph{associative} law \((AB)C = A(BC)\), but not necessarily the \emph{commutative} law \(AB = BA\).

IV. The number of elements is finite.

It follows from the first three conditions that there can be at most one element \(E\) (the \emph{principal element}) that satisfies the equation \(E^2 = E\) and so forms a group all by itself. For if \(F = F^2\) as well, then by I. we have \((E^2)F = E(F^2)\), or by III. \(EEF = EFF\), and hence by II. \(E = F\). If \(A\) is any element, then we also have \(AE^2 = AE\) and \(E^2A = EA\), and therefore \(AE = EA = A\). It follows readily from IV. that such a principal element actually exists.

Now let \(\mathfrak{H}\) be a \emph{group} formed from the given elements whose \emph{order} \(h\) is divisible by the \(\nu\)\textsuperscript{th} (or a higher) power of a prime number \(p\). We are to show that \(\mathfrak{H}\) contains a subgroup of order \(p^{\nu}\). To simplify the presentation, I will assume that the theorem holds for groups of order less than \(h\). The elements of \(\mathfrak{H}\) that, like the principal element, for example, commute with every element of \(\mathfrak{H}\) form a subgroup \(\mathfrak{G}\) whose order \(g\) is a divisor of \(h\). I now distinguish two cases:

1) \(g\) is divisible by \(p\). Let \(A,\penalty300  B,\penalty300  C,\penalty300  \ldots\) be the elements of \(\mathfrak{G}\), any two of which commute by the definition of this group, let \(a,\penalty300  b,\penalty300  c,\penalty300  \ldots\) be their orders, and let \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots\) be variable integers ranging from \(0\) up to \(a-1,\penalty300  b-1,\penalty300  c-1,\penalty300  \ldots\), respectively. Then the expression \(A^{\alpha}B^{\beta}C^{\gamma}\ldots\) represents every element of \(\mathfrak{G}\), and it represents them all equally often, namely as often as it represents the principal element \(E\). So the product \(abc\ldots\) is divisible by \(g\), and hence also by \(p\), and consequently one of its factors must be divisible by \(p\). If that factor is \(a\), then \(A^{\frac{a}{p}} = P\) is an element of \(\mathfrak{H}\) distinct from \(E\), of order \(p\). (Cf. this Journal vol. 86, p. 223.) If we now (cf. \emph{Kronecker}, loc. cit., p. 884; \emph{Camille Jordan}, Bull. de la soc. math. de France, vol. I, p. 46) regard two elements of \(\mathfrak{H}\) as (relatively) equal when they differ only by a power of \(P\), then conditions I--IV still hold for this broader notion of equality, \NFolio{F33}{181}since every power of \(P\) commutes with every element of \(\mathfrak{H}\)\Fn{If the elements of \(\mathfrak{H}\) did not commute with the group formed by the powers of \(P\), not even condition I would hold.}, and the relatively distinct elements of \(\mathfrak{H}\) form a group whose order is \(\frac{h}{p} < h\) and which therefore, by our assumption, contains a subgroup of order \(p^{\nu-1}\). As \(Q\) runs through the elements of this subgroup and \(\lambda\) through the values from \(0\) to \(p-1\), the \(p^{\nu}\) elements \(P^{\lambda}Q\) are absolutely distinct from one another and form a group of order \(p^{\nu}\) contained in \(\mathfrak{H}\).

2) \(g\) is not divisible by \(p\). I call two elements \(A\) and \(B\) \emph{similar} (with respect to \(\mathfrak{H}\)) if there is an element \(H\) in \(\mathfrak{H}\) satisfying the equation \(H^{-1}AH = B\). All the elements similar to one given element, and hence to one another, form a \emph{class} of similar elements. Each of the \(g\) elements \(A_1,\penalty300  A_2,\penalty300  \ldots A_g\) of the group \(\mathfrak{G}\) forms a class by itself. If\FA{q-F33-0-1}
\[A_1, \ldots A_g, \quad B_1, \ldots B_m\tag{1.}\]
is a complete system of pairwise dissimilar elements of \(\mathfrak{H}\), then the elements of \(\mathfrak{H}\) that commute with \(B_{\mu}\) form a group \(\mathfrak{G}_{\mu}\) of order \(g_{\mu} < h\). Otherwise \(B_{\mu}\) would belong to the group \(\mathfrak{G}\). As \(H\) runs through the \(h\) elements of the group \(\mathfrak{H}\), \(H^{-1}B_{\mu}H\) runs through all the elements of the class represented by \(B_{\mu}\). Since \(g_{\mu}\) of these \(h\) elements are equal to \(B_{\mu}\), each distinct element occurs \(g_{\mu}\) times. Thus if \(h_{\mu}\) is the number of distinct elements of \(\mathfrak{H}\) similar to \(B_{\mu}\), then\FA{q-F33-0-2}
\[g_{\mu}h_{\mu} = h. \tag{2.}\]
Moreover, since each element of \(\mathfrak{H}\) is similar to one and only one of the elements \Go{en-q-F33-0-1}{(1.)}, we have
\[h = g + h_1 + \cdots + h_m. \tag{3.}\]
Since \(h\) is divisible by \(p\) but \(g\) is not, this equation shows that the numbers \(h_1, \ldots h_m\) cannot all be divisible by \(p\). But if \(h_{\mu}\) is not divisible by \(p\), then by equation \Go{en-q-F33-0-2}{(2.)} the order \(g_{\mu}\) of the group \(\mathfrak{G}_{\mu}\) is divisible by \(p^{\nu}\). Since \(g_{\mu} < h\), it follows that \(\mathfrak{G}_{\mu}\), and hence \(\mathfrak{H}\), contains a subgroup of order \(p^{\nu}\).

Zurich, March 1884.

\UnitStart{F34}{1}{1887b. Congruence with Respect to a Double Modulus}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 101 (1887), pp.~273–299}
\NFolio{F34}{273}\ChapTitle{On Congruence with Respect to a Double Modulus Formed from Two Finite Groups}
\Center{(By Mr. \emph{G. Frobenius} in Zurich.)}
\ShortRule
I was led to the investigations in \emph{group} theory that make up this paper by studying Mr. \emph{Kronecker}'s remarkable paper “Ueber die Irreductibilität von Gleichungen” \textup{[On the Irreducibility of Equations]} (Monatsber. der Berl. Akad. 1880, p. 155), and in particular by trying to find the relations indicated at the end of p. 157. For the \emph{elements} I consider, I make the assumptions I set out in my paper “\Go{en-F33}{Neuer Beweis des \emph{Sylow}schen Satzes}” (this Journal vol. 100). When any two elements \emph{commute}, Mr. \emph{Kronecker} (Auseinandersetzung einiger Eigenschaften der Klassenanzahl idealer complexer Zahlen \textup{[Exposition of Some Properties of the Class Number of Ideal Complex Numbers]}. Monatsber. 1870) calls two elements \(A\) and \(B\) \emph{equivalent} or \emph{congruent} with respect to a group \(\mathfrak{G}\),
\[A \sim B \pmod{\mathfrak{G}},\]
if \(AB^{-1}\) is contained in \(\mathfrak{G}\), that is, if \(A = GB\), where \(G\) denotes an element of the group \(\mathfrak{G}\). Mr. \emph{Cam. Jordan} (Sur la limite de transitivité des groupes non alternés \textup{[On the Limit of Transitivity of Nonalternating Groups]}. Bull. de la Soc. Math. de France, T. I) also uses this definition when the elements \(A\) and \(B\) commute with the group \(\mathfrak{G}\). I will use it here without making any assumption about the commutativity of the elements and groups under consideration.

I denote by \((\mathfrak{S}:\mathfrak{G})\) the number of distinct elements \(\pmod{\mathfrak{G}}\) in a given group \(\mathfrak{S}\). If \(\mathfrak{G}\) is a \emph{divisor} of \(\mathfrak{S}\) (if all the elements of \(\mathfrak{G}\) are contained in \(\mathfrak{S}\)), then by \emph{Lagrange}'s theorem \((\mathfrak{S}:\mathfrak{G}) = \frac{s}{g}\), where \(s\) and \(g\) denote the orders of the groups \(\mathfrak{S}\) and \(\mathfrak{G}\). In general, let \(\mathfrak{D}\) be the greatest common divisor of \(\mathfrak{S}\) and \(\mathfrak{G}\), \NFolio{F34}{274}and let \(d\) be its order, that is, the number of elements the groups \(\mathfrak{S}\) and \(\mathfrak{G}\) have in common. If \(A\) and \(B\) are two elements of \(\mathfrak{S}\), then \(AB^{-1}\) is also contained in \(\mathfrak{S}\). If in addition \(A \sim B \pmod{\mathfrak{G}}\), then \(AB^{-1}\) is also contained in \(\mathfrak{G}\), and hence in \(\mathfrak{D}\), so \(A \sim B \pmod{\mathfrak{D}}\) as well. Thus
\[(\mathfrak{S}:\mathfrak{G}) = (\mathfrak{S}:\mathfrak{D}) = \frac{s}{d}.\]

For some investigations it may seem convenient to write \(A \sim B \pmod{\mathfrak{G}}\) when \(A = BG\) and \(G(= B^{-1}A)\) is an element of \(\mathfrak{G}\). This observation suggests that the notion of congruence defined above is only a special case of a more general notion, one of great importance in studying groups of noncommuting elements. If \(\mathfrak{G}\) and \(\mathfrak{H}\) are two groups, I call an element \(B\) congruent to another element \(A\) \((\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\) if
\[GAH = B,\]
where \(G\) belongs to the group \(\mathfrak{G}\) and \(H\) to the group \(\mathfrak{H}\). It follows from this equation that \(A = G^{-1}BH^{-1}\). Since \(G^{-1}\) is an element of \(\mathfrak{G}\), we therefore have \(A \sim B\;(\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\) if \(B \sim A\;(\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\). Furthermore, if \(A = G_1CH_1\) and \(B = G_2CH_2\), and we set \(G_2G_1^{-1} = G\) and \(H_1^{-1}H_2 = H\), then \(B = GAH\) as well. Thus if two elements are congruent to a third, they are also congruent to each other. Now if \(\mathfrak{S}\) is a given group, I call the collection of all elements of \(\mathfrak{S}\) congruent \((\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\) to a given one of them a \emph{class of congruent elements}. Any two elements of such a class are then congruent to each other, and the class is completely determined by any one of its elements, or in other words any of its elements can be chosen as a \emph{representative} of the class. I denote by \((\mathfrak{S}:\mathfrak{G}, \mathfrak{H})\) the number of classes into which the elements of \(\mathfrak{S}\) fall, or the number of elements of \(\mathfrak{S}\) incongruent \((\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\).

\Head{\SecMark{F34-s1}{§ 1}§ 1.}
From the equation \(GAH = B\) it follows that \(H^{-1}A^{-1}G^{-1} = B^{-1}\). So if \(A \sim B\;(\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\), then \(A^{-1} \sim B^{-1}\;(\mathrm{modd.}\;\mathfrak{H}, \mathfrak{G})\), and if \(S_1,\penalty300  S_2,\penalty300  \ldots S_m\) form a complete system of incongruent elements of \(\mathfrak{S}\) \((\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\), \NFolio{F34}{275}then \(S_1^{-1},\penalty300  S_2^{-1},\penalty300  \ldots S_m^{-1}\) form such a system \((\mathrm{modd.}\;\mathfrak{H}, \mathfrak{G})\). Hence
\[(\mathfrak{S}:\mathfrak{G}, \mathfrak{H}) = (\mathfrak{S}:\mathfrak{H}, \mathfrak{G}). \tag{1.}\]

As I showed in my paper cited above, every system of elements has one and only one group of order 1, \emph{the principal group}. It consists of a single element \(E\), the \emph{principal element}, which is completely characterized by the very fact that it forms a group on its own. If \(\mathfrak{E}\) is the principal group, we have the following expression for the number denoted above by \((\mathfrak{S}:\mathfrak{G})\):
\[(\mathfrak{S}:\mathfrak{G}) = (\mathfrak{S}:\mathfrak{G}, \mathfrak{E}) = (\mathfrak{S}:\mathfrak{E}, \mathfrak{G}) = \frac{s}{d}. \tag{2.}\]
This equation justifies introducing the notation \((\mathfrak{S}:\mathfrak{G})\) for the case of noncommuting elements as well.

It follows further from the equation \(GAH = B\) that
\[(P^{-1}GP)(P^{-1}AQ)(Q^{-1}HQ) = P^{-1}BQ.\]
Thus if \(P\) and \(Q\) are two elements of \(\mathfrak{S}\), then \(P^{-1}S_1Q, \ldots P^{-1}S_mQ\) form a complete system of incongruent elements of \(\mathfrak{S}\) \((\mathrm{modd.}\;P^{-1}\mathfrak{G} P, Q^{-1}\mathfrak{H} Q)\), and consequently\FA{q-F34-1-3}
\[(\mathfrak{S}:\mathfrak{G}, \mathfrak{H}) = (\mathfrak{S}:P^{-1}\mathfrak{G}P, Q^{-1}\mathfrak{H}Q). \tag{3.}\]
Here \(Q^{-1}\mathfrak{H} Q\) denotes the group (\emph{similar} to the group \(\mathfrak{H}\)) formed by the elements \(Q^{-1}HQ\) as \(H\) runs through the elements of \(\mathfrak{H}\). In much the same way one shows that the following equation holds in general, even when \(P\) does not belong to the group \(\mathfrak{S}\):
\[(\mathfrak{S}:\mathfrak{G}, \mathfrak{H}) = (P^{-1}\mathfrak{S}P:P^{-1}\mathfrak{G}P, P^{-1}\mathfrak{H}P). \tag{4.}\]
Let \(\mathfrak{G}'\) be a divisor of \(\mathfrak{G}\) and \(\mathfrak{H}'\) a divisor of \(\mathfrak{H}\). Then if \(A \sim B\;(\mathrm{modd.}\;\mathfrak{G}', \mathfrak{H}')\), obviously \(A \sim B\;(\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\) as well. The classes \((\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\) are therefore formed from the various classes into which the elements of \(\mathfrak{S}\) fall \((\mathrm{modd.}\;\mathfrak{G}', \mathfrak{H}')\) by merging several classes into one. Hence\FA{q-F34-1-5}
\[(\mathfrak{S}:\mathfrak{G}, \mathfrak{H}) \leq (\mathfrak{S}:\mathfrak{G}', \mathfrak{H}'), \tag{5.}\]
and we have
\[(\mathfrak{S}:\mathfrak{G}, \mathfrak{H}) = (\mathfrak{S}:\mathfrak{G}', \mathfrak{H}')\]
only if any two elements of \(\mathfrak{S}\) that are congruent \((\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\) are also congruent \((\mathrm{modd.}\;\mathfrak{G}', \mathfrak{H}')\).

\NFolio{F34}{276}Let \(\mathfrak{N}\) be a common divisor of \(\mathfrak{G}\), \(\mathfrak{H}\), and \(\mathfrak{S}\), let \(n\) be its order, and suppose the group \(\mathfrak{N}\) commutes with all the elements of \(\mathfrak{G}\), \(\mathfrak{H}\), and \(\mathfrak{S}\). If we treat each complex of \(n\) elements of the group \(\mathfrak{S}\) that are congruent to one another \(\pmod{\mathfrak{N}}\) as \emph{one} element, then these \(\frac{s}{n}\) complex elements form a group, which, following Mr. \emph{Jordan} (loc. cit., p. 46), I denote by \(\frac{\mathfrak{S}}{\mathfrak{N}}\). Then, as is easy to see,
\[(\mathfrak{S}:\mathfrak{G}, \mathfrak{H}) = \left(\frac{\mathfrak{S}}{\mathfrak{N}}:\frac{\mathfrak{G}}{\mathfrak{N}}, \frac{\mathfrak{H}}{\mathfrak{N}}\right).\]

Of particular interest is the case in which the groups \(\mathfrak{G}\) and \(\mathfrak{H}\) are divisors of \(\mathfrak{S}\). In this case we can determine the number \(m = (\mathfrak{S}:\mathfrak{G}, \mathfrak{H})\) by counting how often the equation\FA{q-F34-1-6}
\[GSH = S\tag{6.}\]
is satisfied as \(G\) runs through all the elements of the group \(\mathfrak{G}\), \(H\) through those of \(\mathfrak{H}\), and \(S\) through those of \(\mathfrak{S}\). If \(S_\lambda\) is a given one of the \(s\) elements of \(\mathfrak{S}\), and \(d_\lambda\) is the number of solutions of the equation \(GS_\lambda H = S_\lambda\), then the count is \(d_1 + d_2 + \cdots + d_s\). Now let\FA{q-F34-1-7}
\[S_1, \quad S_2, \quad \ldots \quad S_c\tag{7.}\]
be the \(c\) elements of \(\mathfrak{S}\) that are \(\sim S_1 (\mathrm{modd.}\;\mathfrak{G}, \mathfrak{H})\). If \(\alpha\) and \(\beta\) are two indices, distinct or equal, from 1 to \(c\), then the groups \(\mathfrak{G}\) and \(\mathfrak{H}\) contain two elements \(G_\alpha\) and \(H_\alpha\) satisfying the equation \(G_\alpha S_\alpha H_\alpha = S_1\), and two elements \(G_\beta\) and \(H_\beta\) satisfying the equation \(G_\beta S_\beta H_\beta = S_1\). From any equation of the form \(GS_1H = S_1\), setting \(G_\beta^{-1}GG_\alpha = G'\) and \(H_\alpha HH_\beta^{-1} = H'\) gives the equation \(G'S_\alpha H' = S_\beta\), and conversely any equation of this form gives one of the form \(GS_1H = S_1\). Thus the number of solutions of the equation \(GS_\alpha H = S_\beta\), where \(S_\alpha\) and \(S_\beta\) are two given elements of the class under consideration, is \(d_1\), and in particular for \(\alpha = \beta\) we have \(d_\alpha = d_1\). So as \(G\) runs through all the elements of \(\mathfrak{G}\) and \(H\) through those of \(\mathfrak{H}\), \(GS_1H\) represents each of the \(c\) elements \Go{en-q-F34-1-7}{(7.)} \(d_1\) times, and hence \(cd_1 = gh\), where \(g\) and \(h\) are the orders of the groups \(\mathfrak{G}\) and \(\mathfrak{H}\). Now if \(G\) runs through the elements of \(\mathfrak{G}\) and \(H\) through those of \(\mathfrak{H}\), but \(S\) runs not through all the elements of \(\mathfrak{S}\) but only through the \(c\) elements \Go{en-q-F34-1-7}{(7.)}, then the number of solutions of equation \Go{en-q-F34-1-6}{(6.)} is\FA{q-F34-1-8}
\[d_1 + d_2 + \cdots + d_c = cd_1 = gh. \tag{8.}\]
Since this count is the same for every class, it \NFolio{F34}{277}follows that
\[d_1+d_2+\cdots+d_s = ghm, \tag{9.}\]
where \(m\) is the number of classes. This gives the theorem:

I. \emph{If \(\mathfrak{G}\) and \(\mathfrak{H}\) are two subgroups of the group \(\mathfrak{S}\), and \(S\) runs through all the elements of \(\mathfrak{S}\), \(G\) through those of \(\mathfrak{G}\), and \(H\) through those of \(\mathfrak{H}\), then the number of solutions of the equation \(GSH = S\) is \(ghm\), where \(g\) denotes the order of \(\mathfrak{G}\), \(h\) that of \(\mathfrak{H}\), and \(m = (\mathfrak{S}:\mathfrak{G}, \mathfrak{H})\) is the number of incongruent elements of \(\mathfrak{S}\) (modd. \(\mathfrak{G}\), \(\mathfrak{H}\)).}

Since \(H^{-1}\) runs through the elements of the group \(\mathfrak{H}\) along with \(H\), we can also replace \(H\) by \(H^{-1}\) in equation \Go{en-q-F34-1-6}{(6.)}, and so see that the number of solutions of the equation\FA{q-F34-1-10}
\[GS = SH \quad\text{or}\quad S^{-1}GS = H\tag{10.}\]
is also \(ghm\). Consequently \(d_\lambda\) is the number of solutions of the equation
\[S_\lambda^{-1}GS_\lambda = H,\tag{11.}\]
or the order of the greatest common divisor of the two groups \(\mathfrak{H}\) and
\[\mathfrak{G}_\lambda = S_\lambda^{-1}\mathfrak{G}S_\lambda \qquad (\lambda = 1, 2, \ldots s). \tag{12.}\]
If \(\mathfrak{G}'\) is a subgroup of \(\mathfrak{G}\) and \(\mathfrak{H}'\) is a subgroup of \(\mathfrak{H}\), and \(G'\) runs through the elements of \(\mathfrak{G}'\) and \(H'\) through those of \(\mathfrak{H}'\), then every solution of the equation \(G'SH' = S\) is also a solution of the equation \(GSH = S\), so the former equation has no more solutions than the latter. If, then, \(m' = (\mathfrak{S}:\mathfrak{G}', \mathfrak{H}')\), we have\FA{q-F34-1-13}
\[g'h'm' \leq ghm, \qquad m' \geq m. \tag{13.}\]

\Head{\SecMark{F34-s2}{§ 2}§ 2.}
Each of the various ways of counting the solutions of equation \Go{en-q-F34-1-6}{(6.)} or \Go{en-q-F34-1-10}{(10.)} of \Go{en-F34-s1}{§ 1} gives an expression for the number \(m = (\mathfrak{S}:\mathfrak{G}, \mathfrak{H})\). If exactly \(k_d\) of the \(s\) numbers \(d_1\), \(d_2\), \(\ldots\) \(d_s\) are equal to \(d\), then \(d_1+d_2+\cdots+d_s = k_1+2k_2+3k_3+\cdots\). But it follows from equation \Go{en-q-F34-1-8}{(8.)} of \Go{en-F34-s1}{§ 1}, in which \(d_1 = d_2 = \cdots = d_c\), that \(dk_d\) is divisible by \(gh\)\Fn{\emph{Cauchy} already made this observation for the case \(d = 1\), Compt. rend. vol. 21, p. 1039. In what follows I cite this paper as \emph{C.}}. Thus
\[m = \sum\limits_{\lambda} \frac{\lambda k_\lambda}{gh}, \tag{1.}\]
and every term in this sum is an integer.

\NFolio{F34}{278}If a given element \(H\) of the group \(\mathfrak{H}\) is contained in exactly \(\lambda\) of the groups\FA{q-F34-2-2}
\[\mathfrak{G}_1, \quad \mathfrak{G}_2, \quad \ldots \quad \mathfrak{G}_s,\tag{2.}\]
then there are exactly \(\lambda\) elements \(S\) in \(\mathfrak{S}\) that satisfy the equation\FA{q-F34-2-3}
\[S^{-1}GS = H.\tag{3.}\]
So if \(g_\lambda\) is the number of elements of \(\mathfrak{H}\) that occur in exactly \(\lambda\) of the \(s\) groups \Go{en-q-F34-2-2}{(2.)}, then the number of solutions of equation \Go{en-q-F34-2-3}{(3.)} is
\[ghm = \sum\limits_{\nu}{}_1^s\, d_\nu = \sum\limits_{\lambda}{}_1^s\, \lambda g_\lambda. \tag{4.}\]
If \(S_\alpha\), \(S_\beta\), \(\ldots\) \(S_\varkappa\) are the \(g\) elements of \(\mathfrak{G}\), then the groups \(\mathfrak{G}_\alpha\), \(\mathfrak{G}_\beta\), \(\ldots\) \(\mathfrak{G}_\varkappa\) are all equal to \(\mathfrak{G}\), and likewise the \(s\) groups \Go{en-q-F34-2-2}{(2.)} are equal in sets of \(g\). So if \(S_1\), \(S_2\), \(\ldots\) \(S_{\frac{s}{g}}\) are the \(\frac{s}{g}\) distinct elements of \(\mathfrak{S}\) (modd. \(\mathfrak{G}\), \(\mathfrak{E}\)), then\FA{q-F34-2-5}
\[hm = \sum\limits_{\nu}{}_1^{\frac{s}{g}}\, d_\nu = \sum\limits_{\lambda}{}_1^{\frac{s}{g}}\, \lambda h_\lambda, \tag{5.}\]
where \(h_\lambda\) is the number of elements of \(\mathfrak{H}\) that occur in exactly \(\lambda\) of the groups\FA{q-F34-2-6}
\[\mathfrak{G}_1, \quad \mathfrak{G}_2, \quad \ldots \quad \mathfrak{G}_{\frac{s}{g}}.\tag{6.}\]

There is another remarkable way to count the solutions of equation \Go{en-q-F34-2-3}{(3.)}. Let us call two elements \(A\) and \(B\) \emph{similar} (with respect to \(\mathfrak{S}\)) if there is an element \(S\) \emph{in the group} \(\mathfrak{S}\) satisfying the equation \(S^{-1}AS = B\)\Fn{If, apart from the principal element \(E\), no element of \(\mathfrak{H}\) is similar to an element of \(\mathfrak{G}\), then \(\mathfrak{H}\) and \(\mathfrak{G}_\lambda\) have only \(d_\lambda = 1\) element in common, and hence \(d_1+d_2+\cdots+d_s = s = ghm\), so \(s\) is divisible by \(gh\). (\emph{C.} p. 849.)}. I now divide the elements of \(\mathfrak{S}\) into \emph{classes of similar elements}, putting into one class all the elements similar to a given one, and hence to one another. If \(l\) is the number of classes, I call them, in an arbitrary order, the first, second, \(\ldots\) \(l\)th class. Let \(s_\lambda\) be the number of elements in the \(\lambda\)th class and \(g_\lambda\) the number of those contained in \(\mathfrak{G}\). If \(g_\lambda > 0\) and\FA{q-F34-2-7}
\[G_1, \quad G_2, \quad \ldots \quad G_{g_\lambda}\tag{7.}\]
are the elements of the \(\lambda\)th class contained in \(\mathfrak{G}\), I first ask how many solutions equation \Go{en-q-F34-2-3}{(3.)} admits when \(S\) runs through all \NFolio{F34}{279}the elements of \(\mathfrak{S}\), but \(G\) runs not through all of \(\mathfrak{G}\), only through the \(g_\lambda\) elements \Go{en-q-F34-2-7}{(7.)}. If \(G_\gamma\) is a given one of these elements and \(S\) runs through the \(s\) elements of \(\mathfrak{S}\), then \(S^{-1}G_\gamma S\) represents all \(s_\lambda\) elements of the \(\lambda\)th class, and each equally often, that is, \(\frac{s}{s_\lambda}\) times each. Since this number is independent of \(\gamma\), \(S^{-1}GS\) represents each element of the \(\lambda\)th class \(\frac{s}{s_\lambda}g_\lambda\) times when \(G\) runs through the elements \Go{en-q-F34-2-7}{(7.)}. So if \(h_\lambda\) of the elements of the \(\lambda\)th class are contained in \(\mathfrak{H}\), there are \(\frac{s}{s_\lambda}g_\lambda h_\lambda\) instances in which \(S^{-1}GS\) is an element of \(\mathfrak{H}\), or in which equation \Go{en-q-F34-2-3}{(3.)} is satisfied. Thus when \(G\) runs not only through the elements \Go{en-q-F34-2-7}{(7.)} but through all the elements of \(\mathfrak{G}\), the number of solutions of equation \Go{en-q-F34-2-3}{(3.)} is \(\sum\limits_{\lambda}{}_1^l\, \frac{s}{s_\lambda}g_\lambda h_\lambda\), and since this number is \(ghm\), we have\FA{q-F34-2-8}
\[\frac{gh}{s}m = \sum\limits_{\lambda} \frac{g_\lambda h_\lambda}{s_\lambda}. \tag{8.}\]
In this formula \(g_\lambda\), \(h_\lambda\), \(s_\lambda\) are the numbers of elements of the \(\lambda\)th class contained in \(\mathfrak{G}\), \(\mathfrak{H}\), \(\mathfrak{S}\).

If \(\mathfrak{S}\) is the group of all \(s = n!\) substitutions of \(n\) symbols (the \emph{symmetric} group of \emph{degree} \(n\)), then the numbers \(s_\lambda\) can be calculated using formula \Go{en-q-F34-2-6}{(6.)} given in \Go{en-F34-s6}{§ 6}. In this case, if \(G\) is a given substitution and \(g\) is its order, the elements \(G\) and \(G^\gamma\) are similar when \(\gamma\) is relatively prime to \(g\). So if \(\mathfrak{G}\) is the group of powers of \(G\), then among its \(g\) elements there are \(\varphi(g)\) similar to the element \(G\), and if \(d\) is a divisor of \(g\), there are \(\varphi(d)\) similar to the element \(G^{\frac{g}{d}}\). Let \(G_\lambda\) be any element of the \(\lambda\)th class of \(\mathfrak{S}\), let \(\mathfrak{G}_\lambda\) be the group of powers of \(G_\lambda\), and let \(m_\lambda = (\mathfrak{S}:\mathfrak{G}_\lambda, \mathfrak{H})\). If we choose any other element of the \(\lambda\)th class for \(G_\lambda\), say \(P^{-1}G_\lambda P\), then \(\mathfrak{G}_\lambda\) becomes \(P^{-1}\mathfrak{G}_\lambda P\), so by formula \Go{en-q-F34-1-3}{(3.)} of \Go{en-F34-s1}{§ 1} the number \(m_\lambda\) is unchanged. If we now take for \(\mathfrak{H}\) in formula \Go{en-q-F34-2-8}{(8.)} a fixed group of degree \(n\), and for \(\mathfrak{G}\) each of the \(l\) groups \(\mathfrak{G}_1\), \(\mathfrak{G}_2\), \(\ldots\) \(\mathfrak{G}_l\) in turn, we get \(l\) equations expressing the \(l\) numbers \(m_\lambda\) as linear functions of the \(l\) numbers \(h_\lambda\). My task now is to solve these equations, that is, conversely, to express the numbers \(h_\lambda\) as linear functions of the numbers \(m_\lambda\).

For this purpose I introduce the following notation. If \(G\) is \NFolio{F34}{280}any element of the \(\lambda\)th class of \(\mathfrak{S}\), I denote the number \(s_\lambda\) by \(\sigma(G)\), the number \(h_\lambda\) by \(\chi(G)\) (where \(G\) need not belong to the group \(\mathfrak{H}\)), and, if \(\mathfrak{G}\) is the group of powers of \(G\), the number \((\mathfrak{S}:\mathfrak{G}, \mathfrak{H})\) by \(\mu(G)\). Each of these three numbers, which depend on \(G\), stays unchanged if \(G\) is replaced by any similar substitution. By formula \Go{en-q-F34-2-8}{(8.)} we then have
\[\frac{gh}{s}\mu(G) = \sum\limits_{d} \frac{\chi(G^{\frac{g}{d}})\varphi(d)}{\sigma(G^{\frac{g}{d}})}, \tag{9.}\]
where \(d\) runs through all the divisors of \(g\). If in this formula we replace \(G\) by \(G^\delta\), where \(\delta\) is a divisor of \(g\), we must replace \(g\) by \(\frac{g}{\delta}\), and we get
\[\frac{gh}{s}\frac{\mu(G^\delta)}{\delta} = \sum\limits_{d} \frac{\chi(G^{\frac{g}{d}})\varphi(d)}{\sigma(G^{\frac{g}{d}})},\]
where \(d\) runs through all the divisors of \(\frac{g}{\delta}\). Let \(\varepsilon_k\) be a function of the positive integer \(k\) with the following values: If \(k\) is divisible by the square of a prime number, then \(\varepsilon_k = 0\). Otherwise \(\varepsilon_k = +1\) or \(-1\), according as \(k\) is the product of an even or an odd number of distinct prime numbers, and finally \(\varepsilon_1 = 1\). (\emph{Möbius}, this Journal vol. 9, p. 111; \emph{Kronecker}, Berl. Sitzungsber. 1886, p. 707.) Then \(\sum\varepsilon_\delta = 0\) if \(\delta\) runs through all the divisors of a given number \(k\) that is \(> 1\). Now if we multiply the preceding equation by \(\varepsilon_\delta\) and sum with respect to \(\delta\) over all divisors of \(g\), we get
\[\frac{gh}{s}\sum\limits_{\delta} \frac{\varepsilon_\delta\mu(G^\delta)}{\delta} = \sum\limits_{d,\,\delta} \frac{\varepsilon_\delta\chi(G^{\frac{g}{d}})\varphi(d)}{\sigma(G^{\frac{g}{d}})}.\]
On the right, \(d\) and \(\delta\) run through all pairs of numbers (equal or distinct) for which the product \(d\delta\) divides \(g\). For a given value of \(d\), therefore, \(\delta\) runs through all divisors of \(\frac{g}{d}\), and hence \(\sum\limits_{\delta}\varepsilon_\delta = 0\), except when \(d = g\). Thus the sum on the right equals \(\frac{\chi(G)\varphi(g)}{\sigma(G)}\), and consequently
\[\frac{s}{h}\frac{\varphi(g)}{g}\frac{\chi(G)}{\sigma(G)} = \sum\limits_{\delta} \frac{\varepsilon_\delta\mu(G^\delta)}{\delta}, \tag{10.}\]
\NFolio{F34}{281}or, if \(p\), \(q\), \(r\), \(\ldots\) are the distinct prime numbers dividing \(g\),
\[\frac{\chi(G)}{\sigma(G)}\,\frac{s}{h}\,\prod\limits_{p}\left(1-\frac{1}{p}\right) = \mu(G)-\sum\limits_{p}\frac{\mu(G^{p})}{p}+\sum\limits_{p,q}\frac{\mu(G^{pq})}{pq}-\sum\limits_{p,q,r}\frac{\mu(G^{pqr})}{pqr}+\cdots. \tag{11.}\]
Substituting for \(\sigma(G)\) in this equation its value from formula \Go{en-q-F34-6-6}{(6.)}, \Go{en-F34-s6}{§ 6}, gives the value of \(\chi(G)\), that is, if \(G\) represents the \(\lambda\)th class, the number \(h_{\lambda}\) expressed in terms of the \(l\) numbers
\[m_1 = \mu(G_1), \quad \ldots \quad m_l = \mu(G_l).\]

\Head{\SecMark{F34-s3}{§ 3}§ 3.}
Let the group \(\mathfrak{S}\) of order \(s\) contain the two groups \(\mathfrak{G}\) and \(\mathfrak{H}\) of orders \(g\) and \(h\). If \(S\) is any given element of \(\mathfrak{S}\), and \(G\) runs through the elements of \(\mathfrak{G}\) and \(H\) through those of \(\mathfrak{H}\), then \(GSH\) represents every element of \(\mathfrak{S}\) that is \(\sim S\) (modd. \(\mathfrak{G}\), \(\mathfrak{H}\)), and, as shown in \Go{en-F34-s1}{§ 1}, represents each of them \(d\) times, where \(d\) is the number of solutions of the equation \(GSH = S\) or \(S^{-1}GS = H^{-1}\), that is, the order of the greatest common divisor of the two groups \(\mathfrak{H}\) and \(S^{-1}\mathfrak{G} S\). Therefore the number of distinct elements of \(\mathfrak{S}\) that are \(\sim S\) (modd. \(\mathfrak{G}\), \(\mathfrak{H}\)) is \(c = \frac{gh}{d}\). The number \(d\) is a common divisor, and hence \(c\) is a common multiple of the two numbers \(g\) and \(h\). So if we put \(h = df\), then \(c = fg\), the number \(h\) is divisible by \(f\) and \(g\) by \(\frac{h}{f}\), and the greatest common divisor of the two groups \(\mathfrak{H}\) and \(S^{-1}\mathfrak{G} S\) has order \(\frac{h}{f}\).

If the \(s\) elements of \(\mathfrak{S}\) fall into \(m\) classes with respect to the double modulus \(\mathfrak{G}\), \(\mathfrak{H}\), of which the first contains \(f_1 g\) elements, the second \(f_2 g\), \(\ldots\) the \(m\)th \(f_m g\), then \(f_1 g+f_2 g+\cdots+f_m g = s\) or\FA{q-F34-3-1}
\[f_1+f_2+\cdots+f_m = \frac{s}{g}. \tag{1.}\]
If \(S_{\mu}\) is an element of the \(\mu\)th class and \(d_{\mu}\) is the order of the greatest common divisor of \(\mathfrak{H}\) and \(S_{\mu}^{-1}\mathfrak{G} S_{\mu}\), then
\[d_{\mu}f_{\mu} = h,\tag{2.}\]
and hence
\[\frac{1}{d_1}+\frac{1}{d_2}+\cdots+\frac{1}{d_m} = \frac{s}{gh}. \tag{3.}\]
\NFolio{F34}{282}These observations give some very important theorems found by Mr. \emph{Sylow} (Math. Ann. vol. 5):

I. \emph{If \(p^{\sigma}\) is the highest power of the prime number \(p\) that divides the order of the group \(\mathfrak{S}\), and \(\mathfrak{G}\) is a subgroup of \(\mathfrak{S}\) of order \(p^{\sigma}\), then every subgroup \(\mathfrak{H}\) of \(\mathfrak{S}\) of order \(p^{\nu}\) is similar to a subgroup of \(\mathfrak{G}\), and there is an element \(S\) in \(\mathfrak{S}\) such that \(S\mathfrak{H} S^{-1}\) is a subgroup of \(\mathfrak{G}\).}

\emph{If \(p^{\sigma}\) is the highest power of the prime number \(p\) that divides the order of the group \(\mathfrak{S}\), then any two subgroups \(\mathfrak{G}\) and \(\mathfrak{H}\) of \(\mathfrak{S}\) whose orders are equal to \(p^{\sigma}\) are similar to each other, and there is an element \(S\) in \(\mathfrak{S}\) such that \(S^{-1}\mathfrak{G} S = \mathfrak{H}\).}

Since \(\frac{s}{g} = \frac{s}{p^{\sigma}}\) is not divisible by \(p\), it follows from formula \Go{en-q-F34-3-1}{(1.)} that the numbers \(f_{\mu}\) cannot all be divisible by \(p\). But since \(f_{\mu}\) is a divisor of \(h = p^{\nu}\), if \(f_{\mu}\) is not divisible by \(p\), then we must have \(f_{\mu} = 1\). If \(S\) is then an element of the \(\mu\)th class, the greatest common divisor of the two groups \(\mathfrak{H}\) and \(S^{-1}\mathfrak{G} S\) has order \(\frac{h}{f_{\mu}} = h\), so \(\mathfrak{H}\) is a subgroup of \(S^{-1}\mathfrak{G} S\), and \(S\mathfrak{H} S^{-1}\) is a divisor of \(\mathfrak{G}\). If \(\nu = \sigma\), it follows that \(S^{-1}\mathfrak{G} S = \mathfrak{H}\).

II. \emph{A group whose order is divisible by the \(\lambda\)th power of a prime number \(p\) contains a subgroup of order \(p^{\lambda}\).}

The proof of this theorem rests on the following lemma:

If a group \(\mathfrak{S}\) of order \(s\) contains a divisor of order \(p^{\sigma}\), where \(p^{\sigma}\) is the highest power of the prime number \(p\) dividing \(s\), then every group \(\mathfrak{H}\) of order \(h\) contained in \(\mathfrak{S}\) also contains a divisor of order \(p^{\nu}\), where \(p^{\nu}\) is the highest power of \(p\) dividing \(h\).

If \(\mathfrak{G}\) is a group of order \(g = p^{\sigma}\) contained in \(\mathfrak{S}\), then \(\frac{s}{g}\) is not divisible by \(p\), and hence by formula \Go{en-q-F34-3-1}{(1.)} the numbers \(f_{\mu}\) cannot all be divisible by \(p\). But if \(f_{\mu}\) is not divisible by \(p\), then the integer \(d_{\mu} = \frac{h}{f_{\mu}}\) must equal \(p^{\nu}\), since it divides \(g = p^{\sigma}\). If \(S\) is then an element of the \(\mu\)th class, the greatest common divisor of the two groups \(\mathfrak{H}\) and \(S^{-1}\mathfrak{G} S\) is a subgroup of \(\mathfrak{H}\) of order \(d_{\mu} = p^{\nu}\).

The elements of every group \(\mathfrak{H}\) can be viewed as substitutions of a certain number of symbols. If this number is \(n\), \NFolio{F34}{283}then \(\mathfrak{H}\) is contained in the group \(\mathfrak{S}\) formed by all \(n! = s\) substitutions of the \(n\) symbols. Since this group \(\mathfrak{S}\), as \emph{Cauchy} showed, contains a subgroup \(\mathfrak{G}\) of order \(p^{\sigma}\), this proves that every group \(\mathfrak{H}\) also contains a subgroup of order \(p^{\nu}\), provided that \(p^{\nu}\) is the highest power of \(p\) dividing \(h\). The proof above (or Theorem I.) also shows that this subgroup is similar to a subgroup of \(\mathfrak{G}\)\Fn{Apart from the simplification gained by casting it in abstract form, the proof above is identical to the one Mr. \emph{Netto} developed in Math. Ann. vol. 13, just as the proofs of Theorems I. and III. are identical to those Mr. \emph{Sylow}, loc. cit., gave for them.}.

To complete the proof of Theorem II., then, we need only show that every group of order \(p^{\nu}\) contains a subgroup of order \(p^{\lambda}\), where \(\lambda < \nu\). For this it suffices to show that every group \(\mathfrak{H}\) of order \(h = p^{\nu}\) contains a subgroup of order \(p^{\nu-1}\). \emph{Cauchy} showed that the symmetric group \(\mathfrak{S}\) contains a series of subgroups \(\mathfrak{G}_{\sigma}\), \(\mathfrak{G}_{\sigma-1}\), \(\ldots\) \(\mathfrak{G}_1\), of orders \(p^{\sigma}\), \(p^{\sigma-1}\), \(\ldots\) \(p\), each of which is a divisor of the preceding one. As proved above, every group \(\mathfrak{H}\) of order \(h = p^{\nu}\) is similar to a subgroup of order \(p^{\nu}\) of \(\mathfrak{G}_{\sigma}\). If \(\mathfrak{H}\) is similar to the group \(\mathfrak{G}_{\nu}\), so that there is a substitution \(S\) for which \(S^{-1}\mathfrak{G}_{\nu}S = \mathfrak{H}\), then \(\mathfrak{H}\) contains the subgroup \(S^{-1}\mathfrak{G}_{\nu-1}S\) of order \(p^{\nu-1}\). But if \(\mathfrak{H}\) is not similar to the group \(\mathfrak{G}_{\nu}\), let \(\varrho\) be the smallest number for which \(\mathfrak{H}\) is similar to a subgroup of \(\mathfrak{G}_{\varrho}\). Then \(\nu < \varrho \leq \sigma\), and there is a substitution \(S\) such that \(\mathfrak{H}\) is contained in \(S^{-1}\mathfrak{G}_{\varrho}S\). I will now change the notation and use \(\mathfrak{S}\) and \(\mathfrak{G}\) for the groups I have just called \(S^{-1}\mathfrak{G}_{\varrho}S\) and \(S^{-1}\mathfrak{G}_{\varrho-1}S\).

Then the group \(\mathfrak{S}\) of order \(s = p^{\varrho}\) contains the two groups \(\mathfrak{G}\) and \(\mathfrak{H}\) of orders \(g = p^{\varrho-1}\) and \(h = p^{\nu}\), where \(\nu \leq \varrho-1\), and \(\mathfrak{H}\) is similar to no subgroup of \(\mathfrak{G}\). In formula \Go{en-q-F34-3-1}{(1.)}, which I now apply to these three groups, we cannot then have \(f_{\mu} = 1\) for any of the numbers. For if \(f_{\mu} = 1\) and \(S\) were an element of the \(\mu\)th class, the greatest common divisor of the two groups \(\mathfrak{H}\) and \(S^{-1}\mathfrak{G} S\) would have order \(\frac{h}{f_{\mu}} = h\), so \(\mathfrak{H}\) would be a divisor of \(S^{-1}\mathfrak{G} S\), contrary to the hypothesis. Moreover, the numbers \(f_{\mu}\) are all divisors of \(h = p^{\nu}\), \NFolio{F34}{284}and finally \(f_1+f_2+\cdots+f_m = \frac{s}{g} = p\). So we must have \(m = 1\) and \(f_1 = p\). The greatest common divisor of \(\mathfrak{H}\) and \(\mathfrak{G}\) (\(= E^{-1}\mathfrak{G} E\), where \(E\) is the identity substitution) is therefore a subgroup of \(\mathfrak{H}\) whose order is \(\frac{h}{f_1} = p^{\nu-1}\). From Theorems I. and II. we get the corollary:

\emph{If \(p^{\nu}\) is the highest power of the prime number \(p\) dividing the order of a group \(\mathfrak{H}\), and \(\lambda < \nu\), then every subgroup of order \(p^{\lambda}\) of \(\mathfrak{H}\) is contained in a subgroup of order \(p^{\nu}\) of \(\mathfrak{H}\).}

III. \emph{If \(p^{\sigma}\) is the highest power of the prime number \(p\) dividing the order of a group, then the number of distinct subgroups of order \(p^{\sigma}\) contained in it is congruent to \(1 \pmod{p}\).}

Let \(\mathfrak{S}\) be any group, let \(s\) be its order, and let \(p^{\sigma}\) be the highest power of \(p\) dividing \(s\). Then \(\mathfrak{S}\) contains a subgroup \(\mathfrak{H}\) of order \(h = p^{\sigma}\). All the elements \(G\) of \(\mathfrak{S}\) satisfying the condition \(G^{-1}\mathfrak{H} G = \mathfrak{H}\) form a group \(\mathfrak{G}\) containing \(\mathfrak{H}\). If \(g\) is its order, then \(\frac{s}{g}\) is the number of distinct groups represented by \(S^{-1}\mathfrak{H} S\) as \(S\) runs through all the elements of \(\mathfrak{S}\), and consequently, by Theorem I., also the number of all distinct groups of order \(p^{\sigma}\) contained in \(\mathfrak{S}\).

If the element \(E\) belongs to the first class, that class is formed by the \(g\) elements of the group \(\mathfrak{G}\), since \(\mathfrak{H}\) is a divisor of \(\mathfrak{G}\). Since this class contains \(f_1 g\) elements, it follows that \(f_1 = 1\). But if \(\mu > 1\), then \(f_{\mu}\) is a divisor of \(h = p^{\sigma}\) and is not equal to 1. For if \(f_{\mu} = 1\) and \(S\) is an element of the \(\mu\)th class, the greatest common divisor of the two groups \(\mathfrak{H}\) and \(S^{-1}\mathfrak{G} S\) has order \(\frac{h}{f_{\mu}} = h\). Thus \(\mathfrak{H}\) is a divisor of \(S^{-1}\mathfrak{G} S\), and \(\mathfrak{H}' = S\mathfrak{H} S^{-1}\) is a divisor of \(\mathfrak{G}\) of order \(p^{\sigma}\). Since \(p^{\sigma}\) is the highest power of \(p\) dividing \(g\), by Theorem I. there is an element \(G\) in \(\mathfrak{G}\) satisfying the condition \(G^{-1}\mathfrak{H} G = \mathfrak{H}'\). On the other hand, every element \(G\) of \(\mathfrak{G}\) satisfies the equation \(G^{-1}\mathfrak{H} G = \mathfrak{H}\), so \(\mathfrak{H}' = \mathfrak{H}\), and hence \(S\mathfrak{H} S^{-1} = \mathfrak{H}\). Consequently \(S\) is an element of \(\mathfrak{G}\) and thus belongs to the first class, not to the \(\mu\)th. So one and only one of the numbers \(f_1\), \(f_2\), \(\ldots\) \(f_m\) is equal to 1, the rest are divisible by \(p\), and hence
\[\frac{s}{g} = f_1+f_2+\cdots+f_m \equiv 1 \pmod{p}.\]

\NFolio{F34}{285}IV. \emph{If the order \(s\) of a group is a power of a prime number \(p\), then every divisor of that group of order \(\frac{s}{p}\) is a monotypic subgroup.}

I call a subgroup \(\mathfrak{G}\) of \(\mathfrak{S}\) \emph{monotypic} if \(\mathfrak{G}\) commutes with every element of \(\mathfrak{S}\). Let \(\mathfrak{G}\) be a group of order \(g=\frac{s}{p}\) contained in \(\mathfrak{S}\), let \(S\) be any element of \(\mathfrak{S}\), and let \(S^{-1}\mathfrak{G} S=\mathfrak{H}\). So the greatest common divisor of the two groups \(\mathfrak{H}\) and \(S^{-1}\mathfrak{G} S\) has order \(h=g\). If \(S\) belongs to the first class, then \(\frac{h}{f_1}=h\), and so \(f_1=1\). Each of the \(m\) numbers \(f_\mu\) is a divisor of \(h\), and hence a power of \(p\). But since \(1+f_2+\cdots+f_m=\frac{s}{g}=p\), the numbers \(f_\mu\) are all equal to 1. So if the principal element \(E\) belongs to the \(\mu\)th class, the greatest common divisor of \(\mathfrak{H}\) and \(\mathfrak{G}\) \((=E^{-1}\mathfrak{G} E)\) has order \(\frac{h}{f_\mu}=h\), and therefore \(\mathfrak{G}=\mathfrak{H}\), that is, \(S^{-1}\mathfrak{G} S=\mathfrak{G}\). Consequently \(\mathfrak{G}\) is a monotypic subgroup of \(\mathfrak{S}\).

\Head{\SecMark{F34-s4}{§ 4}§ 4.}
Let \(\mathfrak{S}\) be the group of all \(s=n!\) substitutions of \(n\) symbols (indeterminates) \(x_1,\penalty300  x_2,\penalty300  \ldots x_n\), let \(\mathfrak{G}\) and \(\mathfrak{H}\) be two subgroups of \(\mathfrak{S}\), let \(g\) and \(h\) be their orders, and let \(\varphi(x_1,\penalty300  x_2,\penalty300  \ldots x_n)\) be a rational function of the \(n\) indeterminates that is left unchanged by the substitutions of \(\mathfrak{G}\) but is changed by every other substitution. Let
\[\varphi_1, \quad \varphi_2, \quad \varphi_3, \quad \ldots \quad \varphi_{\frac{s}{g}}\]
be the \(\frac{s}{g}\) distinct functions into which \(\varphi\) is taken by the substitutions of \(\mathfrak{S}\). If the substitutions of the group \(\mathfrak{H}\) take \(\varphi_\alpha\) to \(\varphi_\alpha,\penalty300  \varphi_\beta,\penalty300  \ldots \varphi_\varkappa\), and hence also take each of these functions to each of the others, then I call them a \emph{system of conjugate functions} (with respect to \(\mathfrak{H}\)). For two substitutions \(A\) and \(B\) of \(\mathfrak{S}\) to be congruent (modd. \(\mathfrak{G}\), \(\mathfrak{H}\)), there must be two substitutions \(G\) and \(H\) in \(\mathfrak{G}\) and \(\mathfrak{H}\) satisfying the equation \(G^{-1}AH=B\). If the substitutions \(A\) and \(B\) transform \(\varphi\) into \(\varphi_\alpha\) and \(\varphi_\beta\), then \(H=A^{-1}GB\) takes the function \(\varphi_\alpha\) to \(\varphi_\beta\), so \(\varphi_\alpha\) and \(\varphi_\beta\) are conjugate functions. Conversely, if \(\varphi_\alpha\) and \(\varphi_\beta\) \NFolio{F34}{286}are two such functions, and \(H\) is a substitution of \(\mathfrak{H}\) that takes \(\varphi_\alpha\) to \(\varphi_\beta\), then \(AHB^{-1}\) leaves the function \(\varphi\) unchanged and is therefore equal to a substitution \(G\) of the group \(\mathfrak{G}\). So the number \(m=(\mathfrak{S}:\mathfrak{G}, \mathfrak{H})\) is the number of systems of functions conjugate with respect to \(\mathfrak{H}\). To express this result algebraically, I recall the following theorem (\emph{Jordan}, Traité des substitutions \textup{[Treatise on Substitutions]}, § 366):

If \(\mathfrak{H}\) is the group of the equation \(f(x)=0\) of degree \(n\), whose roots \(x_1,\penalty300  x_2,\penalty300  \ldots x_n\) are distinct, then a rational function of these roots \(\varphi(x_1,\penalty300  x_2,\penalty300  \ldots x_n)\) whose group is \(\mathfrak{G}\) satisfies an irreducible equation of degree \((\mathfrak{H}:\mathfrak{G})\) with rational coefficients. If \(A,\penalty300  B,\penalty300  \ldots\) are the \((\mathfrak{H}:\mathfrak{G})\) distinct substitutions of \(\mathfrak{H}\) (modd. \(\mathfrak{G}\), \(\mathfrak{E}\)), then \(\varphi_A,\penalty300  \varphi_B,\penalty300  \ldots\) are the roots of this equation.

So if \(x_1,\penalty300  x_2,\penalty300  \ldots x_n\) are distinct irrational quantities but the coefficients of the function \(f(x)=(x-x_1)\ldots(x-x_n)\) are rational, and if \(\mathfrak{H}\) is the group of the equation \(f(x)=0\), then the function \((y-\varphi_1)\ldots(y-\varphi_{\frac{s}{g}})\), whose coefficients are rational, breaks up into \(m\) irreducible factors whose degrees are the numbers \(f_1,\penalty300  f_2,\penalty300  \ldots f_m\) defined in \Go{en-F34-s3}{§ 3}.

Now by formula \Go{en-q-F34-2-5}{(5.)} of \Go{en-F34-s2}{§ 2}, the number \(m\), whose meaning has just been made clear, is determined by the equation\FA{q-F34-4-1}
\[hm=\sum\limits_{\nu}{}_{1}^{\frac{s}{g}}d_\nu=\sum\limits_{\lambda}{}_{1}^{\frac{s}{g}}\lambda h_\lambda.\tag{1.}\]
Here \(d_\nu\) is the number of solutions of the equation \(H=S_\nu^{-1}GS_\nu\). But if \(G\) leaves the function \(\varphi\) unchanged and the substitution \(S_\nu\) takes \(\varphi\) to \(\varphi_\nu\), then \(S_\nu^{-1}GS_\nu\) leaves the function \(\varphi_\nu\) unchanged. This gives the theorem:

I. \emph{If \(\mathfrak{H}\) is the group of an equation without a square factor, \(\mathfrak{G}\) the group of a rational function \(\varphi\) of its roots, \(\mathfrak{S}\) the symmetric group, and \(h\), \(g\), \(s\) the orders of these groups, then the number of irreducible factors of the equation satisfied by the \(\frac{s}{g}\) distinct values \(\varphi_1,\penalty300  \varphi_2,\penalty300  \ldots \varphi_{\frac{s}{g}}\) of \(\varphi\) is \(m=(\mathfrak{S}:\mathfrak{G}, \mathfrak{H})\). If \(h_\lambda\) is the number of substitutions of \(\mathfrak{H}\) that leave exactly \(\lambda\) of these \(\frac{s}{g}\) functions unchanged, and \(d_\nu\) is the number of substitutions of \(\mathfrak{H}\) that do not change the function \(\varphi_\nu\), then}
\[hm=\sum\limits_{\nu}{}_{1}^{\frac{s}{g}}d_\nu=\sum\limits_{\lambda}{}_{1}^{\frac{s}{g}}\lambda h_\lambda.\]

\NFolio{F34}{287}I apply this theorem \emph{first} to the case where \(\varphi=x_1\). Then \(\mathfrak{G}\) is the group of the \(g=(n-1)!\) substitutions that leave \(x_1\) unchanged, \(m\) is the number of irreducible factors of the equation \(f(x)=0\), whose group is \(\mathfrak{H}\), and \(d_\nu\) is the number of substitutions of \(\mathfrak{H}\) that do not change \(x_\nu\). So for this case formula \Go{en-q-F34-4-1}{(1.)} says:

II. \emph{If a substitution group of order \(h\) can be decomposed into \(m\) transitive groups, then the sum of the numbers of symbols left unchanged by the individual substitutions of the group is \(hm\).}

\emph{For a group to be transitive it is necessary and sufficient that the sum of the numbers of symbols left unchanged by the individual substitutions of the group equal the order of the group.}

If \(h_\lambda\) is the number of substitutions of \(\mathfrak{H}\) that leave exactly \(\lambda\) symbols unchanged, and \(m_0=1\), then\FA{q-F34-4-2}
\[hm_0=\sum\limits_{\lambda}{}_{0}^{n}h_\lambda. \tag{2.}\]
If we also denote the number \(m\) in the case under consideration by \(m_1\), then\FA{q-F34-4-3}
\[hm_1=\sum\limits_{\lambda}{}_{1}^{n}\lambda h_\lambda=\sum\limits_{\varrho}{}_{1}^{n}d_\varrho. \tag{3.}\]

\emph{Second}, I assume that \(\mathfrak{G}\) is the group of the \(g=(n-2)!\) substitutions that do not change the function \(\varphi=ax_1+bx_2\), where \(a\) and \(b\) are arbitrary constants. If we consider all \(n(n-1)\) pairs of distinct symbols (counting \(x_\alpha, x_\beta\) and \(x_\beta, x_\alpha\) as different pairs), and call \((x_\alpha,\penalty300  x_\beta),\penalty300  (x_\gamma,\penalty300  x_\delta),\penalty300  \ldots (x_\iota,\penalty300  x_\varkappa)\) a \emph{system of conjugate pairs} when the substitutions of \(\mathfrak{H}\) take each of these pairs to each of the others, then \(m_2=(\mathfrak{S}:\mathfrak{G}, \mathfrak{H})\) is the number of systems of conjugate pairs of symbols. Now if \(d_{\varrho\sigma}\) \((\varrho\gtrless\sigma)\) is the number of substitutions of \(\mathfrak{H}\) that leave \(ax_\varrho+bx_\sigma\) unchanged, then \(hm_2=\sum d_{\varrho\sigma}\). (In this sum \(d_{\varrho\sigma}=d_{\sigma\varrho}\), since \(d_{\varrho\sigma}\) is the number of substitutions of \(\mathfrak{H}\) that leave \(x_\varrho\) and \(x_\sigma\) unchanged.) If \(d^{(\lambda)}_{\varrho\sigma}\) is the number of substitutions of \(\mathfrak{H}\) that leave unchanged, besides the two (distinct) symbols \(x_\varrho\) and \(x_\sigma\), exactly \(\lambda-2\) other symbols, then clearly
\[\sum\limits_{\varrho,\sigma}d^{(\lambda)}_{\varrho\sigma}=\lambda(\lambda-1)h_\lambda,\]
and hence
\[\sum\limits_{\lambda}{}_{2}^{n}\lambda(\lambda-1)h_\lambda=\sum\limits_{\lambda}(\sum\limits_{\varrho,\sigma}d^{(\lambda)}_{\varrho\sigma})=\sum\limits_{\varrho,\sigma}(\sum\limits_{\lambda}d^{(\lambda)}_{\varrho\sigma})=\sum\limits_{\varrho,\sigma}d_{\varrho\sigma}=hm_2,\]
so that
\[hm_2=\sum\limits_{\lambda}{}_{2}^{n}\lambda(\lambda-1)h_\lambda=\sum d_{\varrho\sigma}. \tag{4.}\]
\NFolio{F34}{288}In the same way we find the equation
\[hm_3=\sum\limits_{\lambda}{}_{3}^{n}\lambda(\lambda-1)(\lambda-2)h_\lambda=\sum d_{\varrho\sigma\tau}, \tag{5.}\]
where \(m_3\) is the number of systems of conjugate triples of symbols, and in general\FA{q-F34-4-6}
\[hm_\mu=\sum\limits_{\lambda}{}_{0}^{n}\lambda(\lambda-1)(\lambda-2)\ldots(\lambda-\mu+1)h_\lambda=\sum d_{\varrho_1\varrho_2\ldots\varrho_\mu} \qquad (\mu=0, 1, \ldots n),\tag{6.}\]
or\FA{q-F34-4-7}
\[\frac{hm_\mu}{\mu!}=\sum\limits_{\lambda}\binom{\lambda}{\mu}h_\lambda=h_\mu+\binom{\mu+1}{\mu}h_{\mu+1}+\binom{\mu+2}{\mu}h_{\mu+2}+\cdots+\binom{n}{\mu}h_n. \tag{7.}\]
Thus
\[\sum\limits_{\mu}{}_{0}^{n}\frac{hm_\mu}{\mu!}x^\mu=\sum\limits_{\lambda}h_\lambda\left(\sum\limits_{\mu}\binom{\lambda}{\mu}x^\mu\right),\]
so
\[\sum\limits_{\mu}{}_{0}^{n}\frac{hm_\mu}{\mu!}x^\mu=\sum\limits_{\lambda}{}_{0}^{n}h_\lambda(x+1)^\lambda, \tag{8.}\]
and hence also
\[\sum\frac{hm_\mu}{\mu!}(x-1)^\mu=\sum\limits_{\lambda}h_\lambda x^\lambda.\]
Comparing coefficients gives the formula\FA{q-F34-4-9}
\[\frac{\lambda!h_\lambda}{h}=m_\lambda-m_{\lambda+1}+\frac{m_{\lambda+2}}{1\ldotp 2}-\frac{m_{\lambda+3}}{1\ldotp 2\ldotp 3}+\cdots+\frac{(-1)^{n-\lambda}m_n}{(n-\lambda)!}. \tag{9.}\]

Because of the importance of formulas \Go{en-q-F34-4-6}{(6.)}, I will show briefly how to prove them directly, that is, how the group-theoretic arguments I gave in \Go{en-F34-s1}{§ 1} look in the theory of substitutions. For simplicity I will confine myself to formula \Go{en-q-F34-4-3}{(3.)}. I use the following lemma (Traité des substitutions, § 44):

If \(d\) is the number of substitutions of a group \(\mathfrak{H}\) of order \(h\) that leave the \(\mu\) symbols \(x_1,\penalty300  x_2,\penalty300  \ldots x_\mu\) unchanged, and \(c\) is the number of distinct systems of positions to which these symbols are taken by the substitutions of \(\mathfrak{H}\), then \(cd=h\).

So if \(c_\nu\) is the number of positions to which the substitutions of \(\mathfrak{H}\) take the symbol \(x_\nu\), and \(d_\nu\) is the number of substitutions of \(\mathfrak{H}\) that leave \(x_\nu\) unchanged, then \(c_\nu d_\nu=h\). If \(x_\alpha,\penalty300  x_\beta,\penalty300  \ldots x_\varkappa\) is a system of conjugate symbols, then the substitutions of \(\mathfrak{H}\) can take any of these symbols to any other, but to no symbol outside the system, and hence the number of these symbols is \(c_\alpha=c_\beta=\cdots=c_\varkappa\). Consequently \(d_\alpha=d_\beta=\cdots=d_\varkappa\) as well, so \(d_\alpha+d_\beta+\cdots+d_\varkappa=c_\alpha d_\alpha=h\). For every system \NFolio{F34}{289}of conjugate symbols, then, the corresponding sum has the same value \(h\). Therefore
\[\sum\limits_{\nu}{}_1^n d_\nu = hm,\]
where \(m\) is the number of those systems\Fn{If \(m = 1\), the deduction above can be simplified still further. For this special case \(m_\mu = 1\), \emph{Cauchy} already found formula \Go{en-q-F34-4-6}{(6.)}. (\emph{C.} p. 986.)}.

\Head{\SecMark{F34-s5}{§ 5}§ 5.}
For every group \(\mathfrak{H}\) we have
\[h_n = 1, \quad h_{n-1} = 0. \tag{1.}\]
But by formula \Go{en-q-F34-4-9}{(9.)} of \Go{en-F34-s4}{§ 4}, for \(\lambda = n\) and \(n-1\) we have
\[\frac{n!}{h}h_n = m_n \text{ and } \frac{(n-1)!}{h}h_{n-1} = m_{n-1}-m_n.\]
Thus for every group\FA{q-F34-5-2}
\[m_{n-1} = m_n = \frac{n!}{h}. \tag{2.}\]
Hence \(m_n\) is the number of distinct values of a function of \(n\) indeterminates whose group is \(\mathfrak{H}\). If \(\mathfrak{H}\) contains only \emph{even} substitutions, then \(h_{n-2} = 0\) as well, so, since \(\frac{(n-2)!}{h}h_{n-2} = m_{n-2}-m_{n-1}+\frac{m_n}{2}\), we have\FA{q-F34-5-3}
\[h_{n-2} = 0, \quad m_{n-2} = \frac{n!}{2h}. \tag{3.}\]
By formula \Go{en-q-F34-4-7}{(7.)} of \Go{en-F34-s4}{§ 4}, \(hm_\mu\) is divisible by \(\mu!\), and moreover
\[\frac{hm_\mu}{\mu!} \geq \binom{n}{\mu}h_n\]
or
\[hm_\mu \geq n(n-1)\ldots(n-\mu+1). \tag{4.}\]
If \(\mathfrak{G}_\mu\) is the group of the \((n-\mu)!\) substitutions that leave the symbols \(x_1,\penalty300  x_2,\penalty300  \ldots x_\mu\) unchanged, then \(\mathfrak{G}_{\mu+1}\) is a divisor of \(\mathfrak{G}_\mu\). Now since \(m_\mu = (\mathfrak{S}:\mathfrak{G}_\mu, \mathfrak{H})\) and \(m_{\mu+1} = (\mathfrak{S}:\mathfrak{G}_{\mu+1}, \mathfrak{H})\), formulas \Go{en-q-F34-1-5}{(5.)} and \Go{en-q-F34-1-13}{(13.)} of \Go{en-F34-s1}{§ 1} give
\[m_\mu \leq m_{\mu+1}, \quad (n-\mu)m_\mu \geq m_{\mu+1}. \tag{5.}\]
If \(\mathfrak{H}'\) is a subgroup of \(\mathfrak{H}\) of order \(h'\), for which the symbols \(h'_\lambda\) and \(m'_\mu\) have the same meanings as the symbols \(h_\lambda\) and \(m_\mu\) have for \(\mathfrak{H}\), then obviously \(h'_\lambda \leq h_\lambda\), and since \(m'_\mu = (\mathfrak{S}:\mathfrak{G}_\mu, \mathfrak{H}')\), formula \Go{en-q-F34-1-13}{(13.)} of \Go{en-F34-s1}{§ 1} gives
\[m'_\mu \geq m_\mu, \quad h'm'_\mu \leq hm_\mu, \quad h'_\lambda \leq h_\lambda. \tag{6.}\]
\NFolio{F34}{290}If \(m_1 = 1\), the group \(\mathfrak{H}\) is called \emph{transitive}; if \(m_\varkappa = 1\), and hence also \(m_{\varkappa-1} = \cdots = m_1 = 1\), it is called \emph{\(\varkappa\)-fold transitive}. In this case the substitutions of \(\mathfrak{H}\) that leave \(x_1,\penalty300  x_2,\penalty300  \ldots x_\varkappa\) unchanged form a group \(\mathfrak{H}'\) whose order \(h'\) is determined by the equation
\[h = n(n-1)\ldots(n-\varkappa+1)h'.\tag{7.}\]
Viewing \(\mathfrak{H}'\) as a group of permutations of the \(n-\varkappa\) symbols \(x_{\varkappa+1}, \ldots x_n\) alone, let \(h'_\lambda\) be the number of substitutions of \(\mathfrak{H}'\) that leave exactly \(\lambda\) symbols unchanged (apart from \(x_1 \ldots x_\varkappa\)), let \(m'_1\) be the number of systems of conjugate symbols into which \(x_{\varkappa+1}, \ldots x_n\) fall with respect to \(\mathfrak{H}'\), let \(m'_2\) be the number of systems of conjugate pairs, and so on. The group of substitutions of \(\mathfrak{H}\) that leave any \(\varkappa\) given symbols unchanged is similar to the group \(\mathfrak{H}'\) (that is, of the form \(H^{-1}\mathfrak{H}'H\)) and therefore likewise contains \(h'_\lambda\) substitutions that leave exactly \(\lambda\) symbols unchanged. There are \(\binom{n}{\varkappa}\) such subgroups of \(\mathfrak{H}\), so together they contain \(\binom{n}{\varkappa}h'_\lambda\) substitutions that leave exactly \(\lambda\) symbols unchanged. These are all the substitutions of \(\mathfrak{H}\) that leave exactly \(\varkappa+\lambda\) symbols unchanged, each counted \(\binom{\varkappa+\lambda}{\varkappa}\) times. Consequently (cf. \emph{Mathieu}, \emph{Liouville} Journal 1861, p. 304)\FA{q-F34-5-8}
\[\binom{n}{\varkappa}h'_\lambda = \binom{\varkappa+\lambda}{\varkappa}h_{\varkappa+\lambda}, \quad \frac{\lambda!h'_\lambda}{h'} = \frac{(\varkappa+\lambda)!h_{\varkappa+\lambda}}{h}. \tag{8.}\]
But by formula \Go{en-q-F34-4-7}{(7.)} of \Go{en-F34-s4}{§ 4},
\[m'_\mu = \sum\limits_{\lambda}{}_\mu^{n-\varkappa} \frac{\lambda!}{(\lambda-\mu)!} \frac{h'_\lambda}{h'} = \sum\limits_{\lambda}{}_\mu^{n-\varkappa} \frac{(\varkappa+\lambda)!}{(\lambda-\mu)!} \frac{h_{\varkappa+\lambda}}{h} = m_{\varkappa+\mu},\]
so
\[m'_\mu = m_{\varkappa+\mu}. \tag{9.}\]
Thus if \(m'_\lambda = 1\), then \(m_{\varkappa+\lambda} = 1\) as well:

I. \emph{If the group of degree \((n-\varkappa)\) formed by all the substitutions of a \(\varkappa\)-fold transitive group of degree \(n\) that leave \(\varkappa\) given symbols unchanged is itself \(\lambda\)-fold transitive, then the group of degree \(n\) is \((\varkappa+\lambda)\)-fold transitive.}

We mentioned above that for an arbitrary group \(\mathfrak{H}\) we have \(m_{\mu-1} \leq m_\mu\), since two substitutions congruent (modd. \(\mathfrak{G}_\mu\), \(\mathfrak{H}\)) are also congruent (modd. \(\mathfrak{G}_{\mu-1}\), \(\mathfrak{H}\)). So we can have \(m_{\mu-1} = m_\mu\) only if any two substitutions that are congruent (modd. \(\mathfrak{G}_{\mu-1}\), \(\mathfrak{H}\)) are also congruent (modd. \(\mathfrak{G}_\mu\), \(\mathfrak{H}\)). If \(G_{\mu-1}\) is then a substitution that leaves \(x_1, \ldots x_{\mu-1}\) \NFolio{F34}{291}unchanged and takes \(x_\mu\) to \(x_\lambda\) \((\lambda \geq \mu)\), we have \(G_{\mu-1} \sim E\) (modd. \(\mathfrak{G}_{\mu-1}\), \(\mathfrak{H}\)) and consequently also \(G_{\mu-1} \sim E\) (modd. \(\mathfrak{G}_\mu\), \(\mathfrak{H}\)). So there are two substitutions \(G_\mu\) and \(H\) in \(\mathfrak{G}_\mu\) and \(\mathfrak{H}\) that satisfy the condition \(G_{\mu-1} = G_\mu H\) or \(H = G_\mu^{-1}G_{\mu-1}\). Thus \(\mathfrak{H}\) contains a substitution \(H\) that leaves \(x_1, \ldots x_{\mu-1}\) unchanged and takes \(x_\mu\) to \(x_\lambda\).

Let \(x'_1, \ldots x'_n\) be the symbols \(x_1, \ldots x_n\) in an arbitrary order, let \(\mathfrak{G}'_\mu\) be the group of all substitutions that leave \(x'_1, \ldots x'_\mu\) unchanged, and let \(P\) be a substitution that takes \(x_1, \ldots x_\mu\) to \(x'_1, \ldots x'_\mu\). Then \(\mathfrak{G}'_\mu = P^{-1}\mathfrak{G}_\mu P\), and hence by formula \Go{en-q-F34-1-3}{(3.)} of \Go{en-F34-s1}{§ 1}, \(m_\mu = (\mathfrak{S}:\mathfrak{G}'_\mu, \mathfrak{H})\). By the argument above, it follows that \(\mathfrak{H}\) contains a substitution \(H\) that leaves \(\mu-1\) arbitrarily chosen symbols unchanged and takes any one of the remaining symbols to a prescribed other one. If \(\mu < n\), it follows that \(\mathfrak{H}\) is \(\mu\)-fold transitive. For \(\mathfrak{H}\) then contains a substitution that takes any symbol to a prescribed other one, and so it is singly transitive. All the substitutions of \(\mathfrak{H}\) that leave \(x_1\) unchanged form a subgroup \(\mathfrak{H}_1\) of degree \((n-1)\). This contains a substitution that leaves \(\mu-2\) arbitrarily chosen symbols unchanged (in addition to \(x_1\)) and takes any one of the remaining symbols to a prescribed other one. So if we assume the above assertion holds when we replace \(\mu\) by \(\mu-1\) and \(n\) by \(n-1\), then \(\mathfrak{H}_1\) is \((\mu-1)\)-fold transitive. By Theorem I., \(\mathfrak{H}\) is therefore \(\mu\)-fold transitive.

II. \emph{If \(m_\mu = 1\), then \(m_{\mu-1} = 1\) as well. If \(m_\mu > 1\) and \(\mu < n\), then \(m_\mu > m_{\mu-1}\).}

More generally, one can show that the second differences of the numbers \(m_0,\penalty300  m_1,\penalty300  \ldots m_{n-1}\) are positive, \(m_{\mu+2}-2m_{\mu+1}+m_\mu \geq 0\), and this theorem too can be generalized further in several directions.

\Head{\SecMark{F34-s6}{§ 6}§ 6.}
If \(\mathfrak{H}\) is the symmetric group, then since it is \(n\)-fold transitive, the numbers \(m_\mu\) are all equal to 1. Thus formula \Go{en-q-F34-4-9}{(9.)} of \Go{en-F34-s4}{§ 4} gives, for the number \(\psi(n)\) of substitutions of \(n\) symbols that leave no symbol unchanged, the expression\FA{q-F34-6-1}
\[\psi(n) = n!\left(1-1+\frac{1}{1\ldotp 2}-\frac{1}{1\ldotp 2\ldotp 3}+\cdots+\frac{(-1)^n}{n!}\right). \tag{1.}\]
Since
\[\frac{1}{e} = 1-1+\frac{1}{1\ldotp 2}-\frac{1}{1\ldotp 2\ldotp 3}+\cdots+\frac{(-1)^n}{n!}+\frac{(-1)^{n+1}\varepsilon}{n!},\]
\NFolio{F34}{292}where \(\varepsilon\) lies between \(\frac{1}{n+1}\) and \(\frac{1}{n+2}\), it follows that
\[\psi(n) = \frac{n!}{e}+(-1)^n\varepsilon. \tag{2.}\]

I. \emph{The number of substitutions of degree \(n\) that leave no symbol unchanged is the integer that differs least from \(\frac{n!}{e}\).}

II. \emph{The ratio of the number of all substitutions of degree \(n\) to the number of those that leave no symbol unchanged approaches the limit \(e\) as \(n\) increases.}

If \(\mathfrak{H}\) is the \emph{alternating group}, which consists of the \(h = \frac{1}{2}n!\) even substitutions, then according to formulas \Go{en-q-F34-5-2}{(2.)} and \Go{en-q-F34-5-3}{(3.)} of \Go{en-F34-s5}{§ 5} we have \(m_n = m_{n-1} = 2\) and \(m_{n-2} = 1\), and hence \(m_\lambda = 1\) also when \(\lambda < n-1\). This group is therefore \((n-2)\)-fold transitive. So the number \(\chi(n)\) of even substitutions that leave no symbol unchanged is (\emph{C.} p. 1033.)
\[\chi(n) = \frac{1}{2}n!\left(1-1+\frac{1}{1\ldotp 2}-\frac{1}{1\ldotp 2\ldotp 3}+\cdots+\frac{(-1)^{n-2}}{(n-2)!}+\frac{(-1)^{n-1}2}{(n-1)!}+\frac{(-1)^n 2}{n!}\right). \tag{3.}\]
Thus the difference \(\vartheta(n) = \chi(n)-(\psi(n)-\chi(n)) = 2\chi(n)-\psi(n)\) between the number of even and the number of odd substitutions that leave no symbol unchanged is
\[\vartheta(n) = (-1)^{n-1}(n-1). \tag{4.}\]

The formulas developed above can be proved in many ways. For formula \Go{en-q-F34-6-1}{(1.)} there are detailed references in a paper by Mr. \emph{Schröder}, \emph{Grunert}'s Archiv, part 68, p. 353. To add one more to the proofs already given, I start from the following theorem (\emph{C.} p. 604): If \(a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  \ldots\) are nonnegative integers related by\FA{q-F34-6-5}
\[a+2b+3c+4d+\cdots = n,\tag{5.}\]
then the number of substitutions of degree \(n\) consisting of \(a\) cycles of one symbol, \(b\) cycles of 2 symbols, \(c\) cycles of 3 symbols, and so on, is\FA{q-F34-6-6}
\[s_{a,b,c,d,\ldots} = \frac{n!}{1^a\ldotp a!2^b\ldotp b!3^c\ldotp c!4^d\ldotp d!\ldots}. \tag{6.}\]
As \emph{Cauchy} observed, it follows that the remarkable relation
\[\sum\frac{1}{1^a\ldotp a!2^b\ldotp b!3^c\ldotp c!\ldots} = 1 \tag{7.}\]
\NFolio{F34}{293}holds, where \(a\), \(b\), \(c\), \(\ldots\) run through all nonnegative integers satisfying condition \Go{en-q-F34-6-5}{(5.)}. In passing, I will give another proof of this equation. If \(x\) is a positive real number that is \(< 1\), then
\[\begin{aligned} \sum x^n &= \frac{1}{1-x} = e^{-l(1-x)} = e^{x+\frac{x^2}{2}+\frac{x^3}{3}+\cdots} = e^x e^{\frac{x^2}{2}} e^{\frac{x^3}{3}} \cdots \\ &= \left(\sum \frac{x^a}{a!}\right)\left(\sum \frac{x^{2b}}{2^b \ldotp b!}\right)\left(\sum \frac{x^{3c}}{3^c \ldotp c!}\right) \cdots = \sum \frac{x^{a+2b+3c+\cdots}}{1^a \ldotp a!\, 2^b \ldotp b!\, 3^c \ldotp c! \ldots}, \end{aligned}\]
and comparing coefficients gives \emph{Cauchy}'s relation.

The number of substitutions of degree \(n\) containing no cycle of one symbol is
\[\psi(n) = \sum \frac{n!}{2^b \ldotp b!\, 3^c \ldotp c!\, 4^d \ldotp d! \ldots},\]
where the sum is to be taken over all solutions of the equation
\[2b+3c+4d+\cdots = n.\]
Since \(\psi(n) < n!\), it follows, for \(x < 1\) and with \(\psi(0) = 1\), that
\[\begin{aligned} \sum\limits_{n}{}_0^\infty \frac{\psi(n)}{n!} x^n &= \sum \frac{x^{2b+3c+4d+\cdots}}{2^b \ldotp b!\, 3^c \ldotp c!\, 4^d \ldotp d! \ldots} = \left(\sum \frac{x^{2b}}{2^b \ldotp b!}\right)\left(\sum \frac{x^{3c}}{3^c \ldotp c!}\right)\left(\sum \frac{x^{4d}}{4^d \ldotp d!}\right) \cdots \\ &= e^{\frac{x^2}{2}} e^{\frac{x^3}{3}} e^{\frac{x^4}{4}} \cdots = e^{-x-l(1-x)} \\ &= \frac{e^{-x}}{1-x} = \sum \left(1-1+\frac{1}{1 \ldotp 2}-\frac{1}{1 \ldotp 2 \ldotp 3}+\cdots+\frac{(-1)^n}{n!}\right) x^n, \end{aligned}\]
and comparing coefficients gives formula \Go{en-q-F34-6-1}{(1.)}.

A substitution consisting of \(a\) cycles of 1 symbol, \(b\) of 2, \(c\) of 3, and so on, is even or odd according as \(b+2c+3d+\cdots\) is even or odd. So
\[\begin{aligned} \sum \frac{\vartheta(n)}{n!} x^n &= \sum \frac{(-1)^{b+d+\cdots} x^{2b+3c+4d+\cdots}}{2^b \ldotp b!\, 3^c \ldotp c!\, 4^d \ldotp d! \ldots} = e^{-\frac{x^2}{2}+\frac{x^3}{3}-\frac{x^4}{4}+\cdots} \\ &= e^{-x+l(1+x)} = (1+x)e^{-x} = \sum \frac{(-1)^{n-1}(n-1)}{n!} x^n,\end{aligned}\]
and consequently \(\vartheta(n) = (-1)^{n-1}(n-1)\).

With formula \Go{en-q-F34-6-6}{(6.)} one can also readily see that equation \Go{en-q-F34-4-7}{(7.)} of \Go{en-F34-s4}{§ 4} is only a special case of equation \Go{en-q-F34-2-8}{(8.)} of \Go{en-F34-s2}{§ 2}. For two substitutions to be similar it is necessary and sufficient that the numbers \(a\), \(b\), \(c\), \(\ldots\) have the same values for both. These numbers \NFolio{F34}{294}can therefore be called the invariants of a class of similar substitutions. If of the \(s_{a,b,c,\ldots}\) substitutions in the class characterized by the invariants \(a\), \(b\), \(c\), \(\ldots\), there are \(h_{a,b,c,\ldots}\) contained in \(\mathfrak{H}\) and \(g_{a,b,c,\ldots}\) in \(\mathfrak{G}_\mu\), then by formula \Go{en-q-F34-2-8}{(8.)} of \Go{en-F34-s2}{§ 2},
\[\frac{gh}{s} m_\mu = \sum \frac{g_{a,b,c,\ldots} h_{a,b,c,\ldots}}{s_{a,b,c,\ldots}}.\]
If \(\mu > a\), then \(g_{a,b,c,\ldots} = 0\); but if \(\mu \leq a\), then by formula \Go{en-q-F34-6-6}{(6.)}
\[g_{a,b,c,\ldots} = \frac{(n-\mu)!}{(a-\mu)!\, 2^b \ldotp b!\, 3^c \ldotp c! \ldots},\]
and consequently the quotient is given by
\[\frac{s g_{a,b,c,\ldots}}{\mu!\, g s_{a,b,c,\ldots}} = \frac{a!}{\mu!(a-\mu)!} = \binom{a}{\mu},\]
or is zero, according as \(a \geq \mu\) or \(a < \mu\). Hence
\[\frac{h m_\mu}{\mu!} = \sum\limits_{a,b,c,\ldots} \binom{a}{\mu} h_{a,b,c,\ldots} = \sum\limits_{a} \binom{a}{\mu} \left(\sum\limits_{b,c,\ldots} h_{a,b,c,\ldots}\right).\]
But since \(\sum\limits_{b,c,\ldots} h_{a,b,c,\ldots} = h_a\) is the number of substitutions that leave exactly \(a\) elements unchanged, it follows that
\[\frac{h m_\mu}{\mu!} = \sum\limits_{\lambda} \binom{\lambda}{\mu} h_\lambda.\]

\Head{\SecMark{F34-s7}{§ 7}§ 7.}
With the formulas developed in \Go{en-F34-s4}{§ 4} one can easily prove some interesting results of Mr. \emph{Netto} (this Journal, vol. 83; cf. also \emph{Mathieu}, \emph{Liouville} Journal 1861, p. 314):

Taking the difference of formulas \Go{en-q-F34-4-2}{(2.)} and \Go{en-q-F34-4-3}{(3.)} of \Go{en-F34-s4}{§ 4} gives\FA{q-F34-7-1}
\[h(m_1-1)+h_0 = \sum\limits_{\lambda}{}_2^n (\lambda-1) h_\lambda. \tag{1.}\]
So if the group \(\mathfrak{H}\) is transitive, and hence \(m_1 = 1\), then
\[h_0 = \sum\limits_{\lambda}{}_2^n (\lambda-1) h_\lambda. \tag{2.}\]
Since \(h_n = 1\), it follows that \(h_0 \geq n-1\).

I. \emph{Every transitive group contains at least \(n-1\) substitutions that leave no symbol unchanged. If such a group contains more than \(n-1\) such substitutions, then it also contains substitutions that leave some of the symbols, but not all, unchanged.}

\NFolio{F34}{295}In much the same way one shows that \(h_{\mu-1}\) is nonzero if \(m_\mu = 1\)\Fn{\emph{Cauchy} (\emph{C.} p. 1030) already derived these consequences in the same way. This seems to have escaped Mr. \emph{Jordan}, who derived the theorem above somewhat differently (\emph{Liouville} Journal vol. XVII, p. 353). (Cf. formula \Go{en-q-F34-5-8}{(8.)} of \Go{en-F34-s5}{§ 5})}.

If we form all combinations of the \(h_0\) substitutions of \(\mathfrak{H}\) that leave no symbol unchanged, we get a group \(\mathfrak{H}'\) that is a divisor of \(\mathfrak{H}\); let its order be \(h'\). If it contains \(h'_\lambda\) substitutions that leave exactly \(\lambda\) symbols unchanged, then \(h'_0 = h_0\) and \(h'_\lambda \leq h_\lambda\). Now subtracting from formula \Go{en-q-F34-7-1}{(1.)} the analogous formula
\[h'(m'_1-1)+h'_0 = \sum (\lambda-1) h'_\lambda\]
gives
\[h'(m'_1-1)-h(m_1-1)+\sum\limits_{\lambda}{}_2^n (\lambda-1)(h_\lambda-h'_\lambda) = 0.\]
If \(m_1 = 1\), then every term of this vanishing sum is positive, and consequently \(m'_1 = 1\) and \(h_\lambda = h'_\lambda (\lambda > 1)\). It follows that:

II. \emph{If two groups agree in the substitutions that move all the symbols, and one of them is transitive, then so is the other, and they can differ only in the substitutions that leave exactly one symbol unchanged.}

Since \(h_\lambda = h'_\lambda\), equation \Go{en-q-F34-4-6}{(6.)} of \Go{en-F34-s4}{§ 4} also gives \(hm_\mu = h'm'_\mu (\mu > 1)\). Now if \(m_3 = 1\), so that \(m_3 = m_2\), then \(m'_3 = m'_2\) as well. By Theorem II. of \Go{en-F34-s5}{§ 5}, if \(n > 3\), it follows that \(m'_3 = 1\), and hence \(h = h'\). But if \(\mathfrak{H}\) is the symmetric and \(\mathfrak{H}'\) the alternating group of degree 3, then \(h = 2h'\). So we have the theorem:

II. \emph{If a group that is more than doubly transitive and whose degree is greater than \(3\) agrees with another group in the substitutions that move all the symbols, then the two are identical.}

More generally, suppose \(m_2 = 1\) and the group \(\mathfrak{H}_1\) formed by all substitutions of \(\mathfrak{H}\) that do not move the symbol \(x_1\) is primitive. The group \(\mathfrak{H}'\), as is easy to see, commutes with every substitution of \(\mathfrak{H}\). Consequently the group \(\mathfrak{H}'_1\) formed by all substitutions of \(\mathfrak{H}'\) that do not move the symbol \(x_1\) also commutes with every substitution of \(\mathfrak{H}_1\). Since \(\mathfrak{H}_1\) is primitive, a theorem of Mr. \emph{Jordan} (Traité des subst. 53) implies that the group \(\mathfrak{H}'_1\), if it is not the principal group, is transitive. By Theorem I. of \Go{en-F34-s5}{§ 5}, then, \(m'_2 = 1\), and hence, \NFolio{F34}{296}since \(hm_2 = h'm'_2\), we have \(h = h'\). If, however, \(\mathfrak{H}'_1\) is the principal group, then by formula \Go{en-q-F34-5-8}{(8.)} of \Go{en-F34-s5}{§ 5}, \(h'_1 = h'_2 = \cdots = h'_{n-1} = 0\), and consequently also \(h_2 = h_3 = \cdots = h_{n-1} = 0\). The equation \(\sum \lambda(\lambda-1) h_\lambda = hm_2\) therefore gives \(h = n(n-1)\). So the order of the transitive group \(\mathfrak{H}_1\) is equal to its degree \(n-1\). But such a group can be primitive only if it has no subgroup other than itself and the principal group, and by \emph{Sylow}'s theorem this can happen only when \(n-1\) is a prime number (cf. \emph{Dyck}, Math. Ann. vol. 22, p. 89). Conversely, a transitive group \(\mathfrak{H}_1\) whose order \(n-1\) is a prime number is always primitive. Mr. \emph{Jordan} (\emph{Liouville} Journal 1872) investigated the doubly transitive groups of degree \(n\) and order \(h = n(n-1)\). If \(n-1\) is an odd prime number, then, as he showed, \(n = 2^\nu\) and \(\mathfrak{H}\) is isomorphic to the linear group \(|z, az+\alpha| \pmod{2}\), where \(a\) and \(\alpha\) are polynomials in a root of a congruence of degree \(\nu\) that is irreducible \(\pmod{2}\). So we have the theorem:

III. \emph{If the substitutions of a doubly transitive group \(\mathfrak{H}\) that leave a given symbol unchanged form a primitive group, and if this subgroup is not formed by the powers of a cyclic substitution whose order is \(2\) or a prime number of the form \(2^\nu-1\), then no group distinct from \(\mathfrak{H}\) can agree with \(\mathfrak{H}\) in all the substitutions that move every symbol.}

\Head{\SecMark{F34-s8}{§ 8}§ 8.}
To finish, I will briefly reproduce some of the results that \emph{Cauchy}, \emph{Bertrand}, \emph{Serret}, \emph{Mathieu}, \emph{Jordan}, and \emph{Netto} found for the numbers denoted above by \(h_\lambda\) and \(m_\mu\).

I. \emph{If \(m_n > 2\) and \(m_2 = 1\), then \(h_{n-2} = h_{n-3} = 0\).}

By \((1,\penalty300  2,\penalty300  3,\penalty300  \ldots \varkappa)\) I denote the cyclic substitution that takes \(x_1\) to \(x_2\), \(x_2\) to \(x_3\), \(\ldots\) \(x_\varkappa\) to \(x_1\), and leaves the other symbols unchanged. Now if \(h_{n-3} > 0\), then \(\mathfrak{H}\) would contain a substitution of the form \(A = (1,\penalty300  2,\penalty300  3)\). Moreover, since \(m_2 = 1\), there is a substitution \(H\) in \(\mathfrak{H}\) that leaves \(x_3\) unchanged and replaces \(x_1\) by \(x_4\). If it takes \(x_2\) to \(x_\alpha\), then \(B = H^{-1}AH = (4,\penalty300  \alpha,\penalty300  3)\). If \(\alpha\) is different from 1 and 2, then \(B^{-1}AB = (1,\penalty300  2,\penalty300  4)\). If \(\alpha = 1\), then \(AB = (1,\penalty300  2,\penalty300  3)(4,\penalty300  1,\penalty300  3) = (1,\penalty300  2,\penalty300  4)\). If \(\alpha = 2\), then \(B^2A = (4,\penalty300  3,\penalty300  2)(1,\penalty300  2,\penalty300  3) = (1,\penalty300  2,\penalty300  4)\). Thus the group \(\mathfrak{H}\) contains a substitution that \NFolio{F34}{297}differs from \(A\) in that any one of the three indices 1, 2, 3 has been replaced by any new index. Applying the arguments above repeatedly shows that \(\mathfrak{H}\) contains all substitutions of the form \((\alpha,\penalty300  \beta,\penalty300  \gamma)\) and hence also all even substitutions. So \(m_n = 2\) or \(1\). (Cf. \emph{Netto}, Substitutionentheorie \textup{[Theory of Substitutions]}, § 35 and 68.) In the same way one shows that if \(h_{n-2} > 0\), then we must have \(m_n = 1\).

II. \emph{If \(m_n > 2\) and \(m_\varkappa = 1\) and \(\varkappa > 2\), then \(h_{n-2} = h_{n-3} = \cdots = h_{n-2\varkappa+3} = 0\).}

Let \(A\) be a substitution distinct from \(E\) that moves as few symbols as possible, namely \(x_1,\penalty300  x_2,\penalty300  \ldots x_\lambda\). Since \(m_\varkappa = 1\), \(h_{\varkappa-1}\) is nonzero, so there are substitutions that move \(n-\varkappa+1\) symbols. Thus \(\lambda \leq n-\varkappa+1 < n\), and consequently there is a symbol \(x_{\lambda+1}\) that is not moved by \(A\).

If \(\lambda \leq \varkappa\), then there would be a substitution \(H\) in \(\mathfrak{H}\) that leaves \(x_1, \ldots x_{\lambda-1}\) unchanged and replaces \(x_\lambda\) by \(x_{\lambda+1}\). If
\[A = (1, 2, \ldots \alpha)(\alpha+1, \ldots \beta)\ldots(\vartheta, \ldots \lambda-1, \lambda),\]
then we would have
\[B = H^{-1}AH = (1, 2, \ldots \alpha)(\alpha+1, \ldots \beta)\ldots(\vartheta, \ldots \lambda-1, \lambda+1),\]
and hence \(BA^{-1} = (\lambda-1,\penalty300  \lambda+1,\penalty300  \lambda)\). But by Theorem I. there can be no such substitution in \(\mathfrak{H}\). (\emph{Mathieu}, \emph{Liouville} Journal Sér. II, vol. 5, p. 17).

Consequently \(\lambda > \varkappa\). I now distinguish two cases. If, \emph{first}, \(\varkappa\) is the first symbol\Fn{All cycles of \(A\) consist of the same number of symbols, since otherwise a power of \(A\) would move fewer than \(\lambda\) symbols. (\emph{C.} p. 1237.) If \(p\) is the number of symbols in a cycle of \(A\), then the assumption above is the same as assuming \(\varkappa \equiv 1 \pmod{p}\).} of a cycle of \(A\), then
\[A = (1, \ldots \alpha)(\alpha+1, \ldots \beta)\ldots(\gamma, \ldots \varkappa-1)(\varkappa, \varkappa+1, \ldots \delta)\ldots(\vartheta, \ldots \lambda).\]
Since \(m_\varkappa = 1\), there is a substitution \(H\) in \(\mathfrak{H}\) that leaves \(x_1, \ldots x_{\varkappa-1}\) unchanged and replaces \(x_\varkappa\) by \(x_{\lambda+1}\). Then
\[B = H^{-1}AH = (1, \ldots \alpha)(\alpha+1, \ldots \beta)\ldots(\gamma, \ldots \varkappa-1)(\lambda+1, \varrho, \ldots \sigma)\ldots(\xi, \ldots \eta).\]
Since \(B\) moves the symbol \(x_{\lambda+1}\), which \(A\) leaves unchanged, \(B\) is distinct from \(A\), so \(C = BA^{-1}\) is not equal to \(E\). In this substitution the cycles \((1,\penalty300  \ldots \alpha)(\alpha+1,\penalty300  \ldots \beta)\ldots(\gamma,\penalty300  \ldots \varkappa-1)\) cancel, \NFolio{F34}{298}so it moves at most \(2(\lambda-\varkappa+1)\) symbols. Thus by the choice of \(\lambda\) we have \(2(\lambda-\varkappa+1) \geq \lambda\) or \(\lambda \geq 2\varkappa-2\). (\emph{Jordan}, Traité des subst. § 83.)

If, \emph{second}, \(\varkappa\) is not the first element of a cycle, choose a substitution \(H\) in \(\mathfrak{H}\) that leaves \(x_1, \ldots x_{\varkappa-1}\) unchanged and replaces \(x_\varkappa\) by \(x_{\varkappa+1}\). If then
\[A = (1, \ldots \alpha)(\alpha+1, \ldots \beta)\ldots(\gamma, \ldots \varkappa-1, \varkappa, \ldots \delta)\ldots(\vartheta, \ldots \lambda),\]
we have
\[B = H^{-1}AH = (1, \ldots \alpha)(\alpha+1, \ldots \beta)\ldots(\gamma, \ldots \varkappa-1, \varkappa+1, \ldots \varrho)\ldots(\xi, \ldots \eta).\]
Since \(x_{\varkappa-1}\) is replaced by \(x_\varkappa\) in \(A\) and by \(x_{\varkappa+1}\) in \(B\), \(A\) is distinct from \(B\), so \(C = BA^{-1}\) is not equal to \(E\). Furthermore, the symbols \(x_1, \ldots x_{\varkappa-2}\) no longer occur in \(C\). Besides these symbols, the substitutions \(A\) and \(B\) also contain the symbols \(x_{\varkappa-1}, x_{\varkappa+1}\) and, in addition, \(\lambda-\varkappa\) further symbols each. Thus \(C\) moves at most \(2(\lambda-\varkappa)+2\) symbols, and consequently \(2\lambda-2\varkappa+2 \geq \lambda\) or \(\lambda \geq 2\varkappa-2\). (\emph{Netto}, Substitutionentheorie, § 67.) So in \(\mathfrak{H}\) there is no substitution other than \(E\) that moves fewer than \(2\varkappa-2\) symbols, or in other words \(h_{n-2} = h_{n-3} = \cdots = h_{n-2\varkappa+3} = 0\). According to formulas \Go{en-q-F34-4-6}{(6.)} of \Go{en-F34-s4}{§ 4}, the theorems above\Fn{While this paper was in press, a paper by Mr. \emph{Bochert} appeared in vol. 29 of Math. Ann. in which those theorems are proved in the same way.} can also be stated as follows:

III. \emph{If \(m_n > 2\) and \(m_2 = 1\), then \(m_n = 1 \ldotp m_{n-1} = 1 \ldotp 2 \ldotp m_{n-2} = 1 \ldotp 2 \ldotp 3 \ldotp m_{n-3}\).}

IV. \emph{If \(m_n > 2\) and \(m_\varkappa = 1\) and \(\varkappa > 2\), then}
\[m_n = 1!\,m_{n-1} = 2!\,m_{n-2} = 3!\,m_{n-3} = \cdots = (2\varkappa-3)!\,m_{n-2\varkappa+3}.\]

Similar arguments show that if, under the hypotheses of Theorem II., \(h_{n-2\varkappa+2}\) is nonzero, then we must always have \(h_\varkappa = 0\).

Besides the restrictions developed in \Go{en-F34-s5}{§ 5} and those in the theorems above, the numbers \(m_\mu\) (or, what amounts to the same thing, the numbers \(h_\lambda\)) are subject to various others. \(m_n\) cannot lie between \(2\) and \(n\) except when \(n = 4\), where \(m_n = 3\) is possible. If \(m_n = n\), then \(m_\mu = \mu+1\) \((\mu < n)\), and all the substitutions of the group leave one particular symbol unchanged. On the remaining symbols the group is the symmetric group of degree \(n-1\); the case \(n = 6\) is an exception. The number \(m_n\) cannot lie between \(n\) and \(2n\) when \(n > 6\); it can never lie between \(2n\) and \(\frac{n(n-1)}{2}\), nor between \(\frac{n(n-1)}{2}\) and \(n(n-1)\) \NFolio{F34}{299}when \(n > 8\). If \(m_n = 2n\), then \(m_\mu = \mu+1\) \((\mu < n-2)\), \(m_{n-2} = n\), \(m_{n-1} = 2n\), and all the substitutions leave one particular symbol unchanged. On the remaining symbols the group is the alternating group of degree \(n-1\). The case \(n = 6\) is an exception\Rem{7}. Furthermore, if \(m_2 = 1\), and more generally if \(\mathfrak{H}\) is primitive, then \(m_n\) is divisible by every prime number less than \(n-2\).

If \(m_2 = 1\), then \(h_0\) is divisible by \(n-1\), and the quotient equals the number of substitutions of \(\mathfrak{H}\) that leave no element unchanged and replace \(x_1\) by \(x_2\). (\emph{Netto}, this Journal vol. 83, p. 52.)

If \(m_n > 2\) and \(\lambda\) is the least nonzero value for which \(h_{n-\lambda}\) is nonzero, then \(\lambda\) cannot be a prime number\Rem{8} unless \(\lambda \geq n-2\).

All these theorems—in particular the investigations of the relations between the degree of transitivity and the smallest number of symbols moved by a substitution of the group, those on the upper bound for the degree of transitivity, and those on the number of values of a function of several indeterminates—are concerned with solving special cases of a problem that in more general terms reads: Find the restrictions to which the numbers \(m_\mu\) are subject.

Zurich, December 1886.

\UnitStart{F35}{1}{1888a. The Jacobian Covariants}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 103 (1888), pp.~139–183}
\NFolio{F35}{139}\ChapTitle{On the Jacobian Covariants of the Systems of Contact Conics of a Curve of Order Four}
\Center{(By Mr. \emph{G. Frobenius} in Zürich.)}
\ShortRule
In his paper \emph{Eigenschaften der Curven vierten Grades rücksichtlich ihrer Doppeltangenten} \textup{[Properties of Curves of Degree Four with Regard to Their Bitangents]} (this Journal, vol. 49, p. 265) \emph{Steiner} defines some of the most important irrational covariants of the curve of order four, among them in particular the 63 \emph{Jacobian} covariants \(G^3\) that belong to the 63 systems of contact conics. At the end of his paper he raises the question of what relations these 63 systems and their covariants have to one another. Since I know of no result so far in the area marked out by this question, I have put together some results bearing on it, which I had obtained in an investigation of the theta functions of three variables, and have developed them in a purely algebraic way. Of these results, which form the very first beginning of a theory of the (irrational) invariants and covariants of the ternary form of degree four, the theorem developed in \Go{en-F35-s10}{§ 10} is probably the one of greatest geometric interest.

In my paper \emph{\Go{en-F32}{Ueber die Beziehungen zwischen den 28 Doppeltangenten einer ebenen Curve vierter Ordnung}} (this Journal, vol. 99, p. 275), which I will cite in what follows as D., I carried out completely the rational representation of the 28 bitangents by a certain seven among them, whose possibility \emph{Aronhold} (Berliner Monatsberichte 1864) had shown, and I therefore laid particular weight on the rational form of the relations I set up. For the investigations that follow, this point of view is less decisive, and so, giving up the rational form of the formulas, I have put the relations developed there into a simpler and more \NFolio{F35}{140}symmetric shape (\Go{en-F35-s1}{§§ 1}--5). In \Go{en-F35-s6}{§§ 6} and \Go{en-F35-s7}{7} I complete \emph{Hesse}'s theory of the 36 ways of relating the 28 bitangents to the lines joining eight points of space, and of the passage from one of these representations to the 35 others. After these preparations I then turn in \Go{en-F35-s8}{§ 8} to the investigation of the relations that hold between the covariants \(G^3\) defined in \Go{en-F35-s4}{§ 4}. As an application of the results obtained, I treat in detail in \Go{en-F35-s9}{§§ 9} and \Go{en-F35-s10}{10} the theory of the curves of order three that pass through the points of contact of six bitangents. From it come remarkable relations in which the functions \(G^3\) stand to the root functions (\Go{en-F35-s11}{§ 11}) and to their differentials (\Go{en-F35-s12}{§ 12}). To this I add, in \Go{en-F35-s13}{§§ 13} and \Go{en-F35-s14}{14}, the consideration of some covariants of degree three and four that are closely connected with the functions \(G^3\).

\Head{\SecMark{F35-s1}{§ 1. Definition of the 28 bitangents of a curve of order four by means of Hesse's figure in space}§ 1. Definition of the 28 bitangents of a curve of order four by means of \emph{Hesse}'s figure in space.}
Let \(z^0\), \(z'\), \(z''\), \(z'''\) be the coordinates of a point \(z\) with respect to a coordinate tetrahedron, and let\FA{q-F35-1-1}
\[z_\lambda = a_\lambda^0z^0 + a_\lambda'z' + a_\lambda''z'' + a_\lambda'''z''' \qquad (\lambda = 0, 1, \ldots 7)\tag{1.}\]
be eight linear functions of \(z\). For the eight planes \(z_\lambda = 0\) to be the common tangent planes of three surfaces of the second class, it is necessary and sufficient that one can determine eight constants \(g_\lambda\) that satisfy the equation \(\sum g_\lambda z_\lambda^2 = 0\) identically. I assume that no four of the eight planes pass through one point, and that the lines in which one of them meets six of the others never touch a conic. The determinant formed from the coordinates of any four of the eight planes (D. p. 297)\FA{q-F35-1-2}
\[f_{\alpha\beta\gamma\delta} = (a_\alpha, a_\beta, a_\gamma, a_\delta)\tag{2.}\]
is then different from zero, and none of the eight constants \(g_\lambda\) vanishes. I will now replace \(\sqrt{g_\lambda}z_\lambda\) by \(z_\lambda\), that is, assume that the eight linear functions \(z_\lambda\) have been chosen with such constant factors that the relation holding between them has the form
\[\sum z_\lambda^2 = 0.\tag{3.}\]
Then, if \(u^0\), \(u'\), \(u''\), \(u'''\) denote the coordinates \NFolio{F35}{141}of any plane \(u\), and \(g(u)\) is an arbitrary quadratic function of \(u\), we also have\FA{q-F35-1-4}
\[\sum g(a_\lambda) = 0. \tag{4.}\]
For example,
\[\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}f_{\alpha'\beta'\gamma'\lambda} = 0. \tag{5.}\]
If, then, \(\alpha\beta\gamma\delta\alpha'\beta'\gamma'\delta'\) is an even permutation of the eight indices \(0,\penalty300  1,\penalty300  \ldots 7\), we have \(f_{\alpha\beta\gamma\delta}f_{\alpha'\beta'\gamma'\delta} + f_{\alpha\beta\gamma\delta'}f_{\alpha'\beta'\gamma'\delta'} = 0\) or \(f_{\alpha\beta\gamma\delta} : f_{\alpha'\beta'\gamma'\delta'} = -f_{\alpha\beta\gamma\delta'} : f_{\alpha'\beta'\gamma'\delta}\). Applying this proportion repeatedly, we find that the ratio \(f_{\alpha\beta\gamma\delta} : f_{\alpha'\beta'\gamma'\delta'}\) has the same value for all even permutations (and the opposite value for all odd ones). If \(\varrho\) runs through the four indices \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), and \(\varrho'\) through the four remaining indices \(\alpha'\), \(\beta'\), \(\gamma'\), \(\delta'\), then from the equations
\[\sum\limits_\varrho a_\varrho^{(\mu)}a_\varrho^{(\nu)} = -\sum\limits_{\varrho'} a_{\varrho'}^{(\mu)}a_{\varrho'}^{(\nu)}\]
it follows by the multiplication theorem for determinants that \(f_{\alpha\beta\gamma\delta}^2 = f_{\alpha'\beta'\gamma'\delta'}^2\). Since each of the eight linear forms \(z_\lambda\) carries an arbitrary sign, we can assume that
\[f_{0123} = +f_{4567}.\tag{6.}\]
Then in general
\[f_{\varkappa\lambda\mu\nu} = \varepsilon f_{\alpha\beta\gamma\delta}, \tag{7.}\]
where \(\varepsilon = +1\) or \(-1\) according as \(\alpha\beta\gamma\delta\varkappa\lambda\mu\nu\) is an even or an odd permutation of the eight indices \(0,\penalty300  1,\penalty300  \ldots 7\).

Now let \(G'(u) = 0\), \(G''(u) = 0\) and \(G'''(u) = 0\) be three mutually independent surfaces of the second class that touch the eight planes \(a_\lambda\), and let \(x'\), \(x''\), \(x'''\) be three parameters, which I will interpret as the coordinates of a point in an arbitrarily placed plane. If we then set
\[G(x, u) = x'G'(u) + x''G''(u) + x'''G'''(u), \tag{8.}\]
we have identically\FA{q-F35-1-9}
\[G(x, a_\lambda) = 0. \tag{9.}\]
Let \(G(x; u, v)\) be the polar of \(G(x, u)\), and let\FA{q-F35-1-10}
\[x_{\alpha\beta} = x_{\beta\alpha} = G(x; a_\alpha, a_\beta) \qquad (\alpha, \beta = 0, 1, \ldots 7), \tag{10.}\]
so that by equation \Go{en-q-F35-1-9}{(9.)}\FA{q-F35-1-11}
\[x_{\alpha\alpha} = 0. \tag{11.}\]
If \(y'\), \(y''\), \(y'''\) are the coordinates of an arbitrary point \(y\), then \NFolio{F35}{142}by equation \Go{en-q-F35-1-4}{(4.)}
\[\sum\limits_\lambda G(x; a_\alpha, a_\lambda)G(y; a_\beta, a_\lambda) = 0.\]
So if we set
\[y_{\alpha\beta} = G(y; a_\alpha, a_\beta),\]
then between the coefficients of the linear functions \Go{en-q-F35-1-10}{(10.)} there hold quadratic relations that can be gathered into the identical equations\FA{q-F35-1-12}
\[\sum\limits_\lambda x_{\alpha\lambda}y_{\beta\lambda} = 0.\tag{12.}\]
In these, \(\alpha\) and \(\beta\) are any two of the indices from 0 to 7, equal or different.

As is well known, \emph{Hesse} not only found equation \Go{en-q-F35-1-10}{(10.)} (this Journal, vol. 49, p. 298, formula (46.)) but also occupied himself repeatedly with condition \Go{en-q-F35-1-4}{(4.)} (cf. this Journal, vol. 99, p. 111). I do not know, however, whether he derived from these two relations the equations \Go{en-q-F35-1-12}{(12.)}, with whose help it becomes possible to eliminate \emph{Hesse}'s figure in space completely and to found the theory of the bitangents on a system of identical equations between their coordinates that are no more complicated than those between the coefficients of a quaternary orthogonal substitution.

\Head{\SecMark{F35-s2}{§ 2. The invariants of the curve of order four}§ 2. The invariants of the curve of order four.}
Having shown that it is possible to form 28 linear functions
\[x_{\alpha\beta} = x_{\beta\alpha} = a_{\alpha\beta}'x' + a_{\alpha\beta}''x'' + a_{\alpha\beta}'''x'''\tag{1.}\]
that satisfy the conditions\FA{q-F35-2-2}
\[\sum\limits_\lambda x_{\alpha\lambda}y_{\beta\lambda} = 0,\tag{2.}\]
I will now drop the hypotheses made so far and take these equations as the starting point. To them I add, apart from a condition that rests on the reducibility of this system of equations and can be stated only further below in \Go{en-q-F35-2-8}{(8.)}, nothing but the assumptions that none of those 28 linear functions is identically zero, that no two of them differ only by a constant factor, and that at least three among them are linearly independent \Fn{If we leave the constants \(a_{\alpha\beta}'\) and \(a_{\alpha\beta}''\) unchanged but replace the constants \(a_{\alpha\beta}'''\) by zero, we obtain 28 new functions \(x_{\alpha\beta}\) that also satisfy the conditions \Go{en-q-F35-2-2}{(2.)}, but can all be expressed linearly by two among them.} \NFolio{F35}{143}(that the 28 lines \(a_{\alpha\beta}\) do not all pass through one point). For convenience I keep the notation \Go{en-q-F35-1-11}{(11.)} \Go{en-F35-s1}{§ 1}. If \(r\) is the \emph{rank} (this Journal, vol. 86, p. 148) of the symmetric system\FA{q-F35-2-3}
\[x_{\alpha\beta} \qquad (\alpha, \beta = 0, 1, \ldots 7) \tag{3.}\]
when \(x\) is an indeterminate point, then \(r\) is also the rank of the system \(y_{\alpha\beta}\). Among the eight homogeneous linear equations
\[\sum\limits_\lambda x_{\alpha\lambda}v_\lambda = 0 \qquad (\alpha = 0, 1, \ldots 7)\]
there are therefore \(r\) independent ones, and consequently they have no more than \(8 - r\) independent solutions. But by the identities \Go{en-q-F35-2-2}{(2.)} the values \(v_\lambda = y_{\beta\lambda}\) are eight solutions of them, of which \(r\) are independent. Consequently \(r \leq 8 - r\), and so \(r \leq 4\). If for the determinants of order four of the system \Go{en-q-F35-2-3}{(3.)} we use the notation
\[x\binom{\alpha'\beta'\gamma'\delta'}{\alpha\beta\gamma\delta} = |x_{\lambda\lambda'}| \qquad \binom{\lambda' = \alpha', \beta', \gamma', \delta'}{\lambda = \alpha, \beta, \gamma, \delta},\]
then\FA{q-F35-2-4}
\[x\binom{\alpha\beta\gamma\delta}{\alpha\beta\gamma\delta} = (x_{\alpha\gamma}x_{\delta\beta} + x_{\alpha\delta}x_{\beta\gamma} - x_{\alpha\beta}x_{\gamma\delta})^2 - 4x_{\alpha\gamma}x_{\alpha\delta}x_{\beta\gamma}x_{\beta\delta}, \tag{4.}\]
and this can be identically zero only if two of the linear functions \(x_{\varkappa\lambda}\) agree up to a constant factor, or if one of them vanishes identically. Since this contradicts our hypotheses, the rank of the system \Go{en-q-F35-2-3}{(3.)} is equal to four. So all determinants of order five in it vanish, and consequently (cf. this Journal, vol. 82, p. 240, Theorem I.), since the system is symmetric,\FA{q-F35-2-5}
\[x\binom{\alpha\beta\gamma\delta}{\alpha\beta\gamma\delta}x\binom{\alpha'\beta'\gamma'\delta'}{\alpha'\beta'\gamma'\delta'} = \left[x\binom{\alpha'\beta'\gamma'\delta'}{\alpha\beta\gamma\delta}\right]^2. \tag{5.}\]
Hence not only the principal minors of order four in the system \Go{en-q-F35-2-3}{(3.)}, as shown above, but also the non-principal ones are all different from zero.

If \(\xi\), \(\eta\), \(\zeta\), \(\tau\) are four arbitrary indices, and likewise \(\xi'\), \(\eta'\), \(\zeta'\), \(\tau'\), and if furthermore \(\alpha\beta\gamma\delta\varkappa\lambda\mu\nu\) and \(\alpha'\beta'\gamma'\delta'\varkappa'\lambda'\mu'\nu'\) are two even permutations of the eight indices \(0,\penalty300  1,\penalty300  \ldots 7\), then (cf. this Journal, vol. 82, p. 237) from the equations
\[\sum\limits_\sigma x_{\varrho\sigma}y_{\varrho'\sigma} = 0 \qquad \binom{\varrho = \xi, \eta, \zeta, \tau}{\varrho' = \xi', \eta', \zeta', \tau'}\]
follows the relation\FA{q-F35-2-6}
\[x\binom{\alpha\beta\gamma\delta}{\xi\eta\zeta\tau}y\binom{\alpha'\beta'\gamma'\delta'}{\xi'\eta'\zeta'\tau'} = x\binom{\varkappa'\lambda'\mu'\nu'}{\xi\eta\zeta\tau}y\binom{\varkappa\lambda\mu\nu}{\xi'\eta'\zeta'\tau'}. \tag{6.}\]
\NFolio{F35}{144}In particular,
\[\left[x\binom{\alpha\beta\gamma\delta}{\xi\eta\zeta\tau}\right]^2 = \left[x\binom{\varkappa\lambda\mu\nu}{\xi\eta\zeta\tau}\right]^2\]
and consequently\FA{q-F35-2-7}
\[x\binom{\alpha\beta\gamma\delta}{\xi\eta\zeta\tau} = \varepsilon x\binom{\varkappa\lambda\mu\nu}{\xi\eta\zeta\tau}, \tag{7.}\]
where \(\varepsilon^2 = 1\). By equation \Go{en-q-F35-2-6}{(6.)}, the sign \(\varepsilon\) defined in this way is independent of \(\xi\), \(\eta\), \(\zeta\), \(\tau\), and independent of which even permutation of \(0,\penalty300  1,\penalty300  \ldots 7\) is chosen for \(\alpha\beta\gamma\delta\varkappa\lambda\mu\nu\). To the relations \Go{en-q-F35-2-2}{(2.)} I now add the further restriction that\FA{q-F35-2-8}
\[\varepsilon = +1\tag{8.}\]
is to hold.

By formula \Go{en-q-F35-2-6}{(6.)} the ratios of the determinants of order four of the system \Go{en-q-F35-2-3}{(3.)} are independent of \(x\). By equation \Go{en-q-F35-2-5}{(5.)} we therefore have\FA{q-F35-2-9}
\[x\binom{\alpha'\beta'\gamma'\delta'}{\alpha\beta\gamma\delta} = f_{\alpha\beta\gamma\delta}f_{\alpha'\beta'\gamma'\delta'}F(x), \tag{9.}\]
where \(F(x)\) is a function of degree four in \(x\). The constant \(f_{\alpha\beta\gamma\delta}\) defined by this equation is different from zero when the indices \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are different, changes its sign when two of the indices are interchanged, and vanishes when two of the indices are equal to each other. These constants are defined exactly only up to a common factor, which I leave undetermined. Once it is fixed, \(F(x)\) is completely defined by the equations \Go{en-q-F35-2-9}{(9.)}. In particular,\FA{q-F35-2-10}
\[f_{\alpha\beta\gamma\delta}^2F(x) = N(\sqrt{x_{\alpha\beta}x_{\gamma\delta}} + \sqrt{x_{\alpha\gamma}x_{\delta\beta}} + \sqrt{x_{\alpha\delta}x_{\beta\gamma}}), \tag{10.}\]
and consequently the lines \(a_{\alpha\beta}\) are the 28 bitangents of the curve of order four \(F = 0\). By equation \Go{en-q-F35-2-7}{(7.)} we have furthermore\FA{q-F35-2-11}
\[f_{\varkappa\lambda\mu\nu} = \varepsilon f_{\alpha\beta\gamma\delta}, \tag{11.}\]
where \(\varepsilon = +1\) or \(-1\) according as \(\alpha\beta\gamma\delta\varkappa\lambda\mu\nu\) is an even or an odd permutation of the indices \(0,\penalty300  1,\penalty300  \ldots 7\).

If \(\lambda\) is a variable index and \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) are fixed indices, then the determinant
\[x\binom{\alpha'\beta'\gamma'\lambda}{\alpha\beta\gamma\lambda} = f_{\alpha\beta\gamma\lambda}f_{\alpha'\beta'\gamma'\lambda}F(x)\]
is a linear combination of the products \(x_{\alpha\lambda}x_{\alpha'\lambda}\), \(x_{\alpha\lambda}x_{\beta'\lambda}\) and so on. From the equation\FA{q-F35-2-12}
\[\sum\limits_\lambda x_{\alpha\lambda}x_{\beta\lambda} = 0\tag{12.}\]
\NFolio{F35}{145}it therefore follows that\FA{q-F35-2-13}
\[\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}f_{\alpha'\beta'\gamma'\lambda} = 0. \tag{13.}\]
If \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\), \(\varrho\) are the five indices different from \(\alpha'\), \(\beta'\), \(\gamma'\), then with the help of formula \Go{en-q-F35-2-11}{(11.)} this equation can be brought into the form\FA{q-F35-2-14}
\[f_{\alpha\beta\gamma\varkappa}f_{\lambda\mu\nu\varrho} + f_{\alpha\beta\gamma\lambda}f_{\mu\nu\varrho\varkappa} + f_{\alpha\beta\gamma\mu}f_{\nu\varrho\varkappa\lambda} + f_{\alpha\beta\gamma\nu}f_{\varrho\varkappa\lambda\mu} + f_{\alpha\beta\gamma\varrho}f_{\varkappa\lambda\mu\nu} = 0. \tag{14.}\]
But these equations show that eight linear functions \Go{en-q-F35-1-1}{(1.)} \Go{en-F35-s1}{§ 1} can be determined in such a way that \(f_{\alpha\beta\gamma\delta}\) becomes equal to the determinant \Go{en-q-F35-1-2}{(2.)} \Go{en-F35-s1}{§ 1}. By a well-known theorem on determinants we can set, for example,
\[f_{0123}^{\frac{3}{4}}a_\lambda^{(\alpha)} = f_{\lambda\beta\gamma\delta} \qquad (\lambda = 0, 1, \ldots 7)\]
where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) is any even permutation of 0, 1, 2, 3, and so in particular
\[a_\alpha^{(\alpha)} = f_{0123}^{\frac{1}{4}}, \quad a_\beta^{(\alpha)} = 0.\]
This representation shows that the 35 ratios \(f_{\varkappa\lambda\mu\nu} : f_{0123}\) can be expressed rationally by the 16 ratios \(f_{\lambda\beta\gamma\delta} : f_{0123}\) \((\lambda = 4,\penalty300  5,\penalty300  6,\penalty300  7)\). By equation \Go{en-q-F35-2-13}{(13.)}, however, these (multiplied by \(i\)) form the coefficients of an orthogonal substitution, and can therefore be expressed rationally by six parameters with the help of \emph{Cayley}'s formulas. But instead of introducing six such independent constants (cf. \emph{Riemann}, Zur Theorie der \emph{Abel}schen Functionen für den Fall \(p = 3\) \textup{[On the Theory of Abelian Functions for the Case \(p = 3\)]}; Ges. Werke p. 472), it is more advantageous to keep the ratios of all the 36 (or rather 72) quantities \(f_{\alpha\beta\gamma\delta}\) as (irrational) invariants of the form \(F(x)\) \Fn{If \(\alpha\beta\gamma\varkappa\lambda\mu\nu\) is an even permutation of the seven indices \(1,\penalty300  2,\penalty300  \ldots 7\), and if we denote \(f_{\varkappa\lambda\mu\nu} = f_{0\alpha\beta\gamma}\) by \(f_{\alpha\beta\gamma}\), we obtain the quantities whose ratios Mr. \emph{Schottky} (Abriss einer Theorie der \emph{Abel}schen Functionen von drei Variabeln \textup{[Outline of a Theory of Abelian Functions of Three Variables]} \Go{en-F35-s8}{§ 8}, p. 30) has used as invariants of \(F(x)\).}.

By formula \Go{en-q-F35-2-13}{(13.)} we have
\[\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}z_\lambda = 0, \tag{15.}\]
if \(z_{\alpha'} = z_{\beta'} = z_{\gamma'} = 0\) and \(\alpha'\), \(\beta'\), \(\gamma'\) are any three of the eight indices, and consequently this equation holds identically (cf. D. \Go{en-F32-s3}{§ 3}, \Go{en-q-F32-3-17}{(17.)}). If, therefore, \(t^0\), \(t'\), \(t''\), \(t'''\) are the coordinates of an arbitrary point \(t\), and \(z_\lambda\) becomes \(t_\lambda\) when \(z\) is replaced by \(t\), then from this relation we get in the same way the equation \(\sum z_\lambda t_\lambda = 0\), and consequently, if \(g(u)\) is an arbitrary quadratic function, we also have\FA{q-F35-2-16}
\[\sum g(a_\lambda) = 0. \tag{16.}\]
\NFolio{F35}{146}With the help of this relation the following theorem can now be proved: If we set\FA{q-F35-2-17}
\[f = f_{0246}f_{0257}f_{0347}f_{0356} - f_{0357}f_{0346}f_{0256}f_{0247}, \tag{17.}\]
then in general also\FA{q-F35-2-18}
\[\varepsilon f = f_{\varkappa\alpha\beta\gamma}f_{\varkappa\alpha\beta'\gamma'}f_{\varkappa\alpha'\beta\gamma'}f_{\varkappa\alpha'\beta'\gamma} - f_{\varkappa\alpha'\beta'\gamma'}f_{\varkappa\alpha'\beta\gamma}f_{\varkappa\alpha\beta'\gamma}f_{\varkappa\alpha\beta\gamma'}, \tag{18.}\]
where \(\varepsilon = +1\) or \(-1\) according as \(\varkappa\varkappa'\alpha\alpha'\beta\beta'\gamma\gamma'\) is an even or an odd permutation of \(0,\penalty300  1,\penalty300  \ldots 7\). To see this, it is enough to show that the expression \Go{en-q-F35-2-18}{(18.)} changes its sign when the index \(\varkappa'\) is interchanged with any one of the seven remaining indices. If we apply formula \Go{en-q-F35-2-11}{(11.)} to each quantity \(f_{\varkappa\lambda\mu\nu}\) that occurs in the expression \Go{en-q-F35-2-17}{(17.)}, we find
\[f = f_{1357}f_{1346}f_{1256}f_{1247} - f_{1246}f_{1257}f_{1347}f_{1356}.\]
Accordingly the expression \Go{en-q-F35-2-17}{(17.)} changes its sign when 0 is interchanged with 1, and so does the expression \Go{en-q-F35-2-18}{(18.)} when \(\varkappa\) is interchanged with \(\varkappa'\). If, furthermore, we replace \(a_\alpha\) by \(u\) in this expression, we obtain the quadratic function
\[\begin{aligned} g(u) = {} & (a_\varkappa, u, a_\beta, a_\gamma)(a_\varkappa, u, a_{\beta'}, a_{\gamma'})f_{\varkappa\alpha'\beta\gamma'}f_{\varkappa\alpha'\beta'\gamma} \\ & - f_{\varkappa\alpha'\beta'\gamma'}f_{\varkappa\alpha'\beta\gamma}(a_\varkappa, u, a_{\beta'}, a_\gamma)(a_\varkappa, u, a_\beta, a_{\gamma'}), \end{aligned}\]
which vanishes for \(u = a_\varkappa\), \(a_\beta\), \(a_\gamma\), \(a_{\beta'}\), \(a_{\gamma'}\) and \(a_{\alpha'}\). If we apply formula \Go{en-q-F35-2-16}{(16.)} to it, we get the equation \(g(a_\alpha) + g(a_{\varkappa'}) = 0\), which shows that the expression \Go{en-q-F35-2-18}{(18.)} changes its sign when \(\varkappa'\) is interchanged with \(\alpha\), and so on.

\Head{\SecMark{F35-s3}{§ 3. The linear equations between the functions xαβ}§ 3. The linear equations between the functions \(x_{\alpha\beta}\).}
If \(\lambda\) is a variable index, then the determinant
\[x\binom{\alpha'\beta'\gamma'\delta'}{\beta\gamma\delta\lambda} = f_{\beta\gamma\delta\lambda}f_{\alpha'\beta'\gamma'\delta'}F\]
is a linear combination of \(x_{\alpha'\lambda}\), \(x_{\beta'\lambda}\), \(x_{\gamma'\lambda}\), \(x_{\delta'\lambda}\), and hence by the formulas \Go{en-q-F35-2-12}{(12.)} \Go{en-F35-s2}{§ 2}\FA{q-F35-3-1}
\[\sum\limits_\lambda f_{\beta\gamma\delta\lambda}x_{\alpha\lambda} = 0. \tag{1.}\]
As above, it follows from this that also identically
\[\sum\limits_\lambda x_{\alpha\lambda}z_\lambda = 0.\tag{2.}\]
\NFolio{F35}{147}From these equations I proved in D. \Go{en-F32-s7}{§ 7} that a quadratic function of \(u\)\FA{q-F35-3-3}
\[G(x, u) = \sum\limits_{\mu,\nu} x^{\mu,\nu}u^{(\mu)}u^{(\nu)}, \tag{3.}\]
whose coefficients \(x^{\mu,\nu}\) are linear functions of \(x\), can be determined in such a way that the equations \Go{en-q-F35-1-9}{(9.)} and \Go{en-q-F35-1-10}{(10.)} \Go{en-F35-s1}{§ 1} hold.

If we multiply the equation
\[-x_{\varkappa 6}z_6 - x_{\varkappa 7}z_7 = \sum\limits_\lambda{}_0^5\, x_{\varkappa\lambda}z_\lambda\]
by \(z_\varkappa\) and sum over \(\varkappa\) from 0 to 5, we obtain
\[2x_{67}z_6z_7 = \sum\limits_{\varkappa,\lambda}{}_0^5\, x_{\varkappa\lambda}z_\varkappa z_\lambda, \tag{4.}\]
and from this, by setting \(z_3 = z_4 = z_5 = 0\),
\[f_{3456}f_{3457}x_{67} = f_{3451}f_{3452}x_{12} + f_{3452}f_{3450}x_{20} + f_{3450}f_{3451}x_{01}\tag{5.}\]
or\FA{q-F35-3-6}
\[f_{0126}f_{0127}x_{67} = f_{6701}f_{6702}x_{12} + f_{6712}f_{6710}x_{20} + f_{6720}f_{6721}x_{01}. \tag{6.}\]
In this, interchange 6 with 5 and then eliminate \(x_{12}\). With the help of the formula\FA{q-F35-3-7}
\[f_{\varkappa\lambda\alpha\beta}f_{\varkappa\lambda\gamma\delta} + f_{\varkappa\lambda\alpha\gamma}f_{\varkappa\lambda\delta\beta} + f_{\varkappa\lambda\alpha\delta}f_{\varkappa\lambda\beta\gamma} = 0\tag{7.}\]
contained in equation \Go{en-q-F35-2-14}{(14.)} \Go{en-F35-s2}{§ 2}, we find
\[f_{0671}f_{0672}f_{0125}x_{57} - f_{0571}f_{0572}f_{0126}x_{67} = -f_{0257}f_{0267}f_{1567}x_{01} + f_{0157}f_{0167}f_{2567}x_{02}.\]
If we interchange 2 with 3 and then eliminate \(x_{57}\), we obtain, taking into account the formulas \Go{en-q-F35-2-18}{(18.)} \Go{en-F35-s2}{§ 2} and \Go{en-q-F35-3-7}{(7.)},\FA{q-F35-3-8}
\[-fx_{67} = f_{0234}f_{0235}f_{0267}f_{0367}x_{01} + f_{0314}f_{0315}f_{0367}f_{0167}x_{02} + f_{0124}f_{0125}f_{0167}f_{0267}x_{03}. \tag{8.}\]
From this equation (and the analogous ones) it follows that \(f\) is different from zero. For otherwise the seven lines \(a_{0\lambda}\) would all pass through one point \(P_0\), the seven lines \(a_{1\lambda}\) all through one point \(P_1\), and so on; the line \(a_{\alpha\beta}\) would thus pass through the points \(P_\alpha\) and \(P_\beta\). By hypothesis the eight points \(P_0,\penalty300  P_1,\penalty300  \ldots P_7\) cannot all coincide in one. If only some of them coincided, the 28 lines \(a_{\alpha\beta}\) would not all be different from one another. If they were eight different points, then by equation \Go{en-q-F35-2-10}{(10.)} \Go{en-F35-s2}{§ 2} the curve \(F = 0\) would pass through each of them and have seven different bitangents in each.

If we use the notation introduced in D. \Go{en-F32-s5}{§ 5}, then from this equation it follows that
\[-f[67, 01, 02] = f_{0124}f_{0125}f_{0167}f_{0267}[01, 02, 03],\]
\NFolio{F35}{148}and from equation \Go{en-q-F35-3-6}{(6.)} that
\[-f_{0126}f_{0127}[67, 01, 02] = f_{0167}f_{0267}[12, 20, 01].\]
Hence
\[[12, 20, 01]ff_{0123} = [01, 02, 03](\prod\limits_\lambda{}_3^7 f_{012\lambda}).\]
Interchanging 0 and 1, or 3 and 4, we get from this
\[[10, 12, 13] = -[01, 02, 03], \quad \frac{[01, 02, 03]}{f_{0123}} = \frac{[01, 02, 04]}{f_{0124}}.\]
So if we set
\[[01, 02, 03] = mf_{0123},\]
then \(m\) remains unchanged under every interchange of the indices. From the formulas above we consequently obtain the relations\FA{q-F35-3-9}
\[[\alpha\beta, \alpha\gamma, \alpha\delta] = mf_{\alpha\beta\gamma\delta}, \tag{9.}\]
\[\FA{q-F35-3-10}\mathopen{}f[\beta\gamma, \gamma\alpha, \alpha\beta] = m\prod\limits_\lambda(f_{\alpha\beta\gamma\lambda}), \tag{10.}\]
\[\FA{q-F35-3-11}\mathopen{}f[\alpha\beta, \varkappa\lambda, \varkappa\mu] = -mf_{\varkappa\lambda\alpha\beta}f_{\varkappa\mu\alpha\beta}f_{\varkappa\lambda\mu\varrho}f_{\varkappa\lambda\mu\sigma}f_{\varkappa\lambda\mu\tau}. \tag{11.}\]
In equation \Go{en-q-F35-3-10}{(10.)} \(\lambda\) runs through the five indices different from \(\alpha\), \(\beta\), \(\gamma\); in equation \Go{en-q-F35-3-11}{(11.)} \(\varrho\), \(\sigma\), \(\tau\) are the three indices different from \(\alpha\), \(\beta\), \(\varkappa\), \(\lambda\), \(\mu\). Since the 28 lines \(a_{\alpha\beta}\) do not all pass through one point, \(m\) is different from zero. With the help of these formulas the coefficients can be determined in all the identities that hold between the functions \(x_{\alpha\beta}\).

\Head{\SecMark{F35-s4}{§ 4. The quadratic equations between the functions xαβ. The 63 covariants Gα}§ 4. The quadratic equations between the functions \(x_{\alpha\beta}\). The 63 covariants \(G_\alpha\).}
By equation \Go{en-q-F35-3-8}{(8.)} \Go{en-F35-s3}{§ 3} we have
\[\frac{fx_{12}}{f_{0123}f_{0124}f_{0125}} = \sum\limits_\lambda\frac{f_{126\lambda}f_{127\lambda}x_{0\lambda}}{f_{012\lambda}},\]
where \(\lambda\) runs through all indices for which the denominator \(f_{012\lambda}\) does not vanish. Consequently
\[\begin{gathered} f\left(\frac{x_{02}x_{12}}{f_{0123}f_{0124}f_{0125}} + \frac{x_{03}x_{13}}{f_{0132}f_{0134}f_{0135}} + \frac{x_{04}x_{14}}{f_{0142}f_{0143}f_{0145}} + \frac{x_{05}x_{15}}{f_{0152}f_{0153}f_{0154}}\right) \\ = \sum\limits_\lambda\frac{f_{126\lambda}f_{127\lambda}x_{02}x_{0\lambda}}{f_{012\lambda}} + \sum\limits_\lambda\frac{f_{136\lambda}f_{137\lambda}x_{03}x_{0\lambda}}{f_{013\lambda}} + \cdots. \end{gathered}\]
On the right-hand side \(x_{02}x_{03}\), for example, has the coefficient
\[\frac{f_{1263}f_{1273}}{f_{0123}} + \frac{f_{1362}f_{1372}}{f_{0132}} = 0.\]
\NFolio{F35}{149}Hence the sum under consideration vanishes, and likewise in general\FA{q-F35-4-1}
\[\left\{\begin{gathered} f_{\mu\nu\alpha\beta}f_{\mu\nu\alpha\gamma}f_{\mu\nu\alpha\delta}x_{\varkappa\alpha}x_{\lambda\alpha} + f_{\mu\nu\beta\alpha}f_{\mu\nu\beta\gamma}f_{\mu\nu\beta\delta}x_{\varkappa\beta}x_{\lambda\beta} \\ + f_{\mu\nu\gamma\alpha}f_{\mu\nu\gamma\beta}f_{\mu\nu\gamma\delta}x_{\varkappa\gamma}x_{\lambda\gamma} + f_{\mu\nu\delta\alpha}f_{\mu\nu\delta\beta}f_{\mu\nu\delta\gamma}x_{\varkappa\delta}x_{\lambda\delta} = 0. \end{gathered}\right. \tag{1.}\]
If for brevity we set\FA{q-F35-4-2}
\[f_{\alpha\beta\gamma} = \prod\limits_\lambda f_{\alpha\beta\gamma\lambda}, \tag{2.}\]
then, as I remark in passing, we have more generally\FA{q-F35-4-3}
\[\sum\limits_\mu\frac{x_{\varkappa\mu}x_{\lambda\mu}y_{\varkappa\mu}y_{\lambda\mu}}{f_{\varkappa\lambda\mu}} = 0, \tag{3.}\]
where \(x\) and \(y\) are two arbitrary points.

Accordingly the six quadratic functions\FA{q-F35-4-4}
\[x_{02}x_{12}, \quad x_{03}x_{13}, \quad \ldots \quad x_{07}x_{17}\tag{4.}\]
can all be expressed linearly by 3 among them; in other words, the six line pairs \(x_{0\lambda}x_{1\lambda} = 0\) all belong to the same net of conics. I define the \emph{Jacobian} covariant of such a net by the equation\FA{q-F35-4-5}
\[2mf_{\varkappa\lambda\beta\gamma}f_{\varkappa\lambda\gamma\alpha}f_{\varkappa\lambda\alpha\beta}G_{\varkappa\lambda}(x) = \frac{\partial(x_{\varkappa\alpha}x_{\lambda\alpha}, x_{\varkappa\beta}x_{\lambda\beta}, x_{\varkappa\gamma}x_{\lambda\gamma})}{\partial(x', x'', x''')}. \tag{5.}\]
By the relation \Go{en-q-F35-4-1}{(1.)} this function \(G_{\varkappa\lambda}\) remains unchanged when \(\alpha\), \(\beta\), \(\gamma\) are replaced by any three other indices different from \(\varkappa\), \(\lambda\). Furthermore, it follows from this definition that
\[G_{\lambda\varkappa} = -G_{\varkappa\lambda}.\tag{6.}\]
I therefore set \(G_{\lambda\lambda} = 0\). Working out the functional determinant, we obtain
\[2mf_{\varkappa\lambda\beta\gamma}f_{\varkappa\lambda\gamma\alpha}f_{\varkappa\lambda\alpha\beta}G_{\varkappa\lambda} = |a_{\varkappa\mu}^{(\nu)}x_{\lambda\mu} + a_{\lambda\mu}^{(\nu)}x_{\varkappa\mu}| \qquad \binom{\mu = \alpha, \beta, \gamma}{\nu = 1, 2, 3}.\]
But now
\[\sum\limits_\nu{}_1^3(a_{\varkappa\mu}^{(\nu)}x_{\lambda\mu} - a_{\lambda\mu}^{(\nu)}x_{\varkappa\mu})x^{(\nu)} = x_{\varkappa\mu}x_{\lambda\mu} - x_{\lambda\mu}x_{\varkappa\mu} = 0 \qquad (\mu = \alpha, \beta, \gamma).\]
If we eliminate \(x'\), \(x''\), \(x'''\) from these three equations, we obtain
\[|a_{\varkappa\mu}^{(\nu)}x_{\lambda\mu} - a_{\lambda\mu}^{(\nu)}x_{\varkappa\mu}| = 0.\]
If we add this equation to the preceding one, we find
\[\begin{gathered} mf_{\varkappa\lambda\beta\gamma}f_{\varkappa\lambda\gamma\alpha}f_{\varkappa\lambda\alpha\beta}G_{\varkappa\lambda} = [\lambda\alpha, \lambda\beta, \lambda\gamma]x_{\varkappa\alpha}x_{\varkappa\beta}x_{\varkappa\gamma} + [\lambda\alpha, \varkappa\beta, \varkappa\gamma]x_{\varkappa\alpha}x_{\lambda\beta}x_{\lambda\gamma} \\ + [\varkappa\alpha, \lambda\beta, \varkappa\gamma]x_{\lambda\alpha}x_{\varkappa\beta}x_{\lambda\gamma} + [\varkappa\alpha, \varkappa\beta, \lambda\gamma]x_{\lambda\alpha}x_{\lambda\beta}x_{\varkappa\gamma}\end{gathered}\]
\NFolio{F35}{150}and consequently\FA{q-F35-4-7}
\[\left\{\begin{aligned} & ff_{\varkappa\lambda\beta\gamma}f_{\varkappa\lambda\gamma\alpha}f_{\varkappa\lambda\alpha\beta}G_{\varkappa\lambda}(x) = ff_{\lambda\alpha\beta\gamma}x_{\varkappa\alpha}x_{\varkappa\beta}x_{\varkappa\gamma} \\ & + f_{\varkappa\lambda\gamma\alpha}f_{\varkappa\lambda\alpha\beta}f_{\varkappa\beta\gamma\mu}f_{\varkappa\beta\gamma\nu}f_{\varkappa\beta\gamma\varrho}x_{\varkappa\alpha}x_{\lambda\beta}x_{\lambda\gamma} \\ & + f_{\varkappa\lambda\alpha\beta}f_{\varkappa\lambda\beta\gamma}f_{\varkappa\gamma\alpha\mu}f_{\varkappa\gamma\alpha\nu}f_{\varkappa\gamma\alpha\varrho}x_{\lambda\alpha}x_{\varkappa\beta}x_{\lambda\gamma} \\ & + f_{\varkappa\lambda\beta\gamma}f_{\varkappa\lambda\gamma\alpha}f_{\varkappa\alpha\beta\mu}f_{\varkappa\alpha\beta\nu}f_{\varkappa\alpha\beta\varrho}x_{\lambda\alpha}x_{\lambda\beta}x_{\varkappa\gamma}. \end{aligned}\right. \tag{7.}\]

If \(\alpha\), \(\beta\), \(\gamma\) are the numbers 1, 2, 3, then by formula \Go{en-q-F35-3-6}{(6.)} \Go{en-F35-s3}{§ 3}
\[\frac{f_{0\alpha\beta 4}f_{0\alpha\beta 5}x_{45}}{f_{450\alpha}f_{450\beta}f_{45\alpha\beta}} = \frac{x_{0\alpha}}{f_{0\alpha 45}} - \frac{x_{0\beta}}{f_{0\beta 45}} + \frac{x_{\alpha\beta}}{f_{\alpha\beta 45}}.\]
If we multiply by \(\frac{x_{0\gamma}}{f_{0\gamma 45}}\) and add the three equations obtained in this way, we find
\[\begin{gathered} \frac{x_{01}x_{23}}{f_{0145}f_{2345}} + \frac{x_{02}x_{31}}{f_{0245}f_{3145}} + \frac{x_{03}x_{12}}{f_{0345}f_{1245}} \\ = \frac{x_{45}}{f_{4501}f_{4502}f_{4503}}\left[\frac{f_{0234}f_{0235}x_{01}}{f_{2345}} + \frac{f_{0314}f_{0315}x_{02}}{f_{3145}} + \frac{f_{0124}f_{0125}x_{03}}{f_{1245}}\right]. \end{gathered}\]
By formula \Go{en-q-F35-3-8}{(8.)} \Go{en-F35-s3}{§ 3} the last sum is equal to \(\frac{-fx_{67}}{f_{4523}f_{4531}f_{4512}}\), and consequently\FA{q-F35-4-8}
\[-fx_{45}x_{67} = f_{0245}f_{0267}f_{0345}f_{0367}x_{01}x_{23} + f_{0345}f_{0367}f_{0145}f_{0167}x_{02}x_{31} + f_{0145}f_{0167}f_{0245}f_{0267}x_{03}x_{12}. \tag{8.}\]

More generally, the equation\FA{q-F35-4-9}
\[\left\{\begin{aligned} & \frac{x_{01}x_{23}y_{01}y_{23}}{\Pi f_{014\lambda}f_{234\lambda}} + \frac{x_{02}x_{31}y_{02}y_{31}}{\Pi f_{024\lambda}f_{314\lambda}} + \frac{x_{03}x_{12}y_{03}y_{12}}{\Pi f_{034\lambda}f_{124\lambda}} \\ = {} & \frac{x_{45}x_{67}y_{45}y_{67}}{\Pi f_{450\varkappa}f_{670\varkappa}} + \frac{x_{46}x_{75}y_{46}y_{75}}{\Pi f_{460\varkappa}f_{750\varkappa}} + \frac{x_{47}x_{56}y_{47}y_{56}}{\Pi f_{470\varkappa}f_{560\varkappa}} \end{aligned}\right. \tag{9.}\]
holds, where \(\varkappa\) moves from 1 to 3 and \(\lambda\) from 5 to 7. (Only in appearance are the indices 0 and 4 singled out in the denominators.)

Accordingly, the six line pairs that we obtain by setting each of the six quadratic functions\FA{q-F35-4-10}
\[x_{01}x_{23}, \quad x_{02}x_{31}, \quad x_{03}x_{12}, \quad x_{45}x_{67}, \quad x_{46}x_{75} \quad x_{47}x_{56}\tag{10.}\]
equal to zero in turn all belong to the same net of conics. As is easy to show, a conic of this net
\[px_{01}x_{23} + qx_{02}x_{31} + rx_{03}x_{12} = 0\]
touches the curve \(F = 0\) in four points if
\[\frac{1}{p} + \frac{1}{q} + \frac{1}{r} = 0,\]
\NFolio{F35}{151}and every other conic of the net passes through the eight points of contact of two contact conics.

I define the \emph{Jacobian} covariant of such a net by the equation
\[2mf_{\alpha\beta\gamma\delta}^2G_{\alpha\beta\gamma\delta}(x) = \frac{\partial(x_{\alpha\beta}x_{\gamma\delta}, x_{\alpha\gamma}x_{\delta\beta}, x_{\alpha\delta}x_{\beta\gamma})}{\partial(x', x'', x''')}, \tag{11.}\]
so that \(G_{\alpha\beta\gamma\delta}\) changes its sign when two indices are interchanged, and \(G_{0123}\) can differ from \(G_{4567}\) only by a constant factor (\Go{en-F35-s8}{§ 8}, \Go{en-q-F35-8-2}{(2.)}). If the indices are not all different from one another, the symbol \(G_{\alpha\beta\gamma\delta}\) means zero. Working out the functional determinant, we find in the same way as above
\[\begin{aligned} mf_{\alpha\beta\gamma\delta}^2G_{\alpha\beta\gamma\delta} = {} & [\alpha\beta, \alpha\gamma, \alpha\delta]x_{\gamma\delta}x_{\delta\beta}x_{\beta\gamma} + [\alpha\beta, \delta\beta, \beta\gamma]x_{\gamma\delta}x_{\alpha\gamma}x_{\alpha\delta} \\ & + [\gamma\delta, \alpha\gamma, \beta\gamma]x_{\alpha\beta}x_{\delta\beta}x_{\alpha\delta} + [\gamma\delta, \delta\beta, \alpha\delta]x_{\alpha\beta}x_{\alpha\gamma}x_{\beta\gamma} \\ = {} & [\gamma\delta, \delta\beta, \beta\gamma]x_{\alpha\beta}x_{\alpha\gamma}x_{\alpha\delta} + [\gamma\delta, \alpha\gamma, \alpha\delta]x_{\alpha\beta}x_{\delta\beta}x_{\beta\gamma} \\ & + [\alpha\beta, \delta\beta, \alpha\delta]x_{\gamma\delta}x_{\alpha\gamma}x_{\beta\gamma} + [\alpha\beta, \alpha\gamma, \beta\gamma]x_{\gamma\delta}x_{\delta\beta}x_{\alpha\delta}, \end{aligned}\]
and consequently (cf. \emph{Aronhold}, loc. cit. p. 517)\FA{q-F35-4-12}
\[f_{\alpha\beta\gamma\delta}G_{\alpha\beta\gamma\delta} = x_{\beta\gamma}x_{\gamma\delta}x_{\delta\beta} + x_{\gamma\delta}x_{\delta\alpha}x_{\alpha\gamma} + x_{\delta\alpha}x_{\alpha\beta}x_{\beta\delta} + x_{\alpha\beta}x_{\beta\gamma}x_{\gamma\alpha}\tag{12.}\]
and, if \(\lambda\) runs through the four indices different from \(\alpha\), \(\beta\), \(\gamma\), \(\delta\),\FA{q-F35-4-13}
\[\left\{\begin{aligned} -ff_{\alpha\beta\gamma\delta}G_{\alpha\beta\gamma\delta} = {} & (\Pi f_{\beta\gamma\delta\lambda})x_{\alpha\beta}x_{\alpha\gamma}x_{\alpha\delta} + (\Pi f_{\alpha\gamma\delta\lambda})x_{\beta\alpha}x_{\beta\gamma}x_{\beta\delta} \\ & + (\Pi f_{\alpha\beta\delta\lambda})x_{\gamma\alpha}x_{\gamma\beta}x_{\gamma\delta} + (\Pi f_{\alpha\beta\gamma\lambda})x_{\delta\alpha}x_{\delta\beta}x_{\delta\gamma}. \end{aligned}\right. \tag{13.}\]

The six pairs of bitangents \Go{en-q-F35-4-4}{(4.)} form a \emph{Steiner} group, which I will say belongs to the \emph{characteristic} \([01]\). Likewise the six pairs of bitangents \Go{en-q-F35-4-10}{(10.)} form a \emph{Steiner} group, which belongs to the characteristic \([0123]\), so that the two characteristics \([0123]\) and \([4567]\) are to be taken as meaning the same. In D. \Go{en-F32-s6}{§ 6} I called the three bitangents \(a_{\alpha\beta}\), \(a_{\beta\gamma}\), \(a_{\gamma\delta}\), whose points of contact lie on a conic, \emph{syzygetic}, and likewise the three bitangents \(a_{\varkappa\lambda}\), \(a_{\mu\nu}\), \(a_{\varrho\sigma}\). On the other hand, I called the three bitangents \(a_{\alpha\beta}\), \(a_{\alpha\gamma}\), \(a_{\alpha\delta}\), whose points of contact do not lie on a conic, \emph{azygetic}, and likewise \(a_{\beta\gamma}\), \(a_{\gamma\alpha}\), \(a_{\alpha\beta}\) and \(a_{\alpha\beta}\), \(a_{\varkappa\lambda}\), \(a_{\varkappa\mu}\). Now I will call two different \emph{Steiner} groups \emph{syzygetic} or \emph{azygetic} according as their characteristics have an even or an odd number of indices in common. Azygetic, then, are \([\alpha\beta]\) and \([\alpha\gamma]\), \([\alpha\beta]\) and \([\alpha\varkappa\lambda\mu] = [\beta\gamma\delta\nu]\), \([\alpha\beta\gamma\varkappa]\) and \([\alpha\beta\gamma\lambda]\). Syzygetic, however, are \([\alpha\beta]\) \NFolio{F35}{152}and \([\gamma\delta]\), \([\alpha\beta]\) and \([\alpha\beta\gamma\delta]\), \([\alpha\beta\gamma\delta]\) and \([\alpha\beta\varkappa\lambda]\). Among the 63.31 pairs that can be formed from the 63 \emph{Steiner} groups there are 63.15 pairs of syzygetic groups and 63.16 pairs of azygetic groups (\emph{Steiner}, loc. cit. V.). A \emph{Steiner} group contains twelve bitangents, which fall into six pairs of conjugate lines. Two syzygetic groups have four lines in common; for example, the groups characterized by \([0123]\) and \([0145]\) have in common the four bitangents
\[a_{01}, \quad a_{23}, \quad a_{45}, \quad a_{67}, \tag{14.}\]
of which any three are syzygetic, and of which any two are conjugate in one of the two groups or in the group \([2345]\). Two azygetic groups, however, have six lines in common; for example, the groups characterized by \([0126]\) and \([0127]\) have in common the bitangents
\[a_{12}, \quad a_{20}, \quad a_{01}, \quad a_{45}, \quad a_{53}, \quad a_{34}, \tag{15.}\]
of which any three are azygetic, of which no two are conjugate in either of the two groups, and none of which belongs to the group \([67]\).

\Head{\SecMark{F35-s5}{§ 5. The root functions}§ 5. The root functions.}
If the point \(x\) lies on the curve \(F(x) = 0\), then, as I showed in D. \Go{en-F32-s8}{§ 8}, the signs of the roots
\[\sqrt{x_{\alpha\beta}} \qquad (\alpha, \beta = 0, 1, \ldots 7)\tag{1.}\]
can be chosen in such a way that their system becomes alternating and of rank 2. In what follows, \(\sqrt{abc\ldots}\) is always to be understood as the product \(\sqrt{a}\sqrt{b}\sqrt{c}\ldots\). Then the equations\FA{q-F35-5-2}
\[\sqrt{x_{\beta\alpha}} = -\sqrt{x_{\alpha\beta}}, \quad \sqrt{x_{\alpha\beta}x_{\gamma\delta}} + \sqrt{x_{\alpha\gamma}x_{\delta\beta}} + \sqrt{x_{\alpha\delta}x_{\beta\gamma}} = 0 \tag{2.}\]
hold, from which I derived loc. cit. the further relations\FA{q-F35-5-3}
\[f_{\varkappa\lambda\beta\gamma}\sqrt{x_{\varkappa\alpha}x_{\lambda\alpha}} + f_{\varkappa\lambda\gamma\alpha}\sqrt{x_{\varkappa\beta}x_{\lambda\beta}} + f_{\varkappa\lambda\alpha\beta}\sqrt{x_{\varkappa\gamma}x_{\lambda\gamma}} = 0.\tag{3.}\]

From the formulas \Go{en-q-F35-4-8}{(8.)} \Go{en-F35-s4}{§ 4} and \Go{en-q-F35-2-13}{(13.)} \Go{en-F35-s2}{§ 2} follows the equation
\[\begin{aligned} fx_{45}x_{67} = {} & f_{0245}f_{0267}(f_{0245}f_{0267} + f_{0145}f_{0167})x_{01}x_{23} \\ & + f_{0145}f_{0167}(f_{0145}f_{0167} + f_{0245}f_{0267})x_{02}x_{31} \\ & - f_{0145}f_{0167}f_{0245}f_{0267}x_{03}x_{12}. \end{aligned}\]

\NFolio{F35}{153}But by formula \Go{en-q-F35-5-2}{(2.)}
\[x_{01}x_{23} + x_{02}x_{31} - x_{03}x_{12} = +2\sqrt{x_{01}x_{23}x_{02}x_{13}}\]
and hence\FA{q-F35-5-4}
\[fx_{45}x_{67} = (f_{0145}f_{0167}\sqrt{x_{02}x_{13}} + f_{0245}f_{0267}\sqrt{x_{01}x_{23}})^2. \tag{4.}\]
Accordingly \(\sqrt{f}\) can be expressed rationally by the roots defined above. If we set\FA{q-F35-5-5}
\[\sqrt{f}\sqrt{x_{45}x_{67}} = f_{0145}f_{0167}\sqrt{x_{02}x_{13}} + f_{0245}f_{0267}\sqrt{x_{01}x_{23}}, \tag{5.}\]
then, I claim, we also have in general\FA{q-F35-5-6}
\[\sqrt{f}\sqrt{x_{\varkappa\lambda}x_{\mu\nu}} = f_{\alpha\beta\varkappa\lambda}f_{\alpha\beta\mu\nu}\sqrt{x_{\alpha\gamma}x_{\beta\delta}} + f_{\alpha\gamma\varkappa\lambda}f_{\alpha\gamma\mu\nu}\sqrt{x_{\alpha\beta}x_{\gamma\delta}}. \tag{6.}\]
That the right-hand side of equation \Go{en-q-F35-5-5}{(5.)}, for example, remains unchanged when 2 is interchanged with 3 follows from the equations \Go{en-q-F35-2-13}{(13.)} \Go{en-F35-s2}{§ 2} and \Go{en-q-F35-5-2}{(2.)}. If, furthermore, we interchange 5 with 6 or 5 with 7 in equation \Go{en-q-F35-5-5}{(5.)}, and if the left-hand side then becomes \(\varepsilon'\sqrt{f}\sqrt{x_{46}x_{57}}\) or \(\varepsilon''\sqrt{f}\sqrt{x_{47}x_{65}}\), then by formula \Go{en-q-F35-5-4}{(4.)} \(\varepsilon'\) and \(\varepsilon''\) can only be equal to \(\pm 1\). But if we add the three equations obtained in this way, we find by formula \Go{en-q-F35-3-7}{(7.)} \Go{en-F35-s3}{§ 3}
\[\sqrt{x_{45}x_{67}} + \varepsilon'\sqrt{x_{46}x_{75}} + \varepsilon''\sqrt{x_{47}x_{56}} = 0.\]
By equation \Go{en-q-F35-5-2}{(2.)} we must therefore have
\[\varepsilon' = \varepsilon'' = 1.\]
Finally, by equation \Go{en-q-F35-5-3}{(3.)},
\[\begin{gathered} f_{2540}\sqrt{x_{23}x_{53}} + f_{2503}\sqrt{x_{24}x_{54}} + f_{2534}\sqrt{x_{20}x_{50}} = 0, \\ f_{1540}\sqrt{x_{13}x_{53}} + f_{1503}\sqrt{x_{14}x_{54}} + f_{1534}\sqrt{x_{10}x_{50}} = 0. \end{gathered}\]
If we eliminate \(\sqrt{x_{50}}\) from these, we obtain
\[\begin{gathered} \sqrt{x_{53}}(f_{2540}f_{1534}\sqrt{x_{23}x_{10}} - f_{1540}f_{2534}\sqrt{x_{13}x_{20}}) \\ + \sqrt{x_{54}}(f_{2503}f_{1534}\sqrt{x_{24}x_{10}} - f_{1503}f_{2534}\sqrt{x_{14}x_{20}}) = 0. \end{gathered}\]
With the help of this relation it is easily shown that the sign of \(\sqrt{f}\) in equation \Go{en-q-F35-5-5}{(5.)} also remains unchanged when 3 is interchanged with 4.

In consequence of the relations \Go{en-q-F35-5-3}{(3.)}, as I showed in D. \Go{en-F32-s8}{§ 8} \Go{en-q-F32-8-13}{(13.)}, a plane \(u\) can be determined in such a way that\FA{q-F35-5-7}
\[\sqrt{x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}} = (u, a_\alpha, a_\beta, a_\gamma) = u_{\alpha\beta\gamma}.\tag{7.}\]
Because of the equations \Go{en-q-F35-5-2}{(2.)}, 16 quantities \(p_\lambda\), \(q_\lambda\) \((\lambda = 0,\penalty300  1,\penalty300  \ldots 7)\) \NFolio{F35}{154}can be found that satisfy the conditions\FA{q-F35-5-8}
\[\sqrt{x_{\alpha\beta}} = p_\alpha q_\beta - p_\beta q_\alpha.\tag{8.}\]
Then
\[x_{\alpha\beta} = p_\alpha^2q_\beta^2 - 2p_\alpha q_\alpha q_\beta p_\beta + q_\alpha^2p_\beta^2\]
and hence
\[\begin{vmatrix} x_{\alpha\alpha'} & x_{\alpha\beta'} & x_{\alpha\gamma'} \\ x_{\beta\alpha'} & x_{\beta\beta'} & x_{\beta\gamma'} \\ x_{\gamma\alpha'} & x_{\gamma\beta'} & x_{\gamma\gamma'} \end{vmatrix} = \begin{vmatrix} p_\alpha^2 & p_\alpha q_\alpha & q_\alpha^2 \\ p_\beta^2 & p_\beta q_\beta & q_\beta^2 \\ p_\gamma^2 & p_\gamma q_\gamma & q_\gamma^2 \end{vmatrix} \begin{vmatrix} q_{\alpha'}^2 & -2q_{\alpha'}p_{\alpha'} & p_{\alpha'}^2 \\ q_{\beta'}^2 & -2q_{\beta'}p_{\beta'} & p_{\beta'}^2 \\ q_{\gamma'}^2 & -2q_{\gamma'}p_{\gamma'} & p_{\gamma'}^2 \end{vmatrix}.\]
The first factor is equal to
\[-(p_\beta q_\gamma - p_\gamma q_\beta)(p_\gamma q_\alpha - p_\alpha q_\gamma)(p_\alpha q_\beta - p_\beta q_\alpha).\]
Therefore\FA{q-F35-5-9}
\[\begin{vmatrix} p_\alpha^2 & p_\alpha q_\alpha & q_\alpha^2 \\ p_\beta^2 & p_\beta q_\beta & q_\beta^2 \\ p_\gamma^2 & p_\gamma q_\gamma & q_\gamma^2 \end{vmatrix} = -\sqrt{x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}} = -u_{\alpha\beta\gamma}, \tag{9.}\]
and consequently\FA{q-F35-5-10}
\[x\binom{\alpha'\beta'\gamma'}{\alpha\beta\gamma} = 2\sqrt{x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}x_{\beta'\gamma'}x_{\gamma'\alpha'}x_{\alpha'\beta'}} = 2u_{\alpha\beta\gamma}u_{\alpha'\beta'\gamma'}. \tag{10.}\]

\Head{\SecMark{F35-s6}{§ 6. Hesse's 36 arrangements of the 28 bitangents}§ 6. \emph{Hesse}'s 36 arrangements of the 28 bitangents.}
If we write equation \Go{en-q-F35-3-8}{(8.)} \Go{en-F35-s3}{§ 3} in the form
\[\frac{fx_{67}}{f_{0671}f_{0672}f_{0673}} = \sum\limits_\lambda{}_1^3\,\frac{f_{\lambda 674}f_{\lambda 675}}{f_{067\lambda}}x_{0\lambda}\tag{1.}\]
and use the abbreviation \Go{en-q-F35-4-2}{(2.)} \Go{en-F35-s4}{§ 4}, it shows that
\[\frac{fx_{67}}{f_{067}}(a_0, a_6, a_7, u)(a_0, a_6, a_7, v) = \sum\limits_\lambda{}_1^5\,\frac{x_{0\lambda}(a_\lambda, a_6, a_7, u)(a_\lambda, a_6, a_7, v)}{f_{067\lambda}}\tag{2.}\]
holds for \(u = a_4\), \(v = a_5\), and likewise for \(u = a_\varkappa\), \(v = a_\lambda\), where \(\varkappa\) and \(\lambda\) mean any two different indices from 1 to 7. Consequently this equation is satisfied identically. If we set \(u = v = a_5\), we obtain
\[\frac{fx_{67}f_{0567}}{\prod\limits_\lambda{}_1^4 f_{067\lambda}} = \sum\limits_\lambda{}_1^4\,\frac{f_{567\lambda}^2x_{0\lambda}}{f_{067\lambda}}\]
and in general\FA{q-F35-6-3}
\[\frac{ff_{\alpha\beta\gamma\delta}x_{\gamma\delta}}{\prod\limits_\lambda f_{\alpha\gamma\delta\lambda}} = \sum\limits_\lambda\frac{f_{\beta\gamma\delta\lambda}^2x_{\alpha\lambda}}{f_{\alpha\gamma\delta\lambda}}, \tag{3.}\]
where \(\lambda\) runs through the four indices different from \(\alpha\), \(\beta\), \(\gamma\), \(\delta\).

\NFolio{F35}{155}I now divide the eight indices into two groups of four, namely 0123 and 4567, and set for brevity
\[\left\{\begin{aligned} & f_0 = \prod\limits_\lambda{}_4^7 f_{123\lambda}, \quad f_1 = \prod\limits_\lambda{}_4^7 f_{023\lambda}, \quad f_2 = \prod\limits_\lambda{}_4^7 f_{013\lambda}, \quad f_3 = \prod\limits_\lambda{}_4^7 f_{012\lambda}, \\ & f_4 = \prod\limits_\lambda{}_0^3 f_{567\lambda}, \quad f_5 = \prod\limits_\lambda{}_0^3 f_{467\lambda}, \quad f_6 = \prod\limits_\lambda{}_0^3 f_{457\lambda}, \quad f_7 = \prod\limits_\lambda{}_0^3 f_{456\lambda}, \end{aligned}\right. \tag{4.}\]
so that
\[f_0f_1f_2f_3 = f_4f_5f_6f_7.\tag{5.}\]
Multiply equation \Go{en-q-F35-3-6}{(6.)} \Go{en-F35-s3}{§ 3}, or\FA{q-F35-6-6}
\[-\frac{f_{0123}f_{123\lambda}^2x_{0\lambda}}{f_\lambda} = \frac{x_{23}}{f_{023\lambda}} + \frac{x_{31}}{f_{031\lambda}} + \frac{x_{12}}{f_{012\lambda}} \qquad (\lambda = 4, 5, 6, 7)\tag{6.}\]
by \(f_{123\lambda}^2y_{0\lambda}\) and sum over \(\lambda\) from 4 to 7. Then we obtain
\[-f_{0123}\sum\frac{f_{123\lambda}^4x_{0\lambda}y_{0\lambda}}{f_\lambda} = x_{23}\left(\sum\frac{f_{123\lambda}^2y_{0\lambda}}{f_{023\lambda}}\right) + x_{31}\left(\sum\frac{f_{123\lambda}^2y_{0\lambda}}{f_{031\lambda}}\right) + x_{12}\left(\sum\frac{f_{123\lambda}^2y_{0\lambda}}{f_{012\lambda}}\right).\]

But by formula \Go{en-q-F35-6-3}{(3.)}
\[\sum\frac{f_{123\lambda}^2y_{0\lambda}}{f_{023\lambda}} = f_{0123}\frac{fy_{23}}{f_1},\]
and consequently
\[\frac{fx_{23}y_{23}}{f_1} + \frac{fx_{31}y_{31}}{f_2} + \frac{fx_{12}y_{12}}{f_3} + \sum\limits_\lambda{}_4^7\,\frac{f_{123\lambda}^4x_{0\lambda}y_{0\lambda}}{f_\lambda} = 0. \tag{7.}\]
In the same way we find the equation
\[\sum\limits_\lambda{}_0^3\,\frac{f_{567\lambda}^4x_{4\lambda}y_{4\lambda}}{f_\lambda} + \frac{fx_{67}y_{67}}{f_5} + \frac{fx_{75}y_{75}}{f_6} + \frac{fx_{56}y_{56}}{f_7} = 0. \tag{8.}\]
If, however, we multiply equation \Go{en-q-F35-6-6}{(6.)} by \(f_{023\lambda}^2y_{1\lambda}\) and sum over \(\lambda\) from 4 to 7, we obtain
\[-f_{0123}\sum\frac{f_{123\lambda}^2f_{023\lambda}^2x_{0\lambda}y_{1\lambda}}{f_\lambda} = x_{23}(\sum f_{023\lambda}y_{1\lambda}) + x_{31}\left(\sum\frac{f_{023\lambda}^2y_{1\lambda}}{f_{031\lambda}}\right) + x_{12}\left(\sum\frac{f_{023\lambda}^2y_{1\lambda}}{f_{012\lambda}}\right)\]
and consequently, by \Go{en-q-F35-3-1}{(1.)} \Go{en-F35-s3}{§ 3} and \Go{en-q-F35-6-3}{(3.)},
\[\frac{fx_{31}y_{03}}{f_2} + \frac{fx_{12}y_{20}}{f_3} + \sum\limits_\lambda{}_4^7\,\frac{f_{123\lambda}^2f_{023\lambda}^2x_{0\lambda}y_{1\lambda}}{f_\lambda} = 0. \tag{9.}\]
Likewise we find
\[\sum\limits_\lambda{}_0^3\,\frac{f_{567\lambda}^2f_{467\lambda}^2x_{4\lambda}y_{5\lambda}}{f_\lambda} + \frac{fx_{75}y_{47}}{f_6} + \frac{fx_{56}y_{64}}{f_7} = 0. \tag{10.}\]

From two systems of equations of the form
\[x_\alpha = \sum\limits_\beta c_{\alpha\beta}X_\beta, \quad U_\beta = \sum\limits_\alpha c_{\alpha\beta}u_\alpha\]
\NFolio{F35}{156}it follows, as is well known, that
\[\sum x_\alpha u_\alpha = \sum X_\beta U_\beta.\]
Two such transposed systems are the following:
\[\begin{aligned} -f_{0123}\frac{f_{123\lambda}^2x_{0\lambda}}{f_\lambda} & = \frac{x_{23}}{f_{023\lambda}} + \frac{x_{31}}{f_{031\lambda}} + \frac{x_{12}}{f_{012\lambda}} \qquad (\lambda = 5, 6, 7), \\ -f_{4567}\frac{f_{567\varkappa}^2y_{4\varkappa}}{f_\varkappa} & = \frac{y_{67}}{f_{467\varkappa}} + \frac{y_{75}}{f_{475\varkappa}} + \frac{y_{56}}{f_{456\varkappa}} \qquad (\varkappa = 1, 2, 3). \end{aligned}\]
For we have
\[f_{0235} = -f_{4671}, \quad f_{0315} = -f_{4672} \quad \text{and so on}.\]
Hence it follows from them that
\[\left\{\begin{aligned} & \frac{f_{5671}^2x_{23}y_{41}}{f_1} + \frac{f_{5672}^2x_{31}y_{42}}{f_2} + \frac{f_{5673}^2x_{12}y_{43}}{f_3} \\ + {} & \frac{f_{1235}^2x_{05}y_{67}}{f_5} + \frac{f_{1236}^2x_{06}y_{75}}{f_6} + \frac{f_{1237}^2x_{07}y_{56}}{f_7} = 0. \end{aligned}\right. \tag{11.}\]
So if, with \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) being the numbers 0, 1, 2, 3 and \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\) the numbers 4, 5, 6, 7 in any order, we set\FA{q-F35-6-12}
\[\left\{\begin{aligned} & x_{\alpha\beta}' = \frac{fx_{\gamma\delta}}{\sqrt{f_\alpha f_\beta}}, \quad x_{\varkappa\lambda}' = \frac{fx_{\mu\nu}}{\sqrt{f_\varkappa f_\lambda}}, \\ & x_{\alpha\varkappa}' = \frac{\sqrt{f}f_{\beta\gamma\delta\varkappa}^2x_{\alpha\varkappa}}{\sqrt{f_\alpha f_\varkappa}} = \frac{\sqrt{f}f_{\alpha\lambda\mu\nu}^2x_{\alpha\varkappa}}{\sqrt{f_\alpha f_\varkappa}}, \end{aligned}\right. \tag{12.}\]
then the following identical equations hold:\FA{q-F35-6-13}
\[\sum\limits_\lambda{}_0^7\, x_{\alpha\lambda}'y_{\beta\lambda}' = 0. \tag{13.}\]
Now since above I derived all the relations between the bitangents solely and entirely from the equations \Go{en-q-F35-2-2}{(2.)} \Go{en-F35-s2}{§ 2}, it follows from these identities that the same relations hold between the functions \(x_{\alpha\beta}'\) as between the functions \(x_{\alpha\beta}\). To the system of equations \Go{en-q-F35-2-2}{(2.)} \Go{en-F35-s2}{§ 2} I added above the condition \Go{en-q-F35-2-8}{(8.)} \Go{en-F35-s2}{§ 2}. For the analogous condition to be satisfied for the system of equations \Go{en-q-F35-6-13}{(13.)}, the nine square roots that appear in the formulas \Go{en-q-F35-6-12}{(12.)} must be chosen in such a way that, for example,
\[x'\binom{0123}{0145} = x'\binom{4567}{0145}.\]
If we set \(x_{01} = x_{45} = 0\), this equation reduces to
\[\sqrt{f_4f_5f_6f_7}(x_{02}x_{13} - x_{03}x_{12}) = \sqrt{f_0f_1f_2f_3}(x_{46}x_{57} - x_{47}x_{56}).\]
\NFolio{F35}{157}But from the equation
\[x\binom{0123}{0145} = x\binom{4567}{0145}\]
we obtain, if \(x_{01} = x_{45} = 0\),
\[x_{02}x_{13} - x_{03}x_{12} = x_{46}x_{57} - x_{47}x_{56}.\]
Hence
\[\sqrt{f_0f_1f_2f_3} = \sqrt{f_4f_5f_6f_7}. \tag{14.}\]
I will characterize the arrangement \Go{en-q-F35-2-3}{(3.)} \Go{en-F35-s2}{§ 2} of the 28 bitangents in eight rows and eight columns by the (arbitrarily chosen) symbol \([k]\). To derive from it the new arrangement
\[x_{\alpha\beta}' \qquad (\alpha, \beta = 0, 1, \ldots 7),\tag{15.}\]
I divided the eight indices into two groups of four, 0123 and 4567. I will therefore characterize this arrangement by the symbol \([k0123]\), which I regard as meaning the same as \([k4567]\). In a similar way, to each symbol \([k\alpha\beta\gamma\delta] = [k\varkappa\lambda\mu\nu]\) there corresponds a definite arrangement of the 28 bitangents in eight rows and eight columns. Together with the original one these are 36 arrangements, which were also already given by \emph{Hesse} (this Journal, vol. 49, p. 306). What I have added here to his developments are the constant factors by which the functions \(x_{\alpha\beta}\) must be multiplied so that in the new arrangement they satisfy exactly the same equations as in the original one. If we disregard these factors, the rule by which the others are derived from one of \emph{Hesse}'s arrangements can be brought into the following simple form: Take any \emph{Steiner} group and interchange with each other every two bitangents that are conjugate lines in this group, but leave the remaining 16 bitangents standing unchanged. If we take the group \([0123]\), we obtain from the arrangement \([k]\) the arrangement \([k0123]\). But if we take the group \([01]\), then in the arrangement \([k]\) only the first two rows are interchanged with each other, and the first two columns. This arrangement, then, remains essentially unchanged.

Of the seven bitangents that stand in any line of one of \emph{Hesse}'s arrangements, any three are azygetic. Seven such bitangents I will call an \emph{Aronhold} system. To construct one, take two arbitrary bitangents \(t_1\) and \(t_2\), and then \NFolio{F35}{158}choose for \(t_3\) any one of the 16 that are azygetic with \(t_1\) and \(t_2\), for \(t_4\) any one of the ten that are azygetic with any two of the lines \(t_1\), \(t_2\), \(t_3\), for \(t_5\) any one of the six that are azygetic with any two of the lines \(t_1\), \(t_2\), \(t_3\), \(t_4\). Then there is (cf. \Go{en-F35-s10}{§ 10}) one quite definite bitangent \(t\) that together with \(t_1, \ldots t_5\) touches a conic. It is azygetic with any two of these five lines, but must not be taken for \(t_6\), because otherwise it would not be possible to choose \(t_7\) in accordance with the conditions required. Besides this line \(t\) there are two others, \(t_6\) and \(t_7\), that are azygetic with any two of the lines \(t_1, \ldots t_5\). Together with them they form an \emph{Aronhold} system \Fn{All properties of an arbitrary system of bitangents are determined as soon as one can say of any three of them whether they are syzygetic or azygetic, and in addition of any six (or eight) of them whether or not their points of contact lie on a curve of order three (or four) (cf. this Journal, vol. 89, p. 187). It is surely remarkable that it is just these \emph{essential} properties of the bitangents that \emph{Steiner} treated in his fundamental paper. On this occasion I would like to add one more remark to that paper: whenever a curve of order five passes through the points of contact of ten different bitangents, the points of contact of six among them must lie on a curve of order three and those of the four others on a conic; and more generally, whenever a curve of order \(n\) passes through the points of contact of \(2n\) bitangents, there can also be drawn through them a curve of order \(n\) that breaks up entirely into curves of order two, three and four.}.

The number of these systems is hence
\[\frac{28 \ldotp 27 \ldotp 16 \ldotp 10 \ldotp 6 \ldotp 2 \ldotp 1}{1 \ldotp 2 \ldotp 3 \ldotp 4 \ldotp 5 \ldotp 6 \ldotp 7} = 288.\]
Each of them completely determines seven others that together with it form one of \emph{Hesse}'s arrangements, and hence the number of possible \emph{Hesse} arrangements is \(288 : 8 = 36\). So there are no further arrangements besides those developed above.

\Head{\SecMark{F35-s7}{§ 7. The behavior of the invariants, covariants and root functions in the passage from one of Hesse's arrangements to another}§ 7. The behavior of the invariants, covariants and root functions in the passage from one of \emph{Hesse}'s arrangements to another.}
Let \(f_{\alpha\beta\gamma\delta}'\), \(f'\), \(m'\), \(G_{\alpha\beta}'\), \(G_{\alpha\beta\gamma\delta}'\) be the quantities that are derived from the linear functions \(x_{\alpha\beta}'\) in the same way as the quantities \(f_{\alpha\beta\gamma\delta}\), \(f\), \(m\), \(G_{\alpha\beta}\), \(G_{\alpha\beta\gamma\delta}\) from the functions \(x_{\alpha\beta}\). Then
\[x'\binom{0123}{0123} = f_{0123}'^2F(x),\]
\NFolio{F35}{159}and hence
\[f_{0123}'^2 = f_{0123}^2\frac{f^4}{f_0f_1f_2f_3}.\]
The quantities \(f_{\alpha\beta\gamma\delta}\) were defined exactly only up to a factor common to all of them. But if \(F\) means the same function as before, then the quantities \(f_{\alpha\beta\gamma\delta}'\) are defined exactly up to a sign common to all of them, which can be chosen arbitrarily. I now set
\[f_{0123}' = \frac{f^2}{\sqrt{f_0f_1f_2f_3}}f_{0123}. \tag{1.}\]
I denote the functional determinant \([x_{\varkappa\lambda}',\penalty300  x_{\mu\nu}',\penalty300  x_{\varrho\sigma}']\) by \([\varkappa\lambda,\penalty300  \mu\nu,\penalty300  \varrho\sigma]'\). Then by formula \Go{en-q-F35-3-9}{(9.)} \Go{en-F35-s3}{§ 3}
\[m'f_{0123}' = [01, 02, 03]' = \frac{f^3}{f_0\sqrt{f_0f_1f_2f_3}}[23, 31, 12] = -\frac{mf^2f_{0123}}{\sqrt{f_0f_1f_2f_3}}\]
and consequently
\[m' = -m. \tag{2.}\]
Furthermore,
\[m'f_{0124}' = [01, 02, 04]' = \frac{f^2\sqrt{f}f_{1234}^2}{f_0\sqrt{f_0f_1f_2f_4}}[32, 31, 04] = \frac{mf\sqrt{f}\sqrt{f_4}}{\sqrt{f_0f_1f_2}f_{0124}}\]
and therefore
\[f_{0124}' = -\frac{f\sqrt{f}\sqrt{f_4}}{\sqrt{f_0f_1f_2}f_{0124}}. \tag{3.}\]
Next,
\[m'f_{0145}' = [01, 04, 05]' = \frac{f^2f_{1234}^2f_{1235}^2}{f_0\sqrt{f_0f_1f_4f_5}}[23, 04, 05]\]
and hence
\[f_{0145}' = -\frac{f}{\sqrt{f_0f_1f_4f_5}}f_{0145}f_{0234}f_{0235}f_{1234}f_{1235}. \tag{4.}\]
Finally,
\[\frac{m'}{f'}\Pi f_{012\lambda}' = [12, 20, 01]' = \frac{f^3}{f_0f_1f_2}[30, 31, 32],\]
and consequently
\[f' = \frac{f^4}{f_0f_1f_2f_3}f. \tag{5.}\]
The function \(G_{0123}'\) is the functional determinant of the three functions \(x_{01}'x_{23}'\), \(x_{02}'x_{31}'\), \(x_{03}'x_{12}'\) and can therefore differ from \(G_{0123}\) only by a constant factor. Likewise, apart from a constant factor,
\[G_{0124}' = G_{34}, \quad G_{0145}' = G_{0145}, \quad G_{01}' = G_{01}, \quad G_{45}' = G_{45}, \quad G_{34}' = G_{0124}.\]
\NFolio{F35}{160}I will now compute the constant factors by which the functions \(G_\alpha'\) differ from the functions \(G_\alpha\). By formula \Go{en-q-F35-4-12}{(12.)} \Go{en-F35-s4}{§ 4} we have
\[\begin{aligned} f_{0123}'G_{0123}' & = x_{23}'x_{31}'x_{12}' + x_{02}'x_{03}'x_{23}' + x_{03}'x_{01}'x_{31}' + x_{01}'x_{02}'x_{12}' \\ & = \frac{f^3}{f_0f_1f_2f_3}(f_0x_{01}x_{02}x_{03} + f_1x_{10}x_{12}x_{13} + f_2x_{20}x_{21}x_{23} + f_3x_{30}x_{31}x_{32}), \end{aligned}\]
and so by formula \Go{en-q-F35-4-13}{(13.)} \Go{en-F35-s4}{§ 4}
\[\frac{G_{0123}'}{f_{0123}'} = -\frac{G_{0123}}{f_{0123}}. \tag{6.}\]
Likewise
\[f_{0124}'G_{0124}' = x_{01}'x_{02}'x_{12}' + x_{12}'x_{24}'x_{41}' + x_{02}'x_{04}'x_{24}' + x_{04}'x_{01}'x_{41}'\]
and
\[\begin{gathered} ff_{3412}f_{3420}f_{3401}G_{34} = ff_{4012}x_{30}x_{31}x_{32} + f_{3420}f_{3401}f_{3125}f_{3126}f_{3127}x_{30}x_{41}x_{42} \\ + f_{3401}f_{3412}f_{3205}f_{3206}f_{3207}x_{40}x_{31}x_{42} + f_{3412}f_{3420}f_{3015}f_{3016}f_{3017}x_{40}x_{41}x_{32}, \end{gathered}\]
and consequently (cf. \Go{en-F35-s8}{§ 8}, \Go{en-q-F35-8-6}{(6.)})
\[\frac{G_{0124}'}{f_{0124}'} = G_{34}, \quad \frac{G_{5673}'}{f_{5673}'} = G_{43}. \tag{7.}\]
If in this derivation we interchange the two systems \(x_{\alpha\beta}\) and \(x_{\alpha\beta}'\), we get
\[G_{34}' = \frac{G_{0124}}{f_{0124}}, \quad G_{43}' = \frac{G_{5673}}{f_{5673}}. \tag{8.}\]
If we set up the expressions for \(G_{0145}\) and \(G_{0145}'\) by formula \Go{en-q-F35-4-12}{(12.)} \Go{en-F35-s4}{§ 4} and set \(x_{04} = x_{05} = 0\) in them, we obtain
\[\frac{G_{0145}'}{f_{0145}'} = \frac{G_{0145}}{f_{0145}}. \tag{9.}\]
From equation \Go{en-q-F35-4-5}{(5.)} \Go{en-F35-s4}{§ 4} we find the two formulas
\[G_{01}' = G_{01}, \quad G_{45}' = G_{45}, \tag{10.}\]
the first by setting \(\varkappa,\penalty300  \lambda = 0,\penalty300  1\) and \(\alpha,\penalty300  \beta,\penalty300  \gamma = 5,\penalty300  6,\penalty300  7\), the second by setting \(\varkappa,\penalty300  \lambda = 4,\penalty300  5\) and \(\alpha,\penalty300  \beta,\penalty300  \gamma = 0,\penalty300  1,\penalty300  2\).

Finally, I will also express the root functions \(\sqrt{x_{\alpha\beta}'}\) by the functions \(\sqrt{x_{\alpha\beta}}\). Here, when \(\sqrt{a}\) is defined, I will always understand by \(\sqrt[4]{a}\) one of the two square roots of \(\sqrt{a}\), and by \(\sqrt[4]{ab}\) the product \(\sqrt[4]{a}\sqrt[4]{b}\). The quantity \(\sqrt{f}\) I take in the formulas \Go{en-q-F35-6-12}{(12.)} \NFolio{F35}{161}\Go{en-F35-s6}{§ 6} with the same sign as in equation \Go{en-q-F35-5-6}{(6.)} \Go{en-F35-s5}{§ 5}. If we then set
\[\left\{\begin{aligned} & \sqrt{x_{\alpha\beta}'} = \frac{\sqrt{f}\sqrt{x_{\gamma\delta}}}{\sqrt[4]{f_\alpha f_\beta}}, \quad \sqrt{x_{\varkappa\lambda}'} = \frac{\sqrt{f}\sqrt{x_{\mu\nu}}}{\sqrt[4]{f_\varkappa f_\lambda}}, \\ & \sqrt{x_{\alpha\varkappa}'} = \frac{\sqrt[4]{f}f_{\beta\gamma\delta\varkappa}\sqrt{x_{\alpha\varkappa}}}{\sqrt[4]{f_\alpha f_\varkappa}} = \frac{\sqrt[4]{f}f_{\alpha\lambda\mu\nu}\sqrt{x_{\alpha\varkappa}}}{\sqrt[4]{f_\alpha f_\varkappa}}, \\ & \sqrt{x_{\varkappa\alpha}'} = -\sqrt{x_{\alpha\varkappa}'} = -\frac{\sqrt[4]{f}f_{\lambda\mu\nu\alpha}\sqrt{x_{\varkappa\alpha}}}{\sqrt[4]{f_\varkappa f_\alpha}} = -\frac{\sqrt[4]{f}f_{\varkappa\beta\gamma\delta}\sqrt{x_{\varkappa\alpha}}}{\sqrt[4]{f_\varkappa f_\alpha}}, \end{aligned}\right. \tag{11.}\]
where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) is an even permutation of the numbers 0, 1, 2, 3 and \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\) such a permutation of the numbers 4, 5, 6, 7, it is easy to convince oneself that the relations
\[\sqrt{x_{\alpha\beta}'x_{\gamma\delta}'} + \sqrt{x_{\alpha\gamma}'x_{\delta\beta}'} + \sqrt{x_{\alpha\delta}'x_{\beta\gamma}'} = 0\]
are all satisfied. If, furthermore, we subject the fourth roots that enter into the formulas above to the condition
\[\sqrt[4]{f_0f_1f_2f_3} = \sqrt[4]{f_4f_5f_6f_7}, \tag{12.}\]
then carrying equation \Go{en-q-F35-5-5}{(5.)} \Go{en-F35-s5}{§ 5} over to the new arrangement gives the relation
\[\sqrt{f'} = \frac{f^2}{\sqrt{f_0f_1f_2f_3}}\sqrt{f}. \tag{13.}\]

\Head{\SecMark{F35-s8}{§ 8. Relations between the 63 covariants Gα}§ 8. Relations between the 63 covariants \(G_\alpha\).}
If \(e_{\alpha\alpha} = 1\), and \(e_{\alpha\beta} = 0\) when \(\beta\) is different from \(\alpha\), and if \(r\) is an indeterminate quantity, then by equation \Go{en-q-F35-4-12}{(12.)} \Go{en-F35-s4}{§ 4} \(2f_{\alpha\beta\gamma\delta}G_{\alpha\beta\gamma\delta}\) is the coefficient of \(r\) in the determinant of order four
\[|x_{\varkappa\lambda} + re_{\varkappa\lambda}| \qquad (\varkappa, \lambda = \alpha, \beta, \gamma, \delta).\]

If we set
\[x_{\varkappa\lambda} + re_{\varkappa\lambda} = r_{\varkappa\lambda}, \quad x_{\varkappa\lambda} - re_{\varkappa\lambda} = r_{\varkappa\lambda}',\]
then from formula \Go{en-q-F35-2-12}{(12.)} \Go{en-F35-s2}{§ 2} follows the relation
\[\sum\limits_\lambda r_{\alpha\lambda}r_{\lambda\beta}' = -r^2e_{\alpha\beta}.\]
Therefore the system of the elements \(-r_{\alpha\beta}'r^{-2}\) is the reciprocal of the system \(r_{\alpha\beta}\), and hence every determinant of order five from the system \(r_{\alpha\beta}\) is equal \NFolio{F35}{162}to the complementary determinant of order three from the system \(r_{\alpha\beta}'\), multiplied by \(-r^2\).

Let \(\varkappa\), \(\lambda\) be variable indices that run through the four fixed values \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), and \(\varkappa'\), \(\lambda'\) variable indices that run through the four fixed values \(\alpha'\), \(\beta'\), \(\gamma'\), \(\delta'\). In the determinant of order four
\[R = r\binom{\alpha\beta\gamma\delta}{\alpha\beta\gamma\delta}\]
I denote the minor corresponding to the element \(r_{\varkappa\lambda}\) by \(R_{\varkappa\lambda}\). If we then set
\[r\binom{\alpha\beta\gamma\delta\lambda'}{\alpha\beta\gamma\delta\varkappa'} = -r^2S_{\varkappa'\lambda'},\]
we have
\[-r^2S_{\varkappa'\lambda'} = Rr_{\varkappa'\lambda'} - \sum\limits_{\varkappa,\lambda} R_{\varkappa\lambda}r_{\varkappa\lambda'}r_{\varkappa'\lambda} \qquad (\varkappa', \lambda' = \alpha', \beta', \gamma', \delta')\]
and consequently, by the multiplication theorem for determinants \Fn{The method above, which will be used several more times in what follows, for investigating the relations between the minors of a system of elements is due to Mr. \emph{Kronecker} (this Journal, vol. 72, p. 152 and vol. 99, p. 340). The theorem on determinants on which \emph{Hesse}'s investigations are founded (this Journal, vol. 49, p. 251) is a very special case of Mr. \emph{Kronecker}'s developments.},
\[|Rr_{\varkappa'\lambda'} + r^2S_{\varkappa'\lambda'}| = |R_{\varkappa\lambda}| \cdot |r_{\varkappa\lambda'}|^2.\]
By equation \Go{en-q-F35-2-9}{(9.)} \Go{en-F35-s2}{§ 2}, \(|R_{\varkappa\lambda}| = R^3\) is not divisible by \(r\) (for indeterminate values of \(x\)). So if in the equation obtained we drop the terms divisible by \(r^2\) and then divide it by \(R^3\), we see that
\[|r_{\varkappa\lambda}||r_{\varkappa'\lambda'}| - |r_{\varkappa\lambda'}|^2\]
is divisible by \(r^2\). Now the expansion of \(|r_{\varkappa\lambda}|\) in powers of \(r\) begins with \(f_{\alpha\beta\gamma\delta}^2F + 2f_{\alpha\beta\gamma\delta}G_{\alpha\beta\gamma\delta}r\), and that of \(|r_{\varkappa\lambda'}|\) with \(f_{\alpha\beta\gamma\delta}f_{\alpha'\beta'\gamma'\delta'}F\). Hence the coefficient of \(r^1\) in the latter determinant is\FA{q-F35-8-1}
\[\left[r\binom{\alpha'\beta'\gamma'\delta'}{\alpha\beta\gamma\delta}\right]_{r^1} = f_{\alpha\beta\gamma\delta}G_{\alpha'\beta'\gamma'\delta'}(x) + f_{\alpha'\beta'\gamma'\delta'}G_{\alpha\beta\gamma\delta}(x). \tag{1.}\]
If, for example, \(\alpha'\), \(\beta'\), \(\gamma'\), \(\delta'\) are the four indices different from \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), which I will denote by \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\), then the quantities \(e_{\varkappa\lambda'}\) are all zero, and hence the determinant \Go{en-q-F35-8-1}{(1.)} is independent of \(r\). Consequently
\[f_{\alpha\beta\gamma\delta}G_{\varkappa\lambda\mu\nu} + f_{\varkappa\lambda\mu\nu}G_{\alpha\beta\gamma\delta} = 0\]
\NFolio{F35}{163}or\FA{q-F35-8-2}
\[\frac{G_{\varkappa\lambda\mu\nu}}{f_{\varkappa\lambda\mu\nu}} = -\frac{G_{\alpha\beta\gamma\delta}}{f_{\alpha\beta\gamma\delta}}, \quad G_{\varkappa\lambda\mu\nu} = -\varepsilon G_{\alpha\beta\gamma\delta}, \tag{2.}\]
where \(\varepsilon\) has the same meaning as in equation \Go{en-q-F35-2-11}{(11.)} \Go{en-F35-s2}{§ 2}.

Between the minors of a symmetric system \(r_{\alpha\beta}\) there holds, according to Mr. \emph{Kronecker} (Sitzungsberichte der Berl. Akad. 1882, p. 821), the identical equation
\[r\binom{\alpha\beta\gamma\varkappa}{\lambda\mu\nu\varrho} + r\binom{\alpha\beta\gamma\lambda}{\mu\nu\varrho\varkappa} + r\binom{\alpha\beta\gamma\mu}{\nu\varrho\varkappa\lambda} + r\binom{\alpha\beta\gamma\nu}{\varrho\varkappa\lambda\mu} + r\binom{\alpha\beta\gamma\varrho}{\varkappa\lambda\mu\nu} = 0.\]

If \(\alpha'\beta'\gamma'\varkappa\lambda\mu\nu\varrho\) is an even permutation of the indices \(0,\penalty300  1,\penalty300  \ldots 7\), then the coefficient of \(r^1\) in the determinant \(r\binom{\alpha\beta\gamma\varkappa}{\lambda\mu\nu\varrho}\) is equal to
\[f_{\lambda\mu\nu\varrho}G_{\alpha\beta\gamma\varkappa} + f_{\alpha\beta\gamma\varkappa}G_{\lambda\mu\nu\varrho} = f_{\alpha'\beta'\gamma'\varkappa}G_{\alpha\beta\gamma\varkappa} - f_{\alpha\beta\gamma\varkappa}G_{\alpha'\beta'\gamma'\varkappa}.\]
From that identity we consequently get the relation\FA{q-F35-8-3}
\[\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}G_{\alpha'\beta'\gamma'\lambda}(x) = \sum\limits_\lambda f_{\alpha'\beta'\gamma'\lambda}G_{\alpha\beta\gamma\lambda}(x). \tag{3.}\]
If \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) are six different indices, this equation is a consequence of equation \Go{en-q-F35-8-2}{(2.)}; if only five of these indices are different, it is a linear relation between a certain six of the functions \(G_{\alpha\beta\gamma\delta}\).

If \(\nu\) runs through the indices \(\alpha\), \(\beta\), \(\gamma\) and \(\nu'\) through the indices \(\alpha'\), \(\beta'\), \(\gamma'\), and if in the determinant of order three
\[R = r\binom{\alpha'\beta'\gamma'}{\alpha\beta\gamma},\]
the minor corresponding to the element \(r_{\nu\nu'}\) is equal to \(R_{\nu\nu'}\), then
\[r\binom{\alpha'\beta'\gamma'\lambda}{\alpha\beta\gamma\lambda} = Rr_{\lambda\lambda} - \sum\limits_{\nu,\nu'} R_{\nu\nu'}r_{\nu\lambda}r_{\lambda\nu'}\]
and hence by formula \Go{en-q-F35-8-1}{(1.)}
\[f_{\alpha\beta\gamma\lambda}G_{\alpha'\beta'\gamma'\lambda} + f_{\alpha'\beta'\gamma'\lambda}G_{\alpha\beta\gamma\lambda} = [Rr - \sum\limits_{\nu,\nu'} R_{\nu\nu'}r_{\nu\lambda}r_{\lambda\nu'}]_{r^1}.\]
But now it follows from equation \Go{en-q-F35-2-12}{(12.)} \Go{en-F35-s2}{§ 2} that
\[\sum\limits_\lambda{}_0^7\, r_{\nu\lambda}r_{\lambda\nu'} = 2rr_{\nu\nu'} - r^2e_{\nu\nu'}.\]
Taking the relation \Go{en-q-F35-8-3}{(3.)} into account, we therefore get
\[2\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}G_{\alpha'\beta'\gamma'\lambda} = [8Rr - 2r\sum\limits_{\nu,\nu'} R_{\nu\nu'}r_{\nu\nu'}]_{r^1},\]
and so, because
\[\sum\limits_\nu R_{\nu\nu'}r_{\nu\nu'} = R,\]
we \NFolio{F35}{164}have
\[\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}G_{\alpha'\beta'\gamma'\lambda} = [R]_{r^0}\]
or\FA{q-F35-8-4}
\[x\binom{\alpha'\beta'\gamma'}{\alpha\beta\gamma} = \sum\limits_\lambda f_{\alpha\beta\gamma\lambda}G_{\alpha'\beta'\gamma'\lambda}(x). \tag{4.}\]

If by means of this formula we expand the determinant \(x\binom{\alpha'\beta'\gamma'\delta'}{\alpha\beta\gamma\delta}\) by the elements of the first row, we obtain
\[\begin{aligned} f_{\alpha\beta\gamma\delta}f_{\alpha'\beta'\gamma'\delta'}F = {} & x_{\alpha\alpha'}(\sum\limits_\lambda G_{\lambda\beta\gamma\delta}f_{\lambda\beta'\gamma'\delta'}) - x_{\alpha\beta'}(\sum\limits_\lambda G_{\lambda\beta\gamma\delta}f_{\lambda\alpha'\gamma'\delta'}) \\ & + x_{\alpha\gamma'}(\sum\limits_\lambda G_{\lambda\beta\gamma\delta}f_{\lambda\alpha'\beta'\delta'}) - x_{\alpha\delta'}(\sum\limits_\lambda G_{\lambda\beta\gamma\delta}f_{\lambda\alpha'\beta'\gamma'}), \end{aligned}\]
and so, because by formula \Go{en-q-F35-3-1}{(1.)} \Go{en-F35-s3}{§ 3}
\[f_{\lambda\beta'\gamma'\delta'}x_{\alpha\alpha'} - f_{\lambda\alpha'\gamma'\delta'}x_{\alpha\beta'} + f_{\lambda\alpha'\beta'\delta'}x_{\alpha\gamma'} - f_{\lambda\alpha'\beta'\gamma'}x_{\alpha\delta'} = f_{\alpha'\beta'\gamma'\delta'}x_{\alpha\lambda},\]
we have\FA{q-F35-8-5}
\[\sum\limits_\lambda x_{\alpha\lambda}G_{\lambda\beta\gamma\delta}(x) = f_{\alpha\beta\gamma\delta}F(x), \tag{5.}\]
where \(\alpha\) need not be different from \(\beta\), \(\gamma\), \(\delta\).

Finally, I will also show that\FA{q-F35-8-6}
\[\sum\limits_\lambda G_{\alpha\beta\gamma\lambda}(x)G_{\alpha'\beta'\gamma'\lambda}(x) = F(x)\left[r\binom{\alpha'\beta'\gamma'}{\alpha\beta\gamma}\right]_{r^1}.\tag{6.}\]
For this purpose, regarding \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) as fixed and \(\varkappa\), \(\lambda\) as variable indices, I set
\[\sum\limits_\lambda G_{\varkappa\beta\gamma\lambda}G_{\alpha'\beta'\gamma'\lambda} - F\left[r\binom{\alpha'\beta'\gamma'}{\varkappa\beta\gamma}\right]_{r^1} = V_\varkappa.\]
Now
\[\sum\limits_\varkappa x_{\alpha\varkappa}r_{\varkappa\alpha'} = rx_{\alpha\alpha'}\]
and
\[\sum\limits_\varkappa x_{\alpha\varkappa}G_{\varkappa\beta\gamma\lambda} = f_{\alpha\beta\gamma\lambda}F,\]
and consequently
\[\sum\limits_\varkappa x_{\alpha\varkappa}V_\varkappa = F\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}G_{\alpha'\beta'\gamma'\lambda} - Fx\binom{\alpha'\beta'\gamma'}{\alpha\beta\gamma} = 0.\]
For \(\varkappa = \beta\) or \(\gamma\), \(V_\varkappa\) vanishes identically. Suppose now it has already been proved that \(V_\varkappa = 0\) when \(\varkappa\) is not equal to any of the indices \(\alpha'\), \(\beta'\), \(\gamma'\); then the equation above reduces to
\[x_{\alpha\alpha'}V_{\alpha'} + x_{\alpha\beta'}V_{\beta'} + x_{\alpha\gamma'}V_{\gamma'} = 0,\]
and since this equation holds for every value of \(\alpha\), we also have
\[V_{\alpha'} = V_{\beta'} = V_{\gamma'} = 0.\]
\NFolio{F35}{165}So if equation \Go{en-q-F35-8-6}{(6.)} always holds when exactly \(\varrho\) of the six indices \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) are different, then it also holds when only \(\varrho - 1\) among them are different. But now, if those six indices are all different and \(\mu\), \(\nu\) are the two indices still remaining,
\[G_{\alpha\beta\gamma\mu} = \pm G_{\alpha'\beta'\gamma'\nu} \quad \text{and} \quad G_{\alpha\beta\gamma\nu} = \mp G_{\alpha'\beta'\gamma'\mu}\]
and consequently
\[\sum\limits_\lambda G_{\alpha\beta\gamma\lambda}G_{\alpha'\beta'\gamma'\lambda} = 0.\]
With this, equation \Go{en-q-F35-8-6}{(6.)} is established in general; for example,
\[\left\{\begin{aligned} \sum\limits_\lambda{}_5^7\, G_{012\lambda}(x)G_{034\lambda}(x) & = F(x)(x_{13}x_{24} - x_{14}x_{23}), \\ \sum\limits_\lambda{}_4^7\, G_{012\lambda}(x)G_{013\lambda}(x) & = -F(x)(x_{02}x_{03} + x_{12}x_{13}), \\ \sum\limits_\lambda{}_3^7\, G_{012\lambda}^2(x) & = -F(x)(x_{01}^2 + x_{02}^2 + x_{12}^2). \end{aligned}\right. \tag{7.}\]

Each of the formulas set up here can be brought into many different shapes with the help of the method of transfer developed in \Go{en-F35-s6}{§ 6} and § \Go{en-F35-s7}{7}. From the large number of formulas that arise in this way I single out only the following:

By formula \Go{en-q-F35-8-3}{(3.)} we have
\[\sum\limits_\lambda(f_{123\lambda}'G_{034\lambda}' - f_{034\lambda}'G_{123\lambda}') = 0,\]
so
\[\sum\limits_\lambda f_{012\lambda}(G_{034\lambda} - f_{034\lambda}G_{0\lambda}) = 0\]
and likewise in general\FA{q-F35-8-8}
\[\sum\limits_\lambda(f_{\alpha\beta\gamma\lambda}G_{\alpha\lambda} - G_{\alpha\beta\gamma\lambda})f_{\alpha\beta'\gamma'\lambda} = 0. \tag{8.}\]
Therefore the expression
\[\sum\limits_\lambda(f_{\alpha\beta\gamma\lambda}G_{\alpha\lambda} - G_{\alpha\beta\gamma\lambda})(u, v, a_\alpha, a_\lambda)\]
vanishes for \(u = a_{\beta'}\), \(v = a_{\gamma'}\) if \(\beta'\), \(\gamma'\) are any two of the six indices different from \(\beta\), \(\gamma\), and consequently it vanishes identically. Thus equation \Go{en-q-F35-8-8}{(8.)} holds without any restriction, and hence by formula \Go{en-q-F35-8-4}{(4.)}\FA{q-F35-8-9}
\[x\binom{\alpha\beta'\gamma'}{\alpha\beta\gamma} = \sum\limits_\lambda f_{\alpha\beta\gamma\lambda}f_{\alpha\beta'\gamma'\lambda}G_{\alpha\lambda} = \sum\limits_\lambda f_{\alpha\beta\gamma\lambda}G_{\alpha\beta'\gamma'\lambda} = \sum\limits_\lambda f_{\alpha\beta'\gamma'\lambda}G_{\alpha\beta\gamma\lambda}. \tag{9.}\]

So if we set\FA{q-F35-8-10}
\[\sum\limits_\lambda G_{0\lambda}(x)y_{0\lambda}^2 = 2L_0(x, y), \tag{10.}\]
\NFolio{F35}{166}then by formula \Go{en-q-F35-3-9}{(9.)} \Go{en-F35-s3}{§ 3} the quadratic function \(L_0\) of the variables \(y\) has for \(y_{0\alpha} = y_{0\beta} = 0\) the value
\[\frac{1}{2}m^2\sum\limits_\lambda f_{0\alpha\beta\lambda}^2G_{0\lambda} = m^2x_{0\alpha}x_{0\beta}x_{\alpha\beta},\]
and therefore \(L_0\) is identical, up to a constant factor, with the function that I denoted by \(L\) in D. \Go{en-F32-s2}{§ 2} \Go{en-q-F32-2-9}{(9.)}. If, then, \(x\) is a given point, \(L_\alpha(x, y) = 0\) is the equation of the two lines that meet in \(x\) and together with the seven lines \(a_{\alpha 0}, \ldots a_{\alpha 7}\) form the nine common tangents of two curves of class three. But if \(y\) is a given point, then \(L_\alpha(x, y) = 0\) \((\alpha = 0,\penalty300  1,\penalty300  \ldots 7)\) are the equations of the eight contact curves of order three of the curve \(F = 0\) with the characteristic \([k]\) that have an ordinary double point in \(y\). (Cf. D. p. 281, Note II.)

By formula \Go{en-q-F35-8-5}{(5.)} we have
\[f_{0123}'F = \sum\limits_\lambda x_{0\lambda}'G_{\lambda 123}',\]
so
\[-f_{0123}F = \sum\limits_\lambda x_{0\lambda}G_{0\lambda}f_{\lambda 123}\]
and in general\FA{q-F35-8-11}
\[-f_{\alpha\beta\gamma\delta}F(x) = \sum\limits_\lambda x_{\alpha\lambda}G_{\alpha\lambda}(x)f_{\lambda\beta\gamma\delta}. \tag{11.}\]
Consequently we also have\FA{q-F35-8-12}
\[-z_\alpha F(x) = \sum\limits_\lambda x_{\alpha\lambda}G_{\alpha\lambda}(x)z_\lambda, \tag{12.}\]
and therefore, if we set \(z_\alpha = z_\beta = z_\gamma = 0\):
\[\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}x_{\alpha\lambda}G_{\alpha\lambda}(x) = 0. \tag{13.}\]
So equation \Go{en-q-F35-8-11}{(11.)} also holds when \(\alpha\) is equal to one of the indices \(\beta\), \(\gamma\), \(\delta\).

\Head{\SecMark{F35-s9}{§ 9. The 5040 systems of six bitangents whose points of contact lie on a curve of order three, and which form a Pascal hexagon}§ 9. The 5040 systems of six bitangents whose points of contact lie on a curve of order three, and which form a \emph{Pascal} hexagon.}
If in the determinant \(X = x\binom{\alpha\beta\gamma}{\alpha\beta\gamma}\) the minor corresponding to the element \(x_{\varkappa\lambda}\) is equal to \(X_{\varkappa\lambda}\), and if we set \(F_{\varkappa'\lambda'} = x\binom{\alpha\beta\gamma\lambda'}{\alpha\beta\gamma\varkappa'}\), then
\[F_{\varkappa'\lambda'} = Xx_{\varkappa'\lambda'} - \sum\limits_{\varkappa,\lambda} X_{\varkappa\lambda}x_{\varkappa\lambda'}x_{\varkappa'\lambda}.\]
\NFolio{F35}{167}If we give each of the two indices \(\varkappa'\), \(\lambda'\) the values \(\alpha'\), \(\beta'\), \(\gamma'\), it follows that
\[|Xx_{\varkappa'\lambda'} - F_{\varkappa'\lambda'}| = |X_{\varkappa\lambda}| \ldotp |x_{\varkappa\lambda'}|^2.\]
But now \(F_{\varkappa'\lambda'} = f_{\alpha\beta\gamma\varkappa'}f_{\alpha\beta\gamma\lambda'}F\), and hence
\[|Xx_{\varkappa'\lambda'} - F_{\varkappa'\lambda'}| = \begin{vmatrix} 1 & f_{\alpha\beta\gamma\alpha'}F & f_{\alpha\beta\gamma\beta'}F & f_{\alpha\beta\gamma\gamma'}F \\ f_{\alpha\beta\gamma\alpha'} & Xx_{\alpha'\alpha'} & Xx_{\alpha'\beta'} & Xx_{\alpha'\gamma'} \\ f_{\alpha\beta\gamma\beta'} & Xx_{\beta'\alpha'} & Xx_{\beta'\beta'} & Xx_{\beta'\gamma'} \\ f_{\alpha\beta\gamma\gamma'} & Xx_{\gamma'\alpha'} & Xx_{\gamma'\beta'} & Xx_{\gamma'\gamma'} \end{vmatrix} = X^3|x_{\varkappa'\lambda'}| + X^2FS,\]
where
\[S = \begin{vmatrix} 0 & f_{\alpha\beta\gamma\alpha'} & f_{\alpha\beta\gamma\beta'} & f_{\alpha\beta\gamma\gamma'} \\ f_{\alpha\beta\gamma\alpha'} & 0 & x_{\alpha'\beta'} & x_{\alpha'\gamma'} \\ f_{\alpha\beta\gamma\beta'} & x_{\beta'\alpha'} & 0 & x_{\beta'\gamma'} \\ f_{\alpha\beta\gamma\gamma'} & x_{\gamma'\alpha'} & x_{\gamma'\beta'} & 0\end{vmatrix}\]
or\FA{q-F35-9-1}
\[S(x) = N(\sqrt{f_{\alpha\beta\gamma\alpha'}x_{\beta'\gamma'}} + \sqrt{f_{\alpha\beta\gamma\beta'}x_{\gamma'\alpha'}} + \sqrt{f_{\alpha\beta\gamma\gamma'}x_{\alpha'\beta'}}).\tag{1.}\]
Now since \(|x_{\varkappa\lambda}| = 2x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}\) and \(|X_{\varkappa\lambda}| = X^2\), we get the relation\FA{q-F35-9-2}
\[\left[x\binom{\alpha'\beta'\gamma'}{\alpha\beta\gamma}\right]^2 - 4x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}x_{\beta'\gamma'}x_{\gamma'\alpha'}x_{\alpha'\beta'} = F(x)S(x). \tag{2.}\]
Because of the symmetry of this equation we also have\FA{q-F35-9-3}
\[S(x) = N(\sqrt{f_{\alpha'\beta'\gamma'\alpha}x_{\beta\gamma}} + \sqrt{f_{\alpha'\beta'\gamma'\beta}x_{\gamma\alpha}} + \sqrt{f_{\alpha'\beta'\gamma'\gamma}x_{\alpha\beta}}). \tag{3.}\]
If \(\alpha' = \alpha\), \(\beta' = \beta\), \(\gamma' = \delta\), then \(S = f_{\alpha\beta\gamma\delta}^2x_{\alpha\beta}^2\), and equation \Go{en-q-F35-9-2}{(2.)} is identical with formula \Go{en-q-F35-2-4}{(4.)} \Go{en-F35-s2}{§ 2}.

If only \(\gamma' = \gamma\), we obtain\FA{q-F35-9-4}
\[\left[x\binom{\varkappa\gamma\delta}{\varkappa\alpha\beta}\right]^2 - 4x_{\varkappa\alpha}x_{\varkappa\beta}x_{\varkappa\gamma}x_{\varkappa\delta}x_{\alpha\beta}x_{\gamma\delta} = F(x)(f_{\varkappa\alpha\gamma\delta}x_{\varkappa\beta} - f_{\varkappa\beta\gamma\delta}x_{\varkappa\alpha})^2. \tag{4.}\]
From the formulas \Go{en-q-F35-3-9}{(9.)} and \Go{en-q-F35-3-10}{(10.)} \Go{en-F35-s3}{§ 3} we get
\[f_{\varkappa\alpha\gamma\delta}x_{\varkappa\beta} - f_{\varkappa\beta\gamma\delta}x_{\varkappa\alpha} = f_{\varkappa\delta\alpha\beta}x_{\varkappa\gamma} - f_{\varkappa\gamma\alpha\beta}x_{\varkappa\delta} = \frac{f_{\varkappa\gamma\delta\alpha}f_{\varkappa\gamma\delta\beta}x_{\alpha\beta} - f_{\varkappa\alpha\beta\gamma}f_{\varkappa\alpha\beta\delta}x_{\gamma\delta}}{f_{\alpha\beta\gamma\delta}}. \tag{5.}\]
If we carry these formulas over to others of \emph{Hesse}'s arrangements, we see that not only the three points\FA{q-F35-9-6}
\[(a_{\varkappa\alpha}, a_{\varkappa\beta}), \quad (a_{\varkappa\gamma}, a_{\varkappa\delta}), \quad (a_{\alpha\beta}, a_{\gamma\delta})\tag{6.}\]
lie on a line \(\sqrt{S} = 0\), but also the three points\FA{q-F35-9-7}
\[(a_{\beta\gamma'}, a_{\gamma\beta'}), \quad (a_{\gamma\alpha'}, a_{\alpha\gamma'}), \quad (a_{\alpha\beta'}, a_{\beta\alpha'})\tag{7.}\]
\NFolio{F35}{168}and the three points\FA{q-F35-9-8}
\[(a_{\varkappa\alpha}, a_{\varkappa\beta}), \quad (a_{\lambda\gamma}, a_{\lambda\delta}), \quad (a_{\varkappa\lambda}, a_{\varrho\sigma}). \tag{8.}\]
The 12 points of contact of six such bitangents lie, by \Go{en-q-F35-9-4}{(4.)}, on a curve of degree three. Three such pairs of bitangents are characterized by the fact that any three lines from three different pairs are syzygetic, but any three lines from two pairs are azygetic \Fn{Conversely, in a \emph{Steiner} group any three lines from three different pairs are azygetic, but any three lines from two pairs are syzygetic.}. To determine six such lines, choose four arbitrary bitangents of which any three are azygetic, which is possible in
\[\frac{28 \ldotp 27 \ldotp 16 \ldotp 10}{1 \ldotp 2 \ldotp 3 \ldotp 4} = 5040\]
ways, and divide them into two pairs, which can be done in three ways. If the first pair meets in \(A\) and the other in \(B\), then the line \(AB\) passes through the point of intersection \(C\) of a quite definite third pair. In this way we obtain every line \(ABC\) three times \((BC = CA = AB)\), and hence the number of these lines is 5040. The number of lines of the forms \Go{en-q-F35-9-6}{(6.)}, \Go{en-q-F35-9-7}{(7.)} and \Go{en-q-F35-9-8}{(8.)} is
\[840 + 1680 + 2520 = 5040.\]

\Head{\SecMark{F35-s10}{§ 10. The 1008 systems of six bitangents whose points of contact lie on a curve of order three and which form a Brianchon hexagon}§ 10. The 1008 systems of six bitangents whose points of contact lie on a curve of order three and which form a \emph{Brianchon} hexagon.}
If the six indices in formula \Go{en-q-F35-9-2}{(2.)} \Go{en-F35-s9}{§ 9} are distinct, then \(S = 0\) is, by equations \Go{en-q-F35-9-1}{(1.)} and \Go{en-q-F35-9-3}{(3.)} \Go{en-F35-s9}{§ 9}, the equation of a conic that touches the six bitangents\FA{q-F35-10-1}
\[a_{\beta\gamma}, \quad a_{\gamma\alpha}, \quad a_{\alpha\beta}, \quad a_{\beta'\gamma'}, \quad a_{\gamma'\alpha'}, \quad a_{\alpha'\beta'}.\tag{1.}\]
Any five of them determine the sixth completely. But for those five we can take any five bitangents of which every three are azygetic. Consequently the number of these systems \Fn{That the number of all proper curves of order three which pass through the points of contact of six bitangents is equal to 6048 was found by \emph{Steiner}. But it was \emph{Hesse} who made (this Journal, vol. 55, p. 83) the important remark that these curves fall into two essentially different systems of 5040 and 1008 curves.} is equal to
\[\frac{28 \ldotp 27 \ldotp 16 \ldotp 10 \ldotp 6 \ldotp 1}{1 \ldotp 2 \ldotp 3 \ldotp 4 \ldotp 5 \ldotp 6} = 1008.\]
\NFolio{F35}{169}Let \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\), \(\varkappa\), \(\lambda\) be an even permutation of the eight indices \(0,\penalty300  1,\penalty300  \ldots 7\). Since the six lines \Go{en-q-F35-10-1}{(1.)} are the six bitangents that the two \emph{Steiner} groups \([\alpha\beta\gamma\varkappa]\) and \([\alpha\beta\gamma\lambda]\) have in common, I set in this case \(S = S_{\alpha\beta\gamma\varkappa,\alpha\beta\gamma\lambda} = S_{\alpha\beta\gamma\lambda,\alpha\beta\gamma\varkappa}\) and
\[x\binom{\alpha'\beta'\gamma'}{\alpha\beta\gamma} = G_{\alpha\beta\gamma\varkappa,\alpha\beta\gamma\lambda} = -G_{\alpha\beta\gamma\lambda,\alpha\beta\gamma\varkappa}. \tag{2.}\]
Then\FA{q-F35-10-3}
\[G_{\alpha\beta\gamma\varkappa,\alpha\beta\gamma\lambda}^2(x) - 4x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}x_{\beta'\gamma'}x_{\gamma'\alpha'}x_{\alpha'\beta'} = F(x)S_{\alpha\beta\gamma\varkappa,\alpha\beta\gamma\lambda}(x). \tag{3.}\]
Likewise, as I will explain in more detail below, we have in general, when \([a]\) and \([b]\) are two azygetic group characteristics,\FA{q-F35-10-4}
\[G_{a,b}^2 - 4\Pi(x_{\varkappa\lambda}) = FS_{a,b}, \tag{4.}\]
where \(x_{\varkappa\lambda}\) runs through the six bitangents that are common to the two groups characterized by \([a]\) and \([b]\).

Now by formula \Go{en-q-F35-8-4}{(4.)} \Go{en-F35-s8}{§ 8} we have
\[x\binom{\alpha'\beta'\gamma'}{\alpha\beta\gamma} = f_{\alpha'\beta'\gamma'\varkappa}G_{\alpha\beta\gamma\varkappa} + f_{\alpha'\beta'\gamma'\lambda}G_{\alpha\beta\gamma\lambda},\]
and so\FA{q-F35-10-5}
\[G_{\alpha\beta\gamma\varkappa,\alpha\beta\gamma\lambda} = f_{\alpha\beta\gamma\lambda}G_{\alpha\beta\gamma\varkappa} - f_{\alpha\beta\gamma\varkappa}G_{\alpha\beta\gamma\lambda}. \tag{5.}\]
This formula contains the following remarkable theorem:

\emph{The six bitangents of a curve of degree four that are common to two azygetic Steiner groups touch a conic. Their 18 points of contact with the curve of degree four and with the conic lie on a curve of degree three. This curve also passes through the nine points of intersection of the two Jacobian curves of degree three that belong to the two Steiner groups.}

To the \(63 \ldotp 16 = 1008\) pairs of two azygetic \emph{Steiner} groups there correspond just as many curves of degree three \(G_{a,b} = 0\). Each of the 1008 covariants \(G_{a,b}\) can be composed linearly from two particular ones of the 63 covariants \(G_c\), namely from \(G_a\) and \(G_b\).

In D. \Go{en-F32-s10}{§ 10} I developed another property of the curves \(G_{a,b}\): The six bitangents \Go{en-q-F35-10-1}{(1.)} cannot be completed to an \emph{Aronhold} system by a seventh. But if we leave out any one of them, for example \(a_{\beta'\gamma'}\), then the remaining five form an \emph{Aronhold} system together with \(a_{\alpha'\varkappa}\) and \(a_{\alpha'\lambda}\) (and only with these two). If we now determine all pairs of lines that are harmonic polars with respect \NFolio{F35}{170}to the conic \(S_{\alpha\beta\gamma\varkappa,\alpha\beta\gamma\lambda} = 0\) and at the same time, together with the seven lines\FA{q-F35-10-6}
\[a_{\beta\gamma}, \quad a_{\gamma\alpha}, \quad a_{\alpha\beta}, \quad a_{\alpha'\beta'}, \quad a_{\alpha'\gamma'}, \quad a_{\alpha'\varkappa}, \quad a_{\alpha'\lambda},\tag{6.}\]
form the nine common tangents of two curves of the third class, then the locus of the vertices of these pairs of lines is the curve \(G_{\alpha\beta\gamma\varkappa,\alpha\beta\gamma\lambda} = 0\). Here it makes no difference which of the six bitangents \Go{en-q-F35-10-1}{(1.)} is left out. If it is \(a_{\beta\gamma}\), then\FA{q-F35-10-7}
\[a_{\alpha\beta}, \quad a_{\alpha\gamma}, \quad a_{\alpha\varkappa}, \quad a_{\alpha\lambda}, \quad a_{\beta'\gamma'}, \quad a_{\gamma'\alpha'}, \quad a_{\alpha'\beta'}\tag{7.}\]
form an \emph{Aronhold} system. Accordingly \(G_{\alpha\beta\gamma\varkappa,\alpha\beta\gamma\lambda} = 0\) is also the locus of the vertices of the pairs of lines that form the nine common tangents of two curves of the third class together with the seven lines \Go{en-q-F35-10-7}{(7.)}, and at the same time together with the seven lines \Go{en-q-F35-10-6}{(6.)} (at least a part of this locus). To construct two systems such as \Go{en-q-F35-10-6}{(6.)} and \Go{en-q-F35-10-7}{(7.)}, we can choose at will four bitangents of which every three are azygetic. These can then always be completed to an \emph{Aronhold} system in two ways, and no more.

If we apply formulas \Go{en-q-F35-9-1}{(1.)}, \Go{en-q-F35-9-2}{(2.)}, \Go{en-q-F35-9-3}{(3.)}, \Go{en-F35-s9}{§ 9} and \Go{en-q-F35-10-5}{(5.)} to the determinant \(x'\binom{045}{123}\), we get the equation\FA{q-F35-10-8}
\[(G_{06} - G_{07})^2 - \frac{4}{f}x_{01}x_{02}x_{03}x_{04}x_{05}x_{67} = F \ldotp S_{06,07}. \tag{8.}\]
Here
\[\begin{vmatrix} x_{23} & x_{31} & x_{12} \\ f_{0234}^2x_{41} & f_{0314}^2x_{42} & f_{0124}^2x_{43} \\ f_{0235}^2x_{51} & f_{0315}^2x_{52} & f_{0125}^2x_{53} \end{vmatrix} = ff_{1234}f_{0467}(G_{06} - G_{07})\tag{9.}\]
and
\[S_{06,07} = N(\sqrt{f_{0145}f_{0234}f_{0235}x_{01}} + \sqrt{f_{0245}f_{0314}f_{0315}x_{02}} + \sqrt{f_{0345}f_{0124}f_{0125}x_{03}})\tag{10.}\]
or
\[f_{1234}^2f_{1235}^2S_{06,07} = N(\sqrt{-ff_{0123}x_{67}} + f_{1234}\sqrt{f_{0523}f_{0531}f_{0512}x_{04}} + f_{1235}\sqrt{f_{0423}f_{0431}f_{0412}x_{05}}). \tag{11.}\]
In D. \Go{en-F32-s10}{§ 10}, where I singled out the index 0, I denoted \(S_{06,07}\) for short by \(S_{67}\), and \(G_{06,07}\) by \(R_{67}\). That this function is identical with \(G_{06} - G_{07}\) can be seen most simply, along the path taken there, from equation \Go{en-q-F35-8-10}{(10.)} \Go{en-F35-s8}{§ 8}. But if we apply those formulas to the determinant \(x'\binom{567}{123}\), we get the equation\FA{q-F35-10-12}
\[\frac{f(f_{0123}G_{04} + G_{0123})^2}{f_{1234}^2} - 4x_{01}x_{02}x_{03}x_{45}x_{46}x_{47} = F \ldotp S_{04,0123}. \tag{12.}\]
\NFolio{F35}{171}Here
\[\begin{vmatrix} f_{0235}^2x_{15} & f_{0236}^2x_{16} & f_{0237}^2x_{17} \\ f_{0315}^2x_{25} & f_{0316}^2x_{26} & f_{0317}^2x_{27} \\ f_{0125}^2x_{35} & f_{0126}^2x_{36} & f_{0127}^2x_{37} \end{vmatrix} = \frac{f^2}{f_{0567}}(f_{0123}G_{04} + G_{0123})\tag{13.}\]
and
\[fS_{04,0123} = N(\sqrt{f_{0235}f_{0236}f_{0237}x_{01}} + \sqrt{f_{0315}f_{0316}f_{0317}x_{02}} + \sqrt{f_{0125}f_{0126}f_{0127}x_{03}}). \tag{14.}\]

The number of systems of six bitangents of the kinds that occur in equations \Go{en-q-F35-10-8}{(8.)}, \Go{en-q-F35-10-3}{(3.)} and \Go{en-q-F35-10-12}{(12.)} is \(168 + 280 + 560 = 1008\).

\Head{\SecMark{F35-s11}{§ 11. Relations between the covariants Gα and the root functions}§ 11. Relations between the covariants \(G_\alpha\) and the root functions.}
If \(F = 0\), then equation \Go{en-q-F35-10-4}{(4.)} \Go{en-F35-s10}{§ 10} yields the relation
\[\pm 2\Pi\sqrt{x_{\varkappa\lambda}} = G_{a,b} = G_a - G_b.\]
The signs that occur here are found in the following way.

By formulas \Go{en-q-F35-5-10}{(10.)} \Go{en-F35-s5}{§ 5} and \Go{en-q-F35-8-4}{(4.)} \Go{en-F35-s8}{§ 8} we have\FA{q-F35-11-1}
\[\sum\limits_\lambda f_{\alpha'\beta'\gamma'\lambda}G_{\alpha\beta\gamma\lambda} = 2\sqrt{x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}x_{\beta'\gamma'}x_{\gamma'\alpha'}x_{\alpha'\beta'}}, \tag{1.}\]
and consequently
\[f_{\alpha\beta\gamma\sigma}G_{\alpha\beta\gamma\varrho} - f_{\alpha\beta\gamma\varrho}G_{\alpha\beta\gamma\sigma} = 2\varepsilon\sqrt{x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}x_{\lambda\mu}x_{\mu\varkappa}x_{\varkappa\lambda}}, \tag{2.}\]
where \(\varepsilon = +1\) or \(-1\) according as \(\alpha\beta\gamma\varkappa\lambda\mu\varrho\sigma\) is an even or an odd permutation of the indices \(0,\penalty300  1,\penalty300  \ldots 7\).

By formulas \Go{en-q-F35-5-10}{(10.)} \Go{en-F35-s5}{§ 5} and \Go{en-q-F35-8-9}{(9.)} \Go{en-F35-s8}{§ 8} we have
\[\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}f_{\alpha\beta'\gamma'\lambda}G_{\alpha\lambda} = 2\sqrt{x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}x_{\beta'\gamma'}x_{\gamma'\alpha}x_{\alpha\beta'}}. \tag{3.}\]
Consequently by formula \Go{en-q-F35-2-13}{(13.)} \Go{en-F35-s2}{§ 2} we have
\[f_{0125}f_{0345}(G_{05} - G_{07}) + f_{0126}f_{0346}(G_{06} - G_{07}) = 2\sqrt{x_{01}x_{02}x_{03}x_{04}x_{12}x_{34}}.\]

If we interchange the indices 2 and 3 and then eliminate \(G_{05} - G_{07}\), we get, with the help of the relations \Go{en-q-F35-2-18}{(18.)} \Go{en-F35-s2}{§ 2}, \Go{en-q-F35-3-7}{(7.)} \Go{en-F35-s3}{§ 3} and \Go{en-q-F35-5-6}{(6.)} \Go{en-F35-s5}{§ 5},\FA{q-F35-11-4}
\[\sqrt{f}(G_{06} - G_{07}) = 2\sqrt{x_{01}x_{02}x_{03}x_{04}x_{05}x_{67}}. \tag{4.}\]

From equation \Go{en-q-F35-10-12}{(12.)} \Go{en-F35-s10}{§ 10} it follows that
\[\sqrt{f}(f_{0123}G_{04} + G_{0123}) = 2\varepsilon'f_{1234}\sqrt{x_{01}x_{02}x_{03}x_{45}x_{46}x_{47}},\]
where \(\varepsilon' = \pm 1\). If we interchange 4 with 5 and subtract the new equation from the original one, then formula \Go{en-q-F35-11-4}{(4.)} gives
\[f_{1230}\sqrt{x_{06}x_{07}} + \varepsilon'f_{1234}\sqrt{x_{46}x_{47}} + \varepsilon''f_{1235}\sqrt{x_{56}x_{57}} = 0.\]
\NFolio{F35}{172}By equation \Go{en-q-F35-5-3}{(3.)} \Go{en-F35-s5}{§ 5}, therefore, \(\varepsilon' = \varepsilon'' = +1\), and consequently
\[\sqrt{f}(f_{\varrho\alpha\beta\gamma}G_{\varrho\sigma} + G_{\varrho\alpha\beta\gamma}) = -2f_{\sigma\alpha\beta\gamma}\sqrt{x_{\varrho\alpha}x_{\varrho\beta}x_{\varrho\gamma}x_{\sigma\varkappa}x_{\sigma\lambda}x_{\sigma\mu}}. \tag{5.}\]

But if \(x_{\varkappa\lambda}\) runs through one of the 5040 systems of six bitangents that I examined in \Go{en-F35-s9}{§ 9}, then \(2\Pi\sqrt{x_{\varkappa\lambda}}\) can be composed not from two, but only from three of the functions \(G_a\), and this in three different ways; for example, by formulas \Go{en-q-F35-5-10}{(10.)} \Go{en-F35-s5}{§ 5} and \Go{en-q-F35-8-9}{(9.)} \Go{en-F35-s8}{§ 8} we have
\[2\sqrt{x_{\varkappa\alpha}x_{\varkappa\beta}x_{\varkappa\gamma}x_{\varkappa\delta}x_{\alpha\beta}x_{\gamma\delta}} = \sum\limits_\lambda f_{\varkappa\alpha\beta\lambda}G_{\varkappa\gamma\delta\lambda} = \sum\limits_\lambda f_{\varkappa\gamma\delta\lambda}G_{\varkappa\alpha\beta\lambda} = \sum\limits_\lambda f_{\varkappa\alpha\beta\lambda}f_{\varkappa\gamma\delta\lambda}G_{\varkappa\lambda}. \tag{6.}\]

If we use the notation \Go{en-q-F35-5-7}{(7.)} \Go{en-F35-s5}{§ 5}, then by formula \Go{en-q-F35-2-16}{(16.)} \Go{en-F35-s2}{§ 2} we have
\[\sum\limits_\lambda u_{45\lambda}u_{67\lambda} = 0\]
and therefore (D. \Go{en-F32-s8}{§ 8}, \Go{en-q-F32-8-7}{(7.)})
\[\sum\limits_\lambda\sqrt{x_{\lambda 4}x_{\lambda 5}x_{\lambda 6}x_{\lambda 7}} = 0.\]
If we set
\[\sqrt{f}X_\alpha = 2\prod\limits_\lambda\sqrt{x_{\alpha\lambda}}, \tag{7.}\]
where \(\lambda\) runs through the seven indices different from \(\alpha\), we can bring this equation to the form
\[X_0\sqrt{x_{23}x_{31}x_{12}} + X_1\sqrt{x_{02}x_{03}x_{23}} + X_2\sqrt{x_{03}x_{01}x_{31}} + X_3\sqrt{x_{01}x_{02}x_{12}} = 0\tag{8.}\]
or
\[-X_0u_{123} + X_1u_{023} + X_2u_{031} + X_3u_{012} = 0.\]

Consequently, in the system
\[\begin{array}{ccccc} 0 & u^0 & u' & u'' & u''' \\ X_0 & a_0^0 & a_0' & a_0'' & a_0''' \\ \dots & \dots & \dots & \dots & \dots \\ X_7 & a_7^0 & a_7' & a_7'' & a_7'''\end{array}\]
all determinants of order five that contain the first row vanish, and therefore all determinants of order five whatever. Consequently four quantities \(X^{(\nu)}\) can be determined so that\FA{q-F35-11-9}
\[X_\lambda = \sum\limits_\nu{}_0^3\, a_\lambda^{(\nu)}X^{(\nu)}, \quad \sum\limits_\nu{}_0^3\, u^{(\nu)}X^{(\nu)} = 0.\tag{9.}\]

Now it follows from equation \Go{en-q-F35-11-4}{(4.)} that
\[\sqrt{x_{\beta\gamma}}X_\alpha + \sqrt{x_{\gamma\alpha}}(\sqrt{x_{\alpha\beta}}G_{\alpha\beta}) + \sqrt{x_{\alpha\beta}}(\sqrt{x_{\alpha\gamma}}G_{\alpha\gamma}) = 0,\]
\NFolio{F35}{173}or by formula \Go{en-q-F35-5-8}{(8.)} \Go{en-F35-s5}{§ 5} we have
\[\begin{vmatrix} X_\alpha & \sqrt{x_{\alpha\beta}}G_{\alpha\beta} & \sqrt{x_{\alpha\gamma}}G_{\alpha\gamma} \\ p_\alpha & p_\beta & p_\gamma \\ q_\alpha & q_\beta & q_\gamma \end{vmatrix} = 0.\]
Hence two quantities \(P_\alpha\) and \(Q_\alpha\) can be determined so that the equations
\[X_\alpha = P_\alpha p_\alpha + Q_\alpha q_\alpha, \quad \sqrt{x_{\alpha\beta}}G_{\alpha\beta} = P_\alpha p_\beta + Q_\alpha q_\beta\]
hold, the second for every index \(\beta\) different from \(\alpha\). But since \(\sqrt{x_{\alpha\beta}}G_{\alpha\beta}\) remains unchanged when \(\alpha\) is interchanged with \(\beta\), it follows easily that three quantities \(A\), \(B\), \(C\), independent of the indices \(0,\penalty300  1,\penalty300  \ldots 7\), can be determined so that \(P_\alpha = Ap_\alpha + Bq_\alpha\), \(Q_\alpha = Bp_\alpha + Cq_\alpha\). Therefore
\[X_\alpha = Ap_\alpha^2 + 2Bp_\alpha q_\alpha + Cq_\alpha^2 \quad \text{and} \quad \sqrt{x_{\alpha\beta}}G_{\alpha\beta} = Ap_\alpha p_\beta + B(p_\alpha q_\beta + q_\alpha p_\beta) + Cq_\alpha q_\beta.\]
Now the formulas \Go{en-q-F35-5-8}{(8.)} \Go{en-F35-s5}{§ 5}, by which the quantities \(p_\alpha\), \(q_\alpha\) are defined, remain unchanged when these quantities are replaced by \(ap_\alpha + bq_\alpha\), \(cp_\alpha + dq_\alpha\), where \(ad - bc = 1\). Hence we can choose these quantities so that the equations just developed take the form\FA{q-F35-11-10}
\[X_\alpha = 2\sqrt{G}p_\alpha q_\alpha, \quad \sqrt{x_{\alpha\beta}}G_{\alpha\beta} = \sqrt{G}(p_\alpha q_\beta + q_\alpha p_\beta). \tag{10.}\]
Therefore
\[\frac{G_{\alpha\beta}}{\sqrt{G}} = \frac{p_\alpha q_\beta + q_\alpha p_\beta}{p_\alpha q_\beta - q_\alpha p_\beta}. \tag{11.}\]
From the identity
\[(p_\alpha q_\beta + q_\alpha p_\beta)^2 = (p_\alpha q_\beta - q_\alpha p_\beta)^2 + 4p_\alpha q_\alpha p_\beta q_\beta\]
it follows that
\[G = G_{\alpha\beta}^2 - \frac{X_\alpha X_\beta}{x_{\alpha\beta}}. \tag{12.}\]
Further, we have the identical equation
\[\prod\limits_0\left(\frac{p_0q_\lambda + q_0p_\lambda}{p_0q_\lambda - q_0p_\lambda}\right) + \prod\limits_1\left(\frac{p_1q_\lambda + q_1p_\lambda}{p_1q_\lambda - q_1p_\lambda}\right) + \cdots + \prod\limits_{n-1}\left(\frac{p_{n-1}q_\lambda + q_{n-1}p_\lambda}{p_{n-1}q_\lambda - q_{n-1}p_\lambda}\right) = 0 \text{ or } 1\]
according as \(n\) is even or odd. In the product denoted by \(\prod\limits_\alpha\), \(\lambda\) is to be given all values from 0 to \(n - 1\) with the exception of \(\alpha\). Accordingly
\[G_{\alpha\beta} + G_{\beta\alpha} = 0, \quad G_{\alpha\beta}G_{\alpha\gamma}G_{\alpha\delta} + G_{\beta\alpha}G_{\beta\gamma}G_{\beta\delta} + G_{\gamma\alpha}G_{\gamma\beta}G_{\gamma\delta} + G_{\delta\alpha}G_{\delta\beta}G_{\delta\gamma} = 0, \quad \text{and so on,}\tag{13.}\]
\NFolio{F35}{174}but on the other hand\FA{q-F35-11-14}
\[\left\{\begin{gathered} G_{\alpha\beta}G_{\alpha\gamma} + G_{\beta\alpha}G_{\beta\gamma} + G_{\gamma\alpha}G_{\gamma\beta} = G, \\ G_{\alpha\beta}G_{\alpha\gamma}G_{\alpha\delta}G_{\alpha\varepsilon} + \cdots + G_{\varepsilon\alpha}G_{\varepsilon\beta}G_{\varepsilon\gamma}G_{\varepsilon\delta} = G^2, \quad \text{and so on}.\end{gathered}\right. \tag{14.}\]
If in the equation \(G_{01}G_{02} + G_{10}G_{12} + G_{20}G_{21} = G\) we replace \(x_{\alpha\beta}\) by \(x_{\alpha\beta}'\) according to \Go{en-F35-s6}{§ 6}, we see that \(G' = G\). If we carry out the same transfer in the expression \(G_{01}G_{04} + G_{10}G_{14} + G_{40}G_{41} = G\), we get\FA{q-F35-11-15}
\[G_{\varkappa\alpha\beta\gamma}G_{\lambda\alpha\beta\gamma} + G_{\varkappa\lambda}(f_{\varkappa\alpha\beta\gamma}G_{\lambda\alpha\beta\gamma} - f_{\lambda\alpha\beta\gamma}G_{\varkappa\alpha\beta\gamma}) = f_{\varkappa\alpha\beta\gamma}f_{\lambda\alpha\beta\gamma}G. \tag{15.}\]
That the polynomial \(G\) of degree six determined by formulas \Go{en-q-F35-11-14}{(14.)} and \Go{en-q-F35-11-15}{(15.)} is independent of the indices holds, of course, only under the condition \(F = 0\).

\Head{\SecMark{F35-s12}{§ 12. Relations between the covariants Gα and the differentials of the root functions}§ 12. Relations between the covariants \(G_\alpha\) and the differentials of the root functions.}
If, for an arbitrary point \(x\) and an arbitrary choice of the square roots, we set
\[\begin{aligned} & \sqrt{x_{\varkappa\lambda}x_{\mu\nu}} + \sqrt{x_{\varkappa\mu}x_{\nu\lambda}} + \sqrt{x_{\varkappa\nu}x_{\lambda\mu}} = P, \\ & \sqrt{x_{\varkappa\lambda}x_{\mu\nu}} - \sqrt{x_{\varkappa\mu}x_{\nu\lambda}} - \sqrt{x_{\varkappa\nu}x_{\lambda\mu}} = P', \quad \text{and so on,}\end{aligned}\]
then
\[f_{\varkappa\lambda\mu\nu}^2F = PP'P''P'''\]
and consequently
\[f_{\varkappa\lambda\mu\nu}^2\delta F = P'P''P'''\delta P + PP''P'''\delta P' + \cdots.\]
Now if the point \(x\) lies on the curve \(F = 0\), but the point \(x + \delta x\) does not, then \(P = 0\), \(P' = 2\sqrt{x_{\varkappa\lambda}x_{\mu\nu}}\), etc., and consequently\FA{q-F35-12-1}
\[f_{\varkappa\lambda\mu\nu}^2\delta F = 8\sqrt{x_{\varkappa\lambda}x_{\mu\nu}x_{\varkappa\mu}x_{\nu\lambda}x_{\varkappa\nu}x_{\lambda\mu}}\delta(\sqrt{x_{\varkappa\lambda}x_{\mu\nu}} + \sqrt{x_{\varkappa\mu}x_{\nu\lambda}} + \sqrt{x_{\varkappa\nu}x_{\lambda\mu}}). \tag{1.}\]
Now for an arbitrary point \(x\) we have
\[\frac{1}{4}mf_{\varkappa\lambda\mu\nu}^2G_{\varkappa\lambda\mu\nu} = \sqrt{x_{\varkappa\lambda}x_{\mu\nu}x_{\varkappa\mu}x_{\nu\lambda}x_{\varkappa\nu}x_{\lambda\mu}}\frac{\partial(\sqrt{x_{\varkappa\lambda}x_{\mu\nu}}, \sqrt{x_{\varkappa\mu}x_{\nu\lambda}}, \sqrt{x_{\varkappa\nu}x_{\lambda\mu}})}{\partial(x', x'', x''')}.\]
If we multiply the functional determinant by the determinant \((x,\penalty300  dx,\penalty300  \delta x)\), where \(d\) and \(\delta\) are differentials in different directions, we get
\[\frac{mf_{\varkappa\lambda\mu\nu}^2G_{\varkappa\lambda\mu\nu}(x, dx, \delta x)}{4\sqrt{x_{\varkappa\lambda}x_{\mu\nu}x_{\varkappa\mu}x_{\nu\lambda}x_{\varkappa\nu}x_{\lambda\mu}}} = \begin{vmatrix} \sqrt{x_{\varkappa\lambda}x_{\mu\nu}} & \sqrt{x_{\varkappa\mu}x_{\nu\lambda}} & \sqrt{x_{\varkappa\nu}x_{\lambda\mu}} \\ d\sqrt{x_{\varkappa\lambda}x_{\mu\nu}} & d\sqrt{x_{\varkappa\mu}x_{\nu\lambda}} & d\sqrt{x_{\varkappa\nu}x_{\lambda\mu}} \\ \delta\sqrt{x_{\varkappa\lambda}x_{\mu\nu}} & \delta\sqrt{x_{\varkappa\mu}x_{\nu\lambda}} & \delta\sqrt{x_{\varkappa\nu}x_{\lambda\mu}} \end{vmatrix}.\]

\NFolio{F35}{175}Now let \(x\) be a point on the curve \(F = 0\) and \(x+dx\) the infinitely near point on it. Then the differential
\[\frac{2m(x, dx, \delta x)}{\delta F} = \Delta\tag{2.}\]
is independent of the (arbitrary) quantities \(\delta x'\), \(\delta x''\), \(\delta x'''\). If in the determinant above we then add to the elements of the last column those of the first two, we get by formula \Go{en-q-F35-12-1}{(1.)}\FA{q-F35-12-3}
\[G_{\varkappa\lambda\mu\nu}(x)\Delta = \sqrt{x_{\varkappa\lambda}x_{\mu\nu}}d\sqrt{x_{\varkappa\mu}x_{\nu\lambda}} - \sqrt{x_{\varkappa\mu}x_{\nu\lambda}}d\sqrt{x_{\varkappa\lambda}x_{\mu\nu}}, \tag{3.}\]
for example
\[G'_{1234}(x)\Delta = \sqrt{x'_{12}x'_{34}}d\sqrt{x'_{13}x'_{42}} - \sqrt{x'_{13}x'_{42}}d\sqrt{x'_{12}x'_{34}},\]
and consequently
\[f_{0423}G_{04}\Delta = \sqrt{x_{02}x_{42}}d\sqrt{x_{03}x_{43}} - \sqrt{x_{03}x_{43}}d\sqrt{x_{02}x_{42}}.\]

Likewise we have in general\FA{q-F35-12-4}
\[f_{\alpha\beta\varkappa\lambda}G_{\alpha\beta}\Delta = \sqrt{x_{\alpha\varkappa}x_{\beta\varkappa}}d\sqrt{x_{\alpha\lambda}x_{\beta\lambda}} - \sqrt{x_{\alpha\lambda}x_{\beta\lambda}}d\sqrt{x_{\alpha\varkappa}x_{\beta\varkappa}}. \tag{4.}\]
According to these formulas, the curve of order four is touched at each of its points of intersection with the curve \(G_\alpha = 0\) by a conic that has four-point contact with it there and, besides, simple contact with it at two further points (\emph{Steiner}, loc. cit. IV; \emph{Hesse}, this Journal vol. 49, p. 263).

From equation \Go{en-q-F35-12-4}{(4.)} it follows that
\[f_{\alpha\beta\varkappa\lambda}x_{\alpha\beta}G_{\alpha\beta}\Delta = u_{\alpha\beta\varkappa}du_{\alpha\beta\lambda} - u_{\alpha\beta\lambda}du_{\alpha\beta\varkappa}.\]
But this expression is identically equal to \(f_{\alpha\beta\varkappa\lambda}(u,\penalty300  du,\penalty300  a_\alpha,\penalty300  a_\beta)\), and therefore\FA{q-F35-12-5}
\[x_{\alpha\beta}G_{\alpha\beta}\Delta = (u, du, a_\alpha, a_\beta). \tag{5.}\]

By formula \Go{en-q-F35-11-10}{(10.)} \Go{en-F35-s11}{§ 11} we have\FA{q-F35-12-6}
\[x_{\alpha\beta}G_{\alpha\beta} = \sqrt{G}(p_\alpha^2q_\beta^2 - q_\alpha^2p_\beta^2). \tag{6.}\]
Hence, if we expand the determinant \Go{en-q-F35-5-9}{(9.)} \Go{en-F35-s5}{§ 5} by the elements of the second column, we get
\[X_\alpha x_{\beta\gamma}G_{\beta\gamma} + X_\beta x_{\gamma\alpha}G_{\gamma\alpha} + X_\gamma x_{\alpha\beta}G_{\alpha\beta} = 2G\sqrt{x_{\beta\gamma}x_{\gamma\alpha}x_{\alpha\beta}}\]
and consequently
\[\begin{aligned} &(\sum\limits_\nu a_\alpha^{(\nu)}X^{(\nu)})(u, du, a_\beta, a_\gamma) + (\sum\limits_\nu a_\beta^{(\nu)}X^{(\nu)})(u, du, a_\gamma, a_\alpha) \\ &+ (\sum\limits_\nu a_\gamma^{(\nu)}X^{(\nu)})(u, du, a_\alpha, a_\beta) = 2\Delta\ldotp G(u, a_\alpha, a_\beta, a_\gamma). \end{aligned}\]
\NFolio{F35}{176}But the expression on the left-hand side is identically equal to
\[-(\sum\limits_\nu X^{(\nu)}u^{(\nu)})(du, a_\alpha, a_\beta, a_\gamma) + (\sum\limits_\nu X^{(\nu)}du^{(\nu)})(u, a_\alpha, a_\beta, a_\gamma),\]
and therefore by formula \Go{en-q-F35-11-9}{(9.)} \Go{en-F35-s11}{§ 11} we have\FA{q-F35-12-7}
\[2G\Delta = \sum\limits_\nu X^{(\nu)}du^{(\nu)} = -\sum\limits_\nu u^{(\nu)}dX^{(\nu)}. \tag{7.}\]

By equation \Go{en-q-F35-12-3}{(3.)} we have
\[G_{540\lambda}\Delta = -\sqrt{x_{45}x_{0\lambda}}d\sqrt{x_{05}x_{4\lambda}} + \sqrt{x_{05}x_{4\lambda}}d\sqrt{x_{45}x_{0\lambda}}.\]
If we multiply this equation by \(f_{123\lambda}\) and sum over \(\lambda\) from 0 to 7, we get by formulas \Go{en-q-F35-11-1}{(1.)} \Go{en-F35-s11}{§ 11} and \Go{en-q-F35-5-3}{(3.)} \Go{en-F35-s5}{§ 5}
\[2\sqrt{x_{54}x_{40}x_{05}x_{23}x_{31}x_{12}}\Delta = -\sqrt{x_{45}x_{05}}\sum\limits_\lambda f_{123\lambda}(\sqrt{x_{0\lambda}}d\sqrt{x_{4\lambda}} - \sqrt{x_{4\lambda}}d\sqrt{x_{0\lambda}})\]
or
\[\sqrt{x_{23}x_{31}x_{12}x_{04}}\Delta = \sum\limits_\lambda f_{123\lambda}\sqrt{x_{4\lambda}}d\sqrt{x_{0\lambda}}\]
and in general\FA{q-F35-12-8}
\[\sqrt{x_{\sigma\tau}x_{\tau\varrho}x_{\varrho\sigma}x_{\alpha\beta}}\Delta = \sum\limits_\lambda f_{\lambda\varrho\sigma\tau}\sqrt{x_{\alpha\lambda}}d\sqrt{x_{\beta\lambda}}. \tag{8.}\]
If we replace \(x_{\alpha\beta}\) by \(x'_{\alpha\beta}\), we get
\[f_{0567}\sqrt{x_{01}x_{02}x_{03}x_{04}}\Delta = \sqrt{f}(\sqrt{x_{67}}d\sqrt{x_{05}} + \sqrt{x_{75}}d\sqrt{x_{06}} + \sqrt{x_{56}}d\sqrt{x_{07}})\]
and in general
\[f_{\varkappa\lambda\mu\nu}\sqrt{x_{\varkappa\alpha}x_{\varkappa\beta}x_{\varkappa\gamma}x_{\varkappa\delta}}\Delta = \sqrt{f}(\sqrt{x_{\mu\nu}}d\sqrt{x_{\varkappa\lambda}} + \sqrt{x_{\nu\lambda}}d\sqrt{x_{\varkappa\mu}} + \sqrt{x_{\lambda\mu}}d\sqrt{x_{\varkappa\nu}}). \tag{9.}\]
Multiplying by \(2\sqrt{x_{\varkappa\lambda}x_{\varkappa\mu}x_{\varkappa\nu}}\), we get
\[-f_{\varkappa\lambda\mu\nu}X_\varkappa\Delta = u_{\varkappa\mu\nu}dx_{\varkappa\lambda} + u_{\varkappa\nu\lambda}dx_{\varkappa\mu} + u_{\varkappa\lambda\mu}dx_{\varkappa\nu},\]
and so by \Go{en-q-F35-11-9}{(9.)} \Go{en-F35-s11}{§ 11}, \Go{en-q-F35-1-10}{(10.)} \Go{en-F35-s1}{§ 1} and \Go{en-q-F35-3-3}{(3.)} \Go{en-F35-s3}{§ 3} we have
\[(\sum\limits_\nu a_\varkappa^{(\nu)}X^{(\nu)})\Delta = \sum\limits_{\mu,\nu}u^{(\mu)}a_\varkappa^{(\nu)}dx^{\mu,\nu},\]
and since this equation holds for all values of \(\varkappa\),\FA{q-F35-12-10}
\[\Delta = \frac{\sum\limits_\mu u^{(\mu)}dx^{\mu,\nu}}{X^{(\nu)}} = \frac{-\sum\limits_\mu x^{\mu,\nu}du^{(\mu)}}{X^{(\nu)}} = \frac{G(dx; u, v)}{\sum X^{(\nu)}v^{(\nu)}} = \frac{-G(x; du, v)}{\sum X^{(\nu)}v^{(\nu)}}. \tag{10.}\]
From this \Fn{By formula \Go{en-q-F35-12-10}{(10.)}, \(\Delta\) is identical with the differential that Mr. \emph{Schottky} (loc. cit. § 17, p. 102) denotes by \(R^{-\frac{2}{3}}\Delta\). The quantities \(x'\), \(x''\), \(x'''\) are equal to the products of \(R^{-\frac{1}{3}}\) and the expressions that he calls \(H\), \(\bar{H}\), \(\bar{\bar{H}}\), and \(X_0 = R^{\frac{1}{3}}\).} it follows that
\[(\sum\limits_\nu X^{(\nu)}du^{(\nu)})\Delta = \sum\limits_{\mu,\nu}u^{(\mu)}du^{(\nu)}dx^{\mu,\nu} = -\sum\limits_{\mu,\nu} x^{\mu,\nu}du^{(\mu)}du^{(\nu)},\]
\NFolio{F35}{177}and therefore by \Go{en-q-F35-12-7}{(7.)} we have
\[2G\Delta^2 = \sum\limits_{\mu,\nu}u^{(\mu)}du^{(\nu)}dx^{\mu,\nu}.\]
Now by \Go{en-q-F35-5-10}{(10.)} \Go{en-F35-s5}{§ 5}, in the determinant of order four \(|x^{\mu,\nu}| = F = 0\) the minor corresponding to the element \(x^{\mu,\nu}\) is equal to \(2u^{(\mu)}u^{(\nu)}\). Therefore
\[dF = 2\sum\limits_{\mu,\nu}u^{(\mu)}u^{(\nu)}dx^{\mu,\nu},\]
if \(F = 0\), and
\[d^2F = 4\sum\limits_{\mu,\nu}u^{(\mu)}du^{(\nu)}dx^{\mu,\nu},\]
if also \(dF = 0\). Hence \(8G\Delta^2 = d^2F\) or, because \(F = dF = 0\),
\[-288G\ldotp m^2(x, dx, \delta x)^2 = \begin{vmatrix} 12F & 3dF & 3\delta F \\ 3dF & d^2F & d\delta F \\ 3\delta F & \delta dF & \delta^2F\end{vmatrix}\]
and consequently
\[-288m^2G(x) = \left|\frac{\partial^2F}{\partial x^{(\mu)}\partial x^{(\nu)}}\right| \qquad (\mu, \nu = 1, 2, 3). \tag{11.}\]

By formula \Go{en-q-F35-12-8}{(8.)} we have
\[(u, a_\varrho, a_\sigma, a_\tau)\sqrt{x_{\alpha\beta}}\Delta = \sum\limits_\lambda(a_\lambda, a_\varrho, a_\sigma, a_\tau)\sqrt{x_{\alpha\lambda}}d\sqrt{x_{\beta\lambda}}\]
and therefore also, if \(z\) is an arbitrary point,
\[(\sum\limits_\nu u^{(\nu)}z^{(\nu)})\sqrt{x_{\alpha\beta}}\Delta = \sum\limits_\lambda z_\lambda\sqrt{x_{\alpha\lambda}}d\sqrt{x_{\beta\lambda}}\]
or
\[(\sum\limits_\nu u^{(\nu)}z^{(\nu)})(p_\alpha q_\beta - q_\alpha p_\beta)\Delta = \sum\limits_\lambda z_\lambda(p_\alpha q_\lambda - q_\alpha p_\lambda)(p_\beta dq_\lambda - q_\beta dp_\lambda),\]
because
\[\sum\limits_\lambda z_\lambda g(p_\lambda, q_\lambda) = 0\]
if \(g\) is any quadratic function (D. \Go{en-F32-s8}{§ 8}). If we interchange \(\alpha\) and \(\beta\) and subtract the new equation from the original one, we get
\[(\sum\limits_\nu u^{(\nu)}z^{(\nu)})\Delta = \sum\limits_\lambda z_\lambda q_\lambda dp_\lambda = -\sum\limits_\lambda z_\lambda p_\lambda dq_\lambda. \tag{12.}\]

From equation \Go{en-q-F35-12-7}{(7.)} it follows that
\[-2f_{\alpha\beta\gamma\delta}G\Delta = u_{\beta\gamma\delta}dX_\alpha + u_{\alpha\delta\gamma}dX_\beta + u_{\alpha\beta\delta}dX_\gamma + u_{\alpha\gamma\beta}dX_\delta,\]
and therefore by \Go{en-q-F35-5-9}{(9.)} \Go{en-F35-s5}{§ 5} and \Go{en-q-F35-11-10}{(10.)} \Go{en-F35-s11}{§ 11} we have
\[f_{\alpha\beta\gamma\delta}\sqrt{G}\Delta = |d(p_\lambda q_\lambda), p_\lambda^2, p_\lambda q_\lambda, q_\lambda^2| \qquad (\lambda = \alpha, \beta, \gamma, \delta). \tag{13.}\]
\NFolio{F35}{178}Further, we have identically
\[\begin{gathered} (u, du, a_\alpha, a_\beta)(du, a_\alpha, a_\gamma, a_\delta) + (u, du, a_\alpha, a_\gamma)(du, a_\alpha, a_\delta, a_\beta) \\ + (u, du, a_\alpha, a_\delta)(du, a_\alpha, a_\beta, a_\gamma) = 0\end{gathered}\]
and hence
\[x_{\alpha\beta}G_{\alpha\beta}d\sqrt{x_{\alpha\gamma}x_{\alpha\delta}x_{\gamma\delta}} + x_{\alpha\gamma}G_{\alpha\gamma}d\sqrt{x_{\alpha\delta}x_{\alpha\beta}x_{\delta\beta}} + x_{\alpha\delta}G_{\alpha\delta}d\sqrt{x_{\alpha\beta}x_{\alpha\gamma}x_{\beta\gamma}} = 0.\]
In the same way one shows that also
\[x_{\alpha\beta}G_{\alpha\beta}\sqrt{x_{\alpha\gamma}x_{\alpha\delta}x_{\gamma\delta}} + x_{\alpha\gamma}G_{\alpha\gamma}\sqrt{x_{\alpha\delta}x_{\alpha\beta}x_{\delta\beta}} + x_{\alpha\delta}G_{\alpha\delta}\sqrt{x_{\alpha\beta}x_{\alpha\gamma}x_{\beta\gamma}} = 0\]
or more simply
\[G_{\alpha\beta}\sqrt{x_{\alpha\beta}x_{\gamma\delta}} + G_{\alpha\gamma}\sqrt{x_{\alpha\gamma}x_{\delta\beta}} + G_{\alpha\delta}\sqrt{x_{\alpha\delta}x_{\beta\gamma}} = 0.\tag{14.}\]
Therefore also
\[\sqrt{x_{\alpha\gamma}x_{\alpha\delta}x_{\gamma\delta}}d\left(\frac{x_{\alpha\beta}G_{\alpha\beta}}{\sqrt{G}}\right) + \sqrt{x_{\alpha\delta}x_{\alpha\beta}x_{\delta\beta}}d\left(\frac{x_{\alpha\gamma}G_{\alpha\gamma}}{\sqrt{G}}\right) + \sqrt{x_{\alpha\beta}x_{\alpha\gamma}x_{\beta\gamma}}d\left(\frac{x_{\alpha\delta}G_{\alpha\delta}}{\sqrt{G}}\right) = 0,\]
and so by \Go{en-q-F35-5-9}{(9.)} \Go{en-F35-s5}{§ 5} and \Go{en-q-F35-12-6}{(6.)} we have
\[|p_\alpha^2d(q_\lambda^2) - q_\alpha^2d(p_\lambda^2), p_\lambda^2, p_\lambda q_\lambda, q_\lambda^2| = 0 \qquad (\lambda = \alpha, \beta, \gamma, \delta).\]
Since \(\beta\), \(\gamma\), \(\delta\) may also be put here in place of \(\alpha\), this equation breaks up into the two equations
\[\left\{\begin{aligned} |d(p_\lambda^2), p_\lambda^2, p_\lambda q_\lambda, q_\lambda^2| &= 0, \\ |d(q_\lambda^2), p_\lambda^2, p_\lambda q_\lambda, q_\lambda^2| &= 0. \end{aligned}\right. \qquad (\lambda = \alpha, \beta, \gamma, \delta). \tag{15.}\]

\Head{\SecMark{F35-s13}{§ 13. On a class of covariants of degree four}§ 13.}
\Head{On a class of covariants of degree four.}
By formula \Go{en-q-F35-12-5}{(5.)} or \Go{en-q-F35-12-6}{(6.)} \Go{en-F35-s12}{§ 12} the expression
\[x_{01}x_{23}G_{01}G_{23} + x_{02}x_{31}G_{02}G_{31} + x_{03}x_{12}G_{03}G_{12}\]
is divisible by \(F\). The quotient \(\Phi(x)\) is a polynomial of degree four in \(x\). Since \(G_{\alpha\beta}\) vanishes when \(x_{\alpha\gamma} = x_{\beta\gamma} = 0\), we have \(\Phi = 0\) whenever any two of the six functions \(x_{\alpha\beta}\) \((\alpha,\penalty300  \beta = 0,\penalty300  1,\penalty300  2,\penalty300  3)\) vanish, with the exception of \(x_{01}\) and \(x_{23}\), \(x_{02}\) and \(x_{31}\), \(x_{03}\) and \(x_{12}\). Hence this function can be brought to the form
\[\Phi = px_{02}x_{31}x_{03}x_{12} + qx_{03}x_{12}x_{01}x_{23} + rx_{01}x_{23}x_{02}x_{31}.\]
For brevity let
\[f^2p_{01,23} = \prod\limits_\lambda{}_5^7 f_{014\lambda}f_{234\lambda}, \quad f^2p_{02,31} = \prod\limits_\lambda{}_5^7 f_{024\lambda}f_{314\lambda}, \quad f^2p_{03,12} = \prod\limits_\lambda{}_5^7 f_{034\lambda}f_{124\lambda}, \tag{1.}\]
\NFolio{F35}{179}where the index 4 is only apparently singled out. If we then set \(x_{01} = x_{23} = 0\), we have by formula \Go{en-q-F35-4-7}{(7.)} \Go{en-F35-s4}{§ 4}
\[\begin{aligned} G_{02} &= G_{13} = mf_{0123}p_{01,23}x_{03}x_{12}, \\ G_{03} &= G_{12} = mf_{0123}p_{01,23}x_{02}x_{13}\end{aligned}\]
and consequently
\[pF = m^2f_{0123}^2p_{01,23}^2(x_{02}x_{13} - x_{03}x_{12}),\]
and so, since
\[f_{0123}^2F = (x_{01}x_{23} + x_{02}x_{31} - x_{03}x_{12})^2 - 4x_{01}x_{23}x_{02}x_{31}\]
and \(x_{01} = 0\),
\[p(x_{02}x_{13} - x_{03}x_{12}) = m^2f_{0123}^4p_{01,23}^2.\]
From the equation
\[f_{0145}x\left(\begin{array}{cccc} 0 & 1 & 2 & 3 \\ 0 & 1 & 2 & 3 \end{array}\right) = f_{0123}x\left(\begin{array}{cccc} 0 & 1 & 4 & 5 \\ 0 & 1 & 2 & 3 \end{array}\right)\]
it follows, when \(x_{01} = x_{23} = 0\), that
\[f_{0145}(x_{02}x_{13} - x_{03}x_{12}) = f_{0123}(x_{04}x_{15} - x_{05}x_{14}).\]
But now
\[\begin{aligned} x_{04}x_{15} - x_{05}x_{14} &= [04, 01, 23][15, 10, 23] - [05, 01, 23][14, 10, 23] \\ &= m^2f_{0123}^3f_{0145}p_{01,23}\end{aligned}\]
and consequently
\[x_{02}x_{13} - x_{03}x_{12} = m^2f_{0123}^4p_{01,23}.\]
Therefore \(p = p_{01,23}\) and hence
\[\left\{\begin{aligned} &(x_{01}x_{23}G_{01}G_{23} + x_{02}x_{31}G_{02}G_{31} + x_{03}x_{12}G_{03}G_{12}) \\ &= F(x)(p_{01,23}x_{02}x_{31}x_{03}x_{12} + p_{02,31}x_{03}x_{12}x_{01}x_{23} + p_{03,12}x_{01}x_{23}x_{02}x_{31}). \end{aligned}\right. \tag{2.}\]
If we set
\[T_{\alpha\alpha} = F, \quad T_{\alpha\beta} = -T_{\beta\alpha} = x_{\alpha\beta}G_{\alpha\beta},\]
then by equation \Go{en-q-F35-8-12}{(12.)} \Go{en-F35-s8}{§ 8} we have \(\sum\limits_\lambda T_{\alpha\lambda}z_\lambda = 0\), and consequently (cf. D. \Go{en-F32-s7}{§ 7}) the quantities \(T_\alpha^{(\nu)}\) can be determined so that \(T_{\alpha\beta} = \sum\limits_\nu{}_0^3 T_\alpha^{(\nu)}a_\beta^{(\nu)}\). Equation \Go{en-q-F35-2-16}{(16.)} \Go{en-F35-s2}{§ 2} therefore gives \(\sum\limits_\lambda T_{\alpha\lambda}T_{\beta\lambda} = 0\) or
\[\sum\limits_\lambda x_{\alpha\lambda}G_{\alpha\lambda}x_{\lambda\beta}G_{\lambda\beta} = e_{\alpha\beta}F^2. \tag{3.}\]
Thus the quantities \(x_{\alpha\beta}G_{\alpha\beta}\) form an alternating orthogonal system for which the sum of the squares of the elements of each row is equal to \(-F^2\). \NFolio{F35}{180}Consequently
\[|x_{\alpha\beta}G_{\alpha\beta}| = |x_{\varkappa\lambda}G_{\varkappa\lambda}| \qquad (\alpha, \beta = 0, 1, 2, 3; \varkappa, \lambda = 4, 5, 6, 7),\]
and so, if we extract the square root,
\[\left\{\begin{aligned} &x_{01}x_{23}G_{01}G_{23} + x_{02}x_{31}G_{02}G_{31} + x_{03}x_{12}G_{03}G_{12} \\ = {}&x_{45}x_{67}G_{45}G_{67} + x_{46}x_{75}G_{46}G_{75} + x_{47}x_{56}G_{47}G_{56}. \end{aligned}\right. \tag{4.}\]
The proof that the sign is determined correctly I will pass over here. Therefore also
\[\Phi = p_{45,67}x_{46}x_{75}x_{47}x_{56} + p_{46,75}x_{47}x_{56}x_{45}x_{67} + p_{47,56}x_{45}x_{67}x_{46}x_{75},\]
where
\[f^2p_{45,67} = \prod\limits_\lambda{}_1^3 f_{450\lambda}f_{670\lambda},\]
etc.

Thus the curve of order four \(\Phi = 0\) passes not only through twelve points of intersection of the six lines \(a_{\alpha\beta}\) \((\alpha,\penalty300  \beta = 0,\penalty300  1,\penalty300  2,\penalty300  3)\), but also through twelve points of intersection of the six lines \(a_{\varkappa\lambda}\) \((\varkappa,\penalty300  \lambda = 4,\penalty300  5,\penalty300  6,\penalty300  7)\). To be excluded from the points of intersection just named are the six points\FA{q-F35-13-5}
\[(a_{01}, a_{23}), \quad (a_{02}, a_{31}), \quad (a_{03}, a_{12}), \quad (a_{45}, a_{67}), \quad (a_{46}, a_{75}), \quad (a_{47}, a_{56}). \tag{5.}\]
These, as is well known (\emph{Steiner} loc. cit. II.), lie on a conic.

I remark in passing that this theorem follows immediately from equation \Go{en-q-F35-4-9}{(9.)} \Go{en-F35-s4}{§ 4}, just as the analogous theorem, that the six points
\[(a_{0\lambda}, a_{1\lambda}) \qquad (\lambda = 2, 3, \ldots 7)\tag{6.}\]
lie on a conic, follows from equation \Go{en-q-F35-4-3}{(3.)} \Go{en-F35-s4}{§ 4}. For from this formula
\[\sum\limits_\lambda{}_2^7 \frac{x_{0\lambda}x_{1\lambda}y_{0\lambda}y_{1\lambda}}{f_{01\lambda}} = 0\]
it follows by forming polars that
\[\sum\frac{(x_{0\lambda}\xi_{1\lambda} + x_{1\lambda}\xi_{0\lambda})(y_{0\lambda}\eta_{1\lambda} + y_{1\lambda}\eta_{0\lambda})}{f_{01\lambda}} = 0,\]
and so, if we set \(\xi = y\) and \(\eta = x\),
\[\sum\frac{(x_{0\lambda}y_{1\lambda} + x_{1\lambda}y_{0\lambda})^2}{f_{01\lambda}} = 0.\]
From this equation and the original one we get the relation
\[\sum\limits_\lambda\frac{(x_{0\lambda}y_{1\lambda} - x_{1\lambda}y_{0\lambda})^2}{f_{01\lambda}} = 0,\]
which contains the proof of the assertion made.

\NFolio{F35}{181}From the identity
\[N(\sqrt{y+z} + \sqrt{z+x} + \sqrt{x+y}) = -4(yz + zx + xy)\]
it follows that the curve \(\Phi = 0\) is touched by the conic
\[\frac{x_{01}x_{23}}{p_{01,23}} + \frac{x_{02}x_{31}}{p_{02,31}} = 0\]
at the four points of intersection of the two pairs of lines \(x_{01}x_{23} = 0\) and \(x_{02}x_{31} = 0\). Thus a certain system of contact conics of this curve belongs to the net of conics
\[px_{01}x_{23} + qx_{02}x_{31} + rx_{03}x_{12} = 0,\]
and indeed a conic of this net touches the curve when
\[N(\sqrt{pp_{01,23}} + \sqrt{qp_{02,31}} + \sqrt{rp_{03,12}}) = 0.\]
The two curves \(F = 0\) and \(\Phi = 0\) thus have the covariant \(G_{0123}\) in common. To get such a curve \(\Phi = 0\), we must split the six pairs of lines \Go{en-q-F35-13-5}{(5.)} of a \emph{Steiner} group in any way into two systems of three pairs of lines. Accordingly, to each of the 63 \emph{Steiner} groups there correspond ten curves \(\Phi = 0\).

\Head{\SecMark{F35-s14}{§ 14. The cubic polars of the points of intersection of the bitangents}§ 14.}
\Head{The cubic polars of the points of intersection of the bitangents.}
Among the covariants of degree three that can be expressed in a simple way by the functions \(G_\alpha\) are also the cubic polars of the points of intersection of the bitangents. From equation \Go{en-q-F35-2-9}{(9.)} \Go{en-F35-s2}{§ 2} it follows that
\[\begin{aligned} \frac{1}{2}f_{0123}^2\sum\limits_\nu\frac{\partial F}{\partial x^{(\nu)}}y^{(\nu)} = &-y_{01}x\left(\begin{array}{ccc} 1 & 2 & 3 \\ 0 & 2 & 3 \end{array}\right) + y_{02}x\left(\begin{array}{ccc} 1 & 2 & 3 \\ 0 & 1 & 3 \end{array}\right) - y_{03}x\left(\begin{array}{ccc} 1 & 2 & 3 \\ 0 & 1 & 2 \end{array}\right) \\ &-y_{23}x\left(\begin{array}{ccc} 0 & 1 & 3 \\ 0 & 1 & 2 \end{array}\right) + y_{13}x\left(\begin{array}{ccc} 0 & 2 & 3 \\ 0 & 1 & 2 \end{array}\right) - y_{12}x\left(\begin{array}{ccc} 0 & 2 & 3 \\ 0 & 1 & 3 \end{array}\right). \end{aligned}\]
If we denote the functional determinant \(\frac{\partial(P, Q, R)}{\partial(x', x'', x''')}\) for short by \([P,\penalty300  Q,\penalty300  R]\), then, setting \(y_{02} = y_{13} = 0\), we get from this by equation \Go{en-q-F35-8-9}{(9.)} \Go{en-F35-s8}{§ 8}
\[-\frac{1}{2}f_{0123}^2[F, x_{02}, x_{13}] = \sum\limits_\lambda(f_{013\lambda}(f_{023\lambda}y_{21} + f_{012\lambda}y_{23})G_{0\lambda} + f_{123\lambda}(f_{023\lambda}y_{01} + f_{012\lambda}y_{03})G_{2\lambda}),\]
where
\[y_{\alpha\beta} = [\alpha\beta, 02, 13].\]
\NFolio{F35}{182}Now by \Go{en-q-F35-3-1}{(1.)} \Go{en-F35-s3}{§ 3} we have
\[\begin{aligned} f_{023\lambda}y_{21} + f_{012\lambda}y_{23} &= f_{0123}y_{2\lambda} + f_{123\lambda}y_{20}, \\ f_{023\lambda}y_{01} + f_{012\lambda}y_{03} &= f_{0123}y_{0\lambda} + f_{013\lambda}y_{02}, \end{aligned}\]
and so, because \(y_{02} = 0\),
\[-\frac{1}{2}f_{0123}[F, x_{02}, x_{13}] = \sum\limits_\lambda{}_4^7(f_{013\lambda}y_{2\lambda}G_{0\lambda} - f_{213\lambda}y_{0\lambda}G_{2\lambda}).\]
Here, for example,
\[\begin{aligned} y_{04} &= [04, 02, 13] = -\frac{m}{f}f_{1302}f_{1304}f_{0425}f_{0426}f_{0427}, \\ y_{24} &= [24, 20, 13] = -\frac{m}{f}f_{1320}f_{1324}f_{2405}f_{2406}f_{2407}. \end{aligned}\]
In the sum for \(\frac{f}{2m}[F,\penalty300  x_{02},\penalty300  x_{13}]\) the term corresponding to the index \(\lambda = 4\) is therefore equal to
\[f_{0134}f_{2134}f_{0245}f_{0246}f_{0247}(G_{04} - G_{24}).\]
Now by formula \Go{en-q-F35-8-9}{(9.)} \Go{en-F35-s8}{§ 8} we have
\[\sum\limits_\lambda f_{02\lambda\alpha}f_{02\lambda\beta}(G_{0\lambda} - G_{2\lambda}) = 0\]
and consequently also
\[\begin{aligned} \sum\limits_\lambda(&f_{0135}f_{2135}f_{0254}f_{02\lambda6}f_{02\lambda7} + f_{0136}f_{2136}f_{0264}f_{02\lambda7}f_{02\lambda5} \\ &+ f_{0137}f_{2137}f_{0274}f_{02\lambda5}f_{02\lambda6})(G_{0\lambda} - G_{2\lambda}) = 0. \end{aligned}\]
In this sum the terms corresponding to the indices \(\lambda = 5,\penalty300  6,\penalty300  7\) have the same coefficients as in the sum above. The same holds of the coefficient of \(G_{04} - G_{24}\), which is equal to
\[-f_{0245}f_{0246}f_{0247}(f_{0135}f_{2135} + f_{0136}f_{2136} + f_{0137}f_{2137}) = f_{0134}f_{2134}f_{0245}f_{0246}f_{0247}.\]
On the other hand \(G_{01} - G_{21}\) has the coefficient
\[f_{0135}f_{2135}f_{0254}f_{0216}f_{0217} + f_{0136}f_{2136}f_{0264}f_{0217}f_{0215} + f_{0137}f_{2137}f_{0274}f_{0215}f_{0216} = -ff_{0123},\]
as we see by setting \(x_{40} = x_{42} = 0\) in the formula
\[f_{3012}f_{4012}x_{43} = f_{6012}f_{7012}x_{67} + f_{7012}f_{5012}x_{75} + f_{5012}f_{6012}x_{56}.\]
Interchanging 0 and 3, we find in the same way that the coefficient of \(G_{03} - G_{23}\) is equal to \(+ff_{0123}\). Therefore
\[[F, x_{\alpha\gamma}, x_{\beta\delta}] = 2mf_{\alpha\beta\gamma\delta}(G_{\alpha\beta} + G_{\beta\gamma} + G_{\gamma\delta} + G_{\delta\alpha}). \tag{1.}\]
If we replace \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) by 0 4 1 5 or 0 1 4 5 or 0 1 2 4, the method of transfer developed above gives us from this \NFolio{F35}{183}formulas of the shape
\[[F, x_{02}, x_{13}] = -\frac{2m}{f}f_{4567}f_{0245}f_{0256}f_{0267}f_{0274}\left(\frac{G_{0245}}{f_{0245}} + \frac{G_{0256}}{f_{0256}} + \frac{G_{0267}}{f_{0267}} + \frac{G_{0274}}{f_{0274}}\right), \tag{2.}\]
\[[F, x_{02}, x_{13}] = \frac{2mf_{0123}f_{02\alpha\beta}f_{13\alpha\beta}}{f_{03\alpha\beta}f_{12\alpha\beta}}\left(G_{01} + G_{23} + \frac{G_{02\alpha\beta}}{f_{02\alpha\beta}} - \frac{G_{13\alpha\beta}}{f_{13\alpha\beta}}\right), \tag{3.}\]
\[[F, x_{01}, x_{02}] = -\frac{2mf_{012\alpha}f_{012\beta}}{f_{12\alpha\beta}}\left(\frac{G_{012\alpha}}{f_{012\alpha}} - \frac{G_{012\beta}}{f_{012\beta}} - G_{0\alpha} + G_{0\beta}\right). \tag{4.}\]
If any two bitangents are given, there is one quite definite \emph{Steiner} group in which they occur as conjugate lines. But besides this there are ten \emph{Steiner} groups in which they appear as nonconjugate lines. Any one of these ten groups is syzygetic with only one other, but azygetic with the remaining eight. If \([a]\) and \([a']\) are syzygetic, and likewise \([b]\) and \([b']\), then the cubic polar of the point of intersection of the two bitangents passes through the points of intersection of \(G_{a,b} = 0\) and \(G_{a',b'} = 0\) (and of \(G_{a,b'} = 0\) and \(G_{a',b} = 0\)), in all, therefore, through the points of intersection of 20 times two curves. Among these points of intersection there are, each time, the four points of contact of the two given bitangents.

Zürich, June 1887.

\UnitStart{F102}{1}{1888b. The Vanishing of the Even Theta Functions}{1}
\Source{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften und der Georg-Augusts-Universität zu Göttingen}, 1888, pp.~67–74}
\NFolio{F102}{67}\ChapTitle{On the Vanishing of the Even Theta Functions}
\Center{By}
\Center{\textbf{G. Frobenius.}}
\Center{(Presented by F. Klein.)}
If \(x\) and \(y\) are two arbitrary points of a Riemann surface, then \NFolio{F102}{68}the expression
\[\vartheta_k \left( \int_x^y dw \right),\]
as a function of the point \(y\), vanishes at \(p\) places, unless it is identically zero. Here \(\vartheta(u)\) is written for short in place of \(\vartheta(u_1,\penalty300  u_2,\penalty300  \ldots u_p)\), so that \(u\) denotes the system of the \(p\) variables \(u_1,\penalty300  u_2,\penalty300  \ldots u_p\), and likewise \(dw\) the system of the \(p\) differentials of the first kind \(dw_1, dw_2 \ldots dw_p\). If \(k\) is an odd characteristic, then \(y = x\) is one of the zeros, and the \(p - 1\) others are independent of \(x\). At these \(p - 1\) places a certain root function of order one \(\sqrt{\varphi_k}\) vanishes, the one that corresponds to the function \(\vartheta_k(u)\). But if \(k\) is an even characteristic, then those \(p\) points \(y_1,\penalty300  y_2,\penalty300  \ldots y_p\) all depend on \(x\). To find them, Clebsch and Gordan (Theorie der Abel'schen Functionen \textup{[Theory of Abelian Functions]} p. 197; cf. also Weber, Crelle's Journ. vol. 70, p. 328; Fuchs, ibid. vol. 73, p. 311) have given the following rule: Form a rational function \(K\) (that is, an algebraic function that is single-valued on the Riemann surface under consideration) of degree \(2p\) which becomes infinite to the second order at the place \(x\), and to the first order at \(2p - 2\) further places that form a point system (polygon) of the first kind (are linked by an equation \(\varphi = 0\)), and whose \(2p\) zeros coincide in pairs. To every even characteristic \(k\) for which \(\vartheta_k(0)\) is different from zero there corresponds such a function \(K\). Its \(p\) zeros are the points \(y_1, y_2 \ldots y_p\) we are looking for.

In order to get the function \(K\) in invariant form and to determine the relation between \(k\) and \(K\) more closely, Mr. Noether (Math. Ann. vol. 17, p. 280) has brought this rule into the following form: Let \(\varphi_0\) be any function \(\varphi\) that vanishes to the second order at the point \(x\), and let \(x_1,\penalty300  x_2,\penalty300  \ldots x_{2p-4}\) be its other zeros. If then \(\sqrt{\Phi}\) is a root function of order three with the characteristic \(k\) that vanishes at \(x,\penalty300  x_1,\penalty300  \ldots x_{2p-4}\), then \(\Phi = \varphi_0\Psi\), where \(\Psi\) is a function of degree two in \(\varphi_1,\penalty300  \varphi_2,\penalty300  \ldots \varphi_p\) which vanishes to the first order at \(x_1, \ldots x_{2p-4}\) and to the second at the required points \(y_1, y_2 \ldots y_p\).

These rules show how \(y_1, y_2 \ldots y_p\) are determined by \(x\), but they do not characterize the way these \(p\) points depend on one another. This dependence, which came to my attention through investigations on the theta functions of three variables, is what I will set out here.

The root functions of order three with a given characteristic \(k\) form a (linear) system \NFolio{F102}{69}of dimension \(2p - 2\) (Noether, loc. cit. p. 276). Hence one can form a function \(\sqrt{\Phi}\) of this sort that vanishes at \(2p - 3\) prescribed places. If these \(2p - 3\) points form an (incomplete) polygon of the first kind, then they determine \(\sqrt{\Phi}\) uniquely, provided that \(\vartheta_k(0)\) is different from zero. For if \(\sqrt{\Phi'}\) and \(\sqrt{\Phi''}\) were two such functions, then \(\sqrt{\Phi} = a' \sqrt{\Phi'} + a'' \sqrt{\Phi''}\) would be another, and one could choose the constants \(a'\) and \(a''\) so that \(\sqrt{\Phi}\) also vanished at the point which completes the given \(2p - 3\) points to a full polygon of the first kind. But under the assumption we have made, a function \(\sqrt{\Phi}\) cannot vanish at all \(2p - 2\) zeros of a function \(\varphi\). For otherwise \(\sqrt{\Phi} : \varphi = \sqrt{\varphi_k}\) would be a root function of order one with the characteristic \(k\). Such a function, however, exists only if \(\vartheta_k(0) = 0\) (Weber, Math. Ann. vol. 13, p. 35).

All root functions of order three with the characteristic \(k\) that vanish at \(q\) given points \(y_1,\penalty300  y_2,\penalty300  \ldots y_q\) form a system whose dimension is \(r \geq 2p - 2 - q\). Let \(\sqrt{\Phi'}\) be a particular one of these functions and \(\sqrt{\Phi}\) the most general one. Since a root function of order three vanishes at \(3p - 3\) places, \(\sqrt{\frac{\Phi}{\Phi'}}\) is a rational function whose degree is \(n \leq 3p - 3 - q\). If it is a function of the second kind, then by the Riemann-Roch theorem it can contain at most \(n - p + 1 \leq 2p - 2 - q\) arbitrary constants. So if the dimension of the system under consideration is \(r > 2p - 2 - q\), then \(\sqrt{\frac{\Phi}{\Phi'}}\) must be a function of the first kind \(\frac{\varphi}{\varphi'}\). Now a function \(\varphi\) can never contain more than \(p\) arbitrary constants, and therefore, when \(q < p - 1\), we must always have \(r = 2p - 2 - q\). But even when \(q = p - 1\), \(\sqrt{\Phi}\) cannot contain \(p\) arbitrary constants. For otherwise one could give the \(p\) constants in \(\varphi\) such values that \(\varphi\) and \(\varphi'\) had no zero in common. But then \(\sqrt{\Phi} = \frac{\varphi}{\varphi'} \sqrt{\Phi'}\) would vanish at all \(2p - 2\) zeros of \(\varphi\), which is not possible. When \(q = p\), however, it can happen, as I will now show, that \(r > p - 2\), namely \(r = p - 1\). Such sets of \(p\) points can be found in the following way:

A given point \(x\) can be completed in infinitely many ways by \(2p - 3\) points to a full polygon of the first kind. If \(x_1,\penalty300  x_2,\penalty300  \ldots x_{2p-3}\) is a system of such points, then there is a completely determined root function of order three with the characteristic \(k\) that vanishes at these \NFolio{F102}{70}places. If \(x'_1,\penalty300  x'_2,\penalty300  \ldots x'_{2p-3}\) is a second point system of this sort, then there is a function of the first kind \(\frac{\varphi'}{\varphi}\) that vanishes at the points \(x'_1, \ldots x'_{2p-3}\) and becomes infinite at \(x_1, \ldots x_{2p-3}\). Then \(\frac{\varphi'}{\varphi} \sqrt{\Phi} = \sqrt{\Phi'}\) is a root function of order three with the characteristic \(k\) which vanishes at the points \(x'_1, \ldots x'_{2p-3}\) and is completely determined by these conditions. Since a root function of order three vanishes at \(3p - 3\) places, each of the two functions \(\sqrt{\Phi}\) and \(\sqrt{\Phi'}\) has, besides the \(2p - 3\) known zeros, \(p\) others. But by the equation \(\sqrt{\frac{\Phi}{\Phi'}} = \frac{\varphi}{\varphi'}\) these two systems of \(p\) points are identical. These \(p\) points \(y_1,\penalty300  y_2,\penalty300  \ldots y_p\) therefore depend only on \(x\) (and \(k\)), but not on the choice of the function \(\varphi\) that vanishes at \(x\). Since there are \(p\) linearly independent functions \(\varphi\), and these have no zero in common, the most general function \(\varphi\) that vanishes at any given place \(x\) contains \(p - 1\) arbitrary constants. Consequently the functions \(\sqrt{\Phi} = \frac{\varphi}{\varphi'} \sqrt{\Phi'}\), which all vanish at the \(p\) points \(y_1, \ldots y_p\), form a system of dimension \(p - 1\).

Conversely, let \(y_1,\penalty300  y_2,\penalty300  \ldots y_p\) be any \(p\) points for which \(r = p - 1\), let \(\sqrt{\Phi'}\) be a particular root function of order three which vanishes at these points, and \(\sqrt{\Phi}\) the most general function of this sort, with \(p - 1\) arbitrary constants; then, as shown above, \(\sqrt{\frac{\Phi}{\Phi'}} = \frac{\varphi}{\varphi'}\) is a function of the first kind. Its degree is not greater than \(2p - 3\), and, if we except the hyperelliptic case, not smaller either, as long as the \(p - 1\) constants that enter into \(\sqrt{\Phi}\) are arbitrary. For otherwise \(\varphi\) would contain fewer than \(p - 1\) arbitrary constants. Hence \(\varphi\) and \(\varphi'\) have one and only one zero \(x\) in common, and so the construction above gives all systems of \(p\) points \(y_1, \ldots y_p\) for which \(r = p - 1\). It turns out, moreover, that all those functions \(\sqrt{\Phi}\) have no further zero in common besides \(y_1, \ldots y_p\).

In the hyperelliptic case the rule given for determining the point \(x\) becomes illusory, but it can easily be replaced by another. In this case every zero of a function \(\varphi\) determines a second zero along with it. Two such places, each of which is uniquely determined by the other, I will call conjugate places. Hence \(\varphi\) and \(\varphi'\) have \NFolio{F102}{71}in common, besides the zero \(x\), also the conjugate zero \(y_0\), and only this one. Since \(\sqrt{\Phi}\) vanishes at all zeros of \(\varphi\) with the exception of \(x\), it follows that all functions \(\sqrt{\Phi}\) have in common, besides \(y_1, \ldots y_p\), one further zero \(y_0\), and only this one. The point \(x\) we are looking for is the conjugate of this point.

Since it is not possible to determine \(q < p\) points \(y_1, \ldots y_q\) so that \(r > 2p - 2 - q\), the \(p\) points \(y_1, \ldots y_p\) can also be characterized by this, that every root function of order three which vanishes at \(p - 1\) of them must also vanish at the \(p\)th. I have shown how, for \(p\) points that depend on one another in this way, one can determine a certain point \(x\), and conversely, for an arbitrarily given point \(x\), such \(p\) points \(y_1, \ldots y_p\). Now I will prove that these \(p\) points are the zeros of the function \(\vartheta_k(\int_x^y dw)\) of the variable point \(y\).

If one wants to use the theorem of Clebsch and Gordan mentioned at the beginning, then for the proof it is enough to remark that, if \(\varphi\) and \(\sqrt{\Phi}\) are the functions defined above, \(K = \frac{\Phi}{\varphi^3}\), and more generally \(K = \frac{\Phi}{\varphi^2 \varphi'}\), is a rational function of degree \((2p)\) which vanishes to the second order at the points \(y_1, \ldots y_p\), and becomes infinite to the second order at \(x\) and, besides, at \(2p - 2\) places that are linked by the equation \(\varphi = 0\) (or \(\varphi' = 0\)). So to find \(K\), one must first determine the most general root function of order three \(\sqrt{\Phi}\) with the characteristic \(k\), which can be represented as a polynomial of degree three in root functions of order one. Then one must take an arbitrary function \(\varphi\) that vanishes at the place \(x\), and determine the \(2p - 2\) arbitrary constants in \(\sqrt{\Phi}\) so that this function vanishes at the \(2p - 3\) other zeros of \(\varphi\). Since the ratios of the coefficients of the function \(\sqrt{\Phi}\) found in this way are symmetric functions of those \(2p - 3\) roots of \(\varphi = 0\), the determination of \(K\) requires, once the root functions of order one are known, nothing more than rational operations (cf. Clebsch and Gordan, loc. cit. p. 266).

But the zeros of the given theta function can also easily be determined directly, with the help of the remarkable formula which Mr. Weber (Theorie der Abelschen Functionen vom Geschlecht 3 \textup{[Theory of Abelian Functions of Genus 3]}; § 24) has developed for the case \(p = 3\), and Mr. Noether (Math. Ann. vol. 28) in general. Let \(x_0,\penalty300  x_1,\penalty300  \ldots x_{2p-3}\) be any complete point system of the first \NFolio{F102}{72}kind, and let \(y_0,\penalty300  y_1,\penalty300  \ldots y_{2p-3}\) be \(2p - 2\) completely arbitrary points. Let \(\sqrt{\Phi_0},\penalty300  \sqrt{\Phi_1},\penalty300  \ldots \sqrt{\Phi_{2p-3}}\) be \(2p - 2\) linearly independent root functions of order three with the characteristic \(k\), and let \(\sqrt{\Phi_{\alpha\beta}}\) be the value of \(\sqrt{\Phi_\alpha}\) at the point \(y_\beta\). If then the determinant of order \((2p - 2)\) is \(|\sqrt{\Phi_{\alpha\beta}}| = \chi_k\), and
\[u = \sum\limits_{\alpha}{}_{0}^{2p-3} \int_{x_\alpha}^{y_\alpha} dw,\]
then
\[\frac{\vartheta_k(u)}{\vartheta_{k'}(u)} = A \frac{\chi_k}{\chi_{k'}},\]
where \(A\) is a constant. If the polygon \(x,\penalty300  x_1,\penalty300  \ldots x_{2p-3}\) is replaced by any equivalent one, the argument \(u\) changes only by a period. So if the points \(y_1,\penalty300  y_2,\penalty300  \ldots y_{2p-3}\) form an (incomplete) polygon of the first kind, one can let \(x_1,\penalty300  x_2,\penalty300  \ldots x_{2p-3}\) coincide with them. Then \(u = \int_x^y dw\), and the formula above shows that the \(p\) zeros of \(\vartheta_k(u)\) are the \(p\) zeros of \(\chi_k\) that are different from \(x_1, \ldots x_{2p-3}\). Here \(x_1, \ldots x_{2p-3}\) is any polygon of the first kind that is completed to a full one by the given point \(x\), and \(\chi_k\) is that root function of order three with the characteristic \(k\) which vanishes at these \(2p - 3\) points.

For the case \(p = 3\) the result just found can be interpreted geometrically in an especially elegant way. If one regards three linearly independent functions \(\varphi\) as the homogeneous coordinates of a point in a plane, then this point lies on a certain curve of order four \(F\). The four points in which \(F\) meets a straight line form a point system of the first kind. The six zeros of a root function of order three are the points of contact of \(F\) with a contact curve of order three. Such a curve is in general completely determined by its characteristic \(k\) and by three points of \(F\). But there are certain positions of these three points through which infinitely many contact curves of order three with the characteristic \(k\) pass. When this is the case, the three other points of contact lie on a straight line that passes through a fixed point \(x\) of the curve \(F\). Conversely, if one draws a straight line through an arbitrarily given point \(x\) of \(F\), then the three further points in which it meets \(F\) determine a contact curve of order three, which touches \(F\) in three points besides. These are independent of the choice of the line and determined only by \(x\) (and \(k\)). Mr. Weber has already developed these theorems (loc. cit. p. 123), but has not mentioned \NFolio{F102}{73}what they mean for the investigation of the zeros of the function \(\vartheta_k\).

If one now regards the values of four linearly independent root functions of order three with the even characteristic \(k\) as the homogeneous coordinates of a point in space, then this point lies on a space curve of order six \(G\), whose points correspond one to one to the points of \(F\) (Hesse, Crelle's Journ. vol. 49). To each of the 36 even characteristics \(k\) there corresponds such a curve \(G\), which is formed by the vertices of all cones of order two that pass through eight certain points. All quadric surfaces through these eight points form a net, and any two of them determine a pencil contained in the net. In such a pencil there are four cones, whose vertices form the common quadruple of all surfaces of the pencil. To four such vertices there correspond on \(F\) four points that lie on a straight line. To the six points in which the curve of quadruples \(G\) is cut by an arbitrary plane there correspond on \(F\) the points of contact of a certain contact curve of order three with the characteristic \(k\). This plane, just like the contact curve, is determined by three of its points of intersection. An exception can occur only when the three points of \(G\) lie on a straight line. To the points in which \(G\) meets a triple secant \(Y\) there correspond, then, on \(F\) three points \(y_1,\penalty300  y_2,\penalty300  y_3\) through which infinitely many contact curves of order three pass. Since the three other points of contact of such a curve lie on a straight line that passes through a fixed point \(x\), every plane through \(Y\) cuts the curve \(G\) in three more points \(P_1,\penalty300  P_2,\penalty300  P_3\) of a quadruple whose fourth point \(P\) is fixed. But with respect to every quadric surface for which these four points form a quadruple, the plane \(P_1 P_2 P_3\) is the polar plane of \(P\). The polar planes of \(P\) with respect to all surfaces of the net therefore meet in the line \(Y\). If \(P\) is an arbitrary point of space, its polar planes with respect to all surfaces of the net meet in one point. But there are also points whose polar planes meet in a straight line, and the locus of these points is the curve of quadruples. Every such line is, as shown above, a triple secant of \(G\) (Geiser, Crelle's Journ. vol. 69, p. 205; Sturm, ibid. vol. 70, p. 232). So we arrive at the simple result: To the three places at which an even theta function of three variables \(\vartheta_k(\int_x^y dw)\) vanishes there correspond, on the curve of quadruples \(G\) that belongs to its characteristic \(k\), three points that lie on \NFolio{F102}{74}a straight line. In this line meet the polar planes of a certain point \(P\) of \(G\) with respect to all quadric surfaces of the corresponding net, and to this point \(P\) corresponds the lower limit \(x\) of the integrals substituted into the theta function.

\UnitStart{F36}{1}{1889. Jacobian Functions of Three Variables}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 105 (1889), pp.~35–100}
\NFolio{F36}{35}\ChapTitle{On the Jacobian Functions of Three Variables}
\Center{(By Mr. \emph{G. Frobenius} in Zürich.)}
\ShortRule
In the paper \emph{Ueber das Verschwinden der Theta-Functionen} \textup{[On the Vanishing of Theta Functions]} \emph{Riemann} develops (\Go{en-F36-s4}{§ 4}, \Go{en-q-F36-4-5}{(5.)}) the relation
\[\frac{\vartheta(u_\nu - \alpha_\nu + r_\nu)\vartheta(\alpha_\nu - u_\nu + r_\nu)}{\vartheta(u_\nu - \alpha_\nu + t_\nu)\vartheta(\alpha_\nu - u_\nu + t_\nu)} = \frac{\sum D_\mu\vartheta(r_\nu)\varphi_\mu(s, z)}{\sum D_\mu\vartheta(t_\nu)\varphi_\mu(s, z)} \cdot \frac{\sum D_\mu\vartheta(r_\nu)\varphi_\mu(\sigma, \zeta)}{\sum D_\mu\vartheta(t_\nu)\varphi_\mu(\sigma, \zeta)}\]
where \(\mu\) moves from 1 to \(p\), and \(D_\mu\vartheta(v_\nu)\) is the derivative of \(\vartheta(v_\nu)\) with respect to \(v_\mu\) (denoted by \emph{Riemann} by \(\vartheta'_\mu(v_\nu)\)). The quantities \(v_\nu = r_\nu\) and \(v_\nu = t_\nu\) are any two systems of values for which \(\vartheta(v_\nu) = 0\). Consequently we can choose for them two half periods with odd characteristic. Instead of \(\vartheta(v_\nu)\) I write still more simply \(\vartheta(v)\), denoting symbolically by \(v\) the system of the \(p\) variables \(v_1\), \(v_2\), \(\ldots\) \(v_p\). Let the odd theta functions that arise from \(\vartheta(v)\) when \(v\) is increased by the half periods \(r\) and \(t\) and a suitable exponential factor is added be \(\vartheta_\alpha(v)\) and \(\vartheta_\beta(v)\); the two arbitrary points of the \emph{Riemann} surface that are denoted above by \(\sigma\), \(\zeta\) and \(s\), \(z\) I will call \(x\) and \(y\) for short; let the differentials of the first kind be \(dw^{(1)}\), \(\ldots\) \(dw^{(p)}\), so that \(u_\nu - \alpha_\nu = \int\limits_x^y dw^{(\nu)}\). In the expansion of \(\vartheta_\alpha(v)\) in powers of \(v_1\), \(\ldots\) \(v_p\) let the terms of dimension one be \(\sum\limits_\nu a_\alpha^{(\nu)}v_\nu\). For the point \(x\) let
\[dw^{(1)} : \ldots : dw^{(p)} = x^{(1)} : \ldots : x^{(p)},\]
for the point \(y\) let
\[dw^{(1)} : \ldots : dw^{(p)} = y^{(1)} : \ldots : y^{(p)}.\]
In this altered notation, the formula stated reads as follows for the case under consideration (cf. \emph{Riemann}'s lecture \emph{Zur Theorie der Abelschen Functionen für den Fall \(p = 3\)}, Werke p. 457; \emph{Weber}, Theorie der \NFolio{F36}{36}\emph{Abel}schen Functionen vom Geschlecht 3 \textup{[Theory of Abelian Functions of Genus 3]}., \Go{en-F36-s13}{§ 13})\FA{q-F36-0-1}
\[\left(\frac{\vartheta_\alpha\left(\int\limits_x^y dw\right)}{\vartheta_\beta\left(\int\limits_x^y dw\right)}\right)^2 = \frac{(\sum\limits_\mu a_\alpha^{(\mu)}x^{(\mu)})(\sum\limits_\mu a_\alpha^{(\mu)}y^{(\mu)})}{(\sum\limits_\mu a_\beta^{(\mu)}x^{(\mu)})(\sum\limits_\mu a_\beta^{(\mu)}y^{(\mu)})}. \tag{1.}\]
Consequently the factor \(Z\) defined by the equation
\[Z\left(\vartheta_\alpha\left(\int\limits_x^y dw\right)\right)^2 = \sum\limits_{\lambda,\mu}a_\alpha^{(\lambda)}a_\alpha^{(\mu)}x^{(\lambda)}y^{(\mu)}\tag{2.}\]
is independent of \(\alpha\), and so has the same value for every odd theta function \(\vartheta_\alpha(v)\). In the case \(p = 3\) let \(\vartheta_1\), \(\vartheta_2\), \(\ldots\) \(\vartheta_7\) be any 7 of the 28 odd functions. If we put for \(\alpha\) in turn the indices 1, 2, \(\ldots\) 7, we get seven equations, from which we can eliminate the six expressions \(x^{(\lambda)}y^{(\mu)} + x^{(\mu)}y^{(\lambda)}\) and the quantity \(Z\). In this way we find\FA{q-F36-0-3}
\[\left|\left(\vartheta_\alpha\left(\int\limits_x^y dw\right)\right)^2, a_\alpha'^2, a_\alpha''^2, a_\alpha'''^2, a''_\alpha a'''_\alpha, a'''_\alpha a'_\alpha, a'_\alpha a''_\alpha\right| = 0. \tag{3.}\]
The left-hand side is the determinant of order seven whose seven rows are got from the one written down by setting \(\alpha = 1,\penalty300  2,\penalty300  \ldots 7\). The seven odd characteristics can be chosen in many ways so that the seven theta functions of degree two \((\vartheta_\alpha(v))^2\) are linearly independent. (\emph{Weber}, loc. cit. § 5). If we add to them the square of any even theta function \(\vartheta_0(v)\), we have eight like-changing functions that are linearly independent. Since there are no more than eight such functions, every other function that is like-changing with them can be brought to the form
\[\varphi(v) = \sum\limits_\alpha{}_0^7 g_\alpha(\vartheta_\alpha(v))^2,\]
where \(g_0\), \(g_1\), \(\ldots\) \(g_7\) are constants. These can be chosen so that the expansion of \(\varphi(v)\) in powers of \(v'\), \(v''\), \(v'''\) begins with the terms of dimension four. For this to be the case, namely, we must have \(g_0 = 0\), and \(\sum\limits_\alpha{}_1^7 g_\alpha(a'_\alpha v' + a''_\alpha v'' + a'''_\alpha v''')^2\) must vanish identically. I will prove that the six homogeneous linear equations between the quantities \(g_1\), \(\ldots\) \(g_7\) contained in this requirement are independent of one another. Consequently the function \(\varphi(v)\) is completely determined by the condition stated, up to a constant factor, and in fact
\[\varphi(v) = |(\vartheta_\alpha(v))^2, a_\alpha'^2, a_\alpha''^2, a_\alpha'''^2, a''_\alpha a'''_\alpha, a'''_\alpha a'_\alpha, a'_\alpha a''_\alpha|.\]
\NFolio{F36}{37}By equation \Go{en-q-F36-0-3}{(3.)} we therefore have\FA{q-F36-0-4}
\[\varphi\left(\int\limits_x^y dw\right) = 0, \tag{4.}\]
or the function \(\varphi(v)\) vanishes identically when we set\FA{q-F36-0-5}
\[v^{(\nu)} = \int\limits_x^y dw^{(\nu)} \qquad (\nu = 1, 2, 3),\tag{5.}\]
where \(x\) and \(y\) are two arbitrary points of the \emph{Riemann} surface.

The terms of dimension four with which the expansion of \(\varphi(v)\) begins, and whose coefficients, as I will show, do not all vanish, form a polynomial of degree four \(F(v',\penalty300  v'',\penalty300  v''')\), or for short \(F(v)\). If we now let the point \(y\) in the identical equation \Go{en-q-F36-0-4}{(4.)} move infinitely near to \(x\), we get \(F(dw) = 0\), or because \(dw' : dw'' : dw''' = x' : x'' : x'''\),
\[F(x', x'', x''') = 0. \tag{6.}\]
\emph{Riemann} proved (loc. cit. p. 459) that a homogeneous equation of degree four holds between \(x'\), \(x''\), \(x'''\). The direct construction of it carried out above shows how the coefficients of this equation can be composed from the coefficients of the theta series. Since the periods of the theta functions are determined by the coefficients of \(F(v)\), we can form a function \(\varphi(v',\penalty300  v'',\penalty300  v''')\) in whose expansion the terms of dimension four are equal to an arbitrarily given function of degree four \(F(v)\); and if \(k\) is a constant and \(q(v)\) a homogeneous quadratic function, then
\[k^{-4}e^{q(v)}\varphi(kv', kv'', kv''')\]
is the most general function that satisfies the same conditions as \(\varphi(v)\). If
\[nG(v) = \left|\frac{\partial^2F}{\partial v^{(\mu)}\partial v^{(\nu)}}\right|\]
is the \emph{Hessian} covariant of \(F(v)\), provided with a factor \(n\) chosen at will, it can be shown that the terms of dimension six in the expansion of \(\varphi(v)\) must have the form \(KG(v) + Q(v)F(v)\), where the constant \(K\) and the quadratic function \(Q(v)\) are undetermined (\Go{en-F36-s11}{§ 11}). If we choose \(k\) and \(q(v)\) so that these terms become equal to \(G(v)\), then the function \(\varphi(v)\) is now completely determined, and consequently the sum of the terms of any one dimension in the expansion of \(\varphi(v)\) must be a rational covariant of the function of degree four \(F(v)\).

\NFolio{F36}{38}If \(p > 3\), a \emph{Riemann} theta function of degree two is not determined by the conditions that it is like-changing with \((\vartheta(v))^2\) and that the terms of dimension zero and two are missing in its expansion; there are then \(2^p - 1 - \frac{p(p+1)}{2}\) linearly independent functions of this kind. But these must all vanish identically when the integrals \Go{en-q-F36-0-5}{(5.)} are substituted for the variables. If \(p > 3\), however, there are also theta functions of degree two with nonvanishing group characteristic that vanish under that assumption. For example, if \(p = 4\), to each of the 255 nonvanishing group characteristics there corresponds an even theta function of degree two, completely determined up to a constant factor, which is zero for the values \Go{en-q-F36-0-5}{(5.)}. In the expansion of such a function the constant term is zero, and the terms of dimension two are independent of the characteristic.

Mr. \emph{Weierstrass} has pointed out (Berl. Monatsber. 1869; p. 855) that the addition theorem can be used to derive, from particular solutions of the relations that hold between the theta functions, the general solution. By a particular solution is meant one that is obtained by restricting the variability of the variables \(v'\), \(\ldots\) \(v^{(p)}\): to the identical relations between the theta functions we add some further, arbitrarily assumed equations, of which, naturally, at most \(p - 1\) may be independent. But to arrive at a usable particular solution, it is of the greatest importance to choose those arbitrary equations in a skillful way. Now \emph{Riemann}'s formula \Go{en-q-F36-0-1}{(1.)} indicates that it is advisable to express the \(p\) variables \(v'\), \(\ldots\) \(v^{(p)}\) by two independent variables by means of equations \Go{en-q-F36-0-5}{(5.)}, and so for \(p = 3\) to restrict the variability of \(v'\), \(v''\), \(v'''\) by the equation \(\varphi(v) = 0\).

In his work \emph{Abriss einer Theorie der Abelschen Functionen von drei Variabeln} \textup{[Outline of a Theory of Abelian Functions of Three Variables]} Mr. \emph{Schottky}, in order to arrive at the representation \Go{en-q-F36-0-5}{(5.)}, set up a relation \(G = 0\) (p. 46, formula (9.)) whose left-hand side is an odd theta function of degree nine. For it is a determinant of order three whose elements \(L_{\varkappa\lambda}\) are odd theta functions of degree three. Hence we may suspect that \(G\) is divisible by the function \(\varphi\) defined above, and in fact I will prove (\Go{en-F36-s11}{§ 11}, \Go{en-q-F36-11-8}{(8.)}) \NFolio{F36}{39}that, in Mr. \emph{Schottky}'s notation,
\[G = \varphi\sigma_1\sigma_2 \ldots \sigma_7.\]
The function \(\varphi\), whose investigation, as indicated above, forms the center of the theory of the theta functions of three variables, does not, it is true, appear explicitly anywhere in Mr. \emph{Schottky}'s account. But not only does it occur itself, hidden as a factor in the determinant \(G\); its properties are also developed and used, in concealed form, at several other places in his work. For a deeper understanding of this work, so exceedingly difficult and important, the closer investigation of this function, which forms the main content of the following developments, is therefore of particular significance. To give only one example, the law by which Mr. \emph{Schottky} chooses the constant factors of the odd sigma functions (p. 34, formula (79.)) seems rather complicated. But in essence it comes down to this, that the constant factor \(h_\alpha\) in the equation \(\sigma_\alpha(v) = \sqrt{h_\alpha}\vartheta_\alpha(v)\) is the reduced value of \(\varphi(v)\) for the half period corresponding to the characteristic \(\alpha\). From this law it follows that the passage from the theta functions to the sigma functions can be carried out in 36 different ways. The connection between any two of them I have developed in \Go{en-F36-s10}{§ 10}.

As an introduction to the investigation of the theta functions of three variables, I begin (\Go{en-F36-s1}{§ 1}) with a short outline of the general theory of the \emph{Jacobian} functions of order one.

In \Go{en-F36-s3}{§§ 3}, \Go{en-F36-s4}{4}, \Go{en-F36-s5}{5} and \Go{en-F36-s14}{14} I develop the most important representations and properties of the function \(\varphi(v)\). \Go{en-F36-s6}{§§ 6}, \Go{en-F36-s7}{7} and \Go{en-F36-s8}{8} contain the analytic foundations for the theory of the root functions of order two, \Go{en-F36-s11}{§§ 11}, \Go{en-F36-s12}{12} and \Go{en-F36-s13}{13} those for the theory of the root functions of order three.

\Head{\SecMark{F36-s1}{§ 1. The even and odd Jacobian functions of order one}§ 1.}
\Head{The even and odd \emph{Jacobian} functions of order one.}
In my paper \emph{\Go{en-F29}{Ueber die Grundlagen der Theorie der Jacobischen Functionen}} (this Journal vol. 97) I defined the general \emph{Jacobian} functions of \(\varrho\) variables by the conditions that they are holomorphic everywhere in the finite domain and satisfy \(2\varrho\) equations of the form\NFolio{F36}{40}\FA{q-F36-1-1}
\[\vartheta(u_1 + a_{1\alpha}, \ldots u_\varrho + a_{\varrho\alpha}) = \vartheta(u_1, \ldots u_\varrho)E[c_\alpha + \sum\limits_\lambda a'_{\lambda\alpha}(u_\lambda + \frac{1}{2}a_{\lambda\alpha})],\tag{1.}\]
where \(E[z]\) denotes the function \(e^{2\pi iz}\). The quantities
\[a_{1\alpha}, \ldots a_{\varrho\alpha} \qquad (\alpha = 1, 2, \ldots 2\varrho)\]
are \(2\varrho\) arithmetically independent periods from which no infinitely small periods can be composed. These conditions are compatible with one another if and only if the expressions
\[\sum\limits_\lambda{}_1^\varrho(a_{\lambda\alpha}a'_{\lambda\beta} - a_{\lambda\beta}a'_{\lambda\alpha}) = k_{\alpha\beta}\]
are integers, and if for all values of the \(2\varrho\) variables \(x_\alpha\) that satisfy the \(\varrho\) linear equations
\[\sum\limits_\alpha{}_1^{2\varrho}a_{\lambda\alpha}x_\alpha = 0\]
the form
\[i\sum\limits_{\alpha,\beta}{}_1^{2\varrho}k_{\alpha\beta}x_\alpha^{(0)}x_\beta\]
is positive and vanishes only if those variables are all zero. The sign \(x^{(0)}\) here means the complex conjugate of the quantity \(x\). If \(r_1\), \(\ldots\) \(r_{2\varrho}\) are integers, and if we set
\[a_\lambda = \sum\limits_\alpha a_{\lambda\alpha}r_\alpha, \quad a'_\lambda = \sum\limits_\alpha a'_{\lambda\alpha}r_\alpha,\]
then (cf. the note to formula \Go{en-q-F36-1-13}{(13.)})\FA{q-F36-1-2}
\[\vartheta(u_1 + a_1, \ldots u_\varrho + a_\varrho) = \vartheta(u_1, \ldots u_\varrho)E[c + \sum\limits_\lambda a'_\lambda(u_\lambda + \frac{1}{2}a_\lambda)], \tag{2.}\]
where
\[c = \sum\limits_\alpha c_\alpha r_\alpha + \frac{1}{2}\mathop{\mathfrak{S}}\limits_{\alpha,\beta}k_{\alpha\beta}r_\alpha r_\beta.\tag{3.}\]
The sign \(\mathfrak{S}\) I always use, here and in what follows, for sums in which the summation indices do not each run, independently of the other, through all the values that come into consideration, but in which only all the different pairs of unequal numbers are to be put for \(\alpha\), \(\beta\), so that of two conjugate pairs, such as \(\alpha\), \(\beta\) and \(\beta\), \(\alpha\), only the one is to be taken (no matter which).

The number of linearly independent functions that satisfy the above conditions under these hypotheses is equal to the square root of the determinant of order \((2\varrho)\) \(|k_{\alpha\beta}|\), which is always different from zero. If we now assume that \(|k_{\alpha\beta}| = 1\), then the function \(\vartheta(u_1, \ldots u_\varrho)\) is completely determined by the above conditions up to a constant factor. If we suppose further that the parameters \(c_\alpha = \frac{1}{2}k_\alpha\) are halves of integers, then this function is even or odd.

\NFolio{F36}{41}The system of the \(\varrho\) variables \(u_1\), \(\ldots\) \(u_\varrho\) I denote symbolically by one letter \(u\), the system of the \(\varrho\) quantities \(\frac{1}{2}a_1\), \(\ldots\) \(\frac{1}{2}a_\varrho\) by \(a\). Further I set\FA{q-F36-1-4}
\[E[c + \sum\limits_\lambda a'_\lambda(u_\lambda + \frac{1}{2}a_\lambda)] = \eta[2a](u)\tag{4.}\]
and write equation \Go{en-q-F36-1-2}{(2.)} in the symbolic form\FA{q-F36-1-5}
\[\vartheta(u + 2a) = \vartheta(u)\eta[2a](u). \tag{5.}\]
If \(s_1\), \(\ldots\) \(s_{2\varrho}\) are integers, and if \(2b\) denotes the system of the \(\varrho\) quantities \(b_\lambda = \sum\limits_\alpha a_{\lambda\alpha}s_\alpha\), I set\FA{q-F36-1-6}
\[E[\frac{1}{2}\mathop{\mathfrak{S}}\limits_{\alpha,\beta}k_{\alpha\beta}r_\alpha s_\beta + \frac{1}{2}\sum\limits_\alpha k_\alpha r_\alpha s_\alpha] = (a, b)\tag{6.}\]
and\FA{q-F36-1-7}
\[E[\frac{1}{2}\mathop{\mathfrak{S}}\limits_{\alpha,\beta}k_{\alpha\beta}r_\alpha r_\beta + \frac{1}{2}\sum k_\alpha r_\alpha^2] = (a, a) = (a). \tag{7.}\]
If each of the \(2\varrho\) numbers \(r_1\), \(\ldots\) \(r_{2\varrho}\) moves from 0 to 1, then (loc. cit. p. 46, \Go{en-q-F36-1-5}{(5.)})\FA{q-F36-1-8}
\[\sum(a) = 2^\varrho\mu, \tag{8.}\]
where \(\mu = +1\) or \(-1\) according as \(\vartheta(u)\) is even or odd. Accordingly
\[\vartheta(-u) = \mu\vartheta(u). \tag{9.}\]
The number \(\mu\) can be calculated in the following way: Let \(k'_{\alpha\beta} = k_{\alpha\beta}\) when the pair \(\alpha\), \(\beta\) occurs in the sum \(\mathfrak{S} k_{\alpha\beta}r_\alpha r_\beta\), and \(k'_{\beta\alpha} = k'_{\alpha\beta}\) \((= -k_{\beta\alpha})\) and \(k'_{\alpha\alpha} = 2k_\alpha\). Then the symmetric determinant \(|k'_{\alpha\beta}| = k \equiv (-1)^\varrho \pmod{4}\) and
\[\mu = (-1)^{\frac{k^2-1}{8}} = (-1)^{\frac{k-(-1)^\varrho}{4}}.\]
However, I make no use of these formulas in what follows.

From the function \(\vartheta(u)\) we can derive, by increasing the argument by half periods and multiplying by an exponential factor, other \emph{Jacobian} functions of order one with the same periods but other parameters. To this end I set
\[E[\sum\limits_\lambda\frac{1}{2}a'_\lambda(u_\lambda + \frac{1}{4}a_\lambda) + \frac{1}{8}\mathop{\mathfrak{S}}\limits_{\alpha,\beta}k_{\alpha\beta}r_\alpha r_\beta + \frac{1}{8}\sum k_\alpha r_\alpha^2] = \eta[a](u)\tag{10.}\]
or also \(= \eta_a(u)\), and
\[E[\frac{1}{4}\mathop{\mathfrak{S}}\limits_{\alpha,\beta}k_{\alpha\beta}r_\alpha s_\beta + \frac{1}{4}\sum\limits_\alpha k_\alpha r_\alpha s_\alpha] = \sqrt{(a, b)}. \tag{11.}\]
In the case where the numbers \(r_\alpha\) or \(s_\alpha\) are all even, these definitions pass into equations \Go{en-q-F36-1-4}{(4.)} and \Go{en-q-F36-1-6}{(6.)}. Since
\[b_\lambda = \sum\limits_\alpha a_{\lambda\alpha}s_\alpha, \quad b'_\lambda = \sum\limits_\alpha a'_{\lambda\alpha}s_\alpha,\]
\NFolio{F36}{42}we have
\[\sum\limits_\lambda(a_\lambda b'_\lambda - b_\lambda a'_\lambda) = \sum\limits_{\alpha,\beta}k_{\alpha\beta}r_\alpha s_\beta = \mathop{\mathfrak{S}}\limits_{\alpha,\beta}k_{\alpha\beta}(r_\alpha s_\beta - s_\alpha r_\beta). \tag{12.}\]
With the help of this relation we easily get the formula \Fn{Hence \(\eta[2ab](u) = \eta[2a](u + 2b)\eta[2b](u)\). Thus if formula \Go{en-q-F36-1-2}{(2.)} or \Go{en-q-F36-1-5}{(5.)} holds for the two periods \(2a\) and \(2b\), then
\[\vartheta(u + 2a + 2b) = \eta[2a](u + 2b)\vartheta(u + 2b) = \eta[2a](u + 2b)\eta[2b](u)\vartheta(u) = \eta[2ab](u)\vartheta(u),\]
and therefore that formula is also correct for the period \(2ab\). Since by \Go{en-q-F36-1-1}{(1.)} it holds when one of the numbers \(r_\alpha\) is equal to \(\pm 1\) and the others are zero, it is thereby proved in general.}\FA{q-F36-1-13}
\[\eta_{ab}(u) = \sqrt{(a, b)}\eta_a(u + b)\eta_b(u). \tag{13.}\]
By \(ab\) or \(a + b\) I denote the system of the \(\varrho\) quantities \(\frac{1}{2}(a_\lambda + b_\lambda)\) or also the system of the \(2\varrho\) integers \(r_\alpha + s_\alpha\). Now I set\FA{q-F36-1-14}
\[\vartheta[a](u) = \vartheta_a(u) = \frac{\vartheta(u + a)}{\eta_a(u)}. \tag{14.}\]
The sign \(a\), by which I understand the system of the \(\varrho\) quantities \(\frac{1}{2}a_\lambda\) or the system of the \(2\varrho\) indices \(r_\alpha\), I call the characteristic of the function \(\vartheta_a(u)\). From this definition it follows that
\[\vartheta_a(u + b) = \frac{\vartheta(u + a + b)}{\eta_a(u + b)}, \quad \vartheta_{ab}(u) = \frac{\vartheta(u + a + b)}{\eta_{ab}(u)}\]
and consequently, by formula \Go{en-q-F36-1-13}{(13.)}, we have the equation\FA{q-F36-1-15}
\[\vartheta_a(u + b) = \sqrt{(a, b)}\vartheta_{ab}(u)\eta_b(u), \tag{15.}\]
which is a generalization of equation \Go{en-q-F36-1-14}{(14.)}. Used especially often is the following formula, which flows from this equation: If \(u + v = w + s\), and if \(a\), \(b\), \(c\), \(d\), \(p\) mean half periods or characteristics, then
\[\frac{\vartheta_a(u + p)\vartheta_b(v + p)}{\vartheta_c(w + p)\vartheta_d(s + p)} = \frac{\sqrt{(ab, p)}}{\sqrt{(cd, p)}} \frac{\vartheta_{ap}(u)\vartheta_{bp}(v)}{\vartheta_{cp}(w)\vartheta_{dp}(s)}. \tag{16.}\]
By equation \Go{en-q-F36-1-5}{(5.)} we have
\[\vartheta_{abb}(u) = \vartheta[a + 2b](u) = \frac{\vartheta(u + a + 2b)}{\eta[a + 2b](u)} = \frac{\vartheta(u + a)\eta[2b](u + a)}{\eta[a + 2b](u)},\]
and consequently
\[\frac{\vartheta_a(u)}{\vartheta_{abb}(u)} = \frac{\eta[2b + a](u)}{\eta[2b](u + a)\eta_a(u)} = \sqrt{(2b, a)} = (b, a),\]
and so\FA{q-F36-1-17}
\[\vartheta_{abb}(u) = (b, a)\vartheta_a(u). \tag{17.}\]
According to this formula the expression \(\vartheta_a(u)\), if we give \NFolio{F36}{43}the numbers \(r_1\), \(\ldots\) \(r_{2\varrho}\) all possible values, represents only \(2^{2\varrho}\) essentially different functions, which we get by assigning to each of the numbers \(r_1\), \(\ldots\) \(r_{2\varrho}\) the values 0 and 1. If in formula \Go{en-q-F36-1-15}{(15.)} we replace \(b\) by \(2b\), we get
\[\vartheta_a(u + 2b) = \sqrt{(a, 2b)}\vartheta_{abb}(u)\eta[2b](u).\]
So if we set\FA{q-F36-1-18}
\[((a, b)) = ((b, a)) = (a, b)(b, a) = E[\frac{1}{2}\sum\limits_{\alpha,\beta}k_{\alpha\beta}r_\alpha s_\beta], \tag{18.}\]
we get the formula
\[\vartheta_a(u + 2b) = ((a, b))\vartheta_a(u)\eta[2b](u), \tag{19.}\]
which is a generalization of formula \Go{en-q-F36-1-5}{(5.)} \Fn{In my works up to now (cf. this Journ. vol. 89, p. 190) I denoted the expressions \((a, b)\) and \(((a, b))\) by \(\binom{b}{a}\) and \((a, b)\).}.

If we set \(b = -a\) in equation \Go{en-q-F36-1-17}{(17.)}, we find
\[\vartheta[-a](u) = (a)\vartheta[a](u). \tag{20.}\]
Further
\[\vartheta[-a](-u) = \frac{\vartheta(-u - a)}{\eta[-a](-u)} = \frac{\mu\vartheta(u + a)}{\eta[a](u)},\]
and so
\[\vartheta[-a](-u) = \mu\vartheta[a](u), \tag{21.}\]
and consequently
\[\vartheta_a(-u) = (a)\mu\vartheta_a(u). \tag{22.}\]
The function \(\vartheta_a(u)\) is thus even or odd according as \((a) = +\mu\) or \(-\mu\), and accordingly the characteristic \(a\) is also called even or odd. So if among the \(2^{2\varrho}\) functions \(\vartheta_a(u)\) there are \(g\) even and \(h\) odd ones, then \(g + h = 2^{2\varrho}\) and by formula \Go{en-q-F36-1-8}{(8.)} \(g - h = 2^\varrho\), and consequently
\[g = 2^{\varrho-1}(2^\varrho + 1), \quad h = 2^{\varrho-1}(2^\varrho - 1).\]

It is now easy to carry over to the definitions given here all the theorems on the characteristics of the theta functions that I developed in my work \emph{\Go{en-F21}{Ueber das Additionstheorem der Thetafunctionen mehrerer Variabeln}} (this Journ. vol. 89). Between the symbols \Go{en-q-F36-1-7}{(7.)} and \Go{en-q-F36-1-18}{(18.)} there is the relation
\[((a, b)) = (a)(b)(ab). \tag{23.}\]
According as this expression is equal to \(+1\) or \(-1\), the two characteristics \(a\) and \(b\) are called \emph{syzygetic} or \emph{azygetic}. \NFolio{F36}{44}(This definition is applied only when \(a\) and \(b\) are group characteristics, that is, are to be considered as sums of an even number of the original characteristics.) Further, according as the expression
\[((a, b, c)) = (a)(b)(c)(abc) = (bc)(ca)(ab) = ((b, c))((c, a))((a, b)) = ((ab, ac))\]
is equal to \(+1\) or \(-1\), the three characteristics \(a\), \(b\), \(c\) are called syzygetic or azygetic. (This definition comes into consideration only when \(a\), \(b\), \(c\) are simple characteristics or sums of an odd number of them.) This expression remains unchanged when each of the three characteristics is increased by the same characteristic \(r\),
\[((ar, br, cr)) = ((a, b, c)).\]
A system of \(2\varrho + 2\) characteristics of which every three are azygetic is called a fundamental system. If \(r\) is an arbitrary characteristic, and if \(a_0\), \(a_1\), \(\ldots\) \(a_{2\varrho+1}\) form a fundamental system, then \(a_0r\), \(a_1r\), \(\ldots\) \(a_{2\varrho+1}r\) also form one. The \(2^{2\varrho}\) different fundamental systems that are obtained from one in this way I call a \emph{family} of fundamental systems. (Loc. cit. I called them a complex.) If \(a\), \(b\), \(c\), \(d\) are four characteristics of a fundamental system, if \(s\) is their sum, and if we replace these four by \(as\), \(bs\), \(cs\), \(ds\) while leaving the others unaltered, we again get a fundamental system. If the sum of the odd characteristics in the original fundamental system is equal to \(k\), then in the derived one it is equal to \(ks\).

\Head{\SecMark{F36-s2}{§ 2. The Jacobian functions of three variables}§ 2.}
\Head{The \emph{Jacobian} functions of three variables.}
In the case \(\varrho = 3\) I denote the 8 characteristics of an arbitrary fundamental system by \(a_0\), \(a_1\), \(\ldots\) \(a_7\) or still more simply by \([0]\), \([1]\), \(\ldots\) \([7]\). Among them there are either 3 or 7 odd ones. Their sum, which is an even characteristic, I denote by \(k\), the sum of all 8, which is \(\equiv 0 \pmod{2}\), by
\[[012 \ldots 7] = 2j. \tag{1.}\]
If \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are distinct numbers from 0 to 7, then \([k\alpha\beta]\) represents the 28 odd characteristics and \([k\alpha\beta\gamma\delta]\) the 35 even ones different from \([k]\). So if we use the sign \Go{en-q-F36-1-7}{(7.)} \Go{en-F36-s1}{§ 1}, we have
\[(k\alpha\beta) = -(k), \quad (k\alpha\beta\gamma\delta) = +(k). \tag{2.}\]
If \(r\) runs through all 64 characteristics, then \([0r]\), \([1r]\), \(\ldots\) \([7r]\) runs \NFolio{F36}{45}through a family of fundamental systems. Among them there are eight that consist of one even and seven odd characteristics, and 56 that consist of five even and three odd ones. In each of these 64 systems the sum of the odd characteristics is congruent to \(k\). To list all \(36\ldotp 64\) fundamental systems, it is enough to give one representative from each of the 36 families of 64 systems each. If \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\) are the eight numbers from 0 to 7 and if \(a = [\alpha\beta\gamma\delta] \equiv [\varkappa\lambda\mu\nu]\), then
\[[\alpha a], \quad [\beta a], \quad [\gamma a], \quad [\delta a], \quad [\varkappa], \quad [\lambda], \quad [\mu], \quad [\nu]\]
form a fundamental system in which the sum of the odd characteristics is congruent to \(ka\). Since the eight characteristics of the original fundamental system can be split in 35 ways into two half-systems of four characteristics each, we get in this way (together with the original fundamental system) 36 representatives for the 36 families of fundamental systems. To each even characteristic \(k\) there corresponds a particular family, consisting of all those fundamental systems for which the sum of the odd characteristics is congruent to \(k\).

If \(ab = 2j\), then by formula \Go{en-q-F36-1-17}{(17.)} \Go{en-F36-s1}{§ 1} we have
\[(ja, ka)\vartheta[ka](u) = \vartheta[ka + 2j + 2a](u) = \vartheta[kb + 4a](u) = \vartheta[kb](u),\]
and so
\[\vartheta[kb](u) = (ja, ka)\vartheta[ka](u) = (j, k)(jk, a)(k)(ka)\vartheta[ka](u)\tag{3.}\]
and in particular\FA{q-F36-2-4}
\[\vartheta_{k0123}(u) = (j, k)(jk, 0123)\vartheta_{k4567}(u), \quad \vartheta_{k012345}(u) = -(j, k)(jk, 67)\vartheta_{k67}(u). \tag{4.}\]

If \(u\) is a variable (that is, a system of 3 variables \(u'\), \(u''\), \(u'''\)) and \(s\) a constant, and if \(\lambda\) moves from 0 to 7, then the eight products \(\vartheta_{k\lambda}(u)\vartheta_{k\lambda}(u + s)\) are linearly independent. For from the equation
\[\sum C_\lambda\vartheta_{k\lambda}(u)\vartheta_{k\lambda}(u + s) = 0\]
it follows, if we set \(u = [\alpha]\), that \(C_\alpha = 0\). Since there are no more than eight like-changing \emph{Jacobian} functions of degree two, there is therefore, if \(v\) and \(w\) are constants, a relation of the form
\[C\vartheta_k(u + v)\vartheta_k(u + w) = \sum\limits_\lambda C_\lambda\vartheta_{k\lambda}(u)\vartheta_{k\lambda}(u + v + w).\]
If we set \(u = [\alpha]\), we get \(C_\alpha\vartheta_k(0)\vartheta_k(v + w) = (\alpha)C\vartheta_{k\alpha}(v)\vartheta_{k\alpha}(w)\). The argument 0 that occurs here (that is, \(u' = u'' = u''' = 0\)) is not to be confused with the characteristic \([0]\). We thus find the following addition \NFolio{F36}{46}theorem, first established by Mr. \emph{Weber}:\FA{q-F36-2-5}
\[\vartheta_k(0)\vartheta_k(v + w)\vartheta_k(w + u)\vartheta_k(u + v) = \sum\limits_\lambda(\lambda)\vartheta_{k\lambda}(u)\vartheta_{k\lambda}(v)\vartheta_{k\lambda}(w)\vartheta_{k\lambda}(u + v + w). \tag{5.}\]

If \(a\) is an arbitrary characteristic, and if we replace the fundamental system of the characteristics \([\lambda]\) by that of the characteristics \([a\lambda]\), then \(k\) remains unchanged, and consequently we get\FA{q-F36-2-6}
\[\vartheta_k(0)\vartheta_k(v + w)\vartheta_k(w + u)\vartheta_k(u + v) = \sum\limits_\lambda(a\lambda)\vartheta_{ka\lambda}(u)\vartheta_{ka\lambda}(v)\vartheta_{ka\lambda}(w)\vartheta_{ka\lambda}(u + v + w). \tag{6.}\]

\Head{\SecMark{F36-s3}{§ 3. The values of the function φ(u) for the 63 half periods}§ 3.}
\Head{The values of the function \(\varphi(u)\) for the 63 half periods.}
Every \emph{Jacobian} function of degree two that is like-changing with \((\vartheta(u))^2\) can be brought to the form\FA{q-F36-3-1}
\[\varphi(u) = \sum\limits_\lambda{}_0^7 g_\lambda(\vartheta_{k0\lambda}(u))^2.\tag{1.}\]
If it vanishes for \(u = 0\), then \(g_0 = 0\). If in addition the terms of dimension two in its expansion are to vanish, then identically
\[\sum\limits_\lambda{}_1^7 g_\lambda(a'_\lambda u' + a''_\lambda u'' + a'''_\lambda u''')^2 = 0\]
must hold. Here
\[u_\lambda = a'_\lambda u' + a''_\lambda u'' + a'''_\lambda u''' \qquad (\lambda = 1, 2, \ldots 7)\]
denotes the sum of the terms of dimension one in the expansion of \(\vartheta_{k0\lambda}(u)\) in powers of \(u\). By that equation the ratios of the quantities \(g_\lambda\) are determined. If we use the abbreviation
\[f_{\alpha\beta\gamma} = (a_\alpha, a_\beta, a_\gamma) = |a_\lambda^{(\mu)}| \qquad \left(\begin{array}{l} \lambda = \alpha, \beta, \gamma \\ \mu = 1, 2, 3 \end{array}\right)\]
and set
\[g_1 = f_{246}f_{257}f_{347}f_{356} - f_{357}f_{346}f_{256}f_{247},\]
then
\[\pm g_\lambda = f_{\alpha\beta\gamma}f_{\alpha\beta'\gamma'}f_{\alpha'\beta\gamma'}f_{\alpha'\beta'\gamma} - f_{\alpha'\beta'\gamma'}f_{\alpha'\beta\gamma}f_{\alpha\beta'\gamma}f_{\alpha\beta\gamma'},\]
where the upper or lower sign is to be taken according as \(\lambda\alpha\alpha'\beta\beta'\gamma\gamma'\) is an even or an odd permutation of the numbers 1, 2, \(\ldots\) 7.

To calculate the determinants \(f_{\alpha\beta\gamma}\), I introduce the abbreviations
\[\vartheta_k(0) = c, \quad \vartheta_{k\alpha\beta\gamma\delta}(0) = c_{\alpha\beta\gamma\delta}, \tag{2.}\]
so that by formula \Go{en-q-F36-2-4}{(4.)}, \Go{en-F36-s2}{§ 2} we have
\[c_{\varkappa\lambda\mu\nu} = (j, k)(jk, \alpha\beta\gamma\delta)c_{\alpha\beta\gamma\delta}.\tag{3.}\]
If we now set \(a = [0]\), \(v = [57]\), \(w = [67]\) \NFolio{F36}{47}in formula \Go{en-q-F36-2-6}{(6.)} \Go{en-F36-s2}{§ 2}, we get
\[0 = \sum\limits_\lambda{}_1^4(\lambda, 567\lambda)c_{067\lambda}c_{075\lambda}\vartheta_{k056\lambda}(u)\vartheta_{k0\lambda}(u).\]
In calculating the sign we have to take into account that
\[((\beta, \gamma))((\gamma, \alpha))((\alpha, \beta)) = -1\tag{4.}\]
and consequently
\[((\alpha\beta, \gamma\delta)) = +1, \quad (\alpha\beta, \gamma\delta) = (\gamma\delta, \alpha\beta).\tag{5.}\]
From that formula it follows that
\[0 = \sum\limits_\lambda{}_1^4(\lambda, 567\lambda)c_{067\lambda}c_{075\lambda}c_{056\lambda}u_\lambda,\]
and, if we set \(u_1 = u_2 = 0\),
\[(3, 3567)c_{0367}c_{0375}c_{0356}f_{123} + (4, 4567)c_{0467}c_{0475}c_{0456}f_{124} = 0.\]
So if we set
\[f_{123} = l_{123}(1, 2)(2, 3)(3, 1)(123, 0)c_{0456}c_{0457}c_{0467}c_{0567},\]
then \(l_{123} = l_{124}\). Since besides this \(l_{123}\) remains unchanged when the indices are interchanged with one another, \(l_{\alpha\beta\gamma} = l\) is independent of the indices 1, 2, \(\ldots\) 7. Accordingly
\[\begin{gathered} g_1 = -l^4(23, 4567)(45, 67)\prod\limits_\nu{}_4^7(c_{012\nu}c_{013\nu})\ldotp\prod\limits_\nu{}_6^7(c_{014\nu}c_{015\nu}) \\ (c_{0246}c_{0257}c_{0347}c_{0356} - c_{0357}c_{0346}c_{0256}c_{0247}). \end{gathered}\]
But if we set \(u = [056]\), \(v = [047]\), \(w = [146]\) in formula \Go{en-q-F36-2-5}{(5.)} \Go{en-F36-s2}{§ 2}, we find\FA{q-F36-3-6}
\[\left\{\begin{aligned} (j, k)(0, 1)(2, 3)(4, 5)(6, 7)((0, 246))cc_{0123}&c_{0145}c_{0167} \\ &= c_{0246}c_{0257}c_{0347}c_{0356} - c_{0357}c_{0346}c_{0256}c_{0247}. \end{aligned}\right. \tag{6.}\]

So if we use the abbreviations
\[\varepsilon_{\alpha\beta} = (k\alpha)(\alpha, \beta) = -\varepsilon_{\beta\alpha}\tag{7.}\]
and\FA{q-F36-3-8}
\[\varepsilon = \prod\limits_{\alpha<\beta}{}_0^7\varepsilon_{\alpha\beta}, \tag{8.}\]
we get (cf. \emph{Schottky}, loc. cit. p. 29)
\[g_1 = l^4\varepsilon(j, k)(01)c\prod\limits_{\mu,\nu}{}_2^7c_{01\mu\nu},\]
where \(\mu\), \(\nu\) run through all the different pairs of two of the indices 2, 3, \(\ldots\) 7.

If \(a\) is any half period, I call the expression
\[h_a = \frac{\varphi(a)}{(\eta_a(0))^2}\tag{9.}\]
\NFolio{F36}{48}the reduced value of the function \(\varphi(u)\) for \(u = a\). It remains unchanged when \(a\) is replaced by a congruent half period. If we set \(u = [0\alpha]\) in equation \Go{en-q-F36-3-1}{(1.)}, we get \(c^2g_\alpha = (k0\alpha, 0\alpha)h_{0\alpha}\) and consequently
\[c^2\varphi(u) = \sum\limits_\lambda{}_0^7(k, 0\lambda)(0\lambda)h_{0\lambda}(\vartheta_{k0\lambda}(u))^2.\]
If we now make a definite choice of the constant factor of the function \(\varphi(u)\), we can set, according to the developments above,
\[h_{0\lambda} = -(j, k)(k, 0\lambda)c(\prod\limits_{\mu,\nu}c_{0\lambda\mu\nu}) \qquad (\lambda = 1, 2, \ldots 7),\]
where \(\mu\), \(\nu\) run through all pairs of the 6 indices different from 0 and \(\lambda\). In this whole calculation the index 0 is singled out. If we single out another index \(\alpha\), we find that for every index \(\beta\) different from \(\alpha\)\FA{q-F36-3-10}
\[h_{\alpha\beta} = -(j, k)(k, \alpha\beta)c(\prod\limits_{\mu,\nu}c_{\alpha\beta\mu\nu}). \tag{10.}\]
Since \(h_{\alpha0} = h_{0\alpha}\), the constant factor of \(\varphi(u)\) is chosen here in the same way as before, and accordingly\FA{q-F36-3-11}
\[c^2\varphi(u) = \sum\limits_\lambda(k, \alpha\lambda)(\alpha\lambda)h_{\alpha\lambda}(\vartheta_{k\alpha\lambda}(u))^2. \tag{11.}\]
The expression \(h_{\alpha\beta}\) remains unchanged not only when \(\alpha\) or \(\beta\), but also when \(k\) is replaced by a characteristic congruent to it mod. 2.

Now to calculate the reduced values of \(\varphi(u)\) for the remaining half periods as well, I consider another fundamental system. Let \(b = [0127]\) and
\[7' = 7b, \quad 0' = 0b, \quad 1' = 1b, \quad 2' = 2b, \quad 3' = 3, \quad 4' = 4, \quad 5' = 5, \quad 6' = 6,\]
and so \(k' = kb\) and \(j' \equiv j \pmod{2}\). Then by formula \Go{en-q-F36-3-10}{(10.)} we have
\[h_{3'4'} = -(j', k')(k', 3'4')\vartheta[k'](0)\prod\limits_{\mu',\nu'}\vartheta[k'3'4'\mu'\nu'](0).\]
But now
\[\vartheta[k'] = \vartheta[kb] = (j, k)(jk, b)\vartheta[k3456], \quad \vartheta[k'3'4'5'6'] = \vartheta[kjj] = (j, k)\vartheta[k].\]
If \(\mu\) runs through the numbers 0, 1, 2, 7 and \(\nu\) through the numbers 5, 6, then
\[\vartheta[k'3'4'\mu'\nu'] = \vartheta[k34\mu\nu bb] = (b, k34\mu\nu)\vartheta[k34\mu\nu]\]
and \(\prod(b, k34\mu\nu) = 1\). If \(\mu\) and \(\nu\) are two of the numbers 0, 1, 2, 7, and if \(\varrho\) and \(\sigma\) are the two others, then
\[\vartheta[k'3'4'\mu'\nu'] = \vartheta[k34\mu\nu bbb] = (b\mu\nu, k34\varrho\sigma)\vartheta[k34\varrho\sigma]\]
and \(\prod(b\mu\nu,\penalty300  k56\mu\nu) = (b,\penalty300  kb34)\). Hence
\[h_{3'4'} = -(j, k)(k, 34)c(\prod c_{34\mu\nu}) = h_{34}.\]

\NFolio{F36}{49}If further we set \(a = [0123]\), then
\[h_a = h_{3'7'} = -(j', k')(k', 3'7')\vartheta[k'](0)\prod\limits_{\mu',\nu'}\vartheta[k'3'7'\mu'\nu'](0).\]
But now
\[\vartheta[k'] = \vartheta[kb] = (3, kb)\vartheta[ka37].\]
If \(\mu\) runs through the numbers 0, 1, 2 and \(\nu\) through the numbers 4, 5, 6, then
\[\vartheta[k'3'7'\mu'\nu'] = \vartheta[k37\mu\nu bbb] = (7b, ka\mu\nu)\vartheta[ka\mu\nu]\]
and \(\prod(7b,\penalty300  ka\mu\nu) = (7b,\penalty300  kb)\). If \(\mu\) and \(\nu\) are two of the numbers 0, 1, 2, and \(\varrho\) is the third, then
\[\vartheta[k'3'7'\mu'\nu'] = \vartheta[k37\mu\nu] = (\varrho, k37\mu\nu)\vartheta[ka7\varrho]\]
and \(\prod(\varrho,\penalty300  k37\mu\nu) = -(3a,\penalty300  37k)\). If \(\mu\) and \(\nu\) are two of the numbers 4, 5, 6, and \(\varrho\) is the third, then
\[\begin{aligned} \vartheta[k'3'7'\mu'\nu'] &= \vartheta[k37\mu\nu bb] = (b, k37\mu\nu)\vartheta[k37\mu\nu] \\ &= (k)(jkb, ka3\varrho)\vartheta[k012\varrho] = (k)(jkb3, ka3\varrho)\vartheta[ka3\varrho]\end{aligned}\]
and \(\prod(k)(jkb3,\penalty300  ka3\varrho) = (k)(jkb3,\penalty300  k37)\). Hence
\[h_a = (ja, a)(\prod\limits_{\mu,\nu}\vartheta[ka\mu\nu](0)), \tag{12.}\]
where \(\mu\) runs through the numbers 0, 1, 2, 3 and \(\nu\) through the numbers 4, 5, 6, 7. Or we have\FA{q-F36-3-13}
\[h_{\alpha\beta\gamma\delta} = (j, \alpha\beta\gamma\delta)\prod\limits_\nu(c_{\beta\gamma\delta\nu}c_{\alpha\gamma\delta\nu}c_{\alpha\beta\delta\nu}c_{\alpha\beta\gamma\nu}), \tag{13.}\]
where \(\nu\) runs through the four indices different from \(\alpha\), \(\beta\), \(\gamma\), \(\delta\). The characteristics of the 16 even theta functions whose values at zero occur in the product \(h_a\) are all the even characteristics that give an odd characteristic when added to \(a\). Since
\[\vartheta[k4567\mu\nu] = (ja, ka\mu\nu)\vartheta[k0123\mu\nu],\]
we have
\[h_{0123} = h_{4567}. \tag{14.}\]
The 63 constants \(h_a\) defined in this way, where \(a\) means any one of the 63 different nonvanishing group characteristics, remain unchanged when the characteristics \(j\), \(k\), \([0]\), \(\ldots\) \([7]\) are altered (mod. 2), or when any other fundamental system is taken as the basis for calculating them instead of the original one. If \(a\) is the vanishing group characteristic, which I denote by 0, I set \(h_0 = 0\).

In the same way in which formula \Go{en-q-F36-2-5}{(5.)} \Go{en-F36-s2}{§ 2} was obtained above, we find the equation\FA{q-F36-3-15}
\[(\vartheta_k(0))^2\varphi(u) = \sum\limits_\lambda{}_0^7(kb\lambda, b\lambda)h_{b\lambda}(\vartheta_{kb\lambda}(u))^2, \tag{15.}\]
\NFolio{F36}{50}where \(b\) is any characteristic. If, for example, \(b = [012]\), then \(\varphi(u)\) is thereby expressed by three odd and five even theta functions. If further we choose another fundamental system instead of the original one, by setting \(a = [0123]\) and \(0' = 0a\), \(\ldots\) \(3' = 3a\), \(4' = 4\), \(\ldots\) \(7' = 7\), we get\FA{q-F36-3-16}
\[(\vartheta_{ka}(0))^2\varphi(u) = \sum\limits_\lambda{}_0^3(kb\lambda, ab\lambda)h_{ab\lambda}(\vartheta_{kb\lambda}(u))^2 + \sum\limits_\lambda{}_4^7(kab\lambda, b\lambda)h_{b\lambda}(\vartheta_{kab\lambda}(u))^2. \tag{16.}\]
Comparing formulas \Go{en-q-F36-3-15}{(15.)} and \Go{en-q-F36-3-16}{(16.)} shows that \(\varphi(u)\) does not, as one might think, contain the quantity \(c = \vartheta_k(0)\) as a denominator. The latter formula even allows us to determine the expression into which \(\varphi(u)\) passes if \(c = 0\). (Cf. formula \Go{en-q-F36-14-17}{(17.)} \Go{en-F36-s14}{§ 14}). If we choose \(b = [0]\) in it, then, because the quantities \(h_{\alpha\beta}\) all vanish for \(c = 0\), we get
\[c_a^2\varphi(u) = (k, a)h_a(\vartheta_k(u))^2.\]
Likewise, if \(ka\) is any even characteristic different from \(k\), and if \(c_a = 0\), we have
\[c^2\varphi(u) = (ka, a)h_a(\vartheta_{ka}(u))^2.\]
In the hyperelliptic case, therefore, \(\varphi(u)\) passes, apart from a constant factor, into the square of that even theta function which vanishes for \(u = 0\). Now the simplicity with which this case can be settled rests essentially on the existence of this theta function of degree one that vanishes to the second order; and this explains the significance that the adjunction of the irrational function \(\sqrt{\varphi(u)}\) has for the general theory. If no value of an even theta function at zero vanishes, this function cannot be single-valued. For otherwise it would be a \emph{Jacobian} function of degree one whose expansion begins with the terms of dimension two (or higher). But under the assumption made, the expansion of every such function of degree one begins with the terms of dimension zero or one, according as it is even or odd.

I now give the product of the values at zero of all 36 even theta functions a definite sign, by setting
\[h = (j, k)c(\prod\limits_{\lambda,\mu,\nu}c_{0\lambda\mu\nu}),\tag{17.}\]
where \(\lambda\), \(\mu\), \(\nu\) run through all the different triples of the numbers 1, 2, \(\ldots\) 7. For this expression remains unchanged when any one of the characteristics used in forming it is altered mod. 2, further also when another characteristic is singled out instead of \([0]\), and finally when any \NFolio{F36}{51}other fundamental system is chosen instead of the original one.

By an easy calculation we now find the relations\FA{q-F36-3-18}
\[\prod\limits_\nu h_{\alpha\nu} = -c^4h^3, \tag{18.}\]
where \(\nu\) runs through the seven indices different from \(\alpha\), and\FA{q-F36-3-19}
\[h_{\alpha\beta}h_{\alpha\gamma}h_{\alpha\delta}h_{\beta\gamma}h_{\beta\delta}h_{\gamma\delta} = h^2c^4c_{\alpha\beta\gamma\delta}^4h_{\alpha\beta\gamma\delta}. \tag{19.}\]
Further we get the equation\FA{q-F36-3-20}
\[h_{\beta\gamma}h_{\gamma\alpha}h_{\alpha\beta} = -hg_{\alpha,\beta,\gamma}^2, \tag{20.}\]
where\FA{q-F36-3-21}
\[\pm g_{\alpha,\beta,\gamma} = c(\prod\limits_\nu c_{\alpha\beta\gamma\nu}).\tag{21.}\]
Here \(\nu\) runs through the five of the indices 0, 1, \(\ldots\) 7 that are different from \(\alpha\), \(\beta\), \(\gamma\). Finally
\[h_{\alpha\beta\gamma\varkappa}h_{\alpha\beta\gamma\lambda}h_{\varkappa\lambda} = -hg_{\varkappa,\lambda,\alpha\beta\gamma}^2, \tag{22.}\]
where\FA{q-F36-3-23}
\[\pm g_{\varkappa,\lambda,\alpha\beta\gamma} = c_{\varkappa\lambda\beta\gamma}c_{\varkappa\lambda\gamma\alpha}c_{\varkappa\lambda\alpha\beta}c_{\varkappa\lambda\beta'\gamma'}c_{\varkappa\lambda\gamma'\alpha'}c_{\varkappa\lambda\alpha'\beta'},\tag{23.}\]
and \(\varkappa\), \(\lambda\), \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) are the eight indices 0, 1, \(\ldots\) 7. These two formulas can be summed up as follows: If \(a\) and \(b\) are two azygetic characteristics, then
\[h_ah_bh_{ab} = -h(\prod\limits_r\vartheta_r(0))^2, \tag{24.}\]
where \(r\) runs through the six even characteristics for which \(ar\) and \(br\) (and consequently also \(abr\)) are odd. In a similar way it can be shown: If \(a\) and \(b\) are two different nonvanishing syzygetic characteristics, then\FA{q-F36-3-25}
\[\frac{h_ah_b}{h_{ab}} = (\prod\limits_r\vartheta_r(0))^2, \tag{25.}\]
where \(r\) runs through the eight even characteristics for which \(ar\) and \(br\) are odd, and consequently \(abr\) is even.

\Head{\SecMark{F36-s4}{§ 4. The square roots of the values of φ(u) at the half-periods}§ 4.}
\Head{The square roots of the values of \(\varphi(u)\) at the half-periods.}
I will use the formulas just developed to express the square roots of the 63 quantities \(h_a\) in terms of seven of those roots. Up to this point, whenever a characteristic has been singled out, it has only appeared to be so; from now on I will single out the even characteristic \(k\) and the corresponding family \NFolio{F36}{52}of fundamental systems. To settle the sign of the expression \Go{en-q-F36-3-21}{(21.)} \Go{en-F36-s3}{§ 3}, which was left undetermined above, I set\FA{q-F36-4-1}
\[g_{\alpha,\beta,\gamma} = (j, k)(j, \alpha\beta\gamma)(\alpha\beta\gamma, k)c(\prod\limits_\nu c_{\alpha\beta\gamma\nu}). \tag{1.}\]
Then by formula \Go{en-q-F36-3-13}{(13.)} \Go{en-F36-s3}{§ 3},\FA{q-F36-4-2}
\[g_{\beta,\gamma,\delta}g_{\alpha,\gamma,\delta}g_{\alpha,\beta,\delta}g_{\alpha,\beta,\gamma} = (\alpha\beta\gamma\delta, k)c^4c_{\alpha\beta\gamma\delta}^4h_{\alpha\beta\gamma\delta}. \tag{2.}\]
It is also easy to find that\FA{q-F36-4-3}
\[\prod\limits_\lambda g_{\alpha,\beta,\lambda} = (j, \alpha\beta)(\alpha\beta, k)c^4h_{\alpha\beta}^2, \tag{3.}\]
where \(\lambda\) runs through the six indices other than \(\alpha\) and \(\beta\), and finally that\FA{q-F36-4-4}
\[g_{0,1,2}g_{0,1,3}g_{0,1,4}g_{2,3,4} = -(j, 567)(234, k)c^2h_{01}g_{5,6,7}. \tag{4.}\]
I now attach to \(h_a\) the sign with which it occurs in formula \Go{en-q-F36-3-15}{(15.)} \Go{en-F36-s3}{§ 3} and set\FA{q-F36-4-5}
\[(ka, a)h_a = g_a^2, \tag{5.}\]
so that\FA{q-F36-4-6}
\[g_{\alpha\beta}^2 = -(\alpha\beta, k)h_{\alpha\beta} = -(j, k)(\alpha\beta)c(\prod\limits_{\mu,\nu}c_{\alpha\beta\mu\nu})\tag{6.}\]
and\FA{q-F36-4-7}
\[g_{\alpha\beta\gamma\delta}^2 = (\alpha\beta\gamma\delta, k)h_{\alpha\beta\gamma\delta} = (j, \alpha\beta\gamma\delta)(\alpha\beta\gamma\delta, k)\prod\limits_\nu(c_{\beta\gamma\delta\nu}c_{\alpha\gamma\delta\nu}c_{\alpha\beta\delta\nu}c_{\alpha\beta\gamma\nu}). \tag{7.}\]
If, further,
\[h = g^2, \tag{8.}\]
then by formula \Go{en-q-F36-3-20}{(20.)} \Go{en-F36-s3}{§ 3},
\[(g_{\beta\gamma}g_{\gamma\alpha}g_{\alpha\beta})^2 = (gg_{\alpha,\beta,\gamma})^2,\]
and by formula \Go{en-q-F36-3-18}{(18.)} \Go{en-F36-s3}{§ 3},
\[(\prod\limits_\nu g_{\alpha\nu})^2 = (c^2g^3)^2.\]
I now choose the signs of the seven roots \(g_{01}\), \(\ldots\) \(g_{07}\) arbitrarily, and then choose the sign of \(g\) so that
\[\prod\limits_\nu g_{0\nu} = (j, k)(j, 0)(0, k)\varepsilon c^2g^3,\]
where \(\varepsilon\) is the sign introduced by equation \Go{en-q-F36-3-8}{(8.)} \Go{en-F36-s3}{§ 3}. I now define the sign of \(g_{\alpha\beta}\) \((\alpha,\penalty300  \beta = 1,\penalty300  2,\penalty300  \ldots 7)\) by the equation
\[g_{0\alpha}g_{0\beta}g_{\alpha\beta} = gg_{0,\alpha,\beta},\]
so that
\[g_{\alpha\beta} = g_{\beta\alpha}.\tag{9.}\]
\NFolio{F36}{53}From equations \Go{en-q-F36-3-19}{(19.)} \Go{en-F36-s3}{§ 3} and \Go{en-q-F36-4-2}{(2.)} it follows that
\[(g_{0\alpha}g_{0\beta}g_{0\gamma}g_{\beta\gamma}g_{\gamma\alpha}g_{\alpha\beta})^2 = g^4g_{0,\beta,\gamma}g_{0,\gamma,\alpha}g_{0,\alpha,\beta}g_{\alpha,\beta,\gamma}.\]
Dividing this equation by the equations
\[g_{0\beta}g_{0\gamma}g_{\beta\gamma} = gg_{0,\beta,\gamma}, \quad g_{0\gamma}g_{0\alpha}g_{\gamma\alpha} = gg_{0,\gamma,\alpha}, \quad g_{0\alpha}g_{0\beta}g_{\alpha\beta} = gg_{0,\alpha,\beta},\]
we find\FA{q-F36-4-10}
\[g_{\beta\gamma}g_{\gamma\alpha}g_{\alpha\beta} = gg_{\alpha,\beta,\gamma}. \tag{10.}\]
Further, by formula \Go{en-q-F36-4-3}{(3.)},
\[(\prod\limits_\nu g_{0\nu})(\prod\limits_\nu g_{1\nu}) = (\prod\limits_\lambda{}_2^7g_{01}g_{0\lambda}g_{1\lambda}) : g_{01}^4 = g^6(\prod\limits_\lambda g_{0,1,\lambda}) : g_{01}^4 = (j, 01)(01, k)c^4g^6,\]
and consequently
\[(\prod\limits_\nu g_{1\nu}) = (j, k)(j, 1)(1, k)\varepsilon c^2g^3,\]
and in general\FA{q-F36-4-11}
\[\prod\limits_\nu g_{\alpha\nu} = (j, k)(j, \alpha)(\alpha, k)\varepsilon c^2g^3. \tag{11.}\]
These formulas show that in the above definition of the 28 roots \(g_{\alpha\beta}\) none of the eight indices 0, 1, \(\ldots\) 7 is singled out over any other.

The expression
\[\varepsilon_{\alpha\beta\gamma\delta} = \varepsilon_{\alpha\beta}\varepsilon_{\alpha\gamma}\varepsilon_{\alpha\delta}\varepsilon_{\beta\gamma}\varepsilon_{\beta\delta}\varepsilon_{\gamma\delta}\tag{12.}\]
changes sign when any two of the four indices \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are interchanged. It can be put in the form
\[\varepsilon_{\alpha\beta\gamma\delta} = (\beta\gamma\delta, \alpha)(\gamma, \delta)(\delta, \beta)(\beta, \gamma)\tag{13.}\]
and is related to the sign \(\varepsilon\) by\FA{q-F36-4-14}
\[\varepsilon_{\alpha\beta\gamma\delta}\varepsilon_{\varkappa\lambda\mu\nu} = \pm(\alpha\beta\gamma\delta)\varepsilon. \tag{14.}\]
Here, as in all the formulas that follow, the upper or lower sign is to be taken according as \(\alpha\beta\gamma\delta\varkappa\lambda\mu\nu\) is an even or an odd permutation of the numbers 0, 1, \(\ldots\) 7. From formulas \Go{en-q-F36-3-19}{(19.)} \Go{en-F36-s3}{§ 3} and \Go{en-q-F36-4-5}{(5.)} it follows that
\[(c^2c_{\alpha\beta\gamma\delta}^2g^2g_{\alpha\beta\gamma\delta})^2 = (g_{\alpha\beta}g_{\alpha\gamma}g_{\alpha\delta}g_{\beta\gamma}g_{\beta\delta}g_{\gamma\delta})^2.\]
I therefore define the root \(g_{\alpha\beta\gamma\delta}\) by the equation \Fn{The quantities \(g_{\alpha\beta}\) and \(g_{\alpha\beta\gamma\delta}\) are chosen so that the relations among the sigma functions no longer contain any sign which, like \((a, b)\), can be calculated only if the characteristics have been chosen in a definite way. This requirement can be met only by introducing alternating expressions.}\FA{q-F36-4-15}
\[c^2c_{\alpha\beta\gamma\delta}^2g^2g_{\alpha\beta\gamma\delta} = \pm\varepsilon_{\varkappa\lambda\mu\nu}g_{\alpha\beta}g_{\alpha\gamma}g_{\alpha\delta}g_{\beta\gamma}g_{\beta\delta}g_{\gamma\delta}. \tag{15.}\]
\NFolio{F36}{54}Thus \(g_{\alpha\beta\gamma\delta}\) changes sign when any two of the indices \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are interchanged. I stipulate that both \(g_{\alpha\beta}\) and \(g_{\alpha\beta\gamma\delta}\) are zero if two of the indices are equal. By the above definition,
\[\begin{aligned} \frac{g_{1234}}{g_{0567}} &= \frac{\varepsilon_{0567}g_{12}g_{13}g_{14}g_{23}g_{24}g_{34}}{\varepsilon_{1234}g_{05}g_{06}g_{07}g_{56}g_{57}g_{67}} = \frac{\varepsilon_{0567}(g_{01}g_{02}g_{12})(g_{01}g_{03}g_{13})(g_{01}g_{04}g_{14})(g_{23}g_{24}g_{34})}{\varepsilon_{1234}g_{01}^2(g_{01}g_{02} \cdots g_{07})(g_{56}g_{57}g_{67})} \\ &= \frac{(j, k)(j, 0)(0, k)\varepsilon\varepsilon_{1234}\varepsilon_{0567}g_{0,1,2}g_{0,1,3}g_{0,1,4}g_{2,3,4}}{c^2g_{01}^2g_{5,6,7}}. \end{aligned}\]
Now by formula \Go{en-q-F36-4-4}{(4.)},
\[g_{0,1,2}g_{0,1,3}g_{0,1,4}g_{2,3,4} = (j, 567)(567, k)c^2g_{01}^2g_{5,6,7},\]
and by formula \Go{en-q-F36-4-14}{(14.)},
\[\varepsilon\varepsilon_{1234}\varepsilon_{0567} = (0567) = ((k, 0567)),\]
so that
\[g_{1234} = (j, k)(jk, 0567)g_{0567},\]
and in general\FA{q-F36-4-16}
\[g_{\alpha\beta\gamma\delta} = \pm(j, k)(jk, \alpha\beta\gamma\delta)g_{\varkappa\lambda\mu\nu}. \tag{16.}\]
Equations \Go{en-q-F36-4-10}{(10.)} and \Go{en-q-F36-4-15}{(15.)} give\FA{q-F36-4-17}
\[\left\{\begin{aligned} c^2c_{0123}^2g_{01}g_{0123} &= \varepsilon_{4567}g_{0,1,2}g_{0,1,3}g_{23}, \\ c^2c_{0124}^2g_{01}g_{0124} &= -\varepsilon_{3567}g_{0,1,2}g_{0,1,4}g_{24},\end{aligned}\right. \tag{17.}\]
and hence
\[c^4c_{0123}^2c_{0124}^2g_{01}^2(g_{0123}g_{0124}g_{34}) = -\varepsilon_{4567}\varepsilon_{3567}gg_{0,1,2}(g_{0,1,2}g_{0,1,3}g_{0,1,4}g_{2,3,4}),\]
so that by \Go{en-q-F36-4-4}{(4.)},
\[c^2c_{0123}^2c_{0124}^2(g_{0123}g_{0124}g_{34}) = -(567, 34)(j, 567)(567, k)gg_{0,1,2}g_{5,6,7}.\]
Thus if we set\FA{q-F36-4-18}
\[g_{\alpha\beta\gamma\varkappa}g_{\alpha\beta\gamma\lambda}g_{\varkappa\lambda} = gg_{\varkappa,\lambda,\alpha\beta\gamma}, \tag{18.}\]
we have
\[c^2c_{0123}^2c_{0124}^2g_{3,4,012} = -(567, 34)(j, 567)(567, k)g_{0,1,2}g_{5,6,7},\tag{19.}\]
or by formula \Go{en-q-F36-4-1}{(1.)},\FA{q-F36-4-20}
\[\left\{\begin{aligned} (j, 567)(567, k)(012, 34)&g_{3,4,012} \\ &= c_{3401}c_{3402}c_{3412}c_{3456}c_{3457}c_{3467} = c_{0125}c_{0126}c_{0127}c_{5670}c_{5671}c_{5672}. \end{aligned}\right. \tag{20.}\]
This fixes the sign of the expression \Go{en-q-F36-3-23}{(23.)} \Go{en-F36-s3}{§ 3} as well.

To make it easier to calculate with the 63 roots defined above, \NFolio{F36}{55}I mention the following formulas. From \Go{en-q-F36-4-1}{(1.)} and \Go{en-q-F36-4-17}{(17.)} it follows that\FA{q-F36-4-21}
\[\frac{g_{01}g_{0123}}{g_{23}} = (j, 23)(23, k)\varepsilon_{4567}\prod\limits_\lambda{}_4^7(c_{012\lambda}c_{013\lambda}). \tag{21.}\]
If we divide equation \Go{en-q-F36-4-6}{(6.)} for \(g_{01}^2\) by this equation, we find\FA{q-F36-4-22}
\[\frac{g_{01}g_{23}}{g_{0123}} = (j, k)(jk, 23)\varepsilon\varepsilon_{0123}cc_{0123}(\prod\limits_{\mu,\nu}{}_4^7c_{01\mu\nu}). \tag{22.}\]
Finally,
\[g_{0123}g_{0145} : g_{2345} = \frac{g_{23}g_{0123}}{g_{01}} \frac{g_{01}g_{0145}}{g_{45}} : \frac{g_{23}g_{2345}}{g_{45}},\]
and consequently by \Go{en-q-F36-4-21}{(21.)},\FA{q-F36-4-23}
\[\frac{g_{0123}g_{0145}}{g_{2345}} = -(jk, 01)(01, 67)(23, 45)\varepsilon c_{0124}c_{0125}c_{0134}c_{0135}c_{0236}c_{0237}c_{1236}c_{1237}. \tag{23.}\]
This also fixes all the signs that occur in taking square roots of equations \Go{en-q-F36-3-25}{(25.)} \Go{en-F36-s3}{§ 3}.

\Head{\SecMark{F36-s5}{§ 5. Representation of φ(u) and φa(u) in terms of the sigma functions}§ 5.}
\Head{Representation of \(\varphi(u)\) and \(\varphi_a(u)\) in terms of the sigma functions.}
I now set\FA{q-F36-5-1}
\[c\sigma_{\alpha\beta}(u) = g_{\alpha\beta}\vartheta_{k\alpha\beta}(u), \quad c\sigma_{\alpha\beta\gamma\delta}(u) = g_{\alpha\beta\gamma\delta}\vartheta_{k\alpha\beta\gamma\delta}(u), \quad c\sigma(u) = \vartheta_k(u). \tag{1.}\]
In these formulas \(\alpha\beta\) and \(\alpha\beta\gamma\delta\) are no longer to be read as sums of characteristics but only as indices. Then \(\sigma_{\alpha\beta}(u) = \sigma_{\beta\alpha}(u)\), while \(\sigma_{\alpha\beta\gamma\delta}(u)\) changes sign if two of the indices are interchanged. The expressions \(\sigma_{\alpha\beta}(u)\) and \(\sigma_{\alpha\beta\gamma\delta}(u)\) vanish identically if two of the indices are equal. By formulas \Go{en-q-F36-2-4}{(4.)} \Go{en-F36-s2}{§ 2} and \Go{en-q-F36-4-16}{(16.)} \Go{en-F36-s4}{§ 4},\FA{q-F36-5-2}
\[\sigma_{\alpha\beta\gamma\delta}(u) = \pm\sigma_{\varkappa\lambda\mu\nu}(u). \tag{2.}\]
If we set\FA{q-F36-5-3}
\[\sigma_{\alpha\beta\gamma\delta}(0) = f_{\alpha\beta\gamma\delta} = \frac{c_{\alpha\beta\gamma\delta}g_{\alpha\beta\gamma\delta}}{c}, \tag{3.}\]
then we also have\FA{q-F36-5-4}
\[f_{\alpha\beta\gamma\delta} = \pm f_{\varkappa\lambda\mu\nu}. \tag{4.}\]
Formulas \Go{en-q-F36-3-11}{(11.)} and \Go{en-q-F36-3-15}{(15.)} \Go{en-F36-s3}{§ 3} now take the form\FA{q-F36-5-5}
\[\varphi(u) = \sum\limits_\lambda(\sigma_{\alpha\lambda}(u))^2\tag{5.}\]
and
\[\varphi(u) = (\sigma_{\beta\gamma}(u))^2 + (\sigma_{\gamma\alpha}(u))^2 + (\sigma_{\alpha\beta}(u))^2 + \sum\limits_\lambda(\sigma_{\alpha\beta\gamma\lambda}(u))^2, \tag{6.}\]
where \(\lambda\) runs through all eight indices. Hence
\[\sum\limits_\lambda f_{\alpha\beta\gamma\lambda}^2 = 0. \tag{7.}\]
\NFolio{F36}{56}From the function \(\varphi(u)\) we derive a function \(\varphi_a(u)\) by increasing \(u\) by a half-period \(a\) and dropping the factor \((\eta_a(u))^2\). It is like-changing with \((\vartheta(u))^2\). Up to a constant factor, it is completely determined by the condition that its expansion in powers of \(u - a\) begins with the terms of dimension four. I choose the constant factors of \(\varphi_{\alpha\beta}(u)\) and \(\varphi_{\alpha\beta\gamma\delta}(u)\) so that\FA{q-F36-5-8}
\[\varphi_{\alpha\beta}(0) = 1, \quad \varphi_{\alpha\beta\gamma\delta}(0) = f_{\alpha\beta\gamma\delta}^2.\tag{8.}\]
Then
\[\varphi_{\alpha\beta\gamma\delta}(u) = \varphi_{\varkappa\lambda\mu\nu}(u). \tag{9.}\]
By formula \Go{en-q-F36-3-16}{(16.)} \Go{en-F36-s3}{§ 3}, for \(a = [0123]\) we have
\[((0b, a))\varphi_a(u) = \sum\limits_\lambda{}_0^3(kab\lambda, ab\lambda)h_{ab\lambda}(\vartheta_{kab\lambda}(u))^2 - \sum\limits_\lambda{}_4^7(kb\lambda, b\lambda)h_{b\lambda}(\vartheta_{kb\lambda}(u))^2. \tag{10.}\]
Thus for \(b = [0]\) we have\FA{q-F36-5-11}
\[\varphi_{0123} = \sigma_{0123}^2 + \sigma_{23}^2 + \sigma_{31}^2 + \sigma_{12}^2 - \sigma_{04}^2 - \sigma_{05}^2 - \sigma_{06}^2 - \sigma_{07}^2,\tag{11.}\]
for \(b = [123]\),
\[\varphi_{0123} = \sigma_{01}^2 + \sigma_{02}^2 + \sigma_{03}^2 - \sigma_{1234}^2 - \sigma_{1235}^2 - \sigma_{1236}^2 - \sigma_{1237}^2,\tag{12.}\]
and finally for \(b = [045]\),
\[\varphi_{0123} = \sigma_{67}^2 + \sigma_{0167}^2 + \sigma_{0267}^2 + \sigma_{0367}^2 - \sigma_{05}^2 - \sigma_{04}^2 - \sigma_{0456}^2 - \sigma_{0457}^2. \tag{13.}\]
Equations \Go{en-q-F36-5-5}{(5.)} and \Go{en-q-F36-5-11}{(11.)} give\FA{q-F36-5-14}
\[\varphi + \varphi_{\alpha\beta\gamma\delta} = \sigma_{\alpha\beta}^2 + \sigma_{\alpha\gamma}^2 + \sigma_{\alpha\delta}^2 + \sigma_{\beta\gamma}^2 + \sigma_{\beta\delta}^2 + \sigma_{\gamma\delta}^2 + \sigma_{\alpha\beta\gamma\delta}^2. \tag{14.}\]

We arrive at another representation of the function \(\varphi(u)\) by starting from the relation that Mr. \emph{Prym} has called \emph{Riemann}'s theta formula:\FA{q-F36-5-15}
\[\left\{\begin{aligned} 2^\varrho\vartheta_a(u + v')\vartheta_a(u - v')&\vartheta_a(u' + v)\vartheta_a(u' - v) \\ &= \sum\limits_r(ar)\vartheta_r(u + v)\vartheta_r(u - v)\vartheta_r(u' + v')\vartheta_r(u' - v'), \end{aligned}\right. \tag{15.}\]
where \(r\) runs through all characteristics. (Cf. this Journal, vol. 89, p. 201, \Go{en-q-F36-5-5}{(5.)}.) If we set \(\varrho = 3\), \(a = k\), \(u' = 0\), \(v' = v_\lambda\) and replace \(r\) by \(kr\), we find
\[8\vartheta_k(u + v_\lambda)\vartheta_k(u - v_\lambda)(\vartheta_k(v))^2 = \sum\limits_r(r)\vartheta_{kr}(u + v)\vartheta_{kr}(u - v)\vartheta_{kr}(v_\lambda)\vartheta_{kr}(-v_\lambda).\]
If \(v_0\), \(v_1\), \(\ldots\) \(v_7\) are eight arbitrary constants, any function \(\varphi(u)\) like-changing with \((\vartheta(u))^2\) can be put in the form
\[\varphi(u) = \sum\limits_\lambda C_\lambda\vartheta_k(u + v_\lambda)\vartheta_k(u - v_\lambda),\]
where the eight quantities \(C_\lambda\) are independent of \(u\). At \(u = r\) \NFolio{F36}{57}this gives \((k, r)h_r = \sum\limits_\lambda C_\lambda\vartheta_{kr}(v_\lambda)\vartheta_{kr}(-v_\lambda)\). We therefore multiply the equation derived above by \(C_\lambda\) and sum over \(\lambda\) to find
\[8(\vartheta_k(v))^2\varphi(u) = \sum\limits_r(kr, r)h_r\vartheta_{kr}(u + v)\vartheta_{kr}(u - v).\]
If we interchange \(u\) and \(v\) and combine the new equation with the original one by subtraction and addition, we get\FA{q-F36-5-16}
\[4((\sigma(v))^2\varphi(u) - (\sigma(u))^2\varphi(v)) = \mathop{\mathfrak{S}}\limits_{\alpha,\beta}\sigma_{\alpha\beta}(u + v)\sigma_{\alpha\beta}(u - v)\tag{16.}\]
and\FA{q-F36-5-17}
\[4((\sigma(v))^2\varphi(u) + (\sigma(u))^2\varphi(v)) = \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma}\sigma_{0\alpha\beta\gamma}(u + v)\sigma_{0\alpha\beta\gamma}(u - v),\tag{17.}\]
and in particular for \(v = u\),\FA{q-F36-5-18}
\[8(\sigma(u))^2\varphi(u) = \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma}f_{0\alpha\beta\gamma}\sigma_{0\alpha\beta\gamma}(2u). \tag{18.}\]
In these sums the index 0 is singled out only in appearance. If we set \(v = u + du\) in equation \Go{en-q-F36-5-16}{(16.)}, we find
\[8\sigma(u)(\varphi(u)d\sigma(u) - \frac{1}{2}\sigma(u)d\varphi(u)) = \mathop{\mathfrak{S}}\limits_{\alpha,\beta}\sigma_{\alpha\beta}(2u)du_{\alpha\beta}, \tag{19.}\]
where
\[u_{\alpha\beta} = a'_{\alpha\beta}u' + a''_{\alpha\beta}u'' + a'''_{\alpha\beta}u'''\tag{20.}\]
is the sum of the terms of dimension one in the expansion of \(\sigma_{\alpha\beta}(u)\).

Finally, \(\varphi(u)\) can also be represented in terms of a single odd theta function and its logarithmic derivatives of second order. (Cf. this Journal, vol. 96, p. 103.) Let
\[\vartheta(u_1, u_2, u_3) = \sum\limits_\alpha{}_1^3a_\alpha u_\alpha + \frac{1}{6}\sum a_{\alpha\beta\gamma}u_\alpha u_\beta u_\gamma + \cdots\]
be any one of the 28 odd functions. I claim that \(\varphi(u)\) can be formed by taking a linear combination of the seven functions
\[\begin{gathered} 2t_{01} = (\vartheta(u))^2, \quad t_{02} = \vartheta\frac{\partial^2\vartheta}{\partial u_1^2} - \frac{\partial\vartheta}{\partial u_1}\frac{\partial\vartheta}{\partial u_1}, \\ t_{03} = \vartheta\frac{\partial^2\vartheta}{\partial u_1\partial u_2} - \frac{\partial\vartheta}{\partial u_1}\frac{\partial\vartheta}{\partial u_2}, \quad \ldots \quad t_{07} = \vartheta\frac{\partial^2\vartheta}{\partial u_3^2} - \frac{\partial\vartheta}{\partial u_3}\frac{\partial\vartheta}{\partial u_3},\end{gathered}\]
and so can be put in the form
\[\varphi(u) = \sum\limits_\lambda{}_1^7C_\lambda t_{0\lambda}.\]
If we set
\[t_{11} = 0, \quad t_{12} = a_1^2, \quad t_{13} = a_1a_2, \quad \ldots \quad t_{17} = a_3^2,\]
then we must first have \(\sum\limits_\lambda C_\lambda t_{1\lambda} = 0\). If we also set \(t_{\lambda1} = -t_{1\lambda}\) and, when
\[t_{0\alpha} = \vartheta\frac{\partial^2\vartheta}{\partial u_\varkappa\partial u_\lambda} - \frac{\partial\vartheta}{\partial u_\varkappa}\frac{\partial\vartheta}{\partial u_\lambda}, \quad t_{0\beta} = \vartheta\frac{\partial^2\vartheta}{\partial u_\mu\partial u_\nu} - \frac{\partial\vartheta}{\partial u_\mu}\frac{\partial\vartheta}{\partial u_\nu},\]
\NFolio{F36}{58}set
\[t_{\alpha\beta} = a_\varkappa a_{\lambda\mu\nu} + a_\lambda a_{\varkappa\mu\nu} - a_\mu a_{\nu\varkappa\lambda} - a_\nu a_{\mu\varkappa\lambda},\]
then we must also have \(\sum\limits_\lambda C_\lambda t_{\alpha\lambda} = 0\). This gives seven homogeneous linear equations for the seven constants \(C_\lambda\). But since \(t_{\alpha\beta} = -t_{\beta\alpha}\) and \(t_{\alpha\alpha} = 0\), the determinant of these equations vanishes, and this proves the assertion above. If we also set \(t_{00} = 0\) and \(t_{\lambda0} = -t_{0\lambda}\), then
\[C\varphi(u) = |t_{\alpha\beta}|^{\frac{1}{2}} \qquad (\alpha, \beta = 0, 1, \ldots 7)\tag{21.}\]
is the \emph{Pfaff}ian function formed from the elements \(t_{\alpha\beta}\).

\Head{\SecMark{F36-s6}{§ 6. The function ψαβ(u)}§ 6.}
\Head{The function \(\psi_{\alpha\beta}(u)\).}
Of much the same importance as the even function \(\varphi(u)\), whose expansion begins with the terms of dimension four, are the odd theta functions of degree two whose expansions begin with the terms of dimension three. For each nonzero characteristic \(a\) there is only one such function, up to a constant factor, and I will denote it by \(\psi_a(u)\). If we decompose \(a\) in any of the six possible ways into two odd characteristics \(k\alpha\beta\) and \(k\gamma\delta\), then evidently
\[C\psi_a(u) = \begin{vmatrix} \sigma_{\alpha\beta}\frac{\partial\sigma_{\gamma\delta}}{\partial u'} - \sigma_{\gamma\delta}\frac{\partial\sigma_{\alpha\beta}}{\partial u'} & a'_{\alpha\beta} & a'_{\gamma\delta} \\ \sigma_{\alpha\beta}\frac{\partial\sigma_{\gamma\delta}}{\partial u''} - \sigma_{\gamma\delta}\frac{\partial\sigma_{\alpha\beta}}{\partial u''} & a''_{\alpha\beta} & a''_{\gamma\delta} \\ \sigma_{\alpha\beta}\frac{\partial\sigma_{\gamma\delta}}{\partial u'''} - \sigma_{\gamma\delta}\frac{\partial\sigma_{\alpha\beta}}{\partial u'''} & a'''_{\alpha\beta} & a'''_{\gamma\delta} \end{vmatrix}. \tag{1.}\]
The function \(\psi_a(u)\), like every odd function of degree two that is like-changing with it, vanishes at the half-period \(u = b\) if \(a\) and \(b\) are syzygetic. But if \(a\) and \(b\) are azygetic, then \(\psi_a(b)\), as we will see, is always different from zero. By setting \(u\) equal to a half-period that is azygetic with \(a\), we can determine the constant \(C\) with the help of the formulas developed in \Go{en-F36-s9}{§ 9} and § \Go{en-F36-s12}{12}, and thus find
\[\left|\sigma_{\alpha\gamma}\frac{\partial\sigma_{\beta\gamma}}{\partial u^{(\nu)}} - \sigma_{\beta\gamma}\frac{\partial\sigma_{\alpha\gamma}}{\partial u^{(\nu)}}, \quad a_{\alpha\gamma}^{(\nu)}, \quad a_{\beta\gamma}^{(\nu)}\right| = \frac{m}{f}(\prod\limits_\lambda f_{\alpha\beta\gamma\lambda})\psi_{\alpha\beta}(u), \tag{2.}\]
and if \(\alpha\beta\gamma\delta\) are four distinct indices,
\[\left|\sigma_{\alpha\beta}\frac{\partial\sigma_{\gamma\delta}}{\partial u^{(\nu)}} - \sigma_{\gamma\delta}\frac{\partial\sigma_{\alpha\beta}}{\partial u^{(\nu)}}, \quad a_{\alpha\beta}^{(\nu)}, \quad a_{\gamma\delta}^{(\nu)}\right| = -mf_{\alpha\beta\gamma\delta}^2p_{\alpha\beta,\gamma\delta}\psi_{\alpha\beta\gamma\delta}(u). \tag{3.}\]

\NFolio{F36}{59}If we set \(a = [01]\), \(v = [6]\), \(w = [7]\) in equation \Go{en-q-F36-2-6}{(6.)} \Go{en-F36-s2}{§ 2} and increase \(u\) by \([5]\), we find
\[\sum\limits_\lambda{}_2^5(\lambda, 567\lambda)c_{016\lambda}c_{017\lambda}\vartheta_{k015\lambda}(u)\vartheta_{k01567\lambda}(u) = 0,\]
or
\[\sum\limits_\lambda{}_2^4(\lambda, 567\lambda)c_{015\lambda}c_{016\lambda}c_{017\lambda}\vartheta_{k01567\lambda}(u)\frac{\vartheta_{k015\lambda}(u)}{c_{015\lambda}} + c_{0156}c_{0157}c_{0167}\vartheta_{k01}(u)\frac{\vartheta_{k0167}(u)}{c_{0167}} = 0.\]
The terms of dimension one must therefore vanish in the expression
\[\sum\limits_\lambda{}_2^4(\lambda, 567\lambda)c_{015\lambda}c_{016\lambda}c_{017\lambda}\vartheta_{k01567\lambda}(u)\frac{\vartheta_{k567\lambda}(u)}{c_{567\lambda}} + c_{0156}c_{0157}c_{0167}\vartheta_{k01}(u)\frac{\vartheta_k(u)}{c},\]
or, if we clear the denominators, in the expression\FA{q-F36-6-4}
\[\left\{\begin{aligned} &(567, 2)g_{0,1,2}\vartheta_{k0134}(u)\vartheta_{k34}(u) + (567, 3)g_{0,1,3}\vartheta_{k0142}(u)\vartheta_{k42}(u) \\ &+ (567, 4)g_{0,1,4}\vartheta_{k0123}(u)\vartheta_{k23}(u) + (567, 234)g_{0,1,234}\vartheta_k(u)\vartheta_{k01}(u) \\ &\qquad = \varepsilon_{01}(k567)c_{0234}c_{1234}\frac{g_{01}^2}{g}\psi_{01}(u). \end{aligned}\right. \tag{4.}\]
Among the odd theta functions of degree two with characteristic \([01]\) there are exactly four linearly independent ones. The four functions that make up the expression \(\psi_{01}(u)\) are such a set, so that the expression cannot vanish identically. For if we assume a linear relation among them,
\[C\vartheta_k(u)\vartheta_{k01}(u) + C_2\vartheta_{k0134}(u)\vartheta_{k34}(u) + C_3\vartheta_{k0142}(u)\vartheta_{k42}(u) + C_4\vartheta_{k0123}(u)\vartheta_{k23}(u) = 0,\]
and successively set \(u = [0234]\), \([02]\), \([03]\), \([04]\), we see that all the coefficients must be zero. Notice that the half-period \([01]\) is a period of these four functions and of every linear combination of them; that is, when \(u\) is increased by \([01]\), they change only by an exponential factor, and it is the same for each. Thus \(\psi_{01}(u)\) has period \([01]\), and its expansion therefore begins with the terms of dimension three not only at the origin but also at the point \([01]\) \Fn{If \(c = 0\), then \(\psi_{\alpha\beta}(u) = C_{\alpha\beta}\vartheta_k(u)\vartheta_{k\alpha\beta}(u)\).}. By formula \Go{en-q-F36-6-4}{(4.)}, \(\psi_{10} = -\psi_{01}\), and likewise \(\psi_{\beta\alpha}(u) = -\psi_{\alpha\beta}(u)\). If we increase \(u\) by \([0234]\) in the function \Go{en-q-F36-6-4}{(4.)}, then after dropping an exponential factor we get a function with characteristic \([01]\) determined up to a constant factor by the condition that its expansion at \([0234]\) (and hence also at \([1234]\)) begins with \NFolio{F36}{60}the terms of dimension three. It is
\[\sum\limits_\lambda{}_2^4g_{0,1,\lambda}\vartheta_{k0\lambda}(u)\vartheta_{k1\lambda}(u) + g_{0,1,234}\vartheta_{k0234}(u)\vartheta_{k1234}(u),\]
or, by \Go{en-q-F36-4-10}{(10.)} and \Go{en-q-F36-4-18}{(18.)} \Go{en-F36-s4}{§ 4}, up to a constant factor,\FA{q-F36-6-5}
\[\psi_{0234,1234} = \sum\limits_\lambda{}_2^4\sigma_{0\lambda}\sigma_{1\lambda} + \sigma_{0234}\sigma_{1234}. \tag{5.}\]
But the function \(\sum\limits_\lambda{}_5^7\sigma_{0\lambda}\sigma_{1\lambda} + \sigma_{0567}\sigma_{1567}\) has the same property, so it can differ from the expression \Go{en-q-F36-6-5}{(5.)} only by a constant factor. Setting \(u = 0\), we find that the factor is \(-1\). Consequently \(\sum\limits_\lambda{}_2^7\sigma_{0\lambda}\sigma_{1\lambda} = 0\), and in general\FA{q-F36-6-6}
\[\sum\limits_\lambda\sigma_{\alpha\lambda}(u)\sigma_{\beta\lambda}(u) = 0. \tag{6.}\]
If we set \(a = [01]\), \(v = [2]\), \(w = [3]\) in equation \Go{en-q-F36-2-6}{(6.)} \Go{en-F36-s2}{§ 2} and increase \(u\) by \([567]\), we find
\[\sum\limits_\lambda{}_4^7(\lambda, 567\lambda)c_{012\lambda}c_{013\lambda}\vartheta_{k4\lambda}(u)\vartheta_{k234\lambda}(u) = 0,\]
or
\[(4, 01)cc_{0124}c_{0134}\vartheta_{k23}(u)\frac{\vartheta_k(u)}{c} + \sum\limits_\lambda{}_5^7(\lambda, 567\lambda)c_{012\lambda}c_{013\lambda}c_{234\lambda}\vartheta_{k4\lambda}(u)\frac{\vartheta_{k234\lambda}(u)}{c_{234\lambda}} = 0.\]
Consequently the expansion of the function
\[(4, 01)cc_{0124}c_{0134}\vartheta_{k23}(u)\frac{\vartheta_{k0123}(u)}{c_{0123}} + \sum\limits_\lambda{}_5^7(\lambda, 567\lambda)c_{012\lambda}c_{013\lambda}c_{234\lambda}\vartheta_{k4\lambda}(u)\frac{\vartheta_{k014\lambda}(u)}{c_{014\lambda}}\]
begins with the terms of dimension three. Clearing the denominators gives\FA{q-F36-6-7}
\[\left\{\begin{aligned} \varepsilon_{01}(k4)(23, 567)c_{0234}c_{1234}\frac{g_{01}^2}{g}\psi_{01}(u) = {}&(234, 567)g_{0,1,4}\vartheta_{k23}(u)\vartheta_{k0123}(u) \\ &+ \sum\limits_\lambda{}_5^7(234, \lambda)g_{0,1,23\lambda}\vartheta_{k4\lambda}(u)\vartheta_{k014\lambda}(u). \end{aligned}\right. \tag{7.}\]
To see that the constant factor here is chosen in the same way as in equation \Go{en-q-F36-6-4}{(4.)}, set \(u = [04]\). Increasing \(u\) by \([0234]\), we find
\[\psi_{0234,1234} = \sigma_{04}\sigma_{14} - \sum\limits_\lambda{}_5^7\sigma_{023\lambda}\sigma_{123\lambda}. \tag{8.}\]
To see that the constant factor here is chosen in the same way as in equation \Go{en-q-F36-6-5}{(5.)}, set \(u = [23]\). Comparing the two formulas gives\FA{q-F36-6-9}
\[\sigma_{02}(u)\sigma_{12}(u) + \sigma_{03}(u)\sigma_{13}(u) + \sum\limits_\lambda\sigma_{023\lambda}(u)\sigma_{123\lambda}(u) = 0. \tag{9.}\]

To arrive at another representation of the function \(\psi_{\alpha\beta}(u)\), I start \NFolio{F36}{61}from formula \Go{en-q-F36-5-15}{(15.)} \Go{en-F36-s5}{§ 5} and increase each of its four variables by \(\frac{w}{2}\). It then reads\FA{q-F36-6-10}
\[\left\{\begin{aligned} &8\vartheta_k(u + v' + w)\vartheta_k(u - v')\vartheta_k(u' + v + w)\vartheta_k(u' - v) \\ = {}&\sum\limits_r(r)\vartheta_{kr}(u + v + w)\vartheta_{kr}(u - v)\vartheta_{kr}(u' + v' + w)\vartheta_{kr}(u' - v'). \end{aligned}\right. \tag{10.}\]
If we set \(v' = 0\), \(w = [01]\), \(u' = [23]\), we find\FA{q-F36-6-11}
\[\left\{\begin{aligned} &-8\vartheta_k(u)\vartheta_{k01}(u)\vartheta_{k23}(v)\vartheta_{k0123}(v) \\ = {}&\sum(r, 0123r)\vartheta_{kr23}(0)\vartheta_{kr0123}(0)\vartheta_{kr01}(u + v)\vartheta_{kr}(u - v). \end{aligned}\right. \tag{11.}\]
If we interchange \(u\) and \(v\) and subtract the new equation from the original one, we get
\[\begin{aligned} 8(\vartheta_k(v)\vartheta_{k01}(v)\vartheta_{k23}(u)&\vartheta_{k0123}(u) - \vartheta_k(u)\vartheta_{k01}(u)\vartheta_{k23}(v)\vartheta_{k0123}(v)) \\ &= \sum(r, 0123r)(1 - (k)(kr))\vartheta_{kr23}(0)\vartheta_{kr0123}(0)\vartheta_{kr01}(u + v)\vartheta_{kr}(u - v). \end{aligned}\]
In this sum \(r\) need run only through the characteristics for which \([kr23]\) and \([kr0123]\) are even and \([kr]\) is odd. A simple examination shows that this happens only if \(r = [0\lambda]\) or \(r = [1\lambda]\), and \(\lambda = 4,\penalty300  5,\penalty300  6,\penalty300  7\). Consequently
\[\Shrink{0.955}{\begin{aligned} 4(\vartheta_k(v)\vartheta_{k01}(v)\vartheta_{k23}(u)&\vartheta_{k0123}(u) - \vartheta_k(u)\vartheta_{k01}(u)\vartheta_{k23}(v)\vartheta_{k0123}(v)) \\ &= \sum\limits_\lambda{}_4^7(1, 0\lambda)(\lambda, 023\lambda)c_{023\lambda}c_{123\lambda}(\vartheta_{k0\lambda}(u + v)\vartheta_{k1\lambda}(u - v) - \vartheta_{k1\lambda}(u + v)\vartheta_{k0\lambda}(u - v)). \end{aligned}}\]
Multiply this equation by \((567, 4)g_{04}g_{14}\) and then form two more equations from it by cyclically permuting the indices 2, 3, 4. Adding the three equations so formed and then dividing by \(\varepsilon_{01}(k567)c_{0234}c_{1234}\) gives, by \Go{en-q-F36-6-4}{(4.)},
\[\begin{aligned} 4g_{01}(\vartheta_k(v)\vartheta_{k01}(v)\psi_{01}(u) &- \vartheta_k(u)\vartheta_{k01}(u)\psi_{01}(v)) \\ &= \sum\limits_\lambda{}_2^7C_\lambda(\vartheta_{k0\lambda}(u + v)\vartheta_{k1\lambda}(u - v) - \vartheta_{k1\lambda}(u + v)\vartheta_{k0\lambda}(u - v)). \end{aligned}\]
For \(\lambda = 2,\penalty300  3,\penalty300  4\) we have \(C_\lambda = g_{0\lambda}g_{1\lambda}\). Further,
\[-(5, 67)c_{0567}c_{1567}C_5 = \sum\limits_\lambda{}_2^4(\lambda, 67)g_{0\lambda}g_{1\lambda}c_{0\lambda67}c_{1\lambda67}.\]
But by formula \Go{en-q-F36-6-6}{(6.)} we have
\[\sum g_{0\lambda}g_{1\lambda}\vartheta_{k0\lambda}(u)\vartheta_{k1\lambda}(u) = 0,\]
and hence for \(u = [67]\),
\[\sum\limits_\lambda{}_2^5(\lambda, 67)g_{0\lambda}g_{1\lambda}c_{0\lambda67}c_{1\lambda67} = 0,\]
so that \(C_5 = g_{05}g_{15}\). Consequently\FA{q-F36-6-12}
\[\left\{\begin{aligned} &4(\sigma(v)\sigma_{\alpha\beta}(v)\psi_{\alpha\beta}(u) - \sigma(u)\sigma_{\alpha\beta}(u)\psi_{\alpha\beta}(v)) \\ = {}&\sum\limits_\lambda(\sigma_{\alpha\lambda}(u + v)\sigma_{\beta\lambda}(u - v) - \sigma_{\beta\lambda}(u + v)\sigma_{\alpha\lambda}(u - v)). \end{aligned}\right. \tag{12.}\]
\NFolio{F36}{62}From this, for \(v = du\), we find
\[2\psi_{\alpha\beta}(u)du_{\alpha\beta} = \sum\limits_\lambda(\sigma_{\beta\lambda}(u)d\sigma_{\alpha\lambda}(u) - \sigma_{\alpha\lambda}(u)d\sigma_{\beta\lambda}(u)),\]
and so by formula \Go{en-q-F36-6-6}{(6.)},\FA{q-F36-6-13}
\[\psi_{\alpha\beta}(u)du_{\alpha\beta} = \sum\limits_\lambda\sigma_{\beta\lambda}(u)d\sigma_{\alpha\lambda}(u) = -\sum\limits_\lambda\sigma_{\alpha\lambda}(u)d\sigma_{\beta\lambda}(u). \tag{13.}\]

If we add to equation \Go{en-q-F36-6-11}{(11.)} the equation we get by interchanging \(u\) and \(v\), and replace \(r\) by \([1r]\), we find\FA{q-F36-6-14}
\[\left\{\begin{aligned} &-8(\vartheta_k(v)\vartheta_{k01}(v)\vartheta_{k23}(u)\vartheta_{k0123}(u) + \vartheta_k(u)\vartheta_{k01}(u)\vartheta_{k23}(v)\vartheta_{k0123}(v)) \\ = {}&\sum(1, 0r)(r, 023r)(1 + (k)(kr1))\vartheta_{kr023}(0)\vartheta_{kr123}(0)\vartheta_{kr0}(u + v)\vartheta_{kr1}(u - v). \end{aligned}\right. \tag{14.}\]
Here \(r\) runs only through the characteristics for which \([kr023]\), \([kr123]\), and \([kr1]\), and hence also \([kr0]\), are even. Hence \(r = [\alpha\beta\gamma]\), where none of the three indices is 0 or 1.

If we further replace \([r]\) by \([1r]\) in formula \Go{en-q-F36-6-10}{(10.)} and set \(u' = 0\), \(v' = 0\), \(w = [01]\), we find
\[8\vartheta_k(v)\vartheta_{k01}(v)\vartheta_k(u)\vartheta_{k01}(u) = \sum\limits_r(1r, 0r)\vartheta_{kr0}(0)\vartheta_{kr1}(0)\vartheta_{kr0}(u + v)\vartheta_{kr1}(u - v);\]
and if we interchange \(u\) and \(v\) and add the new equation to the original one, we find\FA{q-F36-6-15}
\[\left\{\begin{aligned} &16\vartheta_k(v)\vartheta_{k01}(v)\vartheta_k(u)\vartheta_{k01}(u) \\ = {}&\sum\limits_r(1r, 0r)(1 + (k)(kr1))\vartheta_{kr0}(0)\vartheta_{kr1}(0)\vartheta_{kr0}(u + v)\vartheta_{kr1}(u - v). \end{aligned}\right. \tag{15.}\]
Here too we can only have \([r] = [\alpha\beta\gamma]\), with none of the three indices equal to 0 or 1.

Now multiply equation \Go{en-q-F36-6-14}{(14.)} by \(-(567, 4)g_{04}g_{14}\) and form two more equations from it by cyclically permuting the indices 2, 3, 4. Multiply equation \Go{en-q-F36-6-15}{(15.)} by \((567, 234)g_{0234}g_{1234}\), add the four equations so formed, and divide the sum by \(2\varepsilon_{01}(k567)c_{0234}c_{1234}\). By formula \Go{en-q-F36-6-4}{(4.)} this gives
\[4g_{01}(\vartheta_k(v)\vartheta_{k01}(v)\psi_{01}(u) + \vartheta_k(u)\vartheta_{k01}(u)\psi_{01}(v)) = \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma}C_{\alpha\beta\gamma}\vartheta_{k0\alpha\beta\gamma}(u + v)\vartheta_{k1\alpha\beta\gamma}(u - v),\]
where
\[\begin{aligned} -\varepsilon_{01}(k567)(1\alpha\beta\gamma, 0\alpha\beta\gamma)c_{0234}c_{1234}C_{\alpha\beta\gamma} = {}&(567, 2)(\alpha\beta\gamma, 34)g_{02}g_{12}\vartheta_{k034\alpha\beta\gamma}(0)\vartheta_{k134\alpha\beta\gamma}(0) \\ &+ (567, 3)(\alpha\beta\gamma, 24)g_{03}g_{13}\vartheta_{k024\alpha\beta\gamma}(0)\vartheta_{k124\alpha\beta\gamma}(0) \\ &+ (567, 4)(\alpha\beta\gamma, 23)g_{04}g_{14}\vartheta_{k023\alpha\beta\gamma}(0)\vartheta_{k123\alpha\beta\gamma}(0) \\ &- (567, 234)g_{0234}g_{1234}\vartheta_{k0\alpha\beta\gamma}(0)\vartheta_{k1\alpha\beta\gamma}(0). \end{aligned}\]
Hence \(C_{234} = g_{0234}g_{1234}\) and
\[\begin{aligned} -(5, 01)(235, 45)c_{0234}c_{1234}C_{235} = {}&(2, 45)g_{02}g_{12}c_{0245}c_{1245} \\ &+ (3, 45)g_{03}g_{13}c_{0345}c_{1345} + (4, 01)(234, 45)g_{0234}g_{1234}c_{0235}c_{1235}. \end{aligned}\]
\NFolio{F36}{63}But if we set \(u = [45]\) in formula \Go{en-q-F36-6-9}{(9.)}, we find
\[\begin{aligned} (2, 45)g_{02}g_{12}c_{0245}c_{1245} &+ (3, 45)g_{03}g_{13}c_{0345}c_{1345} \\ &+ (4, 01)(234, 45)g_{0234}g_{1234}c_{0235}c_{1235} + (5, 01)(235, 45)g_{0235}g_{1235}c_{0234}c_{1234} = 0, \end{aligned}\]
and consequently \(C_{235} = g_{0235}g_{1235}\). In the same way we find \(C_{\alpha\beta\gamma} = g_{0\alpha\beta\gamma}g_{1\alpha\beta\gamma}\) if two of the indices \(\alpha\), \(\beta\), \(\gamma\) are among 2, 3, 4. But the easiest way to see that this equation also holds when none or only one of those indices is among 2, 3, 4 is to increase \(u\) by \([01]\) in the equation we have derived and then use relation \Go{en-q-F36-2-4}{(4.)} \Go{en-F36-s2}{§ 2}. We find, for example, that \(C_{467} = -(jk, 01)C_{235}\) and \(C_{567} = -(jk, 01)C_{234}\). This gives the equation\FA{q-F36-6-16}
\[4(\sigma(v)\sigma_{\varkappa\lambda}(v)\psi_{\varkappa\lambda}(u) + \sigma(u)\sigma_{\varkappa\lambda}(u)\psi_{\varkappa\lambda}(v)) = \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma}\sigma_{\varkappa\alpha\beta\gamma}(u + v)\sigma_{\lambda\alpha\beta\gamma}(u - v). \tag{16.}\]
By \Go{en-q-F36-2-4}{(4.)} \Go{en-F36-s2}{§ 2} we can also write it as
\[\begin{aligned} 4(\sigma(v)\sigma_{\varkappa\lambda}(v)\psi_{\varkappa\lambda}(u) &+ \sigma(u)\sigma_{\varkappa\lambda}(u)\psi_{\varkappa\lambda}(v)) \\ &= \mathop{\mathfrak{S}'}\limits_{\alpha,\beta,\gamma}(\sigma_{\varkappa\alpha\beta\gamma}(u + v)\sigma_{\lambda\alpha\beta\gamma}(u - v) - \sigma_{\lambda\alpha\beta\gamma}(u + v)\sigma_{\varkappa\alpha\beta\gamma}(u - v)). \end{aligned}\]
The prime on the summation sign means that of each pair of triples of indices that together with \(\varkappa\), \(\lambda\) make up all eight indices, only one is to be used for \(\alpha\), \(\beta\), \(\gamma\). In particular, for \(u = v\), we have\FA{q-F36-6-17}
\[8\sigma(u)\sigma_{\varkappa\lambda}(u)\psi_{\varkappa\lambda}(u) = \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma}f_{\lambda\alpha\beta\gamma}\sigma_{\varkappa\alpha\beta\gamma}(2u) = -\mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma}f_{\varkappa\alpha\beta\gamma}\sigma_{\lambda\alpha\beta\gamma}(2u). \tag{17.}\]
Formulas \Go{en-q-F36-6-12}{(12.)}, \Go{en-q-F36-6-13}{(13.)}, \Go{en-q-F36-6-16}{(16.)}, and \Go{en-q-F36-6-17}{(17.)} show that \(\psi_{\varkappa\lambda}\) stands in the same relation to each of the six indices other than \(\varkappa\), \(\lambda\), something that is not apparent from the asymmetric equations \Go{en-q-F36-6-4}{(4.)} and \Go{en-q-F36-6-7}{(7.)}. From formulas \Go{en-q-F36-6-6}{(6.)} and \Go{en-q-F36-6-13}{(13.)} we also get the relation
\[\varphi(u)d\sigma_{\alpha\beta}(u) - \frac{1}{2}\sigma_{\alpha\beta}(u)d\varphi(u) = \sum\limits_\lambda\sigma_{\alpha\lambda}(u)\psi_{\beta\lambda}(u)du_{\beta\lambda} = \sum\limits_\lambda\sigma_{\beta\lambda}(u)\psi_{\alpha\lambda}(u)du_{\alpha\lambda}. \tag{18.}\]

\Head{\SecMark{F36-s7}{§ 7. The function ψαβγδ(u)}§ 7.}
\Head{The function \(\psi_{\alpha\beta\gamma\delta}(u)\).}
Setting \(a = [0]\), \(v = [13]\), \(w = [23]\) in formula \Go{en-q-F36-2-6}{(6.)} \Go{en-F36-s2}{§ 2} gives
\[\sum\limits_\lambda{}_4^7(\lambda, \lambda123)c_{013\lambda}c_{023\lambda}\vartheta_{k0\lambda}(u)\vartheta_{k012\lambda}(u) = 0.\]
So the terms of dimension one vanish in the function
\[\sum\limits_\lambda{}_4^7(\lambda, \lambda123)c_{012\lambda}c_{013\lambda}c_{023\lambda}\vartheta_{k0\lambda}(u)\frac{\vartheta_{k123\lambda}(u)}{c_{123\lambda}}.\]
Clearing the denominators gives \(\sum g_{0,\lambda,123}\vartheta_{k0\lambda}(u)\vartheta_{k123\lambda}(u)\) or, up to a constant factor, \(\psi_{0123}(u) = \sum\limits_\lambda\sigma_{0\lambda}(u)\sigma_{\lambda123}(u)\). The theta function of degree \NFolio{F36}{64}two with characteristic \([\alpha\beta\gamma\delta]\)\FA{q-F36-7-1}
\[\psi_{\alpha\beta\gamma\delta}(u) = \sum\limits_\lambda\sigma_{\alpha\lambda}(u)\sigma_{\lambda\beta\gamma\delta}(u)\tag{1.}\]
is therefore determined up to a constant factor by the condition that its expansion in powers of \(u\) begins with the terms of degree three. Hence \(\psi_{4567} = \sum\sigma_{4\lambda}\sigma_{\lambda567}\) can differ from \(\psi_{0123}\) only by a constant factor. Setting \(u = [04]\), we find that the factor is \(-1\). Likewise, in general (cf. formula \Go{en-q-F36-4-14}{(14.)} \Go{en-F36-s4}{§ 4}),\FA{q-F36-7-2}
\[\psi_{\alpha\beta\gamma\delta}(u) = \mp\psi_{\varkappa\lambda\mu\nu}(u). \tag{2.}\]
This equation shows that \(\psi_{\alpha\beta\gamma\delta}\) changes sign if two of the indices are interchanged. I stipulate that \(\psi_{\alpha\beta\gamma\delta}\), like \(\psi_{\alpha\beta}\), vanishes unless all the indices are distinct. The equations \(\psi_{0123} = -\psi_{1023}\) and \(\psi_{0123} = -\psi_{4567}\) give
\[\sum\limits_\lambda{}_4^7(\sigma_{0\lambda}\sigma_{\lambda123} + \sigma_{1\lambda}\sigma_{\lambda023}) = 0\tag{3.}\]
and
\[\sum\limits_\lambda{}_5^7\sigma_{0\lambda}\sigma_{\lambda123} + \sum\limits_\lambda{}_1^3\sigma_{4\lambda}\sigma_{\lambda567} = 0. \tag{4.}\]
To these I add the derivation of two relations of degree two with five terms. By formula \Go{en-q-F36-6-9}{(9.)} \Go{en-F36-s6}{§ 6},
\[\sum\limits_\varkappa\sigma_{\varkappa\lambda12}\sigma_{012\varkappa} = \sigma_{01}\sigma_{1\lambda} + \sigma_{02}\sigma_{2\lambda},\]
and hence
\[\sum\limits_{\varkappa,\lambda}\sigma_{\varkappa\lambda12}\sigma_{012\varkappa}\sigma_{012\lambda} = \sigma_{01}(\sum\limits_\lambda\sigma_{1\lambda}\sigma_{012\lambda}) + \sigma_{02}(\sum\limits_\lambda\sigma_{2\lambda}\sigma_{012\lambda}).\]
But since \(\sigma_{\varkappa\lambda12} = -\sigma_{\lambda\varkappa12}\), the terms of the sum on the left cancel in pairs, and consequently
\[\sigma_{10}\sigma_{12}(\sum\sigma_{1\lambda}\sigma_{012\lambda}) + \sigma_{20}\sigma_{21}(\sum\sigma_{2\lambda}\sigma_{012\lambda}) = 0.\]
If we interchange 0 with 1 and 0 with 2 and add the two equations so formed to the original one, we get \(\sum\sigma_{0\lambda}\sigma_{012\lambda} = 0\), and in general\FA{q-F36-7-5}
\[\sum\limits_\lambda\sigma_{\alpha\lambda}(u)\sigma_{\lambda\alpha\beta\gamma}(u) = 0. \tag{5.}\]
By this formula, equation \Go{en-q-F36-7-1}{(1.)} holds even when the indices \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are not all distinct. By formula \Go{en-q-F36-5-2}{(2.)} \Go{en-F36-s5}{§ 5}, \(\sigma_{0126} = -\sigma_{3457}\) and \(\sigma_{0127} = \sigma_{3456}\), and consequently\FA{q-F36-7-6}
\[\sum\limits_\lambda\sigma_{012\lambda}(u)\sigma_{345\lambda}(u) = 0. \tag{6.}\]
The equation \(\psi_{2345} = \psi_{1067}\) gives
\[\sigma_{20}\sigma_{0345} + \sum\limits_\varkappa{}_5^7\sigma_{2\varkappa}\sigma_{34\varkappa5} = -\sigma_{13}\sigma_{1245} + \sigma_{14}\sigma_{1235} - \sigma_{15}\sigma_{1234},\]
and in general for \(\lambda = 5,\penalty300  6,\penalty300  7\),
\[\sigma_{02}\sigma_{034\lambda} + \sum\limits_\varkappa{}_5^7\sigma_{2\varkappa}\sigma_{34\varkappa\lambda} = -\sigma_{13}\sigma_{124\lambda} + \sigma_{14}\sigma_{123\lambda} - \sigma_{1234}\sigma_{1\lambda}.\]
\NFolio{F36}{65}This formula also holds for \(\lambda = 3, 4\), and, if we multiply it by \(\sigma_{012\lambda}\), for every value of \(\lambda\). Summing over \(\lambda\), we find by \Go{en-q-F36-7-5}{(5.)} that
\[\sigma_{02}(\sum\sigma_{012\lambda}\sigma_{034\lambda}) + \sum\limits_\varkappa{}_5^7\sigma_{2\varkappa}(\sum\limits_\lambda\sigma_{012\lambda}\sigma_{34\varkappa\lambda}) = -\sigma_{13}(\sum\sigma_{012\lambda}\sigma_{124\lambda}) + \sigma_{14}(\sum\sigma_{012\lambda}\sigma_{123\lambda}).\]
By formula \Go{en-q-F36-7-6}{(6.)}, \(\sum\limits_\lambda\sigma_{012\lambda}\sigma_{34\varkappa\lambda} = 0\) for \(\varkappa = 5,\penalty300  6,\penalty300  7\). Hence by equation \Go{en-q-F36-6-9}{(9.)} \Go{en-F36-s6}{§ 6},
\[\sigma_{02}(\sum\sigma_{012\lambda}\sigma_{034\lambda}) = \sigma_{13}(\sigma_{01}\sigma_{41} + \sigma_{02}\sigma_{42}) - \sigma_{14}(\sigma_{01}\sigma_{31} + \sigma_{02}\sigma_{32}),\]
and consequently\FA{q-F36-7-7}
\[\sum\limits_\lambda\sigma_{012\lambda}(u)\sigma_{034\lambda}(u) = \sigma_{13}(u)\sigma_{24}(u) - \sigma_{14}(u)\sigma_{23}(u), \tag{7.}\]
where the index 0 on the left is singled out only in appearance and can be replaced by 5, 6, or 7 without changing the sum. Finally, I want to mention that the function
\[\psi_{\alpha\beta\varkappa\lambda,\gamma\delta\varkappa\lambda}(u) = \sigma_{\alpha\varkappa}(u)\sigma_{\varkappa\beta\gamma\delta}(u) + \sigma_{\beta\varkappa}(u)\sigma_{\varkappa\alpha\delta\gamma}(u) - \sigma_{\gamma\lambda}(u)\sigma_{\lambda\delta\alpha\beta}(u) - \sigma_{\delta\lambda}(u)\sigma_{\lambda\gamma\beta\alpha}(u),\tag{8.}\]
with characteristic \([\alpha\beta\gamma\delta]\), is determined up to a constant factor by the condition that its expansion at the point \([\alpha\beta\varkappa\lambda]\) (and hence also at the point \([\gamma\delta\varkappa\lambda]\)) begins with the terms of degree three. It changes sign if we interchange \(\alpha\) with \(\beta\) (or \(\gamma\) with \(\delta\)) and has the properties
\[\psi_{\alpha\beta\varkappa\lambda,\gamma\delta\varkappa\lambda} = \psi_{\alpha\beta\lambda\varkappa,\gamma\delta\lambda\varkappa} = -\psi_{\gamma\delta\varkappa\lambda,\alpha\beta\varkappa\lambda} = \mp\psi_{\varkappa\lambda\alpha\beta,\mu\nu\alpha\beta}, \tag{9.}\]
which give eight different representations of that function.

\Head{\SecMark{F36-s8}{§ 8. Determinants whose elements are odd sigma functions}§ 8.}
\Head{Determinants whose elements are odd sigma functions.}
I now turn to the meaning of the system of formulas we have developed. I start from the four formulas\FA{q-F36-8-1}
\[\left\{\begin{aligned} \sum\sigma_{012\lambda}^2 &= \varphi - \sigma_{12}^2 - \sigma_{20}^2 - \sigma_{01}^2, \\ \sum\sigma_{012\lambda}\sigma_{013\lambda} &= -\sigma_{02}\sigma_{03} - \sigma_{12}\sigma_{13}, \\ \sum\sigma_{012\lambda}\sigma_{034\lambda} &= \sigma_{13}\sigma_{24} - \sigma_{14}\sigma_{23}, \\ \sum\sigma_{012\lambda}\sigma_{345\lambda} &= 0. \end{aligned}\right. \tag{1.}\]
Each of the four determinants
\[\begin{vmatrix} \sqrt{\varphi} & \sigma_{01} & \sigma_{02} \\ \sigma_{10} & \sqrt{\varphi} & \sigma_{12} \\ \sigma_{20} & \sigma_{21} & \sqrt{\varphi} \end{vmatrix}, \quad \begin{vmatrix} \sqrt{\varphi} & \sigma_{01} & \sigma_{03} \\ \sigma_{10} & \sqrt{\varphi} & \sigma_{13} \\ \sigma_{20} & \sigma_{21} & \sigma_{23} \end{vmatrix}, \quad \begin{vmatrix} \sqrt{\varphi} & \sigma_{03} & \sigma_{04} \\ \sigma_{10} & \sigma_{13} & \sigma_{14} \\ \sigma_{20} & \sigma_{23} & \sigma_{24} \end{vmatrix}, \quad \begin{vmatrix} \sigma_{03} & \sigma_{04} & \sigma_{05} \\ \sigma_{13} & \sigma_{14} & \sigma_{15} \\ \sigma_{23} & \sigma_{24} & \sigma_{25}\end{vmatrix}\]
\NFolio{F36}{66}can be put in the form \(A + B\sqrt{\varphi}\), where \(A\) and \(B\) are single-valued functions. The coefficients \(B\) of \(\sqrt{\varphi}\) are, in order,
\[\varphi - \sigma_{12}^2 - \sigma_{20}^2 - \sigma_{01}^2, \quad -\sigma_{02}\sigma_{03} - \sigma_{12}\sigma_{13}, \quad \sigma_{13}\sigma_{24} - \sigma_{14}\sigma_{23}, \quad 0,\]
which are the right-hand sides of those four formulas. I set
\[s_{\alpha\alpha} = s = \sqrt{\varphi(u)}, \quad s_{\alpha\beta} = \sigma_{\alpha\beta}(u), \tag{2.}\]
and denote, for example, the determinant of order three
\[|s_{\nu\nu'}| \qquad \left(
\begin{array}{l} \nu = \alpha, \beta, \gamma \\ \nu' = \alpha', \beta', \gamma' \end{array}\right)\]
by \(s\left(\begin{array}{ccc} \alpha' & \beta' & \gamma' \\ \alpha & \beta & \gamma \end{array}\right)\) for short. If \(C = A + Bs\), with \(A\) and \(B\) single-valued functions, I will denote the part \(A\) by the symbol \(\mathfrak{A}(C)\) and the part \(B\) by \(\mathfrak{B}(C)\). Those formulas can then be summed up as follows:\FA{q-F36-8-3}
\[\sum\limits_\lambda\sigma_{\alpha\beta\gamma\lambda}(u)\sigma_{\alpha'\beta'\gamma'\lambda}(u) = \mathfrak{B}s\left(%
. \end{gathered}\]
But by formula \Go{en-q-F36-6-6}{(6.)} \Go{en-F36-s6}{§ 6}, \(\sum\limits_\varkappa\sigma_{\varkappa\alpha}s_{\varkappa\beta} = ss_{\alpha\beta}\) (even if \(\alpha = \beta\)), and consequently\FA{q-F36-8-4}
\[\sum\limits_\lambda\sigma_{\alpha'\beta'\gamma'\lambda}(u)\psi_{\alpha\beta\gamma\lambda}(u) = \mathfrak{A}s\left(\begin{array}{ccc} \alpha' & \beta' & \gamma' \\ \alpha & \beta & \gamma \end{array}\right). \tag{4.}\]
This gives, in passing, the equation\FA{q-F36-8-5}
\[\sum\limits_\lambda\sigma_{\alpha'\beta'\gamma'\lambda}(u)\psi_{\alpha\beta\gamma\lambda}(u) = \sum\limits_\lambda\sigma_{\alpha\beta\gamma\lambda}(u)\psi_{\alpha'\beta'\gamma'\lambda}(u). \tag{5.}\]
For example,
\[%
 = \psi_{0126}\sigma_{0127} - \psi_{0127}\sigma_{0126}. \tag{6.}\]
I now set
\[F_{\alpha\beta\gamma\delta}(u) = \psi_{\alpha\beta\gamma\delta}(u) + \sqrt{\varphi(u)}\sigma_{\alpha\beta\gamma\delta}(u), \tag{7.}\]
so that by formulas \Go{en-q-F36-5-2}{(2.)} \Go{en-F36-s5}{§ 5} and \Go{en-q-F36-7-2}{(2.)} \Go{en-F36-s7}{§ 7},\FA{q-F36-8-8}
\[\pm F_{\varkappa\lambda\mu\nu}(u) = -\psi_{\alpha\beta\gamma\delta}(u) + \sqrt{\varphi(u)}\sigma_{\alpha\beta\gamma\delta}(u). \tag{8.}\]
\NFolio{F36}{67}If we multiply formula \Go{en-q-F36-8-3}{(3.)} by \(s\) and add it to formula \Go{en-q-F36-8-4}{(4.)}, we get\FA{q-F36-8-9}
\[\sum\limits_\lambda\sigma_{\alpha'\beta'\gamma'\lambda}(u)F_{\alpha\beta\gamma\lambda}(u) = s\left(\begin{array}{ccc} \alpha' & \beta' & \gamma' \\ \alpha & \beta & \gamma \end{array}\right); \tag{9.}\]
and since \(\sqrt{\varphi}\) is irrational, those two formulas in turn follow from this equation. Further,
\[\sum\limits_\lambda\psi_{\lambda\alpha\beta\gamma}\psi_{\lambda\alpha'\beta'\gamma'} = \sum\limits_{\lambda,\mu,\nu}\sigma_{\lambda\mu}\sigma_{\mu\alpha\beta\gamma}\sigma_{\lambda\nu}\sigma_{\nu\alpha'\beta'\gamma'}.\]
But \(\sum\limits_\lambda\sigma_{\lambda\mu}\sigma_{\lambda\nu} = 0\) or \(\varphi\) according as \(\mu\) and \(\nu\) are distinct or not, and hence\FA{q-F36-8-10}
\[\sum\limits_\lambda\psi_{\alpha\beta\gamma\lambda}(u)\psi_{\alpha'\beta'\gamma'\lambda}(u) = \varphi(u)\sum\limits_\lambda\sigma_{\alpha\beta\gamma\lambda}(u)\sigma_{\alpha'\beta'\gamma'\lambda}(u). \tag{10.}\]
Equations \Go{en-q-F36-8-9}{(9.)} and \Go{en-q-F36-8-10}{(10.)} give\FA{q-F36-8-11}
\[\sum\limits_\lambda\psi_{\alpha'\beta'\gamma'\lambda}(u)F_{\alpha\beta\gamma\lambda}(u) = s\ldotp s\left(\begin{array}{ccc} \alpha' & \beta' & \gamma' \\ \alpha & \beta & \gamma \end{array}\right). \tag{11.}\]
The two relations \Go{en-q-F36-8-9}{(9.)} and \Go{en-q-F36-8-11}{(11.)} can be replaced entirely by the two equations\FA{q-F36-8-12}
\[\sum\limits_\lambda F_{\alpha\beta\gamma\lambda}(u)F_{\alpha'\beta'\gamma'\lambda}(u) = 2s\ldotp s\left(\begin{array}{ccc} \alpha' & \beta' & \gamma' \\ \alpha & \beta & \gamma \end{array}\right)\tag{12.}\]
and
\[\sum\limits_\lambda F_{\alpha'\beta'\gamma'\lambda}(\psi_{\alpha\beta\gamma\lambda} - s\sigma_{\alpha\beta\gamma\lambda}) = 0.\]
With the help of relation \Go{en-q-F36-8-8}{(8.)} the latter can be put in the form\FA{q-F36-8-13}
\[F_{\alpha\beta\gamma\varkappa}F_{\lambda\mu\nu\varrho} + F_{\alpha\beta\gamma\lambda}F_{\mu\nu\varrho\varkappa} + F_{\alpha\beta\gamma\mu}F_{\nu\varrho\varkappa\lambda} + F_{\alpha\beta\gamma\nu}F_{\varrho\varkappa\lambda\mu} + F_{\alpha\beta\gamma\varrho}F_{\varkappa\lambda\mu\nu} = 0. \tag{13.}\]
It holds whether the indices are distinct or not. From the two equations \Go{en-q-F36-8-12}{(12.)} and \Go{en-q-F36-8-13}{(13.)} we recover the four original equations \Go{en-q-F36-8-3}{(3.)}, \Go{en-q-F36-8-4}{(4.)}, \Go{en-q-F36-8-5}{(5.)}, and \Go{en-q-F36-8-10}{(10.)}.

By formula \Go{en-q-F36-7-1}{(1.)} \Go{en-F36-s7}{§ 7},
\[\sum\limits_\varkappa\sigma_{\alpha\varkappa}\psi_{\varkappa\beta\gamma\delta} = \sum\limits_{\varkappa,\lambda}\sigma_{\alpha\varkappa}\sigma_{\varkappa\lambda}\sigma_{\lambda\beta\gamma\delta},\]
so that by formulas \Go{en-q-F36-5-5}{(5.)} \Go{en-F36-s5}{§ 5} and \Go{en-q-F36-6-6}{(6.)} \Go{en-F36-s6}{§ 6},\FA{q-F36-8-14}
\[\sum\limits_\lambda\sigma_{\alpha\lambda}(u)\psi_{\lambda\beta\gamma\delta}(u) = \varphi(u)\sigma_{\alpha\beta\gamma\delta}(u), \tag{14.}\]
and consequently by equation \Go{en-q-F36-7-1}{(1.)} \Go{en-F36-s7}{§ 7},\FA{q-F36-8-15}
\[\sum\limits_\lambda s_{\alpha\lambda}F_{\lambda\beta\gamma\delta} = 2sF_{\alpha\beta\gamma\delta}. \tag{15.}\]
These equations hold in full generality, whether the indices are distinct or not. Subtracting formula \Go{en-q-F36-7-1}{(1.)} \Go{en-F36-s7}{§ 7} multiplied by \(s\) from \NFolio{F36}{68}formula \Go{en-q-F36-8-14}{(14.)}, we find the equation
\[\sum\limits_\lambda s_{\alpha\lambda}(\psi_{\lambda\beta\gamma\delta} - s\sigma_{\lambda\beta\gamma\delta}) = 0,\]
which can be put in the form\FA{q-F36-8-16}
\[s_{\alpha\varkappa}F_{\lambda\mu\nu\varrho} + s_{\alpha\lambda}F_{\mu\nu\varrho\varkappa} + s_{\alpha\mu}F_{\nu\varrho\varkappa\lambda} + s_{\alpha\nu}F_{\varrho\varkappa\lambda\mu} + s_{\alpha\varrho}F_{\varkappa\lambda\mu\nu} = 0 \tag{16.}\]
with the help of relation \Go{en-q-F36-8-8}{(8.)}. Expanding the determinant of order four \(s\left(\begin{array}{cccc} \alpha' & \beta' & \gamma' & \delta' \\ \alpha & \beta & \gamma & \delta \end{array}\right)\) by the elements in its first column gives, by formula \Go{en-q-F36-8-12}{(12.)},
\[\frac{1}{2s}\sum\limits_\lambda F_{\beta'\gamma'\delta'\lambda}(s_{\alpha'\alpha}F_{\beta\gamma\delta\lambda} - s_{\alpha'\beta}F_{\alpha\gamma\delta\lambda} + s_{\alpha'\gamma}F_{\alpha\beta\delta\lambda} - s_{\alpha'\delta}F_{\alpha\beta\gamma\lambda}).\]
By \Go{en-q-F36-8-16}{(16.)} and \Go{en-q-F36-8-15}{(15.)} this expression equals
\[-\frac{1}{2s}\sum\limits_\lambda F_{\beta'\gamma'\delta'\lambda}s_{\alpha'\lambda}F_{\alpha\beta\gamma\delta} = F_{\alpha\beta\gamma\delta}F_{\alpha'\beta'\gamma'\delta'}.\]
Thus we get the equation\FA{q-F36-8-17}
\[s\left(\begin{array}{cccc} \alpha' & \beta' & \gamma' & \delta' \\ \alpha & \beta & \gamma & \delta \end{array}\right) = F_{\alpha\beta\gamma\delta}F_{\alpha'\beta'\gamma'\delta'}. \tag{17.}\]
For example,\FA{q-F36-8-18}
\[\sigma\left(\begin{array}{cccc} 0 & 1 & 2 & 3 \\ 4 & 5 & 6 & 7 \end{array}\right) = \sigma_{0123}^2\varphi - \psi_{0123}^2\tag{18.}\]
and\FA{q-F36-8-19}
\[\begin{vmatrix} \sqrt{\varphi} & \sigma_{\alpha\beta} & \sigma_{\alpha\gamma} & \sigma_{\alpha\delta} \\ \sigma_{\beta\alpha} & \sqrt{\varphi} & \sigma_{\beta\gamma} & \sigma_{\beta\delta} \\ \sigma_{\gamma\alpha} & \sigma_{\gamma\beta} & \sqrt{\varphi} & \sigma_{\gamma\delta} \\ \sigma_{\delta\alpha} & \sigma_{\delta\beta} & \sigma_{\delta\gamma} & \sqrt{\varphi} \end{vmatrix} = (\psi_{\alpha\beta\gamma\delta} + \sqrt{\varphi}\sigma_{\alpha\beta\gamma\delta})^2. \tag{19.}\]
Comparing the coefficients of \(\sqrt{\varphi}\) on the two sides gives\FA{q-F36-8-20}
\[\sigma_{\alpha\beta\gamma\delta}\psi_{\alpha\beta\gamma\delta} = \sigma_{\gamma\delta}\sigma_{\delta\beta}\sigma_{\beta\gamma} + \sigma_{\gamma\delta}\sigma_{\delta\alpha}\sigma_{\alpha\gamma} + \sigma_{\beta\delta}\sigma_{\delta\alpha}\sigma_{\alpha\beta} + \sigma_{\beta\gamma}\sigma_{\gamma\alpha}\sigma_{\alpha\beta}. \tag{20.}\]
Finally, for the determinant of order five we have
\[s\left(\begin{array}{ccccc} \alpha' & \beta' & \gamma' & \delta' & \varepsilon' \\ \alpha & \beta & \gamma & \delta & \varepsilon \end{array}\right) = 0. \tag{21.}\]
For if we expand it by the elements in its first column, we find by \Go{en-q-F36-8-17}{(17.)} and \Go{en-q-F36-8-16}{(16.)} that
\[F_{\beta'\gamma'\delta'\varepsilon'}(s_{\alpha'\alpha}F_{\beta\gamma\delta\varepsilon} + s_{\alpha'\beta}F_{\gamma\delta\varepsilon\alpha} + \cdots + s_{\alpha'\varepsilon}F_{\alpha\beta\gamma\delta}) = 0.\]
Thus in the symmetric system
\[s_{\alpha\beta} \qquad (\alpha, \beta = 0, 1, \ldots 7)\tag{22.}\]
all determinants of order five or higher vanish, but none of order four; in other words, the \emph{rank} of this system is 4.

\NFolio{F36}{69}By the formulas
\[\sum\limits_\lambda\sigma_{\alpha\lambda}^2 = \varphi, \quad \sum\limits_\lambda\sigma_{\alpha\lambda}\sigma_{\beta\lambda} = 0,\]
the elements\FA{q-F36-8-23}
\[\sigma_{\alpha\beta}(u) \qquad (\alpha, \beta = 0, 1, \ldots 7)\tag{23.}\]
form a symmetric orthogonal system. Ordinarily a system of elements \(a_{\alpha\beta}(\alpha,\penalty300  \beta = 1,\penalty300  2,\penalty300  \ldots m)\) is called orthogonal only if it satisfies the conditions \(\sum\limits_\lambda a_{\alpha\lambda}^2 = 1\), \(\sum\limits_\lambda a_{\alpha\lambda}a_{\beta\lambda} = 0\). But in what follows I will use the name also when the equations of the first kind have the form \(\sum\limits_\lambda a_{\alpha\lambda}^2 = a\). If \(m = 2n\) is even, the determinant of the system is \(|a_{\alpha\beta}| = \pm a^n\). I call the orthogonal system proper or improper according as the upper or lower sign applies. The easiest way to find the sign of the determinant is from the familiar equation
\[\begin{vmatrix} a_{1,n+1} & \dots & a_{1,2n} \\ \dots & \dots & \dots \\ a_{n,n+1} & \dots & a_{n,2n} \end{vmatrix} = \pm(-1)^n\begin{vmatrix} a_{n+1,1} & \dots & a_{n+1,n} \\ \dots & \dots & \dots \\ a_{2n,1} & \dots & a_{2n,n} \end{vmatrix},\]
provided that these determinants of order \(n\) do not vanish. Since system \Go{en-q-F36-8-23}{(23.)} is symmetric and determinant \Go{en-q-F36-8-18}{(18.)} is not zero, it is a proper orthogonal system. If \(e_{\alpha\beta} = 0\) or 1 according as \(\alpha\) and \(\beta\) are distinct or equal, and if \(r\) is an indeterminate, I have shown (this Journal, vol. 84, p. 26) that the characteristic determinant\FA{q-F36-8-24}
\[|\sigma_{\alpha\beta} + re_{\alpha\beta}| \qquad (\alpha, \beta = 0, 1, \ldots 7)\tag{24.}\]
of a symmetric orthogonal system vanishes only for \(r = \pm\sqrt{\varphi}\) and that all its elementary divisors are linear. Since \(\sqrt{\varphi}\) is irrational, this determinant must vanish as often at \(+\sqrt{\varphi}\) as at \(-\sqrt{\varphi}\), and so is equal to \((r^2 - \varphi)^4\). Further, since the elementary divisors that vanish for \(r = \pm s\) are all linear, system \Go{en-q-F36-8-24}{(24.)} has rank 4 for \(r = \pm s\), as I showed above in another way.

It is now easy to calculate the determinants of order four of systems \Go{en-q-F36-8-23}{(23.)} and \Go{en-q-F36-8-24}{(24.)}. For example,
\[\begin{vmatrix} r & \sigma_{\alpha\beta} & \sigma_{\alpha\gamma} & \sigma_{\alpha\delta} \\ \sigma_{\beta\alpha} & r & \sigma_{\beta\gamma} & \sigma_{\beta\delta} \\ \sigma_{\gamma\alpha} & \sigma_{\gamma\beta} & r & \sigma_{\gamma\delta} \\ \sigma_{\delta\alpha} & \sigma_{\delta\beta} & \sigma_{\delta\gamma} & r \end{vmatrix} = (\psi_{\alpha\beta\gamma\delta} + r\sigma_{\alpha\beta\gamma\delta})^2 + (r^2 - \varphi)(r^2 - \varphi_{\alpha\beta\gamma\delta}). \tag{25.}\]
\NFolio{F36}{70}For the difference between the right- and left-hand sides is a polynomial of degree four in \(r\) in which the coefficients of \(r^4\) and \(r^3\) vanish, as does that of \(r^2\) by equation \Go{en-q-F36-5-14}{(14.)} \Go{en-F36-s5}{§ 5}. So the difference is a linear function of \(r\). But by \Go{en-q-F36-8-19}{(19.)} it vanishes for \(r = \pm\sqrt{\varphi}\), and so it is identically zero. Setting \(r = 0\) in this formula gives\FA{q-F36-8-26}
\[\psi_{\alpha\beta\gamma\delta}^2 + \varphi\varphi_{\alpha\beta\gamma\delta} = \operatorname{Norm}(\sqrt{\sigma_{\alpha\beta}\sigma_{\gamma\delta}} + \sqrt{\sigma_{\alpha\gamma}\sigma_{\delta\beta}} + \sqrt{\sigma_{\alpha\delta}\sigma_{\beta\gamma}}). \tag{26.}\]
In much the same way we find (cf. formula \Go{en-q-F36-6-5}{(5.)} \Go{en-F36-s6}{§ 6})
\[\begin{vmatrix} \sigma_{01} & \sigma_{02} & \sigma_{03} & \sigma_{04} \\ \sigma_{21} & r & \sigma_{23} & \sigma_{24} \\ \sigma_{31} & \sigma_{32} & r & \sigma_{34} \\ \sigma_{41} & \sigma_{42} & \sigma_{43} & r \end{vmatrix} = (\psi_{0234} + r\sigma_{0234})(\psi_{1234} + r\sigma_{1234}) + (r^2 - \varphi)(\sigma_{01}r - \psi_{0234,1234}),\tag{27.}\]
and consequently for \(r = 0\),\FA{q-F36-8-28}
\[\sigma\left(\begin{array}{cccc} 0 & 2 & 3 & 4 \\ 1 & 2 & 3 & 4 \end{array}\right) = \psi_{0234}\psi_{1234} + \varphi\psi_{0234,1234}. \tag{28.}\]
Now by a familiar theorem on determinants,
\[\sigma\left(\begin{array}{ccccc} 0 & 1 & 2 & 3 & 4 \\ 0 & 1 & 2 & 3 & 4 \end{array}\right)\sigma\left(\begin{array}{ccc} 2 & 3 & 4 \\ 2 & 3 & 4 \end{array}\right) = \sigma\left(\begin{array}{cccc} 0 & 2 & 3 & 4 \\ 0 & 2 & 3 & 4 \end{array}\right)\sigma\left(\begin{array}{cccc} 1 & 2 & 3 & 4 \\ 1 & 2 & 3 & 4 \end{array}\right) - \left(\sigma\left(\begin{array}{cccc} 0 & 2 & 3 & 4 \\ 1 & 2 & 3 & 4 \end{array}\right)\right)^2.\]
But by a familiar property of orthogonal systems,
\[\sigma\left(\begin{array}{ccccc} 0 & 1 & 2 & 3 & 4 \\ 0 & 1 & 2 & 3 & 4 \end{array}\right) = +\varphi\sigma\left(\begin{array}{ccc} 5 & 6 & 7 \\ 5 & 6 & 7 \end{array}\right),\]
and consequently
\[4\varphi\sigma_{67}\sigma_{75}\sigma_{56}\sigma_{34}\sigma_{42}\sigma_{23} = (\psi_{0234}^2 + \varphi\varphi_{0234})(\psi_{1234}^2 + \varphi\varphi_{1234}) - (\psi_{0234}\psi_{1234} + \varphi\psi_{0234,1234})^2,\]
or\FA{q-F36-8-29}
\[\left\{\begin{aligned} 4\sigma_{34}\sigma_{42}\sigma_{23}\sigma_{67}\sigma_{75}\sigma_{56} = {}&\psi_{0234}^2\varphi_{1234} + \psi_{1234}^2\varphi_{0234} \\ &- 2\psi_{0234}\psi_{1234}\psi_{0234,1234} + \varphi(\varphi_{0234}\varphi_{1234} - \psi_{0234,1234}^2). \end{aligned}\right. \tag{29.}\]
Finally,
\[\sigma\left(\begin{array}{cccc} 0 & 1 & 2 & 3 \\ 0 & 4 & 5 & 6 \end{array}\right) = \psi_{0123}\psi_{0456} + \varphi\sigma_{0123}\sigma_{0456}\tag{30.}\]
and, by \Go{en-q-F36-7-7}{(7.)} \Go{en-F36-s7}{§ 7},
\[\sigma\left(\begin{array}{cccc} 0 & 1 & 2 & 3 \\ 0 & 1 & 4 & 5 \end{array}\right) = \psi_{0123}\psi_{0145} - \varphi(\sigma_{0236}\sigma_{0456} + \sigma_{0237}\sigma_{0457}). \tag{31.}\]
If \(z_0\), \(z_1\), \(\ldots\) \(z_7\) are indeterminates, the quadratic form \(\sum s_{\varkappa\lambda}z_\varkappa z_\lambda\) can be transformed, since its rank is 4, into a sum of four squares:
\[\sum s_{\varkappa\lambda}z_\varkappa z_\lambda = \sum\limits_\mu{}_0^3(\sum\limits_\lambda{}_0^7A_\lambda^{(\mu)}z_\lambda)^2. \tag{32.}\]
\NFolio{F36}{71}The quantities \(A_{\lambda}^{(\mu)}\) are not determined by this condition but can be replaced by
\[B_{\lambda}^{(\mu)} = \sum\limits_{\nu}{}_{0}^{3} R_{\mu\nu} A_{\lambda}^{(\nu)},\]
where the 16 quantities \(R_{\mu\nu}\) are the coefficients of an orthogonal substitution with determinant \(+1\) or \(-1\). Hence\FA{q-F36-8-33}
\[\sum\limits_{\mu}{}_{0}^{3} A_{\lambda}^{(\mu)2} = s = \sqrt{\varphi(u)}\tag{33.}\]
and\FA{q-F36-8-34}
\[\sum\limits_{\mu}{}_{0}^{3} A_{\varkappa}^{(\mu)} A_{\lambda}^{(\mu)} = \sigma_{\varkappa\lambda}(u). \tag{34.}\]
Replacing \(s\) by \(-s\) turns that quadratic form into \(\sum s_{\varkappa\lambda} z_{\varkappa} z_{\lambda} - 2s \sum z_{\lambda}^{2}\), and since this too has rank 4, it too can be transformed into a sum of four squares:
\[2s \sum z_{\lambda}^{2} - \sum s_{\varkappa\lambda} z_{\varkappa} z_{\lambda} = \sum\limits_{\mu}{}_{4}^{7} (\sum\limits_{\lambda}{}_{0}^{7} A_{\lambda}^{(\mu)} z_{\lambda})^{2}.\]
Thus
\[\sum\limits_{\mu}{}_{0}^{7} (\sum\limits_{\lambda}{}_{0}^{7} A_{\lambda}^{(\mu)} z_{\lambda})^{2} = 2s \sum z_{\lambda}^{2},\]
so that the quantities \(A_{\lambda}^{(\mu)}\) form an orthogonal system. Consequently\FA{q-F36-8-35}
\[\sum\limits_{\lambda} A_{\lambda}^{(\mu)2} = 2s = 2\sqrt{\varphi(u)}, \quad \sum\limits_{\lambda} A_{\lambda}^{(\mu)} A_{\lambda}^{(\nu)} = 0. \tag{35.}\]
I will make no further use of the quantities \(A_{\lambda}^{(\mu)}\) \((\mu = 4,\penalty300  5,\penalty300  6,\penalty300  7)\). If we now set
\[(A_{\alpha}, A_{\beta}, A_{\gamma}, A_{\delta}) = |A_{\lambda}^{(\mu)}| \qquad \left(\begin{array}{l} \lambda = \alpha, \beta, \gamma, \delta \\ \mu = 0, 1, 2, 3 \end{array}\right),\]
then by \Go{en-q-F36-8-33}{(33.)} and \Go{en-q-F36-8-34}{(34.)},
\[(A_{\alpha}, A_{\beta}, A_{\gamma}, A_{\delta})(A_{\alpha'}, A_{\beta'}, A_{\gamma'}, A_{\delta'}) = s \left(\begin{array}{cccc} \alpha' & \beta' & \gamma' & \delta' \\ \alpha & \beta & \gamma & \delta \end{array}\right) = F_{\alpha\beta\gamma\delta} F_{\alpha'\beta'\gamma'\delta'}.\]
We can therefore choose the quantities \(A_{\lambda}^{(\mu)}\) so that
\[(A_{\alpha}, A_{\beta}, A_{\gamma}, A_{\delta}) = F_{\alpha\beta\gamma\delta}.\tag{36.}\]
Even then they can still be replaced by the more general expressions \(B_{\lambda}^{(\mu)}\), but the quantities \(R_{\mu\nu}\) must be the coefficients of a proper orthogonal substitution. If \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta,\penalty300  \varkappa,\penalty300  \lambda,\penalty300  \mu,\penalty300  \nu\) is an even permutation of the indices \(0,\penalty300  1,\penalty300  \ldots 7\), then
\[(A_{\alpha}, A_{\beta}, A_{\gamma}, A_{\delta}) = \psi_{\alpha\beta\gamma\delta} + \sqrt{\varphi} \sigma_{\alpha\beta\gamma\delta}, \quad (A_{\varkappa}, A_{\lambda}, A_{\mu}, A_{\nu}) = -\psi_{\alpha\beta\gamma\delta} + \sqrt{\varphi} \sigma_{\alpha\beta\gamma\delta},\]
and hence\FA{q-F36-8-37}
\[2\sqrt{\varphi(u)} \sigma_{\alpha\beta\gamma\delta}(u) = (A_{\alpha}, A_{\beta}, A_{\gamma}, A_{\delta}) + (A_{\varkappa}, A_{\lambda}, A_{\mu}, A_{\nu})\tag{37.}\]
and
\[2\psi_{\alpha\beta\gamma\delta}(u) = (A_{\alpha}, A_{\beta}, A_{\gamma}, A_{\delta}) - (A_{\varkappa}, A_{\lambda}, A_{\mu}, A_{\nu}). \tag{38.}\]
\NFolio{F36}{72}The functions \(\sigma_{\alpha\beta}\), \(\sigma_{\alpha\beta\gamma\delta}\), \(\psi_{\alpha\beta\gamma\delta}\), and \(\sqrt{\varphi}\) are thus represented in terms of 32 quantities \(A_{\lambda}^{(\mu)}\) that satisfy equations \Go{en-q-F36-8-33}{(33.)} and \Go{en-q-F36-8-35}{(35.)}, and it is easy to see that these formulas satisfy all the equations developed in \Go{en-F36-s6}{§ 6} and § \Go{en-F36-s7}{7}.

\Head{\SecMark{F36-s9}{§ 9. Irrational invariants and covariants of F(x)}§ 9. Irrational invariants and covariants of \(F(x)\).}
If we set \(u = 0\) in the four formulas \Go{en-q-F36-8-1}{(1.)} \Go{en-F36-s8}{§ 8}, we find\FA{q-F36-9-1}
\[\sum\limits_{\lambda} f_{\alpha\beta\gamma\lambda} f_{\alpha'\beta'\gamma'\lambda} = 0, \tag{1.}\]
whether the indices are distinct or equal. With the help of relation \Go{en-q-F36-5-4}{(4.)} \Go{en-F36-s5}{§ 5} we can put this equation in the form\FA{q-F36-9-2}
\[f_{\alpha\beta\gamma\varkappa} f_{\lambda\mu\nu\varrho} + f_{\alpha\beta\gamma\lambda} f_{\mu\nu\varrho\varkappa} + f_{\alpha\beta\gamma\mu} f_{\nu\varrho\varkappa\lambda} + f_{\alpha\beta\gamma\nu} f_{\varrho\varkappa\lambda\mu} + f_{\alpha\beta\gamma\varrho} f_{\varkappa\lambda\mu\nu} = 0. \tag{2.}\]
We can therefore choose eight linear functions of four variables \(z^{0},\penalty300  z',\penalty300  z'',\penalty300  z'''\),\FA{q-F36-9-3}
\[z_{\lambda} = a_{\lambda}^{(0)} z^{(0)} + a'_{\lambda} z' + a''_{\lambda} z'' + a'''_{\lambda} z''' \qquad (\lambda = 0, 1, \ldots 7),\tag{3.}\]
so that
\[f_{\alpha\beta\gamma\delta} = (a_{\alpha}, a_{\beta}, a_{\gamma}, a_{\delta}) = |a_{\lambda}^{(\mu)}| \qquad \left(\begin{array}{l} \lambda = \alpha, \beta, \gamma, \delta \\ \mu = 0, 1, 2, 3 \end{array}\right).\tag{4.}\]
For example, if \(\varkappa,\penalty300  \lambda,\penalty300  \mu,\penalty300  \nu\) is an even permutation of the indices \(0,\penalty300  1,\penalty300  2,\penalty300  3\), we can set
\[f_{0123}^{\frac{3}{4}} a_{\varrho}^{(\nu)} = f_{\varkappa\lambda\mu\varrho} \qquad (\varrho = 0, 1, \ldots 7).\]
From formulas \Go{en-q-F36-9-1}{(1.)} and the fact that the quantities \(f_{\alpha\beta\gamma\delta}\) are all nonzero, it follows that we have the identity\FA{q-F36-9-5}
\[\sum\limits_{\lambda} z_{\lambda}^{2} = 0\tag{5.}\]
and, more generally, if \(f_{2}(w^{(0)},\penalty300  w',\penalty300  w'',\penalty300  w''') = f_{2}(w)\) is any quadratic function of the variables \(w^{(0)},\penalty300  w',\penalty300  w'',\penalty300  w'''\), that\FA{q-F36-9-6}
\[\sum\limits_{\lambda} f_{2}(a_{\lambda}) = 0. \tag{6.}\]
If we take the quantities \(a_{\lambda}^{(0)},\penalty300  a'_{\lambda},\penalty300  a''_{\lambda},\penalty300  a'''_{\lambda}\) as the coordinates of a plane \(a_{\lambda}\) with respect to any coordinate tetrahedron, this equation says that the eight planes \(a_{0},\penalty300  a_{1},\penalty300  \ldots a_{7}\) are the common tangent planes of three surfaces of the second class.

From formulas \Go{en-q-F36-4-15}{(15.)} \Go{en-F36-s4}{§ 4} and \Go{en-q-F36-5-3}{(3.)} \Go{en-F36-s5}{§ 5} we have
\[c^{3} g c_{\alpha\beta\gamma\delta} f_{\alpha\beta\gamma\delta} = \pm \varepsilon_{\varkappa\lambda\mu\nu} g_{\alpha\beta} g_{\alpha\gamma} g_{\alpha\delta} g_{\beta,\gamma,\delta},\]
and hence
\[c^{12} g^{4} c_{0246} c_{0257} c_{0347} c_{0356} f_{0246} f_{0257} f_{0347} f_{0356} = (01, 23)(45, 67)(23) g_{2,4,6} g_{2,5,7} g_{3,4,7} g_{3,5,6} (\Pi g_{0\lambda}^{2}) : g_{01}^{2}.\]
\NFolio{F36}{73}By \Go{en-q-F36-4-1}{(1.)} and \Go{en-q-F36-4-11}{(11.)} \Go{en-F36-s4}{§ 4} we thus get
\[c^{4} f_{0246} f_{0257} f_{0347} f_{0356} = -(j, k)(01, 23)(45, 67)(0123) h \frac{c_{0357} c_{0346} c_{0256} c_{0247}}{c c_{0123} c_{0145} c_{0167}}.\]
Likewise,
\[c^{4} f_{0357} f_{0346} f_{0256} f_{0247} = -(j, k)(01, 23)(45, 67)(0123) h \frac{c_{0246} c_{0257} c_{0347} c_{0356}}{c c_{0123} c_{0145} c_{0167}}.\]
Thus if we set
\[c^{4} f = -\varepsilon h = -\varepsilon g^{2}, \tag{7.}\]
then by \Go{en-q-F36-3-6}{(6.)} \Go{en-F36-s3}{§ 3},
\[f = f_{0246} f_{0257} f_{0347} f_{0356} - f_{0357} f_{0346} f_{0256} f_{0247}.\]
Only the sign of this expression therefore changes when any two of the indices are interchanged, and consequently in general
\[\pm f = f_{\varkappa\alpha\beta\gamma} f_{\varkappa\alpha\beta'\gamma'} f_{\varkappa\alpha'\beta\gamma'} f_{\varkappa\alpha'\beta'\gamma} - f_{\varkappa\alpha'\beta'\gamma'} f_{\varkappa\alpha'\beta\gamma} f_{\varkappa\alpha\beta'\gamma} f_{\varkappa\alpha\beta\gamma'}, \tag{8.}\]
where the upper or lower sign applies according as \(\varkappa\varkappa'\alpha\alpha'\beta\beta'\gamma\gamma'\) is an even or an odd permutation of the indices \(0,\penalty300  1,\penalty300  \ldots 7\).

By \Go{en-q-F36-4-15}{(15.)} \Go{en-F36-s4}{§ 4},\FA{q-F36-9-9}
\[c^{3} g^{2} c_{\alpha\beta\gamma\delta} f_{\alpha\beta\gamma\delta} = \pm \varepsilon_{\varkappa\lambda\mu\nu} g_{\alpha\beta} g_{\alpha\gamma} g_{\alpha\delta} g_{\beta\gamma} g_{\beta\delta} g_{\gamma\delta},\tag{9.}\]
and hence
\[c^{15} g^{10} \prod\limits_{\lambda}{}_{3}^{7} (c_{012\lambda} f_{012\lambda}) = -(012)(1, 2)(2, 0)(0, 1) \varepsilon (g_{12} g_{20} g_{01})^{3} (\Pi g_{0\lambda})(\Pi g_{1\lambda})(\Pi g_{2\lambda}),\]
where, for example, \(\lambda\) runs through all the indices other than 0 in the product \(\Pi g_{0\lambda}\). So by \Go{en-q-F36-4-11}{(11.)} \Go{en-F36-s4}{§ 4},\FA{q-F36-9-10}
\[c^{4} \prod\limits_{\lambda}{}_{3}^{7} f_{012\lambda} = (012)(1, 2)(2, 0)(0, 1) \varepsilon f g_{0,1,2}^{2}. \tag{10.}\]
Further,
\[\begin{aligned} & c^{18} g^{12} c_{0134} c_{0142} c_{0123} c_{0167} c_{0175} c_{0156} f_{0134} f_{0142} f_{0123} f_{0167} f_{0175} f_{0156} \\ & \quad = -\varepsilon (01)(0234, 1234) g_{01}^{2} (g_{34} g_{42} g_{23})(g_{67} g_{75} g_{56})(\Pi g_{0\lambda})^{2} (\Pi g_{1\lambda})^{2},\end{aligned}\]
and hence by \Go{en-q-F36-4-1}{(1.)} and \Go{en-q-F36-4-11}{(11.)} \Go{en-F36-s4}{§ 4},\FA{q-F36-9-11}
\[c^{4} f_{0134} f_{0142} f_{0123} f_{0167} f_{0175} f_{0156} = -(0234, 1234) f g_{01}^{2} c_{0234}^{2} c_{1234}^{2}. \tag{11.}\]
By formula \Go{en-q-F36-6-4}{(4.)} \Go{en-F36-s6}{§ 6},
\[\begin{aligned} & \varepsilon_{01} (k567) c_{0234} c_{1234} \frac{g_{01}^{2}}{cg} \psi_{01} = (567, 2) \frac{g_{0,1,2}}{g_{34}} \frac{c_{0134} \sigma_{0134}}{f_{0134}} \sigma_{34} + \cdots \\ & \quad \cdots + (567, 234) \frac{g_{0,1,234}}{g_{01}} c \sigma \sigma_{01}. \end{aligned}\]
But by \Go{en-q-F36-4-18}{(18.)} \Go{en-F36-s4}{§ 4} and \Go{en-q-F36-9-11}{(11.)},
\[(567, 234) c^{2} g g_{0,1,234} f_{0134} f_{0142} f_{0123} f_{0167} f_{0175} f_{0156} = \varepsilon_{01} (k567) c_{0234} c_{1234} g_{01}^{3} f f_{0234} f_{1234}.\]
Further,
\[(567, 2) c c_{0134} g g_{0,1,2} f_{0134} f_{2345} f_{2346} f_{2347} = \varepsilon_{01} (k567) c_{0234} c_{1234} f g_{34} g_{01}^{2}.\]
\NFolio{F36}{74}For if we multiply this equation by \(f_{2340} f_{2341}\), then by \Go{en-q-F36-4-10}{(10.)} \Go{en-F36-s4}{§ 4} and \Go{en-q-F36-9-10}{(10.)} it becomes
\[g_{02} g_{12} g_{34} g_{23}^{2} g_{24}^{2} (\varepsilon_{2567} c_{0134} f_{0134}) = -c^{3} g^{2} g_{01} (\varepsilon_{1567} c_{0234} f_{0234})(\varepsilon_{0567} c_{1234} f_{1234}),\]
which is easy to verify using equation \Go{en-q-F36-9-9}{(9.)}. Hence\FA{q-F36-9-12}
\[\frac{f_{2345} f_{2346} f_{2347}}{f} \psi_{01} = \frac{\sigma_{0134} \sigma_{34}}{f_{0134}^{2}} + \frac{\sigma_{0142} \sigma_{42}}{f_{0142}^{2}} + \frac{\sigma_{0123} \sigma_{23}}{f_{0123}^{2}} + \frac{f_{0234} f_{1234} \sigma \sigma_{01}}{f_{0134} f_{0142} f_{0123}}. \tag{12.}\]

By formula \Go{en-q-F36-6-7}{(7.)} \Go{en-F36-s6}{§ 6},
\[\begin{aligned} & \varepsilon_{01} (k4)(23, 567) c_{0234} c_{1234} \frac{g_{01}^{2}}{cg} \psi_{01} = (234, 567) c_{0123} \frac{g_{0,1,4}}{g_{23}} \frac{\sigma_{0123}}{f_{0123}} \sigma_{23} \\ & \quad + \sum\limits_{\lambda}{}_{5}^{7} (234, \lambda) c_{014\lambda} \frac{g_{0,1,23\lambda}}{g_{4\lambda}} \frac{\sigma_{014\lambda}}{f_{014\lambda}} \sigma_{4\lambda}. \end{aligned}\]

But, as we see by interchanging the indices 2 and 4 in the second formula used above,
\[(4, 567) c c_{0123} g g_{0,1,4} f_{0123} f_{2345} f_{2346} f_{2347} = \varepsilon_{01} (k4) c_{0234} c_{1234} f g_{23} g_{01}^{2},\]
and by \Go{en-q-F36-4-22}{(22.)} and \Go{en-q-F36-4-23}{(23.)} \Go{en-F36-s4}{§ 4},
\[(234, 5) c c_{0145} g g_{0,1,235} f_{0123} f_{2345} = -\varepsilon_{01} (k4)(23, 567) c_{0234} c_{1234} g_{01}^{2} g_{45} f_{0235} f_{1235},\]
and consequently\FA{q-F36-9-13}
\[f_{0123} \psi_{01} = \frac{f}{f_{2345} f_{2346} f_{2347}} \frac{\sigma_{0123} \sigma_{23}}{f_{0123}} - \sum\limits_{\lambda}{}_{5}^{7} f_{023\lambda} f_{123\lambda} \frac{\sigma_{014\lambda} \sigma_{4\lambda}}{f_{014\lambda} f_{234\lambda}}. \tag{13.}\]

When \(u\) is replaced by \(x\), let the terms of degree one in the expansion of \(\sigma_{\alpha\beta}(u)\) be
\[x_{\alpha\beta} = a'_{\alpha\beta} x' + a''_{\alpha\beta} x'' + a'''_{\alpha\beta} x'''. \tag{14.}\]
Since the expansions of the functions \(\psi_{\alpha\beta}(u)\) and \(\psi_{\alpha\beta\gamma\delta}(u)\) begin with the terms of degree three, equations \Go{en-q-F36-7-1}{(1.)} \Go{en-F36-s7}{§ 7}, (12.), and \Go{en-q-F36-9-13}{(13.)} give\FA{q-F36-9-15}
\[\sum\limits_{\lambda} f_{\lambda\beta\gamma\delta} x_{\alpha\lambda} = 0, \tag{15.}\]
\[\FA{q-F36-9-16}\mathopen{}\frac{x_{34}}{f_{0134}} + \frac{x_{42}}{f_{0142}} + \frac{x_{23}}{f_{0123}} + \frac{f_{0234} f_{1234} x_{01}}{f_{0134} f_{0142} f_{0123}} = 0, \tag{16.}\]
and\FA{q-F36-9-17}
\[\sum\limits_{\lambda}{}_{5}^{7} \frac{f_{023\lambda} f_{123\lambda}}{f_{234\lambda}} x_{4\lambda} = \frac{f x_{23}}{f_{2345} f_{2346} f_{2347}}. \tag{17.}\]
I denote the determinant of the three linear functions \(x_{\varkappa\lambda},\penalty300  x_{\mu\nu},\penalty300  x_{\varrho\sigma}\) by \([\varkappa\lambda,\penalty300  \mu\nu,\penalty300  \varrho\sigma]\). From equation \Go{en-q-F36-9-15}{(15.)}, which can also be written
\[f_{\alpha\lambda\mu\nu} x_{\alpha\varkappa} - f_{\alpha\varkappa\mu\nu} x_{\alpha\lambda} + f_{\alpha\varkappa\lambda\nu} x_{\alpha\mu} - f_{\alpha\varkappa\lambda\mu} x_{\alpha\nu} = 0,\]
it follows that
\[[\alpha\beta, \alpha\gamma, \alpha\delta] = m_{\alpha} f_{\alpha\beta\gamma\delta},\]
\NFolio{F36}{75}where \(m_{\alpha}\) is independent of \(\beta,\penalty300  \gamma,\penalty300  \delta\). Setting \(x_{46} = x_{47} = 0\) in \Go{en-q-F36-9-17}{(17.)} gives
\[f[23, 46, 47] = -m_{4} f_{2346} f_{2347} f_{4670} f_{4671} f_{4675}.\]
Setting \(x_{34} = x_{42} = 0\) in \Go{en-q-F36-9-16}{(16.)} gives
\[f_{0142} f_{0143} [23, 34, 42] = -f_{2340} f_{2341} [01, 42, 43],\]
so that with the help of the preceding relation we have
\[f[23, 34, 42] = m_{4} f_{2340} f_{2341} f_{2345} f_{2346} f_{2347}.\]
By interchanging the indices we see from this that \(m_{4} = m_{3}\). If we denote the common value of the eight quantities \(m_{\alpha}\) by \(m\), we thus get the equations:\FA{q-F36-9-18}
\[[\alpha\beta, \alpha\gamma, \alpha\delta] = m f_{\alpha\beta\gamma\delta}, \tag{18.}\]
\[\FA{q-F36-9-19}\mathopen{}f[\beta\gamma, \gamma\alpha, \alpha\beta] = m \prod\limits_{\lambda} f_{\alpha\beta\gamma\lambda}, \tag{19.}\]
\[\FA{q-F36-9-20}\mathopen{}f[\alpha\beta, \varkappa\lambda, \varkappa\mu] = -m f_{\varkappa\lambda\alpha\beta} f_{\varkappa\mu\alpha\beta} f_{\varkappa\lambda\mu\varrho} f_{\varkappa\lambda\mu\sigma} f_{\varkappa\lambda\mu\tau}. \tag{20.}\]
In the product \Go{en-q-F36-9-19}{(19.)}, \(\lambda\) runs through the five indices other than \(\alpha,\penalty300  \beta,\penalty300  \gamma\). In formula \Go{en-q-F36-9-20}{(20.)}, \(\alpha\beta\varkappa\lambda\mu\varrho\sigma\tau\) are all eight indices. In our definition of the \emph{Jacobi}an functions a factor common to all of them was left arbitrary, so \(m\) remains completely undetermined. In my paper \emph{\Go{en-F31}{Ueber die constanten Factoren der Thetareihen}} (this Journal, vol. 98) I showed how to calculate the quantity \(m\) when that factor has been fixed.

That the coefficients of the leading terms of the 28 odd theta functions are the coordinates of the 28 bitangents of a curve of order four is surely one of the most remarkable properties of these functions. But in the accounts of their theory so far there is no identity from which this theorem can be read off as directly as from formula \Go{en-q-F36-9-19}{(19.)} or (26.) developed in \Go{en-F36-s8}{§ 8}. For if we denote the terms of degree four in the expansion of \(\varphi(u)\), with \(u\) replaced by \(x\), by \(F(x',\penalty300  x'',\penalty300  x''')\) or simply \(F(x)\), that formula gives the relation\FA{q-F36-9-21}
\[f_{\alpha\beta\gamma\delta}^{2} F(x) = \text{Norm} \, [\sqrt{x_{\alpha\beta} x_{\gamma\delta}} + \sqrt{x_{\alpha\gamma} x_{\delta\beta}} + \sqrt{x_{\alpha\delta} x_{\beta\gamma}}], \tag{21.}\]
from which the theorem follows at once. (It follows still more simply from formula \Go{en-q-F36-14-14}{(14.)} \Go{en-F36-s14}{§ 14}.) If, further, \(G_{\alpha\beta}(x)\) and \(G_{\alpha\beta\gamma\delta}(x)\) are the terms of degree three in the expansions of \(\psi_{\alpha\beta}(u)\) and \(\psi_{\alpha\beta\gamma\delta}(u)\), then equation \Go{en-q-F36-8-20}{(20.)} \Go{en-F36-s8}{§ 8} gives
\[f_{\alpha\beta\gamma\delta} G_{\alpha\beta\gamma\delta}(x) = x_{\gamma\delta} x_{\delta\beta} x_{\beta\gamma} + x_{\delta\alpha} x_{\alpha\gamma} x_{\gamma\delta} + x_{\alpha\beta} x_{\beta\delta} x_{\delta\alpha} + x_{\beta\gamma} x_{\gamma\alpha} x_{\alpha\beta}. \tag{22.}\]
\NFolio{F36}{76}In my paper \emph{\Go{en-F35}{Ueber die Jacobischen Covarianten der Systeme von Berührungskegelschnitten einer Curve vierter Ordnung}} (this Journal, vol. 103), which I will cite below as J. C., I derived the relations developed in this section in another way, as well as many others that follow by comparing coefficients in the formulas of \Go{en-F36-s8}{§ 8}. With the help of equations \Go{en-q-F36-9-18}{(18.)}, \Go{en-q-F36-9-19}{(19.)}, and \Go{en-q-F36-9-20}{(20.)}, I showed there that \(G_{0123}\) is the Jacobian determinant of any three of the quadratic functions
\[x_{01} x_{23}, \quad x_{02} x_{31}, \quad x_{03} x_{12}, \quad x_{45} x_{67}, \quad x_{46} x_{75}, \quad x_{47} x_{56}.\]
The formulas I will develop in \Go{en-F36-s10}{§ 10} then show that \(G_{01}\) is the Jacobian determinant of any three of the functions
\[x_{02} x_{12}, \quad x_{03} x_{13}, \quad x_{04} x_{14}, \quad x_{05} x_{15}, \quad x_{06} x_{16}, \quad x_{07} x_{17}.\]

\Head{\SecMark{F36-s10}{§ 10. Passing from one fundamental system to the others}§ 10. Passing from one fundamental system to the others.}
We can derive new relations from those already developed by examining the forms they take when we start from another fundamental system instead of the original one. If we set
\[a = [0123], \tag{1.}\]
the eight characteristics
\[[0'] = [0a], \quad \ldots \quad [3'] = [3a], \quad [4'] = [4], \quad \ldots \quad [7'] = [7]\tag{2.}\]
form a fundamental system for which the sum of the odd characteristics and half the sum of all the characteristics are given by
\[k' \equiv ka, \quad j' \equiv j \pmod{2}.\tag{3.}\]
For brevity I write, for example, \(\vartheta'_{k\alpha\beta}\) for \(\vartheta_{k'\alpha'\beta'}\), and in general a prime attached to an expression denotes the expression formed in the same way starting from the new fundamental system. By its definition the function \(\varphi'(u)\) can differ from \(\varphi(u)\) only by a constant factor. But since \(h'_{\alpha\beta} = h_{\alpha\beta}\) by \Go{en-F36-s3}{§ 3}, we also have \(\varphi'(u) = \varphi(u)\), and consequently \(F'(x) = F(x)\).

If we set
\[\begin{aligned} & f_{0} = \prod\limits_{\lambda}{}_{4}^{7} f_{123\lambda}, \quad f_{1} = \prod\limits_{\lambda}{}_{4}^{7} f_{023\lambda}, \quad f_{2} = \prod\limits_{\lambda}{}_{4}^{7} f_{013\lambda}, \quad f_{3} = \prod\limits_{\lambda}{}_{4}^{7} f_{012\lambda}, \\ & f_{4} = \prod\limits_{\lambda}{}_{0}^{3} f_{567\lambda}, \quad f_{5} = \prod\limits_{\lambda}{}_{0}^{3} f_{467\lambda}, \quad f_{6} = \prod\limits_{\lambda}{}_{0}^{3} f_{457\lambda}, \quad f_{7} = \prod\limits_{\lambda}{}_{0}^{3} f_{456\lambda}, \end{aligned}\]
\NFolio{F36}{77}then by \Go{en-q-F36-9-10}{(10.)} \Go{en-F36-s9}{§ 9},\FA{q-F36-10-4}
\[\left\{ \begin{aligned} & c^{4} \varepsilon_{4567} f_{4567} f_{0} = -(0, a) f g_{1,2,3}^{2}, \quad c^{4} \varepsilon_{4567} f_{4567} f_{1} = -(1, a) f g_{0,2,3}^{2}, \quad \ldots, \\ & c^{4} \varepsilon_{0123} f_{0123} f_{4} = -(4, a) f g_{5,6,7}^{2}, \quad c^{4} \varepsilon_{0123} f_{0123} f_{5} = -(5, a) f g_{4,6,7}^{2}, \quad \ldots. \end{aligned} \right. \tag{4.}\]
Formula \Go{en-q-F36-3-16}{(16.)} \Go{en-F36-s3}{§ 3} reads, for \(b = [0a]\),
\[c_{0123}^{2} \varphi(u) = \sum\limits_{\lambda}{}_{0}^{3} (k0a\lambda, 0\lambda) h_{0\lambda} (\vartheta_{k0a\lambda}(u))^{2} + \sum\limits_{\lambda}{}_{4}^{7} (k0\lambda, 0a\lambda) h_{0a\lambda} (\vartheta_{k0\lambda}(u))^{2},\]
or
\[\frac{c_{0123}^{2}}{c^{2}} \varphi = (a, 01) \frac{g_{01}^{2}}{g_{23}^{2}} \sigma_{23}^{2} + (a, 02) \frac{g_{02}^{2}}{g_{31}^{2}} \sigma_{31}^{2} + (a, 03) \frac{g_{03}^{2}}{g_{12}^{2}} \sigma_{12}^{2} + \sum\limits_{\lambda}{}_{4}^{7} (a, 0a\lambda) \frac{g_{123\lambda}^{2}}{g_{0\lambda}^{2}} \sigma_{0\lambda}^{2}.\]
But by formulas \Go{en-q-F36-10-4}{(4.)},
\[\frac{c^{6} f_{0} f_{1}}{f^{2}} = (01, a) \frac{g_{1,2,3}^{2} g_{0,2,3}^{2}}{c_{0123}^{2} g_{0123}^{2}},\]
and hence by \Go{en-q-F36-4-10}{(10.)} and \Go{en-q-F36-4-15}{(15.)} \Go{en-F36-s4}{§ 4},
\[(a, 01) \frac{g_{01}^{2} c^{2}}{g_{23}^{2} c_{0123}^{2}} = \frac{f^{2}}{f_{0} f_{1}}.\]
Further,
\[\varepsilon(a) c^{6} c_{0123}^{2} g_{0123}^{2} f_{0} f_{4} = (04, a) f^{2} g_{1,2,3}^{2} g_{5,6,7}^{2},\]
and consequently
\[(a, 0a4) c^{6} f_{0} f_{4} (g_{01} g_{02} g_{03})^{2} = f h c_{0123}^{2} (g_{67} g_{75} g_{56})^{2}.\]
Multiplying by \((g_{04} g_{05} g_{06} g_{07})^{2}\) gives, by \Go{en-q-F36-4-11}{(11.)} \Go{en-F36-s4}{§ 4},
\[(a, 0a4) c^{4} f_{0} f_{4} = f c_{0123}^{2} c_{0567}^{2} g_{04}^{2} f_{0567}^{2},\]
and hence
\[(a, 0a4) \frac{g_{1234}^{2} c^{2}}{g_{04}^{2} c_{0123}^{2}} = \frac{f f_{0567}^{4}}{f_{0} f_{4}}.\]
Substituting these expressions into the formula for \(\varphi\) derived above gives\FA{q-F36-10-5}
\[\varphi(u) = \frac{f^{2}}{f_{0} f_{1}} \sigma_{23}^{2} + \frac{f^{2}}{f_{0} f_{2}} \sigma_{31}^{2} + \frac{f^{2}}{f_{0} f_{3}} \sigma_{12}^{2} + \sum\limits_{\lambda}{}_{4}^{7} \frac{f f_{123\lambda}^{4}}{f_{0} f_{\lambda}} \sigma_{0\lambda}^{2}. \tag{5.}\]
If instead we set \(b = [4]\) in equation \Go{en-q-F36-3-16}{(16.)} \Go{en-F36-s3}{§ 3}, the same sort of rearrangement gives
\[\varphi(u) = \sum\limits_{\lambda}{}_{0}^{3} \frac{f f_{567\lambda}^{4}}{f_{4} f_{\lambda}} \sigma_{4\lambda}^{2} + \frac{f^{2}}{f_{4} f_{5}} \sigma_{67}^{2} + \frac{f^{2}}{f_{4} f_{6}} \sigma_{75}^{2} + \frac{f^{2}}{f_{4} f_{7}} \sigma_{56}^{2}. \tag{6.}\]

As \(\lambda\) runs through the six indices other than \(\alpha\) and \(\beta\), there are three relations among the six functions \(\sigma_{\alpha\lambda} \sigma_{\beta\lambda}\) of the form \(\sum\limits_{\lambda} C_{\lambda} \sigma_{\alpha\lambda} \sigma_{\beta\lambda} = 0\). For the coefficients \(C_{\lambda}\) we can take any system of values that satisfies the equation \(\sum\limits_{\lambda} C_{\lambda} x_{\alpha\lambda} x_{\beta\lambda} = 0\) identically. To see what distinguishes relation \Go{en-q-F36-6-6}{(6.)} \Go{en-F36-s6}{§ 6} among the relations \NFolio{F36}{78}between those functions, I consider the leading term in the expansion of equation \Go{en-q-F36-6-13}{(13.)} \Go{en-F36-s6}{§ 6}. Replacing \(u\) and \(du\) in it by \(x\) and \(y\), we find\FA{q-F36-10-7}
\[\sum\limits_{\lambda} x_{\alpha\lambda} y_{\beta\lambda} = 0, \tag{7.}\]
where
\[y_{\alpha\beta} = a'_{\alpha\beta} y' + a''_{\alpha\beta} y'' + a'''_{\alpha\beta} y'''.\tag{8.}\]
Examining the terms of degree two in formula \Go{en-q-F36-5-5}{(5.)} \Go{en-F36-s5}{§ 5} shows that equation \Go{en-q-F36-10-7}{(7.)} holds even when \(\alpha = \beta\). It follows from the formula \(\sum \sigma'_{0\lambda} \sigma'_{1\lambda} = 0\) that there is a relation of the form
\[C_{2} \sigma_{13} \sigma_{03} + C_{3} \sigma_{12} \sigma_{02} + \sum\limits_{\lambda}{}_{4}^{7} C_{\lambda} \sigma_{0\lambda} \sigma_{1\lambda} = 0\]
whose coefficients satisfy the equation
\[C_{2} x_{13} y_{03} + C_{3} x_{12} y_{02} + \sum\limits_{\lambda}{}_{4}^{7} C_{\lambda} x_{0\lambda} y_{1\lambda} = 0\]
identically. Setting
\[x_{04} = x_{05} = y_{16} = y_{17} = 0\]
gives
\[C_{2} [13, 04, 05][03, 16, 17] + C_{3} [12, 04, 05][02, 16, 17] = 0,\]
and hence, by formula \Go{en-q-F36-9-20}{(20.)} \Go{en-F36-s9}{§ 9}, \(C_{2} f_{2} = C_{3} f_{3}\). Setting
\[x_{12} = x_{05} = y_{16} = y_{17} = 0\]
gives
\[C_{2} [13, 12, 05][03, 16, 17] + C_{4} [04, 12, 05][14, 16, 17] = 0,\]
or \(C_{2} f_{2} f_{0234}^{2} f_{1234}^{2} = C_{4} f f_{4}\). Hence\FA{q-F36-10-9}
\[\frac{f \sigma_{13} \sigma_{03}}{f_{2}} + \frac{f \sigma_{12} \sigma_{02}}{f_{3}} + \sum\limits_{\lambda}{}_{4}^{7} \frac{f_{123\lambda}^{2} f_{023\lambda}^{2} \sigma_{0\lambda} \sigma_{1\lambda}}{f_{\lambda}} = 0. \tag{9.}\]
In much the same way the formula \(\sum \sigma'_{0\lambda} \sigma'_{4\lambda} = 0\) leads to the equation
\[\left\{ \begin{aligned} & \frac{f_{5671}^{2} \sigma_{23} \sigma_{41}}{f_{1}} + \frac{f_{5672}^{2} \sigma_{31} \sigma_{42}}{f_{2}} + \frac{f_{5673}^{2} \sigma_{12} \sigma_{43}}{f_{3}} \\ & + \frac{f_{1235}^{2} \sigma_{05} \sigma_{67}}{f_{5}} + \frac{f_{1236}^{2} \sigma_{06} \sigma_{75}}{f_{6}} + \frac{f_{1237}^{2} \sigma_{07} \sigma_{56}}{f_{7}} = 0, \end{aligned} \right. \tag{10.}\]
and the formula \(\sum \sigma'_{4\lambda} \sigma'_{5\lambda} = 0\) to the equation
\[\sum\limits_{\lambda}{}_{0}^{3} \frac{f_{567\lambda}^{2} f_{467\lambda}^{2} \sigma_{4\lambda} \sigma_{5\lambda}}{f_{\lambda}} + \frac{f \sigma_{57} \sigma_{47}}{f_{6}} + \frac{f \sigma_{56} \sigma_{46}}{f_{7}} = 0. \tag{11.}\]
Now let \(\alpha\beta\gamma\delta\) denote the indices 0123 and \(\varkappa\lambda\mu\nu\) the indices 4567 in any order. Then \(\sigma'_{\alpha\beta} = C_{\alpha\beta} \sigma_{\gamma\delta}\), \(\sigma'_{\varkappa\lambda} = C_{\varkappa\lambda} \sigma_{\mu\nu}\), \NFolio{F36}{79}and \(\sigma'_{\alpha\varkappa} = C_{\alpha\varkappa} \sigma_{\alpha\varkappa}\). Comparing formula \Go{en-q-F36-10-5}{(5.)} with the relation \(\varphi(u) = \sum (\sigma'_{0\lambda})^{2}\) gives
\[C_{01}^{2} = \frac{f^{2}}{f_{0} f_{1}}, \quad C_{02}^{2} = \frac{f^{2}}{f_{0} f_{2}}, \quad \ldots \quad C_{07}^{2} = \frac{f f_{1237}^{4}}{f_{0} f_{7}}.\]
Likewise, we find
\[C_{12}^{2} = \frac{f^{2}}{f_{1} f_{2}}, \quad C_{13}^{2} = \frac{f^{2}}{f_{1} f_{3}}, \quad \ldots \quad C_{17}^{2} = \frac{f f_{0237}^{4}}{f_{1} f_{7}}.\]
Further, relation \Go{en-q-F36-10-9}{(9.)} gives
\[C_{02} C_{12} : C_{03} C_{13} : \cdots : C_{07} C_{17} = \frac{f}{f_{2}} : \frac{f}{f_{3}} : \cdots : \frac{f_{1237}^{2} f_{0237}^{2}}{f_{7}}.\]
We can calculate the constants \(C_{\alpha\beta}\) from these equations. If we set \(\sqrt{abc\ldots} = \sqrt{a} \sqrt{b} \sqrt{c} \ldots\), we find either that\FA{q-F36-10-12}
\[\left\{ \begin{aligned} & \sigma'_{\alpha\beta}(u) = \frac{f \sigma_{\gamma\delta}(u)}{\sqrt{f_{\alpha} f_{\beta}}}, \quad \sigma'_{\varkappa\lambda}(u) = \frac{f \sigma_{\mu\nu}(u)}{\sqrt{f_{\varkappa} f_{\lambda}}}, \\ & \sigma'_{\alpha\varkappa}(u) = \frac{\sqrt{f} f_{\beta\gamma\delta\varkappa}^{2} \sigma_{\alpha\varkappa}(u)}{\sqrt{f_{\alpha} f_{\varkappa}}} = \frac{\sqrt{f} f_{\alpha\lambda\mu\nu}^{2} \sigma_{\alpha\varkappa}(u)}{\sqrt{f_{\alpha} f_{\varkappa}}},\end{aligned} \right. \tag{12.}\]
or that all these expressions may be given the opposite sign. We could therefore include the factor \(\sqrt{1}\) in each of these formulas. They then contain ten square roots \(\sqrt{f_{0}},\penalty300  \ldots \sqrt{f_{7}},\penalty300  \sqrt{f}\) and \(\sqrt{1}\), which the method above does not determine. As I will show, carrying over equation \Go{en-q-F36-5-4}{(4.)} \Go{en-F36-s5}{§ 5} gives the relation\FA{q-F36-10-13}
\[\sqrt{f_{0} f_{1} f_{2} f_{3}} = \sqrt{f_{4} f_{5} f_{6} f_{7}} \tag{13.}\]
among them. Besides, those roots occur in the formulas above only in certain combinations, all of which can be expressed in terms of
\[\sqrt{1}, \quad \sqrt{f_{0} f_{1}}, \quad \ldots \quad \sqrt{f_{0} f_{3}}, \quad \sqrt{f_{0} f_{4} f}, \quad \ldots \quad \sqrt{f_{0} f_{7} f}.\]
Hence only seven signs remain undetermined in them. But since seven signs were also left arbitrary in the definition of the functions \(\sigma_{\alpha\beta}\), namely those of \(g_{01}, \ldots g_{07}\), it follows that the signs of the roots occurring in formulas \Go{en-q-F36-10-12}{(12.)} are subject to no restriction other than equation \Go{en-q-F36-10-13}{(13.)}. For simplicity I will also set \(\sqrt{1} = +1\).

Examining the terms of degree one in those equations leads to the formulas
\[x'_{\alpha\beta} = \frac{f x_{\gamma\delta}}{\sqrt{f_{\alpha} f_{\beta}}}, \quad x'_{\varkappa\lambda} = \frac{f x_{\mu\nu}}{\sqrt{f_{\varkappa} f_{\lambda}}}, \quad x'_{\alpha\varkappa} = \frac{\sqrt{f} f_{\beta\gamma\delta\varkappa}^{2} x_{\alpha\varkappa}}{\sqrt{f_{\alpha} f_{\varkappa}}} = \frac{\sqrt{f} f_{\alpha\lambda\mu\nu}^{2} x_{\alpha\varkappa}}{\sqrt{f_{\alpha} f_{\varkappa}}}. \tag{14.}\]
\NFolio{F36}{80}I derived the same formulas in another way in J. C. \Go{en-F35-s6}{§ 6} and deduced relation \Go{en-q-F36-10-13}{(13.)} from them. But we can also find this relation as follows:

By formula \Go{en-q-F36-5-1}{(1.)} \Go{en-F36-s5}{§ 5} and \Go{en-q-F36-10-12}{(12.)},
\[\frac{g'_{\alpha\beta} \vartheta'_{k\alpha\beta}}{c'} = \frac{f}{\sqrt{f_{\alpha} f_{\beta}}} \frac{g_{\gamma\delta} \vartheta_{k\gamma\delta}}{c},\]
and consequently, since \(\vartheta'_{k\alpha\beta} = \vartheta_{k\alpha\beta aaa} = -(k, \gamma\delta) \vartheta_{k\gamma\delta}\),
\[g'_{\alpha\beta} = -(k, \gamma\delta) \frac{c_{0123}}{c} \frac{f}{\sqrt{f_{\alpha} f_{\beta}}} g_{\gamma\delta}.\]
By formula \Go{en-q-F36-9-9}{(9.)} \Go{en-F36-s9}{§ 9},
\[c'^{3} h' c'_{0123} f'_{0123} = \varepsilon'_{4567} g'_{01} g'_{02} g'_{03} g'_{12} g'_{13} g'_{23}.\]
But \(h' = h\), \(\varepsilon'_{4567} = \varepsilon_{4567}\), \(c'_{0123} = (a, k) c\), and\FA{q-F36-10-15}
\[c^{4} f_{0} f_{1} f_{2} f_{3} = (a) f^{4} c_{0123}^{4}, \tag{15.}\]
and hence
\[f'_{0123} = \frac{f^{2}}{\sqrt{f_{0} f_{1} f_{2} f_{3}}} f_{0123}. \tag{16.}\]
Likewise, we find \(f'_{4567} = \frac{f^{2}}{\sqrt{f_{4} f_{5} f_{6} f_{7}}} f_{4567}\), and relation \Go{en-q-F36-10-13}{(13.)} follows from this. With the help of formulas \Go{en-q-F36-9-18}{(18.)}, \Go{en-q-F36-9-19}{(19.)}, \Go{en-q-F36-9-20}{(20.)} \Go{en-F36-s9}{§ 9}, I went on to show in J. C. \Go{en-F35-s7}{§ 7} that
\[f'_{0124} = -\frac{f \sqrt{f f_{4}}}{\sqrt{f_{0} f_{1} f_{2}} f_{0124}}, \tag{17.}\]
\[f'_{0145} = -\frac{f}{\sqrt{f_{0} f_{1} f_{4} f_{5}}} f_{0145} f_{0234} f_{0235} f_{1234} f_{1235},\tag{18.}\]
and
\[m' = -m, \quad f' = \frac{f^{4}}{f_{0} f_{1} f_{2} f_{3}} f.\tag{19.}\]
Further, for example, \(\sigma'_{0145}\) can differ from \(\sigma_{2345}\) only by a constant factor. Setting \(u = 0\) gives \(\frac{\sigma'_{0145}}{f'_{0145}} = \frac{\sigma_{2345}}{f_{2345}}\). This gives the relations
\[\sigma'(u) = \frac{\sigma_{0123}(u)}{f_{0123}}, \quad \sigma'_{0123}(u) = \frac{f^{2} f_{0123}}{\sqrt{f_{0} f_{1} f_{2} f_{3}}} \sigma(u), \tag{20.}\]
\[\sigma'_{0124}(u) = -\frac{f \sqrt{f f_{4}}}{\sqrt{f_{0} f_{1} f_{2}}} \frac{\sigma_{0124}(u)}{f_{0124}^{2}}, \tag{21.}\]
and
\[\sigma'_{0145}(u) = -\frac{f}{\sqrt{f_{0} f_{1} f_{4} f_{5}}} f_{0145} f_{0234} f_{0235} f_{1234} f_{1235} \frac{\sigma_{2345}(u)}{f_{2345}}. \tag{22.}\]
\NFolio{F36}{81}If we calculate the function \(\psi'_{01}\) by formula \Go{en-q-F36-9-12}{(12.)} \Go{en-F36-s9}{§ 9}, only the last two terms of the sum are interchanged, and we find
\[\psi'_{01} = \psi_{01}, \quad \psi'_{45} = \psi_{45}. \tag{23.}\]
If we interchange the indices 1 and 4 in that formula, we find
\[f_{5670} \psi'_{04} = \sum \sigma_{0\lambda} \sigma_{\lambda567} = \psi_{0567},\]
and hence
\[\psi'_{04} = \frac{\psi_{1234}}{f_{1234}}, \quad \psi'_{40} = \frac{\psi_{5670}}{f_{5670}}. \tag{24.}\]
Conversely, the formula \(\psi'_{0567} = \sum \sigma'_{0\lambda} \sigma'_{\lambda567}\) gives the relation
\[\frac{\psi'_{1234}}{f'_{1234}} = \psi_{04}, \quad \frac{\psi'_{5670}}{f'_{5670}} = \psi_{40}. \tag{25.}\]
Further, \(\psi'_{0123} = \sum \sigma'_{0\lambda} \sigma'_{\lambda123} = -\frac{f^{2}}{\sqrt{f_{0} f_{1} f_{2} f_{3}}} \sum \sigma_{0\lambda} \sigma_{\lambda123}\), and consequently
\[\frac{\psi'_{0123}}{f'_{0123}} = -\frac{\psi_{0123}}{f_{0123}}. \tag{26.}\]
We could determine the constant factor \(C\) by which \(\psi'_{0145}\) differs from \(\psi_{0145}\) by setting \(u = [02]\) in the equation \(\sum \sigma'_{0\lambda} \sigma'_{\lambda145} = C \sum \sigma_{0\lambda} \sigma_{\lambda145}\). It is more convenient, however, to use the method I used in J. C. \Go{en-F35-s7}{§ 7}. This gives
\[\frac{\psi'_{0145}}{f'_{0145}} = \frac{\psi_{0145}}{f_{0145}}. \tag{27.}\]

With the help of these formulas we can put any relation into all the forms it can take. Thus, for example, by \Go{en-q-F36-8-26}{(26.)} \Go{en-F36-s8}{§ 8},
\[\sigma' \left(\begin{array}{cccc} 0 & 1 & 2 & 4 \\ 0 & 1 & 2 & 4 \end{array}\right) = \psi'^{2}_{0124} + \varphi' \varphi'_{0124},\]
and by \Go{en-q-F36-5-8}{(8.)} \Go{en-F36-s5}{§ 5}, \(\varphi'_{0124} = f'^{2}_{0124} \varphi_{34}\), and consequently\FA{q-F36-10-28}
\[\begin{vmatrix} 0 & \sigma_{23} & \sigma_{13} & f_{0567}^{2} \sigma_{04} \\ \sigma_{23} & 0 & \sigma_{03} & f_{1567}^{2} \sigma_{14} \\ \sigma_{13} & \sigma_{03} & 0 & f_{2567}^{2} \sigma_{24} \\ f_{0567}^{2} \sigma_{04} & f_{1567}^{2} \sigma_{14} & f_{2567}^{2} \sigma_{24} & 0 \end{vmatrix} = (\prod\limits_{\lambda}{}_{0}^{2} f_{\lambda567})^{2} (\psi_{34}^{2} + \varphi \varphi_{34}). \tag{28.}\]

The function \(\psi_{0234,1234}\) is defined in \Go{en-F36-s6}{§ 6} by the following conditions: its characteristic is \([01]\), its expansion at the point \([0234]\) begins with the terms of degree three, and for \(u = 0\) it has the value \(f_{0234} f_{1234}\). In the same way, if \(a\) and \(b\) are any two azygetic characteristics, I define a function \(\psi_{a,b} = \psi_{b,a}\). Its characteristic \NFolio{F36}{82}is \(ab\), its expansion at the point \(a\) (and hence also at the point \(b\)) begins with the terms of degree three, and for \(u = 0\) we have
\[\psi_{\varkappa\lambda,\varkappa\mu} = 1, \quad \psi_{\varkappa\lambda,\varkappa\alpha\beta\gamma} = f_{\varkappa\alpha\beta\gamma} \quad \text{and} \quad \psi_{\varkappa\lambda\mu\nu,\varkappa\lambda\mu\varrho} = f_{\varkappa\lambda\mu\nu} f_{\varkappa\lambda\mu\varrho}.\]
Then \(\psi'_{0134,0124} = f'_{0134} f'_{0124} \psi_{24,34}\), and equation \Go{en-q-F36-8-28}{(28.)} \Go{en-F36-s8}{§ 8},
\[\sigma' \left(\begin{array}{cccc} 0 & 1 & 3 & 4 \\ 0 & 1 & 2 & 4 \end{array}\right) = \psi'_{0134} \psi'_{0124} + \varphi' \psi'_{0134,0124},\]
consequently gives the relation\FA{q-F36-10-29}
\[\begin{vmatrix} 0 & \sigma_{23} & \sigma_{13} & f_{0567}^{2} \sigma_{04} \\ \sigma_{23} & 0 & \sigma_{03} & f_{1567}^{2} \sigma_{14} \\ \sigma_{12} & \sigma_{02} & \sigma_{01} & f_{3567}^{2} \sigma_{34} \\ f_{0567}^{2} \sigma_{04} & f_{1567}^{2} \sigma_{14} & f_{2567}^{2} \sigma_{24} & 0 \end{vmatrix} = -f_{0567}^{2} f_{1567}^{2} f_{2567} f_{3567} (\psi_{24} \psi_{34} + \varphi \psi_{24,34}). \tag{29.}\]
From formula \Go{en-q-F36-8-29}{(29.)} \Go{en-F36-s8}{§ 8},
\[4 \sigma'_{23} \sigma'_{31} \sigma'_{12} \sigma'_{04} \sigma'_{05} \sigma'_{45} = \psi'^{2}_{1236} \varphi'_{1237} + \psi'^{2}_{1237} \varphi'_{1236} - 2\psi'_{1236} \psi'_{1237} \psi'_{1236,1237} + \varphi' (\varphi'_{1236} \varphi'_{1237} - \psi'^{2}_{1236,1237}),\]
follows the relation\FA{q-F36-10-30}
\[\frac{4}{f} \sigma_{01} \sigma_{02} \sigma_{03} \sigma_{04} \sigma_{05} \sigma_{67} = \psi_{06}^{2} \varphi_{07} + \psi_{07}^{2} \varphi_{06} - 2\psi_{06} \psi_{07} \psi_{06,07} + \varphi (\varphi_{06} \varphi_{07} - \psi_{06,07}^{2}). \tag{30.}\]

From equation \Go{en-q-F36-8-20}{(20.)} \Go{en-F36-s8}{§ 8},
\[\sigma'_{0123} \psi'_{0123} = \sigma'_{23} \sigma'_{31} \sigma'_{12} + \sigma'_{02} \sigma'_{03} \sigma'_{23} + \sigma'_{03} \sigma'_{01} \sigma'_{31} + \sigma'_{01} \sigma'_{02} \sigma'_{12},\]
we get
\[-f \sigma \psi_{0123} = f_{0} \sigma_{01} \sigma_{02} \sigma_{03} + f_{1} \sigma_{10} \sigma_{12} \sigma_{13} + f_{2} \sigma_{20} \sigma_{21} \sigma_{23} + f_{3} \sigma_{30} \sigma_{31} \sigma_{32}, \tag{31.}\]
so that the quotient of two even sigma functions can be represented in terms of the odd sigma functions in the form
\[\frac{\sigma_{0123}}{f \sigma} = -\frac{\sigma_{23} \sigma_{31} \sigma_{12} + \sigma_{02} \sigma_{03} \sigma_{23} + \sigma_{03} \sigma_{01} \sigma_{31} + \sigma_{01} \sigma_{02} \sigma_{12}}{f_{0} \sigma_{01} \sigma_{02} \sigma_{03} + f_{1} \sigma_{10} \sigma_{12} \sigma_{13} + f_{2} \sigma_{20} \sigma_{21} \sigma_{23} + f_{3} \sigma_{30} \sigma_{31} \sigma_{32}};\tag{32.}\]
or, by \Go{en-q-F36-9-18}{(18.)} and \Go{en-q-F36-9-19}{(19.)} \Go{en-F36-s9}{§ 9},\FA{q-F36-10-33}
\[\left\{ \begin{aligned} & \sigma ([01, 02, 03] \sigma_{23} \sigma_{31} \sigma_{12} - [10, 12, 13] \sigma_{02} \sigma_{03} \sigma_{23} + \cdots) \\ & = \frac{\sigma_{0123}}{f_{0123}} ([23, 31, 12] \sigma_{01} \sigma_{02} \sigma_{03} + [23, 02, 03] \sigma_{10} \sigma_{12} \sigma_{13} + \cdots). \end{aligned} \right. \tag{33.}\]
As I will show in passing, this formula, which can also be derived easily and directly and holds even when the constant factors of the functions \(\sigma_{\alpha\beta}\) are chosen quite arbitrarily, can serve as the basis for a new proof of the theorem I developed in my paper \emph{\Go{en-F31}{Ueber die constanten Factoren der Thetareihen}} (see this Journal, vol. 98; § 5). By formula \Go{en-q-F36-2-6}{(6.)} \Go{en-F36-s2}{§ 2},
\[c \vartheta_{k}(v+w) \vartheta_{k}(w+u) \vartheta_{k}(u+v) = \sum\limits_{\lambda} (\alpha\lambda) \vartheta_{k\alpha\lambda}(u) \vartheta_{k\alpha\lambda}(v) \vartheta_{k\alpha\lambda}(w) \vartheta_{k\alpha\lambda}(u+v+w).\]
\NFolio{F36}{83}If \(\alpha\) is one of the indices 0, 1, 2, 3, and we set \(w = [a] = [0123]\) and replace \(v\) by \(-v-u\), we find
\[\begin{aligned} & c \vartheta_{k'}(u) \vartheta_{k'}(u+v) \vartheta_{k}(v) - c' \vartheta_{k}(u) \vartheta_{k}(u+v) \vartheta_{k'}(v) \\ & \quad = \sum\limits_{\lambda} ((k, \alpha\lambda))(\alpha\lambda, a) \vartheta_{k'\alpha\lambda}(0) \vartheta_{k\alpha\lambda}(u) \vartheta_{k'\alpha\lambda}(v) \vartheta_{k\alpha\lambda}(u+v), \end{aligned}\]
where \(\lambda\) runs from 4 to 7. Increasing \(v\) by \(\alpha\beta\), where \(\beta = 0,\penalty300  1,\penalty300  2,\penalty300  3\) is different from \(\alpha\), gives
\[\begin{aligned} & c \vartheta_{k'}(u) \vartheta_{k'\alpha\beta}(u+v) \vartheta_{k\alpha\beta}(v) - c' \vartheta_{k}(u) \vartheta_{k\alpha\beta}(u+v) \vartheta_{k'\alpha\beta}(v) \\ & \quad = \sum\limits_{\lambda} ((k, \alpha\lambda))(\lambda, a)(\alpha\lambda, \alpha\beta) \vartheta_{k'\alpha\lambda}(0) \vartheta_{k\alpha\lambda}(u) \vartheta_{k'\beta\lambda}(v) \vartheta_{k\beta\lambda}(u+v). \end{aligned}\]
Differentiating this equation with respect to \(v\) and then setting \(v = 0\) gives
\[\begin{aligned} & c \vartheta_{k'}(u) \vartheta_{k'\alpha\beta}(u) d\vartheta_{k\alpha\beta}(0) - c' \vartheta_{k}(u) \vartheta_{k\alpha\beta}(u) d\vartheta_{k'\alpha\beta}(0) \\ & \quad = \sum\limits_{\lambda} ((k, \alpha\lambda))(\lambda, a)(\alpha\lambda, \alpha\beta) \vartheta_{k'\alpha\lambda}(0) \vartheta_{k\alpha\lambda}(u) \vartheta_{k'\beta\lambda}(0) d\vartheta_{k\beta\lambda}(u). \end{aligned}\]
Thus if we set
\[(\lambda, \alpha) \sqrt{((k, \lambda))} \sqrt{(\lambda, a)} \vartheta_{k'\alpha\lambda}(0) \vartheta_{k\alpha\lambda}(u) = R_{\alpha\lambda} \qquad \left(\begin{array}{l} \alpha = 0, 1, 2, 3 \\ \lambda = 4, 5, 6, 7 \end{array}\right),\]
then
\[\sum\limits_{\lambda} R_{\alpha\lambda} dR_{\beta\lambda} = ((k, \alpha))(\alpha, \alpha\beta)(c \vartheta_{k'}(u) \vartheta_{k'\alpha\beta}(u) d\vartheta_{k\alpha\beta}(0) - c' \vartheta_{k}(u) \vartheta_{k\alpha\beta}(u) d\vartheta_{k'\alpha\beta}(0)).\]
But if we set \(v = 0\) in the equations above, we get
\[\sum\limits_{\lambda} R_{\alpha\lambda}^{2} = (c \vartheta_{k'}(u))^{2} - (c' \vartheta_{k}(u))^{2}, \quad \sum\limits_{\lambda} R_{\alpha\lambda} R_{\beta\lambda} = 0.\]
The quantities \(R_{\alpha\lambda}\) thus form an orthogonal system, and hence the determinant of order four is
\[|R_{\alpha\lambda}| = \pm [(c \vartheta_{k'}(u))^{2} - (c' \vartheta_{k}(u))^{2}]^{2}.\]
For any four functions \(\varphi_{0},\penalty300  \varphi_{1},\penalty300  \varphi_{2},\penalty300  \varphi_{3}\) of \(u',\penalty300  u'',\penalty300  u'''\), I denote the determinant
\[\left| \varphi_{\alpha}, \quad \frac{\partial \varphi_{\alpha}}{\partial u'}, \quad \frac{\partial \varphi_{\alpha}}{\partial u''}, \quad \frac{\partial \varphi_{\alpha}}{\partial u'''} \right| \qquad (\alpha = 0, 1, 2, 3)\]
by \([\varphi_{0},\penalty300  \varphi_{1},\penalty300  \varphi_{2},\penalty300  \varphi_{3}]\). Multiplying the determinant \([R_{04},\penalty300  R_{05},\penalty300  R_{06},\penalty300  R_{07}]\) by the determinant \(|R_{\alpha\lambda}|\) then gives, with the help of the formulas we have developed,
\[\begin{gathered} C(\sigma'^{2} - \sigma^{2})[\sigma_{04}, \sigma_{05}, \sigma_{06}, \sigma_{07}] \\ = |\sigma' \sigma_{23} a_{01}^{(\nu)} - \sigma \sigma_{01} a_{23}^{(\nu)}, \quad \sigma' \sigma_{31} a_{02}^{(\nu)} - \sigma \sigma_{02} a_{31}^{(\nu)}, \quad \sigma' \sigma_{12} a_{03}^{(\nu)} - \sigma \sigma_{03} a_{12}^{(\nu)}| \\ = \sigma'^{3} \sigma_{23} \sigma_{31} \sigma_{12} [01, 02, 03] \\ - \sigma'^{2} \sigma (\sigma_{10} \sigma_{12} \sigma_{13} [23, 02, 03] + \sigma_{20} \sigma_{21} \sigma_{23} [31, 03, 01] + \sigma_{30} \sigma_{31} \sigma_{32} [12, 01, 02]) \\ + \sigma' \sigma^{2} (-\sigma_{02} \sigma_{03} \sigma_{23} [10, 12, 13] + \sigma_{03} \sigma_{01} \sigma_{31} [20, 21, 23] - \sigma_{01} \sigma_{02} \sigma_{12} [30, 31, 32]) \\ - \sigma^{3} \sigma_{01} \sigma_{02} \sigma_{03} [23, 31, 12], \end{gathered}\]
\NFolio{F36}{84}where \(C\) is a constant and \(\sigma'(u) = \frac{\sigma_{0123}(u)}{f_{0123}}\). From this equation together with \Go{en-q-F36-10-33}{(33.)} we get
\[C[\sigma_{04}, \sigma_{05}, \sigma_{06}, \sigma_{07}] = [23, 31, 12] \sigma \sigma_{01} \sigma_{02} \sigma_{03} + [01, 02, 03] \sigma' \sigma_{23} \sigma_{31} \sigma_{12}.\]
If we now increase \(u\) by any half-period, we get an equation of the form
\[[\vartheta_{a}, \vartheta_{b}, \vartheta_{c}, \vartheta_{d}] = A \vartheta_{p} \vartheta_{q} \vartheta_{r} \vartheta_{s} + B \vartheta_{pt} \vartheta_{qt} \vartheta_{rt} \vartheta_{st}, \tag{34.}\]
where \(A\) and \(B\) are two constants, the eight characteristics \(a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  p,\penalty300  q,\penalty300  r,\penalty300  s\) form any fundamental system, and \(t = pqrs \equiv abcd\).

\Head{\SecMark{F36-s11}{§ 11. The quadratic form h(z) and its adjoint form g(w)}§ 11. The quadratic form \(h(z)\) and its adjoint form \(g(w)\).}
If we set \(v = -u\), \(v' = 0\), \(u' = [01]\), \(w = [02]\) in equation \Go{en-q-F36-6-10}{(10.)} \Go{en-F36-s6}{§ 6}, we find
\[-8 \vartheta_{k}(u) \vartheta_{k12}(u) \vartheta_{k20}(u) \vartheta_{k01}(u) = \sum\limits_{r} (0r, r)(r, 12) \vartheta_{kr12}(0) \vartheta_{kr20}(0) \vartheta_{kr01}(0) \vartheta_{kr}(2u).\]
Since the left-hand side is an odd function, \(kr\) runs only through the odd characteristics \([k\varkappa\lambda]\), and consequently
\[-8 \vartheta_{k}(u) \vartheta_{k12}(u) \vartheta_{k20}(u) \vartheta_{k01}(u) = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda}{}_{3}^{7} (012\varkappa\lambda, \varkappa\lambda) c_{12\varkappa\lambda} c_{20\varkappa\lambda} c_{01\varkappa\lambda} \vartheta_{k\varkappa\lambda}(2u).\]
By formulas \Go{en-q-F36-4-1}{(1.)} and \Go{en-q-F36-4-20}{(20.)} \Go{en-F36-s4}{§ 4},
\[c c_{012\varkappa} c_{012\lambda} g_{\varkappa,\lambda,012} = -(012\varkappa\lambda, \varkappa\lambda) c_{12\varkappa\lambda} c_{20\varkappa\lambda} c_{01\varkappa\lambda} g_{0,1,2},\]
and hence by \Go{en-q-F36-4-10}{(10.)} and \Go{en-q-F36-4-18}{(18.)} \Go{en-F36-s4}{§ 4},
\[c^{3} f_{012\varkappa} f_{012\lambda} g_{\varkappa\lambda} = -(012\varkappa\lambda, \varkappa\lambda) c_{12\varkappa\lambda} c_{20\varkappa\lambda} c_{01\varkappa\lambda} g_{12} g_{20} g_{01}.\]
This gives
\[8 \sigma(u) \sigma_{12}(u) \sigma_{20}(u) \sigma_{01}(u) = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda} f_{012\varkappa} f_{012\lambda} \sigma_{\varkappa\lambda}(2u),\]
and likewise in general\FA{q-F36-11-1}
\[8 \sigma(u) \sigma_{\beta\gamma}(u) \sigma_{\gamma\alpha}(u) \sigma_{\alpha\beta}(u) = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda} f_{\alpha\beta\gamma\varkappa} f_{\alpha\beta\gamma\lambda} \sigma_{\varkappa\lambda}(2u), \tag{1.}\]
where \(\varkappa, \lambda\) run through all distinct pairs of the indices from 0 to 7. Thus if, using notation \Go{en-q-F36-9-3}{(3.)} \Go{en-F36-s9}{§ 9}, we set\FA{q-F36-11-2}
\[8 \sigma(u) h(z) = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda} \sigma_{\varkappa\lambda}(2u) z_{\varkappa} z_{\lambda}, \tag{2.}\]
then \(h(z)\) is a quadratic function of the four variables \(z^{(0)},\penalty300  z',\penalty300  z'',\penalty300  z'''\) whose value at \NFolio{F36}{85}the point
\[z^{(0)} = \begin{vmatrix} a'_{\alpha} & a''_{\alpha} & a'''_{\alpha} \\ a'_{\beta} & a''_{\beta} & a'''_{\beta} \\ a'_{\gamma} & a''_{\gamma} & a'''_{\gamma} \end{vmatrix}, \quad z' = -\begin{vmatrix} a_{\alpha}^{(0)} & a''_{\alpha} & a'''_{\alpha} \\ a_{\beta}^{(0)} & a''_{\beta} & a'''_{\beta} \\ a_{\gamma}^{(0)} & a''_{\gamma} & a'''_{\gamma} \end{vmatrix}, \quad z'' = \begin{vmatrix} a_{\alpha}^{(0)} & a'_{\alpha} & a'''_{\alpha} \\ a_{\beta}^{(0)} & a'_{\beta} & a'''_{\beta} \\ a_{\gamma}^{(0)} & a'_{\gamma} & a'''_{\gamma} \end{vmatrix}, \quad z''' = -\begin{vmatrix} a_{\alpha}^{(0)} & a'_{\alpha} & a''_{\alpha} \\ a_{\beta}^{(0)} & a'_{\beta} & a''_{\beta} \\ a_{\gamma}^{(0)} & a'_{\gamma} & a''_{\gamma} \end{vmatrix},\]
or, to put it briefly, at the intersection of the three planes \(a_{\alpha},\penalty300  a_{\beta},\penalty300  a_{\gamma}\), is \(\sigma_{\beta\gamma}(u) \sigma_{\gamma\alpha}(u) \sigma_{\alpha\beta}(u)\). If we set \(s_{\lambda\lambda} = \sqrt{\varphi(2u)}\), \(s_{\varkappa\lambda} = \sigma_{\varkappa\lambda}(2u)\), then by equation \Go{en-q-F36-9-5}{(5.)} \Go{en-F36-s9}{§ 9} we also have
\[16 \sigma(u) h(z) = \sum\limits_{\varkappa,\lambda} s_{\varkappa\lambda} z_{\varkappa} z_{\lambda}.\]
If \(A_{\lambda}^{(\mu)}\) are the functions introduced in \Go{en-F36-s8}{§ 8}, but with \(u\) replaced by \(2u\), and if
\[\sum\limits_{\lambda} A_{\lambda}^{(\mu)} a_{\lambda}^{(\nu)} = h_{\mu}^{(\nu)} \qquad (\mu, \nu = 0, 1, 2, 3),\]
then by \Go{en-q-F36-8-33}{(33.)} and \Go{en-q-F36-8-34}{(34.)} \Go{en-F36-s8}{§ 8},
\[16 \sigma(u) h(z) = \sum\limits_{\mu} (\sum\limits_{\nu} h_{\mu}^{(\nu)} z^{(\nu)})^{2}.\]
If we denote the determinant of \(h(z)\) by \(D\), then by the general theorem on multiplication of determinants,
\[(16 \sigma(u))^{2} \sqrt{D} = |h_{\mu}^{(\nu)}| = \mathfrak{S} f_{\alpha\beta\gamma\delta} F_{\alpha\beta\gamma\delta}.\]
But if \(\alpha\beta\gamma\delta\varkappa\lambda\mu\nu\) is an even permutation of the indices \(0,\penalty300  1,\penalty300  \ldots 7\), then
\[f_{\alpha\beta\gamma\delta} F_{\alpha\beta\gamma\delta} + f_{\varkappa\lambda\mu\nu} F_{\varkappa\lambda\mu\nu} = f_{\alpha\beta\gamma\delta} (F_{\alpha\beta\gamma\delta} + F_{\varkappa\lambda\mu\nu}) = 2 f_{\alpha\beta\gamma\delta} \sqrt{\varphi(2u)} \sigma_{\alpha\beta\gamma\delta}(2u),\]
and hence
\[2^{7} (\sigma(u))^{2} \sqrt{D} = \sqrt{\varphi(2u)} \mathfrak{S} f_{0\alpha\beta\gamma} \sigma_{0\alpha\beta\gamma}(2u),\]
and consequently by formula \Go{en-q-F36-5-18}{(18.)} \Go{en-F36-s5}{§ 5},
\[2^{8} D = \varphi(u)^{2} \varphi(2u). \tag{3.}\]
I denote the adjoint form of \(h(z) = \sum a_{\mu\nu} z^{(\mu)} z^{(\nu)}\) by \(\frac{1}{16} \varphi(u) g(w)\) and its polar by
\[\frac{1}{16} \varphi(u) g(v, w) = -\begin{vmatrix} 0 & w^{(0)} & w' & w'' & w''' \\ v^{(0)} & a_{00} & a_{01} & a_{02} & a_{03} \\ \dots & \dots & \dots & \dots & \dots \\ v''' & a_{30} & a_{31} & a_{32} & a_{33} \end{vmatrix}.\]
I will show that the coefficients of \(g(w)\) are odd theta functions of degree seven (with characteristic \(k\)), so that all the first minors of \(D\) are divisible by \(\varphi(u)\). If \(\Phi(z)\) is an arbitrary cubic function of the four variables \(z^{(\nu)}\) and \(\Phi_{\alpha\beta\gamma}\) is its \NFolio{F36}{86}value at the intersection of the three planes \(a_{\alpha},\penalty300  a_{\beta},\penalty300  a_{\gamma}\), then
\[\frac{\Phi(z) h(z)}{\Pi z_{\lambda}} = \mathfrak{S} \frac{\Phi_{\alpha\beta\gamma} \sigma_{\beta\gamma}(u) \sigma_{\gamma\alpha}(u) \sigma_{\alpha\beta}(u)}{z_{\alpha} z_{\beta} z_{\gamma} \Pi' f_{\lambda\alpha\beta\gamma}}, \tag{4.}\]
where \(\lambda\) in the product \(\Pi' f_{\lambda\alpha\beta\gamma}\) runs only through the 5 indices other than \(\alpha\), \(\beta\), \(\gamma\). For the difference between those two expressions, when multiplied by \(\Pi z_{\lambda}\), is a polynomial of degree five that is zero at the intersection of any three of the eight planes \(a_{0},\penalty300  a_{1},\penalty300  \ldots a_{7}\) and hence vanishes identically (see this Journal, vol. 99, p. 288). Setting \(\Phi(z) = z_{5} z_{6} z_{7}\) thus gives
\[-h(z) = \mathfrak{S} \frac{\sigma_{\beta\gamma} \sigma_{\gamma\alpha} \sigma_{\alpha\beta} z_{\varkappa} z_{\lambda}}{f_{567\varkappa} f_{567\lambda}}, \tag{5.}\]
where \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \varkappa,\penalty300  \lambda\) are the indices 0, 1, 2, 3, 4. Let \(h(z) = \sum\limits_{\varkappa,\lambda}{}_{1}^{4} p_{\varkappa\lambda} z_{\varkappa} z_{\lambda}\) be the result of eliminating \(z_{0}\) by means of the equation \(\sum f_{567\lambda} z_{\lambda} = 0\). For brevity, set \(\sigma_{01} \sigma_{02} \sigma_{12} = v_{34} = v_{43}\), \(\sigma_{01} \sigma_{03} \sigma_{13} = v_{24} = v_{42}\), and so on, and set \(v_{\lambda\lambda} = 0\) and \(f_{567\lambda} = c_{\lambda}\). Then
\[-2 c_{0}^{2} c_{\varkappa} c_{\lambda} p_{\varkappa\lambda} = c_{0}^{2} v_{\varkappa\lambda} - c_{\varkappa}^{2} v_{0\lambda} - c_{\lambda}^{2} v_{\varkappa0}.\]
If
\[\begin{aligned} & w_{1} = (w, a_{2}, a_{3}, a_{4}), \quad w_{2} = -(w, a_{1}, a_{3}, a_{4}), \\ & w_{3} = (w, a_{1}, a_{2}, a_{4}), \quad w_{4} = -(w, a_{1}, a_{2}, a_{3}), \end{aligned}\]
so that
\[\sum\limits_{\lambda}{}_{1}^{4} w_{\lambda} z_{\lambda} = f_{1234} \sum\limits_{\nu}{}_{0}^{3} w^{(\nu)} z^{(\nu)},\]
and if \(16 c_{0}^{2} q_{\varkappa\lambda} = \varphi(u) g(a_{\varkappa}, a_{\lambda})\), then the form \(\frac{1}{16} \varphi(u) g(w) = \sum\limits_{\varkappa,\lambda}{}_{1}^{4} q_{\varkappa\lambda} w_{\varkappa} w_{\lambda}\) is the adjoint of the form \(\sum p_{\varkappa\lambda} z_{\varkappa} z_{\lambda}\) even when we take \(z_{1}, \ldots z_{4}\) and \(w_{1}, \ldots w_{4}\) as the independent variables. Hence
\[q_{33} q_{44} - q_{34}^{2} = (p_{11} p_{22} - p_{12}^{2}) |p_{\varkappa\lambda}| \qquad (\varkappa, \lambda = 1, 2, 3, 4),\]
and consequently, since \(c_{0}^{2} |p_{\varkappa\lambda}| = D\),
\[g(a_{3}) g(a_{4}) - (g(a_{3}, a_{4}))^{2} = c_{0}^{2} \varphi(2u) (p_{11} p_{22} - p_{12}^{2}).\]
But
\[4 c_{0}^{4} c_{1}^{2} c_{2}^{2} (p_{11} p_{22} - p_{12}^{2}) = |c_{0}^{2} v_{\alpha\beta} - c_{\alpha}^{2} v_{0\beta} - v_{\alpha0} c_{\beta}^{2}| \qquad (\alpha, \beta = 1, 2),\]
a determinant of order two that can be converted into the determinant of order four
\[-\begin{vmatrix} v_{00} & v_{01} & v_{02} & c_{0}^{2} \\ v_{10} & v_{11} & v_{12} & c_{1}^{2} \\ v_{20} & v_{21} & v_{22} & c_{2}^{2} \\ c_{0}^{2} & c_{1}^{2} & c_{2}^{2} & 0\end{vmatrix}.\]
\NFolio{F36}{87}If we substitute the value of \(v_{\varkappa\lambda}\) and then multiply the elements of the first row and column by \(\sigma_{04}\), those of the second by \(\sigma_{14}\), and those of the third by \(\sigma_{24}\), then each of the elements \(v_{\varkappa\lambda} \sigma_{\varkappa4} \sigma_{\lambda4}\) contains the factor \(\sigma_{04} \sigma_{14} \sigma_{24} \sigma_{34}\). We thus find that the determinant equals \(\sigma_{34}^{2}\) times the determinant \Go{en-q-F36-10-28}{(28.)} \Go{en-F36-s10}{§ 10}. Consequently
\[g(a_{3}) g(a_{4}) - (g(a_{3}, a_{4}))^{2} = -\frac{1}{4} \varphi(2u) \sigma_{34}^{2} (\psi_{34}^{2} + \varphi \varphi_{34}),\]
and in general\FA{q-F36-11-6}
\[g(a_{\alpha}) g(a_{\beta}) - (g(a_{\alpha}, a_{\beta}))^{2} = -\frac{1}{4} \varphi(2u) (\sigma_{\alpha\beta}(u))^{2} ((\psi_{\alpha\beta}(u))^{2} + \varphi(u) \varphi_{\alpha\beta}(u)). \tag{6.}\]
Likewise,
\[g(a_{2}, a_{3}) g(a_{4}) - g(a_{2}, a_{4}) g(a_{3}, a_{4}) = -c_{0}^{2} \varphi(2u) (p_{11} p_{23} - p_{12} p_{13})\]
and
\[4 c_{0}^{4} c_{1}^{2} c_{2} c_{3} (p_{11} p_{23} - p_{12} p_{13}) = -\begin{vmatrix} v_{00} & v_{01} & v_{02} & c_{0}^{2} \\ v_{10} & v_{11} & v_{12} & c_{1}^{2} \\ v_{30} & v_{31} & v_{32} & c_{3}^{2} \\ c_{0}^{2} & c_{1}^{2} & c_{2}^{2} & 0 \end{vmatrix}.\]
This determinant equals \(\sigma_{24} \sigma_{34}\) times the determinant \Go{en-q-F36-10-29}{(29.)} \Go{en-F36-s10}{§ 10}. Hence
\[g(a_{2}, a_{3}) g(a_{4}) - g(a_{2}, a_{4}) g(a_{3}, a_{4}) = -\frac{1}{4} \varphi(2u) \sigma_{24} \sigma_{34} (\psi_{24} \psi_{34} + \varphi \psi_{24,34}),\]
and in general\FA{q-F36-11-7}
\[\left\{ \begin{aligned} & g(a_{\alpha}, a_{\beta}) g(a_{\gamma}) - g(a_{\alpha}, a_{\gamma}) g(a_{\beta}, a_{\gamma}) \\ & = -\frac{1}{4} \varphi(2u) \sigma_{\alpha\gamma}(u) \sigma_{\beta\gamma}(u) (\psi_{\alpha\gamma}(u) \psi_{\beta\gamma}(u) + \varphi(u) \psi_{\alpha\gamma,\beta\gamma}(u)). \end{aligned} \right. \tag{7.}\]

The determinant of order three \(q_{44} = \sum \pm p_{11} p_{22} p_{33}\) can be calculated in much the same way. For a change, though, I will take another route. The relation \(\sum \pm q_{11} q_{22} q_{33} = p_{44} |p_{\varkappa\lambda}|^{2}\) gives the equation
\[\sum \pm g(a_{1}, a_{1}) g(a_{2}, a_{2}) g(a_{3}, a_{3}) = \frac{1}{16} \varphi(u) (\varphi(2u))^{2} \sigma_{23} \sigma_{31} \sigma_{12}.\]
Hence
\[\begin{gathered} (g(a_{0}, a_{0}) g(a_{6}, a_{6}) - (g(a_{0}, a_{6}))^{2})(g(a_{0}, a_{0}) g(a_{7}, a_{7}) - (g(a_{0}, a_{7}))^{2}) \\ - (g(a_{0}, a_{0}) g(a_{6}, a_{7}) - g(a_{0}, a_{6}) g(a_{0}, a_{7}))^{2} = g(a_{0}, a_{0}) \sum \pm g(a_{0}, a_{0}) g(a_{6}, a_{6}) g(a_{7}, a_{7}) \\ = \frac{1}{16} g(a_{0}) \varphi(u) (\varphi(2u))^{2} \sigma_{06} \sigma_{07} \sigma_{67}. \end{gathered}\]
But by \Go{en-q-F36-11-6}{(6.)} and \Go{en-q-F36-11-7}{(7.)} the left-hand side equals
\[\frac{1}{16} (\varphi(2u))^{2} \sigma_{06}^{2} \sigma_{07}^{2} ((\psi_{06}^{2} + \varphi \varphi_{06})(\psi_{07}^{2} + \varphi \varphi_{07}) - (\psi_{06} \psi_{07} + \varphi \psi_{06,07})^{2}).\]
By formula \Go{en-q-F36-10-30}{(30.)} \Go{en-F36-s10}{§ 10}, then, \(g(a_{0}) = \frac{4}{f} \Pi \sigma_{0\lambda}\), and in general\FA{q-F36-11-8}
\[g(a_{\alpha}) = \frac{4}{f} \prod\limits_{\lambda} \sigma_{\alpha\lambda}(u), \tag{8.}\]
\NFolio{F36}{88}where \(\lambda\) runs through the seven indices other than \(\alpha\). In passing, this formula together with equation \Go{en-q-F36-9-6}{(6.)} \Go{en-F36-s9}{§ 9} gives the remarkable relation
\[(\Pi \sigma_{0\lambda}) + (\Pi \sigma_{1\lambda}) + \cdots + (\Pi \sigma_{7\lambda}) = 0,\tag{9.}\]
and hence by \Go{en-q-F36-4-11}{(11.)} \Go{en-F36-s4}{§ 4},
\[(j, 0)(0, k)(\Pi \vartheta_{k0\lambda}) + (j, 1)(1, k)(\Pi \vartheta_{k1\lambda}) + \cdots + (j, 7)(7, k)(\Pi \vartheta_{k7\lambda}) = 0. \tag{10.}\]
Further,
\[\begin{gathered} (g(a_{0}, a_{0}) g(a_{1}, a_{1}) - (g(a_{0}, a_{1}))^{2})(g(a_{0}, a_{1}) g(a_{2}, a_{2}) - g(a_{0}, a_{2}) g(a_{1}, a_{2})) \\ + (g(a_{0}, a_{0}) g(a_{1}, a_{2}) - g(a_{0}, a_{1}) g(a_{0}, a_{2}))(g(a_{1}, a_{1}) g(a_{0}, a_{2}) - g(a_{1}, a_{0}) g(a_{1}, a_{2})) \\ = g(a_{0}, a_{1}) \sum \pm g(a_{0}, a_{0}) g(a_{1}, a_{1}) g(a_{2}, a_{2}),\end{gathered}\]
and hence
\[\frac{\varphi g(a_{0}, a_{1})}{\sigma_{01}} = (\psi_{01}^{2} + \varphi \varphi_{01})(\psi_{02} \psi_{12} + \varphi \psi_{02,12}) + (\psi_{01} \psi_{02} + \varphi \psi_{01,02})(\psi_{10} \psi_{12} + \varphi \psi_{10,12}),\]
where the terms not divisible by \(\varphi\) cancel. In general, therefore,\FA{q-F36-11-11}
\[\left\{ \begin{gathered} \frac{g(a_{\alpha}, a_{\beta})}{\sigma_{\alpha\beta}(u)} = (\psi_{\alpha\beta}(u))^{2} \psi_{\gamma\alpha,\gamma\beta}(u) + \psi_{\alpha\beta}(u) \psi_{\alpha\gamma}(u) \psi_{\beta\alpha,\beta\gamma}(u) \\ + \psi_{\beta\alpha}(u) \psi_{\beta\gamma}(u) \psi_{\alpha\beta,\alpha\gamma}(u) + \varphi_{\alpha\beta}(u) \psi_{\gamma\alpha}(u) \psi_{\gamma\beta}(u) + \varphi(u) \psi_{\alpha\beta,\alpha\gamma}(u) \psi_{\beta\alpha,\beta\gamma}(u) \\ + \varphi(u) \varphi_{\alpha\beta}(u) \psi_{\gamma\alpha,\gamma\beta}(u). \end{gathered} \right. \tag{11.}\]
Thus this expression has the same value for every index \(\gamma\) other than \(\alpha\) and \(\beta\).

If we denote by \(2F(x) G(x; w)\) the terms of degree five in the expansion of \(g(w)\) in powers of \(u\) (with \(u\) replaced by \(x\)), and by \(G(x; v, w)\) the polar of \(G(x; w)\), then by formulas \Go{en-q-F36-11-8}{(8.)} and \Go{en-q-F36-11-11}{(11.)},
\[G(x; a_{\alpha}) = 0, \quad G(x; a_{\alpha}, a_{\beta}) = x_{\alpha\beta}. \tag{12.}\]
Thus \(G(x; w) = x' G'(w) + x'' G''(w) + x''' G'''(w)\) is an integral linear function of \(x\), and \(G'(w) = 0\), \(G''(w) = 0\), \(G'''(w) = 0\) are the equations of three surfaces of the second class tangent to the eight planes \(a_{0},\penalty300  a_{1},\penalty300  \ldots a_{7}\). They are not enveloped by one and the same developable of the fourth class. For otherwise, as we readily see from the formulas above, the determinant of any three of the linear functions \(x_{\alpha\beta}\) would vanish.

If we denote the \emph{Hessian} covariant of \(F(x)\) by
\[\left| \frac{\partial^{2} F}{\partial x^{(\mu)} \partial x^{(\nu)}} \right| = -288 m^{2} G(x),\]
\NFolio{F36}{89}then, as I showed in J. C. \Go{en-F35-s11}{§ 11}.,
\[G \equiv G_{\alpha\beta} G_{\alpha\gamma} + G_{\beta\gamma} G_{\beta\alpha} + G_{\gamma\alpha} G_{\gamma\beta} \pmod{F}.\]
Thus if the terms of degree six in \(\varphi(u)\) are equal to \(G'(x)\), then by \Go{en-q-F36-11-11}{(11.)} those of \(\frac{g(a_{\alpha}, a_{\beta})}{\sigma_{\alpha\beta}}\) are congruent to \(G_{\alpha\beta}^{2} + G + 2G'\). If we therefore divide formula \Go{en-q-F36-11-6}{(6.)} by \(\sigma_{\alpha\beta}^{2}\) and compare the terms of degree ten, we find
\[3G' \equiv G \pmod{F}.\]
So the terms of degree six in \(\varphi(u)\) are \(\frac{1}{3} G(x) + F(x) Q(x)\), where \(Q(x)\) is a quadratic function.

\Head{\SecMark{F36-s12}{§ 12. The function χαβγδ(u)}§ 12. The function \(\chi_{\alpha\beta\gamma\delta}(u)\).}
Calculating the determinants of order two of the system \(g(a_{\alpha}, a_{\beta})\) that were not determined in the preceding section leads to a theta function of degree four that we have not yet considered. The equation\FA{q-F36-12-1}
\[f^{2} p_{01,23} = \prod\limits_{\lambda}{}_{5}^{7} f_{014\lambda} f_{234\lambda}, \tag{1.}\]
where the index 4 is singled out only in appearance, defines a constant \(p_{\alpha\beta,\gamma\delta} = p_{\gamma\delta,\alpha\beta}\) which changes sign if we interchange \(\alpha\) with \(\beta\) or \(\gamma\) with \(\delta\). By formulas \Go{en-q-F36-9-9}{(9.)} and \Go{en-q-F36-9-10}{(10.)} \Go{en-F36-s9}{§ 9},
\[f_{0123} p_{01,23} = -\frac{f_{0123}^{2}}{f^{2}} \frac{(\Pi f_{014\lambda})(\Pi f_{234\lambda})}{(\Pi f_{567\lambda})} = (0123)(01, 23) \varepsilon \left( \frac{g_{0,1,2} g_{0,1,3} g_{0,1,4} g_{2,3,4} g_{23}}{g_{5,6,7} g g_{01} c^{3} c_{0123}} \right)^{2},\]
so by \Go{en-q-F36-4-4}{(4.)} \Go{en-F36-s4}{§ 4},\FA{q-F36-12-2}
\[f_{0123} p_{01,23} = (0123)(01, 23) \varepsilon \left( \frac{g_{01} g_{23}}{g c c_{0123}} \right)^{2}. \tag{2.}\]
Just as formulas \Go{en-q-F36-9-10}{(10.)} and \Go{en-q-F36-9-11}{(11.)} \Go{en-F36-s9}{§ 9} and \Go{en-q-F36-10-15}{(15.)} \Go{en-F36-s10}{§ 10} correspond to formulas \Go{en-q-F36-12-1}{(1.)}, (20.), and \Go{en-q-F36-4-7}{(7.)} \Go{en-F36-s4}{§ 4}, this formula corresponds to formula \Go{en-q-F36-4-22}{(22.)} \Go{en-F36-s4}{§ 4}, and we can also set up formulas that are analogous in the same way to formulas (21.), (23.), and \Go{en-q-F36-4-6}{(6.)} \Go{en-F36-s4}{§ 4}.

If we set \(v = -u\) in equation \Go{en-q-F36-6-11}{(11.)} \Go{en-F36-s6}{§ 6}, we find
\[8 \vartheta_{k}(u) \vartheta_{k01}(u) \vartheta_{k23}(u) \vartheta_{k0123}(u) = \sum (r, 0123r) \vartheta_{kr01}(0) \vartheta_{kr23}(0) \vartheta_{kr0123}(0) \vartheta_{kr}(2u).\]
Here \(r\) can only be \([02\varkappa\lambda]\) or \([03\varkappa\lambda]\), where \(\varkappa,\penalty300  \lambda = 4,\penalty300  5,\penalty300  6,\penalty300  7\), and consequently
\[\begin{gathered} 8 \vartheta_{k}(u) \vartheta_{k01}(u) \vartheta_{k23}(u) \vartheta_{k0123}(u) \\ = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda}{}_{4}^{7} (0, 12)(2, 03)(0123\varkappa\lambda, \varkappa\lambda) c_{02\varkappa\lambda} c_{31\varkappa\lambda} c_{03\varkappa\lambda} c_{12\varkappa\lambda} \left( \frac{\vartheta_{k02\varkappa\lambda}(2u)}{c_{02\varkappa\lambda}} - \frac{\vartheta_{k03\varkappa\lambda}(2u)}{c_{03\varkappa\lambda}} \right). \end{gathered}\]
\NFolio{F36}{90}But from equations \Go{en-q-F36-4-22}{(22.)} and \Go{en-q-F36-4-23}{(23.)} \Go{en-F36-s4}{§ 4} we get
\[\frac{g_{4501} g_{4523}}{g_{0123}} c c_{0123} c_{0145} c_{2345} = \frac{g_{01} g_{23}}{g_{0123}} (0, 12)(2, 03)(45, 67) c_{0245} c_{3145} c_{0345} c_{1245},\]
and hence
\[(0, 12)(2, 03)(45, 67) g_{01} g_{23} c_{0245} c_{3145} c_{0345} c_{1245} = c^{3} c_{0123} f_{0145} f_{2345}.\]
This gives\FA{q-F36-12-3}
\[8 \sigma(u) \sigma_{01}(u) \sigma_{23}(u) \frac{\sigma_{0123}(u)}{f_{0123}} = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda}{}_{4}^{7} f_{01\varkappa\lambda} f_{23\varkappa\lambda} \left( \frac{\sigma_{02\varkappa\lambda}(2u)}{f_{02\varkappa\lambda}} - \frac{\sigma_{03\varkappa\lambda}(2u)}{f_{03\varkappa\lambda}} \right). \tag{3.}\]
Now by equation \Go{en-q-F36-9-9}{(9.)} \Go{en-F36-s9}{§ 9} and \Go{en-q-F36-12-2}{(2.)},
\[p_{01,23} = \frac{(0, 13)(3, 02) c g_{01} g_{23}}{c_{0123} g_{02} g_{31} g_{03} g_{12}}.\]
Thus by increasing \(u\) by \([02]\) we find\FA{q-F36-12-4}
\[8 p_{01,23} \sigma_{02}(u) \sigma_{31}(u) \sigma_{03}(u) \sigma_{12}(u) = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda}{}_{4}^{7} f_{01\varkappa\lambda} f_{23\varkappa\lambda} \left( \frac{\sigma_{02\varkappa\lambda}(2u)}{f_{02\varkappa\lambda}} + \frac{\sigma_{03\varkappa\lambda}(2u)}{f_{03\varkappa\lambda}} \right). \tag{4.}\]
If we therefore set\FA{q-F36-12-5}
\[\chi_{0123}(u) = p_{01,23} \sigma_{02} \sigma_{31} \sigma_{03} \sigma_{12} + p_{02,31} \sigma_{03} \sigma_{12} \sigma_{01} \sigma_{23} + p_{03,12} \sigma_{01} \sigma_{23} \sigma_{02} \sigma_{31}, \tag{5.}\]
then by \Go{en-q-F36-9-2}{(2.)} \Go{en-F36-s9}{§ 9},\FA{q-F36-12-6}
\[-8 \chi_{0123}(u) = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda} (f_{01\varkappa\lambda} \sigma_{23\varkappa\lambda}(2u) + f_{02\varkappa\lambda} \sigma_{31\varkappa\lambda}(2u) + f_{03\varkappa\lambda} \sigma_{12\varkappa\lambda}(2u)). \tag{6.}\]
By this equation,
\[\chi_{\alpha\beta\gamma\delta}(u) = \pm \chi_{\varkappa\lambda\mu\nu}(u). \tag{7.}\]
The function \(\chi_{\alpha\beta\gamma\delta}\) changes sign when any two of its indices are interchanged. Strictly speaking, this function should be denoted by \(\chi_{k,k\alpha\beta\gamma\delta}\). In the same way a function \(\chi_{a,b}\) corresponds to each pair of even characteristics, so the number of such functions is \(\frac{36 \ldotp 35}{2} = 630\), as I calculated in another way in J. C. \Go{en-F35-s13}{§ 13}.

If we also set
\[\chi_{01,23}(u) = p_{01,23} \sigma_{02} \sigma_{31} \sigma_{03} \sigma_{12} + \frac{\sigma \sigma_{0123}}{f_{0123}} (\sigma_{02} \sigma_{31} - \sigma_{03} \sigma_{12}), \tag{8.}\]
then\FA{q-F36-12-9}
\[\chi_{\alpha\beta\gamma\delta} = \chi_{\alpha\beta,\gamma\delta} + \chi_{\alpha\gamma,\delta\beta} + \chi_{\alpha\delta,\beta\gamma},\tag{9.}\]
and by \Go{en-q-F36-12-3}{(3.)} and \Go{en-q-F36-12-4}{(4.)},\FA{q-F36-12-10}
\[8 \chi_{01,23}(u) = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda} (f_{01\varkappa\lambda} \sigma_{23\varkappa\lambda}(2u) - f_{02\varkappa\lambda} \sigma_{31\varkappa\lambda}(2u) - f_{03\varkappa\lambda} \sigma_{12\varkappa\lambda}(2u)). \tag{10.}\]
The function \(\chi_{0123}(u)\) has period \([0123]\), and from equations \Go{en-q-F36-12-6}{(6.)} \NFolio{F36}{91}and \Go{en-q-F36-12-10}{(10.)} it follows that
\[\chi_{01,23}(u) = \frac{(01) \chi_{0123}(u + [01])}{(\eta_{01}(u))^{4}} = \frac{(23) \chi_{0123}(u + [23])}{(\eta_{23}(u))^{4}}.\tag{11.}\]
The function \(\chi_{\alpha\beta\gamma\delta}\) stands in a simple relation to the functions \(\psi_{\alpha\beta}\), which can be found as follows: the sum
\[\begin{aligned} & \sum (F_{0\alpha\beta\gamma} f_{1\alpha\beta\gamma} - F_{1\alpha\beta\gamma} f_{0\alpha\beta\gamma})(F_{2\varkappa\lambda\mu} f_{3\varkappa\lambda\mu} - F_{3\varkappa\lambda\mu} f_{2\varkappa\lambda\mu}) \\ & + (F_{0\alpha\beta\gamma} f_{2\alpha\beta\gamma} - F_{2\alpha\beta\gamma} f_{0\alpha\beta\gamma})(F_{3\varkappa\lambda\mu} f_{1\varkappa\lambda\mu} - F_{1\varkappa\lambda\mu} f_{3\varkappa\lambda\mu}) \\ & + (F_{0\alpha\beta\gamma} f_{3\alpha\beta\gamma} - F_{3\alpha\beta\gamma} f_{0\alpha\beta\gamma})(F_{1\varkappa\lambda\mu} f_{2\varkappa\lambda\mu} - F_{2\varkappa\lambda\mu} f_{1\varkappa\lambda\mu}), \end{aligned}\]
in which each of the six indices runs from 0 to 7, breaks up, when we carry out the multiplications, into twelve sums, which I combine in pairs. Then, for example, by \Go{en-q-F36-8-13}{(13.)} \Go{en-F36-s8}{§ 8},
\[\begin{aligned} & -\mathfrak{S}_{01} = \sum f_{0\alpha\beta\gamma} f_{1\varkappa\lambda\mu} (F_{2\alpha\beta\gamma} F_{3\varkappa\lambda\mu} - F_{3\alpha\beta\gamma} F_{2\varkappa\lambda\mu}) \\ & \quad = \sum f_{0\alpha\beta\gamma} f_{1\varkappa\lambda\mu} (F_{\alpha\beta\gamma\varkappa} F_{23\lambda\mu} + F_{\alpha\beta\gamma\lambda} F_{23\mu\varkappa} + F_{\alpha\beta\gamma\mu} F_{23\varkappa\lambda}). \end{aligned}\]
The three sums that occur here differ only in the names of the summation indices, and hence
\[-\mathfrak{S}_{01} = 3 \sum f_{0\alpha\beta\gamma} f_{1\varkappa\lambda\delta} F_{\alpha\beta\gamma\delta} F_{23\varkappa\lambda}.\]
If we interchange \(\delta\) with \(\alpha\), \(\beta\), and \(\gamma\) and add the three sums so formed to the original sum, we find
\[-4\mathfrak{S}_{01} = 3 \sum (f_{1\varkappa\lambda\delta} f_{0\alpha\beta\gamma} - f_{1\varkappa\lambda\alpha} f_{0\delta\beta\gamma} - f_{1\varkappa\lambda\beta} f_{0\alpha\delta\gamma} - f_{1\varkappa\lambda\gamma} f_{0\alpha\beta\delta}) F_{\alpha\beta\gamma\delta} F_{23\varkappa\lambda},\]
and consequently by \Go{en-q-F36-9-2}{(2.)} \Go{en-F36-s9}{§ 9},
\[-4\mathfrak{S}_{01} = 3 \sum f_{\alpha\beta\gamma\delta} f_{01\varkappa\lambda} F_{\alpha\beta\gamma\delta} F_{23\varkappa\lambda}.\]
Likewise, we find
\[-4\mathfrak{S}_{23} = 4 \sum F_{0\alpha\beta\gamma} F_{1\varkappa\lambda\mu} (f_{2\alpha\beta\gamma} f_{3\varkappa\lambda\mu} - f_{3\alpha\beta\gamma} f_{2\varkappa\lambda\mu}) = 3 \sum f_{\alpha\beta\gamma\delta} f_{23\varkappa\lambda} F_{\alpha\beta\gamma\delta} F_{01\varkappa\lambda}.\]
Now since, for example, \(\sum f_{\alpha\beta\gamma\delta} F_{\alpha\beta\gamma\delta} = 24 \mathfrak{S} f_{\alpha\beta\gamma\delta} F_{\alpha\beta\gamma\delta}\), we get the determinant identity
\[\Shrink{0.978}{\begin{gathered} \mathfrak{S} (F_{0\alpha\beta\gamma} f_{1\alpha\beta\gamma} - F_{1\alpha\beta\gamma} f_{0\alpha\beta\gamma}) \ldotp \mathfrak{S} (F_{2\alpha\beta\gamma} f_{3\alpha\beta\gamma} - F_{3\alpha\beta\gamma} f_{2\alpha\beta\gamma}) \\ + \mathfrak{S} (F_{0\alpha\beta\gamma} f_{2\alpha\beta\gamma} - F_{2\alpha\beta\gamma} f_{0\alpha\beta\gamma}) \ldotp \mathfrak{S} (F_{3\alpha\beta\gamma} f_{1\alpha\beta\gamma} - F_{1\alpha\beta\gamma} f_{3\alpha\beta\gamma}) \\ + \mathfrak{S} (F_{0\alpha\beta\gamma} f_{3\alpha\beta\gamma} - F_{3\alpha\beta\gamma} f_{0\alpha\beta\gamma}) \ldotp \mathfrak{S} (F_{1\alpha\beta\gamma} f_{2\alpha\beta\gamma} - F_{2\alpha\beta\gamma} f_{1\alpha\beta\gamma}) \\ = -\mathfrak{S} (f_{\alpha\beta\gamma\delta} F_{\alpha\beta\gamma\delta}) \ldotp \mathfrak{S} (f_{01\varkappa\lambda} F_{23\varkappa\lambda} + f_{23\varkappa\lambda} F_{01\varkappa\lambda} + f_{02\varkappa\lambda} F_{31\varkappa\lambda} + f_{31\varkappa\lambda} F_{02\varkappa\lambda} + f_{03\varkappa\lambda} F_{12\varkappa\lambda} + f_{12\varkappa\lambda} F_{03\varkappa\lambda}). \end{gathered}}\]
With the help of formulas \Go{en-q-F36-8-37}{(37.)} \Go{en-F36-s8}{§ 8}, \Go{en-q-F36-5-18}{(18.)} \Go{en-F36-s5}{§ 5}, \Go{en-q-F36-6-17}{(17.)} \Go{en-F36-s6}{§ 6}, and \Go{en-q-F36-12-6}{(6.)}, this gives the equation\FA{q-F36-12-12}
\[\sigma_{\alpha\beta} \psi_{\alpha\beta} \sigma_{\gamma\delta} \psi_{\gamma\delta} + \sigma_{\alpha\gamma} \psi_{\alpha\gamma} \sigma_{\delta\beta} \psi_{\delta\beta} + \sigma_{\alpha\delta} \psi_{\alpha\delta} \sigma_{\beta\gamma} \psi_{\beta\gamma} = \varphi \ldotp \chi_{\alpha\beta\gamma\delta}. \tag{12.}\]

\NFolio{F36}{92}If we increase \(u\) by \([01]\) in equation \Go{en-q-F36-5-18}{(18.)} \Go{en-F36-s5}{§ 5}, we find, up to a constant factor,\FA{q-F36-12-13}
\[8 (\sigma_{01}(u))^{2} \varphi_{01}(u) = -\mathfrak{S} f_{01\varkappa\lambda} \sigma_{01\varkappa\lambda}(2u) + \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma}{}_{2}^{7} f_{0\alpha\beta\gamma} \sigma_{0\alpha\beta\gamma}(2u). \tag{13.}\]

Equations \Go{en-q-F36-12-5}{(5.)}, \Go{en-q-F36-12-6}{(6.)}, and \Go{en-q-F36-5-17}{(17.)} \Go{en-F36-s5}{§ 5} (for \(v = 0\)) give the relation
\[4 (\sigma_{01}(u))^{2} = -\mathop{\mathfrak{S}}\limits_{\varkappa,\lambda} (\sigma_{01\varkappa\lambda}(u))^{2} + \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma}{}_{2}^{7} (\sigma_{0\alpha\beta\gamma}(u))^{2}.\]
By examining the terms of degree two in these two formulas, we see that the constant factor in equation \Go{en-q-F36-12-13}{(13.)} is correctly determined. If we increase the variable by \([01]\) in the expression \Go{en-q-F36-6-17}{(17.)} \Go{en-F36-s6}{§ 6} for \(\sigma \sigma_{12} \psi_{12}\), we get, up to a constant factor,
\[-8 \sigma_{01}(u) \sigma_{02}(u) \psi_{01,02}(u) = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda} (f_{01\varkappa\lambda} \sigma_{02\varkappa\lambda}(2u) + f_{02\varkappa\lambda} \sigma_{01\varkappa\lambda}(2u)). \tag{14.}\]
We can see that the constant factor is correctly determined with the help of the equation
\[-2 \sigma_{01}(u) \sigma_{02}(u) = \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda} \sigma_{01\varkappa\lambda}(u) \sigma_{02\varkappa\lambda}(u),\]
which follows from \Go{en-q-F36-8-1}{(1.)} \Go{en-F36-s8}{§ 8}.

After these preparations I turn to the determinant \(g(a_{\alpha},\penalty300  a_{\gamma}) g(a_{\beta},\penalty300  a_{\delta}) - g(a_{\alpha},\penalty300  a_{\delta}) g(a_{\beta},\penalty300  a_{\gamma})\), which I set equal to
\[-\frac{1}{4} \varphi(2u) (\sigma_{\alpha\beta}(u) \sigma_{\gamma\delta}(u) \psi_{\alpha\beta}(u) \psi_{\gamma\delta}(u) - \varphi(u) \chi_{\alpha\beta,\gamma\delta}(u) - f_{\alpha\beta\gamma\delta} t_{\alpha\beta\gamma\delta}).\]
To calculate the quantity \(t_{\alpha\beta\gamma\delta}\) thus defined, I consider the linear function
\[\begin{gathered} f(w) = \frac{4}{\varphi(2u)} (g(a_{0}, a_{2}) g(a_{1}, w) - g(a_{1}, a_{2}) g(a_{0}, w)) \\ + \frac{\sigma_{01}(u) \psi_{01}(u)}{8 \sigma(u)} \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma} \sigma_{2\alpha\beta\gamma}(2u) (w, a_{\alpha}, a_{\beta}, a_{\gamma}) \\ - \frac{\varphi(u)}{8} \mathop{\mathfrak{S}}\limits_{\varkappa,\lambda} (\sigma_{01\varkappa\lambda}(2u) (a_{2}, w, a_{\varkappa}, a_{\lambda}) - \sigma_{02\varkappa\lambda}(2u) (w, a_{1}, a_{\varkappa}, a_{\lambda}) - \sigma_{12\varkappa\lambda}(2u) (a_{0}, w, a_{\varkappa}, a_{\lambda})). \end{gathered}\]
If \(\lambda > 2\), then \(f(a_{\lambda}) = f_{012\lambda} t_{012\lambda}\). By \Go{en-q-F36-11-7}{(7.)} \Go{en-F36-s11}{§ 11}, \(f(a_{0}) = f(a_{1}) = f(a_{2}) = 0\). Finally, by \Go{en-q-F36-9-6}{(6.)} \Go{en-F36-s9}{§ 9}, \(\sum\limits_{\lambda} f_{567\lambda} f(a_{\lambda}) = 0\), and consequently \(t_{0123} = t_{0124}\). Hence \(t_{\alpha\beta\gamma\delta}\) is independent of \(\delta\). Moreover, since \(t_{\alpha\beta\gamma\delta} = t_{\beta\alpha\delta\gamma} = t_{\gamma\delta\alpha\beta} = t_{\delta\gamma\beta\alpha}\), \(t_{\alpha\beta\gamma\delta} = t\) is independent of the indices. With the help of equations \Go{en-q-F36-12-9}{(9.)} and \Go{en-q-F36-12-12}{(12.)} we see from the identity
\[\begin{gathered} (g(a_{\alpha}, a_{\gamma}) g(a_{\beta}, a_{\delta}) - g(a_{\alpha}, a_{\delta}) g(a_{\beta}, a_{\gamma})) + (g(a_{\alpha}, a_{\delta}) g(a_{\beta}, a_{\gamma}) - g(a_{\alpha}, a_{\beta}) g(a_{\gamma}, a_{\delta})) \\ + (g(a_{\alpha}, a_{\beta}) g(a_{\gamma}, a_{\delta}) - g(a_{\alpha}, a_{\gamma}) g(a_{\beta}, a_{\delta})) = 0\end{gathered}\]
that \(t = 0\). Thus we have the relation\FA{q-F36-12-15}
\[\left\{ \begin{aligned} & g(a_{\alpha}, a_{\gamma}) g(a_{\beta}, a_{\delta}) - g(a_{\alpha}, a_{\delta}) g(a_{\beta}, a_{\gamma}) \\ & = -\frac{1}{4} \varphi(2u) (\sigma_{\alpha\beta}(u) \sigma_{\gamma\delta}(u) \psi_{\alpha\beta}(u) \psi_{\gamma\delta}(u) - \varphi(u) \chi_{\alpha\beta,\gamma\delta}(u)). \end{aligned} \right. \tag{15.}\]

\NFolio{F36}{93}\Head{\SecMark{F36-s13}{§ 13. The function h(y, z)}§ 13. The function \(h(y, z)\).}
If \(h(y, z)\) is the polar of \(h(z)\) and \(h_{\alpha\beta\gamma,\alpha'\beta'\gamma'}\) its value when we substitute for \(y\) the coordinates of the intersection of the three planes \(a_{\alpha},\penalty300  a_{\beta},\penalty300  a_{\gamma}\) and for \(z\) those of the intersection of the three planes \(a_{\alpha'},\penalty300  a_{\beta'},\penalty300  a_{\gamma'}\), then\FA{q-F36-13-1}
\[\sum \pm g(a_{\alpha}, a_{\alpha'}) g(a_{\beta}, a_{\beta'}) g(a_{\gamma}, a_{\gamma'}) = \frac{1}{16} \varphi(u) (\varphi(2u))^{2} h_{\alpha\beta\gamma,\alpha'\beta'\gamma'}, \tag{1.}\]
and, as is easily shown,
\[\left\{ \begin{aligned} & -\begin{vmatrix} 0 & f_{\alpha'\beta'\gamma'\varkappa'} & f_{\alpha'\beta'\gamma'\lambda'} & f_{\alpha'\beta'\gamma'\mu'} \\ f_{\alpha\beta\gamma\varkappa} & g(a_{\varkappa}, a_{\varkappa'}) & g(a_{\varkappa}, a_{\lambda'}) & g(a_{\varkappa}, a_{\mu'}) \\ f_{\alpha\beta\gamma\lambda} & g(a_{\lambda}, a_{\varkappa'}) & g(a_{\lambda}, a_{\lambda'}) & g(a_{\lambda}, a_{\mu'}) \\ f_{\alpha\beta\gamma\mu} & g(a_{\mu}, a_{\varkappa'}) & g(a_{\mu}, a_{\lambda'}) & g(a_{\mu}, a_{\mu'}) \end{vmatrix} \\ & = \varphi(2u) (h_{\alpha\beta\gamma,\alpha'\beta'\gamma'} h_{\varkappa\lambda\mu,\varkappa'\lambda'\mu'} - h_{\alpha\beta\gamma,\varkappa'\lambda'\mu'} h_{\varkappa\lambda\mu,\alpha'\beta'\gamma'}). \end{aligned} \right. \tag{2.}\]
I used a special case of this formula several times in \Go{en-F36-s11}{§ 11}, namely the equation\FA{q-F36-13-3}
\[\left\{ \begin{aligned} & f_{\alpha\beta\gamma\delta} f_{\alpha'\beta'\gamma'\delta'} (g(a_{\alpha}, a_{\alpha'}) g(a_{\beta}, a_{\beta'}) - g(a_{\alpha}, a_{\beta'}) g(a_{\beta}, a_{\alpha'})) \\ & \quad = \varphi(2u) (h_{\alpha\beta\gamma,\alpha'\beta'\gamma'} h_{\alpha\beta\delta,\alpha'\beta'\delta'} - h_{\alpha\beta\gamma,\alpha'\beta'\delta'} h_{\alpha\beta\delta,\alpha'\beta'\gamma'}).\end{aligned} \right. \tag{3.}\]

To calculate those values of \(h(y, z)\), I introduce the notation
\[\sigma_{\varkappa\lambda}(u) \psi_{\varkappa\lambda}(u) = \Psi_{\varkappa\lambda}(u), \quad \sigma_{\alpha\beta\gamma\delta}(u) \psi_{\alpha\beta\gamma\delta}(u) = f_{\alpha\beta\gamma\delta} \Psi_{\alpha\beta\gamma\delta}(u).\tag{4.}\]
These functions change sign when two of their indices are interchanged, and\FA{q-F36-13-5}
\[\Psi_{\varkappa\lambda\mu\nu}(u) = \mp \Psi_{\alpha\beta\gamma\delta}(u). \tag{5.}\]
If two of the indices are equal, these expressions are to vanish identically. There are a great many linear equations among the even functions \(\Psi_{\varkappa\lambda}\) as well as among the odd functions \(\Psi_{\alpha\beta\gamma\delta}\). By formulas \Go{en-q-F36-6-17}{(17.)} \Go{en-F36-s6}{§ 6} and \Go{en-q-F36-5-18}{(18.)} \Go{en-F36-s5}{§ 5},\FA{q-F36-13-6}
\[8 \sigma(u) \Psi_{\varkappa\lambda}(u) = \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma} f_{\lambda\alpha\beta\gamma} \sigma_{\varkappa\alpha\beta\gamma}(2u) = -\mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma} f_{\varkappa\alpha\beta\gamma} \sigma_{\lambda\alpha\beta\gamma}(2u)\tag{6.}\]
and
\[8 (\sigma(u))^{2} \varphi(u) = \mathop{\mathfrak{S}}\limits_{\alpha,\beta,\gamma} f_{\varkappa\alpha\beta\gamma} \sigma_{\varkappa\alpha\beta\gamma}(2u).\]
By equation \Go{en-q-F36-9-1}{(1.)} \Go{en-F36-s9}{§ 9}, therefore,
\[\sum\limits_{\lambda} f_{\alpha\beta\gamma\lambda} \Psi_{\lambda\delta}(u) = f_{\alpha\beta\gamma\delta} \sigma(u) \varphi(u), \tag{7.}\]
whether the indices \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta\) are distinct or not, \NFolio{F36}{94}and more generally,
\[\sum\limits_{\lambda} \Psi_{\varkappa\lambda} z_{\lambda} = -\sigma(u) \varphi(u) z_{\varkappa}. \tag{8.}\]
Of the many equations that can be derived from this, I mention only the following. If \(\varkappa, \lambda\) run through the indices 0, 1, 2 and \(\mu, \nu\) through the indices 3, 4, 5, then
\[\sum\limits_{\lambda} \Psi_{\varkappa\lambda} f_{\beta\lambda67} + \sum\limits_{\nu} \Psi_{\varkappa\nu} f_{\beta\nu67} = -\sigma \varphi f_{\beta\varkappa67},\]
and consequently
\[\sum\limits_{\varkappa,\lambda} \Psi_{\varkappa\lambda} f_{\alpha\varkappa67} f_{\beta\lambda67} + \sum\limits_{\varkappa,\nu} \Psi_{\varkappa\nu} f_{\alpha\varkappa67} f_{\beta\nu67} = -\sigma \varphi \sum\limits_{\varkappa} f_{\alpha\varkappa67} f_{\beta\varkappa67}.\]
Likewise,
\[\sum\limits_{\varkappa,\nu} \Psi_{\varkappa\nu} f_{\alpha\varkappa67} f_{\beta\nu67} + \sum\limits_{\mu,\nu} \Psi_{\mu\nu} f_{\alpha\mu67} f_{\beta\nu67} = +\sigma \varphi \sum\limits_{\nu} f_{\alpha\nu67} f_{\beta\nu67},\]
and hence
\[\sum\limits_{\varkappa,\lambda} \Psi_{\varkappa\lambda} f_{\alpha\varkappa67} f_{\beta\lambda67} = \sum\limits_{\mu,\nu} \Psi_{\mu\nu} f_{\alpha\mu67} f_{\beta\nu67},\]
or, since
\[f_{\alpha\varkappa67} f_{\beta\lambda67} - f_{\alpha\lambda67} f_{\beta\varkappa67} = f_{\alpha\beta67} f_{\varkappa\lambda67},\]
\[\sum\limits_{\varkappa,\lambda} \Psi_{\varkappa\lambda} f_{\varkappa\lambda67} = \sum\limits_{\mu,\nu} \Psi_{\mu\nu} f_{\mu\nu67}.\]
In general, if \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \varkappa,\penalty300  \lambda,\penalty300  \mu\) are six distinct indices, then
\[(f_{\alpha\beta\gamma\varkappa} \Psi_{\lambda\mu} + f_{\alpha\beta\gamma\lambda} \Psi_{\mu\varkappa} + f_{\alpha\beta\gamma\mu} \Psi_{\varkappa\lambda}) + (f_{\varkappa\lambda\mu\alpha} \Psi_{\beta\gamma} + f_{\varkappa\lambda\mu\beta} \Psi_{\gamma\alpha} + f_{\varkappa\lambda\mu\gamma} \Psi_{\alpha\beta}) = 0. \tag{9.}\]
Substituting the expressions \Go{en-q-F36-11-1}{(1.)} \Go{en-F36-s11}{§ 11} into equation \Go{en-q-F36-8-20}{(20.)} \Go{en-F36-s8}{§ 8} gives
\[8 \sigma(u) \Psi_{\alpha\beta\gamma\delta}(u) = \sum\limits_{\lambda} (f_{\lambda\beta\gamma\delta} \sigma_{\alpha\lambda}(2u) + f_{\alpha\lambda\gamma\delta} \sigma_{\beta\lambda}(2u) + f_{\alpha\beta\lambda\delta} \sigma_{\gamma\lambda}(2u) + f_{\alpha\beta\gamma\lambda} \sigma_{\delta\lambda}(2u)), \tag{10.}\]
and this equation holds even when the indices are not distinct. More generally, I mention in passing that
\[\left\{ \begin{aligned} & 4 (\sigma(u) \sigma_{\alpha\beta\gamma\delta}(u) \psi_{\alpha\beta\gamma\delta}(v) + \sigma(v) \sigma_{\alpha\beta\gamma\delta}(v) \psi_{\alpha\beta\gamma\delta}(u)) \\ & = f_{\alpha\beta\gamma\delta} \sum\limits_{\lambda} (\sigma_{\lambda\beta\gamma\delta}(u-v) \sigma_{\alpha\lambda}(u+v) + \sigma_{\alpha\lambda\gamma\delta}(u-v) \sigma_{\beta\lambda}(u+v) \\ & + \sigma_{\alpha\beta\lambda\delta}(u-v) \sigma_{\gamma\lambda}(u+v) + \sigma_{\alpha\beta\gamma\lambda}(u-v) \sigma_{\delta\lambda}(u+v)). \end{aligned} \right. \tag{11.}\]
The former equation gives
\[8 \sigma \sum\limits_{\lambda} f_{\alpha'\beta'\gamma'\lambda} \Psi_{\alpha\beta\gamma\lambda} = \sum\limits_{\varkappa,\lambda} f_{\alpha'\beta'\gamma'\lambda} (f_{\varkappa\beta\gamma\lambda} \sigma_{\alpha\varkappa} + f_{\alpha\varkappa\gamma\lambda} \sigma_{\beta\varkappa} + f_{\alpha\beta\varkappa\lambda} \sigma_{\gamma\varkappa} + f_{\alpha\beta\gamma\varkappa} \sigma_{\varkappa\lambda}),\]
and hence by \Go{en-q-F36-9-1}{(1.)} \Go{en-F36-s9}{§ 9},
\[8 \sigma(u) \sum\limits_{\lambda} f_{\alpha'\beta'\gamma'\lambda} \Psi_{\alpha\beta\gamma\lambda}(u) = \sum\limits_{\varkappa,\lambda} f_{\alpha\beta\gamma\varkappa} f_{\alpha'\beta'\gamma'\lambda} \sigma_{\varkappa\lambda}(2u). \tag{12.}\]
By equation \Go{en-q-F36-11-2}{(2.)} \Go{en-F36-s11}{§ 11}, therefore,\FA{q-F36-13-13}
\[2 h_{\alpha\beta\gamma,\alpha'\beta'\gamma'} = \sum\limits_{\lambda} f_{\alpha'\beta'\gamma'\lambda} \Psi_{\alpha\beta\gamma\lambda}(u) = \sum\limits_{\lambda} f_{\alpha\beta\gamma\lambda} \Psi_{\alpha'\beta'\gamma'\lambda}(u). \tag{13.}\]
\NFolio{F36}{95}For example, for \(\alpha'\beta'\gamma' = \alpha\beta\gamma\) we get the equation
\[2 \sigma_{\beta\gamma}(u) \sigma_{\gamma\alpha}(u) \sigma_{\alpha\beta}(u) = \sum\limits_{\lambda} f_{\alpha\beta\gamma\lambda} \Psi_{\alpha\beta\gamma\lambda}(u) = \sum\limits_{\lambda} \sigma_{\alpha\beta\gamma\lambda}(u) \psi_{\alpha\beta\gamma\lambda}(u), \tag{14.}\]
which is a special case of formula \Go{en-q-F36-8-4}{(4.)} \Go{en-F36-s8}{§ 8}.

We can also arrive at formula \Go{en-q-F36-13-13}{(13.)} as follows. By \Go{en-q-F36-8-20}{(20.)} \Go{en-F36-s8}{§ 8}, \Go{en-q-F36-11-1}{(1.)} \Go{en-F36-s11}{§ 11}, and \Go{en-q-F36-13-1}{(1.)}, the coefficient of \(r\) in the determinant of order four
\[|g(a_{\varkappa}, a_{\lambda}) + r e_{\varkappa\lambda}| \qquad (\varkappa, \lambda = \alpha, \beta, \gamma, \delta)\]
is equal to \(\frac{1}{16} \varphi(u) (\varphi(2u))^{2} f_{\alpha\beta\gamma\delta} \Psi_{\alpha\beta\gamma\delta}\). With the help of the method I used in J. C. \Go{en-F35-s8}{§ 8}, we conclude that more generally
\[\left\{ \begin{gathered} \frac{1}{32} \varphi(u) (\varphi(2u))^{2} (f_{\alpha\beta\gamma\delta} \Psi_{\alpha'\beta'\gamma'\delta'}(u) + f_{\alpha'\beta'\gamma'\delta'} \Psi_{\alpha\beta\gamma\delta}(u)) = |g(a_{\lambda}, a_{\lambda'}) + r e_{\lambda\lambda'}|_{r^{1}} \\ \left(\begin{array}{l} \lambda = \alpha \; \beta \; \gamma \; \delta \\ \lambda' = \alpha' \beta' \gamma' \delta' \end{array}\right).\end{gathered} \right. \tag{15.}\]
We now find formula \Go{en-q-F36-13-13}{(13.)} here with the help of equation \Go{en-q-F36-13-1}{(1.)}, just as formula \Go{en-q-F36-13-3}{(3.)} was found there. But we can also carry the rest of the developments of that section over to the present investigation. Just as we found formulas \Go{en-q-F36-13-5}{(5.)} there, we find here the equation
\[\sum\limits_{\lambda} g(a_{\alpha}, a_{\lambda}) \Psi_{\lambda\beta\gamma\delta} = \frac{1}{8} f_{\alpha\beta\gamma\delta} \varphi(u) \varphi(2u), \tag{16.}\]
in which \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta\) need not be distinct; and just as we found formula \Go{en-q-F36-13-6}{(6.)} there, we find here the equation
\[\frac{1}{4} \varphi(2u) \sum\limits_{\lambda} \Psi_{\alpha\beta\gamma\lambda} \Psi_{\alpha'\beta'\gamma'\lambda} = |g(a_{\lambda}, a_{\lambda'}) + r e_{\lambda\lambda'}|_{r^{1}} \qquad \left(\begin{array}{l} \lambda = \alpha \; \beta \; \gamma \\ \lambda' = \alpha' \beta' \gamma' \end{array}\right). \tag{17.}\]
With the help of formulas \Go{en-q-F36-11-6}{(6.)} and \Go{en-q-F36-11-7}{(7.)} \Go{en-F36-s11}{§ 11} and \Go{en-q-F36-12-15}{(15.)} \Go{en-F36-s12}{§ 12}, this yields the relations
\[\left\{ \begin{aligned} & \sum\limits_{\lambda} \Psi_{\alpha\beta\gamma\lambda}^{2} + \Psi_{\beta\gamma}^{2} + \Psi_{\gamma\alpha}^{2} + \Psi_{\alpha\beta}^{2} = -\varphi (\sigma_{\beta\gamma}^{2} \varphi_{\beta\gamma} + \sigma_{\gamma\alpha}^{2} \varphi_{\gamma\alpha} + \sigma_{\alpha\beta}^{2} \varphi_{\alpha\beta}), \\ & \sum\limits_{\lambda} \Psi_{\alpha\beta\gamma\lambda} \Psi_{\alpha\beta\delta\lambda} + \Psi_{\beta\gamma} \Psi_{\beta\delta} + \Psi_{\alpha\gamma} \Psi_{\alpha\delta} = -\varphi (\sigma_{\beta\gamma} \sigma_{\beta\delta} \psi_{\beta\gamma,\beta\delta} + \sigma_{\alpha\gamma} \sigma_{\alpha\delta} \psi_{\alpha\gamma,\alpha\delta}), \\ & \sum\limits_{\lambda} \Psi_{\alpha\beta\varkappa\lambda} \Psi_{\gamma\delta\varkappa\lambda} + \Psi_{\alpha\beta} \Psi_{\gamma\delta} = \varphi \chi_{\alpha\beta,\gamma\delta}, \\ & \sum\limits_{\lambda} \Psi_{\alpha\beta\gamma\lambda} \Psi_{\alpha'\beta'\gamma'\lambda} = 0. \end{aligned} \right. \tag{18.}\]

\Head{\SecMark{F36-s14}{§ 14. New representations of the function φ(u)}§ 14. New representations of the function \(\varphi(u)\).}
In closing I want to develop one more representation of the function \(\varphi(u)\), altogether different from those considered so far. I was led to it by the remarks of Mr. \emph{Schottky} at the end of his paper \emph{Zur Theorie der Abelschen Functionen von vier Variabeln} (this Journal, vol. 102). Let \(p_{1}\) and \(p_{2}\) be two syzygetic characteristics \NFolio{F36}{96}different from the zero characteristic \(p_{0}\), and let \(p_{3} = -p_{1} p_{2}\). We can then choose an odd characteristic \(a_{0}\) so that the four characteristics \(a_{0} p_{\lambda} = a_{0\lambda}\) are all odd, and three even characteristics \(a_{1},\penalty300  a_{2},\penalty300  a_{3}\) so that the twelve characteristics \(a_{\alpha} p_{\lambda} = a_{\alpha\lambda}\) \((\alpha = 1,\penalty300  2,\penalty300  3)\) are all even. (Cf. my paper \emph{\Go{en-F27}{Ueber Gruppen von Thetacharakteristiken}}, this Journal, vol. 96, \Go{en-F27-s3}{§ 3}, which I will cite below as Gr.) Any three of the four characteristics \(a_{0},\penalty300  a_{1},\penalty300  a_{2},\penalty300  a_{3}\) are azygetic, and the sum of the four is congruent to one of the characteristics \(p_{\lambda}\).

If we write \(\vartheta_{\varkappa\lambda}\) for \(\vartheta_{a_{\varkappa} p_{\lambda}}\) for short, the two products \(\vartheta_{\varkappa0} \vartheta_{\varkappa1}\) and \(\vartheta_{\varkappa2} \vartheta_{\varkappa3}\) have the half-period \(p_{1}\) as a period, and the expressions
\[\vartheta_{\varkappa0} \vartheta_{\varkappa1} + \varepsilon (a_{\varkappa}, p_{1}) \sqrt{(p_{2}, p_{3})} \vartheta_{\varkappa2} \vartheta_{\varkappa3},\]
where \(\varepsilon = \pm 1\), have the half-period \(p_{2}\) as well; when \(u\) is increased by \(p_{1}\) or \(p_{2}\), they change in the same way for every value of \(\varkappa\). Thus at most two of these four functions are linearly independent (Gr. \Go{en-F27-s4}{§ 4}). So there is an equation of the form
\[\sum\limits_{\alpha}{}_{1}^{3} C_{\alpha} (\vartheta_{\alpha0}(u) \vartheta_{\alpha1}(u) + \varepsilon (a_{\alpha}, p_{1}) \sqrt{(p_{2}, p_{3})} \vartheta_{\alpha2}(u) \vartheta_{\alpha3}(u)) = 0.\]
We determine the ratios of the constants \(C_{\alpha}\) by setting \(u = a_{1} a_{2}\) or \(a_{1} a_{3}\). This gives the equation (which can also easily be derived from Gr. \Go{en-F27-s6}{§ 6} \Go{en-q-F27-6-2}{(2.)})
\[\begin{aligned} & \sum\limits_{\alpha}{}_{1}^{3} (a_{\alpha}, p_{1})((a_{0}, a_{\alpha}))(\vartheta_{\alpha0}(0) \vartheta_{\alpha1}(0) + \varepsilon (a_{\alpha}, p_{1}) \sqrt{(p_{2}, p_{3})} \vartheta_{\alpha2}(0) \vartheta_{\alpha3}(0)) \\ & \quad \times (\vartheta_{\alpha0}(u) \vartheta_{\alpha1}(u) + \varepsilon (a_{\alpha}, p_{1}) \sqrt{(p_{2}, p_{3})} \vartheta_{\alpha2}(u) \vartheta_{\alpha3}(u)) = 0. \end{aligned}\]
Since it holds for \(\varepsilon = \pm 1\), it gives
\[\sum\limits_{\alpha}{}_{1}^{3} ((a_{0}, a_{\alpha}))(\vartheta_{\alpha2}(0) \vartheta_{\alpha3}(0) \vartheta_{\alpha0}(u) \vartheta_{\alpha1}(u) + \vartheta_{\alpha0}(0) \vartheta_{\alpha1}(0) \vartheta_{\alpha2}(u) \vartheta_{\alpha3}(u)) = 0.\]
If we therefore set
\[r_{\alpha} = ((a_{0}, a_{\alpha})) \prod\limits_{\lambda}{}_{0}^{3} \vartheta_{\alpha\lambda}(0) \qquad (\alpha = 1, 2, 3), \tag{1.}\]
then\FA{q-F36-14-2}
\[\sum\limits_{\alpha}{}_{1}^{3} r_{\alpha} \left( \frac{\vartheta_{\alpha0}(u) \vartheta_{\alpha1}(u)}{\vartheta_{\alpha0}(0) \vartheta_{\alpha1}(0)} + \frac{\vartheta_{\alpha2}(u) \vartheta_{\alpha3}(u)}{\vartheta_{\alpha2}(0) \vartheta_{\alpha3}(0)} \right) = 0,\tag{2.}\]
and for \(u = 0\),\FA{q-F36-14-3}
\[r_{1} + r_{2} + r_{3} = 0. \tag{3.}\]
So the expression
\[\sum\limits_{\alpha}{}_{1}^{3} r_{\alpha} \left( \sum\limits_{\lambda}{}_{0}^{3} \left( \frac{\vartheta_{\alpha\lambda}(u)}{\vartheta_{\alpha\lambda}(0)} \right)^{2} \right)\]
\NFolio{F36}{97}vanishes for \(u = 0\), and since the terms of degree two in its expansion are the same as in the vanishing expression \Go{en-q-F36-14-2}{(2.)}, the expansion begins with the terms of degree four. This expression can therefore differ from the function \(\varphi(u)\) only by a constant factor, which, as I will show below, is equal to \(-r_{1} r_{2} r_{3}\). Hence\FA{q-F36-14-4}
\[-\frac{\varphi(u)}{r_{1} r_{2} r_{3}} = \sum\limits_{\alpha,\lambda} r_{\alpha} \left( \frac{\vartheta_{\alpha\lambda}(u)}{\vartheta_{\alpha\lambda}(0)} \right)^{2}. \tag{4.}\]
Adding to this formula \Go{en-q-F36-14-2}{(2.)} multiplied by 2 and the two analogous formulas gives
\[-\frac{\varphi(u)}{r_{1} r_{2} r_{3}} = \sum\limits_{\alpha,\varkappa,\lambda} r_{\alpha} \frac{\vartheta_{\alpha\varkappa}(u) \vartheta_{\alpha\lambda}(u)}{\vartheta_{\alpha\varkappa}(0) \vartheta_{\alpha\lambda}(0)},\]
or, if we set
\[\mathrm{S}_{\alpha} = \sum\limits_{\lambda}{}_{0}^{3} \frac{\vartheta_{\alpha\lambda}(u)}{\vartheta_{\alpha\lambda}(0)} \qquad (\alpha = 1, 2, 3),\tag{5.}\]
\[\FA{q-F36-14-6}\mathopen{}-\frac{\varphi(u)}{r_{1} r_{2} r_{3}} = \sum\limits_{\alpha}{}_{1}^{3} r_{\alpha} \mathrm{S}_{\alpha}^{2}. \tag{6.}\]
This equation can be put in many other forms with the help of a system of formulas that I will now derive. If \(a,\penalty300  a_{1},\penalty300  \ldots a_{2^{\mu}-1}\) and \(b,\penalty300  b_{1},\penalty300  \ldots b_{2^{2\varrho-\mu}-1}\) are two adjoint complete systems (Gr. \Go{en-F27-s5}{§ 5}), then
\[\begin{aligned} & 2^{\varrho-\mu} \sum (b a_{\lambda}) \vartheta_{a_{\lambda}}(u+v) \vartheta_{a_{\lambda}}(u-v) \vartheta_{a_{\lambda}}(u'+v') \vartheta_{a_{\lambda}}(u'-v') \\ & = (ab) \sum (a b_{\lambda}) \vartheta_{b_{\lambda}}(u+v') \vartheta_{b_{\lambda}}(u-v') \vartheta_{b_{\lambda}}(u'+v) \vartheta_{b_{\lambda}}(u'-v). \end{aligned}\]
For example, for \(\varrho = 3\), \(\mu = 2\), such systems are formed by the four characteristics \(a_{\alpha0},\penalty300  a_{\alpha1},\penalty300  a_{\alpha2},\penalty300  a_{\alpha3}\), with \(\alpha\) a fixed one of the four indices 0, 1, 2, 3, and the 16 characteristics \(a_{\varkappa\lambda}\) \((\varkappa,\penalty300  \lambda = 0,\penalty300  1,\penalty300  2,\penalty300  3)\), and hence
\[\begin{aligned} & 2 \sum\limits_{\lambda} (p_{\lambda}) \vartheta_{\alpha\lambda}(u+v) \vartheta_{\alpha\lambda}(u-v) \vartheta_{\alpha\lambda}(u'+v') \vartheta_{\alpha\lambda}(u'-v') \\ & = \sum\limits_{\varkappa,\lambda} (a_{\alpha} a_{\varkappa\lambda}) \vartheta_{\varkappa\lambda}(u+v') \vartheta_{\varkappa\lambda}(u-v') \vartheta_{\varkappa\lambda}(u'+v) \vartheta_{\varkappa\lambda}(u'-v). \end{aligned}\]
If we replace \(u,\penalty300  v,\penalty300  u',\penalty300  v'\) by \(u + \frac{w}{2},\penalty300  v + \frac{w}{2},\penalty300  \frac{w}{2},\penalty300  \frac{w}{2}\), we find
\[\begin{aligned} & 2 \sum\limits_{\lambda} (p_{\lambda}) \vartheta_{\alpha\lambda}(0) \vartheta_{\alpha\lambda}(w) \vartheta_{\alpha\lambda}(v-u) \vartheta_{\alpha\lambda}(u+v+w) \\ & = \sum\limits_{\varkappa,\lambda} (p_{\lambda})((a_{\alpha}, a_{\varkappa})) \vartheta_{\varkappa\lambda}(u) \vartheta_{\varkappa\lambda}(u+w) \vartheta_{\varkappa\lambda}(v) \vartheta_{\varkappa\lambda}(v+w). \end{aligned}\]
Setting \(v = u + p_{1}\) and \(w = p_{2}\) gives
\[\begin{aligned} & 2 \sum (p_{\lambda}) \vartheta_{a_{\alpha\lambda}}(0) \vartheta_{a_{\alpha\lambda} p_{1}}(0) \vartheta_{a_{\alpha\lambda} p_{2}}(0) \vartheta_{a_{\alpha\lambda} p_{3}}(2u) \\ & = \sum\limits_{\varkappa,\lambda} (p_{\lambda})((a_{\alpha}, a_{\varkappa})) \vartheta_{a_{\varkappa\lambda}}(u) \vartheta_{a_{\varkappa\lambda} p_{1}}(u) \vartheta_{a_{\varkappa\lambda} p_{2}}(u) \vartheta_{a_{\varkappa\lambda} p_{3}}(u). \end{aligned}\]
\NFolio{F36}{98}On the right-hand side the terms are equal in groups of four. Thus if we set
\[R_{\varkappa} = ((a_{0}, a_{\varkappa})) \prod\limits_{\lambda} \vartheta_{\varkappa\lambda} \left( \frac{u}{2} \right) \qquad (\varkappa = 0, 1, 2, 3), \tag{7.}\]
we get, for \(\alpha = 0\), \(\sum R_{\varkappa} = 0\), and for \(\alpha = 1,\penalty300  2,\penalty300  3\),
\[\frac{1}{2} r_{\alpha} S_{\alpha} = \sum\limits_{\varkappa}{}_{0}^{3} ((a_{0}, a_{\alpha}, a_{\varkappa})) R_{\varkappa}.\]
If \(\alpha,\penalty300  \beta,\penalty300  \gamma\) are distinct, then \(((a_{\alpha},\penalty300  a_{\beta},\penalty300  a_{\gamma})) = -1\), since the three characteristics \(a_{\alpha},\penalty300  a_{\beta},\penalty300  a_{\gamma}\) are azygetic. But if \(\alpha,\penalty300  \beta,\penalty300  \gamma\) are not all distinct, then \(((a_{\alpha},\penalty300  a_{\beta},\penalty300  a_{\gamma})) = +1\). This gives the equations\FA{q-F36-14-8}
\[\left\{ \begin{aligned} 0 & = R_{0} + R_{1} \quad + R_{2} + R_{3}, \\ \frac{1}{4} r_{1} S_{1} & = R_{0} + R_{1} = -R_{2} - R_{3}, \\ \frac{1}{4} r_{2} S_{2} & = R_{0} + R_{2} = -R_{3} - R_{1}, \\ \frac{1}{4} r_{3} S_{3} & = R_{0} + R_{3} = -R_{1} - R_{2}. \end{aligned} \right. \tag{8.}\]
Together with formulas \Go{en-q-F36-14-3}{(3.)} and \Go{en-q-F36-14-6}{(6.)}, these relations give
\[\begin{aligned} & \frac{1}{16} \varphi(u) = -r_{2} r_{3} (R_{2} + R_{3})^{2} - r_{3} r_{1} (R_{3} + R_{1})^{2} - r_{1} r_{2} (R_{1} + R_{2})^{2} \\ & = r_{1}^{2} R_{1}^{2} + r_{2}^{2} R_{2}^{2} + r_{3}^{2} R_{3}^{2} - 2 r_{2} r_{3} R_{2} R_{3} - 2 r_{3} r_{1} R_{3} R_{1} - 2 r_{1} r_{2} R_{1} R_{2},\end{aligned}\]
or\FA{q-F36-14-9}
\[\frac{1}{16} \varphi(u) = N (\sqrt{r_{1} R_{1}} + \sqrt{r_{2} R_{2}} + \sqrt{r_{3} R_{3}}). \tag{9.}\]
Here I have used the representations of \(S_{1},\penalty300  S_{2},\penalty300  S_{3}\) in which \(R_{0}\) does not occur. If \(\alpha,\penalty300  \beta,\penalty300  \gamma = 1,\penalty300  2,\penalty300  3\) and we use those in which \(R_{\gamma}\) does not occur, we get
\[\frac{1}{16} \varphi(u) = N (\sqrt{r_{\gamma} R_{0}} - \sqrt{r_{\alpha} R_{\beta}} + \sqrt{r_{\beta} R_{\alpha}}). \tag{10.}\]
Further, from equations \Go{en-q-F36-14-8}{(8.)} we have
\[\begin{aligned} & \frac{1}{4} r_{\alpha} r_{\beta} (S_{\alpha} + S_{\beta}) = -r_{\beta} (R_{\beta} + R_{\gamma}) - r_{\alpha} (R_{\gamma} + R_{\alpha}) = r_{\beta} (R_{0} + R_{\alpha}) + r_{\alpha} (R_{0} + R_{\beta}), \\ & \frac{1}{4} r_{\alpha} r_{\beta} (S_{\alpha} - S_{\beta}) = -r_{\beta} (R_{\beta} + R_{\gamma}) - r_{\alpha} (R_{0} + R_{\beta}) = r_{\beta} (R_{0} + R_{\alpha}) + r_{\alpha} (R_{\gamma} + R_{\alpha}), \end{aligned}\]
so that
\[\frac{1}{4} r_{\alpha} r_{\beta} (S_{\alpha} + S_{\beta}) = r_{\gamma} R_{\gamma} - r_{\alpha} R_{\alpha} - r_{\beta} R_{\beta} = -r_{\gamma} R_{0} + r_{\alpha} R_{\beta} + r_{\beta} R_{\alpha}\tag{11.}\]
and
\[\frac{1}{4} r_{\alpha} r_{\beta} (S_{\alpha} - S_{\beta}) = -r_{\alpha} R_{0} - r_{\beta} R_{\gamma} + r_{\gamma} R_{\beta} = r_{\beta} R_{0} + r_{\alpha} R_{\gamma} - r_{\gamma} R_{\alpha}. \tag{12.}\]
But by \Go{en-q-F36-14-9}{(9.)},
\[\frac{1}{16} \varphi(u) = (r_{\gamma} R_{\gamma} - r_{\alpha} R_{\alpha} - r_{\beta} R_{\beta})^{2} - 4 r_{\alpha} r_{\beta} R_{\alpha} R_{\beta},\]
and hence\FA{q-F36-14-13}
\[\varphi(u) = r_{\alpha}^{2} r_{\beta}^{2} \left( (S_{\alpha} + S_{\beta})^{2} - 64 \frac{R_{\alpha} R_{\beta}}{r_{\alpha} r_{\beta}} \right),\tag{13.}\]
\NFolio{F36}{99}and likewise\FA{q-F36-14-14}
\[\varphi(u) = r_{\alpha}^{2} r_{\beta}^{2} (S_{\alpha} - S_{\beta})^{2} - 64 r_{\alpha} r_{\beta} R_{0} R_{\gamma}. \tag{14.}\]
Finally, if in the identity
\[(x - y - z)(y - z - x)(z - x - y) - 8xyz = (x + y + z) N (\sqrt{x} + \sqrt{y} + \sqrt{z})\]
we replace \(x,\penalty300  y,\penalty300  z\) by \(r_{1} R_{1},\penalty300  r_{2} R_{2},\penalty300  r_{3} R_{3}\) or by \(r_{\gamma} R_{0},\penalty300  r_{\alpha} R_{\beta},\penalty300  r_{\beta} R_{\alpha}\), we find
\[\left\{ \begin{aligned} & r_{1}^{2} r_{2}^{2} r_{3}^{2} (S_{2} + S_{3})(S_{3} + S_{1})(S_{1} + S_{2}) - 8^{3} r_{1} r_{2} r_{3} R_{1} R_{2} R_{3} \\ & = 4 \varphi(u) (r_{1} R_{1} + r_{2} R_{2} + r_{3} R_{3}) = \varphi(u) (r_{1}^{2} S_{1} + r_{2}^{2} S_{2} + r_{3}^{2} S_{3})\end{aligned} \right. \tag{15.}\]
and
\[\left\{ \begin{aligned} & r_{1}^{2} r_{2}^{2} r_{3}^{2} (S_{\alpha} + S_{\beta})(S_{\beta} - S_{\gamma})(S_{\gamma} - S_{\alpha}) - 8^{3} r_{1} r_{2} r_{3} R_{0} R_{\alpha} R_{\beta} \\ & = 4 \varphi(u) (r_{\gamma} R_{0} + r_{\alpha} R_{\beta} + r_{\beta} R_{\alpha}) = \varphi(u) (r_{\gamma}^{2} S_{\gamma} - r_{\alpha}^{2} S_{\alpha} - r_{\beta}^{2} S_{\beta}). \end{aligned} \right. \tag{16.}\]
Comparing the terms of degree four in the formula
\[\varphi(u) = r_{\alpha}^{2} r_{\beta}^{2} \left( \sum\limits_{\lambda} \left( \frac{\vartheta_{\alpha\lambda}(u)}{\vartheta_{\alpha\lambda}(0)} - \frac{\vartheta_{\beta\lambda}(u)}{\vartheta_{\beta\lambda}(0)} \right) \right)^{2} - 64 r_{\alpha} r_{\beta} \prod\limits_{\lambda} \left( \vartheta_{0\lambda} \left( \frac{u}{2} \right) \vartheta_{\gamma\lambda} \left( \frac{u}{2} \right) \right),\tag{14.}\]
with \(u\) replaced by \(x\), we find
\[C F(x) = Q^{2} - 4 r_{\alpha} r_{\beta} r_{\gamma} \Pi (X_{0\lambda}),\]
where \(X_{0\lambda}\) is the sum of the terms of degree one in the expansion of \(\vartheta_{0\lambda}(u)\), \(Q\) denotes a function of degree two in \(x\), and \(C\) is a constant which I will now prove to be 1. This equation shows once again that the coefficients of the leading terms of the 28 odd theta functions are the coordinates of the bitangents of a curve of order four, and that the points of contact of four bitangents, any three of which are syzygetic, lie on a conic. If we choose the fundamental system on which \Go{en-F36-s2}{§ 2} is based so that \(p_{1} = [45]\), \(p_{2} = [67]\), \(-p_{3} = [4567]\), we can set \(a_{0} = [k47]\), \(a_{1} = [k4701]\), \(a_{2} = [k4702]\), and \(a_{3} = [k4703]\). Now by formula \Go{en-q-F36-9-21}{(21.)} \Go{en-F36-s9}{§ 9},
\[f_{4567}^{2} F(x) = (x_{46} x_{75} + x_{47} x_{56} - x_{45} x_{67})^{2} - 4 x_{46} x_{75} x_{47} x_{56},\]
or
\[F(x) = R^{2} - 4 \frac{g_{46} g_{75} g_{47} g_{56}}{c^{4} f_{4567}^{2}} X_{k46} X_{k75} X_{k47} X_{k56},\]
where \(X_{k46}\) is the leading term of \(\vartheta_{k46}(u)\). Further,
\[\frac{g_{46} g_{75} g_{47} g_{56}}{c^{4} f_{4567}^{2}} = \prod\limits_{\alpha}{}_{1}^{3} (c_{046\alpha} c_{075\alpha} c_{047\alpha} c_{056\alpha})\]
and
\[r_{\alpha} r_{\beta} r_{\gamma} (\Pi X_{0\lambda}) = (\prod\limits_{\alpha} c_{046\alpha} c_{075\alpha} c_{047\alpha} c_{056\alpha}) X_{k46} X_{k75} X_{k47} X_{k56}.\]
\NFolio{F36}{100}Denoting this product by \(\frac{1}{4} P\), we thus have \(CF = Q^{2} - P\) and \(F = R^{2} - P\), and hence \((C - 1) F = (Q + R)(Q - R)\). But since the curve \(F = 0\) has 28 distinct bitangents, it cannot break up into two conics, so \(C = 1\).

In formula \Go{en-q-F36-14-13}{(13.)}, \(a_{\alpha0},\penalty300  \ldots a_{\alpha3},\penalty300  a_{\beta0},\penalty300  \ldots a_{\beta3}\) are any eight even characteristics that form a syzygetic (\emph{Göpel}) system. Therefore\FA{q-F36-14-17}
\[\varphi(u) = (\prod\limits_{\lambda}{}_{0}^{7} \vartheta_{\lambda}(0))^{2} \left[ \left( \sum\limits_{\lambda}{}_{0}^{7} \frac{\vartheta_{\lambda}(u)}{\vartheta_{\lambda}(0)} \right)^{2} - 64 \left( \prod\limits_{\lambda}{}_{0}^{7} \frac{\vartheta_{\lambda} \left( \frac{u}{2} \right)}{\vartheta_{\lambda}(0)} \right) \right], \tag{17.}\]
where the characteristics of the eight even theta functions \(\vartheta_{\lambda}(u)\) form any one of the 135 syzygetic systems. This formula gives the theorem proved by Mr. \emph{Schottky}, loc. cit., that the expression is independent of the choice of syzygetic system.

In equation \Go{en-q-F36-14-9}{(9.)}, or
\[\frac{1}{16} \varphi(2u) = N (\sqrt{\Pi_{0}^{3} \vartheta_{1\lambda}(0) \vartheta_{1\lambda}(u)} + \sqrt{\Pi_{0}^{3} \vartheta_{2\lambda}(0) \vartheta_{2\lambda}(u)} + \sqrt{\Pi_{0}^{3} \vartheta_{3\lambda}(0) \vartheta_{3\lambda}(u)}),\tag{18.}\]
the function \(\varphi(2u)\) is expressed in terms of the same twelve even theta functions whose squares were used to form the function \(\varphi(u)\) in formula \Go{en-q-F36-14-4}{(4.)}\Fn{On page 4 of volume 104 of this Journal, Mr. \emph{Thomé} remarks of a theorem I stated in a study of linear differential equations that it needs to be modified, or possibly that its proof needs to be supplemented. In the face of these criticisms I stand by both the theorem and its proof in full. The hypotheses of the theorem do not need to be broadened; they only need to be used and combined correctly. My presentation of the proof, too, seems to me sufficiently complete, given that I had already referred to the fundamental papers of Mr. \emph{Fuchs}, which first appeared in the program of the municipal trade school in Berlin at Easter 1865 and later in this Journal. I have all the less reason to go into the matter more closely since, as is well known, that theorem was treated in detail in a paper on linear differential equations from \emph{Riemann}'s estate, published in his collected works in 1876.}.

\UnitStart{F37}{1}{1890. Theory of Biquadratic Forms}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 106 (1890), pp.~125–188}
\NFolio{F37}{125}\ChapTitle{Theory of Biquadratic Forms}
\Center{(By Mr. \emph{G. Frobenius} in Zurich.)}
\ShortRule
Between two elliptic functions of degree two, \(\varphi(u)\) and \(\psi(u)\), with the same periods, there is a relation that is of degree two in each, and is symmetric when \(\psi(u)=\varphi(u+w)\). Such equations, and only such equations, are what I will call \emph{biquadratic} below. \emph{Euler} had already put the addition theorem for elliptic functions in the form of a symmetric biquadratic relation, and \emph{Lagrange} had already used the general biquadratic relation to transform elliptic integrals (cf. \emph{Jacobi}, Werke vol. II, p. 367). A more detailed algebraic investigation of the symmetric biquadratic form was undertaken by \emph{Richelot} (this Journal vol. 44, p. 277) and by Messrs. \emph{Rosanes} and \emph{Pasch} (this Journal vol. 70, p. 169), and of the general form by Mr. \emph{Cayley} (On the porism of the in-and-circumscribed polygon; Quart. Journ. vol. XI, p. 83). He gave the characteristic equation of the form, whose coefficients are the fundamental invariants of the form, and showed how to use any of its roots to transform the form into a symmetric one. If the biquadratic function \(F(x, y)\) has determinants \(R_1(y)\) and \(R(x)\) with respect to \(x\) and \(y\), then it follows that \(R\) and \(R_1\) have the same invariants.

\emph{Clebsch} was also led to the characteristic function of \(F(x, y)\) in an investigation of the connex conjugate to a connex of the second order and second class (\emph{Lindemann}, Vorlesungen über Geometrie \textup{[Lectures on Geometry]}, p. 952). Messrs. \emph{Zeuthen} (Déduction de différents Théorèmes géométriques d'un seul Principe Algébrique \textup{[Deduction of Various Geometric Theorems from a Single Algebraic Principle]}; Proceed. of the London Math. Soc. vol. X, p. 196) and \emph{Capelli} (Sopra la corrispondenza (2, 2) \textup{[On the (2, 2) Correspondence]}; Giorn. d. Battaglini, vol. XVII) proved by symbolic calculation that \(R\) and \(R_1\) have the same invariants, and they made numerous applications of this theorem to geometry. According to a note by Mr. \emph{Zeuthen} (Proc. vol. XI, p. 156), \NFolio{F37}{126}Mr. \emph{Halphen} also worked on it. As goes without saying for so elementary a subject, the references above make no claim whatsoever to completeness.

Besides Mr. \emph{Cayley}'s proof, which I reproduce in \Go{en-F37-s1}{§ 1}, and the proof that follows from the theory of elliptic functions (\Go{en-F37-s15}{§ 15}), I give two other proofs of this theorem (\Go{en-F37-s2}{§§ 2} and 3). In \Go{en-F37-s3}{§§ 3} and \Go{en-F37-s4}{4} I discuss the necessary and sufficient conditions for \(R(x)\) and \(R_1(y)\) to be equivalent and for \(F(x, y)\) to be transformable into a symmetric form. That theorem gives the necessary condition for solving the problem at the center of the investigations that follow (\Go{en-F37-s8}{§§ 8} and 9): to determine all biquadratic functions \(F(x, y)\) for which \(R(x)\) and \(R_1(y)\) are given functions. I treat the special cases that may arise in solving it in \Go{en-F37-s11}{§§ 11}, \Go{en-F37-s12}{12}, and 13, and the case where \(F(x, y)\) is symmetric in \Go{en-F37-s14}{§ 14}.

\Head{\SecMark{F37-s1}{§ 1. The invariants and covariants of a biquadratic form}§ 1. The invariants and covariants of a biquadratic form.}
Let the biquadratic form
\[\left\{\begin{aligned}&F=\\&(Ax^2+2Bxx_1+Cx_1^2)y^2+2(A'x^2+2B'xx_1+C'x_1^2)yy_1+(A''x^2+2B''xx_1+C''x_1^2)y_1^2\\&\quad=\\&(Ay^2+2A'yy_1+A''y_1^2)x^2+2(By^2+2B'yy_1+B''y_1^2)xx_1+(Cy^2+2C'yy_1+C''y_1^2)x_1^2\end{aligned}\right.\tag{1.}\]
be transformed by the linear substitutions\FA{q-F37-1-2}
\[\left\{\begin{aligned}x&=\alpha x'+\beta x_1',&\quad y&=\alpha'y'+\beta'y_1',\\x_1&=\gamma x'+\delta x_1',&\quad y_1&=\gamma'y'+\delta'y_1'\end{aligned}\right.\tag{2.}\]
into
\[F_0=(A_0x'^2+2B_0x'x_1'+C_0x_1'^2)y'^2+\cdots.\]
Then if we put
\[xy=p,\quad x_1y=q,\quad xy_1=r,\quad x_1y_1=s,\]
the quadratic form
\[\begin{aligned}G=\;&(Ap+Bq+A'r+B's)p+(Bp+Cq+B'r+C's)q\\&+(A'p+B'q+A''r+B''s)r+(B'p+C'q+B''r+C''s)s\end{aligned}\]
\NFolio{F37}{127}in the variables \(p\), \(q\), \(r\), \(s\) is likewise transformed by the linear substitution\FA{q-F37-1-3}
\[\left\{\begin{aligned}p&=\alpha\alpha'p'+\beta\alpha'q'+\alpha\beta'r'+\beta\beta's',&\quad q&=\gamma\alpha'p'+\delta\alpha'q'+\gamma\beta'r'+\delta\beta's',\\r&=\alpha\gamma'p'+\beta\gamma'q'+\alpha\delta'r'+\beta\delta's',&\quad s&=\gamma\gamma'p'+\delta\gamma'q'+\gamma\delta'r'+\delta\delta's'\end{aligned}\right.\tag{3.}\]
into
\[G_0=(A_0p'+B_0q'+A_0'r'+B_0's')p'+\cdots.\]
But these equations say that the bilinear form
\[p'\xi'\eta'+q'\xi_1'\eta'+r'\xi'\eta_1'+s'\xi_1'\eta_1'\]
is transformed by the substitutions
\[\begin{aligned}\xi'&=\alpha\xi+\gamma\xi_1,&\quad\eta'&=\alpha'\eta+\gamma'\eta_1,\\\xi_1'&=\beta\xi+\delta\xi_1,&\quad\eta_1'&=\beta'\eta+\delta'\eta_1\end{aligned}\]
into
\[p\xi\eta+q\xi_1\eta+r\xi\eta_1+s\xi_1\eta_1.\]
So if \(\alpha\delta-\beta\gamma=\varepsilon\) and \(\alpha'\delta'-\beta'\gamma'=\varepsilon'\) are the determinants of these substitutions, then
\[ps-qr=\varepsilon\varepsilon'(p's'-q'r').\]
Thus since substitution \Go{en-q-F37-1-3}{(3.)} takes the quadratic form \(ps-qr\) in the variables \(p\), \(q\), \(r\), \(s\) to \(\varepsilon\varepsilon'(p's'-q'r')\), the square of its determinant is \(\vartheta^2=(\varepsilon\varepsilon')^4\), and consequently \(\vartheta=(\varepsilon\varepsilon')^2\), as we can see by setting
\[\alpha=\delta=\alpha'=\delta'=1,\quad\beta=\gamma=\beta'=\gamma'=0.\]
I call the determinant of the pencil of quadratic forms \(G+2z(ps-qr)\),\FA{q-F37-1-4}
\[R_2(z)=\begin{vmatrix}A&B&A'&B'+z\\B&C&B'-z&C'\\A'&B'-z&A''&B''\\B'+z&C'&B''&C''\end{vmatrix}=\begin{vmatrix}A&A'&B&B'+z\\A'&A''&B'-z&B''\\B&B'-z&C&C'\\B'+z&B''&C'&C''\end{vmatrix},\tag{4.}\]
the \emph{characteristic determinant} or \emph{function} of \(F\). Since this pencil of forms goes into the pencil \(G_0+2z\varepsilon\varepsilon'(p's'-q'r')\) under substitution \Go{en-q-F37-1-3}{(3.)}, the determinant of the latter is \(\vartheta^2R_2(z)\). Therefore the coefficients of\FA{q-F37-1-5}
\[R_2(z)=z^4-6sz^2+4tz+u\tag{5.}\]
are invariants of \(F\) and are related to the corresponding invariants of \(F_0\) by
\[s_0=s(\varepsilon\varepsilon')^2,\quad t_0=t(\varepsilon\varepsilon')^3,\quad u_0=u(\varepsilon\varepsilon')^4.\]

\NFolio{F37}{128}As a rule I will set \(x_1=y_1=1\) and use these variables only for partial differentiation and in homogeneous linear substitutions. For brevity I set
\[2F_1=\frac{\partial F}{\partial x},\quad 2F_2=\frac{\partial F}{\partial y},\quad 2F_{11}=\frac{\partial^2F}{\partial x^2},\quad 2F_{22}=\frac{\partial^2F}{\partial y^2},\quad 4F_{12}=\frac{\partial^2F}{\partial x\partial y}.\]
By the determinant of a quadratic function \(Ax^2+2Bx+C\) I mean the expression \(B^2-AC\), and by the simultaneous invariant of two quadratic functions I mean the expression \(\frac{1}{2}(2BB'-AC'-CA')\). Thus the determinant of \(F(x, y)\) with respect to \(y\) is\FA{q-F37-1-6}
\[R(x)=F_2^2-FF_{22}=(A'x^2+2B'x+C')^2-(Ax^2+2Bx+C)(A''x^2+2B''x+C''),\tag{6.}\]
and with respect to \(x\) it is
\[R_1(y)=F_1^2-FF_{11}=(By^2+2B'y+B'')^2-(Ay^2+2A'y+A'')(Cy^2+2C'y+C'').\tag{7.}\]
If \(F\) is transformed by the linear substitution\FA{q-F37-1-8}
\[x=\gamma x'-\alpha x_1',\quad x_1=\delta x'-\beta x_1'\tag{8.}\]
with determinant \(\alpha\delta-\beta\gamma=\varepsilon\) into \(F_0\), then
\[A_0=A\gamma^2+2B\gamma\delta+C\delta^2,\quad -B_0=A\alpha\gamma+B(\alpha\delta+\beta\gamma)+C\beta\delta,\quad C_0=A\alpha^2+2B\alpha\beta+C\beta^2,\]
and likewise \(A_0'=A'\gamma^2+2B'\gamma\delta+C'\delta^2\), and so on. Now if \(z=c\) is a root of the equation \(R_2(z)=0\), we can determine four quantities \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) to satisfy the linear equations\FA{q-F37-1-9}
\[\left\{\begin{array}{llcr}(\Alpha)&A\alpha+B\beta+A'\gamma+B'\delta&=&-c\delta,\\(\Beta)&B\alpha+C\beta+B'\gamma+C'\delta&=&c\gamma,\\(\Gamma)&A'\alpha+B'\beta+A''\gamma+B''\delta&=&c\beta,\\(\Delta)&B'\alpha+C'\beta+B''\gamma+C''\delta&=&-c\alpha.\end{array}\right.\tag{9.}\]
From these I form the combinations\FA{q-F37-1-9s}
\[\left\{\begin{array}{lrcl}(\Alpha\alpha+\Beta\beta)&C_0-B_0'&=&-c\varepsilon,\\(\Alpha\gamma+\Beta\delta)&-B_0+A_0'&=&0,\\(\Gamma\alpha+\Delta\beta)&C_0'-B_0''&=&0,\\(\Gamma\gamma+\Delta\delta)&-B_0'+A_0''&=&-c\varepsilon.\end{array}\right.\tag{9*.}\]
The second and third equations, together with the equation \(C_0=A_0''\) that follows from the first and fourth, express that the transformed form \(F_0(x',\penalty300  y)=F_0(y,\penalty300  x')\) is \emph{symmetric}.

In determinant \Go{en-q-F37-1-4}{(4.)} I denote the minor corresponding to the element \(A\) \NFolio{F37}{129}by \([A]\), that corresponding to the element \(B'+z\) by \([B'+z]\), and so on. If these minors are not all zero for \(z=c\), we can set\FA{q-F37-1-10}
\[2\alpha^2=-[A],\quad 2\alpha\beta=-[B],\quad 2\alpha\gamma=-[A'],\quad 2\alpha\delta=-[B'+c],\tag{10.}\]
and so on. Since then
\[2(\alpha\delta-\beta\gamma)=[B'-c]-[B'+c]\]
and since
\[\frac{1}{2}R'_2(z)=[B'+z]-[B'-z],\]
we have\FA{q-F37-1-11}
\[\alpha\delta-\beta\gamma=-\frac{1}{4}R'_2(c).\tag{11.}\]
Thus if \(c\) is a simple root of the equation \(R_2(z)=0\), then \(\varepsilon\) is nonzero. If \(R(x)\) goes into \(R_0(x')\) under substitution \Go{en-q-F37-1-8}{(8.)}, then, since the function \(F_0(x',y)\) is symmetric, its two determinants \(R_0(x')\) and \(\varepsilon^2R_1(y)\) have the same coefficients. Thus \(R(x)\) goes into \(R_1(y)\) under the unimodular substitution\FA{q-F37-1-12}
\[\sqrt{\varepsilon}x=\gamma y-\alpha y_1,\quad \sqrt{\varepsilon}x_1=\delta y-\beta y_1,\tag{12.}\]
and hence the two functions have the same invariants. The invariants of \(R(x)\) are polynomials in the coefficients of \(F(x,y)\). Since they are equal to the invariants of \(R_1(y)\) when the equation \(R_2(z)=0\) has a simple root, they must be identically equal to them. For in general that equation has no multiple roots. Indeed, the coefficients of \(F(x,y)\) can be chosen so that the invariants \(s\), \(t\), and \(u\) take prescribed values. For example, the biquadratic form\FA{q-F37-1-13}
\[2(s-x)y^2-2ty+2x^2+2sx+\frac{1}{2}(s^2-u)\tag{13.}\]
has characteristic function \Go{en-q-F37-1-5}{(5.)}.

I will now use the following shorthand. From equations \Go{en-q-F37-1-12}{(12.)} it follows that \(\frac{x}{x_1}=\frac{\gamma y-\alpha y_1}{\delta y-\beta y_1}\), or, if we set \(x_1=y_1=1\),\FA{q-F37-1-14}
\[\alpha-\beta x-\gamma y+\delta xy=0.\tag{14.}\]
So I will say that \(R(x)\) is taken into \(R_1(y)\) by the \emph{unimodular} substitution \Go{en-q-F37-1-14}{(14.)}. Here the determinant \(\alpha\delta-\beta\gamma=\varepsilon\) must be nonzero, but need not be 1. So what I mean by this phrase is that the function \(R\) (made homogeneous) is transformed into \(R_1\) by the (truly unimodular) substitution \Go{en-q-F37-1-12}{(12.)}. \NFolio{F37}{130}It does not matter here, where the functions have even degree, that a sign in this substitution is left undetermined. Now if we set\FA{q-F37-1-15}
\[\begin{vmatrix} 0 & 1 & -x & -y & xy \\ 1 & A & B & A' & B'+z \\ -x & B & C & B'-z & C' \\ -y & A' & B'-z & A'' & B'' \\ xy & B'+z & C' & B'' & C'' \end{vmatrix}=f(x,y,z),\tag{15.}\]
then by formulas \Go{en-q-F37-1-10}{(10.)} equation \Go{en-q-F37-1-14}{(14.)} is identical to \(\sqrt{f(x,y,c)}=0\). If we add to the elements of the last column in this determinant those of the second multiplied by \(xy\), those of the third multiplied by \(y\), and those of the fourth multiplied by \(x\), then to the elements of the fourth column those of the second multiplied by \(y\), and to those of the third those of the second multiplied by \(x\), and if we perform the same operations on the rows, we get\FA{q-F37-1-16}
\[-\begin{vmatrix} F & F_1 & F_2 \\ F_1 & F_{11} & F_{12}-z \\ F_2 & F_{21}-z & F_{22} \end{vmatrix}=f(x,y,z)=F(x,y)z^2+2G(x,y)z+H(x,y).\tag{16.}\]
Thus this expression becomes the square of a bilinear function of \(x\) and \(y\) if for \(z\) we substitute one of the four roots \(c\), \(c_1\), \(c_2\), \(c_3\) of the equation \(R_2(z)=0\), which I now suppose to be distinct. Viewed as a function of \(y\), it has for its determinant a function of degree four in \(z\) in which the coefficient of \(z^4\) is \(R(x)\), because the coefficient of \(z^2\) in \(f(x,\penalty300 y,\penalty300 z)\) is \(F(x,y)\). Since this determinant vanishes at the four roots of the equation \(R_2(z)=0\), it must be divisible by \(R_2(z)\), and so equal to \(R(x)R_2(z)\). Likewise the determinant of \(f\) with respect to \(x\) is \(R_1(y)R_2(z)\). Finally, using the notation for minors introduced above and applying a familiar theorem to determinant \Go{en-q-F37-1-16}{(16.)}, we get
\[-fF=[F_{11}][F_{22}]-[F_{12}-z]^2.\]
But
\[[F_{22}]=FF_{11}-F_1^2=-R_1(y),\quad [F_{12}-z]=\frac{1}{2}\frac{\partial f}{\partial z},\]
and hence
\[RR_1=\left(\frac{1}{2}\frac{\partial f}{\partial z}\right)^2-f\frac{1}{2}\frac{\partial^2 f}{\partial z^2}\]
\NFolio{F37}{131}or\FA{q-F37-1-17}
\[G^2-FH=R(x)R_1(y).\tag{17.}\]
Now \(f\), with \(y\) taken as constant, is a biquadratic function of \(x\) and \(z\), so its determinants with respect to \(x\) and \(z\), that is, \(R_1(y)R_2(z)\) and \(R_1(y)R(x)\), must have the same invariants. This gives the following theorem, a generalization of the theorem discussed in the introduction:

I. \emph{The two determinants of a biquadratic form and its characteristic function are three functions of degree four, all with the same invariants.}

Calculating the invariants of \(R_2\), we find (\Go{en-F37-s5}{§ 5}, \Go{en-q-F37-5-2}{(2.)})
\[g_2=3s^2+u,\quad g_3=s^3-t^2-su,\tag{18.}\]
and consequently\FA{q-F37-1-19}
\[t^2=4s^3-g_2s-g_3,\quad u=g_2-3s^2.\tag{19.}\]
Now since the discriminant
\[g_6=g_2^3-27g_3^2\tag{20.}\]
of \(R_2\) does not vanish, each of the two equations \(R(x)=0\) and \(R_1(y)=0\) also has four distinct roots, which I denote by \(a\), \(a_1\), \(a_2\), \(a_3\) and \(b\), \(b_1\), \(b_2\), \(b_3\). Since \(R(x)\) is taken into \(R_1(y)\) by the substitution \(\sqrt{f(x,y,c)}=0\), this equation makes each root \(a_\varkappa\) of the equation \(R(x)=0\) correspond to a root of the equation \(R_1(y)=0\), which I will denote by \(b_\varkappa\). But \(R\) is likewise transformed into \(R_1\) by each of the four substitutions \(\sqrt{f(x,y,c_\varkappa)}=0\), and since a function of degree four with no repeated factor cannot be transformed into an equivalent function in more than four ways, these are all the transformations of \(R\) into \(R_1\). If \(\alpha,\penalty300 \beta,\penalty300 \gamma=1,\penalty300 2,\penalty300 3\), then the four quantities \(b_\alpha\), \(b\), \(b_\gamma\), \(b_\beta\) have the same cross ratio as \(b\), \(b_\alpha\), \(b_\beta\), \(b_\gamma\). Thus there is a transformation of \(R\) into \(R_1\) that takes the roots \(a\), \(a_\alpha\), \(a_\beta\), \(a_\gamma\) to \(b_\alpha\), \(b\), \(b_\gamma\), \(b_\beta\). If this is \(\sqrt{f(x,y,c_\alpha)}=0\), then the 16 relations\FA{q-F37-1-21}
\[f(a,b,c)=f(a,b_\alpha,c_\alpha)=f(a_\alpha,b,c_\alpha)=f(a_\alpha,b_\alpha,c)=f(a_\alpha,b_\beta,c_\gamma)=0\tag{21.}\]
hold. If we view \(f(x,\penalty300 y,\penalty300 z)\) as a function of \(x\) or \(z\), its determinant vanishes for \(y=b_\varkappa\). Thus \(f(x,\penalty300 b_\varkappa,\penalty300 z)\) is the square of a bilinear function of \(x\) and \(z\), and as equations \Go{en-q-F37-1-21}{(21.)} show, \(R(x)\) is transformed into \(R_2(z)\) by each of the four substitutions \NFolio{F37}{132}\(\sqrt{f(x,b_\varkappa,z)}=0\). Finally, \(\sqrt{f(a_\varkappa,y,z)}=0\) are the four substitutions that take \(R_1(y)\) into \(R_2(z)\).

Let \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\delta_1\) be the solution of the linear equations \Go{en-q-F37-1-9}{(9.)} when \(c\) is replaced in them by \(c_1\). Multiplying those equations in order by \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\delta_1\) and adding them gives
\[(A\alpha+B\beta+A'\gamma+B'\delta)\alpha_1+\cdots=c(\beta\gamma_1+\beta_1\gamma-\alpha\delta_1-\alpha_1\delta).\]
Since the left side is unchanged when \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are interchanged with \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\delta_1\), and since \(c\) is different from \(c_1\), it follows that
\[\beta\gamma_1+\gamma\beta_1-\alpha\delta_1-\delta\alpha_1=0.\tag{22.}\]
So if\FA{q-F37-1-23}
\[f(x,y,c_\varkappa)=2(f_\varkappa(x,y))^2,\quad f_\varkappa(x,y)=\alpha_\varkappa-\beta_\varkappa x-\gamma_\varkappa y+\delta_\varkappa xy,\tag{23.}\]
then the simultaneous invariant of any two of the bilinear forms \(f_\varkappa(x,y)\) vanishes, and by \Go{en-q-F37-1-11}{(11.)} the determinant of \(f_\varkappa(x,y)\),\FA{q-F37-1-24}
\[\alpha_\varkappa\delta_\varkappa-\beta_\varkappa\gamma_\varkappa=-\frac{1}{4}R'_2(c_\varkappa),\tag{24.}\]
is nonzero. It follows that the four forms \(f_\varkappa\) are linearly independent, while their squares satisfy the relation
\[\sideset{}{_0^3}\sum\limits_{\varkappa}\frac{f_\varkappa(x,y)^2}{R'_2(c_\varkappa)}=0.\tag{25.}\]

\Head{\SecMark{F37-s2}{§ 2. The Equality of the Invariants of R and R1}§ 2. The Equality of the Invariants of \(R\) and \(R_1\).}
The second proof I will give that the invariants of \(R\) and \(R_1\) agree requires only rational operations. If we subject only the variable \(x\) in the biquadratic function \(F(x,y)\) to a unimodular substitution, the simultaneous invariants of the three quadratic forms\FA{q-F37-2-1}
\[X_0=Ax^2+2Bx+C,\quad X_1=A'x^2+2B'x+C',\quad X_2=A''x^2+2B''x+C''\tag{1.}\]
remain unchanged. I denote them by
\[q_{00}=B^2-AC,\quad 2q_{01}=2q_{10}=2BB'-AC'-CA',\quad \text{and so on}\tag{2.}\]
and\FA{q-F37-2-3}
\[2t=\begin{vmatrix} A & B & C \\ A' & B' & C' \\ A'' & B'' & C'' \end{vmatrix}.\tag{3.}\]
\NFolio{F37}{133}If, on the other hand, we transform only \(y\), the simultaneous invariants of the three forms\FA{q-F37-2-4}
\[Y_0 = Ay^2+2A'y+A'', \quad Y_1 = By^2+2B'y+B'', \quad Y_2 = Cy^2+2C'y+C''\tag{4.}\]
remain unchanged, namely
\[p_{00} = A'^2-AA'', \quad 2p_{01} = 2p_{10} = 2A'B'-AB''-BA'', \quad \text{and so on}\tag{5.}\]
and \(t\). Thus all simultaneous invariants of the forms \Go{en-q-F37-2-1}{(1.)} that, like \(t\) for example, are also simultaneous invariants of the forms \Go{en-q-F37-2-4}{(4.)} are invariants of \(F(x, y)\) and remain unchanged under every transformation \Go{en-q-F37-1-2}{(2.)} of \Go{en-F37-s1}{§ 1}. To find such expressions, I consider the product of the two determinants
\[\begin{vmatrix} -\frac{1}{2}tC''-\lambda[A] & tB''-\lambda[B] & -\frac{1}{2}tA''-\lambda[C] \\ tC'-\lambda[A'] & -2tB'-\lambda[B'] & tA'-\lambda[C'] \\ -\frac{1}{2}tC-\lambda[A''] & tB-\lambda[B''] & -\frac{1}{2}tA-\lambda[C''] \end{vmatrix} \begin{vmatrix} A & B & C \\ A' & B' & C' \\ A'' & B'' & C'' \end{vmatrix},\]
where the minors of determinant \Go{en-q-F37-2-3}{(3.)} are denoted as in \Go{en-F37-s1}{§ 1}. Combining rows with rows in one case and columns with columns in the other, and canceling the factor \(2t^3\), we find\FA{q-F37-2-6}
\[\begin{vmatrix} p_{00} & p_{01} & p_{02}-2\lambda \\ p_{10} & p_{11}+\lambda & p_{12} \\ p_{20}-2\lambda & p_{21} & p_{22} \end{vmatrix} = \begin{vmatrix} q_{00} & q_{01} & q_{02}-2\lambda \\ q_{10} & q_{11}+\lambda & q_{12} \\ q_{20}-2\lambda & q_{21} & q_{22} \end{vmatrix}. \tag{6.}\]
The coefficients of the various powers of \(\lambda\) in this function are therefore invariants of \(F(x, y)\). This is evident for the constant terms. For if we set \(\lambda = 0\) in the expansion above, it shows that\FA{q-F37-2-7}
\[-t^2 = |p_{\alpha\beta}| = |q_{\alpha\beta}| \qquad (\alpha, \beta = 0, 1, 2).\tag{7.}\]
If further we denote the coefficient of \(\lambda^2\) by \(-12s\), then\FA{q-F37-2-8}
\[3s = p_{11}-p_{02} = q_{11}-q_{02},\tag{8.}\]
or\FA{q-F37-2-9}
\[6s = AC''+CA''-2BB''-2A'C'+2B'^2. \tag{9.}\]

If \(u_0\), \(u_1\), \(u_2\) are variables, then
\[(A'u_0+B'u_1+C'u_2)^2-(Au_0+Bu_1+Cu_2)(A''u_0+B''u_1+C''u_2) = \sum p_{\alpha\beta}u_\alpha u_\beta,\]
and hence
\[\begin{aligned} R(x) &= (A'x^2+2B'x+C')^2-(Ax^2+2Bx+C)(A''x^2+2B''x+C'') \\ &= p_{00}x^4+4p_{01}x^3+2(2p_{11}+p_{02})x^2+4p_{12}x+p_{22}. \end{aligned}\]
\NFolio{F37}{134}But
\[2p_{11}+p_{02} = 3(p_{02}+2s) = 3(p_{11}-s).\]
Thus if \(g_2\) and \(g_3\) are the invariants of \(R(x)\), then by \Go{en-q-F37-5-2}{(2.)} of \Go{en-F37-s5}{§ 5},\FA{q-F37-2-10}
\[-4\lambda^3+g_2\lambda+g_3 = \begin{vmatrix} p_{00} & p_{01} & p_{02}-2(\lambda-s) \\ p_{10} & p_{11}+(\lambda-s) & p_{12} \\ p_{20}-2(\lambda-s) & p_{21} & p_{22} \end{vmatrix}. \tag{10.}\]
Equations \Go{en-q-F37-2-6}{(6.)} and \Go{en-q-F37-2-8}{(8.)} therefore show that \(g_2\) and \(g_3\) are also the invariants of \(R_1(y)\). At the same time we find the expressions
\[g_3 = \begin{vmatrix} p_{00} & p_{01} & p_{02}+2s \\ p_{10} & p_{11}-s & p_{12} \\ p_{20}+2s & p_{21} & p_{22}\end{vmatrix} \tag{11.}\]
and
\[g_2 = 12s^2+(p_{00}p_{22}-p_{02}^2)+4(p_{11}p_{02}-p_{01}p_{12}), \tag{12.}\]
for these quantities, and hence
\[u = g_2-3s^2 = p_{00}p_{22}+p_{11}^2+2p_{11}p_{02}-4p_{01}p_{12}. \tag{13.}\]
Finally, setting \(\lambda = s\) in equation \Go{en-q-F37-2-10}{(10.)} gives, by \Go{en-q-F37-2-7}{(7.)}, the relation
\[t^2 = 4s^3-g_2s-g_3. \tag{14.}\]
We can see that the invariants denoted here by \(s\) and \(t\) have the same values as in \Go{en-F37-s1}{§ 1} as follows. By equation \Go{en-q-F37-1-16}{(16.)} of \Go{en-F37-s1}{§ 1},\FA{q-F37-2-15}
\[G(x, y) = F_1F_2-FF_{12} = \frac{1}{16}\left(\frac{\partial^2 F}{\partial x\partial y_1}\frac{\partial^2 F}{\partial x_1\partial y}-\frac{\partial^2 F}{\partial x\partial y}\frac{\partial^2 F}{\partial x_1\partial y_1}\right), \tag{15.}\]
and hence
\[\left\{\begin{aligned} -4G &= y^2\frac{\partial(X_0, X_1)}{\partial(x, x_1)}+y\frac{\partial(X_0, X_2)}{\partial(x, x_1)}+\frac{\partial(X_1, X_2)}{\partial(x, x_1)} \\ &= x^2\frac{\partial(Y_0, Y_1)}{\partial(y, y_1)}+x\frac{\partial(Y_0, Y_2)}{\partial(y, y_1)}+\frac{\partial(Y_1, Y_2)}{\partial(y, y_1)},\end{aligned}\right. \tag{16.}\]
or\FA{q-F37-2-17}
\[G(x, y) = \begin{vmatrix} 0 & 1 & -x & x^2 \\ 1 & A & B & C \\ -y & A' & B' & C' \\ y^2 & A'' & B'' & C'' \end{vmatrix}. \tag{17.}\]

\NFolio{F37}{135}If we set \(R_2(z) = \varrho(z)\), then equations \Go{en-q-F37-1-4}{(4.)} and \Go{en-q-F37-1-15}{(15.)} of \Go{en-F37-s1}{§ 1} give
\[\begin{aligned} -f(x, y, z) = \left(\frac{\partial\varrho}{\partial A}-\frac{\partial\varrho}{\partial B}x+\frac{\partial\varrho}{\partial C}x^2\right)&-\left(\frac{\partial\varrho}{\partial A'}-\frac{\partial\varrho}{\partial B'}x+\frac{\partial\varrho}{\partial C'}x^2\right)y \\ &+\left(\frac{\partial\varrho}{\partial A''}-\frac{\partial\varrho}{\partial B''}x+\frac{\partial\varrho}{\partial C''}x^2\right)y^2. \end{aligned} \tag{18.}\]
Denoting the expression on the right by \(\delta\varrho\) and expanding in powers of \(z\), we find by \Go{en-q-F37-1-5}{(5.)} and \Go{en-q-F37-1-16}{(16.)} of \Go{en-F37-s1}{§ 1} that
\[F(x, y) = 6\delta s, \quad G(x, y) = -2\delta t, \quad H(x, y) = -\delta u. \tag{19.}\]
Now applying the process \(\delta\) to formula \Go{en-q-F37-2-3}{(3.)} also gives equation \Go{en-q-F37-2-17}{(17.)}, which proves that the two definitions of \(t\) agree. Further, since \(2s = A\frac{\partial s}{\partial A}+B\frac{\partial s}{\partial B}+\cdots\), we get \(12s\), \(-6t\), and \(-4u\) from \(F\), \(G\), and \(H\) by replacing
\[1, \quad x, \quad x^2, \quad y, \quad xy, \quad x^2y, \quad y^2, \quad xy^2, \quad x^2y^2\]
with
\[A, \quad -B, \quad C, \quad -A', \quad B', \quad -C', \quad A'', \quad -B'', \quad C'',\]
and so we get formula \Go{en-q-F37-2-9}{(9.)}.

The covariant \(H\) can also be expressed in terms of the quadratic functions \Go{en-q-F37-2-1}{(1.)} and \Go{en-q-F37-2-4}{(4.)}. In fact,
\[\left\{\begin{aligned} &\qquad H(x, y)-3sF(x, y) = -\frac{1}{2}[(AY_2-2BY_1+CY_0)X_2 \\ &\qquad -2(A'Y_2-2B'Y_1+C'Y_0)X_1+(A''Y_2-2B''Y_1+C''Y_0)X_0] \\ &= (p_{00}x^2+2p_{01}x+p_{02})Y_2-2(p_{10}x^2+2p_{11}x+p_{12})Y_1+(p_{20}x^2+2p_{21}x+p_{22})Y_0 \\ &= (q_{00}y^2+2q_{01}y+q_{02})X_2-2(q_{10}y^2+2q_{11}y+q_{12})X_1+(q_{20}y^2+2q_{21}y+q_{22})X_0. \end{aligned}\right. \tag{20.}\]

\Head{\SecMark{F37-s3}{§ 3. Relations between R, R1, and R2}§ 3. Relations between \(R\), \(R_1\), and \(R_2\).}
The agreement of the invariants \(g_2\) and \(g_3\) is not the only relation between the two determinants \(R(x)\) and \(R_1(y)\) of a biquadratic function \(F(x, y)\). For if \(R_1\) vanishes identically, then \(g_2 = g_3 = 0\), and all that follows from this alone is that \(R\) has a triple linear factor. But the following theorem holds:

I. \emph{If \(R_1(y) = 0\), then \(R(x)\) is the fourth power of a linear function.}

For if \(R_1 = 0\), then \(F(x, y)\) is a square as a function of \(x\). By a well-known theorem, then, either \(F(x, y)\) is the square of a bilinear function and hence \(R = 0\), or \(F = f(x)^2g(y)\), where \(f(x)\) is a linear function and \(g(y)\) a quadratic function, and hence \(R = kf(x)^4\).

\NFolio{F37}{136}It will turn out that there are no further relations between \(R\) and \(R_1\). The problem of finding a biquadratic function whose determinants are two arbitrarily given functions of degree four with the same invariants has no solution in just one case: when one of the two functions is zero and the other has a linear factor of multiplicity only three. Among the three functions \(R(x)\), \(R_1(y)\), \(R_2(z)\), on the other hand, there is a further relation, namely:

II. \emph{If the determinants of a triquadratic function \(f(x,\penalty300  y,\penalty300  z)\) with respect to \(x\), \(y\), \(z\) are \(R_1(y)R_2(z)\), \(R_2(z)R(x)\), and \(R(x)R_1(y)\), and if one of the three functions of degree four \(R\), \(R_1\), \(R_2\) is a square, then another of them is always a square as well.}

If \(R_1 = 0\), it is easy to see, as above, that \(RR_2\) is either zero or a fourth power. So suppose \(R_1\) is not zero but is a square, and that \(R\) is not a square. Then \(R_2\) must be a square: if we regard \(x\) as constant (or adjoin the irrational function \(\sqrt{R}\)), the determinant of \(f\) with respect to \(z\) is a square, so \(f\) can be decomposed into two factors that are integral linear functions of \(z\) and rational functions of \(y\). By a well-known theorem, this decomposition can always be made with factors that are polynomials in \(y\). If both factors are linear functions of \(y\), then the determinant of \(f\) with respect to \(y\), and hence \(R_2\), is also a square. Otherwise one of the factors does not contain the variable \(y\), so it has the form \(P+Q\sqrt{R}\), where \(P\) and \(Q\) are linear functions of \(z\) and rational functions of \(x\). As functions of \(z\), \(P\) and \(Q\) cannot have a linear factor in common; that is, \(P\) cannot equal \(Q\), nor can \(P = 0\) or \(Q = 0\) hold. For otherwise \(f\) could be written as the product of two linear functions of \(z\) that were free of \(\sqrt{R}\). We could then again arrange for both to be polynomials in \(x\) as well, and the determinant of \(f\) with respect to \(z\), the function \(RR_1\), would be the square of a polynomial in \(x\) and \(y\), so \(R\) would be a square. Thus \(f\), as a function of \(z\), is divisible by the quadratic function \(P^2-Q^2R\) of \(z\), and can therefore be decomposed into two factors \(f = \psi(x,\penalty300  z)\chi(x,\penalty300  y)\) that are polynomials in \(x\), \(y\), \(z\). If both are of degree one in \(x\), then the determinant of \(f\) with respect to \(x\), the function \(R_1R_2\), is a square, and hence \(R_2\) is a square. If one of the factors, say \(\chi(x, y)\), does \NFolio{F37}{137}not contain the variable \(x\), then the determinant of \(f\) with respect to \(y\) is \(RR_2 = k\psi(x, z)^2\). In all cases, then, \(R_2\) is a square.

Suppose now that \(R_1\) is a square and that, consequently, another of the three functions, say \(R_2\), is a square as well. Then the following theorem holds:

III. \emph{If \(R_1(y)\) and \(R_2(z)\) are squares, then \(f(x,\penalty300  y,\penalty300  z)\) is divisible by a linear function of \(x\) alone.}

In the proof I restrict myself to the function \(f\) defined in \Go{en-F37-s1}{§ 1}. Suppose first that the coefficients of \(F(x, y)\) are allowed to vary without restriction. Then the resultant of the two functions \(f(x,\penalty300  y,\penalty300  z)\) and \(R(x)\) of the variable \(x\) is \(p^2 \underset{\varkappa}{\Pi}{}_0^3 f(a_\varkappa,\penalty300  y,\penalty300  z)\), where \(p\) is the coefficient of \(x^4\) in \(R\). If \(S_1(y)\) and \(S_2(z)\) are the \emph{Hessian} covariants of \(R_1(y)\) and \(R_2(z)\) (\Go{en-F37-s5}{§ 5}), the linear fractional substitution \(\sqrt{f(a_\varkappa, y, z)} = 0\) transforms the covariant \(S_1 : R_1\) into \(S_2 : R_2\), and hence
\[R_1(y)S_2(z) - S_1(y)R_2(z) = kp\Pi\sqrt{f(a_\varkappa, y, z)},\]
where \(k\) is a constant and, as the quotient of two covariants, an invariant of \(f\). To determine it, transform \(f\) by the unimodular substitution \Go{en-q-F37-1-12}{(12.)} of \Go{en-F37-s1}{§ 1} into another function \(f(x,\penalty300  y,\penalty300  z)\) for which \(R_1(x) = R(x)\). The substitution \(\sqrt{f(x, y, c)} = 0\) then becomes the identity, so by \Go{en-q-F37-1-11}{(11.)} of \Go{en-F37-s1}{§ 1}, \(\sqrt{f(x, y, c)} = \sqrt{-\frac{1}{2}R'_2(c)}(x - y)\); and since \(a_\varkappa = b_\varkappa\), it follows that \(f(a_\varkappa,\penalty300  y,\penalty300  c) = -\frac{1}{2}R'_2(c)(y - b_\varkappa)^2\). But by equation \Go{en-q-F37-5-9}{(9.)} of \Go{en-F37-s5}{§ 5}, \(S_2(c) = (\frac{1}{4}R'_2(c))^2\). So if we set \(z = c\) in the transformed equation, we find \(k = \pm\frac{1}{4}\). Thus\FA{q-F37-3-1}
\[R_1(y)S_2(z) - S_1(y)R_2(z) = \frac{1}{4}p\Pi\sqrt{f(a_\varkappa, y, z)}. \tag{1.}\]
Comparing coefficients of \(z^4\) gives\FA{q-F37-3-2}
\[sR_1(y) - S_1(y) = \frac{1}{4}p\Pi\sqrt{F(a_\varkappa, y)}. \tag{2.}\]
Now if \(R_1\) and \(R_2\) are squares, then \(S_1(y) = eR_1(y)\), where \(e\) is the double root of the equation \(4\lambda^3 - g_2\lambda - g_3 = 0\), and likewise \(S_2(z) = eR_2(z)\), with the same quantity \(e\). By equation \Go{en-q-F37-3-1}{(1.)} the resultant of the two functions \(f(x,\penalty300  y,\penalty300  z)\) and \(R(x)\) therefore vanishes. Consequently one of the factors must vanish, say \(f(a,\penalty300  y,\penalty300  z) = 0\), and hence \(f(x,\penalty300  y,\penalty300  z)\) must be divisible by \(x - a\). This theorem can be reversed as follows:

IV. \emph{If \(F(x, y)\) is divisible by a linear function of \(x\) alone, then \(f(x,\penalty300  y,\penalty300  z)\) is also divisible by it, and \(R_1(y)\) and \(R_2(z)\) are squares.}

If \(F\) is divisible by \(x - n\), then \(F_2\) and \(F_{22}\) are also divisible by \(x - n\), \NFolio{F37}{138}and therefore so is \(f(x,\penalty300  y,\penalty300  z)\) by \Go{en-q-F37-1-16}{(16.)} of \Go{en-F37-s1}{§ 1}. Thus \(f\) decomposes into the product of two linear functions of \(x\), and consequently the determinant of \(f\) with respect to \(x\), the function \(R_1(y)R_2(z)\), is a square.

It is therefore necessary and sufficient, for the functions \(R\), \(R_1\), and \(R_2\) all to be squares, that \(F\) be the product of a linear function of \(x\), a linear function of \(y\), and a bilinear function of \(x\) and \(y\).

I have a few more remarks to make about formula \Go{en-q-F37-3-1}{(1.)}. By this formula,\FA{q-F37-3-3}
\[S(x)R_1(y) - R(x)S_1(y) = \frac{1}{4}\underset{\varkappa}{\Pi}\sqrt{f(x, y, c_\varkappa)}. \tag{3.}\]
This covariant, the square root of the resultant of \(f(x,\penalty300  y,\penalty300  z)\) and \(R_2(z)\), cannot be expressed rationally in terms of \(F\), \(G\), \(H\). Its square, however, can be written as a polynomial of degree four in \(F\), \(G\), \(H\), either by formula \Go{en-q-F37-3-3}{(3.)} itself or, more conveniently, by formulas \Go{en-q-F37-9-13}{(13.)} of \Go{en-F37-s9}{§ 9}. Using equations \Go{en-q-F37-1-23}{(23.)} of \Go{en-F37-s1}{§ 1}, we can also easily show that
\[\begin{vmatrix} F & F_1 & F_2 \\ G & G_1 & G_2 \\ H & H_1 & H_2 \end{vmatrix} = 2(SR_1 - RS_1),\tag{4.}\]
or, in more symmetric form,
\[\begin{vmatrix} x_1y_1 & -x_1y & -xy_1 & xy \\ \frac{\partial^2 F}{\partial x \partial y} & \frac{\partial^2 F}{\partial x \partial y_1} & \frac{\partial^2 F}{\partial x_1 \partial y} & \frac{\partial^2 F}{\partial x_1 \partial y_1} \\ \frac{\partial^2 G}{\partial x \partial y} & \frac{\partial^2 G}{\partial x \partial y_1} & \frac{\partial^2 G}{\partial x_1 \partial y} & \frac{\partial^2 G}{\partial x_1 \partial y_1} \\ \frac{\partial^2 H}{\partial x \partial y} & \frac{\partial^2 H}{\partial x \partial y_1} & \frac{\partial^2 H}{\partial x_1 \partial y} & \frac{\partial^2 H}{\partial x_1 \partial y_1} \end{vmatrix} = 128(SR_1 - RS_1). \tag{5.}\]
These equations give the following theorem:

V. \emph{If the biquadratic forms \(F\), \(G\), \(H\) are not independent of one another, they satisfy an equation of the form}
\[Fn^2 + 2Gn + H = 0,\]
\emph{in which \(n\) is a constant, and the functions \(R\) and \(R_1\) are squares.}

\Head{\SecMark{F37-s4}{§ 4. On the Equivalence of R and R1}§ 4.}
\Head{On the Equivalence of \(R\) and \(R_1\).}
Two functions of degree four with the same invariants are equivalent, that is, they can be transformed into each other \NFolio{F37}{139}by unimodular substitutions, except when one is a square and the other is not, or when one is zero and the other is not. The proof of Theorem II of \Go{en-F37-s3}{§ 3} thus gives the following consequence:

I. \emph{Of the three functions of degree four \(R\), \(R_1\), \(R_2\), at least two are always equivalent.}

If \(R_1\) is nonzero and a square, but \(R\) is not a square, then
\[F(x, y) = f(x)g(x, y),\]
where \(f(x)\) is a linear function and \(g(x, y)\) an indecomposable polynomial. If \(R_1 = 0\) but \(R\) is not zero, then
\[F(x, y) = f(x)^2g(y),\]
where \(g(y)\) is a quadratic function with nonzero determinant.

The developments of \Go{en-F37-s1}{§ 1} show not only that the coefficients of \(R_2(z)\) are invariants of \(F(x, y)\), but also that the elementary divisors of this characteristic determinant are invariant. The two cases in which \(R\) and \(R_1\) are not equivalent can now be characterized very simply by these elementary divisors. I will derive the following theorem:

II. \emph{A necessary and sufficient condition for the two determinants of a biquadratic function \(F\) to be equivalent functions of degree four is that the characteristic determinant of \(F\) have a linear elementary divisor.}

Before the proof I give three lemmas.

1) If the minors of order three of determinant \Go{en-q-F37-1-4}{(4.)} of \Go{en-F37-s1}{§ 1} have a linear factor \(z - n\) in common, then by equation \Go{en-q-F37-1-15}{(15.)} of \Go{en-F37-s1}{§ 1}, \(f(x,\penalty300  y,\penalty300  n) = 0\). Conversely, if \(f(x,\penalty300  y,\penalty300  z)\) is divisible by \(z - n\), so that\FA{q-F37-4-1}
\[f(x, y, n) = Fn^2 + 2Gn + H = 0, \tag{1.}\]
then by Theorem IV of \Go{en-F37-s3}{§ 3}, \(R\) and \(R_1\) are squares, and hence \(F\) is the product of two bilinear functions. Whenever this is the case, an equation of the form \Go{en-q-F37-4-1}{(1.)} must also hold by Theorem III of \Go{en-F37-s3}{§ 3}. Since \(f(x,\penalty300  y,\penalty300  z)\) is divisible by \(z - n\), the determinant of \(f\) with respect to \(x\), and hence also \(R_2(z)\), is divisible by \((z - n)^2\), so
\[\frac{1}{2}R'_2(z) = [B' + z] - [B' - z]\]
is divisible by \(z - n\). Regarded as a biquadratic function of \(x\) and \(y\), \(f\) has all its coefficients divisible by \(z - n\). The coefficient \NFolio{F37}{140}of \(2xy\) is \([B' + z] + [B' - z]\); the remaining coefficients are minors of order three of \(R_2(z)\). Thus all the minors of \(R_2(z)\) are divisible by \(z - n\).

2) If the minors of order three of \(R_2(z)\) have two distinct linear factors in common, then \(R_2(z) = (z^2 - n^2)^2\), where \(n\) is nonzero, and by \Go{en-q-F37-4-1}{(1.)}, \(Fn^2 \pm 2Gn + H = 0\), so \(G = 0\). If the minors of order three have the factor \((z - n)^2\) in common but those of order two do not have the factor \(z - n\) in common, then, by a well-known property of elementary divisors, if \(R_2(z)\) is divisible by \((z - n)^\nu\), we must have \(\nu - 2 \geq 2\), so \(\nu = 4\) and hence \(n = 0\). Then \(f(x,\penalty300  y,\penalty300  z)\) vanishes to second order at \(z = 0\), so again \(G = 0\). But since
\[G = F_1F_2 - FF_{12} = -\frac{1}{4}F^2\frac{\partial^2 \log F}{\partial x \partial y},\]
\(G = 0\) is the necessary and sufficient condition for \(F(x, y) = f(x)g(y)\) to be the product of two quadratic functions, each in one variable. If, conversely, \(F\) has this form, then first of all \(G = 0\), and since \(R\) and \(R_1\) are squares, there is a constant \(n\) for which\FA{q-F37-4-2}
\[f(x, y, n) = Fn^2 + H = 0, \quad G = 0.\tag{2.}\]
Hence \(f(x,\penalty300  y,\penalty300  z) = F(x,\penalty300  y)(z^2 - n^2)\), whether \(n = 0\) or not. Since the determinant of \(f\) with respect to \(y\) is \(R(x)R_2(z)\), it follows that \(R_2(z) = (z^2 - n^2)^2\). Thus \(f(x,\penalty300  y,\penalty300  z)\) and \(R'_2(z)\) are divisible by \(z^2 - n^2\), and from this it follows, as above, that the minors of order three of \(R_2(z)\) are all divisible by \(z^2 - n^2\).

3) If the minors of order two of \(R_2(z)\) have a common divisor \(z - n\), those of order three have the common divisor \((z - n)^2\), and \(R_2(z) = (z - n)^3(z + 3n)\), so that\FA{q-F37-4-3}
\[s = n^2, \quad t = 2n^3. \tag{3.}\]
At \(z = n\), \(f(x,\penalty300  y,\penalty300  z)\) vanishes to second order, so \(f(x,\penalty300  y,\penalty300  z) = F(x,\penalty300  y)(z - n)^2\) and\FA{q-F37-4-4}
\[Fn + G = 0, \quad Gn + H = 0. \tag{4.}\]
Since all the minors of order two of the symmetric determinant \(R_2(n)\) vanish, we can choose four quantities \(p\), \(p'\), \(p''\), \(p'''\) so that\FA{q-F37-4-5}
\[R_2(n) = |p^{(\mu)}p^{(\nu)}| \qquad (\mu, \nu = 0, 1, 2, 3).\tag{5.}\]
\NFolio{F37}{141}Comparing this determinant with \Go{en-q-F37-1-4}{(4.)} of \Go{en-F37-s1}{§ 1} for \(z=n\), we find \(B'+n=pp'''\), \(B'-n=p'p''\), and hence
\[2n = pp'''-p'p'',\tag{6.}\]
and \(2B'=pp'''+p'p''\); further, \(A=pp\), \(B=pp'\), and so on, and consequently
\[F(x, y) = (pxy+p'x+p''y+p''')^2. \tag{7.}\]
If, conversely, \(F\) is a square and \(2n\) is the determinant of the bilinear form \(\sqrt{F}\), then \(R_2(n)\) becomes determinant \Go{en-q-F37-4-5}{(5.)}, in which all minors of order two vanish. If \(n\) is nonzero, then \(\sqrt{F}\) is indecomposable; if \(n=0\) (so \(G=0\)), this form decomposes into the product of two linear forms, each in one variable.

With these preparations I turn to the proof of Theorem II. Suppose \(R\) and \(R_1\) are not equivalent, and suppose \emph{first} that \(R_1\) is nonzero and a square, but \(R\) is not a square. By Theorem II of \Go{en-F37-s3}{§ 3}, \(R_2\) must then be a square, \(R_2=(z^2-3s)^2\), and by 1) the minors of order three of \(R_2\) have no common divisor. Thus \(R_2\) has two elementary divisors of degree two or one of degree four, according as \(s\) is nonzero or zero. Suppose \emph{second} that \(R_1=0\) but \(R\) is not zero. Then by 3) the minors of order two of \(R_2\) have no common divisor, and since \(F=f(x)^2g(y)\), case 2) applies. Further, since \(0=RR_1=G^2-FH\), equation \Go{en-q-F37-4-2}{(2.)} gives \(n=0\). Thus \(R_2=z^4\), and the minors of order three of \(R_2\) have the factor \(z^2\) in common, so \(R_2\) has two elementary divisors of degree two. Thus if \(R\) and \(R_1\) are not equivalent, \(R_2\) has no linear elementary divisor.

Conversely, if \(R_2\) has no linear elementary divisor, then \(R_2\) is a square, and either the minors of order three of \(R_2\) have no common divisor, or they have the common divisor \(z^2\) and the minors of order two are relatively prime. In the first case, by 1), the functions \(R\) and \(R_1\) cannot both be squares, but by Theorem II of \Go{en-F37-s3}{§ 3} one of them must be a square because \(R_2\) is a square. In the second case, by 3), the functions \(R\) and \(R_1\) cannot both be zero, but one of them must vanish because by 2), \(G=0\), \(H=0\), and hence also \(RR_1=G^2-FH=0\).

One can also see directly, and quite easily, that the condition in Theorem II is sufficient, using a theorem that Mr. \emph{Stickelberger} derived in § 7 \NFolio{F37}{142}of his paper \emph{Ueber reelle orthogonale Substitutionen} \textup{[On Real Orthogonal Substitutions]} (Programm der polyt. Schule, Zürich 1877):

\emph{If \(f\) and \(g\) are two quadratic forms in the \(n\) variables \(x_1, \ldots x_n\), and if \(s=c\) is a value for which the determinant of the pencil of forms \(f-sg\) vanishes, then, if the forms \(f\) and \(g\) both vanish for every solution of the \(n\) linear equations}
\[\frac{\partial(f-cg)}{\partial x_\lambda} = 0 \qquad (\lambda=1, 2, \ldots n),\]
\emph{the determinant of \(f-sg\) has no linear elementary divisor vanishing at \(s=c\). But if there is even one solution of these equations for which \(f\) and \(g\) do not both vanish, then that determinant has at least one linear elementary divisor \(s-c\).}

Since these linear equations imply that \(f-cg=0\), for \(f\) and \(g\) both to vanish it is enough that just one more form of the pencil \(f-sg\), different from \(f-cg\), vanish at the indicated values. According to this theorem, \(\alpha\delta-\beta\gamma\) can vanish for all solutions of equations \Go{en-q-F37-1-9}{(9.)} of \Go{en-F37-s1}{§ 1} only if \(R_2(z)\) has no linear elementary divisor \(z-c\). But if it does have one, we can always find a solution of these equations for which \(\alpha\delta-\beta\gamma\) is nonzero, and then the unimodular substitution \Go{en-q-F37-1-12}{(12.)} of \Go{en-F37-s1}{§ 1} transforms the function \(R\) into \(R_1\) and the form \(F(x, y)\) into a symmetric one.

\Head{\SecMark{F37-s5}{§ 5. On Forms of Degree Four}§ 5.}
\Head{On Forms of Degree Four.}
Since the investigation that follows relies essentially on the theory of polynomials of degree four, I will briefly collect their most important properties here. I use the notation that Mr. \emph{Weierstrass} introduced in his exposition of the theory of elliptic functions. The methods I use are, on the one hand, those that Mr. \emph{Darboux} applied in his paper \emph{Sur la résolution de l'équation du quatrième degré} \textup{[On the Solution of the Equation of the Fourth Degree]} (Journ. de \emph{Liouville}, ser. II, vol. 18, 1873) and that I too used in \Go{en-F37-s1}{§ 1}, and, on the other hand, those that Mr. \emph{Klein} developed in his paper \emph{Ueber binäre Formen mit linearen Transformationen in sich selbst} \textup{[On Binary Forms with Linear Transformations into Themselves]} (Math. Ann. vol. 9).

\RunIn{1) Invariants and Covariants.} For a function of degree four
\[R(x) = Ax^4+4Bx^3+6Cx^2+4Dx+E = A(x-a)(x-a_1)(x-a_2)(x-a_3)\tag{1.}\]
\NFolio{F37}{143}to be equivalent to another, it is necessary and sufficient that its \emph{characteristic determinant}\FA{q-F37-5-2}
\[\varphi(\lambda) = -\begin{vmatrix} A & B & C-2\lambda \\ B & C+\lambda & D \\ C-2\lambda & D & E \end{vmatrix} = 4\lambda^3-g_2\lambda-g_3 = 4(\lambda-e_1)(\lambda-e_2)(\lambda-e_3)\tag{2.}\]
agree with the corresponding determinant of the other in its elementary divisors. The roots of the characteristic equation \(\varphi(\lambda)=0\) satisfy the relation
\[e_1+e_2+e_3 = 0. \tag{3.}\]
If
\[k = (e_2-e_3)(e_3-e_1)(e_1-e_2), \tag{4.}\]
then the discriminant of \(R(x)\) and of \(\varphi(\lambda)\) is
\[g_6 = g_2^3-27g_3^2 = 16k^2 = A^2\Pi Q(a_\varkappa), \tag{5.}\]
where \(4Q(x)=R'(x)\). The covariants
\[S(x) = \frac{1}{16}R'(x)^2-\frac{1}{12}R(x)R''(x) = \frac{1}{144}\left(\left(\frac{\partial^2 R}{\partial x\partial x_1}\right)^2-\frac{\partial^2 R}{\partial x^2}\frac{\partial^2 R}{\partial x_1^2}\right)\tag{6.}\]
and\FA{q-F37-5-7}
\[T(x) = \frac{1}{2}(R(x)S'(x)-S(x)R'(x)) = -\frac{1}{8}\frac{\partial(R, S)}{\partial(x, x_1)}\tag{7.}\]
satisfy the relation\FA{q-F37-5-8}
\[T^2 = 4S^3-g_2SR^2-g_3R^3. \tag{8.}\]
For each root of the equation \(R=0\), we have\FA{q-F37-5-9}
\[S(a_\varkappa) = Q(a_\varkappa)^2, \quad T(a_\varkappa) = -2Q(a_\varkappa)^3 \qquad (\varkappa=0, 1, 2, 3). \tag{9.}\]
I define the three (irrational) quadratic covariants of \(R\) by the equation\FA{q-F37-5-10}
\[S(x)-e_\alpha R(x) = Q_\alpha(x)^2 \qquad (\alpha=1, 2, 3)\tag{10.}\]
and, singling out one root \(a\) of the equation \(R=0\), by the condition \(Q_\alpha(a)=Q(a)\). Then
\[\frac{4Q_\alpha(x)}{R(x)} = \frac{1}{x-a}+\frac{1}{x-a_\alpha}-\frac{1}{x-a_\beta}-\frac{1}{x-a_\gamma},\tag{11.}\]
and hence\FA{q-F37-5-12}
\[Q_\alpha(a) = Q(a), \quad Q_\alpha(a_\alpha) = Q(a_\alpha), \quad Q_\alpha(a_\beta) = -Q(a_\beta)\tag{12.}\]
and
\[\frac{1}{12}R''(x)+e_\alpha = A\left(x-\frac{a+a_\alpha}{2}\right)\left(x-\frac{a_\beta+a_\gamma}{2}\right), \tag{13.}\]
\NFolio{F37}{144}so that\FA{q-F37-5-14}
\[e_\alpha-e_\beta = \frac{1}{4}A(a_\alpha-a_\beta)(a_\gamma-a), \quad e_\alpha = \frac{1}{12}A((a+a_\alpha)(a_\beta+a_\gamma)-2aa_\alpha-2a_\beta a_\gamma). \tag{14.}\]
The determinant of \(Q_\alpha(x)\) is\FA{q-F37-5-15}
\[\frac{1}{m_\alpha} = (e_\alpha-e_\beta)(e_\alpha-e_\gamma) = 3e_\alpha^2-\frac{1}{4}g_2 = \frac{1}{4}\varphi'(e_\alpha) = -\frac{Q(a)Q(a_\alpha)}{(a-a_\alpha)^2} = -\frac{Q(a_\beta)Q(a_\gamma)}{(a_\beta-a_\gamma)^2}; \tag{15.}\]
the simultaneous invariant of \(Q_\alpha(x)\) and \(Q_\beta(x)\) is zero. Thus if \(q_\alpha\) and \(q'_\alpha\) are constants, the determinant of \(\sum m_\alpha q_\alpha Q_\alpha(x)\) and the simultaneous invariant of \(\sum m_\alpha q_\alpha Q_\alpha(x)\) and \(\sum m_\alpha q'_\alpha Q_\alpha(x)\) are given by\FA{q-F37-5-16}
\[\sum m_\alpha q_\alpha^2 \quad \text{and} \quad \sum m_\alpha q_\alpha q'_\alpha. \tag{16.}\]
If \(Q_\alpha(x, y)\) is the polar of \(Q_\alpha(x)\), then
\[m_\alpha(Q_\alpha(x, y)^2-Q_\alpha(x)Q_\alpha(y)) = (x-y)^2, \tag{17.}\]
and the quadratic polar of the function of degree four \(Q_\alpha(x)Q_\beta(x)\) is\FA{q-F37-5-18}
\[Q_\alpha(x, y)Q_\beta(x, y) = \frac{1}{2}(Q_\alpha(x)Q_\beta(y)+Q_\alpha(y)Q_\beta(x)). \tag{18.}\]
Thus polarizing \Go{en-q-F37-5-10}{(10.)} gives\FA{q-F37-5-19}
\[\left\{\begin{aligned} S(x, y)-e_\alpha R(x, y)+\phantom{2}(e_\alpha^2-\frac{1}{12}g_2)(x-y)^2 &= Q_\alpha(x, y)^2, \\ S(x, y)-e_\alpha R(x, y)-2(e_\alpha^2-\frac{1}{12}g_2)(x-y)^2 &= Q_\alpha(x)Q_\alpha(y), \end{aligned}\right. \tag{19.}\]
where \(R(x, y)\) and \(S(x, y)\) are the quadratic polars of \(R(x)\) and \(S(x)\), and hence\FA{q-F37-5-20}
\[\sum m_\alpha Q_\alpha(x)Q_\alpha(y) = -2(x-y)^2, \tag{20.}\]
\[\FA{q-F37-5-21}\mathopen{}\sum m_\alpha e_\alpha Q_\alpha(x)Q_\alpha(y) = -R(x, y), \tag{21.}\]
\[\FA{q-F37-5-22}\mathopen{}\sum Q_\alpha(x)Q_\alpha(y) = 3S(x, y)-\frac{1}{2}g_2(x-y)^2,\tag{22.}\]
and\FA{q-F37-5-23}
\[m_\alpha Q_\alpha(x)Q_\alpha(y)-m_\beta Q_\beta(x)Q_\beta(y)-m_\gamma Q_\gamma(x)Q_\gamma(y) = 2m_\alpha Q_\alpha(x, y)^2. \tag{23.}\]
If \(Q_\alpha(x)=A_\alpha x^2+2B_\alpha x+C_\alpha\), then the simultaneous invariant of \(Q_1\), \(Q_2\), and \(Q_3\) is\FA{q-F37-5-24}
\[|A_\alpha, \quad B_\alpha, \quad C_\alpha| = -2k \qquad (\alpha=1, 2, 3). \tag{24.}\]
The Jacobian determinant of \(Q_\alpha\) and \(Q_\beta\) is\FA{q-F37-5-25}
\[\frac{\partial(Q_\alpha, Q_\beta)}{\partial(x, x_1)} = -4(e_\alpha-e_\beta)Q_\gamma. \tag{25.}\]
Now since
\[Q_\alpha+Q_\beta = \frac{1}{2}A(a-a_\gamma)(x-a_\alpha)(x-a_\beta), \quad Q_\alpha-Q_\beta = \frac{1}{2}A(a_\alpha-a_\beta)(x-a)(x-a_\gamma),\tag{26.}\]
we also have
\[Q_\gamma(x) = \frac{1}{8}A\frac{\partial((x-ax_1)(x-a_\gamma x_1), (x-a_\alpha x_1)(x-a_\beta x_1))}{\partial(x, x_1)}. \tag{27.}\]
\NFolio{F37}{145}Further expressions for these functions are given by the formulas
\[\left\{\begin{aligned} Q+Q_\alpha &= A(x-a_\beta)(x-a_\gamma)\left(x-\frac{a+a_\alpha}{2}\right),\\ Q-Q_\alpha &= A(x-a)(x-a_\alpha)\left(x-\frac{a_\beta+a_\gamma}{2}\right)\end{aligned}\right.\tag{28.}\]
and
\[m_\alpha Q_\alpha(x)=\frac{(x-a_\beta)^2}{Q(a_\beta)}+\frac{(x-a_\gamma)^2}{Q(a_\gamma)}=-\frac{(x-a)^2}{Q(a)}-\frac{(x-a_\alpha)^2}{Q(a_\alpha)}.\tag{29.}\]

\RunIn{2) Transformation of \(R\) into Itself.} Since
\[Q_\alpha(x, y)=\frac{1}{4}A\begin{vmatrix} xy & x+y & 1\\ aa_\alpha & a+a_\alpha & 1\\ a_\beta a_\gamma & a_\beta+a_\gamma & 1 \end{vmatrix},\tag{30.}\]
so that
\[Q_\alpha(a, a_\alpha)=0,\quad Q_\alpha(a_\beta, a_\gamma)=0,\tag{31.}\]
the unimodular substitution \(Q_\alpha(x, y)=0\) transforms \(R\) into itself: the roots \(a\), \(a_\alpha\), \(a_\beta\), \(a_\gamma\) go into \(a_\alpha\), \(a\), \(a_\gamma\), \(a_\beta\), and the covariants \(Q_\alpha(x)\), \(Q_\beta(x)\), \(Q_\gamma(x)\) into \(Q_\alpha(y)\), \(-Q_\beta(y)\), \(-Q_\gamma(y)\). Since \(Q_\alpha(x, y)\) is symmetric, the substitution \(Q_\alpha(x, y)=0\) has the form
\[\begin{aligned} y&=\lambda x+\mu x_1, & x&=-\lambda y-\mu y_1,\\ y_1&=\nu x-\lambda x_1, & x_1&=-\nu y+\lambda y_1, \end{aligned}\]
where \(\lambda^2+\mu\nu=-1\). Thus if \(T(x,\penalty300  y)=T(x,\penalty300  x_1; y,\penalty300  y_1)\) is the cubic polar of \(T(x)\), then, since it is a covariant, we have identically
\[T(\lambda x+\mu x_1, \nu x-\lambda x_1; \lambda y+\mu y_1, \nu y-\lambda y_1)=T(x, x_1; y, y_1),\]
and so by the substitution above,
\[T(y, y_1; -x, -x_1)=T(x, x_1; y, y_1).\]
On the other hand, since \(T(x, y)\) is symmetric and of degree three,
\[T(y, y_1; -x, -x_1)=-T(x, x_1; y, y_1),\]
and hence \(T(x, y)=0\) when \(Q_\alpha(x, y)=0\). Likewise, since the fractional substitution \(Q_\alpha(x, y)=0\) transforms the covariant \(\frac{S(x)}{R(x)}\) into \(\frac{S(y)}{R(y)}\), we have \(R(x)S(y)-R(y)S(x)=0\) when \(Q_\alpha(x, y)=0\). It follows that\FA{q-F37-5-32}
\[\frac{1}{2}\frac{R(x)S(y)-R(y)S(x)}{y-x}=T(x, y)=-2Q_1(x, y)Q_2(x, y)Q_3(x, y)\tag{32.}\]
\NFolio{F37}{146}and\FA{q-F37-5-33}
\[T(x)=-2Q_1(x)Q_2(x)Q_3(x).\tag{33.}\]

\RunIn{3) Transformation of \(R\) into Normal Form.} Let \(R_{\alpha\beta}(x, y)\) be the polar of \(R(x)\) of degree \(\alpha\) in \(x\) and degree \(\beta\) in \(y\) \((\alpha+\beta=4)\), and let \(R_{22}(x,\penalty300  y)=R(x,\penalty300  y)\). Then\FA{q-F37-5-34}
\[\left\{\begin{aligned} R_{31}(x, y)^2-R(x)R(x, y)&=(x-y)^2S(x),\\ R_{31}(x, y)R(x, y)-R(x)R_{13}(x, y)&=2(x-y)^2S_{31}(x, y), \end{aligned}\right.\tag{34.}\]
and\FA{q-F37-5-35}
\[\left\{\begin{aligned} R(x, y)^2-R(x)R(y)&=(x-y)^2(4S(x, y)-\frac{1}{3}g_2(x-y)^2),\\ R(x, y)^2-R_{13}(x, y)R_{31}(x, y)&=(x-y)^2(S(x, y)+\frac{1}{6}g_2(x-y)^2). \end{aligned}\right.\tag{35.}\]
From equation \Go{en-q-F37-5-10}{(10.)} it follows that
\[S_{13}(x, y)-e_\alpha R_{13}(x, y)=Q_\alpha(y)Q_\alpha(x, y),\tag{36.}\]
and multiplying these three equations gives\FA{q-F37-5-37}
\[4S_{13}(x, y)^3-g_2S_{13}(x, y)R_{13}(x, y)^2-g_3R_{13}(x, y)^3=T(y)T(x, y).\tag{37.}\]
Setting \(y=a\) gives, by \Go{en-q-F37-5-9}{(9.)} and \Go{en-q-F37-5-32}{(32.)},
\[4S_{13}(x, a)^3R_{13}(x, a)-g_2S_{13}(x, a)R_{13}(x, a)^3-g_3R_{13}(x, a)^4=Q(a)^6R(x).\tag{38.}\]
Thus the unimodular substitution\FA{q-F37-5-39}
\[s=\frac{S_{13}(x, a)}{Q(a)^{\frac{3}{2}}},\quad s_1=\frac{R_{13}(x, a)}{Q(a)^{\frac{3}{2}}}\tag{39.}\]
takes \(R(x)\) into normal form, namely the function of degree four
\[f(s)=4s^3-g_2s-g_3=4s^3s_1-g_2ss_1^3-g_3s_1^4\tag{40.}\]
(not to be confused with the cubic function \(\varphi(s)\)). By \Go{en-q-F37-5-34}{(34.)} we can put substitution \Go{en-q-F37-5-39}{(39.)} in the form\FA{q-F37-5-41}
\[s=\frac{S_{13}(x, a)}{R_{13}(x, a)}=\frac{R(x, a)}{2(x-a)^2}=\frac{1}{4}\frac{R'(a)}{x-a}+\frac{1}{24}R''(a).\tag{41.}\]
If we denote the quadratic covariants of \(f(s)\) by\FA{q-F37-5-42}
\[P_\alpha(s)=(e_\alpha-e_\beta)(e_\alpha-e_\gamma)-(s-e_\alpha)^2=-s^2+2e_\alpha s+2e_\alpha^2-\frac{1}{4}g_2,\tag{42.}\]
then\FA{q-F37-5-43}
\[\left\{\begin{aligned} \frac{1}{2}\sum m_\alpha Q_\alpha(x)Q_\alpha(y)P_\alpha(s)&=S(x, y)-sR(x, y)+(s^2-\frac{1}{12}g_2)(x-y)^2\\ &=\begin{vmatrix} 0 & 1 & -\frac{1}{2}(x+y) & xy\\ 1 & A & B & C-2s\\ -\frac{1}{2}(x+y) & B & C+s & D\\ xy & C-2s & D & E \end{vmatrix}, \end{aligned}\right.\tag{43.}\]
\NFolio{F37}{147}since by \Go{en-q-F37-5-12}{(12.)} and \Go{en-q-F37-5-23}{(23.)} this equation holds for \(s=e_1\), \(e_2\), \(e_3\). The simultaneous invariant of the two quadratic forms in the variable \(s\)
\[2(S(x, y)-sR(x, y)+(s^2-\frac{1}{12}g_2)(x-y)^2),\quad 2(S(z, t)-sR(z, t)+(s^2-\frac{1}{12}g_2)(z-t)^2)\]
is a symmetric function of \(x\), \(y\), \(z\), \(t\), namely
\[\left\{\begin{gathered} \sum m_\alpha Q_\alpha(x)Q_\alpha(y)Q_\alpha(z)Q_\alpha(t)\\ =R(x, y)R(z, t)+R(x, z)R(t, y)+R(x, t)R(y, z)-2R(x, y, z, t)^2, \end{gathered}\right.\tag{44.}\]
where \(R(x,\penalty300  y,\penalty300  z,\penalty300  t)\) is the polar of \(R(x)\) that is linear in each of the variables. If \(R(x)=4x^3-g_2x-g_3\) is the normal form, then
\[\left\{\begin{gathered} S(x, y)-zR(x, y)+(z^2-\frac{1}{12}g_2)(x-y)^2=\frac{1}{2}\sum m_\alpha P_\alpha(x)P_\alpha(y)P_\alpha(z)\\ =(yz+zx+xy+\frac{1}{4}g_2)^2-4(x+y+z)(xyz-\frac{1}{4}g_3)\end{gathered}\right.\tag{45.}\]
is symmetric in \(x\), \(y\), \(z\).

\RunIn{4) Typical Form.} The roots of the equation \(R=0\) are found by comparing coefficients in the equation
\[\frac{R(x)}{x-a}=Q+Q_1+Q_2+Q_3,\quad \frac{R(x)}{x-a_\alpha}=Q+Q_\alpha-Q_\beta-Q_\gamma,\tag{46.}\]
which is an identity in \(x\), where \(4Q=R'(x)\) and \(Q_\alpha=\sqrt{S(x)-e_\alpha R(x)}\), and the square roots are chosen to satisfy the condition
\[T=-2\Pi\sqrt{S-e_\alpha R}.\tag{47.}\]
If we put these equations in the form\FA{q-F37-5-48}
\[\frac{R_{31}(x, a)}{x-a}=Q_1(x)+Q_2(x)+Q_3(x),\quad \frac{R_{31}(x, a_\alpha)}{x-a_\alpha}=Q_\alpha(x)-Q_\beta(x)-Q_\gamma(x),\tag{48.}\]
they show that
\[z=\frac{R_{31}(x, a)}{x-a}\tag{49.}\]
satisfies the equation of degree four \(\varrho(z)=0\) if
\[\varrho(z)=(z-Q_1-Q_2-Q_3)(z-Q_1+Q_2+Q_3)\ldots.\]
Using formulas \Go{en-q-F37-5-10}{(10.)} and \Go{en-q-F37-5-33}{(33.)} we find\FA{q-F37-5-50}
\[\varrho(z)=z^4-6Sz^2+4Tz+g_2R^2-3S^2.\tag{50.}\]
Thus the function of degree four \((x-y)^4\varrho\left(\frac{R_{31}(x, y)}{x-y}\right)\) of the variable \(y\) vanishes at the four roots of the equation \(R(y)=0\), and so equals \(XR(y)\). If we set \(y=x\) after substituting expression \Go{en-q-F37-5-50}{(50.)} for \(\varrho(z)\), we find \(X=R(x)^3\). Hence\FA{q-F37-5-51}
\[(x-y)^4\varrho\left(\frac{R_{31}(x, y)}{x-y}\right)=R(x)^3R(y),\tag{51.}\]
\NFolio{F37}{148}and conversely\FA{q-F37-5-52}
\[\left(z+\frac{1}{4}\frac{\partial R(x)}{\partial x}\right)^4R\left(\frac{xz-\frac{1}{4}\frac{\partial R(x)}{\partial x_1}}{z+\frac{1}{4}\frac{\partial R(x)}{\partial x}}\right)=R(x)\varrho(z).\tag{52.}\]
If we set
\[N=\frac{R_{31}(x, a)}{x-a},\]
then the three covariants \(Q_\alpha(x)\) are the roots of the equation
\[\frac{1}{8}\frac{\varrho(2Q-N)}{Q-N}=2Q^3-2NQ^2+(N^2-3S)Q+T=0.\tag{53.}\]

\Head{\SecMark{F37-s6}{§ 6. The Form λR–S}§ 6. The Form \(\lambda R-S\).}
Let \(\lambda\) be a parameter, and let \(\bar{g}_2\), \(\bar{g}_3\), \(\bar{S}\), \(\bar{T}\), and so on be the invariants and covariants of the function\FA{q-F37-6-1}
\[\bar{R}(x)=\lambda R(x)-S(x).\tag{1.}\]
The various formulas that have been derived for these expressions can be summed up in the following simple theorem:

I. \emph{The function of degree four \(\lambda R(x)-S(x)\) of the variable \(x\), if it is not a square, is equivalent to the function of degree four}\FA{q-F37-6-2}
\[(\lambda-s)(4s^3-g_2s-g_3)\tag{2.}\]
\emph{of the variable \(s\).}

If we regard \(y\) as constant, then by the equation\FA{q-F37-6-3}
\[R_{13}(x, y)=R(y)+\frac{1}{4}(x-y)R'(y)\tag{3.}\]
and formula \Go{en-q-F37-5-7}{(7.)} of \Go{en-F37-s5}{§ 5} the substitution\FA{q-F37-6-4}
\[\sqrt{\frac{1}{2}T(y)}s=S_{13}(x, y),\quad \sqrt{\frac{1}{2}T(y)}s_1=R_{13}(x, y)\tag{4.}\]
is unimodular, and under it, by equation \Go{en-q-F37-5-37}{(37.)} of \Go{en-F37-s5}{§ 5}, we have
\[\sqrt{\frac{1}{2}T(y)}(4s^3-g_2ss_1^2-g_3s_1^3)=2T(x, y)=\frac{S(y)R(x)-R(y)S(x)}{y-x}.\tag{5.}\]
Since further, by \Go{en-q-F37-6-3}{(3.)},
\[S(y)R_{13}(x, y)-R(y)S_{13}(x, y)=\frac{1}{2}T(y)(y-x),\tag{6.}\]
we have
\[(S(y)s_1-R(y)s)(4s^3-g_2ss_1^2-g_3s_1^3)=S(y)R(x)-R(y)S(x),\]
or, setting \(\lambda:\lambda_1=S(y):R(y)\),
\[(\lambda s_1-\lambda_1s)(4s^3-g_2ss_1^2-g_3s_1^3)=\lambda R(x)-\lambda_1S(x).\]
\NFolio{F37}{149}Thus the coefficients of the substitution that takes form \Go{en-q-F37-6-1}{(1.)} into \Go{en-q-F37-6-2}{(2.)} depend on the parameter \(\lambda\).

If \(\varphi(x, x_1)\) is a homogeneous function of \(x\) and \(x_1\), then the invariants of the function \((yx_1-y_1x)\varphi(x, x_1)\) are covariants of \(\varphi(y, y_1)\). By this observation, \(\bar{g}_2\), \(\bar{g}_3\), and \(\bar{g}_6\) are covariants of the cubic function
\[\varphi(\lambda, \lambda_1) = 4\lambda^3-g_2\lambda\lambda_1^2-g_3\lambda_1^3, \tag{7.}\]
so, using the same letters also to denote functions,
\[48\bar{g}_2(\lambda, \lambda_1) = \left(\frac{\partial^2\varphi}{\partial\lambda\partial\lambda_1}\right)^2-\frac{\partial^2\varphi}{\partial\lambda^2}\frac{\partial^2\varphi}{\partial\lambda_1^2}, \quad 36\bar{g}_3(\lambda, \lambda_1) = \frac{\partial(\varphi, \bar{g}_2)}{\partial(\lambda, \lambda_1)}, \quad 16\bar{g}_6 = \varphi^2g_6. \tag{8.}\]
If \(\varphi_{21}(\lambda, \mu)\) is the polar of \(\varphi(\lambda)\) that is linear in \(\mu\), then the roots of the equation \(\bar{\varphi}(\mu) = 0\) are
\[\bar{e}_\alpha = e_\alpha\lambda+e_\alpha^2-\frac{1}{6}g_2 = \frac{1}{4}\frac{\varphi_{21}(\lambda, e_\alpha)}{\lambda-e_\alpha}, \tag{9.}\]
and thus rational functions of \(\lambda\). Hence
\[\bar{e}_\alpha-\bar{e}_\beta = (e_\alpha-e_\beta)(\lambda-e_\gamma). \tag{10.}\]
The characteristic function \(\bar{\varphi}(\mu)\) has the properties
\[4\bar{\varphi}(\mu^2+\lambda\mu-\frac{1}{6}g_2) = -\varphi(\mu)\varphi(-\lambda-\mu)\tag{11.}\]
and
\[16(\lambda-\mu)^3\bar{\varphi}\left(\frac{1}{4}\frac{\varphi_{21}(\lambda, \mu)}{\lambda-\mu}\right) = \varphi(\mu)\varphi(\lambda)^2. \tag{12.}\]
Theorem I can also be proved easily using the latter equation. The covariants of \(\bar{R}\) are
\[12\bar{S} = \frac{\partial\varphi}{\partial\lambda}S+\frac{\partial\varphi}{\partial\lambda_1}R, \quad 4\bar{T} = \varphi T, \quad \bar{Q}_\alpha = \sqrt{(\lambda-e_\beta)(\lambda-e_\gamma)}Q_\alpha. \tag{13.}\]
If we regard \(y\) as constant, substitution \Go{en-q-F37-6-4}{(4.)} takes the cubic function \(T(x, y)\) of \(x\) into \(\sqrt{\frac{1}{8}T(y)}\varphi(s, s_1)\). If we set
\[300G_2(x) = \left(\frac{\partial^2T(x)}{\partial x\partial x_1}\right)^2-\frac{\partial^2T(x)}{\partial x^2}\frac{\partial^2T(x)}{\partial x_1^2}, \quad 144G_3(x) = \frac{\partial(T(x), G_2(x))}{\partial(x, x_1)},\tag{14.}\]
this gives the equations\FA{q-F37-6-15}
\[T^2 = \varphi(S, R), \quad G_2 = \bar{g}_2(S, R), \quad G_3 = \bar{g}_3(S, R), \quad G_2^3-27G_3^2 = \frac{1}{16}g_6T^4. \tag{15.}\]
Further,
\[\left\{\begin{aligned} &\frac{24}{g_6}G_2 = m_1^2Q_1^4+m_2^2Q_2^4+m_3^2Q_3^4, \\ &\frac{27G_3}{4k^3} = (m_2Q_2^2-m_3Q_3^2)(m_3Q_3^2-m_1Q_1^2)(m_1Q_1^2-m_2Q_2^2). \end{aligned}\right. \tag{16.}\]
\NFolio{F37}{150}In the pencil \(\lambda R-\lambda_1S\) there are six forms whose invariants have given values \(g'_2\) and \(g'_3\). Denoting their product by \(\frac{4\ldotp3^6}{g_6^3}P\), we have
\[P = g_3'^2G_2^3-g_2'^3G_3^2 = \frac{1}{16}g_6g_3'^2T^4-g'_6G_3^2 = \frac{1}{16\ldotp27}g_6g_2'^3T^4-\frac{1}{27}g'_6G_2^3. \tag{17.}\]
The function \(T(x)\) is transformed into itself not only by the substitutions \(Q_\alpha(x, y) = 0\), but also by the substitutions that permute the three functions \(Q_\alpha(x)\) among themselves. If we choose the three roots \(\sqrt{-m_\alpha}\) so that
\[\Pi\sqrt{-m} = \frac{1}{k}\tag{18.}\]
and set
\[\sqrt{-m_\alpha}Q_\alpha(x) = J_\alpha(x), \quad \sqrt{-m_\alpha}Q_\alpha(x, y) = J_\alpha(x, y), \quad x-y = J_0(x, y), \tag{19.}\]
then\FA{q-F37-6-20}
\[J_0(x, y) = 0, \quad J_\alpha(x, y) = 0\tag{20.}\]
and\FA{q-F37-6-21}
\[J_0(x, y)\pm J_1(x, y)\pm J_2(x, y)\pm J_3(x, y) = 0, \qquad (n = 8, \; h = 3)\tag{21.}\]
are the 12 unimodular substitutions that transform \(T(x)\) into \(T(y)\), and\FA{q-F37-6-22}
\[J_\alpha(x, y)\pm J_\beta(x, y) = 0, \qquad (n = 6, \; h = 2)\tag{22.}\]
and\FA{q-F37-6-23}
\[J_0(x, y)\pm J_\alpha(x, y) = 0, \qquad (n = 6, \; h = 4)\tag{23.}\]
are the 12 that transform \(T(x)\) into \(-T(y)\) and hence \(G_2(x)\) into \(G_2(y)\). Here \(n\) denotes the number and \(h\) the order of the substitutions in question. Just as we found formula \Go{en-q-F37-5-32}{(32.)} of \Go{en-F37-s5}{§ 5}, we can show that the product of the six symmetric substitutions \Go{en-q-F37-6-22}{(22.)} is
\[\left\{\begin{gathered} -\frac{27}{4k^3}G_3(x, y) \\ = (J_2(x, y)^2-J_3(x, y)^2)(J_3(x, y)^2-J_1(x, y)^2)(J_1(x, y)^2-J_2(x, y)^2),\end{gathered}\right. \tag{24.}\]
where \(G_3(x, y)\) is the polar of \(G_3(x)\) that is of degree six in \(x\) and in \(y\). The product of four of the substitutions \Go{en-q-F37-6-21}{(21.)} is
\[\left\{\begin{aligned} &k^2\Pi(J_0(x, y)+\varepsilon_1J_1(x, y)+\varepsilon_2J_2(x, y)+\varepsilon_3J_3(x, y)) \\ = \; &3G_2(x, y)+\frac{16}{5}k^2(x-y)^4-4\varepsilon k(x-y)T(x, y) \\ = \; &\frac{(T(x, y)-2\varepsilon k(x-y)^3)^2-T(x)T(y)}{(x-y)^2}, \end{aligned}\right. \tag{25.}\]
where \(\varepsilon\), \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3 = \pm1\) and \(\varepsilon_1\varepsilon_2\varepsilon_3 = \varepsilon\).

\NFolio{F37}{151}Among the covariants of \(T\) there is one that admits 60 substitutions into itself. Specifically, if we set
\[\lambda = \frac{-1+\sqrt{5}}{2}, \quad \lambda' = \frac{-1-\sqrt{5}}{2}, \quad \lambda\lambda' = -1,\]
it admits the following in addition to the 12 substitutions \Go{en-q-F37-6-20}{(20.)} and \Go{en-q-F37-6-21}{(21.)}:\FA{q-F37-6-26}
\[J_\alpha(x, y)\pm\lambda J_\beta(x, y)\pm\lambda'J_\gamma(x, y) = 0, \qquad (n = 12, \; h = 2), \tag{26.}\]
where \(\alpha\), \(\beta\), \(\gamma\) is an even permutation of 1, 2, 3, and\FA{q-F37-6-27}
\[J_0(x, y)\pm\lambda J_\alpha(x, y)\pm\lambda'J_\beta(x, y) = 0, \qquad (n = 12, \; h = 3)\tag{27.}\]
and\FA{q-F37-6-28}
\[\begin{gathered} J_\alpha(x, y)\pm\lambda J_0(x, y)\pm\lambda'J_\beta(x, y) = 0, \quad J_\alpha(x, y)\pm\lambda'J_0(x, y)\pm\lambda J_\beta(x, y) = 0 \\ (n = 24, \; h = 5). \end{gathered} \tag{28.}\]
This is the form of degree twelve
\[F = 11kT^2+27\sqrt{5}G_3 = -8k^3(\lambda J_2^2+\lambda'J_3^2)(\lambda J_3^2+\lambda'J_1^2)(\lambda J_1^2+\lambda'J_2^2). \tag{29.}\]
If we set
\[\left\{\begin{aligned} V &= 19\sqrt{5}kT^2-81G_3 = 8k^3(\lambda'^2J_2^2-\lambda^2J_3^2)(\lambda'^2J_3^2-\lambda^2J_1^2)(\lambda'^2J_1^2-\lambda^2J_2^2), \\ W &= 45F^2-5\ldotp2^8kT^2F+2^{14}k^2T^4 = -16k^6\Pi(J_\alpha\pm\lambda J_\beta\pm\lambda'J_\gamma), \\ G &= \sqrt{5}G_2V, \quad H = TW, \end{aligned}\right. \tag{30.}\]
then \Go{en-q-F37-6-15}{(15.)} gives the identity
\[\frac{2}{27}kH^2 = 5G^3+F^5. \tag{31.}\]

If \(W(x, y)\) is the polar of \(W\) that is of degree twelve in each of the variables, then the product of the substitutions \Go{en-q-F37-6-26}{(26.)} is
\[W(x, y) = -16k^6\Pi(J_\alpha(x, y)\pm\lambda J_\beta(x, y)\pm\lambda'J_\gamma(x, y)), \tag{32.}\]
and \(H(x,\penalty300  y) = T(x,\penalty300  y)W(x,\penalty300  y)\) is a polar of \(H(x)\).

The left-hand sides of equations \Go{en-q-F37-6-20}{(20.)} through \Go{en-q-F37-6-23}{(23.)} also form the octahedral group, and the left-hand sides of equations \Go{en-q-F37-6-20}{(20.)}, \Go{en-q-F37-6-21}{(21.)}, \Go{en-q-F37-6-26}{(26.)}, \Go{en-q-F37-6-27}{(27.)}, and \Go{en-q-F37-6-28}{(28.)} also form the icosahedral group, when we regard \(J_0\), \(J_1\), \(J_2\), \(J_3\) as the units of the quaternions and do not count two quaternions as distinct if they differ only by (positive or negative) numerical factors.

\Head{\SecMark{F37-s7}{§ 7. The Function F(x, y)λ2+2G(x, y)λ+H(x, y)}§ 7.}
\Head{The Function \(F(x,\penalty300  y)\lambda^2+2G(x,\penalty300  y)\lambda+H(x,\penalty300  y)\).}
I denote the invariants and covariants of the biquadratic function
\[\bar{F}(x, y) = f(x, y, \lambda) = F(x, y)\lambda^2+2G(x, y)\lambda+H(x, y)\tag{1.}\]
\NFolio{F37}{152}by \(\bar{s}\), \(\bar{t}\), \(\bar{G}\), \(\bar{H}\), and so on. Then by the results of \Go{en-F37-s1}{§ 1}, if we set \(\varrho = \varrho(\lambda) = R_2(\lambda)\), we have
\[\bar{R}(x) = \varrho R(x), \quad \bar{R}_1(y) = \varrho R_1(y), \quad \bar{Q}_\alpha(x) = \varrho Q_\alpha(x), \tag{2.}\]
where \(Q_1\), \(Q_2\), \(Q_3\) are the quadratic covariants of \(R\), and\FA{q-F37-7-3}
\[\bar{g}_2 = \varrho^2g_2, \quad \bar{g}_3 = \varrho^3g_3, \quad \bar{e}_\alpha = \varrho e_\alpha. \tag{3.}\]
Since the coefficient of \(\lambda^2\) in \(\bar{F}\) is \(F\), the invariant \(\bar{s}\) is a function of degree four in \(\lambda\) in which the coefficient of \(\lambda^4\) is \(s\). If \(\lambda = c_\alpha\), then \(\bar{F}(x, y)\) is the square of a bilinear function \(pxy+p'x+p''y+p'''\). If its determinant is \(2n = pp'''-p'p''\), then by \Go{en-q-F37-1-11}{(11.)} of \Go{en-F37-s1}{§ 1}, \(n = -\frac{1}{4}\varrho'(c_\alpha)\), and hence by \Go{en-q-F37-4-3}{(3.)} of \Go{en-F37-s4}{§ 4}, \(\bar{s} = (\frac{1}{4}\varrho'(c_\alpha))^2\). But the five values at \(\lambda = c_\alpha\) and \(\infty\) completely determine the function of degree four \(\bar{s}\). Now by \Go{en-q-F37-5-9}{(9.)} of \Go{en-F37-s5}{§ 5} the \emph{Hessian} covariant of \(\varrho(\lambda)\),
\[\sigma(\lambda) = s\lambda^4-2t\lambda^3+(3s^2-u)\lambda^2-2st\lambda+su+t^2,\tag{4.}\]
has the very same properties, and therefore\FA{q-F37-7-5}
\[\bar{s} = \sigma(\lambda). \tag{5.}\]
If further \(\tau(\lambda) = T_2(\lambda)\), then
\[\tau^2 = 4\sigma^3-g_2\sigma\varrho^2-g_3\varrho^3, \quad \bar{t}^2 = 4\bar{s}^3-\bar{g}_2\bar{s}-\bar{g}_3,\]
and hence\FA{q-F37-7-6}
\[\bar{t} = \tau(\lambda). \tag{6.}\]
The sign follows from the fact that the coefficient of \(\lambda^6\) in \(\tau(\lambda)\) must be \(t\). Since \(u = g_2-3s^2\), we have \(\bar{u} = g_2\varrho^2-3\sigma^2\), and so \(\bar{\varrho}(z)\) is the typical form of \(\varrho(z)\). We reach the same result by considering the roots of the equation \(\varrho(z) = 0\),\FA{q-F37-7-7}
\[c = \sum\sqrt{s-e_\alpha}, \tag{7.}\]
where the square roots are to be taken so that
\[\Pi\sqrt{s-e_\alpha} = -\frac{1}{2}t.\tag{8.}\]
By \Go{en-q-F37-7-3}{(3.)} and \Go{en-q-F37-7-5}{(5.)}, therefore, the roots of the equation \(\bar{\varrho}(z) = 0\) are
\[\bar{c} = \sum\limits_{\alpha}\sqrt{\sigma(\lambda)-e_\alpha\varrho(\lambda)}.\]
Thus by \Go{en-q-F37-5-48}{(48.)} of \Go{en-F37-s5}{§ 5},\FA{q-F37-7-9}
\[\bar{c}_\alpha = \frac{\varrho(\lambda)}{\lambda-c_\alpha}-\frac{1}{4}\varrho'(\lambda) = \frac{\varrho_{31}(\lambda, c_\alpha)}{\lambda-c_\alpha} = c_\alpha\lambda^2+(c_\alpha^2-3s)\lambda+c_\alpha^3-6c_\alpha s+3t\tag{9.}\]
\NFolio{F37}{153}is a rational function of \(\lambda\), with
\[\bar{c}_\alpha-\bar{c}_\beta = (c_\alpha-c_\beta)(\lambda-c_\gamma)(\lambda-c_\delta);\tag{10.}\]
and by \Go{en-q-F37-5-51}{(51.)} and \Go{en-q-F37-5-52}{(52.)} of \Go{en-F37-s5}{§ 5},\FA{q-F37-7-11}
\[(\lambda-z)^4\bar{\varrho}\left(\frac{\varrho_{31}(\lambda, z)}{\lambda-z}\right) = \varrho(\lambda)^3\varrho(z),\tag{11.}\]
and conversely
\[\left(z+\frac{1}{4}\frac{\partial\varrho(\lambda)}{\partial\lambda}\right)^4\varrho\left(\frac{\lambda z-\frac{1}{4}\frac{\partial\varrho(\lambda)}{\partial\lambda_1}}{z+\frac{1}{4}\frac{\partial\varrho(\lambda)}{\partial\lambda}}\right) = \varrho(\lambda)\bar{\varrho}(z). \tag{12.}\]
If we set \(\bar{z} = \frac{\varrho(\lambda)}{\lambda-z}-\frac{1}{4}\varrho'(\lambda)\), then the value \(z = c_\alpha\) corresponds to the value \(\bar{z} = \bar{c}_\alpha\). So differentiating the equation \((\lambda-z)^4\bar{\varrho}(\bar{z}) = \varrho(\lambda)^3\varrho(z)\) with respect to \(z\) and then setting \(z = c_\alpha\) gives
\[(\lambda-c_\alpha)^2\bar{\varrho}'(\bar{c}_\alpha) = \varrho(\lambda)^2\varrho'(c_\alpha).\]
Just as the unimodular substitution \(f_\alpha(x, y) = 0\) transforms the function \(R\) into \(R_1\), the substitution \(\bar{f}_\alpha(x, y) = 0\) transforms \(\bar{R} = \varrho R\) into \(\bar{R}_1 = \varrho R_1\). Since a (general) function of degree four can be transformed into an equivalent one in only four ways, it follows that \(\bar{f}_\alpha(x,\penalty300  y) = kf_\beta(x,\penalty300  y)\). Setting \(\lambda = \infty\) (or \(\lambda_1 = 0\)) gives \(\beta = \alpha\). Comparing the determinants of the two functions, we find by \Go{en-q-F37-1-24}{(24.)} of \Go{en-F37-s1}{§ 1} that \(\bar{\varrho}'(\bar{c}_\alpha) = k^2\varrho'(c_\alpha)\), and hence
\[\bar{f}_\alpha(x, y) = \frac{\varrho(\lambda)}{\lambda-c_\alpha}f_\alpha(x, y). \tag{13.}\]
The polynomial of degree two in the variable \(z\),
\[(\lambda-z)^2\bar{f}\left(x, y, \frac{\varrho_{31}(\lambda, z)}{\lambda-z}\right),\]
becomes, at \(z = c_\alpha\),
\[(\lambda-c_\alpha)^2\bar{f}(x, y, \bar{c}_\alpha) = 2(\lambda-c_\alpha)^2\bar{f}_\alpha(x, y)^2 = 2\varrho^2f_\alpha(x, y)^2.\]
But the function \(\varrho^2f(x,\penalty300  y,\penalty300  z)\) has the same property, which (more than) determines it; therefore
\[(\lambda-z)^2\bar{f}\left(x, y, \frac{\varrho_{31}(\lambda, z)}{\lambda-z}\right) = \varrho(\lambda)^2f(x, y, z), \tag{14.}\]
or, solving the equation \(\bar{z} = \frac{\varrho_{31}(\lambda, z)}{\lambda-z}\) for \(z\),
\[\bar{f}(x, y, z) = F\left(\lambda z-\frac{1}{4}\frac{\partial\varrho}{\partial\lambda_1}\right)^2+2G\left(\lambda z-\frac{1}{4}\frac{\partial\varrho}{\partial\lambda_1}\right)\left(z+\frac{1}{4}\frac{\partial\varrho}{\partial\lambda}\right)+H\left(z+\frac{1}{4}\frac{\partial\varrho}{\partial\lambda}\right)^2,\tag{15.}\]
\NFolio{F37}{154}and hence\FA{q-F37-7-16}
\[\bar{G} = \frac{1}{8}\left(\frac{\partial\varrho}{\partial\lambda}\frac{\partial\bar{F}}{\partial\lambda_1}-\frac{\partial\varrho}{\partial\lambda_1}\frac{\partial\bar{F}}{\partial\lambda}\right) = (3s\lambda^3-3t\lambda^2-u\lambda)F+(\lambda^4-2t\lambda-u)G+(\lambda^3-3s\lambda+t)H\tag{16.}\]
and
\[\bar{H} = \frac{1}{16}\left(F\left(\frac{\partial\varrho}{\partial\lambda_1}\right)^2-2G\frac{\partial\varrho}{\partial\lambda_1}\frac{\partial\varrho}{\partial\lambda}+H\left(\frac{\partial\varrho}{\partial\lambda}\right)^2\right), \tag{17.}\]
so that
\[\bar{H}-\sigma\bar{F} = \frac{1}{12}\varrho\left(F\frac{\partial^2\varrho}{\partial\lambda_1^2}-2G\frac{\partial^2\varrho}{\partial\lambda_1\partial\lambda}+H\frac{\partial^2\varrho}{\partial\lambda^2}\right)\tag{18.}\]
and
\[\bar{F}(\sigma^2-\frac{1}{6}g_2\varrho^2)+\bar{G}\tau+\bar{H}\sigma = \frac{1}{12}\varrho^2\left(F\frac{\partial^2\sigma}{\partial\lambda_1^2}-2G\frac{\partial^2\sigma}{\partial\lambda_1\partial\lambda}+H\frac{\partial^2\sigma}{\partial\lambda^2}\right). \tag{19.}\]
Substituting the above expressions into the equation
\[\bar{G}^2-\bar{F}\bar{H} = \varrho^2(G^2-FH),\]
which follows from formula \Go{en-q-F37-1-17}{(17.)} of \Go{en-F37-s1}{§ 1}, gives a well-known identity.

Of the many consequences we can draw from these formulas, I mention only one here: if \(F(x, y)\) and \(G(x, y)\) are any two biquadratic functions, then\FA{q-F37-7-20}
\[\left\{\begin{gathered}(F, G) = (G, F)\\ = \frac{1}{16}\left(\frac{\partial^2F}{\partial x\partial y_1}\frac{\partial^2G}{\partial x_1\partial y}+\frac{\partial^2F}{\partial x_1\partial y}\frac{\partial^2G}{\partial x\partial y_1}-\frac{\partial^2F}{\partial x\partial y}\frac{\partial^2G}{\partial x_1\partial y_1}-\frac{\partial^2F}{\partial x_1\partial y_1}\frac{\partial^2G}{\partial x\partial y}\right)\end{gathered}\right. \tag{20.}\]
is a simultaneous covariant of the two. Now since by \Go{en-q-F37-2-15}{(15.)} of \Go{en-F37-s2}{§ 2},\FA{q-F37-7-21}
\[(F, F) = 2G,\tag{21.}\]
we also have \((\bar{F}, \bar{F}) = 2\bar{G}\), and comparing the coefficients of \(\lambda^3\) gives\FA{q-F37-7-22}
\[2(F, G) = H+3sF. \tag{22.}\]

\Head{\SecMark{F37-s8}{§ 8. Determining F(x, y) from R and R1}§ 8. Determining \(F(x, y)\) from \(R\) and \(R_1\).}
We now set ourselves the problem of finding a biquadratic function \(F(x, y)\) whose determinants with respect to \(x\) and \(y\) are two given functions \(R_1(y)\) and \(R(x)\), which I assume at first have no square divisors.

We saw in \Go{en-F37-s1}{§ 1} that the bilinear function defined by the equation
\[f(x, y, c) = 2f(x, y)^2\]
\NFolio{F37}{155}satisfies the equations \(f(a_\alpha, b_\alpha) = 0\). Setting
\[\varkappa f(x, y) = \lambda(x-a)(y-b)+\mu(y-b)+\nu(x-a),\]
and eliminating the quantity \(\lambda\) from the equations \(f(a_1, b_1) = 0\) and \(f(a_2, b_2) = 0\) gives
\[\mu R'_1(b)p(a_1-a_2)(a_3-a)+\nu R'(a)q(b_1-b_2)(b_3-b) = 0,\]
where \(p\) and \(q\) are the coefficients of \(x^4\) and \(y^4\) in \(R\) and \(R_1\). But from the equality of the invariants and of the cross ratios it follows by \Go{en-q-F37-5-14}{(14.)} of \Go{en-F37-s5}{§ 5} that \(p(a_1-a_2)(a_3-a) = q(b_1-b_2)(b_3-b)\). Hence
\[\varkappa f(x, y) = \lambda(x-a)(y-b)+R'(a)(y-b)-R'_1(b)(x-a).\]
By equation \Go{en-q-F37-1-11}{(11.)} of \Go{en-F37-s1}{§ 1},
\[\varkappa^2 = -\frac{4R'(a)R'_1(b)}{R'_2(c)},\]
and consequently
\[f(x, b, c) = -\frac{R'_1(b)R'_2(c)}{2R'(a)}(x-a)^2.\]
This gives the values \(f(a_\alpha,\penalty300  b,\penalty300  c)\), and similarly all the values \(f(a_\alpha,\penalty300  b_\beta,\penalty300  c_\gamma)\). If \(a\), \(b\), \(c\) is any one of the 16 triples \Go{en-q-F37-1-21}{(21.)} of \Go{en-F37-s1}{§ 1} for which \(f(a,\penalty300  b,\penalty300  c) = 0\), we conclude that\FA{q-F37-8-1}
\[\left\{\begin{gathered}f(x, b, c) = -\frac{R'_1(b)R'_2(c)}{2R'(a)}(x-a)^2, \quad f(a, y, c) = -\frac{R'_2(c)R'(a)}{2R'_1(b)}(y-b)^2,\\ f(a, b, z) = -\frac{R'(a)R'_1(b)}{2R'_2(c)}(z-c)^2.\end{gathered}\right. \tag{1.}\]
Although these equations are entirely sufficient for the investigation that follows, I still want to determine the coefficient \(\lambda\) in \(f(x, y)\). From the equation \(f(a_\alpha, b_\alpha) = 0\) it follows that \(\lambda = \frac{R'(a)}{a-a_\alpha}-\frac{R'_1(b)}{b-b_\alpha}\) \((\alpha = 1,\penalty300  2,\penalty300  3)\). Adding these three equations and bearing in mind that \(\sum\frac{1}{a-a_\alpha} = \frac{R''(a)}{2R'(a)}\), we find \(6\lambda = R''(a)-R''_1(b)\) and hence
\[\left\{\begin{gathered}f(x, y, c) =\\ -\frac{R'_2(c)}{2R'(a)R'_1(b)}[\frac{1}{6}(R''(a)-R''_1(b))(x-a)(y-b)+R'(a)(y-b)-R'_1(b)(x-a)]^2,\end{gathered}\right. \tag{2.}\]
in agreement with formula \Go{en-q-F37-5-41}{(41.)} of \Go{en-F37-s5}{§ 5}. Here \(a\), \(b\), \(c\) is any one of the 16 triples for which \(f(a,\penalty300  b,\penalty300  c) = 0\), and analogous formulas can be found for \(f(a,\penalty300  y,\penalty300  z)\) and \(f(x,\penalty300  b,\penalty300  z)\).

From these equations we can construct expressions \NFolio{F37}{156}for \(F(x, y)\) and \(f(x,\penalty300  y,\penalty300  z)\) in many ways. By \emph{Euler}'s formulas,
\[F(x, y) = \sum\frac{(c_\varkappa-r)f(x, y, c_\varkappa)}{\varrho'(c_\varkappa)},\]
where \(r\) is an arbitrary constant; hence, since \(f(a_\varkappa,\penalty300  b,\penalty300  c_\varkappa) = 0\),\FA{q-F37-8-3}
\[\left\{\begin{gathered}-2R'_1(b)F(x, y) =\\ \sum\limits_{\varkappa}{}_0^3\frac{c_\varkappa-r}{R'(a_\varkappa)}[\frac{1}{6}(R''(a_\varkappa)-R''_1(b))(x-a_\varkappa)(y-b)+R'(a_\varkappa)(y-b)-R'_1(b)(x-a_\varkappa)]^2.\end{gathered}\right. \tag{3.}\]
Setting \(r = c\) expresses \(F\) as a sum of three squares of bilinear forms. By the third formula in \Go{en-q-F37-8-1}{(1.)}, for any two roots \(a\) and \(b\) of the equations \(R = 0\) and \(R_1 = 0\), we have
\[F(a, b) = -\frac{R'(a)R'_1(b)}{2\varrho'(c)}; \tag{4.}\]
hence by partial fraction decomposition,\FA{q-F37-8-5}
\[\frac{-2F(x, y)}{R(x)R_1(y)} = \sum\limits_{\varkappa}{}_0^3\frac{W_\varkappa}{\varrho'(c_\varkappa)}, \tag{5.}\]
where
\[\begin{gathered}W = \sum\frac{1}{(x-a_\varkappa)(y-b_\varkappa)},\\ W_\gamma = \frac{1}{(x-a)(y-b_\gamma)}+\frac{1}{(x-a_\gamma)(y-b)}+\frac{1}{(x-a_\alpha)(y-b_\beta)}+\frac{1}{(x-a_\beta)(y-b_\alpha)}.\end{gathered}\]
Similarly, more generally,
\[\frac{-2f(x, y, z)}{R(x)R_1(y)} = \sum\frac{W_\varkappa(z-c_\varkappa)^2}{\varrho'(c_\varkappa)}. \tag{6.}\]
Now to find a biquadratic function \(F(x, y)\) with determinants \(R_1(y)\) and \(R(x)\) with respect to \(x\) and \(y\), first of all each of the two functions \(R\) and \(R_1\) determines the invariants \(g_2\) and \(g_3\). If we choose \(s\) arbitrarily, equations \Go{en-q-F37-1-19}{(19.)} of \Go{en-F37-s1}{§ 1} give \(t^2\) and \(u\). If we also choose the sign of \(t\) arbitrarily, the function \(\varrho(z)\) is determined. Now label the roots of the equation \(\varrho = 0\) as \(c\), \(c_1\), \(c_2\), \(c_3\) in such an order that their cross ratio equals that of the roots \(a\), \(a_1\), \(a_2\), \(a_3\), which can be done in four ways. Then formula \Go{en-q-F37-8-3}{(3.)} or \Go{en-q-F37-8-5}{(5.)} gives the desired function \(F(x, y)\). Thus the problem admits infinitely many solutions, but once \(s\) and \(t\) are given, only four.

But we can also derive the general solution \(\bar{F}(x, y)\) from a particular solution \(F(x, y)\), say one for which \(t = 0\). \NFolio{F37}{157}For if we form the function \(f(x,\penalty300  y,\penalty300  z)\) belonging to \(F(x, y)\), then clearly\FA{q-F37-8-7}
\[\bar{F}(x, y) = \frac{f(x, y, \lambda)}{\sqrt{\varrho(\lambda)}}\tag{7.}\]
also satisfies the conditions of the problem and, by \Go{en-q-F37-7-5}{(5.)} of \Go{en-F37-s7}{§ 7}, has the quadratic invariant \(\bar{s} = \frac{\sigma(\lambda)}{\varrho(\lambda)}\). We can therefore determine \(\lambda\), in fact in four ways, so that \(\bar{s}\) has a prescribed value, and then choose the sign of \(\sqrt{\varrho(\lambda)}\) so that \(\bar{t}\) has a prescribed sign. Thus formula \Go{en-q-F37-8-7}{(7.)} also gives \emph{all} the solutions of the problem.

If \(\nu\) is one of the indices 0, 1, 2, 3, and \(\alpha_\nu\), \(\beta_\nu\), \(\gamma_\nu\) are three of these numbers, either all distinct from \(\nu\) and from one another, or with one equal to \(\nu\) and the other two equal to each other, then to each of the four indices \(\nu\) there correspond 16 triples \(\alpha_\nu\), \(\beta_\nu\), \(\gamma_\nu\). Then by \Go{en-q-F37-1-21}{(21.)} of \Go{en-F37-s1}{§ 1}, \(f(a_{\alpha_0},\penalty300  b_{\beta_0},\penalty300  c_{\gamma_0}) = 0\), and when \(\nu\) is nonzero, by \Go{en-q-F37-5-15}{(15.)} of \Go{en-F37-s5}{§ 5} and \Go{en-q-F37-8-1}{(1.)},
\[f(a_{\alpha_\nu}, b_{\beta_\nu}, c_{\gamma_\nu}) = \frac{m_\nu}{32} R'(a_{\alpha_\nu}) R'_1(b_{\beta_\nu}) R'_2(c_{\gamma_\nu}). \tag{8.}\]
Partial fraction decomposition therefore gives
\[\frac{32 f(x, y, z)}{R(x) R_1(y) R_2(z)} = \sum\limits_{\nu}{}_1^3 m_\nu \left( \sum \frac{1}{(x - a_{\alpha_\nu})(y - b_{\beta_\nu})(z - c_{\gamma_\nu})} \right). \tag{9.}\]

\Head{\SecMark{F37-s9}{§ 9. Second Method}§ 9.}
\Head{Second Method.}
I will now solve the problem we have just considered in another way, which at the same time gives a new proof that the invariants of \(R\) and \(R_1\) agree. If the discriminant of the function \(R(x)\) does not vanish, then by \Go{en-q-F37-5-24}{(24.)} of \Go{en-F37-s5}{§ 5} its three quadratic covariants \(X_1\), \(X_2\), \(X_3\) are linearly independent, so any quadratic function of \(x\) can be put in the form \(\sum C_\alpha X_\alpha\). Thus if \(Y_1\), \(Y_2\), \(Y_3\) are the quadratic covariants of \(R_1(y)\), we can set
\[F(x, y) = \sum c_{\alpha\beta} \sqrt{m_\alpha} \sqrt{m'_\beta} X_\alpha Y_\beta,\]
where \(m'_\alpha\) has the same meaning for \(R_1\) as \(m_\alpha\) has for \(R\). By equation \Go{en-q-F37-5-16}{(16.)} of \Go{en-F37-s5}{§ 5}, then,
\[R = \sum\limits_{\beta} (\sum\limits_{\alpha} c_{\alpha\beta} \sqrt{m_\alpha} X_\alpha)^2.\]
\NFolio{F37}{158}But by \Go{en-q-F37-5-10}{(10.)} of \Go{en-F37-s5}{§ 5},
\[R = -\sum m_\alpha e_\alpha X_\alpha^2,\]
and the three functions \(X_\alpha\) are related by the quadratic equation \(\sum m_\alpha X_\alpha^2 = 0\) and by no second one, since otherwise these functions would differ from one another only by constant factors. Hence we have an identity of the form
\[\sum\limits_{\lambda} (\sum\limits_{\alpha} c_{\alpha\lambda} x_\alpha)^2 = -\sum e_\alpha x_\alpha^2 + s \sum x_\alpha^2,\]
where \(s\) is a constant and \(x_1\), \(x_2\), \(x_3\) are independent variables, or
\[\sum\limits_{\lambda} c_{\alpha\lambda}^2 = s - e_\alpha, \quad \sum\limits_{\lambda} c_{\alpha\lambda} c_{\beta\lambda} = 0.\]
In the same way, the condition that the determinant of \(F\) with respect to \(x\) be \(R_1\) gives
\[\sum\limits_{\varkappa} c_{\varkappa\alpha}^2 = s' - e'_\alpha, \quad \sum\limits_{\varkappa} c_{\varkappa\alpha} c_{\varkappa\beta} = 0.\]
It follows first that \(\sum\limits_{\varkappa, \lambda} c_{\varkappa\lambda}^2 = 3s = 3s'\), and further that
\[\sum\limits_{\varkappa, \lambda} c_{\varkappa\beta} c_{\alpha\lambda} c_{\varkappa\lambda} = \sum\limits_{\varkappa} c_{\varkappa\beta} (\sum\limits_{\lambda} c_{\alpha\lambda} c_{\varkappa\lambda}) = c_{\alpha\beta}(s - e_\alpha) = \sum\limits_{\lambda} c_{\alpha\lambda} (\sum\limits_{\varkappa} c_{\varkappa\beta} c_{\varkappa\lambda}) = c_{\alpha\beta}(s - e'_\beta),\]
and hence \((e_\alpha - e'_\beta) c_{\alpha\beta} = 0\), so either \(e_\alpha = e'_\beta\) or \(c_{\alpha\beta} = 0\). If \(e_1 = e'_1\), then \(e_2 - e'_1\), \(e_3 - e'_1\), \(e_1 - e'_2\), \(e_1 - e'_3\) are nonzero. Thus in each row and column of the determinant \(|c_{\alpha\beta}|\) at most one element can be nonzero. By labeling the roots of the characteristic equation of \(R(x)\) in a suitable order as \(e_1\), \(e_2\), \(e_3\), we can arrange that \(c_{\alpha\beta} = 0\) whenever \(\alpha\) differs from \(\beta\). The equations we have derived then reduce to \(c_{\alpha\alpha}^2 = s - e_\alpha = s - e'_\alpha\). Thus \(e_\alpha = e'_\alpha\), and \(R\) and \(R_1\) have the same invariants. Further,\FA{q-F37-9-1}
\[F(x, y) = \sum\limits_{\alpha}{}_1^3 m_\alpha \sqrt{s - e_\alpha} X_\alpha Y_\alpha, \tag{1.}\]
and this function does indeed have the determinants \(R_1\) and \(R\) with respect to \(x\) and \(y\), whatever the value of \(s\) and the signs of the roots \(\sqrt{s - e_\alpha}\).

If\FA{q-F37-9-2}
\[F(x, y) = \sum m_\alpha q_\alpha X_\alpha Y_\alpha\tag{2.}\]
and\FA{q-F37-9-3}
\[F'(x, y) = \sum m_\alpha q'_\alpha X_\alpha Y_\alpha\tag{3.}\]
are two biquadratic forms, then the biquadratic covariant defined \NFolio{F37}{159}in \Go{en-F37-s7}{§ 7} \Go{en-q-F37-7-20}{(20.)} is
\[16(F, F') = -m_2 m_3 (q_2 q'_3 + q_3 q'_2) \frac{\partial(X_2, X_3)}{\partial(x, x_1)} \frac{\partial(Y_2, Y_3)}{\partial(y, y_1)} + \cdots,\]
and so by \Go{en-q-F37-5-25}{(25.)} of \Go{en-F37-s5}{§ 5},\FA{q-F37-9-4}
\[(F, F') = m_1(q_2 q'_3 + q_3 q'_2) X_1 Y_1 + m_2(q_3 q'_1 + q_1 q'_3) X_2 Y_2 + m_3(q_1 q'_2 + q_2 q'_1) X_3 Y_3. \tag{4.}\]
Applying formulas \Go{en-q-F37-7-21}{(21.)} and \Go{en-q-F37-7-22}{(22.)} of \Go{en-F37-s7}{§ 7} to function \Go{en-q-F37-9-2}{(2.)}, we find\FA{q-F37-9-5}
\[G(x, y) = m_1 q_2 q_3 X_1 Y_1 + m_2 q_3 q_1 X_2 Y_2 + m_3 q_1 q_2 X_3 Y_3\tag{5.}\]
and
\[H(x, y) = m_1 q_1 (2q_2^2 + 2q_3^2 - 3s) X_1 Y_1 + \cdots.\]
If for certain values of \(q_1\), \(q_2\), \(q_3\) the function \(F\) is the square of a bilinear function, there is a constant \(n\) for which equations \Go{en-q-F37-4-4}{(4.)} of \Go{en-F37-s4}{§ 4} hold, so that
\[q_2 q_3 = -n q_1, \quad q_3 q_1 = -n q_2, \quad q_1 q_2 = -n q_3.\]
Now \(n\) cannot be zero. For otherwise two of the quantities \(q_\alpha\) would vanish, we would have \(F = m_\gamma q_\gamma X_\gamma Y_\gamma\), and hence \(X_\gamma\) and \(Y_\gamma\) would be squares. Thus \(q_1 = \pm q_2 = \pm q_3\) must hold. If \(q_1\), \(q_2\), \(q_3\) are again arbitrary quantities and \(f(x,\penalty300  y,\penalty300  z) = F z^2 + 2 G z + H\) is a square, then \(z\) must satisfy two equations, one of which is
\[z^2 q_1 + 2 z q_2 q_3 + q_1 (2q_2^2 + 2q_3^2 - 3s) = \pm (z^2 q_2 + 2 z q_3 q_1 + q_2 (2q_3^2 + 2q_1^2 - 3s)),\]
or
\[(z^2 - 3s + 2q_3^2)^2 - 4(q_3 z + q_1 q_2)^2 = 0,\]
or
\[z^4 - 6 s z^2 - 8 q_1 q_2 q_3 z + 9 s^2 + 4 q_3^4 - 4 q_1^2 q_2^2 - 12 q_3^2 s = 0.\]
But since there really are four values of \(z\) for which \(f\) becomes a square, the other equation is identical to this one, so that
\[4 q_3^4 - 4 q_1^2 q_2^2 - 12 q_3^2 s = 4 q_2^4 - 4 q_1^2 q_3^2 - 12 q_2^2 s.\]
From this relation, and by comparing the equation just derived with \(\varrho(z)\), we find\FA{q-F37-9-6}
\[3s = q_1^2 + q_2^2 + q_3^2, \quad t = -2 q_1 q_2 q_3, \quad u = q_1^4 + q_2^4 + q_3^4 - 2 q_2^2 q_3^2 - 2 q_3^2 q_1^2 - 2 q_1^2 q_2^2,\tag{6.}\]
and consequently\FA{q-F37-9-7}
\[H(x, y) = m_1 q_1 (q_2^2 + q_3^2 - q_1^2) X_1 Y_1 + \cdots\tag{7.}\]
\NFolio{F37}{160}and
\[\left\{ \begin{aligned} \varrho(z) &= \begin{vmatrix} -z & q_1 & q_2 & q_3 \\ q_1 & -z & q_3 & q_2 \\ q_2 & q_3 & -z & q_1 \\ q_3 & q_2 & q_1 & -z \end{vmatrix} \\ &= (z - q_1 - q_2 - q_3)(z - q_1 + q_2 + q_3)(z + q_1 - q_2 + q_3)(z + q_1 + q_2 - q_3). \end{aligned} \right. \tag{8.}\]
Regarding \(q_1\), \(q_2\), \(q_3\) as variables, we can combine equations \Go{en-q-F37-9-2}{(2.)}, \Go{en-q-F37-9-5}{(5.)}, and \Go{en-q-F37-9-7}{(7.)} as follows:
\[-4 f(x, y, z) = \sum m_\alpha \frac{\partial \varrho(z)}{\partial q_\alpha} X_\alpha Y_\alpha.\tag{9.}\]

Returning now to the biquadratic function \Go{en-q-F37-9-1}{(1.)}, we see from \Go{en-q-F37-9-6}{(6.)} that the arbitrary constant \(s\) entering it is its quadratic invariant and that
\[t = -2 \Pi \sqrt{s - e_\alpha}\tag{10.}\]
is its cubic invariant. If we give the square roots \(\sqrt{s - e_\alpha}\) all the signs compatible with this relation, formula \Go{en-q-F37-9-1}{(1.)} gives the four functions \(F\) with the prescribed covariants \(R\) and \(R_1\) and invariants \(s\) and \(t\). Since one of the linear substitutions transforming \(R\) into itself takes the covariants \(X_\alpha\), \(X_\beta\), \(X_\gamma\) into \(X_\alpha\), \(-X_\beta\), \(-X_\gamma\), these four functions \(F\) are equivalent to one another. If expression \Go{en-q-F37-9-1}{(1.)} is one of them, then one of the other three is
\[m_\alpha \sqrt{s - e_\alpha} X_\alpha Y_\alpha - m_\beta \sqrt{s - e_\beta} X_\beta Y_\beta - m_\gamma \sqrt{s - e_\gamma} X_\gamma Y_\gamma = 2 m_\alpha \sqrt{s - e_\alpha} X_\alpha Y_\alpha - F.\]
But solving equations \Go{en-q-F37-9-2}{(2.)}, \Go{en-q-F37-9-5}{(5.)}, and \Go{en-q-F37-9-7}{(7.)} when \(q_\alpha = \sqrt{s - e_\alpha}\) gives\FA{q-F37-9-11}
\[-2 X_\alpha Y_\alpha = \sqrt{s - e_\alpha} (s + 2 e_\alpha) F + \frac{t}{\sqrt{s - e_\alpha}} G + \sqrt{s - e_\alpha} H. \tag{11.}\]
Thus the expression we found equals
\[-\frac{m_\alpha}{4(s - e_\alpha)} (F t^2 + 4 G t (s - e_\alpha) + 4 H (s - e_\alpha)^2). \tag{12.}\]
These three forms also belong, then, to the pencil \(F \lambda^2 + 2 G \lambda \lambda_1 + H \lambda_1^2\), as do all biquadratic forms with the covariants \(R\) and \(R_1\), as we noted in the preceding section.

If in formula \Go{en-q-F37-9-11}{(11.)} we set \(X_\alpha = \sqrt{S - e_\alpha R}\), \(Y_\alpha = \sqrt{S_1 - e_\alpha R_1}\), then square it and reduce it using \NFolio{F37}{161}the equation
\[4e^3-g_2e-g_3=0,\]
comparing coefficients gives\FA{q-F37-9-13}
\[\left\{\begin{aligned}4sSS_1&=(s^2F+tG+sH)^2+g_3(G^2-sF^2),\\4s(RS_1+SR_1)&=s(H-sF)^2-(tF+2sG)^2-g_3F^2.\end{aligned}\right.\tag{13.}\]
The same equation also lets us express \(TT_1\) as a cubic function of \(F\), \(G\), and \(H\). Finally, it follows from equation \Go{en-q-F37-9-1}{(1.)} that \(F(x,y)\) is transformed into itself by the unimodular substitutions \(X_\alpha(x,x')=0\), \(Y_\alpha(y,y')=0\).

\Head{\SecMark{F37-s10}{§ 10. Applications}§ 10.}
\Head{Applications.}
The problem just considered is part of the more general one of finding a triquadratic function \(f(x,\penalty300 y,\penalty300 z)\) whose determinants with respect to \(x\), \(y\), \(z\) are \(R_1R_2\), \(R_2R\), \(RR_1\), where \(R(x)\), \(R_1(y)\), \(R_2(z)\) are given functions of degree four with the same invariants. If their common discriminant is nonzero, then, as we have just shown, we must have \(\frac{f}{\sqrt{R_2(z)}}=\sum m_\alpha\sqrt{Z-e_\alpha}X_\alpha Y_\alpha\), where \(Z\) is a function of \(z\), and likewise \(\frac{f}{\sqrt{R_1(y)}}=\sum m_\alpha\sqrt{Y-e_\alpha}X_\alpha Z_\alpha\), where \(Z_1\), \(Z_2\), \(Z_3\) are the quadratic covariants of \(R_2\). Since there is no linear relation among the functions \(X_\alpha\), it follows that \(\sqrt{R_2(z)(Z-e_\alpha)}Y_\alpha=\sqrt{R_1(y)(Y-e_\alpha)}Z_\alpha\). Thus \(\sqrt{R_2(z)(Z-e_\alpha)}=\varepsilon_\alpha Z_\alpha\), where \(\varepsilon_\alpha\) is a constant, and hence\FA{q-F37-10-1}
\[f(x,y,z)=\sum\varepsilon_\alpha m_\alpha X_\alpha Y_\alpha Z_\alpha.\tag{1.}\]
The determinant of this function with respect to \(z\) is
\[R(x)R_1(y)=\sum\varepsilon_\alpha^2m_\alpha X_\alpha^2Y_\alpha^2=\sum\varepsilon_\alpha^2m_\alpha(S(x)-e_\alpha R(x))(S_1(y)-e_\alpha R_1(y)).\]
But since \(S\) and \(R\) do not differ by just a constant factor, nor do \(S_1\) and \(R_1\), we have
\[\sum m_\alpha\varepsilon_\alpha^2=0,\quad\sum m_\alpha e_\alpha\varepsilon_\alpha^2=0,\quad\sum m_\alpha e_\alpha^2\varepsilon_\alpha^2=1,\]
and hence \(\varepsilon_\alpha^2=1\). Consequently expression \Go{en-q-F37-10-1}{(1.)} gives eight functions, all of which do indeed satisfy the conditions of the problem. Regarding \(z\) as constant, we find by \Go{en-q-F37-9-6}{(6.)} of \Go{en-F37-s9}{§ 9} that the invariant \(\bar{t}\) of the biquadratic function \(f(x,\penalty300 y,\penalty300 z)\) is \(-2\Pi(\varepsilon_\alpha Z_\alpha)=T_2(z)\Pi\varepsilon_\alpha\). So if we want \(\bar{t}=T_2(z)\), we must have\FA{q-F37-10-2}
\[\varepsilon_1\varepsilon_2\varepsilon_3=1,\quad\varepsilon_\alpha^2=1,\tag{2.}\]
\NFolio{F37}{162}and there are only four functions satisfying the problem. In defining the signs of the quadratic covariants in \Go{en-q-F37-5-10}{(10.)} of \Go{en-F37-s5}{§ 5}, I singled out a particular root of the equation \(R=0\). If \(a\), \(b\), \(c\) are these distinguished roots for the functions \(R\), \(R_1\), \(R_2\), then
\[64f(a,b,c)=R'(a)R_1'(b)R_2'(c)\sum\varepsilon_\alpha m_\alpha.\]
If \(f(x,\penalty300 y,\penalty300 z)\) is the function \Go{en-q-F37-1-15}{(15.)} of \Go{en-F37-s1}{§ 1}, then \(f(a,\penalty300 b,\penalty300 c)=0\), and hence
\[\varepsilon_1=\varepsilon_2=\varepsilon_3=1\]
and\FA{q-F37-10-3}
\[f(x,y,z)=\sum m_\alpha X_\alpha Y_\alpha Z_\alpha.\tag{3.}\]
I will now put this formula to a number of uses.

By equation \Go{en-q-F37-9-4}{(4.)} of \Go{en-F37-s9}{§ 9}, if \(\lambda\) and \(\mu\) are two parameters, then
\[(f(x,y,\lambda),f(x,y,\mu))=m_1X_1Y_1(Z_2(\lambda)Z_3(\mu)+Z_3(\lambda)Z_2(\mu))+\cdots.\]
But by \Go{en-q-F37-5-18}{(18.)} of \Go{en-F37-s5}{§ 5}, \(Z_2(\lambda)Z_3(\mu)+Z_3(\lambda)Z_2(\mu)\) is the second polar of \(2Z_2(\lambda)Z_3(\lambda)\). Consequently \((f(x,\penalty300 y,\penalty300 \lambda),\penalty300 f(x,\penalty300 y,\penalty300 \mu))\) is the second polar of
\[(f(x,y,\lambda),f(x,y,\lambda))=(\bar{F},\bar{F})=2\bar{G}(x,y).\]
Thus by \Go{en-q-F37-7-16}{(16.)} of \Go{en-F37-s7}{§ 7},\FA{q-F37-10-4}
\[\left\{\begin{aligned}2\bar{\bar{G}}(x,y)=(f(x,y,\lambda),f(x,y,\mu))&=F(3s\lambda\mu(\lambda+\mu)-t(\lambda^2+\mu^2+4\lambda\mu)-u(\lambda+\mu))\\&+G(2\lambda^2\mu^2-2t(\lambda+\mu)-2u)+H(\lambda\mu(\lambda+\mu)-3s(\lambda+\mu)+2t).\end{aligned}\right.\tag{4.}\]
Comparing coefficients gives\FA{q-F37-10-5}
\[\left\{\begin{aligned}(F,F)&=2G,&(G,G)&=-tF,&(H,H)&=2tH-2uG,\\-2(G,H)&=uF+2tG+3sH,&(H,F)&=-tF,&2(F,G)&=3sF+H.\end{aligned}\right.\tag{5.}\]
If we denote the simultaneous invariant of two quadratic functions \(f\) and \(g\) of \(y\) by \(\Delta_y(f,g)\), then by \Go{en-q-F37-5-16}{(16.)} of \Go{en-F37-s5}{§ 5},
\[\Delta_y(f(x,y,\lambda),f(x,y,\mu))=\sum m_\alpha X_\alpha^2Z_\alpha(\lambda)Z_\alpha(\mu)=\sum m_\alpha(S-e_\alpha R)Z_\alpha(\lambda)Z_\alpha(\mu),\]
and hence by \Go{en-q-F37-5-20}{(20.)} and \Go{en-q-F37-5-21}{(21.)} of \Go{en-F37-s5}{§ 5},
\[\Delta_y(f(x,y,\lambda),f(x,y,\mu))=R(x)\varrho(\lambda,\mu)-2S(x)(\lambda-\mu)^2,\tag{6.}\]
where \(\varrho(\lambda,\mu)\) is the second polar of \(\varrho(\lambda)\). Comparing coefficients gives\FA{q-F37-10-7}
\[\left\{\begin{aligned}\Delta_y(F,F)&=R,&\Delta_y(G,G)&=S-sR,&\Delta_y(H,H)&=uR,\\\Delta_y(G,H)&=tR,&\Delta_y(H,F)&=-2S-sR,&\Delta_y(F,G)&=0.\end{aligned}\right.\tag{7.}\]

By \Go{en-q-F37-5-24}{(24.)} of \Go{en-F37-s5}{§ 5} the simultaneous invariant of the three quadratic forms \NFolio{F37}{163}\Go{en-q-F37-10-1}{(1.)}, \Go{en-q-F37-10-5}{(5.)}, and \Go{en-q-F37-9-7}{(7.)} of \Go{en-F37-s9}{§ 9} in \(y\) is\FA{q-F37-10-8}
\[\begin{vmatrix}\frac{\partial^2F}{\partial y^2}&\frac{\partial^2F}{\partial y\partial y_1}&\frac{\partial^2F}{\partial y_1^2}\\\frac{\partial^2G}{\partial y^2}&\frac{\partial^2G}{\partial y\partial y_1}&\frac{\partial^2G}{\partial y_1^2}\\\frac{\partial^2H}{\partial y^2}&\frac{\partial^2H}{\partial y\partial y_1}&\frac{\partial^2H}{\partial y_1^2}\end{vmatrix}=-8\begin{vmatrix}F&F_2&F_{22}\\G&G_2&G_{22}\\H&H_2&H_{22}\end{vmatrix}=16T(x).\tag{8.}\]
This gives a formula important for the applications. The function \(F(x,b)\) is a square and thus vanishes at only one value \(x=a'\), but to second order, so that \(F(a',\penalty300 b)=F_1(a',\penalty300 b)=0\). Now since \(G=F_1F_2-FF_{12}\) and \(2G_2=F_1F_{22}-F\frac{\partial F_{12}}{\partial y}\), we also have
\[G(a',b)=G_2(a',b)=0,\]
and hence by \Go{en-q-F37-10-8}{(8.)}, \(2T(a')=-H(a',\penalty300 b)F_2(a',\penalty300 b)G_{22}(a',\penalty300 b)\). But by \Go{en-q-F37-10-7}{(7.)}, \(2tR=2G_2H_2-GH_{22}-HG_{22}\), so \(2tR(a')=-H(a',\penalty300 b)G_{22}(a',\penalty300 b)\), and by \Go{en-q-F37-1-6}{(6.)} of \Go{en-F37-s1}{§ 1}, \(R(a')=F_2(a',b)^2\), which gives\FA{q-F37-10-9}
\[T(a')=tF_2(a',b)^3.\tag{9.}\]
Apart from the sign, this relation follows at once from equations \Go{en-q-F37-1-19}{(19.)} of \Go{en-F37-s1}{§ 1} and \Go{en-q-F37-5-8}{(8.)} of \Go{en-F37-s5}{§ 5} and from equation \Go{en-q-F37-3-2}{(2.)} of \Go{en-F37-s3}{§ 3}, which gives\FA{q-F37-10-10}
\[S(a')=sR(a')=sF_2(a',b)^2.\tag{10.}\]
These formulas can also be reached as follows: since \(f(a,\penalty300 b,\penalty300 z)\) vanishes to second order at \(z=c\), we have
\[F(a,b)c+G(a,b)=0.\]
Now
\[\begin{aligned}F(a,b)&=F(a',b)+2F_1(a',b)(a-a')+F_{11}(a',b)(a-a')^2,\\G(a,b)&=G(a',b)+2G_1(a',b)(a-a')+G_{11}(a',b)(a-a')^2,\end{aligned}\]
and so, since
\[2G_1=F_2F_{11}-F\frac{\partial F_{12}}{\partial x},\quad G_{11}=F_{11}F_{12}-F_1\frac{\partial F_{12}}{\partial x},\]
we have
\[F(a,b)=F_{11}(a',b)(a-a')^2,\quad G(a,b)=F_{11}(a',b)(a-a')(F_2(a',b)+F_{12}(a',b)(a-a')).\]
Consequently
\[c=\frac{F_2(a',b)}{a'-a}-F_{12}(a',b).\]
\NFolio{F37}{164}But since by \Go{en-q-F37-1-6}{(6.)} of \Go{en-F37-s1}{§ 1},
\[R(a')=F_2(a',b)^2,\quad R'(a')=4F_2(a',b)F_{12}(a',b),\]
we have
\[F_2(a',b)c=\frac{R(a')}{a'-a}-\frac{1}{4}R'(a')=\frac{R_{31}(a',a)}{a'-a}.\]
By \Go{en-q-F37-5-50}{(50.)} of \Go{en-F37-s5}{§ 5} this expression satisfies the equation
\[Z^4-6S(a')Z^2+4T(a')Z+g_2R(a')^2-3S(a')^2=0.\]
Comparing it with the equation \(\varrho(z)=0\) satisfied by \(c\) gives formulas \Go{en-q-F37-10-9}{(9.)} and \Go{en-q-F37-10-10}{(10.)}.

If we denote the quadratic invariant \(s\) of a biquadratic form \(F(x,y)\) by \([F,F]\), then, for two biquadratic forms \(F\) and \(G\), \([F+\lambda G,F+\lambda G]\) is a quadratic function of \(\lambda\), in which I denote the coefficient of \(2\lambda\) by \([F,\penalty300 G]=[G,\penalty300 F]\). By \Go{en-q-F37-9-6}{(6.)} of \Go{en-F37-s9}{§ 9} this simultaneous invariant for the two forms \Go{en-q-F37-9-2}{(2.)} and \Go{en-q-F37-9-3}{(3.)} of \Go{en-F37-s9}{§ 9} is \(\frac{1}{3}\sum q_\alpha q'_\alpha\). Hence
\[3[f(x,y,\lambda),f(x,y,\mu)]=\sum Z_\alpha(\lambda)Z_\alpha(\mu),\]
and therefore by \Go{en-q-F37-5-22}{(22.)} of \Go{en-F37-s5}{§ 5},
\[[f(x,y,\lambda),f(x,y,\mu)]=\sigma(\lambda,\mu)-\frac{1}{6}g_2(\lambda-\mu)^2.\tag{11.}\]
Comparing coefficients gives the formulas
\[\left\{\begin{aligned}[][F,F]&=s,&[G,G]&=s^2-\frac{1}{12}g_2,&[H,H]&=s^3-g_3,\\ [G,H]&=-\frac{1}{2}st,&[H,F]&=-\frac{1}{3}u,&[F,G]&=-\frac{1}{2}t,\end{aligned}\right.\tag{12.}\]
which can also serve to define the invariants \(t\), \(u\), \(g_2\), \(g_3\).

Regarded as quadratic functions of \(z\), \(f(x,\penalty300 y,\penalty300 z)\) and \(f(\xi,\penalty300 \eta,\penalty300 z)\) have, by \Go{en-q-F37-5-16}{(16.)} of \Go{en-F37-s5}{§ 5}, the simultaneous invariant
\[Q=\sum m_\alpha X_\alpha(x)X_\alpha(\xi)Y_\alpha(y)Y_\alpha(\eta).\]
The same expression is also the simultaneous invariant of the two quadratic forms (\Go{en-F37-s5}{§ 5} \Go{en-q-F37-5-43}{(43.)})\FA{q-F37-10-13}
\[\left\{\begin{aligned}\sum m_\alpha X_\alpha(x)X_\alpha(\xi)P_\alpha(z)&=2S(x,\xi)-2zR(x,\xi)+2(z^2-\frac{1}{12}g_2)(x-\xi)^2,\\\sum m_\alpha Y_\alpha(y)Y_\alpha(\eta)P_\alpha(z)&=2S_1(y,\eta)-2zR_1(y,\eta)+2(z^2-\frac{1}{12}g_2)(y-\eta)^2.\end{aligned}\right.\tag{13.}\]
Thus
\[\left\{\begin{aligned}&G(x,y)G(\xi,\eta)-\frac{1}{2}F(x,y)H(\xi,\eta)-\frac{1}{2}H(x,y)F(\xi,\eta)\\=\;&R(x,\xi)R_1(y,\eta)-2S(x,\xi)(y-\eta)^2-2S_1(y,\eta)(x-\xi)^2+\frac{1}{3}g_2(x-\xi)^2(y-\eta)^2.\end{aligned}\right.\tag{14.}\]
Further, since the determinants of \(f(x,\penalty300 y,\penalty300 z)\) and \(f(\xi,\penalty300 \eta,\penalty300 z)\) with respect to \(z\) \NFolio{F37}{165}are \(R(x)R_1(y)\) and \(R(\xi)R_1(\eta)\), the resultant of these two quadratic functions of \(z\) is \(Q^2-R(x)R_1(y)R(\xi)R_1(\eta)\); and since the determinants of the two functions \Go{en-q-F37-10-13}{(13.)} are \(R(x)R(\xi)\) and \(R_1(y)R_1(\eta)\), their resultant is also \(Q^2-R(x)R(\xi)R_1(y)R_1(\eta)\). This gives the remarkable theorem:

\emph{The simultaneous invariant and the resultant of the two quadratic functions \(\frac{1}{2}f(x,\penalty300  y,\penalty300  z)\) and \(\frac{1}{2}f(\xi,\penalty300  \eta,\penalty300  z)\) of the variable \(z\) are the same as those of the functions}
\[S(x, \xi)-zR(x, \xi)+(z^2-\frac{1}{12}g_2)(x-\xi)^2 \quad \text{\emph{and}} \quad S_1(y, \eta)-zR_1(y, \eta)+(z^2-\frac{1}{12}g_2)(y-\eta)^2\]
\emph{and thus remain unchanged if we interchange \(x\) and \(\xi\), or \(y\) and \(\eta\).}

Applying the relations derived in the preceding section to the function \Go{en-q-F37-10-3}{(3.)} lets us calculate the invariants and covariants of any linear combination of \(F\), \(G\), and \(H\). If we set
\[\bar{\bar{F}} = F(x, y)\lambda\mu+G(x, y)(\lambda+\mu)+H(x, y) = \sum m_\alpha X_\alpha Y_\alpha Z_\alpha(\lambda, \mu), \tag{15.}\]
where \(Z_\alpha(\lambda, \mu)\) is the polar of \(Z_\alpha(\lambda)\), then
\[\bar{\bar{R}}(x) = \varrho(\lambda, \mu)R(x)+(\lambda-\mu)^2S(x). \tag{16.}\]
Just as \(\bar{\bar{F}}\) is the polar of the function \(\bar{F}\) of \(\lambda\) studied in \Go{en-F37-s7}{§ 7}, so too are the expressions \(\bar{\bar{c}}_\alpha\), \(\bar{\bar{s}}-\bar{\bar{e}}_\alpha\), \(\bar{\bar{t}}\), and \(\bar{\bar{G}}\) the polars, of equal degree in \(\lambda\) and \(\mu\), of \(\bar{c}_\alpha\), \(\bar{s}-\bar{e}_\alpha\), \(\bar{t}\), and \(\bar{G}\). Thus \(\bar{\bar{G}}\) is given by formula \Go{en-q-F37-10-4}{(4.)}. Further,
\[\left\{\begin{aligned} \bar{\bar{s}} &= \sigma(\lambda, \mu)+\frac{1}{12}g_2(\lambda-\mu)^2, \quad \bar{\bar{t}} = \tau(\lambda, \mu), \\ \bar{\bar{g}}_2 &= g_2\varrho(\lambda, \mu)^2-3g_3\varrho(\lambda, \mu)(\lambda-\mu)^2+\frac{1}{12}g_2^2(\lambda-\mu)^4, \end{aligned}\right. \tag{17.}\]
\[\left\{\begin{aligned} \bar{\bar{c}}_\alpha &= c_\alpha\lambda\mu+\frac{1}{2}(c_\alpha^2-3s)(\lambda+\mu)+c_\alpha^3-6c_\alpha s+3t, \\ \bar{\bar{c}}_\alpha-\bar{\bar{c}}_\beta &= \frac{1}{2}(c_\alpha-c_\beta)((\lambda-c_\gamma)(\mu-c_\delta)+(\lambda-c_\delta)(\mu-c_\gamma)), \end{aligned}\right. \tag{18.}\]
and if we set
\[\left\{\begin{aligned} \Rho(\lambda) &= \frac{1}{12}\left(F\frac{\partial^2\varrho}{\partial\lambda_1^2}-2G\frac{\partial^2\varrho}{\partial\lambda_1\partial\lambda}+H\frac{\partial^2\varrho}{\partial\lambda^2}\right) = \quad 2\sum m_\alpha e_\alpha X_\alpha Y_\alpha Z_\alpha(\lambda), \\ \Sigma(\lambda) &= \frac{1}{12}\left(F\frac{\partial^2\sigma}{\partial\lambda_1^2}-2G\frac{\partial^2\sigma}{\partial\lambda_1\partial\lambda}+H\frac{\partial^2\sigma}{\partial\lambda^2}\right) = -2\sum m_\alpha(e_\alpha^2-\frac{1}{6}g_2)X_\alpha Y_\alpha Z_\alpha(\lambda),\end{aligned}\right. \tag{19.}\]
then
\[\bar{\bar{H}}-\bar{\bar{s}}\,\bar{\bar{F}} = \varrho(\lambda, \mu)\Rho(\lambda, \mu)+(\lambda-\mu)^2\Sigma(\lambda, \mu), \tag{20.}\]
where \(\Rho(\lambda, \mu)\) and \(\Sigma(\lambda, \mu)\) are the polars of the quadratic functions \(\Rho(\lambda)\) and \(\Sigma(\lambda)\). The most remarkable property of these linear \NFolio{F37}{166}combinations is that if
\[c_\alpha, \quad c'_\alpha = \frac{1}{2}(c_\alpha^2-3s), \quad c''_\alpha = c_\alpha^3-6c_\alpha s+3t\]
are the corresponding roots of the characteristic equations of \(F\), \(G\), and \(H\), then the linear function \(c_\alpha r+c'_\alpha r'+c''_\alpha r''\) is the corresponding root of the characteristic equation of \(rF+r'G+r''H\).

\Head{\SecMark{F37-s11}{§ 11. R and R1 Are Not Squares}§ 11. \(R\) and \(R_1\) Are Not Squares.}
The four functions represented by expression \Go{en-q-F37-10-1}{(1.)} of \Go{en-F37-s10}{§ 10} under condition \Go{en-q-F37-10-2}{(2.)} of \Go{en-F37-s10}{§ 10} are the roots of an equation of degree four,
\[\frac{1}{16}g_6f^4-\frac{1}{4}lf^2-mf+n = 0.\]
To form this equation I write, for short,\FA{q-F37-11-1}
\[(S-\lambda R)(S_1-\lambda R_1)(S_2-\lambda R_2)+\frac{1}{4}RR_1R_2(4\lambda^3-g_2\lambda-g_3) = L\lambda^2-M\lambda+N, \tag{1.}\]
so that
\[\begin{aligned} L &= R_1R_2S+R_2RS_1+RR_1S_2, \\ M &= S_1S_2R+S_2SR_1+SS_1R_2+\frac{1}{4}g_2RR_1R_2, \\ N &= SS_1S_2-\frac{1}{4}g_3RR_1R_2. \end{aligned}\]
Then \(m = -8\Pi(X_\alpha Y_\alpha Z_\alpha)\), so
\[m = TT_1T_2. \tag{2.}\]
Further,
\[\frac{1}{8}l = (e_2-e_3)^2(X_1Y_1Z_1)^2+\cdots,\]
and so by \Go{en-q-F37-11-1}{(1.)},
\[\frac{1}{8}l = (e_2-e_3)^2(Le_1^2-Me_1+N)+\cdots.\]
This expression comes from \((e_2-e_3)^2(\lambda-e_1\lambda_1)^2+\cdots\) by replacing \(\lambda_1^2\), \(2\lambda_1\lambda\), \(\lambda^2\) with \(L\), \(M\), \(N\). But this sum is the \emph{Hessian} covariant of the cubic function \(\varphi(\lambda)\),
\[\frac{1}{32}\left(\left(\frac{\partial^2\varphi}{\partial\lambda\partial\lambda_1}\right)^2-\frac{\partial^2\varphi}{\partial\lambda^2}\frac{\partial^2\varphi}{\partial\lambda_1^2}\right) = \frac{1}{8}(12g_2\lambda^2+36g_3\lambda\lambda_1+g_2^2\lambda_1^2),\]
and hence
\[l = g_2^2L+18g_3M+12g_2N. \tag{3.}\]
Finally,
\[\frac{1}{16}g_6n = \Pi((e_2-e_3)\sqrt{Le_1^2-Me_1+N}\pm(e_3-e_1)\sqrt{Le_2^2-Me_2+N}\pm(e_1-e_2)\sqrt{Le_3^2-Me_3+N}).\]
If we regard \(L\), \(M\), \(N\) as independent variables, this product is a homogeneous polynomial of degree two in them, which \NFolio{F37}{167}vanishes when \(M^2-4LN = 0\). For then \(L\lambda^2-M\lambda+N = (P\lambda+Q)^2\) and \((e_2-e_3)(Pe_1+Q)+(e_3-e_1)(Pe_2+Q)+(e_1-e_2)(Pe_3+Q) = 0\). Hence that expression equals \(k(M^2-4LN)\). To determine \(k\), I set \(L\), \(M\), \(N\) equal to \(12g_2\), \(-36g_3\), \(g_2^2\), so that \(L\lambda^2-M\lambda+N = 8((e_2-e_3)^2(\lambda-e_1)^2+\cdots)\) and hence \(Le_1^2-Me_1+N = 16(e_1-e_2)^2(e_1-e_3)^2\). We then find \(k = \frac{1}{16}g_6\), and consequently
\[n = M^2-4LN. \tag{4.}\]
Thus between the function \(f\) and certain of its covariants we find the identity\FA{q-F37-11-5}
\[\frac{1}{16}g_6f^4-\frac{1}{4}(g_2^2L+18g_3M+12g_2N)f^2-TT_1T_2f+M^2-4LN = 0, \tag{5.}\]
which makes it easy to give a new proof of Theorem II of \Go{en-F37-s3}{§ 3}. The identity must also continue to hold when \(g_6 = 0\). It then reduces to the quadratic equation\FA{q-F37-11-6}
\[\frac{1}{4}lf^2+mf-n = 0. \tag{6.}\]
If \(e_2 = e_3(= e)\), then
\[\frac{1}{16}l = (e-e_1)^2(Le^2-Me+N) = (e-e_1)^2(S-eR)(S_1-eR_1)(S_2-eR_2),\]
which can vanish only if either the three roots of the equation \(\varphi(\lambda) = 0\) are all equal or one of the three functions \(R_\varkappa\) is a square. If neither case occurs, the problem has two and only two solutions \(f\). If, on the other hand, \(e_1 = e_2 = e_3 = 0\), so that \(g_2 = g_3 = 0\), then equation \Go{en-q-F37-11-5}{(5.)} reduces to an equation of degree one, \(mf-n = 0\), and if \(a\), \(b\), \(c\) are the simple roots and \(a'\), \(b'\), \(c'\) the triple roots of the equations \(R = 0\), \(R_1 = 0\), \(R_2 = 0\), then
\[\left\{\begin{gathered} -32\ldotp 81R'(a)R'_1(b)R'_2(c)f(x, y, z) \\ = \Pi(\sqrt{R''_1(b)R''_2(c)(x-a)(y-b')(z-c')}\pm\sqrt{R''_2(c)R''(a)(y-b)(z-c')(x-a')} \\ \pm\sqrt{R''(a)R''_1(b)(z-c)(x-a')(y-b')}). \end{gathered}\right. \tag{7.}\]
If none of the three functions \(R_\varkappa\) is a square, so that \(f\) is indecomposable, then \(m\) is nonzero, and the problem has one and only one solution. But if \(f\) is decomposable, all the coefficients of equation \Go{en-q-F37-11-5}{(5.)} vanish.

In deriving this equation we made no use of the meaning of the expressions \(R_\varkappa\) and \(S_\varkappa\). Thus we get the two roots of equation \Go{en-q-F37-11-6}{(6.)} by letting \(e_2 = e_3 = e\) in formula \Go{en-q-F37-10-1}{(1.)} of \Go{en-F37-s10}{§ 10},
\[f = \sum\frac{\sqrt{S-e_\alpha R}\sqrt{S_1-e_\alpha R_1}\sqrt{S_2-e_\alpha R_2}}{(e_\alpha-e_\beta)(e_\alpha-e_\gamma)}.\]
\NFolio{F37}{168}Of the four expressions represented by this formula, two then become infinite, while the other two become equal to
\[f = m_1X_1Y_1Z_1\pm\left[D_\lambda\frac{\sqrt{S-\lambda R}\sqrt{S_1-\lambda R_1}\sqrt{S_2-\lambda R_2}}{\lambda-e_1}\right]_{\lambda = e}. \tag{8.}\]
Finally, if we let \(e_1\), \(e_2\), \(e_3\) all become zero, only one of the four expressions remains finite:
\[f = \frac{1}{2}[D_\lambda^2\sqrt{(S-\lambda R)}\sqrt{S_1-\lambda R_1}\sqrt{S_2-\lambda R_2}]_{\lambda = 0}. \tag{9.}\]
We can combine the three cases by setting
\[f = \sum\limits_{e}\left[\frac{4\sqrt{S-\lambda R}\sqrt{S_1-\lambda R_1}\sqrt{S_2-\lambda R_2}}{\varphi(\lambda)}\right]_{(\lambda-e)^{-1}},\tag{10.}\]
where \(e\) runs through the roots of the equation \(\varphi(\lambda) = 0\).

If we want to avoid the passage to the limit just made, we must recast formula \Go{en-q-F37-10-1}{(1.)} of \Go{en-F37-s10}{§ 10} so that no vanishing denominators appear when all or some of the quantities \(e_\alpha\) become equal. In the case under consideration each of the three equations \(R_\varkappa = 0\) has at least one simple root. If \(c\) is a simple root of the equation \(R_2(z) = 0\), then the substitution \(\sqrt{f(x, y, c)} = 0\) takes \(R\) into \(R_1\). As is easy to see, a simple root \(a\) of the equation \(R = 0\) then corresponds to a simple root \(b\) of the equation \(R_1 = 0\). By \Go{en-q-F37-5-12}{(12.)} of \Go{en-F37-s5}{§ 5} we then have
\[\frac{1}{64}R'(a)R'_1(b)R'_2(c)f(x, y, z) = \sum m_\alpha X_\alpha(x)X_\alpha(a)Y_\alpha(y)Y_\alpha(b)Z_\alpha(z)Z_\alpha(c).\]
But by \Go{en-q-F37-5-19}{(19.)} of \Go{en-F37-s5}{§ 5},
\[X_\alpha(x)X_\alpha(a) = S(x, a)-e_\alpha R(x, a)-2(e_\alpha^2-\frac{1}{12}g_2)(x-a)^2,\]
and hence
\[\left\{\begin{gathered} \frac{1}{64}R'(a)R'_1(b)R'_2(c)f(x, y, z) \\ = -2(x-a)^2(S_1(y, b)S_2(z, c)+\frac{1}{6}g_2R_1(y, b)R_2(z, c))-\cdots \\ +S(x, a)(R_1(y, b)R_2(z, c)+\frac{1}{3}g_2(y-b)^2(z-c)^2)+\cdots \\ -g_3(R(x, a)(y-b)^2(z-c)^2+\cdots)-\frac{1}{6}g_2^2(x-a)^2(y-b)^2(z-c)^2. \end{gathered}\right. \tag{11.}\]

Replacing \(R_2\), \(S_2\), \(T_2\), and \(f\) in the above calculations by \(1\), \(s\), \(t\), and \(F\) gives those biquadratic functions \(F(x, y)\) that have the determinants \(R_1\) and \(R\) with respect to \(x\) and \(y\) and have the invariants \(s\) and \(t\). If neither \(R\) nor \(R_1\) is a square, there are 4, 2, or 1 such functions according as the equation \(\varphi(\lambda) = 0\) has three roots, two, or one.

\NFolio{F37}{169}\Head{\SecMark{F37-s12}{§ 12. R and R1 Are Squares}§ 12.}
\Head{\(R\) and \(R_1\) Are Squares.}
If \(R\) and \(R_1\) are squares, then \(F\) can be decomposed into two factors,
\[F(x, y) = 2XY, \tag{1.}\]
which are bilinear functions of \(x\) and \(y\),\FA{q-F37-12-2}
\[X = pxy+p'x+p''y+p''', \quad Y = qxy+q'x+q''y+q'''. \tag{2.}\]
Since the determinant of the quadratic form \(2(\alpha x+\beta x_1)(\gamma x+\delta x_1)\) is \((\alpha\delta-\beta\gamma)^2\), \(R\) and \(R_1\) are the squares of the Jacobian determinants\FA{q-F37-12-3}
\[\frac{\partial(X, Y)}{\partial(y, y_1)} = f(x), \quad \frac{\partial(X, Y)}{\partial(x, x_1)} = f_1(y). \tag{3.}\]
Thus the problem of finding all biquadratic functions \(F\) whose determinants with respect to \(y\) and \(x\) are the given functions\FA{q-F37-12-4}
\[R(x) = f(x)^2, \quad R_1(y) = f_1(y)^2\tag{4.}\]
reduces to the following: given two quadratic functions
\[f(x) = ax^2+2bx+c, \quad f_1(y) = a'y^2+2b'y+c',\tag{5.}\]
find two bilinear functions \Go{en-q-F37-12-2}{(2.)} whose Jacobian determinants \Go{en-q-F37-12-3}{(3.)} are \(f\) and \(f_1\) (or \(f\) and \(-f_1\)). Since this problem is connected with the one \emph{Gauss} treated in the fifth section of the Disqu. Arithm., I will go into it in a little more detail.

To calculate the unknowns \(p\), \(p'\), \(\ldots\) \(q'''\), we have the equations\FA{q-F37-12-6}
\[\left\{\begin{aligned} pq'-p'q &= a, & pq''-p''q &= a', & pq'''-p'''q &= b'+b, \\ p''q'''-p'''q'' &= c, & p'q'''-p'''q' &= c', & p'q''-p''q' &= b'-b. \end{aligned}\right. \tag{6.}\]
But these six determinants satisfy the relation
\[ac-a'c'+(b'+b)(b'-b) = 0.\]
Thus the problem can be solved only if \(f\) and \(f_1\) have equal determinants\FA{q-F37-12-7}
\[D = b^2-ac = b'^2-a'c'.\tag{7.}\]
Since the invariants of the function of degree four \(f(x)^2\) are\FA{q-F37-12-8}
\[g_2 = \frac{4}{3}D^2, \quad g_3 = -\frac{8}{27}D^3,\tag{8.}\]
in the case under consideration equation \Go{en-q-F37-12-7}{(7.)} expresses the theorem that the invariants of the functions \(R\) and \(R_1\) agree.

\NFolio{F37}{170}If we set
\[A = q'q''-qq''', \quad C = p'p''-pp''', \quad 2B = pq'''+p'''q-p'q''-p''q', \tag{9.}\]
then
\[AX^2+2BXY+CY^2 = -\begin{vmatrix} qX-pY & q'X-p'Y \\ q''X-p''Y & q'''X-p'''Y \end{vmatrix}.\]
If in this determinant we add the elements of the first row, multiplied by \(x\), to those of the second, and the elements of the first column, multiplied by \(y\), to those of the second, then the last element becomes
\[(qxy+q'x+q''y+q''')X-(pxy+p'x+p''y+p''')Y = 0.\]
Thus the determinant decomposes into two factors, one of which is
\[\begin{aligned} (qx+q'')X-(px+p'')Y &= \frac{\partial Y}{\partial y}\left(y\frac{\partial X}{\partial y}+\frac{\partial X}{\partial y_1}\right)-\frac{\partial X}{\partial y}\left(y\frac{\partial Y}{\partial y}+\frac{\partial Y}{\partial y_1}\right) \\ &= -\frac{\partial(X, Y)}{\partial(y, y_1)} = -f(x),\end{aligned}\]
and the other \(-f_1(y)\). This gives the well-known identity
\[AX^2+2BXY+CY^2 = f(x)f_1(y). \tag{10.}\]
Regarding \(y\) as constant, we see that the substitution
\[X = \frac{\partial X}{\partial x}x+\frac{\partial X}{\partial x_1}x_1, \quad Y = \frac{\partial Y}{\partial x}x+\frac{\partial Y}{\partial x_1}x_1\]
takes the quadratic form \(AX^2+2BXY+CY^2\) into \(f_1(y)f(x)\). Thus the determinant of the latter, \(Df_1^2\), is that of the former, \(D\), times the square of the determinant of the substitution, which by \Go{en-q-F37-12-3}{(3.)} is \(f_1\). So
\[B^2-AC = D. \tag{11.}\]
At the value \(z = B\), because
\[\varrho(B) = |p^{(\mu)}q^{(\nu)}+q^{(\mu)}p^{(\nu)}| \qquad (\mu, \nu = 0, 1, 2, 3),\]
all the minors of order three of determinant \Go{en-q-F37-1-4}{(4.)} of \Go{en-F37-s1}{§ 1} vanish, and therefore\FA{q-F37-12-12}
\[FB^2+2GB+H = 0. \tag{12.}\]
Consequently \((BF+G)^2 = G^2-FH = RR_1\), so\FA{q-F37-12-13}
\[BF+G = ff_1 = AX^2+2BXY+CY^2. \tag{13.}\]
That the sign is right can be seen from the special case in which \(G = 0\). In that case \(F\), and hence also \(X\) and \(Y\), decompose into linear factors in one variable each, and so \(A = C = 0\). Thus if \NFolio{F37}{171}in this case \(X = P\) and \(Y = Q\), then\FA{q-F37-12-14}
\[F(x, y) = 2PQ = \frac{f(x)f_1(y)}{\sqrt{D}}. \tag{14.}\]
Equations \Go{en-q-F37-12-12}{(12.)} and \Go{en-q-F37-12-13}{(13.)} give
\[G = AX^2+CY^2, \quad H = -2B(AX^2+BXY+CY^2). \tag{15.}\]
The roots of the equation \(\varphi(\lambda) = 0\) are, by \Go{en-q-F37-12-8}{(8.)},
\[e_1 = -\frac{2}{3}D, \quad e_2 = e_3 = \frac{1}{3}D. \tag{16.}\]
But by formula \Go{en-q-F37-7-7}{(7.)} of \Go{en-F37-s7}{§ 7}, \(B\), as a double root of the equation \(\varrho(z) = 0\), equals \(\sqrt{s-e_1}\), so \(s = e_1+B^2\). The coefficient \(s\) and the double root \(B\) fully determine the function \(\varrho(z)\),
\[\varrho(z) = (z-B)^2((z+B)^2-4AC), \tag{17.}\]
so
\[3s = B^2+2AC, \quad t = 2ABC, \quad s-e_1 = B^2, \quad s-e_2 = s-e_3 = AC. \tag{18.}\]
I now turn to solving the problem posed above. If we use \(X\) and \(Y\) as function symbols, equations \Go{en-q-F37-12-3}{(3.)} are identical with\FA{q-F37-12-19}
\[\left\{\begin{aligned} X(x, y)Y(x, \eta)-X(x, \eta)Y(x, y) &= (y-\eta)f(x), \\ X(x, y)Y(\xi, y)-X(\xi, y)Y(x, y) &= (x-\xi)f_1(y). \end{aligned}\right. \tag{19.}\]
If \(f(x, \xi)\) and \(f_1(y, \eta)\) are the polars of \(f(x)\) and \(f_1(y)\), then by polarization we get
\[\begin{aligned} X(x, y)Y(\xi, \eta)+X(\xi, y)Y(x, \eta)-X(x, \eta)Y(\xi, y)-X(\xi, \eta)Y(x, y) &= 2f(x, \xi)(y-\eta), \\ X(x, y)Y(\xi, \eta)+X(x, \eta)Y(\xi, y)-X(\xi, y)Y(x, \eta)-X(\xi, \eta)Y(x, y) &= 2f_1(y, \eta)(x-\xi),\end{aligned}\]
and on adding,\FA{q-F37-12-20}
\[X(x, y)Y(\xi, \eta)-X(\xi, \eta)Y(x, y) = f(x, \xi)(y-\eta)+f_1(y, \eta)(x-\xi). \tag{20.}\]
Setting \(x = \xi\) or \(y = \eta\) in this equation gives back the two equations \Go{en-q-F37-12-19}{(19.)}, so it takes the place of all the equations \Go{en-q-F37-12-6}{(6.)}.

I now assume that neither of the two given functions \(f\) and \(f_1\) vanishes identically. Then \(X\) and \(Y\) cannot differ by just a constant factor. If these bilinear functions were known, we could therefore choose two pairs of values \(x'\), \(y'\) and \(x''\), \(y''\) so that (after homogenizing)\FA{q-F37-12-21}
\[X(x', y') = 0, \quad Y(x', y') = N, \quad X(x'', y'') = -N, \quad Y(x'', y'') = 0,\tag{21.}\]
\NFolio{F37}{172}where \(N\) is a nonzero constant. Substituting these pairs of values for \(\xi\), \(\eta\) in \Go{en-q-F37-12-20}{(20.)} gives
\[\begin{aligned} NX(x, y) &= f(x, x')(y-y')+f_1(y, y')(x-x'), \\ NY(x, y) &= f(x, x'')(y-y'')+f_1(y, y'')(x-x''). \end{aligned}\]
These expressions satisfy two of equations \Go{en-q-F37-12-21}{(21.)} identically. For the other two to hold as well, we must have
\[N^2 = f(x', x'')(y'-y'')+f_1(y', y'')(x'-x'').\]
This argument can now be reversed and leads to the solution of the problem: set
\[f(x, y; \xi, \eta) = f(x, \xi)(y-\eta)+f_1(y, \eta)(x-\xi), \tag{22.}\]
and let \(x'\), \(y'\), \(x''\), \(y''\) be arbitrary constants subject only to the restriction that \(f(x',\penalty300  y'; x'',\penalty300  y'')\) be nonzero. Then the functions\FA{q-F37-12-23}
\[X = \frac{f(x, y; x', y')}{\sqrt{f(x', y'; x'', y'')}}, \quad Y = \frac{f(x, y; x'', y'')}{\sqrt{f(x', y'; x'', y'')}}\tag{23.}\]
satisfy equation \Go{en-q-F37-12-20}{(20.)} identically. For first of all,
\[f(x, y; \xi, \eta) = -f(\xi, \eta; x, y), \tag{24.}\]
so \(f(x,\penalty300  y; x,\penalty300  y) = 0\). This gives the identity\FA{q-F37-12-25}
\[\left\{\begin{gathered} f(x, y; \xi, \eta)f(x', y'; x'', y'')+f(x, y; x', y')f(x'', y''; \xi, \eta) \\ +f(x, y; x'', y'')f(\xi, \eta; x', y') \\ = ((b'^2-a'c')-(b^2-ac))\begin{vmatrix} xy & x & y & 1 \\ \xi\eta & \xi & \eta & 1 \\ x'y' & x' & y' & 1 \\ x''y'' & x'' & y'' & 1 \end{vmatrix}. \end{gathered}\right. \tag{25.}\]
For regarded as a function of \(x\) and \(y\), the left-hand side is a bilinear form that vanishes for the pairs of values \(\xi\), \(\eta\) and \(x'\), \(y'\) and \(x''\), \(y''\). It can therefore differ from the determinant only by a factor independent of \(x\), \(y\). In the same way we see that this factor is independent of the remaining pairs of variables. Now homogenize the expressions and set \(x = y = 1\), \(x_1 = y_1 = 0\); \(\xi = \eta_1 = 1\), \(\xi_1 = \eta = 0\), and so on. The diagonal elements of the determinant then become \(1\) and the others \(0\). Further,
\[\begin{aligned} f(x, y; \xi, \eta) &= a, & f(x, y; x', y') &= a', & f(x, y; x'', y'') &= b'+b, \\ f(x', y'; x'', y'') &= c, & f(\xi, \eta; x'', y'') &= c', & f(\xi, \eta; x', y') &= b'-b. \end{aligned}\]
\NFolio{F37}{173}Thus if \(f\) and \(f_1\) have equal determinants, expression \Go{en-q-F37-12-25}{(25.)} vanishes identically, the functions \Go{en-q-F37-12-23}{(23.)} satisfy equations \Go{en-q-F37-12-3}{(3.)}, and hence\FA{q-F37-12-26}
\[F(x, y) = \frac{2f(x,y;\, x',y')f(x,y;\, x'',y'')}{f(x',y';\, x'',y'')}. \tag{26.}\]
Let \(\alpha\) and \(\beta\) be the roots of the equation \(f = 0\), and \(\alpha'\) and \(\beta'\) those of the equation \(f_1 = 0\), with
\[a\alpha+b = a'\alpha'+b' = \sqrt{D}, \quad a\beta+b = a'\beta'+b' = -\sqrt{D}.\]
Using the equation \(f(\alpha, \xi) = \sqrt{D}(\xi-\alpha)\) and the analogous equations, we find that \(f(\alpha,\penalty300  \beta';\, \xi,\penalty300  \eta) = 0\) and \(f(\beta,\penalty300  \alpha';\, \xi,\penalty300  \eta) = 0\) identically. Thus \(X(x, y) = 0\) and \(Y(x, y) = 0\) are two transformations of \(f(x)\) into \(f_1(y)\) that take the roots \(\alpha\), \(\beta\) into \(\beta'\), \(\alpha'\). If the problem is not to determine the bilinear functions \(X\) and \(Y\) that satisfy equations \Go{en-q-F37-12-3}{(3.)}, but to determine the biquadratic function \(F\) whose determinants are the functions \Go{en-q-F37-12-4}{(4.)}, then we can also replace \(f_1\) by \(-f_1\) in the argument above. Then \(X = 0\) and \(Y = 0\) become two transformations of \(f\) into \(f_1\) that take the roots \(\alpha\), \(\beta\) into \(\alpha'\), \(\beta'\).

If the bilinear forms \(P\) and \(Q\) make up any particular solution of equations \Go{en-q-F37-12-3}{(3.)}, then formula \Go{en-q-F37-12-20}{(20.)} gives the relation
\[X(x, y)Y(\xi, \eta)-X(\xi, \eta)Y(x, y) = P(x, y)Q(\xi, \eta)-P(\xi, \eta)Q(x, y).\]
Substituting again for \(\xi\), \(\eta\) the two pairs of values defined by equations \Go{en-q-F37-12-21}{(21.)} gives two equations of the form
\[X = \alpha P+\beta Q, \quad Y = \gamma P+\delta Q,\]
where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are constants. Conversely, these expressions satisfy equations \Go{en-q-F37-12-3}{(3.)} if \(\alpha\delta-\beta\gamma = 1\). Hence the family of functions
\[F(x, y) = 2(\alpha P+\beta Q)(\gamma P+\delta Q)\tag{27.}\]
contains two arbitrary constants and, if the invariant \(s\) is given, only one. Depending on the choice of sign of \(\sqrt{R_1}:\sqrt{R}\), we get two such families of functions \(F(x, y)\). According to formula \Go{en-q-F37-12-14}{(14.)}, the simplest way to form the bilinear forms \(P\) and \(Q\) is to pair each linear factor of \(f\) with one of \(f_1\). There are two ways to do this, giving the two families. Solution \Go{en-q-F37-12-14}{(14.)}, the only one for which \(G = 0\), is also the only one common to the two families of biquadratic functions.

\NFolio{F37}{174}\Head{\SecMark{F37-s13}{§ 13. R1 Is a Square, R Is Not}§ 13.}
\Head{\(R_1\) Is a Square, \(R\) Is Not.}
The remaining cases that can arise in finding a biquadratic function \(F\) with given determinants \(R\) and \(R_1\) are easily dealt with. If \(R\) and \(R_1\) are both zero, then \(F\) is the square of an arbitrary bilinear form and contains four arbitrary constants, but if the invariant \(s\) is given, only three by formula \Go{en-q-F37-4-3}{(3.)} of \Go{en-F37-s4}{§ 4}. If \(R_1 = 0\) but \(R\) is not zero, then by Theorem I of \Go{en-F37-s3}{§ 3} the problem can be solved only if \(R = f(x)^4\) is the fourth power of a linear function. Then
\[F(x, y) = f(x)^2g(y),\]
where \(g(y)\) is an arbitrary quadratic function with determinant 1, and hence contains two arbitrary constants. In this case, as in the case where \(R_1\) is a square but \(R\) is not, \(\varrho(z)\) must be a square by \Go{en-F37-s3}{§ 3}, and consequently \(s\) must be the double root \(s = e_2 = e_3\) of the equation \(\varphi(\lambda) = 0\), so
\[g_2 = 12s^2, \quad g_3 = -8s^3, \quad t = 0. \tag{1.}\]
Thus \(s\) is determined by \(g_2\) and \(g_3\) as well. It follows:

I. \emph{If the functions of degree four \(R(x)\) and \(R_1(y)\) are equivalent, then we can find a biquadratic function \(F(x, y)\) whose determinants with respect to \(x\) and \(y\) are \(R_1\) and \(R\), and whose quadratic invariant \(s\) has any prescribed value. But if the determinants \(R\) and \(R_1\) of a biquadratic form \(F\) are not equivalent, then \(s\) is determined by \(R\), since it is the double root of the characteristic equation of \(R\).}

If \(R_1\) is a square but \(R\) is not, then by Theorem III of \Go{en-F37-s3}{§ 3},
\[F(x, y) = 2(x-n)(f_1(y)+(x-n)g(y)), \tag{2.}\]
where
\[g(y) = py^2+2qy+r, \quad f_1(y) = a'y^2+2b'y+c'\]
are quadratic functions of \(y\). Hence\FA{q-F37-13-3}
\[R_1(y) = f_1(y)^2, \quad R(x) = 4(x-n)^2f(x), \tag{3.}\]
where
\[f(x) = a(x-n)^2+2b(x-n)+c = (b'+(x-n)q)^2-(a'+(x-n)p)(c'+(x-n)r).\tag{4.}\]
Conversely, let two functions of degree four of the form \Go{en-q-F37-13-3}{(3.)} with the same invariants be given, for which \(b^2-ac\) does not vanish and \(a'\), \(b'\), \(c'\) are not all zero. Calculating the double root \(s\) of the characteristic equation of \(R\) and of that of \(R_1\) gives \NFolio{F37}{175}the relation
\[3s = c = b'^2-a'c', \tag{5.}\]
which expresses the equality of the invariants of \(R\) and \(R_1\). Thus to find \(F\) we need only calculate the unknowns \(p\), \(q\), \(r\) from the equations
\[q^2-pr = a, \quad 2b'q-c'p-a'r = 2b,\]
which can always be solved because \(a'\), \(b'\), \(c'\) do not all vanish.

Thus if \(R\) and \(R_1\) are given, \(F\) contains one arbitrary constant if the two determinants are not both squares, but two if both are squares and not both zero, and four if both vanish. In the first case the following theorem holds (cf. \Go{en-F37-s8}{§ 8}):

II. \emph{If \(F(x, y)\) is a biquadratic form whose determinants \(R\) and \(R_1\) are not both squares, then \(\frac{f(x, y, \lambda)}{\sqrt{\varrho(\lambda)}}\) is the most general form whose determinants are \(R\) and \(R_1\).}

From the developments of \Go{en-F37-s9}{§§ 9}, \Go{en-F37-s11}{11}, and 12 we can conclude that all biquadratic forms with the same determinants \(R(x)\) and \(R_1(y)\) and the same invariants \(s\) and \(t\) are equivalent to one another. It follows:

III. \emph{For two biquadratic forms to be equivalent, it is necessary and sufficient that they have the same invariants \(s\) and \(t\) and that the covariants \(R(x)\) and \(R_1(y)\) of one each be equivalent to the corresponding covariant of the other.}

Adding the results derived in \Go{en-F37-s4}{§ 4} gives the following consequence:

IV. \emph{For two biquadratic forms to be equivalent, it is necessary and sufficient that their characteristic determinants agree in their elementary divisors.}

\Head{\SecMark{F37-s14}{§ 14. On Symmetric Biquadratic Forms}§ 14.}
\Head{On Symmetric Biquadratic Forms.}
I now look more closely at the case where \(F(x,\penalty300  y) = F(y,\penalty300  x)\) is a symmetric function of \(x\) and \(y\), so that
\[A' = B, \quad A'' = C, \quad B'' = C'.\tag{1.}\]
\NFolio{F37}{176}By formula \Go{en-q-F37-1-9s}{(9*.)} of \Go{en-F37-s1}{§ 1}, the expression
\[n = B'-C\tag{2.}\]
is then equal to a root \(c\) of the characteristic equation \(\varrho(z) = 0\). Indeed, equations \Go{en-q-F37-1-9}{(9.)} of \Go{en-F37-s1}{§ 1} are clearly satisfied if we set
\[\alpha = 0, \quad \beta = 1, \quad \gamma = -1, \quad \delta = 0, \quad c = n.\]
The substitution \(\sqrt{f(x, y, c)} = 0\) is therefore the identity, which, since \(R_1(y) = R(y)\), must in fact be among the four transformations of \(R\) into \(R_1\). Hence by formula \Go{en-q-F37-1-11}{(11.)} of \Go{en-F37-s1}{§ 1}, if we set \(\varrho'(n) = -4q\), then\FA{q-F37-14-3}
\[F(x, y)n^2+2G(x, y)n+H(x, y) = 2q(x-y)^2. \tag{3.}\]
Since \(\alpha\delta-\beta\gamma = 1\) and hence is nonzero, the second part of Mr. \emph{Stickelberger}'s theorem mentioned in \Go{en-F37-s4}{§ 4} shows that the determinant \(\varrho(z)\) has a linear elementary divisor \(z-n\). Thus the following theorem holds:

I. \emph{If a biquadratic form with characteristic determinant \(\varrho(z)\) is equivalent to a symmetric form with invariant \(n\), then \(z-n\) is a \emph{linear} elementary divisor of \(\varrho(z)\).}

We can prove it directly by composing the determinant
\[W = \begin{vmatrix} 1 & 0 & 0 & 0 \\ 0 & 1 & 1 & 0 \\ 0 & -1 & 1 & 0 \\ 0 & 0 & 0 & 1 \end{vmatrix} = 2\]
with the determinant \(\varrho(z)\) of a symmetric form \(F(x, y)\), and then composing the product with \(W\) again. We then find
\[4\varrho(z) = \begin{vmatrix} A & 0 & 2B & B'+z \\ 2B & 0 & 2(B'+C-z) & 2C' \\ 0 & 2(n-z) & 0 & 0 \\ B'+z & 0 & 2C' & C'' \end{vmatrix}.\]
This operation leaves the elementary divisors of \(\varrho(z)\) unchanged. Now in the transformed determinant the row and column containing \(2(n-z)\) have only zero elements apart from that element, so \(z-n\) is a linear elementary divisor of \(\varrho(z)\). Conversely, from the first part of Mr. \emph{Stickelberger}'s theorem and the developments of \Go{en-F37-s1}{§ 1}, particularly formulas \Go{en-q-F37-1-9s}{(9*.)} of \Go{en-F37-s1}{§ 1}, we get:

\NFolio{F37}{177}II. \emph{If the characteristic determinant of a biquadratic form has a linear elementary divisor \(z-n\), then the form is equivalent to a symmetric form with invariant \(n\).}

By Theorem II of \Go{en-F37-s4}{§ 4} it follows that:

III. \emph{If the two determinants of a biquadratic form are equivalent functions of degree four, then the form is equivalent to a symmetric one.}

If the minors of order three of \(\varrho(z)\) have no common divisor, the substitutions \Go{en-q-F37-1-23}{(23.)} of \Go{en-F37-s1}{§ 1} (of which there are 4, 2, or 1) are the only ones that transform \(R\) into \(R_1\). Since by formulas \Go{en-q-F37-1-9s}{(9*.)} of \Go{en-F37-s1}{§ 1} they also transform the form \(F\) into a symmetric one, we get the following theorem:

IV. \emph{If \(R\) is not a square, then every biquadratic form whose determinants with respect to \(x\) and \(y\) are \(R(y)\) and \(R(x)\) is symmetric.}

Every nonsymmetric biquadratic form whose determinants are the same functions can be put into the form
\[F(x, y) = (axy+(b+k)x+(b-k)y+c)(axy+(b+l)x+(b-l)y+c).\tag{4.}\]

The calculation above gives\FA{q-F37-14-5}
\[\frac{\varrho(z)}{z-n} = \begin{vmatrix} A & B & B'+z \\ 2B & B'+C-z & 2C' \\ B'+z & C' & C'' \end{vmatrix} = (z-n)^3+4n(z-n)^2+12p(z-n)-4q,\tag{5.}\]
or\FA{q-F37-14-6}
\[\left\{\begin{aligned} &\tfrac{1}{8}\frac{\varrho(2\mu-n)}{\mu-n} = \tfrac{1}{2}\begin{vmatrix} A & B & C+2\mu \\ A' & B'-\mu & C' \\ A''+2\mu & B'' & C'' \end{vmatrix} \\ &= 2\mu^3-2n\mu^2+(n^2-3s)\mu+t = 2(\mu-n)^3+4n(\mu-n)^2+6p(\mu-n)-q. \end{aligned}\right. \tag{6.}\]
This expression is the determinant of the function \(\frac{1}{2}F(x, y)+\mu(x-y)^2\) when we view it as a bilinear form in \(x^2\), \(2x\), \(1\) and \(y^2\), \(2y\), \(1\). It follows that \(n\), \(p\), and \(q\) remain unchanged if \(F\) is transformed by \emph{cogredient} unimodular substitutions. For the function
\[F(x, y) = \sum m_\alpha q_\alpha Q_\alpha(x) Q_\alpha(y)\tag{7.}\]
studied in \Go{en-F37-s9}{§ 9}, it follows from this observation, since by \Go{en-q-F37-5-20}{(20.)} of \Go{en-F37-s5}{§ 5},
\[F(x, y)+2\mu(x-y)^2 = \sum m_\alpha(q_\alpha-\mu) Q_\alpha(x) Q_\alpha(y),\]
that we must have
\[\varrho(2\mu-n) = 16(\mu-n)\Pi(\mu-q_\alpha),\tag{8.}\]
\NFolio{F37}{178}and hence identically
\[2\varkappa^3+4n\varkappa^2+6p\varkappa-q = 2\Pi(\varkappa+n-q_\alpha), \tag{9.}\]
so that
\[n = q_1+q_2+q_3, \quad 3p-n^2 = q_2q_3+q_3q_1+q_1q_2, \quad q = -2(q_2+q_3)(q_3+q_1)(q_1+q_2). \tag{10.}\]
Formula \Go{en-q-F37-14-5}{(5.)} gives
\[p = \tfrac{1}{24}\varrho''(n) = \tfrac{1}{2}(n^2-s), \quad q = -\tfrac{1}{4}\varrho'(n) = 3ns-n^3-t. \tag{11.}\]
Conversely, then,
\[s = n^2-2p, \quad t = 2n^3-6np-q. \tag{12.}\]
If we set \(z-n = w\), then \(\varrho(z) = w^4+4nw^3+12pw^2-4qw\). Calculating the invariants of this function of degree four, we find\FA{q-F37-14-13}
\[g_2 = 4nq+12p^2, \quad -g_3 = q^2+4npq+8p^3. \tag{13.}\]
Eliminating \(n\) from these two equations gives the relation\FA{q-F37-14-14}
\[q^2 = 4p^3-g_2p-g_3 = \varphi(p). \tag{14.}\]
The roots of the equation \(\varrho(z) = 0\) are
\[c = n, \quad c_\alpha = n+\frac{q}{p-e_\alpha}. \tag{15.}\]
Under the substitution\FA{q-F37-14-16}
\[z = n+\frac{q}{p-v},\tag{16.}\]
\(\varrho(z)\) goes into the normal form \(4v^3-g_2v-g_3\), and hence the quadratic covariant \(Z_\alpha(z)\) goes into \(P_\alpha(v)\). But by \Go{en-q-F37-10-3}{(3.)} of \Go{en-F37-s10}{§ 10},
\[f(x, y, z) = \sum m_\alpha Q_\alpha(x) Q_\alpha(y) Z_\alpha(z),\]
where \(Q_1\), \(Q_2\), \(Q_3\) are the quadratic covariants of \(R\), and consequently
\[(p-v)^2 f\left(x, y, n+\frac{q}{p-v}\right) = q\sum m_\alpha Q_\alpha(x) Q_\alpha(y) P_\alpha(v),\]
or by \Go{en-q-F37-5-43}{(43.)} of \Go{en-F37-s5}{§ 5},
\[\left\{\begin{aligned} &F(x, y)(n(p-v)+q)^2+2G(x, y)(n(p-v)+q)(p-v)+H(x, y)(p-v)^2 \\ &\qquad = 2q(S(x, y)-vR(x, y)+(v^2-\tfrac{1}{12}g_2)(x-y)^2). \end{aligned}\right. \tag{17.}\]
Thus there is a linear relation among any 4 of the 6 biquadratic covariants
\[(x-y)^2, \quad F(x, y), \quad G(x, y), \quad H(x, y) \quad R(x, y), \quad S(x, y).\]
If we expand in powers of \(v-p\) and compare coefficients, we find formula \Go{en-q-F37-14-3}{(3.)} \NFolio{F37}{179}and the relations
\[F(x, y)n+G(x, y) = R(x, y)-2p(x-y)^2\tag{18.}\]
and\FA{q-F37-14-19}
\[\tfrac{1}{2}qF(x, y) = S(x, y)-pR(x, y)+(p^2-\tfrac{1}{12}g_2)(x-y)^2. \tag{19.}\]
For the function \(\bar{F}\) studied in \Go{en-F37-s7}{§ 7}, by formula \Go{en-q-F37-7-9}{(9.)} of \Go{en-F37-s7}{§ 7},\FA{q-F37-14-20}
\[\bar{n} = \frac{\varrho_{31}(\lambda, n)}{\lambda-n} = n\lambda^2+2n_2\lambda+n_3, \tag{20.}\]
where
\[n_2 = 3p-n^2 = \tfrac{1}{2}(n^2-3s) = p-s, \quad n_3 = n^3-6np-3q = n^3-6ns+3t\tag{21.}\]
are the invariants of \(G(x, y)\) and \(H(x, y)\) analogous to the linear invariant \(n\)\Fn{Messrs. \emph{Rosanes} and \emph{Pasch} (this Journal, vol. 70, p. 170) chose the quantities \(\delta = 2n\), \(\sigma = -4n_2\), and \(\lambda = -8q\) as invariants.}. Just as substitution \Go{en-q-F37-14-16}{(16.)} takes \(\varrho(z)\) into \(4v^3-g_2v-g_3\), so by \Go{en-q-F37-7-3}{(3.)} of \Go{en-F37-s7}{§ 7} the substitution \(\bar{z} = \bar{n}+\frac{\bar{q}}{\bar{p}-\bar{v}}\) takes \(\bar{\varrho}(\bar{z})\) into \(4\bar{v}^3-g_2\varrho^2\bar{v}-g_3\varrho^3\), where \(\varrho = \varrho(\lambda)\). Now by \Go{en-q-F37-7-11}{(11.)} of \Go{en-F37-s7}{§ 7} the substitution\FA{q-F37-14-22}
\[\bar{z} = \frac{\varrho_{31}(\lambda, z)}{\lambda-z}\tag{22.}\]
transforms \(\bar{\varrho}(\bar{z})\) into \(\varrho(z)\), so \(\bar{v}\) is a linear function of \(v\), which for \(v = e_1\), \(e_2\), \(e_3\) takes the values \(\bar{v} = e_1\varrho\), \(e_2\varrho\), \(e_3\varrho\) (as we can see by varying the parameter continuously from \(\lambda = \infty\)), and hence \(\bar{v} = v\varrho\). But from equations \Go{en-q-F37-14-20}{(20.)} and \Go{en-q-F37-14-22}{(22.)} we find
\[(\lambda-z)(\bar{z}-\bar{n}) = \frac{\varrho}{\lambda-n}(z-n),\]
and consequently we have the identity
\[\left(\lambda-n-\frac{q}{p-v}\right)\frac{\bar{q}}{\bar{p}-v\varrho} = \frac{\varrho}{\lambda-n}\frac{q}{p-v},\]
so that
\[\bar{p} = \left(p-\frac{q}{\lambda-n}\right)\varrho(\lambda), \quad \bar{q} = q\left(\frac{\varrho(\lambda)}{\lambda-n}\right)^2. \tag{23.}\]

Formula \Go{en-q-F37-14-19}{(19.)} contains the solution to the problem of finding a symmetric biquadratic function \(F(x, y)\) whose determinant with respect to \(y\) is a given function of degree four
\[R(x) = Ax^4+4Bx^3+6Cx^2+4Dx+E.\tag{24.}\]
\NFolio{F37}{180}The function \(R(x)\) determines \(R(x, y)\), \(S(x, y)\), \(g_2\), and \(g_3\). Thus in expression \Go{en-q-F37-14-19}{(19.)}, \(p\) is an arbitrary constant and \(q\) is determined up to sign by equation \Go{en-q-F37-14-14}{(14.)}. So there is one and only one symmetric biquadratic form \(F(x, y)\) with the covariant \(R(x)\) and the invariants \(p\) and \(q\).

For this problem \emph{Richelot} gave the following elegant direct solution: setting
\[u_0 = 1, \quad -2u_1 = x+y, \quad u_2 = xy,\]
we can put \(F\) in the form
\[\begin{aligned} F(x, y) = -2\sum a_{\alpha\beta}u_\alpha u_\beta = {}&(-2a_{22}x^2+2a_{12}x-\tfrac{1}{2}a_{11})y^2 \\ &+2(a_{12}x^2-2(a_{02}+\tfrac{1}{4}a_{11})x+a_{01})y+(-\tfrac{1}{2}a_{11}x^2+2a_{01}x-2a_{00}),\end{aligned}\]
where \(a_{\alpha\beta} = a_{\beta\alpha}\). Then
\[R(x) = (a_{12}x^2-2(a_{02}+\tfrac{1}{4}a_{11})x+a_{01})^2-(2a_{22}x^2-2a_{12}x+\tfrac{1}{2}a_{11})(\tfrac{1}{2}a_{11}x^2-2a_{01}x+2a_{00}).\]
Thus if \(-A_{\alpha\beta}\) is the coefficient of \(a_{\alpha\beta}\) in the determinant \(|a_{\alpha\beta}| = q\), then
\[A = A_{00}, \quad B = A_{01}, \quad D = A_{12}, \quad E = A_{22}\]
and \(3C = 2A_{11}+A_{02}\). If we set \(3p = A_{11}-A_{02}\), then
\[C-2p = A_{02}, \quad C+p = A_{11}.\]
Hence (cf. formula \Go{en-q-F37-5-43}{(43.)} of \Go{en-F37-s5}{§ 5})
\[\tfrac{1}{2}qF(x, y) = \begin{vmatrix} 0 & 1 & -\tfrac{1}{2}(x+y) & xy \\ 1 & A & B & C-2p \\ -\tfrac{1}{2}(x+y) & B & C+p & D \\ xy & C-2p & D & E \end{vmatrix}, \tag{25.}\]
and since the determinant formed from the minors is the square of the original determinant,
\[-q^2 = \begin{vmatrix} A & B & C-2p \\ B & C+p & D \\ C-2p & D & E \end{vmatrix} = -4p^3+g_2p+g_3.\]
If \(q = 0\), this solution fails. In that case the quadratic form \(\sum a_{\alpha\beta}u_\alpha u_\beta\), whose determinant is \(q\), can be decomposed into two linear factors, so \(F\) decomposes into two bilinear factors and
\[R(x) = (ax^2+2bx+c)^2\]
\NFolio{F37}{181}is a square. By formula \Go{en-q-F37-12-26}{(26.)} of \Go{en-F37-s12}{§ 12} we therefore have
\[F(x, y) = \frac{2f(x, y; x', y')f(x, y; x'', y'')}{f(x', y'; x'', y'')}, \tag{26.}\]
where
\[f(x, y; \xi, \eta) = \begin{vmatrix} 1 & x+y & xy \\ 1 & \xi+\eta & \xi\eta \\ a & -2b & c\end{vmatrix}.\]
The foregoing developments also give the following consequence:

V. \emph{If two equivalent symmetric biquadratic forms have the same linear invariant \(n\), then they can be transformed into one another by cogredient linear substitutions.}

If\FA{q-F37-14-27}
\[-\frac{1}{2}F(x, y) = (x+y)(xy+n(x+y)+3p)-q, \tag{27.}\]
so that
\[R(x) = (x^2-3p)^2+4q(x+n), \tag{28.}\]
then \(F\) has the invariants \(n\), \(p\), \(q\), and hence \(R\) has the invariants \(g_2\) and \(g_3\). Thus by Theorem III of \Go{en-F37-s13}{§ 13}, every (general) symmetric biquadratic form with invariants \(n\), \(p\), \(q\) is equivalent to form \Go{en-q-F37-14-27}{(27.)}. Since the coefficients of this form depend only on \(n\), \(p\), \(q\), it follows:

VI. \emph{Every invariant of a symmetric biquadratic form is a polynomial in \(n\), \(p\), and \(q\).}

Similarly, since the determinants of form \Go{en-q-F37-1-13}{(13.)} of \Go{en-F37-s1}{§ 1} are
\[R(x) = 4x^3-g_2x-g_3, \quad R_1(y) = y^4-6sy^2+4ty+u,\]
any biquadratic form can be transformed into this normal form, and it follows:

VII. \emph{Every invariant of a biquadratic form is a polynomial in \(s\), \(t\), and \(u\).}

\Head{\SecMark{F37-s15}{§ 15. On Elliptic Functions of Degree Two}§ 15. On Elliptic Functions of Degree Two.}
In closing I will briefly explain how the investigation we have carried out is connected with the theory of elliptic functions. If \(x = \varphi(u)\) is an elliptic function of degree two, there is a constant \(2\alpha\) for which\FA{q-F37-15-1}
\[\varphi(2\alpha-u) = \varphi(u), \quad \varphi'(2\alpha-u) = -\varphi'(u).\tag{1.}\]
\NFolio{F37}{182}A necessary and sufficient condition for this constant to have the same value for two such functions (with the same periods) is that a bilinear equation hold between them. If \(x = \varphi(u)\) does not become infinite to second order at any point, \(\varphi'(u)\) vanishes at \(u = \alpha\), \(\alpha+\omega_1\), \(\alpha+\omega_2\), \(\alpha+\omega_3\), where \(\omega_1\), \(\omega_2\), \(\omega_3\) are three incongruent half-periods; and if \(\left(\frac{dx}{du}\right)^2 = R(x)\), where \(R(x)\) is a polynomial of degree four, then \(a = \varphi(\alpha)\), \(a_\lambda = \varphi(\alpha+\omega_\lambda)\) are the roots of the equation \(R = 0\). If, for example,\FA{q-F37-15-2}
\[z = \frac{\sigma'}{\sigma}(v+2w)-\frac{\sigma'}{\sigma}(v)-\frac{\sigma'}{\sigma}(2w) = \frac{1}{2}\frac{\wp'(v)-\wp'(2w)}{\wp(v)-\wp(2w)}, \tag{2.}\]
so that
\[\left\{\begin{aligned} \left(\frac{dz}{dv}\right)^2 &= z^4-6\wp(2w)z^2+4\wp'(2w)z-3\wp(2w)^2+g_2 = \varrho(z), \\ \frac{dz}{dv} &= \wp(v)-\wp(v+2w) = \sqrt{\varrho(z)}, \end{aligned}\right. \tag{3.}\]
then \(\alpha = -w\), and hence\FA{q-F37-15-4}
\[\left\{\begin{aligned} c &= 2\frac{\sigma'}{\sigma}(w)-\frac{\sigma'}{\sigma}(2w) = -\frac{1}{2}\frac{\wp''(w)}{\wp'(w)} = \frac{\sigma_1}{\sigma}(2w)+\frac{\sigma_2}{\sigma}(2w)+\frac{\sigma_3}{\sigma}(2w), \\ c_\lambda &= c+\frac{\wp'(w)}{\wp(w)-e_\lambda} = c-\frac{2\sigma_\mu(w)\sigma_\nu(w)}{\sigma(w)\sigma_\lambda(w)} = \frac{\sigma_\lambda}{\sigma}(2w)-\frac{\sigma_\mu}{\sigma}(2w)-\frac{\sigma_\nu}{\sigma}(2w)\end{aligned}\right. \tag{4.}\]
are the roots of the equation \(\varrho(z) = 0\).

If \(\varphi(u)\) is any elliptic function of degree two and \(u\), \(v\), \(w\) are three variables, then we have the formula
\[\left\{\begin{aligned} &\frac{1}{2}\frac{\varphi'(v)+\varphi'(w)}{\varphi(v)-\varphi(w)}+\frac{1}{2}\frac{\varphi'(w)+\varphi'(u)}{\varphi(w)-\varphi(u)}+\frac{1}{2}\frac{\varphi'(u)+\varphi'(v)}{\varphi(u)-\varphi(v)} \\ &\quad = \frac{\sigma'}{\sigma}(v-w)+\frac{\sigma'}{\sigma}(w-u)+\frac{\sigma'}{\sigma}(u-v), \end{aligned}\right. \tag{5.}\]
which I take from Mr. \emph{Weierstrass}'s lectures. Expanding these functions of \(w\) in powers of \(w-u\) and comparing coefficients of \(w-u\) gives
\[\wp(u-v) = \frac{\varphi'(u)^2+\varphi''(u)(\varphi(v)-\varphi(u))+\frac{1}{6}\frac{\varphi'''(u)}{\varphi'(u)}(\varphi(v)-\varphi(u))^2+\varphi'(u)\varphi'(v)}{2(\varphi(u)-\varphi(v))^2}. \tag{6.}\]
If \(\varphi(u) = x\), \(\varphi'(u) = \sqrt{R(x)}\), then\FA{q-F37-15-7}
\[\varphi''(u) = \frac{1}{2}R'(x), \quad \frac{\varphi'''(u)}{\varphi'(u)} = \frac{1}{2}R''(x),\tag{7.}\]
\NFolio{F37}{183}and hence\FA{q-F37-15-8}
\[\wp(u-v) = \frac{R(x, y)+\sqrt{R(x)}\sqrt{R(y)}}{2(x-y)^2}, \tag{8.}\]
where the signs of the square roots are fixed by the equations
\[\varphi'(u) = \sqrt{R(x)}, \quad \varphi'(v) = \sqrt{R(y)}.\tag{9.}\]
Differentiating gives\FA{q-F37-15-10}
\[\wp'(u-v) = \frac{R_{13}(x, y)\sqrt{R(x)}+R_{31}(x, y)\sqrt{R(y)}}{(y-x)^3}. \tag{10.}\]
Rationalizing equation \Go{en-q-F37-15-8}{(8.)} gives, by formula \Go{en-q-F37-5-35}{(35.)} of \Go{en-F37-s5}{§ 5}, the following theorem:

I. \emph{Between \(x = \varphi(u)\), \(y = \varphi(v)\), and \(p = \wp(u-v)\) the following equation holds:}\FA{q-F37-15-11}
\[S(x, y)-pR(x, y)+(p^2-\frac{1}{12}g_2)(x-y)^2 = 0,\tag{11.}\]
\emph{or}
\[\begin{vmatrix} 0 & 1 & -\frac{1}{2}(x+y) & xy \\ 1 & A & B & C-2p \\ -\frac{1}{2}(x+y) & B & C+p & D \\ xy & C-2p & D & E \end{vmatrix} = 0. \tag{12.}\]

This, then, is the equation of the general integral of the differential equation\FA{q-F37-15-13}
\[\frac{dx}{\sqrt{R(x)}} = \frac{dy}{\sqrt{R(y)}},\tag{13.}\]
with the arbitrary constant \(p\).

If \(2\alpha\) is the sum of the two values at which \(\varphi(u)\) becomes infinite, then replacing \(v\) by \(2\alpha-v\) in equations \Go{en-q-F37-15-8}{(8.)} and \Go{en-q-F37-15-10}{(10.)} gives, by \Go{en-q-F37-15-1}{(1.)},
\[\left\{\begin{aligned} \wp(u+v-2\alpha) &= \frac{R(x, y)-\sqrt{R(x)}\sqrt{R(y)}}{2(x-y)^2}, \\ \wp'(u+v-2\alpha) &= \frac{R_{13}(x, y)\sqrt{R(x)}-R_{31}(x, y)\sqrt{R(y)}}{(y-x)^3},\end{aligned}\right. \tag{14.}\]
and hence\FA{q-F37-15-15}
\[\left\{\begin{aligned} R(x, y) &= (x-y)^2(\wp(u-v)+\wp(u+v-2\alpha)), \\ \sqrt{R(x)}\sqrt{R(y)} &= (x-y)^2(\wp(u-v)-\wp(u+v-2\alpha)), \\ 2R_{13}(x, y)\sqrt{R(x)} &= (y-x)^3(\wp'(u-v)+\wp'(u+v-2\alpha))\end{aligned}\right. \tag{15.}\]
\NFolio{F37}{184}and\FA{q-F37-15-16}
\[\left\{\begin{aligned} S(x, y) &= (x-y)^2(\wp(u-v)\wp(u+v-2\alpha)+\frac{1}{12}g_2), \\ T(x, y) &= \frac{1}{2}(y-x)^3\wp'(u-v)\wp'(u+v-2\alpha), \\ Q_\lambda(x, y) &= (x-y)\frac{\sigma_\lambda}{\sigma}(u-v)\frac{\sigma_\lambda}{\sigma}(u+v-2\alpha). \end{aligned}\right. \tag{16.}\]
The next-to-last formula follows using the equation \(R_{13}^2R(x)-R_{31}^2R(y) = (x-y)^2(R(x)S(y)-R(y)S(x))\), which follows from \Go{en-q-F37-5-34}{(34.)} of \Go{en-F37-s5}{§ 5}. The last formula, up to sign, is found from equation \Go{en-q-F37-5-19}{(19.)} of \Go{en-F37-s5}{§ 5},
\[\begin{aligned} \frac{Q_\lambda(x, y)^2}{(x-y)^2} &= \wp(u-v)\wp(u+v-2\alpha)-e_\lambda(\wp(u-v)+\wp(u+v-2\alpha))+e_\lambda^2 \\ &= (\wp(u-v)-e_\lambda)(\wp(u+v-2\alpha)-e_\lambda). \end{aligned}\]
To determine the sign, I set \(x = y\) in the preceding formulas. This gives\FA{q-F37-15-17}
\[\left\{\begin{gathered} S(x) = R(x)\wp(2u-2\alpha), \quad T(x) = \sqrt{R(x)^3}\wp'(2u-2\alpha), \\ Q_\lambda(x) = \sqrt{R(x)}\frac{\sigma_\lambda}{\sigma}(2u-2\alpha). \end{gathered}\right. \tag{17.}\]
Since \(\sqrt{R(x)} = \varphi'(u) = \varphi''(\alpha)(u-\alpha)+\cdots\), the last formula, on setting \(u = \alpha\), \(x = \varphi(\alpha) = a\), becomes \(R'(a) = 2\varphi''(\alpha)\). Thus by equation \Go{en-q-F37-15-7}{(7.)} the sign is correct. If, for example, \(\varphi(u) = \wp(u)\), then by \Go{en-q-F37-5-42}{(42.)} of \Go{en-F37-s5}{§ 5},\FA{q-F37-15-18}
\[\left\{\begin{aligned} \frac{\sigma_\lambda(2u)}{\sigma(u)^4} &= (\wp(u)-e_\lambda)^2-(e_\lambda-e_\mu)(e_\lambda-e_\nu) = -P_\lambda(\wp(u)), \\ \frac{\sigma_\lambda(u+v)\sigma_\lambda(u-v)}{\sigma(u)^2\sigma(v)^2} &= (\wp(u)-e_\lambda)(\wp(v)-e_\lambda)-(e_\lambda-e_\mu)(e_\lambda-e_\nu) \\ &= -P_\lambda(\wp(u), \wp(v)). \end{aligned}\right. \tag{18.}\]

The simplest way to find the formulas to which these relations reduce when \(\varphi(u) = \wp(u)\) is as follows: choose \(\varkappa\) and \(\lambda\) so that the function \(\wp'(\xi)-\varkappa\wp(\xi)-\lambda\) of the variable \(\xi\) vanishes at the two values \(\xi = u\) and \(v\). It then vanishes also at \(\xi = w\) if
\[u+v+w = 0.\tag{19.}\]
Therefore \(4\eta^3-g_2\eta-g_3-(\varkappa\eta+\lambda)^2\) vanishes at \(\eta = \wp(u)\), \(\wp(v)\), and \(\wp(w)\), so that
\[4\eta^3-g_2\eta-g_3-4(\eta-\wp(u))(\eta-\wp(v))(\eta-\wp(w)) = (\varkappa\eta+\lambda)^2.\]
Hence the determinant of this quadratic function of \(\eta\) vanishes:\FA{q-F37-15-20}
\[\left\{\begin{aligned} &(\wp(v)\wp(w)+\wp(w)\wp(u)+\wp(u)\wp(v)+\frac{1}{4}g_2)^2 \\ &\qquad -4(\wp(u)+\wp(v)+\wp(w))(\wp(u)\wp(v)\wp(w)-\frac{1}{4}g_3) = 0. \end{aligned}\right. \tag{20.}\]
\NFolio{F37}{185}Arranging in powers of \(z = \wp(w)\) gives
\[\begin{aligned} (\wp(u)-\wp(v))^2z^2-((\wp(u)+\wp(v))(2\wp(u)\wp(v)-\tfrac{1}{2}g_2)-g_3)z & \\ +(\wp(u)\wp(v)+\tfrac{1}{4}g_2)^2+g_3(\wp(u)+\wp(v)) &= 0. \end{aligned}\]
Since the roots of this quadratic equation are \(\wp(u+v)\) and \(\wp(u-v)\), it gives formulas \Go{en-q-F37-15-15}{(15.)} and \Go{en-q-F37-15-16}{(16.)} for the sum and product of these two expressions.

Any two elliptic functions of degree two with the same periods, \(x = \varphi(u)\) and \(y = \psi(u)\), satisfy a biquadratic equation \(F(x, y) = 0\). I assume there is no bilinear equation between \(x\) and \(y\). Thus if, in analogy with equations \Go{en-q-F37-15-1}{(1.)},\FA{q-F37-15-21}
\[\psi(2\beta-u) = \psi(u), \quad \psi'(2\beta-u) = -\psi'(u), \tag{21.}\]
then\FA{q-F37-15-22}
\[2\alpha-2\beta = 2w\tag{22.}\]
is not a period. Since the functions \(\psi(2\alpha-u)-\psi(u)\) and \(\varphi'(u)\) both vanish at the four values for which \(2u \equiv 2\alpha\), the quotient \(\varphi'(u):(\psi(2\alpha-u)-\psi(u))\) becomes infinite only at the two points \(u_0\) and \(u_1 = 2\alpha-u_0\) where \(\varphi(u)\) does, but to second order; and in its expansions in powers of \(u-u_0\) and \(u-u_1\), the coefficients of \((u-u_0)^{-2}\) and \((u-u_1)^{-2}\) are equal. But there are only three linearly independent functions of this kind. In this way we get three equations of the form
\[\left\{\begin{aligned} \frac{2\varphi'(u)}{\psi(2\alpha-u)-\psi(u)} &= Ax^2+2Bx+C, \\ \frac{-\varphi'(u)(\psi(2\alpha-u)+\psi(u))}{\psi(2\alpha-u)-\psi(u)} &= A'x^2+2B'x+C', \\ \frac{2\varphi'(u)\psi(2\alpha-u)\psi(u)}{\psi(2\alpha-u)-\psi(u)} &= A''x^2+2B''x+C'', \end{aligned}\right. \tag{23.}\]
and the same holds also when \(u_0\) and \(u_1\) coincide. It follows that \(F(x, y) = 0\) and \(F_2(x, y) = -\varphi'(u)\), so, since
\[F_1(x, y)\varphi'(u)+F_2(x, y)\psi'(u) = 0,\]
we have\FA{q-F37-15-24}
\[F_1(x, y) = \frac{dy}{du} = \psi'(u), \quad F_2(x, y) = -\frac{dx}{du} = -\varphi'(u),\tag{24.}\]
and hence
\[\frac{dx}{du} = \sqrt{R(x)}, \quad \frac{dy}{du} = \sqrt{R_1(y)}. \tag{25.}\]
Since the sum of the two values at which \(x' = \varphi(u+w)\) becomes infinite is \(2\beta\), a bilinear equation holds between \(x'\) and \(y\), and since \NFolio{F37}{186}also \(\frac{dx'}{du} = \sqrt{R(x')}\), we have thus shown (directly from the theory of elliptic functions) that \(R(x)\) and \(R_1(y)\) have equal invariants. Thus the invariants \(g_2\) and \(g_3\) of the function of degree four \(R(x)\), which is the square of the derivative of an elliptic function of degree two \(x = \varphi(u)\), depend only on the periods of \(\varphi(u)\) and not on the choice of the function itself.

If \(x = \varphi(u)\) and \(y = \psi(u)\) are given, then the function \(F(x, y)\) is determined only up to a constant factor. In what follows I always assume that this factor has been chosen so that equations \Go{en-q-F37-15-24}{(24.)} hold. By equations \Go{en-q-F37-15-1}{(1.)} and \Go{en-q-F37-15-21}{(21.)}, \(y = \psi(u)\) and \(y = \psi(2\alpha-u)\) are the two roots of the equation \(F(\varphi(u), y) = 0\), and \(x = \varphi(u)\) and \(x = \varphi(2\beta-u)\) are those of the equation \(F(x, \psi(u)) = 0\). Thus \(b = \psi(\beta)\) is a root of the equation \(R_1(y) = 0\) and \(a' = \varphi(\beta)\) is the double root of the equation \(F(x, b) = 0\). But by formulas \Go{en-q-F37-10-9}{(9.)} and \Go{en-q-F37-10-10}{(10.)} of \Go{en-F37-s10}{§ 10},
\[s = \frac{S(a')}{F_2(a', b)^2}, \quad t = \frac{T(a')}{F_2(a', b)^3}\]
are the invariants of \(F(x, y)\). Thus setting \(u = \beta\), \(x = a'\) in equations \Go{en-q-F37-15-17}{(17.)} gives\FA{q-F37-15-26}
\[s = \wp(2w), \quad t = \wp'(2w). \tag{26.}\]
By \Go{en-F37-s9}{§ 9} there are four functions \(F(x, y)\) with covariants \(R(x)\) and \(R_1(y)\) and invariants \(s\) and \(t\). If \(x = \varphi(u)\), the three functions different from \(F(x, y)\) each vanish for one of the three functions \(y = \psi(u+\omega_\lambda)\), for which \(2\beta\) has the same value as for \(\psi(u)\).

If \(z\) is the function \Go{en-q-F37-15-2}{(2.)}, so that \(\frac{dz}{dv} = \sqrt{\varrho(z)}\), and if we set
\[\left(\frac{dz}{dv}\right)^2\bar{s} = \sigma(z), \quad \left(\frac{dz}{dv}\right)^3\bar{t} = \tau(z),\]
then by \Go{en-q-F37-7-5}{(5.)} and \Go{en-q-F37-7-6}{(6.)} of \Go{en-F37-s7}{§ 7}, \(\bar{s}\) and \(\bar{t}\) are the invariants of the function \(\bar{F}\) defined by the equation
\[\frac{dz}{dv}\bar{F}(x, y) = f(x, y, z),\tag{27.}\]
and by \Go{en-q-F37-15-17}{(17.)},
\[\bar{s} = \wp(2v+2w), \quad \bar{t} = \wp'(2v+2w). \tag{28.}\]
Now since \(\bar{F}\) also has the covariants \(R(x)\) and \(R_1(y)\), and since the quantity \Go{en-q-F37-15-22}{(22.)} becomes \(2v+2w\) when we replace \(\psi(u)\) by \(\psi(u+v)\), the equation \(\bar{F}(x, \psi(u+v)) = 0\) is satisfied by \(\varphi(u)\) or by one of the three functions \(\varphi(u+\omega_\lambda)\). But at \(v = 0\) it is satisfied by \(x = \varphi(u)\), so, \NFolio{F37}{187}as continuity shows, the function \(\varphi(u)\) must always satisfy it. Differentiating the equation \(f(x,\penalty300  y,\penalty300  z) = 0\) with respect to \(v\) gives \(\frac{\partial f}{\partial y}\frac{\partial y}{\partial v}+\frac{\partial f}{\partial z}\frac{\partial z}{\partial v} = 0\). Hence the following theorem:

II. \emph{If \(x = \varphi(u)\) and \(y = \psi(u)\) satisfy the equation \(F(x, y) = 0\), and if the constant factor of \(F\) is chosen so that \(\frac{\partial F}{\partial x} = 2\frac{dy}{du}\), \(\frac{\partial F}{\partial y} = -2\frac{dx}{du}\), then}
\[x = \varphi(u), \quad y = \psi(u+v), \quad z = \frac{\sigma'}{\sigma}(v+2w)-\frac{\sigma'}{\sigma}(v)-\frac{\sigma'}{\sigma}(2w)\]
\emph{satisfy the equation \(f(x,\penalty300  y,\penalty300  z) = 0\), and}
\[\frac{\partial f}{\partial x} = 2\frac{\partial y}{\partial u}\frac{\partial z}{\partial v}, \quad \frac{\partial f}{\partial y} = -2\frac{\partial x}{\partial u}\frac{\partial z}{\partial v}, \quad \frac{\partial f}{\partial z} = 2\frac{\partial x}{\partial u}\frac{\partial y}{\partial u}. \tag{29.}\]

In a less explicit form, the theorem reads:

III. \emph{If the indecomposable biquadratic equation}
\[(Ax^2+2Bx+C)y^2+2(A'x^2+2B'x+C')y+(A''x^2+2B''x+C'') = 0\]
\emph{is a particular integral of the differential equation}
\[\frac{dx}{\sqrt{R(x)}} = \frac{dy}{\sqrt{R_1(y)}},\]
\emph{then}
\[\begin{vmatrix} 0 & 1 & -x & -y & xy \\ 1 & A & B & A' & B'+\lambda \\ -x & B & C & B'-\lambda & C' \\ -y & A' & B'-\lambda & A'' & B'' \\ xy & B'+\lambda & C' & B'' & C'' \end{vmatrix} = 0\]
\emph{is its general integral.}

To illustrate this theory by an example, let
\[x = \wp(u), \quad y = \tfrac{1}{2}\frac{\wp'(u)-\wp'(2w)}{\wp(u)-\wp(2w)}.\]
Then \(\alpha = 0\), \(\beta = -w\), and further
\[\frac{\varphi'(u)}{\psi(-u)-\psi(u)} = s-x, \quad \psi(u)+\psi(-u) = \frac{t}{s-x}, \quad \psi(u)\psi(-u) = \frac{x^2+xs+s^2-\frac{1}{4}g_2}{s-x},\]
so that (cf. \Go{en-q-F37-1-13}{(13.)} of \Go{en-F37-s1}{§ 1})
\[F(x, y) = 2(s-x)y^2-2ty+2x^2+2sx+2s^2-\tfrac{1}{2}g_2. \tag{30.}\]

If \(\psi(u) = \varphi(u+w)\), so that \(\psi(2\alpha-u) = \varphi(u-w)\), then \(F(x, y)\) is symmetric; and conversely, if \(F(x, y)\) is symmetric, the differential equation \Go{en-q-F37-15-13}{(13.)} shows that \(\psi(u) = \varphi(u+w)\). The quantity \(w\) determined by this equation is one of the four quantities, differing by half-periods, that satisfy the condition \(2w \equiv 2\alpha-2\beta\). Setting \(u+w = v\) and comparing formula \Go{en-q-F37-15-11}{(11.)} with formula \Go{en-q-F37-14-19}{(19.)} \NFolio{F37}{188}of \Go{en-F37-s14}{§ 14} shows that \(p = \wp(w)\). Differentiating equation \Go{en-q-F37-14-14}{(14.)} of \Go{en-F37-s14}{§ 14} gives, by \Go{en-q-F37-14-13}{(13.)} of \Go{en-F37-s14}{§ 14}, \(\frac{dq}{dp} = -2n\). Therefore\FA{q-F37-15-31}
\[p = \wp(w), \quad q = \wp'(w), \quad n = -\tfrac{1}{2}\frac{\wp''(w)}{\wp'(w)}. \tag{31.}\]
For if \(q\), and hence \(n\) as well, had the opposite sign, then by formula \Go{en-q-F37-15-4}{(4.)} \(n\) would not be a root of the equation \(\varrho(z) = 0\).

If, for example, \(x = \wp(u)\), \(y = \wp(u+w) = \wp(v)\), then by equation \Go{en-q-F37-15-20}{(20.)},\FA{q-F37-15-32}
\[\left\{\begin{aligned} \tfrac{1}{2}qF(x, y) &= (xy+p(x+y)+\tfrac{1}{4}g_2)^2-4(x+y+p)(pxy-\tfrac{1}{4}g_3) \\ &= ((x-p)(y-p)-3p^2+\tfrac{1}{4}g_2)^2-q^2(x+y+p). \end{aligned}\right. \tag{32.}\]
Equations \Go{en-q-F37-15-24}{(24.)} are easily verified using \Go{en-q-F37-15-8}{(8.)}.

If \(u\), \(v\), \(w\) are independent variables, then the left-hand side of equation \Go{en-q-F37-15-20}{(20.)} vanishes when \(u \pm v \pm w = 0\). It is therefore equal to
\[\frac{\sigma(u+v+w)\sigma(u-v-w)\sigma(-u+v-w)\sigma(-u-v+w)}{\sigma(u)^4\sigma(v)^4\sigma(w)^4}. \tag{33.}\]
But
\[\left\{\begin{aligned} &-2\sigma(u+v+w+r)\sigma(u-v-w+r)\sigma(-u+v-w+r)\sigma(-u-v+w+r) \\ &\quad = \sigma(2u)\sigma(2v)\sigma(2w)\sigma(2r)+\sum m_\lambda\sigma_\lambda(2u)\sigma_\lambda(2v)\sigma_\lambda(2w)\sigma_\lambda(2r),\end{aligned}\right. \tag{34.}\]
so at \(r = 0\),
\[\left\{\begin{aligned} -2\sigma(u+v+w)\sigma(u-v-w)\sigma(-u+v-w)\sigma(-u-v+w) & \\ = \sum m_\lambda\sigma_\lambda(2u)\sigma_\lambda(2v)\sigma_\lambda(2w). \end{aligned}\right. \tag{35.}\]
Consequently
\[F(x, y) = \sum m_\lambda\frac{\sigma_\lambda(2u)\sigma_\lambda(2v)\sigma_\lambda(2w)}{\sigma(u)^4\sigma(v)^4\sigma(2w)}.\]
Expanding this equation in powers of \(w\) and comparing coefficients of \(w^{-1}\) gives
\[-2(x-y)^2 = \sum m_\lambda\frac{\sigma_\lambda(2u)\sigma_\lambda(2v)}{\sigma(u)^4\sigma(v)^4}.\]
By formula \Go{en-q-F37-15-18}{(18.)}, then,
\[F(x, y)+2\mu(x-y)^2 = \sum m_\lambda P_\lambda(x)P_\lambda(y)\left(\frac{\sigma_\lambda}{\sigma}(2w)-\mu\right).\]
Thus determinant \Go{en-q-F37-14-6}{(6.)} of \Go{en-F37-s14}{§ 14} vanishes for the three values \(\frac{\sigma_\lambda}{\sigma}(2w)\), and so
\[2\mu^3-2n\mu^2+(n^2-3s)\mu+t = 2\prod\limits_{\lambda}\left(\mu-\frac{\sigma_\lambda}{\sigma}(2w)\right). \tag{36.}\]
Now since any indecomposable biquadratic form can be transformed into form \Go{en-q-F37-15-32}{(32.)} (by putting \(R(x)\) and \(R_1(y)\) into normal form), formulas \Go{en-q-F37-15-26}{(26.)} and \Go{en-q-F37-15-31}{(31.)} have been proved again.

\UnitStart{F103}{1}{1891. Potential Functions with Vanishing Hessian}{1}
\Source{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften und der Georg-Augusts-Universität zu Göttingen}, 1891, pp.~323–338}
\NFolio{F103}{323}\ChapTitle{On Potential Functions Whose Hessian Determinant Vanishes}
\Center{By}
\Center{\textbf{G. Frobenius} in Zurich.}
\Center{(Presented by Mr. F. Klein).}
If the three partial derivatives of the first order of a potential function are not independent of one another, then the equation that holds between them represents a minimal surface, if one regards those derivatives themselves as coordinates. For this interesting theorem, which Mr. Weingarten derived a short time ago (1890) in these Nachrichten, I will develop another proof here, and at the same time report some further results connected with this investigation.

\Head{\SecMark{F103-s1}{§ 1}§ 1.}
Let \(x_1,\penalty300  x_2,\penalty300  x_3\) be three independent variables, \(s\) a function of them, \(s_\alpha = \frac{\partial s}{\partial x_\alpha}\) and \(s_{\alpha\beta} = s_{\beta\alpha} = \frac{\partial^2 s}{\partial x_\alpha \partial x_\beta}\). If the Hessian determinant of \(s\) vanishes,
\[|s_{\alpha\beta}| = 0, \qquad (\alpha, \beta = 1, 2, 3),\tag{1}\]
then there holds between \(s_1,\penalty300  s_2,\penalty300  s_3\) an equation
\[\Phi(s_1, s_2, s_3) = 0. \tag{2}\]
Regarding this as the equation of a surface, I denote the direction cosines of its normal at the point \(s_1,\penalty300  s_2,\penalty300  s_3\) by \(r_1,\penalty300  r_2,\penalty300  r_3\) and set \(r_{\alpha\beta} = \frac{\partial r_\alpha}{\partial x_\beta}\). Since the coordinates \(s_\alpha\) of the points of this surface are represented as functions of \emph{three} independent variables \(x_\beta\), the variability of the quantities \(s_\alpha\) is in general not restricted if one assumes an arbitrary equation between the quantities \(x_\beta\), for example if one regards one of them as constant. Now if \(s_\alpha + ds_\alpha\) is the point infinitely near to \(s_\alpha\) on a line of curvature of the surface (2), and if \(\varrho\) is the corresponding principal radius of curvature, then the following equations hold:
\[\varrho\, dr_\alpha - ds_\alpha = 0, \quad \sum\limits_{\beta} (\varrho r_{\alpha\beta} - s_{\alpha\beta}) dx_\beta = 0 \qquad (\alpha = 1, 2, 3). \tag{3}\]
Since one can satisfy these three homogeneous linear \NFolio{F103}{324}equations between the differentials \(dx_\beta\) even when the differential of an arbitrary function of the quantities \(x_\beta\) vanishes, all determinants of order two in the system of their coefficients must be zero. So the sum of the three principal minors must vanish too:
\[\begin{aligned} & (\varrho r_{22} - s_{22})(\varrho r_{33} - s_{33}) - (\varrho r_{23} - s_{23})(\varrho r_{32} - s_{32}) \\ + & (\varrho r_{33} - s_{33})(\varrho r_{11} - s_{11}) - (\varrho r_{31} - s_{31})(\varrho r_{13} - s_{13}) \\ + & (\varrho r_{11} - s_{11})(\varrho r_{22} - s_{22}) - (\varrho r_{12} - s_{12})(\varrho r_{21} - s_{21}) = 0. \end{aligned}\]
If one denotes the left-hand side of this equation by\FA{q-F103-1-4}
\[a' \varrho^2 - c' \varrho + b' = 0, \tag{4}\]
then
\[\begin{aligned} c' &= r_{11} (s_{22} + s_{33} + s_{11}) - r_{11} s_{11} - r_{12} s_{21} - r_{21} s_{12} + \cdots \\ &= (r_{11} + r_{22} + r_{33}) (s_{11} + s_{22} + s_{33}) - \sum\limits_{\alpha, \beta} r_{\alpha\beta} s_{\beta\alpha}. \end{aligned}\]
So if for short one sets\FA{q-F103-1-5}
\[a = r_{11} + r_{22} + r_{33}, \quad b = s_{11} + s_{22} + s_{33}, \tag{5}\]
then\FA{q-F103-1-6}
\[\sum\limits_{\alpha, \beta} r_{\alpha\beta} s_{\beta\alpha} = ab - c'. \tag{6}\]

But if one differentiates the equation\FA{q-F103-1-7}
\[\sum\limits_{\alpha} r_\alpha s_{\alpha\beta} = 0\tag{7}\]
with respect to \(x_\beta\), one finds
\[\sum\limits_{\alpha} r_{\alpha\beta} s_{\alpha\beta} + \sum\limits_{\alpha} r_\alpha s_{\alpha\beta\beta} = 0,\]
and so, because \(s_{\alpha\beta} = s_{\beta\alpha}\),
\[\sum\limits_{\alpha, \beta} r_{\alpha\beta} s_{\beta\alpha} = - \sum\limits_{\alpha} r_\alpha \frac{\partial b}{\partial x_\alpha}\]
and hence
\[c' = \sum r_\alpha \frac{\partial b}{\partial x_\alpha} + b \sum \frac{\partial r_\alpha}{\partial x_\alpha}\]
or\FA{q-F103-1-8}
\[c' = \sum \frac{\partial (b r_\alpha)}{\partial x_\alpha}. \tag{8}\]
Now if \(s\) is a potential function, so that \(b = 0\), then \(c' = 0\) too, and consequently, by formula \Go{en-q-F103-1-4}{(4)}, the equation \(\Phi = 0\) \NFolio{F103}{325}represents a minimal surface. For it cannot happen in this case that all coefficients of equation \Go{en-q-F103-1-4}{(4)} vanish. Indeed, since
\[\begin{aligned} a' &= r_{22} r_{33} - r_{23} r_{32} + r_{33} r_{11} - r_{31} r_{13} + r_{11} r_{22} - r_{12} r_{21}, \\ b' &= s_{22} s_{33} - s_{23}^2 + s_{33} s_{11} - s_{31}^2 + s_{11} s_{22} - s_{12}^2,\end{aligned} \tag{9}\]
we have\FA{q-F103-1-10}
\[b^2 - 2b' = \sum\limits_{\alpha, \beta} s_{\alpha\beta}^2. \tag{10}\]
So if \(s\) is real, \(b'\) cannot vanish together with \(b\).

But for the surface (2) to be a minimal surface it is not necessary that \(b = 0\), but only, if one sets
\[D\varphi = \sum r_\alpha \frac{\partial \varphi}{\partial x_\alpha},\tag{11}\]
that \(b\) satisfy the partial differential equation \(D\varphi = -a\varphi\). This can be integrated as follows: By equation \Go{en-q-F103-1-7}{(7)}, because \(s_{\alpha\beta} = s_{\beta\alpha}\), the functions \(s_\beta\) are three particular integrals of the differential equation \(D\varphi = 0\), two of which are independent, and hence its general integral is an arbitrary function of the quantities \(s_\beta\). For example, since \(r_\beta\) is a function of the coordinates \(s_\alpha\), we have \(Dr_\beta = 0\) or\FA{q-F103-1-12}
\[\sum\limits_{\alpha} r_\alpha r_{\beta\alpha} = 0. \tag{12}\]
If one denotes the minors of the determinant (1) by \(S_{\alpha\beta}\), then by equations \Go{en-q-F103-1-7}{(7)} \(S_{\alpha\beta} = k r_\alpha r_\beta\), and because\FA{q-F103-1-13}
\[\sum\limits_{\alpha} r_\alpha^2 = 1,\tag{13}\]
we have \(b' = \sum S_{\alpha\alpha} = k\), and so
\[S_{\alpha\beta} = b' r_\alpha r_\beta. \tag{14}\]
Now \(S_{11},\penalty300  S_{21},\penalty300  S_{31}\) are the three determinants that can be formed from the partial derivatives of the first order of the two functions \(s_2\) and \(s_3\), and hence there holds between them the equation \(\sum \frac{\partial S_{\alpha 1}}{\partial x_\alpha} = 0\) or \(\sum \frac{\partial (b' r_\alpha r_1)}{\partial x_\alpha} = 0\); and so, because by equation \Go{en-q-F103-1-12}{(12)} \(\sum r_\alpha \frac{\partial r_1}{\partial x_\alpha} = 0\), it follows that
\[\sum \frac{\partial (b' r_\alpha)}{\partial x_\alpha} = 0, \quad Db' = -ab'.\]
\NFolio{F103}{326}Hence
\[\sum r_\alpha \frac{\partial \left( \frac{b}{b'} \right)}{\partial x_\alpha} = \frac{c'}{b'} = \frac{1}{\varrho'} + \frac{1}{\varrho''}\]
is the sum of the two principal curvatures. Now if \(b\) is to satisfy the condition \(c' = 0\) or \(Db = -ab\), then \(D\left(\frac{b}{b'}\right) = 0\), and hence \(\frac{b}{b'}\) is a function of the coordinates \(s_\alpha\). So if one sets \(e_{\alpha\beta} = 1\) or 0, according as \(\alpha = \beta\) or not, one has the theorem:

If the Hessian determinant \(|s_{\alpha\beta}|\) of a function \(s\) of three parameters vanishes, then there holds an equation between its partial derivatives of the first order \(s_\alpha\). For this equation to represent a minimal surface, it is necessary and sufficient that the sum of the reciprocals of the two roots of the equation \(\frac{1}{\lambda} |s_{\alpha\beta} - \lambda e_{\alpha\beta}| = 0\) be a function of the coordinates \(s_\alpha\).

The coefficient \(a'\) in equation \Go{en-q-F103-1-4}{(4)} can be represented in a way similar to the one that formula \Go{en-q-F103-1-8}{(8)} gives for the coefficient \(c'\). For with the help of equation \Go{en-q-F103-1-12}{(12)} one finds
\[Da = \sum\limits_{\alpha, \beta} r_\alpha \frac{\partial r_{\beta\beta}}{\partial x_\alpha} = \sum r_\alpha \frac{\partial r_{\beta\alpha}}{\partial x_\beta} = - \sum r_{\alpha\beta} r_{\beta\alpha} = -a^2 + 2a'\]
and accordingly
\[\sum\limits_{\alpha} \frac{\partial (a r_\alpha)}{\partial x_\alpha} = 2a', \quad Da = 2a' - a^2.\]
Finally, since by equation \Go{en-q-F103-1-4}{(4)} \(\frac{a'}{b'}\) and \(\frac{c'}{b'}\) are functions of the coordinates \(s_\alpha\), we have \(D\left(\frac{a'}{b'}\right) = 0\) and \(D\left(\frac{c'}{b'}\right) = 0\), and this gives the formulas\FA{q-F103-1-15}
\[\begin{aligned} Da' &= -aa', & Db' &= -ab', & Dc' &= -ac', \\ Da &= 2a' - a^2, & Db &= c' - ab, & Dc &= -ac. \end{aligned} \tag{15}\]
The last of them, which I have included for the sake of completeness, refers to a quantity \(c\) that I will use only later, and that is defined as follows: From equation \Go{en-q-F103-1-13}{(13)} it follows that
\[\sum\limits_{\alpha} r_\alpha r_{\alpha\beta} = 0\tag{16}\]
and from this in conjunction with (12) that \(\sum r_\alpha (r_{\alpha\beta} - r_{\beta\alpha}) = 0\), and so\Fn{If the quantities \(r_\alpha\) are three arbitrary functions of the variables \(x_\beta\), then the Pfaffian differential expression \(\sum r_\alpha dx_\alpha\) has class 1 if the three quantities \(r_{\alpha\beta} - r_{\beta\alpha}\) vanish, class 2 if this is not the case but the quantity \(c = r_1 (r_{23} - r_{32}) + r_2 (r_{31} - r_{13}) + r_3 (r_{12} - r_{21}) = 0\), and class 3 if \(c\) is different from zero. By equation \Go{en-q-F103-1-17}{(17)} the expression investigated above never has class 2.}\NFolio{F103}{327}\FA{q-F103-1-17}
\[\frac{r_{23} - r_{32}}{r_1} = \frac{r_{31} - r_{13}}{r_2} = \frac{r_{12} - r_{21}}{r_3} = c, \tag{17}\]
so that
\[\begin{aligned} c &= r_1 (r_{23} - r_{32}) + r_2 (r_{31} - r_{13}) + r_3 (r_{12} - r_{21}), \\ c^2 &= (r_{23} - r_{32})^2 + (r_{31} - r_{13})^2 + (r_{12} - r_{21})^2.\end{aligned} \tag{18}\]
From the identical equation
\[\frac{\partial (r_{23} - r_{32})}{\partial x_1} + \frac{\partial (r_{31} - r_{13})}{\partial x_2} + \frac{\partial (r_{12} - r_{21})}{\partial x_3} = 0\]
there follows, then, the relation \(Dc = -ac\). From equations \Go{en-q-F103-1-15}{(15)} one derives the important relations
\[D\left(\frac{a}{2a'}\right) = 1, \quad D\left(\frac{b}{c'}\right) = 1. \tag{19}\]
The same differential equation \(D\varphi = 1\) is also satisfied by each of the two roots of the equation \(a'\lambda^2 - a\lambda + 1 = 0\), and also by the expression \(\sum r_\alpha x_\alpha\).

\Head{\SecMark{F103-s2}{§ 2}§ 2.}
Since one cannot conclude from the equation \(c' = 0\) that \(b = 0\), the theorem we have developed is not yet enough to solve the problem of finding all potential functions whose Hessian determinant vanishes. To reach this goal, Mr. Weingarten states the following further theorem:

If \(\Delta\varphi\) is the second differential parameter of the function \(\varphi(s_1,\penalty300  s_2,\penalty300  s_3)\) for the surface \(\Phi = 0\), then
\[t = \sum s_\alpha x_\alpha - s\tag{1}\]
is a function of the coordinates \(s_\alpha\) which satisfies the equation \(\Delta t = 0\).

For the second differential parameter Mr. Beltrami (Math. Ann. vol. 1, p. 581) has given the expression
\[\Delta \varphi = \sum \frac{\partial^2 \varphi}{\partial s_\alpha^2} - \sum r_\alpha r_\beta \frac{\partial^2 \varphi}{\partial s_\alpha \partial s_\beta} - \left( \frac{1}{\varrho'} + \frac{1}{\varrho''} \right) \sum r_\alpha \frac{\partial \varphi}{\partial s_\alpha}.\]
\NFolio{F103}{328}If one uses the three linear differential parameters
\[\Delta_\alpha \varphi = \frac{\partial \varphi}{\partial s_\alpha} - r_\alpha \sum\limits_{\beta} r_\beta \frac{\partial \varphi}{\partial s_\beta}, \tag{2}\]
then one can bring this equation into the elegant form
\[\Delta \varphi = \sum \Delta_\alpha^2 \varphi,\tag{3}\]
as I will show before long in a more detailed paper. The sign \(\Delta_\alpha^2 \varphi\) here means \(\Delta_\alpha (\Delta_\alpha \varphi)\), that is, the operation \(\Delta_\alpha\) is to be applied to the expression \(\Delta_\alpha \varphi\). The proof of the theorem stated above rests on the following identical equation (cf. Borchardt, Crelle's Journ. vol. 30, p. 44, (9)):

If \(|\lambda e_{\alpha\beta} - a_{\alpha\beta}| = \lambda^3 - a\lambda^2 + a'\lambda - a''\) is the characteristic determinant of the bilinear form \(f = \sum a_{\alpha\beta} u_\alpha v_\beta\), and if \(f^0 = \sum u_\lambda v_\lambda\), \(f' = \sum \frac{\partial f}{\partial v_\lambda} \frac{\partial f}{\partial u_\lambda}\), then the adjoint form of \(f\) is\FA{q-F103-2-4}
\[- \begin{vmatrix} 0 & u_1 & u_2 & u_3 \\ v_1 & a_{11} & a_{12} & a_{13} \\ v_2 & a_{21} & a_{22} & a_{23} \\ v_3 & a_{31} & a_{32} & a_{33} \end{vmatrix} = f' - af + a'f^0. \tag{4}\]
If one applies this theorem to the quadratic form \(\sum s_{\alpha\beta} u_\alpha u_\beta\), whose adjoint form is \(\sum S_{\alpha\beta} u_\alpha u_\beta = b' (\sum r_\alpha u_\alpha)^2\), and if one sets
\[s'_{\alpha\beta} = \sum\limits_{\lambda} s_{\alpha\lambda} s_{\beta\lambda}, \tag{5}\]
then one gets\FA{q-F103-2-6}
\[\sum s'_{\alpha\beta} u_\alpha u_\beta = \sum\limits_{\alpha} (\sum\limits_{\beta} s_{\alpha\beta} u_\beta)^2 = b \sum s_{\alpha\beta} u_\alpha u_\beta - b' \sum u_\alpha^2 + b' (\sum r_\alpha u_\alpha)^2, \tag{6}\]
or, replacing \(u_\alpha\) by \(dx_\alpha\),
\[\sum ds_\alpha^2 = b \sum ds_\alpha dx_\alpha - b' \sum dx_\alpha^2 + b' (\sum r_\alpha dx_\alpha)^2. \tag{7}\]
Now if one sets \(\frac{\partial t}{\partial s_\alpha} = t_\alpha\), then it follows from \(dt = \sum x_\alpha ds_\alpha = \sum t_\alpha ds_\alpha\) and \(\sum r_\alpha ds_\alpha = 0\) that \(x_\alpha - t_\alpha = p r_\alpha\), where \(p\) is a factor of proportionality. Hence
\[\Delta_\alpha t = t_\alpha - r_\alpha \sum r_\beta t_\beta = x_\alpha - p r_\alpha - r_\alpha \sum r_\beta (x_\beta - p r_\beta),\]
and so
\[\Delta_\alpha t = x_\alpha - r_\alpha \sum\limits_{\beta} r_\beta x_\beta. \tag{8}\]
One arrives at the same result by means \NFolio{F103}{329}of the formula\FA{q-F103-2-9}
\[b' \Delta_\alpha \varphi = b \frac{\partial \varphi}{\partial x_\alpha} - \sum\limits_{\beta} s_{\alpha\beta} \frac{\partial \varphi}{\partial x_\beta}, \tag{9}\]
which follows from equation \Go{en-q-F103-2-6}{(6)} and the relations
\[\frac{\partial \varphi}{\partial x_\alpha} = \sum\limits_{\beta} s_{\alpha\beta} \frac{\partial \varphi}{\partial s_\beta}, \quad \sum\limits_{\beta} s_{\alpha\beta} \frac{\partial \varphi}{\partial x_\beta} = \sum\limits_{\beta} s'_{\alpha\beta} \frac{\partial \varphi}{\partial s_\beta}.\]

If one sets \(\sum r_\beta x_\beta = r\), then, as remarked above, \(Dr = \sum r_\alpha \frac{\partial r}{\partial x_\alpha} = 1\). Since furthermore \(\sum\limits_{\alpha} r_\alpha s_{\alpha\beta} = 0\), we have
\[\begin{gathered} b' \Delta t = \sum b' \Delta_\alpha (\Delta_\alpha t) = b \sum\limits_{\alpha} \frac{\partial (x_\alpha - r r_\alpha)}{\partial x_\alpha} - \sum\limits_{\alpha, \beta} s_{\alpha\beta} \frac{\partial (x_\alpha - r r_\alpha)}{\partial x_\beta} = \\ 3b - b - br \sum r_{\alpha\alpha} - \sum s_{\alpha\alpha} + r \sum s_{\alpha\beta} r_{\alpha\beta}, \end{gathered}\]
and so by \Go{en-q-F103-1-5}{(5)} and (6) of \Go{en-F103-s1}{§ 1}\FA{q-F103-2-10}
\[b' \Delta t = b - c' (\sum r_\alpha x_\alpha), \quad - \frac{b' \Delta t}{r^2} = \sum \frac{\partial \left( \frac{b r_\alpha}{r} \right)}{\partial x_\alpha}. \tag{10}\]
So if \(b = 0\) and accordingly also \(c' = 0\), then \(\Delta t = 0\) too.

Now Mr. Weingarten's theorems can be reversed. Let \(s_1,\penalty300  s_2,\penalty300  s_3\) be rectangular coordinates, let \(\Phi(s_1,\penalty300  s_2,\penalty300  s_3) = 0\) be the equation of a surface and \(t\) an arbitrary function of the coordinates \(s_\alpha\). If one then computes the four quantities \(s_\alpha\) and \(p\) from the four equations \(t_\alpha + p r_\alpha = x_\alpha\) and \(\Phi = 0\), and substitutes the values found into the expression \(s = \sum s_\alpha x_\alpha - t\), then \(s\) becomes a function of the variables \(x_\alpha\) whose partial derivatives are \(\frac{\partial s}{\partial x_\alpha} = s_\alpha\), and by the equation \(\Phi = 0\) the determinant \(|s_{\alpha\beta}|\) vanishes. Now if the equation \(\Phi = 0\) represents a minimal surface, then \(c' = 0\), and if furthermore \(t\) satisfies the differential equation \(\Delta\varphi = 0\), then by formula \Go{en-q-F103-2-10}{(10)} \(b = 0\) as well, and so \(s\) is a potential function.

If one wants to carry out the transformation of the second differential parameter in general, then formula \Go{en-q-F103-2-9}{(9)} gives
\[\begin{aligned} b' \Delta(\varphi) &= \sum\limits_{\alpha} b \frac{\partial \Delta_\alpha(\varphi)}{\partial x_\alpha} - \sum\limits_{\alpha, \beta} s_{\alpha\beta} \frac{\partial \Delta_\beta(\varphi)}{\partial x_\beta} \\ &= \sum\limits_{\alpha} \frac{\partial}{\partial x_\alpha} (b \Delta_\alpha \varphi - \sum\limits_{\beta} s_{\alpha\beta} \Delta_\beta(\varphi)), \end{aligned}\]
because
\[\sum\limits_{\alpha} \frac{\partial s_{\alpha\beta}}{\partial x_\alpha} = \frac{\partial \sum s_{\alpha\alpha}}{\partial x_\beta} = \frac{\partial b}{\partial x_\beta}.\]
\NFolio{F103}{330}But now
\[bb' \Delta_\alpha \varphi - b' \sum\limits_{\beta} s_{\alpha\beta} \Delta_\beta(\varphi) = b^2 \frac{\partial \varphi}{\partial x_\alpha} - 2b \sum\limits_{\beta} s_{\alpha\beta} \frac{\partial \varphi}{\partial x_\beta} + \sum\limits_{\beta} s'_{\alpha\beta} \frac{\partial \varphi}{\partial x_\beta},\]
which by formula \Go{en-q-F103-2-6}{(6)} is equal to
\[(b^2 - b') \frac{\partial \varphi}{\partial x_\alpha} - b \sum\limits_{\beta} s_{\alpha\beta} \frac{\partial \varphi}{\partial x_\beta}.\]
For because \(\varphi\) is a function of the coordinates \(s_\alpha\), we have
\[\sum r_\alpha \frac{\partial \varphi}{\partial x_\alpha} = 0.\]
Accordingly
\[\Delta(\varphi) = \frac{1}{b'} \sum \frac{\partial}{\partial x_\alpha} \frac{1}{b'} \left( (b^2 - b') \frac{\partial \varphi}{\partial x_\alpha} - b \sum s_{\alpha\beta} \frac{\partial \varphi}{\partial x_\beta} \right). \tag{11}\]

\Head{\SecMark{F103-s3}{§ 3}§ 3.}
The transformation of the second differential parameter can also be reduced, by a special device, to the well-known theorem of Jacobi (Gesammelte Werke, vol. 2, p. 196):

If \(\sum a_{\alpha\beta} dx_\alpha dx_\beta\) is a quadratic differential expression whose determinant \(A = |a_{\alpha\beta}|\) is different from zero, and if \(A_{\alpha\beta}\) is the coefficient of \(a_{\alpha\beta}\) in this determinant, then
\[\frac{1}{\sqrt{A}} \sum\limits_{\alpha} \frac{\partial}{\partial x_\alpha} \left[ \frac{1}{\sqrt{A}} \sum\limits_{\beta} A_{\alpha\beta} \frac{\partial \varphi}{\partial x_\beta} \right]\]
is a form \emph{associated} with the expression, which remains invariant under every transformation of it.

Since the coordinates \(s_\alpha\) satisfy the equation \(\Phi = 0\), they can be expressed by two independent variables \(p_1\) and \(p_2\), which are functions of the quantities \(x_\beta\). Let \(p_3\) be a third function of these quantities, independent of those two, and
\[\sum r_\alpha dx_\alpha = \sum q_\alpha dp_\alpha. \tag{1}\]
Then, because \(p_1\) and \(p_2\) are functions of the coordinates \(s_\alpha\),
\[\begin{aligned} \sum \frac{\partial p_1}{\partial x_\alpha} r_\alpha &= 0, & \sum \frac{\partial p_2}{\partial x_\alpha} r_\alpha &= 0, & \sum r_\alpha r_\alpha &= 1, \\ \sum \frac{\partial p_1}{\partial x_\alpha} \frac{\partial x_\alpha}{\partial p_3} &= 0, & \sum \frac{\partial p_2}{\partial x_\alpha} \frac{\partial x_\alpha}{\partial p_3} &= 0, & \sum r_\alpha \frac{\partial x_\alpha}{\partial p_3} &= q_3\end{aligned}\]
\NFolio{F103}{331}and hence
\[\frac{\partial x_\alpha}{\partial p_3} = q_3 r_\alpha. \tag{2}\]
Therefore, because \(r_\alpha\) is independent of \(p_3\),
\[\begin{gathered} \frac{\partial q_3}{\partial p_1} - \frac{\partial q_1}{\partial p_3} = \frac{\partial}{\partial p_1} \left( \sum r_\alpha \frac{\partial x_\alpha}{\partial p_3} \right) - \frac{\partial}{\partial p_3} \left( \sum r_\alpha \frac{\partial x_\alpha}{\partial p_1} \right) = \\ \sum \frac{\partial r_\alpha}{\partial p_1} \frac{\partial x_\alpha}{\partial p_3} = q_3 \sum r_\alpha \frac{\partial r_\alpha}{\partial p_1} = 0, \end{gathered}\]
and so\FA{q-F103-3-3}
\[\frac{\partial q_1}{\partial p_3} = \frac{\partial q_3}{\partial p_1}, \quad \frac{\partial q_2}{\partial p_3} = \frac{\partial q_3}{\partial p_2} \tag{3}\]
(but not necessarily \(\frac{\partial q_1}{\partial p_2} = \frac{\partial q_2}{\partial p_1}\)). But to simplify the representation still more, I choose \(p_3\) so that \(Dp_3 = 1\)\Fn{The quantity \(p_3\) was denoted by \(r\) by Mr. Weingarten, and by \(p\) by me in the preceding section. The assumption \(p_3 = \frac{a}{2a'}\) satisfies the condition (16) that Mr. Weingarten sets up on p. 322.}; so I set, for example, \(p_3 = \frac{a}{2a'}\) (cf. (19) \Go{en-F103-s1}{§ 1}). Then
\[q_3 = q_3 \sum r_\alpha \frac{\partial p_3}{\partial x_\alpha} = \sum \frac{\partial p_3}{\partial x_\alpha} \frac{\partial x_\alpha}{\partial p_3} = \frac{\partial p_3}{\partial p_3} = 1,\]
and hence by equations \Go{en-q-F103-3-3}{(3)} \(q_1\) and \(q_2\) are independent of \(p_3\)\Fn{The class of the differential expression \(\sum r_\alpha dx_\alpha\) is therefore equal to 1 or 3, according as \(q_1 dp_1 + q_2 dp_2\) is an exact differential or not, and consequently can never be equal to 2.}.

Now if \(\sum ds_\alpha^2 = a_{11} dp_1^2 + 2a_{12} dp_1 dp_2 + a_{22} dp_2^2\), then by the introduction of the variables \(x_\beta\) the ternary quadratic differential expression
\[a_{11} dp_1^2 + 2a_{12} dp_1 dp_2 + a_{22} dp_2^2 + (\sum q_\alpha dp_\alpha)^2\tag{4}\]
goes over into
\[\sum s'_{\alpha\beta} dx_\alpha dx_\beta + (\sum r_\alpha dx_\alpha)^2.\tag{5}\]
The determinant of the expression (4) is
\[A = \begin{vmatrix} a_{11} + q_1^2 & a_{12} + q_1 q_2 & q_1 \\ a_{21} + q_2 q_1 & a_{22} + q_2^2 & q_2 \\ q_1 & q_2 & 1 \end{vmatrix} = a_{11} a_{22} - a_{12}^2,\]
and its minors \NFolio{F103}{332}are
\[\begin{gathered} A_{11} = a_{22}, \quad A_{12} = -a_{12}, \quad A_{22} = a_{11} \\ A_{13} = a_{12} q_2 - a_{22} q_1, \quad A_{23} = a_{12} q_1 - a_{11} q_2. \end{gathered}\]
Accordingly \(A\), \(A_{13}\) and \(A_{23}\) are independent of \(p_3\). Now if one sets
\[\sqrt{A}\, \Delta \varphi = \frac{\partial}{\partial p_1} \frac{1}{\sqrt{A}} \left[ a_{22} \frac{\partial \varphi}{\partial p_1} - a_{12} \frac{\partial \varphi}{\partial p_2} \right] + \frac{\partial}{\partial p_2} \frac{1}{\sqrt{A}} \left[ -a_{21} \frac{\partial \varphi}{\partial p_1} + a_{11} \frac{\partial \varphi}{\partial p_2} \right], \tag{6}\]
then the form associated with the expression (4) is equal to
\[\begin{aligned} \Delta \varphi + \frac{1}{\sqrt{A}} \left[ \frac{\partial}{\partial p_1} \left( \frac{A_{13}}{\sqrt{A}} \frac{\partial \varphi}{\partial p_3} \right) + \frac{\partial}{\partial p_2} \left( \frac{A_{23}}{\sqrt{A}} \frac{\partial \varphi}{\partial p_3} \right) + \frac{\partial}{\partial p_3} \left( \frac{A_{33}}{\sqrt{A}} \frac{\partial \varphi}{\partial p_3} \right) \right] + & \\ + \frac{1}{A} \left[ A_{31} \frac{\partial^2 \varphi}{\partial p_1 \partial p_3} + A_{32} \frac{\partial^2 \varphi}{\partial p_2 \partial p_3} \right], \end{aligned}\]
and so, if \(\varphi\) is independent of \(p_3\), equal to \(\Delta \varphi\).

To compute the determinant and the adjoint form of the expression (5), I remark that
\[\begin{gathered} |\lambda u_\alpha, r_\alpha, s_{\alpha 1}, s_{\alpha 2}, s_{\alpha 3}|^2 = |s'_{\alpha\beta} + r_\alpha r_\beta + \lambda^2 u_\alpha u_\beta| \\ = - \begin{vmatrix} -1 & \lambda u_1 & \lambda u_2 & \lambda u_3 \\ \lambda u_1 & s'_{11} + r_1^2 & s'_{12} + r_1 r_2 & s'_{13} + r_1 r_3 \\ \lambda u_2 & s'_{21} + r_2 r_1 & s'_{22} + r_2^2 & s'_{23} + r_2 r_3 \\ \lambda u_3 & s'_{31} + r_3 r_1 & s'_{32} + r_3 r_2 & s'_{33} + r_3^2 \end{vmatrix}. \end{gathered}\]
Hence the required determinant is the constant term, and the adjoint form is the coefficient of \(\lambda^2\), in this expression. The determinant is consequently the sum of the squares of 4 determinants, one of which is \(|s_{\alpha\beta}| = 0\). One of the three others is
\[|r_\alpha, s_{\alpha 1}, s_{\alpha 2}| = \sum S_{\alpha 3} r_\alpha = b' r_3 \sum r_\alpha^2,\]
and the sum of their squares is \(b'^2\).

The adjoint form, on the other hand, is the sum of the squares of 6 determinants. Three of them have the form
\[|u_\alpha, s_{\alpha 1}, s_{\alpha 2}| = \sum S_{\alpha 3} u_\alpha = b' r_3 \sum r_\alpha u_\alpha,\]
and the sum of their squares is \(b'^2 (\sum r_\alpha u_\alpha)^2\). The square of one of the three remaining determinants is
\[\begin{vmatrix} u_1 & r_1 & s_{11} \\ u_2 & r_2 & s_{21} \\ u_3 & r_3 & s_{31} \end{vmatrix}^2 = \begin{vmatrix} \sum u_\alpha^2 & \sum u_\alpha r_\alpha & \sum u_\alpha s_{\alpha 1} \\ \sum u_\alpha r_\alpha & 1 & 0 \\ \sum u_\alpha s_{\alpha 1} & 0 & \sum s_{\alpha 1}^2\end{vmatrix},\]
and their sum is, by \Go{en-q-F103-1-10}{(10)} of \Go{en-F103-s1}{§ 1},
\[(b^2 - 2b') [\sum u_\alpha^2 - (\sum r_\alpha u_\alpha)^2] - \sum\limits_{\beta} (\sum\limits_{\alpha} s_{\alpha\beta} u_\alpha)^2,\]
\NFolio{F103}{333}which by formula \Go{en-q-F103-2-6}{(6)} of \Go{en-F103-s2}{§ 2} is equal to
\[(b^2 - b') [\sum u_\alpha^2 - (\sum r_\alpha u_\alpha)^2] - b \sum s_{\alpha\beta} u_\alpha u_\beta.\]
Hence the determinant of the expression (5) is equal to \(b'^2\), and its minors are the coefficients of the form
\[(b^2 - b') \sum u_\alpha^2 - b \sum s_{\alpha\beta} u_\alpha u_\beta + (b'^2 + b' - b^2) (\sum r_\alpha u_\alpha)^2. \tag{7}\]
Now if \(\varphi\) is independent of \(p_3\), then \(\sum r_\alpha \frac{\partial \varphi}{\partial x_\alpha} = 0\), and hence the form (11) of \Go{en-F103-s2}{§ 2} is the form belonging to the expression (5).

\Head{\SecMark{F103-s4}{§ 4}§ 4.}
The developments above are, as equation \Go{en-q-F103-2-4}{(4)} of \Go{en-F103-s2}{§ 2} already shows, most closely connected with the theory of matrices, or of forms, as I called them in my paper \emph{\Go{en-F12}{Ueber lineare Substitutionen und bilineare Formen}} (Crelle's Journal vol. 84). If
\[|\lambda E - A| = \lambda^3 - a\lambda^2 + a'\lambda - a'' = \varphi(\lambda)\]
is the characteristic function of a ternary form \(A = \sum a_{\alpha\beta} u_\alpha v_\beta\), then \(A\) satisfies the equation\FA{q-F103-4-1}
\[\varphi(A) = 0, \quad A^3 - aA^2 + a'A - a''E = 0. \tag{1}\]
The coefficient \(a\), which I often use in what follows, I will call the trace of the form \(A\), following the example of Mr. Dedekind. Since \(a''\) is the determinant of the form \(A\), \(a''A^{-1}\) is its \emph{adjoint} form, which I will denote by \(\bar{A}\). From equation \Go{en-q-F103-4-1}{(1)} it then follows, if \(a''\) is different from zero, that\FA{q-F103-4-2}
\[\bar{A} = A^2 - aA + a'E. \tag{2}\]
But since both sides of this equation, which agrees with formula \Go{en-q-F103-2-4}{(4)} of \Go{en-F103-s2}{§ 2}, are \emph{polynomials} in the coefficients \(a_{\alpha\beta}\), it also holds when \(a'' = 0\).

What follows is about the relations between the three forms
\[R = \begin{pmatrix} r_{11} & r_{12} & r_{13} \\ r_{21} & r_{22} & r_{23} \\ r_{31} & r_{32} & r_{33} \end{pmatrix}, \quad S = \begin{pmatrix} s_{11} & s_{12} & s_{13} \\ s_{21} & s_{22} & s_{23} \\ s_{31} & s_{32} & s_{33} \end{pmatrix}, \quad T = \begin{pmatrix} 0 & r_3 & -r_2 \\ -r_3 & 0 & r_1 \\ r_2 & -r_1 & 0\end{pmatrix}\]
and those that arise from them by composition. Of these forms \(S\) is \emph{symmetric} and \(T\) \emph{alternating}. If one denotes the \emph{conjugate} form of \(R\) by \(R'\), then by \Go{en-q-F103-1-17}{(17)} \NFolio{F103}{334}of \Go{en-F103-s1}{§ 1}\FA{q-F103-4-3}
\[R - R' = cT. \tag{3}\]
By theorem (1) these forms satisfy the equations\FA{q-F103-4-4}
\[R^3 - aR^2 + a'R = 0, \quad S^3 - bS^2 + b'S = 0, \quad T^3 + T = 0. \tag{4}\]
The adjoint form of \(T\) is\FA{q-F103-4-5}
\[E + T^2 = \begin{pmatrix} r_1^2 & r_1 r_2 & r_1 r_3 \\ r_2 r_1 & r_2^2 & r_2 r_3 \\ r_3 r_1 & r_3 r_2 & r_3^2 \end{pmatrix}. \tag{5}\]
By formulas \Go{en-q-F103-1-7}{(7)}, (12) and (16) of \Go{en-F103-s1}{§ 1} the products \(R(E + T^2)\), \((E + T^2)R\), \(S(E + T^2)\) and \((E + T^2)S\) vanish. Accordingly\FA{q-F103-4-6}
\[RT^2 = T^2R = -R, \quad ST^2 = T^2S = -S. \tag{6}\]

By the same equations the minors of the form \(R\) can differ from the elements (5) only by a common factor \(k\), and hence the adjoint form of \(R\) is
\[\bar{R} = R^2 - aR + a'E = k(E + T^2).\]
If one multiplies this equation by \(E + T^2\), one gets \(a' = k\) by \Go{en-q-F103-4-4}{(4)} and (6). In this way one finds the equations\FA{q-F103-4-7}
\[R^2 = aR + a'T^2, \quad S^2 = bS + b'T^2. \tag{7}\]
The same method can also be applied to the form
\[X = \varrho R + \sigma S + \tau T + \vartheta T^2,\tag{8}\]
where \(\varrho,\penalty300  \sigma,\penalty300  \tau,\penalty300  \vartheta\) are arbitrary constants. Its trace is
\[f = \varrho a + \sigma b - 2\vartheta. \tag{9}\]
Hence\FA{q-F103-4-10}
\[X^2 = fX + gT^2, \tag{10}\]
and I will show that
\[g(\varrho, \sigma, \tau, \vartheta) = a'\varrho^2 + b'\sigma^2 + \tau^2 + \vartheta^2 + c'\varrho\sigma + c\varrho\tau - a\varrho\vartheta - b\sigma\vartheta.\tag{11}\]
That in this quadratic form the coefficients of \(\varrho^2,\penalty300  \sigma^2,\penalty300  \tau^2,\penalty300  \vartheta^2,\penalty300  \varrho\vartheta,\penalty300  \sigma\vartheta,\penalty300  \tau\vartheta\) are correctly determined follows from equations \Go{en-q-F103-4-6}{(6)} and (7). So it only remains to prove that in the equations\FA{q-F103-4-12}
\[\begin{aligned} RS + SR &= aS + bR + c'T^2 \\ RT + TR &= aT + cT^2 \\ ST + TS &= bT\end{aligned} \tag{12}\]
\NFolio{F103}{335}the coefficients of \(T^2\) have the values given. For the last equation this follows from the fact that \(ST + TS\) is an alternating form, because the conjugate form of \(AB\) is equal to \(B'A'\), and for the last but one from the fact that by \Go{en-q-F103-4-3}{(3)} \(RT + TR' = RT + TR - cT^2\) is an alternating form. Finally, to prove the first equation, it is enough to remark that the trace\Fn{The forms \(AB\) and \(BA\) always have the same trace. For if the coefficients of \(B\) are at first arbitrary quantities, then the forms \(BA\) and \(AB = B^{-1}(BA)B\) are similar, and so both have the same characteristic function. But since its coefficients are polynomials in the coefficients of \(B\), \(AB\) and \(BA\) have the same characteristic function also when the determinant of \(B\) vanishes.} of \(RS\) and of \(SR\) is by \Go{en-q-F103-1-6}{(6)} of \Go{en-F103-s1}{§ 1} equal to \(\sum r_{\alpha\beta} s_{\beta\alpha} = ab - c'\), and that of \(T^2\) by \Go{en-q-F103-4-5}{(5)} equal to \(-2\). A special case of formula \Go{en-q-F103-4-10}{(10)} is the equation
\[(\varrho R - S)^2 = (a\varrho - b)(\varrho R - S) + (a'\varrho^2 - c'\varrho + b')T^2,\]
which forms the basis of the proof given in \Go{en-F103-s1}{§ 1}.

By equation \Go{en-q-F103-4-10}{(10)} all forms of the pencil \(\varrho R + \sigma S + \tau T + \vartheta T^2\) have (apart from a scalar factor) the same adjoint form \(E + T^2\), and an easy count shows that conversely all forms that satisfy the conditions \(X(E + T^2) = (E + T^2)X = 0\) are contained in this pencil. The minors of the determinant of this pencil of forms are all divisible by the quadratic form \(g(\varrho,\penalty300  \sigma,\penalty300  \tau,\penalty300  \vartheta)\), and differ from one another only by factors that are independent of \(\varrho,\penalty300  \sigma,\penalty300  \tau,\penalty300  \vartheta\). But since a product of any number of the forms \(R,\penalty300  S,\penalty300  T\) satisfies the same conditions, all these products can be put together linearly from four among them. The formulas needed for this can be found as follows.

If one differentiates the equation \(\sum\limits_{\lambda} s_{\alpha\lambda} r_\lambda = 0\) with respect to \(x_\beta\), one gets \(\sum\limits_{\lambda} s_{\alpha\lambda} r_{\lambda\beta} = - \sum\limits_{\lambda} s_{\alpha\beta\lambda} r_\lambda\). Hence the form \(SR\) is symmetric:
\[SR = R'S.\tag{13}\]
Likewise \(ST - TS\) is symmetric, and so is \(RT - TR\), because by \Go{en-q-F103-4-3}{(3)} \(RT - TR = -TR' + R'T\). By (12)
\[(ST - TS)^2 = (2ST - bT)(-2TS + bT) = 4(S^2 - bS) - b^2 T^2,\]
and in this way one finds the equations
\[(ST - TS)^2 = -(b^2 - 4b')T^2, \quad (RT - TR)^2 = -(a^2 + c^2 - 4a')T^2. \tag{14}\]
\NFolio{F103}{336}Since the roots of the equations
\[|s_{\alpha\beta} - \lambda e_{\alpha\beta}| = 0 \quad \text{and} \quad |r_{\alpha\beta} + r_{\beta\alpha} - \lambda e_{\alpha\beta}| = 0\]
are real, \(b^2 - 4b'\) and \(a^2 + c^2 - 4a'\) are positive. Furthermore, by means of formulas \Go{en-q-F103-4-12}{(12)} and (13) one finds
\[\begin{gathered} (RT - TR)(ST - TS) = (2RT - aT - cT^2)(-2TS + bT) = \\ 2(2R - cT)S - 2(aS + bR) + bcT - abT^2 \\ = 2(R + R')S - 2(RS + SR - c'T^2) + bcT - abT^2 = bcT - (ab - 2c')T^2\end{gathered}\]
and hence, passing also to the conjugate forms,\FA{q-F103-4-15}
\[\begin{aligned} (RT - TR)(ST - TS) &= bcT - (ab - 2c')T^2 \\ (ST - TS)(RT - TR) &= -bcT - (ab - 2c')T^2. \end{aligned} \tag{15}\]
Finally
\[T(ST - TS) = T(-2TS + bT) = 2S + bT^2,\]
and, passing also to the conjugate forms, one gets the relations
\[\begin{aligned} T(ST - TS) &= -(ST - TS)T = 2S + bT^2 \\ T(RT - TR) &= -(RT - TR)T = 2R - cT + aT^2. \end{aligned} \tag{16}\]
So if one multiplies the first of equations \Go{en-q-F103-4-15}{(15)} on the left by \(T\) and on the right by \(ST - TS\), one finds
\[bc(ST - TS) = -(b^2 - 4b')(2R - cT + aT^2) + (ab - 2c')(2S + bT^2). \tag{17}\]
If one multiplies the second of those equations on the left by \(T\) and on the right by \(RT - TR\), one finds
\[bc(RT - TR) = -(ab - 2c')(2R - cT + aT^2) + (a^2 + c^2 - 4a')(2S + bT^2). \tag{18}\]
Furthermore
\[2SR = SR + R'S = (SR + RS) - cTS\]
and hence by \Go{en-q-F103-4-12}{(12)} and (17)
\[bSR = b'(2R - cT + aT^2) + (ab - c')S. \tag{19}\]
Finally \(R'R = R^2 - cTR\) and consequently by \Go{en-q-F103-4-7}{(7)}, (12) and (18)
\[bR'R = c'(2R - cT + aT^2) + (a^2 + c^2 - 4a')S - ba'T^2. \tag{20}\]
From the identical equation
\[(S^2 - bS)R'R + S^2(R^2 - aR) = S(SR' + SR - aS - bR')R\]
there follows, by means of formulas \Go{en-q-F103-4-3}{(3)}, (7), (12) and (13), the relation\FA{q-F103-4-21}
\[b'R'R - c'SR + a'S^2 = 0. \tag{21}\]
\NFolio{F103}{337}Since by \Go{en-q-F103-4-12}{(12)} the trace of \(TR\) is equal to \(-c\), the trace of
\[R'R = R^2 - cTR = aR + a'T^2 - cTR \text{ equals } a^2 + c^2 - 2a'.\]
The trace of \(S^2 = bS + b'T^2\) is \(b^2 - 2b'\), and that of \(SR\), as already mentioned above, is equal to \(ab - c'\). Hence the last formula gives the remarkable relation
\[\begin{gathered} c'^2 - 4a'b' + b^2a' - bac' + (a^2 + c^2)b' = 0, \\ (b^2 - 4b')(a^2 + c^2 - 4a') - (ab - 2c')^2 = b^2c^2. \end{gathered} \tag{22}\]
If one regards the symmetric forms as quadratic forms with the variables \(dx_\alpha\), one recognizes in the symbolic relation \Go{en-q-F103-4-21}{(21)} the equation, important for the theory of surfaces (cf. Weingarten, Sitzungsberichte der Berl. Akad. 1886, p. 83),
\[b' \sum dr_\alpha^2 - c' \sum dr_\alpha ds_\alpha + a' \sum ds_\alpha^2 = 0, \tag{23}\]
in which the coefficients are the same as in equation \Go{en-q-F103-1-4}{(4)} of \Go{en-F103-s1}{§ 1}.

With the help of the formulas we have developed, the forms \(R,\penalty300  S,\penalty300  T\) and the products of any number of them can now all be expressed linearly by four among them. If one sets
\[U = 2S + bT^2, \quad V = ST - TS, \quad k = b^2 - 4b', \tag{24}\]
then one gets for those relations the particularly simple formulas\FA{q-F103-4-25}
\[\begin{aligned} U^2 = V^2 &= -kT^2, & UV = -VU &= kT, \\ TV = -VT &= U, & UT = -TU &= V, \end{aligned} \tag{25}\]
or, between the four forms
\[J_0 = -T^2, \quad J_1 = T, \quad J_2 = \frac{1}{\sqrt{-k}} U, \quad J_3 = \frac{1}{\sqrt{-k}} V\]
the same relations hold as between the units of the quaternions. Since
\[2S = U - bT^2, \quad 2kR = k(cT - aT^2) + (ab - 2c')U - bcV,\tag{26}\]
the quadratic form (11) can be transformed by a \emph{real} substitution into a sum of 2 positive and 2 negative squares,
\[4g(\varrho, \sigma, \tau, \vartheta) = [a\varrho + b\sigma - 2\vartheta]^2 + [c\varrho + 2\tau]^2 - \frac{1}{k} [(ab - 2c')\varrho + k\sigma]^2 - \frac{1}{k} b^2c^2\varrho^2, \tag{27}\]
or it has the index of inertia 2 (while the analogous quadratic form in the theory of quaternions is \NFolio{F103}{338}a sum of 4 squares). One gets the same formulas \Go{en-q-F103-4-25}{(25)} if one sets
\[U = 2R - cT + aT^2, \quad V = RT - TR, \quad k = a^2 + c^2 - 4a'.\tag{28}\]
That the 4 forms \(T,\penalty300  T^2,\penalty300  U,\penalty300  V\) are linearly independent is easy to see. For if \(\alpha T + \beta T^2 + \gamma U + \delta V = 0\), then, because \(T\) is alternating and \(T^2, U\) and \(V\) are symmetric, \(\alpha = 0\). If one now multiplies the equation by \(T, V\) or \(U\), one sees by the same argument that \(\beta, \gamma\) and \(\delta\) vanish too.

By the relation \Go{en-q-F103-4-10}{(10)} the form \(X\) satisfies the equation
\[X^3 - fX^2 + gX = 0\tag{29}\]
and accordingly has the characteristic function
\[|\varrho R + \sigma S + \tau T + \vartheta T^2 + \lambda E| = \lambda^3 + f\lambda^2 + g\lambda = \lambda g(\varrho, \sigma, \tau, \vartheta - \lambda). \tag{30}\]
If one forms from this the equation that the form \(X + \lambda E\) satisfies, one finds by \Go{en-q-F103-4-2}{(2)} for its adjoint form the expression
\[\overline{X + \lambda E} = g(E + T^2) - \lambda(X - fE) + \lambda^2 E. \tag{31}\]
For example, the form
\[S^2 + E + T^2 = bS + (b' + 1)T^2 + E\]
has the determinant \(b'^2\) and the adjoint form
\[(b'^2 + b' - b^2)T^2 - bS + b'^2E,\]
as was shown directly by computation in \Go{en-F103-s3}{§ 3}.

\UnitStart{F38}{1}{1892. Differential Parameters in the Theory of Surfaces}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 110 (1892), pp.~1–36}
\NFolio{F38}{1}\ChapTitle{On the Differential Parameters That Occur in the Theory of Surfaces}
\Center{(By Mr. \emph{G. Frobenius} in Zurich.)}
\ShortRule
The associated forms of the quadratic form in two differentials that represents the square of the line element of a surface have been called differential parameters by Mr. \emph{Beltrami}, who studied them in a series of papers. If \(\varphi(p, q) = \text{const.}\) is the equation of a system of curves on the surface, and \(\delta n\) is the line element of the surface issuing from the point \(p, q\) normal to the curve of the system through \(p, q\), then, as he shows, the first-order quadratic differential parameter is equal to \(\left( \frac{\delta \varphi}{\delta n} \right)^{2}\). (Math. Annalen, vol. 1, p. 576.) Now construct a straight segment whose length is \(\frac{\delta \varphi}{\delta n}\) and whose direction is that of \(\delta n\). Its projections onto the axes of an orthogonal coordinate system are three linear differential parameters, which I denote by \(\Delta_{x} \varphi,\penalty300  \Delta_{y} \varphi,\penalty300  \Delta_{z} \varphi\) and whose study is the main subject of this paper. If we map the given surface onto the unit sphere by parallel normals, and the point \(\xi,\penalty300  \eta,\penalty300  \zeta\) on the sphere corresponds to the point \(x,\penalty300  y,\penalty300  z\), we can compute three analogous differential parameters for the sphere, which I denote by \(\Delta_{\xi} \varphi,\penalty300  \Delta_{\eta} \varphi,\penalty300  \Delta_{\zeta} \varphi\). The three bilinear differential parameters corresponding to the three quadratic forms
\[\sum dx^{2}, \quad \sum dx d\xi, \quad \sum d\xi^{2}\]
in \(dp\) and \(dq\) can then be put in the form
\[\sum \Delta_{x} \varphi \ldotp \Delta_{x} \psi, \quad \sum \Delta_{x} \varphi \ldotp \Delta_{\xi} \psi = \sum \Delta_{\xi} \varphi \ldotp \Delta_{x} \psi, \quad \sum \Delta_{\xi} \varphi \ldotp \Delta_{\xi} \psi,\]
and the three associated second-order differential \NFolio{F38}{2}parameters in the form
\[\sum \Delta_{x}^{2} \varphi, \quad \frac{1}{\sqrt{k}} \sum \Delta_{x} (\sqrt{k} \Delta_{\xi} \varphi) = \sqrt{k} \sum \Delta_{\xi} \left( \frac{1}{\sqrt{k}} \Delta_{x} \varphi \right), \quad \sum \Delta_{\xi}^{2} \varphi\]
where \(k\) is the Gaussian curvature. Finally, to the bilinear form \(\sum \pm \xi dy \delta\zeta\), which occurs in the theory of lines of curvature, there correspond the bilinear differential parameter \(\sum \pm \xi \Delta_{y} \varphi \ldotp \Delta_{\zeta} \psi\) and two different second-order differential parameters,
\[\sum \pm \xi \Delta_{\eta} (\Delta_{z} \varphi), \quad \sum \pm \xi \Delta_{y} (\Delta_{\zeta} \varphi),\]
the first of which vanishes for \(\varphi = x,\penalty300  y,\penalty300  z\) and \(\sum x^{2}\), the second for \(\varphi = \xi,\penalty300  \eta,\penalty300  \zeta\) and \(\sum x \xi\). After defining these various differential parameters in \Go{en-F38-s1}{§§ 1}–5 and investigating their relations to one another, I use the results in \Go{en-F38-s6}{§ 6} to find the third-order differential equation that the parameter of a family of surfaces must satisfy if the family is to belong to an orthogonal system of surfaces, and in \Go{en-F38-s8}{§ 8} to derive the condition for the isometry of the lines of curvature. Finally, in \Go{en-F38-s7}{§ 7} I investigate how the differential parameters introduced here are related to Gaussian curvature and geodesic curvature.

\Head{\SecMark{F38-s1}{§ 1. On the form A = dx2 + dy2 + dz2}§ 1. On the form \(A = dx^{2} + dy^{2} + dz^{2}\).}
If \(\xi,\penalty300  \eta,\penalty300  \zeta\) are the direction cosines of the normal to the surface \(\Phi(x,\penalty300  y,\penalty300  z) = 0\) at the point \(x,\penalty300  y,\penalty300  z\), then on passing to an infinitesimally close point on a line of curvature we have\FA{q-F38-1-1}
\[d\xi = r dx, \quad d\eta = r dy, \quad d\zeta = r dz, \tag{1.}\]
where \(r\) is the corresponding principal curvature of the surface. Thus the two principal curvatures \(r'\) and \(r''\) are two roots of the cubic equation (cf., for example, \emph{Lipschitz}, this Journal, vol. 78, p. 25)\FA{q-F38-1-2}
\[\begin{vmatrix} \frac{\partial \xi}{\partial x} - r & \frac{\partial \xi}{\partial y} & \frac{\partial \xi}{\partial z} \\ \frac{\partial \eta}{\partial x} & \frac{\partial \eta}{\partial y} - r & \frac{\partial \eta}{\partial z} \\ \frac{\partial \zeta}{\partial x} & \frac{\partial \zeta}{\partial y} & \frac{\partial \zeta}{\partial z} - r \end{vmatrix} = 0. \tag{2.}\]
Quadratic equations for \(r\) can be found by adding \NFolio{F38}{3}to equations \Go{en-q-F38-1-1}{(1.)} the relation\FA{q-F38-1-3}
\[\xi dx + \eta dy + \zeta dz = 0.\tag{3.}\]
The third root of equation \Go{en-q-F38-1-2}{(2.)} can be found by considering one of these quadratic equations, or by the following argument. The quantities \(\xi,\penalty300  \eta,\penalty300  \zeta\) can be expressed as functions of the coordinates \(x,\penalty300  y,\penalty300  z\) in infinitely many ways by means of the equation \(\Phi = 0\). If we use any one of these representations, the equation
\[\xi^{2} + \eta^{2} + \zeta^{2} = 1\tag{4.}\]
will not hold identically, but only by virtue of the equation \(\Phi = 0\). The derivative of its left side with respect to \(x\) is therefore in general not zero but proportional to \(\frac{\partial \Phi}{\partial x}\), or to \(\xi\), which gives the equation
\[\xi \frac{\partial \xi}{\partial x} + \eta \frac{\partial \eta}{\partial x} + \zeta \frac{\partial \zeta}{\partial x} = r_{0} \xi\]
and the two analogous equations. The factor of proportionality \(r_{0}\) defined in this way, whose value depends essentially on how \(\xi,\penalty300  \eta,\penalty300  \zeta\) are expressed in terms of \(x,\penalty300  y,\penalty300  z\), therefore satisfies equation \Go{en-q-F38-1-2}{(2.)} and, since \(r'\) and \(r''\) are independent of that representation, is the third root we were looking for.

This observation led me to put into the calculation, in place of the derivatives with respect to \(x\), \(y\), and \(z\), expressions that do not depend on the form of the representation. For this purpose I use the three linear differential parameters\FA{q-F38-1-5}
\[\left\{ \begin{aligned} & \Delta_{x} \varphi = \frac{\partial \varphi}{\partial x} - \xi \left( \xi \frac{\partial \varphi}{\partial x} + \eta \frac{\partial \varphi}{\partial y} + \zeta \frac{\partial \varphi}{\partial z} \right), \\ & \Delta_{y} \varphi = \frac{\partial \varphi}{\partial y} - \eta \left( \xi \frac{\partial \varphi}{\partial x} + \eta \frac{\partial \varphi}{\partial y} + \zeta \frac{\partial \varphi}{\partial z} \right), \\ & \Delta_{z} \varphi = \frac{\partial \varphi}{\partial z} - \zeta \left( \xi \frac{\partial \varphi}{\partial x} + \eta \frac{\partial \varphi}{\partial y} + \zeta \frac{\partial \varphi}{\partial z} \right), \end{aligned} \right. \tag{5.}\]
which satisfy the equation\FA{q-F38-1-6}
\[\xi \Delta_{x} \varphi + \eta \Delta_{y} \varphi + \zeta \Delta_{z} \varphi = 0.\tag{6.}\]
If we project the segment whose projections onto the axes are \(\frac{\partial \varphi}{\partial x},\penalty300  \frac{\partial \varphi}{\partial y},\penalty300  \frac{\partial \varphi}{\partial z}\), or any of the segments whose projections onto the axes are \(\frac{\partial \varphi}{\partial x} + \lambda \frac{\partial \Phi}{\partial x},\penalty300  \frac{\partial \varphi}{\partial y} + \lambda \frac{\partial \Phi}{\partial y},\penalty300  \frac{\partial \varphi}{\partial z} + \lambda \frac{\partial \Phi}{\partial z}\), onto the tangent plane to the surface \(\Phi = 0\) at the point \(x,\penalty300  y,\penalty300  z\), we get the segment whose projections onto the axes \NFolio{F38}{4}are \(\Delta_{x} \varphi,\penalty300  \Delta_{y} \varphi,\penalty300  \Delta_{z} \varphi\). We might therefore call these expressions the \emph{tangential derivatives} of \(\varphi\). It follows from the proportion
\[\frac{\frac{\partial \Phi}{\partial x}}{\xi} = \frac{\frac{\partial \Phi}{\partial y}}{\eta} = \frac{\frac{\partial \Phi}{\partial z}}{\zeta} = \frac{\xi \frac{\partial \Phi}{\partial x} + \eta \frac{\partial \Phi}{\partial y} + \zeta \frac{\partial \Phi}{\partial z}}{\xi^{2} + \eta^{2} + \zeta^{2}}\]
that \(\Delta_{x} \Phi = \Delta_{y} \Phi = \Delta_{z} \Phi = 0\). Thus if the equation \(\varphi = \psi\) follows from the equation \(\Phi = 0\), then the equation \(\Delta_{x} \varphi = \Delta_{x} \psi\) follows from the same equation. By \Go{en-q-F38-1-3}{(3.)},\FA{q-F38-1-7}
\[d\varphi = \Delta_{x} \varphi \ldotp dx + \Delta_{y} \varphi \ldotp dy + \Delta_{z} \varphi \ldotp dz, \tag{7.}\]
and hence, by \Go{en-q-F38-1-1}{(1.)}, the function\FA{q-F38-1-8}
\[\begin{vmatrix} \Delta_{x} \xi - r & \Delta_{y} \xi & \Delta_{z} \xi \\ \Delta_{x} \eta & \Delta_{y} \eta - r & \Delta_{z} \eta \\ \Delta_{x} \zeta & \Delta_{y} \zeta & \Delta_{z} \zeta - r \end{vmatrix} = -r(r - r')(r - r'') = -r(r^{2} - hr + k)\tag{8.}\]
vanishes for the two principal curvatures \(r'\) and \(r''\), and also for \(r = 0\), as we see from \Go{en-q-F38-1-6}{(6.)} by setting \(\varphi = \xi, \eta\) and \(\zeta\). Therefore\FA{q-F38-1-9}
\[h = r' + r'' = \Delta_{x} \xi + \Delta_{y} \eta + \Delta_{z} \zeta = \sum \Delta_{x} \xi. \tag{9.}\]
I will show below that the determinant \Go{en-q-F38-1-8}{(8.)} is symmetric, that is, that \(\Delta_{x} \eta = \Delta_{y} \xi\), and so on.

Now let \(p\) and \(q\) be two functions of \(x,\penalty300  y,\penalty300  z\) independent of each other and of \(\Phi\), and conversely let \(x,\penalty300  y,\penalty300  z\) be expressed as functions of \(p\) and \(q\). Then by \Go{en-q-F38-1-7}{(7.)}\FA{q-F38-1-10}
\[\frac{\partial \varphi}{\partial p} = \sum \Delta_{x} (\varphi) \frac{\partial x}{\partial p}, \quad \frac{\partial \varphi}{\partial q} = \sum \Delta_{x} (\varphi) \frac{\partial x}{\partial q}, \tag{10.}\]
and from this, by setting \(\varphi = p\) or \(q\), we get the relations\FA{q-F38-1-11}
\[\left\{ \begin{aligned} & \sum \frac{\partial x}{\partial p} \Delta_{x} p = 1, \quad \sum \frac{\partial x}{\partial p} \Delta_{x} q = 0, \\ & \sum \frac{\partial x}{\partial q} \Delta_{x} p = 0, \quad \sum \frac{\partial x}{\partial q} \Delta_{x} q = 1, \end{aligned} \right. \tag{11.}\]
on which the following development essentially rests. Thus the two determinants\Fn{It is convenient to label the two independent variables \(p\) and \(q\) in an order that makes \(\sqrt{a}\) positive.}\FA{q-F38-1-12}
\[\begin{vmatrix} \xi & \eta & \zeta \\ \frac{\partial x}{\partial p} & \frac{\partial y}{\partial p} & \frac{\partial z}{\partial p} \\ \frac{\partial x}{\partial q} & \frac{\partial y}{\partial q} & \frac{\partial z}{\partial q} \end{vmatrix} = \sqrt{a}, \quad \begin{vmatrix} \xi & \eta & \zeta \\ \Delta_{x} p & \Delta_{y} p & \Delta_{z} p \\ \Delta_{x} q & \Delta_{y} q & \Delta_{z} q \end{vmatrix} = \frac{1}{\sqrt{a}}\tag{12.}\]
\NFolio{F38}{5}are reciprocal, that is, each element of either is equal to the corresponding minor of the other divided by that determinant. Now if in a determinant \(A = |a_{\alpha\beta}|\) the coefficient of \(a_{\alpha\beta}\) is \(A_{\alpha\beta}\), then \(\frac{\partial \log A}{\partial p} = \sum \frac{A_{\alpha\beta}}{A} \frac{\partial a_{\alpha\beta}}{\partial p}\). Applying this formula to the first determinant in \Go{en-q-F38-1-12}{(12.)} gives
\[\frac{1}{2} \frac{\partial \log a}{\partial p} = \sum \xi \frac{\partial \xi}{\partial p} + \sum \left( \Delta_{x} p \cdot \frac{\partial}{\partial p} \left( \frac{\partial x}{\partial p} \right) + \Delta_{x} q \cdot \frac{\partial}{\partial q} \left( \frac{\partial x}{\partial p} \right) \right).\]
Since\FA{q-F38-1-13}
\[\Delta_{x} \varphi = \frac{\partial \varphi}{\partial p} \Delta_{x} p + \frac{\partial \varphi}{\partial q} \Delta_{x} q\tag{13.}\]
it follows that
\[\frac{1}{2a} \frac{\partial a}{\partial p} = \sum \Delta_{x} \left( \frac{\partial x}{\partial p} \right), \quad \frac{1}{2a} \frac{\partial a}{\partial q} = \sum \Delta_{x} \left( \frac{\partial x}{\partial q} \right). \tag{14.}\]
Thus if \(R\) is any function of \(p\) and \(q\), then
\[\begin{aligned} & \sqrt{a} \sum \Delta_{x} \left( R \frac{\partial x}{\partial p} \right) = \sqrt{a} \sum \frac{\partial x}{\partial p} \Delta_{x} (R) + R \sqrt{a} \sum \Delta_{x} \left( \frac{\partial x}{\partial p} \right) \\ & \quad = \sqrt{a} \frac{\partial R}{\partial p} + R \frac{\partial \sqrt{a}}{\partial p} = \frac{\partial (R \sqrt{a})}{\partial p}, \end{aligned}\]
so that, on replacing \(R \sqrt{a}\) by \(R\), we have\FA{q-F38-1-15}
\[\sum \Delta_{x} \left( \frac{1}{\sqrt{a}} R \frac{\partial x}{\partial p} \right) = \frac{1}{\sqrt{a}} \frac{\partial R}{\partial p}, \quad \sum \Delta_{x} \left( \frac{1}{\sqrt{a}} R \frac{\partial x}{\partial q} \right) = \frac{1}{\sqrt{a}} \frac{\partial R}{\partial q}. \tag{15.}\]
If \(X,\penalty300  Y,\penalty300  Z\) are any three functions of \(p\) and \(q\) that satisfy the equation\FA{q-F38-1-16}
\[\sum \xi X = 0\tag{16.}\]
and if
\[\sqrt{a} \sum X \Delta_{x} p = P, \quad \sqrt{a} \sum X \Delta_{x} q = Q, \tag{17.}\]
then by \Go{en-q-F38-1-12}{(12.)}
\[\sqrt{a} X = P \frac{\partial x}{\partial p} + Q \frac{\partial x}{\partial q}, \quad \sqrt{a} Y = P \frac{\partial y}{\partial p} + Q \frac{\partial y}{\partial q}, \quad \sqrt{a} Z = P \frac{\partial z}{\partial p} + Q \frac{\partial z}{\partial q}\tag{18.}\]
and hence, by \Go{en-q-F38-1-15}{(15.)},\FA{q-F38-1-19}
\[\sum \Delta_{x} (X) = \frac{1}{\sqrt{a}} \left( \frac{\partial P}{\partial p} + \frac{\partial Q}{\partial q} \right). \tag{19.}\]
If \(\sum \xi X\) is not zero but equal to \(R\), then \(\sum \xi (X - \xi R) = 0\), and by \Go{en-q-F38-1-6}{(6.)} and \Go{en-q-F38-1-9}{(9.)}
\[\sum \Delta_{x} (\xi R) = \sum \xi \Delta_{x} (R) + R \sum \Delta_{x} (\xi) = hR.\]
\NFolio{F38}{6}Consequently, replacing \(X\) by \(X - \xi R\) in \Go{en-q-F38-1-19}{(19.)} gives\FA{q-F38-1-20}
\[\sum \Delta_{x} X = \frac{1}{\sqrt{a}} \left( \frac{\partial}{\partial p} (\sqrt{a} \sum X \Delta_{x} p) + \frac{\partial}{\partial q} (\sqrt{a} \sum X \Delta_{x} q) \right) + h \sum \xi X. \tag{20.}\]

The last two rows of each of the determinants \Go{en-q-F38-1-12}{(12.)} give two independent solutions of the linear equation \Go{en-q-F38-1-16}{(16.)} in the unknowns \(X,\penalty300  Y,\penalty300  Z\). But since that equation has no more than two independent solutions, two pairs of coefficients \(a_{11}, a_{12}\) and \(a_{21}, a_{22}\) can be chosen so that\FA{q-F38-1-21}
\[\left\{ \begin{aligned} & \frac{\partial x}{\partial p} = a_{11} \Delta_{x} p + a_{12} \Delta_{x} q, \quad \frac{\partial x}{\partial q} = a_{21} \Delta_{x} p + a_{22} \Delta_{x} q, \\ & \frac{\partial y}{\partial p} = a_{11} \Delta_{y} p + a_{12} \Delta_{y} q, \quad \frac{\partial y}{\partial q} = a_{21} \Delta_{y} p + a_{22} \Delta_{y} q, \\ & \frac{\partial z}{\partial p} = a_{11} \Delta_{z} p + a_{12} \Delta_{z} q, \quad \frac{\partial z}{\partial q} = a_{21} \Delta_{z} p + a_{22} \Delta_{z} q.\end{aligned} \right. \tag{21.}\]
If we multiply these equations by \(\frac{\partial x}{\partial p},\penalty300  \frac{\partial y}{\partial p},\penalty300  \frac{\partial z}{\partial p}\) or by \(\frac{\partial x}{\partial q},\penalty300  \frac{\partial y}{\partial q},\penalty300  \frac{\partial z}{\partial q}\) and add, we find by \Go{en-q-F38-1-11}{(11.)} that \(a_{12} = a_{21}\) and that
\[\sum dx^{2} = a_{11} dp^{2} + 2 a_{12} dp dq + a_{22} dq^{2} = A.\tag{22.}\]
Squaring the first determinant in \Go{en-q-F38-1-12}{(12.)} gives
\[a = a_{11} a_{22} - a_{12}^{2}. \tag{23.}\]
Solving equations \Go{en-q-F38-1-21}{(21.)} therefore gives
\[a \Delta_{x} p = a_{22} \frac{\partial x}{\partial p} - a_{12} \frac{\partial x}{\partial q}, \quad a \Delta_{x} q = -a_{21} \frac{\partial x}{\partial p} + a_{11} \frac{\partial x}{\partial q}\tag{24.}\]
and consequently, by \Go{en-q-F38-1-10}{(10.)},
\[\begin{aligned} & P = \frac{1}{\sqrt{a}} \left( a_{22} \frac{\partial \varphi}{\partial p} - a_{12} \frac{\partial \varphi}{\partial q} \right) = \sqrt{a} \sum \Delta_{x} (p) \Delta_{x} (\varphi), \\ & Q = \frac{1}{\sqrt{a}} \left( -a_{21} \frac{\partial \varphi}{\partial p} + a_{11} \frac{\partial \varphi}{\partial q} \right) = \sqrt{a} \sum \Delta_{x} (q) \Delta_{x} (\varphi). \end{aligned}\]
Thus if \(\varphi\) and \(\psi\) are two unspecified functions, then
\[\frac{1}{\sqrt{a}} \left( P \frac{\partial \psi}{\partial p} + Q \frac{\partial \psi}{\partial q} \right) = \sum \Delta_{x} (\varphi) \left( \frac{\partial \psi}{\partial p} \Delta_{x} p + \frac{\partial \psi}{\partial q} \Delta_{x} q \right) = \sum \Delta_{x} (\varphi) \Delta_{x} (\psi).\]
If we now set\FA{q-F38-1-25}
\[a \mathsf{A} (\varphi, \psi) = a_{22} \frac{\partial \varphi}{\partial p} \frac{\partial \psi}{\partial p} - a_{12} \left( \frac{\partial \varphi}{\partial p} \frac{\partial \psi}{\partial q} + \frac{\partial \varphi}{\partial q} \frac{\partial \psi}{\partial p} \right) + a_{11} \frac{\partial \varphi}{\partial q} \frac{\partial \psi}{\partial q}, \tag{25.}\]
\NFolio{F38}{7}then (cf. \emph{Beltrami}, Math. Ann. vol. 1, p. 581)\FA{q-F38-1-26}
\[\mathsf{A} (\varphi, \psi) = \sum \Delta_{x} (\varphi) \Delta_{x} (\psi). \tag{26.}\]
Furthermore, by \Go{en-q-F38-1-19}{(19.)},
\[\frac{1}{\sqrt{a}} \left( \frac{\partial P}{\partial p} + \frac{\partial Q}{\partial q} \right) = \sum \Delta_{x} (\Delta_{x} \varphi) = \sum \Delta_{x}^{2} (\varphi).\]
Thus if we set\FA{q-F38-1-27}
\[\sqrt{a} \mathsf{A} (\varphi) = \frac{\partial}{\partial p} \frac{1}{\sqrt{a}} \left( a_{22} \frac{\partial \varphi}{\partial p} - a_{12} \frac{\partial \varphi}{\partial q} \right) + \frac{\partial}{\partial q} \frac{1}{\sqrt{a}} \left( -a_{21} \frac{\partial \varphi}{\partial p} + a_{11} \frac{\partial \varphi}{\partial q} \right), \tag{27.}\]
then\FA{q-F38-1-28}
\[\mathsf{A} (\varphi) = \sum \Delta_{x}^{2} (\varphi). \tag{28.}\]
This elegant representation of the second differential parameter of the form \(A = \sum dx^{2}\) is a rearrangement of the formula given by Mr. \emph{Beltrami}\Fn{In this formula, in which I have kept Mr. \emph{Beltrami}'s notation, the second term is to be read symbolically, so that it is equal to \(-\xi^{2} \frac{\partial^{2} \varphi}{\partial x^{2}} - 2 \xi \eta \frac{\partial^{2} \varphi}{\partial x \partial y} - \cdots\). In contrast, \(\Delta_{x}^{2} (\varphi)\) in formula \Go{en-q-F38-1-28}{(28.)} means that the operation denoted by \(\Delta_{x}\) is to be applied to the expression \(\Delta_{x} (\varphi)\).}:
\[\mathsf{A} (\varphi) = \frac{\partial^{2} \varphi}{\partial x^{2}} + \frac{\partial^{2} \varphi}{\partial y^{2}} + \frac{\partial^{2} \varphi}{\partial z^{2}} - \left( \xi \frac{\partial}{\partial x} + \eta \frac{\partial}{\partial y} + \zeta \frac{\partial}{\partial z} \right)^{2} \varphi - (r' + r'') \left( \xi \frac{\partial \varphi}{\partial x} + \eta \frac{\partial \varphi}{\partial y} + \zeta \frac{\partial \varphi}{\partial z} \right). \tag{29.}\]

Since expressions \Go{en-q-F38-1-26}{(26.)} and \Go{en-q-F38-1-28}{(28.)} are obviously independent of the choice of orthogonal coordinate system, these formulas show that \(\mathsf{A} (\varphi, \psi)\) and \(\mathsf{A} (\varphi)\) are \emph{associated forms} of the differential expression \(A\), that is, they remain invariant under every transformation of that expression.

Remark: To bring out the analytical meaning of formula \Go{en-q-F38-1-19}{(19.)}, I make the following observation. Let \(y_{1},\penalty300  y_{2},\penalty300  \ldots,\penalty300  y_{n}\) be \(n\) independent functions of the \(n\) independent variables \(x_{1},\penalty300  x_{2},\penalty300  \ldots,\penalty300  x_{n}\), let \(A_{1},\penalty300  A_{2},\penalty300  \ldots,\penalty300  A_{n}\) be any \(n\) functions of \(x_{1},\penalty300  x_{2},\penalty300  \ldots,\penalty300  x_{n}\), and, if \(\varphi\) is an unspecified function of these variables, let\FA{q-F38-1-30}
\[\sum A_{\alpha} \frac{\partial \varphi}{\partial x_{\alpha}} = \sum B_{\alpha} \frac{\partial \varphi}{\partial y_{\alpha}}. \tag{30.}\]
If we then set \(\frac{\partial y_{\alpha}}{\partial x_{\beta}} = y_{\alpha\beta}\) and \(\frac{\partial x_{\alpha}}{\partial y_{\beta}} = x_{\alpha\beta}\), the two determinants of order \(n\),
\[|y_{\alpha\beta}| = D, \quad |x_{\beta\alpha}| = \frac{1}{D}\tag{31.}\]
\NFolio{F38}{8}are reciprocal in the sense used above, and consequently
\[\frac{\partial \log D}{\partial x_{\gamma}} = \sum\limits_{\alpha,\beta} x_{\beta\alpha} \frac{\partial y_{\alpha\beta}}{\partial x_{\gamma}} = \sum \frac{\partial x_{\beta}}{\partial y_{\alpha}} \frac{\partial^{2} y_{\alpha}}{\partial x_{\beta} \partial x_{\gamma}} = \sum \frac{\partial y_{\alpha\gamma}}{\partial x_{\beta}} \frac{\partial x_{\beta}}{\partial y_{\alpha}}\]
so that (cf. \emph{Jacobi}, de determin. funct. § 9, (1.); Ges. Werke vol. 3, p. 412)
\[\frac{\partial \log D}{\partial x_{\gamma}} = \sum\limits_{\alpha} \frac{\partial y_{\alpha\gamma}}{\partial y_{\alpha}}. \tag{32.}\]
Hence
\[A_{\gamma} \frac{\partial \log (A_{\gamma} D)}{\partial x_{\gamma}} = A_{\gamma} \sum\limits_{\alpha} \frac{\partial y_{\alpha\gamma}}{\partial y_{\alpha}} + \sum\limits_{\alpha} \frac{\partial A_{\gamma}}{\partial y_{\alpha}} y_{\alpha\gamma} = \sum\limits_{\alpha} \frac{\partial (A_{\gamma} y_{\alpha\gamma})}{\partial y_{\alpha}}.\]
Now since by \Go{en-q-F38-1-30}{(30.)} \(\sum\limits_{\gamma} A_{\gamma} y_{\alpha\gamma} = B_{\alpha}\), it follows that
\[\sum \frac{\partial (A_{\alpha} D)}{\partial x_{\alpha}} = D \sum \frac{\partial B_{\alpha}}{\partial y_{\alpha}}. \tag{33.}\]
This is \emph{Jacobi}'s well-known formula, which underlies his principle of the last multiplier (Ges. Werke, vol. 4, p. 367, \Go{en-q-F38-1-12}{(12.)}).

\Head{\SecMark{F38-s2}{§ 2. On the form C = dξ2 + dη2 + dζ2}§ 2. On the form \(C = d\xi^{2} + d\eta^{2} + d\zeta^{2}\).}
If the Gaussian curvature \(k = r' r''\) is nonzero, so that the surface under consideration is not a developable, then a function of the quantities \(p\) and \(q\) can also be expressed in terms of the quantities \(\xi,\penalty300  \eta,\penalty300  \zeta\). The differential parameter\FA{q-F38-2-1}
\[\Delta_{\xi} \varphi = \frac{\partial \varphi}{\partial \xi} - \xi \sum \xi \frac{\partial \varphi}{\partial \xi}\tag{1.}\]
and the two analogous ones then satisfy the relation\FA{q-F38-2-2}
\[\sum \xi \Delta_{\xi} \varphi = 0, \tag{2.}\]
and from equations \Go{en-q-F38-1-1}{(1.)} of \Go{en-F38-s1}{§ 1} we see that the determinant
\[\begin{vmatrix} \Delta_{\xi} x - \varrho & \Delta_{\eta} x & \Delta_{\zeta} x \\ \Delta_{\xi} y & \Delta_{\eta} y - \varrho & \Delta_{\zeta} y \\ \Delta_{\xi} z & \Delta_{\eta} z & \Delta_{\zeta} z - \varrho \end{vmatrix} = -\varrho (\varrho - \varrho')(\varrho - \varrho'') = -\frac{\varrho}{k} (k \varrho^{2} - h \varrho + 1)\tag{3.}\]
vanishes for the two principal radii of curvature \(\varrho' = \frac{1}{r'}\) and \(\varrho'' = \frac{1}{r''}\). Since, furthermore,\FA{q-F38-2-4}
\[\left\{ \begin{aligned} & \sum \frac{\partial \xi}{\partial p} \Delta_{\xi} p = 1, \quad \sum \frac{\partial \xi}{\partial p} \Delta_{\xi} q = 0, \\ & \sum \frac{\partial \xi}{\partial q} \Delta_{\xi} p = 0, \quad \sum \frac{\partial \xi}{\partial q} \Delta_{\xi} q = 1\end{aligned} \right. \tag{4.}\]
\NFolio{F38}{9}the two determinants\FA{q-F38-2-5}
\[\begin{vmatrix} \xi & \eta & \zeta \\ \frac{\partial \xi}{\partial p} & \frac{\partial \eta}{\partial p} & \frac{\partial \zeta}{\partial p} \\ \frac{\partial \xi}{\partial q} & \frac{\partial \eta}{\partial q} & \frac{\partial \zeta}{\partial q} \end{vmatrix} = \sqrt{c}, \quad \begin{vmatrix} \xi & \eta & \zeta \\ \Delta_{\xi} p & \Delta_{\eta} p & \Delta_{\zeta} p \\ \Delta_{\xi} q & \Delta_{\eta} q & \Delta_{\zeta} q \end{vmatrix} = \frac{1}{\sqrt{c}}\tag{5.}\]
are reciprocal, from which we get
\[\frac{1}{2c} \frac{\partial c}{\partial p} = \sum \Delta_{\xi} \left( \frac{\partial \xi}{\partial p} \right), \quad \frac{1}{2c} \frac{\partial c}{\partial q} = \sum \Delta_{\xi} \left( \frac{\partial \xi}{\partial q} \right)\tag{6.}\]
and, in general,\FA{q-F38-2-7}
\[\sum \Delta_{\xi} X = \frac{1}{\sqrt{c}} \left( \frac{\partial}{\partial p} (\sqrt{c} \sum X \Delta_{\xi} p) + \frac{\partial}{\partial q} (\sqrt{c} \sum X \Delta_{\xi} q) \right) + 2 \sum \xi X. \tag{7.}\]

As in \Go{en-F38-s1}{§ 1}, we find six equations of the form\FA{q-F38-2-8}
\[\left\{ \begin{aligned} & \frac{\partial \xi}{\partial p} = c_{11} \Delta_{\xi} p + c_{12} \Delta_{\xi} q, \quad \frac{\partial \xi}{\partial q} = c_{21} \Delta_{\xi} p + c_{22} \Delta_{\xi} q, \\ & \frac{\partial \eta}{\partial p} = c_{11} \Delta_{\eta} p + c_{12} \Delta_{\eta} q, \quad \frac{\partial \eta}{\partial q} = c_{21} \Delta_{\eta} p + c_{22} \Delta_{\eta} q, \\ & \frac{\partial \zeta}{\partial p} = c_{11} \Delta_{\zeta} p + c_{12} \Delta_{\zeta} q, \quad \frac{\partial \zeta}{\partial q} = c_{21} \Delta_{\zeta} p + c_{22} \Delta_{\zeta} q\end{aligned} \right. \tag{8.}\]
and see from formulas \Go{en-q-F38-2-4}{(4.)} that \(c_{12} = c_{21}\) and that
\[\sum d\xi^{2} = c_{11} dp^{2} + 2 c_{12} dp dq + c_{22} dq^{2} = C\tag{9.}\]
and
\[c = c_{11} c_{22} - c_{12}^{2}.\tag{10.}\]
If we now set\FA{q-F38-2-11}
\[c \mathsf{\Gamma} (\varphi, \psi) = c_{22} \frac{\partial \varphi}{\partial p} \frac{\partial \psi}{\partial p} - c_{12} \left( \frac{\partial \varphi}{\partial p} \frac{\partial \psi}{\partial q} + \frac{\partial \varphi}{\partial q} \frac{\partial \psi}{\partial p} \right) + c_{11} \frac{\partial \varphi}{\partial q} \frac{\partial \psi}{\partial q}\tag{11.}\]
and
\[\sqrt{c} \mathsf{\Gamma} (\varphi) = \frac{\partial}{\partial p} \frac{1}{\sqrt{c}} \left( c_{22} \frac{\partial \varphi}{\partial p} - c_{12} \frac{\partial \varphi}{\partial q} \right) + \frac{\partial}{\partial q} \frac{1}{\sqrt{c}} \left( -c_{21} \frac{\partial \varphi}{\partial p} + c_{11} \frac{\partial \varphi}{\partial q} \right), \tag{12.}\]
we find, as above,\FA{q-F38-2-13}
\[\mathsf{\Gamma} (\varphi, \psi) = \sum \Delta_{\xi} (\varphi) \Delta_{\xi} (\psi)\tag{13.}\]
and
\[\mathsf{\Gamma} (\varphi) = \sum \Delta_{\xi}^{2} (\varphi). \tag{14.}\]
All these formulas, incidentally, are special cases of the formulas in \Go{en-F38-s1}{§ 1}: they are applications of them to the case in which the surface \(\Phi = 0\) is a sphere of radius 1.

\NFolio{F38}{10}\Head{\SecMark{F38-s3}{§ 3. On the form B = dx dξ+ dy dη+ dz dζ}§ 3. On the form \(B = dx d\xi + dy d\eta + dz d\zeta\).}
Since the last two rows of each of the determinants \Go{en-q-F38-1-12}{(12.)} of \Go{en-F38-s1}{§ 1} and \Go{en-q-F38-2-5}{(5.)} of \Go{en-F38-s2}{§ 2} give two independent solutions of the linear equation \Go{en-q-F38-1-16}{(16.)} of \Go{en-F38-s1}{§ 1}, there are six equations of the form\FA{q-F38-3-1}
\[\left\{ \begin{aligned} & \frac{\partial \xi}{\partial p} = b_{11} \Delta_{x} p + b_{12} \Delta_{x} q, \quad \frac{\partial \xi}{\partial q} = b_{21} \Delta_{x} p + b_{22} \Delta_{x} q, \\ & \frac{\partial \eta}{\partial p} = b_{11} \Delta_{y} p + b_{12} \Delta_{y} q, \quad \frac{\partial \eta}{\partial q} = b_{21} \Delta_{y} p + b_{22} \Delta_{y} q, \\ & \frac{\partial \zeta}{\partial p} = b_{11} \Delta_{z} p + b_{12} \Delta_{z} q, \quad \frac{\partial \zeta}{\partial q} = b_{21} \Delta_{z} p + b_{22} \Delta_{z} q. \end{aligned} \right. \tag{1.}\]
Multiplying them by \(\frac{\partial x}{\partial p},\penalty300  \frac{\partial y}{\partial p},\penalty300  \frac{\partial z}{\partial p}\) or by \(\frac{\partial x}{\partial q},\penalty300  \frac{\partial y}{\partial q},\penalty300  \frac{\partial z}{\partial q}\) and adding, we find by \Go{en-q-F38-1-11}{(11.)} of \Go{en-F38-s1}{§ 1} that
\[b_{12} = b_{21} = \sum \frac{\partial \xi}{\partial p} \frac{\partial x}{\partial q} = \sum \frac{\partial x}{\partial p} \frac{\partial \xi}{\partial q} = -\sum \xi \frac{\partial^{2} x}{\partial p \partial q}\]
and
\[\sum d\xi \ldotp dx = b_{11} dp^{2} + 2 b_{12} dp dq + b_{22} dq^{2} = B. \tag{2.}\]

In the same way we get the equations\FA{q-F38-3-3}
\[\left\{ \begin{aligned} & \frac{\partial x}{\partial p} = b_{11} \Delta_{\xi} p + b_{12} \Delta_{\xi} q, \quad \frac{\partial x}{\partial q} = b_{21} \Delta_{\xi} p + b_{22} \Delta_{\xi} q, \\ & \frac{\partial y}{\partial p} = b_{11} \Delta_{\eta} p + b_{12} \Delta_{\eta} q, \quad \frac{\partial y}{\partial q} = b_{21} \Delta_{\eta} p + b_{22} \Delta_{\eta} q, \\ & \frac{\partial z}{\partial p} = b_{11} \Delta_{\zeta} p + b_{12} \Delta_{\zeta} q, \quad \frac{\partial z}{\partial q} = b_{21} \Delta_{\zeta} p + b_{22} \Delta_{\zeta} q\end{aligned} \right. \tag{3.}\]
and see from \Go{en-q-F38-2-4}{(4.)} of \Go{en-F38-s2}{§ 2} that the coefficients \(b_{\varkappa\lambda}\) in them are the same as in \Go{en-q-F38-3-1}{(1.)}. If we set\FA{q-F38-3-4}
\[\sqrt{a} [\varphi, \psi] = \frac{\partial \varphi}{\partial p} \frac{\partial \psi}{\partial q} - \frac{\partial \varphi}{\partial q} \frac{\partial \psi}{\partial p}, \tag{4.}\]
then by \Go{en-q-F38-1-12}{(12.)} of \Go{en-F38-s1}{§ 1} we have \([y, z] = \xi\), and hence by \Go{en-q-F38-1-1}{(1.)} of \Go{en-F38-s1}{§ 1},
\[[ry - \eta, rz - \zeta] = \xi (r - r')(r - r'') = \xi (r^{2} - hr + k), \tag{5.}\]
where \(r\) is a constant. In particular,\FA{q-F38-3-6}
\[[y, z] = \xi, \quad [y, \zeta] + [\eta, z] = h \xi, \quad [\eta, \zeta] = k \xi. \tag{6.}\]

If \(r\) and \(s\) are two constants, then calculating the sum \(\sum [ry - \eta,\penalty300  rz - \zeta][sy - \eta,\penalty300  sz - \zeta]\) and changing the notation \NFolio{F38}{11}gives the equation\FA{q-F38-3-7}
\[\left\{ \begin{aligned} |\alpha a_{\varkappa\lambda} + \beta b_{\varkappa\lambda} + \gamma c_{\varkappa\lambda}| & = a(\alpha + r' \beta + r'^{2} \gamma)(\alpha + r'' \beta + r''^{2} \gamma) \\ & = a(\alpha^{2} + h \alpha \beta + k \beta^{2} + (h^{2} - 2k) \alpha \gamma + hk \beta \gamma + k^{2} \gamma^{2}), \end{aligned} \right. \tag{7.}\]
where \(\alpha,\penalty300  \beta,\penalty300  \gamma\) are three indeterminates. In particular, if we set \(b_{11} b_{22} - b_{12}^{2} = b\), then
\[b = ak, \quad c = ak^{2}, \quad \sqrt{c} = k \sqrt{a}, \tag{8.}\]
where \(\sqrt{a}\) and \(\sqrt{c}\) are defined by equations \Go{en-q-F38-1-12}{(12.)} of \Go{en-F38-s1}{§ 1} and \Go{en-q-F38-2-5}{(5.)} of \Go{en-F38-s2}{§ 2}.

Solving equations \Go{en-q-F38-3-3}{(3.)} gives
\[b \Delta_{\xi} p = b_{22} \frac{\partial x}{\partial p} - b_{12} \frac{\partial x}{\partial q}, \quad b \Delta_{\xi} q = -b_{21} \frac{\partial x}{\partial p} + b_{11} \frac{\partial x}{\partial q}\]
and, more generally,
\[\begin{aligned} \frac{1}{\sqrt{b}} \left( b_{22} \frac{\partial \varphi}{\partial p} - b_{12} \frac{\partial \varphi}{\partial q} \right) & = \sqrt{a} \sum \Delta_{x} p (\sqrt{k} \Delta_{\xi} \varphi) = \sqrt{c} \sum \Delta_{\xi} p \left( \frac{1}{\sqrt{k}} \Delta_{x} \varphi \right), \\ \frac{1}{\sqrt{b}} \left( -b_{21} \frac{\partial \varphi}{\partial p} + b_{11} \frac{\partial \varphi}{\partial q} \right) & = \sqrt{a} \sum \Delta_{x} q (\sqrt{k} \Delta_{\xi} \varphi) = \sqrt{c} \sum \Delta_{\xi} q \left( \frac{1}{\sqrt{k}} \Delta_{x} \varphi \right). \end{aligned}\]
Thus if we set\FA{q-F38-3-9}
\[b \mathsf{B} (\varphi, \psi) = b_{22} \frac{\partial \varphi}{\partial p} \frac{\partial \psi}{\partial p} - b_{12} \left( \frac{\partial \varphi}{\partial p} \frac{\partial \psi}{\partial q} + \frac{\partial \varphi}{\partial q} \frac{\partial \psi}{\partial p} \right) + b_{11} \frac{\partial \varphi}{\partial q} \frac{\partial \psi}{\partial q}\tag{9.}\]
and
\[\sqrt{b} \mathsf{B} (\varphi) = \frac{\partial}{\partial p} \frac{1}{\sqrt{b}} \left( b_{22} \frac{\partial \varphi}{\partial p} - b_{12} \frac{\partial \varphi}{\partial q} \right) + \frac{\partial}{\partial q} \frac{1}{\sqrt{b}} \left( -b_{21} \frac{\partial \varphi}{\partial p} + b_{11} \frac{\partial \varphi}{\partial q} \right), \tag{10.}\]
we get\FA{q-F38-3-11}
\[\mathsf{B} (\varphi, \psi) = \sum \Delta_{x} (\varphi) \Delta_{\xi} (\psi) = \sum \Delta_{\xi} (\varphi) \Delta_{x} (\psi)\tag{11.}\]
and, by \Go{en-q-F38-1-19}{(19.)} of \Go{en-F38-s1}{§ 1} and \Go{en-q-F38-2-7}{(7.)} of \Go{en-F38-s2}{§ 2},
\[\mathsf{B} (\varphi) = \frac{1}{\sqrt{k}} \sum \Delta_{x} (\sqrt{k} \Delta_{\xi} \varphi) = \sqrt{k} \sum \Delta_{\xi} \left( \frac{1}{\sqrt{k}} \Delta_{x} \varphi \right). \tag{12.}\]
Therefore\FA{q-F38-3-13}
\[\left\{ \begin{aligned} & \mathsf{B} (\varphi) + \frac{1}{2k} \mathsf{B} (k, \varphi) = \sum \Delta_{\xi} \Delta_{x} \varphi \\ & = \frac{1}{\sqrt{a} k} \left( \frac{\partial}{\partial p} \frac{1}{\sqrt{a}} \left( b_{22} \frac{\partial \varphi}{\partial p} - b_{12} \frac{\partial \varphi}{\partial q} \right) + \frac{\partial}{\partial q} \frac{1}{\sqrt{a}} \left( -b_{21} \frac{\partial \varphi}{\partial p} + b_{11} \frac{\partial \varphi}{\partial q} \right) \right)\end{aligned} \right. \tag{13.}\]
and\FA{q-F38-3-14}
\[\left\{ \begin{aligned} & \mathsf{B} (\varphi) - \frac{1}{2k} \mathsf{B} (k, \varphi) = \sum \Delta_{x} \Delta_{\xi} \varphi \\ & = \frac{1}{\sqrt{a}} \left( \frac{\partial}{\partial p} \frac{1}{\sqrt{a} k} \left( b_{22} \frac{\partial \varphi}{\partial p} - b_{12} \frac{\partial \varphi}{\partial q} \right) + \frac{\partial}{\partial q} \frac{1}{\sqrt{a} k} \left( -b_{21} \frac{\partial \varphi}{\partial p} + b_{11} \frac{\partial \varphi}{\partial q} \right) \right). \end{aligned} \right. \tag{14.}\]

\NFolio{F38}{12}\Head{\SecMark{F38-s4}{§ 4. On the relation between the forms A, B, and C}§ 4. On the relation between the forms \(A\), \(B\), and \(C\).}
To apply the formulas we have developed, we must know the relations between the differential parameters \Go{en-q-F38-1-5}{(5.)} of \Go{en-F38-s1}{§ 1} and \Go{en-q-F38-2-1}{(1.)} of \Go{en-F38-s2}{§ 2}. If we denote the (symmetric) matrices
\[\begin{bmatrix} a_{11} & a_{12} \\ a_{21} & a_{22} \end{bmatrix}, \quad \begin{bmatrix} b_{11} & b_{12} \\ b_{21} & b_{22} \end{bmatrix}, \quad \begin{bmatrix} c_{11} & c_{12} \\ c_{21} & c_{22}\end{bmatrix}\]
by \(A\), \(B\), and \(C\), then equations \Go{en-q-F38-1-21}{(21.)} of \Go{en-F38-s1}{§ 1} and \Go{en-q-F38-3-1}{(1.)} of \Go{en-F38-s3}{§ 3} give (cf. \emph{Weingarten}, this Journal, vol. 59, p. 382)
\[\begin{bmatrix} \frac{\partial \xi}{\partial p} & \frac{\partial \eta}{\partial p} & \frac{\partial \zeta}{\partial p} \\ \frac{\partial \xi}{\partial q} & \frac{\partial \eta}{\partial q} & \frac{\partial \zeta}{\partial q} \end{bmatrix} = B A^{-1} \begin{bmatrix} \frac{\partial x}{\partial p} & \frac{\partial y}{\partial p} & \frac{\partial z}{\partial p} \\ \frac{\partial x}{\partial q} & \frac{\partial y}{\partial q} & \frac{\partial z}{\partial q} \end{bmatrix}. \tag{1.}\]
From equations \Go{en-q-F38-2-8}{(8.)} of \Go{en-F38-s2}{§ 2} and \Go{en-q-F38-3-3}{(3.)} of \Go{en-F38-s3}{§ 3} we see that \(C B^{-1}\) can also take the place of \(B A^{-1}\) in this formula. Thus \(C B^{-1} = B A^{-1}\), or\FA{q-F38-4-2}
\[C = B A^{-1} B, \quad A = B C^{-1} B. \tag{2.}\]

Since by \Go{en-q-F38-3-7}{(7.)} of \Go{en-F38-s3}{§ 3} the characteristic function of \(B A^{-1}\) is \(r^{2} - hr + k\), this matrix satisfies the equation \((B A^{-1})^{2} - h B A^{-1} + k = 0\), and consequently by \Go{en-q-F38-4-2}{(2.)}
\[C - hB + kA = 0. \tag{3.}\]
Writing this relation in the form \(\frac{A}{a} - h \frac{B}{b} + k \frac{C}{c} = 0\) gives the identity\FA{q-F38-4-4}
\[\mathsf{A} (\varphi, \psi) - h \mathsf{B} (\varphi, \psi) + k \mathsf{\Gamma} (\varphi, \psi) = 0 \tag{4.}\]
between the differential parameters \Go{en-q-F38-1-25}{(25.)} of \Go{en-F38-s1}{§ 1}, \Go{en-q-F38-2-11}{(11.)} of \Go{en-F38-s2}{§ 2}, and \Go{en-q-F38-3-9}{(9.)} of \Go{en-F38-s3}{§ 3}. The definitions \Go{en-q-F38-1-5}{(5.)} of \Go{en-F38-s1}{§ 1} and \Go{en-q-F38-2-1}{(1.)} of \Go{en-F38-s2}{§ 2} give\FA{q-F38-4-5}
\[\left\{ \begin{aligned} & \begin{bmatrix} \Delta_{x} x & \Delta_{y} x & \Delta_{z} x \\ \Delta_{x} y & \Delta_{y} y & \Delta_{z} y \\ \Delta_{x} z & \Delta_{y} z & \Delta_{z} z \end{bmatrix} = \begin{bmatrix} \Delta_{\xi} \xi & \Delta_{\eta} \xi & \Delta_{\zeta} \xi \\ \Delta_{\xi} \eta & \Delta_{\eta} \eta & \Delta_{\zeta} \eta \\ \Delta_{\xi} \zeta & \Delta_{\eta} \zeta & \Delta_{\zeta} \zeta \end{bmatrix} \\ & = \begin{bmatrix} 1 - \xi^{2} & -\xi \eta & -\xi \zeta \\ -\eta \xi & 1 - \eta^{2} & -\eta \zeta \\ -\zeta \xi & -\zeta \eta & 1 - \zeta^{2} \end{bmatrix} = -\begin{bmatrix} 0 & \zeta & -\eta \\ -\zeta & 0 & \xi \\ \eta & -\xi & 0 \end{bmatrix}^{2}. \end{aligned} \right. \tag{5.}\]
\NFolio{F38}{13}It follows from equations \Go{en-q-F38-1-26}{(26.)} of \Go{en-F38-s1}{§ 1}, \Go{en-q-F38-2-13}{(13.)} of \Go{en-F38-s2}{§ 2}, and \Go{en-q-F38-3-11}{(11.)} of \Go{en-F38-s3}{§ 3} that\Fn{The formula \(\Delta_x\varphi = \mathsf{A}(x, \varphi)\) is a special case of Mr. \emph{Beltrami}'s formula \(\Delta_1\varphi\psi = \sqrt{\Delta_1\varphi}\cdot\frac{\delta\psi}{\delta n}\). (Math. Ann. vol. 1, p. 576.)}\FA{q-F38-4-6}
\[\Delta_x\varphi = \mathsf{A}(x, \varphi) = \mathsf{B}(\xi, \varphi), \quad \Delta_\xi\varphi = \mathsf{\Gamma}(\xi, \varphi) = \mathsf{B}(x, \varphi), \tag{6.}\]
and so \Go{en-q-F38-4-4}{(4.)} gives the relations\FA{q-F38-4-7}
\[\mathsf{A}(\xi, \varphi) = h\Delta_x\varphi - k\Delta_\xi\varphi, \quad k\mathsf{\Gamma}(x, \varphi) = h\Delta_\xi\varphi - \Delta_x\varphi, \tag{7.}\]
by which the operations \Go{en-q-F38-1-5}{(5.)} of \Go{en-F38-s1}{§ 1} and \Go{en-q-F38-2-1}{(1.)} of \Go{en-F38-s2}{§ 2} can be reduced to one another. By the first of these relations and equation \Go{en-q-F38-1-26}{(26.)} of \Go{en-F38-s1}{§ 1},\FA{q-F38-4-8}
\[k\Delta_\xi\varphi = h\Delta_x\varphi - \Delta_x\xi\ldotp\Delta_x\varphi - \Delta_y\xi\ldotp\Delta_y\varphi - \Delta_z\xi\ldotp\Delta_z\varphi. \tag{8.}\]
This equation and the two analogous ones solve the equation \(\Delta_x\varphi = \mathsf{B}(\xi, \varphi)\), or, by \Go{en-q-F38-3-11}{(11.)} of \Go{en-F38-s3}{§ 3},\FA{q-F38-4-9}
\[\Delta_x\varphi = \Delta_x\xi\ldotp\Delta_\xi\varphi + \Delta_y\xi\ldotp\Delta_\eta\varphi + \Delta_z\xi\ldotp\Delta_\zeta\varphi\tag{9.}\]
and its analogues. The three equations can be solved even though their determinant vanishes, because equation \Go{en-q-F38-2-2}{(2.)} of \Go{en-F38-s2}{§ 2} holds as well.

Just as by \Go{en-q-F38-4-5}{(5.)} we have \(\Delta_x y = \Delta_y x\) and \(\Delta_\xi\eta = \Delta_\eta\xi\), so by \Go{en-q-F38-4-6}{(6.)} we also have \(\Delta_x\eta = \mathsf{B}(\xi, \eta) = \Delta_y\xi\) and \(\Delta_\xi y = \mathsf{B}(x, y) = \Delta_\eta x\). If we further set \(\varphi = x\) or \(y\) in \Go{en-q-F38-4-8}{(8.)}, we get
\[\Delta_x\xi + k\Delta_\xi x = h(1 - \xi^2), \quad \Delta_y\xi + k\Delta_\xi y = -h\xi\eta,\]
or, putting the equations together,
\[\begin{bmatrix} \Delta_x\xi & \Delta_y\xi & \Delta_z\xi \\ \Delta_x\eta & \Delta_y\eta & \Delta_z\eta \\ \Delta_x\zeta & \Delta_y\zeta & \Delta_z\zeta \end{bmatrix} + k \begin{bmatrix} \Delta_\xi x & \Delta_\eta x & \Delta_\zeta x \\ \Delta_\xi y & \Delta_\eta y & \Delta_\zeta y \\ \Delta_\xi z & \Delta_\eta z & \Delta_\zeta z \end{bmatrix} = h \begin{bmatrix} 1-\xi^2 & -\xi\eta & -\xi\zeta \\ -\eta\xi & 1-\eta^2 & -\eta\zeta \\ -\zeta\xi & -\zeta\eta & 1-\zeta^2 \end{bmatrix}. \tag{10.}\]
Finally, these three symmetric matrices satisfy the relation
\[\begin{bmatrix} \Delta_x\xi & \Delta_y\xi & \Delta_z\xi \\ \Delta_x\eta & \Delta_y\eta & \Delta_z\eta \\ \Delta_x\zeta & \Delta_y\zeta & \Delta_z\zeta \end{bmatrix} \begin{bmatrix} \Delta_\xi x & \Delta_\eta x & \Delta_\zeta x \\ \Delta_\xi y & \Delta_\eta y & \Delta_\zeta y \\ \Delta_\xi z & \Delta_\eta z & \Delta_\zeta z \end{bmatrix} = \begin{bmatrix} 1-\xi^2 & -\xi\eta & -\xi\zeta \\ -\eta\xi & 1-\eta^2 & -\eta\zeta \\ -\zeta\xi & -\zeta\eta & 1-\zeta^2 \end{bmatrix}. \tag{11.}\]
Relations \Go{en-q-F38-4-8}{(8.)} and \Go{en-q-F38-4-9}{(9.)} can be put in a particularly simple form by using the direction cosines \(\xi'\), \(\eta'\), \(\zeta'\) and \(\xi''\), \(\eta''\), \(\zeta''\) of the tangents to the lines of curvature, which we take to be chosen so that \NFolio{F38}{14}the determinant\FA{q-F38-4-12}
\[\begin{vmatrix} \xi & \eta & \zeta \\ \xi' & \eta' & \zeta' \\ \xi'' & \eta'' & \zeta'' \end{vmatrix} = +1\tag{12.}\]
is equal to +1. If for short we set
\[\Delta'\varphi = \sum\xi'\Delta_x\varphi = \sum\xi'\frac{\partial\varphi}{\partial x}, \quad \Delta''\varphi = \sum\xi''\Delta_x\varphi = \sum\xi''\frac{\partial\varphi}{\partial x}, \tag{13.}\]
then by \Go{en-q-F38-1-1}{(1.)} and \Go{en-q-F38-1-7}{(7.)} of \Go{en-F38-s1}{§ 1},\FA{q-F38-4-14}
\[\left\{\begin{aligned} &\xi'\Delta_x\xi + \eta'\Delta_y\xi + \zeta'\Delta_z\xi = r'\xi', & \Delta'\xi &= r'\xi', \\ &\xi''\Delta_x\xi + \eta''\Delta_y\xi + \zeta''\Delta_z\xi = r''\xi'', & \Delta''\xi &= r''\xi'', \end{aligned}\right. \tag{14.}\]
and hence \Go{en-q-F38-4-9}{(9.)} gives\FA{q-F38-4-15}
\[\Delta'\varphi = \sum\xi'\Delta_x\varphi = r'\sum\xi'\Delta_\xi\varphi, \quad \Delta''\varphi = \sum\xi''\Delta_x\varphi = r''\sum\xi''\Delta_\xi\varphi. \tag{15.}\]
If we add the equation \(0 = \sum\xi\Delta_x\varphi = \sum\xi\Delta_\xi\varphi\), we can conversely derive relations \Go{en-q-F38-4-8}{(8.)} and \Go{en-q-F38-4-9}{(9.)} from these equations. Setting \(\varphi = x\) in these equations gives
\[\xi'\Delta_\xi x + \eta'\Delta_\eta x + \zeta'\Delta_\zeta x = \frac{1}{r'}\xi', \quad \xi''\Delta_\xi x + \eta''\Delta_\eta x + \zeta''\Delta_\zeta x = \frac{1}{r''}\xi''. \tag{16.}\]

With the help of these relations we can calculate the expressions to which the differential parameters \(\mathsf{A}(\varphi, \psi)\), \(\mathsf{B}(\varphi, \psi)\), and \(\mathsf{\Gamma}(\varphi, \psi)\) reduce when any two of the six quantities \(x\), \(y\), \(z\), \(\xi\), \(\eta\), \(\zeta\) are put in place of \(\varphi\) and \(\psi\).

I now want to find the values of the second-order differential parameters for these quantities as well. By definition \Go{en-q-F38-1-27}{(27.)} of \Go{en-F38-s1}{§ 1},
\[\begin{aligned} \sqrt{a}\mathsf{A}(\varphi) &= \frac{\partial}{\partial p}(\sqrt{a}\mathsf{A}(p, \varphi)) + \frac{\partial}{\partial q}(\sqrt{a}\mathsf{A}(q, \varphi)) \\ &= \frac{\partial}{\partial p}\left(\frac{\sqrt{c}}{k}\sum\mathsf{A}(\xi, \varphi)\Delta_\xi p\right) + \frac{\partial}{\partial q}\left(\frac{\sqrt{c}}{k}\sum\mathsf{A}(\xi, \varphi)\Delta_\xi q\right)\end{aligned}\]
and hence by \Go{en-q-F38-2-7}{(7.)} of \Go{en-F38-s2}{§ 2},
\[\mathsf{A}(\varphi) = k\sum\Delta_\xi\left(\frac{1}{k}\mathsf{A}(\xi, \varphi)\right), \quad \mathsf{\Gamma}(\varphi) = \frac{1}{k}\sum\Delta_x(k\mathsf{\Gamma}(x, \varphi)).\]

By \Go{en-q-F38-4-7}{(7.)} we therefore have
\[k\mathsf{\Gamma}(\varphi) = \sum\Delta_x(h\Delta_\xi\varphi - \Delta_x\varphi),\]
so that
\[k\mathsf{\Gamma}(\varphi) + \mathsf{A}(\varphi) = \sum\Delta_x\left(\frac{h}{\sqrt{k}}(\sqrt{k}\Delta_\xi\varphi)\right) = \frac{h}{\sqrt{k}}\sum\Delta_x(\sqrt{k}\Delta_\xi\varphi) + \sqrt{k}\sum\Delta_\xi\varphi\ldotp\Delta_x\frac{h}{\sqrt{k}}\]
\NFolio{F38}{15}and consequently\FA{q-F38-4-17}
\[\mathsf{A}(\varphi) - h\mathsf{B}(\varphi) + k\mathsf{\Gamma}(\varphi) = \sqrt{k}\,\mathsf{B}\left(\frac{h}{\sqrt{k}}, \varphi\right). \tag{17.}\]

If \(l\) is one of the three quantities \(x\), \(y\), \(z\) and \(\lambda\) the corresponding one of \(\xi\), \(\eta\), \(\zeta\), then by \Go{en-q-F38-4-5}{(5.)} \(\Delta_x l = -\xi\lambda\) or \(1 - \xi\lambda\), and consequently
\[\mathsf{A}(l) = \sum\Delta_x(\Delta_x l) = -\sum\Delta_x(\xi\lambda) = -\sum\xi\Delta_x\lambda - \lambda\sum\Delta_x\xi = -h\lambda\]
by \Go{en-q-F38-1-6}{(6.)} and \Go{en-q-F38-1-9}{(9.)} of \Go{en-F38-s1}{§ 1}. In the same way we get \(\mathsf{B}(l)\) by means of relation \Go{en-q-F38-3-13}{(13.)} of \Go{en-F38-s3}{§ 3}, and then find \(\mathsf{\Gamma}(l)\) from formula \Go{en-q-F38-4-17}{(17.)}. Similarly we calculate \(\mathsf{\Gamma}(\lambda)\), then \(\mathsf{B}(\lambda)\) by means of relation \Go{en-q-F38-3-14}{(14.)} of \Go{en-F38-s3}{§ 3}, and finally \(\mathsf{A}(\lambda)\) from formula \Go{en-q-F38-4-17}{(17.)}. Thus we arrive at the equations
\[\left\{\begin{aligned} &\mathsf{A}(x) = -h\xi, & &\mathsf{B}(x) = -2\xi - \frac{1}{2k}\Delta_\xi k, & &\mathsf{\Gamma}(x) = -\frac{h}{k}\xi + \Delta_\xi\left(\frac{h}{k}\right), \\ &\mathsf{A}(\xi) = -(h^2 - 2k)\xi + \Delta_x h, & &\mathsf{B}(\xi) = -h\xi + \frac{1}{2k}\Delta_x k, & &\mathsf{\Gamma}(\xi) = -2\xi, \end{aligned}\right. \tag{18.}\]
the first of which was given by Mr. \emph{Beltrami}.

If we set
\[2t = \sum x^2, \quad \tau = \sum x\xi, \tag{19.}\]
then\FA{q-F38-4-20}
\[\Delta_x t = \Delta_\xi\tau = x - \xi \tau\tag{20.}\]
and hence (cf. \emph{Weingarten}, Ueber die Theorie der auf einander abwickelbaren Oberflächen \textup{[On the Theory of Surfaces Applicable to One Another]}; Festschrift der techn. Hochschule zu Berlin, 1884; p. 42)
\[\mathsf{A}(t) = 2 - h\tau, \quad \mathsf{\Gamma}(\tau) = \frac{h}{k} - 2\tau. \tag{21.}\]

The formulas above give new representations of the differential parameters \(\mathsf{A}(\varphi)\), \(\mathsf{B}(\varphi)\), and \(\mathsf{\Gamma}(\varphi)\). If \(\mathsf{H}(\varphi)\) is any one of them, then, since \(\mathsf{H}(\varphi)\) is a linear combination of \(\frac{\partial^2\varphi}{\partial p^2}\), \(\frac{\partial^2\varphi}{\partial p\partial q}\), \(\frac{\partial^2\varphi}{\partial q^2}\), \(\frac{\partial\varphi}{\partial p}\), \(\frac{\partial\varphi}{\partial q}\), we have
\[\mathsf{H}(\varphi\ldotp\psi) = \varphi\mathsf{H}(\psi) + \psi\mathsf{H}(\varphi) + 2\mathsf{H}(\varphi, \psi).\]
If we now express \(\mathsf{H}(\varphi)\) in terms of \(\frac{\partial^2\varphi}{\partial x^2}\), \(\frac{\partial^2\varphi}{\partial x\partial y},\penalty300  \cdots \frac{\partial\varphi}{\partial x},\penalty300  \cdots\), we can find the coefficients by setting \(\varphi = x\), \(y\), \(z\), \(x^2\), \(xy\), \(\ldots\). This gives the formulas
\[\left\{\begin{aligned} \mathsf{H}(\varphi) &= \mathsf{H}(x, x)\frac{\partial^2\varphi}{\partial x^2} + 2\mathsf{H}(x, y)\frac{\partial^2\varphi}{\partial x\partial y} + \cdots + \sum\mathsf{H}(x)\frac{\partial\varphi}{\partial x} \\ &= \mathsf{H}(\xi, \xi)\frac{\partial^2\varphi}{\partial\xi^2} + 2\mathsf{H}(\xi, \eta)\frac{\partial^2\varphi}{\partial\xi\partial\eta} + \cdots + \sum\mathsf{H}(\xi)\frac{\partial\varphi}{\partial\xi}\end{aligned}\right. \tag{22.}\]
\NFolio{F38}{16}and
\[\left\{\begin{aligned} \mathsf{H}(\varphi, \psi) &= \mathsf{H}(x, x)\frac{\partial\varphi}{\partial x}\frac{\partial\psi}{\partial x} + \mathsf{H}(x, y)\left(\frac{\partial\varphi}{\partial x}\frac{\partial\psi}{\partial y} + \frac{\partial\varphi}{\partial y}\frac{\partial\psi}{\partial x}\right) + \cdots \\ &= \mathsf{H}(\xi, \xi)\frac{\partial\varphi}{\partial\xi}\frac{\partial\psi}{\partial\xi} + \mathsf{H}(\xi, \eta)\left(\frac{\partial\varphi}{\partial\xi}\frac{\partial\psi}{\partial\eta} + \frac{\partial\varphi}{\partial\eta}\frac{\partial\psi}{\partial\xi}\right) + \cdots. \end{aligned}\right. \tag{23.}\]

In the expression \(\Delta_y(\Delta_z\varphi) - \Delta_z(\Delta_y\varphi)\) the second-order derivatives cancel, as is well known. Now if \(l\) and \(\lambda\) have the same meaning as above, this first-order differential expression is equal to \(-\Delta_y(\zeta\lambda) + \Delta_z(\eta\lambda)\) for \(\varphi = l\), or, since \(\Delta_y\zeta = \Delta_z\eta\), to
\[\eta\Delta_z\lambda - \zeta\Delta_y\lambda = \eta\Delta_l\zeta - \zeta\Delta_l\eta = \eta\mathsf{A}(\zeta, l) - \zeta\mathsf{A}(\eta, l),\]
and hence\FA{q-F38-4-24}
\[\Delta_y(\Delta_z\varphi) - \Delta_z(\Delta_y\varphi) = \eta\mathsf{A}(\zeta, \varphi) - \zeta\mathsf{A}(\eta, \varphi)\tag{24.}\]
and likewise\FA{q-F38-4-25}
\[\Delta_\eta(\Delta_\zeta\varphi) - \Delta_\zeta(\Delta_\eta\varphi) = \eta\Delta_\zeta\varphi - \zeta\Delta_\eta\varphi. \tag{25.}\]
These formulas can be put in yet another form. From equations \Go{en-q-F38-1-12}{(12.)} and \Go{en-q-F38-1-13}{(13.)} of \Go{en-F38-s1}{§ 1} and \Go{en-q-F38-3-4}{(4.)} of \Go{en-F38-s3}{§ 3} we get
\[[\varphi, \psi] = \begin{vmatrix} \xi & \eta & \zeta \\ \Delta_x\varphi & \Delta_y\varphi & \Delta_z\varphi \\ \Delta_x\psi & \Delta_y\psi & \Delta_z\psi \end{vmatrix} = \frac{1}{\xi}(\Delta_y\varphi\ldotp\Delta_z\psi - \Delta_z\varphi\ldotp\Delta_y\psi). \tag{26.}\]
The last formula and the two analogous ones follow from the equations \(\sum\xi\Delta_x\varphi = 0\) and \(\sum\xi\Delta_x\psi = 0\). Thus for \(\psi = x\),
\[[\varphi, x] = \eta\Delta_z\varphi - \zeta\Delta_y\varphi\tag{27.}\]
and consequently
\[-\Delta_x\varphi = \eta[\varphi, z] - \zeta[\varphi, y]. \tag{28.}\]
In the same way we find the equations
\[\frac{1}{k}[\varphi, \psi] = \begin{vmatrix} \xi & \eta & \zeta \\ \Delta_\xi\varphi & \Delta_\eta\varphi & \Delta_\zeta\varphi \\ \Delta_\xi\psi & \Delta_\eta\psi & \Delta_\zeta\psi \end{vmatrix} = \frac{1}{\xi}(\Delta_\eta\varphi\ldotp\Delta_\zeta\psi - \Delta_\zeta\varphi\ldotp\Delta_\eta\psi)\tag{29.}\]
and
\[\frac{1}{k}[\varphi, \xi] = \eta\Delta_\zeta\varphi - \zeta\Delta_\eta\varphi\tag{30.}\]
and consequently
\[-k\Delta_\xi\varphi = \eta[\varphi, \zeta] - \zeta[\varphi, \eta]. \tag{31.}\]
\NFolio{F38}{17}Equations \Go{en-q-F38-4-7}{(7.)}, \Go{en-q-F38-4-24}{(24.)}, and \Go{en-q-F38-4-25}{(25.)} therefore give the relations\FA{q-F38-4-32}
\[\Delta_y(\Delta_z\varphi) - \Delta_z(\Delta_y\varphi) = h[\varphi, x] - [\varphi, \xi], \quad \Delta_\eta(\Delta_\zeta\varphi) - \Delta_\zeta(\Delta_\eta\varphi) = \frac{1}{k}[\varphi, \xi], \tag{32.}\]
which can also be derived directly from equations \Go{en-q-F38-1-20}{(20.)} of \Go{en-F38-s1}{§ 1} and \Go{en-q-F38-2-7}{(7.)} of \Go{en-F38-s2}{§ 2}. I mention in passing that
\[\mathsf{A}(\varphi, \psi) = \sum[\varphi, x][\psi, x], \quad \mathsf{A}(\varphi) = \sum[[\varphi, x], x]\tag{33.}\]
and that \(\mathsf{B}(\varphi)\) and \(\mathsf{\Gamma}(\varphi)\) can be represented in a similar way. The operations used in these formulas are related to those in equation \Go{en-q-F38-1-28}{(28.)} of \Go{en-F38-s1}{§ 1} by\FA{q-F38-4-34}
\[\sum\Delta_x[\varphi, x] = 0, \quad \sum[\Delta_x\varphi, x] = 0. \tag{34.}\]

\Head{\SecMark{F38-s5}{§ 5. On the skew covariant L}§ 5. On the skew covariant \(L\).}
The system of simultaneous covariants of the forms \(A\) and \(B\) is made complete by adding the bilinear form
\[\left\{\begin{aligned} L &= \frac{1}{\sqrt{a}}((a_{11}dp + a_{12}dq)(b_{21}\delta p + b_{22}\delta q) - (a_{21}dp + a_{22}dq)(b_{11}\delta p + b_{12}\delta q)) \\ &= l_{11}dp\delta p + l_{12}dp\delta q + l_{21}dq\delta p + l_{22}dq\delta q, \end{aligned}\right. \tag{1.}\]
where
\[l_{11}l_{22} - l_{12}l_{21} = ak, \quad l_{12} - l_{21} = \sqrt{a}h.\tag{2.}\]
Let the associated differential parameters be
\[ak\mathsf{\Lambda}(\varphi, \psi) = l_{22}\frac{\partial\varphi}{\partial p}\frac{\partial\psi}{\partial p} - l_{21}\frac{\partial\varphi}{\partial p}\frac{\partial\psi}{\partial q} - l_{12}\frac{\partial\varphi}{\partial q}\frac{\partial\psi}{\partial p} + l_{11}\frac{\partial\varphi}{\partial q}\frac{\partial\psi}{\partial q}\tag{3.}\]
and, with a slight departure from our earlier conventions,\FA{q-F38-5-4}
\[\left\{\begin{aligned} \sqrt{a}k\mathsf{\Lambda}(\varphi) &= \frac{\partial}{\partial p}\frac{1}{\sqrt{a}}\left(l_{22}\frac{\partial\varphi}{\partial p} - l_{12}\frac{\partial\varphi}{\partial q}\right) + \frac{\partial}{\partial q}\frac{1}{\sqrt{a}}\left(-l_{21}\frac{\partial\varphi}{\partial p} + l_{11}\frac{\partial\varphi}{\partial q}\right), \\ \sqrt{a}\mathsf{M}(\varphi) &= \frac{\partial}{\partial p}\frac{1}{\sqrt{a}k}\left(l_{22}\frac{\partial\varphi}{\partial p} - l_{21}\frac{\partial\varphi}{\partial q}\right) + \frac{\partial}{\partial q}\frac{1}{\sqrt{a}k}\left(-l_{12}\frac{\partial\varphi}{\partial p} + l_{11}\frac{\partial\varphi}{\partial q}\right). \end{aligned}\right. \tag{4.}\]
They satisfy the relations\FA{q-F38-5-5}
\[\mathsf{\Lambda}(\varphi, \psi) - \mathsf{\Lambda}(\psi, \varphi) = \frac{h}{k}[\varphi, \psi], \quad \mathsf{\Lambda}(\varphi) - \mathsf{M}(\varphi) = \frac{1}{h}\mathsf{\Lambda}(\varphi, h) - \frac{k}{h}\mathsf{\Lambda}\left(\frac{h}{k}, \varphi\right). \tag{5.}\]
Now
\[\begin{aligned} a_{11}dp + a_{12}dq &= \sum\frac{\partial x}{\partial p}dx, & a_{21}dp + a_{22}dq &= \sum\frac{\partial x}{\partial q}dx, \\ b_{11}\delta p + b_{12}\delta q &= \sum\frac{\partial x}{\partial p}\delta\xi, & b_{21}\delta p + b_{22}\delta q &= \sum\frac{\partial x}{\partial q}\delta\xi\end{aligned}\]
\NFolio{F38}{18}and hence by \Go{en-q-F38-3-6}{(6.)} of \Go{en-F38-s3}{§ 3},
\[\sqrt{a}L = \sum\begin{vmatrix} \frac{\partial y}{\partial p} & \frac{\partial z}{\partial p} \\ \frac{\partial y}{\partial q} & \frac{\partial z}{\partial q} \end{vmatrix} \begin{vmatrix} dy & dz \\ \delta\eta & \delta\zeta \end{vmatrix} = \sqrt{a}\sum\xi\begin{vmatrix} dy & dz \\ \delta\eta & \delta\zeta \end{vmatrix},\]
so that
\[L = \begin{vmatrix} \xi & \eta & \zeta \\ dx & dy & dz \\ \delta\xi & \delta\eta & \delta\zeta \end{vmatrix} = \frac{1}{\xi}(dy\delta\zeta - dz\delta\eta). \tag{6.}\]
The last formula and its two analogues follow from \(\sum\xi dx = \sum\xi\delta\xi = 0\). Furthermore,
\[\begin{aligned} \sqrt{a}ak\mathsf{\Lambda}(\varphi, \psi) = {}&\left(a_{22}\frac{\partial\varphi}{\partial p} - a_{12}\frac{\partial\varphi}{\partial q}\right)\left(-b_{21}\frac{\partial\psi}{\partial p} + b_{11}\frac{\partial\psi}{\partial q}\right) \\ &-\left(-a_{21}\frac{\partial\varphi}{\partial p} + a_{11}\frac{\partial\varphi}{\partial q}\right)\left(b_{22}\frac{\partial\psi}{\partial p} - b_{12}\frac{\partial\psi}{\partial q}\right), \end{aligned}\]
so by \Go{en-q-F38-1-26}{(26.)} of \Go{en-F38-s1}{§ 1} and \Go{en-q-F38-3-11}{(11.)} of \Go{en-F38-s3}{§ 3},
\[\frac{1}{\sqrt{a}}\mathsf{\Lambda}(\varphi, \psi) = (\sum\Delta_x p\ldotp\Delta_x\varphi)(\sum\Delta_x q\ldotp\Delta_\xi\psi) - (\sum\Delta_x q\ldotp\Delta_x\varphi)(\sum\Delta_x p\ldotp\Delta_\xi\psi)\]
and hence by \Go{en-q-F38-1-12}{(12.)} of \Go{en-F38-s1}{§ 1},\FA{q-F38-5-7}
\[\mathsf{\Lambda}(\varphi, \psi) = \begin{vmatrix} \xi & \eta & \zeta \\ \Delta_x\varphi & \Delta_y\varphi & \Delta_z\varphi \\ \Delta_\xi\psi & \Delta_\eta\psi & \Delta_\zeta\psi \end{vmatrix} = \frac{1}{\xi}(\Delta_y\varphi\ldotp\Delta_\zeta\psi - \Delta_z\varphi\ldotp\Delta_\eta\psi). \tag{7.}\]
Therefore\FA{q-F38-5-8}
\[\left\{\begin{aligned} &\mathsf{\Lambda}(\varphi, \xi) = [\varphi, x] = \eta\Delta_z\varphi - \zeta\Delta_y\varphi, \\ &\mathsf{\Lambda}(x, \varphi) = \frac{1}{k}[\xi, \varphi] = -(\eta\Delta_\zeta\varphi - \zeta\Delta_\eta\varphi), \end{aligned}\right. \tag{8.}\]
and so by \Go{en-q-F38-4-32}{(32.)} of \Go{en-F38-s4}{§ 4} and \Go{en-q-F38-5-5}{(5.)},\FA{q-F38-5-9}
\[k\mathsf{\Lambda}(\varphi, x) = \Delta_y(\Delta_z\varphi) - \Delta_z(\Delta_y\varphi), \quad -\mathsf{\Lambda}(x, \varphi) = \Delta_\eta(\Delta_\zeta\varphi) - \Delta_\zeta(\Delta_\eta\varphi). \tag{9.}\]
By \Go{en-q-F38-5-4}{(4.)},
\[\sqrt{a}k\mathsf{\Lambda}(\varphi) = \frac{\partial}{\partial p}(\sqrt{a}k\mathsf{\Lambda}(\varphi, p)) + \frac{\partial}{\partial q}(\sqrt{a}k\mathsf{\Lambda}(\varphi, q)),\]
and from this, by means of formulas \Go{en-q-F38-1-19}{(19.)} of \Go{en-F38-s1}{§ 1} and \Go{en-q-F38-2-7}{(7.)} of \Go{en-F38-s2}{§ 2}, we get
\[\mathsf{\Lambda}(\varphi) = \sum\Delta_\xi\mathsf{\Lambda}(\varphi, \xi), \quad k\mathsf{\Lambda}(\varphi) = \sum\Delta_x(k\mathsf{\Lambda}(\varphi, x))\]
and hence by \Go{en-q-F38-5-9}{(9.)},\FA{q-F38-5-10}
\[k\mathsf{\Lambda}(\varphi) = \sum\pm\Delta_x\Delta_y\Delta_z\varphi, \tag{10.}\]
\NFolio{F38}{19}where the sign \(\sum\pm\) denotes an aggregate of six terms formed in the manner of a determinant. Similarly,
\[\mathsf{\Lambda}(\varphi) = \sum\pm\Delta_\xi(\eta\Delta_z\varphi) = \sum\pm\eta\Delta_\xi\Delta_z\varphi,\]
because \(\Delta_\eta\zeta = \Delta_\zeta\eta\), so that\FA{q-F38-5-11}
\[-\mathsf{\Lambda}(\varphi) = \sum\pm\xi\Delta_\eta\Delta_z\varphi = \sum\pm\Delta_\xi\Delta_\eta\Delta_z\varphi. \tag{11.}\]
Now
\[\begin{aligned} \zeta[\varphi, y] - \eta[\varphi, z] = \Delta_x\varphi = \mathsf{B}(\xi, \varphi) &= \Delta_\xi\xi\ldotp\Delta_x\varphi + \Delta_\xi\eta\ldotp\Delta_y\varphi + \Delta_\xi\zeta\ldotp\Delta_z\varphi \\ &= -\xi\Delta_\xi\Delta_x\varphi - \eta\Delta_\xi\Delta_y\varphi - \zeta\Delta_\xi\Delta_z\varphi. \end{aligned}\]
If we eliminate the first term of the last sum by means of the formula \(\sum\xi\Delta_\xi\psi = 0\), we get \(\eta Z - \zeta Y = 0\), provided we put, for short,
\[X = \Delta_\eta\Delta_z\varphi - \Delta_\zeta\Delta_y\varphi - [\varphi, x].\]
Hence
\[\frac{X}{\xi} = \frac{Y}{\eta} = \frac{Z}{\zeta} = \frac{\sum\xi X}{\sum\xi^2},\]
and since by \Go{en-q-F38-5-11}{(11.)} \(\sum\xi X = -\mathsf{\Lambda}(\varphi)\), we get\FA{q-F38-5-12}
\[\Delta_\eta\Delta_z\varphi - \Delta_\zeta\Delta_y\varphi = \mathsf{\Lambda}(\varphi, \xi) - \xi\mathsf{\Lambda}(\varphi). \tag{12.}\]
But by \Go{en-q-F38-4-34}{(34.)} of \Go{en-F38-s4}{§ 4}, \(\sum\Delta_x\mathsf{\Lambda}(\varphi, \xi) = 0\), and \(\sum\Delta_x(\xi\psi) = h\psi\), so \Go{en-q-F38-5-12}{(12.)} gives
\[-h\mathsf{\Lambda}(\varphi) = \sum\pm\Delta_x\Delta_\eta\Delta_z\varphi. \tag{13.}\]

In the same way we find the formulas
\[\Delta_y\Delta_\zeta\varphi - \Delta_z\Delta_\eta\varphi = \mathsf{\Lambda}(\varphi, \xi) + \xi\mathsf{M}(\varphi), \tag{14.}\]
\[\FA{q-F38-5-15}\mathopen{}\mathsf{M}(\varphi) = \sum\pm\xi\Delta_y\Delta_\zeta\varphi,\tag{15.}\]
and
\[\mathsf{M}(\varphi) = -\sum\pm\Delta_x\Delta_\eta\Delta_\zeta\varphi = \frac{1}{h}\sum\pm\Delta_x\Delta_y\Delta_\zeta\varphi, \tag{16.}\]
while \(\sum\pm\Delta_\xi\Delta_\eta\Delta_\zeta\varphi\) vanishes identically.

Multiplying determinant \Go{en-q-F38-5-7}{(7.)} by determinant \Go{en-q-F38-4-12}{(12.)} of \Go{en-F38-s4}{§ 4} gives, by \Go{en-q-F38-4-15}{(15.)} of \Go{en-F38-s4}{§ 4},
\[k\mathsf{\Lambda}(\varphi, \psi) = r'\Delta'\varphi\ldotp\Delta''\psi - r''\Delta''\varphi\ldotp\Delta'\psi, \tag{17.}\]
so that\FA{q-F38-5-18}
\[\left\{\begin{aligned} &[\varphi, \psi] = \Delta'\varphi\ldotp\Delta''\psi - \Delta''\varphi\ldotp\Delta'\psi, \\ &k(\mathsf{\Lambda}(\varphi, \psi) + \mathsf{\Lambda}(\psi, \varphi)) = (r' - r'')(\Delta'\varphi\ldotp\Delta''\psi + \Delta''\varphi\ldotp\Delta'\psi)\end{aligned}\right. \tag{18.}\]
\NFolio{F38}{20}and hence
\[\left\{\begin{aligned} &k\mathsf{\Lambda}(x, x) = \mathsf{\Lambda}(\xi, \xi) = [\xi, x] = (r' - r'')\xi'\xi'', \\ &\begin{aligned} k(\mathsf{\Lambda}(x, y) + \mathsf{\Lambda}(y, x)) = \mathsf{\Lambda}(\xi, \eta) + \mathsf{\Lambda}(\eta, \xi) &= [\xi, y] + [\eta, x] \\ &= (r' - r'')(\xi'\eta'' + \xi''\eta'). \end{aligned} \end{aligned}\right. \tag{19.}\]
By \Go{en-q-F38-5-8}{(8.)} and \Go{en-q-F38-5-11}{(11.)},
\[k\mathsf{\Lambda}(\varphi) = \sum[\xi, \Delta_x\varphi] = \sum\left[\xi, \frac{\partial\varphi}{\partial x}\right] = [\xi, x]\frac{\partial^2\varphi}{\partial x^2} + ([\xi, y] + [\eta, x])\frac{\partial^2\varphi}{\partial x\partial y} + \cdots\]
and therefore\FA{q-F38-5-20}
\[\frac{k}{r' - r''}\mathsf{\Lambda}(\varphi) = \xi'\xi''\frac{\partial^2\varphi}{\partial x^2} + (\xi'\eta'' + \xi''\eta')\frac{\partial^2\varphi}{\partial x\partial y} + \cdots\tag{20.}\]
and similarly
\[\frac{1}{r' - r''}\mathsf{M}(\varphi) = \xi'\xi''\frac{\partial^2\varphi}{\partial\xi^2} + (\xi'\eta'' + \xi''\eta')\frac{\partial^2\varphi}{\partial\xi\partial\eta} + \cdots. \tag{21.}\]
Since by \Go{en-q-F38-5-11}{(11.)} \(-\mathsf{\Lambda}(\varphi) = \sum\pm\xi\frac{\partial}{\partial\eta}(\Delta_z\varphi)\), the differential equation \(\mathsf{\Lambda}(\varphi) = 0\) says that the expression \(\sum\Delta_x\varphi\ldotp d\xi\), or\FA{q-F38-5-22}
\[\sum\frac{\partial\varphi}{\partial x}d\xi = \sum\mathsf{A}(\xi, \varphi)dx\tag{22.}\]
is an exact differential under the condition \(\sum\xi dx = 0\). Similarly, by \Go{en-q-F38-5-15}{(15.)}, the differential equation \(\mathsf{M}(\varphi) = 0\) says that the expression
\[\sum\frac{\partial\varphi}{\partial\xi}dx = \sum\mathsf{\Gamma}(x, \varphi)d\xi\tag{23.}\]
is an exact differential on the surface \(\Phi = 0\). We can also state these results as follows. If \(\varphi\) and \(\psi\) are two functions of \(p\) and \(q\) satisfying the relations\FA{q-F38-5-24}
\[\Delta_x\varphi = \Delta_\xi\psi, \quad \Delta_y\varphi = \Delta_\eta\psi, \quad \Delta_z\varphi = \Delta_\zeta\psi\tag{24.}\]
then
\[\mathsf{\Lambda}(\varphi) = 0, \quad \mathsf{M}(\psi) = 0, \quad \mathsf{\Lambda}(\varphi, \psi) = 0, \tag{25.}\]
and conversely, if \(\mathsf{\Lambda}(\varphi) = 0\), there is a function \(\psi\) satisfying conditions \Go{en-q-F38-5-24}{(24.)}, and if \(\mathsf{M}(\psi) = 0\), there is a function \(\varphi\) satisfying them. Thus by \Go{en-q-F38-4-5}{(5.)} and \Go{en-q-F38-4-20}{(20.)} of \Go{en-F38-s4}{§ 4}, \(\mathsf{\Lambda}(\varphi)\) vanishes for \(\varphi = x\), \(y\), \(z\), and \(t\), and \(\mathsf{M}(\psi)\) for \(\psi = \xi\), \(\eta\), \(\zeta\), and \(\tau\) (cf. \emph{Lamé}, Leçons sur les coordonnées curvilignes \textup{[Lectures on Curvilinear Coordinates]}, p. 89). By \Go{en-q-F38-4-15}{(15.)} of \Go{en-F38-s4}{§ 4}, the three equations \Go{en-q-F38-5-24}{(24.)}, one of which follows from the other two, can be replaced by the two equations
\[r'\Delta'\varphi = \Delta'\psi, \quad r''\Delta''\varphi = \Delta''\psi.\tag{26.}\]

\NFolio{F38}{21}\Head{\SecMark{F38-s6}{§ 6. On orthogonal systems of surfaces}§ 6. On orthogonal systems of surfaces.}
I apply the formulas derived in the last section to a problem that has often been treated: to find the condition under which a family of surfaces \(\Phi(x,\penalty300  y,\penalty300  z) = \lambda\) belongs to an orthogonal system of surfaces. (Cf. \emph{Weingarten}, this Journal, vol. 83, cited below as \emph{W.}) I keep the notation used so far, but assume that the quantities \(\xi\), \(\xi'\), \(r'\), \(\ldots\) are expressed either as functions of \(x\), \(y\), \(z\) or as functions of \(p\), \(q\), \(\lambda\) (but not of \(x\), \(y\), \(z\) and \(\lambda\)). The relations we have derived between them are then identities. For the partial derivative \(\frac{\partial\varphi}{\partial x}\) I also use the symbols \(D_x\varphi\) and \(\varphi_x\), and for short I put
\[\Delta\varphi = \sum\xi D_x\varphi. \tag{1.}\]
Writing equation \Go{en-q-F38-4-14}{(14.)} of \Go{en-F38-s4}{§ 4} in the form
\[\xi'\Delta_x\xi + \eta'\Delta_x\eta + \zeta'\Delta_x\zeta = r'\xi'\]
gives
\[\xi\Delta_x\xi' + \eta\Delta_x\eta' + \zeta\Delta_x\zeta' = -r'\xi'\]
and hence by \Go{en-q-F38-1-6}{(6.)} of \Go{en-F38-s1}{§ 1},
\[\eta(\Delta_x\eta' - \Delta_y\xi') + \zeta(\Delta_x\zeta' - \Delta_z\xi') = -r'\xi'.\]
Multiplying by \(\xi''\) and summing gives
\[\sum\pm\xi'\Delta_y\zeta' = 0. \tag{2.}\]
If we substitute\FA{q-F38-6-3}
\[\Delta_x\varphi = D_x\varphi - \xi\Delta\varphi \tag{3.}\]
here, we find \(\sum\pm\xi'D_y\zeta' = -\sum\xi''\Delta\xi'\). Therefore (cf. \emph{Cayley}, Comptes Rendus vol. 75, p. 181)\FA{q-F38-6-4}
\[J = \sum\pm\xi'D_y\zeta' = \sum\pm\xi''D_y\zeta'' = \sum\xi'\Delta\xi'' = -\sum\xi''\Delta\xi'. \tag{4.}\]
If we now set
\[m^{-2} = \Phi_x^2 + \Phi_y^2 + \Phi_z^2, \tag{5.}\]
then
\[-m^{-3}D_x m = \Phi_x\Phi_{xx} + \Phi_y\Phi_{xy} + \Phi_z\Phi_{xz} = \frac{1}{m}\Delta\Phi_x = \frac{1}{m}\Delta\frac{\xi}{m},\]
\NFolio{F38}{22}so that \(D_x m = \xi\Delta m - m\Delta\xi\), and hence (\emph{W.}, p. 5, bottom)\FA{q-F38-6-6}
\[\Delta_x m = -m\Delta\xi. \tag{6.}\]
Therefore \(\Delta'm = \sum\xi'\Delta_x m = -m\sum\xi'\Delta\xi\). Solving the three equations
\[\sum\xi\Delta\xi' = \frac{1}{m}\Delta'm, \quad \sum\xi'\Delta\xi' = 0, \quad \sum\xi''\Delta\xi' = -J\]
gives
\[\Delta\xi' = \frac{1}{m}\Delta'(m)\xi - J\xi''. \tag{7.}\]
Since \(\Delta\varphi = \sum\xi D_x\varphi\) and \(\Delta'\varphi = \sum\xi'D_x\varphi\), it follows by \Go{en-q-F38-4-14}{(14.)} of \Go{en-F38-s4}{§ 4} that
\[\Delta'\Delta\varphi - \Delta\Delta'\varphi = \sum(\Delta'\xi - \Delta\xi')D_x\varphi = r'\Delta'\varphi - \frac{1}{m}\Delta'm\ldotp\Delta\varphi + J\Delta''\varphi\]
(cf. \Go{en-q-F38-8-6}{(6.)} of \Go{en-F38-s8}{§ 8}), or
\[\frac{1}{m}\Delta'(m\Delta\varphi) - \Delta\Delta'\varphi = r'\Delta'\varphi + J\Delta''\varphi. \tag{8.}\]
If in this equation\Fn{If we assume that \(\Phi = \lambda\) belongs to an orthogonal system of surfaces, then \(J = 0\) and \(\sum dx^2 = m^2d\lambda^2 + m_1^2d\lambda_1^2 + m_2^2d\lambda_2^2\), so that \(m\Delta\varphi = \frac{\partial\varphi}{\partial\lambda}\) and \(m_1\Delta'\varphi = \frac{\partial\varphi}{\partial\lambda_1}\), and consequently the formula above reduces to the equation \(mm_1r' = \frac{\partial m_1}{\partial\lambda}\), on which Mr. \emph{Weingarten}'s first (incomplete) proof rests. At the same time the derivation above shows how closely his two proofs are related.} we put \(\varphi = \xi\), we find
\[\frac{1}{m}\Delta'\Delta_x m + r'\Delta\xi' + \xi'\Delta r' = -r'^2\xi' - Jr''\xi''.\]
Multiplying by \(\xi''\) and summing gives, by \Go{en-q-F38-6-4}{(4.)},
\[m(r' - r'')J = \sum\xi''\Delta'(\Delta_x m) = \sum\xi''\Delta'(D_x m),\]
because
\[\sum\xi''\Delta'(\xi\Delta m) = \Delta m\sum\xi''r'\xi' + \Delta'\Delta m\sum\xi''\xi = 0.\]
By \Go{en-q-F38-5-20}{(20.)} of \Go{en-F38-s5}{§ 5}, the expression we have found is equal to
\[\xi'\xi''D_xD_x m + (\xi'\eta'' + \xi''\eta')D_xD_y m + \cdots = \frac{k}{r' - r''}\mathsf{\Lambda}(m),\]
and consequently we find the relation\FA{q-F38-6-9}
\[m(r' - r'')^2J = k\mathsf{\Lambda}(m). \tag{9.}\]

With the help of the formulas derived in the preceding \NFolio{F38}{23}section, \(\mathsf{\Lambda}(m)\) can be written in all sorts of forms. If the elements of the square of the matrix\FA{q-F38-6-10}
\[\begin{bmatrix} \xi_x & \xi_y & \xi_z \\ \eta_x & \eta_y & \eta_z \\ \zeta_x & \zeta_y & \zeta_z\end{bmatrix} \tag{10.}\]
are denoted by \(N_{\varkappa\lambda}\), then, for example,\FA{q-F38-6-11}
\[N_{23} = D_x\eta D_z\xi + D_y\eta D_z\eta + D_z\eta D_z\zeta = D_z\Delta\eta - \Delta D_z\eta. \tag{11.}\]
But by \Go{en-q-F38-6-3}{(3.)},
\[\Delta_z\Delta\varphi - \Delta\Delta_z\varphi = D_z\Delta\varphi - \zeta\Delta^2\varphi - \Delta(D_z\varphi - \zeta\Delta\varphi) = D_z\Delta\varphi - \Delta D_z\varphi + \Delta\zeta\ldotp\Delta\varphi,\]
so that by \Go{en-q-F38-6-6}{(6.)},
\[\frac{1}{m}\Delta_z(m\Delta\varphi) - \Delta\Delta_z\varphi = D_z\Delta\varphi - \Delta D_z\varphi.\]
Therefore
\[mN_{23} = \Delta_z(m\Delta\eta) - m\Delta\Delta_z\eta = -\Delta_z\Delta_y m - m\Delta\Delta_z\eta.\]
Thus if we set\FA{q-F38-6-12}
\[X = N_{23} - N_{32} = \eta_x\xi_z + \eta_y\eta_z + \eta_z\zeta_z - \zeta_x\xi_y - \zeta_y\eta_y - \zeta_z\zeta_y, \tag{12.}\]
then by \Go{en-q-F38-4-24}{(24.)} of \Go{en-F38-s4}{§ 4},\FA{q-F38-6-13}
\[mX = \Delta_y\Delta_z m - \Delta_z\Delta_y m = \eta\mathsf{A}(\zeta, m) - \zeta\mathsf{A}(\eta, m)\tag{13.}\]
and so
\[\sum\xi X = 0. \tag{14.}\]
Hence by \Go{en-q-F38-5-10}{(10.)} of \Go{en-F38-s5}{§ 5},
\[k\mathsf{\Lambda}(m) = \sum\Delta_x(mX). \tag{15.}\]
This expression is equal to \(m\sum\Delta_x X + \sum X\Delta_x m = m\sum D_x X - m\sum(\xi\Delta X + X\Delta\xi)\), which gives the equation\FA{q-F38-6-16}
\[k\mathsf{\Lambda}(m) = m\sum\frac{\partial X}{\partial x}, \tag{16.}\]
probably the simplest representation of the quantity in question. From \Go{en-q-F38-6-11}{(11.)} we get
\[\sum D_x X = \sum\pm D_xD_z\Delta\eta - \sum\pm D_x\Delta D_z\eta.\]
The first aggregate vanishes because \(D_xD_z\varphi = D_zD_x\varphi\), and so
\[k\mathsf{\Lambda}(m) = m\sum\pm D_x\Delta D_y\zeta\tag{17.}\]
or \(k\mathsf{\Lambda}(m) = m\sum\pm(D_x\Delta - \Delta D_x)D_y\zeta\). Thus if we set
\[\mathsf{\Xi} = \frac{\partial\eta}{\partial z} - \frac{\partial\zeta}{\partial y}, \tag{18.}\]
\NFolio{F38}{24}then (\emph{W.}, p. 9, bottom)
\[\left\{\begin{gathered} -\frac{k}{m}\mathsf{\Lambda}(m) = \sum(D_x\Delta - \Delta D_x)\mathsf{\Xi} \\ = \xi_x\mathsf{\Xi}_x + \eta_x\mathsf{\Xi}_y + \zeta_x\mathsf{\Xi}_z + \xi_y\mathsf{H}_x + \eta_y\mathsf{H}_y + \zeta_y\mathsf{H}_z + \xi_z\mathsf{Z}_x + \eta_z\mathsf{Z}_y + \zeta_z\mathsf{Z}_z. \end{gathered}\right. \tag{19.}\]

From the equation \(\Delta_y\zeta = \Delta_z\eta\) we get
\[\mathsf{\Xi} = D_z\eta - D_y\zeta = \zeta\Delta\eta - \eta\Delta\zeta = \frac{1}{m}(\eta\Delta_z m - \zeta\Delta_y m) = \frac{1}{m}[m, x]\tag{20.}\]
and hence by \Go{en-q-F38-5-11}{(11.)} of \Go{en-F38-s5}{§ 5},
\[\mathsf{\Lambda}(m) = \sum\Delta_\xi(m\mathsf{\Xi}). \tag{21.}\]
If for short we set\FA{q-F38-6-22}
\[\Delta'm = r_1m, \quad \Delta''m = r_2m, \quad R^2 = r_1^2 + r_2^2, \tag{22.}\]
then \(R\) is the curvature, at the point \(x\), \(y\), \(z\), of the orthogonal trajectory of the family of surfaces through that point. At that point the direction cosines for this curve are:
\[\begin{array}{llll} \text{Tangent:} & \xi, & \eta, & \zeta, \\ \text{Principal normal:} & \frac{\Delta\xi}{R}, & \frac{\Delta\eta}{R}, & \frac{\Delta\zeta}{R}, \\ \text{Binormal:} & \frac{\mathsf{\Xi}}{R}, & \frac{\mathsf{H}}{R}, & \frac{\mathsf{Z}}{R}. \end{array}\]
And if the equation
\[|\xi, \quad \Delta\xi, \quad \Delta^2\xi| = R^2T\tag{23.}\]
defines the torsion \(T\) of that trajectory at the point \(x\), \(y\), \(z\), then
\[J = \Delta\arctan\left(\frac{r_2}{r_1}\right) - T. \tag{24.}\]
By definition \Go{en-q-F38-6-12}{(12.)}, \(X = \mathsf{\Xi}(\eta_y + \zeta_z) - \mathsf{H}\eta_x - \mathsf{Z}\zeta_x\), and so, since \(\sum\xi_x = h\),
\[\left\{\begin{aligned} \frac{1}{m}[m, \xi] &= h\mathsf{\Xi} - X = \mathsf{\Xi}D_x\xi + \mathsf{H}D_x\eta + \mathsf{Z}D_x\zeta \\ &= \mathsf{\Xi}D_x\xi + \mathsf{H}D_y\xi + \mathsf{Z}D_z\xi = \mathsf{\Xi}\Delta_x\xi + \mathsf{H}\Delta_y\xi + \mathsf{Z}\Delta_z\xi \\ &= [\zeta_y] - [\eta_z], \end{aligned}\right. \tag{25.}\]
where \([\zeta_y]\) is the minor corresponding to the element \(\zeta_y\) in matrix \Go{en-q-F38-6-10}{(10.)}. The identities
\[r'[\varphi, x] - [\varphi, \xi] = (r' - r'')\xi''\Delta'\varphi, \quad r''[\varphi, x] - [\varphi, \xi] = (r' - r'')\xi'\Delta''\varphi\]
\NFolio{F38}{25}therefore give the remarkable relations\Fn{Mr. \emph{Cayley} says, loc. cit., p. 183: A moins de se servir de quantités arbitraires il n'y a pas d'expression symétrique pour les valeurs de \(\xi' : \eta' : \zeta'\) et \(\xi'' : \eta'' : \zeta''\) [Unless arbitrary quantities are used, there is no symmetric expression for the values of \(\xi' : \eta' : \zeta'\) and \(\xi'' : \eta'' : \zeta''\)]. This observation is indeed correct when it comes to solving an arbitrary system of three equations of the form \(\xi_x\xi' + \xi_y\eta' + \xi_z\zeta' = r'\xi'\), \(\ldots\). Only the products \(\xi'^2\), \(\xi'\eta'\), \(\ldots\) can then be expressed symmetrically, which is why Mr. \emph{Weingarten} (\emph{W.}, p. 6) uses them as well. The coefficients of the system of equations before us, however, have the special property that the quantities \(\xi\), \(\eta\), \(\zeta\) defined by the three equations \(\xi_x\xi + \eta_x\eta + \zeta_x\zeta = 0\), \(\ldots\) also satisfy the equation \(\xi(\eta_z - \zeta_y) + \eta(\zeta_x - \xi_z) + \zeta(\xi_y - \eta_x) = 0\), and it is this that makes possible the completely symmetric representation above of the values of \(\xi' : \eta' : \zeta'\).}:
\[X - r'\mathsf{\Xi} = r_2(r' - r'')\xi', \quad X - r''\mathsf{\Xi} = r_1(r' - r'')\xi''. \tag{26.}\]

With the help of the formulas I will derive in \Go{en-F38-s8}{§ 8}, the expression \(\mathsf{\Lambda}(m)\) can be put in still another form. If we denote the geodesic curvatures of the lines of curvature by
\[l' = r'_2, \quad l'' = r''_1,\]
then by \Go{en-q-F38-8-5}{(5.)} of \Go{en-F38-s8}{§ 8},
\[\frac{k}{r' - r''}\mathsf{\Lambda}(m) = \Delta'\Delta''m - r'_2\Delta'm = \Delta''\Delta'm - r''_1\Delta''m\]
and hence by \Go{en-q-F38-6-22}{(22.)} (cf. \emph{Lamé}, loc. cit., p. 80),
\[\frac{k}{m(r' - r'')}\mathsf{\Lambda}(m) = \Delta'r_2 - r_1(r'_2 - r_2) = \Delta''r_1 - r_2(r''_1 - r_1). \tag{27.}\]

By relations \Go{en-q-F38-6-4}{(4.)} and \Go{en-q-F38-6-9}{(9.)}, the condition \(\mathsf{\Lambda}(m) = 0\), which we have expressed above in all sorts of forms, is necessary and sufficient for the family of surfaces \(\Phi = \lambda\) to belong to an orthogonal system of surfaces (\emph{W.}, p. 11, IV). But by \Go{en-q-F38-5-22}{(22.)} of \Go{en-F38-s5}{§ 5}, this is equivalent to saying that the expression (\emph{W.}, p. 4)
\[\sum\frac{\partial m}{\partial x}d\xi = \sum\mathsf{A}(\xi, m)dx = d\Psi(x, y, z)\tag{28.}\]
is an exact differential on the surface \(\Phi = \lambda\). Thus \(\Delta_x\Psi = \mathsf{A}(\xi, m)\), and so by \Go{en-q-F38-6-13}{(13.)}, \(mX = \eta\Delta_z\Psi - \zeta\Delta_y\Psi\), or
\[X = \frac{\partial\Phi}{\partial y}\frac{\partial\Psi}{\partial z} - \frac{\partial\Phi}{\partial z}\frac{\partial\Psi}{\partial y}\tag{29.}\]
in agreement with equation \Go{en-q-F38-6-16}{(16.)}.

\Head{\SecMark{F38-s7}{§ 7. On Gaussian curvature and geodesic curvature}§ 7. On Gaussian curvature and geodesic curvature.}
The second-order differential parameter \(\mathsf{A}(\varphi)\) has a curious relation to the Gaussian curvature \(k\), discovered by Mr. \emph{Beltrami}, \NFolio{F38}{26}which I will present here in a somewhat more general form. To begin with, to put \emph{Gauss}'s expression for the quantity \(k\) in as clear and usable a form as possible, I use \emph{Joachimsthal}'s method with a slight modification. Let \(\xi_1\), \(\eta_1\), \(\zeta_1\) and \(\xi_2\), \(\eta_2\), \(\zeta_2\) be any six functions of \(p\) and \(q\) satisfying the three equations\FA{q-F38-7-1}
\[\eta_1\zeta_2 - \eta_2\zeta_1 = \xi, \quad \zeta_1\xi_2 - \zeta_2\xi_1 = \eta, \quad \xi_1\eta_2 - \xi_2\eta_1 = \zeta.\tag{1.}\]
If we then set
\[\sum\xi_1^2 = \alpha, \quad \sum\xi_1\xi_2 = \beta, \quad \sum\xi_2^2 = \gamma, \tag{2.}\]
we have\FA{q-F38-7-3}
\[\sum\xi\xi_1 = 0, \quad \sum\xi\xi_2 = 0, \quad \alpha\gamma - \beta^2 = 1. \tag{3.}\]
Conversely, equations \Go{en-q-F38-7-1}{(1.)} follow from equations \Go{en-q-F38-7-3}{(3.)}, but only up to a common sign, and from any two independent solutions of the equation \(\sum\xi X = 0\) one can construct, by inserting suitable factors, six functions that satisfy equations \Go{en-q-F38-7-1}{(1.)}. Now by \Go{en-q-F38-3-6}{(6.)} of \Go{en-F38-s3}{§ 3},
\[k = \sum\xi[\eta, \zeta] = \sum(\eta_1\zeta_2 - \eta_2\zeta_1)[\eta, \zeta],\]
so by the multiplication theorem for determinants,
\[\begin{aligned} \sqrt{a}k &= \left(\sum\xi_1\frac{\partial\xi}{\partial p}\right)\left(\sum\xi_2\frac{\partial\xi}{\partial q}\right) - \left(\sum\xi_2\frac{\partial\xi}{\partial p}\right)\left(\sum\xi_1\frac{\partial\xi}{\partial q}\right) \\ &= \left(\sum\xi\frac{\partial\xi_1}{\partial p}\right)\left(\sum\xi\frac{\partial\xi_2}{\partial q}\right) - \left(\sum\xi\frac{\partial\xi_2}{\partial p}\right)\left(\sum\xi\frac{\partial\xi_1}{\partial q}\right)\end{aligned}\]
and consequently by \Go{en-q-F38-7-1}{(1.)},
\[\begin{aligned} 4\sqrt{a}k = {}&
. \end{aligned}\]
If we set
\[\sum\xi_1d\xi_2 - \xi_2d\xi_1 = Qdp - Pdq,\]
then
\[2\sum\xi_1d\xi_2 = d\beta + Qdp - Pdq, \quad 2\sum\xi_2d\xi_1 = d\beta - Qdp + Pdq.\]
\NFolio{F38}{27}If we now carry out the multiplication of the determinants in the formula derived for \(k\) and separate off the first element in each of the two resulting determinants, we find
\[\begin{aligned} 4\sqrt{a}k = {}&4\sum\left(\frac{\partial\xi_1}{\partial p}\frac{\partial\xi_2}{\partial q} - \frac{\partial\xi_1}{\partial q}\frac{\partial\xi_2}{\partial p}\right) \\ &+ %
. \end{aligned}\]
In the difference of the two determinants, the terms multiplied by \(PQ\) cancel. Furthermore, \(P\) has the factor
\[\alpha\frac{\partial\gamma}{\partial p} + \gamma\frac{\partial\alpha}{\partial p} - 2\beta\frac{\partial\beta}{\partial p} = \frac{\partial(\alpha\gamma - \beta^2)}{\partial p} = 0\]
and likewise \(Q\). The sum of the remaining terms can be rearranged by means of the identity
\[%
\]
giving the relation
\[k = \sum[\xi_1, \xi_2] - \frac{1}{4\sqrt{a}}%
. \tag{4.}\]
In \Go{en-F38-s1}{§§ 1} and \Go{en-F38-s2}{2} we considered many different solutions of the equation \(\sum\xi X = 0\). For example, we can satisfy conditions \Go{en-q-F38-7-1}{(1.)} by setting
\[\xi_1 = \frac{\partial x}{\partial p}, \quad \xi_2 = \frac{\sqrt{a}}{a_{11}}\Delta_x q\]
or
\[\xi_1 = \frac{\sqrt{a}}{a_{22}}\Delta_x p, \quad \xi_2 = \frac{\partial x}{\partial q}\]
and so get particularly simple expressions for \(k\) (cf. \emph{Brioschi}, Annali di Mat. Ser. II, vol. I, p. 5, \Go{en-q-F38-7-8}{(8.)}).

\NFolio{F38}{28}If we set
\[\xi_1 = \frac{1}{\sqrt[4]{a}}\frac{\partial x}{\partial p}, \quad \xi_2 = \frac{1}{\sqrt[4]{a}}\frac{\partial x}{\partial q},\]
then
\[\begin{aligned} -2\sqrt{a}[\xi_1, \xi_2] &= \frac{\partial}{\partial p}\left(\xi_2\frac{\partial\xi_1}{\partial q} - \xi_1\frac{\partial\xi_2}{\partial q}\right) - \frac{\partial}{\partial q}\left(\xi_2\frac{\partial\xi_1}{\partial p} - \xi_1\frac{\partial\xi_2}{\partial p}\right) \\ &= \frac{\partial}{\partial p}\frac{1}{\sqrt{a}}\left(\frac{\partial x}{\partial q}\frac{\partial^2x}{\partial p\partial q} - \frac{\partial x}{\partial p}\frac{\partial^2x}{\partial q^2}\right) + \frac{\partial}{\partial q}\frac{1}{\sqrt{a}}\left(\frac{\partial x}{\partial p}\frac{\partial^2x}{\partial p\partial q} - \frac{\partial x}{\partial q}\frac{\partial^2x}{\partial p^2}\right). \end{aligned}\]

If we denote the Gaussian curvature \(k\) of the quadratic form \(A\) by \(K(A)\), we thus find (cf. \emph{Weingarten}, Festschrift, p. 9)\FA{q-F38-7-5}
\[\left\{\begin{aligned} -2K(A) = {}&\frac{1}{\sqrt{a}}\left(\frac{\partial}{\partial p}\frac{1}{\sqrt{a}}\left(\frac{\partial a_{22}}{\partial p} - \frac{\partial a_{21}}{\partial q}\right) + \frac{\partial}{\partial q}\frac{1}{\sqrt{a}}\left(-\frac{\partial a_{12}}{\partial p} + \frac{\partial a_{11}}{\partial q}\right)\right) \\ &+ \frac{1}{2a^2}\begin{vmatrix} a_{11} & a_{12} & a_{22} \\ \frac{\partial a_{11}}{\partial p} & \frac{\partial a_{12}}{\partial p} & \frac{\partial a_{22}}{\partial p} \\ \frac{\partial a_{11}}{\partial q} & \frac{\partial a_{12}}{\partial q} & \frac{\partial a_{22}}{\partial q} \end{vmatrix}. \end{aligned}\right. \tag{5.}\]
If we now multiply the quadratic form \(A\) by an arbitrary function \(\varphi\) of \(p\) and \(q\), we can readily derive from this expression the invariant \(K(\varphi A)\) of the form
\[\varphi A = a_{11}\varphi dp^2 + 2a_{12}\varphi dpdq + a_{22}\varphi dq^2.\]
If we call the first part of expression \Go{en-q-F38-7-5}{(5.)} \(G\) and the determinant occurring in the second\Fn{The expression
\[-2k = G + \frac{1}{2a^2}H\]
is related to \emph{Gauss}'s formula (Disqu. § 11, p. 236) as follows. If we set
\[p_{11} = \sum\frac{\partial^2x}{\partial p^2}\frac{\partial x}{\partial p}, \quad q_{11} = \sum\frac{\partial^2x}{\partial p^2}\frac{\partial x}{\partial q}, \quad p_{12} = \sum\frac{\partial^2x}{\partial p\partial q}\frac{\partial x}{\partial p}, \ldots,\]
the formula reads
\[-2k = G' + \frac{2}{a^2}H',\]
where
\[aG' = \frac{\partial^2a_{22}}{\partial p^2} - 2\frac{\partial^2a_{21}}{\partial p\partial q} + \frac{\partial^2a_{11}}{\partial q^2},\]
and
\[H' = a_{11}(q_{11}q_{22} - {q_{12}}^2) - a_{12}(q_{11}p_{22} + q_{22}p_{11} - 2q_{12}p_{12}) + a_{22}(p_{11}p_{22} - {p_{12}}^2).\]
Now
\[\begin{vmatrix} a_{11} & a_{12} & a_{22} \\ p_{11} & p_{12} & p_{22} \\ q_{11} & q_{12} & q_{22} \end{vmatrix} = \frac{1}{2}H - H' = \frac{1}{2}a^2(G' - G) + \frac{1}{4}H.\]
} \(H\), then on replacing \(A\) by \(\varphi A\), \(H\) becomes \(\varphi^3H\) and \(\sqrt{a}G\) becomes \(\sqrt{a}G + \sqrt{a}\mathsf{A}(\log\varphi)\). This gives the remarkable relation\FA{q-F38-7-6}
\[K(A) - \varphi K(\varphi A) = \frac{1}{2}\mathsf{A}(\log\varphi). \tag{6.}\]
\NFolio{F38}{29}In ordinary invariant theory it is by analogous processes that one derives contravariants from invariants. For example, setting \(\varphi = \frac{1}{\sqrt{a}}\) gives the formula
\[\left\{\begin{aligned} -\sqrt{a}(4K(A) + \mathsf{A}(\log a)) = {}&2\left(\frac{\partial^2\frac{a_{22}}{\sqrt{a}}}{\partial p^2} - 2\frac{\partial^2\frac{a_{12}}{\sqrt{a}}}{\partial p\partial q} + \frac{\partial^2\frac{a_{11}}{\sqrt{a}}}{\partial q^2}\right) \\ &+ \begin{vmatrix} \frac{a_{11}}{\sqrt{a}} & \frac{a_{12}}{\sqrt{a}} & \frac{a_{22}}{\sqrt{a}} \\ \frac{\partial}{\partial p}\frac{a_{11}}{\sqrt{a}} & \frac{\partial}{\partial p}\frac{a_{12}}{\sqrt{a}} & \frac{\partial}{\partial p}\frac{a_{22}}{\sqrt{a}} \\ \frac{\partial}{\partial q}\frac{a_{11}}{\sqrt{a}} & \frac{\partial}{\partial q}\frac{a_{12}}{\sqrt{a}} & \frac{\partial}{\partial q}\frac{a_{22}}{\sqrt{a}} \end{vmatrix}, \end{aligned}\right. \tag{7.}\]
and thus equation \Go{en-q-F38-7-6}{(6.)} says that \(\sqrt{a}(4K(A) + \mathsf{A}(\log a))\) remains unchanged when \(A\) is replaced by \(\varphi A\).

Formula \Go{en-q-F38-7-6}{(6.)} is important in the theory of conformal mapping of one surface onto another. If, for example, we map the given surface conformally onto a plane (or a surface of zero Gaussian curvature), and the line element \(ds\) of the original surface and the corresponding line element \(d\sigma\) of the image are related by \(d\sigma = \mu ds\), then the Gaussian curvature \(K(\mu^2A) = 0\), and hence by \Go{en-q-F38-7-6}{(6.)},\FA{q-F38-7-8}
\[K(A) = \mathsf{A}(\log\mu). \tag{8.}\]
This is the relation given by Mr. \emph{Beltrami}. Conversely, the general relation \Go{en-q-F38-7-6}{(6.)} can also be derived from it. For since \(\left(\frac{\mu}{\sqrt{\varphi}}\right)^2\varphi ds^2\) is the square of the line element of a surface of zero Gaussian curvature, \Go{en-q-F38-7-8}{(8.)} gives
\[\varphi K(\varphi A) = \mathsf{A}\left(\log\frac{\mu}{\sqrt{\varphi}}\right) = \mathsf{A}(\log\mu) - \frac{1}{2}\mathsf{A}(\log\varphi) = K(A) - \frac{1}{2}\mathsf{A}(\log\varphi).\]

\NFolio{F38}{30}In the same way, by mapping the given surface onto another of constant Gaussian curvature \(\varkappa\), whose line element is \(d\sigma = \lambda ds\), we get the relation
\[K(A) = \varkappa\lambda^2 + \mathsf{A}(\log\lambda). \tag{9.}\]

Finally, to mention a third special case, if the scale factor \(\lambda = \frac{d\sigma}{ds}\) of a conformal mapping satisfies the partial differential equation \(\mathsf{A}(\log\lambda) = 0\), as it always does in a conformal mapping of one plane region onto another, then \(K(A) = \lambda^2K(\lambda^2A)\), and hence corresponding parts of the two surfaces have the same total curvature.

From equation \Go{en-q-F38-7-8}{(8.)}, as Mr. \emph{Beltrami} has shown, one can derive a particularly simple expression for \(k\). Namely, if
\[A = a_{11}dp^2 + 2a_{12}dpdq + a_{22}dq^2 = (Qdp - Pdq)(Q'dp - P'dq),\]
and if \(M\) is an integrating factor of the expression \(Qdp - Pdq\) and \(M'\) one of \(Q'dp - P'dq\), then \(MM'A = dudv\), so we can choose \(\mu^2 = MM'\) in \Go{en-q-F38-7-8}{(8.)}. If we now set
\[\sqrt{a}R = \frac{\partial P}{\partial p} + \frac{\partial Q}{\partial q}, \quad \sqrt{a}R' = \frac{\partial P'}{\partial p} + \frac{\partial Q'}{\partial q}, \tag{10.}\]
then, since \(M(Qdp - Pdq)\) is an exact differential,
\[P\frac{\partial\log M}{\partial p} + Q\frac{\partial\log M}{\partial q} = -\sqrt{a}R, \quad P'\frac{\partial\log M'}{\partial p} + Q'\frac{\partial\log M'}{\partial q} = -\sqrt{a}R'.\]
But by \Go{en-q-F38-1-27}{(27.)} of \Go{en-F38-s1}{§ 1},
\[\begin{aligned} (PQ' - P'Q)\mathsf{A}(\varphi) = {}&\frac{\partial}{\partial p}\left(\frac{PP'\frac{\partial\varphi}{\partial p} + \frac{1}{2}(PQ' + P'Q)\frac{\partial\varphi}{\partial q}}{PQ' - P'Q} - \frac{1}{2}\frac{\partial\varphi}{\partial q}\right) \\ &+ \frac{\partial}{\partial q}\left(\frac{\frac{1}{2}(PQ' + P'Q)\frac{\partial\varphi}{\partial p} + QQ'\frac{\partial\varphi}{\partial q}}{PQ' - P'Q} + \frac{1}{2}\frac{\partial\varphi}{\partial p}\right), \end{aligned}\]
and hence we get the equation
\[\sqrt{a}\mathsf{A}(\varphi) = \frac{\partial}{\partial p}\frac{P'}{\sqrt{a}}\left(P\frac{\partial\varphi}{\partial p} + Q\frac{\partial\varphi}{\partial q}\right) + \frac{\partial}{\partial q}\frac{Q'}{\sqrt{a}}\left(P\frac{\partial\varphi}{\partial p} + Q\frac{\partial\varphi}{\partial q}\right), \tag{11.}\]
in which \(P\), \(Q\) can also be interchanged with \(P'\), \(Q'\). Therefore
\[-\sqrt{a}\mathsf{A}(\log M) = \frac{\partial(P'R)}{\partial p} + \frac{\partial(Q'R)}{\partial q}, \quad -\sqrt{a}\mathsf{A}(\log M') = \frac{\partial(PR')}{\partial p} + \frac{\partial(QR')}{\partial q}\]
\NFolio{F38}{31}and consequently by \Go{en-q-F38-7-8}{(8.)},
\[-2\sqrt{a}k = \frac{\partial(PR' + P'R)}{\partial p} + \frac{\partial(QR' + Q'R)}{\partial q}\tag{12.}\]
or
\[-2k = 2RR' + \frac{1}{\sqrt{a}}\left(P\frac{\partial R'}{\partial p} + Q\frac{\partial R'}{\partial q}\right) + \frac{1}{\sqrt{a}}\left(P'\frac{\partial R}{\partial p} + Q'\frac{\partial R}{\partial q}\right). \tag{13.}\]
If we set \(\sqrt{a} = PQ' - P'Q\), the individual parts of this expression are simultaneous absolute invariants of the two linear differential expressions \(Qdp - Pdq\) and \(Q'dp - P'dq\), and occur in a combination that remains unchanged when one of the two expressions is multiplied by \(\lambda\) and the other divided by \(\lambda\).

Equation \Go{en-q-F38-7-6}{(6.)} is a special case of the following general formula. Let \(\alpha\), \(\beta\), \(\gamma\) be three functions of \(p\) and \(q\), and for short set
\[\omega = \alpha^2 + h\alpha\beta + k\beta^2 + (h^2 - 2k)\alpha\gamma + hk\beta\gamma + k^2\gamma^2, \quad \omega' = 2\alpha + h\beta + 2k\gamma\tag{14.}\]
and
\[(h^2 - 4k)\Theta(\varphi) = k\mathsf{B}(h, \varphi) - \mathsf{A}(k, \varphi). \tag{15.}\]
Then
\[\left\{\begin{aligned} &-2\omega K(\alpha A + \beta B + \gamma C) = -k\omega' - \sqrt{\omega}\Theta\left(\frac{\omega'}{\sqrt{\omega}}\right) \\ &+ \mathsf{A}(\alpha) + k\mathsf{B}(\beta) + k^2\mathsf{\Gamma}(\gamma) - \frac{1}{2\omega}\mathsf{A}(\alpha, \omega) - \frac{k^2}{2\omega}\mathsf{B}\left(\beta, \frac{\omega}{k}\right) - \frac{k^4}{2\omega}\mathsf{\Gamma}\left(\gamma, \frac{\omega}{k^2}\right), \end{aligned}\right. \tag{16.}\]
so that, for example,
\[2K(B) = h + \frac{1}{\sqrt{k}}\Theta\left(\frac{h}{\sqrt{k}}\right). \tag{17.}\]
If we replace \(\alpha\), \(\beta\), \(\gamma\) by \(\alpha + \lambda k\), \(\beta - \lambda h\), \(\gamma + \lambda\), the form \(\alpha A + \beta B + \gamma C\) and its determinant \(a\omega\) remain unchanged, and we get the remarkable relation
\[\mathsf{A}(k) - k\mathsf{B}(h) + \Theta(h^2 - 4k) - \frac{1}{2}\mathsf{B}(h, k) + k(h^2 - 4k) = 0. \tag{18.}\]
The form \(\Theta(\varphi)\) that occurs here can be expressed in many different ways. If \(A\) and \(B\) are any two quadratic differential expressions, \(a\) and \(b\) their determinants, and \(g = a_{11}b_{22} + a_{22}b_{11} - 2a_{12}b_{12}\) their simultaneous invariant, then, as Mr. \emph{Weingarten} (Festschrift, p. 19) has shown, \NFolio{F38}{32}the equation\FA{q-F38-7-19}
\[\left\{\begin{aligned} 2a^2\mathsf{B}_{\mathsf{A}}(\varphi) = {}&2a\left[\left(\frac{\partial b_{22}}{\partial p} - \frac{\partial b_{21}}{\partial q}\right)\frac{\partial\varphi}{\partial p} + \left(-\frac{\partial b_{12}}{\partial p} + \frac{\partial b_{11}}{\partial q}\right)\frac{\partial\varphi}{\partial q}\right] \\ &- g\left[\left(\frac{\partial a_{22}}{\partial p} - \frac{\partial a_{21}}{\partial q}\right)\frac{\partial\varphi}{\partial p} + \left(-\frac{\partial a_{12}}{\partial p} + \frac{\partial a_{11}}{\partial q}\right)\frac{\partial\varphi}{\partial q}\right] \\ &- \begin{vmatrix} \frac{\partial(a_{11}, \varphi)}{\partial(p, q)} & \frac{\partial(a_{12}, \varphi)}{\partial(p, q)} & \frac{\partial(a_{22}, \varphi)}{\partial(p, q)} \\ a_{11} & a_{12} & a_{22} \\ b_{11} & b_{12} & b_{22}\end{vmatrix} \end{aligned}\right. \tag{19.}\]
defines a linear simultaneous associated form of \(A\) and \(B\).

Now for the differential expressions considered here,
\[\left\{\begin{gathered} \mathsf{B}_{\mathsf{A}}(\varphi) = 0, \quad \mathsf{B}_{\mathsf{\Gamma}}(\varphi) = 0, \\ (h^2 - 4k)\Theta(\varphi) = \mathsf{\Gamma}_{\mathsf{A}}(\varphi) = 2k\mathsf{\Gamma}_{\mathsf{B}}(\varphi) = 2k^2\mathsf{A}_{\mathsf{B}}(\varphi) = k^3\mathsf{A}_{\mathsf{\Gamma}}(\varphi). \end{gathered}\right. \tag{20.}\]

If in the associated form \Go{en-q-F38-7-19}{(19.)} we replace \(b_{11}\), \(b_{12}\), \(b_{22}\) by \(\left(\frac{\partial\psi}{\partial p}\right)^2\), \(\frac{\partial\psi}{\partial p}\frac{\partial\psi}{\partial q}\), \(\left(\frac{\partial\psi}{\partial q}\right)^2\), then \(\mathsf{B}_{\mathsf{A}}(\psi) : \mathsf{A}(\psi, \psi)^{\frac{3}{2}}\) becomes equal to the geodesic curvature \(l\) of the curve \(\psi(p, q) = 0\) on the surface \(\Phi = 0\). I define \(l\) by the equation\FA{q-F38-7-21}
\[lds^3 = |\xi, \quad dx, \quad d^2x|\tag{21.}\]
or
\[l = \left|\xi, \quad \frac{dx}{ds}, \quad \frac{d\frac{dx}{ds}}{ds}\right|,\]
so that if we set \(\frac{dx}{ds} = X'\), then
\[l = |\xi, \quad X', \quad X'\Delta_xX' + Y'\Delta_yX' + Z'\Delta_zX'|.\]
I assume that a \emph{system} of curves \(\psi(p, q) = \lambda\) is given, and denote by \(X\), \(Y\), \(Z\) the direction cosines of that tangent to the surface which is normal to the curve of the system through the point \(p\), \(q\). Thus I set \(X = Y'\zeta - Z'\eta\), \(\ldots\). Then
\[l = -X'(X\Delta_xX' + Y\Delta_xY' + Z\Delta_xZ') - \cdots = X'(X'\Delta_xX + Y'\Delta_xY + Z'\Delta_xZ) + \cdots,\]
so that, since \(X'^2 + X^2 + \xi^2 = 1\), \(X'Y' + XY + \xi\eta = 0\), \(\ldots\), we have
\[l = \sum\Delta_xX - X(X\Delta_xX + Y\Delta_xY + Z\Delta_xZ) - \cdots - \xi(\xi\Delta_xX + \eta\Delta_yX + \zeta\Delta_zX) - \cdots,\]
and hence, since \(X^2 + Y^2 + Z^2 = 1\),
\[l = \sum\Delta_xX. \tag{22.}\]
\NFolio{F38}{33}Multiplying the determinant
\[\begin{vmatrix} \Delta_xX - r & \Delta_yX & \Delta_zX \\ \Delta_xY & \Delta_yY - r & \Delta_zY \\ \Delta_xZ & \Delta_yZ & \Delta_zZ - r \end{vmatrix} = -r^2(r - l)\tag{23.}\]
twice by \(|\xi,\penalty300  X,\penalty300  X'|\) shows that it vanishes for \(r = l\) and otherwise only for \(r = 0\).

To prove the assertion above about the relation between \(l\) and the associated form \(\mathsf{B}_{\mathsf{A}}(\varphi)\), I split determinant \Go{en-q-F38-7-21}{(21.)} into the sum of the two determinants
\[\left|\xi, \frac{\partial x}{\partial p}dp + \frac{\partial x}{\partial q}dq, d\left(\frac{\partial x}{\partial p}\right)dp + d\left(\frac{\partial x}{\partial q}\right)dq\right| + \left|\xi, \frac{\partial x}{\partial p}dp + \frac{\partial x}{\partial q}dq, \frac{\partial x}{\partial p}d^2p + \frac{\partial x}{\partial q}d^2q\right|,\]
the second of which is equal to \(\sqrt{a}(dpd^2q - dqd^2p)\). I multiply the first by determinant \Go{en-q-F38-1-12}{(12.)} of \Go{en-F38-s1}{§ 1}. If for short we set
\[\sum\left(\frac{\partial x}{\partial p}d\frac{\partial x}{\partial q} - \frac{\partial x}{\partial q}d\frac{\partial x}{\partial p}\right) = \left(\frac{\partial a_{11}}{\partial q} - \frac{\partial a_{12}}{\partial p}\right)dp - \left(\frac{\partial a_{22}}{\partial p} - \frac{\partial a_{21}}{\partial q}\right)dq = R,\]
we get
\[\frac{1}{2}\begin{vmatrix} a_{11}dp + a_{12}dq & da_{11}\ldotp dp + da_{12}\ldotp dq + Rdq \\ a_{21}dp + a_{22}dq & da_{21}\ldotp dp + da_{22}\ldotp dq - Rdp \end{vmatrix}.\]
The factor multiplying \(-\frac{1}{2}R\) is \(a_{11}dp^2 + 2a_{12}dpdq + a_{22}dq^2 = ds^2\), so we get\FA{q-F38-7-24}
\[\left\{\begin{aligned} 2\sqrt{a}ds^3l = {}&2a(dpd^2q - dqd^2p) - ds^2\left(\left(\frac{\partial a_{11}}{\partial q} - \frac{\partial a_{12}}{\partial p}\right)dp - \left(\frac{\partial a_{22}}{\partial p} - \frac{\partial a_{21}}{\partial q}\right)dq\right) \\ &+ \begin{vmatrix} a_{11} & a_{12} & a_{22} \\ da_{11} & da_{12} & da_{22} \\ dq^2 & -dqdp & dp^2 \end{vmatrix}. \end{aligned}\right. \tag{24.}\]
If we replace \(dp\) by \(\frac{\partial\psi}{\partial q}\) and \(dq\) by \(-\frac{\partial\psi}{\partial p}\), and thus \(ds^2\) by \(a\mathsf{A}(\psi, \psi)\), then \(l\) becomes an associated form of \(A\), which I denote by \(L(A)\). If \(\varphi\) is then any function of \(p\) and \(q\), equation \Go{en-q-F38-7-24}{(24.)} shows that
\[L(A) - \sqrt{\varphi}L(\varphi A) = \frac{1}{2}\frac{\mathsf{A}(\psi, \log\varphi)}{\sqrt{\mathsf{A}(\psi, \psi)}} = -\frac{1}{2}\frac{\delta\log\varphi}{\delta n}\tag{25.}\]
where \(n\) denotes the direction \(X\), \(Y\), \(Z\). Choosing \(\varphi\) once more so that the curvature invariant of \(\varphi A\) vanishes gives \NFolio{F38}{34}a formula of Mr. \emph{Beltrami} (Delle variabili complesse sopra una superficie qualunque, Annali di Mat. ser. II, vol. I (1867) p. 361).

Mr. \emph{Weingarten} has replaced the two first-order partial differential equations that the quantities \(b_{\varkappa\lambda}\) satisfy with the elegant theorem that the associated form \(\mathsf{B}_{\mathsf{A}}(\varphi)\) vanishes identically. The equations can be put in the form
\[\left\{\begin{aligned} \frac{1}{2\sqrt{a}}\left(b_{11}\frac{\partial a_{22}}{\partial p} - 2b_{12}\frac{\partial a_{12}}{\partial p} + b_{22}\frac{\partial a_{11}}{\partial p}\right) &= \frac{\partial l_{12}}{\partial p} - \frac{\partial l_{11}}{\partial q}, \\ \frac{1}{2\sqrt{a}}\left(b_{11}\frac{\partial a_{22}}{\partial q} - 2b_{12}\frac{\partial a_{12}}{\partial q} + b_{22}\frac{\partial a_{11}}{\partial q}\right) &= \frac{\partial l_{22}}{\partial p} - \frac{\partial l_{21}}{\partial q}\end{aligned}\right. \tag{26.}\]
or
\[\left\{\begin{aligned} a_{11}\frac{\partial}{\partial p}\frac{b_{22}}{\sqrt{a}} - 2a_{12}\frac{\partial}{\partial p}\frac{b_{12}}{\sqrt{a}} + a_{22}\frac{\partial}{\partial p}\frac{b_{11}}{\sqrt{a}} &= 2\frac{\partial l_{11}}{\partial q} - \frac{\partial(l_{12} + l_{21})}{\partial p}, \\ a_{11}\frac{\partial}{\partial q}\frac{b_{22}}{\sqrt{a}} - 2a_{12}\frac{\partial}{\partial q}\frac{b_{12}}{\sqrt{a}} + a_{22}\frac{\partial}{\partial q}\frac{b_{11}}{\sqrt{a}} &= \frac{\partial(l_{12} + l_{21})}{\partial q} - 2\frac{\partial l_{22}}{\partial p}. \end{aligned}\right. \tag{27.}\]

The analogous formulas for geodesic curvature are familiar:
\[\left\{\begin{aligned} dsd\frac{a_{11}dp + a_{12}dq}{ds} - \frac{1}{2}\left(\frac{\partial a_{11}}{\partial p}dp^2 + 2\frac{\partial a_{12}}{\partial p}dpdq + \frac{\partial a_{22}}{\partial p}dq^2\right) &= -\sqrt{a}ldsdq, \\ dsd\frac{a_{21}dp + a_{22}dq}{ds} - \frac{1}{2}\left(\frac{\partial a_{11}}{\partial q}dp^2 + 2\frac{\partial a_{12}}{\partial q}dpdq + \frac{\partial a_{22}}{\partial q}dq^2\right) &= \sqrt{a}ldsdp. \end{aligned}\right. \tag{28.}\]

\Head{\SecMark{F38-s8}{§ 8. On the conditions for the isometry of the lines of curvature}§ 8. On the conditions for the isometry of the lines of curvature.}
From relations \Go{en-q-F38-8-14}{(14.)} derived in \Go{en-F38-s4}{§ 4},
\[\Delta'\xi = r'\xi', \quad \Delta''\xi = r''\xi''\tag{1.}\]
we get \(\sum\xi\Delta'\xi'' = -\sum\xi''\Delta'\xi = 0\), and since also \(\sum\xi''\Delta'\xi'' = 0\), we have
\[\Delta'\xi'' = l'\xi', \quad \Delta''\xi' = l''\xi'', \tag{2.}\]
where \(l'\) is a factor of proportionality. And since \(\xi^2 + \xi'^2 + \xi''^2 = 1\),
\[\Delta'\xi' = -r'\xi - l'\xi'', \quad \Delta''\xi'' = -r''\xi - l''\xi'. \tag{3.}\]
Multiplying the equation \(\xi'\Delta_x\xi'' + \eta'\Delta_y\xi'' + \zeta'\Delta_z\xi'' = l'\xi'\) by \(\xi'\) and summing, we get, by a rearrangement used in the preceding section (formula \Go{en-q-F38-8-22}{(22.)}),
\[l' = \sum\Delta_x\xi'', \quad l'' = \sum\Delta_x\xi'. \tag{4.}\]
Thus \(l'\) is the geodesic curvature of the first line of curvature, whose tangent has direction cosines \(\xi'\), \(\eta'\), \(\zeta'\), and \(l''\) is that of the second.

\NFolio{F38}{35}By \Go{en-q-F38-5-20}{(20.)} of \Go{en-F38-s5}{§ 5},
\[\frac{k}{r' - r''}\mathsf{\Lambda}(\varphi) = \sum\xi''\Delta'D_x\varphi = \Delta'(\sum\xi''D_x\varphi) - \sum\Delta'\xi''\ldotp D_x\varphi\]
and consequently\FA{q-F38-8-5}
\[\frac{k}{r' - r''}\mathsf{\Lambda}(\varphi) = \Delta'\Delta''\varphi - l'\Delta'\varphi = \Delta''\Delta'\varphi - l''\Delta''\varphi. \tag{5.}\]

From the relation\FA{q-F38-8-6}
\[\Delta'\Delta''\varphi - \Delta''\Delta'\varphi = l'\Delta'\varphi - l''\Delta''\varphi\tag{6.}\]
we get, by setting \(\varphi = \xi\),\FA{q-F38-8-7}
\[\Delta'r'' = (r' - r'')l'', \quad \Delta''r' = -(r' - r'')l', \tag{7.}\]
and by setting \(\varphi = \xi'\) (cf. \emph{Bertrand}, Calcul différentiel I, p. 762),\FA{q-F38-8-8}
\[\Delta'l'' + \Delta''l' = -k - l'^2 - l''^2. \tag{8.}\]

We can calculate \(\mathsf{M}(\varphi)\) in much the same way as we found \(\mathsf{\Lambda}(\varphi)\) above, and so get the formula
\[\frac{k}{(r' - r'')^2}(\mathsf{M}(\varphi) - \mathsf{\Lambda}(\varphi)) = \frac{l'}{r'}\Delta'\varphi - \frac{l''}{r''}\Delta''\varphi, \tag{9.}\]
from which the values of \(\mathsf{\Lambda}(\xi)\) and \(\mathsf{M}(x)\) can be found.

I apply these formulas to the problem of finding the conditions for the isometry of the lines of curvature. If \(p\) and \(q\) are the parameters of the lines of curvature, then \(a_{12} = 0\) and
\[\Delta'\varphi = \frac{1}{\sqrt{a_{11}}}\frac{\partial\varphi}{\partial p}, \quad \Delta''\varphi = \frac{1}{\sqrt{a_{22}}}\frac{\partial\varphi}{\partial q}, \quad l' = \frac{1}{\sqrt{a}}\frac{\partial\sqrt{a_{11}}}{\partial q}, \quad l'' = \frac{1}{\sqrt{a}}\frac{\partial\sqrt{a_{22}}}{\partial p}.\]
A suitable choice of the variables \(p\) and \(q\) can make \(a_{11} = a_{22}\) if and only if
\[\frac{\partial^2\log\frac{a_{11}}{a_{22}}}{\partial p\partial q} = 0.\]
But this condition is identical with the equation\FA{q-F38-8-10}
\[\Delta'l' - \Delta''l'' = 0. \tag{10.}\]
It can also be expressed by saying that there is a function \(\lambda\) of \(p\) and \(q\) satisfying the two conditions\FA{q-F38-8-11}
\[\Delta'\lambda = l'', \quad \Delta''\lambda = l'.\tag{11.}\]
By \Go{en-q-F38-5-18}{(18.)} of \Go{en-F38-s5}{§ 5} these can be combined into the single condition that, for an arbitrary function \(\varphi\),
\[l'\Delta'\varphi - l''\Delta''\varphi = [\varphi, \lambda].\tag{12.}\]
But by stating the condition in one of these forms we have made ourselves independent of the particular choice of the variables \(p\) and \(q\). \NFolio{F38}{36}Since
\[\mathsf{A}(\varphi) = \Delta'^2\varphi + l'\Delta''\varphi + \Delta''^2\varphi + l''\Delta'\varphi\tag{13.}\]
it follows from \Go{en-q-F38-8-8}{(8.)} that\FA{q-F38-8-14}
\[\mathsf{A}(\lambda) = -k. \tag{14.}\]
Hence by \Go{en-q-F38-7-8}{(8.)} of \Go{en-F38-s7}{§ 7}, \(e^{-2\lambda}ds^2\) is a form of zero Gaussian curvature. With the help of relations \Go{en-q-F38-8-5}{(5.)} and \Go{en-q-F38-8-7}{(7.)}, condition \Go{en-q-F38-8-10}{(10.)} can be put in the form
\[\mathsf{\Lambda}\left(\frac{h}{\sqrt{h^2 - 4k}}\right) - h\mathsf{\Lambda}\left(\frac{1}{\sqrt{h^2 - 4k}}\right) = 0.\tag{15.}\]
If we set
\[2\lambda + \log(r' - r'') = \mu,\]
then by \Go{en-q-F38-8-7}{(7.)} and \Go{en-q-F38-8-11}{(11.)},\FA{q-F38-8-16}
\[(r' - r'')\Delta'\mu = \Delta'h, \quad (r' - r'')\Delta''\mu = -\Delta''h, \tag{16.}\]
so that, since by \Go{en-q-F38-4-15}{(15.)} of \Go{en-F38-s4}{§ 4},
\[\Delta_x\varphi = \xi'\Delta'\varphi + \xi''\Delta''\varphi, \quad \Delta_\xi\varphi = \frac{1}{r'}\xi'\Delta'\varphi + \frac{1}{r''}\xi''\Delta''\varphi\tag{17.}\]
we have
\[(h^2 - 4k)\Delta_x\mu = h\Delta_xh - 2k\Delta_\xi h, \quad (h^2 - 4k)\Delta_\xi\mu = 2\Delta_xh - h\Delta_\xi h\tag{18.}\]
and consequently (\emph{Weingarten}, Monatsber. d. Berl. Akad. 1883, p. 1163)
\[(h^2 - 4k)d\mu = hdh - 2k\sum\frac{\partial h}{\partial\xi}dx = 2\sum\frac{\partial h}{\partial x}d\xi - hdh. \tag{19.}\]

If the equation
\[(k_{11}k_{22} - k_{12}^2)\mathsf{K}(\varphi, \psi) = k_{22}\frac{\partial\varphi}{\partial p}\frac{\partial\psi}{\partial p} - k_{12}\left(\frac{\partial\varphi}{\partial p}\frac{\partial\psi}{\partial q} + \frac{\partial\varphi}{\partial q}\frac{\partial\psi}{\partial p}\right) + k_{11}\frac{\partial\varphi}{\partial q}\frac{\partial\psi}{\partial q}\tag{20.}\]
defines the bilinear differential parameter of the form
\[K = \frac{2}{\sqrt{a}}((a_{11}dp + a_{12}dq)(b_{21}dp + b_{22}dq) - (a_{21}dp + a_{22}dq)(b_{11}dp + b_{12}dq))\tag{21.}\]
whose determinant is \(k_{11}k_{22} - k_{12}^2 = -a(h^2 - 4k)\), then\FA{q-F38-8-22}
\[-(h^2 - 4k)\mathsf{K}(\varphi, \psi) = k(\mathsf{\Lambda}(\varphi, \psi) + \mathsf{\Lambda}(\psi, \varphi))\tag{22.}\]
and hence by \Go{en-q-F38-5-18}{(18.)} of \Go{en-F38-s5}{§ 5},
\[-(r' - r'')\mathsf{K}(\varphi, \psi) = \Delta'\varphi\ldotp\Delta''\psi + \Delta''\varphi\ldotp\Delta'\psi. \tag{23.}\]
From \Go{en-q-F38-8-16}{(16.)} we therefore get
\[\mathsf{K}(\varphi, h) = [\varphi, \mu]. \tag{24.}\]
Mr. \emph{Knoblauch} (this Journal, vol. 103, p. 42) put the condition for the isometry of the lines of curvature in this form.

\UnitStart{F39}{1}{1893a. Solvable Groups}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1893, pp.~337–345}
\NFolio{F39}{337}\ChapTitle{On Solvable Groups}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
Even if one knows only the order of a finite group, one can, as Mr. \textsc{Sylow} was the first to show, draw far-reaching conclusions about the constitution of the group from the way this number is composed of prime factors (Math. Ann. vol. 5). Every group whose order is a power of a prime number is, by a theorem of \textsc{Sylow}, the group of an equation solvable by radicals or, as I will say for short, a solvable group. Here I want to develop a counterpart to this theorem: \emph{Every group whose order is a product of distinct prime numbers is solvable.} The composition factors of its order are the individual prime numbers, taken in turn from the smallest to the largest. So if \(h = p_1 p_2 \ldots p_n\) is the order of a group \(\mathfrak{H}\) and \(p_1 < p_2 < \ldots < p_n\) are its prime factors, then \(\mathfrak{H}\) has a series of invariant subgroups \(\mathfrak{H}_1, \mathfrak{H}_2 \ldots \mathfrak{H}_n\), of which \(\mathfrak{H}_\lambda\) has the order \(p_{\lambda+1} p_{\lambda+2} \cdots p_n\) and is contained in \(\mathfrak{H}_{\lambda-1}\).

\Head{\SecMark{F39-h3381}{1}1.}
\textsc{Galois} already observed that every group of order less than 60 is solvable. Mr. \textsc{Hölder} (Math. Ann. vol. 40) investigated all groups of order less than 200 and determined their structure from the order alone. Mr. \textsc{Cole} (American Journ. of Math. vol. 14) extended this investigation to groups of order less than 500 (cf. § 6).

Such inductive investigations are useful above all because they yield a wealth of remarkable general properties of groups. But it seems to me more advantageous to consider how the order is made up of prime factors rather than how large it is. Leaving aside the trivial case in which the order of the group is a prime number, every group whose order is a product of two prime numbers is solvable, and it can fail to be \textsc{Abel}ian only if one \NFolio{F39}{338}prime number is congruent to 1 modulo the other. A group of order \(p^2\) is therefore always \textsc{Abel}ian, that is, its elements commute. In the paper mentioned above, Mr. \textsc{Hölder} showed that every group whose order is a product of three prime numbers is also solvable. I carried this induction further and proved the same theorem for a product of four prime numbers. The sole exception is the icosahedral group, whose order is \(60 = 2^2 \cdot 3 \cdot 5\). For such a group to be nonsolvable, the two smallest prime numbers must be equal; and if the order is \(p^2 q r\), where \(p < q < r\), then we must have \(p^2 \equiv 1 \;\mathrm{mod.}\; q\), which is possible only if \(p = 2\), \(q = 3\). Finally, we must have \(pq \equiv 1 \pmod{r}\) and consequently \(r = 5\). From the point of view adopted here, the impossibility of solving the general equation of degree five by radicals appears in a new light. It arises only because the number 60 satisfies a set of conditions that no other number made up of just four prime factors satisfies.

The analogous investigation of groups whose order is made up of five prime factors, though not difficult, is already quite laborious. I believe, however, that among these groups the following are the only ones that are not solvable\Rem{9}: First. 2 groups of order \(120 = 2^3 \cdot 3 \cdot 5\). The composition factors of the order are 2 and 60 in one case, and 60 and 2 in the other. Second. 3 simple groups formed by the proper linear fractional substitutions modulo a prime number \(p\), of order \(\frac{1}{2} p (p^2 - 1)\) for \(p = 7\), 11, and 13. Their orders are
\[168 = 2^3 \cdot 3 \cdot 7, \quad 660 = 2^2 \cdot 3 \cdot 5 \cdot 11, \quad 1092 = 2^2 \cdot 3 \cdot 7 \cdot 13.\]

\Head{\SecMark{F39-h3385}{2}2.}
\textsc{Sylow}'s theorem that every group of order \(p^\alpha\) is solvable can be proved in two ways. Either we divide the elements into classes of similar elements and thus show that the group contains an element different from the principal element \(E\) that commutes with every element, or we prove that each of its subgroups of order \(p^{\alpha-1}\) is invariant. The latter theorem can be generalized as follows: If \(p\) is the smallest prime number dividing \(g\), and if \(f \leq p\), then a subgroup of order \(g\) of a group of order \(fg\) is always invariant. To see this, we need only let \(\mathfrak{G}\) be the subgroup of order \(g\) and divide the elements of the whole group \(\mathfrak{H}\) into classes of elements equivalent with respect to the double modulus \(\mathfrak{G}, \mathfrak{G}\).

\NFolio{F39}{339}It seems not to have been noticed before that \textsc{Sylow}'s theorem allows us to put the conditions for solvability of a group in a particularly simple form. \textsc{Galois} states the necessary and sufficient conditions for solvability as follows: The group \(\mathfrak{H}\) contains a series of subgroups \(\mathfrak{H}_1, \mathfrak{H}_2 \ldots \mathfrak{H}_n\), the last of which consists only of the principal element, each of which is an invariant subgroup of the \emph{preceding} group, and in which the quotient of the orders of any two successive groups is a prime number. Or, more briefly: \(\mathfrak{H}\) contains an invariant subgroup \(\mathfrak{G}\) that is itself solvable and whose order differs from that of \(\mathfrak{H}\) by only one prime factor. Or, finally: Either the order of \(\mathfrak{H}\) is a prime number, or \(\mathfrak{H}\) has an invariant subgroup \(\mathfrak{G}\) distinct from \(\mathfrak{H}\) and the principal group, and the groups \(\frac{\mathfrak{H}}{\mathfrak{G}}\) and \(\mathfrak{G}\) are both solvable.

Using \textsc{Sylow}'s theorem, we can now recast \textsc{Galois}'s criterion as follows: The group \(\mathfrak{H}\) contains a series of invariant subgroups \(\mathfrak{H}_1, \mathfrak{H}_2 \ldots \mathfrak{H}_m\), the last of which consists only of the principal element, each of which is divisible by the next, and in which the quotient of the orders of any two successive groups is a power of a prime number. This sufficient condition is also necessary if the series of invariant subgroups has no gaps, that is, if there is no group distinct from \(\mathfrak{H}_\lambda\) and \(\mathfrak{H}_{\lambda+1}\) that is contained in \(\mathfrak{H}_\lambda\), contains \(\mathfrak{H}_{\lambda+1}\), and is an invariant subgroup of \(\mathfrak{H}\). Or, more briefly: Either the order of \(\mathfrak{H}\) is a power of a prime number, or \(\mathfrak{H}\) contains an invariant subgroup \(\mathfrak{G}\) whose order is a power of a prime number and for which the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\) is solvable. The difference between the two criteria is chiefly that the invariant subgroup \(\mathfrak{G}\) of \(\mathfrak{H}\) under consideration has as high a degree as possible in the first and as low a degree as possible in the second. This last form gives a particularly simple way to derive the theorems that \textsc{Abel} gave on the primitivity of the group, using \textsc{Camille Jordan}'s theorem that every invariant subgroup of a primitive group is transitive.

Mr. \textsc{Sylow} stated more generally that a group of order \(p^\alpha q^\beta r^\gamma s^\delta \ldots\) is always solvable if \(p > q^\beta r^\gamma s^\delta \ldots\), \(q > r^\gamma s^\delta \ldots\), \(r > s^\delta \ldots\). After the groups of order \(p^\alpha\), the next to investigate would be those whose order \(p^\alpha q^\beta\) is divisible by only two distinct prime numbers. For various smaller values of \(\alpha\) \NFolio{F39}{340}and \(\beta\) it is easy to determine the structure of the group. For example, as I will show on another occasion, a group of order \(p^{\alpha}q\) is always solvable.

\Head{\SecMark{F39-h3390}{3}3.}
I turn now to the theorem that is the real subject of this paper. Its proof rests on the following lemma:

If the prime factors of the number \(a\) are all distinct, and every prime factor of \(b\) is greater than the greatest prime factor of \(a\), then a group of order \(ab\) has exactly \(b\) elements whose order divides \(b\).

If \(p\) is a prime number dividing \(a\), then by \textsc{Cauchy}'s theorem a group \(\mathfrak{H}\) of order \(h = ab\) contains a subgroup \(\mathfrak{P}\) of order \(p\) consisting of the powers of an element \(P\). The elements of \(\mathfrak{H}\) that commute with the group \(\mathfrak{P}\) form a group \(\mathfrak{Q}\). Let its order be \(a'pb'\), where \(a'p\) is a divisor of \(a\) and \(b'\) is a divisor of \(b\). Finally, let \(a = a'a''p\) and \(b = b'b''\). Since \(h\) contains the prime number \(p\) only to the first power, by \textsc{Sylow}'s theorem there are \(a''b''\) distinct and conjugate groups \(\mathfrak{P}\) in \(\mathfrak{H}\), and to each of them there corresponds, in the manner described, a group \(\mathfrak{Q}\) of order \(a'pb'\). Each such group \(\mathfrak{Q}\) contains only one subgroup \(\mathfrak{P}\) of order \(p\). Every element \(Q\) of \(\mathfrak{H}\) whose order \(q = rp\) is divisible by \(p\) belongs to one of the groups \(\mathfrak{Q}\). For \(Q^r = P\) has order \(p\). If, then, \(\mathfrak{P}\) is the group of powers of \(P\), then \(Q\) commutes with \(P\) and hence with \(\mathfrak{P}\). But two distinct groups \(\mathfrak{Q}\) have no such element \(Q\) in common. Otherwise they would also have \(Q^r = P\) in common, and thus the group \(\mathfrak{P}\) of powers of \(P\) as well.

I will now base the proof on induction. If \(a = 1\), so that the number \(n\) of prime factors of \(a\) is \(0\), the theorem is obvious. Suppose it has already been proved for the case in which the number of prime factors dividing \(a\) is \(< n\). If \(p\) is then the greatest prime number dividing \(a\), the group \(\mathfrak{H}\) of order \(\frac{a}{p} \cdot pb\) contains exactly \(pb\) elements whose order divides \(pb\). Likewise, a group \(\mathfrak{Q}\) of order \(a'pb'\) contains exactly \(pb'\) elements whose order divides \(pb\), hence also \(pb'\). For the order of every element of \(\mathfrak{Q}\) divides the order \(a'pb'\) of this group. So if it also divides \(pb\), it must divide the greatest common divisor \(pb'\) of these two \NFolio{F39}{341}numbers. I will now show that \(\mathfrak{H}\) contains exactly \((p-1)b\) elements whose order is both a multiple of \(p\) and a divisor of \(pb\). It follows that \(\mathfrak{H}\) contains exactly \(pb-(p-1)b = b\) elements whose order is a divisor of \(pb\) but not a multiple of \(p\), and thus divides \(b\).

To this end I will prove the following: If \(Q\) is an element of \(\mathfrak{Q}\) whose order \(q\) divides \(pb\), and hence also \(pb'\), then
\[Q, \quad QP, \quad QP^2, \ldots \quad QP^{p-1},\]
that is, the \(p\) elements of the complex \(Q\mathfrak{P}\), have the same property, and among them there are \(p-1\) whose order is divisible by \(p\) and one whose order is not divisible by \(p\). For every element \(Q\) of \(\mathfrak{Q}\) commutes with the group \(\mathfrak{P}\) and therefore satisfies the condition \(Q^{-1}PQ = P^s\). But we must have \(s \equiv 1 \pmod{p}\), so that \(Q\) commutes with \(P\). For since \(Q^q = E\), we have \(P = Q^{-q}PQ^q = P^{(s^q)}\) and hence \(s^q \equiv 1 \pmod{p}\). But since \(q\) is a divisor of \(pb\) and the prime factors of \(b\) are all \(\geq p\), the numbers \(q\) and \(p-1\) are relatively prime. The congruences \(s^q \equiv 1\) and \(s^{p-1} \equiv 1\) therefore give \(s \equiv 1\).

Suppose first that \(q\) is not divisible by \(p\) and is thus a divisor of \(b'\). Then the order of \(QP^{\lambda}\) is \(qp\) if \(\lambda\) is different from \(0\), and this proves the assertion above about the \(p\) elements of the complex \(Q\mathfrak{P}\). But if \(q = rp\) is divisible by \(p\), then \(Q^r\) has order \(p\), so \(Q^r = P^s\), and \(Q\mathfrak{P}\) consists of the \(p\) elements \(QP^{s\lambda} = Q^{1+r\lambda}\) \((\lambda = 0,\penalty300  1,\penalty300  \ldots p-1)\). The order of such an element is \(pr\), except that it is \(r\) precisely when \(1+r\lambda \equiv 0 \;\mathrm{mod.}\; p\). Since \(r\) is not divisible by \(p\), this occurs for one and only one value of \(\lambda\).

A group \(\mathfrak{Q}\) contains exactly \(pb'\) elements whose order divides \(pb\). These break up into \(b'\) complexes of the form \(Q\mathfrak{P}\). So among them there are \((p-1)b'\) whose order is divisible by \(p\) and \(b'\) whose order is not divisible by \(p\). The group \(\mathfrak{H}\) contains \(a''b''\) distinct groups \(\mathfrak{Q}\). Every element of \(\mathfrak{H}\) whose order is divisible by \(p\) occurs in one and only one of these \(a''b''\) groups. Consequently \(\mathfrak{H}\) contains exactly \((p-1)b' \cdot a''b'' = a''(p-1)b\) elements whose order is a multiple of \(p\) and a divisor of \(pb\). But \(\mathfrak{H}\) contains exactly \(pb\) elements whose order divides \(pb\), and among them is the principal element \(E\), whose order \(1\) is not divisible by \(p\). Therefore \(a''(p-1)b < pb\) or \((a''-1)(p-1) < 1\), and hence \(a'' = 1\). Thus \(\mathfrak{H}\) contains exactly \((p-1)b\) elements whose order is a multiple of \(p\) and a divisor of \(pb\), and consequently exactly \(b\) elements whose order divides \(b\). The equation \(a'' = 1\) also gives the following consequence:

\NFolio{F39}{342}Let the order of a group \(\mathfrak{H}\) be \(apb\), where \(p\) is a prime number, \(a\) is divisible by no square and only by prime numbers that are \(< p\), and \(b\) is divisible only by prime numbers that are \(> p\). Let \(\mathfrak{P}\) be a subgroup of \(\mathfrak{H}\) of order \(p\). Then the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{P}\) form a group whose order is divisible by \(ap\).

The argument above already lets us conclude that a group of order \(h = ab\) contains exactly \(b\) elements whose order divides \(b\) on the following conditions alone: \(a\) and \(b\) are relatively prime, the prime factors \(p,\penalty300  q,\penalty300  r,\penalty300  \ldots v\) of \(a\) are all distinct, and they can be arranged so that the pairs \(p-1\) and \(\frac{h}{p}\), \(q-1\) and \(\frac{h}{pq}\), \(r-1\) and \(\frac{h}{pqr}\), \(\ldots\), \(v-1\) and \(\frac{h}{pqr \ldots v}\) each consist of relatively prime numbers.

\Head{\SecMark{F39-h3400}{4}4.}
The lemma just proved readily gives the following theorem:

If \(p_1 < p_2 < \ldots < p_n\) are \(n\) distinct prime numbers, then a group \(\mathfrak{H}\) of order \(p_1 p_2 \ldots p_n\) contains one and only one subgroup \(\mathfrak{H}_{\lambda}\) of order \(p_{\lambda+1} p_{\lambda+2} \ldots p_n\). This is therefore an invariant subgroup of \(\mathfrak{H}\) and is contained in \(\mathfrak{H}_{\lambda-1}\). The group \(\mathfrak{H}\) is composed of the groups
\[\frac{\mathfrak{H}}{\mathfrak{H}_1}, \quad \frac{\mathfrak{H}_1}{\mathfrak{H}_2}, \ldots \quad \frac{\mathfrak{H}_{n-2}}{\mathfrak{H}_{n-1}}, \quad \mathfrak{H}_{n-1}\]
of orders
\[p_1, \quad p_2, \ldots \quad p_{n-1}, \quad p_n.\]

For \(\mathfrak{H}\) contains a subgroup \(\mathfrak{H}_{n-1}\) of order \(p_n\), and only one, because there are no more than \(p_n\) elements in \(\mathfrak{H}\) whose order divides \(p_n\). Consequently \(\mathfrak{H}_{n-1}\) is an invariant subgroup of \(\mathfrak{H}\). Hence \(\frac{\mathfrak{H}}{\mathfrak{H}_{n-1}}\) is a group of order \(p_1 p_2 \ldots p_{n-1}\) and so contains one and only one subgroup \(\frac{\mathfrak{H}_{n-2}}{\mathfrak{H}_{n-1}}\) of order \(p_{n-1}\). Therefore \(\mathfrak{H}_{n-2}\) is an invariant subgroup of \(\mathfrak{H}\) of order \(p_{n-1} p_n\) and consists of all elements of \(\mathfrak{H}\) whose order divides \(p_{n-1} p_n\), while the group \(\frac{\mathfrak{H}}{\mathfrak{H}_{n-2}}\) has order \(p_1 p_2 \ldots p_{n-2}\), and so on.

\NFolio{F39}{343}A particularly remarkable consequence of the theorem just proved is this: Let \(A\) and \(B\) be two elements of \(\mathfrak{H}\), and let \(a\) and \(b\) be their orders. If \(p_{\lambda+1}\) is the smallest prime number dividing \(ab\), then by the assumptions on \(h\), both \(a\) and \(b\) divide \(p_{\lambda+1}p_{\lambda+2}\ldots p_n\). Thus both elements belong to the group \(\mathfrak{H}_\lambda\), and so does their product. Consequently the order of \(AB\) is also a divisor of \(p_{\lambda+1}p_{\lambda+2}\ldots p_n\). The order of a product of several elements is therefore divisible by no prime number smaller than the smallest prime number dividing the order of any of the factors.

Some of these results are connected with the following theorem, which I mean to return to on another occasion:

If \(\mathfrak{G}\) is an invariant subgroup of \(\mathfrak{H}\), if \(g\) and \(h\) are the orders of \(\mathfrak{G}\) and \(\mathfrak{H}\), and if the numbers \(g\) and \(\frac{h}{g}\) are relatively prime, then every subgroup of \(\mathfrak{H}\) whose order divides \(g\) is contained in \(\mathfrak{G}\). Thus \(\mathfrak{G}\) consists of all elements of \(\mathfrak{H}\) whose order divides \(g\).

\Head{\SecMark{F39-h3407}{5}5.}
The same principles also give a proof of the following theorem:

If \(p_1 < p_2 \ldots < p_n < p\) are \(n+1\) distinct prime numbers, then a group of order \(p_1p_2\ldots p_np^\alpha\) contains one and only one subgroup \(\mathfrak{H}_\lambda\) of order \(p_{\lambda+1}p_{\lambda+2}\ldots p_np^\alpha\). This is therefore an invariant subgroup of \(\mathfrak{H}\) and is contained in \(\mathfrak{H}_{\lambda-1}\). The group \(\mathfrak{H}\) is composed of the groups
\[\frac{\mathfrak{H}}{\mathfrak{H}_1}, \quad \frac{\mathfrak{H}_1}{\mathfrak{H}_2}, \ldots \quad \frac{\mathfrak{H}_{n-1}}{\mathfrak{H}_n}, \quad \mathfrak{H}_n\]
of orders
\[p_1, \quad p_2, \ldots \quad p_n, \quad p^\alpha,\]
the last, \(\mathfrak{H}_n\), being composed in turn of \(\alpha\) groups of order \(p\). Every group of order \(p_1p_2\ldots p_np^\alpha\) is consequently solvable.

For by \textsc{Sylow}'s theorem, \(\mathfrak{H}\) contains a subgroup \(\mathfrak{H}_n\) of order \(p^\alpha\), and only one, because there are no more than \(p^\alpha\) elements in \(\mathfrak{H}\) whose order divides \(p^\alpha\). Consequently \(\mathfrak{H}_n\) is \NFolio{F39}{344}an invariant subgroup of \(\mathfrak{H}\). Hence \(\frac{\mathfrak{H}}{\mathfrak{H}_n}\) is a group of order \(p_1p_2\ldots p_n\), and so on.

On another occasion I will use the lemma above to derive the following theorem as well:

If \(p_1 < p_2 < \ldots < p_n < q < r\) are distinct prime numbers, then a group \(\mathfrak{H}\) of order \(p_1p_2\ldots p_nq^2r^\gamma\) contains one and only one subgroup \(\mathfrak{H}_\lambda\) of order \(p_{\lambda+1}p_{\lambda+2}\ldots p_nq^2r^\gamma\), one and only one subgroup \(\mathfrak{H}_n\) of order \(q^2r^\gamma\), one and only one subgroup \(\mathfrak{H}_{n+2}\) of order \(r^\gamma\), and a subgroup \(\mathfrak{H}_{n+1}\) of order \(qr^\gamma\). These are therefore invariant subgroups of \(\mathfrak{H}\), each is contained in the preceding one, and \(\mathfrak{H}\) is composed of the groups
\[\frac{\mathfrak{H}}{\mathfrak{H}_1}, \quad \frac{\mathfrak{H}_1}{\mathfrak{H}_2}, \ldots \quad \frac{\mathfrak{H}_{n-1}}{\mathfrak{H}_n}, \quad \frac{\mathfrak{H}_n}{\mathfrak{H}_{n+1}}, \quad \frac{\mathfrak{H}_{n+1}}{\mathfrak{H}_{n+2}}, \quad \mathfrak{H}_{n+2}\]
of orders
\[p_1, \quad p_2, \ldots \quad p_n, \quad q, \quad q, \quad r^\gamma,\]
so it is solvable. An exception occurs only for \(q = 2\), \(r = 3\), and thus \(n = 0\). A group of order \(2^2 \cdot 3^\gamma\) that has no invariant subgroup of order \(2 \cdot 3^\gamma\) has one of order \(2^2 \cdot 3^{\gamma-1}\) and one of order \(3^{\gamma-1}\), and with the latter as modulus it is the tetrahedral group of order \(12\).

\Head{\SecMark{F39-h3413}{6}6.}
In the paper by Mr. \textsc{Cole} mentioned at the beginning, it was left open whether there are simple groups of order \(432 = 2^4 \cdot 3^3\). I will therefore show that no group \(\mathfrak{H}\) of order \(h = p^4q^\beta\) can be simple when \(p\) and \(q\) are prime numbers and \(p < q\). If \(\beta = 1\), the assertion follows from the theorem stated at the end of § 2. Suppose, then, that \(\beta > 1\) and that \(\mathfrak{H}\) is simple. A subgroup \(\mathfrak{Q}\) of order \(q^\beta\) is then not an invariant subgroup. So there is a subgroup \(\mathfrak{Q}_1\) distinct from \(\mathfrak{Q}\) and conjugate to it. Let \(\mathfrak{C}\) be the least common multiple and \(\mathfrak{D}\) the greatest common divisor of \(\mathfrak{Q}\) and \(\mathfrak{Q}_1\).

The order \(c\) of \(\mathfrak{C}\) cannot be \(p^3q^\beta = \frac{h}{p}\). Otherwise, since \(p\) is the smallest prime number dividing \(h\), by § 2 \(\mathfrak{C}\) would be an invariant subgroup of \(\mathfrak{H}\). Nor can we have \(c = pq^\beta\), because a group \(\mathfrak{C}\) of order \(pq^\beta\) does not contain two distinct subgroups \(\mathfrak{Q}\) and \(\mathfrak{Q}_1\) of order \(q^\beta\). Suppose \(c = p^2q^\beta\). The elements of \(\mathfrak{C}\) that commute with \(\mathfrak{Q}\) form a group \(\mathfrak{Q}'\). Its order cannot be \(p^2q^\beta\), since \NFolio{F39}{345}otherwise \(\mathfrak{C}\) would not contain two distinct subgroups of order \(q^\beta\). Nor can it be \(pq^\beta\), since \(p < q\) and hence \(p \equiv 1 \;\mathrm{mod.}\; q\) cannot hold. If it equals \(q^\beta\), then \(p^2 \equiv 1 \;\mathrm{mod.}\; q\), so \(p = 2\), \(q = 3\). Since \(\mathfrak{H}\) is simple and has a subgroup \(\mathfrak{C}\) of order \(p^2q^\beta = \frac{h}{4}\), we can represent \(\mathfrak{H}\) as a group of substitutions on 4 symbols. But this is impossible, since \(4!\) is not divisible by \(2^4\).

Hence \(c = p^4q^\beta\) and \(\mathfrak{C} = \mathfrak{H}\). The order of the greatest common divisor \(\mathfrak{D}\) of two distinct conjugate groups \(\mathfrak{Q}\) and \(\mathfrak{Q}_1\) cannot be \(q^{\beta-1}\). Otherwise \(\mathfrak{D}\) would be an invariant subgroup of \(\mathfrak{Q}\) and \(\mathfrak{Q}_1\), and hence also of their least common multiple \(\mathfrak{H}\), and \(\mathfrak{D}\) would be distinct from the principal group since \(\beta > 1\). Now let \(\mathfrak{Q}'\) be the group of elements of \(\mathfrak{H}\) that commute with \(\mathfrak{Q}\). If we then divide the elements of \(\mathfrak{H}\) into classes of elements equivalent with respect to the double modulus \(\mathfrak{Q}\), \(\mathfrak{Q}'\), we see that the quotient of the orders of \(\mathfrak{H}\) and \(\mathfrak{Q}'\) is congruent to \(1 \pmod{q^2}\). It therefore cannot be \(p\) or \(p^2\), nor can it be \(p^3\), since \(p^2 + p + 1 \equiv 0 \;\mathrm{mod.}\; q^2\) cannot hold, nor can it be \(p^4\), since otherwise we would have \((p^2 - 1)(p^2 + 1) \equiv 0 \;\mathrm{mod.}\; q^2\). But if it equals \(1\), then \(\mathfrak{Q}\) is an invariant subgroup of \(\mathfrak{H}\).

\UnitStart{F40}{1}{1893b. Inaugural Address}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1893, pp.~626–628}
\ChapTitle{Inaugural Address}
\NFolio{F40}{626}Mr. \textsc{Frobenius} delivered the following inaugural address:

Immediately upon my return to my hometown, the Royal Academy of Sciences did me the honor of admitting me to its fellowship. I must prize this distinction all the more because in recent decades the Berlin Academy counted among its members three representatives of mathematics who secured for it an undisputed first place in this field among all scientific bodies. I had the good fortune to be introduced to the study of mathematics by those men, \textsc{Kummer}, \textsc{Weierstrass}, and \textsc{Kronecker}, and my own scientific efforts have likewise been chiefly in the disciplines that these researchers chiefly cultivated: algebra and arithmetic, analysis and the theory of functions.

\NFolio{F40}{627}Working on algebraic questions held a special attraction for me from the start, and I have returned to them with pleasure time and again whenever I needed a respite after strenuous work in analysis. The two branches of modern algebra, the theory of equations and the theory of forms, fascinated me equally. In the latter I was drawn especially to the theory of determinants, in the former to that of groups. The concept of a group, introduced into mathematics by \textsc{Gauss} and \textsc{Galois}, has in recent times acquired fundamental importance in every branch of our science, especially in that part of arithmetic for which \textsc{Kummer}'s discovery of ideal numbers laid the foundation. After all, a large part of the results we bring together under the name of number theory is nothing but a theory of groups of commuting elements, finite as well as infinite, provided they are of finite rank.

My first work in analysis was in the field of linear differential equations, which \textsc{Fuchs}'s fundamental investigations had just opened up. Here I could put the fruits of my algebraic studies to use, by looking for what I might glean in this field for the theory of determinants or by undertaking to carry the concept of irreducibility from the theory of algebraic equations into that of differential equations. After a few smaller investigations of elliptic functions, I turned to a field that held me for a long time, the theory of \textsc{Jacobi}an functions in several variables. The properties of these transcendents can easily be found by calculation, because they can be represented by infinite series whose rule of formation is of elementary simplicity. But since in modern mathematics we are accustomed to avoiding proofs by calculation whenever possible, I took their periodic behavior as my starting point in developing the foundations of their theory. I paid particular attention to the grouping of the indices that characterize these functions. I also succeeded in settling a question raised by \textsc{Kronecker} about theta functions with singular moduli, whose importance for number theory is suggested by that researcher's famous work on elliptic transcendents.

I tried to go more deeply into the especially remarkable properties of \textsc{Jacobi}an functions of three variables \NFolio{F40}{628}and their relations to curves of order four. To investigate the connection between the theory of \textsc{Jacobi}an transcendents and the theory of algebraic functions was the great problem that \textsc{Riemann} and \textsc{Weierstrass} solved by starting from the properties of integrals of algebraic functions. What still remained was to go the other way and develop the theory of algebraic quantities and their integrals from the relations among theta functions. Along this route, which \textsc{Jacobi} himself used to take for elliptic functions in his lectures, \textsc{Rosenhain} and \textsc{Göpel} had treated the simplest class of ultraelliptic functions. Before the work of \textsc{Riemann} and \textsc{Weierstrass}, the sheer profusion of particular results yielded by this very procedure had deterred analysts from following that route any further; but once their pioneering investigations had given us our bearings, that very profusion offered a special incentive to pursue the subject. In the theory of theta functions it is easy to set up as many relations as one likes, but the difficulty begins when it comes to finding a way out of this labyrinth of formulas.

Working with those masses of formulas seems to have a withering effect on the mathematical imagination. More than one distinguished researcher whose dogged persistence advanced the theory of theta functions in two, three, or four variables fell silent for a long time or for good after the most remarkable displays of brilliant gifts for analysis. I have tried to overcome that paralysis of mathematical creativity by seeking refreshment again and again at the fountain of youth that is arithmetic. I hope I may go on drawing from this inexhaustible spring results that let me show myself worthy of the honor the Academy has done me by electing me.

\UnitStart{F104}{1}{1893c. Memorial Address on Kronecker}{1}
\Source{\emph{Abhandlungen der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1893, pp.~3–22}
\NFolio{F104}{3}\ChapTitle{Memorial Address on Leopold Kronecker}
\Center{By}
\Center{\textsc{Georg Frobenius}.}
\Center{(Delivered in the public session of June 29, 1893.)}
For the loss that the mathematical section of the Academy suffered in the fifties through Jacobi's death and Dirichlet's departure, it soon found brilliant compensation in three men whose names the history of mathematics will always count among the first. Every mathematician praises Kummer's pioneering creations in number theory and is familiar with his beautiful investigations in line geometry. Everyone knows the fundamental works of Weierstrass in the theory of functions and appreciates his fruitful critical survey of the whole field of analysis. It is far harder to describe Kronecker's place in our science briefly and accurately, because the far-reaching discoveries that secure him lasting fame do not fit within the frame of any single mathematical discipline. In versatility of talent, in keenness of judgment, and in the ability to work his way quickly into a new circle of ideas, no one has surpassed him. But outstanding as his achievements are in the most varied fields of the study of quantity, he does not quite come up to Cauchy and Jacobi in analysis, to Riemann and Weierstrass in the theory of functions, to Dirichlet and Kummer in arithmetic, to Abel and Galois in algebra. For this reason his importance has not infrequently been underestimated by scholars whose studies extended only to one or another of these disciplines. What moved the first mathematicians of his time to astonished admiration was that he was the first after Gauss to succeed, on a larger scale, in making algebra and the theory of functions fruitful with the results of modern arithmetic, at a time when only very few had \NFolio{F104}{4}come to understand these fully. “The linking of these three branches of mathematics,” he says in his inaugural address to the Academy, “heightens the charm and the fruitfulness of the investigation. For much as in the relations of different sciences to one another, where different disciplines of one science interlock, the one is advanced by the other, and research is guided into natural paths.” Arithmetic, which with Diophantus and Fermat had the character of an entertaining exercise in thinking, of an ingenious game, had been raised by Gauss, after the preparatory work of Euler, Lagrange and Legendre, to the rank of a science. The queen of mathematics, the prince of mathematicians called it, and it deserved this title not only for its high rank but also for the proud seclusion in which it sat enthroned, far from all other fields of knowledge, far even from the other mathematical disciplines. To it the genius of Gauss, in his theory of cyclotomy, made algebra pay tribute; at its feet Jacobi's victorious strength laid the immeasurable treasure of formulas of the theory of elliptic functions; into its service Dirichlet's acumen forced the finest limiting methods of analysis. To have raised this self-sufficient science to be the first servant of algebra and the theory of functions is Kronecker's immortal merit. Its high importance is only now gradually beginning to dawn on wider circles, and its full appreciation can be expected only from generations to come. To give an exhaustive account of his scientific achievements is beyond my powers. But I will try to wind a wreath from the most beautiful blossoms of his rich life and lay it at the imperishable monument that he has built himself in the publications of our Academy, in grateful memory of the loyal, caring friendship that he gave me for twenty-five years.

Leopold Kronecker was born in Liegnitz on December 7, 1823. His father, a well-informed merchant with a philosophical education, attached the highest value to a careful upbringing and thorough instruction for his children. He had his son taught at first by a private tutor and then sent him to a preparatory school run by Werner, who later became deputy headmaster. This excellent man, to whom the young Kronecker was devoted with the most heartfelt reverence, \NFolio{F104}{5}was also his teacher later at the Gymnasium, in Greek, in introductory philosophy and in the Christian religion, in which he was allowed to take part in the lessons although he was not a Christian. But a still more lasting influence on his development came from another of his teachers, Kummer, who at that time was still working in a modest position at the Gymnasium in Liegnitz. He recognized his pupil's outstanding mathematical gift early on, and under his guidance the boy very soon began to make his way into the higher parts of analysis.

In any science to which Kronecker had devoted himself he would have achieved something significant. To his love of classical antiquity, Greek antiquity above all, he remained faithful to the end. In jurisprudence he acquired a wide knowledge, which he later broadened and deepened still further when two of his sons turned to this study. I am certain, his friend Hermite wrote to him on one occasion, that in politics or diplomacy you would have had the most complete success. One fruit of his studies in public finance was the pamphlet in which he fought against the bill of the minister Camphausen on the consolidation of the Prussian state loans.

At the university, too, which he entered in 1841, he by no means confined himself to his own subject. In Berlin he heard Jacobi, Steiner and especially Dirichlet, with whom he soon had close personal ties. In Bonn, where he spent a semester in 1843, he played a prominent part in founding the student fraternity Fridericia, and by his active share in drafting its statutes he showed the practical ability that he had developed early. Then for a year he attended the University of Breslau, to which Kummer had meanwhile been called as professor. Since Kummer did not like to speak in his lectures of the newest results of his research, it must have been in private conversation that he introduced his pupil to the depths of the arithmetical speculations that were occupying him at that very time. In the fall of 1844 Kronecker returned to Berlin, where he took his doctorate a year later.

His dissertation de unitatibus complexis \textup{[On Complex Units]} aroused the greatest interest in Dirichlet and Kummer by its results and its methods. When Cauchy, Jacobi and Kummer had begun to extend Gauss's \NFolio{F104}{6}investigations of complex numbers to more general algebraic numbers formed from roots of unity, the unwelcome result emerged that in this domain two numbers do not always have a greatest common divisor, and that products of indecomposable factors can be equal to one another without the individual factors agreeing. The equality of such products could therefore only ever be proved by special devices, notably by substituting certain rational numbers for the algebraic ones and so turning the equations under investigation into congruences. A large part of Kronecker's dissertation, too, is concerned with methods for mastering such difficulties. Today, when Kummer's ingenious creation of the ideal numbers has solved all those riddles for us, the study of this work strikes us as strange, rather like a chemistry without the atomic hypothesis. Especially remarkable is the proof of the theorem that the number of ideal classes in every species domain is finite, a proof that Kronecker had already communicated to Dirichlet earlier. In the second part he treats the problem of setting up a fundamental system of conjugate units for numbers that are formed from roots of unity. By an interesting symbolic method he reduces the problem to determining a system of infinitely many fractional algebraic numbers of a certain genus, a system to which all the integers of the genus belong, and which reproduces itself under addition and subtraction, and also when the numbers of the system are multiplied by all the integers of the genus. In Dedekind's terminology we today call such a system of numbers an ideal, and more specifically the reciprocal of an integral ideal. Kronecker shows that one can always find two units that together with their conjugates form a fundamental system, but that in special cases one can reduce them to a single one. The ideal that belongs to it is then what we today call a principal ideal, and this reduction is always possible when all the ideal numbers of that genus are actual. An example of this, which Kronecker had already communicated to Kummer earlier, is given by the genus of the numbers formed from the seventh roots of unity. It deserves special mention because Kronecker's name appears for the first time in the mathematical literature at the place \NFolio{F104}{7}in a paper of Kummer's where he praises the subtle method by which the young student had arrived at that beautiful result. Yet closely as the methods and results of the dissertation are connected with the theory of ideal numbers, Kronecker himself later says that the idea of considering the ideal numbers in their own right, and of attaching to them a definition of equivalence, had been far removed from his conception of divisors at that time, and that in his work on complex numbers in the years 1843 to 1846 he had not been able to break through to such an insight.

In his dissertation Kronecker announces several shorter papers that are most closely connected with the subject treated there and deal with the irreducibility of the equation for the primitive \(n\)th roots of unity. He succeeds in generalizing this theorem, which Gauss had found, and on whose proof so many able arithmeticians have tried their strength, in a highly significant way: he shows that this equation remains irreducible even when one adjoins to the domain of rationality a root of an algebraic equation whose discriminant has no divisor in common with that of the equation for the roots of unity. Here we find the first trace of the important role that the discriminant of an equation plays when one investigates its relations to other equations, and that result opens a view onto the still little cultivated part of arithmetic and algebra that deals with the kinship between the different genera of algebraic quantities.

During the next few years Kronecker was drawn away from his mathematical studies by a variety of occupations. At his father's wish he learned farming, and for a time he managed the family's estate of Neuguth in Silesia. When his uncle Lippmann Prausnitzer died in 1846, he took on the liquidation of the banking business that his uncle had run. It was not in his nature to be a mere dilettante in any activity that interested him. As a farmer he attended to every detail of the work and rode about the fields in wind and weather. As a businessman he learned double-entry bookkeeping from the ground up and managed to carry out his task with skill and ease. But although he was in poor health in those very years, he still found leisure amid the press of business \NFolio{F104}{8}to continue his mathematical studies and, above all, to stay in constant touch with Kummer through an eager scientific correspondence. For him it was an extraordinary benefit that these favorable circumstances let him ripen slowly. But for those who were striving alongside him it was a great loss not to be allowed to share in the course of his development. When, after a silence of eight years, he began to publish the fruits of his leisure, there were hardly three among his fellow mathematicians who were able to follow the flight of his thoughts.

In 1848, in the midst of the storms of the revolution, he married Fanny Prausnitzer, his uncle's daughter, with whom he lived in the happiest of marriages until her death. After winding up the business he had taken over, he moved to Berlin in 1855, where in the same year his friend and teacher Kummer was called as professor. He now wished to live more exclusively than before for his love of mathematics, and he felt the need to come into closer contact with his fellow mathematicians. Dirichlet, it is true, accepted a call to Göttingen that same year. But Kronecker took every opportunity he could to meet with him, and tried to make up for personal contact by a lively correspondence. In spite of these close ties, and although Kronecker liked to call himself a pupil of Dirichlet, it does seem to me that this great scholar did not determine the direction of his scientific work to the extent that is usually assumed. Dirichlet himself no doubt felt this, for he claims credit only for having introduced Kronecker to the \emph{lower} regions of \emph{one} of the sciences on whose heights the latter strides as a master, and declares himself wholly innocent of his algebraic greatness. So far as Kronecker was a pupil, he was the pupil of Kummer, and it is no effusiveness when, in the dedication of the Festschrift for the fiftieth anniversary of Kummer's doctorate, he says that he owes Kummer his mathematical existence, that he owes him, in the science to which Kummer turned him early, as in the friendship that he early offered him, an essential part of the happiness of his life. Kummer for his part often expressed, in earnest and in jest, his pride in this pupil.

\NFolio{F104}{9}But next to Kummer it was Weierstrass, called to the Berlin Trade Institute in 1856, who gained the greatest influence on his development. The ties between these three great scholars, whom Borchardt joined as a fourth, became closer still after Kronecker was elected a member of the Academy in 1861. There was no greater pleasure for him than to exchange views with his colleagues on mathematical papers or problems. Insatiable in his delight in scientific conversation, he could hold on to anyone who listened to him with understanding and entered into his ideas until deep into the night, and anyone he had not managed to convince could be sure of finding, the very next morning, a letter on the subject they had discussed. In recent times the close bond that had embraced these men for so many years had, it is true, loosened somewhat. But in Weierstrass's mind there still lives, with undiminished freshness, the memory of the years when in giving he received from Kronecker, and in receiving gave to him; and were he not confined to his room, he would be honoring the memory of the younger friend who has gone before him, here in this place, as warmly and as worthily as my own powers, alas, do not allow me to.

In a memoir that Kummer presented to the Academy in 1846 he set out in broad strokes his discovery of the ideal numbers, one of the deepest mathematical conceptions of all time. By a thought of genius, and of the utmost simplicity, he removed the seemingly insurmountable obstacles that appeared to block the progress of the theory of algebraic numbers; he laid down for arithmetic the paths along which its further development had to move, and he opened up to it the possibility of gaining the most lasting influence on the other mathematical disciplines. Among the few who at that time knew how to appreciate the full significance of this thought, the young Doctor Kronecker stood in the front rank, though his whole mind just then seemed bent much more on farming and the stock exchange than on arithmetical speculations. Kummer did not extend his investigations beyond the circle of the numbers that are formed from roots of unity. Although he recognized the scope of his discovery perfectly well, it had always been enough for him, as he once told me, to see the general idea in the special \NFolio{F104}{10}case. Kronecker, on the other hand, soon felt the need to define the ideal prime factors for arbitrary genera of algebraic numbers, and with the help of the theory of higher congruences worked out by Schönemann he succeeded, by a route that in spite of some imperfections is still valued today for its convenience. He communicated his results to Kummer and Dirichlet in 1858, in a paper on the general complex numbers, which, however, he never published. But with it he had made himself a tool that, apart from his closest scientific friends, he alone knew and knew how to handle. Equipped with this mighty weapon he turned to the study of algebra, prompted probably by the publication of the works of Galois, which had appeared in Liouville's Journal in 1846.

In the critical introduction to his dissertation, an inexhaustible mine of mathematical ideas, the young Gauss had expressed the opinion that after the vain efforts of so many outstanding mathematicians there was, after all, little hope of solving the equations of higher degree in general, and that it was becoming more and more probable that there was no such solution at all. After Ruffini and Abel had proved this conjecture correct, the problem that arose for algebra was to find and to characterize the special equations that can be solved, that is, reduced to pure equations. According to Gauss, the equations on which cyclotomy rests have this property. Abel found the deeper reason for this phenomenon in the rational relations between their roots, and he treated in detail the simplest and most important class of solvable equations, which Kronecker and Jordan later named “Abelian equations.” Galois, following in the footsteps of Lagrange and Cauchy, replaced the study of the rational relations between the different roots of an equation by the investigation of those permutations of the roots that leave these relations unchanged, and so got to the bottom of the conditions for an equation to be solvable, which Abel too had worked on with success.

The foundation of the works of Abel and Galois is the concept of irreducibility, which Gauss introduced into the science, and which is relative insofar as it presupposes that a definite domain of rationality has been fixed. But the investigations of those \NFolio{F104}{11}algebraists concerned only such properties of equations as are independent of the choice of the domain of rationality. Kronecker stepped out of the purely algebraic sphere in which these scholars moved by setting himself the more arithmetical problem of finding all solvable equations for a prescribed domain of rationality. But since every such equation can be reduced to a chain of Abelian equations, the first and most important task was to get to the bottom of the irrationalities that these define. In the simplest case, that of the absolute domain of rationality, which is formed by the rational numbers alone, Kronecker decomposed the Lagrange resolvent of an Abelian equation into its ideal prime factors, compared this with Kummer's decomposition of the resolvent of a cyclotomic equation, and so arrived at a result of astonishing simplicity and perfect beauty: in that domain the roots of all Abelian equations can be represented as rational functions of roots of unity. After he had also generalized, in the most far-reaching way, the concept of periods of roots of unity that Gauss had introduced, he succeeded in representing the roots of all Abelian equations completely. Later he simplified his investigations by introducing the concept of the composition of Abelian equations. To set up all these equations it is then enough to give the simplest ones, from which all the others can be composed, much as every integer can be composed of units and prime factors.

Kronecker also extended his investigations to more general domains of rationality, in particular to those that contain a square root of a rational number, perhaps also to those that comprise arbitrarily many square roots. At various places in his writings and in conversation he indicated that here the singular moduli of the elliptic functions play the same role as the roots of unity do in the absolute domain of rationality. This result seemed to him significant especially because it opens a purely algebraic approach to those remarkable irrationalities that had originally come from the theory of the elliptic transcendents in much the same way as the roots of unity had come from the theory of the circular functions.

\NFolio{F104}{12}Kronecker's attention was drawn to the singular moduli of the elliptic functions by Abel's remark that these quantities all seemed to be calculable by the extraction of roots. Searching for a proof of this, he discovered one of the most wonderful interrelations between analysis and arithmetic. In the fifth section of his arithmetical masterpiece Gauss had given a connected treatment of the theory of binary quadratic forms and had enriched it, above all, by the theory of composition. More than twenty years after that book appeared, Dirichlet was held to be the only one who had completely mastered this part of the work in particular. Now Kronecker found that to every theorem that Gauss had established about the forms of negative determinant there belongs a theorem in the theory of elliptic functions with singular modulus. Without doubt this interesting discovery was made considerably easier for him by the form, easier to grasp and more supple in the applications, into which Kummer, by means of his theory of ideals, had recast Gauss's rigid theory of composition.

To every class of primitive positive quadratic forms there correspond six singular moduli, or more simply one definite invariant, and to every singular invariant one definite class of forms. If one class is contained under another, the invariant of the latter can be expressed rationally by that of the former. The invariants that belong to all the different primitive classes of a definite determinant are the roots of an algebraic equation with rational coefficients, and this equation, whose degree is equal to the class number, is, after adjunction of the square root of the determinant, an Abelian one. To every class of forms there corresponds not only a definite root of the class equation but also a rational function whose value for any root of the class equation is equal to another of its roots. And in fact the class of the latter root is composed of the class of the former and the class of the rational function. The group formed by the classes of forms of a determinant is therefore isomorphic to the group of the class equation. If one adjoins to the domain of rationality the square roots of the different prime factors of the determinant, the class equation breaks up into factors of equal degree, each of which vanishes for the invariants of the classes of one genus \NFolio{F104}{13}of forms. If one applies to an elliptic function with singular modulus a transformation whose degree can be represented by a form of the corresponding determinant, the multiplier that appears is an algebraic number. Associated to the quadratic genus domain that is determined by the square root of the determinant, this number takes the place of an ideal factor of the degree of the transformation. The greatest difficulty was the proof that the class equation is irreducible. After many unsuccessful attempts Kronecker finally overcame it by determining the ideal prime numbers in the domain of rationality defined by the roots of the class equation, and by means of the interesting discovery that the density of the ideal prime numbers of the first degree is the same in every domain of rationality.

This correspondence between two theories that have developed from such different roots, independently of each other, one would almost like to explain by a pre-established harmony, just as the founder of our Academy, whose memory we celebrate today, explained the agreement of the inner processes in his monads. Our famous foreign member, the French mathematician Hermite, to whom the theory of elliptic functions owes so many enrichments and simplifications, expresses his surprise at these unsuspected relations between two such distant mathematical disciplines when he says: “In science, and especially in ours, we are servants as much as masters. We are at work on something that will be revealed to us only later in its whole connection, and of which we know only the parts that occupy us at the moment and are in our hands. We must let ourselves be led, and accept for our efforts a direction whose principle is outside us and above us. The theory of elliptic functions did not in any way have arithmetic as its object. It is the immortal merit of Jacobi, and after him of Kronecker, to have observed and recognized that it gave what no one expected, by leading along a new path to the deepest properties of numbers.”

Kronecker's investigations of the singular moduli yielded a by-product that, although theoretically of less importance than the results above, nevertheless aroused the greatest admiration among \NFolio{F104}{14}arithmeticians and called forth an extensive literature. If in the modular equation one sets the transformed modulus equal to the original one, one gets an equation with one unknown that is the product of several class equations, each raised to a power whose exponent is equal to the number of representations of the degree of the transformation by the principal form of the determinant in question. By calculating the degree of that equation, and of equations found in a similar way, Kronecker therefore arrived at linear relations between the numbers of classes of different determinants whose values form an arithmetic progression of the second order. These relations are also remarkable for the new number-theoretic functions that appear in them, such as the sum of the divisors of a number that are greater than its square root. The theory of elliptic functions thus leads to formulas for calculating the class number that are so different from Dirichlet's famous results that no one has yet succeeded in reducing the two to each other. With their help Kronecker was able to express sums of power series whose coefficients depend on class numbers by elliptic functions. For these interesting relations Hermite found a new proof by replacing the concept of the class by that of the reduced form. Kronecker, on the other hand, sought to prove the class number relations by purely arithmetical means. For it was precisely the element of wonder that clings to results reached with the help of analysis that he took as a sign that the natural source of the knowledge had not yet been found. The formulas in which the number-theoretic functions mentioned above do not occur he derived very simply, by comparing the known numbers of representations of a number by a sum of three and by a sum of four squares. But to the other relations he was finally led by the insight that the sums of class numbers appearing in them also have the meaning of class numbers, for bilinear forms of two sets of two variables each, provided one subjects the coefficients of the substitutions to suitably chosen congruence conditions modulo 2. Generalizing Gauss's distinction between proper and improper equivalence was always one of his favorite ideas, and he always held it against Eisenstein that in the theory of quadratic forms \NFolio{F104}{15}in several variables he had taken the concept of class too superficially, so that the different classes would have turned out to have different densities of forms. But as to how this defect could be remedied, he never expressed himself clearly.

Kronecker's discoveries in the theory of elliptic functions at first remained as inaccessible to most mathematicians as his algebraic works. As late as 1870 one of the most versatile experts in algebra, Camille Jordan, had to give up the idea of including these results in his great work on the theory of substitutions, “ces beaux théorèmes qui font maintenant l'envie et le désespoir des géomètres” \textup{[these beautiful theorems that are now the envy and the despair of geometers]}. Dedekind was the first who knew how to clear himself a path to those deeply hidden theorems, after his persistent efforts had succeeded in creating a theory of ideal numbers that deserves admiration for its unbroken consistency and its validity without exception no less than for its classical simplicity, and also in opening an approach to the theory of modular functions that is independent of the theory of the elliptic transcendents. But Heinrich Weber has earned especially commendable merit by providing Kronecker's investigations with a commentary and completing them, much as Camille Jordan once did for the works of Galois.

Kronecker himself hesitated for a long time to grant his colleagues' urgent wish for a detailed account of his methods. When at last, on the occasion of the fiftieth anniversary of Kummer's doctorate, he decided to publish his “Grundzüge einer arithmetischen Theorie der algebraischen Grössen” \textup{[Foundations of an Arithmetic Theory of Algebraic Quantities]}, he had raised expectations so high that people felt almost a little disappointed. It was known that with every genus of algebraic numbers one can associate a higher one in which the quantities that appear as ideal in the lower domain can be represented as actual; it was also known that for the quadratic genus domains Kronecker had found those higher genera in the domain of the singular moduli. Those who knew number theory therefore supposed that he might have succeeded in getting to the bottom, in full generality, of the question of which genera are to be associated. He himself admits that he had believed he should not publish his works on the complex \NFolio{F104}{16}numbers until he had been able to bring them to their real conclusion by settling that question. Perhaps the association of higher genera is in fact not the simplest means for treating the algebraic numbers, but only the highest goal, the one worth striving for. The aid that Kronecker uses to define the ideal quantities is the methodical application of indeterminate coefficients. The imperfections that show themselves when functions of \emph{one} variable are used he overcomes by using several variables. Instead of associating higher genera of algebraic irrationalities, he extends the dimension of the original domain of quantities by associating forms in several indeterminates. By treating the primitive forms like units in division, he puts himself in a position to represent the ideal numbers almost without any symbolism. But he gives essentially new points of view for those domains of rationality that do not consist only of numbers or of functions of one variable but contain several independent variables. Here too he can represent the integral quantities of the domain by a finite number of them, except that the number of elements of a fundamental system is usually greater than the order of the genus. The place of the fundamental discriminant is therefore taken by the discriminant form. The greatest common divisor of several integral quantities of such a domain is not the only thing they have in common; it is only their common divisor of the first level. But they can also have divisors of higher levels in common, and the task of finding these is connected with the problem of the general theory of elimination.

Kronecker applied his methods for investigating and representing the integral quantities of a genus at an early date to the integral algebraic functions of one variable. In this way, as Dedekind and Weber later also found and carried out with such great success, one can develop the algebraic foundations of Riemann's theory of Abelian functions purely algebraically, in a generality that embraces all special cases. Riemann, in his account, which starts from entirely different principles, had restricted himself to a certain regular case and regarded the others as limiting cases of it. It therefore gave Kronecker particular satisfaction that he succeeded in reducing every configuration to a regular one by an algebraic transformation.

\NFolio{F104}{17}After this detailed account of Kronecker's most important discoveries, those that concern the connection of arithmetic with algebra and the theory of elliptic functions, I must now be briefer in presenting his other achievements. In his algebraic investigations of how the irrationalities depend on the affect of the equations, he found that the general equation of the fifth degree, after adjunction of the square root of its discriminant, can be reduced to an equation of the sixth degree for which there are three linear relations between the square roots of its roots. Since the equation that Jacobi had found for the multiplier in the transformation of the fifth order of the elliptic functions has that property, he succeeded in solving the general equation of the fifth degree with the help of elliptic functions. Hermite came to the same result by another route, starting from Galois's theorem that the modular equations of the sixth, eighth and twelfth degree have resolvents of a degree lower by one. Since the modular equation depends on only one parameter, Hermite had to transform the general equation of the fifth degree into one that contains only one parameter. But that can be achieved only with the help of irrational resolvents. If, like Abel in solving equations by radicals, one wants to use only rational resolvents, then, as Kronecker showed, one can reduce the equation of the fifth degree only to one with two parameters.

Since the investigation of the elliptic functions with singular moduli had led Kronecker to such extraordinarily interesting results, Weierstrass encouraged him to extend his research to the complex multiplication of theta functions of several variables. In this field, where we also owe him the proof that all canonical systems of periods can be derived from one of them by composing a definite number of elementary transformations, he was not, it is true, able to advance very far, but he did succeed in showing how to find the parameters of a theta function that admits a complex multiplication. In this question, as in many other investigations, an important role is played by the conditions under which two pencils of quadratic or bilinear forms can be transformed into each other. Weierstrass had \NFolio{F104}{18}solved this problem in 1858 by transforming the pencil of forms into an aggregate of elementary pencils that admit no further decomposition. But since the manuscript of his paper was lost on a journey, he was so put off the subject that he did not return to it until ten years later, and then he attacked the investigation by a completely different, entirely direct route. The communication that he made to the Academy about it aroused Kronecker's interest in the highest degree. He at once tried to extend the results to the case that Weierstrass had left aside, where the determinant of the pencil of forms vanishes identically. By replacing the analytic methods with more arithmetical ones, he came back again to Weierstrass's original procedure of transforming a pencil into a sum of elementary pencils. He also extended his investigations to bilinear forms in which both sets of variables are subjected to cogredient transformations. Even in his last years he was occupied with this subject, and among the papers he left there is a longer work in which, going beyond the algebraic reduction of pencils, he undertook a purely arithmetical treatment of the problem.

Another series of papers that Weierstrass prompted him to write dealt with extending to systems of equations with several unknowns the integral formula that Cauchy had given for the number of roots of an equation in an arbitrarily bounded region. Here he was led to the important concept of the characteristic of a system of functions, which is most closely connected on the one hand with Sturm's theorem, on the other with considerations of Gauss's from analysis situs. He further succeeded in carrying over Cauchy's famous general integral formula to potential functions of arbitrarily many variables.

By his election to the Academy he had gained the right to give lectures at the university, and he made the fullest use of it. But it held no charm for him to lecture on the parts of the science that have already reached a certain completion. Usually he would very soon leave the beaten paths and pass on to his listeners his newest results, even at the risk that they had not yet fully ripened. Not infrequently he presented in the morning results that he had \NFolio{F104}{19}found only the night before. Though this made his lectures uncommonly stimulating, minds that climb step by step were often unable to follow him in his swift, bold ascent. The subjects of his lectures were number theory, algebraic equations, the theory of determinants and definite integrals. A large part of his papers grew directly out of the lectures, above all through his unceasing effort to simplify the known theories and to throw light on them from a new side.

Thus he never tires of tracking down ever new modifications of the proofs of the law of reciprocity of quadratic forms, and of comparing the different proofs with one another and linking them together; thus he ponders how to make the fullest possible use of the analytic methods whose introduction into the theory of quadratic forms is Dirichlet's immortal merit. Thus he seeks to penetrate ever more deeply into the magnificent simplicity of the principles from which Dirichlet had drawn the theory of units for an arbitrary species domain, and to make them fruitful for the approximate solution of linear equations in integers. In doing so he creates the fundamental concepts of the absolute rank and the rationality rank of a system of linear equations, by means of which he can formulate more sharply the theorems of Riemann and Weierstrass on the periods of functions. To determining the number of classes into which the ideal numbers of a genus fall, and to exploring the properties of this number, he returns again and again, not only for the case of cyclotomy that Kummer had treated but also for arbitrary genera. This task is one of the highest problems of modern number theory. Its solution, from which we are still very far away, seems, as Dedekind says, to require a much more precise development of the theory of transcendental functions. According to remarks that Kronecker made in conversation, the theory of Jacobian functions of several variables is supposed to offer the tools needed to settle that problem.

In algebra it is Sturm's theorem and its relation to the law of inertia of quadratic forms that he seeks to fathom more precisely. He is constantly polishing the theory of symmetric functions, and by generalizing Cauchy's reduction of a polynomial in the roots of an equation he proves, for every genus of polynomials \NFolio{F104}{20}in the roots, the existence of a fundamental system in which the number of elements is equal to the order of the genus. For polynomials in several variables he sets up an interpolation formula as simple as it is fruitful, and with its help he arrives at a rigorous proof of Jacobi's relations between the values that satisfy a system of algebraic equations.

He never stops working on the further building up of the theory of determinants. The improvements that the textbook of his friend Baltzer brings in each successive edition are for the most part due to his suggestions. For a difficulty in the theory of quadratic forms that people had gone around rather than overcome, he finds the ultimate reason in the existence, not noticed before, of linear relations between the minors of a symmetric system.

In the theory of definite integrals it is, besides potential theory, above all the subtle investigations undertaken by \emph{Paul du Bois-Reymond} in which he takes the liveliest part, advising and helping to create.

His work at the university grew more and more extensive with time, especially after 1883, when because of Kummer's increasingly poor health he had agreed to take on a full professorship. As early as 1868 the University of Göttingen had offered him the position in which Gauss, Dirichlet and Riemann had worked, but in spite of Wilhelm Weber's efforts he could not bring himself to leave the bond of friends and the sphere of activity that he had at the Berlin university and Academy. At an age when others begin to long for rest, his capacity for work seemed still to be growing, and the thought that even his unbroken creative drive was given only a finite span in which to act merely spurred him on to make ever higher demands on his powers. He meant to dissolve the entire content of mathematical knowledge into arithmetic; he believed he had to shake the very foundations of analysis; he wanted to banish the limiting process from the study of quantity; and although these ideas met with more opposition than applause among his colleagues, he did not cease to defend them in speech and in writing. In 1880, after Borchardt's death, he took \NFolio{F104}{21}over, at first together with Weierstrass, later alone, the editorship of the Journal für Mathematik that Crelle had founded. Soon afterwards he began, on behalf of the Academy, the edition of Dirichlet's collected works, and his strict sense of order could never do enough in observing the most scrupulous care, which he believed he owed to the memory of the celebrated master. In his last years he formed the plan of bringing out a complete edition of his own papers and lectures himself. All the while he did not stop making communication after communication, from the newest results of his research as well as from the rich store of his earlier discoveries. Then, in the midst of fresh creation and bold designs, the heavy blow struck him of losing his wife, and even the principle of his life, restless work, could not ease his despair over the irreplaceable loss. A few months later, on December 29, 1891, he succumbed to an attack of bronchitis.

My account of his services to mathematics would be incomplete if I did not also recall the decisive influence that he exercised in the life of the German universities, and in part of the foreign ones as well. His completely independent position as a wealthy private citizen made him especially suited to such a position of trust; his close association with Kummer and Weierstrass and his own scientific standing gave his judgment the necessary weight; his skill in affairs and his knowledge of people raised the value of his advice. To discover young talents and to further them with all his strength gave him the greatest, purest joy. With all outstanding mathematicians at home and abroad he was personally acquainted; the younger ones had for the most part been his students, and with the older ones he formed ties on his many travels in France, Italy, England and Sweden, ties that he knew how to keep alive by a diligent correspondence. But most of them had also enjoyed his hospitality in the beautiful house by whose purchase he had created a visible meeting point not only for his family and friends but for the entire mathematical world. “Bellevuestrasse 13” had the same ring of home in the great mathematical family as “Leipzigerstrasse 3” once had in the Mendelssohn circle. When Kronecker strolled with a chosen band of his students in the garden \NFolio{F104}{22}behind the house, he believed himself carried back to the days of the Academy of Athens. Whoever had once found a way into this house turned their steps there again and again, full of trust, when they needed advice or help in questions of science or in the troubles of life, not only because an acute, inventive scholar, a wise man who knew the world, lived there, but above all because the man's ear was open to every concern at every hour. He might be overwhelmed with work, he might be ailing himself and in need of rest: nothing kept him from hearing even the humblest who knocked at his door, and from helping them as far as he could. In this kindly sympathy, in this tireless readiness to help, in this practical self-sacrifice, the deep, simple goodness of heart of the great scholar revealed itself. Even in our fast-living generation the gap that his passing has torn will long be felt: in the family, where he presided like a patriarch; at the university, where he worked with the fullest devotion; but above all at the Academy, where the fulfillment of his duties gave his inclinations the deepest satisfaction.

\UnitStart{F41}{1}{1894a. Elementary Divisors of Determinants}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1894, pp.~31–44}
\NFolio{F41}{31}\ChapTitle{On the Elementary Divisors of Determinants}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
When his collected works were being published, \textsc{Weierstrass} drew my attention once again to the passage in his paper “Zur Theorie der bilinearen und quadratischen Formen” \textup{[On the Theory of Bilinear and Quadratic Forms]} (Monatsberichte 1868) where he prepares the \textsc{Jacobi} transformation of the given form by first reshaping the form. What he achieves by this is that, for every value of \(r\), the minor formed from the last \(r\) rows and columns of its determinant contains a certain linear factor \(p\) to no higher power than any other minor of order \(r\). Proving that a quadratic form can always be reshaped in this way presented considerable difficulties. This finally led \textsc{Stickelberger} (\textsc{Crelle}'s Journal vol. 86) to modify the method of \textsc{Weierstrass} so that the difficulty was avoided, and he did so without using any new tools, merely by a skillful rearrangement of the pieces of the proof. But in the process an essential advantage of the original presentation was lost. For in the original presentation the invariant elementary divisors of the determinant are brought into the calculation from the very start; in the modified one, however, the form is first carried into a normal form that breaks up entirely into elementary, indecomposable pencils, and only then is it inferred, from the invariance of the elementary divisors, that their exponents agree with the ranks of those pencils.

Later I pointed out (\textsc{Crelle}'s Journal vol. 88 p. 116) that the possibility of that preliminary transformation can be established by means of a theorem that H. \textsc{Stephen Smith} discovered (Phil. Trans. vol. 151 p. 318; Proc. of the London math. soc. vol. IV p. 237) and for which I gave a new proof there. But both this proof and \textsc{Smith}'s rely on a normal form arrived at by \emph{arithmetic} methods. It is, however, considerably simpler than \textsc{Weierstrass}'s, since in forming it one may use not only substitutions whose \NFolio{F41}{32}coefficients are independent of the parameter of the pencil, but also substitutions whose coefficients are polynomials in that parameter and whose determinant is a nonzero constant.

In the introduction to his paper \textsc{Stickelberger} points to the gap still to be filled here in these words: “In applying Mr. \textsc{Weierstrass}'s analysis we convinced ourselves by an indirect procedure that the difficulty mentioned above can indeed be removed in all cases by the substitution he specifies, and despite repeated efforts we have not managed to replace this procedure by a direct one, for instance by establishing a determinant identity.” Such an identity does in fact exist, and \textsc{Kronecker} discovered it as early as 1870 (\textsc{Crelle}'s Journal vol. 72 p. 153). But it escaped him that it provides everything needed to remove the difficulty just mentioned. \textsc{Kronecker} always thought he could overcome it by subjecting the form to a completely general transformation with nothing but undetermined coefficients. (Cf., for example, Monatsberichte 1874 p. 38.) But he did not manage to show that such a transformation invariably achieves the intended result even for pencils of quadratic forms. He discussed this point repeatedly, in person and in writing, with \textsc{Stickelberger} and me, and his efforts to rebut our objections finally led him to the beautiful discovery of the linear relations that hold among the minors of a symmetric system (Sitzungsberichte 1882).

\Head{\SecMark{F41-s1}{§ 1}§ 1.}
Let there be given a system with arbitrarily many rows and columns, whose elements \(a_{\alpha\beta}\) are integers, or polynomials in one or more variables with arbitrary constant coefficients, or integral quantities of some field. Accordingly, let \(p\) be a prime number, a linear or irreducible function, or an actual or ideal prime divisor in the field under consideration. Suppose the greatest common divisor of all \(\varrho\)\textsuperscript{th}-order determinants \(D_\varrho\) of the system \(a_{\alpha\beta}\) contains \(p\) to the power \(\delta_\varrho\). Since \(p\) is a prime divisor, there is then at least one \(D_\varrho\) divisible by exactly the \(\delta_\varrho\)\textsuperscript{th} power of \(p\). For short, I call such a determinant a \emph{regular} \(D_\varrho\) (with respect to \(p\)). If we write out one or more rows of the system \(a_{\alpha\beta}\) more than once, the collection of all \(D_\varrho\) stays unchanged, since the additional \(D_\varrho\) all vanish identically, and the same happens if we also \NFolio{F41}{33}repeat some columns in the enlarged system. Since \(\delta_\varrho \geq \delta_{\varrho-1}\), I set
\[\delta_\varrho - \delta_{\varrho-1} = \varepsilon_\varrho\tag{1.}\]
and, following \textsc{Weierstrass}, call the quantities \(p^{\varepsilon_\varrho}\) the elementary divisors or the \emph{elementary invariants} of the system \(a_{\alpha\beta}\). I will now prove the following three theorems about them, assuming that \(r\) is no greater than the rank of the system \(a_{\alpha\beta}\).

I. Every regular \(r\)\textsuperscript{th}-order determinant contains a regular \((r-1)\)\textsuperscript{th}-order determinant as a minor.

II. Every regular \((r-1)\)\textsuperscript{th}-order determinant is contained as a minor in a regular \(r\)\textsuperscript{th}-order determinant.

III. We always have
\[\varepsilon_{r-1} \leq \varepsilon_r, \quad \delta_r - 2\delta_{r-1} + \delta_{r-2} \geq 0. \tag{2.}\]

Since all the elements \(a_{\alpha\beta}\) contain the factor \(p\) to the power \(\delta_1 = \varepsilon_1\), all determinants of order two contain it to at least the power \(2\delta_1\), and hence \(\delta_2 \geq 2\delta_1\) or \(\varepsilon_1 \leq \varepsilon_2\). I now assume that for a given value \(r\) it has already been proved that in \emph{every} system \(a_{\alpha\beta}\) we have\FA{q-F41-1-3}
\[\varepsilon_1 \leq \varepsilon_2 \leq \ldots \leq \varepsilon_{r-1},\tag{3.}\]
and I will show that the three theorems above hold for this value of \(r\). The third theorem then establishes them in general. Let
\[M = |a_{\mu\nu}| \qquad (\mu = \mu_1, \ldots \mu_r; \; \nu = \nu_1, \ldots \nu_r)\]
be any nonzero \(r\)\textsuperscript{th}-order determinant of the system. Suppose the greatest common divisor of all \(\varrho\)\textsuperscript{th}-order minors of \(M\) contains the factor \(p\) to the power \(\delta'_\varrho\), so that \(M\) itself contains it to the power \(\delta'_r\). Let \(T\) be an \((r-2)\)\textsuperscript{th}-order minor of \(M\) that contains the factor \(p\) to exactly the power \(\delta'_{r-2}\). Then \(MT = PS - QR\), where \(P\), \(Q\), \(R\), and \(S\) are \((r-1)\)\textsuperscript{th}-order minors of \(M\) and therefore contain the factor \(p\) to at least the power \(\delta'_{r-1}\). Thus \(\delta'_r + \delta'_{r-2} \geq 2\delta'_{r-1}\), and since by hypothesis the conditions \Go{en-q-F41-1-3}{(3.)} hold for every system,\FA{q-F41-1-4}
\[\delta'_1 - \delta'_0 \leq \delta'_2 - \delta'_1 \leq \ldots \leq \delta'_{r-1} - \delta'_{r-2} \leq \delta'_r - \delta'_{r-1}. \tag{4.}\]

Let also
\[L = |a_{\varkappa\lambda}| \qquad (\varkappa = \varkappa_1, \ldots \varkappa_{r-1}; \; \lambda = \lambda_1, \ldots \lambda_{r-1})\]
be any \((r-1)\)\textsuperscript{th}-order determinant of the system, and let
\[L_{\mu\nu} = |a_{\xi\eta}| \qquad (\xi = \varkappa_1, \ldots \varkappa_{r-1}, \mu; \; \eta = \lambda_1, \ldots \lambda_{r-1}, \nu)\]
\NFolio{F41}{34}be the \(r\)\textsuperscript{th}-order determinant formed from \(L\) by adjoining the row and column containing the element \(a_{\mu\nu}\). Then \textsc{Kronecker} has shown that the identity
\[|L_{\mu\nu} - La_{\mu\nu}| = 0 \qquad (\mu = \mu_1, \ldots \mu_r; \; \nu = \nu_1 \ldots \nu_r)\tag{5.}\]
holds. Since this identity is the basis of the following proof, I will give another derivation of it.

In the Phil. Mag. for 1851, \textsc{Sylvester} states a theorem on determinants for which I gave a proof in \textsc{Crelle}'s Journ. vol. 86 (p. 54). By this theorem, in any system \(a_{\alpha\beta}\) we have
\[|L_{\mu\nu}| = L^{r-1} \begin{vmatrix} a_{\varkappa\lambda} & a_{\varkappa\nu} \\ a_{\mu\lambda} & a_{\mu\nu} \end{vmatrix},\]
where the second factor on the right denotes, in readily understood notation, a \((2r-1)\)\textsuperscript{th}-order determinant. If we replace the quantities \(a_{\mu\nu}\) by \(0\) in these determinants, \(L_{\mu\nu}\) becomes \(L_{\mu\nu} - La_{\mu\nu}\), and hence
\[|L_{\mu\nu} - La_{\mu\nu}| = L^{r-1} \begin{vmatrix} a_{\varkappa\lambda} & a_{\varkappa\nu} \\ a_{\mu\lambda} & 0 \end{vmatrix} = 0,\]
because all the elements that the last \(r\) rows and last \(r\) columns of this \((2r-1)\)\textsuperscript{th}-order determinant have in common vanish.

Expanding this equation in powers of \(L\) gives\FA{q-F41-1-6}
\[L^r M = L^{r-1} M_1 + L^{r-2} M_2 + \ldots + M_r. \tag{6.}\]

Here \(M_\varrho\) is a \(\varrho\)\textsuperscript{th}-degree polynomial in the quantities \(L_{\mu\nu}\), and its coefficients are \((r-\varrho)\)\textsuperscript{th}-order minors of \(M\). Thus if \(L\) contains the factor \(p\) to the power \(\delta\) and the greatest common divisor of the determinants \(L_{\mu\nu}\) contains it to the power \(\delta'\), then \(L^{r-\varrho} M_\varrho\) contains it to at least the power
\[(r-\varrho)\delta + \varrho\delta' + \delta'_{r-\varrho} = \tau_\varrho \qquad (\varrho = 0, 1, \ldots r).\]
Now since by \Go{en-q-F41-1-4}{(4.)}
\[\tau_{\varrho+1} - \tau_\varrho = (\delta' - \delta) - (\delta'_{r-\varrho} - \delta'_{r-\varrho-1}) \geq (\delta' - \delta) - (\delta'_r - \delta'_{r-1}),\]
we must have\FA{q-F41-1-7}
\[\delta' - \delta \leq \delta'_r - \delta'_{r-1}.\tag{7.}\]
For if \(\delta' - \delta > \delta'_r - \delta'_{r-1}\), then \(\tau_{\varrho+1} > \tau_\varrho\) and in particular \(\tau_1 > \tau\). But the left side of equation \Go{en-q-F41-1-6}{(6.)} contains the factor \(p\) to exactly the power \(\tau\), so not every term on the right can contain it to a higher power. This gives the following theorem, which is the basis for all that follows:

\NFolio{F41}{35}IV. The product \(D_r D_{r-1}\) of two determinants of \(r\)\textsuperscript{th} and \((r-1)\)\textsuperscript{th} order in a system is divisible by the product of the greatest common divisor of all \((r-1)\)\textsuperscript{th}-order subdeterminants of \(D_r\) and the greatest common divisor of all \(r\)\textsuperscript{th}-order superdeterminants of \(D_{r-1}\).

More generally, if \(r < s\) and \(t \leq s - r\), the product \(D_r D_s\) of two determinants of \(r\)\textsuperscript{th} and \(s\)\textsuperscript{th} order in a system is divisible by the product of the greatest common divisor of all \((s-t)\)\textsuperscript{th}-order subdeterminants of \(D_s\) and the greatest common divisor of all \((r+t)\)\textsuperscript{th}-order superdeterminants of \(D_r\).

The second part of this theorem follows easily from the first.

Now I choose for \(L\) and \(M\) regular \((r-1)\)\textsuperscript{th}-order and \(r\)\textsuperscript{th}-order determinants of the system. Then \(\delta = \delta_{r-1}\) and \(\delta'_r = \delta_r\), so by \Go{en-q-F41-1-7}{(7.)}
\[\delta' + \delta'_{r-1} \leq \delta_r + \delta_{r-1}.\]
But since \(p\) occurs to the power \(\delta_r\) in the greatest common divisor of all \(D_r\), and to the power \(\delta'\) in the greatest common divisor of some \(D_r\), we have
\[\delta' \geq \delta_r, \delta'_{r-1} \geq \delta_{r-1}.\]
It follows from these three inequalities that
\[\delta' = \delta_r, \delta'_{r-1} = \delta_{r-1},\tag{8.}\]
and this proves the first two theorems for the value of \(r\) under consideration and for every smaller one. By I., then, \(\delta'_{r-2} = \delta_{r-2}\), and hence by the last inequality in \Go{en-q-F41-1-4}{(4.)}
\[\delta_{r-1} - \delta_{r-2} \leq \delta_r - \delta_{r-1}.\]
This argument thus gives all three of the theorems above at one stroke. From I. and II. we have also the following consequence:

V. If \(R\) and \(T\) are two regular determinants of \(\varrho\)\textsuperscript{th} and \(\tau\)\textsuperscript{th} order in a system, if \(R\) is a subdeterminant of \(T\), and if \(\sigma\) is a number between \(\varrho\) and \(\tau\), then there is a regular \(\sigma\)\textsuperscript{th}-order determinant \(S\) that is a subdeterminant of \(T\) and a superdeterminant of \(R\).

Since \(R\) contains the factor \(p\) to no higher power than any \(\varrho\)\textsuperscript{th}-order minor of the whole system, it is still a regular minor if we consider only the system of elements of \(T\) instead of the system of all the elements. By II. there is thus a \(\sigma\)\textsuperscript{th}-order minor \(S\) of \(T\) that contains \(R\) and is regular with respect to \(T\), that is, it contains the factor \(p\) to the same power \(\delta'_\sigma\) as the greatest common divisor \NFolio{F41}{36}of all \(\sigma\)\textsuperscript{th}-order minors of \(T\). But by I., since \(T\) is regular, \(\delta'_\sigma = \delta_\sigma\), so \(S\) is a regular determinant of the whole system that contains \(R\) and is contained in \(T\).

\Head{\SecMark{F41-s2}{§ 2}§ 2.}
In a system of integral quantities \(a_{\alpha\beta}\), let \(A_1 = a_{11}\) be a regular determinant of order one. By II. we can then find a regular determinant of order two containing \(a_{11}\). Let one such determinant be \(A_2 = a_{11} a_{22} - a_{12} a_{21}\). Then there is a regular determinant of order three containing \(A_2\), say \(A_3 = \sum \pm a_{11} a_{22} a_{33}\). If \(r\) is the rank of the system, then by suitably arranging the rows and columns we arrive in this way at a sequence of regular determinants\FA{q-F41-2-1}
\[A_1, A_2, \ldots A_r, \tag{1.}\]
in which \(A_\varrho = \sum \pm a_{11} \ldots a_{\varrho\varrho}\) is contained in \(A_{\varrho+1}\). We could also start from an arbitrary regular determinant \(A_r\) and use I. to find the regular determinants \(A_{r-1}, \ldots A_1\), or finally use V. to complete any sequence \Go{en-q-F41-2-1}{(1.)} that is still incomplete.

If the given system is \emph{symmetric}, so that \(a_{\alpha\beta} = a_{\beta\alpha}\), I call a minor whose diagonal elements all belong to the diagonal of the given system, and which is therefore itself symmetric, a principal minor. If none of the principal elements \(a_{\alpha\alpha}\) is regular, let \(a_{\alpha\beta}\) be a regular element. Then the principal minor of order two \(A_2 = a_{\alpha\alpha} a_{\beta\beta} - a_{\alpha\beta}^2\) contains the factor \(p\) to exactly the power \(2\delta_1\), and so \(\delta_2 \leq 2\delta_1\). Since on the other hand \(\delta_2 \geq 2\delta_1\), we have \(\delta_2 = 2\delta_1\), and the determinant \(A_2\) is regular.

More generally, suppose that the \((\varrho-1)\)\textsuperscript{th}-order principal minor
\[A_{\varrho-1} = \sum \pm a_{11} \ldots a_{\varrho-1,\varrho-1}\]
is regular, but that none of the \(\varrho\)\textsuperscript{th}-order principal minors
\[A_{\alpha\alpha} = \sum \pm a_{11} \ldots a_{\varrho-1,\varrho-1} a_{\alpha\alpha}\]
containing \(A_{\varrho-1}\) is regular. Then by II. there is a regular determinant \(A_{\alpha\beta} = \sum \pm a_{11} \ldots a_{\varrho-1,\varrho-1} a_{\alpha\beta}\). If now
\[A_{\varrho+1} = \sum \pm a_{11} \ldots a_{\varrho-1,\varrho-1} a_{\alpha\alpha} a_{\beta\beta},\]
then
\[A_{\varrho-1} A_{\varrho+1} = A_{\alpha\alpha} A_{\beta\beta} - A_{\alpha\beta}^2.\]
Since \(A_{\alpha\beta}\) contains the factor \(p\) to exactly the power \(\delta_\varrho\), while \(A_{\alpha\alpha}\) and \(A_{\beta\beta}\) contain it to higher powers, if \(A_{\varrho+1}\) contains it to the power \(\delta'_{\varrho+1}\), then
\[\delta_{\varrho-1} + \delta'_{\varrho+1} = 2\delta_\varrho\]
\NFolio{F41}{37}and consequently, by III., \(\delta_{\varrho+1} \geq \delta'_{\varrho+1}\). But since \(p\) occurs to the power \(\delta_{\varrho+1}\) in the greatest common divisor of all \(D_{\varrho+1}\) and \(A_{\varrho+1}\) is a particular \(D_{\varrho+1}\), we have \(\delta_{\varrho+1} \leq \delta'_{\varrho+1}\) and hence \(\delta_{\varrho+1} = \delta'_{\varrho+1}\) and \(\varepsilon_{\varrho+1} = \varepsilon_\varrho\). Thus \(A_{\varrho+1}\) is a regular determinant. So by suitably arranging the rows and arranging the columns to match, leaving the system symmetric, we can form a sequence \Go{en-q-F41-2-1}{(1.)} of principal minors with the following property:

If \(A_\varrho = \sum \pm a_{11} \ldots a_{\varrho-1,\varrho-1} a_{\varrho\varrho}\) is not regular, then not only are \(A_{\varrho-1}\) and \(A_{\varrho+1}\) regular, but so is
\[B_\varrho = \sum \pm a_{11} \ldots a_{\varrho-1,\varrho-1} a_{\varrho,\varrho+1},\]
whereas \(C_\varrho = \sum \pm a_{11} \ldots a_{\varrho-1,\varrho-1} a_{\varrho+1,\varrho+1}\) is not, and \(\varepsilon_\varrho = \varepsilon_{\varrho+1}\). Moreover, \(A_r\) is always regular.

The last assertion was proved above for the case in which \(A_{r-1}\) is not regular. But if \(A_{r-1}\) is regular and \(A_{\alpha\beta} = \sum \pm a_{11} \ldots a_{r-1,r-1} a_{\alpha\beta}\), then \(A_{\alpha\alpha} A_{\beta\beta} = A_{\alpha\beta}^2\). Now if none of the principal minors \(A_{\alpha\alpha}\) were regular, there would by II. be a regular determinant \(A_{\alpha\beta}\), and the right side of that equation would contain \(p\) to the power \(2\delta_r\), the left to a higher power. These considerations give the following theorem:

VI. A symmetric determinant contains, if \(\varepsilon_{\varrho+1} > \varepsilon_\varrho\), a regular principal minor of order \(\varrho\), and in particular, if \(r\) is its rank, a regular principal minor of order \(r\).

If in the quadratic form \(\sum a_{\alpha\beta} x_\alpha x_\beta\) we replace \(x_{\varrho+1}\) by the variable \(x'_{\varrho+1} = x_{\varrho+1} - x_\varrho\), leaving the other variables unchanged, then \(A_1,\penalty300  \ldots A_{\varrho-1},\penalty300  A_{\varrho+1},\penalty300  \ldots A_r\) stay unchanged, while the transformed determinant is given by
\[A'_\varrho = A_\varrho + 2B_\varrho + C_\varrho\]
and so becomes regular. A few such simple transformations give an equivalent form for which all the determinants \Go{en-q-F41-2-1}{(1.)} are regular.

To make this clear I add the following remarks: With the same notation as above, let \(A_{\varrho-1}\) and \(A_{\varrho+1}\) be regular determinants. There are now only three determinants of order \(\varrho\) that contain \(A_{\varrho-1}\) and are contained in \(A_{\varrho+1}\), namely \(A_\varrho\), \(B_\varrho\), and \(C_\varrho\), and the relation among them is
\[A_{\varrho-1} A_{\varrho+1} = A_\varrho C_\varrho - B_\varrho^2.\]
By V. one of them must be regular. If \(A_\varrho\) is not regular, then \(\varepsilon_{\varrho+1} = \varepsilon_\varrho\) or \(\varepsilon_{\varrho+1} > \varepsilon_\varrho\), according as \(B_\varrho\) is regular or not. If \(C_\varrho\) is regular, the substitution \(x'_\varrho = x_{\varrho+1}\), \(x'_{\varrho+1} = -x_\varrho\) \NFolio{F41}{38}makes \(A'_\varrho = C_\varrho\) regular and leaves \(A_1,\penalty300  \ldots A_{\varrho-1},\penalty300  A_{\varrho+1},\penalty300  \ldots A_r\) unchanged. But if \(A_\varrho\) and \(C_\varrho\) are both nonregular, then \(B_\varrho\) is certainly regular, so \(\varepsilon_\varrho = \varepsilon_{\varrho+1}\), and if we set \(x'_{\varrho+1} = x_{\varrho+1} - x_\varrho\), then \(A'_\varrho = A_\varrho + 2B_\varrho + C_\varrho\) becomes regular.

There is, however, an exception here when the quantities \(a_{\alpha\beta}\) are integral quantities of a field and \(p = 2\) or is a prime divisor of 2. Suppose the number 2 contains this divisor to the power \(\zeta\), and the greatest common divisor of all principal minors and twice the nonprincipal minors of \(\varrho\)\textsuperscript{th} order contains it to the power \(\delta_\varrho + \zeta_\varrho\). The numbers \(\zeta_\varrho\) so defined stay unchanged if we transform the quadratic form by a substitution whose coefficients are integral quantities and whose determinant is a unit (or at least relatively prime to 2). We always have \(\zeta_\varrho \leq \zeta\). If \(\zeta_\varrho > 0\), then by the argument above \(\zeta_{\varrho-1} = \zeta_{\varrho+1} = 0\) and \(\varepsilon_{\varrho+1} = \varepsilon_\varrho\). For the absolute domain of rationality, H. \textsc{Stephen Smith} (On the Orders and Genera of Quadratic Forms containing more than three Indeterminates, Proceedings of the royal society of London tom. XVI p. 198) and \textsc{Minkowski} (Mémoire sur la théorie des formes quadratiques à coefficients entiers \textup{[Memoir on the Theory of Quadratic Forms with Integer Coefficients]}, Mém. prés. tom. XXIX p. 31) proved these theorems using a normal form.

Similar considerations apply to alternating systems, in which \(a_{\alpha\beta} = -a_{\beta\alpha}\) and \(a_{\alpha\alpha} = 0\). Since the principal minors of odd order all vanish identically, we have \(\varepsilon_{2\varrho-1} = \varepsilon_{2\varrho}\), and we can form a sequence of regular principal minors of even order \(A_2,\penalty300  A_4,\penalty300  \ldots A_{2r}\) in which \(A_{2\varrho} = \sum \pm a_{11} \ldots a_{2\varrho,2\varrho}\) is contained in \(A_{2\varrho+2}\).

\Head{\SecMark{F41-s3}{§ 3}§ 3.}
We derived the results so far from the fundamental formula \Go{en-q-F41-1-7}{(7.)} \Go{en-F41-s1}{§ 1} by taking \(L\) and \(M\) to be regular determinants. We get further results by choosing only one of these determinants to be regular.

First let \(L\) be regular, so that \(\delta = \delta_{r-1}\). Since \(\delta' \geq \delta_r\), we have \(\varepsilon_r = \delta_r - \delta_{r-1} \leq \delta' - \delta \leq \delta'_r - \delta'_{r-1}\). If \(\delta'_r = \delta_r\), then by I. \(\varepsilon_r = \delta'_r - \delta'_{r-1}\).

Second let \(M\) be regular, so that \(\delta'_r = \delta_r\). Now \(\delta'_{r-1} \geq \delta_{r-1}\) (indeed, by Theorem I., which we will not use here, we always have \(\delta'_{r-1} = \delta_{r-1}\)), and consequently \(\varepsilon_r = \delta_r - \delta_{r-1} \geq \delta'_r - \delta'_{r-1} \geq \delta' - \delta\). If \(p\) occurs to the power \(\delta^{(r)}\) in all \(r\)\textsuperscript{th}-order determinants of the system \(a_{\alpha\beta}\) that contain \(L\), then \(\delta^{(r)} \leq \delta'\), and all the more \(\delta^{(r)} - \delta \leq \varepsilon_r\). If \(\delta = \delta_{r-1}\), then by II. \(\delta^{(r)} - \delta = \varepsilon_r\). This gives the following two theorems of \textsc{Smith}:

\NFolio{F41}{39}VII. If we divide a nonzero \(r\)\textsuperscript{th}-order determinant \(M\) of a system by the greatest common divisor of its \((r-1)\)\textsuperscript{th}-order minors, the quotient contains the factor \(p\) to at least the power \(\varepsilon_r\) and, if \(M\) is regular, to exactly that power.

VIII. If we divide the greatest common divisor of all \(r\)\textsuperscript{th}-order determinants that contain a given nonzero \((r-1)\)\textsuperscript{th}-order determinant \(L\) by \(L\), the numerator of the reduced quotient contains the factor \(p\) to at most the power \(\varepsilon_r\) and, if \(L\) is regular, to exactly that power.

For another application of formula \Go{en-q-F41-1-7}{(7.)} \Go{en-F41-s1}{§ 1}, consider two systems of integral quantities
\[a_{\alpha\beta},\quad b_{\alpha\beta} \qquad (\alpha, \beta = 1, 2, \ldots n)\]
and the system composed from them
\[c_{\alpha\beta} = a_{\alpha 1} b_{1\beta} + a_{\alpha 2} b_{2\beta} + \ldots + a_{\alpha n} b_{n\beta}.\]
Let the greatest common divisor of all \(\varrho\)\textsuperscript{th}-order determinants of the system \(b_{\alpha\beta}(c_{\alpha\beta})\) contain the prime divisor \(p\) to the power \(\beta_\varrho(\gamma_\varrho)\). Let
\[|b_{\varkappa\lambda}| \qquad (\varkappa = \varkappa_1, \ldots \varkappa_{r-1};\ \lambda = \lambda_1, \ldots \lambda_{r-1})\]
be a regular \((r-1)\)\textsuperscript{th}-order determinant of the system \(b_{\alpha\beta}\) and
\[|c_{\mu\nu}| \qquad (\mu = \mu_1, \ldots \mu_r;\ \nu = \nu_1, \ldots \nu_r)\]
a regular \(r\)\textsuperscript{th}-order determinant of the system \(c_{\alpha\beta}\). By I. the greatest common divisor of its \((r-1)\)\textsuperscript{th}-order minors then contains the factor \(p\) to exactly the power \(\gamma_{r-1}\). Applying formula \Go{en-q-F41-1-7}{(7.)} \Go{en-F41-s1}{§ 1} to the system
\[\begin{array}{cc} b_{\varkappa\lambda} & b_{\varkappa\nu} \\ c_{\mu\lambda} & c_{\mu\nu}\end{array}\]
of \(2r-1\) rows and columns, we get
\[\delta' - \beta_{r-1} \leq \gamma_r - \gamma_{r-1}.\]

Here \(\delta'\) is the power to which \(p\) occurs in the greatest common divisor of the determinants
\[\begin{vmatrix} b_{\varkappa_1,\lambda_1} & \ldots & b_{\varkappa_1,\lambda_{r-1}} & b_{\varkappa_1,\nu} \\ \dots & \dots & \dots & \dots \\ b_{\varkappa_{r-1},\lambda_1} & \ldots & b_{\varkappa_{r-1},\lambda_{r-1}} & b_{\varkappa_{r-1},\nu} \\ c_{\mu,\lambda_1} & \ldots & c_{\mu,\lambda_{r-1}} & c_{\mu\nu} \end{vmatrix}.\]

But this determinant is a linear combination of all \(r\)\textsuperscript{th}-order determinants \NFolio{F41}{40}of the system
\[\begin{array}{cccc} b_{1,\lambda_1} & \ldots & b_{1,\lambda_{r-1}} & b_{1,\nu} \\ \dots & \dots & \dots & \dots \\ b_{n,\lambda_1} & \ldots & b_{n,\lambda_{r-1}} & b_{n\nu}\end{array}\]
and so contains \(p\) to at least the power \(\beta_r\). Thus \(\beta_r \leq \delta'\) and consequently
\[\beta_r - \beta_{r-1} \leq \gamma_r - \gamma_{r-1}. \tag{1.}\]

This gives the following theorem, fundamental to this whole theory:

IX. The \(r\)\textsuperscript{th} elementary divisor of a system composed of two or more systems is divisible by the \(r\)\textsuperscript{th} elementary divisor of each of them.

\Head{\SecMark{F41-s4}{§ 4}§ 4.}
For a system of integral elements \(a_{\alpha\beta}\), let \(p\), \(\delta_\varrho\), and \(\varepsilon_\varrho\) have the same meanings as in \Go{en-F41-s1}{§ 1}. Let
\[\begin{gathered} \begin{aligned} P &= |a_{\varkappa\lambda}|, & Q &= |a_{\varkappa\nu}|, \\ R &= |a_{\mu\lambda}|, & S &= |a_{\mu\nu}| \end{aligned} \\ (\varkappa = \varkappa_1, \ldots \varkappa_r;\ \lambda = \lambda_1, \ldots \lambda_r;\ \mu = \mu_1, \ldots \mu_r;\ \nu = \nu_1 \ldots \nu_r)\end{gathered}\]
be four \(r\)\textsuperscript{th}-order determinants of the system. (Some of the indices \(\nu_1, \ldots \nu_r\) may coincide with some of the indices \(\lambda_1, \ldots \lambda_r\).) Then by \textsc{Sylvester}'s theorem
\[|P_{\mu\nu}| = P^{r-1} \begin{vmatrix} a_{\varkappa\lambda} & a_{\varkappa\nu} \\ a_{\mu\lambda} & a_{\mu\nu} \end{vmatrix},\]
where
\[P_{\mu\nu} = |a_{\xi\eta}| \qquad (\xi = \varkappa_1, \ldots \varkappa_r, \mu;\ \eta = \lambda_1 \ldots \lambda_r, \nu).\]
Consequently, as in \Go{en-F41-s1}{§ 1},
\[|P_{\mu\nu} - P a_{\mu\nu}| = P^{r-1} \begin{vmatrix} a_{\varkappa\lambda} & a_{\varkappa\nu} \\ a_{\mu\lambda} & 0 \end{vmatrix},\]
and so
\[|P a_{\mu\nu} - P_{\mu\nu}| = P^{r-1} QR. \tag{1.}\]

Expanding the determinant in powers of \(P\) gives an equation of the form\FA{q-F41-4-2}
\[(PS - QR)\, P^{r-1} = S_1 P^{r-1} + S_2 P^{r-2} + \ldots + S_r. \tag{2.}\]

Here \(S_\varrho\) is a sum of products of \((r-\varrho)\)\textsuperscript{th}-order determinants of the system \(S\) and \(\varrho\)\textsuperscript{th}-order determinants formed from the quantities \(P_{\mu\nu}\). But by \textsc{Sylvester}'s theorem each of the latter is equal to an \((r+\varrho)\)\textsuperscript{th}-order determinant of the whole system \NFolio{F41}{41}multiplied by \(P^{\varrho-1}\). Thus \(S_\varrho P^{r-\varrho}\) contains the factor \(p\) to at least the power
\[\delta_{r-\varrho} + \delta_{r+\varrho} + (r-1)\,\delta = \tau_\varrho,\]
if \(P\) contains it to the power \(\delta\). Since by III.
\[\tau_{\varrho+1} - \tau_\varrho = (\delta_{r+\varrho+1} - \delta_{r+\varrho}) - (\delta_{r-\varrho} - \delta_{r-\varrho-1}) \geq 0,\]
\(p\) occurs in every term on the right side of equation \Go{en-q-F41-4-2}{(2.)} to at least the power
\[\tau_1 = \delta_{r-1} + \delta_{r+1} + (r-1)\,\delta,\]
so \(PS - QR\) \emph{contains} \emph{the factor} \(p\) \emph{to at least the power} \(\delta_{r-1} + \delta_{r+1}\). Of course this result has content only if \(\delta_{r-1} + \delta_{r+1} > 2\delta_r\). If \(r\) is the rank of the system, then, as I have shown before (\textsc{Crelle}'s Journal vol. 82, p. 240), \(PS - QR\) vanishes identically.

In the formula just described we can cancel the factor \(P^{r-1}\) and arrive, after a slight generalization, at the following theorem on determinants:

X. If \(\varrho \leq r \leq s \leq n\), if \(D_\varrho\) runs through all \(\varrho\)\textsuperscript{th}-order determinants of the system
\[a_{\varkappa\lambda} \qquad (\varkappa = 1, \ldots r;\ \lambda = 1, \ldots s),\]
and if \(D'_\varrho\) is the \((n-\varrho)\)\textsuperscript{th}-order minor complementary to \(D_\varrho\) in the \(n\)\textsuperscript{th}-order determinant
\[\begin{vmatrix} a_{\varkappa\lambda} & a_{\varkappa\nu} \\ a_{\mu\lambda} & a_{\mu\nu} \end{vmatrix} \qquad \left(\begin{array}{ll} \varkappa = 1, \ldots r; & \mu = r+1, \ldots n \\ \lambda = 1, \ldots s; & \nu = s+1, \ldots n \end{array}\right),\]
then
\[\sideset{}{_0^r}\sum\limits_{\varrho} \sum\limits_{D_\varrho} (-1)^\varrho D_\varrho D'_\varrho = \begin{vmatrix} 0 & a_{\varkappa\nu} \\ a_{\mu\lambda} & a_{\mu\nu} \end{vmatrix}.\]

Two determinants
\[D_\varrho = |a_{\alpha\beta}| \qquad (\alpha = \alpha_1, \ldots \alpha_\varrho;\ \beta = \beta_1, \ldots \beta_\varrho)\]
and
\[D'_\varrho = |a_{\gamma\delta}| \qquad (\gamma = \alpha_{\varrho+1}, \ldots \alpha_n;\ \delta = \beta_{\varrho+1}, \ldots \beta_n)\]
are called complementary if \(\alpha_1,\penalty300  \ldots \alpha_\varrho,\penalty300  \alpha_{\varrho+1},\penalty300  \ldots \alpha_n\) and \(\beta_1,\penalty300  \ldots \beta_\varrho,\penalty300  \beta_{\varrho+1},\penalty300  \ldots \beta_n\) are two permutations of the indices \(1,\penalty300  2,\penalty300  \ldots n\) that are either both even or both odd. For the \(D_\varrho\) occurring above, \(\alpha_1, \ldots \alpha_\varrho\) are any \(\varrho\) of the numbers \(1, \ldots r\), and \(\beta_1, \ldots \beta_\varrho\) are any \(\varrho\) of the numbers \(1, \ldots s\). In particular, \(D_0 = 1\) and \(D'_0\) is the whole \(n\)\textsuperscript{th}-order determinant.

To prove this formula, let \(S\) be the system \(a_{\varkappa\lambda}\) of \(r\) rows and \(s\) columns, and \(A\) the whole system of \(n\) rows \NFolio{F41}{42}and \(n\) columns. On deleting the first row and the first column, let the systems \(A\) and \(S\) become \(B\) and \(T\). Let \(E_\varrho\) run through the \(\varrho\)\textsuperscript{th}-order determinants of the system \(T\), and let \(E'_\varrho\) be the minor of \(|B|\) that is complementary to \(E_\varrho\). Then
\[\begin{aligned} \frac{\partial}{\partial a_{11}} \sum (-1)^\varrho D_\varrho D'_\varrho &= \sum (-1)^\varrho \frac{\partial D_\varrho}{\partial a_{11}} D'_\varrho + \sum (-1)^\varrho D_\varrho \frac{\partial D'_\varrho}{\partial a_{11}} \\ &= \sum (-1)^\varrho E_{\varrho-1} E'_{\varrho-1} + \sum (-1)^\varrho E_\varrho E'_\varrho. \end{aligned}\]
If we replace the summation index \(\varrho\) by \(\varrho+1\) in the first sum, it becomes the negative of the second. Thus we see that \(\sum (-1)^\varrho D_\varrho D'_\varrho\) is independent of all the elements of the system \(S\). If we set them all equal to zero, all the \(D_\varrho\) except \(D_0\) vanish, and the term \(D_0 D'_0\) becomes the right side of the equation to be proved.

\Head{\SecMark{F41-s5}{§ 5}§ 5.}
The \emph{arithmetic} proofs that \textsc{Smith} and I myself gave earlier for the theorems developed here can also be considerably simplified. I will confine myself to the case where the elements of the systems under consideration are rational integers.

Let \(A\) be the system of the \(n^2\) elements \(a_{\alpha\beta}\), \(B\) that of the elements \(b_{\alpha\beta}\), and \(C = AB\) the system of elements composed from them,
\[c_{\alpha\beta} = a_{\alpha 1} b_{1\beta} + a_{\alpha 2} b_{2\beta} + \ldots + a_{\alpha n} b_{n\beta},\]
and let \(d_\varrho [d'_\varrho]\) be the greatest common divisor of all \(\varrho\)\textsuperscript{th}-order determinants of \(A[C]\). If \(P\) and \(Q\) are two systems of \(n^2\) integers each whose determinants equal \(\pm 1\), the elementary divisors \(e'_\varrho = d'_\varrho : d'_{\varrho-1}\) of \(C\) are the same as those of
\[D = PC = (PAQ)(Q^{-1}B) = GH.\]
Now we can choose \(P\) and \(Q\) so that in the system \(G = PAQ\) we have
\[g_{\alpha\beta} = 0 (\alpha \gtrless \beta) \text{ and } g_{\alpha\alpha} = e_\alpha = d_\alpha : d_{\alpha-1},\]
where the last quantity is the \(\alpha\)\textsuperscript{th} elementary divisor of \(A\). Thus \(e_\varrho\) is divisible by \(e_{\varrho-1}\), and if the rank of \(A\) is \(r < n\), then \(e_{r+1} = \ldots = e_n = 0\). Let \(D'_\varrho\) be a \(\varrho\)\textsuperscript{th}-order determinant of the system \(D\), formed from the elements in rows \(\alpha,\penalty300  \beta,\penalty300  \ldots \vartheta\). If \(\alpha < \beta < \ldots < \vartheta\), then \(\alpha \geq 1, \beta \geq 2 \ldots \vartheta \geq \varrho\). So \(e_\alpha\) is divisible by \(e_1\), \(e_\beta\) by \(e_2\), \(\ldots\) and \(e_\vartheta\) by \(e_\varrho\). Since in the system \(D\) the elements \(d_{\alpha\beta} = e_\alpha h_{\alpha\beta}\) of row \(\alpha\) are all divisible by \(e_\alpha\), the elements of the first row of the determinant \(D'_\varrho\) are divisible by \(e_1\), those of the second by \(e_2\), \(\ldots\), and those of the \(\varrho\)\textsuperscript{th} \NFolio{F41}{43}by \(e_\varrho\). Dividing out these factors divides \(D'_\varrho\) by \(e_1 e_2 \ldots e_\varrho = d_\varrho\) and reduces it to a \(\varrho\)\textsuperscript{th}-order determinant \(D_\varrho\) with integer elements. Since the greatest common divisor of all \(D'_\varrho\) is \(d'_\varrho\), that of all \(D_\varrho\) is \(d'_\varrho : d_\varrho\). But the \((\varrho-1)\)\textsuperscript{th}-order minors corresponding to the elements of the \emph{last} row of a determinant \(D_\varrho\) are reduced determinants \(D_{\varrho-1}\) and are therefore all divisible by \(d'_{\varrho-1} : d_{\varrho-1}\). Thus each determinant \(D_\varrho\), and therefore also their greatest common divisor \(d'_\varrho : d_\varrho\), is divisible by \(d'_{\varrho-1} : d_{\varrho-1}\), and hence \(d'_\varrho : d'_{\varrho-1} = e'_\varrho\) is divisible by \(d_\varrho : d_{\varrho-1} = e_\varrho\).

Mr. \textsc{Hensel}, to whom I had communicated my \emph{algebraic} proofs, has found other \emph{arithmetic} derivations of Theorem IX just developed, as well as of all the other theorems stated above. Because of its particular simplicity, I will briefly give here his derivation of Theorem IV, on which all my deductions rest. Using the notation of \Go{en-F41-s1}{§ 1}, let \(L\) be the system of the \((r-1)^2\) elements \(a_{\varkappa\lambda}\), \(M\) that of the \(r^2\) elements \(a_{\mu\nu}\), \(P\) that of the \((r-1)r\) elements \(a_{\varkappa\nu}\), and \(Q\) that of the \(r(r-1)\) elements \(a_{\mu\lambda}\). In the system of \((2r-1)^2\) elements
\[\begin{array}{cc} L & P \\ Q & M \end{array} = \begin{array}{cc} a_{\varkappa\lambda} & a_{\varkappa\nu} \\ a_{\mu\lambda} & a_{\mu\nu},\end{array}\]
as in \Go{en-F41-s1}{§ 1}, I denote by \(L_{\mu\nu}\) the \(r\)\textsuperscript{th}-order superdeterminants of the \((r-1)\)\textsuperscript{th}-order determinant \(|L| = \pm l_{r-1}\) and by \(l_r\) their greatest common divisor. If we interchange any two of the last \(r\) rows of this system, and add to the elements of one of these rows the corresponding elements of another row or subtract them, then repeated use of such elementary transformations gives a new system
\[\begin{array}{cc} L & P \\ Q' & M'. \end{array}\]

The superdeterminants \(L'_{\mu\nu}\) of \(L\) in this system are linear combinations with integer coefficients of the \(L_{\mu\nu}\), and conversely, so \(l_r\) has the same value for both systems. Likewise the absolute value \(m_r\) of the \(r\)\textsuperscript{th}-order determinant \(|M|\) and the greatest common divisor \(m_{r-1}\) of its \((r-1)\)\textsuperscript{th}-order minors stay unchanged in passing from \(M\) to \(M'\). But since \(Q\) consists of \(r\) rows and only \(r-1\) columns, we can use the transformation above to make all the elements of one row of \(Q'\), say the last, vanish. For example, we can do this by reducing the system \(Q\) to triangular form (cf. \textsc{Dirichlet}, \NFolio{F41}{44}Zahlentheorie 2nd ed. p. 444; 3rd ed. p. 486). Each determinant \(L'_{\mu\nu}\) for which \(\mu = \mu_r\) then splits into the product of \(l_{r-1}\) and an element of the last row of \(M'\). So if the greatest common divisor of these \(r\) elements is \(k\), the greatest common divisor of those \(r\) determinants \(L'_{\mu\nu}\) is \(k l_{r-1}\), and therefore \(k l_{r-1}\) is divisible by \(l_r\). But if we expand the determinant \(|M'|\) in the elements of the last row, we see that \(m_r\) is divisible by \(k m_{r-1}\). Consequently, since \(k l_{r-1}\) is divisible by \(l_r\) and \(m_r\) is divisible by \(k m_{r-1}\), \(l_{r-1} m_r\) must also be divisible by \(l_r m_{r-1}\).

\UnitStart{F42}{1}{1894b. The Law of Inertia of Quadratic Forms}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1894, pp.~241–256}
\NFolio{F42}{241}\ChapTitle{On the Law of Inertia of Quadratic Forms}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
If two quadratic forms with real coefficients are considered equivalent when each can be transformed into the other by a real linear substitution, then every class includes forms that contain only the squares of the variables, and in all these forms the number of positive coefficients is the same, and so is the number of negative ones. The difference of these numbers I call the signature, their sum the rank of the class and also of every individual form of the class. The rank \(r\) of a quadratic form is equal to the rank of its determinant, and is therefore determined by the condition that the determinants of order \((r+1)\) formed from the system of its coefficients all vanish, but those of order \(r\) do not all vanish. The signature \(s\) of the form
\[\sideset{}{_1^n}\sum\limits_{\alpha,\beta} a_{\alpha\beta} x_\alpha x_\beta\tag{1.}\]
is equal to the difference between the number of permanences of sign and the number of changes of sign in the sequence of the \(r+1\) quantities\FA{q-F42-0-2}
\[A_0 = 1, A_1 = a_{11}, A_2 = a_{11} a_{22} - a_{12}^2, \ldots A_r = \sum \pm a_{11} \ldots a_{rr}. \tag{2.}\]
This presupposes, however, that none of these determinants vanishes. If this condition is not satisfied, one usually tries first whether it might not perhaps be satisfied when the variables are arranged differently. But there are cases where some of those expressions are zero in every arrangement, for example when the principal elements \(a_{11},\penalty300  a_{22},\penalty300  \ldots a_{nn}\) all vanish. Then one can calculate the signature by passing to an equivalent form through a transformation, and it is easy to show that in every class there are forms that satisfy the above condition.

But in this case it is more convenient to compute the signature using a rule found by Mr. \textsc{Gundelfinger}. (\textsc{Hesse}, Analytische Geometrie des Raumes \textup{[Analytic Geometry of Space]}, 3rd ed. p. 460; \textsc{Crelle}'s Journal vol. 91, p. 235).

\NFolio{F42}{242}We can always arrange the variables so that no two successive quantities \Go{en-q-F42-0-2}{(2.)} vanish and \(A_r\) is nonzero. If then \(A_\varrho = 0\), the quantities \(A_{\varrho-1}\) and \(A_{\varrho+1}\) have opposite signs, and the signature \(s\) is the difference between the number of permanences of sign and the number of changes of sign in the sequence \Go{en-q-F42-0-2}{(2.)}, whether we count the vanishing determinants as positive or negative. (For ternary forms this rule is already found in \textsc{Gauss}, Disqu. arithm. § 271). If, following \textsc{Kronecker}, we take \(\operatorname{sign}(a)\) to mean the value \(+1\) or \(-1\) or \(0\), according as \(a\) is positive, negative, or zero, then we have\FA{q-F42-0-3}
\[s = \sideset{}{_1^r}\sum\limits_{\varrho} \operatorname{sign}(A_{\varrho-1} A_\varrho). \tag{3.}\]
The route I took in my paper \emph{\Go{en-F10}{Über das \textsc{Pfaff}'sche Problem}} (\textsc{Crelle}'s Journal, vol. 82; \Go{en-F10-s5}{§ 5}) to find analogous properties of alternating systems leads to this result in a particularly simple way.

The signs of the quantities \Go{en-q-F42-0-2}{(2.)} still let us compute the signature when in one or more places \emph{two} successive quantities vanish, though not by formula \Go{en-q-F42-0-3}{(3.)}; but in general they no longer suffice when \emph{three} successive quantities are zero. There are, however, special kinds of quadratic forms for which the signature can be found in this way even if arbitrarily many of the quantities \Go{en-q-F42-0-2}{(2.)} are zero. This is true in particular for forms whose coefficients \(a_{\alpha\beta}\) depend only on the sum of the indices \(\alpha+\beta\), and for those whose coefficients arise when a variable is eliminated from two algebraic equations by \textsc{Bézout}'s method. Studying these forms lets us derive, from determinant identities alone and without using \textsc{Sturm}'s original procedure, the theorems that \textsc{Kronecker} found about \textsc{Sturm} functions by comparing that procedure with the results of the theory of quadratic forms.

\Head{\SecMark{F42-s1}{§ 1}§ 1.}
In the Philosophical Magazine for 1851 (p. 297), \textsc{Sylvester} states without proof a remarkable theorem on determinants, which he describes as one of the most prolific in results of any with which I am acquainted. Since it is the basis for the whole investigation that follows, I will put the proof I gave in vol. 86 of \textsc{Crelle}'s \NFolio{F42}{243}Journal (p. 54) into a form closely connected with the theory developed here. If
\[\varphi = \sideset{}{_1^n}\sum\limits_{\alpha,\beta} a_{\alpha\beta} x_\alpha y_\beta\tag{1.}\]
is a bilinear form in two sets of \(n\) variables each, \(x_1, \ldots x_n\), \(y_1 \ldots y_n\), and we set
\[\xi_\beta = \frac{\partial \varphi}{\partial y_\beta} = \sum\limits_{\alpha} a_{\alpha\beta} x_\alpha, \eta_\alpha = \frac{\partial \varphi}{\partial x_\alpha} = \sum\limits_{\beta} a_{\alpha\beta} y_\beta\tag{2.}\]
and
\[\psi = \begin{vmatrix} a_{11} & \ldots & a_{1r} & \eta_1 \\ \dots & \dots & \dots & \dots \\ a_{r1} & \ldots & a_{rr} & \eta_r \\ \xi_1 & \ldots & \xi_r & \varphi \end{vmatrix} = \sum B_{\alpha\beta} x_\alpha y_\beta, \tag{3.}\]
then\FA{q-F42-1-4}
\[B_{\alpha\beta} = \begin{vmatrix} a_{11} & \ldots & a_{1r} & a_{1\beta} \\ \dots & \dots & \dots & \dots \\ a_{r1} & \ldots & a_{rr} & a_{r\beta} \\ a_{\alpha 1} & \ldots & a_{\alpha r} & a_{\alpha\beta} \end{vmatrix}. \tag{4.}\]
Thus if either of the two indices \(\alpha\) or \(\beta \leq r\), then \(B_{\alpha\beta} = 0\). Thus \(\psi\) depends only on the variables \(x_{r+1}, \ldots x_n\) and \(y_{r+1}, \ldots y_n\), and vanishes identically if all the \((r+1)\)\textsuperscript{th}-order determinants formed from the coefficients of \(\varphi\) are zero. If
\[A_r = \sum \pm a_{11} \ldots a_{rr}\tag{5.}\]
is nonzero, then \(\xi_1 \ldots \xi_r,\penalty300  x_{r+1},\penalty300  \ldots x_n\) are \(n\) independent linear functions of \(x_1, \ldots x_n\). If we set
\[\chi = - \begin{vmatrix} a_{11} & \ldots & a_{1r} & \eta_1 \\ \dots & \dots & \dots & \dots \\ a_{r1} & \ldots & a_{rr} & \eta_r \\ \xi_1 & \ldots & \xi_r & 0 \end{vmatrix}, \tag{6.}\]
then\FA{q-F42-1-7}
\[A_r \varphi = \chi + \psi,\tag{7.}\]
so \(\varphi\), regarded as a function of \(\xi_1,\penalty300  \ldots \xi_r,\penalty300  x_{r+1},\penalty300  \ldots x_n\) and \(\eta_1,\penalty300  \ldots \eta_r,\penalty300  y_{r+1},\penalty300  \ldots y_n\), is \emph{decomposable} into a sum of two bilinear forms, one of which, \(\chi\), depends only on \(\xi_1, \ldots \xi_r\) and \(\eta_1, \ldots \eta_r\), while the other, \(\psi\), depends only on \(x_{r+1}, \ldots x_n\) and \(y_{r+1}, \ldots y_n\). The determinant of this form is consequently equal to the product of the determinants of \(\chi\) and \(\psi\).

\NFolio{F42}{244}But since \(\chi\) is the adjoint form of \(\sideset{}{_1^r}\sum\limits_{\alpha,\beta} a_{\alpha\beta} x_\alpha y_\beta\), its determinant equals \(A_r^{r-1}\). The determinant of \(\psi\) is
\[\sum \pm B_{r+1,r+1} \ldots B_{nn}.\]
But when we regard \(\chi + \psi\) as a function of \(x_1, \ldots x_n\), the product of the substitution determinants \(A_r A_r\) comes in as an additional factor in the determinant just calculated. This gives \textsc{Sylvester}'s theorem on determinants
\[\sum \pm B_{r+1,r+1} \ldots B_{nn} = A_r^{n-r-1} \sum \pm a_{11} \ldots a_{nn}. \tag{8.}\]
This formula holds in full generality, since it has been proved for all values of the coefficients \(a_{\alpha\beta}\) for which \(A_r\) is nonzero.

If the \((r+1)\)\textsuperscript{th}-order determinants \(B_{\alpha\beta}\) all vanish but \(A_r\) is nonzero, then \(\varphi = A_r^{-1} \chi\) is a bilinear form in \(r+r\) independent variables \(\xi_1, \ldots \xi_r\) and \(\eta_1 \ldots \eta_r\), and consequently all \((r+1)\)\textsuperscript{th}-order minors formed from the coefficients \(a_{\alpha\beta}\) vanish. This theorem of \textsc{Kronecker}'s (\textsc{Crelle}'s Journal, vol. 72, p. 152) is thus contained in \textsc{Sylvester}'s theorem on determinants and can also be derived from it as follows. If we replace the last element of determinant \Go{en-q-F42-1-4}{(4.)} by \(0\), it becomes \(B_{\alpha\beta} - A_r a_{\alpha\beta}\). If, then, \(\alpha\beta \ldots \vartheta\) are any \(s\) of the indices \(1,\penalty300  2,\penalty300  \ldots n\), and likewise \(\varkappa\lambda \ldots \tau\), we have
\[\sum \pm (B_{\alpha\varkappa} - A_r a_{\alpha\varkappa}) \ldots (B_{\vartheta\tau} - A_r a_{\vartheta\tau}) = A_r^{s-1} \begin{vmatrix} a_{11} & \ldots & a_{1r} & a_{1\varkappa} & \ldots & a_{1\tau} \\ \dots & \dots & \dots & & & \\ a_{r1} & \ldots & a_{rr} & a_{r\varkappa} & \ldots & a_{r\tau} \\ a_{\alpha 1} & \ldots & a_{\alpha r} & 0 & \ldots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\vartheta 1} & \ldots & a_{\vartheta r} & 0 & \ldots & 0 \end{vmatrix},\]
which therefore vanishes identically if \(s > r\). Thus if \(A_r\) is nonzero and all the determinants \(B_{\alpha\beta} = 0\), then all \(s\)\textsuperscript{th}-order determinants of the system \(a_{\alpha\beta}\) vanish. If \(s = r\), then the identity
\[\sum \pm (A_r a_{\alpha\varkappa} - B_{\alpha\varkappa}) \ldots (A_r a_{\vartheta\tau} - B_{\vartheta\tau}) = A_r^{r-1} \left(\sum \pm a_{\alpha 1} \ldots a_{\vartheta r}\right) \left(\sum \pm a_{1\varkappa} \ldots a_{r\tau}\right)\tag{9.}\]
holds, and so, under the same hypothesis,\FA{q-F42-1-10}
\[\left(\sum \pm a_{11} \ldots a_{rr}\right) \left(\sum \pm a_{\alpha\varkappa} \ldots a_{\vartheta\tau}\right) = \left(\sum \pm a_{\alpha 1} \ldots a_{\vartheta r}\right) \left(\sum \pm a_{1\varkappa} \ldots a_{r\tau}\right), \tag{10.}\]
as I proved by a different route in vol. 82 of \textsc{Crelle}'s Journal (p. 240, 1).

An important consequence of formula \Go{en-q-F42-1-7}{(7.)} holds in the case where \(a_{\alpha\beta} = a_{\beta\alpha}\) and
\[\varphi = \sum a_{\alpha\beta} x_\alpha x_\beta\]
\NFolio{F42}{245}is a quadratic form in \(x_1, \ldots x_n\). If \(A_r\) is nonzero, then
\[\xi_1, \ldots \xi_r, x_{r+1}, \ldots x_n\]
are independent variables, and since \(\chi\) depends only on \(\xi_1, \ldots \xi_r\) and \(\psi\) only on \(x_{r+1}, \ldots x_n\), we can transform \(\varphi\) into a sum of squares by transforming each of the two functions \(\chi\) and \(\psi\) separately. Thus the signature and rank of \(\varphi\) are the sums of the signatures and of the ranks of \(\chi\) and \(\psi\). But if the determinant of a quadratic form \(A_r^{-1}\chi\) in \(r\) variables is nonzero, the form has the same signature as its reciprocal form. For if a substitution with nonvanishing determinant transforms it into a sum of \(r\) squares \(\sum c_\varrho y_\varrho^2\), the transposed substitution transforms \(\sum \frac{1}{c_\varrho} y_\varrho^2\) into the reciprocal form. This gives the following theorem:

The signature (rank) of the quadratic form
\[\varphi = \sum\limits_{\alpha, \beta}{}_{1}^{n} a_{\alpha\beta} x_\alpha x_\beta,\]
on setting
\[A_r = \sum \pm a_{11} \ldots a_{rr}, B_{\alpha\beta} = \sum \pm a_{11} \ldots a_{rr} a_{\alpha\beta},\]
is, if \(A_r\) is nonzero, equal to the sum of the signatures (ranks) of the two quadratic forms
\[\sum\limits_{\alpha, \beta}{}_{1}^{r} a_{\alpha\beta} x_\alpha x_\beta \text{ and } \frac{1}{A_r} \sum\limits_{\alpha, \beta}{}_{r+1}^{n} B_{\alpha\beta} x_\alpha x_\beta,\]
of which the first comes from the form \(\varphi\) by setting \(x_{r+1}, \ldots x_n\) equal to zero, and the second by setting \(\frac{\partial \varphi}{\partial x_1}, \ldots \frac{\partial \varphi}{\partial x_r}\) equal to zero.

\Head{\SecMark{F42-s2}{§ 2}§ 2.}
The following considerations lead to Mr. \textsc{Gundelfinger}'s theorem mentioned in the introduction.

1. If in a symmetric system the \(r\)\textsuperscript{th}-order principal minor
\[A_r = \sum \pm a_{11} \ldots a_{rr}\]
is nonzero, but all the \((r + 1)\)\textsuperscript{th}-order principal minors
\[\sum \pm a_{11} \ldots a_{rr} a_{\alpha\alpha} \qquad (\alpha = r + 1, \ldots n)\]
\NFolio{F42}{246}and \((r + 2)\)\textsuperscript{th}-order principal minors
\[\sum \pm a_{11} \ldots a_{rr} a_{\alpha\alpha} a_{\beta\beta} \qquad (\alpha, \beta = r + 1, \ldots n)\]
vanish, then all \((r + 1)\)\textsuperscript{th}-order minors vanish.

I call a minor a principal minor if its diagonal elements (principal elements) all belong to the diagonal of the given system. If \(B_{\alpha\beta}\) is the determinant \Go{en-q-F42-1-4}{(4.)} \Go{en-F42-s1}{§ 1}, then \(B_{\alpha\beta} = B_{\beta\alpha}\), and by a familiar theorem on adjoint systems, or by \textsc{Sylvester}'s theorem,\FA{q-F42-2-1}
\[B_{\alpha\alpha} B_{\beta\beta} - B_{\alpha\beta}^2 = A_r \sum \pm a_{11} \ldots a_{rr} a_{\alpha\alpha} a_{\beta\beta}, \tag{1.}\]
so this expression is zero, and since \(B_{\alpha\alpha} = 0\), we also have \(B_{\alpha\beta} = 0\). Thus by \textsc{Kronecker}'s theorem all \((r + 1)\)\textsuperscript{th}-order minors of the system \(a_{\alpha\beta}\) vanish.

2. If in a symmetric system all \(r\)\textsuperscript{th}- and \((r + 1)\)\textsuperscript{th}-order principal minors vanish, then all minors of \(r\)\textsuperscript{th} and higher order vanish.

If \(r = 1\), then by hypothesis \(a_{\alpha\alpha} = 0\) and \(a_{\alpha\alpha} a_{\beta\beta} - a_{\alpha\beta}^2 = 0\), so \(a_{\alpha\beta} = 0\) as well. Suppose, then, that the theorem has already been proved for a particular value of \(r\); I will show that in that case it also holds for \(r + 1\). So in the symmetric system under consideration, all the \((r + 1)\)\textsuperscript{th}- and \((r + 2)\)\textsuperscript{th}-order principal minors vanish. If, first, all the \(r\)\textsuperscript{th}-order principal minors vanish as well, then by the induction hypothesis all minors of \(r\)\textsuperscript{th} and higher order are zero. If, second, an \(r\)\textsuperscript{th}-order principal minor, say \(A_r\), is nonzero, then by Theorem 1. all \((r + 1)\)\textsuperscript{th}-order minors vanish, and consequently so do all those of higher order.

3. If \(r\) is the rank of a symmetric system, there is a nonvanishing principal minor of order \(r\) in it.

By hypothesis all \((r + 1)\)\textsuperscript{th}-order principal minors vanish. So if all the \(r\)\textsuperscript{th}-order principal minors vanished as well, by 2. all the \(r\)\textsuperscript{th}-order minors would be zero. But then the rank of the system would be less than \(r\).

I derived this theorem in a different way in vol. 82 of \textsc{Crelle}'s Journal (p. 242) [cf. formula \Go{en-q-F42-1-10}{(10.)} \Go{en-F42-s1}{§ 1} above]. Mr. \textsc{Gundelfinger} gives a third proof in \textsc{Crelle}'s Journal vol. 91, p. 229.

\NFolio{F42}{247}4. The variables of any quadratic form \(\sum a_{\alpha\beta} x_\alpha x_\beta\) of rank \(r\) can always be labeled \(x_1,\penalty300  x_2,\penalty300  \ldots x_n\) in such an order that no two successive quantities\FA{q-F42-2-2}
\[A_0 = 1, A_1 = a_{11}, A_2 = a_{11} a_{22} - a_{12}^2, \ldots A_r = \sum \pm a_{11} \ldots a_{rr}\tag{2.}\]
vanish and \(A_r\) is nonzero.

If the \(n\) elements \(a_{\alpha\alpha}\) do not all vanish, choose the first variable so that \(a_{11}\) is nonzero. If the minors \(a_{11} a_{\alpha\alpha} - a_{1\alpha}^2\) do not all vanish, choose the second variable so that \(A_2\) is nonzero, and so on. If in this way we reach the nonzero determinant \(A_\varrho = \sum \pm a_{11} \ldots a_{\varrho\varrho}\) but all the minors
\[\sum \pm a_{11} \ldots a_{\varrho\varrho} a_{\alpha\alpha} \qquad (\alpha = \varrho + 1, \ldots n)\]
are zero, then, if \(\varrho < r\), by 1. not all the minors
\[\sum \pm a_{11} \ldots a_{\varrho\varrho} a_{\alpha\alpha} a_{\beta\beta} \qquad (\alpha, \beta = \varrho + 1, \ldots n)\]
can vanish. Thus we can choose \(x_{\varrho+1}\) and \(x_{\varrho+2}\) so that \(A_{\varrho+1} = 0\) but \(A_{\varrho+2}\) is nonzero. If this rule gives \(A_{r-1} = 0\), then \(A_r\) will be nonzero. But even if \(A_{r-1}\) is nonzero, we cannot have \(\sum \pm a_{11} \ldots a_{r-1, r-1} a_{\alpha\alpha} = 0\) for all the minors. For since \(r\) is the rank of the form, all the \((r + 1)\)\textsuperscript{th}-order minors satisfy
\[\sum \pm a_{11} \ldots a_{r-1, r-1} a_{\alpha\alpha} a_{\beta\beta} = 0,\]
and consequently by 1. all the \(r\)\textsuperscript{th}-order minors would have to vanish, so that the rank of the system would be less than \(r\). But we can also start from an arbitrary nonvanishing principal minor \(A_r\), which always exists by 3., look for a nonvanishing principal minor \(A_{r-1}\) in it, and so on. If we then reach a principal minor \(A_{\varrho+1}\) all of whose \(\varrho\)\textsuperscript{th}-order principal minors are zero, then since \(A_{\varrho+1}\) is nonzero, not all of its \(\varrho\)\textsuperscript{th}-order minors can vanish. If, for example, the cofactor \(B_\varrho\) of \(a_{\varrho, \varrho+1}\) is nonzero, and we denote the cofactor of \(a_{\varrho\varrho}\) by \(C_\varrho\), then by the formula \(A_{\varrho+1} A_{\varrho-1} = A_\varrho C_\varrho - B_\varrho^2 = - B_\varrho^2\) the determinant \(A_{\varrho-1}\) is nonzero.

Finally, we can also start from an arbitrary nonvanishing principal minor \(A_s\) \((0 < s < r)\) and find, for that minor,
\[A_{s+1}, A_{s+2}, \ldots A_r \text{ and } A_{s-1}, A_{s-2} \ldots A_1\]
so as to meet the required conditions.

\NFolio{F42}{248}\Head{\SecMark{F42-s3}{§ 3}§ 3.}
Let the \(n\) variables of a quadratic form of rank \(r\)
\[\xi = \sum\limits_{\alpha, \beta}{}_{1}^{n} a_{\alpha\beta} x_\alpha x_\beta\]
be labeled \(x_1,\penalty300  x_2,\penalty300  \ldots x_n\) in such an order that no two successive ones of the \(r + 1\) quantities (2) \Go{en-F42-s2}{§ 2} vanish and \(A_r\) is nonzero. The order need not have been determined by the procedure given in the preceding section. (In that procedure, \(A_{\varrho+1} = 0\) only if all the determinants
\[\sum \pm a_{11} \ldots a_{\varrho\varrho} a_{\alpha\alpha} \qquad (\alpha = \varrho + 1, \ldots n)\]
vanish. But this condition need not hold here.) If we set
\[B_\varrho = \begin{vmatrix} a_{11} & \ldots & a_{1, \varrho-1} & a_{1, \varrho+1} \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1, 1} & \ldots & a_{\varrho-1, \varrho-1} & a_{\varrho-1, \varrho+1} \\ a_{\varrho 1} & \ldots & a_{\varrho, \varrho-1} & a_{\varrho, \varrho+1} \end{vmatrix}, \quad C_\varrho = \begin{vmatrix} a_{11} & \ldots & a_{1, \varrho-1} & a_{1, \varrho+1} \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1, 1} & \ldots & a_{\varrho-1, \varrho-1} & a_{\varrho-1, \varrho+1} \\ a_{\varrho+1, 1} & \ldots & a_{\varrho+1, \varrho-1} & a_{\varrho+1, \varrho+1} \end{vmatrix}\]
(\(B_1 = a_{12}, C_1 = a_{22}\)), then by formula \Go{en-q-F42-2-1}{(1.)} \Go{en-F42-s2}{§ 2}\FA{q-F42-3-1}
\[A_{\varrho-1} A_{\varrho+1} = A_\varrho C_\varrho - B_\varrho^2. \tag{1.}\]

Now if \(A_\varrho = 0\), then by hypothesis \(A_{\varrho-1}\) and \(A_{\varrho+1}\), and hence also \(B_\varrho\), are nonzero, so \(A_{\varrho-1}\) and \(A_{\varrho+1}\) have opposite signs. If we set
\[\xi_\alpha = \frac{1}{2} \frac{\partial \xi}{\partial x_\alpha} = \sum\limits_{\beta} a_{\alpha\beta} x_\beta\]
and
\[\eta^{(\varrho)} = \begin{vmatrix} a_{11} & \ldots & a_{1\varrho} & \xi_1 \\ \dots & \dots & \dots & \dots \\ a_{\varrho 1} & \ldots & a_{\varrho\varrho} & \xi_\varrho \\ \xi_1 & \ldots & \xi_\varrho & \xi \end{vmatrix}, \quad \zeta^{(\varrho)} = - \begin{vmatrix} a_{11} & \ldots & a_{1\varrho} & \xi_1 \\ \dots & \dots & \dots & \dots \\ a_{\varrho 1} & \ldots & a_{\varrho\varrho} & \xi_\varrho \\ \xi_1 & \ldots & \xi_\varrho & 0 \end{vmatrix},\]
then, as shown in \Go{en-F42-s1}{§ 1}, \(\eta^{(\varrho)} = \sum B_{\alpha\beta} x_\alpha x_\beta\) is a quadratic form that depends only on the variables \(x_{\varrho+1}, \ldots x_n\), and if \(r\) is the rank of \(\xi\), the form \(\eta^{(r)}\) vanishes identically because its coefficients are \((r + 1)\)\textsuperscript{th}-order minors of the system \(a_{\alpha\beta}\). Moreover,\FA{q-F42-3-2}
\[A_\varrho \xi = \zeta^{(\varrho)} + \eta^{(\varrho)}\tag{2.}\]
and consequently\FA{q-F42-3-3}
\[\xi = \eta^{(0)} = \frac{\zeta^{(r)}}{A_r}. \tag{3.}\]

\NFolio{F42}{249}Finally, if we set \(y_1 = \xi_1, y_{r+1} = 0\) and
\[y_\varrho = \begin{vmatrix} a_{11} & \ldots & a_{1,\varrho-1} & \xi_1 \\ \dots & \dots & \dots & \dots \\ a_{\varrho 1} & \ldots & a_{\varrho,\varrho-1} & \xi_\varrho \end{vmatrix},\]
then by the theorem on determinants \Go{en-q-F42-2-1}{(1.)} \Go{en-F42-s2}{§ 2} we have
\[A_{\varrho-1}\eta^{(\varrho)} = A_\varrho \eta^{(\varrho-1)} - y_\varrho^2\]
or
\[\frac{\eta^{(\varrho-1)}}{A_{\varrho-1}} - \frac{\eta^{(\varrho)}}{A_\varrho} = \frac{\zeta^{(\varrho)}}{A_\varrho} - \frac{\zeta^{(\varrho-1)}}{A_{\varrho-1}} = \frac{y_\varrho^2}{A_{\varrho-1}A_\varrho}. \tag{4.}\]

Thus if \(A_0,\penalty300  A_1,\penalty300  \ldots A_r\) are nonzero, then by \Go{en-q-F42-3-3}{(3.)}\FA{q-F42-3-5}
\[\xi = \sideset{}{_1^r}\sum\limits_{\varrho} \frac{y_\varrho^2}{A_{\varrho-1}A_\varrho}. \tag{5.}\]

This familiar transformation of \textsc{Gauss} and \textsc{Jacobi} gives the formula\FA{q-F42-3-6}
\[s = \sideset{}{_1^r}\sum\limits_{\varrho} \operatorname{sign}(A_{\varrho-1}A_\varrho)\tag{6.}\]
for the signature of the form \(\xi\).

To keep the formulas just developed usable when \(A_\varrho = 0\), I rewrite them as follows. If we set
\[z_\varrho = \begin{vmatrix} a_{11} & \ldots & a_{1,\varrho-1} & \xi_1 \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1,1} & \ldots & a_{\varrho-1,\varrho-1} & \xi_{\varrho-1} \\ a_{\varrho+1,1} & \ldots & a_{\varrho+1,\varrho-1} & \xi_{\varrho+1}\end{vmatrix}\]
(\(z_1 = \xi_2\)), we have
\[A_{\varrho-1}y_{\varrho+1} = A_\varrho z_\varrho - B_\varrho y_\varrho,\]
and hence
\[A_{\varrho-1}^2 y_{\varrho+1}^2 = A_\varrho^2 z_\varrho^2 - 2A_\varrho B_\varrho z_\varrho y_\varrho + (A_\varrho C_\varrho - A_{\varrho-1}A_{\varrho+1})y_\varrho^2,\]
or\FA{q-F42-3-7}
\[\frac{\eta^{(\varrho-1)}}{A_{\varrho-1}} - \frac{\eta^{(\varrho+1)}}{A_{\varrho+1}} = \frac{y_\varrho^2}{A_{\varrho-1}A_\varrho} + \frac{y_{\varrho+1}^2}{A_\varrho A_{\varrho+1}} = \frac{A_\varrho z_\varrho^2 - 2B_\varrho z_\varrho y_\varrho + C_\varrho y_\varrho^2}{A_{\varrho-1}^2 A_{\varrho+1}}. \tag{7.}\]

Using this relation we can introduce the variable \(z_\varrho\) in place of \(y_{\varrho+1}\) in formula \Go{en-q-F42-3-5}{(5.)}. If then \(A_\varrho = 0\), by hypothesis \(A_{\varrho-1}\) and \(A_{\varrho+1}\) are nonzero. That quadratic form in \(y_\varrho\) and \(z_\varrho\),
\[\frac{y_\varrho}{A_{\varrho-1}^2 A_{\varrho+1}}(-2B_\varrho z_\varrho + C_\varrho y_\varrho),\]
\NFolio{F42}{250}thus becomes a product of two real linear forms and consequently has signature \(0\). Likewise, for the sum of the two terms in formula \Go{en-q-F42-3-6}{(6.)} we have
\[\operatorname{sign}(A_{\varrho-1}A_\varrho) + \operatorname{sign}(A_\varrho A_{\varrho+1}) = 0,\]
whether we count \(A_\varrho\) as positive, negative, or zero.

We can also carry out the above transformation using \textsc{Sylvester}'s theorem on determinants. It gives directly
\[A_{\varrho-1}^2 \eta^{(\varrho+1)} = \begin{vmatrix} A_\varrho & B_\varrho & y_\varrho \\ B_\varrho & C_\varrho & z_\varrho \\ y_\varrho & z_\varrho & \eta^{(\varrho-1)} \end{vmatrix},\]
and hence, by equation \Go{en-q-F42-3-1}{(1.)}, formula \Go{en-q-F42-3-7}{(7.)}.

For completeness I add the following remark. Since \(A_r\) is nonzero, \(\xi_1, \ldots \xi_r\) are \(r\) independent linear functions of \(x_1, \ldots x_n\). Now \(y_\varrho\) depends only on \(\xi_1, \ldots \xi_\varrho\), and the coefficient of \(\xi_\varrho\) is \(A_{\varrho-1}\), while \(z_\varrho\) depends only on \(\xi_1, \ldots \xi_{\varrho+1}\), and the coefficient of \(\xi_{\varrho+1}\) is \(A_{\varrho-1}\). Thus the \(r\) new variables introduced in place of \(\xi_1, \ldots \xi_r\) are independent linear combinations of these \(r\) variables.

The result just obtained, incidentally, is entirely analogous to the rule that a real orthogonal substitution leads to. Such a substitution can always transform the quadratic form \(\xi\) into \(c_1 y_1^2 + \ldots + c_r y_r^2\). The \(r\) coefficients \(c_1, \ldots c_r\) (distinct or equal) are the \(r\) nonvanishing roots of the characteristic equation
\[|xe_{\alpha\beta} - a_{\alpha\beta}| = 0 \qquad (\alpha, \beta = 1, 2, \ldots n),\]
where \(e_{\alpha\beta} = 0\) or \(1\) according as \(\alpha\) and \(\beta\) are distinct or equal. Since the roots of this equation
\[a_0 x^n - a_1 x^{n-1} + a_2 x^{n-2} \ldots + (-1)^r a_r x^{n-r} = 0\]
are all real, by \textsc{Harriot}'s rule no two successive coefficients
\[a_0, a_1, a_2, \ldots a_r\]
can vanish, and if \(a_\varrho = 0\), then \(a_{\varrho-1}\) and \(a_{\varrho+1}\) have opposite signs. Thus
\[s = \sideset{}{_1^r}\sum\limits_{\varrho} \operatorname{sign}(a_{\varrho-1}a_\varrho)\tag{8.}\]
is the difference between the number of positive roots and the number of negative roots of the characteristic equation, and hence equals the signature of the form \(\xi\).

\NFolio{F42}{251}As an application of the rule developed above, I compute the signature of a quadratic form in which \(a_{\alpha\beta} = 0\) if \(\alpha + \beta \leq n\). Its determinant
\[A = A_n = (-1)^{\frac{n(n-1)}{2}} a_{1,n}a_{2,n-1} \ldots a_{n,1},\]
on the other hand, is assumed to be nonzero.

If \(n = 2m\) is even, then
\[A = (-1)^m a_{1,n}^2 a_{2,n-1}^2 \ldots a_{m,m+1}^2.\]

I then consider the sequence of determinants
\[\begin{aligned} &A_0 = 1, A_1 = a_{m,m} = 0, A_2 = \sum \pm a_{m,m}a_{m+1,m+1} = -a_{m,m+1}^2, \\ &A_3 = \sum \pm a_{m-1,m-1}a_{m,m}a_{m+1,m+1} = 0, A_4 = \sum \pm a_{m-1,m-1} \ldots a_{m+2,m+2} \\ &\qquad\qquad = a_{m,m+1}^2 a_{m-1,m+2}^2, \text{ and so on}.\end{aligned}\]

These quantities have the signs
\[+1, 0, -1, 0, +1, 0, \ldots 0, (-1)^m,\]
and so the signature of the form is \(s = 0\).

But if \(n = 2m - 1\) is odd, then
\[A = (-1)^{m-1} a_{m,m}a_{m-1,m+1}^2 \ldots a_{1,n}^2.\]

I then consider the sequence of determinants
\[\begin{aligned} &A_0 = 1, A_1 = a_{m,m}, A_2 = \sum \pm a_{m-1,m-1}a_{m,m} = 0, \\ &A_3 = \sum \pm a_{m-1,m-1}a_{m,m}a_{m+1,m+1} = -a_{m,m}a_{m-1,m+1}^2, \\ &A_4 = \sum \pm a_{m-2,m-2} \ldots a_{m+1,m+1} = 0, \\ &A_5 = \sum \pm a_{m-2,m-2} \ldots a_{m+2,m+2} = +a_{m,m}a_{m-1,m+1}^2 a_{m-2,m+2}^2, \text{ and so on}.\end{aligned}\]

If we denote the sign of \(a_{m,m}\) by \(\varepsilon\), these quantities have the signs
\[1, \varepsilon, 0, -\varepsilon, \ldots 0, (-1)^{m-1}\varepsilon,\]
and so the signature of the form is \(s = \varepsilon\), or\FA{q-F42-3-9}
\[s = (-1)^{\frac{n-1}{2}} \operatorname{sign}(A). \tag{9.}\]

\Head{\SecMark{F42-s4}{§ 4}§ 4.}
The method we have developed still applies when in the sequence of quantities \Go{en-q-F42-2-2}{(2.)} \Go{en-F42-s2}{§ 2} no more than \emph{two} successive terms vanish. Suppose \(A_{\varrho+1} = A_{\varrho+2} = 0\), but \(A_\varrho\) and \(A_{\varrho+3}\) are nonzero. If, then, treating \(\varrho\) as a fixed index, \NFolio{F42}{252}we set
\[B_{\alpha\beta} = \begin{vmatrix} a_{11} & \ldots & a_{1\varrho} & a_{1,\varrho+\beta} \\ \dots & \dots & \dots & \\ a_{\varrho 1} & \ldots & a_{\varrho\varrho} & a_{\varrho,\varrho+\beta} \\ a_{\varrho+\alpha,1} & \ldots & a_{\varrho+\alpha,\varrho} & a_{\varrho+\alpha,\varrho+\beta} \end{vmatrix}, z_\alpha = \begin{vmatrix} a_{11} & \ldots & a_{1\varrho} & \xi_1 \\ \dots & \dots & \dots & \\ a_{\varrho 1} & \ldots & a_{\varrho\varrho} & \xi_\varrho \\ a_{\varrho+\alpha,1} & \ldots & a_{\varrho+\alpha,\varrho} & \xi_{\varrho+\alpha} \end{vmatrix},\]
\textsc{Sylvester}'s theorem gives
\[A_\varrho^3 \eta^{(\varrho+3)} = \begin{vmatrix} B_{11} & B_{12} & B_{13} & z_1 \\ B_{21} & B_{22} & B_{23} & z_2 \\ B_{31} & B_{32} & B_{33} & z_3 \\ z_1 & z_2 & z_3 & \eta^{(\varrho)}\end{vmatrix}\]
and
\[A_\varrho^2 A_{\varrho+3} = \sum \pm B_{11}B_{22}B_{33},\]
and hence\FA{q-F42-4-1}
\[\frac{\eta^{(\varrho)}}{A_\varrho} - \frac{\eta^{(\varrho+3)}}{A_{\varrho+3}} = -\frac{1}{A_\varrho} \begin{vmatrix} B_{11} & B_{12} & B_{13} & z_1 \\ B_{21} & B_{22} & B_{23} & z_2 \\ B_{31} & B_{32} & B_{33} & z_3 \\ z_1 & z_2 & z_3 & 0 \end{vmatrix} : \begin{vmatrix} B_{11} & B_{12} & B_{13} \\ B_{21} & B_{22} & B_{23} \\ B_{31} & B_{32} & B_{33} \end{vmatrix}. \tag{1.}\]

This quadratic form thus takes the place of the three squares
\[\frac{y_{\varrho+1}^2}{A_\varrho A_{\varrho+1}} + \frac{y_{\varrho+2}^2}{A_{\varrho+1}A_{\varrho+2}} + \frac{y_{\varrho+3}^2}{A_{\varrho+2}A_{\varrho+3}}\]
in formula \Go{en-q-F42-3-5}{(5.)} \Go{en-F42-s3}{§ 3}, and the signature of this form is to replace the sum of the signs of the denominators of these three squares in formula \Go{en-q-F42-3-6}{(6.)} \Go{en-F42-s3}{§ 3}. But that form is the reciprocal of the form \(A_\varrho \sideset{}{_1^3}\sum\limits_{\alpha,\beta} B_{\alpha\beta}Z_\alpha Z_\beta\), and so we have to compute the signature of the ternary form \(\sum B_{\alpha\beta}Z_\alpha Z_\beta\). Now \(B_{11} = A_{\varrho+1} = 0\) and \(B_{11}B_{22} - B_{12}^2 = A_\varrho A_{\varrho+2} = 0\), so \(B_{12} = 0\); and \(\sum \pm B_{11}B_{22}B_{33} = A_\varrho^2 A_{\varrho+3}\), so
\[A_\varrho^2 A_{\varrho+3} = -B_{13}^2 B_{22},\]
and hence \(B_{13}\) and \(B_{22}\) are nonzero. By the rule given at the end of \Go{en-F42-s3}{§ 3}, the signature of the form thus equals \(\operatorname{sign}(B_{22}) = -\operatorname{sign}(A_{\varrho+3})\), and that of the form \(A_\varrho \sum B_{\alpha\beta}Z_\alpha Z_\beta\) or its reciprocal form \Go{en-q-F42-4-1}{(1.)} equals \(-\operatorname{sign}(A_\varrho A_{\varrho+3})\). Thus in computing the signature of the form \(\xi\) by formula \Go{en-q-F42-3-6}{(6.)} \Go{en-F42-s3}{§ 3}, if \(A_{\varrho+1} = A_{\varrho+2} = 0\) but \(A_\varrho\) and \(A_{\varrho+3}\) are nonzero, we must replace the sum of the three terms
\[\operatorname{sign}(A_\varrho A_{\varrho+1}) + \operatorname{sign}(A_{\varrho+1}A_{\varrho+2}) + \operatorname{sign}(A_{\varrho+2}A_{\varrho+3}), \tag{2.}\]
which vanish, by
\[-\operatorname{sign}(A_\varrho A_{\varrho+3}).\tag{2.*}\]
\NFolio{F42}{253}The signature therefore still depends on the quantities \Go{en-q-F42-2-2}{(2.)} \Go{en-F42-s2}{§ 2} alone if no more than two successive terms in their sequence are zero and \(A_r\) is nonzero.

But if three successive quantities vanish, those quantities alone do not determine the signature, as I will now show by an example. Let \(n = 4\) and
\[\xi = a_{22}x_2^2 + a_{33}x_3^2 + 2a_{23}x_2x_3 + 2a_{14}x_1x_4,\]
so that \(a_{11} = a_{12} = a_{13} = a_{24} = a_{34} = a_{44} = 0\), but suppose \(a_{14}\) is nonzero and \(a_{22}a_{33} - a_{23}^2 > 0\). Thus \(a_{22}\) is nonzero, but may be positive or negative. If we take the variables in the order \(x_2,\penalty300  x_3,\penalty300  x_1,\penalty300  x_4\), the four quantities to be computed are given in
\[1, \quad a_{22}, \quad a_{22}a_{33} - a_{23}^2, \quad 0, \quad -a_{14}^2(a_{22}a_{33} - a_{23}^2),\]
so by \Go{en-F42-s3}{§ 3} the signature is \(s = 2\operatorname{sign}(a_{22})\). Thus the quantities \(A_0 = 1\), \(A_1 = A_2 = A_3 = 0\), and the negative quantity \(A_4\) do not by themselves determine \(s\).

\Head{\SecMark{F42-s5}{§ 5}§ 5.}
There are special symmetric systems for which we can compute the signature of \(\xi\) from the quantities \Go{en-q-F42-2-2}{(2.)} \Go{en-F42-s2}{§ 2} alone even if arbitrarily many of them vanish. Among these, in particular, are systems in which
\[a_{\alpha\beta} = a_{\alpha+\beta} \qquad (\alpha, \beta = 0, 1, \ldots n-1)\]
depends only on the sum of the indices, and which I will call \emph{recurrent} systems. The investigations that \textsc{Kronecker} made on this subject can be considerably simplified by using one of the linear relations among the minors of a symmetric system that he himself discovered (Sitzungsberichte 1882, p. 821), for which I will give a simple proof in \Go{en-F43-s11}{§ 11} \Go{en-q-F43-11-12}{(12.)}. If
\[a_{\alpha\beta} \qquad (\alpha, \beta = 0, 1, \ldots n-1)\]
is an arbitrary system, and if \(\alpha\beta\ldots\vartheta\) are any \(r\) of the indices \(0,\penalty300  1,\penalty300  \ldots n-1\), and likewise \(\varkappa\lambda\ldots\tau\), then I write the \(r\)\textsuperscript{th}-order determinant as
\[\sum \pm a_{\alpha\varkappa}a_{\beta\lambda}\ldots a_{\vartheta\tau} = \left(
\begin{array}{cccc} \alpha & \beta & \ldots & \vartheta \\ \varkappa & \lambda & \ldots & \tau \end{array}\right).\]

Now if \(a_{\alpha\beta} = a_{\beta\alpha}\), certain linear relations hold among the \((\varrho+1)\)\textsuperscript{th}-order minors, of which I use the following one with three \NFolio{F42}{254}terms:
\[\left(\begin{array}{ccc} 1\ldots\varrho-1 & 0 & \varrho \\ 1\ldots\varrho-1 & \varrho+1 & \varrho+2 \end{array}\right) + \left(\begin{array}{ccc} 1\ldots\varrho-1 & \varrho & \varrho+1 \\ 1\ldots\varrho-1 & 0 & \varrho+2 \end{array}\right) + \left(\begin{array}{ccc} 1\ldots\varrho-1 & \varrho+1 & 0 \\ 1\ldots\varrho-1 & \varrho & \varrho+2 \end{array}\right) = 0,\]
which can also be written as
\[\Shrink{0.965}{\left(\begin{array}{cccc} 0 & 1\ldots\varrho-2 & \varrho-1 & \varrho+1 \\ 1 & 2\ldots\varrho-1 & \varrho & \varrho+2 \end{array}\right) - \left(\begin{array}{cccc} 1 & 2\ldots\varrho-1 & \varrho & \varrho+1 \\ 0 & 1\ldots\varrho-2 & \varrho-1 & \varrho+2 \end{array}\right) = \left(\begin{array}{cccc} 0 & 1\ldots\varrho-2 & \varrho-1 & \varrho \\ 1 & 2\ldots\varrho-1 & \varrho+1 & \varrho+2 \end{array}\right).}\]
Applying it to the system
\[\begin{array}{cccccccc} 0 & a_0 & a_1 & \ldots & a_{\varrho-2} & a_{\varrho-1} & x_0 & y_0 \\ a_0 & a_1 & a_2 & \ldots & a_{\varrho-1} & a_{\varrho} & x_1 & y_1 \\ a_1 & a_2 & a_3 & \ldots & a_{\varrho} & a_{\varrho+1} & x_2 & y_2 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho-2} & a_{\varrho-1} & a_{\varrho} & \ldots & a_{2\varrho-3} & a_{2\varrho-2} & x_{\varrho-1} & y_{\varrho-1} \\ a_{\varrho-1} & a_{\varrho} & a_{\varrho+1} & \ldots & a_{2\varrho-2} & a_{2\varrho-1} & x_{\varrho} & y_{\varrho} \\ x_0 & x_1 & x_2 & \ldots & x_{\varrho-1} & x_{\varrho} & 0 & z \\ y_0 & y_1 & y_2 & \ldots & y_{\varrho-1} & y_{\varrho} & z & 0\end{array}\]
gives the identity\FA{q-F42-5-1}
\[%
. \tag{1.}\]

Since it plays an important part in the investigation that follows, I will also verify it in the following simple way. The difference between the left and right sides is a homogeneous linear function of the \(\varrho+2\) variables \(x_0,\penalty300  x_1,\penalty300  \ldots x_{\varrho-1},\penalty300  x_{\varrho},\penalty300  z\), but, as is easy to see, the coefficients of \(x_0\), \(x_{\varrho}\), and \(z\) in it vanish. It can thus depend on at most the \(\varrho-1\) variables
\[x_1, x_2, \ldots x_{\varrho-1}.\]
But if we give them the values
\[a_{\alpha+1}, a_{\alpha+2}, \ldots a_{\alpha+\varrho-1} \qquad (\alpha = 0, 1, \ldots \varrho-2)\]
and at the same time give the quantities \(x_0,\penalty300  x_{\varrho},\penalty300  z\) the values \(a_{\alpha},\penalty300  a_{\alpha+\varrho},\penalty300  y_{\alpha+1}\), then each of the three determinants vanishes. Consequently that linear function is zero if the determinant
\[
\]
is nonzero. Equation (1) must therefore be an identity even when this condition is not met.

\NFolio{F42}{255}\Head{\SecMark{F42-s6}{§ 6}§ 6.}
From the coefficients of the recurrent system
\[a_{\alpha+\beta} \qquad (\alpha, \beta = 0, 1, \ldots n-1)\tag{1.}\]
I form the determinants\FA{q-F42-6-2}
\[A_{\varrho} = %
 \tag{2.}\]
and, first treating \(\varrho\) as a fixed index,
\[B_{\alpha\beta} = %
. \tag{3.}\]

If \(A_{\varrho}\) is nonzero and
\[B_{00}, B_{01}, \ldots B_{0,\sigma-2} \tag{4.}\]
vanish, then the quantities\FA{q-F42-6-5}
\[B_{\alpha\beta} \qquad (\alpha, \beta = 0, 1, \ldots \sigma-1)\tag{5.}\]
form a recurrent system; thus \(B_{\alpha\beta} = 0\) if
\[\alpha + \beta < \sigma - 1,\]
and we can set \(B_{\alpha\beta} = B_{\alpha+\beta}\).

By \textsc{Kronecker}'s theorem \Go{en-F42-s1}{§ 1}, it follows from this hypothesis that in the system
\[\begin{array}{cccccc} a_0 & \ldots & a_{\varrho-1} & a_{\varrho} & \ldots & a_{\varrho+\sigma-2} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & a_{2\varrho-1} & \ldots & a_{2\varrho+\sigma-3} \\ a_{\varrho} & \ldots & a_{2\varrho-1} & a_{2\varrho} & \ldots & a_{2\varrho+\sigma-2}\end{array}\]
all \((\varrho+1)\)\textsuperscript{th}-order determinants vanish. But by \Go{en-q-F42-5-1}{(1.)} \Go{en-F42-s5}{§ 5} we have\FA{q-F42-6-6}
\[\Shrink{0.905}{%
.} \tag{6.}\]
If, then, \(\alpha\) and \(\beta\) are any two of the values \(0,\penalty300  1,\penalty300  \ldots \sigma-2\), the determinant on the right vanishes, and hence \(B_{\alpha+1,\beta} = B_{\alpha,\beta+1}\). Thus the system \Go{en-q-F42-6-5}{(5.)} is recurrent, so \(B_{\alpha\beta} = B_{\alpha+\beta}\). In particular the quantities \(B_0 = B_{00},\penalty300  B_1 = B_{01},\penalty300  \ldots B_{\sigma-2} = B_{0,\sigma-2}\) vanish. For the case \(\varrho = 0\), to which formula \Go{en-q-F42-6-6}{(6.)} does not apply, the theorem needs no proof.

\NFolio{F42}{256}I also denote the quantity \(B_{\sigma-1}\), which will be particularly important below, by
\[A_{\varrho,\varrho+\sigma} = \begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & a_{\varrho+\beta} \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & a_{2\varrho-1+\beta} \\ a_{\varrho+\alpha} & \ldots & a_{2\varrho-1+\alpha} & a_{2\varrho+\alpha+\beta} \end{vmatrix} \qquad (\alpha+\beta = \sigma-1). \tag{7.}\]

\Head{\SecMark{F42-s7}{§ 7}§ 7.}
The result just proved gives at once \textsc{Kronecker}'s theorem (Monatsber. 1881, p. 584):

If \(A_{\varrho}\) is nonzero and\FA{q-F42-7-1}
\[B_{00}, B_{01}, \ldots B_{0,\sigma-2} \tag{1.}\]
vanish, then\FA{q-F42-7-2}
\[A_{\varrho+1}, A_{\varrho+2}, \ldots A_{\varrho+\sigma-1} \tag{2.}\]
vanish as well. Conversely, if the quantities \Go{en-q-F42-7-2}{(2.)} vanish while \(A_{\varrho}\) is nonzero, then the quantities \Go{en-q-F42-7-1}{(1.)} vanish as well. Moreover,
\[A_{\varrho}^{\sigma-1}A_{\varrho+\sigma} = (-1)^{\frac{\sigma(\sigma-1)}{2}}A_{\varrho,\varrho+\sigma}^{\sigma}. \tag{3.}\]

By \textsc{Sylvester}'s theorem,\FA{q-F42-7-4}
\[A_{\varrho}^{\lambda-1}A_{\varrho+\lambda} = \sum \pm B_{00}B_{11}\ldots B_{\lambda-1,\lambda-1}. \tag{4.}\]
If, then, \(B_{00} = B_{01} = \ldots = B_{0,\lambda-1} = 0\), then \(A_{\varrho+\lambda} = 0\) as well. If the quantities \Go{en-q-F42-7-1}{(1.)} vanish, the quantities\FA{q-F42-7-5}
\[B_{\alpha\beta} = B_{\alpha+\beta} \qquad (\alpha, \beta = 0, 1 \ldots \sigma-1)\tag{5.}\]
form a recurrent system, and since \(B_{\alpha\beta} = 0\) when \(\alpha+\beta < \sigma-1\), we have
\[\sum \pm B_{00}\ldots B_{\sigma-1,\sigma-1} = (-1)^{\frac{\sigma(\sigma-1)}{2}}B_{\sigma-1}^{\sigma}.\]

Conversely, \(A_{\varrho+1} = B_{00}\), so if \(A_{\varrho+1} = 0\), then \(B_{00} = 0\) as well. By \Go{en-q-F42-7-4}{(4.)} we therefore have \(A_{\varrho}A_{\varrho+2} = -B_{01}^2\), so if \(A_{\varrho+2} = 0\), then \(B_{01} = 0\) as well. Hence by \Go{en-F42-s6}{§ 6}, \(B_{02} = B_{11} = B_{20} = B_2\), and so \(A_{\varrho}^2A_{\varrho+3} = -B_2^3\), so if \(A_{\varrho+3} = 0\), then \(B_{02} = 0\) as well. Hence \(B_{03} = B_{12} = B_3\), and so \(A_{\varrho}^3A_{\varrho+4} = B_3^4\), so if \(A_{\varrho+4} = 0\), then \(B_{03} = 0\) as well, and so on.

Thus if \(A_{\varrho}\) is nonzero but the determinants \Go{en-q-F42-7-2}{(2.)} vanish, then the quantities \Go{en-q-F42-7-5}{(5.)} form a recurrent system in which \(B_0 = B_1 = \ldots = B_{\sigma-2} = 0\).

\Center{(To be continued.)}
\UnitStart{F43}{1}{1894c. The Law of Inertia (continued)}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1894, pp.~407–431}
\NFolio{F43}{407}\ChapTitle{On the Law of Inertia of Quadratic Forms}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
\Center{(Continuation and conclusion of the communication of March 8, XII.)}
\ShortRule
\Head{\SecMark{F43-s8}{§ 8}§ 8.}
A particularly striking consequence can be drawn from this theorem when the system\FA{q-F43-8-1}
\[a_{\alpha+\beta} \qquad (\alpha, \beta = 0, 1, 2, \ldots)\tag{1.}\]
is infinite but has only finite rank \(r\). If \(r > 0\), the quantities \(a_0,\penalty300  a_1,\penalty300  a_2,\penalty300  \ldots\) cannot all vanish. If
\[a_0 = a_1 = \ldots = a_{\lambda-2} = 0,\]
but \(a_{\lambda-1}\) is nonzero, then \(A_\lambda = \pm a_{\lambda-1}^{\lambda}\). Thus the determinants \(A_1,\penalty300  A_2,\penalty300  \ldots\) are not all zero. But since \(A_\sigma = 0\) whenever \(\sigma > r\), there is a greatest value \(\varrho (\leq r)\) for which \(A_\varrho\) is nonzero. Then \(A_{\varrho+1},\penalty300  A_{\varrho+2},\penalty300  \ldots\) are all zero, and hence, by the theorem above, so are all the determinants \(B_{\alpha\beta}\). By \textsc{Kronecker}'s theorem, all determinants of order \((\varrho + 1)\) in the system \Go{en-q-F43-8-1}{(1.)} therefore vanish, and since \(A_\varrho\) is nonzero, \(\varrho\) is equal to the rank \(r\) of the system.

If \(r\) is the rank of an \emph{infinite} recurrent system, then \(A_r\) is nonzero.

This interesting theorem of \textsc{Kronecker} (Monatsber. 1881, p. 560) holds, however, only for infinite systems. If the system
\[a_{\alpha+\beta} \qquad (\alpha, \beta = 0, 1, \ldots n-1)\tag{2.}\]
is \emph{finite} (of degree \(n\)), then, as the simplest example
\[n = 2, a_0 = a_1 = 0, r = 1\]
shows, we may have \(A_r = 0\), or, if \(\varrho\) is again the greatest value for which \(A_\varrho\) is nonzero, we may have \(r - \varrho = \sigma > 0\). In this case, as I will now show, the determinant of order \(r\)\NFolio{F43}{408}
\[A'_r = \begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & a_{n-\sigma} & \ldots & a_{n-1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & a_{n-\sigma+\varrho-1} & \ldots & a_{n+\varrho-2} \\ a_{n-\sigma} & \ldots & a_{n-\sigma+\varrho-1} & a_{2n-2\sigma} & \ldots & a_{2n-\sigma-1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ a_{n-1} & \ldots & a_{n+\varrho-2} & a_{2n-\sigma-1} & \ldots & a_{2n-2} \end{vmatrix} \tag{3.}\]
formed from the first \(\varrho\) and the last \(\sigma\) rows and columns of the recurrent system is always nonzero.

I first consider the special case \(\varrho = 0\). Then \(A_1 = a_0 = 0\), so \(A_2 = -a_1^2 = 0\), so \(A_3 = -a_2^3 = 0\), and so on; hence
\[a_0 = a_1 = \ldots = a_{n-1} = 0.\]
Consequently the determinant formed from the last \(n-1\) rows and columns is equal to \(\pm a_n^{n-1}\). Since \(A_n = 0\), the rank is \(r < n\). Thus if \(a_n\) is nonzero, then \(r = n-1\), and conversely; but if \(r < n-1\), then \(a_n = 0\). Consequently the determinant formed from the last \(n-2\) rows and columns is equal to \(\pm a_{n+1}^{n-2}\). Thus if \(a_{n+1}\) is nonzero, then \(r = n-2\), and conversely; but if \(r < n-2\), then \(a_{n+1} = 0\), and so on. Thus the determinant formed from the last \(r\) rows and columns is nonzero and equal to \(\pm a_{2n-r-1}^{r}\), while \(a_0,\penalty300  a_1,\penalty300  \ldots a_{2n-r-2}\) vanish.

In the general case I consider the quadratic form\FA{q-F43-8-4}
\[\xi = \sideset{}{_0^{n-1}}\sum\limits_{\alpha,\beta} a_{\alpha+\beta} x_\alpha x_\beta\tag{4.}\]
in the variables \(x_0,\penalty300  x_1,\penalty300  \ldots x_{n-1}\) and set
\[\xi_\alpha = \frac{1}{2} \frac{\partial \xi}{\partial x_\alpha} = \sum\limits_{\beta} a_{\alpha+\beta} x_\beta. \tag{5.}\]

Then by \Go{en-q-F42-3-2}{(2.)} of \Go{en-F42-s3}{§ 3},\FA{q-F43-8-6}
\[A_\varrho \xi = \eta^{(\varrho)} + \zeta^{(\varrho)} = \begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & \xi_0 \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & \xi_{\varrho-1} \\ \xi_0 & \ldots & \xi_{\varrho-1} & \xi \end{vmatrix} - \begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & \xi_0 \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & \xi_{\varrho-1} \\ \xi_0 & \ldots & \xi_{\varrho-1} & 0 \end{vmatrix}, \tag{6.}\]
and by the theorem developed in \Go{en-F42-s1}{§ 1} the rank of the form\FA{q-F43-8-7}
\[\eta^{(\varrho)} = \sideset{}{_0^{n-\varrho-1}}\sum\limits_{\alpha,\beta} B_{\alpha\beta} x_{\varrho+\alpha} x_{\varrho+\beta}\tag{7.}\]
is equal to \(r - \varrho = \sigma\). Moreover, since \(A_\varrho\) is nonzero and \(A_{\varrho+1}, \ldots A_n\) vanish, we have \(B_{\alpha\beta} = B_{\alpha+\beta}\) and \(B_0 = B_1 = \ldots = B_{n-\varrho-1} = 0\). It follows from the case treated above that \(B_{n-\varrho} = \ldots = B_{2n-r-\varrho-2} = 0\) as well, but that \(B_{2n-r-\varrho-1} = A'_{\varrho r}\) is nonzero. But by \textsc{Sylvester}'s \NFolio{F43}{409}theorem,\FA{q-F43-8-8}
\[A_\varrho^{\sigma-1} A'_r = \begin{vmatrix} B_{2n-2r} & \ldots & B_{2n-r-\varrho-1} \\ \dots & \dots & \dots \\ B_{2n-r-\varrho-1} & \ldots & B_{2n-2\varrho-2} \end{vmatrix} = (-1)^{\frac{1}{2}\sigma(\sigma-1)} A'^{\sigma}_{\varrho r}, \tag{8.}\]
and hence \(A'_r\) is nonzero.

Likewise, the signature of the form \(A_\varrho \xi\) is the sum of the signatures of the two quadratic forms, one in \(\xi_0 \ldots \xi_{\varrho-1}\) and the other in \(x_\varrho, \ldots x_{n-1}\), into which it can be decomposed by \Go{en-q-F43-8-6}{(6.)}. Since \(B_{\alpha\beta} = 0\) when \(\alpha + \beta < 2n - r - \varrho - 1\), the form \Go{en-q-F43-8-7}{(7.)} depends only on the variables \(x_{n-\sigma}, \ldots x_{n-1}\) and is thus of the special kind that I considered at the end of \Go{en-F42-s3}{§ 3}. Its signature is therefore zero if \(\sigma\) is even, and \((-1)^{\frac{1}{2}(\sigma-1)} \operatorname{sign}(A'_r)\) if \(\sigma\) is odd. The signature of \(\xi\) is thus found by adding \(0\) or
\[(-1)^{\frac{1}{2}(r-\varrho-1)} \operatorname{sign}(A_\varrho A'_r)\tag{9.}\]
to the signature of the form \(\frac{\zeta^{(\varrho)}}{A_\varrho}\), according as \(r - \varrho\) is even or odd. But that form in the variables \(\xi_0, \ldots \xi_{\varrho-1}\) is the reciprocal of the form \(\sideset{}{_0^{\varrho-1}}\sum\limits_{\alpha,\beta} a_{\alpha+\beta} x_\alpha x_\beta\), and I will now show how to calculate the signature of such a form when its determinant does not vanish.

To use the original notation, I consider more generally a form \Go{en-q-F43-8-4}{(4.)} of rank \(r\) for which \(A_r\) is nonzero. Let \(\varrho\) again be a fixed index, and let
\[z_\alpha = \begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & \xi_0 \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & \xi_{\varrho-1} \\ a_{\varrho+\alpha} & \ldots & a_{2\varrho+\alpha-1} & \xi_{\varrho+\alpha} \end{vmatrix}.\]
Then by \textsc{Sylvester}'s theorem we have
\[A_\varrho^{\sigma} \eta^{(\varrho+\sigma)} = \begin{vmatrix} B_{00} & \ldots & B_{0,\sigma-1} & z_0 \\ \dots & \dots & \dots & \\ B_{\sigma-1,0} & \ldots & B_{\sigma-1,\sigma-1} & z_{\sigma-1} \\ z_0 & \ldots & z_{\sigma-1} & \eta^{(\varrho)}\end{vmatrix} \tag{10.}\]
and\FA{q-F43-8-11}
\[A_\varrho^{\sigma-1} A_{\varrho+\sigma} = \sum \pm B_{00} \ldots B_{\sigma-1,\sigma-1}\tag{11.}\]
and consequently
\[\frac{\eta^{(\varrho)}}{A_\varrho} - \frac{\eta^{(\varrho+\sigma)}}{A_{\varrho+\sigma}} = -\frac{1}{A_\varrho} \begin{vmatrix} B_{00} & \ldots & B_{0,\sigma-1} & z_0 \\ \dots & \dots & \dots & \dots \\ B_{\sigma-1,0} & \ldots & B_{\sigma-1,\sigma-1} & z_{\sigma-1} \\ z_0 & \ldots & z_{\sigma-1} & 0 \end{vmatrix} : \begin{vmatrix} B_{00} & \ldots & B_{0,\sigma-1} \\ \dots & \dots & \dots \\ B_{\sigma-1,0} & \ldots & B_{\sigma-1,\sigma-1} \end{vmatrix}. \tag{12.}\]

\NFolio{F43}{410}The signature of this form in the variables \(z_0, \ldots z_{\sigma-1}\) is equal to the signature of the reciprocal form \(A_\varrho \sideset{}{_0^{\sigma-1}}\sum\limits_{\alpha,\beta} B_{\alpha\beta} z_\alpha z_\beta\). I now assume that \(A_{\varrho+1}, \ldots A_{\varrho+\sigma-1}\) vanish, while \(A_\varrho\) and \(A_{\varrho+\sigma}\) are nonzero. Then \(B_{\alpha\beta} = 0\) when \(\alpha + \beta < \sigma - 1\). Thus by \Go{en-q-F42-3-9}{(9.)} of \Go{en-F42-s3}{§ 3} the signature of the form is zero if \(\sigma\) is even, but if \(\sigma\) is odd it is\FA{q-F43-8-13}
\[(-1)^{\frac{1}{2}(\sigma-1)} \operatorname{sign}(A_\varrho A_{\varrho+\sigma}) = \operatorname{sign}(A_\varrho A_{\varrho,\varrho+\sigma}). \tag{13.}\]

For by \Go{en-q-F43-8-11}{(11.)} the determinant of the form is equal to \(A_\varrho^{2\sigma-1} A_{\varrho+\sigma}\), and we have\FA{q-F43-8-14}
\[A_\varrho^{\sigma-1} A_{\varrho+\sigma} = (-1)^{\frac{1}{2}\sigma(\sigma-1)} A_{\varrho,\varrho+\sigma}^{\sigma}, \tag{14.}\]
where
\[A_{\varrho,\varrho+\sigma} = B_{\sigma-1} = B_{0,\sigma-1} = B_{1,\sigma-2} = \ldots = B_{\sigma-1,0}\tag{15.}\]
can be written as a determinant in various ways, including, when \(\sigma\) is odd, as the principal minor \(B_{\frac{\sigma-1}{2},\frac{\sigma-1}{2}}\).

To calculate the signature of an arbitrary recurrent form \Go{en-q-F43-8-4}{(4.)}, these developments, together with those of \Go{en-F42-s3}{§ 3}, give the following rule. Let\FA{q-F43-8-16}
\[A_0 \quad A_\alpha \quad A_\beta \quad A_\gamma \quad \ldots A_\varkappa \quad A_\lambda \quad \ldots A_\nu \quad A_\varrho \qquad (0 < \alpha < \beta \ldots < \varrho)\tag{16.}\]
be the nonzero determinants among those in \Go{en-q-F42-2-2}{(2.)} of \Go{en-F42-s2}{§ 2}. If \(\varrho < r\), add the determinant \(A'_r\) to these. Of the differences of indices \(\alpha,\penalty300  \beta - \alpha,\penalty300  \gamma - \beta,\penalty300  \ldots r - \varrho\) keep only the odd ones. If \(\lambda - \varkappa\) is odd, calculate the sign \((-1)^{\frac{1}{2}(\lambda-\varkappa-1)} \operatorname{sign}(A_\varkappa A_\lambda)\); if \(r - \varrho\) is odd, calculate the sign \((-1)^{\frac{1}{2}(r-\varrho-1)} \operatorname{sign}(A_\varrho A'_r)\). Then the signature of the form \(\xi\) is equal to the sum of these signs:\FA{q-F43-8-17}
\[s = \sum (-1)^{\frac{1}{2}(\lambda-\varkappa-1)} \operatorname{sign}(A_\varkappa A_\lambda) = \sum \operatorname{sign}(A_\varkappa A_{\varkappa\lambda}) \qquad (\lambda - \varkappa \text{ odd}). \tag{17.}\]

But by the formula\FA{q-F43-8-18}
\[A_\varkappa^{\lambda-\varkappa-1} A_\lambda = (-1)^{\frac{1}{2}(\lambda-\varkappa)(\lambda-\varkappa-1)} A_{\varkappa\lambda}^{\lambda-\varkappa}, \tag{18.}\]
which is replaced by \Go{en-q-F43-8-8}{(8.)} for \(\lambda = r\), we have\FA{q-F43-8-19}
\[\operatorname{sign}(A_\lambda) = (-1)^{\frac{1}{2}(\lambda-\varkappa-1)} \operatorname{sign}(A_{\varkappa\lambda}) \text{ or } \operatorname{sign}(A_\lambda) = (-1)^{\frac{1}{2}(\lambda-\varkappa)} \operatorname{sign}(A_\varkappa), \tag{19.}\]
according as \(\lambda - \varkappa\) is odd or even. Repeated application of these formulas gives\FA{q-F43-8-20}
\[s = \sum (-1)^{\frac{1}{2}(\xi-\varkappa-1)} \operatorname{sign}(A_{\varkappa\lambda} A_{\xi\eta}) = \sum (-1)^{\frac{1}{2}(\eta-\lambda-1)} \operatorname{sign}(A_\lambda A_\eta), \tag{20.}\]
\NFolio{F43}{411}if, in the sequence of indices
\[0\,\alpha\,\beta\ldots\varkappa\,\lambda\ldots\xi\,\eta\ldots\varrho\,r\tag{21.}\]
the differences \(\lambda-\varkappa\) and \(\eta-\xi\) are odd, but the differences of successive indices between \(\lambda\) and \(\xi\) are even. Since \(\lambda-\varkappa\) is odd in formulas \Go{en-q-F43-8-17}{(17.)} and \Go{en-q-F43-8-20}{(20.)}, we can use the principal minor
\[A_{\varkappa\lambda}=\begin{vmatrix} a_0 & \ldots & a_{\varkappa-1} & a_{\frac{1}{2}(\varkappa+\lambda-1)} \\ \dots & \dots & \dots & \dots \\ a_{\varkappa-1} & \ldots & a_{2\varkappa-2} & a_{\frac{1}{2}(3\varkappa+\lambda-3)} \\ a_{\frac{1}{2}(\varkappa+\lambda-1)} & \ldots & a_{\frac{1}{2}(3\varkappa+\lambda-3)} & a_{\varkappa+\lambda-1}\end{vmatrix}\tag{22}\]
for \(A_{\varkappa\lambda}\).

\Head{\SecMark{F43-s9}{§ 9}§ 9.}
To reach \textsc{Sturm}'s theorem, we must consider a recurrent form
\[\sideset{}{_0^{n-1}}\sum\limits_{\alpha,\beta}f_{\alpha+\beta}x_\alpha x_\beta\tag{1.}\]
whose coefficients
\[f_\lambda=a_\lambda x-a_{\lambda+1}\qquad(\lambda=0,1,\ldots 2n-2)\tag{2.}\]
are linear functions of a variable \(x\) with constant coefficients. If the signature of the form is \(s\) for a given value of \(x\) and \(s'\) for another value \(x'\), the problem is to calculate the difference\FA{q-F43-9-3}
\[s'-s=\Delta s.\tag{3.}\]
Since in the applications the system\FA{q-F43-9-4}
\[
\begin{array}{ccc} a_0 & \ldots & a_{n-1} \\ \dots & \dots & \dots \\ a_n & \ldots & a_{2n-1}\end{array}\tag{4.}\]
is part of an infinite recurrent system whose rank is \(r\leq n\), I assume that \(A_r\) is nonzero when \(r\) is the rank of the system \Go{en-q-F43-9-4}{(4.)}. The determinant
\[F_\varrho=%
\tag{5.}\]
analogous to determinant \Go{en-q-F42-6-2}{(2.)} of \Go{en-F42-s6}{§ 6} can be put in the form\FA{q-F43-9-6}
\[F_\varrho(x)=%
\tag{6.}\]
\NFolio{F43}{412}and is thus a polynomial of degree \(\varrho\) in \(x\) in which the coefficient of \(x^\varrho\) is equal to \(A_\varrho\). If \(F_\varrho\) is identically zero, then \(A_\varrho\) vanishes, and so does \(A_{\varrho+1}\), since the coefficients of \(F_\varrho\) are the minors corresponding to the elements of the last column of \(A_{\varrho+1}\). Thus if \(A_\varrho\) is nonzero, neither \(F_\varrho\) nor \(F_{\varrho-1}\) vanishes identically. Applying \textsc{Sylvester}'s theorem to the determinant
\[F_{\varrho+\lambda}=%
.\tag{8.}\]
Now let \(A_{\varrho+1}=\ldots=A_{\varrho+\sigma-1}=0\), with \(A_\varrho\) and \(A_{\varrho+\sigma}\) nonzero. Then
\[B_{\alpha\beta}=B_{\alpha+\beta}\qquad(\alpha,\beta=0,1,\ldots\sigma-1)\]
and \(B_{\alpha\beta}=0\) when \(\alpha+\beta<\sigma-1\). Thus we have identically
\[F_{\varrho+1}=\ldots=F_{\varrho+\sigma-2}=0,\tag{9.}\]
but, since \(B_{\sigma-1}=A_{\varrho,\varrho+\sigma}\) and \(G_0=F_\varrho\),
\[A_\varrho^{\sigma-1}F_{\varrho+\sigma-1}=(-1)^{\frac{1}{2}\sigma(\sigma-1)}A_{\varrho,\varrho+\sigma}^{\sigma-1}F_\varrho\]
or, by \Go{en-q-F43-8-14}{(14.)} of \Go{en-F43-s8}{§ 8} [cf. \textsc{Kronecker}, Monatsber. 1878, p. 99 (D.)],
\[A_{\varrho,\varrho+\sigma}F_{\varrho+\sigma-1}=A_{\varrho+\sigma}F_\varrho.\tag{10.}\]

I first exclude values of the variable \(x\) for which one of the functions \(F_\varrho\), \(F_{\varrho+\sigma}\), which do not vanish identically, takes the value zero. If \(\sigma-1\) is then even (or zero), passing from \(F_\varrho\) to \(F_{\varrho+\sigma-1}\) makes no contribution to the signature; but if \(\sigma-1\) is odd, the contribution by \Go{en-q-F43-8-13}{(13.)} of \Go{en-F43-s8}{§ 8} is
\[-(-1)^{\frac{1}{2}\sigma}\operatorname{sign}(F_\varrho F_{\varrho+\sigma-1})=-(-1)^{\frac{1}{2}\sigma}\operatorname{sign}(A_{\varrho+\sigma}A_{\varrho,\varrho+\sigma})=-\operatorname{sign}(A_\varrho A_{\varrho,\varrho+\sigma}).\tag{11.}\]

\NFolio{F43}{413}But this sign is independent of \(x\), so this term cancels in the difference \Go{en-q-F43-9-3}{(3.)}.

Passing from \(F_{\varrho+\sigma-1}\) to \(F_{\varrho+\sigma}\), on the other hand, gives the contribution
\[\operatorname{sign}(F_{\varrho+\sigma-1}F_{\varrho+\sigma})=\operatorname{sign}(A_{\varrho+\sigma}A_{\varrho,\varrho+\sigma}F_\varrho F_{\varrho+\sigma}).\tag{12.}\]

Thus \(\Delta s\) is equal to the change in the expression\FA{q-F43-9-13}
\[\sum\operatorname{sign}(F_{\lambda-1}F_\lambda)=\sum\operatorname{sign}(A_\lambda A_{\varkappa\lambda}F_\varkappa F_\lambda)\tag{13.}\]
as we pass from \(x\) to \(x'\). In the sum on the left the index \(\lambda\) is to take only the values for which \(A_\lambda\) \((\lambda>0)\) is nonzero. But for the other values \(F_{\lambda-1}F_\lambda\) vanishes or, if \(A_\lambda=0\) and \(A_{\lambda-1}\) and \(A_{\lambda+1}\) are nonzero, is a square [\textsc{Kronecker}, loc. cit. p. 100 \((F')\)]; so \(\lambda\) may also run through all values from \(1\) to \(n\). For the signature \(s\) itself the preceding argument gives the formula
\[s+h=\sum\operatorname{sign}(F_{\lambda-1}F_\lambda),\tag{14.}\]
where the sum is to extend only over the values of \(\lambda\) defined above, and the constant \(h\) has the value
\[h=\sum\operatorname{sign}(A_\varkappa A_{\varkappa\lambda})\qquad(\lambda-\varkappa\text{ even}).\tag{15.}\]

If in particular \(x'=+\infty\) and \(x=-\infty\), then \(\operatorname{sign}(F_{\lambda-1}F_\lambda)\) has the same value at these two limits if the degree of \(F_{\lambda-1}F_\lambda\) is even, but opposite values if it is odd. Now if \(A_\varkappa\) and \(A_\lambda\) \((\lambda>\varkappa)\) are nonzero while \(A_{\varkappa+1}\ldots A_{\lambda-1}\) vanish, then\FA{q-F43-9-10s}
\[A_{\varkappa\lambda}F_{\lambda-1}=A_\lambda F_\varkappa.\tag{10*.}\]

Thus the degree of \(F_{\lambda-1}F_\lambda\) is equal to \(\varkappa+\lambda\), and when \(\varkappa+\lambda\) is odd the coefficient of \(x^{\varkappa+\lambda}\) has the same sign as \(A_\varkappa A_{\varkappa\lambda}\).

Consequently in this case\FA{q-F43-9-16}
\[\frac{1}{2}\Delta s=\sum\operatorname{sign}(A_\varkappa A_{\varkappa\lambda})\qquad(\lambda-\varkappa\text{ odd}),\tag{16.}\]
with the sum taken over the terms of the sequence
\[A_0\quad A_\alpha\quad A_\beta\ldots A_\varkappa\quad A_\lambda\ldots A_r,\]
for which \(\lambda-\varkappa\) is odd. The same rule follows directly from the result in \Go{en-F43-s8}{§ 8}, according to which the right-hand side of equation \Go{en-q-F43-9-16}{(16.)} is equal to \(s'=-s\).

\NFolio{F43}{414}\Head{\SecMark{F43-s10}{§ 10}§ 10.}
Formula \Go{en-q-F43-9-13}{(13.)} of \Go{en-F43-s9}{§ 9} remains valid even when \(x\) or \(x'\) takes a value for which one of the functions \(F_\lambda\) takes the value zero. To prove this I need the linear relations among the functions \(F_\lambda\). By formula \Go{en-q-F42-5-1}{(1.)} of \Go{en-F42-s5}{§ 5},
\[\begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & 1 \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & x^{\varrho-1} \\ a_{\varrho+1} & \ldots & a_{2\varrho} & x^{\varrho+1} \end{vmatrix}-\begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & x \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & x^\varrho \\ a_\varrho & \ldots & a_{2\varrho-1} & x^{\varrho+1} \end{vmatrix}=\begin{vmatrix} a_0 & \ldots & a_{\varrho-2} & a_\varrho & 1 \\ \dots & \dots & \dots & \dots & \dots \\ \dots & \dots & \dots & \dots & \dots \\ a_\varrho & \ldots & a_{2\varrho-2} & a_{2\varrho} & x^\varrho \end{vmatrix},\]
so if we denote the first of these determinants by \(F'_\varrho\) \((F'_0=x)\) and the last by \(H_\varrho(H_0=0, H_1=a_1x-a_2)\), then
\[F'_\varrho-xF_\varrho=H_\varrho.\tag{1.}\]

In the system
\[\begin{array}{ccccccc} a_0 & \ldots & a_{\varrho-2} & a_{\varrho-1} & a_\varrho & 1 & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-3} & a_{2\varrho-2} & a_{2\varrho-1} & x^{\varrho-1} & 0 \\ a_\varrho & \ldots & a_{2\varrho-2} & a_{2\varrho-1} & a_{2\varrho} & x^\varrho & 1\end{array}\]
of \(\varrho+1\) rows and \(\varrho+3\) columns I denote the determinant of order \((\varrho+1)\) formed from the \(\varrho+1\) columns \(0,\penalty300 \ldots\varrho-2,\penalty300 \alpha,\penalty300 \beta\) by \((\alpha,\beta)\). Then by a well-known theorem\FA{q-F43-10-2}
\[(\varrho-1,\varrho)(\varrho+1,\varrho+2)+(\varrho-1,\varrho+1)(\varrho+2,\varrho)+(\varrho-1,\varrho+2)(\varrho,\varrho+1)=0,\tag{2.}\]
and so
\[A_{\varrho+1}F_{\varrho-1}-A'_\varrho F_\varrho+A_\varrho H_\varrho=0,\tag{3.}\]
if we set
\[A'_\varrho=\begin{vmatrix} a_0 & \ldots & a_{\varrho-2} & a_\varrho \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-3} & a_{2\varrho-1}\end{vmatrix}\]
\((A'_1=a_1)\).

Finally, by the determinant theorem \Go{en-q-F42-2-1}{(1.)} of \Go{en-F42-s2}{§ 2},
\[A_\varrho F_{\varrho+1}=A_{\varrho+1}F'_\varrho-A'_{\varrho+1}F_\varrho.\tag{4.}\]

Eliminating \(F'_\varrho\) and \(H_\varrho\) from these three equations gives the recursion formula\FA{q-F43-10-5}
\[A_\varrho^2F_{\varrho+1}+(A_\varrho A'_{\varrho+1}-A_{\varrho+1}A'_\varrho-xA_\varrho A_{\varrho+1})F_\varrho+A_{\varrho+1}^2F_{\varrho-1}=0.\tag{5.}\]

It was found by \textsc{Jacobi} (De eliminatione variabilis e duabus aequationibus algebraicis \textup{[On the Elimination of a Variable from Two Algebraic Equations]}, Ges. Werke vol. 3, p. 319) and proved in a different way by \textsc{Joachimsthal} (\textsc{Crelle}'s Journ. vol. 48, p. 397) \NFolio{F43}{415}and \textsc{Hattendorf} (Die \textsc{Sturm}'schen Functionen \textup{[Sturm's Functions]} \Go{en-F43-s11}{§ 11}), but here for the first time it has been derived from identities among determinants alone.

The formula can be generalized as follows. Again let \(A_{\varrho+1} = \ldots = A_{\varrho+\sigma-1} = 0\), with \(A_\varrho\) and \(A_{\varrho+\sigma}\) nonzero. By formula \Go{en-q-F42-5-1}{(1.)} of \Go{en-F42-s5}{§ 5},
\[\Shrink{0.911}{G_\lambda - xG_{\lambda-1} =
.}\]

If we now apply relation \Go{en-q-F43-10-2}{(2.)} to the system
\[\begin{array}{ccccccc} a_0 & \ldots & a_{\varrho-2} & a_{\varrho-1} & a_{\varrho+\lambda-1} & 1 & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-3} & a_{2\varrho-2} & a_{2\varrho+\lambda-2} & x^{\varrho-1} & 0 \\ a_\varrho & \ldots & a_{2\varrho-2} & a_{2\varrho-1} & a_{2\varrho+\lambda-1} & x^{\varrho} & 1,\end{array}%
.\]

Multiplying the last column by \(A_\varrho = C_0\) and then, starting with the last row, subtracting from each row the preceding row multiplied by \(x\), we get
\[\Shrink{0.799}{\begin{aligned} A_\varrho^{\sigma+1}F_{\varrho+\sigma} &= %
. \end{aligned}}\]
\NFolio{F43}{416}But since \(B_0 = B_1 = \ldots = B_{\sigma-2} = 0\), the coefficient of \(-F_{\varrho-1}\) is equal to
\[(-1)^{\frac{1}{2}\sigma(\sigma-1)}B_{\sigma-1}^{\sigma+1} = A_\varrho^{\sigma-1}A_{\varrho+\sigma}B_{\sigma-1},\]
and is therefore independent of the variable \(x\). If we denote the factor of \(F_\varrho\) by \(A_\varrho^{\sigma-1}Q_{\varrho+\sigma,\varrho}\), it follows that\FA{q-F43-10-8}
\[A_\varrho^2F_{\varrho+\sigma} = Q_{\varrho+\sigma,\varrho}F_\varrho - A_{\varrho+\sigma}A_{\varrho,\varrho+\sigma}F_{\varrho-1}. \tag{8.}\]
Apart from a constant factor, then, \(F_{\varrho-1}\) is the remainder when \(F_{\varrho+\sigma}\) is divided by \(F_\varrho\). Simple rearrangements give the following expression for the quotient denoted by \(Q\):\FA{q-F43-10-9}
\[A_\varrho^{\sigma-1}Q_{\varrho+\sigma,\varrho} = \begin{vmatrix} B_0 & \ldots & B_{\sigma-1} & C_0 \\ B_1 & \ldots & B_\sigma & C_1 + C_0x \\ \dots & \dots & \dots & \dots \\ B_{\sigma-1} & \ldots & B_{2\sigma-2} & C_{\sigma-1} + C_{\sigma-2}x + \ldots + C_0x^{\sigma-1} \\ B_{\sigma,0} & \ldots & B_{\sigma,\sigma-1} & C_\sigma + C_{\sigma-1}x + \ldots + C_1x^{\sigma-1} + C_0x^\sigma \end{vmatrix}. \tag{9.}\]

By \textsc{Sylvester}'s theorem, then, since \(C_0 = A_\varrho\),\FA{q-F43-10-10}
\[Q_{\varrho+\sigma,\varrho} = \begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & a_\varrho & \ldots & a_{\varrho+\sigma-1} & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & a_{2\varrho-1} & \ldots & a_{2\varrho+\sigma-2} & 0 \\ a_\varrho & \ldots & a_{2\varrho-1} & a_{2\varrho} & \ldots & a_{2\varrho+\sigma-1} & C_0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho+\sigma} & \ldots & a_{2\varrho+\sigma-1} & a_{2\varrho+\sigma} & \ldots & a_{2\varrho+2\sigma-1} & C_\sigma + C_{\sigma-1}x + \ldots + C_0x^\sigma \end{vmatrix}. \tag{10.}\]

Replacing \(\varrho\) and \(\varrho+\sigma\) in formula \Go{en-q-F43-10-8}{(8.)} by \(\lambda\) and \(\mu\) gives\FA{q-F43-10-8s}
\[A_\lambda^2F_\mu - Q_{\mu,\lambda}F_\lambda + A_\mu A_{\lambda\mu}F_{\lambda-1} = 0, \tag{8*.}\]
where \(Q_{\mu,\lambda}\) is a polynomial of degree \(\mu-\lambda\). In the sequence of quantities \Go{en-q-F42-6-2}{(2.)} of \Go{en-F42-s6}{§ 6} let \(A_\varkappa\), \(A_\lambda\), \(A_\mu\) \((\varkappa < \lambda < \mu)\) be nonzero, while the intervening determinants \(A_\varrho\) vanish. By \Go{en-q-F43-9-10s}{(10*.)} of \Go{en-F43-s9}{§ 9} this recursion formula then becomes\FA{q-F43-10-11}
\[A_\lambda^2F_\mu - Q_{\mu,\lambda}F_\lambda + \frac{A_\lambda A_\mu A_{\lambda\mu}}{A_{\varkappa\lambda}}F_\varkappa = 0, \tag{11.}\]
and by \Go{en-q-F43-8-18}{(18.)} of \Go{en-F43-s8}{§ 8} we have
\[A_\lambda^{\mu-\lambda-1}A_\mu = (-1)^{\frac{1}{2}(\mu-\lambda)(\mu-\lambda-1)}A_{\lambda\mu}^{\mu-\lambda}. \tag{12.}\]
If in the sequence of quantities \(A_0 \quad A_1 \quad A_2 \ldots\) only the determinants\FA{q-F43-10-13}
\[A_0 \quad A_\alpha \quad A_\beta \ldots A_\varkappa \quad A_\lambda \quad A_\mu \ldots A_r\tag{13.}\]
are nonzero, then no two consecutive functions in the sequence
\[F_0 \quad F_\alpha \quad F_\beta, \ldots F_\varkappa \quad F_\lambda \quad F_\mu \ldots F_r\tag{14.}\]
\NFolio{F43}{417}can vanish for the same value of \(x\), since otherwise \Go{en-q-F43-10-11}{(11.)} would imply that \(F_0 (= 1)\) also vanishes for that value. (The same theorem is proved in \Go{en-F43-s11}{§ 11} by calculating the resultant of \(F_\lambda\) and \(F_\mu\) directly.)

If we now again denote two consecutive terms of the sequence \Go{en-q-F43-10-13}{(13.)} by \(A_\varrho\) and \(A_{\varrho+\sigma}\), the determinants \(F_{\varrho-1}\), \(F_\varrho\), \(F_{\varrho+\sigma-1}\), \(F_{\varrho+\sigma}\) give the following contribution to the signature \(s\):
\[\operatorname{sign}(F_{\varrho-1}F_\varrho) + \operatorname{sign}(F_{\varrho+\sigma-1}F_{\varrho+\sigma}), \tag{15.}\]
and in addition, if \(\sigma-1\) is odd, there is the term\FA{q-F43-10-16}
\[-(-1)^{\frac{1}{2}\sigma}\operatorname{sign}(A_{\varrho+\sigma}A_{\varrho,\varrho+\sigma}), \tag{16.}\]
which cancels in the difference \(s'-s\). This assumes, however, that none of those functions takes the value zero for the value of \(x\) under consideration. But if \(F_\varrho = 0\) and hence also \(F_{\varrho+\sigma-1} = 0\), then \(F_{\varrho-1}\) and \(F_{\varrho+\sigma}\) are nonzero, and these two consecutive determinants give, by \Go{en-q-F43-8-13}{(13.)} of \Go{en-F43-s8}{§ 8}, a contribution to the signature of zero or \((-1)^{\frac{1}{2}\sigma}\operatorname{sign}(F_{\varrho-1}F_{\varrho+\sigma})\), according as \(\sigma\) is odd or even. But by formula \Go{en-q-F43-10-8}{(8.)}, since \(F_\varrho = 0\), we have \(A_\varrho^2F_{\varrho+\sigma} = -A_{\varrho+\sigma}A_{\varrho,\varrho+\sigma}F_{\varrho-1}\), and hence that sign is equal to \Go{en-q-F43-10-16}{(16.)}. Thus formula \Go{en-q-F43-9-13}{(13.)} of \Go{en-F43-s9}{§ 9} remains valid without change even for values of \(x\) for which one of the functions \(F_\varrho\) with index \(\varrho < r\) vanishes. In the case considered here this result remains valid for \(\varrho = r\) as well. For since the system \(f_{\alpha+\beta}\) is assumed to be part of an infinite system, its rank for a value of \(x\) for which \(F_r = 0\) is equal to the number denoted by \(\varrho\) in the sequence \Go{en-q-F43-8-16}{(16.)} of \Go{en-F43-s8}{§ 8}.

The result stated in formula \Go{en-q-F43-9-13}{(13.)} of \Go{en-F43-s9}{§ 9} can now be put in another form with the help of the recursion formula \Go{en-q-F43-10-11}{(11.)} and the continuity argument underlying \textsc{Sturm}'s derivation. To find the change in expression \Go{en-q-F43-9-13}{(13.)} of \Go{en-F43-s9}{§ 9} over a given interval, I let the variable \(x\) increase continuously through it. Then that expression can change only at a point where one of the functions \(F_\lambda\) vanishes. If \(\lambda < r\), then \(F_\varkappa\) and \(F_\mu\) are nonzero at that point. But from \Go{en-q-F43-9-10s}{(10*.)} of \Go{en-F43-s9}{§ 9} and \Go{en-q-F43-10-8s}{(8*.)} it follows that
\[A_\lambda^2F_{\mu-1}F_\mu - Q_{\mu,\lambda}F_\lambda F_{\mu-1} + A_\mu^2F_{\lambda-1}F_\lambda = 0, \tag{17.}\]
where \(F_{\mu-1}\) is proportional to \(F_\lambda\) and \(F_{\lambda-1}\) to \(F_\varkappa\). Now if \(F_\lambda\), and hence also \(F_{\mu-1}\), vanishes to order \(m\) for a given value of \(x\), the first and third terms in that formula vanish to exactly order \(m\), but the middle term \NFolio{F43}{418}to at least order \(2m\). In the immediate neighborhood of a point where \(F_\lambda\) vanishes, \(F_{\lambda-1}F_\lambda\) and \(F_{\mu-1}F_\mu\) therefore have opposite signs, and consequently
\[\operatorname{sign}(F_{\lambda-1}F_\lambda) + \operatorname{sign}(F_{\mu-1}F_\mu) = 0,\]
no matter which side of the point \(x\) is on. Thus as \(x\) increases continuously through a given interval, expression (13,) of \Go{en-F43-s9}{§ 9} can change only when \(x\) passes through a root of the equation \(F_r = 0\), and then by \(2\), \(-2\), or \(0\). If we assign such a root the characteristic \(+1\), \(-1\), or \(0\) according as, when \(x\) increases through it, \(F_{r-1}F_r\) goes from negative to positive, goes from positive to negative, or does not change sign, then, if \(x' > x\), \(\frac{1}{2}\Delta s\) is equal to the sum of the characteristics of the roots of the equation \(F_r = 0\) lying between \(x\) and \(x'\), and is thus determined by the two functions \(F_r\) and \(F_{r-1}\) \emph{alone}.

\Head{\SecMark{F43-s11}{§ 11}§ 11.}
To use the theorem just proved to characterize the real roots of an \emph{arbitrary} algebraic equation in a given interval, we must ask whether we can choose the constants \(a_\lambda\) so that \(F_r\) and \(F_{r-1}\) are two prescribed functions (cf. \textsc{Kronecker}, Göttinger Nachr. 1881, p. 274). The following identity, found by \textsc{Kronecker} (Monatsber. 1881, p. 600), leads to this goal. If we set
\[G_\varrho(x,y) = -\begin{vmatrix} a_0 & \ldots & a_{\varrho-1} & 1 \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-2} & y^{\varrho-1} \\ 1 & \ldots & x^{\varrho-1} & 0 \end{vmatrix}, \tag{1.}\]
then\FA{q-F43-11-2}
\[F_\varrho(x)F_{\varrho-1}(y) - F_\varrho(y)F_{\varrho-1}(x) = A_\varrho(x-y)G_\varrho(x,y). \tag{2.}\]
For on setting \(x_\lambda = x^\lambda\), \(y_\lambda = y^\lambda\), \(z = 0\) in formula \Go{en-q-F42-5-1}{(1.)} of \Go{en-F42-s5}{§ 5} we get
\[-(x-y)G_\varrho(x,y) = \begin{vmatrix} a_0 & \ldots & a_{\varrho-2} & 1 & 1 \\ \dots & \dots & \dots & \dots & \dots \\ a_\varrho & \ldots & a_{2\varrho-2} & x^\varrho & y^\varrho \end{vmatrix}.\]
If we then apply relation \Go{en-q-F43-10-2}{(2.)} of \Go{en-F43-s10}{§ 10} to the system
\[\begin{array}{ccccccc} a_0 & \ldots & a_{\varrho-2} & a_{\varrho-1} & 1 & 1 & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho-1} & \ldots & a_{2\varrho-3} & a_{2\varrho-2} & x^{\varrho-1} & y^{\varrho-1} & 0 \\ a_\varrho & \ldots & a_{2\varrho-2} & a_{2\varrho-1} & x^\varrho & y^\varrho & 1\end{array}\]
\NFolio{F43}{419}of \(\varrho+1\) rows and \(\varrho+3\) columns, we get formula \Go{en-q-F43-11-2}{(2.)}.

Let \(F(x)\) and \(G(x)\) be two polynomials of degrees \(r\) and \(r'\), let \(A\) be the coefficient of \(x^r\) in \(F\), and let
\[R=A^{r'}\prod G(x_\lambda)\tag{3.}\]
be their resultant, where the product is taken over the \(r\) roots \(x_\lambda\) of the equation \(F(x)=0\). If we then set
\[\frac{F(x)G(y)-F(y)G(x)}{x-y}=\sideset{}{_0^{r-1}}\sum\limits_{\alpha,\beta}b_{\alpha\beta}x^\alpha y^\beta,\]
we have, provided \(r'\leq r\),\FA{q-F43-11-4}
\[\sum\pm b_{00}\ldots b_{r-1,r-1}=(-1)^{\frac{1}{2}r(r-1)}A^{r-r'}R. \tag{4.}\]

Now if \(A_\varrho\) is nonzero and we regard \(\frac{1}{A_\varrho}G_\varrho(x,y)\) as a bilinear form in \(1,\penalty300 x,\penalty300 \ldots x^{\varrho-1}\) and \(1,\penalty300 y,\penalty300 \ldots y^{\varrho-1}\), it is the reciprocal form of \(\sideset{}{_0^{\varrho-1}}\sum\limits_{\alpha,\beta}a_{\alpha+\beta}x_\alpha y_\beta\), and consequently its determinant is equal to \(A_\varrho^{-1}\). Thus if the degree of \(F_{\varrho-1}\) is \(\varrho'\), the resultant of \(F_\varrho\) and \(F_{\varrho-1}\) is equal to
\[(-1)^{\frac{1}{2}\varrho(\varrho-1)}A_\varrho^{\varrho+\varrho'-1}. \tag{5.}\]
This proves once again that \(F_\varrho\) and \(F_{\varrho-1}\) are relatively prime if \(A_\varrho\) is nonzero.

The quantities \(a_0,\penalty300 a_1,\penalty300 \ldots a_{2n-1}\) satisfy only the one condition that \(A_r\) be nonzero when \(r\) is the rank of the system \(a_{\alpha+\beta}\). The coefficients of the functions \(F_r\) and \(F_{r-1}\), of degrees \(r\) and \(r'<r\), are polynomials in \(a_0,\penalty300 a_1,\penalty300 \ldots a_{2r-1}\). Conversely, if these two functions are known, \(A_r\) is the coefficient of \(x^r\) in \(F_r\). Formula \Go{en-q-F43-11-2}{(2.)} then gives the coefficients \(b_{\alpha\beta}\) of the bilinear form\FA{q-F43-11-6}
\[\frac{1}{A_r}G_r(x,y)=\sideset{}{_0^{r-1}}\sum\limits_{\alpha,\beta}b_{\alpha\beta}x^\alpha y^\beta. \tag{6.}\]

If \(\sum a_{\alpha\beta}x_\alpha y_\beta\) is its reciprocal form, then, as \textsc{Jacobi} (loc. cit. § 5) has shown and as I will prove more directly in \Go{en-F43-s12}{§ 12}, \(a_{\alpha\beta}=a_{\alpha+\beta}\) depends only on the sum of the indices. Once \(a_0,\penalty300 a_1,\penalty300 \ldots a_{2r-2}\) have been found in this way, expression (6) of \Go{en-F43-s9}{§ 9} for \(F_r\) becomes a linear function of \(a_{2r-1}\):
\[F_r=-a_{2r-1}F_{r-1}(x)+H, \tag{7.}\]
\NFolio{F43}{420}where \(H\) is determinant \Go{en-q-F43-9-6}{(6.)} of \Go{en-F43-s9}{§ 9} with \(\varrho=r\) and with \(a_{2r-1}\) replaced by \(0\). This gives \(a_{2r-1}\), and from the fact that all determinants of order \((r+1)\) in the system \Go{en-q-F43-8-1}{(1.)} of \Go{en-F43-s8}{§ 8} vanish, we find \(a_{2r},\penalty300 a_{2r+1},\penalty300 \ldots a_{2n-1}\) in turn by solving a linear equation for each, with a single unknown multiplied by \(A_r\).

Conversely, let \(F\) and \(G\) now be two arbitrarily given polynomials in the variable \(x\) satisfying the following conditions:

The degree \(r'\) of \(G\) is less than the degree \(r\) of \(F\). If \(A\) is the coefficient of \(x^r\) in \(F\), the resultant of \(F\) and \(G\) is equal to \((-1)^{\frac{1}{2}r(r-1)}A^{r+r'-1}\) and is therefore nonzero.

If the latter condition is not satisfied and \(R\) is the resultant of the relatively prime functions \(F\) and \(G\), we can choose a real constant \(k\) so that \(kF\) and \(kG\) satisfy it. For this we must have
\[k^{r+r'}R=(-1)^{\frac{1}{2}r(r-1)}(kA)^{r+r'-1}\text{ or }k=(-1)^{\frac{1}{2}r(r-1)}A^{r+r'-1}R^{-1}.\]
Now put \(F\), \(G\) and \(A\) in place of \(F_r\), \(F_{r-1}\) and \(A_r\) in the calculation just described, and then work back from the uniquely determined values \(a_0,\penalty300 a_1,\penalty300 \ldots a_{2n-1}\), using formula \Go{en-q-F43-9-6}{(6.)} of \Go{en-F43-s9}{§ 9} and \Go{en-q-F42-6-2}{(2.)} of \Go{en-F42-s6}{§ 6}, to calculate the quantities \(F_r\), \(F_{r-1}\) and \(A_r\). By that calculation \(\sideset{}{_0^{r-1}}\sum\limits_{\alpha,\beta}a_{\alpha+\beta}x_\alpha y_\beta\) is the reciprocal form of
\[\frac{F(x)G(y)-F(y)G(x)}{A^2(x-y)}=\sideset{}{_0^{r-1}}\sum\limits_{\alpha,\beta}b_{\alpha\beta}x^\alpha y^\beta. \tag{8.}\]

By formula \Go{en-q-F43-11-4}{(4.)} the resultant of \(F\) and \(G\) is therefore equal to
\[(-1)^{\frac{1}{2}r(r-1)}A^{r+r'}\sum\pm b_{00}\ldots b_{r-1,r-1}\]
and by hypothesis it is equal to \((-1)^{\frac{1}{2}r(r-1)}A^{r+r'-1}\). Consequently \(\sum\pm b_{00}\ldots b_{r-1,r-1}=A^{-1}\), so the determinant \(A_r\) of the reciprocal form \(\sum a_{\alpha+\beta}x_\alpha y_\beta\) is equal to \(A\); thus \(A_r=A\) is nonzero. Since the reciprocal of the reciprocal form is the original one,
\[F(x)G(y)-F(y)G(x)=F_r(x)F_{r-1}(y)-F_r(y)F_{r-1}(x). \tag{9.}\]

Comparing the coefficients of \(y^r\) on both sides gives, since \(A=A_r\), \(G(x)=F_{r-1}(x)\). Consequently
\[\frac{F(x)-F_r(x)}{F_{r-1}(x)}=\frac{F(y)-F_r(y)}{F_{r-1}(y)}=k\]
\NFolio{F43}{421}is independent of \(x\), and so
\[F(x)=F_r+kF_{r-1}=-(a_{2r-1}-k)F_{r-1}+H.\]
But \(a_{2r-1}\) is to be chosen so that \(F=-a_{2r-1}G+H\), and thus \(k=0\) and \(F=F_r\).

For practical use of formula \Go{en-q-F43-9-13}{(13.)} of \Go{en-F43-s9}{§ 9} it is helpful to express all the quantities that occur in it in terms of the constants \(b_{\alpha\beta}\) defined in formula \Go{en-q-F43-11-6}{(6.)}.

From the properties of reciprocal systems,\FA{q-F43-11-10}
\[A_r^{-1}A_\varrho=\sum\pm b_{\varrho\varrho}\ldots b_{r-1,r-1}, \tag{10.}\]
and \(A_r^{-1}B_{\alpha\beta}\) is equal to the minor by which the element \(b_{\varrho+\alpha,\varrho+\beta}\) is multiplied in this determinant. Moreover,
\[A_r^{-1}F_\varrho=\begin{vmatrix}\left(\sum b_{\varrho\lambda}x^\lambda\right) & b_{\varrho,\varrho+1} & \ldots & b_{\varrho,r-1} \\ \dots & \dots & \dots & \dots \\ \left(\sum b_{r-1,\lambda}x^\lambda\right) & b_{r-1,\varrho+1} & \ldots & b_{r-1,r-1}\end{vmatrix}, \tag{11.}\]
where \(\lambda\) runs from \(0\) to \(\varrho\). For this determinant remains unchanged if we let \(\lambda\) take the values from \(0\) to \(r-1\). If we then replace
\[x^0,\ x^1,\ \ldots\ x^{r-1}\]
by
\[a_\varkappa,\ a_{\varkappa+1},\ldots a_{\varkappa+r-1}\qquad(\varkappa=0,1,\ldots\varrho-1),\]
the elements of the first column vanish. Thus it can differ from determinant \Go{en-q-F43-9-6}{(6.)} of \Go{en-F43-s9}{§ 9} only by a constant factor. That this factor has been correctly determined follows, however, from formula \Go{en-q-F43-11-10}{(10.)}.

In his investigations \textsc{Kronecker} used, besides the functions \(F_\varrho(x)\), the functions\FA{q-F43-11-12}
\[G_\varrho(x)=\begin{vmatrix}a_0 & \ldots & a_{\varrho-1} & 0 \\ a_1 & \ldots & a_\varrho & a_0 \\ a_2 & \ldots & a_{\varrho+1} & a_0x+a_1 \\ \dots & \dots & \dots & \\ a_\varrho & \ldots & a_{2\varrho-1} & a_0x^{\varrho-1}+a_1x^{\varrho-2}+\ldots+a_{\varrho-1}\end{vmatrix} \tag{12.}\]
(\(G_0=0\), \(G_1=a_0^2\)). They satisfy the same linear recursion formulas \Go{en-q-F43-10-5}{(5.)} and \Go{en-q-F43-10-11}{(11.)} of \Go{en-F43-s10}{§ 10} as the functions \(F_\varrho\), and are related to them (cf. \textsc{Kronecker}, Monatsber. 1881, p. 564) by
\[F_{\varrho-1}G_\varrho-G_{\varrho-1}F_\varrho=A_\varrho^2, \tag{13.}\]
so that
\[\frac{G_\varrho}{F_\varrho}=a_0x^{-1}+a_1x^{-2}+\ldots+a_{2\varrho-1}x^{-2\varrho}+k_{2\varrho}x^{-2\varrho-1}+\ldots\tag{14.}\]
\NFolio{F43}{422}is a convergent of the continued fraction into which
\[\frac{G_r}{F_r}=a_0x^{-1}+a_1x^{-2}+\ldots+a_{2n-1}x^{-2n}+\ldots\tag{15.}\]
can be expanded. But his account has lost something of its clarity precisely because he considered so many sequences of functions at once, so I have made a point of carrying out the whole investigation using the functions \(F_\varrho\) alone.

\Head{\SecMark{F43-s12}{§ 12}§ 12.}
The signature can be found much as it is for recurrent forms when we consider quadratic forms\FA{q-F43-12-1}
\[\sideset{}{_0^{n-1}}\sum\limits_{\alpha,\beta}a_{\alpha\beta}u_\alpha u_\beta\tag{1.}\]
which I will call \textsc{Bézout} forms. Their coefficients \(a_{\alpha\beta}\) are formed as follows from \(2n+2\) independent quantities
\[p_0,\ldots p_n,q_0,\ldots q_n.\]
If
\[F(u)=\sideset{}{_0^n}\sum\limits_{\lambda}p_\lambda u^{n-\lambda},\ G(u)=\sideset{}{_0^n}\sum\limits_{\lambda}q_\lambda u^{n-\lambda}\tag{2.}\]
are two polynomials of degree \(n\) in the variable \(u\), then\FA{q-F43-12-3}
\[\frac{F(u)G(v)-F(v)G(u)}{u-v}=\sideset{}{_0^{n-1}}\sum\limits_{\alpha,\beta}a_{\alpha\beta}u^{n-1-\alpha}v^{n-1-\beta}. \tag{3.}\]
If the determinant of the form \Go{en-q-F43-12-1}{(1.)} is nonzero, then \(F(u)\) and \(G(u)\) are relatively prime by \Go{en-q-F43-11-4}{(4.)} of \Go{en-F43-s11}{§ 11}, and conversely. The theory of such forms in this case was already treated in \Go{en-F43-s11}{§ 11}. For \textsc{Sturm}'s theorem, however, it is important to extend the formulas found to the case where \(F(u)\) and \(G(u)\) have a common divisor.

Multiplying equation \Go{en-q-F43-12-3}{(3.)} by \(u-v\) and comparing coefficients gives\FA{q-F43-12-4}
\[a_{\alpha,\beta-1}-a_{\alpha-1,\beta}=p_\alpha q_\beta-p_\beta q_\alpha=d_{\alpha\beta}\qquad(\alpha,\beta=0,1,\ldots n), \tag{4.}\]
and this formula is valid at the limiting values \(0\) and \(n\) as well, if we stipulate that \(a_{\alpha\beta}=0\) whenever either index is negative or greater than \(n-1\). In particular,\FA{q-F43-12-5}
\[a_{0,\beta-1}=a_{\beta-1,0}=d_{0\beta},\ a_{\alpha,n-1}=a_{n-1,\alpha}=d_{\alpha n}\tag{5.}\]
and in general
\[a_{\alpha,\beta-1}=d_{\alpha,\beta}+d_{\alpha-1,\beta+1}+d_{\alpha-2,\beta+2}+\ldots, \tag{6.}\]
\NFolio{F43}{423}where the sum is to be continued until the first index is \(0\) or the second is \(n\). From the identity
\[d_{0n}d_{\alpha\beta}+d_{0\alpha}d_{\beta n}+d_{0\beta}d_{n\alpha}=0\tag{7.}\]
it follows that
\[a_{0,n-1}a_{\alpha,\beta-1}-a_{0,\beta-1}a_{\alpha,n-1}=a_{n-1,0}a_{\alpha-1,\beta}-a_{n-1,\beta}a_{\alpha-1,0}. \tag{8.}\]
More generally, if \(\alpha\ \beta\ldots\vartheta\) are any \(r\) of the indices \(1,\penalty300  2,\penalty300 \ldots n-1\) and likewise \(\varkappa\ \lambda\ldots\tau\), then\FA{q-F43-12-9}
\[\left(\begin{array}{ccccc} 0 & \alpha & \beta & \ldots & \vartheta \\ n-1 & \varkappa-1 & \lambda-1 & \ldots & \tau-1 \end{array}\right)=\left(\begin{array}{ccccc} n-1 & \alpha-1 & \beta-1 & \ldots & \vartheta-1 \\ 0 & \varkappa & \lambda & \ldots & \tau \end{array}\right). \tag{9.}\]
The equality of these two minors of order \((r+1)\) was discovered by \textsc{Jacobi} [loc. cit. § 12, (40)], but his statement about the sign \(\pm\) is incorrect. For by \textsc{Sylvester}'s theorem,
\[\begin{aligned} &a_{0,n-1}^{r-1}\sum\pm a_{0,n-1}a_{\alpha,\varkappa-1}\ldots a_{\vartheta,\tau-1} \\ &=\sum\pm(a_{0,n-1}a_{\alpha,\varkappa-1}-a_{0,\varkappa-1}a_{\alpha,n-1})\ldots(a_{0,n-1}a_{\vartheta,\tau-1}-a_{0,\tau-1}a_{\vartheta,n-1}) \\ &=\sum\pm(a_{n-1,0}a_{\alpha-1,\varkappa}-a_{n-1,\varkappa}a_{\alpha-1,0})\ldots(a_{n-1,0}a_{\vartheta-1,\tau}-a_{n-1,\tau}a_{\vartheta-1,0}) \\ &=a_{n-1,0}^{r-1}\sum\pm a_{n-1,0}a_{\alpha-1,\varkappa}\ldots a_{\vartheta-1,\tau}. \end{aligned}\]
Thus formula \Go{en-q-F43-12-9}{(9.)} holds if \(a_{0,n-1}\) is nonzero, and consequently it holds for all values of the variables \(p_\lambda\), \(q_\lambda\). For example,
\[\left(\begin{array}{ccccc} 0 & 1 & 2 & \ldots & n-2 \\ n-1 & 1 & 2 & \ldots & n-2 \end{array}\right)=\left(\begin{array}{ccccc} n-1 & 0 & 1 & \ldots & n-3 \\ 0 & 2 & 3 & \ldots & n-1 \end{array}\right),\]
or, if \(A_{\alpha\beta}\) is the coefficient of \(a_{\alpha\beta}\) in the determinant \(A_n=\sum\pm a_{00}\ldots a_{n-1,n-1}\), then \(A_{n-1,0}=A_{n-2,1}\) and likewise, in general, \(A_{\alpha,\beta-1}=A_{\alpha-1,\beta}\). Thus the quantities \(A_{\alpha\beta}\) form a recurrent system.

From the identity
\[d_{\alpha\lambda}d_{\varkappa\mu}+d_{\alpha\varkappa}d_{\mu\lambda}+d_{\alpha\mu}d_{\lambda\varkappa}=0\]
it follows by \Go{en-q-F43-12-4}{(4.)} that\FA{q-F43-12-10}
\[\begin{aligned} &\left(\begin{array}{cc} \alpha & \varkappa \\ \lambda-1 & \mu-1 \end{array}\right)+\left(\begin{array}{cc} \alpha-1 & \varkappa-1 \\ \lambda & \mu \end{array}\right)+\left(\begin{array}{cc} \alpha & \mu \\ \varkappa-1 & \lambda-1 \end{array}\right)+\left(\begin{array}{cc} \alpha-1 & \mu-1 \\ \varkappa & \lambda \end{array}\right) \\ &\qquad+\left(\begin{array}{cc} \alpha & \lambda \\ \mu-1 & \varkappa-1 \end{array}\right)+\left(\begin{array}{cc} \alpha-1 & \lambda-1 \\ \mu & \varkappa \end{array}\right)=0. \end{aligned} \tag{10.}\]
For we can write that equation as
\[\sum[\varkappa\lambda\mu]\,d_{\alpha\lambda}d_{\varkappa\mu}=0.\]
The sum extends over all permutations of the indices \(\varkappa\), \(\lambda\), \(\mu\); \NFolio{F43}{424}the sign \([\varkappa\lambda\mu]\) is equal to \(1\) for one particular permutation, and for every other it is \(+1\) or \(-1\) according as the permutation is obtained from that one by an even or an odd substitution. Thus
\[\sum[\varkappa\lambda\mu]\,(a_{\alpha,\lambda-1}-a_{\alpha-1,\lambda})\,(a_{\varkappa,\mu-1}-a_{\varkappa-1,\mu})=0.\]
But \(\sum[\varkappa\lambda\mu]\,a_{\alpha,\lambda-1}a_{\varkappa,\mu-1}=\sum-[\varkappa\lambda\mu]\,a_{\alpha,\lambda-1}a_{\varkappa-1,\mu}\), since by its very meaning the first sum is unchanged when \(\varkappa\) and \(\mu\) are interchanged. This gives the equation
\[\sum[\varkappa\lambda\mu]\,(a_{\alpha,\lambda-1}a_{\varkappa,\mu-1}+a_{\alpha-1,\lambda}a_{\varkappa-1,\mu})=0,\]
which agrees with formula \Go{en-q-F43-12-10}{(10.)}. More generally, let \(\alpha\ \beta\ldots\vartheta\ \varkappa\) be any \(r\ (>1)\) of the indices \(0,\penalty300  1,\penalty300 \ldots n-1\), and likewise \(\lambda\ \mu\ldots\sigma\ \tau\). If for short we set
\[\Shrink{0.937}{\left(\left(\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \varkappa \\ \lambda & \mu & \ldots & \sigma & \tau \end{array}\right)\right)=\left(\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \varkappa \\ \lambda-1 & \mu-1 & \ldots & \sigma-1 & \tau-1 \end{array}\right)+\left(\begin{array}{ccccc} \alpha-1 & \beta-1 & \ldots & \vartheta-1 & \varkappa-1 \\ \lambda & \mu & \ldots & \sigma & \tau \end{array}\right),}\]
then the relation\FA{q-F43-12-11}
\[\Shrink{0.864}{\left(\left(\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \varkappa \\ \lambda & \mu & \ldots & \sigma & \tau \end{array}\right)\right)=\left(\left(\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \lambda \\ \varkappa & \mu & \ldots & \sigma & \tau \end{array}\right)\right)+\left(\left(\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \mu \\ \lambda & \varkappa & \ldots & \sigma & \tau \end{array}\right)\right)+\ldots+\left(\left(\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \tau \\ \lambda & \mu & \ldots & \sigma & \varkappa \end{array}\right)\right)} \tag{11.}\]
holds. It can be written as
\[\sum[\varkappa\lambda\mu\ldots\sigma\tau]\,(a_{\alpha,\lambda-1}a_{\beta,\mu-1}\ldots a_{\vartheta,\sigma-1}a_{\varkappa,\tau-1}+a_{\alpha-1,\lambda}a_{\beta-1,\mu}\ldots a_{\vartheta-1,\sigma}a_{\varkappa-1,\tau})=0.\]
Since this formula has already been proved for \(r=2\), I will assume it holds for determinants of order \((r-1)\). Then
\[\sum[\varkappa\lambda\mu\ldots\sigma\tau]\,(a_{\beta,\mu-1}\ldots a_{\vartheta,\sigma-1}a_{\varkappa,\tau-1}+a_{\beta-1,\mu}\ldots a_{\vartheta-1,\sigma}a_{\varkappa-1,\tau})=0,\]
if we permute only \(\varkappa,\penalty300  \mu,\penalty300 \ldots\sigma,\penalty300  \tau\) (not \(\lambda\)). Multiplying by \(a_{\alpha,\lambda-1}\), then interchanging \(\lambda\) with the other indices too and adding the resulting equations, we get, if we interchange \(\varkappa\) and \(\tau\) in the second sum,
\[\sum[\varkappa\lambda\mu\ldots\sigma\tau]\,(a_{\alpha,\lambda-1}a_{\beta,\mu-1}\ldots a_{\vartheta,\sigma-1}a_{\varkappa,\tau-1}-a_{\alpha,\lambda-1}a_{\beta-1,\mu}\ldots a_{\vartheta-1,\sigma}a_{\varkappa,\tau-1})=0.\]

But now by \Go{en-q-F43-12-11}{(11.)},
\[\sum[\varkappa\lambda\mu\ldots\sigma\tau]\,(a_{\alpha,\lambda-1}a_{\varkappa,\tau-1}+a_{\alpha-1,\lambda}a_{\varkappa-1,\tau})=0,\]
if we interchange only \(\varkappa\), \(\lambda\), \(\tau\). Multiplying by \(a_{\beta-1,\mu}\ldots a_{\vartheta-1,\sigma}\), then interchanging the indices \(\mu,\ldots\sigma\) with one another and with \(\varkappa,\penalty300  \lambda,\penalty300  \tau\) and summing gives
\[\sum[\varkappa\lambda\mu\ldots\sigma\tau]\,(a_{\alpha,\lambda-1}a_{\beta-1,\mu}\ldots a_{\vartheta-1,\sigma}a_{\varkappa,\tau-1}+a_{\alpha-1,\lambda}a_{\beta-1,\mu}\ldots a_{\vartheta-1,\sigma}a_{\varkappa-1,\tau})=0,\]
and adding the two equations just derived gives the relation to be proved.

\NFolio{F43}{425}It is built much like the linear relation
\[\left(
\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \varkappa \\ \lambda & \mu & \ldots & \sigma & \tau \end{array}\right)=\left(\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \lambda \\ \varkappa & \mu & \ldots & \sigma & \tau \end{array}\right)+\left(\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \mu \\ \lambda & \varkappa & \ldots & \sigma & \tau \end{array}\right)+\ldots+\left(\begin{array}{ccccc} \alpha & \beta & \ldots & \vartheta & \tau \\ \lambda & \mu & \ldots & \sigma & \varkappa \end{array}\right)\tag{12.}\]
discovered by \textsc{Kronecker} among the minors of an arbitrary symmetric system \(a_{\alpha\beta}\). Writing it in the form
\[\sum[\varkappa\lambda\mu\ldots\sigma\tau]\,a_{\alpha\lambda}a_{\beta\mu}\ldots a_{\vartheta\sigma}a_{\varkappa\tau}=0\]
makes it immediately clear that any two terms obtained from one another by interchanging \(\varkappa\) and \(\tau\) cancel.

In particular,
\[\Shrink{0.900}{\left(\left(%
. \end{aligned} \tag{13.}\]

If we set
\[A_\varrho=\sum\pm a_{00}\ldots a_{\varrho-1,\varrho-1}\tag{14.}\]
and
\[B_{\alpha\beta}=\sum\pm a_{00}\ldots a_{\varrho-1,\varrho-1}a_{\varrho+\alpha,\varrho+\beta}\tag{15.}\]
then this equation gives, as in \Go{en-F42-s6}{§ 6} and § \Go{en-F42-s7}{7}, the theorem:

If \(A_\varrho\) is nonzero and
\[B_{00},\ B_{01},\ldots B_{0,\sigma-2}\]
vanish, then \(A_{\varrho+1}\), \(A_{\varrho+2},\ldots A_{\varrho+\sigma-1}\) also vanish, and conversely; the quantities
\[B_{\alpha\beta}=B_{\alpha+\beta} \qquad (\alpha, \beta=0, 1,\ldots\sigma-1)\tag{16.}\]
then form a recurrent system, and if we set
\[A_{\varrho,\varrho+\sigma}=B_{\sigma-1}=B_{0,\sigma-1}=B_{1,\sigma-2}=\ldots=B_{\sigma-1,0}\tag{17.}\]
\NFolio{F43}{426}we have
\[A_\varrho^{\sigma-1}A_{\varrho+\sigma}=(-1)^{\frac{1}{2}\sigma(\sigma-1)}A_{\varrho,\varrho+\sigma}^{\sigma}. \tag{18.}\]

The proof, however, does not apply to the case \(\varrho=0\), where \(A_0=1\) and \(B_{\alpha\beta}=a_{\alpha\beta}\). If the quantities \(a_{00},\penalty300  a_{01},\penalty300  \ldots a_{0,\sigma-2}\) vanish, we can assert with certainty that \(A_1,\penalty300  A_2,\penalty300  \ldots A_{\sigma-1}\) also vanish and that the quantities
\[a_{\alpha\beta} \qquad (\alpha, \beta=0, 1, \ldots \sigma-1)\]
form a recurrent system only if \(p_0\) and \(q_0\) are not both zero. For under this hypothesis it follows from
\[\begin{gathered} a_{0,\alpha-1}=p_0q_\alpha-q_0p_\alpha=0, \; a_{0,\beta-1}=p_0q_\beta-q_0p_\beta=0 \\ (\alpha, \beta=0, 1, \ldots \sigma-1) \end{gathered}\]
that \(p_\alpha q_\beta-p_\beta q_\alpha=0\) as well, and hence \(a_{\alpha,\beta-1}=a_{\alpha-1,\beta}\).

Suppose \(A_n,\penalty300  A_{n-1},\penalty300  \ldots A_{\varrho+1}\) vanish and \(\varrho\) is the greatest value for which \(A_\varrho\) is nonzero. Then the quantities
\[B_{\alpha\beta}=B_{\alpha+\beta} \qquad (\alpha, \beta=0, 1, \ldots n-\varrho-1)\]
form a recurrent system in which \(B_0,\penalty300  B_1,\penalty300  \ldots B_{n-\varrho-1}\) vanish. This follows from the fact that all determinants of order \((\varrho+1)\) on the right-hand side of equation \Go{en-q-F43-12-13}{(13.)} are zero. But this equation also holds for \(\beta=n-1\) [when it is identical with equation \Go{en-q-F43-12-9}{(9.)}]. In that case the second determinant on the left vanishes identically, since \(a_{\varkappa n}=0\), so the equation shows that \(B_{\alpha,n-\varrho-1}=B_{n-\varrho-1,\alpha}=0\) as well, and thus all the determinants \(B_{\alpha\beta}\) vanish. Since \(A_\varrho\) is nonzero, it follows by \textsc{Kronecker}'s theorem that all determinants of order \((\varrho+1)\) of the system \(a_{\alpha\beta}\) vanish, and hence its rank is \(r=\varrho\).

The rank \(r\) of form \Go{en-q-F43-12-1}{(1.)} is the greatest value \(\varrho\) for which \(A_\varrho\) is nonzero, except when \(p_0=q_0=0\).

For in this case \(a_{00}=a_{01}=\ldots a_{0,n-1}=0\), and hence \(A_1=A_2=\ldots=A_n=0\), while the rank can be \(r=0,\penalty300  1,\penalty300  \ldots\) or \(n-1\).

The theorems we have developed now give exactly the same formulas for the signature \(s\) of form \Go{en-q-F43-12-1}{(1.)} as we found in \Go{en-F43-s8}{§ 8} for the signature of a recurrent form.

\Head{\SecMark{F43-s13}{§ 13}§ 13.}
I apply the results to a quadratic form\FA{q-F43-13-1}
\[\sum f_{\alpha\beta}u_\alpha u_\beta\tag{1.}\]
whose coefficients \(f_{\alpha\beta}\) are functions of a variable \(x\) but satisfy \NFolio{F43}{427}the same conditions as the coefficients of form \Go{en-q-F43-12-1}{(1.)} of \Go{en-F43-s12}{§ 12}. Keeping the notation of that section, I set\FA{q-F43-13-2}
\[\underset{\beta}{\sum\nolimits_0^{n-1}} a_{\alpha\beta}x^{n-1-\beta}=x_\alpha, \tag{2.}\]
so that \(x_n=0\), and\FA{q-F43-13-3}
\[\frac{F(x)G(u)-F(u)G(x)}{x-u}=G(x,u)=\underset{\alpha}{\sum\nolimits_0^{n-1}} x_\alpha u^{n-1-\alpha}, \tag{3.}\]
and, replacing the functions \(F(u)\) and \(G(u)\) in equation \Go{en-q-F43-12-3}{(3.)} of \Go{en-F43-s12}{§ 12} by \(\frac{F(u)}{F(x)}\) and \(G(x,u)\), I set
\[\begin{aligned} &\frac{F(u)G(x,v)-F(v)G(x,u)}{F(x)(u-v)}=\underset{\alpha,\beta}{\sum\nolimits_0^{n-1}} f_{\alpha\beta}u^{n-1-\alpha}v^{n-1-\beta} \\ &=\frac{F(u)F(v)}{(u-v)(x-u)(x-v)}\left((u-v)\frac{G(x)}{F(x)}+(v-x)\frac{G(u)}{F(u)}+(x-u)\frac{G(v)}{F(v)}\right). \end{aligned} \tag{4.}\]

From the identity
\[F(x)\bigl(F(u)G(v)-F(v)G(u)\bigr)+F(u)\bigl(F(v)G(x)-F(x)G(v)\bigr)+F(v)\bigl(F(x)G(u)-F(u)G(x)\bigr)=0\]
we get
\[F(x)(u-v)G(u,v)+F(u)(v-x)G(v,x)+F(v)(x-u)G(x,u)=0\]
or
\[\bigl(F(u)G(x,v)-F(v)G(x,u)\bigr)(v-x)=\bigl(-F(x)G(u,v)+F(v)G(x,u)\bigr)(u-v),\]
hence
\[(v-x)\frac{F(u)G(x,v)-F(v)G(x,u)}{F(x)(u-v)}=-G(u,v)+G(x,u)\frac{F(v)}{F(x)}\]
and consequently
\[(v-x)\sum f_{\alpha\beta}u^{n-1-\alpha}v^{n-1-\beta}=-\sum a_{\alpha\beta}u^{n-1-\alpha}v^{n-1-\beta}+F^{-1}\bigl(\sum x_\alpha u^{n-1-\alpha}\bigr)\bigl(\sum p_\beta v^{n-\beta}\bigr).\]
Comparing coefficients then gives
\[f_{\alpha\beta}-xf_{\alpha,\beta-1}=-a_{\alpha,\beta-1}+p_\beta x_\alpha F^{-1}, \; f_{\alpha0}=p_0x_\alpha F^{-1}. \tag{5.}\]

I now assume that \(p_0\) is nonzero and set\FA{q-F43-13-6}
\[p_0F_\varrho=F\sum\pm f_{00}\ldots f_{\varrho\varrho}, \; p_0F_{-1}=F, \; F_0=p_0G-q_0F. \tag{6.}\]
The determinant is equal to
\[F\begin{vmatrix} f_{00} & f_{01}-xf_{00} & \ldots & f_{0\varrho}-xf_{0,\varrho-1} \\ \dots & \dots & \dots & \dots \\ f_{\varrho0} & f_{\varrho1}-xf_{\varrho0} & \ldots & f_{\varrho\varrho}-xf_{\varrho,\varrho-1} \end{vmatrix}=p_0\begin{vmatrix} x_0 & -a_{00}+p_1x_0F^{-1} & \ldots & -a_{0,\varrho-1}+p_\varrho x_0F^{-1} \\ \dots & \dots & \dots & \\ x_\varrho & -a_{\varrho0}+p_1x_\varrho F^{-1} & \ldots & -a_{\varrho,\varrho-1}+p_\varrho x_\varrho F^{-1}\end{vmatrix}\]
\NFolio{F43}{428}and hence
\[F_\varrho=\begin{vmatrix} a_{00} & \ldots & a_{0,\varrho-1} & x_0 \\ \dots & \dots & \dots & \dots \\ a_{\varrho0} & \ldots & a_{\varrho,\varrho-1} & x_\varrho \end{vmatrix}. \tag{7.}\]
If we substitute expression \Go{en-q-F43-13-2}{(2.)} for \(x_\alpha\) here, the coefficients of \(x^{n-1}, \ldots x^{n-\varrho}\) vanish, and thus \(F_{\varrho-1}\) is a polynomial of degree \((n-\varrho)\) in which the coefficient of \(x^{n-\varrho}\) is equal to \(A_\varrho\).

If further
\[G_\lambda=\begin{vmatrix} a_{00} & \ldots & a_{0,\varrho-1} & x_0 \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1,0} & \ldots & a_{\varrho-1,\varrho-1} & x_{\varrho-1} \\ a_{\varrho+\lambda,0} & \ldots & a_{\varrho+\lambda,\varrho-1} & x_{\varrho+\lambda} \end{vmatrix}, \tag{8.}\]
so that \(G_0=F_\varrho\), then \textsc{Sylvester}'s theorem gives
\[A_\varrho^\lambda F_{\varrho+\lambda}=\begin{vmatrix} B_{00} & \ldots & B_{0,\lambda-1} & G_0 \\ \dots & \dots & \dots & \dots \\ B_{\lambda0} & \ldots & B_{\lambda,\lambda-1} & G_\lambda \end{vmatrix}. \tag{9.}\]

Now if \(A_{\varrho+1}=\ldots=A_{\varrho+\sigma-1}=0\), so that \(B_{00}=\ldots=B_{0,\sigma-2}=0\), then \(F_{\varrho+1}=\ldots=F_{\varrho+\sigma-2}=0\) as well, but
\[A_\varrho^{\sigma-1}F_{\varrho+\sigma-1}=(-1)^{\frac{1}{2}\sigma(\sigma-1)}A_{\varrho,\varrho+\sigma}^{\sigma-1}F_\varrho\]
or, by \Go{en-q-F43-8-14}{(14.)} of \Go{en-F43-s8}{§ 8},
\[A_{\varrho,\varrho+\sigma}F_{\varrho+\sigma-1}=A_{\varrho+\sigma}F_\varrho. \tag{10.}\]
Thus if \(A_\varrho\) and \(A_{\varrho+\sigma}\) are nonzero, \(F_\varrho\) is a polynomial of degree \(n-\varrho-\sigma\) in which the coefficient of \(x^{n-\varrho-\sigma}\) is equal to \(A_{\varrho,\varrho+\sigma}\). If \(A_\varrho\) is nonzero, neither \(F_{\varrho-1}\) nor \(F_\varrho\) vanishes identically, except when \(\varrho\) is equal to the rank \(r\) of form \Go{en-q-F43-12-1}{(1.)} of \Go{en-F43-s12}{§ 12}. The function \(F_r\) vanishes identically because its coefficients are determinants of order \((r+1)\) of the system \(a_{\alpha\beta}\).

Replacing \(\alpha\) by \(\varrho+\lambda-1\) in equation \Go{en-q-F43-12-13}{(13.)} of \Go{en-F43-s12}{§ 12}, multiplying it by \(x^{n-\beta-1}\) and then summing over \(\beta\) from \(-1\) to \(n-1\) gives
\[G_\lambda-xG_{\lambda-1}=\begin{vmatrix} a_{00} & \ldots & a_{0,\varrho-2} & a_{0,\varrho+\lambda-1} & x_0 \\ \dots & \dots & \dots & \dots & \dots \\ a_{\varrho0} & \ldots & a_{\varrho,\varrho-2} & a_{\varrho,\varrho+\lambda-1} & x_\varrho \end{vmatrix}. \tag{11.}\]

If we now apply relation \Go{en-q-F43-10-2}{(2.)} of \Go{en-F43-s10}{§ 10} to the system
\[\begin{array}{ccccccc} a_{00} & \ldots & a_{0,\varrho-2} & a_{0,\varrho-1} & a_{0,\varrho+\lambda-1} & x_0 & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\varrho-1,0} & & a_{\varrho-1,\varrho-2} & a_{\varrho-1,\varrho-1} & a_{\varrho-1,\varrho+\lambda-1} & x_{\varrho-1} & 0 \\ a_{\varrho0} & & a_{\varrho,\varrho-2} & a_{\varrho,\varrho-1} & a_{\varrho,\varrho+\lambda-1} & x_\varrho & 1\end{array}\]
\NFolio{F43}{429}of \(\varrho+1\) rows and \(\varrho+3\) columns, we get
\[A_\varrho (G_\lambda - x G_{\lambda-1}) = C_\lambda F_\varrho - B_{0,\lambda-1} F_{\varrho-1}, \tag{12.}\]
where
\[C_\lambda = \begin{vmatrix} a_{00} & \ldots & a_{0,\varrho-2} & a_{0,\varrho+\lambda-1} \\ \dots & \dots & \dots & \dots \\ a_{\varrho-1,0} & \ldots & a_{\varrho-1,\varrho-2} & a_{\varrho-1,\varrho+\lambda-1}\end{vmatrix}. \tag{13.}\]
From these relations it follows, as in \Go{en-F43-s10}{§ 10}, that
\[A_\varrho^2 F_{\varrho+\sigma} = Q_{\varrho+\sigma,\varrho} F_\varrho - A_{\varrho,\varrho+\sigma} A_{\varrho+\sigma} F_{\varrho-1}. \tag{14.}\]
Thus when we divide the function \(F_{\varrho-1}\) of degree \(n-\varrho\) by the function \(F_\varrho\) of degree \(n-\varrho-\sigma\), the remainder is equal to \(F_{\varrho+\sigma}\) and the quotient is the function \(Q_{\varrho+\sigma,\varrho}\) of degree \(\sigma\), which can be written as a determinant as in \Go{en-F43-s10}{§ 10} \Go{en-q-F43-10-9}{(9.)} and \Go{en-q-F43-10-10}{(10.)}.

The preceding derivation can be adapted with a slight change to the case \(\varrho = 0\). If \(\alpha\) is the smallest value \(> 0\) for which \(A_\alpha\) is nonzero, then \(a_{00},\penalty300  \ldots a_{0,\alpha-2}\) vanish, while
\[a_{0,\alpha-1} = a_{1,\alpha-2} = \ldots = a_{\alpha-1,0} = A_{0\alpha}\]
is nonzero, and the quantities
\[a_{\varkappa\lambda} \qquad (\varkappa, \lambda = 0, 1, \ldots \alpha-1)\]
form a recurrent system whose determinant is
\[A_\alpha = (-1)^{\frac{1}{2}\alpha(\alpha-1)} A_{0\alpha}^\alpha.\tag{15.}\]
Thus \(F_1, \ldots F_{\alpha-2}\) vanish, while we have
\[A_{0\alpha} F_{\alpha-1} = A_\alpha F_0.\tag{16.}\]
Finally,
\[F_\alpha = \begin{vmatrix} a_{00} & \ldots & a_{0,\alpha-1} & x_0 \\ a_{10} - x a_{00} & \ldots & a_{1,\alpha-1} - x a_{0,\alpha-1} & x_1 - x x_0 \\ \dots & \dots & \dots & \dots \\ a_{\alpha 0} - x a_{\alpha-1,0} & \ldots & a_{\alpha,\alpha-1} - x a_{\alpha-1,\alpha-1} & x_\alpha - x x_{\alpha-1} \end{vmatrix}.\]

Multiplying equation \Go{en-q-F43-13-3}{(3.)} by \(x - u\) and comparing the coefficients of \(u^{n-\alpha}\) gives
\[x_\alpha - x x_{\alpha-1} = p_\alpha G - q_\alpha F\tag{17.}\]
and hence, by \Go{en-q-F43-12-5}{(5.)} of \Go{en-F43-s12}{§ 12} and \Go{en-q-F43-13-6}{(6.)},
\[p_0 (x_\alpha - x x_{\alpha-1}) = p_\alpha F_0 - a_{\alpha-1,0} F.\]
Thus\FA{q-F43-13-18}
\[F_\alpha = Q_{\alpha 0} F_0 - A_\alpha A_{0\alpha} F_{-1}, \tag{18.}\]
\NFolio{F43}{430}where
\[p_0 Q_{\alpha 0} = \begin{vmatrix} a_{00} & \ldots & a_{0,\alpha-1} & p_0 \\ a_{10} & \ldots & a_{1,\alpha-1} & p_1 + p_0 x \\ \dots & \dots & \dots & \dots \\ a_{\alpha 0} & \ldots & a_{\alpha,\alpha-1} & p_\alpha + p_{\alpha-1} x + \ldots + p_0 x^\alpha\end{vmatrix}. \tag{19.}\]

If in the sequence of determinants \(A_\varrho\) the terms\FA{q-F43-13-20}
\[A_0 \quad A_\alpha \quad A_\beta \quad \ldots A_\varkappa \quad A_\lambda \quad A_\mu \quad \ldots A_\sigma \quad A_\tau \quad A_r \qquad (0 < \alpha < \beta \ldots < \tau < r)\tag{20.}\]
are nonzero, then\FA{q-F43-13-21}
\[A_\lambda^2 F_\mu - Q_{\mu\lambda} F_\lambda + \frac{A_\lambda A_\mu A_{\lambda\mu}}{A_{\varkappa\lambda}} F_\varkappa = 0, \tag{21.}\]
and, replacing \(\varkappa,\penalty300  \lambda,\penalty300  \mu\) by \(\sigma,\penalty300  \tau,\penalty300  r\),\FA{q-F43-13-22}
\[Q_{r,\tau} F_\tau = \frac{A_\tau A_r A_{\tau r}}{A_{\sigma\tau}} F_\sigma. \tag{22.}\]

From equations \Go{en-q-F43-13-18}{(18.)}, \Go{en-q-F43-13-21}{(21.)}, and \Go{en-q-F43-13-22}{(22.)} it follows that the function \(F_\tau\) or \(F_{r-1}\), of degree \(n - r\), is the greatest common divisor of \(F_{-1}\) and \(F_0\) or, by \Go{en-q-F43-13-6}{(6.)}, of \(F\) and \(G\). Dividing each of the functions\FA{q-F43-13-23}
\[F_{-1} \quad F_0 \quad F_\alpha \quad F_\beta \quad \ldots F_\varkappa \quad F_\lambda \quad F_\mu \quad \ldots F_\sigma \quad F_\tau\tag{23.}\]
by \(F_\tau\) makes any two consecutive functions relatively prime and the last one a constant.

Now let \(x\) and \(x'\) be two given values for which \(F\), and hence also \(F_\tau\), is nonzero. If \(s\) is the signature of form \Go{en-q-F43-13-1}{(1.)} for the value \(x\) and \(s'\) for \(x'\), we get, as in \Go{en-F43-s9}{§ 9} and § \Go{en-F43-s10}{10}, the relation
\[\Delta s = \Delta \sum_0^{n-1} \operatorname{sign}(F_{\lambda-1} F_\lambda) = \Delta \sum \operatorname{sign}(A_\lambda A_{\varkappa\lambda} F_\varkappa F_\lambda). \tag{24.}\]

The first sum can be taken over all values of \(\lambda\) from \(0\) to \(n - 1\), or just over the values \(0,\penalty300  \alpha,\penalty300  \ldots \sigma,\penalty300  \tau\).

With the help of equation
\[A_\lambda^2 F_{\mu-1} F_\mu - Q_{\mu\lambda} F_\lambda F_{\mu-1} + A_\mu^2 F_{\lambda-1} F_\lambda = 0\tag{25.}\]
we can now calculate the value of the expression
\[\Delta s = \Delta \sum \operatorname{sign}\left(\frac{F_{\lambda-1}}{F_\tau} \frac{F_\lambda}{F_\tau}\right)\]
as in \Go{en-F43-s10}{§ 10}. Assign to a real root of the equation \(\frac{F_{-1}}{F_\tau} = 0\) the characteristic \(\chi = +1, -1\) or \(0\) according as, when \NFolio{F43}{431}the variable \(x\) increases through it, \(\frac{F_{-1}}{F_\tau} : \frac{F_0}{F_\tau}\) goes from negative to positive, goes from positive to negative, or does not change sign, and write the sum of the characteristics of the roots lying between \(x\) and \(x'\) \((> x)\) as
\[\sum_x^{x'} \chi\left(\frac{F_{-1}}{F_\tau}, \frac{F_{-1}}{F_0}\right) = \frac{1}{2} \Delta s.\]
For the root \(a\) the three cases occur according as the expansion of
\[\frac{F_{-1}}{F_0} = \frac{F}{p_0 (p_0 G - q_0 F)}\]
in powers of \(x - a\) begins with an odd power of \(x - a\) with a positive coefficient, with one with a negative coefficient, or with an even power. Since \(\frac{F_{-1}}{F_\tau}\) and \(\frac{F_0}{F_\tau}\) are relatively prime, the roots of the equation \(\frac{F_{-1}}{F_\tau} = 0\) are identical with those of \(\frac{F_{-1}}{F_0} = 0\) or of \(\frac{F}{G} = 0\). These observations give the equation
\[\frac{1}{2} \Delta s = \sum_x^{x'} \chi\left(\frac{F}{G}, \frac{F}{G}\right). \tag{26.}\]
The calculation of the sum
\[\sum \operatorname{sign}(A_\lambda A_{\varkappa\lambda} F_\varkappa F_\lambda)\]
can be simplified a little further using formulas \Go{en-q-F43-8-19}{(19.)} of \Go{en-F43-s8}{§ 8}.

If, among the differences of the indices \(\varkappa \, \lambda \, \mu \ldots \xi \, \eta\) in sequence \Go{en-q-F43-13-20}{(20.)}, \(\eta - \xi, \ldots \mu - \lambda\) are even and \(\lambda - \varkappa\) is odd, then those formulas give
\[\operatorname{sign}(A_\eta) = (-1)^{\frac{1}{2}(\eta-\varkappa-1)} \operatorname{sign}(A_{\varkappa\lambda}). \tag{27.}\]

Thus to calculate \(\Delta s\) one need only determine the signs of the values taken by the functions \Go{en-q-F43-13-23}{(23.)} at the two values \(x\) and \(x'\) and, in addition, if \(\lambda - \varkappa\) is even or if both \(\lambda - \varkappa\) is odd and \(\mu - \lambda\) is even, the sign of the coefficient \(A_{\varkappa\lambda}\) of the highest power \(x^{n-\lambda}\) in the function \(F_\varkappa\).

\UnitStart{F45}{1}{1895a. Finite Groups}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1895, pp.~163–194}
\NFolio{F45}{163}\ChapTitle{On Finite Groups}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
In the theory of finite groups one considers a system of elements, any two of which, \(A\) and \(B\), produce a third, \(AB\). About the operation by which \(AB\) arises from \(A\) and \(B\), nothing is assumed except that it satisfies the following conditions (cf. my paper \emph{\Go{en-F33}{Neuer Beweis des \textsc{Sylow}'schen Satzes}}, \textsc{Crelle}'s Journal vol. 100.) It is to be

1. \emph{single-valued}. If \(A = A'\) and \(B = B'\), then \(AB = A'B'\).

2. \emph{uniquely reversible}. If \(AB = A'B'\), each of the two equations \(A = A'\) and \(B = B'\) follows from the other.

3. \emph{associative}, but not necessarily \emph{commutative}. Thus \((AB)C = A(BC)\), but in general not \(AB = BA\).

4. \emph{limited} in its effect, so that from a finite number of the given elements, however often the operation is repeated, only a finite number of elements are generated.

It follows from these hypotheses that among the elements in question there is one and only one, the principal element, that satisfies the condition \(E^2 = E\), and that for each element \(A\) there exists one and only one \emph{inverse} \(A^{-1}\) satisfying the equations \(AA^{-1} = A^{-1}A = E\).

Following \textsc{Dedekind}, I will write the equation
\[\mathfrak{A} = A + B + C + \cdots\]
to express that the elements \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) are collected into a complex \(\mathfrak{A}\), and the equation
\[\mathfrak{H} = \mathfrak{A} + \mathfrak{B} + \mathfrak{C} + \cdots\]
to express that the complexes \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots\) are combined into a further complex \(\mathfrak{H}\). To specify a complex completely, we must know how often each of its elements occurs in it. As a rule, however, in considering complexes we disregard the multiplicities of the elements. The order of a complex is therefore the number of \emph{distinct} elements contained \NFolio{F45}{164}in the complex. Here I consider only \emph{finite complexes}, that is, those of finite order. A complex \(\mathfrak{B}\) is said to be divisible by another complex \(\mathfrak{A}\), or \(\mathfrak{A}\) is said to be contained in \(\mathfrak{B}\), if every element of \(\mathfrak{A}\) also occurs in \(\mathfrak{B}\), though a given element may occur more often in \(\mathfrak{A}\) than in \(\mathfrak{B}\). The order of \(\mathfrak{A}\) is no greater than that of \(\mathfrak{B}\). Two complexes are said to be equal if each is divisible by the other.

As \(A\) runs through all the elements of the complex \(\mathfrak{A}\) and \(B\) through those of \(\mathfrak{B}\), \(AB\) runs through a complex that I denote by \(\mathfrak{A}\mathfrak{B}\). If \(\mathfrak{B}\) consists of only one element \(B\), I also write \(\mathfrak{A}\mathfrak{B}\) as \(\mathfrak{A} B\). If
\[\mathfrak{A} = A_1 + A_2 + \cdots + A_r, \qquad \mathfrak{B} = B_1 + B_2 + \cdots + B_s,\]
then
\[\mathfrak{A}\mathfrak{B} = A_1\mathfrak{B} + A_2\mathfrak{B} + \cdots + A_r\mathfrak{B} = \mathfrak{A}B_1 + \mathfrak{A}B_2 + \cdots + \mathfrak{A}B_s.\]
From the associative law for elements we get the corresponding law for complexes
\[(\mathfrak{A}\mathfrak{B})\mathfrak{C} = \mathfrak{A}(\mathfrak{B}\mathfrak{C})\]
and with it the possibility of forming powers. The operation that gives \(\mathfrak{A}\mathfrak{B}\) from \(\mathfrak{A}\) and \(\mathfrak{B}\) is single-valued but not uniquely reversible, and thus it satisfies conditions 1., 3. and 4., but not condition 2. Only when \(\mathfrak{C}\) consists of a single element \(C\) does \(\mathfrak{A} C = \mathfrak{B} C\) imply, by multiplication by \(C^{-1}\), that \(\mathfrak{A} = \mathfrak{B}\). Likewise, from a finite number of elements we can form only a finite number of complexes if we disregard multiplicities.

\Head{\SecMark{F45-s1}{§ 1}§ 1.}
A complex \(\mathfrak{G}\) is called a group if \(\mathfrak{G}\) is divisible by \(\mathfrak{G}^2\). If the element \(G\) belongs to the group \(\mathfrak{G}\), then\FA{q-F45-1-1}
\[\mathfrak{G}G = \mathfrak{G}, \qquad G\mathfrak{G} = \mathfrak{G}, \tag{1.}\]
and consequently \(\mathfrak{G}^2 = \mathfrak{G}\). The principal element \(E\) alone forms a group \(\mathfrak{E}\), the principal group. Every group contains the principal element, and for every element \(A\) it also contains the inverse \(A^{-1}\). Conversely, then, if either of the two equations \Go{en-q-F45-1-1}{(1.)} holds, the element \(G\) belongs to the group \(\mathfrak{G}\).

By condition 4. the powers of an arbitrary finite complex \(\mathfrak{A}\) form a sequence \(\mathfrak{A},\penalty300  \mathfrak{A}^2,\penalty300  \mathfrak{A}^3,\penalty300  \cdots\) whose terms repeat periodically starting at a certain term, which need not be the first. If \(\mathfrak{A}^{r+s}\) is the first of these complexes equal to an earlier one \(\mathfrak{A}^r\), then only the first \(r+s-1\) powers of \(\mathfrak{A}\) \NFolio{F45}{165}are distinct, and \(\mathfrak{A}^{\varrho} = \mathfrak{A}^{\sigma}\) whenever \(\sigma - \varrho\) is divisible by \(s\), with both \(\varrho\) and \(\sigma \geq r\). If \(t\) is divisible by \(s\) and \(r \leq t < r+s\), then \((\mathfrak{A}^t)^2 = \mathfrak{A}^t\), so \(\mathfrak{A}^t = \mathfrak{A}^{s+t} = \mathfrak{A}^{2s+t} = \cdots\) is a group, and this is the only group that is a power of \(\mathfrak{A}\). The power of \(E + \mathfrak{A}\) that is a group is the group of smallest order divisible by the complex \(\mathfrak{A}\) and is called the group generated by the elements of the complex \(\mathfrak{A}\) or by the complex \(\mathfrak{A}\) itself.

If \(\mathfrak{G}\) is a group and \(R\) and \(S\) are any two elements, the complexes \(\mathfrak{G} R\) and \(\mathfrak{G} S\) have either no element in common or all their elements in common, since by \Go{en-q-F45-1-1}{(1.)} the complex \(\mathfrak{G} R\) remains unchanged if we replace \(R\) by any other element \(GR\) of it. In the latter case \(RS^{-1}\) is contained in \(\mathfrak{G}\), and \(R\) and \(S\) are said to be \emph{equivalent} \(\pmod{\mathfrak{G}}\). If the group \(\mathfrak{G}\) is contained in the group \(\mathfrak{H}\), then \(\mathfrak{H}\) consists of a number of distinct complexes
\[\mathfrak{H} = \mathfrak{G}H_1 + \mathfrak{G}H_2 + \cdots + \mathfrak{G}H_n,\]
no two of which have an element in common. If \(g\) and \(h\) are the orders of \(\mathfrak{G}\) and \(\mathfrak{H}\), then \(h = gn\) (\textsc{Lagrange}'s theorem). Denoting the complex \(H_1 + H_2 + \cdots + H_n\) by \(\mathfrak{H}_0\), we have \(\mathfrak{H} = \mathfrak{G}\mathfrak{H}_0\). The elements \(H_1,\penalty300  H_2,\penalty300  \cdots H_n\) of the complex \(\mathfrak{H}_0\) form a complete system of inequivalent elements \emph{with respect to the modulus} \(\mathfrak{G}\), or, more briefly, a \emph{complete residue system} of \(\mathfrak{H}\). Any one of them, such as \(H_1\), can be replaced by any other element of the complex \(\mathfrak{G} H_1\).

If \(\mathfrak{G} = G_1 + G_2 + \cdots + G_r\) is a group of order \(r\), then \(\mathfrak{G}\mathfrak{G} = \mathfrak{G} G_1 + \mathfrak{G} G_2 + \cdots + \mathfrak{G} G_r\). As each of these \(r\) complexes is equal to \(\mathfrak{G}\), the \(r^2\) elements of the complex \(\mathfrak{G}^2\) fall into sets of \(r\) equal elements. If \(\mathfrak{A}\) and \(\mathfrak{B}\) are two groups, all the elements common to \(\mathfrak{A}\) and \(\mathfrak{B}\) form a group \(\mathfrak{D}\), called the greatest common divisor of \(\mathfrak{A}\) and \(\mathfrak{B}\). Let \(d\), \(a = rd\), \(b = sd\) be the orders of \(\mathfrak{D}\), \(\mathfrak{A}\) and \(\mathfrak{B}\), and let
\[\begin{aligned} \mathfrak{A} &= A_1\mathfrak{D} + \cdots + A_r\mathfrak{D} = \mathfrak{A}_0\mathfrak{D}, & \qquad \mathfrak{B} &= \mathfrak{D}B_1 + \cdots + \mathfrak{D}B_s = \mathfrak{D}\mathfrak{B}_0, \\ \mathfrak{A}_0 &= A_1 + \cdots + A_r, & \qquad \mathfrak{B}_0 &= B_1 + \cdots + B_s. \end{aligned}\]
Then \(\mathfrak{A}\mathfrak{B} = \mathfrak{A}_0\mathfrak{D}\mathfrak{D}\mathfrak{B}_0\). Since the complex \(\mathfrak{D}\mathfrak{D}\) contains each element of \(\mathfrak{D}\) exactly \(d\) times, \(\mathfrak{A}\mathfrak{B}\) contains each element of
\[\mathfrak{A}_0\mathfrak{D}\mathfrak{B}_0 = \mathfrak{A}\mathfrak{B}_0 = \mathfrak{A}_0\mathfrak{B}\]
\(d\) times. The \(\frac{ab}{d}\) elements of \(\mathfrak{A}\mathfrak{B}_0\) are all distinct. For if \(A\) and \(A'\) are two elements of \(\mathfrak{A}\) (equal or distinct) and \(B\) and \(B'\) two elements of \(\mathfrak{B}_0\), and if \(AB = A'B'\), then \(B'B^{-1} = A'^{-1}A\) belongs to both the group \(\mathfrak{A}\) and the group \(\mathfrak{B}\), \NFolio{F45}{166}and is therefore an element \(D\) of \(\mathfrak{D}\). But if \(B' = DB\), then \(\mathfrak{D} B' = \mathfrak{D} B\), so \(B' = B\). For two distinct elements of \(\mathfrak{B}_0\) are distinct \(\pmod{\mathfrak{D}}\). Thus \(A' = A\) as well.

The group \(\mathfrak{C}\) generated by the complex \(\mathfrak{A} + \mathfrak{B}\) (or by \(\mathfrak{A}\mathfrak{B}\)) is called the least common multiple of the two groups \(\mathfrak{A}\) and \(\mathfrak{B}\). The group \(\mathfrak{C}\) must contain all \(\frac{ab}{d}\) distinct elements of the complex \(\mathfrak{A}\mathfrak{B}\). Its order is therefore \(c \geq \frac{ab}{d}\), or
\[cd \geq ab. \tag{2.}\]
For \(cd = ab\), it is necessary and sufficient that \(\mathfrak{C} = \mathfrak{A}\mathfrak{B}\), that is, that the complex \(\mathfrak{A}\mathfrak{B}\) be a group. This group also contains all the elements of the complex \(\mathfrak{B}\mathfrak{A}\), and since the latter has order \(\frac{ba}{d}\), we have \(\mathfrak{B}\mathfrak{A} = \mathfrak{A}\mathfrak{B}\), or the two complexes \emph{commute}. Conversely, if \(\mathfrak{A}\mathfrak{B} = \mathfrak{B}\mathfrak{A}\), then
\[(\mathfrak{A}\mathfrak{B})^2 = \mathfrak{A}(\mathfrak{B}\mathfrak{A})\mathfrak{B} = \mathfrak{A}(\mathfrak{A}\mathfrak{B})\mathfrak{B} = \mathfrak{A}^2\mathfrak{B}^2 = \mathfrak{A}\mathfrak{B},\]
so \(\mathfrak{A}\mathfrak{B}\) is a group and consequently \(\mathfrak{A}\mathfrak{B} = \mathfrak{C}\). This gives the theorem:

I. \emph{If \(a\) and \(b\) are the orders of the two groups \(\mathfrak{A}\) and \(\mathfrak{B}\), and \(d\) is the order of their greatest common divisor \(\mathfrak{D}\), then the complex \(\mathfrak{A}\mathfrak{B}\) contains exactly \(\frac{ab}{d}\) distinct elements and each element \(d\) times. The complex \(\mathfrak{A}\mathfrak{B}\) is a group if and only if \(\mathfrak{A}\) and \(\mathfrak{B}\) commute. If \(c\) is the order of the least common multiple \(\mathfrak{C}\) of the groups \(\mathfrak{A}\) and \(\mathfrak{B}\), then \(cd \geq ab\), and \(cd = ab\), hence \(\mathfrak{C} = \mathfrak{A}\mathfrak{B}\), if and only if \(\mathfrak{A}\) and \(\mathfrak{B}\) commute.}

In the latter case \(\mathfrak{C} = \mathfrak{A}\mathfrak{B}_0 = \mathfrak{A}_0\mathfrak{B}\). The elements \(B_1,\penalty300  B_2,\penalty300  \cdots B_s\), which form a complete residue system of \(\mathfrak{B}\) with respect to the modulus \(\mathfrak{D}\), also form a complete residue system of \(\mathfrak{C}\) with respect to the modulus \(\mathfrak{A}\). First, they are distinct \(\pmod{\mathfrak{A}}\). For if \(B_1B_2^{-1}\) were contained in \(\mathfrak{A}\), then this element, since it also belongs to the group \(\mathfrak{B}\), would be contained in \(\mathfrak{D}\). Moreover, multiplying the equation\FA{q-F45-1-3}
\[\mathfrak{B} = \mathfrak{D}B_1 + \mathfrak{D}B_2 + \cdots + \mathfrak{D}B_s\tag{3.}\]
on the left by \(\mathfrak{A}\) gives
\[\mathfrak{C} = \mathfrak{A}B_1 + \mathfrak{A}B_2 + \cdots + \mathfrak{A}B_s. \tag{4.}\]

If \(\mathfrak{G}\) is a group and \(R\) is any element, then \(R^{-1}\mathfrak{G} R\) is also a group. It is said to be \emph{similar} to \(\mathfrak{G}\) or \emph{conjugate} to \(\mathfrak{G}\). If \(\mathfrak{A}\) and \(\mathfrak{B}\) are two groups of orders \(a\) and \(b\), then the complex \(\mathfrak{A} R\mathfrak{B}\) remains unchanged if we replace \(R\) by any \NFolio{F45}{167}other element \(ARB\) of it. Thus two complexes \(\mathfrak{A} R\mathfrak{B}\) and \(\mathfrak{A} S\mathfrak{B}\) have either no element in common or all their elements in common. In the latter case \(R\) and \(S\) are said to be equivalent with respect to the double modulus \((\mathfrak{A}, \mathfrak{B})\) (cf. my paper \emph{\Go{en-F34}{Über die Congruenz nach einem aus zwei endlichen Gruppen gebildeten Doppelmodul},} \textsc{Crelle}'s Journal vol. 101, and \textsc{Dedekind}, \emph{Zur Theorie der Ideale} \textup{[On the Theory of Ideals]}, Göttinger Nachrichten 1894). To find the order of the complex \(\mathfrak{A} R\mathfrak{B}\), I assign to each of its elements \(X\) an element \(R^{-1}X\) of the complex \((R^{-1}\mathfrak{A} R)\mathfrak{B}\). Since \(R^{-1}\mathfrak{A} R\) is a group, the order of this complex is \(\frac{ab}{d}\), where \(d\) is the order of the greatest common divisor of the groups \(R^{-1}\mathfrak{A} R\) and \(\mathfrak{B}\). Now in this correspondence two equal elements \(X\) and \(Y\) give two equal elements \(R^{-1}X\) and \(R^{-1}Y\), and two distinct elements give two distinct ones. This gives the theorem:

II. \emph{If \(a\) and \(b\) are the orders of the two groups \(\mathfrak{A}\) and \(\mathfrak{B}\), then the complex \(\mathfrak{A} R\mathfrak{B}\) contains exactly \(\frac{ab}{d}\) distinct elements and each \(d\) times, provided \(d\) is the order of the greatest common divisor of the two groups \(R^{-1}\mathfrak{A} R\) and \(\mathfrak{B}\) (or \(\mathfrak{A}\) and \(R\mathfrak{B} R^{-1}\)).}

If \(\mathfrak{A}\) and \(\mathfrak{B}\) are two subgroups of a group \(\mathfrak{H}\) of order \(h\), the elements of \(\mathfrak{H}\) decompose with respect to the double modulus \((\mathfrak{A}, \mathfrak{B})\) into complexes
\[\mathfrak{H} = \mathfrak{A}H_1\mathfrak{B} + \mathfrak{A}H_2\mathfrak{B} + \cdots + \mathfrak{A}H_m\mathfrak{B},\]
no two of which have an element in common. Then \(H_1,\penalty300  H_2,\penalty300  \cdots H_m\) form a complete system of inequivalent elements or a \emph{complete residue system of the group \(\mathfrak{H}\) with respect to the double modulus} \((\mathfrak{A}, \mathfrak{B})\). If \(d_\mu\) is the order of the greatest common divisor of the two groups \(H_\mu^{-1}\mathfrak{A} H_\mu\) and \(\mathfrak{B}\), then the complex \(\mathfrak{A} H_\mu\mathfrak{B}\) consists of \(\frac{ab}{d_\mu}\) distinct elements, and consequently
\[\frac{h}{ab} = \frac{1}{d_1} + \frac{1}{d_2} + \cdots + \frac{1}{d_m}. \tag{5.}\]
We need this formula especially for the case where \(\mathfrak{B}\) consists of all elements of \(\mathfrak{H}\) that commute with \(\mathfrak{A}\). Since \(\mathfrak{B}\) is a group divisible by \(\mathfrak{A}\), if \(H_1\) is equivalent to the principal element, then for the complex we have \(\mathfrak{A} H_1\mathfrak{B} = \mathfrak{A}\mathfrak{B} = \mathfrak{B}\), so it consists of all elements of \(\mathfrak{H}\) that commute with \(\mathfrak{A}\). Consequently none of the other complexes contains such an element. Thus if \(\mu > 1\), then \(H_\mu^{-1}\mathfrak{A} H_\mu\) is distinct from \(\mathfrak{A}\).

If the group \(\mathfrak{H}\) is divisible by the group \(\mathfrak{G}\) and \(\mathfrak{G}\) commutes with every element \(H\) of \(\mathfrak{H}\),
\[\mathfrak{G}H = H\mathfrak{G}, \qquad H^{-1}\mathfrak{G}H = \mathfrak{G},\]
\NFolio{F45}{168}then \(\mathfrak{G}\) is called an \emph{invariant} subgroup of \(\mathfrak{H}\). Let \(g\) and \(h = gn\) be the orders of \(\mathfrak{G}\) and \(\mathfrak{H}\), and let
\[\mathfrak{H} = \mathfrak{G}H_1 + \mathfrak{G}H_2 + \cdots + \mathfrak{G}H_n.\]
If \(A\) is any element of \(\mathfrak{H}\), then the complex \(\mathfrak{G} A\) is equal to one and only one of these \(n\) distinct complexes \(\mathfrak{G} H_\nu = \mathfrak{G}_\nu\). If \(\mathfrak{G} A\) and \(\mathfrak{G} B\) are two (distinct or equal) of these \(n\) complexes, then \((\mathfrak{G} A)(\mathfrak{G} B) = \mathfrak{G}(A\mathfrak{G})B = \mathfrak{G}(\mathfrak{G} A)B = \mathfrak{G} AB\), again one of those \(n\) complexes. The complex containing the principal element is equal to \(\mathfrak{G}\). To each complex \(\mathfrak{G} A\) there corresponds another \(\mathfrak{G} A^{-1}\) that satisfies the condition \((\mathfrak{G} A)(\mathfrak{G} A^{-1}) = \mathfrak{G}\) and can be found by replacing each element \(GA\) of \(\mathfrak{G} A\) by its inverse \(A^{-1}G^{-1} = G'A^{-1}\). From the equation \((\mathfrak{G} A)(\mathfrak{G} C) = (\mathfrak{G} B)(\mathfrak{G} C)\) it follows by multiplication by \(\mathfrak{G} C^{-1}\) that \(\mathfrak{G} A = \mathfrak{G} B\). The complexes \(\mathfrak{G}_1,\penalty300  \mathfrak{G}_2,\penalty300  \cdots \mathfrak{G}_n\), taken as new complex elements, therefore satisfy not only conditions 1., 3. and 4., but also condition 2., and hence form a group of order \(n\). We denote it by \(\frac{\mathfrak{H}}{\mathfrak{G}}\), call it a factor of \(\mathfrak{H}\), and say that \(\mathfrak{H}\) is composed of the two groups \(\frac{\mathfrak{H}}{\mathfrak{G}}\) and \(\mathfrak{G}\), \(\mathfrak{H} = \frac{\mathfrak{H}}{\mathfrak{G}} \cdot \mathfrak{G}\) (C. \textsc{Jordan}, \emph{Sur la limite de transitivité des groupes non alternés} \textup{[On the Limit of Transitivity of Nonalternating Groups]}. Bull. de la Soc. Math. de France, tome I; \textsc{Hölder}, Math. Ann. vol. 34, p. 35). This way of composing two complexes must not be confused with the one defined above, in which complexes with elements of the same kind were multiplied. The two groups \(\mathfrak{H}\) and \(\frac{\mathfrak{H}}{\mathfrak{G}}\) are already equal in themselves (merohedrically isomorphic); it is just that in the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\) we take as elements not the original \(h\) elements but the \(n\) complexes \(\mathfrak{G}_1,\penalty300  \mathfrak{G}_2,\penalty300  \cdots \mathfrak{G}_n\). The notation \(\frac{\mathfrak{H}}{\mathfrak{G}} \cdot \mathfrak{G}\) merely expresses that each of the \(n\) complex elements of \(\frac{\mathfrak{H}}{\mathfrak{G}}\) is to be broken up again into the \(g\) original elements of which it consists.

The notion of the factor group \(\frac{\mathfrak{H}}{\mathfrak{G}}\) makes that of merohedric isomorphism, or of a still more general isomorphism (\textsc{Capelli}, \emph{Sopra l'isomorfismo dei gruppi di sostituzioni} \textup{[On the Isomorphism of Groups of Substitutions]}, \textsc{Battaglini} G. XVI.), unnecessary. Instead of introducing those notions, we should state the following theorems:

III. \emph{If to each element \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) of a group \(\mathfrak{H}\) there corresponds an element \(A',\penalty300  B',\penalty300  C',\penalty300  \cdots\) of a group \(\mathfrak{H}'\) in such a way that \(A'B' = C'\) whenever \(AB = C\), then the elements of \(\mathfrak{H}\) to which the principal element of \(\mathfrak{H}'\) corresponds form a group \(\mathfrak{G}\) that is an invariant subgroup of \(\mathfrak{H}\), and the groups \(\frac{\mathfrak{H}}{\mathfrak{G}}\) and \(\mathfrak{H}'\) are isomorphic.}

\NFolio{F45}{169}IV. \emph{If the elements \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) of a group \(\mathfrak{H}\) can be divided into complexes, and the elements \(A',\penalty300  B',\penalty300  C',\penalty300  \cdots\) of a group \(\mathfrak{H}'\) into corresponding complexes, so that \(AB\) and \(A'B'\) always belong to corresponding complexes whenever \(A\) and \(A'\) do and \(B\) and \(B'\) do, then the complex \(\mathfrak{G}\) of \(\mathfrak{H}\) containing the principal element is an invariant subgroup of \(\mathfrak{H}\), and the same holds for the corresponding complex \(\mathfrak{G}'\) of \(\mathfrak{H}'\); the groups \(\frac{\mathfrak{H}}{\mathfrak{G}}\) and \(\frac{\mathfrak{H}'}{\mathfrak{G}'}\) are isomorphic, and in them each complex reduces to a single element.}

Let \(\mathfrak{A}\) and \(\mathfrak{B}\) be two groups, \(\mathfrak{C}\) their least common multiple, and \(\mathfrak{D}\) their greatest common divisor. If \(\mathfrak{A}\) commutes with every element \(B\) of \(\mathfrak{B}\), then \(\mathfrak{C} = \mathfrak{A}\mathfrak{B}\), and since \(\mathfrak{A}\) also commutes with every element of \(\mathfrak{A}\), it is an invariant subgroup of \(\mathfrak{C}\). Now \(B^{-1}\mathfrak{D} B\) is the greatest common divisor of \(B^{-1}\mathfrak{A} B = \mathfrak{A}\) and \(B^{-1}\mathfrak{B} B = \mathfrak{B}\), and thus equal to \(\mathfrak{D}\); hence \(\mathfrak{D}\) is an invariant subgroup of \(\mathfrak{B}\). If in equation \Go{en-q-F45-1-3}{(3.)} we have \(\mathfrak{D} B_1 \cdot \mathfrak{D} B_2 = \mathfrak{D} B_3\), then we also have \(\mathfrak{A} B_1 \cdot \mathfrak{A} B_2 = \mathfrak{A} B_3\). Consequently the two groups \(\frac{\mathfrak{C}}{\mathfrak{A}}\) and \(\frac{\mathfrak{B}}{\mathfrak{D}}\) are holohedrically isomorphic (cf. \textsc{Weber}, \emph{Elliptische Functionen,} § 53, 4).

V. \emph{If the group \(\mathfrak{A}\) commutes with every element of the group \(\mathfrak{B}\) and \(\mathfrak{C} = \mathfrak{A}\mathfrak{B}\) is the least common multiple of \(\mathfrak{A}\) and \(\mathfrak{B}\), then the greatest common divisor \(\mathfrak{D}\) of \(\mathfrak{A}\) and \(\mathfrak{B}\) is an invariant subgroup of \(\mathfrak{B}\), and the two groups \(\frac{\mathfrak{C}}{\mathfrak{A}}\) and \(\frac{\mathfrak{B}}{\mathfrak{D}}\) are holohedrically isomorphic.}

On the strength of this theorem I use the equation
\[\frac{\mathfrak{B}}{\mathfrak{A}} = \frac{\mathfrak{C}}{\mathfrak{A}} = \frac{\mathfrak{B}}{\mathfrak{D}}\tag{6.}\]
to define the notation \(\frac{\mathfrak{B}}{\mathfrak{A}}\) also for the case in which the group \(\mathfrak{A}\), without necessarily being a divisor of \(\mathfrak{B}\), commutes with every element of \(\mathfrak{B}\).

The special case of this theorem in which \(\mathfrak{A}\) and \(\mathfrak{B}\) are both invariant subgroups of \(\mathfrak{C}\) is the basis for the proof of the theorem: If a group has two different composition series, then the factor groups arising from one series are, apart from the order in which they occur, holohedrically isomorphic to those arising from the other (\textsc{Hölder}, loc. cit. p. 37). In the proof, \textsc{Hölder}, following C. \textsc{Jordan} and \textsc{Netto}, uses the following theorem in place of the one above:

VI. \emph{If each of the two relatively prime groups \(\mathfrak{A}\) and \(\mathfrak{B}\) commutes with every element of the other, then every element of \(\mathfrak{A}\) commutes with every element of \(\mathfrak{B}\).}

\NFolio{F45}{170}\Head{\SecMark{F45-s2}{§ 2}§ 2.}
The general theorems developed in \Go{en-F45-s1}{§ 1} have many consequences, and I collect a few of them here.

I. \emph{If \(\mathfrak{A}\) is an invariant subgroup of the group \(\mathfrak{H}\), if \(a\) and \(h\) are the orders of \(\mathfrak{A}\) and \(\mathfrak{H}\), and if \(a\) and \(\frac{h}{a}\) are relatively prime, then every subgroup of \(\mathfrak{H}\) whose order is a divisor of \(a\) is a divisor of \(\mathfrak{A}\). Thus \(\mathfrak{H}\) contains only one subgroup of order \(a\), and it consists of all elements of \(\mathfrak{H}\) whose order divides \(a\).}

For let \(\mathfrak{B}\) be a subgroup of \(\mathfrak{H}\) whose order \(b\) divides \(a\). Since \(\mathfrak{A}\) commutes with every element of \(\mathfrak{H}\), the two groups \(\mathfrak{A}\) and \(\mathfrak{B}\) commute. Thus if \(c\) and \(d\) are the orders of their least common multiple \(\mathfrak{C}\) and their greatest common divisor \(\mathfrak{D}\), then \(cd = ab\). Since \(\mathfrak{H}\) is divisible by \(\mathfrak{C}\), \(\frac{h}{a}\) is divisible by \(\frac{c}{a}\). Moreover, \(a\) is divisible by \(b\), and hence also by \(\frac{b}{d}\). Therefore \(\frac{c}{a} = \frac{b}{d}\) is a common divisor of \(\frac{h}{a}\) and \(a\), and so is equal to \(1\). Thus \(b = d\), and the group \(\mathfrak{B} = \mathfrak{D}\) is a divisor of \(\mathfrak{A}\).

If, for example, \(p^\alpha\) is the highest power of the prime number \(p\) that divides the order \(h\) of a group \(\mathfrak{H}\), then \(\mathfrak{H}\) contains a group \(\mathfrak{A}\) of order \(p^\alpha\). The elements of \(\mathfrak{H}\) that commute with \(\mathfrak{A}\) form a group \(\mathfrak{A}'\), whose order \(p^\alpha q\) is a divisor of \(h\). Since \(\mathfrak{A}\) is an invariant subgroup of \(\mathfrak{A}'\) and \(q\) is not divisible by \(p\), it follows from the theorem above that every group of order \(p^\beta\) contained in \(\mathfrak{A}'\) is a divisor of \(\mathfrak{A}\), and that the group \(\mathfrak{A}\) consists of all elements of \(\mathfrak{A}'\) whose order is a power of \(p\) (\textsc{Sylow}, \emph{Théorèmes sur les groupes de substitutions} \textup{[Theorems on Groups of Substitutions]}, Math. Ann. vol. 5, p. 585). Thus if \(H\) is an element of \(\mathfrak{H}\) that commutes with \(\mathfrak{A}'\), then the group \(H^{-1}\mathfrak{A} H\) contained in \(H^{-1}\mathfrak{A}'H = \mathfrak{A}'\) must be equal to \(\mathfrak{A}\), since \(\mathfrak{A}'\) contains only one group of order \(p^\alpha\). Consequently the group \(\mathfrak{A}'\) can never be an invariant subgroup of \(\mathfrak{H}\) if it is distinct from \(\mathfrak{H}\).

II. \emph{If \(\mathfrak{A}\) is an invariant subgroup of \(\mathfrak{B}\) and \(\mathfrak{B}\) an invariant subgroup of \(\mathfrak{C}\), if \(a\) and \(b\) are the orders of \(\mathfrak{A}\) and \(\mathfrak{B}\), and if \(a\) and \(\frac{b}{a}\) are relatively prime, then \(\mathfrak{A}\) is also an invariant subgroup of \(\mathfrak{C}\).}

For let \(C\) be any element of \(\mathfrak{C}\). Since \(\mathfrak{A}\) is a subgroup of \(\mathfrak{B}\), \(C^{-1}\mathfrak{A} C\) is also a subgroup of \(C^{-1}\mathfrak{B} C = \mathfrak{B}\). By I., however, \(\mathfrak{B}\) contains only one subgroup of order \(a\). Thus \(C^{-1}\mathfrak{A} C = \mathfrak{A}\).

More generally, let each group in the sequence \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots \mathfrak{G},\penalty300  \mathfrak{H}\) be an invariant subgroup of the next. If \(a\) and \(\frac{g}{a}\) \NFolio{F45}{171}are relatively prime, then \(\mathfrak{A}\) is also an invariant subgroup of \(\mathfrak{H}\). If \(a\) and \(\frac{h}{a}\) are relatively prime as well, then \(\mathfrak{H}\) contains only one subgroup of order \(a\). It is divisible by every subgroup of \(\mathfrak{H}\) whose order is a divisor of \(a\), and it consists of all elements of \(\mathfrak{H}\) whose order divides \(a\).

III. \emph{If \(p\) is the smallest prime number dividing \(g\) and \(f \leq p\), then a subgroup of order \(g\) in a group of order \(fg\) is always invariant.}

Let the group \(\mathfrak{H}\) of order \(h = fg\) contain a subgroup \(\mathfrak{G}\) of order \(g\). If \(H_1,\penalty300  H_2,\penalty300  \cdots H_m\) form a complete residue system of \(\mathfrak{H}\) (modd. \(\mathfrak{G}, \mathfrak{G}\)), then
\[f = \frac{h}{g} = \frac{g}{d_1} + \frac{g}{d_2} + \cdots + \frac{g}{d_m},\]
where \(d_\mu\) is the order of the greatest common divisor of the groups \(\mathfrak{G}\) and \(H_\mu^{-1}\mathfrak{G} H_\mu\). If \(H_1\) is equivalent to the principal element, then \(d_1 = g\). Each of the numbers \(\frac{g}{d_2}, \cdots \frac{g}{d_m}\) is a divisor of \(g\), and hence either equal to \(1\) or \(\geq p\). But since \(f \leq p\), none of these numbers can be \(\geq p\). Thus \(d_\mu = g\) always, so \(H_\mu^{-1}\mathfrak{G} H_\mu = \mathfrak{G}\), and since \(H_\mu\) can be replaced by any element equivalent to it (modd. \(\mathfrak{G}, \mathfrak{G}\)), we have \(H^{-1}\mathfrak{G} H = \mathfrak{G}\) for every element \(H\) of the group \(\mathfrak{H}\).

For example, every group of order \(p^{\alpha-1}\) contained in a group \(\mathfrak{H}\) of order \(p^\alpha\) is an invariant subgroup of \(\mathfrak{H}\).

If \(f < p\), then \(\mathfrak{H}\) contains only one subgroup of order \(g\), because \(f\) and \(g\) are relatively prime. We can see this directly as follows. Let \(\mathfrak{G}\) and \(\mathfrak{G}_1\) be two subgroups of order \(g\), and let \(c\) and \(d\) be the orders of their least common multiple \(\mathfrak{C}\) and their greatest common divisor \(\mathfrak{D}\). Then \(cd \geq gg\), and since \(\mathfrak{C}\) is contained in \(\mathfrak{H}\), we have \(fg \geq c\), so \(fgd \geq gg\) and \(p > f \geq \frac{g}{d}\). But since \(p\) is the smallest divisor of \(g\) other than \(1\), we have \(d = g\), and thus \(\mathfrak{G}_1 = \mathfrak{G}\).

But the case \(f = p\) can be handled in this way too. If \(\mathfrak{H}\) contains only one subgroup of order \(g\), then it is invariant. But if \(\mathfrak{H}\) contains two distinct ones, \(\mathfrak{G}\) and \(\mathfrak{G}_1\), then \(c > g\), and \(c\) is divisible by \(g\) and is a divisor of \(h = gp\), so \(c = h\) and \(\mathfrak{C} = \mathfrak{H}\). Moreover, \(cd \geq gg\), so \(d \geq \frac{g}{p}\), and \(d < g\), with \(d\) a divisor of \(g\); thus, since \(\frac{g}{p}\) is the greatest proper divisor of \(g\), we have \(d = \frac{g}{p}\). If we now assume that the theorem above has already been proved for groups whose order is \(< h\), then \(\mathfrak{D}\) is an invariant subgroup of \(\mathfrak{G}\) and of \(\mathfrak{G}_1\), hence also of their least common multiple \(\mathfrak{H}\). \NFolio{F45}{172}The group \(\frac{\mathfrak{H}}{\mathfrak{D}}\) has order \(p^2\), so any two of its elements commute. Thus \(\frac{\mathfrak{G}}{\mathfrak{D}}\) is an invariant subgroup of \(\frac{\mathfrak{H}}{\mathfrak{D}}\), and consequently \(\mathfrak{G}\) is an invariant subgroup of \(\mathfrak{H}\) as well. The theorem thus proved can be generalized as follows:

IV. \emph{If the order of a group \(\mathfrak{H}\) having a subgroup \(\mathfrak{G}\) of order \(ab\) is \(anb\), with every prime number dividing \(a\) being \(< n\) and every prime number dividing \(b\) being \(\geq n\), then \(\mathfrak{G}\) contains a group that is an invariant subgroup of \(\mathfrak{H}\) and whose order is divisible by \(b\).}

Let \(p,\penalty300  p_1,\penalty300  p_2,\penalty300  \cdots\) be the distinct prime numbers dividing \(b\), let \(p^\alpha\) be the highest power of \(p\) dividing \(b\), and let \(\mathfrak{P}\) be a group of order \(p^\alpha\) contained in \(\mathfrak{G}\). If \(H_1,\penalty300  H_2,\penalty300  \cdots H_m\) then form a complete residue system of \(\mathfrak{H}\) (modd. \(\mathfrak{P}, \mathfrak{G}\)), we have
\[n = \frac{h}{ab} = \frac{p^\alpha}{p^{\delta_1}} + \frac{p^\alpha}{p^{\delta_2}} + \cdots + \frac{p^\alpha}{p^{\delta_m}},\]
where \(p^{\delta_\mu}\) is the order of the greatest common divisor of the groups \(H_\mu^{-1}\mathfrak{P} H_\mu\) and \(\mathfrak{G}\). If \(H_1\) is equivalent to the principal element, then \(\delta_1 = \alpha\). If \(\delta_\mu < \alpha\), then by hypothesis \(p^{\alpha-\delta_\mu} \geq p \geq n\), whereas the equation above gives \(n \geq 1 + p^{\alpha-\delta_\mu}\). Thus \(\delta_\mu = \alpha\) always, so \(\mathfrak{G}\) is divisible by \(H_\mu^{-1}\mathfrak{P} H_\mu\). But \(H_\mu\) can be replaced by any element equivalent to it (modd. \(\mathfrak{P}, \mathfrak{G}\)). Thus as \(H\) runs through all the elements of \(\mathfrak{H}\), we see that \(\mathfrak{G}\) is divisible by each of the groups \(H^{-1}\mathfrak{P} H\), and hence also by their least common multiple \(\mathfrak{M}\), an invariant subgroup of \(\mathfrak{H}\) whose order is divisible by \(p^\alpha\). If in this way the groups \(\mathfrak{M},\penalty300  \mathfrak{M}_1,\penalty300  \mathfrak{M}_2,\penalty300  \cdots\) correspond to the prime numbers \(p,\penalty300  p_1,\penalty300  p_2,\penalty300  \cdots\), then \(\mathfrak{G}\) is divisible by each of these groups, and consequently by their least common multiple, an invariant subgroup of \(\mathfrak{H}\) whose order is divisible by \(b\).

If, for example, \(p\) is a prime number dividing \(h\) and \(\frac{h}{p}\) is divisible by a prime number that is \(\geq p\), then a simple group of order \(h\) cannot have a subgroup of order \(\frac{h}{p}\).

V. \emph{If \(p^\alpha\) is the highest power of the prime number \(p\) dividing the order of a group \(\mathfrak{H}\), if \(\gamma < \alpha\), and if \(\mathfrak{C}\) is a subgroup of \(\mathfrak{H}\) of order \(p^\gamma\), then the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{C}\) form a group \(\mathfrak{C}'\) whose order \(c'\) contains the prime number \(p\) to a power higher than the \(\gamma\)th. If \(c'\) is not divisible by \(p^\alpha\), then \(\mathfrak{C}'\) contains at least one group distinct from \(\mathfrak{C}\) that is conjugate to \(\mathfrak{C}\) with respect to \(\mathfrak{H}\).}

If \(H_1,\penalty300  H_2,\penalty300  \cdots H_m\) form a complete residue system of \(\mathfrak{H}\) (modd. \(\mathfrak{C}, \mathfrak{C}'\)), \NFolio{F45}{173}then
\[\frac{h}{c'} = \frac{p^\gamma}{p^{\delta_1}} + \frac{p^\gamma}{p^{\delta_2}} + \cdots + \frac{p^\gamma}{p^{\delta_m}},\]
where \(p^{\delta_\mu}\) is the order of the greatest common divisor of \(H_\mu^{-1}\mathfrak{C} H_\mu\) and \(\mathfrak{C}'\). If \(H_1\) is equivalent to the principal element, then \(\delta_1 = \gamma\). But if \(\mu > 1\), then by \Go{en-F45-s1}{§ 1}, \(H_\mu^{-1}\mathfrak{C} H_\mu\) is distinct from \(\mathfrak{C}\). If \(c'\) is divisible by \(p^\alpha\), then by hypothesis \(\alpha > \gamma\). But if \(c'\) is not divisible by \(p^\alpha\), then \(\frac{h}{c'}\) is divisible by \(p\), so by the formula above \(p^{\gamma-\delta_2}, \cdots p^{\gamma-\delta_m}\) cannot all be divisible by \(p\). Consequently for at least one index \(\mu\) we must have \(\delta_\mu = \gamma\), so \(\mathfrak{C}'\) is divisible by \(H_\mu^{-1}\mathfrak{C} H_\mu\). Now \(\mathfrak{C}\) is an invariant subgroup of \(\mathfrak{C}'\). Thus if \(c'\) did not contain the prime factor \(p\) to a power higher than the \(\gamma\)th, then by Theorem I. there would be no more than one group \(\mathfrak{C}\) of order \(p^\gamma\) in \(\mathfrak{C}'\).

VI. \emph{If the group \(\mathfrak{A}\) of order \(p^\alpha\) is divisible by the group \(\mathfrak{C}\) of order \(p^\gamma\), and if \(\alpha > \beta > \gamma\), then there is a group \(\mathfrak{B}\) of order \(p^\beta\) contained in \(\mathfrak{A}\) and containing \(\mathfrak{C}\). If \(\mathfrak{C}\) is an invariant subgroup of \(\mathfrak{A}\), there is a group \(\mathfrak{B}\) that is also an invariant subgroup of \(\mathfrak{A}\).}

If the order of a group is a power of the prime number \(p\), so too is the order of each of its elements \(Q\), say \(p^\lambda\). Then \(Q^{p^{\lambda-1}} = P\) has order \(p\), and the powers of \(P\) form a subgroup of order \(p\).

If the elements of \(\mathfrak{A}\) that commute with \(\mathfrak{C}\) form a group \(\mathfrak{C}'\) of order \(p^{\gamma'}\), then by V. we have \(\gamma' > \gamma\) (cf. also \textsc{Netto}, \emph{Untersuchungen aus der Theorie der Substitutionengruppen} \textup{[Investigations from the Theory of Substitution Groups]}, \textsc{Crelle}'s Journ. vol. 103, p. 335, note). The group \(\frac{\mathfrak{C}'}{\mathfrak{C}}\) of order \(p^{\gamma'-\gamma}\) contains a group \(\frac{\mathfrak{C}_1}{\mathfrak{C}}\) of order \(p\). Thus in \(\mathfrak{A}\) there is a group \(\mathfrak{C}_1\) of order \(p^{\gamma+1}\) divisible by \(\mathfrak{C}\), likewise a group \(\mathfrak{C}_2\) of order \(p^{\gamma+2}, \cdots\) divisible by \(\mathfrak{C}_1\), and so on, finally a group \(\mathfrak{B}\) divisible by \(\mathfrak{C}\).

A group \(\mathfrak{A}\) of order \(p^\alpha\) contains an element \(P\) of order \(p\) that commutes with every element of \(\mathfrak{A}\): If two elements of \(\mathfrak{A}\) are conjugate to a third (with respect to \(\mathfrak{A}\)), they are also conjugate to each other. Thus we can divide the elements of \(\mathfrak{A}\) into classes of conjugate elements. Let \(m\) be their number and let \(A_\mu\) be an element of the \(\mu\)\textsuperscript{th} class. If the elements of \(\mathfrak{A}\) commuting with \(A_\mu\) form a group of order \(p^{\alpha_\mu}\), then the \(\mu\)\textsuperscript{th} class consists of \(p^{\alpha-\alpha_\mu}\) distinct elements (cf. my paper \emph{\Go{en-F33}{Neuer Beweis des \textsc{Sylow}'schen Satzes}}, \textsc{Crelle}'s Journ. vol. 100, p. 181, [2]). Consequently
\[p^\alpha = p^{\alpha-\alpha_1} + p^{\alpha-\alpha_2} + \cdots + p^{\alpha-\alpha_m}.\]
\NFolio{F45}{174}If the principal element belongs to the first class, then \(\alpha_1 = \alpha\). Hence there must be at least one other index \(\mu > 1\) for which \(\alpha_\mu = \alpha\). Then \(A_\mu\) commutes with every element of \(\mathfrak{A}\), and so does every power of \(A_\mu\) (\textsc{Sylow}, loc. cit. § 3).

The powers of \(P\) form a group \(\mathfrak{P}_1\) of order \(p\) that is an invariant subgroup of \(\mathfrak{A}\). Likewise \(\frac{\mathfrak{A}}{\mathfrak{P}_1}\) has an invariant subgroup \(\frac{\mathfrak{P}_2}{\mathfrak{P}_1}\) of order \(p\), so \(\mathfrak{A}\) has an invariant subgroup \(\mathfrak{P}_2\) of order \(p^2\), and so on. If \(\gamma < \beta < \alpha\) and \(\mathfrak{C}\) is an invariant subgroup of \(\mathfrak{A}\) of order \(p^\gamma\), then \(\frac{\mathfrak{A}}{\mathfrak{C}}\) has an invariant subgroup \(\frac{\mathfrak{B}}{\mathfrak{C}}\) of order \(p^{\beta-\gamma}\), so \(\mathfrak{A}\) has an invariant subgroup of order \(p^\beta\) divisible by \(\mathfrak{C}\).

VII. \emph{If \(p^\alpha\) is the highest power of the prime number \(p\) dividing the order of a group \(\mathfrak{H}\), then any two groups of order \(p^\alpha\) contained in \(\mathfrak{H}\) are conjugate with respect to \(\mathfrak{H}\); and every subgroup of \(\mathfrak{H}\) whose order is a power of \(p\) is contained in a subgroup of \(\mathfrak{H}\) of order \(p^\alpha\).}

Let \(\beta \leq \alpha\), and let \(\mathfrak{A}\) and \(\mathfrak{B}\) be any two groups of orders \(p^\alpha\) and \(p^\beta\) contained in \(\mathfrak{H}\). If \(H_1,\penalty300  H_2,\penalty300  \cdots H_m\) form a complete residue system of \(\mathfrak{H}\) (modd. \(\mathfrak{A}, \mathfrak{B}\)), then
\[\frac{h}{p^\alpha} = \frac{p^\beta}{p^{\delta_1}} + \frac{p^\beta}{p^{\delta_2}} + \cdots + \frac{p^\beta}{p^{\delta_m}},\]
where \(p^{\delta_\mu}\) is the order of the greatest common divisor of the two groups \(\mathfrak{A}_\mu = H_\mu^{-1}\mathfrak{A} H_\mu\) and \(\mathfrak{B}\). On the left-hand side of this equation is a number not divisible by \(p\). Thus the \(m\) terms on the right-hand side cannot all be divisible by \(p\). Consequently for at least one value of \(\mu\) we have \(\delta_\mu = \beta\), and then \(\mathfrak{A}_\mu\) is divisible by \(\mathfrak{B}\). If \(\beta = \alpha\), then \(\mathfrak{A}_\mu = \mathfrak{B}\): the groups \(\mathfrak{A}\) and \(\mathfrak{B}\) are conjugate with respect to \(\mathfrak{H}\), that is, there is an element \(H\) in \(\mathfrak{H}\) such that \(H^{-1}\mathfrak{A} H = \mathfrak{B}\) (\textsc{Sylow}, loc. cit. § 2).

VIII. \emph{If \(p^\alpha\) is the highest power of the prime number \(p\) dividing the order \(h\) of a group \(\mathfrak{H}\), then the number of distinct subgroups of order \(p^\alpha\) contained in \(\mathfrak{H}\) is}
\[\frac{h}{p'} \equiv 1 \pmod{p^{\alpha-\delta}},\]
\emph{provided that the order of the greatest common divisor of any two distinct such groups is always \(\leq p^\delta\).}

Let \(\mathfrak{P}\) be a group of order \(p^\alpha\) contained in \(\mathfrak{H}\). The elements of \(\mathfrak{H}\) that commute with \(\mathfrak{P}\) form a group \(\mathfrak{P}'\) whose order \(p'\) is divisible by \(p^\alpha\). If \(h = p'r\) and
\[\mathfrak{H} = \mathfrak{P}'H_1 + \mathfrak{P}'H_2 + \cdots + \mathfrak{P}'H_r,\]
\NFolio{F45}{175}then \(\mathfrak{H}\) contains exactly \(r\) distinct subgroups of order \(p^\alpha\), all conjugate to \(\mathfrak{P}\), namely
\[H_1^{-1}\mathfrak{P}H_1,\; H_2^{-1}\mathfrak{P}H_2, \cdots H_r^{-1}\mathfrak{P}H_r, \tag{1.}\]
and their corresponding groups \(\mathfrak{P}'\) are
\[H_1^{-1}\mathfrak{P}'H_1,\; H_2^{-1}\mathfrak{P}'H_2, \cdots H_r^{-1}\mathfrak{P}'H_r. \tag{2.}\]

It follows incidentally that the number \(p'\) is independent of the choice of the group \(\mathfrak{P}\). Now if \(H_1,\penalty300  H_2,\penalty300  \cdots H_m\) form a complete residue system of \(\mathfrak{H}\) (modd. \(\mathfrak{P}', \mathfrak{P}\)), then
\[\frac{h}{p'} = \frac{p^\alpha}{p^{\delta_1}} + \frac{p^\alpha}{p^{\delta_2}} + \cdots + \frac{p^\alpha}{p^{\delta_m}},\]
where \(p^{\delta_\mu}\) is the order of the greatest common divisor of \(\mathfrak{P}\) and \(H_\mu^{-1}\mathfrak{P}'H_\mu\). But by I. the elements of \(H_\mu^{-1}\mathfrak{P}'H_\mu\) whose order divides \(p^\alpha\) form the group \(H_\mu^{-1}\mathfrak{P} H_\mu\). Thus \(p^{\delta_\mu}\) is also the order of the greatest common divisor \(\mathfrak{D}_\mu\) of \(\mathfrak{P}\) and \(H_\mu^{-1}\mathfrak{P} H_\mu\). If \(H_1\) is equivalent to the principal element, then \(\mathfrak{D}_1 = \mathfrak{P}\), so \(\delta_1 = \alpha\). But if \(\mu > 1\), then \(H_\mu^{-1}\mathfrak{P} H_\mu\) is distinct from \(\mathfrak{P}\). Hence \(\delta_\mu \leq \delta\), and consequently by the formula above,
\[\frac{h}{p'} \equiv 1 \pmod{p^{\alpha-\delta}}. \tag{3.}\]
Since \(\delta < \alpha\) always, in any case (\textsc{Sylow}, loc. cit. p. 586)
\[\frac{h}{p'} \equiv 1 \pmod{p}. \tag{4.}\]
The generalization of this formula stated in the theorem above can be found, though not fully formulated, in \textsc{Sylow}'s paper \emph{Sur les groupes transitifs, dont le degré est le carré d'un nombre premier} \textup{[On the Transitive Groups Whose Degree Is the Square of a Prime Number]}, Acta Math. vol. 11 (e.g. p. 215).

IX. \emph{If \(p^\alpha\) is the highest power of the prime number \(p\) dividing the order of a group \(\mathfrak{H}\), if the elements of \(\mathfrak{H}\) that commute with a subgroup of order \(p^\alpha\) form the group \(\mathfrak{P}'\), and if the elements of \(\mathfrak{H}\) whose order is a power of \(p\) generate the group \(\mathfrak{M}\), then \(\mathfrak{H} = \mathfrak{M}\mathfrak{P}'\) is the least common multiple of \(\mathfrak{M}\) and \(\mathfrak{P}'\).}

Let \(H\) be any element of \(\mathfrak{H}\), let \(\mathfrak{P}\) be a group of order \(p^\alpha\) contained in \(\mathfrak{H}\), and let \(H^{-1}\mathfrak{P} H = \mathfrak{P}_1\).

The groups \(\mathfrak{P}\) and \(\mathfrak{P}_1\) are both contained in \(\mathfrak{M}\), and their order \(p^\alpha\) is the highest power of \(p\) dividing the order of \(\mathfrak{M}\). By VII. there is therefore an element \(M\) in \(\mathfrak{M}\) such that \(M^{-1}\mathfrak{P} M = \mathfrak{P}_1\). Consequently
\[\mathfrak{P}(HM^{-1}) = (\mathfrak{P}H)M^{-1} = (H\mathfrak{P}_1)M^{-1} = H(\mathfrak{P}_1M^{-1}) = H(M^{-1}\mathfrak{P}) = (HM^{-1})\mathfrak{P},\]
so \(HM^{-1} = P'\) commutes with the group \(\mathfrak{P}\) and belongs \NFolio{F45}{176}to the group \(\mathfrak{P}'\). Since the equation \(H = P'M\) holds for every element \(H\) of \(\mathfrak{H}\), we have \(\mathfrak{H} = \mathfrak{P}'\mathfrak{M}\) and, since \(\mathfrak{H}\) is a group, also \(\mathfrak{H} = \mathfrak{M}\mathfrak{P}'\). The group \(\mathfrak{M}\) is an invariant subgroup of \(\mathfrak{H}\) and thus commutes with every element of \(\mathfrak{H}\) (and of \(\mathfrak{P}'\)). It is the least common multiple of all groups conjugate to \(\mathfrak{P}\), or equivalently the smallest invariant subgroup of \(\mathfrak{H}\) that is divisible by \(\mathfrak{P}\), or whose order is divisible by \(p^\alpha\).

\Head{\SecMark{F45-s3}{§ 3}§ 3.}
\emph{Let \(p^\alpha\) be the highest power of the prime number \(p\) dividing the order of a group \(\mathfrak{H}\), let \(\mathfrak{A}\) be any group of order \(p^\alpha\) contained in \(\mathfrak{H}\), and let \(p^\delta\) be the order of the greatest common divisor \(\mathfrak{D}\) of two distinct groups \(\mathfrak{A}\) chosen so that \(\delta\) is as large as possible. If the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{D}\) form the group \(\mathfrak{D}'\) of order \(d'\), let \(p^\beta\) be the highest power of \(p\) dividing \(d'\), and let \(\mathfrak{B}\) be any group of order \(p^\beta\) contained in \(\mathfrak{D}'\).}

\emph{Then \(\mathfrak{D}\) is a divisor of every group \(\mathfrak{B}\) contained in \(\mathfrak{D}'\), and the greatest common divisor of any two distinct ones. Every invariant subgroup of \(\mathfrak{D}'\) whose order is a power of \(p\) is a divisor of \(\mathfrak{D}\). We have \(\beta > \delta\), the group \(\mathfrak{B}\) is not an invariant subgroup of \(\mathfrak{D}'\), and \(d'\) is divisible by at least one prime number other than \(p\).}

\emph{Every group \(\mathfrak{B}\) is contained in one and only one group \(\mathfrak{A}\), and every group \(\mathfrak{A}\) divisible by \(\mathfrak{D}\) contains one and only one group \(\mathfrak{B}\), which is the greatest common divisor of \(\mathfrak{A}\) and \(\mathfrak{D}'\). The number of groups \(\mathfrak{A}\) divisible by \(\mathfrak{D}\) is equal to the number of groups \(\mathfrak{B}\). It is \(\equiv 1 \pmod{p^{\beta-\delta}}\) and \(> p^{\beta-\delta}\).}

\emph{Apart from the elements of \(\mathfrak{D}'\) itself, there is no element of \(\mathfrak{H}\) that commutes with \(\mathfrak{D}'\). Every element of \(\mathfrak{H}\) that commutes with \(\mathfrak{B}\) also commutes with the group \(\mathfrak{A}\) that is divisible by \(\mathfrak{B}\). Every element of \(\mathfrak{D}'\) that commutes with \(\mathfrak{A}\) also commutes with \(\mathfrak{B}\). If the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{A}\) form the group \(\mathfrak{A}'\), and the elements of \(\mathfrak{D}'\) that commute with \(\mathfrak{B}\) form the group \(\mathfrak{B}'\), then \(\mathfrak{B}'\) is the greatest common divisor of \(\mathfrak{A}'\) and \(\mathfrak{D}'\).}

We assume that there are two distinct subgroups \(\mathfrak{A}\) of order \(p^\alpha\) in \(\mathfrak{H}\), so that \(\mathfrak{A}\) is not an invariant subgroup of \(\mathfrak{H}\). (The theorem above holds in this case too, if we set \(\mathfrak{D} = \mathfrak{A}\).) If \(\mathfrak{C}\) is a group of order \(p^\gamma\) contained in \(\mathfrak{H}\), there is a group \(\mathfrak{A}\) of order \(p^\alpha\) in \(\mathfrak{H}\) that is divisible by \(\mathfrak{C}\). If \(\mathfrak{C} = \mathfrak{D}\), then \(\mathfrak{H}\) contains a second group \(\mathfrak{A}_1\) of order \(p^\alpha\), distinct from \(\mathfrak{A}\), that is divisible by \(\mathfrak{C}\). But if \(\gamma > \delta\), this is not the case, for otherwise \(\mathfrak{A}\) and \(\mathfrak{A}_1\) would \NFolio{F45}{177}have a divisor \(\mathfrak{C}\) of order \(p^\gamma > p^\delta\) in common. The group \(\mathfrak{A}\) is thus completely determined by the group \(\mathfrak{C}\) contained in it.

Let \(\mathfrak{A}\) be any group of order \(p^\alpha\) contained in \(\mathfrak{H}\) and divisible by \(\mathfrak{D}\). If the elements of \(\mathfrak{A}\) that commute with \(\mathfrak{D}\) form the group \(\mathfrak{C}\) of order \(p^\gamma\), then \(\gamma > \delta\) by Theorem V. of \Go{en-F45-s2}{§ 2}. Since \(\mathfrak{D}'\) contains all elements of \(\mathfrak{H}\) that commute with \(\mathfrak{D}\), \(\mathfrak{C}\) is a divisor of \(\mathfrak{D}'\), namely the greatest common divisor of \(\mathfrak{A}\) and \(\mathfrak{D}'\). Consequently there is in \(\mathfrak{D}'\) a group \(\mathfrak{B}\) of order \(p^\beta\) that is divisible by \(\mathfrak{C}\), and \(\beta \geq \gamma > \delta\). Thus \(\mathfrak{H}\) contains one and only one group of order \(p^\alpha\) divisible by \(\mathfrak{B}\). This group is also divisible by \(\mathfrak{C}\), so it must be the group \(\mathfrak{A}\), since no other group of order \(p^\alpha\) divisible by \(\mathfrak{C}\) exists in \(\mathfrak{H}\). But if \(\mathfrak{A}\) and \(\mathfrak{D}'\) are divisible by \(\mathfrak{B}\), then their greatest common divisor \(\mathfrak{C}\) is also divisible by \(\mathfrak{B}\); since, on the other hand, \(\mathfrak{B}\) is divisible by \(\mathfrak{C}\), we have \(\mathfrak{B} = \mathfrak{C}\) and \(\beta = \gamma\). Thus to each group \(\mathfrak{A}\) there corresponds one and only one group \(\mathfrak{B}\), which is the greatest common divisor of \(\mathfrak{A}\) and \(\mathfrak{D}'\).

If \(\mathfrak{G}\) is an invariant subgroup of \(\mathfrak{D}'\) whose order is a power of \(p\), there is a group \(\mathfrak{B}_1\) of order \(p^\beta\) in \(\mathfrak{D}'\) that is divisible by \(\mathfrak{G}\). But since \(p^\beta\) is the highest power of \(p\) dividing \(d'\), the groups \(\mathfrak{B}\) and \(\mathfrak{B}_1\) are conjugate, and \(\mathfrak{B} = D^{-1}\mathfrak{B}_1D\) for some element \(D\) of \(\mathfrak{D}'\). Thus \(\mathfrak{B}\), and hence every group of order \(p^\beta\) contained in \(\mathfrak{D}'\), is divisible by \(D^{-1}\mathfrak{G} D = \mathfrak{G}\). Since \(\mathfrak{D}\) is an invariant subgroup of order \(p^\delta\) of \(\mathfrak{D}'\), it follows that \(\mathfrak{D}\) is a common divisor of all the groups \(\mathfrak{B}\). Because \(\beta > \delta\), there is one and only one group \(\mathfrak{A}\) of order \(p^\alpha\) in \(\mathfrak{H}\) that is divisible by \(\mathfrak{B}\), and it, like \(\mathfrak{B}\), is divisible by \(\mathfrak{D}\).

Thus since the groups \(\mathfrak{A}\) and \(\mathfrak{B}\) can be put in one-to-one correspondence, the number of groups \(\mathfrak{A}\) of order \(p^\alpha\) contained in \(\mathfrak{H}\) and divisible by \(\mathfrak{D}\) is equal to the number of groups of order \(p^\beta\) contained in \(\mathfrak{D}'\). Any two distinct groups \(\mathfrak{B}\) and \(\mathfrak{B}_1\) have the common divisor \(\mathfrak{D}\) but no larger one, for otherwise their corresponding groups \(\mathfrak{A}\) and \(\mathfrak{A}_1\), which are distinct, would also have a divisor in common whose order would be \(> p^\delta\). Thus the number \(\delta\) has the same meaning for the group \(\mathfrak{D}'\) as for the group \(\mathfrak{H}\). By Theorem VIII. of \Go{en-F45-s2}{§ 2} the number of groups \(\mathfrak{B}\) (or \(\mathfrak{A}\)) is therefore \(\equiv 1 \pmod{p^{\beta-\delta}}\).

At the same time \(\mathfrak{D}\) is the greatest common divisor of all the groups \(\mathfrak{B},\penalty300  \mathfrak{B}_1,\penalty300  \mathfrak{B}_2,\penalty300  \cdots\) of order \(p^\beta\) contained in \(\mathfrak{D}'\). Thus if \(\mathfrak{G}\) is any invariant subgroup of \(\mathfrak{D}'\) whose order is a power of \(p\), then \(\mathfrak{G}\), being a common divisor of all these groups, is contained in \(\mathfrak{D}\). Now since \(\beta > \delta\), \(\mathfrak{B}\) is not a divisor of \(\mathfrak{D}\) and so \NFolio{F45}{178}cannot be an invariant subgroup of \(\mathfrak{D}'\). That \(\mathfrak{D}'\) contains more than one group \(\mathfrak{B}\) of order \(p^\beta\) also follows from the results found for the number of groups \(\mathfrak{B}\). In particular we cannot have \(\mathfrak{B} = \mathfrak{D}'\). Thus \(d' > p^\beta\), and since \(p^\beta\) is the highest power of \(p\) dividing \(d'\), \(d'\) must also be divisible by at least one prime number other than \(p\).

If \(H\) is an element of \(\mathfrak{H}\) commuting with \(\mathfrak{D}'\), then \(H^{-1}\mathfrak{D} H\) is an invariant subgroup of \(H^{-1}\mathfrak{D}'H = \mathfrak{D}'\) of order \(p^\delta\). It is thus a divisor of \(\mathfrak{D}\), and hence \(H^{-1}\mathfrak{D} H = \mathfrak{D}\). Consequently \(H\) is contained in \(\mathfrak{D}'\). The number of elements of \(\mathfrak{H}\) commuting with \(\mathfrak{D}'\) is therefore equal to \(d'\). Thus the number of distinct subgroups of \(\mathfrak{H}\) conjugate to \(\mathfrak{D}'\) is equal to \(\frac{h}{d'}\). The group \(\mathfrak{D}'\) can never be an invariant subgroup of \(\mathfrak{H}\) if it is distinct from \(\mathfrak{H}\).

Let \(H\) be an element of \(\mathfrak{H}\) commuting with \(\mathfrak{B}\). If \(\mathfrak{A}\) is divisible by \(\mathfrak{B}\), then \(H^{-1}\mathfrak{A} H\) is also divisible by \(H^{-1}\mathfrak{B} H = \mathfrak{B}\). But since there is only one group of order \(p^\alpha\) in \(\mathfrak{H}\) divisible by \(\mathfrak{B}\), we have \(H^{-1}\mathfrak{A} H = \mathfrak{A}\), so \(H\) is contained in \(\mathfrak{A}'\).

Conversely, if \(H\) belongs to the group \(\mathfrak{A}'\), then \(H^{-1}\mathfrak{A} H = \mathfrak{A}\) is divisible by \(H^{-1}\mathfrak{B} H\). If \(H\) is also an element of \(\mathfrak{D}'\), then \(\mathfrak{D}'\) is divisible by \(H^{-1}\mathfrak{B} H\) as well. But there is only one group of order \(p^\beta\) in \(\mathfrak{D}'\) that is contained in \(\mathfrak{A}\). Consequently \(H^{-1}\mathfrak{B} H = \mathfrak{B}\), so \(H\) is contained in \(\mathfrak{B}'\).

\Head{\SecMark{F45-s4}{§ 4}§ 4.}
Let the group \(\mathfrak{G}\) of order \(g\) be contained in the group \(\mathfrak{H}\) of order \(h = gn\), and let\FA{q-F45-4-1}
\[\mathfrak{H} = \mathfrak{G}H_1 + \mathfrak{G}H_2 + \cdots + \mathfrak{G}H_n. \tag{1.}\]
If \(A\) is an element of \(\mathfrak{H}\), then \(\mathfrak{H} A = \mathfrak{H}\), and consequently\FA{q-F45-4-2}
\[\mathfrak{H} = \mathfrak{G}H_1A + \mathfrak{G}H_2A + \cdots + \mathfrak{G}H_nA. \tag{2.}\]
The \(n\) complexes in this equation are all distinct from one another and therefore agree with those in equation \Go{en-q-F45-4-1}{(1.)}, apart from their order. In this way each element \(A\) is assigned a permutation of the \(n\) complexes \Go{en-q-F45-4-1}{(1.)}, which I will denote by \(a\). If the permutation \(b\) corresponds to the element \(B\), then the permutation \(ab\) corresponds to the element \(AB\), and so a group of permutations corresponds to the group \(\mathfrak{H}\). The elements corresponding to the identity permutation are all those \(A\) for which \(\mathfrak{G} H_\nu A = \mathfrak{G} H_\nu\) for every value of \(\nu\). Since \(H_\nu\) can be replaced by any equivalent element \(H\) (mod. \(\mathfrak{G}\)), \NFolio{F45}{179}these are the elements for which \((H^{-1}\mathfrak{G} H)A = H^{-1}\mathfrak{G} H\) for every element \(H\) of \(\mathfrak{H}\). By \Go{en-q-F45-1-1}{(1.)}, \Go{en-F45-s1}{§ 1}, \(A\) is therefore contained in the group \(H^{-1}\mathfrak{G} H\). As \(H\) runs through all the elements of \(\mathfrak{H}\), \(H^{-1}\mathfrak{G} H\) runs through all the groups conjugate to \(\mathfrak{G}\) (in \(\mathfrak{H}\)). The greatest common divisor \(\mathfrak{D}\) of all these conjugate groups is an invariant subgroup of \(\mathfrak{H}\) and is at the same time the greatest group contained in \(\mathfrak{G}\) that is an invariant subgroup of \(\mathfrak{H}\) (cf. \textsc{Camille Jordan}, Traité des substitutions \textup{[Treatise on Substitutions]}, 368). The two groups \(\mathfrak{h}\) and \(\frac{\mathfrak{H}}{\mathfrak{D}}\) are therefore (holohedrically) isomorphic. This gives the theorem:

I. \emph{If the group \(\mathfrak{G}\) of order \(g\) is contained in the group \(\mathfrak{H}\) of order \(h\), and if \(\mathfrak{D}\) is the greatest invariant subgroup of \(\mathfrak{H}\) contained in \(\mathfrak{G}\), then the group \(\frac{\mathfrak{H}}{\mathfrak{D}}\) can be represented as a transitive group of permutations of \(\frac{h}{g}\) symbols.}

If \(\mathfrak{D}\) is the principal group \(\mathfrak{E}\), so that \(\mathfrak{G}\) contains no group other than the principal group that is an invariant subgroup of \(\mathfrak{H}\), then \(\mathfrak{H}\) can be represented as a transitive group \(\mathfrak{h}\) of permutations of \(\frac{h}{g} = n\) symbols. Conversely, if \(\mathfrak{h}\) is a transitive group of permutations of \(n\) symbols, hence of degree \(n\) and order \(h\), and if the permutations that leave a given symbol unchanged form the group \(\mathfrak{g}\) of order \(g = \frac{h}{n}\), then \(\mathfrak{g}\) contains no group other than the principal group that is an invariant subgroup of \(\mathfrak{h}\).

If \(\mathfrak{D} = \mathfrak{E}\) and there is a group \(\mathfrak{A}\), distinct from \(\mathfrak{G}\) and \(\mathfrak{H}\), that is contained in \(\mathfrak{H}\) and contains \(\mathfrak{G}\), then \(\mathfrak{h}\) is \emph{imprimitive}. But if there is no such group \(\mathfrak{A}\), then \(\mathfrak{h}\) is \emph{primitive} (\textsc{Dyck}, Math. Ann. vol. 22). The group \(\mathfrak{A}\) need not meet the condition \((\mathfrak{D} = \mathfrak{E})\) that \(\mathfrak{G}\) must satisfy: the greatest common divisor of all the groups conjugate to \(\mathfrak{A}\) may be an invariant subgroup of \(\mathfrak{H}\) other than \(\mathfrak{E}\). If it is equal to \(\mathfrak{E}\), then \(\mathfrak{H}\) can be represented as a transitive group of permutations of \(\frac{h}{a} < \frac{h}{g}\) symbols. An imprimitive group of degree \(n\) is thus either composite or isomorphic to a transitive group whose degree is a proper divisor of \(n\). The group \(\mathfrak{A}\) consists of several of the complexes \(\mathfrak{G} H_1,\penalty300  \mathfrak{G} H_2,\penalty300  \cdots \mathfrak{G} H_n\), but does not contain them all. One of these complexes, the one that contains the principal element, is equal to \(\mathfrak{G}\), say \(\mathfrak{G} H_1\). Besides this one, \(\mathfrak{A}\) contains at least one other, say \(\mathfrak{G} H_2\), and hence also the element \(H_2\) and the group \(H_2^{-1}\mathfrak{G} H_2\). These observations give the following two criteria:

\NFolio{F45}{180}For \(\mathfrak{h}\) to be primitive, it is necessary and sufficient that each of the \(n-1\) complexes \(\mathfrak{G} H_2, \cdots \mathfrak{G} H_n\) generate the group \(\mathfrak{H}\). If \(\mathfrak{h}\) is imprimitive, at least one of these complexes generates a group \(\mathfrak{A}\), distinct from \(\mathfrak{G}\) and \(\mathfrak{H}\), that is a divisor of \(\mathfrak{H}\) and a multiple of \(\mathfrak{G}\) (\textsc{Rudio}, \emph{Über primitive Gruppen} \textup{[On Primitive Groups]}, \textsc{Crelle's} Journ. vol. 102, I).

If the order of \(\mathfrak{H}\) is a prime number, then \(\mathfrak{h}\) is always primitive. For a group \(\mathfrak{h}\) whose order is not a prime number to be primitive, it is necessary and sufficient that the least common multiple of \(\mathfrak{G}\) and \(H^{-1}\mathfrak{G} H\) always equal \(\mathfrak{H}\) whenever \(H\) is an element of \(\mathfrak{H}\) not contained in \(\mathfrak{G}\). For suppose that for a particular \(H\) the least common multiple of \(\mathfrak{G}\) and \(H^{-1}\mathfrak{G} H\) is \(\mathfrak{C} < \mathfrak{H}\). If \(H^{-1}\mathfrak{G} H\) is distinct from \(\mathfrak{G}\), then \(\mathfrak{C} > \mathfrak{G}\). But if \(H^{-1}\mathfrak{G} H = \mathfrak{G}\), then \(H\) belongs to the group \(\mathfrak{G}'\) formed by all the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{G}\). The group \(\mathfrak{G}'\) contains \(\mathfrak{G}\) and the element \(H\), which does not belong to \(\mathfrak{G}\), so \(\mathfrak{G}' > \mathfrak{G}\). If instead of \(\mathfrak{G}' < \mathfrak{H}\) we had \(\mathfrak{G}' = \mathfrak{H}\), then \(\mathfrak{G}\) would be an invariant subgroup of \(\mathfrak{H}\), so that, since \(\mathfrak{D} = \mathfrak{E}\), we would have \(\mathfrak{G} = \mathfrak{E}\). If the order of \(\mathfrak{H}\) is not a prime number, then \(\mathfrak{H}\) contains a subgroup \(\mathfrak{A}\) distinct from \(\mathfrak{E} = \mathfrak{G}\) and \(\mathfrak{H}\) (cf. \textsc{Rudio}, loc. cit. p. 3; \textsc{Netto} loc. cit. § 6).

A particularly important representation of a group \(\mathfrak{H}\) comes from choosing \(\mathfrak{G} = \mathfrak{E}\). As we have just seen, \(\mathfrak{h}\) is then imprimitive unless \(h\) is a prime number. Every permutation of \(\mathfrak{h}\) except the identity permutation moves all \(h\) symbols. If, for example, \(h = 2n \equiv 2 \pmod{4}\), then \(\mathfrak{h}\) contains a permutation of order 2 that consists of \(n\) cycles of order 2 and is therefore odd. Every group whose order \(h\) is twice an odd number consequently has an invariant subgroup of order \(\frac{1}{2}h\).

A \emph{simple} group of order \(h\) that has a subgroup of order \(\frac{h}{n}\), where \(n > 1\), can always be represented as a transitive group of degree \(n\).

The theorem above gives a new proof of Theorem IV., \Go{en-F45-s2}{§ 2}, and lets us generalize it a little:

II. \emph{If a group \(\mathfrak{H}\) of order \(gn\) is divisible by a group \(\mathfrak{G}\) of order \(g\), and if \(a\) is the greatest common divisor of \(g\) and \((n-1)!\), then \(\mathfrak{G}\) contains a group that is an invariant subgroup of \(\mathfrak{H}\) and whose order is divisible by \(\frac{g}{a}\).}

For if \(\mathfrak{D}\) is the greatest group contained in \(\mathfrak{G}\) that is an invariant subgroup of \(\mathfrak{H}\), and \(d\) is its order, then \(\frac{\mathfrak{H}}{\mathfrak{D}}\) can be \NFolio{F45}{181}represented as a transitive group of permutations of \(n\) symbols. Hence \(n!\) is divisible by \(\frac{h}{d}\), so \(\frac{(n-1)!}{a} d\) is divisible by \(\frac{g}{a}\). But since \(\frac{(n-1)!}{a}\) and \(\frac{g}{a}\) are relatively prime, \(d\) is divisible by \(\frac{g}{a}\).

We arrive at a representation of \(\mathfrak{H}\) that is only apparently more general by choosing an arbitrary group for \(\mathfrak{G}\). Then by I., \Go{en-F45-s1}{§ 1}, the complex \(\mathfrak{G}\mathfrak{H}\) breaks up into a number of distinct complexes\FA{q-F45-4-3}
\[\mathfrak{G}\mathfrak{H} = \mathfrak{G}H_1 + \mathfrak{G}H_2 + \cdots + \mathfrak{G}H_n, \tag{3.}\]
no two of which have an element in common. The elements \(H_1,\penalty300  H_2,\penalty300  \cdots H_n\) belong to the group \(\mathfrak{H}\) and form a complete residue system for \(\mathfrak{H} \pmod{\mathfrak{G}}\). Their number \(n\), which I denote by \((\mathfrak{H}, \mathfrak{G})\), is equal to \(\frac{h}{g_0}\), where \(g_0\) is the order of the greatest common divisor \(\mathfrak{G}_0\) of \(\mathfrak{G}\) and \(\mathfrak{H}\). If \(A\) is any element of \(\mathfrak{H}\), then we also have
\[\mathfrak{G}\mathfrak{H} = \mathfrak{G}H_1A + \mathfrak{G}H_2A + \cdots + \mathfrak{G}H_nA, \tag{4.}\]
and so the element \(A\) is assigned a permutation \(a\). As \(H\) runs through all the elements of \(\mathfrak{H}\), let \(\mathfrak{D}\) be the greatest common divisor of all the groups \(H^{-1}\mathfrak{G} H\) conjugate to \(\mathfrak{G}\) in \(\mathfrak{H}\). Then \(\mathfrak{D}\) commutes with every element of \(\mathfrak{H}\). The group \(\mathfrak{h}\) formed by the permutations \(a\) is isomorphic to the group
\[\frac{\mathfrak{H}}{\mathfrak{D}} = \frac{\mathfrak{D}\mathfrak{H}}{\mathfrak{D}} = \frac{\mathfrak{H}}{\mathfrak{D}_0},\]
where \(\mathfrak{D}_0\) is the greatest common divisor of \(\mathfrak{D}\) and \(\mathfrak{H}\). If we take from each complex in equation \Go{en-q-F45-4-3}{(3.)} the elements it has in common with \(\mathfrak{H}\), we get
\[\mathfrak{H} = \mathfrak{G}_0H_1 + \mathfrak{G}_0H_2 + \cdots + \mathfrak{G}_0H_n.\]
Since \(\mathfrak{D}_0\) is also the greatest common divisor of all the groups conjugate to \(\mathfrak{G}_0\) in \(\mathfrak{H}\), this reduces the representation to the one above.

There is a \emph{second} way to use a subgroup \(\mathfrak{G}\) to represent a group \(\mathfrak{H}\) as a transitive group of permutations. For if\FA{q-F45-4-5}
\[\mathfrak{H} = K_1\mathfrak{G} + K_2\mathfrak{G} + \cdots + K_n\mathfrak{G}, \tag{5.}\]
then, provided \(A\) is an element of \(\mathfrak{H}\), we also have
\[\mathfrak{H} = A^{-1}K_1\mathfrak{G} + A^{-1}K_2\mathfrak{G} + \cdots + A^{-1}K_n\mathfrak{G}, \tag{6.}\]
and a permutation \(a'\) takes the former \(n\) complexes to the latter. If the permutation \(b'\) corresponds to the element \(B\) of \(\mathfrak{H}\), then the permutation \(a'b'\) \NFolio{F45}{182}corresponds to the element \(AB\) (cf. \textsc{Frattini}, \emph{I gruppi transitivi di sostituzioni dell' istesso ordine e grado} \textup{[The Transitive Groups of Substitutions of the Same Order and Degree]}, Memorie della Academia Reale dei Lincei, tom. XIV). The relation between these two representations is easy to see. If we replace each element in \Go{en-q-F45-4-1}{(1.)} by its inverse, we get\FA{q-F45-4-7}
\[\mathfrak{H} = H_1^{-1}\mathfrak{G} + H_2^{-1}\mathfrak{G} + \cdots + H_n^{-1}\mathfrak{G}. \tag{7.}\]
Thus a certain permutation \(r\) takes the \(n\) complexes \Go{en-q-F45-4-7}{(7.)} in order to the \(n\) complexes \Go{en-q-F45-4-5}{(5.)}. But the permutation taking the \(n\) complexes \Go{en-q-F45-4-7}{(7.)} to the \(n\) complexes
\[\mathfrak{H} = A^{-1}H_1^{-1}\mathfrak{G} + A^{-1}H_2^{-1}\mathfrak{G} + \cdots + A^{-1}H_n^{-1}\mathfrak{G}\tag{8.}\]
is identical to the permutation \(a\) that takes \Go{en-q-F45-4-1}{(1.)} to \Go{en-q-F45-4-2}{(2.)}. For if \(\mathfrak{G} H_\alpha A = \mathfrak{G} H_\beta\), replacing each element by its inverse gives \(A^{-1}H_\alpha^{-1}\mathfrak{G} = H_\beta^{-1}\mathfrak{G}\). Consequently \(a' = r^{-1}ar\).

Finally, as a \emph{third} method, we can proceed as follows (\textsc{Hölder}, Math. Ann. vol. 40, p. 57): Let \(\mathfrak{G}\) be a subgroup of \(\mathfrak{H}\), and let\FA{q-F45-4-9}
\[H_1^{-1}\mathfrak{G}H_1, \cdots H_n^{-1}\mathfrak{G}H_n\tag{9.}\]
be the \(n\) distinct groups conjugate to \(\mathfrak{G}\) (in \(\mathfrak{H}\)). Then, if \(A\) is any element of \(\mathfrak{H}\),\FA{q-F45-4-10}
\[A^{-1}H_1^{-1}\mathfrak{G}H_1A, \cdots A^{-1}H_n^{-1}\mathfrak{G}H_nA\tag{10.}\]
are the same \(n\) groups, only in a different order, and so the element \(A\) corresponds to the permutation \(a\) that takes \Go{en-q-F45-4-9}{(9.)} to \Go{en-q-F45-4-10}{(10.)}. If \(H_\alpha^{-1}\mathfrak{G} H_\alpha = H_\beta^{-1}\mathfrak{G} H_\beta\), then \(\mathfrak{G}(H_\alpha H_\beta^{-1}) = (H_\alpha H_\beta^{-1})\mathfrak{G}\). Thus if the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{G}\) form the group \(\mathfrak{G}'\) of order \(g'\), then \(H_\alpha H_\beta^{-1}\) belongs to \(\mathfrak{G}'\); and conversely, if \(H_\alpha\) and \(H_\beta \pmod{\mathfrak{G}'}\) are equivalent, then \(H_\alpha^{-1}\mathfrak{G} H_\alpha = H_\beta^{-1}\mathfrak{G} H_\beta\). Thus \(H_1 \cdots H_n\) are all the elements of \(\mathfrak{H}\) that are distinct \(\pmod{\mathfrak{G}'}\), \(n = \frac{h}{g'}\) in number, and we have\FA{q-F45-4-11}
\[\mathfrak{H} = \mathfrak{G}'H_1 + \cdots + \mathfrak{G}'H_n. \tag{11.}\]
If \(\alpha\) is one of the numbers \(1, \cdots n\), then the permutation \(a\) takes the group \(H_\alpha^{-1}\mathfrak{G} H_\alpha\) to \(A^{-1}H_\alpha^{-1}\mathfrak{G} H_\alpha A = H_\beta^{-1}\mathfrak{G} H_\beta\), where \(\beta\) too is one of the numbers \(1, \cdots n\) and may equal \(\alpha\). Then \(\mathfrak{G}(H_\alpha AH_\beta^{-1}) = (H_\alpha AH_\beta^{-1})\mathfrak{G}\), so \(H_\alpha AH_\beta^{-1}\) belongs to the group \(\mathfrak{G}'\), and consequently \(\mathfrak{G}'H_\alpha A = \mathfrak{G}'H_\beta\). Thus the permutation \(a\) is identical to the one that takes the \(n\) complexes \Go{en-q-F45-4-11}{(11.)} to the \(n\) complexes
\[\mathfrak{H} = \mathfrak{G}'H_1A + \cdots + \mathfrak{G}'H_nA,\tag{12.}\]
and this reduces the representation to the first one.

\NFolio{F45}{183}All the representations of \(\mathfrak{H}\) as an \emph{intransitive} group of permutations can be found as follows: Let \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots\) be several subgroups of \(\mathfrak{H}\), not necessarily all distinct. Then
\[\mathfrak{H} = \mathfrak{A}H_1 + \cdots + \mathfrak{A}H_\alpha = \mathfrak{B}H_{\alpha+1} + \cdots + \mathfrak{B}H_{\alpha+\beta} = \mathfrak{C}H_{\alpha+\beta+1} + \cdots + \mathfrak{C}H_{\alpha+\beta+\gamma} = \cdots,\]
so also
\[\mathfrak{H} = \mathfrak{A}H_1 + \cdots + \mathfrak{A}H_\alpha + \mathfrak{B}H_{\alpha+1} + \cdots + \mathfrak{B}H_{\alpha+\beta} + \mathfrak{C}H_{\alpha+\beta+1} + \cdots + \mathfrak{C}H_{\alpha+\beta+\gamma} + \cdots,\]
and if \(R\) is any element of \(\mathfrak{H}\),
\[\mathfrak{H} = \mathfrak{A}H_1R + \cdots + \mathfrak{A}H_\alpha R + \mathfrak{B}H_{\alpha+1}R + \cdots + \mathfrak{B}H_{\alpha+\beta}R + \mathfrak{C}H_{\alpha+\beta+1}R + \cdots + \mathfrak{C}H_{\alpha+\beta+\gamma}R + \cdots.\]
A permutation \(r\) takes the former complexes to the latter, and it permutes only the first \(\alpha\) complexes among themselves, likewise the next \(\beta\), the next \(\gamma\), and so on. Let \(\mathfrak{N}\) be the greatest common divisor of the groups \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots\) and all the groups conjugate to them (in \(\mathfrak{H}\)), or, equivalently, the greatest group contained in the greatest common divisor of \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots\) that is an \emph{invariant} subgroup of \(\mathfrak{H}\). Then the group of the permutations \(r\) is (holohedrically) isomorphic to the group \(\frac{\mathfrak{H}}{\mathfrak{N}}\).

\Head{\SecMark{F45-s5}{§ 5}§ 5.}
Among the invariant subgroups of a group \(\mathfrak{H}\), certain ones deserve special mention. Suppose we have somehow found a larger group \(\mathfrak{H}'\) in which \(\mathfrak{H}\) is contained as an invariant subgroup. If \(R\) is an element of \(\mathfrak{H}'\), and if \(\mathfrak{A}\) is an invariant subgroup of \(\mathfrak{H}\), then \(R^{-1}\mathfrak{A} R = \mathfrak{B}\) is an invariant subgroup of \(R^{-1}\mathfrak{H} R = \mathfrak{H}\). It is possible that \(\mathfrak{B}\) is distinct from \(\mathfrak{A}\). But if for every element \(R\) of every possible extended group we have \(R^{-1}\mathfrak{A} R = \mathfrak{A}\), let us call \(\mathfrak{A}\) a \emph{characteristic} subgroup of \(\mathfrak{H}\). If \(\mathfrak{B}\) is an invariant subgroup of \(\mathfrak{C}\), and \(\mathfrak{A}\) is a characteristic subgroup of \(\mathfrak{B}\), then \(\mathfrak{A}\) is also an invariant subgroup of \(\mathfrak{C}\) (cf. Theorem II., \Go{en-F45-s2}{§ 2}).

If \(\mathfrak{H}\) has only one invariant subgroup of order \(g\), it must be characteristic. The greatest common divisor or the least common multiple of all the groups of order \(g\) contained in \(\mathfrak{H}\) is a characteristic subgroup of \(\mathfrak{H}\). For example, in \Go{en-F45-s3}{§ 3} the group \(\mathfrak{D}\) is a characteristic subgroup of \(\mathfrak{D}'\). The elements of \(\mathfrak{H}\) that commute with every element of \(\mathfrak{H}\) form a characteristic subgroup of \(\mathfrak{H}\), and so do those among them whose order divides \(g\).

\NFolio{F45}{184}These subgroups can also be defined differently: Let \(n\) be the order of \(\mathfrak{H}\), let \(H_1,\penalty300  H_2,\penalty300  H_3,\penalty300  \cdots H_n\) be the elements of \(\mathfrak{H}\) in a certain order, and \(H_\alpha,\penalty300  H_\beta,\penalty300  H_\gamma,\penalty300  \cdots H_\nu\) the same \(n\) elements in another order, and let
\[r = \begin{pmatrix} H_1 & H_2 & H_3 & \cdots & H_n \\ H_\alpha & H_\beta & H_\gamma & \cdots & H_\nu\end{pmatrix}\]
be the permutation that takes the first ordering to the second. If this permutation is such that whenever \(H_1H_2 = H_3\) we also have \(H_\alpha H_\beta = H_\gamma\), then it effects an \emph{isomorphism of the group with itself} (\textsc{Hölder}, Math. Ann. vol. 43, p. 313). If, for example, \(R\) is an element of \(\mathfrak{H}'\) and
\[R^{-1}H_1R = H_\alpha,\ R^{-1}H_2R = H_\beta,\ R^{-1}H_3R = H_\gamma, \cdots,\]
then the permutation satisfies the stated condition. We may now also call a subgroup \(\mathfrak{A}\) of \(\mathfrak{H}\) characteristic if every isomorphism of \(\mathfrak{H}\) with itself takes the elements of \(\mathfrak{A}\) back to the elements of \(\mathfrak{A}\). But I will prove that this definition agrees completely with the one above, by showing how to find all the isomorphisms of \(\mathfrak{H}\) with itself and all the characteristic subgroups of \(\mathfrak{H}\).

If \(A\) is any element of \(\mathfrak{H}\), then
\[a = \begin{pmatrix} H_1, & H_2, & \cdots & H_n \\ H_1A, & H_2A, & \cdots & H_nA\end{pmatrix}\]
is a permutation of the \(n\) symbols \(H_1,\penalty300  H_2,\penalty300  \cdots H_n\). If the permutations \(h_1,\penalty300  h_2,\penalty300  \cdots h_n\) correspond in this way to the elements \(H_1,\penalty300  H_2,\penalty300  \cdots H_n\), they form a group \(\mathfrak{h}\) (holohedrically) isomorphic to \(\mathfrak{H}\). The permutation denoted above by \(r\), which is to effect an isomorphism of \(\mathfrak{H}\) with itself, may or may not be contained in this group \(\mathfrak{h}\). Let it take the element \(A\) of \(\mathfrak{H}\) to \(B\), and let
\[b = \begin{pmatrix} H_1, & H_2, & \cdots & H_n \\ H_1B, & H_2B, & \cdots & H_nB\end{pmatrix}\]
be the permutation of \(\mathfrak{h}\) corresponding to the element \(B\) of \(\mathfrak{H}\). By the definition of isomorphism, \(r\) then takes the element \(H_1A\) to \(H_\alpha B\), \(H_2A\) to \(H_\beta B, \cdots\), or in other words
\[r = \begin{pmatrix} H_1A, & H_2A, & \cdots & H_nA \\ H_\alpha B, & H_\beta B, & \cdots & H_\nu B \end{pmatrix}.\]
Hence
\[\begin{aligned} r^{-1}ar &= \begin{pmatrix} H_\alpha, & H_\beta, & \cdots & H_\nu \\ H_1, & H_2, & \cdots & H_n \end{pmatrix} \begin{pmatrix} H_1, & H_2, & \cdots & H_n \\ H_1A, & H_2A, & \cdots & H_nA \end{pmatrix} \begin{pmatrix} H_1A, & H_2A, & \cdots & H_nA \\ H_\alpha B, & H_\beta B, & \cdots & H_\nu B \end{pmatrix} \\ &= \begin{pmatrix} H_\alpha, & H_\beta, & \cdots & H_\nu \\ H_\alpha B, & H_\beta B, & \cdots & H_\nu B \end{pmatrix} = \begin{pmatrix} H_1, & H_2, & \cdots & H_n \\ H_1B, & H_2B, & & H_nB \end{pmatrix}, \end{aligned}\]
\NFolio{F45}{185}so \(r^{-1}ar = b\), and therefore, on taking \(A = H_1,\penalty300  H_2,\penalty300  \cdots H_n\) in turn,
\[r^{-1}h_1r = h_\alpha, \qquad r^{-1}h_2r = h_\beta, \cdots \qquad r^{-1}h_nr = h_\nu.\]

Of all \(n!\) permutations of the symbols \(H_1,\penalty300  H_2,\penalty300  \cdots H_n\), those that commute with the group \(\mathfrak{h}\) form a group \(\mathfrak{h}'\). For the permutation \(r\) to effect an isomorphism of \(\mathfrak{H}\) with itself, it is therefore necessary, but clearly also sufficient, that \(r\) belong to the group \(\mathfrak{h}'\).

The elements of a group \(\mathfrak{A}\) contained in \(\mathfrak{H}\) correspond to the permutations of a group \(\mathfrak{a}\) contained in \(\mathfrak{h}\). By what we have shown above, for \(\mathfrak{A}\) to be a characteristic subgroup of \(\mathfrak{H}\) it is necessary and sufficient that \(\mathfrak{a}\) be an invariant subgroup of \(\mathfrak{h}'\). If \(\mathfrak{h}' = \mathfrak{h}\), then every isomorphism of \(\mathfrak{H}\) with itself is effected by a permutation
\[r = \begin{pmatrix} H_1, & H_2, & \cdots & H_n \\ R^{-1}H_1R, & R^{-1}H_2R, & \cdots & R^{-1}H_nR\end{pmatrix},\]
where \(R\) is an element of \(\mathfrak{H}\). But for \(\mathfrak{H}\) to have this property it is not necessary that \(\mathfrak{h}' = \mathfrak{h}\); the necessary and sufficient condition is this: If the permutations of \(\mathfrak{h}'\) that commute with every permutation of \(\mathfrak{h}\) form the group \(\mathfrak{g}\), then \(\mathfrak{h}' = \mathfrak{g}\mathfrak{h}\) must be the \emph{least} common multiple of \(\mathfrak{g}\) and \(\mathfrak{h}\). Every invariant subgroup of such a group \(\mathfrak{H}\) is characteristic.

\Head{\SecMark{F45-s6}{§ 6}§ 6.}
With the theorems developed above, we can in many special cases describe the structure of a group whose order is made up of prime factors in some specified way.

I. \emph{If \(p\) and \(q\) are two distinct prime numbers, then every group \(\mathfrak{H}\) of order \(p^\alpha q\) is solvable. It is composed of a group \(\frac{\mathfrak{H}}{\mathfrak{C}}\) consisting of the powers of an element of order \(p^{\alpha-\delta}\), a group \(\frac{\mathfrak{C}}{\mathfrak{D}}\) of order \(q\), and a group \(\mathfrak{D}\) of order \(p^\delta\). The group \(\frac{\mathfrak{H}}{\mathfrak{D}}\) of order \(p^{\alpha-\delta}q\), which has an invariant subgroup \(\frac{\mathfrak{C}}{\mathfrak{D}}\) of order \(q\), can be represented as a transitive group of permutations of \(q\) symbols.}

\emph{\(\mathfrak{C}\) and \(\mathfrak{D}\) are two characteristic subgroups of \(\mathfrak{H}\). The group \(\mathfrak{C}\) of order \(p^\delta q\) is generated by all \(p^\delta(q-1)\) elements of \(\mathfrak{H}\) whose order is divisible by \(q\). The group \(\mathfrak{D}\) is the greatest common divisor of all the groups of order \(p^\alpha\) \NFolio{F45}{186}contained in \(\mathfrak{H}\)} \emph{and at the same time, if there are several, the greatest common divisor of any two of them.}

\emph{If the elements of \(\mathfrak{H}\) that commute with a subgroup \(\mathfrak{Q}\) of order \(q\) form the group \(\mathfrak{H}_0\) of order \(p^{\alpha-\lambda}q\), then those that commute with every element of \(\mathfrak{Q}\) form a group \(\mathfrak{C}_0\) of order \(p^{\delta-\lambda}q\), which is the greatest common divisor of \(\mathfrak{C}\) and \(\mathfrak{H}_0\). The group \(\mathfrak{C}_0\) is formed by the elements of \(\mathfrak{C}\) that commute with \(\mathfrak{Q}\). It is generated by the \(p^{\delta-\lambda}(q-1)\) elements of \(\mathfrak{H}_0\) whose order is divisible by \(q\). Its invariant subgroup \(\mathfrak{D}_0\) of order \(p^{\delta-\lambda}\) is the greatest common divisor of \(\mathfrak{D}\) and \(\mathfrak{H}_0\). Conversely, \(\mathfrak{D}\) (and likewise \(\mathfrak{C}\)) is the least common multiple of all the groups conjugate to \(\mathfrak{D}_0\) (or \(\mathfrak{C}_0\)). If \(\lambda > 0\), then}
\[p^\lambda + q - 1 \equiv 0 \pmod{p^{\alpha-\delta}q}, \qquad \lambda \geq 2(\alpha-\delta), \qquad 3\delta \geq 2\alpha,\]
\emph{and equality can occur only when the conditions}
\[p = 2, \qquad q = 2^{\alpha-\delta} + 1\]
\emph{are met.}

\emph{The \(p^\lambda(q-1)\) elements of \(\mathfrak{H}\) whose order is equal to \(q\) break up into \((q-1) : p^{\alpha-\delta}\) classes of \(p^{\alpha+\lambda-\delta}\) conjugate elements each, and generate a group \(\mathfrak{L}\) of order \(p^\mu q\) contained in \(\mathfrak{C}\). It contains an invariant subgroup \(\mathfrak{M}\) of order \(p^\mu\), which is the greatest common divisor of \(\mathfrak{D}\) and \(\mathfrak{L}\). The groups \(\mathfrak{L}\) and \(\mathfrak{M}\) are characteristic subgroups of \(\mathfrak{H}\). Every invariant subgroup of \(\mathfrak{H}\) whose order is equal to \(p^\gamma q\) is divisible by \(\mathfrak{M}\), and every one whose order is equal to \(p^\gamma\) is contained in \(\mathfrak{D}\). If \(\gamma\) is any number between \(\alpha\) and \(\mu\), then \(\mathfrak{H}\) has an invariant subgroup of order \(p^\gamma q\). The least common multiple of \(\mathfrak{M}\) and \(\mathfrak{H}_0\) is \(\mathfrak{M}\mathfrak{H}_0 = \mathfrak{H}\).}

Let \(\mathfrak{A}\) be a group of order \(p^\alpha\) contained in \(\mathfrak{H}\). If \(\mathfrak{A}\) is not an invariant subgroup of \(\mathfrak{H}\), then \(\mathfrak{H}\) contains \(q\) distinct groups of order \(p^\alpha\). Choose two of these so that the order \(p^\delta\) of their greatest common divisor is as large as possible.

If \(\delta = 0\), so that any two of those \(q\) groups are relatively prime, then \(\mathfrak{H}\) contains exactly \((p^\alpha-1)q\) elements whose order is a power of \(p\), and hence only \(q\) other elements. Therefore \(\mathfrak{H}\) has an invariant subgroup \(\mathfrak{C}\) of order \(q\).

In any case, the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{D}\) form a group \(\mathfrak{D}'\) whose order \(p^\beta q\) is divisible by \(q\), since by \Go{en-F45-s3}{§ 3} it cannot be a power of \(p\). This group contains more than one group \(\mathfrak{B}\) of order \(p^\beta\), hence exactly \(q\). Consequently there are exactly \(q\) groups \(\mathfrak{A}\) in \(\mathfrak{H}\) that are divisible by \(\mathfrak{D}\). But since \(\mathfrak{H}\) contains no more than \(q\) groups \(\mathfrak{A}\) of order \(p^\alpha\), \(\mathfrak{D}\) is the greatest common divisor of all these groups and at the same time, since \(\delta\) is a maximum, the greatest common divisor of any \NFolio{F45}{187}two of them\Fn{Thus the elements of \(\mathfrak{H}\) (modd. \(\mathfrak{A}\), \(\mathfrak{A}\)) break up into \(1+\frac{q-1}{p^{\alpha-\delta}}\) classes. They can be represented by the principal element \(E\) and the elements
\[Q^{g^{\varrho}} \qquad \left(\varrho = 0, 1, \cdots \quad \frac{q-1}{p^{\alpha-\delta}}-1\right),\]
where \(Q\) is any element of order \(q\) and \(g\) is a primitive root modulo the prime number \(q\). The latter elements also represent the \((q-1):p^{\alpha-\delta}\) classes of conjugate elements into which the elements of order \(q\) contained in \(\mathfrak{H}\) break up.}. But the greatest common divisor \(\mathfrak{D}\) of all the groups conjugate to \(\mathfrak{A}\) is an invariant subgroup of \(\mathfrak{H}\). Hence \(\mathfrak{D}' = \mathfrak{H}\) and \(\beta = \alpha\).

The group \(\frac{\mathfrak{H}}{\mathfrak{D}}\) contains the \(q\) groups \(\frac{\mathfrak{A}}{\mathfrak{D}}\) of order \(p^{\alpha-\delta}\), any two of which are relatively prime, and so it has an invariant subgroup \(\frac{\mathfrak{C}}{\mathfrak{D}}\) of order \(q\). Consequently \(\mathfrak{H}\) has an invariant subgroup \(\mathfrak{C}\) of order \(p^{\delta}q\) and is composed of the groups \(\frac{\mathfrak{H}}{\mathfrak{C}}\), \(\frac{\mathfrak{C}}{\mathfrak{D}}\), and \(\mathfrak{D}\). Since the orders \(p^{\alpha-\delta}\), \(q\), and \(p^{\delta}\) of these three groups are powers of prime numbers, the group \(\mathfrak{H}\) is solvable.

Every invariant subgroup of \(\mathfrak{H} = \mathfrak{D}'\) whose order is a power of \(p\) must, by \Go{en-F45-s3}{§ 3}, be a divisor of \(\mathfrak{D}\); \(\mathfrak{D}\) is the greatest invariant subgroup of \(\mathfrak{H}\) whose order is a power of \(p\), or that is contained in a group \(\mathfrak{A}\) of order \(p^{\alpha}\). Thus the group \(\frac{\mathfrak{H}}{\mathfrak{D}}\) of order \(p^{\alpha-\delta}q\) has no invariant subgroup whose order is a power of \(p\). Its subgroup \(\frac{\mathfrak{A}}{\mathfrak{D}}\) of order \(p^{\alpha-\delta}\) is therefore not divisible by any invariant subgroup of \(\frac{\mathfrak{H}}{\mathfrak{D}}\). By \Go{en-F45-s4}{§ 4}, it follows that \(\frac{\mathfrak{H}}{\mathfrak{D}}\) can be represented as a transitive group of permutations of \(q\) symbols. It is composed of the group \(\frac{\mathfrak{H}}{\mathfrak{C}}\), whose order \(p^{\alpha-\delta}\) is a divisor of \(q-1\), and the invariant subgroup \(\frac{\mathfrak{C}}{\mathfrak{D}}\) of order \(q\). By the known properties of solvable groups of permutations whose degree is a prime number \(q\), it follows that \(\frac{\mathfrak{H}}{\mathfrak{C}}\) consists of the powers of an element of order \(p^{\alpha-\delta}\). Hence there is an element in \(\mathfrak{H}\) whose order is divisible by \(p^{\alpha-\delta}\) and whose \((p^{\alpha-\delta})\)\textsuperscript{th} power is the first to lie in \(\mathfrak{D}\).

The group \(\mathfrak{C}\) of order \(p^{\delta}q\) has an invariant subgroup \(\mathfrak{D}\) of order \(p^{\delta}\), so by I., \Go{en-F45-s2}{§ 2}, it contains exactly \(p^{\delta}\) elements whose order divides \(p^{\delta}\), and hence \(p^{\delta}(q-1)\) elements whose order is divisible by \(q\). Since \(\mathfrak{D}\) is the greatest common divisor of any two of the \(q\) groups conjugate to \(\mathfrak{A}\), each of these \NFolio{F45}{188}contains \(p^{\alpha}-p^{\delta}\) elements that occur neither in any of the others nor in \(\mathfrak{D}\). Thus there are \((p^{\alpha}-p^{\delta})q\) elements in \(\mathfrak{H}\) whose order divides \(p^{\alpha}\) and that are not contained in \(\mathfrak{D}\), leaving only \(p^{\delta}q\) other elements, and these form the group \(\mathfrak{C}\). For every element of \(\mathfrak{C}\) is either contained in \(\mathfrak{D}\) or has order divisible by \(q\). Consequently \(\mathfrak{C}\) contains all the elements of \(\mathfrak{H}\) whose order is divisible by \(q\), and their number is \(p^{\delta}(q-1)\). Finally, \(\mathfrak{C}\) is the group generated by these elements. For the group they generate is a divisor of \(\mathfrak{C}\). If its order, which must be divisible by \(q\), is \(p^{\gamma}q\), then \(\gamma \leq \delta\). It contains a subgroup of order \(p^{\gamma}\), and hence at most \(p^{\gamma}(q-1)\) elements whose order is divisible by \(q\). Therefore \(p^{\gamma}(q-1) \geq p^{\delta}(q-1)\), so \(\gamma \geq \delta\) and consequently \(\gamma = \delta\).

Let \(\mathfrak{Q}\) be a group of order \(q\) contained in \(\mathfrak{H}\). The elements of \(\mathfrak{H}\) that commute with \(\mathfrak{Q}\) form a group \(\mathfrak{H}_0\) of order \(qp^{\alpha-\lambda}\). If \(\mathfrak{D}_0\) and \(\delta_0\) have the same meaning for \(\mathfrak{H}_0\) as \(\mathfrak{D}\) and \(\delta\) have for \(\mathfrak{H}\), then \(\mathfrak{H}_0\) contains exactly \(p^{\delta_0}(q-1)\) elements whose order is divisible by \(q\). The number of distinct groups \(\mathfrak{Q}\), or of the corresponding groups \(\mathfrak{H}_0\), is \(p^{\lambda}\). Two distinct groups \(\mathfrak{H}_0\) have no element \(R\) in common whose order \(qr\) is divisible by \(q\). For otherwise they would also have the element \(R^r = Q\) of order \(q\) in common, and hence the group \(\mathfrak{Q}\) formed by the powers of \(Q\). Every element \(R\) of order \(qr\) belongs to one of the groups \(\mathfrak{H}_0\). For \(R\) commutes with \(R^r = Q\), and hence with \(\mathfrak{Q}\). Consequently there are exactly \(p^{\lambda}p^{\delta_0}(q-1)\) elements in \(\mathfrak{H}\) whose order is divisible by \(q\), and since their number is equal to \(p^{\delta}(q-1)\), we have \(\delta_0 = \delta-\lambda\). Because \(\mathfrak{C}\) contains all the elements of \(\mathfrak{H}\) whose order is divisible by \(q\), the number of groups conjugate to \(\mathfrak{Q}\) in \(\mathfrak{C}\) is \(p^{\lambda}\). Consequently the elements of \(\mathfrak{C}\) that commute with \(\mathfrak{Q}\) form a group \(\mathfrak{C}_0\) of order \(p^{\delta_0}q\), which is the greatest common divisor of \(\mathfrak{C}\) and \(\mathfrak{H}_0\). It contains all the elements of \(\mathfrak{H}_0\) whose order is divisible by \(q\), so it stands in the same relation to \(\mathfrak{H}_0\) as \(\mathfrak{C}\) does to \(\mathfrak{H}\).

The group \(\mathfrak{C}_0\) of order \(p^{\delta_0}q\) has an invariant subgroup \(\mathfrak{D}_0\) of order \(p^{\delta_0}\) and an invariant subgroup \(\mathfrak{Q}\) of order \(q\). By Theorem VI., \Go{en-F45-s1}{§ 1}, every element of \(\mathfrak{D}_0\), and hence every element of \(\mathfrak{C}_0\), commutes with every element \(Q\) of \(\mathfrak{Q}\). Conversely, every element \(R\) of \(\mathfrak{H}\) that commutes with an element \(Q\) of order \(q\) contained in \(\mathfrak{Q}\) belongs to the group \(\mathfrak{C}_0\). For first of all, \(R\) is an element of \(\mathfrak{H}_0\), because \(R\) commutes with \(\mathfrak{Q}\). If the order of \(R\) is divisible by \(q\), then \(R\) also belongs to \(\mathfrak{C}\), and hence to the greatest common divisor \(\mathfrak{C}_0\) of \(\mathfrak{C}\) and \(\mathfrak{H}_0\). If the order of \(R\) is not divisible by \(q\), \NFolio{F45}{189}then that of \(QR\) is, since \(R\) commutes with \(Q\). Thus \(QR\), and hence \(R\), belongs to the group \(\mathfrak{C}_0\). Accordingly, \(\mathfrak{C}_0\) consists of all the elements of \(\mathfrak{H}\) that commute with \(Q\). But if in a group \(\mathfrak{H}\) of order \(p^{\alpha}q\) the number of elements that commute with \(Q\) is equal to \(p^{\delta-\lambda}q\), then the number of elements conjugate to \(Q\) (in \(\mathfrak{H}\)) is equal to \(p^{\alpha}q:p^{\delta-\lambda}q = p^{\alpha-\delta+\lambda}\). The \(p^{\lambda}(q-1)\) elements of \(\mathfrak{H}\) whose order is equal to \(q\) thus break up into \((q-1):p^{\alpha-\delta}\) classes of conjugate elements.

By Theorem VIII., \Go{en-F45-s2}{§ 2},
\[p^{\lambda} \equiv 1 \pmod{q}, \qquad q \equiv 1 \pmod{p^{\alpha-\delta}}.\]
If \(\lambda > 0\), then consequently \(p^{\lambda} > q \geq p^{\alpha-\delta}+1\), so \(\lambda > \alpha-\delta\). Now \(p^{\lambda} = 1+qu\), and \(u \equiv -1 \pmod{p^{\alpha-\delta}}\), so \(u = -1+p^{\alpha-\delta}v\), where \(v \geq 1\), and hence
\[p^{\lambda}-1 = q(p^{\alpha-\delta}v-1) \geq (p^{\alpha-\delta}+1)(p^{\alpha-\delta}-1).\]
Consequently \(\lambda \geq 2(\alpha-\delta)\) and \(\delta \geq \lambda \geq 2\alpha-2\delta\). Equality in these relations can occur only if \(q = p^{\alpha-\delta}+1\), and thus, since \(q\) is odd, only if \(p = 2\). If \(3\delta < 2\alpha\), then \(\lambda = 0\), so \(\mathfrak{Q}\) is an invariant subgroup of \(\mathfrak{H}\).

If the \(p^{\lambda}(q-1)\) elements of \(\mathfrak{H}\) whose order is equal to \(q\) generate the group \(\mathfrak{L}\) of order \(p^{\mu}q\), then \(\mathfrak{L}\) is a characteristic subgroup of \(\mathfrak{H}\) and a divisor of \(\mathfrak{C}\), so \(\lambda \leq \mu \leq \delta\). If \(\mathfrak{M}\) is a group of order \(p^{\mu}\) contained in \(\mathfrak{L}\), then \(\mathfrak{M}\) is also contained in \(\mathfrak{C}\), and hence by I., \Go{en-F45-s2}{§ 2}, in \(\mathfrak{D}\) as well, since \(\mathfrak{C}\) has only this one subgroup of order \(p^{\delta}\). Therefore \(\mathfrak{M}\) is the greatest common divisor of the two groups \(\mathfrak{L}\) and \(\mathfrak{D}\), and consequently, like them, a characteristic subgroup of \(\mathfrak{H}\) and of \(\mathfrak{L}\), hence the only group of order \(p^{\mu}\) contained in \(\mathfrak{L}\). If \(\mathfrak{G}\) is an invariant subgroup of \(\mathfrak{H}\) whose order is \(p^{\gamma}q\), then \(\mathfrak{G}\) contains a group \(\mathfrak{Q}\) of order \(q\), hence also all the groups conjugate to \(\mathfrak{Q}\) (in \(\mathfrak{H}\)), and consequently their least common multiple \(\mathfrak{L}\). The order of the group \(\frac{\mathfrak{H}}{\mathfrak{L}}\) is \(p^{\alpha-\mu}\). Thus if \(\gamma\) lies between \(\alpha\) and \(\mu\), then by Theorem VI, \Go{en-F45-s2}{§ 2}, it contains (at least) one invariant subgroup \(\frac{\mathfrak{G}}{\mathfrak{L}}\) of order \(p^{\gamma-\mu}\). Hence \(\mathfrak{H}\) has an invariant subgroup of order \(p^{\gamma}q\). But if \(\gamma < \mu\), this is not the case, because \(\mathfrak{G}\) is divisible by \(\mathfrak{L}\).

By Theorem IX., \Go{en-F45-s2}{§ 2}, the least common multiple of \(\mathfrak{L}\) and \(\mathfrak{H}_0\) is \(\mathfrak{H} = \mathfrak{L}\mathfrak{H}_0\), and since \(\mathfrak{L} = \mathfrak{M}\mathfrak{Q}\) and \(\mathfrak{Q}\mathfrak{H}_0 = \mathfrak{H}_0\), \(\mathfrak{H} = \mathfrak{M}\mathfrak{H}_0\) is also the least common multiple of \(\mathfrak{M}\) and \(\mathfrak{H}_0\).

The group \(\mathfrak{H}\) can contain \(q\) distinct groups \(\mathfrak{A}\) only if \(q \equiv 1 \pmod{p}\). If \(q-1\) is not divisible by \(p\), and thus whenever \(q < p\), we must have \(\mathfrak{D} = \mathfrak{A}\), \(\delta = \alpha\). The arguments \NFolio{F45}{190}above extend almost without change to the case where \(h = p^{\alpha}q^{\beta}\) and \(q \pmod{p}\) belongs to the exponent \(\beta\), and lead to the theorem:

II. \emph{If \(p\) and \(q\) are two distinct prime numbers, and \(q \pmod{p}\) belongs to the exponent \(\beta\), then every group \(\mathfrak{H}\) of order \(p^{\alpha}q^{\beta}\) is solvable. If it does not have an invariant subgroup of order \(p^{\alpha}\), it is composed of a group \(\frac{\mathfrak{H}}{\mathfrak{C}}\) of order \(p^{\alpha-\delta}\), a group \(\frac{\mathfrak{C}}{\mathfrak{D}}\) of order \(q^{\beta}\), and a group \(\mathfrak{D}\) of order \(p^{\delta}\). Every element of the group \(\frac{\mathfrak{C}}{\mathfrak{D}}\) has order \(q\), and any two of its elements commute. The group \(\frac{\mathfrak{H}}{\mathfrak{D}}\) of order \(p^{\alpha-\delta}q^{\beta}\), which has an invariant subgroup \(\frac{\mathfrak{C}}{\mathfrak{D}}\) of order \(q^{\beta}\), can be represented as a \emph{primitive} group of permutations of \(q^{\beta}\) symbols, and the group \(\frac{\mathfrak{H}}{\mathfrak{C}}\) is isomorphic to a homogeneous linear group of dimension \(\beta\) with modulus \(q\).}

\emph{\(\mathfrak{C}\) and \(\mathfrak{D}\) are two characteristic subgroups of \(\mathfrak{H}\): The group \(\mathfrak{C}\) of order \(p^{\delta}q^{\beta}\) is generated by all \(p^{\delta}(q^{\beta}-1)\) elements of \(\mathfrak{H}\) whose order is divisible by \(q\). The group \(\mathfrak{D}\) is the greatest common divisor of any two groups of order \(p^{\alpha}\) contained in \(\mathfrak{H}\).}

\emph{If the elements of \(\mathfrak{H}\) that commute with a subgroup \(\mathfrak{Q}\) of order \(q^{\beta}\) form the group \(\mathfrak{H}_0\), and those that commute with every element of \(\mathfrak{Q}\) form the group \(\mathfrak{C}_0\), then \(\mathfrak{C}_0\) is the greatest common divisor of \(\mathfrak{C}\) and \(\mathfrak{H}_0\).}

For the number of groups \(\mathfrak{A}\) of order \(p^{\alpha}\) contained in \(\mathfrak{H}\) is equal to \(1\) or \(q^{\beta}\), since there is no other divisor of \(q^{\beta}\) that is \(\equiv 1 \pmod{p}\). If in the latter case \(\mathfrak{D}'\) contains \(q^{\varrho}\) groups \(\mathfrak{B}\), then \(\varrho > 0\) and \(q^{\varrho} \equiv 1 \pmod{p}\), so \(\varrho = \beta\), and from this it follows as above that \(\mathfrak{D}' = \mathfrak{H}\). In the same way we see that \(\mathfrak{H}\) has no subgroup of order \(p^{\alpha}q^{\varrho}\), where \(0 < \varrho < \beta\), since in that subgroup too we would have \(\mathfrak{A}' = \mathfrak{A}\) and \(q^{\varrho} \equiv 1 \pmod{p}\). Thus \(\mathfrak{H}\) has no invariant subgroup \(\mathfrak{R}\) of order \(q^{\varrho}\) \((0 < \varrho < \beta)\) either, since otherwise \(\mathfrak{A}\mathfrak{R}\) would be a subgroup of order \(p^{\alpha}q^{\varrho}\).

If \(\delta = 0\), so that any two of the \(q^{\beta}\) subgroups \(\mathfrak{A}\) are relatively prime, then \(\mathfrak{H}\) contains an invariant subgroup \(\mathfrak{C}\) of order \(q^{\beta}\). On the other hand, \(\mathfrak{H}\) has no invariant subgroup whose order is a power of \(p\), since every such subgroup is a divisor of \(\mathfrak{D}\). But since the order of \(\mathfrak{C}\) is a power of a prime number, the elements of \(\mathfrak{C}\) whose order is equal to \(q\) and that commute with every element of \(\mathfrak{C}\) form a group \(\mathfrak{R}\) of order \(q^{\varrho}\), where \(\varrho > 0\). Since \(\mathfrak{R}\) is a characteristic subgroup of \(\mathfrak{C}\), and \(\mathfrak{C}\) is an invariant subgroup of \(\mathfrak{H}\), \(\mathfrak{R}\) is also an invariant subgroup of \(\mathfrak{H}\). Consequently \(\varrho = \beta\) and \(\mathfrak{R} = \mathfrak{C}\). Thus \(\mathfrak{C}\) is a group of commuting elements of order \(q\).

\NFolio{F45}{191}A group \(\mathfrak{A}\) of order \(p^{\alpha}\) contained in \(\mathfrak{H}\) contains no invariant subgroup of \(\mathfrak{H}\). We can therefore use \(\mathfrak{A}\) to represent \(\mathfrak{H}\) as a transitive group of permutations of \(q^{\beta}\) symbols, and this group is primitive because \(\mathfrak{H}\) has no subgroup of order \(p^{\alpha}q^{\varrho}\). The known properties of a primitive solvable group of degree \(q^{\beta}\) give not only the result about the structure of the group \(\mathfrak{C}\) that we have just reached, but also a representation of \(\mathfrak{H}\) by nonhomogeneous linear substitutions and of \(\frac{\mathfrak{H}}{\mathfrak{C}}\) by homogeneous linear substitutions in \(\beta\) indeterminates, with integer coefficients taken with modulus \(q\).

If \(\delta\) is arbitrary but \(<\alpha\), then in the group \(\frac{\mathfrak{H}}{\mathfrak{D}}\) any two subgroups of order \(p^{\alpha-\delta}\) are relatively prime. Thus all the theorems proved in the case \(\delta=0\) for the groups \(\mathfrak{H}\) and \(\mathfrak{C}\) hold in the general case for the groups \(\frac{\mathfrak{H}}{\mathfrak{D}}\) and \(\frac{\mathfrak{C}}{\mathfrak{D}}\). Finally, the same line of argument leads to the theorem:

III. \emph{If \(n\) is not divisible by the prime number \(p\), and no divisor of \(n\) other than \(1\) and \(n\) itself is congruent to \(1 \pmod{p}\), then a group \(\mathfrak{H}\) of order \(p^{\alpha}n\) has an invariant subgroup \(\mathfrak{D}\) of order \(p^{\delta}\) that is the greatest common divisor of any two groups of order \(p^{\alpha}\) contained in \(\mathfrak{H}\).}

\emph{If \(\mathfrak{H}\) does not have an invariant subgroup of order \(p^{\alpha}\), then the group \(\frac{\mathfrak{H}}{\mathfrak{D}}\) can be represented as a \emph{primitive} group of permutations of \(n\) symbols. If \(n\) is divisible by more than one prime number, then \(\mathfrak{H}\) is not solvable.}

For the number of groups \(\mathfrak{A}\) of order \(p^{\alpha}\) contained in \(\mathfrak{H}\) is equal to \(n\), and \(\mathfrak{H}\) has no subgroup of order \(p^{\alpha}m\) with \(1<m<n\) (nor any subgroup of order \(p^{\beta}m\) with \(\delta<\beta\leq\alpha\) and \(1<m<n\), where \(m\) is a divisor of \(n\)). Thus \(\mathfrak{H}\) has no invariant subgroup of order \(m\) where \(m\) is a proper divisor of \(n\). If \(\delta=0\), so that \(n\equiv 1 \pmod{p^{\alpha}}\), then \(\mathfrak{H}\) also has no invariant subgroup whose order is a power of \(p\). But every solvable group has an invariant subgroup whose order is a power of a prime number (cf. Theorem IV.). Thus if \(n\) is not a power of a prime number, then \(\mathfrak{H}\) cannot be solvable. The same conclusion follows from the theorem discovered by \textsc{Abel} (Oeuvres compl. II. p. 222, prop. 3) that a solvable group of permutations can be primitive only if its degree is a power of a prime number. Thus if \(\delta\) is arbitrary but \(<\alpha\), then \(\frac{\mathfrak{H}}{\mathfrak{D}}\) is not solvable, and neither is \(\mathfrak{H}\) itself.

\NFolio{F45}{192}To make the course of the arguments above clearer, I add the following observation:

IV. \emph{If \(p^{\alpha}\) is the highest power of the prime number \(p\) that divides the order of a group \(\mathfrak{H}\), and if for every prime number \(p\) the greatest common divisor of all the groups of order \(p^{\alpha}\) contained in \(\mathfrak{H}\) is the principal group, then \(\mathfrak{H}\) is not solvable.}

Let \(\mathfrak{R}\) be an invariant subgroup of \(\mathfrak{H}\), distinct from the principal group, that contains no invariant subgroup of \(\mathfrak{H}\) other than the principal group and the group \(\mathfrak{R}\) itself. If \(\mathfrak{H}\) is solvable, then the order of \(\mathfrak{R}\) is a power of a prime number, say \(p^{\varrho}\), where \(\varrho>0\). Let \(p^{\alpha}\) be the highest power of \(p\) dividing \(h\), and \(\mathfrak{A}\) a group of order \(p^{\alpha}\) contained in \(\mathfrak{H}\). Then every group conjugate to \(\mathfrak{A}\), and thus every group of order \(p^{\alpha}\) contained in \(\mathfrak{H}\), is divisible by \(\mathfrak{R}\), and hence so is the greatest common divisor \(\mathfrak{D}\) of those groups. Consequently \(\mathfrak{D}\) is distinct from the principal group.

\Head{\SecMark{F45-s7}{§ 7}§ 7.}
The theorem proved above can be generalized as follows:

\emph{If \(p\) and \(q\) are two distinct prime numbers, if \(m\) is divisible by no square and \(m\varphi(m)\) is divisible by neither \(p\) nor \(q\), then every group \(\mathfrak{S}\) of order \(s=mp^{\alpha}q\) is solvable and contains an invariant subgroup \(\mathfrak{H}\) of order \(p^{\alpha}q\), and either just one or \(q\) subgroups of order \(p^{\alpha}\).}

\emph{If \(r\) is any divisor of \(s\) relatively prime to \(\frac{s}{r}\), then \(\mathfrak{S}\) has a subgroup of order \(r\).}

\emph{The groups \(\mathfrak{C}\) and \(\mathfrak{D}\) belonging to \(\mathfrak{H}\) are also characteristic subgroups of \(\mathfrak{S}\).}

\emph{The elements of \(\mathfrak{S}\) that commute with a subgroup of order \(p^{\alpha}\) form a group of order \(mp^{\alpha}\) or \(mp^{\alpha}q\); the elements of \(\mathfrak{S}\) that commute with a subgroup of order \(q\) form a group of order \(mp^{\alpha-\lambda}q\).}

If \(m=p_1p_2\cdots p_n\), then the prime numbers \(p_1,\penalty300 p_2,\penalty300 \cdots p_n\), \(p\) and \(q\) are all distinct from one another, and none of the numbers \(p_1-1,\penalty300 p_2-1,\penalty300 \cdots p_n-1\) is divisible by \(p\) or \(q\). In my paper \emph{\Go{en-F39}{Über auflösbare Gruppen}}, Sitzungsber. 1893, whose results I use several times below, I showed that a group \(\mathfrak{S}\) of such an order contains exactly \(p^{\alpha}q\) elements whose order divides \(p^{\alpha}q\). We have to prove that these form a group \(\mathfrak{H}\). Then \(\mathfrak{H}\) is an invariant subgroup of \(\mathfrak{S}\). I assume that this theorem has already been proved for groups whose order is a proper divisor of \(s\). For every divisor of \(s\) is a number of the same form as \(s\). To see this, we need only arrange the prime \NFolio{F45}{193}factors of \(m\) so that \(p_1<p_2<\cdots<p_n\), or more generally so that \(p_1-1\) is relatively prime to \(\frac{m}{p_1}\), \(p_2-1\) to \(\frac{m}{p_1p_2}\), and so on.

Let \(\mathfrak{A}\) be a group of order \(p^{\alpha}\) contained in \(\mathfrak{S}\). The elements of \(\mathfrak{S}\) that commute with \(\mathfrak{A}\) form a group \(\mathfrak{A}'\) of order \(a'=ap^{\alpha}\) or \(ap^{\alpha}q\), where \(a\) is a divisor of \(m\). In the latter case \(\frac{\mathfrak{A}'}{\mathfrak{A}}\) has a subgroup of order \(q\), so \(\mathfrak{A}'\) has a subgroup \(\mathfrak{H}\) of order \(p^{\alpha}q\). This is an invariant subgroup of \(\mathfrak{S}\) and, as a subgroup of \(\mathfrak{A}'\), contains an invariant subgroup \(\mathfrak{A}\) of order \(p^{\alpha}\). Consequently, by II., \Go{en-F45-s2}{§ 2}, \(\mathfrak{A}\) is also an invariant subgroup of \(\mathfrak{S}\), and there is only one subgroup \(\mathfrak{A}\) in \(\mathfrak{S}\). Therefore \(a'=s\) and \(a=m\).

If \(a'=ap^{\alpha}\), then \(\mathfrak{S}\) contains exactly \(\frac{s}{a'}\), and thus at least \(q\), groups \(\mathfrak{A}\) of order \(p^{\alpha}\). Choose two of these so that the order \(p^{\delta}\) of their greatest common divisor \(\mathfrak{D}\) is as large as possible.

If \(\delta=0\), so that any two of those groups \(\mathfrak{A}\) are relatively prime, then, since their number is \(\geq q\), they contain between them at least \((p^{\alpha}-1)q\) elements whose order divides \(p^{\alpha}\). Thus \(\mathfrak{S}\) contains at most \(q\) elements of order \(q\), so it has an invariant subgroup \(\mathfrak{Q}\) of order \(q\) and also contains no more than \(q\) groups \(\mathfrak{A}\), so that \(a=m\). The group \(\frac{\mathfrak{S}}{\mathfrak{Q}}\) of order \(mp^{\alpha}\) has an invariant subgroup \(\frac{\mathfrak{H}}{\mathfrak{Q}}\) of order \(p^{\alpha}\), and hence \(\mathfrak{S}\) itself has an invariant subgroup \(\mathfrak{H}\) of order \(p^{\alpha}q\).

Now let \(\delta>0\). The elements of \(\mathfrak{S}\) that commute with \(\mathfrak{D}\) form a group \(\mathfrak{D}'\) of order \(d'=bp^{\beta}\) or \(bp^{\beta}q\), where \(b\) is a divisor of \(m\). This group does not contain an invariant subgroup \(\mathfrak{B}\) of order \(p^{\beta}\), and therefore we cannot have \(d'=bp^{\beta}\).

The order \(bp^{\beta-\delta}q\) of the group \(\frac{\mathfrak{D}'}{\mathfrak{D}}\) is a proper divisor of \(s\). It therefore has an invariant subgroup of order \(p^{\beta-\delta}q\), and consequently \(\mathfrak{D}'\) has an invariant subgroup \(\mathfrak{H}\) of order \(p^{\beta}q\). This group does not have an invariant subgroup \(\mathfrak{B}\) of order \(p^{\beta}\), since otherwise, by II., \Go{en-F45-s2}{§ 2}, \(\mathfrak{B}\) would be an invariant subgroup of \(\mathfrak{D}'\). Thus \(\mathfrak{H}\) contains \(q\) distinct groups \(\mathfrak{B}\), and \(\mathfrak{D}'\) contains just as many, because all the elements of \(\mathfrak{D}'\) whose order divides \(p^{\beta}q\) are contained in \(\mathfrak{H}\). Consequently there are exactly \(q\) groups \(\mathfrak{A}\) of order \(p^{\alpha}\) in \(\mathfrak{S}\) that are divisible by \(\mathfrak{D}\), and \(\mathfrak{D}\) is also the greatest common divisor of any two of those \(q\) groups. Thus they contain between them \((p^{\alpha}-p^{\delta})q\) elements that do not belong to the group \(\mathfrak{D}\). Since \(\mathfrak{D}\) is also the greatest common divisor of any two of the \(q\) groups \(\mathfrak{B}\), \NFolio{F45}{194}\(\mathfrak{H}\) has an invariant subgroup \(\mathfrak{C}\) of order \(p^{\delta}q\) that contains the invariant subgroup \(\mathfrak{D}\) and in addition \(p^{\delta}(q-1)\) elements whose order is divisible by \(q\). Thus the \(p^{\delta}q\) elements of the group \(\mathfrak{C}\) are distinct from the \((p^{\alpha}-p^{\delta})q\) elements defined above whose order divides \(p^{\alpha}\), and together with them they make up all \(p^{\alpha}q\) elements of \(\mathfrak{S}\) whose order divides \(p^{\alpha}q\). Consequently there are no more than those \(p^{\delta}(q-1)\) elements in \(\mathfrak{S}\) whose order is divisible by \(q\) and divides \(p^{\alpha}q\). The group \(\mathfrak{C}\) they generate is therefore an invariant subgroup of \(\mathfrak{S}\), and, by II., \Go{en-F45-s2}{§ 2}, so is the group \(\mathfrak{D}\). Hence \(\mathfrak{D}'=\mathfrak{S}\), \(d'=s\), \(\beta=\alpha\), \(b=m\).

The group \(\mathfrak{H}\) of order \(p^{\alpha}q\) contains all the elements of \(\mathfrak{S}\) whose order divides \(p^{\alpha}q\), and hence all the subgroups \(\mathfrak{A}\) of order \(p^{\alpha}\). Thus there are exactly \(q\) groups \(\mathfrak{A}\) in \(\mathfrak{S}\), and
\[a'=\frac{s}{q}=mp^{\alpha}.\]
Likewise, \(\mathfrak{H}\) contains all the elements of \(\mathfrak{S}\) whose order is equal to \(q\), and hence all the subgroups \(\mathfrak{Q}\) of order \(q\). Their number is thus a divisor of \(p^{\alpha}\), say \(p^{\lambda}\). Consequently, if the elements of \(\mathfrak{S}\) that commute with \(\mathfrak{Q}\) form a group \(\mathfrak{S}_0\), then its order is \(s_0=mp^{\alpha-\lambda}q\).

If \(r\) is a divisor of \(s\) relatively prime to \(\frac{s}{r}\), then \(\mathfrak{S}\) contains at least one subgroup of order \(r\): I assume that this theorem too has already been proved for all groups whose order is a proper divisor of \(s\). Let \(p_1<p_2<\cdots<p_n\).

If \(r\) is not divisible by \(q\), let \(p_{\lambda}\) be the last of the numbers \(p_1,\penalty300 p_2,\penalty300 \cdots p_n\) and \(p_{n+1}=p^{\alpha}\) that divides \(r\), and let \(\mathfrak{P}\) be a group of order \(p_{\lambda}\) contained in \(\mathfrak{S}\). The elements of \(\mathfrak{S}\) that commute with \(\mathfrak{P}\) form a group \(\mathfrak{P}'\) whose order, by the paper cited above, is divisible by \(p_1p_2\cdots p_{\lambda}\) and is thus equal to \(p_1p_2\cdots p_{\lambda}c\). By the assumption we have made, \(\frac{\mathfrak{P}'}{\mathfrak{P}}\) contains a group of order \(\frac{r}{p_{\lambda}}\), so \(\mathfrak{P}'\) contains a group of order \(r\).

If \(r\) is divisible by \(p^{\alpha}q\), then \(\frac{\mathfrak{S}}{\mathfrak{H}}\) contains a group of order \(\frac{r}{p^{\alpha}q}\), so \(\mathfrak{S}\) contains a group of order \(r\).

Finally, if \(r\) is divisible by \(q\) but not by \(p\), then the group \(\frac{\mathfrak{S}_0}{\mathfrak{Q}}\) contains a group of order \(\frac{r}{q}\), so \(\mathfrak{S}_0\) contains a group of order \(r\).

\UnitStart{F46}{1}{1895b. Generalization of Sylow's Theorem}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1895, pp.~981–993}
\NFolio{F46}{981}\ChapTitle{Generalization of Sylow's Theorem}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
Every finite group whose order is divisible by the prime number \(p\) contains elements of order \(p\). (\textsc{Cauchy}, \emph{Mémoire sur les arrangements que l'on peut former avec des lettres données} \textup{[Memoir on the Arrangements That Can Be Formed with Given Letters]}. Exercices d'analyse et de physique Mathématique, tome III, § XII p. 250.) The number of these elements, as I will show here, is always a number of the form \((p-1)(np+1)\). From that theorem \textsc{Sylow} derived the more general one that a group whose order \(h\) is divisible by \(p^{\varkappa}\) must have subgroups of order \(p^{\varkappa}\). (\emph{Théorèmes sur les groupes de substitutions} \textup{[Theorems on Groups of Substitutions]}, Math. Ann. vol. V.) I gave a simple proof of this in my paper \emph{\Go{en-F33}{Neuer Beweis des \textsc{Sylow}'schen Satzes}}, \textsc{Crelle}'s Journal vol. 100. The number of these subgroups, as I will show here, must always be \(\equiv 1 \pmod{p}\). If \(p^{\lambda}\) is the highest power of \(p\) contained in \(h\), then \textsc{Sylow} proved this theorem only for the case \(\varkappa = \lambda\). In that case any two groups of order \(p^{\lambda}\) contained in \(\mathfrak{H}\) are conjugate, and their number \(np+1\) is a divisor of \(h\), whereas for \(\varkappa < \lambda\) this is in general not so. I reach the results just mentioned by a new route, from a theorem of group theory that seems not to have been noticed until now:

\emph{In a group of order \(h\), the number of elements whose order divides \(g\) is divisible by the greatest common divisor of \(g\) and \(h\).}

\Head{\SecMark{F46-s1}{§ 1}§ 1.}
If \(p\) is a prime number, then a group \(\mathfrak{P}\) of order \(p^{\lambda}\) has a series of invariant subgroups (a principal series) \(\mathfrak{P}_1,\penalty300  \mathfrak{P}_2,\penalty300  \ldots \mathfrak{P}_{\lambda-1}\) of orders \(p, p^2 \ldots p^{\lambda-1}\), each contained in the next. \textsc{Sylow} (loc. cit. p. 588) deduces this result from the theorem:

I. \emph{Every group of order \(p^{\lambda}\) contains an invariant element of order \(p\).}

An \emph{invariant element of a group} \(\mathfrak{H}\) is an element of \(\mathfrak{H}\) that commutes with every element of \(\mathfrak{H}\). If \(\mathfrak{P}\) contains \NFolio{F46}{982}the invariant element \(P\) of order \(p\), then the powers of \(P\) form an invariant subgroup \(\mathfrak{P}_1\) of \(\mathfrak{P}\) whose order is \(p\). Likewise \(\frac{\mathfrak{P}}{\mathfrak{P}_1}\) has an invariant subgroup \(\frac{\mathfrak{P}_2}{\mathfrak{P}_1}\) of order \(p\), so \(\mathfrak{P}\) has an invariant subgroup \(\mathfrak{P}_2\) of order \(p^2\) that contains \(\mathfrak{P}_1\), and so on. In my paper \emph{\Go{en-F34}{Über die Congruenz nach einem aus zwei endlichen Gruppen gebildeten Doppelmodul}}, \textsc{Crelle}'s Journal vol. 101 (\Go{en-F34-s3}{§ 3}, IV), I added the following observation to that theorem:

II. \emph{Every group of order \(p^{\lambda-1}\) contained in a group of order \(p^{\lambda}\) is an invariant subgroup.}

I gave other proofs of this in my paper \emph{\Go{en-F45}{Über endliche Gruppen}}, Sitzungsberichte 1895 (\Go{en-F45-s2}{§ 2}, III, IV, V; \Go{en-F45-s4}{§ 4}, II). It can be deduced from Theorem I as follows: Let \(\mathfrak{H}\) be a group of order \(p^{\lambda}\), \(\mathfrak{G}\) a subgroup of order \(p^{\lambda-1}\), \(P\) an invariant element of \(\mathfrak{H}\) whose order is \(p\), and \(\mathfrak{P}\) the group of powers of \(P\). If \(\mathfrak{G}\) is divisible by \(\mathfrak{P}\), then \(\frac{\mathfrak{G}}{\mathfrak{P}}\) is an invariant subgroup of \(\frac{\mathfrak{H}}{\mathfrak{P}}\), since we may assume Theorem II already proved for groups whose order is less than \(p^{\lambda}\). Hence \(\mathfrak{G}\) is also an invariant subgroup of \(\mathfrak{H}\). If \(\mathfrak{G}\) is not divisible by \(\mathfrak{P}\), then \(\mathfrak{H} = \mathfrak{G}\mathfrak{P}\), or in other words every element of \(\mathfrak{H}\) can be written in the form \(H = GP^{\nu}\), where \(G\) is an element of \(\mathfrak{G}\). Now \(G\) commutes with \(\mathfrak{G}\), and \(P\) even commutes with every element of \(\mathfrak{G}\). Hence \(H\) also commutes with \(\mathfrak{G}\).

The theorem mentioned at the start can be supplemented in another direction:

III. \emph{Every invariant subgroup of order \(p\) of a group of order \(p^{\lambda}\) consists of the powers of an invariant element.}

Let \(\mathfrak{H}\) be a group of order \(p^{\lambda}\), and \(\mathfrak{P}\) an invariant subgroup of order \(p\). If \(Q\) is any element of \(\mathfrak{H}\) and \(q = p^{\varkappa}\) is its order, then the powers of \(Q\) form a group \(\mathfrak{Q}\) of order \(q\) contained in \(\mathfrak{H}\). If \(\mathfrak{P}\) is a divisor of \(\mathfrak{Q}\), then every element \(P\) of \(\mathfrak{P}\) is a power of \(Q\) and hence commutes with \(Q\). If \(\mathfrak{P}\) is not a divisor of \(\mathfrak{Q}\), then \(\mathfrak{P}\) and \(\mathfrak{Q}\) are relatively prime. The group \(\mathfrak{P}\) commutes with every element of \(\mathfrak{H}\), and hence with every element of \(\mathfrak{Q}\). Thus \(\mathfrak{P}\mathfrak{Q}\) is a group of order \(p^{\varkappa+1}\), and \(\mathfrak{P}\) is an invariant subgroup of it. But by Theorem II, \(\mathfrak{Q}\) is also such a subgroup. Hence \(P\) commutes with \(Q\), by the theorem:

IV. \emph{If each of the two relatively prime groups \(\mathfrak{A}\) and \(\mathfrak{B}\) commutes with every element of the other, then every element of \(\mathfrak{A}\) commutes with every element of \(\mathfrak{B}\).}

\NFolio{F46}{983}For if \(A\) is an element of \(\mathfrak{A}\) and \(B\) an element of \(\mathfrak{B}\), then the element
\[A(BA^{-1}B^{-1}) = (ABA^{-1})B^{-1}\]
is contained in both \(\mathfrak{A}\) and \(\mathfrak{B}\), and is therefore the principal element \(E\).

I will prove Theorem III in a second way: If \(Q^{-1}PQ = P^a\), then \(Q^{-q}PQ^q = P^{a^q}\). Thus if \(Q^q = E\), we have \(a^q \equiv 1 \pmod{p}\). Now \(a^{p-1} \equiv 1 \pmod{p}\), so since \(q\) and \(p-1\) are relatively prime, we also have \(a \equiv 1 \pmod{p}\), and hence \(PQ = QP\).

Finally, a third proof follows from the more general theorem:

V. \emph{Every invariant subgroup of a group \(\mathfrak{H}\) of order \(p^{\lambda}\) contains an invariant element of \(\mathfrak{H}\) whose order is \(p\).}

Divide the elements of \(\mathfrak{H}\) into classes of conjugate elements (conjugate in \(\mathfrak{H}\)). If a class consists of just one element, that element is invariant, and conversely every invariant element of \(\mathfrak{H}\) forms a class by itself. Let \(\mathfrak{G}\) be an invariant subgroup of \(\mathfrak{H}\) and \(p^{\varkappa}\) its order. Then if the group \(\mathfrak{G}\) contains one element of a class, it contains all the elements of that class. Choose one element from each of the \(n\) classes contained in \(\mathfrak{G}\), giving \(G_1,\penalty300  G_2,\penalty300  \ldots G_n\). If the elements of \(\mathfrak{H}\) that commute with \(G_{\nu}\) form a group of order \(p^{\lambda_{\nu}}\), then the number of elements of \(\mathfrak{H}\) conjugate to \(G_{\nu}\), and hence the number of elements of the class represented by \(G_{\nu}\), is \(p^{\lambda-\lambda_{\nu}}\) (\textsc{Crelle}'s Journal vol. 100, p. 181). Hence
\[p^{\varkappa} = p^{\lambda-\lambda_1} + p^{\lambda-\lambda_2} + \cdots + p^{\lambda-\lambda_n}.\]

If \(G_1\) is the principal element \(E\), then \(\lambda = \lambda_1\). Thus the last \(n-1\) terms on the right side of this equation cannot all be divisible by \(p\). There must therefore be another index \(\nu > 1\) for which \(\lambda_{\nu} = \lambda\). Then \(G_{\nu}\) is an invariant element of \(\mathfrak{H}\) whose order is \(p^{\mu} > 1\), and the \(p^{\mu-1}\)th power of \(G_{\nu}\) is an invariant element of \(\mathfrak{H}\) of order \(p\) contained in \(\mathfrak{G}\).

\Head{\SecMark{F46-s2}{§ 2}§ 2.}
I. \emph{If \(a\) and \(b\) are relatively prime, an element of order \(ab\) can always be written, in just one way, as a product of two elements of orders \(a\) and \(b\) that commute with each other.}

If \(A\) and \(B\) are two commuting elements whose orders \(a\) and \(b\) are relatively prime, then \(AB = C\) has order \(ab\). Conversely, let \(C\) be any element of order \(ab\). If we choose the integers \(x\) and \(y\) so that \(ax + by = 1\), \NFolio{F46}{984}and set \(ax = \beta\), \(by = \alpha\), then \(C = C^{\alpha}C^{\beta}\), and \(C^{\alpha}\), since \(y\) is relatively prime to \(a\), has order \(a\), and \(C^{\beta}\) has order \(b\). (\textsc{Cauchy}, loc. cit. § V, p. 179.) Now suppose also that \(C = AB\), where \(A\) and \(B\) have orders \(a\) and \(b\) and commute with each other. Then \(C^{\alpha} = A^{\alpha}B^{\alpha}\), \(B^{\alpha} = B^{by} = E\), \(A^{\alpha} = A^{1-\beta} = A\), so \(A = C^{\alpha}\) and \(B = C^{\beta}\). As powers of \(C\), both \(A\) and \(B\) belong to every group to which \(C\) belongs.

II. \emph{If the order of a group is divisible by \(n\), then the number of elements of the group whose order divides \(n\) is a multiple of \(n\).}

Let \(\mathfrak{H}\) be a group of order \(h\) and \(n\) a divisor of \(h\). I assume the theorem proved for every group whose order is \(h' < h\) and for every divisor \(n'\) of \(h'\). The number of elements of \(\mathfrak{H}\) whose order divides \(n\) is equal to \(n\) if \(n = h\). Thus if \(n < h\), I can assume that the theorem has already been proved for every divisor of \(h\) that is \(> n\). Then if \(p\) is a prime number dividing \(\frac{h}{n}\), the number of elements of \(\mathfrak{H}\) whose order divides \(np\) is divisible by \(np\), and hence also by \(n\). Let \(np = p^{\lambda}r\), where \(r\) is not divisible by \(p\) and \(\lambda \geq 1\). Let \(\mathfrak{K}\) be the complex of elements of \(\mathfrak{H}\) whose order divides \(np\) but not \(n\), and hence is divisible by \(p^{\lambda}\), and let \(k\) be the order of this complex. It remains only to show that the number \(k\), if nonzero, is divisible by \(n\). To this end I prove that \(k\) is divisible by \(p^{\lambda-1}\) and by \(r\).

I divide the elements of \(\mathfrak{K}\) into systems, counting two elements as belonging to the same system if each is a power of the other. All the elements of a system have the same order \(m\). Their number is \(\varphi(m)\). The system is completely determined by any one of its elements \(A\): it is formed by the elements \(A^{\mu}\), where \(\mu\) runs through the \(\varphi(m)\) numbers that are \(< m\) and relatively prime to \(m\). If \(A\) is an element of the complex \(\mathfrak{K}\), then all the elements of the system represented by \(A\) also belong to \(\mathfrak{K}\). Then the order \(m\) of \(A\) is divisible by \(p^{\lambda}\), and so \(\varphi(m)\) is divisible by \(p^{\lambda-1}\). Since the number of elements in each of the systems into which \(\mathfrak{K}\) is divided is divisible by \(p^{\lambda-1}\), \(k\) must also be divisible by \(p^{\lambda-1}\).

To show, secondly, that \(k\) is also divisible by \(r\), I again divide the elements of \(\mathfrak{K}\) into systems, this time of a different kind, but still so that the number of elements in each system is divisible by \(r\). Every element of \(\mathfrak{K}\) can be written, in just one way, as the product of an element \(P\) of order \(p^{\lambda}\) and an element \(Q\) that commutes with it and whose order divides \(r\). \NFolio{F46}{985}Conversely, every product \(PQ\) formed in this way belongs to the complex \(\mathfrak{K}\).

Let \(P\) be any fixed element of order \(p^{\lambda}\). All the elements of \(\mathfrak{H}\) that commute with \(P\) form a group \(\mathfrak{Q}\) whose order \(q\) is divisible by \(p^{\lambda}\). The powers of \(P\) form a group \(\mathfrak{P}\) of order \(p^{\lambda}\) that is an invariant subgroup of \(\mathfrak{Q}\). The elements \(Q\) of \(\mathfrak{Q}\) that satisfy the equation \(Y^r = E\) are exactly those that satisfy the equation \(Y^t = E\), where \(t\) is the greatest common divisor of \(q\) and \(r\). The first question is how many such elements there are.

Every element of \(\mathfrak{Q}\) can be written, in just one way, as a product of an element \(A\) whose order is a power of \(p\) and an element \(B\) that commutes with it and whose order is not divisible by \(p\).

If the \(t\)th power of \(AB\) belongs to the group \(\mathfrak{P}\), then
\[(AB)^t = A^t B^t = P^s, \quad \text{so} \quad A^t = P^s, \quad B^t = E,\]
because this element too can be decomposed in the indicated way in only one way. Thus \(A^t\) belongs to the group \(\mathfrak{P}\), and hence so does \(A\) itself, since \(t\) is not divisible by \(p\). The order of the group \(\frac{\mathfrak{Q}}{\mathfrak{P}}\) is \(\frac{q}{p^{\lambda}} < h\). The number of (complex) elements of this group that satisfy the equation \(Y^t = E\) is therefore a multiple of \(t\), say \(tu\). If \(\mathfrak{P} AB\) is such an element, then, because \(A\) belongs to the group \(\mathfrak{P}\), we have \(\mathfrak{P} A = \mathfrak{P}\), so \(\mathfrak{P} AB = \mathfrak{P} B\). Since \(B\), as an element of \(\mathfrak{Q}\), commutes with \(P\), the complex \(\mathfrak{P} B\) contains only one element whose order divides \(t\), namely \(B\) itself, while the order of every other element of \(\mathfrak{P} B\) is divisible by \(p\). Let
\[\mathfrak{P}B + \mathfrak{P}B_1 + \mathfrak{P}B_2 + \cdots\]
be the \(tu\) distinct (complex) elements of the group \(\frac{\mathfrak{Q}}{\mathfrak{P}}\) whose \(t\)th power is contained in \(\mathfrak{P}\); this complex then also contains all the elements of \(\mathfrak{Q}\) whose \(t\)th power is (absolutely) equal to \(E\). But only the elements \(B,\penalty300  B_1,\penalty300  B_2,\penalty300  \cdots\) have this property. Hence \(\mathfrak{Q}\) contains exactly \(tu\) elements that satisfy the equation \(Y^t = E\), or in other words, for any fixed element \(P\) of order \(p^{\lambda}\), there are exactly \(tu\) elements that commute with \(P\) and whose order divides \(r\).

The number of elements of \(\mathfrak{H}\) that commute with \(P\) is \(q\). The number of elements \(P,\penalty300  P_1,\penalty300  P_2,\penalty300  \cdots\) of \(\mathfrak{H}\) that are conjugate to \(P\) in \(\mathfrak{H}\) is therefore \(\frac{h}{q}\). Then there are also exactly \(tu\) \NFolio{F46}{986}elements \(Q_1\) in \(\mathfrak{H}\) that commute with \(P_1\) and whose order divides \(r\). If we take for \(X\) in turn each of the \(\frac{h}{q}\) elements \(P,\penalty300  P_1,\penalty300  P_2,\penalty300  \cdots\), and for \(Y\) each time the \(tu\) elements that commute with \(X\) and satisfy the equation \(Y^r = E\), we get a system \(\mathfrak{K}'\) of
\[k' = \frac{h}{q} tu\]
distinct elements \(XY\) of the complex \(\mathfrak{K}\). Now \(h\) is divisible by each of the two numbers \(q\) and \(r\), and hence also by their least common multiple \(\frac{qr}{t}\). Thus \(k'\) is divisible by \(r\). The system \(\mathfrak{K}'\) is completely determined by any one of its elements. No two distinct systems \(\mathfrak{K}',\penalty300  \mathfrak{K}'',\penalty300  \cdots\) have an element in common. Their orders \(k',\penalty300  k'',\penalty300  \cdots\) are all divisible by \(r\). Hence \(k = k' + k'' + \cdots\) is also divisible by \(r\).

The number of elements of a group that satisfy the equation \(X^n = E\) is \(mn\); the integer \(m\) is \(> 0\), because \(X = E\) always satisfies that equation.

III. \emph{If the order of a group \(\mathfrak{H}\) is divisible by \(n\), then the elements of \(\mathfrak{H}\) whose order divides \(n\) generate a characteristic subgroup of \(\mathfrak{H}\) whose order is divisible by \(n\).}

Let \(\mathfrak{N}\) be the complex of elements of \(\mathfrak{H}\) that satisfy the equation \(X^n = E\). If \(X\) is an element of \(\mathfrak{N}\), and \(R\) is any element that commutes with \(\mathfrak{H}\), then \(R^{-1}XR\) is also an element of \(\mathfrak{N}\). Hence \(R^{-1}\mathfrak{N} R = \mathfrak{N}\). Let the complex \(\mathfrak{N}\) generate a group \(\mathfrak{G}\) of order \(g\). Then \(R^{-1}\mathfrak{G} R = \mathfrak{G}\) as well, so \(\mathfrak{G}\) is a characteristic subgroup of \(\mathfrak{H}\).

If \(q^{\mu}\) is the highest power of the prime number \(q\) dividing \(n\), then \(q^{\mu}\) also divides \(h\). Hence \(\mathfrak{H}\) contains a group \(\mathfrak{Q}\) of order \(q^{\mu}\). Now \(\mathfrak{N}\) is divisible by \(\mathfrak{Q}\), so \(\mathfrak{G}\) is too, and consequently \(g\) is divisible by \(q^{\mu}\). Since this holds for every prime number \(q\) dividing \(n\), \(g\) is divisible by \(n\).

I add the following observation about the relation of the complex \(\mathfrak{N}\) to the group \(\mathfrak{G}\): In \emph{\Go{en-F45}{Über endliche Gruppen},} \Go{en-F45-s1}{§ 1}, I considered the powers \(\mathfrak{N},\penalty300  \mathfrak{N}^2,\penalty300  \mathfrak{N}^3,\penalty300  \cdots\) of a complex \(\mathfrak{N}\). If \(\mathfrak{N}^{r+s}\) is the first in the sequence to equal an earlier power \(\mathfrak{N}^r\), then \(\mathfrak{N}^{\varrho} = \mathfrak{N}^{\sigma}\) if and only if \(\varrho \equiv \sigma \pmod{s}\) and \(\varrho\) and \(\sigma\) are both \(\geq r\). Let \(t\) be the number uniquely determined by the conditions \(t \equiv 0 \pmod{s}\) and \(r \leq t < r + s\). Then \(\mathfrak{N}^t\) is the only group among those powers. If \(\mathfrak{N}\) contains the principal element \(E\), then \(\mathfrak{N}^{\varrho+1}\) is divisible by \(\mathfrak{N}^{\varrho}\). Hence \(\mathfrak{G} = \mathfrak{N}^t\) is divisible by \(\mathfrak{N}\). If \(N\) is an element of the group \(\mathfrak{G}\), then \(\mathfrak{G} N = \mathfrak{G}\). More generally, then, if \(\mathfrak{N}\) is a complex \NFolio{F46}{987}of elements contained in the group \(\mathfrak{G}\), we have \(\mathfrak{G}\mathfrak{N} = \mathfrak{G}\). Thus \(\mathfrak{N}^{t+1} = \mathfrak{N}^t\), so \(s = 1\) and \(t = r\). Consequently, in the sequence of powers of \(\mathfrak{N}\), \(\mathfrak{N}^r = \mathfrak{N}^{r+1}\) is the first to equal a later power, and it is the group generated by the complex \(\mathfrak{N}\).

IV. \emph{If the order of a group \(\mathfrak{H}\) is divisible by the two relatively prime numbers \(r\) and \(s\), and if there are in \(\mathfrak{H}\) exactly \(r\) elements \(A\) whose order divides \(r\) and exactly \(s\) elements \(B\) whose order divides \(s\), then each of the \(r\) elements \(A\) commutes with each of the \(s\) elements \(B\), and there are in \(\mathfrak{H}\) exactly \(rs\) elements whose order divides \(rs\), namely the \(rs\) distinct elements \(AB = BA\).}

For every element \(C\) of \(\mathfrak{H}\) whose order divides \(rs\) can be written as a product of two commuting elements \(A\) and \(B\) whose orders divide \(r\) and \(s\). Now \(\mathfrak{H}\) contains no more than \(r\) elements \(A\) and no more than \(s\) elements \(B\). So unless each of the \(r\) elements \(A\) commuted with each of the \(s\) elements \(B\) and the \(rs\) elements \(AB\) were all distinct as well, \(\mathfrak{H}\) would contain fewer than \(rs\) elements \(C\). But that contradicts Theorem II.

\Head{\SecMark{F46-s3}{§ 3}§ 3.}
If the order \(h\) of the group \(\mathfrak{H}\) is divisible by the prime number \(p\), then \(\mathfrak{H}\) contains elements of order \(p\), in fact \(mp - 1\) of them, because there are \(mp\) elements in \(\mathfrak{H}\) whose order divides \(p\). From this theorem of \textsc{Cauchy}, \textsc{Sylow} deduced the more general theorem that every group whose order is divisible by \(p^{\varkappa}\) has a subgroup of order \(p^{\varkappa}\). In his proof he uses the language of substitution theory. If we want to avoid it, we should use the method I followed in proving Theorems V and VIII, \Go{en-F45-s2}{§ 2}, in my paper \emph{\Go{en-F45}{Über endliche Gruppen}}.

Another proof comes from dividing the \(mp - 1\) elements \(P\) of order \(p\) contained in \(\mathfrak{H}\) into classes of conjugate elements. If the elements of \(\mathfrak{H}\) that commute with \(P\) form the group \(\mathfrak{G}\) of order \(g\), then the number of elements conjugate to \(P\) is \(\frac{h}{g}\). Hence
\[mp - 1 = \sum \frac{h}{g},\]
where the sum is taken over the distinct classes into which the elements \(P\) break up. It follows from this equation that the terms \(\frac{h}{g}\) are not all divisible by \(p\). Let \(p^{\lambda}\) be the highest power of \(p\) dividing \(h\), and let \(\varkappa \leq \lambda\). If \(\frac{h}{g}\) is not divisible by \(p\), \NFolio{F46}{988}then \(g\) is divisible by \(p^{\lambda}\). The powers of \(P\) form a group \(\mathfrak{P}\) of order \(p\) that is an invariant subgroup of \(\mathfrak{G}\). The order of the group \(\frac{\mathfrak{G}}{\mathfrak{P}}\) is \(\frac{g}{p} < h\). For this group we may therefore take the theorems we want to prove for \(\mathfrak{H}\) as already known. It thus contains a group \(\frac{\mathfrak{P}_{\varkappa}}{\mathfrak{P}}\) of order \(p^{\varkappa-1}\) and, if \(\varkappa < \lambda\), a group \(\frac{\mathfrak{P}_{\varkappa+1}}{\mathfrak{P}}\) of order \(p^{\varkappa}\) divisible by \(\frac{\mathfrak{P}_{\varkappa}}{\mathfrak{P}}\). Consequently \(\mathfrak{H}\) contains the group \(\mathfrak{P}_{\varkappa}\) of order \(p^{\varkappa}\) and the group \(\mathfrak{P}_{\varkappa+1}\) of order \(p^{\varkappa+1}\) divisible by \(\mathfrak{P}_{\varkappa}\).

\Head{\SecMark{F46-s4}{§ 4}§ 4.}
I. \emph{If the order of a group is divisible by the \(\varkappa\)th power of the prime number \(p\), then the number of groups of order \(p^{\varkappa}\) contained in it is of the form \(np+1\).}

Let \(r_{\varkappa}\) be the number of groups of order \(p^{\varkappa}\) contained in \(\mathfrak{H}\). Then the number of elements of \(\mathfrak{H}\) whose order is \(p\) is equal to \(r_1(p-1)\). As shown above, this number has the form \(mp-1\). Hence\FA{q-F46-4-1}
\[r_1 \equiv 1 \pmod{p}. \tag{1.}\]

Let \(r_{\varkappa-1} = r\), \(r_{\varkappa} = s\), and let\FA{q-F46-4-2}
\[\mathfrak{A}_1, \mathfrak{A}_2, \cdots \mathfrak{A}_r\tag{2.}\]
be the \(r\) groups of order \(p^{\varkappa-1}\) contained in \(\mathfrak{H}\) and\FA{q-F46-4-3}
\[\mathfrak{B}_1, \mathfrak{B}_2, \cdots \mathfrak{B}_s\tag{3.}\]
the \(s\) groups of order \(p^{\varkappa}\). Let the group \(\mathfrak{A}_{\varrho}\) be contained in \(a_{\varrho}\) of the groups \Go{en-q-F46-4-3}{(3.)}. Let the group \(\mathfrak{B}_{\sigma}\) be divisible by \(b_{\sigma}\) of the groups \Go{en-q-F46-4-2}{(2.)}. Then
\[a_1 + a_2 + \cdots + a_r = b_1 + b_2 + \cdots + b_s\tag{4.}\]
is the number of distinct pairs of groups \(\mathfrak{A}_{\varrho}\), \(\mathfrak{B}_{\sigma}\) for which \(\mathfrak{A}_{\varrho}\) is contained in \(\mathfrak{B}_{\sigma}\).

Let \(\mathfrak{A}\) be one of the groups \Go{en-q-F46-4-2}{(2.)}. Among the groups \Go{en-q-F46-4-3}{(3.)}, let \(\mathfrak{B}_1,\penalty300  \mathfrak{B}_2,\penalty300  \cdots \mathfrak{B}_a\) be those divisible by \(\mathfrak{A}\). By \Go{en-F46-s3}{§ 3}, \(a > 0\), and by Theorem II, \Go{en-F46-s1}{§ 1}, \(\mathfrak{A}\) is an invariant subgroup of each of these \(a\) groups, and hence of their least common multiple \(\mathfrak{G}\) as well. Thus the group \(\frac{\mathfrak{G}}{\mathfrak{A}}\) contains the \(a\) groups \(\frac{\mathfrak{B}_1}{\mathfrak{A}},\penalty300  \frac{\mathfrak{B}_2}{\mathfrak{A}},\penalty300  \cdots \frac{\mathfrak{B}_a}{\mathfrak{A}}\) of order \(p\) and no others. For if \(\frac{\mathfrak{B}}{\mathfrak{A}}\) is a group of order \(p\) contained in \(\frac{\mathfrak{G}}{\mathfrak{A}}\), \NFolio{F46}{989}then \(\mathfrak{B}\) is a group of order \(p^{\varkappa}\) divisible by \(\mathfrak{A}\). Thus by formula \Go{en-q-F46-4-1}{(1.)}, \(a \equiv 1 \pmod{p}\). Hence
\[a_{\varrho} \equiv 1, a_1 + a_2 + \cdots + a_r \equiv r \pmod{p}. \tag{5.}\]

I now need the lemma:

\emph{The number of groups of order \(p^{\lambda-1}\) contained in a group of order \(p^{\lambda}\) is \(\equiv 1 \pmod{p}\).}

I assume that this lemma has already been proved for groups of order \(p^{\varkappa}\) when \(\varkappa < \lambda\). If, then, \(\varkappa < \lambda\) in the argument above, we have
\[b_{\sigma} \equiv 1, b_1 + b_2 + \cdots + b_s \equiv s \pmod{p}. \tag{6.}\]

Therefore \(r \equiv s\), or \(r_{\varkappa-1} \equiv r_{\varkappa} \pmod{p}\), and since this congruence holds for every value \(\varkappa < \lambda\), we have
\[1 \equiv r_1 \equiv r_2 \equiv \cdots \equiv r_{\lambda-1} \pmod{p}.\]

Applying this result to a group \(\mathfrak{H}\) whose order is \(p^{\lambda}\), we thus have \(r_{\lambda-1} \equiv 1 \pmod{p}\) for such a group. This proves the lemma above for groups of order \(p^{\lambda}\) if it holds for groups of order \(p^{\varkappa} < p^{\lambda}\), so it holds in general. For every value of \(\varkappa\) we consequently have \(r_{\varkappa} \equiv r_{\varkappa-1}\), and therefore \(r_{\varkappa} \equiv 1 \pmod{p}\).

The more general theorem can be proved in exactly the same way:

II. \emph{If the order of a group \(\mathfrak{H}\) is divisible by the \(\varkappa\)th power of the prime number \(p\), if \(\vartheta \leq \varkappa\), and if \(\mathfrak{P}\) is a group of order \(p^{\vartheta}\) contained in \(\mathfrak{H}\), then the number of groups of order \(p^{\varkappa}\) contained in \(\mathfrak{H}\) that are divisible by \(\mathfrak{P}\) is of the form \(np+1\).}

\Head{\SecMark{F46-s5}{§ 5}§ 5.}
The lemma used in \Go{en-F46-s4}{§ 4} can also be proved as follows, using the theorem that every group \(\mathfrak{H}\) of order \(p^{\lambda}\) has a subgroup \(\mathfrak{A}\) of order \(p^{\lambda-1}\) and that such a subgroup is always invariant. Let \(\mathfrak{A}\) and \(\mathfrak{B}\) be two distinct groups of order \(p^{\lambda-1}\) contained in \(\mathfrak{H}\), and let \(\mathfrak{D}\) be their greatest common divisor. Since \(\mathfrak{A}\) and \(\mathfrak{B}\) are invariant subgroups of \(\mathfrak{H}\), so is \(\mathfrak{D}\), and since \(\mathfrak{H}\) is the least common multiple of \(\mathfrak{A}\) and \(\mathfrak{B}\), \(\mathfrak{D}\) has order \(p^{\lambda-2}\). Hence \(\frac{\mathfrak{H}}{\mathfrak{D}}\) is a group of order \(p^2\). Such a group has 1 or \(p+1\) subgroups of order \(p\), according as it is cyclic or not; in our case, then, it has \(p+1\), since \(\frac{\mathfrak{A}}{\mathfrak{D}}\) and \(\frac{\mathfrak{B}}{\mathfrak{D}}\) are two distinct groups of this kind. Thus \(\mathfrak{H}\) contains exactly \(p+1\) distinct groups of order \(p^{\lambda-1}\) that are divisible by \(\mathfrak{D}\).

\NFolio{F46}{990}The group \(\mathfrak{H}\) always contains a group \(\mathfrak{A}\) of order \(p^{\lambda-1}\). If it contains another, then \(\mathfrak{H}\) has an invariant subgroup \(\mathfrak{D}\) of order \(p^{\lambda-2}\) that is contained in \(\mathfrak{A}\) and for which the group \(\frac{\mathfrak{H}}{\mathfrak{D}}\) is not cyclic. Let \(\mathfrak{D}_1,\penalty300  \mathfrak{D}_2,\penalty300  \cdots \mathfrak{D}_n\) be all the groups of this kind. Then, besides \(\mathfrak{A}\), there are in \(\mathfrak{H}\) another \(p\) groups of order \(p^{\lambda-1}\) divisible by \(\mathfrak{D}_1\),
\[\mathfrak{A}_1, \mathfrak{A}_2, \cdots \mathfrak{A}_p; \tag{1.}\]
likewise \(p\) groups divisible by \(\mathfrak{D}_2\),
\[\mathfrak{A}_{p+1}, \mathfrak{A}_{p+2}, \cdots \mathfrak{A}_{2p}; \tag{2.}\]
and so on, and finally \(p\) groups divisible by \(\mathfrak{D}_n\),
\[\mathfrak{A}_{(n-1)p+1}, \mathfrak{A}_{(n-1)p+2}, \cdots \mathfrak{A}_{np}. \tag{3.}\]

The \(np+1\) groups \(\mathfrak{A},\penalty300  \mathfrak{A}_1,\penalty300  \cdots \mathfrak{A}_{np}\) are all the groups of order \(p^{\lambda-1}\) contained in \(\mathfrak{H}\), since every such group \(\mathfrak{B}\) must have a certain divisor \(\mathfrak{D}\) in common with \(\mathfrak{A}\), and it must be one of the \(n\) groups \(\mathfrak{D}_1, \mathfrak{D}_2 \cdots \mathfrak{D}_n\). Moreover, they are all distinct. For if \(\mathfrak{A}_1 = \mathfrak{A}_{p+1}\), then \(\mathfrak{A}_1\) would be divisible by both groups \(\mathfrak{D}_1\) and \(\mathfrak{D}_2\), and hence by their least common multiple \(\mathfrak{A}\). If \(\mathfrak{P}\) is a group of order \(p^{\vartheta}\) contained in \(\mathfrak{H}\), we can also require all the subgroups of \(\mathfrak{H}\) considered above to be divisible by \(\mathfrak{P}\). If, conversely, \(\mathfrak{H}\) is an invariant subgroup of a group \(\mathfrak{P}\) of order \(p^{\vartheta}\), we can require them all to be invariant subgroups of \(\mathfrak{P}\).

By Theorem V, \Go{en-F46-s1}{§ 1}, it is easy to prove that the number of groups of order \(p^{\lambda-1}\) contained in a group \(\mathfrak{H}\) of order \(p^{\lambda}\) is equal to 1 only if \(\mathfrak{H}\) is a cyclic group.

I. \emph{The number of invariant subgroups of order \(p^{\varkappa}\) contained in a group of order \(p^{\lambda}\) is of the form \(np+1\).}

Let \(\mathfrak{H}\) be a group of order \(h\), let \(p^{\lambda}\) be the highest power of \(p\) dividing \(h\), let \(\varkappa \leq \lambda\), and let \(\mathfrak{P}_{\varkappa}\) be any group of order \(p^{\varkappa}\) contained in \(\mathfrak{H}\). Every group \(\mathfrak{P}_{\varkappa}\) is contained in \(np+1\) groups \(\mathfrak{P}_{\lambda}\), and therefore in at least one. I divide the groups \(\mathfrak{P}_{\varkappa}\) into two kinds. For a group of the first kind there is a group \(\mathfrak{P}_{\lambda}\) of which \(\mathfrak{P}_{\varkappa}\) is an invariant subgroup; for a group of the second kind there is no such group. The number of elements of \(\mathfrak{H}\) that commute with \(\mathfrak{P}_{\varkappa}\) is divisible by \(p^{\lambda}\) in the first case, but not in the second. The number of groups conjugate to \(\mathfrak{P}_{\varkappa}\) is therefore divisible by \(p\) in the second case, but not in the first. Thus if we divide the groups \(\mathfrak{P}_{\varkappa}\) into classes of conjugate groups, we see \NFolio{F46}{991}that the number of groups \(\mathfrak{P}_\varkappa\) of the second kind is divisible by \(p\). Consequently the number of groups \(\mathfrak{P}_\varkappa\) of the first kind is \(\equiv 1 \pmod{p}\).

II. \emph{If \(\mathfrak{H}\) is a group of order \(p^\lambda\) and \(\mathfrak{G}\) is an invariant subgroup of \(\mathfrak{H}\) whose order is divisible by \(p^\varkappa\), then the number of groups of order \(p^\varkappa\) contained in \(\mathfrak{G}\) that are invariant subgroups of \(\mathfrak{H}\) is of the form \(np + 1\).}

Here too, more generally, let \(p^\lambda\) be the highest power of the prime number \(p\) dividing the order \(h\) of \(\mathfrak{H}\). Let \(\mathfrak{G}\) be an invariant subgroup of \(\mathfrak{H}\) whose order \(g\) is divisible by \(p^\varkappa\). The number of all groups \(\mathfrak{P}_\varkappa\) of order \(p^\varkappa\) contained in \(\mathfrak{G}\) is \(\equiv 1 \pmod{p}\). I divide them into groups of the first and second kinds (in \(\mathfrak{H}\)) and then into classes of conjugate groups. If \(\mathfrak{G}\) is divisible by \(\mathfrak{P}_\varkappa\), then \(\mathfrak{G}\) is also divisible by every group conjugate to \(\mathfrak{P}_\varkappa\). The assertion follows in the same way as above. But it can also be proved directly, and easily, by the method used in \Go{en-F46-s4}{§ 4}:

Let the order of \(\mathfrak{H}\) be \(h = p^\lambda\). By Theorem V, \Go{en-F46-s1}{§ 1}, \(\mathfrak{G}\) contains elements of order \(p\) that are invariant elements of \(\mathfrak{H}\). Together with the principal element they form a group. If \(p^\alpha\) is its order, then \(p^\alpha - 1\) is the number of those elements. By Theorem III, \Go{en-F46-s1}{§ 1}, every invariant subgroup of \(\mathfrak{H}\) whose order is \(p\) consists of the powers of such an element. Thus there are \(r = \frac{p^\alpha - 1}{p - 1}\) groups of order \(p\) in \(\mathfrak{G}\) that are invariant subgroups of \(\mathfrak{H}\). This number is\FA{q-F46-5-4}
\[r \equiv 1 \pmod{p}. \tag{4.}\]
Let\FA{q-F46-5-5}
\[\mathfrak{A}_1, \mathfrak{A}_2, \cdots \mathfrak{A}_r\tag{5.}\]
be these \(r\) groups, and let\FA{q-F46-5-6}
\[\mathfrak{B}_1, \mathfrak{B}_2, \cdots \mathfrak{B}_s\tag{6.}\]
be the \(s\) groups of order \(p^\varkappa\) contained in \(\mathfrak{G}\) that are invariant subgroups of \(\mathfrak{H}\). Let \(\mathfrak{B}\) be one of the groups \Go{en-q-F46-5-6}{(6.)}. Among the groups \Go{en-q-F46-5-5}{(5.)}, let \(\mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \cdots \mathfrak{A}_b\) be the ones contained in \(\mathfrak{B}\). By \Go{en-q-F46-5-4}{(4.)}, then, \(b \equiv 1 \pmod{p}\). Let \(\mathfrak{A}\) be one of the groups \Go{en-q-F46-5-5}{(5.)}. Among the groups \Go{en-q-F46-5-6}{(6.)}, let \(\mathfrak{B}_1,\penalty300  \mathfrak{B}_2,\penalty300  \cdots \mathfrak{B}_a\) be the ones divisible by \(\mathfrak{A}\). Then \(\frac{\mathfrak{B}_1}{\mathfrak{A}},\penalty300  \frac{\mathfrak{B}_2}{\mathfrak{A}},\penalty300  \cdots \frac{\mathfrak{B}_a}{\mathfrak{A}}\) are the groups of order \(p^{\varkappa-1}\) contained in \(\frac{\mathfrak{G}}{\mathfrak{A}}\) that are invariant subgroups of \(\frac{\mathfrak{H}}{\mathfrak{A}}\). By induction, then, \(a \equiv 1 \pmod{p}\). Thus, using the same notation as in \Go{en-F46-s4}{§ 4}, we have
\[1 \equiv r \equiv a_1 + a_2 + \cdots + a_r \equiv b_1 + b_2 + \cdots + b_s \equiv s \pmod{p}.\]

\NFolio{F46}{992}I add a few remarks on the number of groups \(\mathfrak{P}_\varkappa\) of the first kind conjugate to a given one, and on the number of classes of conjugate groups into which the groups \(\mathfrak{P}_\varkappa\) break up.

Let \(\mathfrak{P}\) be a group of order \(p^\lambda\) contained in \(\mathfrak{H}\), and \(\mathfrak{Q}\) an invariant subgroup of \(\mathfrak{P}\) of order \(p^\varkappa\). The elements of \(\mathfrak{H}\) that commute with \(\mathfrak{P}(\mathfrak{Q})\) form a group \(\mathfrak{P}'(\mathfrak{Q}')\) of order \(p'(q')\). Let the greatest common divisor of \(\mathfrak{P}'\) and \(\mathfrak{Q}'\) be the group \(\mathfrak{R}\) of order \(r\). The groups \(\mathfrak{P}'\), \(\mathfrak{Q}'\), and \(\mathfrak{R}\) are divisible by \(\mathfrak{P}\). Let \(p^\delta\) be the order of the greatest common divisor of \(\mathfrak{P}\) and a group conjugate to it in \(\mathfrak{H}\), chosen so that \(\delta\) is a maximum. Then (\emph{\Go{en-F45}{Über endliche Gruppen},} \Go{en-F45-s2}{§ 2}, VIII)
\[\frac{h}{p'} \equiv 1 \pmod{p^{\lambda-\delta}}.\]
The group \(\mathfrak{R}\) consists of all the elements of \(\mathfrak{Q}'\) that commute with \(\mathfrak{P}\). Hence we also have
\[\frac{q'}{r} \equiv 1 \pmod{p^{\lambda-\delta}}.\]
Consequently
\[\frac{h}{q'} \equiv \frac{p'}{r} \pmod{p^{\lambda-\delta}}. \tag{7.}\]

Here \(\frac{h}{q'}\) is the number of groups conjugate to \(\mathfrak{Q}\) in \(\mathfrak{H}\), and \(\frac{p'}{r}\) is the number of groups conjugate to \(\mathfrak{Q}\) in \(\mathfrak{P}'\). For the group \(\mathfrak{R}\) consists of all the elements of \(\mathfrak{P}'\) that commute with \(\mathfrak{Q}\). Thus the number of groups in a given class in \(\mathfrak{H}\) is congruent to the number of groups in the corresponding class in \(\mathfrak{P}'\) \(\pmod{p^{\lambda-\delta}}\).

Moreover, the number of distinct classes (into which the groups \(\mathfrak{P}_\varkappa\) of the first kind break up) in \(\mathfrak{H}\) is equal to the number of these classes in \(\mathfrak{P}'\). This follows from the theorem:

III. \emph{If two invariant subgroups of \(\mathfrak{P}\) are conjugate in \(\mathfrak{H}\), then they are also conjugate in \(\mathfrak{P}'\).}

Let \(\mathfrak{Q}\) and \(\mathfrak{Q}_0\) be two invariant subgroups of \(\mathfrak{P}\). If they are conjugate in \(\mathfrak{H}\), then there is an element \(H\) in \(\mathfrak{H}\) such that\FA{q-F46-5-4b}
\[H^{-1}\mathfrak{Q}_0 H = \mathfrak{Q}.\tag{4.}\]
Since \(\mathfrak{Q}_0\) is an invariant subgroup of \(\mathfrak{P}\), \(H^{-1}\mathfrak{Q}_0 H = \mathfrak{Q}\) is an invariant subgroup of
\[H^{-1}\mathfrak{P}H = \mathfrak{P}_0.\]
\NFolio{F46}{993}Hence \(\mathfrak{Q}'\) is divisible by \(\mathfrak{P}\) and by \(\mathfrak{P}_0\). Consequently (\emph{\Go{en-F45}{Über endliche Gruppen},} \Go{en-F45-s2}{§ 2}, VII) there is an element \(Q\) in \(\mathfrak{Q}'\) such that
\[Q^{-1}\mathfrak{P}_0 Q = \mathfrak{P},\]
and hence
\[\mathfrak{P}HQ = HQ\mathfrak{P}.\]
Therefore \(HQ = P\) is an element of \(\mathfrak{P}'\). Substituting the expression \(H = PQ^{-1}\) in equation \Go{en-q-F46-5-4b}{(4.)} gives, since \(Q\) commutes with \(\mathfrak{Q}\),
\[P^{-1}\mathfrak{Q}_0 P = Q^{-1}\mathfrak{Q}Q = \mathfrak{Q}.\]
Thus there is an element \(P\) in \(\mathfrak{P}'\) that transforms \(\mathfrak{Q}_0\) into \(\mathfrak{Q}\).

Now divide the groups \(\mathfrak{P}_\varkappa\) (of the first kind) contained in \(\mathfrak{H}\) into classes of conjugate groups (in \(\mathfrak{H}\)), and choose a representative from each class. If \(\mathfrak{Q}_0\) is such a representative, then \(\mathfrak{Q}_0\) is a group of order \(p^\varkappa\) contained in a certain group \(\mathfrak{P}_0\) as an invariant subgroup. If \(H^{-1}\mathfrak{P}_0 H = \mathfrak{P}\), then \(H^{-1}\mathfrak{Q}_0 H = \mathfrak{Q}\) is an invariant subgroup of \(\mathfrak{P}\). We can thus choose the representatives of the distinct classes so that they are all invariant subgroups of a given group \(\mathfrak{P}\) of order \(p^\lambda\). Every invariant subgroup of order \(p^\varkappa\) of \(\mathfrak{P}\) is then conjugate to one of these groups in \(\mathfrak{H}\), and hence also in \(\mathfrak{P}'\). Suppose the invariant subgroups \(\mathfrak{P}_\varkappa\) of \(\mathfrak{P}\) break up into \(s\) classes of groups conjugate in \(\mathfrak{P}'\). Then the groups \(\mathfrak{P}_\varkappa\) of the first kind in \(\mathfrak{H}\) also break up into \(s\) classes of groups conjugate in \(\mathfrak{H}\).

\UnitStart{F47}{1}{1895c. Solvable Groups. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1895, pp.~1027–1044}
\NFolio{F47}{1027}\ChapTitle{On Solvable Groups. II}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
In my paper \emph{\Go{en-F39}{Über auflösbare Gruppen}} (Sitzungsberichte 1893) I proved the following theorem:

\emph{If \(ab\) is the order of a group \(\mathfrak{H}\), if the prime factors of \(a\) are all different from one another, and if \(b\) is relatively prime to \(a\varphi(a)\), then there are in \(\mathfrak{H}\) exactly \(b\) elements whose order divides \(b\); and if \(d\) is any divisor of \(a\), then \(\mathfrak{H}\) contains a group of order \(d\).}

Because of the numerous consequences that follow from this theorem, I have tried to extend it, with suitable restrictions added, to the case where the prime factors of \(a\) are not all different.

\Head{\SecMark{F47-s1}{§ 1}§ 1.}
Let \(\mathfrak{H}_1,\penalty300  \mathfrak{H}_2,\penalty300  \mathfrak{H}_3 \cdots\) be \emph{characteristic subgroups} of a group \(\mathfrak{H}\) (\emph{\Go{en-F45}{Über endliche Gruppen}}, \Go{en-F45-s5}{§ 5}; Sitzungsberichte 1895). If each of them, \(\mathfrak{H}_\mu\), is contained in the following one, \(\mathfrak{H}_{\mu+1}\), I call \(\mathfrak{H}_1,\penalty300  \mathfrak{H}_2,\penalty300  \mathfrak{H}_3 \cdots\) a \emph{series} of characteristic subgroups. The series is called \emph{gapless} if for no index \(\mu\) is there a characteristic subgroup \(\mathfrak{G}\) of \(\mathfrak{H}\) that contains \(\mathfrak{H}_\mu\), is contained in \(\mathfrak{H}_{\mu+1}\) and is different from both, and if, moreover, the first group of the series is the principal group \(\mathfrak{E}\) and the last is the group \(\mathfrak{H}\) itself. If \(\mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \mathfrak{A}_3,\penalty300  \cdots \mathfrak{A}_\alpha\) is a \emph{gapless series of characteristic subgroups} of \(\mathfrak{H}\), and \(\mathfrak{B}_1,\penalty300  \mathfrak{B}_2,\penalty300  \mathfrak{B}_3,\penalty300  \cdots \mathfrak{B}_\beta\) another, then \(\alpha = \beta\), and the groups
\[\mathfrak{A}_1, \ \frac{\mathfrak{A}_2}{\mathfrak{A}_1}, \ \frac{\mathfrak{A}_3}{\mathfrak{A}_2}, \cdots \ \frac{\mathfrak{A}_\alpha}{\mathfrak{A}_{\alpha-1}}\]
are, apart from the order in which they come, (holohedrically) isomorphic to the groups
\[\mathfrak{B}_1, \ \frac{\mathfrak{B}_2}{\mathfrak{B}_1}, \ \frac{\mathfrak{B}_3}{\mathfrak{B}_2}, \cdots \ \frac{\mathfrak{B}_\alpha}{\mathfrak{B}_{\alpha-1}}.\]
This theorem can be proved in the same way as the analogous one on the \emph{principal series} of a group. But it can also be derived from the latter by means of the theorem proved loc. cit., p. 22: By a suitable \NFolio{F47}{1028}extension of the given system of elements one can construct a group \(\mathfrak{H}'\) such that \(\mathfrak{H}\), and consequently also every characteristic subgroup of \(\mathfrak{H}\), is an invariant subgroup of \(\mathfrak{H}'\), and such that conversely every invariant subgroup of \(\mathfrak{H}'\) contained in \(\mathfrak{H}\) is a characteristic subgroup of \(\mathfrak{H}\). Just as with the principal series, therefore, each of the groups \(\frac{\mathfrak{A}_{\mu+1}}{\mathfrak{A}_\mu}\) has the property: A minimal invariant subgroup of it is a simple group, every principal series is at the same time a series, and the simple groups of which it is composed are all isomorphic to one another.

Let \(p\) be a prime number and \(\mathfrak{P}\) a group of order \(p^\lambda\), and let
\[\mathfrak{E}, \ \mathfrak{P}_1, \ \mathfrak{P}_2, \ \mathfrak{P}_3, \cdots \ \mathfrak{P}\]
be a gapless series of characteristic subgroups of \(\mathfrak{P}\). Let
\[1, \ p^{\lambda_1}, \ p^{\lambda_1+\lambda_2}, \ p^{\lambda_1+\lambda_2+\lambda_3}, \cdots \ p^\lambda\]
be the orders of these groups. If \(\varkappa\) is the greatest of the numbers \(\lambda_1,\penalty300  \lambda_2,\penalty300  \lambda_3,\penalty300  \cdots\), I set
\[\vartheta(\mathfrak{P}) = (p-1)(p^2-1) \cdots (p^\varkappa-1). \tag{1.}\]
If the order \(h\) of a group \(\mathfrak{H}\) is divisible by several different prime numbers \(p,\penalty300  q,\penalty300  r,\penalty300  \cdots\), \(h = p^\lambda q^\mu r^\nu \cdots\), then \(\mathfrak{H}\) contains groups \(\mathfrak{P},\penalty300  \mathfrak{Q},\penalty300  \mathfrak{R},\penalty300  \cdots\) of orders \(p^\lambda,\penalty300  q^\mu,\penalty300  r^\nu,\penalty300  \cdots\). Since any two groups \(\mathfrak{P}\) of order \(p^\lambda\) contained in \(\mathfrak{H}\) are conjugate, \(\vartheta(\mathfrak{P})\) has the same value for all these groups. I therefore set
\[\vartheta(\mathfrak{H}) = \vartheta(\mathfrak{P})\,\vartheta(\mathfrak{Q})\,\vartheta(\mathfrak{R}) \cdots. \tag{2.}\]

In the case where any two elements of the group \(\mathfrak{P}\) commute with each other, a gapless series of characteristic subgroups of \(\mathfrak{P}\) can be determined in the following way: Let \(P_1,\penalty300  P_2,\penalty300  \cdots P_\varrho\) be a basis of independent elements of \(\mathfrak{P}\), and let \(p^{\varepsilon_1},\penalty300  p^{\varepsilon_2},\penalty300  \cdots p^{\varepsilon_\varrho}\) be the orders of those elements. (\emph{\Go{en-F17}{Über Gruppen von vertauschbaren Elementen}}, \textsc{Crelle}'s Journal, vol. 86). If \(\varepsilon_\xi = \varepsilon_\eta\), one gets an isomorphism of the group with itself by assigning to the element
\[P_1^a \cdots P_\xi^x \cdots P_\eta^y \cdots P_\varrho^r\]
the element
\[P_1^a \cdots P_\eta^x \cdots P_\xi^y \cdots P_\varrho^r\]
that arises from it when the two basis elements \(P_\xi\) and \(P_\eta\) are interchanged. The elements of \(\mathfrak{P}\) that satisfy the equation
\[X^{p^\alpha} = E\]
form a characteristic subgroup \(\mathfrak{P}_\alpha\). If all elements of \(\mathfrak{P}\) are raised to the \(p^\beta\)\textsuperscript{th} power, the result is \NFolio{F47}{1029}a characteristic subgroup \(\mathfrak{Q}_\beta\). The greatest common divisor of \(\mathfrak{P}_\alpha\) and \(\mathfrak{Q}_\beta\) is a characteristic subgroup \(\mathfrak{P}_{\alpha\beta}\). Then, to begin with,
\[\mathfrak{E}, \ \mathfrak{P}_1, \ \mathfrak{P}_2, \ \mathfrak{P}_3 \cdots \ \mathfrak{P}_\lambda\]
form a series of characteristic subgroups, which, however, is in general not gapless. Let \(\varepsilon_1 \geq \varepsilon_2 \geq \varepsilon_3, \cdots\) and let
\[\begin{array}{llll} \varepsilon_1 & = \varepsilon_2 & = \cdots = \varepsilon_\xi & = \alpha, \\ \varepsilon_{\xi+1} & = \varepsilon_{\xi+2} & = \cdots = \varepsilon_{\xi+\eta} & = \beta, \\ \varepsilon_{\xi+\eta+1} & = \varepsilon_{\xi+\eta+2} & = \cdots = \varepsilon_{\xi+\eta+\zeta} & = \gamma, \cdots, \end{array}\]
then one can insert between \(\mathfrak{E}\) and \(\mathfrak{P}_1\) the groups
\[\mathfrak{P}_{1,\alpha-1}, \ \mathfrak{P}_{1,\beta-1}, \ \mathfrak{P}_{1,\gamma-1}, \cdots,\]
between \(\mathfrak{P}_1\) and \(\mathfrak{P}_2\) the groups
\[\mathfrak{P}_1\mathfrak{P}_{2,\alpha-2}, \ \mathfrak{P}_1\mathfrak{P}_{2,\beta-2}, \ \mathfrak{P}_1\mathfrak{P}_{2,\gamma-2}, \cdots,\]
and so on. With the help of the above remark about an isomorphism of \(\mathfrak{P}\) with itself it is easy to show that this series is gapless. Therefore \(\varkappa\) is the greatest of the numbers \(\xi,\penalty300  \eta,\penalty300  \zeta,\penalty300  \cdots\).

If \(\mathfrak{P}\) is an arbitrary group of order \(p^\lambda\), the elements of \(\mathfrak{P}\) that commute with every element of \(\mathfrak{P}\) form a group \(\mathfrak{P}'\). Likewise the elements of \(\frac{\mathfrak{P}}{\mathfrak{P}'}\) that commute with every element of \(\frac{\mathfrak{P}}{\mathfrak{P}'}\) form a group \(\frac{\mathfrak{P}''}{\mathfrak{P}'}\), and so on. The groups \(\mathfrak{P}',\penalty300  \mathfrak{P}'',\penalty300  \mathfrak{P}''',\penalty300  \cdots \mathfrak{P}\) found in this way form a series of characteristic subgroups of \(\mathfrak{P}\). (Cf. \textsc{Young}, \emph{On the Determination of Groups whose Order is a Power of a Prime}, American Journal of Math. vol. XV (p. 130).)

Now a characteristic subgroup of a characteristic subgroup of \(\mathfrak{H}\) is also a characteristic subgroup of \(\mathfrak{H}\) itself. For the group \(\mathfrak{P}'\) of commuting elements one can construct, in the way given above, a series of characteristic subgroups \(\mathfrak{P}'_1,\penalty300  \mathfrak{P}'_2,\penalty300  \mathfrak{P}'_3,\penalty300  \cdots\) that is gapless (with respect to \(\mathfrak{P}'\)), and likewise for the group \(\frac{\mathfrak{P}''}{\mathfrak{P}'}\) the subgroups \(\frac{\mathfrak{P}''_1}{\mathfrak{P}'},\penalty300  \frac{\mathfrak{P}''_2}{\mathfrak{P}'},\penalty300  \frac{\mathfrak{P}''_3}{\mathfrak{P}'},\penalty300  \cdots\). This gives a more complete series of characteristic subgroups of \(\mathfrak{P}\)
\[\mathfrak{P}'_1, \mathfrak{P}'_2, \mathfrak{P}'_3, \cdots \ \mathfrak{P}', \mathfrak{P}''_1, \mathfrak{P}''_2, \mathfrak{P}''_3, \cdots \ \mathfrak{P}'', \cdots.\]

If \(\mathfrak{A}\) and \(\mathfrak{B}\) are two successive groups of this series, then \(\frac{\mathfrak{B}}{\mathfrak{A}}\) is a group of commuting elements, all of which have the order \(p\) (or 1).

For the case where any two elements of the group \(\mathfrak{P}\) of order \(p^\lambda\) commute, I use in what follows, besides the symbol \(\vartheta(\mathfrak{P})\) defined above, \NFolio{F47}{1030}the symbol
\[\Theta(\mathfrak{P}) = (p-1)(p^2-1) \cdots (p^\varrho-1), \tag{3.}\]
where \(\varrho\) denotes the \emph{rank} of \(\mathfrak{P}\). If then \(\mathfrak{Q}\) is a subgroup of \(\mathfrak{P}\), its rank is \(\sigma \leq \varrho\) (loc. cit., p. 232). Hence \(\Theta(\mathfrak{P})\) is divisible by \(\Theta(\mathfrak{Q})\). A group of rank \(\varrho\) can be generated by \(\varrho\) elements, but not by fewer than \(\varrho\). Let \(\mathfrak{R}\) be a group that need not be contained in \(\mathfrak{P}\) but that commutes with every element of \(\mathfrak{P}\). Let \(\mathfrak{Q}\) be the group into which \(\mathfrak{P}\) passes when two elements of \(\mathfrak{P}\) that are equivalent \(\pmod{\mathfrak{R}}\) are not regarded as different. If then \(P,\penalty300  Q,\penalty300  R,\penalty300  \cdots\) generate the group \(\mathfrak{P}\), they also generate the group \(\mathfrak{Q}\). Hence in this case too the rank of \(\mathfrak{Q}\) is \(\sigma \leq \varrho\), and \(\Theta(\mathfrak{P})\) is divisible by \(\Theta(\mathfrak{Q})\).

If \(\mathfrak{P}_\alpha\) has the same meaning as above, the order of \(\mathfrak{P}_1\) is equal to \(p^\varrho\), and the orders of \(\mathfrak{P}_1,\penalty300  \frac{\mathfrak{P}_2}{\mathfrak{P}_1},\penalty300  \frac{\mathfrak{P}_3}{\mathfrak{P}_2},\penalty300  \cdots\) form a decreasing series (loc. cit., p. 237). Consequently \(\varrho \geq \varkappa\), and \(\Theta(\mathfrak{P})\) is divisible by \(\vartheta(\mathfrak{P})\).

\Head{\SecMark{F47-s2}{§ 2}§ 2.}
\emph{I. If a group \(\mathfrak{A}\) of order \(a\) commutes with an element \(B\) of order \(b\), and if \(b\) and \(a\vartheta(\mathfrak{A})\) are relatively prime, then every element of \(\mathfrak{A}\) commutes with \(B\).}

If \(b = rst \cdots\), and if any two of the numbers \(r,\penalty300  s,\penalty300  t,\penalty300  \cdots\) are relatively prime, the integers \(\varrho,\penalty300  \sigma,\penalty300  \tau,\penalty300  \cdots\) can be determined so that
\[\frac{1}{b} = \frac{\varrho}{r} + \frac{\sigma}{s} + \frac{\tau}{t} + \cdots.\]
If one then sets
\[B^{\frac{b\varrho}{r}} = R, \ B^{\frac{b\sigma}{s}} = S, \ B^{\frac{b\tau}{t}} = T, \cdots,\]
then \(B = RST \cdots\). The elements \(R,\penalty300  S,\penalty300  T \cdots\) have the orders \(r,\penalty300  s,\penalty300  t \cdots\). In particular, one can take for \(r,\penalty300  s,\penalty300  t \cdots\) the powers of the different prime numbers whose product is \(b\). If \(B\) commutes with \(\mathfrak{A}\), every power of \(B\) also commutes with \(\mathfrak{A}\). If one can now show that \(R,\penalty300  S,\penalty300  T,\penalty300  \cdots\) commute with every element of \(\mathfrak{A}\), then \(B\) has this property too. The above theorem therefore needs to be proved only for the case where \(b = q^\mu\) is a power of a prime number \(q\) that does not divide \(a\vartheta(\mathfrak{A})\). Let \(\mathfrak{B}\) be the group of order \(b\) formed by the powers of \(B\).

I first consider the case where \(a = p^\lambda\) too is a power of a prime number \(p\). Let \(\mathfrak{E},\penalty300  \mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \mathfrak{A}_3,\penalty300  \cdots \mathfrak{A}\) be a gapless series of characteristic subgroups of \(\mathfrak{A}\), and let \(1,\penalty300  p^{\lambda_1},\penalty300  p^{\lambda_1+\lambda_2},\penalty300  p^{\lambda_1+\lambda_2+\lambda_3},\penalty300  \cdots p^\lambda\) be the orders of these groups. If then \(\varkappa\) is the greatest of the numbers \(\lambda_1,\penalty300  \lambda_2,\penalty300  \lambda_3,\penalty300  \cdots\), we have
\[\vartheta(\mathfrak{A}) = (p-1)(p^2-1) \cdots (p^\varkappa-1).\]
\NFolio{F47}{1031}Since \(B\) commutes with \(\mathfrak{A}\), \(B\) also commutes with each of the groups \(\mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \mathfrak{A}_3,\penalty300  \cdots\) (\emph{\Go{en-F45}{Über endliche Gruppen}} p. 21). The elements of the group \(\mathfrak{A}_1\mathfrak{B}\) of order \(p^{\lambda_1}q^{\mu}\) that commute with \(\mathfrak{B}\) form a group of order \(p^{\alpha}q^{\mu}\). Then by \textsc{Sylow}'s theorem \(p^{\lambda_1-\alpha} \equiv 1 \pmod{q}\). But now \(\lambda_1-\alpha \leq \varkappa\), and \(\vartheta(\mathfrak{A})\) is not divisible by \(q\). Consequently \(\alpha = \lambda_1\), and so \(\mathfrak{B}\), just like \(\mathfrak{A}_1\), is an invariant subgroup of \(\mathfrak{A}_1\mathfrak{B}\). The two groups \(\mathfrak{A}_1\) and \(\mathfrak{B}\) are relatively prime because their orders are relatively prime. Therefore every element of \(\mathfrak{A}_1\) commutes with \(B\).

The elements of the group \(\mathfrak{A}_2\mathfrak{B}\) of order \(p^{\lambda_1+\lambda_2}q^{\mu}\) that commute with \(\mathfrak{B}\) accordingly form a group that is divisible by \(\mathfrak{A}_1\). Hence its order is \(p^{\lambda_1+\beta}q^{\mu}\), and because \(p^{\lambda_2-\beta} \equiv 1 \pmod{q}\), we must have \(\beta = \lambda_2\). Consequently \(\mathfrak{A}_2\) and \(\mathfrak{B}\) are two invariant subgroups of \(\mathfrak{A}_2\mathfrak{B}\), and since they are relatively prime, every element of \(\mathfrak{A}_2\) commutes with \(B\), and so on.

I now assume that \(a\) is divisible by several different prime numbers \(p,\penalty300  p_1,\penalty300  p_2,\penalty300  \cdots\). Since \(B\) commutes with \(\mathfrak{A}\), \(\mathfrak{A}\mathfrak{B} = \mathfrak{H}\) is a group of order \(ab\). Let \(p^{\lambda}\) be the highest power of \(p\) that divides \(ab\), and so also \(a\), and let \(\mathfrak{P}\) be a group of order \(p^{\lambda}\) contained in \(\mathfrak{A}\). Since \(\mathfrak{A}\) is an invariant subgroup of \(\mathfrak{H}\), \(\mathfrak{A}\) also contains all groups that are conjugate to \(\mathfrak{P}\) with respect to \(\mathfrak{H}\), that is, all subgroups of \(\mathfrak{H}\) whose order is \(p^{\lambda}\). If the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{P}\) form the group \(\mathfrak{P}'\) of order \(p'\), then \(\frac{ab}{p'} = r\) is the number of different groups of order \(p^{\lambda}\) contained in \(\mathfrak{H}\). At the same time \(r\) is the number of groups of order \(p^{\lambda}\) contained in \(\mathfrak{A}\), and hence \(a\) is divisible by \(r\), and so \(p'\) by \(b\). Consequently \(\mathfrak{P}'\) contains a group \(\mathfrak{B}_0\) of order \(b = q^{\mu}\). But since \(q^{\mu}\) is the highest power of \(q\) that divides \(ab\), there is in \(\mathfrak{H}\) an element \(H\) that satisfies the equation \(H^{-1}\mathfrak{B}_0H = \mathfrak{B}\). Then \(H^{-1}\mathfrak{P}'H\) is divisible by \(\mathfrak{B}\). If \(\mathfrak{P}\) is replaced by \(H^{-1}\mathfrak{P} H\), then \(\mathfrak{P}'\) becomes divisible by \(\mathfrak{B}\), so \(\mathfrak{P}\) commutes with \(B\), and consequently, because \(p\vartheta(\mathfrak{P})\) is not divisible by \(q\), every element of \(\mathfrak{P}\) also commutes with \(B\).

Just as this group \(\mathfrak{P}\) corresponds to the prime number \(p\), certain groups \(\mathfrak{P}_1,\penalty300  \mathfrak{P}_2,\penalty300  \cdots\) belong to the other prime numbers \(p_1,\penalty300  p_2,\penalty300  \cdots\) that divide \(a\). The least common multiple of these groups is \(\mathfrak{A}\), because its order must be divisible by the order of each of the groups \(\mathfrak{P},\penalty300  \mathfrak{P}_1,\penalty300  \mathfrak{P}_2,\penalty300  \cdots\). Since \(B\) commutes with every element of \(\mathfrak{P},\penalty300  \mathfrak{P}_1,\penalty300  \mathfrak{P}_2,\penalty300  \cdots\), \(B\) also commutes with every element of \(\mathfrak{A}\).

\NFolio{F47}{1032}In the same way one can prove the following theorem:

\emph{II. If the orders of the group \(\mathfrak{A}\) and of the element \(C\) are relatively prime, if \(\mathfrak{B}\) is an invariant subgroup of \(\mathfrak{A}\), and if \(C\) commutes with every element of \(\mathfrak{B}\), and commutes with every element of \(\mathfrak{A} \pmod{\mathfrak{B}}\), then \(C\) also commutes with every element of \(\mathfrak{A}\).}

Let \(\mathfrak{C}\) be the group of the powers of \(C\), and let \(a,\penalty300  b,\penalty300  c\) be the orders of the groups \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C}\). Then the complexes \(\mathfrak{A}\mathfrak{C}\) and \(\mathfrak{B}\mathfrak{C}\) are groups, \(\mathfrak{A}\) and \(\mathfrak{B}\mathfrak{C}\) are invariant subgroups of \(\mathfrak{A}\mathfrak{C}\), and \(\mathfrak{C}\) is an invariant subgroup of \(\mathfrak{B}\mathfrak{C}\). But since \(b\) and \(c\) are relatively prime, \(\mathfrak{C}\) is also an invariant subgroup of \(\mathfrak{A}\mathfrak{C}\) (\emph{\Go{en-F45}{Über endliche Gruppen},} \Go{en-F45-s2}{§ 2}, I). The orders \(a\) and \(c\) of the two invariant subgroups \(\mathfrak{A}\) and \(\mathfrak{C}\) of \(\mathfrak{A}\mathfrak{C}\) are relatively prime. Consequently \(C\) commutes with every element of \(\mathfrak{A}\).

\Head{\SecMark{F47-s3}{§ 3}§ 3.}
\emph{If \(a\) and \(b\) are relatively prime, and if a group \(\mathfrak{H}\) of order \(ab\) contains an invariant subgroup \(\mathfrak{A}\) of order \(a\), then there are in \(\mathfrak{H}\) exactly \(a\) elements whose order divides \(a\), namely those of \(\mathfrak{A}\).}

\emph{If \(\vartheta(\mathfrak{A})\) and \(b\) are also relatively prime, then there are in \(\mathfrak{H}\) exactly \(b\) elements whose order divides \(b\), and each of them commutes with every element of \(\mathfrak{A}\).}

\emph{Those \(b\) elements generate a group \(\mathfrak{H}_1\) of order \(a_1b\) that contains an invariant subgroup \(\mathfrak{A}_1\) of order \(a_1\). Every element of the group \(\mathfrak{A}_1\) commutes with every element of \(\mathfrak{H}\). This group is the greatest common divisor of \(\mathfrak{A}\) and \(\mathfrak{H}_1\) and, like both of these, an invariant subgroup of \(\mathfrak{H}\).}

The first part of this theorem I proved in the paper \emph{\Go{en-F45}{Über endliche Gruppen},} \Go{en-F45-s2}{§ 2}, I. Now let\FA{q-F47-3-1}
\[\mathfrak{H} = \mathfrak{A}B_1 + \mathfrak{A}B_2 + \cdots + \mathfrak{A}B_b. \tag{1.}\]
If \(B\) is one of the \(b\) elements \(B_1,\penalty300  B_2,\penalty300  \cdots B_b\), which are different \(\pmod{\mathfrak{A}}\), the order of \(B\) is a divisor of \(h = ab\), and so equal to \(rs\), where \(r\) divides \(a\) and \(s\) divides \(b\). Since \(r\) and \(s\) are relatively prime, \(B = B^{\varrho}B^{\sigma}\), where \(B^{\varrho}\) has the order \(r\) and \(B^{\sigma}\) the order \(s\). Since \(r\) is a divisor of \(a\), \(B^{\varrho}\) is an element of \(\mathfrak{A}\); hence \(\mathfrak{A} B^{\varrho} = \mathfrak{A}\) and \(\mathfrak{A} B = \mathfrak{A} B^{\sigma}\). One can therefore replace \(B\) by \(B^{\sigma}\) in equation \Go{en-q-F47-3-1}{(1.)}, and so bring it about that the order \(s\) of \(B\) is a divisor of \(b\). Then \(s\) is relatively prime to \(a\vartheta(\mathfrak{A})\), and consequently, by I, \Go{en-F47-s2}{§ 2}, \(B\) commutes with every element of \(\mathfrak{A}\). So if \(A\) is any element of \(\mathfrak{A}\), and \(r\) is its order, then \(rs\) is the order of \(AB\). Accordingly the complex \(\mathfrak{A} B\) contains one and only one element \(B\) whose order divides \(b\), and the group \(\mathfrak{H}\) \NFolio{F47}{1033}contains exactly \(b\) such elements; let their complex be
\[\mathfrak{B} = B_1 + B_2 + \cdots + B_b.\]
Each of them commutes with every element of \(\mathfrak{A}\).

All elements of \(\mathfrak{H}\) that commute with every element of \(\mathfrak{A}\) form a group \(\mathfrak{H}_0\) of order \(h_0\). This group is divisible by the complex \(\mathfrak{B}\). If \(H\) is an element of \(\mathfrak{H}\), then all elements of \(\mathfrak{H}\) that commute with every element of \(H^{-1}\mathfrak{A} H\) form the group \(H^{-1}\mathfrak{H}_0H\). Since \(H^{-1}\mathfrak{A} H = \mathfrak{A}\), it follows that \(H^{-1}\mathfrak{H}_0H = \mathfrak{H}_0\) too. Hence \(\mathfrak{H}_0\) is an invariant subgroup of \(\mathfrak{H}\). The least common multiple of \(\mathfrak{A}\) and \(\mathfrak{H}_0\) is the group \(\mathfrak{A}\mathfrak{H}_0\) contained in \(\mathfrak{H}\). Since \(\mathfrak{H}_0\) is divisible by \(\mathfrak{B}\), \(\mathfrak{A}\mathfrak{H}_0\) is divisible by \(\mathfrak{A}\mathfrak{B} = \mathfrak{H}\). Consequently \(\mathfrak{A}\mathfrak{H}_0 = \mathfrak{H}\). So if \(a_0\) is the order of the greatest common divisor \(\mathfrak{A}_0\) of \(\mathfrak{A}\) and \(\mathfrak{H}_0\), then \(a_0h = ah_0\), and so \(h_0 = a_0b\). Since \(\mathfrak{A}\) and \(\mathfrak{H}_0\) are invariant subgroups of \(\mathfrak{H}\), so is \(\mathfrak{A}_0\). \(\mathfrak{A}_0\) consists of all elements of \(\mathfrak{A}\) that commute with every element of \(\mathfrak{A}\), and is accordingly completely determined by \(\mathfrak{A}\) alone. Every element of \(\mathfrak{A}_0\) commutes with every element of \(\mathfrak{A}\) and with every element of \(\mathfrak{B}\), and so also with every element of \(\mathfrak{A}\mathfrak{B} = \mathfrak{H}\).

If \(H\) is an element of \(\mathfrak{H}\), the complex
\[H^{-1}\mathfrak{B}H = H^{-1}B_1H + H^{-1}B_2H + \cdots + H^{-1}B_bH\]
consists of \(b\) different elements whose orders divide \(b\). Since \(\mathfrak{H}\) contains no more than \(b\) such elements, \(H^{-1}\mathfrak{B} H = \mathfrak{B}\). So if the complex \(\mathfrak{B}\) generates the group \(\mathfrak{H}_1\) of order \(h_1\), then \(\mathfrak{H}_1\) is an invariant subgroup of \(\mathfrak{H}\), and so is the greatest common divisor \(\mathfrak{A}_1\) of \(\mathfrak{A}\) and \(\mathfrak{H}_1\); let its order be \(a_1\). Since \(\mathfrak{H}_0\) is divisible by \(\mathfrak{H}_1\), \(\mathfrak{A}_0\) is also divisible by \(\mathfrak{A}_1\), and hence every element of \(\mathfrak{A}_1\) commutes with every element of \(\mathfrak{H}\). As above, it turns out that \(a_1h = ah_1\), and so \(h_1 = a_1b\).

\Head{\SecMark{F47-s4}{§ 4}§ 4.}
\emph{Let \(p^{\lambda}\) be the highest power of the prime number \(p\) that divides the order \(p^{\lambda}ab\) of a group \(\mathfrak{H}\), and let any two groups \(\mathfrak{P}\) of order \(p^{\lambda}\) contained in \(\mathfrak{H}\) be relatively prime. If \(\vartheta(\mathfrak{P})\) and \(b\) are relatively prime, and if \(\mathfrak{H}\) contains exactly \(p^{\lambda}b\) elements whose order divides \(p^{\lambda}b\), then \(\mathfrak{H}\) also contains exactly \(b\) elements whose order divides \(b\), and the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{P}\) form a group whose order is \(p^{\lambda}ab'\), where \(\frac{b}{b'}\) and \(a\) are relatively prime, and \(\frac{b}{b'} \equiv 1 \pmod{p^{\lambda}}\).}

Any two groups \(\mathfrak{P}\) and \(\mathfrak{Q}\) of order \(p^{\lambda}\) contained in \(\mathfrak{H}\) are conjugate (with respect to \(\mathfrak{H}\)). Therefore \(\vartheta(\mathfrak{P}) = \vartheta(\mathfrak{Q})\). The hypothesis \NFolio{F47}{1034}we have made is thus independent of the choice of \(\mathfrak{P}\). The elements of \(\mathfrak{H}\) that commute with \(\mathfrak{P}(\mathfrak{Q})\) form a group \(\mathfrak{P}'(\mathfrak{Q}')\) of order \(h' = p^{\lambda}a'b'\), where \(b'\) is taken to be the greatest common divisor of \(h'\) and \(b\). The groups \(\mathfrak{P}'\) and \(\mathfrak{Q}'\) have no element \(R\) in common whose order \(pq\) is divisible by \(p\). For otherwise they would also have the element \(R^q = P\) in common, and this, since its order is \(p\), would belong to each of the two groups \(\mathfrak{P}\) and \(\mathfrak{Q}\), whereas these are by hypothesis relatively prime.

The group \(\mathfrak{P}'\) contains \(p^{\lambda}b'c\) elements whose order divides \(p^{\lambda}b'\) (or \(p^{\lambda}b\)). (\emph{\Go{en-F46}{Verallgemeinerung des \textsc{Sylow}'schen Satzes},} \Go{en-F46-s2}{§ 2}, II.) Such an element \(R\) can be represented as a product of two elements \(P\) and \(Q\) that commute with each other and whose orders divide \(p^{\lambda}\) and \(b\). Hence \(P\) belongs to the group \(\mathfrak{P}\), and consequently \(\mathfrak{P} P = \mathfrak{P}\), \(\mathfrak{P} R = \mathfrak{P} PQ = \mathfrak{P} Q\). The element \(Q\), as a power of \(R\), belongs to the group \(\mathfrak{P}'\); its order divides \(b\), and so is relatively prime to \(\vartheta(\mathfrak{P})\). By \Go{en-F47-s2}{§ 2}, therefore, \(Q\) commutes with every element of \(\mathfrak{P}\). Consequently the complex \(\mathfrak{P} Q\) contains only one element, namely \(Q\), whose order divides \(b\), while the order of each of the other \(p^{\lambda}-1\) elements is divisible by \(p\) but divides \(p^{\lambda}b\). The \(p^{\lambda}b'c\) elements of \(\mathfrak{P}'\) whose order divides \(p^{\lambda}b\) thus break up into \(b'c\) complexes \(\mathfrak{P} R\), and there are among them exactly \((p^{\lambda}-1)b'c\) elements whose order is divisible by \(p\).

Since \(\mathfrak{P}'\) and \(\mathfrak{Q}'\) are conjugate, \(\mathfrak{Q}'\) too contains exactly \((p^{\lambda}-1)b'c\) elements whose order divides \(p^{\lambda}b\) and is divisible by \(p\). Two groups \(\mathfrak{P}'\) and \(\mathfrak{Q}'\) have no such element in common, and the number of different groups \(\mathfrak{P}'\) contained in \(\mathfrak{H}\) is \(\frac{h}{h'} = \frac{ab}{a'b'}\). Hence \(\mathfrak{H}\) contains at least \(\frac{ab}{a'b'}(p^{\lambda}-1)b'c\) elements whose order divides \(p^{\lambda}b\) and is divisible by \(p\). By hypothesis, however, there are in \(\mathfrak{H}\) no more than \(p^{\lambda}b\) elements whose order divides \(p^{\lambda}b\), and to them belongs the principal element, whose order is not divisible by \(p\). Therefore
\[\frac{a}{a'}c(p^{\lambda}-1)b < p^{\lambda}b, \quad \left(\frac{a}{a'}c-1\right)(p^{\lambda}-1) < 1,\]
and so, because \(\frac{a}{a'}\) and \(c\) are integers,
\[c = 1, \quad a' = a, \quad h' = p^{\lambda}ab'.\]

Since \(b'\) is the greatest common divisor of \(h'\) and \(b\), \(a\) and \(\frac{b}{b'}\) are relatively prime.

The condition that \(\vartheta(\mathfrak{P})\) and \(b\) or, what is already enough, \(\vartheta(\mathfrak{P})\) and \(b'\) be relatively prime can also be replaced \NFolio{F47}{1035}by the following: Every element of \(\mathfrak{H}\) whose order divides \(b\) and that commutes with the group \(\mathfrak{P}\) must commute with every element of \(\mathfrak{P}\).

\Head{\SecMark{F47-s5}{§ 5}§ 5.}
\emph{Let the order of a group \(\mathfrak{H}\) be \(h = ab\), where \(a\) and \(b\) are relatively prime. Let}
\[a = k^{\alpha} l^{\beta} m^{\gamma} \cdots p^{\lambda}\]
\emph{where \(k,\penalty300  l,\penalty300  m,\penalty300  \cdots p\) are different prime numbers. Let \(\mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \mathfrak{M},\penalty300  \cdots \mathfrak{P}\) be groups of orders \(k^{\alpha},\penalty300  l^{\beta},\penalty300  m^{\gamma},\penalty300  \cdots p^{\lambda}\) that are contained in \(\mathfrak{H}\).}

\emph{If any two elements of \(\mathfrak{K}\), any two of \(\mathfrak{L}, \cdots\) commute with each other, and if \(\Theta(\mathfrak{K})\) and \(\frac{h}{k^{\alpha}}\), \(\Theta(\mathfrak{L})\) and \(\frac{h}{k^{\alpha} l^{\beta}}, \cdots\) are relatively prime, then \(\mathfrak{H}\) contains exactly \(b\) elements whose order divides \(b\). If \(d\) is a divisor of \(a\) that is relatively prime to \(\frac{a}{d}\), then \(\mathfrak{H}\) contains subgroups of order \(d\), and any two such subgroups are conjugate.}

Since \(m^{\gamma}\) is the highest power of \(m\) that divides \(h\), any two groups \(\mathfrak{M}\) and \(\mathfrak{M}_1\) of order \(m^{\gamma}\) contained in \(\mathfrak{H}\) are conjugate. Therefore any two elements of \(\mathfrak{M}_1\) commute as well, and \(\Theta(\mathfrak{M}) = \Theta(\mathfrak{M}_1)\). The hypotheses we have made are thus independent of the choice of the groups \(\mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \mathfrak{M},\penalty300  \cdots\). I assume that the above theorem, which is self-evident for \(a = 1\), has been proved in all its parts for every group \(\mathfrak{H}'\) of order \(a'b'\) with \(a' < a\). Then \(\mathfrak{H}\) contains exactly \(p^{\lambda} b\) elements whose order divides \(p^{\lambda} b\), and so it only remains to show that \(\mathfrak{H}\) contains exactly \((p^{\lambda} - 1)\, b\) elements whose order divides \(p^{\lambda} b\) and is divisible by \(p\).

Every such element \(R\) can be represented, and in only one way, as a product of two elements \(P\) and \(Q\) that commute with each other and whose orders divide \(p^{\lambda}\) and \(b\). So take for \(P\) one after another all elements of \(\mathfrak{H}\) whose order is a power of \(p\), the principal element \(E\) excluded. To each \(P\) assign the elements \(Q\) that commute with \(P\) and whose order divides \(b\). Then \(R = PQ\) represents once each element of \(\mathfrak{H}\) whose order divides \(p^{\lambda} b\) and is divisible by \(p\).

The elements of \(\mathfrak{H}\) that commute with \(P\) form a group \(\mathfrak{Q}\) of order \(rs\), where \(r\) divides \(a\) and \(s\) divides \(b\), and where \(r\) is divisible by \(p^{\lambda}\). The powers of \(P\) form a group \(\mathfrak{N}\) of order \(p^{\nu} (\nu > 0)\). This is an invariant subgroup of \(\mathfrak{Q}\). By the remarks at the end of \Go{en-F47-s1}{§ 1}, the group \(\frac{\mathfrak{Q}}{\mathfrak{N}}\) satisfies the same conditions as \(\mathfrak{H}\). Because \(\frac{r}{p^{\nu}} < a\), it therefore contains exactly \(s\) elements whose \NFolio{F47}{1036}order divides \(s\) (or \(b\)). If \(\mathfrak{N} C\) is one of these, then \(C^s\) is contained in \(\mathfrak{N}\), and so \(C^{p^{\nu} s} = E\). Therefore \(C\) can be represented as a product of two elements \(A\) and \(B\) that commute with each other and whose orders divide \(p^{\nu}\) and \(s\). Then \(C^s = A^s B^s = A^s\) is contained in \(\mathfrak{N}\), and so, since \(s\) is not divisible by \(p\), is \(A\). Hence \(\mathfrak{N} A = \mathfrak{N}\) and \(\mathfrak{N} C = \mathfrak{N} B\). As a power of \(C\), \(B\) commutes with every element of \(\mathfrak{N}\). Therefore the complex \(\mathfrak{N} B\) contains only one element, namely \(B\), whose order divides \(s\). But in \(\mathfrak{Q}\) there are \(s\) such complexes. Together they contain all elements of \(\mathfrak{Q}\) whose \(s\)\textsuperscript{th} power is contained in \(\mathfrak{N}\), and so also all whose order divides \(s\). Each of the \(s\) complexes, however, contains only one such element. Hence there are in \(\mathfrak{Q}\) exactly \(s\) elements whose order is a divisor of \(b\).

The number of elements of \(\mathfrak{H}\) that commute with \(P\) is \(rs\). The number of elements that are conjugate to \(P\) with respect to \(\mathfrak{H}\) is therefore \(\frac{ab}{rs}\). To each element of this class, such as \(P\), there correspond \(s\) elements \(Q\) that commute with \(P\) and whose order divides \(b\). This class therefore gives rise to \(\frac{a}{r} b\) elements \(R = PQ\). Hence there are in \(\mathfrak{H}\)\FA{q-F47-5-1}
\[ab \sum\limits_{(\mathfrak{H})} \frac{1}{r} = bc\tag{1.}\]
elements whose order divides \(p^{\lambda} b\) and is divisible by \(p\). To form this sum, one has to determine all elements of \(\mathfrak{H}\) whose order is a power of \(p\), exclude the principal element from them, divide the rest into classes of conjugate elements (with respect to \(\mathfrak{H}\)), choose from each class a representative \(P\), and determine the number \(rs\) of elements of \(\mathfrak{H}\) that commute with \(P\) (the order of \(\mathfrak{Q}\)). The number of all elements of \(\mathfrak{H}\) whose order divides \(p^{\lambda} b\) is \(p^{\lambda} b\). To them belongs the principal element, whose order is not divisible by \(p\). Therefore \(bc < p^{\lambda} b\), and so the integer
\[c \leq p^{\lambda} - 1.\]

Let \(\mathfrak{P}\) be a definite group of order \(p^{\lambda}\) contained in \(\mathfrak{H}\). If \(P_0\) is an element of order \(p^{\nu}\) in \(\mathfrak{H}\), there is an element \(P\) conjugate to \(P_0\) that belongs to the group \(\mathfrak{P}\). We can therefore choose the representatives \(P\) of the different classes to which the sum \Go{en-q-F47-5-1}{(1.)} refers all in \(\mathfrak{P}\). The elements of \(\mathfrak{H}\) that commute with \(\mathfrak{P}\) form a group \(\mathfrak{P}'\) of order \(a'b'\), where \(a'\) divides \(a\) and \(b'\) divides \(b\).

To calculate the sum \Go{en-q-F47-5-1}{(1.)}, I carry out for this group \(\mathfrak{P}'\) the same investigation as above for \(\mathfrak{H}\). It contains \NFolio{F47}{1037}exactly \(p^{\lambda} b'\) elements \(R\) whose order divides \(p^{\lambda} b'\) (or \(p^{\lambda} b\)). If, as above, \(R = PQ\), then the element \(P\), because its order is a power of \(p\), belongs to the group \(\mathfrak{P}\). Therefore \(\mathfrak{P} P = \mathfrak{P}\) and \(\mathfrak{P} R = \mathfrak{P} Q\). The order of \(Q\) divides \(b\), and so is relatively prime to \(\Theta(\mathfrak{P})\). As a power of \(R\), \(Q\) commutes with \(\mathfrak{P}\), and consequently with every element of \(\mathfrak{P}\). Therefore the complex \(\mathfrak{P} Q\) contains one and only one element, namely \(Q\), whose order divides \(b\), while the order of each of the \(p^{\lambda} - 1\) other elements is divisible by \(p\). So if \(R\) is an element of \(\mathfrak{P}'\) whose order divides \(p^{\lambda} b\), every element of the complex \(\mathfrak{P} R\) has the same property. The number of elements \(R\) is \(p^{\lambda} b'\). They consequently break up into \(b'\) complexes \(\mathfrak{P} R\), each of which contains one element \(Q\). Accordingly \(\mathfrak{P}'\) contains exactly \(b'\) elements \(Q\) whose order divides \(b\), and exactly \((p^{\lambda} - 1) b'\) whose order divides \(p^{\lambda} b\) and is divisible by \(p\). Now take in \(\mathfrak{P}'\) the elements of \(\mathfrak{P}\), exclude the principal element from them, divide the rest into classes of conjugate elements (with respect to \(\mathfrak{P}'\)), and choose from each class a representative \(P\). The elements of \(\mathfrak{P}'\) that commute with \(P\) form a group \(\mathfrak{R}\) of order \(r's'\), where \(r'\) divides \(a'(a)\) and \(s'\) divides \(b'(b)\). Then\FA{q-F47-5-2}
\[a'b' \sum\limits_{(\mathfrak{P}')} \frac{1}{r'} = b'(p^{\lambda} - 1). \tag{2.}\]

The two sums that occur in formulas \Go{en-q-F47-5-1}{(1.)} and \Go{en-q-F47-5-2}{(2.)} agree, as I will now prove, term by term. By the last part of the theorem to be proved, the group \(\frac{\mathfrak{Q}}{\mathfrak{N}}\) contains a subgroup \(\frac{\mathfrak{B}}{\mathfrak{N}}\) of order \(\frac{r}{p^{\nu}}\), and so \(\mathfrak{Q}\) itself contains a group \(\mathfrak{B}\) of order \(r\). Since \(\frac{r}{p^{\lambda}} < a\), there are in \(\mathfrak{B}\) exactly \(p^{\lambda}\) elements whose order divides \(p^{\lambda}\). Accordingly \(\mathfrak{B}\) has an invariant subgroup \(\mathfrak{P}_0\) of order \(p^{\lambda}\). The two groups \(\mathfrak{P}\) and \(\mathfrak{P}_0\) are conjugate with respect to \(\mathfrak{Q}\). So by replacing \(\mathfrak{B}\) by a group conjugate to it with respect to \(\mathfrak{Q}\), one can arrange that \(\mathfrak{P}_0 = \mathfrak{P}\). Then \(\mathfrak{P}\) commutes with every element of \(\mathfrak{B}\); hence \(\mathfrak{B}\) is contained in \(\mathfrak{P}'\) and in \(\mathfrak{Q}\), and so also in the greatest common divisor of \(\mathfrak{P}'\) and \(\mathfrak{Q}\). This is the group \(\mathfrak{R}\) of order \(r's'\) used above. Consequently \(r's'\), and so also \(r'\), is divisible by \(r\). But since \(\mathfrak{R}\) is a divisor of \(\mathfrak{Q}\), \(r\) is divisible by \(r'\). Hence \(r' = r\). It would also be easy to prove that \(s' = b'\).

The representatives of the different classes to which the sum \Go{en-q-F47-5-1}{(1.)} refers all belong to the group \(\mathfrak{P}'\), and for this group too they represent different classes. But I now want \NFolio{F47}{1038}to show that these are all the classes to which the sum \Go{en-q-F47-5-2}{(2.)} refers. So what has to be proved is this:

If \(P\) and \(P_0\) are two (invariant) elements of \(\mathfrak{P}\) that are conjugate with respect to \(\mathfrak{H}\), then they are also conjugate with respect to \(\mathfrak{P}'\). For let\FA{q-F47-5-3}
\[H^{-1} P_0 H = P. \tag{3.}\]
Since \(P_0\) belongs to the group \(\mathfrak{P}\), \(P\) is an element of
\[H^{-1} \mathfrak{P} H = \mathfrak{P}_0.\]
Hence \(P\) commutes with every element of \(\mathfrak{P}\) and every element of \(\mathfrak{P}_0\). The group \(\mathfrak{Q}\) is consequently divisible by \(\mathfrak{P}\) as well as by \(\mathfrak{P}_0\). But now \(p^{\lambda}\) is the highest power of \(p\) that divides the order of \(\mathfrak{Q}\). Therefore there is in \(\mathfrak{Q}\) an element \(Q\) such that
\[Q^{-1} \mathfrak{P}_0 Q = \mathfrak{P}.\]
From these equations it follows that
\[\mathfrak{P} H Q = H Q \mathfrak{P},\]
and hence \(HQ = P'\) is an element of \(\mathfrak{P}'\). If the expression \(H = P'Q^{-1}\) is substituted in equation \Go{en-q-F47-5-3}{(3)}, then, since \(Q\) commutes with \(P\), we get
\[P'^{-1} P_0 P' = Q^{-1} P Q = P.\]

Accordingly the two sums \Go{en-q-F47-5-1}{(1.)} and \Go{en-q-F47-5-2}{(2.)} can be referred to exactly the same representatives. Therefore
\[a'c = a(p^{\lambda} - 1).\]
But since
\[a' \leq a, \quad c \leq p^{\lambda} - 1,\]
we must have
\[a' = a, \quad c = p^{\lambda} - 1.\]
(The equation \(r' = r\) used above expresses for the group \(\mathfrak{Q}\) the same property as the equation \(a' = a\) does for the group \(\mathfrak{H}\).) Consequently \(\mathfrak{H}\) contains exactly \((p^{\lambda} - 1) b\) elements whose order divides \(p^{\lambda} b\) but not \(b\), and exactly \(b\) elements whose order divides \(b\).

The group \(\frac{\mathfrak{P}'}{\mathfrak{P}}\) of order \(\frac{a}{p^{\lambda}} b'\) contains a group \(\frac{\mathfrak{A}}{\mathfrak{P}}\) of order \(\frac{a}{p^{\lambda}}\), and so \(\mathfrak{P}'\) contains a group \(\mathfrak{A}\) of order \(a\).

In the proof of the last part of the above theorem, too, I use the argument by induction. This part then no longer needs to be proved if \(h\) is decomposed into the factors \(\frac{a}{p^{\lambda}}\) and \(p^{\lambda} b\), that is, when \(d\) divides \(\frac{a}{p^{\lambda}}\); so it needs to be proved only when \(d\) is divisible by \(p^{\lambda}\). But now the group \(\frac{\mathfrak{A}}{\mathfrak{P}}\) of order \(\frac{a}{p^{\lambda}}\) \NFolio{F47}{1039}contains a group \(\frac{\mathfrak{D}}{\mathfrak{P}}\) of order \(\frac{d}{p^\lambda}\), and so \(\mathfrak{A}\) contains a group \(\mathfrak{D}\) of order \(d\). Let \(\mathfrak{D}\) and \(\mathfrak{D}_0\) be any two groups of order \(d\) (which is divisible by \(p^\lambda\)) contained in \(\mathfrak{H}\). If one wants to prove that they are conjugate with respect to \(\mathfrak{H}\), one can replace each by an arbitrary conjugate group. In this way one can arrange that both contain the same group \(\mathfrak{P}\) of order \(p^\lambda\). Since \(\mathfrak{D}(\mathfrak{D}_0)\) contains exactly \(p^\lambda\) elements whose order divides \(p^\lambda\), \(\mathfrak{P}\) is an invariant subgroup of \(\mathfrak{D}\) and \(\mathfrak{D}_0\). Therefore \(\mathfrak{D}\) and \(\mathfrak{D}_0\) are both contained in \(\mathfrak{P}'\), and \(\frac{\mathfrak{D}}{\mathfrak{P}}\) and \(\frac{\mathfrak{D}_0}{\mathfrak{P}}\) both in \(\frac{\mathfrak{P}'}{\mathfrak{P}}\). Consequently there is in \(\frac{\mathfrak{P}'}{\mathfrak{P}}\) an element \(H\) such that \(\frac{H^{-1}\mathfrak{D} H}{\mathfrak{P}} = \frac{\mathfrak{D}_0}{\mathfrak{P}}\), and so \(H^{-1}\mathfrak{D} H = \mathfrak{D}_0\).

\Head{\SecMark{F47-s6}{§ 6}§ 6.}
I now turn to some especially interesting special cases of the general theorem just developed. The simplest is the one where each of the groups \(\mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \cdots \mathfrak{P}\) has the rank \(\varrho = 1\), and so is a cyclic group (consists of the powers of one element). Then \(\Theta(\mathfrak{K}) = k-1\). So if \(k < l < m < \cdots < p\), and if every prime number dividing \(b\) is \(> p\), or if, more generally, \(b\) and \(a\varphi(a)\) are relatively prime, then the hypotheses are all satisfied. This case was treated by \textsc{Burnside} in a paper \emph{Notes on the Theory of Groups of Finite Order,} Proceedings of the London Math. Soc. vol. XXVI, p. 199. As an example I give the following theorem:

\emph{I. If \(m\) is an odd number, then a group \(\mathfrak{H}\) of order \(2^\lambda m\) that contains an element of order \(2^\lambda\) has one and only one subgroup \(\mathfrak{H}_\varkappa\) of order \(2^{\lambda-\varkappa} m\). It consists of all elements of \(\mathfrak{H}\) whose order divides \(2^{\lambda-\varkappa} m\). Of the \(\lambda\) characteristic subgroups \(\mathfrak{H}_1,\penalty300  \mathfrak{H}_2,\penalty300  \cdots \mathfrak{H}_\lambda\) of the group \(\mathfrak{H}\), each is divisible by the following one.}

For if \(G_1,\penalty300  G_2,\penalty300  \cdots G_h\) are the \(h = 2^\lambda m\) elements of \(\mathfrak{H}\), and \(A\) is one of them, then
\[\bar{A} = \left(\begin{array}{lll} G_1 & , G_2 & , \cdots G_h \\ G_1 A & , G_2 A & , \cdots G_h A \end{array}\right)\]
is a permutation of them. The \(h\) different permutations that arise in this way form a group \(\bar{\mathfrak{H}}\) isomorphic to the group \(\mathfrak{H}\). If \(a\) is the order of \(A\), then \(\bar{A}\) consists of \(\frac{h}{a}\) cycles of \(a\) symbols each. So if \(L\) is an element of order \(2^\lambda\), \(\bar{L}\) is an odd permutation. Therefore the even permutations of \(\bar{\mathfrak{H}}\) form an invariant subgroup \(\bar{\mathfrak{H}}_1\) of order \(\frac{h}{2}\). The odd permutations are those whose order is divisible by \(2^\lambda\), the even ones those whose \NFolio{F47}{1040}order divides \(2^{\lambda-1} m\). To the group \(\bar{\mathfrak{H}}_1\) corresponds an invariant subgroup \(\mathfrak{H}_1\) of \(\mathfrak{H}\) that consists of all elements of \(\mathfrak{H}\) whose order divides \(2^{\lambda-1} m\). It contains the element \(L^2\) of order \(2^{\lambda-1}\). Hence it has an invariant subgroup \(\mathfrak{H}_2\) of order \(2^{\lambda-2} m\). This consists of all elements \(B\) of \(\mathfrak{H}\) whose order divides \(2^{\lambda-2} m\) and that are contained in \(\mathfrak{H}_1\). The second condition, however, is a consequence of the first. For if the order of \(B\) divides \(2^{\lambda-2} m\), it also divides \(2^{\lambda-1} m\), and hence \(B\) is contained in \(\mathfrak{H}_1\). Consequently \(\mathfrak{H}_2\) is the only group of order \(2^{\lambda-2} m\) contained in \(\mathfrak{H}\), and accordingly \(\mathfrak{H}_2\) is a characteristic subgroup of \(\mathfrak{H}\).

The next case is the one where each of the groups \(\mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \cdots \mathfrak{P}\) has the rank 1 or 2. If \(\mathfrak{K}\) has the rank 2, then \(\Theta(\mathfrak{K}) = (k-1)(k^2-1)\). In this case too the hypotheses are satisfied if \(k < l < m < \cdots < p\) and every prime number dividing \(b\) is \(> p\), or, more generally, if \(b\) is relatively prime to \((k^2-1)(l^2-1) \cdots (p^2-1)\). But here an exception occurs when \(k = 2\) and \(l = 3\), and \(\mathfrak{K}\) has the rank 2.

The condition that \(\Theta(\mathfrak{K})\) and \(\frac{h}{k^\alpha}\) are to be relatively prime can be replaced by this other one: Let \(\mathfrak{C}\) be any subgroup of \(\mathfrak{K}\), let \(\mathfrak{N}\) be a subgroup of \(\mathfrak{C}\), and let \(Q\) be an element of \(\mathfrak{H}\) whose order divides \(\frac{h}{k^\alpha}\). If then \(Q\) commutes with \(\mathfrak{C} \pmod{\mathfrak{N}}\), \(Q\) must commute with every element of \(\mathfrak{C} \pmod{\mathfrak{N}}\). It is also enough to know that this condition is satisfied by every such element \(Q\) whose order is a power of a prime number. The exceptional case mentioned above therefore does not occur under the following condition: If an element \(Q\) whose order is a power of 3 commutes with \(\mathfrak{C} \pmod{\mathfrak{N}}\), then \(Q\) must commute with every element of \(\mathfrak{C} \pmod{\mathfrak{N}}\).

Let \(\frac{\mathfrak{C}}{\mathfrak{N}} = \mathfrak{P}\) and let \(\mathfrak{P}_1,\penalty300  \mathfrak{P}_2,\penalty300  \mathfrak{P}_3 \cdots \mathfrak{P}\) be a gapless series of characteristic subgroups of \(\mathfrak{P}\). Then each of the groups \(\frac{\mathfrak{P}_{\mu+1}}{\mathfrak{P}_\mu}\) has either the rank 1 and the order 2 or the rank 2 and the order 4. If \(Q\) commutes with every element of \(\mathfrak{P}_1\), with every element of \(\frac{\mathfrak{P}_2}{\mathfrak{P}_1}\), of \(\frac{\mathfrak{P}_3}{\mathfrak{P}_2}\), and so on, then by Theorem II, \Go{en-F47-s2}{§ 2}, \(Q\) also commutes with every element of \(\mathfrak{P}\). So if \(Q\) does commute with \(\mathfrak{P}\), but not with every element of \(\mathfrak{P}\), there must also be an index \(\mu\) such that \(Q\) does commute with \(\frac{\mathfrak{P}_{\mu+1}}{\mathfrak{P}_\mu}\), but not with every element of this group. But then \(\frac{\mathfrak{P}_{\mu+1}}{\mathfrak{P}_\mu}\) must necessarily \NFolio{F47}{1041}have the rank 2 and the order 4. We can now replace the group \(\frac{\mathfrak{C}}{\mathfrak{N}}\) completely by this group \(\frac{\mathfrak{P}_{\mu+1}}{\mathfrak{P}_\mu}\), that is, we can suppose that \(\frac{\mathfrak{C}}{\mathfrak{N}} = \mathfrak{P}\) has the rank 2 and the order 4. Then \(\mathfrak{P}\) consists of the principal element \(E\) and 3 elements \(A,\penalty300  B,\penalty300  C\) of order 2 that commute with one another and satisfy the conditions
\[A^2 = E, \; B^2 = E, \; C^2 = E, \; ABC = E.\]
Since \(Q\) commutes with \(\mathfrak{P}\), but not with \(A,\penalty300  B,\penalty300  C\), relations of the form
\[QA = BQ, \; QB = CQ, \; QC = AQ\]
must hold. Therefore \(Q^3\) commutes with every element of \(\mathfrak{P}\). So if the powers of \(Q\) form the group \(\mathfrak{Q}\), and those of \(Q^3\) the group \(\mathfrak{R}\), then \(\mathfrak{R}\) is an invariant subgroup of \(\mathfrak{P}\mathfrak{Q}\), the above relations also hold \(\pmod{\mathfrak{R}}\), and moreover
\[Q^3 = E \pmod{\mathfrak{R}}.\]
Therefore \(\frac{\mathfrak{P}\mathfrak{Q}}{\mathfrak{R}}\) is the tetrahedral group.

\emph{II. If each of the groups of commuting elements \(\mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \mathfrak{M},\penalty300  \cdots \mathfrak{P}\) of order \(k^\alpha,\penalty300  l^\beta,\penalty300  m^\gamma,\penalty300  \cdots p^\lambda\) has the rank 1 or 2, and if every prime factor of \(b\) is greater than the greatest prime factor of \(a\), or if, more generally, \(b\) is relatively prime to \(\Theta(\mathfrak{K})\,\Theta(\mathfrak{L}) \cdots \Theta(\mathfrak{P})\), then \(\mathfrak{H}\) contains exactly \(b\) elements whose order divides \(b\).}

\emph{An exception occurs only when \(k = 2\), \(l = 3\), \(\mathfrak{K}\) has the rank 2, and \(\mathfrak{H}\) has a subgroup whose order divides \(2^\alpha 3^\beta\) and that has the tetrahedral group as a quotient group.}

The groups \(\mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \cdots \mathfrak{P}\) certainly have the rank 1 or 2 if the exponents \(\alpha,\penalty300  \beta,\penalty300  \cdots \lambda\) are all equal to 1 or 2. The special case where \(\alpha = 2, \beta = \gamma = \cdots = \lambda = 1\) has likewise already been treated by \textsc{Burnside} (loc. cit., p. 202). Another I mentioned in \emph{\Go{en-F39}{Über auflösbare Gruppen}} § 5. Let me remark on this occasion that the wording of the theorem there does not make it clear enough that \(\mathfrak{H}_{n+1}\) need not be an invariant subgroup of \(\mathfrak{H}\) itself.

With the help of the theorems developed here it no longer takes any particular trouble to confirm the conjecture that I stated in the introduction to that paper:

\emph{III. Among all groups whose order is a product of 5 prime numbers there are only 3 simple groups, formed by the proper fractional linear substitutions with respect to a prime modulus \(p\), of order \(\frac{1}{2} p(p^2-1)\) for \(p = 7\), 11 and 13, and so of order}
\[168 = 2^3 \cdot 3 \cdot 7, \; 660 = 2^2 \cdot 3 \cdot 5 \cdot 11, \; 1092 = 2^2 \cdot 3 \cdot 7 \cdot 13.\]

\NFolio{F47}{1042}Among all groups whose order is a product of fewer than 5 prime numbers only one is simple, the icosahedral group of order 60. So if a group whose order is a product of 5 prime numbers is composite but not solvable, it must be composed of the icosahedral group and a group of prime order.

Let \(\mathfrak{F}\) and \(\mathfrak{G}\) be any two groups of orders \(f\) and \(g\). By denoting the elements of \(\mathfrak{G}\) (except \(E\)) by other letters than those of \(\mathfrak{F}\), one gets two relatively prime groups that are isomorphic to the given ones. If one then stipulates that every element of \(\mathfrak{F}\) is to commute with every element of \(\mathfrak{G}\), then \(\mathfrak{F}\mathfrak{G} = \mathfrak{H}\) is a group of order \(fg\) that has two relatively prime invariant subgroups \(\mathfrak{F}\) and \(\mathfrak{G}\). This trivial way of forming a third group from two was already taught by \textsc{Cauchy}. Such groups \(\mathfrak{H}\) have fittingly been called \emph{decomposing} (\textsc{Dyck}, \emph{Math. Ann.} vol. 17 p. 482).

If \(f\) is a prime number \(p\), and \(\mathfrak{G}\) is an icosahedral group, then \(\mathfrak{H}\) is a group of order \(60p\).

These decomposing groups I had excluded from consideration from the very start of my investigation, but then, when I put the results together, I forgot to list them. Apart from them, however, there are, as was asserted loc. cit., only two more composite but not solvable groups whose order is a product of 5 prime numbers. Both have the order 120, and each has only one invariant subgroup, the one the icosahedral group, the other a group of order 2. The former is the symmetric group of degree 5, the latter the group of linear substitutions
\[x \equiv \alpha x' + \beta y' \quad y \equiv \gamma x' + \delta y' \pmod{5} \qquad (\alpha\delta - \beta\gamma \equiv 1).\]
These results, which I already knew when I wrote that paper, have been proved in detail by \textsc{Hölder} in the recently published paper \emph{Bildung zusammengesetzter Gruppen} \textup{[Construction of Composite Groups]} (Math. Ann. vol. 46) (cf. especially § 60).

Of the numerous generalizations of the above results I mention here only the following two:

\emph{IV. If \(p < q < r\) are three different prime numbers, then apart from the icosahedral group there is no simple group of order \(p^{\alpha}qr\) in which any two subgroups of order \(p^{\alpha}\) are relatively prime.}

\emph{V. If \(p < q < r\) are three different prime numbers, then a group \(\mathfrak{H}\) of order \(p^2qr^{\gamma}\) has an invariant subgroup of order \(r^{\gamma}\) and is consequently solvable. Only when \(p = 2\), \(q = 3\), \(r = 5\) need this not be the case. But then \(\mathfrak{H}\) has an invariant subgroup \(\mathfrak{F}\) of order \(r^{\gamma-1}\), and \(\frac{\mathfrak{H}}{\mathfrak{F}}\) is the icosahedral group.}

\NFolio{F47}{1043}\Head{\SecMark{F47-s7}{§ 7}§ 7.}
The group \(\mathfrak{H}\) considered in \Go{en-F47-s5}{§ 5} has a subgroup of order \(d\) if \(d\) and \(\frac{a}{d}\) are relatively prime. This theorem can be generalized as follows: Suppose the group \(\mathfrak{K}(\mathfrak{L}, \cdots \mathfrak{P})\) has a characteristic (for \(\mathfrak{K}\)) subgroup \(\mathfrak{K}_0(\mathfrak{L}_0, \cdots \mathfrak{P}_0)\) of order \(k^{\alpha_0}(l^{\beta_0}, \cdots p^{\lambda_0})\). For example, we can have \(\mathfrak{K}_0 = \mathfrak{E}\) or \(\mathfrak{K}_0 = \mathfrak{K}\). Then \(\mathfrak{H}\) has a subgroup of order \(d = k^{\alpha_0}l^{\beta_0} \cdots p^{\lambda_0}\). For the group \(\mathfrak{A}\) of order \(a\) has the invariant subgroup \(\mathfrak{P}\) of order \(p^{\lambda}\), and this has the characteristic subgroup \(\mathfrak{P}_0\). Consequently \(\mathfrak{P}_0\) is also an invariant subgroup of \(\mathfrak{A}\). Further, \(\mathfrak{A}\) has a subgroup \(\mathfrak{A}_0\) of order \(\frac{a}{p^{\lambda}}\). If one now assumes that the assertion has already been proved for this group, then \(\mathfrak{A}_0\) has a subgroup \(\mathfrak{D}_0\) of order \(\frac{d}{p^{\lambda_0}}\). The group \(\mathfrak{P}_0\) commutes with every element of \(\mathfrak{A}\), and so also with every element of \(\mathfrak{D}_0\). Hence \(\mathfrak{A}\) has the subgroup \(\mathfrak{D} = \mathfrak{D}_0\mathfrak{P}_0\) of order \(d\).

I now consider the special case where each of the groups \(\mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \cdots \mathfrak{P}\) is cyclic. Then \(\mathfrak{P}\) has only a single subgroup of given order \(p^{\lambda_0}\), which is consequently characteristic. So if \(d\) is any divisor of \(a\), \(\mathfrak{H}\) has a subgroup \(\mathfrak{D}\) of order \(d\). Further, any two such groups \(\mathfrak{D}\) and \(\mathfrak{D}'\) are conjugate. For let \(\mathfrak{P}_0\) and \(\mathfrak{P}'_0\) be the groups of order \(p^{\lambda_0}\) contained in them, and let \(\mathfrak{P}\) and \(\mathfrak{P}'\) be groups of order \(p^{\lambda}\) in which \(\mathfrak{P}_0\) and \(\mathfrak{P}'_0\) are contained. Then \(\mathfrak{P}' = H^{-1}\mathfrak{P} H\), and so also \(\mathfrak{P}'_0 = H^{-1}\mathfrak{P}_0H\), because \(\mathfrak{P}\) contains only one subgroup of order \(p^{\lambda_0}\). By replacing \(\mathfrak{D}\) by a conjugate group, one can therefore arrange that \(\mathfrak{D}\) and \(\mathfrak{D}'\) both contain the same (invariant) subgroup \(\mathfrak{P}_0\). From this the result follows in the same way as in \Go{en-F47-s5}{§ 5}.

If the exponents \(\alpha,\penalty300  \beta,\penalty300  \cdots \lambda\) are all equal to 1, the existence of the group \(\mathfrak{D}\) yields in an especially simple way the interesting theorem that \textsc{Hölder} developed in the recently published paper \emph{Die Gruppen mit quadratfreier Ordnungszahl} \textup{[Groups of Square-Free Order]} (Göttinger Nachrichten, 1895).

Let the order \(h = p_1p_2p_3 \cdots\) of the group \(\mathfrak{H}\) contain no prime factor \(p_1,\penalty300  p_2,\penalty300  p_3 \cdots\) to a higher power than the first. Let \(\mathfrak{P}_{\alpha}\) be a group of order \(p_{\alpha}\) contained in \(\mathfrak{H}\), formed by the powers of the element \(P_{\alpha}\). To represent \(\mathfrak{H}\) as a transitive group of permutations, one must look for a subgroup \(\mathfrak{G}\) that contains no invariant subgroup of \(\mathfrak{H}\) (except \(\mathfrak{E}\)). (\emph{\Go{en-F45}{Über endliche Gruppen}} \Go{en-F45-s4}{§ 4}.) Let \(\mathfrak{F}\) be an invariant subgroup of \(\mathfrak{H}\) different from \(\mathfrak{E}\), \(q\) the greatest prime number contained in its order \(f\), and \(\mathfrak{Q}\) a group of order \(q\) contained in \(\mathfrak{F}\). \NFolio{F47}{1044}Then \(\mathfrak{Q}\) is an invariant subgroup of \(\mathfrak{F}\), and so also of \(\mathfrak{H}\), because \(q\) and \(\frac{f}{q}\) are relatively prime (loc. cit., § 2, II). So for \(\mathfrak{G}\) to contain no invariant subgroup of \(\mathfrak{H}\), it is necessary and sufficient that it contain no such group of prime order.

Let \(\mathfrak{P}_{\alpha},\penalty300  \mathfrak{P}_{\beta},\penalty300  \mathfrak{P}_{\gamma} \cdots\) be the invariant subgroups of \(\mathfrak{H}\) whose orders \(p_{\alpha},\penalty300  p_{\beta},\penalty300  p_{\gamma},\penalty300  \cdots\) are prime numbers. Then their least common multiple \(\mathfrak{P}_{\alpha}\mathfrak{P}_{\beta}\mathfrak{P}_{\gamma} \cdots = \mathfrak{M}\) is also an invariant subgroup of \(\mathfrak{H}\), of order \(m = p_{\alpha}p_{\beta}p_{\gamma} \cdots\). Since \(\mathfrak{P}_{\alpha}\) and \(\mathfrak{P}_{\beta}\) are relatively prime, \(P_{\alpha}\) commutes with \(P_{\beta}\). Consequently \(P_{\alpha}P_{\beta}P_{\gamma} \cdots = M\) is an element of order \(m\), and \(\mathfrak{M}\) consists of the powers of \(M\). To the prime numbers \(p_{\alpha},\penalty300  p_{\beta},\penalty300  p_{\gamma} \cdots\) necessarily belongs every prime number \(p\) contained in \(h\) that does not divide \(\varphi\left(\frac{h}{p}\right)\), for example the greatest prime factor of \(h\).

If \(h = gm\), then \(\mathfrak{H}\) has a subgroup \(\mathfrak{G}\) of order \(g\). With the use of such a group \(\mathfrak{G}\) it is now possible to simplify \textsc{Hölder}'s procedure. \(\mathfrak{G}\) contains no invariant subgroup of \(\mathfrak{H}\). For otherwise it would also contain one of prime order, and so one of the groups \(\mathfrak{P}_{\alpha},\penalty300  \mathfrak{P}_{\beta},\penalty300  \mathfrak{P}_{\gamma} \cdots\), whereas \(g\) is not divisible by any of the prime numbers \(p_{\alpha},\penalty300  p_{\beta},\penalty300  p_{\gamma} \cdots\). Hence \(\mathfrak{H}\) can be represented as a transitive group of permutations of \(m = \frac{h}{g}\) symbols. In this representation the element \(M\) of order \(m\) becomes a substitution that consists of a single cycle of \(m\) symbols, and so can be represented, for example, by the linear substitution \(y \equiv x + 1 \pmod{m}\). The \(b\)\textsuperscript{th} power of \(M\) is then the substitution
\[y \equiv x + b \pmod{m}.\]
Every substitution of \(\mathfrak{H}\) commutes with the group \(\mathfrak{M}\) that is formed by these powers. It is therefore of the form \(y \equiv ax + b \pmod{m}\), where \(a\) runs through a group of \(g\) values. The substitutions \(y \equiv ax \pmod{m}\) form a group of commuting elements of order \(g\) contained in \(\mathfrak{H}\). To this group, by \Go{en-F47-s5}{§ 5}, the group \(\mathfrak{G}\) is conjugate. So any two elements of \(\mathfrak{G}\) commute as well. Since \(g\) is not divisible by any square, \(\mathfrak{G}\) has the rank 1, and so is a cyclic group. Hence the \(g\) values of \(a\) can all be represented as powers of one of them, \(c\), which belongs to the exponent \(g \pmod{m}\).

\UnitStart{F48}{1}{1896a. Cogredient Transformations of Bilinear Forms}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1896, pp.~7–16}
\NFolio{F48}{7}\ChapTitle{On the Cogredient Transformations of Bilinear Forms}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
A pencil of bilinear forms \(B = uB_1 + vB_2\) is said to be contained under another pencil \(A = uA_1 + vA_2\) if two linear substitutions \(P\) and \(Q\), independent of \(u\) and \(v\), can be found that transform \(A\) into \(B\); two pencils are called equivalent if each is contained under the other. Since terms with vanishing coefficients can be added to any form, we may assume that the number \(m\) of variables of the first set and the number \(n\) of variables of the second set are the same for the form \(A\) as for \(B\). Then the form \(A\) can be carried into an equivalent form \(B\) by two substitutions \(P\) and \(Q\) whose determinants (of orders \(m\) and \(n\)) do not vanish, so that \(B\) goes over into \(A\) by the inverse substitutions \(P^{-1}\) and \(Q^{-1}\).

An invariant of \(A\) is found by arranging the coefficients of \(A\) in \(m\) rows and \(n\) columns and computing the greatest common divisor of all determinants of order \(k\) of this system. If the invariants of two forms \(A\) and \(B\) determined in this way (for \(k = 1,\penalty300  2,\penalty300  3,\penalty300  \cdots\)) agree, then the forms are equivalent, provided that \(m = n\) and that the determinant of \(A\) does not vanish identically. (\textsc{Weierstrass}, \emph{Zur Theorie der bilinearen und quadratischen Formen} \textup{[On the Theory of Bilinear and Quadratic Forms]}, Monatsber. 1868). But if \(m\) is different from \(n\), or if \(m = n\) and the determinant of \(A\) is zero for all values of \(u\) and \(v\), then there are linear relations between the partial derivatives of first order of \(A\) with respect to the \(m + n\) variables. If one determines a complete system of such relations, of the lowest possible degrees, then these degrees, together with those greatest common divisors, form a complete system of invariants of \(A\) (\textsc{Kronecker}, \emph{Algebraische Reduction der Schaaren bilinearer Formen} \textup{[Algebraic Reduction of Pencils of Bilinear Forms]}, Sitzungsber. 1890).

For the case where \(m = n\) and the given pencils of forms \(A = uA_1 + vA_2\) and \(B = uB_1 + vB_2\) are \emph{symmetric}, or where \(A_1\) and \(B_1\) are \emph{symmetric} forms and \(A_2\) and \(B_2\) \emph{alternating} ones, \textsc{Weierstrass} and \textsc{Kronecker} \NFolio{F48}{8}investigated a more restricted kind of equivalence, by imposing the condition that the substitutions \(P\) and \(Q\) for the two series of variables should be the same (\emph{congruent, cogredient}); and the case where \(A\) and \(B\) are both \emph{alternating} forms can, as I have shown, be treated in the same way. The conditions necessary for equivalence in the wider sense are of course also required for the narrower kind of equivalence. But that they are also sufficient was not to be expected from the outset, and may well be regarded as one of the most interesting results of those developments. The real reason for this remarkable phenomenon is hard to make out from the investigations so far; to lay it bare completely is the purpose of the following lines.

If any two substitutions \(P\) and \(Q\) of nonvanishing determinant are known that transform a symmetric (or alternating) form \(A\) into a form \(B\) that is again symmetric (alternating), then I derive from \(P\) and \(Q\) a substitution \(R\) which, applied to both series of variables, takes \(A\) into \(B\). The representation of the substitution \(R\) is independent of the forms \(A\) and \(B\), and can be carried out without the forms \(A\) and \(B\) themselves having to be known. It also follows the same rule for alternating forms as for symmetric ones. Hence every symmetric and every alternating form that is transformed by the substitutions \(P\) and \(Q\) into a form that is again symmetric or alternating, respectively, is also taken into that same form by the substitution \(R\) applied to both series of variables.

To set out briefly the train of thought that led me to this rule, I remark that \emph{all} pairs of substitutions \(X\), \(Y\) that take the symmetric (or alternating) form \(A\) into the symmetric (or alternating) form \(B\) arise from \emph{one} such pair \(P\), \(Q\), by composing with it all pairs of substitutions \(U\), \(V\) that transform \(A\) into itself. So if there are cogredient substitutions that transform \(A\) into \(B\), they must be found among the substitutions \(X = PU\), \(Y = VQ\). Now if \(P\) and \(Q\) are not themselves cogredient, then by interchanging the corresponding variables of the two series in \(A\) and \(B\) one gets from \(P\) and \(Q\) a second pair of substitutions \(X_0\), \(Y_0\) that transform \(A\) into \(B\), and from this, to begin with, a pair of substitutions \(U_0 = P^{-1}X_0\), \(V_0 = Y_0Q^{-1}\) that transform \(A\) into itself. But from \emph{one} such pair one can derive new ones by applying the substitutions repeatedly, and by combining these linearly in a suitable way one can even gain a whole family of pairs of substitutions \(U\), \(V\). This family does not, it is true, contain in general \NFolio{F48}{9}all pairs of substitutions that change \(A\) into itself. But one always finds in it a finite number of substitutions \(U\), \(V\) for which \(X = PU\), \(Y = VQ\) become cogredient.

The coefficients of the substitutions \(P\), \(Q\) can be found by rational operations alone from the coefficients of the equivalent forms or pencils of forms \(A\) and \(B\) (cf. my paper \emph{\Go{en-F16}{Theorie der linearen Formen mit ganzen Coefficienten},} \textsc{Crelle}'s Journ. vol. 86, introduction and \Go{en-F16-s13}{§ 13}). To determine the substitution \(R\) from \(P\) and \(Q\), on the other hand, a number of algebraic equations must be solved, as lies in the nature of the matter. A particular advantage of the method developed here for finding cogredient transformations of a form into an equivalent one is that these unavoidable irrational operations need not be carried out until the very end of the whole calculation.

For the detailed investigations that \textsc{Kronecker} made, \emph{Über die congruenten Transformationen der bilinearen Formen} \textup{[On the Congruent Transformations of Bilinear Forms]}, Sitzungsber. 1874, and on the \emph{Algebraische Reduction der Schaaren quadratischer Formen} \textup{[Algebraic Reduction of Pencils of Quadratic Forms]}, Sitzungsber. 1890 and 1891, the extremely simple consideration set out here is a complete substitute; and with its help one can also avoid, in the paper of \textsc{Weierstrass}, the subtle considerations that an exact treatment of the case of symmetric bilinear forms (or, what comes to the same thing, of quadratic forms) requires (cf. my paper \emph{\Go{en-F41}{Über die Elementartheiler der Determinanten}}, Sitzungsber. 1894).

\Head{\SecMark{F48-s1}{§ 1}§ 1.}
Let \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) be the distinct values for which the function
\[\psi(x) = K(x-a)^\alpha (x-b)^\beta (x-c)^\gamma \cdots\]
of degree \(m = \alpha + \beta + \gamma + \cdots\) vanishes, and let \(F(x),\penalty300  G(x),\penalty300  H(x) \cdots\) be arbitrarily given polynomials. If \(F(x) : \psi(x)\) is then expanded in ascending powers of \(x-a\), let
\[\frac{A_0}{(x-a)^\alpha} + \frac{A_1}{(x-a)^{\alpha-1}} + \cdots + \frac{A_{\alpha-1}}{x-a} = \frac{A_0 + A_1(x-a) + \cdots + A_{\alpha-1}(x-a)^{\alpha-1}}{(x-a)^\alpha} = \frac{A(x)}{(x-a)^\alpha}\]
be the sum of the terms with negative exponents. Let \(\frac{B(x)}{(x-b)^\beta}\) have the same meaning for the expansion of \(\frac{G(x)}{\psi(x)}\) in powers of \(x-b\), and so on. Then
\[\chi(x) = A(x)\frac{\psi(x)}{(x-a)^\alpha} + B(x)\frac{\psi(x)}{(x-b)^\beta} + C(x)\frac{\psi(x)}{(x-c)^\gamma} + \cdots\]
is a polynomial of degree \((m-1)\) in \(x\) with the following \NFolio{F48}{10}properties: If it is expanded in powers of \(x-a\), then \((x-a)^0,\penalty300  (x-a)^1,\penalty300  \cdots (x-a)^{\alpha-1}\) have the same coefficients as in the expansion of \(F(x)\), and so on; or in other words,
\[\begin{aligned} &\chi(a) = F(a), \quad \chi'(a) = F'(a), \cdots \quad \chi^{(\alpha-1)}(a) = F^{(\alpha-1)}(a), \\ &\chi(b) = G(b), \quad \chi'(b) = G'(b), \cdots \quad \chi^{(\beta-1)}(b) = G^{(\beta-1)}(b), \cdots. \end{aligned}\]
If the polynomial \(\vartheta(x)\) of degree \((m-1)\) satisfies the same conditions, then \(\vartheta(x) - \chi(x)\) is divisible by \(\psi(x)\) and only of degree \((m-1)\), and so is identically zero.

For example, if none of the values \(a,\penalty300  b,\penalty300  c \cdots\) is zero, then a polynomial \(\chi(x)\) of degree \((m-1)\) can be determined so that \(\left(\chi(x)\right)^2 - x\) becomes divisible by \(\psi(x)\). Namely, after choosing the sign of \(\sqrt{a}\) \((\sqrt{b},\penalty300  \sqrt{c},\penalty300  \cdots)\) arbitrarily, expand \(\sqrt{x}\) in ascending powers of \(x-a\) \((x-b,\penalty300  x-c,\penalty300  \cdots)\) in a series that begins with \(\sqrt{a}\) \((\sqrt{b},\penalty300  \sqrt{c},\penalty300  \cdots)\), and denote by \(F(x)\) \(\left(G(x),\penalty300  H(x),\penalty300  \cdots\right)\) the sum of the first \(\alpha\) \((\beta,\penalty300  \gamma,\penalty300  \cdots)\) terms of the series. If \(\chi(x)\) is then the function determined above, the expansion of \(\chi(x) - \sqrt{x}\) in powers of \(x-a\) \((x-b,\penalty300  x-c,\penalty300  \cdots)\) begins with \((x-a)^\alpha\) \(\left((x-b)^\beta, (x-c)^\gamma \cdots\right)\), and consequently \(\chi(x)^2 - x\) is divisible by \(\psi(x)\). The same procedure can also be applied when \(a = 0\) and at the same time \(\alpha = 1\), but not when in that case \(\alpha > 1\), because \(\left(\chi(x)\right)^2 - x\) can vanish at \(x = 0\) to at most the first order.

I now make use of the notation and the theorems that I developed in my paper \emph{\Go{en-F12}{Über lineare Substitutionen und bilineare Formen},} \textsc{Crelle}'s Journ. vol. 84. Let \(U\) be a form of nonvanishing determinant, and let \(\psi(U) = 0\) be the equation of lowest degree that \(U\) satisfies, so that \(\psi(0)\) is different from zero. If \(\chi(x)^2 - x\) is then divisible by \(\psi(x)\), we have
\[\left(\chi(U)\right)^2 = U.\]
Any one of the polynomials in \(U\) found in this way (by a definite choice of the roots \(\sqrt{a},\penalty300  \sqrt{b},\penalty300  \sqrt{c},\penalty300  \cdots\)) I denote by
\[\chi(U) = U^{\frac{1}{2}} = \sqrt{U}.\]

Since the determinant of \(V^2\) is equal to \(|V^2| = |V|^2\), the determinant too is
\[|U^{\frac{1}{2}}| = \pm |U|^{\frac{1}{2}},\]
and so different from zero. The conjugate form of \(\chi(U)^2 = U\) is \(\chi(U')^2 = U'\). Among the various expressions for \(\sqrt{U'}\) there is therefore one that satisfies the condition
\[\sqrt{(U')} = (\sqrt{U})',\]
and among the various expressions for \((\sqrt{U})'\) one that is equal to \(\sqrt{(U')}\). In the same sense we have \NFolio{F48}{11}the equation
\[\sqrt{(U^{-1})} = (\sqrt{U})^{-1} = U^{-\frac{1}{2}}.\]
For if \(V^2 = U\), then \((V^{-1})^2 = U^{-1}\). Since the determinant of \(U\) does not vanish, both \(U^{-1}\) and \(U^{-\frac{1}{2}}\) can be represented as polynomials in \(U\).

In a similar way one can define every algebraic or transcendental function of \(U\) that behaves regularly in the neighborhood of the points \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\). One can also explain \(f(U)\) more briefly as the residue of \((xE - U)^{-1} f(x)\) with respect to all roots of the characteristic equation of \(U\). This is how \textsc{Stickelberger}, in his academic inaugural paper “\emph{Zur Theorie der linearen Differentialgleichungen}” \textup{[On the Theory of Linear Differential Equations]} (Leipzig 1881), defined the general power \(U^x\) and used it in solving linear difference equations and differential equations. A less exact definition is given by \textsc{Sylvester}, \emph{Sur les puissances et les racines de substitutions linéaires} \textup{[On the Powers and Roots of Linear Substitutions]}, Compt. Rend. 1882, vol. 94, p. 55. Just as in deriving \textsc{Taylor}'s series from \textsc{Cauchy}'s integral, the simplest way to the expansion of \(f(U)\) in a convergent series proceeding in powers of \(U\) or \(U - aE\) is to start from the definition above. In this shape the function \(e^U\) is defined and used by \textsc{Schur}, \emph{Zur Theorie der endlichen Transformationsgruppen} \textup{[On the Theory of Finite Transformation Groups]}, Math. Ann. vol. 38.

If \(A\) and \(B\) are two forms of nonvanishing determinant, and if we set
\[P = B(AB)^{-\frac{1}{2}},\]
then
\[PAP = B(AB)^{-\frac{1}{2}}(AB)(AB)^{-\frac{1}{2}} = B,\]
and so
\[PAP = B, \quad P^{-1}BP^{-1} = A.\]
Consequently we have the theorem:

\emph{If \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) and \(B = \sum b_{\alpha\beta} x'_\alpha y'_\beta\) are two arbitrary bilinear forms whose determinants are different from zero, then there are two substitutions of the form}\FA{q-F48-1-1}
\[x_\alpha = \sum\limits_{\beta} p_{\beta\alpha} x'_\beta, \quad y_\alpha = \sum\limits_{\beta} p_{\alpha\beta} y'_\beta \tag{1.}\]
\emph{that transform \(A\) into \(B\).}

On such substitutions I would like to add the following remark: The conditions for two pencils of bilinear forms to be transformable into one another by two substitutions of the form \Go{en-q-F48-1-1}{(1.)} do not all have the separated form, that certain invariants of the one are equal to the corresponding invariants of the other. Nor is it possible, when the conditions of equivalence \NFolio{F48}{12}are restricted in this way, to divide the pencils of forms into classes of equivalent pencils, because composing two substitutions of the form \Go{en-q-F48-1-1}{(1.)} does not again give two substitutions of the same form.

If \(\chi(U)\) is any function of the form \(U\), then
\[B^{-1}\chi(U)B = \chi(B^{-1}UB),\]
and therefore, if we set \(\chi(U) = U^{-\frac{1}{2}}\) and \(U = BA\),
\[B^{-1}(BA)^{-\frac{1}{2}}B = (AB)^{-\frac{1}{2}},\]
and so
\[P = B(AB)^{-\frac{1}{2}} = (BA)^{-\frac{1}{2}}B.\]

Hence, if the forms \(A\) and \(B\) are both symmetric or both alternating,
\[P' = \left(B(AB)^{-\frac{1}{2}}\right)' = (B'A')^{-\frac{1}{2}}B' = \pm(BA)^{-\frac{1}{2}}B = \pm P.\]

Accordingly, if \(A = \sum a_{\alpha\beta} x_\alpha x_\beta\) and \(B = \sum b_{\alpha\beta} x'_\alpha x'_\beta\) are two quadratic forms whose determinants do not vanish, so that
\[a_{\beta\alpha} = a_{\alpha\beta}, \quad b_{\beta\alpha} = b_{\alpha\beta},\]
then \(A\) can be transformed into \(B\) by a substitution
\[x_\alpha = \sum\limits_{\beta} p_{\alpha\beta} x'_\beta\]
whose coefficients
\[p_{\beta\alpha} = p_{\alpha\beta}\]
form a symmetric system.\Fn{If \(A\) and \(B\) are two symmetric forms, the equation \(P'AP = B\) is also satisfied by the substitution
\[P = A^{-\frac{1}{2}}B^{\frac{1}{2}}, \quad P' = B^{\frac{1}{2}}A^{-\frac{1}{2}},\]
which, however, does not in general fulfill the condition \(P' = P\). Cf. \textsc{Henry Taber}, \emph{On the Linear Transformations between Two Quadrics, Proceedings of the London Math. Soc.}, vol. XXIV, p. 305. My paper on linear substitutions mentioned above seems to have remained unknown to Mr. \textsc{Taber}, to judge by his remarks on p. 296, which have been completely settled by the investigations in that paper, and also by his paper \emph{On Orthogonal Substitutions that can be expressed as a Function of a Single Alternate Linear Substitution}, American Journ. vol. 16.} And if \(A = \sum a_{\alpha\beta} x_\alpha y_\beta\) and \(B = \sum b_{\alpha\beta} x'_\alpha y'_\beta\) are two alternating bilinear forms whose determinants do not vanish, so that
\[a_{\beta\alpha} = -a_{\alpha\beta}, \quad b_{\beta\alpha} = -b_{\alpha\beta},\]
then \(A\) can be transformed into \(B\) by cogredient substitutions
\[x_\alpha = \sum\limits_{\beta} q_{\alpha\beta} x'_\beta, \quad y_\alpha = \sum\limits_{\beta} q_{\alpha\beta} y'_\beta\]
\NFolio{F48}{13}whose coefficients
\[q_{\beta\alpha} = -q_{\alpha\beta}\]
form an alternating system, namely \(q_{\alpha\beta} = ip_{\alpha\beta}\). If, more generally, \(a_{\beta\alpha}\) and \(a_{\alpha\beta}\), \(b_{\beta\alpha}\) and \(b_{\alpha\beta}\), \(y_\alpha\) and \(x_\alpha\), \(y'_\alpha\) and \(x'_\alpha\) are complex conjugate quantities, then the bilinear form \(A\) can be transformed into \(B\)\Rem{10} by two substitutions \Go{en-q-F48-1-1}{(1.)} in which \(p_{\beta\alpha}\) and \(p_{\alpha\beta}\) are complex conjugate quantities.

\Head{\SecMark{F48-s2}{§ 2}§ 2.}
Let \(A\) be a bilinear form in \(n\) pairs of variables, let \(P\) and \(Q\) be two substitutions of nonvanishing determinant, and let
\[PAQ = B\]
be a form equivalent to \(A\). If \(A\) and \(B\) are both symmetric or both alternating, then passing to the conjugate forms gives
\[Q'AP' = B\]
and therefore
\[PAQ = Q'AP', \quad (Q'^{-1}P)A = A(P'Q^{-1}),\]
or, if we set \(Q'^{-1}P = U\) and so \(P'Q^{-1} = U'\),
\[UA = AU'.\]
Hence \(U^2A = UAU' = AU'^2\), and in general \(U^kA = AU'^k\); so also, if \(\chi(U)\) is an arbitrary polynomial in \(U\),
\[\chi(U)A = A\chi(U'),\]
and if the determinant of \(\chi(U)\) does not vanish,
\[\chi(U)^{-1}A\chi(U') = A, \quad P\chi(U)^{-1}A\chi(U')Q = B,\]
so that, if we set
\[P\chi(U)^{-1} = S, \quad \chi(U')Q = R,\]
we have \(SAR = B\). Now if these substitutions are to be cogredient, we must have \(S = R'\), that is,
\[P\chi(U)^{-1} = Q'\chi(U), \quad U = Q'^{-1}P = \chi(U)^2, \quad \chi(U) = U^{\frac{1}{2}},\]
and conversely, if
\[R = (P'Q^{-1})^{\frac{1}{2}}Q,\]
then also
\[R'AR = B.\]

If \(A_1,\penalty300  A_2,\penalty300  A_3,\penalty300  \cdots\) are several symmetric or alternating forms such that the forms \(PA_1Q,\penalty300  PA_2Q,\penalty300  PA_3Q \cdots\) are likewise symmetric or alternating, respectively, then, since \(R\) depends only on \(P\) and \(Q\), but not on \(A\) and \(B\),
\[\Shrink{0.961}{PA_1Q = R'A_1R, \quad PA_2Q = R'A_2R, \cdots,}\]
\NFolio{F48}{14}and so also
\[P(u_1 A_1 + u_2 A_2 + u_3 A_3 + \cdots) Q = R'(u_1 A_1 + u_2 A_2 + u_3 A_3 + \cdots) R.\]

For example, let \(A\) and \(B\) be two bilinear forms, \(A'\) and \(B'\) the conjugate forms, and let the pencils of forms \(uA + vA'\) and \(uB + vB'\) be equivalent, so that
\[P(uA + vA') Q = uB + vB'.\]

If we set
\[u + v = u_1, \quad u - v = u_2, \quad A + A' = A_1, \quad A - A' = A_2, \quad B + B' = B_1, \quad B - B' = B_2,\]
then also
\[P(u_1 A_1 + u_2 A_2) Q = u_1 B_1 + u_2 B_2.\]

Now since the forms \(A_1\) and \(B_1\) are symmetric, and \(A_2\) and \(B_2\) alternating, a substitution \(R\) can be determined so that
\[R'(u_1 A_1 + u_2 A_2) R = u_1 B_1 + u_2 B_2, \quad R'(uA + vA') R = uB + vB',\]
and so the equation
\[R'AR = B\]
holds, of which the equation \(R'A'R = B'\) is a consequence. In this way we arrive at the main result of the paper of \textsc{Kronecker} cited above (cf. also \textsc{Christoffel}, \emph{Theorie der bilinearen Formen} \textup{[Theory of Bilinear Forms]}, \textsc{Crelle}'s Journ. vol. 68):

\emph{For two bilinear forms \(A\) and \(B\) to be transformable into one another by \emph{cogredient} substitutions, it is necessary and sufficient that the pencils of forms \(uA + vA'\) and \(uB + vB'\) are equivalent.}

\Head{\SecMark{F48-s3}{§ 3}§ 3.}
The method just used can also be applied to \emph{orthogonal} forms. Let \(A\) and \(B\) be two orthogonal forms, so that
\[A' = A^{-1}, \quad B' = B^{-1},\]
and let \(P\) and \(Q\) be any two substitutions that transform \(A\) into \(B\),
\[PAQ = B.\]
Passing to the conjugate forms, we get
\[Q'A^{-1}P' = B^{-1}, \quad P'^{-1}AQ'^{-1} = B = PAQ,\]
and so
\[(P'P)A = A(QQ')^{-1}, \quad A^{-1}(P'P)A = (QQ')^{-1}.\]
Hence the substitutions
\[U = P'P, \quad V = (QQ')^{-1} = A^{-1}UA\]
are similar, and so satisfy the same equation \(\psi(U) = 0\) and \(\psi(V) = 0\). Furthermore
\[A^{-1}U^k A = V^k, \quad A^{-1}\chi(U)A = \chi(V),\]
\NFolio{F48}{15}and therefore, if the determinant of \(\chi(U)\) does not vanish,
\[\chi(U)^{-1}A\chi(V) = A, \quad P\chi(U)^{-1}A\chi(V)Q = B.\]
So if we set
\[P\chi(U)^{-1} = R, \quad \chi(V)Q = S,\]
then
\[RAS = B.\]
If \(R\) is an orthogonal form, then so is \(S = A^{-1}R^{-1}B\). For this it is required that \(R' = R^{-1}\), and so, because \(U' = U = P'P\), that
\[\chi(U)^{-1}P' = \chi(U)P^{-1}, \quad U = P'P = \chi(U)^2, \quad \chi(U) = U^{\frac{1}{2}}.\]
If \(A_1,\penalty300  A_2,\penalty300  A_3,\penalty300  \cdots\) are several orthogonal forms that are taken by the substitutions \(P, Q\) into forms \(B_1,\penalty300  B_2,\penalty300  B_3,\penalty300  \cdots\) that are again orthogonal, then, since \(R\) and \(S\) are independent of \(A\) and \(B\), two orthogonal substitutions \(R, S\) can be determined so that
\[R(u_1 A_1 + u_2 A_2 + u_3 A_3 + \cdots) S = u_1 B_1 + u_2 B_2 + u_3 B_3 + \cdots,\]
and so that \(R\) and \(S\) do not depend on the parameters \(u_1,\penalty300  u_2,\penalty300  u_3,\penalty300  \cdots\).

Let \(A\) and \(B\) be two \emph{similar} forms that are both symmetric, or both alternating, or both orthogonal. There is then a substitution \(P\) that satisfies the condition
\[P^{-1}AP = B.\]
Hence also
\[P^{-1}(A - rE)P = B - rE,\]
and so the pencils of forms \(A - rE\) and \(B - rE\) are equivalent. Now the form \(E\) is both symmetric and orthogonal. One can therefore apply the rules of this section or of the preceding one, and gets the result: If \(P\) is an \emph{arbitrary} substitution, then
\[R = (PP')^{-\frac{1}{2}}P = (PP')^{\frac{1}{2}}P'^{-1}\]
is always an orthogonal substitution (\textsc{Kelland} \emph{and} \textsc{Tait}, \emph{Quaternions, Chap. X.}). It satisfies the condition
\[R'AR = R^{-1}AR = B.\]
This gives the theorem that I derived in \textsc{Crelle}'s \emph{Journal} vol. 84, pp. 21 and 58:

\emph{If two symmetric or two alternating or two orthogonal forms are similar, then they are also congruent, and can be transformed into one another by an orthogonal substitution.}

The form \(U = PP' = PEP'\) is congruent to the form \(E\). So if the corresponding variables of the two series are set equal to each other, the symmetric bilinear form \(U\) passes into a quadratic form that is transformed by the substitution \(P'^{-1}\) into a sum of squares. When the coefficients of \(P\) are real, it is therefore a definite positive form, and consequently \NFolio{F48}{16}the roots \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) of the characteristic equation of \(U\) are all real positive quantities. Hence it follows from the rule for forming \(\chi(U) = U^{\frac{1}{2}}\) that the coefficients of each of these forms are real as well, and therefore \(R\) is a real orthogonal substitution.

If \(U\) is any form of nonvanishing determinant, and if
\[\varphi(x) = (x-a)^{\varkappa}(x-b)^{\lambda}(x-c)^{\mu} \cdots = |xE - U|\]
is its characteristic determinant, then the characteristic function of \(\chi(U) = U^{\frac{1}{2}}\) is equal to
\[\bigl(x - \chi(a)\bigr)^{\varkappa}\bigl(x - \chi(b)\bigr)^{\lambda}\bigl(x - \chi(c)\bigr)^{\mu} \cdots = (x - \sqrt{a})^{\varkappa}(x - \sqrt{b})^{\lambda}(x - \sqrt{c})^{\mu} \cdots,\]
and consequently the determinant of this form is
\[\left|\sqrt{U}\right| = \sqrt{a}^{\varkappa} \sqrt{b}^{\lambda} \sqrt{c}^{\mu} \cdots.\]
By a suitable choice of \(\sqrt{a},\penalty300  \sqrt{b},\penalty300  \sqrt{c},\penalty300  \cdots\), that is, by a suitable determination of \(\sqrt{U}\), one can therefore make the determinant of \(\sqrt{U}\) equal to the one or to the other of the two values of \(\sqrt{|U|}\), except when the exponents \(\varkappa,\penalty300  \lambda,\penalty300  \mu,\penalty300  \cdots\) are all even, that is, when \(\varphi(x)\) is a square. In this case
\[\left|\sqrt{U}\right| = a^{\frac{\varkappa}{2}} b^{\frac{\lambda}{2}} c^{\frac{\mu}{2}} \cdots\]
is uniquely determined. If
\[\sqrt{\varphi(x)} = (x-a)^{\frac{\varkappa}{2}}(x-b)^{\frac{\lambda}{2}}(x-c)^{\frac{\mu}{2}} \cdots = \vartheta(x),\]
then
\[\left|\sqrt{U}\right| = (-1)^{\frac{n}{2}} \vartheta(0).\]
If \(\varphi(x)\) is not decomposed into linear factors, the coefficients of the polynomial \(\vartheta(x)\) can be found from the coefficients of \(\varphi(x)\) by rational operations, and this function is uniquely determined by the condition that the coefficient of the highest power of \(x\) in it is to be equal to \(+1\).

By a suitable choice of \((PP')^{\frac{1}{2}}\) one can therefore make \(R\) a proper or an improper orthogonal substitution, except when the characteristic function of \(PP'\) is a square. In this case the sign of the determinant of the substitution \(R\) is independent of the choice of that square root.

\UnitStart{F49}{1}{1896b. Commuting Matrices}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1896, pp.~601–614}
\NFolio{F49}{601}\ChapTitle{On Commuting Matrices}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
In 1884 \textsc{Weierstrass} published a paper in the Göttinger Nachrichten, \emph{Zur Theorie der aus \(n\) Haupteinheiten gebildeten complexen Grössen} \textup{[On the Theory of Complex Quantities Formed from \(n\) Principal Units]}, whose results he had already presented in his lectures in 1861; and in 1885, in the same place and under the same title, \textsc{Dedekind} set out his own investigations of this subject, part of which he had already communicated in 1871 in the second edition of \textsc{Dirichlet}'s lectures on number theory. If we leave aside the philosophical dress of those developments, the pivot on which they turn is an algebraic theorem that, as \textsc{Dedekind} too (p. 157, (90)) particularly stresses, contains all the other results in itself. This theorem, however, holds more widely, that is, under weaker hypotheses, than it is proved in those papers, and in purely algebraic form it can be stated as follows:

I. \emph{If \(a_{\alpha\beta\gamma}\) \((\alpha,\penalty300  \beta = 1,\penalty300  2,\penalty300  \cdots n; \gamma = 1,\penalty300  2,\penalty300  \cdots m)\) are any \(mn^2\) quantities that satisfy the conditions}
\[\sum\limits_{\lambda} a_{\alpha\lambda\gamma}\, a_{\lambda\beta\delta} = \sum\limits_{\lambda} a_{\alpha\lambda\delta}\, a_{\lambda\beta\gamma},\]
\emph{and if one sets}
\[a_{\alpha\beta} = \sum\limits_{\gamma} a_{\alpha\beta\gamma}\, x_{\gamma}\]
\emph{then the determinant \(|a_{\alpha\beta}|\) of order \(n\) is a product of \(n\) linear functions of the \(m\) independent variables \(x_1,\penalty300  x_2,\penalty300  \cdots x_m\).}

This theorem can be generalized somewhat further. \textsc{Study} already pointed out, in his paper \emph{Über Systeme von complexen Zahlen} \textup{[On Systems of Complex Numbers]} (Göttinger Nachrichten, 1889), that many of the results derived in this connection differ from known theorems of the theory of linear transformations only in the way they are expressed. I will therefore use here the symbolic notation for the composition of matrices (forms) that I explained in my paper (cited in what follows as L.) \emph{\Go{en-F12}{Über lineare Substitutionen und bilineare Formen}} (\textsc{Crelle}'s Journal, vol. 84). With its help the theorem can then be formulated like this:

\NFolio{F49}{602}II. \emph{If \(f(x,\penalty300  y,\penalty300  z,\penalty300  \cdots)\) is an arbitrary function of the \(m\) variables \(x,\penalty300  y,\penalty300  z,\penalty300  \cdots\), if \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) are \(m\) forms, any two of which commute, and if \(a_1,\penalty300  a_2,\penalty300  a_3,\penalty300  \cdots\) (respectively \(b_1,\penalty300  b_2,\penalty300  b_3 \cdots; c_1,\penalty300  c_2,\penalty300  c_3,\penalty300  \cdots\)) are the roots of the characteristic equation of \(A\) (respectively \(B,\penalty300  C,\penalty300  \cdots\)), then these roots can be assigned to one another, and in fact independently of the choice of \(f\), in such a way that the determinant of the form \(f(A,\penalty300  B,\penalty300  C,\penalty300  \cdots)\) becomes equal to the product}
\[f(a_1, b_1, c_1, \cdots)\, f(a_2, b_2, c_2, \cdots)\, f(a_3, b_3, c_3, \cdots) \cdots.\]

If this theorem is applied to the function \(r - f(x,\penalty300  y,\penalty300  z,\penalty300  \cdots)\), where \(r\) is an indeterminate coefficient, one sees that it is identical with the (apparently) more general theorem:

III. \emph{The quantities \(f(a_1,\penalty300  b_1,\penalty300  c_1,\penalty300  \cdots),\penalty300  f(a_2,\penalty300  b_2,\penalty300  c_2,\penalty300  \cdots),\penalty300  f(a_3,\penalty300  b_3,\penalty300  c_3,\penalty300  \cdots),\penalty300  \cdots\) are the roots of the characteristic equation of the form \(f(A,\penalty300  B,\penalty300  C,\penalty300  \cdots)\).}

Since the assignment of the roots is the same for every function \(f\), the theorem contains in itself the means of defining it. Namely, if \(x,\penalty300  y,\penalty300  z,\penalty300  \cdots\) are independent variables (indeterminate coefficients), and if we apply the theorem to the form \(Ax + By + Cz + \cdots\), we see that
\[a_1 x + b_1 y + c_1 z + \cdots, \; a_2 x + b_2 y + c_2 z + \cdots, \; a_3 x + b_3 y + c_3 z + \cdots, \cdots\]
are the roots of its characteristic equation, and this determines the assignment we are looking for. This theorem is a generalization of the theorem developed in L. \Go{en-F12-s3}{§ 3}, III:

IV. \emph{If \(r_1,\penalty300  r_2,\penalty300  \cdots r_n\) are the roots of the characteristic equation of the form \(A\), then \(f(r_1),\penalty300  f(r_2),\penalty300  \cdots f(r_n)\) are the roots of the characteristic equation of the form \(f(A)\).}

If this theorem, which is easy to prove, is assumed as known, then to arrive at the general Theorem III one need only prove the following special case of it:

V. \emph{If \(A\) and \(B\) are two forms that commute with each other, and if \(x\) and \(y\) are two variables, then the roots of the characteristic equation of the form \(Ax + By\) are integral linear functions of \(x\) and \(y\).}

For if we take this theorem as proved, the determinant of the form \(Er + Ax + By\) is equal to \((r + a_1 x + b_1 y)\,(r + a_2 x + b_2 y) \cdots\). Setting \(x = 1\) and \(y = 0\), one sees that \(a_1,\penalty300  a_2,\penalty300  \cdots\) are the roots of the characteristic equation of \(A\), or, as I will say for short, the roots of \(A\), and likewise that \(b_1,\penalty300  b_2,\penalty300  \cdots\) have the same meaning for \(B\). Now if the form \(C\) commutes with \(A\) and \(B\), then \(C\) also commutes with \(Ax + By\). Hence the roots \(a_1 x + b_1 y,\penalty300  a_2 x + b_2 y,\penalty300  \cdots\) of \(Ax + By\) can be assigned to the roots \(c_1,\penalty300  c_2,\penalty300  \cdots\) of \(C\) in such a way that the roots of \((Ax + By) + Cz\) become equal to \((a_1 x + b_1 y) + c_1 z,\penalty300  (a_2 x + b_2 y) + c_2 z,\penalty300  \cdots\). In the same way one sees \NFolio{F49}{603}that the analogous theorem holds for a system of arbitrarily many forms, any two of which commute with each other. But by the theorem L. \Go{en-F12-s1}{§ 1}, II the system keeps this property when arbitrary functions of \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) are added to its forms. If we first add \(A^2\), and if \(h_1, h_2 \cdots\) are the roots of \(A^2\) in suitable order, then \(a_\nu x + b_\nu y + c_\nu z + \cdots + h_\nu u\) \((\nu = 1, 2 \cdots n)\) are the roots of \(Ax + By + Cz \cdots + A^2 u\). Setting \(y = z = \cdots = 0\), we see that \(a_\nu x + h_\nu u\) are the roots of \(Ax + A^2 u\), and since by Theorem IV these are equal to \(a_\nu x + a_\nu^2 u\), we must have \(h_\nu = a_\nu^2\). In the same way the roots of the form \(Ax + By + Cz + \cdots + A^2 u + B^2 v + ABw\) are equal to \(a_\nu x + b_\nu y + c_\nu z + \cdots + a_\nu^2 u + b_\nu^2 v + h_\nu w\), where \(h_1,\penalty300  h_2,\penalty300  \cdots h_n\) are the roots of the form \(AB = BA\) in suitable order. On the other hand, the roots of the form \(pA + qB\) are equal to \(pa_\nu + qb_\nu\), and hence the roots of the form \(Ax + By + Cz + \cdots + (pA + qB)^2\) are equal to \(a_\nu x + b_\nu y + c_\nu z + \cdots + (pa_\nu + qb_\nu)^2\). Comparing these two results shows that \(h_\nu = a_\nu b_\nu\). So if, by decomposing the determinant of \(Ax + By\) into its linear factors, one finds that the roots \(b_1,\penalty300  b_2,\penalty300  \cdots b_n\) of \(B\), in this order, correspond to the roots \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) of \(A\), then \(a_1 b_1, a_2 b_2 \cdots a_n b_n\) are the roots of \(AB\) in the corresponding order (cf. L. \Go{en-F12-s7}{§ 7}, XII). Hence the roots of \((AB)\,C\), correspondingly ordered, are equal to \((a_1 b_1)\,c_1,\penalty300  (a_2 b_2)\,c_2,\penalty300  \cdots (a_n b_n)\,c_n\). This gives Theorem III for a product of arbitrarily many forms, and further for an arbitrary linear combination of such products, that is, for an arbitrary function of \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\).

On the strength of these simple remarks, then, all that is left for us to do is to prove Theorem V. In doing so I will presuppose as little as possible of the contents of the paper L., and at the same time take the opportunity to derive in a simpler way some of the theorems that I found there with the help of an infinite series.

I already knew the theorems on commuting forms stated above at the time when I wrote the paper L., as one easily sees from some hints given in it. I put together a part of my results on commuting forms in L. \Go{en-F12-s7}{§ 7}, Theorems XII to XV. These were proved by Voss (\emph{Über die mit einer bilinearen Form vertauschbaren bilinearen Formen} \textup{[On the Bilinear Forms That Commute with a Bilinear Form]}, Sitzungsber. d. math.-phys. Classe der Akad. zu München, vol. XIX, p. 283) with the help of the normal form of \textsc{Weierstrass}. If I have not come back to these results until now, the reason is this: If the forms \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) are all functions of one and the same form \(R\), then any two of them commute. For this case the theorems stated all follow from Theorem IV. They would therefore \NFolio{F49}{604}be trivial in content if the following theorem held: If any two of the forms \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) commute, then they can all be represented as functions of one and the same form \(R\). This theorem would be an analogue of a well-known theorem of \textsc{Abel} from the theory of algebraic equations. But whereas in the algebraic theorem one can choose for \(R\) a function of \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\), this is not the case here, as the simplest example shows. For if
\[A = \left\{\begin{array}{ccc} 0 & 1 & 0 \\ 0 & 0 & 0 \\ 0 & 0 & 0 \end{array}\right\}, \qquad B = \left\{\begin{array}{ccc} 0 & 0 & 1 \\ 0 & 0 & 0 \\ 0 & 0 & 0 \end{array}\right\},\]
then \(A^2 = B^2 = AB = BA = 0\). So every function of \(A\) and \(B\) is of the form \(F = aA + bB + cE\), and every function of \(F\) of the form \(pE + qF\).

But whether that theorem of the theory of forms is correct or not without this addition, I have not yet been able to decide. Connected with this is another question in the theory of commuting matrices that has not been solved so far, namely the question of the nature of a system of \(m\) linearly independent matrices (of degree \(n\)), any two of which commute, and of the greatest value that \(m\) can have.

\Head{\SecMark{F49-s1}{§ 1}§ 1.}
If the determinant \(a = |A|\) of the form \(A\) is different from zero, then there is an \emph{inverse} form \(A^{-1}\), which is uniquely determined by each of the two conditions
\[A A^{-1} = A^{-1} A = E.\tag{1.}\]
If it is multiplied by the determinant \(a\), then \(aA^{-1}\) is called the \emph{adjoint} form, and is to be denoted by \(\bar{A}\). It consists of the elements \(b_{\alpha\beta}\), where \(b_{\alpha\beta}\) is the minor in the determinant \(|A|\) that corresponds to the element \(a_{\beta\alpha}\), and so is a \emph{polynomial} in the elements of \(A\); it can therefore also be formed when \(a = 0\). It satisfies the equations
\[A \bar{A} = \bar{A} A = aE. \tag{2.}\]

The determinant\FA{q-F49-1-3}
\[|rE - A| = \varphi(r)\tag{3.}\]
is called the characteristic function, the equation \(\varphi(r) = 0\) the characteristic equation of \(A\). The adjoint form of \(rE - A\) \NFolio{F49}{605}is a form \(F\) whose elements are polynomials of degree \((n-1)\) in \(r\), and which may therefore also be denoted by \(F(r)\). Then\FA{q-F49-1-4}
\[(rE-A)F(r)=F(r)(rE-A)\tag{4.}\]
and\FA{q-F49-1-5}
\[(rE-A)F(r)=\varphi(r)\,E. \tag{5.}\]

If
\[F(r)=F_0+F_1r+F_2r^2+\cdots\]
is expanded in powers of \(r\), it follows from \Go{en-q-F49-1-4}{(4.)} that each of the forms \(F_0,\penalty300  F_1,\penalty300  F_2,\penalty300  \cdots\) commutes with \(A\). If
\[\varphi(r)=a_0+a_1r+a_2r^2+\cdots+a_nr^n,\]
then \Go{en-q-F49-1-5}{(5.)} gives the equations
\[\begin{array}{rrcr} -AF_0 & & = & a_0E, \\ -AF_1 & +F_0 & = & a_1E, \\ -AF_2 & +F_1 & = & a_2E, \\ \dots & \dots & \dots & \dots \\ -AF_{n-1} & +F_{n-2} & = & a_{n-1}E, \\ & F_{n-1} & = & a_nE. \end{array}\]

Now if \(B\) is another form, multiply these equations on the right by \(B^0,\penalty300  B^1,\penalty300  \cdots B^n\) and add them. If we set
\[F(B)=F_0+F_1B+\cdots+F_{n-1}B^{n-1},\]
we get
\[-AF(B)+F(B)B=\varphi(B). \tag{6.}\]

Since one has to watch the position of \(B\) with particular care when forming \(F(B)\), this result can be used to advantage only when \(B\) commutes with each of the forms \(F_0,\penalty300  F_1,\penalty300  F_2,\penalty300  \cdots\). Then
\[(B-A)F(B)=\varphi(B), \tag{7.}\]
that is, equation \Go{en-q-F49-1-5}{(5.)} turns again into a correct equation when the indeterminate \(r\) in it is replaced by any form \(B\) that commutes with \(A\) and \(F(r)\), a principle of which I made ample use in the paper L. If we set \(B=A\), we get the equation\FA{q-F49-1-8}
\[\varphi(A)=0. \tag{8.}\]

This fundamental theorem of the theory of forms was found by \textsc{Cayley} and, I believe, first published in \emph{A Memoir on the Theory of Matrices}, Phil. Trans. vol. 148, but without a general proof. In the shape given above it was proved by \textsc{Pasch}, \NFolio{F49}{606}\emph{Über bilineare Formen und deren geometrische Anwendung} \textup{[On Bilinear Forms and Their Geometric Application]}, Math. Ann. vol. 38, p. 48. Now by the same route one can also arrive at the second fundamental theorem of the theory:

VI. \emph{If \(\vartheta(r)\) is the greatest common divisor of all minors of order \((n-1)\) of the form \(rE-A\), and if \(\frac{\varphi(r)}{\vartheta(r)}=\psi(r)\), then}\FA{q-F49-1-9}
\[\psi(A)=0\tag{9.}\]
\emph{is the equation of lowest degree that the form \(A\) satisfies, and if \(\chi(A)=0\) is any other equation that \(A\) satisfies, then \(\chi(r)\) is divisible by \(\psi(r)\).}

The equation
\[\frac{\varphi(r)-\varphi(s)}{r-s}=F(r,s)=F(s,r)\]
defines a \emph{polynomial} \(F\) in the two variables \(r\) and \(s\). From the equation
\[\varphi(r)-\varphi(s)=(r-s)\,F(s,r),\]
it follows that
\[\varphi(r)E-\varphi(A)=(rE-A)F(A,r),\]
and therefore, by \Go{en-q-F49-1-8}{(8.)},\FA{q-F49-1-10}
\[(rE-A)F(A,r)=\varphi(r)E\tag{10.}\]
and
\[(rE-A)^{-1}=\frac{F(A,r)}{\varphi(r)}. \tag{11.}\]

The adjoint form of \(rE-A\) is accordingly equal to \(F(A,r)\), and so is a polynomial in \(A\) whose elements are polynomials in \(r\). Consequently \(F_0,\penalty300  F_1,\penalty300  F_2,\penalty300  \cdots\) too are polynomials in \(A\), and for \(B\) to commute with each of these forms it is enough that \(B\) commutes with \(A\). Under this condition, then, we have the equation
\[(B-A)F(A,B)=\varphi(B). \tag{7*.}\]

The elements of the form \(F(A,r)\) are the minors of order \((n-1)\) of \(rE-A\), and so are all divisible by \(\vartheta(r)\). If the determinant \Go{en-q-F49-1-3}{(3.)} is expanded by the elements of a row, one sees that \(\varphi(r)\) too is divisible by \(\vartheta(r)\). Accordingly the elements of the form
\[\frac{F(A,r)}{\vartheta(r)}=G(A,r),\]
which is a polynomial in \(A\), are \emph{polynomials} in \(r\), and by \Go{en-q-F49-1-10}{(10.)} we have
\[(rE-A)\,G(A,r)=\psi(r)E.\]
\NFolio{F49}{607}By the principle developed in detail above, one gets a correct equation from this when any form \(B\) that commutes with \(A\) is put for \(r\). If \(B=A\), the result is equation \Go{en-q-F49-1-9}{(9.)}.

On the other hand, let \(\chi(r)\) be any polynomial in \(r\) such that \(\chi(A)=0\). If we then set
\[\frac{\chi(r)-\chi(s)}{r-s}=H(r,s)=H(s,r),\]
we have
\[\chi(r)E-\chi(A)=(rE-A)H(A,r),\]
so
\[(rE-A)H(A,r)=\chi(r)E,\]
and therefore
\[\chi(r)G(A,r)=\psi(r)H(A,r).\]
The form \(G(A,r)\) consists of \(n^2\) elements \(g_{\alpha\beta}(r)\), which are polynomials in \(r\) and by hypothesis have no divisor in common. The \(n^2\) elements \(h_{\alpha\beta}(r)\) of the form \(H(A,r)\) are likewise polynomials in \(r\). From the \(n^2\) equations
\[\chi(r)g_{\alpha\beta}(r)=\psi(r)h_{\alpha\beta}(r),\]
of which the last equation is the symbolic summary, it therefore follows that \(\chi(r)\) is divisible by \(\psi(r)\). Hence \(\psi(A)=0\) is the equation of lowest degree that \(A\) satisfies, and every other such equation has the shape \(\psi(A)g(A)=0\), where \(g(r)\) is a polynomial in \(r\). In particular, \(\varphi(r)\) is divisible by \(\psi(r)\). But by differentiating the determinant \Go{en-q-F49-1-3}{(3.)} with respect to \(r\), one sees that every root of the equation \(\varphi(r)=0\) also satisfies the equation \(\psi(r)=0\), and so that a power of \(\psi(r)\) is divisible by \(\varphi(r)\).

I stated Theorem VI for the first time in L. \Go{en-F12-s3}{§ 3}, and proved it with the help of the infinite series in which \((rE-A)^{-1}\) can be expanded. But I also pointed to the proof given here, in L. \Go{en-F12-s3}{§ 3} and especially in \Go{en-F12-s13}{§ 13}. This theorem, rich in consequences as it is, has so far received only little attention. The special case where \(\psi(r)\) is a divisor of \(r^m-1\), which I also singled out in L. \Go{en-F12-s3}{§ 3}, VIII, was proved by \textsc{Lipschitz} in the paper \emph{Beweis eines Satzes aus der Theorie der Substitutionen} \textup{[Proof of a Theorem from the Theory of Substitutions]}, Acta Math. vol. X, by considerations that agree in essence with those above, and so make no use of the decomposition of polynomials into linear factors. \textsc{Kronecker} too treated this theorem in detail in the paper \emph{Über die Composition der Systeme von \(n^2\) Grössen mit sich selbst} \textup{[On the Composition of Systems of \(n^2\) Quantities with Themselves]}, Sitzungsber. 1890. But it escaped these authors that I had proved that theorem as early as 1877, as a special case of the general Theorem VI. The English and American algebraists \NFolio{F49}{608}too, who have occupied themselves so much with the theory of matrices, have with few exceptions (\textsc{Young}, \textsc{Taber}) remained as unaware of my paper as of the great paper by \textsc{Laguerre}, \emph{Sur le calcul des systèmes linéaires} \textup{[On the Calculus of Linear Systems]}, Journ. de l'école polyt. tom. 25 cah. 42 p. 215. Another proof of Theorem VI, but a less simple one, is given by E. \textsc{Weyr}, \emph{Zur Theorie der bilinearen Formen} \textup{[On the Theory of Bilinear Forms]}, Monatshefte für Math. und Physik, vol. 1 p. 187.

\Head{\SecMark{F49-s2}{§ 2}§ 2.}
If a form \(A\) satisfies the equation \(A^k=0\), then \(\psi(r)\) is a divisor of \(r^k\), so \(\psi(r)=r^m\) is a power of \(r\), and therefore \(\varphi(r)=r^n\). Conversely, if all roots of the characteristic equation of \(A\) vanish, we must have \(A^n=0\). On such forms the following theorem holds, a special case of Theorem V, whose proof I repeat here from L. \Go{en-F12-s3}{§ 3}, VII:

VII. \emph{If the form \(B\) commutes with the form \(A\), a power of which vanishes, then the determinant of \(A+B\) is equal to that of \(B\).}

From the equation \(r^n=\varphi(r)=|rE-A|\) it follows, on setting \(r=-1\), that \(|A+E|=1\). If \(s\) is an indeterminate quantity, then \((B+sE)^{-1}\) also commutes with \(A\). If we set \((B+sE)^{-1}A=C\), then because of this commutativity \(C^n=(B+sE)^{-n}A^n=0\), and consequently also \(|C+E|=1\). But now \((B+sE)(C+E)=A+B+sE\), so also \(|B+sE|\cdot|C+E|=|A+B+sE|\), and therefore, on setting \(s=0\), \(|B|=|A+B|\).

The most essential advance that \textsc{Weierstrass} made in the theory of forms beyond \textsc{Cauchy} and \textsc{Jacobi} is that he taught us how to decompose still further even those forms of which a power vanishes, or more generally, whose characteristic equation has only one root, except when the lowest power that vanishes is the \(n\)\textsuperscript{th}. Theorem VII makes it possible to carry out the following development without applying this decomposition, and so without using the theory of elementary divisors.

\Head{\SecMark{F49-s3}{§ 3}§ 3.}
Let \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) be the distinct values for which the characteristic function
\[\varphi(r)=(r-a)^{\alpha}(r-b)^{\beta}(r-c)^{\gamma}\cdots\]
of the form \(A\) vanishes. Then, by a generalization of \textsc{Lagrange}'s interpolation formula, there is one quite definite polynomial \(f(r)\) of degree \((n-1)\) that is divisible by \((r-b)^{\beta}(r-c)^{\gamma}\cdots\) and for which \(f(r)-1\) is divisible by \((r-a)^{\alpha}\). If the functions \(g(r),\penalty300  h(r),\penalty300  \cdots\) \NFolio{F49}{609}correspond in the same way to the roots \(b,\penalty300  c,\penalty300  \cdots\), then\FA{q-F49-3-1}
\[f(r) + g(r) + h(r) + \cdots = 1, \tag{1.}\]
because the difference between the left and right sides is a polynomial of degree \((n-1)\) that is divisible by \((r-a)^{\alpha},\penalty300  (r-b)^{\beta},\penalty300  (r-c)^{\gamma},\penalty300  \cdots\), and so by the polynomial \(\varphi(r)\) of degree \(n\).

The function \(f(r)\) can also be defined as the coefficient of \((s-a)^{-1}\) in the expansion of\FA{q-F49-3-2}
\[\frac{\varphi(r) - \varphi(s)}{r-s} \, \frac{1}{\varphi(s)}\tag{2.}\]
in ascending powers of \(s-a\). For, to begin with, in the expansion of this function in descending powers of \(s\) the coefficient of \(s^{-1}\) is equal to 1. Since furthermore this function becomes infinite only for the values \(s = a,\penalty300  b,\penalty300  c,\penalty300  \cdots\), but not for \(s = r\), equation \Go{en-q-F49-3-1}{(1.)} follows from the residue theorem. Because the expression \Go{en-q-F49-3-2}{(2.)} is a polynomial in \(r\), its residues \(f(r),\penalty300  g(r),\penalty300  h(r),\penalty300  \cdots\) too are polynomials of degree at most \((n-1)\) in \(r\). The expansion of the second term of the difference
\[\frac{\varphi(r)}{(r-s)\varphi(s)} - \frac{1}{r-s}\]
in ascending powers of \(s-a\) contains no negative powers of \(s-a\); that of the first is
\[\varphi(r) \left( \frac{1}{r-a} + \frac{s-a}{(r-a)^2} + \frac{(s-a)^2}{(r-a)^3} + \cdots \right) \left( \frac{a_0}{(s-a)^{\alpha}} + \frac{a_1}{(s-a)^{\alpha-1}} + \cdots \right),\]
if the last series is the expansion of \(\frac{1}{\varphi(s)}\). Consequently \(f(r) = \frac{\varphi(r)\vartheta(r)}{(r-a)^{\alpha}}\), where \(\vartheta(r)\) is a polynomial of degree \((\alpha-1)\) in \(r\). Hence \(f(r)\) is divisible by \(\varphi(r)(r-a)^{-\alpha}\), likewise \(g(r)\) by \(\varphi(r)(r-b)^{-\beta}, \cdots\), and because each of the functions \(g(r),\penalty300  h(r),\penalty300  \cdots\) is divisible by \((r-a)^{\alpha}\), it follows from \Go{en-q-F49-3-1}{(1.)} that \(f(r)-1\) too is divisible by \((r-a)^{\alpha}\).

I will now change the notation and denote the \(n\) roots of \(\varphi(r)\) by \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\), the distinct ones among them by \(a_1,\penalty300  a_2,\penalty300  \cdots a_m\), and the polynomials of degree \((n-1)\) corresponding to these by \(\varphi_1(r),\penalty300  \varphi_2(r),\penalty300  \cdots \varphi_m(r)\). By equation \Go{en-q-F49-3-1}{(1.)} we then have
\[\sum \varphi_{\lambda}(r) = 1,\tag{3.}\]
and therefore\FA{q-F49-3-4}
\[\sum \varphi_{\lambda}(A) = E. \tag{4.}\]
Furthermore \(\varphi_{\lambda}(r)(\varphi_{\lambda}(r)-1)\) is divisible by \(\varphi(r)\), and if \(\varkappa\) and \(\lambda\) are different, so is \(\varphi_{\varkappa}(r)\varphi_{\lambda}(r)\). \NFolio{F49}{610}Consequently\FA{q-F49-3-5}
\[(\varphi_{\lambda}(A))^2 = \varphi_{\lambda}(A), \qquad \varphi_{\varkappa}(A)\varphi_{\lambda}(A) = 0. \tag{5.}\]
If, finally,\FA{q-F49-3-6}
\[\sum a_{\lambda}\varphi_{\lambda}(A) - A = A_0, \tag{6.}\]
then by Theorem IV the roots of the characteristic equation of \(A_0\) are all zero, and hence \(A_0^n = 0\). The properties of the forms \(\varphi_{\lambda}(A)\) expressed by equations \Go{en-q-F49-3-4}{(4.)} and \Go{en-q-F49-3-5}{(5.)} were also treated by \textsc{Study}, \emph{Recurrirende Reihen und bilineare Formen} \textup{[Recurrent Series and Bilinear Forms]}, Monatshefte für Math. und Physik, vol. II. I derived them by another route in my paper \emph{\Go{en-F15}{Über die schiefe Invariante einer bilinearen oder quadratischen Form}}, \textsc{Crelle's} Journ. vol. 86, \Go{en-F15-s6}{§ 6}.

If \(B\) is a form that commutes with \(A\), and if \(x_1,\penalty300  x_2,\penalty300  \cdots x_m\) and \(y\) are variables, then
\[\begin{aligned} &(x_1 E + y\varphi_1(A) B)(x_2 E + y\varphi_2(A) B) \cdots (x_m E + y\varphi_m(A) B) \\ &\qquad = x_1 x_2 \cdots x_m \left( E + \frac{y\varphi_1(A)B}{x_1} + \frac{y\varphi_2(A)B}{x_2} + \cdots + \frac{y\varphi_m(A)B}{x_m} \right). \end{aligned}\]

All other terms in the expansion of the product vanish; for example, \(\varphi_1(A)B\varphi_2(A)B = \varphi_1(A)\varphi_2(A)B^2 = 0\). If the form on the right-hand side is further multiplied by \(\sum x_{\lambda}\varphi_{\lambda}(A)\), then by \Go{en-q-F49-3-5}{(5.)} the result is
\[\sum x_{\lambda}\varphi_{\lambda}(A) + y(\varphi_1(A)B + \varphi_2(A)B + \cdots + \varphi_m(A)B).\]
Consequently, by \Go{en-q-F49-3-4}{(4.)},
\[(\sum x_{\lambda}\varphi_{\lambda}(A)) \prod (x_{\lambda}E + y\varphi_{\lambda}(A)B) = (yB + \sum x_{\lambda}\varphi_{\lambda}(A)) \prod (x_{\lambda}), \tag{7.}\]
and hence the determinants of these two forms are also equal to each other. The determinant of \(x_{\lambda}E + y\varphi_{\lambda}(A)B\) is the characteristic function (made homogeneous) of \(-\varphi_{\lambda}(A)B\), and so a homogeneous polynomial of degree \(n\) in \(x_{\lambda}\) and \(y\), in which the coefficient of \(x_{\lambda}^n\) is equal to 1. The determinant of \(\sum x_{\lambda}\varphi_{\lambda}(A)\) is, by Theorem IV, a product of \(n\) factors \(\sum\limits_{\lambda} x_{\lambda}\varphi_{\lambda}(a_{\varkappa})\). It does not vanish identically, because by \Go{en-q-F49-3-4}{(4.)} it has the value 1 for \(x_1 = x_2 = \cdots = x_m = 1\). Consequently the determinant of the form \(yB + \sum x_{\lambda}\varphi_{\lambda}(A)\) too is different from zero and a product of \(n\) linear functions of the variables \(x_1,\penalty300  x_2,\penalty300  \cdots x_m\) and \(y\). If we set \(x_{\lambda} = xa_{\lambda} - r\), then by \Go{en-q-F49-3-4}{(4.)} and \Go{en-q-F49-3-6}{(6.)}
\[\sum x_{\lambda}\varphi_{\lambda}(A) = x \sum a_{\lambda}\varphi_{\lambda}(A) - rE = xA - rE + xA_0.\]
But since \(A_0\) commutes with \(xA + yB - rE\), and \(A_0^n = 0\), the determinant of \(xA + yB - rE + xA_0\) is, by \Go{en-F49-s2}{§ 2}, equal to that of \(xA + yB - rE\). The latter is therefore a product of \(n\) linear functions of \(x, y\) and \(r\). This proves Theorem V, from which the more general Theorem III then follows.

\NFolio{F49}{611}\Head{\SecMark{F49-s4}{§ 4}§ 4.}
Let \(A_1,\penalty300  A_2,\penalty300  \cdots A_m\) be \(m\) forms, any two of which commute. If for \(\gamma = 1,\penalty300  2,\penalty300  \cdots m\)
\[a_{\alpha\beta\gamma} \qquad (\alpha, \beta = 1, 2, \cdots n)\]
are the elements of \(A_{\gamma}\), then it follows from \(A_{\gamma}A_{\delta} = A_{\delta}A_{\gamma}\) that\FA{q-F49-4-1}
\[\sum\limits_{\lambda} a_{\alpha\lambda\gamma} a_{\lambda\beta\delta} = \sum\limits_{\lambda} a_{\alpha\lambda\delta} a_{\lambda\beta\gamma}. \tag{1.}\]
Then, if \(x_1,\penalty300  x_2,\penalty300  \cdots x_m\) and \(r\) are variables,\FA{q-F49-4-2}
\[|\sum\limits_{\gamma} A_{\gamma}x_{\gamma} - rE| = \prod\limits_{\varkappa} (r_1^{(\varkappa)}x_1 + \cdots + r_m^{(\varkappa)}x_m - r), \tag{2.}\]
where \(r_{\gamma}^{(1)},\penalty300  r_{\gamma}^{(2)},\penalty300  \cdots r_{\gamma}^{(n)}\) are the roots of the characteristic equation of \(A_{\gamma}\). If
\[A = \sum\limits_{\gamma} A_{\gamma}x_{\gamma}, \qquad a_{\alpha\beta} = \sum\limits_{\gamma} a_{\alpha\beta\gamma}x_{\gamma},\]
then\FA{q-F49-4-3}
\[r^{(\varkappa)} = \sum\limits_{\gamma} r_{\gamma}^{(\varkappa)}x_{\gamma}\tag{3.}\]
are the roots of \(A\). Formula \Go{en-q-F49-4-2}{(2.)} assigns the roots of the forms \(A_1,\penalty300  A_2,\penalty300  \cdots A_m\) and \(A\) to one another in a definite way, and to have a convenient expression for this correspondence, I will call \(r_{\gamma}^{(\varkappa)}\) (respectively \(r^{(\varkappa)}\)) the \(\varkappa\)\textsuperscript{th} root of \(A_{\gamma}\) (respectively of \(A\)). If \(f(u_1,\penalty300  u_2,\penalty300  \cdots u_m)\) is then a function of \(u_1,\penalty300  u_2,\penalty300  \cdots u_m\), then \(f(r_1^{(\varkappa)},\penalty300  r_2^{(\varkappa)},\penalty300  \cdots r_m^{(\varkappa)})\) is the \(\varkappa\)\textsuperscript{th} root of the form \(f(A_1,\penalty300  A_2,\penalty300  \cdots A_m)\).

Comparing coefficients, we get from \Go{en-q-F49-4-2}{(2.)}
\[\sum\limits_{\varkappa} r^{(\varkappa)} = \sum\limits_{\alpha} a_{\alpha\alpha} = \sum\limits_{\alpha, \lambda} a_{\alpha\alpha\lambda}x_{\lambda}\]
and
\[\sideset{}{'}\sum\limits_{\varkappa, \lambda} r^{(\varkappa)}r^{(\lambda)} = \sideset{}{'}\sum\limits_{\alpha, \beta} (a_{\alpha\alpha}a_{\beta\beta} - a_{\alpha\beta}a_{\beta\alpha}) = \sideset{}{'}\sum\limits_{\alpha, \beta} (\sum\limits_{\varkappa} a_{\alpha\alpha\varkappa}x_{\varkappa})(\sum\limits_{\lambda} a_{\beta\beta\lambda}x_{\lambda}) - (\sum\limits_{\varkappa} a_{\alpha\beta\varkappa}x_{\varkappa})(\sum\limits_{\lambda} a_{\beta\alpha\lambda}x_{\lambda}),\]
and therefore
\[\sum\limits_{\varkappa} (r^{(\varkappa)})^2 = \sum\limits_{\alpha, \beta, \varkappa, \lambda} a_{\alpha\beta\varkappa} a_{\beta\alpha\lambda} x_{\varkappa} x_{\lambda}. \tag{4.}\]

So if we set
\[\sum\limits_{\alpha, \beta} a_{\alpha\beta\varkappa} a_{\beta\alpha\lambda} = c_{\varkappa\lambda} = c_{\lambda\varkappa} \tag{5.}\]
then
\[\sum\limits_{\varkappa} (r^{(\varkappa)})^2 = \sum\limits_{\alpha, \beta} c_{\alpha\beta} x_{\alpha} x_{\beta}, \tag{6.}\]
and so\FA{q-F49-4-7}
\[c_{\alpha\beta} = \sum\limits_{\varkappa} r_{\alpha}^{(\varkappa)} r_{\beta}^{(\varkappa)}. \tag{7.}\]

\NFolio{F49}{612}Now to the hypotheses \Go{en-q-F49-4-1}{(1.)}, the only ones made so far, I add the further assumption that \(m = n\), and that the quantities
\[a_{\alpha\beta\gamma} = a_{\alpha\gamma\beta}\tag{8.}\]
remain unchanged when the last two indices are interchanged. Then the elements \(g_{\varrho\sigma}\) of the form \(A_\beta A_\gamma = A_\gamma A_\beta\) are equal to
\[g_{\varrho\sigma} = \sum\limits_{\alpha} a_{\varrho\alpha\beta}\, a_{\alpha\sigma\gamma} = \sum\limits_{\alpha} a_{\varrho\alpha\gamma}\, a_{\alpha\sigma\beta}.\]
Since the first expression remains unchanged when \(\sigma\) and \(\gamma\) are interchanged, the same holds of the second. Hence also
\[g_{\varrho\sigma} = \sum\limits_{\alpha} a_{\varrho\alpha\sigma}\, a_{\alpha\gamma\beta} = \sum\limits_{\alpha} a_{\alpha\beta\gamma}\, a_{\varrho\sigma\alpha},\]
and so\FA{q-F49-4-9}
\[A_\beta A_\gamma = A_\gamma A_\beta = \sum\limits_{\alpha} a_{\alpha\beta\gamma}\, A_\alpha. \tag{9.}\]

By Theorem III the \(\varkappa\)\textsuperscript{th} root of \(\sum\limits_{\alpha} a_{\alpha\beta\gamma}\, A_\alpha\) is equal to \(\sum\limits_{\alpha} a_{\alpha\beta\gamma}\, r_\alpha^{(\varkappa)}\) and that of \(A_\beta A_\gamma\) is equal to \(r_\beta^{(\varkappa)} r_\gamma^{(\varkappa)}\), and therefore it follows from \Go{en-q-F49-4-9}{(9.)} that\FA{q-F49-4-10}
\[r_\beta^{(\varkappa)} r_\gamma^{(\varkappa)} = \sum\limits_{\alpha} a_{\alpha\beta\gamma}\, r_\alpha^{(\varkappa)}. \tag{10.}\]

The equations
\[r_\beta r_\gamma = \sum\limits_{\alpha} a_{\alpha\beta\gamma}\, r_\alpha\tag{11.}\]
between the unknowns \(r_1,\penalty300  r_2,\penalty300  \cdots r_n\) therefore have \(n\) systems of solutions\FA{q-F49-4-12}
\[r_1 = r_1^{(\varkappa)}, r_2 = r_2^{(\varkappa)}, \cdots r_n = r_n^{(\varkappa)} \qquad (\varkappa = 1, 2, \cdots n),\tag{12.}\]
and no others, if one disregards the solution \(r_1 = r_2 = \cdots = r_n = 0\) in case it is not contained among \Go{en-q-F49-4-12}{(12.)}. For if we set \(\sum r_\gamma x_\gamma = r\), then\FA{q-F49-4-13}
\[r_\beta r = \sum\limits_{\alpha} a_{\alpha\beta} r_\alpha. \tag{13.}\]

What vanishes, consequently, is the determinant
\[|A - rE| = \prod\limits_{\varkappa} (r_1^{(\varkappa)} x_1 + \cdots + r_n^{(\varkappa)} x_n - r),\]
so that \(r = \sum r_\gamma x_\gamma\) is equal to one of the \(n\) functions \(\sum\limits_{\gamma} r_\gamma^{(\varkappa)} x_\gamma\), or in other words, one of the \(n\) equations \Go{en-q-F49-4-12}{(12.)} holds. This gives, to begin with, the following theorem, which differs from all results found so far in this field in that no inequality occurs among its hypotheses:

VIII. \emph{If the \(n^3\) quantities \(a_{\alpha\beta\gamma}\) satisfy the equations}
\[a_{\alpha\beta\gamma} = a_{\alpha\gamma\beta}, \qquad \sum\limits_{\lambda} a_{\alpha\lambda\gamma}\, a_{\lambda\beta\delta} = \sum\limits_{\lambda} a_{\alpha\lambda\delta}\, a_{\lambda\beta\gamma}\]
\NFolio{F49}{613}\emph{then the coefficients of the linear factors into which the determinant}
\[|\sum\limits_{\gamma} a_{\alpha\beta\gamma}\, x_\gamma - r e_{\alpha\beta}| = \prod\limits_{\varkappa} (r_1^{(\varkappa)} x_1 + \cdots + r_n^{(\varkappa)} x_n - r)\]
\emph{can be decomposed all satisfy the equations}
\[r_\beta r_\gamma = \sum\limits_{\alpha} a_{\alpha\beta\gamma}\, r_\alpha\]
\emph{and are their only solutions.}

By formula \Go{en-q-F49-4-7}{(7.)} we now have further
\[|c_{\alpha\beta}| = |r_\alpha^{(\varkappa)}|^2, \tag{14.}\]
and from this follows the theorem of \textsc{Dedekind}, distinguished by its precision:

IX. \emph{If the \(n^3\) quantities \(a_{\alpha\beta\gamma}\) satisfy the equations}
\[a_{\alpha\beta\gamma} = a_{\alpha\gamma\beta}, \qquad \sum\limits_{\lambda} a_{\alpha\lambda\gamma}\, a_{\lambda\beta\delta} = \sum\limits_{\lambda} a_{\alpha\lambda\delta}\, a_{\lambda\beta\gamma}\]
\emph{and if the determinant of order \(n\) formed from the quantities}
\[c_{\varkappa\lambda} = \sum\limits_{\alpha, \beta} a_{\alpha\beta\varkappa}\, a_{\beta\alpha\lambda} = \sum\limits_{\alpha, \beta} a_{\alpha\alpha\beta}\, a_{\beta\varkappa\lambda}\]
\emph{is different from zero, then the equations}
\[r_\beta r_\gamma = \sum\limits_{\alpha} a_{\alpha\beta\gamma}\, r_\alpha\]
\emph{have exactly \(n\) distinct solutions \(r_\alpha = r_\alpha^{(\varkappa)}\), and the determinant of order \(n\) formed from these solutions is different from zero.}

If \(|r_\alpha^{(\varkappa)}| = 0\), then \(n\) quantities \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\), not all zero, can be determined so that the \(n\) quantities \Go{en-q-F49-4-3}{(3.)}, the roots of the characteristic equation of \(A\), all vanish, and therefore a power of this form \(A\) vanishes. The necessary and sufficient condition for that determinant to vanish is therefore that in the pencil of forms \(\sum A_\gamma x_\gamma\) there is a form of which a power is zero without the form itself being zero\Rem{11} (cf. \textsc{Weierstrass}, loc. cit. p. 402).

If \(|r_\alpha^{(\varkappa)}|\) is different from zero, let \((s_\alpha^{(\varkappa)})\) be the system \emph{complementary} to \((r_\alpha^{(\varkappa)})\), that is, the conjugate system of the inverse one, so that, if \(e_{\alpha\beta}\) are the elements of \(E\),\FA{q-F49-4-15}
\[\sum\limits_{\varkappa} r_\alpha^{(\varkappa)} s_\beta^{(\varkappa)} = e_{\alpha\beta}, \qquad \sum\limits_{\alpha} r_\alpha^{(\varkappa)} s_\alpha^{(\lambda)} = e_{\varkappa\lambda}. \tag{15.}\]
Then from \Go{en-q-F49-4-10}{(10.)} follows the equation\FA{q-F49-4-16}
\[a_{\alpha\beta\gamma} = \sum\limits_{\varkappa} s_\alpha^{(\varkappa)} r_\beta^{(\varkappa)} r_\gamma^{(\varkappa)}\tag{16.}\]
and
\[s_\alpha^{(\varkappa)} r_\gamma^{(\varkappa)} = \sum\limits_{\beta} a_{\alpha\beta\gamma}\, s_\beta^{(\varkappa)}, \tag{17.}\]
\NFolio{F49}{614}and so also
\[s_\alpha^{(\varkappa)} r^{(\varkappa)} = \sum\limits_{\beta} a_{\alpha\beta}\, s_\beta^{(\varkappa)}. \tag{18.}\]

Hence these equations completely determine the ratios of the \(n\) quantities
\[s_1^{(\varkappa)}, s_2^{(\varkappa)}, \cdots s_n^{(\varkappa)}.\]
To each root \(r\) of the equation \(|A - rE| = 0\) there correspond in this way \(n\) quantities \(s_1, s_2 \cdots s_n\), whose ratios are determined by the equations\FA{q-F49-4-19}
\[s_\alpha r = \sum\limits_{\beta} a_{\alpha\beta}\, s_\beta.\tag{19.}\]
Let\FA{q-F49-4-20}
\[|r\, e_{\alpha\beta} - a_{\alpha\beta}| = \varphi(r), \tag{20.}\]
and in this determinant let the minor corresponding to the element \(r e_{\alpha\beta} - a_{\alpha\beta}\) be equal to \(\varphi_{\alpha\beta}(r)\). If \(r\) is then a root of the equation \(\varphi(r) = 0\), it follows from equations \Go{en-q-F49-4-13}{(13.)} and \Go{en-q-F49-4-19}{(19.)} that \(\varphi_{\alpha\beta} = \varrho r_\alpha s_\beta\), where \(\varrho\) is independent of \(\alpha\) and \(\beta\). But now \(\varphi'(r) = \sum \varphi_{\alpha\alpha}\), and by \Go{en-q-F49-4-15}{(15.)} \(\sum r_\alpha s_\alpha = 1\). Hence \(\varrho = \varphi'(r)\), and so
\[\varphi_{\alpha\beta}(r) = \varphi'(r)\, r_\alpha s_\beta. \tag{21.}\]

Now if \(r\) again denotes an indeterminate, decomposition into partial fractions gives
\[\frac{\varphi_{\alpha\beta}(r)}{\varphi(r)} = \sum\limits_{\varkappa} \frac{\varphi_{\alpha\beta}(r^{(\varkappa)})}{\varphi'(r^{(\varkappa)})}\, \frac{1}{r - r^{(\varkappa)}}.\]
Hence in the determinant \Go{en-q-F49-4-20}{(20.)}
\[\varphi_{\alpha\beta}(r) = \varphi(r) \sum\limits_{\varkappa} \frac{r_\alpha^{(\varkappa)} s_\beta^{(\varkappa)}}{r - r^{(\varkappa)}}\tag{22.}\]
is the minor corresponding to the element \(r e_{\alpha\beta} - a_{\alpha\beta}\).

If \(r_\alpha^{(\varkappa)}\) is any system of \(n^2\) quantities whose determinant does not vanish, then, as \textsc{Dedekind} remarks, loc. cit. p. 146, the expressions \(a_{\alpha\beta\gamma}\) defined by equations \Go{en-q-F49-4-16}{(16.)} represent the most general system of quantities that satisfy the conditions of Theorem IX.

\UnitStart{F50}{1}{1896c. Prime Ideals of a Field and Its Group}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1896, pp.~689–703}
\NFolio{F50}{689}\ChapTitle{On Relations between the Prime Ideals of an Algebraic Field and the Substitutions of Its Group}
\Center{By \textsc{G. Frobenius}.}
\ShortRule
In his paper \emph{Über die Irreductibilität von Gleichungen} \textup{[On the Irreducibility of Equations]} (Sitzungsber. 1880, p. 155) \textsc{Kronecker} developed the following theorem:

\emph{If \(\Phi(x)\) is a polynomial in \(x\) with integer coefficients, if \(p\) runs through all positive rational prime numbers, and if \(\nu_p\) is the number of real roots of the congruence \(\Phi(x) \equiv 0 \pmod{p}\), then}\FA{q-F50-0-1}
\[\sum \nu_p\, p^{-1-w} = m \log \left(\frac{1}{w}\right) + \mathfrak{P}(w) \tag{1.}\]
\emph{where \(m\) denotes the number of irreducible factors of \(\Phi(x)\) and \(\mathfrak{P}(w)\) a series in ascending positive integral powers of \(w\) that converges for sufficiently small values of \(w\).}

With this theorem he not only proves the irreducibility of some numerical equations, but also draws attention to several other arithmetical and algebraic questions that can be settled with its help, in particular to the question of the density of the prime numbers for which a given congruence has a definite number of real roots. This investigation will be carried further here, following the hints he gave.

I wrote the following paper in November 1880 and communicated the results developed in it to my friends \textsc{Stickelberger} and \textsc{Dedekind}. Its foundations are very closely related to the laws by which the rational prime numbers are decomposed into ideal prime factors in an algebraic field and especially in a normal one. From some remarks in \textsc{Dedekind}'s writings I had to assume that he had been occupied for a long time with exploring those laws, and indeed, in reply to my inquiry, he sent me on June 8, 1882 the skeleton of this theory, which he published under the title \emph{Zur Theorie der Ideale} \textup{[On the Theory of Ideals]} \NFolio{F50}{690}on September 10, 1894 in the Göttinger Nachrichten. I had always wished that this outline would be published before my own paper, and this was one of the reasons why I have decided only now to bring mine out. The group-theoretical part of the investigation, however, I already published in 1887 in the paper \emph{\Go{en-F34}{Über die Congruenz nach einem aus zwei endlichen Gruppen gebildeten Doppelmodul}}, \textsc{Crelle}'s Journal vol. 101.

If one assumes the relations set out in \textsc{Dedekind}'s paper as known, the present investigation can be shortened considerably. It was in this way that \textsc{Hurwitz} found the theorem developed in \Go{en-F50-s5}{§ 5} of this paper, as he told me in a letter of January 2, 1896. This letter moved me to give up my original intention of reworking the present investigation completely, and to publish it, apart from some cuts, exactly in the form in which I wrote it in 1880.

\Head{\SecMark{F50-s1}{§ 1}§ 1.}
Let \(\mathfrak{S}\) be the group of all \(n! = s\) substitutions of \(n\) symbols. If \(A,\penalty300  B,\penalty300  S\) are substitutions of \(\mathfrak{S}\), and if \(S^{-1}AS = B\), then \(A\) and \(B\) are called \emph{similar} substitutions, and \(S\) is called the transformation that takes \(A\) into \(B\). The totality of the substitutions of \(\mathfrak{S}\) that are similar to a particular one, and consequently also to one another, I call a \emph{class} of substitutions. If a substitution of a class consists of \(e\) cycles of \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) elements, I call the numbers \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\), which satisfy the condition
\[f_1 + f_2 + \cdots + f_e = n\tag{2.}\]
the \emph{invariants} of the class, because their agreement is the necessary and sufficient condition for the similarity of two substitutions (\textsc{Cauchy}, \emph{Exercices d'analyse et de physique math.} tom. 3, p. 165). Let these classes, whose number is \(l\), be arranged so that a later class does not have a greater number of invariants than an earlier one. The first class thus consists of the identity substitution \(E\) and has \(n\) invariants, each of which is equal to \(1\); the second class has \(n-1\) invariants, of which one is equal to \(2\) and the others equal to \(1\), and so on; the \(l\)\textsuperscript{th} class has only one invariant \(n\). The arrangement of the classes that have equally many invariants is left quite arbitrary here. If \(\lambda\) is one of the numbers from \(1\) to \(l\), if \(F\) is any substitution of the \(\lambda\)\textsuperscript{th} class, and if \(S_1,\penalty300  S_2,\penalty300  \cdots S_s\) are the \(s\) substitutions of the group \(\mathfrak{S}\) in any order, then
\[S_1^{-1}FS_1,\ S_2^{-1}FS_2,\ \cdots\ S_s^{-1}FS_s\]
\NFolio{F50}{691}are all the substitutions of the \(\lambda\)\textsuperscript{th} class. If \(v_\lambda\) of them are equal to \(F\), so that there are \(v_\lambda\) substitutions commuting with \(F\), then those \(s\) substitutions are equal to one another in sets of \(v_\lambda\). Hence if \(s_\lambda\) is the number of distinct substitutions of the \(\lambda\)\textsuperscript{th} class, then \(s = s_\lambda v_\lambda\).

Let \(\varphi(x)\) be a polynomial of degree \(n\) in \(x\) with integer coefficients and without a square divisor, in which for simplicity I assume the coefficient of \(x^n\) equal to \(1\). Let \(p\) be a positive rational prime number that does not divide the discriminant \(d\) of \(\varphi(x)\), and let
\[\varphi(t) \equiv P_1(t)\ P_2(t)\ \cdots\ P_e(t) \pmod{p},\]
where \(P_1,\penalty300  P_2,\penalty300  \cdots P_e\) are prime functions \(\pmod{p}\), of degrees \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) respectively. If \(f\) is a common multiple of \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) and \(P(t)\) a prime function of degree \(f\), then there are \(f_1\) distinct polynomials \(x\) in \(t\) that satisfy the congruence \(P_1(x) \equiv 0\ (\mathrm{modd.}\ p, P)\). If \(x_1\) is one of them, then \(x_1^p \equiv x_2,\penalty300 \ x_2^p \equiv x_3,\penalty300 \ \cdots\ x_{f_1-1}^p \equiv x_{f_1}\) are the others, and \(x_{f_1}^p \equiv x_1\). Hence if \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) are the \(n\) distinct functions of \(t\) that satisfy the congruence \(\varphi(x) \equiv 0\ (\mathrm{modd.}\ p, P)\), and if \(x_1^p \equiv x_\alpha,\penalty300 \ x_2^p \equiv x_\beta,\penalty300 \ \cdots\ x_n^p \equiv x_\gamma\), then \(x_\alpha,\penalty300  x_\beta,\penalty300  \cdots x_\gamma\) agree with \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) apart from the order, and the substitution
\[F = \left(\begin{array}{cccc} x_1 & x_2 & \cdots & x_n \\ x_\alpha & x_\beta & \cdots & x_\gamma \end{array}\right)\]
consists of \(e\) cycles of \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) elements each. If \(\varphi(x)\) is given, the numbers \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) depend on the prime number \(p\) alone, but the substitution \(F\) depends not only on \(p\) but also on the choice of the prime function \(P\). Yet however one may choose this function, the class of substitutions to which \(F\) belongs is always the same, and so this class is completely determined by \(p\) alone. We will therefore say that this class of substitutions and the prime number \(p\) correspond to each other.

If \(\psi(x_1,\penalty300  x_2,\penalty300  \cdots x_n)\) is a function of \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\), I also denote the function \(\psi(x_\alpha,\penalty300  x_\beta,\penalty300  \cdots x_\gamma)\) by \(\psi(x_1,\penalty300  x_2,\penalty300  \cdots x_n)_F\).

If \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n\) are the \(n\) roots of the equation \(\varphi(x) = 0\), then every symmetric polynomial in \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n\) with integer coefficients is a polynomial with integer coefficients in the coefficients of \(\varphi(x)\), and is therefore congruent to the analogous function of \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) \((\mathrm{modd.}\ p, P)\).

\Head{\SecMark{F50-s2}{§ 2}§ 2.}
Let \(\mathfrak{G}\) be an arbitrary group of substitutions, \(g\) its order, and let \(\psi(t_1,\penalty300  t_2,\penalty300  \cdots t_n)\) be a polynomial with integer coefficients in the \(n\) independent variables \(t_1,\penalty300  t_2,\penalty300  \cdots t_n\) that is left unchanged by the substitutions \NFolio{F50}{692}of \(\mathfrak{G}\) and only by these. In addition, let it be chosen so that the \(\frac{s}{g}\) distinct functions into which \(\psi\) is carried by the substitutions of \(\mathfrak{S}\) also have distinct values when one sets \(t_1 = \xi_1, \cdots t_n = \xi_n\). According to \textsc{Abel} one satisfies these requirements by setting
\[\psi(t_1, t_2, \cdots t_n) = \prod (u + t_\alpha u_1 + t_\beta u_2 + \cdots + t_\gamma u_n),\]
where
\[\left(\begin{array}{cccc} t_1 & t_2 & \cdots & t_n \\ t_\alpha & t_\beta & \cdots & t_\gamma \end{array}\right)\]
runs through the substitutions of \(\mathfrak{G}\), and \(u,\penalty300  u_1,\penalty300  \cdots u_n\) are integers for which only certain values are to be excluded. Of such a function \(\psi\) I will say that it \emph{belongs} to the group \(\mathfrak{G}\).

If \(S\) then runs through all \(s\) substitutions of \(\mathfrak{S}\),
\[\prod\limits_{S} \left(x - \psi(\xi_1, \xi_2, \cdots \xi_n)_S\right) = \Phi(x)\]
is a polynomial of degree \(s\) in \(x\) with integer coefficients, and to it I will now apply formula \Go{en-q-F50-0-1}{(1.)}.

Since \(p^{-1-w}\) in this formula can be expanded in powers of \(w\) in an everywhere convergent series, one can omit a finite number of prime numbers on the left side of equation \Go{en-q-F50-0-1}{(1.)}, or more generally replace the numbers \(\nu_p\) by arbitrary other constant coefficients in a finite number of terms, without this equation changing its form, and so without the integer \(m\) changing its meaning.

If in \(\psi(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n)\) one makes only the \(\frac{s}{g}\) substitutions of the group \(\mathfrak{S}\) that are distinct with respect to \(\mathfrak{G}\), then the square of the product of the differences of the values so found,
\[d' = \prod \left(\psi(\xi_\alpha, \xi_\beta, \cdots \xi_\gamma) - \psi(\xi_\varkappa, \xi_\lambda, \cdots \xi_\mu)\right)^2,\]
is a nonzero integer. From what follows I exclude not only the prime numbers that divide the discriminant \(d\) of \(\varphi(x)\), but also those that divide \(d'\). If \(A\) and \(B\) are then two substitutions of \(\mathfrak{S}\), the congruence \(\psi(x_1,\penalty300  x_2,\penalty300  \cdots x_n)_A \equiv \psi(x_1,\penalty300  x_2,\penalty300  \cdots x_n)_B\ (\mathrm{modd.}\ p,\penalty300  P)\) cannot hold unless \(A \sim B\) with respect to \(\mathfrak{G}\), that is, unless \(AB^{-1}\) is contained in \(\mathfrak{G}\). For since \(d'\) is a symmetric function of \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n\), we have
\[d' \equiv \prod \left(\psi(x_\alpha, x_\beta, \cdots x_\gamma) - \psi(x_\varkappa, x_\lambda, \cdots x_\mu)\right)^2\ (\mathrm{modd.}\ p, P).\]

So if \(A\) and \(B\) were not equivalent with respect to \(\mathfrak{G}\), one of the factors of this product would be congruent to \(0\) \((\mathrm{modd.}\ p, P)\), and therefore \(d'\) would be divisible by \(p\).

\NFolio{F50}{693}First we have to determine the number \(\nu_p\) of real roots of the congruence \(\Phi(x) \equiv 0 \pmod{p}\). If two functions of a variable \(x\) are called congruent when their corresponding coefficients are congruent, each to each, then
\[\Phi(x) \equiv \prod\limits_{S} \left(x - \psi(x_1, x_2, \cdots x_n)_S\right) \ (\mathrm{modd.}\ p, P),\]
because the coefficients of \(\Phi(x)\) are symmetric functions of \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n\). Consequently the \(s\) expressions \(\psi(x_1,\penalty300  x_2,\penalty300  \cdots x_n)_S\) are the roots of the congruence \(\Phi(x) \equiv 0 \ (\mathrm{modd.}\ p, P)\). For one of these roots \(\psi(x_\varrho,\penalty300  x_\sigma,\penalty300  \cdots x_\tau)\) to be congruent to a rational number, it is necessary and sufficient, by \textsc{Fermat}'s theorem, that
\[\psi(x_\varrho, x_\sigma, \cdots x_\tau) \equiv \left(\psi(x_\varrho, x_\sigma, \cdots x_\tau)\right)^p \equiv \psi(x_\varrho^p, x_\sigma^p, \cdots x_\tau^p) \qquad (\mathrm{modd.}\ p, P).\]
Let
\[S = \begin{pmatrix} x_1 & x_2 & \cdots & x_n \\ x_\varrho & x_\sigma & \cdots & x_\tau \end{pmatrix} \text{ and } F = \begin{pmatrix} x_1 & x_2 & \cdots & x_n \\ x_\alpha & x_\beta & \cdots & x_\gamma \end{pmatrix},\]
where \(x_1^p \equiv x_\alpha,\penalty300  x_2^p \equiv x_\beta,\penalty300  \cdots x_n^p \equiv x_\gamma\). Then the above condition reads
\[\psi(x_1, x_2, \cdots x_n)_S \equiv \psi(x_1, x_2, \cdots x_n)_{SF}.\]
Consequently the substitutions \(S\) and \(SF\) must be equal to each other with respect to the group \(\mathfrak{G}\), or in other words \(SFS^{-1}\) must be contained in \(\mathfrak{G}\). The number \(\nu_p\) therefore tells how many of the \(s\) substitutions
\[S_1 F S_1^{-1}, S_2 F S_2^{-1}, \cdots S_s F S_s^{-1}\]
belong to the group \(\mathfrak{G}\). Let \(F\) be a substitution of the \(\lambda\)\textsuperscript{th} class and \(g_\lambda\) the number of substitutions of this class contained in \(\mathfrak{G}\). Among those \(s\) substitutions every substitution of the \(\lambda\)\textsuperscript{th} class occurs, and each of them \(v_\lambda = \frac{s}{s_\lambda}\) times. It follows that \(g_\lambda \frac{s}{s_\lambda}\) of these substitutions are contained in \(\mathfrak{G}\), and hence\FA{q-F50-2-3}
\[\nu_p = \frac{g_\lambda s}{s_\lambda}. \tag{3.}\]

Now we have to find the number \(m\) of irreducible factors of \(\Phi(x)\). For this purpose I use the following theorem (\textsc{Camille Jordan}, \emph{Traité des substitutions} \textup{[Treatise on Substitutions]}, § 366):

If \(\mathfrak{G}\) is a group of substitutions to which the function \(\psi(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n)\) belongs, if \(\mathfrak{H}\) is the group of the equation \(\varphi(x) = 0\) and \(\mathfrak{D}\) the greatest common divisor of \(\mathfrak{G}\) and \(\mathfrak{H}\), and if \(d\) and \(h\) are the orders of the groups \(\mathfrak{D}\) and \(\mathfrak{H}\), then \(\psi\) satisfies an irreducible equation of degree \(\frac{h}{d}\) with rational coefficients. If \(A,\penalty300  B,\penalty300  \cdots\) are the \(\frac{h}{d}\) substitutions of \(\mathfrak{H}\) that are distinct with respect to \(\mathfrak{G}\), then \(\psi_A,\penalty300  \psi_B,\penalty300  \cdots\) are the roots of this equation.

\NFolio{F50}{694}If \(S_\sigma\) is one of the \(s\) substitutions of \(\mathfrak{S}\), and if \(G\) runs through all substitutions of \(\mathfrak{G}\), then the substitutions \(S_\sigma^{-1} G S_\sigma\) form a group of order \(g\), which I will denote by \(S_\sigma^{-1} \mathfrak{G} S_\sigma = \mathfrak{G}_\sigma\). The function \(\psi(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n)_{S_\sigma}\) then belongs to the group \(\mathfrak{G}_\sigma\). Now let
\[\psi_{S_\alpha}, \psi_{S_\beta}, \cdots \psi_{S_\gamma}\]
be the \(c\) distinct roots of an irreducible divisor of degree \(c\) of the equation \(\Phi(x) = 0\). By the above theorem the degree of the irreducible equation that \(\psi_{S_\alpha}\) satisfies is \(c = \frac{h}{d^{(\alpha)}}\), if \(d^{(\alpha)}\) is the order of the greatest common divisor \(\mathfrak{D}_\alpha\) of the groups \(\mathfrak{H}\) and \(\mathfrak{G}_\alpha\). But in the same way \(c = \frac{h}{d^{(\beta)}}, \cdots c = \frac{h}{d^{(\gamma)}}\) as well, and hence
\[d^{(\alpha)} + d^{(\beta)} + \cdots + d^{(\gamma)} = c d^{(\alpha)} = h.\]
This sum therefore has one and the same value \(h\) for all irreducible factors of \(\Phi(x)\). From this it follows that
\[d^{(1)} + d^{(2)} + \cdots + d^{(s)} = mh,\tag{4.}\]
where \(m\) denotes the number of irreducible factors of \(\Phi(x)\).

If \(d_\lambda^{(\sigma)}\) is the number of substitutions of the \(\lambda\)\textsuperscript{th} class in \(\mathfrak{D}_\sigma\), then \(d^{(\sigma)} = \sum\limits_{\lambda}{}_1^l d_\lambda^{(\sigma)}\) and hence
\[mh = \sum\limits_{\sigma}{}_1^s d^{(\sigma)} = \sum\limits_{\sigma} (\sum\limits_{\lambda} d_\lambda^{(\sigma)}) = \sum\limits_{\lambda} (\sum\limits_{\sigma} d_\lambda^{(\sigma)}).\]
If \(G_1,\penalty300  G_2,\penalty300  \cdots G_{g_\lambda}\) are the substitutions of the \(\lambda\)\textsuperscript{th} class in \(\mathfrak{G}\), then \(S_\sigma^{-1} G_1 S_\sigma,\penalty300  S_\sigma^{-1} G_2 S_\sigma,\penalty300  \cdots S_\sigma^{-1} G_{g_\lambda} S_\sigma\) are the substitutions of the \(\lambda\)\textsuperscript{th} class in \(\mathfrak{G}_\sigma\). Consequently \(\sum\limits_{\sigma} d_\lambda^{(\sigma)}\) is the number of the substitutions
\[\begin{array}{cccc} S_1^{-1} G_1 S_1, & S_2^{-1} G_1 S_2, & \cdots & S_s^{-1} G_1 S_s, \\ S_1^{-1} G_2 S_1, & S_2^{-1} G_2 S_2, & \cdots & S_s^{-1} G_2 S_s, \\ \cdot & \cdot & \cdots & \cdot \\ S_1^{-1} G_{g_\lambda} S_1, & S_2^{-1} G_{g_\lambda} S_2, & \cdots & S_s^{-1} G_{g_\lambda} S_s \end{array}\]
that are contained in \(\mathfrak{H}\). In the first row stand all the substitutions of the \(\lambda\)\textsuperscript{th} class, each of them \(\frac{s}{s_\lambda}\) times. Hence if \(h_\lambda\) is the number of substitutions of the \(\lambda\)\textsuperscript{th} class in the group \(\mathfrak{H}\), then \(h_\lambda \frac{s}{s_\lambda}\) of the substitutions of this row are contained in \(\mathfrak{H}\), and consequently, since this number is independent of \(G_1\), \(g_\lambda h_\lambda \frac{s}{s_\lambda}\) of all the substitutions listed. Thus \(\sum\limits_{\sigma} d_\lambda^{(\sigma)} = g_\lambda h_\lambda \frac{s}{s_\lambda}\) and therefore\FA{q-F50-2-5}
\[m = \frac{s}{h} \sum\limits_{\lambda}{}_1^l \frac{g_\lambda h_\lambda}{s_\lambda}. \tag{5.}\]

\NFolio{F50}{695}If \(p_\lambda\) runs through all prime numbers that correspond to the \(\lambda\)\textsuperscript{th} class of substitutions, then formulas \Go{en-q-F50-0-1}{(1.)}, \Go{en-q-F50-2-3}{(3.)} and \Go{en-q-F50-2-5}{(5.)} now give
\[\sum\limits_{\lambda}{}_1^l \frac{g_\lambda s}{s_\lambda} (\sum p_\lambda^{-1-w}) = \frac{s}{h} \left(\sum\limits_{\lambda}{}_1^l \frac{g_\lambda h_\lambda}{s_\lambda}\right) \log\left(\frac{1}{w}\right) + \mathfrak{P}(w).\]

By an earlier remark it makes no difference here whether the prime numbers that divide the discriminants \(d\) and \(d'\) are excluded or not. So if one sets
\[\sum p_\lambda^{-1-w} = \frac{h_\lambda}{h} \log\left(\frac{1}{w}\right) + \mathfrak{P}_\lambda(w), \tag{6.}\]
where the sum extends over all prime numbers corresponding to the \(\lambda\)\textsuperscript{th} class of substitutions, then\FA{q-F50-2-7}
\[\sum\limits_{\lambda}{}_1^l \frac{g_\lambda}{s_\lambda} \mathfrak{P}_\lambda = \mathfrak{P}(w). \tag{7.}\]

By choosing one group after another for \(\mathfrak{G}\) in this equation, one gets as many equations as there are groups. I assert that they are completely sufficient to determine the \(l\) unknowns \(\mathfrak{P}_\lambda\) (which are independent of \(\mathfrak{G}\)) (cf. \textsc{Crelle}'s Journal vol. 101, p. 280). Choose one substitution from each class, and take for \(\mathfrak{G}\) the group of its powers. In this way one gets \(l\) equations, from which the \(l\) unknowns \(\mathfrak{P}_\lambda\) can be found one after the other, provided the classes of substitutions are arranged in the way laid down in \Go{en-F50-s1}{§ 1}. For in the first of these equations \(\mathfrak{G}\) consists of the identity substitution \(E\) alone. So only the unknown \(\mathfrak{P}_1\) occurs in it with a nonzero coefficient. In the \(\lambda\)\textsuperscript{th} equation \(\mathfrak{G}\) consists of the powers of a substitution \(F\) of the \(\lambda\)\textsuperscript{th} class. If \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) are the invariants of this class, then a power of \(F\) either has the same \(e\) invariants, or it has more than \(e\) invariants. In the equation in question, therefore, \(\mathfrak{P}_\lambda\) has a nonzero coefficient, and besides \(\mathfrak{P}_\lambda\) only such unknowns \(\mathfrak{P}_\mu, \mathfrak{P}_\nu \cdots\) occur as have indices smaller than \(\lambda\). This proves the assertion, and it follows from the system of equations \Go{en-q-F50-2-7}{(7.)} that \(\mathfrak{P}_\lambda(w)\) is a linear combination of several power series \(\mathfrak{P}(w)\), and so can likewise be expanded in a convergent series in ascending positive integral powers of \(w\). Hence if the coefficient \(D_\lambda\) determined by the equation
\[\sum p_\lambda^{-1-w} = D_\lambda \log\left(\frac{1}{w}\right) + \mathfrak{P}(w)\tag{8.}\]
is called the density of the prime numbers \(p_\lambda\), \NFolio{F50}{696}then
\[D_\lambda = \frac{h_\lambda}{h}. \tag{9.}\]

I. \emph{If \(\varphi(x)\) is a polynomial of degree \(n\) with integer coefficients, and if \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) are arbitrary positive integers whose sum is equal to \(n\), then the density of the prime moduli for which \(\varphi(x)\) breaks up into a product of \(e\) prime functions of degrees \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) is equal to the number of those substitutions of the group of \(\varphi(x)\) that consist of \(e\) cycles of \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) elements, divided by the order of this group.}

So if such substitutions exist in the group of \(\varphi(x)\), there are infinitely many prime numbers that correspond to this class of substitutions. But if there is no substitution in the group of \(\varphi(x)\) that consists of \(e\) cycles of \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) elements, it can be shown that there can be only a finite number of prime moduli with respect to which \(\varphi(x)\) is congruent to a product of \(e\) prime functions of degrees \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\). In view of this supplement to the above theorem, however, it is better to state it as follows (cf. \textsc{Dedekind}, Über den Zusammenhang zwischen der Theorie der Ideale und der Theorie der höheren Congruenzen \textup{[On the Connection between the Theory of Ideals and the Theory of Higher Congruences]}; Göttinger Abh. vol. 23):

II. \emph{If a field of degree \(n\) is given and \(e\) positive integers \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) whose sum is equal to \(n\), then the density of the rational prime numbers that break up into \(e\) ideal prime factors of degrees \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\), measured by the density of all prime numbers, is equal to the number of those substitutions of the group of the field that consist of \(e\) cycles of \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) symbols, divided by the order of the whole group.}

The density of the prime numbers that correspond to the \(\lambda\)\textsuperscript{th} or \(\mu\)\textsuperscript{th} class of substitutions is obviously \(D_\lambda + D_\mu = \frac{h_\lambda + h_\mu}{h}\). Let \(\nu\) be one of the numbers from \(0\) to \(n\). If one then considers all those classes among whose invariants \(\nu\) and no more than \(\nu\) are equal to \(1\), one arrives at the theorem:

III. \emph{The density of the prime moduli for which a congruence \(\varphi(x) \equiv 0\) has exactly \(\nu\) real roots is equal to the number of substitutions of the group of \(\varphi(x)\) that leave exactly \(\nu\) symbols unchanged, divided by the order of this group.}

\Head{\SecMark{F50-s3}{§ 3}§ 3.}
I had expressed to \textsc{Dedekind} the conjecture that, conversely, whenever a rational prime number breaks up in a field into \(e\) ideal prime factors of degrees \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\), the group of the field must \NFolio{F50}{697}also contain a substitution that consists of \(e\) cycles of \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) symbols. If the group of the field contains no such substitution, Theorem II implies only that the density of the corresponding prime numbers is 0. But that would not rule out the existence of such prime numbers in finite and even in infinite number. For the prime numbers that do not divide the discriminant of the field, the theorem I had conjectured does in fact follow, as \textsc{Dedekind} replied to me, from his theory. The relevant passage of his letter of June 8, 1882, which uses the same notation as the outline of 1894, reads:

\emph{If a rational prime number \(\mathfrak{o}'p = \mathfrak{p}'_1 \mathfrak{p}'_2 \cdots \mathfrak{p}'_{e'}\), where \(\mathfrak{p}'_1, \mathfrak{p}'_2 \cdots \mathfrak{p}'_{e'}\) are distinct prime ideals in \(\mathfrak{o}'\) of degrees \(f'_1,\penalty300  f'_2,\penalty300  \cdots f'_{e'}\), then there is in the group \(\Phi\) of the field \(\Omega'\) a substitution \(\psi_0\) that consists of \(e'\) cycles of \(f'_1,\penalty300  f'_2,\penalty300  \cdots f'_{e'}\) elements.}

For if all \(a_r = 1\), and hence all \(g_r = g\), then \(X\) is a common divisor of all \(\varphi_r \Phi' \varphi_r^{-1}\) and indeed of all groups \(\varphi \Phi' \varphi^{-1}\) conjugate to \(\Phi'\); but since these, if \(\Phi\) is really the group of \(\Omega'\), that is, if \(\Omega\) is the norm of \(\Omega'\), have no common divisor\Fn{Cf. C. \textsc{Jordan}, \emph{Traité des substitutions}, no. 382, and my paper \emph{\Go{en-F45}{Über endliche Gruppen}, Sitzungsber.} 1895, p. 179.}, we must have \(X = 1\), \(g = 1\), that is, \(p\) is not divisible by the square of any prime ideal in \(\Omega\). Then
\[\Psi'_r = 1 + \psi_r^{f'_r} + \psi_r^{2f'_r} + \cdots + \psi_r^{(f_r-1)f'_r},\]
where \(\psi_r = \varphi_r^{-1} \psi_0 \varphi_r\), and
\[\Phi' \varphi_r^{-1} \Psi = \Phi' \varphi_r^{-1} + \Phi' \varphi_r^{-1} \psi_0 + \Phi' \varphi_r^{-1} \psi_0^2 + \cdots + \Phi' \varphi_r^{-1} \psi_0^{f'_r-1}\]
if in the decomposition
\[\Phi = \Phi' \varphi_1^{-1} \Psi + \cdots + \Phi' \varphi_{e'}^{-1} \Psi\]
one replaces each single complex \(\Phi' \varphi_r^{-1} \Psi\) by the above system of \(f'_r\) complexes, then \(\Phi\) as a whole is decomposed into
\[n' = f'_1 + f'_2 + \cdots + f'_{e'}\]
complexes \(\Phi' \varphi\), to each of which, as is well known\Fn{\Go{en-F45}{Über endliche Gruppen} \Go{en-F45-s4}{§ 4}.}, there corresponds a permutation of \(\Omega'\) (a root of the irreducible equation of degree \(n'\)); the permutation \(\psi_0\) turns them into the complexes \(\Phi' \varphi \psi_0\), and so produces a permutation of these \(n'\) complexes (elements) \(\Phi' \varphi\) in which the \(f'_r\) complexes (elements, roots) contained in \(\Phi' \varphi_r^{-1} \Psi\) pass cyclically into one another.

\NFolio{F50}{698}\Head{\SecMark{F50-s4}{§ 4}§ 4.}
I will now take the concept of a \emph{class} of substitutions more narrowly than in \Go{en-F50-s1}{§ 1}, by putting a particular group \(\mathfrak{H}\) throughout in place of the group \(\mathfrak{S}\) that comprises all substitutions. Two substitutions \(A\) and \(B\) of the group \(\mathfrak{H}\) will be called conjugate if there is in \(\mathfrak{H}\) a substitution \(H\) that satisfies the equation \(H^{-1}AH = B\). The totality of the substitutions of \(\mathfrak{H}\) that are conjugate to a given one I call a \emph{class} of substitutions of the group \(\mathfrak{H}\). Any two conjugate substitutions are also similar, but two similar substitutions of \(\mathfrak{H}\) are not always conjugate. If a substitution of a class consists of \(e\) cycles of \(f_1,\penalty300  f_2,\penalty300  \cdots f_e\) elements, then these numbers are indeed invariants of the class, but they are not all of its invariants.

If \(l\) is the number of classes and \(F\) a substitution of the \(\lambda\)\textsuperscript{th} class, and if \(H_1,\penalty300  H_2,\penalty300  \cdots H_h\) are the \(h\) substitutions of \(\mathfrak{H}\), then\FA{q-F50-4-10}
\[H_1^{-1}FH_1, \quad H_2^{-1}FH_2, \cdots \quad H_h^{-1}FH_h\tag{10.}\]
are all the substitutions of the \(\lambda\)\textsuperscript{th} class. If \(v_\lambda\) of them are equal to \(F\), so that there are \(v_\lambda\) substitutions in \(\mathfrak{H}\) commuting with \(F\), then these \(h\) substitutions are equal to one another in sets of \(v_\lambda\). If \(h_\lambda\) is the number of distinct substitutions of the \(\lambda\)\textsuperscript{th} class, then therefore \(h = v_\lambda h_\lambda\). Since \(v_\lambda\) denotes the number of transformations of any substitution of the \(\lambda\)\textsuperscript{th} class into itself, \(\frac{1}{v_\lambda}\) was called by \textsc{Eisenstein} (\textsc{Crelle's} Journal vol. 35, p. 120) the \emph{density} of the \(\lambda\)\textsuperscript{th} class.

Now let \(\Omega\) be a normal field of degree \(h\), that is, one whose conjugate fields are identical with it, and let \(\mathfrak{o}\) be the species of all integers in \(\Omega\). If \(\mathfrak{p}\) is a prime ideal in \(\mathfrak{o}\), I call a polynomial in several independent variables \(u_1,\penalty300  u_2,\penalty300  u_3,\penalty300  \cdots\) whose coefficients are integers in \(\mathfrak{o}\) divisible by \(\mathfrak{p}\) if all its coefficients are divisible by \(\mathfrak{p}\). Arrange the terms of such a polynomial so that \(\omega u_1^a u_2^b u_3^c \cdots\) stands before \(\omega' u_1^{a'} u_2^{b'} u_3^{c'} \cdots\) if the first of the differences \(a - a'\), \(b - b'\), \(c - c'\), \(\cdots\) that does not vanish is positive (cf. \textsc{Gauss'} Werke, vol. 3, p. 36). Then the leading term of the product of several polynomials is equal to the product of the leading terms of the individual factors. So if in each factor one omits the terms divisible by \(\mathfrak{p}\), the leading term of the product is not divisible by \(\mathfrak{p}\), provided that in none of the factors all coefficients are divisible by \(\mathfrak{p}\). Therefore a product of several polynomials cannot be divisible by \(\mathfrak{p}\) unless one of the factors is divisible by \(\mathfrak{p}\).

\NFolio{F50}{699}Let \(\mathfrak{H}\) be the group of the \(h\) substitutions that carry the field \(\Omega\) into the \(h\) conjugate fields. When a number \(\omega\) is carried into \(\omega'\) by the substitution \(H\) of the group \(\mathfrak{H}\), I will set \(\omega' = \omega_H\). If \(H_1,\penalty300  H_2,\penalty300  \cdots H_h\) are the substitutions of \(\mathfrak{H}\), if \(\omega_1,\penalty300  \omega_2,\penalty300  \cdots \omega_h\) form a basis of the species \(\mathfrak{o}\), and if \(\omega_\beta^{(\alpha)} = (\omega_\beta)_{H_\alpha}\), then the coefficients of the polynomial
\[\prod\limits_{\alpha}{}_1^h (u - u_1 \omega_1^{(\alpha)} - u_2 \omega_2^{(\alpha)} - \cdots - u_h \omega_h^{(\alpha)}) = \varphi(u, u_1, u_2, \cdots u_h)\]
are rational integers. Furthermore, in the expansion of
\[\varphi(u_1 \omega_1 + u_2 \omega_2 + \cdots + u_h \omega_h, u_1, u_2, \cdots u_h)\]
in powers of \(u_1,\penalty300  u_2,\penalty300  \cdots u_h\) all coefficients are equal to zero. One can therefore replace each single coefficient by its \(p\)\textsuperscript{th} power, and so finds, if \(p\) is the rational prime number divisible by \(\mathfrak{p}\),
\[\varphi(u_1 \omega_1^p + \cdots + u_h \omega_h^p, u_1, u_2, \cdots u_h) \equiv 0 \pmod{p},\]
and thus
\[\prod \left( u_1 (\omega_1^p - \omega_1^{(\alpha)}) + \cdots + u_h (\omega_h^p - \omega_h^{(\alpha)}) \right) \equiv 0 \pmod{\mathfrak{p}}.\]

It follows that one of the factors of this product must be divisible by \(\mathfrak{p}\); there must therefore be in the group \(\mathfrak{H}\) a substitution \(F\) for which
\[\omega_1^p \equiv (\omega_1)_F, \quad \omega_2^p \equiv (\omega_2)_F, \cdots \quad \omega_h^p \equiv (\omega_h)_F,\]
and hence also, if \(x_1,\penalty300  x_2,\penalty300  \cdots x_h\) are rational integers,
\[(x_1 \omega_1 + \cdots + x_h \omega_h)^p \equiv (x_1 \omega_1 + \cdots + x_h \omega_h)_F.\]
It is also easy to see that there cannot be more than one such substitution if \(p\) does not divide the fundamental number of the field. Now since every integer \(\omega\) of the species \(\mathfrak{o}\) can be brought to the form
\[x_1 \omega_1 + \cdots + x_h \omega_h,\]
there is in the group \(\mathfrak{H}\) a substitution \(F\) such that every number \(\omega\) in \(\mathfrak{o}\) satisfies the congruence
\[\omega^p \equiv \omega_F \pmod{\mathfrak{p}}.\tag{11.}\]
I will say that the substitution \(F\) and the prime ideal \(\mathfrak{p}\) \emph{correspond} to each other.

This theorem forms the basis of the paper by \textsc{Dedekind} mentioned at the beginning, \emph{Zur Theorie der Ideale.} He himself, as he wrote to me on June 14, 1882, derived it from the existence, which is easy to prove, of an integer \(\theta\) that, if \(f\) is the degree of \(\mathfrak{p}\), satisfies \(\pmod{\mathfrak{p}}\) an irreducible congruence of degree \(f\) with rational coefficients, and that can at the same time be chosen so that it is \NFolio{F50}{700}not divisible by \(\mathfrak{p}\), but is divisible by every other prime ideal that divides \(p\).

I communicated the above proof to \textsc{Stickelberger} in November 1880. The principle on which it rests, the use of polynomials in several variables, was chosen by \textsc{Kronecker} as the foundation of the theory of ideals in the Festschrift \emph{Grundzüge einer arithmetischen Theorie der algebraischen Grössen} \textup{[Foundations of an Arithmetic Theory of Algebraic Quantities]}, which appeared in 1882.

If \(\mathfrak{p}_{H_\alpha} = \mathfrak{p}_\alpha\), then the product of the \(h\) prime ideals conjugate to \(\mathfrak{p}\) is
\[\mathfrak{p}_1 \mathfrak{p}_2 \cdots \mathfrak{p}_h = N(\mathfrak{p}_\alpha) = p^f.\]

If \(h = ef\), and if \(p\) does not divide the discriminant \(d\) of the field \(\Omega\), then these \(h\) ideals are equal to one another in sets of \(f\), and if, say, \(\mathfrak{p}_1,\penalty300  \mathfrak{p}_2,\penalty300  \cdots \mathfrak{p}_e\) are distinct, then
\[\mathfrak{o}p = \mathfrak{p}_1 \mathfrak{p}_2 \cdots \mathfrak{p}_e. \tag{12.}\]

If the substitution \(F\) corresponds to the prime ideal \(\mathfrak{p}\), then the substitution \(H_\alpha^{-1}FH_\alpha\) corresponds to the prime ideal \(\mathfrak{p}_\alpha\). To the prime ideals that divide \(p\) there correspond, therefore, the substitutions \Go{en-q-F50-4-10}{(10.)}, that is, all the substitutions of the class to which \(F\) belongs. I therefore say that this class of substitutions of the group \(\mathfrak{H}\) corresponds to the rational prime number \(p\). The task now is the converse one: given a class of substitutions, to determine the density of the corresponding prime numbers.

\Head{\SecMark{F50-s5}{§ 5}§ 5.}
Let \(\mathfrak{G}\) be a group of order \(g\), a divisor of \(\mathfrak{H}\), and \(\xi\) a number in \(\mathfrak{o}\) that is left unchanged by the substitutions of \(\mathfrak{G}\) and only by these. If the \(\frac{h}{g} = n\) substitutions of \(\mathfrak{H}\) that are distinct with respect to \(\mathfrak{G}\) carry \(\xi\) into \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n\), then
\[\prod (x - \xi_\nu) = \Psi(x)\]
is the irreducible function with rational coefficients that vanishes for \(x = \xi\).

Let \(p\) be a prime number that divides neither the discriminant \(d'\) of this function nor \(d\), and let \(\mathfrak{p}\) be a prime ideal contained in \(p\). If \(\Psi(a) \equiv 0 \pmod{p}\) for a rational integer \(a\), then \(\prod (a - \xi_\nu) \equiv 0 \pmod{\mathfrak{p}}\), and consequently one of the factors of this product must be divisible by \(\mathfrak{p}\), and only one, because \(d'\), and so also \(\xi_\mu - \xi_\nu\), is not divisible by \(\mathfrak{p}\). If \(\xi_\nu \equiv a \pmod{\mathfrak{p}}\), then \(\xi_\nu^p \equiv \xi_\nu \pmod{\mathfrak{p}}\). Conversely, it follows from this congruence, or \(\xi_\nu (\xi_\nu - 1)(\xi_\nu - 2) \cdots (\xi_\nu - p + 1) \equiv 0\), that \(\xi_\nu\) is congruent to a rational number \(a \pmod{\mathfrak{p}}\), and that this number satisfies \NFolio{F50}{701}the congruence \(\Psi(a) \equiv 0 \pmod{p}\). The number of real roots of this congruence is therefore equal to the number of those among the numbers \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n\) that satisfy the congruence \(\xi_\nu^p \equiv \xi_\nu \pmod{\mathfrak{p}}\). If \(\xi_{H_\alpha} = \xi_\alpha\) and
\[\Pi_1^h (x - \xi_\alpha) = \Phi(x),\]
then\FA{q-F50-5-13}
\[\Phi(x) = \left(\Psi(x)\right)^g, \tag{13.}\]
and therefore the number \(\nu_p\) of real roots of the congruence \(\Phi(x) \equiv 0 \pmod{p}\) is equal to the number of those among the numbers \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_h\) that satisfy the congruence \(\xi_\alpha^p \equiv \xi_\alpha \pmod{\mathfrak{p}}\). If \(F\) is the substitution of \(\mathfrak{H}\) corresponding to the prime ideal \(\mathfrak{p}\), then \(\xi_{H_\alpha}^p \equiv \xi_{H_\alpha F} \pmod{\mathfrak{p}}\). So for \(\xi_{H_\alpha}^p \equiv \xi_{H_\alpha}\) to hold, we must have \(\xi_{H_\alpha F} = \xi_{H_\alpha}\), and consequently \(H_\alpha F\) and \(H_\alpha\) must be equal to each other with respect to \(\mathfrak{G}\). The number \(\nu_p\) therefore tells how many of the \(h\) substitutions
\[H_1 F H_1^{-1}, H_2 F H_2^{-1}, \cdots H_h F H_h^{-1}\]
belong to the group \(\mathfrak{G}\). If \(F\) is a substitution of the \(\lambda\)\textsuperscript{th} class, this sequence represents all the substitutions of the \(\lambda\)\textsuperscript{th} class, each of them \(\frac{h}{h_\lambda}\) times. So if there are \(g_\lambda\) substitutions of the \(\lambda\)\textsuperscript{th} class in \(\mathfrak{G}\), then \(g_\lambda \frac{h}{h_\lambda}\) of those \(h\) substitutions are contained in \(\mathfrak{G}\), and consequently\FA{q-F50-5-14}
\[\nu_p = g_\lambda \frac{h}{h_\lambda}. \tag{14.}\]

Furthermore, by formula \Go{en-q-F50-5-13}{(13.)} the number of irreducible factors of \(\Phi(x)\) is equal to\FA{q-F50-5-15}
\[m = g = \sum\limits_{\lambda}{}_1^l g_\lambda. \tag{15.}\]

If \(p_\lambda\) runs through all rational prime numbers that correspond to the \(\lambda\)\textsuperscript{th} class of substitutions, then formulas \Go{en-q-F50-0-1}{(1.)}, \Go{en-q-F50-5-14}{(14.)} and \Go{en-q-F50-5-15}{(15.)} therefore give
\[\sum\limits_{\lambda}{}_1^l \frac{h}{h_\lambda} g_\lambda (\sum p_\lambda^{-1-w}) = (\sum\limits_{\lambda}{}_1^l g_\lambda) \log \left(\frac{1}{w}\right) + \mathfrak{P}(w).\]

By putting here for \(\mathfrak{G}\) all cyclic subgroups of \(\mathfrak{H}\) in turn, one gets a series of equations, but these are not sufficient to allow the conclusion that\FA{q-F50-5-16}
\[\sum p_\lambda^{-1-w} = \frac{h_\lambda}{h} \log \left(\frac{1}{w}\right) + \mathfrak{P}_\lambda(w).\tag{16.}\]
The partial equations into which that relation breaks up are found by the following consideration: If \(r\) is relatively prime to \(f\), then the substitutions \(F\) and \(F^r\) are similar in the sense of \Go{en-F50-s1}{§ 1}, but not necessarily conjugate with respect to \(\mathfrak{H}\). If they are not conjugate, they belong to two \NFolio{F50}{702}different classes, say the \(\lambda\)\textsuperscript{th} and the \(\mu\)\textsuperscript{th} class. Since \(F\) is also a power of \(F^r\), every substitution of \(\mathfrak{H}\) that commutes with one of these two substitutions also commutes with the other. Consequently \(v_\lambda = v_\mu\), and so also \(h_\lambda = h_\mu\). Furthermore, the group \(\mathfrak{G}\) contains either neither of the two substitutions \(H_\alpha F H_\alpha^{-1}\) and \(H_\alpha F^r H_\alpha^{-1} = (H_\alpha F H_\alpha^{-1})^r\) or both, and hence also \(g_\lambda = g_\mu\). Letting \(r\) run through the \(\varphi(f)\) numbers that are relatively prime to \(f\), I unite the classes to which the powers \(F^r\) belong into a division. Such a division can also be found as follows: Take a cyclic subgroup of \(\mathfrak{H}\) and the groups conjugate to it. If \(f\) is its order, take in the system of these groups the elements whose order is equal to \(f\).

Now if the \(l\) classes break up into \(m\) divisions, I imagine the notation chosen so that the classes \(1,\penalty300  2,\penalty300  \cdots m\) all belong to different divisions, and let these \(m\) classes be arranged in the same way as in \Go{en-F50-s1}{§ 1}. If the \(\mu\)\textsuperscript{th} division contains, besides the class \(\mu\), also the classes \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\), then \(g_\mu = g_\alpha = g_\beta = g_\gamma \cdots\).

So if \(k_\mu\) is the number of classes united in the \(\mu\)\textsuperscript{th} division, then \(g_\mu + g_\alpha + g_\beta + g_\gamma \cdots = k_\mu g_\mu\). Now if \(p_\mu\) runs through the prime numbers that correspond to all the classes united in the \(\mu\)\textsuperscript{th} division, then
\[\sum\limits_{\mu}{}_1^m \frac{h}{h_\mu} g_\mu (\sum p_\mu^{-1-w}) = (\sum\limits_{\mu}{}_1^m g_\mu k_\mu) \log \left(\frac{1}{w}\right) + \mathfrak{P}(w),\]
and from this it follows, as in \Go{en-F50-s2}{§ 2},
\[\sum p_\mu^{-1-w} = \frac{h_\mu}{h} k_\mu \log \left(\frac{1}{w}\right) + \mathfrak{P}_\mu(w). \tag{17.}\]

The result is therefore:

IV. \emph{If in the group \(\mathfrak{H}\) the substitution \(F\) has order \(f\), and if \(r\) runs through the \(\varphi(f)\) numbers relatively prime to \(f\), then the number of distinct substitutions of \(\mathfrak{H}\) that are conjugate to the \(\varphi(f)\) powers \(F^r\) is proportional to the density of the rational prime numbers that correspond to these classes of substitutions.}

If one succeeded in proving formula \Go{en-q-F50-5-16}{(16.)}, the density of the prime numbers \(p_\lambda\) that correspond to the \(\lambda\)\textsuperscript{th} class of substitutions would have the simple expression
\[D_\lambda = \frac{h_\lambda}{h} = \frac{1}{v_\lambda},\tag{18.}\]
and so the following theorem would hold:

V. \emph{To every class of substitutions of the group \(\mathfrak{H}\) there correspond infinitely many rational prime numbers. Their density is proportional to the number of distinct substitutions of the class.}

\NFolio{F50}{703}Or:

\emph{The density of the prime numbers that correspond to a class of substitutions of the group \(\mathfrak{H}\) is equal to the density of the class.}

To the prime ideals \(\mathfrak{p}_1,\penalty300  \mathfrak{p}_2,\penalty300  \cdots \mathfrak{p}_h\) there correspond in turn the substitutions \Go{en-q-F50-4-10}{(10.)}, of which \(v_\lambda\) are equal to \(F\). Among the distinct prime factors \(\mathfrak{p}_1,\penalty300  \mathfrak{p}_2,\penalty300  \cdots \mathfrak{p}_e\) of \(p\) there are consequently \(\frac{v_\lambda}{f}\) that correspond to the substitution \(F\). Hence if one includes each prime number \(p\) in the series \(\sum p_\lambda^{-1-w}\) not once, but as many times as there are prime ideals dividing \(p\) that correspond to the substitution \(F\), then
\[\sum \frac{v_\lambda}{f} p_\lambda^{-1-w} = \frac{1}{f} \log \left(\frac{1}{w}\right) + \mathfrak{P}(w).\]

VI. \emph{To every substitution of the group \(\mathfrak{H}\) there correspond infinitely many prime ideals. Their density is equal to the reciprocal of the order of the substitution.}

\UnitStart{F91}{1}{1896d. Group Characters}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1896, pp.~985–1021}
\NFolio{F91}{985}\ChapTitle{On Group Characters}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
\Center{(Presented on July 16 [see above, p. 837].)}
\ShortRule
In proving the theorem that every linear function of one variable represents infinitely many prime numbers if its coefficients are relatively prime integers, \textsc{Dirichlet} used for the first time certain systems of roots of unity. They also occur in the closely related question of the number of ideal classes in a cyclotomic field (cf. \textsc{Dedekind's} remark in \textsc{Dirichlet's} Vorlesungen über Zahlentheorie \textup{[Lectures on Number Theory]}, 4th ed., p. 625), as well as in the generalization of that theorem to quadratic forms and in the investigations on the division of these forms into genera. The characteristic property of these expressions is, according to \textsc{Dedekind}, that they are quantities \(\chi(n)\) depending on a variable positive integer \(n\) which have only a finite number of values and satisfy the condition
\[\chi(m)\chi(n) = \chi(mn).\]
As he explains in purely abstract form, one can assign to the elements \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) of every finite group \(\mathfrak{H}\) of commuting elements (\textsc{Abel}ian group) roots of unity \(\chi(A),\penalty300  \chi(B),\penalty300  \chi(C),\penalty300  \cdots\) of this kind, which satisfy the equations
\[\chi(A)\chi(B) = \chi(AB)\]
and which he called, following \textsc{Gauss}, the \emph{characters of the group}.

By a \emph{character} of a quadratic form \textsc{Gauss}, \emph{Disqu. arithm.} Art. 230, understands a relation of the numbers that can be represented by the form to the odd prime numbers \(p\) (or 4 or 8) that divide its determinant. He expresses that relation by the signs \(Rp\) and \(Np\). These symbols \textsc{Dirichlet}, \emph{Recherches sur diverses applications de l'analyse infinitésimale à la théorie des nombres} \textup{[Investigations on Various Applications of Infinitesimal Analysis to the Theory of Numbers]}, \Go{en-F91-s3}{§ 3} (\textsc{Crelle's} Journal vol. 19), replaces by the \textsc{Legendre} (and \textsc{Jacobi}) symbol \(\left(\frac{m}{p}\right)\), which (next to the resolvent of \textsc{Lagrange}) is probably the oldest example of the use of characters of commutative \NFolio{F91}{986}groups. The advantage of this change is that the genus characters of \textsc{Gauss} are only relations, but those of \textsc{Dirichlet} are numbers, with which one can calculate. Thus the composition of the characters that corresponds to the composition of the genera (Art. 246 to 248) is replaced by the multiplication of these characteristic numbers\Fn{I take the remarks in this paragraph from a letter of \textsc{Dedekind's} of July 8, 1896.}.

The number \(h\) of the characters of an \textsc{Abel}ian group \(\mathfrak{H}\) is equal to the order of the group. One can get the \(h\) characters by representing the elements of \(\mathfrak{H}\) by a basis of independent elements and assigning to each basis element an arbitrary root of unity whose degree is equal to the order of the element. They can be assigned (in more than one way) to the elements of the group and can accordingly be denoted by \(\chi_B(A)\). Since the product of two characters is again a character, they form a group, and this group is isomorphic to \(\mathfrak{H}\). Their relations to the subgroups of \(\mathfrak{H}\) have been discussed most fully by \textsc{Weber} (\emph{Theorie der \textsc{Abel}'schen Zahlkörper} \textup{[Theory of Abelian Number Fields]}, I. \Go{en-F91-s3}{§ 3}, IV. \Go{en-F91-s2}{§ 2} and \Go{en-F91-s3}{3}, Acta Math. vol. 8 and 9).

In April of this year \textsc{Dedekind} told me of a problem that he had come upon in the year 1880. Since it belonged to the theory of groups as well as to the theory of determinants, it might well, in his opinion, interest me, while for himself going into it more closely would lead too far away from his arithmetical investigations. Its solution, which I hope to be able to communicate soon, led me to a generalization of the concept of characters to arbitrary finite groups. This concept I want to develop here, in the belief that its introduction should substantially advance and enrich the theory of groups. The theory of characters gains a special interest, moreover, from its remarkable relations to the theory of the complex quantities formed from several principal units.

\Head{\SecMark{F91-s1}{§ 1}§ 1.}
Two elements \(A\) and \(B\) of a finite group \(\mathfrak{H}\) are called \emph{conjugate} (with respect to \(\mathfrak{H}\)) if there is in \(\mathfrak{H}\) an element \(T\) that satisfies the condition \(T^{-1}AT = B\). If two elements are conjugate to a third, they are also conjugate to each other. Hence the \(h\) elements of \(\mathfrak{H}\) can be divided into \emph{classes of conjugate elements}, a division that I have used to advantage several \NFolio{F91}{987}times, especially in my new proof of \textsc{Sylow}'s theorem, \textsc{Crelle's} Journal vol. 100. The principal element \(E\) forms a class by itself, the \emph{principal class.} Let it be denoted by \((0)\) and the others by \((1),\penalty300  (2),\penalty300  \cdots (k-1)\), if \(k\) is the number of classes. If \(A\) is any element of the \(\alpha\)\textsuperscript{th} class, then the elements of \(\mathfrak{H}\) that commute with \(A\) form a group contained in \(\mathfrak{H}\). If \(\frac{h}{h_\alpha}\) is its order, then \(h_\alpha\) is the number of distinct elements of the \(\alpha\)\textsuperscript{th} class, and so \(h_0 = 1\). Since every element of \(\mathfrak{H}\) belongs to one and only one of these \(k\) classes,\FA{q-F91-1-1}
\[\sum h_\alpha = h. \tag{1.}\]

The number of classes \(k\) can also be found as follows: While each of the two variable elements \(R\) and \(S\) runs through the \(h\) elements of \(\mathfrak{H}\) independently of the other, count how often \(SR = RS\). If we put for \(R\) a definite element of the \(\alpha\)\textsuperscript{th} class, there are \(\frac{h}{h_\alpha}\) elements \(S\) that commute with \(R\). So if we put for \(R\) each of the \(h_\alpha\) elements of the \(\alpha\)\textsuperscript{th} class in turn, we get \(\frac{h}{h_\alpha} h_\alpha\) solutions of that equation. Since this number is the same for each of the \(k\) classes, \(hk\) is the number of solutions of the equation \(SR = RS\).

If \(A\) runs through the \(h_\alpha\) elements of the \(\alpha\)\textsuperscript{th} class, then \(A^{-1}\) also runs through all the elements of a class. Let it be called the \emph{inverse class} of \((\alpha)\) and be denoted by \((\alpha')\). Inverse classes contain equally many elements,
\[h_{\alpha'} = h_\alpha. \tag{2.}\]
If, as for example with the principal class, \((\alpha') = (\alpha)\), then the \(\alpha\)\textsuperscript{th} class is called \emph{two-sided}.

Let \((\alpha),\penalty300  (\beta),\penalty300  (\gamma)\) be any three classes, distinct or equal. If \(A\) runs through the \(h_\alpha\) distinct elements of the \(\alpha\)\textsuperscript{th} class, \(B\) through the \(h_\beta\) elements of the \(\beta\)\textsuperscript{th} and \(C\) through the \(h_\gamma\) elements of the \(\gamma\)\textsuperscript{th}, then the number \(h_{\alpha\beta\gamma}\) (which can also be zero) is to indicate how many of the \(h_\alpha h_\beta h_\gamma\) elements \(ABC\) are equal to the principal element, that is, satisfy the equation\FA{q-F91-1-3}
\[ABC = E.\tag{3.}\]
Since then \(AB = C^{-1}\), \(h_{\alpha\beta\gamma}\) also indicates how many of the \(h_\alpha h_\beta\) elements \(AB\) belong to the class \((\gamma')\). Equation \Go{en-q-F91-1-3}{(3.)} is identical with \(BCA = E\) and \(CAB = E\). Hence also \(h_{\alpha\beta\gamma}\) of the \(h_\beta h_\gamma\) products \(BC\) are contained in \((\alpha')\), and \(h_{\alpha\beta\gamma}\) of the \(h_\gamma h_\alpha\) products \(CA\) in \((\beta')\). Therefore \(h_{\alpha\beta\gamma}\) is not greater than the smallest of the three numbers \(h_\beta h_\gamma\), \(h_\gamma h_\alpha\) and \(h_\alpha h_\beta\).

\NFolio{F91}{988}Now the two elements \(AB\) and
\[BA = A^{-1}(AB)A = B(AB)B^{-1}\tag{4.}\]
are conjugate. Hence either both belong to the class \((\gamma')\) or neither does. Therefore \(h_{\beta\alpha\gamma} = h_{\alpha\beta\gamma}\). Together with the remarks above it follows from this that the number \(h_{\alpha\beta\gamma}\) remains unchanged under every interchange of the three indices. Since equation \Go{en-q-F91-1-3}{(3.)} also implies \(C^{-1}B^{-1}A^{-1} = E\), we have\FA{q-F91-1-5}
\[h_{\alpha'\beta'\gamma'} = h_{\alpha\beta\gamma}. \tag{5.}\]

If in equation \Go{en-q-F91-1-3}{(3.)} we put for \(A\) a definite element of the \(\alpha\)\textsuperscript{th} class, while \(B\) and \(C\) remain variable just as above, let the equation have \(m\) solutions. If \(A' = T^{-1}AT\) is any other definite element of the \(\alpha\)\textsuperscript{th} class, and if we put \(B' = T^{-1}BT\) and \(C' = T^{-1}CT\), then also \(A'B'C' = E\). Now \(B'\) runs through the \(h_\beta\) elements of the \(\beta\)\textsuperscript{th} class at the same time as \(B\), and \(C'\) through the \(h_\gamma\) elements of the \(\gamma\)\textsuperscript{th} class at the same time as \(C\). Hence this equation too has \(m\) solutions. So if in \Go{en-q-F91-1-3}{(3.)} we put for \(A\) the \(h_\alpha\) elements of the \(\alpha\)\textsuperscript{th} class in turn, it has altogether \(h_\alpha m = h_{\alpha\beta\gamma}\) solutions. In the same way that equation has \(\frac{h_{\alpha\beta\gamma}}{h_\beta}\) solutions if \(B\) is a definite element of the \(\beta\)\textsuperscript{th} class, while \(A\) and \(C\) are variable elements of the \(\alpha\)\textsuperscript{th} and the \(\gamma\)\textsuperscript{th} class. Therefore \(h_{\alpha\beta\gamma}\) is divisible by each of the three numbers \(h_\alpha,\penalty300  h_\beta,\penalty300  h_\gamma\), and so also by their least common multiple.

If we put for \(A\) the \(h_\alpha\) elements of the \(\alpha\)\textsuperscript{th} class in turn and for \(B\) the \(h_\beta\) elements of the \(\beta\)\textsuperscript{th} class, we get \(h_\alpha h_\beta\) elements \(AB\), which need not be distinct. Each of them belongs either to the class \((0)\) or to the class \((1)\) \(\ldots\) or to the class \((k-1)\). Hence\FA{q-F91-1-6}
\[\sum\limits_{\gamma} h_{\alpha\beta\gamma} = h_\alpha h_\beta. \tag{6.}\]

What we have done for three classes can be carried out in the same way for any number of classes. Let \((\alpha),\penalty300  (\beta),\penalty300  (\gamma),\penalty300  (\delta)\), say, be four classes, distinct or equal, and let \(h_{\alpha\beta\gamma\delta}\) be the number of solutions of the equation\FA{q-F91-1-7}
\[ABCD = E, \tag{7.}\]
where \(A\) (resp. \(B,\penalty300  C,\penalty300  D\)) runs through the \(h_\alpha\) (resp. \(h_\beta,\penalty300  h_\gamma,\penalty300  h_\delta\)) elements of the class \((\alpha)\) (resp. \((\beta),\penalty300  (\gamma),\penalty300  (\delta)\)). Then also \(BCDA = CDAB = DABC = E\), so that \(h_{\alpha\beta\gamma\delta}\) remains unchanged under cyclic interchange of the indices. Furthermore \(BCD = A^{-1}\), \(CDA = B^{-1}\), and so on. Therefore \(h_{\alpha\beta\gamma\delta}\) indicates how many of the \(h_\beta h_\gamma h_\delta\) elements \(BCD\) belong to the class \((\alpha')\), or how many of the \(h_\gamma h_\delta h_\alpha\) elements \(CDA\) belong to the class \((\beta')\). Consequently \(h_{\alpha\beta\gamma\delta}\) is not greater than the smallest of the four numbers \(h_\beta h_\gamma h_\delta\), \(h_\gamma h_\delta h_\alpha\), \NFolio{F91}{989}\(h_\delta h_\alpha h_\beta\), \(h_\alpha h_\beta h_\gamma\). If \(B\) is a fixed element of the \(\beta\)\textsuperscript{th} class, while \(A,\penalty300  C,\penalty300  D\) run through the \(\alpha\)\textsuperscript{th}, \(\gamma\)\textsuperscript{th}, \(\delta\)\textsuperscript{th} class, then equation \Go{en-q-F91-1-7}{(7.)} has only \(\frac{h_{\alpha\beta\gamma\delta}}{h_\beta}\) solutions. Accordingly \(h_{\alpha\beta\gamma\delta}\) is divisible by each of the four numbers \(h_\alpha,\penalty300  h_\beta,\penalty300  h_\gamma,\penalty300  h_\delta\). Finally
\[\sum\limits_{\delta} h_{\alpha\beta\gamma\delta} = h_\alpha h_\beta h_\gamma. \tag{8.}\]

If \(A,\penalty300  B,\penalty300  C,\penalty300  D\) is a solution of equation \Go{en-q-F91-1-7}{(7.)}, and if we put
\[B^{-1}AB = A', \qquad BA'B^{-1} = A,\]
then \(BA'CD = E\). Since \(A'\), just like \(A\), belongs to the \(\alpha\)\textsuperscript{th} class, the solutions of this equation and those of equation \Go{en-q-F91-1-7}{(7.)} can in this way be paired off with one another, one to one. Therefore \(h_{\beta\alpha\gamma\delta} = h_{\alpha\beta\gamma\delta}\). In this way one sees that \(h_{\alpha\beta\gamma\delta}\) remains unchanged under every interchange of the four indices. Hence also
\[h_{\alpha'\beta'\gamma'\delta'} = h_{\alpha\beta\gamma\delta}. \tag{9.}\]

For \(n\) classes \((\alpha),\penalty300  (\beta),\penalty300  (\gamma),\penalty300  \cdots (\nu)\) the number \(h_{\alpha\beta\gamma\cdots\nu}\) has the same meaning and the analogous properties. For the case \(n = 1\) this symbol will not be used, but it will still be used for \(n = 2\). So \(h_{\alpha\beta}\) is the number of solutions of the equation \(AB = E\) or \(B = A^{-1}\). Accordingly, if \((\alpha)\) and \((\beta)\) are not inverse classes, then \(h_{\alpha\beta} = 0\). But if \((\beta) = (\alpha')\), then\FA{q-F91-1-10}
\[h_{\alpha\alpha'} = h_\alpha = h_{\alpha'}. \tag{10.}\]
If \(\nu = 0\), then \(h_{\alpha\beta\gamma\cdots\mu 0}\) is the number of solutions of the equation \(ABC \cdots ME = E\). Hence
\[h_{\alpha\beta\gamma\cdots\mu 0} = h_{\alpha\beta\gamma\cdots\mu}. \tag{11.}\]
In particular\FA{q-F91-1-12}
\[h_{\alpha\beta 0} = h_{\alpha\beta}, \tag{12.}\]
and so it is zero except when \((\beta) = (\alpha')\), but then equal to \(h_\alpha\).

\Head{\SecMark{F91-s2}{§ 2}§ 2.}
The most important property of the numbers \(h_{\alpha\beta\gamma}\) is found by splitting the equation \(ABCD = E\) into the two equations
\[AB = L^{-1}, \qquad CD = L.\]
If we put for \(L\) a definite element of the \(\lambda\)\textsuperscript{th} class, then the first equation has \(\frac{h_{\alpha\beta\lambda}}{h_\lambda}\) solutions, the second \(\frac{h_{\lambda'\gamma\delta}}{h_\lambda}\). This gives \(\frac{h_{\alpha\beta\lambda} h_{\lambda'\gamma\delta}}{h_\lambda^2} = m_\lambda\) solutions of equation \Go{en-q-F91-1-7}{(7.)} \Go{en-F91-s1}{§ 1}. If we put for \(L\) each of the \(h_\lambda\) elements of the \(\lambda\)\textsuperscript{th} class in turn, \NFolio{F91}{990}we get \(h_\lambda m_\lambda\) solutions, and if finally we put for \((\lambda)\) each of the \(k\) classes, we see that the equation has altogether\FA{q-F91-2-1}
\[h_{\alpha\beta\gamma\delta} = \sum\limits_{\lambda} \frac{1}{h_\lambda} h_{\alpha\beta\lambda} h_{\lambda'\gamma\delta}\tag{1.}\]
solutions. In the same way we find
\[h_{\alpha\beta\cdots\xi\eta\cdots\sigma\tau} = \sum\limits_{\lambda} \frac{1}{h_\lambda} h_{\alpha\beta\cdots\xi\lambda} h_{\lambda'\eta\cdots\sigma\tau}. \tag{2.}\]
If we also take into account equations \Go{en-q-F91-1-10}{(10.)} and \Go{en-q-F91-1-12}{(12.)}, \Go{en-F91-s1}{§ 1}, we can therefore put together all the numbers \(h_{\alpha\beta\gamma\cdots\nu}\) from the numbers \(h_{\alpha\beta\gamma}\).

The sum on the right-hand side of equation \Go{en-q-F91-2-1}{(1.)} consequently remains unchanged, not only if we interchange \(\alpha\) with \(\beta\) or \(\gamma\) with \(\delta\), but also if we interchange \(\beta\) with \(\delta\) or carry out any permutation whatever of the four numbers \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta\). The same reasoning is used by \textsc{Gauss}, \emph{Theoria residuorum biquadraticorum,} Comm. prima, § 17 (Ges. Werke vol. II, p. 81). So if for a moment we put
\[\frac{1}{h_\alpha} h_{\alpha'\beta\gamma} = a_{\alpha\beta\gamma},\]
then
\[a_{\alpha\beta\gamma} = a_{\alpha\gamma\beta}, \qquad \sum\limits_{\lambda} a_{\alpha\lambda\gamma} a_{\lambda\beta\delta} = \sum\limits_{\lambda} a_{\alpha\lambda\delta} a_{\lambda\beta\gamma}. \tag{3.}\]
Hence one can apply to these quantities the theorems that \textsc{Weierstrass} and \textsc{Dedekind} developed in their papers \emph{Zur Theorie der aus \(n\) Haupteinheiten gebildeten complexen Grössen} \textup{[On the Theory of Complex Quantities Formed from \(n\) Principal Units]}, Göttinger Nachrichten 1884 and 1885, and which, since they form the foundation of this investigation, I have derived anew and generalized in my paper \emph{\Go{en-F49}{Über vertauschbare Matrizen}} (p. 601 of this volume): If the determinant of order \(k\) formed from the \(k^2\) quantities
\[p_{\alpha\beta} = \sum\limits_{\varkappa, \lambda} a_{\varkappa\lambda\alpha} a_{\lambda\varkappa\beta} = \sum\limits_{\varkappa, \lambda} a_{\varkappa\varkappa\lambda} a_{\lambda\alpha\beta}\]
is different from zero, then the equations
\[r_\beta r_\gamma = \sum\limits_{\alpha} a_{\alpha\beta\gamma} r_\alpha\]
have exactly \(k\) distinct solutions \(r_\alpha = r_\alpha^{(\varkappa)}\), and the determinant of order \(k\) formed from these solutions is different from zero. If \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\) are variables, and if we put \(a_{\alpha\beta} = \sum\limits_{\gamma} a_{\alpha\beta\gamma} x_\gamma\), then the determinant of order \(k\) is
\[|a_{\alpha\beta} - r e_{\alpha\beta}| = \prod\limits_{\varkappa} (r_0^{(\varkappa)} x_0 + \cdots + r_{k-1}^{(\varkappa)} x_{k-1} - r).\]
If \((s_\alpha^{(\varkappa)})\) is the system complementary to \((r_\alpha^{(\varkappa)})\), then the ratios of the \(k\) quantities
\[s_0 = s_0^{(\varkappa)}, \qquad s_1 = s_1^{(\varkappa)}, \cdots \qquad s_{k-1} = s_{k-1}^{(\varkappa)}\]
\NFolio{F91}{991}are completely determined by the linear equations
\[s_\alpha r = \sum\limits_{\beta} a_{\alpha\beta} s_\beta,\]
if in them we put \(r = r_0^{(\varkappa)} x_0 + \cdots + r_{k-1}^{(\varkappa)} x_{k-1}\) (pp. 613 and 614).

In the present case
\[p_{\alpha\beta} = \sum\limits_{\varkappa, \lambda} \frac{h_{\varkappa'\lambda\alpha} h_{\lambda'\varkappa\beta}}{h_\varkappa h_\lambda}.\]
Since \((\varkappa')\) runs through all \(k\) classes together with \((\varkappa)\), we can also replace \((\varkappa)\) by \((\varkappa')\) in this sum, and then get by \Go{en-q-F91-1-5}{(5.)}, \Go{en-F91-s1}{§ 1}\FA{q-F91-2-4}
\[p_{\alpha\beta'} = \sum\limits_{\varkappa, \lambda} \frac{h_{\varkappa\lambda\alpha} h_{\varkappa\lambda\beta}}{h_\varkappa h_\lambda}, \tag{4.}\]
and so
\[p_{\alpha\beta'} = p_{\beta\alpha'} = p_{\alpha'\beta} = p_{\beta'\alpha}. \tag{5.}\]
The determinant \(|p_{\alpha\beta'}|\) of order \(k\) arises from \(|p_{\alpha\beta}|\) by an interchange among the columns, and so differs from it at most in sign. Now consider the \(k\) quantities
\[\frac{h_{\varkappa\lambda 0}}{\sqrt{h_\varkappa h_\lambda}}, \qquad \frac{h_{\varkappa\lambda 1}}{\sqrt{h_\varkappa h_\lambda}}, \cdots \qquad \frac{h_{\varkappa\lambda, k-1}}{\sqrt{h_\varkappa h_\lambda}}.\]
If we put for \(\varkappa\) and for \(\lambda\) the values \(0,\penalty300  1,\penalty300  \cdots k-1\), we get a system of \(k^3\) quantities, arranged in \(k^2\) rows and \(k\) columns. From this system we can form a determinant of order \(k\) by selecting any \(k\) rows, and so in \(\binom{k^2}{k}\) ways. By the general multiplication theorem of the theory of determinants, the sum of the squares of all these determinants is, according to equation \Go{en-q-F91-2-4}{(4.)}, equal to \(|p_{\alpha\beta'}|\). If we put \(\varkappa = 0\) and \(\lambda' = 0,\penalty300  1,\penalty300  \cdots k-1\), we get a definite system of \(k\) rows. In the determinant formed from their elements, the elements of the diagonal \(\frac{h_{0\lambda'\lambda}}{\sqrt{h_\lambda}} = \sqrt{h_\lambda}\) are different from zero, the other elements zero. Consequently the determinant \(|p_{\alpha\beta}|\) of order \(k\) is different from zero.

Let \(f\) be a factor of proportionality, left undetermined for the time being, and
\[r_\alpha = \frac{h_\alpha \chi_\alpha}{f}.\]
Then the equations\FA{q-F91-2-6}
\[h_\beta h_\gamma \chi_\beta \chi_\gamma = f \sum\limits_{\alpha} h_{\alpha'\beta\gamma} \chi_\alpha\tag{6.}\]
have \(k\) distinct systems of solutions
\[\chi_\alpha = \chi_\alpha^{(\varkappa)}, \qquad f = f^{(\varkappa)} \qquad (\varkappa = 0, 1, \cdots k-1), \tag{7.}\]
\NFolio{F91}{992}and the determinant of order \(k\)\FA{q-F91-2-8}
\[|\chi_\alpha^{(\varkappa)}|\tag{8.}\]
is different from zero. Later I will make a definite choice of the factor \(f\), that is, of the \(k\) factors \(f^{(\varkappa)}\), and then call the quantities \(\chi_\alpha^{(\varkappa)}\) the \(k\) \emph{characters of the group} \(\mathfrak{H}\). \emph{A character} \(\chi\) is a system of \(k\) numbers \(\chi_0,\penalty300  \chi_1,\penalty300  \cdots \chi_{k-1}\), which correspond to the \(k\) classes \((0),\penalty300  (1),\penalty300  \cdots (k-1)\). The \(\varkappa\)\textsuperscript{th} character \(\chi^{(\varkappa)}\) is the system of the \(k\) numbers
\[\chi_0 = \chi_0^{(\varkappa)}, \quad \chi_1 = \chi_1^{(\varkappa)}, \cdots \quad \chi_{k-1} = \chi_{k-1}^{(\varkappa)} \qquad (\varkappa = 0, 1, \cdots k-1).\]
The meaning of equations \Go{en-q-F91-2-6}{(6.)} emerges from the following consideration: If \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\) and \(y_0,\penalty300  y_1,\penalty300  \cdots y_{k-1}\) are \(2k\) independent variables, and if
\[h_\gamma z_{\gamma'} = \sum\limits_{\alpha, \beta} h_{\alpha\beta\gamma} x_\alpha y_\beta\tag{9.}\]
are \(k\) bilinear functions of them, then
\[f \sum\limits_{\gamma} h_\gamma \chi_\gamma z_\gamma = f \sum\limits_{\alpha, \beta, \gamma} h_{\alpha\beta\gamma'} \chi_\gamma x_\alpha y_\beta = \sum\limits_{\alpha, \beta} h_\alpha \chi_\alpha x_\alpha h_\beta \chi_\beta y_\beta,\]
and so
\[f \left(\sum\limits_{\gamma} h_\gamma \chi_\gamma z_\gamma\right) = \left(\sum\limits_{\alpha} h_\alpha \chi_\alpha x_\alpha\right) \left(\sum\limits_{\beta} h_\beta \chi_\beta y_\beta\right). \tag{10.}\]
I now define a linear function \(\xi^{(\varkappa)}\) of \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\) corresponding to the character \(\chi^{(\varkappa)}\) by the equation\FA{q-F91-2-11}
\[\sum\limits_{\alpha} h_\alpha \chi_\alpha^{(\varkappa)} x_\alpha = f^{(\varkappa)} \xi^{(\varkappa)} \qquad (\varkappa = 0, 1, \cdots k-1). \tag{11.}\]
Then the determinant of order \(k\) is\FA{q-F91-2-12}
\[|\sum\limits_{\gamma} h_{\alpha\beta'\gamma} x_\gamma - h_{\alpha\beta'} r| = \prod\limits_{\varkappa} h_\varkappa (\xi^{(\varkappa)} - r). \tag{12.}\]
If we put \(x_1 = \cdots = x_{k-1} = 0\) and \(x_0 = 1\), then it follows that
\[(1 - r)^k = \prod\limits_{\varkappa} \left(\frac{\chi_0^{(\varkappa)}}{f^{(\varkappa)}} - r\right)\]
and therefore\FA{q-F91-2-13}
\[\chi_0^{(\varkappa)} = f^{(\varkappa)}, \qquad \chi_0 = f, \tag{13.}\]
since in equations that hold for every value of the upper index \(\varkappa\) I will also omit this index. (Cf. the discussion by \textsc{Dedekind} of many-valued systems of quantities, loc. cit., p. 144.) Accordingly equation \Go{en-q-F91-2-12}{(12.)} is in no way more general than the equation\FA{q-F91-2-14}
\[|\sum\limits_{\gamma} h_{\alpha\beta'\gamma} x_\gamma| = \prod\limits_{\varkappa} h_\varkappa \xi^{(\varkappa)}, \tag{14.}\]
because it arises from the latter when \(x_0\) is replaced by \(x_0 - r\). If we write the former in the form
\[\left|\sum\limits_{\gamma} \frac{h_{\alpha\beta'\gamma}}{h_\alpha} x_\gamma - \frac{h_{\alpha\beta'}}{h_\alpha} r\right| = \prod\limits_{\varkappa} (\xi^{(\varkappa)} - r),\]
\NFolio{F91}{993}then \(\frac{h_{\alpha\beta'}}{h_\alpha}\) is \(1\) in the elements of the diagonal and \(0\) in the others. Furthermore the quantities \(\frac{h_{\alpha\beta'\gamma}}{h_\alpha}\) are integers. So if we put all the variables \(x_\gamma = 0\) except one, the equation shows that the quantities
\[\frac{h_\alpha \chi_\alpha}{f}\tag{15.}\]
are algebraic integers.

\Head{\SecMark{F91-s3}{§ 3}§ 3.}
The elements of each row of the system \((s_\alpha^{(\varkappa)})\) complementary to \((r_\alpha^{(\varkappa)})\) are determined, up to a common factor, by the equations
\[\sum\limits_{\beta} \frac{h_{\alpha'\beta\gamma}}{h_\alpha} s_\beta = \frac{h_\gamma \chi_\gamma}{f} s_\alpha.\]
Because of the symmetry properties of the quantities \(h_{\alpha\beta\gamma}\) these equations are, by \Go{en-q-F91-2-6}{(6.)}, \Go{en-F91-s2}{§ 2}, satisfied by the values \(s_\beta = \chi_{\beta'}\). Hence \(s_\beta = \frac{e}{h} \chi_{\beta'}\), where \(e\) is a new factor of proportionality. Accordingly the two systems
\[\left(\frac{h_\alpha \chi_\alpha^{(\varkappa)}}{f^{(\varkappa)}}\right), \qquad \left(\frac{e^{(\varkappa)} \chi_{\alpha'}^{(\varkappa)}}{h}\right)\tag{1.}\]
are complementary. So we have the equations\FA{q-F91-3-2}
\[\sum\limits_{\alpha} h_\alpha \chi_\alpha^{(\varkappa)} \chi_{\alpha'}^{(\lambda)} = 0, \tag{2.}\]
if \(\varkappa\) and \(\lambda\) are different, but\FA{q-F91-3-3}
\[\sum\limits_{\alpha} h_\alpha \chi_\alpha^{(\varkappa)} \chi_{\alpha'}^{(\varkappa)} = \frac{h f^{(\varkappa)}}{e^{(\varkappa)}}. \tag{3.}\]

Furthermore\FA{q-F91-3-4}
\[\sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{f^{(\varkappa)}} \chi_\alpha^{(\varkappa)} \chi_\beta^{(\varkappa)} = \frac{h h_{\alpha\beta}}{h_\alpha h_\beta}, \tag{4.}\]
and so by \Go{en-q-F91-2-13}{(13.)}, \Go{en-F91-s2}{§ 2}, for \(\beta = 0\),\FA{q-F91-3-5}
\[\sum\limits_{\varkappa} e^{(\varkappa)} \chi_\alpha^{(\varkappa)} = 0, \tag{5.}\]
if \(\alpha\) is different from \(0\), whereas for \(\alpha = 0\)\FA{q-F91-3-6}
\[\sum\limits_{\varkappa} e^{(\varkappa)} f^{(\varkappa)} = h. \tag{6.}\]
Equation \Go{en-q-F91-3-3}{(3.)} I also write in the simpler form\FA{q-F91-3-7}
\[\sum\limits_{\alpha} h_\alpha \chi_\alpha \chi_{\alpha'} = \frac{hf}{e}\tag{7.}\]
and equation \Go{en-q-F91-3-2}{(2.)} in the form\FA{q-F91-3-8}
\[\sum\limits_{\alpha} h_\alpha \chi_\alpha \psi_{\alpha'} = 0, \tag{8.}\]
where \(\psi_\alpha\) denotes a character different from \(\chi_\alpha\).

\NFolio{F91}{994}By equation \Go{en-q-F91-1-5}{(5.)}, \Go{en-F91-s1}{§ 1} and \Go{en-q-F91-2-6}{(6.)}, \Go{en-F91-s2}{§ 2} we have
\[h_\alpha h_\gamma \chi_\alpha \chi_{\gamma'} = f \sum\limits_{\beta} h_{\alpha\beta'\gamma'} \chi_\beta = f \sum\limits_{\beta} h_{\alpha'\beta\gamma} \chi_\beta.\]
If we multiply by \(\chi_\gamma\) and sum over \(\gamma\), then by \Go{en-q-F91-3-7}{(7.)} we get the formula\FA{q-F91-3-9}
\[\frac{h}{e} h_\alpha \chi_\alpha = \sum\limits_{\beta, \gamma} h_{\alpha'\beta\gamma} \chi_\beta \chi_\gamma, \tag{9.}\]
which for \(\alpha = 0\) agrees with \Go{en-q-F91-3-7}{(7.)}. In the same way one finds the formula\FA{q-F91-3-10}
\[\sum\limits_{\beta, \gamma} h_{\alpha\beta\gamma} \chi_\beta \psi_\gamma = 0, \tag{10.}\]
which for \(\alpha = 0\) turns into \Go{en-q-F91-3-8}{(8.)}.

If we eliminate the products \(\chi_\beta \chi_\gamma\) from equations \Go{en-q-F91-2-6}{(6.)}, \Go{en-F91-s2}{§ 2} and \Go{en-q-F91-3-9}{(9.)}, we get the linear equations\FA{q-F91-3-11}
\[\frac{h}{ef} h_\alpha \chi_\alpha = \sum\limits_{\beta} p_{\alpha\beta'} \chi_\beta. \tag{11.}\]
Hence the \(k\) quantities \(g^{(\varkappa)} = e^{(\varkappa)} f^{(\varkappa)}\) are the roots of the equation of degree \(k\)\FA{q-F91-3-12}
\[|g p_{\alpha\beta'} - h h_{\alpha\beta'}| = 0. \tag{12.}\]
By equation \Go{en-q-F91-2-4}{(4.)}, \Go{en-F91-s2}{§ 2}
\[\sum p_{\alpha\beta'} x_\alpha x_\beta = \sum\limits_{\varkappa, \lambda} \frac{1}{h_\varkappa h_\lambda} \left(\sum\limits_{\alpha} h_{\alpha\varkappa\lambda} x_\alpha\right)^2. \tag{13.}\]
This quadratic form, whose determinant is different from zero, is therefore a positive definite form. Hence the \(k\) roots \(g\) of equation \Go{en-q-F91-3-12}{(12.)} are all real positive quantities, and the elementary divisors of that determinant are all linear. So for an \(m\)-fold root \(g = ef\) its minors of order \((k - m + 1)\) and higher vanish as well. Therefore the rank of the system of linear equations \Go{en-q-F91-3-11}{(11.)} is equal to \(k - m\), and they have \(m\) independent solutions. The \(m\) characters \(\chi_\alpha\) that correspond to an \(m\)-fold root \(g = ef\) can then at first be represented as linear combinations of \(m\) such independent solutions, and if we insert these in equations \Go{en-q-F91-2-6}{(6.)}, \Go{en-F91-s2}{§ 2}, we find the coefficients of these combinations by solving an equation of degree \(m\). The equation of degree \(k\) \Go{en-q-F91-2-12}{(12.)}, \Go{en-F91-s2}{§ 2}, originally found for determining the \(k\) characters, thus breaks up, once equation \Go{en-q-F91-3-12}{(12.)} is solved, into as many factors as this equation has distinct roots, and to an \(m\)-fold root of equation \Go{en-q-F91-3-12}{(12.)} there corresponds a factor of degree \(m\).

But as for equation \Go{en-q-F91-3-12}{(12.)} itself, it can be shown further that its roots are not only real and positive, but \NFolio{F91}{995}that they are integers (\Go{en-F91-s6}{§ 6}), and even the squares of integers that divide \(h\). So far, however, I have not succeeded in proving these theorems by considerations as simple as those that gave the results above.

The factors \(f^{(\varkappa)}\) have so far been taken as arbitrary, but different from zero. By means of formulas \Go{en-q-F91-3-3}{(3.)} the factors \(e^{(\varkappa)}\) follow from them. Since \(g^{(\varkappa)} = e^{(\varkappa)} f^{(\varkappa)}\) is a real positive quantity, \(f^{(\varkappa)}\) too is to be chosen real and positive. Then the same holds for \(e^{(\varkappa)}\). One arrives at the simplest formulas by putting \(f = \sqrt{g}\). Then \(e = f = \chi_0\). As already mentioned, \(e\) is then a positive integer that divides \(h\), and it can be shown that \(\chi_\alpha\) is a sum of \(f\) roots of unity of degree \(n\), if \(n\) denotes the order of the elements of the \(\alpha\)\textsuperscript{th} class.

By equations \Go{en-q-F91-1-1}{(1.)} and \Go{en-q-F91-1-6}{(6.)}, \Go{en-F91-s1}{§ 1} and \Go{en-q-F91-2-4}{(4.)}, \Go{en-F91-s2}{§ 2} we have
\[\sum\limits_{\beta} p_{\alpha\beta'} = h h_\alpha. \tag{14.}\]
Now by \Go{en-q-F91-1-6}{(6.)}, \Go{en-F91-s1}{§ 1} equations \Go{en-q-F91-2-6}{(6.)}, \Go{en-F91-s2}{§ 2} are satisfied if we put all the quantities \(\chi_\alpha = f\). The corresponding value of \(ef\) is \(1\). Hence we can put \(e = f = 1\), and so \(\chi_\alpha = 1\). Let this character be called the principal character. If in equation \Go{en-q-F91-3-8}{(8.)} we choose it for \(\psi\), we see that every other character satisfies the equation
\[\sum\limits_{\alpha} h_\alpha \chi_\alpha = 0.\tag{15.}\]

Since the determinant \Go{en-q-F91-2-8}{(8.)}, \Go{en-F91-s2}{§ 2} is different from zero, equation \Go{en-q-F91-2-12}{(12.)}, \Go{en-F91-s2}{§ 2} has no multiple roots. Nor can the quantities \(\chi_0,\penalty300  \chi_1,\penalty300  \cdots \chi_{k-1}\), if \(\chi\) and \(\psi\) are two different characters, be proportional to the quantities \(\psi_0,\penalty300  \psi_1,\penalty300  \cdots \psi_{k-1}\). Likewise every class \((\alpha)\) is completely determined by the \(k\) corresponding values \(\chi_\alpha^{(\varkappa)}\); if \(\alpha\) and \(\beta\) are different, \(\chi_\alpha^{(\varkappa)} = \chi_\beta^{(\varkappa)}\) cannot hold for all values of \(\varkappa\). Since the coefficients of equation \Go{en-q-F91-2-12}{(12.)}, \Go{en-F91-s2}{§ 2} are real, to every complex root there corresponds, if \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\) are real variables, a complex conjugate root. So if \(\chi_\alpha\) and \(\chi'_\alpha\) are complex conjugate quantities, to every character \(\chi_\alpha\) there corresponds a complex conjugate character \(\chi'_\alpha\). But then \(\chi'_\alpha = \chi_{\alpha'}\) must hold. For in the first place, by \Go{en-q-F91-2-6}{(6.)}, \Go{en-F91-s2}{§ 2},
\[h_\beta h_\gamma \chi_{\beta'} \chi_{\gamma'} = f \sum\limits_{\alpha} h_{\alpha\beta'\gamma'} \chi_{\alpha'} = f \sum\limits_{\alpha} h_{\alpha'\beta\gamma} \chi_{\alpha'},\]
and consequently \(\psi_\alpha = \chi_{\alpha'}\) is a character. If it were different from \(\chi'_\alpha\), then by \Go{en-q-F91-3-8}{(8.)} \(\sum h_\alpha \chi'_\alpha \psi_{\alpha'} = 0\), and accordingly \(\sum h_\alpha \chi_\alpha \chi'_\alpha = 0\), whereas every term, being the product of two complex conjugate \NFolio{F91}{996}quantities, is positive. In every character, then (if \(f\) is taken to be real), complex conjugate values \(\chi_\alpha\) and \(\chi_{\alpha'}\) correspond to inverse classes, and therefore a real value to a two-sided class. From every complex character \(\chi_0,\penalty300  \chi_1,\penalty300  \cdots \chi_{k-1}\) there arises a complex conjugate character, and this is \(\chi_{0'},\penalty300  \chi_{1'},\penalty300  \cdots \chi_{(k-1)'}\). A real character is also called \emph{two-sided}, and two complex conjugate characters are also called \emph{inverse} (cf. \textsc{Weber}, \emph{Beweis des Satzes, dass jede eigentlich primitive quadratische Form unendlich viele Primzahlen darzustellen fähig ist} \textup{[Proof of the Theorem That Every Properly Primitive Quadratic Form Can Represent Infinitely Many Primes]}. Math. Ann. vol. 20, p. 308).

\Head{\SecMark{F91-s4}{§ 4}§ 4.}
If we multiply equation \Go{en-q-F91-2-6}{(6.)}, \Go{en-F91-s2}{§ 2}
\[h_\beta h_\gamma \chi_\beta^{(\varkappa)} \chi_\gamma^{(\varkappa)} = f^{(\varkappa)} \sum\limits_{\lambda} h_{\lambda\beta\gamma} \chi_{\lambda'}^{(\varkappa)}\]
by \(\frac{e^{(\varkappa)} \chi_\alpha^{(\varkappa)}}{f^{(\varkappa)2}}\) and then sum over \(\varkappa\), we get
\[\frac{h h_{\alpha\beta\gamma}}{h_\alpha h_\beta h_\gamma} = \sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{f^{(\varkappa)2}} \chi_\alpha^{(\varkappa)} \chi_\beta^{(\varkappa)} \chi_\gamma^{(\varkappa)}, \tag{1.}\]
and in the same way we have in general, for \(n\) indices \(\alpha,\penalty300  \beta,\penalty300  \gamma \cdots \nu\), the formula\FA{q-F91-4-2}
\[\frac{h h_{\alpha\beta\gamma\cdots\nu}}{h_\alpha h_\beta h_\gamma \cdots h_\nu} = \sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{f^{(\varkappa)n-1}} \chi_\alpha^{(\varkappa)} \chi_\beta^{(\varkappa)} \chi_\gamma^{(\varkappa)} \cdots \chi_\nu^{(\varkappa)}, \tag{2.}\]
which for \(n = 2\) turns into \Go{en-q-F91-3-4}{(4.)}, \Go{en-F91-s3}{§ 3}. Hence by \Go{en-q-F91-2-11}{(11.)}, \Go{en-F91-s2}{§ 2}\FA{q-F91-4-3}
\[h \sum\limits_{\alpha, \beta, \gamma \cdots \nu} h_{\alpha\beta\gamma\cdots\nu} x_\alpha x_\beta x_\gamma \cdots x_\nu = \sum e^{(\varkappa)} f^{(\varkappa)} \xi^{(\varkappa)n}. \tag{3.}\]
By \Go{en-q-F91-2-4}{(4.)}, \Go{en-F91-s2}{§ 2} and \Go{en-q-F91-1-5}{(5.)}, \Go{en-F91-s1}{§ 1} we have
\[p_{\alpha\beta} = \sum\limits_{\varkappa, \lambda} \frac{h_{\varkappa\lambda\alpha} h_{\varkappa'\lambda'\beta}}{h_\varkappa h_\lambda},\]
and so, if we carry out the summation over \(\varkappa\) by means of formula \Go{en-q-F91-2-1}{(1.)}, \Go{en-F91-s2}{§ 2},\FA{q-F91-4-4}
\[p_{\alpha\beta} = \sum\limits_{\lambda} \frac{1}{h_\lambda} h_{\alpha\beta\lambda\lambda'}, \tag{4.}\]
and consequently by \Go{en-q-F91-3-3}{(3.)}, \Go{en-F91-s3}{§ 3} and \Go{en-q-F91-4-2}{(2.)}
\[\frac{p_{\alpha\beta}}{h_\alpha h_\beta} = \sum\limits_{\varkappa} \frac{\chi_\alpha^{(\varkappa)} \chi_\beta^{(\varkappa)}}{f^{(\varkappa)2}}. \tag{5.}\]
Therefore
\[\sum\limits_{\alpha, \beta} p_{\alpha\beta} x_\alpha x_\beta = \sum\limits_{\varkappa} (\xi^{(\varkappa)})^2\tag{6.}\]
and
\[\sum\limits_{\alpha, \beta} p_{\alpha\beta'} x_\alpha x_\beta = \sum\limits_{\varkappa} \xi^{(\varkappa)} \xi^{(\varkappa)\prime}. \tag{7.}\]
\NFolio{F91}{997}Since \(\xi^{(\varkappa)}\) and \(\xi^{(\varkappa)\prime}\) are complex conjugate quantities, this formula shows once more that this form is a positive one.

The coefficients of equation \Go{en-q-F91-3-12}{(12.)}, \Go{en-F91-s3}{§ 3}, which serves to determine the quantities \(g = ef\), can also be calculated by determining the power sums of its roots. If we consider \(\frac{h}{g}\) as the unknown, then the sum of its roots is
\[\sum\limits_{\varkappa} \frac{h}{e^{(\varkappa)} f^{(\varkappa)}} = \sum\limits_{\alpha} \frac{p_{\alpha\alpha'}}{h_\alpha} = \sum\limits_{\alpha, \beta} \frac{h_{\alpha\alpha'\beta\beta'}}{h_\alpha h_\beta} = \sum\limits_{\alpha, \beta, \gamma} \frac{h_{\alpha\beta\gamma} h_{\alpha'\beta'\gamma'}}{h_\alpha h_\beta h_\gamma} = \sum\limits_{\alpha, \beta, \gamma} \frac{h_{\alpha\beta\gamma}^2}{h_\alpha h_\beta h_\gamma}.\]
If we compose the system \(\frac{p_{\alpha\beta'}}{h_\alpha}\) with itself, we get
\[\sum\limits_{\varkappa} \frac{p_{\alpha\varkappa'} p_{\varkappa\beta'}}{h_\alpha h_\varkappa} = \sum\limits_{\varkappa, \lambda, \mu} \frac{h_{\alpha\varkappa'\lambda\lambda'} h_{\varkappa\beta'\mu\mu'}}{h_\alpha h_\varkappa h_\lambda h_\mu} = \sum\limits_{\lambda, \mu} \frac{h_{\alpha\beta'\lambda\lambda'\mu\mu'}}{h_\alpha h_\lambda h_\mu} = \frac{1}{h_\alpha} \sum\limits_{\varkappa, \lambda, \mu} \frac{h_{\alpha\varkappa\lambda\mu} h_{\beta\varkappa\lambda\mu}}{h_\varkappa h_\lambda h_\mu}.\]
Hence the sum of the squares of the roots is
\[\sum\limits_{\varkappa} \left(\frac{h}{e^{(\varkappa)} f^{(\varkappa)}}\right)^2 = \sum\limits_{\alpha, \beta, \gamma} \frac{h_{\alpha\alpha'\beta\beta'\gamma\gamma'}}{h_\alpha h_\beta h_\gamma} = \sum\limits_{\alpha, \beta, \gamma, \delta} \frac{h_{\alpha\beta\gamma\delta}^2}{h_\alpha h_\beta h_\gamma h_\delta}.\]
By composing the system with itself \(n - 2\) times, one finds in the same way for the sum of the \((n - 2)\)\textsuperscript{nd} powers of its roots
\[\sum\limits_{\varkappa} \left(\frac{h}{e^{(\varkappa)} f^{(\varkappa)}}\right)^{n-2} = \sum\limits_{\alpha, \beta, \gamma \cdots \mu} \frac{h_{\alpha\alpha'\beta\beta'\cdots\mu\mu'}}{h_\alpha h_\beta \cdots h_\mu} = \sum\limits_{\alpha, \beta, \gamma \cdots \mu, \nu} \frac{h_{\alpha\beta\cdots\mu\nu}^2}{h_\alpha h_\beta \cdots h_\mu h_\nu}, \tag{8.}\]
where \(n\) is the number of the indices \(\alpha,\penalty300  \beta,\penalty300  \cdots \mu,\penalty300  \nu\). (Cf. \textsc{Borchardt}, \textsc{Crelle's} Journal vol. 30, p. 38.) One can also reduce the \(k^2\) quantities \(p_{\alpha\beta}\) to the \(k\) quantities
\[p_{\alpha 0} = p_\alpha = p_{\alpha'} = \sum\limits_{\lambda} \frac{h_{\alpha\lambda\lambda'}}{h_\lambda} = h_\alpha \sum\limits_{\varkappa} \frac{\chi_\alpha^{(\varkappa)}}{f^{(\varkappa)}}\tag{9.}\]
(denoted by \(\sigma_r\) in \textsc{Dedekind}, loc. cit., p. 147 \Go{en-q-F91-5-25}{(25.)}). For by \Go{en-q-F91-2-1}{(1.)}, \Go{en-F91-s2}{§ 2} and \Go{en-q-F91-4-4}{(4.)} we have
\[p_{\alpha\beta} = \sum\limits_{\lambda} \frac{1}{h_\lambda} \left(\sum\limits_{\gamma} \frac{1}{h_\gamma} h_{\alpha\beta\gamma} h_{\gamma'\lambda\lambda'}\right),\]
and therefore
\[p_{\alpha\beta} = \sum\limits_{\gamma} \frac{1}{h_\gamma} h_{\alpha\beta\gamma} p_\gamma. \tag{10.}\]
So equation \Go{en-q-F91-3-12}{(12.)}, \Go{en-F91-s3}{§ 3} turns into equation \Go{en-q-F91-2-12}{(12.)}, \Go{en-F91-s2}{§ 2} if we put \(x_\gamma = \frac{p_\gamma}{h_\gamma}\) and \(\xi = \frac{h}{g}\). Indeed, by \Go{en-q-F91-3-11}{(11.)}, \Go{en-F91-s3}{§ 3} and \Go{en-q-F91-2-13}{(13.)}, \Go{en-F91-s2}{§ 2},\FA{q-F91-4-11}
\[\sum\limits_{\alpha} p_\alpha \chi_\alpha = \frac{h}{e}. \tag{11.}\]
So if we choose \(f\) in such a way that \(\chi_0,\penalty300  \chi_1,\penalty300  \cdots \chi_{k-1}\) become algebraic \NFolio{F91}{998}integers, then \(e\) is a divisor of \(h\). For these values of the variables formula \Go{en-q-F91-4-3}{(3.)} gives\FA{q-F91-4-12}
\[\sum\limits_{\varkappa} \left(\frac{h}{e^{(\varkappa)} f^{(\varkappa)}}\right)^{n-1} = \sum\limits_{\alpha, \beta, \gamma \cdots \nu} h_{\alpha\beta\gamma\cdots\nu} \frac{p_\alpha p_\beta p_\gamma \cdots p_\nu}{h_\alpha h_\beta h_\gamma \cdots h_\nu}. \tag{12.}\]
The number \(p_\alpha\) has the following meaning: If \(A\) is a definite element of the \(\alpha\)\textsuperscript{th} class, and if each of the two variable elements \(R\) and \(S\) runs through the \(h\) elements of \(\mathfrak{H}\) independently of the other, then \(\frac{h p_\alpha}{h_\alpha}\) is the number of solutions of the equation\FA{q-F91-4-13}
\[SR = RSA. \tag{13.}\]
For if \(A\) is a definite element of the \(\alpha\)\textsuperscript{th} class, and if at first \(R^{-1}\) runs through the \(h_\lambda\) elements of the class \((\lambda)\), and \(R'\) through the \(h_\lambda\) elements of the inverse class \((\lambda')\), then the equation \(R^{-1}R'A = E\) has exactly \(\frac{h_{\alpha\lambda\lambda'}}{h_\alpha}\) solutions. But if we put for \(R'\) every element of the class \((\lambda')\), each of them \(\frac{h}{h_\lambda}\) times, then it has \(\frac{h h_{\alpha\lambda\lambda'}}{h_\alpha h_\lambda}\) solutions. This is achieved by putting \(R' = S^{-1}RS\) for every \(R\) and then letting \(S\) run through all \(h\) elements of \(\mathfrak{H}\). If finally \(\lambda\) also moves from \(0\) to \(k - 1\), then
\[\sum\limits_{\lambda} \frac{h h_{\alpha\lambda\lambda'}}{h_\alpha h_\lambda} = \frac{h p_\alpha}{h_\alpha}\]
is the number of solutions of the equation \(R^{-1}(S^{-1}RS)A = E\), that is, of equation \Go{en-q-F91-4-13}{(13.)}. In particular \(p_0 = k\), and so \(hk\) is the number of solutions of the equation \(SR = RS\).

In the same way, more generally, \(h p_{\alpha\beta}\) is the number of solutions of the equation
\[SR = RSAB, \tag{14.}\]
if \(A\) runs through the \(h_\alpha\) elements of the \(\alpha\)\textsuperscript{th} class, \(B\) through the \(h_\beta\) of the \(\beta\)\textsuperscript{th} class, and \(R\) and \(S\) through all \(h\) elements of \(\mathfrak{H}\). But if we put for \(A\) a definite element of the \(\alpha\)\textsuperscript{th} class, then that equation has \(\frac{h p_{\alpha\beta}}{h_\alpha}\) solutions. With the help of formulas \Go{en-q-F91-3-5}{(5.)} and \Go{en-q-F91-3-6}{(6.)}, \Go{en-F91-s3}{§ 3} this theorem and similar ones can also be proved by calculation.

\Head{\SecMark{F91-s5}{§ 5}§ 5.}
For the further development of this theory it is advantageous to replace the symbol \(\chi_\alpha\), if \(A\) is an element of the \(\alpha\)\textsuperscript{th} class, by \(\chi_A\), or also, using \(\chi\) as a function sign, by \(\chi(A)\). Then, since this quantity has the same value for all elements of the \(\alpha\)\textsuperscript{th} class,
\[\chi(B^{-1}AB) = \chi(A), \tag{1.}\]
\NFolio{F91}{999}or, if we replace \(A\) by \(BA\),\FA{q-F91-5-2}
\[\chi(AB) = \chi(BA). \tag{2.}\]
In particular \(\chi(E) = f\). In the same way I denote the variables \(x_\alpha\) and \(y_\alpha\) by \(x_A\) and \(y_A\), and the constants \(h_\alpha\) and \(p_\alpha\) by \(h_A\) and \(p_A\). For all these quantities the equation analogous to \Go{en-q-F91-5-2}{(2.)} holds. Furthermore \(h_{A^{-1}} = h_A\), while \(\chi(A^{-1})\) and \(\chi(A)\) are complex conjugate quantities.

Equation \Go{en-q-F91-2-6}{(6.)}, \Go{en-F91-s2}{§ 2}, from which the ratios of the \(\chi_\alpha\) follow, can then be written in the form\FA{q-F91-5-3}
\[h_B \chi(A)\chi(B) = f \sideset{}{'}\sum\limits_{S} \chi(AS),\tag{3.}\]
where \(S\) runs through the \(h_B\) elements conjugate to \(B\). For if \((\alpha)\) and \((\beta)\) are the classes of \(A\) and \(B\), then the \(h_\beta\) elements of the \(\beta\)\textsuperscript{th} class are to be put for \(S\). Since \(A\) is a definite element of the \(\alpha\)\textsuperscript{th} class, it happens \(\frac{h_{\alpha\beta\gamma'}}{h_\alpha}\) times that \(AS\) belongs to the \(\gamma\)\textsuperscript{th} class, and so that \(\chi(AS) = \chi_\gamma\). Therefore \(\sideset{}{'}\sum \chi(AS) = \frac{1}{h_\alpha} \sum\limits_{\gamma} h_{\alpha\beta\gamma'} \chi_\gamma\). Since \(\chi(E) = f\) and \(\chi(S) = \chi(B)\), equation \Go{en-q-F91-5-3}{(3.)} can also be brought into the form\FA{q-F91-5-4}
\[\sideset{}{'}\sum\limits_{S} (\chi(E)\chi(AS) - \chi(A)\chi(S)) = 0,\tag{4.}\]
where \(S\) runs through the elements of a class. If we put \(S = R^{-1}BR\) and for \(R\) all \(h\) elements of \(\mathfrak{H}\), then \(S\) becomes equal to every element of the \(\beta\)\textsuperscript{th} class, and to each of them \(\frac{h}{h_\beta}\) times. Hence\FA{q-F91-5-5}
\[h\chi(A)\chi(B) = f \sum\limits_{R} \chi(AR^{-1}BR). \tag{5.}\]
By repeated application of this relation we get
\[\left(\frac{h}{f}\right)^{n-1} \chi(A_1)\chi(A_2) \cdots \chi(A_n) = \sum \chi(A_1R_1A_2R_2 \cdots A_nR_n), \tag{6.}\]
where \(R_1,\penalty300  R_2,\penalty300  \cdots R_n\) run through all systems of \(n\) elements of the group \(\mathfrak{H}\) that satisfy the equation
\[R_1R_2 \cdots R_n = E.\]
In the same way we get the formula
\[p_{\alpha\beta} = \sideset{}{'}\sum\limits_{R, S} \frac{p_{RS}}{h_{RS}}, \tag{7.}\]
where \(R\) runs through the \(h_\alpha\) elements of the \(\alpha\)\textsuperscript{th} class and \(S\) through the \(h_\beta\) of the \(\beta\)\textsuperscript{th}.

If \(R\) and \(S\) run through all elements that satisfy the condition \(RS = A\), then by \Go{en-q-F91-3-9}{(9.)} and \Go{en-q-F91-3-10}{(10.)}, \Go{en-F91-s3}{§ 3}
\[\frac{h}{e} \chi(A) = \sum \chi(R)\chi(S), \qquad 0 = \sum \chi(R)\psi(S) \qquad (RS = A). \tag{8.}\]
For if \(A\) is a fixed element of the \(\alpha\)\textsuperscript{th} class, it happens \(\frac{h_{\alpha'\beta\gamma}}{h_\alpha}\) times, while \(R\) \NFolio{F91}{1000}runs through the \(\beta\)\textsuperscript{th} and \(S\) through the \(\gamma\)\textsuperscript{th} class, that \(RS = A\). For this one can also write\FA{q-F91-5-9}
\[\frac{h}{e} \chi(AB^{-1}) = \sum\limits_{R} \chi(AR^{-1})\chi(RB^{-1}), \qquad 0 = \sum\limits_{R} \chi(AR^{-1})\psi(RB^{-1}), \tag{9.}\]
where \(R\) runs through all elements of \(\mathfrak{H}\). In particular\FA{q-F91-5-10}
\[\frac{hf}{e} = \sum\limits_{R} \chi(R^{-1})\chi(R), \qquad 0 = \sum\limits_{R} \chi(R^{-1})\psi(R). \tag{10.}\]

As a result of the conditions
\[x_{AB} = x_{BA}, \qquad y_{AB} = y_{BA}\tag{11.}\]
the \(h\) variables \(x_R\) (resp. \(y_R\)) reduce to only \(k\) independent variables in each case; they have the same value for all elements \(R\) that belong to the same class. From them I form the two systems of \(h^2\) elements each\FA{q-F91-5-12}
\[(x_{PQ^{-1}}), \qquad (y_{PQ^{-1}}). \tag{12.}\]
The \(h\) rows of the first system are obtained by putting for \(P\) the \(h\) elements of \(\mathfrak{H}\) in any order, the \(h\) columns by putting for \(Q\) the same elements in the same order. The system has certain symmetry properties determined by \(\mathfrak{H}\), by virtue of which only \(k\) of its \(h^2\) elements are distinct. The system composed of the two systems \Go{en-q-F91-5-12}{(12.)} has the same symmetry properties, and is moreover independent of the order in which the composition is carried out. We have\FA{q-F91-5-13}
\[z_{PQ^{-1}} = \sum\limits_{R} x_{PR^{-1}} y_{RQ^{-1}} = \sum\limits_{S} y_{PS^{-1}} x_{SQ^{-1}}. \tag{13.}\]
For if we put \(PR^{-1} = SQ^{-1}\), then \(S = PR^{-1}Q\). So \(S\) runs through all \(h\) elements of \(\mathfrak{H}\) at the same time as \(R\), and \(S^{-1}P = Q^{-1}R\), hence \(y_{PS^{-1}} = y_{S^{-1}P} = y_{Q^{-1}R} = y_{RQ^{-1}}\). If furthermore we replace \(R\) by \(RP\), we see that the first sum depends only on the product \(PQ^{-1}\). At first we would have been allowed to denote it only by \(z_{P,Q}\), but now we may set it equal to a quantity \(z_R = z_{PQ^{-1}}\) that depends on only one element \(R = PQ^{-1}\). Finally
\[z_{AB} = \sum x_{AR^{-1}} y_{RB} = \sum y_{AS^{-1}} x_{SB} = \sum x_{BS} y_{S^{-1}A} = \sum x_{BR^{-1}} y_{RA} = z_{BA}.\]
For \(R = S^{-1}\) runs through all \(h\) elements of \(\mathfrak{H}\) at the same time as \(S\).

Any two systems \Go{en-q-F91-5-12}{(12.)} that have the symmetry properties assumed here commute with each other. If we put \(x_\varkappa = 1\) and the other \(k - 1\) of the variables \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\) zero, we get \(k\) special systems of this kind for \(\varkappa = 0,\penalty300  1,\penalty300  \cdots k - 1\). So any two of these \(k\) systems commute. From them the most general system arises again when we multiply them by the \(k\) \NFolio{F91}{1001}variables \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\) and add. Consequently the determinant of order \(h\)\FA{q-F91-5-14}
\[|x_{PQ^{-1}}| = \Theta(x_0, x_1, \cdots x_{k-1}) = \Theta((x))\tag{14.}\]
is a product of \(h\) linear functions of the \(k\) variables (\emph{\Go{en-F49}{Über vertauschbare Matrizen}}, p. 601 of this volume). In this determinant the \(h\) elements of the diagonal, and only these, are equal to \(x_0\), and so \(x_0^h\) has the coefficient \(1\). Hence we can stipulate that in every linear factor of \(\Theta\)\FA{q-F91-5-15}
\[\xi = \frac{1}{f} \sum h_\alpha \chi_\alpha x_\alpha\tag{15.}\]
too, the coefficient of \(x_0\) is equal to \(1\). Here \(h_\alpha\) is to have the same meaning as before, \(f\) is to be different from zero, and \(\chi_0,\penalty300  \chi_1,\penalty300  \cdots \chi_{k-1}\) are to denote the coefficients, which are still unknown. Accordingly \(\chi_0 = f\). Now by \Go{en-q-F91-5-13}{(13.)}
\[|z_{PQ^{-1}}| = |x_{PQ^{-1}}| \, |y_{PQ^{-1}}|.\]
Consequently every linear factor of \(\Theta((z))\) must also break up into the product of a linear function of \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\) and one of \(y_0,\penalty300  y_1,\penalty300  \cdots y_{k-1}\),
\[\frac{1}{f} \sum h_\gamma \chi_\gamma z_\gamma = (\sum a_\alpha x_\alpha)(\sum b_\beta y_\beta),\]
where \(a_0 = b_0 = 1\). If we put \(y_0 = y_E = 1\) and \(y_1 = \cdots = y_{k-1} = 0\), then \(z_R = x_R\), and so \(\frac{1}{f} \sum h_\gamma \chi_\gamma x_\gamma = \sum a_\alpha x_\alpha\). Therefore\FA{q-F91-5-16}
\[f \sum h_\gamma \chi_\gamma z_\gamma = (\sum h_\alpha \chi_\alpha x_\alpha)(\sum h_\beta \chi_\beta y_\beta). \tag{16.}\]

But now equation \Go{en-q-F91-5-13}{(13.)}, or\FA{q-F91-5-17}
\[z_C = \sum x_R y_S \qquad (RS = C),\tag{17.}\]
is identical with\FA{q-F91-5-18}
\[h_\gamma z_\gamma = \sum\limits_{\alpha, \beta} h_{\alpha\beta\gamma'} x_\alpha y_\beta. \tag{18.}\]

For if \(C\) is an element of the \(\gamma\)\textsuperscript{th} class, it happens \(\frac{h_{\alpha\beta\gamma'}}{h_\gamma}\) times, while \(R\) runs through the elements of the \(\alpha\)\textsuperscript{th} class and \(S\) through those of the \(\beta\)\textsuperscript{th}, that \(RS = C\). Comparing the coefficients of \(x_\alpha y_\beta\) in \Go{en-q-F91-5-16}{(16.)} therefore gives
\[h_\alpha h_\beta \chi_\alpha \chi_\beta = f \sum\limits_{\gamma} h_{\alpha\beta\gamma'} \chi_\gamma, \tag{19.}\]
and consequently the system of values \(\chi_0,\penalty300  \chi_1,\penalty300  \cdots \chi_{k-1}\) is equal to one of the \(k\) distinct characters. Equation \Go{en-q-F91-5-15}{(15.)} can be brought into the form
\[f\xi = \sum \chi(R) x_R.\tag{20.}\]

\NFolio{F91}{1002}Conversely, if \(\chi\) is any one of the \(k\) characters, then \(\xi\) is a linear factor of the determinant \(\Theta\). For if in equations \Go{en-q-F91-5-17}{(17.)} and \Go{en-q-F91-5-18}{(18.)} we put \(y_\beta = \chi_{\beta'}\), we get
\[z_C = \sum\limits_{S} x_{CS^{-1}} y_S = \sum\limits_{R} x_{CR} \chi(R), \qquad h_\gamma z_\gamma = \sum\limits_{\alpha, \beta} h_{\alpha\beta\gamma'} x_\alpha \chi_{\beta'} = \frac{1}{f} \sum\limits_{\alpha} h_\alpha h_\gamma \chi_\alpha \chi_{\gamma'} x_\alpha,\]
and so\FA{q-F91-5-21}
\[\sum\limits_{R} \chi(R) x_{CR} = \chi(C^{-1})\xi, \qquad \sum\limits_{R} \chi(CR) x_R = \chi(C)\xi. \tag{21.}\]
In the determinant \Go{en-q-F91-5-14}{(14.)} multiply the elements of the first row \((P = E)\) by the number \(\chi(E) = f\), which is different from zero, and the elements of the row characterized by the index \(P\) by \(\chi(P)\), and then add all the rows to the first. Then any element of the first row becomes
\[\sum\limits_{P} \chi(P) x_{PQ^{-1}} = \chi(Q)\xi,\]
and consequently \(\Theta\) is divisible by \(\xi\). Hence\FA{q-F91-5-22}
\[\Theta = |x_{PQ^{-1}}| = \prod\limits_{\varkappa} (\xi^{(\varkappa)})^{g^{(\varkappa)}} = \prod\limits_{\varkappa} \left(\frac{1}{f^{(\varkappa)}} \sum\limits_{\alpha} h_\alpha \chi_\alpha^{(\varkappa)} x_\alpha\right)^{g^{(\varkappa)}}, \tag{22.}\]
where \(g^{(\varkappa)}\) is a nonzero integer.

With the help of the theorems on matrices (linear systems) that I developed in my paper \emph{\Go{en-F12}{Über lineare Substitutionen und bilineare Formen}}, \textsc{Crelle's} Journal vol. 84, we get a second proof of this theorem, which at the same time makes clear the meaning of the numbers \(g^{(\varkappa)}\). The system of \(h\) rows and columns denoted so far by \((x_{PQ^{-1}})\) I will denote still more briefly by \((x)\). If \(\varepsilon_R = 0\) when \(R\) is different from \(E\), but \(\varepsilon_E = 1\), then \((\varepsilon_{PQ^{-1}}) = (\varepsilon)\) is the unit system, which arises from \((x)\) when we put \(x_0 = 1\), \(x_1 = x_2 = \cdots = x_{k-1} = 0\). Then the content of equations \Go{en-q-F91-3-5}{(5.)} and \Go{en-q-F91-3-6}{(6.)}, \Go{en-F91-s3}{§ 3} is expressed by the formula
\[\sum\limits_{\varkappa} \left(\frac{1}{h} e^{(\varkappa)} \chi^{(\varkappa)}\right) = (\varepsilon)\tag{23.}\]
and that of equations \Go{en-q-F91-5-9}{(9.)} by the formulas\FA{q-F91-5-24}
\[\left(\frac{1}{h} e^{(\varkappa)} \chi^{(\varkappa)}\right)^2 = \left(\frac{1}{h} e^{(\varkappa)} \chi^{(\varkappa)}\right), \qquad \left(\frac{1}{h} e^{(\varkappa)} \chi^{(\varkappa)}\right) \left(\frac{1}{h} e^{(\lambda)} \chi^{(\lambda)}\right) = 0. \tag{24.}\]
If we omit the index \(\varkappa\) in the first of these, it shows: The equation of lowest degree that the system \(\left(\frac{e\chi}{h}\right)\) satisfies is \(\psi\left(\left(\frac{e\chi}{h}\right)\right) = 0\), where \(\psi(r) = r(r - 1)\). Hence the characteristic determinant \(\varphi(r)\) of this system can also vanish only for \(r = 0\) and \(r = 1\), and because \(\psi(r)\) has no multiple linear factor, the elementary divisors of \(\varphi(r)\) are all of the first degree. So if\FA{q-F91-5-25}
\[\varphi(r) = \left|r(\varepsilon) - \left(\frac{e\chi}{h}\right)\right| = r^{h-g}(r - 1)^g, \tag{25.}\]
\NFolio{F91}{1003}then for \(r = 0\) all minors of \(\varphi(0)\) of order \(h,\penalty300  h - 1,\penalty300  \cdots g + 1\) vanish, but not all those of order \(g\). Consequently \(g\) is the rank of the system \((\chi)\).

By solving the linear equations \Go{en-q-F91-2-11}{(11.)}, \Go{en-F91-s2}{§ 2} we get\Rem{22}
\[h x_\alpha = \sum\limits_{\varkappa} \chi_\alpha^{(\varkappa)} e^{(\varkappa)} \xi^{(\varkappa)}. \tag{26.}\]
Therefore
\[(x) = \sum\limits_{\varkappa} \xi^{(\varkappa)} \left(\frac{1}{h} e^{(\varkappa)} \chi^{(\varkappa)}\right)\tag{27.}\]
and consequently
\[\prod\limits_{\varkappa} \left(r(\varepsilon) - \xi^{(\varkappa)} \left(\frac{1}{h} e^{(\varkappa)} \chi^{(\varkappa)}\right)\right) = r^k(\varepsilon) - r^{k-1}(x),\]
because in the expansion of this symbolic product all other terms vanish by \Go{en-q-F91-5-24}{(24.)}. Therefore the determinants of these two systems are also equal,
\[\prod\limits_{\varkappa} (r^{h - g^{(\varkappa)}} (r - \xi^{(\varkappa)})^{g^{(\varkappa)}}) = r^{h(k-1)} |r(\varepsilon) - (x)|.\]
Hence, to begin with, the powers of \(r\) on the two sides of this equation must have equal exponents. If we cancel them and then put \(r = 0\), we get equation \Go{en-q-F91-5-22}{(22.)}. Consequently \(g^{(\varkappa)}\) in it is the rank of the system
\[(\chi^{(\varkappa)}(PQ^{-1})). \tag{28.}\]

\Head{\SecMark{F91-s6}{§ 6}§ 6.}
In the determinant \(|x_{P,Q}|\) of order \(h\) let the \(h^2\) elements \(x_{P,Q}\) at first be independent variables. If \(T\) is a definite element of \(\mathfrak{H}\), and if we put
\[T^{-1}PT = P', \qquad T^{-1}QT = Q',\]
then \(P'\) runs through the \(h\) elements of \(\mathfrak{H}\) together with \(P\), and \(Q'\) through the same elements in the same order. Hence\FA{q-F91-6-1}
\[\Theta = |x_{P,Q}| = |x_{P',Q'}|, \tag{1.}\]
and also the minor \(\Theta_{A,B}\) that is complementary to the element \(x_{A,B}\) in the first determinant is equal to the minor that is complementary in the second determinant to the same element \(x_{A,B}\), which however stands in a different place there.

I now restrict the variability of the \(h^2\) elements of the determinant \(\Theta\), at first by putting \(x_{P,Q} = x_{PQ^{-1}}\). Then it depends on only \(h\) independent variables; the \(h^2\) elements are equal to one another in sets of \(h\); in each row all the \(h\) distinct variables occur, and likewise in each column. The different \NFolio{F91}{1004}rows differ from one another only in the order of the variables, which is determined by the constitution of the group \(\mathfrak{H}\). I now assert that the minor \(\Theta_{A,B}\) too does not depend on \(A\) and \(B\) separately, but only on \(AB^{-1} = C\). Or: The variable \(x_C\) is found in \(\Theta\) at \(h\) places. At each of them the same minor is complementary to it. First, for a variable of the diagonal, \(\Theta_{A,A} = |x_{R,S}|\), where \(R\) runs through the elements of \(\mathfrak{H}\) with the exception of \(A\), and \(S\) through the same \(h - 1\) elements in the same order. If we put \(R = UA\), \(S = VA\), then
\[x_{R,S} = x_{UA,VA} = x_{UAA^{-1}V^{-1}} = x_{UV^{-1}} = x_{U,V},\]
and so \(\Theta_{A,A} = |x_{U,V}|\), where \(U\) and \(V\) run through the elements of \(\mathfrak{H}\) with the exception of \(E\). Therefore \(|x_{U,V}| = \Theta_{E,E}\).

If \(A\) and \(B\) are two definite elements of \(\mathfrak{H}\), and if \(C = AB^{-1}\), then \(CP\) runs through the \(h\) elements of \(\mathfrak{H}\) at the same time as \(P\), only in a different order. Hence
\[\pm |x_{P,Q}| = |x_{CP,Q}| = |y_{P,Q}|,\]
if we put \(x_{CPQ^{-1}} = y_{PQ^{-1}} = y_{P,Q}\). Now \(\Theta_{B,B}(y) = \Theta_{E,E}(y)\), and therefore\FA{q-F91-6-2}
\[\Theta_{A,B} = \Theta_{C,E} \qquad (C = AB^{-1}). \tag{2.}\]

From this theorem we get the relation
\[\Theta_{A,B} = \frac{1}{h} \frac{\partial\Theta}{\partial x_{AB^{-1}}}. \tag{3.}\]

The theory of these and of still more general determinants, for which the present investigation forms the foundation, I treat in the paper announced at the beginning. But now I restrict the variability of the \(h\) quantities \(x_R\) further by the conditions (11), \Go{en-F91-s5}{§ 5}; that is, I put \(x_R = x_S\) if \(R\) and \(S\) are conjugate. If \(C\) belongs to the \(\gamma\)\textsuperscript{th} class, the variable \(x_C = x_\gamma\) is now found \(h_\gamma\) times in each row, and \(h h_\gamma\) times in the whole determinant. But here too the minor \(\Theta_{A,B}\) has the same value for each of these \(h h_\gamma\) places.

Under the hypothesis made, not only do the two determinants \Go{en-q-F91-6-1}{(1.)} have the same value, but the variables standing at corresponding places are also equal, \(x_{P,Q} = x_{P',Q'}\). Hence the minor that is complementary to the variable \(x_{P,Q}\) in the first is also equal to the minor that is complementary to the variable \(x_{P',Q'}\) in the second; but the latter, as already remarked above, is equal to the minor that is complementary to the variable \(x_{P',Q'}\) in the first. Together with \Go{en-q-F91-6-2}{(2.)}, this proves the assertion
\[\Theta_{P,Q} = \Theta_{R,S}, \text{ if } RS^{-1} = T^{-1}PQ^{-1}T. \tag{4.}\]
\NFolio{F91}{1005}For \(RS^{-1} = P'Q'^{-1}\), and so
\[\Theta_{P,Q} = \Theta_{P',Q'} = \Theta_{R,S}.\]
Therefore we now have\FA{q-F91-6-5}
\[\Theta_{A,B} = \frac{1}{h h_{AB^{-1}}} \frac{\partial\Theta}{\partial x_{AB^{-1}}}. \tag{5.}\]
From the identical equations between the elements of a determinant and the minors complementary to them we therefore get
\[\sum\limits_{R} \frac{1}{h_R} \frac{\partial\log\Theta}{\partial x_R} x_{RA^{-1}} = h\varepsilon_A,\]
and so, if we insert for \(\Theta\) its expression \Go{en-q-F91-5-22}{(22.)}, \Go{en-F91-s5}{§ 5},
\[\sum\limits_{R} \sum\limits_{\varkappa} \frac{g^{(\varkappa)}}{f^{(\varkappa)} \xi^{(\varkappa)}} \chi_R^{(\varkappa)} x_{RA^{-1}} = h\varepsilon_A,\]
and since by \Go{en-q-F91-5-21}{(21.)}, \Go{en-F91-s5}{§ 5}
\[\sum\limits_{R} \chi_R^{(\varkappa)} x_{RA^{-1}} = \chi^{(\varkappa)}(A) \xi^{(\varkappa)},\]
we have
\[\sum\limits_{\varkappa} \frac{g^{(\varkappa)}}{f^{(\varkappa)}} \chi^{(\varkappa)}(A) = h\varepsilon_A,\]
and since by \Go{en-q-F91-3-5}{(5.)} and \Go{en-q-F91-3-6}{(6.)}, \Go{en-F91-s3}{§ 3} also
\[\sum\limits_{\varkappa} e^{(\varkappa)} \chi^{(\varkappa)}(A) = h\varepsilon_A,\tag{6.}\]
we have
\[\sum\limits_{\varkappa} \left(\frac{g^{(\varkappa)}}{f^{(\varkappa)}} - e^{(\varkappa)}\right) \chi_\alpha^{(\varkappa)} = 0.\]
Since the determinant \Go{en-q-F91-2-8}{(8.)}, \Go{en-F91-s2}{§ 2} is different from zero, it follows from this that
\[g^{(\varkappa)} = e^{(\varkappa)} f^{(\varkappa)}, \tag{7.}\]
and with that it is proved that the roots \(g = ef\) of equation \Go{en-q-F91-3-12}{(12.)}, \Go{en-F91-s3}{§ 3} are integers.

The characteristic function of \(\Theta\) is obtained by replacing \(x_0\) by \(x_0 - r\), and so also \(\xi^{(\varkappa)}\) by \(\xi^{(\varkappa)} - r\). Hence
\[\Theta(x_0 - r, x_1, \cdots x_{k-1}) = \prod\limits_{\varkappa} (\xi^{(\varkappa)} - r)^{g^{(\varkappa)}}\]
and consequently by \Go{en-q-F91-4-3}{(3.)}, \Go{en-F91-s4}{§ 4}
\[\begin{aligned} & \frac{1}{h} \frac{\partial\log\Theta(x_0 - r, x_1, \cdots x_{k-1})}{\partial r} = \frac{1}{h} \sum\limits_{\varkappa} \frac{e^{(\varkappa)} f^{(\varkappa)}}{r - \xi^{(\varkappa)}} \\ & = r^{-1} + x_0 r^{-2} + (\sum\limits_{\alpha, \beta} h_{\alpha\beta} x_\alpha x_\beta) r^{-3} + (\sum\limits_{\alpha, \beta, \gamma} h_{\alpha\beta\gamma} x_\alpha x_\beta x_\gamma) r^{-4} + (\sum\limits_{\alpha, \beta, \gamma, \delta} h_{\alpha\beta\gamma\delta} x_\alpha x_\beta x_\gamma x_\delta) r^{-5} + \cdots. \end{aligned} \tag{8.}\]
Accordingly this expression is the generating function of all the numbers \(h_{\alpha\beta\gamma\cdots\nu}\) defined in \Go{en-F91-s1}{§ 1}. Once the numbers \(h_{\alpha\beta\gamma}\) have been found from this expansion, the determinant \Go{en-q-F91-2-14}{(14.)}, \Go{en-F91-s2}{§ 2} yields \NFolio{F91}{1006}the product of the \(k\) distinct linear factors of \(\Theta\). The relation between these two determinants of orders \(h\) and \(k\) is probably one of the most remarkable results of the theory developed here.

From equation \Go{en-q-F91-6-5}{(5.)} it also follows that, if \(\xi^g\) is a factor of \(\Theta\), the minors of order \((h - 1)\) of \(\Theta\) are all divisible by \(\xi^{g-1}\). Hence the minors of order \((h - 2)\) are all divisible by \(\xi^{g-2}\), \(\cdots\) those of order \((h - g + 1)\) all by \(\xi\), but those of order \((h - g)\) no longer all by \(\xi\). So if \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\) are independent variables, \(\Theta\) has only linear elementary divisors.

If every two elements of \(\mathfrak{H}\) commute, then \(k = h\); the characters, which are determined by the conditions\FA{q-F91-6-9}
\[\chi(AB) = \chi(A)\chi(B),\tag{9.}\]
are all of degree \(f = 1\); the determinant \(\Theta\) of order \(h\), which becomes identical with the determinant \Go{en-q-F91-2-14}{(14.)}, \Go{en-F91-s2}{§ 2} of order \(k\), contains every linear factor to the power \(e = 1\); and its decomposition is easy to carry out directly with the help of relations \Go{en-q-F91-6-9}{(9.)}. For cyclic groups, where \(\xi\) turns into the resolvent of \textsc{Lagrange}, it was given as early as 1853 by \textsc{Spottiswoode}, \emph{Elementary Theorems relating to Determinants}, \textsc{Crelle's} Journal vol. 51, p. 375. Other cases have been treated by \textsc{Noether}, \emph{Notiz über eine Classe symmetrischer Determinanten}, Math. Ann. vol. 16, \textsc{Gegenbauer}, \emph{Über eine specielle symmetrische Determinante} \textup{[On a Special Symmetric Determinant]}, Wiener Ber. 1880, and \textsc{Puchta}, \emph{Ein neuer Satz aus der Theorie der Determinanten} \textup{[A New Theorem from the Theory of Determinants]}, Wiener Denkschriften vol. 43. The general formula for the determinant of a commutative group was found by \textsc{Dedekind} in the year 1880, in the course of the investigation of group determinants mentioned at the beginning, by multiplying the determinants \(|x_{PQ^{-1}}|\) and \(|\chi^{(\varkappa)}(R)|\). As I see from the 25th volume of the \emph{Fortschritte der Mathematik}, p. 220, \textsc{Burnside} has also derived this formula, in the journal \emph{Messenger of Math.} (2) XXIII, p. 112 (to which I have no access), in a paper \emph{On a property of certain determinants}.

\Head{\SecMark{F91-s7}{§ 7}§ 7.}
The theorems and formulas developed so far all remain valid if the concept of class, on which they rest, is taken more broadly. If the group \(\mathfrak{H}\) is an invariant subgroup of another group \(\mathfrak{H}'\), let two elements \(R\) and \(R'\) of \(\mathfrak{H}\) be called \emph{conjugate} (with respect to \(\mathfrak{H}'\)) if there is in \(\mathfrak{H}'\) an element \(T\) that satisfies the condition\FA{q-F91-7-1}
\[R' = T^{-1}RT.\tag{1.}\]
\NFolio{F91}{1007}Let \(T\) be a definite element of \(\mathfrak{H}'\). Then, by equation \Go{en-q-F91-7-1}{(1.)}, to every element \(R\) of \(\mathfrak{H}\) there corresponds an element \(R'\) of \(\mathfrak{H}\). If \(R\) runs through all elements of \(\mathfrak{H}\), then \(R'\) also runs through them, only in a different order. In this way one gets an isomorphism of \(\mathfrak{H}\) with itself, and indeed every possible one, by a suitable choice of the group \(\mathfrak{H}'\) and of the element \(T\) in it (\emph{\Go{en-F45}{Über endliche Gruppen}} \Go{en-F45-s5}{§ 5}, Sitzungsber. 1895, p. 22).

Let \(A\), \(B\) and \(P\) be elements of \(\mathfrak{H}\), and let \(B = P^{-1}AP\) be conjugate to \(A\) with respect to \(\mathfrak{H}\). Then \(A'\) and \(B' = P'^{-1}A'P'\) are also conjugate with respect to \(\mathfrak{H}\), and conversely. So by that isomorphism the elements of a class \((\alpha)\) pass into the elements of the same class or of another class \((\beta)\). For two such classes, which I will call \emph{conjugate}, we therefore have \(h_\alpha = h_\beta\). So if we now unite all elements of \(\mathfrak{H}\) that are conjugate to one another with respect to \(\mathfrak{H}'\) into one class, the number of the new classes is \(k' \leq k\), and every new class \((\varrho)'\) arises by uniting a certain number \(r\) of conjugate old classes \((\alpha),\penalty300  (\beta),\penalty300  (\gamma),\penalty300  \cdots\). Since \(h_\alpha = h_\beta = h_\gamma = \cdots\), it contains\FA{q-F91-7-2}
\[h'_\varrho = h_\alpha + h_\beta + h_\gamma + \cdots = r h_\alpha\tag{2.}\]
elements of \(\mathfrak{H}\).

The \(k\) quantities \(\chi_0,\penalty300  \chi_1,\penalty300  \cdots \chi_{k-1}\) that form a character \(\chi\) are determined, up to a common factor \(f\), by the condition that
\[f\xi = \sum h_\alpha \chi_\alpha x_\alpha\tag{3.}\]
is a linear factor of the determinant \(\Theta\). In the same way every new character \(\chi'\) is determined by the condition that
\[f'\xi' = \sum h'_\varrho \chi'_\varrho x'_\varrho\]
is a linear factor of an analogous determinant \(\Theta'\). The latter arises from \(\Theta\) when, for every \(r\) conjugate classes \((\alpha),\penalty300  (\beta),\penalty300  (\gamma),\penalty300  \cdots\) that unite into one class \((\varrho)'\), we put \(x_\alpha = x_\beta = x_\gamma = \cdots = x'_\varrho\). Therefore
\[\frac{1}{f'} h'_\varrho \chi'_\varrho = \frac{1}{f} (h_\alpha \chi_\alpha + h_\beta \chi_\beta + h_\gamma \chi_\gamma + \cdots)\]
or by \Go{en-q-F91-7-2}{(2.)}\FA{q-F91-7-4}
\[\frac{f}{f'} \chi'_\varrho = \frac{1}{r} (\chi_\alpha + \chi_\beta + \chi_\gamma + \cdots). \tag{4.}\]
If \(R\) is an element of one of those \(r\) classes, this equation can also be replaced by\FA{q-F91-7-5}
\[\frac{f}{f'} \chi'(R) = \frac{1}{h'} \sideset{}{'}\sum\limits_{U} \chi(U^{-1}RU),\tag{5.}\]
where \(U\) runs through all \(h'\) elements of \(\mathfrak{H}'\). For \NFolio{F91}{1008}in this sum of \(h'\) terms each of the \(r\) terms of the sum \Go{en-q-F91-7-4}{(4.)} occurs, and each equally often.

But when certain complexes of the variables of \(\Theta\) are set equal to one another, two different linear factors \(\xi\) and \(\eta\) of \(\Theta\) can also become equal to each other. So two different characters \(\chi\) and \(\psi\) can generate the same character \(\chi'\). This happens in the following case:

If \(T\) is a definite element of \(\mathfrak{H}'\), then by \Go{en-q-F91-7-1}{(1.)} to every element \(R\) of \(\mathfrak{H}\) there corresponds an element \(R'\) of \(\mathfrak{H}\). If \(S\) runs through the elements of a class \((\alpha)\), then \(S'\) also runs through the elements of a class \((\beta)\). Hence by equation \Go{en-q-F91-5-4}{(4.)}, \Go{en-F91-s5}{§ 5}
\[\sum\limits_{S'} (\chi(E)\chi(A'S') - \chi(A')\chi(S')) = 0.\]
So if we put
\[\chi(R') = \chi(T^{-1}RT) = \psi(R),\]
then, because \(A'S' = (AS)'\),
\[\sum\limits_{S} (\psi(E)\psi(AS) - \psi(A)\psi(S)) = 0.\]
But from this relation, which is identical with equation \Go{en-q-F91-2-6}{(6.)}, \Go{en-F91-s2}{§ 2}, it follows that \(\psi(R)\) is a character. Two such characters are to be called \emph{conjugate} (with respect to \(\mathfrak{H}'\)). If the substitution \(T\) does not carry each of the old classes into itself, then the character \(\chi\) can be chosen so that \(\psi\) is different from it. For if \(A\) and \(A'\), say, represent different classes, then \(\chi^{(\varkappa)}(A) = \chi^{(\varkappa)}(A')\) cannot hold for every value of \(\varkappa\). If we choose \(\varkappa\) so that this equation does not hold, and then put \(\chi^{(\varkappa)} = \chi\), then \(\psi(A) = \chi(A')\) is different from \(\chi(A)\), and so \(\psi\) is a character other than \(\chi\).

Two conjugate characters differ only in the arrangement of the \(k\) quantities \(\chi_0,\penalty300  \chi_1,\penalty300  \cdots \chi_{k-1}\). Now by formula \Go{en-q-F91-5-10}{(10.)}, \Go{en-F91-s5}{§ 5}\FA{q-F91-7-6}
\[\sum\limits_{R} \chi(R^{-1})\chi(R) = \frac{hf}{e}, \tag{6.}\]
and so also
\[\sum\limits_{R} \psi(R^{-1})\psi(R) = \sum\limits_{R'} \chi(R'^{-1})\chi(R') = \frac{hf}{e},\]
because \(R'\) runs through all elements of \(\mathfrak{H}\) together with \(R\). Hence, because \(f = \chi(E) = \psi(E)\), the number \(g = ef\), the exponent of the linear factor \(\xi\) in \(\Theta\), also has the same value for two conjugate characters.

Two conjugate characters \(\chi\) and \(\psi\) generate the same new character \(\chi'\). For we have\FA{q-F91-7-7}
\[\frac{h'f}{f'} \chi'(R) = \sideset{}{'}\sum\limits_{U} \chi(U^{-1}RU) = \sideset{}{'}\sum\limits_{U} \psi(U^{-1}RU). \tag{7.}\]
\NFolio{F91}{1009}The last sum, namely, is equal to \(\sideset{}{'}\sum \chi((UT)^{-1}R(UT))\), and so differs from the first only in the order of the summands, since \(UT\) runs through all elements of \(\mathfrak{H}'\) together with \(U\).

Conversely, two characters \(\chi\) and \(\psi\) that generate the same character \(\chi'\) must always be conjugate. So if equation \Go{en-q-F91-7-7}{(7.)} holds, there must be an element \(T\) in \(\mathfrak{H}'\) such that \(\psi(R) = \chi(T^{-1}RT)\) for every element \(R\) of \(\mathfrak{H}\). For from that equation it follows that
\[\sideset{}{'}\sum\limits_{U} \sum\limits_{R} \chi(U^{-1}RU)\psi(R^{-1}) = \sideset{}{'}\sum\limits_{U} \sum\limits_{R} \psi(U^{-1}RU)\psi(R^{-1}).\]
Let \(U\) be a definite element of \(\mathfrak{H}'\). If then \(\psi(U^{-1}RU) = \psi(R)\) for every element \(R\) of \(\mathfrak{H}\), then by \Go{en-q-F91-7-6}{(6.)} \(\sum\limits_{R} \psi(U^{-1}RU)\psi(R^{-1})\) is a positive quantity different from zero. This condition is satisfied by every element \(U\) of \(\mathfrak{H}'\) that is contained in \(\mathfrak{H}\). But if it is not fulfilled, then \(\psi(U^{-1}RU) = \vartheta(R)\) is a character different from \(\psi(R)\), and therefore this sum vanishes by equation \Go{en-q-F91-5-10}{(10.)}, \Go{en-F91-s5}{§ 5}. So the right-hand side of the last equation has a value different from zero, and therefore so does the sum on the left-hand side. Now if again \(U\) is a definite element of \(\mathfrak{H}'\) and \(R\) a variable element of \(\mathfrak{H}\), then \(\chi(U^{-1}RU) = \vartheta(R)\) is a character. If it is different from \(\psi(R)\), then \(\sum\limits_{R} \chi(U^{-1}RU)\psi(R^{-1}) = 0\). Therefore \(\vartheta\) cannot be different from \(\psi\) for every \(U\); so there must be an element \(U = T\) for which \(\chi(T^{-1}RT) = \psi(R)\), and consequently \(\chi\) and \(\psi\) are conjugate characters.

The sum \Go{en-q-F91-7-5}{(5.)} contains all the characters conjugate to \(\chi\), and each of them equally often. For the elements \(U\) of \(\mathfrak{H}'\) that satisfy the equation \(\chi(U^{-1}RU) = \chi(R)\) for every element \(R\) of \(\mathfrak{H}\) form a group which is contained in \(\mathfrak{H}'\) and which contains \(\mathfrak{H}\). Hence the number \(s\) of the characters \(\chi^{(\varkappa)},\penalty300  \chi^{(\lambda)},\penalty300  \chi^{(\mu)},\penalty300  \cdots\) that are conjugate to \(\chi\) is a divisor of \(\frac{h'}{h}\), and that equation can also be brought into the form\FA{q-F91-7-8}
\[\frac{f}{f'} \chi' = \frac{1}{s} (\chi^{(\varkappa)} + \chi^{(\lambda)} + \chi^{(\mu)} + \cdots).\tag{8.}\]
The formulas \Go{en-q-F91-7-4}{(4.)} and \Go{en-q-F91-7-8}{(8.)} set before our eyes the two different ways in which one can think of the new characters, which I will call the \emph{relative characters} of \(\mathfrak{H}\) with respect to \(\mathfrak{H}'\), as arising from the old ones.

When, in passing from \(\Theta\) to \(\Theta'\), several different linear factors \(\xi,\penalty300  \eta,\penalty300  \cdots\) of \(\Theta\) become equal to one another, they correspond to conjugate characters \(\chi,\penalty300  \psi,\penalty300  \cdots\), and conversely. Hence the powers of \(\xi,\penalty300  \eta,\penalty300  \cdots\) that divide \(\Theta\) all have the same exponent \(g\). \NFolio{F91}{1010}The exponent \(g'\) of the power in which the corresponding linear factor \(\xi'\) is contained in \(\Theta'\) is consequently
\[g' = sg. \tag{9.}\]
We can therefore put, say, \(f' = sf\), \(e' = e\). Now while \(g\), as mentioned above, is a square, \(g'\) need not be a square. This explains why that theorem cannot be proved with the means used so far alone.

For the group \(\mathfrak{H}'\) itself the relative characters of \(\mathfrak{H}\) have a simple meaning. The new classes into which I have divided the elements of \(\mathfrak{H}\) are also classes of \(\mathfrak{H}'\), because \(\mathfrak{H}\) is an invariant subgroup of \(\mathfrak{H}'\). Since from now on I make no more use of the old classes and of the function \(\Theta\), I will change the notation throughout and denote what I have so far called \(k'\) and \(\Theta'\) by \(k\) and \(\Theta\), the new classes themselves by \((0), (1) \cdots (k-1)\), and the variables corresponding to them by \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\). On the other hand, let \(k'\) now be the number of classes of \(\mathfrak{H}'\). Then the classes \((k),\penalty300  (k+1),\penalty300  \cdots (k'-1)\) contain no element of \(\mathfrak{H}\). Let the determinant \Go{en-q-F91-5-14}{(14.)}, \Go{en-F91-s5}{§ 5} of order \(h'\) that corresponds to the group \(\mathfrak{H}'\) be
\[\Theta' = |x_{P,Q}| = |x_{PQ^{-1}}|,\]
where \(P\) and \(Q\) run through the \(h' = nh\) elements of \(\mathfrak{H}'\) in the same order. If \(\mathfrak{H}' \pmod{\mathfrak{H}}\) decomposes into the \(n\) complexes
\[\mathfrak{H}' = \mathfrak{H} + \mathfrak{H}T + \mathfrak{H}U + \cdots,\]
I arrange the rows and columns of that determinant so that \(P\) first runs through the \(h\) elements of \(\mathfrak{H}\), then the \(h\) elements of \(\mathfrak{H} T\), then those of \(\mathfrak{H} U\), and so on. If we now put \(x_k = \cdots = x_{k'-1} = 0\) in \(\Theta'\), only those \(k\) variables \(x_R\) remain whose index \(R\) is an element of \(\mathfrak{H}\).

In the first \(h\) rows only the elements of the first \(h\) columns remain, and these form the determinant of order \(h\)
\[\Theta = |x_{R,S}| = |x_{RS^{-1}}|,\]
where \(R\) and \(S\) run through the elements of \(\mathfrak{H}\). In the next \(h\) rows only the elements \(x_{RT,ST} = x_{RT(ST)^{-1}} = x_{RS^{-1}}\) remain, which stand in the columns \(h + 1\) to \(2h\), and these again form the determinant \(\Theta\), and so on. Hence, if we put \(x_k = \cdots =x_{k'-1} = 0\), we have\FA{q-F91-7-10}
\[\Theta' = \Theta^n. \tag{10.}\]
Now the coefficients of the linear factors of \(\Theta\) are the relative characters \(\chi_0,\penalty300  \chi_1,\penalty300  \cdots \chi_{k-1}\) of \(\mathfrak{H}\), and those of the linear factors of \(\Theta'\) are the characters of \(\mathfrak{H}'\). So in every character \(\chi_0,\penalty300  \cdots \chi_{k-1},\penalty300  \chi_k,\penalty300  \cdots \chi_{k'-1}\) of \(\mathfrak{H}'\) the first \(k\) values \(\chi_0, \cdots \chi_{k-1}\) form (apart from \NFolio{F91}{1011}a common factor \(f\)) a relative character of \(\mathfrak{H}\), and conversely every relative character of \(\mathfrak{H}\), \(\chi_0, \cdots \chi_{k-1}\), can be completed in one or more ways to a character of \(\mathfrak{H}'\) by adding suitable values \(\chi_k, \cdots \chi_{k'-1}\).

\Head{\SecMark{F91-s8}{§ 8}§ 8.}
I will now illustrate the theory of group characters by some examples. The even permutations of 4 symbols form a group \(\mathfrak{H}\) of order \(h = 12\). Its elements fall into 4 classes: the elements of order 2 form a two-sided class \((1)\), those of order 3 two inverse classes \((2)\) and \((3) = (2')\). Let \(\varrho\) be a primitive cube root of unity.

\Center{Tetrahedron. \(h = 12\).}
\FitTab{\begin{tabular}{c|cccc|c} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(2)}\) & \(\chi^{(3)}\) & \(h_\alpha\) \\ \hline \(\chi_0\) & \(1\) & \(3\) & \(1\) & \(1\) & \(1\) \\ \(\chi_1\) & \(1\) & \(-1\) & \(1\) & \(1\) & \(3\) \\ \(\chi_2\) & \(1\) & \(0\) & \(\varrho\) & \(\varrho^2\) & \(4\) \\ \(\chi_3\) & \(1\) & \(0\) & \(\varrho^2\) & \(\varrho\) & \(4\) \end{tabular}}

The values of \(\chi_0\) are at the same time those of \(f = e\).

All the permutations of 4 symbols form a group \(\mathfrak{H}'\) of order \(h' = 24\), of which \(\mathfrak{H}\) is an invariant subgroup. The classes \((2)\) and \((3)\) are conjugate and unite into one class \((2)'\). The characters \(\chi^{(2)}\) and \(\chi^{(3)}\) are likewise conjugate. The relative characters are

\FitTab{\begin{tabular}{c|ccc|c} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(2)}\) & \(h_\alpha\) \\ \hline \(\chi_0\) & \(1\) & \(3\) & \(2\) & \(1\) \\ \(\chi_1\) & \(1\) & \(-1\) & \(2\) & \(3\) \\ \(\chi_2\) & \(1\) & \(0\) & \(-1\) & \(8\) \end{tabular}}

\noindent To get this table, add the last two columns of the previous one, by formula \Go{en-q-F91-7-8}{(8)}, \Go{en-F91-s7}{§ 7}, and of the last two rows, which then become equal to each other, keep only one. Or else take, by formula \Go{en-q-F91-7-4}{(4)}, \Go{en-F91-s7}{§ 7}, the arithmetic mean of the elements of the last two rows, and of the last two columns keep only one. To get integers, multiply the elements of the last column by \(f' = 2\) as well. For the first two characters \(e = f = \chi_0\), but for the last \(e = 1\), \(f = 2\), so that \(g = 2\) is not a square.

In the group \(\mathfrak{H}'\) the even permutations of order 2 form a class \((1)\), the odd ones a class \((2)\), and the permutations \NFolio{F91}{1012}of orders 3 and 4 form one class each, \((3)\) and \((4)\). Each of the 5 classes is two-sided. The classes \((2)\) and \((4)\) contain the odd permutations; the classes \((0)\), \((1)\) and \((3)\) contain the even ones and together form the group \(\mathfrak{H}\).

\Center{Octahedron. \(h = 24\).}
\FitTab{\begin{tabular}{c|ccccc|c} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(2)}\) & \(\chi^{(3)}\) & \(\chi^{(4)}\) & \(h_\alpha\) \\ \hline \(\chi_0\) & \(1\) & \(3\) & \(3\) & \(2\) & \(1\) & \(1\) \\ \(\chi_1\) & \(1\) & \(-1\) & \(-1\) & \(2\) & \(1\) & \(3\) \\ \(\chi_2\) & \(1\) & \(1\) & \(-1\) & \(0\) & \(-1\) & \(6\) \\ \(\chi_3\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(1\) & \(8\) \\ \(\chi_4\) & \(1\) & \(-1\) & \(1\) & \(0\) & \(-1\) & \(6\) \end{tabular}}

For every character \(e = f = \chi_0\).

2. The permutations of 5 symbols form a group \(\mathfrak{H}'\) of order \(h' = 120\), the even ones alone a group \(\mathfrak{H}\) of order \(h = 60\). The elements of \(\mathfrak{H}'\) fall into 7 classes. The elements of order 3, 4, 5, 6 form one class each, \((3)\), \((4)\), \((5)\), \((6)\). Of the permutations of order 2, the even ones form the class \((1)\), the odd ones the class \((2)\). The classes \((2)\), \((4)\) and \((6)\) contain the odd permutations; the others contain the even ones and together form the subgroup \(\mathfrak{H}\). Each of the 7 classes is two-sided. If we consider \(\mathfrak{H}\) by itself, the class \((5)\) of \(\mathfrak{H}'\) breaks up into 2 classes. The 5 classes of \(\mathfrak{H}\) will therefore be denoted by \((0)\), \((1)\), \((3)\), \((4)\), \((5)\), where \((4)\) and \((5)\) contain the elements of order 5. Both in \(\mathfrak{H}\) and in \(\mathfrak{H}'\) every class is two-sided.

\Center{Icosahedron. \(h = 60\).}
\FitTab{\begin{tabular}{c|ccccc|c} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(3)}\) & \(\chi^{(4)}\) & \(\chi^{(5)}\) & \(h_\alpha\) \\ \hline \(\chi_0\) & \(1\) & \(5\) & \(4\) & \(3\) & \(3\) & \(1\) \\ \(\chi_1\) & \(1\) & \(1\) & \(0\) & \(-1\) & \(-1\) & \(15\) \\ \(\chi_3\) & \(1\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(20\) \\ \(\chi_4\) & \(1\) & \(0\) & \(-1\) & \(\frac{1}{2}(1+\sqrt{5})\) & \(\frac{1}{2}(1-\sqrt{5})\) & \(12\) \\ \(\chi_5\) & \(1\) & \(0\) & \(-1\) & \(\frac{1}{2}(1-\sqrt{5})\) & \(\frac{1}{2}(1+\sqrt{5})\) & \(12\) \end{tabular}}

Here \(e = f = \chi_0\) always. But the relative characters with respect to \(\mathfrak{H}'\) are

\FitTab{\begin{tabular}{c|cccc|c} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(3)}\) & \(\chi^{(5)}\) & \(h_\alpha\) \\ \hline \(\chi_0\) & \(1\) & \(5\) & \(4\) & \(6\) & \(1\) \\ \(\chi_1\) & \(1\) & \(1\) & \(0\) & \(-2\) & \(15\) \\ \(\chi_3\) & \(1\) & \(-1\) & \(1\) & \(0\) & \(20\) \\ \(\chi_5\) & \(1\) & \(0\) & \(-1\) & \(1\) & \(24\) \end{tabular}}

\noindent Here \(e^{(5)} = 3\), \(f^{(5)} = 6\), so that \(g^{(5)} = 18\) is not a square. Finally, for the group \(\mathfrak{H}'\) we find:

\NFolio{F91}{1013}\Center{\(h = 120\)}
\FitTab{\begin{tabular}{c|ccccccc|c} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(2)}\) & \(\chi^{(3)}\) & \(\chi^{(4)}\) & \(\chi^{(5)}\) & \(\chi^{(6)}\) & \(h_\alpha\) \\ \hline \(\chi_0\) & \(1\) & \(5\) & \(5\) & \(4\) & \(4\) & \(6\) & \(1\) & \(1\) \\ \(\chi_1\) & \(1\) & \(1\) & \(1\) & \(0\) & \(0\) & \(-2\) & \(1\) & \(15\) \\ \(\chi_2\) & \(1\) & \(1\) & \(-1\) & \(2\) & \(-2\) & \(0\) & \(-1\) & \(10\) \\ \(\chi_3\) & \(1\) & \(-1\) & \(-1\) & \(1\) & \(1\) & \(0\) & \(1\) & \(20\) \\ \(\chi_4\) & \(1\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(0\) & \(-1\) & \(30\) \\ \(\chi_5\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(-1\) & \(1\) & \(1\) & \(24\) \\ \(\chi_6\) & \(1\) & \(1\) & \(-1\) & \(-1\) & \(1\) & \(0\) & \(-1\) & \(20\) \end{tabular}}

For the symmetric group \(\mathfrak{H}\) of degree \(n\), too, all the characters are rational integers. The reason is that \(R\) and \(R^a\) are always conjugate in \(\mathfrak{H}\) when \(a\) is relatively prime to the order of \(R\).

\Head{\SecMark{F91-s9}{§ 9}§ 9.}
To carry through one more general example, I choose the group \(\mathfrak{H}\) of order
\[h = \frac{1}{2} p(p^2 - 1), \tag{1.}\]
which is formed by the linear substitutions\FA{q-F91-9-2}
\[y \equiv \frac{\gamma + \delta x}{\alpha + \beta x} \pmod{p}\tag{2.}\]
of determinant
\[\alpha\delta - \beta\gamma \equiv 1 \pmod{p}\tag{3.}\]
where \(p\) denotes an odd prime number. Those of its properties that matter here are derived most fully by \textsc{Gierster}, \emph{Die Untergruppen der \textsc{Galois}'schen Gruppe der Modulargleichungen für den Fall eines primzahligen Transformationsgrades} \textup{[The Subgroups of the Galois Group of the Modular Equations for a Prime Degree of Transformation]}, Math. Ann. vol. 18, p. 319. From this interesting and important work I take the following results:

The \(h\) elements of the group \(\mathfrak{H}\) fall into
\[k = \frac{1}{2}(p - 1) + 3\tag{4.}\]
classes of conjugate elements. The principal class, formed by the element \(E\), will be denoted not by \((0)\), as in the general theory, but by \((\lambda)\). The elements of order \(p\) form two classes, which I will also denote not by numerals but by the letters \((\mu)\) and \((\nu)\). Let \(P\) and \(Q\) be two elements of order \(p\) that are not conjugate. If \(a\) is a quadratic residue of \(p\) and \(b\) a nonresidue, then \(P^a\) is conjugate to \(P\), and \(P^b\) is not. Hence if \(p \equiv 3 \pmod{4}\), then \((\mu)\) and \((\nu)\) are inverse classes, and we can choose \(Q = P^{-1}\). But if \(p \equiv 1 \pmod{4}\), then \(P\) and \(P^{-1}\) are \NFolio{F91}{1014}conjugate, and so are \(Q\) and \(Q^{-1}\); hence each of these two classes is two-sided.

The order of every other element of the group is a divisor of \(\frac{1}{2}(p - 1)\) or of \(\frac{1}{2}(p + 1)\). There is an element \(R\) of order \(\frac{1}{2}(p - 1)\) and an element \(S\) of order \(\frac{1}{2}(p + 1)\). Among the powers of \(R\) any two with opposite exponents, \(R^a\) and \(R^{-a}\), are conjugate, and likewise among the powers of \(S\). On the other hand, according as \(p \equiv 1\) or \(3 \pmod{4}\), the elements\FA{q-F91-9-5}
\[\begin{gathered} R, \; R^2, \cdots R^{\frac{p-1}{4}} \left(\text{or } R^{\frac{p-3}{4}}\right), \\ S, \; S^2, \cdots S^{\frac{p-1}{4}} \left(\text{or } S^{\frac{p+1}{4}}\right)\end{gathered} \tag{5.}\]
represent \(\frac{1}{2}(p - 1)\) different classes. If we add to these the three elements \(E\), \(P\) and \(Q\), we have one and only one representative for each of the \(k\) classes. Every class is two-sided. Only when \(p \equiv 3 \pmod{4}\) are \((\mu)\) and \((\nu)\) inverse classes. Once \(R\) and \(S\) have been chosen in some definite way, the number \(\pm a \pmod{\frac{1}{2}(p - 1)}\) will be called the index of the class represented by \(R^a\) or \(R^{-a}\), and likewise the number \(\pm b \pmod{\frac{1}{2}(p + 1)}\) the index of the class represented by \(S^b\) or \(S^{-b}\).

For any two conjugate substitutions \Go{en-q-F91-9-2}{(2.)} the number
\[\varkappa \equiv \frac{1}{2}(\alpha + \delta) \pmod{p}\tag{6.}\]
has the same value apart from the sign, and so, therefore, have the two roots of each of the two congruences\FA{q-F91-9-7}
\[x^2 \pm 2\varkappa x + 1 \equiv 0 \pmod{p}. \tag{7.}\]
For this reason I call \(\pm\varkappa\) the \emph{invariant} of the class to which the substitution \Go{en-q-F91-9-2}{(2.)} belongs. Conversely, if two substitutions have the same invariant \(\pm\varkappa\), they are conjugate, except when \(\varkappa \equiv \pm 1\). The substitutions of invariant \(\varkappa \equiv \pm 1\) fall into three classes according to the quadratic character \(\pmod{p}\) of the numbers represented by the form
\[\frac{1}{2}(\alpha + \delta)(\beta x^2 + (\alpha - \delta)xy - \gamma y^2).\tag{8.}\]
If these are all divisible by \(p\), then \(\beta \equiv \gamma \equiv 0\), \(\alpha \equiv \delta \equiv \pm 1\), and we get the principal class \((\lambda)\). If they are not all divisible by \(p\), then the numbers that can be represented by the form and are relatively prime to \(p\) are either all residues or all nonresidues of \(p\). In the first case \(\varkappa\beta\) is a residue, and if \(\beta \equiv 0\), \(-\varkappa\gamma\) is a residue. This class will be called \((\mu)\). In the second case \(\varkappa\beta\) is a nonresidue, and if \(\beta = 0\), \(-\varkappa\gamma\) is a nonresidue. This class will be called \((\nu)\). But if \(\varkappa\) is different from \(\pm 1\), there is only one class \NFolio{F91}{1015}of invariant \(\pm\varkappa\); it will be denoted by \((\varkappa)\) or also by \((\pm\varkappa)\) \(\left(\varkappa = 0,\penalty300  2,\penalty300  3,\penalty300  \cdots \frac{p-1}{2}\right)\). If we put
\[\varepsilon_\varkappa = \left(\frac{\varkappa^2 - 1}{p}\right), \qquad \varepsilon_0 = \varepsilon = \left(\frac{-1}{p}\right), \qquad \varepsilon_1 = 0, \tag{9.}\]
the number of elements in each of these \(k\) classes is given by the formulas\FA{q-F91-9-10}
\[h_\lambda = 1, \quad h_\mu = h_\nu = \frac{1}{2}(p^2 - 1), \quad h_0 = \frac{1}{2} p(p + \varepsilon), \quad h_\varkappa = p(p + \varepsilon_\varkappa). \tag{10.}\]

The elements of the classes \((\mu)\) and \((\nu)\) all have the order \(p\). The class \((0)\) consists of all the elements of \(\mathfrak{H}\) whose order is equal to \(2\). That it behaves a little differently from the other classes \((\varkappa)\) is explained as follows: If \(A\) is an element of the class \((\varkappa)\), then \(A\) and \(A^{-1}\) are conjugate, to be sure, but different. But if \(\varkappa = 0\), these two elements are equal. If \(R^a\) does not have the order \(2\) (or \(1\)), then the \(\frac{1}{2}(p - 1)\) powers of \(R\) are the only elements of \(\mathfrak{H}\) that commute with \(R^a\). But there is also an element \(T\) of order \(2\) that commutes with the group of these powers; it satisfies the condition \(T^{-1}RT = R^{-1}\). The same holds, correspondingly, for \(S^b\). But if \(R^a\) (resp. \(S^b\)) has the order \(2\), then \(T\) too, besides the powers of \(R\), commutes with \(R^a\).

If \(\varkappa^2 - 1\) is a quadratic residue of \(p\), so that \(\varepsilon_\varkappa = +1\), then the order of an element of the class \((\varkappa)\) is the exponent to which \((\varkappa + \sqrt{\varkappa^2 - 1})^2 \pmod{p}\) belongs, and so is a divisor of \(\frac{1}{2}(p - 1)\). But if \(\varkappa^2 - 1\) is a nonresidue, so that \(\varepsilon_\varkappa = -1\), then this order is the exponent to which \(x^2\) (modd. \(p, x^2 - 2\varkappa x + 1\)) belongs, and so is a divisor of \(\frac{1}{2}(p + 1)\); in both cases, therefore, it is a divisor of \(\frac{1}{2}(p - \varepsilon_\varkappa)\). Conversely, then, \(\varepsilon_\varkappa = +1\) for the class to which \(R^a\) belongs, and \(\varepsilon_\varkappa = -1\) for the class to which \(S^b\) belongs. By \Go{en-q-F91-9-5}{(5.)}, if we take the elements whose order divides
\[\frac{1}{2}(p - 1), \quad \text{they fall into} \quad \frac{1}{4}(p - \varepsilon) - \frac{1}{2}(1 - \varepsilon)\tag{11.}\]
classes, and if we take those whose order divides
\[\frac{1}{2}(p + 1), \quad \text{they fall into} \quad \frac{1}{4}(p - \varepsilon)\tag{12.}\]
classes. The principal element is excluded here. Or, grouped differently: if we take the elements whose order divides
\[\frac{1}{2}(p - \varepsilon), \quad \text{they fall into} \quad \frac{1}{4}(p - \varepsilon)\tag{13.}\]
classes, and if we take those whose order divides
\[\frac{1}{2}(p + \varepsilon), \quad \text{they fall into} \quad \frac{1}{4}(p - \varepsilon) - \frac{1}{2}(1 - \varepsilon)\tag{14.}\]
classes. If \(\pm\varkappa\) is the invariant of a class, I will now \NFolio{F91}{1016}define its index as follows: If \(r\) and \(s\) are primitive roots of the congruences
\[r^{p-1} \equiv 1, \qquad s^{p+1} \equiv 1 \pmod{p}, \tag{15.}\]
then \(r\) is real, and while \(s\) is imaginary, \(s^b + s^{-b}\) is real. Now if \(\varepsilon_\alpha = +1\), each of the two congruences \Go{en-q-F91-9-7}{(7.)} has two real roots, \(r^{\pm a}\), \(r^{\frac{1}{2}(p-1) \pm a}\). Then I call the number \(\pm a\), taken with respect to the modulus \(\frac{1}{2}(p - 1)\), the index of the class \((\pm\alpha)\). But if \(\varepsilon_\beta = -1\), each has two imaginary roots \(s^{\pm b}\), \(s^{\frac{1}{2}(p+1) \pm b}\). Then I call the number \(\pm b\), taken with respect to the modulus \(\frac{1}{2}(p + 1)\), the index of the class \((\pm\beta)\). This definition turns into the one above if we choose for \(R\) the substitution \(y \equiv \frac{rx}{r^{-1}}\), and for \(S\) a substitution that in imaginary form reads \(y \equiv \frac{sx}{s^{-1}}\). (\textsc{Gierster}, loc. cit. § 3.) For if \(r\) and \(r^{-1}\) are the roots of the characteristic equation \Go{en-q-F91-9-7}{(7.)} for the substitution \(R\), then \(r^a\) and \(r^{-a}\) are those for the substitution \(R^a\).

\Head{\SecMark{F91-s10}{§ 10}§ 10.}
Three classes (different or equal) will be called \emph{concordant} if the relation\FA{q-F91-10-1}
\[\alpha^2 + \beta^2 + \gamma^2 \pm 2\alpha\beta\gamma \equiv 1 \pmod{p}\tag{1.}\]
holds between their invariants \(\alpha,\penalty300  \beta,\penalty300  \gamma\), and otherwise \emph{discordant.} If, for example, \(\gamma \equiv \pm 1\), this relation reduces to \(\beta \equiv \pm\alpha\). If \(\gamma \equiv 0\), it reads \(\alpha^2 + \beta^2 \equiv 1\). I now exclude the case where one of the invariants is equal to \(\pm 1\). If we write equation \Go{en-q-F91-10-1}{(1.)} in the form
\[(\alpha^2 - 1)(\beta^2 - 1) \equiv (\alpha\beta \pm \gamma)^2,\]
it follows that\FA{q-F91-10-2}
\[\varepsilon_\alpha = \varepsilon_\beta = \varepsilon_\gamma. \tag{2.}\]
If \(\alpha\) and \(\beta\) are given, then concordant with them are\FA{q-F91-10-3}
\[\pm\gamma \equiv \alpha\beta + \sqrt{(\alpha^2 - 1)(\beta^2 - 1)}, \qquad \pm\delta \equiv \alpha\beta - \sqrt{(\alpha^2 - 1)(\beta^2 - 1)}, \tag{3.}\]
and \(\varepsilon_\alpha = \varepsilon_\beta = \varepsilon_\gamma = \varepsilon_\delta\). If, for example, \(\beta \equiv \pm\alpha\), then \(\pm\gamma \equiv 2\alpha^2 - 1\) and \(\pm\delta \equiv 1\), and therefore always \(\varepsilon_\alpha = \varepsilon_{(2\alpha^2 - 1)}\). The orders of the elements of three concordant classes all divide \(\frac{1}{2}(p - 1)\) or all divide \(\frac{1}{2}(p + 1)\). So if \(a,\penalty300  b,\penalty300  c\) are their indices, these all refer to the same primitive root \(r\) (or \(s\)). If
\[2\alpha \equiv r^a + r^{-a}, \qquad 2\beta \equiv r^b + r^{-b}, \qquad 2\gamma \equiv r^c + r^{-c},\]
the congruence \Go{en-q-F91-10-1}{(1.)} (for the upper sign) turns into
\[(r^{a+b+c} + 1)(r^{a-b-c} + 1)(r^{-a+b-c} + 1)(r^{-a-b+c} + 1) \equiv 0,\]
\NFolio{F91}{1017}and so is identical with the condition
\[a \pm b \pm c \equiv 0 \qquad (\text{mod. } \frac{1}{2}(p - 1), \text{ or } \frac{1}{2}(p + 1)). \tag{4.}\]
The indices of the two classes \Go{en-q-F91-10-3}{(3.)} are consequently
\[c \equiv a + b, \qquad d \equiv a - b. \tag{5.}\]
Further, I put for brevity
\[2\eta_\varkappa = \left(\frac{-2}{p}\right) \left(\left(\frac{1 + \varkappa}{p}\right) + \left(\frac{1 - \varkappa}{p}\right)\right), \qquad \eta_0 = \left(\frac{-2}{p}\right), \qquad 2\eta_1 = \varepsilon. \tag{6.}\]
If \(\varepsilon_\beta = -\varepsilon\), then \(\eta_\beta = 0\). But if \(\varepsilon_\alpha = +\varepsilon\), then\FA{q-F91-10-7}
\[\eta_\alpha = \left(\frac{-2}{p}\right) \left(\frac{1 + \alpha}{p}\right) = \left(\frac{-2}{p}\right) \left(\frac{1 - \alpha}{p}\right) = (-1)^a \varepsilon. \tag{7.}\]
For if \(\varepsilon = +1\) and \(2\alpha \equiv r^a + r^{-a}\), then \(2(\alpha + 1) \equiv (r^{-a} + 1)^2 r^a\), so that \(\left(\frac{2}{p}\right) \left(\frac{1 + \alpha}{p}\right) = \left(\frac{r^a}{p}\right) = (-1)^a\). But if \(\varepsilon = -1\) and \(2\alpha \equiv s^a + s^{-a}\), then \(2\alpha + 2 \equiv s^a + s^{-a} + 2\). So if \(a = 2b\) is even, then \(2\alpha + 2 \equiv (s^b + s^{-b})^2\), and is thus a quadratic residue, since \(s^b + s^{-b}\) is real. Conversely, if \(2\alpha + 2 \equiv 4\beta^2\) is a quadratic residue, then \(2\alpha - 2 = 4(\beta^2 - 1)\) is a nonresidue, since \(\varepsilon_\alpha = -1\) and so \(\alpha^2 - 1 = (\alpha - 1)(\alpha + 1)\) is a nonresidue. If then \(s^b\) and \(s^{-b}\) are the roots of the congruence \(x^2 - 2\beta x + 1 \equiv 0\), then \(2\beta \equiv s^b + s^{-b}\), so that \(s^a + s^{-a} + 2 \equiv (s^b + s^{-b})^2\) or \(s^a + s^{-a} \equiv s^{2b} + s^{-2b}\). Therefore \(a \equiv \pm 2b \pmod{p + 1}\), and so \(a\) is even.

Now let \(\alpha,\penalty300  \beta,\penalty300  \gamma\) be numbers from \(2\) to \(\frac{1}{2}(p - 1)\). Then
\[h_{000} = \frac{1}{2} h, \qquad h_{00\alpha} = h, \qquad h_{0\alpha\beta} = 2h, \qquad h_{\alpha\beta\gamma} = 4h,\]
if the three classes are discordant. But if they are concordant, then
\[h_{0\alpha\beta} = 2h + \varepsilon p^2(p + \varepsilon), \qquad h_{\alpha\beta\gamma} = 4h + \varepsilon_\alpha p^2(p + \varepsilon_\alpha).\]
Further,
\[\begin{gathered} h_{\lambda\lambda\lambda} = 1, \qquad h_{\lambda\mu\mu} = h_{\lambda\nu\nu} = h_\mu \frac{1}{2}(1 + \varepsilon), \qquad h_{\lambda\mu\nu} = h_\mu \frac{1}{2}(1 - \varepsilon), \\ h_{00\lambda} = \frac{1}{2} p(p + \varepsilon), \qquad h_{\alpha\alpha\lambda} = p(p + \varepsilon_\alpha), \qquad h_{\alpha\beta\lambda} = 0. \\ h_{\mu\mu\mu} = h_{\nu\nu\nu} = h_\mu (\frac{3}{4}(p - \varepsilon) + \frac{1}{2}(p - 1)), \qquad h_{\mu\mu\nu} = h_{\mu\nu\nu} = h_\mu (\frac{1}{4}(p - \varepsilon) - \frac{1}{2}(1 - \varepsilon)). \\ h_{00\mu} = h_{00\nu} = h \frac{1}{2}(1 + \varepsilon), \qquad h_{0\alpha\mu} = h_{0\alpha\nu} = h, \\ h_{\alpha\beta\mu} = h_{\alpha\beta\nu} = 2h, \qquad h_{\alpha\alpha\mu} = h_{\alpha\alpha\nu} = 2h + \varepsilon_\alpha h. \\ h_{0\mu\mu} = h_{0\nu\nu} = h \frac{1}{2}(1 + \varepsilon\eta_0), \qquad h_{0\mu\nu} = h \frac{1}{2}(1 - \varepsilon\eta_0), \\ h_{\alpha\mu\mu} = h_{\alpha\nu\nu} = h(1 + \varepsilon\eta_\alpha), \qquad h_{\alpha\mu\nu} = h(1 - \varepsilon\eta_\alpha). \end{gathered}\]

I will only indicate briefly the way in which I have computed these numbers: To find \(\frac{h_{0\alpha\beta}}{h_0}\), take a definite substitution of the class \((0)\) and compose it with all the substitutions of the class \((\alpha)\),
\[\begin{pmatrix} 0 & 1 \\ -1 & 0 \end{pmatrix} \begin{pmatrix} \xi & \eta \\ \zeta & 2\alpha - \xi \end{pmatrix} = \begin{pmatrix} \zeta & 2\alpha - \xi \\ -\xi & -\eta \end{pmatrix}.\]
\NFolio{F91}{1018}For the composite substitution to belong to the class \((\beta)' = (\beta)\), we must have
\[\zeta - \eta \equiv \pm 2\beta, \qquad \xi(2\alpha - \xi) - \eta\zeta \equiv 1,\]
and so
\[(\xi - \alpha)^2 + (\eta \pm \beta)^2 \equiv \alpha^2 + \beta^2 - 1.\]
If \(\beta\) is different from zero, the number of solutions of these two congruences is twice that of the congruence \(\xi^2 + \eta^2 \equiv \omega\), where \(\omega \equiv \alpha^2 + \beta^2 - 1\). If \(\omega\) is different from zero, this number is \(p - \varepsilon\). But if \(\omega \equiv 0\), that is, if \((0),\penalty300  (\alpha),\penalty300  (\beta)\) are concordant classes, it is \(p - \varepsilon + \varepsilon p\). Now since \(h_0 = \frac{1}{2} p(p + \varepsilon)\), we have \(h_{0\alpha\beta} = 2h\), except when \(\alpha^2 + \beta^2 \equiv 1\); but then \(h_{0\alpha\beta} = 2h + \varepsilon p^2(p + \varepsilon)\).

The group \(\mathfrak{H}\) can be extended to a group of order \(2h\) in which \(P\) and \(Q\) are conjugate elements. It thus has an isomorphism with itself that carries the classes \((\mu)\) and \((\nu)\) into each other. Hence the same relations result for the class \((\mu)\) as for \((\nu)\). For example, \(h_{\mu\nu\nu} = h_{\nu\mu\mu}\). By the formulas \Go{en-q-F91-9-10}{(10.)}, \Go{en-F91-s9}{§ 9}, \(h_{\lambda\mu\nu} = h_\mu \frac{1}{2}(1 - \varepsilon)\). Now to find \(\frac{1}{h_\mu}(h_{\mu\nu\mu} + h_{\mu\nu\nu} + h_{\mu\nu\lambda})\), take a definite substitution of the class \((\mu)\), compose it with all the substitutions of \((\nu)\)
\[\begin{pmatrix} 0 & 1 \\ -1 & 2 \end{pmatrix} \begin{pmatrix} \xi & \eta \\ \zeta & 2 - \xi\end{pmatrix}\]
and set the invariant of the composite substitution equal to \(\pm 1\); this gives the equations
\[\zeta - \eta + 4 - 2\xi \equiv \pm 2, \qquad 2\xi - \xi^2 - \eta\zeta \equiv 1.\]
If we take the lower sign, eliminating \(\xi\) yields
\[(\eta + \zeta + 4)^2 \equiv 16\eta.\]
This congruence has no admissible solution. For \(\eta\) is to be a nonresidue, and if \(\eta = 0\), \(-\zeta\) is to be a nonresidue. If we take the upper sign, we find \((\eta + \zeta)^2 \equiv 0\), that is, \(\eta \equiv -\zeta\). Hence every nonresidue can be put for \(\eta\), and we get \(\frac{1}{2}(p - 1)\) solutions. Therefore \(2h_{\mu\mu\nu} + h_\mu \frac{1}{2}(1 - \varepsilon) = h_\mu \frac{1}{2}(p - 1)\), and so
\[h_{\mu\mu\nu} = h_\mu (\frac{1}{4}(p - \varepsilon) - \frac{1}{2}(1 - \varepsilon)).\]

To determine the characters of the group \(\mathfrak{H}\) we accordingly have to solve the following equations. For brevity I put
\[\begin{aligned} x & = \chi_0 + 2\sum \chi_\varkappa + \chi_\mu + \chi_\nu, \\ y & = \eta_0 \chi_0 + 2\sum \eta_\varkappa \chi_\varkappa + \eta_1(\chi_\mu + \chi_\nu), \end{aligned}\]
where \(\varkappa = 2,\penalty300  3,\penalty300  \cdots \frac{1}{2}(p - 1)\). Let \(\alpha\) and \(\beta\) be numbers of the series \(0,\penalty300  2,\penalty300  3,\penalty300  \cdots \frac{1}{2}(p - 1)\).

\NFolio{F91}{1019}1) If \(\alpha\) is different from \(\beta\) and \(\varepsilon_\beta = -\varepsilon_\alpha\),
\[p\chi_\alpha \chi_\beta = fx.\]

2) But if \(\varepsilon_\beta = +\varepsilon_\alpha\),
\[\frac{p(p + \varepsilon_\alpha)}{f} \chi_\alpha \chi_\beta = x(p - \varepsilon_\alpha) + \varepsilon_\alpha p(\chi_\gamma + \chi_\delta),\]
where \(\gamma\) and \(\delta\) are determined by \Go{en-q-F91-10-3}{(3.)}.
\[\begin{aligned} \frac{(p + \varepsilon_\alpha)}{f} \chi_\alpha \chi_\mu & = x + \varepsilon_\alpha \chi_\alpha + \eta_\alpha(\chi_\mu - \chi_\nu), \\ \frac{(p + \varepsilon_\alpha)}{f} \chi_\alpha \chi_\nu & = x + \varepsilon_\alpha \chi_\alpha + \eta_\alpha(\chi_\nu - \chi_\mu). \end{aligned} \tag{3)}\]
\[\begin{aligned} \frac{p(p + \varepsilon)}{f} \chi_0^2 & = x(p - \varepsilon) + \varepsilon(p - \varepsilon)(\chi_\mu + \chi_\nu) + 2f, \\ \frac{p(p + \varepsilon_\alpha)}{f} \chi_\alpha^2 & = x(p - \varepsilon_\alpha) + \frac{1}{2} \varepsilon_\alpha(p - \varepsilon_\alpha)(\chi_\mu + \chi_\nu) + f + \varepsilon_\alpha p \chi_{(2\alpha^2 - 1)}. \end{aligned} \tag{4)}\]
\[\FA{q-F91-10-5b}\mathopen{}\begin{aligned} \frac{p^2 - 1}{pf} \chi_\mu^2 & = x + \varepsilon y + \frac{f}{p}(1 + \varepsilon) - \frac{1}{p} \left(1 + \frac{\varepsilon}{2}\right)(\chi_\mu + \chi_\nu) + \frac{\varepsilon(p - \varepsilon)}{p}(\chi_\mu - \chi_\nu), \\ \frac{p^2 - 1}{pf} \chi_\nu^2 & = x + \varepsilon y + \frac{f}{p}(1 + \varepsilon) - \frac{1}{p} \left(1 + \frac{\varepsilon}{2}\right)(\chi_\mu + \chi_\nu) + \frac{\varepsilon(p - \varepsilon)}{p}(\chi_\nu - \chi_\mu), \\ \frac{p^2 - 1}{pf} \chi_\mu \chi_\nu & = x - \varepsilon y + \frac{f}{p}(1 - \varepsilon) - \frac{1}{p} \left(1 - \frac{\varepsilon}{2}\right)(\chi_\mu + \chi_\nu). \end{aligned} \tag{5)}\]

I. I first examine whether there are solutions in which \(\chi_\mu\) and \(\chi_\nu\) are different. From 3) it follows that \((p + \varepsilon_\alpha)\chi_\alpha = 2f\eta_\alpha\). If \(\varepsilon_\alpha = -\varepsilon\), then \(\eta_\alpha = 0\), and so also \(\chi_\alpha = 0\). So if we take \(f = \frac{1}{2}(p + \varepsilon)\) for the factor of proportionality, which is arbitrary for the time being, then
\[\chi_\alpha = \eta_\alpha \qquad (\alpha = 0, 2, 3, \cdots \frac{1}{2}(p - 1)).\]
By 1), \(x = 0\). By equation \Go{en-q-F91-10-2}{(2.)}, \(\varepsilon_\alpha = \varepsilon_{(2\alpha^2 - 1)}\). So if \(\varepsilon_\alpha = -\varepsilon\) in 4), we find \(\chi_\mu + \chi_\nu = \varepsilon\). By 5) we then have \(y = \frac{1}{2}(p - \varepsilon - 1)\) and \(4\chi_\mu \chi_\nu = 1 - \varepsilon p\), and therefore
\[\chi_\mu = \frac{1}{2}(\varepsilon \pm \sqrt{\varepsilon p}), \qquad \chi_\nu = \frac{1}{2}(\varepsilon \mp \sqrt{\varepsilon p}).\]
That the two solutions we have found really satisfy all the equations, for example the equations 2)
\[2\eta_\alpha \eta_\beta = \varepsilon_\alpha(\eta_\gamma + \eta_\delta)\tag{8.}\]
is confirmed most simply by means of the formulas \Go{en-q-F91-10-7}{(7.)}, \Go{en-F91-s10}{§ 10} and \Go{en-q-F91-10-5b}{(5.)}.

II. For every other solution \(\chi_\mu = \chi_\nu\). This simplifies the equations considerably; for example, 5) is to be replaced by
\[\begin{gathered} \frac{p^2 - 1}{f} \chi_\mu^2 = px + f - 2\chi_\mu, \\ py = \chi_\mu - f. \end{gathered} \tag{5*)}\]

\NFolio{F91}{1020}I now examine whether there are solutions in which \(x\) is different from zero. Then by 1) \(\chi_0,\penalty300  \chi_2,\penalty300  \chi_3,\penalty300  \cdots \chi_{\frac{1}{2}(p-1)}\) are different from zero, and moreover all those \(\chi_\alpha\) are equal to one another for which \(\varepsilon_\alpha\) has the same value. Let \(\varepsilon_\alpha = +\varepsilon\) and \(\varepsilon_\beta = -\varepsilon\). Then
\[y = \eta_0 \chi_0 + 2\chi_0 \sum \eta_\alpha + \varepsilon\chi_\mu,\]
and so, because \(\eta_0 + 2\sum \eta_\alpha = -\varepsilon\),
\[y = \varepsilon(\chi_\mu - \chi_0) = \frac{\chi_\mu - f}{p}.\]
Further, in the sum \(x = \chi_0 + 2\chi_\mu + 2\sum(\chi_\alpha + \chi_\beta)\) the number of characters \(\chi_\alpha\) is equal to \(\frac{1}{4}(p - \varepsilon) - 1\), but that of the characters \(\chi_\beta\) is equal to \(\frac{1}{4}(p - \varepsilon) - \frac{1}{2}(1 - \varepsilon)\). Hence
\[x = 2\chi_\mu + (\frac{1}{2}(p - \varepsilon) - 1)\chi_0 + (\frac{1}{2}(p + \varepsilon) - 1)\chi_\beta.\]
By 1) and 2) we have
\[fx = p\chi_0 \chi_\beta, \qquad \frac{p(p - \varepsilon)}{f} \chi_\beta^2 = x(p + \varepsilon) - 2\varepsilon p\chi_\beta,\]
and so
\[(p - \varepsilon)\chi_\beta = (p + \varepsilon)\chi_0 - 2\varepsilon f, \qquad px = (p^2 + 1)\chi_\mu - f.\]
If we substitute these values in 5\textsuperscript{*}), we get
\[\chi_\mu(\chi_\mu - f) = 0,\]
and so either \(\chi_\mu = f\) or \(\chi_\mu = 0\). In the first case let \(f = 1\). Then \(\chi_\mu = \chi_\nu = 1\), \(\chi_0 = 1\), \(\chi_\beta = 1\), \(\chi_\alpha = 1\) \((x = p, y = 0)\). In the second case let \(f = p\). Then \(x = -1\), \(y = -1\), and \(\chi_0 = \varepsilon\), \(\chi_\beta = -\varepsilon\), \(\chi_\alpha = \varepsilon\), or in general \(\chi_\varkappa = \varepsilon_\varkappa\), and also \(\chi_\mu = \chi_\nu = \varepsilon_1 = 0\).

III. For all other solutions \(x = 0\). Hence by 1) we have \(\chi_\alpha = 0\) either whenever \(\varepsilon_\alpha = -1\) or whenever \(\varepsilon_\alpha = +1\). First let \(\chi_\alpha = 0\) if \(\varepsilon_\alpha = -1\), and let \(f = p + 1\). By 3), if \(\varepsilon_\alpha = +1\), we have \(\chi_\alpha \chi_\mu = \chi_\alpha\), and, since the \(\chi_\varkappa\) cannot all vanish, \(\chi_\mu = +1\). If \(\varepsilon_\alpha = \varepsilon_\beta = +1\), and so also \(\varepsilon_\gamma = \varepsilon_\delta = +1\), then by 2) and 4)
\[\chi_\alpha \chi_\beta = \chi_\gamma + \chi_\delta, \qquad \chi_\alpha^2 = \chi_{(2\alpha^2 - 1)} + 2.\]
So if we put \(\chi_\alpha = \xi_a\), \(\chi_\beta = \xi_b\), and \(\xi_0 = 2\), where \(a\) and \(b\) are the indices of the classes \((\alpha)\) and \((\beta)\), then by \Go{en-q-F91-10-5b}{(5.)}
\[\xi_a \xi_b = \xi_{a+b} + \xi_{a-b}\]
even when \(b = a\). If \(\varrho\) is a new unknown, and \(\xi_1 = \varrho + \varrho^{-1}\), then it follows from \(\xi_1 \xi_1 = \xi_2 + \xi_0\) that \(\xi_2 = \varrho^2 + \varrho^{-2}\), then from \(\xi_1 \xi_2 = \xi_3 + \xi_1\) that \(\xi_3 = \varrho^3 + \varrho^{-3}\), and in general that \(\xi_a = \varrho^a + \varrho^{-a}\). From \(\xi_{\frac{1}{2}(p-1)} = \xi_0\) it then follows that
\[\varrho^{\frac{1}{2}(p-1)} = 1.\tag{9.}\]
In this way we arrive at the solutions
\[\begin{array}{llll} \chi_\lambda = p + 1, & \chi_\mu = \chi_\nu = 1, & \chi_\alpha = \varrho^a + \varrho^{-a}, & \text{if } \varepsilon_\alpha = +1 \text{ and } 2\alpha \equiv r^a + r^{-a}, \\ & & \chi_\beta = 0, & \text{if } \varepsilon_\beta = -1 \text{ .}\end{array}\]

\NFolio{F91}{1021}The values we have found also satisfy all the equations, except that when \(\varrho = 1\) they do not satisfy the equation \(x = 0\), and when \(\frac{1}{2}(p - 1)\) is even and \(\varrho = -1\) they do not satisfy the equation \(y = -1\) (5\textsuperscript{*}). Their number is therefore
\[n = \frac{1}{4}(p - \varepsilon) - 1. \tag{10.}\]

IV. Finally, let \(\chi_\alpha = 0\) if \(\varepsilon_\alpha = +1\), and let \(f = p - 1\). Then \(\chi_\beta \chi_\mu = -\chi_\beta\) and therefore \(\chi_\mu = -1\). If \(\varepsilon_\alpha = \varepsilon_\beta = -1\), then
\[\chi_\alpha \chi_\beta = -\chi_\gamma - \chi_\delta, \qquad \chi_\alpha^2 = -\chi_{(2\alpha^2 - 1)} + 2.\]
If we then put \(\chi_\alpha = -\xi_a\), \(\chi_\beta = -\xi_b\) and \(\xi_0 = 2\), where \(a\) and \(b\) are the indices of the classes \((\alpha)\) and \((\beta)\), we have
\[\xi_a \xi_b = \xi_{a+b} + \xi_{a-b}.\]
So if \(\xi_1 = \sigma + \sigma^{-1}\), then \(\xi_b = \sigma^b + \sigma^{-b}\), and because \(\xi_{\frac{1}{2}(p+1)} = \xi_0\), we have
\[\sigma^{\frac{1}{2}(p+1)} = 1. \tag{11.}\]
Thus we arrive at the solutions
\[\begin{array}{llll} \chi_\lambda = p - 1, & \chi_\mu = \chi_\nu = -1, & \chi_\beta = -\sigma^b - \sigma^{-b}, & \text{if } \varepsilon_\beta = -1 \text{ and } 2\beta \equiv s^b + s^{-b}, \\ & & \chi_\alpha = 0, & \text{if } \varepsilon_\alpha = +1 \text{ .}\end{array}\]

For \(\sigma\) the value \(+1\) is inadmissible, and when \(\frac{1}{2}(p + 1)\) is even, so is the value \(-1\). The number of these solutions is therefore
\[n = \frac{1}{4}(p - \varepsilon) - \frac{1}{2}(1 - \varepsilon). \tag{12.}\]
With this the \(k = \frac{1}{2}(p - 1) + 3\) characters have all been found. For each of them a number \(e\) still has to be determined with the help of the formula
\[\frac{hf}{e} = \sum h_\alpha \chi_\alpha \chi_{\alpha'}.\]
One finds that \(e = f\) in all \(k\) cases. The factors of proportionality have thus been chosen in accordance with the rule given in \Go{en-F91-s3}{§ 3}.

I will put the \(k\) characters together once more, using the notation introduced in \Go{en-F91-s5}{§ 5}:

\FitTab{\begin{tabular}{c|ccccc} \(n\) & \(1\) & \(1\) & \(2\) & \(\frac{1}{4}(p - \varepsilon) - 1\) & \(\frac{1}{4}(p - \varepsilon) - \frac{1}{2}(1 - \varepsilon)\) \\ \hline \(\chi(E)\) & \(1\) & \(p\) & \(\frac{1}{2}(p + \varepsilon)\) & \(p + 1\) & \(p - 1\) \\ \(\chi(P)\) & \(1\) & \(0\) & \(\frac{1}{2}(\varepsilon \pm \sqrt{\varepsilon p})\) & \(1\) & \(-1\) \\ \(\chi(Q)\) & \(1\) & \(0\) & \(\frac{1}{2}(\varepsilon \mp \sqrt{\varepsilon p})\) & \(1\) & \(-1\) \\ \(\chi(R^a)\) & \(1\) & \(1\) & \(\frac{1}{2}(1 + \varepsilon)(-1)^a\) & \(\varrho^a + \varrho^{-a}\) & \(0\) \\ \(\chi(S^b)\) & \(1\) & \(-1\) & \(-\frac{1}{2}(1 - \varepsilon)(-1)^b\) & \(0\) & \(-\sigma^b - \sigma^{-b}\) \end{tabular}}

\noindent For \(p = 3\) and \(p = 5\) this gives the characters of the group of the tetrahedron and of the icosahedron stated in \Go{en-F91-s8}{§ 8}.

\UnitStart{F92}{1}{1896e. The Prime Factors of the Group Determinant}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1896, pp.~1343–1382}
\NFolio{F92}{1343}\ChapTitle{On the Prime Factors of the Group Determinant}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
The theory of the characters of a group, whose foundations I developed in my last paper, requires for its further elaboration the study of a determinant whose order is equal to the order of the group. Following \textsc{Dedekind}, who first recognized its importance for the theory of groups and drew my attention to it, I call it the \emph{group determinant} corresponding to the group. I use the \(h\) elements \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) of the group \(\mathfrak{H}\) as indices for \(h\) independent variables \(x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \cdots\). In choosing this notation I lay it down that, if \(L = MN\), then also \(x_L = x_{MN}\). From these \(h\) quantities, which are distinguished from one another by \emph{one} index, I form \(h^2\) quantities that carry \emph{two} indices, by putting \(x_{P,Q} = x_{PQ^{-1}}\). If \(G_1,\penalty300  G_2,\penalty300  \cdots G_h\) are the \(h\) elements of \(\mathfrak{H}\) in some definite order, I consider the matrix \((x_{P,Q}) = (x_{PQ^{-1}})\), whose \(h\) rows we get by putting for \(P\) the \(h\) elements \(G_1,\penalty300  G_2,\penalty300  \cdots G_h\) one after another, and whose \(h\) columns we get by putting for \(Q\) the same \(h\) elements in the same order. This matrix has certain symmetry properties that depend on the constitution of the group \(\mathfrak{H}\). Each row contains all the \(h\) variables, and so does each column. The different rows (columns) differ from one another only in the arrangement of the variables. The group determinant that corresponds to the group \(\mathfrak{H}\) is the determinant of this matrix
\[\Theta = |x_{P,Q}| = |x_{PQ^{-1}}|.\]

If we add to the elements of the first row those of all the other rows, the elements of the first row all become equal to \(\sum x_R = \xi\). Hence the polynomial \(\Theta\) of degree \(h\) in the \(h\) variables \(x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \cdots\) is divisible by the linear function \(\xi\). Therefore, apart from the trivial case \(h = 1\), \(\Theta\) always decomposes into factors of lower degree. The number \(k\) of the different irreducible factors or prime \NFolio{F92}{1344}factors of \(\Theta\) is equal to the number of classes of conjugate elements into which the elements of \(\mathfrak{H}\) fall. If \(f\) is the degree of such a prime factor \(\Phi\), then \(\Theta\) is divisible by the \(f\)th power of \(\Phi\) and by no higher one. The degree \(f\) is a divisor of the order \(h\). By a linear substitution \(\Phi\) can be transformed into a function of \(f^2\) variables, but not of fewer, and if every prime factor of
\[\Theta = \prod \Phi^f\]
is recast in this way, the \(\sum f^2 = h\) new variables are all independent of one another. If we always set those variables \(x_R\) equal to one another whose indices are elements of the same class, then
\[\Phi = \xi^f\]
becomes the \(f\)th power of a linear function \(\xi\) of \(k\) independent variables, and the \(k\) linear functions that arise in this way from the \(k\) prime factors of \(\Theta\) are linearly independent. The coefficients of the linear function \(\xi\) yield a character \(\chi\) of the group \(\mathfrak{H}\), and from its \(k\) values \(\chi(R)\) the coefficients of the prime function \(\Phi\) can all be computed. The theory of the general group determinant, in which the \(h\) quantities \(x_R\) vary without restriction, is thus reduced to the theory of the special group determinant, in which the variability of these quantities is restricted by the conditions \(x_{BA} = x_{AB}\). But the computation of this determinant of order \(h\)
\[\Theta = \prod \xi^{f^2}\]
can be reduced to that of a determinant of order \(k\)
\[\left| \sum\limits_{\gamma} \frac{1}{h_\alpha} h_{\alpha\beta'\gamma} x_\gamma \right| = \prod \xi\]
in which the linear factor \(\xi\), which occurs in \(\Theta\) raised to the power \(f^2\), is contained only once. The definition of the positive integers \(h_{\alpha\beta\gamma}\) and the development of their relations to the characters make up the main content of my paper \emph{\Go{en-F91}{Über Gruppencharaktere}}, Sitzungsberichte 1896, which I will cite in what follows as \emph{Ch.}

Properties quite analogous to those of such a prime factor \(\Phi\) of a group determinant belong to the polynomial of degree \(2^{\varrho}\) in \(2^{2\varrho}\) variables that I studied in my paper \emph{Über Thetafunctionen mehrerer Variabelen} (\textsc{Crelle's} Journal vol. 96). There, however, I was led to it not by considering the group of the relations that hold between the theta functions, but by the addition theorem that is valid for these functions. Otherwise the group determinant \NFolio{F92}{1345}has so far been studied only in the case of commutative groups, where its prime factors are all linear. For some particularly simple noncommutative groups \textsc{Dedekind} decomposed the determinant \(\Theta\) into prime factors by calculation in the year 1886, and his interesting results, which he communicated to me a short time ago, have prompted me to study the decomposition of the group determinant into prime factors in general, for an arbitrarily given group.

\Head{\SecMark{F92-s1}{§ 1}§ 1.}
I denote the determinant of the matrix of degree \(h\)\FA{q-F92-1-1}
\[(x_{P,Q}) = (x_{PQ^{-1}}) = (x)\tag{1.}\]
by\FA{q-F92-1-2}
\[|x_{P,Q}| = |x_{PQ^{-1}}| = \Theta(x_E, x_A, x_B, x_C, \cdots) = \Theta(x_R) = \Theta(x) = \Theta. \tag{2.}\]
By \(E\) I always understand the principal element. In the sign \(\Theta(x_R)\), \(R\) means a variable element, for which the \(h\) elements \(E,\penalty300  A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) of the group \(\mathfrak{H}\) are to be put. When the notation \((x)\) or \(\Theta(x)\) is used, \(x\) is an empty sign, which acquires a meaning only when the indices \(E,\penalty300  A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) are attached to it.

Now let \(y_E,\penalty300  y_A,\penalty300  y_B,\penalty300  y_C \cdots\) be a second system of \(h\) independent variables. From them I form the matrix\FA{q-F92-1-3}
\[(y_{P,Q}) = (y_{PQ^{-1}}) = (y). \tag{3.}\]
We get its rows (columns) by putting for \(P\,(Q)\) the \(h\) elements \(G_1,\penalty300  G_2,\penalty300  \cdots G_h\) of \(\mathfrak{H}\) in the same order in which they were used in forming the matrix \Go{en-q-F92-1-1}{(1.)}.

From those two systems of \(h\) variables each, \(x_R\) and \(y_R\), I form a third system \(z_R\) by putting\FA{q-F92-1-4}
\[z_A = \sum x_R y_S \qquad (RS = A).\tag{4.}\]
In this sum the \(h\) elements of \(\mathfrak{H}\) are to be put for \(R\), and each element \(R\) is to be combined with the element \(S\ (= R^{-1}A)\) that satisfies the condition \(RS = A\) (not \(SR = A\)), so that \(S\) too runs through the \(h\) elements of \(\mathfrak{H}\), combined each time with \(R = AS^{-1}\). Then composing the two matrices \Go{en-q-F92-1-1}{(1.)} and \Go{en-q-F92-1-3}{(3.)}, which have the symmetry properties assumed here, those that depend on the constitution of the group \(\mathfrak{H}\), gives the matrix\FA{q-F92-1-5}
\[(z_{P,Q}) = (z_{PQ^{-1}}) = (z) = (x)(y)\tag{5.}\]
\NFolio{F92}{1346}with the same symmetry properties. For we have
\[z_{P,Q} = \sum\limits_{R} x_{P,R}\, y_{R,Q} = \sum\limits_{R} x_{PR^{-1}}\, y_{RQ^{-1}}.\]
If we put \(R = SQ\) in this sum, \(S\) runs through the \(h\) elements of \(\mathfrak{H}\) simultaneously with \(R\), only in a different order, and by \Go{en-q-F92-1-4}{(4.)} we get
\[z_{P,Q} = \sum\limits_{S} x_{PQ^{-1}S^{-1}}\, y_S = z_{PQ^{-1}}.\]

The same theorem holds when we compose any number of such matrices. If, for example, \(z_E,\penalty300  z_A,\penalty300  z_B,\penalty300  z_C,\penalty300  \cdots\) are \(h\) arbitrary quantities, and if we put
\[v_A = \sum x_R\, y_S\, z_T, \qquad (RST = A)\]
then the matrix \((v_{PQ^{-1}}) = (v) = (x)(y)(z)\) is composed of the three matrices \((x)\), \((y)\) and \((z)\) in this order. If we compose the matrix \((x)\) with itself \(n\) times, let the resulting matrix be
\[(x_{P,Q})^n = (x)^n = (x^{(n)}_{PQ^{-1}}) = (x^{(n)}).\]
Then\FA{q-F92-1-6}
\[x^{(n)}_R = \sum x_{R_1} x_{R_2} \cdots x_{R_n}. \qquad (R_1 R_2 \cdots R_n = R).\tag{6.}\]

Accordingly, every function of the matrix \((x)\) also has the symmetry properties assumed here, for example the \emph{adjoint matrix} of \((x)\) (\emph{\Go{en-F12}{Über lineare Substitutionen und bilineare Formen}}, \textsc{Crelle's} Journal vol. 84 p. 7), and likewise the \emph{principal matrix} (unit matrix)
\[(x)^0 = (\varepsilon_{P,Q}) = (\varepsilon_{PQ^{-1}}) = (\varepsilon),\]
where \(\varepsilon_R = 0\) except when \(R = E\), and \(\varepsilon_E = 1\).

Now let \(\Phi,\penalty300  \Phi',\penalty300  \Phi'',\penalty300  \cdots\) be the different indecomposable functions (prime functions) that divide\FA{q-F92-1-7}
\[\Theta = \Phi^e \Phi'^{e'} \Phi''^{e''} \cdots = \prod \Phi^e\tag{7.}\]
and let \(f,\penalty300  f',\penalty300  f'' \cdots\) be the degrees of these homogeneous polynomials in the \(h\) variables \(x_E,\penalty300  x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \cdots\). In the group determinant \(\Theta\) the elements of the diagonal, and only these, are equal to \(x_E\). Hence \(\Theta\) reduces to \(x_E^h\) when all the variables except \(x_E\) are set equal to zero, and consequently \(\Phi\) then also reduces to the \(f\)th power of \(x_E\). We can therefore choose the constant factor of \(\Phi\), which is still undetermined, so that \(x_E^f\) has the coefficient 1 in this function.

By the multiplication theorem for determinants, the equations \Go{en-q-F92-1-2}{(2.)} and \Go{en-q-F92-1-5}{(5.)} imply the relation\FA{q-F92-1-8}
\[\Theta(z) = \Theta(x)\ \Theta(y). \tag{8.}\]
From this there follows for every prime factor of \(\Theta\)
\[\Phi = \Phi(x_E, x_A, x_B, x_C, \cdots) = \Phi(x_R) = \Phi(x)\]
\NFolio{F92}{1347}the analogous relation\FA{q-F92-1-9}
\[\Phi(z) = \Phi(x)\Phi(y), \text{ if } (z) = (x)(y),\tag{9.}\]
by which the function \(\Phi\) can be characterized independently of its connection with the group determinant \(\Theta\). For if we decompose the right-hand side of equation \Go{en-q-F92-1-8}{(8.)} into prime factors, it follows that \(\Phi(z)\) breaks up into the product of a function \(\Lambda(x)\) of the \(h\) variables \(x_R\) alone and a function \(\Mu(y)\) of the \(h\) variables \(y_R\) alone. If we then put \(y_R = \varepsilon_R\) in the equation \(\Phi(z) = \Lambda(x)\ \Mu(y)\), we get \(z_R = x_R\), and so \(\Phi(x) = \Lambda(x)\ \Mu(\varepsilon)\). Likewise \(\Mu(y) = \Lambda(\varepsilon)\ \Phi(y)\) and \(\Lambda(\varepsilon)\ \Mu(\varepsilon) = \Phi(\varepsilon) = 1\).

Conversely, every indecomposable homogeneous polynomial \(\Phi\) in \(x_E,\penalty300  x_A,\penalty300  x_B,\penalty300  \cdots\) that satisfies the condition \Go{en-q-F92-1-9}{(9.)} must be a factor of the group determinant \(\Theta(x)\). For if in this equation we put for \((y)\) the adjoint matrix of \((x)\), we get \(z_R = \varepsilon_R \Theta(x)\), and so
\[\Phi(z) = \Theta(x)^f = \Phi(x)\Phi(y),\]
where \(y_A\) is a polynomial in the \(h\) variables \(x_R\). Hence the function \(\Phi(x)\), because it is indecomposable, must be a factor of \(\Theta(x)\).

With the help of the relation \Go{en-q-F92-1-9}{(9.)} all the properties of determinants that flow from the multiplication theorem can be carried over to the prime factors of the group determinant, in particular the properties that I developed in my paper \emph{\Go{en-F49}{Über vertauschbare Matrizen}} (p. 601 of this volume), cited in what follows as \emph{V.}

\Head{\SecMark{F92-s2}{§ 2}§ 2.}
Every prime factor \(\Phi(x)\) of the group determinant satisfies the condition
\[\Phi(z) = \Phi(x)\Phi(y), \tag{1.}\]
if we put
\[z_C = \sum x_A y_B \qquad (AB = C).\tag{2.}\]
With the help of this relation the linear factors\FA{q-F92-2-3}
\[\Phi(x) = \sum \chi(A) x_A\tag{3.}\]
can be determined completely. For from the equation
\[(\sum \chi(A) x_A)(\sum \chi(B) y_B) = (\sum \chi(C) z_C) = \sum \chi(AB) x_A y_B\]
there follows for the coefficients \(\chi(A)\) of these functions the relation\FA{q-F92-2-4}
\[\chi(AB) = \chi(A)\chi(B). \tag{4.}\]
\NFolio{F92}{1348}Therefore \(\chi(E) = 1\), \(\chi(A)\chi(A^{-1}) = 1\) and more generally \(\chi(ABCD \cdots) = \chi(A)\chi(B)\chi(C)\chi(D) \cdots\), and consequently
\[\chi(B^{-1}A^{-1}BA) = \chi(B^{-1})\chi(A^{-1})\chi(B)\chi(A) = 1.\]

The element \(F\) that is given in terms of \(A\) and \(B\) by the equation
\[BA = ABF\tag{5.}\]
I call, following \textsc{Dedekind}, the \emph{commutator} of \(A\) and \(B\). Accordingly \(\chi(F) = 1\) for every commutator \(F\) of any two elements of the group \(\mathfrak{H}\). If \(T\) is an arbitrary element of \(\mathfrak{H}\), and if
\[T^{-1}AT = A', \quad T^{-1}BT = B', \quad T^{-1}FT = F',\]
then also \(B'A' = A'B'F'\). So if \(F\) is a commutator, every element \(F'\) conjugate to \(F\) is one too. If we divide the elements of \(\mathfrak{H}\) into classes of conjugate elements, the commutators are thus formed by all the elements of some of these classes. The group \(\mathfrak{G}\) \emph{generated} by them is therefore an invariant subgroup of \(\mathfrak{H}\). (It can also be equal to \(\mathfrak{H}\), or also equal to the principal group \(\mathfrak{E}\), the latter if and only if \(\mathfrak{H}\) is a commutative group.) If \(G\) is an element of \(\mathfrak{G}\), there are commutators \(F,\penalty300  F',\penalty300  F'',\penalty300  \cdots\) (which need not be different) such that \(G = FF'F'' \cdots\). Hence \(\chi(G) = \chi(F)\chi(F')\chi(F'') \cdots = 1\). Now let
\[\mathfrak{H} = \mathfrak{G}A + \mathfrak{G}B + \mathfrak{G}C + \cdots,\]
so that \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) are the elements of \(\mathfrak{H}\) that are different (mod. \(\mathfrak{G}\)). Their number is \(\frac{h}{g}\), if \(g\) is the order of \(\mathfrak{G}\). The \(\frac{h}{g}\) complexes \(\mathfrak{G} A = A\mathfrak{G},\penalty300  \mathfrak{G} B = B\mathfrak{G},\penalty300  \cdots\) form a group, which is denoted by \(\frac{\mathfrak{H}}{\mathfrak{G}}\). If \(\mathfrak{G}\) is the commutator group, then \(\frac{\mathfrak{H}}{\mathfrak{G}}\) is a commutative (\textsc{Abel}ian) group, and for \(\frac{\mathfrak{H}}{\mathfrak{G}}\) to be a commutative group it is necessary and sufficient that \(\mathfrak{G}\) be divisible by the commutator group. For if \(\mathfrak{G} A\) and \(\mathfrak{G} B\) are two elements of \(\frac{\mathfrak{H}}{\mathfrak{G}}\), there is an element \(F\) in \(\mathfrak{G}\) such that \(BA = ABF\), and so also \(\mathfrak{G} BA = \mathfrak{G} ABF\). Now \(\mathfrak{G} ABF = (\mathfrak{G} A)(\mathfrak{G} B)(\mathfrak{G} F)\) and \(\mathfrak{G} F = \mathfrak{G}\), and so
\[(\mathfrak{G}B)(\mathfrak{G}A) = (\mathfrak{G}A)(\mathfrak{G}B).\]
\textsc{Dedekind} found these properties of the commutator group in the year 1880. But they were first published by \textsc{Miller}, \emph{The regular substitution groups whose order is less than 48.} Quarterly Journal of Math. 1896, vol. 28, p. 266.

If \(G\) is any element of \(\mathfrak{G}\), then \(\chi(GA) = \chi(G)\chi(A) = \chi(A)\). Hence \(\chi(R)\) has the same value for all the elements \(R\) of the complex \(\mathfrak{G} A\). We \NFolio{F92}{1349}can therefore also assign the number \(\chi(A)\) to the complex \(\mathfrak{G} A\). Since these complexes form a commutative group, and the numbers \(\chi(A)\) assigned to them have the property \Go{en-q-F92-2-4}{(4.)}, the numbers \(\chi(A),\penalty300  \chi(B),\penalty300  \chi(C),\penalty300  \cdots\) form a character of the commutative group \(\frac{\mathfrak{H}}{\mathfrak{G}}\). For such a group there are, as is well known, always \(\frac{h}{g}\) different characters, whose values are all roots of unity. If \(\psi\) is one of them, and if we put \(\chi(R) = \psi(\mathfrak{G} A)\) for every element \(R\) contained in the complex \(\mathfrak{G} A\), then \(\chi(G) = 1\) for every element \(G\) of the group \(\mathfrak{G}\), and equation \Go{en-q-F92-2-4}{(4.)} holds for any two elements of \(\mathfrak{H}\). Further, the function \Go{en-q-F92-2-3}{(3.)} whose coefficients are these values \(\chi(A)\) is then a linear factor of the group determinant \(\Theta\). For if we put \(y_R = \chi(R) x_R\), then
\[y_{PQ^{-1}} = \chi(PQ^{-1}) x_{PQ^{-1}} = \chi(P)\chi(Q^{-1}) x_{PQ^{-1}},\]
and therefore \(|y_{PQ^{-1}}| = |x_{PQ^{-1}}|\). But this determinant contains the factor \(\sum y_R = \sum \chi(R) x_R = \Phi\), and only to the first power. For if we add the elements of all the rows to those of the first row, these all become equal to \(\sum y_R = \Phi\), and if we then cancel the factor \(\Phi\), all equal to 1. If we now subtract the elements of the first column from those of the following ones, we see that \(\Theta : \Phi\) depends only on the differences \(y_B - y_A\). Therefore this quotient cannot be divisible by the sum \(\sum y_R\) once more.

Consequently the number of linear factors of the group determinant is equal to the quotient of the order of the group by the order of its commutator group, and every linear factor is contained in \(\Theta\) only to the first power.

\textsc{Dedekind} found this theorem by induction. One linear factor, namely \(\sum x_R\), always exists. The corresponding character, \(\chi(R) = 1\) for every element \(R\), is called the \emph{principal character}. If \(\mathfrak{G} = \mathfrak{H}\), there is no other linear factor. This must always happen when \(\mathfrak{H}\) is a simple group whose order is a composite number.

\Head{\SecMark{F92-s3}{§ 3}§ 3.}
Now choose an arbitrary integer \(f \leq h\) and try to form a polynomial \(\Phi\) of degree \(f\) in the \(h\) variables \(x_E,\penalty300  x_A,\penalty300  x_B,\penalty300  \cdots\) that satisfies the condition \Go{en-q-F92-1-9}{(9.)} \Go{en-F92-s1}{§ 1}. In it the coefficient of \(x_E^f\) must be equal to 1. For if we put \(y_R = \varepsilon_R\), we get \(z_R = x_R\), so that \(\Phi(x) = \Phi(x)\Phi(\varepsilon)\), and therefore \(\Phi(\varepsilon) = 1\). But \(\Phi(\varepsilon)\) is the coefficient of \(x_E^f\) in \(\Phi(x)\). Now, when \(R\) is different from \(E\), I denote the coefficient of \(x_E^{f-1} x_R\) in \(\Phi(x)\) by \(\chi(R)\), but \NFolio{F92}{1350}I put
\[\chi(E) = f. \tag{1.}\]

For every element \(R\), \(\chi(R)\) is then the coefficient of \(x_E^{f-1}\) in \(\frac{\partial \Phi}{\partial x_R}\). If \(u\) is a variable, I put for brevity
\[\Phi(x + u\varepsilon) = \Phi(x_E + u, x_A, x_B, x_C, \cdots).\]
The sign \(u\), which denotes a variable quantity, is here to be sharply distinguished from the empty signs \(x\) and \(\varepsilon\), which acquire a meaning only when the indices \(E,\penalty300  A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) are attached. Now if\FA{q-F92-3-2}
\[\Phi(x + u\varepsilon) = u^f + \Phi_1 u^{f-1} + \Phi_2 u^{f-2} + \cdots + \Phi_f, \tag{2.}\]
then \(\Phi_n\) is a homogeneous polynomial of degree \(n\) in the \(h\) variables \(x_E,\penalty300  x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \cdots\); here \(\Phi_f = \Phi\) and
\[\Phi_n = \frac{1}{(f-n)!}\ \frac{\partial^{f-n}\Phi}{\partial x_E^{f-n}}, \quad \frac{\partial \Phi_{n+1}}{\partial x_E} = (f-n)\Phi_n. \tag{3.}\]
Finally,\FA{q-F92-3-4}
\[\Phi_1 = \sum \chi(R) x_R. \tag{4.}\]
I regard the \(h\) constants \(\chi(R)\) as the values of a function \(\chi\). If \(\Phi\) is indecomposable, I call \(\chi\) the \emph{character of degree \(f\)} of the group \(\mathfrak{H}\) that corresponds to the prime function \(\Phi\) of degree \(f\).

In particular, if \(\sum \psi(R) x_R\) is a linear factor of \(\Theta\), then \(\psi(R)\) is called a character of the first degree of \(\mathfrak{H}\). For this, as shown above, the relation
\[\psi(A)\psi(B) = \psi(AB)\]
is the necessary and sufficient condition. If we put \(\psi(R) x_R = y_R\), then \(\Theta(y) = \Theta(x)\). So if \(\Phi(x)\) is a prime factor of degree \(f\) of \(\Theta(x)\), then \(\Phi(y)\) is one too. In it the coefficient of \(x_E^{f-1} x_R\) is equal to \(\chi(R)\psi(R)\). Thus the following theorem holds:

\emph{If \(\chi(R)\) is a character of degree \(f\) and \(\psi(R)\) a character of the first degree of \(\mathfrak{H}\), then \(\chi(R)\psi(R)\) is also a character of degree \(f\) of \(\mathfrak{H}\).}

This new character is equal to \(\chi(R)\) if \(\psi(R)\) is the \emph{principal character}. But in other cases, too, it need not be different from \(\chi(R)\), namely when \(\chi(R) = 0\) for every element \(R\) for which \(\psi(R)\) is different from 1.

Let \(u_1,\penalty300  u_2,\penalty300  \cdots u_f\) be the \(f\) values of \(-u\) for which
\[\Phi(x + u\varepsilon) = (u + u_1)(u + u_2) \cdots (u + u_f)\tag{5.}\]
vanishes. Let \(a,\penalty300  v_1,\penalty300  v_2,\penalty300  \cdots v_n\) be constants and
\[g(u) = a(u + v_1)(u + v_2) \cdots (u + v_n)\]
\NFolio{F92}{1351}a polynomial in \(u\). Then, if the variable \(u\) is replaced by the matrix \((x)\), we also have
\[(y) = g\big((x)\big) = a\big((x) + v_1(\varepsilon)\big)\big((x) + v_2(\varepsilon)\big) \cdots \big((x) + v_n(\varepsilon)\big).\]
Therefore, by applying the relation \Go{en-q-F92-1-9}{(9.)} \Go{en-F92-s1}{§ 1} repeatedly, we find
\[\Phi(y) = a^f \Phi(x + v_1\varepsilon)\Phi(x + v_2\varepsilon) \cdots \Phi(x + v_n\varepsilon).\]
If we put here
\[\Phi(x + v\varepsilon) = (u_1 + v)(u_2 + v) \cdots (u_f + v),\]
we get the theorem: If the matrix \((y) = g\big((x)\big)\) is a polynomial in the matrix \((x)\), then
\[\Phi(y) = g(u_1) g(u_2) \cdots g(u_f).\]
If we replace \(g(u)\) here by \(g(u) + v\), where \(v\) is a parameter, but keep the abbreviation \((y)\) for \(g\big((x)\big)\), we get the equation
\[\Phi(y + v\varepsilon) = \big(v + g(u_1)\big)\big(v + g(u_2)\big) \cdots \big(v + g(u_f)\big).\]
If, for example, \(g(u) = u^n\), then
\[\Phi(x^{(n)} + v\varepsilon) = (v + u_1^n)(v + u_2^n) \cdots (v + u_f^n).\]
From this, by comparing the coefficients of \(v^{f-1}\), we find by \Go{en-q-F92-3-4}{(4.)}\FA{q-F92-3-6}
\[S_n = \sum\limits_{R} \chi(R) x_R^{(n)}, \tag{6.}\]
where \(S_n\) is the sum of the \(n\)th powers of the \(f\) quantities \(u_1,\penalty300  u_2,\penalty300  \cdots u_f\). By formula \Go{en-q-F92-1-6}{(6.)} \Go{en-F92-s1}{§ 1} this can also be written\FA{q-F92-3-7}
\[S_n = \sum\limits_{R_1, R_2, \cdots R_n} \chi(R_1 R_2 \cdots R_n) x_{R_1} x_{R_2} \cdots x_{R_n}, \tag{7.}\]
where each of the \(n\) summation indices \(R_1,\penalty300  R_2,\penalty300  \cdots R_n\) runs through the \(h\) elements of \(\mathfrak{H}\) independently of the others.

But from the power sums \(S_n\) the coefficients \(\Phi_n\) of the function \Go{en-q-F92-3-2}{(2.)} can be computed by the formula\FA{q-F92-3-8}
\[(-1)^n \Phi_n = \sum \frac{(-1)^{a+b+c+\cdots} S_1^a S_2^b S_3^c \cdots}{1^a 2^b 3^c \cdots a!\, b!\, c! \cdots}, \qquad (a + 2b + 3c + \cdots = n)\tag{8.}\]
where \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) run through all the integers (\(\geq 0\)) that satisfy the condition \(a + 2b + 3c + \cdots = n\). This formula also holds when \(n > f\), if we then put \(\Phi_n = 0\). With its help we will represent the functions \(\Phi_2,\penalty300  \Phi_3,\penalty300  \cdots\) and especially \(\Phi_f = \Phi\). The coefficients of \(\Phi\) are polynomials in the \(h\) constants \(\chi(R)\), whose coefficients are rational numbers. If we choose \(n > f\), that formula yields relations that the \(h\) quantities \(\chi(R)\) must satisfy. But before I pass to these calculations, I must first set down an important property of the function \(\chi(R)\).

\NFolio{F92}{1352}If in equation \Go{en-q-F92-1-9}{(9.)} \Go{en-F92-s1}{§ 1} we put all the variables \(y_R = 0\) except one, \(y_A\), we get
\[\Phi(x_{RA^{-1}}) = \vartheta(A)\Phi(x_R), \tag{9.}\]
where \(\vartheta(A)\) denotes the coefficient of \(x_A^f\) in \(\Phi(x_R)\). But if we put all the variables \(x_R = 0\) except one, \(x_A\) (and then replace the letter \(y\) by \(x\)), we get\FA{q-F92-3-10}
\[\Phi(x_{A^{-1}R}) = \vartheta(A)\Phi(x_R). \tag{10.}\]
If here, \(B\) being a fixed element, we replace the variable \(x_R\) by \(x_{B^{-1}R}\) for every index \(R\), we find
\[\Phi(x_{B^{-1}A^{-1}R}) = \vartheta(A)\Phi(x_{B^{-1}R}) = \vartheta(A)\vartheta(B)\Phi(x_R).\]
If, on the other hand, we replace \(A\) by \(AB\) in equation \Go{en-q-F92-3-10}{(10.)}, we have
\[\Phi(x_{B^{-1}A^{-1}R}) = \vartheta(AB)\Phi(x_R).\]

Therefore \(\vartheta(AB) = \vartheta(A)\vartheta(B)\), and accordingly \(\vartheta(R)\) is a character of the first degree of the group \(\mathfrak{H}\), a root of unity. If \(A\) is a fixed element, and if for every \(R\) we put \(y_R = x_{RA^{-1}}\), then
\[y_{P,Q} = y_{PQ^{-1}} = x_{PQ^{-1}A^{-1}} = x_{P,AQ}.\]
But if we replace \(Q\) by \(AQ\) in the determinant \(|x_{P,Q}|\), this changes only the order of the \(h\) columns. If \(m\) is the order of the element \(A\), that permutation of the \(h\) columns consists entirely of cycles of order \(m\). The number of these cycles is therefore \(\frac{h}{m}\), and consequently the permutation is even or odd according as \(h - \frac{h}{m}\) is even or odd. Hence
\[\Theta(x_{RA^{-1}}) = (-1)^{h - \frac{h}{m}} \Theta(x_R),\]
and so
\[\prod \vartheta(A)^e = (-1)^{h - \frac{h}{m}}. \tag{11.}\]

If in equation \Go{en-q-F92-3-10}{(10.)} we replace \(x_R\) by \(x_{RA}\), we get
\[\Phi(x_{A^{-1}RA}) = \vartheta(A)\ \Phi(x_{RA}) = \vartheta(A)\vartheta(A^{-1})\Phi(x_R),\]
and so\FA{q-F92-3-12}
\[\Phi(x_{A^{-1}RA}) = \Phi(x_R). \tag{12.}\]
The function \(\Phi(x_R)\) thus remains unchanged when for every index \(R\) we replace the variable \(x_R\) by \(x_{A^{-1}RA}\), where \(A\) is a fixed element of \(\mathfrak{H}\). The variable \(x_E\) remains unchanged in this. But by comparing the coefficients of \(x_E^{f-1} x_R\) we find from \Go{en-q-F92-3-12}{(12.)} that \(\chi(ARA^{-1}) = \chi(R)\) or, if we put \(R = BA\),\NFolio{F92}{1353}\FA{q-F92-3-13}
\[\chi(AB) = \chi(BA). \tag{13.}\]
So if we divide the \(h\) elements of \(\mathfrak{H}\) into classes of conjugate elements, \(\chi(R)\) has the same value for all the elements \(R\) of a class.

I now turn to the computation of the functions \(\Phi_n\) with the help of formula \Go{en-q-F92-3-8}{(8.)}. First of all, by \Go{en-q-F92-3-6}{(6.)},
\[\begin{gathered} \Phi_1 = S_1 = \sum \chi(A) x_A, \\ 2\Phi_2 = S_1^2 - S_2 = \sum \big(\chi(A)\chi(B) - \chi(AB)\big) x_A x_B, \\ \begin{aligned} 6\Phi_3 = S_1^3 - 3S_1 S_2 + 2S_3 = \sum \big(&\chi(A)\chi(B)\chi(C) - \chi(A)\chi(BC) - \chi(B)\chi(AC) \\ &- \chi(C)\chi(AB) + \chi(ABC) + \chi(ACB)\big) x_A x_B x_C. \end{aligned} \end{gathered}\]

I therefore put
\[\begin{aligned} \chi(A, B) &= \chi(A)\chi(B) - \chi(AB) \\ \chi(A, B, C) &= \chi(A)\chi(B)\chi(C) - \chi(A)\chi(BC) - \chi(B)\chi(AC) \\ &\quad - \chi(C)\chi(AB) + \chi(ABC) + \chi(ACB). \end{aligned} \tag{14.}\]
This expression is symmetric in \(A,\penalty300  B,\penalty300  C\), because by \Go{en-q-F92-3-13}{(13.)} \(\chi(ABC)\) remains unchanged when the elements \(A,\penalty300  B,\penalty300  C\) are permuted cyclically. The general law of formation of the coefficients of the function\FA{q-F92-3-15}
\[n!\, \Phi_n(x) = \sum\limits_{R_1, R_2, \cdots R_n} \chi(R_1, R_2, \cdots R_n) x_{R_1} x_{R_2} \cdots x_{R_n}\tag{15.}\]
is somewhat complicated: Let \(A,\penalty300  B,\penalty300  C,\penalty300  D,\penalty300  F,\penalty300  G,\penalty300  H,\penalty300  \cdots L,\penalty300  M\) be any \(n\) of the \(h\) elements of \(\mathfrak{H}\), different or equal. Form the \(n!\) permutations of \(n\) symbols and decompose each of them into cyclic factors. If we then put the \(n\) elements \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots L,\penalty300  M\) for the \(n\) symbols, let, say,\FA{q-F92-3-16}
\[(ABCD)(FGH) \cdots (LM)\tag{16.}\]
be one of these \(n!\) permutations. Assign to it the product\FA{q-F92-3-17}
\[\pm \chi(ABCD)\chi(FGH) \cdots \chi(LM)\tag{17.}\]
where the sign \(+\) or \(-\) is to be chosen according as the permutation \Go{en-q-F92-3-16}{(16.)} is even or odd. In the permutation \Go{en-q-F92-3-16}{(16.)} the sign \((FGH)\) means that the three symbols \(F,\penalty300  G,\penalty300  H\) are to be permuted cyclically, but in the expression \Go{en-q-F92-3-17}{(17.)} \(FGH\) means the product of the three elements \(F,\penalty300  G,\penalty300  H\).

A given permutation can be represented as a product of cyclic factors in only one way. We can, however, arrange the individual cycles as we like and, within each cycle, permute the symbols cyclically without changing its meaning. But other rearrangements are not allowed. Thus the permutation \Go{en-q-F92-3-16}{(16.)} \NFolio{F92}{1354}is equal to
\[(GHF)\ (ML) \cdots (CDAB).\]
But in the corresponding product \Go{en-q-F92-3-17}{(17.)} the same changes are permitted, for \(\chi(ABCD)\) remains unchanged when the elements \(A,\penalty300  B,\penalty300  C,\penalty300  D\) are permuted cyclically. Let the sum of the \(n!\) products corresponding to the \(n!\) permutations be
\[\chi(A, B, C, \cdots L, M) = \sum{}^{(n)} (\pm \prod \chi). \tag{18.}\]
This function remains unchanged when the \(n\) elements
\[A, B, C, \cdots L, M\]
are permuted among themselves in any way. If the permutation \Go{en-q-F92-3-16}{(16.)} consists of \(l\) cycles, it is even or odd according as \(n - l\) is even or odd. Hence we can also write\FA{q-F92-3-19}
\[(-1)^n \chi(A, B, C, \cdots L, M) = \sum{}^{(n)} (\prod - \chi). \tag{19.}\]
For example, no matter whether the elements denoted by \(A,\penalty300  B,\penalty300  C,\penalty300  D\) are different or not,\FA{q-F92-3-20}
\[\begin{aligned} \chi(A, B, C, D) = \\ \chi(A)\chi(B)\chi(C)\chi(D) - \chi(B)\chi(C)\chi(AD) - \chi(A)\chi(C)\chi(BD) - \chi(A)\chi(B)\chi(CD) \\ - \chi(A)\chi(D)\chi(BC) - \chi(B)\chi(D)\chi(AC) - \chi(C)\chi(D)\chi(AB) \\ + \chi(BC)\chi(AD) + \chi(AC)\chi(BD) + \chi(AB)\chi(CD) \\ + \chi(A)\chi(BCD) + \chi(B)\chi(ACD) + \chi(C)\chi(ABD) + \chi(D)\chi(ABC) \\ + \chi(A)\chi(BDC) + \chi(B)\chi(ADC) + \chi(C)\chi(ADB) + \chi(D)\chi(ACB) \\ - \chi(ABCD) - \chi(ACBD) - \chi(BACD) - \chi(BCAD) - \chi(CABD) - \chi(CBAD). \end{aligned} \tag{20.}\]

I now form the sum
\[(-1)^n \sum \chi(A, B, C, \cdots L, M)\ x_A x_B x_C \cdots x_L x_M,\]
in which each of the \(n\) summation indices \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots L,\penalty300  M\) runs through the \(h\) elements of \(\mathfrak{H}\) independently of the others. The expression \((-1)^n \chi(A,\penalty300  B,\penalty300  C,\penalty300  \cdots L,\penalty300  M)\) is a sum of \(n!\) products \(\prod (-\chi)\). Let the permutation of the \(n\) symbols from which one of these products is formed consist of \(a\) cycles of 1 symbol, \(b\) of 2 symbols, \(c\) of 3 symbols, and so on, so that \(a + 2b + 3c + \cdots = n\). If we then multiply this product \(\prod (-\chi)\) by \(x_A x_B x_C \cdots x_L x_M\) and sum, we get by \Go{en-q-F92-3-7}{(7.)}
\[(-1)^{a+b+c+\cdots} S_1^a S_2^b S_3^c \cdots.\]
This term arises as often as there are permutations that can be represented in the stated way as a product of cyclic factors, that is (\textsc{Cauchy}, \emph{Comptes rendus} tom. 21, p. 604),
\[\frac{n!}{1^a 2^b 3^c \cdots a!\, b!\, c! \cdots}\]
times. Therefore the sum under consideration \NFolio{F92}{1355}is equal to
\[n! \sum \frac{(-1)^{a+b+c+\cdots} S_1^a S_2^b S_3^c \cdots}{1^a 2^b 3^c \cdots a!\, b!\, c! \cdots} = n!\, (-1)^n \Phi_n.\]
With this the formula \Go{en-q-F92-3-15}{(15.)} is proved. So if \(n > f\), then
\[\chi(R_1, R_2, \cdots R_n) = 0 \qquad (n > f). \tag{21.}\]

In each of the \((n+1)!\) products of the sum \(\chi(R,\penalty300  R_1,\penalty300  R_2,\penalty300  \cdots R_n)\), put the factor that contains the element denoted by \(R\) in the first place, and in this factor itself put \(R\) in the first place by means of a cyclic permutation. Then take first the products that contain the factor \(\chi(R)\), then those in which \(R\) is followed by the element \(R_1\), then those in which \(R\) is followed by the element \(R_2\), and so on. In this way we get the recursion formula\FA{q-F92-3-22}
\[\begin{gathered} \chi(R, R_1, R_2, R_3, \cdots R_n) = \chi(R)\chi(R_1, R_2, R_3, \cdots R_n) \\ - \chi(RR_1, R_2, R_3, \cdots R_n) - \chi(R_1, RR_2, R_3, \cdots R_n) - \chi(R_1, R_2, RR_3, \cdots R_n) \\ - \cdots - \chi(R_1, R_2, R_3, \cdots RR_n). \end{gathered} \tag{22.}\]

This shows that if for one value of \(n\) the quantities \(\chi(R_1,\penalty300  R_2,\penalty300  \cdots R_n)\) all vanish, the same must also happen for every greater value of \(n\). In particular,
\[\chi(E, R_1, R_2, \cdots R_n) = (f-n)\chi(R_1, R_2, \cdots R_n). \tag{23.}\]

\Head{\SecMark{F92-s4}{§ 4}§ 4.}
If one differentiates the equation \(\Phi(z) = \Phi(x)\Phi(y)\) with respect to \(y_A\), one gets
\[\sum\limits_{R} \frac{\partial \Phi(z)}{\partial z_R} x_{RA^{-1}} = \Phi(x) \frac{\partial \Phi(y)}{\partial y_A},\]
and setting \(y_R = \varepsilon_R\),\FA{q-F92-4-1}
\[\sum\limits_{R} \frac{\partial \Phi(x)}{\partial x_R} x_{RA^{-1}} = \chi(A)\Phi(x). \tag{1.}\]
If, however, one differentiates that equation with respect to \(x_A\), one finds in the same way
\[\sum\limits_{R} \frac{\partial \Phi(x)}{\partial x_R} x_{A^{-1}R} = \chi(A)\Phi(x). \tag{2.}\]
In these equations I replace \(x_E\) by \(x_E - u\). Then, since
\[\frac{\partial l\Phi(x - u\varepsilon)}{\partial u} = \frac{1}{u - u_1} + \cdots + \frac{1}{u - u_f} = \sum\limits_{n}{}_0^\infty \frac{S_n}{u^{n+1}}\]
the result is the recursion formula
\[\frac{1}{n+1} \frac{\partial S_{n+1}}{\partial x_A} = \frac{1}{n} \sum\limits_{R} \frac{\partial S_n}{\partial x_R} x_{RA^{-1}} = \frac{1}{n} \sum\limits_{R} \frac{\partial S_n}{\partial x_R} x_{A^{-1}R}, \qquad (n > 0)\tag{3.}\]
\NFolio{F92}{1356}from which a new proof of formula \Go{en-q-F92-3-7}{(7.)} \Go{en-F92-s3}{§ 3} can be derived. If one differentiates equation \Go{en-q-F92-4-1}{(1.)} with respect to \(x_S\), then multiplies it by \(x_{SB^{-1}}\) and sums over \(S\), one gets the equation
\[\sum\limits_{R,S} \frac{\partial^2 \Phi}{\partial x_R \partial x_S} x_{RA^{-1}} x_{SB^{-1}} = \big(\chi(A)\chi(B) - \chi(BA)\big)\Phi,\]
which yields formula \Go{en-q-F92-3-13}{(13.)} \Go{en-F92-s3}{§ 3} directly. In the same way, if \(A,\penalty300  B,\penalty300  \cdots M\) are any \(n\) elements of \(\mathfrak{H}\), we have in general
\[\sum\limits_{R,S,\cdots V} \frac{\partial^n \Phi}{\partial x_R \partial x_S \cdots \partial x_V} x_{RA^{-1}} x_{SB^{-1}} \cdots x_{VM^{-1}} = \chi(A, B, \cdots M)\Phi.\]

Here I make a different use of those relations. If one sets
\[y_{R^{-1}} = \frac{\partial \Phi(x - u\varepsilon)}{\partial x_R},\]
they read
\[\sum\limits_{R} y_{PR^{-1}} (x_{RQ^{-1}} - u\varepsilon_{RQ^{-1}}) = \sum\limits_{R} (x_{PR^{-1}} - u\varepsilon_{PR^{-1}}) y_{RQ^{-1}} = \chi(QP^{-1})\Phi(x - u\varepsilon).\]

I also set \(\chi(R^{-1}) = \chi'(R)\) and denote the matrix \(\big(\chi'(PQ^{-1})\big)\) by \((\chi')\) for short. Then this formula expresses the following relation between matrices:\FA{q-F92-4-4}
\[(y)\big((x) - u(\varepsilon)\big) = \big((x) - u(\varepsilon)\big)(y) = (\chi')\Phi(x - u\varepsilon). \tag{4.}\]
Hence \((y)(x) = (x)(y)\). So if, expanded in powers of \(u\), \((y) = (p) + (q)u + (r)u^2 + \cdots\), then \((x)\) commutes with each of the matrices \((p),\penalty300  (q),\penalty300  (r),\penalty300  \cdots\). If one now expands \(\Phi(x - u\varepsilon)\) in the relation \Go{en-q-F92-4-4}{(4.)} in powers of \(u\) as well, the coefficients of the individual powers of \(u\) must agree on both sides. Put the equations found in this way together again, after multiplying them not by the powers of the variable \(u\), but by the corresponding powers of the matrix \((x)\). This procedure leads to the same result as replacing the variable \(u\) by the matrix \((x)\) directly in equation \Go{en-q-F92-4-4}{(4.)}. (This way of reasoning is set out in more detail in \emph{V.}, p. 605.) Then it follows that \((\chi')\Phi(x - (x)\varepsilon) = 0\), or more clearly \((\chi')\Phi(x_E - (x),\penalty300  x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \cdots) = 0\), and in still more detail, by \Go{en-q-F92-3-2}{(2.)} \Go{en-F92-s3}{§ 3},\FA{q-F92-4-5}
\[(\chi')\big((x)^f - (x)^{f-1}\Phi_1 + (x)^{f-2}\Phi_2 - \cdots + (-1)^f (x)^0 \Phi_f\big) = 0. \tag{5.}\]
If one multiplies further by \((x)^{n-f}\), one gets
\[\sum\limits_{R} \chi(AR)\big(x_R^{(n)} - x_R^{(n-1)}\Phi_1 + x_R^{(n-2)}\Phi_2 - \cdots + (-1)^f x_R^{(n-f)}\Phi_f\big) = 0. \tag{6.}\]
If one sets \(n = f\) and determines the coefficient of \(x_S^f\), one finds
\[\chi\big(AS^f\big) - \vartheta_1(S)\chi\big(AS^{f-1}\big) + \vartheta_2(S)\chi\big(AS^{f-2}\big) - \cdots + (-1)^f \vartheta_f(S)\chi(A) = 0, \tag{7.}\]
\NFolio{F92}{1357}where\FA{q-F92-4-8}
\[\vartheta_n(S) = \frac{1}{n!} \chi(S, S, \cdots S)\tag{8.}\]
is the coefficient of \(x_S^n\) in \(\Phi_n\), and so is independent of \(A\). In particular, \(\vartheta_1(S) = \chi(S)\) and \(\vartheta_f(S) = \vartheta(S)\). If in the function \(\Phi(x_E + u,\penalty300  x_A,\penalty300  x_B,\penalty300  \cdots x_S,\penalty300  \cdots)\) one sets all variables equal to zero except \(u\) and \(x_S\), then\FA{q-F92-4-9}
\[\Phi(u, 0, 0, \cdots x_S, 0, \cdots) = u^f + \vartheta_1(S)u^{f-1}x_S + \vartheta_2(S)u^{f-2}x_S^2 + \cdots + \vartheta_f(S)x_S^f. \tag{9.}\]
Therefore \(\vartheta_n(E) = \binom{f}{n}\).

\Head{\SecMark{F92-s5}{§ 5}§ 5.}
I have derived the results so far from the relation \Go{en-q-F92-1-9}{(9.)} \Go{en-F92-s1}{§ 1} alone, without using the indecomposability of \(\Phi\) or the exponent \(e\) of the power of \(\Phi\) by which the group determinant \(\Theta\) is divisible. Each of the \(h\) variables \(x_R\) occurs once in every row and in every column of \(\Theta\), and so in \(h\) places altogether. But in each of these \(h\) places the minor complementary to it is the same, as I have shown in \emph{Ch.} \Go{en-F91-s6}{§ 6}. So if \(\Theta_{P,Q}\) is the minor that is complementary to the element \(x_{P,Q}\) in the determinant \(\Theta = |x_{P,Q}|\), then\FA{q-F92-5-1}
\[\Theta_{P,Q} = \frac{1}{h} \frac{\partial \Theta}{\partial x_{PQ^{-1}}} = \Theta_{PQ^{-1}}, \tag{1.}\]
provided one sets \(h\Theta_R = \frac{\partial \Theta}{\partial x_R}\). The minors of \(\Theta\) accordingly form a matrix that has the same symmetry properties as the matrix \((x)\). By the well-known relations between the elements of a determinant and the minors complementary to them,
\[\sum\limits_{R} x_{P,R} \Theta_{Q,R} = \sum\limits_{R} x_{R,P} \Theta_{R,Q} = \varepsilon_{P,Q} \Theta\]
or
\[\sum\limits_{R} x_{AR} \frac{\partial \Theta}{\partial x_R} = \sum\limits_{R} x_{RA} \frac{\partial \Theta}{\partial x_R} = \varepsilon_A h\Theta. \tag{2.}\]
By \Go{en-q-F92-1-7}{(7.)} \Go{en-F92-s1}{§ 1}, \(\Theta = \Phi^e \Psi\), where \(\Psi\) is relatively prime to \(\Phi\). Hence
\[\sum\limits_{R} x_{AR} \left( e \frac{\partial l\Phi}{\partial x_R} + \frac{\partial l\Psi}{\partial x_R} \right) = \varepsilon_A h\]
or
\[\sum\limits_{R} x_{AR} \left( e\Psi \frac{\partial \Phi}{\partial x_R} + \Phi \frac{\partial \Psi}{\partial x_R} \right) = \varepsilon_A h\Phi\Psi.\]
Since \(\Psi\) is relatively prime to \(\Phi\), it follows that \(\sum x_{AR} \frac{\partial \Phi}{\partial x_R}\) is divisible by \(\Phi\), \NFolio{F92}{1358}and because both functions are of the same degree, they can differ only by a constant factor. This factor is found by comparing the coefficients of \(x_E^f\), and so we have the formula\FA{q-F92-5-3}
\[\sum\limits_{R} x_{AR} \frac{\partial \Phi}{\partial x_R} = \sum\limits_{R} x_{RA} \frac{\partial \Phi}{\partial x_R} = \chi(A^{-1})\Phi, \tag{3.}\]
which has already been derived in another way in \Go{en-F92-s4}{§ 4}. If one multiplies the equation
\[\sum\limits_{S} x_{RS} \frac{\partial \Phi}{\partial x_S} = \chi(R^{-1})\Phi\]
by \(\Theta_{RA}\) and sums over \(R\), one gets
\[h\Theta \frac{\partial \Phi}{\partial x_A} = \Phi \sum \chi(R^{-1}) \frac{\partial \Theta}{\partial x_{RA}} = \Phi \sum \chi(AR^{-1}) \frac{\partial \Theta}{\partial x_R}.\]
If one sets \(\Theta = \Phi^e \Psi\) here, one gets
\[h\Psi \frac{\partial \Phi}{\partial x_A} = \sum \chi(AR^{-1}) \left( e\Psi \frac{\partial \Phi}{\partial x_R} + \Phi \frac{\partial \Psi}{\partial x_R} \right),\]
and consequently
\[\frac{h}{e} \frac{\partial \Phi}{\partial x_A} = \sum\limits_{R} \chi(AR^{-1}) \frac{\partial \Phi}{\partial x_R}, \tag{4.}\]
because the difference of these two functions is divisible by \(\Phi\) and is only of degree \(f - 1\). But if one sets \(\Theta = \Phi'^{e'} \Psi'\), where \(\Phi'\) is a prime factor of \(\Theta\) different from \(\Phi\), one gets
\[h\Phi'\Psi' \frac{\partial \Phi}{\partial x_A} = \Phi \sum \chi(AR^{-1}) \left( e'\Psi' \frac{\partial \Phi'}{\partial x_R} + \Phi' \frac{\partial \Psi'}{\partial x_R} \right),\]
and consequently
\[\sum \chi(AR^{-1}) \frac{\partial \Phi'}{\partial x_R} = 0, \tag{5.}\]
because this function is divisible by \(\Phi'\). If one compares the coefficients of \(x_E^{f-1}\) (or of \(x_E^{f'-1}\)) in these relations, the result is
\[\sum \chi(AR^{-1})\chi(R) = \frac{h}{e} \chi(A), \quad \sum \chi(AR^{-1})\psi(R) = 0,\]
where \(\psi(R)\) is the character corresponding to the prime function \(\Phi'\). These equations can also be written\FA{q-F92-5-6}
\[\sum \chi(R)\chi(S) = \frac{h}{e} \chi(A), \quad \sum \chi(R)\psi(S) = 0 \qquad (RS = A)\tag{6.}\]
or\FA{q-F92-5-7}
\[\sum\limits_{R} \chi(PR^{-1})\chi(RQ^{-1}) = \frac{h}{e} \chi(PQ^{-1}), \quad \sum\limits_{R} \chi(PR^{-1})\psi(RQ^{-1}) = 0. \tag{7.}\]
\NFolio{F92}{1359}For \(A = E\) we have\FA{q-F92-5-8}
\[\sum\limits_{R} \chi(R)\chi(R^{-1}) = \frac{hf}{e}, \quad \sum\limits_{R} \chi(R)\psi(R^{-1}) = 0. \tag{8.}\]
From this flows the conclusion that the values \(\chi(E),\penalty300  \chi(A),\penalty300  \chi(B),\penalty300  \cdots\) of the character \(\chi\) cannot be proportional to the corresponding values \(\psi(E),\penalty300  \psi(A),\penalty300  \psi(B) \cdots\) of the character \(\psi\). If one denotes the matrix \(\big(\chi(PQ^{-1})\big)\) by \((\chi)\) for short, the relations \Go{en-q-F92-5-7}{(7.)} can also be brought into the form\FA{q-F92-5-9}
\[(\frac{e}{h} \chi)^2 = (\frac{e}{h} \chi), \quad (\chi)(\psi) = 0.\tag{9.}\]

\Head{\SecMark{F92-s6}{§ 6}§ 6.}
As \(P\) runs through the \(h\) elements of \(\mathfrak{H}\), so does \(P^{-1}\), only in a different order. Therefore
\[|x_{P,Q}| = |x_{P^{-1},Q^{-1}}| = |x_{Q^{-1},P^{-1}}|,\]
and so
\[|x_{PQ^{-1}}| = |x_{Q^{-1}P}|. \tag{1.}\]
In each of these two determinants one gets the rows by putting the elements \(G_1,\penalty300  G_2,\penalty300  \cdots G_h\) of \(\mathfrak{H}\) for \(P\), and the columns by putting them for \(Q\). So if \(x_R\) and \(y_R\) are two systems of \(h\) variables each, then
\[|x_{PQ^{-1}}| = \prod (\Phi(x)^e), \quad |y_{Q^{-1}P}| = \prod (\Phi(y)^e).\]
But the two matrices \((x_{PQ^{-1}})\) and \((y_{Q^{-1}P})\) commute with each other; we have
\[\sum\limits_{R} x_{PR^{-1}}\, y_{Q^{-1}R} = \sum\limits_{S} y_{S^{-1}P}\, x_{SQ^{-1}}.\]
For if one sets \(SQ^{-1} = PR^{-1}\), that is, \(S = PR^{-1}Q\), then \(S\) runs through the \(h\) elements of \(\mathfrak{H}\) together with \(R\), and we also have \(S^{-1}P = Q^{-1}R\). Let \(a_1,\penalty300  a_2,\penalty300  a_3,\penalty300  \cdots\) be the \(h\) roots of (the characteristic equation of) the matrix \((x_{PQ^{-1}})\), that is, the roots of the equation \(|x_{PQ^{-1}} - u\varepsilon_{PQ^{-1}}| = 0\), and \(b_1,\penalty300  b_2,\penalty300  b_3,\penalty300  \cdots\) the \(h\) roots of the equation \(|y_{Q^{-1}P} - u\varepsilon_{PQ^{-1}}| = 0\), and so also of the equation \(|y_{PQ^{-1}} - u\varepsilon_{PQ^{-1}}| = 0\). Then (\emph{V.}, p. 602, III) these two sequences of \(h\) roots each can be assigned to each other in such a way that \(a_1 + b_1,\penalty300  a_2 + b_2,\penalty300  a_3 + b_3,\penalty300  \cdots\) become the roots of the matrix \((x_{PQ^{-1}} + y_{Q^{-1}P})\).

I will come back to this general theorem later (\Go{en-F92-s10}{§ 10}). Here I now make the hypothesis that for any two elements of \(\mathfrak{H}\)\FA{q-F92-6-2}
\[y_{BA} = y_{AB}.\tag{2.}\]
So if one divides the \(h\) elements of \(\mathfrak{H}\) into classes \NFolio{F92}{1360}of conjugate elements, \(y_R\) has the same value for all elements of a class, say the value \(y_R = y_\varrho\) for the elements \(R\) of the \(\varrho\)\textsuperscript{th} class. If \(k\) is the number of classes, let the \(k\) variables \(y_0,\penalty300  y_1,\penalty300  \cdots y_{k-1}\), which correspond to the \(k\) classes \((0),\penalty300  (1),\penalty300  \cdots (k-1)\), be independent of one another. Now since \(y_{Q^{-1}P} = y_{PQ^{-1}}\), the matrix \((y_{PQ^{-1}})\) commutes with the matrix \((x_{PQ^{-1}})\). Every matrix \((x)\) that has the symmetry properties defined in \Go{en-F92-s1}{§ 1} commutes with every other matrix \((y)\) whose elements satisfy the conditions \Go{en-q-F92-6-2}{(2.)} in addition. Therefore, if \(u,\penalty300  v,\penalty300  w\) are variables, the determinant
\[|ux_{PQ^{-1}} + vy_{PQ^{-1}} + w\varepsilon_{PQ^{-1}}| = \prod \big(\Phi(ux + vy + w\varepsilon)^e\big)\]
is a product of linear functions of \(u,\penalty300  v,\penalty300  w\), and hence so is
\[\Phi(ux + vy + w\varepsilon) = (u_1 u + v_1 v + w)(u_2 u + v_2 v + w) \cdots (u_f u + v_f v + w), \tag{3.}\]
where \(u_1,\penalty300  v_1,\penalty300  \cdots u_f,\penalty300  v_f\) are independent of \(u,\penalty300  v,\penalty300  w\). The coefficient of \(w\) can be assumed equal to 1 in each of these \(f\) linear functions, because for \(u = v = 0\) the left side becomes equal to \(w^f\). If one sets \(v = 0\) and \(u = 1\), one gets
\[\Phi(x + w\varepsilon) = (u_1 + w)(u_2 + w) \cdots (u_f + w), \tag{4.}\]
and if one sets \(u = 0\) and \(v = 1\),
\[\Phi(y + w\varepsilon) = (v_1 + w)(v_2 + w) \cdots (v_f + w). \tag{5.}\]
Therefore \(u_1,\penalty300  u_2,\penalty300  \cdots u_f\) depend only on the \(h\) variables \(x_R\) and have the same meaning as in \Go{en-F92-s3}{§ 3}, while \(v_1,\penalty300  v_2,\penalty300  \cdots v_f\) depend only on the \(k\) variables \(y_\varrho\).

Since \(\Phi(x)\) is indecomposable, \(\Phi(x + w\varepsilon)\) is also irreducible as a function of \(w\); that is, this expression cannot be represented as a product of two polynomials in \(w\) whose coefficients are rational functions of the \(h\) independent variables \(x_R\). If one regards the \(k\) quantities \(y_\varrho\) as constant, then \(v_1\) is a constant too, and hence
\[\Phi(x_E + v_1 + w, x_A, x_B, \cdots) = (u_1 + v_1 + w)(u_2 + v_1 + w) \cdots (u_f + v_1 + w)\]
is also irreducible as a function of \(w\). But this function has the linear factor \(u_1 + v_1 + w\) in common with the function
\[\Phi(x + y + w\varepsilon) = (u_1 + v_1 + w)(u_2 + v_2 + w) \cdots (u_f + v_f + w).\]
Consequently the two functions must be identical. So if one sets \(w = 0\) and \(v_1 = \eta\), then\FA{q-F92-6-6}
\[\Phi(x_E + y_E, x_A + y_A, x_B + y_B, \cdots) = \Phi(x_E + \eta, x_A, x_B, \cdots), \tag{6.}\]
where \(\eta\) depends only on the variables \(y_R\). If one sets the variables \(x_R\) all equal to zero except \(x_E = u\), one \NFolio{F92}{1361}gets\FA{q-F92-6-7}
\[\Phi(y_E + u, y_A, y_B, \cdots) = (u + \eta)^f, \qquad (y_{BA} = y_{AB})\tag{7.}\]
and from this, by comparing the coefficients of \(u^{f-1}\),
\[f\eta = \sum \chi(R) y_R. \tag{8.}\]
This gives the theorem:

\emph{If \(x_{BA} = x_{AB}\) for every two elements \(A\) and \(B\) of the group \(\mathfrak{H}\), then the prime function \(\Phi(x)\) of degree \(f\) becomes equal to the \(f\)\textsuperscript{th} power of a linear function \(\xi = \frac{1}{f} \sum \chi(R) x_R\).}

For all elements \(R\) of the \(\varrho\)\textsuperscript{th} class, whose number is \(h_R = h_\varrho\), \(\chi(R)\) has the same value \(\chi_\varrho\). If \(x_{BA} = x_{AB}\), then \(x_R\) also has the same value \(x_\varrho\) for these \(h_\varrho\) elements. Therefore \(\sum \chi(R) x_R = \sum h_\varrho \chi_\varrho x_\varrho\). If \(\Phi'\) is a prime factor of \(\Theta\) different from \(\Phi\), and \(\psi(R)\) the character corresponding to it, then by \Go{en-F92-s5}{§ 5} the \(k\) quantities \(\psi_\varrho\) cannot be proportional to the \(k\) quantities \(\chi_\varrho\), and hence it cannot happen that the two linear functions \(\sum h_\varrho \psi_\varrho x_\varrho\) and \(\sum h_\varrho \chi_\varrho x_\varrho\) differ merely by a constant factor. If one now applies the theorem above to every prime factor of \(\Theta\), one gets\FA{q-F92-6-9}
\[|x_{PQ^{-1}}| = \prod \left( \frac{1}{f} \sum\limits_{R} \chi(R) x_R \right)^{ef} = \prod (\xi^{ef}). \qquad (x_{BA} = x_{AB}).\tag{9.}\]
To each prime factor \(\Phi\) of the determinant \Go{en-q-F92-1-7}{(7.)} \Go{en-F92-s1}{§ 1}, in which the \(h\) variables \(x_R\) are independent of one another, there corresponds a linear factor \(\xi\) of the determinant \Go{en-q-F92-6-9}{(9.)}, in which \(x_{BA} = x_{AB}\) has been set. If the \(k\) variables \(x_\varrho\) are independent, then to two different prime factors of the former determinant there correspond two essentially different linear factors of the determinant \Go{en-q-F92-6-9}{(9.)}. If \(f\) is the degree of the prime function \(\Phi\), and \(e\) the exponent of the power of \(\Phi\) that divides \(\Theta\), then \(g = ef\) is the exponent of the power of the corresponding linear factor \(\xi\) by which the determinant \Go{en-q-F92-6-9}{(9.)} is divisible.

If one compares this result with formula \Go{en-q-F92-3-22}{(22.)}, \emph{Ch.} \Go{en-F91-s5}{§ 5}, one sees that the quantities \(\chi_\varrho\), which were introduced there in an entirely different way as the characters of the group \(\mathfrak{H}\), agree completely with the quantities \(\chi(R)\) defined here, and likewise the numbers \(g = ef\). Only, there the two factors \(e\) and \(f\) of \(g\) were left arbitrary, while here each of them has a definite meaning of its own. One could therefore now make use of all the properties of the characters developed there. However, I prefer to derive the results of that paper once more from the starting point chosen here.

\NFolio{F92}{1362}\Head{\SecMark{F92-s7}{§ 7}§ 7.}
If one differentiates equation \Go{en-q-F92-6-6}{(6.)} \Go{en-F92-s6}{§ 6} with respect to \(y_\varrho\) and then sets the \(k\) variables \(y_\varkappa\) all equal to zero, one finds
\[\sideset{}{'}\sum\limits_{(\varrho)} \frac{\partial \Phi(x)}{\partial x_R} = \frac{h_\varrho \chi_\varrho}{f} \frac{\partial \Phi(x)}{\partial x_E},\]
where the summation index \(R\) runs through the \(h_\varrho\) elements of the \(\varrho\)\textsuperscript{th} class. If \(A\) is a fixed element, and one replaces the variable \(x_R\) by \(x_{AR}\) for every \(R\), then by \Go{en-q-F92-3-10}{(10.)} \Go{en-F92-s3}{§ 3} \(\Phi\) changes only by a constant factor different from zero. Hence we also have
\[\sideset{}{'}\sum\limits_{(\varrho)} \frac{\partial \Phi(x)}{\partial x_{AR}} = \frac{h_\varrho \chi_\varrho}{f} \frac{\partial \Phi(x)}{\partial x_A}, \tag{1.}\]
where \(R\) again runs through the \(h_\varrho\) elements of the class \((\varrho)\). If one compares the coefficients of \(x_E^{f-1}\), one gets\FA{q-F92-7-2}
\[\sideset{}{'}\sum \chi(AS) = \frac{h_B}{f}\, \chi(A)\, \chi(B), \tag{2.}\]
where \(S\) runs through the \(h_B\) elements conjugate to \(B\). One gets this relation directly by computing the expression \(S_2(y) = \sum \chi(PQ) y_P y_Q = f\eta^2\) for the function \Go{en-q-F92-6-7}{(7.)} \Go{en-F92-s6}{§ 6}. If one sets \(S = R^{-1}BR\) and puts all \(h\) elements of \(\mathfrak{H}\) for \(R\), then \(S\) becomes equal to every element of the class of \(B\), and to each of them \(\frac{h}{h_B}\) times. Therefore (\emph{Ch.} \Go{en-F91-s5}{§ 5}, \Go{en-q-F91-5-5}{(5.)})\FA{q-F92-7-3}
\[h\chi(A)\chi(B) = f \sum\limits_{R} \chi(AR^{-1}BR). \tag{3.}\]
One arrives at the same result directly from formula \Go{en-q-F92-6-9}{(9.)} \Go{en-F92-s6}{§ 6} in the way indicated in \emph{Ch.} p. 1001, that is, by the same inferences that led to formula \Go{en-q-F92-1-9}{(9.)} in \Go{en-F92-s1}{§ 1}.

Let the number of different prime factors of the group determinant \(\Theta\) be \(l\). Let these \(l\) functions \(\Phi\) and the characters \(\chi\) corresponding to them be distinguished from one another by upper indices \(\lambda = 0,\penalty300  1,\penalty300  \cdots l-1\). Now in the expansion of the determinant \(\Theta(x + u\varepsilon)\) in powers of \(u\), the coefficient of \(u^{h-1}\) is equal to \(hx_E\). Therefore, if in the product
\[\Theta = \prod\limits_{\lambda} \big(\Phi^{(\lambda)e^{(\lambda)}}\big)\tag{4.}\]
one replaces \(x_E\) by \(x_E + u\) and then compares the coefficients of \(u^{h-1}\), one gets\FA{q-F92-7-5}
\[\sum\limits_{\lambda} e^{(\lambda)}\chi^{(\lambda)}(R) = h\varepsilon_R. \tag{5.}\]
Now by \Go{en-q-F92-5-8}{(8.)} \Go{en-F92-s5}{§ 5} and \Go{en-q-F92-7-3}{(3.)}
\[\sum\limits_{R} \chi(S^{-1}R^{-1}SR) = \frac{h}{f} \chi(S)\chi(S^{-1}), \quad \sum\limits_{S} \chi(S)\chi(S^{-1}) = \frac{hf}{e},\]
\NFolio{F92}{1363}and hence for every value of \(\lambda\)
\[\sum\limits_{R,S} \frac{e^{(\lambda)}}{h} \chi^{(\lambda)}(S^{-1}R^{-1}SR) = h,\]
and consequently, since this value is independent of \(\lambda\),
\[\sum\limits_{\lambda} \sum\limits_{R,S} \frac{e^{(\lambda)}}{h} \chi^{(\lambda)}(S^{-1}R^{-1}SR) = hl.\]
Now I reverse the order of the two summations. Then by \Go{en-q-F92-7-5}{(5.)}
\[\sum\limits_{\lambda} \frac{e^{(\lambda)}}{h} \chi^{(\lambda)}(S^{-1}R^{-1}SR) = 0\]
except when \(S^{-1}R^{-1}SR = E\), that is, \(SR = RS\); then the sum is equal to 1. Therefore \(hl\) is equal to the number of solutions of the equation \(SR = RS\). But this number, as I have shown in \emph{Ch.} p. 987 by the simplest considerations, is equal to \(hk\), and consequently \(l = k\).

\emph{The number of different prime factors of the group determinant is equal to the number of classes of conjugate elements into which the elements of the group break up.}

If \(R\) runs through the class \((\alpha)\), then \(R^{-1}\) runs through the inverse class, which I denote by \((\alpha')\). Therefore the equations \Go{en-q-F92-5-8}{(8.)} \Go{en-F92-s5}{§ 5} are identical with\FA{q-F92-7-6}
\[\sum\limits_{\alpha} h_\alpha \chi_\alpha^{(\varkappa)} \chi_{\alpha'}^{(\varkappa)} = \frac{hf^{(\varkappa)}}{e^{(\varkappa)}}, \quad \sum\limits_{\alpha} h_\alpha \chi_\alpha^{(\varkappa)} \chi_{\alpha'}^{(\lambda)} = 0. \tag{6.}\]
Accordingly the two matrices of degree \(k\)\FA{q-F92-7-7}
\[\left( \frac{h_\alpha}{h} \chi_\alpha^{(\varkappa)} \right), \quad \left( \frac{e^{(\varkappa)}}{f^{(\varkappa)}} \chi_{\alpha'}^{(\varkappa)} \right)\tag{7.}\]
are complementary, and consequently the equations
\[\sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{f^{(\varkappa)}} \chi_\alpha^{(\varkappa)} \chi_{\alpha'}^{(\varkappa)} = \frac{h}{h_\alpha}, \quad \sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{f^{(\varkappa)}} \chi_\alpha^{(\varkappa)} \chi_{\beta'}^{(\varkappa)} = 0\]
hold as well. So if one sets \(h_{\alpha\beta} = h_\alpha\) or \(0\), according as \((\beta) = (\alpha')\) or not, then\FA{q-F92-7-8}
\[\sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{f^{(\varkappa)}} \chi_\alpha^{(\varkappa)} \chi_\beta^{(\varkappa)} = \frac{h\ h_{\alpha\beta}}{h_\alpha h_\beta}. \tag{8.}\]
One gets this equation immediately from the relation \Go{en-q-F92-7-2}{(2.)}. For if \(\chi(A) = \chi_\alpha\) and \(\chi(B) = \chi_\beta\), that relation reads
\[\sideset{}{'}\sum\limits_{S} \chi^{(\varkappa)}(AS) = \frac{h_\beta}{f^{(\varkappa)}} \chi_\alpha^{(\varkappa)} \chi_\beta^{(\varkappa)},\]
where \(S\) runs through the \(h_\beta\) elements of the \(\beta\)\textsuperscript{th} class. Therefore
\[\sum\limits_{\varkappa} \sideset{}{'}\sum\limits_{S} \frac{e^{(\varkappa)}}{h} \chi^{(\varkappa)}(AS) = \frac{h_\beta}{h} \sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{f^{(\varkappa)}} \chi_\alpha^{(\varkappa)} \chi_\beta^{(\varkappa)}.\]
\NFolio{F92}{1364}But now \(\sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{h} \chi^{(\varkappa)}(AS) = 0\), except when \(AS = E\), that is, \(S = A^{-1}\). Then the sum is equal to 1. But this last case occurs if and only if \((\beta) = (\alpha')\), and so equation \Go{en-q-F92-7-8}{(8)} results. From this equation as well as from \Go{en-q-F92-7-6}{(6.)} it follows that the determinant of order \(k\)
\[|\chi_\alpha^{(\varkappa)}|\tag{9.}\]
is different from zero.

More generally, let \(A\) be a particular element of the \(\alpha\)\textsuperscript{th} class and \(R\) a variable element that runs through the \(h_\alpha\) elements conjugate to \(A\). Let the signs \(B\) and \(S\) have the same meaning for the \(\beta\)\textsuperscript{th} class, and the signs \(C\) and \(T\) for the \(\gamma\)\textsuperscript{th}. Then by \Go{en-q-F92-7-2}{(2.)}
\[\sideset{}{'}\sum\limits_{R} \chi(RSC) = \frac{h_\alpha}{f} \chi(A)\chi(SC), \quad \sideset{}{'}\sum\limits_{S} \chi(SC) = \frac{h_\beta}{f} \chi(B)\chi(C),\]
so
\[\sideset{}{'}\sum\limits_{R,S} \chi(RSC) = \frac{h_\alpha h_\beta}{f^2} \chi_\alpha \chi_\beta \chi_\gamma\]
and hence
\[\sum\limits_{\varkappa} \sideset{}{'}\sum\limits_{R,S} \frac{e^{(\varkappa)}}{h} \chi^{(\varkappa)}(RSC) = \frac{h_\alpha h_\beta}{h} \sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{f^{(\varkappa)^2}} \chi_\alpha^{(\varkappa)} \chi_\beta^{(\varkappa)} \chi_\gamma^{(\varkappa)}.\]

The left side is equal to the number of solutions of the equation \(RSC = E\). The right side shows that this number depends not on the element \(C\), but only on the class \((\gamma)\) to which \(C\) belongs. If one denotes it by \(\frac{h_{\alpha\beta\gamma}}{h_\gamma}\), then accordingly\FA{q-F92-7-10}
\[\frac{h\, h_{\alpha\beta\gamma}}{h_\alpha h_\beta h_\gamma} = \sum\limits_{\varkappa} \frac{e^{(\varkappa)}}{f^{(\varkappa)^2}} \chi_\alpha^{(\varkappa)} \chi_\beta^{(\varkappa)} \chi_\gamma^{(\varkappa)}. \tag{10.}\]
If one puts for \(C\) the \(h_\gamma\) elements \(T\) of the class \((\gamma)\) one after another, it follows that \(h_{\alpha\beta\gamma}\) is the number of solutions of the equation \(RST = E\), where \(R\) runs through the \(h_R\) elements of the class \((\alpha)\), \(S\) through the \(h_\beta\) of the class \((\beta)\) and \(T\) through the \(h_\gamma\) of the class \((\gamma)\). As the right side of this equation shows, the number \(h_{\alpha\beta\gamma}\) stays unchanged under every interchange of its three indices among themselves. Therefore \(\frac{h_{\alpha\beta\gamma}}{h_\beta}\) is also the number of solutions of the equation \(RBT = E\), in which a fixed element \(B\) of the \(\beta\)\textsuperscript{th} class has taken the place of \(S\).

From \Go{en-q-F92-7-6}{(6.)} and \Go{en-q-F92-7-10}{(10.)} follow the relations
\[h_\beta h_\gamma \chi_\beta^{(\varkappa)} \chi_\gamma^{(\varkappa)} = f^{(\varkappa)} \sum\limits_{\alpha} h_{\alpha\beta\gamma} \chi_{\alpha'}^{(\varkappa)}.\]
These show that the quantities \(\chi_\alpha\) satisfy the equations\FA{q-F92-7-11}
\[h_\beta h_\gamma \chi_\beta \chi_\gamma = f \sum\limits_{\alpha} h_{\alpha'\beta\gamma} \chi_\alpha.\tag{11.}\]
\NFolio{F92}{1365}These equations therefore have \(k\) systems of solutions
\[\chi_\alpha = \chi_\alpha^{(\varkappa)}, \qquad (\varkappa = 0, 1, \cdots k-1)\]
but no more. For if \(x_0,\penalty300  x_1,\penalty300  \cdots x_{k-1}\) are variables and one sets
\[\sum\limits_{\alpha} h_\alpha \chi_\alpha^{(\varkappa)} x_\alpha = f^{(\varkappa)} \xi^{(\varkappa)}, \tag{12.}\]
then it follows from \Go{en-q-F92-7-11}{(11.)} that
\[h_\alpha \chi_\alpha^{(\varkappa)} \xi^{(\varkappa)} = \sum\limits_{\beta} \big(\sum\limits_{\gamma} h_{\alpha\beta'\gamma} x_\gamma\big)\ \chi_\beta^{(\varkappa)}\]
or
\[\sum\limits_{\beta} \big(\big(\sum\limits_{\gamma} h_{\alpha\beta'\gamma} x_\gamma\big) - h_{\alpha\beta'} \xi^{(\varkappa)}\big) \chi_\beta^{(\varkappa)} = 0.\]
Consequently the determinant
\[\big|\big(\sum\limits_{\gamma} h_{\alpha\beta'\gamma} x_\gamma\big) - h_{\alpha\beta'} r\big|, \qquad (\alpha, \beta = 0, 1, \cdots k-1)\tag{13.}\]
which is a polynomial of degree \(k\) in \(r\), vanishes for the \(k\) values \(r = \xi^{(\varkappa)}\), which are different from one another (cf. \textsc{Dedekind}, \emph{Zur Theorie der aus \(n\) Haupteinheiten gebildeten complexen Grössen} \textup{[On the Theory of Complex Quantities Formed from \(n\) Principal Units]}. Göttinger Nachrichten 1885, p. 146).

The equations \Go{en-q-F92-7-11}{(11.)} determine the quantities \(\frac{\chi_\alpha}{f}\). Equation \Go{en-q-F92-7-6}{(6.)}
\[\frac{h}{ef} = \sum h_\alpha \frac{\chi_\alpha}{f} \frac{\chi_{\alpha'}}{f}\]
then supplies, for each of the \(k\) systems of values \(\frac{\chi_\alpha}{f}\), the corresponding value of \(ef = g\). By \Go{en-F92-s3}{§ 3}, then, nothing more is needed for the complete computation of the \(k\) prime functions \(\Phi\) than to determine separately the positive integers \(e\) and \(f\), whose product \(g\) is already known. This problem, the most difficult of all the questions concerning the group determinant, is solved in \Go{en-F92-s9}{§ 9} by the theorem that \(e = f = \sqrt{g}\) always. If one adds to this the result from \Go{en-F92-s12}{§ 12} that \(\chi_\alpha\) and \(\chi_{\alpha'}\) are complex conjugate quantities, it follows from \Go{en-q-F92-7-7}{(7.)} that the matrix
\[\left( \sqrt{\frac{h_\alpha}{h}} \chi_\alpha^{(\varkappa)} \right)\tag{14.}\]
is complementary to the complex conjugate matrix.

\Head{\SecMark{F92-s8}{§ 8}§ 8.}
In equation \Go{en-q-F92-6-7}{(7.)} \Go{en-F92-s6}{§ 6} I give the variables \(y_R\) the values \(\chi(R^{-1}) = \chi'(R)\), which by \Go{en-q-F92-3-13}{(13.)} \Go{en-F92-s3}{§ 3} satisfy the condition \(y_{BA} = y_{AB}\). Then by \Go{en-q-F92-5-8}{(8.)} \Go{en-F92-s5}{§ 5} \(\eta = \frac{h}{e}\), and hence
\[\Phi(\frac{e}{h} \chi') = 1. \tag{1.}\]
\NFolio{F92}{1366}Because of the property \Go{en-q-F92-3-13}{(13.)} \Go{en-F92-s3}{§ 3}, the matrix \((\chi')\) commutes with every matrix \((x)\). I set
\[\frac{h}{e}\, \xi_A = \sum \chi(R^{-1}) x_S = \sum \chi(S^{-1}) x_R, \qquad (RS = A)\tag{2.}\]
and form the matrix \((\xi)\) from the quantities \(\xi_{PQ^{-1}}\). Then
\[\big((x) + u(\varepsilon)\big)(\frac{e}{h} \chi') = (\xi) + u(\frac{e}{h} \chi')\]
and hence by \Go{en-q-F92-1-9}{(9.)} \Go{en-F92-s1}{§ 1}
\[\Phi(x + u\varepsilon) = \Phi(\xi + u\frac{e}{h} \chi').\]
But by equation \Go{en-q-F92-6-6}{(6.)} \Go{en-F92-s6}{§ 6}
\[\Phi(\xi + u\frac{e}{h} \chi') = \Phi(\xi + u\varepsilon),\]
because the value of \(\eta\) corresponding to the quantities \(y_R = \frac{e}{h} \chi'(R)\) is equal to 1 by \Go{en-q-F92-5-8}{(8.)} \Go{en-F92-s5}{§ 5}. Consequently\FA{q-F92-8-3}
\[\Phi(x + u\varepsilon) = \Phi(\xi + u\varepsilon). \tag{3.}\]
If, on the other hand, \(\Phi'\) is a prime factor of the group determinant different from \(\Phi\), \(f'\) its degree and \(\psi\) the corresponding character, then by \Go{en-q-F92-6-7}{(7.)} \Go{en-F92-s6}{§ 6}
\[\Phi'(y_R + u\varepsilon_R) = (u + \eta')^{f'}, \qquad (y_{BA} = y_{AB})\]
where \(f'\eta' = \sum \psi(R) y_R\). So if one sets \(y_R = \frac{e}{h} \chi'(R)\), then \(\eta' = 0\) by \Go{en-q-F92-5-8}{(8.)} \Go{en-F92-s5}{§ 5}. Accordingly, by \Go{en-q-F92-6-6}{(6.)} \Go{en-F92-s6}{§ 6}, for \(h\) independent variables \(z_R\)
\[\Phi'(uz + \frac{e}{h} \chi') = \Phi'(uz) = u^{f'} \Phi'(z).\]
Let \((z) = (x)^{-1}\), so that \((z)(x) = (\varepsilon)\) and \(\Phi(z)\Phi(x) = 1\). Then
\[\Phi'(x)\ \Phi'\left( uz + \frac{e}{h} \chi' \right) = u^{f'},\]
and therefore, because \((x)\big(u(z) + (\frac{e}{h} \chi')\big) = u(\varepsilon) + (\xi)\),
\[\Phi'(\xi + u\varepsilon) = u^{f'}. \tag{4.}\]

From these two equations, which are only special cases of a more general formula, it follows by \Go{en-q-F92-1-7}{(7.)} \Go{en-F92-s1}{§ 1} that\FA{q-F92-8-5}
\[|\xi_{PQ^{-1}} + u\varepsilon_{PQ^{-1}}| = \Phi(x + u\varepsilon)^e\ u^{h-ef}\tag{5.}\]
and for \(x_R = \varepsilon_R\)\FA{q-F92-8-6}
\[\left| \frac{e}{h} \chi(PQ^{-1}) + u\varepsilon_{PQ^{-1}} \right| = (u + 1)^{ef}\ u^{h-ef}. \tag{6.}\]
\NFolio{F92}{1367}Therefore the characteristic determinant of the matrix \((\xi)\) vanishes for the \(f + 1\) values \(u = 0,\penalty300  u_1,\penalty300  u_2,\penalty300  \cdots u_f\). For since the group determinant \(\Theta(x)\) always contains the linear factor \(\sum x_R\), and contains it only to the first power, we necessarily have \(h - ef > 0\), if one excludes the trivial case \(h = 1\).

Now let \(G((\xi)) = 0\) be the equation of lowest degree that the matrix \((\xi)\) satisfies (\emph{V.} \Go{en-F49-s1}{§ 1}, VI). Then the polynomial \(G(u)\), which is a divisor of the characteristic determinant \(|\xi_{PQ^{-1}} - u\varepsilon_{PQ^{-1}}|\), must vanish for every root of the matrix \((\xi)\), and so for each of the \(f + 1\) values \(u = 0,\penalty300  u_1,\penalty300  u_2,\penalty300  \cdots u_f\), and hence must be divisible by \(u\Phi(x - u\varepsilon)\). Since, further, the matrix \((\chi')\) commutes with every matrix \((x)\), we have by \Go{en-q-F92-5-9}{(9.)} \Go{en-F92-s5}{§ 5}\FA{q-F92-8-7}
\[(\xi)^n = \left( (\frac{e}{h} \chi')(x) \right)^n = (\frac{e}{h} \chi')^n (x)^n = (\frac{e}{h} \chi')(x)^n. \tag{7.}\]
Therefore, if one multiplies the relation \Go{en-q-F92-4-5}{(5.)} \Go{en-F92-s4}{§ 4} by \((x)\), one gets\FA{q-F92-8-8}
\[(\xi)^{f+1} - (\xi)^f\, \Phi_1 + (\xi)^{f-1}\, \Phi_2 - \cdots + (-1)^f (\xi)\, \Phi_f = 0, \tag{8.}\]
where by \Go{en-q-F92-8-3}{(3.)}\FA{q-F92-8-9}
\[\Phi_n = \Phi_n(x) = \Phi_n(\xi)\tag{9.}\]
or more briefly
\[(\xi)\Phi\big(x - (\xi)\varepsilon\big) = 0.\]
Hence \(u\Phi(x - u\varepsilon)\) is divisible by \(G(u)\), and so equal to \(G(u)\), and consequently \Go{en-q-F92-8-8}{(8.)} is the equation of lowest degree that the matrix \((\xi)\) satisfies.

Without using the relation \Go{en-q-F92-4-5}{(5.)} \Go{en-F92-s4}{§ 4}, one can also see this theorem as follows: The function \(G(u)\) is found by dividing the determinant \((\xi_{PQ^{-1}} - u\varepsilon_{PQ^{-1}})\) of order \(h\) by the greatest common divisor of its minors of order \((h-1)\). If the \(h\) variables \(x_R\) are independent, it follows from equation \Go{en-q-F92-5-1}{(1.)} \Go{en-F92-s5}{§ 5} that the minors of order \((h-1)\) of \(\Theta(x)\) are all divisible by \(\Phi(x)^{e-1}\). Therefore the minors of \(\Theta(\xi - u\varepsilon)\) are all divisible by \(\Phi(\xi - u\varepsilon)^{e-1} = \Phi(x - u\varepsilon)^{e-1}\), and so also by \((u - u_1)^{e-1}\), and not by a higher power of \(u - u_1\), because otherwise \(\Theta(\xi - u\varepsilon)\) would have to be divisible by a higher power of \(u - u_1\) than the \(e\)\textsuperscript{th}. By means of the same theorems it follows from the equations \Go{en-q-F92-5-9}{(9.)}, \Go{en-F92-s5}{§ 5} and \Go{en-q-F92-8-6}{(6.)} that the rank of the matrix \((\chi)\) is equal to \(ef\), as I have shown in more detail in \emph{Ch.} \Go{en-F91-s5}{§ 5}. Therefore the rank of the matrix
\[(\xi) = (\frac{e}{h} \chi')(x) = (x)(\frac{e}{h} \chi')\tag{10.}\]
is also equal to \(ef\). Consequently \(h - ef\) elementary divisors of the characteristic determinant of \((\xi)\) vanish for \(u = 0\), and because \NFolio{F92}{1368}their product is equal to \(u^{h-ef}\) by \Go{en-q-F92-8-6}{(6.)}, each of them must be linear. Hence the greatest common divisor of the minors of order \((h-1)\) of that determinant contains the factor \(u\) exactly to the \((h-ef-1)\)\textsuperscript{th} power, and accordingly we must have
\[(-1)^f G(u) = u\Phi(x - u\varepsilon).\]

\Head{\SecMark{F92-s9}{§ 9}§ 9.}
After these preparations I now turn to the proof of the fundamental theorem of the theory of group determinants:

\emph{The exponent of the power to which the group determinant contains a prime factor is equal to the degree of the factor.}

The case \(f = 1\) I have already settled in \Go{en-F92-s2}{§ 2}. Because of the difficulty of the general proof, I first take up the special cases \(f = 2\) and 3.

If \(f = 2\), then\FA{q-F92-9-1}
\[2\Phi(x) = S_1^2 - S_2, \tag{1.}\]
and the corresponding character \(\chi\) satisfies the relations \(\chi(A,\penalty300  B,\penalty300  C) = 0\) or\FA{q-F92-9-2}
\[\chi(A)\chi(B)\chi(C) - \chi(A)\chi(BC) - \chi(B)\chi(AC) - \chi(C)\chi(AB) + \chi(ABC) + \chi(ACB) = 0. \tag{2.}\]
In this equation I replace \(B\) by \(BC^{-1}\) and then sum over \(C\) through the \(h\) elements of \(\mathfrak{H}\) (or sum in \Go{en-q-F92-9-2}{(2.)} over all elements \(B, C\) that satisfy the condition \(BC = B'\), where \(B'\) is a fixed element). With the help of formulas \Go{en-q-F92-5-7}{(7.)} \Go{en-F92-s5}{§ 5} and \Go{en-q-F92-7-3}{(3.)} \Go{en-F92-s7}{§ 7} one finds
\[\frac{h}{e} \chi(A)\chi(B) - h\chi(A)\chi(B) - \frac{h}{e} \chi(AB) - \frac{h}{e} \chi(AB) + h\chi(AB) + \frac{h}{f} \chi(A)\chi(B) = 0,\]
so, because \(f = 2\),
\[\left( \frac{h}{e} - \frac{h}{f} \right) \big(\chi(A)\chi(B) - 2\chi(AB)\big) = 0.\]
Therefore \(e = f\), because
\[\chi(A)\chi(B) - 2\chi(AB) = 0\]
cannot hold for every pair of elements. For otherwise, multiplying this equation by \(x_A x_B\) and summing over \(A\) and \(B\), one would get \(S_1^2 - 2S_2 = 0\). By \Go{en-q-F92-9-1}{(1.)} we would then have \(4\Phi = S_1^2\), whereas \(\Phi\) is indecomposable.

If \(f = 3\), then\FA{q-F92-9-3}
\[6\Phi = S_1^3 - 3S_1 S_2 + 2S_3, \tag{3.}\]
and the corresponding character satisfies the relations \(\chi(A,\penalty300  B,\penalty300  C,\penalty300  D) = 0\) (\Go{en-q-F92-3-20}{(20.)} \Go{en-F92-s3}{§ 3}). If in these one replaces \(C\) by \(CD^{-1}\) and then sums over \(D\), one \NFolio{F92}{1369}gets
\[\begin{gathered} \frac{h}{e} \big(\chi(A)\chi(B)\chi(C) - \chi(B)\chi(AC) - \chi(A)\chi(BC) - \chi(A)\chi(BC) - \chi(B)\chi(AC) \\ - \chi(C)\chi(AB) + \chi(ABC) + \chi(ACB) + \chi(ABC) + \chi(ABC) + \chi(ACB) + \chi(ACB)\big) \\ + h\big(-\chi(A)\chi(B)\chi(C) + \chi(C)\chi(AB) + \chi(A)\chi(BC) + \chi(B)\chi(AC) - \chi(ABC) - \chi(ACB)\big) \\ + \frac{h}{f} \big(\chi(A)\chi(B)\chi(C) + \chi(A)\chi(B)\chi(C) - \chi(B)\chi(AC) - \chi(A)\chi(BC) - \chi(C)\chi(AB) \\ - \chi(C)\chi(AB)\big) = 0, \end{gathered}\]
so, replacing the factor \(h\) by \(3\frac{h}{f}\),\FA{q-F92-9-4}
\[\begin{gathered} \left( \frac{h}{e} - \frac{h}{f} \right) \big(\chi(A)\chi(B)\chi(C) - 2\chi(A)\chi(BC) - 2\chi(B)\chi(AC) - \chi(C)\chi(AB) \\ + 3\chi(ABC) + 3\chi(ACB)\big) = 0. \end{gathered} \tag{4.}\]

Now if the second factor were always zero, one would get, by multiplying by \(x_A x_B x_C\) and summing, \(S_1^3 - 5S_1 S_2 + 6S_3 = 0\), and by using this equation to eliminate \(S_3\) from \Go{en-q-F92-9-3}{(3.)}, \(9\Phi = S_1(S_1^2 - 2S_2)\), whereas \(\Phi\) is indecomposable. Therefore \(e = f = 3\).

In the general case the character \(\chi\) satisfies the relations
\[\chi(A, B, C, \cdots Q, R, S) = 0,\]
where \(A,\penalty300  B,\penalty300  \cdots R,\penalty300  S\) are any \(f + 1\) elements, or in short
\[\sum{}^{(f+1)} (\prod - \chi) = 0.\]
In each of the \((f+1)!\) terms of this sum I replace \(R\) by \(RS^{-1}\) and then sum over \(S\). Each term corresponds to a certain permutation of \(f + 1\) symbols, decomposed into cyclic factors. With respect to this permutation I distinguish three cases:

1. \(R\) and \(S\) occur in two different cycles of the permutation, e.g.
\[\big(-\chi(ABCD \cdots FR)\big)\big(-\chi(S)\big)\big(-\chi(G \cdots K)\big) \cdots.\]
If one replaces \(R\) by \(RS^{-1}\) and then sums over \(S\), one gets by \Go{en-q-F92-5-7}{(7.)} \Go{en-F92-s5}{§ 5}
\[-\frac{h}{e} \big(-\chi(ABCD \cdots FR)\big)\big(-\chi(G \cdots K)\big) \cdots.\]
The same result comes in the same way from the term
\[\big(-\chi(BCD \cdots FR)\big)\big(-\chi(SA)\big)\big(-\chi(G \cdots K)\big) \cdots\]
and from
\[\big(-\chi(CD \cdots FR)\big)\big(-\chi(SAB)\big)\big(-\chi(G \cdots K)\big) \cdots\]
and so on, and finally from
\[\big(-\chi(R)\big)\big(-\chi(SABCD \cdots F)\big)\big(-\chi(G \cdots K)\big) \cdots,\]
but from no other term. So if \(r\) is the number of elements \(ABCD \cdots FR\), one gets in this \NFolio{F92}{1370}way\FA{q-F92-9-5}
\[-\frac{h}{e} \sum{}^{(f)} r(\prod - \chi). \tag{5.}\]
The \(f!\) terms of this sum are formed from the \(f!\) permutations of the \(f\) elements \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots Q,\penalty300  R\) in the same way as those of the sum \Go{en-q-F92-3-19}{(19.)} \Go{en-F92-s3}{§ 3}. Only, in this sum, where the element \(R\) is singled out, each term \((\prod - \chi)\) also receives a numerical factor \(r\). This is equal to the number of elements of the cycle in which \(R\) occurs (cf. \Go{en-q-F92-9-4}{(4.)}).

2. \(R\) and \(S\) both occur in the same cycle of the permutation, and \(S\) follows immediately after \(R\) in the cycle (so \(S\) can also be the first and \(R\) the last element of the cycle), e.g.
\[\big(-\chi(AB \cdots FRS)\big)\big(-\chi(G \cdots K)\big) \cdots.\]
If one replaces \(R\) by \(RS^{-1}\) and then sums over \(S\), one gets
\[h\big(-\chi(AB \cdots FR)\big)\big(-\chi(G \cdots K)\big) \cdots,\]
and each term only once, so altogether\FA{q-F92-9-6}
\[h \sum{}^{(f)} (\prod - \chi). \tag{6.}\]

3. \(R\) and \(S\) both occur in the same cycle, but \(S\) does not follow immediately after \(R\), e.g.
\[\big(-\chi(A \cdots RBCD \cdots FS)\big)\big(-\chi(G \cdots K)\big)\big(-\chi(L \cdots N)\big) \cdots.\]
If one replaces \(R\) by \(RS^{-1}\) and then sums over \(S\), one gets by \Go{en-q-F92-7-3}{(3.)} \Go{en-F92-s7}{§ 7}
\[-\frac{h}{f} \big(-\chi(A \cdots R)\big)\big(-\chi(BCD \cdots F)\big)\big(-\chi(G \cdots K)\big)\big(-\chi(L \cdots N)\big) \cdots.\]
The same result comes in the same way from the term
\[\big(-\chi(A \cdots RCD \cdots FBS)\big)\big(-\chi(G \cdots K)\big)\big(-\chi(L \cdots N)\big) \cdots,\]
which arises from the one above by cyclic permutation of the elements \(BCD \cdots F\) standing between \(R\) and \(S\). The number of cyclic permutations that can be carried out in this way is equal to the number of elements \(BCD \cdots F\). Further, the same result comes from the term
\[\big(-\chi(A \cdots RG \cdots KS)\big)\big(-\chi(BCD \cdots F)\big)\big(-\chi(L \cdots N)\big) \cdots.\]
Here too one can still cyclically permute the elements \(G \cdots K\) standing between \(R\) and \(S\), which is possible in as many ways as there are elements \(G \cdots K\).

The same result comes from the term
\[\big(-\chi(A \cdots RL \cdots NS)\big)\big(-\chi(BCD \cdots F)\big)\big(-\chi(G \cdots K)\big) \cdots\]
and so on, so altogether in as many ways as there are \NFolio{F92}{1371}elements \(BCD \cdots FG \cdots KL \cdots N \cdots\), and in no more ways, that is, in \(f - r\) ways, if, as above, the number of elements \(A \cdots R\) is denoted by \(r\). Accordingly one gets\FA{q-F92-9-7}
\[-\frac{h}{f} \sum{}^{(f)} (f - r)(\prod - \chi). \tag{7.}\]

If one combines the three expressions \Go{en-q-F92-9-5}{(5.)}, \Go{en-q-F92-9-6}{(6.)} and \Go{en-q-F92-9-7}{(7.)}, the result is the equation\FA{q-F92-9-8}
\[\left( \frac{h}{f} - \frac{h}{e} \right) \big(\sum{}^{(f)} r(\prod - \chi)\big) = 0. \tag{8.}\]

Hence \(e = f\), if one can show that not every \(f\) elements \(AB \cdots QR\) satisfy
\[\sum{}^{(f)} r(\prod - \chi) = 0.\]
If one multiplies this equation by \(x_A x_B \cdots x_Q x_R\) and sums over each of the \(f\) elements \(A,\penalty300  B,\penalty300  \cdots Q,\penalty300  R\), one gets a relation between \(S_1,\penalty300  S_2,\penalty300  \cdots S_f\). This relation is not satisfied identically (without regard to the meaning of \(S_1,\penalty300  S_2,\penalty300  \cdots S_f\)), since it is linear in \(S_f\) and the coefficient of \(S_f\) is a nonvanishing integer. But I will show that \(S_1,\penalty300  S_2,\penalty300  \cdots S_f\) are \(f\) independent functions of the \(h\) variables \(x_R\), that is, that there is no relation between them whose coefficients are independent of the variables \(x_R\). From this it then follows that \(\Phi_1,\penalty300  \Phi_2,\penalty300  \cdots \Phi_f\) are also independent, and likewise \(u_1,\penalty300  u_2,\penalty300  \cdots u_f\).

If there were an equation between the \(f\) functions \(S_1,\penalty300  S_2,\penalty300  \cdots S_f\) of the \(h\) independent variables \(x_R\), then differentiating it with respect to \(x_R\) would give a relation of the form
\[\Psi_1 \frac{\partial S_1}{\partial x_R} + \Psi_2 \frac{\partial S_2}{\partial x_R} + \cdots + \Psi_f \frac{\partial S_f}{\partial x_R} = 0\]
where \(\Psi_1,\penalty300  \Psi_2,\penalty300  \cdots \Psi_f\) are polynomials in the \(h\) variables that are independent of \(R\). But now
\[S_n = \sum\limits_{R_1, R_2, R_3, \ldots R_n} \chi(R_1 R_2 R_3 \cdots R_n) x_{R_1} x_{R_2} x_{R_3} \cdots x_{R_n}\]
and consequently
\[\begin{aligned} \frac{\partial S_n}{\partial x_R} = &\sum\limits_{R_2, R_3, \cdots R_n} \chi(R R_2 R_3 \cdots R_n) x_{R_2} x_{R_3} \cdots x_{R_n} \\ + &\sum\limits_{R_1, R_3, \cdots R_n} \chi(R_1 R R_3 \cdots R_n) x_{R_1} x_{R_3} \cdots x_{R_n} + \cdots \\ + &\sum\limits_{R_1, R_2, \cdots R_{n-1}} \chi(R_1 R_2 \cdots R_{n-1} R) x_{R_1} x_{R_2} \cdots x_{R_{n-1}}, \end{aligned}\]
so, since \(\chi(ABC \cdots F)\) stays unchanged under cyclic permutation \NFolio{F92}{1372}of the elements,
\[\frac{\partial S_n}{\partial x_R} = n \sum\limits_{R_1, R_2, \cdots R_{n-1}} \chi(RR_1 R_2 \cdots R_{n-1}) x_{R_1} x_{R_2} \cdots x_{R_{n-1}}\tag{9.}\]
or by \Go{en-q-F92-1-6}{(6.)} \Go{en-F92-s1}{§ 1} and \Go{en-q-F92-8-7}{(7.)} \Go{en-F92-s8}{§ 8}\FA{q-F92-9-10}
\[\frac{\partial S_n}{\partial x_R} = n \sum\limits_{S} \chi(RS) x_S^{(n-1)} = \frac{nh}{e} \xi_{R^{-1}}^{(n-1)}, \tag{10.}\]
where \(\xi_R^{(n)}\) is formed from the quantities \(\xi_R\) in the same way as \(x_R^{(n)}\) from the quantities \(x_R\). In particular,
\[\frac{\partial S_n}{\partial x_E} = n S_{n-1}. \tag{11.}\]
If one inserts these expressions into the relation above, one gets, on also replacing \(R\) by \(R^{-1}\),
\[\Psi_1 \frac{e}{h} \chi(R^{-1}) + 2\Psi_2 \xi_R + 3\Psi_3 \xi_R^{(2)} + \cdots + f\Psi_f \xi_R^{(f-1)} = 0.\]
If one sets \(R = PQ^{-1}\), this becomes an equation between matrices, which, multiplied by \((x)\), reads
\[(\xi)\, \Psi_1 + 2(\xi)^2\, \Psi_2 + 3(\xi)^3\, \Psi_3 + \cdots + f(\xi)^f\, \Psi_f = 0.\]
But I have shown in \Go{en-F92-s8}{§ 8} that the equation of lowest degree that the matrix \((\xi)\) satisfies is of degree \(f + 1\). So the second factor of the expression \Go{en-q-F92-9-8}{(8.)} cannot vanish for every system of \(f\) elements, and hence we must have
\[e = f.\tag{12.}\]

\Head{\SecMark{F92-s10}{§ 10}§ 10.}
If \(x_R\) and \(y_R\) are two systems of \(h\) variables each, then by \Go{en-F92-s6}{§ 6} the matrix \((x_{PQ^{-1}})\) commutes with the matrix \((y_{Q^{-1}P})\), and consequently the determinant\FA{q-F92-10-1}
\[|ux_{PQ^{-1}} + vy_{Q^{-1}P} + w\varepsilon_{PQ^{-1}}|\tag{1.}\]
is a product of \(h\) linear functions of the three variables \(u,\penalty300  v,\penalty300  w\) of the form \(ua_\alpha + vb_\alpha + w\). Here \(a_1,\penalty300  a_2,\penalty300  a_3 \cdots\) are the \(h\) roots of the matrix \((x_{PQ^{-1}})\) and \(b_1,\penalty300  b_2,\penalty300  b_3,\penalty300  \cdots\) those of the matrix \((y_{Q^{-1}P})\) or, what is the same by \Go{en-F92-s6}{§ 6}, of the matrix \((y_{PQ^{-1}})\). The question now is how the roots of these two matrices must be assigned to each other for \(ua_\alpha + vb_\alpha + w\) to be a linear factor of the determinant \Go{en-q-F92-10-1}{(1.)}. I set
\[\sum\limits_{R} x_R \chi(RS^{-1}) = \frac{h}{e} \xi_S, \quad \sum\limits_{R} y_R \chi(RS^{-1}) = \frac{h}{e} \eta_S,\]
and further
\[(x_{PQ^{-1}}) = (x), \quad (\xi_{PQ^{-1}}) = (\xi), \quad (y_{Q^{-1}P}) = (\bar{y}), \quad (\eta_{Q^{-1}P}) = (\bar{\eta}),\]
where \(P\) always denotes the rows and \(Q\) the columns \NFolio{F92}{1373}of the matrix. Then
\[(\frac{e}{h} \chi')(x) = (x)(\frac{e}{h} \chi') = (\xi), \quad (\frac{e}{h} \chi')(\bar{y}) = (\bar{y})(\frac{e}{h} \chi') = (\bar{\eta}).\]
I distinguish the \(k\) different characters \(\chi\) by upper indices \(\chi^{(\varkappa)}\) \((\varkappa = 0,\penalty300  1,\penalty300  \cdots k-1)\). The matrices \((\xi)\) and \((\bar{\eta})\) corresponding to the character \(\chi^{(\varkappa)}\) I denote by \((\xi^{(\varkappa)})\) and \((\bar{\eta}^{(\varkappa)})\). If then \(\varkappa\) and \(\lambda\) are different, it follows from \Go{en-q-F92-5-9}{(9.)} \Go{en-F92-s5}{§ 5} that\FA{q-F92-10-2}
\[(\xi^{(\varkappa)})(\xi^{(\lambda)}) = 0, \quad (\bar{\eta}^{(\varkappa)})(\bar{\eta}^{(\lambda)}) = 0, \quad (\xi^{(\varkappa)})(\bar{\eta}^{(\lambda)}) = 0, \quad (\bar{\eta}^{(\varkappa)})(\xi^{(\lambda)}) = 0. \tag{2.}\]
By equation \Go{en-q-F92-7-5}{(5.)} \Go{en-F92-s7}{§ 7}
\[\sum\limits_{\varkappa} (\frac{e^{(\varkappa)}}{h} \chi^{(\varkappa)\prime}) = (\varepsilon)\]
and hence
\[\sum (\xi^{(\varkappa)}) = (x), \quad \sum\limits_{\varkappa} (\bar{\eta}^{(\varkappa)}) = (\bar{y}).\]
So if one expands the product of the \(k\) matrices
\[\prod\limits_{\varkappa} \left( u\big(\xi^{(\varkappa)}\big) + v\big(\bar{\eta}^{(\varkappa)}\big) + w(\varepsilon) \right)\]
in powers of \(w\), one gets
\[w^k(\varepsilon) + w^{k-1}\big(u(x) + v(\bar{y})\big),\]
while the remaining terms vanish by \Go{en-q-F92-10-2}{(2.)}. Between the determinants of these matrices there is therefore the relation\FA{q-F92-10-3}
\[\prod\limits_{\varkappa} |u\xi_{PQ^{-1}}^{(\varkappa)} + v\eta_{Q^{-1}P}^{(\varkappa)} + w\varepsilon_{PQ^{-1}}| = w^{h(k-1)} |ux_{PQ^{-1}} + vy_{Q^{-1}P} + w\varepsilon_{PQ^{-1}}|\tag{3.}\]
(cf. the analogous development in \emph{V.} p. 610). Let any one of the \(k\) factors of the left side be\FA{q-F92-10-4}
\[|u\xi_{PQ^{-1}} + v\eta_{Q^{-1}P} + w\varepsilon_{PQ^{-1}}|. \tag{4.}\]
As the right side shows, this determinant is equal to a power of \(w\), multiplied by a number of the linear factors \(ua_\alpha + vb_\alpha + w\) of the determinant (1). On the other hand, one can regard the determinant \Go{en-q-F92-10-4}{(4.)} as a special case of the determinant \Go{en-q-F92-10-1}{(1.)}: The roots of the matrix \((\xi)\) are, by \Go{en-q-F92-8-5}{(5.)} \Go{en-F92-s8}{§ 8}, the \(f\) roots \(u_1,\penalty300  u_2,\penalty300  \cdots u_f\) of the equation \(\Phi(x - u\varepsilon) = 0\), each counted \(e\) times, and besides these the number 0, counted \((h - ef)\) times. Likewise the roots of the matrix \((\bar{\eta})\) are the number 0 and the roots \(v_1,\penalty300  v_2,\penalty300  \cdots v_f\) of the equation \(\Phi(y - v\varepsilon) = 0\). Therefore the determinant \Go{en-q-F92-10-4}{(4.)} is a product of linear factors \(au + bv + w\), where \(a\) is one of the \(f + 1\) quantities \(0,\penalty300  u_1,\penalty300  u_2,\penalty300  \cdots u_f\) and \(b\) one of the \(f + 1\) quantities \(0,\penalty300  v_1,\penalty300  v_2,\penalty300  \cdots v_f\). But a combination such as \(a = u_1, b = 0\) cannot occur, as the right side of equation \Go{en-q-F92-10-3}{(3.)} shows. Apart from a power of \(w\), the determinant \Go{en-q-F92-10-4}{(4.)} therefore \NFolio{F92}{1374}contains only linear factors of the form \(uu_\alpha + vv_\beta + w\), in which \(u_\alpha\) is one of the \(f\) quantities \(u_1, u_2 \cdots u_f\) and \(v_\beta\) one of the \(f\) quantities \(v_1,\penalty300  v_2,\penalty300  \cdots v_f\). Now
\[u(\xi) + v(\bar{\eta}) = (\frac{e}{h} \chi')\big(u(x) + v(\bar{y})\big),\]
and therefore this matrix has rank \(ef\). Hence the determinant contains the factor \(w\) at least to the power \(h - ef\), but also to no higher one, because by \Go{en-q-F92-8-5}{(5.)} \Go{en-F92-s8}{§ 8} this is not the case even for \(v = 0\). The remaining \(ef\) linear factors are accordingly all of the form \(uu_\alpha + vv_\beta + w\). Let \(uu_1 + vv_1 + w\) be one of them. If one regards the \(h\) quantities \(y_R\), and so the \(f\) quantities \(v_\beta\), as constant, then the determinant \Go{en-q-F92-10-4}{(4.)}, regarded as a function of \(w\), has the linear factor \(uu_1 + vv_1 + w\) in common with the irreducible function \(\Phi(ux_E + vv_1 + w,\penalty300  ux_A,\penalty300  ux_B,\penalty300  \cdots)\). Consequently it has all the factors \(uu_\alpha + vv_1 + w\) \((\alpha = 1,\penalty300  2,\penalty300  \cdots f)\) in common with it. In the same way one sees that the determinant contains all of the \(f^2\) linear functions
\[uu_\alpha + vv_\beta + w \qquad (\alpha, \beta = 1, 2, \cdots f)\]
and each of them equally often. If each factor occurs \(m\) times, then \(ef = mf^2\), so \(e = fm\). In this way one can therefore prove, without using the result of \Go{en-F92-s9}{§ 9}, that \(e\) is divisible by \(f\). By that result, however, \(e = f\), and hence \(m = 1\), so
\[|u\xi_{PQ^{-1}} + v\eta_{Q^{-1}P} + w\varepsilon_{PQ^{-1}}| = w^{h-ef} \prod\limits_{\alpha,\beta}{}_1^f (uu_\alpha + vv_\beta + w). \tag{5.}\]

These considerations have now determined how the roots of the two matrices \((x)\) and \((y)\) must be assigned to each other to give the linear factors of the determinant \Go{en-q-F92-10-1}{(1.)}. If \(\Phi\) and \(\Phi'\) are two different prime factors of \(\Theta\), then each root of the equation \(\Phi(x - w\varepsilon) = 0\) is to be combined with each root of the equation \(\Phi(y - w\varepsilon) = 0\), but with no root of the equation \(\Phi'(y - w\varepsilon) = 0\). The formula loses none of its generality if one sets \(u = v = 1\) and \(w = 0\). If\FA{q-F92-10-6}
\[\Psi(x, y) = \prod\limits_{\alpha,\beta}{}_1^f (u_\alpha + v_\beta)\tag{6.}\]
is the resultant of the two functions \(\Phi(x - \varepsilon w)\) and \(\Phi(y + \varepsilon w)\) of the variable \(w\), then
\[|x_{PQ^{-1}} + y_{Q^{-1}P}| = \prod \Psi(x, y). \tag{7.}\]
If one could prove directly that this determinant, regarded as a function of the \(2h\) independent variables \(x_R, y_R\), has no multiple factor, this would supply a new proof of the equation \(e = f\). If one sets the \(h\) quantities \(y_R = 0\), then \(\Psi(x, y) = \Phi(x)^f\). \NFolio{F92}{1375}In this way one gains a deeper insight into the reason for the remarkable phenomenon that the group determinant contains each prime factor to a power whose exponent is equal to the degree of the factor.

Of particular interest is the special case where \(y_R = -x_R\). Then for the determinant we have\FA{q-F92-10-8}
\[|x_{PQ^{-1}} - x_{Q^{-1}P} + w\varepsilon_{PQ^{-1}}| = w^s \prod \Psi, \tag{8.}\]
where
\[\Psi = \prod\limits_{\alpha > \beta} \big(w - (u_\beta - u_\alpha)^2\big)\tag{9.}\]
and
\[s = \sum f.\tag{10.}\]
So the squares of the differences of the roots of the equation \(\Phi(x - w\varepsilon) = 0\) satisfy the equation \(\Psi = 0\). I will now show that the elementary divisors of that determinant that vanish for \(w = 0\) are all linear, or, what is the same, that the rank \(r\) of the matrix
\[(x_{PQ^{-1}} - x_{Q^{-1}P})\tag{11.}\]
is equal to
\[r = h - s.\tag{12.}\]
By formula \Go{en-q-F92-10-8}{(8.)}, \(r \geq h - s\). Since the two matrices \((x)\) and \((x)^n\) commute with each other, we have
\[x_A^{(n+1)} = \sum x_R x_S^{(n)} = \sum x_R^{(n)} x_S \qquad (RS = A)\]
or
\[x_A^{(n+1)} = \sum\limits_{R} x_{AR^{-1}} x_R^{(n)} = \sum\limits_{R} x_R^{(n)} x_{R^{-1}A},\]
so
\[\sum\limits_{R} (x_{AR^{-1}} - x_{R^{-1}A}) x_R^{(n)} = 0.\]
If one puts all \(h\) elements of \(\mathfrak{H}\) for \(A\) one after another, then\FA{q-F92-10-13}
\[\sum\limits_{R} (x_{AR^{-1}} - x_{R^{-1}A}) y_R = 0\tag{13.}\]
is a system of \(h\) linear equations between the \(h\) unknowns \(y_R\). The rank of the matrix formed by their coefficients is \(r\). Hence the complete system of their solutions forms a matrix of rank \(h - r\), and the rank of any system of their solutions, e.g. of the system
\[y_R = x_R^{(n)} \qquad (n = 0, 1, 2, \cdots)\]
is \(\leq h - r\). If the characteristic determinant \(|x_{PQ^{-1}} - u\varepsilon_{PQ^{-1}}|\) of the matrix \((x)\) contains any linear factor \(u - u_1\) to the \(e\)\textsuperscript{th} power, then by \Go{en-F92-s8}{§ 8} the greatest common divisor of its minors of order \((h-1)\) contains it to the \((e-1)\)\textsuperscript{th} power. Consequently \NFolio{F92}{1376}the equation of lowest degree that the matrix \((x)\) satisfies is of degree \(\sum f = s\), namely \(G((x)) = 0\), where
\[(-1)^s G(u) = \prod \Phi(x - u\varepsilon).\]
Therefore the matrices \((x)^0,\penalty300  (x)^1,\penalty300  \cdots (x)^{s-1}\) are linearly independent, so the \(s\) solutions\FA{q-F92-10-14}
\[y_R = x_R^{(n)} \qquad (n = 0, 1, 2, \cdots s-1)\tag{14.}\]
are also independent, and hence \(s \leq h - r\). Consequently \(r = h - s\), and the quantities \Go{en-q-F92-10-14}{(14.)} form a complete system of independent solutions of the \(h\) linear equations \Go{en-q-F92-10-13}{(13.)}, among which \(r\) are independent.

\Head{\SecMark{F92-s11}{§ 11}§ 11.}
By the equations \Go{en-q-F92-8-9}{(9.)} \Go{en-F92-s8}{§ 8}
\[\Phi(x) = \Phi(\xi), \quad \Phi_n(x) = \Phi_n(\xi), \quad S_n(x) = S_n(\xi), \tag{1.}\]
so
\[n!\ \Phi_n(x) = \sum\limits_{R_1, R_2, \cdots R_n} \chi(R_1, R_2, \cdots R_n) \xi_{R_1} \xi_{R_2} \cdots \xi_{R_n}\tag{2.}\]
and
\[S_n(x) = \sum\limits_{R_1, R_2, \cdots R_n} \chi(R_1 R_2 \cdots R_n) \xi_{R_1} \xi_{R_2} \cdots \xi_{R_n}. \tag{3.}\]
Another representation follows from the formulas \Go{en-q-F92-9-10}{(10.)} \Go{en-F92-s9}{§ 9}, namely
\[\frac{e}{h} S_n(x) = \xi_E^{(n)} = \sum\limits_{R_1, R_2, \cdots R_n} \xi_{R_1} \xi_{R_2} \cdots \xi_{R_n}. \qquad (R_1 R_2 \cdots R_n = E).\tag{4.}\]
Accordingly the functions \(S_n\) and \(\Phi_n\), and in particular \(\Phi\) itself, can be expressed by the \(h\) variables
\[\xi_S = \frac{e}{h} \sum\limits_{R} \chi(RS^{-1}) x_R\tag{5.}\]
of which only \(ef\) are independent, because by \Go{en-F92-s8}{§ 8} the rank of the matrix formed by the coefficients of these \(h\) linear functions of the \(h\) variables \(x_R\) is equal to \(ef\). If one carries out this transformation for every prime factor of \(\Theta\), the group determinant is expressed by
\[\sum ef = h\tag{6.}\]
new variables.

Transform each of the \(k\) prime functions \(\Phi,\penalty300  \Phi',\penalty300  \cdots\) separately by a linear substitution into a function of as few new variables as possible. If their number for \(\Phi,\penalty300  \Phi',\penalty300  \cdots\) is equal to \(g,\penalty300  g',\penalty300  \cdots\), then \(g \leq ef,\penalty300  g' \leq e'f',\penalty300  \cdots\). It could then be that the functions \(\Phi,\penalty300  \Phi',\penalty300  \cdots\) taken all together could be represented by still fewer than \(g + g' + \cdots\) new variables, linear combinations of the \(h\) independent variables \(x_R\). If this were the case, or if \(g < ef\), or \(g' < e'f', \cdots\), \NFolio{F92}{1377}then \(\Theta\) could be transformed by a linear substitution into a function of fewer than \(h\) variables. But now
\[\sum\limits_{R} \frac{\partial l\Theta}{\partial x_R} x_{RA^{-1}} = \varepsilon_A h.\]
If one differentiates this equation with respect to \(x_{B^{-1}}\), one gets
\[\sum\limits_{R} \frac{\partial^2 l\Theta}{\partial x_R \partial x_{B^{-1}}} x_{RA^{-1}} = -\frac{\partial l\Theta}{\partial x_{B^{-1}A}} = -\frac{h}{\Theta} \Theta_{B^{-1},A^{-1}}\]
and hence
\[\left| \frac{\partial^2 l\Theta}{\partial x_P \partial x_{Q^{-1}}} \right| \left| x_{PQ^{-1}} \right| = \left( -\frac{h}{\Theta} \right)^h \left| \Theta_{P,Q} \right|,\]
so
\[\left| \frac{\partial^2 l\Theta}{\partial x_P \partial x_{Q^{-1}}} \right| = \frac{(-h)^h}{\Theta^2}.\tag{7.}\]
But if \(\Theta\) could be transformed by a linear substitution into a function of fewer than \(h\) variables, this determinant would have to vanish. Consequently \(\Phi\) can be expressed by \(ef\), but not by fewer than \(ef\), variables that are linear combinations of the \(h\) variables \(x_R\), and the \(ef\) variables of \(\Phi\), the \(e'f'\) of \(\Phi', \cdots\) are all independent of one another.

There is a particularly simple way to represent \(\Phi^e\) by the variables \(\xi_R\). For this I use the following theorem on determinants (cf. my paper \emph{\Go{en-F10}{Über das \textsc{Pfaff}'sche Problem}}, \textsc{Crelle's} Journal vol. 82: \Go{en-F10-s4}{§ 4}, I):

\emph{If \(r\) is the rank of the matrix}
\[a_{\alpha\beta}, \qquad (\alpha, \beta, = 1, 2, \cdots n),\]
\emph{then the determinants of order \(r\) that can be formed from the elements of \(r\) columns of this matrix are to one another as the corresponding determinants of order \(r\) that can be formed from the elements of any \(r\) other columns of this matrix.}

Here two determinants are called corresponding if the same rows, and in the same order, are used to form them. The same theorem holds if one interchanges the rows and the columns. It can be generalized as follows:

\emph{If the matrix \((c_{\alpha\beta})\) is composed of the two matrices \((a_{\alpha\beta})\) and \((b_{\alpha\beta})\), and if \(r\) is the rank of the matrix \((a_{\alpha\beta})\), then the determinants of order \(r\) that can be formed from the elements of \(r\) columns of the matrix \((a_{\alpha\beta})\) are to one another as the corresponding determinants of order \(r\) that can be formed from the elements of any \(r\) columns of the matrix \((c_{\alpha\beta})\).}

The rank of the matrix
\[c_{\alpha\beta} = a_{\alpha 1} b_{1\beta} + a_{\alpha 2} b_{2\beta} + \cdots + a_{\alpha n} b_{n\beta}\]
\NFolio{F92}{1378}is then at most equal to \(r\). But this theorem has a meaning only if the rank of \((c_{\alpha\beta})\) is equal to \(r\). This must be the case if the determinant \((b_{\alpha\beta})\) of order \(n\) is different from zero.

By the sign
\[\left| a \begin{array}{cccc} \alpha_1 & \alpha_2 & \cdots & \alpha_r \\ \beta_1 & \beta_2 & \cdots & \beta_r \end{array} \right|\]
I denote the determinant of order \(r\) formed from the elements of the rows \(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots \alpha_r\) and the columns \(\beta_1,\penalty300  \beta_2,\penalty300  \cdots \beta_r\) of the matrix \((a_{\alpha\beta})\), in the order given. So then the ratio
\[\left| a \begin{array}{cccc} \varrho_1 & \varrho_2 & \cdots & \varrho_r \\ \alpha_1 & \alpha_2 & \cdots & \alpha_r \end{array} \right| : \left| c \begin{array}{cccc} \varrho_1 & \varrho_2 & \cdots & \varrho_r \\ \beta_1 & \beta_2 & \cdots & \beta_r \end{array} \right|\]
is independent of the choice of the indices \(\varrho_1, \varrho_2 \cdots \varrho_r\).

If again \((c_{\alpha\beta}) = (a_{\alpha\beta})(b_{\alpha\beta})\), and if \(r\) is the rank of the matrix \((b_{\alpha\beta})\), then the determinants of order \(r\) that can be formed from the elements of \(r\) rows of the matrix \((b_{\alpha\beta})\) are to one another as the corresponding determinants of order \(r\) that can be formed from the elements of any \(r\) rows of the matrix \((c_{\alpha\beta})\).

I apply this theorem to the matrix
\[(\xi) = (\frac{e}{h} \chi')(x) = (x)(\frac{e}{h} \chi').\tag{8.}\]
The rank of the matrix \((\chi')\) is \(g = ef\), and so is that of the matrix \((\xi)\). Therefore the theorem above holds for the rows as well as for the columns, and we have
\[\left| \xi \begin{array}{cccc} A_1 & A_2 & \cdots & A_g \\ B_1 & B_2 & \cdots & B_g \end{array} \right| = \left( \frac{e}{h} \right)^g \left| \chi' \begin{array}{cccc} A_1 & A_2 & \cdots & A_g \\ B_1 & B_2 & \cdots & B_g \end{array} \right| \Psi,\]
where \(\Psi\) is independent of the choice of the elements \(A_1,\penalty300  A_2,\penalty300  \cdots A_g,\penalty300  B_1,\penalty300  B_2,\penalty300  \cdots B_g\). If one compares the coefficients of \(u^{h-g}\) in the relations
\[|\xi_{PQ^{-1}} + u\varepsilon_{PQ^{-1}}| = \Phi(x + u\varepsilon)^e u^{h-g}, \quad \left| \frac{e}{h} \chi'(PQ^{-1}) + u\varepsilon_{PQ^{-1}} \right| = (u + 1)^g u^{h-g}\]
the result is: The sum of all principal minors of order \(g\) is equal to \(\Phi(x)^e\) for the matrix \((\xi)\) and equal to 1 for the matrix \((\frac{e}{h} \chi')\). Consequently \(\Psi = \Phi^e\), so
\[\left| \xi \begin{array}{cccc} A_1 & A_2 & \cdots & A_g \\ B_1 & B_2 & \cdots & B_g \end{array} \right| = \left( \frac{e}{h} \right)^g \left| \chi \begin{array}{cccc} B_1 & B_2 & \cdots & B_g \\ A_1 & A_2 & \cdots & A_g \end{array} \right| \Phi(x)^e. \tag{9.}\]

If one chooses the \(2g\) elements \(A_1,\penalty300  B_1,\penalty300  \cdots A_g,\penalty300  B_g\) so that the determinant of order \(g\) of the matrix \((\chi)\) that appears here is different from zero, then the corresponding determinant of the matrix \((\xi)\) is equal to \(\Phi^e\) up to a constant factor. Among the determinants of order \(g\) of these two matrices that are different from zero there are also principal minors (in which \(B_1 = A_1, \cdots B_g = A_g\)), because the sum of all principal minors of order \(g\) does not vanish.

\NFolio{F92}{1379}In the same way one finds the more general formula
\[\left| \xi_{PQ^{-1}} + \eta_{Q^{-1}P} \right| = \left( \frac{e}{h} \right)^g \left| \chi(QP^{-1}) \right| \Psi(x, y), \qquad \left( \begin{aligned} P &= A_1, A_2, \cdots A_g \\ Q &= B_1, B_2, \cdots B_g \end{aligned} \right)\tag{10.}\]
where \(\Psi(x, y)\) has the same meaning as in equation \Go{en-q-F92-10-6}{(6.)} \Go{en-F92-s10}{§ 10}.

\Head{\SecMark{F92-s12}{§ 12}§ 12.}
Finding the \(k\) prime factors into which the group determinant decomposes has been reduced to determining the constants \(\chi_\alpha^{(\varkappa)}\), which depends on the solution of an equation of degree \(k\). I will now examine the algebraic and arithmetic nature of these quantities more closely. First I determine the algebraic field to which these numbers belong.

Let \(\mathfrak{G}\) be a subgroup of \(\mathfrak{H}\), \(g\) its order, let \(h = gn\) and let \(\Eta\) be the group determinant belonging to \(\mathfrak{G}\). Let \(E,\penalty300  A,\penalty300  B,\penalty300  \cdots\) be the \(g\) elements of \(\mathfrak{G}\), and \(L,\penalty300  M,\penalty300  \cdots\) the elements of \(\mathfrak{H}\) not contained in \(\mathfrak{G}\). If one then sets the variables \(x_L,\penalty300  x_M,\penalty300  \cdots\) in \(\Theta\) all equal to zero, then, as I have shown in \emph{Ch.} \Go{en-F91-s7}{§ 7}, \Go{en-q-F91-7-10}{(10.)},\FA{q-F92-12-1}
\[\Theta = \Eta^n. \tag{1.}\]
Therefore the coefficients of those terms of \(\Theta\) that depend only on \(x_E,\penalty300  x_A,\penalty300  x_B,\penalty300  \cdots\) are equal to the coefficients of the corresponding terms of \(\Eta^n\).

If \(\mathfrak{G}\) is a commutative group, then \(\Eta\) is a product of \(g\) linear factors
\[\Eta = \big(\sum \psi_1(R) x_R\big)\big(\sum \psi_2(R) x_R\big) \cdots,\]
and the characters \(\psi_1(R),\penalty300  \psi_2(R),\penalty300  \cdots\) are all of the first degree, and so roots of unity. In particular, \(\psi_1(E) = \psi_2(E) = \cdots = 1\). So if \(\Phi\) is a prime factor of degree \(f\) of \(\Theta\), this function becomes, when one sets \(x_L = x_M = \cdots = 0\) in it, equal to the product of \(f\) of these linear factors, say\FA{q-F92-12-2}
\[\Phi = \big(\sum \psi_1(R) x_R\big)\big(\sum \psi_2(R) x_R\big) \cdots \big(\sum \psi_f(R) x_R\big). \tag{2.}\]
If one replaces \(x_E\) by \(x_E - u\), one sees that the \(f\) roots of the equation \(\Phi(x - u\varepsilon) = 0\), when one sets \(x_L = x_M = \cdots = 0\), become integral linear functions of the variables \(x_E,\penalty300  x_A,\penalty300  x_B,\penalty300  \cdots\), say
\[u_\lambda = \sum\limits_{R} \psi_\lambda(R) x_R, \qquad (\lambda = 1, 2, \cdots f)\tag{3.}\]
whose coefficients are roots of unity. So if \(A\) is one of the elements of \(\mathfrak{G}\), the coefficient of \(x_E^{f-1} x_A\) in \(\Phi(x)\) is equal to
\[\chi(A) = \psi_1(A) + \psi_2(A) + \cdots + \psi_f(A), \tag{4.}\]
and this equation also holds for \(A = E\). If, further, \(A\) and \(B\) \NFolio{F92}{1380}are two elements of \(\mathfrak{G}\), then, because \(\psi_\lambda\) is a character of the first degree, \(\psi_\lambda(AB) = \psi_\lambda(A)\psi_\lambda(B)\) and hence\FA{q-F92-12-5}
\[\chi(AB) = \psi_1(A)\psi_1(B) + \psi_2(A)\psi_2(B) + \cdots + \psi_f(A)\psi_f(B). \tag{5.}\]
Therefore the matrix \(\big(\chi(PQ^{-1})\big)\), which has rank \(ef\) for the group \(\mathfrak{H}\), has at most rank \(f\) when \(P\) and \(Q\) run only through the elements of \(\mathfrak{G}\).

If \(A\) is any element of \(\mathfrak{H}\), and \(m\) its order, then the powers of \(A\) form a commutative group of order \(m\). If one chooses this group for \(\mathfrak{G}\), the \(m\) characters \(\psi_1(A) = \varrho_1,\penalty300  \psi_2(A) = \varrho_2,\penalty300  \cdots\) are all \(m\)\textsuperscript{th} roots of unity. Hence\FA{q-F92-12-6}
\[\chi(A) = \varrho_1 + \varrho_2 + \cdots + \varrho_f, \quad \chi(A^n) = \varrho_1^n + \varrho_2^n + \cdots + \varrho_f^n\tag{6.}\]
for every value of \(n\). For \(n = m - 1\) it follows that \(\chi(A)\) and \(\chi(A^{-1})\) are complex conjugate quantities (\emph{Ch.} \Go{en-F91-s3}{§ 3}).

\emph{If \(A\) is an element of order \(m\) and \(\chi\) a character of degree \(f\), then \(\chi(A)\) can be represented as a sum of \(f\) \(m\)\textsuperscript{th} roots of unity.}

These are determined individually by the fact that \(\chi(A^n)\) is equal to the sum of their \(n\)\textsuperscript{th} powers. If one sets all variables in \(\Phi\) equal to zero except \(x_E,\penalty300  x_A,\penalty300  x_{A^2},\penalty300  \cdots x_{A^{m-1}}\), then by \Go{en-q-F92-12-2}{(2.)}
\[\Phi = (x_E + \varrho_1 x_A + \varrho_1^2 x_{A^2} + \cdots + \varrho_1^{m-1} x_{A^{m-1}}) \cdots (x_E + \varrho_f x_A + \varrho_f^2 x_{A^2} + \cdots + \varrho_f^{m-1} x_{A^{m-1}}).\]

Therefore, if one sets all variables in \(\Phi\) equal to zero except \(x_E\) and \(x_A\), then\FA{q-F92-12-7}
\[\Phi(x_E, x_A, 0, 0, \cdots) = (x_E + \varrho_1 x_A)(x_E + \varrho_2 x_A) \cdots (x_E + \varrho_f x_A)\tag{7.}\]
and hence by \Go{en-q-F92-4-9}{(9.)} \Go{en-F92-s4}{§ 4}
\[u^f + \vartheta_1(A) u^{f-1} + \vartheta_2(A) u^{f-2} + \cdots + \vartheta_f(A) = (u + \varrho_1)(u + \varrho_2) \cdots (u + \varrho_f). \tag{8.}\]
In particular, since \(\vartheta_f(A) = \vartheta(A)\),\FA{q-F92-12-9}
\[\vartheta(A) = \varrho_1 \varrho_2 \cdots \varrho_f. \tag{9.}\]
If one applies formula \Go{en-q-F92-12-1}{(1.)} to the group \(\mathfrak{G}\) formed by the powers of \(A\), one gets
\[\Theta = \big(\prod\limits_{\varrho} (x_E + \varrho x_A + \varrho^2 x_{A^2} + \cdots + \varrho^{m-1} x_{A^{m-1}})\big)^{\frac{h}{m}},\]
where \(\varrho\) runs through all \(m\)\textsuperscript{th} roots of unity. So if one sets all variables in \(\Theta\) equal to zero except \(x_E\) and \(x_A\), then
\[\Theta(x_E, x_A, 0, 0, \cdots) = \big(x_E^m - (-x_A)^m\big)^{\frac{h}{m}}. \tag{10.}\]

Consequently, as I have shown in another way in \Go{en-F92-s3}{§ 3}, the coefficient of \(x_A^h\) in \(\Theta\) is equal to
\[\prod \vartheta(A)^e = (-1)^{h - \frac{h}{m}}. \tag{11.}\]

\NFolio{F92}{1381}Let \(B\) be a second element of \(\mathfrak{H}\), and let \(\sigma_1,\penalty300  \sigma_2,\penalty300  \cdots \sigma_f\) be the \(f\) roots of unity corresponding to the character \(\chi(B)\), so that
\[\chi(B) = \sigma_1 + \sigma_2 + \cdots + \sigma_f, \quad \chi(B^n) = \sigma_1^n + \sigma_2^n + \cdots + \sigma_f^n. \tag{12.}\]
Now if \(A\) and \(B\) commute with each other, they generate a group \(\mathfrak{G}\). One can therefore apply formula \Go{en-q-F92-12-5}{(5.)} and sees: The roots of unity of the two systems can be assigned to each other in such a way that
\[\chi(AB) = \varrho_1 \sigma_1 + \cdots + \varrho_f \sigma_f, \quad \chi(A^r B^s) = \varrho_1^r \sigma_1^s + \cdots + \varrho_f^r \sigma_f^s.\tag{13.}\]
If in the prime function \(\Phi\) that corresponds to the character \(\chi\) one sets all variables equal to zero except \(x_E, x_A\) and \(x_B\), one gets by \Go{en-q-F92-12-2}{(2.)}
\[\Phi(x_E, x_A, x_B, 0, 0, \cdots) = (x_E + \varrho_1 x_A + \sigma_1 x_B) \cdots (x_E + \varrho_f x_A + \sigma_f x_B), \tag{14.}\]
which at the same time determines how the roots of unity are assigned.

To give an example of the theorems developed here, I consider an invariant element \(B\) of the group \(\mathfrak{H}\), that is, one that commutes with every element \(R\) of \(\mathfrak{H}\). In formula \Go{en-q-F92-7-3}{(3.)} \Go{en-F92-s7}{§ 7} we then have \(R^{-1}BR = B\), and hence, if \(A\) is any other element of \(\mathfrak{H}\),
\[\chi(A)\chi(B) = f\chi(AB).\]
All the invariant elements of \(\mathfrak{H}\) form a commutative group \(\mathfrak{G}\). So if one sets \(\chi(G) = f\psi(G)\) for every element \(G\) of this group, then for any two elements \(A\) and \(B\) of \(\mathfrak{G}\) we have \(\psi(A)\psi(B) = \psi(AB)\). Hence \(\psi(G)\) is a character of \(\mathfrak{G}\), and so a root of unity \(\varrho\). Further, \(\psi(G^n) = \psi(G)^n\), so \(\chi(G) = f\varrho\) and \(\chi(G^n) = f\varrho^n\). Consequently, for an invariant element \(G\) of \(\mathfrak{H}\), the \(f\) roots of unity appearing in formula \Go{en-q-F92-12-6}{(6.)} are all equal to one another.

The same result follows from the remark that an invariant element \(A\) forms a class of conjugate elements all by itself. Therefore, if one sets all variables in \(\Phi\) equal to zero except \(x_E\) and \(x_A\), then by formula \Go{en-q-F92-6-7}{(7.)} \Go{en-F92-s6}{§ 6} \(\Phi\) becomes the \(f\)\textsuperscript{th} power of a linear function of \(x_E\) and \(x_A\), and consequently by formula \Go{en-q-F92-12-7}{(7.)} \(\varrho_1 = \varrho_2 = \cdots = \varrho_f\).

Now let \(A\) again be an arbitrary element of \(\mathfrak{H}\), and let \(m\) be its order. If \(\varrho\) is a primitive \(m\)\textsuperscript{th} root of unity, then the quantities \(\varrho_1,\penalty300  \varrho_2,\penalty300  \cdots \varrho_f\) in formula \Go{en-q-F92-12-6}{(6.)} are all powers of \(\varrho\), and therefore \(\chi(A)\) is a number of the field \(K(\varrho)\) formed by all rational functions of \(\varrho\). Among the elements of the group \(\mathfrak{H}\) conjugate to \(A\) there can also be powers of \(A\), \(A^r,\penalty300  A^s,\penalty300  A^t \cdots\). Their exponents are relatively prime to \(m\) and form a group; that is, one of them is \(\equiv rs \pmod{m}\) if \(r\) and \(s\) are any two of them. Since \(A\) and \(A^r\) are conjugate, \(\chi(A) = \chi(A^r)\), \NFolio{F92}{1382}so \(\varrho_1 + \cdots + \varrho_f = \varrho_1^r + \cdots + \varrho_f^r\). Accordingly, if one expresses \(\chi(A)\) by \(\varrho\), this number stays unchanged when one replaces \(\varrho\) by \(\varrho^r\). Those numbers of the field \(K(\varrho)\) that stay unchanged when one replaces \(\varrho\) by \(\varrho^r\) or \(\varrho^s\), or \(\varrho^t, \cdots\) form a field \(\Lambda(\varrho)\), a divisor of \(\Kappa(\varrho)\). The number \(\chi(A)\) consequently belongs to this field \(\Lambda(\varrho)\).

If, for example, \(\mathfrak{H}\) is the symmetric group of degree \(n\), so that \(h = n!\), then \(A\) is conjugate (similar) to every power \(A^r\) whose exponent \(r\) is relatively prime to \(m\). Therefore the characters of the symmetric group are all rational integers (cf. the examples \(n = 4\) and 5, \emph{Ch.} \Go{en-F91-s8}{§ 8}).

In the field \(\Lambda(\varrho)\), \(\chi(A)\), being a sum of roots of unity, is an algebraic \emph{integer}. But so is every coefficient of \(\Phi\), and therefore also of \(\Phi_n\). For if in a product \(\Theta = \Phi\Psi\) of two polynomials in arbitrarily many variables, whose coefficients are algebraic numbers, all coefficients are algebraic integers, then the product of any coefficient of \(\Phi\) and any coefficient of \(\Psi\) is also an algebraic integer (cf. \textsc{Dedekind}, \emph{Über einen arithmetischen Satz von \textsc{Gauss}} \textup{[On an Arithmetical Theorem of Gauss]}. Prager Math. Ges. 1892). If \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) are different elements of \(\mathfrak{H}\) and \(r + s + t + \cdots = n\), then \(x_A^r x_B^s x_C^t \cdots\) has in \(\Phi_n\) the coefficient
\[\frac{1}{r!\, s!\, t! \cdots} \chi(A, \cdots A, B, \cdots B, C, \cdots C, \cdots). \tag{15.}\]
Consequently this expression is an algebraic integer. If one applies the same theorem to the factors of the product \Go{en-q-F92-6-9}{(9.)} \Go{en-F92-s6}{§ 6}, one sees that
\[\frac{h_\alpha \chi_\alpha}{f}\tag{16.}\]
is also an algebraic integer. Consequently, by \Go{en-q-F92-7-6}{(6.)} \Go{en-F92-s7}{§ 7},
\[\sum \frac{h_\alpha \chi_\alpha}{f} \chi_{\alpha'} = \frac{h}{e}\]
is also an integer. Therefore the number \(e = f\) is a divisor of the order \(h\).

\UnitStart{F105}{1}{1896f. Pencils of Bilinear Forms}{1}
\Source{\emph{Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich} 41 (1896), Jubelband, part~2, pp.~20–23}
\NFolio{F105}{20}\ChapTitle{On the Theory of Pencils of Bilinear Forms}
\Center{By}
\Center{\textbf{Georg Frobenius} in Berlin.}
\Center{(Extract from a letter to K. Weierstrass.)}
\ShortRule
\Right{Zürich, November 1881.}
When we last talked in Berlin, you drew my attention to a remarkable result that you had found in the theory of a special kind of bilinear forms. As you asked, I have derived it by the method that I set out in my paper \emph{\Go{en-F12}{Ueber lineare Substitutionen und bilineare Formen}} (Crelle's Journal vol. 84), which is essentially identical with the one you developed in the Berliner Monatsberichte of 1858. Allow me, for the sake of brevity, to use in my account the symbolic notation for the composition of bilinear forms that I employed in that paper. The following deduction is then entirely analogous to the one carried out there on pp. 51--53 for orthogonal forms.

Let
\[P = \sum\limits_{\varkappa, \lambda} p_{\varkappa\lambda} x_\varkappa y_\lambda, \quad Q = \sum\limits_{\varkappa, \lambda} q_{\varkappa\lambda} x_\varkappa y_\lambda\]
be two bilinear forms in \(n\) pairs of variables \(x_1,\penalty300  y_1,\penalty300  \ldots x_n,\penalty300  y_n\); let \(p_{\varkappa\lambda}\) and \(p_{\lambda\varkappa}\) be complex conjugate quantities, and likewise \(q_{\varkappa\lambda}\) and \(q_{\lambda\varkappa}\). Let the determinant of order \(n\), \(|p_{\varkappa\lambda}|\), be different from zero, but let \(|q_{\varkappa\lambda}|\), together with a certain number of minors, be zero. When \(x_\lambda\) and \(y_\lambda\) have complex conjugate values, let the form \(Q\) never be negative. From the well-known theorems of the differential calculus on maxima and minima it then follows, as you also pointed out to me, that \(Q\) can vanish only for those values of \(x_1, \ldots x_n\) for which the derivatives of \(Q\) \NFolio{F105}{21}with respect to \(y_1, \ldots y_n\) are all zero. Now let\FA{q-F105-0-1}
\[(Q - rP)^{-1} = Ar^{-\alpha} + Br^{-\alpha+1} + \ldots, \tag{1}\]
where the bilinear form
\[A = \sum\limits_{\varkappa, \lambda} a_{\varkappa\lambda} x_\varkappa y_\lambda\]
is not identically zero. Then \(a_{\varkappa\lambda}\) and \(a_{\lambda\varkappa}\) are also complex conjugate quantities, and so are \(b_{\varkappa\lambda}\) and \(b_{\lambda\varkappa}\), if
\[B = \sum\limits_{\varkappa, \lambda} b_{\varkappa\lambda} x_\varkappa y_\lambda.\]
Your result\Fn{Cf. also Gundelfinger, Vorlesungen aus der analytischen Geometrie der Kegelschnitte \textup{[Lectures on the Analytic Geometry of Conic Sections]}, Leipzig 1895, p. 74.} is now that \(\alpha > 2\) cannot occur. To prove this, I assume that \(\alpha > 1\) and show that then necessarily \(\alpha = 2\).

If we compose both sides of equation \Go{en-q-F105-0-1}{(1)} with \(Q - rP\), we get
\[E = (Ar^{-\alpha} + Br^{-\alpha+1} + \cdots) (Q - rP), \tag{2}\]
and from this, by comparing the coefficients of \(r^{-\alpha}\) and \(r^{-\alpha+1}\), since \(\alpha > 1\),
\[AQ = 0\tag{3}\]
and\FA{q-F105-0-4}
\[AP = BQ. \tag{4}\]

Hence \(BQ\) cannot vanish identically. For otherwise we would have \(AP = 0\) and, since the determinant of \(P\) is different from zero, \(A = 0\). Consequently the form \(BQB\) cannot be zero either. For the coefficient of \(x_\nu y_\nu\) in \(BQB\) is
\[\sum\limits_{\varkappa, \lambda} q_{\varkappa\lambda} b_{\nu\varkappa} b_{\lambda\nu}.\]

This is the value of the form \(Q\) for
\[x_\varkappa = b_{\nu\varkappa}, \; y_\varkappa = b_{\varkappa\nu} \qquad (\varkappa = 1, 2, \ldots n),\]
that is, for complex conjugate values of \(x_\varkappa\) and \(y_\varkappa\). So if this expression were zero, the \(n\) expressions
\[\sum\limits_{\varkappa} b_{\nu\varkappa} q_{\varkappa\lambda} \qquad (\lambda = 1, 2, \ldots n)\]
would also have to vanish. If this were the case for \(\nu = 1,\penalty300  2,\penalty300  \ldots n\), then all coefficients of the form \(BQ\) would have to vanish.

\NFolio{F105}{22}Now that it is established that the form \(BQB\) does not vanish, your method can be applied. From equation \Go{en-q-F105-0-1}{(1)}, composition with \(P\) gives
\[(P^{-1}Q - rE)^{-1} = APr^{-\alpha} + BPr^{-\alpha+1} + \cdots.\]

Consequently the forms \(AP\), \(BP, \ldots\) commute with one another (loc. cit. § 3, IX). If we compose this equation with itself, we find
\[(P^{-1}Q - rE)^{-2} = APAPr^{-2\alpha} + 2APBPr^{-2\alpha+1} + \cdots.\tag{5}\]

But if we differentiate that same equation with respect to \(r\), we get
\[(P^{-1}Q - rE)^{-2} = -\alpha APr^{-\alpha-1} - (\alpha - 1) BPr^{-\alpha} - \cdots.\tag{6}\]

From these two expansions it follows first of all that \(APAP = 0\). For otherwise comparing the exponents of the initial terms would give \(-2\alpha = -\alpha - 1\), and so \(\alpha = 1\). On the other hand, \(APBP\) is different from zero, for by \Go{en-q-F105-0-4}{(4)}
\[(AP)(BP) = (BQ)(BP) = (BQB)P,\]
and so is not zero, since the determinant of \(P\) does not vanish. Comparing the exponents of the initial terms therefore gives
\[-2\alpha + 1 = -\alpha - 1, \quad \alpha = 2.\]

I now turn to another subject that you discussed with me. In the introduction to my paper \emph{Theorie der linearen Formen mit ganzen Koefficienten} (Crelle's Journal, vol. 86.) I show that the following conditions are necessary and sufficient for the equivalence of two pencils of bilinear forms: In a certain system of \(2n^2\) homogeneous linear equations in \(2n^2\) unknowns \(p_{\gamma\alpha}\) and \(s_{\delta\gamma}\), the determinant must vanish; and it must be possible to give the arbitrary constants that enter into their most general solution such values that the two determinants of order \(n\)
\[p = |p_{\gamma\alpha}|, \qquad s = |s_{\delta\gamma}|\]
become different from zero.

It is true, as you explained, that no objection can be made to the cogency of the proof. Nevertheless the result is highly disconcerting and needs further clarification. \NFolio{F105}{23}For two pencils of bilinear forms to be equivalent, their determinants must agree. These are polynomials of degree \(n\) in the parameter of the pencil. Their agreement therefore requires \(n\) conditions. Instead, the path I took yields only one condition.

On further reflection I found the solution of this paradox, which had already struck me too, in the fact that a pencil of bilinear forms always admits a substitution into itself whose coefficients contain at least \(n\) arbitrary constants. So if two pencils of bilinear forms are equivalent, the most general transformation of the one into the other must also contain at least \(n\) arbitrary constants. Consequently, besides the determinant of order \(2n^2\) mentioned above, all its minors of orders \(2n^2 - 1\), \(2n^2 - 2, \ldots 2n^2 - n + 1\) must vanish as well. Otherwise the equations can have no solution for which the two determinants of order \(n\), \(p\) and \(s\), are different from zero. A closer discussion of those \(2n^2\) linear equations can probably hardly be carried out unless one assumes that the pencil of bilinear forms from which they arise has been brought to reduced form.

\UnitStart{F93}{1}{1897. Representation of Finite Groups}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1897, pp.~994–1015}
\NFolio{F93}{994}\ChapTitle{On the Representation of Finite Groups by Linear Substitutions}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
In my paper \emph{\Go{en-F92}{Über die Primfactoren der Gruppendeterminante}} (Sitzungsberichte 1896; cited in what follows as \emph{Pr.}) I assigned to every finite group \(\mathfrak{H}\) of order \(h\) a matrix of degree \(h\) whose elements depend on \(h\) variables. Its importance rests on the connection in which the matrix itself and the prime factors of its determinant stand with the linear substitutions by which the group \(\mathfrak{H}\) and the groups isomorphic to it can be represented. From every such representation one can derive a matrix belonging to the group \(\mathfrak{H}\), whose determinant is contained in a power of the group determinant (\Go{en-F93-s2}{§ 2}). If the determinant is indecomposable, and so equal to a prime factor of the group determinant, I call the representation a primitive one. Conversely, to every prime factor of the group determinant, of the \(f^{\mathrm{th}}\) degree, there corresponds one, and, apart from the choice of the variables, only one primitive representation of the group by substitutions of \(f\) variables (\Go{en-F93-s4}{§ 4}).

The group matrix can be transformed into a similar matrix that decomposes into submatrices. If one uses only the \(k\) group characters for this, one can decompose it into \(k\) matrices, each of which has as its determinant the \(f^{\mathrm{th}}\) power of a prime function \(\Phi\) of the \(f^{\mathrm{th}}\) degree (\Go{en-F93-s3}{§ 3}). But if one uses higher irrationalities, one can decompose it into \(\sum f\) matrices, each of which has a prime function \(\Phi\) itself as its determinant (\Go{en-F93-s5}{§ 5}). With the help of some remarkable theorems on determinants of the \(n^{\mathrm{th}}\) order whose elements are \(n^2\) independent variables (\Go{en-F93-s7}{§ 7}), I then show that the transformation can be arranged in such a way that each set of \(f\) submatrices whose determinants are equal to the same prime factor \(\Phi\) of the \(f^{\mathrm{th}}\) degree are identically equal to one another. Then the elements of all the submatrices together are \(\sum f^2 = h\) variables independent of one another. From such a submatrix with determinant \(\Phi\) there arise \(h\) linear substitutions that form a group isomorphic to \(\mathfrak{H}\). The isomorphism \NFolio{F93}{995}can also be a merohedric one. This depends on a special relation in which the character \(\chi\) of the group \(\mathfrak{H}\) that corresponds to the prime function \(\Phi\) can stand to an invariant subgroup of \(\mathfrak{H}\) (\Go{en-F93-s1}{§ 1}). The primitive representations of a group by linear substitutions throw a new light on the meaning of the relations from which the characters of the group, and with them the coefficients of the prime factors of the group determinant, are calculated (\Go{en-F93-s6}{§ 6}). I communicated the most important results of this paper in April of this year to \textsc{Dedekind}, to whom I owe the stimulus for these investigations.

\Head{\SecMark{F93-s1}{§ 1}§ 1.}
Among the characters of a group \(\mathfrak{H}\) the principal character, whose values are all equal to \(1\), has a privileged place. If \(\mathfrak{H}\) is composite, and \(\mathfrak{G}\) is an invariant subgroup of \(\mathfrak{H}\), then there are also certain characters of \(\mathfrak{H}\) that show a special behavior in relation to \(\mathfrak{G}\). For such a character has the same value for any two elements of \(\mathfrak{H}\) that are equivalent mod. \(\mathfrak{G}\). I therefore say that it \emph{belongs} to the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\), on the strength of the theorem:

\emph{If \(\mathfrak{G}\) is an invariant subgroup of the group \(\mathfrak{H}\), then every character of \(\frac{\mathfrak{H}}{\mathfrak{G}}\) is also a character of \(\mathfrak{H}\).}

This is to be understood as follows: If \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) form a complete residue system of \(\mathfrak{H} \pmod{\mathfrak{G}}\), then
\[\mathfrak{H} = A\mathfrak{G} + B\mathfrak{G} + C\mathfrak{G} + \cdots.\]
The complexes \(A\mathfrak{G} = \mathfrak{G} A,\penalty300  B\mathfrak{G} = \mathfrak{G} B,\penalty300  \cdots\) can then be taken as the elements of the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\). Let \(\psi\) be a character of this group, and \(\psi(A\mathfrak{G})\) its value for the element \(A\mathfrak{G}\). Every element \(R\) of the group \(\mathfrak{H}\) belongs to one and only one of these complexes. For all elements \(R\) of the complex \(A\mathfrak{G}\) let \(\chi(R) = \psi(A\mathfrak{G})\). The \(h\) quantities \(\chi(R)\) defined in this way form a character of \(\mathfrak{H}\). Conversely, let \(\chi(R)\) be a character of \(\mathfrak{H}\) that has the same value for any two elements of \(\mathfrak{H}\) that are equivalent mod. \(\mathfrak{G}\). If one then sets \(\psi(A\mathfrak{G}) = \chi(R)\) for every element \(R\) of \(\mathfrak{H}\) that is equivalent to \(A \pmod{\mathfrak{G}}\), and so belongs to the complex \(A\mathfrak{G}\), then \(\psi\) is a character of \(\frac{\mathfrak{H}}{\mathfrak{G}}\). The two corresponding characters have the same degree
\[f = \chi(E) = \psi(\mathfrak{G}).\]
If the character \(\chi\) belongs to the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\), then it also belongs to \(\frac{\mathfrak{H}}{\mathfrak{G}'}\), where \(\mathfrak{G}'\) is an invariant subgroup of \(\mathfrak{H}\) contained in \(\mathfrak{G}\).

\NFolio{F93}{996}For the following conditions are necessary and sufficient for \(h\) quantities \(\chi(R)\) to form a character of \(\mathfrak{H}\):\FA{q-F93-1-1}
\[\chi(E) = f\tag{1.}\]
is a positive (whole) number. For any two elements \(A\) and \(B\) of \(\mathfrak{H}\)\FA{q-F93-1-2}
\[\chi(AB) = \chi(BA)\tag{2.}\]
and\FA{q-F93-1-3}
\[h\chi(A)\chi(B) = f\sum\limits_{R} \chi(AR^{-1}BR). \tag{3.}\]

Finally,\FA{q-F93-1-4}
\[h = \sum\limits_{R} \chi(R)\chi(R^{-1}). \tag{4.}\]
For by the second condition \(\chi(R)\) has the same value for all elements of a class of conjugate elements, say the value \(\chi_\varrho\) for the elements of the \(\varrho^{\mathrm{th}}\) class \((\varrho = 0,\penalty300  1,\penalty300  \cdots k-1)\). Equations \Go{en-q-F93-1-3}{(3.)} and \Go{en-q-F93-1-4}{(4.)} are therefore identical with (cf. \emph{Pr.} \Go{en-F92-s7}{§ 7})\FA{q-F93-1-3b}
\[h_\alpha h_\beta \chi_\alpha \chi_\beta = f\sum\limits_{\gamma} h_{\alpha\beta\gamma'} \chi_\gamma, \tag{3.}\]
\[\FA{q-F93-1-4b}\mathopen{}h = \sum\limits_{\varrho} h_\varrho \chi_\varrho \chi_{\varrho'}. \tag{4.}\]

Every solution of equations \Go{en-q-F93-1-3b}{(3.)} gives the ratios of the values of a character \(\chi\). Equation \Go{en-q-F93-1-4b}{(4.)} then supplies the square of the factor of proportionality, which was still left undetermined, and finally equation \Go{en-q-F93-1-1}{(1.)} supplies its sign.

Now \(\chi(E) = \psi(\mathfrak{G}) = f\). Further, \(A\mathfrak{G} B\mathfrak{G} = AB\mathfrak{G}\). So if \(R\) is an element of the complex \(A\mathfrak{G}\), and \(S\) an element of \(B\mathfrak{G}\), then \(RS\) is an element of \(AB\mathfrak{G}\). Therefore \(\chi(RS) = \psi(AB\mathfrak{G}) = \psi(A\mathfrak{G} B\mathfrak{G})\) and \(\chi(SR) = \psi(B\mathfrak{G} A\mathfrak{G})\), and hence, because \(\psi\) has the property \Go{en-q-F93-1-2}{(2.)}, \(\chi(RS) = \chi(SR)\). Further,
\[\frac{h}{g}\psi(A\mathfrak{G})\psi(B\mathfrak{G}) = f\sum\limits_{S} \psi(AS^{-1}BS\mathfrak{G}),\]
where \(S\) runs through a complete residue system of \(\mathfrak{H} \pmod{\mathfrak{G}}\). Now \(AS^{-1}BS\mathfrak{G} = A\mathfrak{G} S^{-1}BS\mathfrak{G}\), and this therefore remains unchanged when \(S\) is replaced by \(SG\), where \(G\) is any element of \(\mathfrak{G}\). Therefore we also have
\[h\psi(A\mathfrak{G})\psi(B\mathfrak{G}) = f\sum\limits_{R} \psi(AR^{-1}BR\mathfrak{G}),\]
where \(R\) runs through all elements of \(\mathfrak{H}\), and so also
\[h\chi(A)\chi(B) = f\sum\limits_{R} \chi(AR^{-1}BR).\]
In the same way, from the relation
\[\frac{h}{g} = \sum\limits_{S} \psi(S\mathfrak{G})\psi(S^{-1}\mathfrak{G})\]
\NFolio{F93}{997}there follows the equation
\[h = \sum\limits_{R} \chi(R)\chi(R^{-1}).\]
Therefore \(\chi(R)\) is a character of \(\mathfrak{H}\).

Conversely, let \(\chi(R)\) be a character of \(\mathfrak{H}\), and let \(\chi(R) = \chi(S)\) always hold when \(R \sim S \pmod{\mathfrak{G}}\). Then one sees in the same way that \(\psi(R\mathfrak{G}) = \chi(R)\) is a character of \(\frac{\mathfrak{H}}{\mathfrak{G}}\).

The principal character belongs to the group \(\frac{\mathfrak{H}}{\mathfrak{H}}\), the characters of the first degree to the commutative group \(\frac{\mathfrak{H}}{\mathfrak{G}}\), if \(\mathfrak{G}\) is the commutator group of \(\mathfrak{H}\).

If \(G\) runs through the elements of the group \(\mathfrak{G}\), let\FA{q-F93-1-5}
\[\sum\limits_{G} x_{RG} = y_{R\mathfrak{G}}. \tag{5.}\]
Then under the above hypotheses (cf. \emph{Pr.} \Go{en-F92-s8}{§ 8})
\[\frac{h}{f}\xi_A = \sum\limits_{R} \chi(R) x_{RA} = \sum\limits_{S} \psi(S\mathfrak{G}) y_{SA\mathfrak{G}} = \frac{h : g}{f} \eta_{A\mathfrak{G}}.\]

The rank of the matrix \((\xi_{PQ^{-1}})\) is equal to \(f^2\). If \(\Phi(x)\) is the prime factor of the group determinant \(\Theta(x)\) of \(\mathfrak{H}\) that corresponds to the character \(\chi\), then every minor of order \(f^2\) of that matrix is equal to \(\Phi(x)^f\) up to a constant factor. If \(\Psi(y)\) is the prime factor of the group determinant \(\Eta(y)\) of \(\frac{\mathfrak{H}}{\mathfrak{G}}\) that corresponds to the character \(\psi\), then every minor of order \(f^2\) of the matrix \(\eta_{PQ^{-1}\mathfrak{G}}\) is equal to \(\Psi(y)^f\). Now \(g\xi_A = \eta_{A\mathfrak{G}}\), and hence, under the hypothesis \Go{en-q-F93-1-5}{(5.)}, \(\Phi(x) = \Psi(y)\). Since \(\Theta(x)\) and \(\Eta(y)\) contain the factors \(\Phi(x)\) and \(\Psi(y)\) exactly to the \(f^{\mathrm{th}}\) power, \(\Theta(x)\) is divisible by \(\Eta(y)\), and the quotient is relatively prime to \(\Eta(y)\) (cf. \emph{Pr.} \Go{en-F92-s2}{§ 2}).

\Head{\SecMark{F93-s2}{§ 2}§ 2.}
A finite number of linear substitutions
\[\begin{array}{lll} (A) & x_\alpha = a_{\alpha 1}y_1 + a_{\alpha 2}y_2 + \cdots + a_{\alpha n}y_n, & (\alpha = 1, 2, \cdots n) \\ (B) & x_\alpha = b_{\alpha 1}y_1 + b_{\alpha 2}y_2 + \cdots + b_{\alpha n}y_n, & \\ & \ldots, &\end{array}\]
whose determinants are different from zero form a group \(\mathfrak{H}'\) if the substitution \((C) = (A)(B)\) composed of any two of them, \((A)\) and \((B)\), is likewise contained among them. The coefficients of \((C)\) are
\[c_{\alpha\beta} = a_{\alpha 1}b_{1\beta} + a_{\alpha 2}b_{2\beta} + \cdots + a_{\alpha n}b_{n\beta}.\]
\NFolio{F93}{998}One can also, following the example of \textsc{Gauss}, disregard the notation for the variables altogether and understand by \((A),\penalty300  (B),\penalty300  (C),\penalty300  \cdots\) the matrices of the \(n^{\mathrm{th}}\) degree that are formed by the systems of coefficients \(a_{\alpha\beta},\penalty300  b_{\alpha\beta},\penalty300  c_{\alpha\beta},\penalty300  \cdots\).

Let \(\mathfrak{H}\) be an abstract group, \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) its elements. Assign to the element \(A\) the matrix \((A)\), to the element \(B\) the matrix \((B)\), and so on, and let the group \(\mathfrak{H}'\) be isomorphic to the group \(\mathfrak{H}\), that is, let \((A)(B) = (AB)\). Then I say that the substitutions or the matrices \((A),\penalty300  (B),\penalty300  (C),\penalty300  \cdots\) \emph{represent} the group \(\mathfrak{H}\). The isomorphism can also be a merohedric one. Then \(\mathfrak{H}'\) is holohedrically isomorphic to a group \(\frac{\mathfrak{H}}{\mathfrak{G}}\), where \(\mathfrak{G}\) is a certain invariant subgroup of \(\mathfrak{H}\), formed by those elements of \(\mathfrak{H}\) to which the principal element \((E)\) of \(\mathfrak{H}'\) corresponds. This substitution \((E)\) corresponds to the principal element \(E\) of \(\mathfrak{H}\). Since \(E^2 = E\), we also have \((E)^2 = (E)\). Hence \((E)\) is the identical substitution, since no other substitution with nonvanishing determinant satisfies this condition.

If \((P)\) is any matrix of the \(n^{\mathrm{th}}\) degree with nonvanishing determinant, then the matrices \((P)^{-1}(A)(P),\penalty300  (P)^{-1}(B)(P),\penalty300  \cdots\) also represent the group \(\mathfrak{H}\). The corresponding substitutions arise from the original ones when every system of \(n\) variables \(x_1,\penalty300  \cdots x_n; y_1,\penalty300  \cdots y_n; \cdots\) is subjected to the substitution \((P)\). Two such \emph{representations} of \(\mathfrak{H}\) I call \emph{equivalent}. All representations that are equivalent to a given one form a \emph{class} of equivalent representations of \(\mathfrak{H}\).

To the \(h\) elements \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) of \(\mathfrak{H}\) I assign \(h\) independent variables \(x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \cdots\), and from the matrices \((A),\penalty300  (B),\penalty300  (C),\penalty300  \cdots\) I then put together the matrix
\[(A)x_A + (B)x_B + (C)x_C + \cdots = \sum (R)x_R\]
whose elements are linear functions of the independent variables. Every matrix \emph{corresponding} in this way \emph{to a representation of \(\mathfrak{H}\)} I call a \emph{matrix belonging to the group \(\mathfrak{H}\)}.

Let \(y_A,\penalty300  y_B,\penalty300  y_C,\penalty300  \cdots\) be a second system of \(h\) independent variables, and let (\emph{Pr.} \Go{en-F92-s1}{§ 1})\FA{q-F93-2-1}
\[z_T = \sum x_R y_S. \qquad (RS = T).\tag{1.}\]
Then the product of the two matrices is\FA{q-F93-2-2}
\[(\sum (R)x_R)(\sum (S)y_S) = \sum (RS)x_R y_S = \sum (T)z_T. \tag{2.}\]

Conversely, this property characterizes the matrix \(\sum (R)x_R\) as a matrix belonging to the group \(\mathfrak{H}\). Such a matrix, for example, is therefore the group matrix \((x_{PQ^{-1}})\). Now if the determinant \(|\sum (R)x_R| = F(x)\), \NFolio{F93}{999}then \(F(x)F(y) = F(z)\). By \emph{Pr.} \Go{en-F92-s1}{§ 1} it follows from this that \(F(x)\) divides a power of the group determinant
\[\Theta(x) = |x_{PQ^{-1}}| = \Phi^f \Phi'^{f'} \Phi''^{f''} \cdots\]
and so is a product of powers of the prime factors \(\Phi,\penalty300  \Phi',\penalty300  \Phi'',\penalty300  \cdots\) of \(\Theta\),\FA{q-F93-2-3}
\[|\sum (R)x_R| = \Phi^s \Phi'^{s'} \Phi''^{s''} \cdots, \tag{3.}\]
whose exponents \(s,\penalty300  s',\penalty300  s'',\penalty300  \cdots\) can also in part be zero.

If \(\Phi\) is a prime factor of \(\Theta\) of the \(f^{\mathrm{th}}\) degree, then \(\Theta\) is divisible exactly by the \(f^{\mathrm{th}}\) power of \(\Phi\). By \emph{Pr.} \Go{en-F92-s5}{§ 5} the minor of \(\Theta\) of the \((h-1)^{\mathrm{th}}\) order that is complementary to the element \(x_{PQ^{-1}}\) is equal to \(\frac{1}{h} \frac{\partial \Theta}{\partial x_{PQ^{-1}}}\). Hence the greatest common divisor of all minors of \(\Theta\) of the \((h-1)^{\mathrm{th}}\) order contains the prime factor \(\Phi\) exactly to the \((f-1)^{\mathrm{th}}\) power. By the known properties of the elementary divisors of a determinant, the greatest common divisor of all minors of \(\Theta\) of the \((h-m)^{\mathrm{th}}\) order therefore contains the factor \(\Phi\) exactly to the \((f-m)^{\mathrm{th}}\) power \((m < f)\), and the minors of \(\Theta\) of the \((h-f)^{\mathrm{th}}\) order are not all divisible by \(\Phi\). The characteristic determinant \(\Theta(x-u\varepsilon)\) of the group matrix accordingly has, as a function of \(u\), nothing but linear elementary divisors, and if one puts for \(u\) a root of the equation \(\Phi(x-u\varepsilon) = 0\), that determinant has the rank \(h-f\).

If in formula \Go{en-q-F93-2-1}{(1.)} one sets \(y_R = \frac{1}{h\Phi^{f-1}} \frac{\partial \Theta}{\partial x_{R^{-1}}}\), then \(z_R = \frac{\Theta}{\Phi^{f-1}} \varepsilon_R\), and so, because \(\sum (R)\varepsilon_R = (E)\),\FA{q-F93-2-4}
\[(\sum (R)x_R)(\sum (S)y_S) = \frac{\Theta}{\Phi^{f-1}}(E). \tag{4.}\]
Now those elementary divisors of the determinant of the latter matrix that are powers of \(\Phi\) are all equal to the first power of \(\Phi\). But by \Go{en-q-F93-2-4}{(4.)} these elementary divisors are divisible by the corresponding ones of \(|\sum (R)x_R|\) (\emph{\Go{en-F41}{Über die Elementartheiler der Determinanten}}, Theorem IX, Sitzungsberichte 1894). Hence those elementary divisors of the determinant \(|\sum x_R(R)|\) that are powers of \(\Phi\) are also all equal to the first power of \(\Phi\), and their number is equal to \(s\). If one replaces \(x_R\) by \(x_R - u\varepsilon_R\), one sees that the characteristic determinant of that matrix, \(|(\sum x_R(R)) - u(E)|\), has nothing but linear elementary divisors.

\Head{\SecMark{F93-s3}{§ 3}§ 3.}
If a matrix belonging to the group \(\mathfrak{H}\) decomposes into submatrices, then by formula \Go{en-q-F93-2-2}{(2.)} \Go{en-F93-s2}{§ 2} every single one of them is also a matrix belonging to the group. The product of the determinants of the submatrices \NFolio{F93}{1000}is equal to the determinant of the whole matrix. As I will show, one can find a matrix equivalent to the group matrix that decomposes into \(\sum f\) submatrices. Their determinants are equal to the \(\sum f\) prime factors of \(\Theta\). It is impossible to carry the decomposition of the group matrix any further. But before I go on to present this transformation, I will first carry out another, simpler one, in which the determinant of each submatrix is equal to the \(f^{\mathrm{th}}\) power of a prime factor \(\Phi\) of the \(f^{\mathrm{th}}\) degree. Hence the individual submatrices all have different determinants, any two of which are relatively prime. To carry out this decomposition it is enough to know the characters.

Let \(\Phi\) be a prime factor of \(\Theta\) of the \(f^{\mathrm{th}}\) degree, and let \(\chi\) be the corresponding character. Then the matrix \((\chi(PQ^{-1}))\) of the \(h^{\mathrm{th}}\) degree has the rank \(r = f^2\), and there is in it a principal minor of the \(r^{\mathrm{th}}\) order different from zero (\emph{Pr.} \Go{en-F92-s11}{§ 11}). Suppose that such a minor is obtained by putting for \(P\) and \(Q\) the \(r\) elements \(A_1,\penalty300  A_2,\penalty300  \cdots A_r\). Let \(\psi\) be a character different from \(\chi\), \(s\) the rank of the matrix \((\psi(PQ^{-1}))\), and suppose that in it a principal minor of the \(s^{\mathrm{th}}\) order different from zero is obtained by setting \(P\) and \(Q\) equal to \(B_1,\penalty300  B_2,\penalty300  \cdots B_s\). These \(s\) elements can also agree wholly or in part with \(A_1,\penalty300  A_2,\penalty300  \cdots A_r\). If one makes such a choice for each of the \(k\) characters of \(\mathfrak{H}\), then the sum of the \(k\) numbers is
\[r + s + \cdots = \sum r = \sum f^2 = h.\]
Now let \(M\) be the matrix of the \(h^{\mathrm{th}}\) degree whose \(h\) rows are obtained from the row
\[\chi(PA_1^{-1}), \cdots \chi(PA_r^{-1}), \psi(PB_1^{-1}), \cdots \psi(PB_s^{-1}), \cdots\]
by putting for \(P\) the \(h\) elements of \(\mathfrak{H}\). Further, let \(L'\) be the matrix whose rows arise in an analogous way from
\[\chi(A_1Q^{-1}), \cdots \chi(A_rQ^{-1}), \psi(B_1Q^{-1}), \cdots \psi(B_sQ^{-1}), \cdots.\]
Interchanging rows and columns in \(L'\), one obtains the conjugate matrix \(L\). I now form the composed matrix \(LM\). If \(\alpha\) and \(\beta\) are two of the indices \(1,\penalty300  2,\penalty300  \cdots r\), then the \(\beta^{\mathrm{th}}\) element of the \(\alpha^{\mathrm{th}}\) row in it is
\[\sum\limits_{R} \chi(A_\alpha R^{-1})\chi(RA_\beta^{-1}) = \frac{h}{f}\chi(A_\alpha A_\beta^{-1}).\]
The determinant of the \(r^{\mathrm{th}}\) order formed from these \(r^2\) elements is by hypothesis different from zero. Further, if \(\alpha\) is one of the indices \(1,\penalty300  2,\penalty300  \cdots r\) and \(\beta\) one of the indices \(1,\penalty300  2,\penalty300  \cdots s\), then the \((r+\beta)^{\mathrm{th}}\) element of the \(\alpha^{\mathrm{th}}\) row is
\[\sum\limits_{R} \chi(A_\alpha R^{-1})\psi(RB_\beta^{-1}) = 0.\]
Consequently the matrix \(LM\) decomposes into \(k\) submatrices, and its \NFolio{F93}{1001}determinant is
\[\Pi\left|\frac{h}{f}\chi(A_\alpha A_\beta^{-1})\right|,\]
and so different from zero. Hence the determinants \(|L|\) and \(|M|\) are both different from zero.

Now let \(X\) be the group matrix \((x_{PQ^{-1}})\) and \(Y = LXM\). If \(\alpha\) and \(\beta\) are two of the numbers \(1,\penalty300  2,\penalty300  \cdots r\), then the \(\beta^{\mathrm{th}}\) element of the \(\alpha^{\mathrm{th}}\) row in it is
\[\sum\limits_{R, S} \chi(A_\alpha R^{-1}) x_{RS^{-1}} \chi(SA_\beta^{-1}).\]
But because \(\chi(PQ) = \chi(QP)\), the two matrices \((x_{PQ^{-1}})\) and \((\chi(PQ^{-1}))\) commute with each other (\emph{Pr.} \Go{en-F92-s6}{§ 6}), and that sum is equal to
\[\sum\limits_{R, S} \chi(A_\alpha R^{-1})\chi(RS^{-1}) x_{SA_\beta^{-1}} = \frac{h}{f} \sum\limits_{S} \chi(A_\alpha S^{-1}) x_{SA_\beta^{-1}}.\]
If \(\alpha\) is one of the numbers \(1,\penalty300  2,\penalty300  \cdots r\), and \(\beta\) one of the numbers \(1,\penalty300  2,\penalty300  \cdots s\), then the \((r+\beta)^{\mathrm{th}}\) element of the \(\alpha^{\mathrm{th}}\) row is
\[\sum\limits_{R, S} \chi(A_\alpha R^{-1}) x_{RS^{-1}} \psi(SB_\beta^{-1}) = \sum\limits_{R, S} \chi(A_\alpha R^{-1})\psi(RS^{-1}) x_{SB_\beta^{-1}} = 0.\]
Consequently \(Y\) decomposes into \(k\) submatrices, the first of which is formed by the \(r^2\) elements
\[\frac{h}{f} \sum\limits_{R} \chi(A_\alpha R^{-1}) x_{RA_\beta^{-1}} = \sum\limits_{R} \frac{h}{f} \chi(A_\alpha A_\beta^{-1} R^{-1}) x_R.\]

In this sum \(x_E\) is multiplied by the matrix
\[N_1 = \left(\frac{h}{f} \chi(A_\alpha A_\beta^{-1})\right) \qquad (\alpha, \beta = 1, 2, \cdots r)\]
whose determinant is different from zero. In the same way let
\[N_2 = \left(\frac{h}{f'} \psi(B_\alpha B_\beta^{-1})\right) \qquad (\alpha, \beta = 1, 2, \cdots s)\]
and so on. From these matrices of degrees \(r,\penalty300  s,\penalty300  \cdots\) form the matrix
\[\left(\begin{array}{cccc} N_1 & 0 & 0 & \cdots \\ 0 & N_2 & 0 & \cdots \\ 0 & 0 & N_3 & \cdots \\ \dots & \dots & \dots & \cdots \end{array}\right) = N\]
of degree \(h\); then \(YN^{-1} = Z\) also decomposes into \(k\) submatrices, the first of which is\FA{q-F93-3-1}
\[\left(\sum\limits_{R} \frac{h}{f} \chi(A_\alpha A_\beta^{-1} R^{-1}) x_R\right) \left(\frac{h}{f} \chi(A_\alpha A_\beta^{-1})\right)^{-1}. \qquad (\alpha, \beta = 1, 2, \cdots f^2).\tag{1.}\]
In it \(x_E\) is multiplied by the principal matrix. So if in the equation \(LXMN^{-1} = Z\) one compares the matrices multiplied by \(x_E\), one obtains \(LMN^{-1} = E\), and hence
\[LXL^{-1} = Z\tag{2.}\]
\NFolio{F93}{1002}is a matrix equivalent to \(X\). Therefore \(Z\) and every submatrix of \(Z\), such as \Go{en-q-F93-3-1}{(1.)}, belongs to the group \(\mathfrak{H}\). By \emph{Pr.} \Go{en-F92-s11}{§ 11} the determinant of \Go{en-q-F93-3-1}{(1.)} is equal to \(\Psi^f\), where \(\Psi\) is the prime factor of \(\Theta\) conjugate to \(\Phi\).

If \(\mathfrak{G}\) is an invariant subgroup of \(\mathfrak{H}\), if the character \(\chi\) belongs to the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\), and if the matrix \Go{en-q-F93-3-1}{(1.)} is equal to \(\sum (R)x_R\), then \((R) = (S)\) when \(R \sim S \pmod{\mathfrak{G}}\). Therefore the matrices \((A),\penalty300  (B),\penalty300  (C),\penalty300  \cdots\) represent the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\).

The above transformation can be carried out in the same way, without any new tools, for an arbitrary matrix belonging to the group. Such a matrix too, if its determinant \Go{en-q-F93-2-3}{(3.)} \Go{en-F93-s2}{§ 2} is divisible by different prime factors of the group determinant, can be transformed, using the characters alone, into an equivalent matrix that decomposes and whose individual parts have the determinants \(\Phi^s,\penalty300  \Phi'^{s'},\penalty300  \cdots\).

\Head{\SecMark{F93-s4}{§ 4}§ 4.}
I now turn to the complete decomposition of the group matrix that was discussed at the beginning of the preceding section. Its characteristic determinant \(\Theta(x-u\varepsilon)\) has only simple elementary divisors and therefore has the rank \(h-f\) for a root \(u\) of the equation \(\Phi(x-u\varepsilon) = 0\). I now put for the variables \(x_R\) constants \(k_R\) such that the equation \(\Phi(k-u\varepsilon) = 0\) has a simple root \(\varrho\) for which none of the functions \(\Phi'(k-u\varepsilon),\penalty300  \Phi''(k-u\varepsilon),\penalty300  \cdots\) vanishes. Then the matrix \((k_{PQ^{-1}} - \varrho\varepsilon_{PQ^{-1}})\) also has the rank \(h-f\). Consequently the \(h\) linear equations\FA{q-F93-4-1}
\[\sum\limits_{Q} k_{PQ^{-1}} a_Q = \varrho a_P\tag{1.}\]
have \(f\) independent solutions \(a'_Q,\penalty300  a''_Q,\penalty300  \cdots a^{(f)}_Q\). From them every other solution can be put together by multiplying them by certain factors and then adding. If one replaces \(P\) and \(Q\) by \(PR^{-1}\) and \(QR^{-1}\), one gets
\[\sum\limits_{Q} k_{PQ^{-1}} a_{QR^{-1}} = \varrho a_{PR^{-1}},\]
and consequently, if \(x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \cdots\) are independent variables,
\[\sum\limits_{Q, R} k_{PQ^{-1}} a_{QR^{-1}} x_R = \varrho \sum\limits_{R} a_{PR^{-1}} x_R.\]
Hence \(a_Q = \sum\limits_{R} a^{(\varkappa)}_{QR^{-1}} x_R\) is also a solution of equations \Go{en-q-F93-4-1}{(1.)}. Accordingly there are factors \(x_{\varkappa 1}, \cdots x_{\varkappa f}\) such that
\[\sum\limits_{R} a^{(\varkappa)}_{QR^{-1}} x_R = \sum\limits_{\lambda} x_{\varkappa\lambda} a^{(\lambda)}_Q. \qquad (\varkappa, \lambda = 1, 2, \cdots f).\tag{2.}\]

The factors \(x_{\varkappa\lambda}\) are completely determined by these conditions and are consequently linear functions of the variables \(x_R\). \NFolio{F93}{1003}The \(f\) new solutions of equations \Go{en-q-F93-4-1}{(1.)} obtained in this way are linearly independent or not, according as the determinant \(|x_{\varkappa\lambda}|\) of the \(f^{\mathrm{th}}\) order is different from zero or not. Since \(x_{\varkappa\lambda} = e_{\varkappa\lambda}\) for \(x_R = \varepsilon_R\), that determinant cannot vanish identically.

If \(x_{\varkappa\lambda}\) goes over into \(y_{\varkappa\lambda}\) or into \(z_{\varkappa\lambda}\) when the variables \(x_R\) are replaced by other variables \(y_R\) or \(z_R\), then we also have
\[\sum\limits_{R} a^{(\varkappa)}_{QR^{-1}} y_R = \sum\limits_{\lambda} y_{\varkappa\lambda} a^{(\lambda)}_Q, \qquad \sum\limits_{R} a^{(\varkappa)}_{QR^{-1}} z_R = \sum\limits_{\lambda} z_{\varkappa\lambda} a^{(\lambda)}_Q\]
and hence
\[\sum\limits_{Q, R} a^{(\varkappa)}_{PQ^{-1}} x_{QR^{-1}} y_R = \sum\limits_{\lambda} x_{\varkappa\lambda} \sum\limits_{R} a^{(\lambda)}_{PR^{-1}} y_R = \sum\limits_{\lambda, \mu} x_{\varkappa\lambda} y_{\lambda\mu} a^{(\mu)}_P,\]
so that, under the hypothesis \Go{en-q-F93-2-1}{(1.)}, \Go{en-F93-s2}{§ 2},
\[\sum\limits_{\mu} z_{\varkappa\mu} a^{(\mu)}_P = \sum\limits_{Q} a^{(\varkappa)}_{PQ^{-1}} z_Q = \sum\limits_{\lambda, \mu} x_{\varkappa\lambda} y_{\lambda\mu} a^{(\mu)}_P\]
and hence
\[z_{\varkappa\mu} = \sum\limits_{\lambda} x_{\varkappa\lambda} y_{\lambda\mu}.\]

Therefore \((x_{\varkappa\lambda})\) is a matrix of the \(f^{\mathrm{th}}\) degree belonging to \(\mathfrak{H}\), and hence its determinant is
\[|x_{\varkappa\lambda}| = \Phi^s \Phi'^{s'} \cdots.\]

If \(\chi\) is the character that corresponds to the prime function \(\Phi\), and if one sets \(\frac{f}{h}\chi(R^{-1}) = c_R\), then by \emph{Pr.} \Go{en-F92-s8}{§ 8}
\[\Phi(c) = 1, \; \Phi'(c) = 0, \cdots, \qquad \Phi(c-u\varepsilon) = (1-u)^f, \; \Phi'(c-u\varepsilon) = (-u)^{f'}, \cdots,\]
where \(\Phi'\) is any prime function different from \(\Phi\), of degree \(f'\). If \(\varrho,\penalty300  \varrho',\penalty300  \varrho'',\penalty300  \cdots\) are the \(f\) roots of the equation \(\Phi(k-u\varepsilon) = 0\), then by \emph{Pr.} \Go{en-F92-s6}{§ 6} those of the equation \(\Phi(k-\lambda c-u\varepsilon) = 0\) are \(\varrho-\lambda,\penalty300  \varrho'-\lambda,\penalty300  \varrho''-\lambda,\penalty300  \cdots\). So if \(\lambda\) is a constant different from \(0,\penalty300  \varrho'-\varrho,\penalty300  \varrho''-\varrho,\penalty300  \cdots\), then \(\Phi(k-\lambda c-\varrho\varepsilon)\) is different from zero. Further, \(\Phi'(k-\lambda c-\varrho\varepsilon) = \Phi'(k-\varrho\varepsilon)\) is different from zero, and therefore the determinant \(\Theta(k-\lambda c-\varrho\varepsilon)\) cannot vanish.

For \(x_R = c_R\) the determinant \(|x_{\varkappa\lambda}|\) does not vanish. For otherwise the \(f\) solutions
\[\sum\limits_{Q} a^{(\varkappa)}_{PQ^{-1}} c_Q \qquad (\varkappa = 1, 2, \cdots f)\]
would not be linearly independent. So one could put together from them a solution \(\sum\limits_{Q} a_{PQ^{-1}} c_Q = 0\) in which the quantities \(a_R\) satisfy equations \Go{en-q-F93-4-1}{(1.)} and are not all zero. Since \(c_{PQ} = c_{QP}\), the matrices \(a_{PQ^{-1}}\) and \(c_{PQ^{-1}}\) commute, and hence we also have \(\sum\limits_{Q} c_{PQ^{-1}} a_Q = 0\). Therefore we would also have
\[\sum\limits_{Q} (k_{PQ^{-1}} - \lambda c_{PQ^{-1}} - \varrho\varepsilon_{PQ^{-1}}) a_Q = 0.\]
But since the determinant of these \(h\) equations is different from zero, only the values \(a_Q = 0\) can satisfy them.

\NFolio{F93}{1004}But the product \(\Phi(c)^s \Phi'(c)^{s'} \Phi''(c)^{s''} \cdots\) can be different from zero only if \(s' = s'' = \cdots = 0\). Since \(|x_{\varkappa\lambda}|\) is of degree \(f\), it follows that\FA{q-F93-4-3}
\[|x_{\varkappa\lambda}| = \Phi(x), \qquad |x_{\varkappa\lambda} - ue_{\varkappa\lambda}| = \Phi(x-u\varepsilon). \tag{3.}\]
Now I showed in \emph{Pr.} \Go{en-F92-s11}{§ 11} that \(\Phi(x)\) can be represented by \(f^2\), but not by fewer, linear combinations of the variables \(x_R\). Hence the \(f^2\) linear functions \(x_{\varkappa\lambda}\) of the \(h\) variables \(x_R\) are independent of one another.

This remarkable theorem, that there is a matrix belonging to the group \(\mathfrak{H}\) whose \(f^2\) elements are independent variables, was also found by \textsc{Molien} in his excellent paper \emph{Über Systeme höherer complexer Zahlen} \textup{[On Systems of Higher Complex Numbers]} (Math. Ann. vol. 41, p. 124), to which \textsc{Study} drew my attention a short time ago. In a further paper, \emph{Eine Bemerkung zur Theorie der homogenen Substitutionsgruppen} \textup{[A Remark on the Theory of Homogeneous Substitution Groups]}, Sitzungsberichte der Naturforscher-Gesellschaft zu Dorpat 1897, year 18, p. 259, \textsc{Molien} applied the general results found there specifically to the group determinant.

If \(X = (x_{\varkappa\lambda}) = \sum (R)x_R\), then comparing the coefficients of \(u^{f-1}\) in \Go{en-q-F93-4-3}{(3.)} gives
\[\sum\limits_{R} \chi(R)x_R = \sum\limits_{\lambda} x_{\lambda\lambda}. \tag{4.}\]
So if \((R) = (r_{\varkappa\lambda})\), then\FA{q-F93-4-5}
\[\chi(R) = \sum\limits_{\lambda} r_{\lambda\lambda}. \tag{5.}\]
Now if the group formed by the matrices \((A),\penalty300  (B),\penalty300  (C) \cdots\) is isomorphic to the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\), then \((R) = (S)\) when \(R \sim S \pmod{\mathfrak{G}}\). Therefore also \(\chi(R) = \chi(S)\). So the character \(\chi\) likewise belongs to the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\).

Let \(L = (l_{\varkappa\lambda})\) be any constant matrix of the \(f^{\mathrm{th}}\) degree with nonvanishing determinant. If for the \(f\) solutions \(a'_Q,\penalty300  a''_Q,\penalty300  \cdots\) of equations \Go{en-q-F93-4-1}{(1.)} one then chooses any \(f\) other independent solutions, one always obtains in place of \(X\) a matrix \(L^{-1}XL\) similar to \(X\), and, with a suitable choice of the \(f\) solutions, every such matrix.

But one can also choose for \(\varrho\) another root of the equation \(\Phi(k-u\varepsilon) = 0\), and further, for \(k_R\) every system of \(h\) numbers is admissible that satisfies certain inequalities. Then other quantities take the place of the quantities \(a'_Q,\penalty300  a''_Q,\penalty300  \cdots\), and instead of the matrix \(X\) one obtains a matrix \(U = (u_{\varkappa\lambda})\) whose elements \(u_{\varkappa\lambda}\) are linear functions of the variables \(x_R\). But however the arbitrary quantities are chosen, \(U\) is a matrix of the \(f^{\mathrm{th}}\) degree belonging to \(\mathfrak{H}\) whose characteristic determinant \NFolio{F93}{1005}is \(\Phi(x-u\varepsilon)\). Since \(\Phi(x)\) contains the \(h\) quantities \(x_R\) only in the \(f^2\) independent linear combinations \(x_{\varkappa\lambda}\), the \(f^2\) quantities \(u_{\varkappa\lambda}\) must be linear combinations of the variables \(x_{\varkappa\lambda}\). By a theorem that I will develop in \Go{en-F93-s7}{§ 7}, one can therefore determine a constant matrix \(L\) such that either \(U = L^{-1}XL\) or \(U = L^{-1}X'L\), where \(X'\) is the matrix conjugate to \(X\); and, if \(f > 1\), only one of these two cases is possible.

But for the matrices considered here, if \(f > 1\), it cannot be that \(U = L^{-1}X'L\). For if one replaces the variables \(x_R\) by \(y_R\) or \(z_R\), let \(X\) go over into \(Y\) or \(Z\), and \(U\) into \(V\) or \(W\). Then \(XY = Z\) and \(UV = W\). Now if \(U = L^{-1}X'L\), \(V = L^{-1}Y'L\), \(W = L^{-1}Z'L\), then also \(X'Y' = Z'\), and consequently, because \(X'Y' = (YX)'\), we have \(Z = YX = XY\). So if \(X = \sum (R)x_R\), then any two of the matrices \((A),\penalty300  (B),\penalty300  (C) \cdots\) commute with each other. The group formed by them, and the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\) holohedrically isomorphic to it, is consequently a commutative one, and the character \(\chi\) belonging to it has the degree \(f = 1\) (\emph{Pr.} \Go{en-F92-s2}{§ 2}). Accordingly \(U = L^{-1}XL\), and however one disposes of the arbitrary quantities, one can choose the \(f\) solutions \(a'_Q,\penalty300  a''_Q,\penalty300  \cdots\) so that \(U = X\).

If the character \(\chi\) belongs to the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\), then the determinant of this group has a prime function \(\Psi(y)\) of the \(f^{\mathrm{th}}\) degree that goes over into \(\Phi(x)\) by the substitution \Go{en-q-F93-1-5}{(5.)} \Go{en-F93-s1}{§ 1}. This function can be represented as the determinant of a matrix \((y_{\varkappa\lambda})\) of the \(f^{\mathrm{th}}\) degree whose elements are linear functions of the variables \(y_{R\mathfrak{G}}\), and which belongs to the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\). If one makes the substitution \Go{en-q-F93-1-5}{(5.)} \Go{en-F93-s1}{§ 1} in it, it goes over into a matrix \(X = (x_{\varkappa\lambda})\) that belongs to the group \(\mathfrak{H}\) and whose determinant is equal to \(\Phi(x)\). Since every other matrix that has the same properties is equal to \(L^{-1}XL\), this proves the converse of the theorem obtained above, namely that, if \(\chi\) belongs to the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\), then also always \((R) = (S)\) whenever \(R \sim S \pmod{\mathfrak{G}}\).

\Head{\SecMark{F93-s5}{§ 5}§ 5.}
Now let the quantities \(k_R\) be chosen so that the equation
\[\Phi(k-u\varepsilon) \; \Phi'(k-u\varepsilon) \; \Phi''(k-u\varepsilon) \cdots = 0\]
has no multiple roots. Then the determinant of the pencil of bilinear forms\FA{q-F93-5-1}
\[\sum\limits_{P, Q} (k_{PQ^{-1}} - u\varepsilon_{PQ^{-1}}) u_P v_Q\tag{1.}\]
\NFolio{F93}{1006}has nothing but linear elementary divisors. By a theorem of \textsc{Weierstrass}, the form \(\sum k_{PQ^{-1}} u_P v_Q\) can therefore be transformed, by a linear substitution with nonvanishing determinant\FA{q-F93-5-2}
\[u'_\nu = \sum\limits_{R} a^{(\nu)}_R u_R, \qquad v_R = \sum a^{(\nu)}_R v'_\nu \qquad (\nu = 1, 2, \cdots h), \tag{2.}\]
which carries \(\sum u_R v_R\) over into \(\sum u'_\nu v'_\nu\), into\FA{q-F93-5-3}
\[\varrho u'_1 v'_1 + \varrho u'_2 v'_2 + \cdots + \varrho u'_f v'_f + \varrho' u'_{f+1} v'_{f+1} + \cdots + \varrho' u'_{f+f'} v'_{f+f'} + \cdots\tag{3.}\]
if \(\varrho\) is an \(f\)-fold, \(\varrho'\) an \(f'\)-fold, \(\cdots\) root of the characteristic equation \(\Theta(k-u\varepsilon) = 0\). Then
\[\sum\limits_{P, Q} k_{PQ^{-1}} u_P a^{(\nu)}_Q v'_\nu = \varrho(\sum\limits_{P} a^{(1)}_P u_P) v'_1 + \varrho(\sum\limits_{P} a^{(2)}_P u_P) v'_2 + \cdots,\]
and hence
\[\sum\limits_{Q} k_{PQ^{-1}} a^{(\varkappa)}_Q = \varrho a^{(\varkappa)}_P \qquad (\varkappa = 1, 2, \cdots f).\]

Since the determinant \(|a^{(\nu)}_R|\) of the \(h^{\mathrm{th}}\) order is different from zero, not all determinants of the \(f^{\mathrm{th}}\) order vanish in the system of the \(fh\) quantities \(a^{(\varkappa)}_Q\), and hence these form \(f\) independent solutions of equations \Go{en-q-F93-4-1}{(1.)} \Go{en-F93-s4}{§ 4}. If one replaces them by any \(f\) other independent solutions, the substitution \Go{en-q-F93-5-2}{(2.)} keeps the double property that its determinant is different from zero and that it transforms the pencil of forms \Go{en-q-F93-5-1}{(1.)} into the normal form \Go{en-q-F93-5-3}{(3.)}. Therefore one can define the \(h^2\) quantities \(a^{(\nu)}_R\) by the linear equations \Go{en-q-F93-4-1}{(1.)} \Go{en-F93-s4}{§ 4} and by the analogous equations that correspond to the roots \(\varrho',\penalty300  \varrho'',\penalty300  \ldots\), and the essential content of the theorem of \textsc{Weierstrass} used above is that the determinant \(|a^{(\nu)}_R|\) of the \(h^{\mathrm{th}}\) order is then different from zero. Now let, as above,
\[\sum\limits_{Q} a^{(\varkappa)}_{PQ^{-1}} x_Q = \sum\limits_{\lambda} x_{\varkappa\lambda} a^{(\lambda)}_P\]
or
\[\sum\limits_{P} a^{(\varkappa)}_{P^{-1}} x_{PQ^{-1}} = \sum\limits_{\lambda} x_{\varkappa\lambda} a^{(\lambda)}_{Q^{-1}}. \qquad (\varkappa, \lambda = 1, 2, \ldots f).\]
In the same way, corresponding to the \(f'\)-fold root \(\varrho'\), let
\[\sum\limits_{P} a^{(\varkappa)}_{P^{-1}} x_{PQ^{-1}} = \sum\limits_{\lambda} x_{\varkappa\lambda} a^{(\lambda)}_{Q^{-1}}. \qquad (\varkappa, \lambda = f+1, f+2, \ldots f+f').\]
In the special case where \(\varrho'\) is a root of the same equation \(\Phi(k-u\varepsilon) = 0\) as \(\varrho\) (so that \(f' = f\)), one can, by a suitable choice of the solution of the equations analogous to \Go{en-q-F93-4-1}{(1.)} \Go{en-F93-s4}{§ 4}, bring it about that \(x_{f+\varkappa, f+\lambda} = x_{\varkappa\lambda}\).

Then the bilinear form
\[\sum\limits_{P, Q} x_{PQ^{-1}} u_P v_Q\tag{4.}\]
goes over, by the substitution
\[u_R = \sum\limits_{\nu} a^{(\nu)}_{R^{-1}} u'_\nu, \qquad v'_\nu = \sum\limits_{R} a^{(\nu)}_{R^{-1}} v_R\tag{5.}\]
\NFolio{F93}{1007}into
\[\sum\limits_{\varkappa, \lambda}{}_{1}^{f} x_{\varkappa\lambda} u'_\varkappa v'_\lambda + \sum\limits_{\varkappa, \lambda}{}_{f+1}^{f+f'} x_{\varkappa\lambda} u'_\varkappa v'_\lambda + \cdots\tag{6.}\]
which decomposes into \(f\) forms of \(f^2\) variables, \(f'\) forms of \(f'^2\) variables, and so on. By the same substitution \(\sum u_R v_R\) goes over into \(\sum u'_\nu v'_\nu\). So if \(X\) is the group matrix \((x_{PQ^{-1}})\), then there is a constant matrix \(L\) of the \(h^{\mathrm{th}}\) degree, with nonvanishing determinant, such that the equivalent matrix \(L^{-1}XL\) decomposes into \(f\) submatrices of degree \(f\), equal to one another, whose characteristic determinants are equal to \(\Phi(x-u\varepsilon)\), into \(f'\) submatrices of degree \(f'\), equal to one another, whose characteristic determinants are equal to \(\Phi'(x-u\varepsilon)\), and so on; and the \(f^2 + f'^2 + \cdots = h\) elements of these submatrices are \(h\) variables independent of one another, because \(\Theta(x)\) cannot be expressed by fewer than \(h\) linear combinations of the \(h\) variables \(x_R\).

A representation of a group by linear substitutions for which the corresponding determinant \Go{en-q-F93-2-3}{(3.)} \Go{en-F93-s2}{§ 2} is indecomposable I call a \emph{primitive representation}. Then the number of classes of primitive representations, for the group \(\mathfrak{H}\) and for the groups isomorphic to it, is equal to the number \(k\) of classes of conjugate elements into which the elements of \(\mathfrak{H}\) divide. If \(f\) is the number of variables that one of the substitutions transforms, then the \(k\) numbers \(g = f^2\) are found by solving an equation of the \(k^{\mathrm{th}}\) degree that I developed in my paper \emph{\Go{en-F91}{Über Gruppencharaktere}} (Sitzungsberichte 1896, \Go{en-F91-s4}{§ 4}, \Go{en-q-F91-4-12}{(12.)}).

To illustrate this transformation of the group matrix I choose the example that \textsc{Dedekind} found in 1886 and communicated to me in April 1896. Let
\[1. \; abc \qquad 2. \; bca \qquad 3. \; cab \qquad 4. \; acb \qquad 5. \; cba \qquad 6. \; bac\]
be the 6 permutations of 3 symbols. The substitutions that carry \(abc\) over into these 6 permutations will be denoted by the digits \(1,\penalty300  2,\penalty300  \cdots 6\) instead of by \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\). Let \(\varrho\) be a cube root of unity and
\[\begin{aligned} u &= x_1 + x_2 + x_3, & \qquad v &= x_4 + x_5 + x_6, \\ u_1 &= x_1 + \varrho x_2 + \varrho^2 x_3, & v_1 &= x_4 + \varrho x_5 + \varrho^2 x_6, \\ u_2 &= x_1 + \varrho^2 x_2 + \varrho x_3, & v_2 &= x_4 + \varrho^2 x_5 + \varrho x_6. \end{aligned}\]

Further, let \(X\), \(L\) and \(U\) be the three matrices
\[\begin{array}{cccccc} x_1 & x_3 & x_2 & x_4 & x_5 & x_6 \\ x_2 & x_1 & x_3 & x_5 & x_6 & x_4 \\ x_3 & x_2 & x_1 & x_6 & x_4 & x_5 \\ x_4 & x_5 & x_6 & x_1 & x_3 & x_2 \\ x_5 & x_6 & x_4 & x_2 & x_1 & x_3 \\ x_6 & x_4 & x_5 & x_3 & x_2 & x_1 \end{array} \qquad \begin{array}{cccccc} 1 & -1 & 1 & 0 & 0 & 1 \\ 1 & -1 & \varrho^2 & 0 & 0 & \varrho \\ 1 & -1 & \varrho & 0 & 0 & \varrho^2 \\ 1 & 1 & 0 & 1 & 1 & 0 \\ 1 & 1 & 0 & \varrho & \varrho^2 & 0 \\ 1 & 1 & 0 & \varrho^2 & \varrho & 0\end{array}\]\NFolio{F93}{1008}
\[\begin{array}{cccccc} u+v & 0 & 0 & 0 & 0 & 0 \\ 0 & u-v & 0 & 0 & 0 & 0 \\ 0 & 0 & u_1 & v_1 & 0 & 0 \\ 0 & 0 & v_2 & u_2 & 0 & 0 \\ 0 & 0 & 0 & 0 & u_1 & v_1 \\ 0 & 0 & 0 & 0 & v_2 & u_2 \end{array}.\]
Then \(X\) is the group matrix, and
\[XL = LU, \qquad L^{-1}XL = U,\]
and by forming \(L'L\) one sees that the determinant of \(L\) does not vanish.

\Head{\SecMark{F93-s6}{§ 6}§ 6.}
Formula \Go{en-q-F93-4-5}{(5.)} \Go{en-F93-s4}{§ 4} leads to a deeper insight into the meaning of the equations that I developed for calculating the characters of a group \(\mathfrak{H}\). If the determinant of the matrix belonging to the group
\[X = (x_{\varkappa\lambda}) = \sum\limits_{R} (R)x_R \qquad (\varkappa, \lambda = 1, 2, \cdots f)\]
is a prime factor \(\Phi\) of the group determinant, of the \(f^{\mathrm{th}}\) degree, then the \(f^2\) quantities \(x_{\varkappa\lambda}\) are independent variables. Therefore one can give the \(h\) variables \(x_R\) values such that \(X\) becomes equal to an arbitrary matrix of the \(f^{\mathrm{th}}\) degree.

The two similar matrices \((A)\) and \((R)^{-1}(A)(R) = (B)\) have the same characteristic function \(|(A)-u(E)| = |(B)-u(E)|\). If one compares the coefficients of \(u^{f-1}\) on both sides of this equation, one obtains, by \Go{en-q-F93-4-5}{(5.)}, \Go{en-F93-s4}{§ 4}, that \(\chi(A) = \chi(B)\). Accordingly \(\chi(R^{-1}AR) = \chi(A)\) or, what is the same thing, \(\chi(QP) = \chi(PQ)\).

If one divides the elements of \(\mathfrak{H}\) into the \(k\) classes of conjugate elements, let the \(\alpha^{\mathrm{th}}\) class consist of \(h_\alpha\) elements \((\alpha = 0,\penalty300  1,\penalty300  \cdots k-1)\). If \(R\) runs through all \(h\) elements of \(\mathfrak{H}\), and \(A\) is a definite element of the \(\alpha^{\mathrm{th}}\) class, then \(R^{-1}AR\) represents every element of the class, and each one \(\frac{h}{h_\alpha}\) times. Therefore
\[\sum\limits_{R} (R^{-1}AR) = \frac{h}{h_\alpha} \sideset{}{'}\sum\limits_{(\alpha)} (R),\]
where the sum on the right is to be taken over the \(h_\alpha\) elements of the \(\alpha^{\mathrm{th}}\) class. But now
\[(S)\sum\limits_{R} (R^{-1}AR) = \sum\limits_{R} (SR^{-1}AR) = \sum\limits_{R} (R^{-1}ARS) = (\sum\limits_{R} (R^{-1}AR))(S).\]
The third sum is obtained from the second by replacing \(R\) by \(RS\). Hence the matrix \(\sideset{}{'}\sum\limits_{(\alpha)} (R)\) commutes with \((S)\), and so also with \(\sum (S)x_S\), and accordingly with every matrix of the \(f^{\mathrm{th}}\) degree. \NFolio{F93}{1009}But only the principal matrix, multiplied by a scalar factor, has this property. Consequently
\[f \sideset{}{'}\sum\limits_{(\alpha)} (R) = (E)h_\alpha \chi_\alpha, \qquad f \sum\limits_{R} (R^{-1}AR) = (E)h\chi_\alpha. \tag{1.}\]
To determine the factor \(\chi_\alpha\), which is still unknown, form the sum of the diagonal elements on both sides. For each of the \(h_\alpha\) matrices \((R)\) similar to \((A)\) this sum is equal to \(\chi(R) = \chi(A)\), and for \((E)\) it is equal to \(f\). Hence
\[\chi_\alpha = \chi(A).\]
If one composes the matrix \((A)\) with the matrix
\[f \sideset{}{'}\sum\limits_{(\beta)} (S) = (E)h_\beta \chi_\beta,\]
one obtains
\[f \sideset{}{'}\sum\limits_{(\beta)} (AS) = (A)h_\beta \chi_\beta,\]
and, if one again forms the sum of the diagonal elements on both sides,
\[f \sideset{}{'}\sum\limits_{(\beta)} \chi(AS) = h_\beta \chi(A)\chi(B), \qquad f \sum\limits_{R} \chi(AR^{-1}BR) = h\chi(A)\chi(B). \tag{2.}\]
These are the equations that determine the ratios of the \(k\) values of each of the \(k\) characters.

But one can give these formulas yet another interpretation: Let \(e_A,\penalty300  e_B,\penalty300  e_C,\penalty300  \cdots\) be the \(h\) independent units of a system of hypercomplex numbers for which the usual rules of addition and the distributive and associative laws of multiplication are assumed, but not the commutative law. The law of multiplication\FA{q-F93-6-3}
\[e_A e_B = e_{AB} \tag{3.}\]
satisfies these conditions. Accordingly \(e_E\) takes the place of the number \(1\). If one now sets
\[\sideset{}{'}\sum\limits_{(\alpha)} e_R = \frac{h_\alpha}{f} e_\alpha, \tag{4.}\]
then the \(k\) complex numbers \(e_0,\penalty300  e_1,\penalty300  \cdots e_{k-1}\) commute with every number of the system, and so also with one another. The product of two of these commutative numbers is
\[\frac{h_\alpha h_\beta}{f^2} e_\alpha e_\beta = (\sideset{}{'}\sum\limits_{(\alpha)} e_R)(\sideset{}{'}\sum\limits_{(\beta)} e_S) = \sum\limits_{T} h_{\alpha, \beta, T} e_T,\]
where \(h_{\alpha, \beta, T}\) tells how many of the \(h_\alpha h_\beta\) products \(RS\) are equal to the definite element \(T\). By \emph{Pr.} \Go{en-F92-s7}{§ 7} this number, if \(T\) belongs to the \(\gamma^{\mathrm{th}}\) class, is equal to \(\frac{1}{h_\gamma} h_{\alpha\beta\gamma'}\), and so has the same value for conjugate elements \(T\). Hence\NFolio{F93}{1010}\FA{q-F93-6-5}
\[\frac{h_\alpha h_\beta}{f^2} e_\alpha e_\beta = \sum\limits_{\gamma}{}_{0}^{k-1} \frac{1}{f} h_{\alpha\beta\gamma'} e_\gamma. \tag{5.}\]

Accordingly the \(k\) independent numbers \(e_0,\penalty300  e_1,\penalty300  \cdots e_{k-1}\) by themselves form the basis of a system of complex numbers, for which, however, the commutative law of multiplication also holds. As I showed in \emph{\Go{en-F91}{Über Gruppencharaktere}} p. 991, it is moreover subject to the restrictions under which \textsc{Weierstrass} and \textsc{Dedekind} investigated such number systems. Accordingly there are actual numbers \(\chi_\alpha\) that, put for \(e_\alpha\), satisfy equations \Go{en-q-F93-6-5}{(5.)}:
\[h_\alpha h_\beta \chi_\alpha \chi_\beta = f \sum\limits_{\gamma} h_{\alpha\beta\gamma'} \chi_\gamma. \tag{6.}\]
One can therefore run into no contradictions if one restricts the independence that the \(h\) complex units \(e_R\) have had so far by the linear equations \(e_\alpha = \chi_\alpha e_E\) or
\[f \sideset{}{'}\sum\limits_{(\alpha)} e_R = h_\alpha \chi_\alpha e_E.\tag{7.}\]
From these, on multiplication by \(e_B\), there flow by \Go{en-q-F93-6-3}{(3.)} the further linear equations
\[f \sideset{}{'}\sum\limits_{(\alpha)} e_{BR} = h_\alpha \chi_\alpha e_B. \tag{8.}\]
As a result of these relations the number of linearly independent ones among the units \(e_R\) is reduced to \(f^2\), and these can be chosen so that the formulas for their multiplication agree with those for the composition of all matrices of the \(f^{\mathrm{th}}\) degree.

The calculation indicated here was carried out by \textsc{Dedekind} for the example, given in \Go{en-F93-s5}{§ 5}, of a group of order \(h = 6\), and for some other groups of the smallest orders, in particular for the group \(\mathfrak{Q}\) of order 8, which he called the quaternion group because the system of hypercomplex numbers derived from it agrees with the system of \textsc{Hamilton}'s quaternions. In his paper \emph{Über Gruppen, deren sämmtliche Theiler Normaltheiler sind} \textup{[On Groups All of Whose Divisors Are Normal Divisors]}, Math. Ann. vol. 48, he alludes to these relations on p. 551 with the words: “But, as I recognized as early as February 1886, there is a still deeper relation between the group \(\mathfrak{Q}\) and \textsc{Hamilton}'s quaternions.” Calculating with quaternions is, after all, completely equivalent to calculating with matrices of the second degree, if one admits ordinary complex numbers as scalar coefficients, because the two quaternary quadratic forms \(x^2 + y^2 + z^2 + t^2\) and \(xt - yz\) can be transformed into each other. Only if one restricts oneself to real coefficients can the quaternions claim a meaning of their own, the essence of which is that, apart from them and the ordinary complex numbers, there is no \NFolio{F93}{1011}number system in which a product cannot vanish without one of the factors being zero, as I first set out in my paper \emph{\Go{en-F12}{Über lineare Substitutionen und bilineare Formen}}, \textsc{Crelle}'s Journ. vol. 84, \Go{en-F12-s14}{§ 14}.

\Head{\SecMark{F93-s7}{§ 7}§ 7.}
Let the elements \(x_{\alpha\beta}\) \((\alpha,\penalty300  \beta = 1,\penalty300  2,\penalty300  \cdots n)\) of a matrix \(X\) of the \(n^{\mathrm{th}}\) degree be \(n^2\) variables independent of one another. If one interchanges the rows with the columns in \(X\), one obtains the matrix \(X'\) \emph{conjugate} to \(X\). Let the elements of the two matrices \(A\) and \(B\) be constant quantities. Let their determinants \(|A|\) and \(|B|\) be quantities different from zero, whose product is equal to \(k\). Then the two matrices \(AXB\) and \(AX'B\) have the determinant \(k|X|\), and in each of them the elements are linear functions of the \(n^2\) variables \(x_{\alpha\beta}\). Conversely, the following theorem holds:

I. \emph{If the elements of the matrix \(X\) are independent variables and those of the matrix \(Y\) are linear functions of these variables, and if the determinant of the matrix \(Y\) differs from that of the matrix \(X\) only by a constant factor different from zero, then either \(Y = AXB\) or \(Y = AX'B\), where \(A\) and \(B\) are constant matrices; and indeed, if the degree of \(X\) is greater than 1, only one of these two cases occurs, and the matrices \(A\) and \(B\) are completely determined up to a scalar factor.}

The second part of this theorem is easy to prove. For let \(Y = AXB = CXD\). If one sets \(x_{\alpha\beta} = 0\) or \(1\) in this, according as \(\alpha\) and \(\beta\) are different or equal, it follows that \(AB = CD\), and if one sets \(BD^{-1} = A^{-1}C = F\), that \(XF = FX\). Accordingly \(F\) commutes with every matrix, and hence \(F = hE\), where \(h\) is a scalar factor and \(E\) the principal matrix. Consequently \(C = hA\) and \(D = \frac{1}{h}B\). Further, if \(n > 1\), it also cannot be that \(AXB = CX'D\). For from this it follows in the same way that \(XF = FX'\), so for example for \(n = 2\)
\[\left(\begin{array}{cc} x & y \\ z & t \end{array}\right) \left(\begin{array}{cc} a & b \\ c & d \end{array}\right) = \left(\begin{array}{cc} a & b \\ c & d \end{array}\right) \left(\begin{array}{cc} x & z \\ y & t \end{array}\right).\]
If the unknowns \(a,\penalty300  b,\penalty300  c,\penalty300  d\) are to be independent of the variables \(x,\penalty300  y,\penalty300  z,\penalty300  t\), these four linear equations can be satisfied only by vanishing values of the constants.

Between the minors of the \(m^{\mathrm{th}}\) order \((0 < m < n)\) of the matrix \(X\) there is no linear relation with constant coefficients. For let \(u,\penalty300  v,\penalty300  w,\penalty300  \cdots\) be these minors, \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) constants, and let \(au + bv + cw + \cdots = 0\). If in this one sets all variables \(x_{\alpha\beta} = 0\) except the \(m^2\) that occur in \(u\), then \(v,\penalty300  w,\penalty300  \cdots\) \NFolio{F93}{1012}vanish, and hence \(a = 0\) must hold. The minors of the \((n-1)^{\mathrm{th}}\) order are the first derivatives of \(|X|\) with respect to the variables \(x_{\alpha\beta}\). Since there is no linear relation with constant coefficients between them, one cannot represent \(|X|\) as a function of fewer than \(n^2\) variables that are linear functions of the \(n^2\) variables \(x_{\alpha\beta}\). So if \(|Y| = k|X|\), then the \(n^2\) variables \(y_{\alpha\beta}\) are independent of one another. Therefore there is also no linear relation with constant coefficients between the minors of the \(m^{\mathrm{th}}\) order of the matrix \(Y\).

Let the coefficient of \(x_{\varkappa\varkappa}\) in \(y_{\alpha\beta}\) be \(c^{(\varkappa)}_{\alpha\beta}\) or, since for the time being \(\varkappa\) is an index that stays fixed, \(c_{\alpha\beta}\) for short. If \(r\) is a new variable, and one replaces \(x_{\varkappa\varkappa}\) by \(x_{\varkappa\varkappa} + r\), then \(y_{\alpha\beta}\) goes over into \(y_{\alpha\beta} + rc_{\alpha\beta}\). Therefore \(|y_{\alpha\beta} + rc_{\alpha\beta}|\) is equal to the determinant that arises from \(k|x_{\alpha\beta}|\) when \(x_{\varkappa\varkappa}\) is replaced by \(x_{\varkappa\varkappa} + r\). But this is a function of the first degree in \(r\), and consequently the coefficient of \(r^2\) vanishes in the former determinant too. This coefficient is equal to the sum of the products of each determinant of the second order of the matrix \(c_{\alpha\beta}\) and the complementary determinant of the \((n-2)^{\mathrm{th}}\) order of the matrix \(y_{\alpha\beta}\). But between the latter, if \(n > 2\), there is no linear relation with constant coefficients. Consequently the determinants of the second order of the matrix \(c_{\alpha\beta}\) must all vanish. For \(n = 2\) this is immediately evident. Therefore one can determine \(2n\) quantities \(p_\alpha\), \(q_\alpha\) such that \(c_{\alpha\beta} = p_\alpha q_\beta\).

Let \(c^{(\varkappa)}_{\alpha\beta} = p_{\alpha\varkappa} q_{\varkappa\beta}\). If one sets equal to zero the variables \(x_{\alpha\beta}\) whose indices \(\alpha\) and \(\beta\) are different, let \(X\) and \(Y\) go over into \(X_0\) and \(Y_0\). The elements of the matrix \(Y_0\) are then
\[\sum\limits_{\varkappa} c^{(\varkappa)}_{\alpha\beta} x_{\varkappa\varkappa} = \sum\limits_{\varkappa} p_{\alpha\varkappa} x_{\varkappa\varkappa} q_{\varkappa\beta}.\]
So if \(P\) is the matrix formed by the quantities \(p_{\alpha\beta}\), and \(Q\) the one formed by the quantities \(q_{\alpha\beta}\), then
\[Y_0 = PX_0Q,\]
and so, because \(|Y_0| = k|X_0| = kx_{11}x_{22} \cdots x_{nn}\), we have \(|P||Q| = k\). Accordingly \(|P|\) and \(|Q|\) are different from zero.

The elements \(z_{\alpha\beta}\) of the matrix \(Z = P^{-1}YQ^{-1}\) therefore become equal to those of \(X_0\) if one sets equal to zero the variables \(x_{\alpha\beta}\) whose indices are different; they become equal, that is, to \(x_{\alpha\alpha}\) or \(0\), according as \(\beta = \alpha\) or not. In other words, the quantities \(z_{\alpha\beta}\) \((\alpha \lessgtr \beta)\) and \(z_{\alpha\alpha} - x_{\alpha\alpha} = v_\alpha\) depend only on the variables \(x_{\alpha\beta}\) with different indices. If one expands the identical equation \(|X| = |Z|\) in powers of \(x_{11},\penalty300  x_{22},\penalty300  \cdots x_{nn}\), then comparing the coefficients of the product \(x_{22}x_{33} \cdots x_{nn}\) shows that \(v_1 = 0\). In the same way \(v_\alpha = 0\). If one then compares the terms multiplied by \(x_{33}x_{44} \cdots x_{nn}\), one finds \(x_{12}x_{21} = z_{12}z_{21}\) \NFolio{F93}{1013}and in general\FA{q-F93-7-1}
\[x_{\alpha\beta} x_{\beta\alpha} = z_{\alpha\beta} z_{\beta\alpha}. \tag{1.}\]

If, finally, one compares the coefficients of \(x_{44} x_{55} \cdots x_{nn}\), one obtains
\[\begin{vmatrix} 0 & x_{12} & x_{13} \\ x_{21} & 0 & x_{23} \\ x_{31} & x_{32} & 0 \end{vmatrix} = \begin{vmatrix} 0 & z_{12} & z_{13} \\ z_{21} & 0 & z_{23} \\ z_{31} & z_{32} & 0\end{vmatrix}\]
and likewise in general
\[x_{\beta\gamma} x_{\gamma\alpha} x_{\alpha\beta} + x_{\gamma\beta} x_{\alpha\gamma} x_{\beta\alpha} = z_{\beta\gamma} z_{\gamma\alpha} z_{\alpha\beta} + z_{\gamma\beta} z_{\alpha\gamma} z_{\beta\alpha}.\]
By \Go{en-q-F93-7-1}{(1.)} the product of the two summands on the left is also equal to that of the summands on the right. Therefore either
\[x_{\beta\gamma} x_{\gamma\alpha} x_{\alpha\beta} = z_{\beta\gamma} z_{\gamma\alpha} z_{\alpha\beta}, \qquad x_{\gamma\beta} x_{\alpha\gamma} x_{\beta\alpha} = z_{\gamma\beta} z_{\alpha\gamma} z_{\beta\alpha}\]
or
\[x_{\beta\gamma} x_{\gamma\alpha} x_{\alpha\beta} = z_{\gamma\beta} z_{\alpha\gamma} z_{\beta\alpha}, \qquad x_{\gamma\beta} x_{\alpha\gamma} x_{\beta\alpha} = z_{\beta\gamma} z_{\gamma\alpha} z_{\alpha\beta}.\]

Since the quantities \(z_{\alpha\beta}\) are linear functions of the \(n^2\) independent variables \(x_{\alpha\beta}\), by \Go{en-q-F93-7-1}{(1.)}, up to a constant factor, which we will disregard for the time being, either \(z_{\alpha\beta} = x_{\alpha\beta}\), \(z_{\beta\alpha} = x_{\beta\alpha}\) or \(z_{\alpha\beta} = x_{\beta\alpha}\), \(z_{\beta\alpha} = x_{\alpha\beta}\).

Let \(z_{12} = x_{12}\), \(z_{21} = x_{21}\). Then it cannot be that \(x_{12} x_{2\alpha} x_{\alpha 1} = z_{21} z_{\alpha 2} z_{1\alpha}\) \((\alpha > 2)\), because the right-hand side is not divisible by \(x_{12}\). Therefore \(x_{12} x_{2\alpha} x_{\alpha 1} = z_{12} z_{2\alpha} z_{\alpha 1}\), so \(z_{\alpha 1} = x_{\alpha 1}\), \(z_{2\alpha} = x_{2\alpha}\), and hence \(z_{1\alpha} = x_{1\alpha}\), \(z_{\alpha 2} = x_{\alpha 2}\). Further, we must then have \(x_{1\alpha} x_{\alpha\beta} x_{\beta 1} = z_{1\alpha} z_{\alpha\beta} z_{\beta 1}\) and consequently \(z_{\alpha\beta} = x_{\alpha\beta}\). If, on the other hand, \(z_{12} = x_{21}\), one sees in the same way that in general \(z_{\alpha\beta} = x_{\beta\alpha}\).

But these equations are exact only up to constant factors. If \(z_{\alpha 1} = \frac{k_\alpha}{k_1} x_{\alpha 1}\), then by \Go{en-q-F93-7-1}{(1.)} \(z_{1\alpha} = \frac{k_1}{k_\alpha} x_{1\alpha}\), and by the equation \(z_{1\alpha} z_{\alpha\beta} z_{\beta 1} = x_{1\alpha} x_{\alpha\beta} x_{\beta 1}\) in general \(z_{\alpha\beta} = \frac{k_\alpha}{k_\beta} x_{\alpha\beta}\). So if one sets
\[R = \left(\begin{array}{cccc} k_1 & 0 & 0 & \cdots \\ 0 & k_2 & 0 & \cdots \\ 0 & 0 & k_3 & \cdots \\ \dots & \dots & \dots & \cdots \end{array}\right),\]
then \(Z = RXR^{-1}\) and \(Y = PRXR^{-1}Q = AXB\). In the same way, in the other case \(z_{\alpha\beta} = \frac{k_\alpha}{k_\beta} x_{\beta\alpha}\), \(Y = PRX'R^{-1}Q = AX'B\).

II. \emph{If the hypotheses of Theorem} I \emph{are satisfied, and if the characteristic functions of the matrices \(X\) and \(Y\) are also equal to each other, then either \(Y = AXA^{-1}\) or \(Y = AX'A^{-1}\).}

Let \(e_{\alpha\beta} = 1\) or \(0\), according as \(\alpha = \beta\) or not. Then \(|X-rE| = |Y-rE|\) are the characteristic functions of \(X\) and \(Y\). If \NFolio{F93}{1014}one sets \(x_{\alpha\beta} = e_{\alpha\beta}\), suppose that this makes \(y_{\alpha\beta} = c_{\alpha\beta}\). If one then replaces every \(x_{\alpha\beta}\) in the equation \(|Y| = |X|\) by \(x_{\alpha\beta} - re_{\alpha\beta}\), one obtains
\[|Y-rC| = |X-rE| = |Y-rE|.\]

If one compares the coefficients of the first powers of \(r\) on both sides, one finds
\[\sum c_{\alpha\beta} Y_{\alpha\beta} = \sum e_{\alpha\beta} Y_{\alpha\beta},\]
where \(Y_{\alpha\beta}\) is the minor of \(Y\) of the \((n-1)^{\mathrm{th}}\) order that is complementary to the element \(y_{\alpha\beta}\). Since there is no linear relation between these minors, \(c_{\alpha\beta} = e_{\alpha\beta}\). Now by Theorem I one can determine the matrices \(A\) and \(B\) so that \(Y = AXB\) or \(Y = AX'B\). If one sets \(X = E\) here, then, as was just shown, also \(Y = E\), and hence \(AB = E\), so \(B = A^{-1}\).

The theorems developed here remain valid if the variability of the \(n^2\) variables \(x_{\alpha\beta}\) is restricted by the relations \(x_{\beta\alpha} = x_{\alpha\beta}\):

III. \emph{If in a symmetric matrix \(X\) the elements \(x_{\alpha\beta}\) \((\beta \geq \alpha)\) are independent variables, and if the elements of the symmetric matrix \(Y\) are linear functions of these variables, and if the determinant \(|Y|\) differs from \(|X|\) only by a constant factor different from zero, then \(Y = AXA'\), where \(A\) is a constant matrix that is completely determined up to its sign. If in addition the characteristic functions of \(X\) and \(Y\) are equal to each other, then \(A\) is an orthogonal matrix.}

First, if \(AXA' = BXB'\), then setting \(X = E\) gives \(AA' = BB'\). If one sets \(A^{-1}B = A'B'^{-1} = F\), then \(XF = FX\) and \(FF' = E\). If one sets equal to zero the variables \(x_{\alpha\beta}\) whose indices are different, then \(x_{\alpha\alpha} f_{\alpha\beta} = f_{\alpha\beta} x_{\beta\beta}\), so \(f_{\alpha\beta} = 0\) when \(\alpha\) is different from \(\beta\). From \(FF' = E\) it then follows that \(f_{\alpha\alpha} = \pm 1\). The general equation \(XF = FX\) therefore gives \(x_{\alpha\beta} f_{\beta\beta} = f_{\alpha\alpha} x_{\alpha\beta}\). Hence \(F = \pm E\), and \(B = \pm A\), and consequently \(A\) is completely determined up to its sign.

Between the first derivatives of \(|X|\) with respect to the variables \(x_{\alpha\beta}\) \((\beta \geq \alpha)\) there is no relation, because conversely the elements \(x_{\alpha\beta}\) can be represented as functions of these derivatives. Between the minors of the \(m^{\mathrm{th}}\) order \(u,\penalty300  v,\penalty300  w,\penalty300  \cdots\) there are, it is true, linear relations (\textsc{Kronecker}, \emph{Über die Subdeterminante symmetrischer Systeme} \textup{[On the Subdeterminants of Symmetric Systems]}, Sitzungsberichte 1882). If \(au + bv + cw + \cdots = 0\) is one of these, and if \(u\) is a principal minor, then \(a = 0\) must hold. For if one sets all variables \(x_{\alpha\beta} = 0\) except those that occur in \(u\), then \(v = w = \cdots = 0\).

Now if \(c^{(\varkappa)}_{\alpha\beta}\) is the coefficient of \(x_{\varkappa\varkappa}\) in \(y_{\alpha\beta}\), it follows from this in the same way as above that in the symmetric matrix \(c^{(\varkappa)}_{\alpha\beta}\) all principal minors of the second and third order vanish. \NFolio{F93}{1015}As I showed in my paper \emph{\Go{en-F42}{Über das Trägheitsgesetz der quadratischen Formen}}, \Go{en-F42-s2}{§ 2}, Theorem 2 (Sitzungsberichte 1894), all minors of the second order consequently vanish, and hence \(c^{(\varkappa)}_{\alpha\beta} = p_{\alpha\varkappa} p_{\beta\varkappa}\). Now the same conclusions follow as above. Only, because \(z^2_{\alpha\beta} = x^2_{\alpha\beta}\), one can set the quantities \(k_\alpha = \pm 1\). Then \(R^{-1} = R = R'\) and \(Y = PRXR'P' = AXA'\).

If the characteristic functions of \(X\) and \(Y\) are equal to each other, one shows, as above, that for \(X = E\) also \(Y = E\), and consequently \(AA' = E\), so \(A\) is an orthogonal matrix.

\UnitStart{F94}{1}{1898. Characters of a Group and of Its Subgroups}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1898, pp.~501–515}
\NFolio{F94}{501}\ChapTitle{On Relations between the Characters of a Group and Those of Its Subgroups}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
In my paper \emph{\Go{en-F91}{Über Gruppencharaktere}} (Sitzungsberichte 1896) I developed a general method for computing the characters of a finite group of known constitution, and I showed on a series of simple examples that it can be used in practice. But since its application to more complicated groups involves considerable difficulties, I have looked for other ways of finding the characters of a group and, with them, its primitive representations by linear substitutions, and I have found two quite different methods which in special cases can lead to this goal more easily than that general method.

The first, which I want to set out here, rests on considering the groups \(\mathfrak{G}\) contained in the given group \(\mathfrak{H}\) and on the relations that hold between the characters of \(\mathfrak{G}\) and \(\mathfrak{H}\). These relations can be reached in two different ways. The one (\Go{en-F94-s1}{§ 1}) leads from the prime factors of the determinant of the group \(\mathfrak{H}\) to those of the determinant of the group \(\mathfrak{G}\), the other (\Go{en-F94-s3}{§ 3}) conversely from the latter to the former. These considerations lead to especially simple results in the case where \(\mathfrak{G}\) is an invariant subgroup of \(\mathfrak{H}\) (\Go{en-F94-s2}{§§ 2}, 4). The formulas found are closely related to the decomposition of the group \(\mathfrak{H}\) into complexes of elements that are equivalent with respect to a double modulus formed from two groups \(\mathfrak{G}\) and \(\mathfrak{G}'\) contained in \(\mathfrak{H}\). The study of the special case where \(\mathfrak{G}' = \mathfrak{G}\) leads directly to the determination of a character of every doubly transitive group of permutations (\Go{en-F94-s5}{§ 5}).

A second method of computing the characters of a group follows from the theory of the composition of characters, which I will develop on another occasion.

\NFolio{F94}{502}\Head{\SecMark{F94-s1}{§ 1}§ 1.}
Let \(\mathfrak{H}\) be a group of order \(h\), and let
\[\Theta = \prod\limits_{\lambda} \Phi_\lambda^{f_\lambda} \qquad (\lambda = 0, 1, \cdots l-1)\]
be its group determinant, decomposed into prime factors. Let \(\mathfrak{G}\) be a group of order \(g = \frac{h}{n}\) contained in \(\mathfrak{H}\), and let
\[\Eta = \prod\limits_{\varkappa} \Psi_\varkappa^{e_\varkappa} \qquad (\varkappa = 0, 1, \cdots k-1)\]
be its group determinant. If in \(\Theta\) we set all variables \(x_R = 0\) except those whose indices are the elements of \(\mathfrak{G}\), then (\emph{Gruppencharaktere} \Go{en-F91-s7}{§ 7})\FA{q-F94-1-1}
\[\Theta = \Eta^n, \tag{1.}\]
and consequently every prime factor \(\Phi_\lambda\) of \(\Theta\) also becomes a product of prime factors of \(\Eta\),\FA{q-F94-1-2}
\[\Phi_\lambda = \prod\limits_{\varkappa} \Psi_\varkappa^{r_{\varkappa\lambda}}. \tag{2.}\]
Here \(r_{\varkappa\lambda} = 0\) is to be set if \(\Psi_\varkappa\) does not divide \(\Phi_\lambda\). If in this equation we replace \(x_E\) by \(x_E + u\), then comparing the coefficients of \(u^{f_\lambda - 1}\) gives\FA{q-F94-1-3}
\[\sum\limits_{\varkappa} r_{\varkappa\lambda} \psi^{(\varkappa)}(P) = \chi^{(\lambda)}(P), \tag{3.}\]
where \(\psi^{(\varkappa)}\) is the character of \(\Psi_\varkappa\) and \(\chi^{(\lambda)}\) that of \(\Phi_\lambda\), and where \(P\) denotes an element of \(\mathfrak{G}\). With the help of the equations
\[\sum\limits_{P} \psi^{(\varkappa)}(P^{-1})\psi^{(\varkappa)}(P) = g, \qquad \sum\limits_{P} \psi^{(\varkappa)}(P^{-1})\psi^{(\lambda)}(P) = 0\]
it follows that\FA{q-F94-1-4}
\[\sum\limits_{P} \psi^{(\varkappa)}(P^{-1})\chi^{(\lambda)}(P) = gr_{\varkappa\lambda}. \tag{4.}\]
Hence if \(R\) is an element of \(\mathfrak{H}\), then
\[g \sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = \sum\limits_{P} \psi^{(\varkappa)}(P) \left(\sum\limits_{\lambda} \chi^{(\lambda)}(P^{-1})\chi^{(\lambda)}(R)\right).\]

But by \emph{Gruppencharaktere} \Go{en-F91-s3}{§ 3}, \Go{en-q-F91-3-4}{(4.)},
\[\sum\limits_{\lambda} \chi^{(\lambda)}(P^{-1})\chi^{(\lambda)}(R) = 0\]
except when \(P\) is conjugate to \(R\) (with respect to \(\mathfrak{H}\)). In that case, however, the sum is equal to \(\frac{h}{h_R} = \frac{h}{h_\varrho}\), if \(R\) and \(P\) are elements of the \(\varrho^{\mathrm{th}}\) class of \(\mathfrak{H}\). Consequently\FA{q-F94-1-5}
\[\sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = \frac{h}{gh_\varrho} \sum\limits_{(\varrho)} \psi^{(\varkappa)}(P), \tag{5.}\]
\NFolio{F94}{503}where \(P\) runs through the elements of the \(\varrho^{\mathrm{th}}\) class that are contained in \(\mathfrak{G}\). If we set \(\psi(R) = 0\) when \(R\) is not contained in \(\mathfrak{G}\), then we can also take for \(P\) all elements of \(\mathfrak{H}\) conjugate to \(R\). With this convention, however, one must pay particular attention to the fact that equation \Go{en-q-F94-1-3}{(3.)} holds only for the elements \(P\) that belong to the group \(\mathfrak{G}\).

When the \(k\) characters \(\psi^{(\varkappa)}\) of a subgroup \(\mathfrak{G}\) are known, the new property of the \(l\) characters \(\chi^{(\lambda)}\), which equations \Go{en-q-F94-1-3}{(3.)}, \Go{en-q-F94-1-4}{(4.)} and \Go{en-q-F94-1-5}{(5.)} express in three different but equivalent forms, is that
\[\frac{1}{g} \sum\limits_{P} \psi(P^{-1})\chi(P) = r\tag{4\textsuperscript{a}.}\]
is a positive integer.

For a given value of \(\lambda\) the \(k\) numbers \(r_{\varkappa\lambda}\) are not all zero, nor are the \(l\) numbers \(r_{\varkappa\lambda}\) for a given value of \(\varkappa\). This follows from equation \Go{en-q-F94-1-2}{(2.)} in conjunction with the relation \Go{en-q-F94-1-1}{(1.)}.

If \((0)\) is the principal class, then setting \(P = R = E\) in \Go{en-q-F94-1-3}{(3.)} and \Go{en-q-F94-1-5}{(5.)} gives the equations\FA{q-F94-1-6}
\[\sum\limits_{\varkappa} r_{\varkappa\lambda} e_\varkappa = f_\lambda, \qquad \sum\limits_{\lambda} r_{\varkappa\lambda} f_\lambda = \frac{h}{g} e_\varkappa, \tag{6.}\]
which also follow immediately from \Go{en-q-F94-1-2}{(2.)} and \Go{en-q-F94-1-1}{(1.)}. Hence\FA{q-F94-1-7}
\[e_\varkappa r_{\varkappa\lambda} \leq f_\lambda, \qquad r_{\varkappa\lambda} \leq f_\lambda. \tag{7.}\]

If we choose the index \(0\) for the principal character, then
\[r_{00} = 1, \qquad r_{\varkappa 0} = 0, \qquad (\varkappa > 0)\tag{8.}\]
and, if we set \(r_{0\lambda} = r_\lambda\),\FA{q-F94-1-9}
\[\sum\limits_{\varrho} g_\varrho \chi^{(\lambda)}_\varrho = gr_\lambda, \qquad \sum\limits_{\lambda} r_\lambda \chi^{(\lambda)}_\varrho = \frac{hg_\varrho}{gh_\varrho}, \tag{9.}\]
where \(g_\varrho\) denotes the number of elements in the \(\varrho^{\mathrm{th}}\) class of \(\mathfrak{H}\) that belong to the group \(\mathfrak{G}\).

Since the values of the characters are algebraic integers, the last formula shows that \(hg_\varrho\) is divisible by \(gh_\varrho\). This theorem is easy to prove directly: If \(H\) runs through the \(h\) elements of \(\mathfrak{H}\), and \(R\) is a given element of the \(\varrho^{\mathrm{th}}\) class, then the \(h\) elements \(H^{-1}RH\) are the \(h_\varrho\) different elements of the \(\varrho^{\mathrm{th}}\) class, each counted \(\frac{h}{h_\varrho}\) times. In \(\mathfrak{H}\) there are therefore \(g_\varrho \frac{h}{h_\varrho}\) different elements \(H\) such that \(H^{-1}RH\) is contained in \(\mathfrak{G}\). Let \(\mathfrak{R}\) be the complex of these elements \(H\). If \(A^{-1}RA\) is contained in \(\mathfrak{G}\), and \(G\) is an element of \(\mathfrak{G}\), then
\[G^{-1}(A^{-1}RA)G = (AG)^{-1}R(AG)\]
\NFolio{F94}{504}is also contained in \(\mathfrak{G}\). So if \(A\) is an element of \(\mathfrak{R}\), then all elements of the complex \(A\mathfrak{G}\) belong to the complex \(\mathfrak{R}\) as well. Consequently \(\mathfrak{R}\) breaks up into a number of complexes \(A\mathfrak{G} + B\mathfrak{G} + C\mathfrak{G} + \cdots\), any two of which are relatively prime. Hence the order \(\frac{hg_\varrho}{h_\varrho}\) of \(\mathfrak{R}\) is divisible by \(g\). The number \(\frac{hg_\varrho}{gh_\varrho}\) tells how many of the \(n\) complexes\FA{q-F94-1-10}
\[A_0\mathfrak{G} + A_1\mathfrak{G} + \cdots + A_{n-1}\mathfrak{G} = \mathfrak{H}\tag{10.}\]
satisfy the condition \(A_\nu\mathfrak{G} = RA_\nu\mathfrak{G}\).

By formula \Go{en-q-F94-1-3}{(3.)},
\[\sum\limits_{P} \chi^{(\lambda)}(P^{-1})\chi^{(\mu)}(P) = \sum\limits_{\alpha, \beta} r_{\alpha\lambda} r_{\beta\mu} \left(\sum\limits_{P} \psi^{(\alpha)}(P^{-1})\psi^{(\beta)}(P)\right)\]
and hence\FA{q-F94-1-11}
\[\sum\limits_{P} \chi^{(\lambda)}(P^{-1})\chi^{(\mu)}(P) = g \sum\limits_{\varkappa} r_{\varkappa\lambda} r_{\varkappa\mu}, \tag{11.}\]
where \(P\) runs only through the elements of \(\mathfrak{G}\), or
\[\sum\limits_{\varrho} g_\varrho \chi^{(\lambda)}_\varrho \chi^{(\mu)}_{\varrho'} = g \sum\limits_{\varkappa} r_{\varkappa\lambda} r_{\varkappa\mu}. \tag{12.}\]
But if \(R\) runs through all elements of \(\mathfrak{H}\), then
\[\sum\limits_{R} \chi^{(\lambda)}(R^{-1})\chi^{(\lambda)}(R) = h.\]
Since \(\chi(R)\) and \(\chi(R^{-1})\) are complex conjugate quantities, their product is a real positive quantity. Hence
\[\sum\limits_{\varkappa} r^2_{\varkappa\lambda} \leq \frac{h}{g}. \tag{13.}\]

If, however, we set \(\mu = \lambda\) in \Go{en-q-F94-1-11}{(11.)} and then sum over \(\lambda\), we get
\[\sum\limits_{\varkappa, \lambda} r^2_{\varkappa\lambda} = \sum\limits_{\lambda} \frac{hg_\lambda}{gh_\lambda}, \tag{14.}\]
where on the right the sum is to be taken over the \(l\) classes of \(\mathfrak{H}\). Multiplied by \(g\), this number is equal to the number of solutions of the equation \(QR = RQ\), if \(Q\) runs through the \(g\) elements of \(\mathfrak{G}\), and \(R\) through the \(h\) elements of \(\mathfrak{H}\).

If \(\mathfrak{G}\) and \(\mathfrak{G}'\) are two subgroups of \(\mathfrak{H}\), let the numbers that were denoted by \(g,\penalty300  g_\varrho,\penalty300  r_{\varkappa\lambda}\) for the group \(\mathfrak{G}\) be denoted by \(g',\penalty300  g'_\varrho,\penalty300  r'_{\varkappa\lambda}\) for the group \(\mathfrak{G}'\). Then by \Go{en-q-F94-1-9}{(9.)}
\[gg' \sum\limits_{\lambda} r_\lambda r'_\lambda = \sum\limits_{\varrho, \sigma} g_\varrho g'_\sigma \left(\sum\limits_{\lambda} \chi^{(\lambda)}_\varrho \chi^{(\lambda)}_\sigma\right).\]
The last sum, taken over \(\lambda\), is zero except when \((\sigma) = (\varrho')\), and then it is equal to \(\frac{h}{h_\varrho}\). \NFolio{F94}{505}Hence
\[gg' \sum\limits_{\lambda} r_\lambda r'_\lambda = h \sum\limits_{\varrho} \frac{g_\varrho g'_\varrho}{h_\varrho}.\]

In my paper \emph{\Go{en-F34}{Über die Congruenz nach einem aus zwei endlichen Gruppen gebildeten Doppelmodul}}, \textsc{Crelle}'s Journal vol. 101, \Go{en-F34-s2}{§ 2}, \Go{en-q-F34-2-8}{(8.)}, I established, for the number \((\mathfrak{H} : \mathfrak{G}, \mathfrak{G}')\) of classes into which the elements of \(\mathfrak{H}\) decompose with respect to the double modulus \((\mathfrak{G}, \mathfrak{G}')\), the relation\FA{q-F94-1-15}
\[\frac{gg'}{h}(\mathfrak{H} : \mathfrak{G}, \mathfrak{G}') = \sum\limits_{\varrho} \frac{g_\varrho g'_\varrho}{h_\varrho}. \tag{15.}\]
From this follows the formula\FA{q-F94-1-16}
\[\sum\limits_{\lambda} r_\lambda r'_\lambda = (\mathfrak{H} : \mathfrak{G}, \mathfrak{G}'), \qquad \sum\limits_{\lambda} r^2_\lambda = (\mathfrak{H} : \mathfrak{G}, \mathfrak{G}). \tag{16.}\]

If we set all variables \(x_R = 0\) whose index \(R\) is not contained in \(\mathfrak{G}'\), then \(\Phi_\lambda\) contains the factor \(\Psi_0'^{r'_\lambda}\). If \(\mathfrak{G}'\) is a subgroup of \(\mathfrak{G}\), we can insert those values in the expression \Go{en-q-F94-1-2}{(2.)} for \(\Phi_\lambda\); then \(\Psi_0^{r_\lambda}\) goes over into \(\Psi_0'^{r_\lambda}\). Consequently
\[r'_\lambda \geq r_\lambda, \text{ if } \mathfrak{G}' < \mathfrak{G},\tag{17.}\]
that is, if \(\mathfrak{G}'\) is contained in \(\mathfrak{G}\).

If \(g < h\), there are always classes in \(\mathfrak{H}\) of which no element is contained in \(\mathfrak{G}\). For under the hypothesis \Go{en-q-F94-1-10}{(10.)}, \(A_\nu\mathfrak{G} A_\nu^{-1} = \mathfrak{G}_\nu\) are the \(n\) groups conjugate to \(\mathfrak{G}\), which need not be different. Let \(t_\mu\) be the number of elements of \(\mathfrak{H}\) that are contained in exactly \(\mu\) of these \(n\) groups. Then
\[t_0 + t_1 + t_2 + \cdots + t_n = h.\]
On the other hand, the complex \(\mathfrak{G}_0 + \mathfrak{G}_1 + \cdots + \mathfrak{G}_{n-1}\) contains \(gn = h\) elements, provided that those occurring several times are also counted several times, that is, each of the \(t_\mu\) elements that occur in exactly \(\mu\) of those \(n\) groups is counted \(\mu\)-fold. Accordingly
\[t_1 + 2t_2 + \cdots + nt_n = h\]
and consequently
\[t_0 = t_2 + 2t_3 + \cdots + (n-1)t_n.\]
Since the principal element \(E\) occurs in all \(n\) groups, \(t_n > 0\). So if \(n > 1\), then \(t_0 > 0\). If \(R\) is one of these \(t_0\) elements, and \(H\) runs through the \(h\) elements of \(\mathfrak{H}\), then \(R\) occurs in none of the groups \(H\mathfrak{G} H^{-1}\), and so none of the elements \(H^{-1}RH\) conjugate to \(R\) is contained in \(\mathfrak{G}\). By equation \Go{en-q-F94-1-5}{(5.)}, therefore,
\[\sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = 0.\]
So if \(k \geq l\), then in the matrix
\[r_{\varkappa\lambda} \qquad (\varkappa = 0, 1, \cdots k-1; \lambda = 0, 1, \cdots l-1)\tag{18.}\]
all determinants of the \(l^{\mathrm{th}}\) order vanish.

\NFolio{F94}{506}\Head{\SecMark{F94-s2}{§ 2}§ 2.}
The \(kl\) numbers \(r_{\varkappa\lambda}\) can be determined more precisely when \(\mathfrak{G}\) is an invariant subgroup of \(\mathfrak{H}\). For this case I developed the following theorems in \emph{Gruppencharaktere} \Go{en-F91-s7}{§ 7}: Let \(S\) be a fixed element of \(\mathfrak{H}\), and \(P\) a variable element of \(\mathfrak{G}\). Since \(S^{-1}\mathfrak{G} S = \mathfrak{G}\), the element \(S^{-1}PS\) runs through the \(g\) elements of \(\mathfrak{G}\) at the same time as \(P\). If we set \(\psi^{(\varkappa)}(S^{-1}PS) = \psi^{(\varkappa')}(P)\), then \(\psi^{(\varkappa')}(P)\) is a character of \(\mathfrak{G}\). If it is different from \(\psi^{(\varkappa)}(P)\), I call it \emph{conjugate} to \(\psi^{(\varkappa)}(P)\) (with respect to \(\mathfrak{H}\)). Conjugate characters have the same degree \(e_\varkappa = e_{\varkappa'}\) and differ only in the arrangement of their values. Let \(s_\varkappa = s_{\varkappa'} = \cdots\) be the number of different characters of \(\mathfrak{G}\) that are conjugate to \(\psi^{(\varkappa)}\) and consequently also to one another. To every character \(\psi^{(\varkappa)}\) of \(\mathfrak{G}\) there correspond one or more characters \(\chi^{(\lambda)},\penalty300  \chi^{(\lambda')},\penalty300  \cdots\) of \(\mathfrak{H}\), such that\FA{q-F94-2-1}
\[\psi^{(\varkappa)}(P) + \psi^{(\varkappa')}(P) + \cdots = \frac{s_\varkappa e_\varkappa}{f_\lambda} \chi^{(\lambda)}(P) = \frac{s_\varkappa e_\varkappa}{f_{\lambda'}} \chi^{(\lambda')}(P) = \cdots\tag{1.}\]
for all \(g\) elements \(P\) of \(\mathfrak{G}\). Conversely, to every character \(\chi^{(\lambda)}\) of \(\mathfrak{H}\) there corresponds at least one character \(\psi^{(\varkappa)}\) of \(\mathfrak{G}\) such that equation \Go{en-q-F94-2-1}{(1.)} is satisfied, and if several correspond to it, any two of them are conjugate. If \(\chi^{(\lambda)}\) is given, then \(\chi^{(\lambda')},\penalty300  \chi^{(\lambda'')},\penalty300  \cdots\) are determined by the fact that the \(g\) values \(\chi^{(\lambda')}(P)\) are proportional to the \(g\) values \(\chi^{(\lambda)}(P)\). If \(R\) runs through the \(h\) elements of \(\mathfrak{H}\), and \(\chi^{(\lambda)}\) and \(\chi^{(\mu)}\) are different characters, then by \emph{Gruppencharaktere} \Go{en-F91-s3}{§ 3} the \(h\) values \(\chi^{(\lambda)}(R)\) cannot be proportional to the \(h\) values \(\chi^{(\mu)}(R)\).

If we now insert the expression \Go{en-q-F94-2-1}{(1.)} for \(\chi^{(\lambda)}(P)\) in formula \Go{en-q-F94-1-3}{(3.)}, \Go{en-F94-s1}{§ 1}, we see that always \(r_{\varkappa\lambda} = 0\), except when \(\psi^{(\varkappa)}\) and \(\chi^{(\lambda)}\) correspond to each other. In that case, however,
\[r_{\varkappa\lambda} = r_{\varkappa'\lambda} = \cdots = \frac{f_\lambda}{s_\varkappa e_\varkappa}\tag{2.}\]
is different from zero, where \(\psi^{(\varkappa)},\penalty300  \psi^{(\varkappa')},\penalty300  \cdots\) are the \(s_\varkappa\) characters of \(\mathfrak{G}\), conjugate to one another, that correspond to \(\chi^{(\lambda)}\). Accordingly equation \Go{en-q-F94-1-2}{(2.)}, \Go{en-F94-s1}{§ 1} reduces to
\[\Phi_\lambda = (\Psi_\varkappa \Psi_{\varkappa'} \cdots)^{\frac{f_\lambda}{s_\varkappa e_\varkappa}}\tag{3.}\]
and from \Go{en-q-F94-1-6}{(6.)}, \Go{en-F94-s1}{§ 1} it follows that\FA{q-F94-2-4}
\[f^2_\lambda + f^2_{\lambda'} + \cdots = ns_\varkappa e^2_\varkappa, \qquad r^2_{\varkappa\lambda} + r^2_{\varkappa\lambda'} + \cdots = \frac{n}{s_\varkappa}. \tag{4.}\]

Consequently \(f_\lambda\) is divisible by \(s_\varkappa e_\varkappa\), and the quotient \(\frac{f_\lambda}{s_\varkappa e_\varkappa}\) is a common divisor of the \(g\) algebraic integers \(\chi^{(\lambda)}(P)\). That \(n\) is divisible by \(s_\varkappa\) I have already shown in \emph{Gruppencharaktere} \Go{en-F91-s7}{§ 7}.

\NFolio{F94}{507}If \(R\) is not contained in \(\mathfrak{G}\), then no element \(P\) conjugate to \(R\) belongs to the group \(\mathfrak{G}\) either. Hence it follows from \Go{en-q-F94-1-5}{(5.)}, \Go{en-F94-s1}{§ 1} that
\[f_\lambda \chi^{(\lambda)}(R) + f_{\lambda'} \chi^{(\lambda')}(R) + \cdots = 0, \tag{5.}\]
if \(R\) is not contained in \(\mathfrak{G}\).

\Head{\SecMark{F94-s3}{§ 3}§ 3.}
We passed from the \(l\) prime factors \(\Phi\) of the determinant \(\Theta\) of the group \(\mathfrak{H}\) to the \(k\) prime factors \(\Psi\) of the determinant \(\Eta\) of the subgroup \(\mathfrak{G}\) by setting all variables \(x_R = 0\) whose index \(R\) is an element of \(\mathfrak{H}\) not contained in \(\mathfrak{G}\). I now want to show how, by a different construction, one can ascend from the \(k\) functions \(\Psi\) to the \(l\) functions \(\Phi\).

Let \(X\) be a matrix of degree \(e\) belonging to the group \(\mathfrak{G}\). Its elements are linear functions of the \(g\) variables \(x_P\), and its determinant does not vanish identically. It is characterized by the following property: When \(x_P\) is replaced by \(y_P\) or \(z_P\), let \(X\) go over into \(Y\) or \(Z\). If then
\[z_Q = \sum\limits_{P} x_{P^{-1}} y_{PQ},\]
we have \(Z = XY\). If in \(X\) we replace each of the \(g\) variables \(x_P\) by \(x_{APB^{-1}}\), where \(A\) and \(B\) are two elements of \(\mathfrak{H}\), we get a matrix that I denote by \(X_{A, B}\). Let the \(n\) elements \(A_0,\penalty300  A_1,\penalty300  \cdots A_{n-1}\) form a complete residue system of \(\mathfrak{H} \pmod{\mathfrak{G}}\), so that\FA{q-F94-3-1}
\[\mathfrak{H} = A_0\mathfrak{G} + A_1\mathfrak{G} + \cdots + A_{n-1}\mathfrak{G} = \mathfrak{G}A_0^{-1} + \mathfrak{G}A_1^{-1} + \cdots + \mathfrak{G}A_{n-1}^{-1}. \tag{1.}\]
Then I consider the \(n^2\) matrices of the \(e^{\mathrm{th}}\) degree that arise from \(X_{A, B}\) when each of the \(n\) elements \(A_0,\penalty300  A_1,\penalty300  \cdots A_{n-1}\) is taken for \(A\) and for \(B\), and from them I form a matrix \((X_{A, B})\) of the \(ne^{\mathrm{th}}\) degree. When \(x_R\) is replaced by \(y_R\) or \(z_R\), let \(X_{A, B}\) go over into \(Y_{A, B}\) or \(Z_{A, B}\). If \(A\), \(B\) and \(N\) are elements of \(\mathfrak{H}\), then the matrix \(X_{A, N}Y_{N, B}\) arises from \(X\) when \(x_Q\) is replaced by
\[\sum\limits_{P} x_{AP^{-1}N^{-1}} y_{NPQB^{-1}}.\]
Here \(P\) and \(Q\) are, as above, elements of \(\mathfrak{G}\). Now the elements of \(X\) are linear functions of the \(g\) variables \(x_Q\). Therefore the elements of the matrix
\[\sum\limits_{N} X_{A, N}Y_{N, B} \qquad (N = A_0, A_1, \cdots A_{n-1})\]
arise from \(X\) when \(x_Q\) is replaced by
\[\sum\limits_{N, P} x_{AP^{-1}N^{-1}} y_{NPQB^{-1}} = \sum\limits_{R} x_{AR^{-1}} y_{RQB^{-1}}.\]
\NFolio{F94}{508}If \(P\) runs through the \(g\) elements of \(\mathfrak{G}\) and \(N\) through the \(n\) elements \(A_0,\penalty300  A_1,\penalty300  \cdots A_{n-1}\), then by \Go{en-q-F94-3-1}{(1.)} \(R = NP\) runs through the \(gn = h\) different elements of \(\mathfrak{H}\). So if we now set, when \(R\) and \(S\) are elements of \(\mathfrak{H}\),
\[z_S = \sum\limits_{R} x_{R^{-1}} y_{RS},\]
then the last sum is equal to \(z_{AQB^{-1}}\), and hence
\[\sum\limits_{N} X_{A, N}Y_{N, B} = Z_{A, B}\]
or
\[(X_{A, B})(Y_{A, B}) = (Z_{A, B}).\]
Consequently \((X_{A, B})\) is a matrix of degree \(ne\) belonging to the group \(\mathfrak{H}\), and therefore its determinant is a product of prime factors of the group determinant \(\Theta\),\FA{q-F94-3-2}
\[|(X_{A, B})| = \prod\limits_{\lambda} \Phi_\lambda^{r_\lambda}. \tag{2.}\]
In every matrix belonging to a group, \(x_E\) is multiplied by the principal matrix. So if \(x_E\) is replaced in it by \(x_E + u\), all that happens is that the term \(u\) is added to each element of the diagonal. Therefore the coefficient of \(u^{ne-1}\) in the determinant \Go{en-q-F94-3-2}{(2.)} of the \(ne^{\mathrm{th}}\) order is equal to the sum of the diagonal elements.

If \(\Psi(x)\) is a prime factor of the \(e^{\mathrm{th}}\) degree of \(\Eta\), then one can find a matrix \(X\) belonging to \(\mathfrak{G}\) whose determinant is equal to \(\Psi(x)\) (\emph{\Go{en-F93}{Über die Darstellung der endlichen Gruppen durch lineare Substitutionen}}, Sitzungsberichte 1897). The coefficient of \(u^{e-1}\) in \(\Psi(x+u\varepsilon)\) is \(\sum\limits_{P} \psi(P)x_P\). For the matrix \(X_{N, N}\) the sum of the diagonal elements is therefore equal to
\[\sum\limits_{P} \psi(P)x_{NPN^{-1}} = \sum\limits_{R} \psi(N^{-1}RN)x_R.\]
Here \(P\) and \(R = NPN^{-1}\) can run through all elements of \(\mathfrak{H}\), if we stipulate as above that \(\psi(R) = 0\) when \(R\) does not belong to the group \(\mathfrak{G}\). Comparing the coefficients of \(u^{ne-1}\) in equation \Go{en-q-F94-3-2}{(2.)}, we therefore get, if \(r_\lambda = r_{\varkappa\lambda}\) is set for \(\Psi = \Psi_\varkappa\),
\[\sum\limits_{N} \psi^{(\varkappa)}(N^{-1}RN) = \sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R). \tag{3.}\]

If \(P\) is an element of \(\mathfrak{G}\), then \(\psi(P^{-1}SP) = \psi(S)\). For if \(S\) is an element of \(\mathfrak{G}\), this is the equation \emph{Gruppencharaktere} \Go{en-F91-s5}{§ 5}, \Go{en-q-F91-5-2}{(2.)}. But if \(S\) is not contained in \(\mathfrak{G}\), then \(P^{-1}SP\) does not belong to the group \(\mathfrak{G}\) either, and both sides of the equation are zero. Therefore
\[g \sum\limits_{N} \psi(N^{-1}RN) = \sum\limits_{N, P} \psi(P^{-1}N^{-1}RNP) = \sum\limits_{S} \psi(S^{-1}RS),\]
\NFolio{F94}{509}where \(S = NP\) runs through the \(h\) elements of \(\mathfrak{H}\), and so
\[g \sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = \sum\limits_{S} \psi^{(\varkappa)}(S^{-1}RS). \tag{4.}\]
If \(R\) is an element of the \(\varrho^{\mathrm{th}}\) class in \(\mathfrak{H}\), then \(S^{-1}RS\) represents each of the \(h_\varrho\) different elements of this class \(\frac{h}{h_\varrho}\) times. Hence
\[\sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = \frac{h}{gh_\varrho} \sum\limits_{(\varrho)} \psi^{(\varkappa)}(P), \tag{5.}\]
where \(P\) runs through the \(h_\varrho\) elements of the \(\varrho^{\mathrm{th}}\) class, or else only through those among them that are contained in \(\mathfrak{G}\). Since the \(kl\) numbers \(r_{\varkappa\lambda}\) are completely determined by these equations, they are identical with the exponents that appear in the equations
\[\Phi_\lambda = \prod\limits_{\varkappa} \Psi_\varkappa^{r_{\varkappa\lambda}}.\tag{6.}\]
As a consequence of the inequalities \Go{en-q-F94-1-7}{(7.)} \Go{en-F94-s1}{§ 1}, the \(e_\varkappa^{\mathrm{th}}\) power of the expression
\[|(X^{(\varkappa)}_{A, B})| = \prod\limits_{\lambda} \Phi_\lambda^{r_{\varkappa\lambda}}\tag{7.}\]
is a divisor of the group determinant \(\Theta\).

If \(\mathfrak{G}\) is an invariant subgroup of \(\mathfrak{H}\), then in the above notation
\[|(X^{(\varkappa)}_{A, B})|^{s_\varkappa e_\varkappa} = \Phi_\lambda^{f_\lambda} \Phi_{\lambda'}^{f_{\lambda'}} \cdots, \tag{8.}\]
and this is therefore a divisor of \(\Theta\) that is relatively prime to the complementary divisor.

\Head{\SecMark{F94-s4}{§ 4}§ 4.}
In the especially remarkable case \(\varkappa = 0\), if
\[\mathfrak{A} = P + Q + R + \cdots\]
is a complex of elements, I set, to simplify the exposition,
\[x_{\mathfrak{A}} = x_P + x_Q + x_R + \cdots. \tag{1.}\]
Then the matrix of the \(n^{\mathrm{th}}\) degree\FA{q-F94-4-2}
\[(x_{A\mathfrak{G}B^{-1}}) \qquad (A, B = A_0, A_1, \cdots A_{n-1})\tag{2.}\]
is a matrix belonging to \(\mathfrak{H}\), and its determinant is
\[|x_{A\mathfrak{G}B^{-1}}| = \prod\limits_{\lambda} \Phi_\lambda^{r_\lambda}. \tag{3.}\]
To every matrix belonging to \(\mathfrak{H}\) there corresponds a representation of the group \(\mathfrak{H}\), or of a group merohedrically isomorphic to \(\mathfrak{H}\), by linear substitutions. To the matrix \Go{en-q-F94-4-2}{(2.)} there corresponds the representation of a group isomorphic to \(\mathfrak{H}\) \NFolio{F94}{510}by permutations of \(n\) symbols that I developed in my paper \emph{\Go{en-F45}{Über endliche Gruppen}} \Go{en-F45-s4}{§ 4} (Sitzungsberichte 1895).

If \(\mathfrak{G}\) is an invariant subgroup of \(\mathfrak{H}\), then, since \(e_0 = s_0 = 1\),
\[|x_{AB^{-1}\mathfrak{G}}| = \prod\limits_{\lambda} \Phi_\lambda^{r_\lambda} = \Phi_\nu^{f_\nu} \Phi_{\nu'}^{f_{\nu'}} \cdots, \tag{4.}\]
where \(\chi^{(\nu)},\penalty300  \chi^{(\nu')},\penalty300  \cdots\) are the characters of \(\mathfrak{H}\) that correspond to the character \(\psi^{(0)}\) of \(\mathfrak{G}\). The left side is the determinant of the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\), which I considered in \emph{Darstellung} \Go{en-F94-s1}{§ 1}. There too I showed that the exponents \(r_\lambda\) that are different from zero are equal to \(f_\lambda\). That equation has another remarkable consequence: The indices \(\lambda = \nu,\penalty300  \nu',\penalty300  \cdots\) are characterized by the fact that \(\chi^{(\lambda)}(P)\) has the same value for all \(g\) elements \(P\) of the group \(\mathfrak{G}\). But since the left side contains the \(h\) quantities \(x_R\) only in the \(n\) linear combinations \(x_{N\mathfrak{G}}\), the same is true of each of the prime functions \(\Phi_\nu,\penalty300  \Phi_{\nu'},\penalty300  \cdots\), and consequently, if \(N\) is a fixed element of \(\mathfrak{H}\) and \(P\) a variable element of \(\mathfrak{G}\), \(\chi^{(\lambda)}(NP)\) also has the same value for all \(g\) elements \(P\) of \(\mathfrak{G}\). This gives the theorem:

I. \emph{For a character of \(\mathfrak{H}\) to belong to the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\), it is necessary and sufficient that it have the same value for all elements of \(\mathfrak{G}\). It then also has equal values for any two elements of \(\mathfrak{H}\) that are equivalent mod. \(\mathfrak{G}\).}

This theorem can also be derived from the formula (\emph{Gruppencharaktere} \Go{en-F91-s5}{§ 5})\FA{q-F94-4-5}
\[h_\beta \chi(A)\chi(B) = f \sum\limits_{(\beta)} \chi(AS), \tag{5.}\]
in which \(S\) runs through the \(h_\beta\) elements conjugate to \(B\). Since then \(\chi(S) = \chi(B)\), this equation can also be written in the form
\[\chi(R) \sum\limits_{(\beta)} \chi(S) = f \sum\limits_{(\beta)} \chi(RS).\]
If \(\mathfrak{G}\) is an invariant subgroup of \(\mathfrak{H}\), it contains either no element of the \(\beta^{\mathrm{th}}\) class or all of them. If for \((\beta)\) we take in turn all the classes whose elements are contained in \(\mathfrak{G}\), then by adding the corresponding equations we find
\[\chi(R) \sum \chi(P) = f \sum \chi(P'),\]
where \(P\) runs through the elements of the group \(\mathfrak{G}\), and \(P'\) through those of the complex \(R\mathfrak{G}\). Hence if \(\sum \chi(P) = 0\), then for every element \(R\) of \(\mathfrak{H}\) also \(\sum \chi(P') = 0\). If, furthermore, \(S \sim R \pmod{\mathfrak{G}}\), then \(R\mathfrak{G} = S\mathfrak{G}\) and consequently also
\[\chi(S) \sum \chi(P) = f \sum \chi(P'),\]
\NFolio{F94}{511}where \(P'\) runs through the same elements as above. So if \(\sum \chi(P)\) is different from zero, we must have\FA{q-F94-4-6}
\[\chi(R) = \chi(S), \quad \text{if} \quad R \sim S \pmod{\mathfrak{G}}. \tag{6.}\]
The last case certainly occurs when the \(g\) values \(\chi(P)\) are all equal to one another, and so all equal to \(\chi(E) = f\). Then, accordingly, the character \(\chi = \chi^{(\nu)}\) belongs to the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\), the function \(\Phi_\nu\) contains the \(h\) variables \(x_R\) only in the \(n\) linear combinations \(x_{N\mathfrak{G}}\), and up to a numerical factor it becomes equal to the corresponding prime factor of the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\) when we set in it\FA{q-F94-4-7}
\[x_R = x_S, \quad \text{if} \quad R \sim S \pmod{\mathfrak{G}}. \tag{7.}\]
But if the character \(\chi = \chi^{(\lambda)}\) does not belong to the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\), then equation \Go{en-q-F94-4-6}{(6.)} is not satisfied for every pair of equivalent elements; therefore \(\sum \chi(P) = 0\), and consequently also, for every element \(N\) of \(\mathfrak{H}\),
\[\sum\limits_{P} \chi(NP) = 0. \tag{8.}\]

Theorem I has a partial converse. From formula \Go{en-q-F94-4-5}{(5.)} follows, if \(\chi(A) = \chi(B) = f\), the equation
\[h_\beta f = \sum \chi(AS).\]
Since \(\chi(R)\) is a sum of \(f\) roots of unity, the right side is a sum of \(h_\beta f\) roots of unity. But such a sum can be equal to \(h_\beta f\) only if each term is equal to \(1\). Hence \(\chi(AS) = f\). So if \(\chi(A) = f\) and \(\chi(B) = f\), then also \(\chi(AB) = f\). Consequently all elements \(R\) of \(\mathfrak{H}\) for which \(\chi(R) = f\) form a group \(\mathfrak{G}\). If this group contains the element \(B\), it also contains all elements \(S\) conjugate to \(B\), because \(\chi(S) = \chi(B)\). Therefore \(\mathfrak{G}\) is an invariant subgroup of \(\mathfrak{H}\).

II. \emph{If \(\chi(R)\) is a character of the \(f^{\mathrm{th}}\) degree of the group \(\mathfrak{H}\), then all elements \(R\) of \(\mathfrak{H}\) for which \(\chi(R) = f\) form an invariant subgroup \(\mathfrak{G}\) of \(\mathfrak{H}\), and the character \(\chi\) belongs to the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\).}

With the help of these two theorems one can, when the characters of a group are known, list all its invariant subgroups. In the special case where \(\mathfrak{H}\) is a commutative group, this procedure was already given by \textsc{Weber}.

Among the \(h\) linear functions
\[\frac{h}{f} \xi_R = \sum\limits_{S} \chi(S)x_{RS}\]
there are \(f^2\) that are independent of one another, and \(\Phi\) can be expressed by these \(f^2\) combinations of the \(h\) variables \(x_R\). If \(P\) runs through the \(g\) \NFolio{F94}{512}elements of \(\mathfrak{G}\) and \(N\) through a complete residue system of \(\mathfrak{H} \pmod{\mathfrak{G}}\), then \(S = NP\) runs through the \(h\) elements of \(\mathfrak{H}\). Therefore
\[\frac{h}{f} \xi_R = \sum\limits_{N, P} \chi(NP)x_{RNP},\]
and consequently \(\xi_R = 0\) if the hypothesis \Go{en-q-F94-4-7}{(7.)} is made. If \(\Phi\) is represented in any way whatever as a function of \(f^2\) independent variables, then these are linear combinations of the variables \(\xi_R\) and therefore have the same property. So the following theorem holds:

III. \emph{If \(\Phi\) is a prime factor of the \(f^{\mathrm{th}}\) degree of the determinant of the group \(\mathfrak{H}\), if \(\mathfrak{G}\) is an invariant subgroup of \(\mathfrak{H}\), and if in \(\Phi\) we always set \(x_R = x_S\) when \(R \sim S \pmod{\mathfrak{G}}\), then the function \(\Phi\), if its character \(\chi\) belongs to \(\frac{\mathfrak{H}}{\mathfrak{G}}\), becomes equal to a prime factor of this group; but if \(\chi\) does not belong to \(\frac{\mathfrak{H}}{\mathfrak{G}}\), then each of the \(f^2\) independent variables by which \(\Phi\) can be represented vanishes.}

If the group matrix \(X\) is now brought to the reduced form \(L^{-1}XL\) (\emph{Darstellung}, \Go{en-F94-s5}{§ 5}), then under the assumption \Go{en-q-F94-4-7}{(7.)} this goes over into the reduced form of the matrix of the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\), the rank of \(L^{-1}XL\) becomes \(\frac{h}{g} = n\), and of its minors of order \(n\) only one is different from zero. Consequently the rank of the group matrix \(X\) also becomes equal to \(n\), and every minor of the \(n^{\mathrm{th}}\) order of \(X\) becomes equal, up to a constant factor, to the determinant of the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\).

\Head{\SecMark{F94-s5}{§ 5}§ 5.}
Formula \Go{en-q-F94-1-5}{(5.)}, \Go{en-F94-s1}{§ 1} and formula \Go{en-q-F94-1-9}{(9.)}, \Go{en-F94-s1}{§ 1}, which is contained in it,
\[\sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = \frac{h}{gh_\varrho} \sum\limits_{(\varrho)} \psi^{(\varkappa)}(P), \qquad \sum\limits_{\lambda} r_\lambda \chi^{(\lambda)}_\varrho = \frac{hg_\varrho}{gh_\varrho}\tag{1.}\]
are especially suited to deriving characters of the group \(\mathfrak{H}\) from the characters of the subgroup \(\mathfrak{G}\). With the help of the latter formula I have succeeded, as I want to show on another occasion, in determining the characters of the symmetric group of degree \(n\) in general. An especially simple application of this equation is the following theorem:

\emph{If the group \(\mathfrak{H}\) of order \(h\) contains the group \(\mathfrak{G}\) of order \(g\), if the \(\varrho^{\mathrm{th}}\) class of conjugate elements in \(\mathfrak{H}\) consists of \(h_\varrho\) elements, and if \(g_\varrho\) of these belong to the group \(\mathfrak{G}\), then the necessary and sufficient condition for the quantities}\FA{q-F94-5-1b}
\[\chi_\varrho = \frac{hg_\varrho}{gh_\varrho} - 1\tag{1.}\]
\NFolio{F94}{513}\emph{to form a character of \(\mathfrak{H}\) is that the number of classes into which the elements of \(\mathfrak{H}\) decompose with respect to the double modulus \((\mathfrak{G}, \mathfrak{G})\) is equal to \emph{two}.}

If \(\chi_\varrho\) is a character, then\FA{q-F94-5-2}
\[\sum\limits_{\varrho} h_\varrho \chi_\varrho \chi_{\varrho'} = h, \tag{2.}\]
and so
\[\sum\limits_{\varrho} h_\varrho \left(\frac{hg_\varrho}{gh_\varrho} - 1\right)^2 = h, \qquad \sum\limits_{\varrho} \frac{g_\varrho^2}{h_\varrho} = 2\,\frac{g^2}{h}.\]
By formula \Go{en-q-F94-1-15}{(15.)}, \Go{en-F94-s1}{§ 1}, consequently,\FA{q-F94-5-3}
\[(\mathfrak{H} : \mathfrak{G}, \mathfrak{G}) = 2. \tag{3.}\]

The principal element \(E\) represents (modd. \(\mathfrak{G}, \mathfrak{G}\)) the complex \(\mathfrak{G} E\mathfrak{G} = \mathfrak{G}\). If \(L\) is an element of \(\mathfrak{H}\) that is not contained in \(\mathfrak{G}\), then the elements of \(\mathfrak{H}\) equivalent to \(L\) form the complex \(\mathfrak{G} L\mathfrak{G}\). Since \((\mathfrak{H} : \mathfrak{G}, \mathfrak{G}) = 2\), it follows that\FA{q-F94-5-4}
\[\mathfrak{H} = \mathfrak{G} + \mathfrak{G}L\mathfrak{G}. \tag{4.}\]
So if \(\mathfrak{H} \pmod{\mathfrak{G}}\) is decomposed into \(n\) different complexes
\[\mathfrak{H} = \mathfrak{G} + P\mathfrak{G} + Q\mathfrak{G} + R\mathfrak{G} + \cdots,\]
then there is in \(\mathfrak{G}\) an element \(G\) such that \(G(P\mathfrak{G}) = Q\mathfrak{G}\).

Finally, the condition we have found can also be expressed as follows: If \(\mathfrak{D}\) is the greatest common divisor of all subgroups of \(\mathfrak{H}\) conjugate to \(\mathfrak{G}\), then \(\frac{\mathfrak{H}}{\mathfrak{D}}\) can always be represented as a transitive group of permutations of \(n\) symbols in such a way that the subgroup \(\frac{\mathfrak{G}}{\mathfrak{D}}\) is formed by all the permutations that leave a given symbol unchanged. The above condition now says that this group of permutations is doubly transitive. If the permutation corresponding to the element \(R\) is decomposed into its cyclic factors, then by \Go{en-q-F94-1-10}{(10.)}, \Go{en-F94-s1}{§ 1}, \(1 + \chi(R)\) is equal to the number of cycles of degree one, or equal to the number of symbols that this permutation leaves unchanged.

That the condition \Go{en-q-F94-5-3}{(3.)} is also sufficient follows from formula \Go{en-q-F94-1-16}{(16)}, \Go{en-F94-s1}{§ 1}, according to which \(\sum r_\lambda^2 = 2\). Since \(r_0 = 1\), it follows that one and only one number \(r_\nu = 1\), and each of the other \(l - 2\) numbers \(r_\lambda = 0\). If then \(\chi^{(\nu)} = \chi\), we have by \Go{en-q-F94-1-9}{(9.)}, \Go{en-F94-s1}{§ 1}
\[\chi_\varrho^{(0)} + \chi_\varrho^{(\nu)} = \frac{hg_\varrho}{gh_\varrho}, \qquad \chi_\varrho = \frac{hg_\varrho}{gh_\varrho} - 1.\]

But one can also prove directly that under the condition \Go{en-q-F94-5-4}{(4.)} the quantities \(\chi_\varrho\) satisfy the equations that serve for computing the characters. Of the elements of the \(\varrho\)\textsuperscript{th} class, \(h_\varrho - g_\varrho\) are \NFolio{F94}{514}not contained in \(\mathfrak{G}\). Of these \(h_\varrho - g_\varrho\) elements, each of the \(n - 1\) complexes \(P\mathfrak{G},\penalty300  Q\mathfrak{G},\penalty300  R\mathfrak{G},\penalty300  \cdots\) contains equally many, and so \(\frac{h_\varrho - g_\varrho}{n - 1}\). For let
\[PA, \qquad PB, \qquad PC, \cdots\]
be the elements of the \(\varrho\)\textsuperscript{th} class that belong to the complex \(P\mathfrak{G}\), so that \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) are elements of \(\mathfrak{G}\). Now there is in \(\mathfrak{G}\) an element \(G\) such that \(GP\mathfrak{G} = Q\mathfrak{G}\). Then the elements
\[GPAG^{-1}, GPBG^{-1}, GPCG^{-1}, \cdots\]
are different from one another and conjugate to the above elements, and so they too are contained in the \(\varrho\)\textsuperscript{th} class. Finally, they belong to the complex \(Q\mathfrak{G}\). This complex accordingly contains no fewer elements of the \(\varrho\)\textsuperscript{th} class than \(P\mathfrak{G}\), and since the same holds conversely, each of the \(n - 1\) complexes \(P\mathfrak{G},\penalty300  Q\mathfrak{G},\penalty300  R\mathfrak{G},\penalty300  \cdots\) contains equally many elements of the \(\varrho\)\textsuperscript{th} class.

Now let \((\alpha')\) and \((\beta)\) be any two classes, equal or different, and let \(A\) be an element of \((\alpha')\), so that \(A^{-1}\) is an element of \((\alpha)\), and \(B\) an element of \((\beta)\). If \(A\) and \(B\) are both contained in \(\mathfrak{G}\), then \(A^{-1}B\) is also contained in \(\mathfrak{G}\). If one of these two elements is contained in \(\mathfrak{G}\) and the other is not, then \(A^{-1}B\) is not contained in \(\mathfrak{G}\). If neither is contained in \(\mathfrak{G}\), then \(A^{-1}B\) is contained in \(\mathfrak{G}\) or not according as \(A\) and \(B\) both belong to the same complex \(P\mathfrak{G}\) (or \(Q\mathfrak{G}\), or \(R\mathfrak{G}, \cdots\)) or not. Hence if \(A\) runs through the \(h_\alpha\) elements of \((\alpha')\) and \(B\) through the \(h_\beta\) elements of \((\beta)\), then of the \(h_\alpha h_\beta\) elements \(A^{-1}B\),
\[g_\alpha g_\beta + (n - 1)\, \frac{h_\alpha - g_\alpha}{n - 1}\, \frac{h_\beta - g_\beta}{n - 1}\]
are contained in \(\mathfrak{G}\).

If \(C\) is an element of the class \((\gamma)\), then \(\frac{h_{\alpha\beta\gamma'}}{h_\gamma}\) of the \(h_\alpha h_\beta\) elements \(A^{-1}B\) are equal to \(C\). Therefore \(\frac{h_{\alpha\beta\gamma'}}{h_\gamma}\, g_\gamma\) of them are contained in the class \((\gamma)\) and at the same time in the group \(\mathfrak{G}\), and consequently, of those \(h_\alpha h_\beta\) elements,
\[\sum\limits_{\gamma} \frac{h_{\alpha\beta\gamma'}}{h_\gamma}\, g_\gamma = g_\alpha g_\beta + \frac{1}{n - 1}\, (h_\alpha - g_\alpha)(h_\beta - g_\beta)\]
belong to the group \(\mathfrak{G}\). With the help of the relation
\[\sum\limits_{\gamma} h_{\alpha\beta\gamma'} = h_\alpha h_\beta\]
this equation can easily be transformed into
\[h_\alpha h_\beta \chi_\alpha \chi_\beta = f \sum\limits_{\gamma} h_{\alpha\beta\gamma'}\, \chi_\gamma\tag{5.}\]
where \(\chi_\varrho\) is defined by equation \Go{en-q-F94-5-1b}{(1.)}. But from these \NFolio{F94}{515}relations, in conjunction with \Go{en-q-F94-5-2}{(2.)}, it follows that the quantities \(\chi_\varrho\) form a character of \(\mathfrak{H}\).

For the group of order \(\frac{1}{2}p(p^2 - 1)\) that I studied in \emph{Gruppencharaktere} \Go{en-F91-s9}{§§ 9}, \Go{en-F91-s10}{10}, formula \Go{en-q-F94-5-1b}{(1.)} gives the character of degree \(p\). For this group can be represented as a doubly transitive group of degree \(p + 1\).

\UnitStart{F95}{1}{1899a. Composition of Characters}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1899, pp.~330–339}
\NFolio{F95}{330}\ChapTitle{On the Composition of the Characters of a Group}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
To make it easier to compute the characters of a group, I derived in my last paper (Sitzungsberichte 1898) relations that hold between the characters of a group and those of its subgroups. Another method that serves the same purpose follows from the theorem that I want to develop in this paper. It says that the product of two characters of a group can be represented as a linear combination of its characters whose coefficients are positive integers. These coefficients, which I denote by \(f_{\varkappa\lambda\mu}\), have properties similar to those of the numbers \(h_{\alpha\beta\gamma}\) that I introduced in my paper \emph{\Go{en-F91}{Über Gruppencharaktere}} (Sitzungsberichte 1896). It is true that I have not succeeded in finding out what the numbers \(f_{\varkappa\lambda\mu}\) mean for a given group. But the mere certainty that relations of this kind exist between the characters of a group allows us in many cases to derive new characters from one or more known ones.

\Head{\SecMark{F95-s1}{§ 1}§ 1.}
From two linear substitutions
\[u_\alpha = \sum\limits_{\beta} a_{\alpha\beta}\, v_\beta \qquad (\alpha, \beta = 1, 2, \cdots f)\tag{a}\]
and
\[u'_\gamma = \sum\limits_{\delta} a'_{\gamma\delta}\, v'_\delta \qquad (\gamma, \delta = 1, 2, \cdots f')\tag{a\('\)}\]
one can derive a third,
\[u_\alpha u'_\gamma = \sum\limits_{\beta, \delta} a_{\alpha\beta} a'_{\gamma\delta}\, v_\beta v'_\delta \tag{A}\]
by denoting the \(ff'\) products \(u_\alpha u'_\gamma\), in any order, by \(U_\lambda\, (\lambda = 1,\penalty300  2,\penalty300  \cdots ff')\), and the products \(v_\alpha v'_\gamma\), in the same order, by \(V_\lambda\). If, following \textsc{Dedekind}, we call the sum of the diagonal elements of a substitution or matrix its \emph{trace}, then the trace of \((A)\) is equal to the product of the traces of \((a)\) and \((a')\). In the same way, form from the matrices \((b)\) and \((b')\) \NFolio{F95}{331}of degrees \(f\) and \(f'\) the matrix \((B)\) of degree \(ff'\), and from \((c)\) and \((c')\) the matrix \((C)\). If then \((c) = (a)(b)\) and \((c') = (a')(b')\), we also have \((C) = (A)(B)\), as is immediately clear from the way described above in which \((A)\) arises from \((a)\) and \((a')\).

Let \(\Phi_\nu\, (\nu = 0,\penalty300  1 \cdots k - 1)\) be the \(k\) prime factors of the determinant of the group \(\mathfrak{H}\), and \(\chi^{(\nu)}\) their characters. To the elements \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) of \(\mathfrak{H}\) let there correspond, in the primitive representation of \(\mathfrak{H}\) by linear substitutions that belongs to \(\Phi_\varkappa\), the matrices \((a),\penalty300  (b),\penalty300  (c),\penalty300  \cdots\), and in the representation belonging to \(\Phi_\lambda\) the matrices \((a'),\penalty300  (b'),\penalty300  (c'),\penalty300  \cdots\). If then \(AB = C\), we have \((a)(b) = (c)\) and \((a')(b') = (c')\), and hence also \((A)(B) = (C)\). Consequently \((A)x_A + (B)x_B + (C)x_C + \cdots\) is a matrix belonging to the group \(\mathfrak{H}\), and its determinant is\FA{q-F95-1-1}
\[\prod\limits_{\mu} \Phi_{\mu'}^{f_{\varkappa\lambda\mu}}, \tag{1.}\]
where \(f_{\varkappa\lambda\mu}\) is a positive integer or zero, and \(\Phi_{\mu'}\) is to denote the complex conjugate prime function of \(\Phi_\mu\).

Since the trace of \((a)\) is equal to \(\chi^{(\varkappa)}(A)\) and that of \((a')\) equal to \(\chi^{(\lambda)}(A)\), that of \((A)\) is equal to \(\chi^{(\varkappa)}(A)\chi^{(\lambda)}(A)\). But from formula \Go{en-q-F95-1-1}{(1.)} we get for this trace the expression
\[\chi^{(\varkappa)}(A)\chi^{(\lambda)}(A) = \sum\limits_{\mu} f_{\varkappa\lambda\mu}\, \chi^{(\mu')}(A) = \sum\limits_{\mu} f_{\varkappa\lambda\mu}\, \chi^{(\mu)}(A^{-1}),\]
or also, because \(\mu'\) runs through the values \(0,\penalty300  1,\penalty300  \cdots k - 1\) at the same time as \(\mu\),\FA{q-F95-1-2}
\[\chi^{(\varkappa)}(R)\chi^{(\lambda)}(R) = \sum\limits_{\mu} f_{\varkappa\lambda\mu'}\, \chi^{(\mu)}(R), \qquad \chi_\varrho^{(\varkappa)} \chi_\varrho^{(\lambda)} = \sum\limits_{\mu} f_{\varkappa\lambda\mu'}\, \chi_\varrho^{(\mu)}. \tag{2.}\]
This formula contains the rules by which the \emph{composition} of the characters takes place. If we set
\[hf_{\varkappa\varkappa'} = \sum\limits_{R} \chi^{(\varkappa)}(R)\chi^{(\varkappa')}(R) = h, \qquad hf_{\varkappa\lambda} = \sum\limits_{R} \chi^{(\varkappa)}(R)\chi^{(\lambda)}(R) = 0\tag{3.}\]
(where \(\lambda\) is different from \(\varkappa'\)), then with the help of these relations it follows that\FA{q-F95-1-4}
\[hf_{\varkappa\lambda\mu} = \sum\limits_{R} \chi^{(\varkappa)}(R)\chi^{(\lambda)}(R)\chi^{(\mu)}(R), \tag{4.}\]
or, if \(\varrho\) runs through the \(k\) classes of conjugate elements,\FA{q-F95-1-5}
\[hf_{\varkappa\lambda\mu} = \sum\limits_{\varrho} h_\varrho \chi_\varrho^{(\varkappa)} \chi_\varrho^{(\lambda)} \chi_\varrho^{(\mu)}. \tag{5.}\]

Hence \(f_{\varkappa\lambda\mu}\) remains unchanged under all interchanges of the indices, and since \(R^{-1}\) runs through the \(h\) elements of \(\mathfrak{H}\) at the same time as \(R\),\FA{q-F95-1-6}
\[f_{\varkappa'\lambda'\mu'} = f_{\varkappa\lambda\mu}. \tag{6.}\]

That the right side of equation \Go{en-q-F95-1-4}{(4.)} is an integer is easy to see directly. For this sum is a polynomial with integer coefficients in a primitive \(h\)\textsuperscript{th} root of unity \(\vartheta\), and it remains unchanged when \(\vartheta\) is replaced by any conjugate quantity \(\vartheta^n\), \NFolio{F95}{332}where \(n\) is relatively prime to \(h\). For to carry out the substitution of \(\vartheta^n\) for \(\vartheta\), one need only replace \(R\) by \(R^n\) in each term of the sum (\emph{Primfactoren}, \Go{en-F92-s12}{§ 12}). This leaves the sum unchanged, because \(R^n\) runs through the \(h\) elements of \(\mathfrak{H}\) at the same time as \(R\). But in this way one does not see that this integer is positive, nor that it is divisible by \(h\).

Since \(\chi^{(\varkappa)}(E) = f_\varkappa = f_{\varkappa'}\) is the degree of \(\Phi_\varkappa\), it follows from \Go{en-q-F95-1-2}{(2.)} that\FA{q-F95-1-7}
\[f_\varkappa f_\lambda = \sum\limits_{\mu} f_{\varkappa\lambda\mu} f_\mu. \tag{7.}\]

Hence\FA{q-F95-1-8}
\[f_{\varkappa\lambda\mu} \leq \frac{f_\varkappa f_\lambda}{f_\mu}, \tag{8.}\]
where for \(f_\mu\) one can take the greatest of the three numbers \(f_\varkappa,\penalty300  f_\lambda,\penalty300  f_\mu\), and \(f_{\varkappa\lambda\mu} \leq f_\varkappa\).

If we set\FA{q-F95-1-9}
\[\sum\limits_{\varrho} f_{\varkappa\lambda\varrho'} f_{\varrho\mu\nu} = f_{\varkappa\lambda\mu\nu}, \tag{9.}\]
then
\[h^2 f_{\varkappa\lambda\mu\nu} = \sum\limits_{R, S} \chi^{(\varkappa)}(R)\chi^{(\lambda)}(R)\chi^{(\mu)}(S)\chi^{(\nu)}(S)\left(\sum\limits_{\varrho} \chi^{(\varrho')}(R)\chi^{(\varrho)}(S)\right).\]

But now
\[\sum\limits_{\varrho} \chi^{(\varrho')}(R)\chi^{(\varrho)}(S) = 0\]
except when \(S\) is conjugate to \(R\), and then it is equal to \(\frac{h}{h_R}\). If \(R\) is given, the last case occurs for \(h_R\) different values of \(S\), for which \(\chi(S) = \chi(R)\). Consequently
\[hf_{\varkappa\lambda\mu\nu} = \sum\limits_{R} \chi^{(\varkappa)}(R)\chi^{(\lambda)}(R)\chi^{(\mu)}(R)\chi^{(\nu)}(R). \tag{10.}\]

Accordingly this number too remains unchanged under every interchange of the indices, which cannot be seen from formula \Go{en-q-F95-1-9}{(9.)}. The symbol \(f_{\varkappa\lambda\mu\ldots}\) is to be defined in a similar way for any number of indices, but not for only one index, where \(f_\varkappa\) means the degree of \(\Phi_\varkappa\). As already remarked above, \(f_{\varkappa\varkappa'} = 1\) and \(f_{\varkappa\lambda} = 0\) if \(\chi_\varkappa\) and \(\chi_\lambda\) are not inverse characters. Furthermore \(f_{\varkappa\lambda 0} = f_{\varkappa\lambda}, f_{\varkappa\lambda\mu 0} = f_{\varkappa\lambda\mu}\).

If \(\chi_\varkappa\) is a character of degree one, so that \(f_\varkappa = 1\), then by \Go{en-q-F95-1-8}{(8.)} \(f_{\varkappa\lambda\mu}\) is not greater than \(\frac{f_\lambda}{f_\mu}\) or \(\frac{f_\mu}{f_\lambda}\), and so equal to zero. Only when \(f_\lambda = f_\mu\) can \(f_{\varkappa\lambda\mu} = 1\). By \Go{en-q-F95-1-7}{(7.)}, \(f_\lambda = \sum\limits_{\mu} f_{\varkappa\lambda\mu} f_\mu\), and consequently, for a given \(\lambda\), the last case must occur for one value of \(\mu\), but also for only one. So if \(f_\varkappa = 1\), then for every value of \(\lambda\) one of the \(k\) numbers \(f_{\varkappa\lambda\mu}\) is equal to 1, and the other \(k - 1\) are zero; and if \(f_{\varkappa\lambda\mu} = 1\), then \(f_\lambda = f_\mu\). The product of a character \(\chi^{(\lambda)}(R)\) of degree \(f\) and a character \(\chi^{(\varkappa)}(R)\) of degree one is therefore a character \(\chi^{(\mu)}(R) = \chi^{(\varkappa)}(R)\chi^{(\lambda)}(R)\) of degree \(f\), as I have \NFolio{F95}{333}already shown in another way in \emph{Primfactoren}, \Go{en-F92-s3}{§ 3}. Formula \Go{en-q-F95-1-2}{(2.)} is to be seen as a generalization of this theorem.

With the help of the formula
\[\sum\limits_{\varkappa} \chi^{(\varkappa')}(R)\chi^{(\varkappa)}(R) = \frac{h}{h_R}\tag{11.}\]
it follows easily that\FA{q-F95-1-12}
\[\sum\limits_{\lambda} f_{\varkappa\lambda\lambda'} = \sum\limits_{\varrho} \chi_\varrho^{(\varkappa)}, \qquad \sum\limits_{\mu} f_{\varkappa\lambda\mu\mu'} = \sum\limits_{\varrho} \chi_\varrho^{(\varkappa)} \chi_\varrho^{(\lambda)}, \qquad \sum\limits_{\nu} f_{\varkappa\lambda\mu\nu\nu'} = \sum\limits_{\varrho} \chi_\varrho^{(\varkappa)} \chi_\varrho^{(\lambda)} \chi_\varrho^{(\mu)}. \tag{12.}\]
Therefore
\[\sum\limits_{\lambda, \mu} f_{\lambda\lambda'\mu\mu'} = \sum\limits_{\varrho} \left(\sum\limits_{\lambda} \chi_\varrho^{(\lambda')} \chi_\varrho^{(\lambda)}\right) = \sum\limits_{\varrho} \frac{h}{h_\varrho}\]
and hence, by \Go{en-q-F95-1-9}{(9.)} and \Go{en-q-F95-1-6}{(6.)},
\[\sum\limits_{\varkappa, \lambda, \mu} f_{\varkappa\lambda\mu}^2 = \sum\limits_{\varrho} \frac{h}{h_\varrho}. \tag{13.}\]
Accordingly the numbers \(f_{\varkappa\lambda\mu}\) have comparatively small values.

That the sums \Go{en-q-F95-1-12}{(12.)} are rational integers can be seen directly, in the same way as was shown above for the sum \Go{en-q-F95-1-5}{(5.)}. As the formulas \Go{en-q-F95-1-12}{(12.)} show, these numbers are positive, and they can be expressed by the numbers \(f_{\varkappa\lambda\mu}\).

The numbers \(f_{\varkappa\lambda\mu}\) introduced here have many properties in common with the numbers \(h_{\alpha\beta\gamma}\) used earlier. For example, the determinant of order \(k\) is
\[\left|\left(\sum\limits_{\mu} f_{\varkappa\lambda'\mu} x_\mu\right) - f_{\varkappa\lambda'} u\right| = \prod\limits_{\lambda} \left(\left(\sum\limits_{\varkappa} \chi_\lambda^{(\varkappa)} x_\varkappa\right) - u\right) \qquad (\varkappa, \lambda = 0, 1, \cdots k - 1). \tag{14.}\]
Their indices \(\varkappa\), \(\lambda\), \(\mu\) refer to the \(k\) prime factors of the group determinant, while the indices \(\alpha\), \(\beta\), \(\gamma\) refer to the \(k\) classes of conjugate elements into which the \(h\) elements of \(\mathfrak{H}\) decompose. The formulas developed here can also be generalized by adding to the characters of \(\mathfrak{H}\), as in my last paper, the characters of a subgroup.

\Head{\SecMark{F95-s2}{§ 2}§ 2.}
From two linear substitutions \((a)\) and \((a')\) of \(f\) and \(f'\) variables we have formed a linear substitution \((A)\) of \(ff'\) variables. The roots of its characteristic equation are the \(ff'\) products that one gets by multiplying each of the \(f\) roots of the characteristic equation of \((a)\) by each of the \(f'\) roots of the characteristic equation of \((a')\). This follows easily from the observation that, if \((c)^{-1}(a)(c) = (b)\) and \((c')^{-1}(a')(c') = (b')\), then \((C)^{-1}(A)(C) = (B)\) must also hold.

\NFolio{F95}{334}If the matrices \((a),\penalty300  (b),\penalty300  (c) \cdots\) form the primitive representation of \(\mathfrak{H}\) that corresponds to the prime function \(\Phi(x)\), then one gets the characteristic function of \((a)\) by setting \(x_A = -1\) in \(\Phi(x + \varepsilon u)\) and the other variables \(x_R = 0\). If it is equal to
\[F_A(u) = (u - \alpha_1)(u - \alpha_2) \cdots (u - \alpha_f),\]
then \(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots \alpha_f\) are \(m\)\textsuperscript{th} roots of unity, if \(m\) is the order of the element \(A\) (\emph{Primfactoren}, \Go{en-F92-s12}{§ 12}). Their sum is\FA{q-F95-2-1}
\[\chi(A) = \alpha_1 + \alpha_2 + \cdots + \alpha_f. \tag{1.}\]
If \(\Phi = \Phi_\varkappa\), let \(F_A(u)\) be denoted by \(F_A^{(\varkappa)}(u)\), or by \(F_\alpha^{(\varkappa)}(u)\) if \(A\) belongs to the \(\alpha\)\textsuperscript{th} class. From formula \Go{en-q-F95-1-2}{(2.)} \Go{en-F95-s1}{§ 1}, in conjunction with equation \Go{en-q-F95-2-1}{(1.)}, then follows the theorem:

\emph{The roots of the equation}\FA{q-F95-2-2}
\[\prod\limits_{\mu} \left(F_\alpha^{(\mu)}(u)\right)^{f_{\varkappa\lambda\mu'}} = 0\tag{2.}\]
\emph{of degree \(f_\varkappa f_\lambda\) are obtained by multiplying each of the \(f_\varkappa\) roots of the equation \(F_\alpha^{(\varkappa)}(u) = 0\) by each of the \(f_\lambda\) roots of the equation \(F_\alpha^{(\lambda)}(u) = 0\).}

If the logarithmic derivative of the expression \Go{en-q-F95-2-2}{(2.)} is expanded in descending powers of \(u\), then the coefficient of \(u^{-n-1}\) is
\[\sum\limits_{\mu} f_{\varkappa\lambda\mu'} \chi^{(\mu)}(A^n) = \chi^{(\varkappa)}(A^n)\, \chi^{(\lambda)}(A^n).\]

This shows that the relation stated in that theorem is in no way more general than formula \Go{en-q-F95-1-2}{(2.)}, \Go{en-F95-s1}{§ 1}.

In the function
\[(-1)^f F_\alpha^{(\varkappa)}(-u) = (u + \alpha_1)(u + \alpha_2) \cdots (u + \alpha_f)\tag{3.}\]
the coefficient of \(u^{f-1}\) is equal to \(\chi_\alpha^{(\varkappa)}\). The constant term is a character of degree one (\emph{Primfactoren}, \Go{en-F92-s12}{§ 12}). More generally, the coefficient of \(u^{f-n}\), for which I choose the notation introduced in \emph{Primfactoren}, \Go{en-F92-s4}{§ 4} \Go{en-q-F92-4-8}{(8.)}, is equal to an expression of the form\FA{q-F95-2-4}
\[\vartheta_n(A) = \frac{1}{n!}\chi(A, A, \cdots A) = \sum\limits_{\lambda} s_{\varkappa\lambda} \chi^{(\lambda)}(A), \tag{4.}\]
where the quantities \(s_{\varkappa\lambda}\) are \emph{positive integers} that are independent of \(\alpha\).

To prove this, form from the substitution \((a)\) \(n\) different substitutions\FA{q-F95-2-5}
\[u_\alpha^{(\nu)} = \sum\limits_{\beta} a_{\alpha\beta}\, v_\beta^{(\nu)} \qquad (\alpha, \beta = 1, 2, \cdots f), \tag{5.}\]
where
\[u_1^{(\nu)}, u_2^{(\nu)}, \cdots u_f^{(\nu)} \qquad (\nu = 1, 2, \cdots n)\]
\NFolio{F95}{335}are \(nf\) independent variables. Let the \(\binom{f}{n} = g\) determinants of order \(n\) that can be formed from them be denoted, in any order, by \(U_1,\penalty300  U_2,\penalty300  \cdots U_g\), and the determinants formed analogously from the variables
\[v_1^{(\nu)}, v_2^{(\nu)}, \cdots v_f^{(\nu)} \qquad (\nu = 1, 2, \cdots n)\]
by \(V_1,\penalty300  V_2,\penalty300  \cdots V_g\). By equations \Go{en-q-F95-2-5}{(5.)}, \(U_1,\penalty300  U_2,\penalty300  \cdots U_g\) are then linear functions of \(V_1,\penalty300  V_2,\penalty300  \cdots V_g\), whose coefficients are the \(g^2\) minors of order \(n\) of the matrix \(a_{\alpha\beta}\). Let the linear substitution so obtained now be denoted by \((A)\). The roots of its characteristic equation are the products of any \(n\) of the roots \(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots \alpha_f\); its trace is the sum of the principal minors of order \(n\) of the matrix \((a)\), and so equal to the expression \(\vartheta_n(A)\). If in the same way the matrices \((B),\penalty300  (C),\penalty300  \cdots\) of degree \(g\) correspond to the matrices \((b),\penalty300  (c),\penalty300  \cdots\) of degree \(f\), then, if \((c) = (a)(b)\), also \((C) = (A)(B)\). Consequently \((A)x_A + (B)x_B + (C)x_C + \cdots\) is a matrix belonging to \(\mathfrak{H}\). This matrix has also been considered by \textsc{Molien}, \emph{Ueber die Invarianten der linearen Substitutionsgruppen} \textup{[On the Invariants of Linear Substitution Groups]}, § 5 (Sitzungsberichte 1897). Its determinant is an expression of the form \(\prod\limits_{\lambda} \Phi_\lambda^{s_{\varkappa\lambda}}\), and from this follows the relation \Go{en-q-F95-2-4}{(4.)}. Furthermore, the roots of the equation
\[\prod\limits_{\lambda} \left(F_\alpha^{(\lambda)}(u)\right)^{s_{\varkappa\lambda}} = 0\]
of degree \(\binom{f_\varkappa}{n}\) are the products of any \(n\) of the \(f_\varkappa\) roots \(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots\) of the equation \(F_\alpha^{(\varkappa)}(u) = 0\).

The expressions \Go{en-q-F95-2-4}{(4.)} have the form
\[2\vartheta_2(R) = \chi(R)^2 - \chi(R^2), \quad 6\vartheta_3(R) = \chi(R)^3 - 3\chi(R)\chi(R^2) + 2\chi(R^3), \tag{6.}\]
and in general
\[\vartheta_n(R) = \sum (-1)^{\beta + \delta + \cdots}\, \frac{\chi(R)^\alpha}{1^\alpha \alpha!}\, \frac{\chi(R^2)^\beta}{2^\beta \beta!}\, \frac{\chi(R^3)^\gamma}{3^\gamma \gamma!}\, \frac{\chi(R^4)^\delta}{4^\delta \delta!} \cdots, \tag{7.}\]
where the sum is to be extended over all positive solutions of the equation\FA{q-F95-2-8}
\[\alpha + 2\beta + 3\gamma + 4\delta + \cdots = n.\tag{8.}\]

As \textsc{Molien} has shown, loc. cit. § 2, a formula analogous to formula \Go{en-q-F95-2-4}{(4.)} holds for the coefficient \(\zeta_n(R)\) of \(u^{-f-n}\) in the expansion of the function \(\frac{1}{F_\alpha^{(\varkappa)}(u)}\). This coefficient is equal to the sum
\[\zeta_n(R) = \sum \frac{\chi(R)^\alpha}{1^\alpha \alpha!}\, \frac{\chi(R^2)^\beta}{2^\beta \beta!}\, \frac{\chi(R^3)^\gamma}{3^\gamma \gamma!}\, \frac{\chi(R^4)^\delta}{4^\delta \delta!} \cdots \tag{9.}\]
extended over the positive solutions of equation \Go{en-q-F95-2-8}{(8)}.

\NFolio{F95}{336}\Head{\SecMark{F95-s3}{§ 3}§ 3.}
In conclusion I give a few more examples of groups whose characters I have computed with the help of the methods that I have developed here and in my last paper.

The elements of the symmetric group of degree \(n = 6\) are the 720 permutations of 6 symbols \(a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  e,\penalty300  f\), those of the alternating group the 360 even permutations. In the first column of the accompanying table each class of conjugate elements is represented by a permutation decomposed into its cycles. By composition with the character \(\chi^{(1)}\) of degree one, the characters \(\chi^{(2)}\), \(\chi^{(4)}\), \(\chi^{(6)}\), \(\chi^{(8)}\) give rise to the characters \(\chi^{(3)}\), \(\chi^{(5)}\), \(\chi^{(7)}\), \(\chi^{(9)}\), while \(\chi^{(10)}\) remains unchanged. Especially remarkable is the character \(\chi = \chi^{(2)}\). If \(\lambda\) symbols are not moved by the permutation \(R\) (if \(R\) contains \(\lambda\) cycles of degree one), then \(\chi(R) = \lambda - 1\).

By the developments of my last paper (\Go{en-F94-s5}{§ 5}), the rule by which \(\chi_\varrho\) is to be computed can also be expressed as follows: The permutations of \(\mathfrak{H}\) that leave a given symbol unchanged form a group \(\mathfrak{G}\) of order \(g = \frac{h}{n}\). If the \(\varrho\)\textsuperscript{th} class contains \(h_\varrho\) elements, and \(g_\varrho\) of these are contained in \(\mathfrak{G}\), then\FA{q-F95-3-1}
\[\chi_\varrho = \frac{hg_\varrho}{gh_\varrho} - 1. \tag{1.}\]

From the same formula one finds the character \(\chi^{(6)}\) by taking for \(\mathfrak{G}\) the group of order \(g = 72\) contained in \(\mathfrak{H}\). One gets this imprimitive group by dividing the \(n = 6\) symbols into \(s = 2\) systems of \(r = 3\) symbols each, \(abc\), \(def\), and then permuting the \(s\) systems and the \(r\) symbols of each system in all possible ways. The order of this group is \(g = (r!)^s s! = (3!)^2 2! = 72\).

Finally, by means of formula \Go{en-q-F95-3-1}{(1.)} one can also compute the character \(\chi^{(4)}\), by taking for \(\mathfrak{G}\) the triply transitive group of order 120 that is isomorphic to the symmetric group of degree 5. Instead of this, one can derive \(\chi^{(4)}\) from \(\chi^{(2)}\) by the well-known isomorphism of \(\mathfrak{H}\) with itself that interchanges the classes 1 and 7, 4 and 10, 5 and 9 with each other, while the others remain unchanged. By this isomorphism \(\chi^{(8)}\) also goes over into \(\chi^{(9)} = \chi^{(8)}\chi^{(1)}\).

\Head{\SecMark{F95-s4}{§ 4}§ 4.}
The \emph{binary} groups of the tetrahedron, octahedron and icosahedron have the orders \(h = 24\), 48 and 120. The classes are for the most part already determined by the orders of their elements, which are found in the \NFolio{F95}{338}first column of each table. Only where the order is not enough to define the class does that column show an element of the class, and there, in the group of the tetrahedron (octahedron, icosahedron), the symbol \(R\) (\(S\), \(T\)) means an arbitrary element of order 6 (8, 10). The class (4) of the octahedral group contains every element of order 4 that cannot be represented as the square of an element of order 8; the other elements of order 4 form the class (5), characterized by the symbol \(S^2\).

\NFolio{F95}{337}\Center{\emph{Symmetric group of degree} 6.}
\Center{\(h = 720\).}
\FitTab{
\begin{tabular}{l|l|rrrrrrrrrrr|r} \multicolumn{2}{l|}{} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(2)}\) & \(\chi^{(3)}\) & \(\chi^{(4)}\) & \(\chi^{(5)}\) & \(\chi^{(6)}\) & \(\chi^{(7)}\) & \(\chi^{(8)}\) & \(\chi^{(9)}\) & \(\chi^{(10)}\) & \(h_\alpha\) \\ \hline  & \(\chi_0\) & \(1\) & \(1\) & \(5\) & \(5\) & \(5\) & \(5\) & \(9\) & \(9\) & \(10\) & \(10\) & \(16\) & \(1\) \\ \((ab)\) & \(\chi_1\) & \(1\) & \(-1\) & \(3\) & \(-3\) & \(-1\) & \(1\) & \(3\) & \(-3\) & \(2\) & \(-2\) & \(0\) & \(15\) \\ \((ab)(cd)\) & \(\chi_2\) & \(1\) & \(1\) & \(1\) & \(1\) & \(1\) & \(1\) & \(1\) & \(1\) & \(-2\) & \(-2\) & \(0\) & \(45\) \\ \((abcd)\) & \(\chi_3\) & \(1\) & \(-1\) & \(1\) & \(-1\) & \(1\) & \(-1\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(0\) & \(90\) \\ \((abc)\) & \(\chi_4\) & \(1\) & \(1\) & \(2\) & \(2\) & \(-1\) & \(-1\) & \(0\) & \(0\) & \(1\) & \(1\) & \(-2\) & \(40\) \\ \((abc)(de)\) & \(\chi_5\) & \(1\) & \(-1\) & \(0\) & \(0\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(1\) & \(0\) & \(120\) \\ \((abcde)\) & \(\chi_6\) & \(1\) & \(1\) & \(0\) & \(0\) & \(0\) & \(0\) & \(-1\) & \(-1\) & \(0\) & \(0\) & \(1\) & \(144\) \\ \((ab)(cd)(ef)\) & \(\chi_7\) & \(1\) & \(-1\) & \(-1\) & \(1\) & \(3\) & \(-3\) & \(3\) & \(-3\) & \(-2\) & \(2\) & \(0\) & \(15\) \\ \((abcd)(ef)\) & \(\chi_8\) & \(1\) & \(1\) & \(-1\) & \(-1\) & \(-1\) & \(-1\) & \(1\) & \(1\) & \(0\) & \(0\) & \(0\) & \(90\) \\ \((abcdef)\) & \(\chi_9\) & \(1\) & \(-1\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(0\) & \(0\) & \(1\) & \(-1\) & \(0\) & \(120\) \\ \((abc)(def)\) & \(\chi_{10}\) & \(1\) & \(1\) & \(-1\) & \(-1\) & \(2\) & \(2\) & \(0\) & \(0\) & \(1\) & \(1\) & \(-2\) & \(40\) \end{tabular}}

\Center{\emph{Alternating group of degree} 6.}
\Center{\(h = 360\).}
\FitTab{\begin{tabular}{l|l|rrrrrrr|r} \multicolumn{2}{l|}{} & \(\chi^{(0)}\) & \(\chi^{(2)}\) & \(\chi^{(4)}\) & \(\chi^{(6)}\) & \(\chi^{(8)}\) & \(\chi^{(10)}\) & \(\chi^{(\overline{10})}\) & \(h_\alpha\) \\ \hline  & \(\chi_0\) & \(1\) & \(5\) & \(5\) & \(9\) & \(10\) & \(8\) & \(8\) & \(1\) \\ \((ab)(cd)\) & \(\chi_2\) & \(1\) & \(1\) & \(1\) & \(1\) & \(-2\) & \(0\) & \(0\) & \(45\) \\ \((abc)\) & \(\chi_4\) & \(1\) & \(2\) & \(-1\) & \(0\) & \(1\) & \(-1\) & \(-1\) & \(40\) \\ \((abcde)\) & \(\chi_6\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(0\) & \(\frac{1}{2}(1 + \sqrt{5})\) & \(\frac{1}{2}(1 - \sqrt{5})\) & \(72\) \\ \((acebd)\) & \(\chi_{\bar{6}}\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(0\) & \(\frac{1}{2}(1 - \sqrt{5})\) & \(\frac{1}{2}(1 + \sqrt{5})\) & \(72\) \\ \((abcd)(ef)\) & \(\chi_8\) & \(1\) & \(-1\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(0\) & \(90\) \\ \((abc)(def)\) & \(\chi_{10}\) & \(1\) & \(-1\) & \(2\) & \(0\) & \(1\) & \(-1\) & \(-1\) & \(40\) \end{tabular}}

Each of the three groups contains an invariant subgroup \(\mathfrak{F} = E + F\) of order 2. The element \(F\) of order 2 commutes with every element of the group and forms the class (1) all by itself. The group \(\frac{\mathfrak{H}}{\mathfrak{F}}\) is the group of order 12 (24, 60) whose characters I computed in \emph{Gruppencharaktere}, \Go{en-F91-s8}{§ 8}. From those tables one can read off immediately the values of the characters for which \(\chi_0 = \chi_1\), and which belong to the group \(\frac{\mathfrak{H}}{\mathfrak{F}}\). For these characters we have in general \(\chi(RF) = \chi(R)\), but for all others \(\chi(RF) = -\chi(R)\).

The most interesting property of these groups is that they have proper characters of degree two. (In the table for the octahedral group, \emph{Gruppencharaktere}, \Go{en-F91-s8}{§ 8}, the character \(\chi^{(3)}\) of degree \(f = 2\) belongs to the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\), where \(\mathfrak{G}\) is the invariant subgroup of order 4 of \(\mathfrak{H}\)). Their values follow at once from the known representations of these groups by binary linear substitutions, with the help of the formula \emph{Darstellung}, \Go{en-F95-s4}{§ 4} (5). For the octahedral group there are exactly two inequivalent representations of this kind, which differ, however, only in the sign of \(\sqrt{2}\) (for the character \(\chi^{(4)}\) belongs to the group \(\frac{\mathfrak{H}}{\mathfrak{F}}\)).

The same is true of the icosahedral group. For the tetrahedral group, however, there are three inequivalent representations. Their characters \(\chi^{(4)}\), \(\chi^{(5)}\) and \(\chi^{(6)}\) follow from one of them by composition with the three characters of degree one. In this way one finds the characters of these three groups, all of them, without using the numbers \(h_{\alpha\beta\gamma}\). For the characters still missing, \(\chi^{(7)}\) of the octahedral group and \(\chi^{(7)}\) and \(\chi^{(8)}\) of the icosahedral group, follow from the quadratic relations that hold between the characters.

\NFolio{F95}{339}\Center{\emph{Tetrahedron.}}
\Center{\(h = 24\).}
\FitTab{
\begin{tabular}{c|c|rrrrrrr|r} \multicolumn{2}{c|}{} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(2)}\) & \(\chi^{(3)}\) & \(\chi^{(4)}\) & \(\chi^{(5)}\) & \(\chi^{(6)}\) & \(h_\alpha\) \\ \hline \(1\) & \(\chi_0\) & \(1\) & \(1\) & \(1\) & \(3\) & \(2\) & \(2\) & \(2\) & \(1\) \\ \(2\) & \(\chi_1\) & \(1\) & \(1\) & \(1\) & \(3\) & \(-2\) & \(-2\) & \(-2\) & \(1\) \\ \(4\) & \(\chi_2\) & \(1\) & \(1\) & \(1\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(6\) \\ \(R^2\) & \(\chi_3\) & \(1\) & \(\varrho\) & \(\varrho^2\) & \(0\) & \(-1\) & \(-\varrho\) & \(-\varrho^2\) & \(4\) \\ \(R^4\) & \(\chi_4\) & \(1\) & \(\varrho^2\) & \(\varrho\) & \(0\) & \(-1\) & \(-\varrho^2\) & \(-\varrho\) & \(4\) \\ \(R^5\) & \(\chi_5\) & \(1\) & \(\varrho\) & \(\varrho^2\) & \(0\) & \(1\) & \(\varrho\) & \(\varrho^2\) & \(4\) \\ \(R\) & \(\chi_6\) & \(1\) & \(\varrho^2\) & \(\varrho\) & \(0\) & \(1\) & \(\varrho^2\) & \(\varrho\) & \(4\) \end{tabular}}

\Center{\emph{Octahedron.}}
\Center{\(h = 48\).}
\FitTab{\begin{tabular}{c|c|rrrrrrrr|r} \multicolumn{2}{c|}{} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(2)}\) & \(\chi^{(3)}\) & \(\chi^{(4)}\) & \(\chi^{(5)}\) & \(\chi^{(6)}\) & \(\chi^{(7)}\) & \(h_\alpha\) \\ \hline \(1\) & \(\chi_0\) & \(1\) & \(1\) & \(3\) & \(3\) & \(2\) & \(2\) & \(2\) & \(4\) & \(1\) \\ \(2\) & \(\chi_1\) & \(1\) & \(1\) & \(3\) & \(3\) & \(2\) & \(-2\) & \(-2\) & \(-4\) & \(1\) \\ \(3\) & \(\chi_2\) & \(1\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(-1\) & \(-1\) & \(1\) & \(8\) \\ \(6\) & \(\chi_3\) & \(1\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(1\) & \(1\) & \(-1\) & \(8\) \\ \(4\) & \(\chi_4\) & \(1\) & \(-1\) & \(1\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(0\) & \(12\) \\ \(S^2\) & \(\chi_5\) & \(1\) & \(1\) & \(-1\) & \(-1\) & \(2\) & \(0\) & \(0\) & \(0\) & \(6\) \\ \(S^3\) & \(\chi_6\) & \(1\) & \(-1\) & \(-1\) & \(1\) & \(0\) & \(\sqrt{2}\) & \(-\sqrt{2}\) & \(0\) & \(6\) \\ \(S\) & \(\chi_7\) & \(1\) & \(-1\) & \(-1\) & \(1\) & \(0\) & \(-\sqrt{2}\) & \(\sqrt{2}\) & \(0\) & \(6\) \end{tabular}}

\Center{\emph{Icosahedron.}}
\Center{\(h = 120\).}
\FitTab{\begin{tabular}{c|c|rrrrrrrrr|r} \multicolumn{2}{c|}{} & \(\chi^{(0)}\) & \(\chi^{(1)}\) & \(\chi^{(2)}\) & \(\chi^{(3)}\) & \(\chi^{(4)}\) & \(\chi^{(5)}\) & \(\chi^{(6)}\) & \(\chi^{(7)}\) & \(\chi^{(8)}\) & \(h_\alpha\) \\ \hline \(1\) & \(\chi_0\) & \(1\) & \(5\) & \(4\) & \(3\) & \(3\) & \(2\) & \(2\) & \(4\) & \(6\) & \(1\) \\ \(2\) & \(\chi_1\) & \(1\) & \(5\) & \(4\) & \(3\) & \(3\) & \(-2\) & \(-2\) & \(-4\) & \(-6\) & \(1\) \\ \(4\) & \(\chi_2\) & \(1\) & \(1\) & \(0\) & \(-1\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(0\) & \(30\) \\ \(3\) & \(\chi_3\) & \(1\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(-1\) & \(1\) & \(0\) & \(20\) \\ \(6\) & \(\chi_4\) & \(1\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(1\) & \(1\) & \(-1\) & \(0\) & \(20\) \\ \(T^4\) & \(\chi_5\) & \(1\) & \(0\) & \(-1\) & \(\frac{1}{2}(1 + \sqrt{5})\) & \(\frac{1}{2}(1 - \sqrt{5})\) & \(\frac{1}{2}(-1 + \sqrt{5})\) & \(\frac{1}{2}(-1 - \sqrt{5})\) & \(-1\) & \(1\) & \(12\) \\ \(T^2\) & \(\chi_6\) & \(1\) & \(0\) & \(-1\) & \(\frac{1}{2}(1 - \sqrt{5})\) & \(\frac{1}{2}(1 + \sqrt{5})\) & \(\frac{1}{2}(-1 - \sqrt{5})\) & \(\frac{1}{2}(-1 + \sqrt{5})\) & \(-1\) & \(1\) & \(12\) \\ \(T^3\) & \(\chi_7\) & \(1\) & \(0\) & \(-1\) & \(\frac{1}{2}(1 - \sqrt{5})\) & \(\frac{1}{2}(1 + \sqrt{5})\) & \(\frac{1}{2}(1 + \sqrt{5})\) & \(\frac{1}{2}(1 - \sqrt{5})\) & \(1\) & \(-1\) & \(12\) \\ \(T\) & \(\chi_8\) & \(1\) & \(0\) & \(-1\) & \(\frac{1}{2}(1 + \sqrt{5})\) & \(\frac{1}{2}(1 - \sqrt{5})\) & \(\frac{1}{2}(1 - \sqrt{5})\) & \(\frac{1}{2}(1 + \sqrt{5})\) & \(1\) & \(-1\) & \(12\) \end{tabular}}

% part 2 of english.tex
\UnitStart{F96}{1}{1899b. Representation of Finite Groups. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1899, pp.~482–500}
\NFolio{F96}{482}\ChapTitle{On the Representation of Finite Groups by Linear Substitutions. II}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
To the \(h\) distinct elements \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) of a finite group \(\mathfrak{H}\) let \(h\) homogeneous linear substitutions \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) of \(n\) variables be assigned in such a way that whenever \(AB = C\), we also have \(ab = c\). Then these substitutions form a group that is holohedrically or merohedrically isomorphic to \(\mathfrak{H}\), or, to put it another way, the substitutions form a \emph{representation} of the group \(\mathfrak{H}\). The signs \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) can also be understood to mean the matrices of the substitutions, and \(ab\) the matrix composed of \(a\) and \(b\).

From the given representation one can derive a new one by introducing other variables in the substitutions. This procedure amounts to replacing the matrices \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) by \(p^{-1}ap,\penalty300  p^{-1}bp,\penalty300  p^{-1}cp,\penalty300  \cdots\), where \(p\) is an arbitrary matrix whose determinant does not vanish. Two such representations I called \emph{equivalent} in the first part of this work (Sitzungsberichte 1897, cited in what follows as \emph{D.}, \Go{en-F93-s2}{§ 2}).

If one knows a second representation of the same group \(\mathfrak{H}\), by the matrices \(a',\penalty300  b',\penalty300  c' \cdots\) of degree \(n'\), then the matrices
\[\begin{pmatrix} a & 0 \\ 0 & a' \end{pmatrix}, \begin{pmatrix} b & 0 \\ 0 & b' \end{pmatrix}, \begin{pmatrix} c & 0 \\ 0 & c' \end{pmatrix}, \cdots\]
form a new representation, of degree \(n + n'\). Here the case is not excluded that the second representation is identical with the first or equivalent to it. In the same way one can derive a new representation from several known ones, equal or different. Under certain circumstances this group of substitutions can be holohedrically isomorphic to the group \(\mathfrak{H}\), even though the given representations were only merohedrically isomorphic to it; and this is the reason why, in investigating all the representations of a given group \(\mathfrak{H}\), one must not exclude those that in reality represent a group merohedrically isomorphic to \(\mathfrak{H}\).

\NFolio{F96}{483}Every representation that is obtained from several others in the way just explained I call a \emph{decomposed} or \emph{decomposable} one, and every representation that is equivalent to a decomposed one, an \emph{imprimitive} or \emph{reducible} one. But if a representation is not equivalent to any decomposable one, I call it \emph{primitive} or \emph{irreducible} (cf. the earlier provisional definition, \emph{D.} \Go{en-F93-s5}{§ 5}).

If equivalent representations are not regarded as different, there is only a finite number of different primitive representations of a group \(\mathfrak{H}\) by linear substitutions or their matrices. This number \(k\) is equal to the number of classes of conjugate elements into which the elements of \(\mathfrak{H}\) divide. Every imprimitive representation is equivalent to another that decomposes into nothing but primitive representations, where, however, each single one of the \(k\) primitive representations can occur several times. And such a decomposition is possible in only one way.

Let \(x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \cdots\) be \(h\) independent variables, and let
\[\Theta = |x_{PQ^{-1}}| = \Phi^f \Phi'^{f'} \Phi''^{f''} \cdots\]
be the determinant of the group \(\mathfrak{H}\), and \(\Phi,\penalty300  \Phi',\penalty300  \Phi'',\penalty300  \cdots\) its distinct prime factors. If the matrices \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) of degree \(n\) form a representation of \(\mathfrak{H}\), then I call (\emph{D.} \Go{en-F93-s2}{§ 2}) the matrix \(ax_A + bx_B + cx_C + \cdots\) of degree \(n\) \emph{the matrix corresponding to the representation of \(\mathfrak{H}\)} or \emph{a matrix belonging to the group \(\mathfrak{H}\)}. Its \(n^2\) elements are linear functions of the \(h\) variables \(x_A,\penalty300  x_B,\penalty300  x_C,\penalty300  \cdots\), and its determinant
\[|ax_A + bx_B + cx_C + \cdots| = \Phi^s \Phi'^{s'} \Phi''^{s''} \cdots\]
is a product of prime factors of the group determinant. Conversely, to every such product there corresponds one and only one representation of \(\mathfrak{H}\), that is, two representations whose corresponding matrices have equal determinants are equivalent. To each of the \(k\) prime factors \(\Phi\) of the group determinant \(\Theta\) corresponds one of the \(k\) primitive representations, which I will denote by \([\Phi]\). To a product \(\Phi^s \Phi'^{s'} \cdots\) corresponds a representation that decomposes into \(s\) representations \([\Phi]\), \(s'\) representations \([\Phi'], \cdots\). By investigating the determinant of the matrix that corresponds to a given representation, one can therefore tell whether the representation is primitive or not, and, if it is not, into which primitive representations it can be decomposed.

The results developed here, which are distinguished by their simplicity, bring my general investigations of the group determinant to a close. \textsc{Molien} obtained them by a different route in the paper cited in \emph{D.} \Go{en-F93-s4}{§ 4}.

\NFolio{F96}{484}At the end I go into the construction of the primitive representations in more detail. To obtain one, it is enough to compute one solution of a certain system of linear and quadratic equations. Every such solution I therefore call a \emph{determining system of values} of the representation.

\Head{\SecMark{F96-s1}{§ 1}§ 1.}
In the matrix \(u\) of degree \(f\) let the elements
\[u_{\alpha\beta} \qquad (\alpha, \beta = 1, 2, \cdots f)\]
be \(f^2\) variables independent of one another. Let \(v_{\alpha\beta}\) be \(f^2\) other variables, and let
\[w_{\alpha\beta} = u_{\alpha 1} v_{1\beta} + u_{\alpha 2} v_{2\beta} + \cdots + u_{\alpha f} v_{f\beta}.\]
If the matrix \(u\) then becomes \(v\) or \(w\) when \(u_{\alpha\beta}\) is replaced by \(v_{\alpha\beta}\) or \(w_{\alpha\beta}\), we have \(w = uv\).

Let the \(n^2\) elements \(x_{\varkappa\lambda}\) of the matrix \(X\) of degree \(n\) be linear functions of the \(f^2\) variables \(u_{\alpha\beta}\). Let it become \(Y\) or \(Z\) when \(u_{\alpha\beta}\) is replaced by \(v_{\alpha\beta}\) or \(w_{\alpha\beta}\). We want to investigate what those linear functions must be like in order that \(Z = XY\) whenever \(w = uv\). I restrict myself here to the case where the determinant \(|X|\) is different from zero.

If \(X\) has that property, then so does \(PXP^{-1}\), where \(P\) is a matrix of \(n^2\) constant elements and \(|P|\) is different from zero. If, further, \(0\) is the matrix of degree \(f\) whose elements all vanish, and if \(n = fg\) is a multiple of \(f\), then
\[U = \begin{array}{cccc} u & 0 & 0 & \cdots \\ 0 & u & 0 & \cdots \\ 0 & 0 & u & \cdots \\ \dots & \dots & \dots & \dots\end{array}\]
has the required property, and so does \(P^{-1}UP = X\). I will now show, conversely: If \(X\) is an arbitrary matrix of the kind considered, then \(n = fg\) must be a multiple of \(f\), and one can determine a constant matrix \(P\) in such a way that \(PXP^{-1} = U\).

If \(B\) is the principal matrix of degree \(g\), then the matrix \(U\) of degree \(fg\) can be brought, by a certain rearrangement of the rows and the same rearrangement of the columns, to the form
\[V = \begin{pmatrix} u_{11} B & u_{12} B & \cdots & u_{1f} B \\ u_{21} B & u_{22} B & \cdots & u_{2f} B \\ \dots & \dots & \dots & \dots \\ u_{f1} B & u_{f2} B & \cdots & u_{ff} B\end{pmatrix}.\]
The columns are rearranged by composing \(U\) with a matrix \(Q\) in which in every row and in every column one element is \NFolio{F96}{485}equal to 1 and the others are equal to 0. If one then carries out the same rearrangement of the rows in \(UQ\), one obtains \(Q'UQ\), where \(Q'\) is the matrix conjugate to \(Q\). But since \(Q\) is an orthogonal matrix, we have \(Q' = Q^{-1}\), and so \(V = Q^{-1}UQ\).

Since the elements of the matrix \(X\) are linear functions of \(u_{11},\penalty300  u_{12},\penalty300  \cdots,\penalty300  u_{ff}\), one can set \(X = \sum A_{\alpha\beta} u_{\alpha\beta}\), where \(A_{\alpha\beta}\) is a constant matrix of degree \(n\). Now we are to have \(XY = Z\), and so
\[(\sum A_{\alpha\beta} u_{\alpha\beta})(\sum A_{\gamma\delta} v_{\gamma\delta}) = \sum A_{\alpha\gamma} w_{\alpha\gamma} = \sum A_{\alpha\gamma} u_{\alpha\beta} v_{\beta\gamma}.\]
Therefore \(A_{\alpha\beta} A_{\gamma\delta} = 0\) when \(\beta\) is different from \(\gamma\), whereas \(A_{\alpha\beta} A_{\beta\gamma} = A_{\alpha\gamma}\). Since \(A_{11}^2 = A_{11}\), we have
\[|A_{11} + rE| = r^{n - g_1}(1 + r)^{g_1}.\]
If we had \(g_1 = 0\), we would have \(A_{11} = 0\), and so also \(A_{\alpha\beta} = A_{\alpha 1} A_{11} A_{1\beta} = 0\). Therefore \(g_1 > 0\), and one can determine \(P\) in such a way that \(P^{-1}A_{11}P\) becomes a matrix in which \(c_{11} = \cdots = c_{g_1, g_1} = 1\) and all other elements are equal to zero. We imagine \(X\) replaced by \(P^{-1}XP\), and so assume that \(A_{11}\) is itself that matrix. Now \(A_{11} A_{22} = A_{22} A_{11} = 0\), and hence in \(A_{22}\) the elements of the first \(g_1\) rows and columns are all zero, so that \(A_{22}\) can also be regarded as a matrix of degree \(n - g_1\) and transformed as such. Consequently a matrix \(P\) of degree \(n\), in which the elements of the first \(g_1\) rows and columns agree with the corresponding ones of \(A_{11}\), can be determined in such a way that in \(P^{-1}A_{22}P\) we have \(c_{g_1 + 1, g_1 + 1} = \cdots = c_{g_1 + g_2, g_1 + g_2} = 1\), while all other elements vanish. Then in \(A_{12} = A_{11} A_{12} A_{22}\) the only elements that are not necessarily zero are those that the rows \(1,\penalty300  2,\penalty300  \cdots g_1\) have in common with the columns \(g_1 + 1,\penalty300  g_1 + 2,\penalty300  \cdots g_1 + g_2\). After these transformations have been carried out, we have
\[A_{11} = \begin{array}{cccc} B_{11} & N_{12} & N_{13} & \cdots \\ N_{21} & N_{22} & N_{23} & \cdots \\ N_{31} & N_{32} & N_{33} & \cdots \\ \dots & \dots & \dots & \dots \end{array}, \quad A_{12} = \begin{array}{cccc} N_{11} & B_{12} & N_{13} & \cdots \\ N_{21} & N_{22} & N_{23} & \cdots \\ N_{31} & N_{32} & N_{33} & \cdots \\ \dots & \dots & \dots & \dots \end{array}, \cdots,\]
where \(B_{\alpha\beta}\) is a matrix of \(g_\alpha\) rows and \(g_\beta\) columns, and \(N_{\alpha\beta}\) a matrix of the same kind whose elements all vanish. \(B_{\alpha\alpha}\) is the principal matrix of degree \(g_\alpha\). From \(A_{\alpha\beta} A_{\beta\gamma} = A_{\alpha\gamma}\) it follows that \(B_{\alpha\beta} B_{\beta\gamma} = B_{\alpha\gamma}\). Thus \(B_{12} B_{21} = B_{11}\). So if we had \(g_2 < g_1\), the determinant of \(B_{11}\) would have to vanish. In the same way it follows from \(B_{21} B_{12} = B_{22}\) that \(g_2 \leq g_1\). Hence \(g_1 = g_2 = g_3 = \cdots = g\), and \(n = fg\). For if we had \(n > fg\), the last rows and columns of \(X\) would consist of nothing but zeros. If \(B\) is the principal matrix of degree \(g\), then \(B_{\alpha\alpha} = B\) and \(B_{\alpha\beta} B_{\beta\alpha} = B\). Consequently \(B_{\alpha\beta}\) and \(B_{\beta\alpha}\) are reciprocal matrices of degree \(g\), and their \NFolio{F96}{486}determinants are different from zero. Let \(N\) be a matrix of \(g^2\) vanishing elements. Then the determinant of the matrix of degree \(n\)
\[L = \begin{array}{cccc} B_{11} & N & N & \cdots \\ N & B_{12} & N & \cdots \\ N & N & B_{13} & \cdots \\ \dots & \dots & \dots & \dots\end{array}\]
is different from zero, and we have
\[L^{-1} = \begin{array}{cccc} B_{11} & N & N & \cdots \\ N & B_{21} & N & \cdots \\ N & N & B_{31} & \cdots \\ \dots & \dots & \dots & \dots \end{array}.\]

The matrix \(LA_{\alpha\beta}L^{-1}\) differs from \(A_{\alpha\beta}\) only in that \(B_{\alpha\beta}\) is replaced by \(B_{1\alpha} B_{\alpha\beta} B_{\beta 1} = B_{11} = B\). Therefore \(LXL^{-1} = V\), and with this the assertion made above is proved.

\Head{\SecMark{F96-s2}{§ 2}§ 2.}
If \((x_{PQ^{-1}})\) is the matrix of the group \(\mathfrak{H}\) of order \(h\), and if\FA{q-F96-2-1}
\[z_R = \sum x_P y_Q \qquad (PQ = R), \tag{1.}\]
then \((z_{PQ^{-1}}) = (x_{PQ^{-1}})(y_{PQ^{-1}})\). Let
\[X = (x_{\varkappa\lambda}) \qquad (\varkappa, \lambda = 1, 2, \cdots n)\]
be a matrix of degree \(n\) whose determinant does not vanish, and whose \(n^2\) elements \(x_{\varkappa\lambda}\) are linear functions of the \(h\) variables \(x_R\). Let it become \(Y\) or \(Z\) when \(x_R\) is replaced by \(y_R\) or \(z_R\). If then \(Z = XY\) under the condition \Go{en-q-F96-2-1}{(1.)}, \(X\) is called \emph{a matrix belonging to the group \(\mathfrak{H}\)}.

Let \(\Phi,\penalty300  \Phi',\penalty300  \cdots\) be distinct prime factors of the determinant \(\Theta\) of the group \(\mathfrak{H}\), let \(f,\penalty300  f',\penalty300  \cdots\) be their degrees, \(\chi(R),\penalty300  \psi(R),\penalty300  \cdots\) their characters, \(\chi'(R) = \chi(R^{-1}),\penalty300  \psi'(R) = \psi(R^{-1}),\penalty300  \cdots\) the conjugate characters. Then by \emph{Primfactoren}, \Go{en-F92-s8}{§ 8}
\[\Phi(\varepsilon + u\,\frac{f}{h}\,\chi') = (1 + u)^f, \quad \Phi(\varepsilon + u\,\frac{f'}{h}\,\psi') = 1, \cdots. \tag{2.}\]
If we set \(x_R = \frac{f}{h}\,\chi'(R)\), let \(X = A\); if we set \(x_R = \frac{f'}{h}\,\psi'(R)\), let \(X = B\), and so on. Then
\[\sum \frac{f}{h}\,\chi'(P)\,\frac{f}{h}\,\chi'(Q) = \frac{f}{h}\,\chi'(R), \quad \sum \frac{f}{h}\,\chi'(P)\,\frac{f'}{h}\,\psi'(Q) = 0 \qquad (PQ = R),\]
and hence \(A^2 = A\), \(B^2 = B\), \(AB = BA = 0\). Since
\[\sum \frac{f}{h}\,\chi'(P) x_Q = \sum x_P\,\frac{f}{h}\,\chi'(Q) \qquad (PQ = R),\]
\NFolio{F96}{487}\(A\) (and likewise \(B,\penalty300  C,\penalty300  \cdots\)) commutes with every matrix \(X\). Finally, because
\[\frac{f}{h}\,\chi'(R) + \frac{f'}{h}\,\psi'(R) + \cdots = \varepsilon_R\]
when the sum is extended over all \(k\) characters of \(\mathfrak{H}\), we have\FA{q-F96-2-3}
\[A + B + C + \cdots = E. \tag{3.}\]
Hence
\[(E + uAX)(E + uBX)(E + uCX) \cdots = E + u(A + B + C + \cdots)X = E + uX.\]
All other terms in the expansion of the symbolic product in powers of \(u\) vanish, because \(AXBX = ABXX = 0\). Consequently we also have\FA{q-F96-2-4}
\[|E + uAX|\,|E + uBX| \cdots = |E + uX|. \tag{4.}\]
But this determinant, because \(X\) is a matrix belonging to the group \(\mathfrak{H}\), is a product of powers of the prime functions \(\Phi(\varepsilon + ux),\penalty300  \Phi'(\varepsilon + ux),\penalty300  \cdots\). Therefore we also have
\[|E + uAX| = \Phi(\varepsilon + ux)^s\, \Phi'(\varepsilon + ux)^t \cdots.\]
But we must have \(t = 0\). For if we set \(x_R = \frac{f'}{h}\,\psi'(R)\), and so \(X = B\), then \(AX = AB = 0\), and so the determinant on the left becomes equal to 1. On the right, however, \(\Phi'(\varepsilon + u\,\frac{f'}{h}\,\psi') = (1 + u)^{f'}\). Consequently\FA{q-F96-2-5}
\[|E + uAX| = \Phi(\varepsilon + ux)^s, \qquad |E + uBX| = \Phi'(\varepsilon + ux)^{s'}, \cdots\tag{5.}\]
and hence by \Go{en-q-F96-2-4}{(4.)}
\[|X| = \Phi(x)^s\, \Phi'(x)^{s'} \cdots, \tag{6.}\]
and
\[n = fs + f's' + \cdots.\]

If in equation \Go{en-q-F96-2-5}{(5.)} we set \(x_R = \frac{f}{h}\,\chi'(R)\), and so \(X = A\), we obtain\FA{q-F96-2-7}
\[|E + uA| = (1 + u)^{fs}, \qquad |uE - A| = (u - 1)^{fs} u^{n - fs}. \tag{7.}\]
Since \(A^2 = A\), the elementary divisors of this determinant are all linear. Hence the rank of \(A\) is equal to \(r = fs\), and the principal minors of order \(r\) of \(A\) are not all zero, since their sum is equal to 1. If \(s = 0\), then \(r = 0\) and consequently \(A = 0\). In the sum \Go{en-q-F96-2-3}{(3.)}, therefore, the only matrices \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) that really occur are those formed from the characters \(\chi\) of prime functions \(\Phi\) that divide \(|X|\). If, for example, \(|X|\) is a power of \(\Phi\), then \(A = E\). Let
\[|a_{\varkappa\lambda}| \qquad (\varkappa, \lambda = \alpha_1, \alpha_2, \cdots \alpha_r)\tag{8.}\]
\NFolio{F96}{488}be a principal minor of order \(r\) of \(A\) that is different from zero. Let \(r' = f's'\) be the rank of \(B\) and let
\[|b_{\varkappa\lambda}| \qquad (\varkappa, \lambda = \beta_1, \beta_2, \cdots \beta_{r'})\]
be a principal minor of order \(r'\) of \(B\) that is different from zero, and so on.

Let \(M\) be the matrix of degree \(n = r + r' + \cdots\) whose \(n\) rows are obtained from the row
\[a_{\lambda, \alpha_1} \cdots a_{\lambda, \alpha_r}, b_{\lambda, \beta_1}, \cdots b_{\lambda, \beta_{r'}}, \cdots\]
by setting \(\lambda = 1,\penalty300  2,\penalty300  \cdots n\). Likewise let \(L'\) be the matrix
\[a_{\alpha_1, \varkappa}, \cdots a_{\alpha_r, \varkappa}, b_{\beta_1, \varkappa}, \cdots b_{\beta_{r'}, \varkappa} \cdots,\]
and \(L\) the conjugate matrix. Then I form the matrix \(LXM\). If \(\varrho\) and \(\sigma\) are two of the indices \(1,\penalty300  2,\penalty300  \cdots r\), the \(\sigma\)th element of the \(\varrho\)th row is
\[\sum\limits_{\varkappa, \lambda} a_{\alpha\varkappa}\, x_{\varkappa\lambda}\, a_{\lambda\beta},\]
where \(\alpha = \alpha_\varrho\) and \(\beta = \alpha_\sigma\). This is an element of the matrix \(AXA = XAA = XA = AX\), and so is equal to
\[\xi_{\alpha\beta} = \sum\limits_{\lambda} a_{\alpha\lambda} x_{\lambda\beta} = \sum\limits_{\lambda} x_{\alpha\lambda} a_{\lambda\beta}\tag{9.}\]
and arises from \(x_{\alpha\beta}\) when \(x_R\) is replaced there by
\[\xi_R = \sum\limits_{S} \frac{f}{h}\,\chi'(RS^{-1}) x_S.\tag{10.}\]
If \(\varrho\) is one of the numbers \(1,\penalty300  2,\penalty300  \cdots r\), and \(\sigma\) one of the numbers \(1,\penalty300  2,\penalty300  \cdots r'\), the \((r + \sigma)\)th element of the \(\varrho\)th row is
\[\sum\limits_{\varkappa, \lambda} a_{\alpha\varkappa}\, x_{\varkappa\lambda}\, b_{\lambda\beta},\]
where \(\alpha = \alpha_\varrho, \beta = \beta_\sigma\). This is an element of the matrix \(AXB = XAB = 0\). Consequently \(LXM\) decomposes into submatrices of degrees \(r,\penalty300  r',\penalty300  \cdots\), the first of which is formed by the \(r^2\) elements
\[(\xi_{\varkappa\lambda}) \qquad (\varkappa, \lambda = \alpha_1, \alpha_2, \cdots \alpha_r).\]
In it \(x_E\) is multiplied by the matrix
\[N_1 = (a_{\varkappa\lambda}) \qquad (\varkappa, \lambda = \alpha_1, \alpha_2, \cdots \alpha_r),\]
whose determinant does not vanish. Likewise let
\[N_2 = (b_{\varkappa\lambda}) \qquad (\varkappa, \lambda = \beta_1, \beta_2, \cdots \beta_{r'})\]
and
\[N = \begin{array}{cccc} N_1 & 0 & 0 & \cdots \\ 0 & N_2 & 0 & \cdots \\ 0 & 0 & N_3 & \cdots \\ \dots & \dots & \dots & \dots.\end{array}\]
\NFolio{F96}{489}Then \(LXMN^{-1} = Z\) also decomposes into submatrices of degrees \(r,\penalty300  r',\penalty300  \cdots\), the first of which is\FA{q-F96-2-11}
\[(\xi_{\varkappa\lambda})(a_{\varkappa\lambda})^{-1} \qquad (\varkappa, \lambda = \alpha_1, \alpha_2, \cdots \alpha_r). \tag{11.}\]
In the matrix \(Z\), therefore, \(x_E\) is multiplied by the principal matrix \(E\). If we now set \(x_R = \varepsilon_R\), and so \(X = E\), then \(Z = E\) as well, and hence \(LMN^{-1} = E\). Therefore \(|L|\) and \(|M|\) are different from zero, and \(MN^{-1} = L^{-1}\). Consequently \(Z = LXL^{-1}\) is a matrix belonging to the group \(\mathfrak{H}\), and so is each of the submatrices, such as \Go{en-q-F96-2-11}{(11.)}, into which it decomposes.

The matrix \(A\) has rank \(r\). By \emph{Primfactoren}, \Go{en-F92-s11}{§ 11}, the determinants of order \(r\) of the matrix \(AX = XA\) are therefore in the same ratios as the corresponding ones of the matrix \(A\), and so differ from one another only by constant factors. Now by \Go{en-q-F96-2-5}{(5.)} and \Go{en-q-F96-2-7}{(7.)} the sum of the principal minors of order \(r\) is equal to \(\Phi(x)^s\) for \(AX\) and equal to 1 for \(A\). Consequently the determinant of the matrix \Go{en-q-F96-2-11}{(11.)} is equal to \(\Phi(x)^s\).

\Head{\SecMark{F96-s3}{§ 3}§ 3.}
The matrix \((x_{PQ^{-1}})\) of the group \(\mathfrak{H}\) I transformed, in \emph{Darstellung}, \Go{en-F96-s5}{§ 5}, into an equivalent one that decomposes into \(f\) submatrices\FA{q-F96-3-1}
\[(u_{\alpha\beta}) \qquad (\alpha, \beta = 1, 2 \cdots f)\tag{1.}\]
of degree \(f\), equal to one another, into \(f'\) submatrices\FA{q-F96-3-2}
\[(u'_{\alpha\beta}) \qquad (\alpha, \beta = 1, 2, \cdots f')\tag{2.}\]
of degree \(f'\), equal to one another, and so on. The \(f^2 + f'^2 + \cdots = h\) elements \(u_{\alpha\beta},\penalty300  u'_{\alpha\beta},\penalty300  \cdots\) of these matrices are \(h\) linear functions, independent of one another, of the \(h\) variables \(x_R\). Their determinants are
\[|u_{\alpha\beta}| = \Phi(x), |u'_{\alpha\beta}| = \Phi'(x), \cdots.\]
In the same way the matrix \(X\) belonging to the group \(\mathfrak{H}\) that was considered in the previous section can be transformed into an equivalent one that decomposes into \(s\) submatrices \Go{en-q-F96-3-1}{(1.)}, into \(s'\) submatrices \Go{en-q-F96-3-2}{(2.)}, and so on.

If \(|X|\) is divisible by several distinct prime functions \(\Phi,\penalty300  \Phi',\penalty300  \cdots\), then by \Go{en-F96-s2}{§ 2} \(X\) can be transformed into a decomposed matrix in which each submatrix has a power of one prime function as its determinant. It is therefore enough to prove the assertion for the case that \(|X| = \Phi^s\) is a power of one prime function \(\Phi\).

The \(h\) variables \(x_R\) are linear functions of the \(h\) variables \(u_{\alpha\beta},\penalty300  u'_{\alpha\beta},\penalty300  \cdots\). If the elements \(x_{\varkappa\lambda}\) of \(X\) are expressed by these, then \(\Phi\), and so also \(|X|\), depends only on the \(f^2\) variables \(u_{\alpha\beta}\). But that each of the \(n^2\) elements \(x_{\varkappa\lambda}\) also depends only on these quantities follows from the developments of \Go{en-F96-s2}{§ 2}. According \NFolio{F96}{490}to these, in the present case \(A = E\), so \(X = XA\), accordingly \(x_{\varkappa\lambda} = \xi_{\varkappa\lambda}\), and hence \(x_{\varkappa\lambda}\) can be represented as a function of the \(h\) variables \(\xi_R\). Among these there are exactly \(f^2\) linearly independent ones. On the other hand, \(\Phi\) can be represented by the \(f^2\) mutually independent variables \(u_{\alpha\beta}\), and cannot be transformed by a linear substitution into a function of fewer than \(f^2\) variables. Consequently the \(h\) quantities \(\xi_R\), and hence also the \(n^2\) quantities \(x_{\varkappa\lambda}\), are linear functions of the \(f^2\) variables \(u_{\alpha\beta}\).

When \(x_R\) is replaced by \(y_R\) or \(z_R\), let \(u = (u_{\alpha\beta})\) become \((v)\) or \((w)\), and \(X\) become \(Y\) or \(Z\). Then \(w = uv\) and \(Z = XY\), provided \(z_R\) is defined by equation \Go{en-q-F96-2-1}{(1.)}, \Go{en-F96-s2}{§ 2}. The elements \(x_{\varkappa\lambda}\) of \(X\) are thus linear functions of the elements \(u_{\alpha\beta}\) of \(u\) such that \(Z = XY\) when \(w = uv\). That the asserted transformation of \(X\) is possible therefore follows from the developments of \Go{en-F96-s1}{§ 1}.

In this proof we could also have done without the theorems of \Go{en-F96-s2}{§ 2}, and would only have had to give the theorems of \Go{en-F96-s1}{§ 1} a somewhat more general form. Instead of one matrix \(u\) one can start from several matrices \(u,\penalty300  u',\penalty300  \cdots\) of degrees \(f,\penalty300  f',\penalty300  \cdots\), whose \(f^2 + f'^2 + \cdots\) elements are all variables independent of one another. The elements of the matrix \(X\) are then linear functions of all these variables, and \(Z = XY\) when simultaneously \(w = uv,\penalty300  w' = u'v',\penalty300  \cdots\). Still, the transformation carried out in \Go{en-F96-s2}{§ 2} is also of interest in itself, because all it requires is knowledge of the characters.

\Head{\SecMark{F96-s4}{§ 4}§ 4.}
Every prime factor \(\Phi\) of degree \(f\) of the group determinant \(\Theta\) can be represented as a determinant of order \(f\) whose elements are \(f^2\) mutually independent linear functions of the \(h\) variables \(x_R\). This representation can be chosen in such a way that the elements of the determinant form a matrix belonging to the group \(\mathfrak{H}\). The \(f\)th power of \(\Phi\) I expressed (\emph{Darstellung}, \Go{en-F96-s3}{§ 3}) by a determinant of order \(f^2\). This representation is distinguished by the fact that its elements are all obtained from the linear function \(\sum \chi(R) x_R\) by permuting the \(h\) variables \(x_R\) in a particular way. Every determinant of order \(f^2\) formed from the elements of the matrix
\[\sum\limits_{R} \chi(R) x_{PRQ^{-1}}\tag{1.}\]
is equal to \(\Phi^f\) up to a constant factor.

I will now show that the determinant of order \(f\) that is equal to \(\Phi\) can also be brought to a similar form. To determine \NFolio{F96}{491}this determinant, too, it is enough to compute one single linear function \(\sum a_{R^{-1}} x_R\). Then every determinant of order \(f\) of the matrix
\[x_{P, Q} = \sum\limits_{R} a_{R^{-1}}\, x_{PRQ^{-1}}\tag{2.}\]
is equal to \(\Phi\) up to a constant factor. But while the character \(\chi(R)\) is completely determined by the prime function \(\Phi\), the \(h\) quantities \(a_R\) can be chosen in infinitely many ways, apart from the case \(f = 1\), where the two representations coincide. The reason is that \(\chi(PQ) = \chi(QP)\), while the quantities \(a_R\) do not satisfy this condition.

To arrive at this representation of \(\Phi\), I need some lemmas on matrices, which are known, it is true, but will be briefly developed here. For convenience of presentation I denote by the signs \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) not only matrices of degree \(h\) but at the same time bilinear forms whose coefficients are the elements of those matrices, as in my paper \emph{\Go{en-F12}{Über lineare Substitutionen und bilineare Formen}}, \textsc{Crelle's} Journal vol. 84. The following theorems hold for an arbitrary matrix \(K\) (loc. cit. § 13), but will be derived here only for one whose characteristic determinant \(|uE - K|\) has only linear elementary divisors. Then one can determine a substitution \(P\) (that is, a matrix \(P\) with nonvanishing determinant) in such a way that the bilinear form \(P^{-1}KP\) takes the normal form
\[\varrho(u_1 v_1 + \cdots + u_f v_f) + \varrho'\, (u_{f+1} v_{f+1} + \cdots + u_{f+f'} v_{f+f'}) + \cdots.\]
Here \(\varrho,\penalty300  \varrho',\penalty300  \cdots\) are the distinct roots of that characteristic equation, \(\varrho\) being an \(f\)-fold root, \(\varrho'\) an \(f'\)-fold root, and so on. Since the elementary divisors of \(|uE - K|\) that vanish for \(u = \varrho\) are all linear, the expansion\FA{q-F96-4-3}
\[(uE - K)^{-1} = \frac{A}{u - \varrho} + \cdots\tag{3.}\]
begins with the \((-1)\)th power of \(u - \varrho\). From the normal form it is evident that \(P^{-1}AP = u_1 v_1 + \cdots + u_f v_f\). Hence \(A\) has rank \(f\), satisfies the equation\FA{q-F96-4-4}
\[A^2 = A, \tag{4.}\]
and we have
\[|E + uA| = (u + 1)^f. \tag{5.}\]
Consequently the sum of the principal minors of order \(f\) of \(A\) is equal to 1. In the matrix \(A\), in which the minors of order \((f + 1)\) all vanish, the principal minors of order \(f\) therefore cannot all be zero. If, \NFolio{F96}{492}further,
\[(uE - K)^{-1} = \frac{B}{u - \varrho'} + \cdots,\]
then \(P^{-1}BP = u_{f+1} v_{f+1} + \cdots + u_{f+f'} v_{f+f'}\), and consequently
\[AB = BA = 0. \tag{6.}\]

These theorems can also be reached without using the normal form, by the following considerations. By squaring equation \Go{en-q-F96-4-3}{(3.)} on the one hand, and differentiating it with respect to \(u\) on the other, one obtains the two relations
\[(uE - K)^{-2} = \frac{A^2}{(u - \varrho)^2} + \cdots, \qquad -(uE - K)^{-2} = -\frac{A}{(u - \varrho)^2} + \cdots,\]
from which the property \Go{en-q-F96-4-4}{(4.)} follows at once. (Cf. \textsc{Weierstrass}, Monatsber. 1858, p. 215).

From the identical equation
\[(uE - K)\left((uE - K)^{-1} - (vE - K)^{-1}\right)(vE - K) = (vE - K) - (uE - K) = (v - u)E\]
follows the relation
\[-\frac{(uE - K)^{-1} - (vE - K)^{-1}}{u - v} = (uE - K)^{-1}(vE - K)^{-1}.\]
If these expressions are expanded in ascending powers of \(u - \varrho\) and \(v - \varrho'\), one obtains
\[-\frac{1}{(u - \varrho) - (v - \varrho') + (\varrho - \varrho')}\left(\frac{A}{u - \varrho} + \cdots - \frac{B}{v - \varrho'} - \cdots\right) = \frac{AB}{(u - \varrho)(v - \varrho')} + \cdots.\]
If \(u - \varrho\) and \(v - \varrho'\) are sufficiently small, only positive powers of \(u - \varrho\) and \(v - \varrho'\) occur in the expansion of the first factor of the left-hand side, and consequently on the left no negative power of \(u - \varrho\) is found multiplied by a negative one of \(v - \varrho'\). Therefore \(AB = 0\).

Since \((uE - K)^{-1}\) is a proper rational function of \(u\), we have
\[(uE - K)^{-1} = \frac{A}{u - \varrho} + \frac{B}{u - \varrho'} + \cdots. \tag{7.}\]
If both sides of this equation are expanded in descending powers of \(u\), comparison of the coefficients gives
\[E = A + B + C + \cdots, \qquad K = \varrho A + \varrho' B + \varrho'' C + \cdots. \tag{8.}\]

That, finally, the rank of \(A\) is equal to \(f\) can be seen as follows. If \(\psi(u) = (u - \varrho)(u - \varrho')(u - \varrho'') \cdots\), then \(\psi(K) = 0\) is the equation of lowest degree that \(K\) satisfies. If then
\[\frac{\psi(u) - \psi(v)}{u - v} = \psi(u, v),\]
\NFolio{F96}{493}we also have
\[\frac{\psi(u)E - \psi(K)}{uE - K} = \psi(u, K),\]
and so
\[(uE - K)^{-1} = \frac{\psi(u, K)}{\psi(u)}.\]
Therefore
\[A = \frac{\psi(\varrho, K)}{\psi'(\varrho)} = g(K),\]
where
\[\psi'(\varrho) g(v) = \psi(\varrho, v) = \frac{\psi(v)}{v - \varrho} = (v - \varrho')(v - \varrho'') \cdots.\]
Hence \(g(\varrho) = 1\), \(g(\varrho') = 0\), \(g(\varrho'') = 0, \cdots\).

Now it follows from \Go{en-q-F96-4-3}{(3.)} that
\[\left((\varrho E - K) + (u - \varrho)E\right)\left(\frac{A}{u - \varrho} + \cdots\right) = E,\]
and hence\FA{q-F96-4-9}
\[(\varrho E - K)A = 0. \tag{9.}\]
Since the determinant \(|uE - K|\) has \(f\) linear elementary divisors \(u - \varrho\), the rank of the matrix \(\varrho E - K\) is equal to \(h - f\). By equation \Go{en-q-F96-4-9}{(9.)}, therefore, the rank of the matrix \(A\) can be at most equal to \(f\). It must be equal to \(f\) if among the various columns of \(A\) there are \(f\) independent solutions of the linear equations
\[(\varrho e_{\alpha 1} - k_{\alpha 1}) v_1 + (\varrho e_{\alpha 2} - k_{\alpha 2}) v_2 + \cdots + (\varrho e_{\alpha h} - k_{\alpha h}) v_h = 0,\]
that is, if it can be shown: If \(X\) is any solution of the equation \((\varrho E - K)X = 0\), then \(Y\) can be determined in such a way that \(X = AY\). Now it follows from \(KX = \varrho X\) that \(K^2 X = \varrho KX = \varrho^2 X,\penalty300  \cdots,\penalty300  K^n X = \varrho^n X\), and so also \(g(K)X = g(\varrho)X\), if \(g(v)\) is a polynomial in \(v\). If, as above, \((v - \varrho)\psi'(\varrho) g(v) = \psi(v)\), then \(g(K) = A\), \(g(\varrho) = 1\), and so \(AX = X\), which proves the assertion.

\Head{\SecMark{F96-s5}{§ 5}§ 5.}
In the group matrix \(X = (x_{PQ^{-1}})\) I give the \(h\) independent variables \(x_R\) constant values \(x_R = k_R\) such that the \(f + f' + \cdots\) roots \(\varrho\), \(\varrho'\), \(\cdots\) of the equation \(\Phi(k - u\varepsilon)\Phi'(k - u\varepsilon) \cdots = 0\) are all different from one another. If then \(\varrho\) is a root of the equation \(\Phi(k - u\varepsilon) = 0\) of degree \(f\), the characteristic determinant of the matrix \(K = (k_{PQ^{-1}})\) has \(f\) linear elementary divisors \(u - \varrho\). If now, expanded in powers of \(u - \varrho\) (or \(u - \varrho', \cdots\)),
\[(uE - K)^{-1} = \frac{A}{u - \varrho} + \cdots = \frac{B}{u - \varrho'} + \cdots, \tag{1.}\]
\NFolio{F96}{494}then the matrices \(A,\penalty300  B,\penalty300  \cdots\) show the same symmetry relations as \(X\), that is, one can set \(A = (a_{PQ^{-1}}), B = (b_{PQ^{-1}}) \cdots\). Then \(A^2 = A, AB = 0\), and so\FA{q-F96-5-2}
\[\sum a_P a_Q = a_R \qquad (PQ = R)\tag{2.}\]
and\FA{q-F96-5-3}
\[\sum a_P b_Q = 0 \qquad (PQ = R). \tag{3.}\]
The matrix \(A\) has rank \(f\) and is a polynomial in \(K\), \(A = g(K)\), where \(g(\varrho) = 1\), but \(g(\varrho') = 0\) for every other root. If, then, \(\varrho\), \(\varrho_1\), \(\cdots\) \(\varrho_{f-1}\) are the roots of the equation \(\Phi(k - u\varepsilon) = 0\), then \(g(\varrho) = 1,\penalty300  g(\varrho_1) = 0,\penalty300  \cdots g(\varrho_{f-1}) = 0\) are those of the equation \(\Phi(a - u\varepsilon) = 0\), as I showed in \emph{Primfactoren}, \Go{en-F92-s3}{§ 3}.

Accordingly\FA{q-F96-5-4}
\[\Phi(a + u\varepsilon) = u^{f-1}(u + 1), \quad \Phi'(a + u\varepsilon) = u^{f'}, \quad \Phi''(a + u\varepsilon) = u^{f''}, \cdots. \tag{4.}\]
If \(x_{PQ} = x_{QP}\), then \(\Phi(x)\) is equal to the \(f\)th power of a linear function of the variables \(x_R\). By the first equation, therefore, the quantities \(a_R\) cannot have that property if \(f > 1\).

Now the sum of the roots of the equation \(\Phi(x - u\varepsilon) = 0\) is equal to \(\sum \chi(R) x_R\). Therefore, if \(\psi\) denotes any one of the \(k - 1\) characters different from \(\chi\), we have\FA{q-F96-5-5}
\[\sum\limits_{R} \chi(R) a_R = 1, \qquad \sum\limits_{R} \psi(R) a_R = 0. \tag{5.}\]
A system of \(h\) quantities \(a_R\) that satisfies equations \Go{en-q-F96-5-2}{(2.)} and \Go{en-q-F96-5-5}{(5.)} I call a \emph{determining system of values} of the prime function \(\Phi\) or of the corresponding primitive representation of the group \(\mathfrak{H}\).

If \(R\) runs through the \(h_\varrho\) elements of the \(\varrho\)th class, let
\[\sum\limits_{(\varrho)} a_R = h_\varrho a_\varrho.\]
Since \(\chi(R)\) has the same value \(\chi_\varrho\) for these \(h_\varrho\) elements, it follows from \Go{en-q-F96-5-5}{(5.)} that
\[\sum\limits_{\varrho} h_\varrho \chi_\varrho a_\varrho = 1, \qquad \sum h_\varrho \psi_\varrho a_\varrho = 0.\]
But by these \(k\) equations the \(k\) quantities \(a_\varrho\) are completely determined. According to \emph{Gruppencharaktere}, \Go{en-F91-s3}{§ 3}, they are satisfied by the values
\[a_\varrho = \frac{1}{h} \chi_{\varrho'}.\]
Hence\FA{q-F96-5-6}
\[\sum\limits_{(\varrho)} a_R = \frac{h_\varrho}{h} \chi_{\varrho'}, \qquad \sum\limits_{S} a_{S^{-1}RS} = \chi(R^{-1}). \tag{6.}\]
For example,\FA{q-F96-5-7}
\[a_E = \frac{f}{h}. \tag{7.}\]
\NFolio{F96}{495}The \(k\) linear equations \Go{en-q-F96-5-5}{(5.)} are fully equivalent to the \(k\) linear equations \Go{en-q-F96-5-6}{(6.)}. But equations \Go{en-q-F96-5-2}{(2.)} and \Go{en-q-F96-5-5}{(5.)}, by which we have defined a determining system of values \(a_R\) of the prime function \(\Phi\), are also equivalent to equations \Go{en-q-F96-5-2}{(2.)} and \Go{en-q-F96-5-4}{(4.)}. For above we obtained \Go{en-q-F96-5-5}{(5.)} from \Go{en-q-F96-5-4}{(4.)}. But if we use the notation of \emph{Primfactoren}, \Go{en-F92-s1}{§ 1}, \Go{en-q-F92-1-6}{(6.)}, then by \Go{en-q-F96-5-2}{(2.)} \(a_R^{(2)} = a_R\), and so also \(a_R^{(n)} = a_R\). Now the sum of the \(n\)th powers of the roots of the equation \(\Phi(a - u\varepsilon) = 0\) is equal to
\[\sum\limits_{R} \chi(R) a_R^{(n)} = \sum\limits_{R} \chi(R) a_R = 1,\]
and since the roots are fully determined by the sums of their powers, one of them is 1 and the other \(f - 1\) are zero. In the same way one sees that the \(f'\) roots of the equation \(\Phi'(a - u\varepsilon) = 0\) all vanish. Therefore, for the determinant of order \(h\), we have
\[|a_{PQ^{-1}} + u\varepsilon_{PQ^{-1}}| = (u + 1)^f u^{h-f}.\]
Because of the equation \(A^2 = A\) its elementary divisors are all linear. Hence the matrix \(A\) has rank \(f\) and the matrix \(A - E\) has rank \(h - f\).

If \(H\) is a fixed and \(R\) a variable element of \(\mathfrak{H}\), and if one sets (independently of the notation used in equation \Go{en-q-F96-5-3}{(3.)}) \(b_R = a_{H^{-1}RH}\), then the \(h\) quantities \(b_R\) satisfy equations \Go{en-q-F96-5-2}{(2.)} and \Go{en-q-F96-5-5}{(5.)}, and so form a determining system of values of the function \(\Phi\). If, more generally, \(v_R\) are \(h\) independent variables, and if \(V = (v_{PQ^{-1}})\) and \(V^{-1}AV = B = (b_{PQ^{-1}})\), then the \(h\) quantities \(b_R\) form such a system of values (\emph{Primfactoren}, \Go{en-F92-s1}{§ 1}, \Go{en-q-F92-1-9}{(9.)}). As I will now show, every such system of values is obtained in this way, that is, by taking for \(V\) every group matrix with nonvanishing determinant.

If in the group matrix \(X = (x_{PQ^{-1}})\) the \(h\) quantities \(x_R\) are independent variables, then one can (\emph{D.} \Go{en-F93-s5}{§ 5}) determine a constant matrix \(L\) (whose \(h^2\) elements are independent of the variables \(x_R\), and whose determinant does not vanish) in such a way that \(L^{-1}XL = Z\) decomposes into \(f\) matrices \(Z_1,\penalty300  Z_2,\penalty300  \cdots Z_f\) of degree \(f\) that agree in their elements, into \(f'\) matrices \(Z_{f+1}, \cdots Z_{f+f'}\) of degree \(f'\), and so on. The \(f^2 + f'^2 + \cdots = h\) elements of the matrices \(Z_1,\penalty300  Z_{f+1},\penalty300  \cdots\) are \(h\) mutually independent linear functions of the \(h\) variables \(x_R\). If, therefore, \(C\) is any matrix that decomposes in the same way as \(Z\), and for which \(C_1 = C_2 = \cdots C_f,\penalty300  C_{f+1} = \cdots C_{f+f'},\penalty300  \cdots\), then \(LCL^{-1}\) can be obtained from \(X\) by giving the variables \(x_R\) particular values. The characteristic determinant of \(Z_1\) is \(\Phi(x - u\varepsilon)\), that of \(Z_{f+1}\) is \(\Phi'(x - u\varepsilon)\), and so on. The signs \(L\), \(Z\), \(C\) do not denote group matrices here.

When one sets \(x_R = a_R\), let \(Z\) and \(Z_\lambda\) become \(C\) and \(C_\lambda\). Since \(A^2 = A\), the elementary divisors of \(|uE - A|\) are all \NFolio{F96}{496}linear, and so are those of \(|uE - C|\). But if a determinant decomposes into parts, its elementary divisors are those of the individual parts taken together. Consequently the elementary divisors of
\[|uE_1 - C_1| = (u - 1) u^{f-1}\]
are linear too. Now let \(B = (b_{PQ^{-1}})\) be a second matrix whose elements satisfy conditions \Go{en-q-F96-5-2}{(2.)} and \Go{en-q-F96-5-6}{(6.)}. Then \(L^{-1}BL = D\) decomposes correspondingly into the parts \(D_1,\penalty300  D_2,\penalty300  \cdots\), and \(uE_1 - C_1\) and \(uE_1 - D_1\) agree in their elementary divisors. Therefore one can determine a matrix \(M_1\) with nonvanishing determinant in such a way that \(M_1^{-1} C_1 M_1 = D_1\). If \(M_2, \cdots M_f\) agree with \(M_1\) in their elements, then also \(M_2^{-1} C_2 M_2 = D_2\), and so on. Determine \(M_{f+1},\penalty300  M_{f+2},\penalty300  \cdots\) in the same way, and put the matrix \(M\) together from these parts. Then \(LML^{-1} = K\) is a group matrix, and from \(M^{-1}CM = D\) it follows that
\[(LML^{-1})^{-1}(LCL^{-1})(LML^{-1}) = LDL^{-1}\]
or \(K^{-1}AK = B\).

Now it is also easy to give the most general group matrix \(V\) that transforms \(A\) into \(B\). For if \(u_R\) are \(h\) independent variables, and if \(U = (u_{PQ^{-1}})\), then
\[V = AUB + (E - A)U(E - B). \tag{8.}\]
For from the equations \(A^2 = A\) and \(B^2 = B\) it follows that \(AV = AUB\) and \(VB = AUB\), and so \(AV = VB\). If, further, \(K\) is any given group matrix that satisfies the condition \(K^{-1}AK = B\), then one can give the variables \(u_R\) values such that \(V = K\). For then \(AK = KB, (E - A)K = K(E - B)\). So if one sets \(U = K\), one gets
\[\begin{aligned} V = A(KB) + (E - A)\left(K(E - B)\right) &= A(AK) + (E - A)\left((E - A)K\right) \\ &= AK + (E - A)K = K. \end{aligned}\]

Now I proved above that there exists a group matrix \(K\) whose determinant does not vanish and which satisfied the condition \(AK = KB\). For \(U = K\), therefore, \(|V|\) is different from zero, and consequently \(|V|\) cannot vanish for indeterminate \(u_R\).

With the help of the theorem just developed, one can derive from the quadratic and linear equations \Go{en-q-F96-5-2}{(2.)} and \Go{en-q-F96-5-5}{(5.)} more general linear relations between the quantities \(a_R\). The group matrix \(C = \left(\frac{f}{h}\,\chi'(PQ^{-1})\right)\) commutes with every group matrix and satisfies the equation \(C^2 = C\). So if one sets \(AC = L = (l_{PQ^{-1}})\), then \(L^2 = L\). The quantities \(l_R\) satisfy equations \Go{en-q-F96-5-5}{(5.)} as well, as follows easily from \emph{Primfactoren}, \Go{en-F92-s5}{§ 5}, \Go{en-q-F92-5-6}{(6.)} or § 8. Therefore one can determine a group matrix \(K\) in such a way that \(A = K^{-1}ACK = K^{-1}AKC\), or, if one sets \(K^{-1}AK = M\), \(MC = A\).

\NFolio{F96}{497}Hence \(AC = MC^2 = MC = A\). If \(\Psi\) is a prime factor of \(\Theta\) different from \(\Phi\), \(\psi\) its character and \(D = \left(\frac{f'}{h}\,\psi'(PQ^{-1})\right)\), then \(CD = 0\), and therefore also \(AD = (AC)D = A(CD) = 0\). If \(b_R\) is any determining system of values of the prime function \(\Psi\) and \(B = (b_{PQ^{-1}})\), then \(B = BD\), and hence \(AB = (AC)(BD) = (AB)(CD) = 0\). If \(X\) is an arbitrary group matrix, one can replace \(B\) by \(XBX^{-1}\). Therefore also \(A(XBX^{-1}) = 0\) and consequently
\[AXB = 0. \tag{9.}\]

The \(h\) quantities \(a_R\) accordingly satisfy the equations \(AC = A\), or\FA{q-F96-5-10}
\[\sum\limits_{R} \chi(RS^{-1}) a_R = \frac{h}{f} a_S,\tag{10.}\]
and \(AD = 0\), or\FA{q-F96-5-11}
\[\sum\limits_{R} \psi(RS^{-1}) a_R = 0. \tag{11.}\]

The latter, as the derivation above of the relation \(AD = 0\) from \(AC = A\) shows, are a consequence of the former. But these equations \Go{en-q-F96-5-10}{(10.)}, or \((E - C)A = 0\), contain, since the rank of the matrix \(E - C\) is equal to \(h - f^2\), exactly \(h - f^2\) independent homogeneous linear relations between the \(h\) quantities \(a_R\). The \(k\) equations \Go{en-q-F96-5-5}{(5.)}, however, are contained among equations \Go{en-q-F96-5-10}{(10.)} and \Go{en-q-F96-5-11}{(11.)}, if one adds to these the nonhomogeneous equation \Go{en-q-F96-5-7}{(7.)} as well. Indeed, the number of independent linear equations set up between the \(h\) quantities \(a_R\) is \(h - f^2 + 1 \geq k\), because \(h - k = (f^2 - 1) + (f'^2 - 1) + (f''^2 - 1) + \cdots\).

Equations \Go{en-q-F96-5-5}{(5.)} can be brought to the form \Go{en-q-F96-5-6}{(6.)}. In the same way equations \Go{en-q-F96-5-10}{(10.)} and \Go{en-q-F96-5-11}{(11.)} can be transformed into\FA{q-F96-5-12}
\[f \sum\limits_{(\varrho)} a_{PRQ} = h_\varrho \chi_{\varrho'} a_{PQ},\tag{12.}\]
where \(R\) runs through the \(h_\varrho\) elements of the \(\varrho\)th class.

\Head{\SecMark{F96-s6}{§ 6}§ 6.}
If \(X = (x_{PQ^{-1}})\) is any group matrix, I set \(\bar{X} = (x_{Q^{-1}P})\). If then \(Z = XY\), we have \(\bar{Z} = \bar{Y}\bar{X}\). The two matrices \(X\) and \(\bar{Y}\) commute with each other. Let \(u_1, \cdots u_f\) be the roots of the equation \(\Phi(x - u\varepsilon) = 0\), and \(v_1, \cdots v_f\) those of the equation \(\Phi(y - u\varepsilon) = 0\). If then \(g(u, v)\) is a polynomial in \(u\) and \(v\), the roots of the characteristic equation of the matrix \(g(X, \bar{Y})\) are the \(f^2\) quantities
\[g(u_1, v_1), g(u_1, v_2), \cdots g(u_1, v_f), g(u_2, v_1), \cdots g(u_f, v_f)\]
and the \(f'^2 + f''^2 + \cdots\) quantities that are formed in an analogous way from the other prime factors \(\Phi',\penalty300  \Phi'',\penalty300  \cdots\) of \(\Theta\) (\emph{Primfactoren}, \Go{en-F92-s10}{§ 10}).

\NFolio{F96}{498}Therefore the roots of the characteristic equation of the matrix \(X\bar{A}\) are equal to \(u_1,\penalty300  u_2,\penalty300  \cdots u_f,\penalty300  0,\penalty300  0,\penalty300  \cdots 0\), and consequently\FA{q-F96-6-1}
\[|E + uX\bar{A}| = (1 + u_1 u) \cdots (1 + u_f u) = \Phi(\varepsilon + ux). \tag{1.}\]

The elements of the matrix \(X\bar{A} = \bar{A}X\) are
\[\begin{aligned} x_{P, Q} &= \sum\limits_{R} x_{PR^{-1}}\, a_{Q^{-1}R} = \sum\limits_{R} a_{R^{-1}P}\, x_{RQ^{-1}} \\ &= \sum\limits_{R} a_{Q^{-1}R^{-1}P}\, x_R = \sum\limits_{R} a_{R^{-1}}\, x_{PRQ^{-1}}. \end{aligned} \tag{2.}\]

If in the matrix \(X = (x_{PQ^{-1}})\) one replaces \(P\) by \(P^{-1}\) and \(Q\) by \(Q^{-1}\), one obtains the matrix \((x_{P^{-1}Q})\). The latter thus arises from the former by interchanging the rows among themselves and the columns among themselves in the same way. Therefore the two matrices are similar to each other. The same result follows from the identity, easy to prove,
\[(y_{PQ})(x_{PQ^{-1}}) = (x_{P^{-1}Q})(y_{PQ}).\]
If one then interchanges the rows with the columns in \((x_{P^{-1}Q})\), one obtains the matrix \(\bar{X} = (x_{Q^{-1}P})\). For the matrix \(\bar{X}\), therefore, the totality of all minors of order \(f\) is the same as for \(X\). Hence the rank of \(\bar{A}\) is also equal to \(f\). By \emph{Primfactoren}, \Go{en-F92-s11}{§ 11}, the minors of order \(f\) of the matrix \(X\bar{A} = \bar{A}X\) are therefore in the same ratios as the corresponding minors of order \(f\) of the matrix \(\bar{A}\). Now by \Go{en-q-F96-6-1}{(1.)} the sum of all principal minors of order \(f\) of \(X\bar{A}\) is equal to \(\Phi(x)\). Hence every minor of order \(f\) of \(X\bar{A}\) is equal to the corresponding one of \(\bar{A}\), multiplied by \(\Phi(x)\),
\[|x_{P, Q}| = \Phi(x)|a_{Q^{-1}P}| \qquad (P = A_1, \cdots A_f; Q = B_1, \cdots B_f). \tag{3.}\]

In the matrix of degree \(f\)
\[(x_{P, Q})_f \qquad (P = A_1, \cdots A_f; Q = B_1, \cdots B_f)\]
\(x_E\) is multiplied by the matrix \((a_{Q^{-1}P})_f\). If the determinant of this matrix is different from zero, then, as I will now show,\FA{q-F96-6-4}
\[(x_{P, Q})_f\, (a_{Q^{-1}P})_f^{-1} \qquad (P = A_1, \cdots A_f; Q = B_1, \cdots B_f)\tag{4.}\]
is \emph{a matrix belonging to the group \(\mathfrak{H}\)}.

If one sets \(E - A = B\), then the rank of \(B\) is equal to \(h - f = g\), and we have
\[\sum a_P a_Q = a_R, \qquad \sum b_P b_Q = b_R, \qquad \sum a_P b_Q = \sum b_P a_Q = 0 \qquad (PQ = R).\]
Let the two determinants of orders \(f\) and \(g\)
\[|a_{Q^{-1}P}| \qquad (P = A_1, \cdots A_f; Q = B_1, \cdots B_f)\tag{5.}\]
and
\[|b_{Q^{-1}P}| \qquad (P = C_1, \cdots C_g; Q = D_1, \cdots D_g)\]
\NFolio{F96}{499}be different from zero. Let \(M\) be the matrix of degree \(h\) whose rows are obtained from the row
\[a_{B_1^{-1}R}, \cdots a_{B_f^{-1}R}, b_{D_1^{-1}R}, \cdots b_{D_g^{-1}R}\]
by putting for \(R\) the \(h\) elements of \(\mathfrak{H}\). Let \(L'\) be the matrix whose rows are obtained in the same way from
\[a_{R^{-1}A_1}, \cdots a_{R^{-1}A_f}, b_{R^{-1}C_1}, \cdots b_{R^{-1}C_g},\]
and let \(L\) be the matrix conjugate to \(L'\).

I now form the matrix \(LXM\). Let \(\alpha\) and \(\beta\) be two of the indices \(1,\penalty300  2,\penalty300  \cdots f\), and \(\gamma\) and \(\delta\) two of the indices \(1,\penalty300  2,\penalty300  \cdots g\). Then in that matrix the \(\beta\)th element of the \(\alpha\)th row is
\[\sum\limits_{R, S} a_{R^{-1}A_\alpha}\, x_{RS^{-1}}\, a_{B_\beta^{-1}S} = \sum\limits_{R, S} a_{R^{-1}P}\, x_{RS^{-1}}\, a_{Q^{-1}S},\]
if one sets \(A_\alpha = P, B_\beta = Q\). This is an element of the matrix \(\bar{A}X\bar{A} = X\bar{A}\bar{A} = X\bar{A}\), and so is equal to \(x_{P, Q}\). The \((f + \delta)\)th element of the \(\alpha\)th row, if one sets \(A_\alpha = P, D_\delta = Q\), is
\[\sum\limits_{R, S} a_{R^{-1}P}\, x_{RS^{-1}}\, b_{Q^{-1}S}.\]
This is an element of the matrix \(\bar{A}X\bar{B} = X\bar{A}\bar{B} = 0\), and so vanishes. In the same way the \(\beta\)th element of the \((f + \gamma)\)th row vanishes. Finally, the \((f + \delta)\)th element of the \((f + \gamma)\)th row, if one sets \(C_\gamma = P, D_\delta = Q\), is
\[\sum\limits_{R, S} b_{R^{-1}P}\, x_{RS^{-1}}\, b_{Q^{-1}S}.\]
This is an element of the matrix \(\bar{B}X\bar{B} = X\bar{B}\bar{B} = X\bar{B} = X - X\bar{A}\), and so is equal to \(x_{PQ^{-1}} - x_{P, Q}\).

The elements of the matrix \(LXM\) are linear functions of the \(h\) variables \(x_R\). It can therefore be regarded as a linear combination of \(h\) constant matrices, each of which is multiplied by one of the \(h\) variables \(x_R\). In particular, \(x_E\) is multiplied by the matrix
\[\begin{pmatrix} a_{B_\beta^{-1}A_\alpha} & 0 \\ 0 & b_{D_\delta^{-1}C_\gamma} \end{pmatrix} = N,\]
whose determinant does not vanish. The matrix \(LXMN^{-1}\) decomposes into a matrix of degree \(f\)
\[(x_{P, Q})(a_{Q^{-1}P})^{-1} \qquad (P = A_1, \cdots A_f; Q = B_1, \cdots B_f)\]
and a matrix of degree \(g\)
\[(x_{PQ^{-1}} - x_{P, Q})(\varepsilon_{PQ^{-1}} - a_{Q^{-1}P})^{-1}. \qquad (P = C_1, \cdots C_g; Q = D_1, \cdots D_g).\]
If in this representation one gives the variables \(x_R\) the value \(\varepsilon_R\), and so sets \(X = E\), one obtains \(LMN^{-1} = E\). Therefore the determinants of \(L\) and \(M\) are different from zero, and \(MN^{-1} = L^{-1}\). \NFolio{F96}{500}But now \(LXL^{-1}\) is a matrix belonging to the group \(\mathfrak{H}\). Since it decomposes into two matrices of degrees \(f\) and \(g\), each of the two parts has the same property. Accordingly \Go{en-q-F96-6-4}{(4.)} is a matrix belonging to the group \(\mathfrak{H}\) whose determinant is equal to \(\Phi(x)\).

So if \(\Phi\) is one of the \(k\) prime factors of the determinant of the group \(\mathfrak{H}\), it is enough to know any one determining system of values \(a_R\) of that function in order to be able to give the primitive representation of the group \(\mathfrak{H}\) by linear substitutions that corresponds to the prime function \(\Phi\).

\UnitStart{F97}{1}{1900. The Characters of the Symmetric Group}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1900, pp.~516–534}
\NFolio{F97}{516}\ChapTitle{On the Characters of the Symmetric Group}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
\Center{(Read on April 26 [see above, p. 417].)}
\ShortRule
All the permutations of \(n\) symbols \(1,\penalty300  2,\penalty300  \cdots n\) are the elements of a group \(\mathfrak{H}\) of order \(h = n!\), which is called the \emph{symmetric} group. A permutation can always be represented, and in only one way, as a product of cyclic permutations no two of which have a symbol in common. For two permutations to be conjugate with respect to \(\mathfrak{H}\), it is necessary and sufficient that they be composed of equally many cycles of the same order. If the permutations of the \(\varrho\)th class \((\varrho = 0,\penalty300  1,\penalty300  \cdots k - 1)\) consist of \(\alpha\) cycles of order 1, \(\beta\) cycles of order 2, \(\gamma\) cycles of order 3, \(\cdots\), then their number, according to \textsc{Cauchy}, is equal to
\[h_\varrho = \frac{n!}{1^\alpha \alpha!\, 2^\beta \beta!\, 3^\gamma \gamma! \cdots}. \tag{1.}\]
The number \(k\) of classes of conjugate elements into which the \(h\) permutations divide is equal to the number of solutions of the equation\FA{q-F97-0-2}
\[n = \alpha + 2\beta + 3\gamma + \cdots\tag{2.}\]
in positive integers \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\), which can also be zero, or also to the number of different partitions of the number\FA{q-F97-0-3}
\[n = n_1 + n_2 + \cdots\tag{3.}\]
into an undetermined number of positive parts.

To compute the \(k\) characters of the group \(\mathfrak{H}\)
\[\chi_\varrho^{(\varkappa)} \qquad (\varrho = 0, 1, \cdots k - 1; \varkappa = 0, 1, \cdots k - 1)\]
I use \(k\) particular subgroups of \(\mathfrak{H}\). After the number \(n\) has been divided into the summands \Go{en-q-F97-0-3}{(3.)}, form all permutations that permute only the first \(n_1\) symbols among themselves, likewise only the following \(n_2\) symbols, and so on. These permutations form a group \(\mathfrak{G}\) of order
\[g = n_1!\, n_2! \cdots. \tag{4.}\]
Every permutation \(R\) of \(\mathfrak{G}\) decomposes into a permutation \(R_1\) among the first \(n_1\) symbols, a permutation \(R_2\) among the following \(n_2\) symbols, \NFolio{F97}{517}and so on. If \(R_\nu\) consists of \(\alpha_\nu\) cycles of order 1, \(\beta_\nu\) cycles of order 2, \(\cdots\), then\FA{q-F97-0-5}
\[n_1 = \alpha_1 + 2\beta_1 + \cdots, \qquad n_2 = \alpha_2 + 2\beta_2 + \cdots, \cdots, \tag{5.}\]
and if \(R\) belongs to the \(\varrho\)th class in \(\mathfrak{H}\),\FA{q-F97-0-6}
\[\alpha = \alpha_1 + \alpha_2 + \cdots, \qquad \beta = \beta_1 + \beta_2 + \cdots. \tag{6.}\]
The number of permutations of this class contained in \(\mathfrak{G}\) is therefore
\[g_\varrho = \sum \frac{n_1!}{1^{\alpha_1} \alpha_1!\, 2^{\beta_1} \beta_1! \cdots}\, \frac{n_2!}{1^{\alpha_2} \alpha_2!\, 2^{\beta_2} \beta_2! \cdots} \cdots,\]
the sum extended over all solutions of equations \Go{en-q-F97-0-5}{(5.)} and \Go{en-q-F97-0-6}{(6.)}. If these equations have no solution, then \(g_\varrho = 0\). Otherwise, since
\[\frac{h}{h_\varrho} = 1^\alpha \alpha!\, 2^\beta \beta!\, 3^\gamma \gamma! \cdots,\tag{7.}\]
we have
\[\frac{hg_\varrho}{gh_\varrho} = \sum \frac{\alpha!}{\alpha_1!\, \alpha_2! \cdots}\, \frac{\beta!}{\beta_1!\, \beta_2! \cdots} \cdots.\]
Let \(x_1,\penalty300  x_2,\penalty300  \cdots x_m\) be independent variables whose number \(m\) is not smaller than the number of parts \(n_1,\penalty300  n_2,\penalty300  \cdots\) of \(n\). Then this sum, extended over all solutions of equations \Go{en-q-F97-0-5}{(5.)} and \Go{en-q-F97-0-6}{(6.)}, is equal to the coefficient of \(x_1^{n_1} x_2^{n_2} \cdots\) in the expansion of the product\FA{q-F97-0-8}
\[(x_1 + x_2 + \cdots + x_m)^\alpha\, (x_1^2 + x_2^2 + \cdots + x_m^2)^\beta\, (x_1^3 + x_2^3 + \cdots + x_m^3)^\gamma \cdots\tag{8.}\]
in powers of the variables.

This result, which is fundamental for the following investigation, can also be seen without any calculation, like this: Let \(R = C_1 C_2 \cdots C_s\) be a permutation of the \(\varrho\)th class that consists of \(s\) cycles, of \(c_1,\penalty300  c_2,\penalty300  \cdots,\penalty300  c_s\) symbols, so that
\[n = c_1 + c_2 + \cdots + c_s.\tag{9.}\]
According to the developments in \Go{en-F94-s1}{§ 1} of my paper \emph{\Go{en-F94}{Über Relationen zwischen den Charakteren einer Gruppe und denen ihrer Untergruppen}}, Sitzungsberichte 1898, which I will cite in what follows as \emph{U.}, the number \(\frac{hg_\varrho}{gh_\varrho}\) tells how many of the \(\frac{h}{g}\) subgroups of \(\mathfrak{H}\) that are conjugate to \(\mathfrak{G}\) contain the permutation \(R\). These groups are found by dividing the \(n\) symbols in all possible ways into systems of \(n_1,\penalty300  n_2,\penalty300  \cdots\) symbols, and permuting the symbols of each of these systems among themselves in every way. The number of groups obtained in this way is
\[\frac{h}{g} = \frac{n!}{n_1!\, n_2! \cdots},\]
\NFolio{F97}{518}but they need not all be different from one another. For \(R\) to occur in one of these groups, it must be possible to form from some of the cycles \(C_1,\penalty300  C_2,\penalty300  \cdots C_s\) a permutation of \(n_1\) symbols, from some others one of \(n_2\) symbols, and so on. This can be done in as many ways as the numbers \(n_1,\penalty300  n_2,\penalty300  \cdots\) can be represented as sums of the numbers \(c_1,\penalty300  c_2,\penalty300  \cdots c_s\). But this number is equal to the coefficient of \(x_1^{n_1} x_2^{n_2} \cdots\) in the expansion of the product
\[(x_1^{c_1} + x_2^{c_1} + \cdots + x_m^{c_1})(x_1^{c_2} + x_2^{c_2} + \cdots + x_m^{c_2}) \cdots (x_1^{c_s} + x_2^{c_s} + \cdots + x_m^{c_s}), \tag{10.}\]
which, apart from the notation chosen, agrees with the expression \Go{en-q-F97-0-8}{(8.)}. If several of the numbers \(n_1,\penalty300  n_2,\penalty300  \cdots\) or several of the numbers \(c_1,\penalty300  c_2,\penalty300  \cdots\) are equal to one another, two decompositions are to be counted as different even when they differ only in the designation of the numbers that occur in them. For even if \(c_1 = c_2\), \(C_1\) is still different from \(C_2\).

By the formula \emph{U.} \Go{en-F94-s1}{§ 1}, \Go{en-q-F94-1-9}{(9.)}, \(\frac{hg_\varrho}{gh_\varrho}\) can be represented as a linear combination of the characters of \(\mathfrak{H}\) with integer coefficients (or, to put it another way, the system of the \(k\) numbers \(\frac{hg_\varrho}{gh_\varrho}\) is divisible by the module that is formed by the \(k^2\) values of the \(k\) characters). Every such combination I will call a \emph{composite character} of \(\mathfrak{H}\). In the expansion of the symmetric polynomial \Go{en-q-F97-0-8}{(8.)} of degree \(n\) in powers of \(x_1,\penalty300  x_2,\penalty300  \cdots x_m\), every coefficient is therefore a composite character of \(\mathfrak{H}\), that is, the value of such a character for the class \((\varrho)\) determined by the exponents \(\alpha,\penalty300  \beta,\penalty300  \gamma \cdots\).

\Head{\SecMark{F97-s2}{§ 2}§ 2.}
Let the product of all differences of the \(m\) variables \(x_1,\penalty300  x_2,\penalty300  \cdots x_m\) be
\[\Delta(x_1, x_2, \cdots x_m) = (x_2 - x_1)(x_3 - x_1)(x_3 - x_2) \cdots (x_m - x_{m-1}).\]
In the expansion of this function of degree \(\frac{1}{2}m(m - 1)\) every term has the form
\[\pm x_1^{k_1} x_2^{k_2} \cdots x_m^{k_m},\]
where \(k_1,\penalty300  k_2,\penalty300  \cdots k_m\) are the numbers \(0,\penalty300  1,\penalty300  \cdots m - 1\) in some order. According as this permutation is a positive or a negative one, the coefficient of the term is equal to \(+1\) or \(-1\). Also when \(k_1,\penalty300  k_2,\penalty300  \cdots k_m\) are any \(m\) positive or negative numbers, I use in what follows the sign
\[[k_1, k_2, \cdots k_m] = \text{sign.}\, \Delta(k_1, k_2, \cdots k_m). \tag{1.}\]
\NFolio{F97}{519}It has the value 0 if two of the \(m\) numbers are equal to each other, and otherwise the value \(+1\) or \(-1\), according as an even or an odd number of the differences \(k_2 - k_1,\penalty300  k_3 - k_1,\penalty300  k_3 - k_2,\penalty300  \cdots\) are negative, according as an even or an odd number of inversions occurs in the sequence \(k_1,\penalty300  k_2,\penalty300  \cdots k_m\).

Then in the product\FA{q-F97-2-2}
\[(x_1 + x_2 + \cdots + x_m)^\alpha (x_1^2 + x_2^2 + \cdots + x_m^2)^\beta (x_1^3 + x_2^3 + \cdots + x_m^3)^\gamma \cdots \Delta(x_1, x_2, \cdots x_m)\tag{2.}\]
every coefficient is a linear combination, with integer coefficients, of certain coefficients of the expression \Go{en-q-F97-0-8}{(8.)}, \Go{en-F97}{§ 1}, and hence likewise a composite character of \(\mathfrak{H}\). How I came upon the idea of turning the symmetric function \Go{en-q-F97-0-8}{(8.)}, \Go{en-F97}{§ 1} into an alternating one by multiplying it by the product of the differences is made clear by the proof that follows. In this alternating function I denote the coefficient of
\[x_1^{\lambda_1} x_2^{\lambda_2} \cdots x_m^{\lambda_m} \quad \text{by} \quad [\lambda_1, \lambda_2, \cdots \lambda_m]\chi_\varrho^{(\lambda)}.\]
The symbol \((\lambda)\) denotes the system of the \(m\) exponents \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_m\), whose sum is\FA{q-F97-2-3}
\[\lambda_1 + \lambda_2 + \cdots + \lambda_m = n + \frac{1}{2}m(m - 1),\tag{3.}\]
and the symbol \((\varrho)\) the class of conjugate elements of \(\mathfrak{H}\) determined by the numbers \(\alpha,\penalty300  \beta,\penalty300  \gamma \cdots\) of the partition \Go{en-q-F97-0-2}{(2.)}, \Go{en-F97}{§ 1}. Just like the classes, I imagine the different solutions of equation \Go{en-q-F97-2-3}{(3.)}, in which the order of the summands does not matter, numbered quite arbitrarily and denoted by \((0),\penalty300  (1),\penalty300  \cdots\), in general by \((\lambda)\).

For a particular \(\lambda\), as I will now show, the \(k\) numbers
\[\chi_\varrho^{(\lambda)} \qquad (\varrho = 0, 1, \cdots k - 1)\]
form a (simple) character of \(\mathfrak{H}\), and for different \(\lambda\) different characters. If \(m = n\), there are exactly \(k\) systems of \(n\) different numbers each that satisfy the condition
\[\varkappa_1 + \varkappa_2 + \cdots + \varkappa_n = \frac{1}{2}n(n + 1).\tag{4.}\]
For if in a solution one orders the summands so that\FA{q-F97-2-5}
\[\varkappa_1 < \varkappa_2 < \cdots < \varkappa_n,\tag{5.}\]
then there corresponds to it a partition of the number \(n\) into the parts
\[\varkappa_1 \leq \varkappa_2 - 1 \leq \varkappa_3 - 2 \leq \cdots \leq \varkappa_n - n + 1\]
and conversely. Hence the alternating function\FA{q-F97-2-6}
\[\begin{aligned} &(x_1 + x_2 + \cdots + x_n)^\alpha (x_1^2 + x_2^2 + \cdots + x_n^2)^\beta (x_1^3 + x_2^3 + \cdots + x_n^3)^\gamma \cdots \Delta(x_1, x_2, \cdots x_n) \\ &\qquad = \sum\limits_{(\varkappa)} [\varkappa_1, \varkappa_2, \cdots \varkappa_n]\chi_\varrho^{(\varkappa)}\, x_1^{\varkappa_1} x_2^{\varkappa_2} \cdots x_n^{\varkappa_n}\end{aligned} \tag{6.}\]
\NFolio{F97}{520}yields the values of the \(k\) characters of the symmetric group \(\mathfrak{H}\). One obtains all of them already by considering, in this sum of \(n!\,k\) terms, only the \(k\) in which the exponents satisfy the condition \Go{en-q-F97-2-5}{(5.)}.

The characters \(\psi_\varrho^{(\varkappa)}\) of a group \(\mathfrak{H}\) satisfy the relations
\[\sum\limits_{\varrho} h_\varrho \psi_\varrho^{(\varkappa)} \psi_\varrho^{(\varkappa')} = h, \qquad \sum\limits_{\varrho} h_\varrho \psi_\varrho^{(\varkappa)} \psi_\varrho^{(\lambda)} = 0, \tag{7.}\]
if \((\lambda)\) is different from the character \((\varkappa')\) inverse (complex conjugate) to \((\varkappa)\). Now let
\[\chi_\varrho = \sum\limits_{\varkappa} r_\varkappa \psi_\varrho^{(\varkappa)}\]
be a composite character, so that the coefficients \(r_\varkappa\) are positive or negative integers. Then, because \(\psi_\varrho^{(\varkappa')} = \psi_{\varrho'}^{(\varkappa)}\), we have
\[\sum\limits_{\varrho} h_\varrho \chi_\varrho \chi_{\varrho'} = h \sum\limits_{\varkappa} r_\varkappa^2.\]
So if one can show that this sum is equal to \(h\), then one of the numbers \(r_\varkappa\) must be equal to \(\pm 1\) and the \(k - 1\) others equal to 0. If, moreover, \(\chi_0\) is a positive integer, where (0) is the principal class, it follows that \(\chi_\varrho\) is a (simple) character. If one knows several such characters \(\chi_\varrho^{(\varkappa)},\penalty300  \chi_\varrho^{(\lambda)},\penalty300  \cdots\) and if
\[\sum\limits_{\varrho} h_\varrho \chi_\varrho^{(\varkappa)} \chi_{\varrho'}^{(\lambda)} = 0,\]
then they are different from one another.

For the symmetric group these formulas become simpler still, because the characters \(\chi_\varrho^{(\varkappa)}\) that appear in formula \Go{en-q-F97-2-6}{(6.)} have only real values, and so are equal to the inverse characters.

\Head{\SecMark{F97-s3}{§ 3}§ 3.}
To prove the assertion made above, I introduce a second system of \(m\) independent variables \(y_1,\penalty300  y_2,\penalty300  \cdots y_m\) and form the sum\FA{q-F97-3-1}
\[\begin{aligned} &\sum\limits_{\varrho} \frac{h_\varrho}{h} (x_1 + \cdots + x_m)^\alpha (x_1^2 + \cdots + x_m^2)^\beta \cdots (y_1 + \cdots + y_m)^\alpha (y_1^2 + \cdots + y_m^2)^\beta \cdots \\ &= \sum \frac{1}{1^\alpha \alpha!} (x_1 + \cdots + x_m)^\alpha (y_1 + \cdots + y_m)^\alpha \frac{1}{2^\beta \beta!} (x_1^2 + \cdots + x_m^2)^\beta (y_1^2 + \cdots + y_m^2)^\beta \cdots. \end{aligned} \tag{1.}\]
If at first one does not restrict the exponents \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\) by the condition\FA{q-F97-3-2}
\[\alpha + 2\beta + 3\gamma + \cdots = n, \tag{2.}\]
but gives each of them the values from 0 to \(\infty\), then the sum of this series is
\[e^{(x_1 + \cdots + x_m)(y_1 + \cdots + y_m) + \frac{1}{2}(x_1^2 + \cdots + x_m^2)(y_1^2 + \cdots + y_m^2) + \cdots}.\]

\NFolio{F97}{521}If the multiplication is carried out in every term, the exponent becomes equal to
\[-l(1 - x_1 y_1) - l(1 - x_1 y_2) - l(1 - x_2 y_1) - \cdots - l(1 - x_m y_m).\]
Consequently the sum is equal to the reciprocal of the product
\[(1 - x_1 y_1)(1 - x_1 y_2)(1 - x_2 y_1) \cdots (1 - x_m y_m).\]
If, therefore, the expression under consideration is also multiplied by
\[\Delta(x_1, x_2, \cdots x_m)\, \Delta(y_1, y_2, \cdots y_m),\]
it becomes, by a well-known formula of \textsc{Cauchy}, equal to the determinant of order \(m\)
\[\left|\frac{1}{1 - x_\mu y_\nu}\right| \qquad (\mu, \nu = 1, 2, \cdots m)\]
or, written out,
\[\sum\limits_{\mu} [\mu_1, \mu_2, \cdots \mu_m] \frac{1}{(1 - x_{\mu_1} y_1)(1 - x_{\mu_2} y_2) \cdots (1 - x_{\mu_m} y_m)}.\]
Now
\[\frac{1}{1 - xy} = \sum\limits_{\lambda}{}_0^\infty\, x^\lambda y^\lambda,\]
and consequently the determinant is equal to
\[\sum\limits_{\lambda} \sum\limits_{\mu} [\mu_1, \mu_2, \cdots \mu_m] x_{\mu_1}^{\lambda_1} y_1^{\lambda_1}\, x_{\mu_2}^{\lambda_2} y_2^{\lambda_2} \cdots x_{\mu_m}^{\lambda_m} y_m^{\lambda_m},\]
or, if the factors in every term are rearranged in a suitable way,\FA{q-F97-3-3}
\[\sum\limits_{\varkappa, \lambda} [\varkappa_1, \varkappa_2, \cdots \varkappa_m][\lambda_1, \lambda_2, \cdots \lambda_m] x_1^{\varkappa_1} x_2^{\varkappa_2} \cdots x_m^{\varkappa_m}\, y_1^{\lambda_1} y_2^{\lambda_2} \cdots y_m^{\lambda_m}. \tag{3.}\]
Each of the \(m\) exponents \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_m\) runs through the values from 0 to \(\infty\). If two of these exponents are equal to each other, the term has the coefficient 0. For every system of \(m\) different exponents, \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_m\) run through the \(m!\) permutations of \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_m\).

If in the sum \Go{en-q-F97-3-1}{(1.)} one takes only the terms that satisfy the condition \Go{en-q-F97-3-2}{(2.)}, then in the series \Go{en-q-F97-3-3}{(3.)} one has to restrict oneself to the terms in which\FA{q-F97-3-4}
\[\lambda_1 + \lambda_2 + \cdots + \lambda_m = n + \frac{1}{2}m(m - 1).\tag{4.}\]
Therefore by \Go{en-q-F97-2-6}{(6.)}, \Go{en-F97-s2}{§ 2} this finite series is equal to
\[\sum\limits_{\varkappa, \lambda} \left(\sum\limits_{\varrho} \frac{h_\varrho}{h} \chi_\varrho^{(\varkappa)} \chi_\varrho^{(\lambda)}\right) [\varkappa_1, \cdots \varkappa_m][\lambda_1, \cdots \lambda_m] x_1^{\varkappa_1} \cdots x_m^{\varkappa_m}\, y_1^{\lambda_1} \cdots y_m^{\lambda_m},\]
where the summation is over all systems of values \(\varkappa, \lambda\) that satisfy the condition \Go{en-q-F97-3-4}{(4.)} and the analogous condition
\[\varkappa_1 + \varkappa_2 + \cdots + \varkappa_m = n + \frac{1}{2}m(m - 1).\]
So if \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_m\) do not differ from \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_m\) merely in their order, \NFolio{F97}{522}then
\[\sum\limits_{\varrho} h_\varrho \chi_\varrho^{(\varkappa)} \chi_\varrho^{(\lambda)} = 0,\]
but in the other case the sum is equal to \(h\). With this the essential part of the proof is done, and it only remains to show that the numbers \(\chi_0^{(\varkappa)} = f^{(\varkappa)}\) are positive.

For the principal class (0) we have \(\alpha = n\), \(\beta = 0\), \(\gamma = 0, \cdots\), and therefore
\[(x_1 + x_2 + \cdots + x_m)^n\, \Delta(x_1, x_2 \cdots x_m) = \sum [\lambda_1, \cdots \lambda_m] f^{(\lambda)} x_1^{\lambda_1} \cdots x_m^{\lambda_m}. \tag{5.}\]
The left-hand side is equal to
\[\left(\sum \frac{n!}{\mu_1! \cdots \mu_m!}\, x_1^{\mu_1} \cdots x_m^{\mu_m}\right)(\sum [\varkappa_1, \cdots \varkappa_m] x_1^{\varkappa_1} \cdots x_m^{\varkappa_m}),\]
where \(n = \mu_1 + \cdots + \mu_m\), and \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_m\) denotes one of the \(m!\) permutations of the numbers \(0,\penalty300  1,\penalty300  \cdots m - 1\). The function \(\frac{1}{\mu!} = \frac{1}{\Pi(\mu)}\) is zero when \(\mu\) is negative. The product of the two sums is equal to \(n!\) times
\[\sum [\varkappa_1, \cdots \varkappa_m] \frac{1}{(\lambda_1 - \varkappa_1)!} \cdots \frac{1}{(\lambda_m - \varkappa_m)!}\, x_1^{\lambda_1} \cdots x_m^{\lambda_m}.\]

In this sum the coefficient of \(x_1^{\lambda_1} \cdots x_m^{\lambda_m}\) is equal to the determinant of order \(m\)
\[\frac{f^{(\lambda)}}{h} = \left|\frac{1}{(\lambda_\mu - \nu + 1)!}\right| \qquad (\mu, \nu = 1, 2, \ldots m).\]
If the elements of the \(\mu\)th row are multiplied by \(\lambda_\mu!\), and those of the \(\nu\)th column divided by \((\nu - 1)!\), one obtains
\[\frac{\lambda_1! \cdots \lambda_m!}{0! \cdots (m - 1)!}\, \frac{f^{(\lambda)}}{h} = \left|\binom{\lambda_\mu}{\nu - 1}\right|.\]
I use the sign
\[\binom{x}{n} = \frac{x(x - 1) \cdots (x - n + 1)}{1 \cdot 2 \cdots n}\]
also in the case where \(x\) is a variable. The rows of the last determinant are the values of the functions
\[\binom{x}{0}, \binom{x}{1}, \cdots \binom{x}{m - 1} \text{ for } x = \lambda_1, \lambda_2, \cdots \lambda_m.\]
The degrees of these functions are \(0, 1 \cdots m - 1\). So if \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_m\) are independent variables, this determinant is equal to \(\Delta(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_m)\) up to a constant divisor \(\Delta(0,\penalty300  1,\penalty300  \cdots m - 1)\), which is obtained by setting \(\lambda_1 = 0,\penalty300  \lambda_2 = 1,\penalty300  \cdots \lambda_m = m - 1\). Since
\[\Delta(0, 1, \cdots m - 1) = 0!\, 1! \cdots (m - 1)!,\]
we have\FA{q-F97-3-6}
\[f^{(\lambda)} = \frac{n!\, \Delta(\lambda_1, \lambda_2, \cdots \lambda_m)}{\lambda_1!\, \lambda_2! \cdots \lambda_m!}, \tag{6.}\]
and so it is positive when \(\lambda_1 < \lambda_2 < \cdots < \lambda_m\).

\NFolio{F97}{523}\Head{\SecMark{F97-s4}{§ 4}§ 4.}
To get the \(k\) different characters, we must put \(m = n\). Then \(\chi^{(\varkappa)}\) is characterized by a system of \(n\) numbers\FA{q-F97-4-1}
\[(\varkappa) = \varkappa_1, \varkappa_2, \cdots \varkappa_n\tag{1.}\]
that satisfy the conditions\FA{q-F97-4-2}
\[\varkappa_1 + \varkappa_2 + \cdots + \varkappa_n = \frac{1}{2}n(n + 1), \qquad 0 \leq \varkappa_1 < \varkappa_2 < \cdots < \varkappa_n.\tag{2.}\]
As for the relation between the two expansions \Go{en-q-F97-2-2}{(2.)} and \Go{en-q-F97-2-6}{(6.)}, \Go{en-F97-s2}{§ 2}, we have
\[[\lambda_1, \lambda_2, \cdots \lambda_m]\chi_\varrho^{(\lambda)} = [\varkappa_1, \varkappa_2, \cdots \varkappa_n]\chi_\varrho^{(\varkappa)},\]
where, in the case \(m < n\), \((\varkappa)\) is the system of the \(n\) numbers\FA{q-F97-4-3}
\[\varkappa_1, \varkappa_2 \cdots \varkappa_n = 0, 1, \cdots \mu - 1, \mu + \lambda_1, \cdots \mu + \lambda_m \qquad (m + \mu = n).\tag{3.}\]
Conversely, in the case \(m > n\),\FA{q-F97-4-4}
\[\lambda_1, \lambda_2, \cdots \lambda_m = 0, 1, \cdots \mu - 1, \mu + \varkappa_1, \cdots \mu + \varkappa_n \qquad (n + \mu = m). \tag{4.}\]
So, to be independent of \(m\), one could use for the definition of the character \(\chi\) those of the numbers
\[\lambda_1 \leq \lambda_2 - 1 \leq \lambda_3 - 2 \leq \cdots \leq \lambda_m - m + 1\]
that are different from zero. It proves more practical, however, to use the following \emph{characteristic} for this purpose.

The \(n\) numbers \Go{en-q-F97-4-1}{(1.)} are all \(\leq 2n - 1\), for \(\varkappa_n\) reaches the maximal value \(2n - 1\) when the \(n - 1\) other numbers have the minimal values \(\varkappa_1 = 0,\penalty300  \varkappa_2 = 1,\penalty300  \cdots \varkappa_{n-1} = n - 2\). Let \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) be the numbers \(0,\penalty300  1,\penalty300  \cdots n - 1\) in some order. Then
\[n - 1 - a_1, \qquad n - 1 - a_2, \cdots n - 1 - a_n\]
are the same numbers. Of these, let \(n - r\) occur among the numbers \Go{en-q-F97-4-1}{(1.)}, say \(n - 1 - a_{r+1}, \cdots n - 1 - a_n\). The remaining \(r\) of the numbers \Go{en-q-F97-4-1}{(1.)} are \(\geq n\), and may be denoted by \(n + b_1, \cdots n + b_r\). Then I call\FA{q-F97-4-5}
\[(\varkappa) = \begin{pmatrix} a_1 & a_2 & \cdots & a_r \\ b_1 & b_2 & \cdots & b_r\end{pmatrix} \tag{5.}\]
the characteristic of \(\chi^{(\varkappa)}\). So that it is completely determined, let
\[a_1 < a_2 < \cdots < a_r, \qquad b_1 < b_2 < \cdots < b_r.\tag{6.}\]
Equation \Go{en-q-F97-4-2}{(2.)} now reads
\[(n - 1 - a_{r+1}) + \cdots + (n - 1 - a_n) + (n + b_1) + \cdots + (n + b_r) = \frac{1}{2}n(n + 1).\]
Furthermore,
\[a_1 + \cdots + a_r + a_{r+1} + \cdots + a_n = 0 + 1 + \cdots + (n - 1) = \frac{1}{2}n(n - 1),\]
\NFolio{F97}{524}and therefore\FA{q-F97-4-7}
\[a_1 + a_2 + \cdots + a_r + b_1 + b_2 + \cdots + b_r = n - r. \tag{7.}\]
The left side is \(\geq 2(0 + 1 + \cdots + (r-1)) = r(r-1)\), and consequently the number \(r\), which I call the \emph{rank of the characteristic} \Go{en-q-F97-4-5}{(5.)}, satisfies
\[r \leq \sqrt{n}. \tag{8.}\]
The degree of the character \(\chi^{(\varkappa)}\) now becomes\FA{q-F97-4-9}
\[f^{(\varkappa)} = \frac{n!\, \Delta(\varkappa_1, \varkappa_2, \cdots \varkappa_n)}{\varkappa_1!\, \varkappa_2! \cdots \varkappa_n!} = \frac{n!\, \Delta(a_1, \cdots a_r)\, \Delta(b_1, \cdots b_r)}{a_1! \cdots a_r!\, b_1! \cdots b_r!\, \prod (a_\alpha + b_\beta + 1)}, \tag{9.}\]
where in the last product \(\alpha\) and \(\beta\) run through the values \(1,\penalty300  2,\penalty300  \cdots r\).

In carrying out this conversion we will disregard the signs, since \(f^{(\varkappa)}\) is positive. Then we have to show that
\[\begin{aligned} &a_1! \cdots a_r!\, b_1! \cdots b_r!\, \prod (a_\alpha + b_\beta + 1)\, \Delta(-a_{r+1} - 1, \cdots -a_n - 1, b_1, \cdots b_r) \\ &\quad = \pm (n - a_{r+1} - 1)! \cdots (n - a_n - 1)!\, (n + b_1)! \cdots (n + b_r)!\, \Delta(a_1, \cdots a_r)\, \Delta(b_1, \cdots b_r).\end{aligned}\]
Now
\[\frac{(b_\beta + n)!}{b_\beta!} = \prod\limits_{\alpha} (a_\alpha + b_\beta + 1) \prod\limits_{\gamma} (a_\gamma + b_\beta + 1),\]
where \(\gamma\) runs through the values \(r + 1, \cdots n\), and
\[\pm \Delta(-a_{r+1} - 1, \cdots -a_n - 1, b_1, \cdots b_r) = \Delta(a_{r+1}, \cdots a_n)\, \Delta(b_1, \cdots b_r) \prod\limits_{\gamma, \beta} (a_\gamma + b_\beta + 1).\]
Hence it still has to be proved that
\[a_1! \cdots a_r!\, \Delta(a_{r+1}, \cdots a_n) = (n - 1 - a_{r+1})! \cdots (n - 1 - a_n)!\, \Delta(a_1, \cdots a_r).\]
Now (if the factor \(a_\alpha - a_\alpha\) is omitted in the products)
\[(a_\alpha - a_1)(a_\alpha - a_2) \cdots (a_\alpha - a_n) = (a_\alpha - 0)(a_\alpha - 1) \cdots (a_\alpha - n + 1) = \pm a_\alpha!\, (n - 1 - a_\alpha)!.\]
So if the equation above is multiplied by \((n - 1 - a_1)! \cdots (n - 1 - a_r)!\), we get
\[\Delta(a_1, \cdots a_r)^2 \prod (a_\alpha - a_\gamma)\, \Delta(a_{r+1}, \cdots a_n) = \pm 0!\, 1! \cdots (n-1)!\, \Delta(a_1, \cdots a_r).\]
But this formula follows from the equation
\[\begin{aligned} 0!\, 1! \cdots (n-1)! = \Delta(0, 1, \cdots n-1) &= \pm \Delta(a_1, \cdots a_r, a_{r+1}, \cdots a_n) \\ &= \pm \Delta(a_1, \cdots a_r)\, \Delta(a_{r+1}, \cdots a_n) \prod (a_\gamma - a_\alpha). \end{aligned}\]

The expression \Go{en-q-F97-4-9}{(9.)} can be brought into the form of a determinant of order \(r\),
\[f^{(\varkappa)} = \frac{n!}{a_1! \cdots a_r!\, b_1! \cdots b_r!} \left| \frac{1}{a_\alpha + b_\beta + 1} \right| \qquad (\alpha, \beta = 1, 2, \cdots r).\tag{9.}\]

The characteristic \Go{en-q-F97-4-5}{(5.)} can also be derived from the \(m\) numbers denoted above by \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_m\). Of these, \(r\) are \(\geq m\), and equal to \(m + b_1,\penalty300  m + b_2,\penalty300  \cdots m + b_r\), and of the numbers \(0,\penalty300  1,\penalty300  \cdots m - 1\) \NFolio{F97}{525}the \(r\) numbers \(m - 1 - a_1,\penalty300  m - 1 - a_2,\penalty300  \cdots m - 1 - a_r\) are missing among them. To compute \(\chi^{(\lambda)}_\varrho\) with the help of the expansion of the expression \Go{en-q-F97-2-2}{(2.)}, \Go{en-F97-s2}{§ 2}, one need only choose \(m \geq a_r + 1\) in it.

The character that corresponds to the characteristic \Go{en-q-F97-4-5}{(5.)} I will also denote by
\[\chi^{(\varkappa)}_\varrho = \chi \left( \begin{array}{c} a_1\, a_2 \cdots a_r \\ b_1\, b_2 \cdots b_r \end{array} \right)_\varrho.\]
If, for example, we put \(m = 2\) in formula \Go{en-q-F97-2-2}{(2.)}, \Go{en-F97-s2}{§ 2}, we get
\[\begin{aligned} (1 - x)&(1 + x)^\alpha (1 + x^2)^\beta (1 + x^3)^\gamma \cdots \\ &= 1 + x\, \chi \left( \begin{array}{c} 1 \\ n - 2 \end{array} \right) + x^2\, \chi \left( \begin{array}{cc} 0 & 1 \\ 0 & n - 3 \end{array} \right) + x^3\, \chi \left( \begin{array}{cc} 0 & 1 \\ 1 & n - 4 \end{array} \right) + \cdots \\ &\qquad + x^\lambda\, \chi \left( \begin{array}{cc} 0 & 1 \\ \lambda - 2 & n - \lambda - 1 \end{array} \right) + \cdots, \end{aligned} \tag{10.}\]
provided that \(\lambda < \frac{1}{2}(n + 1)\). If \(n + 1\) is even and \(\lambda = \frac{1}{2}(n + 1)\), then the coefficient of \(x^\lambda\) is equal to \(0\). After that the same coefficients return in reverse order, but with the opposite sign. Hence, for example,
\[\begin{aligned} &\chi \left( \begin{array}{c} 1 \\ n - 2 \end{array} \right) = \alpha - 1, \qquad \chi \left( \begin{array}{cc} 0 & 1 \\ 0 & n - 3 \end{array} \right) = \frac{1}{2} \alpha (\alpha - 3) + \beta, \\ &\chi \left( \begin{array}{cc} 0 & 1 \\ 1 & n - 4 \end{array} \right) = \frac{1}{6} \alpha (\alpha - 1)(\alpha - 5) + (\alpha - 1) \beta + \gamma, \\ &\chi \left( \begin{array}{cc} 0 & 1 \\ 2 & n - 5 \end{array} \right) = \frac{1}{24} \alpha (\alpha - 1)(\alpha - 2)(\alpha - 7) + \frac{1}{2} (\alpha - 1)(\alpha - 2) \beta + \frac{1}{2} \beta (\beta - 3) + (\alpha - 1) \gamma + \delta. \end{aligned} \tag{11.}\]
The last expression accordingly has the value \(0\) for all solutions of the equation \(\alpha + 2\beta + 3\gamma + 4\delta = 7\).

\Head{\SecMark{F97-s5}{§ 5}§ 5.}
The characters of rank one can be computed in a particularly simple way. Among them is the character \(\chi(R) = \alpha - 1\), which (\emph{U.}, \Go{en-F94-s5}{§ 5}) belongs to every doubly transitive group of substitutions. Its characteristic function is
\[F(x) = (1 - x)^{\alpha - 1} (1 - x^2)^\beta (1 - x^3)^\gamma \cdots. \tag{1.}\]
For the sum of the roots of the equation \(F(x) = 0\) is \(\chi(R) = \alpha - 1\), and the sum of their \(\varkappa\)th powers is \(\chi(R^\varkappa)\), namely the number of symbols that \(R^\varkappa\) leaves unchanged, diminished by \(1\). By the results of \Go{en-F95-s2}{§ 2} of my paper \emph{\Go{en-F95}{Über die Composition der Charaktere einer Gruppe}}, Sitzungsberichte 1899, the coefficient of \((-x)^{n-1-\lambda}\) in the expansion of \(F(x)\) in powers of \(x\) is a linear combination of the characters of \(\mathfrak{H}\) with positive integers as \NFolio{F97}{526}coefficients. To find these, I make \(F(x)\) homogeneous and form the sum
\[\sum\limits_{\varrho} \frac{h_\varrho}{h} (u - v)^\alpha (u^2 - v^2)^\beta (u^3 - v^3)^\gamma \cdots (x_1 + \cdots + x_n)^\alpha (x_1^2 + \cdots + x_n^2)^\beta (x_1^3 + \cdots + x_n^3)^\gamma \cdots,\]
in which
\[\frac{h_\varrho}{h} = \frac{1}{1^\alpha \alpha!\, 2^\beta \beta!\, 3^\gamma \gamma! \cdots}.\]
If for the moment we leave aside the restriction on the summation
\[n = \alpha + 2\beta + 3\gamma + \cdots,\]
we get for the infinite series, as in \Go{en-F97-s3}{§ 3}, the expression
\[\left( \frac{(1 - x_1 v) \cdots (1 - x_n v)}{(1 - x_1 u) \cdots (1 - x_n u)} - 1 \right).\]
Here, to avoid complications, the system of values \(\alpha = \beta = \gamma = \cdots = 0\) has been excluded from the summation. This expression is to be multiplied by
\[\frac{\Delta(x_1, x_2, \cdots x_n)}{u - v},\]
and then the coefficient of \(u^\lambda (-v)^{n-1-\lambda}\) in its expansion in ascending powers of \(u\) and \(v\) is to be determined. If we replace \(u\) and \(v\) by their reciprocal values, and put
\[f(x) = (x - x_1)(x - x_2) \cdots (x - x_n),\]
then in the expansion of the expression
\[\frac{\Delta(x_1, x_2, \cdots x_n)}{v - u} \left( \frac{f(v)}{f(u)} - \frac{v^n}{u^n} \right)\]
in descending powers of \(u\) and \(v\) we have to find the coefficient of
\[(-1)^{n-1-\lambda} u^{-n-1-\lambda} v^\lambda \qquad (\lambda = 0, 1, \cdots n - 1).\]
Now
\[\frac{1}{v - u} \left( \frac{f(v)}{f(u)} - \frac{v^n}{u^n} \right) = -\frac{1}{u^n} \frac{u^n - v^n}{u - v} + \sum\limits_{\nu} \frac{f(v)}{f'(x_\nu)(v - x_\nu)(u - x_\nu)},\]
and in this the coefficient of \(u^{-n-1-\lambda}\), multiplied by \(\Delta(x_1,\penalty300  x_2,\penalty300  \cdots x_n)\), is equal to
\[\Delta(x_1, x_2, \cdots x_n) \sum \frac{f(v)\, x_\nu^{n+\lambda}}{f'(x_\nu)(v - x_\nu)} = \sum\limits_{\nu} \Delta(x_1, \cdots x_{\nu-1}, v, x_{\nu+1}, \cdots x_n)\, x_\nu^{n+\lambda}.\]
In this sum we have to compute the coefficient of \((-1)^{n-1-\lambda} v^\lambda x_1^{\varkappa_1} x_2^{\varkappa_2} \cdots x_n^{\varkappa_n}\), where \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_n\) satisfy the conditions \Go{en-q-F97-4-2}{(2.)}, \Go{en-F97-s4}{§ 4}. It is zero, except when \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_{n-1} \leq n - 1\) and \(\varkappa_n = n + \lambda\). Hence this partition has the rank \(r = 1\), and
\[(\varkappa) = \left( \begin{array}{c} n - 1 - \lambda \\ \lambda \end{array} \right).\]
\NFolio{F97}{527}Finally, the coefficient of
\[(-1)^{n-1-\lambda} v^\lambda x_1^0 x_2^1 \cdots x_\lambda^{\lambda-1} x_{\lambda+1}^{\lambda+1} \cdots x_{n-1}^{n-1} x_n^{n+\lambda}\]
in \(\Delta(x_1,\penalty300  \cdots x_{n-1},\penalty300  v)\, x_n^{n+\lambda}\) is equal to \(+1\).

Hence
\[\begin{aligned} F(x) = \chi \left( \begin{array}{c} 0 \\ n - 1 \end{array} \right) &- x \chi \left( \begin{array}{c} 1 \\ n - 2 \end{array} \right) + x^2 \chi \left( \begin{array}{c} 2 \\ n - 3 \end{array} \right) \cdots \\ + (-x)^\lambda \chi \left( \begin{array}{c} \lambda \\ n - 1 - \lambda \end{array} \right) &+ \cdots + (-x)^{n-2} \chi \left( \begin{array}{c} n - 2 \\ 1 \end{array} \right) + (-x)^{n-1} \chi \left( \begin{array}{c} n - 1 \\ 0 \end{array} \right). \end{aligned} \tag{2.}\]
The characters of rank one are therefore\FA{q-F97-5-3}
\[\begin{aligned} &\chi \left( \begin{array}{c} 0 \\ n - 1 \end{array} \right) = 1, \qquad \chi \left( \begin{array}{c} 1 \\ n - 2 \end{array} \right) = \alpha - 1, \qquad \chi \left( \begin{array}{c} 2 \\ n - 3 \end{array} \right) = \binom{\alpha - 1}{2} - \beta, \\ &\chi \left( \begin{array}{c} 3 \\ n - 4 \end{array} \right) = \binom{\alpha - 1}{3} - (\alpha - 1) \beta + \gamma, \\ &\chi \left( \begin{array}{c} 4 \\ n - 5 \end{array} \right) = \binom{\alpha - 1}{4} - \binom{\alpha - 1}{2} \beta + (\alpha - 1) \gamma + \binom{\beta}{2} - \delta, \cdots. \end{aligned} \tag{3.}\]
Furthermore,
\[\chi \left( \begin{array}{c} n - 1 \\ 0 \end{array} \right) = (-1)^{\beta + \delta + \cdots} = (-1)^{n-s}, \tag{4.}\]
if \(s = \alpha + \beta + \gamma + \delta + \cdots\) is the number of cycles of \(R\), and in general
\[\chi \left( \begin{array}{c} b \\ a \end{array} \right)_\varrho = (-1)^{\beta + \delta + \cdots} \chi \left( \begin{array}{c} a \\ b \end{array} \right)_\varrho.\]

\Head{\SecMark{F97-s6}{§ 6}§ 6.}
If \(\mathfrak{H}\) is the symmetric and \(\mathfrak{G}\) the alternating group of degree \(n\), and if \(T\) is any odd permutation, then \(\mathfrak{H} = \mathfrak{G} + \mathfrak{G} T\), where the complex \(\mathfrak{G}\) contains the \(\frac{1}{2} n!\) even permutations and the complex \(\mathfrak{G} T = T\mathfrak{G}\) the \(\frac{1}{2} n!\) odd ones. These two complexes are the elements of the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\) of order \(2\). It has two characters, \(1, 1\) and \(1, -1\). Consequently the group \(\mathfrak{H}\) has a character
\[\chi^{(1)}_\varrho = \chi \left( \begin{array}{c} n - 1 \\ 0 \end{array} \right)_\varrho = (-1)^{\beta + \delta + \cdots} = (-1)^{n-s}, \tag{1.}\]
which has the value \(+1\) for the elements of \(\mathfrak{G}\) and the value \(-1\) for those of \(\mathfrak{G} T\). Multiplication by this character of degree one yields from every character \(\chi^{(\varkappa)}\) another one, \(\chi^{(\lambda)}\). Two such characters, for which\FA{q-F97-6-2}
\[\chi^{(\lambda)} = \chi^{(\varkappa)} \chi^{(1)}, \qquad \chi^{(\varkappa)} = \chi^{(\lambda)} \chi^{(1)},\tag{2.}\]
I call \emph{associated}. If \(\chi^{(\varkappa)}(R)\) has the value \(0\) for every odd permutation \(R\), then this character is \NFolio{F97}{528}\emph{self-associated}. Otherwise two associated characters are different from each other. We characterize \(\chi^{(\lambda)}\) by a system of \(n\) numbers that satisfy the conditions\FA{q-F97-6-3}
\[\frac{1}{2} n (n + 1) = \lambda_1 + \lambda_2 + \cdots + \lambda_n, \qquad 0 \leq \lambda_1 < \lambda_2 < \cdots < \lambda_n,\tag{3.}\]
and \(\chi^{(\varkappa)}\) by an analogous partition \Go{en-q-F97-4-2}{(2.)}, \Go{en-F97-s4}{§ 4}, and we call these two partitions associated as well. I will now show that the numbers\FA{q-F97-6-4}
\[\varkappa_1, \varkappa_2, \cdots \varkappa_n, 2n - 1 - \lambda_1, 2n - 1 - \lambda_2, \cdots 2n - 1 - \lambda_n\tag{4.}\]
then agree, apart from the order, with the numbers \(0,\penalty300  1,\penalty300  \cdots 2n - 1\). First of all, the partitions \Go{en-q-F97-6-3}{(3.)} are in this way assigned to each other in pairs. For \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_n\) are \(n\) of the \(2n\) numbers \(0,\penalty300  1,\penalty300  \cdots 2n - 1\). If the \(n\) others are denoted by \(2n - 1 - \lambda_1,\penalty300  2n - 1 - \lambda_2,\penalty300  \cdots 2n - 1 - \lambda_n\), then
\[\sum (\varkappa) + \sum (2n - 1 - \lambda) = 0 + 1 + \cdots + 2n - 1 = n(2n - 1),\]
and hence \(\sum \varkappa = \sum \lambda\). That the relations \Go{en-q-F97-6-2}{(2.)} then hold follows from the equation\FA{q-F97-6-5}
\[\sum\limits_{\varrho} \frac{h_\varrho}{h} \chi^{(1)}_\varrho \chi^{(\varkappa)}_\varrho \chi^{(\lambda)}_\varrho = 1.\tag{5.}\]
To prove it, I form the infinite series
\[\begin{aligned} \sum (-1)^{\beta + \delta + \cdots} &\frac{1}{\alpha!} (x_1 + \cdots + x_n)^\alpha (y_1 + \cdots + y_n)^\alpha \frac{1}{2^\beta \beta!} (x_1^2 + \cdots + x_n^2)^\beta (y_1^2 + \cdots + y_n^2)^\beta \cdots\\ &= e^{(x_1 + \cdots + x_n)(y_1 + \cdots + y_n) - \frac{1}{2}(x_1^2 + \cdots + x_n^2)(y_1^2 + \cdots + y_n^2) + \cdots} \\ &= \prod (1 + x_\mu y_\nu). \end{aligned}\]
Then the sum \Go{en-q-F97-6-5}{(5.)} is equal to the coefficient of \(x_1^{\varkappa_1} \cdots x_n^{\varkappa_n} y_1^{\lambda_1} \cdots y_n^{\lambda_n}\) in the expansion of the product
\[\Delta(x_1, \cdots x_n)\, \Delta(y_1, \cdots y_n) \prod (1 + x_\mu y_\nu).\]
If \(y_1, \cdots y_n\) are replaced by \(-\frac{1}{y_1}, \cdots -\frac{1}{y_n}\), this is the coefficient of \(\pm x_1^{\varkappa_1} \cdots x_n^{\varkappa_n}\penalty200  y_1^{2n-1-\lambda_1} \cdots\penalty200  y_n^{2n-1-\lambda_n}\) in the expansion of the expression
\[\Shrink{0.933}{\Delta(x_1, \cdots x_n)\, \Delta(y_1, \cdots y_n) \prod (y_\nu - x_\mu) = \Delta(x_1, \cdots x_n, y_1, \cdots y_n).}\]
But this is equal to \(0\) unless the \(2n\) numbers \Go{en-q-F97-6-4}{(4.)} are all different from one another, and so agree, apart from the order, with the numbers \(0,\penalty300  1,\penalty300  \cdots 2n - 1\). In that case the coefficient is \(\pm 1\). Even without going into the exact determination of the sign, we get equation \Go{en-q-F97-6-5}{(5.)} from this, because the sum on the left can have only one of the two values \(0\) or \(+1\).

The relation between two associated characters can be presented more conveniently if \(\chi^{(\varkappa)}\) is defined by the characteristic \Go{en-q-F97-4-5}{(5.)}, \Go{en-F97-s4}{§ 4}. Let \(b_1,\penalty300  \cdots b_r,\penalty300  b_{r+1},\penalty300  \cdots b_n\) be the numbers \(0,\penalty300  1,\penalty300  \cdots n - 1\). If \(\varkappa_1, \cdots \varkappa_n\) are then the numbers \(n - 1 - a_{r+1},\penalty300  \cdots n - 1 - a_n,\penalty300  n + b_1,\penalty300  \cdots n + b_r\), \NFolio{F97}{529}then \(2n - 1 - \lambda_1, \cdots 2n - 1 - \lambda_n\) are the numbers \(n - 1 - a_1,\penalty300  \cdots n - 1 - a_r,\penalty300  n + b_{r+1},\penalty300  \cdots n + b_n\), and \(\lambda_1, \cdots \lambda_n\) themselves are the numbers \(n - 1 - b_{r+1},\penalty300  \cdots n - 1 - b_n,\penalty300  n + a_1,\penalty300  \cdots n + a_r\). Hence\FA{q-F97-6-6}
\[(\varkappa) = \left( \begin{array}{c} a_1 \cdots a_r \\ b_1 \cdots b_r \end{array} \right), \qquad (\lambda) = \left( \begin{array}{c} b_1 \cdots b_r \\ a_1 \cdots a_r \end{array} \right)\tag{6.}\]
are associated characteristics, or
\[\chi \left( \begin{array}{c} b_1 \cdots b_r \\ a_1 \cdots a_r \end{array} \right)_\varrho = (-1)^{n-s} \chi \left( \begin{array}{c} a_1 \cdots a_r \\ b_1 \ldots b_r \end{array} \right)_\varrho. \tag{7.}\]

A characteristic is consequently self-associated if and only if \(a_1 = b_1, \cdots a_r = b_r\). But then equation \Go{en-q-F97-4-7}{(7.)}, \Go{en-F97-s4}{§ 4} gives\FA{q-F97-6-8}
\[n = (2a_1 + 1) + \cdots + (2a_r + 1),\tag{8.}\]
a representation of \(n\) as a sum of odd numbers that are all different. Conversely, to every such representation there corresponds a self-associated characteristic
\[(\varkappa) = \left( \begin{array}{c} a_1 \cdots a_r \\ a_1 \cdots a_r \end{array} \right), \qquad a_1 + a_2 + \cdots + a_r = \frac{1}{2}(n - r). \tag{9.}\]

The number \(v\) of self-associated characters of \(\mathfrak{H}\) is therefore equal to the number of representations of \(n\) as a sum of odd numbers that are all different. By the well-known formula
\[\prod (1 + x^{2\varkappa - 1}) = 1 : \prod (1 - (-1)^{\varkappa - 1} x^\varkappa)\]
this number is equal to the difference between the number of partitions
\[n = c_1 + c_2 + c_3 + \cdots, \tag{10.}\]
for which \(\sum (c - 1)\) is even and the number of those for which \(\sum (c - 1)\) is odd, and so to the difference between the number of even and the number of odd classes. The \(k\) classes accordingly divide into
\[\frac{1}{2}(k + v) = u + v \text{ even and } \frac{1}{2}(k - v) = u \text{ odd classes.}\tag{11.}\]
To every representation \Go{en-q-F97-6-8}{(8.)} there corresponds a partition
\[n = 1 + (2a_1 + 1) + \cdots + (2a_{r-1} + 1) + 2a_r,\]
for which \(\sum (c - 1)\) is odd. Hence \(u > v\); only for \(n = 3\) is \(u = v\).

The theorems developed here are important for computing the characters of the alternating group, which, as I will show before long, can likewise be completely determined from their relations to the characters of subgroups.

\Head{\SecMark{F97-s7}{§ 7}§ 7.}
I will single out a few more special cases in which certain values of characters can be determined in a simple way. \NFolio{F97}{530}Let the substitutions of the \(\varrho\)th class consist of \(s\) cycles of \(c_1,\penalty300  c_2,\penalty300  \cdots c_s\) symbols. Then
\[n = c_1 + c_2 + \cdots + c_s, \tag{1.}\]
and let\FA{q-F97-7-2}
\[c_1 \leq c_2 \leq \cdots \leq c_s. \tag{2.}\]
Now \([\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_n] \chi^{(\varkappa)}_\varrho\) is the coefficient of \(x_1^{\varkappa_1} x_2^{\varkappa_2} \cdots x_n^{\varkappa_n}\) in the expansion of the product\FA{q-F97-7-3}
\[(x_1^{c_1} + \cdots + x_n^{c_1}) \cdots (x_1^{c_s} + \cdots + x_n^{c_s}) \Delta(x_1, \cdots x_n). \tag{3.}\]
If the characteristic of \(\chi^{(\varkappa)}\) is
\[(\varkappa) = \left( \begin{array}{c} a_1\, a_2 \cdots a_r \\ b_1\, b_2 \cdots b_r \end{array} \right), \tag{4.}\]
then
\[\varkappa_1, \varkappa_2, \cdots \varkappa_n = n - 1 - a_{r+1}, \cdots n - 1 - a_n, n + b_1, \cdots n + b_r.\]
Any term in the expansion of \(\Delta(x_1, \cdots x_n)\) is \(\pm x_1^{k_1} x_2^{k_2} \cdots x_n^{k_n}\), where \(k_1,\penalty300  k_2,\penalty300  \cdots k_n\) are the numbers \(0,\penalty300  1,\penalty300  \cdots n - 1\). Any term in the expansion of the product\FA{q-F97-7-5}
\[(x_1^{c_1} + \cdots + x_n^{c_1}) \cdots (x_1^{c_s} + \cdots + x_n^{c_s})\tag{5.}\]
is \(x_\sigma^{l_1} x_\tau^{l_2} \cdots x_\omega^{l_{s'}}\), where \(l_1 = c_{\sigma_1} + c_{\sigma_2} + \cdots, l_2 = c_{\tau_1} + c_{\tau_2} + \cdots\), and
\[\sigma_1, \sigma_2, \cdots \qquad \tau_1, \tau_2, \cdots\]
taken together are the numbers \(1,\penalty300  2,\penalty300  \cdots s\). Consequently \(s' \leq s\), and \(s' = s\) only when \(l_1,\penalty300  l_2,\penalty300  \cdots l_s\) agree, apart from the order, with \(c_1,\penalty300  c_2,\penalty300  \cdots c_s\). When these two terms are multiplied together, \(s'\) of the exponents \(k_1,\penalty300  k_2,\penalty300  \cdots k_n\) are increased. If this gives the term \(x_1^{\varkappa_1} x_2^{\varkappa_2} \cdots x_n^{\varkappa_n}\), then \(r\) of the \(n\) exponents \(k_1,\penalty300  k_2,\penalty300  \cdots k_n\), which are \(\leq n - 1\), become greater than \(n - 1\) through this increase, namely equal to
\[n + b_1, \cdots n + b_r.\]
Hence \(s' \geq r\) must hold. This is not possible when \(s < r\), and consequently in that case \(\chi^{(\varkappa)}_\varrho = 0\).

\emph{If the number \(s\) of cycles of which the substitutions of the \(\varrho\)th class consist is smaller than the rank \(r\) of the characteristic \((\varkappa)\), then \(\chi^{(\varkappa)}_\varrho = 0\).}

Now let \(s = r\). Then exactly \(s\) of the exponents \(k_1,\penalty300  k_2,\penalty300  \cdots k_n\) must be increased for them to become equal to \(n + b_1, \cdots n + b_s\), and the remaining \(n - s\) exponents must agree with \(n - 1 - a_{s+1}, \cdots n - 1 - a_n\). Furthermore, we must have \(s' = s\) and \(l_1,\penalty300  l_2,\penalty300  \cdots l_s = c_1,\penalty300  c_2,\penalty300  \cdots c_s\). The \(s\) exponents \(n - 1 - a_1, \cdots n - 1 - a_s\) are each increased by one of the numbers \(c_1, \cdots c_s\), and this produces the numbers \(n + b_1, \cdots n + b_s\). Hence\FA{q-F97-7-6}
\[c_1 - 1 = a_\alpha + b_\lambda, c_2 - 1 = a_\beta + b_\mu, \cdots c_s - 1 = a_\vartheta + b_\tau, \tag{6.}\]
\NFolio{F97}{531}where \(\alpha,\penalty300  \beta,\penalty300  \cdots \vartheta\) and \(\lambda,\penalty300  \mu,\penalty300  \cdots \tau\) are two permutations of the numbers \(1,\penalty300  2,\penalty300  \cdots s\). In a different order, let these \(s\) equations read
\[c_\xi - 1 = a_\gamma + b_1, c_\eta - 1 = a_\delta + b_2, \cdots c_\zeta - 1 = a_\nu + b_s.\]
So we get a contribution to the term
\[[n + b_1, \cdots n + b_s, n - 1 - a_{s+1}, \cdots n - 1 - a_n]\, \chi^{(\varkappa)}_\varrho\, x_1^{n+b_1} \cdots x_s^{n+b_s} x_{s+1}^{n-1-a_{s+1}} \cdots x_n^{n-1-a_n}\]
of \Go{en-q-F97-7-3}{(3.)} by multiplying the term
\[x_1^{n-1-a_\gamma} \cdots x_s^{n-1-a_\nu} x_{s+1}^{n-1-a_{s+1}} \cdots x_n^{n-1-a_n}\]
of \(\Delta(x_1, \cdots x_n)\) by the term \(x_1^{c_\xi} \cdots x_s^{c_\zeta}\) of \Go{en-q-F97-7-5}{(5.)}. Hence
\[\chi^{(\varkappa)}_\varrho = [-a_{s+1} - 1, \cdots -a_n - 1, b_1, \cdots b_s] \sum [-a_{s+1}, \cdots -a_n, -a_\gamma, \cdots -a_\nu],\]
or, if we restore the order \Go{en-q-F97-7-6}{(6.)},
\[\chi^{(\varkappa)}_\varrho = \sum [-a_{s+1} - 1, \cdots -a_n - 1, b_\lambda, \cdots b_\tau]\, [-a_{s+1}, \cdots -a_n, -a_\alpha, \cdots -a_\vartheta],\]
the sum extended over all solutions of the equations \Go{en-q-F97-7-6}{(6.)}. The product of the two signs is equal to
\[\begin{gathered} [b_\lambda, \cdots b_\tau][a_\alpha, \cdots a_\vartheta](-1)^{\frac{1}{2}s(s-1)} \\ \operatorname{sign.} (a_{s+1} - a_\alpha) \cdots (a_n - a_\alpha) \cdots (a_{s+1} - a_\vartheta) \cdots (a_n - a_\vartheta). \end{gathered}\]
Since \(\alpha,\penalty300  \beta,\penalty300  \cdots \vartheta\) differ from \(1,\penalty300  2,\penalty300  \cdots s\) only in their order, the latter sign is equal to
\[\operatorname{sign.} (a_{s+1} - a_1) \cdots (a_n - a_1) \cdots (a_{s+1} - a_s) \cdots (a_n - a_s).\]
Since \(a_1 < a_2 < \cdots < a_s\), and \(a_1,\penalty300  \cdots a_s,\penalty300  a_{s+1} \cdots a_n = 0,\penalty300  1,\penalty300  \cdots n - 1\), the numbers \(0,\penalty300  1,\penalty300  \cdots a_1 - 1\) occur among the numbers \(a_{s+1}, \cdots a_n\), and accordingly exactly \(a_1\) of the \(n - s\) differences \(a_{s+1} - a_1, \cdots a_n - a_1\) are negative. In the same way the numbers \(0,\penalty300  1,\penalty300  \cdots a_2 - 1\), with the exception of \(a_1\), occur among the numbers \(a_{s+1}, \cdots a_n\), and accordingly exactly \(a_2 - 1\) of the \(n - s\) differences \(a_{s+1} - a_2, \cdots a_n - a_2\) are negative.

Hence the last sign is equal to
\[(-1)^{a_1 + (a_2 - 1) + (a_3 - 2) + \cdots + (a_s - s + 1)}.\]
Since, finally, \(b_1 < b_2 < \cdots < b_s\), we have \([b_\lambda,\penalty300  b_\mu,\penalty300  \cdots b_\tau] = [\lambda,\penalty300  \mu,\penalty300  \cdots \tau]\), and consequently
\[\chi^{(\varkappa)}_\varrho = (-1)^{a_1 + a_2 + \cdots + a_s} \sum [\alpha, \beta, \cdots \vartheta][\lambda, \mu, \cdots \tau], \tag{7.}\]
the sum extended over all solutions of the equations \Go{en-q-F97-7-6}{(6.)}. A term of this sum has the value \(+1\) or \(-1\), according as \(\lambda,\penalty300  \mu,\penalty300  \cdots \tau\) is a positive or a negative permutation of \(\alpha,\penalty300  \beta,\penalty300  \cdots \vartheta\).

If, for example,\FA{q-F97-7-8}
\[c_1 - 1 = a_1 + b_1, \qquad c_2 - 1 = a_2 + b_2, \cdots \qquad c_s - 1 = a_s + b_s, \tag{8.}\]
then this gives one solution of the equations \Go{en-q-F97-7-6}{(6.)}. They cannot have another. For if \(a_1 + b_1 = c_1 - 1 = a_\alpha + b_\lambda\), then, \NFolio{F97}{532}because \(a_\alpha \geq a_1\) and \(b_\lambda \geq b_1\), we must have \(a_\alpha = a_1\) and \(b_\lambda = b_1\), and therefore \(\alpha = 1\) and \(\lambda = 1\), and so on. Hence under the condition \Go{en-q-F97-7-8}{(8.)}
\[\chi^{(\varkappa)}_\varrho = (-1)^{a_1 + a_2 + \cdots + a_s}. \tag{9.}\]
Every character \(\chi^{(\varkappa)}\) thus has the value \(\pm 1\) for at least one class. If, still more specially, \(a_1 = b_1, \cdots a_s = b_s\), and so by \Go{en-q-F97-7-8}{(8.)}\FA{q-F97-7-10}
\[c_1 = 2a_1 + 1, \qquad c_2 = 2a_2 + 1, \cdots \qquad c_s = 2a_s + 1, \tag{10.}\]
then\FA{q-F97-7-11}
\[\chi^{(\varkappa)}_\varrho = (-1)^{\frac{1}{2}(n-s)} = (-1)^{\frac{1}{2}(p-1)}, \tag{11.}\]
where
\[p = c_1 c_2 \cdots c_s.\tag{12.}\]
For this product is
\[(1 + 2a_1) \cdots (1 + 2a_s) \equiv 1 + 2(a_1 + \cdots + a_s) \qquad \pmod{4}.\]

But if \(r = s\) and \(a_1 = b_1 \cdots a_s = b_s\) without the condition \Go{en-q-F97-7-10}{(10.)} being satisfied, then
\[\chi^{(\varkappa)}_\varrho = (-1)^{\frac{1}{2}(n-s)} \sum [\alpha, \beta, \cdots \vartheta][\lambda, \mu, \cdots \tau],\]
the sum extended over all solutions of the equations
\[c_1 - 1 = a_\alpha + a_\lambda, \qquad c_2 - 1 = a_\beta + a_\mu, \cdots \qquad c_s - 1 = a_\vartheta + a_\tau.\]
These equations are not satisfied by putting
\[\alpha = \lambda, \qquad \beta = \mu, \cdots \qquad \vartheta = \tau,\]
for otherwise, by \Go{en-q-F97-7-2}{(2.)}, we would have \(\alpha = \lambda = 1,\penalty300  \beta = \mu = 2,\penalty300  \cdots \vartheta = \tau = s\). Hence to every solution there corresponds another,
\[c_1 - 1 = a_\lambda + a_\alpha, \qquad c_2 - 1 = a_\mu + a_\beta, \cdots \qquad c_s - 1 = a_\tau + a_\vartheta,\]
which is different from it, and consequently \(\chi^{(\varkappa)}_\varrho\) is an even number. For all other classes too, as I will show, \(\chi^{(\varkappa)}_\varrho\) is even, with the exception of the one class \Go{en-q-F97-7-10}{(10.)}.

To treat one more example, I will compute \(\chi^{(\varkappa)}_\varrho\) for the case where the permutations of the \(\varrho\)th class consist of one cycle of \(c\) symbols and of \(n - c\) cycles of one symbol each, and I will do so by the method used in \Go{en-F97-s3}{§ 3} to determine \(f^{(\lambda)}\). If we also keep the notation used there, then
\[\begin{aligned} \sum [\lambda_1, \cdots \lambda_n]\, \chi^{(\lambda)}_\varrho x_1^{\lambda_1} \cdots x_n^{\lambda_n} &= (x_1^c + \cdots + x_n^c)(x_1 + \cdots + x_n)^{n-c} \Delta(x_1 \cdots x_n), \\ &= (x_1^c + \cdots + x_n^c) \left( \sum \frac{(n-c)!}{\mu_1! \cdots \mu_n!} x_1^{\mu_1} \cdots x_n^{\mu_n} \right) (\sum [\varkappa_1, \cdots \varkappa_n]\, x_1^{\varkappa_1} \cdots x_n^{\varkappa_n}), \end{aligned}\]
where \(\mu_1 + \cdots + \mu_n = n - c\), and \(\varkappa_1, \cdots \varkappa_n\) are the numbers \(0,\penalty300  1,\penalty300  \cdots n - 1\). If \(\lambda_1 < \lambda_2 < \cdots < \lambda_n\), then \(\chi^{(\lambda)}_\varrho : (n - c)!\) consists of \(n\) parts. We get \NFolio{F97}{533}the first by taking only the first term of the sum \(x_1^c + \cdots + x_n^c\). It is equal to
\[\sum [\varkappa_1, \varkappa_2, \cdots \varkappa_n] \frac{1}{(\lambda_1 - c - \varkappa_1)!} \frac{1}{(\lambda_2 - \varkappa_2)!} \cdots \frac{1}{(\lambda_n - \varkappa_n)!},\]
and so, by \Go{en-F97-s3}{§ 3}, equal to
\[\frac{\Delta(\lambda_1 - c, \lambda_2, \cdots \lambda_n)}{(\lambda_1 - c)!\, \lambda_2! \cdots \lambda_n!}.\]
If we divide by
\[f^{(\lambda)} = \frac{n!\, \Delta(\lambda_1, \lambda_2, \cdots \lambda_n)}{\lambda_1!\, \lambda_2! \cdots \lambda_n!}\]
and multiply by
\[h_\varrho = \frac{n!}{c(n - c)!},\]
then
\[\frac{-c^2 h_\varrho \chi^{(\lambda)}_\varrho}{f^{(\lambda)}}\]
becomes a sum of \(n\) terms, the first of which is
\[\frac{(\lambda_1 - c - \lambda_1)(\lambda_1 - c - \lambda_2) \cdots (\lambda_1 - c - \lambda_n)\, \lambda_1 (\lambda_1 - 1) \cdots (\lambda_1 - c + 1)}{(\lambda_1 - \lambda_2) \cdots (\lambda_1 - \lambda_n)}.\]
So if we put
\[\varphi(x) = (x - \lambda_1) \cdots (x - \lambda_n), \quad \psi(x) = (x - c - \lambda_1) \cdots (x - c - \lambda_n)\, x(x - 1) \cdots (x - c + 1),\]
then
\[\frac{-c^2 h_\varrho \chi^{(\lambda)}_\varrho}{f^{(\lambda)}} = \frac{\psi(\lambda_1)}{\varphi'(\lambda_1)} + \cdots + \frac{\psi(\lambda_n)}{\varphi'(\lambda_n)},\]
or equal to the coefficient of \(x^{-1}\) in the expansion of \(\frac{\psi(x)}{\varphi(x)}\) in descending powers of \(x\). If
\[(\lambda) = \left( \begin{array}{c} a_1\, a_2 \cdots a_r \\ b_1\, b_2 \cdots b_r \end{array} \right),\]
let numerator and denominator of this fraction be multiplied by
\[(x - (n - 1 - a_1)) \cdots (x - (n - 1 - a_r))\; (x - c - (n - 1 - a_1)) \cdots (x - c - (n - 1 - a_r)).\]
Now the numbers
\[\lambda_1, \cdots \lambda_n, n - 1 - a_1, \cdots n - 1 - a_r\]
are equal to
\[0, 1, \cdots n - 1, n + b_1, \cdots n + b_r.\]
If we now replace \(x\) by \(x + n\), the fraction becomes equal to
\[\frac{(x + a_1 + 1) \cdots (x + a_r + 1)(x - c - b_1) \cdots (x - c - b_r)\, x(x - 1) \cdots (x - c + 1)}{(x - b_1) \cdots (x - b_r)(x - c + a_1 + 1) \cdots (x - c + a_r + 1)}.\]
So if
\[f(x) = \frac{(x - b_1) \cdots (x - b_r)}{(x + a_1 + 1) \cdots (x + a_r + 1)}, \tag{13.}\]
\NFolio{F97}{534}then
\[\begin{aligned} \frac{-c^2 h_\varrho \chi^{(\lambda)}_\varrho}{f^{(\lambda)}} &= \left[ \frac{f(x - c)\, x(x - 1) \cdots (x - c + 1)}{f(x)} \right]_{x^{-1}} \\ &= \left[ \frac{\varphi(x - c)\, x(x - 1) \cdots (x - c + 1)}{\varphi(x)} \right]_{x^{-1}},\end{aligned} \tag{14.}\]
that is, equal to the coefficient of \(x^{-1}\) in the expansion of this rational function in descending powers of \(x\), and this formula also remains valid if, using the notation \Go{en-q-F97-4-3}{(3.)} or \Go{en-q-F97-4-4}{(4.)}, \Go{en-F97-s4}{§ 4}, we put
\[\varphi(x) = (x - \lambda_1)(x - \lambda_2) \cdots (x - \lambda_m).\tag{15.}\]
For \(c = 2\), therefore,
\[\frac{h_\varrho \chi^{(\lambda)}_\varrho}{f^{(\lambda)}} = \frac{1}{2} (\sum b(b + 1) - \sum a(a + 1)). \tag{16.}\]
That this expression is an integer I have already proved in \Go{en-F91-s2}{§ 2} of my paper \emph{\Go{en-F91}{Über Gruppencharaktere}}, Sitzungsberichte 1896.

\UnitStart{F98}{1}{1901a. The Characters of the Alternating Group}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1901, pp.~303–315}
\NFolio{F98}{303}\ChapTitle{On the Characters of the Alternating Group}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
The characters of the alternating group of the permutations of \(n\) symbols can be determined by a procedure similar to the one I used (Sitzungsberichte 1900) to compute the characters of the symmetric group.

The alternating group \(\mathfrak{H}\) of degree \(n\) consists of the even or positive permutations of the symmetric group \(\mathfrak{H}'\). A permutation that consists of \(s\) cycles \(C_1,\penalty300  C_2,\penalty300  \cdots C_s\) of \(c_1,\penalty300  c_2,\penalty300  \cdots c_s\) symbols is even or odd according as \(\sum (c - 1) = n - s\) is even or odd. The groups \(\mathfrak{H}\) and \(\mathfrak{H}'\) have the orders \(h = \frac{1}{2} n!\) and \(h' = 2h\); let their elements divide into \(k\) and \(k'\) classes. In \(\mathfrak{H}\) too, two permutations can be conjugate only if they consist of equally many cycles of the same order. The question, however, is whether all such permutations also form only one class in \(\mathfrak{H}\). For two even permutations \(R\) and \(S\) are conjugate in \(\mathfrak{H}\) if and only if there is an \emph{even} permutation \(P\) that satisfies the condition \(P^{-1}RP = S\).

If \(R\) and \(S\) are conjugate in \(\mathfrak{H}'\), this condition is always satisfied when \(R\) commutes with a negative permutation \(T\). For in \(\mathfrak{H}'\) there is a permutation \(Q\) such that \(Q^{-1}RQ = S\). Furthermore, \((TQ)^{-1}R(TQ) = Q^{-1}(T^{-1}RT)Q = Q^{-1}RQ = S\), and of the two permutations \(Q\) and \(TQ\) one is always even. In this case, then, the class of \(\mathfrak{H}\) is completely determined by the numbers \(c_1,\penalty300  c_2,\penalty300  \cdots c_s\).

But if \(R\) commutes with no negative permutation, then \(R\) and \(T^{-1}RT = S\) cannot be conjugate in \(\mathfrak{H}\) if \(T\) is odd. For otherwise there would be a positive permutation \(P\) such that \(P^{-1}SP = R\), and hence the negative permutation \(TP\) would commute with \(R\).

If \(P_1,\penalty300  P_2,\penalty300  \cdots P_h\) are the \(h\) positive permutations, then \(TP_1,\penalty300  TP_2,\penalty300  \cdots TP_h\) are the \(h\) negative ones. Hence
\[P_\lambda^{-1}RP_\lambda, \qquad P_\lambda^{-1}T^{-1}RTP_\lambda \qquad (\lambda = 1, 2, \cdots h)\]
\NFolio{F98}{304}are all the permutations that are conjugate to \(R\) in \(\mathfrak{H}'\). They form one class in \(\mathfrak{H}'\), but two in \(\mathfrak{H}\), which are represented by \(R\) and \(T^{-1}RT = S\). Two such \emph{conjugate classes} of \(\mathfrak{H}\) have the same order.

But for \(R\) to commute only with positive permutations, it is necessary and sufficient that the orders of the cycles of \(R\) be odd numbers that are all different. For every single cycle \(C\) of \(R\) is a permutation that commutes with \(R\), and a negative one if its order \(c\) is even. But if \(c\) is odd, and two of these cycles, say \((1,\penalty300  2,\penalty300  \cdots c)\) and \((c + 1,\penalty300  c + 2,\penalty300  \cdots 2c)\), are of the same order, then \(R\) commutes with the permutation \((1,\penalty300  c + 1)(2,\penalty300  c + 2) \cdots (c,\penalty300  2c)\), which consists of an odd number \(c\) of transpositions, and so is odd.

But if the orders \(c_1,\penalty300  c_2,\penalty300  \cdots c_s\) of the cycles \(C_1,\penalty300  C_2,\penalty300  \cdots C_s\) of \(R\) are odd numbers that are all different, then \(R\) commutes only with positive permutations. These form a group of commuting elements\FA{q-F98-0-1}
\[C_1^{\gamma_1} C_2^{\gamma_2} \cdots C_s^{\gamma_s} \qquad (\gamma_1 = 0, 1, \cdots c_1 - 1, \cdots \gamma_s = 0, 1, \cdots c_s - 1)\tag{1.}\]
of order
\[p = c_1 c_2 \cdots c_s\tag{2.}\]
and are all even, because the basis elements \(C_1,\penalty300  C_2,\penalty300  \cdots C_s\) are all even.

In the symmetric group \(\mathfrak{H}'\), let \(u\) be the number of odd classes and \(u + v\) that of even classes. Then \(v\) is the number of classes of \(\mathfrak{H}'\) whose permutations consist entirely of cycles of different odd orders. In the group \(\mathfrak{H}\) each of these \(v\) classes of \(\mathfrak{H}'\) breaks up into two conjugate classes, but each of the \(u\) other even classes of \(\mathfrak{H}'\) remains one class in \(\mathfrak{H}\) too. Hence
\[k = u + 2v, \qquad k' = 2u + v, \tag{3.}\]
and since \(u > v\), we also have \(k' > k\).

\Head{\SecMark{F98-s2}{§ 2}§ 2.}
With the help of the rules that I developed in \Go{en-F94-s1}{§ 1} of my paper \emph{\Go{en-F94}{Über Relationen zwischen den Charakteren einer Gruppe und denen ihrer Untergruppen}}, Sitzungsberichte 1898 (cited below as U.), the \(k\) characters of \(\mathfrak{H}\) can for the most part be derived from those of \(\mathfrak{H}'\). If in a character \(\chi(S)\) of \(\mathfrak{H}'\) we take for \(S\) only the \(h\) elements \(R\) of \(\mathfrak{H}\), then \(\chi(R)\) is a linear combination of the \(k\) characters \(\varphi^{(\varkappa)}(R)\) of the group \(\mathfrak{H}\),\NFolio{F98}{305}
\[\chi(R) = \sum\limits_{\varkappa} r_\varkappa \varphi^{(\varkappa)}(R),\]
with positive integral coefficients \(r_\varkappa\), and therefore
\[\sum\limits_{R} \chi(R)\, \chi(R^{-1}) = h \sum\limits_{\varkappa} r_\varkappa^2.\]

For the symmetric group the two values \(\chi(R)\) and \(\chi(R^{-1})\) (which in general are complex conjugates) are equal. If \(S\) runs through the \(2h\) elements of \(\mathfrak{H}'\), then
\[\sum\limits_{S} \chi(S)^2 = 2h.\]

If \(T\) is a particular negative permutation, then \(R\) and \(RT\) together run through the \(2h\) elements \(S\) of \(\mathfrak{H}'\), and therefore
\[\sum\limits_{R} \chi(R)^2 + \sum\limits_{R} \chi(RT)^2 = 2h.\]
The character of \(\mathfrak{H}'\) associated with \(\chi(S)\) has the values \(\omega(R) = \chi(R)\), \(\omega(RT) = -\chi(RT)\). Now if \(\chi(S)\) is not self-associated, then \(\chi(S)\) and \(\omega(S)\) are different characters of \(\mathfrak{H}'\), and consequently
\[\sum \chi(S)\, \omega(S) = 0, \qquad \sum \chi(R)^2 = \sum \chi(RT)^2,\]
and so
\[\sum \chi(R)\, \chi(R^{-1}) = h, \qquad \sum r_\varkappa^2 = 1.\]
Hence one of the \(k\) positive numbers \(r_\varkappa\) is equal to \(1\), the others equal to \(0\), and therefore \(\chi(R)\) is a character of \(\mathfrak{H}\). In this way each of the \(u\) pairs of associated characters of \(\mathfrak{H}'\) gives rise to a character of \(\mathfrak{H}\) that satisfies the condition
\[\chi(T^{-1}RT) = \chi(R),\tag{1.}\]
that is, one that is self-conjugate.

But if \(\chi(S)\) is self-associated, then \(\chi(RT) = 0\),
\[\sum \chi(R)^2 = 2h, \qquad \sum r_\varkappa^2 = 2.\]
Consequently two of the numbers \(r_\varkappa\) are equal to \(1\), the others equal to \(0\), and \(\chi(R)\) is equal to the sum of two different characters \(\varphi(R)\) and \(\psi(R)\) of \(\mathfrak{H}\). By U. \Go{en-F94-s2}{§ 2}, since \(\mathfrak{H}\) is an invariant subgroup of \(\mathfrak{H}'\), these are two conjugate characters, so that
\[\psi(R) = \varphi(T^{-1}RT), \quad \chi(R) = \varphi(R) + \psi(R) = \varphi(R) + \varphi(T^{-1}RT). \tag{2.}\]
If \(R\) belongs to one of the \(u\) classes of \(\mathfrak{H}'\) that do not break up, then \(R\) and \(T^{-1}RT\) are conjugate in \(\mathfrak{H}\) too, and therefore for such an element \(R\)
\[\varphi(R) = \psi(R) = \frac{1}{2} \chi(R). \tag{u.}\]
In particular, this holds for \(R = E\). The degrees of the two \NFolio{F98}{306}conjugate characters \(\varphi\) and \(\psi\) are thus equal to each other and equal to half the degree of \(\chi\). But if the orders of the cycles of \(R\) are odd numbers that are all different, so that \(R\) belongs to one of the \(v\) classes of \(\mathfrak{H}'\) that break up, then the values of \(\varphi(R)\) and \(\psi(R)\) can be different, and in fact, if we put \(T^{-1}RT = S\),
\[\varphi(R) = \psi(S), \qquad \varphi(S) = \psi(R). \tag{v.}\]
Each of the \(v\) self-associated characters of \(\mathfrak{H}'\) thus gives rise to two different characters of \(\mathfrak{H}\), and these are conjugate.

The \(u + 2v = k\) characters of \(\mathfrak{H}\) found in this way are all different from one another. For let \(\varphi(R) = \chi(R)\) and \(\bar{\varphi}(R) = \bar{\chi}(R)\) be two of the first \(u\) characters of \(\mathfrak{H}\), and, when \(S\) runs through the \(2h\) elements of \(\mathfrak{H}'\), let \(\bar{\chi}(S)\) be different both from \(\chi(S)\) and from the character associated with \(\chi(S)\). Then
\[\sum\limits_{R} \chi(R)\, \bar{\chi}(R) + \sum\limits_{R} \chi(RT)\, \bar{\chi}(RT) = 0,\]
and, if we replace \(\chi(R)\) by the associated character, also
\[\sum \chi(R)\, \bar{\chi}(R) - \sum \chi(RT)\, \bar{\chi}(RT) = 0,\]
and consequently
\[\sum\limits_{R} \varphi(R)\, \bar{\varphi}(R^{-1}) = 0,\]
so \(\bar{\varphi}(R)\) is different from \(\varphi(R)\).

But if \(\bar{\varphi}(R) = \bar{\chi}(R)\) is one of the first \(u\) characters of \(\mathfrak{H}\), and \(\varphi(R)\) one of the last \(2v\), arising from \(\chi(R) = \varphi(R) + \psi(R)\), then \(\chi(RT) = 0\), and so
\[\sum \bar{\chi}(S^{-1})\, \chi(S) = 0, \qquad \sum \bar{\varphi}(R^{-1})(\varphi(R) + \psi(R)) = 0.\]
Now \(\varphi\) and \(\psi\) are different. If \(\bar{\varphi}\) were equal to one of these two characters, this sum would therefore be equal to \(h\). Finally, one sees in the same way that any two of the last \(2v\) characters of \(\mathfrak{H}\) are different.

So, to determine the \(u + 2v = k\) different characters of \(\mathfrak{H}\), all that remains is to split each of the \(v\) self-associated characters \(\chi\) of \(\mathfrak{H}'\) into two conjugate characters \(\varphi\) and \(\psi\), and this only for the \(v\) permutations \(R\) that consist entirely of cycles of different odd orders.

The \(k' = 2u + v\) characters of \(\mathfrak{H}'\) consist of \(u\) pairs of associated characters and \(v\) characters that are self-associated. The \(k = u + 2v\) characters of \(\mathfrak{H}\) consist of \(v\) pairs of conjugate characters and \(u\) characters that are self-conjugate.

\NFolio{F98}{307}\Head{\SecMark{F98-s3}{§ 3}§ 3.}
I refer first to the examples \(n = 4\) and \(n = 5\) in \Go{en-F91-s3}{§ 3} of my paper \emph{\Go{en-F91}{Über Gruppencharaktere}} and \(n = 6\) in \Go{en-F95-s4}{§ 4} of my paper \emph{\Go{en-F95}{Über die Composition der Charaktere einer Gruppe}}, Sitzungsberichte 1896 and 1899. In these cases \(v = 1\), and likewise for \(n = 7\). I therefore give here the further example \(n = 8\), where \(v = 2\).

In the first column of the accompanying table the class of a permutation is given by the formula \(n = 1 \cdot \alpha + 2 \cdot \beta + \cdots\), that is, by its consisting of \(\alpha\) cycles of order \(1\), \(\beta\) cycles of order \(2\), and so on. If only one cycle of a particular order occurs, the multiplier \(\alpha,\penalty300  \beta,\penalty300  \cdots\) is omitted. First come the \(u = 10\) odd classes, then the \(u + v = 12\) even ones.

Of each of the \(u = 10\) pairs of associated characters only one is given. The other arises from it through multiplication by the character of degree one \(\chi \left(
\begin{array}{c} 7 \\ 0 \end{array} \right)\), which is associated with the principal character \(\chi \left( \begin{array}{c} 0 \\ 7 \end{array} \right) = 1\). In the last two columns stand the \(v = 2\) self-associated characters.

The characters are given by the formulas (11.), \Go{en-F98-s4}{§ 4} and \Go{en-q-F97-5-3}{(3.)}, \Go{en-F97-s5}{§ 5} of my paper \emph{\Go{en-F97}{Über die Charaktere der symmetrischen Gruppe}} and by the following:
\[\begin{aligned} \chi \left( \begin{array}{cc} 0 & 2 \\ 0 & n - 4 \end{array} \right) &= \frac{1}{3} \alpha (\alpha - 2)(\alpha - 4) - \gamma, \\ \chi \left( \begin{array}{cc} 0 & 2 \\ 1 & n - 5 \end{array} \right) &= \frac{1}{8} \alpha (\alpha - 1)(\alpha - 3)(\alpha - 6) + \frac{1}{2} (\alpha - 1)(\alpha - 2) \beta - \frac{1}{2} \beta (\beta - 1) - \delta, \\ \chi \left( \begin{array}{cc} 1 & 2 \\ 0 & n - 5 \end{array} \right) &= \frac{1}{12} \alpha (\alpha - 1)(\alpha - 4)(\alpha - 5) + \beta (\beta - 2) - (\alpha - 1) \gamma, \\ \chi \left( \begin{array}{cc} 0 & 3 \\ 0 & n - 5 \end{array} \right) &= \frac{1}{8} \alpha (\alpha - 2)(\alpha - 3)(\alpha - 5) - \frac{1}{2} \alpha (\alpha - 3) \beta - \frac{1}{2} \beta (\beta - 1) + \delta, \\ \chi \left( \begin{array}{cc} 1 & 2 \\ 1 & n - 6 \end{array} \right) &= \frac{1}{24} \alpha (\alpha - 1)(\alpha - 2)(\alpha - 5)(\alpha - 7) + \frac{1}{6} \alpha (\alpha - 1)(\alpha - 5) \beta \\ &\quad + \frac{1}{2} (\alpha - 1) \beta (\beta - 1) - \frac{1}{2} (\alpha - 1)(\alpha - 2) \gamma + \beta \gamma - (\alpha - 1) \delta. \end{aligned} \tag{1.}\]

In the alternating group the class \((1 + 7)\) breaks up into two classes, which I distinguish by an appended sign \(+\) or \(-\). Likewise the character \(\chi \left( \begin{array}{c} 03 \\ 03 \end{array} \right)\) breaks up into two. The same is true of the class \((3 + 5)\) and the character \(\chi \left( \begin{array}{c} 12 \\ 12 \end{array} \right)\) that corresponds to it.

In the same way as in these examples one finds the characters of the alternating group \(\mathfrak{H}\) for every value of \(n\). Let\FA{q-F98-3-2}
\[c_1 = 2a_1 + 1, \quad c_2 = 2a_2 + 1, \cdots \quad c_s = 2a_s + 1 \qquad (c_1 < c_2 < \cdots < c_s)\tag{2.}\]
be \(s\) different odd numbers whose sum is\NFolio{F98}{310}\FA{q-F98-3-3}
\[c_1 + c_2 + \cdots + c_s = n.\tag{3.}\]
To the class \Go{en-q-F98-3-2}{(2.)} of the symmetric group \(\mathfrak{H}'\) there corresponds the self-associated character\FA{q-F98-3-4}
\[\chi \left( \begin{array}{c} a_1\, a_2 \cdots a_s \\ a_1\, a_2 \cdots a_s \end{array} \right), \tag{4.}\]
and conversely to this character the class \Go{en-q-F98-3-2}{(2.)}. In this way the \(v\) self-associated characters \Go{en-q-F98-3-4}{(4.)} of the group \(\mathfrak{H}'\) and the \(v\) classes \Go{en-q-F98-3-2}{(2.)} are assigned to each other one to one. If \(R\) belongs to the class \Go{en-q-F98-3-2}{(2.)}, and if \(T\) is any negative permutation, then \(R\) and \(T^{-1}RT = S\) represent the two conjugate classes into which the class \Go{en-q-F98-3-2}{(2.)} breaks up in the alternating group \(\mathfrak{H}\). Likewise the character \Go{en-q-F98-3-4}{(4.)} of \(\mathfrak{H}'\) breaks up into two conjugate characters of \(\mathfrak{H}\),
\[\chi(P) = \varphi(P) + \psi(P), \tag{5.}\]
where
\[\psi(P) = \varphi(T^{-1}PT).\]
Then for every class of \(\mathfrak{H}\) represented by \(Q\)\FA{q-F98-3-6}
\[\varphi(Q) = \psi(Q) = \frac{1}{2} \chi(Q),\tag{6.}\]
with the exception of the two classes \((R)\) and \((S)\). I have already shown in \Go{en-F98-s2}{§ 2} that this equation holds for the \(u\) classes of \(\mathfrak{H}\) whose cycles do not satisfy the conditions \Go{en-q-F98-3-2}{(2.)}. But it also holds for \(2v - 2\) of the remaining classes. On the other hand,
\[\begin{aligned} \varphi(R) &= \frac{1}{2}(\varepsilon + \sqrt{\varepsilon p}), & \psi(R) &= \frac{1}{2}(\varepsilon - \sqrt{\varepsilon p}), \\ \varphi(S) &= \frac{1}{2}(\varepsilon - \sqrt{\varepsilon p}), & \psi(S) &= \frac{1}{2}(\varepsilon + \sqrt{\varepsilon p}), \end{aligned} \tag{7.}\]
where
\[p = c_1 c_2 \cdots c_s = \frac{h}{h_R}, \qquad \varepsilon = (-1)^{\frac{1}{2}(p-1)} = (-1)^{\frac{1}{2}(n-s)}.\tag{8.}\]

\NFolio{F98}{308}\Head{\SecMark{F98-h4639}{Symmetric group}Symmetric group.}
\Center{\(h = 8! = 40320\).}
\FitTab{
\begin{tabular}{c|c|cccccccccc|cc} \(1 \cdot \alpha + 2 \cdot \beta + \cdots\) & \(h_\varrho\) & \(\binom{7}{0}\) & \(\binom{1}{6}\) & \(\binom{2}{5}\) & \(\binom{3}{4}\) & \(\binom{01}{05}\) & \(\binom{01}{14}\) & \(\binom{01}{23}\) & \(\binom{02}{04}\) & \(\binom{02}{13}\) & \(\binom{12}{03}\) & \(\binom{03}{03}\) & \(\binom{12}{12}\) \\ \hline \(1 \cdot 6 + 2\) & \(28\) & \(-1\) & \(5\) & \(9\) & \(5\) & \(10\) & \(10\) & \(4\) & \(16\) & \(10\) & \(4\) & \(0\) & \(0\) \\ \(1 \cdot 4 + 4\) & \(420\) & \(-1\) & \(3\) & \(3\) & \(1\) & \(2\) & \(-2\) & \(-2\) & \(0\) & \(-4\) & \(0\) & \(0\) & \(0\) \\ \(1 \cdot 3 + 2 + 3\) & \(1120\) & \(-1\) & \(2\) & \(0\) & \(-1\) & \(1\) & \(1\) & \(1\) & \(-2\) & \(1\) & \(-2\) & \(0\) & \(0\) \\ \(1 \cdot 2 + 2 \cdot 3\) & \(420\) & \(-1\) & \(1\) & \(-3\) & \(-3\) & \(2\) & \(2\) & \(0\) & \(0\) & \(-2\) & \(4\) & \(0\) & \(0\) \\ \(1 \cdot 2 + 6\) & \(3360\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(-1\) & \(0\) & \(0\) & \(1\) & \(1\) & \(0\) & \(0\) \\ \(1 + 2 + 5\) & \(4032\) & \(-1\) & \(0\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(-1\) & \(1\) & \(0\) & \(-1\) & \(0\) & \(0\) \\ \(1 + 3 + 4\) & \(3360\) & \(-1\) & \(0\) & \(0\) & \(1\) & \(-1\) & \(1\) & \(1\) & \(0\) & \(-1\) & \(0\) & \(0\) & \(0\) \\
\end{tabular}}

\NFolio{F98}{309}\Head{\SecMark{F98-h4642}{Alternating group}Alternating group.}
\Center{\(h = \frac{1}{2} 8! = 20160\).}
\FitTab{\begin{tabular}{c|c|cccccccccc|cccc} \(1 \cdot \alpha + 2 \cdot \beta\) & \(h_\varrho\) & \(\binom{0}{7}\) & \(\binom{1}{6}\) & \(\binom{2}{5}\) & \(\binom{3}{4}\) & \(\binom{01}{05}\) & \(\binom{01}{14}\) & \(\binom{01}{23}\) & \(\binom{02}{04}\) & \(\binom{02}{13}\) & \(\binom{12}{03}\) & \(\binom{03}{03}_+\) & \(\binom{03}{03}_-\) & \(\binom{12}{12}_+\) & \(\binom{12}{12}_-\) \\ \hline \(1 \cdot 8\) & \(1\) & \(1\) & \(7\) & \(21\) & \(35\) & \(20\) & \(28\) & \(14\) & \(64\) & \(70\) & \(56\) & \(45\) & \(45\) & \(21\) & \(21\) \\ \(1 \cdot 5 + 3\) & \(112\) & \(1\) & \(4\) & \(6\) & \(5\) & \(5\) & \(1\) & \(-1\) & \(4\) & \(-5\) & \(-4\) & \(0\) & \(0\) & \(-3\) & \(-3\) \\ \(1 \cdot 4 + 2 \cdot 2\) & \(210\) & \(1\) & \(3\) & \(1\) & \(-5\) & \(4\) & \(4\) & \(2\) & \(0\) & \(2\) & \(0\) & \(-3\) & \(-3\) & \(1\) & \(1\) \\ \(1 \cdot 3 + 5\) & \(1344\) & \(1\) & \(2\) & \(1\) & \(0\) & \(0\) & \(-2\) & \(-1\) & \(-1\) & \(0\) & \(1\) & \(0\) & \(0\) & \(1\) & \(1\) \\ \(1 \cdot 2 + 2 + 4\) & \(2520\) & \(1\) & \(1\) & \(-1\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(0\) & \(0\) & \(0\) & \(1\) & \(1\) & \(-1\) & \(-1\) \\ \(1 \cdot 2 + 3 \cdot 2\) & \(1120\) & \(1\) & \(1\) & \(0\) & \(2\) & \(-1\) & \(1\) & \(2\) & \(-2\) & \(1\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(0\) \\ \(1 + 2 \cdot 2 + 3\) & \(1680\) & \(1\) & \(0\) & \(-2\) & \(1\) & \(1\) & \(1\) & \(-1\) & \(0\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(1\) & \(1\) \\
\end{tabular}}

The cyclic permutation \(C = (0,\penalty300  1,\penalty300  2,\penalty300  \cdots a,\penalty300  a + 1,\penalty300  \cdots 2a - 1,\penalty300  2a)\) of order \(c = 2a + 1\) is transformed by the permutation
\[G = (1, 2a)(2, 2a - 1) \cdots (a, a + 1)\]
into
\[G^{-1}CG = (0, 2a, 2a - 1, \cdots a + 1, a, \cdots 2, 1) = C^{-1}.\]
\(G\) consists of \(a = \frac{1}{2}(c - 1)\) transpositions. Hence \(R = C_1 C_2 \cdots C_s\) is transformed into \(H^{-1}RH = R^{-1}\) by a permutation \(H\) that consists of \(\frac{1}{2} \sum (c - 1) = \frac{1}{2}(n - s)\) transpositions. Now under the hypothesis (2) the permutations that transform \(R\) into \(R^{-1}\) are either all even or all odd. Hence \(R\) and \(R^{-1}\) belong in \(\mathfrak{H}\) to the same class or to two different conjugate classes, according as \(\varepsilon = +1\) or \(-1\). In the first case \(\varphi(R) = \varphi(R^{-1})\) is real; in the other, \(\varphi(R)\) and \(\varphi(R^{-1}) = \psi(R)\) are complex conjugate quantities.

\NFolio{F98}{311}\Head{\SecMark{F98-s4}{§ 4}§ 4.}
Before the proof of the theorem stated above I put two remarks that hold for arbitrary groups.

1. Let \(\mathfrak{H}_1\) and \(\mathfrak{H}_2\) be two groups of orders \(h_1\) and \(h_2\) that have only the principal element in common. Furthermore, let every element of \(\mathfrak{H}_1\) commute with every element of \(\mathfrak{H}_2\). Then \(\mathfrak{H} = \mathfrak{H}_1 \mathfrak{H}_2 = \mathfrak{H}_2 \mathfrak{H}_1\) is a group of order \(h = h_1 h_2\). If the elements of \(\mathfrak{H}_1\) and \(\mathfrak{H}_2\) divide into \(k_1\) and \(k_2\) classes, then those of \(\mathfrak{H}\) divide into \(k = k_1 k_2\) classes. If \(A_1,\penalty300  B_1,\penalty300  \cdots R_1,\penalty300  \cdots\) \((A_2,\penalty300  B_2,\penalty300  \cdots R_2,\penalty300  \cdots)\) are representatives of the \(k_1\) \((k_2)\) classes of \(\mathfrak{H}_1\) \((\mathfrak{H}_2)\), then \(A_1 A_2,\penalty300  A_1 B_2,\penalty300  A_2 B_1,\penalty300  B_1 B_2,\penalty300  \cdots R_1 R_2,\penalty300  \cdots\) represent the \(k_1 k_2 = k\) classes of \(\mathfrak{H}\). If \(\chi_1(R_1)\) \((\chi_2(R_2))\) is a character of \(\mathfrak{H}_1\) \((\mathfrak{H}_2)\), and if \(R = R_1 R_2\), then \(\chi(R) = \chi_1(R_1) \chi_2(R_2)\) is a character of \(\mathfrak{H}\). If for \(\chi_1\) \((\chi_2)\) we put in turn each of the \(k_1\) \((k_2)\) different characters of \(\mathfrak{H}_1\) \((\mathfrak{H}_2)\), we get the \(k_1 k_2 = k\) different characters of \(\mathfrak{H}\). These theorems follow at once from the properties by which I defined the characters in \Go{en-F93-s1}{§ 1} of my paper \emph{\Go{en-F93}{Über die Darstellung der endlichen Gruppen durch lineare Substitutionen}}, Sitzungsberichte 1897.

2. Between the characters \(\chi\) of a group \(\mathfrak{H}\) and the characters \(\psi\) of one of its subgroups \(\mathfrak{G}\) there holds, by U. \Go{en-F94-s1}{§ 1} \Go{en-q-F94-1-5}{(5.)}, the relation\FA{q-F98-4-1}
\[\sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = \frac{h}{g h_\varrho} \sum\limits_{(\varrho)} \psi^{(\varkappa)}(P). \tag{1.}\]

The positive integers \(r_{\varkappa\lambda}\) are independent of the class \((\varrho)\) of the element \(R\). The \(g_\varrho\) elements \(P\) of the \(\varrho\)th class of \(\mathfrak{H}\) that are contained in \(\mathfrak{G}\) are distributed over several different classes of \(\mathfrak{G}\), say over \(m\). Let these be represented by \(P_1,\penalty300  P_2,\penalty300  \cdots P_m\). If the class of \(P_\mu\) consists of \(l_\mu\) elements, then
\[\sum\limits_{(\varrho)} \psi(P) = l_1 \psi(P_1) + l_2 \psi(P_2) + \cdots + l_m \psi(P_m).\]

The group of the elements of \(\mathfrak{G}\) that commute with \(P\) is contained in the group of the elements of \(\mathfrak{H}\) that commute with \(P\). In the case I have to consider in what follows, these two groups are identical for each of the \(g_\varrho\) elements \(P\) of \(\mathfrak{G}\) that belong to a particular class \((\varrho)\) of \(\mathfrak{H}\); in other words, every element of \(\mathfrak{H}\) that commutes with \(P\) is contained in \(\mathfrak{G}\). The number of elements of \(\mathfrak{H}\) that commute with \(P\) is \(\frac{h}{h_\varrho}\); the number of elements of \(\mathfrak{G}\) that commute with \(P_\mu\) is \(\frac{g}{l_\mu}\). Hence
\[l_1 = l_2 = \cdots = l_m = \frac{g_\varrho}{m}, \qquad \frac{h}{h_\varrho} = \frac{g}{l_\mu} = \frac{gm}{g_\varrho},\]
\NFolio{F98}{312}and by \Go{en-q-F98-4-1}{(1.)}
\[\psi^{(\varkappa)}(P_1) + \psi^{(\varkappa)}(P_2) + \cdots + \psi^{(\varkappa)}(P_m) = \sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R). \tag{2.}\]

\Head{\SecMark{F98-s5}{§ 5}§ 5.}
I now turn to the proof of the rule that I stated in \Go{en-F98-s3}{§ 3} for computing the characters of the alternating group \(\mathfrak{H}\) of degree \(n\). In doing so I assume that this rule has already been proved for every alternating group \(\mathfrak{H}_1\) of degree \(n_1 < n\).

I use the notation \Go{en-q-F98-3-2}{(2.)} and \Go{en-q-F98-3-3}{(3.)}, \Go{en-F98-s3}{§ 3}, but assume, if \(n\) is odd, that \(s > 1\). I divide the \(n\) symbols into the first \(c_1\) and the last \(n - c_1\), and form the symmetric and the alternating group, \(\mathfrak{H}'_1, \mathfrak{H}_1\) and \(\mathfrak{H}'_2, \mathfrak{H}_2\), for the former \(c_1\) and for the latter \(n - c_1\) symbols. If \(c_1 = 1\), the following arguments need a modification, which I pass over because it is so simple.

Then \(\mathfrak{G} = \mathfrak{H}_1 \mathfrak{H}_2\) is a subgroup of the alternating group \(\mathfrak{H}\) of degree \(n\). Let \(R_1\) consist of one cycle of the first \(c_1\) symbols, and \(R_2\) of \(s - 1\) cycles of \(c_2, \cdots c_s\) of the last \(n - c_1\) symbols. Let \(T_1\) \((T_2)\) be a particular negative permutation of \(\mathfrak{H}'_1\) \((\mathfrak{H}'_2)\). Furthermore, let \(T_1^{-1} R_1 T_1 = S_1\) and \(T_2^{-1} R_2 T_2 = S_2\). If then
\[p_1 = c_1, \; p_2 = c_2 \cdots c_s, \; \varepsilon_1 = (-1)^{\frac{1}{2}(p_1 - 1)}, \; \varepsilon_2 = (-1)^{\frac{1}{2}(p_2 - 1)},\]
there are in \(\mathfrak{H}_1\) two conjugate characters \(\varphi_1(P_1)\) and \(\psi_1(P_1) = \varphi_1(T_1^{-1} P_1 T_1)\) for which
\[\varphi_1(R_1) = \psi_1(S_1) = \frac{1}{2}(\varepsilon_1 + \sqrt{\varepsilon_1 p_1}), \quad \varphi_1(S_1) = \psi_1(R_1) = \frac{1}{2}(\varepsilon_1 - \sqrt{\varepsilon_1 p_1}),\]
and in \(\mathfrak{H}_2\) two conjugate characters \(\varphi_2(P_2)\) and \(\psi_2(P_2) = \varphi_2(T_2^{-1} P_2 T_2)\) for which
\[\varphi_2(R_2) = \psi_2(S_2) = \frac{1}{2}(\varepsilon_2 + \sqrt{\varepsilon_2 p_2}), \quad \varphi_2(S_2) = \psi_2(R_2) = \frac{1}{2}(\varepsilon_2 - \sqrt{\varepsilon_2 p_2}),\]
while for every other class \(\varphi_1(Q_1) = \psi_1(Q_1)\) and \(\varphi_2(Q_2) = \psi_2(Q_2)\) is a rational integer. By \Go{en-F98-s4}{§ 4} this gives four different characters of \(\mathfrak{G}\), \(\varphi_1 \varphi_2,\penalty300  \varphi_1 \psi_2,\penalty300  \varphi_2 \psi_1,\penalty300  \psi_1 \psi_2\). If
\[R_1 R_2 = R, \qquad R_1 S_2 = S, \qquad T_1 T_2 = T,\]
then \(T\) is a positive permutation, and
\[T^{-1} R T = S_1 S_2, \qquad T^{-1} S T = S_1 R_2, \qquad T_2^{-1} R T_2 = S.\]

Hence the two classes \((R_1 R_2)\) and \((S_1 S_2)\) of \(\mathfrak{G}\) unite into one class \((R)\) of \(\mathfrak{H}\), and the two classes \((R_1 S_2)\) and \((S_1 R_2)\) into one class \((S)\); but the two classes \((R)\) and \((S)\) of \(\mathfrak{H}\) are different, because \(T_2\) is odd.

\NFolio{F98}{313}The class \((R)\) can contain only such elements of \(\mathfrak{G}\) as belong to one of the two classes \((R_1 R_2)\) or \((S_1 S_2)\). For every permutation \(P\) of the class \((R)\) consists of \(s\) cycles \(C_1,\penalty300  C_2,\penalty300  \cdots C_s\) of \(c_1, c_2 \cdots c_s\) symbols. If it is to belong to the group \(\mathfrak{G}\), we must have \(P = P_1 P_2\), where \(P_1\) moves only the first \(c_1\) symbols and \(P_2\) only the last \(n - c_1\). But this is possible only if \(P_1 = C_1\) and \(P_2 = C_2 \cdots C_s\), because \(c_1\) is the smallest of the numbers \(c_1,\penalty300  c_2,\penalty300  \cdots c_s\) and so cannot be represented as a sum of some of the numbers \(c_2, \cdots c_s\).

That is the reason why I have divided the \(n\) symbols in just this way into two parts of \(n_1 = c_1\) and \(n_2 = n - c_1\) symbols. But one achieves the same purpose by putting \(n_1 = c_2, n_2 = c_1 + c_3 + \cdots + c_s\), and then one has the further advantage that \(n_1 = 1\) cannot occur.

Accordingly \(P_1\) belongs to the class \((R_1)\) or \((S_1)\), and \(P_2\) to the class \((R_2)\) or \((S_2)\). But as shown above, only the combinations
\[(R) = (R_1 R_2) + (S_1 S_2), \qquad (S) = (R_1 S_2) + (S_1 R_2)\]
are possible.

The elements of \(\mathfrak{H}\) that commute with \(R\) are, by \Go{en-q-F98-0-1}{(1.)}, \Go{en-F98}{§ 1}, all contained in \(\mathfrak{G}\). Hence there is a composite character \(\varphi(P)\) of \(\mathfrak{H}\) for which
\[\varphi(R) = \frac{1}{4}(\varepsilon_1 + \sqrt{\varepsilon_1 p_1})(\varepsilon_2 + \sqrt{\varepsilon_2 p_2}) + \frac{1}{4}(\varepsilon_1 - \sqrt{\varepsilon_1 p_1})(\varepsilon_2 - \sqrt{\varepsilon_2 p_2}).\]
If we put
\[p = p_1 p_2 = c_1 c_2 \cdots c_s, \qquad \varepsilon = \varepsilon_1 \varepsilon_2 = (-1)^{\frac{1}{2}(p-1)} = (-1)^{\frac{1}{2}(n-s)},\]
and if \(\psi(P) = \varphi(T_2^{-1} P T_2)\) is the character conjugate to \(\varphi(P)\), then
\[\varphi(R) = \psi(S) = \frac{1}{2}(\varepsilon + \sqrt{\varepsilon p}), \; \varphi(S) = \psi(R) = \frac{1}{2}(\varepsilon - \sqrt{\varepsilon p}).\]

For every element \(Q_2\) of \(\mathfrak{H}_2\) that does not belong to the class \((R_2)\), we have \(\varphi_2(Q_2) = \varphi_2(T_2^{-1} Q_2 T_2)\). If we now apply formula \Go{en-q-F98-4-1}{(1.)}, \Go{en-F98-s4}{§ 4} to the element \(Q = R_1 Q_2\) of \(\mathfrak{H}\), then on the right, beside every term \(\varphi_1(R_1) \varphi_2(Q_2)\), there also stands the term \(\varphi_1(T_1^{-1} R_1 T_1) \varphi_2(T_2^{-1} Q_2 T_2)\), and the sum of these two terms is a rational number that does not change when \(Q\) is replaced by \(T_2^{-1} Q T_2\). Hence \(\varphi(Q) = \psi(Q)\) is a rational integer, and the same holds for an element \(Q = Q_1 R_2\) or \(Q = Q_1 Q_2\).

Consequently \(\mathfrak{H}\) has a composite character \(\varphi - \psi = \vartheta\) with the values\FA{q-F98-5-1}
\[\vartheta(R) = \sqrt{\varepsilon p}, \quad \vartheta(S) = -\sqrt{\varepsilon p}, \quad \vartheta(Q) = 0,\tag{1.}\]
\NFolio{F98}{314}if \((Q)\) is any class different from the two particular conjugate classes \((R)\) and \((S)\). For each of these two classes \(h_\varrho = \frac{h}{p}\), and therefore
\[\sum\limits_{\varrho} h_\varrho \vartheta_\varrho \vartheta_{\varrho'} = 2h,\]
if \(\vartheta_{\varrho'}\) denotes the complex conjugate of the quantity \(\vartheta_\varrho\). So if, as in \Go{en-F98-s2}{§ 2}, \(\vartheta(P) = \sum r_\varkappa \varphi^{(\varkappa)}(P)\), then \(\sum r_\varkappa^2 = 2\); hence two of the numbers \(r_\varkappa\) are equal to \(\pm 1\), the others equal to \(0\). Now \(\varphi^{(\varkappa)}(E)\) is a positive integer and \(\vartheta(E) = 0\). Consequently \(\vartheta(P)\) is the difference of two simple characters of \(\mathfrak{H}\). The two characters \(\varphi\) and \(\psi\) of \(\mathfrak{H}\) whose difference gave us \(\vartheta\) above may be composite. From now on I denote by \(\varphi\) and \(\psi\) the two simple characters of \(\mathfrak{H}\) whose difference is \(\varphi - \psi = \vartheta\).

If \(\chi(P)\) is one of the \(u\) characters of \(\mathfrak{H}\) that arise from a pair of associated characters of \(\mathfrak{H}'\), then \(\chi(R) = \chi(S)\), and therefore, by \Go{en-q-F98-5-1}{(1.)}, \(\sum h_\varrho \vartheta_\varrho \chi_{\varrho'} = 0\). Consequently neither of the two characters \(\varphi\) or \(\psi\) is equal to \(\chi\); rather, \(\varphi\) and \(\psi\) belong to the \(2v\) characters of \(\mathfrak{H}\) that arise from the \(v\) self-associated characters of \(\mathfrak{H}'\) and that divide into \(v\) pairs of conjugate characters. The character \(\omega\) conjugate to \(\varphi\) is thus different from \(\varphi\). If \(\chi = \varphi + \omega\), then \(\chi(R) = \chi(S)\) and therefore \(\sum h_\varrho \vartheta_\varrho \chi_{\varrho'} = 0\) or \(\sum h_\varrho (\varphi_\varrho - \psi_\varrho)(\varphi_{\varrho'} + \omega_{\varrho'}) = 0\), and, because \(\varphi\) is different from \(\psi\) and from \(\omega\), \(\sum h_\varrho \psi_\varrho \omega_{\varrho'} = h\). Consequently \(\omega = \psi\), or \(\varphi\) and \(\psi\) are conjugate characters.

The pair of conjugate classes \((R)\) and \((S)\) and the pair of conjugate characters \(\varphi\) and \(\psi\) I assign to each other. Then by \Go{en-q-F98-5-1}{(1.)} different pairs \((R), (S)\) correspond to different pairs \(\varphi, \psi\), and conversely. The values of a character are algebraic integers. Hence \(\chi(R) = \chi(S) = 2\varphi(R) - \sqrt{\varepsilon p}\) is an odd (rational) number, whereas \(\chi(Q) = 2\varphi(Q) = 2\psi(Q)\) is an even number.

To be able to apply the inductive argument, we have so far assumed that \(s > 1\). So if \(n\) is odd, there remains one pair of conjugate classes \((R), (S)\) whose permutations consist of a single cycle of \(n\) symbols, and therefore also one pair of conjugate characters \(\varphi, \psi\), whose sum and difference I denote by \(\chi\) and \(\vartheta\). If then \((\bar{R}), (\bar{S})\) is any other pair of conjugate classes, and \(\bar{\varphi}, \bar{\psi}\) the corresponding pair of conjugate characters, and if \(\bar{\vartheta} = \bar{\varphi} - \bar{\psi}\), then \(\sum h_\varrho \bar{\vartheta}_{\varrho'} \varphi_\varrho = 0\) and therefore \(\varphi(\bar{R}) = \varphi(\bar{S}) = \psi(\bar{R}) = \psi(\bar{S})\). So if \((Q)\) is any class, different from \((R)\) and \((S)\), that is different from its conjugate, then \(\vartheta(Q) = 0\), \(\varphi(Q) = \psi(Q) = \frac{1}{2}\chi(Q)\). By \Go{en-F98-s2}{§ 2}, \(\varphi(R) = \psi(S)\) and \(\varphi(S) = \psi(R)\). The elements \(R\) and \(R^{-1}\) belong to the same class if \(n \equiv 1 \pmod{4}\), to two \NFolio{F98}{315}conjugate classes if \(n \equiv -1 \pmod{4}\). Hence in the first case \(\varphi(R)\) and \(\varphi(S)\) are real quantities, in the second complex conjugates. Now \(\sum h_\varrho \varphi_{\varrho'} \vartheta_\varrho = h\); so if \(\varepsilon = (-1)^{\frac{1}{2}(n-1)} = +1\), then \(h_R(\varphi(R)\vartheta(R) + \varphi(S)\vartheta(S)) = h\), and so \(\vartheta(R)^2 = \frac{h}{h_R} = p = n\). But if \(\varepsilon = -1\), then \(h_R(\varphi(R)\vartheta(S) + \varphi(S)\vartheta(R)) = h\), and so \(\vartheta(R)^2 = -p\). Therefore \(\vartheta(R) = \sqrt{\varepsilon p}, \vartheta(S) = -\sqrt{\varepsilon p}\), and accordingly the same laws hold for this assignment as above.

By the condition that \(\chi(R) = \chi(S)\) is odd, but \(\chi(Q)\) otherwise even, the assignment between a pair of conjugate characters whose sum is \(\chi\) and the corresponding pair of conjugate classes \((R), (S)\) is completely determined; and in fact, as asserted above, \(\chi\) must have the characteristic
\[\left( \begin{array}{c} a_1\, a_2 \cdots a_s \\ a_1\, a_2 \cdots a_s \end{array} \right)\]
if
\[c_1 = 2a_1 + 1, \quad c_2 = 2a_2 + 1, \cdots \quad c_s = 2a_s + 1\]
are the orders of the cycles of \(R\). For by formula \Go{en-q-F97-7-11}{(11.)} \Go{en-F97-s7}{§ 7} of my paper \emph{\Go{en-F97}{Über die Charaktere der symmetrischen Gruppe}},
\[\chi \left( \begin{array}{c} a_1 \cdots a_s \\ a_1 \cdots a_s \end{array} \right)(R) = \varepsilon = (-1)^{\frac{1}{2}(p-1)} = (-1)^{\frac{1}{2}(n-s)}\]
is odd. With this the \(k\) characters of \(\mathfrak{H}\) are completely determined.

If the class \((\varkappa)\) and its conjugate correspond to the character \(\chi^{(\varkappa)}\) and its conjugate, then by formula (9.), \Go{en-F98-s4}{§ 4} of the paper just cited and formula \Go{en-q-F98-3-6}{(6.)}, \Go{en-F98-s3}{§ 3} of this paper,
\[f^{(\varkappa)} = \frac{1}{2} \frac{n!\, \Delta(a_1, \cdots a_s)^2}{(a_1! \cdots a_s!)^2 \prod (a_\alpha + a_\beta + 1)}.\]
Now
\[\frac{h}{h_\varkappa} = (2a_1 + 1) \cdots (2a_s + 1)\]
and consequently
\[\frac{h_\varkappa}{f^{(\varkappa)}} = \left( \frac{a_1! \cdots a_s! \prod' (a_\alpha + a_\beta + 1)}{\Delta(a_1, \cdots a_s)} \right)^2\tag{2.}\]
is the square of an integer. The product \(\prod'\) is to be extended only over the \(\frac{1}{2} s(s - 1)\) pairs of different indices. The square root that occurs in \(\chi^{(\varkappa)}_\varkappa\) can therefore be extracted from
\[\frac{\varepsilon h}{h_\varkappa} \text{ or } \frac{\varepsilon h}{f^{(\varkappa)}}.\]
In exceptional cases it can be rational, for example when \(n = 9\) and \(R\) consists of one cycle of 9 symbols.

\UnitStart{F51}{1}{1901b. Solvable Groups. III}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1901, pp.~849–857}
\NFolio{F51}{849}\ChapTitle{On Solvable Groups. III}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
In my paper \emph{\Go{en-F39}{Über auflösbare Gruppen}}, Sitzungsberichte 1893 (cited in what follows as \emph{A. I}), I proved the following theorem:

\emph{If the prime factors of the number \(a\) are all distinct, and every prime factor of \(b\) is greater than the greatest prime factor of \(a\), then in a group \(\mathfrak{H}\) of order \(ab\) there are exactly \(b\) elements whose order divides \(b\).}

Using the theory of group characters, I want to prove here that these \(b\) elements form a group which, being the only one of its kind, must be a characteristic subgroup of \(\mathfrak{H}\). In my paper \emph{\Go{en-F45}{Über endliche Gruppen}}, Sitzungsberichte 1895, I showed (\Go{en-F45-s2}{§ 2}, II):

\emph{If \(\mathfrak{A}\) is an invariant subgroup of \(\mathfrak{B}\) and \(\mathfrak{B}\) is an invariant subgroup of \(\mathfrak{C}\), if \(a\) and \(ab\) are the orders of \(\mathfrak{A}\) and \(\mathfrak{B}\), and if \(a\) and \(b\) are relatively prime, then \(\mathfrak{A}\) is also an invariant subgroup of \(\mathfrak{C}\).}

Thus the general theorem stated above is an immediate consequence of the more specific theorem:

I. \emph{If the order \(h\) of the group \(\mathfrak{H}\) is divisible by only the first power of the prime number \(p\) and \(p-1\) is relatively prime to \(h\), then \(\mathfrak{H}\) contains one and only one (hence characteristic) subgroup of order \(h:p\). It consists of all the elements of the group \(\mathfrak{H}\) whose order is not divisible by \(p\).}

The condition that \(p-1\) and \(h\) be relatively prime is always met if \(p\) is the smallest prime factor of \(h\). Mr. \textsc{Burnside} proves the theorem above for the two cases \(p=3\) and \(5\) in his interesting paper \emph{On some properties of groups of odd order (Proceedings of the London Math. Soc., vol. XXXIII)}, in which he used the theory of group characters for the first time to investigate the properties of a group. But even in the long familiar case \(p=2\) the proof rests on the same foundations. For if we represent \(\mathfrak{H}\) as a transitive group of permutations of \(h\) symbols, \NFolio{F51}{850}half these permutations are even and half are odd. Thus \(\mathfrak{H}\) has a character of degree one with value \(+1\) on the even permutations and \(-1\) on the odd permutations.

A group \(\mathfrak{H}\) whose order \(h\) is divisible by the prime number \(p\) contains an element \(P\) of order \(p\). The powers of \(P\) form a group \(\mathfrak{P}\), and the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{P}\) form a group \(\mathfrak{Q}\) of order \(q\). If \(Q\) is an element of \(\mathfrak{Q}\), then \(Q^{-1}PQ=P^s\). Now if \(p-1\) is relatively prime to \(q\), we must have \(s\equiv 1 \pmod{p}\), so that \(Q\) commutes with \(P\). For since \(Q^q=E\), we have \(P=Q^{-q}PQ^q=P^{(s^q)}\), and hence \(s^q\equiv 1 \pmod{p}\). Since we also have \(s^{p-1}\equiv 1\), and since \(q\) and \(p-1\) are relatively prime, it follows that \(s\equiv 1\) (\emph{A. I}, § 3).

Suppose the elements of \(\mathfrak{H}\) fall into \(k\) classes of conjugate elements. No two of the \(p-1\) elements \(P,\penalty300  P^2,\penalty300  \cdots P^{p-1}\) are conjugate. For if \(H^{-1}P^{\alpha}H=P^{\beta}\) and \(\alpha\gamma\equiv 1 \pmod{p}\), then \(H^{-1}PH=P^{\beta\gamma}\), so \(H^{-1}\mathfrak{P} H=\mathfrak{P}\). Hence \(H\) belongs to the group \(\mathfrak{Q}\), and so, as we have just shown, \(\beta\gamma\equiv 1\) and therefore \(\alpha\equiv\beta\).

Let the \(k\) distinct characters of \(\mathfrak{H}\) be
\[\chi^{(\varkappa)}(R) \qquad (\varkappa=0,1,\cdots k-1).\]
Then (\emph{\Go{en-F92}{Über die Primfactoren der Gruppendeterminante}}, Sitzungsberichte 1896; cited below as \emph{Pr.}; \Go{en-F92-s7}{§ 7}, \Go{en-q-F92-7-8}{(8.)}) we have
\[\sum\limits_{\varkappa}\chi^{(\varkappa)}(R^{-1})\chi^{(\varkappa)}(R)=\frac{h}{h_R}, \tag{1.}\]
where \(h_R\) denotes the number of elements conjugate to \(R\); on the other hand,\FA{q-F51-0-2}
\[\sum\limits_{\varkappa}\chi^{(\varkappa)}(R^{-1})\chi^{(\varkappa)}(S)=0, \tag{2.}\]
if the elements \(R\) and \(S\) are not \emph{conjugate}.

Thus under the hypotheses above we have\FA{q-F51-0-3}
\[\sum\limits_{\varkappa}\chi^{(\varkappa)}(P^{-1})\chi^{(\varkappa)}(P^{\alpha})=0, \qquad (\alpha=2,3,\cdots p-1),\tag{3.}\]
but\FA{q-F51-0-4}
\[\sum\limits_{\varkappa}\chi^{(\varkappa)}(P^{-1})\chi^{(\varkappa)}(P)=\frac{h}{h_P}. \tag{4.}\]
If \(\chi^{(\varkappa)}(E)=f^{(\varkappa)}\), then \(\chi^{(\varkappa)}(P)\) is a sum of \(f^{(\varkappa)}\) roots of the equation \(x^p=1\) (\emph{Pr.} \Go{en-F92-s12}{§ 12}, \Go{en-q-F92-12-6}{(6.)}). The individual roots are determined by the fact that \(\chi^{(\varkappa)}(P^{\alpha})\) is the sum of their \(\alpha\)\textsuperscript{th} powers. So if \(\varrho\) is a primitive \(p\)\textsuperscript{th} root of unity, then\FA{q-F51-0-5}
\[\begin{aligned} \chi^{(\varkappa)}(P)&=r_0^{(\varkappa)}+r_1^{(\varkappa)}\varrho+\cdots+r_{p-1}^{(\varkappa)}\varrho^{p-1},\\ \chi^{(\varkappa)}(P^{\alpha})&=r_0^{(\varkappa)}+r_1^{(\varkappa)}\varrho^{\alpha}+\cdots+r_{p-1}^{(\varkappa)}\varrho^{(p-1)\alpha},\\ \chi^{(\varkappa)}(E)&=r_0^{(\varkappa)}+r_1^{(\varkappa)}+\cdots+r_{p-1}^{(\varkappa)}, \end{aligned} \tag{5.}\]
\NFolio{F51}{851}where \(r_0^{(\varkappa)}, r_1^{(\varkappa)}\cdots r_{p-1}^{(\varkappa)}\) are nonnegative integers. Hence by \Go{en-q-F51-0-3}{(3.)} and \Go{en-q-F51-0-4}{(4.)},
\[\sum\limits_{\varkappa}(r_0^{(\varkappa)}+r_1^{(\varkappa)}\varrho^{-1}+r_2^{(\varkappa)}\varrho^{-2}+\cdots+r_{p-1}^{(\varkappa)}\varrho^{-p+1})(r_0^{(\varkappa)}+r_1^{(\varkappa)}\varrho^{\alpha}+r_2^{(\varkappa)}\varrho^{2\alpha}+\cdots+r_{p-1}^{(\varkappa)}\varrho^{(p-1)\alpha})=0\]
for \(\alpha=2,\penalty300 3,\penalty300 \cdots p-1\), but \(=\frac{h}{h_P}\) for \(\alpha=1\).

I also use the symbols \(r_p^{(\varkappa)},\penalty300  r_{p+1}^{(\varkappa)},\penalty300  \cdots\), setting \(r_{\alpha}^{(\varkappa)}=r_{\beta}^{(\varkappa)}\) whenever \(\alpha\equiv\beta \pmod{p}\). On the left-hand side, after reduction by the equation \(\varrho^p=1\), the term independent of \(\varrho\) is then
\[\sum\limits_{\varkappa}(r_0^{(\varkappa)}r_0^{(\varkappa)}+r_{\alpha}^{(\varkappa)}r_1^{(\varkappa)}+r_{2\alpha}^{(\varkappa)}r_2^{(\varkappa)}+\cdots+r_{(p-1)\alpha}^{(\varkappa)}r_{p-1}^{(\varkappa)})=\sum\limits_{\varkappa}r_0^{(\varkappa)}r_0^{(\varkappa)}+\sum\limits_{\varkappa}\sum\limits_{\beta}r_{\alpha\beta}^{(\varkappa)}r_{\beta}^{(\varkappa)},\]
where \(\beta\) runs through the values \(1,\penalty300  2,\penalty300  \cdots p-1\).

The equations just found still hold if we replace \(\varrho\) by \(\varrho^2,\penalty300  \varrho^3,\penalty300  \cdots \varrho^{p-1}\). For \(\varrho=1\), however, we have
\[\sum\limits_{\varkappa}(r_0^{(\varkappa)}+r_1^{(\varkappa)}+\cdots+r_{p-1}^{(\varkappa)})^2=\sum\limits_{\varkappa}f^{(\varkappa)2}=h.\]
Adding the \(p\) equations found in this way gives
\[\sum\limits_{\varkappa}r_0^{(\varkappa)}r_0^{(\varkappa)}+\sum\limits_{\varkappa}\sum\limits_{\beta}r_{\alpha\beta}^{(\varkappa)}r_{\beta}^{(\varkappa)}=\frac{h}{p}\]
for \(\alpha=2,\penalty300  3,\penalty300  \cdots p-1\), while for \(\alpha=1\) the value is \(\frac{h}{p}+(p-1)\frac{h}{ph_P}\). If we multiply by \(\alpha\) and sum over \(\alpha\) from \(1\) to \(p-1\), we get
\[\frac{1}{2}p(p-1)\sum\limits_{\varkappa}r_0^{(\varkappa)}r_0^{(\varkappa)}+\sum\limits_{\varkappa}\sum\limits_{\alpha,\beta}\alpha r_{\alpha\beta}^{(\varkappa)}r_{\beta}^{(\varkappa)}=\frac{1}{2}(p-1)h+(p-1)\frac{h}{ph_P}.\]
Hence, if \(p\) is odd, the congruence
\[\sum\limits_{\varkappa}\sum\limits_{\alpha,\beta}\alpha r_{\alpha\beta}^{(\varkappa)}r_{\beta}^{(\varkappa)}\equiv-\frac{h}{ph_P} \pmod{p}\]
holds, where \(\alpha\) and \(\beta\) each run through \(p-1\) numbers congruent to the numbers \(1,\penalty300  2,\penalty300  \cdots p-1 \pmod{p}\). By \(\beta^{-1} \pmod{p}\) I mean the integer \(\gamma\) that satisfies the congruence \(\beta\gamma\equiv 1\). If we now replace the summation index \(\alpha\) in the congruence above by \(\alpha\beta^{-1}\), we get
\[\sum\limits_{\varkappa}(\sum\limits_{\alpha}\alpha r_{\alpha}^{(\varkappa)})(\sum\limits_{\beta}\beta^{-1}r_{\beta}^{(\varkappa)})\equiv-\frac{h}{ph_P} \pmod{p}.\]

I now assume that \(h\) is divisible by only the first power of \(p\). Then \(\frac{h}{ph_P}\) is not divisible by \(p\). So there is a value of \(\varkappa\) for which
\[\sum\limits_{\alpha}\alpha r_{\alpha}^{(\varkappa)}=r_1^{(\varkappa)}+2r_2^{(\varkappa)}+\cdots+(p-1)r_{p-1}^{(\varkappa)}\]
is not divisible by \(p\). The last expression is the exponent of the power of \(\varrho\) that equals the product of the \(f^{(\varkappa)}\) roots of unity \NFolio{F51}{852}in the sum \Go{en-q-F51-0-5}{(5.)}. But this product \(\vartheta(P)\) is a character of \(\mathfrak{H}\) of degree one (\emph{Pr.} \Go{en-F92-s12}{§ 12}, \Go{en-q-F92-12-9}{(9.)}). Thus the group \(\mathfrak{H}\) has a character of degree one whose value for \(R = P\) is a primitive \(p^{\mathrm{th}}\) root of unity.

For an element \(S\) of order \(s\), \(\vartheta(S)\) is an \(s^{\mathrm{th}}\) root of unity. If \(g = \frac{h}{p}\), then \(\vartheta(R)^g = \chi(R)\) is also a character of \(\mathfrak{H}\) of degree one. Its value for \(R = P\) is a primitive \(p^{\mathrm{th}}\) root of unity, but for every element \(R\) whose order divides \(g\) its value is \(1\). Now I showed (\emph{\Go{en-F94}{Über Relationen zwischen den Charakteren einer Gruppe und denen ihrer Untergruppen}}, Sitzungsberichte 1898; \Go{en-F94-s4}{§ 4}, II; cited below as \emph{Rel.}):

\emph{If \(\chi(R)\) is an \(f^{\mathrm{th}}\)-degree character of the group \(\mathfrak{H}\), then all the elements \(R\) of \(\mathfrak{H}\) for which \(\chi(R) = f\) form an invariant subgroup \(\mathfrak{G}\) of \(\mathfrak{H}\), and the character \(\chi\) belongs to the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\).}

Thus \(\mathfrak{H}\) has an invariant subgroup \(\mathfrak{G}\) consisting of all the elements of \(\mathfrak{H}\) for which \(\chi(R) = 1\). It does not contain the element \(P\), so it is \(< \mathfrak{H}\). But it contains all the elements of \(\mathfrak{H}\) whose order divides \(g\). If, on factoring into primes, we have \(g = a^\alpha b^\beta c^\gamma \cdots\), then \(\mathfrak{H}\) contains subgroups of orders \(a^\alpha\), \(b^\beta\), \(c^\gamma\), \(\cdots\). Since these are all contained in \(\mathfrak{G}\), the order of \(\mathfrak{G}\) is divisible by \(a^\alpha\), \(b^\beta\), \(c^\gamma\), \(\cdots\), hence by \(g\), and consequently, since it is \(< h\), it equals \(g\). This also gives a new proof of the theorems developed in the paper \emph{A. I}, which have not been assumed here.

Theorem I requires \(p-1\) to be relatively prime to \(h\). But as the proof shows, it is enough for \(p-1\) to be relatively prime to \(q\). For example, by \textsc{Sylow}, the order of a transitive group \(\mathfrak{H}\) of permutations of \(p\) symbols is a number of the form
\[h = pq\ (np+1),\]
where \(q\) is a divisor of \(p-1\), and \(np+1\) is the number of groups \(\mathfrak{P}\) of order \(p\) contained in \(\mathfrak{H}\). The elements of \(\mathfrak{H}\) that commute with such a group \(\mathfrak{P}\) form a metacyclic group \(\mathfrak{Q}\) of order \(pq\). Now \textsc{Mathieu} observed: “\emph{If \(q = 1\), then \(n = 0\).}” For then, by Theorem I, \(\mathfrak{H}\) has one and only one subgroup \(\mathfrak{G}\) of order \(np+1\). But the permutations of the transitive group \(\mathfrak{H}\) that leave \(x_\alpha\) unchanged form just such a group \(\mathfrak{G}\). Thus every permutation of \(\mathfrak{G}\) leaves the symbol \(x_\alpha\) unchanged, that is, it leaves \(x_0,\penalty300  x_1,\penalty300  \cdots x_{p-1}\) unchanged, and so \(\mathfrak{G}\) is the principal group and for its order we have \(np+1 = 1\).

\Head{\SecMark{F51-s2}{§ 2}§ 2.}
In much the same way we can complete and simplify the more general considerations I set out in my paper \NFolio{F51}{853}\emph{Über auflösbare Gruppen} II, Sitzungsberichte 1895 (cited below as \emph{A. II}). Let \(\mathfrak{F}\) be a subgroup of \(\mathfrak{H}\) no two of whose elements are conjugate in \(\mathfrak{H}\). So if \(A\) and \(B\) are two elements of \(\mathfrak{F}\), then the conjugate of \(A\) given by the element \(B^{-1}AB\) of \(\mathfrak{F}\) is equal to \(A\); that is, any two elements of \(\mathfrak{F}\) commute, \(AB = BA\).

Let \(m\) be the rank of the commutative group \(\mathfrak{F}\), let \(L_1, L_2 \cdots L_m\) be a basis of \(\mathfrak{F}\), and let \(l_\mu\) be the order of \(L_\mu\). Then every element \(P\) of \(\mathfrak{F}\) can be put in the form \(P = L_1^{\lambda_1} L_2^{\lambda_2} \cdots L_m^{\lambda_m}\), and in only one way. If, further, \(\varrho_\mu\) is a primitive \(l_\mu^{\mathrm{th}}\) root of unity, and \(\alpha_1, \alpha_2 \cdots \alpha_m\) are any \(m\) numbers, then
\[\psi(P) = \varrho_1^{\alpha_1\lambda_1} \varrho_2^{\alpha_2\lambda_2} \cdots \varrho_m^{\alpha_m\lambda_m}\]
is a character of \(\mathfrak{F}\). If \(A = L_1^{\alpha_1} L_2^{\alpha_2} \cdots L_m^{\alpha_m}\), I denote this character by \(\psi_A(P)\). If \(f\) is the order of \(\mathfrak{F}\), this assigns the \(f\) characters of \(\mathfrak{F}\) to the elements \(A\), but the assignment depends on the choice of basis and on the choice of the roots \(\varrho_1, \cdots \varrho_m\) (cf. H. \textsc{Weber}, \emph{Theorie der \textsc{Abel}'schen Zahlkörper} \textup{[Theory of Abelian Number Fields]}, Act. Math. vol. 9, p. 112). The product of two characters (of degree one) is another such character, and in fact \(\psi_A(P)\psi_B(P) = \psi_{AB}(P)\). The inverse of \(\psi_A(P)\) is the character \(\psi_A(P)^{-1} = \psi_A(P^{-1}) = \psi_{A^{-1}}(P)\).

Between the characters \(\chi^{(\varkappa)}(R)\) of the group \(\mathfrak{H}\) and the characters \(\psi_A(P)\) of \(\mathfrak{F}\) there are relations (\emph{Rel.} \Go{en-F94-s1}{§ 1}) of the form\FA{q-F51-2-6}
\[\chi^{(\varkappa)}(P) = \sum\limits_{A} r_A^{(\varkappa)} \psi_A(P), \tag{6.}\]
whose coefficients \(r_A^{(\varkappa)}\) are positive integers. The sum runs over all elements \(A\) of \(\mathfrak{F}\). By hypothesis, equation \Go{en-q-F51-0-2}{(2.)}, \Go{en-F51}{§ 1}, holds for any two distinct elements of \(\mathfrak{F}\). Hence
\[\sum\limits_{\varkappa} \sum\limits_{A,B} r_A^{(\varkappa)} \psi_A(P^{-1}) r_B^{(\varkappa)} \psi_B(Q) = 0,\]
but if \(P = Q\) the value is \(\frac{h}{h_P}\). If we set
\[\sum\limits_{\varkappa} r_A^{(\varkappa)} r_B^{(\varkappa)} = s_{A,B} = s_{B,A},\]
then
\[\sum\limits_{A,B} s_{A,B} \psi_A(P^{-1}) \psi_B(Q) = 0,\]
or \(\frac{h}{h_P}\). Hence
\[\sum\limits_{Q} \psi_B(Q) \left( \sum\limits_{A,C} s_{A,C} \psi_A(P) \psi_C(Q^{-1}) \right) = \frac{h}{h_P} \psi_B(P).\]

Now \(\sum\limits_{Q} \psi_B(Q) \psi_C(Q^{-1}) = 0\), but if \(B = C\) the sum is \(f\). Hence
\[\sum\limits_{A} s_{A,B} \psi_A(P) = \frac{h}{f h_P} \psi_B(P),\]
\NFolio{F51}{854}and in just the same way this equation gives
\[s_{A,B} = \frac{h}{f^2} \sum\limits_{P} \frac{1}{h_P} \psi_A(P^{-1}) \psi_B(P).\]

Now \(\psi_A(P^{-1}) = \psi_{A^{-1}}(P)\) and \(\psi_{A^{-1}}(P)\psi_B(P) = \psi_{A^{-1}B}(P)\). So if we set
\[s_{A,E} = s_A = \frac{h}{f^2} \sum\limits_{P} \frac{1}{h_P} \psi_A(P),\]
then
\[s_{A,B} = s_{B,A} = s_{A^{-1}B} = s_{AB^{-1}}.\]

Further, \(\sum\limits_{A} \psi_A(P) = 0\), but if \(P = E\) the sum is \(f\). Hence
\[\sum\limits_{A} s_A = \frac{h}{f} = g.\]

Formula \Go{en-q-F51-2-6}{(6.)} holds for every element \(P\) of \(\mathfrak{F}\), hence also for \(P^\alpha\) and for \(E\). Thus it gives the expression for \(\chi^{(\varkappa)}(P)\) as a sum of \(f^{(\varkappa)}\) roots of unity. Their product
\[\vartheta^{(\varkappa)}(P) = \prod\limits_{A} \psi_A(P)^{r_A^{(\varkappa)}}\]
is a character of \(\mathfrak{H}\) of degree one; more precisely, there is a character \(\vartheta^{(\varkappa)}(R)\) that takes the values given on the elements \(P\) of the group \(\mathfrak{F}\). Hence
\[\vartheta_B(P) = \prod\limits_{\varkappa} \vartheta^{(\varkappa)}(P)^{r_B^{(\varkappa)}} = \prod\limits_{A} \psi_A(P)^{s_{AB^{-1}}}\]
is also a character of \(\mathfrak{H}\) of degree one, or, on replacing \(A\) by \(AB\),
\[\vartheta_B(P) = \prod\limits_{A} \psi_{AB}(P)^{s_A} = \psi_B(P)^g \prod\limits_{A} \psi_A(P)^{s_A};\]
and finally so is
\[\frac{\vartheta_B(P)}{\vartheta_C(P)} = \psi_{BC^{-1}}(P)^g,\]
or, on setting \(BC^{-1} = A\), \(\psi_A(P)^g\).

If we now assume that \(f\) and \(g\) are relatively prime, it follows that \(\psi_A(P)\) is itself a character of \(\mathfrak{H}\); that is, there are one or more characters of degree one \(\chi(R)\) of \(\mathfrak{H}\) that take the values \(\psi_A(P)\) on the elements \(P\) of the group \(\mathfrak{F}\). Let \(\mathfrak{G}\) be the complex of elements of \(\mathfrak{H}\) whose order divides \(g\). Then if \(gg' \equiv 1 \pmod{f}\), \(\chi(R)^{gg'}\) is a character of \(\mathfrak{H}\) of degree one with the same property, and it equals \(1\) on the elements of the complex \(\mathfrak{G}\). I denote such \NFolio{F51}{855}a character by \(\chi_A(R)\). All elements of \(\mathfrak{H}\) on which each of the \(f\) distinct characters satisfies \(\chi_A(R) = 1\) form an invariant subgroup of \(\mathfrak{H}\), and this is precisely \(\mathfrak{G}\). For let \(R\) be an element of \(\mathfrak{H}\) that does not belong to the complex \(\mathfrak{G}\). Then the order of \(R\) is divisible by a prime factor \(p\) of \(f\). Let \(p^\lambda\) be the highest power of \(p\) dividing \(f\), and let \(\mathfrak{P}\) be a subgroup of order \(p^\lambda\) in \(\mathfrak{F}\). Then \(R^{h:p^\lambda} = Q\) is an element other than \(E\) in \(\mathfrak{H}\) whose order is a power of \(p\). Now any two groups of order \(p^\lambda\) contained in \(\mathfrak{H}\) are conjugate, and \(Q\) is contained in one of these groups. Thus an element conjugate to \(Q\), say \(P\), is contained in \(\mathfrak{P}\). We can now choose the character \(\psi_A\) so that the value \(\psi_A(P)\) differs from 1. But this value is equal to \(\chi_A(P) = \chi_A(Q)\). Hence \(\chi_A(R)\) also differs from 1.

The group \(\mathfrak{G}\) is divisible by \(\mathfrak{P}\), so its order is divisible by \(p^\lambda\), and hence, since we can take \(p\) to be any prime number dividing \(g\), by \(g\). Its order, however, contains no prime number \(l\) dividing \(f\), for otherwise \(\mathfrak{G}\) would contain an element of order \(l\). Thus the order of \(\mathfrak{G}\) is \(g\). This proves the theorem:

II. \emph{If \(f\) and \(g\) are relatively prime numbers and a group \(\mathfrak{H}\) of order \(fg\) contains a group \(\mathfrak{F}\) of order \(f\) no two of whose elements are conjugate in \(\mathfrak{H}\), then \(\mathfrak{H}\) contains one and only one characteristic subgroup of order \(g\). It consists of all the elements of \(\mathfrak{H}\) whose order divides \(g\).}

Then \(\mathfrak{H} = \mathfrak{F}\mathfrak{G} = \mathfrak{G}\mathfrak{F}\), the group \(\mathfrak{F}\) is isomorphic to the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\), and the characters of \(\mathfrak{F}\) or \(\frac{\mathfrak{H}}{\mathfrak{G}}\) are also characters of \(\mathfrak{H}\). For every element of the complex \(\mathfrak{G} P\) they have the same value \(\chi(P) = \psi(P)\).

The following theorem holds more generally (cf. the paper \emph{\Go{en-F17}{Über Gruppen von vertauschbaren Elementen}}, Journal für Math., vol. 86, § 3, V):

III. \emph{If a group \(\mathfrak{H}\) of order \(fg\) contains a group \(\mathfrak{F}\) of order \(f\) no two of whose elements are conjugate in \(\mathfrak{H}\), if the \(g\)\textsuperscript{th} powers of the elements of \(\mathfrak{F}\) form a group \(\mathfrak{A}\) of order \(a\), and if \(\mathfrak{B}\) is the group of elements of \(\mathfrak{F}\) whose \(g\)\textsuperscript{th} power is \(E\), then \(\mathfrak{H}\) contains an invariant subgroup that contains all the elements of \(\mathfrak{H}\) whose order is relatively prime to \(a\), and whose greatest common divisor with \(\mathfrak{F}\) is \(\mathfrak{B}\).}

The theorem I proved in \emph{A. II}, \Go{en-F47-s3}{§ 3}, involves a group \(\mathfrak{H}_1\) of order \(a_1 b\) that contains a group \(\mathfrak{A}_1\) of order \(a_1\). The numbers \(a_1\) and \(b\) are relatively prime, and every element of \(\mathfrak{A}_1\) commutes with every element of \(\mathfrak{H}_1\), thus forming a class of conjugate elements by itself in \(\mathfrak{H}_1\). Hence \(\mathfrak{H}_1\) contains a group of order \(b\), \NFolio{F51}{856}and it follows that the number denoted there by \(a_1\) is equal to 1. That theorem can therefore be given the more precise form:

IV. \emph{If a group \(\mathfrak{H}\) of order \(fg\) contains an invariant subgroup \(\mathfrak{F}\) of order \(f\), and \(g\) and \(f\vartheta(\mathfrak{F})\) are relatively prime, then \(\mathfrak{H}\) is the product of \(\mathfrak{F}\) and a group \(\mathfrak{G}\) of order \(g\) whose elements commute with those of \(\mathfrak{F}\).}

\Head{\SecMark{F51-s3}{§ 3}§ 3.}
We assumed: “Two elements of \(\mathfrak{F}\) that are conjugate in \(\mathfrak{H}\) are equal.” It follows that “Every element of \(\mathfrak{H}\) that commutes with \(\mathfrak{F}\) commutes with every element of \(\mathfrak{F}\).” For if \(R^{-1}\mathfrak{F} R = \mathfrak{F}\), then for every element \(P\) of \(\mathfrak{F}\), \(R^{-1}PR = Q\) is also an element of \(\mathfrak{F}\). Since \(P\) and \(Q\) are conjugate, \(P = Q\).

Thus the second property of \(\mathfrak{F}\) says less than the first. But if the order \(f = p^\lambda\) of \(\mathfrak{F}\) is the highest power of a prime number \(p\) dividing \(h\), then the first property follows from the second as well. Let us now denote \(\mathfrak{F}\) by \(\mathfrak{P}\). The elements of \(\mathfrak{H}\) that commute with \(\mathfrak{P}\) form a group \(\mathfrak{Q}\). The hypothesis then requires every element of \(\mathfrak{Q}\) to commute with every element of \(\mathfrak{P}\). Let \(P\) be an element of \(\mathfrak{P}\). The elements of \(\mathfrak{H}\) that commute with \(P\) form a group \(\mathfrak{R}\). Then \(\mathfrak{P} < \mathfrak{Q} < \mathfrak{R} < \mathfrak{H}\), where the sign \(<\) denotes inclusion. We are now to prove: If \(P\) and \(P'\) are two elements of \(\mathfrak{P}\) conjugate in \(\mathfrak{H}\), then \(P = P'\). For let \(H^{-1}P'H = P\). Since \(P'\) belongs to the group \(\mathfrak{P}\), \(P\) is an element of the group \(H^{-1}\mathfrak{P} H = \mathfrak{P}'\). In \(\mathfrak{P}'\) as in \(\mathfrak{P}\), any two elements commute. Thus \(P\) commutes with every element of \(\mathfrak{P}\) and every element of \(\mathfrak{P}'\); that is, \(\mathfrak{R}\) is divisible by \(\mathfrak{P}\) and \(\mathfrak{P}'\). Now \(p^\lambda\) is the highest power of \(p\) dividing the order of \(\mathfrak{R}\). By \textsc{Sylow}'s theorem there is therefore an element \(R\) in \(\mathfrak{R}\) such that \(R^{-1}\mathfrak{P}'R = \mathfrak{P}\). Hence \(\mathfrak{P} HR = HR\mathfrak{P}\), so \(HR = Q\) is an element of the group \(\mathfrak{Q} < \mathfrak{R}\). Thus \(H = QR^{-1}\) is also contained in \(\mathfrak{R}\), so it commutes with \(P\), and consequently \(P' = HPH^{-1} = P\) (cf. \emph{A. II}, \Go{en-F47-s5}{§ 5}).

Let \(p^{\lambda_1}, p^{\lambda_2} \cdots p^{\lambda_m}\) be the invariants (denoted above by \(l_1, l_2 \cdots l_m\)) of the commutative group \(\mathfrak{P}\), let \(\varkappa_\lambda\) count those of the numbers \(\lambda_1, \lambda_2 \cdots \lambda_m\) that are \(\geq \lambda\)\Fn{Then \(\lambda = \lambda_1 + \lambda_2 + \cdots\) and \(\lambda = \varkappa_1 + \varkappa_2 + \cdots\) are two partitions of the number \(\lambda\) that one may call \emph{associated} (\emph{\Go{en-F97}{Über die Charaktere der symmetrischen Gruppe}}, Sitzungsberichte 1900, \Go{en-F97-s6}{§ 6}).}, and let \(\varkappa\) be the greatest of the differences \(\varkappa_1 - \varkappa_2\), \(\varkappa_2 - \varkappa_3 \cdots\). Then in \emph{A. II}, \Go{en-F47-s1}{§ 1}, I set
\[\vartheta(\mathfrak{P}) = (p-1)(p^2-1) \cdots (p^\varkappa-1).\]
\NFolio{F51}{857}Now if \(p^\lambda q\) is the order of the group \(\mathfrak{Q}\) and \(q\) is relatively prime to \(\vartheta(\mathfrak{P})\), then every element \(R\) of \(\mathfrak{Q}\) commutes with every element of \(\mathfrak{P}\). For if \(p'q'\) is the order of \(R\), where \(p'\) is a power of \(p\) and \(q'\) a divisor of \(q\), then \(R = PQ\), where \(P\) and \(Q\) have orders \(p'\) and \(q'\) and are both powers of \(R\). The element \(P\) belongs to the group \(\mathfrak{P}\) and therefore commutes with every element of \(\mathfrak{P}\). The same holds for \(Q\), since \(q'\) is relatively prime to \(p\vartheta(\mathfrak{P})\) (\emph{A. II}, \Go{en-F47-s2}{§ 2}). Hence \(R\) also commutes with every element of \(\mathfrak{P}\). Thus we have the theorem:

V. \emph{If \(p^\lambda\) is the highest power of the prime number \(p\) dividing the order \(h = p^\lambda g\) of the group \(\mathfrak{H}\), if \(\mathfrak{P}\) is a group of order \(p^\lambda\) contained in \(\mathfrak{H}\), if any two elements of \(\mathfrak{P}\) commute, and if \(g\) is relatively prime to \(\vartheta(\mathfrak{P})\), then \(\mathfrak{H}\) contains one and only one (hence characteristic) subgroup of order \(g\). It consists of all the elements of the group \(\mathfrak{H}\) whose order is not divisible by \(p\).}

For example, if \(g\) and \(p(p^2-1)\) are relatively prime, a group of order \(p^2 g\) contains one and only one subgroup of order \(g\).

\UnitStart{F52}{1}{1901c. Solvable Groups. IV}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1901, pp.~1216–1230}
\NFolio{F52}{1216}\ChapTitle{On Solvable Groups. IV}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
When I was writing my paper \emph{\Go{en-F51}{Über auflösbare Gruppen III}.}, Sitzungsberichte 1901 (cited in what follows as \emph{A. III}), I had before me Mr. \textsc{Burnside}'s memoir \emph{On some properties of groups of odd order} (Proceedings of the London Math. Soc., vol. XXXIII, p. 163), but not yet its continuation, ibid. p. 257. In the continuation he obtained the theorems developed in \Go{en-F52-s1}{§ 1} and § \Go{en-F52-s3}{3} of my paper by another route, which can also lead to the more general result of \Go{en-F52-s2}{§ 2}. With the method of proof that I used, I will derive in what follows a theorem that goes further still, and in \Go{en-F52-s4}{§ 4} I will attach to it the complete proof of a result that Messrs. \textsc{Maillet} and \textsc{Burnside} obtained only conditionally. I use the same notation as in my paper \emph{\Go{en-F94}{Über Relationen zwischen den Charakteren einer Gruppe und denen ihrer Untergruppen}}, Sitzungsberichte 1898, which I will cite in what follows as \emph{Rel.}

\Head{\SecMark{F52-s1}{§ 1}§ 1.}
If the group \(\mathfrak{G}\) of order \(g\) is contained in the group \(\mathfrak{H}\) of order \(h = gn\), then\FA{q-F52-1-1}
\[\Phi_\lambda = \prod\limits_{\varkappa} \Psi_\varkappa^{r_{\varkappa\lambda}}. \qquad (\varkappa = 0, 1, \cdots k-1;\ \lambda = 0, 1, \cdots l-1).\tag{1.}\]
Here \(\Phi_\lambda\) is one of the \(l\) prime factors of the group determinant of \(\mathfrak{H}\), in which we have set \(x_R = 0\) for all variables whose indices \(R\) are not elements of \(\mathfrak{G}\), and \(\Psi_\varkappa\) runs through the \(k\) prime factors of the group determinant of \(\mathfrak{G}\). This gives the relations between the characters of the two groups:\FA{q-F52-1-2}
\[\sum\limits_{\varkappa} r_{\varkappa\lambda} \psi^{(\varkappa)}(P) = \chi^{(\lambda)}(P), \tag{2.}\]
where \(P\) is an arbitrary element of \(\mathfrak{G}\). Solving these equations, we find\FA{q-F52-1-3}
\[\sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = \frac{h}{g h_R} \sum\limits_{P} \psi^{(\varkappa)}(P). \tag{3.}\]
\NFolio{F52}{1217}Here \(R\) is an arbitrary element of \(\mathfrak{H}\), and \(P\) runs through the \(g_R\) elements of \(\mathfrak{G}\) that are conjugate to \(R\) in \(\mathfrak{H}\). If there is no such element \(P\), the sum on the left is zero.

I now make the following hypothesis: Any two elements of \(\mathfrak{G}\) that are conjugate in \(\mathfrak{H}\) are already conjugate in \(\mathfrak{G}\). Then the \(g_R\) terms of the last sum are all equal, and so equation \Go{en-q-F52-1-3}{(3.)} takes the simpler form\FA{q-F52-1-4}
\[\sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = \frac{h g_R}{g h_R} \psi^{(\varkappa)}(P),\tag{4.}\]
where \(P\) is an element of \(\mathfrak{G}\) conjugate to \(R\). Thus if we set
\[\sum\limits_{\lambda} r_{\alpha\lambda} r_{\beta\lambda} = s_{\alpha\beta} = s_{\beta\alpha}, \qquad (\alpha, \beta = 0, 1, \cdots k-1),\tag{5.}\]
it follows from \Go{en-q-F52-1-2}{(2.)} and \Go{en-q-F52-1-4}{(4.)} that
\[\sum\limits_{\beta} s_{\alpha\beta} \psi^{(\beta)}(P) = \frac{h g_P}{g h_P} \psi^{(\alpha)}(P), \tag{6.}\]
and, if \(\psi^{(\varkappa)}(E) = e_\varkappa\), that\FA{q-F52-1-7}
\[\sum\limits_{\beta} s_{\alpha\beta} e_\beta = n e_\alpha. \tag{7.}\]
This gives\FA{q-F52-1-8}
\[\sum\limits_{P} \frac{h g_P}{g h_P} \psi^{(\alpha)}(P) \psi^{(\beta)}(P^{-1}) = g s_{\alpha\beta}. \tag{8.}\]
If \(\psi^{(0)}(P)\) is the principal character and we set
\[s_{\alpha 0} = s_{0\alpha} = s_\alpha,\]
then for \(\beta = 0\) we have\FA{q-F52-1-9}
\[\sum\limits_{P} \frac{h g_P}{g h_P} \psi^{(\alpha)}(P) = g s_\alpha. \tag{9.}\]

Now let \(\psi^{(\beta)}(P)\) be a fixed character of degree one on \(\mathfrak{G}\). Then the product\FA{q-F52-1-10}
\[\psi^{(\varkappa)}(P) \psi^{(\beta)}(P^{-1}) = \psi^{(\varkappa')}(P)\tag{10.}\]
is also an (associated) character of degree \(e_\varkappa = e_{\varkappa'}\) of \(\mathfrak{G}\), and as \(\varkappa\) runs through all values from \(0\) to \(k-1\), \(\varkappa'\) takes the same values, only in a different order. From equations \Go{en-q-F52-1-8}{(8.)} and \Go{en-q-F52-1-9}{(9.)} it follows that
\[s_{\alpha\beta} = s_{\alpha'}.\]

The character \(\chi^{(\lambda)}(R)\) of \(\mathfrak{H}\), when \(r\) is the order of the element \(R\), is a sum of \(f_\lambda = \chi^{(\lambda)}(E)\) \(r\)\textsuperscript{th} roots of unity, the individual roots being determined by the fact that \(\chi^{(\lambda)}(R^m)\) is the sum of their \(m\)\textsuperscript{th} powers. Their product \(\vartheta^{(\lambda)}(R)\) is a linear character of \(\mathfrak{H}\). Likewise, the character \(\psi^{(\varkappa)}(P)\) of \(\mathfrak{G}\) is a sum of \(e_\varkappa\) roots of unity whose product \(\eta^{(\varkappa)}(P)\) is a linear character of \(\mathfrak{G}\). \NFolio{F52}{1218}Formula \Go{en-q-F52-1-2}{(2.)} also holds for all powers of \(P\), so the \(f_\lambda\) roots of unity that sum to \(\chi^{(\lambda)}(P)\) are individually equal to the
\[\sum\limits_{\varkappa} r_{\varkappa\lambda} e_\varkappa = f_\lambda\]
roots of unity whose sum appears on the left-hand side. The same conclusion follows directly from formula \Go{en-q-F52-1-1}{(1.)} if we set all variables except \(x_P\) and \(x_E\) equal to zero. Thus the product of those \(f_\lambda\) roots of unity is
\[\prod\limits_{\varkappa} \eta^{(\varkappa)}(P)^{r_{\varkappa\lambda}} = \vartheta^{(\lambda)}(P),\]
and consequently
\[\prod\limits_{\lambda} \vartheta^{(\lambda)}(P)^{r_{\beta\lambda}} = \prod\limits_{\alpha} \eta^{(\alpha)}(P)^{s_{\alpha\beta}}.\]
Since formula \Go{en-q-F52-1-10}{(10.)} also holds for every power of \(P\), the \(e_\varkappa\) roots of unity that sum to \(\psi^{(\varkappa')}(P)\) are found from those that sum to \(\psi^{(\varkappa)}(P)\) by multiplying each by the root of unity \(\psi^{(\beta)}(P^{-1})\). Hence
\[\eta^{(\varkappa')}(P) = \eta^{(\varkappa)}(P) \psi^{(\beta)}(P^{-1})^{e_\varkappa},\]
and consequently
\[\prod\limits_{\alpha} \eta^{(\alpha)}(P)^{s_{\alpha\beta}} = \prod\limits_{\alpha} \eta^{(\alpha)}(P)^{s_{\alpha'}} = \prod\limits_{\alpha} \eta^{(\alpha')}(P)^{s_{\alpha'}} \psi^{(\beta)}(P)^{e_{\alpha'} s_{\alpha'}}.\]
Since \(\alpha'\), like \(\alpha\), runs through the values from \(0\) to \(k-1\), it follows from \Go{en-q-F52-1-7}{(7.)} that
\[\sum\limits_{\alpha'} e_{\alpha'} s_{\alpha'} = \sum\limits_{\alpha} e_\alpha s_\alpha = n,\]
and hence
\[\prod\limits_{\lambda} \vartheta^{(\lambda)}(P)^{r_{\beta\lambda}} = \psi^{(\beta)}(P)^n \prod\limits_{\alpha} \eta^{(\alpha)}(P)^{s_\alpha}.\]

The left-hand side is a linear character of \(\mathfrak{H}\); more precisely, there is such a character whose values on the elements \(P\) of the group \(\mathfrak{G}\) are those on the right-hand side. Setting \(\beta = 0\), we see that
\[\prod\limits_{\alpha} \eta^{(\alpha)}(P)^{s_\alpha}\]
is also a linear character of \(\mathfrak{H}\)\Fn{If \(\mathfrak{D}\) is the greatest common divisor of the subgroups of \(\mathfrak{H}\) conjugate to \(\mathfrak{G}\), we can represent \(\frac{\mathfrak{H}}{\mathfrak{D}}\) as a transitive group of permutations of \(n\) symbols in such a way that the permutations that leave a particular symbol unchanged form the group \(\frac{\mathfrak{G}}{\mathfrak{D}}\). According as the element \(P\) corresponds to a positive or a negative permutation, the character above has value \(+1\) or \(-1\). For it is the determinant of the linear substitution \(P\), hence the product of the determinants \(\vartheta(P)\) of the irreducible substitutions into which it decomposes.}, and hence so is the quotient of the two characters,
\[\psi^{(\beta)}(P)^n.\]

Thus the \(n\)\textsuperscript{th} power of every linear character of \(\mathfrak{G}\) is a linear character of \(\mathfrak{H}\). Conversely, since such a character is characterized \NFolio{F52}{1219}by the condition \(\chi(R)\chi(S) = \chi(RS)\), a linear character of \(\mathfrak{H}\) is also a linear character of any subgroup \(\mathfrak{G}\).

Let \(\mathfrak{R}\) be the commutator group of \(\mathfrak{G}\) and \(r\) its order, and let \(g = mr\). Then there are \(m\) distinct linear characters of \(\mathfrak{G}\), say
\[\psi^{(\beta)}(P). \qquad (\beta = 0, 1, \cdots m-1).\]

Now if \(m\) and \(n\) are relatively prime, we can choose \(a\) and \(b\) so that \(ma + nb = 1\). Since \(\psi^{(\beta)}(P)^m = 1\), we have
\[\psi^{(\beta)}(P) = \psi^{(\beta)}(P)^{ma+nb} = \psi^{(\beta)}(P)^{nb}.\]
Thus there is a linear character \(\chi(R)\) of \(\mathfrak{H}\) such that on the elements of \(\mathfrak{G}\) we have \(\chi(P) = \psi^{(\beta)}(P)\). The character \(\chi(R)^{nb}\), which I will denote by \(\chi^{(\beta)}(R)\), has the same property. For all elements of \(\mathfrak{H}\) satisfying the equation \(R^n = E\), we have \(\chi^{(\beta)}(R) = 1\). Let \(\mathfrak{N}\) be the complex of these elements.

The elements of \(\mathfrak{H}\) on which all \(m\) linear characters \(\chi^{(\beta)}(R)\) of \(\mathfrak{H}\) have the value \(1\) form an invariant subgroup \(\mathfrak{S}'\) of \(\mathfrak{H}\) divisible by \(\mathfrak{N}\) and by the commutator group \(\mathfrak{R}'\) of \(\mathfrak{H}\), hence also by \(\mathfrak{R}\). The group \(\mathfrak{S}\) generated by \(\mathfrak{R}'\) and \(\mathfrak{N}\) is contained in \(\mathfrak{S}'\), and its order \(s\) is divisible by \(r\) and \(n\), as one easily sees by factoring \(n\) into prime powers.

The \(m\) characters \(\psi^{(\beta)}(P)\) all have value \(1\) on every element of \(\mathfrak{R}\), but not on any other element of \(\mathfrak{G}\). Thus \(\mathfrak{R}\) is the greatest common divisor of \(\mathfrak{G}\) and \(\mathfrak{S}'\), and hence also of \(\mathfrak{G}\) and \(\mathfrak{S}\). The least common multiple of \(\mathfrak{G}\) and \(\mathfrak{S}\) is a group \(\mathfrak{H}' = \mathfrak{G}\mathfrak{S} = \mathfrak{S}\mathfrak{G}\) of order \(h'\) contained in \(\mathfrak{H}\). It follows from a familiar theorem that the groups
\[\frac{\mathfrak{H}'}{\mathfrak{S}} = \frac{\mathfrak{G}}{\mathfrak{R}}\tag{11.}\]
are isomorphic, and that \(\frac{h'}{s} = \frac{g}{r}\), so \(h' = ms\) and \(\frac{h}{s} = m\frac{h}{h'}\). Since \(h'\) is divisible by the numbers \(g\) and \(n\), if these are relatively prime then \(h' = h\), \(\mathfrak{H}' = \mathfrak{H}\), \(s = rn\).

I. \emph{If the group \(\mathfrak{G}\) of order \(g\) is contained in the group \(\mathfrak{H}\) of order \(h = gn\), and any two elements of \(\mathfrak{G}\) that are conjugate in \(\mathfrak{H}\) are already conjugate in \(\mathfrak{G}\), then the \(n\)\textsuperscript{th} power of every linear character of \(\mathfrak{G}\) is a linear character of \(\mathfrak{H}\).}

\emph{If \(r\) is the order and \(m\) the index of the commutator group \(\mathfrak{R}\) of \(\mathfrak{G}\), and \(m\) and \(n\) are relatively prime, then the elements of \(\mathfrak{H}\) whose orders divide \(n\), together with the commutator group of \(\mathfrak{H}\), generate a characteristic subgroup \(\mathfrak{S}\) of \(\mathfrak{H}\) whose order \(s\) is divisible by \(r\) and \(n\), and whose index is divisible by \(m\). If \(g\) and \(n\) are relatively prime, then \(s = rn = \frac{h}{m}\), and the commutative group \(\frac{\mathfrak{H}}{\mathfrak{S}}\) is isomorphic to the group \(\frac{\mathfrak{G}}{\mathfrak{R}}\).}

\NFolio{F52}{1220}\Head{\SecMark{F52-s2}{§ 2}§ 2.}
The conditions of this theorem are met if two distinct elements of \(\mathfrak{G}\) are never conjugate in \(\mathfrak{H}\). Then \(r = 1\), \(m = g\), and \(\mathfrak{S} = \mathfrak{N}\) is a characteristic subgroup of order \(n\) in \(\mathfrak{H}\). This is the main result of my paper \emph{A. III} (\Go{en-F51-s2}{§ 2}, II). The following theorem is closely related to Theorem IV, \Go{en-F52-s2}{§ 2}, which was derived from that result:

II. \emph{If \(f\) and \(g\) are relatively prime and a group of order \(fg\) contains no more than \(f\) elements whose orders divide \(f\) and no more than \(g\) elements whose orders divide \(g\), then those \(f\) elements and these \(g\) elements each form a group, and every element of either group commutes with every element of the other.}

In the group \(\mathfrak{H}\) of order \(fg\), let \(\mathfrak{F}\) and \(\mathfrak{G}\) be the complexes of elements whose orders divide \(f\) and \(g\), respectively. Since \(f\) and \(g\) are relatively prime, every element of \(\mathfrak{H}\) can be written as the product of two commuting elements, one from the complex \(\mathfrak{F}\) and one from the complex \(\mathfrak{G}\), and in only one way. So if not every element \(R\) of \(\mathfrak{F}\) commuted with every element \(S\) of \(\mathfrak{G}\), then \(\mathfrak{H}\) would contain fewer than \(h = fg\) elements (cf. my paper \emph{\Go{en-F46}{Verallgemeinerung des \textsc{Sylow}'schen Satzes}}, Sitzungsberichte 1895; \Go{en-F46-s2}{§ 2}, IV). All the elements of \(\mathfrak{H}\) that commute with every element \(R\) of \(\mathfrak{F}\) form a group \(\mathfrak{G}'\). Since it is divisible by \(\mathfrak{G}\), its order \(f_0 g\) is divisible by \(g\) (ibid. § 2, III). The elements of \(\mathfrak{G}'\) whose orders divide \(f\), and thus \(f_0\), belong to the complex \(\mathfrak{F}\), so they commute with every element of \(\mathfrak{G}'\). Thus any two of them, \(A\) and \(B\), also commute with each other. From \(A^f = E\) and \(B^f = E\) it therefore follows that \((AB)^f = E\). Hence these elements form a group \(\mathfrak{F}_0\). Its order divides \(f_0 g\) and is divisible by \(f_0\), but by no prime factor \(q\) of \(g\). For otherwise \(\mathfrak{F}_0\) would contain an element whose order \(q\) does not divide \(f\). So the order of the group \(\mathfrak{F}_0\) is \(f_0\), and since each of its elements is an invariant element of \(\mathfrak{G}'\), no two distinct elements of \(\mathfrak{F}_0\) can be conjugate in \(\mathfrak{G}'\). Hence by the theorem mentioned above, the elements of \(\mathfrak{G}'\) whose order divides \(g\), that is, the elements of the complex \(\mathfrak{G}\), form a group. In the same way we see that \(\mathfrak{F}\) is a group. Mr. \textsc{Burnside} (\emph{Theory of groups of finite order}, p. 131, § 100) proved this theorem only in the case where \(f\) is a power of a prime number and \(\mathfrak{H}\) is a solvable group.

\Head{\SecMark{F52-s3}{§ 3}§ 3.}
As an application of Theorem I, I use the results Mr. \textsc{Burnside} obtained in \emph{Theory of groups}, § 257, to prove the following theorem:

\NFolio{F52}{1221}III. \emph{Let \(p\) be a prime number, let \(\mathfrak{H}\) be a group of order \(p^\alpha n\), let \(\mathfrak{P}\) be a group of order \(p^\alpha\) contained in \(\mathfrak{H}\), and let \(\mathfrak{R}\) be the commutator group of \(\mathfrak{P}\). Suppose the elements of \(\mathfrak{P}\) that commute with any given one of its elements form either the whole group \(\mathfrak{P}\) or a group \(\mathfrak{R}'\), \(\mathfrak{R}''\), \(\ldots\) of order \(p^{\alpha-1}\). If \(n\) is relatively prime to \(p\), \(\vartheta(\mathfrak{P})\), \(\vartheta(\mathfrak{R})\), \(\vartheta(\mathfrak{R}')\), \(\vartheta(\mathfrak{R}'')\), \(\ldots\), then \(\mathfrak{H}\) contains one and only one subgroup of order \(n\).}

It is deduced, loc. cit., that under these hypotheses any two elements of \(\mathfrak{P}\) that are conjugate in \(\mathfrak{H}\) are already conjugate in \(\mathfrak{P}\). The commutator group \(\mathfrak{R}\) of \(\mathfrak{P}\) consists entirely of invariant elements of \(\mathfrak{P}\) and is therefore itself a commutative group.

Thus if \(p^\varrho\) is the order of \(\mathfrak{R}\), then by Theorem I, \(\mathfrak{H}\) contains an invariant subgroup \(\mathfrak{S}\) of order \(p^\varrho n\). It is divisible by the commutator group of \(\mathfrak{H}\), hence also by \(\mathfrak{R}\), and contains all the elements of \(\mathfrak{H}\) whose orders divide \(n\).

But the group \(\mathfrak{R}\) of order \(p^\varrho\) contained in \(\mathfrak{S}\) is a commutative group, and \(n\) is relatively prime to \(\vartheta(\mathfrak{R})\). By Theorem V, \emph{A. III}, \(\mathfrak{S}\), and consequently \(\mathfrak{H}\), therefore contains no more than \(n\) elements whose orders divide \(n\), and these form a group \(\mathfrak{N}\). For example, for \(\alpha = 3\) we get:

IV. \emph{A group \(\mathfrak{H}\) of order \(p^3 n\) always contains an invariant subgroup of order \(n\), provided \(n\) is relatively prime to \(p\) and \(p^2-1\). Only if \(\mathfrak{H}\) contains a linear group of order \(p^3\) must \(n\) also be relatively prime to \(p^2+p+1\).}

For completeness I add a slightly simpler proof of the lemma I have used.

The elements of \(\mathfrak{H}\) that commute with \(\mathfrak{P}\) form a group \(\mathfrak{Q}\) of order \(p^\alpha q\). Since \(q\) is relatively prime to \(\vartheta(\mathfrak{P})\), every element \(Q\) of \(\mathfrak{Q}\) whose order divides \(q\) commutes with every element \(P\) of \(\mathfrak{P}\) (\emph{A. II}, \Go{en-F47-s2}{§ 2}), and every element of \(\mathfrak{Q}\) can be written as a product of two such elements \(PQ\). Let \(\mathfrak{R}\) be an invariant subgroup of \(\mathfrak{P}\), for example any group of order \(p^{\alpha-1}\) contained in \(\mathfrak{P}\). Then \(P\) commutes with \(\mathfrak{R}\), and \(Q\) with every element of \(\mathfrak{R}\), so \(PQ\) also commutes with \(\mathfrak{R}\). Thus if the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{R}\) form the group \(\mathfrak{R}'\) of order \(p^\alpha r\), then \(\mathfrak{R}'\) is divisible by \(\mathfrak{Q}\). If \(R\) and \(R_1\) are two elements of \(\mathfrak{P}\) that are conjugate in \(\mathfrak{Q}\), then \(R_1 = A^{-1}RA\), \(A = QP\), \(Q^{-1}RQ = R\), and hence \(R_1 = P^{-1}RP\). Thus \(R\) and \(R_1\) are also conjugate in \(\mathfrak{P}\). The elements of \(\mathfrak{H}\) that commute with \(R\) form a group \(\mathfrak{S}\) whose order, by hypothesis, is divisible by \(p^\alpha\) or by \(p^{\alpha-1}\) only.

If, \emph{first}, the order of \(\mathfrak{S}\) is \(p^\alpha s\), then every group \(\mathfrak{P}\) of order \(p^\alpha\) in which \(R\) occurs is contained in \(\mathfrak{S}\). For suppose the elements \NFolio{F52}{1222}of \(\mathfrak{P}\) that commute with \(R\) form only a group \(\mathfrak{R}\) of order \(p^{\alpha-1}\). Then \(\mathfrak{S}\) contains a group of order \(p^\alpha\), say \(\mathfrak{P}_1\), divisible by \(\mathfrak{R}\). The elements of \(\mathfrak{H}\) that commute with \(\mathfrak{R}\) form the group \(\mathfrak{R}'\) of order \(p^\alpha r\). Since \(r\) is relatively prime to \(\vartheta(\mathfrak{R})\), every element of \(\mathfrak{R}'\) whose order divides \(r\) commutes with every element of \(\mathfrak{R}\), hence also with \(R\). These elements of \(\mathfrak{R}'\) generate a group contained in \(\mathfrak{R}'\) and \(\mathfrak{S}\) whose order is divisible by \(r\). Moreover, \(\mathfrak{R}'\) and \(\mathfrak{S}\) have the group \(\mathfrak{P}_1\) of order \(p^\alpha\) in common. Consequently \(\mathfrak{S}\) is divisible by \(\mathfrak{R}'\), hence also by \(\mathfrak{P}\), and \(R\) is an invariant element of \(\mathfrak{P}\).

Now let \(R\) and \(R_1\) be two elements of \(\mathfrak{P}\) that are conjugate in \(\mathfrak{H}\), so \(R_1 = A^{-1}RA\). If \(R_1\) is an invariant element of \(\mathfrak{P}\), then \(R\) is an invariant element of \(A\mathfrak{P} A^{-1}\). Hence the order of \(\mathfrak{S}\) contains the factor \(p^\alpha\). Thus \(R\) is an invariant element of \(\mathfrak{P}\) as well. But if two invariant elements of \(\mathfrak{P}\) are conjugate in \(\mathfrak{H}\), then they are also conjugate in \(\mathfrak{Q}\) (\emph{A. II}, \Go{en-F47-s5}{§ 5}), hence also in \(\mathfrak{P}\).

If, \emph{second}, the order of \(\mathfrak{S}\) is \(p^{\alpha-1}s\), then the elements of \(\mathfrak{P}\) that commute with \(R\) form a group \(\mathfrak{R}\) of order \(p^{\alpha-1}\), and, as we just proved, the elements of \(\mathfrak{P}\) that commute with \(R_1 = A^{-1}RA\) form a group \(\mathfrak{R}_1\) of the same order. Thus \(\mathfrak{S}\) contains \(\mathfrak{R}\) and \(A\mathfrak{R}_1A^{-1}\), and since its order is divisible by no higher power than \(p^{\alpha-1}\), there is an element \(S\) in \(\mathfrak{S}\) such that \(S^{-1}\mathfrak{R} S = A\mathfrak{R}_1A^{-1}\). So if we set \(SA = B\), then, since \(R\) commutes with \(S\),
\[B^{-1}\mathfrak{R}B = \mathfrak{R}_1, \quad B^{-1}RB = R_1.\]

The group \(\mathfrak{R}\) is contained in \(\mathfrak{P}\) and in \(B\mathfrak{P} B^{-1} = \mathfrak{P}_1\) as an invariant subgroup. Thus \(\mathfrak{R}'\) is divisible by \(\mathfrak{P}\) and \(\mathfrak{P}_1\), and consequently \(\mathfrak{P}_1 = C^{-1}\mathfrak{P} C\), where \(C\) is an element of \(\mathfrak{R}'\). Therefore \(CB\) commutes with \(\mathfrak{P}\), so it is contained in \(\mathfrak{Q}\) and hence also in \(\mathfrak{R}'\). Thus \(B\) is also an element of \(\mathfrak{R}'\), so it commutes with \(\mathfrak{R}\), and hence \(\mathfrak{R}_1 = B^{-1}\mathfrak{R} B = \mathfrak{R}\), and \(R_1 = B^{-1}RB\) is contained in \(\mathfrak{R}\) and conjugate to \(R\) in \(\mathfrak{R}'\).

The element \(R\) commutes with \(p^{\alpha-1}\) elements of \(\mathfrak{P}\), so it is conjugate to \(p\) distinct elements of \(\mathfrak{P}\) in \(\mathfrak{P}\). Since \(\mathfrak{R}'\) is divisible by \(\mathfrak{P}\), not all elements of \(\mathfrak{R}'\) commute with \(R\). On the other hand, every element of \(\mathfrak{R}'\) whose order divides \(r\), and every element of \(\mathfrak{R}\), commutes with \(R\). Hence the elements of \(\mathfrak{R}'\) that commute with \(R\) form a group \(\mathfrak{T}\) of order \(p^{\alpha-1}r\). Consequently \(\mathfrak{R}'\) contains exactly \(p\) elements conjugate to \(R\) in \(\mathfrak{R}'\). But there are already \(p\) such elements in \(\mathfrak{P}\). Thus the \(p\) elements of \(\mathfrak{R}'\) conjugate to \(R\) in \(\mathfrak{R}'\) are all contained in \(\mathfrak{P}\) and are already conjugate to \(R\) in \(\mathfrak{P}\). So there is an element \(P\) in \(\mathfrak{P}\) such that \(R_1 = P^{-1}RP\).

\NFolio{F52}{1223}The last conclusions can also be deduced from the equation \(\mathfrak{R}' = \mathfrak{T}\mathfrak{P}\), where \(\mathfrak{T}\) is the greatest common divisor of \(\mathfrak{R}'\) and \(\mathfrak{S}\).

\Head{\SecMark{F52-s4}{§ 4}§ 4.}
I now investigate the structure of the group \(\mathfrak{H}\) under the more precise hypothesis: Any two elements of \(\mathfrak{G}\) that are conjugate in \(\mathfrak{H}\) can be transformed into each other only by elements of \(\mathfrak{G}\). Or, what comes to the same thing together with the hypothesis of Theorem I: All elements of \(\mathfrak{H}\) that commute with an element \(P\) of \(\mathfrak{G}\) other than \(E\) belong to the group \(\mathfrak{G}\). The condition that \(g\) and \(n\) be relatively prime can then be dropped, since it will follow from the remaining hypotheses that \(g\) is a divisor of \(n-1\).

If \(Q\) is an element of \(\mathfrak{H}\) not contained in \(\mathfrak{G}\), then the groups \(\mathfrak{G}\) and \(Q^{-1}\mathfrak{G} Q\) have only the element \(E\) in common. For if they had the element \(P' = Q^{-1}PQ\) in common, then \(P\) and \(P'\) would be two elements of \(\mathfrak{G}\) conjugate in \(\mathfrak{H}\), and so \(Q\) would have to belong to the group \(\mathfrak{G}\) as well. If
\[\mathfrak{H} = \mathfrak{G} + \mathfrak{G}Q_1 + \mathfrak{G}Q_2 + \cdots + \mathfrak{G}Q_{n-1},\]
then any two of the \(n\) groups conjugate to \(\mathfrak{G}\),
\[\mathfrak{G}, \; Q_1^{-1}\mathfrak{G}Q_1, \; Q_2^{-1}\mathfrak{G}Q_2, \cdots Q_{n-1}^{-1}\mathfrak{G}Q_{n-1},\]
are relatively prime. For if the complexes \(\mathfrak{G} Q_1\) and \(\mathfrak{G} Q_2\) are distinct, then \(Q_1Q_2^{-1} = Q\) is not contained in \(\mathfrak{G}\). Hence \(\mathfrak{G}\) and \(Q^{-1}\mathfrak{G} Q\) are relatively prime, and so are \(Q_2^{-1}\mathfrak{G} Q_2\) and \(Q_2^{-1}(Q^{-1}\mathfrak{G} Q)Q_2 = Q_1^{-1}\mathfrak{G} Q_1\). Those \(n\) groups therefore contain \(1+(g-1)n\) distinct elements, and so there are exactly \(n-1\) elements in \(\mathfrak{H}\) that occur in none of the \(n\) groups conjugate to \(\mathfrak{G}\).

In particular, apart from the principal group, \(\mathfrak{G}\) contains no group \(\mathfrak{D}\) that is an invariant subgroup of \(\mathfrak{H}\). For otherwise the groups conjugate to \(\mathfrak{G}\) would also all be divisible by \(\mathfrak{D}\). Hence \(\mathfrak{H}\) can be represented as a transitive group of permutations of \(n\) symbols in such a way that the permutations that do not move a particular symbol form the group \(\mathfrak{G}\) or one of the \(n\) groups conjugate to \(\mathfrak{G}\). Thus the condition above is identical with the requirement that no permutation in this transitive group besides \(E\) leave more than one symbol unchanged.

If \(P\) is an element of \(\mathfrak{G}\), the number of elements of \(\mathfrak{H}\) that commute with \(P\) is \(\frac{h}{h_P}\). If \(P\) differs from \(E\), they are all contained in \(\mathfrak{G}\). Now since \(P\) is conjugate to \(g_P\) elements in \(\mathfrak{G}\), \NFolio{F52}{1224}the number of elements of \(\mathfrak{G}\) that commute with \(P\) is \(\frac{g}{g_P}\). Thus
\[\frac{hg_R}{gh_R}\]
has the value \(1\) for the elements \(R\) other than \(E\) in the group \(\mathfrak{G}\) and the \(n\) groups conjugate to \(\mathfrak{G}\), the value \(n\) for \(R = E\), and the value \(0\) for the \(n-1\) elements of \(\mathfrak{H}\) that belong to none of those \(n\) groups. This also follows from the fact that this number counts the symbols left unchanged by the permutation \(R\) (\emph{Rel.} \Go{en-F94-s1}{§ 1} \Go{en-q-F94-1-10}{(10.)}).

Hence equation \Go{en-q-F52-1-4}{(4.)}, \Go{en-F52-s1}{§ 1}, gives the corresponding values\FA{q-F52-4-1}
\[\sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) = \psi^{(\varkappa)}(P),\ ne_{\varkappa},\ 0,\tag{1.}\]
and for the elements \(P\) of \(\mathfrak{G}\) it gives
\[\sum\limits_{\alpha} s_{\alpha\beta} \psi^{(\alpha)}(P) = \psi^{(\beta)}(P) \text{ or } ne_{\beta},\]
according as \(P\) is different from \(E\) or not. But correspondingly (\emph{\Go{en-F91}{Über Gruppencharaktere}}, \Go{en-F91-s3}{§ 3} \Go{en-q-F91-3-5}{(5.)}), we have
\[\sum e_{\alpha} \psi^{(\alpha)}(P) = 0 \text{ or } g.\]
Hence for all elements \(P\) of \(\mathfrak{G}\), including \(P = E\), we have
\[\sum\limits_{\alpha} s_{\alpha\beta} \psi^{(\alpha)}(P) = \psi^{(\beta)}(P) + \frac{n-1}{g} e_{\beta} \sum\limits_{\alpha} e_{\alpha} \psi^{(\alpha)}(P),\]
and consequently\FA{q-F52-4-2}
\[s_{\alpha\beta} = \frac{n-1}{g} e_{\alpha} e_{\beta} + e_{\alpha\beta}, \tag{2.}\]
where \(e_{\alpha\beta} = 0\) or \(1\) according as \(\alpha\) and \(\beta\) are distinct or equal. From \(s_{00} = 1 + \frac{n-1}{g}\) it follows that \(g\) is a divisor of \(n-1\), hence relatively prime to \(n\). This proof is no different from the usual elementary proof of this result. For by \emph{Rel.} \Go{en-F94-s1}{§ 1}, (16),
\[s_{00} = (\mathfrak{H} : \mathfrak{G}, \mathfrak{G}) = 1 + \frac{n-1}{g}.\]

The \((g-1)n+1\) elements of the group \(\mathfrak{G}\) and of the conjugate groups satisfy the equation \(R^g = E\). Since the equation \(R^n = E\) has at least \(n\) solutions, it is satisfied, apart from \(E\), by the \(n-1\) elements of \(\mathfrak{H}\) that are not conjugate to any element of \(\mathfrak{G}\). There are no further elements in \(\mathfrak{H}\), and thus no element whose order shares a nontrivial divisor with each of \(g\) and \(n\). Hence none of those \((g-1)n\) elements ever commutes with any of these \(n-1\) elements. Now
\[\sum\limits_{\lambda} (r_{\varkappa\lambda} - e_{\varkappa} r_{\lambda})^2 = s_{\varkappa\varkappa} - 2 e_{\varkappa} s_{\varkappa 0} + e_{\varkappa}^2 s_{00}.\]
\NFolio{F52}{1225}Thus if \(\varkappa > 0\), this sum is equal by \Go{en-q-F52-4-2}{(2.)} to
\[1 + \frac{n-1}{g} e_{\varkappa}^2 - 2 e_{\varkappa} \frac{n-1}{g} e_{\varkappa} + e_{\varkappa}^2 \left(1 + \frac{n-1}{g}\right) = 1 + e_{\varkappa}^2.\]
But \(r_{\varkappa 0} = 0\) and \(r_0 = 1\), so
\[r_{\varkappa 0} - e_{\varkappa} r_0 = -e_{\varkappa}.\]
Hence
\[\sum\limits_{\lambda}{}_{1}^{l-1} (r_{\varkappa\lambda} - e_{\varkappa} r_{\lambda})^2 = 1,\]
and consequently, of the \(l-1\) integers
\[r_{\varkappa\lambda} - e_{\varkappa} r_{\lambda} \qquad (\lambda = 1, 2 \cdots l-1)\]
one is equal to \(\pm 1\) and the others to \(0\). If \(\alpha\) and \(\beta\) are distinct from each other and from \(0\), we find in the same way
\[\sum\limits_{\lambda}{}_{1}^{l-1} (r_{\alpha\lambda} - e_{\alpha} r_{\lambda})(r_{\beta\lambda} - e_{\beta} r_{\lambda}) = 0.\]
So if for \(\varkappa = \alpha\) we have \(r_{\alpha\mu} - e_{\alpha} r_{\mu} = \pm 1\) and for \(\varkappa = \beta\) we have \(r_{\beta\nu} - e_{\beta} r_{\nu} = \pm 1\), then \(\mu\) differs from \(\nu\). Thus we can choose the notation so that
\[r_{\varkappa\varkappa} - e_{\varkappa} r_{\varkappa} = \pm 1 \qquad (\varkappa = 1, 2, \cdots k-1).\]
On the other hand,
\[r_{\varkappa\lambda} = e_{\varkappa} r_{\lambda}, \qquad (\lambda = 1, 2, \cdots l-1)\]
if \(\varkappa\) differs from \(\lambda\), and this holds for all values of \(\varkappa\), including \(\varkappa = 0\). For \(\lambda = 0\), however, we have \(r_{00} = 1\), \(r_{\varkappa 0} = 0\).

Now by \Go{en-q-F52-4-1}{(1.)} we have
\[\sum\limits_{\lambda} (r_{\varkappa\lambda} - e_{\varkappa} r_{\lambda}) \chi^{(\lambda)}(R) = \psi^{(\varkappa)}(P) - e_{\varkappa} \psi^{(0)}(P)\]
for every element \(R\) of \(\mathfrak{H}\) conjugate to an element \(P\) of \(\mathfrak{G}\), including \(R = E\). On the other hand, the sum vanishes for each of the \(n-1\) other elements of \(\mathfrak{H}\). If we substitute the value found for \(r_{\varkappa\lambda}\), then, when \(\varkappa > 0\),
\[\pm \chi^{(\varkappa)}(R) - e_{\varkappa} \chi^{(0)}(R) = \psi^{(\varkappa)}(P) - e_{\varkappa} \psi^{(0)}(P) \text{ or } 0.\]
Thus for \(R = E\) we have \(\pm f_{\varkappa} = e_{\varkappa}\). So the positive sign holds, and \(\chi^{(\varkappa)}(R) = \psi^{(\varkappa)}(P)\) if \(R\) is conjugate to \(P\), but \(\chi^{(\varkappa)}(R) = e_{\varkappa} = f_{\varkappa}\) if \(R^n = E\).

All elements \(R\) of a group \(\mathfrak{H}\) for which an \(f\)\textsuperscript{th}-degree character satisfies \(\chi(R) = f\) form an invariant subgroup of \(\mathfrak{H}\) (\emph{Rel.} \Go{en-F94-s4}{§ 4}, II). Hence all the elements of \(\mathfrak{H}\) for which the \(k\) equations
\[\chi^{(\varkappa)}(R) = f_{\varkappa} \qquad (\varkappa = 0, 1, \cdots k-1)\]
hold also form an invariant subgroup \(\mathfrak{N}\). It consists of the \(n\) elements whose order divides \(n\), and of these alone.

Mr. \textsc{Burnside} proves this theorem for an \emph{even} \(g\) (\emph{Theory of groups}, p. 141--144) by entirely elementary means, and shows at \NFolio{F52}{1226}the same time that in this case \(\mathfrak{N}\) is a commutative group. For an \emph{odd} \(g\), however, he succeeds in proving it only on the assumption that \(\mathfrak{G}\) is a solvable group (\emph{On Transitive Groups of degree \(n\) and class \(n-1\);} Proc. of the London Math. Soc. vol. XXXII). For in that case the result can be deduced from Theorem I alone. The proof above holds for even and odd \(g\) without any restriction.

V. \emph{If a transitive group of degree \(n\) contains no substitution other than the identical substitution that leaves two symbols unchanged, then the \(n-1\) substitutions that move every symbol, together with the identical substitution, form a characteristic subgroup.}

\emph{If the group \(\mathfrak{G}\) of order \(g\) is contained in the group \(\mathfrak{H}\) of order \(gn\) and is conjugate in it to \(n\) distinct groups, any two of which are relatively prime, then \(\mathfrak{H}\) contains one and only one (characteristic) subgroup of order \(n\). It consists of all the elements of \(\mathfrak{H}\) whose orders divide \(n\).}

On the strength of this result, Theorem III, \Go{en-F45-s6}{§ 6}, of my paper \emph{\Go{en-F45}{Über endliche Gruppen}}, Sitzungsberichte 1895, can be given the more precise form:

VI. \emph{Let \(p\) be a prime number, and suppose that no divisor of \(n\) except \(1\) and \(n\) itself is congruent to \(1 \pmod{p}\). If \(p^{\alpha}n\) is the order of the group \(\mathfrak{H}\) and \(p^{\delta}\) that of the greatest common divisor \(\mathfrak{D}\) of all the groups of order \(p^{\alpha}\) contained in \(\mathfrak{H}\), then \(\mathfrak{H}\) contains \(p^{\delta}(n-1)\) elements whose orders share a nontrivial divisor with \(n\). They generate a characteristic subgroup \(\mathfrak{C}\) of order \(p^{\delta}n\) divisible by \(\mathfrak{D}\). If \(\delta < \alpha\), then \(\frac{\mathfrak{H}}{\mathfrak{C}}\) is a cyclic group, \(\frac{\mathfrak{C}}{\mathfrak{D}}\) is either simple or the direct product of several isomorphic simple groups, and \(\frac{\mathfrak{H}}{\mathfrak{D}}\) can be represented as a primitive group of permutations of \(n\) symbols.}

The \(k\) characters \(\chi^{(\lambda)}(R)\) \((\lambda = 0, 1 \ldots k-1)\) just calculated are the characters of the group \(\frac{\mathfrak{H}}{\mathfrak{N}}\) isomorphic to \(\mathfrak{G}\). For completeness I also determine the values of the remaining \(l-k\) characters of \(\mathfrak{H}\). If \(\lambda \geq k\) and \(R\) is conjugate to an element \(P\) of \(\mathfrak{G}\), then
\[\chi^{(\lambda)}(R) = \chi^{(\lambda)}(P) = \sum\limits_{\varkappa} r_{\varkappa\lambda} \psi^{(\varkappa)}(P) = r_{\lambda} \sum\limits_{\varkappa} e_{\varkappa} \psi^{(\varkappa)}(P).\]
If \(P\) differs from \(E\), then \(\chi^{(\lambda)}(R) = 0\). But if \(P = E\), then\FA{q-F52-4-3}
\[f_{\lambda} = gr_{\lambda}. \qquad (\lambda = k, k+1, \cdots l-1).\tag{3.}\]
Since \(f_{\lambda}\) is a divisor of \(h = gn\), it follows that \(r_{\lambda}\) is a divisor of \(n\). If \(\lambda < k\), \NFolio{F52}{1227}then
\[f_{\lambda} = e_{\lambda}. \qquad (\lambda = 0, 1, \cdots k-1).\tag{4.}\]
I will therefore no longer need the notation \(e_{\varkappa}\) in its former sense. In passing I note that by \emph{Rel.} \Go{en-F94-s1}{§ 1} \Go{en-q-F94-1-9}{(9.)},
\[gr_{\lambda} = \sum\limits_{P} \chi^{(\lambda)}(P).\]
Now if \(\lambda < k\), then \(\chi^{(\lambda)}(P) = \psi^{(\lambda)}(P)\) and hence
\[r_{\lambda} = 0. \qquad (\lambda = 1, 2, \cdots k-1).\tag{5.}\]

Let the characters of the group \(\mathfrak{N}\) be
\[\varphi^{(\varkappa)}(Q), \qquad (\varkappa = 0, 1, 2 \cdots),\]
and now let \(\varphi^{(\varkappa)}(E) = e_{\varkappa}\). Since \(\mathfrak{N}\) is an invariant subgroup of \(\mathfrak{H}\), the characters \(\varphi^{(\varkappa)}(Q)\) of \(\mathfrak{N}\) and \(\chi^{(\lambda)}(R)\) of \(\mathfrak{H}\) are related as follows, by \emph{Rel.} \Go{en-F94-s2}{§ 2}.

For each character \(\varphi^{(\varkappa)}\) there are a number of characters \(\varphi^{(\varkappa')},\penalty300  \varphi^{(\varkappa'')},\penalty300  \ldots\) conjugate to it in \(\mathfrak{H}\). Let their number be \(s_{\varkappa} = s_{\varkappa'} = s_{\varkappa''} = \ldots\). To each character \(\varphi^{(\varkappa)}\) of \(\mathfrak{N}\) there correspond one or more characters \(\chi^{(\lambda)},\penalty300  \chi^{(\lambda')},\penalty300  \ldots\) of \(\mathfrak{H}\) in such a way that, for every element \(Q\) of \(\mathfrak{N}\),
\[\varphi^{(\varkappa)}(Q) + \varphi^{(\varkappa')}(Q) + \cdots = \frac{s_{\varkappa} e_{\varkappa}}{f_{\lambda}} \chi^{(\lambda)}(Q) = \frac{s_{\varkappa} e_{\varkappa}}{f_{\lambda'}} \chi^{(\lambda')}(Q) = \cdots.\]
Conversely, to each character \(\chi^{(\lambda)}\) of \(\mathfrak{H}\) there corresponds a character \(\varphi^{(\varkappa)}\) of \(\mathfrak{N}\) and the characters conjugate to it. Each of the \(s_{\varkappa}\) characters \(\varphi^{(\varkappa)},\penalty300  \varphi^{(\varkappa')},\penalty300  \ldots\) of \(\mathfrak{N}\) corresponds to each of the characters \(\chi^{(\lambda)},\penalty300  \chi^{(\lambda')},\penalty300  \ldots\), and conversely, and for two corresponding characters
\[\frac{f_{\lambda}}{s_{\varkappa} e_{\varkappa}} = r'_{\varkappa\lambda}\]
is an integer. Given \(\chi^{(\lambda)}\), the characters \(\chi^{(\lambda')},\penalty300  \chi^{(\lambda'')},\penalty300  \ldots\) are determined by the condition that the \(n\) values \(\chi^{(\lambda)}(Q)\) are proportional to the \(n\) values \(\chi^{(\lambda')}(Q)\). Thus the principal character \(\varphi^{(0)}\) of \(\mathfrak{N}\) corresponds to the \(k\) characters
\[\chi^{(0)}, \chi^{(1)}, \cdots \chi^{(k-1)}\]
and to no other character \(\chi^{(\lambda)}\). For otherwise this character would have the same value \(f_{\lambda}\) for all \(n\) elements \(Q\) of \(\mathfrak{N}\) and would therefore (\emph{Rel.} \Go{en-F94-s4}{§ 4}, I) be a character of \(\frac{\mathfrak{H}}{\mathfrak{N}} = \mathfrak{G}\), whereas this group has only those \(k\) characters.

If \(\varkappa > 0\) and \(\chi^{(\lambda)}(R)\) and \(\chi^{(\lambda')}(R)\) are two characters, distinct or equal, corresponding to the character \(\varphi^{(\varkappa)}(Q)\), then \(\lambda \geq k\), so \(\chi^{(\lambda)}(R) = 0\) if \(R\) does not belong to the group \(\mathfrak{N}\). Hence
\[\sum\limits_{R} \chi^{(\lambda)}(R^{-1}) \chi^{(\lambda')}(R) = \sum\limits_{Q} \chi^{(\lambda)}(Q^{-1}) \chi^{(\lambda')}(Q) = \frac{f_{\lambda'}}{f_{\lambda}} \sum\limits_{Q} \chi^{(\lambda)}(Q^{-1}) \chi^{(\lambda)}(Q),\]
\NFolio{F52}{1228}and since \(\chi(Q)\) and \(\chi(Q^{-1})\) are complex conjugate quantities, the sum is nonzero (\(= \frac{f_{\lambda'}}{f_\lambda}\, gn\)). Consequently \(\chi^{(\lambda')}(R) = \chi^{(\lambda)}(R)\), since otherwise that sum would be zero. Thus a character \(\varphi^{(\varkappa)}(Q)\) corresponds to only one character \(\chi^{(\lambda)}(R)\), and so by \emph{Rel.} \Go{en-F94-s2}{§ 2} \Go{en-q-F94-2-4}{(4.)},
\[f_\lambda^2 = g s_\varkappa e_\varkappa^2, \qquad r'^2_{\varkappa\lambda} = \frac{g}{s_\varkappa},\]
and hence by \Go{en-q-F52-4-3}{(3.)},
\[g r_\lambda^2 = s_\varkappa e_\varkappa^2.\]
Now \(s_\varkappa\) is a divisor of \(g\), and \(r_\lambda\) and \(e_\varkappa\) are divisors of \(n\), hence relatively prime to \(g\) and \(s_\varkappa\). Therefore
\[s_\varkappa = g, \qquad e_\varkappa = r_\lambda = \frac{f_\lambda}{g}, \qquad r'_{\varkappa\lambda} = 1. \tag{6.}\]
In my paper \emph{\Go{en-F91}{Über Gruppencharaktere}}, Sitzungsberichte 1896, \Go{en-F91-s7}{§ 7}, \Go{en-q-F91-7-7}{(7.)}, I showed that
\[n\chi^{(\lambda)}(Q) = \sum\limits_{R} \varphi^{(\varkappa)}(R^{-1}QR).\]
We get the proportionality factor \(n\) by setting \(Q = E\), from the formula \(n f_\lambda = h e_\varkappa\). Since \(\mathfrak{H} = \mathfrak{G}\mathfrak{N}\), we can put \(R\) in the form \(PN\), where \(P\) runs through the group \(\mathfrak{G}\) and \(N\) through the group \(\mathfrak{N}\). Hence
\[\varphi(R^{-1}QR) = \varphi(N^{-1}P^{-1}QPN) = \varphi(P^{-1}QP),\]
and consequently
\[\chi^{(\lambda)}(Q) = \sum\limits_{P} \varphi^{(\varkappa)}(P^{-1}QP). \qquad (\varkappa > 0,\ \lambda \geq k).\tag{7.}\]
The \(g\) characters \(\varphi^{(\varkappa)}(P^{-1}QP)\) are thus the \(s_\varkappa\) distinct characters \(\varphi^{(\varkappa)}(Q)\), \(\varphi^{(\varkappa')}(Q)\), \(\cdots\) conjugate to \(\varphi^{(\varkappa)}\). As we have already shown above, \(\chi^{(\lambda)}(R) = 0\) if \(R\) does not belong to the group \(\mathfrak{N}\). This completely determines the \(l\) characters of \(\mathfrak{H}\) if the \(k\) characters of \(\mathfrak{G}\) and the \(g(l-k)+1\) characters of \(\mathfrak{N}\) are known.

\Head{\SecMark{F52-s5}{§ 5}§ 5.}
If \(p^\lambda\) is the highest power of the prime number \(p\) dividing \(g\), then, as Mr. \textsc{Burnside} has shown, every group \(\mathfrak{P}\) of order \(p^\lambda\) contained in \(\mathfrak{G}\) is cyclic, except when \(p = 2\), in which case \(\mathfrak{P}\) may also be the noncyclic group with only one element of order 2. If, further, the prime factorization is
\[n = a^\alpha b^\beta c^\gamma \cdots,\]
then he has shown that \(g\) can be no greater than any of the numbers\FA{q-F52-5-1}
\[a^\alpha - 1,\ b^\beta - 1,\ c^\gamma - 1,\ \cdots.\tag{1.}\]
\NFolio{F52}{1229}This last result can be made more precise: \(g\) must be a common divisor of the numbers \Go{en-q-F52-5-1}{(1.)}. It can be sharpened still further if we know not only \(n\) but also the constitution of \(\mathfrak{N}\).

Let \(\mathfrak{A}\) be a group of order \(a^\alpha\) contained in \(\mathfrak{N}\). Every group of order \(a^\alpha\) contained in \(\mathfrak{H}\) is conjugate to \(\mathfrak{A}\), so it too is contained in the invariant subgroup \(\mathfrak{N}\). If the elements of \(\mathfrak{N}\) that commute with \(\mathfrak{A}\) form a group of order \(a^\alpha r\), then \(\mathfrak{N}\), and hence \(\mathfrak{H}\), contains
\[\frac{n}{a^\alpha r} = \frac{h}{g a^\alpha r}\]
distinct groups of order \(a^\alpha\). Hence the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{A}\) form a group \(\mathfrak{A}'\) of order \(g a^\alpha r\). If \(p^\lambda\) is the highest power of the prime number \(p\) dividing \(g\), and \(\mathfrak{P}\) is a group of order \(p^\lambda\) in \(\mathfrak{A}'\), then the groups \(\mathfrak{P}\) and \(\mathfrak{A}\) commute, since \(\mathfrak{A}\) is an invariant subgroup of \(\mathfrak{A}'\), and consequently \(\mathfrak{P}\mathfrak{A}\) is a group of order \(p^\lambda a^\alpha\) in \(\mathfrak{A}'\). Since the order \(a^\alpha\) of its invariant subgroup \(\mathfrak{A}\) is relatively prime to \(p^\lambda\), this group contains exactly \(a^\alpha\) elements whose order is a power of \(a\), and as a subgroup of \(\mathfrak{H}\) it contains no element whose order is divisible by both \(p\) and \(a\). It therefore contains \((p^\lambda - 1)\, a^\alpha + 1\) elements whose order is a power of \(p\), and this is possible only if it contains \(a^\alpha\) groups of order \(p^\lambda\), any two of which are relatively prime. So this group \(\mathfrak{P}\mathfrak{A}\) satisfies the same conditions as the group \(\mathfrak{G}\mathfrak{N}\), and hence \(p^\lambda\) is a divisor of \(a^\alpha - 1\).

Now choose for \(\mathfrak{A}\) a series of characteristic subgroups with no gaps,
\[\mathfrak{E}, \qquad \mathfrak{A}_1, \qquad \mathfrak{A}_2, \qquad \mathfrak{A}_3, \qquad \ldots \qquad \mathfrak{A},\]
of orders
\[1, \qquad a^{\alpha_1}, \qquad a^{\alpha_1+\alpha_2}, \qquad a^{\alpha_1+\alpha_2+\alpha_3}, \qquad \ldots \qquad a^\alpha.\]

The group \(\mathfrak{A}_1\) is a characteristic subgroup of \(\mathfrak{A}\), and \(\mathfrak{A}\) is an invariant subgroup of \(\mathfrak{P}\mathfrak{A}\). Hence \(\mathfrak{A}_1\) is also an invariant subgroup of \(\mathfrak{P}\mathfrak{A}\), so \(\mathfrak{A}_1\) commutes with \(\mathfrak{P}\). The group \(\mathfrak{P}\mathfrak{A}_1\) has the same properties as those proved above for \(\mathfrak{P}\mathfrak{A}\), and hence \(a^{\alpha_1} - 1\) is divisible by \(p^\lambda\). The same holds for the group
\[\frac{\mathfrak{P}\mathfrak{A}_2}{\mathfrak{A}_1} = \frac{\mathfrak{P}\mathfrak{A}_1}{\mathfrak{A}_1} \cdot \frac{\mathfrak{A}_2}{\mathfrak{A}_1},\]
so \(a^{\alpha_2} - 1\) is also divisible by \(p^\lambda\). If \(\alpha'\) is the greatest common divisor of \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\ldots\), then \(a^{\alpha'} - 1\) is the greatest common divisor of \(a^{\alpha_1} - 1\), \(a^{\alpha_2} - 1\), \(a^{\alpha_3} - 1\), \(\ldots\). Hence \(a^{\alpha'} - 1\) is divisible by \(p^\lambda\), and since this holds for every prime power dividing \(g\), it follows that \(a^{\alpha'} - 1\) is divisible by \(g\).

\NFolio{F52}{1230}If \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) are groups of orders \(b^\beta\), \(c^\gamma\), \(\ldots\) contained in \(\mathfrak{H}\) and hence in \(\mathfrak{N}\), and the numbers \(\beta'\), \(\gamma'\), \(\ldots\) have the same meaning for these groups as \(\alpha'\) has for \(\mathfrak{A}\), then \(g\) divides each of the numbers
\[a^{\alpha'} - 1, \qquad b^{\beta'} - 1, \qquad c^{\gamma'} - 1, \qquad \ldots.\tag{2.}\]
\textsc{Jordan} (\emph{Recherches sur les substitutions} \textup{[Investigations on Substitutions]}, Liouv. Journ. sér. II, tome 17, 1872) considered the case where \(g = n - 1\). Then \(n = a^\alpha\) must be a power of a prime number, and we must have \(\alpha' = \alpha\), that is, \(\mathfrak{A}\) can have no characteristic subgroup. Hence \(\mathfrak{A} = \mathfrak{N}\) is a commutative group whose elements all have order \(a\). The group \(\mathfrak{N}\) must always have this structure if \(g > \sqrt{n}\).

\UnitStart{F53}{1}{1901d. Solvable Groups. V}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1901, pp.~1324–1329}
\NFolio{F53}{1324}\ChapTitle{On Solvable Groups. V}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
In my paper \emph{\Go{en-F52}{Über auflösbare Gruppen IV}.}, which I will cite here as \emph{A. IV}, I developed in § 3 a special theorem that can be generalized as follows:

I. \emph{If \(p^\lambda\) is the highest power of the prime number \(p\) dividing the order of a group \(\mathfrak{H}\), and every element of \(\mathfrak{H}\) that commutes with any subgroup of order \(p^\mu\) and whose order is not divisible by \(p\) commutes with every element of that subgroup, then \(\mathfrak{H}\) has a characteristic subgroup of index \(p^\lambda\), consisting of all the elements of \(\mathfrak{H}\) whose orders are not divisible by \(p\).}

Thus the theorem in \emph{A. II}, \Go{en-F47-s2}{§ 2}, gives:

II. \emph{If \(p^\lambda\) is the highest power of the prime number \(p\) dividing the order of a group \(\mathfrak{H}\), and for any subgroup \(\mathfrak{Q}\) of order \(p^\mu\) the number of elements of \(\mathfrak{H}\) commuting with \(\mathfrak{Q}\) is relatively prime to \(\vartheta(\mathfrak{Q})\), then \(\mathfrak{H}\) contains a characteristic subgroup of index \(p^\lambda\).}

If
\[\mathfrak{Q} = Q_0 + Q_1 + \cdots + Q_{m-1}\]
is a group of order \(m\) that commutes with the element \(R\), and \(R^{-1}Q_\mu R = Q'_\mu\), then we also have
\[\mathfrak{Q} = Q'_0 + Q'_1 + \cdots + Q'_{m-1}.\]
I denote the \emph{isomorphism of \(\mathfrak{Q}\) with itself} so obtained, or, briefly, the \emph{automorphism of \(\mathfrak{Q}\)}, by \((R)\), and I say that it is induced by the element \(R\). The order of \((R)\) is a divisor of the order of \(R\). If the element \(R\) belongs to the group \(\mathfrak{H}\), I also say that the automorphism \((R)\) is contained in \(\mathfrak{H}\). I call the automorphisms of \(\mathfrak{Q}\) contained in \(\mathfrak{Q}\) \emph{inner}, and those that are not inner \emph{outer}.

Thus the hypothesis of Theorem I says that \(\mathfrak{H}\) contains only such automorphisms of any subgroup \(\mathfrak{Q}\) of order \(p^\mu\) as have orders dividing \(p^\lambda\). And Theorem II follows from the observation (cf. \textsc{Burnside}, \emph{Theory of groups}, § 175) that the order of an automorphism of \(\mathfrak{Q}\), if it is not divisible by \(p\), must be a divisor of \(\vartheta(\mathfrak{Q})\).

\NFolio{F53}{1325}Let \(p^\lambda n\) be the order of \(\mathfrak{H}\), so that \(n\) is not divisible by \(p\), and let \(\mathfrak{P}\) be a group of order \(p^\lambda\) contained in \(\mathfrak{H}\). Then the proof rests on two lemmas:

\emph{Lemma I: If an element or a subgroup of \(\mathfrak{P}\) commutes with \(p^\beta\) elements of \(\mathfrak{P}\) and with \(p^\beta a\) elements of \(\mathfrak{H}\), then \(a\) is not divisible by \(p\).}

The elements of \(\mathfrak{P}\) that commute with an element \(A\) of \(\mathfrak{P}\) form a group \(\mathfrak{K}\), those that commute with \(\mathfrak{K}\) form a group \(\mathfrak{L}\), those that commute with \(\mathfrak{L}\) form a group \(\mathfrak{M}\), and so on. If \(\mathfrak{L}\) is smaller than \(\mathfrak{P}\), then \(\mathfrak{M}\) is larger than \(\mathfrak{L}\). Hence in the series
\[A, \mathfrak{K}, \mathfrak{L}, \mathfrak{M}, \ldots \mathfrak{N}, \mathfrak{P}\tag{A}\]
the last group is \(\mathfrak{P}\).

Let \(\mathfrak{A}\) be a term of the series (A), either the element \(A\) or one of the groups \(\mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \mathfrak{M},\penalty300  \ldots\), and let \(\mathfrak{B}\) and \(\mathfrak{C}\) be the two terms following \(\mathfrak{A}\), with orders \(p^\beta\) and \(p^\gamma\). The elements of \(\mathfrak{P}\) that commute with \(\mathfrak{A}\) form the group \(\mathfrak{B}\), and those that commute with \(\mathfrak{B}\) form the group \(\mathfrak{C}\). The elements of \(\mathfrak{H}\) that commute with \(\mathfrak{A}\) form a group \(\mathfrak{A}'\) of order \(p^\beta a\), and those that commute with \(\mathfrak{B}\) form a group \(\mathfrak{B}'\) of order \(p^\gamma b\). If \(\mathfrak{B} = \mathfrak{N}\) is the next-to-last group of the series (A) and \(\mathfrak{C} = \mathfrak{P}\) the last, then \(\gamma = \lambda\), so \(b\) is not divisible by \(p\). If \(\mathfrak{B}\) is any group of the series (A) for which \(b\) is not divisible by \(p\), then, as I will show, \(a\) is not divisible by \(p\) either. Taking for \(\mathfrak{B}\) in turn the groups \(\mathfrak{N},\penalty300  \ldots,\penalty300  \mathfrak{L},\penalty300  \mathfrak{K}\) then proves the assertion.

If the sign \(\mathfrak{B} > \mathfrak{A}\) means that \(\mathfrak{B}\) is divisible by the group or element \(\mathfrak{A}\), then, since \(\mathfrak{H} > \mathfrak{P}\), we have
\[\mathfrak{A} < \mathfrak{B} < \mathfrak{A}', \qquad \mathfrak{A} < \mathfrak{B} < \mathfrak{C} < \mathfrak{B}'.\]
The greatest common divisor \(\mathfrak{D}\) of \(\mathfrak{A}'\) and \(\mathfrak{B}'\) consists of all the elements of the group \(\mathfrak{H}\) that commute with both \(\mathfrak{A}\) and \(\mathfrak{B}\). The group \(\mathfrak{D}\) consists of all the elements of \(\mathfrak{A}'\) that commute with \(\mathfrak{B}\); \(\mathfrak{D}\) consists of all the elements of \(\mathfrak{B}'\) that commute with \(\mathfrak{A}\).

Every element of \(\mathfrak{B}'\) commutes with \(\mathfrak{B}\). By hypothesis, every element of \(\mathfrak{B}'\) whose order divides \(b\), and is therefore not divisible by \(p\), commutes with every element of \(\mathfrak{B}\) and hence also with \(\mathfrak{A}\). It is thus contained in \(\mathfrak{A}'\) and consequently in \(\mathfrak{D}\). Hence the order of \(\mathfrak{D}\) is divisible by \(b\), and, since it divides \(p^\gamma b\), equals \(p^\delta b\). The group \(\mathfrak{D}\) consists of the elements of \(\mathfrak{B}'\) that commute with \(\mathfrak{A}\). Thus \(\mathfrak{A}\) commutes with \(p^\delta b\) elements of \(\mathfrak{B}'\). So if we transform \(\mathfrak{A}\) by the \(p^\gamma b\) elements of \(\mathfrak{B}'\), we get
\[\frac{p^\gamma b}{p^\delta b} = p^{\gamma-\delta}\]
\NFolio{F53}{1326}distinct groups (elements), all those conjugate to \(\mathfrak{A}\) in \(\mathfrak{B}'\). That the factor \(b\) cancels here is the heart of the proof. The elements of \(\mathfrak{C}\) that commute with \(\mathfrak{A}\) form the group \(\mathfrak{B}\). So if we transform \(\mathfrak{A}\) only by the elements of \(\mathfrak{C}\), we get \(p^{\gamma-\beta}\) distinct groups (elements). Since \(\mathfrak{B}' > \mathfrak{C}\), we have \(p^{\gamma-\delta} \geq p^{\gamma-\beta}\), \(\delta \leq \beta\), and, since \(\mathfrak{D} > \mathfrak{B}\), \(\delta = \beta\).

I now use the theorem (\emph{\Go{en-F45}{Über endliche Gruppen}}, \Go{en-F45-s2}{§ 2}, V; 1895):

\emph{If \(p^\lambda\) is the highest power of the prime number \(p\) dividing the order of a group \(\mathfrak{H}\), if \(\varkappa < \lambda\), and if \(\mathfrak{K}\) is a group of order \(p^\varkappa\) contained in \(\mathfrak{H}\), then the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{K}\) form a group \(\mathfrak{K}'\) whose order contains the prime number \(p\) to a \emph{higher} power than the \(\varkappa\)\textsuperscript{th}.}

The group \(\mathfrak{D}\) consists of the elements of \(\mathfrak{A}'\) that commute with the group \(\mathfrak{B}\) of order \(p^\beta\). Now if \(a\) were divisible by \(p\), then the order \(p^\beta a\) of \(\mathfrak{A}'\) would be divisible by \(p^{\beta+1}\), and so would the order \(p^\beta b\) of \(\mathfrak{D}\), whereas \(b\) is not divisible by \(p\). Hence \(a\) is not divisible by \(p\), and the orders of the two groups \(\mathfrak{B}\) and \(\mathfrak{A}'\) contain the prime factor \(p\) to exactly the same power.

Since \(\delta = \beta\), we already get all the \(p^{\gamma-\beta}\) distinct groups (elements) conjugate to \(\mathfrak{A}\) in \(\mathfrak{B}'\) by transforming \(\mathfrak{A}\) by all the elements of \(\mathfrak{C}\). So they are all (contained in \(\mathfrak{B}\) and) already conjugate to \(\mathfrak{A}\) in \(\mathfrak{C}\).

\emph{Lemma II: Two elements or subgroups of \(\mathfrak{P}\) conjugate in \(\mathfrak{H}\) are already conjugate in \(\mathfrak{P}\).}

Let \(A_1\) be an element of \(\mathfrak{P}\), and let
\[A_1, \mathfrak{K}_1, \mathfrak{L}_1, \mathfrak{M}_1, \ldots, \mathfrak{N}_1, \mathfrak{P}\tag{A\(_1\)}\]
be the series in \(\mathfrak{P}\) for \(A_1\). If \(A\) and \(A_1\) are conjugate in \(\mathfrak{H}\), I call \(A\) and \(A_1\), \(\mathfrak{K}\) and \(\mathfrak{K}_1\), \(\mathfrak{L}\) and \(\mathfrak{L}_1\), \(\ldots\) corresponding terms of the two series. Let \(\mathfrak{A}\) and \(\mathfrak{B}\) be two consecutive terms of the series (A), and \(\mathfrak{A}_1\) and \(\mathfrak{B}_1\) the corresponding terms of the series (A\(_1\)). Then if \(\mathfrak{A}_1 = H^{-1}\mathfrak{A} H\) is conjugate to \(\mathfrak{A}\) in \(\mathfrak{H}\), \(\mathfrak{B}_1\) is also conjugate to \(\mathfrak{B}\). For, keeping the notation introduced above, the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{A}\) form the group \(\mathfrak{A}'\) of order \(p^\beta a\), where \(a\) is not divisible by \(p\), so the elements that commute with \(\mathfrak{A}_1 = H^{-1}\mathfrak{A} H\) form the group \(H^{-1}\mathfrak{A}'H\) of the same order. The elements of \(\mathfrak{P}\) that commute with \(\mathfrak{A}_1\) form the group \(\mathfrak{B}_1\). Hence by \emph{Lemma I} the order of \(\mathfrak{B}_1\) is \(p^\beta\).

\(\mathfrak{A}_1\) commutes with every element of \(\mathfrak{B}_1\), and hence \(\mathfrak{A} = H\mathfrak{A}_1H^{-1}\) commutes with every element of \(H\mathfrak{B}_1H^{-1}\). So \(\mathfrak{B}\) and \(H\mathfrak{B}_1H^{-1}\) are two groups of order \(p^\beta\) contained in the group \(\mathfrak{A}'\) of order \(p^\beta a\). Thus by \textsc{Sylow}'s theorem they are conjugate in \(\mathfrak{A}'\), \NFolio{F53}{1327}\(H\mathfrak{B}_1H^{-1} = A'^{-1}\mathfrak{B} A'\), where \(A'\) is an element of \(\mathfrak{A}'\). So if \(A'H = G\), then, since \(A'\) commutes with \(\mathfrak{A}\),
\[G^{-1}\mathfrak{A}G = \mathfrak{A}_1, \qquad G^{-1}\mathfrak{B}G = \mathfrak{B}_1.\]

If we take for \(\mathfrak{A}\) in turn the terms \(A,\penalty300  \mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \mathfrak{M},\penalty300  \ldots\) of the series \((\mathrm{A})\), we see that any two corresponding terms of the series \((\mathrm{A})\) and \((\mathrm{A}_1)\) are conjugate in \(\mathfrak{H}\), hence have the same order, and that the two series have the same number of terms. Finally, we can find an element \(G\) that simultaneously transforms \(\mathfrak{A}\) into \(\mathfrak{A}_1\) and \(\mathfrak{B}\) into \(\mathfrak{B}_1\).

The last terms of the two series are both equal to \(\mathfrak{P}\), so they are conjugate in \(\mathfrak{P}\). Thus all that remains to be shown in general is this: If the groups \(\mathfrak{B}\) and \(\mathfrak{B}_1\) are conjugate in \(\mathfrak{P}\), so are the preceding terms \(\mathfrak{A}\) and \(\mathfrak{A}_1\). So let \(Q\) be an element of \(\mathfrak{P}\), with \(G^{-1}\mathfrak{B} G = \mathfrak{B}_1 = Q^{-1}\mathfrak{B} Q\). Then \(GQ^{-1} = B'\) commutes with \(\mathfrak{B}\), so it is contained in \(\mathfrak{B}'\). But every group (element) \(B'^{-1}\mathfrak{A} B'\) of \(\mathfrak{B}'\) that is conjugate to \(\mathfrak{A}\) in \(\mathfrak{B}'\) is already conjugate to \(\mathfrak{A}\) in \(\mathfrak{C}\), as shown above. Thus \(B'^{-1}\mathfrak{A} B' = P^{-1}\mathfrak{A} P\), where \(P < \mathfrak{C} < \mathfrak{P}\); so, since \(G = B'Q\),
\[\mathfrak{A}_1 = G^{-1}\mathfrak{A}G = Q^{-1}(B'^{-1}\mathfrak{A}B')Q = Q^{-1}(P^{-1}\mathfrak{A}P)Q,\]
and consequently
\[\mathfrak{A}_1 = (PQ)^{-1}\mathfrak{A}(PQ),\]
where \(PQ\) is an element of \(\mathfrak{P}\).

Taking for \(\mathfrak{B}\) in turn the groups \(\mathfrak{P},\penalty300  \mathfrak{N},\penalty300  \cdots \mathfrak{M},\penalty300  \mathfrak{L},\penalty300  \mathfrak{K}\), we see at last that \(A\) and \(A_1\) are conjugate in \(\mathfrak{P}\).

Now let \(\mathfrak{R}\) be the commutator group of \(\mathfrak{P}\) and \(p^{\varrho}\) its order. Then, by \emph{A. IV}, Theorem I, it follows from the second lemma that the group \(\mathfrak{H}\) of order \(p^{\lambda}n\) has a characteristic subgroup of order \(p^{\varrho}n\) divisible by \(\mathfrak{R}\). Since \(\varrho < \lambda\) (in fact \(\varrho \leq \lambda - 2\)), we can assume Theorem I already proved for this group. It therefore has a characteristic subgroup of order \(n\), which is also a characteristic subgroup of the group \(\mathfrak{H}\). Since \(n\) and \(p^{\lambda}\) are relatively prime, it consists of the \(n\) elements of \(\mathfrak{H}\) whose orders divide \(n\).

The hypothesis of Theorem I need not hold for every subgroup \(\mathfrak{Q}\) of \(\mathfrak{P}\), but only for the subgroups \(\mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \mathfrak{M},\penalty300  \cdots \mathfrak{P}\) found by determining the corresponding series \((\mathrm{A})\) for each element \(A\) of \(\mathfrak{P}\). These groups are all divisible by the group \(\mathfrak{S}\) formed by the invariant elements of \(\mathfrak{P}\), and if one of them is a commutative group, it can only be the group \(\mathfrak{K}\) immediately following \(A\).

The most precise form of Theorem I is the following:

III. \emph{Let \(p\) be a prime number, let \(n\) not be divisible by \(p\), let \(\mathfrak{H}\) be a group of order \(p^{\lambda}n\), let \(\mathfrak{P}\) be a subgroup of order \(p^{\lambda}\), and let \(\mathfrak{R}\) be the commutator} \NFolio{F53}{1328}\emph{group of \(\mathfrak{P}\), of order \(p^{\varrho}\). Now for any element \(A\) of \(\mathfrak{P}\), with the corresponding series \(A,\penalty300  \mathfrak{K},\penalty300  \mathfrak{L},\penalty300  \cdots,\penalty300  \mathfrak{N},\penalty300  \mathfrak{P}\), suppose that every element of \(\mathfrak{H}\) whose order is not divisible by \(p\) and that commutes with a term of this series also commutes with the preceding term. Then \(\mathfrak{H}\) has a characteristic subgroup of order \(p^{\varrho}n\) divisible by \(\mathfrak{R}\) and containing all the elements of \(\mathfrak{H}\) whose orders divide \(n\).}

Conversely, suppose that a group \(\mathfrak{H}\) of order \(p^{\lambda}n\), where \(n\) is not divisible by the prime number \(p\), has an invariant subgroup \(\mathfrak{A}\) of order \(n\). Let \(\mathfrak{C}\) be a subgroup of order \(p^{\gamma}\), and suppose the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{C}\) form the group \(\mathfrak{B}\) of order \(p^{\beta}d\), where \(d\) is a divisor of \(n\). If \(\mathfrak{D}\) is the greatest common divisor of \(\mathfrak{A}\) and \(\mathfrak{B}\), then its order \(d'\) is a divisor of \(d\). Since \(\mathfrak{A}\) commutes with every element of \(\mathfrak{B}\), the group \(\mathfrak{A}\mathfrak{B}\) has order \(np^{\beta}\frac{d}{d'}\), and since this number is a divisor of \(p^{\lambda}n\), we have \(d' = d\). Further, \(\mathfrak{D}\) is an invariant subgroup of \(\mathfrak{B}\), and since \(d\) and \(p^{\beta}\) are relatively prime, it consists of all the elements of \(\mathfrak{B}\) whose orders are not divisible by \(p\). Thus \(\mathfrak{C}\) and \(\mathfrak{D}\) are two invariant subgroups of \(\mathfrak{B}\) whose orders are relatively prime. So every element of \(\mathfrak{C}\) commutes with every element of \(\mathfrak{D}\). Hence every element of \(\mathfrak{H}\) whose order is not divisible by \(p\) and that commutes with \(\mathfrak{C}\) must commute with every element of \(\mathfrak{C}\).

If \(\mathfrak{P}\) is a commutative group (\emph{A. III}, \Go{en-F51-s3}{§ 3}), then its commutator group \(\mathfrak{R}\) is the principal group. If, then, every element of \(\mathfrak{H}\) that commutes with \(\mathfrak{P}\) and whose order is not divisible by \(p\) commutes with every element of \(\mathfrak{P}\), or if \(n\) is relatively prime to \(\vartheta(\mathfrak{P})\), then \(\mathfrak{H}\) has a characteristic subgroup of order \(n\).

If every element of \(\mathfrak{P}\) commutes with at least \(p^{\lambda-1}\) elements of \(\mathfrak{P}\) (\emph{A. IV}, \Go{en-F52-s3}{§ 3}), then the series for each noninvariant element \(A\) consists of only three terms, \(A,\penalty300  \mathfrak{L},\penalty300  \mathfrak{P}\). Further, \(\mathfrak{R}\) then consists entirely of invariant elements of \(\mathfrak{P}\) (\textsc{Burnside}, \emph{Theory of groups}, p. 379). For if \(\mathfrak{Q}\) is a group of order \(p^{\lambda-1}\) contained in \(\mathfrak{P}\), then \(\mathfrak{Q}\) is an invariant subgroup of \(\mathfrak{P}\) and \(\frac{\mathfrak{P}}{\mathfrak{Q}}\) is a commutative group. Hence \(\mathfrak{Q} > \mathfrak{R}\). If \(A\) is an invariant element of \(\mathfrak{P}\), then \(A\) also commutes with every element of \(\mathfrak{R}\). But if the elements of \(\mathfrak{P}\) that commute with \(A\) form a group \(\mathfrak{L}\) of order \(p^{\lambda-1}\), then \(\mathfrak{L} > \mathfrak{R}\). Thus every element of \(\mathfrak{R}\) commutes with every element \(A\) of \(\mathfrak{P}\). So the hypothesis of Theorem I need hold only for \(\mathfrak{P}\) itself, for the groups \(\mathfrak{L}\) of order \(p^{\lambda-1}\) belonging to the noninvariant elements \(A\), \NFolio{F53}{1329}and for the commutative group \(\mathfrak{R}\). Then \(\mathfrak{H}\) has a characteristic subgroup of order \(n\).

As an application of the principles developed here, I prove Mr. \textsc{Burnside}'s theorem: If \(p\), \(q\), \(r\) are three distinct odd prime numbers, every group \(\mathfrak{H}\) of order \(h = p^4qr\) is solvable. For every subgroup of \(\mathfrak{H}\) is solvable, since its order is a product of at most 5 odd prime numbers. Thus if \(\mathfrak{H}\) is not solvable, then \(\mathfrak{H}\) is a simple group. Of the three prime numbers, \(p\) must be the smallest. Hence \(n = qr\) is relatively prime to \(p^2-1\). The group \(\mathfrak{H}\) has no subgroup of order \(p^4q\) (or \(p^4r\)). For otherwise \(\mathfrak{H}\) can be represented as a transitive group of prime degree \(r\). But according to a theorem of Mr. \textsc{Burnside}, such a group is doubly transitive if it is not solvable. Its order is then divisible by \(r(r-1)\), so it is an even number. Hence \(\mathfrak{P}' = \mathfrak{P}\) and, if \(\mathfrak{R}\) is a group of order \(p^3\) contained in \(\mathfrak{P}\), also \(\mathfrak{R}' = \mathfrak{P}\). Thus \(\mathfrak{H}\) contains no element whose order divides \(n\) and that commutes with \(\mathfrak{Q} = \mathfrak{P}\) or \(\mathfrak{Q} = \mathfrak{R}\). But if the order of \(\mathfrak{Q}\) is \(p\) or \(p^2\), then \(n\) is relatively prime to \(\vartheta(\mathfrak{Q})\). Consequently \(\mathfrak{H}\) has an invariant subgroup of order \(n\).

If \(\lambda = 4\), then as a rule it is enough, for Theorem I to apply, that \(n\) be relatively prime to \(p^2-1\). The only exceptions are the two cases where \(\mathfrak{P}\) is a linear group of order \(p^4\) and where \(\mathfrak{P}\) is not commutative but contains a linear group of order \(p^3\). The other conceivable exception is ruled out by Mr. \textsc{Young}'s theorem that there is no group \(\mathfrak{P}\) composed of the group \(\mathfrak{S}\) of order \(p\) and the linear group \(\frac{\mathfrak{P}}{\mathfrak{S}}\) of order \(p^3\).

\UnitStart{F54}{1}{1902a. Groups of Degree p or p+1}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1902, pp.~351–369}
\NFolio{F54}{351}\ChapTitle{On Groups of Degree \(p\) or \(p+1\)}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
If the degree of a transitive group \(\mathfrak{H}\) is a prime number \(p\), then its order is \(h = pq(np+1)\), where \(q\) is a divisor of \(p-1\) and \(np+1\) is the number of distinct groups \(\mathfrak{P}\) of order \(p\) contained in \(\mathfrak{H}\). All these subgroups are conjugate to one another, and the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{P}\) form a group \(\mathfrak{P}'\) of order \(pq\). If \(n = 0\), then \(\mathfrak{H}\) is a metacyclic group. There is such a group for every divisor \(q\) of \(p-1\). This case \(n = 0\) always occurs when \(q = 1\) and, if \(p = 4k+3\), also always when \(q = 2\). All these results we owe to \textsc{Mathieu} (Liouv. Journ. sér. II, tome VI, 1861; Chap. IV).

For every value of \(p\), besides the metacyclic groups, there are the alternating group, for which \(q = \frac{1}{2}(p-1)\), and the symmetric group, for which \(q = p-1\). The following transitive groups are also known:
\[\begin{array}{ccccccccc} p & 7 & 11 & 13 & 17 & 23 & 31 & 31 & 73 \\ q & 3 & 5 & 3 & 2, 4, 8 & 11 & 3 & 5 & 3, 9 \\ n & 1 & 1, 13 & 11 & 7 & 1753 & 129 & 2081 & 1031\end{array}\]
and, more generally, if \(s\) and \(t\) are prime numbers, \(t-1\) is not divisible by \(s\), we set \(r = t^{s^{\mu}}\), and
\[p = \frac{r^s-1}{r-1} = \frac{t^{s^{\mu+1}}-1}{t^{s^{\mu}}-1}\]
is a prime number, there are the groups given by
\[h = p(r^s-r)(r^s-r^2)\cdots(r^s-r^{s-1})s^{\lambda}, \qquad q = s^{\lambda+1}. \qquad (\lambda = 0, 1, \cdots \mu).\]
That \(q = s^{\lambda+1}\) follows from the congruence identity
\[(x-1)(x-r)(x-r^2)\cdots(x-r^{s-1}) \equiv x^s-1 \pmod{p}.\]

Thus for every prime number of the form \(p = 2^m+1\), where \(m = 2^{\mu}\), there are \(\mu+1\) groups of orders \((2^{2m}-1)2^{m+\lambda}\), with \(q = 2^{\lambda+1}\) and \(n = 2^{m-1}-1 = \frac{1}{2}(p-3)\).

C. \textsc{Jordan} asserts that no such groups exist for \(p = 19\), 47, and 59 (C. R. vol. 79, 1874, p. 1149).

\NFolio{F54}{352}In an interesting paper, \emph{Sur les groupes du degré \(p\) et de l'ordre \(p(p+1)\pi\), \(p\) étant un nombre premier, et \(\pi\) un diviseur de \(p-1\)} \textup{[On the Groups of Degree \(p\) and Order \(p(p+1)\pi\), Where \(p\) Is a Prime Number and \(\pi\) a Divisor of \(p-1\)]} (Videnskabsselskabets Skrifter I. Mathematisk-naturv. Klasse 1897, No. 9), \textsc{Sylow} studies the groups of degree \(p\) for which \(n = 1\) and finds that only four groups satisfy this condition, all of them already discovered by \textsc{Galois}:

I. \emph{There are only four transitive groups whose degree is a prime number \(p\) and that contain \(p+1\) subgroups of order \(p\): the alternating and symmetric groups of degree 5, whose orders are 60 and 120, and the two simple groups of degrees 7 and 11, whose orders are 168 and 660.}

But he succeeds in proving this theorem only under the hypothesis that \(q = \frac{1}{2}(p-1)\) or \(p-1\). The substitutions of a group \(\mathfrak{H}\) of order \(h = pq(p+1)\) that leave a given one of the \(p\) symbols unchanged form a group \(\mathfrak{G}\) of order \(q(p+1)\). The properties of the group \(\mathfrak{H}\) are easier to see if we represent it by permutations of \(p+1\) symbols rather than of \(p\). The construction of the group \(\mathfrak{G}\) then presents a certain difficulty, which \textsc{Sylow} overcomes as follows: he assigns to the group \(\mathfrak{G}\) a uniquely determined substitution \(J\) of the \(p+1\) symbols, consisting of \(\frac{1}{2}(p+1)\) 2-cycles. Since the transitive group \(\mathfrak{G}\) contains no substitution of order \(p\), all substitutions of \(\mathfrak{G}\) that leave a symbol \(\alpha\) unchanged must also leave a certain other symbol \(\beta\) unchanged. Then \((\alpha, \beta)\) is a cycle of \(J\). This substitution does not belong to the group \(\mathfrak{H}\), but \(\mathfrak{G}\) consists of all the substitutions of \(\mathfrak{H}\) that commute with \(J\). Conjugating \(J\) by the \(h\) substitutions of \(\mathfrak{H}\) gives only \(p\) distinct conjugate substitutions \(J,\penalty300  J_1,\penalty300  \cdots J_{p-1}\), corresponding to the \(p\) groups \(\mathfrak{G},\penalty300  \mathfrak{G}_1,\penalty300  \cdots \mathfrak{G}_{p-1}\) conjugate to \(\mathfrak{G}\).

If the order \(h = pq(np+1)\) of a group \(\mathfrak{H}\) of degree \(p\) has \(n > 0\), then \(\mathfrak{H}\) is either a simple group or is composed of a cyclic group \(\frac{\mathfrak{H}}{\mathfrak{H}'}\) of order \(\frac{q}{q'}\), where \(q'\) is a divisor of \(q\), and a simple group \(\mathfrak{H}'\) of order \(pq'(np+1)\), generated by the \(np+1\) groups \(\mathfrak{P}\) of order \(p\) contained in \(\mathfrak{H}\) (\textsc{Sylow}, Math. Ann. vol. 5). If \(p-1 = q'r'\), then \(\mathfrak{H}'\) contains a substitution \(Q'\) consisting of \(r'\) cycles of order \(q'\). Since \(\mathfrak{H}'\), being simple, contains no odd substitution, \(r'\) must be even.

The attempts \textsc{Sylow} makes in § 3 of his paper to prove that \(n = 1\) cannot hold when \(2q < p-1\) did not succeed. But, as he particularly points \NFolio{F54}{353}out, the group \(\mathfrak{G}\) of degree \(p-1\) is then intransitive. Thus the gap is filled by the important theorem that \textsc{Burnside} (Proc. of the London Math. Soc. vol. 33, p. 174) obtained three years later using group characters:

\emph{Every transitive group of prime degree that is not metacyclic is doubly transitive.}

So if \(n > 0\), then \(h = pq(np+1)\) is divisible by \(p(p-1) = pqr\), and thus \(np+1\) is divisible by \(r\), and also by \(r'\) if \(q' < q\). Hence \(n \equiv -1 \pmod{r}\), and even \(\pmod{r'}\). It follows, incidentally, that \(n\) is always odd.

I will give a new proof here (\Go{en-F54-s5}{§ 5}) of the theorem stated by \textsc{Sylow}, avoiding the use of substitutions that do not belong to the group \(\mathfrak{H}\). Instead, alongside the substitutions of order 2, which \textsc{Sylow} also used, I make the fullest use of those of order 3. At the same time I give the proof a different turn by connecting Theorem I with more general theorems that may have some interest in their own right.

For every prime number \(p\) there is a transitive group \(\mathfrak{H}\) of degree \(p+1\) and order \(\frac{1}{2}p(p^2-1)\). If \(p > 3\), it is simple. The investigations of the particular cases of degrees 6, 12, and 14 have shown that there is at most one such group. But for \(p = 7\) there are two, of which only one is simple, the other being solvable. Here I prove in general:

II. \emph{If \(p\) is a prime number, there is at most one transitive group of degree \(p+1\) and order \(\frac{1}{2}p(p^2-1)\). Only for \(p = 7\) are there two such groups.}

I take this opportunity to draw attention to the following theorem, which \textsc{Cauchy} (Compt. Rend. vol. 21, p. 1200) stated but did not prove:

If \(gn\) is the order of a primitive but only 1-fold transitive group of degree \(n\), then \(g\) is the order of a group whose degree is a proper divisor of \(n-1\).

In \emph{On the Primitive Substitution Groups of Degree Sixteen,} American Journ. of Math. vol. 20, p. 234, \textsc{Miller} found four primitive groups of degree \(n = 16\) for which \(g = 18\), 36, 36, and 72. But there is no group of degree 3 or 5 whose order is a number \(g\) divisible by 9. Thus that assertion is not true in general. \textsc{Cauchy} infers from it:

\emph{If \(p\) is a prime number, every primitive group of degree \(p+1\) is doubly transitive.}

This has been confirmed for prime numbers up to \(p = 13\).

\NFolio{F54}{354}\Head{\SecMark{F54-s1}{§ 1}§ 1.}
Let the group \(\mathfrak{H}\) of order \(h = pq(p+1)\), where \(2q = p-1\), be representable as a transitive group of permutations of the \(p+1\) symbols\FA{q-F54-1-1}
\[\infty, 0, 1, \cdots p-1 \pmod{p}.\tag{1.}\]
In what follows, the prime number \(p\) is the modulus in every congruence for which no other modulus is expressly given. The permutations of \(\mathfrak{H}\) that leave the symbol \(\infty\) unchanged form a group \(\mathfrak{P}'\) of order \(pq\), which contains no invariant subgroup of \(\mathfrak{H}\). Since \(q < p\), \(\mathfrak{P}'\) contains only one group \(\mathfrak{P}\) of order \(p\). Let it consist of the powers of the substitution
\[P = (\infty)(0, 1, \cdots p-1) \qquad \text{or} \qquad \eta \equiv \xi+1.\tag{2.}\]
Thus \(\mathfrak{H}\) contains \(p+1\) groups of order \(p\), and \(\mathfrak{P}'\) consists of all the substitutions of \(\mathfrak{H}\) that commute with \(\mathfrak{P}\). The substitutions of \(\mathfrak{P}'\) that leave the symbol 0 unchanged, that is, the substitutions of \(\mathfrak{H}\) that leave 0 and \(\infty\) unchanged, form a cyclic group \(\mathfrak{Q}\) of order \(q\). It consists of the powers of the substitution
\[Q = (\infty)(0)(1, \gamma^2, \gamma^4, \cdots \gamma^{p-3})(\gamma, \gamma^3, \gamma^5, \cdots \gamma^{p-2}) \qquad \text{or} \qquad \eta \equiv \gamma^2\xi, \tag{3.}\]
where \(\gamma\) is a primitive root of the prime number \(p\). Apart from the identity substitution \(E\), \(\mathfrak{H}\) contains none that leaves more than two symbols unchanged.

Since the group \(\mathfrak{H}\) is doubly transitive, it contains a substitution \(R\) of order 2 in which the cycle \((0, \infty)\) occurs. This substitution commutes with \(\mathfrak{Q}\); we have\FA{q-F54-1-4}
\[R^{-1}\mathfrak{Q}R = \mathfrak{Q}, \qquad R^{-1}QR = Q^n. \tag{4.}\]
This relation is unchanged if we replace \(R\) by \(R' = RQ^{\varkappa}\) and \(Q\) by \(Q' = Q^{\lambda}\), so the number \(n \pmod{q}\) depends only on the structure of the group \(\mathfrak{H}\). Conjugating that equation once more by \(R\), we get, since \(R^2 = E\),
\[n^2 \equiv 1 \pmod{q}. \tag{5.}\]
The proof of Theorem II takes very different forms according as \(p \equiv 1\) or \(3 \pmod{4}\).

\Head{\SecMark{F54-s2}{§ 2. p = 4k+1}§ 2. \(p = 4k+1\).}
The group \(\mathfrak{H}\) contains one and only one substitution of order 2 that leaves 0 and \(\infty\) unchanged, namely \(Q^{\frac{1}{2}q}\); hence, since it is doubly transitive, it contains \(\frac{1}{2}p(p+1)\) substitutions of order 2 that \NFolio{F54}{355}leave two symbols unchanged. They are conjugate to one another, and each contains \(q\) 2-cycles, so together they contain \(\frac{1}{2}p(p+1)q\).

If \(R\) and \(R'\) are two substitutions in which the cycle \((0, \infty)\) occurs, then \(R'R^{-1}\) leaves the symbols \(0\) and \(\infty\) unchanged and is therefore a substitution \(Q^{\varkappa}\) of the group \(\mathfrak{Q}\). The cycle \((0, \infty)\) thus occurs in exactly \(q\) distinct substitutions \(RQ^{\varkappa}\), and the same is true of every other 2-cycle \((\alpha, \beta)\). Consequently all the substitutions of \(\mathfrak{H}\) together contain only \(\frac{1}{2}p(p+1)q\) 2-cycles. Thus \(\mathfrak{H}\) contains at most \(\frac{1}{2}p(p+1)\) substitutions of order 2, each of them leaves two symbols unchanged, and every substitution of \(\mathfrak{H}\) that contains a 2-cycle has order 2, for example the substitution \(RQ\). Hence\FA{q-F54-2-1}
\[R^{-1}QR = Q^{-1}, \tag{1.}\]
or the invariant number \(n\) occurring in formula \Go{en-q-F54-1-4}{(4.)}, \Go{en-F54-s1}{§ 1}, is equal to \(-1\).

Since the substitution \(R\) leaves two symbols \(\varkappa, \lambda\) unchanged, it transforms each of the two cycles of \(Q\) into itself. It therefore interchanges \(1\) with a quadratic residue, \(1,\penalty300  \gamma^2,\penalty300  \cdots \gamma^{p-3}\). But we can replace \(R\) by \(RQ^{\varkappa}\) and so make this other residue one of our choosing, say \(-1\). Only then is \(R\) completely determined. By relation \Go{en-q-F54-2-1}{(1.)} it replaces every residue \(\alpha\) by \(-\frac{1}{\alpha}\), and if it replaces a particular nonresidue \(\beta'\) by \(-\frac{\varrho}{\beta'}\), then it replaces every nonresidue \(\beta\) by \(-\frac{\varrho}{\beta}\), where \(\varrho\) is a particular residue.

The substitution \(S = RP\) contains the 3-cycle \((0,\penalty300  \infty,\penalty300  1)\). So \(S^3\) leaves three symbols unchanged and therefore, since no substitution of \(\mathfrak{H}\) moves fewer than \(p-1\) symbols, it leaves all of them unchanged. Thus every cycle of \(S\) has order 3 or 1. Since \(-1\) is a residue, among the numbers \(2,\penalty300  3,\penalty300  \cdots p-2\) there is a nonresidue \(\alpha-1\) followed by a residue \(\alpha\). Then \(S\) contains the cycle
\[\left(\alpha, \quad \frac{\alpha-1}{\alpha}, \quad -\frac{(\varrho-1)\alpha+1}{\alpha-1}\right).\]
The substitution \(S^{-1} = P^{-1}R\) sends \(\alpha\) to \(-\frac{\varrho}{\alpha-1}\). Hence \((\varrho-1)\alpha+1 \equiv \varrho\) and therefore \(\varrho \equiv 1\). So \(R\) replaces every index \(\xi\) by \(\eta \equiv -\frac{1}{\xi}\).

\Head{\SecMark{F54-s3}{§ 3. p = 4k+3}§ 3.}
\Head{\(p = 4k+3\).}
The same holds for \(p = 4k+3\), but with one exception, and that is just why the derivation is a little more involved. Since \(q = 2k+1\) is odd, \(\mathfrak{Q}\) contains no substitution of order 2. Every such \NFolio{F54}{356}substitution \(R\) therefore moves all the symbols. Thus the substitution \(R\) satisfying the condition\FA{q-F54-3-1}
\[R^{-1}QR = Q^n\tag{1.}\]
cannot transform each cycle of \(Q\) into itself, since the number \(q\) of symbols in a cycle is odd and at least one of those symbols would therefore not be moved by \(R\). So \(R\) interchanges the symbols of one cycle of \(Q\) with those of the other. If \(R\) replaces the residue \(1\) by the nonresidue \(-\varrho \equiv -\gamma^{2\lambda}\), then by relation \Go{en-q-F54-3-1}{(1.)} it replaces every residue \(\alpha\) by the nonresidue \(-\varrho\alpha^n \equiv \beta\).

Since \(n-1\), \(n+1\), and \(q\) have no common divisor greater than one, we can choose the numbers \(\mu\) and \(\nu\) so that \(\mu(n-1)+\nu(n+1) \equiv \lambda \pmod{q}\). If we then take \(\varkappa \equiv -\mu(n-1)\), we have \(\varkappa+\lambda \equiv \nu(n+1)\) and hence, since \(n^2 \equiv 1 \pmod{q}\),
\[\varkappa(n+1) \equiv 0, \qquad (\varkappa+\lambda)(n-1) \equiv 0 \pmod{q}.\]
So if \(R' = RQ^{\varkappa}\), then \(R'^2 = (R^{-1}Q^{\varkappa}R)Q^{\varkappa} = Q^{(n+1)\varkappa} = E\). We can therefore replace \(R\) by \(R'\). Then \(\varrho\) becomes \(\varrho' = \gamma^{2(\varkappa+\lambda)}\), which thus satisfies the congruence \(\varrho'^{n-1} \equiv 1\). We take \(R\) to be chosen from the outset so that \(\varrho^n \equiv \varrho\). From \(-\beta \equiv \varrho\alpha^n\) it then follows that \((-\beta)^n \equiv \varrho^n\alpha^{n^2} \equiv \varrho\alpha\), since \(\alpha^q \equiv 1\) and \(n^2 \equiv 1 \pmod{q}\). Thus \(R\) consists of \(\frac{1}{2}(p+1)\) 2-cycles of the form
\[R: \quad (0, \infty), \quad (\alpha, -\varrho\alpha^n), \quad (\beta, \varrho^{-1}(-\beta)^n),\]
where \(\alpha\) runs through the \(q\) residues and \(\beta\) through the \(q\) nonresidues. Now if \(Q'\) is the power of \(Q\) that multiplies every symbol by \(\varrho^{-1}\), that is, the substitution \(\eta \equiv \varrho^{-1}\xi\), then the substitution
\[S = RQ'P\]
contains the 3-cycle \((0,\penalty300  \infty,\penalty300  1)\) and consequently only cycles of order 3 or 1. I now distinguish the cases in which \(\varrho-1\) is a residue, a nonresidue, or zero.

If \(\varrho-1 = \sigma\) is a residue, then \(S\) contains the cycle
\[(\varrho, \quad -\sigma, \quad 1+\varrho^{-2}\sigma^n),\]
and since \(S^{-1}\) sends \(\varrho\) to \(-\varrho^2\sigma^n\), we have
\[(\varrho^2+\varrho^{-2})\sigma^n \equiv -1.\]

By considering the cycle
\[(\varrho^{-1}, \quad \varrho^{-1}\sigma, \quad 1-\varrho^{-1}\sigma^n),\]
which may also break up into 3 cycles of order 1, we find in the same way
\[2\sigma^n \equiv \varrho.\]
Eliminating \(\sigma^n\) and canceling the factor \(\varrho+1\), we find
\[\varrho^3-\varrho^2+\varrho+1 \equiv 0, \qquad 1+\varrho \equiv -\varrho^2\sigma.\]
\NFolio{F54}{357}Hence \(S\) contains the cycle
\[(-\varrho, \quad -\varrho\sigma, \quad 1+\varrho^{-1}\sigma^n),\]
so that
\[(\varrho^4+\varrho^{-1})\sigma^n \equiv -1, \qquad \varrho^5 \equiv -3.\]
Eliminating \(\varrho\) gives \(p = 7\), \(\varrho \equiv 2\), hence
\[R = (0, \infty)(1, -2)(2, -4)(4, -1), \tag{2.}\]
and since \(\varrho^{n-1} \equiv 1\), we have \(n \equiv 1 \pmod{q}\), so \(QR = RQ\).

The group \(\mathfrak{P}\) formed by the powers of the substitution
\[P = (\infty)(0, 1, 2, \cdots p-1)\]
generates, together with the two substitutions
\[\begin{gathered} Q = (0)(\infty)(1, \gamma^2, \cdots \gamma^{p-3})(-1, -\gamma^2, \cdots -\gamma^{p-3}) \\ R: \quad (0, \infty), \quad (\alpha, -\varrho\alpha^n), \quad (\beta, \varrho^{-1}(-\beta)^n),\end{gathered}\]
a group whose order is divisible by \(pq\). It contains two distinct groups \(\mathfrak{P}\) and \(R^{-1}\mathfrak{P} R\) of order \(p\), and thus at least \(p+1\) such groups. So \(\mathfrak{P},\penalty300  Q,\penalty300  R\) generate the group \(\mathfrak{H}\), if such a group exists.

Replacing every symbol \(\lambda\) by \(-\lambda\) throughout the representation we have found for \(\mathfrak{H}\) gives a group \(\mathfrak{H}'\) isomorphic to \(\mathfrak{H}\). But this sends \(P\) to
\[(\infty)(0, -1, -2, \cdots -p+1) = P^{-1},\]
so \(\mathfrak{P}\) is unchanged, as is \(Q\), whereas \(R\), if we replace the symbols \(-\alpha\) and \(-\beta\) by \(\beta\) and \(\alpha\), becomes
\[R': \quad (0, \infty), \quad (\beta, \varrho(-\beta)^n), \quad (\alpha, -\varrho^{-1}\alpha^n).\]
Thus this group \(\mathfrak{H}'\) differs from \(\mathfrak{H}\) only in that \(\varrho\) is replaced by \(\varrho^{-1}\). But if \(\varrho-1\) is a residue, then \(\varrho^{-1}-1 = -\varrho^{-1}(\varrho-1)\) is a nonresidue.

The case in which \(\varrho-1\) is a nonresidue follows from the one just treated by replacing \(\varrho\) by \(\varrho^{-1}\), and leads to a group \(\mathfrak{H}'\) isomorphic to \(\mathfrak{H}\).

Finally, let \(\varrho = 1\). We can take \(n\) to be a number between \(0\) and \(q\). If \(n\) is even, replace \(n\) by \(n-q\). Then \(n\) is an odd number between \(-q\) and \(+q\). Hence \(n^2 \equiv 1 \pmod{p-1}\) and
\[R = (0, \infty), \quad (\xi, -\xi^n),\]
since we no longer need to distinguish between residues and nonresidues. The substitution \(S = RP\) contains the cycle \((0,\penalty300  \infty,\penalty300  1)\) and so, if \(\xi\) differs from \(0\) and \(1\), contains the cycle
\[(\xi, \quad 1-\xi^n, \quad 1-(1-\xi^n)^n),\]
\NFolio{F54}{358}and since \(S^{-1}\) sends \(\xi\) to \((1-\xi)^n\), we have
\[(1-\xi)^n+(1-\xi^n)^n \equiv 1\]
for every value of \(\xi\) other than \(0\) and \(1\). Thus, apart from \(0\) and \(1\), the congruence \(\xi^n \equiv \xi\) is satisfied only by a value for which \(2(1-\xi)^n \equiv 1\), or, on raising to the \(n\)\textsuperscript{th} power, \(2^n(1-\xi) \equiv 1\). Since the congruence \(\xi^{n-1} \equiv 1\) thus has only two roots, the greatest common divisor of \(n-1\) and \(p-1\) is \(2\). So \(n-1\) is relatively prime to \(q\), and since \((n-1)(n+1)\) is divisible by \(q\), we have \(n \equiv -1 \pmod{q}\), and hence \(R\) is the substitution \(\eta \equiv -\frac{1}{\xi}\).

\Head{\SecMark{F54-s4}{§ 4}§ 4.}
Apart from the exceptional case, possible only for \(p = 7\), in which \(n = 1\), we always have \(n = -1\), and \(\mathfrak{H}\) contains a substitution \(R\) sending \(\xi\) to \(\eta \equiv -\frac{1}{\xi}\) and a substitution \(P\) sending \(\xi\) to \(\eta \equiv \xi+1\). But these two can be composed to give all the substitutions\FA{q-F54-4-1}
\[\eta \equiv \frac{\gamma+\delta\xi}{\alpha+\beta\xi}, \qquad \alpha\delta-\beta\gamma \equiv 1.\tag{1.}\]
Since these form a group of degree \(p+1\) and order \(\frac{1}{2}p(p^2-1)\), that group must coincide with \(\mathfrak{H}\).

There can be a group different from this one only for \(p = 7\), and then at most one; and there really is one:

In a \textsc{Galois} field of order \(p^m\) the substitutions \(\eta = \alpha\xi+\beta\) form a group of order \(p^m(p^m-1)\). More generally, if \(m = cd\), then, as \textsc{Mathieu} found, loc. cit., the substitutions\FA{q-F54-4-2}
\[\eta = \alpha\xi^{p^{cn}}+\beta \qquad (n = 0, 1, \cdots d-1)\tag{2.}\]
form a group \(\mathfrak{H}\) of degree \(p^m\) and order \(p^m(p^m-1)d\). It has an invariant subgroup of order \(p^m(p^m-1)\) and, inside that subgroup, an invariant subgroup of order \(p^m\). The latter is an elementary group, that is, a commutative group whose elements all have order \(p\). More generally, I call a group \emph{elementary} if it has no \emph{characteristic} subgroup, that is, if it is the direct product of several isomorphic simple groups.

Let \(p = 2\) and let \(2^m-1\) be a prime number, which I will now again denote by \(p\). Then \(m\) is a prime number that, by \textsc{Fermat}'s theorem, divides \(p-1\), and \(\mathfrak{H}\) is a group of degree \(p+1\) and order \(p(p+1)q\), where \(q = 1\) or \(m\).

If \(q = m = 3\), then \(2q = p-1\). The group \(\mathfrak{H}\) of order 168 contains a substitution \(Q\) of order 3, \(\eta = \xi^2\), which leaves \NFolio{F54}{359}two symbols, 0 and 1, unchanged, and a substitution \(R\) of order 2, \(\eta = \xi + 1\), that commutes with it.

We can also get this group \(\mathfrak{H}\) as a subgroup of the \emph{complete linear group} \(\mathfrak{L}\) of degree \(2^3\) and order \(2^3(2^3-1)(2^3-2)(2^3-2^2)\). The group \(\mathfrak{L}\) contains an invariant subgroup \(\mathfrak{M}\) of order 8. The substitutions of \(\mathfrak{L}\) that leave a given symbol unchanged form the simple group \(\mathfrak{G}\) of order 168, represented as a group of degree 7. If \(\mathfrak{P}'\) is a group of order \(pq = 7\ldotp 3\) contained in it, then \(\mathfrak{H} = \mathfrak{M}\mathfrak{P}'\) is the solvable group of order 168. Thus the transitive groups \(\mathfrak{G}\) and \(\mathfrak{H}\) of degree 8 and order 168 are both contained in \(\mathfrak{L}\).

The two isomorphic groups \(\mathfrak{H}\) and \(\mathfrak{H}'\) generate the alternating group of degree 8, since
\[\begin{aligned} R &= (0, \infty)(1, -2)(2, -4)(4, -1), &\qquad Q &= (1, 2, 4)(-1, -2, -4) \\ R' &= (0, \infty)(1, -4)(2, -1)(4, -2), &\qquad R'RQ &= (1, 4, 2),\end{aligned}\]
but they can be transformed into each other only by an outer automorphism of that group, not by an inner one.

I mention a few more consequences of Theorem II:

III. \emph{If \(p\) is a prime number \(> 3\), there is one and only one simple group of order \(\frac{1}{2}\, p(p^2-1)\).}

For such a group \(\mathfrak{H}\) contains \(p+1\) conjugate groups of order \(p\), and so can be represented as a transitive group of degree \(p+1\). It is therefore the group \Go{en-q-F54-4-1}{(1.)}, which is simple if \(p > 3\).

IV. \emph{If \(p\) is a prime number, there is at most one transitive group of degree \(p+1\) and order \(p(p^2-1)\).}

For such a group \(\mathfrak{G}\) contains a substitution
\[Q = (\infty)(0)(1, \gamma, \gamma^2, \cdots \gamma^{p-2}), \qquad \text{or} \qquad \eta \equiv \gamma\xi\]
of order \(p-1\) that commutes with \(\mathfrak{P}\) and is odd. The even substitutions of \(\mathfrak{G}\) therefore form a group \(\mathfrak{H}\) of degree \(p+1\) and order \(\frac{1}{2}\, p(p^2-1)\). It contains the substitutions denoted by \(R\) and \(P\), \(\eta \equiv -\frac{1}{\xi}\) and \(\eta \equiv \xi + 1\). The substitutions \(P\), \(Q\), \(R\) generate the group of linear substitutions\FA{q-F54-4-3}
\[\eta \equiv \frac{\gamma + \delta\xi}{\alpha + \beta\xi}\tag{3.}\]
of order \(p(p^2-1)\).

If \(p = 7\), then \(\mathfrak{H}\) cannot be the solvable group of order 168. For if
\[Q = (1, -4, 2, -1, 4, -2), \qquad R = (0, \infty)(1, -2)(2, -4)(4, -1),\]
\NFolio{F54}{360}then
\[RQ = (0, \infty)(-1, -2, -4), \qquad (RQ)^3 = (0, \infty),\]
and consequently \(\mathfrak{H}\) and \(Q\) generate the symmetric group of degree 8.

\Head{\SecMark{F54-s5}{§ 5}§ 5.}
Theorem I, stated by \textsc{Sylow}, follows easily from Theorem II. The order of a transitive group \(\mathfrak{H}\) of degree \(p\) is \(h = pq(np+1)\), where \(q\) is a divisor of \(p-1 = qr\) and \(n \equiv -1 \pmod{r}\). So if \(n = 1\), then \(r = 1\) or 2 and \(q = p-1\) or \(\frac{1}{2}(p-1)\). In the first case \(\mathfrak{H}\) is composite, because the permutations of order \(p-1\) are odd. In both cases \(\mathfrak{H}\) contains a simple group \(\mathfrak{H}'\) of degree \(p\) and order \(pq'(p+1)\), where \(q'\) is a divisor of \(q\) but is not equal to \(p-1\). As we have just seen, no values of \(q'\) other than \(p-1\) or \(\frac{1}{2}(p-1)\) are admissible. Hence \(q' = \frac{1}{2}(p-1)\), and consequently \(\mathfrak{H}'\) is the group \Go{en-q-F54-4-1}{(1.)}, \Go{en-F54-s4}{§ 4}. But by \textsc{Galois} this group can be represented as a group of degree \(p\) only if \(p = 5, 7\) or 11.

If \(2q = p-1\), then a group \(\mathfrak{H}\) of order \(h = pq(p+1)\) and degree \(p+1\) contains a substitution \(P\) of order \(p\) whose powers form a group \(\mathfrak{P}\), a substitution \(Q\) of order \(q\) that commutes with \(\mathfrak{P}\), and a substitution \(R\) satisfying the conditions
\[R^{-1}QR = Q^{-1}, \qquad R^2 = E, \qquad (RP)^3 = E.\]
Now if \(\mathfrak{H}\) can also be represented as a transitive group of permutations of the \(p\) symbols
\[0, 1, \cdots \; p-1 \pmod{p},\tag{1.}\]
let
\[P = (0, 1, \cdots p-1), \qquad Q = (0)(1, \gamma^2, \cdots \gamma^{p-3})(\gamma, \gamma^3, \cdots \gamma^{p-2}). \tag{2.}\]

If \(p = 4k+3\), so that \(q\) is odd, \(R\) cannot transform the two cycles of \(Q\) into each other. Otherwise \(R\) would consist of \(q\) 2-cycles and would thus be odd. So \(R\) transforms each of the two cycles of \(Q\) into itself, and thus consists of cycles of the form
\[R: \quad (0), \quad \left(\alpha, \frac{\varrho}{\alpha}\right), \quad \left(\beta, \frac{\sigma}{\beta}\right), \tag{3.}\]
where \(\alpha\) runs through the \(q\) residues and \(\beta\) through the \(q\) nonresidues, and where \(\varrho\) and \(\sigma\) are two particular residues. The substitution \(S = RP\) of order 3 contains the cycle \((0,\penalty300  1,\penalty300  \varrho+1)\), while \(S^{-1}\) sends 0 to \(-\sigma\). Hence
\[\varrho + \sigma + 1 \equiv 0. \tag{4.}\]
\NFolio{F54}{361}But we cannot have \(\varrho \equiv \sigma \equiv -\frac{1}{2}\). Otherwise \(S\) would contain the cycle \((\frac{1}{4},\penalty300  -1,\penalty300  \frac{3}{2})\) and send \(\frac{3}{2}\) to \(\frac{2}{3} \equiv \frac{1}{4}\), whereas \(p = 4k+3\).

If \(q = p-1\), then the group \(\mathfrak{H}\) of order \(h = pq(p+1)\) contains an invariant subgroup \(\mathfrak{H}'\) of order \(\frac{1}{2}h\), but no other. The elements of \(\mathfrak{H}\) that commute with \(\mathfrak{P}\) form a group \(\mathfrak{P}'\) of order \(pq\). Since this group contains no invariant subgroup of \(\mathfrak{H}\), we can represent \(\mathfrak{H}\) as a transitive group of degree \(p+1\), and so \(\mathfrak{H}\) is the group \Go{en-q-F54-4-3}{(3.)}, \Go{en-F54-s4}{§ 4}. If \(Q'\) and \(R\) are the substitutions \(\eta \equiv \gamma\xi\) and \(\eta \equiv -\frac{1}{\xi}\) of degree \(p+1\), then \(R^{-1}Q'R = Q'^{-1}\).

Now it is easy to prove that for \(p = 7\) or 11, \(\mathfrak{H}\) cannot be represented as a group of degree \(p\). For otherwise the representation on \(p\) symbols has
\[Q' = (0)(1, \gamma, \gamma^2, \cdots \gamma^{p-2}),\]
and consequently
\[R = (0), \quad \left(\xi, \; \frac{\varrho}{\xi}\right),\]
whereas we have just shown that the factor \(\varrho\) cannot be the same for residues and nonresidues.

\Head{\SecMark{F54-s6}{§ 6}§ 6.}
For completeness I will also derive the theorem of \textsc{Galois} just used, along the lines taken here. If \(p = 4k+3\), let \(P\), \(Q\), \(R\), and \(S = RP\) denote the same substitutions on \(p\) symbols as in the preceding section. The group \(\mathfrak{H}\) of order \(\frac{1}{2}p(p^2-1)\) and degree \(p\) is generated by \(\mathfrak{P}\), \(Q\), \(R\). Replacing \(\xi\) by \(-\xi\) throughout gives an isomorphic group; \(\mathfrak{P}\) and \(Q\) are unchanged, while in \(R\) the two quantities \(\varrho\) and \(\sigma\) interchange. Since \(\sigma\) differs from \(\varrho\), we can restrict ourselves to the case in which \(\sigma - \varrho\) is a residue. Since
\[\varrho + \sigma + 1 \equiv 0,\]
\(S = RP\) contains the 3-cycle
\[\left(\frac{\varrho}{\sigma}, \quad -\varrho, \quad \frac{\varrho - \sigma}{\varrho}\right)\]
and sends the last symbol to
\[\frac{\varrho\sigma}{\varrho - \sigma} + 1 \equiv \frac{\varrho}{\sigma}.\]
Hence
\[(\sigma - \varrho)^2 \equiv \varrho\sigma^2.\]

1. If 2 is a residue, then \(S\) contains the cycle
\[(-2\sigma, \quad \frac{1}{2}, \quad \varrho - \sigma)\]
\NFolio{F54}{362}and sends \(\varrho - \sigma\) to
\[\frac{\sigma}{\varrho - \sigma} + 1 \equiv -2\sigma \equiv \varrho - \sigma + 1.\]
Hence
\[\begin{aligned} (\sigma - \varrho)^2 &\equiv \sigma, &\qquad \varrho\sigma &\equiv 1, \\ 4\varrho^2 + 5\varrho + 2 &\equiv 0, &\qquad \varrho^2 + \varrho + 1 &\equiv 0, \end{aligned}\]
and therefore \(\varrho \equiv 2\), \(\sigma \equiv -3\), \(p = 7\).

2. If 2 is a nonresidue, then \(S\) contains the cycle
\[(-2\varrho, \quad \frac{1}{2}, \quad \sigma - \varrho)\]
and sends \(\sigma - \varrho\) to
\[\frac{\varrho}{\sigma - \varrho} + 1 \equiv -2\varrho \equiv \sigma - \varrho + 1.\]
Hence
\[(\sigma - \varrho)^2 \equiv \varrho, \qquad \sigma^2 \equiv 1,\]
and therefore \(\sigma \equiv 1\), \(\varrho \equiv -2\), \(p = 11\).

If \(p = 4k+1\), we cannot have
\[R = (0), \quad \left(\alpha, \frac{\varrho}{\alpha}\right), \quad \left(\beta, \frac{\sigma}{\beta}\right):\]
\(S\) contains the cycle \((0,\penalty300  1,\penalty300  \varrho+1)\), while \(S^{-1}\) sends 0 to \(-\varrho\), so \(\varrho \equiv -\frac{1}{2}\). Thus 2 is a residue, and consequently \(p \equiv 1 \pmod{8}\). Let \(\beta\) be a nonresidue.

If \(\beta - 1\) is also a nonresidue, then \(\beta\) occurs in the cycle
\[\left(\frac{\sigma}{\beta - 1}, \quad \beta, \quad \frac{\sigma + \beta}{\beta}\right).\]
If \(\sigma + \beta\) is a residue, so that we do not have \(\sigma \equiv -1\), then
\[\frac{\sigma\beta}{\sigma + \beta} + 1 \equiv \frac{\sigma}{\beta - 1},\]
and hence, after canceling \(\sigma + 1\),\FA{q-F54-6-1}
\[(\beta - 1)\beta \equiv \sigma. \tag{1.}\]
But if \(\sigma + \beta\) is a nonresidue, then
\[\frac{\varrho\beta}{\sigma + \beta} + 1 \equiv \frac{\sigma}{\beta - 1},\]
so\FA{q-F54-6-2}
\[(\beta - 1)\beta \equiv 2\sigma(\sigma + 1). \tag{2.}\]

If, on the other hand, \(\beta - 1\) is a residue, we get two other quadratic congruences for \(\beta\). Since these 4 congruences have at most 8 solutions, there are at most 8 nonresidues, and since \(p \equiv 1 \pmod{8}\), we have \(p = 17\) and each of these congruences has 2 solutions. \NFolio{F54}{363}A shorter way to reach this conclusion is to use the theorem that in the sequence \(1,\penalty300  2,\penalty300  \cdots p-1\) there are always \(\frac{1}{4}(p-1)\) pairs of consecutive nonresidues.

For \(p = 17\) the product of two consecutive nonresidues \((\beta-1)\beta = (-\beta)(-\beta+1)\) can only be \(5 \cdot 6 \equiv -4\) or \(6 \cdot 7 \equiv 8\). Thus by \Go{en-q-F54-6-1}{(1.)} and \Go{en-q-F54-6-2}{(2.)} we have \(\sigma \equiv -4\) or \(8\) and, correspondingly, \(2\sigma(\sigma+1) \equiv 8\) or \(-4\), which is not so.

So if \(p = 4k+1\), then \(R\) interchanges the two cycles of \(Q\) and therefore consists of cycles of the form
\[R = (0) \left(\xi, \frac{\nu}{\xi}\right),\]
where \(\nu\) is a particular nonresidue. Since \(S = RP\) contains the cycle \((0,\penalty300  1,\penalty300  \nu+1)\) and \(S^{-1}\) sends \(0\) to \(-\nu\), we have \(\nu+1 \equiv \frac{1}{2}\). If \(\lambda\) is none of \(0,\penalty300  1,\penalty300  \nu+1\), then \(S\) contains the cycle
\[\left(\lambda, \quad \frac{\nu+\lambda}{\lambda}, \quad \frac{(\nu+1)\lambda+\nu}{\nu+\lambda}\right),\]
and since \(S^{-1}\) sends \(\lambda\) to \(\frac{\nu}{\lambda-1}\), we have
\[\frac{(\nu+1)\lambda+\nu}{\nu+\lambda} \equiv \frac{\nu}{\lambda-1}, \qquad \lambda \equiv \frac{\nu+\lambda}{\lambda}.\]
Hence \(S\) leaves the symbol \(\lambda\) unchanged and so consists of a single cycle \((0,\penalty300  1,\penalty300  \nu+1)\). Consequently \(\mathfrak{H}\) is the alternating group of degree \(p\), and therefore \(p = 5\).

\Head{\SecMark{F54-s7}{§ 7. p = 4k+1}§ 7. \(p = 4k+1\)}
The way in which relation \Go{en-q-F54-7-1}{(1.)} was found in \Go{en-F54-s2}{§ 2} can be used to derive a more general theorem:

V. \emph{If \(p\) is a prime number of the form \(4k+1\) and \(q\) is not divisible by \(p\), then a group of order \(pq(p+1)\) can contain \(p+1\) subgroups of order \(p\) only if \(q\) is divisible by \(\frac{1}{2}(p-1)\).}

The order \(h = pq(p+1)\) of the group \(\mathfrak{H}\) contains \(p\) only to the first power. Thus any two of the \(p+1\) groups \(\mathfrak{P}\) of order \(p\) contained in \(\mathfrak{H}\) are conjugate, and the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{P}\) form a group \(\mathfrak{P}'\) of order \(pq\). The order \(d\) of the greatest common divisor \(\mathfrak{D}\) of the \(p+1\) groups \(\mathfrak{P}'\) is not divisible by \(p\), because each of them contains one and only one group \(\mathfrak{P}\). Hence \(d\) is a divisor of \(q = q'd\).

If \(d = 1\), then \(\mathfrak{H}\) can be represented as a (2-fold) transitive group of permutations of the \(p+1\) symbols \Go{en-q-F54-1-1}{(1.)}, \Go{en-F54-s1}{§ 1}, so that \(\mathfrak{P}\) consists of the powers of the substitution \(\eta \equiv \xi+1\).

\NFolio{F54}{364}All the substitutions that commute with \(\mathfrak{P}\) form a group of order \(p(p-1)\), and those among them that do not move \(0\) are the \(p-1\) powers of the substitution \(\eta \equiv \gamma\xi\). Thus \(q\) is a divisor of \(p-1 = qr\), and the substitutions of \(\mathfrak{P}'\) that do not move \(0\) form a cyclic group \(\mathfrak{Q}\) of order \(q\), consisting of the powers of the substitution
\[Q = (\infty)(0)(1, \gamma, \gamma^2, \cdots \gamma^{p-2})^r,\]
which contains \(r\) cycles of \(q\) symbols each. The group \(\mathfrak{Q}\) is formed by all the substitutions of \(\mathfrak{H}\) that leave \(0\) and \(\infty\) unchanged. No substitution of \(\mathfrak{H}\) other than \(E\) leaves more than two symbols unchanged.

If \(q\) is even, then \(\mathfrak{H}\) contains one and only one substitution of order 2 that leaves \(0\) and \(\infty\) unchanged, namely \(S = Q^{\frac{1}{2}q}\), and likewise one and only one substitution conjugate to \(S\) that leaves any two given symbols unchanged. In all, then, there are \(\frac{1}{2}p(p+1)\) distinct substitutions of order 2 conjugate to \(S\). Each contains \(\frac{1}{2}(p-1)\) 2-cycles, and together they contain \(\frac{1}{4}p(p+1)(p-1)\).

If \(R\) and \(R'\) are two substitutions of the doubly transitive group \(\mathfrak{H}\) that contain the cycle \((0, \infty)\), then \(R'R^{-1}\) leaves the symbols \(0\) and \(\infty\) unchanged and is therefore contained in \(\mathfrak{Q}\). Conversely, the cycle \((0, \infty)\) occurs in \(R' = RQ^{\varkappa}\). Thus every 2-cycle occurs in \(q\) substitutions of \(\mathfrak{H}\), so all the substitutions of \(\mathfrak{H}\) together contain \(\frac{1}{2}p(p+1)q\) 2-cycles. This number is therefore \(\geq \frac{1}{4}p(p+1)(p-1)\), and hence \(q \geq \frac{1}{2}(p-1)\). Since it is a divisor of \(p-1\), we therefore have \(q = p-1\) or \(\frac{1}{2}(p-1)\).

If we now assume that \(p = 4k+1\), then \(q\) must always be even. For any substitution \(R\) of order 2 contained in \(\mathfrak{H}\) leaves either no symbol or two symbols unchanged. In the first case \(R\) consists of \(\frac{1}{2}(p+1) = 2k+1\) cycles and is therefore odd, so \(\mathfrak{H}\) contains an invariant subgroup \(\mathfrak{H}'\) of order \(\frac{1}{2}h\). This order is divisible by \(p(p+1)\), since \(\mathfrak{H}'\) contains all \(p+1\) conjugate groups \(\mathfrak{P}\), and so \(q\) is divisible by 2. In the other case the doubly transitive group \(\mathfrak{H}\) also contains a substitution of order 2 that leaves \(0\) and \(\infty\) unchanged. It is a power of the substitution \(Q\), so the order \(q\) of that substitution is even.

If the order of the greatest common divisor \(\mathfrak{D}\) of the \(p+1\) groups conjugate to \(\mathfrak{P}'\) is \(d > 1\), then the group \(\frac{\mathfrak{H}}{\mathfrak{D}}\) of order \(pq'(p+1)\) can be represented as a transitive group of permutations of \(p+1\) symbols, and so contains \(p+1\) groups of order \(p\). Hence \(q' = p-1\) or \(\frac{1}{2}(p-1)\), and consequently \(q = q'd\) is a multiple of \(\frac{1}{2}(p-1)\). If \(q = \frac{1}{2}(p-1)\), then we always have \(d = 1\):

\NFolio{F54}{365}VI. \emph{If \(p\) is a prime number of the form \(4k+1\), there is one and only one group of order \(\frac{1}{2}p(p^2-1)\) that contains more than one subgroup of order \(p\).}

If \(q = p-1\) and \(d = 1\), then \(\mathfrak{H}\) is the group \Go{en-q-F54-4-3}{(3.)}, \Go{en-F54-s4}{§ 4}. But if \(d = 2\), then \(\mathfrak{H}\) can decompose into the direct product of the group \(\mathfrak{D}\) and the group \Go{en-q-F54-4-1}{(1.)}, \Go{en-F54-s4}{§ 4}; or \(\mathfrak{H}\) can consist of the substitutions\FA{q-F54-7-1}
\[\xi' \equiv \alpha\xi+\beta\eta, \qquad \eta' \equiv \gamma\xi+\delta\eta, \qquad \alpha\delta-\beta\gamma \equiv 1.\tag{1.}\]
This probably exhausts the possibilities.

Theorem V has the following consequence:

VII. \emph{If \(p\) is a prime number of the form \(4k+1\), and if \(q < p-1\) but is not equal to \(\frac{1}{2}(p-1)\), then a group of order \(pq(p+1)\) always has an invariant subgroup of order \(p\).}

The same holds if \(q\) is divisible by neither \(p\) nor \(\frac{1}{2}(p-1)\) and if \(1\) and \(p+1\) are the only divisors of the form \(np+1\) of \(q(p+1)\).

\Head{\SecMark{F54-s8}{§ 8. p = 4k+3}§ 8. \(p = 4k+3\).}
In closing I give some results I have found for the case \(p = 4k+3\) concerning transitive groups \(\mathfrak{H}\) of degree \(p+1\) and order \((p+1)pq\) that contain \(p+1\) groups \(\mathfrak{P}\) of order \(p\). If \(q\) is even, then by the preceding section \(q = p-1\) and \(\mathfrak{H}\) is the group \Go{en-q-F54-4-3}{(3.)}, \Go{en-F54-s4}{§ 4}. So let \(q\) be odd.

As \textsc{Miller}, \emph{On Several Classes of Simple Groups}, Proc. of the London Math. Soc. vol. 31, has shown, the \(p+1\) groups \(\mathfrak{P}\) generate a simple group \(\mathfrak{H}'\) of order \((p+1)pq'\), where \(q'\) is a divisor of \(q\), and \(\mathfrak{H}\) is composed of the cyclic group \(\frac{\mathfrak{H}}{\mathfrak{H}'}\) of order \(\frac{q}{q'}\) and the group \(\mathfrak{H}'\). An exception can occur, however, if \(p\) is of the form \(2^m-1\). Then \(\mathfrak{H}\) can have a characteristic subgroup \(\mathfrak{R}\) of order \(p+1 = 2^m\) that is an elementary group. This follows from C. \textsc{Jordan}'s theorem:

\emph{Every invariant subgroup of a primitive group is transitive, except for the principal group.}

For let \(\mathfrak{R}\) be an invariant subgroup of \(\mathfrak{H}'\) other than the principal group. If its order \(r\) is divisible by \(p\), then \(\mathfrak{R}\) contains the \(p+1\) conjugate groups \(\mathfrak{P}\) and the group \(\mathfrak{H}'\) they generate, so \(\mathfrak{R} = \mathfrak{H}'\). Let \(r\) not be divisible by \(p\). Since \(\mathfrak{H}'\) is doubly transitive, \(\mathfrak{R}\) is transitive, and so \(r\) is divisible by \(p+1\). Let the substitutions of \(\mathfrak{H}'\) and of \(\mathfrak{R}\) that leave a given \NFolio{F54}{366}symbol unchanged form the groups \(\mathfrak{K}\) and \(\mathfrak{S}\), respectively. Then \(\mathfrak{S}\) is an invariant subgroup of \(\mathfrak{K}\). The group \(\mathfrak{K}\) is transitive and, since its degree \(p\) is a prime number, primitive. Thus \(\mathfrak{S}\) is the principal group; otherwise this group would be transitive and its order divisible by \(p\). Hence \(r = p+1\). Since \(p+1\) is relatively prime to \(pq\), \(\mathfrak{R}\) is a characteristic subgroup of \(\mathfrak{H}'\) and consequently of \(\mathfrak{H}\) as well.

A substitution \(P\) of order \(p\) in \(\mathfrak{H}\) consists of a cycle on \(p\) symbols and therefore commutes only with its powers. So if \(R\) is a substitution of order 2 in \(\mathfrak{R}\), the \(p\) substitutions
\[P^{-\lambda}RP^{\lambda} \qquad (\lambda = 0, 1 \cdots p-1)\]
are all distinct and, since \(P\) commutes with \(\mathfrak{R}\), all belong to \(\mathfrak{R}\). Consequently all elements of \(\mathfrak{R}\) other than \(E\) have order 2. If \(R\) and \(S\) are two of them, then \(RS\) also has order 2, and hence \(RS = SR\). This exceptional case always occurs if \(\mathfrak{H}\) has an invariant subgroup \(\mathfrak{R}\) of order \(p+1\), as it does, for example, in the two groups \Go{en-q-F54-4-2}{(2.)}, \Go{en-F54-s4}{§ 4}, of orders \((p+1)p\) and \((p+1)pm\).

Let \(P,\penalty300  Q,\penalty300  R\) now denote the same substitutions as in the preceding section. Then
\[R^{-1}QR = Q^{n}, \qquad n^2 \equiv 1 \pmod{q}.\]
So if \(s\) is the greatest common divisor of \(n+1\) and \(q\), and \(t\) that of \(n-1\) and \(q\), then \(q = st\) and \(s\) is relatively prime to \(t\). If we then set
\[Q^t = S, \qquad Q^s = T,\]
\(S\) and \(T\) have orders \(s\) and \(t\), and
\[R^{-1}SR = S^{-1}, \qquad R^{-1}TR = T.\]
And \(R^{-1}Q^{\lambda}R = Q^{-\lambda}\) holds if and only if \(\lambda\) is divisible by \(t\), and \(R^{-1}Q^{\varkappa}R = Q^{\varkappa}\) if and only if \(\varkappa\) is divisible by \(s\).

There are \(s\) substitutions of order 2 in \(\mathfrak{H}\) that contain the cycle \((0, \infty)\): \(R' = RQ^{\lambda}\) when \(\lambda = t\sigma\) is divisible by \(t\), or \(R' = RS^{\sigma}\). In the doubly transitive group \(\mathfrak{H}\), therefore, the substitutions of order 2 together contain \(\frac{1}{2}(p+1)ps\) cycles, and each contains \(\frac{1}{2}(p+1)\) cycles. So there are \(ps\) such substitutions in \(\mathfrak{H}\). Since \(S^{-\sigma}RS^{\sigma} = RS^{2\sigma} = RS^{2\sigma+s}\), and since \(\mathfrak{H}\) is doubly transitive, any two of these \(ps\) substitutions are conjugate. Hence the substitutions of \(\mathfrak{H}\) that commute with \(R\) form a group \(\mathfrak{R}'\) of order
\[\frac{h}{ps} = (p+1)t.\]

\NFolio{F54}{367}The simple group denoted above by \(\mathfrak{H}'\) must contain all those \(ps\) substitutions, so the factor \(s\) of \(q' = st'\) has the same value for \(\mathfrak{H}'\) as for \(\mathfrak{H}\).

A substitution of order \(p\) commutes only with its powers, and likewise a substitution \(Q^{\varkappa}\), except when \(\varkappa\) is divisible by \(s\). Then it also commutes with \(R\). The cycle \((0, \infty)\) occurs in \(q\) substitutions \(R' = RQ^{\varkappa}\). Of these, \(s\) have order 2. Any one of the remaining \(q-s = s(t-1)\) has order \(2t'\), where \(t'\) is a divisor of \(t\), since \(R'^2 = Q^{(n+1)\varkappa}\) is a power of \(T\). The doubly transitive group \(\mathfrak{H}\) contains \(\frac{1}{2}(p+1)p(q-s)\) distinct substitutions of this kind. They leave no symbol unchanged and, since their \(t'\)\textsuperscript{th} power moves all the symbols, contain one cycle of order 2 and \(\frac{p-1}{2t'}\) cycles of order \(2t'\).

Besides these, there are in \(\mathfrak{H}\) \((p^2-1)\) substitutions of order \(p\) that leave exactly one symbol unchanged, and \(\frac{1}{2}(p+1)p(q-1)\) substitutions that leave exactly two symbols unchanged and whose orders divide \(q\). The remaining
\[(p+1)pq - \frac{1}{2}(p+1)p(q-s) - \frac{1}{2}(p+1)p(q-1) - p^2 + 1 = (p+1)(p\frac{s-1}{2} + 1)\]
substitutions, except for \(E\), move every symbol and, since their powers also move every symbol, must be regular. Their orders therefore divide \(p+1\).

So if \(s = 1\), and hence \(n \equiv 1 \pmod{q}\), then \(\mathfrak{H}\) contains at most \(p+1\) such substitutions. These include the \(ps = p\) substitutions of order 2, so the only other one is \(E\). Consequently \(\mathfrak{R}'\) too can contain no more than \(p+1\) elements satisfying the equation \(X^{p+1} = E\), but no fewer either. For the order \((p+1)t\) of \(\mathfrak{R}'\) is divisible by \(p+1\), so the number of such elements in \(\mathfrak{R}'\) must be a multiple of \(p+1\). Thus if \(R\) is an element of order 2 in \(\mathfrak{H}\), all such elements belong to \(\mathfrak{R}'\) and hence commute with \(R\). Therefore any two elements of order 2 in \(\mathfrak{H}\) commute, and so they form an elementary group \(\mathfrak{R}\) of order \(p+1 = 2^m\) that is a characteristic subgroup of \(\mathfrak{H}\). This brings us back to the exceptional case we have already discussed. If it does not occur, then \(s > 1\).

Every substitution of \(\mathfrak{R}'\) commutes with the substitution \(R\), which contains the cycle \((0, \infty)\). Thus every element of \(\mathfrak{R}'\) that leaves \(\infty\) unchanged must also leave 0 unchanged, so it is a power of \(Q\) and, since it commutes with \(R\), a power of \(T\). The group \(\mathfrak{R}'\) of order \((p+1)t\) and degree \(p+1\) contains \(t\) substitutions that leave \(\infty\) unchanged, so it is transitive. The \(t\) substitutions \NFolio{F54}{368}\(T^{\tau}\) that leave 0 and \(\infty\) unchanged and the \(t\) substitutions \(RT^{\tau}\) that interchange 0 and \(\infty\) form a group \(\mathfrak{T}\) of order \(2t\). Let \((\alpha, \beta)\) be any one of the \(\frac{1}{2}(p+1)\) 2-cycles of \(R\). Then if \(U\) is a substitution of \(\mathfrak{R}'\) that sends \(\infty\) to \(\alpha\), it must, since it commutes with \(R\), send 0 to \(\beta\). So if \(U^{-1}TU = T'\), the group \(U^{-1}\mathfrak{T} U\) consists of all the elements \(T'^{\tau}\) and \(RT'^{\tau}\) of \(\mathfrak{R}'\) that leave \(\alpha\) and \(\beta\) unchanged or interchange them. The two groups \(\mathfrak{T}\) and \(U^{-1}\mathfrak{T} U\) have only the group \(E+R = \mathfrak{F}\) in common.

The group \(\frac{\mathfrak{R}'}{\mathfrak{F}}\) has order \(\frac{1}{2}(p+1)t\) and contains \(\frac{1}{2}(p+1)\) distinct conjugate groups \(\frac{\mathfrak{T}}{\mathfrak{F}}\) of order \(t\), any two of which are relatively prime. Consequently \(\frac{\mathfrak{R}'}{\mathfrak{F}}\) contains one and only one subgroup \(\frac{\mathfrak{R}}{\mathfrak{F}}\) of order \(\frac{1}{2}(p+1)\), as I showed in my paper \emph{\Go{en-F52}{Über auflösbare Gruppen IV}.}, \Go{en-F52-s4}{§ 4}, Sitzungsberichte 1901. Furthermore, if the prime factorization is
\[\frac{1}{2}(p+1) = a^{\alpha} b^{\beta} c^{\gamma} \cdots,\]
then \(t\) is a common divisor of \(a^{\alpha}-1\), \(b^{\beta}-1\), \(c^{\gamma}-1\), \(\cdots\). If, for example, \(p \equiv 3 \pmod{8}\), then we must have \(t = 1\), so \(n \equiv -1 \pmod{q}\).

Thus there are exactly \(p+1\) elements in \(\mathfrak{H}\) that commute with \(R\) and satisfy the equation \(X^{p+1} = E\), and they form a group \(\mathfrak{R}\) of order \(p+1\). Since each of its substitutions except \(E\) moves all the symbols, \(\mathfrak{R}\) is transitive and so contains one and only one substitution that replaces the symbol \(\alpha\) by \(\beta\). We have assumed that \(\mathfrak{R}\) is not an invariant subgroup of \(\mathfrak{H}\) \((s > 1)\). Then the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{R}\) form the group \(\mathfrak{G} = \mathfrak{R}'\) of order \(g = (p+1)t\).

For if \(g\) is divisible by \(p\), then \(\mathfrak{G}\) contains the \(p+1\) groups \(\mathfrak{P}\), since the order of \(\mathfrak{P}'\) is not divisible by \(p+1\). If they generate the group \(\mathfrak{H}'\) of order \(h' = (p+1)pq'\), then \(\mathfrak{R}\) is an invariant subgroup of \(\mathfrak{H}'\) and hence, since \(p+1\) is relatively prime to \(pq'\) and \(\mathfrak{H}'\) is an invariant subgroup of \(\mathfrak{H}\), also an invariant subgroup of \(\mathfrak{H}\).

But if \(g = (p+1)q'\) and \(q' > t\), then \(\mathfrak{G}\) contains a substitution \(S'\) whose order \(s'\) divides \(s\) and that leaves two symbols \(\alpha, \beta\) unchanged. The group \(\mathfrak{R}\) contains one and only one substitution \(R'\) that sends \(\alpha\) to \(\beta\). Thus \(S'^{-1}R'S' = R'\), so \(R'\) interchanges the symbols \(\alpha\) and \(\beta\) and therefore contains the 2-cycle \((\alpha, \beta)\). But such a substitution of \(\mathfrak{H}\) has order \(2t'\), \NFolio{F54}{369}where \(t'\) is a divisor of \(t\). Since \(R'\) is an element of the group \(\mathfrak{R}\), whose order \(p+1\) is relatively prime to \(t\), the order of \(R'\) can only be 2. But an element \(R'\) of order 2 does not commute with an element \(S'\) of order \(s'\) in \(\mathfrak{H}\), since the elements of \(\mathfrak{H}\) that commute with \(R'\) form a group of order \((p+1)t\).

Thus if \(s > 1\), there are in \(\mathfrak{H}\) \(ps\) distinct groups of order \(p+1\) conjugate to \(\mathfrak{R}\) and, since each group \(\mathfrak{R}'\) contains only one group \(\mathfrak{R}\), also \(ps\) distinct groups of order \((p+1)t\) conjugate to \(\mathfrak{R}'\), each consisting of the elements of \(\mathfrak{H}\) that commute with one of the \(ps\) elements \(R\) of order 2.

\UnitStart{F55}{1}{1902b. Primitive Groups of Class n–1}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1902, pp.~455–459}
\NFolio{F55}{455}\ChapTitle{On Primitive Groups of Degree \(n\) and Class \(n-1\)}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
In \Go{en-F52-s4}{§ 4} of my paper \emph{\Go{en-F52}{Über auflösbare Gruppen IV}}, Sitzungsberichte 1901, I proved the following theorem:

I. \emph{If the group \(\mathfrak{G}\) of order \(g\) is contained in the group \(\mathfrak{H}\) of order \(gn\), and if any two elements of \(\mathfrak{G}\) other than the principal element that are conjugate in \(\mathfrak{H}\) can be transformed into each other only by elements of \(\mathfrak{G}\), then \(\mathfrak{H}\) contains one and only one subgroup of order \(n\), formed by all the elements of \(\mathfrak{H}\) whose orders divide \(n\). If \(d\) is a divisor of \(n\) that is relatively prime to its complementary divisor, then \(d \equiv 1 \pmod{g}\).}

Or, to put it another way:

II. \emph{If a \emph{transitive} group of degree \(n\) contains no substitution that leaves two symbols unchanged except the identity, then the \(n-1\) substitutions that move every symbol, together with the identity substitution, form a characteristic subgroup.}

Finding the \emph{intransitive} groups that satisfy the same condition can be reduced entirely to finding the transitive ones:

III. \emph{If a group \(\mathfrak{H}\) contains no substitution that leaves two symbols unchanged except the identity, then the \(n-1\) substitutions that move every symbol, together with the identity substitution, form a characteristic subgroup of order \(n\). If \(gn\) is the order of the group \(\mathfrak{H}\), then it contains \(n\) conjugate groups \(\mathfrak{G}\) of order \(g\). Such a group \(\mathfrak{G}\) contains all the substitutions of \(\mathfrak{H}\) that leave a particular one of \(n\) conjugate symbols unchanged. Each of the other symbols, however, is conjugate to \(gn\) other symbols and is moved by every substitution of \(\mathfrak{H}\) other than the identity.}

\emph{If \(n > 1\), the transitive components of \(\mathfrak{H}\) are all isomorphic to \(\mathfrak{H}\), and so have order \(gn\). One of them is of degree \(n\) and class \(n-1\). Each of the others, however, is a regular group of degree \(gn\).}

\NFolio{F55}{456}I always use the word \emph{isomorphic} in the strict sense (simply isomorphic; cf. also Math. Ann. vol. 41, p. 22, where, following \textsc{Klein}, the word \emph{homomorphic} is proposed for the broader notion).

Let \(h\) be the order and \(m\) the degree of such an intransitive group \(\mathfrak{H}\). I call symbols that can be transformed into each other by the substitutions of \(\mathfrak{H}\) \emph{conjugate} symbols (conjugate in \(\mathfrak{H}\)). Then the \(m\) symbols fall into several systems of conjugate symbols: \(n\) conjugate symbols \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\), \(n'\) conjugate symbols \(\alpha',\penalty300  \beta',\penalty300  \gamma',\penalty300  \cdots\), so that \(m = n + n' + n'' + \cdots\). If the substitutions of \(\mathfrak{H}\) that leave \(\alpha\) unchanged form the group \(\mathfrak{G}_\alpha\), then \(\mathfrak{G}_\alpha,\penalty300  \mathfrak{G}_\beta,\penalty300  \mathfrak{G}_\gamma \cdots\) are \(n\) conjugate groups of order \(g\), \(\mathfrak{G}_{\alpha'},\penalty300  \mathfrak{G}_{\beta'},\penalty300  \mathfrak{G}_{\gamma'} \cdots\) are \(n'\) conjugate groups of order \(g'\), and so on, and \(h = gn = g'n' = g''n'' = \cdots\). By hypothesis, any two of these \(m\) groups are relatively prime.

If \(g > 1\), let \(A\) and \(B = H^{-1}AH\) be two substitutions of \(\mathfrak{G}_\alpha\) other than \(E\) that are conjugate in \(\mathfrak{H}\). Then \(H\) leaves the symbol \(\alpha\) unchanged and so also belongs to the group \(\mathfrak{G}_\alpha\). For if \(H\) sent \(\alpha\) to \(\beta\), then \(B\) would leave \(\alpha\) and \(\beta\) unchanged.

So by Theorem I, \(\mathfrak{H}\) contains one and only one subgroup \(\mathfrak{N}\) of order \(n\), and it consists of \(E\) and all the elements of \(\mathfrak{H}\) that occur in none of the \(n\) groups \(\mathfrak{G}_\alpha,\penalty300  \mathfrak{G}_\beta,\penalty300  \mathfrak{G}_\gamma,\penalty300  \cdots\). Furthermore, \(n \equiv 1 \pmod{g}\), so \(n\) is relatively prime to \(g\), and if \(d\) is a divisor of \(n\) that is relatively prime to its complementary divisor, then also \(d \equiv 1 \pmod{g}\).

Every element of \(\mathfrak{G}_{\alpha'}\) except \(E\) occurs in none of the groups \(\mathfrak{G}_\alpha,\penalty300  \mathfrak{G}_\beta,\penalty300  \mathfrak{G}_\gamma,\penalty300  \cdots\). Therefore \(\mathfrak{N}\) is divisible by \(\mathfrak{G}_{\alpha'}\), so \(n\) is divisible by \(g'\).

Just as \(g\) and \(n\) are relatively prime, so are \(g'\) and \(n' = \frac{h}{g'}\), and hence so are \(g'\) and \(\frac{n}{g'}\). Thus by Theorem I, \(g' \equiv 1 \pmod{g}\). But likewise \(g \equiv 1 \pmod{g'}\). So if \(g > 1\), then \(g' = 1\), likewise \(g'' = 1\), and so on, and hence \(n' = n'' = \cdots = h\).

The groups \(\mathfrak{G}_{\alpha'},\penalty300  \mathfrak{G}_{\beta'},\penalty300  \cdots\) all reduce to \(E\), so the \(n\) groups \(\mathfrak{G}_\alpha,\penalty300  \mathfrak{G}_\beta,\penalty300  \mathfrak{G}_\gamma,\penalty300  \cdots\) contain, apart from \(E\), all the substitutions of \(\mathfrak{H}\) that leave exactly one symbol unchanged, and \(\mathfrak{N}\) contains, apart from \(E\), all the substitutions of \(\mathfrak{H}\) that move each of the \(n\) symbols.

Each substitution \(\bar{A}\) of \(\mathfrak{H}\) consists of parts \(A\,A'\,A'' \cdots\), of which \(A\) moves only the \(n\) symbols \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\), \(A'\) only the \(n'\) symbols \(\alpha',\penalty300  \beta',\penalty300  \gamma',\penalty300  \cdots\), and so on. Likewise, let \(\bar{B} = BB'B'' \cdots\), \(\bar{C} = CC'C'' \cdots\). Then \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) form a transitive group of degree \(n\) and class \(n-1\) of the kind described in Theorem II. It is isomorphic to \(\mathfrak{H}\), not to \(\frac{\mathfrak{H}}{\mathfrak{D}}\), for otherwise in each substitution \(\bar{D}\) \NFolio{F55}{457}of the invariant subgroup \(\mathfrak{D}\) the part \(D\) would leave the \(n\) symbols \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\) unchanged. The exception is the case \(n = 1\), where \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) are all equal to \(E\), so \(\mathfrak{D} = \mathfrak{H}\). The substitutions \(A',\penalty300  B',\penalty300  C',\penalty300  \cdots\) form a transitive group of degree and order \(h\) isomorphic to \(\mathfrak{H}\), hence a regular group. Each of them, except \(E'\), moves all the \(h\) symbols \(\alpha',\penalty300  \beta',\penalty300  \gamma',\penalty300  \cdots\). With these facts it is easy to construct all intransitive groups of degree \(m\) and class \(m-1\) once we know all the transitive groups of this kind.

\Head{\SecMark{F55-s2}{§ 2}§ 2.}
IV. \emph{Let a group \(\mathfrak{H}\) of order \(gn\) contain \(n\) distinct conjugate groups \(\mathfrak{G}\) of order \(g\), any two of which are relatively prime, and consequently a characteristic subgroup \(\mathfrak{N}\) of order \(n\). Let it have a subgroup \(\mathfrak{H}'\) of order \(g'n'\), where \(g' > 1\) divides \(g\) and \(n'\) divides \(n\).}

\emph{Then \(\mathfrak{H}'\) contains \(n'\) distinct conjugate groups \(\mathfrak{G}'\) of order \(g'\), any two of which are relatively prime, and a characteristic subgroup \(\mathfrak{N}'\) of order \(n'\). Each group \(\mathfrak{G}'\) is the greatest common divisor of \(\mathfrak{H}'\) and a particular group \(\mathfrak{G}\), and the group \(\mathfrak{N}'\) is the greatest common divisor of \(\mathfrak{H}'\) and \(\mathfrak{N}\).}

\emph{Every group of order \(g'\) that divides \(\mathfrak{H}\) is contained in one and only one of the \(n\) groups \(\mathfrak{G}\).}

The number of elements of \(\mathfrak{H}'\) whose orders divide \(n'\) is a multiple of \(n'\) and is therefore at least \(n'\). They are all contained in \(\mathfrak{N}\), and hence also in the greatest common divisor \(\mathfrak{N}'\) of \(\mathfrak{H}'\) and \(\mathfrak{N}\), which is an invariant subgroup of \(\mathfrak{H}'\). Its order is thus no smaller than \(n'\), but no greater either, since it is a common divisor of \(g'n'\) and \(n\).

Now \(\mathfrak{H}\) can be represented as a transitive group of permutations of \(n\) symbols in such a way that the substitutions that leave a particular symbol unchanged form the group \(\mathfrak{G}\). Then, apart from \(E\), \(\mathfrak{H}\) contains only substitutions that move all the symbols or all but one. The former, together with \(E\), form the group \(\mathfrak{N}\). Consequently there are \(n'-1\) substitutions in \(\mathfrak{H}'\) that move every symbol. Thus by Theorem III, \(\mathfrak{H}'\) contains \(n'\) conjugate groups \(\mathfrak{G}'\) of order \(g'\). Such a group \(\mathfrak{G}'\) consists of all substitutions of \(\mathfrak{H}'\) that leave a particular symbol unchanged, and so is contained in one of the groups \(\mathfrak{G}\).

\Head{\SecMark{F55-s3}{§ 3}§ 3.}
Let \(r^\varrho\) be the highest power of the prime number \(r\) that divides \(n\), and let \(\mathfrak{R}\) be a group of order \(r^\varrho\) contained in \(\mathfrak{H}\) and hence in \(\mathfrak{N}\). If the elements of \(\mathfrak{N}\) that commute with \(\mathfrak{R}\) form a group \(\mathfrak{N}'\) \NFolio{F55}{458}of order \(n' = r^{\varrho}s\), then \(\mathfrak{N}\), and thus also \(\mathfrak{H}\), contains \(\frac{n}{n'} = \frac{h}{gn'}\) distinct groups of order \(r^\varrho\), so the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{R}\) form a group \(\mathfrak{H}'\) of order \(gn'\). It therefore contains \(n'\) of the \(n\) groups \(\mathfrak{G}\) and a characteristic subgroup \(\mathfrak{N}'\) of order \(n'\).

I now assume that the transitive group \(\mathfrak{H}\) is \emph{primitive}. Then \(\mathfrak{G}\) is a maximal subgroup of \(\mathfrak{H}\). Since \(\mathfrak{H}' > \mathfrak{G}\), we must have \(\mathfrak{H}' = \mathfrak{H}\). Hence \(\mathfrak{R}\) is an invariant subgroup of \(\mathfrak{H}\). Every element of \(\mathfrak{G}\) commutes with \(\mathfrak{R}\). Thus \(\mathfrak{G}\mathfrak{R}\) is a group of order \(gr^{\varrho}\) contained in \(\mathfrak{H}\). Since \(\mathfrak{G}\mathfrak{R} > \mathfrak{G}\), we have \(\mathfrak{G}\mathfrak{R} = \mathfrak{H}\), so \(n = r^{\varrho}\) and \(\mathfrak{N} = \mathfrak{R}\). The invariant elements of \(\mathfrak{N}\) of order \(r\) form a characteristic subgroup \(\mathfrak{N}'\) of \(\mathfrak{N}\). It is consequently an invariant subgroup of \(\mathfrak{H}\). Then \(\mathfrak{H}\) contains the group \(\mathfrak{G}\mathfrak{N}' > \mathfrak{G}\), and hence \(\mathfrak{G}\mathfrak{N}' = \mathfrak{H}\), so \(\mathfrak{N}' = \mathfrak{N}\). Thus \(\mathfrak{N}\) is an elementary group.

V. \emph{A transitive group \(\mathfrak{H}\) of degree \(n\) and class \(n-1\) can be primitive only if \(n\) is a power of a prime number and the subgroup \(\mathfrak{N}\) of order \(n\) contained in \(\mathfrak{H}\) is elementary.}

\emph{Under this condition \(\mathfrak{H}\) is primitive if and only if \(\mathfrak{N}\) is a minimal invariant subgroup of \(\mathfrak{H}\).}

For if \(\mathfrak{N}\) contains a subgroup \(\mathfrak{N}'\) that is an invariant subgroup of \(\mathfrak{H}\), then \(\mathfrak{H}\) contains the group \(\mathfrak{H}' = \mathfrak{G}\mathfrak{N}' > \mathfrak{G}\). And if \(\mathfrak{H}\) contains a group \(\mathfrak{H}'\) that is \(< \mathfrak{H}\) but \(> \mathfrak{G}\), then its order \(h'\) is a divisor of \(h = gn\) and a multiple of \(g\), so \(h' = gn'\), where \(n' = r^{\sigma}\) is a divisor of \(n = r^{\varrho}\). The greatest common divisor of \(\mathfrak{H}'\) and \(\mathfrak{N}\) is a group \(\mathfrak{N}'\) of order \(n'\) that is an invariant subgroup of \(\mathfrak{H}'\) but also of \(\mathfrak{H}\). For since \(\mathfrak{N}\) is a commutative group, \(\mathfrak{N}'\) also commutes with every element of \(\mathfrak{N}\).

These groups include the doubly transitive groups of degree \(n\) and order \(n(n-1)\) investigated by C. \textsc{Jordan}, \emph{Recherches sur les substitutions} \textup{[Investigations on Substitutions]}, Liouv. Journ. sér. II, vol. 17.

Since we also have \(n \equiv n' \equiv 1 \pmod{g}\), under the stated hypothesis \(\mathfrak{H}\) is certainly primitive if \(\varrho\) is the exponent to which \(r \pmod{g}\) belongs. (Cf. \emph{\Go{en-F45}{Über endliche Gruppen}}, Sitzungsberichte 1895, \Go{en-F45-s6}{§ 6}, Theorem III.)

\textsc{Maillet}, \emph{Des groupes transitifs de substitutions de degré \(N\) et de classe \(N-1\)} \textup{[On Transitive Substitution Groups of Degree \(N\) and Class \(N-1\)]}, Bull. de la Soc. Math. de France, vol. 26, proves the above theorem for degree \(n \leq 401\), using lemmas that the general result found here makes largely unnecessary.

\NFolio{F55}{459}\Head{\SecMark{F55-s4}{§ 4}§ 4.}
With the result just established, Theorem VI of my paper \emph{\Go{en-F52}{Über auflösbare Gruppen IV}} can be put as follows:

VI. \emph{If \(p\) is a prime number, \(n\) is not divisible by \(p\) but is divisible by \emph{several} distinct prime numbers, and no divisor of \(n\) other than \(1\) and \(n\) is congruent to \(1 \pmod{p}\), then a group of order \(p^{\lambda}n\) always contains an invariant subgroup of order \(p^{\lambda}\).}

For if this is not the case, such a group \(\mathfrak{H}\) contains exactly \(n\) subgroups \(\mathfrak{G}\) of order \(p^{\lambda}\), and \(\mathfrak{G}\) commutes with no elements of \(\mathfrak{H}\) except its own.

If any two of the \(n\) groups \(\mathfrak{G}\) are relatively prime, then \(\mathfrak{H}\) can be represented as a transitive group of permutations of \(n\) symbols and satisfies the conditions of Theorem II. Furthermore, \(\mathfrak{H}\) contains no group \(\mathfrak{H}'\) of order \(p^{\lambda}n'\) with \(1 < n' < n\). For since no divisor of \(n'\) except \(1\) is congruent to \(1 \pmod{p}\), \(\mathfrak{G}\) would be an invariant subgroup of \(\mathfrak{H}'\) and so would commute with elements of \(\mathfrak{H}\) that are not contained in \(\mathfrak{G}\). Thus \(\mathfrak{H}\) is primitive. But this is possible only if \(n\) is a power of a prime number.

But if the \(n\) groups \(\mathfrak{G}\) are not relatively prime in pairs, then by the arguments in \emph{\Go{en-F45}{Über endliche Gruppen}} \Go{en-F45-s3}{§ 3} the greatest common divisor \(\mathfrak{D}\) of two groups \(\mathfrak{G}\) is also the greatest common divisor of any two others. In the group \(\frac{\mathfrak{H}}{\mathfrak{D}}\), therefore, any two of the \(n\) groups \(\frac{\mathfrak{G}}{\mathfrak{D}}\) are relatively prime. But as we have just shown, this is possible only if \(n\) is a power of a prime number.

So if \(n\) is divisible by several distinct prime numbers, then \(\mathfrak{G}\) is an invariant subgroup of \(\mathfrak{H}\).

\UnitStart{F106}{1}{1902c. Groups of Order pαqβ}{1}
\Source{\emph{Acta mathematica} 26 (1902), pp.~189–198}
\NFolio{F106}{189}\ChapTitle{On Groups of Order \(p^\alpha q^\beta\)}
\Center{BY}
\Center{G. FROBENIUS}
\Center{in BERLIN.}
\textsc{Abel} and \textsc{Galois}, inspired by the pioneering works of \textsc{Gauss}, laid the foundation of modern algebra and in particular developed the conditions for the solvability of an algebraic equation. With the help of these conditions it is possible, in a number of cases where the order of the equation is known, to recognize that it is solvable merely from the way this number is composed of prime factors. In this area of research too, \textsc{Abel} took the first step, by proving that every equation of prime order is solvable. Mr. \textsc{Sylow}, in a paper that is fundamental for the theory of groups, extended this theorem to equations whose order is a power of a prime number. In what follows I deal with equations whose order is divisible by only two different prime numbers.

\ShortRule
In my paper \emph{\Go{en-F45}{Über endliche Gruppen}}, \emph{Sitzungsberichte der Berliner Akademie} 1895, I proved the following theorem:

I. \emph{In a group \(\mathfrak{H}\) whose order is divisible by exactly the \(\alpha\)\textsuperscript{th} power of the prime number \(p\), and which contains more than one group \(\mathfrak{A}\) of order \(p^\alpha\), choose two of these subgroups so that the order \(p^\delta\) of their greatest common divisor \(\mathfrak{D}\) is as large as possible. If the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{D}\) form the group \(\mathfrak{D}'\) of order \(d'\), let \(p^\beta\) be the highest power of \(p\) that divides \(d'\).}

\NFolio{F106}{190}\emph{Then \(\mathfrak{D}\) is a characteristic subgroup of \(\mathfrak{D}'\), namely the greatest common divisor of any two groups \(\mathfrak{B}\) of order \(p^\beta\) contained in \(\mathfrak{D}'\). Every group \(\mathfrak{B}\) is contained in one and only one group \(\mathfrak{A}\), and every group \(\mathfrak{A}\) divisible by \(\mathfrak{D}\) contains one and only one group \(\mathfrak{B}\). The number of groups \(\mathfrak{A}\) divisible by \(\mathfrak{D}\) is equal to the number of groups \(\mathfrak{B}\). It is \(\equiv 1 \pmod{p^{\beta-\delta}}\) and \(> p^{\beta-\delta} > 1\). Accordingly \(\beta > \delta\), and \(d'\) is always divisible by a prime number different from \(p\).}

\emph{Every element of \(\mathfrak{H}\) that commutes with \(\mathfrak{D}'\) is contained in \(\mathfrak{D}'\). If \(\mathfrak{B}\) is contained in \(\mathfrak{A}\), and if the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{A}\) form the group \(\mathfrak{A}'\), and the elements of \(\mathfrak{D}'\) that commute with \(\mathfrak{B}\) form the group \(\mathfrak{B}'\), then \(\mathfrak{B}'\) is the greatest common divisor of \(\mathfrak{A}'\) and \(\mathfrak{D}'\).}

From this principle follows the solvability of every group of order \(p^\alpha q\), where \(q\) is a prime number different from \(p\), and more generally of order \(p^\alpha q^\mu\), where \(\mu\) is the exponent to which \(q \pmod{p}\) belongs (loc. cit. § 6); furthermore of order \(p^\alpha q^2\) (\textsc{Burnside}, \emph{Theory of groups}, § 244; C. \textsc{Jordan}, Liouv. Journ. sér. 5, tome 4, 1898) and of order \(p^\alpha q^\beta\), where \(\beta < 2\mu\) (\textsc{Burnside}, § 243). I will derive these theorems here somewhat more simply and extend them to groups of order \(p^\alpha q^{2\mu}\), as well as to those groups of order \(p^\alpha q^\beta\) that contain no more than \(q^\mu\) groups of order \(p^\alpha\).

So as not to have to interrupt the argument, I begin with the following lemma:

II. \emph{If a group \(\mathfrak{H}\) of order \(h\) commutes with every element of a group \(\mathfrak{P}\) whose order is a power of a prime number \(p\), and if the elements of \(\mathfrak{H}\) that commute with every element of \(\mathfrak{P}\) form a group \(\mathfrak{G}\) of order \(g\), then \(h \equiv g \pmod{p}\).}

If \(A\) is an element of \(\mathfrak{H}\) and \(P\) an element of \(\mathfrak{P}\), then \(P^{-1}AP = B\) is also an element of \(\mathfrak{H}\). Two such elements of \(\mathfrak{H}\) I call \emph{conjugate with respect to} \(\mathfrak{P}\). If two elements are conjugate to a third, they are also conjugate to each other. Hence the \(h\) elements of \(\mathfrak{H}\) can be divided into classes of conjugate elements. Each of the \(g\) elements of \(\mathfrak{G}\) forms a class by itself. If \(p^\lambda\) is the order of \(\mathfrak{P}\), and if \(A\) is not contained in \(\mathfrak{G}\), then \(A\) commutes with \(p^\alpha < p^\lambda\) elements of \(\mathfrak{P}\) and is consequently conjugate to \(p^{\lambda-\alpha}\) elements of \(\mathfrak{H}\). If \(B\) is not contained in \(\mathfrak{G}\), and is \NFolio{F106}{191}not conjugate to \(A\) either, then \(B\) is conjugate to \(p^{\lambda-\beta} > 1\) elements of \(\mathfrak{H}\). Hence \(h = g + p^{\lambda-\alpha} + p^{\lambda-\beta} + \ldots \equiv g \pmod{p}\).

Now let \(\mathfrak{H}\) be a group of order \(h = p^\alpha q^\beta\). If \(\mathfrak{A}\) and \(\mathfrak{B}\) are two subgroups of orders \(p^\alpha\) and \(q^\beta\), then \(\mathfrak{H} = \mathfrak{A}\mathfrak{B}\). More generally, if \(\mathfrak{G}\) is a subgroup of order \(p^\alpha q^\sigma\), then also \(\mathfrak{H} = \mathfrak{G}\mathfrak{B}\). Accordingly the elements of \(\mathfrak{B}\) form a complete residue system of \(\mathfrak{H} \pmod{\mathfrak{G}}\), and we already get all the subgroups that are conjugate to \(\mathfrak{G}\) in \(\mathfrak{H}\) by transforming \(\mathfrak{G}\) by every element of \(\mathfrak{B}\). Let \(B\) be an invariant element of \(\mathfrak{B}\) different from \(E\). If \(B\) is contained in \(\mathfrak{G}\), this consideration shows that the groups conjugate to \(\mathfrak{G}\) also all contain the element \(B\). But the greatest common divisor \(\mathfrak{D}\) of these groups is an invariant subgroup of \(\mathfrak{H}\). So if \(\sigma < \beta\), then \(\mathfrak{H}\) is composite. In the proofs of the two following theorems I therefore exclude the case where an invariant element \(B\) of a group \(\mathfrak{B}\) is contained in a subgroup of order \(p^\alpha q^\sigma\) (\(\sigma < \beta\)), or where an invariant element \(A\) of a group \(\mathfrak{A}\) is contained in a subgroup of order \(p^\varrho q^\beta\) (\(\varrho < \alpha\)).

III. \emph{If \(p\) and \(q\) are two different prime numbers, and if \(q \pmod{p}\) belongs to the exponent \(\mu\), then every group of order \(p^\alpha q^\beta\) that contains no more than \(q^\mu\) groups of order \(p^\alpha\) is solvable.}

It suffices to show that a group \(\mathfrak{H}\) of order \(h = p^\alpha q^\beta\) that contains no more than \(q^\mu\) groups \(\mathfrak{A},\penalty300  \mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \ldots\) of order \(p^\alpha\) always has an invariant subgroup \(\mathfrak{G}\). For then the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\) of order \(p^\gamma q^\delta < h\) has the subgroup \(\frac{\mathfrak{A}\mathfrak{G}}{\mathfrak{G}}\) of order \(p^\gamma\) and the subgroups conjugate to it, \(\frac{\mathfrak{A}_1\mathfrak{G}}{\mathfrak{G}},\penalty300  \frac{\mathfrak{A}_2\mathfrak{G}}{\mathfrak{G}},\penalty300  \ldots\), whose number is \(\leq q^\mu\).

If the elements of \(\mathfrak{H}\) that commute with \(\mathfrak{A}\) form the group \(\mathfrak{A}'\) of order \(p^\alpha q^\lambda\), then \(\mathfrak{H}\) contains \(q^{\beta-\lambda}\) groups of order \(p^\alpha\), any two of which are conjugate, and \(q^{\beta-\lambda} \equiv 1 \pmod{p}\). So if \(\beta - \lambda\) is smaller than the exponent \(\mu\) to which \(q \pmod{p}\) belongs, then \(\beta - \lambda = 0\), and so \(\mathfrak{A}\) is an invariant subgroup of \(\mathfrak{H}\). Let therefore \(\beta = \lambda + \mu\). If the \(q^\mu\) groups conjugate to \(\mathfrak{A}\) are not relatively prime in pairs, let \(\mathfrak{D}\) be the group defined in Theorem I. Then the number of groups \(\mathfrak{A}\) divisible by \(\mathfrak{D}\) is at most equal to \(q^\mu\), greater than 1, a power of \(q\), \NFolio{F106}{192}and \(\equiv 1 \pmod{p}\), and so equal to \(q^\mu\). Hence \(\mathfrak{D}\) is the greatest common divisor of all \(q^\mu\) groups conjugate to \(\mathfrak{A}\), and so an invariant subgroup of \(\mathfrak{H}\). Let therefore any two of the groups \(\mathfrak{A}\) be relatively prime. Then \(q^\mu \equiv 1 \pmod{p^\alpha}\). Now if \(\lambda = 0\), \(\beta = \mu\), then \(\mathfrak{H}\) contains \((p^\alpha - 1)q^\beta + 1\) elements whose order divides \(p^\alpha\), and so an invariant subgroup \(\mathfrak{B}\) of order \(q^\beta\). Let therefore \(\lambda > 0\).

1) Let \(\mathrm{O}\) be an element of \(\mathfrak{H}\) whose order is a power of \(q\), \(\mathfrak{B}\) a subgroup of order \(q^\beta\) divisible by \(\mathrm{O}\), and \(B\) an invariant element of \(\mathfrak{B}\). Then \(B\) is not contained in the group \(\mathfrak{A}'\) of order \(p^\alpha q^\lambda\), and so does not commute with \(\mathfrak{A}\); accordingly the group \(B^{-1}\mathfrak{A} B\) is different from \(\mathfrak{A}\). The elements of \(\mathfrak{H}\) that commute with \(\mathrm{O}\) form a group \(\mathfrak{G}\) of order \(p^\varrho q^\sigma\). \(\mathfrak{G}\) contains the element \(B\) and a group \(\mathfrak{R}\) of order \(p^\varrho\), and so also the group \(B^{-1}\mathfrak{R} B\). Let \(\mathfrak{A}\) be a group of order \(p^\alpha\) divisible by \(\mathfrak{R}\).

If \(\varrho > 0\), then \(B^{-1}\mathfrak{R} B\) is different from \(\mathfrak{R}\). For otherwise \(\mathfrak{R} = B^{-1}\mathfrak{R} B\) would be a common divisor of the two different groups \(\mathfrak{A}\) and \(B^{-1}\mathfrak{A} B\). Accordingly \(\mathfrak{G}\) contains several groups \(\mathfrak{R},\penalty300  \mathfrak{R}_1,\penalty300  \ldots,\penalty300  \mathfrak{R}_\varkappa,\penalty300  \ldots\) of order \(p^\varrho\). Two of these groups, \(\mathfrak{R}\) and \(\mathfrak{R}_1\), cannot be contained in the same group \(\mathfrak{A}\) of order \(p^\alpha\). For otherwise they would also be contained in the greatest common divisor of \(\mathfrak{A}\) and \(\mathfrak{G}\), whose order can be at most \(p^\varrho\). So if \(\mathfrak{R}_\varkappa\) is contained in \(\mathfrak{A}_\varkappa\), the groups \(\mathfrak{A},\penalty300  \mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \ldots\) are all different from one another. Hence the number of groups \(\mathfrak{R}_\varkappa\) is at most equal to \(q^\mu\), greater than 1, a power of \(q\), and \(\equiv 1 \pmod{p}\), and so equal to \(q^\mu\). Now \(\mathrm{O}\) commutes with \(\mathfrak{R}_\varkappa\), and so also with \(\mathfrak{A}_\varkappa\), because otherwise the two different groups \(\mathfrak{A}_\varkappa\) and \(\mathrm{O}^{-1}\mathfrak{A}_\varkappa\mathrm{O}\) would both be divisible by \(\mathfrak{R}_\varkappa\). Consequently \(\mathrm{O}\) is contained in \(\mathfrak{A}'_\varkappa\); so the \(q^\mu\) groups \(\mathfrak{A}'_\varkappa\) conjugate to \(\mathfrak{A}'\) all have a divisor in common, and accordingly \(\mathfrak{H}\) is composite.

Let therefore \(\varrho = 0\) for every \(\mathrm{O}\); then an element of \(\mathfrak{H}\) whose order is a power of \(p\) never commutes with an element whose order is a power of \(q\), and \(\mathfrak{H}\) contains no element whose order is divisible by \(p\) and \(q\).

2) The subgroup \(\mathfrak{A}'\) of order \(p^\alpha q^\lambda\) contains \(p^\alpha\) elements whose orders divide \(p^\alpha\), and no element whose order is divisible by \(pq\), and so \(p^\alpha(q^\lambda - 1) + 1\) elements whose orders divide \(q^\lambda\). But this is possible only if \(\mathfrak{A}'\) contains \(p^\alpha\) different subgroups \(\mathfrak{B}\) \NFolio{F106}{193}of order \(q^\lambda\) and any two of them are relatively prime. Hence \(p^\alpha \equiv 1 \pmod{q^\lambda}\), and since \(q^\mu \equiv 1 \pmod{p^\alpha}\), it follows that \(\lambda < \mu\).

Let \(\mathfrak{L},\penalty300  \mathfrak{L}_1,\penalty300  \ldots,\penalty300  \mathfrak{L}_\varkappa,\penalty300  \ldots\) be the \(p^\alpha\) groups of order \(q^\lambda\) (\(> 1\)) contained in \(\mathfrak{A}'\). A group \(\mathfrak{B}\) of order \(q^\beta\) cannot contain two of these groups, because the order of the greatest common divisor of \(\mathfrak{B}\) and \(\mathfrak{A}'\) can be at most equal to \(q^\lambda\). So if \(\mathfrak{L}_\varkappa\) is contained in \(\mathfrak{B}_\varkappa\), the \(p^\alpha\) groups \(\mathfrak{B},\penalty300  \mathfrak{B}_1,\penalty300  \mathfrak{B}_2,\penalty300  \ldots\) are all different from one another. Hence \(\mathfrak{H}\) contains no fewer, and also no more, than \(p^\alpha\) groups \(\mathfrak{B}\) of order \(q^\beta\).

The \(p^\alpha\) groups \(\mathfrak{B}\) cannot be relatively prime in pairs. Otherwise they would together contain \((q^\beta - 1)p^\alpha + 1\) elements, and consequently \(\mathfrak{H}\) would contain only one group \(\mathfrak{A}\). If we choose two of the groups \(\mathfrak{B}\) so that the order \(q^\delta\) of their greatest common divisor \(\mathfrak{D}\) is as large as possible, then \(\delta > 0\). The elements of \(\mathfrak{H}\) that commute with \(\mathfrak{D}\) form a group \(\mathfrak{D}'\) of order \(p^\varrho q^\sigma\), where \(\varrho > 0\) and \(\sigma > \delta\). If \(\varrho = \alpha\), then \(\mathfrak{H}\) is composite: if \(\sigma < \beta\), because \(\mathfrak{D}'\) contains every invariant element \(B\) of every group \(\mathfrak{B}\) divisible by \(\mathfrak{D}\), and if \(\sigma = \beta\), because \(\mathfrak{D}\) is an invariant subgroup of \(\mathfrak{H}\).

3) But the assumption \(\varrho < \alpha\) is inadmissible. For let \(\mathfrak{R}\) be a group of order \(p^\varrho\) contained in \(\mathfrak{D}'\). Then \(\mathfrak{D}\) commutes with every element of \(\mathfrak{R}\), but no element of \(\mathfrak{D}\) except \(E\) does. By Theorem II, consequently, \(q^\delta \equiv 1 \pmod{p}\), and so \(\delta = \mu\), hence \(\sigma > \mu > \lambda\).

Since \(\varrho < \alpha\), \(\mathfrak{R}\) is contained as an invariant subgroup in a group of order \(p^{\varrho+1}\). Let \(P\) be an element of this group that is not contained in the group \(\mathfrak{D}'\) of order \(p^\varrho q^\sigma\). Then \(P^{-1}\mathfrak{D} P = \mathfrak{D}_1\) is different from \(\mathfrak{D}\) and commutes with every element of \(P^{-1}\mathfrak{R} P = \mathfrak{R}\).

\(\mathfrak{D}\) and \(\mathfrak{D}_1\) have no divisor in common. For their greatest common divisor would commute with every element of \(\mathfrak{R}\), but none of its elements except \(E\) would. Hence by Theorem II its order would be \(\equiv 1 \pmod{p}\), and so equal to \(q^\mu\), the order of \(\mathfrak{D}\).

For the same reason \(\mathfrak{D}_1\) and \(\mathfrak{D}'\), which both commute with every element of \(\mathfrak{R}\), have no element in common. For otherwise the order of their greatest common divisor would be equal to \(q^\mu\); this divisor would be \(\mathfrak{D}_1\), would be contained in \(\mathfrak{D}'\), and so \(\mathfrak{D}\) would commute with every element of \(\mathfrak{D}_1\). Consequently \(\mathfrak{D}\mathfrak{D}_1\) would be a group of order \(q^{2\mu}\), whereas \(h\) is divisible only by \(q^\beta\), and \(\beta = \lambda + \mu < 2\mu\).

\NFolio{F106}{194}No element of \(\mathfrak{D}_1\) except \(E\) is contained in \(\mathfrak{D}'\), that is, commutes with \(\mathfrak{D}\). So if we transform \(\mathfrak{D}\) by every element of \(\mathfrak{D}_1\), we get \(q^\mu\) different groups conjugate to \(\mathfrak{D}\). Since \(\mathfrak{D}\) commutes with \(p^\varrho q^\sigma\) elements of \(\mathfrak{H}\), \(\mathfrak{H}\) contains exactly \(p^{\alpha-\varrho} q^{\beta-\sigma}\) groups conjugate to \(\mathfrak{D}\). Consequently \(q^\mu < p^{\alpha-\varrho} q^{\beta-\sigma}\). Now \(q^\mu = 1 + rp^\alpha\) and \(p^\alpha \equiv 1 \pmod{q^\lambda}\), and so, since \(\lambda < \mu\), \(r \equiv -1 \pmod{q^\lambda}\). Hence
\[q^\mu = 1 - p^\alpha + sp^\alpha q^\lambda > p^\alpha(q^\lambda - 1).\]
Consequently
\[p^\alpha(q^\lambda - 1) < p^{\alpha-\varrho} q^{\beta-\sigma}, \qquad p^\varrho(q^\lambda - 1) < q^{\lambda-(\sigma-\mu)}.\]
But since \(\varrho > 0\) and \(\sigma > \mu\), we have
\[p^\varrho > 1, \qquad q^\lambda - 1 > q^{\lambda-(\sigma-\mu)}.\]
Hence the case under consideration (\(\varrho < \alpha\)) cannot occur.

IV. \emph{If \(p\) and \(q\) are two different prime numbers, if \(q \pmod{p}\) belongs to the exponent \(\mu\), and if \(\beta \leq 2\mu\), then every group of order \(p^\alpha q^\beta\) is solvable.}

Here too it suffices to show that \(\mathfrak{H}\) is not a simple group. This follows from Theorem III if \(\mathfrak{A}'\) has the order \(p^\alpha q^{\beta-\mu}\), and so always if \(\beta < 2\mu\). Thus only the case where \(\beta = 2\mu\) and \(\mathfrak{A}' = \mathfrak{A}\) has to be considered. Then \(\mathfrak{H}\) contains \(q^{2\mu}\) groups \(\mathfrak{A}\). If any two of them are relatively prime, then \(\mathfrak{B}\) is an invariant subgroup of \(\mathfrak{H}\). Let therefore \(\mathfrak{D}\) and \(\mathfrak{D}'\) be the groups defined in Theorem I, and let their orders be \(p^\delta > 1\) and \(d' = p^\varrho q^\sigma\). Then I will first show that \(\mathfrak{H}\) is composite unless 1) \(\sigma = \mu\) and 2) \(\varrho = \alpha\).

1) \(\sigma = \mu\): The group \(\mathfrak{D}'\) contains several groups \(\mathfrak{R}\) of order \(p^\varrho\), and so \(q^\mu\) or \(q^{2\mu}\) of them. In the latter case \(\mathfrak{D}\) is contained in all \(q^{2\mu}\) groups conjugate to \(\mathfrak{A}\), and is an invariant subgroup of \(\mathfrak{H}\). Let therefore \(q^\mu\) be the number of groups \(\mathfrak{R}\), and accordingly \(\sigma \geq \mu\).

Let \(\mathfrak{S}\) be a group of order \(q^\sigma\) contained in \(\mathfrak{D}'\), and \(\mathfrak{B}\) a group of order \(q^{2\mu}\) divisible by \(\mathfrak{S}\). If \(\mathfrak{A}\) is divisible by \(\mathfrak{D}\), then \(\mathfrak{D}\) commutes with \(p^\varrho\) elements of \(\mathfrak{A}\). So if we transform \(\mathfrak{D}\) by the \(p^\alpha\) elements of \(\mathfrak{A}\), we get \(p^{\alpha-\varrho}\) groups conjugate to \(\mathfrak{D}\), one of which is equal to \(\mathfrak{D}\). The same holds for each of the \(q^\mu\) groups \(\mathfrak{A}\) that are divisible by \(\mathfrak{D}\). Any two of these have no divisor in common except \(\mathfrak{D}\). Together \NFolio{F106}{195}they therefore contain \((p^{\alpha-\varrho} - 1)q^\mu + 1\) different groups that are conjugate to \(\mathfrak{D}\) in \(\mathfrak{H}\). In all, since \(\mathfrak{D}\) commutes with \(p^\varrho q^\sigma\) elements, \(\mathfrak{H}\) contains \(p^{\alpha-\varrho} q^{2\mu-\sigma}\) such groups. Hence
\[(p^{\alpha-\varrho} - 1)q^\mu < p^{\alpha-\varrho} q^{2\mu-\sigma}, \qquad (p^{\alpha-\varrho} - 1)q^{\sigma-\mu} < p^{\alpha-\varrho}.\]
Consequently we do not have \(\sigma > \mu\), but \(\sigma = \mu\).

The same conclusion follows from the remark that in the case \(\sigma > \mu\) the group \(\mathfrak{D}'\) would contain an element \(\mathrm{O}\) of order \(q\) that would commute with \(\mathfrak{R}\) but not with \(\mathfrak{A}\). But two different groups \(\mathfrak{A}\) and \(\mathrm{O}^{-1}\mathfrak{A}\mathrm{O}\) cannot have a group \(\mathfrak{R} = \mathrm{O}^{-1}\mathfrak{R}\mathrm{O}\) of order \(p^\varrho > p^\delta\) in common.

2) \(\varrho = \alpha\): There are in \(\mathfrak{H}\) \(p^{\alpha-\varrho} q^\mu\) groups conjugate to \(\mathfrak{D}\), of which at least \(p^{\alpha-\varrho} q^\mu - q^\mu + 1\) are contained in the \(q^\mu\) groups \(\mathfrak{A},\penalty300  \mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \ldots\) that are divisible by \(\mathfrak{D}\). Each of these \(q^\mu\) groups \(\mathfrak{A},\penalty300  \mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \ldots\) contains one of the \(q^\mu\) groups \(\mathfrak{R},\penalty300  \mathfrak{R}_1,\penalty300  \mathfrak{R}_2,\penalty300  \ldots\) of order \(p^\varrho\) by which \(\mathfrak{D}'\) is divisible. Since \(\mathfrak{D}' = \mathfrak{R}\mathfrak{S}\), there is in \(\mathfrak{S}\) an element \(S\) such that \(S^{-1}\mathfrak{R} S = \mathfrak{R}_\varkappa\). So if \(\mathfrak{R}\) is contained in \(\mathfrak{A}\), then \(\mathfrak{R}_\varkappa\) is contained in \(\mathfrak{A}_\varkappa = S^{-1}\mathfrak{A} S\). Any two of the groups \(\mathfrak{A},\penalty300  \mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \ldots\) can therefore be transformed into each other by an element of \(\mathfrak{S}\).

Now let \(\mathfrak{S}\) be \emph{any} group of order \(q^\mu\) contained in \(\mathfrak{D}'\), and \(\mathfrak{B}\) \emph{any} group of order \(q^{2\mu}\) divisible by \(\mathfrak{S}\). Then \(\mathfrak{S}\) is the greatest common divisor of \(\mathfrak{D}'\) and \(\mathfrak{B}\), and \(\mathfrak{D}\) commutes with the \(q^\mu\) elements of \(\mathfrak{S}\), but with no other elements of \(\mathfrak{B}\). So if we transform \(\mathfrak{D}\) by the \(q^{2\mu}\) elements of \(\mathfrak{B}\), we get \(q^\mu\) different groups \(\mathfrak{D},\penalty300  \mathfrak{D}_1,\penalty300  \ldots,\penalty300  \mathfrak{D}_\varkappa,\penalty300  \ldots\) conjugate to \(\mathfrak{D}\), one of which is equal to \(\mathfrak{D}\). Of the \(q^\mu - 1\) others, none is contained in any of the \(q^\mu\) groups \(\mathfrak{A},\penalty300  \mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \ldots\) that are divisible by \(\mathfrak{D}\). For let \(\mathrm{O}\) be an element of \(\mathfrak{B}\), and let \(\mathrm{O}\mathfrak{D}\mathrm{O}^{-1}\) be contained in \(\mathfrak{A}\). Then \(\mathfrak{D}\) is contained in \(\mathrm{O}^{-1}\mathfrak{A}\mathrm{O} = \mathfrak{A}_\varkappa\). But as shown above, we also have \(S^{-1}\mathfrak{A} S = \mathfrak{A}_\varkappa\), where \(S\) is an element of \(\mathfrak{S}\), and so also of \(\mathfrak{B}\). Hence \(\mathrm{O}S^{-1}\) commutes with \(\mathfrak{A}\), and so is contained in \(\mathfrak{A}' = \mathfrak{A}\), but also in \(\mathfrak{B}\); consequently \(\mathrm{O}S^{-1} = E\), and so \(\mathrm{O} = S\) is contained in \(\mathfrak{S}\). So if \(\mathrm{O}\) is contained in \(\mathfrak{B}\) but not in \(\mathfrak{S}\), then \(\mathrm{O}\mathfrak{D}\mathrm{O}^{-1}\) is contained in none of the \(q^\mu\) groups \(\mathfrak{A}\) that are divisible by \(\mathfrak{D}\). If
\[\mathfrak{B} = \mathfrak{S} + \mathfrak{S}\mathrm{O}_1 + \mathfrak{S}\mathrm{O}_2 + \ldots,\]
then \(\mathrm{O}_1\mathrm{O}_2^{-1}\) is not contained in \(\mathfrak{S}\). So if we transform \(\mathfrak{D}\) by all \NFolio{F106}{196}elements of \(\mathfrak{B}\), we get \(q^\mu\) groups \(\mathfrak{D},\penalty300  \mathfrak{D}_1 = \mathrm{O}_1^{-1}\mathfrak{D}\mathrm{O}_1,\penalty300  \mathfrak{D}_2 = \mathrm{O}_2^{-1}\mathfrak{D}\mathrm{O}_2,\penalty300  \ldots\), of which none except \(\mathfrak{D}\) is contained in any of the \(q^\mu\) groups \(\mathfrak{A},\penalty300  \mathfrak{A}_1,\penalty300  \mathfrak{A}_2,\penalty300  \ldots\). But these contain at least \(p^{\alpha-\varrho} q^\mu - q^\mu + 1\) of the \(p^{\alpha-\varrho} q^\mu\) groups conjugate to \(\mathfrak{D}\). Hence they also contain no more than that; exactly \(q^\mu - 1\) of the groups conjugate to \(\mathfrak{D}\), say \(\mathfrak{D}_1,\penalty300  \mathfrak{D}_2,\penalty300  \ldots,\penalty300  \mathfrak{D}_\varkappa,\penalty300  \ldots\), are contained in no group \(\mathfrak{A}\) divisible by \(\mathfrak{D}\); and the \(q^\mu\) groups \(\mathfrak{D},\penalty300  \mathfrak{D}_1,\penalty300  \mathfrak{D}_2,\penalty300  \ldots\), and no others, are found by transforming \(\mathfrak{D}\) by the \(q^{2\mu}\) elements of \emph{any} group \(\mathfrak{B}\) that has a divisor \(\mathfrak{S}\) of order \(q^\mu\) in common with \(\mathfrak{D}'\). This ingenious argument is the core of the proof that Mr. C. \textsc{Jordan} gave for the solvability of the groups of order \(p^\alpha q^2\).

Now let \(P\) be any element of \(\mathfrak{D}'\), and \(\mathrm{O}\) any element of \(\mathfrak{B}\). Then we can also arrive at the \(q^\mu\) groups \(\mathfrak{D},\penalty300  \mathfrak{D}_1,\penalty300  \mathfrak{D}_2,\penalty300  \ldots,\penalty300  \mathfrak{D}_\varkappa,\penalty300  \ldots\) by using, instead of \(\mathfrak{B}\), the group \(P^{-1}\mathfrak{B} P\), which has the group \(P^{-1}\mathfrak{S} P\) in common with \(\mathfrak{D}'\). So if we transform \(\mathfrak{D}\) by the element \(P^{-1}\mathrm{O}P\) of the group \(P^{-1}\mathfrak{B} P\), we get one of those groups \(\mathfrak{D}_\varkappa\). But there is also in \(\mathfrak{B}\) an element \(\mathrm{O}'\) that transforms \(\mathfrak{D}\) into \(\mathfrak{D}_\varkappa\). Hence \(P^{-1}\mathrm{O}P\mathrm{O}'^{-1}\) commutes with \(\mathfrak{D}\), and so is contained in \(\mathfrak{D}'\). Consequently \(\mathrm{O}P\mathrm{O}'^{-1} = P'\) is also contained in \(\mathfrak{D}'\). So if \(P\) and \(\mathrm{O}\) are any two elements of \(\mathfrak{D}'\) and \(\mathfrak{B}\), there are in these groups two elements \(P'\) and \(\mathrm{O}'\) such that \(\mathrm{O}P = P'\mathrm{O}'\). Hence \(\mathfrak{B}\) and \(\mathfrak{D}'\) commute with each other; their product \(\mathfrak{B}\mathfrak{D}' = \mathfrak{D}'\mathfrak{B}\) is a group whose order is equal to \(p^\varrho q^{2\mu}\), because the greatest common divisor \(\mathfrak{S}\) of \(\mathfrak{D}'\) and \(\mathfrak{B}\) has the order \(q^\mu\).

But if \(A\) is an invariant element of one of the groups \(\mathfrak{A}\) divisible by \(\mathfrak{D}\), then \(A\) is contained in \(\mathfrak{D}'\), and so also in \(\mathfrak{B}\mathfrak{D}'\). So if \(\varrho < \alpha\), then \(\mathfrak{H}\) is composite.

3) If \(\varrho = \alpha\) and \(\sigma = \mu\), then \(\mathfrak{H}\) contains exactly \(q^\mu\) groups \(\mathfrak{D}_\varkappa\) conjugate to \(\mathfrak{D}\). The elements of \(\mathfrak{H}\) that commute with \(\mathfrak{D}_\varkappa\) form a group \(\mathfrak{D}'_\varkappa\) of order \(p^\alpha q^\mu\). Of the \(q^\mu\) groups conjugate to \(\mathfrak{D}\) it contains only the one, \(\mathfrak{D}_\varkappa\), and of the \(q^{2\mu}\) groups conjugate to \(\mathfrak{A}\) exactly \(q^\mu\), namely those that are divisible by \(\mathfrak{D}_\varkappa\). Each of the \(q^{2\mu}\) groups \(\mathfrak{A}\) contains only one of the \(q^\mu\) groups \(\mathfrak{D}\). Each of the \(q^\mu\) groups \(\mathfrak{D}\) is contained in \(q^\mu\) of the \(q^{2\mu}\) groups \(\mathfrak{A}\), and these are all contained in \(\mathfrak{D}'\). Two different groups \(\mathfrak{D}'\) and \(\mathfrak{D}'_1\) have no group \(\mathfrak{A}\) in common.

Choose \(\mathfrak{D}'\) and \(\mathfrak{D}'_1\) so that they are both divisible by a group \(\mathfrak{T}\) \NFolio{F106}{197}whose order \(p^\tau\) is as high a power of \(p\) as possible. Then \(\tau < \alpha\). If \(\tau > 0\), then \(\mathfrak{H}\) always has an invariant subgroup: The elements of \(\mathfrak{H}\) that commute with \(\mathfrak{T}\) form a group \(\mathfrak{T}'\); let its order be \(p^\varrho q^\sigma < h\). Since \(\tau < \alpha\), we have \(\varrho > \tau\). If \(\sigma = 2\mu\), then \(\mathfrak{H}\) is composite, because \(\mathfrak{T}'\) contains an element \(A\) that is invariant in a group \(\mathfrak{A}\). Let therefore \(\sigma < 2\mu\).

The groups \(\mathfrak{R},\penalty300  \mathfrak{R}_1,\penalty300  \mathfrak{R}_2,\penalty300  \ldots\) of order \(p^\varrho\) contained in \(\mathfrak{T}'\) cannot all be contained in \(\mathfrak{D}'\). For \(\mathfrak{T}\) commutes with the elements of a group of order \(p^{\tau+1}\) contained in \(\mathfrak{D}'_1\). This group is therefore contained in \(\mathfrak{T}'\), hence in one of the groups \(\mathfrak{R},\penalty300  \mathfrak{R}_1,\penalty300  \ldots\), and so it would be contained in \(\mathfrak{D}'\), whereas the order of the greatest common divisor of \(\mathfrak{D}'\) and \(\mathfrak{D}'_1\) is divisible only by \(p^\tau\). This settles the case where \(\mathfrak{T}'\) contains only one group \(\mathfrak{R}\).

In the other case, since \(\sigma < 2\mu\), \(\mathfrak{T}'\) contains \(q^\mu\) groups \(\mathfrak{R},\penalty300  \mathfrak{R}_1,\penalty300  \ldots\). No two of these are contained in \(\mathfrak{D}'\). For otherwise the greatest common divisor of \(\mathfrak{T}'\) and \(\mathfrak{D}'\) would be a group of order \(p^\varrho q^\vartheta\) and would contain two, and so \(q^\mu\), of the groups \(\mathfrak{R}\), and consequently the \(q^\mu\) groups \(\mathfrak{R}\) would all be contained in \(\mathfrak{D}'\). So if \(\mathfrak{R}_\varkappa\) is contained in \(\mathfrak{D}'_\varkappa\), the \(q^\mu\) groups \(\mathfrak{D}',\penalty300  \mathfrak{D}'_1,\penalty300  \mathfrak{D}'_2,\penalty300  \ldots\) are all different from one another. The \(q^\mu\) groups conjugate to \(\mathfrak{D}'\) are consequently all divisible by \(\mathfrak{T}\), and so \(\mathfrak{H}\) is composite.

Accordingly let \(\tau = 0\). Then no two of the \(q^\mu\) groups \(\mathfrak{D}'\) have an element in common whose order is a power of \(p\). Now \(\mathfrak{D}'\) contains \(q^\mu\) groups \(\mathfrak{A}\) that are divisible by \(\mathfrak{D}\) but otherwise have no element in common. Hence \(\mathfrak{D}'\) contains, besides the principal element, \((p^\alpha - p^\delta)q^\mu + p^\delta - 1\) elements whose orders divide \(p^\alpha\), and the \(q^\mu\) groups conjugate to \(\mathfrak{D}'\) contain
\[p^\alpha q^{2\mu} - (q^\mu - 1)(p^\delta q^\mu + 1)\]
such elements. But the number of elements of \(\mathfrak{H}\) whose orders divide \(p^\alpha\) is divisible by \(p^\alpha\). Hence \(q^\mu \equiv 1 \pmod{p^\alpha}\).

4) Let \(\mathrm{O}\) be an element of \(\mathfrak{H}\) whose order is a power of \(q\). The elements of \(\mathfrak{H}\) that commute with \(\mathrm{O}\) form a group \(\mathfrak{G}\) of order \(p^\varrho q^\sigma\). We can choose \(\mathrm{O}\) so that \(\varrho > 0\). For otherwise \(\mathfrak{H}\) would contain no element whose order is divisible by \(p\) and \(q\), and so would contain
\[(q^\mu - 1)(p^\delta q^\mu + 1) + 1 = p^\delta q^{2\mu} - (p^\delta - 1)q^\mu\]
elements whose orders divide \(q^{2\mu}\). This number must be divisible by \(q^{2\mu}\). Hence we would have \(p^\delta \equiv 1 \pmod{q^\mu}\), whereas \(q^\mu \equiv 1 \pmod{p^\alpha}\).

\NFolio{F106}{198}Let \(\mathfrak{R}\) and \(\mathfrak{S}\) be two groups of orders \(p^\varrho\) and \(q^\sigma\) contained in \(\mathfrak{G}\), \(\mathfrak{B}\) a group of order \(q^{2\mu}\) divisible by \(\mathfrak{S}\), and \(B\) an invariant element of \(\mathfrak{B}\). Then \(B\) is contained in \(\mathfrak{G}\). So if \(\varrho = \alpha\), then \(\mathfrak{H}\) is composite. Let therefore \(0 < \varrho < \alpha\). \(B\) is not contained in the group \(\mathfrak{D}'\) of order \(p^\alpha q^\mu\), and so does not commute with \(\mathfrak{D}\), nor with \(\mathfrak{D}'\) either. Hence \(\mathfrak{R}\) is different from \(B^{-1}\mathfrak{R} B\). For otherwise \(\mathfrak{R} = B^{-1}\mathfrak{R} B\) would be contained in the two different groups \(\mathfrak{D}'\) and \(B^{-1}\mathfrak{D}'B\), whereas by the assumption we have made these have no divisor in common whose order is a power of \(p\). Consequently \(\mathfrak{G}\) contains several groups \(\mathfrak{R},\penalty300  \mathfrak{R}_1,\penalty300  \mathfrak{R}_2,\penalty300  \ldots\), and so \(q^\mu\) or \(q^{2\mu}\) of them. In the latter case we would have \(\sigma = 2\mu\), and \(\mathfrak{R}\) would commute with no element of \(\mathfrak{G}\) whose order is a power of \(q\). But since \(\mathfrak{R}\) commutes with \(\mathrm{O}\), \(\mathfrak{G}\) contains exactly \(q^\mu\) groups \(\mathfrak{R}\). No two of these are contained in \(\mathfrak{D}'\). For otherwise the greatest common divisor of \(\mathfrak{G}\) and \(\mathfrak{D}'\) would also contain two, and so \(q^\mu\), and so all the groups \(\mathfrak{R}\). Consequently \(\mathfrak{D}'\) would contain the group \(B\mathfrak{R} B^{-1}\), and \(\mathfrak{R}\) would be contained in the two different groups \(\mathfrak{D}'\) and \(B^{-1}\mathfrak{D}'B\).

So if \(\mathfrak{R}_\varkappa\) is contained in \(\mathfrak{D}'_\varkappa\), the \(q^\mu\) groups \(\mathfrak{D}'_\varkappa\) are all different from one another. Now \(\mathrm{O}\) commutes with \(\mathfrak{R}_\varkappa\), and so also with \(\mathfrak{D}'_\varkappa\), because otherwise the two groups \(\mathfrak{D}'_\varkappa\) and \(\mathrm{O}^{-1}\mathfrak{D}'_\varkappa\mathrm{O}\) would be different and both divisible by \(\mathfrak{R}_\varkappa\). Consequently \(\mathrm{O}\) is contained in \(\mathfrak{D}'_\varkappa\), and so in all groups conjugate to \(\mathfrak{D}'\), and hence \(\mathfrak{H}\) is not a simple group.

To prove the solvability of every group \(\mathfrak{H}\) of order \(p^\alpha q^2\), the arguments given under 1) and 2) are enough. For every group \(\mathfrak{B}\) of order \(q^2\) is commutative. So if \(\mathfrak{H}\) contains a group of order \(p^\alpha q\), then an element \(B\) of order \(q\) contained in it is an invariant element of every group \(\mathfrak{B}\) of order \(q^2\) divisible by \(B\).

With this the proof has been carried out by purely group-theoretic considerations, without any help from the theory of substitutions, that is, without using any representation of the group \(\mathfrak{H}\).

\UnitStart{F56}{1}{1903a. Characteristic Units of the Symmetric Group}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1903, pp.~328–358}
\NFolio{F56}{328}\ChapTitle{On the Characteristic Units of the Symmetric Group}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
In my paper \emph{\Go{en-F97}{Über die Charaktere der symmetrischen Gruppe}}, Sitzungsberichte 1900 (cited in what follows as \emph{Sym.}), I set up a polynomial in several variables whose expansion has as its coefficients the values of the \(k\) characters of the symmetric group \(\mathfrak{H}\) of degree \(n\) for a particular one of the \(k\) classes into which the \(h = n!\) substitutions of \(\mathfrak{H}\) fall. The \(k\) distinct characters \(\chi^{(\varkappa)}\) can be assigned to the \(k\) partitions of the number \(n\) into positive parts \(n = \varkappa_1 + \varkappa_2 + \cdots + \varkappa_\mu\). If the \(\varrho^{\mathrm{th}}\) class consists of all substitutions that contain \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\) cycles of degrees \(1,\penalty300  2,\penalty300  3,\penalty300  \cdots\), then each individual character \(\chi_\varrho\) appears as a polynomial in the numbers \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\). To the partition \(n = \varkappa'_1 + \varkappa'_2 + \cdots + \varkappa'_\nu\) associated with \((\varkappa)\) there corresponds the character \(\chi^{(\varkappa')}\) associated with \(\chi^{(\varkappa)}\). But this relation can be derived from the formula given for \(\chi_\varrho\) only by quite laborious considerations.

There is, then, a second representation of the \(k^2\) numbers \(\chi_\varrho^{(\varkappa)}\), entirely different from the one developed there. In this representation, for a particular one of the \(k\) classes, \(\chi^{(\varkappa)}\) appears as a function of the numbers \(\varkappa_1,\penalty300  \cdots \varkappa_\mu,\penalty300  \varkappa'_1,\penalty300  \cdots \varkappa'_\nu\) that is symmetric or alternating according as the substitutions of the class are even or odd. The way it depends on these numbers can be described and derived in a surprisingly simple way, and is stated in Theorems I, II, and III of \Go{en-F56-s8}{§ 8}. But it is unlikely to be easy to express it in explicit formulas, as with the first representation (cf. \Go{en-F56-s12}{§ 12}).

To each of the \(k\) characters \(\chi\) there corresponds a primitive representation of the group \(\mathfrak{H}\) by linear substitutions. But knowing the \(k\) values \(\chi_\varrho\) is not enough to find this representation; one must also calculate another system of \(h\) numbers, for which I introduce the name \emph{characteristic unit} for the group \(\mathfrak{H}\). From the \(h\) values that such a unit has for the \(h\) elements of \(\mathfrak{H}\) we can get directly the \(k\) values that the corresponding character \(\chi\) takes on the \(k\) classes of elements. One advantage \NFolio{F56}{329}of the method given here over the earlier one is that it gives a characteristic unit for every primitive representation of the symmetric group in the simplest way. As it turns out, the \(h\) linear substitutions of every primitive representation of the symmetric group can be chosen so that their coefficients are all rational numbers.

In \Go{en-F56-s1}{§ 1} and § \Go{en-F56-s2}{2} I set out the properties of characteristic units for a group in more detail than in my papers \emph{\Go{en-F93}{Über die Darstellungen der endlichen Gruppen durch lineare Substitutionen}}, Sitzungsberichte 1897 and 1899 (cited below as \emph{D.} I. and \emph{D.} II.). In \Go{en-F93-s2}{§ 2} I examine more closely the primitive units, the only ones I considered there. In \Go{en-F56-s3}{§ 3} I consider the units derived from units of a subgroup, and thus arrive at new proofs of the theorems I developed in my paper \emph{\Go{en-F94}{Über Relationen zwischen den Charakteren einer Gruppe und denen ihrer Untergruppen}}, Sitzungsberichte 1898 (cited below as \emph{Rel.}). In \Go{en-F94-s4}{§ 4} and § \Go{en-F94-s5}{5} I draw several consequences from my earlier representation of the characters of the symmetric group, and use them to derive the new representation in two different ways in \Go{en-F56-s6}{§ 6} and § \Go{en-F56-s8}{8}.

In the second part of the paper I take up the whole investigation afresh, give a derivation of the characters completely independent of the earlier one, develop the conceptual content of the new theory in \Go{en-F56-s7}{§ 7} and its formal content in \Go{en-F56-s9}{§§ 9}--\Go{en-F56-s11}{11}, and finally use this method in \Go{en-F56-s12}{§ 12} to calculate the values of the characters for several particular classes.

\Head{\SecMark{F56-s1}{§ 1}§ 1.}
Let \(R,\penalty300  S,\penalty300  T,\penalty300  \cdots\) be the elements of a group \(\mathfrak{H}\) of order \(h\), and let \((R),\penalty300  (S),\penalty300  (T),\penalty300  \cdots\) be matrices of the \(n^{\mathrm{th}}\) degree that form a group homomorphic to \(\mathfrak{H}\). If \(x_R,\penalty300  x_S,\penalty300  x_T,\penalty300  \cdots\) are then \(h\) independent variables, I call the matrix
\[(X) = (R)x_R + (S)x_S + (T)x_T + \cdots = \sum (R)x_R\]
the matrix \emph{corresponding} to this \emph{representation} of \(\mathfrak{H}\), or a \emph{matrix belonging} to the group \(\mathfrak{H}\). Let \(y_R,\penalty300  y_S,\penalty300  y_T,\penalty300  \cdots\) be a second system of \(h\) independent variables, and let\FA{q-F56-1-1}
\[z_T = \sum x_R y_S \qquad (RS = T), \tag{1.}\]
where \(R\) and \(S\) run through all the elements of \(\mathfrak{H}\) whose product is \(RS = T\). Then if \((Y) = \sum (R)y_R\) and \((Z) = \sum (R)z_R\), we have \((X)(Y) = (Z)\), \NFolio{F56}{330}and conversely this equation characterizes \((X)\) as a matrix belonging to \(\mathfrak{H}\). In my investigations (\emph{D.} I. and \emph{D.} II.) I confined myself to the case in which the determinants of the matrices \((R),\penalty300  (S),\penalty300  (T),\penalty300  \cdots\) are nonzero. But the methods I used also apply when this condition is not met (most simply by putting \((E)\) in normal form).

If the representation is \emph{primitive}, the determinant of the matrix \((X)\) is a \emph{prime factor} \(\Phi(x)\) of the group determinant \(|x_{RS^{-1}}|\). If \(n = f\) is the degree of \(\Phi\), then, departing from my earlier conventions, I denote the coefficient of \(u^{f-1}\) in \(\Phi(x + u\varepsilon)\), which I call the \emph{trace} of the prime function \(\Phi\), by \(\sum \chi(R^{-1})x_R\), and call \(\chi(R)\) the (simple) \emph{character} of \(\mathfrak{H}\) corresponding to the prime function \(\Phi\) or to the representation in question.

But if the representation is not primitive, an equivalent representation can be decomposed into a number of completely determined primitive representations. If the one corresponding to the character \(\chi^{(\lambda)}(R)\) occurs \(r_\lambda\) \((\geq 0)\) times among them, then the trace of the matrix \((X)\) is \(\sum \varphi(R^{-1})x_R\), where
\[\varphi(R) = \sum\limits_{\lambda} r_\lambda \chi^{(\lambda)}(R)\]
is a \emph{composite character} of \(\mathfrak{H}\). More suitably than before, I now use this name for a linear combination of the characters only when its coefficients are \emph{positive} \((\geq 0)\) integers, since only such a combination corresponds to a representation of \(\mathfrak{H}\).

I call a system of \(h\) quantities \(a_R\), not all zero and satisfying the conditions\FA{q-F56-1-2}
\[\sum a_R a_S = a_T \qquad (RS = T),\tag{2.}\]
a \emph{characteristic unit} for the group \(\mathfrak{H}\). The matrix of the \(h^{\mathrm{th}}\) degree \(A = (a_{RS^{-1}})\), like every matrix belonging to \(\mathfrak{H}\) for \(x_R = a_R\), satisfies the equation \(A^2 = A\). Its characteristic determinant
\[|u\varepsilon_{RS^{-1}} - a_{RS^{-1}}| = (u - 1)^n u^{h-n}\]
therefore breaks up entirely into linear elementary divisors, so \(n\) is the \emph{rank} of \(A\). Its trace is likewise
\[ha_E = n, \tag{3.}\]
since in a matrix the sum of the principal elements equals the sum of the characteristic roots. Thus if \(a_E = 0\), then \(A\) already satisfies the equation \(A = 0\). So for the numbers \(a_R\) not all \NFolio{F56}{331}to vanish it is necessary and sufficient that \(a_E\), and hence also the trace \(ha_E\), be nonzero.

The matrix of the \(h^{\mathrm{th}}\) degree \(X = (x_{RS^{-1}})\) is called the \emph{group matrix}, and the matrix \(\bar{X} = (x_{S^{-1}R})\) the \emph{antistrophic group matrix}. The matrices \(X\) and \(\bar{Y} = (y_{S^{-1}R})\) commute. If \(Z = XY\), then \(\bar{Z} = \bar{Y}\bar{X}\). So if \(A^2 = A\), then also \(\bar{A}^2 = \bar{A}\).

It follows from the equation \(XY = Z\) that \(X\bar{A} \ldotp Y\bar{A} = Z\bar{A}\), and hence
\[X\bar{A} = \bar{A}X = \bar{A}X\bar{A}\]
is a matrix belonging to the group \(\mathfrak{H}\) (\emph{D.} II, \Go{en-F96-s6}{§ 6}). Its trace is \(\sum\limits_{R,S} a_{S^{-1}R^{-1}S}\, x_R\), and consequently\FA{q-F56-1-4}
\[\varphi(R) = \sum\limits_{S} a_{S^{-1}RS} = \sum\limits_{\lambda} r_\lambda \chi^{(\lambda)}(R)\tag{4.}\]
is a composite character of \(\mathfrak{H}\). I call it the \emph{character determined by the unit \(a_R\).} If \(\varphi(R)\) is a simple character, I call the unit \(a_R\) \emph{primitive.} Since \(\varphi(E) = ha_E\),
\[n = \sum r_\lambda f^{(\lambda)}\tag{5.}\]
is the trace and also the rank of the matrix \(A\).

I showed in \emph{D.} II, \Go{en-F96-s5}{§ 5} how to find one unit, or more generally all the units, that determine a given simple character \(\chi(R)\), and how to use such a unit to find a primitive representation of \(\mathfrak{H}\) corresponding to the character \(\chi(R)\). These arguments also give the most general solution to the analogous problems for an arbitrary composite character \(\varphi(R)\). Mr. \textsc{Issai Schur} drew my attention to the fact that every unit generates a (simple or composite) character of \(\mathfrak{H}\).

If \(\chi(R)\) is a (simple) character of degree \(f\) with coefficient \(r\) in the sum \Go{en-q-F56-1-4}{(4.)}, then
\[\sum \varphi(R)\chi(S) = \frac{hr}{f} \chi(T) \qquad (RS = T).\]
If we further set\FA{q-F56-1-6}
\[\left(\frac{f}{h} \chi(RS^{-1})\right) = J, \tag{6.}\]
this matrix commutes with every group matrix and satisfies the equation \(J^2 = J\). (The unit \(\frac{f}{h}\chi(R)\) determines the character \(f\chi(R)\).) Hence \((AJ)^2 = AJ\) as well. So if we set
\[\sum a_R \chi(S) = \sum \chi(R)a_S = \frac{h}{f} b_T \qquad (RS = T),\tag{7.}\]
\NFolio{F56}{332}or more simply \(AJ = JA = B\), then \(b_R\) is also a unit. Furthermore,
\[\frac{h}{f} \sum\limits_{U} b_{U^{-1}TU} = \sum a_{U^{-1}RU} \chi(U^{-1}SU) = \sum a_{U^{-1}RU} \chi(S) = \sum \varphi(R)\chi(S),\]
and hence
\[\sum\limits_{S} b_{S^{-1}RS} = r\chi(R)\tag{8.}\]
is the character determined by this unit. In particular \(hb_E = rf\), so\FA{q-F56-1-9}
\[\sum\limits_{R} \chi(R^{-1})a_R = r\tag{9.}\]
is a \emph{positive} (\(\geq 0\)) integer, the coefficient of \(\chi(R)\) in the composite character \(\varphi(R)\) determined by \(A\).

If \(\varepsilon_E = 1\), but \(\varepsilon_R = 0\) when \(R\) is different from the principal element, then \(\varepsilon_R\) is a unit determining the character\FA{q-F56-1-10}
\[h\varepsilon_R = \sum\limits_{\lambda} f^{(\lambda)}\chi^{(\lambda)}(R).\tag{10.}\]
(\emph{\Go{en-F91}{Über Gruppencharaktere}}, \Go{en-F91-s3}{§ 3}, \Go{en-q-F91-3-5}{(5.)}, \Go{en-q-F91-3-6}{(6.)}). The matrix \(E = (\varepsilon_{RS^{-1}})\) is the principal matrix. But if \(A^2 = A\), then also \((E-A)^2 = E-A\). Therefore \(\varepsilon_R - a_R\) is a unit that determines the character
\[\sum (f^{(\lambda)} - r_\lambda)\chi^{(\lambda)}(R),\]
and consequently \(r_\lambda \leq f^{(\lambda)}\). Using the same methods that I used for primitive units in \emph{D.} II, \Go{en-F96-s5}{§ 5}, we thus arrive at the theorems:

I. \emph{If the unit \(A\) determines the composite character}
\[\sum\limits_{S} a_{S^{-1}RS} = \sum\limits_{\lambda} r_\lambda \chi^{(\lambda)}(R),\]
\emph{then the coefficient of \(\chi(R)\) in this sum is}
\[r = \sum\limits_{S} \chi(S^{-1})a_S,\]
\emph{a positive (\(\geq 0\)) integer that is \(\leq f\). The number \(ha_E = \sum r_\lambda f^{(\lambda)}\) is the trace and also the rank of the matrix \(A\).}

Two group matrices \(L\) and \(M\) are called \emph{equivalent} if a group matrix \(K\) with nonvanishing determinant \(|K| = |k_{RS^{-1}}|\) can be chosen so that \(K^{-1}LK = M\), \(LK = KM\).

II. \emph{Two characteristic units are equivalent if and only if they determine the same character.}

Let \(A\) be a unit, \(\chi\) a character of degree \(f\), \(\sum\limits_{S} \chi(S^{-1})a_S = r\), and \(J\) the matrix \Go{en-q-F56-1-6}{(6.)}. Then the following theorem holds:

III. \emph{If \(r = 0\), then \(AJ = 0\). But if \(r > 0\), then \(AJ = JA = B\), or}
\[\frac{f}{h} \sum\limits_{S} \chi(RS^{-1})a_S = b_R,\]
\emph{gives a unit as well, which determines the character \(r\chi(R)\).}

\NFolio{F56}{333}\emph{If \(A\) and \(AJ\) are equivalent, then \(AJ = A\). Conversely, if \(AJ = A\), then the character \(r\chi(R)\) determined by \(A\) is a multiple of a simple character, and \(rf = ha_E\) is the trace (the rank) of \(A\).}

\Head{\SecMark{F56-s2}{§ 2}§ 2.}
If the unit \(a_R\) determines the character \(\varphi(R)\), and another unit \(b_R\) determines the character
\[\sum\limits_{S} b_{S^{-1}RS} = \psi(R) = \sum s_\lambda \chi^{(\lambda)}(R),\]
then
\[\sum\limits_{R} \varphi(R^{-1})\psi(R) = h \sum\limits_{\lambda} r_\lambda s_\lambda = hm.\]
Now
\[\varphi(R) = \sum\limits_{S} a_{SRS^{-1}}, \qquad \psi(R) = \sum\limits_{T} b_{T^{-1}RT},\]
so (if we replace \(R\) by \(S^{-1}RS\))
\[hm = \sum\limits_{R,S,T} a_{R^{-1}} b_{T^{-1}S^{-1}RST}.\]
Now \(ST\) runs through the \(h\) elements \(S\) of \(\mathfrak{H}\), each \(h\) times. Thus
\[m = \sum\limits_{R,S} a_{R^{-1}} b_{S^{-1}RS} = \sum\limits_{R,S} a_{RS} b_{R^{-1}S^{-1}} = \sum\limits_{R} a_{R^{-1}} \psi(R) = \sum\limits_{R} b_{R^{-1}} \varphi(R)\]
is the trace of the matrix \(A\bar{B} = \bar{B}A\) and, since \((A\bar{B})^2 = (A\bar{B})\), also the rank of that matrix.

I now consider the case in which \(m = 1\), that is, since the numbers \(r_\lambda\) and \(s_\lambda\) are all \(\geq 0\), the case in which both \(\varphi\) and \(\psi\) contain the character \(\chi\) only once and have no other character in common. Then the matrix
\[A\bar{B} = (\sum\limits_{T} a_{RT^{-1}} b_{S^{-1}T})\]
has rank 1. So the determinants of order two in the matrix
\[c_{R,S} = \sum\limits_{T} a_{RT^{-1}} b_{ST} = \sum\limits_{T} a_{RTS} b_{T^{-1}} = \sum\limits_{T} a_{T^{-1}} b_{STR}\]
also vanish, hence
\[c_{E,E}\, c_{R,S} = c_{R,E}\, c_{E,S},\]
so
\[hc_{E,E} \sum\limits_{S} c_{R,S^{-1}} x_S = c_{R,E} h \sum\limits_{S} c_{E,S^{-1}} x_S = c_{R,E}\, z,\]
and therefore
\[c \sum\limits_{R,S} a_{PR^{-1}} x_{RS^{-1}} b_{SQ^{-1}} = z \sum\limits_{R} a_{PR^{-1}} b_{RQ^{-1}}\]
or\FA{q-F56-2-1}
\[c\, AXB = z\, AB, \tag{1.}\]
where \(c\) and \(z\) are the traces of \(AB\) and \(AXB\) (or \(BAX\)). If we set
\[\sum b_R a_S = d_T \qquad (RS = T),\]
\NFolio{F56}{334}then
\[z = h \sum\limits_{R} d_{R^{-1}} x_R \qquad (D = BA). \tag{2.}\]

If \(\chi'\) runs through the \(k-1\) characters of \(\mathfrak{H}\) other than \(\chi\), and we set
\[J' = \left(\frac{f'}{h} \chi'(RS^{-1})\right),\]
then by \Go{en-q-F56-1-10}{(10.)}, \Go{en-F56-s1}{§ 1}, \(J + \sum J' = E\). If \(\chi'\) does not occur in \(\varphi\) (or \(\psi\)), then \(AJ' = 0\) (or \(BJ' = 0\)). Since \(J'\) commutes with every group matrix, we thus always have \(ABJ' = 0\), and hence
\[AB = ABE = AB(J + \sum J') = ABJ = AJB.\]

Before drawing any further conclusions from this, I consider the case \(A = B\). Then
\[m = \sum\limits_{R,S} a_{RS} a_{R^{-1}S^{-1}} = \sum r_\lambda^2\]
is equal to \(1\) if and only if \(A\) is a primitive unit and \(\varphi = \chi\) is a simple character:

I. \emph{If \(a_E\) is nonzero and \(A^2 = A\), the necessary and sufficient condition for \(A\) to be a primitive unit is that the trace of \(A\bar{A}\) be \(1\):}\FA{q-F56-2-3}
\[\sum\limits_{R,S} a_{R^{-1}} a_{S^{-1}RS} = \sum\limits_{R,S} a_{RS} a_{R^{-1}S^{-1}} = 1. \tag{3.}\]

The trace of \(A^2 = A\) is \(f\). If \(B = A\), then \(D = BA = A\). Hence by \Go{en-q-F56-2-1}{(1.)}\FA{q-F56-2-4}
\[fAXA = xA, \tag{4.}\]
where
\[x = h \sum a_{R^{-1}} x_R\tag{5.}\]
is the trace of \(AX\). Consequently \(f(AX)^2 = x(AX)\). So if \(x\) is nonzero, then \(\frac{f}{x} AX\) is a unit with trace \(f\). Since \(JA = A\), we have \(J(AX) = (AX)\), and hence \(\chi\) is the character determined by this unit.

II. \emph{If \(A\) is a primitive unit of rank \(f\), \(X\) is an arbitrary group matrix, and the trace \(x\) of the matrix \(AX\) is nonzero, then \(\frac{f}{x} AX\) (and \(\frac{f}{x} XA\)) is a unit equivalent to \(A\).}

I now return to the hypotheses above. Since \(\varphi\) contains the character \(\chi\) only once, \(AJ\) is a primitive unit, to which I apply Theorem II. So if the trace \(c\) of \((AJ)B = AB\) is nonzero, then \(\frac{f}{c} AJB\) is a unit equivalent to \(AJ\).

\NFolio{F56}{335}III. \emph{If the composite characters determined by the units \(A\) and \(B\) each contain the character \(\chi\) of degree \(f\) only once and have no other character in common (or more briefly, if the trace of \(A\bar{B}\) satisfies}
\[\sum\limits_{R,S} a_{R^{-1}} b_{S^{-1}RS} = \sum\limits_{R,S} a_{RS} b_{R^{-1}S^{-1}} = 1\tag{6.}\]
\emph{), and if the trace \(c\) of \(AB\) is nonzero, then}
\[\frac{f}{c} AB \left(= \frac{f}{z} AXB\right)\]
\emph{is a unit determining the character \(\chi\). But if \(c = 0\), then either \(AB = 0\) or \(BA = 0\).}

If \(Y\) is an arbitrary group matrix, then by \Go{en-q-F56-2-4}{(4.)}
\[fA(YX)A = zA,\]
where \(z\) is the trace of \(AYX\) or \(XAY\). Hence
\[fX(AYXA)Y = zXAY, \qquad f(XAY)^2 = zXAY.\]
So if \(z\) is nonzero, \(\frac{f}{z} XAY\) is a unit determining the character \(\chi\). The methods used above now give the following:

Let \(A,\penalty300  A',\penalty300  A'',\penalty300  \cdots\) be several units, \(\varphi,\penalty300  \varphi',\penalty300  \varphi'',\penalty300  \cdots\) the composite characters they determine, and let \(AA'A'' \cdots = B\). If \(\varphi,\penalty300  \varphi',\penalty300  \varphi'',\penalty300  \cdots\) do not all have a character \(\chi\) in common, then \(B = 0\). If they have only one character \(\chi\) in common, and \(\chi\) occurs only once in one of these expressions, then \(\frac{f}{b} B\) is a unit determining the character \(\chi\), provided the trace \(b\) of \(B\) is nonzero.

The following theorem is a special case of the theorem that \(\frac{f}{z} XAY\) is a unit equivalent to \(A\):

IV. \emph{If \(a_R\) is a primitive unit, \(P\) and \(Q\) are two fixed elements, and, provided \(a_{PQ}\) is nonzero, we set}
\[a_E\, a_{PRQ} = a_{PQ}\, b_R,\]
\emph{then \(b_R\) is a unit equivalent to \(a_R\). But if \(a_{PQ} = 0\) and \(a_{PRQ} = b_R\), then \(B^2 = 0\).}

If \(A\) is a primitive unit, then by \Go{en-q-F56-2-4}{(4.)}\FA{q-F56-2-7}
\[a_E \sum\limits_{T} a_{T^{-1}} a_{RTS} = a_R a_S. \tag{7.}\]

This equation, which becomes \Go{en-q-F56-1-2}{(2.)}, \Go{en-F56-s1}{§ 1}, when \(R = E\), encompasses, if \(a_E\) is nonzero, all the properties of the \emph{primitive} units \NFolio{F56}{336}and of the characters they determine. From it follows equation \Go{en-q-F56-2-3}{(3.)}, by which \Go{en-q-F56-1-4}{(4.)}, \Go{en-F56-s1}{§ 1}, is a (simple) character of degree \(f = ha_E\).

Thus equation \Go{en-q-F56-2-4}{(4.)} characterizes \(A\) as a primitive unit, provided \(x\) in it is a linear function of the \(h\) variables \(x_R\) in which the coefficient of \(x_E\) is \(f\).

We can verify directly that the unit \(\frac{f}{x} AX\) determines the character \(\chi\) by using formula \emph{D.} II, \Go{en-F96-s5}{§ 5} \Go{en-q-F96-5-12}{(12.)}, which is easily derived from \Go{en-q-F56-2-7}{(7.)}: by \Go{en-q-F56-1-2}{(2.)}, \Go{en-F56-s1}{§ 1}, we have
\[a_{PS^{-1}QS} = \sum\limits_{T} a_{T^{-1}} a_{TPS^{-1}QS}.\]
Summing over \(S\) and replacing \(S\) on the right by \(STP\), we get by \Go{en-q-F56-2-7}{(7.)}
\[\sum\limits_{S} a_{PS^{-1}QS} = \sum\limits_{S,T} a_{T^{-1}} a_{S^{-1}QSTP} = \frac{h}{f} \sum\limits_{S} a_{S^{-1}QS} a_P,\]
hence
\[a_E \sum\limits_{S} a_{PS^{-1}QS} = a_P \sum\limits_{S} a_{S^{-1}QS}, \tag{8.}\]
or, if \(\chi\) is the character determined by \(a_R\),
\[\sum\limits_{S} a_{PS^{-1}QS} = \frac{h}{f} a_P \chi(Q). \tag{9.}\]
This formula also holds when (and only when) \Go{en-q-F56-1-4}{(4.)}, \Go{en-F56-s1}{§ 1}, is a multiple of the (simple) character \(\chi\).

We can also arrive at formula \Go{en-q-F56-2-4}{(4.)} by the transformation of the group matrix that I used in \emph{D.} II, \Go{en-F96-s5}{§ 5}.

\Head{\SecMark{F56-s3}{§ 3}§ 3.}
Let \(\mathfrak{G}\) be a group of order \(g\) contained in \(\mathfrak{H}\), let \(a_P\) be a characteristic unit for \(\mathfrak{G}\), and let \(\psi(P)\) be the character it determines. Then
\[\sum a_P a_Q = a_T \qquad (PQ = T),\]
where \(P\), \(Q\), \(T\) are elements of \(\mathfrak{G}\). If we set \(a_R = 0\) when \(R\) is an element of \(\mathfrak{H}\) not contained in \(\mathfrak{G}\), then also
\[\sum a_R a_S = a_T \qquad (RS = T),\]
where \(R\), \(S\), \(T\) are elements of \(\mathfrak{H}\). For if \(RS\) is an element of \(\mathfrak{G}\), either both \(R\) and \(S\) belong to \(\mathfrak{G}\) or neither does. But if \(T\) does not belong to \(\mathfrak{G}\), then \(a_T = 0\), and since \(R\) and \(S\) are then not both in \(\mathfrak{G}\), for every term of the sum we also have \(a_R a_S = 0\).

Consequently
\[\sum\limits_{S} a_{S^{-1}RS} = \varphi(R)\]
\NFolio{F56}{337}is a composite character of \(\mathfrak{H}\). If \(R\) belongs to the \(\varrho\)\textsuperscript{th} class of conjugate elements in \(\mathfrak{H}\), then \(S^{-1}RS\) takes each of the \(h_\varrho\) elements of this class as its value \(\frac{h}{h_\varrho}\) times. If \(\mathfrak{G}\) contains no element of this class, then \(\varphi(R) = 0\). Otherwise
\[\frac{h_\varrho}{h} \varphi(R) = \sum\limits_{(\varrho)} a_P,\]
where \(P\) runs through the distinct elements of the \(\varrho\)\textsuperscript{th} class contained in \(\mathfrak{G}\). But then \(Q^{-1}PQ\) also runs through them if \(Q\) is any fixed element of \(\mathfrak{G}\). Therefore
\[\sum\limits_{P} a_P = \sum\limits_{P} a_{Q^{-1}PQ}, \qquad g \sum\limits_{P} a_P = \sum\limits_{P,Q} a_{Q^{-1}PQ} = \sum\limits_{P} \psi(P),\]
and consequently
\[\varphi(R) = \frac{h}{gh_\varrho} \sum\limits_{(\varrho)} \psi(P), \qquad g\varphi(R) = \sideset{}{'}\sum\limits_{S} \psi(S^{-1}RS) \qquad (S^{-1}RS < \mathfrak{G}). \tag{1.}\]
The last sum runs only over the elements \(S\) of \(\mathfrak{H}\) for which \(S^{-1}RS < \mathfrak{G}\), that is, for which the conjugate is contained in \(\mathfrak{G}\); the first runs over the distinct elements contained in \(\mathfrak{G}\) that belong to the \(\varrho\)\textsuperscript{th} class.

If \(\chi(R)\) is a (simple) character of degree \(f\) of \(\mathfrak{H}\), and \(P\) once again runs through the \(g\) elements of \(\mathfrak{G}\), then by \Go{en-q-F56-1-9}{(9.)}, \Go{en-F56-s1}{§ 1},
\[\sum\limits_{P} \chi(P^{-1}) a_P = r\tag{2.}\]
is a positive integer. Hence
\[gr = \sum\limits_{P,Q} \chi(Q^{-1}P^{-1}Q) a_{Q^{-1}PQ} = \sum\limits_{P,Q} \chi(P^{-1}) a_{Q^{-1}PQ},\]
and consequently\FA{q-F56-3-3}
\[\sum\limits_{P} \psi(P^{-1}) \chi(P) = gr, \tag{3.}\]
where \(0 \leq r \leq f\). I arrived at these results in a different way in \emph{Rel.} \Go{en-F94-s1}{§ 1} and \Go{en-F94-s3}{3}.

Then by Theorem III, \Go{en-F56-s1}{§ 1}, if \(r > 0\),\FA{q-F56-3-4}
\[b_R = \frac{f}{h} \sum\limits_{P} a_{P^{-1}} \chi(PR)\tag{4.}\]
is a characteristic unit for \(\mathfrak{H}\) determining the character \(r\chi(R)\).

I. \emph{If \(\chi(R)\) is a character of degree \(f\) for the group \(\mathfrak{H}\) of order \(h\), and \(a_P\) is a characteristic unit for a subgroup \(\mathfrak{G}\) of \(\mathfrak{H}\), then}
\[\sum\limits_{P} a_{P^{-1}} \chi(P) = r\]
\emph{is a positive integer that is \(\leq f\). If it is nonzero, then}
\[\frac{f}{h} \sum\limits_{P} a_{P^{-1}} \chi(PR)\]
\emph{is a characteristic unit for \(\mathfrak{H}\) determining the character \(r\chi(R)\).}

\NFolio{F56}{338}Let \(h = gn\) and
\[\mathfrak{H} = A_0\mathfrak{G} + A_1\mathfrak{G} + \cdots + A_{n-1}\mathfrak{G} = \mathfrak{G}A_0^{-1} + \mathfrak{G}A_1^{-1} + \cdots + \mathfrak{G}A_{n-1}^{-1}.\]
If we choose \(ga_P = \psi(P)\) to be a linear character of \(\mathfrak{G}\), then
\[\left(\sum\limits_{P} \psi(P^{-1}) x_{APB^{-1}}\right)\]
is a matrix belonging to \(\mathfrak{H}\), and consequently (\emph{Rel.} \Go{en-F94-s3}{§ 3}) the determinant of the \(n\)\textsuperscript{th} order is\FA{q-F56-3-5}
\[\left|\sum\limits_{P} \psi(P^{-1}) x_{APB^{-1}}\right| = \Pi \Phi^r \qquad (A, B = A_0, A_1, \cdots A_{n-1}). \tag{5.}\]
The product runs over the \(k\) prime factors \(\Phi\) of the group determinant of \(\mathfrak{H}\). If the character \(\chi\) corresponds to the prime function \(\Phi\), then, as a comparison of the traces shows, formula \Go{en-q-F56-3-3}{(3.)} gives the exponent \(r\) of \(\Phi\).

So if we can choose the subgroup \(\mathfrak{G}\) and its linear character \(\psi\) so that one of the exponents is \(r = 1\), then the unit \(b_R\) determines a \emph{simple} character \(\chi(R)\). We can therefore find a corresponding primitive representation of \(\mathfrak{H}\) in which the elements of the matrices \((R)\), \((S)\), \((T)\), \(\cdots\) of the \(f\)\textsuperscript{th} degree contain no irrationalities other than the periods of roots of unity occurring in the values of \(\psi(P)\) and \(\chi(R)\). This follows also from the remark I made in \emph{D.} I at the end of \Go{en-F56-s3}{§ 3}.

Let \(\mathfrak{P}\) and \(\mathfrak{Q}\) be two subgroups of \(\mathfrak{H}\), let \(P\) \((Q)\) be a variable element of \(\mathfrak{P}\) \((\mathfrak{Q})\), and let \(a_P\) \((b_Q)\) be a characteristic unit for \(\mathfrak{P}\) \((\mathfrak{Q})\). If we then set \(a_R = 0\) \((b_R = 0)\) when \(R\) is not contained in \(\mathfrak{P}\) \((\mathfrak{Q})\), then \(A\) and \(B\) are two characteristic units for \(\mathfrak{H}\). The elements of the matrix \(AB = \frac{c}{f} C\) are
\[\frac{c}{f} c_R = \sum a_P b_Q;\]
the sum runs over all elements \(P\) and \(Q\) of the groups \(\mathfrak{P}\) and \(\mathfrak{Q}\) that satisfy the condition \(PQ = R\). So if \(R\) does not belong to the complex \(\mathfrak{P}\mathfrak{Q}\), then \(c_R = 0\).

I now assume that \(\mathfrak{P}\) and \(\mathfrak{Q}\) are relatively prime. Then an element \(R\) of the complex \(\mathfrak{P}\mathfrak{Q}\) can be put in the form \(PQ\) in only one way. Hence
\[c_{PQ} = \frac{f}{c} a_P b_Q. \tag{6.}\]
The trace of \(AB\),
\[c = h a_E b_E,\tag{7.}\]
\NFolio{F56}{339}is therefore nonzero. Let \(\varphi\) and \(\psi\) be the composite characters of \(\mathfrak{H}\) determined by \(A\) and \(B\). If they have only one character \(\chi\) in common and one of them contains \(\chi\) only once, then by Theorem III, \Go{en-F56-s2}{§ 2}, \(C\) is a primitive unit of \(\mathfrak{H}\) that determines the character \(\chi\). In particular this holds if the trace of \(A\bar{B}\) is 1, so that \(\varphi\) and \(\psi\) both contain the character \(\chi\) only once. This trace is
\[\sum\limits_{R,S} a_S b_{R^{-1}S^{-1}R} = \sum\limits_{P,R} a_P b_{R^{-1}P^{-1}R} = \sum a_P b_Q;\]
the sum runs over the elements \(P\) and \(Q\) of the groups \(\mathfrak{P}\) and \(\mathfrak{Q}\) that satisfy the condition \(R^{-1}PRQ = E\). So if\FA{q-F56-3-8}
\[\sum a_P b_Q = 1 \qquad (R^{-1}PRQ = E), \tag{8.}\]
then \(C\) is always a primitive unit of \(\mathfrak{H}\).

\Head{\SecMark{F56-s4}{§ 4}§ 4.}
The characters of the symmetric group \(\mathfrak{H}\) of degree \(n\) and order \(h = n!\) follow from the formula (\emph{Sym.} \Go{en-F97-s2}{§ 2}, \Go{en-q-F97-2-2}{(2.)})\FA{q-F56-4-1}
\[s_1^\alpha s_2^\beta s_3^\gamma \cdots \Delta(x_1, \cdots x_m) = \sum [\lambda_1, \cdots \lambda_m] \chi_\varrho^{(\lambda)} x_1^{\lambda_1} \cdots x_m^{\lambda_m}, \tag{1.}\]
in which
\[s_\varkappa = x_1^\varkappa + x_2^\varkappa + \cdots + x_m^\varkappa.\]
The \(\varrho\)\textsuperscript{th} of the \(k\) classes into which the elements of \(\mathfrak{H}\) fall consists of all substitutions containing \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\) cycles of orders \(1,\penalty300  2,\penalty300  3,\penalty300  \cdots\), so that
\[\alpha + 2\beta + 3\gamma + \cdots = n.\tag{2.}\]
The \(\lambda\)\textsuperscript{th} character \(\chi^{(\lambda)}\) is determined by the \(m\) distinct numbers \(\lambda_1, \cdots \lambda_m\) satisfying the condition\FA{q-F56-4-3}
\[\lambda_1 + \lambda_2 + \cdots + \lambda_m = n + \frac{1}{2} m (m-1).\tag{3.}\]
The number \(m\) can be chosen arbitrarily. But if formula \Go{en-q-F56-4-1}{(1.)} is to give all \(k\) characters of \(\mathfrak{H}\), then we must have \(m \geq n\). The numbers \(\lambda_1, \cdots \lambda_m\) vary with the choice of \(m\) (\emph{Sym.} \Go{en-F97-s4}{§ 4}). If \(r\) of these numbers are \(\geq m\), namely \(m + a_1, \cdots m + a_r\), and the \(m - r\) numbers that are \(< m\), together with the \(r\) numbers
\[m - 1 - b_1, \cdots m - 1 - b_r,\]
make up the \(m\) numbers \(0,\penalty300  1,\penalty300  \cdots m-1\), then the \(2r\) numbers of the characteristic\FA{q-F56-4-4}
\[\left(\begin{array}{cccc} b_1 & b_2 & \cdots & b_r \\ a_1 & a_2 & \cdots & a_r \end{array}\right), \tag{4.}\]
arranged so that
\[a_1 > a_2 > \cdots > a_r, \qquad b_1 > b_2 > \cdots > b_r,\]
are independent of the choice of \(m\). Or we can arrange the numbers \(\lambda_1, \cdots \lambda_m\) so that \(\lambda_1 < \lambda_2 < \cdots < \lambda_m\), \NFolio{F56}{340}and let\FA{q-F56-4-5}
\[\varkappa_1 \geq \varkappa_2 \geq \ldots \geq \varkappa_\mu > 0\tag{5.}\]
be the \(\mu\) nonzero numbers among
\[\lambda_m - m + 1 \geq \lambda_{m-1} - m + 2 \geq \cdots \geq \lambda_3 - 2 \geq \lambda_2 - 1 \geq \lambda_1.\]
Then these \(\mu\) numbers, which satisfy the condition\FA{q-F56-4-6}
\[\varkappa_1 + \varkappa_2 + \cdots + \varkappa_\mu = n,\tag{6.}\]
are independent of the choice of \(m\). At the same time \(\mu\) is the smallest admissible value of \(m\), and \(\mu - 1 = b_1\). Furthermore,
\[a_1 = \varkappa_1 - 1, \; a_2 = \varkappa_2 - 2, \cdots \; a_r = \varkappa_r - r\]
are those of the \(\mu\) numbers \(\varkappa_\varrho - \varrho\) that are \(\geq 0\), and the absolute values of those that are \(< 0\), together with \(b_1 + 1, \cdots b_r + 1\), make up the numbers \(1,\penalty300  2,\penalty300  \cdots \mu\).

For any two systems of integers, I say that
\[(\alpha_1, \alpha_2, \alpha_3, \cdots) > (\beta_1, \beta_2, \beta_3, \cdots), \tag{7.}\]
if the first nonzero difference among \(\alpha_1 - \beta_1,\penalty300  \alpha_2 - \beta_2,\penalty300  \alpha_3 - \beta_3,\penalty300  \cdots\) is positive. If the two systems do not have the same number of entries, complete them with zeros so that those differences can be formed.

The number \(n\) can be partitioned in \(k\) ways into parts satisfying conditions \Go{en-q-F56-4-5}{(5.)}. Let us assign these partitions the ordinal numbers \(0,\penalty300  1,\penalty300  \cdots k-1\) so that the ordinal number \(\alpha\) of the partition \(\alpha_1 + \alpha_2 + \cdots\) is smaller than the ordinal number \(\beta\) of \(\beta_1 + \beta_2 + \cdots\) if \((\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots) > (\beta_1,\penalty300  \beta_2,\penalty300  \cdots)\), for example:
\[(0): n, \quad (1): (n-1) + 1, \quad (2): (n-2) + 2, \quad (3): (n-2) + 1 + 1.\]
If partition \Go{en-q-F56-4-6}{(6.)} has ordinal number \(\varkappa\), let \(\chi^{(\varkappa)}\) be the corresponding character. I divide the \(n\) symbols permuted by the permutations of \(\mathfrak{H}\) in any way into \(\mu\) parts of \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_\mu\) symbols each. All permutations of \(\mathfrak{H}\) that permute only the symbols of each part among themselves form a group \(\mathfrak{P}_\varkappa\) of order \(p_\varkappa = \varkappa_1! \varkappa_2! \cdots \varkappa_\mu!\). To the \(\mu\) numbers \(\varkappa_1, \cdots \varkappa_\mu\) of the characteristic \((\varkappa)\) I will, when necessary, add another \(m - \mu\) numbers \(\varkappa_{\mu+1} = \cdots = \varkappa_m = 0\), without changing the meaning of this characteristic. I denote the number \(\mu\) of nonzero numbers \(\varkappa_1, \cdots \varkappa_m\) by \(\varkappa'_1\). Then \(\varkappa'_1\) is the number of \emph{transitive} (symmetric) groups into which \(\mathfrak{P}_\varkappa\) decomposes.

If we denote the determinant of the \(m\)\textsuperscript{th} order
\[\left| x_\mu^{\lambda_1}, x_\mu^{\lambda_2}, \cdots x_\mu^{\lambda_m} \right| \qquad (\mu = 1, 2, \cdots m)\]
\NFolio{F56}{341}by \(D_{\lambda_1, \lambda_2, \cdots \lambda_m}\), then solving equations \Go{en-q-F56-4-1}{(1.)}, when \(\lambda_1 < \lambda_2 < \cdots < \lambda_m\), gives
\[\frac{D_{\lambda_1, \lambda_2, \cdots \lambda_m}}{D_{0, 1, \cdots m-1}} = \sum\limits_{\varrho} \frac{h_\varrho}{h} \chi_\varrho^{(\lambda)} s_1^\alpha s_2^\beta s_3^\gamma \cdots,\]
where \((\lambda)\) denotes the characteristic \Go{en-q-F56-4-3}{(3.)} and
\[\frac{h}{h_\varrho} = 1^\alpha \alpha! \, 2^\beta \beta! \, 3^\gamma \gamma! \cdots.\tag{8.}\]
Replacing \(\lambda_m,\penalty300  \lambda_{m-1},\penalty300  \cdots \lambda_1\) by \(\lambda_1 + m - 1,\penalty300  \lambda_2 + m - 2,\penalty300  \cdots \lambda_m\) gives\FA{q-F56-4-9}
\[\frac{D_{\lambda_1+m-1, \lambda_2+m-2, \cdots \lambda_m}}{D_{m-1, m-2, \cdots 0}} = \sum\limits_{\varrho} \frac{h_\varrho}{h} \chi_\varrho^{(\lambda)} s_1^\alpha s_2^\beta s_3^\gamma \cdots, \tag{9.}\]
where \((\lambda)\) now denotes the ordinal number of the partition
\[n = \lambda_1 + \lambda_2 + \cdots + \lambda_m \qquad (\lambda_1 \geq \lambda_2 \geq \cdots \geq \lambda_m \geq 0).\tag{\(\lambda\)}\]

If \(p_\varrho^{(\varkappa)}\) is the number of substitutions of the \(\varrho\)\textsuperscript{th} class contained in \(\mathfrak{P}_\varkappa\), then, if \(m \geq \varkappa'_1\), \(\frac{h p_\varrho^{(\varkappa)}}{p_\varkappa h_\varrho}\) is the coefficient of \(x_1^{\varkappa_1} x_2^{\varkappa_2} \cdots x_m^{\varkappa_m}\) in the expansion of \(s_1^\alpha s_2^\beta s_3^\gamma \cdots\) (\emph{Sym.} \Go{en-F97}{§ 1}). Hence
\[s_1^\alpha s_2^\beta s_3^\gamma \cdots = \sum\limits_{(\varkappa)} \frac{h p_\varrho^{(\varkappa)}}{p_\varkappa h_\varrho} \, S(x_1^{\varkappa_1} x_2^{\varkappa_2} \cdots x_m^{\varkappa_m}).\]
Here \(S\) is a symmetric function of \(x_1, \cdots x_m\), the sum of all the \emph{distinct} terms obtained from \(x_1^{\varkappa_1} \cdots x_m^{\varkappa_m}\) by all permutations of \(x_1, \cdots x_m\). I now set
\[\sum\limits_{\varrho} p_\varrho^{(\varkappa)} \chi_\varrho^{(\lambda)} = p_\varkappa r_{\varkappa\lambda},\]
or more simply, if \(P_\varkappa\) runs through the \(p_\varkappa\) elements of the group \(\mathfrak{P}_\varkappa\),\FA{q-F56-4-10}
\[\sum\limits_{\mathfrak{P}_\varkappa} \chi^{(\lambda)}(P_\varkappa) = p_\varkappa r_{\varkappa\lambda}. \tag{10.}\]
By \Go{en-q-F56-3-3}{(3.)}, \Go{en-F56-s3}{§ 3}, \(r_{\varkappa\lambda}\) is then a positive integer, for example \(r_{k-1,\lambda} = f_\lambda\), and by \Go{en-q-F56-4-9}{(9.)} we have\FA{q-F56-4-11}
\[\frac{D_{\lambda_1+m-1, \lambda_2+m-2, \cdots \lambda_m}}{D_{m-1, m-2, \cdots 0}} = \sum\limits_{\varkappa} r_{\varkappa\lambda} \, S(x_1^{\varkappa_1} x_2^{\varkappa_2} \cdots x_m^{\varkappa_m}). \tag{11.}\]
In this polynomial I arrange the terms so that \(x_1^{\alpha_1} x_2^{\alpha_2} \cdots x_m^{\alpha_m}\) stands before \(x_1^{\beta_1} x_2^{\beta_2} \cdots x_m^{\beta_m}\) if \((\alpha_1,\penalty300  \alpha_2 \cdots) > (\beta_1,\penalty300  \beta_2 \cdots)\). Then the first term in the numerator of the fraction \Go{en-q-F56-4-11}{(11.)} is \(x_1^{\lambda_1+m-1} x_2^{\lambda_2+m-2} \cdots x_m^{\lambda_m}\), and in the denominator it is \(x_1^{m-1} x_2^{m-2}, \cdots x_m^0\), so in the quotient it is \(x_1^{\lambda_1} x_2^{\lambda_2} \cdots x_m^{\lambda_m}\). Hence (\textsc{Issai Schur}, \emph{Dissertation}, § 22)\FA{q-F56-4-12}
\[r_{\varkappa\lambda} = 0 \quad (\varkappa < \lambda) \quad , \quad r_{\lambda\lambda} = 1, \tag{12.}\]
when \((\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots) > (\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots)\).

\NFolio{F56}{342}Now if in formula \Go{en-q-F56-3-5}{(5.)}, \Go{en-F56-s3}{§ 3}, \(\mathfrak{G} = \mathfrak{P}_\varkappa\), \(h = p_\varkappa n\), then\FA{q-F56-4-13}
\[D_\varkappa = \left| \sum\limits_{\mathfrak{P}_\varkappa} x_{APB^{-1}} \right| = \prod\limits_{\lambda} \Phi_\lambda^{r_{\varkappa\lambda}} \qquad (A, B = A_0, A_1, \cdots A_{n-1}), \tag{13.}\]
where \(\Phi_\lambda\) is the prime function corresponding to the character \(\chi^{(\lambda)}\). So in the decomposition of \(D_\varkappa\) we do not find \(\Phi_{\varkappa+1}, \cdots \Phi_{k-1}\), but only \(\Phi_0, \Phi_1 \cdots \Phi_\varkappa\), with \(\Phi_\varkappa\) (and \(\Phi_0\)) occurring to exactly the first power. For example, \(D_0 = \Phi_0\), \(D_1 = \Phi_0 \Phi_1\), and for \(n = 3\) we have \(D_2 = \Phi_0 \Phi_1^2 \Phi_2\), while for \(n = 4\) we have \(D_2 = \Phi_0 \Phi_1 \Phi_2\), \(D_3 = \Phi_0 \Phi_1^2 \Phi_2 \Phi_3\), \(D_4 = \Phi_0 \Phi_1^3 \Phi_2^2 \Phi_3^3 \Phi_4\).

\Head{\SecMark{F56-s5}{§ 5}§ 5.}
Among the \(\mu\) positive numbers of the partition
\[n = \alpha_1 + \alpha_2 + \cdots + \alpha_\mu \qquad (\alpha_1 \geq \alpha_2 \geq \cdots \geq \alpha_\mu > 0),\tag{\(\alpha\)}\]
let \(\beta_1\) be the number that are \(\geq 1\), \(\beta_2\) the number that are \(\geq 2\), and in general \(\beta_\sigma\) the number that are \(\geq \sigma\). Or let \(\beta_1 = \mu\), and among those \(\mu\) numbers let there be \(\beta_1 - \beta_2\) that are equal to 1, \(\beta_2 - \beta_3\) that are equal to 2, and in general \(\beta_\sigma - \beta_{\sigma+1}\) that are equal to \(\sigma\). Then
\[n = (\beta_1 - \beta_2) + 2(\beta_2 - \beta_3) + 3(\beta_3 - \beta_4) + \cdots,\]
and so
\[n = \beta_1 + \beta_2 + \cdots + \beta_\nu \qquad (\beta_1 \geq \beta_2 \geq \cdots \geq \beta_\nu > 0). \tag{\(\beta\)}\]

If \(\alpha_\varrho \geq \sigma\), then also \(\alpha_1 \geq \alpha_2 \geq \cdots \geq \alpha_\varrho \geq \sigma\). Hence for the number of entries \(\alpha_1, \alpha_2 \cdots \alpha_\mu\) that are \(\geq \sigma\), we have \(\beta_\sigma \geq \varrho\). If \(\beta = \beta_\sigma\), then \(\alpha_\beta\) is the last of the numbers \(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots \alpha_\mu\) that is \(\geq \sigma\). Thus if \(\alpha_\varrho < \sigma\), then \(\alpha_\beta > \alpha_\varrho\), and consequently \(\beta < \varrho\). So each of the two inequalities
\[\alpha_\varrho \geq \sigma \quad , \quad \beta_\sigma \geq \varrho\tag{1.}\]
follows from the other, and the same holds for
\[\alpha_\varrho < \sigma \quad , \quad \beta_\sigma < \varrho. \tag{2.}\]

So among the \(\nu\) numbers \(\beta_1,\penalty300  \beta_2,\penalty300  \cdots \beta_\nu\) there are \(\alpha_\varrho\) that are \(\geq \varrho\). The two partitions \((\alpha)\) and \((\beta)\) are called \emph{associated partitions} of the number \(n\). We also always have\FA{q-F56-5-3}
\[\alpha_\varrho + \beta_\sigma \gtrless \varrho + \sigma - 1. \tag{3.}\]

Conversely, inequalities \Go{en-q-F56-5-3}{(3.)}, together with equations
\[\alpha_1 = \nu \quad , \quad \beta_1 = \mu,\tag{4.}\]
determine the \(\nu\) numbers \(\beta_1,\penalty300  \beta_2,\penalty300  \cdots \beta_\nu\) when \(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots \alpha_\mu\) are given, and conversely. For the \(\mu + \nu\) numbers
\[\alpha_1 - 1, \alpha_2 - 2, \cdots \; \alpha_\mu - \mu, \; -\beta_1, \; -\beta_2 + 1, \cdots \; -\beta_\nu + \nu - 1\tag{5.}\]
are all distinct, the greatest is \(\alpha_1 - 1 = \nu - 1\), and the smallest is \(-\beta_1 = -\mu\); so, apart from their order, they \NFolio{F56}{343}coincide with the \(\mu + \nu\) consecutive numbers \(\nu - 1,\penalty300  \nu - 2,\penalty300  \cdots 0,\penalty300  -1,\penalty300  \cdots -\mu\) (\emph{Sym.} \Go{en-F97-s6}{§ 6}, \Go{en-q-F97-6-4}{(4.)}).

Let \((\varkappa)\) and \((\lambda)\) be two other associated partitions. Then for \(r_{\alpha\varkappa}\) actually to occur in the formula
\[\frac{D_{\varkappa_1+m-1, \varkappa_2+m-2, \cdots \varkappa_m}}{D_{m-1, m-2, \cdots 0}} = \sum r_{\alpha\varkappa} \, S(x_1^{\alpha_1} x_2^{\alpha_2} \cdots x_m^{\alpha_m}),\]
we must have \(m \geq \lambda_1\) and \(m \geq \beta_1\). So if \(m = \lambda_1\), then all the numbers \(r_{\alpha\varkappa}\) for which \(\beta_1 \leq \lambda_1\) occur in the expansion. But then \(\varkappa_m > 0\), so the left-hand side is divisible by \(x_1 x_2 \cdots x_m\). Consequently \(r_{\alpha\varkappa} = 0\) if \(\alpha_m = 0\), that is, if \(\beta_1 < m \; (= \lambda_1)\).

So the only terms on the right-hand side are those for which \(\beta_1 = \lambda_1 \; (= m)\), and hence \(\alpha_m > 0\), so we can divide both sides by \(x_1 x_2 \cdots x_m\). Of the numbers \(\varkappa_m,\penalty300  \varkappa_{m-1},\penalty300  \cdots\), there are \(\lambda_1 - \lambda_2\) equal to 1. If \(\lambda_1 - \lambda_2 > 0\), set \(x_m = 0\), cancel \(x_1 x_2 \cdots x_{m-1}\) from the fraction, then set \(x_{m-1} = 0\), cancel \(x_1 x_2 \cdots x_{m-2}\), and so on; finally set \(x_{\lambda_2+1} = 0\) and cancel \(x_1 x_2 \cdots x_{\lambda_2}\). None of the symmetric functions \(S\) occurring in the sum becomes identically zero in the process, and if \(m\) now denotes \(\lambda_2\), we get
\[\frac{D_{\varkappa_1+m-2, \varkappa_2+m-3, \cdots \varkappa_m-1}}{D_{m-1, m-2, \cdots 0}} = \sum r_{\alpha\varkappa} \, S(x_1^{\alpha_1-1} x_2^{\alpha_2-1} \cdots x_m^{\alpha_m-1}).\]
Since \(\varkappa_m > 1\), the left-hand side is divisible by \(x_1 x_2 \cdots x_m\). Consequently \(r_{\alpha\varkappa} = 0\) if \(\alpha_m = 1\), that is, if \(\beta_2 < m \; (= \lambda_2)\). Continuing in this way, we see that \(r_{\alpha\varkappa} = 0\) whenever \((\beta_1,\penalty300  \beta_2,\penalty300  \beta_3,\penalty300  \cdots) < (\lambda_1,\penalty300  \lambda_2,\penalty300  \lambda_3,\penalty300  \cdots)\). So if \((\varkappa)\) and \((\lambda)\) are now two arbitrary partitions and \((\varkappa')\) and \((\lambda')\) the partitions associated with them, then (cf. \textsc{Schur}, \emph{Dissertation}, § 20)
\[r_{\varkappa\lambda} = 0 \qquad (\varkappa' > \lambda'), \tag{6.}\]
when \((\varkappa'_1,\penalty300  \varkappa'_2,\penalty300  \cdots) < (\lambda'_1,\penalty300  \lambda'_2,\penalty300  \cdots)\).

If the substitution \(R\) consists of \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta,\penalty300  \cdots\) cycles of degrees \(1,\penalty300  2,\penalty300  3,\penalty300  4,\penalty300  \cdots\), then
\[\vartheta(R) = (-1)^{\beta + \delta + \cdots}\tag{7.}\]
is the character \(\chi^{(k-1)} = \chi^{(0')}\) associated with the principal character. If \((\varkappa')\) is the partition associated with \((\varkappa)\), then (\emph{Sym.} \Go{en-F97-s6}{§ 6})
\[\chi^{(\varkappa')}(R) = \chi^{(\varkappa)}(R) \, \vartheta(R)\tag{8.}\]
is the character associated with \(\chi^{(\varkappa)}\), and
\[\Phi_{\varkappa'}(x_R) = \Phi_\varkappa(\vartheta(R) \, x_R)\tag{9.}\]
is the corresponding prime function.

\NFolio{F56}{344}If \(Q\) runs through the elements of the group \(\mathfrak{Q}_\varkappa = \mathfrak{P}_{\varkappa'}\), then, as in formula \Go{en-q-F56-4-13}{(13.)}, \Go{en-F56-s4}{§ 4},
\[\left|\sum\limits_{\mathfrak{Q}_\varkappa} x_{AQB^{-1}}\right| = \prod\limits_{\lambda} \Phi_{\lambda'}^{r_{\varkappa'\lambda'}},\]
so if we replace \(x_R\) by \(\vartheta(R)x_R\), then
\[D'_\varkappa = \left|\sum\limits_{\mathfrak{Q}_\varkappa} \vartheta(Q) x_{AQB^{-1}}\right| = \prod\limits_{\lambda} \Phi_{\lambda}^{r_{\varkappa'\lambda'}}. \tag{10.}\]

In this product only \(\Phi_\varkappa,\penalty300  \Phi_{\varkappa+1},\penalty300  \cdots \Phi_{k-1}\) occur, with \(\Phi_\varkappa\) (and \(\Phi_{k-1}\)) to the first power. Consequently \(\Phi_\varkappa\) is the greatest common divisor of \(D_\varkappa\) and \(D'_\varkappa\).

\Head{\SecMark{F56-s6}{§ 6}§ 6.}
If \(P = P_\varkappa\) is an element of the group \(\mathfrak{P} = \mathfrak{P}_\varkappa\) of order \(p = p_\varkappa\), we get a characteristic unit \(a_P\) for \(\mathfrak{P}\) by setting \(p a_P = 1\). If \(Q = P_{\varkappa'}\) is an element of the group \(\mathfrak{Q} = \mathfrak{Q}_\varkappa = \mathfrak{P}_{\varkappa'}\) of order \(q = p_{\varkappa'}\), we get a characteristic unit \(b_Q\) for \(\mathfrak{Q}\) by setting \(q b_Q = \vartheta(Q)\). If, further, \(a_R = 0\) (\(b_R = 0\)) when \(R\) does not belong to \(\mathfrak{P}\) (\(\mathfrak{Q}\)), then \(A\) and \(B\) are two characteristic units for \(\mathfrak{H}\). If \((\varkappa')\) is the partition associated with \((\varkappa)\), we can choose the group \(\mathfrak{Q}\) to be relatively prime to \(\mathfrak{P}\) (\Go{en-F56-s7}{§ 7}). Then and only then do I call \(\mathfrak{P}\) and \(\mathfrak{Q}\) \emph{associated subgroups} of \(\mathfrak{H}\).

If the unit \(b_R\) determines the character
\[\psi(R) = \sum r_\lambda \chi^{(\lambda)}(R),\]
then by \Go{en-q-F56-1-9}{(9.)}, \Go{en-F56-s1}{§ 1},
\[q r_\lambda = q \sum\limits_{R} b_{R^{-1}} \chi^{(\lambda)}(R) = \sum\limits_{Q} \vartheta(Q) \chi^{(\lambda)}(Q) = \sum\limits_{Q} \chi^{(\lambda')}(Q),\]
and since \(Q = P_{\varkappa'}\) runs through the \(q = p_{\varkappa'}\) elements of the group \(\mathfrak{P}_{\varkappa'}\), it follows from \Go{en-q-F56-4-10}{(10.)}, \Go{en-F56-s4}{§ 4}, that \(r_\lambda = r_{\varkappa'\lambda'}\). Thus\FA{q-F56-6-1}
\[\varphi(R) = \sum\limits_{\lambda} r_{\varkappa\lambda} \chi^{(\lambda)}(R) \quad , \quad \psi(R) = \sum\limits_{\lambda} r_{\varkappa'\lambda'} \chi^{(\lambda)}(R)\tag{1.}\]
are the characters of \(\mathfrak{H}\) determined by \(A\) and \(B\). Since \(r_{\varkappa\varkappa} = r_{\varkappa'\varkappa'} = 1\), each contains the character \(\chi = \chi^{(\varkappa)}\) once. Since, moreover, \(r_{\varkappa\lambda} = 0\) when \(\varkappa < \lambda\), and \(r_{\varkappa'\lambda'} = 0\) when \(\varkappa > \lambda\), they have no character other than \(\chi\) in common.

By the formulas developed at the end of \Go{en-F56-s3}{§ 3}, we therefore get a unit \(C\) of \(\mathfrak{H}\) determining the character \(\chi\) by setting \(c_R = 0\) if \(R\) does not belong to the complex \(\mathfrak{P}\mathfrak{Q}\), and otherwise setting
\[c_{PQ} = \frac{f a_P b_Q}{h a_E b_E},\]
that is,\FA{q-F56-6-2}
\[c_{PQ} = \frac{f}{h} \vartheta(Q). \tag{2.}\]

\NFolio{F56}{345}There is a more contrived way to use the results of \Go{en-F56-s4}{§§ 4} and \Go{en-F56-s5}{5}, by forming the sums
\[\sum\limits_{\lambda} r_{\varkappa\lambda} r_{\varkappa'\lambda'} \frac{\chi^{(\lambda)}(R)}{f^{(\lambda)}}, \qquad \sum\limits_{\lambda} \frac{1}{f^{(\lambda)}} r_{\varkappa\lambda} r_{\varkappa'\lambda'}^2.\tag{3.}\]
I will not pursue it here.

But we can also reach result \Go{en-q-F56-6-2}{(2.)} without assuming any of the formulas developed in \Go{en-F56-s4}{§ 4} and § \Go{en-F56-s5}{5} beyond the equation \(r_{\varkappa\varkappa} = 1\). This uses a property of associated subgroups, to whose derivation I now turn.

\Head{\SecMark{F56-s7}{§ 7}§ 7.}
Let \((\alpha)\) and \((\beta)\) be two associated partitions
\[n = \alpha_1 + \alpha_2 + \cdots + \alpha_\mu = \beta_1 + \beta_2 + \cdots + \beta_\nu,\]
and let
\[\begin{array}{cccccccc} a_{11} & a_{12} & \cdots & \cdot & \cdot & \cdot & \cdot & a_{1,\alpha_1} \\ a_{21} & a_{22} & \cdots & \cdot & \cdot & a_{2,\alpha_2} & \cdot & \cdot \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{\mu 1} & a_{\mu 2} & \cdots & a_{\mu,\alpha_\mu} & \cdot & \cdot & \cdot & \cdot \end{array} \tag{\(\mathfrak{p}\)}\]
be the \(\mu = \beta_1\) systems of symbols permuted among themselves by the substitutions of \(\mathfrak{P}_\alpha = \mathfrak{P}\). Each horizontal line, or row, of this array (\emph{graph} in \textsc{Sylvester}'s terminology) contains the symbols of one part. Since \(\alpha_1 \geq \alpha_2 \geq \cdots \geq \alpha_\mu > 0\), each row contains at least as many (\(\geq\)) symbols as the next. The \(n\) symbols are also arranged in vertical lines, or columns, so that empty places occur only at the end of a row. The first column contains \(\mu = \beta_1\) symbols; the second contains fewer by the number of parts with only one symbol, hence \(\beta_1 - (\beta_1 - \beta_2) = \beta_2\), and so on. Interchanging rows and columns in \(\mathfrak{p}\) therefore gives the array
\[\begin{array}{cccccccc} a_{11} & a_{21} & \cdots & \cdot & \cdot & \cdot & \cdot & a_{\beta_1,1} \\ a_{12} & a_{22} & \cdots & \cdot & \cdot & a_{\beta_2,2} & \cdot & \cdot \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{1\nu} & a_{2\nu} & \cdots & a_{\beta_\nu,\nu} & \cdot & \cdot & \cdot & \cdot \end{array}. \tag{\(\mathfrak{q}\)}\]

If we use this division of the \(n\) symbols to form the group \(\mathfrak{P}_\beta = \mathfrak{Q}_\alpha = \mathfrak{Q}\), then \(\mathfrak{P}\) and \(\mathfrak{Q}\) are relatively prime. If we divide the \(n\) symbols in some other way into \(\nu\) systems of \(\beta_1,\penalty300  \beta_2,\penalty300  \cdots \beta_\nu\) symbols, say
\[\begin{array}{cccccccc} c_{11} & c_{21} & \cdots & \cdot & \cdot & \cdot & \cdot & c_{\beta_1,1} \\ c_{12} & c_{22} & \cdots & \cdot & \cdot & c_{\beta_2,2} & \cdot & \cdot \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ c_{1\nu} & c_{2\nu} & \cdots & c_{\beta_\nu,\nu} & \cdot & \cdot & \cdot & \cdot \end{array}, \tag{\(\mathfrak{q}'\)}\]
\NFolio{F56}{346}where the \(n\) symbols \(c_{\varrho\sigma}\) differ from the \(a_{\varrho\sigma}\) only in their arrangement and thus arise from them by a substitution
\[S = \begin{pmatrix} a_{\varrho\sigma} \\ c_{\varrho\sigma}\end{pmatrix},\]
then the group corresponding to this array is \(\mathfrak{Q}' = S^{-1}\mathfrak{Q} S\). Now if \(\mathfrak{Q}'\) is to be relatively prime to \(\mathfrak{P}\), any two symbols in the same row of \(\mathfrak{q}'\) must be in different rows of \(\mathfrak{p}\). For the \(\beta_1\) symbols of the first row of \(\mathfrak{q}'\) we must therefore choose one symbol from each of the \(\mu = \beta_1\) rows of \(\mathfrak{p}\): say, from the first row \(b_{11}\), from the second \(b_{21}, \cdots\), and from the \(\beta_1^{\mathrm{th}}\) \(b_{\beta_1,1}\). If we cross out these \(\mu\) symbols in \(\mathfrak{p}\), only \(\beta_2\) rows remain in \(\mathfrak{p}\), since the last \(\beta_1 - \beta_2\) rows disappear altogether. For the \(\beta_2\) symbols of the second row of \(\mathfrak{q}'\) we must therefore again choose one symbol from each of these \(\beta_2\) rows: say, from the first \(b_{12}\), from the second \(b_{22}, \cdots\), and from the \(\beta_2^{\mathrm{th}}\) \(b_{\beta_2,2}\). Thus, after the symbols in each row of \(\mathfrak{q}'\) have been suitably permuted, \(\mathfrak{q}'\) comes from interchanging rows and columns in an array
\[\begin{array}{cccccccc} b_{11} & b_{12} & \cdots & \cdot & \cdot & \cdot & \cdot & b_{1,\alpha_1} \\ b_{21} & b_{22} & \cdots & \cdot & \cdot & b_{2,\alpha_2} & \cdot & \cdot \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ b_{\mu 1} & b_{\mu 2} & \cdots & b_{\mu,\alpha_\mu} & \cdot & \cdot & \cdot & \cdot \end{array} \tag{\(\mathfrak{p}''\)}\]
formed from \(\mathfrak{p}\) by suitably rearranging the symbols in each row of \(\mathfrak{p}\). Hence
\[P = \begin{pmatrix} a_{\varrho\sigma} \\ b_{\varrho\sigma}\end{pmatrix}\]
is a substitution of the group \(\mathfrak{P}\). If we now interchange rows and columns in \(\mathfrak{p}''\), we get an array \(\mathfrak{q}''\) corresponding to the group \(P^{-1}\mathfrak{Q} P\). But \(\mathfrak{q}'\) comes from this array by permuting the symbols in each row of \(\mathfrak{q}''\) in a certain way. Hence
\[P^{-1}QP = \begin{pmatrix} b_{\varrho\sigma} \\ c_{\varrho\sigma}\end{pmatrix}\]
is a substitution of the group \(P^{-1}\mathfrak{Q} P\). Consequently,
\[S = \begin{pmatrix} a_{\varrho\sigma} \\ c_{\varrho\sigma} \end{pmatrix} = \begin{pmatrix} a_{\varrho\sigma} \\ b_{\varrho\sigma} \end{pmatrix} \begin{pmatrix} b_{\varrho\sigma} \\ c_{\varrho\sigma} \end{pmatrix} = P(P^{-1}QP) = QP.\]

Conversely, if \(S = QP\) is an element of the complex \(\mathfrak{Q}\mathfrak{P}\), then \(\mathfrak{P} = P^{-1}\mathfrak{P} P\) and \(S^{-1}\mathfrak{Q} S = P^{-1}\mathfrak{Q} P\) are relatively prime, because \(\mathfrak{P}\) and \(\mathfrak{Q}\) are relatively prime. This gives the theorem on which the whole development rests:

\NFolio{F56}{347}I. \emph{If \(\mathfrak{P}\) and \(\mathfrak{Q}\) are associated groups, then \(R^{-1}\mathfrak{P} R\) is also associated with \(\mathfrak{Q}\), and hence relatively prime to \(\mathfrak{Q}\), if and only if \(R = PQ\) belongs to the complex \(\mathfrak{P}\mathfrak{Q}\).}

If \(R\) does not belong to the complex \(\mathfrak{P}\mathfrak{Q}\), then \(R^{-1}\mathfrak{P} R\) and \(\mathfrak{Q}\) have a substitution in common, and since their transitive constituents are symmetric groups, they also have a transposition \(T\) in common.

Another proof, which I will not go into here, rests on the theorem:

\emph{If the elements of the symmetric group \(\mathfrak{H}\) that commute with \(\mathfrak{P}\) form the group \(\mathfrak{P}'\), and if \(\mathfrak{D}\) is the greatest common divisor of \(\mathfrak{P}'\) and \(\mathfrak{Q}\), then \(\mathfrak{P}' = \mathfrak{P}\mathfrak{D} = \mathfrak{D}\mathfrak{P}\).}

If we now use \(\mathfrak{Q}\) for any one of the groups \(\mathfrak{P}_\beta\) corresponding to the partition \((\beta)\), we can also state the result above as follows:

II. \emph{Among the complexes}
\[\mathfrak{H} = \mathfrak{P}A\mathfrak{Q} + \mathfrak{P}B\mathfrak{Q} + \mathfrak{P}C\mathfrak{Q} + \cdots\]
\emph{into which the group \(\mathfrak{H}\) decomposes with respect to the double modulus \(\mathfrak{P}, \mathfrak{Q}\), there is one and only one that consists of \(pq\) distinct elements.}

The complex \(\mathfrak{P} A\mathfrak{Q}\) consists of \(\frac{pq}{a}\) distinct elements if \(a\) is the order of the greatest common divisor of the two groups \(A^{-1}\mathfrak{P} A\) and \(\mathfrak{Q}\). Thus one and only one of the numbers \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) is equal to \(1\). If it is \(a\), then \(A\mathfrak{Q} A^{-1} = \mathfrak{Q}'\) is a group associated with \(\mathfrak{P}\), and \(P^{-1}\mathfrak{Q}'P\) is the most general such group.

The array \(\mathfrak{p}\) gives a particularly clear picture of the meaning of the numbers that occur in the characteristic \Go{en-q-F56-4-4}{(4.)}, \Go{en-F56-s4}{§ 4}. The rank \(r\) of the partition \((\alpha)\) or \((\beta)\) is the number of symbols \(a_{11},\penalty300  a_{22},\penalty300  \cdots a_{rr}\) on the diagonal. To the right of the diagonal the first row has \(a_1\) symbols, the second \(a_2, \cdots\), the \(r^{\mathrm{th}}\) \(a_r\), and the subsequent rows none. To the left of the diagonal the first column has \(b_1\) symbols, the second \(b_2, \cdots\), the \(r^{\mathrm{th}}\) \(b_r\), and the subsequent columns none. The total number of symbols off the diagonal is (\emph{Sym.} \Go{en-F97-s4}{§ 4}, \Go{en-q-F97-4-7}{(7.)})
\[n - r = a_1 + a_2 + \cdots + a_r + b_1 + b_2 + \cdots + b_r.\]

If
\[\chi^{(\alpha)} = \chi \begin{pmatrix} b_1 & b_2 & \cdots & b_r \\ a_1 & a_2 & \cdots & a_r \end{pmatrix},\]
then (\emph{Sym.} \Go{en-F97-s6}{§ 6}, \Go{en-q-F97-6-6}{(6.)})
\[\chi^{(\beta)} = \chi \begin{pmatrix} a_1 & a_2 & \cdots & a_r \\ b_1 & b_2 & \cdots & b_r \end{pmatrix}.\]

\NFolio{F56}{348}\Head{\SecMark{F56-s8}{§ 8}§ 8.}
If \(A\), \(B\) and \(C\) denote the same matrices as in \Go{en-F56-s6}{§ 6}, then by Theorem III, \Go{en-F56-s2}{§ 2}, \(C\) is always a primitive unit of \(\mathfrak{H}\) if the trace of \(A\bar{B}\) is equal to 1. By \Go{en-q-F56-3-8}{(8.)}, \Go{en-F56-s3}{§ 3}, we therefore have to show that
\[\sum \vartheta(Q^{-1}) = \sum \vartheta(Q) = pq\]
when the sum is taken over all solutions of the equation
\[R^{-1}PR = Q.\]
For the \(h\) elements \(R\) I split the sum into \(h\) partial sums,
\[\sum\limits_{\mathfrak{R}} \vartheta(Q),\]
in which \(Q\) runs through the elements of the group \(\mathfrak{R}\) that is the greatest common divisor of \(R^{-1}\mathfrak{P} R\) and \(\mathfrak{Q}\). If \(R\) does not belong to the complex \(\mathfrak{P}\mathfrak{Q}\), then \(\mathfrak{R} = \mathfrak{R} T\) contains a transposition \(T\), and hence
\[\sum\limits_{\mathfrak{R}} \vartheta(Q) = \sum \vartheta(QT) = -\sum \vartheta(Q) = 0.\]
But if \(R\) is one of the \(pq\) elements of the complex \(\mathfrak{P}\mathfrak{Q}\), then \(\mathfrak{R}\) consists only of the principal element \(E\), and hence
\[\sum\limits_{\mathfrak{R}} \vartheta(Q) = 1.\]
This proves that the composite characters \(\varphi\) and \(\psi\) determined by the units \(A\) and \(B\) each contain a certain character \(\chi\) of \(\mathfrak{H}\) just once and have no other character in common. Using the equations \(r_{\varkappa\varkappa} = r_{\varkappa'\varkappa'} = 1\), we see from \Go{en-q-F56-6-1}{(1.)}, \Go{en-F56-s6}{§ 6}, that \(\chi = \chi^{(\varkappa)}\). Thus \(C\) determines the character
\[\chi_{\varrho} = \chi^{(\varkappa)}_{\varrho} = \sum\limits_{S} c_{S^{-1}RS} = \frac{h}{h_{\varrho}} \sum\limits_{(\varrho)} c_R,\]
where in the last sum \(R\) runs through the \(h_{\varrho}\) distinct elements of the \(\varrho\)\textsuperscript{th} class. Consequently,\FA{q-F56-8-1}
\[\frac{h_{\varrho}\chi_{\varrho}}{f} = \sum \vartheta(Q) \qquad (PQ = R). \tag{1.}\]
The sum runs over all solutions of the equation \(PQ = R\) as \(P\) runs through the elements of \(\mathfrak{P}\), \(Q\) through those of \(\mathfrak{Q}\), and \(R\) through the \(h_{\varrho}\) elements of the \(\varrho\)\textsuperscript{th} class. By replacing \(P\) by \(P^{-1}\) we can also write the condition of summation in the form \(PR = Q\), or, by replacing \(R\) by \(P^{-1}RP\), in the form \(RP = Q\). If a particular element \(Q\) of the group \(\mathfrak{Q}\) can be put in the form \(PR\) in several ways, it must be counted several times in the sum \Go{en-q-F56-8-1}{(1.)}.

\NFolio{F56}{349}The equation \(\sum c_{R^{-1}} c_R = c_E\) further gives
\[\frac{h}{f} = \sum \vartheta(QQ') \qquad (QP = P'Q'). \tag{2.}\]
The sum runs only over the elements \(R\) for which both \(R = P'Q'\) and \(R^{-1} = P^{-1}Q^{-1}\) hold, so that \(QP = P'Q'\). This leads to the following theorems, which contain some of what may be the most remarkable properties of the symmetric group and its characters:

I. \emph{If \(P\) and \(P'\) are variable elements of the group \(\mathfrak{P}\), and \(Q\) and \(Q'\) are variable elements of the associated group \(\mathfrak{Q}\), then the equation \(PQ = Q'P'\) has more solutions in which \(QQ'\) is even than solutions in which \(QQ'\) is odd. The excess is equal to \(\frac{h}{f}\).}

II. \emph{If \(P\) is a variable element of the group \(\mathfrak{P}\) and \(R\) a variable element of the \(\varrho\)\textsuperscript{th} class, then \(\frac{h_{\varrho}\chi_{\varrho}}{f}\) is the difference between the number of even and the number of odd substitutions among the \(PR\) (or \(RP\)) that belong to the group \(\mathfrak{Q}\) associated with \(\mathfrak{P}\).}

III. \emph{Let \(\zeta(R) = 0\) if \(R\) does not belong to the complex \(\mathfrak{P}\mathfrak{Q}\). But if \(R = PQ\), let \(\zeta(R) = +1\) or \(-1\) according as the substitution \(Q\) is even or odd. Then \(\frac{f}{h}\zeta(R)\) is a characteristic primitive unit for the symmetric group that determines the character \(\chi(R)\). If \(\mathfrak{P} = \mathfrak{P}_{\varkappa}\), then \(\chi = \chi^{(\varkappa)}\).}

Since \(\frac{f}{h}\zeta(R)\) is a unit determining the character \(\chi(R)\), Theorem III, \Go{en-F56-s1}{§ 1}, gives
\[\frac{h}{f}\zeta(R) = \sum\limits_{S} \zeta(S^{-1})\chi(SR) = \sum\limits_{P,Q} \zeta(P^{-1}Q^{-1})\chi(QPR),\]
and hence (cf. \emph{D.} II, \Go{en-F96-s5}{§ 5} \Go{en-q-F96-5-10}{(10.)})
\[\frac{h}{f}\zeta(R) = \sum\limits_{P,Q} \vartheta(Q)\chi(PRQ). \tag{3.}\]

Mr. A. \textsc{Young} investigated the properties of the function \(\zeta(R)\) defined in Theorem III in two papers well worth attention, \emph{On Quantitative Substitutional Analysis}, Proceedings of the London Math. Soc., vol. 33 and 34, cited below as \emph{Y.} I and \emph{Y.} II. But he did not recognize the relation of the function \(\zeta(R)\) to the character \(\chi(R)\) and the corresponding primitive representation of the symmetric group. It is only through this relation that his papers take on their proper significance, since otherwise most of the numerical coefficients in his formulas remain undetermined. The only number he actually calculated (\emph{Y.} II, 5) is the one I denote by \(f\) \NFolio{F56}{350}and call the degree of the character \(\chi\). But to judge from this exceedingly complicated calculation, it would be quite laborious to calculate all the values of the character \(\chi\) by the route he took (cf. \Go{en-F56-s12}{§ 12}).

Mr. A. \textsc{Young} uses the noncommutative hypercomplex numbers \(e_R\) that I introduced in \emph{D.} I, \Go{en-F93-s6}{§ 6}, whose multiplication law is \(e_R e_S = e_{RS}\), and writes simply \(R\) for \(e_R\), so that, for example, equation \Go{en-q-F56-1-1}{(1.)} \Go{en-F56-s1}{§ 1} reads
\[(\sum x_R R)\,(\sum y_R R) = \sum z_R R.\]
The expression he denotes by \(T_{\alpha_1, \alpha_2},\penalty300  \cdots\) is equal to \(\frac{h}{f^{(\alpha)}} \sum\limits_{R} \chi^{(\alpha)}(R)R\), and the number he denotes by \(A^{-\frac{1}{2}}\) is \(\frac{h}{f^{(\alpha)}}\).

I derive his results again here and simplify them considerably, chiefly by placing at the beginning of the development the theorem of \Go{en-F56-s7}{§ 7}, which gives conceptual expression to the whole system of formulas set out in \Go{en-F56-s9}{§ 9} and § \Go{en-F56-s11}{11}, whereas Mr. A. \textsc{Young} does not state it in full until the end (\emph{Y.} II, 15). It matters less that I forgo the use of hypercomplex quantities, since, convenient as they sometimes are, they do not always make the exposition clearer.

Once the characters of the symmetric group \(\mathfrak{H}\) have thus been determined afresh, independently of all earlier results and without using the results of \Go{en-F56-s4}{§§ 4} and \Go{en-F56-s5}{5}, I prove that they agree with the characters of \(\mathfrak{H}\) I calculated in full by another route. This also makes the calculation of \(f\) mentioned above (\emph{Y.} II, 5) unnecessary. Finally, in \Go{en-F56-s11}{§ 11}, I show that \(\frac{f}{h}\zeta(R)\) is a unit for \(\mathfrak{H}\). Mr. A. \textsc{Young} denotes the corresponding hypercomplex quantity \(\sum \zeta(R)R\) by \(G_1 \cdots G_h \Gamma'_1 \cdots \Gamma'_h\), or more simply by \(PN\). What he calls \(ATP\) and \(ATN\) are the units denoted in \Go{en-F56-s11}{§ 11} by \(\frac{f}{h} \sum \xi(R)R\) and \(\frac{f}{h} \sum \eta(R)R\).

\Head{\SecMark{F56-s9}{§ 9}§ 9.}
I. Let \(\mathfrak{P}\) and \(\mathfrak{Q}\) be two associated groups of orders
\[p = \alpha_1!\, \alpha_2! \cdots \alpha_{\mu}!\,, \qquad q = \beta_1!\, \beta_2! \cdots \beta_{\nu}!\,,\]
and let \(P\) be a variable element of \(\mathfrak{P}\) and \(Q\) a variable element of \(\mathfrak{Q}\).

The definition of the function \(\zeta(R)\) in Theorem III, \Go{en-F56-s8}{§ 8}, gives\FA{q-F56-9-1}
\[\zeta(PR) = \zeta(R)\,, \qquad \zeta(RQ) = \zeta(R)\zeta(Q). \tag{1.}\]

\NFolio{F56}{351}Furthermore, if \(A\) and \(B\) are arbitrary substitutions, then (\emph{Y.} II, 11)\FA{q-F56-9-2}
\[\sum\limits_{P} \zeta(APB) = \sum\limits_{P} \zeta(AP)\zeta(B), \quad \sum\limits_{Q} \zeta(Q)\zeta(AQB) = \sum\limits_{Q} \zeta(A)\zeta(Q)\zeta(QB). \tag{2.}\]
For if \(B = P_1 Q\) belongs to the complex \(\mathfrak{P}\mathfrak{Q}\), the first equation follows from \Go{en-q-F56-9-1}{(1.)}, because \(PP_1\) runs through the group \(\mathfrak{P} = \mathfrak{P} P_1\) as \(P\) does. But if it does not, then \(\zeta(B) = 0\) and the sum on the left vanishes as well. For the group \(B^{-1}\mathfrak{P} B = \mathfrak{P}'\) then has in common with \(\mathfrak{Q}\) a transposition \(Q\) for which \(\zeta(Q) = -1\). Thus, letting \(P'\) run through the group \(\mathfrak{P}' = \mathfrak{P}'Q\), we get from \Go{en-q-F56-9-1}{(1.)}
\[\sum\limits_{P'} \zeta(ABP') = \sum \zeta(ABP'Q) = \sum \zeta(ABP')\zeta(Q) = -\sum \zeta(ABP') = 0,\]
or, on setting \(P' = B^{-1}PB\), \(\sum\limits_{P} \zeta(APB) = 0\). We get the second equation \Go{en-q-F56-9-2}{(2.)} in the same way, or more simply by interchanging \(\mathfrak{P}\) and \(\mathfrak{Q}\), in which case the function \(\zeta(R)\) must be replaced by\FA{q-F56-9-3}
\[\zeta'(R) = \vartheta(R)\zeta(R^{-1}).\tag{3.}\]
In what follows, too, when two formulas can be obtained from one another in this way, I will prove only one of them.

II. Now let \(\mathfrak{H}\) be the symmetric group \(\mathfrak{P}_0\) or, for greater generality, a subgroup of \(\mathfrak{P}_0\) divisible by \(\mathfrak{P}\) or by \(\mathfrak{Q}\). Let \(h\) be its order, and let \(R\), \(S\), \(T\) be elements of \(\mathfrak{H}\), but let \(A\) and \(B\) be arbitrary elements of \(\mathfrak{P}_0\). According as \(\mathfrak{H}\) is divisible by \(\mathfrak{P}\) or by \(\mathfrak{Q}\), we then have\FA{q-F56-9-4}
\[\begin{aligned} \sum\limits_{R} \zeta(R^{-1}ARB) &= \sum\limits_{R} \zeta(R^{-1}AR)\zeta(B) \qquad (\mathfrak{H} > \mathfrak{P}). \\ \sum\limits_{S} \zeta(AS^{-1}BS) &= \sum\limits_{S} \zeta(A)\zeta(S^{-1}BS) \qquad (\mathfrak{H} > \mathfrak{Q}). \end{aligned} \tag{4.}\]

For if \(\mathfrak{H} > \mathfrak{P}\), so that \(\mathfrak{H} = \mathfrak{H} P\), the first sum is unchanged when we replace \(R\) by \(RP\). Summing then over \(P\), we get from \Go{en-q-F56-9-1}{(1.)} and \Go{en-q-F56-9-2}{(2.)}
\[p \sum\limits_{R} \zeta(R^{-1}ARB) = \sum\limits_{P,R} \zeta(R^{-1}ARPB) = \sum \zeta(R^{-1}ARP)\zeta(B) = p \sum \zeta(R^{-1}AR)\zeta(B).\]
The last step comes from replacing \(R\) again by \(RP^{-1}\).

III. Furthermore, if \(\mathfrak{H} > \mathfrak{P}\), then by \Go{en-q-F56-9-4}{(4.)}
\[\sum = \sum\limits_{R,S} \zeta(RSR^{-1}S^{-1}) = \sum \zeta(RSR^{-1})\zeta(S^{-1}).\]
Replacing \(S\) by \(SP\) and then summing over \(P\), we get from \Go{en-q-F56-9-1}{(1.)} and \Go{en-q-F56-9-2}{(2.)}
\[p \sum = \sum\limits_{P,R,S} \zeta(RSPR^{-1})\zeta(S^{-1}) = \sum \zeta(RSP)\zeta(R^{-1})\zeta(S^{-1}),\]
and if we now replace \(S\) again by \(SP^{-1}\),\NFolio{F56}{352}
\[\Sigma = \sum\limits_{R, S} \zeta(RS)\zeta(R^{-1})\zeta(S^{-1}).\]
If we now replace \(R\) by \(RP\), sum over \(P\), use formula \Go{en-q-F56-9-2}{(2.)}, and then replace \(R\) again by \(RP^{-1}\), we get
\[\Sigma = \sum\limits_{R, S} \zeta(R)\zeta(S)\zeta(R^{-1})\zeta(S^{-1}),\]
so that, if we set\FA{q-F56-9-5}
\[\sum\limits_{R} \zeta(R^{-1})\zeta(R) = \frac{h}{f},\tag{5.}\]
then\FA{q-F56-9-6}
\[\sum\limits_{R, S} \zeta(RSR^{-1}S^{-1}) = \left(\frac{h}{f}\right)^2. \tag{6.}\]
The same holds if \(\mathfrak{H} > \mathfrak{Q}\). If in the equation
\[\left(\frac{h}{f}\right)^2 = \sum\limits_{R, S} \zeta(S^{-1}RS)\zeta(R^{-1})\]
we replace \(R\) by \(T^{-1}RT\) and then \(S\) by \(T^{-1}S\), we get
\[\left(\frac{h}{f}\right)^2 = \sum\limits_{R, S} \zeta(S^{-1}RS)\zeta(T^{-1}R^{-1}T),\]
and summing over the \(h\) elements \(T\) of \(\mathfrak{H}\) gives
\[h\left(\frac{h}{f}\right)^2 = \sum\limits_{R} (\sum\limits_{S} \zeta(S^{-1}RS))(\sum\limits_{S} \zeta(S^{-1}R^{-1}S)).\]
If \(\mathfrak{H}\) is the symmetric group \(\mathfrak{P}_0\) or one of the groups \(\mathfrak{P}_\varkappa\), then \(R\) and \(R^{-1}\) are conjugate in \(\mathfrak{H}\), and consequently (\emph{Y.} I, 15, p. 136)
\[\sum\limits_{S} \zeta(S^{-1}RS) = \sum\limits_{S} \zeta(S^{-1}R^{-1}S).\]
But this equation holds even if \(R\) and \(R^{-1}\) are not conjugate. For by the definition of \(\zeta(R)\),
\[\sum\limits_{S} \zeta(S^{-1}RS) = \sum \vartheta(Q),\]
the sum extending over all solutions of the equation \(S^{-1}RS = PQ\) as \(S\) runs through the elements of \(\mathfrak{H}\), \(P\) through those of \(\mathfrak{P}\), and \(Q\) through those of \(\mathfrak{Q}\). Replacing \(S\) by \(SP^{-1}\) gives \(S^{-1}RS = QP\); replacing \(P\) by \(P^{-1}\) and \(Q\) by \(Q^{-1}\), with \(\vartheta(Q) = \vartheta(Q^{-1})\) unchanged, gives \(S^{-1}R^{-1}S = PQ\), which proves the assertion.

Thus
\[h\left(\frac{h}{f}\right)^2 = \sum\limits_{R} (\sum\limits_{S} \zeta(S^{-1}RS))^2.\]
The term of the sum corresponding to the element \(R = E\) is equal to \(h^2\). Consequently \(\frac{h}{f}\) is nonzero, one of the most important conclusions of the development.

\NFolio{F56}{353}IV. If we now set\FA{q-F56-9-7}
\[\sum\limits_{S} \zeta(S^{-1}RS) = \frac{h}{f} \chi(R), \tag{7.}\]
so that \(\chi(E) = f\), then\FA{q-F56-9-8}
\[\sum\limits_{R} \chi(R^{-1})\zeta(R) = h. \tag{8.}\]
The function \(\chi(R)\) is unchanged when \(R\) is replaced by an element \(S^{-1}RS\) conjugate to it in \(\mathfrak{H}\), or, equivalently,\FA{q-F56-9-9}
\[\chi(RS) = \chi(SR). \tag{9.}\]
Furthermore, if \(A\) and \(B\) are elements of \(\mathfrak{H}\), then
\[\frac{h}{f} \sum\limits_{S} \chi(AS^{-1}BS) = \sum\limits_{R, S} \zeta(R^{-1}AS^{-1}BSR) = \sum \zeta(R^{-1}ARS^{-1}BS)\]
(on replacing \(S\) by \(SR^{-1}\)), and consequently by \Go{en-q-F56-9-4}{(4.)} and \Go{en-q-F56-9-7}{(7.)},\FA{q-F56-9-10}
\[\sum\limits_{S} \chi(AS^{-1}BS) = \frac{h}{f} \chi(A)\chi(B). \tag{10.}\]
Finally, if \(\mathfrak{H} > \mathfrak{P}\), then
\[\frac{h}{f} \sum\limits_{P} \chi(P) = \sum\limits_{P, S} \zeta(S^{-1}PS) = \sum \zeta(S^{-1}P)\zeta(S) = p \sum\limits_{S} \zeta(S^{-1})\zeta(S)\]
(on replacing \(S\) by \(PS\)), so that\FA{q-F56-9-11}
\[\sum\limits_{P} \chi(P) = p \qquad (\mathfrak{H} > \mathfrak{P}), \tag{11.}\]
and likewise\FA{q-F56-9-12}
\[\sum\limits_{Q} \vartheta(Q)\chi(Q) = q \qquad (\mathfrak{H} > \mathfrak{Q}). \tag{12.}\]

By \emph{D.} I, \Go{en-F93-s1}{§ 1}, it follows from \Go{en-q-F56-9-9}{(9.)} and \Go{en-q-F56-9-10}{(10.)} that \(\chi(R)\) is proportional to a character of the group \(\mathfrak{H}\), and from \Go{en-q-F56-9-8}{(8.)} that the factor of proportionality is \(\pm 1\). By \Go{en-q-F56-3-3}{(3.)}, \Go{en-F56-s3}{§ 3}, \(\sum \chi(P)\) (or \(\sum \vartheta(Q)\chi(Q)\)) is positive or negative according as \(\chi\) or \(-\chi\) is a character. Thus \Go{en-q-F56-9-11}{(11.)} or \Go{en-q-F56-9-12}{(12.)} finally shows that \(\chi(R)\) is a character of \(\mathfrak{H}\). Hence \(\chi(E) = f\) is a positive integer that divides \(h\).

Formula \Go{en-q-F56-9-6}{(6.)} is contained in the formula
\[\sum p_\alpha \chi_\alpha = \frac{h}{f}\tag{13.}\]
(\emph{\Go{en-F91}{Über Gruppencharaktere}}, \Go{en-F91-s4}{§ 4}, \Go{en-q-F91-4-11}{(11.)} and \Go{en-q-F91-4-13}{(13.)}); for \(\frac{h p_\alpha}{h_\alpha}\) is the number of solutions of the equation \(ASR = RS\) in which \(A\) is a fixed element of the \(\alpha\)\textsuperscript{th} class and \(R\) and \(S\) are variable elements of \(\mathfrak{H}\).

\NFolio{F56}{354}\Head{\SecMark{F56-s10}{§ 10}§ 10.}
Now let \(\mathfrak{H}\) be the symmetric group of degree \(n\). To each of the \(k\) groups \(\mathfrak{P}_\varkappa\) there then corresponds a function \(\zeta^{(\varkappa)}(R)\) and a character \(\chi^{(\varkappa)}(R)\); but the former also depends on which of the conjugate groups \(S^{-1}\mathfrak{P} S\) is chosen for \(\mathfrak{P}_\varkappa\). If we order the \(k\) groups \(\mathfrak{P}_\varkappa\) as in \Go{en-F56-s4}{§ 4}, then when \(\varkappa < \lambda\),
\[(\varkappa_1, \varkappa_2, \varkappa_3, \cdots) > (\lambda_1, \lambda_2, \lambda_3, \cdots).\]
In that case \(\mathfrak{P}_\varkappa\) has a divisor, and hence a transposition, in common with the group \(\mathfrak{Q}_\lambda\) associated with \(\mathfrak{P}_\lambda\). For let \(\mathfrak{p}_\varkappa\) (\(\mathfrak{q}_\lambda\)) be the array corresponding to the group \(\mathfrak{P}_\varkappa\) (\(\mathfrak{Q}_\lambda\)) (\Go{en-F56-s7}{§ 7}). Then \(\mathfrak{q}_\lambda\) has \(\lambda_1\) rows, and the first row of \(\mathfrak{p}_\varkappa\) has \(\varkappa_1\) symbols. So if \(\lambda_1 < \varkappa_1\), at least one of those \(\lambda_1\) rows must contain two of these \(\varkappa_1\) symbols, and therefore \(\mathfrak{P}_\varkappa\) and \(\mathfrak{Q}_\lambda\) have a substitution in common. If \(\varkappa_1 = \lambda_1\) and none of the \(\lambda_1\) rows of \(\mathfrak{q}_\lambda\) contains two of the \(\varkappa_1\) symbols, then each contains exactly one of them. Put it at the beginning of each row, since \(\mathfrak{Q}_\lambda\) is unchanged when the symbols in each row of \(\mathfrak{q}_\lambda\) are rearranged arbitrarily. Then cross out the \(\varkappa_1\) symbols of the first row in \(\mathfrak{p}_\varkappa\), and cross out the same symbols in \(\mathfrak{q}_\lambda\), namely the \(\lambda_1\) symbols of the first column. Then
\[(\varkappa_2, \varkappa_3, \cdots) > (\lambda_2, \lambda_3, \cdots),\]
and the new array \(\mathfrak{p}'_\varkappa\) stands in the same relation to the new \(\mathfrak{q}'_\lambda\) as \(\mathfrak{p}_\varkappa\) did to \(\mathfrak{q}_\lambda\) before. The same reasoning therefore applies, and \(\mathfrak{P}_\varkappa\) and \(\mathfrak{Q}_\lambda\) have a transposition \(T\) in common (\emph{Y.} I, 15, p. 135).

Thus, if \(P_\varkappa\) is a variable element of the group \(\mathfrak{P}_\varkappa = \mathfrak{P}_\varkappa T\), then by \Go{en-q-F56-9-1}{(1.)}, \Go{en-F56-s9}{§ 9}, since \(T\) also belongs to the group \(\mathfrak{Q}_\lambda\),
\[\sum\limits_{P_\varkappa} \zeta^{(\lambda)}(P_\varkappa) = \sum \zeta^{(\lambda)}(P_\varkappa T) = \sum \zeta^{(\lambda)}(P_\varkappa)\zeta^{(\lambda)}(T) = -\sum \zeta^{(\lambda)}(P_\varkappa),\]
and hence
\[\sum\limits_{\mathfrak{P}_\varkappa} \zeta^{(\lambda)}(P_\varkappa) = 0 \qquad (\varkappa < \lambda). \tag{1.}\]
The division \(\mathfrak{p}_\varkappa\) for the group \(\mathfrak{P}_\varkappa\) can be chosen quite arbitrarily. Thus \(\mathfrak{P}_\varkappa\) can be replaced by \(S^{-1}\mathfrak{P}_\varkappa S\), so that in the sum \(P_\varkappa\) can be replaced by \(S^{-1}P_\varkappa S\). Summing then over \(S\), we get\FA{q-F56-10-2}
\[\sum\limits_{\mathfrak{P}_\varkappa} \chi^{(\lambda)}(P_\varkappa) = 0 \qquad (\varkappa < \lambda). \tag{2.}\]
By contrast, according to \Go{en-q-F56-9-11}{(11.)}, \Go{en-F56-s9}{§ 9},
\[\sum\limits_{\mathfrak{P}_\lambda} \chi^{(\lambda)}(P_\lambda) = p_\lambda\tag{3.}\]
is nonzero. Thus the \(k\) characters \(\chi^{(\varkappa)}(R)\) are all distinct, and the \(k\) characters of \(\mathfrak{H}\) have been determined in a way entirely independent of the earlier derivation.

\NFolio{F56}{355}But if we compare this result with the earlier one, we see that \(\chi^{(\lambda)}(R)\) is the character that was also assigned the number \(\lambda\) in \Go{en-F56-s4}{§ 4}. For if in formula \Go{en-q-F56-10-2}{(2.)} we set \(\varkappa\) equal in turn to \(0,\penalty300  1,\penalty300  2 \cdots\), then \(\varkappa = \lambda\) is the smallest value for which the left-hand side is nonzero. By \Go{en-q-F56-4-12}{(12.)}, \Go{en-F56-s4}{§ 4}, the character denoted there by \(\chi^{(\lambda)}(R)\) stands in the same relation to the groups \(\mathfrak{P}_0,\penalty300  \mathfrak{P}_1,\penalty300  \mathfrak{P}_2,\penalty300  \cdots\). If \((\varkappa')\) and \((\lambda')\) are the partitions associated with \((\varkappa)\) and \((\lambda)\), then \(\mathfrak{P}_{\lambda'} = \mathfrak{Q}_\lambda\) and \(\mathfrak{Q}_{\varkappa'} = \mathfrak{P}_\varkappa\) have a transposition in common, and from this we get, as above,
\[\sum\limits_{\mathfrak{P}_{\lambda'}} \chi^{(\varkappa')}(P_{\lambda'}) = 0 \qquad (\varkappa < \lambda),\]
or, in the notation introduced in \Go{en-q-F56-4-10}{(10.)}, \Go{en-F56-s4}{§ 4}, \(r_{\lambda'\varkappa'} = 0\). Thus
\[r_{\varkappa\lambda} = 0 \qquad (\varkappa' > \lambda'). \tag{4.}\]

\Head{\SecMark{F56-s11}{§ 11}§ 11.}
I now return to the notation and hypotheses of \Go{en-F56-s9}{§ 9} and will show that \(\frac{f}{h} \zeta(R)\) is a characteristic primitive unit for the group \(\mathfrak{H}\), that is, that (\emph{Y.} II, 5)\FA{q-F56-11-1}
\[\sum \zeta(R)\zeta(S) = \frac{h}{f} \zeta(T) \qquad (RS = T).\tag{1.}\]
By \Go{en-q-F56-9-7}{(7.)}, \Go{en-F56-s9}{§ 9}, it determines the character \(\chi(R)\). If \(\mathfrak{H} > \mathfrak{P}\), then in the sum
\[\Sigma = \sum\limits_{R} \zeta(R)\zeta(R^{-1}T)\]
we can replace \(R\) by \(P^{-1}R\). Summing then over \(P\), we get from \Go{en-q-F56-9-1}{(1.)} and \Go{en-q-F56-9-2}{(2.)}, \Go{en-F56-s9}{§ 9},
\[p\,\Sigma = \sum\limits_{P, R} \zeta(R)\zeta(R^{-1}PT) = \sum\limits_{P, R} \zeta(R)\zeta(R^{-1}P)\zeta(T) = p \sum\limits_{R} \zeta(R)\zeta(R^{-1})\zeta(T)\]
(on replacing \(R\) again by \(PR\)), and thus by \Go{en-q-F56-9-5}{(5.)}, \Go{en-F56-s9}{§ 9},
\[\Sigma = \frac{h}{f} \zeta(T).\]
If \(\mathfrak{H} > \mathfrak{Q}\), we get the same formula from \Go{en-q-F56-9-3}{(3.)}, \Go{en-F56-s9}{§ 9}, or by setting \(\Sigma = \sum\limits_{S} \zeta(TS^{-1})\zeta(S)\).

Formula \Go{en-q-F56-3-4}{(4.)}, \Go{en-F56-s3}{§ 3}, gives two other units \(\frac{f}{h} \xi(R)\) and \(\frac{f}{h} \eta(R)\) determining the character \(\chi(R)\). I will work out their relations to \(\frac{f}{h} \zeta(R)\). If, when \(\mathfrak{H} > \mathfrak{P}\), we set
\[p\xi(R) = \sum\limits_{P} \chi(RP),\]
\NFolio{F56}{356}then by \Go{en-q-F56-9-2}{(2.)}, \Go{en-F56-s9}{§ 9} and \Go{en-q-F56-11-1}{(1.)},
\[\frac{ph}{f}\,\xi(R)=\sum\limits_{P,S}\zeta(S^{-1}RPS)=\sum\limits_{P,S}\zeta(S)\zeta(S^{-1}RP)=\frac{h}{f}\sum\limits_{P}\zeta(RP),\]
and hence (\emph{Y}. II, 7)
\[p\xi(R)=\sum\limits_{P}\chi(RP)=\sum\limits_{P}\zeta(RP)\qquad(\mathfrak{H}>\mathfrak{P}).\tag{2.}\]
Likewise,
\[q\eta(R)=\sum\limits_{Q}\vartheta(Q)\chi(QR)=\sum\limits_{Q}\vartheta(Q)\zeta(QR)=\sum\limits_{Q}\zeta(Q^{-1}RQ)\qquad(\mathfrak{H}>\mathfrak{Q}).\tag{3.}\]
Thus \(p\,\xi(R)=\sum\vartheta(Q)\), the sum extending over all solutions of the equation \(Q=P'RP\). If \(r\) is the order of the greatest common divisor of the two groups \(R^{-1}\mathfrak{P} R\) and \(\mathfrak{P}\), then the complex \(\mathfrak{P} R\mathfrak{P}\) contains \(\frac{p^2}{r}\) distinct elements and represents each of them \(r\) times. Hence
\[\frac{p}{r}\,\xi(R)=\sum\vartheta(Q)\qquad(Q<\mathfrak{P}R\mathfrak{P}),\tag{4.}\]
the sum extending over the distinct elements \(Q\) of the group \(\mathfrak{Q}\) that belong to the complex \(\mathfrak{P} R\mathfrak{P}\). It is also clear from the original definition of \(\xi(R)\) that this function has the same value for all elements of the complex \(\mathfrak{P} R\mathfrak{P}\).

Likewise, if the greatest common divisor of \(R^{-1}\mathfrak{Q} R\) and \(\mathfrak{Q}\) has order \(r\), then
\[\frac{q}{r}\,\eta(R)=\vartheta(R)\sum\vartheta(P)\qquad(P<\mathfrak{Q}R\mathfrak{Q}).\tag{5.}\]

\Head{\SecMark{F56-s12}{§ 12}§ 12.}
The following observation simplifies the calculation of \(\chi\) by formula \Go{en-q-F56-8-1}{(1.)}, \Go{en-F56-s8}{§ 8}: If \(PR=Q\), then a symbol \(b\) left unchanged by the substitution \(R\) can be moved by neither \(P\) nor \(Q\). For if, say, \(P^{-1}\) takes the symbol \(b\) to \(a\), both \(PR\) and \(P\) replace \(a\) by \(b\). Thus \(a\) and \(b\) are in the same row of the table \(\mathfrak{p}\), so they are in different rows of \(\mathfrak{q}\). Hence \(Q\) cannot take \(a\) to \(b\), and we cannot have \(PR=Q\).

Thus, if \((\varrho)=(2)\) is the class of the \(h_2=\frac{1}{2}n(n-1)\) transpositions of the symmetric group \(\mathfrak{H}\), then for a given transposition \(R\) the equation \(PQ=R\) can have only the two solutions \(P=R\), \(Q=E\) and \(P=E\), \(Q=R\). In the first case \(\vartheta(Q)=+1\), in the second \(\vartheta(Q)=-1\). Consequently \(\frac{h_2\chi_2}{f}\) is the difference between the numbers of transpositions in \(\mathfrak{P}\) and in \(\mathfrak{Q}\).

Of the numbers \(\beta_1,\penalty300 \beta_2,\penalty300 \cdots\beta_\nu\), \(\alpha_1-\alpha_2\) are equal to 1, \(\alpha_2-\alpha_3\) are equal to 2, and so on. Thus, if \(F(x)\) is an arbitrary function, \NFolio{F56}{357}then
\[F(\beta_1)+F(\beta_2)+\cdots+F(\beta_\nu)=(\alpha_1-\alpha_2)F(1)+(\alpha_2-\alpha_3)F(2)+\cdots+(\alpha_{\mu-1}-\alpha_\mu)F(\mu-1)+\alpha_\mu F(\mu),\]
or
\[\begin{aligned}\sum F(\beta)&=\alpha_1F(1)+\alpha_2\bigl(F(2)-F(1)\bigr)+\alpha_3\bigl(F(3)-F(2)\bigr)+\cdots+\alpha_\mu\bigl(F(\mu)-F(\mu-1)\bigr)\\&=\sum\alpha_\varrho\bigl(F(\varrho)-F(\varrho-1)\bigr)+\alpha_1F(0).\end{aligned}\tag{1.}\]
Hence\FA{q-F56-12-2}
\[\frac{h_2\chi_2}{f}=\sum\limits_{\alpha}\frac{1}{2}\alpha(\alpha-1)-\sum\limits_{\beta}\frac{1}{2}\beta(\beta-1)=\sum\limits_{\varrho}(\varrho-1)(\beta_\varrho-\alpha_\varrho),\tag{2.}\]
or\FA{q-F56-12-3}
\[\frac{h_2\chi_2}{f}=\sum\limits_{\alpha}\frac{1}{2}\alpha(\alpha-1)-\sum\limits_{\varrho}(\varrho-1)\alpha_\varrho.\tag{3.}\]

The last formula occurs in another connection as early as Mr. A. \textsc{Hurwitz}'s \emph{Über \textsc{Riemann}’sche Flächen mit gegebenen Verzweigungspunkten} \textup{[On Riemann Surfaces with Given Branch Points]}, Math. Ann. vol. 39. Its meaning is clearer in the form \Go{en-q-F56-12-2}{(2.)}.

Among the numbers \(\alpha_1-1,\penalty300 \alpha_2-2,\penalty300 \cdots\alpha_\mu-\mu\), let \(a_1,\cdots a_r\) be the nonnegative ones (\(\geq 0\)) and \(-(b'_1+1),\cdots-(b'_{\mu-r}+1)\) the negative ones (\(<0\)); among the numbers \(\beta_1-1,\penalty300 \beta_2-2,\penalty300 \cdots\beta_\nu-\nu\), let \(b_1,\cdots b_r\) be the nonnegative ones and \(-(a'_1+1),\cdots-(a'_{\nu-r}+1)\) the negative ones. Then the numbers \(b\) and \(b'\) together are the \(\mu\) numbers \(0,\penalty300 1,\penalty300 \cdots\mu-1\), and the numbers \(a\) and \(a'\) together are the numbers \(0,\penalty300 1,\penalty300 \cdots\nu-1\). Thus, as \(\varrho\) runs from 1 to \(\mu\),
\[\begin{aligned}\sum\frac{1}{2}(\alpha_\varrho-\varrho)(\alpha_\varrho-\varrho+1)&=\sum\frac{1}{2}a(a+1)+\sum\frac{1}{2}b'(b'+1)\\\sum\frac{1}{2}\varrho(\varrho-1)&=\sum\frac{1}{2}b(b+1)+\sum\frac{1}{2}b'(b'+1),\end{aligned}\]
so that
\[\sum\frac{1}{2}\alpha_\varrho(\alpha_\varrho+1)-\sum\varrho\alpha_\varrho=\sum\frac{1}{2}a(a+1)-\sum\frac{1}{2}b(b+1),\]
and consequently\FA{q-F56-12-4}
\[\frac{h_2\chi_2}{f}=\sum\frac{1}{2}a(a+1)-\sum\frac{1}{2}b(b+1).\tag{4.}\]

Finally, using the characteristic \Go{en-q-F56-3-3}{(3.)}, \Go{en-F56-s3}{§ 3}, we get
\[\frac{h_2\chi_2}{f}=\sum\frac{1}{2}(\lambda-m)(\lambda-m+1)-\frac{1}{6}m(m^2-1).\tag{5.}\]

In my paper \emph{\Go{en-F91}{Über Gruppencharaktere}}, Sitzungsberichte 1896, \Go{en-F91-s4}{§ 4}, \Go{en-q-F91-4-2}{(2.)}, I showed that if \(A,\penalty300 B,\penalty300 C,\penalty300 D,\penalty300 \cdots\) run through the classes \(\alpha,\penalty300 \beta,\penalty300 \gamma,\penalty300 \delta,\penalty300 \cdots\), then the number of solutions of the equation\FA{q-F56-12-6}
\[ABCD\cdots=E\tag{6.}\]
is equal to
\[h_{\alpha\beta\gamma\delta\cdots}=\frac{1}{h}\sum\limits_{\varkappa}f^{(\varkappa)\,2}\,\frac{h_\alpha\chi^{(\varkappa)}_\alpha}{f^{(\varkappa)}}\,\frac{h_\beta\chi^{(\varkappa)}_\beta}{f^{(\varkappa)}}\,\frac{h_\gamma\chi^{(\varkappa)}_\gamma}{f^{(\varkappa)}}\,\frac{h_\delta\chi^{(\varkappa)}_\delta}{f^{(\varkappa)}}\cdots.\tag{7.}\]
But if \(A\) in equation \Go{en-q-F56-12-6}{(6.)} is a fixed element of the \(\alpha\)\textsuperscript{th} class, this number must be divided by \(h_\alpha\). Let the \(m\) classes \(\beta,\penalty300 \gamma,\penalty300 \delta,\penalty300 \cdots\) all be the class of transpositions. For \(\chi=\chi^{(\varkappa)}\) let the number \Go{en-q-F56-12-3}{(3.)} be denoted by \(t_\varkappa\). Then the number\NFolio{F56}{358}
\[\sum\limits_{\varkappa}\frac{f^{(\varkappa)}\chi^{(\varkappa)}_\alpha}{h}\,t^m_\varkappa\tag{8.}\]
tells us in how many ways a substitution of the \(\alpha\)\textsuperscript{th} class can be represented as a product of \(m\) transpositions. If
\[n=\varkappa_1+\varkappa_2+\cdots+\varkappa_\mu\tag{\(\varkappa\)}\]
is the partition \((\varkappa)\), then
\[\frac{h}{f^{(\varkappa)}}=\frac{\varkappa_\mu!\,(\varkappa_{\mu-1}+1)!\cdots(\varkappa_1+\mu-1)!}{\Delta(\varkappa_\mu,\varkappa_{\mu-1}+1,\cdots\varkappa_1+\mu-1)}.\tag{9.}\]
The number of representations of \(E\) as a product of \(m\) transpositions is
\[\frac{1}{h}\sum\limits_{\varkappa}f^{(\varkappa)\,2}t^m_\varkappa.\tag{10.}\]
Mr. A. \textsc{Hurwitz} uses this application of my developments in his paper \emph{Über die Anzahl der \textsc{Riemann}’schen Flächen mit gegebenen Verzweigungspunkten} \textup{[On the Number of Riemann Surfaces with Given Branch Points]}, Math. Ann. vol. 55. Mr. \textsc{Netto}, on the other hand, in his paper \emph{Über die Zusammensetzung von Substitutionen aus den Transpositionen} \textup{[On the Composition of Substitutions from Transpositions]}, Math. Ann. vol. 55, takes the values of the numbers \(t_\varkappa\) from A. \textsc{Hurwitz}'s earlier paper and calculates the values of the numbers \(f^{(\varkappa)}\) and \(\chi^{(\varkappa)}_\alpha\) for smaller values of \(n\), without noticing their connection with the theory of the characters of the symmetric group.

If the permutations of classes \Go{en-q-F56-12-3}{(3.)} and \Go{en-q-F56-12-4}{(4.)} consist of a single cycle of 3 or 4 symbols, then by the same reasoning
\[\begin{aligned}\frac{h_3\chi_3}{f}&=2\sum\binom{\alpha}{3}+2\sum\binom{\beta}{3}-\sideset{}{'}\sum(\alpha_\varrho-1)(\beta_\sigma-1)\\&=\sum\frac{1}{6}a(a+1)(2a+1)+\sum\frac{1}{6}b(b+1)(2b+1)-\binom{n}{2}\\&=\sum\frac{1}{6}(\lambda-m)(\lambda-m+1)(2\lambda-2m+1)+\frac{1}{12}m^2(m^2-1)-\binom{n}{2},\end{aligned}\tag{11.}\]
where the sum \(\sideset{}{'}\sum\) extends only over pairs of indices \(\varrho=1,\penalty300 2,\penalty300 \cdots\mu\) and \(\sigma=1,\penalty300 2,\penalty300 \cdots\nu\) satisfying either of the two equivalent conditions
\[\alpha_\varrho\geq\sigma,\qquad\beta_\sigma\geq\varrho.\tag{12.}\]
And finally,
\[\begin{aligned}\frac{h_4\chi_4}{f}&=6\sum\binom{\alpha}{4}-6\sum\binom{\beta}{4}-\sideset{}{'}\sum(\alpha_\varrho-1)(\alpha_\varrho-2)(\beta_\sigma-1)\\&+\sideset{}{'}\sum(\beta_\sigma-1)(\beta_\sigma-2)(\alpha_\varrho-1)-\sum\limits_{(\varrho>\varrho')}\alpha_\varrho(\alpha_\varrho-1)(\alpha_{\varrho'}-1)+\sum\limits_{(\sigma>\sigma')}\beta_\sigma(\beta_\sigma-1)(\beta_{\sigma'}-1)\end{aligned}\tag{13.}\]
and
\[\begin{aligned}\frac{h_4\chi_4}{f}+(2n-3)\frac{h_2\chi_2}{f}&=\sum\Bigl(\frac{1}{2}a(a+1)\Bigr)^2-\sum\Bigl(\frac{1}{2}b(b+1)\Bigr)^2\\&=\sum\Bigl(\frac{1}{2}(\lambda-m)(\lambda-m+1)\Bigr)^2-\frac{1}{60}m(m^2-1)(3m^2-2).\end{aligned}\tag{14.}\]

\UnitStart{F57}{1}{1903b. The Prime Factors of the Group Determinant. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1903, pp.~401–409}
\NFolio{F57}{401}\ChapTitle{On the Prime Factors of the Group Determinant. II}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
If \(P,\penalty300  Q,\penalty300  R,\penalty300  \cdots\) are the elements of a group \(\mathfrak{H}\) of order \(h\), I call the determinant of order \(h\)
\[\Theta = |x_{PQ^{-1}}| = \prod \Phi^e\tag{1.}\]
the determinant of the group \(\mathfrak{H}\). Let the \(k\) distinct prime factors \(\Phi,\penalty300  \Phi',\penalty300  \cdots\) into which it decomposes be homogeneous functions of the \(h\) variables \(x_P,\penalty300  x_Q,\penalty300  x_R,\penalty300  \cdots\) of degrees \(f,\penalty300  f',\penalty300  \cdots\). Then the main result of my paper \emph{\Go{en-F92}{Über die Primfactoren der Gruppendeterminante}}, Sitzungsberichte 1896, is the theorem that the exponent \(e\) of the power of \(\Phi\) that divides \(\Theta\) is equal to the degree \(f\) of this function.

The proof I gave in \Go{en-F92-s9}{§ 9} requires rather lengthy calculations and cumbersome arguments. I therefore tried in \Go{en-F92-s10}{§ 10} to derive the theorem more simply, but managed to show only that \(e\) is divisible by \(f\). I reach this result with the aid of the determinant
\[|x_{PQ^{-1}} + y_{Q^{-1}P}| = \prod \Psi^{\frac{e}{f}}. \tag{2.}\]
If the \(2h\) variables \(x_R, y_R\) are all independent of one another, this determinant too contains \(k\) distinct prime factors \(\Psi\). To the \(f\)\textsuperscript{th}-degree prime factor \(\Phi(x)\) of \(\Theta\) there corresponds a prime factor of degree \(f^2\),
\[\Psi(x, y) = \prod (u_\alpha + v_\beta), \tag{3.}\]
where \(u_1,\penalty300  u_2,\penalty300  \cdots u_f\) are the \(f\) characteristic roots of \(\Phi(x)\) (that is, the roots of the equation \(\Phi(u\varepsilon - x) = 0\)), and \(v_1,\penalty300  v_2,\penalty300  \cdots v_f\) are those of \(\Phi(y)\).

Using the antistrophic group, Mr. \textsc{Burnside} also shows, in \emph{Proc. of the London Math. Soc.} vol. 29, p. 553, that \(e \geq f\) (but not that \(e = f\), as is stated there).

If we replace \(x_R\) and \(y_R\) by \(x_R + w\varepsilon_R\) and \(-x_R\), we get\FA{q-F57-0-4}
\[|x_{PQ^{-1}} - x_{Q^{-1}P} + w\varepsilon_{PQ^{-1}}| = w^r \prod \Psi^{\frac{e}{f}}, \tag{4.}\]
\NFolio{F57}{402}where
\[\Psi = \prod\limits_{\alpha<\beta} \left(w^2 - (u_\beta - u_\alpha)^2\right)\]
and
\[r = \sum e.\tag{5.}\]

The \(h\) linear equations\FA{q-F57-0-6}
\[\sum\limits_{R} (x_{AR^{-1}} - x_{R^{-1}A}) y_R = 0\tag{6.}\]
in the \(h\) unknowns \(y_R\) are satisfied by the values\FA{q-F57-0-7}
\[y_R = x_R^{(n)} \qquad (n = 0, 1, 2, \cdots). \tag{7.}\]

If\FA{q-F57-0-8}
\[g(u) = \prod \Phi(u\varepsilon - x)\tag{8.}\]
is the product of the \(k\) distinct prime factors of \(\Theta(u\varepsilon - x)\), then \(g(X) = 0\) is the \emph{reduced} equation for the group matrix \(X = (x_{PQ^{-1}})\). Its degree is
\[s = \sum f, \tag{9.}\]
and consequently of the solutions \Go{en-q-F57-0-7}{(7.)} the first \(s\), and only these, are linearly independent.

If we now take it as known that \(e = f\), so that \(r = s\), two consequences follow, as I showed at the end of \Go{en-F92-s10}{§ 10}:

1. The rank of the matrix\FA{q-F57-0-10}
\[(x_{PQ^{-1}} - x_{Q^{-1}P})\tag{10.}\]
is \(h - r\), so the \(r\) elementary divisors of the determinant \Go{en-q-F57-0-4}{(4.)} that vanish for \(w = 0\) are all linear, and

2. The \(s\) solutions \Go{en-q-F57-0-7}{(7.)}, for \(n = 0,\penalty300  1,\penalty300  \cdots s - 1\), form a complete system.

Conversely, it follows easily from these two theorems that \(r = s\), and hence \(e = f\). I have now managed, by fairly simple arguments, to give the direct proof of both that I looked for in vain while writing that paper.

\Head{\SecMark{F57-s2}{§ 2}§ 2.}
In equation \Go{en-q-F57-0-4}{(4.)} \Go{en-F57}{§ 1} I assign the \(h\) variables \(x_R\) values such that \(x_R\) and \(x_{R^{-1}}\) are complex conjugates. Thus \(x_R\) is taken to be real for the elements of the group \(\mathfrak{H}\) satisfying the equation \(R^2 = E\). If \(R = PQ^{-1}\) and \(S = Q^{-1}P\), then in the matrix \Go{en-q-F57-0-10}{(10.)} \Go{en-F57}{§ 1}, interchanging \(P\) and \(Q\) gives, \NFolio{F57}{403}for the element
\[x_{PQ^{-1}} - x_{Q^{-1}P} = x_R - x_S,\]
the conjugate element
\[x_{QP^{-1}} - x_{P^{-1}Q} = x_{R^{-1}} - x_{S^{-1}}.\]
Thus every pair of conjugate elements has complex conjugate values; the principal elements (\(P = Q\)) are real (zero). By a well-known theorem, the elementary divisors of the determinant \Go{en-q-F57-0-4}{(4.)} \Go{en-F57}{§ 1} are therefore all linear for the values under consideration of the \(h\) variables \(x_R\). If the determinant is divisible by \(w^{r'}\), then \(r' \geq r\), and since the elementary divisors that vanish for \(w = 0\) are all linear, the rank of the matrix \Go{en-q-F57-0-10}{(10.)} \Go{en-F57}{§ 1} is \(h - r' \leq h - r\). Every minor \(D\) of order \(h - r + 1\) is therefore zero.

If \(x_P,\penalty300  x_Q,\penalty300  x_R,\penalty300  \cdots\) are now allowed to vary without restriction again, then \(D\) is a polynomial in these \(h\) variables. If \(R\) is distinct from \(R^{-1}\), introduce new variables in it for \(x_R + x_{R^{-1}}\) and \(i(x_R - x_{R^{-1}})\). But if \(R^2 = E\), retain \(x_R\). Then, as we have just shown, \(D\) vanishes for all real values of the new variables, and hence also for all complex values of the new variables and of the original ones.

Because the determinant \Go{en-q-F57-0-4}{(4.)} \Go{en-F57}{§ 1} contains the factor \(w\) to the \(r\)\textsuperscript{th} power, the rank of the matrix \Go{en-q-F57-0-10}{(10.)} \Go{en-F57}{§ 1} cannot be \(< h - r\). Since the minors of \((h - r + 1)\)\textsuperscript{th} order vanish, its rank is therefore equal to \(h - r\).

For the proof of the second theorem I need a few lemmas on commuting matrices, which also give another proof of the first theorem.

\Head{\SecMark{F57-s3}{§ 3}§ 3.}
I. \emph{If \(A\) and \(B\) are two commuting matrices of the \(n\)\textsuperscript{th} degree, their characteristic roots \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) and \(b_1,\penalty300  b_2,\penalty300  \cdots b_n\) can be paired so that \(f(a_1,\penalty300  b_1),\penalty300  f(a_2,\penalty300  b_2),\penalty300  \cdots f(a_n,\penalty300  b_n)\) are the characteristic roots of the matrix \(f(A, B)\). This pairing is the same for every polynomial \(f(u, v)\).}

II. \emph{If the characteristic determinants of the two commuting matrices \(A\) and \(B\) decompose entirely into linear elementary divisors, then every matrix \(f(A, B)\) has the same property.}

III. \emph{If, in addition, this pairing always gives \(b_\varkappa = b_\lambda\) whenever \(a_\varkappa = a_\lambda\), then \(B\) is a polynomial in \(A\).}

I developed the first theorem in my paper \emph{\Go{en-F49}{Über vertauschbare Matrizen}}, Sitzungsberichte 1896. Mr. \textsc{Issai Schur} gave a particularly simple proof of it in his paper \emph{Über einen Satz} \emph{aus der Theorie der vertauschbaren Matrizen} \NFolio{F57}{404}\textup{[On a Theorem from the Theory of Commuting Matrices]}, Sitzungsberichte 1902.

Let \(a_1,\penalty300  a_2,\penalty300  \cdots a_p\) be the \(p\) distinct roots among the \(n\) characteristic roots \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) of the matrix \(A\). If
\[f(u) = (u-a_1)(u-a_2) \cdots (u-a_p),\]
then \(f(A) = 0\) is the reduced equation for \(A\), provided the elementary divisors of \(|uE-A|\) are all linear. For the moment I do not use \(b_\varkappa\) to denote a root of the matrix \(B\) paired with the root \(a_\varkappa\); instead I use \(b_1,\penalty300  b_2,\penalty300  \cdots b_q\) for the \(q\) distinct roots among the \(n\) roots \(b_1,\penalty300  b_2,\penalty300  \cdots b_n\). If
\[g(u) = (u-b_1)(u-b_2) \cdots (u-b_q),\]
then \(g(B) = 0\) is the reduced equation for \(B\). If \(\chi(u, v)\) is a polynomial in \(u\) and \(v\), I denote by \(c_1,\penalty300  c_2,\penalty300  \cdots c_r\) the \(r\) distinct quantities among the \(pq\) quantities
\[\chi(a_\alpha, b_\beta) \qquad (\alpha = 1, 2, \cdots p;\ \beta = 1, 2, \cdots q)\]
and set
\[h(u) = (u-c_1)(u-c_2) \cdots (u-c_r).\]

The function \(h(\chi(u, b_\beta))\) then vanishes for the \(p\) distinct values \(a_1,\penalty300  a_2,\penalty300  \cdots a_p\), and is therefore divisible by \(f(u)\). If \(\psi_\beta(u) = \sum \psi_\beta^{(\lambda)} u^\lambda\) is the quotient, let \(\psi^{(\lambda)}(v)\) be the polynomial of the \((q-1)\)\textsuperscript{th} degree that takes the values \(\psi_\beta^{(\lambda)}\) at the \(q\) distinct values \(v = b_\beta\), and let \(\psi(u, v) = \sum \psi^{(\lambda)}(v) u^\lambda\). Then \(h(\chi(u,\penalty300  v)) - f(u)\psi(u,\penalty300  v)\) vanishes for \(v = b_1,\penalty300  b_2,\penalty300  \cdots b_q\), and is therefore divisible by \(g(v)\). Since the coefficient of \(v^q\) in \(g(v)\) is equal to 1, the quotient \(\varphi(v, u)\) is a polynomial in \(v\) and \(u\). The equation
\[h(\chi(u, v)) = f(u)\psi(u, v) + g(v)\varphi(v, u)\]
remains an identity when two commuting matrices \(A\) and \(B\) are substituted for \(u\) and \(v\). Thus if \(C = \chi(A, B)\), then \(h(C) = 0\). If \(\psi(C) = 0\) is the reduced equation for the matrix \(C\), then \(h(u)\) is therefore divisible by \(\psi(u)\). Hence the equation \(\psi(u) = 0\) has no multiple roots, and consequently the characteristic determinant of \(\chi(A, B)\) has only linear elementary divisors.

I now use \(b_\varkappa\) to denote the root paired with the root \(a_\varkappa\), and assume that \(b_\varkappa = b_\lambda\) whenever \(a_\varkappa = a_\lambda\). Let \(\varphi(u)\) be the polynomial of the \((p-1)\)\textsuperscript{th} degree that takes the values \(b_1,\penalty300  b_2,\penalty300  \cdots b_p\) at the \(p\) distinct values \(a_1,\penalty300  a_2,\penalty300  \cdots a_p\), and consequently takes the value \(b_\varkappa\) at each of the \(n\) values \(a_\varkappa\). Then the \(n\) characteristic roots of the matrix \(C = B - \varphi(A)\) are equal to \(b_\varkappa - \varphi(a_\varkappa) = 0\). Consequently a power of \(C\) vanishes. But by Theorem II the elementary divisors of \(|uE-C|\) are all linear. So already the first power of \(C\) vanishes, and consequently \(B = \varphi(A)\).

\NFolio{F57}{405}\Head{\SecMark{F57-s4}{§ 4}§ 4.}
The three lemmas above can also be proved by transforming the matrices, or the corresponding bilinear forms, \(A\) and \(B\). If the elementary divisors of \(|uE-A|\) are all linear, we can choose a substitution \(P\) such that
\[P^{-1}AP = a_1x_1y_1 + a_2x_2y_2 + \cdots + a_nx_ny_n.\]
Suppose, say, that \(a_1 = a_2 = \cdots = a_\alpha\), \(a_{\alpha+1} = a_{\alpha+2} = \cdots = a_\beta\), \(a_{\beta+1} = a_{\beta+2} = \cdots = a_\gamma, \cdots\), and let \(a_\alpha,\penalty300  a_\beta,\penalty300  a_\gamma \cdots\) be distinct. Let
\[E_1 = x_1y_1 + \cdots + x_\alpha y_\alpha,\quad E_2 = x_{\alpha+1}y_{\alpha+1} + \cdots + x_\beta y_\beta,\quad \text{etc.}\]
Then \(P^{-1}AP = a_\alpha E_1 + a_\beta E_2 + a_\gamma E_3 + \cdots\). Now if \(B\) commutes with \(A\), then \(P^{-1}BP\) also commutes with \(P^{-1}AP\). A simple calculation shows that \(P^{-1}BP\) then decomposes into parts \(B_1 + B_2 + B_3 + \cdots\), of which \(B_\varkappa\) depends only on the variables occurring in \(E_\varkappa\). Now the elementary divisors of the determinant of a decomposable matrix are those of its individual parts taken together. Thus the elementary divisors of the \(\alpha\)\textsuperscript{th}-order determinant \(|uE_1 - B_1|\) are all linear. Consequently we can choose a matrix \(Q_1\) of the \(\alpha\)\textsuperscript{th} degree with nonzero determinant, or a bilinear form \(Q_1\) in the variables occurring in \(E_1\), such that \(Q_1^{-1}B_1Q_1 = b_1x_1y_1 + \cdots + b_\alpha x_\alpha y_\alpha\); likewise we can choose a form \(Q_2\) such that \(Q_2^{-1}B_2Q_2 = b_{\alpha+1}x_{\alpha+1}y_{\alpha+1} + \cdots + b_\beta x_\beta y_\beta\), and so on. If we then set \(Q_1 + Q_2 + Q_3 + \cdots = Q\), and \(PQ = R\), then \(R^{-1}AR = Q^{-1}(P^{-1}AP)Q = P^{-1}AP\), so that
\[R^{-1}AR = a_1x_1y_1 + a_2x_2y_2 + \cdots + a_nx_ny_n,\]
and
\[R^{-1}BR = b_1x_1y_1 + b_2x_2y_2 + \cdots + b_nx_ny_n.\]
If \(f(u, v)\) is a polynomial in \(u\) and \(v\), then
\[R^{-1}f(A, B)R = f(a_1, b_1)x_1y_1 + f(a_2, b_2)x_2y_2 + \cdots + f(a_n, b_n)x_ny_n.\]
Thus \(f(a_1,\penalty300  b_1),\penalty300  \cdots f(a_n,\penalty300  b_n)\) are the characteristic roots of the matrix \(f(A, B)\), and the elementary divisors of \(|uE - f(A, B)|\) are all linear.

Finally, if the conditions of Theorem III. are satisfied, we can choose \(\varphi(u)\) as above so that for \(\varkappa = 1,\penalty300  2,\penalty300  \cdots,\penalty300  n\) we have \(b_\varkappa = \varphi(a_\varkappa)\). Then
\[R^{-1}\varphi(A)R = \varphi(a_1)x_1y_1 + \varphi(a_2)x_2y_2 + \cdots + \varphi(a_n)x_ny_n = R^{-1}BR,\]
so that \(B = \varphi(A)\).

In my paper \emph{\Go{en-F12}{Über lineare Substitutionen und bilineare Formen}}, \textsc{Crelle}'s Journal vol. 84, p. 25, I showed that if \(B = f(A)\) and \(b = f(a)\), and if \((r-a)^\alpha\) is an elementary divisor of \(|rE-A|\), then, \NFolio{F57}{406}provided \(f'(a)\) is nonzero, \((r-b)^\alpha\) is an elementary divisor of \(|rE-B|\). More generally, Mr. \textsc{Bromwich} showed in a paper \emph{Theorems on Matrices and Bilinear Forms}, Proc. of the Cambridge Phil. Soc. vol. XI, Pt. I, that if \(f'(a) = \cdots = f^{(\beta-1)}(a) = 0\), but \(f^{(\beta)}(a)\) is nonzero, then, if \(\beta \geq \alpha\), the elementary divisor \((r-a)^\alpha\) of \(|rE-A|\) corresponds to \(\alpha\) linear elementary divisors \(r-b\) of \(|rE-B|\). But if \(\alpha > \beta\), let \(\varkappa\) be the quotient and \(\lambda (< \beta)\) the remainder in the division of \(\alpha = \varkappa\beta + \lambda\) by \(\beta\). Then the elementary divisor \((r-a)^\alpha\) corresponds to \(\beta\) elementary divisors whose exponents are as nearly equal as possible, namely \(\beta - \lambda\) elementary divisors \((r-b)^\varkappa\) and \(\lambda\) elementary divisors \((r-b)^{\varkappa+1}\).

I had known this theorem for a long time. Mr. P. \textsc{Muth} also found it independently and communicated the proof to me a few years ago. It would be useful to establish the analogous theorem for a function \(f(A,\penalty300  B,\penalty300  C,\penalty300  \cdots)\) of several matrices that commute in pairs.

\Head{\SecMark{F57-s5}{§ 5}§ 5.}
The \(s\)\textsuperscript{th}-degree function \Go{en-q-F57-0-8}{(8.)} \Go{en-F57}{§ 1},
\[g(u, x) = \prod \Phi(u\varepsilon - x),\]
is a product of \(k\) distinct polynomials in the variable \(u\) of degrees \(f,\penalty300  f',\penalty300  \cdots\), whose coefficients are polynomials in the \(h\) independent variables \(x_P,\penalty300  x_Q,\penalty300  x_R,\penalty300  \cdots\). Each of these \(k\) functions of \(u\) is irreducible, so the \(s = \sum f\) roots \(u_1,\penalty300  u_2,\penalty300  \cdots u_s\) of the equation \(g(u, x) = 0\) are all distinct. The group matrix \(X = (x_{PQ^{-1}})\) satisfies the equation \(g(X, x) = 0\). Since \(u_1, u_2 \cdots u_s\) are distinct, the elementary divisors of the determinant \(|uE-X|\) are all linear.

The equation \(g(X, x) = 0\) is an identity in the \(h\) variables \(x_P,\penalty300  x_Q,\penalty300  x_R,\penalty300  \cdots\). It is therefore satisfied by every particular system of values of these variables. For such a system the elementary divisors of \(|uE-X|\) need not all be linear. But if \(x\) is chosen so that \(u_1,\penalty300  u_2,\penalty300  \cdots u_s\) are all distinct, they are always all linear (cf. \Go{en-F57-s3}{§ 3}).

Now equations \Go{en-q-F57-0-6}{(6.)} \Go{en-F57}{§ 1} say that the matrix \(Y = (y_{PQ^{-1}})\) commutes with \(X\). Hence the determinant\FA{q-F57-5-1}
\[|uX + vY + wE| = \prod \left(\Phi(ux + vy + w)\right)^e\tag{1.}\]
is a product of linear factors \(uu_\alpha + vv_\alpha + w\), where \(u_\alpha\) and \(v_\alpha\) are paired characteristic roots of the two commuting matrices \(X\) and \(Y\). Thus\FA{q-F57-5-2}
\[\Phi(ux + vy + w) = \prod\limits_{\alpha}{}_1^f (uu_\alpha + vv_\alpha + w)\tag{2.}\]
is also a product of linear functions of \(u,\penalty300  v,\penalty300  w\).

\NFolio{F57}{407}Setting \(v = 0\) or \(u = 0\), we see that the \(f\) characteristic roots \(u_1,\penalty300  u_2,\penalty300  \cdots u_f\) of \(\Phi(x)\) are paired in a definite order with the \(f\) roots \(v_1,\penalty300  v_2,\penalty300  \cdots v_f\) of \(\Phi(y)\), and thus the \(s\) roots of \(g(u, x) = 0\) with the \(s\) roots of \(g(v, y) = 0\). Since, moreover, \(u_1,\penalty300  u_2,\penalty300  \cdots u_s\) are distinct, formulas \Go{en-q-F57-5-1}{(1.)} and \Go{en-q-F57-5-2}{(2.)} show that any two equal roots \(u_\varkappa = u_\lambda\) of \(|uE - X| = 0\) are paired with equal roots \(v_\varkappa = v_\lambda\) of \(|vE - Y| = 0\).

If \(l\) is a constant, then \(v_1 - lu_1, \cdots v_s - lu_s\) are the \(s\) roots of the equation \(g(w, y - lx) = 0\). If \(l\) is not equal to any of the fractions \(\frac{v_\varrho - v_\sigma}{u_\varrho - u_\sigma}\), then those \(s\) roots are all distinct. Now since \(Z = Y - lX\) satisfies the equation \(g(Z, y - lx) = 0\), the elementary divisors of \(|wE - Z|\) are all linear, and hence by Theorem II, since \(Y = lX + Z\), so are those of \(|vE - Y|\). By Theorem III, \(Y\) is therefore a polynomial in \(X\).

This proves that the \(s\) systems of quantities
\[y_R = x_R^{(n)} \qquad (n = 0, 1, \cdots s - 1)\]
form a complete system of independent solutions of the linear equations \Go{en-q-F57-0-6}{(6.)} \Go{en-F57}{§ 1}. Consequently the matrix of their coefficients\FA{q-F57-5-3}
\[(x_{PQ^{-1}} - x_{Q^{-1}P})\tag{3.}\]
has rank \(h - s\).

Now the group matrix \((x_{PQ^{-1}})\) commutes with the antistrophic group matrix \((x_{Q^{-1}P})\), and the characteristic determinants of both have only linear elementary divisors. By Theorem II. the same therefore holds for the matrix \Go{en-q-F57-5-3}{(3.)}, and in particular for the elementary divisors of its characteristic determinant \Go{en-q-F57-0-4}{(4.)} \Go{en-F57}{§ 1} that vanish for \(w = 0\). Since this determinant has the factor \(w^r\), the rank of the matrix \Go{en-q-F57-5-3}{(3.)} is \(h - r\). Consequently \(r = s\), \(e + e' + \cdots = f + f' + \cdots\). But \(e\) is divisible by \(f\), so \(e \geq f,\penalty300  e' \geq f',\penalty300  \cdots\). Hence in general \(e = f\).

\Head{\SecMark{F57-s6}{§ 6}§ 6.}
In the paper \emph{Über Systeme höherer complexer Zahlen} \textup{[On Systems of Higher Complex Numbers]}, Math. Ann. vol. 41, Mr. \textsc{Molien} proves the following theorem by a series of most ingenious arguments:

29. \emph{The number of basic numbers of an original number system is equal to the square of the degree of the rank equation.}

The theorem \(e = f\) is an immediate consequence of this result, as Mr. \textsc{Molien} explains in more detail in two papers, \emph{Eine Bemerkung zur Theorie der homogenen Substitutionsgruppen} \textup{[A Remark on the Theory of Homogeneous Substitution Groups]} and \emph{Über die Anzahl der Variabeln einer irreductibelen Substitutionsgruppe} \NFolio{F57}{408}\textup{[On the Number of Variables of an Irreducible Substitution Group]}, Sitzungsberichte der Naturforschergesellschaft zu Dorpat 1897. The lemmas that lead him to this result have some points of contact with the arguments above. He calls the equation\FA{q-F57-6-1}
\[| \sum\limits_{l} (a^i_{kl} - a^i_{lk}) u_l - \delta_{ik} \varrho | = 0,\tag{1.}\]
analogous to equation \Go{en-q-F57-0-4}{(4.)} \Go{en-F57}{§ 1}, the \textsc{Killing} equation of the number system (\emph{Mol.} § 5 (2.)), and proves the theorem:

19. \emph{If a number system is generated by a form with the polar property, then its \textsc{Killing} equation has as many vanishing roots as there are linearly independent numbers that commute with a general number of the system.}

In other words, the elementary divisors of determinant \Go{en-q-F57-6-1}{(1.)} that vanish for \(\varrho = 0\) are all linear, provided the determinant
\[|g_{ik}| \qquad (i, k = 1, 2, \cdots n)\]
of a certain quadratic form\FA{q-F57-6-2}
\[\sum g_{ik} x_i x_k\tag{2.}\]
is nonzero. But the proof Mr. \textsc{Molien} gives for this theorem is insufficient. After choosing the last \(n - r\) variables of form \Go{en-q-F57-6-2}{(2.)}, he claims that the first \(r\) can be changed by adding linear combinations of the last \(n - r\) so that form \Go{en-q-F57-6-2}{(2.)} decomposes into the two forms
\[\sum_1^r g_{ik} x_i x_k + \sum_{r+1}^n g_{jh} x_j x_h,\]
the first of which depends only on \(x_1, \cdots x_r\), the other only on \(x_{r+1}, \cdots x_n\). But this is possible only if the \(r\)\textsuperscript{th}-order determinant
\[D = |g_{ik}| \qquad (i, k = 1, 2, \cdots r)\tag{3.}\]
for form \Go{en-q-F57-6-2}{(2.)} is nonzero, which Mr. \textsc{Molien} does not prove. Yet that this is precisely the crux of the whole deduction is shown by the criterion Mr. \textsc{Stickelberger} established for deciding when linear elementary divisors occur (\textsc{Muth}, \emph{Elementartheiler}, Theorem 39, § 15):

\emph{If \(f(x,\penalty300  y) + sg(x,\penalty300  y)\) is a pencil of bilinear forms in the variables \(x_1, \cdots x_n\), \(y_1, \cdots y_n\), and if each of the two systems of \(n\) linear equations}
\[\frac{\partial f}{\partial y_\alpha} = 0 \qquad \textit{and} \qquad \frac{\partial f}{\partial x_\alpha} = 0 \qquad (\alpha = 1, 2, \cdots n)\]
\emph{has \(k\) independent solutions}
\[x_1^{(\varkappa)}, \cdots x_n^{(\varkappa)} \qquad \textit{and} \qquad y_1^{(\varkappa)}, \cdots y_n^{(\varkappa)} \qquad (\varkappa = 1, 2, \cdots k),\]
\NFolio{F57}{409}\emph{then the number of linear elementary divisors of the determinant of the pencil \(f + sg\) that vanish for \(s = 0\) is equal to the rank of the matrix}
\[g(x^{(\varkappa)}, y^{(\lambda)}) \qquad (\varkappa, \lambda = 1, 2, \cdots k).\]

I cannot decide whether Theorem 19 is correct in the general form in which Mr. \textsc{Molien} states it. For the development of his theory it is enough to prove it for an original number system. For such a system, by Theorem 27 the \(r\) linearly independent powers of the number \(u\) form the complete system of linearly independent numbers commuting with \(u\). Using this result, we can show that the \(r\)\textsuperscript{th}-order determinant \(D\) is equal to the discriminant of the rank equation of the original number system, and by Theorem 24 this equation is irreducible. Thus \textsc{Stickelberger}'s theorem makes the arguments Mr. \textsc{Molien} put forward for Theorem 19. entirely unnecessary.

But Theorem 19 follows much more simply from Theorem II, as does the analogous property of the determinant \Go{en-q-F57-0-4}{(4.)} \Go{en-F57}{§ 1}.

\UnitStart{F99}{1}{1903c. Hypercomplex Quantities}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1903, pp.~504–537}
\NFolio{F99}{504}\ChapTitle{Theory of Hypercomplex Quantities}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
\Center{(Presented on April 16 [see p. 433 above].)}
\ShortRule
The methods that I developed in my paper \emph{\Go{en-F92}{Über die Primfactoren der Gruppendeterminante}}, Sitzungsberichte 1896 (cited below as \emph{Gr.}), for exploring the properties of the determinant of a finite group are also sufficient for investigating an arbitrary system of hypercomplex quantities formed from \(n\) basic numbers. Mr. \textsc{Molien} studies such quantities in his fundamental memoir \emph{Über Systeme höherer complexer Zahlen} \textup{[On Systems of Higher Complex Numbers]}, Math. Ann. vol. 41 (cited below as \textsc{Mol.}).

He has made his paper somewhat harder to understand by suppressing the calculations wherever possible and trying to present the conceptual content of the proofs in its pure form. Thus I have not been able to make out for certain whether the tools he develops are sufficient for a rigorous proof of Theorem 25. Conversely, he corrected a false inference made in \Go{en-F99-s5}{§ 5} by a quite laborious calculation, in a note in volume 42 of the Math. Ann. By using, in place of the equation that he calls \textsc{Killing}'s, a linear combination \(S(x) + T(y)\) of the matrices of the two antistrophic groups, expressed in different variables, I succeed in simplifying precisely this proof considerably.

Besides this, however, there is, as I remarked a short time ago (on p. 408 of this volume), a not inessential gap in his proof of Theorem 19. But in spite of these small defects, his pioneering paper, rich in ideas, which he carried through with unflagging perseverance and penetrating acuteness despite rather imperfect equipment, is one of the most important advances in the branch of algebra that is called group theory. For the reasons given, I consider it appropriate to take up the investigation anew with \NFolio{F99}{505}the tools that I developed, in particular, in my paper \emph{\Go{en-F49}{Über vertauschbare Matrizen}}, Sitzungsberichte 1896.

The methods of \textsc{Lie} are not used at all in this purely algebraic paper. On the other hand, my presentation has a number of points of contact with that of \textsc{Dedekind} in his memoir \emph{Zur Theorie der aus \(n\) Haupteinheiten gebildeten complexen Grössen} \textup{[On the Theory of Complex Quantities Formed from \(n\) Principal Units]}, Göttinger Nachrichten 1885 (cited below as \textsc{Ded.}).

The foundation of my investigation is formula \Go{en-q-F99-5-2}{(2)} \Go{en-F99-s5}{§ 5}. With its help I show directly in \Go{en-F99-s6}{§ 6} that the variables occurring in the different prime factors of the group determinant are all independent of one another, and in this way I bypass Theorems 3, 4, and 5 of \textsc{Molien} as well as the proof of Theorem 25. And with the same formula I prove in \Go{en-F99-s7}{§ 7} that the elementary divisors of the determinant of a simple group are all linear. But on these two results the whole development rests.

For the classification of groups, on which only inadequate first attempts have been made so far, the most suitable invariants prove to be not so much the exponents and degrees of the elementary divisors into which the determinants of the two antistrophic groups decompose as (\Go{en-F99-s9}{§ 9}) the same numbers for the parastrophic matrix \(R(\xi)\), which has hardly been noticed until now, in particular the rank of \(R(\sigma)\); but for noncommutative groups, above all, the elementary invariants of the matrix \(uR(\xi) + vR'(\xi)\) and of the matrices \(S(x) + T(y)\) and \(R(\xi) + R'(\eta)\), which depend on \(2n\) variables. And these invariants are significant even when, say, the determinant of \(R(\xi)\) or of \(R(\xi) + R'(\eta)\) vanishes identically.

Only after completing this investigation did I become aware of the excellent memoir of Mr. \textsc{Cartan}, \emph{Sur les groupes bilinéaires et les systèmes de nombres complexes} \textup{[On Bilinear Groups and Systems of Complex Numbers]}, Ann. de Toulouse, tome XII, 1898, in which he derives the results of \textsc{Molien} without, as it seems, knowing his paper. With the latter's methods, and with those used here, the path taken by Mr. \textsc{Cartan} has not the least thing in common. The transformation of the basis, the starting point and the final goal of his investigation, I have avoided for as long as at all possible (\Go{en-F99-s9}{§ 9}). The invariant properties, independent of every representation of the group, with which I begin, emerge in his work only at the end, through the interpretation of a normal form of the group, reached by a long series of transformations whose goal becomes clear only at the close of the development. The difference between the two methods is thus the same as that between the procedure of \textsc{Weierstrass} and that of \textsc{Kronecker} in the theory \NFolio{F99}{506}of pencils of bilinear forms. One especially noteworthy formula of Mr. \textsc{Cartan} (§ 65, (37.)), which is not found in \textsc{Molien}, I had obtained (\Go{en-f-F99-529}{§ 12}, \Go{en-q-F99-11-5}{(5.)}) in the simplest way by decomposing the determinant \(|S(x) + T(y)|\) into prime factors.

\Head{\SecMark{F99-s1}{§ 1}§ 1.}
The \emph{coordinates} \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) of the \emph{hypercomplex quantity}
\[x = \varepsilon_1 x_1 + \varepsilon_2 x_2 + \cdots + \varepsilon_n x_n\tag{1.}\]
formed from \(n\) \emph{basic numbers} \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots \varepsilon_n\) can take all real and complex values. The totality of these quantities, which reproduce themselves under addition and under multiplication by \emph{ordinary} quantities, I call a \emph{group} \((\varepsilon)\) if, in addition, the product of any two of them again belongs to the system, and the associative law \((xy)z = x(yz)\) holds for the multiplication of any three.

The basic numbers may be connected with one another by linear relations. The number of independent ones among them I call the \emph{order} of the group. This case can easily be reduced to the one where the basic numbers are independent. I therefore assume that \(n\) is the order of the group \((\varepsilon)\) under consideration.

If the multiplication of the basic numbers follows the law\FA{q-F99-1-2}
\[\varepsilon_\beta \varepsilon_\gamma = \sum\limits_{\alpha} a_{\alpha\beta\gamma} \varepsilon_\alpha, \tag{2.}\]
then the associative principle and the independence of the basic numbers yield, between the coefficients that occur here, the relations\FA{q-F99-1-3}
\[\sum\limits_{\varkappa} a_{\varkappa\alpha\beta} a_{\gamma\varkappa\delta} = \sum\limits_{\varkappa} a_{\varkappa\beta\delta} a_{\gamma\alpha\varkappa}. \tag{3.}\]

If then \(x = yz\) is the product of the two quantities
\[y = \sum \varepsilon_\lambda y_\lambda, \qquad z = \sum \varepsilon_\lambda z_\lambda,\]
we have\FA{q-F99-1-4}
\[x_\alpha = \sum\limits_{\beta, \gamma} a_{\alpha\beta\gamma} y_\beta z_\gamma, \tag{4.}\]
or, if \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_n\) are variables, whose system I denote by \(\xi\) and call a \emph{parameter},
\[\xi(x) = x(\xi) = \sum\limits_{\alpha} \xi_\alpha x_\alpha = F(\xi, y, z) = \sum\limits_{\alpha, \beta, \gamma} a_{\alpha\beta\gamma} \xi_\alpha y_\beta z_\gamma. \tag{5.}\]
If we put
\[r_{\alpha\beta}(\xi) = \sum\limits_{\varkappa} a_{\varkappa\alpha\beta} \xi_\varkappa, \qquad s_{\alpha\beta}(y) = \sum\limits_{\lambda} a_{\alpha\lambda\beta} y_\lambda, \qquad t_{\alpha\beta}(z) = \sum\limits_{\mu} a_{\alpha\beta\mu} z_\mu, \tag{6.}\]
so that
\[s_{\alpha\beta}(y) = \frac{\partial x_\alpha}{\partial z_\beta}, \qquad t_{\alpha\beta}(z) = \frac{\partial x_\alpha}{\partial y_\beta},\]
\NFolio{F99}{507}then the trilinear form is accordingly\FA{q-F99-1-7}
\[F(\xi, y, z) = \sum r_{\beta\gamma}(\xi) y_\beta z_\gamma = \sum s_{\alpha\gamma}(y) \xi_\alpha z_\gamma = \sum t_{\alpha\beta}(z) \xi_\alpha y_\beta. \tag{7.}\]

The matrices of degree \(n\) formed from those three systems of linear functions I denote by
\[R(\xi) = R_\xi = (r_{\alpha\beta}(\xi)), \qquad S(y) = S_y = (s_{\alpha\beta}(y)), \qquad T(z) = T_z = (t_{\alpha\beta}(z)).\]

By \(f(x)\) I always understand a function of the \emph{coordinates} \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) of the quantity \(x\), by \(S(x)\) or \(S_x\) a matrix whose elements are (linear) functions of these coordinates. When it is a question of a function of the hypercomplex quantity \(x\) itself, I will use the symbol \(f((x))\).

The conditions \Go{en-q-F99-1-3}{(3.)} of the associative principle are easier to discuss if they are combined by multiplying them by variables and adding. In this way, if \(x\) and \(y\) are two arbitrary quantities, we get (\textsc{Ded.} (36.))\FA{q-F99-1-8}
\[\sum\limits_{\lambda} s_{\alpha\lambda}(x) t_{\lambda\beta}(y) = \sum\limits_{\lambda} t_{\alpha\lambda}(y) s_{\lambda\beta}(x),\tag{8.}\]
or more simply\FA{q-F99-1-9}
\[S_x T_y = T_y S_x, \tag{9.}\]
and
\[\sum\limits_{\lambda} r_{\alpha\lambda}(\xi) s_{\lambda\beta}(x) = \sum\limits_{\lambda} t_{\lambda\alpha}(x) r_{\lambda\beta}(\xi),\tag{10.}\]
or\FA{q-F99-1-11}
\[R_\xi S_x = T'_x R_\xi, \tag{11.}\]
where \(T'\) is the matrix \emph{conjugate} to \(T\).

I call \(S(x)\) and \(|S(x)|\) the \emph{group matrix} and the \emph{group determinant}, \(T(x)\) and \(|T(x)|\) the \emph{antistrophic group matrix} and \emph{group determinant}, \(R(\xi)\) and \(|R(\xi)|\) the \emph{parastrophic matrix} and \emph{determinant}. The theorem contained in formula \Go{en-q-F99-1-9}{(9.)} can be stated, and its converse added, as follows:

\emph{The group matrix \(S(x)\) commutes with the antistrophic matrix \(T(y)\). If the parastrophic determinant does not vanish identically, then every matrix independent of \(x\) that commutes with \(S(x)\) \((T(x))\) for every value of \(x\) can be brought into the form \(T(y)\) \((S(y))\).}

For let the parameter \(\xi\) be chosen so that the determinant of the matrix \(R(\xi) = R = (r_{\alpha\beta})\) does not vanish, and let \(U = (u_{\alpha\beta})\) be any matrix of degree \(n\), independent of \(x\), that commutes with \(S(x)\) for every \(x\). Then we can determine \(y\) so that for \(\lambda = 1,\penalty300  2,\penalty300  \cdots n\)
\[\sum\limits_{\varkappa} \xi_\varkappa u_{\varkappa\lambda} = \sum\limits_{\beta} r_{\lambda\beta} y_\beta = \sum \xi_\varkappa t_{\varkappa\lambda}(y)\]
\NFolio{F99}{508}(by \Go{en-q-F99-1-7}{(7.)}). Now \(SU = US\), so
\[\sum\limits_{\lambda} s_{\varkappa\lambda}(x) u_{\lambda\beta} = \sum\limits_{\lambda} u_{\varkappa\lambda} s_{\lambda\beta}(x),\]
and therefore
\[\sum\limits_{\varkappa, \lambda} \xi_\varkappa s_{\varkappa\lambda}(x) u_{\lambda\beta} = \sum \xi_\varkappa u_{\varkappa\lambda} s_{\lambda\beta}(x) = \sum \xi_\varkappa t_{\varkappa\lambda}(y) s_{\lambda\beta}(x),\]
and so by \Go{en-q-F99-1-8}{(8.)}
\[\sum\limits_{\varkappa, \lambda} \xi_\varkappa s_{\varkappa\lambda}(x) u_{\lambda\beta} = \sum \xi_\varkappa s_{\varkappa\lambda}(x) t_{\lambda\beta}(y).\]
But now by \Go{en-q-F99-1-7}{(7.)}
\[\sum\limits_{\varkappa} \xi_\varkappa s_{\varkappa\lambda}(x) = \sum\limits_{\alpha} r_{\alpha\lambda} x_\alpha.\]
If we substitute this, comparison of the coefficients of \(x_\alpha\) gives
\[\sum\limits_{\lambda} r_{\alpha\lambda} u_{\lambda\beta} = \sum\limits_{\lambda} r_{\alpha\lambda} t_{\lambda\beta}(y),\]
and therefore, because \(|R|\) is different from zero, \(u_{\alpha\beta} = t_{\alpha\beta}(y)\), \(U = T(y)\).

If in particular \(U = E = (e_{\alpha\beta})\) is the \emph{principal matrix}, then a quantity \(y = e\) can be determined so that \(T(e) = E\) (\textsc{Ded.} (44.)). By \Go{en-q-F99-1-11}{(11.)} we then also have \(S(e) = E\). This quantity
\[e = \varepsilon_1 e_1 + \varepsilon_2 e_2 + \cdots + \varepsilon_n e_n\tag{12.}\]
is called the \emph{principal unit.} Its coordinates satisfy the conditions
\[s_{\alpha\beta}(e) = t_{\alpha\beta}(e) = e_{\alpha\beta}\tag{13.}\]
or\FA{q-F99-1-14}
\[\sum\limits_{\lambda} a_{\alpha\lambda\beta} e_\lambda = e_{\alpha\beta}, \qquad \sum\limits_{\mu} a_{\alpha\beta\mu} e_\mu = e_{\alpha\beta}. \tag{14.}\]

So if \(S(x) = S(y)\) or \(T(x) = T(y)\) or \(S(x) = T(y)\), then \(x = y\); if \(R(\xi) = R(\eta)\) or \(R(\xi) = R'(\eta)\), then \(\xi = \eta\).

\Head{\SecMark{F99-s2}{§ 2}§ 2.}
If \(x = yz\), so that\FA{q-F99-2-1}
\[x_\varkappa = \sum\limits_{\lambda, \mu} a_{\varkappa\lambda\mu} y_\lambda z_\mu = \sum\limits_{\mu} s_{\varkappa\mu}(y) z_\mu = \sum\limits_{\lambda} t_{\varkappa\lambda}(z) y_\lambda, \tag{1.}\]
then
\[s_{\alpha\beta}(x) = \sum\limits_{\varkappa} a_{\alpha\varkappa\beta} x_\varkappa = \sum\limits_{\varkappa, \lambda, \mu} a_{\alpha\varkappa\beta} a_{\varkappa\lambda\mu} y_\lambda z_\mu = \sum\limits_{\varkappa, \lambda, \mu} a_{\alpha\lambda\varkappa} a_{\varkappa\mu\beta} y_\lambda z_\mu = \sum\limits_{\varkappa} s_{\alpha\varkappa}(y) s_{\varkappa\beta}(z)\]
and
\[t_{\alpha\beta}(x) = \sum\limits_{\varkappa} a_{\alpha\beta\varkappa} x_\varkappa = \sum\limits_{\varkappa, \lambda, \mu} a_{\alpha\beta\varkappa} a_{\varkappa\lambda\mu} y_\lambda z_\mu = \sum\limits_{\varkappa, \lambda, \mu} a_{\alpha\varkappa\mu} a_{\varkappa\beta\lambda} y_\lambda z_\mu = \sum\limits_{\varkappa} t_{\alpha\varkappa}(z) t_{\varkappa\beta}(y).\]

By \(f(yz)\) or \(S(yz)\) I denote what \(f(x)\) or \(S(x)\) becomes when the \(n\) variables \(x_\varkappa\) in it are replaced by the coordinates \Go{en-q-F99-2-1}{(1.)} of the product \(yz\). Then we have\FA{q-F99-2-2}
\[S(yz) = S(y)S(z), \qquad T(yz) = T(z)T(y). \tag{2.}\]

\NFolio{F99}{509}Consequently, if \(S(x) = x_1 E_1 + x_2 E_2 + \cdots + x_n E_n\), then\FA{q-F99-2-3}
\[E_\beta E_\gamma = \sum\limits_{\alpha} a_{\alpha\beta\gamma} E_\alpha, \tag{3.}\]
and since \(S(x) = 0\) only when \(x = 0\), the \(n\) constant matrices \(E_1,\penalty300  E_2,\penalty300  \cdots E_n\) are linearly independent. They therefore form a \emph{representation} (cf. \Go{en-F99-s16}{§ 16}) of the group \((\varepsilon)\), and from this representation it follows that the hypothesis that the basic numbers are independent is compatible with the quadratic equations \Go{en-q-F99-1-2}{(2.)} \Go{en-F99-s1}{§ 1}, whose coefficients satisfy the equations \Go{en-q-F99-1-3}{(3.)} \Go{en-F99-s1}{§ 1} and the inequalities \Go{en-q-F99-3-1}{(1.)} \Go{en-F99-s3}{§ 3}, or in other words that no linear relations between the basic numbers flow from these conditions. Only on the strength of this certainty are proofs admissible that use the hypercomplex quantities themselves, such as the one attached to formula \Go{en-q-F99-3-3}{(3.)} \Go{en-F99-s3}{§ 3}.

Further, if \(T(x) = x_1 F_1 + x_2 F_2 + \cdots + x_n F_n\), then\FA{q-F99-2-4}
\[F_\beta F_\gamma = \sum\limits_{\alpha} a_{\alpha\gamma\beta} F_\alpha. \tag{4.}\]
Since the associative law holds for matrices, \(F_1,\penalty300  F_2,\penalty300  \cdots F_n\) form the \emph{basis} of a group, the \emph{antistrophic group} \((\varepsilon')\). Another representation of \((\varepsilon)\) is supplied by the matrix \(T'\) conjugate to \(T\). One could therefore also call \(T'\) the matrix of the group \((\varepsilon)\) and \(S'\) that of the antistrophic group \((\varepsilon')\).

If \(\zeta\) is a parameter, and if we set\FA{q-F99-2-5s}
\[\zeta_\mu = \sum\limits_{\varkappa, \lambda} a_{\varkappa\lambda\mu} \xi_\varkappa y_\lambda = \sum\limits_{\lambda} r_{\lambda\mu}(\xi) y_\lambda = \sum\limits_{\varkappa} s_{\varkappa\mu}(y) \xi_\varkappa, \tag{5*.}\]
then
\[r_{\alpha\beta}(\zeta) = \sum\limits_{\mu} a_{\mu\alpha\beta} \zeta_\mu = \sum\limits_{\varkappa, \mu} \xi_\varkappa s_{\varkappa\mu}(y) a_{\mu\alpha\beta}.\]
This is the coefficient of \(z_\beta\) in
\[\sum\limits_{\beta} r_{\alpha\beta}(\zeta) z_\beta = \sum\limits_{\varkappa, \mu} \xi_\varkappa s_{\varkappa\mu}(y) t_{\mu\alpha}(z) = \sum\limits_{\varkappa, \mu} \xi_\varkappa t_{\varkappa\mu}(z) s_{\mu\alpha}(y) = \sum\limits_{\mu, \beta} s_{\mu\alpha}(y) r_{\mu\beta}(\xi) z_\beta.\]
Hence\FA{q-F99-2-5}
\[r_{\alpha\beta}(\zeta) = \sum\limits_{\mu} s_{\mu\alpha}(y) r_{\mu\beta}(\xi)\tag{5.}\]
or
\[R(\zeta) = S'(y)R(\xi). \tag{5.}\]
If, finally, we set
\[\eta_\lambda = \sum\limits_{\varkappa, \mu} a_{\varkappa\lambda\mu} \xi_\varkappa z_\mu = \sum\limits_{\mu} r_{\lambda\mu}(\xi) z_\mu = \sum\limits_{\varkappa} t_{\varkappa\lambda}(z) \xi_\varkappa, \tag{6*.}\]
then
\[r_{\alpha\beta}(\eta) = \sum\limits_{\lambda} a_{\lambda\alpha\beta} \eta_\lambda = \sum\limits_{\varkappa, \lambda} \xi_\varkappa t_{\varkappa\lambda}(z) a_{\lambda\alpha\beta}\]
and hence
\[\sum\limits_{\alpha} r_{\alpha\beta}(\eta) y_\alpha = \sum\limits_{\varkappa, \lambda} \xi_\varkappa t_{\varkappa\lambda}(z) s_{\lambda\beta}(y) = \sum\limits_{\varkappa, \lambda} \xi_\varkappa s_{\varkappa\lambda}(y) t_{\lambda\beta}(z) = \sum\limits_{\alpha, \lambda} r_{\alpha\lambda}(\xi) t_{\lambda\beta}(z) y_\alpha,\]
\NFolio{F99}{510}and therefore\FA{q-F99-2-6}
\[r_{\alpha\beta}(\eta) = \sum\limits_{\lambda} r_{\alpha\lambda}(\xi) t_{\lambda\beta}(z)\tag{6.}\]
or
\[R(\eta) = R(\xi)T(z). \tag{6.}\]
With a suitable change of notation this gives:

\emph{If the parastrophic determinant does not vanish identically, and if for the value \(\zeta\) of the parameter the determinant of the matrix \(R_\zeta = R = (r_{\alpha\beta})\) is different from zero, then the substitution \(\xi_\alpha = \sum\limits_{\beta} r_{\alpha\beta} x_\beta\) turns \(R_\xi\) into \(RT_x\), and the conjugate substitution \(\xi_\beta = \sum\limits_{\alpha} r_{\alpha\beta} x_\alpha\) turns it into \(S'_x R\).}

\emph{Under that condition the group determinant is identically equal to the antistrophic group determinant and also, up to the factor \(|R|\), equal to the function into which the parastrophic determinant is turned by either one of those two conjugate substitutions; and all three determinants agree in their elementary divisors.}

If \(\xi,\penalty300  \eta,\penalty300  \zeta,\penalty300  \tau\) are arbitrary parameters, it follows from \Go{en-q-F99-1-9}{(9.)} \Go{en-F99-s1}{§ 1} that \(R_\eta^{-1} R_\xi\) commutes with \(R'^{-1}_\tau R'_\zeta\), or that the matrix \(R'_\zeta R_\eta^{-1} R_\xi R'^{-1}_\zeta\) is independent of \(\zeta\).

\Head{\SecMark{F99-s3}{§ 3}§ 3.}
If \(|R(\xi)|\) does not vanish identically, then neither of the two determinants \(|S(x)|\) and \(|T(x)|\) vanishes identically, and there is a number \(e\) for which \(S(e) = T(e) = E\). But if \(|R(\xi)| = 0\) identically, then I add to the hypotheses made so far the further one that neither of the two determinants\FA{q-F99-3-1}
\[|S(x)|, \qquad |T(x)|\tag{1.}\]
is identically zero. If we choose \(z\) so that \(|S(z)|\) and \(|T(z)|\) are both different from zero, then, because \(|S(z)|\) is different from zero, we can determine a number \(e\) that satisfies the equation \(ze = z\) (cf., for example, \textsc{Mol.} Theorem 1). Further, if \(x\) is an arbitrary quantity, then, because \(|T(z)|\) is different from zero, we can determine \(y\) so that \(yz = x\). Then we also have \(xe = x\) and \(zex = zx\), and so, because \(|S(z)|\) is different from zero, \(ex = x\). Since, further, \(S(z) = S(z)S(e)\) and \(T(z) = T(e)T(z)\) by \Go{en-q-F99-2-2}{(2.)} \Go{en-F99-s2}{§ 2}, we have \(S(e) = T(e) = E\).

The theorem of \Go{en-F99-s1}{§ 1} remains true when neither \(|S(x)|\) nor \(|T(x)|\) vanishes identically, even if \(|R(\xi)| = 0\) identically. For if we set \(\sum\limits_{\varkappa} u_{\alpha\varkappa} e_\varkappa = y_\alpha\), then
\[\sum\limits_{\beta, \varkappa} u_{\alpha\beta} s_{\beta\varkappa}(x) e_\varkappa = \sum\limits_{\gamma, \varkappa} s_{\alpha\gamma}(x) u_{\gamma\varkappa} e_\varkappa,\]
\NFolio{F99}{511}so
\[\sum\limits_{\beta} u_{\alpha\beta} x_\beta = \sum\limits_{\gamma} s_{\alpha\gamma}(x) y_\gamma = \sum\limits_{\beta} t_{\alpha\beta}(y) x_\beta,\]
and therefore \(u_{\alpha\beta} = t_{\alpha\beta}(y)\).

If \(|S(x)|\) is different from zero for a particular quantity \(x\), we can determine \(y\) so that \(xy = e\). Then, by \Go{en-q-F99-2-2}{(2.)} \Go{en-F99-s2}{§ 2}, \(T(y)T(x) = T(e) = E\). So if \(|S(x)|\) is different from zero for the value \(x\), then \(|T(x)|\) is also different from zero, and conversely. So if \(|S(x)| = 0\), then also \(|T(x)| = 0\). Every prime factor \(\Phi(x)\) of the group determinant \(|S(x)|\) is therefore also contained in the antistrophic determinant \(|T(x)|\), and conversely. In the two decompositions\FA{q-F99-3-2}
\[|S(x)| = \prod \Phi(x)^s, \qquad |T(x)| = \prod \Phi(x)^t\tag{2.}\]
exactly the same prime factors \(\Phi(x)\) occur, though the exponents \(s\) and \(t\) can be different, but only when \(|R(\xi)| = 0\) identically.

The simplest example of this possibility, as \textsc{Molien} has told me, is supplied by the only noncommutative group of order \(n = 3\), for which
\[x_1 = y_1 z_1, \qquad x_2 = y_2 z_2, \qquad x_3 = y_1 z_3 + y_3 z_2.\]
Accordingly
\[R(\xi) = \left( \begin{array}{ccc} \xi_1 & 0 & \xi_3 \\ 0 & \xi_2 & 0 \\ 0 & \xi_3 & 0 \end{array} \right), \quad S(y) = \left( \begin{array}{ccc} y_1 & 0 & 0 \\ 0 & y_2 & 0 \\ 0 & y_3 & y_1 \end{array} \right), \quad T(z) = \left( \begin{array}{ccc} z_1 & 0 & 0 \\ 0 & z_2 & 0 \\ z_3 & 0 & z_2 \end{array} \right),\]
so, decomposed into elementary divisors,
\[|S(x)| = x_1 x_1 x_2, \quad |T(x)| = x_1 x_2 x_2, \quad |uR(\xi) + vR'(\xi)| = -(\xi_1 + \xi_2) \xi_3^2 uv(u + v).\]
From the equation \Go{en-q-F99-2-2}{(2.)} \Go{en-F99-s2}{§ 2} it follows by repeated application that
\[S_x^\varkappa = S(x^\varkappa), \quad T_x^\varkappa = T(x^\varkappa).\]
By \(u,\penalty300  v,\penalty300  w\) I always mean ordinary (not hypercomplex) quantities here. If \(g(u)\) is a polynomial in the variable \(u\), and so \(g((x))\) a polynomial in the hypercomplex quantity \(x\) itself, it follows that\FA{q-F99-3-3}
\[g(S_x) = S(g((x))), \quad g(T_x) = T(g((x))). \tag{3.}\]
Accordingly, if one of the expressions \(g((x))\), \(g(S_x)\) or \(g(T_x)\) vanishes for all values of \(x\), then the other two vanish as well (\textsc{Mol.} § 4). The equation of lowest degree that a matrix \(S_x = S\) satisfies, \(g(S) = 0\), is called its \emph{reduced equation}. The function \(g(u)\) is found by dividing the \emph{characteristic determinant} of \(S\), the determinant of the matrix
\[uE - S(x) = S(ue - x) \tag{4.}\]
\NFolio{F99}{512}by the greatest common divisor of its minors of order \((n - 1)\). By \Go{en-q-F99-3-3}{(3.)}, \(S\) and \(T\) satisfy the same reduced equation, \(g(S) = 0\) and \(g(T) = 0\), and this is at the same time the equation of lowest degree that a variable quantity \(x\) satisfies, \(g((x)) = 0\). So even though the determinants of the two antistrophic groups can be different, their first elementary divisors always agree.

The reduced function \(g(u)\) vanishes for each of the \emph{characteristic roots} of \(S\), that is, the roots of the \emph{characteristic equation} \(|uE - S| = 0\). This proves once again that the two antistrophic group determinants contain exactly the same prime factors.

\Head{\SecMark{F99-s4}{§ 4}§ 4.}
If \(\Theta(x) = |S(x)|\) is the group determinant, then \(\Theta(yz) = \Theta(y)\Theta(z)\) by \Go{en-q-F99-2-2}{(2.)} \Go{en-F99-s2}{§ 2}. In every prime factor \(\Phi(x)\) of \(\Theta(x)\) I imagine the constant factor chosen so that \(\Phi(e) = 1\). If \(\Phi(x)\) is then such a factor, or a product of several of them, we also have\FA{q-F99-4-1}
\[\Phi(yz) = \Phi(y)\Phi(z). \tag{1.}\]
Conversely, every homogeneous function \(\Phi(x)\) that has this property must be a product of prime factors of \(\Theta(x)\) (\emph{Gr.} \Go{en-F92-s1}{§ 1}). For if we determine \(y\) so that \(xy = \Theta(x)e\), then \(y_1,\penalty300  y_2,\penalty300  \cdots y_n\) are found from \(n\) linear equations with the determinant \(\Theta(x)\), and are therefore \emph{polynomials} in \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\). If \(r\) is the degree of \(\Phi(x)\), then by \Go{en-q-F99-4-1}{(1.)}
\[\Phi(x)\Phi(y) = \Theta(x)^r.\]

The roots \(u_1,\penalty300  u_2,\penalty300  \cdots u_r\) of the equation \(\Phi(ue - x) = 0\) I call the \emph{characteristic roots} of \(\Phi(x)\). Then\FA{q-F99-4-2}
\[\Phi(ue - x) = u^r - \Phi_1(x)u^{r-1} + \Phi_2(x)u^{r-2} - \cdots \pm \Phi_r(x) = (u - u_1)(u - u_2) \cdots (u - u_r). \tag{2.}\]
The sum of the \(r\) roots, \(\Phi_1(x)\) or
\[u_1 + u_2 + \cdots + u_r = \chi(x) = \sum\limits_{\alpha} \chi_\alpha x_\alpha, \tag{3.}\]
I call the \emph{trace} of \(\Phi(x)\). The system of its \(n\) coefficients, which I likewise denote by \(\chi\) and call the \emph{characteristic parameter} for \(\Phi(x)\), determines the function \(\Phi(x)\) completely (\textsc{Mol.} § 3; \emph{Gr.} \Go{en-F92-s3}{§ 3}). For if
\[g(u) = a(u + v_1)(u + v_2) \cdots (u + v_m)\]
is a polynomial in \(u\), then also
\[y = g((x)) = a(x + v_1 e)(x + v_2 e) \cdots (x + v_m e)\]
\NFolio{F99}{513}and therefore by \Go{en-q-F99-4-1}{(1.)}
\[\Phi(y) = a^r \Phi(x + v_1 e)\Phi(x + v_2 e) \cdots \Phi(x + v_m e).\]
If we set
\[\Phi(x + ve) = (u_1 + v)(u_2 + v) \cdots (u_r + v)\]
here, we obtain
\[\Phi(y) = g(u_1)g(u_2) \cdots g(u_r).\]
If we now replace \(g(u)\) by \(g(u) - v\), we see that \(g(u_1), g(u_2) \cdots g(u_r)\) are the characteristic roots of \(\Phi(y)\). Hence
\[\chi(g((x))) = g(u_1) + g(u_2) + \cdots + g(u_r)\tag{4.}\]
and in particular\FA{q-F99-4-5}
\[\chi(x^\varkappa) = u_1^\varkappa + u_2^\varkappa + \cdots + u_r^\varkappa, \tag{5.}\]
so for \(\varkappa = 0\)
\[r = \chi(e) = \sum\limits_{\alpha} \chi_\alpha e_\alpha. \tag{6.}\]

By the well-known relations between the coefficients of an equation and the power sums of its roots we therefore have, identically, for prime functions of degree one
\[\chi(x)\chi(y) - \chi(xy) = 0, \qquad \chi_\beta \chi_\gamma = \sum\limits_{\alpha} a_{\alpha\beta\gamma} \chi_\alpha, \tag{7.}\]
for those of degree two
\[\chi(x)\chi(y)\chi(z) - \chi(x)\chi(yz) - \chi(y)\chi(zx) - \chi(z)\chi(xy) + \chi(xyz) + \chi(xzy) = 0. \tag{8.}\]
The general law by which these equations are formed I have explained in \emph{Gr.} \Go{en-F92-s3}{§ 3}.

In particular, the number of different linear prime functions is equal to the number of solutions of the equations \Go{en-q-F99-1-2}{(2.)} \Go{en-F99-s1}{§ 1} in ordinary numbers (\textsc{Ded.} (19.)). As I will show in \Go{en-F99-s6}{§ 6}, these solutions are all linearly independent.

If \(\Theta(x)\) is different from zero for a particular value \(x\), then by \Go{en-q-F99-4-1}{(1.)} \Go{en-F99-s4}{§ 4}
\[\Phi(x^{-1}yx + ue) = \Phi(x^{-1})\Phi(y + ue)\Phi(x) = \Phi(y + ue)\]
and therefore \(\chi(x^{-1}yx) = \chi(y)\), or, if we replace \(y\) by \(xy\) (\textsc{Mol.} Theorem 14; \emph{Gr.} \Go{en-F92-s3}{§ 3}, \Go{en-q-F92-3-13}{(13.)}),\FA{q-F99-4-9}
\[\chi(xy) = \chi(yx). \tag{9.}\]
The matrix of this symmetric bilinear form \(F(\chi,\penalty300  x,\penalty300  y)\) is\FA{q-F99-4-10}
\[R_\chi = R'_\chi. \tag{10.}\]

So if we call \(\xi\) a \emph{symmetric parameter} when it satisfies the equations \(r_{\alpha\beta}(\xi) = r_{\beta\alpha}(\xi)\) or \(R_\xi = R'_\xi\), then \(\chi\) is such a parameter.

\NFolio{F99}{514}A quantity \(x\) is called an \emph{invariant quantity} of the group \((\varepsilon)\) if it commutes with every quantity \(y\) of this group, \(xy = yx\). Accordingly
\[\sum\limits_{\gamma} a_{\alpha\beta\gamma} x_\gamma = \sum\limits_{\gamma} a_{\alpha\gamma\beta} x_\gamma \qquad \text{or} \qquad t_{\alpha\beta}(x) = s_{\alpha\beta}(x).\]
Conversely, if the variability of \(x\) is restricted by the equation \(S(x) = T(x)\), then \(x\) is an invariant quantity of \((\varepsilon)\).

Even the more general equation \(S(x) = T(y)\) or
\[x_1 E_1 + \cdots + x_n E_n = y_1 F_1 + \cdots + y_n F_n\]
can, by \Go{en-q-F99-1-14}{(14.)} \Go{en-F99-s1}{§ 1}, hold only if \(x = y\) is an invariant quantity. The group formed by the invariant quantities is thus the greatest common divisor of the two antistrophic groups \Go{en-q-F99-2-3}{(3.)} and \Go{en-q-F99-2-4}{(4.)} \Go{en-F99-s2}{§ 2}.

If \(y\) varies without restriction, but \(x\) is an invariant variable, then \(S(x) = T(x)\) commutes with \(S(y)\), and so the characteristic roots \(u_1,\penalty300  u_2,\penalty300  \cdots\) of the matrix \(S(x)\) can be assigned to the characteristic roots \(v_1,\penalty300  v_2,\penalty300  \cdots\) of the matrix \(S(y)\) in such a way that \(u_1 v_1, u_2 v_2 \cdots\) are the characteristic roots of \(S(x)S(y) = S(xy)\). Therefore we also have
\[\Phi(ue - xy) = (u - u_1 v_1)(u - u_2 v_2) \cdots (u - u_r v_r),\]
where \(u_1,\penalty300  u_2,\penalty300  \cdots u_r\) depend only on \(x\), and \(v_1,\penalty300  v_2,\penalty300  \cdots v_r\) only on \(y\). Setting \(y = e\), we see that \(u_1,\penalty300  u_2,\penalty300  \cdots u_r\) are the characteristic roots of \(\Phi(x)\); setting \(x = e\), that \(v_1,\penalty300  v_2,\penalty300  \cdots v_r\) are those of \(\Phi(y)\).

In determining how these roots are assigned to one another in the decomposition above, I restrict myself to the case where \(\Phi(y)\) is a prime function. Then \(\Phi(ue - y)\) is irreducible as a function of \(u\), that is, it cannot be represented as a product of polynomials in \(u\) whose coefficients are rational functions of the \(n\) quantities \(y_1,\penalty300  y_2,\penalty300  \cdots y_n\), which vary without restriction. Since \(u_1\) is independent of these, the function \(\Phi(ue - u_1 y)\) of the variable \(u\) is irreducible in the same sense. The function \(\Phi(ue - xy)\) has the factor \(u - u_1 v_1\) in common with it, and is consequently identical with it, \(\Phi(ue - xy) = \Phi(ue - u_1 y)\). Therefore \(\chi(xy) = u_1 \chi(y)\), and so, for \(y = e\), \(\chi(x) = ru_1\). If we set \(u = 0\), \(y = e\), we get \(\Phi(x) = u_1^r\). This gives the theorem (\emph{Gr.} \Go{en-F92-s6}{§ 6}):

\emph{If \(\chi(x)\) is the trace of the prime factor \(\Phi(x)\) of degree \(r\) of the group determinant, and if \(y\) is a quantity that varies without restriction, but \(x\) an invariant one, then}\FA{q-F99-4-11}
\[\chi(x)\chi(y) = r\chi(xy) = \chi(e)\chi(xy) \tag{11.}\]
\NFolio{F99}{515}\emph{and}\FA{q-F99-4-12}
\[\Phi(x) = \left( \frac{1}{r} \chi(x) \right)^r, \qquad \Phi(ue - x) = \left( u - \frac{1}{r} \chi(x) \right)^r\tag{12.}\]
\emph{is the \(r\)th power of a linear function, and the \(r\) characteristic roots of \(\Phi(x)\) are all equal to \(\frac{1}{r} \chi(x)\).}

\Head{\SecMark{F99-s5}{§ 5}§ 5.}
If \(t = xy\), then \(t + ux = x(y + ue)\) and consequently, if \(\Phi(x)\) is a factor of a power of \(\Theta(x)\), \(\Phi(t + ux) = \Phi(x)\Phi(y + ue)\). Comparing the coefficients of \(u^{r-1}\) here, we obtain
\[\sum\limits_{\alpha} \frac{\partial \Phi(x)}{\partial x_\alpha} t_\alpha = \Phi(x)\chi(y),\]
so, because \(t_\alpha = \sum\limits_{\beta} s_{\alpha\beta}(x) y_\beta\),
\[\sum\limits_{\alpha} \frac{\partial \Phi(x)}{\partial x_\alpha} s_{\alpha\beta} = \Phi(x)\chi_\beta.\]
In this way, and by means of the decomposition \(yx + ux = (y + ue)x\), we obtain (\emph{Gr.} \Go{en-F92-s5}{§ 5}, \Go{en-q-F92-5-3}{(3.)})
\[\sum\limits_{\varkappa} \frac{\partial \Phi(x)}{\partial x_\varkappa} s_{\varkappa\alpha}(x) = \sum\limits_{\varkappa} \frac{\partial \Phi(x)}{\partial x_\varkappa} t_{\varkappa\alpha}(x) = \Phi(x)\chi_\alpha. \tag{1.}\]
So if we set \(\xi_\varkappa = \frac{\partial \Phi}{\partial x_\varkappa}\) in formula \Go{en-q-F99-2-5s}{(5*.)} \Go{en-F99-s2}{§ 2}, then \(\zeta_\mu = \Phi \chi_\mu\), and by \Go{en-q-F99-2-5}{(5.)} and \Go{en-q-F99-2-6}{(6.)} \Go{en-F99-s2}{§ 2} we therefore have (\emph{Gr.} \Go{en-F92-s4}{§ 4}, \Go{en-q-F92-4-1}{(1.)})\FA{q-F99-5-2}
\[S'(x)\, R\left( \frac{\partial \Phi}{\partial x} \right) = R\left( \frac{\partial \Phi}{\partial x} \right) T(x) = \Phi(x)\, R(\chi), \tag{2.}\]
where the matrix is given by
\[R\left( \frac{\partial \Phi}{\partial x} \right) = \left( \sum\limits_{\varkappa} a_{\varkappa\alpha\beta} \frac{\partial \Phi}{\partial x_\varkappa} \right).\]
If this turns into
\[R_1 u^{r-1} + R_2 u^{r-2} + \cdots + R_r\]
when \(x\) is replaced by \(ue - x\), then by \Go{en-q-F99-4-2}{(2.)} \Go{en-F99-s4}{§ 4}
\[(R_1 u^{r-1} + \cdots + R_r)(Eu - T) = R_\chi (u^r - \Phi_1 u^{r-1} + \Phi_2 u^{r-2} - \cdots \pm \Phi_r).\]
Comparing the coefficients of \(u^r,\penalty300  u^{r-1},\penalty300  \cdots u^0\), we obtain \(r + 1\) equations. If we multiply these on the right by \(T^r,\penalty300  T^{r-1},\penalty300  \cdots T^0\) and add them, the result is (\emph{Gr.} \Go{en-F92-s4}{§ 4}, \Go{en-q-F92-4-5}{(5.)})\FA{q-F99-5-3}
\[R_\chi (T^r - \Phi_1 T^{r-1} + \Phi_2 T^{r-2} - \cdots \pm \Phi_r) = 0\tag{3.}\]
or more simply
\[R_\chi \Phi(xE - eT) = 0.\]
\NFolio{F99}{516}In the same way we get \(\Phi(xE-eS')R_{\chi} = 0\), and so, taking the conjugate matrices, by \Go{en-q-F99-4-10}{(10.)} \Go{en-F99-s4}{§ 4}
\[R_{\chi}\Phi(xE-eS) = 0 \quad , \qquad R_{\chi}\Phi(xE-eT) = 0. \tag{3.}\]
By \Go{en-q-F99-3-3}{(3.)} \Go{en-F99-s3}{§ 3} we can also write \(S\big(\Phi(x-((x))e)\big)\) for \(\Phi(xE-eS)\), that is, \(S(y)\), where \(y = g((x))\) and \(g(u) = \Phi(x-ue)\).

The formula \Go{en-q-F99-5-2}{(2.)}, on which the development that follows essentially rests, can also be reached by setting \(t = xyz\) (or \(yzx\)) and, in the equation
\[\sum\limits_{\varkappa} \frac{\partial \Phi(x)}{\partial x_{\varkappa}}\, t_{\varkappa} = \Phi(x)\chi(yz),\]
in which
\[t_{\varkappa} = \sum a_{\varkappa\lambda\mu} x_{\lambda} a_{\mu\alpha\beta} y_{\alpha} z_{\beta} \quad , \qquad \chi(yz) = \sum r_{\alpha\beta}(\chi) y_{\alpha} z_{\beta},\]
comparing the coefficients of \(y_{\alpha} z_{\beta}\).

\Head{\SecMark{F99-s6}{§ 6}§ 6.}
The smallest number of independent linear combinations of the variables by which a function or a system of functions can be expressed I call its \emph{linear rank}, or even just its \emph{rank}, whenever confusion with the concept of the rank of a determinant or matrix is ruled out. The linear rank \(m\) of a quadratic function
\[\sum\limits_{\alpha,\beta} r_{\alpha\beta}(\chi) x_{\alpha} x_{\beta} = F(\chi, x, x) = \chi(x^2) = \Phi_1^2 - 2\Phi_2\tag{1.}\]
is equal to the rank of the symmetric matrix \(R_{\chi}\) formed from its coefficients, and equal to the linear rank of the system of the \(n\) linear functions\FA{q-F99-6-2}
\[\sum\limits_{\beta} r_{\alpha\beta}(\chi) x_{\beta}, \tag{2.}\]
the halves of the derivatives of the quadratic function. \(\chi(x^2)\) can be represented by any \(m\) of precisely these linear functions that are independent of one another. In the same way its covariant, the symmetric bilinear form
\[\sum\limits_{\alpha,\beta} r_{\alpha\beta}(\chi) x_{\alpha} y_{\beta} = F(\chi, x, y) = \chi(xy) = \chi(yx)\tag{3.}\]
can be expressed by those \(m\) variables and by the \(m\) that are independent of one another among the \(n\) variables \(\sum\limits_{\beta} r_{\alpha\beta} y_{\beta}\).

The trilinear function \(\chi(xyz) = \chi((xy)z)\) is a bilinear function of the coordinates of \(xy\) and of \(z\), and so can be expressed by the \(m\) variables that are independent of one another among the \(n\) variables \(\sum\limits_{\beta} r_{\alpha\beta} z_{\beta}\). It is equal to \(\chi(x(yz)) = \chi(z(xy)) = \chi((zx)y)\), \NFolio{F99}{517}and so also depends only on the variables \(\sum\limits_{\beta} r_{\alpha\beta} x_{\beta}\) and the variables \(\sum\limits_{\beta} r_{\alpha\beta} y_{\beta}\). The same holds for \(\chi(xyzt) = \chi(yztx) = \chi(ztxy) = \chi(txyz)\). Hence
\[\chi(x^{\varkappa}) = u_1^{\varkappa} + u_2^{\varkappa} + \cdots + u_r^{\varkappa}\]
too depends only on the variables \Go{en-q-F99-6-2}{(2.)}, and so does the product \(\Phi(x) = u_1 u_2 \cdots u_r\), which is a polynomial in those power sums. Conversely, the linear combinations of the variables \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) on which \(\Phi(x)\) depends also suffice to express the functions \(\Phi_1(x),\penalty300  \Phi_2(x),\penalty300  \cdots\) that occur in the expansion of \(\Phi(ue-x)\), and so also \(\chi(x^2)\).

I. \emph{If \(\Phi(x)\) is a product of prime factors of the group determinant, and \(\chi(x)\) the trace of \(\Phi(x)\), then the linear rank of \(\Phi(x)\) is equal to that of the quadratic function \(\chi(x^2)\), and so equal to the rank of the matrix \(R_{\chi}\), and the function \(\Phi(x)\) can be expressed by the derivatives of \(\chi(x^2)\).}

Now let \(\Phi,\penalty300  \Phi',\penalty300  \Phi'',\penalty300  \cdots\) be the \(k\) different prime factors of \(\Theta\), and \(\chi,\penalty300  \chi',\penalty300  \chi'',\penalty300  \cdots\) their traces. If \(C,\penalty300  C',\penalty300  C'',\penalty300  \ldots\) are then any matrices of degree \(n\), I will show: A relation\FA{q-F99-6-4}
\[C R_{\chi} + C' R_{\chi'} + C'' R_{\chi''} + \cdots = 0\tag{4.}\]
can hold only if, individually,
\[C R_{\chi} = C' R_{\chi'} = C'' R_{\chi''} = \cdots = 0.\]
For by \Go{en-q-F99-5-2}{(2.)} \Go{en-F99-s5}{§ 5}
\[R_{\chi} = R\left(\frac{\partial l(\Phi)}{\partial x}\right) T(x)\]
and therefore, since \(|T(x)|\) is different from zero,
\[C R\left(\frac{\partial l(\Phi)}{\partial x}\right) + C' R\left(\frac{\partial l(\Phi')}{\partial x}\right) + C'' R\left(\frac{\partial l(\Phi'')}{\partial x}\right) + \cdots = 0.\]
Now let \(\Psi = \Phi'\Phi'' \cdots\) be the product of the \(k-1\) prime functions different from \(\Phi\). Multiplying by \(\Phi\Psi\), we see that the elements of the matrix \(\Psi(x) C R\left(\frac{\partial \Phi}{\partial x}\right)\) are all divisible by the function \(\Phi(x)\) of degree \(r\), and so, because \(\Phi\) and \(\Psi\) are relatively prime, those of the matrix \(C R\left(\frac{\partial \Phi}{\partial x}\right)\) are too. But since these are only of degree \((r-1)\), they must be zero. Therefore
\[0 = C R\left(\frac{\partial l(\Phi)}{\partial x}\right) T(x) = C R_{\chi}.\]

This result can also be reached by means of formula \Go{en-q-F99-5-3}{(3.)} \Go{en-F99-s5}{§ 5}. By this formula \(R_{\chi'}\Psi(xE-eS) = 0\), and because any two polynomials in the matrix \(S\) commute with each other, also
\[R_{\chi''}\Psi(xE-eS) = R_{\chi''}\Phi''(xE-eS)\Phi'(xE-eS) \cdots = 0.\]
\NFolio{F99}{518}Consequently we also have
\[C R_{\chi}\big(\Psi(xE-eS) + \Phi(xE-eS)\big) = 0.\]
The determinant of the matrix in the parentheses, a function of \(S\), is different from zero, because the function \(\Psi(x-ue) + \Phi(x-ue)\) of the variable \(u\) does not vanish for any root of the characteristic equation \(\Theta(x-ue) = 0\). Consequently \(C R_{\chi} = 0\) must hold.

If \(m,\penalty300  m',\penalty300  m'',\penalty300  \cdots\) are the ranks of the matrices \(R_{\chi},\penalty300  R_{\chi'},\penalty300  R_{\chi''},\penalty300  \cdots\), then among the \(n\) variables \(\sum\limits_{\beta} r_{\alpha\beta}(\chi') x_{\beta}\) exactly \(m'\) are independent, among the \(n\) variables \(\sum\limits_{\beta} r_{\alpha\beta}(\chi'') x_{\beta}\) exactly \(m''\), and so on. But the \(m + m' + m'' + \cdots\) linear combinations of the \(n\) variables \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) obtained in this way are all independent of one another. For a relation
\[\sum\limits_{\alpha} c_{\alpha}\big(\sum\limits_{\beta} r_{\alpha\beta}(\chi) x_{\beta}\big) + \sum\limits_{\alpha} c'_{\alpha}\big(\sum\limits_{\beta} r_{\alpha\beta}(\chi') x_{\beta}\big) + \sum\limits_{\alpha} c''_{\alpha}\big(\sum\limits_{\beta} r_{\alpha\beta}(\chi'') x_{\beta}\big) + \cdots = 0\]
that is an identity in \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) can hold only if the \(k\) partial sums vanish individually. The \(n\) equations
\[\sum\limits_{\alpha} c_{\alpha} r_{\alpha\beta}(\chi) + \sum\limits_{\alpha} c'_{\alpha} r_{\alpha\beta}(\chi') + \sum\limits_{\alpha} c''_{\alpha} r_{\alpha\beta}(\chi'') + \cdots = 0\]
have, after all, the form \Go{en-q-F99-6-4}{(4.)} if \(C\) is a matrix in which one row consists of the elements \(c_1,\penalty300  c_2,\penalty300  \cdots c_n\), while the elements of the other rows vanish.

Since \(\sum\limits_{\alpha} \chi_{\alpha} x_{\alpha} = \sum\limits_{\alpha} e_{\alpha}\big(\sum\limits_{\beta} r_{\alpha\beta}(\chi) x_{\beta}\big)\) is a linear combination of the \(n\) variables \Go{en-q-F99-6-2}{(2.)}, the \(k\) functions\FA{q-F99-6-5}
\[\chi(x), \quad \chi'(x), \quad \chi''(x), \cdots\tag{5.}\]
are also linearly independent.

Further, \(\chi(x^2)\) can be expressed as a quadratic function of \(m\) independent variables with nonvanishing determinant, \(\chi'(x^2)\) as a function of \(m'\) variables of rank \(m'\), and so on, and these \(m + m' + m'' + \cdots\) variables are all independent of one another. So if \(c,\penalty300  c',\penalty300  c'',\penalty300  \cdots\) are constants, the rank of the quadratic function
\[c\chi(x^2) + c'\chi'(x^2) + c''\chi''(x^2) + \cdots\]
is equal to the sum of the ranks of the individual summands. The rank of \(c\chi(x^2)\) is 0 or \(m\), according as \(c = 0\) or not.

II. \emph{The rank of the matrix \(c R_{\chi} + c' R_{\chi'} + c'' R_{\chi''} + \cdots\) is equal to the sum of the ranks of the matrices \(c R_{\chi},\penalty300  c' R_{\chi'},\penalty300  c'' R_{\chi''},\penalty300  \cdots\).}

\emph{The linear rank of a product of prime factors of the group determinant is equal to the sum of the ranks of its \emph{different} prime factors.}

\NFolio{F99}{519}\Head{\SecMark{F99-s7}{§ 7}§ 7.}
The traces of the determinants \(|S(x)|\) and \(|T(x)|\) I denote by\FA{q-F99-7-1}
\[\sigma(x) = \sum\limits_{\alpha} \sigma_{\alpha} x_{\alpha} = \sum\limits_{\varkappa} s_{\varkappa\varkappa}(x) \quad , \qquad \tau(x) = \sum\limits_{\alpha} \tau_{\alpha} x_{\alpha} = \sum\limits_{\varkappa} t_{\varkappa\varkappa}(x). \tag{1.}\]
Their coefficients are\FA{q-F99-7-2}
\[\sigma_{\alpha} = \sum\limits_{\varkappa} a_{\varkappa\alpha\varkappa} \quad , \qquad \tau_{\alpha} = \sum\limits_{\varkappa} a_{\varkappa\varkappa\alpha}, \tag{2.}\]
and by \Go{en-q-F99-3-2}{(2.)} \Go{en-F99-s3}{§ 3}
\[\begin{aligned} \sigma &= s\chi + s'\chi' + s''\chi'' + \cdots = \sum s\chi \quad , \\ \tau &= t\chi + t'\chi' + t''\chi'' + \cdots = \sum t\chi. \end{aligned} \tag{3.}\]
Hence, by Theorem II, \Go{en-F99-s6}{§ 6}, the matrices \(R_{\sigma}\) and \(R_{\tau}\) both have the rank \(m + m' + m'' + \cdots\).

A group \((\varepsilon)\) for which the determinant of the symmetric matrix
\[R_{\sigma} = P = (p_{\alpha\beta})\tag{4.}\]
is different from zero I call a \emph{\textsc{Dedekind} group} (\textsc{Ded}. (27.)), since \textsc{Dedekind} was the first to recognize the significance of this condition, at least for the commutative groups. For such a group, by the theorem of \Go{en-F99-s2}{§ 2}, \(\Theta(x) = |S(x)| = |T(x)|\), so \(\sigma = \tau\), and the rank of \(R_{\sigma}\) is
\[n = m + m' + m'' + \cdots = \sum m.\]
A \textsc{Dedekind} group can thus also be defined as one whose order is equal to the linear rank of its determinant. If
\[\psi = \chi + \chi' + \chi'' + \cdots = \sum \chi\]
is the trace of the product of the \(k\) different prime factors of \(\Theta\),
\[\Psi(x) = \Phi\Phi'\Phi'' \cdots = \Pi\Phi(x),\]
then by Theorem II, \Go{en-F99-s6}{§ 6}, \(R_{\psi}\) also has the rank \(\sum m = n\). Accordingly \(|R_{\psi}|\) is different from zero. But by \Go{en-q-F99-5-3}{(3.)} \Go{en-F99-s5}{§ 5}
\[R_{\psi}\Psi(Se-Ex) = 0,\]
and consequently
\[\Psi(Se-Ex) = 0. \tag{5.}\]
Since the function\FA{q-F99-7-6}
\[g(u) = \Psi(ue-x) = \Pi\Phi(ue-x)\tag{6.}\]
has no multiple factors, \(g(S) = 0\) is therefore the reduced equation for the matrix \(S\) (cf. \textsc{Mol}. Theorem 24).

\NFolio{F99}{520}This can also be seen as follows: By \Go{en-q-F99-5-2}{(2.)} \Go{en-F99-s5}{§ 5}
\[S' R\left(\frac{\partial \Theta}{\partial x}\right) = \Theta R_{\sigma}.\]
Now \(\Theta S'^{-1} = \overline{S'}\) is the matrix adjoint to \(S'\), and accordingly (\textsc{Ded}. (63.))
\[\overline{S'} = R\left(\frac{\partial \Theta}{\partial x}\right) R_{\sigma}^{-1}. \tag{7.}\]
The elements of the matrix \(\overline{S'}\) are the minors of order \((n-1)\) of \(\Theta\). These are thus linear combinations of the derivatives of \(\Theta\) with respect to the \(n\) variables \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\). Conversely, the derivatives of a determinant are linear combinations of its minors. Hence the greatest common divisor of the minors is equal to that of the derivatives, and so, if we replace \(x\) by \(ue-x\), equal to
\[\Pi\big(\Phi(ue-x)\big)^{s-1}.\]
But by the rule mentioned in \Go{en-F99-s3}{§ 3} the reduced equation \(g(S) = 0\) is found by dividing
\[\Theta(ue-x) = \Pi\big(\Phi(ue-x)\big)^{s}\]
by that expression, and consequently \(g(u)\) is the function \Go{en-q-F99-7-6}{(6.)}. The roots \(u_1,\penalty300  u_2,\penalty300  \cdots u_p\) of the equation \(g(u) = 0\) are the \(p = r + r' + r'' + \cdots\) different ones among the \(n\) roots \(u_1,\penalty300  u_2,\penalty300  \cdots u_n\) of the equation \(\Theta(ue-x) = 0\).

\Head{\SecMark{F99-s8}{§ 8}§ 8.}
If \(A\) and \(B\) are two commuting matrices of degree \(n\), their characteristic roots \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) and \(b_1,\penalty300  b_2,\penalty300  \cdots b_n\) can be assigned to one another in such a way that \(f(a_1,\penalty300  b_1),\penalty300  f(a_2,\penalty300  b_2),\penalty300  \cdots f(a_n,\penalty300  b_n)\) are the characteristic roots of the matrix \(f(A, B)\), and this assignment is independent of the choice of the polynomial \(f(u, v)\). In \Go{en-F99-s3}{§ 3} of the preceding paper I have further proved:

I. \emph{If the characteristic determinants of two (or more) matrices \(A\) and \(B\) that commute with one another decompose into nothing but linear elementary divisors, then every matrix \(f(A, B)\) has the same property.}

II. \emph{If, moreover, \(b_{\varkappa} = b_{\lambda}\) always holds when \(a_{\varkappa} = a_{\lambda}\), then \(B\) is a polynomial in \(A\).}

Now
\[g(u, x) = \Pi\Phi(ue-x)\tag{1.}\]
is a polynomial of degree \(p\) in \(u\), whose coefficients are polynomials in the \(n\) variables \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\). The \(p\) roots \(u_1,\penalty300  u_2,\penalty300  \cdots u_p\) of the equation \(g(u, x) = 0\) are all different from one \NFolio{F99}{521}another. If \(X = S(x)\), then the elementary divisors of \(|uE-X|\) are all linear and \(X\) satisfies the equation \(g(X, x) = 0\).

This equation, an identity in \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\), is therefore also satisfied by every special system of values of the variables. For such a system \(u_1,\penalty300  u_2,\penalty300  \cdots u_p\) need not all be different, the elementary divisors of \(|uE-X|\) need not all be linear, and \(g(X, x) = 0\) need not be the reduced equation for \(X\). But if \(x\) is chosen so that \(u_1,\penalty300  u_2,\penalty300  \cdots u_p\) are different, then \(g(X, x) = 0\) is the reduced equation for the matrix \(X\). For the equation \(|uE-X| = 0\) cannot have more than \(p\) different roots, and if \(\psi(X) = 0\), then \(\psi(u)\) must vanish for every root of this characteristic equation. Since the equation \(g(u, x) = 0\) then has no multiple root, the elementary divisors of \(|uE-X|\) are all linear.

Let \(x\) be chosen as just now, and let \(y\) be a quantity that commutes with \(x\). Then the matrix \(Y = S(y)\) also commutes with \(X = S(x)\). Hence the determinant\FA{q-F99-8-2}
\[|uX + vY + wE| = |S(ux + vy + we)| = \Pi\big(\Phi(ux + vy + we)\big)^{s}\tag{2.}\]
is a product of linear factors \(uu_{\alpha} + vv_{\alpha} + w\), in which \(u_{\alpha}\) and \(v_{\alpha}\) are associated characteristic roots of the two commuting matrices \(X\) and \(Y\), and therefore\FA{q-F99-8-3}
\[\Phi(ux + vy + we) = \mathop{\Pi^{r}}\limits_{\alpha} (uu_{\alpha} + vv_{\alpha} + w)\tag{3.}\]
is also a product of linear functions of \(u,\penalty300  v,\penalty300  w\). Setting \(v = 0\) or \(u = 0\), we see: to the \(r\) characteristic roots \(u_1, \cdots u_r\) of \(\Phi(x)\) the \(r\) roots \(v_1, \cdots v_r\) of \(\Phi(y)\) are assigned in a definite order, and consequently also to the \(p\) roots \(u_1, \cdots u_p\) of \(g(u, x) = 0\) the \(p\) roots \(v_1, \cdots v_p\) of \(g(v, y) = 0\). Since, further, \(u_1, \cdots u_p\) are different, the formulas \Go{en-q-F99-8-2}{(2.)} and \Go{en-q-F99-8-3}{(3.)} show that to any two equal roots \(u_{\varkappa} = u_{\lambda}\) among the \(n\) characteristic roots \(u_1, \cdots u_n\) of \(X\) equal roots \(v_{\varkappa} = v_{\lambda}\) of \(Y\) are assigned.

If \(l\) is a constant, then \(v_1 - lu_1, \cdots v_p - lu_p\) are the roots of the equation \(g(w, y-lx) = 0\). If \(l\) is not equal to one of the fractions \(\frac{v_{\alpha} - v_{\beta}}{u_{\alpha} - u_{\beta}}\), then those \(p\) roots are all different, and consequently the elementary divisors of the characteristic determinant of the matrix \(Z = Y - lX\) are all linear. Since \(X\) and \(Z\) commute, and \(Y = lX + Z\) is a function of \(X\) and \(Z\), the elementary divisors of \(|vE-Y|\) are, by Theorem I, also all linear. By Theorem II, therefore, \(Y\) is a polynomial in \(X\) (cf. \textsc{Mol}. Theorem 27).

The equation of lowest degree that \(x\) satisfies has the degree \(p\). Hence \(x^0,\penalty300  x^1,\penalty300  \cdots x^{p-1}\) are linearly independent, but every \NFolio{F99}{522}polynomial in \(x\) is dependent on these \(p\). The linear equations \(xy - yx = 0\) between the \(n\) unknowns \(y_1,\penalty300  y_2,\penalty300  \cdots y_n\) therefore have exactly \(p\) independent solutions. The matrix of their coefficients \(S(x) - T(x)\) therefore has the rank \(n-p\).

III. \emph{If for a particular quantity \(x\) of a \textsc{Dedekind} group the \(r + r' + r'' + \cdots\) roots of the equation \(\Pi\Phi(ue-x) = 0\) are all different, then the matrix \(S(x) - T(x)\) has the rank \(n - (r + r' + r'' + \cdots)\). Then every quantity \(y\) that commutes with \(x\) is a polynomial in \(x\), and for every such quantity \(y\) the elementary divisors of \(|vE - S(y)|\) are all linear.}

\Head{\SecMark{F99-s9}{§ 9}§ 9.}
I will bring the theory of the \textsc{Dedekind} groups to its conclusion in \Go{en-F99-s13}{§§ 13} to \Go{en-F99-s16}{16}. Now I return to the general theory. In place of the basis \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots \varepsilon_n\) of the group \((\varepsilon)\) we can introduce a new basis by a linear substitution
\[\varepsilon_{\beta} = \sum\limits_{\alpha} c_{\alpha\beta} \bar{\varepsilon}_{\alpha}\tag{1.}\]
in which the determinant of the matrix \(C = (c_{\alpha\beta})\) is different from zero. If then\FA{q-F99-9-2}
\[\sum \varepsilon_{\alpha} x_{\alpha} = \sum \bar{\varepsilon}_{\alpha} \bar{x}_{\alpha}, \tag{2.}\]
we have
\[\bar{x}_{\alpha} = \sum\limits_{\beta} c_{\alpha\beta} x_{\beta}. \tag{3.}\]
The quantities \(\frac{\partial \Phi}{\partial x_{\alpha}},\penalty300  \xi_{\alpha},\penalty300  \chi_{\alpha},\penalty300  \sigma_{\alpha}\) are \emph{cogredient} to the basic numbers \(\varepsilon_{\alpha}\); the quantities \(y_{\alpha}, z_{\alpha}\) are cogredient to the coordinates \(x_{\alpha}\) and \emph{contragredient} to the basic numbers \(\varepsilon_{\alpha}\). Further,\FA{q-F99-9-4}
\[\begin{aligned} S(x) &= C^{-1}\bar{S}(\bar{x})C, & T(x) &= C^{-1}\bar{T}(\bar{x})C, \\ R(\xi) &= C'\bar{R}(\bar{\xi})C, & R'(\xi) &= C'\bar{R}'(\bar{\xi})C. \end{aligned} \tag{4.}\]

Accordingly, the exponents and the degrees of the elementary divisors into which the determinants of the matrices \(R(\xi)\), \(S(x)\), \(T(x)\) decompose are \emph{invariants} of the group. But the same holds for the determinants of the matrices, each depending on \(2n\) variables,
\[S(x) + T(y) \; , \qquad R(\xi) + R'(\eta), \tag{5.}\]
and in particular also for the elementary divisors of the determinant of the matrix of the bilinear form \(uF(\xi,\penalty300  y,\penalty300  z) + vF(\xi,\penalty300  z,\penalty300  y)\) in \(y\) and \(z\),
\[uR(\xi) + vR'(\xi). \tag{6.}\]
To illustrate this remark I consider a few examples from the paper by Mr. \textsc{Study}, \emph{Über Systeme von complexen Zahlen} \textup{[On Systems of Complex Numbers]}, Göttinger Nachrichten 1889. If \NFolio{F99}{523}(\textsc{St}. IX)
\[R(\xi) = \left(\begin{array}{cccc} \xi_1 & \xi_2 & \xi_3 & \xi_4 \\ \xi_2 & \xi_4 & \xi_4 & 0 \\ \xi_3 & -\xi_4 & c\xi_4 & 0 \\ \xi_4 & 0 & 0 & 0 \end{array}\right), \tag{7.}\]
then those elementary divisors are
\[\xi_4^3 \xi_4 (u+v)(u+v)\big((u-v)^2 + c(u+v)^2\big), \tag{8.}\]
where the last factor is a quadratic elementary divisor for \(c = 0\), and otherwise decomposes into two different linear elementary divisors. This formula shows that \(c\) is a (nonnumerical) invariant of the group.

Further, if (\textsc{St}. XIV)
\[R(\xi) = \left(\begin{array}{cccc} \xi_1 & \xi_2 & \xi_3 & \xi_4 \\ \xi_2 & 0 & \xi_4 & 0 \\ \xi_3 & -\xi_4 & 0 & 0 \\ \xi_4 & 0 & 0 & 0 \end{array}\right), \tag{9.}\]
then the elementary divisors of \(|uR(\xi) + vR'(\xi)|\) are
\[\xi_4^2 \xi_4^2 (u+v)(u+v)(u-v)(u-v), \tag{10.}\]
and so essentially different from those above (for \(c = 0\)). But I do not want to go further into the classification of the groups here.

It is possible that the quantities \Go{en-q-F99-9-2}{(2.)} still form a group \((\vartheta)\) even when the coordinates are subjected to certain linear relations. Then \((\vartheta)\) is called a subgroup of \((\varepsilon)\). Its basic numbers \(\vartheta_1,\penalty300  \vartheta_2,\penalty300  \cdots\) are linear combinations of the \(n\) basic numbers \(\varepsilon_{\alpha}\), and for \((\vartheta)\) to be a group, each of the products \(\vartheta_{\alpha} \vartheta_{\beta}\) must be a linear combination of the quantities \(\vartheta_1,\penalty300  \vartheta_2,\penalty300  \cdots\).

If each of the products \(\varepsilon_{\alpha} \vartheta_{\beta}\) is also a linear combination of the quantities \(\vartheta_1,\penalty300  \vartheta_2,\penalty300  \cdots\), then \((\vartheta)\) is called an invariant subgroup\Fn{If \(\mathfrak{H}\) is a finite group of order \(n\) and \(\mathfrak{G}\) a subgroup of order \(\frac{n}{m}\), and if \(R\) is an element of \(\mathfrak{H}\) and \(P\) an element of \(\mathfrak{G}\), then the hypercomplex quantities \(\sum R\, x_R\) form a group \((\varepsilon)\) of order \(n\), and the quantities \(\sum P\, x_P\) a subgroup \((\vartheta)\). It is not, as one might suppose, an invariant subgroup of \((\varepsilon)\) when \(\mathfrak{G}\) is one of \(\mathfrak{H}\). But if \(\mathfrak{H} = \mathfrak{G} + \mathfrak{G} A + \mathfrak{G} B + \cdots\), then in that case an invariant subgroup of \((\varepsilon)\) of order \(n-m\) is obtained by restricting the variability of the \(n\) coordinates \(x_R\) by the \(m\) equations \(\sum\limits_{P} x_P = 0\), \(\sum\limits_{P} x_{AP} = 0\), \(\sum\limits_{P} x_{BP} = 0, \cdots\). The group \((\eta)\) complementary to it and homomorphic to \((\varepsilon)\) stands in the same relation to the group \(\frac{\mathfrak{H}}{\mathfrak{G}}\) as \((\varepsilon)\) does to \(\mathfrak{H}\).} of \((\varepsilon)\). Then the formulas \Go{en-q-F99-1-2}{(2.)} \Go{en-F99-s1}{§ 1} still define a group \((\eta)\) even when the \(n\) basic numbers \(\varepsilon_{\alpha}\) are subjected to the linear relations \(\vartheta_1 = 0,\penalty300  \vartheta_2 = 0,\penalty300  \cdots\), or when any two quantities of \((\varepsilon)\) whose difference belongs to the group \((\vartheta)\) are regarded as equal mod. \((\vartheta)\). It is called the group \emph{complementary} to the invariant subgroup \((\vartheta)\) and \emph{homomorphic} to \((\varepsilon)\) (\emph{accompanying number system} in \textsc{Molien}).

\NFolio{F99}{524}To see this, transform the basis so that \(\vartheta_1,\penalty300  \vartheta_2,\penalty300  \cdots\) become the basic numbers \(\varepsilon_{m+1}, \cdots \varepsilon_n\). Then the subgroup \((\vartheta)\) is determined by the \(m\) linear equations \(x_1 = 0, \cdots x_m = 0\) between the coordinates. For \((\vartheta)\) to be a subgroup, it is necessary and sufficient that \(a_{\alpha\beta\gamma} = 0\) if \(\alpha \leq m\), \(\beta > m\) and \(\gamma > m\); for \((\vartheta)\) to be an invariant subgroup, that \(a_{\alpha\beta\gamma} = 0\) if \(\alpha \leq m\) and even just one of the two numbers \(\beta\) or \(\gamma > m\) (\textsc{Mol}. Theorem 2). Then the equations \Go{en-q-F99-1-2}{(2.)} \Go{en-F99-s1}{§ 1} still define a group even when we set \(\varepsilon_{m+1} = \cdots = \varepsilon_n = 0\). For in the formulas \Go{en-q-F99-1-4}{(4.)} \Go{en-F99-s1}{§ 1}, \(x_1, \cdots x_m\) depend only on \(y_1, \cdots y_m\) and \(z_1, \cdots z_m\). In the two matrices \(S(x)\) and \(T(x)\), therefore, all the elements vanish that the first \(m\) rows have in common with the last \(n-m\) columns. Accordingly
\[S = \left(\begin{array}{cc} S_1 & 0 \\ S_{21} & S_2 \end{array}\right) \quad , \qquad T = \left(\begin{array}{cc} T_1 & 0 \\ T_{21} & T_2 \end{array}\right),\]
where the submatrix \(S_1\), for example, contains only the first \(m\) rows and columns of \(S\). Hence from \(S(y)S(z) = S(yz)\) it follows that \(S_1(y)S_1(z) = S_1(yz)\), and since \(S_1(x) = x_1 E_1 + \cdots + x_m E_m\) depends only on \(x_1, \cdots x_m\), the equations
\[\varepsilon_{\beta} \varepsilon_{\gamma} = \mathop{\sum\nolimits_{1}^{m}}\limits_{\alpha} a_{\alpha\beta\gamma} \varepsilon_{\alpha} \qquad (\beta, \gamma = 1, 2, \cdots m)\]
define a \emph{group} \((\eta)\), which arises from \((\varepsilon)\) by setting \(\varepsilon_{m+1} = \cdots = \varepsilon_n = 0\). Because \(|S| = |S_1||S_2|\) and \(|T| = |T_1||T_2|\), \((\eta)\) also satisfies the conditions \Go{en-q-F99-3-1}{(1.)} \Go{en-F99-s3}{§ 3}. Further, the determinant of the group \((\varepsilon)\) is divisible by the determinant of every group \((\eta)\) homomorphic to \((\varepsilon)\), and the same holds for the groups antistrophic to \((\varepsilon)\) and \((\eta)\).

If, moreover, we also have \(a_{\alpha\beta\gamma} = 0\) when \(\alpha > m\) and one of the two numbers \(\beta\) or \(\gamma \leq m\), then \((\varepsilon)\) \emph{decomposes} into two groups, each of which is both an invariant subgroup of \((\varepsilon)\) and a group homomorphic to \((\varepsilon)\).

\Head{\SecMark{F99-s10}{§ 10}§ 10.}
If \(m,\penalty300  m',\penalty300  m'',\penalty300  \cdots\) are the ranks of the \(k\) matrices \(R_{\chi},\penalty300  R_{\chi'},\penalty300  R_{\chi''},\penalty300  \cdots\), then \(\Phi\) depends only on the \(m\) independent ones among the \(n\) linear functions \(\sum\limits_{\beta} r_{\alpha\beta}(\chi) x_{\beta}\), \(\Phi'\) only on the \(m'\) independent ones among the functions \(\sum\limits_{\beta} r_{\alpha\beta}(\chi') x_{\beta}\), and so on, and these \(m + m' + m'' + \cdots\) variables are all independent of one another. We can therefore choose the basic numbers so that \(\Phi\) depends only on \(x_1, \cdots x_m\), \(\Phi'\) only on \(x_{m+1}, \cdots x_{m+m'}\), and so on. Then \(\chi(x^2) = \sum r_{\alpha\beta}(\chi) x_{\alpha} x_{\beta}\) also depends only on \(x_1, \cdots x_m\). \NFolio{F99}{525}Hence \(r_{\alpha\beta}(\chi) = 0\) when \(\alpha\) or \(\beta > m\), and since \(R_{\chi}\) has the rank \(m\), the determinant of order \(m\)
\[|r_{\varkappa\lambda}(\chi)| \qquad (\varkappa, \lambda = 1, 2 \cdots m)\]
is different from zero. Further, by \Go{en-F99-s6}{§ 6}, the trilinear function
\[\chi(xyz) = \sum r_{\varkappa\alpha}(\chi) a_{\alpha\beta\gamma} x_{\varkappa} y_{\beta} z_{\gamma} = \sum r_{\varkappa\lambda}(\chi) a_{\lambda\beta\gamma} x_{\varkappa} y_{\beta} z_{\gamma}\]
also depends only on \(x_1,\penalty300  \cdots x_m,\penalty300  y_1,\penalty300  \cdots y_m,\penalty300  z_1,\penalty300  \cdots z_m\). Hence if \(\beta\) or \(\gamma > m\), then \(\mathop{\sum\nolimits_{1}^{m}}\limits_{\lambda} r_{\varkappa\lambda}(\chi) a_{\lambda\beta\gamma} = 0\) and therefore \(a_{\lambda\beta\gamma} = 0\). Accordingly, to the \(k\) different prime factors of \(\Theta\) there correspond \(k\) groups homomorphic to \((\varepsilon)\).

Or still more simply: All quantities \(x\) whose coordinates satisfy the linear equations \(\sum\limits_{\beta} r_{\alpha\beta}(\chi) x_{\beta} = 0\) form an invariant subgroup \((\vartheta)\) of \((\varepsilon)\). For these equations say that \(\chi(tx) = 0\) for every quantity \(t\). If \(y\) is an arbitrary quantity of \((\varepsilon)\), and we replace \(t\) by \(yt\) or \(ty\), we obtain \(\chi(t(xy)) = 0\) or \(\chi(t(yx)) = 0\). So if \(x\) belongs to the complex \((\vartheta)\), then \(xy\) and \(yx\) belong to it too. Consequently \((\vartheta)\) is an invariant subgroup of \((\varepsilon)\).

A group \((\varepsilon)\) of order \(n\) is called \emph{simple} (\textsc{Molien}: \emph{original number system}) if it has no invariant subgroup (except \((\varepsilon)\)), that is, if it has no homomorphic group whose order is \(< n\).

By the development above, the determinant \(\Theta\) of a simple group must not contain any prime factor \(\Phi\) whose linear rank is \(m < n\). By Theorem II, \Go{en-F99-s6}{§ 6}, therefore, \(\Theta\) must not contain two different prime factors, and so \(\Theta = \Phi^{s}\) must be a power of a prime function, and therefore \(\sigma = s\chi\). Further, the rank \(m\) of \(\Phi\), and so the rank of the matrix \(R_{\sigma} = sR_{\chi}\), must be equal to \(m = n = rs\), and so \((\varepsilon)\) must be a \textsc{Dedekind} group.

Conversely, if \(|R_{\sigma}|\) is different from zero, and \(\Theta = \Phi^{s}\) is a power of a prime function, then \((\varepsilon)\) is a simple group: it is not homomorphic to a group \((\eta)\) whose order is \(n' < n\) (\textsc{Mol}. Theorem 23). For the determinant of \((\eta)\) is a divisor of \(\Theta\), and so equal to \(\Theta' = \Phi^{s'}\), and therefore has the same rank as \(\Phi\), namely \(n\). But the rank \(n\) of \(\Theta'\) cannot be greater than the order \(n'\) of \((\eta)\).

Since \(S(x)\) and \(T(y)\) are commuting matrices, the determinant (\emph{Gr.} \Go{en-F92-s10}{§ 10}, \Go{en-q-F92-10-1}{(1.)})
\[|uS(x) + vT(y) + wE|\]
decomposes into a product of linear functions of \(u,\penalty300  v,\penalty300  w\). If \(uu_1 + vv_1 + w\) is one of them, we see by setting \(v = 0\) (\(u = 0\)) that \(u_1\) (\(v_1\)) is a characteristic root of \(\Phi(x)\) (\(\Phi(y)\)). If we \NFolio{F99}{526}regard \(y\) as constant, but \(x\) as variable, then \(\Phi(ux + we)\) is irreducible as a function of \(w\), and so is \(\Phi(ux + (vv_1 + w)e)\). With this function the determinant has the factor \(uu_1 + vv_1 + w\) in common, and so all \(r\) factors \(uu_{\alpha} + vv_1 + w\). If we then regard \(x\) as constant and \(y\) as variable, we see that the determinant contains each of the \(r^2\) factors
\[uu_{\alpha} + vv_{\beta} + w \qquad (\alpha, \beta = 1, 2, \cdots r)\]
and contains each equally often. Therefore
\[|uS(x) + vT(y) + wE| = \big(\Pi(uu_{\alpha} + vv_{\beta} + w)\big)^{c}\]
and accordingly \(s = rc\). In particular (\emph{Gr.} \Go{en-F92-s10}{§ 10}, \Go{en-q-F92-10-8}{(8.)})\FA{q-F99-10-1}
\[|S(x) - T(x) + wE| = w^{s} \mathop{\Pi}\limits_{\beta > \alpha} \big(w^2 - (u_{\beta} - u_{\alpha})^2\big)^{c}. \tag{1.}\]

The elementary divisors of the characteristic determinants of the two commuting matrices \(S(x)\) and \(T(x)\) are all linear. By Theorem I, \Go{en-F99-s8}{§ 8}, so are the elementary divisors of the determinant \Go{en-q-F99-10-1}{(1.)}, and in particular the \(s\) that vanish for \(w = 0\). Consequently the matrix \(S(x) - T(x)\) has the rank \(n-s\).

But by Theorem III, \Go{en-F99-s8}{§ 8} it has the rank \(n-r\). Hence (\textsc{Mol}. Theorem 29)
\[r = s \quad , \qquad m = n = r^2, \tag{2.}\]
therefore \(c = 1\) and\FA{q-F99-10-3}
\[|uS(x) + vT(y) + wE| = \mathop{\Pi_{1}^{r}}\limits_{\alpha,\beta} (uu_{\alpha} + vv_{\beta} + w). \tag{3.}\]

\emph{The determinant of a simple group is a power of a prime function, and its exponent is equal to the degree of the prime function. The linear rank of this function, which agrees with the order of the group, is equal to the square of its degree.}

\Head{\SecMark{F99-s11}{§ 11}§ 11.}
If for a particular quantity \(h\) of the simple group \((\varepsilon)\) of order \(n = r^2\) the \(r\) roots of the equation \(\Phi(ue-h) = 0\) are all different, and if \(a\) is a particular one of these \(r\) roots, then the determinant \(|S(ue-h)|\) has nothing but linear elementary divisors, and consequently the matrix \(S(ae-h)\) has the rank \(n-r\). Hence (\textsc{Mol}. § 8) the linear equations \((ae-h)t = 0\) between the coordinates \(t_1, \cdots t_n\) of the unknown quantity \(t\) have exactly \(r\) independent solutions, \(t = t^{(1)},\penalty300  t^{(2)},\penalty300  \cdots t^{(r)}\).

If \(x\) is a variable quantity, then \(t^{(\varkappa)} x\) is also a solution, and therefore
\[t^{(\varkappa)} x = \sum\limits_{\lambda} x_{\varkappa\lambda} t^{(\lambda)}.\]
\NFolio{F99}{527}Since the \(r\) solutions \(t^{(\lambda)}\) are independent, the quantities \(x_{\varkappa\lambda} = f_{\varkappa\lambda}(x)\) are linear functions of the coordinates \(x_1, \cdots x_n\). If \(y\) and \(z\) are two other quantities, and we set \(y_{\varkappa\lambda} = f_{\varkappa\lambda}(y)\), \(z_{\varkappa\lambda} = f_{\varkappa\lambda}(z)\), then also
\[t^{(\varkappa)} y = \sum\limits_{\lambda} y_{\varkappa\lambda} t^{(\lambda)} \quad , \qquad t^{(\varkappa)} z = \sum\limits_{\lambda} z_{\varkappa\lambda} t^{(\lambda)}\]
and therefore
\[t^{(\varkappa)} yz = \sum\limits_{\mu} y_{\varkappa\mu} t^{(\mu)} z = \sum\limits_{\lambda,\mu} y_{\varkappa\mu} z_{\mu\lambda} t^{(\lambda)}.\]
So if \(x = yz\), then\FA{q-F99-11-1}
\[x_{\varkappa\lambda} = \sum\limits_{\mu} y_{\varkappa\mu} z_{\mu\lambda}. \tag{1.}\]
Among the \(n = r^2\) linear functions \(x_{\varkappa\lambda} = f_{\varkappa\lambda}(x)\) let \(m\) be independent. Then if \(x = yz\), these \(m\) combinations of \(x_1, \cdots x_n\) depend, by \Go{en-q-F99-11-1}{(1.)}, on the very same \(m\) combinations of \(y_1, \cdots y_n\) and those of \(z_1, \cdots z_n\). Consequently \((\varepsilon)\) has a homomorphic group of order \(m\). But since \((\varepsilon)\) is simple, \(m = n = r^2\), and therefore we can introduce \(r^2\) new basic numbers \(\varepsilon_{\varkappa\lambda}\) such that
\[\sum \varepsilon_{\alpha} x_{\alpha} = \sum \varepsilon_{\varkappa\lambda} x_{\varkappa\lambda}.\]
For these the formulas \Go{en-q-F99-1-4}{(4.)} \Go{en-F99-s1}{§ 1} turn into \Go{en-q-F99-11-1}{(1.)} and the relations \Go{en-q-F99-1-2}{(2.)} \Go{en-F99-s1}{§ 1} into
\[\varepsilon_{\alpha\beta} \varepsilon_{\beta\gamma} = \varepsilon_{\alpha\gamma} \quad , \qquad \varepsilon_{\alpha\delta} \varepsilon_{\beta\gamma} = 0 \qquad (\beta \gtrless \delta).\tag{2.}\]

To the \(k\) different prime factors of \(\Theta\) there correspond, as was shown at the beginning of \Go{en-F99-s10}{§ 10}, \(k\) groups homomorphic to \((\varepsilon)\). The first has the order \(m\); its determinant is a divisor of \(\Theta\) and depends only on \(x_1, \cdots x_m\). Since \(\Phi',\penalty300  \Phi'',\penalty300  \cdots\) are independent of \(x_1, \cdots x_m\), its determinant is a power of \(\Phi\), and so, just like \(\Phi\), has the linear rank \(m\). Because its order is likewise equal to \(m\), it is, by \Go{en-F99-s10}{§ 10}, a simple group. Consequently its determinant is equal to \(\Phi^{r}\), and the rank of \(\Phi\) is \(m = r^2\).

I. \emph{The linear rank of every prime factor of the group determinant is equal to the square of its degree.}

I now denote the \(k\) different functions \(\Phi\) by \(\Phi_1,\penalty300  \Phi_2,\penalty300  \cdots \Phi_k\). In the group determinant \(S\) all the elements \(s_{\alpha\beta}\) vanish that the first \(m_1\) rows have in common with the last \(n - m_1\) columns, likewise all the elements that the next \(m_2\) rows have in common with the first \(m_1\) and the last \(n - m_1 - m_2\) columns, further those that the next \(m_3\) rows have in common with the first \(m_1 + m_2\) and the last \(n - m_1 - m_2 - m_3\) columns, and so on, while nothing is known about the last \(n - m_1 - \cdots - m_k\) rows. The same holds for the antistrophic matrix \(T\), and so also for \(uS(x) + vT(y) + wE\). If \NFolio{F99}{528}the first \(m_1\) rows and columns of \(S\) (\(T\)) form the matrix \(S_1\) (\(T_1\)), the next \(m_2\) rows and columns the matrix \(S_2\) (\(T_2\)), \(\cdots\), let
\[U = \left(\begin{array}{cccc} S_1 & 0 & \cdots & 0 \\ 0 & S_2 & \cdots & 0 \\ . & . & \cdots & . \\ 0 & 0 & \cdots & S_k \end{array}\right) \quad , \qquad V = \left(\begin{array}{cccc} T_1 & 0 & \cdots & 0 \\ 0 & T_2 & \cdots & 0 \\ . & . & \cdots & . \\ 0 & 0 & \cdots & T_k \end{array}\right).\]
Then
\[S = \left(\begin{array}{cc} U & 0 \\ U_0 & S_0 \end{array}\right) \quad , \qquad T = \left(\begin{array}{cc} V & 0 \\ V_0 & T_0 \end{array}\right).\]
This gives \textsc{Molien}'s theorem:

II. \emph{Every group is homomorphic to a \textsc{Dedekind} group whose determinant contains every prime factor of its determinant \(\Theta\), and whose order is equal to the linear rank of \(\Theta\).}

This rank \(m\) is equal to the rank of the quadratic form \(\sigma(x^2) = \sum p_{\alpha\beta} x_{\alpha} x_{\beta}\), and to obtain that group one need only introduce the \(m\) independent ones among the \(n\) functions \(\sum\limits_{\beta} p_{\alpha\beta} x_{\beta}\) as new variables; that is, choose the substitution \(C\) in formula \Go{en-q-F99-9-4}{(4.)} \Go{en-F99-s9}{§ 9} so that it transforms the form \(\sigma(x^2)\) into a function of \(m\) variables, say into a sum of \(m\) squares. But I have not succeeded in proving this theorem directly, that is, without using the prime functions \(\Phi_{\varkappa}\).

Further,
\[|S| = |S_1| \cdots |S_k||S_0| \quad , \qquad |T| = |T_1| \cdots |T_k||T_0|\]
and
\[|uS(x) + vT(y) + wE| = |uS_1 + vT_1 + wE_1| \cdots |uS_k + vT_k + wE_k||uS_0 + vT_0 + wE_0|.\]
Since \(S_{\varkappa}\) is the matrix of a simple group, we have by \Go{en-q-F99-10-3}{(3.)} \Go{en-F99-s10}{§ 10}
\[\Psi_{\varkappa} = |uS_{\varkappa}(x) + vT_{\varkappa}(y) + wE_{\varkappa}| = \Pi(uu_{\alpha} + vv_{\beta} + w),\]
where \(u_1, \cdots u_r\) are the characteristic roots of \(\Phi_{\varkappa}(x)\), and \(v_1, \cdots v_r\) those of \(\Phi_{\varkappa}(y)\). These results remain unchanged if the basic numbers of \((\varepsilon)\) are chosen not in the way described above, but arbitrarily.

\(\Psi_0 = |uS_0(x) + vT_0(y) + wE_0|\) also decomposes into linear factors \(uu_0 + vv_0 + w\). Here \(u_0\) is a characteristic root of a prime factor \(\Phi_{\varkappa}(x)\) and \(v_0\) one of a prime factor \(\Phi_{\lambda}(y)\). From the irreducibility of \(\Phi_{\varkappa}(ue-x)\) and \(\Phi_{\lambda}(ve-y)\) it then follows that \(\Psi_0\) also contains all \(r_{\varkappa} r_{\lambda}\) factors of the product \(\Pi(uu_{\alpha} + vv_{\beta} + w)\), in which \(u_{\alpha}\) runs through the \(r_{\varkappa}\) characteristic roots of \(\Phi_{\varkappa}(x)\) and \(v_{\beta}\) through the \(r_{\lambda}\) of \(\Phi_{\lambda}(y)\). So if \(\varkappa = \lambda\), the factor \(\Psi_{\varkappa}\) occurs repeatedly. But as the example of \Go{en-F99-s3}{§ 3} shows, \(\varkappa\) can also be different from \(\lambda\).

\NFolio{F99}{529}If we choose an invariant quantity for \(x\), then by \Go{en-q-F99-4-12}{(12.)} \Go{en-F99-s4}{§ 4} the \(r_{\varkappa}\) quantities \(u_{\alpha}\) are all equal to \(\frac{1}{r_{\varkappa}} \chi^{(\varkappa)}(x)\). But the formulas \Go{en-q-F99-8-2}{(2.)} and \Go{en-q-F99-8-3}{(3.)} \Go{en-F99-s8}{§ 8} show that then the root \(\frac{1}{r_{\lambda}} \chi^{(\lambda)}(x)\), and only this one, is assigned to the root \(v_{\beta}\). Accordingly, \(\varkappa\) can be different from \(\lambda\) only if for every invariant quantity \(x\)\FA{q-F99-11-1b}
\[\frac{1}{r_{\varkappa}} \chi^{(\varkappa)}(x) = \frac{1}{r_{\lambda}} \chi^{(\lambda)}(x) \qquad (S_x = T_x).\tag{1.}\]

Now let \(w = 0\), \(u = v = 1\) and
\[\Psi_{\varkappa\lambda}(x, y) = \Pi(u_{\alpha} + v_{\beta}), \tag{2.}\]
where \(u_{\alpha}\) runs through the \(r_{\varkappa}\) characteristic roots of \(\Phi_{\varkappa}(x)\), and \(v_{\beta}\) through the \(r_{\lambda}\) of \(\Phi_{\lambda}(y)\). Then \(\Psi_{\varkappa\lambda}\) is an irreducible function of \(x_1,\penalty300  \cdots x_n,\penalty300  y_1,\penalty300  \cdots y_n\), of degree \(r_{\varkappa} r_{\lambda}\) in the former and of degree \(r_{\varkappa} r_{\lambda}\) in the latter, and
\[\Psi(x, y) = |S(x) + T(y)| = \Pi\big(\Psi_{\varkappa\lambda}(x, y)\big)^{c_{\varkappa\lambda}}, \tag{3.}\]
where the integer \(c_{\lambda\lambda} > 0\), but \(c_{\varkappa\lambda} \geq 0\), and \(c_{\varkappa\lambda} > 0\) is possible only under the condition \Go{en-q-F99-11-1b}{(1.)}. Since
\[\Psi_{\varkappa\lambda}(x, 0) = \Phi_{\varkappa}(x)^{r_{\lambda}} \quad , \qquad \Psi_{\varkappa\lambda}(0, y) = \Phi_{\lambda}(y)^{r_{\varkappa}},\]
the exponents that occur in the decompositions
\[|S(x)| = \Pi\Phi_{\lambda}(x)^{s_{\lambda}} \quad , \qquad |T(x)| = \Pi\Phi_{\lambda}(x)^{t_{\lambda}}\tag{4.}\]
are given by the expressions\FA{q-F99-11-5}
\[\begin{aligned} s_{\lambda} &= c_{\lambda 1} r_1 + c_{\lambda 2} r_2 + \cdots + c_{\lambda k} r_k, \\ t_{\lambda} &= c_{1\lambda} r_1 + c_{2\lambda} r_2 + \cdots + c_{k\lambda} r_k, \end{aligned} \tag{5.}\]
so that always\FA{q-F99-11-6}
\[s_{\lambda} \geq r_{\lambda} \quad , \qquad t_{\lambda} \geq r_{\lambda}.\tag{6.}\]
The two functions \(|S(x)|\) and \(|T(x)|\) have the same linear rank\FA{q-F99-11-7}
\[m = r_1^2 + r_2^2 + \cdots + r_k^2; \tag{7.}\]
this is equal to the rank of the matrix \(R_{\sigma}\) and to that of \(R_{\tau}\), and equal to the sum of the ranks of the \(k\) matrices \(R(\chi^{(\varkappa)})\) or of the \(k\) prime functions \(\Phi_{\varkappa}(x)\). The order of the group \((\varepsilon)\), on the other hand, is\FA{q-F99-11-8}
\[n = r_1 s_1 + \cdots + r_k s_k = r_1 t_1 + \cdots + r_k t_k = \sum c_{\varkappa\lambda} r_{\varkappa} r_{\lambda}, \tag{8.}\]
where \(r_{\varkappa} r_{\lambda}\), if \(\varkappa\) is different from \(\lambda\), has the coefficient \(c_{\varkappa\lambda} + c_{\lambda\varkappa}\).

\NFolio{F99}{530}\Head{\SecMark{F99-s13}{§ 13}§ 13.}
I now take up again the theory of the \textsc{Dedekind} groups begun in \Go{en-F99-s7}{§§ 7} and \Go{en-F99-s8}{8}. For such a group \(m = n\), and so by \Go{en-q-F99-11-6}{(6.)}, \Go{en-q-F99-11-7}{(7.)} and \Go{en-q-F99-11-8}{(8.)} \Go{en-f-F99-529}{§ 12}, \(s_{\varkappa} = t_{\varkappa} = r_{\varkappa}\).

I. \emph{The exponent of the power of a prime function that divides the determinant of a \textsc{Dedekind} group is equal to the degree of this function.}

The group \((\varepsilon)\) decomposes into \(k\) simple groups of orders \(r^2,\penalty300  r'^2,\penalty300  \cdots\); in each of them \(S(x)\) decomposes into \(r\) identical matrices of degree \(r\), and the \(r^2\) elements \(x_{\varkappa\lambda}\) of such a matrix are independent of one another and of the variables of the other simple groups. In my paper \emph{Über die Darstellung der endlichen Gruppen durch lineare Substitutionen} II., Sitzungsberichte 1899, \Go{en-F96-s5}{§ 5}, I derived the following theorem from this:

II. \emph{If \(a\) and \(b\) are two particular quantities of a \textsc{Dedekind} group, and if the elementary invariants of the two matrices \(S(ue-a)\) and \(S(ue-b)\) agree, then there is in the group a quantity \(c\) for which \(|S(c)|\) is different from zero and which satisfies the condition \(c^{-1}ac = b\).}

The determinant of a \textsc{Dedekind} group is
\[\Theta(x) = |S(x)| = |T(x)| = \Pi\Phi^{r}, \tag{1.}\]
its trace is
\[\sigma = \tau = r\chi + r'\chi' + r''\chi'' + \cdots = \sum r\chi, \tag{2.}\]
and accordingly also\FA{q-F99-13-3}
\[P = R_{\sigma} = rR_{\chi} + r'R_{\chi'} + r''R_{\chi''} + \cdots = \sum rR_{\chi}. \tag{3.}\]

The matrix \(R_{\chi}\) has the rank \(r^2\); the matrix \(r'R_{\chi'} + r''R_{\chi''} + \cdots = P - rR_{\chi}\) has, by Theorem II, \Go{en-F99-s6}{§ 6}, the rank \(r'^2 + r''^2 + \cdots = n - r^2\). The determinant \(|uP - rR_{\chi}|\) therefore vanishes at least to the order \(n - r^2\) for \(u = 0\), at least to the order \(r^2\) for \(u = 1\), and since it does not vanish for more than \(n\) values, not only is
\[|uP - rR_{\chi}| = |P|\, u^{n-r^2} (u-1)^{r^2}, \tag{4.}\]
but the elementary divisors of this determinant are also all linear (because otherwise it would vanish to a higher order for \(u = 0\) or 1). Consequently the matrix \(H = rP^{-1}R_{\chi}\) satisfies the equation \(H^2 = H\), and so\FA{q-F99-13-5}
\[R_{\chi} P^{-1} R_{\chi} = \frac{1}{r} R_{\chi}. \tag{5.}\]
Hence if we add the factor \(R_{\chi} P^{-1}\) on the left in \Go{en-q-F99-13-3}{(3.)}, we obtain
\[0 = r'(R_{\chi} P^{-1}) R_{\chi'} + r''(R_{\chi} P^{-1}) R_{\chi''} + \cdots,\]
and therefore by \Go{en-q-F99-6-4}{(4.)} \Go{en-F99-s6}{§ 6}
\[R_{\chi} P^{-1} R_{\chi'} = 0. \tag{6.}\]
\NFolio{F99}{531}If between \(\xi_1, \cdots \xi_n\) and \(x_1, \cdots x_n\) the equations
\[\xi_{\alpha} = \sum\limits_{\beta} p_{\alpha\beta} x_{\beta} \tag{7.}\]
hold, I call the parameter \(\xi\) and the quantity \(x\) \emph{conjugate}. Then
\[R_{\xi} = S'_x P = P T_x \quad , \qquad R'_{\xi} = P S_x = T'_x P. \tag{8.}\]
So if \(R_{\xi} = R'_{\xi}\), then \(S_x = T_x\): conjugate to a symmetric parameter is an invariant quantity, and conversely.

The invariant quantity \(x = h\) conjugate to the \emph{characteristic parameter} \(\xi = \chi\) I call a \emph{characteristic quantity} for the prime function \(\Phi\). Then
\[\chi_{\alpha} = \sum\limits_{\beta} p_{\alpha\beta} h_{\beta}\tag{9.}\]
and\FA{q-F99-13-10}
\[R_{\chi} = P S_h = P T_h. \tag{10.}\]
From \Go{en-q-F99-13-5}{(5.)} and \Go{en-q-F99-13-10}{(10.)} it follows that \(\frac{1}{r} S(h) = S(h)^2 = S(h^2)\) and \(0 = S(h)S(h') = S(hh')\), so (\emph{Gr.} \Go{en-F92-s5}{§ 5} \Go{en-q-F92-5-9}{(9.)})\FA{q-F99-13-11}
\[h^2 = \frac{1}{r} h \quad , \qquad hh' = 0\tag{11.}\]
and from \Go{en-q-F99-13-3}{(3.)}\FA{q-F99-13-12}
\[e = rh + r'h' + r''h'' + \cdots = \sum rh, \tag{12.}\]
so that the parameter \(\sigma\) and the principal unit \(e\) are conjugate. Further,
\[r R_{\chi} S_h = R_{\chi} \quad , \qquad r \sum\limits_{\lambda} r_{\alpha\lambda}(\chi) s_{\lambda\beta}(h) = r_{\alpha\beta}(\chi).\]
Multiplying by \(e_{\alpha} e_{\beta}\) and summing over \(\alpha\) and \(\beta\), we obtain (cf. \textsc{Ded}. \Go{en-q-F99-13-13}{(13.)})\FA{q-F99-13-13}
\[\sum\limits_{\alpha} \chi_{\alpha} h_{\alpha} = 1 \quad , \qquad \sum \chi'_{\alpha} h_{\alpha} = 0, \tag{13.}\]
or, if we set
\[h(\xi) = h_1 \xi_1 + \cdots + h_n \xi_n,\]
\[\chi(h) = h(\chi) = 1 \quad , \qquad \chi(h') = h(\chi') = 0\tag{14.}\]
or finally, if \(P^{-1} = Q = (q_{\alpha\beta})\),
\[\sum p_{\alpha\beta} h_{\alpha} h_{\beta} = \sum q_{\alpha\beta} \chi_{\alpha} \chi_{\beta} = 1 \; , \qquad \sum p_{\alpha\beta} h_{\alpha} h'_{\beta} = \sum q_{\alpha\beta} \chi_{\alpha} \chi'_{\beta} = 0. \tag{15.}\]

\Head{\SecMark{F99-s14}{§ 14}§ 14.}
Let \(u_1, \cdots u_r\) be the characteristic roots of \(\Phi(x)\), and \(v_1, \cdots v_r\) those of \(\Phi(y)\). If \(g(u, v)\) is then a polynomial in \(u\) and \(v\), the \(n\) characteristic roots of the matrix \(g(S_x, T_y)\) \NFolio{F99}{532}are, by \Go{en-f-F99-529}{§ 12}, the \(r^2\) quantities \(g(u_{\alpha}, v_{\beta})\) and the \(r'^2,\penalty300  r''^2,\penalty300  \cdots\) quantities that are obtained from \(\Phi', \Phi''\) in the very same way.

If \(x\) is an invariant quantity, then by the theorem of \Go{en-F99-s4}{§ 4}, \(u_1 = \cdots = u_r = \frac{1}{r} \chi(x) = c\). By \Go{en-q-F99-13-13}{(13.)} \Go{en-F99-s13}{§ 13}, therefore, the characteristic determinant of \(S_h = T_h\) is equal to \(\left(u - \frac{1}{r}\right)^{r^2} u^{n-r^2}\), and the characteristic roots of \((S(x) - cE)\,T(h) = S((x-ce)h)\) are all zero. Therefore a power of this matrix vanishes. But since it commutes with every group matrix \(S(y)\), the elementary divisors of its characteristic determinant are, by Theorem III, \Go{en-F99-s8}{§ 8}, all linear. Hence the first power vanishes, and therefore
\[xh = ch = h \frac{1}{r} \chi(x). \tag{1.}\]
So if we multiply \Go{en-q-F99-13-12}{(12.)} \Go{en-F99-s13}{§ 13} by \(x\), we obtain\FA{q-F99-14-2}
\[x = rch + r'c'h' + r''c''h'' + \cdots = h\chi(x) + h'\chi'(x) + h''\chi''(x) + \cdots, \tag{2.}\]
where the coefficients \(rc = \chi(x)\), \(r'c' = \chi'(x), \cdots\) are ordinary quantities.

The \(k\) quantities \(h,\penalty300  h',\penalty300  h'',\penalty300  \cdots\), which by \Go{en-q-F99-6-5}{(5.)} \Go{en-F99-s6}{§ 6} or by \Go{en-q-F99-13-11}{(11.)} \Go{en-F99-s13}{§ 13} are linearly independent of one another, thus form a complete system of solutions of the linear equations \(S(x) = T(x)\). Among the \(n^2\) equations \(s_{\alpha\beta}(x) = t_{\alpha\beta}(x)\) there are accordingly \(n-k\) independent ones. Now if the quantity \(x\) also satisfies the equations \(\chi(x) = \chi'(x) = \cdots = 0\), then by \Go{en-q-F99-14-2}{(2.)}, \(x = 0\).

This can also be seen as follows: If \(xy = yx\), then by \Go{en-q-F99-4-11}{(11.)} \Go{en-F99-s4}{§ 4}, \(r\chi(xy) = \chi(x)\chi(y)\). So if \(\chi(x) = 0\), then also \(\chi(xy) = 0\) or \(\sum\limits_{\beta} r_{\alpha\beta}(\chi) x_{\beta} = 0\). If this holds for \(\chi',\penalty300  \chi'',\penalty300  \cdots\) as well, we get \(r^2 + r'^2 + \cdots = n\) independent linear equations, and therefore \(x_{\beta} = 0\).

I. \emph{Among the \(n^2\) linear functions \(s_{\alpha\beta}(x) - t_{\alpha\beta}(x)\) of the \(n\) variables \(x_1, \cdots x_n\) there are \(n-k\) independent ones. Together with the \(k\) functions \(\chi(x),\penalty300  \chi'(x),\penalty300  \cdots\) they form \(n\) independent functions. The \(k\) characteristic quantities \(h,\penalty300  h',\penalty300  \cdots\) form a complete system of independent solutions of the equations \(s_{\alpha\beta}(x) = t_{\alpha\beta}(x)\).}

II. \emph{Among the linear functions \(r_{\alpha\beta}(\xi) - r_{\beta\alpha}(\xi)\) of the \(n\) variables \(\xi_1, \cdots \xi_n\) there are \(n-k\) independent ones. Together with the \(k\) functions \(h(\xi),\penalty300  h'(\xi),\penalty300  \cdots\) they form \(n\) independent functions. The \(k\) characteristic parameters \(\chi,\penalty300  \chi',\penalty300  \cdots\) form a complete system of independent solutions of the equations \(r_{\alpha\beta}(\xi) = r_{\beta\alpha}(\xi)\).}

A special case of these theorems is the elegant criterion for the simplicity of a group that Mr. \textsc{Molien} gives in Theorems 9 \NFolio{F99}{533}and 10, \Go{en-F99-s3}{§ 3}. Every simple group is, by \Go{en-F99-s10}{§ 10}, a \textsc{Dedekind} group, and for such a group to be simple, it is necessary and sufficient that \(k = 1\).

III. \emph{For a group to be simple, it is necessary and sufficient that the determinant \(|\sum\limits_{\varkappa} \sigma_{\varkappa} a_{\varkappa\alpha\beta}|\) of order \(n\) is different from zero, and that the linear equations}
\[\sum\limits_{\varkappa} (a_{\varkappa\alpha\beta} - a_{\varkappa\beta\alpha}) \xi_{\varkappa} = 0\]
\emph{have \(\xi_{\varkappa} = \sigma_{\varkappa}\) as their only solution.}

Or also:

IV. \emph{For a group to be simple, it is necessary and sufficient that the determinant \(|\sum\limits_{\varkappa} \sigma_{\varkappa} a_{\varkappa\alpha\beta}|\) of order \(n\) is different from zero, and that the linear equations}
\[\sum\limits_{\lambda} (a_{\alpha\lambda\beta} - a_{\alpha\beta\lambda}) x_{\lambda} = 0\]
\emph{have \(x_{\lambda} = e_{\lambda}\) as their only solution.}

That every theorem appears here in two different shapes has its reason in this: for the group itself two \emph{conjugate} forms can be placed side by side. If the quantities \(x,\penalty300  y,\penalty300  z\) are conjugate to the parameters \(\xi,\penalty300  \eta,\penalty300  \zeta\), let
\[F(\xi, y, z) = G(x, \eta, \zeta) = \sum b_{\alpha\beta\gamma} x_{\alpha} \eta_{\beta} \zeta_{\gamma}.\]
Then
\[a_{\alpha\beta\gamma} = \sum\limits_{\lambda} b_{\beta\lambda\alpha} p_{\lambda\gamma} = \sum\limits_{\lambda} b_{\gamma\alpha\lambda} p_{\lambda\beta}. \tag{3.}\]
By this transformation the group \((\varepsilon)\) thus turns into an equivalent group \((\bar{\varepsilon})\), the \emph{conjugate} group. If we use the notation \Go{en-q-F99-9-4}{(4.)} \Go{en-F99-s9}{§ 9} for it, then, setting \(C = P\) in those formulas, we get
\[R_x = \bar{T}_x P \; , \qquad R'_x = \bar{S}_x P \; , \qquad S_x = \bar{R}'_x P \; , \qquad T_x = \bar{R}_x P. \tag{4.}\]

Further, \(\bar{\sigma}_{\alpha} = e_{\alpha}\). Just as we have set \(\bar{a}_{\alpha\beta\gamma} = b_{\alpha\beta\gamma}\), let us set \(\bar{p}_{\alpha\beta} = q_{\alpha\beta}\). Then \(q_{\alpha\beta} = \sum e_{\varkappa} b_{\varkappa\alpha\beta}\) and therefore
\[\sum\limits_{\lambda} p_{\alpha\lambda} q_{\lambda\beta} = \sum\limits_{\varkappa,\lambda} p_{\alpha\lambda} e_{\varkappa} b_{\varkappa\lambda\beta} = \sum\limits_{\varkappa} e_{\varkappa} a_{\beta\varkappa\alpha} = e_{\alpha\beta},\]
so \(Q = P^{-1}\). Consequently the conjugate group of \((\bar{\varepsilon})\) is again the original group,
\[b_{\alpha\beta\gamma} = \sum\limits_{\lambda} a_{\beta\lambda\alpha} q_{\lambda\gamma} = \sum a_{\gamma\alpha\lambda} q_{\lambda\beta}. \tag{5.}\]

\Head{\SecMark{F99-s15}{§ 15}§ 15.}
In \Go{en-F99-s6}{§ 6}, \Go{en-q-F99-6-5}{(5.)} it was shown that the \(k\) functions \(\chi(x),\penalty300  \chi'(x),\penalty300  \cdots\) are linearly independent. By Theorem I, \Go{en-F99-s14}{§ 14} this is still the case when \(x\) is not unrestrictedly variable, but runs only \NFolio{F99}{534}through the invariant quantities of \((\varepsilon)\). These form a subgroup \((\eta)\) of \((\varepsilon)\) whose order is \(k\) (in general not an invariant subgroup). As basic numbers \(\eta_1,\penalty300  \eta_2,\penalty300  \cdots \eta_k\) of \((\eta)\) one can choose the \(k\) quantities \(rh,\penalty300  r'h',\penalty300  \cdots\). Then
\[\eta_{\varkappa}^2 = \eta_{\varkappa} \quad , \qquad \eta_{\varkappa} \eta_{\lambda} = 0. \tag{1.}\]
Consequently \((\eta)\) is a commutative \textsc{Dedekind} group, whose determinant, if the quantities \(\eta_1, \cdots \eta_k\) are expressed by \(\varepsilon_1, \cdots \varepsilon_n\), is equal to \(\Pi \frac{1}{r} \chi(x)\). Indeed, these \(k\) linear factors, in which the variability of the coordinates is restricted by the conditions \(s_{\alpha\beta}(x) = t_{\alpha\beta}(x)\), are linearly independent.

I. \emph{If \(k\) is the number of distinct prime factors of the determinant of a \textsc{Dedekind} group, then its invariant quantities form a commutative group of order \(k\), which is likewise a \textsc{Dedekind} group. Its determinant is \(\Pi \frac{1}{r} \chi(x)\), while the determinant of the given group, for an invariant variable \(x\), is equal to \(\Pi \left(\frac{1}{r} \chi(x)\right)^{r^2}\).}

If the degrees \(r = r' = \cdots = 1\), then \(k = n\), and so by Theorem I, \Go{en-F99-s14}{§ 14} we have identically \(s_{\alpha\beta}(x) = t_{\alpha\beta}(x)\), \(a_{\alpha\beta\gamma} = a_{\alpha\gamma\beta}\).

II. \emph{The determinant of a \textsc{Dedekind} group breaks up into nothing but linear factors always, but also only, when the group is commutative.}

For the determinant of an arbitrary group to break up into nothing but linear factors, it is necessary and sufficient, by Theorem II, \Go{en-F99-s11}{§ 11}, that the \textsc{Dedekind} group of order \(m = \sum r^2\) homomorphic to it has this property, and hence is a commutative group. We get this group by introducing as coordinates of a quantity \(t\) the \(m\) independent ones among the \(n\) functions \(\sum\limits_{\beta} p_{\alpha\beta} t_{\beta}\). So if we set \(t = yz\), these bilinear functions of \(y_1,\penalty300  \cdots y_n,\penalty300  z_1,\penalty300  \cdots z_n\) must remain unchanged when \(y\) and \(z\) are interchanged. If \(x\) is a third variable, then the function
\[\sum\limits_{\alpha,\beta} p_{\alpha\beta} x_{\alpha} t_{\beta} = \sigma(xt) = \sigma(xyz)\]
accordingly has the same property. By \Go{en-F99-s6}{§ 6} it always remains unchanged under a cyclic interchange of \(x,\penalty300  y,\penalty300  z\), and so, in the case considered, under every interchange. It is the trace of the matrix \(S(xyz) = S(x)S(y)S(z)\), and so equal to
\[\sigma(xyz) = \sum\limits_{\varkappa,\lambda,\mu} s_{\lambda\mu}(x) s_{\mu\varkappa}(y) s_{\varkappa\lambda}(z) = \sum a_{\lambda\alpha\mu} a_{\mu\beta\varkappa} a_{\varkappa\gamma\lambda} x_{\alpha} y_{\beta} z_{\gamma}. \tag{2.}\]
If one uses the antistrophic group, \(\tau(xyz)\) takes the place of \(\sigma(xyz)\). This gives the theorem (cf. \textsc{Cartan}, \emph{I. Thèse, Sur} \NFolio{F99}{535}\emph{la structure des groupes de transformations finis et continus} \textup{[On the Structure of Finite and Continuous Transformation Groups]}, Paris 1894, p. 48, \Go{en-q-F99-15-5}{(5.)}):

III. \emph{For the determinant of a group to break up into nothing but linear factors, it is necessary and sufficient that the trilinear function \(\sigma(xyz)\) (or \(\tau(xyz)\)) remains unchanged when \(y\) and \(z\) are interchanged, and hence is a symmetric function of the three rows of variables; that is, that the expressions}\FA{q-F99-15-3}
\[\sum\limits_{\varkappa,\lambda,\mu} a_{\lambda\alpha\mu} a_{\mu\beta\varkappa} a_{\varkappa\gamma\lambda} \quad \text{\emph{or}} \quad \sum\limits_{\varkappa,\lambda,\mu} a_{\lambda\mu\alpha} a_{\mu\varkappa\beta} a_{\varkappa\lambda\gamma}\tag{3.}\]
\emph{remain unchanged also under a transposition of \(\alpha,\penalty300  \beta,\penalty300  \gamma\).}

Since \(\sigma(xyz)\) is also the trace of \(S(x)S(yz)\), one can take instead of the sums \Go{en-q-F99-15-3}{(3.)} also the expressions
\[\sum\limits_{\varkappa,\lambda,\mu} a_{\varkappa\lambda\mu} a_{\mu\alpha\varkappa} a_{\lambda\beta\gamma} \quad \text{\emph{or}} \quad \sum\limits_{\varkappa,\lambda,\mu} a_{\varkappa\lambda\mu} a_{\lambda\varkappa\alpha} a_{\mu\beta\gamma}.\tag{4.}\]
Finally, by means of the formulas \Go{en-q-F99-7-1}{(1.)} and \Go{en-q-F99-7-2}{(2.)} \Go{en-F99-s7}{§ 7} one gets the expressions\FA{q-F99-15-5}
\[\begin{aligned} \sum\limits_{\varkappa,\lambda,\mu} a_{\varkappa\lambda\varkappa} a_{\lambda\alpha\mu} a_{\mu\beta\gamma} \quad &\text{\emph{or}} \quad \sum\limits_{\varkappa,\lambda,\mu} a_{\varkappa\varkappa\lambda} a_{\lambda\alpha\mu} a_{\mu\beta\gamma}, \\ \sum\limits_{\varkappa,\lambda,\mu} a_{\varkappa\lambda\varkappa} a_{\lambda\mu\alpha} a_{\mu\beta\gamma} \quad &\text{\emph{or}} \quad \sum\limits_{\varkappa,\lambda,\mu} a_{\varkappa\varkappa\lambda} a_{\lambda\mu\alpha} a_{\mu\beta\gamma}. \end{aligned} \tag{5.}\]

With the help of the theorems above, the determinant of a \textsc{Dedekind} group can be decomposed into its prime factors. The linear equations \(s_{\alpha\beta}(x) - t_{\alpha\beta}(x) = 0\) have \(k\) independent solutions. Now set up the quadratic equations between the unknowns \(\chi_1,\penalty300  \chi_2,\penalty300  \cdots \chi_n\) that come from
\[\chi(x)\chi(y) = \chi(e)\chi(xy)\tag{6.}\]
when one puts for \(x\) in turn those \(k\) solutions, and for \(y\) the \(n\) basic numbers. Together with the linear equations \(r_{\alpha\beta}(\chi) = r_{\beta\alpha}(\chi)\) they yield, for the ratios \(\chi_1,\penalty300  \chi_2,\penalty300  \cdots \chi_n\), \(k\) different systems of values. Choose the constant factor each time so that \(\sum q_{\alpha\beta} \chi_{\alpha} \chi_{\beta} = 1\) and \(\sum \chi_{\alpha} e_{\alpha}\) becomes positive. The latter then becomes equal to a positive integer \(r\), the degree of the prime function \(\Phi\) that is determined by the characteristic parameter \(\chi\).

Or denote \(k\) independent solutions of the equations \(s_{\alpha\beta}(x) = t_{\alpha\beta}(x)\) by \(g,\penalty300  g',\penalty300  \cdots\) or also by \(\eta_1,\penalty300  \eta_2,\penalty300  \cdots \eta_k\). These form the basis of a commutative \textsc{Dedekind} group of order \(k\), so that \(\eta_{\beta} \eta_{\gamma} = \sum\limits_{\alpha} c_{\alpha\beta\gamma} \eta_{\alpha}\), where \(c_{\alpha\beta\gamma} = c_{\alpha\gamma\beta}\). Its determinant is a product of \(k\) independent linear functions; when the basis \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots \varepsilon_n\) is introduced again, let it go over into \(\Pi \psi(x)\), where \(\psi(x) = \sum \psi_{\alpha} x_{\alpha}\). Then, since \(\psi_1,\penalty300  \psi_2,\penalty300  \cdots \psi_n\) \NFolio{F99}{536}contain an arbitrary constant factor, determine the ratios of the unknowns \(\chi_1,\penalty300  \chi_2,\penalty300  \cdots \chi_n\) from the linear equations
\[r_{\alpha\beta}(\chi) - r_{\beta\alpha}(\chi) = 0 \quad , \qquad g(\chi) = g(\psi) \quad , \qquad g'(\chi) = g'(\psi), \cdots,\]
and from these the actual values as above.

\Head{\SecMark{F99-s16}{§ 16}§ 16.}
If \(E_1,\penalty300  E_2,\penalty300  \cdots E_n\) are \(n\) matrices of degree \(m\) that satisfy the conditions
\[E_{\beta} E_{\gamma} = \sum\limits_{\alpha} a_{\alpha\beta\gamma} E_{\alpha},\tag{1.}\]
they form a \emph{representation} of the group \((\varepsilon)\). If these \(n\) matrices are not linearly independent (but cf. \textsc{Mol}. p. 126, condition 1), they represent a group homomorphic to \((\varepsilon)\).

If then\FA{q-F99-16-2}
\[(x_{\varkappa\lambda}) = \sum x_{\alpha} E_{\alpha}, \tag{2.}\]
we have, for \(x = yz\),
\[(x_{\varkappa\lambda}) = (y_{\varkappa\lambda})(z_{\varkappa\lambda}).\]
I therefore call the matrix \Go{en-q-F99-16-2}{(2.)} a \emph{matrix belonging} to the group \((\varepsilon)\). If its determinant is different from zero, then by \Go{en-q-F99-4-1}{(1.)} \Go{en-F99-s4}{§ 4} it is
\[|x_{\varkappa\lambda}| = \Pi\, \Phi(x)^{s}\tag{3.}\]
a product of prime factors of the group determinant \(\Theta\).

If \(C\) is a constant matrix of degree \(m\) whose determinant is different from zero, then the \(n\) matrices \(C^{-1}E_1 C,\penalty300  C^{-1}E_2 C,\penalty300  \cdots C^{-1}E_n C\) also form a representation of \((\varepsilon)\), which is called \emph{equivalent} to the first. If \(C\) cannot be chosen so that these \(n\) matrices take the form
\[\left(\begin{array}{cc} E'_1 & 0 \\ E_1^{(0)} & E''_1 \end{array}\right) \quad , \qquad \left(\begin{array}{cc} E'_2 & 0 \\ E_2^{(0)} & E''_2 \end{array}\right) \quad , \quad \cdots \quad \left(\begin{array}{cc} E'_n & 0 \\ E_n^{(0)} & E''_n \end{array}\right),\]
I call the representation \emph{primitive} or \emph{irreducible}; but if this is possible, I call it \emph{imprimitive} or \emph{reducible}, and if also \(E_1^{(0)}, \cdots E_n^{(0)} = 0\), \emph{breaking up} or \emph{decomposable}.

The methods that I developed in my paper \emph{\Go{en-F93}{Über die Darstellung der endlichen Gruppen durch lineare Substitutionen}}, II., Sitzungsberichte 1899, can be carried over directly to arbitrary \textsc{Dedekind} groups (with the modification indicated at the end of \Go{en-F99-s3}{§ 3}).

The \(r^2\) linear functions of \(x_1, \cdots x_n\) that I denoted by \(x_{\varkappa\lambda}\) in \Go{en-F99-s11}{§ 11} form a matrix of degree \(r\) belonging to the group \((\varepsilon)\), whose determinant is \(|x_{\varkappa\lambda}| = \Phi(x)\). I denote the corresponding representation of \((\varepsilon)\) by \([\Phi]\). The representations we get in this way, corresponding to the \(k\) distinct \NFolio{F99}{537}prime factors of the group determinant \(\Theta\), are all the primitive representations of the group \((\varepsilon)\).

A representation equivalent to \Go{en-q-F99-16-2}{(2.)} then breaks up into \(s\) primitive representations \([\Phi]\), \(s'\) representations \([\Phi']\), etc. The coefficient of \(u^{m-1}\) in the determinant \(|x_{\varkappa\lambda} + ue_{\varkappa\lambda}|\),
\[\varphi(x) = \sum s\chi(x),\]
is called the \emph{trace} of the representation \Go{en-q-F99-16-2}{(2.)}. For two representations of a \textsc{Dedekind} group to be equivalent, it is necessary and sufficient that their traces agree.

\UnitStart{F100}{1}{1903d. Hypercomplex Quantities. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1903, pp.~634–645}
\NFolio{F100}{634}\ChapTitle{Theory of Hypercomplex Quantities. II}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
In my paper \emph{\Go{en-F99}{Theorie der hyperkomplexen Größen}}, cited below as \emph{H.}, I treat, following on from my investigations of the determinants of finite groups, chiefly the properties of the \textsc{Dedekind} groups. As Mr. \textsc{Molien} has shown (\emph{H.} \Go{en-F99-s11}{§ 11}, II), every group \((\varepsilon)\) with a principal unit is homomorphic to a \textsc{Dedekind} group \((\vartheta)\) whose determinant is divisible by every prime factor of the determinant of the whole group. If \((\eta)\) is the greatest invariant subgroup of \((\varepsilon)\) that consists of nothing but \emph{roots of zero} --- I call it the \emph{radical} of \((\varepsilon)\) ---, then \((\varepsilon)\) mod. \((\eta) = (\vartheta)\), that is, \((\vartheta)\) is the group \((\varepsilon)\) if one regards any two quantities in it as equal when their difference is contained in \((\eta)\).

If, of the \(n\) independent basic numbers \(\varepsilon_1, \cdots \varepsilon_n\) of a group \((\varepsilon)\), the first \(m\) form the basis of a group \((\vartheta)\) and the last \(n-m\) that of a group \((\eta)\), I call \((\varepsilon) = (\vartheta) + (\eta)\) the \emph{sum} of these two subgroups. If one of them, \((\eta)\), is an invariant subgroup of \((\varepsilon)\), then the other, \((\vartheta)\), is a group homomorphic to \((\varepsilon)\), because
\[\varepsilon_1 x_1 + \cdots + \varepsilon_m x_m + \varepsilon_{m+1} x_{m+1} + \cdots + \varepsilon_n x_n \equiv \varepsilon_1 x_1 + \cdots + \varepsilon_m x_m \pmod{\eta}.\]
If both subgroups are invariant, then the product of any quantity of \((\vartheta)\) and any quantity of \((\eta)\) vanishes, and \((\varepsilon)\) \emph{breaks up} into the two groups \((\vartheta)\) and \((\eta)\). (\emph{H.} \Go{en-F99-s9}{§ 9}.)

A group \((\eta)\) contained in \((\varepsilon)\) is called an \emph{invariant subgroup} of \((\varepsilon)\) if \(xy\) and \(yx\) are quantities of \((\eta)\) whenever \(y\) is any quantity of \((\eta)\) and \(x\) any quantity of \((\varepsilon)\). If \(n-m\) is the order of \((\eta)\), then \((\varepsilon) \pmod{\eta}\) is homomorphic to a group \((\vartheta)\) of order \(m\). But there need not always be a subgroup \((\vartheta)\) of \((\varepsilon)\) such that \((\varepsilon) = (\vartheta) + (\eta)\).

In his paper \emph{Sur les groupes bilinéaires et les systèmes de nombres complexes} \textup{[On Bilinear Groups and Systems of Complex Numbers]}, Ann. de Toulouse, tome XII, 1898, (cited below as C.), Mr. \textsc{Cartan} has given \textsc{Molien}'s theorem a more precise form, which, to complete my account, I will derive from the results of my first paper:

\NFolio{F100}{635}\emph{Every group with a principal unit is the sum of its radical and a \textsc{Dedekind} group whose determinant is divisible by every prime factor of the determinant of the whole group.}

But while the invariant subgroup \((\eta)\), which I call the \emph{radical} of \((\varepsilon)\), is completely determined, the subgroup \((\vartheta)\) can usually be chosen in infinitely many ways.

If a power of a number vanishes, I call the number a \emph{root of zero} (\emph{Pseudo-Nul} in \textsc{Cartan}, No. 21, \emph{nilpotent} in \textsc{Peirce}). A group that consists of nothing but roots of zero I call a \emph{root group}.

If a group \((\varepsilon)\) is the sum of a \textsc{Dedekind} group \((\vartheta)\) of order \(m\) and a root group \((\eta)\) of order \(n-m\) that is an invariant subgroup of \((\varepsilon)\), then \((\eta)\) is the radical of \((\varepsilon)\). For since \((\varepsilon)\) and \((\vartheta)\) are homomorphic, the determinant of the group \((\varepsilon)\) is divisible by that of the group \((\vartheta)\) (\emph{H.} \Go{en-F99-s9}{§ 9}). The linear rank of the determinant of a \textsc{Dedekind} group \((\vartheta)\) is equal to its order \(m\). Consequently the linear rank of the determinant of \((\varepsilon)\) is \(\bar{m} \geq m\). The radical \((\bar{\eta})\) of \((\varepsilon)\) has order \(n - \bar{m}\). Since \((\eta)\) is contained in \((\bar{\eta})\), we have \(n - m \leq n - \bar{m}\). Hence \(m = \bar{m}\) and \((\eta) = (\bar{\eta})\).

Before I go on to the proof of \textsc{Cartan}'s theorem (\Go{en-F100-s5}{§ 5}), I will briefly derive the main properties of root groups.

\Head{\SecMark{F100-s2}{§ 2}§ 2.}
If neither of the two determinants \(|S(x)|\) and \(|T(x)|\) vanishes identically, the group \((\varepsilon)\) has a \emph{principal unit} \(e\), and for every quantity \(x\) in \((\varepsilon)\) we have
\[ex = xe = x. \tag{1.}\]

Conversely, Mr. \textsc{Cartan} (C. 15) has shown: If \(ex = x\) for every quantity \(x\), then \(S(e) = E\), and so \(|S(e)| = 1\); and if \(xe = x\), then \(T(e) = E\), and so \(|T(e)| = 1\). For if we try to determine \(x\) so that \(ex = 0\), we get for the coordinates \(x_1, \cdots x_n\) a set of \(n\) homogeneous linear equations with the matrix \(S(e)\). But then \(x = ex = 0\), so these equations are satisfied only by the system of values \(x_1 = \cdots = x_n = 0\), and consequently their determinant \(|S(e)|\) is different from zero. Now since \(S(e)^2 = S(e^2) = S(e)\), we have \(S(e) = E\).

If \(|S(x)| = \Theta\) and \(|T(x)| = \Theta'\) are the two antistrophic determinants of the group \((\varepsilon)\), one can determine two quantities \(y\) and \(z\), whose coordinates are \emph{polynomials} in \(x_1, \cdots x_n\), so that \(xy = \Theta e\) and \(zx = \Theta' e\). Then \(T(y)T(x) = T(xy) = \Theta T(e)\), and hence \(|T(y)|\Theta' = \Theta^{n}\), and likewise \(|S(z)|\Theta = \Theta'^{n}\). Consequently \NFolio{F100}{636}every prime factor of one of the two determinants \(\Theta\) and \(\Theta'\) is contained in the other as well (\emph{H.} \Go{en-F99-s3}{§ 3}).

Since I often have to consider groups without a principal unit too, I begin with the following remarks about them: If between \((n-1)^3\) quantities \(a_{\alpha\beta\gamma}\) \((\alpha,\penalty300  \beta,\penalty300  \gamma = 1,\penalty300  2,\penalty300  \cdots n-1)\) the relations\FA{q-F100-2-2}
\[\sum\limits_{\varkappa} a_{\varkappa\alpha\beta} a_{\gamma\varkappa\delta} = \sum\limits_{\varkappa} a_{\varkappa\beta\delta} a_{\gamma\alpha\varkappa} \tag{2.}\]
hold, then there is always a group \((\bar{\varepsilon})\) with \(n-1\) linearly independent basic numbers \(\varepsilon_1, \cdots \varepsilon_{n-1}\), between which the relations
\[\varepsilon_{\beta} \varepsilon_{\gamma} = \sum\limits_{\alpha} a_{\alpha\beta\gamma} \varepsilon_{\alpha}\tag{3.}\]
hold. If \((\bar{\varepsilon})\) has a principal unit, I proved this in \emph{H.} \Go{en-F99-s2}{§ 2} (cf. also \textsc{Study} in the Enzyklopädie). In the other case, set
\[a_{\alpha 0 \alpha} = a_{\alpha\alpha 0} = 1 \qquad (\alpha = 0, 1, \cdots n-1), \tag{4.}\]
but otherwise \(a_{\alpha\beta\gamma} = 0\) if one of the indices is 0. Then the equations \Go{en-q-F100-2-2}{(2.)} hold also for the \(n^3\) quantities \(a_{\alpha\beta\gamma}\) \((\alpha,\penalty300  \beta,\penalty300  \gamma = 0,\penalty300  1,\penalty300  \cdots n-1)\). If, further, for a definite \(\lambda\) we denote the matrix \((a_{\alpha\lambda\beta})\) by \(E_{\lambda}\), then \(E_0 = E\) and
\[E_{\beta} E_{\gamma} = \sum\limits_{\alpha} a_{\alpha\beta\gamma} E_{\alpha}. \tag{5.}\]

If, further, we had \(\sum c_{\lambda} E_{\lambda} = 0\), then \(\sum c_{\lambda} a_{\alpha\lambda 0} = 0\) would hold, and so \(c_{\alpha} = 0\). Accordingly \(E_1, \cdots E_{n-1}\) form a representation of the group \((\bar{\varepsilon})\) of order \(n-1\) by matrices of degree \(n\).

This group \((\bar{\varepsilon})\) is an invariant subgroup of a group \((\varepsilon)\) with the basis \(\varepsilon_0,\penalty300  \varepsilon_1,\penalty300  \cdots \varepsilon_{n-1}\), for which \(\varepsilon_0\) is the principal unit. In its two antistrophic matrices \(S(x)\) and \(T(x)\) we have \(s_{00}(x) = t_{00}(x) = x_0\), but \(s_{0\beta}(x) = t_{0\beta}(x) = 0\) (and \(s_{\alpha 0}(x) = t_{\alpha 0}(x) = x_{\alpha}\)). If one leaves out the first row and column, and sets \(x_0 = 0\) in the resulting matrices of degree \((n-1)\), one gets the two antistrophic matrices \(\bar{S}(x)\) and \(\bar{T}(x)\) of \((\bar{\varepsilon})\). Since at least one of their determinants vanishes identically, one of the two determinants \(|S(x)|\) or \(|T(x)|\) is divisible by \(x_0^2\).

Conversely, let \((\varepsilon)\) be a group of order \(n\) with the principal unit \(e\) that contains an invariant subgroup \((\bar{\varepsilon})\) of order \(n-1\). Let \(\varepsilon_1, \cdots \varepsilon_{n-1}\) be a basis of \((\bar{\varepsilon})\), and \(\varepsilon_0\) a quantity of \((\varepsilon)\) not contained in \((\bar{\varepsilon})\). Then \(|S(x)|\) and \(|T(x)|\) are both divisible by \(x_0\). According as neither of these two determinants or at least one of them is divisible by \(x_0^2\), \((\bar{\varepsilon})\) has a principal unit \((\bar{e})\) or not. If \(e\) were contained in \((\bar{\varepsilon})\), then by the definition of an invariant subgroup \(e\varepsilon_0 = \varepsilon_0\) would be too. Hence one can always choose the principal unit \(e\) for \(\varepsilon_0\).

\NFolio{F100}{637}\Head{\SecMark{F100-s3}{§ 3}§ 3.}
If \(A\) and \(B\) are two matrices of degree \(n\), the characteristic functions of \(AB\) and \(BA\) are equal to each other. For if \(|B|\) is different from zero, then \(B^{-1}(BA)B = AB\) is similar to the matrix \(BA\). So if the elements of \(A\) and \(B\) are variable quantities, the equation \(|uE-AB| = |uE-BA|\) holds for all values of these variables for which \(|B|\) is not zero, and consequently it holds identically.

If \(y\) and \(z\) are two quantities of the group \((\varepsilon)\), the coordinates of their product \(x = yz\) are
\[x_{\alpha} = \sum\limits_{\beta,\gamma} a_{\alpha\beta\gamma} y_{\beta} z_{\gamma} = \sum\limits_{\gamma} s_{\alpha\gamma}(y) z_{\gamma}. \tag{1.}\]
Now if \(S(y) = 0\), that is, if \(y_1, \cdots y_n\) satisfy the linear equations \(s_{\alpha\gamma}(y) = 0\), then \(yz = 0\) when \(z\) is an arbitrary quantity of \((\varepsilon)\). So if \((\varepsilon)\) has a principal unit, then \(y = 0\); but in every case \(y^2 = 0\).

More generally, if \(x\) is a quantity of \((\varepsilon)\) for which \(S(x)^{m} = S(x^{m}) = 0\), then \(x^{m} z = 0\) and \(x^{m+1} = 0\). So for \(x\) to be a root of zero, it is necessary and sufficient that the matrix \(S(x)\) (or \(T(x)\)) is a root of zero, and hence that the characteristic roots of \(S(x)\) all vanish. If \(zy\) is a root of zero, then so is \(yz\). For the characteristic roots of the matrix \(S(zy) = S(z)S(y)\) are all zero, and consequently so are those of the matrix \(S(y)S(z) = S(yz)\).

In a group \((\varepsilon)\) a quantity \(y\) is called a \emph{root quantity} if \(yz\) is always a root of zero when \(z\) is an arbitrary quantity of \((\varepsilon)\). If \(x\) and \(z\) are any two quantities of \((\varepsilon)\), then \(y(zx) = (yz)x\) is also a root of zero, and therefore so is \(x(yz)\). So if \(y\) is a root quantity of \((\varepsilon)\), then \(xy\), \(yz\) and \(xyz\) are too.

Then the characteristic roots of the matrix \(S(yz)\) vanish, and consequently so does their sum \(\sigma(yz)\). Conversely, let \(\sigma(yz) = 0\) for every quantity \(z\) of \((\varepsilon)\). If we replace \(z\) by \(z(yz)^{\varkappa-1}\), we get \(\sigma((yz)^{\varkappa}) = 0\). Accordingly (\emph{H.} \Go{en-F99-s4}{§ 4}, \Go{en-q-F99-4-5}{(5.)}) the sum of the \(\varkappa\)th powers of the characteristic roots of the matrix \(S(yz)\) vanishes, and so these roots themselves vanish too, and consequently \(yz\) is a root of zero. Hence the coordinates \(y_1, \cdots y_n\) of the root quantities \(y\) are found by solving the homogeneous linear equations that one gets by setting equal to zero the derivatives of the bilinear form \(\sigma(yz)\) with respect to \(z_1, \cdots z_n\) (or those of the quadratic form \(\sigma(y^2)\) with respect to \(y_1, \cdots y_n\)). The root quantities of \((\varepsilon)\) therefore reproduce themselves under addition and under multiplication by ordinary quantities. Further, \(yz\) and \(zy\) are root quantities if \(y\) is one. Consequently \NFolio{F100}{638}the root quantities of \((\varepsilon)\) form an invariant subgroup, which I call the \emph{radical} of \((\varepsilon)\).

I. \emph{The radical of a group \((\varepsilon)\) is formed by all the quantities \(y\) whose coordinates satisfy the linear equations \(\sigma(yz) = 0\) (or \(\tau(yz) = 0\)) for every quantity \(z\).}

That
\[\sigma(xy) = \sigma(yx)\tag{2.}\]
for groups without a principal unit too (\emph{H.} \Go{en-F99-s4}{§ 4}, \Go{en-q-F99-4-9}{(9.)}) follows from \Go{en-q-F100-2-2}{(2.)}, \Go{en-F100-s2}{§ 2}, if one sets \(\gamma = \delta\) and sums over \(\gamma\) (\textsc{Mol}. § 3, (4.)).

A root group can also be defined as a group that is equal to its radical. If one calls a quantity \(x\) that is different from zero and satisfies the equation \(x^2 = x\) a \emph{unit}, then \textsc{Peirce}, \emph{Linear Associative Algebra, No. 51} (American Journ. tome IV) has shown:

II. \emph{For a group to be a root group, it is necessary and sufficient that it contains no unit.}

For if \(m\) is the smallest exponent for which \(x^{m} = 0\), then \(x = x^2\) is impossible, because otherwise \(x^{m-1} = x^{m} = 0\).

Further, let \(\psi((x)) = 0\) be the \emph{reduced} equation that the quantity \(x\) of the group \((\varepsilon)\) satisfies. This is the equation of lowest degree of the form \(px^0 + qx + rx^2 + \cdots = 0\) or \(px + qx^2 + rx^3 + \cdots = 0\), according as \((\varepsilon)\) has a principal unit \(x^0 = e\) or not. Let \(\psi(u) = (u-a)^{\alpha} \chi(u)\) and \(\chi(a)\) be different from zero. Determine (\emph{\Go{en-F49}{Über vertauschbare Matrizen}}, Sitzungsberichte 1896, \Go{en-F49-s3}{§ 3}) a polynomial \(f(u)\) so that \(f(u) - 1\) is divisible by \((u-a)^{\alpha}\). If \((\varepsilon)\) has a principal unit, let \(f(u)\) further be divisible by \(\chi(u)\); but if this is not the case and \(a\) is different from zero, let \(f(u)\) be divisible by \(u\chi(u)\). Then \(f(u)^2 - f(u)\) is divisible by \(\psi(u)\), but \(f(u)\) itself is not. So if \(y = f((x))\), then \(y^2 = y\) and \(y\) is different from zero. Accordingly, if \((\varepsilon)\) is not a root group, it contains a unit.

If \((\varepsilon)\) has a principal unit, and if
\[\psi(u) = (u-a)^{\alpha} (u-b)^{\beta} (u-c)^{\gamma} \cdots,\]
let the polynomials \(f(u),\penalty300  g(u),\penalty300  h(u),\penalty300  \cdots\) correspond in the way described to the distinct roots \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) of \(\psi(u)\). Then \(f(u)g(u)\) and \(f(u) + g(u) + h(u) + \cdots - 1\) are divisible by \(\psi(u)\), and hence\FA{q-F100-3-3}
\[f((x))^2 = f((x)) \quad , \qquad f((x))g((x)) = 0\tag{3.}\]
and
\[f((x)) + g((x)) + h((x)) + \cdots = e. \tag{4.}\]
\NFolio{F100}{639}In this way (C. 17) the principal unit \(e\) can be decomposed into as many independent units as the equation \(\psi(u) = 0\) has distinct roots.

III. \emph{If the prime factors of the determinant of a group with a principal unit are all linear, then its radical consists of all the roots of zero contained in the group.}

For if \(x\) and \(y\) are two quantities of the group \((\varepsilon)\), then
\[|S(ux + vy + we)| = \Pi(uu_{\alpha} + vv_{\alpha} + w)\]
is a product of linear factors. Setting \(v = 0\) or \(u = 0\), one sees that here \(u_1, \cdots u_n\) are the characteristic roots of \(S(x)\) and \(v_1, \cdots v_n\) those of \(S(y)\). If \(y\) is a root of zero, then \(v_1 = \cdots = v_n = 0\). If \(z = g((y))\), the characteristic roots of \(S(z)\) are therefore all equal to \(g(0)\). So if \(v\) is different from zero and \(z = u(y + ve)^{-1}\), they are all equal to \(\frac{u}{v}\). Consequently
\[\left|S(x + u(y + ve)^{-1})\right| = \Pi\left(u_{\alpha} + \frac{u}{v}\right) \quad , \qquad |S(y + ve)| = v^{n},\]
and so, because
\[S(x + u(y + ve)^{-1})\,S(y + ve) = S(xy + vx + ue),\]
we have
\[|S(xy + vx + ue)| = \Pi(u_{\alpha}v + u).\]
Since both sides of this equation are polynomials in \(v\), it holds also for the value \(v = 0\), which was excluded until now. Accordingly \(|S(xy + ue)| = u^{n}\); consequently (C. 28) \(xy\) is a root of zero and \(y\) a root quantity of \((\varepsilon)\).

The converse of this theorem follows from the results of \Go{en-F100-s5}{§ 5}, according to which, if \(r > 1\) there, \(\varepsilon_{12}^2 = 0\), but \(\varepsilon_{12}\) does not belong to the radical of \((\varepsilon)\).

\Head{\SecMark{F100-s4}{§ 4}§ 4.}
I. \emph{In every root group there is a quantity \(x\), different from zero, that satisfies the equations \(xy = yx = 0\) when \(y\) is an arbitrary quantity of the group.}

For this theorem Mr. \textsc{Cartan} (Nos. 31--34) gives a very ingenious but somewhat laborious proof, which I will replace here by a much simpler one. The theorem can also be stated like this:

II. \emph{Every root group contains an invariant subgroup of order} 1.

That the two theorems are identical follows from a lemma much used by Mr. \textsc{Cartan} (C. 29), in which \(x\) and \(y\) denote two quantities of a group with or without a principal unit:

\NFolio{F100}{640}III. \emph{If \(xy = ax\) (or \(yx = ax\)), where \(a\) is an ordinary quantity, and if \(y\) is a root of zero, then either \(x = 0\) or \(a = 0\).}

By hypothesis there is a number \(k\) such that \(y^{k} = 0\), and so also a number \(l\) such that \(xy^{l} = 0\). Suppose that \(x = 0\) does not hold, and let \(m\) be the smallest number of this kind. Then \(m > 0\), and \(xy^{m} = 0\), but \(xy^{m-1}\) (by which, for \(m = 1\), \(x\) is to be understood) is different from zero. From \(xy^{m} = axy^{m-1}\) it therefore follows that \(a = 0\). One comes to the same result by multiplying the equation \(x(y-a) = 0\) on the right by \(y^{m-1} + y^{m-2}a + \cdots + a^{m-1}\). The theorem can be generalized as follows:

IV. \emph{If \(x_1,\penalty300  x_2,\penalty300  \cdots x_m\) are quantities of a root group, and if the product \(x_1 x_2 \cdots x_m\) is different from zero, then the \(m\) quantities}
\[x_1, \quad x_1 x_2, \quad x_1 x_2 x_3, \cdots \quad x_1 x_2 \cdots x_m\]
\emph{are linearly independent.}

For let
\[ax_1 \cdots x_l + bx_1 \cdots x_l x_{l+1} + cx_1 \cdots x_l x_{l+1} x_{l+2} + \cdots = 0,\]
where \(a\) is the first coefficient different from zero. Then
\[bx_{l+1} + cx_{l+1} x_{l+2} + \cdots = -y\]
is a quantity of the root group \((\eta)\), and so a root of zero, and we have
\[x_1 \cdots x_l (a-y) = 0,\]
so that \(x_1 \cdots x_l = 0\) and hence also \(x_1 \cdots x_m = 0\).

V. \emph{In a root group of order \(n-1\) the product of any \(n\) quantities vanishes.}

For if \(x_1 \cdots x_n\) were different from zero, the \(n\) quantities
\[x_1, \quad x_1 x_2, \quad x_1 x_2 x_3, \cdots \quad x_1 x_2 \cdots x_n\]
would be linearly independent, and so the order of the group would be \(\geq n\).

By this theorem there is for a root group \((\eta)\) an invariant number \(m\) such that the product of any \(m\) quantities of \((\eta)\) vanishes, but not that of every \(m-1\). If \(x\) is a nonvanishing product of \(m-1\) quantities of \((\eta)\), then \(xy\) and \(yx\) are products of \(m\) quantities, and consequently zero. Repeated application of this theorem gives (C. 31):

VI. \emph{The basic numbers \(\eta_1,\penalty300  \eta_2,\penalty300  \cdots \eta_{n-1}\) of a root group of order \(n-1\) can be chosen so that the product \(\eta_{\alpha} \eta_{\beta}\) is a linear combination of the basic numbers whose index is \(> \alpha\) and \(> \beta\).}

By Theorem V there is, further, for a root group \((\eta)\) an invariant number \(l\) \((\leq m)\), the smallest such that the \(l\)th power of every quantity of the group vanishes. For a commutative group \(l = m\). Further, we have the theorem:

\NFolio{F100}{641}VII. \emph{If in a root group whose order is \(n-1\) there are \(n-1\) quantities whose product \(x_1 x_2 \cdots x_{n-1}\) is different from zero, then \(x_1^{n-1}\) is also different from zero, and the group is the commutative group formed by all polynomials in \(x_1\).}

For by Theorem IV the \(n-1\) quantities
\[x_1, \quad x_1 x_2, \quad x_1 x_2 x_3, \cdots \quad x_1 x_2 \cdots x_{n-1}\]
are linearly independent, and so form a basis of the group \((\eta)\). Therefore
\[x_{\varkappa} = a_{\varkappa 1} x_1 + a_{\varkappa 2} x_1 x_2 + \cdots + a_{\varkappa, n-1} x_1 x_2 \cdots x_{n-1} \qquad (\varkappa = 1, 2, \cdots n-1).\]
Since the product of any \(n\) quantities of the group \((\eta)\) vanishes, multiplying these \(n-1\) equations together gives
\[x_1 x_2 \cdots x_{n-1} = a_{11} a_{21} \cdots a_{n-1,1} x_1^{n-1},\]
and hence \(x_1^{n-1}\) is different from zero. Therefore, if we set \(x_1 = x\),
\[x, \; x^2, \; \cdots \; x^{n-1}\]
also form a basis of \((\eta)\). If one completes them by \(x^0 = e\) to a group \((\varepsilon)\) of order \(n\), which consists of the quantities \(z = z_0x^0 + z_1 x + \cdots + z_{n-1} x^{n-1}\), then its determinant \(|S(z)| = z_0^{n}\) contains only one elementary divisor.

\Head{\SecMark{F100-s5}{§ 5}§ 5.}
I now turn to the proof of \textsc{Cartan}'s theorem. Let \((\varepsilon)\) be a group of order \(n\) with a principal unit, let \((\eta)\) be its radical and \(n-m\) the order of the radical. Then \(m\) is the linear rank of the determinant of \((\varepsilon)\)
\[\Theta(x) = |S(x)| = \Pi\Phi^{s}. \tag{1.}\]
By a suitable choice of the basic numbers, each of its \(k\) prime factors can be brought to the form of a determinant
\[\Phi(x) = |x_{\alpha\beta}| \qquad (\alpha, \beta = 1, 2, \cdots r).\tag{2.}\]
The
\[m = r^2 + r'^2 + r''^2 + \cdots\tag{3.}\]
elements\FA{q-F100-5-4}
\[x_{\alpha\beta} \quad , \qquad x'_{\alpha\beta} \quad , \qquad x''_{\alpha\beta}, \cdots\tag{4.}\]
of the \(k\) distinct determinants \(\Phi,\penalty300  \Phi',\penalty300  \Phi'',\penalty300  \cdots\) of degrees \(r,\penalty300  r',\penalty300  r'',\penalty300  \cdots\) are all independent variables. The determinant of the \textsc{Dedekind} group \((\vartheta)\) homomorphic to \((\varepsilon)\) is \(\Pi\Phi^{r}\); the exponent \(r\) of \(\Phi\) is equal to the degree of the prime factor.

The \(n\) basic numbers of \((\varepsilon)\) can be chosen so that \(\varepsilon_{m+1}, \cdots \varepsilon_n\) form the basis of the radical \((\eta)\), and that the quantities \Go{en-q-F100-5-4}{(4.)} become \NFolio{F100}{642}the coordinates of \(\varepsilon_1, \cdots \varepsilon_m\). I therefore denote these \(m\) basic numbers by\FA{q-F100-5-5}
\[\varepsilon_{\alpha\beta}, \quad \varepsilon'_{\alpha\beta}, \quad \varepsilon''_{\alpha\beta}, \cdots, \tag{5.}\]
and those \(n-m\) by \(\eta_1, \cdots \eta_{n-m}\), so that
\[x = \sum x_{\alpha\beta} \varepsilon_{\alpha\beta} + \sum x'_{\alpha\beta} \varepsilon'_{\alpha\beta} + \sum x''_{\alpha\beta} \varepsilon''_{\alpha\beta} + \cdots + \sum y_r \eta_r\tag{6.}\]
becomes an arbitrary quantity of \((\varepsilon)\). The characteristic determinant of \(S(x)\) is then
\[|S(ue-x)| = \Pi |ue_{\alpha\beta} - x_{\alpha\beta}|^{s}. \tag{7.}\]
Between the basic numbers \Go{en-q-F100-5-5}{(5.)} there hold the relations\FA{q-F100-5-8}
\[\varepsilon_{\alpha\beta} \varepsilon_{\beta\gamma} \equiv \varepsilon_{\alpha\gamma} \quad , \qquad \varepsilon_{\alpha\delta} \varepsilon_{\beta\gamma} \equiv 0 \quad , \qquad \varepsilon_{\alpha\delta} \varepsilon'_{\beta\gamma} \equiv 0 \pmod{\eta}, \tag{8.}\]
where in the second \(\beta\) and \(\delta\) are assumed to be different. We have to show that the basic numbers \Go{en-q-F100-5-5}{(5.)} can be altered mod. \((\eta)\) so that these equations hold absolutely. Let
\[z = a_1 \varepsilon_{11} + \cdots + a_r \varepsilon_{rr} + a_{r+1} \varepsilon'_{11} + \cdots + a_{r+r'} \varepsilon'_{r'r'} + \cdots,\]
or, if we set
\[\varepsilon_{11} = \varepsilon_1, \cdots \varepsilon_{rr} = \varepsilon_r \quad , \qquad \varepsilon'_{11} = \varepsilon_{r+1}, \cdots \varepsilon'_{r'r'} = \varepsilon_{r+r'}, \cdots,\tag{9.}\]
\(z = \sum \varepsilon_{\lambda} a_{\lambda}\). The
\[p = r + r' + r'' + \cdots\tag{10.}\]
coordinates \(a_{\lambda}\) can be chosen in any definite way, except that they are all to be different from one another. Then
\[\varphi(u) = |S(ue-z)| = (u-a_1)^{s} \cdots (u-a_r)^{s} (u-a_{r+1})^{s'} \cdots (u-a_{r+r'})^{s'} \cdots,\]
and if \(f(u)\) is a polynomial in \(u\), then by \Go{en-q-F100-5-8}{(8.)}
\[f((z)) \equiv \sum \varepsilon_{\lambda} f(a_{\lambda}) \pmod{\eta}.\]

As in \Go{en-F100-s3}{§ 3}, \Go{en-q-F100-3-3}{(3.)} I now determine \(p\) polynomials \(f_{\lambda}(u)\) so that \((u-a_1)^{s} f_1(u)\) is divisible by \(\varphi(u)\) and \(f_1(u) - 1\) by \((u-a_1)^{s}\). Then
\[f_{\lambda}((z))^2 = f_{\lambda}((z)) \quad , \qquad f_{\varkappa}((z)) f_{\lambda}((z)) = 0\tag{11*.}\]
and
\[\sum f_{\lambda}((z)) = e. \tag{12*.}\]

Further, \(f_{\lambda}((z)) \equiv \varepsilon_{\lambda} \pmod{\eta}\), and therefore one can alter \(\varepsilon_{\lambda} \pmod{\eta}\) so that \(f_{\lambda}((z)) = \varepsilon_{\lambda}\). Then\FA{q-F100-5-11}
\[\varepsilon_{\alpha\alpha}^2 = \varepsilon_{\alpha\alpha} \quad , \qquad \varepsilon_{\alpha\alpha} \varepsilon_{\beta\beta} = 0 \quad , \qquad \varepsilon_{\alpha\alpha} \varepsilon'_{\beta\beta} = 0\tag{11.}\]
and\FA{q-F100-5-12}
\[\sum \varepsilon_{\lambda} = e. \tag{12.}\]

\NFolio{F100}{643}Now by \Go{en-q-F100-5-8}{(8.)}
\[\varepsilon_{\alpha\beta} \equiv \varepsilon_{\alpha\alpha} \varepsilon_{\alpha\beta} \varepsilon_{\beta\beta} \quad , \qquad \varepsilon'_{\alpha\beta} \equiv \varepsilon'_{\alpha\alpha} \varepsilon'_{\alpha\beta} \varepsilon'_{\beta\beta}, \cdots \pmod{\eta}.\]

If \(\alpha = \beta\), the equations hold absolutely. If \(\alpha\) is different from \(\beta\), replace \(\varepsilon_{\alpha\beta}\) by \(\varepsilon_{\alpha\alpha} \varepsilon_{\alpha\beta} \varepsilon_{\beta\beta}\). This alters the basic number \(\pmod{\eta}\) in such a way that by \Go{en-q-F100-5-11}{(11.)} we now have\FA{q-F100-5-13}
\[\varepsilon_{\alpha\alpha} \varepsilon_{\alpha\beta} = \varepsilon_{\alpha\beta} \quad , \qquad \varepsilon_{\alpha\beta} \varepsilon_{\beta\beta} = \varepsilon_{\alpha\beta}\tag{13.}\]
and\FA{q-F100-5-14}
\[\varepsilon_{\alpha\beta} \varepsilon_{\delta\gamma} = 0 \quad , \qquad \varepsilon_{\alpha\beta} \varepsilon'_{\delta\gamma} = 0,\tag{14.}\]
if in the first equation \(\delta\) is different from \(\beta\).

The basic numbers \(\varepsilon_{\alpha\alpha},\penalty300  \varepsilon'_{\alpha\alpha},\penalty300  \cdots\) I do not alter any further, but I do alter the basic numbers \(\varepsilon_{\alpha\beta},\penalty300  \varepsilon'_{\alpha\beta},\penalty300  \cdots\), though in such a way that the relations already gained continue to hold. If \(\eta\) is an arbitrary quantity of \((\varepsilon)\), I call
\[\varepsilon_{\varkappa} \eta \varepsilon_{\lambda} = \eta_{\varkappa\lambda}\tag{15.}\]
a quantity of type \((\varkappa, \lambda)\). It satisfies the equations
\[\varepsilon_{\varkappa} \eta_{\varkappa\lambda} = \eta_{\varkappa\lambda} \quad , \qquad \eta_{\varkappa\lambda} \varepsilon_{\lambda} = \eta_{\varkappa\lambda}, \tag{16.}\]
and, if \(\mu\) is different from \(\varkappa\), and \(\nu\) from \(\lambda\),\FA{q-F100-5-17}
\[\varepsilon_{\mu} \eta_{\varkappa\lambda} = 0 \quad , \qquad \eta_{\varkappa\lambda} \varepsilon_{\nu} = 0. \tag{17.}\]

If \(\eta\) is a quantity of the invariant subgroup \((\eta)\), then \(\eta_{\varkappa\lambda}\) also belongs to the radical. One can then alter \(\varepsilon_{\alpha\beta}\) by an arbitrary root quantity \(\eta_{\alpha\beta}\) of type \((\alpha, \beta)\) without any change in the equations \Go{en-q-F100-5-13}{(13.)} and \Go{en-q-F100-5-14}{(14.)}.

Now \(\varepsilon_{\alpha\beta} \varepsilon_{\beta\alpha} \equiv \varepsilon_{\alpha\alpha}\), and so\FA{q-F100-5-18}
\[\varepsilon_{\alpha\beta} \varepsilon_{\beta\alpha} = \varepsilon_{\alpha\alpha} - \eta_{\alpha\alpha}, \tag{18.}\]
where \(\eta_{\alpha\alpha}\) is a quantity of \((\eta)\), and by \Go{en-q-F100-5-13}{(13.)} one of type \((\alpha, \alpha)\). Therefore the right-hand side is equal to \(\varepsilon_{\alpha\alpha}(e - \eta_{\alpha\alpha})\). From the equation
\[e - x^{l} = (e-x)(x^0 + x + \cdots + x^{l-1})\]
it follows that
\[e = (e-x)(x^0 + x + \cdots + x^{l-1})\]
if \(x^{l} = 0\). Now if \(\eta_{\alpha\alpha}^{l} = 0\), multiply the equation \Go{en-q-F100-5-18}{(18.)} on the right by
\[\eta_{\alpha\alpha}^{0} + \eta_{\alpha\alpha} + \cdots + \eta_{\alpha\alpha}^{l-1}.\]
Then one gets
\[\varepsilon_{\alpha\beta}(\varepsilon_{\beta\alpha} + \eta_{\beta\alpha}) = \varepsilon_{\alpha\alpha},\]
where
\[\eta_{\beta\alpha} = \varepsilon_{\beta\alpha}(\eta_{\alpha\alpha} + \eta_{\alpha\alpha}^{2} + \cdots + \eta_{\alpha\alpha}^{l-1})\]
\NFolio{F100}{644}is a root quantity of type \((\beta, \alpha)\). So if we alter \(\varepsilon_{\beta\alpha}\) by \(\eta_{\beta\alpha}\), we have
\[\varepsilon_{\alpha\beta} \varepsilon_{\beta\alpha} = \varepsilon_{\alpha\alpha}. \tag{19.}\]
But then we also always have (C. 52)
\[\varepsilon_{\beta\alpha} \varepsilon_{\alpha\beta} = \varepsilon_{\beta\beta}. \tag{20.}\]
For first of all \(\varepsilon_{\beta\alpha} \varepsilon_{\alpha\beta} = \varepsilon_{\beta\beta} - \eta_{\beta\beta}\), and from this it follows, just as before, that \(\varepsilon_{\beta\alpha}(\varepsilon_{\alpha\beta} + \eta_{\alpha\beta}) = \varepsilon_{\beta\beta}\); so, multiplying on the left by \(\varepsilon_{\alpha\beta}\), we get \(\varepsilon_{\alpha\beta} + \eta_{\alpha\beta} = \varepsilon_{\alpha\beta}\) and hence \(\eta_{\alpha\beta} = 0\).

Now choose \(\varepsilon_{12}, \cdots \varepsilon_{1r}\) in any way (C. 67) that agrees with the relations set up so far, and then \(\varepsilon_{21}, \cdots \varepsilon_{r1}\) so that \(\varepsilon_{1\alpha} \varepsilon_{\alpha 1} = \varepsilon_{11}\), and consequently also \(\varepsilon_{\alpha 1} \varepsilon_{1\alpha} = \varepsilon_{\alpha\alpha}\). Then the equation\FA{q-F100-5-21}
\[\varepsilon_{\alpha\beta} = \varepsilon_{\alpha 1} \varepsilon_{1\beta} \tag{21.}\]
holds if \(\alpha = 1\) or \(\beta = 1\) or \(\alpha = \beta\), that is, for the cases where \(\varepsilon_{\alpha\beta}\) has already been fixed. But if \(\alpha\) and \(\beta\) are different and both \(> 1\), then \(\varepsilon_{\alpha\beta} = \varepsilon_{\alpha 1} \varepsilon_{1\beta} + \eta_{\alpha\beta}\), where \(\eta_{\alpha\beta}\) is a root quantity of type \((\alpha, \beta)\). Therefore one can alter \(\varepsilon_{\alpha\beta}\) so that the equation \Go{en-q-F100-5-21}{(21.)} is satisfied. Then
\[\varepsilon_{\alpha\beta} \varepsilon_{\beta\gamma} = \varepsilon_{\alpha 1}(\varepsilon_{1\beta} \varepsilon_{\beta 1})\varepsilon_{1\gamma} = \varepsilon_{\alpha 1} \varepsilon_{11} \varepsilon_{1\gamma} = \varepsilon_{\alpha 1} \varepsilon_{1\gamma} = \varepsilon_{\alpha\gamma}.\]
The equations \Go{en-q-F100-5-8}{(8.)} now all hold absolutely, and hence the \(m\) quantities \Go{en-q-F100-5-5}{(5.)} are the basic numbers of a group \((\vartheta)\).

By \Go{en-q-F100-5-12}{(12.)}
\[\eta = (\varepsilon_1 + \cdots + \varepsilon_p)\, \eta\, (\varepsilon_1 + \cdots + \varepsilon_p) = \sum (\varepsilon_{\varkappa} \eta \varepsilon_{\lambda}).\]
Therefore all the root quantities can be composed from the \((n-m)p^2\) quantities \(\varepsilon_{\varkappa} \eta_{\nu} \varepsilon_{\lambda}\). If one selects a system of independent ones from these, then each of the basic numbers of the radical also belongs to a definite type \((\varkappa, \lambda)\). In the subgroup \((\vartheta)\), \(\varepsilon_{\alpha\beta}\) has the type \((\alpha, \beta)\) if \(\alpha\) and \(\beta\) are two of the numbers from 1 to \(r\). On the other hand it contains, for example, no quantity of type \((1, r+1)\).

If the \(n\) basic numbers of \((\varepsilon)\) are chosen in the way described, then by \Go{en-q-F100-5-17}{(17.)} all quantities \(\xi_{\varkappa\lambda}\) of type \((\varkappa, \lambda)\) can be expressed by those basic numbers alone that have the same type. The basic numbers of type \((1, 1)\) form the basis of a group for which \(\varepsilon_1 = \varepsilon_{11}\) is the principal unit and at the same time the only unit. The other basic numbers of type \((1, 1)\) form the basis of its radical. If \(\alpha\) and \(\beta\) are two of the numbers \(1, 2 \cdots r\), then of the two equations
\[\varepsilon_{\alpha\beta} \xi_{\beta\lambda} = \xi_{\alpha\lambda} \quad , \qquad \varepsilon_{\beta\alpha} \xi_{\alpha\lambda} = \xi_{\beta\lambda}\]
each is a consequence of the other. Therefore one gets (C. 57) all quantities of type \((\beta, \lambda)\) by multiplying \(\varepsilon_{\beta\alpha}\) by all quantities of type \((\alpha, \lambda)\).

\NFolio{F100}{645}Further, all the basic numbers of type
\[\begin{aligned} &(1, 1), (1, r+1), (1, r+r'+1), \cdots (r+1, 1)(r+1, r+1), (r+1, r+r'+1), \cdots \\ &(r+r'+1, 1), (r+r'+1, r+1), (r+r'+1, r+r'+1), \cdots\end{aligned}\]
taken together form the basis of a group \((\varepsilon')\); the \(k\) quantities of \((\vartheta)\) contained among them, \(\varepsilon_1,\penalty300  \varepsilon_{r+1},\penalty300  \varepsilon_{r+r'+1},\penalty300  \cdots\), form the basis of a commutative \textsc{Dedekind} group \((\vartheta')\), and the others the basis of a root group \((\eta')\) that is an invariant subgroup of \((\varepsilon')\). By \Go{en-F100}{§ 1}, therefore, \((\eta')\) is the radical of \((\varepsilon')\). Since \((\vartheta')\) is a commutative group, the determinant of \((\varepsilon')\) breaks up into nothing but linear factors. How the relations between the basic numbers of \((\varepsilon)\) can be derived from those between the basic numbers of this group \((\varepsilon')\), Mr. \textsc{Cartan} (C. 57--60) has set out in such detail that I will not come back to it here.

\UnitStart{F58}{1}{1903e. A Fundamental Theorem of Group Theory}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1903, pp.~987–991}
\NFolio{F58}{987}\ChapTitle{On a Fundamental Theorem of Group Theory}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
The order of a group is divisible by the order of each of its elements. In my paper \emph{\Go{en-F46}{Verallgemeinerung des \textsc{Sylow}schen Satzes}}, Sitzungsberichte 1895, I gave this elementary theorem the following converse:

I. \emph{If \(n\) is a divisor of the order of a group, then the number of elements of the group satisfying the equation \(X^n = E\) is a multiple of \(n\).}

The proof given there is rather cumbersome and not very clear. I arrived at a more natural proof only after I had managed to generalize the theorem:

II. \emph{The number of elements of a group of order \(h\) satisfying the equation \(X^n = A\) is divisible by the greatest common divisor of \(n\) and \(g\), where \(g\) is the number of elements commuting with the element \(A\) of the group, so that \(\frac{h}{g}\) is the number of elements of the group conjugate to \(A\).}

Or, more simply:

III. \emph{If \(A\) is an invariant element of a group and \(n\) is a divisor of the order of the group, then the number of elements of the group satisfying the equation \(X^n = A\) is a multiple of \(n\).}

As in the first theorem, then, the number of solutions is \(kn\). The difference, however, is that there \(k > 0\) always, whereas here we can also have \(k = 0\). In the latter case the theorem needs no proof; in deriving it we can therefore always assume that there is an element \(X\) in the group \(\mathfrak{H}\) satisfying the equation \(X^n = A\).

Theorem II contains Theorem III as a special case, and conversely it is easy to derive II from III. For if \(X^n = A\), the element \(X\) commutes with \(A\) and thus belongs to the group \(\mathfrak{G}\) formed by all the elements of \(\mathfrak{H}\) that commute with \(A\). But in this group \(A\) is an invariant element.

\NFolio{F58}{988}If \(g\) is the order of \(\mathfrak{G}\), then \(X^g = E\). Thus if \(d\) is the greatest common divisor of \(n\) and \(g\), then \(A^{\frac{g}{d}} = (X^g)^{\frac{n}{d}} = E\). The condition \(A^{\frac{g}{d}} = E\) is therefore necessary (but not sufficient) for the equation \(X^n = A\) to have a solution. If we now choose \(r\) and \(s\) so that \(nr - gs = d\), then \(X^n = A\) and \(X^g = E\) give the equation \(X^d = A^r\), and conversely this equation gives \(X^n = (A^r)^{\frac{n}{d}} = A(A^{\frac{g}{d}})^s = A\). Since \(d\) is a divisor of \(g\) and \(A\) is an invariant element of \(\mathfrak{G}\), by Theorem III the group \(\mathfrak{G}\) contains \(kd\) elements satisfying the equation \(X^d = A^r\), and these are precisely all the elements of \(\mathfrak{H}\) that satisfy the equation \(X^n = A\).

\Head{\SecMark{F58-s2}{§ 2}§ 2.}
Before going on to prove Theorem II or III, I will generalize it further:

IV. \emph{If the elements \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) form an invariant complex in a group of order \(h\), then the number of elements of the group satisfying one of the equations \(X^n = A\) or \(B\) or \(C \cdots\) is divisible by the greatest common divisor of \(n\) and \(h\).}

Or, more simply:

V. \emph{If \(n\) is a divisor of the order of a group in which the elements \(A,\penalty300  B,\penalty300  C \cdots\) form an invariant complex, then the number of elements of the group satisfying one of the equations \(X^n = A\) or \(B\) or \(C \cdots\) is a multiple of \(n\).}

A complex \(\mathfrak{A} = A + B + C + \cdots\) of elements of the group \(\mathfrak{H}\) is called invariant if it commutes with every element \(R\) of \(\mathfrak{H}\), so that \(\mathfrak{A} R = R\mathfrak{A}\), or if for every complex conjugate to \(\mathfrak{A}\) we have \(R^{-1}\mathfrak{A} R = \mathfrak{A}\). Thus if \(A\) belongs to \(\mathfrak{A}\), so does \(R^{-1}AR\). As \(R\) runs through all elements of \(\mathfrak{H}\), the elements \(R^{-1}AR\) conjugate to \(A\) form an invariant complex of the simplest kind, and every other invariant complex is the union of several such complexes. It is therefore enough to prove the theorem for invariant complexes whose elements are all conjugate to one another. The condition on \(X\) can be written in the form \(X^n < \mathfrak{A}\), that is, the \(n\)\textsuperscript{th} power of the element \(X\) is to belong to the invariant complex \(\mathfrak{A}\).

If \(g\) is the number of elements of \(\mathfrak{H}\) that commute with \(A\), then \(\frac{h}{g}\) is the number of distinct elements \(A,\penalty300  B,\penalty300  C \cdots\) conjugate to \(A\). If \(B = R^{-1}AR\) and \(Y = R^{-1}XR\), then \(Y^n = B\) if \(X^n = A\). Each of the \(\frac{h}{g}\) equations \(X^n = A\) or \(B\) or \(C \cdots\) therefore \NFolio{F58}{989}has the same number of solutions, namely, by Theorem II, \(kd\) solutions, where \(d\) is the greatest common divisor of \(n\) and \(g\). Altogether they thus have \(l = \frac{kdh}{g}\) solutions. Since \(d = nr - gs\), \(l = kr\frac{h}{g}n - ksh\) is divisible by the greatest common divisor of \(n\) and \(h\).

Theorem IV can be derived from V in the same way as Theorem II from III. In this derivation we can assume that \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) are the elements of \(\mathfrak{H}\) conjugate to \(A\).

\Head{\SecMark{F58-s3}{§ 3}§ 3.}
I preface the proof with two lemmas:

VI. \emph{If the order of the element \(A\) of a group is divisible by every prime number that divides \(n\), then the number of elements of the group satisfying the equation \(X^n = A\) is a multiple of \(n\).}

Here \(A\) denotes an arbitrary element of \(\mathfrak{H}\), not an invariant one as in Theorem III. If \(k\) is the order of \(A\), then \(X^{nk} = A^k = E\). But if \(p\) is any prime number dividing \(nk\), then by hypothesis \(p\) also divides \(k\). Hence \(X^{\frac{nk}{p}} = A^{\frac{k}{p}}\) is distinct from \(E\). The order of \(X\) is therefore \(nk\). It follows incidentally that \(h\) is divisible by \(n\) (and even that \(g\) is divisible by \(nk\)). This property, which had to be assumed in the theorems above, follows here from the other conditions and the assumption that the equation \(X^n = A\) has at least one solution.

I divide the solutions of the equation \(X^n = A\) into classes, putting two solutions in the same class if each is a power of the other. If \(l \equiv 1 \pmod{k}\), then \((X^l)^n = A^l = A\). Conversely, for a power of \(X\), \(Y = X^l\), to satisfy the equation \(Y^n = A\), we must have \(l \equiv 1 \pmod{k}\). But then \(l\) is relatively prime to \(nk\), and hence we can choose \(m\) so that \(lm \equiv 1 \pmod{nk}\) and consequently \(X = Y^m\). The number of solutions of the congruence \(l \equiv 1 \pmod{k}\) that are distinct \(\pmod{nk}\) is equal to \(n\). Each class therefore consists of exactly \(n\) elements, and consequently the total number of solutions of the equation \(X^n = A\) is divisible by \(n\).

For completeness I also prove the other lemma:

VII. \emph{A commutative group whose order is divisible by the prime number \(p\) contains an element of order \(p\).}

Let \(h\) be the order of the commutative group \(\mathfrak{H}\), and let \(p\) be a prime number dividing \(h\). Assume the theorem has already been proved for groups whose order is \(< h\). Let \(A\) be an element of \(\mathfrak{H}\) distinct from \(E\), let \(k\) be its order, and let \(q\) be a prime number dividing \(k\). Then \NFolio{F58}{990}\(A^{\frac{k}{q}} = B\) is an element of order \(q\). If \(q = p\), the theorem is proved. Otherwise let \(\mathfrak{B}\) be the group formed by the powers of \(B\). Then the order \(\frac{h}{q}\) of the group \(\frac{\mathfrak{H}}{\mathfrak{B}}\) is divisible by \(p\) and is \(< h\). Hence it contains an element \(\mathfrak{B} C\) of order \(p\), that is, \(C^p\) belongs to \(\mathfrak{B}\) but \(C\) does not. Thus the order of \(C\) is either \(p\) or \(pq\). In the latter case \(C^q\) has order \(p\).

I gave another, equally simple proof of this lemma in my paper \emph{\Go{en-F33}{Neuer Beweis des \textsc{Sylow}schen Satzes}}, \textsc{Crelle}'s Journal, vol. 100.

\Head{\SecMark{F58-s4}{§ 4}§ 4.}
Since each of Theorems II–V implies the others, they are only different forms of one and the same theorem. Theorem V proves to be the most suitable form for the induction on which I will base the proof.

If \(r\) and \(s\) are relatively prime, then Theorem V holds for the exponent \(n = rs\) if it holds for the exponents \(r\) and \(s\). For let \(\mathfrak{A}\) be an invariant complex in \(\mathfrak{H}\). If the condition \(Y^r < \mathfrak{A}\) has no solution, neither does the condition \(X^n < \mathfrak{A}\), since any solution \(X\) of the latter gives a solution \(Y = X^s\) of the former. But if the condition \(Y^r < \mathfrak{A}\) has solutions, they form an invariant complex \(\mathfrak{B}\), and the number \(l\) of solutions of the condition \(X^n < \mathfrak{A}\) is equal to the number of solutions of the condition \(X^s < \mathfrak{B}\). By hypothesis, however, this number is divisible by \(s\). In the same way we show that \(l\) is divisible by \(r\). Thus if \(r\) and \(s\) are relatively prime, \(l\) is also divisible by \(n = rs\). It is therefore enough to prove Theorem V when \(n = p^\nu\) is a power of a prime number \(p\) that divides \(h\).

I further assume that the theorem has already been proved for every (proper) subgroup \(\mathfrak{G}\) of \(\mathfrak{H}\). Theorem IV then also holds for the group \(\mathfrak{G}\). I now divide the elements of \(\mathfrak{H}\) into classes of conjugate elements \(\mathfrak{H} = \mathfrak{A} + \mathfrak{B} + \mathfrak{C} + \cdots\). If \(A\) is not an invariant element of \(\mathfrak{H}\), then the elements conjugate to \(A\) form a complex \(\mathfrak{A} = A + B + C + \cdots\) of order \(\frac{h}{g} > 1\), and the elements of \(\mathfrak{H}\) commuting with \(A\) form a group \(\mathfrak{G}\) of order \(g < h\). The equation \(X^n = A\) has the same solutions in \(\mathfrak{H}\) as in \(\mathfrak{G}\). By our induction hypothesis this number is divisible by the greatest common divisor of \(n\) and \(g\). But it follows, as in \Go{en-F58-s2}{§ 2}, that the number of solutions of the condition \(X^n < \mathfrak{A}\) is a multiple of \(n\).

\NFolio{F58}{991}Thus for the group \(\mathfrak{H}\) only Theorem III remains to be proved. If \(n = p^\nu\) and the order of the invariant element \(A\) is divisible by \(p\), the assertion follows from Theorem VI.

The invariant elements of \(\mathfrak{H}\) whose orders are not divisible by \(p\) form a group \(\mathfrak{F}\), whose order \(f\) is not divisible by \(p\) by Theorem VII. The number of solutions of the condition \(X^n < \mathfrak{H}\) is equal to \(h\), and thus divisible by \(n\). If \(\mathfrak{B}\) is any one of the complexes above that is not contained in \(\mathfrak{F}\), the number of solutions of the condition \(X^n < \mathfrak{B}\) is also divisible by \(n\). Consequently so is the number of solutions of the condition \(X^n < \mathfrak{F}\).

Since \(n = p^\nu\) is relatively prime to \(f\), we can choose \(m\) so that \(mn \equiv 1 \pmod{f}\). If \(A\) is then an element of \(\mathfrak{F}\), we have \(A^f = E\), and consequently if \(A^m = B\), then \(B^n = A\). Thus, if \(X^n = A\) and \(X = BY\), then, since \(B\) is an invariant element of \(\mathfrak{H}\) and so commutes with \(X\) and \(Y\), we have \(Y^n = E\), and conversely \(Y^n = E\) gives the equation \(X^n = A\). The number \(l\) of its solutions is thus the same for each of the \(f\) elements \(A\) of \(\mathfrak{F}\). Consequently \(fl\) elements of \(\mathfrak{H}\) satisfy the condition \(X^n < \mathfrak{F}\). As shown above, this number is divisible by \(n = p^\nu\), while \(f\) is not divisible by \(p\). Consequently \(l\) is a multiple of \(n\). This also gives a new proof of Theorem I, which I did not use in the derivation.

\UnitStart{F59}{1}{1904. Characters of Multiply Transitive Groups}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1904, pp.~558–571}
\NFolio{F59}{558}\ChapTitle{On the Characters of Multiply Transitive Groups}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
A doubly transitive group of permutations has the character \(\chi(R) = \alpha - 1\), where \(\alpha\) is the number of symbols that the substitution \(R\) leaves unchanged. This well-known theorem is the first member of a series of theorems that I develop in what follows: A quadruply transitive group has, besides this one, the two characters \(\frac{1}{2}\alpha(\alpha-3)+\beta\) and \(\frac{1}{2}(\alpha-1)(\alpha-2)-\beta\), where \(\beta\) is the number of binary cycles in the substitution \(R\). When the transitivity is higher still, the group has yet other characters in common with the symmetric group of the same degree (\Go{en-F59-s3}{§ 3}). I derive these results from a theorem on substitution groups found by Mr. \textsc{Netto} (\Go{en-F59-s1}{§ 1}).

I take this occasion to give (\Go{en-F59-s4}{§ 4}) a new way of expressing the characters of the symmetric group that seems particularly well suited to calculating them. Using the results, I calculate in conclusion the characters of the two quintuply transitive groups of degrees 12 and 24 discovered by \textsc{Mathieu}.

\Head{\SecMark{F59-s1}{§ 1}§ 1.}
By generalizing theorems established by \textsc{Cauchy} and me, Mr. \textsc{Netto} arrived at the following results in § 1 and § 2 of his paper \emph{Untersuchungen aus der Theorie der Substitutionen-Gruppen} \textup{[Investigations from the Theory of Substitution Groups]}, \textsc{Crelle's} Journal, vol. 103:

I. \emph{If we multiply the number of cycles of degree \(s\) occurring among all the substitutions of a group of order \(h\) by the number \(s\), we get a multiple of \(h\), and if the group is \(s\)-fold transitive, we get the number \(h\) itself.}

II. \emph{If we multiply the number of combinations of \(\varkappa\) cycles of degree \(1\), \(\lambda\) cycles of degree \(2\), \(\mu\) cycles of degree \(3\), and so on, occurring among all the substitutions of a group of order \(h\) by the number} \NFolio{F59}{559}\emph{\(s = 1^{\varkappa}\varkappa!\; 2^{\lambda}\lambda!\; 3^{\mu}\mu!\; \cdots\), we get a multiple of \(h\), and if the group is \(r = (\varkappa + 2\lambda + 3\mu + \cdots)\)-fold transitive, we get the number \(h\) itself.}

Since this theorem is the basis of the investigation that follows, I will give its proof here as well.

Write down \(\varkappa + \lambda + \mu + \cdots\) empty pairs of parentheses, with \(\varkappa\) of them containing one place, \(\lambda\) two places, \(\mu\) three places, and so on. Take \(\varkappa + 2\lambda + 3\mu + \cdots = r\) distinct symbols and put them in the empty places in every possible arrangement. This gives all substitutions of these symbols that consist of \(\varkappa\) cycles of degree \(1\), \(\lambda\) cycles of degree \(2\), \(\mu\) cycles of degree \(3\), and so on, and gives each of these substitutions \(s = 1^{\varkappa}\varkappa!\; 2^{\lambda}\lambda!\; 3^{\mu}\mu!\; \cdots\) times.

Now suppose we are given a group \(\mathfrak{H}\) of degree \(n\) and order \(h\). Choose \(r(\leq n)\) distinct symbols \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\) from the \(n\) symbols. Let the \(h\) substitutions of the group \(\mathfrak{H}\) take them to \(\alpha',\penalty300  \beta',\penalty300  \gamma',\penalty300  \cdots \vartheta'\), to \(\alpha'',\penalty300  \beta'',\penalty300  \gamma'',\penalty300  \cdots \vartheta''\), and so on. I call the \(p\) distinct systems of symbols obtained in this way \emph{conjugate} systems (relative to \(\mathfrak{H}\)). If the group contains \(q\) substitutions that leave each of the \(r\) symbols \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\) unchanged, then \(pq = h\) (\textsc{Cam. Jordan}, \emph{Traité des substitutions} \textup{[Treatise on Substitutions]}, no. 44).

Let \(R\) be a substitution of \(\mathfrak{H}\) containing \(\varkappa\) cycles of degree \(1\), \(\lambda\) cycles of degree \(2\), \(\mu\) cycles of degree \(3\), and so on. Arrange the cycles of \(R\), say, so that the \(\varkappa\) cycles of degree \(1\) come first, then the \(\lambda\) cycles of degree \(2\), and so on, and only then do the remaining cycles follow, in arbitrary order. It may happen that \(R\) contains more than \(\varkappa,\penalty300  \lambda,\penalty300  \mu \cdots\) cycles of degrees \(1,\penalty300  2,\penalty300  3 \cdots\). In that case \(R\) can be written in the specified way in several forms. Let \(v\) be the number of such substitutions \(R\), each counted as many times as just indicated. Then \(v\) is the number of combinations of \(\varkappa\) cycles of degree \(1\), \(\lambda\) cycles of degree \(2\), and so on, occurring among all the substitutions of \(\mathfrak{H}\).

In each of these \(v\) substitutions we can still interchange the first \(\varkappa\) cycles among themselves, interchange the next \(\lambda\) among themselves, and write each of these \(\lambda\) cycles in 2 ways, \((\alpha, \beta)\) or \((\beta, \alpha)\), and so on. Thus we can write each of these \(v\) substitutions in \(s = 1^{\varkappa}\varkappa!\; 2^{\lambda}\lambda!\; 3^{\mu}\mu!\; \cdots\) ways. This gives \(vs\) substitutions, all distinct at least in form.

In one of these \(vs\) substitutions, say \(A\), let the \(r\) symbols \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\) occupy the first \(r\) places inside the parentheses, in that order. Let \(E,\penalty300  B_1,\penalty300  B_2,\penalty300  \cdots B_{q-1}\) be the \(q\) substitutions of \(\mathfrak{H}\) that leave each of the \(r\) symbols \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\) unchanged. Then in the \(q\) distinct substitutions \(A,\penalty300  AB_1,\penalty300  AB_2 \cdots AB_{q-1}\), and in no others, the \(r\) symbols \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\) occupy the same places, \NFolio{F59}{560}at least in one of the various forms in which each of these substitutions occurs among the \(vs\) listed. If \(\alpha',\penalty300  \beta',\penalty300  \gamma',\penalty300  \cdots \vartheta'\) is one of the \(p\) systems conjugate to \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\), then we also find exactly \(q\) substitutions among them in which \(\alpha',\penalty300  \beta',\penalty300  \gamma',\penalty300  \cdots \vartheta'\) occupy the first \(r\) places in that order. Among the \(vs\) substitutions under consideration there are thus \(pq = h\) in which the first \(r\) places in the parentheses are occupied by the symbols \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\), or \(\alpha',\penalty300  \beta',\penalty300  \gamma',\penalty300  \cdots \vartheta'\), or \(\alpha'',\penalty300  \beta'',\penalty300  \gamma'',\penalty300  \cdots \vartheta'',\penalty300  \cdots\), in that order. These \(h\) substitutions are all completely determined by any one of them. If the system of \(vs\) substitutions listed contains a further substitution \(A_1\), it again gives rise to \(h\) substitutions, distinct at least in form both from one another and from the first \(h\). Thus \(vs = mh\) is a multiple of \(h\). If the group \(\mathfrak{H}\) is \(r\)-fold transitive, then \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\) is conjugate to every system of \(r\) distinct symbols. Hence \(m = 1\).

\Head{\SecMark{F59-s2}{§ 2}§ 2.}
Let \(R\) be a substitution of \(\mathfrak{H}\) that contains exactly \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\) cycles of degrees \(1,\penalty300  2,\penalty300  3,\penalty300  \cdots\). Then \(R\) occurs \(\binom{\alpha}{\varkappa}\binom{\beta}{\lambda}\binom{\gamma}{\mu}\cdots\) times among the \(v\) substitutions listed above. This remains true even if we do not have \(\alpha \geq \varkappa,\penalty300  \beta \geq \lambda,\penalty300  \gamma \geq \mu,\penalty300  \cdots\), since that number is then zero. Consequently
\[v = \sum\limits_{R} \binom{\alpha}{\varkappa}\binom{\beta}{\lambda}\binom{\gamma}{\mu} \cdots = \frac{mh}{1^{\varkappa}\varkappa!\; 2^{\lambda}\lambda!\; 3^{\mu}\mu! \cdots},\]
where the sum is taken over the \(h\) substitutions \(R\) of \(\mathfrak{H}\). If \(\mathfrak{H}\) is \(r\)-fold transitive, then \(m = 1\). Now let \(s_1,\penalty300  s_2,\penalty300  s_3,\penalty300  \cdots\) be variables to which we assign the dimensions (weights) \(1,\penalty300  2,\penalty300  3,\penalty300  \cdots\), so that the product \(s_1^{\varkappa} s_2^{\lambda} s_3^{\mu} \cdots\) is assigned the dimension \(\varkappa + 2\lambda + 3\mu + \cdots\). If \(\mathfrak{H}\) is \(r\)-fold transitive, the coefficients of the terms of dimension \(\leq r\) in the difference
\[\sum\limits_{\varkappa, \lambda, \mu, \cdots} \left( \sum\limits_{R} \binom{\alpha}{\varkappa}\binom{\beta}{\lambda}\binom{\gamma}{\mu} \cdots s_1^{\varkappa} s_2^{\lambda} s_3^{\mu} \cdots \right) - h\, e^{s_1 + \frac{1}{2}s_2 + \frac{1}{3}s_3 + \cdots}\]
vanish. For \(\varkappa,\penalty300  \lambda,\penalty300  \mu,\penalty300  \cdots\) we may take all the values \(0,\penalty300  1,\penalty300  2,\penalty300  \cdots\). After interchanging the order of the two summations, we can carry out one of them. The expansion of the difference
\[\frac{1}{h} (\sum\limits_{R} (1+s_1)^{\alpha} (1+s_2)^{\beta} (1+s_3)^{\gamma} \cdots) - e^{s_1 + \frac{1}{2}s_2 + \frac{1}{3}s_3 + \cdots}\tag{1.}\]
therefore begins with terms of dimension \(> r\).

Now let \(x_1,\penalty300  x_2,\penalty300  \cdots x_{n-1},\penalty300  y_1,\penalty300  y_2,\penalty300  \cdots y_{n-1}\) be variables, all of dimension \(1\). If we set
\[1 + s_{\varkappa} = (1 + x_1^{\varkappa} + \cdots + x_{n-1}^{\varkappa})(1 + y_1^{\varkappa} + \cdots + y_{n-1}^{\varkappa}),\]
\NFolio{F59}{561}the expansion of \(s_{\varkappa}\) begins with terms of dimension \(\varkappa\). Hence the expansion of the difference
\[\begin{aligned} &\frac{1}{h} \sum\limits_{R} (1 + x_1 + \cdots + x_{n-1})^{\alpha} (1 + x_1^2 + \cdots + x_{n-1}^2)^{\beta} \cdots (1 + y_1 + \cdots + y_{n-1})^{\alpha} \\ &\qquad\qquad\qquad\qquad\qquad\qquad (1 + y_1^2 + \cdots + y_{n-1}^2)^{\beta} \cdots \\ &\quad - e^{s_1 + \frac{1}{2}s_2 + \frac{1}{3}s_3 + \cdots}\end{aligned}\]
begins with terms of dimension \(> r\).

In my paper \emph{\Go{en-F97}{Über die Charaktere der symmetrischen Gruppe}}, Sitzungsberichte 1900, cited below as S., I showed in \Go{en-F97-s3}{§ 3} that
\[\begin{aligned} &(x_1 + x_2 + \cdots + x_n)^{\alpha} (x_1^2 + x_2^2 + \cdots + x_n^2)^{\beta} \cdots \Delta(x_1, x_2, \cdots x_n) \\ &\qquad\qquad = \sum\limits_{(\varkappa)} [\varkappa_1, \varkappa_2, \cdots \varkappa_n] \chi^{(\varkappa)}(R) x_1^{\varkappa_1} x_2^{\varkappa_2} \cdots x_n^{\varkappa_n}.\end{aligned} \tag{2.}\]
Here \(\chi^{(\varkappa)}(R) = \chi^{(\varkappa)}_{\alpha, \beta, \gamma, \cdots}\) is a character of the symmetric group, or more precisely the value of such a character for a substitution \(R\) consisting of \(\alpha,\penalty300  \beta,\penalty300  \gamma \cdots\) cycles of degrees \(1,\penalty300  2,\penalty300  3 \cdots\). If \(\varkappa_n\) is the largest of the \(n\) numbers \(\varkappa_1, \varkappa_2 \cdots \varkappa_n\) of the system \((\varkappa)\), I will call (S. \Go{en-F97-s4}{§ 4}, \Go{en-q-F97-4-2}{(2.)})
\[\varkappa_1 + \cdots + \varkappa_{n-1} - \frac{1}{2}(n-1)(n-2) = 2n - 1 - \varkappa_n = n'\tag{3.}\]
the \emph{dimension} of the character \(\chi\). Thus there is only one character of dimension \(0\), the principal character \(\chi = 1\); only one character of dimension \(1\), \(\chi\begin{bmatrix} 0 \\ 0 \end{bmatrix} = \alpha - 1\); two characters of dimension \(2\),\FA{q-F59-2-4}
\[\chi\begin{bmatrix} 0 \\ 1 \end{bmatrix} = \frac{1}{2}\alpha(\alpha-3) + \beta, \qquad \chi\begin{bmatrix} 1 \\ 0 \end{bmatrix} = \frac{1}{2}(\alpha-1)(\alpha-2) - \beta; \tag{4.}\]
three characters of dimension \(3\),\FA{q-F59-2-5}
\[\begin{array}{llr} \chi\begin{bmatrix} 0 \\ 2 \end{bmatrix} & = \frac{1}{6}\alpha(\alpha-1)(\alpha-5) & + (\alpha-1)\beta + \gamma, \\ \chi\begin{bmatrix} 2 \\ 0 \end{bmatrix} & = \frac{1}{6}(\alpha-1)(\alpha-2)(\alpha-3) & - (\alpha-1)\beta + \gamma, \\ \chi\begin{bmatrix} 1 \\ 1 \end{bmatrix} & = \frac{1}{3}\alpha(\alpha-2)(\alpha-4) & - \gamma; \end{array} \tag{5.}\]
five characters of dimension \(4\),\FA{q-F59-2-6}
\[\begin{array}{lllllr} \chi\begin{bmatrix} 0 \\ 3 \end{bmatrix} & = \frac{1}{24}\alpha(\alpha-1)(\alpha-2)(\alpha-7) & + \frac{1}{2}(\alpha-1)(\alpha-2)\beta & + \frac{1}{2}\beta(\beta-3) & + (\alpha-1)\gamma & + \delta, \\ \chi\begin{bmatrix} 3 \\ 0 \end{bmatrix} & = \frac{1}{24}(\alpha-1)(\alpha-2)(\alpha-3)(\alpha-4) & - \frac{1}{2}(\alpha-1)(\alpha-2)\beta & + \frac{1}{2}\beta(\beta-1) & + (\alpha-1)\gamma & - \delta, \\ \chi\begin{bmatrix} 1 \\ 2 \end{bmatrix} & = \frac{1}{8}\alpha(\alpha-1)(\alpha-3)(\alpha-6) & + \frac{1}{2}(\alpha-1)(\alpha-2)\beta & - \frac{1}{2}\beta(\beta-1) & & - \delta, \\ \chi\begin{bmatrix} 2 \\ 1 \end{bmatrix} & = \frac{1}{8}\alpha(\alpha-2)(\alpha-3)(\alpha-5) & - \frac{1}{2}\alpha(\alpha-3)\beta & - \frac{1}{2}\beta(\beta-1) & & + \delta, \\ \chi\begin{bmatrix} 01 \\ 01 \end{bmatrix} & = \frac{1}{12}\alpha(\alpha-1)(\alpha-4)(\alpha-5) & & + \beta(\beta-2) & - (\alpha-1)\gamma, &;\end{array} \tag{6.}\]
\NFolio{F59}{562}seven characters of dimension 5; and in general as many characters of dimension \(n'\) as there are ways to express \(n'\) as a sum of positive (\(>0\)) summands, or to express \(\frac{1}{2}n'(n'+1)\) as a sum of \(n'\) distinct nonnegative (\(\geq 0\)) summands.

Each of the functions of the variables \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta,\penalty300  \cdots\) given here is a character \(\chi\) for all values of \(n\) above a certain bound. For smaller values, however, it may be equal to \(-\chi\) or even identically equal to \(0\) (cf. S. \Go{en-F97-s4}{§ 4}). This can be seen from whether the first term is positive, negative, or zero for \(\alpha = n\). Finally, for a given \(n\), one of these expressions, formally of higher dimension, may have the same values as one of lower dimension. For example, \(\chi\left[\begin{array}{cc} 0 & 1 \\ 0 & 1 \end{array}\right] = \chi\left[\begin{array}{c} 1 \\ 0 \end{array}\right]\) for \(n = 3\). For a given \(n\) we must therefore choose, for each character, the expression as a function of \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\) in which its dimension is as small as possible. Then the number of characters of degree \(n\) and dimension \(n'\) is equal to the number of partitions of \(\frac{1}{2}n'(n'+1)\) into \(n'\) distinct summands, each of which is \(< n\). Only the character \((-1)^{\beta+\delta+\cdots}\) associated with the principal character has the highest dimension, \(n-1\).

To each such partition\FA{q-F59-2-7}
\[\frac{1}{2}n'(n'+1) = \lambda_1 + \lambda_2 + \cdots + \lambda_{n'} \qquad (0 \leq \lambda_1 < \lambda_2 < \cdots < \lambda_{n'} < n)\tag{7.}\]
corresponds a character of dimension \(n'\) that for \(\beta = \gamma = \cdots = 0\) has the value
\[(\alpha-\lambda_1)(\alpha-\lambda_2)\cdots(\alpha-\lambda_{n'})\frac{\Delta(\lambda_1, \lambda_2, \cdots \lambda_{n'})}{\lambda_1!\,\lambda_2!\cdots\lambda_{n'}!}.\tag{8.}\]
We can specify it by the \(n'\) numbers \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_{n'}\) satisfying conditions \Go{en-q-F59-2-7}{(7.)}, or more simply as follows:

Let \(n'-1-\alpha_1, \cdots n'-1-\alpha_{\varrho}\) be those of the numbers \(0,\penalty300  1,\penalty300  \cdots n'-1\) that do not occur among \(\lambda_1, \cdots \lambda_{n'}\), and let \(n'+\beta_1, \cdots n'+\beta_{\varrho}\) be those of the numbers \(\lambda_1, \cdots \lambda_{n'}\) that are \(\geq n'\). Then this character is denoted above by \(\chi\left[\begin{array}{c} \alpha_1 \cdots \alpha_{\varrho} \\ \beta_1 \cdots \beta_{\varrho} \end{array}\right]\).

\Head{\SecMark{F59-s3}{§ 3}§ 3.}
When \(x_n = 1\), the expansion of the function \(\Delta(x_1,\penalty300  x_2,\penalty300  \cdots x_{n-1},\penalty300  x_n)\) begins with terms of dimension \(\frac{1}{2}(n-1)(n-2)\). Let
\[V = \Delta(x_1, \cdots x_{n-1}, 1)\,\Delta(y_1, \cdots y_{n-1}, 1)\,e^{s_1+\frac{1}{2}s_2+\frac{1}{3}s_3+\cdots}\]
and
\[\begin{aligned} U = \frac{1}{h}\sum\limits_{(\varkappa)(\lambda)}\sum\limits_{R}\,&[\varkappa_1, \varkappa_2, \cdots \varkappa_n]\,[\lambda_1, \lambda_2, \cdots \lambda_n]\,\chi^{(\varkappa)}(R)\,\chi^{(\lambda)}(R) \\ &x_1^{\varkappa_1}x_2^{\varkappa_2}\cdots x_{n-1}^{\varkappa_{n-1}}\,y_1^{\lambda_1}y_2^{\lambda_2}\cdots y_{n-1}^{\lambda_{n-1}}, \end{aligned}\]
\NFolio{F59}{563}where \(R\) runs through the \(h\) substitutions of \(\mathfrak{H}\) and
\[\varkappa_1 + \cdots + \varkappa_{n-1} + \varkappa_n = \lambda_1 + \cdots + \lambda_{n-1} + \lambda_n = \frac{1}{2}n(n+1).\]
Then the expansion of the difference \(U-V\) begins with terms of dimension \(> r+(n-1)(n-2)\). The same holds for any other \(r\)-fold transitive group \(\mathfrak{H}'\) of degree \(n\). For this group the expression \(V\) remains the same, while \(U\) becomes a sum \(U'\) in which \(R\) runs through the \(h'\) substitutions of \(\mathfrak{H}'\). Consequently the expansion of
\[(U-V)-(U'-V) = U-U'\]
also begins with terms of dimension \(> r+(n-1)(n-2)\). The sum\FA{q-F59-3-1}
\[\frac{1}{h}\sum\limits_{R}\chi^{(\varkappa)}(R)\,\chi^{(\lambda)}(R^{-1})\tag{1.}\]
therefore has the same value for \(\mathfrak{H}\) and \(\mathfrak{H}'\) provided
\[\varkappa_1 + \cdots + \varkappa_{n-1} + \lambda_1 + \cdots + \lambda_{n-1} \leq r+(n-1)(n-2).\]
This condition has its widest scope when we take \(\varkappa_n\) (\(\lambda_n\)) to be the largest of the numbers \(\varkappa_1, \cdots \varkappa_n\) (\(\lambda_1, \cdots \lambda_n\)). It then says that the sum of the dimensions of the two characters \(\chi^{(\varkappa)}\) and \(\chi^{(\lambda)}\) is \(\leq r\). Now let
\[\varkappa_1 < \varkappa_2 < \cdots < \varkappa_n \quad , \quad \lambda_1 < \lambda_2 < \cdots < \lambda_n. \tag{2.}\]

If we then choose the symmetric group \(\mathfrak{S}\) of degree \(n\) for \(\mathfrak{H}'\), the sum \Go{en-q-F59-3-1}{(1.)} vanishes unless \(\varkappa_1 = \lambda_1, \cdots \varkappa_n = \lambda_n\), in short, \((\varkappa) = (\lambda)\); in that case its value is \(1\). Thus under the condition above the same holds for every \(r\)-fold transitive group \(\mathfrak{H}\).

Now \(\mathfrak{H}\) is a subgroup of \(\mathfrak{S}\). Consequently every character \(\chi^{(\varkappa)}(R)\) of \(\mathfrak{S}\) is a linear combination of the characters of \(\mathfrak{H}\) with positive integer coefficients. From the formula
\[\sum\limits_{R}\chi^{(\varkappa)}(R)\,\chi^{(\varkappa)}(R^{-1}) = h \qquad (2\varkappa \leq r),\]
where \(R\) runs through the substitutions of \(\mathfrak{H}\) (not of \(\mathfrak{S}\)), and from the bilinear relations between the characters of \(\mathfrak{H}\), we therefore get the theorem:

I. \emph{Every character of the symmetric group whose dimension is \(\leq \frac{1}{2}r\) is also a character of every \(r\)-fold transitive group.}

And in particular:

\emph{II. Every doubly transitive group has the character \(\alpha-1\), and every transitive group that has this character is doubly transitive.}

\emph{III. Every quadruply transitive group has the characters}
\[\alpha-1 \quad , \quad \frac{1}{2}\alpha(\alpha-3)+\beta \quad , \quad \frac{1}{2}(\alpha-1)(\alpha-2)-\beta,\]
\emph{and every transitive group that has all these characters is quadruply transitive.}

\NFolio{F59}{564}Furthermore, if \((\varkappa)\) is distinct from \((\lambda)\), then
\[\sum\limits_{R}\chi^{(\varkappa)}(R)\,\chi^{(\lambda)}(R^{-1}) = 0,\]
provided the sum of the dimensions of \(\chi^{(\varkappa)}\) and \(\chi^{(\lambda)}\) is \(\leq r\). Thus if the dimension of \(\chi^{(\lambda)} > \frac{1}{2}r\), and hence that of \(\chi^{(\varkappa)} < \frac{1}{2}r\), then \(\chi^{(\varkappa)}\) is a character of \(\mathfrak{H}\), but \(\chi^{(\lambda)}\) is a linear combination of characters of \(\mathfrak{H}\) among which the character \(\chi^{(\varkappa)}\) does not occur.

\Head{\SecMark{F59-s4}{§ 4}§ 4.}
If, as in S. \Go{en-F97-s3}{§ 3}, we define the character \(\chi^{(\lambda)}\) by \(m\) distinct numbers \(\lambda_1, \ldots \lambda_m\), the largest of which is \(\lambda_m\), then its dimension is
\[\lambda_1 + \cdots + \lambda_{m-1} - \frac{1}{2}(m-1)(m-2) = n+m-1-\lambda_m = n'. \tag{1.}\]

Then\FA{q-F59-4-2}
\[\begin{aligned} (x_1 + \cdots + x_m)^{\alpha}\,(x_1^2 + \cdots + x_m^2)^{\beta}\,&(x_1^3 + \cdots + x_m^3)^{\gamma}\cdots\Delta(x_1, \cdots x_m) \\ &= \sum\limits_{(\lambda)}\chi^{(\lambda)}_{\alpha,\beta,\gamma}\cdots[\lambda_1, \lambda_2, \cdots \lambda_m]\,x_1^{\lambda_1}x_2^{\lambda_2}\cdots x_m^{\lambda_m}. \end{aligned} \tag{2.}\]

For a given character
\[\chi\left(\begin{array}{c} a_1, \cdots a_r \\ b_1, \cdots b_r \end{array}\right)\tag{3.}\]
to occur in this expansion, it is enough to choose \(m \geq a_r+1\). Now by S. \Go{en-F97-s4}{§ 4} \Go{en-q-F97-4-7}{(7.)},
\[a_1 + \cdots + a_r + b_1 + \cdots + b_r = n-r,\]
so that \(a_r+b_r \leq n-1\) and \(n' = n-1-b_r \geq a_r\). We can therefore set \(m = n'+1\); then \(\lambda_m = n\), and the character \(\chi^{(\lambda)}\) of dimension \(n'\) is specified by the \(n'+1\) distinct numbers\FA{q-F59-4-4}
\[(\chi^{(\lambda)}) \qquad (\lambda) : \lambda_1, \lambda_2, \cdots \lambda_{n'}, n\tag{4.}\]
satisfying condition \Go{en-q-F59-2-7}{(7.)}, \Go{en-F59-s2}{§ 2}.

I will now show how to express \(\chi^{(\lambda)}\) in terms of the \emph{corresponding} character
\[(\psi^{(\lambda)}) \qquad (\lambda) : \lambda_1, \lambda_2, \cdots \lambda_{n'}\tag{5.}\]
of the symmetric group of degree \(n'\). I use the following well-known formula: If
\[(x-x_1)(x-x_2)\cdots(x-x_n) = x^n + t_1x^{n-1} + \cdots + t_n \quad , \quad x_1^{\varkappa} + x_2^{\varkappa} + \cdots + x_n^{\varkappa} = s_{\varkappa},\]
then\FA{q-F59-4-6}
\[t_{\nu} = \sum\limits_{\alpha,\beta,\gamma\cdots}\frac{(-1)^{\alpha+\beta+\gamma+\cdots}s_1^{\alpha}s_2^{\beta}s_3^{\gamma}\cdots}{1^{\alpha}\alpha!\,2^{\beta}\beta!\,3^{\gamma}\gamma!\cdots}, \tag{6.}\]
where the sum extends over all nonnegative numbers \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\) satisfying the condition
\[\alpha+2\beta+3\gamma+\cdots = \nu.\]

\NFolio{F59}{565}In formula \Go{en-q-F59-4-2}{(2.)} let \(m = n'+1\), \(x_m = x\), and
\[(x-x_1)\cdots(x-x_{n'}) = x^{n'} + t_1x^{n'-1} + \cdots + t_{n'}, \quad x_1^{\varkappa} + \cdots + x_{n'}^{\varkappa} = s_{\varkappa}.\]

After we take out the factor \(\Delta(x_1, \cdots x_{n'})\), the left-hand side is then
\[(x+s_1)^{\alpha}\,(x^2+s_2)^{\beta}\,(x^3+s_3)^{\gamma}\cdots(x^{n'} + t_1x^{n'-1} + \cdots + t_{n'}),\]
with \(t_{\nu}\) to be expressed in terms of \(s_1,\penalty300  s_2,\penalty300  \cdots s_{n'}\) by formula \Go{en-q-F59-4-6}{(6.)}. The factor multiplying \(x^n\) then consists of terms of the form \(s_1^{\alpha'}s_2^{\beta'}s_3^{\gamma'}\ldots\), with\FA{q-F59-4-7}
\[\alpha'+2\beta'+3\gamma'+\cdots = n'.\tag{7.}\]
To calculate the coefficient of such a term, we must multiply the numerical coefficient
\[\binom{\alpha}{\varkappa}\binom{\beta}{\lambda}\binom{\gamma}{\mu}\cdots\]
of \(s_1^{\varkappa}s_2^{\lambda}s_3^{\mu}\cdots\) in \((x+s_1)^{\alpha}\,(x^2+s_2)^{\beta}\,(x^3+s_3)^{\gamma}\cdots\) by the numerical coefficient of \(s_1^{\alpha'-\varkappa}s_2^{\beta'-\lambda}s_3^{\gamma'-\mu}\cdots\) in \(x^{n'} + t_1x^{n'-1} + \cdots + t_{n'}\). By \Go{en-q-F59-4-6}{(6.)} this is
\[\frac{(-1)^{\alpha'-\varkappa+\beta'-\lambda+\gamma'-\mu+\cdots}}{1^{\alpha'-\varkappa}(\alpha'-\varkappa)!\,2^{\beta'-\lambda}(\beta'-\lambda)!\,3^{\gamma'-\mu}(\gamma'-\mu)!\cdots}.\]

For brevity set
\[\vartheta_{\varrho}(\xi, \eta) = \sum(-1)^{\varkappa}\varkappa!\,\varrho^{\varkappa}\binom{\xi}{\varkappa}\binom{\eta}{\varkappa}, \tag{8.}\]
where \(\varkappa\) runs from \(0\) to the smaller of the two numbers \(\xi, \eta\). If either is zero, set \(\vartheta_{\varrho} = 1\). Then the coefficient of \(x^ns_1^{\alpha'}s_2^{\beta'}s_3^{\gamma'}\cdots\) is equal to
\[\frac{(-1)^{\alpha'+\beta'+\gamma'+\cdots}}{1^{\alpha'}\alpha'!\,2^{\beta'}\beta'!\,3^{\gamma'}\gamma'!\cdots}\vartheta_1(\alpha, \alpha')\,\vartheta_2(\beta, \beta')\,\vartheta_3(\gamma, \gamma')\cdots.\]
Now if we put back the factor \(\Delta(x_1, \cdots x_{n'})\), we have
\[s_1^{\alpha'}s_2^{\beta'}s_3^{\gamma'}\cdots\Delta(x_1, \cdots x_{n'}) = \sum\psi^{(\lambda)}_{\alpha',\beta',\gamma',\cdots}[\lambda_1, \lambda_2, \cdots \lambda_{n'}]\,x_1^{\lambda_1}x_2^{\lambda_2}\cdots x_{n'}^{\lambda_{n'}}.\]
Thus, by comparing the coefficients of \(x_1^{\lambda_1}\cdots x_{n'}^{\lambda_{n'}}x^n\) in formula \Go{en-q-F59-4-2}{(2.)}, we get\FA{q-F59-4-9}
\[\chi_{\alpha,\beta,\gamma\cdots} = \sum\limits_{\alpha',\beta',\gamma'\cdots}\frac{\vartheta_1(\alpha, \alpha')\,\vartheta_2(\beta, \beta')\,\vartheta_3(\gamma, \gamma')\cdots}{1^{\alpha'}\alpha'!\,2^{\beta'}\beta'!\,3^{\gamma'}\gamma'!\cdots}(-1)^{\alpha'+\beta'+\gamma'+\cdots}\psi_{\alpha',\beta',\gamma',\cdots}, \tag{9.}\]
where \(\psi = \psi^{(\lambda)}\) is any character of degree \(n'\), and \(\chi = \chi^{(\lambda)}\) is the corresponding character of degree \(n\) and dimension \(n'\). The sum is taken over all solutions of equation \Go{en-q-F59-4-7}{(7.)}. Formulas \Go{en-q-F59-2-4}{(4.)}, \Go{en-q-F59-2-5}{(5.)}, \Go{en-q-F59-2-6}{(6.)}, \Go{en-F59-s2}{§ 2}, follow from this general relation in the simplest way.

\NFolio{F59}{566}Using the characteristic introduced in S. \Go{en-F97-s4}{§ 4}, we find that to the character
\[\psi = \psi \begin{pmatrix} \alpha_1 \cdots \alpha_\varrho \\ \beta_1 \cdots \beta_\varrho\end{pmatrix}\]
there corresponds, in the notation of \Go{en-F59-s2}{§ 2}, the character
\[\chi = \chi \begin{bmatrix} \alpha_1 \cdots \alpha_\varrho \\ \beta_1 \cdots \beta_\varrho \end{bmatrix} = \chi \begin{pmatrix} a_1 \cdots a_r \\ b_1 \cdots b_r \end{pmatrix},\]
and by \Go{en-q-F59-4-4}{(4.)},
\[\begin{pmatrix} a_1 \cdots a_r \\ b_1 \cdots b_r \end{pmatrix} = \left( \begin{array}{rrrr} 0, & \alpha_1 + 1, & \cdots \; \alpha_{\varrho-1} + 1, & \alpha_\varrho + 1 \\ \beta_1 - 1, & \beta_2 - 1, & \cdots \; \beta_\varrho - 1, & n - n' - 1 \end{array} \right), \tag{10.}\]
where, however, if \(\beta_1 = 0\), the \(0\) above and the \(-1\) below are to be deleted.

By solving equations \Go{en-q-F59-4-9}{(9.)} we get the sum over all pairs of corresponding characters:\FA{q-F59-4-11}
\[(-1)^{\alpha' + \beta' + \gamma' + \cdots} \sum\limits_{(\lambda)} \chi^{(\lambda)}_{\alpha, \beta, \gamma, \cdots} \psi^{(\lambda)}_{\alpha', \beta', \gamma', \cdots} = \vartheta_1(\alpha, \alpha') \vartheta_2(\beta, \beta') \vartheta_3(\gamma, \gamma') \cdots. \tag{11.}\]

By S. \Go{en-F97-s3}{§ 3}, \Go{en-q-F97-3-6}{(6.)}, for \(\alpha = n,\penalty300  \beta = 0,\penalty300  \gamma = 0,\penalty300  \cdots\) we have
\[\chi_{\alpha, 0, 0, \cdots} = \frac{\Delta(\lambda_1, \cdots \lambda_{n'}) (\alpha - \lambda_1) \cdots (\alpha - \lambda_{n'})}{\lambda_1! \cdots \lambda_{n'}!} = \frac{\psi_{n', 0, 0, \cdots}}{n'!} (\alpha - \lambda_1) \cdots (\alpha - \lambda_{n'}).\]

Substituting these values in formula \Go{en-q-F59-4-11}{(11.)} gives a property of the characters of degree \(n'\). Stated for the group of degree \(n\), it reads
\[\sum f^{(\lambda)} \chi^{(\lambda)}_{\alpha, \beta, \gamma, \cdots} (\xi - \lambda_1) \cdots (\xi - \lambda_n) = (-1)^{\alpha + \beta + \gamma + \cdots} n! \, \vartheta_1(\xi, \alpha), \tag{12.}\]
where \((\lambda)\) runs through all systems of numbers \(\lambda_1, \cdots \lambda_n\) satisfying the conditions
\[\lambda_1 + \cdots + \lambda_n = \frac{1}{2} n (n + 1) \qquad (0 \leq \lambda_1 < \lambda_2 < \cdots < \lambda_n),\tag{13.}\]
and where \(\xi\) is a variable. If here too we set \(\alpha = n,\penalty300  \beta = 0,\penalty300  \gamma = 0,\penalty300  \cdots\), then
\[\begin{aligned} \sum\limits_{(\lambda)} \left( \frac{\Delta(\lambda_1, \cdots \lambda_n)}{\lambda_1! \cdots \lambda_n!} \right)^2 (\xi - \lambda_1) \cdots (\xi - \lambda_n) &= \frac{(-1)^n}{n!} \vartheta_1(\xi, n) \\ &= \sum\limits_{\varkappa}{}_0^n \frac{(-1)^\varkappa}{\varkappa!} \binom{\xi}{n - \varkappa}. \end{aligned} \tag{14.}\]

The function \(\vartheta_\varrho(\xi, \eta)\) can be found from the series expansion
\[\sum\limits_{\eta}{}_0^\infty \vartheta_\varrho(\xi, \eta) \frac{z^\eta}{\varrho^\eta \eta!} = e^{\frac{z}{\varrho}} (1 - z)^\xi,\]
or from \NFolio{F59}{567}the formula
\[e^z z^\xi \vartheta_\varrho(\xi, \eta) = D_z^\eta (e^z z^\xi) \qquad \left( z = -\frac{1}{\varrho} \right),\]
or from
\[e^{xy} x^\eta y^\xi \vartheta_\varrho(\xi, \eta) = D_x^\xi D_y^\eta e^{xy} \qquad \left( xy = -\frac{1}{\varrho} \right).\]

\Head{\SecMark{F59-s5}{§ 5}§ 5.}
Using the theorems developed above, I have calculated the characters of all multiply transitive groups whose degree is \(\leq 24\). Apart from the symmetric and alternating groups of the various degrees, no group is known that is more than quintuply transitive, and only two quintuply transitive groups are known, both discovered by \textsc{Mathieu}. I will give their characters here.

The substitutions of the quintuply transitive group \(\mathfrak{M}_{12}\) of degree \(n = 12\) and order \(h = 12 \ldotp 11 \ldotp 10 \ldotp 9 \ldotp 8\) fall into 15 classes. Two substitutions of \(\mathfrak{M}_{12}\) are conjugate if they are conjugate in the alternating group of degree 12. Thus all substitutions that decompose into the same numbers of cycles of the same degrees form a class, except that the substitutions of order 11 fall into two inverse classes \((11)_+\) and \((11)_-\). In the first column of the table the symbol \((6)\,(3)\,(2)\) denotes the class of substitutions that decompose into 4 cycles of degrees 6, 3, 2, 1, and the symbol \((3)^4\) denotes the class of substitutions that decompose into 4 cycles of degree 3. Cycles of degree one are omitted except in the principal class \((1)^{12}\).

In earlier tables I used to give the number \(h_\varrho\) of elements of the \(\varrho\)\textsuperscript{th} class. It seems more convenient to replace it by \(\frac{h}{h_\varrho}\), the number of elements of the group that commute with a substitution \(R\) of the \(\varrho\)\textsuperscript{th} class, and thus the order of a certain subgroup. The sum of the norms of the values of all the characters in a row is equal to \(\frac{h}{h_\varrho}\). The first row gives the degree \(f_\varkappa = \chi^{(\varkappa)}(E)\) of each character \(\chi^{(\varkappa)}\). I use this number to identify \(\chi^{(\varkappa)}\). I distinguish the three characters for which \(f_\varkappa = 55\) by \(55^{(1)}\), \(55^{(2)}\), \(55^{(3)}\). The symbol \(\overline{16}\) in the last column is meant to recall that only one of the two inverse characters \(16^{(1)}\) and \(16^{(2)}\) is given.

By the theorems developed above, \(\mathfrak{M}_{12}\) has the characters \(\alpha - 1 : 11^{(1)}\), \(\frac{1}{2} (\alpha - 1) (\alpha - 2) - \beta : 55^{(1)}\) and \(\frac{1}{2} \alpha (\alpha - 3) + \beta : 54\). The three characters of dimension three of the symmetric group \(\mathfrak{S}_{12}\) listed in formula \Go{en-q-F59-2-5}{(5)}, \Go{en-F59-s2}{§ 2}, each decompose into two characters of \(\mathfrak{M}_{12}\), namely \(99 + 55^{(3)}\), \(120 + 45\), \(144 + 176\). The first two characters of formula \Go{en-q-F59-2-6}{(6)}, \Go{en-F59-s2}{§ 2}, decompose into \(11^{(2)} + 54 + 66 + 144\) and \(66 + 120 + 144\).\NFolio{F59}{568}
\[h = 12 \ldotp 11 \ldotp 10 \ldotp 9 \ldotp 8\]

\FitTab{
\begin{tabular}{c|r|rrrrrrrrrrrrrr} \((1)^{12}\) & \(h\) & \(1\) & \(11^{(1)}\) & \(11^{(2)}\) & \(55^{(1)}\) & \(55^{(2)}\) & \(55^{(3)}\) & \(45\) & \(54\) & \(66\) & \(99\) & \(120\) & \(144\) & \(176\) & \(\overline{16}\) \\ \((2)^4\) & \(192\) & \(1\) & \(3\) & \(3\) & \(-1\) & \(-1\) & \(7\) & \(-3\) & \(6\) & \(2\) & \(3\) & \(-8\) & \(0\) & \(0\) & \(0\) \\ \((4)^2\) & \(32\) & \(1\) & \(3\) & \(-1\) & \(3\) & \(-1\) & \(-1\) & \(1\) & \(2\) & \(-2\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(0\) \\ \((3)^3\) & \(54\) & \(1\) & \(2\) & \(2\) & \(1\) & \(1\) & \(1\) & \(0\) & \(0\) & \(3\) & \(0\) & \(3\) & \(0\) & \(-4\) & \(-2\) \\ \((5)^2\) & \(10\) & \(1\) & \(1\) & \(1\) & \(0\) & \(0\) & \(0\) & \(0\) & \(-1\) & \(1\) & \(-1\) & \(0\) & \(-1\) & \(1\) & \(1\) \\ \((8)(2)\) & \(8\) & \(1\) & \(1\) & \(-1\) & \(-1\) & \(1\) & \(-1\) & \(-1\) & \(0\) & \(0\) & \(1\) & \(0\) & \(0\) & \(0\) & \(0\) \\ \((6)(3)(2)\) & \(6\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(-1\) & \(1\) & \(0\) & \(0\) & \(-1\) & \(0\) & \(1\) & \(0\) & \(0\) & \(0\) \\ \((11)_+\) & \(11\) & \(1\) & \(0\) & \(0\) & \(0\) & \(0\) & \(0\) & \(1\) & \(-1\) & \(0\) & \(0\) & \(-1\) & \(1\) & \(0\) & \(\frac{1}{2}(-1 + \sqrt{-11})\) \\
\end{tabular}}

The substitutions of \(\mathfrak{M}_{12}\) that leave one symbol unchanged form a quadruply transitive group \(\mathfrak{M}_{11}\) of degree 11 and order \(11 \ldotp 10 \ldotp 9 \ldotp 8\). Furthermore, \(\mathfrak{M}_{12}\) contains a triply transitive group isomorphic to \(\mathfrak{M}_{11}\), of degree 12 and order \(12 \ldotp 11 \ldotp 10 \ldotp 6\). We can therefore also use this group to represent \(\mathfrak{M}_{12}\) as a transitive group of permutations of 12 symbols, and so get an outer automorphism of \(\mathfrak{M}_{12}\) that interchanges the classes \((8)\,(2)\) and \((8)\,(4)\) and their squares \((4)^2\) and \((4)^2(2)^2\). Under this automorphism the character \(11^{(1)}\) goes to \(11^{(2)}\), and the character \(55^{(1)}\) to \(55^{(2)}\). The remaining characters were calculated using the subgroup \(\mathfrak{M}_{11}\).

The following particularly remarkable subgroup of \(\mathfrak{M}_{12}\) can also be used to advantage. Let \((1,\penalty300  2,\penalty300  3,\penalty300  4,\penalty300  5,\penalty300  6)\,(7,\penalty300  8,\penalty300  9)\,(10,\penalty300  11)\,(12)\) be a substitution of the class \((6)\,(3)\,(2)\). Then all substitutions \(R\) of \(\mathfrak{M}_{12}\) that permute the first 6 symbols (and the last 6 symbols) only among themselves form a group of order \(6!\) Each such substitution \(R\) decomposes into two substitutions, \(R_1\), which permutes only the first 6 symbols among themselves, and \(R_2\), which permutes only the last 6 among themselves. Both \(R_1\) and \(R_2\) run through the \(6!\) substitutions of the symmetric group \(\mathfrak{S}_6\) of degree 6, and \(R_1\) and \(R_2\) correspond under the well-known outer automorphism of this group. Indeed, the classes \((6)\), \((3)^2\) and \((2)^3\) of \(\mathfrak{S}_6\) correspond in this way to the classes \((3)\,(2)\), \((3)\) and \((2)\), and combining them gives the classes \((6)\,(3)\,(2)\), \((3)^3\) \NFolio{F59}{569}and \((2)^4\) of \(\mathfrak{M}_{12}\). The principal character of \(\mathfrak{S}_6\) gives the composite character \(1 + 11^{(1)} + 11^{(2)} + 54 + 55^{(3)}\) of \(\mathfrak{M}_{12}\), and the other linear character of \(\mathfrak{S}_6\) gives the character \(11^{(2)} + 55^{(2)} + 66\). This gives the two simple characters \(55^{(3)}\) and \(66\). The formulas above then give all the characters except \(16^{(1)}\) and \(16^{(2)}\), which are easily determined from the bilinear relations.

If \(\chi(R)\) is a character of \(\mathfrak{H}\), then\FA{q-F59-5-1}
\[\frac{1}{2}\left(\chi(R)^2 - \chi(R^2)\right) \quad , \qquad \frac{1}{2}\left(\chi(R)^2 + \chi(R^2)\right)\tag{1.}\]
are linear combinations of the characters with positive integer coefficients. If we choose the character \(16^{(1)}\) for \(\chi(R)\), this gives \(120\) and \(16^{(2)} + 54 + 66\).

\Head{\SecMark{F59-s6}{§ 6}§ 6.}
The substitutions of the quintuply transitive group \(\mathfrak{M}_{24}\) of degree \(n = 24\) and order
\[h = 24\ldotp 23\ldotp 22\ldotp 21\ldotp 20\ldotp 48\]
fall into 26 classes. The class \((7)^3_+\) contains the squares of the substitutions of the class \((14)(7)(2)_+\) and the cubes of the substitutions of the class \((21)(3)_+\). The group \(\mathfrak{M}_{24}\) has the character \(\alpha - 1 : 23\) and the two characters (4), \Go{en-F59-s2}{§ 2}: \(7\ldotp 36\) and \(23\ldotp 11\). The three characters (5), \Go{en-F59-s2}{§ 2}, are \(23\ldotp 21 + 23\ldotp 55\), \(23\ldotp 77\), \(55\ldotp 64\); the five characters (6), \Go{en-F59-s2}{§ 2}, are
\[\begin{gathered} 7\ldotp 36 + 55\ldotp 64 + 23\ldotp 21 + 23\ldotp 144 + 23\ldotp 45^{(3)}, \\ 23\ldotp 77 + 77\ldotp 72 + 770^{(1)} + 770^{(2)}, \\ 23\ldotp 55 + 55\ldotp 64 + 23\ldotp 99 + 23\ldotp 144 + 23\ldotp 11\ldotp 21 + 11\ldotp 35\ldotp 27, \\ 77\ldotp 72 + 11\ldotp 35\ldotp 27 + 11\ldotp 35\ldotp 27, \\ 23\ldotp 45 + 23\ldotp 88 + 23\ldotp 144 + 23\ldotp 21\ldotp 11 + 23\ldotp 7\ldotp 36. \end{gathered}\]

The substitutions that leave one, two, or three symbols unchanged form the groups \(\mathfrak{M}_{23}\), \(\mathfrak{M}_{22}\), \(\mathfrak{M}_{21}\). Besides \(\mathfrak{M}_{23}\) I used the following two particularly remarkable subgroups to calculate the characters of \(\mathfrak{M}_{24}\):

If we split a substitution \(R\) of the class \((15)(1)(5)(3)\) into the two parts \(R_1 = (15)(1)\) and \(R_2 = (5)(3)\) (or a substitution \(R = (14)(2)(7)(1)\) into \(R_1 = (14)(2)\) and \(R_2 = (7)(1)\)), we get a division of the 24 symbols into two systems of 16 and 8 symbols. The substitutions of \(\mathfrak{M}_{24}\) that permute the symbols of each of these two systems only among themselves form an intransitive group \(\mathfrak{M}_{16+8}\). Each of its substitutions \(R\) comes from combining two corresponding substitutions \(R_1\) and \(R_2\) of two homomorphic \NFolio{F59}{570}transitive groups \(\mathfrak{M}_{16}\) and \(\mathfrak{T}_8\) of degrees 16 and 8. \(\mathfrak{M}_{16}\) is the triply transitive linear group of order
\[2^4(2^4 - 1)(2^4 - 2)(2^4 - 2^2)(2^4 - 2^3). \tag{1.}\]

It contains the elementary group \(\mathfrak{R}\) of order 16 as an invariant subgroup, and \(\frac{\mathfrak{M}_{16}}{\mathfrak{R}} = \mathfrak{T}_8\) is isomorphic to the alternating group of degree 8.

The group \(\mathfrak{M}_{16+8}\) can also be obtained as follows. The substitutions of \(\mathfrak{M}_{24}\) that leave 5 symbols unchanged form an intransitive group of order 48 and degree \(16 + 3\). It contains 32 substitutions of the class \((3)^6\) and 15 of the class \((2)^8\). The latter, together with the identity substitution, form an elementary group \(\mathfrak{R}\) of order 16. The group \(\mathfrak{M}_{16+8}\) consists of all substitutions of \(\mathfrak{M}_{24}\) that commute with \(\mathfrak{R}\).

The group \(\mathfrak{M}_{23}\) thus contains the two nonisomorphic simple groups of order \(\frac{1}{2}8!\) as subgroups. One is \(\mathfrak{M}_{21}\). The other, \(\mathfrak{T}_8\), is obtained by using a substitution of the class \((15)(5)(3)\) to divide the 23 symbols into two systems of 15 and \(5 + 3 = 8\) symbols. The substitutions of \(\mathfrak{M}_{23}\) that permute the symbols of each of these two systems only among themselves form the group \(\mathfrak{T}_8\).

Most of the characters of \(\mathfrak{M}_{24}\) can be found just from the characters of \(\mathfrak{M}_{16}\) that belong to the group \(\frac{\mathfrak{M}_{16}}{\mathfrak{R}} = \mathfrak{T}_8\). I gave the characters of \(\mathfrak{T}_8\) in my paper \emph{Über die Charaktere der alternierenden Gruppe}, Sitzungsberichte 1901, p. 309. From the characters \(1\), \(14\), \(21\), \(\overline{21}\) of \(\mathfrak{T}_8\) arise the following composite characters of \(\mathfrak{M}_{24}\):
\[\begin{gathered} 1 + 23 + 7\ldotp 36 + 23\ldotp 21 = 23\ldotp 33\ldotp \quad 1 \\ 7\ldotp 36 + 55\ldotp 64 + 23\ldotp 21 + 23\ldotp 45^{(3)} + 23\ldotp 88 + 23\ldotp 144 = 23\ldotp 33\ldotp \quad 14 \\ 55\ldotp 64 + 23\ldotp 11 + 23\ldotp 77 + 11\ldotp 35\ldotp 27 = 23\ldotp 33\ldotp \quad 21 \\ 23\ldotp 11\ldotp 21 + 11\ldotp 35\ldotp 27 + \overline{11\ldotp 21} = 23\ldotp 33\ldotp \quad \overline{21}, \end{gathered}\]
where \(23\ldotp 33\) is the ratio of the orders of \(\mathfrak{M}_{24}\) and \(\mathfrak{M}_{16}\).

Another important subgroup of \(\mathfrak{M}_{24}\) is obtained by dividing the 24 symbols suitably into two systems of 12 each. The substitutions of \(\mathfrak{M}_{24}\) that permute the symbols of each of these two systems only among themselves form a group isomorphic to \(\mathfrak{M}_{12}\). If \(R = R_1 R_2\) is such a substitution, then the isomorphism between the two groups \(\mathfrak{M}_{12}\) that \(R_1\) and \(R_2\) \NFolio{F59}{571}run through is the outer automorphism of this group mentioned in \Go{en-F59-s5}{§ 5}. For example, from the principal character of \(\mathfrak{M}_{12}\) arises the composite character
\[1 + 23 + 7\ldotp 36 + 23\ldotp 55 + 23\ldotp 45 = 23\ldotp 7\ldotp 16\]
of \(\mathfrak{M}_{24}\), whose degree is equal to the ratio of the orders of the two groups.

If in the formulas \Go{en-q-F59-5-1}{(1)} \Go{en-F59-s5}{§ 5} we take the character \(45^{(1)}\) for \(\chi(R)\), we get the two characters \(45\ldotp 22^{(2)}\) and \(45\ldotp 23^{(3)}\).

\[h = 24\ldotp 23\ldotp 22\ldotp 21\ldotp 20\ldotp 48\]

\FitTab{
\begin{tabular}{c|r|rrrrrrrrr} \((1)^{24}\) & \(h\) & \(1\) & \(23\) & \(7\ldotp 36\) & \(23\ldotp 11\) & \(23\ldotp 77\) & \(55\ldotp 64\) & \(\overline{45}\) & \(\overline{22\ldotp 45}\) & \(\overline{23\ldotp 45}\) \\ \((2)^8\) & \(21\ldotp 2^{10}\) & \(1\) & \(7\) & \(28\) & \(13\) & \(-21\) & \(64\) & \(-3\) & \(-18\) & \(-21\) \\ \((3)^6\) & \(27\ldotp 40\) & \(1\) & \(5\) & \(9\) & \(10\) & \(16\) & \(10\) & \(0\) & \(0\) & \(0\) \\ \((5)^4\) & \(60\) & \(1\) & \(3\) & \(2\) & \(3\) & \(1\) & \(0\) & \(0\) & \(0\) & \(0\) \\ \((4)^4(2)^2\) & \(128\) & \(1\) & \(3\) & \(4\) & \(1\) & \(-5\) & \(0\) & \(1\) & \(2\) & \(3\) \\ \((7)^3_{+}(A^3=B^2)\) & \(42\) & \(1\) & \(2\) & \(0\) & \(1\) & \(0\) & \(-1\) & \(\frac{1}{2}(-1+\sqrt{-7})\) & \(\frac{1}{2}(-1+\sqrt{-7})\) & \(-1+\sqrt{-7}\) \\ \((7)^3_{-}(A^{-3}=B^{-2})\) & \(42\) & \(1\) & \(2\) & \(0\) & \(1\) & \(0\) & \(-1\) & \(\frac{1}{2}(-1-\sqrt{-7})\) & \(\frac{1}{2}(-1-\sqrt{-7})\) & \(-1-\sqrt{-7}\) \\ \((8)^2(4)(2)\) & \(16\) & \(1\) & \(1\) & \(0\) & \(-1\) & \(-1\) & \(0\) & \(-1\) & \(0\) & \(-1\) \\
\end{tabular}}

\FitTab{\begin{tabular}{c|rrrrrrrrrrrr} \((1)^{24}\) & \(23\ldotp 45^{(3)}\) & \(\overline{11\ldotp 21}\) & \(\overline{770}\) & \(23\ldotp 21\) & \(23\ldotp 55\) & \(23\ldotp 88\) & \(23\ldotp 99\) & \(23\ldotp 144\) & \(23\ldotp 11\ldotp 21\) & \(23\ldotp 7\ldotp 36\) & \(77\ldotp 72\) & \(11\ldotp 35\ldotp 27\) \\ \((2)^8\) & \(27\) & \(7\) & \(-14\) & \(35\) & \(49\) & \(8\) & \(21\) & \(48\) & \(49\) & \(-28\) & \(-56\) & \(-21\) \\ \((3)^6\) & \(0\) & \(-3\) & \(5\) & \(6\) & \(5\) & \(-1\) & \(0\) & \(0\) & \(-15\) & \(-9\) & \(9\) & \(0\) \\ \((5)^4\) & \(0\) & \(1\) & \(0\) & \(-2\) & \(0\) & \(-1\) & \(-3\) & \(-3\) & \(3\) & \(1\) & \(-1\) & \(0\) \\ \((4)^4(2)^2\) & \(-1\) & \(-1\) & \(-2\) & \(3\) & \(1\) & \(0\) & \(1\) & \(0\) & \(-3\) & \(4\) & \(0\) & \(-1\) \\ \((7)^3_{+}(A^3=B^2)\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(-2\) & \(1\) & \(2\) & \(1\) & \(0\) & \(0\) & \(0\) & \(0\) \\ \((7)^3_{-}(A^{-3}=B^{-2})\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(-2\) & \(1\) & \(2\) & \(1\) & \(0\) & \(0\) & \(0\) & \(0\) \\ \((8)^2(4)(2)\) & \(1\) & \(-1\) & \(0\) & \(-1\) & \(1\) & \(0\) & \(-1\) & \(0\) & \(-1\) & \(0\) & \(0\) & \(1\) \\
\end{tabular}}

\UnitStart{F60}{1}{1905. On the Theory of Linear Equations}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 129 (1905), pp.~175–180}
\NFolio{F60}{175}\ChapTitle{On the Theory of Linear Equations}
\Center{By Mr. \emph{G. Frobenius} in Berlin.}
\ShortRule
The conditions for the solvability of a system of nonhomogeneous linear equations were first stated in general form by \emph{Fontené} (Théorème pour la discussion d'un système de \(n\) équations du premier degré à \(n\) inconnues \textup{[Theorem for the Discussion of a System of \(n\) Equations of the First Degree in \(n\) Unknowns]}. Nouv. Ann. (2) t. 14, 1875) and by \emph{Rouché} (Sur la discussion des équations du premier degré \textup{[On the Discussion of Equations of the First Degree]}. Comptes Rendus, tome 81, 1875), and soon afterwards by me (\Go{en-F10}{Über das \emph{Pfaff}sche Problem}, this Journal vol. 82, at the end of \Go{en-F10-s3}{§ 3}; 1876). They can be formulated more conveniently with the help of the concept of the \emph{rank} of a matrix or of a determinant, whose importance for the theory of linear equations I was the first to make clear, in the same place. The name \emph{rank}, too, I was the first to introduce, in the paper “\Go{en-F14}{Über homogene totale Differentialgleichungen},” this Journal vol. 86, \Go{en-F14-s1}{§ 1}; until then I had made do with somewhat long-winded circumlocutions. How the above conditions are expressed by means of this concept I stated in my paper “Theorie der linearen Formen mit ganzen Koeffizienten,” this Journal vol. 86 (§ 10, Theorem III).

If
\[u_\alpha = a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n \qquad (\alpha = 1, 2, 3, \ldots)\tag{1.}\]
are any number of homogeneous linear functions of the \(n\) variables \(x_1,\penalty300  x_2,\penalty300  \ldots x_n\), then the number of linearly independent ones among them is equal to the rank \(r\) of their system of coefficients\FA{q-F60-0-2}
\[a_{\alpha\beta}. \qquad (\alpha = 1, 2, 3, \ldots;\ \beta = 1, 2, \ldots n).\tag{2.}\]
For the sake of simplicity I assume that the first \(r\) functions are independent. The linear equations \(u_{r+1} = 0\), \(u_{r+2} = 0, \ldots\) are \NFolio{F60}{176}then a consequence of the \(r\) independent equations\FA{q-F60-0-3}
\[a_{\alpha 1} x_1 + a_{\alpha 2} x_2 + \cdots + a_{\alpha n} x_n = 0. \qquad (\alpha = 1, 2, \ldots r).\tag{3.}\]
Let
\[x_1 = b_{\alpha 1},\ x_2 = b_{\alpha 2},\ \ldots\ x_n = b_{\alpha n} \qquad (\alpha = 1, 2, 3, \ldots)\]
be a \emph{complete} system of solutions of these equations.

Then the system of coefficients\FA{q-F60-0-4}
\[b_{\alpha\beta} \qquad (\alpha = 1, 2, 3, \ldots;\ \beta = 1, 2, \ldots n)\tag{4.}\]
has rank \(s = n - r\). Because of the equations
\[a_{\alpha 1} b_{\beta 1} + a_{\alpha 2} b_{\beta 2} + \cdots + a_{\alpha n} b_{\beta n} = 0\tag{5.}\]
and the relation \(r = n - s\), the quantities
\[x_1 = a_{\alpha 1},\quad x_2 = a_{\alpha 2},\quad \ldots\quad x_n = a_{\alpha n}\]
also form a complete system of solutions of the linear equations\FA{q-F60-0-6}
\[v_\alpha = b_{\alpha 1} x_1 + b_{\alpha 2} x_2 + \cdots + b_{\alpha n} x_n = 0. \qquad (\alpha = 1, 2, 3, \ldots).\tag{6.}\]
I have therefore called the two systems of linear functions \(u_1,\penalty300  u_2,\penalty300  u_3,\penalty300  \ldots\) and \(v_1,\penalty300  v_2,\penalty300  v_3,\penalty300  \ldots\) adjoint systems, likewise the two systems of linear equations \Go{en-q-F60-0-3}{(3.)} and \Go{en-q-F60-0-6}{(6.)}, and finally also the systems of their coefficients \Go{en-q-F60-0-2}{(2.)} and \Go{en-q-F60-0-4}{(4.)}. Of the functions \(v_\alpha\), too, I will assume that the first \(s\) are independent of one another.

The two adjoint matrices
\[a_{\alpha\beta} \qquad (\alpha = 1, 2, \ldots r;\ \beta = 1, 2, \ldots n)\tag{R.}\]
and
\[b_{\alpha\beta} \qquad (\alpha = 1, 2, \ldots s;\ \beta = 1, 2, \ldots n)\tag{S.}\]
have the following property: The determinants of order \(r\) of the matrix \(R\) are to one another as the complementary determinants of order \(s\) of the adjoint matrix \(S\). (\emph{Jacobi}, de formatione et proprietatibus Determinantium, § 11 (12.), this Journal vol. 22.)

I derived this theorem in \Go{en-F10-s3}{§ 3} of my paper “\Go{en-F10}{Über das \emph{Pfaff}sche Problem},” and soon afterwards I found the second property of the complementary parts of two adjoint matrices, which is developed in what follows, and treated it in a course of lectures; the first trace of it is to be found in that same paper, at the end of § 3.

\NFolio{F60}{177}That the matrix \(R\) consists of \(r\) rows and \(n\) columns I will indicate, when clarity requires it, by the symbol \(R_{r,n}\). Each of the two adjoint matrices \(R_{r,n}\) and \(S_{s,n}\), where
\[r + s = n\tag{7.}\]
I divide in a corresponding way into two submatrices, by separating in both, say, the first \(r'\) columns from the last \(s'\) columns. Accordingly we also have
\[r' + s' = n. \tag{8.}\]
The two parts of \(R\) I denote by \(A\) and \(B\), those of \(S\) by \(C\) and \(D\). The scheme
\[\left\{\begin{aligned} R_{r,n} &= A_{r,r'} \mid B_{r,s'} \\ S_{s,n} &= C_{s,r'} \mid D_{s,s'}\end{aligned}\right. \tag{9.}\]
may serve to make this decomposition visible. One can also call \(A\) and \(D\) (and likewise \(B\) and \(C\)) \emph{complementary} submatrices.

Now if the matrices \(A\) and \(D\) have the ranks \(\varrho\) and \(\sigma\), then the theorem to be proved is expressed in the equation
\[\varrho - \sigma = r - s' = r' - s.\tag{10.}\]
Perhaps the lack of symmetry that this formula shows, which is only apparent, is the reason why this remarkable theorem, in spite of its exceedingly elementary character, has to my knowledge so far escaped the attention of researchers. One can also picture its content in the following way:

If, say, \(r \leq r'\), then \(s \geq s'\), because \(r + s = r' + s' = n\). Then in general the rank of the matrix \(A_{r,r'}\) is equal to \(r\), and that of \(D_{s,s'}\) is equal to \(s'\). In special cases, however, the rank of \(A\) can be smaller than \(r\), say \(\varrho = r - t\). Then the rank of \(D\) is in turn equal to \(\sigma = s' - t\). But the same also holds when \(r \geq r'\) and \(s \leq s'\). If the rank of \(A\) is smaller by \(t\) than the most it can be, given the number of rows and columns of \(A\), then the rank of the complementary matrix \(D\) is also smaller, by just as much, than the most it can be.

To prove the theorem, I consider the \(r\) linear equations\FA{q-F60-0-11}
\[a_{\alpha 1} x_1 + \cdots + a_{\alpha r'} x_{r'} = 0. \qquad (\alpha = 1, 2, \ldots r).\tag{11.}\]
\NFolio{F60}{178}The matrix of their coefficients is \(A\), their rank \(\varrho\). If\FA{q-F60-0-12}
\[x_1 = b_1, \ldots x_{r'} = b_{r'}\tag{12.}\]
is one of their solutions, then\FA{q-F60-0-13}
\[x_1 = b_1, \ldots x_{r'} = b_{r'},\; x_{r'+1} = 0, \ldots x_n = 0\tag{13.}\]
is a solution of the equations \Go{en-q-F60-0-3}{(3.)}. Conversely, if \Go{en-q-F60-0-13}{(13.)} is a solution of the equations \Go{en-q-F60-0-3}{(3.)}, then \Go{en-q-F60-0-12}{(12.)} is a solution of the equations \Go{en-q-F60-0-11}{(11.)}. If
\[\begin{array}{ccc} b_1, & \ldots & b_{r'}, \\ c_1, & \ldots & c_{r'}, \\ \dots & \dots & \dots\end{array}\]
are several independent solutions of the equations \Go{en-q-F60-0-11}{(11.)}, then
\[\begin{array}{cccc} b_1, \ldots & b_{r'}, & 0, \ldots & 0 \\ c_1, \ldots & c_{r'}, & 0, \ldots & 0 \\ \dots & \dots & \dots & \dots\end{array}\]
are just as many independent solutions of the equations \Go{en-q-F60-0-3}{(3.)}, and conversely. Now exactly \(\varrho\) of the equations \Go{en-q-F60-0-11}{(11.)} are independent, and since the number of unknowns is \(r'\), they have exactly \(r' - \varrho\) independent solutions. There are thus exactly \(r' - \varrho\) independent combinations of the solutions
\[b_{\alpha 1}, \ldots b_{\alpha n}, \qquad (\alpha = 1, 2, \ldots s)\]
in which \(b_{r'+1} = \cdots = b_n = 0\). If\FA{q-F60-0-14}
\[b_1 = \sum b_{\alpha 1} z_\alpha, \ldots b_n = \sum b_{\alpha n} z_\alpha\tag{14.}\]
is such a combination, then \(z_1, \ldots z_s\) satisfy the \(n - r'\) equations\FA{q-F60-0-15}
\[\sum b_{\alpha, r'+1} z_\alpha = 0, \ldots \quad \sum b_{\alpha n} z_\alpha = 0. \tag{15.}\]
The matrix of their coefficients is \(D\) (more precisely, the matrix \(D'\) conjugate to \(D\)), and their rank is \(\sigma\). These equations between the \(s\) unknowns \(z_1, \ldots z_s\) therefore have \(s - \sigma\) independent solutions.

By the formulas \Go{en-q-F60-0-14}{(14.)}, just as many solutions of the equations \Go{en-q-F60-0-11}{(11.)} correspond to them, and these \(s - \sigma\) solutions, too, are independent: For otherwise one could determine a linear combination \(z_1, \ldots z_s\) of \(s - \sigma\) independent solutions of the equations \Go{en-q-F60-0-15}{(15.)} in such a way that the corresponding values \(b_1, \ldots b_n\) were all zero, not only the \(n - r'\) last ones \(b_{r'+1}, \ldots b_n\). The \(s\) quantities \(z_1, \ldots z_s\) would then satisfy the \(n\) \NFolio{F60}{179}equations
\[\sum b_{\alpha 1} z_\alpha = 0, \quad \ldots \quad \sum b_{\alpha n} z_\alpha = 0.\]
But since \(s\) of these equations are independent, we must have \(z_1 = \cdots = z_s = 0\).

Accordingly there are exactly \(s - \sigma\) independent combinations of the solutions \Go{en-q-F60-0-4}{(4.)} for which \(b_{r'+1} = \cdots = b_n = 0\). But since this number was found above to be equal to \(r' - \varrho\), we have \(r' - \varrho = s - \sigma\). The theorem remains valid without change if the matrices \Go{en-q-F60-0-2}{(2.)} and \Go{en-q-F60-0-4}{(4.)} are taken instead of the matrices \(R\) and \(S\).

The criterion for the solvability of nonhomogeneous linear equations is a special case of the theorem just derived. If the nonhomogeneous equations\FA{q-F60-0-16}
\[a_{\alpha 0} = a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n \qquad (\alpha = 1, 2, 3, \ldots)\tag{16.}\]
are to have a solution, then the homogeneous equations
\[a_{\alpha 0} x_0 + a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n = 0\]
must have a solution in which \(x_0\) is different from zero. So if one divides the matrix \(R\) of their coefficients and the matrix \(S\) of their solutions
\[b_{\alpha 0}, b_{\alpha 1}, \quad \ldots \quad b_{\alpha n} \qquad (\alpha = 1, 2, 3, \ldots)\]
into two parts each, \(R = A | B\) and \(S = C | D\), by separating the first column from the \(n\) last columns, then the equations \Go{en-q-F60-0-16}{(16.)} have a solution if the rank of \(C\) is \(\varepsilon = 1\), but none if \(\varepsilon = 0\). Now if \(r'\) is the rank of the matrix \(R\)
\[a_{\alpha 0}, a_{\alpha 1}, \ldots a_{\alpha n} \qquad (\alpha = 1, 2, 3, \ldots)\tag{17.}\]
and \(r\) that of the matrix \(B\)
\[a_{\alpha 1}, \ldots a_{\alpha n}, \tag{18.}\]
then by the theorem developed here \(r' - r = 1 - \varepsilon\). The equations \Go{en-q-F60-0-16}{(16.)} therefore have a solution if \(r' = r\), but none if \(r' = r + 1\).

\ShortRule
\Head{\SecMark{F60-h5455}{Remark}Remark.}
I take this occasion to set right a statement in the Édition française de l'Encyclopédie, Tome I, vol. I, Fasc. I, pag. 90. The well-known definition of the determinant as a function of \(n^2\) independent \NFolio{F60}{180}variables by three characteristic properties is there awarded to \emph{Kronecker}. The same is probably meant by the phrase in the German edition of the Enzyklopädie: in his lectures \emph{Kronecker} took as his basis a function-theoretic (definition of determinants).

But this definition comes from \emph{Weierstrass}, as all his students know. He used it as early as 1864 (or perhaps even earlier) in the mathematical seminar and in his lectures. Even 10 years later \emph{Kronecker} was still quite averse to this function-theoretic definition. The extension to rectangular matrices, which serves to prove the general multiplication theorem and \emph{Laplace}'s decomposition theorem, I gave (for the first time, as far as I know) in a course of lectures on the theory of determinants that I held in Berlin in the summer of 1874.

\UnitStart{F61}{1}{1906a. The Real Representations of Finite Groups}{1}
\Source{With Issai Schur. \emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1906, pp.~186–208}
\NFolio{F61}{186}\ChapTitle{On the Real Representations of Finite Groups}
\Center{By G. \textsc{Frobenius} and I. \textsc{Schur}.}
\ShortRule
To decompose a finite or infinite group of real linear substitutions into its irreducible constituents, one can first split it into nothing but real parts that are irreducible in the domain of real quantities. According to the investigations of Mr. A. \textsc{Loewy} (\emph{Über die Reduzibilität der reellen Gruppen linearer homogener Substitutionen} \textup{[On the Reducibility of Real Groups of Linear Homogeneous Substitutions]}, Transactions of the American Math. Soc. vol. 4), these are either irreducible in the domain of complex quantities as well, or they decompose into two complex conjugate irreducible constituents. The two parts may or may not be equivalent to each other, but neither of them is equivalent to a real group. Correspondingly, the (absolutely) irreducible representations of an arbitrary group can be divided into three \emph{kinds}: 1. those that are equivalent to a real representation, 2. those that are equivalent to the complex conjugate representation but to no real one, 3. those that are not equivalent to the complex conjugate group (\emph{Arithmetische Untersuchungen über endliche Gruppen linearer Substitutionen} \textup{[Arithmetical Investigations on Finite Groups of Linear Substitutions]} \Go{en-F61-s2}{§ 2}, Sitzungsberichte 1906). If we restrict ourselves to \emph{completely decomposable} groups, it follows that such a group is equivalent to a real group if and only if every irreducible constituent of the second kind occurs an even number of times, and every one of the third kind just as often as its complex conjugate.

An irreducible representation of a \emph{finite} group \(\mathfrak{H}\) is completely defined by its character \(\chi\). But knowing \(\chi\) is also enough, as we will show, to determine the \emph{kind} of the corresponding representation. For if one sets \(c = +1, -1\) or \(0\), according as the representation belongs to the first, second or third kind, then
\[\sum\limits_{R} \chi(R^2) = ch,\]
where the sum extends over the \(h\) elements \(R\) of the group \(\mathfrak{H}\). Or put differently: The \(k\) constants \(c_\varkappa\) that correspond to the \(k\) characters \(\chi^{(\varkappa)}\) are determined by the fact \NFolio{F61}{187}that
\[\sum\limits_{\varkappa} c_\varkappa \chi^{(\varkappa)}(R) = \zeta(R)\]
is the number of solutions \(S\) of the equation \(S^2 = R\) in \(\mathfrak{H}\).

The finite groups belong to the more general class of groups of linear substitutions that transform a positive \textsc{Hermit}ian form \(F\) into itself; we will call them \emph{\textsc{Hermit}ian groups}. If there is a bilinear form \(G\) that is transformed into itself (cogrediently) by the substitutions of an irreducible group, then \(G\) is completely determined up to a constant factor. For a group of the third kind there can be no such form. For a \textsc{Hermit}ian group of the first or second kind, however, there always is such a form, and it is \emph{symmetric} for the groups of the first kind, \emph{alternating} for those of the second. In terms of the constant \(c\) defined above, the form conjugate to \(G\) is therefore in all cases \(G' = cG\). But quite generally, for reducible groups as well, the following remarkable theorem holds:

\emph{If the substitutions of a \textsc{Hermit}ian group transform into itself a quadratic form of nonvanishing determinant, then the group is equivalent to a real (orthogonal) one.}

Conversely, the substitutions of a real \textsc{Hermit}ian group always transform a \emph{positive} quadratic form into itself. Accordingly the group is equivalent to a real, orthogonal one. In particular we have:

\emph{Every finite group of orthogonal substitutions is equivalent to a \emph{real} (orthogonal) group.}

The \textsc{Hermit}ian groups whose substitutions transform into itself an alternating form of nonvanishing determinant are completely characterized by the fact that they contain every irreducible constituent of the first kind an even number of times, and every one of the third kind just as often as its complex conjugate.

In his interesting investigations \emph{Sur les groupes linéaires, réels et orthogonaux} \textup{[On Linear, Real, and Orthogonal Groups]} (Bulletin de la Soc. Math. de France vol. 30) Mr. \textsc{Autonne} comes very close to that result. But that a group which has, besides the \textsc{Hermit}ian invariant \(F\), also a quadratic invariant is equivalent to a real group, he succeeds in proving only by adding the following hypothesis: After the group has been transformed so that \(F\) goes over into the principal form \(E\), the quadratic invariant \(G\) is to be a \emph{unitary} form, that is, it is to satisfy the condition \(G'G_0 = E\), where \(G_0\) is the complex conjugate matrix of \(G\). This hypothesis, a nuisance when the theorem is applied, turns out, however, to be superfluous, and in the case where the representation is irreducible it can be derived from the assumption that the two invariants \(F\) and \(G\) exist.

\NFolio{F61}{188}In what follows we restrict ourselves to finite groups. But the investigations carried out in \Go{en-F61-s1}{§§ 1}, \Go{en-F61-s2}{2} and \Go{en-F61-s8}{8}, in which the group characters do not occur, can be carried over without further ado to infinite \textsc{Hermit}ian groups. Every reducible group \(\mathfrak{H}\) of this sort is completely reducible, and the lemma used in \Go{en-F61-s3}{§ 3} and generalized in \Go{en-F61-s8}{§ 8} holds for it, provided that in the lemma the group matrix \(X\) is replaced by a variable element \(R\) of \(\mathfrak{H}\).

\Head{\SecMark{F61-s1}{§ 1}§ 1.}
Let \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) be \(h\) matrices of degree \(f\) whose determinants do not vanish and which form a representation of a finite group \(\mathfrak{H}\). If \(R\) is any matrix, then \(R'R_0 = H\) is the matrix of a \textsc{Hermit}ian form \(\sum h_{\alpha\beta} x_\alpha x_\beta^{(0)}\), in which \(h_{\alpha\beta}\) and \(h_{\beta\alpha}\) are complex conjugate quantities, hence a matrix that satisfies the condition \(H' = H_0\); and if the determinant of \(R\) does not vanish, then \(H = \sum\limits_{\lambda} (\sum\limits_{\alpha} r_{\lambda\alpha} x_\alpha) \sum\limits_{\alpha} (r_{\lambda\alpha}^{(0)} x_\alpha^{(0)})\) is a \emph{positive} form, that is, if \(x_\alpha\) and \(x_\alpha^{(0)}\) are complex conjugate quantities, then the value of \(H\) is positive, and cannot vanish unless the variables \(x_\alpha\) are all zero. Accordingly, if the variables \(x_\alpha\) are assumed to be real, the real quadratic form \(2\sum h_{\alpha\beta} x_\alpha x_\beta\) is a positive one. Its matrix is \(H + H' = H + H_0\). Hence, if \(k\) is a positive constant (cf. A. \textsc{Loewy}, Comptes Rendus 1896, p. 168 and \textsc{Moore}, Math. Ann. vol. 50, p. 213),\FA{q-F61-1-1}
\[A'A_0 + B'B_0 + C'C_0 + \cdots = \sum R'R_0 = kF\tag{1.}\]
is also a positive \textsc{Hermit}ian form (that is, the matrix of one). Furthermore
\[kA'FA_0 = \sum (RA)'(RA)_0 = \sum R'R_0 = kF,\]
because \(RA\) runs through the \(h\) matrices of the group \(\mathfrak{H}\) when \(R\) does. Therefore each of the \(h\) substitutions \(R\) of the group \(\mathfrak{H}\) transforms the form \(F\) into itself,\FA{q-F61-1-2}
\[R'FR_0 = F. \tag{2.}\]
In the special case where the matrices of \(\mathfrak{H}\) are all real,
\[kG = A'A + B'B + C'C + \cdots = \sum R'R\tag{3.}\]
is a quadratic form (symmetric matrix) that is transformed into itself by the \(h\) substitutions of \(\mathfrak{H}\). But that there is such a form \(G\) also follows directly from the existence of the invariant \(F\). For if \(R\) is real, equation \Go{en-q-F61-1-2}{(2.)} reads \(R'FR = F\). Passing to the conjugate matrices, we then also have \(R'F'R = F'\), and consequently, if the positive quadratic form \(F + F'\) is denoted by \(G\), \NFolio{F61}{189}\(R'GR = G\). This positive form \(G\) can be transformed by a real substitution into a sum of \(f\) squares, that is, into the principal form \(E\). The representation of \(\mathfrak{H}\) under consideration then goes over into an equivalent representation whose substitutions are \emph{orthogonal}. This result can be reversed in the following remarkable way:

\emph{Every representation of a finite group by orthogonal substitutions is equivalent to a \emph{real} representation (by orthogonal substitutions).}

For our immediate purpose it is enough to prove the theorem for the case where the representation under consideration is \emph{irreducible}. We will extend the proof to reducible representations in \Go{en-F61-s8}{§ 8}.

If \(R\) is an orthogonal substitution, then
\[R'R = RR' = E, \qquad R' = R^{-1}. \tag{4.}\]
Now if \(F\) is the \textsc{Hermit}ian form \Go{en-q-F61-1-1}{(1.)}, then\FA{q-F61-1-5}
\[F = R'FR_0, \qquad RF = FR_0, \qquad FR'_0 = R'F, \tag{5.}\]
hence, taking the conjugate forms,
\[R_0F' = F'R\]
and consequently
\[R(FF') = (RF)F' = (FR_0)F' = F(R_0F') = F(F'R) = (FF')R.\]
But a matrix \(FF'\) can commute with every matrix \(R\) of an \emph{irreducible} representation (\emph{\Go{en-F93}{Über die Darstellung der endlichen Gruppen durch lineare Substitutionen}}, \Go{en-F93-s6}{§ 6}, Sitzungsberichte 1897, p. 1008) only if it is equal to the principal matrix up to a constant factor \(c\), \(FF' = cE\) (this also follows from the lemma used in \Go{en-F61-s3}{§ 3}). Since \(F' = F_0\), we also have \(FF_0 = cE\), and consequently \(F'FF_0 = cF'\). Hence \(c\) is a real positive constant. For \(F'\) is a positive \textsc{Hermit}ian form, and so is \(F'FF_0\) and, more generally, if \(P\) is a matrix of nonvanishing determinant, \(P'FP_0\). For this is the form into which \(F\) goes over by the substitution \(P\). If one replaces \(F\) by \(\sqrt{c}F\), one obtains a positive \textsc{Hermit}ian form that satisfies the relation\FA{q-F61-1-6}
\[FF' = F'F = E, \qquad FF_0 = F_0F = E\tag{6.}\]
and so is at the same time an orthogonal form. Since \(E\) and \(F\) are two positive \textsc{Hermit}ian forms, \(E + F\) is also one, and so has a determinant different from zero. If one now transforms each of the \(h\) matrices \(R\) of \(\mathfrak{H}\) by the substitution \(E + F\), then the \(h\) matrices
\[(E + F)^{-1}R(E + F) = S\tag{7.}\]
\NFolio{F61}{190}form a representation of \(\mathfrak{H}\) equivalent to the given one. Now by \Go{en-q-F61-1-6}{(6.)}
\[F = \frac{E+F}{E+F_0}.\]
If one puts this expression for \(F\) into the formula \Go{en-q-F61-1-5}{(5.)}
\[F^{-1}RF = R_0\]
one obtains
\[(E+F)^{-1}R(E+F) = (E+F_0)^{-1}R_0(E+F_0),\]
and accordingly each of the \(h\) transformed matrices \(S = S_0\) is real.

For an irreducible real representation of a group the \textsc{Hermit}ian invariant must agree with the quadratic one (because no more than one form \(F\) can satisfy the \(h\) conditions \(R'FR = F\)). In the present case this is easy to confirm by calculation. For by the substitution \(E+F\) the quadratic form \(E\) goes over into \((E+F')E(E+F)\) and the \textsc{Hermit}ian form \(F\) into
\[(E+F')F(E+F_0) = (E+F')(F+E).\]
The matrix
\[G = (E+F')(E+F) = (E+F_0)(E+F)\]
is symmetric and, because \(F\) and \(F_0\) commute, real, and since \(G\), as a \textsc{Hermit}ian form, is equivalent to \(F\), \(G\) is a positive quadratic form. This can be carried over into the principal form \(E\) by a \emph{real} substitution, and so one obtains a representation of the group \(\mathfrak{H}\) by real orthogonal substitutions, equivalent to the given one.

\Head{\SecMark{F61-s2}{§ 2}§ 2.}
The method of Mr. \textsc{Autonne} differs from the proof we have just used in the following points: While we transformed the quadratic invariant \(G\) into the principal form, he imagines from the outset that the \textsc{Hermit}ian invariant \(F\) has been carried over into \(E\). Then\FA{q-F61-2-1}
\[R'R_0 = R_0R' = E\tag{1.}\]
and\FA{q-F61-2-2}
\[R'GR = G. \tag{2.}\]
From this it follows that
\[GR = R_0G, \qquad G_0R_0 = RG_0\]
and hence
\[(G_0G)R = G_0R_0G = R(G_0G).\]
So if the representation is irreducible, we must have \(G_0G = cE\). Since \(E\) and \(G_0G = G_0G'\) are positive \textsc{Hermit}ian forms, \(c\) is real and positive, and if one replaces \(G\) by \(\sqrt{c}G\), \NFolio{F61}{191}then
\[G_0G = GG_0 = E, \qquad G_0 = G^{-1}. \tag{3.}\]
This equation, which is \emph{assumed} to hold in the proof of Mr. \textsc{Autonne}, is thus first of all shown to be a consequence of the assumptions made here. Now if the determinant of \(E+G\) is different from zero, then
\[G = \frac{E+G}{E+G_0},\]
and if one puts this into \(GRG^{-1} = R_0\), one obtains
\[(E+G)R(E+G)^{-1} = (E+G_0)R_0(E+G_0)^{-1}.\]
But this particularly simple procedure of the above proof is not admissible here in general, and one is forced to take a more complicated path in order to bring \(G\) into the form
\[G = \frac{\Phi(G)}{\Phi_0(G_0)}\]
where \(\Phi(r)\) is a polynomial in the variable \(r\), and \(\Phi_0(r)\) arises from \(\Phi(r)\) when each coefficient is replaced by the complex conjugate quantity.

Since the determinant of \(G\) is different from zero, there is a polynomial \(\Phi(G) = H\) that satisfies the condition \(H^2 = G\). (\emph{\Go{en-F48}{Über die cogredienten Transformationen der bilinearen Formen}}, Sitzungsberichte 1896, p. 10.) As a function of \(G\), \(H = H'\) is likewise symmetric, and since \(H_0 = \Phi_0(G_0) = \Phi_0(G^{-1})\) is also a function of \(G\), \(H\) commutes with \(H_0\). Therefore
\[(HH_0)^2 = H^2H_0^2 = GG_0 = E.\]
Since \(HH_0 = H'H_0\) is a positive \textsc{Hermit}ian form, \(HH_0+E\) is also one, and so has a determinant different from zero, and hence from the equation \((HH_0+E)(HH_0-E) = 0\) there follows the relation
\[HH_0 = E.\]
From
\[GRG^{-1} = R_0, \qquad H^2RH^{-2} = R_0\]
it then follows that
\[HRH^{-1} = H_0R_0H_0^{-1} = S\]
is a real substitution.

By the substitution \(H^{-1}\) the quadratic invariant \(G\) and the \textsc{Hermit}ian form \(E\) go over into
\[H'^{-1}GH^{-1} = E, \qquad H'^{-1}EH_0^{-1} = E.\]
Accordingly the transformed substitutions \(S\) are orthogonal.

\NFolio{F61}{192}If one applies the same method to an irreducible representation of the second kind, one arrives at a result that is less simple, to be sure, but still deserves mention. In equation \Go{en-q-F61-2-2}{(2.)}, as we will show in \Go{en-F61-s3}{§ 3}, \(G = -G'\) is then an alternating matrix, whose degree, since its determinant does not vanish, must be an even number \(f = 2n\). Combining this with equation \Go{en-q-F61-2-1}{(1.)}, one obtains, for a suitable choice of the constant factor of \(G\),
\[G'G_0 = E, \qquad GG_0 = -E, \tag{4.}\]
and if, as above, \(H^2 = G\), then any two of the matrices \(H\), \(H'\) and \(H_0\) commute, being functions of \(G\), and we have
\[H'H_0 = E\]
(but not \(H' = H\)). By the substitution \(H^{-1}\) the alternating form \(G\) and the \textsc{Hermit}ian form \(E\) go over into
\[H'^{-1}GH^{-1} = L, \qquad H'^{-1}EH_0^{-1} = E.\]
Since \(G = H^2\), the alternating form is
\[L = H'^{-1}H = H_0H = HH_0\]
it is therefore real, and satisfies the equation
\[L^2 = H^2H_0^2 = GG_0 = -E.\]

Of the elementary divisors of its characteristic determinant \(|sE-L|\), therefore, \(n\) are equal to \(s-i\) and \(n\) equal to \(s+i\). Let
\[J = \left(\begin{array}{rr} 0 & -E \\ E & 0 \end{array}\right), \tag{5.}\]
where \(E\) in the parentheses denotes the principal matrix of degree \(n\). Then \(J\), too, is a real alternating form that satisfies the equation \(J^2 = -E\). Hence \(L\) can be transformed into \(J\) by a \emph{real} orthogonal substitution. (\emph{\Go{en-F48}{Über die cogredienten Transformationen der bilinearen Formen}} \Go{en-F48-s3}{§ 3}, Sitzungsberichte 1896, p. 15.) But such a substitution leaves the \textsc{Hermit}ian form \(E\) unchanged. In this way one obtains for the representations of the second kind a normal form, for which the \textsc{Hermit}ian form is equal to \(E\) and the alternating invariant equal to \(J\). If
\[R = \left(\begin{array}{rr} A & B \\ C & D \end{array}\right)\]
is a substitution of \(\mathfrak{H}\), then it follows from \(JR = R_0J\) that \(C = -B_0\) and \(D = A_0\), so that \(R\) has the form
\[R = \left(\begin{array}{rr} A & B \\ -B_0 & A_0 \end{array}\right).\]
Between \(A\) and \(B\) there are then relations that follow from \NFolio{F61}{193}the equations
\[R_0R' = R'R_0 = E.\]

\emph{Remark.} The method of Mr. \emph{\textsc{Autonne}} can also be applied to the hypotheses made in \Go{en-F61-s1}{§ 1}. Let \(H = \Phi(F)\) be a polynomial in \(F\) that satisfies the equation \(H^2 = F\). Since the characteristic roots \(a,\penalty300  b,\penalty300  c,\penalty300  \ldots\) of \(F\) are all real and positive, the coefficients of \(\Phi(r)\) are all real. Hence \(H' = H_0\) is a \textsc{Hermit}ian form. In determining \(\Phi(r)\) one can take the signs of \(\sqrt{a},\penalty300  \sqrt{b},\penalty300  \sqrt{c} \ldots\) arbitrarily. If one chooses them all positive, then \(H\) becomes a positive form. Then \(H'\) and \(H'HH_0\) are also positive forms, and consequently the determinant of \(H'+H'HH_0 = H'(E+HH_0)\) is different from zero, and so is that of \(E+HH_0\). From this there follows, as above, the equation
\[HH_0 = E.\]
By the substitution \(H\) the form \(F\) goes over into
\[H'FH_0 = E\]
and hence the transformed substitutions
\[H^{-1}RH = H_0^{-1}R_0H_0,\]
which are real, are at the same time orthogonal.

\Head{\SecMark{F61-s3}{§ 3}§ 3.}
If the representation of the group \(\mathfrak{H}\) by the matrices \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots,\penalty300  R,\penalty300  \cdots\) is real or is equivalent to a real one, then the character \(\chi(R)\) corresponding to it is also real. For\FA{q-F61-3-1}
\[\chi(R) = \sum r_{\lambda\lambda}\tag{1.}\]
is the sum of the diagonal elements of the matrix \(R\) and has the same value for equivalent matrices \(P^{-1}RP\).

If, conversely, the character \(\chi(R)\) of a representation is real (that is, if the \(h\) values of \(\chi(R)\) are all real), it does not follow that any of the representations corresponding to it must be real. If the character \(\chi(R)\) is imaginary (that is, if the \(h\) values of \(\chi(R)\) are not all real), then by \Go{en-q-F61-3-1}{(1.)} none of the representations corresponding to it (which are equivalent to one another) can be real. Accordingly three cases are to be distinguished here:

I. A representation corresponding to the character \(\chi(R)\) is real.

II. The character \(\chi(R)\) is real, but no real representation corresponds to it.

III. \(\chi(R)\) is imaginary.

\NFolio{F61}{194}If the \(h\) matrices\FA{q-F61-3-2}
\[A, B, C, \cdots\tag{2.}\]
form a representation of \(\mathfrak{H}\), then the matrices\FA{q-F61-3-3}
\[A'^{-1}, B'^{-1}, C'^{-1}, \cdots\tag{3.}\]
also form a representation. For if, say, \(AB = C\), then also \(A'^{-1}B'^{-1} = C'^{-1}\). By the equation \(F^{-1}R'^{-1}F = R_0\) the representation \Go{en-q-F61-3-3}{(3.)} is equivalent to the representation \(A_0,\penalty300  B_0,\penalty300  C_0,\penalty300  \cdots\), the complex conjugate of \Go{en-q-F61-3-2}{(2.)}. If one of these two \emph{inverse} representations is irreducible, then so is the other. If the character \(\chi(R)\) corresponds to the first, then the \emph{inverse} character \(\chi(R^{-1})\) corresponds to the other (because conjugate matrices have the same diagonal elements). Now \(\chi(R)\) and \(\chi(R^{-1})\) are always complex conjugate quantities. So if \(\chi(R)\) is real, then \(\chi(R^{-1}) = \chi(R)\), and accordingly the two representations \Go{en-q-F61-3-2}{(2.)} and \Go{en-q-F61-3-3}{(3.)} are equivalent. There is thus a matrix \(G\) whose determinant does not vanish and which satisfies the \(h\) equations \(GRG^{-1} = R'^{-1}\). If one writes these in the form\FA{q-F61-3-4}
\[R'GR = G, \tag{4.}\]
then \(G\) can be regarded as a bilinear form that is transformed into itself by the \(h\) substitutions \(R\) of the group \(\mathfrak{H}\).

If, conversely, there is a bilinear form \(G\) that satisfies the \(h\) equations \Go{en-q-F61-3-4}{(4.)}, then \(GR = R'^{-1}G\). If the representation \Go{en-q-F61-3-2}{(2.)} is irreducible, the determinant of \(G\) must therefore be different from zero. This follows from the theorem (\emph{Neue Begründung der Theorie der Gruppencharaktere} \textup{[A New Foundation for the Theory of Group Characters]} \Go{en-F61-s2}{§ 2}, Sitzungsberichte 1905, p. 409):

\emph{Let \(X\) and \(X'\) be two irreducible group matrices of degrees \(f\) and \(f'\). If \(P\) is a constant matrix with \(f\) rows and \(f'\) columns for which the equation \(XP = PX'\) holds, then either \(P = 0\), or \(X\) and \(X'\) are equivalent, and \(P\) is a square matrix of degree \(f = f'\) of nonvanishing determinant.}

Therefore \(GRG^{-1} = R'^{-1}\), and consequently \(\chi(R) = \chi(R^{-1})\) is a real character.

If the representation under consideration is irreducible, there cannot be more than one bilinear form \(G\) that satisfies the conditions \Go{en-q-F61-3-4}{(4.)}. For if \(H = R'HR\) is a second one, then \(R(G^{-1}H) = (G^{-1}H)R\), and hence \(G^{-1}H = cE\), where \(c\) is a constant, and \(H = cG\). But now it follows from the equations \Go{en-q-F61-3-4}{(4.)}, by passing to the conjugate matrices, that \(R'G'R = G'\). Therefore \(G' = cG\), and if one takes the conjugate matrices, \(G = cG'\) and hence \(G = c^2G\), so that \(c = \pm 1\). The form \(G\) is thus either symmetric or alternating. If it is symmetric, it \NFolio{F61}{195}can be transformed into \(E\) by a (perhaps imaginary) substitution. By the theorem developed in \Go{en-F61-s1}{§ 1} the representation \Go{en-q-F61-3-2}{(2.)} is therefore equivalent to a real one. Conversely, when this is the case, there is a quadratic form \(G\) that admits the substitutions of \(\mathfrak{H}\). So if the character \(\chi(R)\) is real without a real representation of \(\mathfrak{H}\) corresponding to it, then \(G\) must be alternating, and conversely. Accordingly we have the following criterion for which of the three cases distinguished above occurs:

I. There is a symmetric bilinear form that admits the substitutions of \(\mathfrak{H}\).

II. There is an alternating form.

III. There is no form of this sort.

We will assign to the character \(\chi(R)\) a constant \(c\), the one that occurs in the equation \(G' = cG\); it is equal to \(+1\) in the first case, to \(-1\) in the second, and in the third case it is to be equal to \(0\). Thus to the \(k\) characters \(\chi^{(\varkappa)}(R)\) of the group \(\mathfrak{H}\) there correspond \(k\) constants \(c_\varkappa\). If \(c_\varkappa = -1\), then the degree \(f_\varkappa\) is always an even number, because an alternating determinant of odd order vanishes.

\Head{\SecMark{F61-s4}{§ 4}§ 4.}
Let \(U = (u_{\alpha\beta})\) be a matrix whose \(f^2\) elements \(u_{\alpha\beta}\) are independent variables. Then
\[\sum\limits_{R} R'UR = G\]
is a bilinear form that admits the \(h\) substitutions of \(\mathfrak{H}\). For we have
\[A'GA = \sum\limits_{R} (RA)'U(RA) = \sum\limits_{R} R'UR = G.\]
In the third case, therefore, \(G\) must vanish identically. Consequently
\[\sum\limits_{R} \sum\limits_{\alpha,\beta} r_{\alpha\gamma} u_{\alpha\beta} r_{\beta\delta} = 0\]
and hence
\[\sum\limits_{R} r_{\alpha\gamma} r_{\beta\delta} = 0.\]
Now the \(f^2\) quantities
\[\sum\limits_{\lambda} r_{\alpha\lambda} r_{\lambda\beta} = r^{(2)}_{\alpha\beta}\]
are the elements of the matrix \(R^2\). Therefore
\[\sum\limits_{R} R^2 = 0,\]
and because \(\chi(R)\) is the trace of \(R\),
\[\sum\limits_{R} \chi(R^2) = 0.\]
In every case \(G = cG'\), consequently
\[\sum\limits_{R} \sum\limits_{\alpha,\beta} r_{\alpha\gamma} u_{\alpha\beta} r_{\beta\delta} = c \sum\limits_{R} \sum\limits_{\alpha,\beta} r_{\alpha\delta} u_{\alpha\beta} r_{\beta\gamma},\]
\NFolio{F61}{196}hence
\[\sum\limits_{R} r_{\alpha\gamma} r_{\beta\delta} = c \sum\limits_{R} r_{\alpha\delta} r_{\beta\gamma}\tag{1.}\]
and in particular
\[\sum\limits_{R} r_{\varkappa\lambda} r_{\lambda\varkappa} = c \sum\limits_{R} r_{\varkappa\varkappa} r_{\lambda\lambda}.\]
Now
\[\sum\limits_{\varkappa} r_{\varkappa\varkappa} = \chi(R), \quad \sum\limits_{\varkappa,\lambda} r_{\varkappa\lambda} r_{\lambda\varkappa} = \sum\limits_{\varkappa} r^{(2)}_{\varkappa\varkappa} = \chi(R^2)\]
and accordingly
\[\sum\limits_{R} \chi(R^2) = c \sum\limits_{R} \chi(R)\chi(R).\]

But we have
\[\sum\limits_{R} \chi(R^{-1})\chi(R) = h, \tag{2.}\]
and if \(\psi\) is a character different from \(\chi\),
\[\sum\limits_{R} \psi(R^{-1})\chi(R) = 0. \tag{3.}\]
Hence in the third case
\[\sum\limits_{R} \chi(R)\chi(R) = 0,\]
but in the first two
\[\sum\limits_{R} \chi(R)\chi(R) = h.\]
Together with the equation above this gives, for all three cases, the relation
\[\sum\limits_{R} \chi(R^2) = ch, \tag{4.}\]
which determines the constant \(c\) corresponding to the character \(\chi(R)\).

The matrix \(\sum R^2\) commutes with every matrix of the group \(\mathfrak{H}\), and so is equal to\FA{q-F61-4-5}
\[\sum\limits_{R} R^2 = \frac{ch}{f} E. \tag{5.}\]
For we have
\[A^{-1}(\sum R^2)A = \sum (A^{-1}RA)^2 = \sum R^2,\]
because \(A^{-1}RA\) runs through the \(h\) matrices of the group \(\mathfrak{H}\) when \(R\) does. That matrix can therefore differ from \(E\) only by a constant factor, whose value is found by comparing the traces.

From equation \Go{en-q-F61-4-5}{(5.)} it follows that
\[\sum\limits_{R} AR^2 = \frac{ch}{f} A,\]
and from this, by comparing the traces,\FA{q-F61-4-6}
\[\sum\limits_{R} \chi(AR^2) = \frac{ch}{f} \chi(A). \tag{6.}\]

If in the sum
\[\sum\limits_{S} \chi^{(\varkappa)}(S^2) = c_\varkappa h\]
\NFolio{F61}{197}one takes together the terms for which \(S^2\) has the same value \(R\), one obtains
\[\sum\limits_{R} \zeta(R)\chi^{(\varkappa)}(R) = c_\varkappa h,\]
where \(\zeta(R)\) is the number of matrices \(S\) of \(\mathfrak{H}\) that satisfy the equation \(S^2 = R\). Solving these equations gives, since \(\zeta(R) = \zeta(R^{-1})\),\FA{q-F61-4-7}
\[\zeta(R) = \sum\limits_{\varkappa} c_\varkappa \chi^{(\varkappa)}(R). \tag{7.}\]

\emph{The number of solutions \(S\) of the equation \(S^2 = R\) is}
\[\zeta(R) = \sum\limits_{\varkappa} c_\varkappa \chi^{(\varkappa)}(R).\]

\emph{In this sum \(c_\varkappa = 0\) if \(\chi^{(\varkappa)}(R)\) is imaginary. But if the character \(\chi^{(\varkappa)}(R)\) is real, then \(c_\varkappa = +1\) or \(-1\), according as a real representation of the group corresponds to it or not.}

In particular the number \(m = \zeta(E)\) of solutions of the equation \(S^2 = E\) is equal to
\[m = \sum\limits_{\varkappa} c_\varkappa f_\varkappa, \tag{8.}\]
that is, equal to the excess of the sum of the degrees of the real representations over the sum of the degrees of the imaginary ones with real character. The latter sum is consequently always smaller than the former.

The formula \Go{en-q-F61-4-7}{(7.)} can also be derived from equation \Go{en-q-F61-4-6}{(6.)}. More generally,
\[h^{\mu-1} \sum\limits_{\lambda} \frac{c_\lambda^\mu}{f_\lambda^{\mu-2}}\tag{9.}\]
is the number of solutions of the equation
\[R_1^2 R_2^2 \cdots R_\mu^2 = E. \tag{10.}\]
In particular (for \(\mu = 2\)) the number of solutions of the equation \(R^2 = S^2\) is equal to \(h\) times the number of real characters.

\Head{\SecMark{F61-s5}{§ 5}§ 5.}
The calculations carried out in the preceding section can be replaced by the following argument (cf. \textsc{Molien}, \emph{Über die Invarianten der linearen Substitutionsgruppen} \textup{[On the Invariants of Linear Substitution Groups]}, Sitzungsberichte 1897): If\FA{q-F61-5-1}
\[x_\alpha = \sum\limits_{\varkappa} r_{\alpha\varkappa} y_\varkappa\tag{1.}\]
is the linear substitution whose matrix is \(R\), then
\[x_\alpha x_\beta = \sum\limits_{\varkappa,\lambda} r_{\alpha\varkappa} r_{\beta\lambda} y_\varkappa y_\lambda.\]
\NFolio{F61}{198}From the given substitution, which introduces the \(f\) new variables \(y_\alpha\) for the \(f\) variables \(x_\alpha\), there thus arises a new substitution\FA{q-F61-5-2}
\[x_{\alpha\beta} = \sum\limits_{\varkappa,\lambda} \frac{1}{2} (r_{\alpha\varkappa} r_{\beta\lambda} + r_{\alpha\lambda} r_{\beta\varkappa}) y_{\varkappa\lambda}, \tag{2.}\]
which introduces for the \(\frac{1}{2} f(f+1)\) variables \(x_{\alpha\beta} = x_{\beta\alpha}\) just as many new variables \(y_{\alpha\beta} = y_{\beta\alpha}\). The trace of this substitution is
\[\frac{1}{2} (\chi(R)\chi(R) + \chi(R^2)). \tag{3.}\]

Now if there is a quadratic form \(G = \sum a_{\alpha\beta} x_\alpha x_\beta\) that admits the substitution \Go{en-q-F61-5-1}{(1.)}, then \(\sum a_{\alpha\beta} x_{\alpha\beta}\) is a linear form that is transformed into itself by the substitution \Go{en-q-F61-5-2}{(2.)}, and conversely.

If the \(h\) substitutions \Go{en-q-F61-5-1}{(1.)} form a representation of the group \(\mathfrak{H}\), then the \(h\) new substitutions \Go{en-q-F61-5-2}{(2.)} also form such a representation. In the case under consideration the principal representation occurs in it, and only once, because there is no more than one quadratic form like \(G\). Consequently in this case\FA{q-F61-5-4}
\[\sum\limits_{R} \frac{1}{2} (\chi(R)\chi(R) + \chi(R^2)) = h. \tag{4.}\]

Furthermore, if
\[x'_\alpha = \sum\limits_{\varkappa} r_{\alpha\varkappa} y'_\varkappa\]
is the substitution \Go{en-q-F61-5-1}{(1.)}, written in other variables, then
\[x_\alpha x'_\beta - x_\beta x'_\alpha = \sum\limits_{\varkappa,\lambda} (r_{\alpha\varkappa} r_{\beta\lambda} - r_{\alpha\lambda} r_{\beta\varkappa}) (y_\varkappa y'_\lambda - y_\lambda y'_\varkappa).\]
In this way \Go{en-q-F61-5-1}{(1.)} gives rise to the substitution\FA{q-F61-5-5}
\[x_{\alpha\beta} = \sum\limits_{\varkappa,\lambda} (r_{\alpha\varkappa} r_{\beta\lambda} - r_{\alpha\lambda} r_{\beta\varkappa}) y_{\varkappa\lambda}\tag{5.}\]
of degree \(\frac{1}{2} f(f-1)\), whose trace is\FA{q-F61-5-6}
\[\frac{1}{2} (\chi(R)\chi(R) - \chi(R^2)). \tag{6.}\]

Now if there is an alternating form that admits the \(h\) substitutions \(R\), then the (composite) character \Go{en-q-F61-5-6}{(6.)} contains the principal character once and only once, and consequently in this case\FA{q-F61-5-7}
\[\sum \frac{1}{2} (\chi(R)\chi(R) - \chi(R^2)) = h. \tag{7.}\]
But if no bilinear form \(G\) admits the substitutions of \(\mathfrak{H}\), then each of the two sums just calculated has the value zero. Accordingly we have in general\FA{q-F61-5-8}
\[\sum\limits_{R} \chi(R^2) = ch. \tag{8.}\]

\NFolio{F61}{199}That there is no more than one bilinear form \(G\) satisfying the conditions \(R'GR = G\) need not be used in the above development. For if the sum \Go{en-q-F61-5-4}{(4.)} is equal to \(hp\) and \Go{en-q-F61-5-7}{(7.)} equal to \(hq\), then \(p + q = 1\), because \(\sum \chi(R)\chi(R) = h\), and consequently of the two positive integers \(p\) and \(q\) one is \(0\) and the other \(1\).

That the case \(c = -1\) occurs has already been shown directly on an earlier occasion (\emph{Über eine Klasse von endlichen Gruppen linearer Substitutionen} \textup{[On a Class of Finite Groups of Linear Substitutions]}, Sitzungsberichte 1903, p. 80), by the example of the quaternion group. This group of order \(h = 8\) contains 2 invariant elements \(E\) and \(F\). The square of each of the 6 other elements \(G\) is \(G^2 = F\), while \(F^2 = E\). Of the 5 irreducible representations of the group 4 are linear, the fifth quadratic. If \(\chi\) is the character of the latter, then \(\chi(E) = 2\), \(\chi(F) = -2\) and \(\chi(G) = 0\). Therefore
\[\sum\limits_{R} \chi(R^2) = 2\chi(E) + 6\chi(F) = -8 = -h,\]
and hence no real representation corresponds to this real character.

Other examples are provided by the (extended) groups of the tetrahedron, octahedron and icosahedron, whose characters are given in the paper \emph{\Go{en-F95}{Über die Composition der Charaktere einer Gruppe}}, Sitzungsberichte 1899, p. 339; the case \(c = -1\) occurs for the representation \Go{en-q-F61-5-4}{(4.)} of the tetrahedral group, the representations \Go{en-q-F61-5-5}{(5.)}, \Go{en-q-F61-5-6}{(6.)} and \Go{en-q-F61-5-7}{(7.)} of the octahedral group and the representations \Go{en-q-F61-5-5}{(5.)}, \Go{en-q-F61-5-6}{(6.)}, \Go{en-q-F61-5-7}{(7.)} and \Go{en-q-F61-5-8}{(8.)} of the icosahedral group. But these examples provide nothing essentially new, because all these groups contain the quaternion group.

That these groups contain representations of the second kind can also be concluded from the following theorem, which is easy to prove:

\emph{Every finite group that contains only one element of order \(2\) and has no character of the second kind is the direct product of a cyclic group of order \(2^n\) and a group of odd order.}

Conversely, a group that is such a direct product has no representation of the second kind.

\Head{\SecMark{F61-s6}{§ 6}§ 6.}
If \(R\) runs through the \(h\) elements of the group \(\mathfrak{H}\), then \(R^{-1}AR\) represents all the elements \emph{conjugate} to \(A\) (and each equally often). Now \((R^{-1}AR)^\mu = R^{-1}A^\mu R\). If, therefore,\FA{q-F61-6-1}
\[A, B, C, \cdots\tag{1.}\]
are the elements of a class (of conjugate elements), then\FA{q-F61-6-2}
\[A^\mu, B^\mu, C^\mu, \cdots\tag{2.}\]
\NFolio{F61}{200}are likewise all the elements of a class. Furthermore, if \(\mu\) is relatively prime to \(h\), then the elements \Go{en-q-F61-6-2}{(2.)} are also different from one another. In this case we call the two classes \Go{en-q-F61-6-1}{(1.)} and \Go{en-q-F61-6-2}{(2.)} \emph{conjugate.} If two classes are conjugate to a third, they are also conjugate to each other.

If, in particular, the two classes \Go{en-q-F61-6-1}{(1.)} and \Go{en-q-F61-6-2}{(2.)} are equal to each other, we say that the class \Go{en-q-F61-6-1}{(1.)} admits the substitution \((R, R^\mu)\). A class that admits the substitution \((R, R^{-1})\) is called a \emph{two-sided} class.

If \(\mu\) is relatively prime to \(h\), then \(R^\mu\) runs through the \(h\) elements of \(\mathfrak{H}\) when \(R\) does, only in a different order. Therefore the \(h\) values \(\chi(R^\mu)\) differ from the \(h\) values \(\chi(R)\) of a character \(\chi\) only in their arrangement. Now each single value \(\chi(R)\) is a polynomial with integer coefficients in a primitive \(h^{\mathrm{th}}\) root of unity \(\omega\), and \(\chi(R^\mu)\) arises from it when \(\omega\) is replaced by the (algebraically) conjugate number \(\omega^\mu\). But the \(h\) values \(\chi(R)\) can be defined as a solution of a certain system of algebraic equations with rational coefficients. Accordingly \(\chi(R^\mu) = \psi(R)\) satisfies the very same equations, and is consequently a character of \(\mathfrak{H}\). Two such characters we call \emph{conjugate.} If \(\psi(R) = \chi(R)\), we say that the character \(\chi(R)\) admits the substitution \((R, R^\mu)\). Then the following theorem holds:

\emph{The number of characters that admit the substitution \((R, R^\mu)\) is equal to the number of classes that have the same property.}

To prove this, we consider the sum
\[s = \sum\limits_{\varkappa} \sum\limits_{R} \chi^{(\varkappa)}(R^{-1}) \chi^{(\varkappa)}(R^\mu).\]
If the character \(\chi^{(\varkappa)}\) does not admit the substitution \((R, R^\mu)\), then \(\chi^{(\varkappa)}(R^\mu) = \chi^{(\lambda)}(R)\) is a character different from \(\chi^{(\varkappa)}\), and hence
\[\sum\limits_{R} \chi^{(\varkappa)}(R^{-1}) \chi^{(\varkappa)}(R^\mu) = \sum\limits_{R} \chi^{(\varkappa)}(R^{-1}) \chi^{(\lambda)}(R) = 0.\]
But if \(\chi^{(\varkappa)}\) admits that substitution, then this sum is equal to \(h\). Consequently \(s = hm\), where \(m\) is the number of characters that admit the substitution \((R, R^\mu)\).

Furthermore the sum
\[\sum\limits_{\varkappa} \chi^{(\varkappa)}(R^{-1}) \chi^{(\varkappa)}(R^\mu) = 0,\]
if \(R\) and \(R^\mu\) are not conjugate. But if they are, then that sum is equal to \(\frac{h}{h_R}\). It has the same value for each of the \(h_R\) elements of the class to which \(R\) belongs. This class admits the substitution \((R, R^\mu)\), and if one sums over the \(h_R\) elements of this class, \NFolio{F61}{201}one obtains \(\frac{h}{h_R} \cdot h_R = h\). Consequently \(s = hm'\), where \(m'\) is the number of classes that admit the substitution \((R, R^\mu)\). Accordingly \(m = m'\). In particular the following theorem holds:

\emph{The number of real characters of a group is equal to the number of two-sided classes.}

If both \(R\) and \(S\) run through the \(h\) elements of \(\mathfrak{H}\), then \(hm\) is the number of solutions of the equation \(SRS^{-1} = R^{-1}\). For this equation has a solution only if \(R\) belongs to a two-sided class. If \(R\) is one of the \(h_R\) elements of such a class, there are \(\frac{h}{h_R}\) elements that commute with \(R\), and just as many that transform \(R\) into the conjugate element \(R^{-1}\). If one puts for \(R\) in turn the \(h_R\) elements of such a class, one obtains \(\frac{h}{h_R} h_R = h\) solutions, and accordingly the equation \(SRS^{-1} = R^{-1}\) has \(hm\) solutions in all. If one replaces \(R\) by \(RS^{-1}\), that equation takes the shape
\[R^2 = S^2\tag{3.}\]
(cf. \Go{en-F61-s4}{§ 4}).

If the numbers of irreducible representations of \(\mathfrak{H}\) that correspond to the three cases distinguished in \Go{en-F61-s3}{§ 3} are denoted by \(k_1\), \(k_2\), \(k_3\), then
\[k_1 + k_2 + k_3 = k, \qquad k_1 + k_2 = m,\]
where \(k\) denotes the number of classes and \(m\) that of the two-sided classes. The individual values of these numbers we have not been able to find. The number \(k_3\) is always even, because to every imaginary character \(\chi(R)\) there corresponds the conjugate imaginary, or inverse, character \(\chi(R^{-1})\), which is different from it. The numbers \(k_2\) and \(k_3\) can vanish; \(k_1\) is always \(> 0\), because the principal character is of the first kind.

If \(h\) is odd, then \(m = 1\) and consequently \(k_1 = 1\), \(k_2 = 0\), \(k_3 = k - 1\), that is, all characters except the principal character are imaginary. As Mr. \textsc{Burnside} (Proc. of the London Math. Soc. vol. 33, p. 168) has remarked, this can also be derived directly from the equation
\[\sum\limits_{R} \chi(R) = 0\]
which holds for every character except the principal character. Since \(h\) is odd, only the principal element \(E\) satisfies the equation \(R^2 = E\), while otherwise \(R\) and \(R^{-1}\) are different; the above equation can therefore be written \NFolio{F61}{202}in the form
\[\chi(E) + \sideset{}{'}\sum (\chi(R) + \chi(R^{-1})) = 0\]
where the sum extends over only \(\frac{1}{2}(h-1)\) elements. Now if \(\chi(R)\) were real, we would have \(\chi(R^{-1}) = \chi(R)\) and hence
\[2 \sideset{}{'}\sum \chi(R) = -f.\]
Consequently \(\frac{1}{2} f\) would be an algebraic integer and therefore a rational integer, whereas \(f\), after all, is odd, being a divisor of \(h\).

But if \(h\) is even, then \(k_1 > 1\); there is thus at least one real representation of \(\mathfrak{H}\) besides the trivial one that corresponds to the principal character. This follows from the relation \(h = \sum f_\varkappa^2\). If one divides this sum into 3 parts, corresponding to the 3 kinds of representations, one obtains
\[h = \sum f_\alpha^2 + \sum f_\beta^2 + \sum f_\gamma^2.\]
In the third sum the terms are equal in pairs, because inverse characters have the same degree. In the second every single one of the numbers \(f_\beta\) is even. Therefore the first sum is even, and since \(f_0 = 1\) for the principal character, it must consist of at least two terms (and besides \(f_0\) at least one more of the numbers \(f_\alpha\) must be odd).

If \(\mu,\penalty300  \nu,\penalty300  \varrho,\penalty300  \cdots\) are several numbers relatively prime to \(h\), one can count the classes and the characters that admit the substitutions \((R, R^\mu)\), \((R, R^\nu)\), \((R,\penalty300  R^\varrho),\penalty300  \cdots\) simultaneously. But whether these two numbers agree we have not been able to fathom. From the above theorem, however, there follows yet another remarkable consequence:

Let \(\mu\) run through the \(p = \varphi(h)\) numbers that are relatively prime to \(h\); let \(p_\lambda\) be the number of substitutions \((R, R^\mu)\) that the \(\lambda\)\textsuperscript{th} class of \(\mathfrak{H}\) admits, and \(q_\mu\) the number of classes that admit a particular substitution \((R, R^\mu)\). Then \(\sum p_\lambda = \sum q_\mu\) is the number of pairs \((\lambda, \mu)\) that one obtains by combining the index \(\lambda\) of one of the \(k\) classes with the number \(\mu\) each time that the \(\lambda\)\textsuperscript{th} class admits the substitution \((R, R^\mu)\).

Likewise let \(p'_\lambda\) be the number of substitutions \((R, R^\mu)\) that the character \(\chi^{(\lambda)}(R)\) admits, and \(q'_\mu\) the number of characters that admit the substitution \((R, R^\mu)\). Then in the same way \(\sum p'_\lambda = \sum q'_\mu\).

Now by that theorem \(q_\mu = q'_\mu\) and hence \(\sum p_\lambda = \sum p'_\lambda\). Since the \(\lambda\)\textsuperscript{th} class admits \(p_\lambda\) substitutions \((R, R^\mu)\), this class is conjugate to \(\frac{p}{p_\lambda}\) different classes, and each of these \(\frac{p}{p_\lambda}\) classes likewise admits \(p_\lambda\) substitutions. The part of the sum \(\sum p_\lambda\) that refers to these \(\frac{p}{p_\lambda}\) classes \NFolio{F61}{203}is therefore equal to \(\frac{p}{p_\lambda} p_\lambda = p\). Hence the whole sum is equal to \(pl\), where \(l\) denotes the number of nonconjugate classes. Likewise \(\sum p'_\lambda = pl'\), where \(l'\) is the number of nonconjugate characters. Consequently \(l = l'\).

\emph{The number of nonconjugate classes is equal to the number of nonconjugate characters.}

This number is equal to the number of different representations of the group that are irreducible in the field of rational numbers.

\Head{\SecMark{F61-s7}{§ 7}§ 7.}
The results obtained so far can be generalized by assuming that there is a bilinear form \(G\) that is transformed by the substitutions of the group \(\mathfrak{H}\) into itself, multiplied by constant factors. The constants \(\eta_R\) that occur in the equations\FA{q-F61-7-1}
\[R'GR = \eta_R G\tag{1.}\]
have the property
\[\eta_R \eta_S = \eta_{RS}, \tag{2.}\]
and so form a linear character of \(\mathfrak{H}\). If the representation under consideration is irreducible, then the determinant of \(G\) must be different from zero, and when the linear character \(\eta_R = \eta(R)\) is given, there cannot be more than one bilinear form \(G\) that satisfies the conditions \Go{en-q-F61-7-1}{(1.)}. This form is accordingly either symmetric or alternating. Here, too, we set \(c = 1, -1\) or \(0\), corresponding to the three possible cases, so that \(G' = cG\).

If the form \(G\) is symmetric, it can be transformed into the principal form. Then
\[R'R = RR' = \eta_R E, \tag{3.}\]
and the substitution \(E + F\) then carries the matrix \(R\) over into a matrix \(S\) that satisfies the condition\FA{q-F61-7-4}
\[S = \eta_R S_0.\tag{4.}\]
Accordingly \(\frac{1}{\sqrt{\eta_R}} S\) is a real matrix.

If \(\chi(R)\) is the character of the representation under consideration, then \(\frac{1}{\sqrt{\eta_R}} \chi(R)\) is real and accordingly
\[\chi(R) = \eta_R \chi(R^{-1}). \tag{5.}\]

If, conversely, this condition is fulfilled, then there is a form \(G\) (and only one) that satisfies the condition \Go{en-q-F61-7-1}{(1.)}. So if this form \(G\) \NFolio{F61}{204}is alternating, there is no representation corresponding to the character \(\chi(R)\) in which \(\frac{1}{\sqrt{\eta_R}} R\) is real.

The condition \Go{en-q-F61-7-1}{(1.)} is satisfied by the form
\[G = \sum \eta(R^{-1}) R'UR. \tag{6.}\]
Considering it leads to the formula
\[\sum \eta(R^{-1}) \chi(R^2) = ch\tag{7.}\]
for the constant \(c\).

Let \(\zeta(R)\) be the sum
\[\zeta(R) = \sum\limits_{S} \eta(S) \qquad (S^2 = R) \tag{8.}\]
extended over the solutions \(S\) of the equation \(S^2 = R\). Then
\[\zeta(R) = \sum\limits_{\varkappa} c_\varkappa \chi^{(\varkappa)}(R). \tag{9.}\]

If \(\eta(R) = \vartheta(R)^2 = \vartheta(R^2)\) is the square of a linear character, then the results indicated here are only inessentially different from the earlier ones. For then \(\vartheta(R^{-1}) \chi(R)\) is a character of \(\mathfrak{H}\), and the matrices \(\vartheta(R^{-1}) R\) form a representation corresponding to it. But there are examples where this is not the case, such as the character \Go{en-q-F61-7-4}{(4.)} of the octahedral group mentioned in \Go{en-F61-s5}{§ 5}, for which \(G\) is alternating.

\Head{\SecMark{F61-s8}{§ 8}§ 8.}
The lemma used in \Go{en-F61-s3}{§ 3} can be generalized in the following way: Let \(X\) and \(X'\) be two group matrices of degrees \(n\) and \(n'\), and let \(P\) be a constant matrix for which the equation \(XP = PX'\) holds. If \(r\) is the rank of \(P\), set \(n - r = s\) and \(n' - r = t\). Now determine two matrices \(A\) and \(B\) of degrees \(n\) and \(n'\), whose determinants do not vanish, in such a way that the matrix \(APB = Q\) takes the shape
\[Q = \left(\begin{array}{cc} E_r & N_{rt} \\ N_{sr} & N_{st} \end{array}\right).\]
If one then sets
\[AXA^{-1} = X_1, \qquad B^{-1}X'B = X'_1,\]
one gets
\[X_1 Q = Q X'_1.\]
If one now writes \(X_1\) and \(X'_1\) in the forms
\[X_1 = \left(\begin{array}{cc} X_{rr} & X_{rs} \\ X_{sr} & X_{ss} \end{array}\right), \qquad X'_1 = \left(\begin{array}{cc} X'_{rr} & X'_{rt} \\ X'_{tr} & X'_{tt} \end{array}\right),\]
it follows that
\[\left(\begin{array}{cc} X_{rr} & N_{rt} \\ X_{sr} & N_{st} \end{array}\right) = \left(\begin{array}{cc} X'_{rr} & X'_{rt} \\ N_{sr} & N_{st} \end{array}\right).\]
\NFolio{F61}{205}Therefore, first of all, \(X_{sr} = 0\) and \(X'_{rt} = 0\), and accordingly both \(X\) and \(X'\) are reducible, except when \(r = n = n'\)\Rem{12}. But furthermore \(X_{rr} = X'_{rr}\). Since \(X_{sr} = 0\), \(X_{rr}\) is a constituent of \(X\), and consequently the two representations have a constituent of degree \(r\) in common.

If the group matrix is \(X = \sum R x_R\), then the \(h\) matrices \(R\) form a representation of the group \(\mathfrak{H}\). If \(F\) is a positive \textsc{Hermit}ian form belonging to it, then \(R'FR_0 = F\). If, in addition, the substitutions \(R\) transform into itself a bilinear form \(G\) of nonvanishing determinant, then \(R'GR = G\). Hence \(G^{-1}R'^{-1}G = R\) and \(F^{-1}R'^{-1}F = R_0\), and accordingly the two complex conjugate representations \(R\) and \(R_0\) are equivalent. Their irreducible constituents must consequently agree, and since for the constituents of \(R_0\) one can take the complex conjugates of those of \(R\), every irreducible constituent of the third kind must occur just as often as its complex conjugate. Let \(S\) be an irreducible representation of \(\mathfrak{H}\) that occurs \(g\) times in the given representation (by the matrices \(R\)). So if \(S\) is of the third kind, then \(S_0\) also occurs in it \(g\) times. But furthermore the following theorem holds:

\emph{The number \(g\) is even, first, if \(G\) is symmetric and \(S\) is of the second kind, and second, if \(G\) is alternating and \(S\) is of the first kind.}

Let the form \(G\) be symmetric, let the representation \(R\) be of degree \(n\), and the irreducible representation \(S\), contained in it exactly \(g\) times, of degree \(f\). Then \(R\) is equivalent to a decomposing representation
\[\left(\begin{array}{cc} P & 0 \\ 0 & Q \end{array}\right)\]
where \(P\) is a representation of degree \(fg\) that decomposes into \(g\) representations equivalent to \(S\), and \(Q\) a representation of degree \(n - fg\) that does not contain \(S\). If
\[\left(\begin{array}{cc} A & B \\ C & D \end{array}\right)\]
is the quadratic invariant into which \(G\) has gone over for this decomposing representation, then
\[\left(\begin{array}{cc} A & B \\ C & D \end{array}\right) \left(\begin{array}{cc} P & 0 \\ 0 & Q \end{array}\right) = \left(\begin{array}{cc} P'^{-1} & 0 \\ 0 & Q'^{-1} \end{array}\right) \left(\begin{array}{cc} A & B \\ C & D \end{array}\right).\]
Hence
\[BQ = P'^{-1}B.\]
Now the representation \(P'^{-1}\) is equivalent to the representation \(P_0\), and consequently, if \(S\) is of the second kind, also to the representation \(P\). Therefore the two representations \(Q\) and \(P'^{-1}\) have no constituent in common. By the principle developed above, that equation can therefore \NFolio{F61}{206}hold in no other way than with \(B = 0\). Likewise \(C = 0\). Therefore \(A\) is a quadratic form of nonvanishing determinant, which by the equation \(P'AP = A\) is transformed into itself by the substitutions \(P\).

The representation \(P\) has the shape
\[P = \left(\begin{array}{cccc} S & 0 & 0 & \cdots \\ 0 & S & 0 & \cdots \\ 0 & 0 & S & \cdots \\ \cdot & \cdot & \cdot & \cdots \end{array}\right).\]
Correspondingly let
\[A = (L_{\alpha\beta}) \qquad (\alpha, \beta = 1, 2, \cdots g),\]
where \(L_{\alpha\beta}\) denotes a matrix of degree \(f\). Then
\[S'L_{\alpha\beta}S = L_{\alpha\beta}.\]
Since the representation \(S\) is irreducible, there is, apart from a constant factor, only one bilinear form
\[M = (m_{\gamma\delta}) \qquad (\gamma, \delta = 1, 2, \cdots f),\]
that is transformed into itself by the substitutions \(S\), and since \(S\) is of the second kind, \(M = -M'\) is alternating. Accordingly \(L_{\alpha\beta} = l_{\alpha\beta}M\). But since the matrix \(A\) is symmetric, \(L_{\beta\alpha} = L'_{\alpha\beta}\) and hence \(l_{\beta\alpha} = -l_{\alpha\beta}\). By a well-known theorem of \textsc{Kronecker} the determinant of \(L\) is
\[|L| = |l_{\alpha\beta}|^f |m_{\gamma\delta}|^g.\]
Therefore the alternating determinant \(|l_{\alpha\beta}|\) of order \(g\) is different from zero, and consequently \(g\) is an even number. In exactly the same way one can prove the second part of the above theorem.

The theorem obtained in \Go{en-F61-s1}{§ 1} can now be extended to reducible groups:

\emph{Every finite group of orthogonal substitutions is equivalent to a real (orthogonal) group.}

Let the substitutions \(R\) of the group \(\mathfrak{H}\) be orthogonal, or, more generally, let them transform into itself a quadratic form \(G\) of nonvanishing determinant. Let \(S\) be an irreducible representation of \(\mathfrak{H}\) that is contained exactly \(g\) times in \(R\). Then, if the representation \(S\) is of the first kind, it can be assumed to be real. If it is of the second kind, then \(S\) is equivalent to \(S_0\) and \(g\) is even. Therefore these irreducible constituents of \(R\) can be chosen so that they can be combined into pairs of complex conjugates
\[T = \begin{pmatrix} S & 0 \\ 0 & S_0 \end{pmatrix} = \begin{pmatrix} U + iV & 0 \\ 0 & U - iV\end{pmatrix}.\]
\NFolio{F61}{207}The same holds for the representations of the third kind. If one now sets correspondingly
\[\sqrt{2}\, H = \begin{pmatrix} E & iE \\ iE & E \end{pmatrix},\]
then
\[H^{-1}TH = \begin{pmatrix} U & -V \\ V & U\end{pmatrix}\]
becomes real. If one chooses \(S\) so that \(S'S_0 = E\), then also \(T'T_0 = E\). Since likewise \(H'H_0 = E\), \(H^{-1}TH\) also has the same property, and so, because it is moreover real, it is orthogonal.

In the very same way the last theorem of \Go{en-F61-s2}{§ 2} can be extended.

\emph{Every finite group of substitutions that transform into itself an alternating form of nonvanishing determinant is equivalent to a group for which the \textsc{Hermit}ian form becomes equal to \(E\) and the alternating form equal to \(J\).}

We will call this form of the group its \emph{normal form}. We imagine the representation transformed so that it decomposes into nothing but irreducible parts \(S\). Each of these irreducible representations \(S\) we can assume to be \emph{unitary}, that is, such that \(S'S_0 = E\), or that the \textsc{Hermit}ian form belonging to it is the principal form \(E\). Furthermore, by \Go{en-F61-s2}{§ 2}, we can assume that the representations of the second kind already have the normal form. Finally we can suppose that the representations of the third kind are complex conjugate in pairs, and those of the first kind real. We can then unite each pair of complex conjugate representations of the third kind into one representation
\[T = \begin{pmatrix} S & 0 \\ 0 & S_0\end{pmatrix}\]
and by the second part of the above theorem we can proceed likewise with the representations of the first kind, except that then \(S_0 = S\); for the representations of the second kind we set \(T = S\). Now
\[\begin{pmatrix} 0 & -E \\ E & 0 \end{pmatrix} \begin{pmatrix} S & 0 \\ 0 & S_0 \end{pmatrix} = \begin{pmatrix} S_0 & 0 \\ 0 & S \end{pmatrix} \begin{pmatrix} 0 & -E \\ E & 0\end{pmatrix}\]
or
\[JT = T_0J\]
and since \(T'T_0 = E\),
\[T'JT = J.\]
In this way the representation decomposes into constituents \(T_1,\penalty300  T_2,\penalty300  T_3,\penalty300  \cdots\); let these transform the forms \(J_1,\penalty300  J_2,\penalty300  J_3,\penalty300  \ldots\) into themselves. The decomposable \NFolio{F61}{208}form
\[\begin{array}{cccc} J_1 & 0 & 0 & \cdot \\ 0 & J_2 & 0 & \cdot \\ 0 & 0 & J_3 & \cdot \\ \cdot & \cdot & \cdot & \cdot\end{array}\]
does not yet have exactly the same shape as \(J\), it is true, but it can be brought to it by interchanging the rows and correspondingly interchanging the columns, that is, by a real orthogonal substitution, which leaves the \textsc{Hermit}ian form \(E\) unchanged.

If the substitutions of \(\mathfrak{H}\) transform both a symmetric and an alternating form into themselves, then every constituent of the first kind and every one of the second kind occurs in the representation \(R\) an even number of times. The constituents \(S\) of the first kind can therefore be united in pairs into
\[T = \begin{pmatrix} S & 0 \\ 0 & S\end{pmatrix}.\]
Here one can assume that \(S\), and so also \(T\), is real and orthogonal. Every constituent of the second and third kind can be united with its complex conjugate into a real and orthogonal matrix
\[T = \begin{pmatrix} U & -V \\ V & U\end{pmatrix}.\]
In both cases we then have
\[JT = TJ\]
and, since \(T'T = E\), also
\[T'JT = J.\]
Accordingly there is a \emph{real} and orthogonal group, equivalent to the given one, whose substitutions transform \(J\) into itself.

\UnitStart{F62}{1}{1906b. Equivalence of Groups of Linear Substitutions}{1}
\Source{With Issai Schur. \emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1906, pp.~209–217}
\NFolio{F62}{209}\ChapTitle{On the Equivalence of Groups of Linear Substitutions}
\Center{By G. \textsc{Frobenius} and I. \textsc{Schur}.}
\ShortRule
A system \(\mathfrak{G}\) of finitely or infinitely many linear homogeneous substitutions in \(n\) variables will be called a \emph{group} in what follows if the product of any two substitutions of \(\mathfrak{G}\) is again contained in \(\mathfrak{G}\). It is thus not required that the determinants of the substitutions be different from zero, nor that every group contain a unit element \(E\) that satisfies the equations \(AE = EA = A\) for every substitution \(A\) of the group.

If a linear transformation of the variables (with nonvanishing determinant) turns \(\mathfrak{G}\) into \(\mathfrak{G}'\), we call \(\mathfrak{G}\) and \(\mathfrak{G}'\) \emph{equivalent} systems.

To each element \(R\) of the group \(\mathfrak{G}\) let there correspond one (and only one) substitution \(H_R\) of a second group \(\mathfrak{H}\), and to each substitution of \(\mathfrak{H}\) one or more substitutions of \(\mathfrak{G}\). If then the equation
\[H_R H_S = H_{RS}\]
holds for any two substitutions \(R\) and \(S\) of \(\mathfrak{G}\), we say that the group \(\mathfrak{H}\) is \emph{homomorphic} to the group \(\mathfrak{G}\). If, in particular, only one substitution of \(\mathfrak{G}\) corresponds to each substitution of \(\mathfrak{H}\), then \(\mathfrak{G}\) and \(\mathfrak{H}\) are called \emph{isomorphic} groups.

A system of substitutions \(\mathfrak{G}\) is called \emph{irreducible} if there is no system \(\mathfrak{G}'\) equivalent to it in which the matrix of coefficients of every substitution has the shape
\[\left(\begin{array}{cc} R & 0 \\ S & T \end{array}\right),\]
where the matrices \(R\) that correspond to the various substitutions of \(\mathfrak{G}'\) all have the same degree.

In a recent publication (Proceedings of the London Mathematical Society, Ser. 2, vol. 3, 1905, p. 430) Mr. \textsc{Burnside} has stated the following theorem, which is of fundamental importance for the theory of groups of linear substitutions:

\NFolio{F62}{210}“A group of linear substitutions \(A = (a_{\alpha\beta})\) in \(n\) variables is irreducible if and only if there is no linear homogeneous relation
\[\underset{\alpha,\beta}{\sum\nolimits_1^n} k_{\beta\alpha} a_{\alpha\beta} = 0\]
with constant coefficients \(k_{\beta\alpha}\) that is satisfied by the coefficients \(a_{\alpha\beta}\) of every substitution \(A\) of the group.”

In the present paper we wish to communicate an important generalization of \textsc{Burnside}'s theorem:

I. \emph{Let}
\[\mathfrak{A},\ \mathfrak{B},\ \mathfrak{C},\ \cdots\]
\emph{be \(r\) irreducible groups of linear substitutions that are homomorphic to a given group \(\mathfrak{G}\), and to the element \(R\) of \(\mathfrak{G}\) let there correspond in the groups \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\cdots\) the substitutions}
\[A = (a_{\alpha\beta}), \qquad B = (b_{\gamma\delta}), \qquad C = (c_{\varepsilon\eta}),\ \cdots\]
\emph{. If then no two of the groups \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\cdots\) are equivalent, there can be no linear homogeneous relation}
\[\sum\limits_{\alpha,\beta} k_{\beta\alpha} a_{\alpha\beta} + \sum\limits_{\gamma,\delta} l_{\delta\gamma} b_{\gamma\delta} + \sum\limits_{\varepsilon,\eta} m_{\eta\varepsilon} c_{\varepsilon\eta} + \cdots = 0\]
\emph{with constant coefficients \(k_{\beta\alpha}\), \(l_{\delta\gamma}\), \(m_{\eta\varepsilon}\), \(\cdots\) that is satisfied by the coefficients \(a_{\alpha\beta}\), \(b_{\gamma\delta}\), \(c_{\varepsilon\eta}\), \(\cdots\) of every \(r\) substitutions \(A\), \(B\), \(C\), \(\cdots\) that belong together.}

\Head{\SecMark{F62-s1}{§ 1}§ 1.}
For the sake of clarity we first give the proof of \textsc{Burnside}'s theorem here, in a somewhat modified form.

Suppose that the coefficients \(a_{\alpha\beta}\) of every substitution (matrix) \(A\) of the irreducible group \(\mathfrak{G}\) satisfy the relation\FA{q-F62-1-1}
\[\sum\limits_{\alpha,\beta} k_{\beta\alpha} a_{\alpha\beta} = 0, \tag{1.}\]
and denote the matrix \((k_{\alpha\beta})\) by \(K\). Equation \Go{en-q-F62-1-1}{(1.)} then says that the trace of the matrix \(KA\) is zero, that is, if we denote the trace of a matrix \(P\) by \(\chi(P)\),\FA{q-F62-1-2}
\[\chi(KA) = 0. \tag{2.}\]
Now among the various matrices \(K\) that satisfy these conditions let there be \(s\) in all that are linearly independent, say \(K_1\), \(K_2\), \(\cdots\), \(K_s\). Then every matrix \(K\) for which the equations \Go{en-q-F62-1-2}{(2.)} hold must be expressible as a linear homogeneous combination of \(K_1\), \(K_2\), \(\cdots\), \(K_s\). If we now think of the element \(A\) of \(\mathfrak{G}\) as fixed and take \(A'\) to be an arbitrary other substitution of \(\mathfrak{G}\), then, because \(AA'\) is also contained in \(\mathfrak{G}\), we have as well
\[\chi(KAA') = 0.\]
\NFolio{F62}{211}Hence the matrix \(KA\) has the same property as the matrix \(K\), and must therefore have the form \(\sum\limits_{\sigma=1}^{s} r_\sigma K_\sigma\), where the \(s\) constants \(r_1\), \(r_2\), \(\cdots\) \(r_s\) have completely determined values, because the matrices \(K_1\), \(K_2\), \(\cdots\) \(K_s\) are independent. In particular, let\FA{q-F62-1-3}
\[K_\varrho A = \sum\limits_{\sigma=1}^{s} r_{\varrho\sigma} K_\sigma \qquad (\varrho = 1, 2, \cdots, s). \tag{3.}\]
If we set
\[K_\varrho = (k^{(\varrho)}_{\alpha\beta}),\]
the \(s\) equations \Go{en-q-F62-1-3}{(3.)} stand for the \(sn^2\) equations\FA{q-F62-1-4}
\[\sum\limits_{\gamma=1}^{n} k^{(\varrho)}_{\alpha\gamma} a_{\gamma\beta} = \sum\limits_{\sigma=1}^{s} r_{\varrho\sigma} k^{(\sigma)}_{\alpha\beta}. \tag{4.}\]
Now denote the matrix
\[\left(\begin{array}{cccc} r_{11} & r_{12} & \cdots & r_{1s} \\ r_{21} & r_{22} & \cdots & r_{2s} \\ \dots & \dots & \dots & \dots \\ r_{s1} & r_{s2} & \cdots & r_{ss} \end{array}\right)\]
by \(R\) and the (rectangular) matrix
\[\left(\begin{array}{cccc} k^{(1)}_{\alpha 1} & k^{(1)}_{\alpha 2} & \cdots & k^{(1)}_{\alpha n} \\ k^{(2)}_{\alpha 1} & k^{(2)}_{\alpha 2} & \cdots & k^{(2)}_{\alpha n} \\ \dots & \dots & \dots & \dots \\ k^{(s)}_{\alpha 1} & k^{(s)}_{\alpha 2} & \cdots & k^{(s)}_{\alpha n} \end{array}\right)\]
by \(P_\alpha\). Then the equations \Go{en-q-F62-1-4}{(4.)} can also be written in the form\FA{q-F62-1-5}
\[P_\alpha A = R P_\alpha.\tag{5.}\]

We now use the following lemma (\emph{Neue Begründung der Theorie der Gruppencharaktere} \textup{[A New Foundation for the Theory of Group Characters]}, \Go{en-F62-s2}{§ 2}, Sitzungsberichte 1905, p. 406):

“If the matrices \(A\) of degree \(n\) form an irreducible system \(\mathfrak{G}\), and if \(P\) is a nonzero matrix with \(s\) rows and \(n\) columns which has the property that for every matrix \(A\) of \(\mathfrak{G}\)
\[PA = RP,\]
where \(R\) is a certain matrix of degree \(s\), then either the system \(\mathfrak{R}\) formed by the matrices \(R\) is reducible, or \(P\) is a square matrix of degree \(s = n\) with nonvanishing determinant. In that case, because \(R = PAP^{-1}\), the systems \(\mathfrak{R}\) and \(\mathfrak{G}\) are equivalent.”

For the case that the matrices \(R\) are all equal to \(0\), this theorem says that an equation of the form \(PA = 0\) cannot hold for the substitutions \(A\) of an irreducible system unless the matrix \(P\) is equal to \(0\). Nor can there be a nonzero matrix \(P\) that satisfies the equations \(AP = 0\).

\NFolio{F62}{212}Now suppose first that in our case the matrices \(R = (r_{\varrho\sigma})\) form an irreducible group \(\mathfrak{R}\). Since the \(s\) matrices \(K_1,\penalty300  K_2,\penalty300  \cdots,\penalty300  K_s\) are linearly independent, certainly not all \(n\) matrices \(P_\alpha\) can be equal to \(0\). By our lemma it therefore follows from the equations \Go{en-q-F62-1-5}{(5.)} that \(\mathfrak{R}\) must be a group equivalent to the group \(\mathfrak{G}\).

Now let the quantities \(v_{\varrho\sigma}\) be any \(s^2\) numbers subject to the condition that the determinant \(|v_{\varrho\sigma}|\) of the matrix \(V = (v_{\varrho\sigma})\) is different from zero. If we set
\[K'_\varrho = \sum\limits_{\sigma = 1}^{s} v_{\varrho\sigma} K_\sigma\]
and
\[R' = VRV^{-1} = (r'_{\varrho\sigma}),\]
we see at once that
\[K'_\varrho A = \sum\limits_{\sigma = 1}^{s} r'_{\varrho\sigma} K'_\sigma.\]
Hence in our argument the group \(\mathfrak{R}\) can be replaced by any group \(\mathfrak{R}'\) equivalent to it.

We can therefore also assume that the group \(\mathfrak{R}\), if it is irreducible, coincides with the group \(\mathfrak{G}\) equivalent to it, so that \(R = A\). The equations \Go{en-q-F62-1-5}{(5.)} then take the simpler form
\[P_\alpha A = A P_\alpha,\]
that is, \(P_\alpha\) commutes with \(A\). Now every matrix \(P\) that commutes with all substitutions of an irreducible group must have the form \(kE\), where \(E\) is the unit matrix and \(k\) a constant. Accordingly let \(P_\alpha = k_\alpha E\); then
\[k^{(\varrho)}_{\alpha\beta} = k_\alpha e_{\varrho\beta},\]
where \(e_{\varrho\beta}\) is equal to \(1\) or to \(0\) according as \(\varrho = \beta\) or \(\varrho \neq \beta\). Now since for every value of \(\varrho\)
\[\sum\limits_{\alpha, \beta} k^{(\varrho)}_{\beta\alpha} a_{\alpha\beta} = 0\]
is to hold, we get the \(n\) relations\FA{q-F62-1-6}
\[\sum\limits_{\beta = 1}^{n} a_{\varrho\beta} k_\beta = 0. \tag{6.}\]
But for these relations to hold, the \(n\) quantities \(k_1,\penalty300  k_2,\penalty300  \cdots k_n\) would have to be equal to \(0\). For if we denote the matrix
\[\left(\begin{array}{c} k_1 \\ k_2 \\ \dots \\ k_n \end{array}\right)\]
\NFolio{F62}{213}by \(F\), the system of equations \Go{en-q-F62-1-6}{(6.)} becomes identical with the equation \(AF = 0\), and consequently, by what was said earlier, we must have \(F = 0\).

Now let the group \(\mathfrak{R}\) be reducible. Since \(\mathfrak{R}\) can be replaced by any equivalent group, we can assume without loss of generality that each of the matrices \(R\) has the form
\[R = \left(\begin{array}{cc} S & 0 \\ T & U \end{array}\right),\]
where the matrices \(S\) either are zero or generate an irreducible group \(\mathfrak{S}\). If now, say,
\[S = \left(\begin{array}{cccc} s_{11} & s_{12} & \cdots & s_{1t} \\ s_{21} & s_{22} & \cdots & s_{2t} \\ \dots & \dots & \dots & \dots \\ s_{t1} & s_{t2} & \cdots & s_{tt} \end{array}\right),\]
then the first \(t\) of the equations \Go{en-q-F62-1-3}{(3.)} take the form
\[K_\varrho A = \sum\limits_{\sigma = 1}^{t} s_{\varrho\sigma} K_\sigma \qquad (\varrho = 1, 2, \cdots, t).\]
If the quantities \(s_{\varrho\sigma}\) are not all equal to \(0\), we conclude in exactly the same way as in the case treated first, where we supposed the group \(\mathfrak{R}\) itself to be irreducible, that the \(t\) matrices\FA{q-F62-1-7}
\[K_1, K_2, \cdots, K_t\tag{7.}\]
would have to be equal to \(0\). For the case that all the quantities \(s_{\varrho\sigma}\) vanish, the same follows directly from the equations
\[K_1 A = 0, \quad K_2 A = 0, \cdots, \quad K_t A = 0.\]
But since the matrices \Go{en-q-F62-1-7}{(7.)} are supposed to be linearly independent, we are led to a contradiction in each of the cases considered.

\Head{\SecMark{F62-s2}{§ 2}§ 2.}
We now turn to the proof of our Theorem I. Suppose that the groups \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots\) satisfy a relation\FA{q-F62-2-8}
\[\sum\limits_{\alpha, \beta} k_{\beta\alpha} a_{\alpha\beta} + \sum\limits_{\gamma, \delta} l_{\delta\gamma} b_{\gamma\delta} + \sum\limits_{\varepsilon, \eta} m_{\eta\varepsilon} c_{\varepsilon\eta} + \cdots = 0, \tag{8.}\]
and denote the matrices
\[(k_{\alpha\beta}), \; (l_{\gamma\delta}), \; (m_{\varepsilon\eta}), \cdots\]
by \(K,\penalty300  L,\penalty300  M,\penalty300  \cdots\). Then equation \Go{en-q-F62-2-8}{(8.)} says that the sum of the traces of the matrices
\[KA, \; LB, \; MC, \cdots\]
is to be equal to zero,
\[\chi(KA) + \chi(LB) + \chi(MC) + \cdots = 0.\]

\NFolio{F62}{214}This equation would have to hold for every system of \(r\) substitutions \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) that correspond to an element \(R\) of the group \(\mathfrak{G}\).

Now let the equations \Go{en-q-F62-2-8}{(8.)} have exactly \(s\) linearly independent solutions
\[k^{(\varrho)}_{\beta\alpha}, \; l^{(\varrho)}_{\delta\gamma}, \; m^{(\varrho)}_{\eta\varepsilon}, \cdots \qquad (\varrho = 1, 2, \cdots s).\]
Every other solution then has the form
\[k_{\beta\alpha} = \sum\limits_{\varrho = 1}^{s} r_\varrho k^{(\varrho)}_{\beta\alpha}, \qquad l_{\delta\gamma} = \sum\limits_{\varrho = 1}^{s} r_\varrho l^{(\varrho)}_{\delta\gamma}, \qquad m_{\eta\varepsilon} = \sum\limits_{\varrho = 1}^{s} r_\varrho m^{(\varrho)}_{\eta\varepsilon}, \cdots.\]

If we denote the matrices
\[(k^{(\varrho)}_{\alpha\beta}), \; (l^{(\varrho)}_{\gamma\delta}), \; (m^{(\varrho)}_{\varepsilon\eta}), \cdots\]
by \(K_\varrho,\penalty300  L_\varrho,\penalty300  M_\varrho,\penalty300  \cdots\), we therefore have
\[K = \sum\limits_{\varrho = 1}^{s} r_\varrho K_\varrho, \qquad L = \sum\limits_{\varrho = 1}^{s} r_\varrho L_\varrho, \qquad M = \sum\limits_{\varrho = 1}^{s} r_\varrho M_\varrho, \cdots.\]

Now let \(R\) be a fixed element and \(R'\) an arbitrary element of \(\mathfrak{G}\), to which the substitutions \(A',\penalty300  B',\penalty300  C',\penalty300  \cdots\) correspond in the groups \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots\). Then, since the groups \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots\) are after all supposed to be homomorphic to the group \(\mathfrak{G}\), the system of substitutions \(AA',\penalty300  BB',\penalty300  CC',\penalty300  \cdots\) corresponds to the element \(RR'\) of \(\mathfrak{G}\). Hence we must also have
\[\chi(KAA') + \chi(LBB') + \chi(MCC') + \cdots = 0.\]
But from this it follows that the matrices
\[KA, \; LB, \; MC, \cdots\]
have the same property as the matrices \(K,\penalty300  L,\penalty300  M,\penalty300  \cdots\) themselves. Hence it must also be possible to determine \(s^2\) quantities \(r_{\varrho\sigma}\) so that
\[K_\varrho A = \sum\limits_{\sigma = 1}^{s} r_{\varrho\sigma} K_\sigma, \qquad L_\varrho B = \sum\limits_{\sigma = 1}^{s} r_{\varrho\sigma} L_\sigma, \qquad M_\varrho C = \sum\limits_{\sigma = 1}^{s} r_{\varrho\sigma} M_\sigma, \cdots.\]

Now let the matrices \(R = (r_{\varrho\sigma})\) generate the group \(\mathfrak{R}\). We then conclude as in \Go{en-F62-s1}{§ 1} that the group \(\mathfrak{R}\) can be replaced by any group equivalent to it, and that there is no loss of generality in assuming \(\mathfrak{R}\) to be irreducible.

From the equations
\[K_\varrho A = \sum\limits_{\sigma = 1}^{s} r_{\varrho\sigma} K_\sigma\]
it now follows in exactly the same way as before that, if the matrices \(K_1,\penalty300  K_2,\penalty300  \cdots K_s\) are not all \(0\), the group \(\mathfrak{R}\) must be equivalent to the group \(\mathfrak{A}\). The same holds for the groups \(\mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots\). Now since no two of the groups \(\mathfrak{A},\penalty300  \mathfrak{B},\penalty300  \mathfrak{C},\penalty300  \cdots\) are supposed to be equivalent, \(\mathfrak{R}\) can be equivalent to at most one of these groups. Let this be, say, the group \(\mathfrak{A}\). Then we must have
\[L_\varrho = 0, \qquad M_\varrho = 0, \ldots.\]
\NFolio{F62}{215}But it then follows that the trace of the matrix \(AK_\varrho\) is equal to \(0\) for every element \(A\) of \(\mathfrak{A}\). Since \(\mathfrak{A}\) is irreducible, by \textsc{Burnside}'s theorem we must have \(K_\varrho = 0\) as well.

\Head{\SecMark{F62-s3}{§ 3}§ 3.}
Theorem I, just proved, has interesting consequences. First of all we get:

II. \emph{Two isomorphic irreducible groups \(\mathfrak{A}\) and \(\mathfrak{B}\) are equivalent if and only if any two substitutions \(A\) and \(B\) that correspond to each other have the same trace.}

For if, say,
\[A = (a_{\alpha\beta}) \quad , \qquad B = (b_{\gamma\delta}),\]
then the traces \(\chi(A)\) and \(\chi(B)\) of \(A\) and \(B\) are
\[\chi(A) = \sum\limits_{\alpha} a_{\alpha\alpha} \quad , \qquad \chi(B) = \sum\limits_{\gamma} b_{\gamma\gamma}.\]

Hence if
\[\chi(A) = \chi(B),\]
there is a linear homogeneous relation between the coefficients of any two corresponding substitutions of the two groups \(\mathfrak{A}\) and \(\mathfrak{B}\). But by Theorem I this is possible only if \(\mathfrak{A}\) and \(\mathfrak{B}\) are equivalent. And if they are, then, as is well known, the equation \(\chi(A) = \chi(B)\) always holds.

This argument can be generalized further.

Let \(\mathfrak{G}\) and \(\mathfrak{H}\) be two isomorphic groups of linear substitutions in \(m\) and \(n\) variables, so related to each other that the traces of any two corresponding substitutions \(G\) and \(H\) have the same value.

Then determine two matrices \(P\) and \(Q\) of degrees \(m\) and \(n\), with nonvanishing determinants, such that
\[G' = PGP^{-1} = \left(\begin{array}{cccc} G_{11} & 0 & \cdots & 0 \\ G_{21} & G_{22} & \cdots & 0 \\ \cdot & \cdot & \cdots & \cdot \\ G_{p1} & G_{p2} & \cdots & G_{pp} \end{array}\right), \quad H' = QHQ^{-1} = \left(\begin{array}{cccc} H_{11} & 0 & \cdots & 0 \\ H_{21} & H_{22} & \cdots & 0 \\ \cdot & \cdot & \cdots & \cdot \\ H_{q1} & H_{q2} & \cdots & H_{qq} \end{array}\right),\]
where the substitutions \(G_{\lambda\lambda}\) (or \(H_{\mu\mu}\)) that correspond to the various substitutions \(G\) and \(H\) either are all \(0\) or else, if this is not the case, generate an irreducible group. In this way let the irreducible groups\FA{q-F62-3-9}
\[\mathfrak{G}_1, \mathfrak{G}_2, \cdots, \mathfrak{G}_r \tag{9.}\]
correspond to the group \(\mathfrak{G}\), and the irreducible groups\FA{q-F62-3-10}
\[\mathfrak{H}_1, \mathfrak{H}_2, \cdots, \mathfrak{H}_s\tag{10.}\]
\NFolio{F62}{216}to the group \(\mathfrak{H}\). The groups \Go{en-q-F62-3-9}{(9.)} and \Go{en-q-F62-3-10}{(10.)} are then obviously homomorphic to the group \(\mathfrak{G}\). If, further, the substitution \(G_\lambda\) of the group \(\mathfrak{G}_\lambda\) belongs to \(G'\) and the substitution \(H_\mu\) of the group \(\mathfrak{H}_\mu\) to \(H'\), then
\[\begin{gathered} \chi(G') = \chi(G) = \sum\limits_{\lambda=1}^{r} \chi(G_\lambda), \\ \chi(H') = \chi(H) = \sum\limits_{\mu=1}^{s} \chi(H_\mu). \end{gathered}\]

We now assert that \(r = s\) and that the groups \Go{en-q-F62-3-10}{(10.)}, in a certain order, must be equivalent to the groups \Go{en-q-F62-3-9}{(9.)}.

Indeed, among the \(r + s\) groups \Go{en-q-F62-3-9}{(9.)} and \Go{en-q-F62-3-10}{(10.)} let there be \(k\) groups in all,
\[\mathfrak{R}_1, \mathfrak{R}_2, \cdots \mathfrak{R}_k,\]
no two of which are equivalent to each other. Let exactly \(p_\varkappa\) of the groups \Go{en-q-F62-3-9}{(9.)} and exactly \(q_\varkappa\) of the groups \Go{en-q-F62-3-10}{(10.)} be equivalent to the group \(\mathfrak{R}_\varkappa\). If \(R_\varkappa\) is the substitution that corresponds to the element \(G\) of the group \(\mathfrak{G}\) in the group \(\mathfrak{R}_\varkappa\) homomorphic to it, then
\[\begin{aligned} \chi(G) &= \sum\limits_{\varkappa} p_\varkappa \chi(R_\varkappa) \\ \chi(H) &= \sum\limits_{\varkappa} q_\varkappa \chi(R_\varkappa). \end{aligned}\]
Now since \(\chi(G) = \chi(H)\) is supposed to hold, we get the relation
\[\sum (p_\varkappa - q_\varkappa) \chi(R_\varkappa) = 0.\]

If now \(p_\varkappa - q_\varkappa = 0\) did not hold for some index \(\varkappa\), there would be a relation for the coefficients of every \(k\) substitutions of the \(k\) groups \(\mathfrak{R}_1,\penalty300  \mathfrak{R}_2,\penalty300  \cdots \mathfrak{R}_k\) that belong together, and by Theorem I such a relation cannot hold. Consequently we must always have \(p_\varkappa = q_\varkappa\), and with this our assertion is proved.

The assumptions made about the groups \(\mathfrak{G}\) and \(\mathfrak{H}\) are in any case satisfied when \(\mathfrak{H} = \mathfrak{G}\). In this way we get, in a somewhat more general form, the theorem first proved, by another route, by Mr. \textsc{Loewy} (Transactions of the American Mathematical Society, vol. 4, 1903, p. 44):

“Let \(\mathfrak{G}\) be a group of linear substitutions and \(\mathfrak{G}'\) a group equivalent to it in which the matrix of coefficients of every substitution has the form
\[\left(\begin{array}{ccccc} G_{11} & 0 & 0 & \cdots & 0 \\ G_{21} & G_{22} & 0 & \cdots & 0 \\ G_{31} & G_{32} & G_{33} & \cdots & 0 \\ \cdot & \cdot & \cdot & \cdots & \cdot \\ G_{p1} & G_{p2} & G_{p3} & \cdots & G_{pp} \end{array}\right),\]
where the matrices \(G_{\lambda\lambda}\) that correspond to the various substitutions of \(\mathfrak{G}'\) (for a definite \(\lambda\)) either are all \(0\) or generate \NFolio{F62}{217}an irreducible group. In this way let the irreducible groups \(\mathfrak{G}_1,\penalty300  \mathfrak{G}_2,\penalty300  \cdots \mathfrak{G}_s\) belong to the group \(\mathfrak{G}'\). If two equivalent irreducible groups are then regarded as not different from each other, the irreducible groups \(\mathfrak{G}_1,\penalty300  \mathfrak{G}_2,\penalty300  \cdots,\penalty300  \mathfrak{G}_s\) are, apart from their order, determined by the group \(\mathfrak{G}\) alone and independent of the choice of the group \(\mathfrak{G}'\).”

The groups \(\mathfrak{G}_1,\penalty300  \mathfrak{G}_2,\penalty300  \cdots,\penalty300  \mathfrak{G}_s\) are called the \emph{irreducible constituents} of the group \(\mathfrak{G}\).

If a group \(\mathfrak{G}'\) equivalent to the group \(\mathfrak{G}\) can be chosen so that for each of its substitutions the matrices
\[G_{21}, \; G_{31}, \; G_{32}, \; \cdots \; G_{p1}, \; G_{p2}, \; G_{p3}, \; \cdots \; G_{p,p-1}\]
are also equal to \(0\), then \(\mathfrak{G}\) is said to be a \emph{completely reducible} group.

The result we have reached can also be stated as follows:

III. \emph{Two isomorphic groups of linear substitutions in \(m\) and \(n\) variables contain the same irreducible constituents if and only if any two substitutions that correspond to each other have the same trace.}

If, in particular, \(m = n\) and \(\mathfrak{G}\) and \(\mathfrak{H}\) are completely reducible groups, then from the agreement of their irreducible constituents it also follows that the two groups are equivalent. Hence we get:

IV. \emph{Two completely reducible groups of linear substitutions in \(n\) variables are equivalent if and only if any two substitutions that correspond to each other have the same trace.}

\UnitStart{F63}{1}{1906c. The Law of Inertia of Quadratic Forms. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1906, pp.~657–663}
\NFolio{F63}{657}\ChapTitle{On the Law of Inertia of Quadratic Forms. II}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
For calculating the \emph{signature} \(S\) of a quadratic form \(F = \sum a_{\alpha\beta} x_\alpha x_\beta\) in \(n\) variables \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\), Mr. \textsc{Gundelfinger} developed the following rule: Let \(A_0 = 1\) and let \(A_\lambda\) be the determinant of the form
\[F_\lambda = \sum\limits_{\alpha, \beta}{}_1^\lambda\, a_{\alpha\beta} x_\alpha x_\beta.\]
If for the sake of simplicity we assume that \(A_n = A\) is different from zero, then the \(n\) variables can be arranged so that among the \(n+1\) quantities \(A_0, A_1 \cdots A_n\) no two successive ones vanish. If then \(s_\lambda = +1, -1\) or \(0\), according as \(A_\lambda\) is positive, negative or zero, we have
\[S = \sum\limits_{\alpha}{}_1^n\, s_{\alpha-1} s_\alpha. \tag{1.}\]
If \(s_\lambda = 0\), then \(s_{\lambda-1}\) and \(s_{\lambda+1}\) have opposite signs. Therefore \(s_{\lambda-1} s_\lambda + s_\lambda s_{\lambda+1} = 0\) even if \(s_\lambda\) is defined in any other way for \(A_\lambda = 0\).

In a paper \emph{Die symmetrischen Zahlensysteme und der Satz von \textsc{Sturm}} \textup{[Symmetric Number Systems and Sturm's Theorem]} in the Bulletin international de l'Académie des Sciences de Bohême, 1906, Mr. \textsc{Petr} shows how \(S\) can be calculated when arbitrarily many of the determinants \(A_1, \cdots A_{n-1}\) vanish. Let \(r_\lambda\) \((\leq \lambda)\) be the rank of \(A_\lambda\), \(r_0 = 0\), \(r_n = n\). The principal minors of order \(r_\lambda\) of \(A_\lambda\) cannot all vanish, and those different from zero all have the same sign \(s_\lambda\) \((s_0 = 1)\). Then\FA{q-F63-0-2}
\[S = \sum\limits_{\gamma}{}_1^n\, s_{\gamma-1} s_\gamma. \tag{2.}\]

But between the signs \(s_\lambda\), which Mr. \textsc{Petr} has defined in this ingenious way, there are, as he does not seem to have noticed, simple relations that, to begin with, allow his formula to be simplified considerably. For the difference \(r_\lambda - r_{\lambda-1}\) can have only one of the values 0, 1 or 2. If \(r_\lambda = r_{\lambda-1}\), then, as one sees immediately, \(s_\lambda = s_{\lambda-1}\). But if \(r_\lambda = r_{\lambda-1} + 2\), then always \(s_\lambda = -s_{\lambda-1}\). Only when \(r_\lambda = r_{\lambda-1} + 1\) can no relation between \(s_\lambda\) and \(s_{\lambda-1}\) \NFolio{F63}{658}be given. The case where \(r_\lambda = r_{\lambda-1}\) occurs just as often as the one where \(r_\lambda = r_{\lambda-1} + 2\). Therefore the corresponding terms of the sum \Go{en-q-F63-0-2}{(2.)} cancel in pairs, and we have
\[S = \sum s_{\alpha-1} s_\alpha \qquad (r_\alpha = r_{\alpha-1} + 1), \tag{3.}\]
where \(\alpha\) runs only through those of the indices \(1,\penalty300  2,\penalty300  \cdots n\) for which \(r_\alpha = r_{\alpha-1} + 1\). In this reduced form, however, Mr. \textsc{Petr}'s formula agrees term for term with Mr. \textsc{Gundelfinger}'s, if in the latter one strikes out the summands in which \(s_\lambda = 0\). Still, each of the two ways of looking at the formula has its particular merits.

My paper \emph{\Go{en-F42}{Über das Trägheitsgesetz der quadratischen Formen}}, Sitzungsberichte 1894, of which the present work is a continuation, I cite below as \emph{Tr}.

\Head{\SecMark{F63-s1}{§ 1}§ 1.}
A real quadratic form \(F = \sum a_{\alpha\beta} x_\alpha x_\beta\) in the \(n\) variables \(x_1, \cdots x_n\) can be brought by a real orthogonal substitution to the form
\[a_1 y_1^2 + \cdots + a_p y_p^2 - a_{p+1} y_{p+1}^2 - \cdots - a_{p+q} y_{p+q}^2,\]
where \(a_1,\penalty300  \cdots a_p,\penalty300  a_{p+1},\penalty300  \cdots a_{p+q}\) are \emph{positive} \((> 0)\) quantities. Then \(p + q = r\) is the \emph{rank} and \(p - q = S\) the \emph{signature} of \(F\). If \(\varepsilon\) is an infinitely small positive quantity, the form
\[F^+ = F + \varepsilon \sum x_\alpha^2\]
goes over by the same substitution into
\[(a_1 + \varepsilon) y_1^2 + \cdots + (a_p + \varepsilon) y_p^2 - (a_{p+1} - \varepsilon) y_{p+1}^2 - \cdots - (a_r - \varepsilon) y_r^2 + \varepsilon y_{r+1}^2 + \cdots + \varepsilon y_n^2,\]
and therefore has the signature
\[S^+ = S + (n - r). \tag{1.}\]
On the other hand, the signature of the form
\[F^- = F - \varepsilon \sum x_\alpha^2\]
is equal to
\[S^- = S - (n - r). \tag{2.}\]

Let
\[F_\lambda = \sum\limits_{\alpha, \beta}{}_1^\lambda\, a_{\alpha\beta} x_\alpha x_\beta,\]
let \(A_\lambda\) be the determinant of \(F_\lambda\), \(r_\lambda\) the rank and \(S_\lambda\) the signature of \(F_\lambda\). If then
\[F_\lambda^+ = F_\lambda + \varepsilon \sum\limits_{\alpha}{}_1^\lambda\, x_\alpha^2 , \qquad F_\lambda^- = F_\lambda - \varepsilon \sum\limits_{\alpha}{}_1^\lambda\, x_\alpha^2,\]
\NFolio{F63}{659}we have
\[S_\lambda^+ = S_\lambda + (\lambda - r_\lambda), \qquad S_\lambda^- = S_\lambda - (\lambda - r_\lambda). \tag{3.}\]
If in particular \(r_\lambda = \lambda\), that is, if the determinant \(A_\lambda\) is different from zero, then
\[S_\lambda^+ = S_\lambda^- = S_\lambda. \tag{4.}\]

Let \(s_\lambda\) be the sign of the determinant of the form \(F_\lambda^+\)
\[A_\lambda^+ = \begin{vmatrix} a_{11} + \varepsilon & \cdots & a_{1\lambda} \\ \cdot & \cdots & \cdot \\ a_{\lambda 1} & \cdots & a_{\lambda\lambda} + \varepsilon \end{vmatrix} = \varepsilon^\lambda + c_1 \varepsilon^{\lambda-1} + \cdots + c_\lambda.\]

If \(\varrho = r_\lambda\) is the rank of \(A_\lambda\), then \(c_\lambda = c_{\lambda-1} = \cdots = c_{\varrho+1} = 0\). On the other hand, the principal minors of order \(\varrho\) of \(A_\lambda\) are not all zero (\emph{Tr}. \Go{en-F42-s2}{§ 2}, Theorem 3). If \(\alpha,\penalty300  \beta,\penalty300  \cdots \vartheta\) is a system of \(\varrho\) different ones of the indices \(1,\penalty300  2,\penalty300  \cdots n\), and \(\varkappa,\penalty300  \lambda,\penalty300  \cdots \tau\) another, I set
\[\left| a \begin{matrix} \alpha\beta \cdots \vartheta \\ \varkappa\lambda \cdots \tau \end{matrix} \right| = \begin{vmatrix} a_{\alpha\varkappa} & a_{\alpha\lambda} & \cdots & a_{\alpha\tau} \\ a_{\beta\varkappa} & a_{\beta\lambda} & \cdots & a_{\beta\tau} \\ \cdot & \cdot & \cdots & \cdot \\ a_{\vartheta\varkappa} & a_{\vartheta\lambda} & \cdots & a_{\vartheta\tau} \end{vmatrix}.\]

Then, if \(\varrho\) is the rank of \(A_\lambda\),
\[\left| a \begin{matrix} \alpha\beta \cdots \vartheta \\ \alpha\beta \cdots \vartheta \end{matrix} \right| \cdot \left| a \begin{matrix} \varkappa\lambda \cdots \tau \\ \varkappa\lambda \cdots \tau \end{matrix} \right| = \left| a \begin{matrix} \alpha\beta \cdots \vartheta \\ \varkappa\lambda \cdots \tau \end{matrix} \right|^2,\]
because in a matrix of rank \(\varrho\) the determinants of order \(\varrho\) from \(\varrho\) definite rows are proportional to the corresponding determinants from \(\varrho\) other rows. Hence the principal minors of order \(\varrho\) of \(A_\lambda\) that are different from zero all have the same sign, and so does their sum \(c_\varrho\), and consequently, for an infinitely small \(\varepsilon\), so does the function
\[c_\varrho \varepsilon^{\lambda-\varrho} + c_{\varrho-1} \varepsilon^{\lambda-\varrho+1} + \cdots + c_1 \varepsilon^{\lambda-1} + \varepsilon^\lambda.\]
Accordingly, \(s_\lambda\) can also be defined as the common sign of all the principal minors of order \(r_\lambda\) of \(A_\lambda\) that are different from zero (\textsc{Petr}, p. 6).

In the same way one sees that the sign of the determinant of the form \(F_\lambda^-\) is equal to \((-1)^{\lambda-\varrho} s_\lambda\).

Among the determinants
\[A_0, A_1, \cdots A_n\tag{5.}\]
let
\[A_0, A_\alpha, A_\beta, A_\gamma, \cdots A_\varkappa, A_\lambda, \cdots A_\nu\]
be different from zero, while all the others, for example \(A_{\varkappa+1}, \cdots A_{\lambda-1}\), vanish. Then\FA{q-F63-1-6}
\[S = S_\alpha + (S_\beta - S_\alpha) + (S_\gamma - S_\beta) + \cdots + (S_\lambda - S_\varkappa) + \cdots + (S_n - S_\nu). \tag{6.}\]
\NFolio{F63}{660}Since \(A_\lambda\) is different from zero, \(S_\lambda^+ = S_\lambda^- = S_\lambda\). But for the form \(F_\lambda^+\) the determinants \(A_1^+, \cdots A_\lambda^+\) are all different from zero. Therefore, by \textsc{Jacobi}, the signature of \(F_\lambda^+\) is equal to
\[S_\lambda = S_\lambda^+ = s_0 s_1 + \cdots + s_{\varkappa-1} s_\varkappa + s_\varkappa s_{\varkappa+1} + \cdots + s_{\lambda-1} s_\lambda.\]

Consequently\FA{q-F63-1-7}
\[S_\lambda - S_\varkappa = S_\lambda^+ - S_\varkappa^+ = s_\varkappa s_{\varkappa+1} + \cdots + s_{\lambda-1} s_\lambda. \tag{7.}\]

In the same way we find
\[S_\lambda - S_\varkappa = S_\lambda^- - S_\varkappa^- = (-1)^{r_{\varkappa+1} - r_\varkappa - 1} s_\varkappa s_{\varkappa+1} + \cdots + (-1)^{r_\lambda - r_{\lambda-1} - 1} s_{\lambda-1} s_\lambda. \tag{8.}\]
Since \(A_\gamma\) arises from \(A_{\gamma-1}\) by the addition of a row and a column, \(r_\gamma - r_{\gamma-1}\) can have only one of the values 0, 1 or 2. Accordingly\FA{q-F63-1-9}
\[S_\lambda - S_\varkappa = \sum s_{\alpha-1} s_\alpha \qquad (r_\alpha = r_{\alpha-1} + 1), \tag{9.}\]
where \(\alpha\) runs only through those of the values \(\varkappa + 1\) to \(\lambda\) for which \(r_\alpha - r_{\alpha-1}\) is odd, and so equal to 1. On the other hand\FA{q-F63-1-10}
\[0 = \sum s_{\beta-1} s_\beta \qquad (r_\beta = r_{\beta-1} \text{ or } r_{\beta-1} + 2), \tag{10.}\]
where \(\beta\) runs only through those of the values \(\varkappa + 1\) to \(\lambda\) for which \(r_\beta - r_{\beta-1}\) is even, and so equal to 0 or 2.

If \(B\) is a principal minor of order \(r_{\beta-1}\) of \(A_{\beta-1}\) that is different from zero, and if \(r_\beta = r_{\beta-1}\), then \(B\) is also a principal minor of order \(r_\beta\) of \(A_\beta\) that is different from zero. Consequently \(s_\beta = s_{\beta-1}\). Further, \(r_\varkappa = \varkappa\) and \(r_\lambda = \lambda\), and hence
\[(r_{\varkappa+1} - r_\varkappa - 1) + (r_{\varkappa+2} - r_{\varkappa+1} - 1) + \cdots + (r_\lambda - r_{\lambda-1} - 1) = 0.\]
But a term \(r_\gamma - r_{\gamma-1} - 1\) of this sum can have only one of the values \(0, +1\) or \(-1\). Since the sum vanishes, as many of its terms are equal to \(+1\) as are equal to \(-1\). So if \(t\) of the differences \(r_\gamma - r_{\gamma-1}\) are equal to 0, then \(t\) of them are also equal to 2. The sum \Go{en-q-F63-1-10}{(10.)} consists of \(2t\) terms, each of which is equal to \(\pm 1\). For \(t\) of them \(r_\beta = r_{\beta-1}\), and so \(s_{\beta-1} s_\beta = +1\). The sum can therefore vanish only if the other \(t\) terms, for which \(r_\beta = r_{\beta-1} + 2\), have the value \(-1\).

\emph{If \(r_\beta = r_{\beta-1}\), then \(s_\beta = s_{\beta-1}\); but if \(r_\beta = r_{\beta-1} + 2\), then \(s_\beta = -s_{\beta-1}\).}

In particular \(r_{\varkappa+1} < \varkappa + 1\), and so, since \(A_\varkappa\) is different from zero, \(r_{\varkappa+1} = \varkappa = r_\varkappa\). On the other hand \(r_{\lambda-1} < \lambda - 1 = r_\lambda - 1\) and \(r_\lambda - r_{\lambda-1} \leq 2\), and so \(r_{\lambda-1} = r_\lambda - 2\). Therefore we always have
\[s_{\varkappa+1} = s_\varkappa, \quad s_{\lambda-1} = -s_\lambda; \quad r_{\varkappa+1} = r_\varkappa = \varkappa, \quad r_{\lambda-1} = r_\lambda - 2 = \lambda - 2. \tag{11.}\]

Accordingly, in the sum \Go{en-q-F63-1-7}{(7.)} the two terms \(s_\varkappa s_{\varkappa+1} + s_{\lambda-1} s_\lambda\) always cancel, and hence\FA{q-F63-1-12}
\[\begin{aligned} S_\lambda - S_\varkappa &= s_{\varkappa+1} s_{\varkappa+2} + s_{\varkappa+2} s_{\varkappa+3} + \cdots + s_{\lambda-3} s_{\lambda-2} + s_{\lambda-2} s_{\lambda-1} \\ &= s_\varkappa \; s_{\varkappa+2} + s_{\varkappa+2} s_{\varkappa+3} + \cdots + s_{\lambda-3} s_{\lambda-2} - s_{\lambda-2} s_\lambda. \end{aligned} \tag{12.}\]

\NFolio{F63}{661}\Head{\SecMark{F63-s2}{§ 2}§ 2.}
I now consider some special cases. If \(\lambda - \varkappa = 2\), then \(s_\varkappa = s_{\varkappa+1} = -s_{\varkappa+2}\), so that, as is well known, \(A_\varkappa\) and \(A_{\varkappa+2}\) have opposite signs, and we have
\[S_\lambda - S_\varkappa = 0 \qquad (\lambda - \varkappa = 2). \tag{1.}\]

If \(\lambda - \varkappa = 3\), then by \Go{en-q-F63-1-12}{(12.)}, \Go{en-F63-s1}{§ 1} \(S_\lambda - S_\varkappa = s_{\varkappa+1} s_{\varkappa+2}\), or, because \(s_{\varkappa+1} = s_\varkappa\) and \(s_{\varkappa+2} = -s_{\varkappa+3}\),
\[S_\lambda - S_\varkappa = -s_\varkappa s_{\varkappa+3} \qquad (\lambda - \varkappa = 3). \tag{2.}\]
I derived this formula in another way in \emph{Tr}. \Go{en-F42-s4}{§ 4}.

If \(\lambda - \varkappa = 4\), then by \Go{en-q-F63-1-12}{(12.)}, \Go{en-F63-s1}{§ 1}
\[S_\lambda - S_\varkappa = s_{\varkappa+2} (s_\varkappa - s_{\varkappa+4}) \qquad (\lambda - \varkappa = 4). \tag{3.}\]
So besides the signs \(s_\varkappa\) and \(s_\lambda = s_{\varkappa+4}\) of the determinants \(A_\varkappa\) and \(A_\lambda\), only the sign \(s_{\varkappa+2}\) remains to be calculated. Even that is unnecessary if \(s_\varkappa = s_\lambda\). This always happens when \(r_{\varkappa+2}\), which can have only the values \(\varkappa\) or \(\varkappa + 1\), is equal to \(\varkappa\). For then
\[s_\varkappa = s_{\varkappa+1} = s_{\varkappa+2} = -s_{\varkappa+3} = s_{\varkappa+4}.\]

If \(\lambda - \varkappa = 5\), then 4 cases are possible: we can have \(r_{\varkappa+2} = \varkappa\) or \(\varkappa + 1\), \(r_{\varkappa+3} = \varkappa + 1\) or \(\varkappa + 2\).

As the normal case I regard the one where
\[r_\gamma = \gamma - 1 \qquad (\gamma = \varkappa + 1, \cdots \lambda - 1),\]
where, that is, the differences \(r_\gamma - r_{\gamma-1}\) are all equal to 1 except the first and the last. Then the formula \Go{en-q-F63-1-12}{(12.)}, \Go{en-F63-s1}{§ 1}
\[S_\lambda - S_\varkappa = s_\varkappa s_{\varkappa+2} + s_{\varkappa+2} s_{\varkappa+3} - s_{\varkappa+3} s_{\varkappa+5} \qquad (\lambda - \varkappa = 5)\tag{4.}\]
cannot be simplified any further. But in each of the three other cases we find
\[S_\lambda - S_\varkappa = s_\varkappa s_{\varkappa+5} \qquad (\lambda - \varkappa = 5). \tag{5.}\]

If \(\lambda - \varkappa = 6\), then 9 cases are possible. The 8 cases that are not normal can be summed up as follows: We always have
\[S_\lambda - S_\varkappa = s_{\varkappa+2} (s_\varkappa + s_{\varkappa+6}), \qquad (r_{\varkappa+2} = \varkappa + 1), \tag{6.}\]
if \(r_{\varkappa+2} = \varkappa + 1\). Likewise
\[S_\lambda - S_\varkappa = s_{\varkappa+3} (s_\varkappa + s_{\varkappa+6}) \qquad (r_{\varkappa+3} = \varkappa + 1)\tag{7.}\]
and
\[S_\lambda - S_\varkappa = -s_{\varkappa+4} (s_\varkappa + s_{\varkappa+6}) \qquad (r_{\varkappa+4} = \varkappa + 3). \tag{8.}\]

One of these three cases always occurs. If, for example, \(r_{\varkappa+2} = \varkappa + 1\), \(r_{\varkappa+3} = \varkappa + 1\), \(r_{\varkappa+4} = \varkappa + 3\) at the same time, then each of the three formulas holds. If \(s_{\varkappa+6} = -s_\varkappa\), then (except in the normal case) we always have \(S_\lambda - S_\varkappa = 0\). \NFolio{F63}{662}This always happens when \(r_{\varkappa+2},\penalty300  r_{\varkappa+3},\penalty300  r_{\varkappa+4}\) have the values \(\varkappa,\penalty300  \varkappa,\penalty300  \varkappa + 2\) or \(\varkappa,\penalty300  \varkappa + 2,\penalty300  \varkappa + 2\), that is, when the differences \(r_\gamma - r_{\gamma-1}\) are all even.

If \(\lambda - \varkappa = 7\), then \(S_\lambda - S_\varkappa\) is equal to \(-s_\varkappa s_{\varkappa+7}\) in the 10 cases where only one of the differences \(r_\gamma - r_{\gamma-1} = 1\); it is an expression of three terms in the 10 cases where three of these differences are equal to 1, and one of five terms in the normal case.

In general, if \(\lambda - \varkappa\) is odd, and only one of the differences \(r_\gamma - r_{\gamma-1}\) is equal to 1, then
\[S_\lambda - S_\varkappa = (-1)^{\frac{1}{2}(\lambda - \varkappa - 1)} s_\varkappa s_\lambda, \tag{9.}\]
because half of the \(\lambda - \varkappa - 1\) other differences are equal to 2. (Cf. \emph{Tr}. \Go{en-F43-s8}{§ 8}.) But if \(\lambda - \varkappa\) is even, and only two of the differences \(r_\gamma - r_{\gamma-1}\) are equal to 1, say \(r_\alpha - r_{\alpha-1}\) and \(r_\beta - r_{\beta-1}\), then
\[S_\lambda - S_\varkappa = \pm s_\gamma \left( s_\lambda - (-1)^{\frac{1}{2}(\lambda - \varkappa)} s_\varkappa \right), \tag{10.}\]
where \(\gamma\) is one of the indices lying between \(\alpha\) and \(\beta - 1\).

Here I have considered only one term \(S_\lambda - S_\varkappa\) of the sum \Go{en-q-F63-1-6}{(6.)}, \Go{en-F63-s1}{§ 1}. If the rank \(r < n\), the last term \(S_n - S_\nu\) calls for a somewhat different treatment, which I do not go into here because of its slight practical importance.

\Head{\SecMark{F63-s3}{§ 3}§ 3.}
One can also reach these results by converting Mr. \textsc{Petr}'s formula directly into Mr. \textsc{Gundelfinger}'s. Let \(B_{r_\gamma}\) be a principal minor of order \(r_\gamma\) of \(A_\gamma\) that is different from zero. For \(\gamma = \varkappa + 1, \cdots \lambda\) these determinants can be chosen so that \(B_{r_{\gamma-1}}\) is contained in \(B_{r_\gamma}\). If \(r_\gamma = r_{\gamma-1}\), one can set \(B_{r_\gamma} = B_{r_{\gamma-1}}\). If \(r_{\gamma-1} = r\) and \(r_\gamma = r + 1\), then \(B_{r_{\gamma-1}} = B_r\) is a principal minor, different from zero, of \(A_{\gamma-1}\), and so also of \(A_\gamma\). Now we have the theorem (\emph{Tr}. \Go{en-F42-s2}{§ 2}):

\emph{If in a symmetric system the principal minor \(B\) of order \(r\) is different from zero, but all principal minors of orders \((r+1)\) and \((r+2)\) that contain \(B\) vanish, then all determinants of order \((r+1)\) vanish.}

Accordingly, the principal minors of orders \((r+1)\) and \((r+2)\) of \(A_\gamma\) that contain \(B_r\) cannot all vanish, since \(r + 1\) is the rank of \(A_\gamma\). But for the same reason all minors of order \((r+2)\) of \(A_\gamma\) vanish. Therefore the principal minors of order \((r+1)\) of \(A_\gamma\) that contain \(B_r\) cannot all vanish. Hence the determinant \(B_{r_\gamma} = B_{r+1}\) can be chosen so that it contains \(B_{r_{\gamma-1}} = B_r\).

\NFolio{F63}{663}Finally, let \(r_{\gamma-1} = r\) and \(r_\gamma = r + 2\). Then the principal minors \(B_{r+1}\) of order \((r+1)\) and \(B_{r+2}\) of order \((r+2)\) of \(A_\gamma\) that contain \(B_{r_{\gamma-1}} = B_r\) cannot all vanish. So if the \(B_{r+1}\) are all zero, there is a determinant \(B_{r+2} = B_{r_\gamma}\) different from zero. But if some \(B_{r+1}\) is different from zero, it follows, as in the previous case, that a determinant \(B_{r+2}\) that contains \(B_{r+1}\) is different from zero, because \(r + 2\) is the rank of \(A_\gamma\) and consequently all \(B_{r+3}\) vanish. Then \(B_r = B_{r_{\gamma-1}}\) is contained in \(B_{r+1}\), and so also in \(B_{r+2} = B_{r_\gamma}\).

Accordingly, one can determine the determinants\FA{q-F63-3-1}
\[B_{r_\varkappa} = A_\varkappa , \quad B_{r_{\varkappa+1}} = A_\varkappa , \quad B_{r_{\varkappa+2}} , \cdots \quad B_{r_{\lambda-1}} , \quad B_{r_\lambda} = A_\lambda\tag{1.}\]
one after the other so that each contains the preceding ones.

Now \(s_\beta\) is the sign of \(B_{r_\beta}\). So if \(r_\beta = r_{\beta-1}\), then \(B_{r_\beta} = B_{r_{\beta-1}}\), and so \(s_\beta = s_{\beta-1}\). But if \(r_{\beta-1} = r\) and \(r_\beta = r + 2\), let \(B_r = B\) and \(B_{r+2} = D\). Then \(D\) must contain the \(\beta\)th row of \(A_\beta\). For otherwise \(D = 0\), as a minor of order \((r+2)\) of \(A_{\beta-1}\). Let
\[B = \left| a \begin{matrix} \xi, \cdots \sigma \\ \xi, \cdots \sigma \end{matrix} \right| , \quad D = \left| a \begin{matrix} \xi, \cdots \sigma, \tau, \beta \\ \xi, \cdots \sigma, \tau, \beta \end{matrix} \right|\]
and
\[C = \left| a \begin{matrix} \xi \cdots \sigma, \tau \\ \xi \cdots \sigma, \tau \end{matrix} \right| , \quad C' = \left| a \begin{matrix} \xi \cdots \sigma \beta \\ \xi \cdots \sigma \tau \end{matrix} \right| , \quad C'' = \left| a \begin{matrix} \xi, \cdots \sigma, \beta \\ \xi, \cdots \sigma, \beta \end{matrix} \right|.\]
Then \(BD = CC'' - C'^2\).

As a minor of order \((r+1)\) of \(A_{\beta-1}\), \(C = 0\). Therefore \(B\) and \(D\) have opposite signs, and hence \(s_\beta = -s_{\beta-1}\).

In the series \Go{en-q-F63-3-1}{(1.)} it happens \(t\) times that two successive determinants are equal. If one always leaves out one of such a pair, one has struck out \(t\) determinants. Likewise it happens \(t\) times that the orders of two successive determinants \(B_{r_{\beta-1}} = B_r = B\) and \(B_{r_\beta} = B_{r+2} = D\) differ by 2. If one inserts \(C = B_{r+1} = 0\) between these, one has put in as many determinants as were left out.

But in this way one converts the series of determinants by means of which Mr. \textsc{Petr} defines the signs \(s_\gamma\) into the series of those that Mr. \textsc{Gundelfinger} uses for this purpose. So if in the latter's formula one leaves out \(s_{\lambda-1} s_\lambda + s_\lambda s_{\lambda+1}\) when \(A_\lambda = 0\), it agrees term for term with the formula \Go{en-q-F63-1-9}{(9.)} \Go{en-F63-s1}{§ 1}.

\UnitStart{F64}{1}{1907. A Fundamental Theorem of Group Theory. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1907, pp.~428–437}
\NFolio{F64}{428}\ChapTitle{On a Fundamental Theorem of Group Theory. II}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
In the first part of this paper (Sitzungsberichte 1903) I derived, in various forms, the following theorem:

\emph{The number of elements of a group that satisfy the equation \(X^n = A\) is divisible by the greatest common divisor of \(n\) and \(g\), if \(g\) is the number of elements of the group that commute with \(A\).}

This theorem can be generalized: the number of these elements \(X = R\) is replaced by the sum \(\sum \chi(R)\), where \(\chi\) is any character of the group \(\mathfrak{H}\). The theorem above then follows by choosing for \(\chi\) the principal character, which has the value \(1\) for every element \(R\).

I have not succeeded in proving this more general theorem with the same simple means as the special case treated before. For this I have to call on considerations of the kind that Mr. \textsc{Blichfeldt} (\emph{Transactions of the American Math. Soc. 1904, p. 465}) used to prove the special theorem.

The word \emph{character} can be taken here in the widest sense. For if the theorem holds for every \emph{simple} character, it also holds for every linear combination \(\chi\) of these characters whose coefficients are \emph{positive} or even \emph{negative} integers. In the former case I call \(\chi\) a \emph{composite} character, in the latter a character \emph{in the widest sense} or also an \emph{improper} character.

If \(A = E\) is the principal element, the new theorem can also be put into the following convenient form:

\emph{If \(n\) is a divisor of the order \(h\) of a group \(\mathfrak{H}\), and if we set \(\vartheta(R) = \frac{h}{n}\) when \(R^n = E\), but \(\vartheta(R) = 0\) when \(R^n = E\) does not hold, then \(\vartheta(R)\) is an (improper) character of \(\mathfrak{H}\).}

\Head{\SecMark{F64-s5}{§ 5}§ 5.}
In a finite group \(\mathfrak{H}\) of order \(h\) let \(R\) be an element of order \(r\). In the normal representation of the group by substitutions of \(h\) symbols, \(R\) appears as a permutation that \NFolio{F64}{429}breaks up into \(\frac{h}{r}\) cycles of \(r\) symbols each. The characteristic function of this substitution is \((1-x^r)^{\frac{h}{r}}\). For the \(r\) characteristic roots of a cyclic substitution of \(r\) symbols are the roots of the equation \(x^r = 1\). Hence if \((1-x^r)^{\frac{h}{r}}\) is expanded in powers of \(x\), then for every \(n\) the coefficient of \((-x)^n\) is a (composite) real character of \(\mathfrak{H}\), that is, an expression of the form \(\vartheta(R) = \vartheta(R^{-1}) = \sum c_\varkappa \chi^{(\varkappa)}(R) = \sum c_\varkappa \chi^{(\varkappa)}(R^{-1})\), where \(c_\varkappa\) \((\varkappa = 0,\penalty300  1,\penalty300  \cdots k-1)\) is a positive integer. (\emph{Über die Komposition der Charaktere einer Gruppe, \Go{en-F95-s2}{§ 2}; Sitzungsberichte 1899, p. 334.}) So if \(\chi(R)\) is any one of the \(k\) simple characters, then \(\sum\limits_{R} \chi(R)\vartheta(R) = \sum\limits_{\varkappa} c_\varkappa \left(\sum\limits_{R} \chi^{(\varkappa)}(R^{-1})\chi(R)\right) = ch\), where the positive integer \(c\) tells how often the character \(\chi(R)\) occurs in \(\vartheta(R)\). Consequently
\[\sum\limits_{R} \chi(R)(1-x^r)^{\frac{h}{r}} = h\Phi(x). \tag{1.}\]

Here \(\Phi(x)\) is a polynomial of degree \(h\) in \(x\), in which the coefficient of \((-x)^n\) is a (positive) integer. If \(\chi(R)\) is not the principal character, then \(\Phi(0) = 0\). Further, the first power of \(x\) occurs only in the term in which \(r = 1\), and hence has in \(\Phi(x)\) the coefficient \(-\chi(E) = -f\).

If \(r\) is a definite divisor of \(h\), then in the sum above \((1-x^r)^{\frac{h}{r}}\) is multiplied by
\[\sum \chi(R) = b_r,\]
where \(R\) runs through the elements of \(\mathfrak{H}\) whose order is equal to \(r\). If \(\mathfrak{H}\) contains no such element, we have to set \(b_r = 0\). Then
\[h\Phi(x) = \sum\limits_{r} b_r(1-x^r)^{\frac{h}{r}}, \tag{2.}\]
where \(r\) runs through the divisors of \(h\).

First I consider a special case: Let \(\mathfrak{H}\) be a cyclic group of order \(m\), formed by the powers of the element \(A\). Then \(\chi(A)\) is an \(m\)\textsuperscript{th} root of unity \(\varrho\), and if \(R = A^n\), then \(\chi(R) = \varrho^n\). If we denote the function \(\Phi(x)\) in this case by \(\Phi_m(x)\), then\FA{q-F64-5-3}
\[m\Phi_m(x) = \sum \mu_d(1-x^d)^{\frac{m}{d}}. \tag{3.}\]
Here \(d\) runs through the divisors of \(m\), and \(\mu_d\) is the quantity denoted above by \(b_d\). If \(\varrho\) is different from \(1\), the constant term of this function is\FA{q-F64-5-4}
\[\sum\limits_{d} \mu_d = 0. \tag{4.}\]
\NFolio{F64}{430}If one uses formula \Go{en-q-F64-5-3}{(3.)} for different values of \(m\), one must bear in mind that \(\mu_d\) depends not only on \(d\) but also on \(m\) and on \(\varrho\). But if one chooses for \(\varrho\) a \emph{primitive} \(m\)\textsuperscript{th} root of unity, then \(\mu_d\) is the sum of the primitive \(d\)\textsuperscript{th} roots of unity, and so is independent of \(m\) (and of \(\varrho\)). Hence formula \Go{en-q-F64-5-4}{(4.)} then holds for all values of \(m\) except \(m = 1\), where \(\Phi_1(x) = 1-x\) and \(\mu_1 = 1\). By setting \(m = 1,\penalty300  2,\penalty300  3,\penalty300  \cdots\) in it one after the other, one can calculate the quantities \(\mu_1,\penalty300  \mu_2,\penalty300  \mu_3,\penalty300  \cdots\) from it successively.

So if \(\varrho\) is taken to be a primitive \(m\)\textsuperscript{th} root of unity, \(\Phi_m(x)\) depends only on \(m\), but not on the choice of \(\varrho\). The coefficient of \(x\) in \(\Phi_m(x)\) is \(-f = -1\).

Accordingly, if \(d\) is a definite divisor of \(m\),
\[d\Phi_d(x) = \sum \mu_r(1-x^r)^s,\]
the sum extending over all solutions of the equation \(d = rs\). Hence if \(d\) runs through all divisors of \(m\), then
\[\sum d\Phi_d(x^{\frac{m}{d}}) = \sum \mu_r(1-x^{\frac{m}{s}})^s.\]
Here \(r\) and \(s\) run through all pairs of numbers whose product \(rs\) divides \(m\). For a definite \(s\), consequently, \(r\) runs through the divisors of \(\frac{m}{s}\), and therefore \(\sum \mu_r = 0\), except when \(\frac{m}{s} = 1\). Accordingly
\[\sum\limits_{d} d\Phi_d(x^{\frac{m}{d}}) = (1-x)^m \tag{5.}\]
where \(d\) runs through the divisors of \(m\).

I now return to the general investigation. As just shown,
\[(1-x^r)^{\frac{h}{r}} = \sum\limits_{t} t\Phi_t(x^{\frac{h}{t}}),\]
where \(t\) runs through the divisors of \(\frac{h}{r} = st\), and therefore
\[h\Phi(x) = \sum\limits_{r} b_r(1-x^r)^{\frac{h}{r}} = \sum\limits_{r,t} b_r t\Phi_t(x^{\frac{h}{t}}) = \sum\limits_{r,s} b_r \frac{h}{rs} \Phi_{\frac{h}{rs}}(x^{rs}),\]
where \(r\) and \(s\) run through all pairs of numbers whose product \(rs = n\) divides \(h\), or
\[h\Phi(x) = \sum\limits_{r,n} b_r \frac{h}{n} \Phi_{\frac{h}{n}}(x^n),\]
where \(n\) runs through the divisors of \(h\), and \(r\) through those of \(n\). So if we set
\[\sum\limits_{r} b_r = na_n,\]
where \(r\) runs through the divisors of \(n\), then\FA{q-F64-5-6}
\[\Phi(x) = \sum\limits_{n} a_n \Phi_{\frac{h}{n}}(x^n). \tag{6.}\]
\NFolio{F64}{431}Here \(n\) runs through the divisors of \(h\), and
\[na_n = \sum \chi(R) \qquad (R^n = E), \tag{7.}\]
where \(R\) runs through all elements of \(\mathfrak{H}\) whose order \(r\) divides \(n\), or which satisfy the equation \(R^n = E\).

If the sum \Go{en-q-F64-5-6}{(6.)} is expanded in powers of \(x\), all coefficients are integers. From this it is easy to conclude that the quantities \(a_n\) too are all rational integers. For to begin with, \(a_1 = f\), and \(a_h = 0\) except for the principal character, where \(a_h = 1\). Let
\[1, \cdots l, m, \cdots p, \cdots s, h\]
be the divisors of \(h\), arranged in order of magnitude. Suppose it has already been proved for \(n = 1, \cdots l\) that \(a_n\) is an integer. If we then strike out of that sum the terms that correspond to the values \(n = 1, \cdots l\) and to the value \(n = h\), the sum that is left,
\[a_m \Phi_{\frac{h}{m}}(x^m) + \cdots + a_p \Phi_{\frac{h}{p}}(x^p) + \cdots + a_s \Phi_{\frac{h}{s}}(x^s),\]
also has the property that in its expansion in powers of \(x\) all coefficients are integers. The power \(x^m\) occurs only in the first term and has the coefficient \(-a_m\). Consequently \(a_m\) is an integer.

\emph{If \(\chi(R)\) is a character of a group \(\mathfrak{H}\) of order \(h\), if \(n\) is a divisor of \(h\), and if \(R\) runs through the elements of \(\mathfrak{H}\) that satisfy the equation \(R^n = E\), then \(\sum \chi(R)\) is a rational integer divisible by \(n\).}

If we choose for \(\chi\) the character \(\chi^{(\varkappa)}\), let the (positive or negative) integer \(a_n\) be denoted by \(a_n^{(\varkappa)}\). Then
\[na_n^{(\varkappa)} = \sum\limits_{R} \chi^{(\varkappa)}(R) \qquad (R^n = E).\]
Let \(\varepsilon(E) = 1\), but \(\varepsilon(R) = 0\) if \(R\) is different from \(E\). Then we can also write
\[na_n^{(\varkappa)} = \sum\limits_{R} \varepsilon(R^n)\chi^{(\varkappa)}(R) \qquad (\varkappa = 0, 1, \cdots k-1),\]
where \(R\) runs through all \(h\) elements of \(\mathfrak{H}\). With the help of the bilinear relations that hold between the values of the \(k\) characters, these equations can be solved, and we get
\[\frac{h}{n} \varepsilon(R^n) = \sum\limits_{\varkappa} a_n^{(\varkappa)} \chi^{(\varkappa)}(R). \tag{8.}\]

\emph{If \(n\) is a divisor of \(h\), then \(\frac{h}{n} \varepsilon(R^n)\) is an (improper) character of \(\mathfrak{H}\).}

Or:

\NFolio{F64}{432}\emph{If \(n\) is a divisor of \(h\), we get an improper character \(\vartheta(R)\) of \(\mathfrak{H}\) by setting \(\vartheta(R) = \frac{h}{n}\) if \(R^n = E\), but \(\vartheta(R) = 0\) for all other elements.}

\Head{\SecMark{F64-s6}{§ 6}§ 6.}
In the derivation above I have avoided the use of arithmetical tools and have obtained the lemmas I used by group-theoretic considerations. Otherwise the proof can be carried out with the help of the well-known theorem:

Let \(\varphi(m)\) be a function that is uniquely defined for every value of the positive integer \(m\), and let\FA{q-F64-6-1}
\[f(m) = \sum \varphi(d), \tag{1.}\]
where \(d\) runs through all divisors of \(m\). Then conversely\FA{q-F64-6-2}
\[\varphi(m) = \sum \mu_d f\left(\frac{m}{d}\right). \tag{2.}\]
The numbers \(\mu_k\) that appear here are called the \emph{\textsc{Möbius} coefficients.} If \(k\) is divisible by a square \((> 1)\), then \(\mu_k = 0\), but if \(k\) is a product of \(\varkappa\) distinct prime factors, then \(\mu_k = (-1)^{\varkappa}\).

Conversely, the relation \Go{en-q-F64-6-1}{(1.)} follows from equation \Go{en-q-F64-6-2}{(2.)}. If, for example, \(f(1) = 1\), but \(f(m) = 0\) when \(m > 1\), then \(\varphi(m) = \mu_m\). Since \(f(m)\) is the sum of the \(m\)\textsuperscript{th} roots of unity, \(\mu_m\) is accordingly the sum of the primitive \(m\)\textsuperscript{th} roots of unity, and
\[\sum \mu_d = 0, \tag{3.}\]
if \(d\) runs through the divisors of a number \(m > 1\), but \(\mu_1 = 1\).

To make another application of the formulas above, let\FA{q-F64-6-4}
\[m\,\Phi_m(x) = \sum\limits_{d} \mu_d (1-x^d)^{\frac{m}{d}}. \tag{4.}\]
If we set
\[\varphi(m) = m\,\Phi_m(x^{\frac{1}{m}}), \qquad f(m) = (1-x^{\frac{1}{m}})^m,\]
the relation \Go{en-q-F64-6-2}{(2.)} holds, and therefore also \Go{en-q-F64-6-1}{(1.)}. Hence\FA{q-F64-6-5}
\[(1-x)^m = \sum\limits_{d} d\,\Phi_d(x^{\frac{m}{d}}). \tag{5.}\]
We have \(\Phi_1(x) = 1-x\), but if \(m > 1\), the constant term in \(\Phi_m(x)\) is \(0\), and the coefficient of \(x\) is equal to \(-1\). That all the other coefficients are integers too can be seen like this:

Let \(p^n\) be the highest power of the prime number \(p\) that divides \(m\). In the expansion of the sum \Go{en-q-F64-6-4}{(4.)} in powers of \(x\) all coefficients are then divisible by \(p^n\). For the sum consists of pairs of terms \NFolio{F64}{433}of the form
\[\pm\left[(1-x^r)^{p^n q} - (1-x^{pr})^{p^{n-1} q}\right],\]
where \(m = p^n q r\). Now
\[(1-x^r)^p \equiv 1-x^{pr} \pmod{p}\]
and consequently
\[(1-x^r)^{p^n q} \equiv (1-x^{pr})^{p^{n-1} q} \pmod{p^n}.\]

According to equation \Go{en-q-F64-6-5}{(5.)},
\[(1-x^r)^{\frac{h}{r}} = \sum\limits_{s} \frac{h}{rs} \Phi_{\frac{h}{sr}}(x^{rs}),\]
where \(s\) runs through the divisors of \(\frac{h}{r}\). For this we can also write\FA{q-F64-6-6}
\[(1-x^r)^{\frac{h}{r}} = \sum\limits_{n} \frac{h}{n}\,\varepsilon(R^n)\,\Phi_{\frac{h}{n}}(x^n), \tag{6.}\]
where \(n\) runs through the divisors of \(h\), and \(R\) is an element of order \(r\). For \(\varepsilon(R^n)\) is different from zero only when \(n = rs\) is divisible by \(r\). Since in the expansion of \((1-x^r)^{\frac{h}{r}}\) in powers of \(x\) every coefficient is a character of the group \(\mathfrak{H}\), it follows from this equation that \(\frac{h}{n}\,\varepsilon(R^n)\) is also a character of \(\mathfrak{H}\). For when \(n = 1\), \(h\,\varepsilon(R)\) is a character, the one that corresponds to the regular representation of the group (by permutations of \(h\) symbols),
\[h\,\varepsilon(R) = \sum\limits_{\varkappa} f_{\varkappa}\chi^{(\varkappa)}(R). \tag{7.}\]
When \(n = h\), \(\frac{h}{n}\,\varepsilon(R^n)\) is the principal character. Let
\[1, \cdots l, m, \cdots p, \cdots s, h\]
be the divisors of \(h\), and suppose it has been proved for \(n = 1, \cdots l\) that \(\frac{h}{n}\,\varepsilon(R^n)\) is a character. If we then take the terms in equation \Go{en-q-F64-6-6}{(6.)} that correspond to the values \(n = h\) and \(n = 1, \cdots l\) over to the left side, then in the expression that is left the coefficient of \(-x^m\) is equal to \(\frac{h}{m}\,\varepsilon(R^m)\), and consequently this is a character of \(\mathfrak{H}\).

If for a definite divisor \(n\) of \(h\)\FA{q-F64-6-8}
\[\frac{h}{n}\,\varepsilon(R^n) = \sum\limits_{\varkappa} a_{\varkappa}\chi^{(\varkappa)}(R), \tag{8.}\]
then conversely
\[\sum\limits_{R} \frac{h}{n}\,\varepsilon(R^n)\,\chi^{(\varkappa)}(R^{-1}) = h a_{\varkappa}\]
or
\[\sum\limits_{R} \varepsilon(R^n)\,\chi^{(\varkappa)}(R) = n a_{\varkappa}\]
\NFolio{F64}{434}or, written in another way,
\[n a_{\varkappa} = \sum\limits_{R} \chi^{(\varkappa)}(R) \qquad (R^n = E),\]
where the sum is to be extended over the solutions of the equation \(R^n = E\). If \(\chi^{(0)}\) is the principal character, \(n a_0\) is accordingly the number of solutions of the equation \(R^n = E\).

The numbers \(a_{\varkappa}\) belong to a definite divisor \(n\) of \(h\). If the numbers \(a'_{\varkappa}\) correspond to the divisor \(n'\) and the numbers \(a''_{\varkappa}\) to the divisor \(n''\), then
\[\frac{h}{n'}\,\varepsilon(R^{n'}) = \sum\limits_{\varkappa} a'_{\varkappa}\chi^{(\varkappa)}(R^{-1}), \qquad \frac{h}{n''}\,\varepsilon(R^{n''}) = \sum\limits_{\lambda} a''_{\lambda}\chi^{(\lambda)}(R)\]
and therefore
\[\frac{h^2}{n'n''}\,\varepsilon(R^{n'})\,\varepsilon(R^{n''}) = \sum\limits_{\varkappa,\lambda} a'_{\varkappa}a''_{\lambda}\chi^{(\varkappa)}(R^{-1})\chi^{(\lambda)}(R).\]
Now
\[\sum\limits_{R} \chi^{(\varkappa)}(R^{-1})\chi^{(\lambda)}(R) = 0\]
except for \(\varkappa = \lambda\), where this sum is equal to \(h\). Consequently
\[\frac{h}{n'n''} \sum\limits_{R} \varepsilon(R^{n'})\,\varepsilon(R^{n''}) = \sum\limits_{\varkappa} a'_{\varkappa}a''_{\varkappa}.\]

The sum on the left is equal to the number of elements \(R\) that satisfy both equations \(R^{n'} = E\) and \(R^{n''} = E\) at the same time, and so satisfy the equation \(R^n = E\), where \(n\) is the greatest common divisor of \(n'\) and \(n''\).

So if \(m = \frac{n'n''}{n}\) is the least common multiple of \(n'\) and \(n''\), then
\[\frac{h}{m} a_0 = \sum\limits_{\varkappa} a'_{\varkappa}a''_{\varkappa}\tag{9.}\]
and in particular
\[\frac{h}{n} a_0 = \sum\limits_{\varkappa} a_{\varkappa}^2. \tag{10.}\]

The necessary and sufficient condition for the \(n a_0\) solutions of the equation \(R^n = E\) to form a group is that the character \Go{en-q-F64-6-8}{(8.)} is a \emph{proper} one, that is, that the numbers \(a_{\varkappa}\) are all positive. Then either \(a_{\varkappa} = 0\) or \(a_{\varkappa} = a_0 f_{\varkappa}\).

\Head{\SecMark{F64-s7}{§ 7}§ 7.}
The other theorems that I developed in the first part of this paper can be generalized in a similar way:

\emph{If \(h\) is the order and \(\chi\) a character of a group \(\mathfrak{H}\) in which the elements \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) form an invariant system, and if \(R\) runs through the elements of \(\mathfrak{H}\) that satisfy one of the equations \(R^n = A\) or \(B\) or \(C \cdots\)}\emph{, \NFolio{F64}{435}then \(\sum \chi(R)\) is an algebraic integer that is divisible by the greatest common divisor of \(n\) and \(h\).}

Exactly as in \Go{en-F58-s4}{§ 4} one sees that it is enough to prove the theorem for the case where \(n = p^{\nu}\) is a power of a prime number \(p\). To begin with, let the invariant complex consist of only one invariant element \(A\) of order \(k\).

For \(A = E\) the theorem is proved above. If \(k\) is not divisible by \(p\), so that \(n = p^{\nu}\) is relatively prime to \(k\), let \(mn \equiv 1 \;\mathrm{mod.}\;k\). If then \(B = A^m\), we have \(B^n = A\). As a power of \(A\), \(B\) is an invariant element of \(\mathfrak{H}\). So if \(R^n = A\) and \(R = BS\), then \(S^n = E\), and conversely. Hence \(\sum \chi(S)\) is divisible by the greatest common divisor \(d\) of \(n\) and \(h\). But if \(\chi\) is a simple character, then (\emph{Über die Primfaktoren der Gruppendeterminante, \Go{en-F92-s12}{§ 12}, p. 1381, Sitzungsberichte 1896})
\[\chi(R) = \frac{1}{f} \chi(B)\chi(S),\]
where \(\frac{1}{f}\chi(B)\) is a root of unity. Therefore \(\sum \chi(R)\) is also divisible by \(d\).

If, secondly, \(k\) is divisible by \(p\), and if \(R^n = A\), then \(nk\) is the order of \(R\). For we have \(R^{nk} = E\); but if \(q\) is any prime number that divides \(nk\), and so also \(k\), then
\[R^{\frac{nk}{q}} = (R^n)^{\frac{k}{q}} = A^{\frac{k}{q}}\]
is different from \(E\). I now divide the solutions of the equation \(R^n = A\) into classes, counting two solutions in the same class if each is a power of the other. If \(l \equiv 1 \pmod{k}\), then \((R^l)^n = A^l = A\). Conversely, for a power of \(R\), \(S = R^l\), to satisfy the equation \(S^n = A\), we must have \(l \equiv 1 \pmod{k}\). But then \(l\) is relatively prime to \(nk\), and therefore \(m\) can be determined so that \(lm \equiv 1 \pmod{nk}\) and consequently \(R = S^m\). The part of the sum \(\sum \chi(R)\) that extends over the solutions of one class is therefore equal to
\[\sigma = \sum\limits_{\lambda}{}_{0}^{n-1} \chi(R^{1+\lambda k}).\]
The powers of \(R\) form a cyclic group \(\mathfrak{R}\) of order \(nk\). For this group too \(\chi\) is a character. If \(\vartheta\) is one of the simple characters of \(\mathfrak{R}\) of which \(\chi\) is composed, then \(\vartheta(R) = \varrho\) is an \((nk)\)th root of unity. Hence
\[\sum\limits_{\lambda} \vartheta(R^{1+\lambda k}) = \varrho \sum\limits_{\lambda} \varrho^{\lambda k},\]
and so is equal to \(\varrho n\) or \(0\) according as \(\varrho^k = 1\) or not. Therefore \(\sigma\) is divisible by \(n\), and so is \(\sum \chi(R)\), extended over all solutions of the equation \(R^n = A\).

\NFolio{F64}{436}If \(A\) is any element of \(\mathfrak{H}\), the elements of \(\mathfrak{H}\) that commute with \(A\) form a group \(\mathfrak{G}\) of order \(g\), in which \(A\) is an invariant element. Every element \(R\) of \(\mathfrak{H}\) that satisfies the equation \(R^n = A\) commutes with \(A\), and so belongs to the group \(\mathfrak{G}\). A character \(\chi\) of \(\mathfrak{H}\) is also a character of \(\mathfrak{G}\). So if \(R\) runs through the solutions of the equation \(R^n = A\), then, as just shown, \(\sigma = \sum \chi(R)\) is divisible by the greatest common divisor \(d\) of \(n\) and \(g\).

If \(B = P^{-1}AP\) is an element of \(\mathfrak{H}\) conjugate to \(A\), and if \(R\) runs through the solutions of the equation \(R^n = A\), then \(S = P^{-1}RP\) runs through the solutions of the equation \(S^n = B\). A character \(\chi\) has the same value \(\chi(R) = \chi(S)\) for conjugate elements. If \(A,\penalty300  B,\penalty300  C \cdots\) are the \(\frac{h}{g}\) elements of \(\mathfrak{H}\) that are conjugate to \(A\), and if \(R\) now runs through the elements of \(\mathfrak{H}\) that satisfy one of the equations \(R^n = A\) or \(R^n = B\) or \(R^n = C, \cdots\), then \(\sum \chi(R) = \frac{h}{g}\sigma\), and so is divisible by \(\frac{h}{g}d\), the greatest common divisor of \(h\) and \(n\frac{h}{g}\), and so also divisible by the greatest common divisor of \(h\) and \(n\).

\emph{If \(\chi\) is a character of the group \(\mathfrak{H}\), if \(R\) runs through the elements of the group that satisfy the equation \(R^n = A\), and if \(g\) is the number of elements of \(\mathfrak{H}\) that commute with \(A\), then \(\sum \chi(R)\) is an algebraic integer that is divisible by the greatest common divisor of \(n\) and \(g\).}

\Head{\SecMark{F64-s8}{§ 8}§ 8.}
The sum extended over the solutions of the equation \(S^n = R\),
\[\sum\limits_{S} \chi(S) = \vartheta(R) \qquad (S^n = R),\tag{1.}\]
is an improper character of \(\mathfrak{H}\). For, to begin with, \(\chi(R^n) = \eta(R)\) is such a character: a character of degree \(f\) is a sum of \(f\) roots of unity
\[\chi(R) = \varrho_1 + \varrho_2 + \cdots + \varrho_f,\]
which are individually determined by the fact that for every \(n\)
\[\chi(R^n) = \varrho_1^n + \varrho_2^n + \cdots + \varrho_f^n = \sigma_n.\]
Now the elementary symmetric functions of \(\varrho_1,\penalty300  \varrho_2,\penalty300  \cdots \varrho_f\) are (composite) characters of \(\mathfrak{H}\). (\emph{Über die Komposition der Charaktere einer Gruppe, \Go{en-F95-s2}{§ 2}; Sitzungsberichte 1899.}) But the power sum \(\sigma_n\) is a polynomial with integer coefficients in these expressions, and therefore likewise a character (in the widest sense).

\NFolio{F64}{437}For a given \(n\) we thus have
\[\chi^{(\lambda)}(R^n) = \sum\limits_{\varkappa} c_{\varkappa\lambda}\chi^{(\varkappa)}(R) \qquad (\varkappa, \lambda = 0, 1 \cdots k-1), \tag{2.}\]
where the coefficients \(c_{\varkappa\lambda}\) are (positive or negative) integers; and in fact
\[hc_{\varkappa\lambda} = \sum\limits_{S} \chi^{(\varkappa)}(S)\chi^{(\lambda)}(S^{-n}).\]

In this sum I collect the terms in which \(S^n\) has one and the same value \(R\). Let
\[\sum\limits_{S} \chi^{(\varkappa)}(S) = \vartheta^{(\varkappa)}(R) \qquad (S^n = R).\]
Then
\[hc_{\varkappa\lambda} = \sum\limits_{R} \vartheta^{(\varkappa)}(R)\chi^{(\lambda)}(R^{-1})\]
and therefore
\[\vartheta^{(\varkappa)}(R) = \sum\limits_{\lambda} c_{\varkappa\lambda}\chi^{(\lambda)}(R). \tag{3.}\]
The value \(\vartheta(R)\) is divisible by the greatest common divisor of \(n\) and \(\frac{h}{h_R}\), if \(h_R\) is the number of elements conjugate to \(R\), and so \(\frac{h}{h_R}\) the number of elements of \(\mathfrak{H}\) that commute with \(R\). The quantities \(h_R\vartheta(R)\) are all divisible by the greatest common divisor of \(n\) and \(h\).

\UnitStart{F65}{1}{1908. Matrices with Positive Elements}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1908, pp.~471–476}
\NFolio{F65}{471}\ChapTitle{On Matrices with Positive Elements}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
If the elements of a matrix are all real and positive, then its characteristic determinant and the minors of that determinant have some remarkable properties. The most important of them were discovered by Mr. \textsc{Oskar Perron}, who derived them in two memoirs, \emph{Grundlagen für eine Theorie der \textsc{Jacobi}schen Kettenbruchalgorithmen} \textup{[Foundations for a Theory of Jacobi's Continued Fraction Algorithms]} and \emph{Zur Theorie der Matrices} \textup{[On the Theory of Matrices]}, in volume 64 of the \emph{Mathematische Annalen}. As he himself points out, he was able to carry out the proof only by using limit arguments. I have succeeded in avoiding these, in simplifying the proofs, and in completing the theorems on some points.

\Head{\SecMark{F65-s1}{§ 1}§ 1.}
\emph{If the elements of a matrix \(A\) are all real and positive, its characteristic equation has a root \(r\) that is real, positive, simple, and greater in absolute value than every other root. If \(s \geq r\), the elements of the adjoint matrix of \(sE - A\) are all positive.}

Let the elements \(a_{\varkappa\lambda}\) of the matrix \(A\) of degree \(n\) all be positive \((> 0)\). I denote the determinant \(|sE - A|\) by \(\varphi(s)\) or \(A(s)\), and the minor of order \((n-1)\) complementary to the element \(se_{\varkappa\lambda} - a_{\varkappa\lambda}\) by \(A_{\lambda\varkappa}(s)\).

I assume that the assertion has already been proved for a matrix whose degree is \(< n\). If then \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \nu\) are the numbers \(1,\penalty300  2,\penalty300  3,\penalty300  \cdots n\) in any arrangement, and if
\[B(s) = A_{\alpha\alpha}(s) = \begin{vmatrix} -a_{\beta\beta} + s & \cdots & -a_{\beta\nu} \\ \cdot & \cdots & \cdot \\ -a_{\nu\beta} & \cdots & -a_{\nu\nu} + s \end{vmatrix},\]
then the equation \(B(s) = 0\) has a root \(q\) that is positive, simple, and greater in absolute value than every other root. Further, the minor \(B_{\lambda\varkappa}(s)\) of order \((n-2)\) that is complementary to the element \(se_{\varkappa\lambda} - a_{\varkappa\lambda}\) in \(B(s)\) is positive \((> 0)\) if \(s \geq q\).

\NFolio{F65}{472}Now
\[A(s) = (s - a_{\alpha\alpha}) B(s) - \sum\limits_{\varkappa, \lambda} a_{\alpha\varkappa} a_{\lambda\alpha} B_{\varkappa\lambda}(s),\]
where \(\varkappa\) and \(\lambda\) run through the values \(\beta,\penalty300  \gamma,\penalty300  \cdots \nu\). Since \(B(q) = 0\) and \(B_{\varkappa\lambda}(q) > 0\), we have \(A(q) < 0\). Consequently the equation \(A(s) = 0\) has a positive root that is \(> q\). If \(r\) is the greatest root of this kind, then \(r > q\) for every value of \(\alpha\). So if \(s \geq r\), then \(s > q\), and therefore \(A_{\alpha\alpha}(s) > 0\). Let
\[C(s) = \begin{vmatrix} -a_{\gamma\gamma} + s & \cdots & -a_{\gamma\nu} \\ \cdot & \cdots & \cdot \\ -a_{\nu\gamma} & \cdots & -a_{\nu\nu} + s\end{vmatrix}\]
and let \(C_{\lambda\varkappa}(s)\) be the minor of order \((n-3)\) that is complementary to the element \(se_{\varkappa\lambda} - a_{\varkappa\lambda}\) in \(C(s)\). If \(p\) is the greatest positive root of the equation \(C(s) = 0\), then \(p < q < r\). If \(s > p\), then \(C(s)\) and \(C_{\varkappa\lambda}(s)\) are positive. Now
\[-A_{\alpha\beta}(s) = \begin{vmatrix} -a_{\alpha\beta} & -a_{\alpha\gamma} & \cdots & -a_{\alpha\nu} \\ -a_{\gamma\beta} & -a_{\gamma\gamma} + s & \cdots & -a_{\gamma\nu} \\ \cdot & & & \\ -a_{\nu\beta} & -a_{\nu\gamma} & \cdots & -a_{\nu\nu} + s \end{vmatrix},\]
and accordingly
\[A_{\alpha\beta}(s) = a_{\alpha\beta} C(s) + \sum\limits_{\varkappa, \lambda} a_{\alpha\varkappa} a_{\lambda\beta} C_{\varkappa\lambda}(s). \tag{1.}\]
Hence \(A_{\alpha\beta}(s) > 0\) if \(s \geq p\), and so all the more if \(s \geq r\).

If \(\varphi(s) = A(s)\), the derivative
\[\varphi'(s) = \sum\limits_{\alpha} A_{\alpha\alpha}(s)\]
is the sum of all principal minors of order \((n-1)\) of the matrix \(sE - A\). Hence \(\varphi'(r) > 0\), and therefore \(r\) is a simple root of the equation \(\varphi(r) = 0\).

If the equation \(\varphi(s) = 0\) has a negative root, let \(-q\) be the smallest; then \(q = r\) is impossible. For the elements of the matrix \(A^2\) are all positive too. But its greatest real positive characteristic root would be equal to \(r^2 = q^2\), and so it would not be a simple root.

But neither can we have \(q > r\). For otherwise the elements of the matrix \(A + \frac{1}{2}(q - r)E\) would also all be positive, its greatest positive root would be \(r' = \frac{1}{2}(q + r)\), its smallest negative one \(-q' = -\frac{1}{2}(q + r) = -r'\), which is not possible. Accordingly \(q < r\).

Incidentally, it is easy to see that we even have \(r - q > 2k\), if \(k\) is smaller than each of the principal elements \(a_{11},\penalty300  a_{22},\penalty300  \cdots a_{nn}\).

\NFolio{F65}{473}Let \(a + bi\) be a root of the equation \(\varphi(r) = 0\) whose absolute value is as great as possible. Should there be, besides \(a \pm bi\), still other roots of the same absolute value, choose \(a + bi\) so that \(a\) (with its sign taken into account) is as small as possible. So if \(a' + b'i\) is a root of the equation \(\varphi(r) = 0\) different from \(a \pm bi\), then \(a'^2 + b'^2 \leq a^2 + b^2\), and if \(a'^2 + b'^2 = a^2 + b^2\), then \(a' > a\). Then a positive quantity \(g\) can be chosen so that, if \(0 < k < g\), for every root \(a' + b'i\)
\[(a - k)^2 + b^2 > (a' - k)^2 + b'^2\]
or
\[a^2 + b^2 - a'^2 - b'^2 > 2k(a - a').\]
For if \(a^2 + b^2 = a'^2 + b'^2\), then \(a - a' < 0\). That condition is likewise satisfied automatically when we do have \(a^2 + b^2 > a'^2 + b'^2\), but \(a \leq a'\). But if \(a > a'\), then we must have
\[k < \frac{a^2 + b^2 - a'^2 - b'^2}{2(a - a')}.\]
Determine this positive quantity for every root \(a' + b'i\) different from \(a \pm bi\) for which \(a' < a\). To these quantities add the elements \(a_{11},\penalty300  a_{22},\penalty300  \cdots a_{nn}\) as well, and denote by \(g\) the smallest of all these positive quantities.

If then \(0 < k < g\), the elements of the matrix \(A - kE\) are all positive. Its characteristic equation has the roots \(a - k \pm bi\), and every other of its roots \(a' - k + b'i\) is smaller in absolute value. In the interval given, \(k\) can further be chosen so that the \emph{phase} of the quantity \(a - k + bi = \varrho e^{i\vartheta}\) stands in a rational ratio \(\frac{l}{m}\) to \(2\pi\), \(\vartheta = \frac{2l\pi}{m}\). Then all elements of the matrix \((A - kE)^m\) are positive too, and its root of greatest absolute value is \((a - k \pm bi)^m = \varrho^m\), and so is a real positive quantity. So if \(b\) were different from zero, this root would not be a simple one. The root of the equation \(\varphi(s) = 0\) of greatest absolute value is consequently real; accordingly, as shown above, \(a\) is positive. If, further, \(a' + b'i\) is another root, then \(a'^2 + b'^2 = a^2\) is not possible either, because otherwise we would have \(a' < a\).

For the greatest root \(r\), not only are the minors of order \((n-1)\) of \(rE - A\) positive, but so are all principal minors of all orders. In particular, \(r\) is greater than each of the principal elements \(a_{11},\penalty300  a_{22},\penalty300  \cdots a_{nn}\).

\Head{\SecMark{F65-s2}{§ 2}§ 2.}
Let \(q\) be the greatest root of the equation \(A_{\alpha\alpha}(s) = 0\), \(q'\) that of \(A_{\beta\beta}(s) = 0\), \(q''\) that of \(A_{\gamma\gamma}(s) = 0\), etc. Then \(r\) is the only positive root of the equation \(A(s) = 0\) that is \(> q\). This is \NFolio{F65}{474}clear if \(q\) is the greatest of the numbers \(q,\penalty300  q',\penalty300  q'',\penalty300  \cdots\). For if then \(s > q\), the quantities \(A_{\alpha\alpha}(s)\), \(A_{\beta\beta}(s)\), \(A_{\gamma\gamma}(s), \cdots\) are all positive, and consequently so is their sum \(\varphi'(s)\). Accordingly, if \(s\) increases from \(q\) onward, \(\varphi(s)\) also increases constantly, and so can vanish at most once.

It therefore only remains to show that \(\varphi(s)\) does not vanish if \(s\) lies between any two of those quantities, \(q\) and \(q'\). Now
\[A(s)\, C(s) = A_{\alpha\alpha}(s)\, A_{\beta\beta}(s) - A_{\alpha\beta}(s)\, A_{\beta\alpha}(s).\]
Let, say, \(q > q'\); then \(q > q' > p\). For the determinant \(A_{\alpha\alpha}(s)\) of order \((n-1)\) the assertion can be regarded as already proved. So this determinant vanishes for no value between \(q\) and \(p\) and hence, because \(q\) is a simple root, is constantly negative in this interval. \(A_{\beta\beta}(s)\) is positive if \(s > q'\). \(A_{\alpha\beta}(s)\) and \(A_{\beta\alpha}(s)\) are positive if \(s > p\). Hence \(A(s)\) cannot vanish between \(q\) and \(q'\).

If \(q > s > q'\), then \(A_{\alpha\alpha}(s)\) cannot vanish, because \(q > s > p\), and \(A_{\beta\beta}(s)\) cannot, because \(s > q'\). If \(q > q' > q''\), and \(s\) lies between \(q\) and \(q''\), then \(A_{\beta\beta}(s)\) vanishes only for \(s = q'\), but for no value between \(q\) and \(q'\) and for none between \(q'\) and \(q''\). So in the whole interval between the greatest and the smallest of the quantities \(q,\penalty300  q',\penalty300  q'',\penalty300  \cdots\), \(A_{\alpha\alpha}(s)\) vanishes only for \(s = q\), \(A_{\beta\beta}(s)\) only for \(s = q'\), etc. If, say, \(q\) is the greatest and \(q'\) the smallest of these quantities, then
\[\begin{array}{lll} A_{\alpha\alpha}(q) = 0, & A_{\beta\beta}(q) \geq 0, & A_{\gamma\gamma}(q) \geq 0, \cdots \\ A_{\alpha\alpha}(q') \leq 0, & A_{\beta\beta}(q') = 0, & A_{\gamma\gamma}(q') \leq 0, \cdots. \end{array}\]
Therefore \(\varphi'(q) \geq 0\) and \(\varphi'(q') \leq 0\).

\emph{The equation \(\varphi'(s) = 0\) has a real positive root between the greatest and the smallest of the quantities \(q_1,\penalty300  q_2,\penalty300  \cdots q_n\), if \(q_\alpha\) is the greatest root of the equation \(A_{\alpha\alpha}(s) = 0\).}

\emph{If the equation \(\varphi(s) = 0\) has other positive roots besides \(r\), these are all smaller than the smallest of the quantities \(q_1,\penalty300  q_2,\penalty300  \cdots q_n\).}

\Head{\SecMark{F65-s3}{§ 3}§ 3.}
If the characteristic equation \(\varphi(s) = 0\) of the matrix \(A\) has a simple root \(r\) that is greater in absolute value than every other root, then the series\FA{q-F65-3-1}
\[(sE - A)^{-1} = \frac{E}{s} + \frac{A}{s^2} + \frac{A^2}{s^3} + \cdots + \frac{A^k}{s^{k+1}} + \cdots\tag{1.}\]
converges if \(|s| > |r|\). For it is the expansion of a rational function (that is, of \(n^2\) rational functions) with the denominator \(\varphi(s)\), and so converges if \(s\) is greater than every root \NFolio{F65}{475}of the equation \(\varphi(s) = 0\). Let the \emph{adjoint matrix} of \(P\) be denoted by \(\bar{P}\). Then
\[(sE - A)^{-1} = \frac{1}{\varphi(s)}\, \overline{(sE - A)}.\]

If \(\varphi(s) = (s - r)\psi(s)\), decomposition into partial fractions gives\FA{q-F65-3-2}
\[(sE - A)^{-1} = \frac{1}{\varphi'(r)(s - r)}\, \overline{(rE - A)} + \frac{1}{\psi(s)}\, B, \tag{2.}\]
where \(B\) is a polynomial in \(s\). If\FA{q-F65-3-3}
\[\frac{B}{\psi(s)} = \sum \frac{B_k}{s^{k+1}}, \tag{3.}\]
then this series converges if \(s\) is greater than every root of the equation \(\psi(s) = 0\), and so for \(s = r\). Hence
\[\lim \frac{B_k}{r^k} = 0 \qquad (k = \infty).\]

By \Go{en-q-F65-3-1}{(1.)}, \Go{en-q-F65-3-2}{(2.)} and \Go{en-q-F65-3-3}{(3.)} we have
\[A^k = \frac{1}{\varphi'(r)}\, \overline{(rE - A)}\; r^k + B_k\]
and consequently
\[\lim \frac{A^k}{r^k} = \frac{1}{\varphi'(r)}\, \overline{(rE - A)},\]
or, if the elements of the matrix \(A^k\) are denoted by \(a^{(k)}_{\alpha\beta}\),
\[\lim \frac{a^{(k)}_{\alpha\beta}}{r^k} = \frac{A_{\alpha\beta}(r)}{\varphi'(r)}\tag{4.}\]
and accordingly, if \(A_{\alpha\beta}(r)\) is different from zero,\FA{q-F65-3-5}
\[\lim \frac{a^{(k+1)}_{\alpha\beta}}{a^{(k)}_{\alpha\beta}} = r. \tag{5.}\]

Formula \Go{en-q-F65-3-5}{(5.)} also holds if \(r\) is a multiple root of the equation \(\varphi(r) = 0\) that is greater in absolute value than every other root. The only thing is that \(p_{\alpha\beta}\) must then be different from zero, if the matrix \(P = (p_{\alpha\beta})\) is the coefficient of the initial term in the expansion of \((sE - A)^{-1}\) in ascending powers of \(s - r\).

\Head{\SecMark{F65-s4}{§ 4}§ 4.}
If all we suppose about the matrix \(A\) is that its elements \(a_{\varkappa\lambda} \geq 0\), then the methods of proof above, together with considerations of continuity, make it easy to establish the modifications under which the theorems we have developed remain valid. The greatest root \(r\) of the equation \(\varphi(s) = 0\) is real and positive (\(\geq 0\)). \NFolio{F65}{476}It can be a multiple root, but only if the principal minors \(A_{\alpha\alpha}(r)\) all vanish. If it is a \(k\)-fold root, then all principal minors of orders \((n-1)\), \((n-2)\), \(\cdots (n-k+1)\) of the matrix \(rE - A\) vanish.

The value \(0\) is possible for \(r\) only if the quantities \(a_{\alpha\alpha}\), \(a_{\alpha\beta}a_{\beta\alpha}\), \(a_{\alpha\beta}a_{\beta\gamma}a_{\gamma\alpha}\), \(a_{\alpha\beta}a_{\beta\gamma}a_{\gamma\delta}a_{\delta\alpha}, \cdots\) all vanish.

If the quantities \(a_{\varkappa\lambda}\) are arbitrary, the real parts of the roots of the equation \(|a_{\varkappa\lambda} - se_{\varkappa\lambda}| = 0\) lie between the greatest and the smallest root of the equation
\[\left| \frac{1}{2}(a_{\varkappa\lambda} + \bar{a}_{\lambda\varkappa}) - se_{\varkappa\lambda} \right| = 0,\]
where \(\bar{a}_{\varkappa\lambda}\) is the complex conjugate of the quantity \(a_{\varkappa\lambda}\). (\textsc{Hirsch}, \emph{Sur les racines d'une équation fondamentale} \textup{[On the Roots of a Fundamental Equation]}, Acta math. vol. 25.) So if \(a_{\varkappa\lambda}\) is positive, the greatest root \(r\) of the equation \(\varphi(s) = 0\) is smaller than the greatest root of the equation\Rem{13}
\[\left| \frac{1}{2}(a_{\varkappa\lambda} + a_{\lambda\varkappa}) - se_{\varkappa\lambda} \right| = 0. \tag{1.}\]

If we regard the \(n^2\) elements \(a_{\varkappa\lambda}\) as real positive variables, \(r\) is a single-valued function of them. If we differentiate the equation \(\varphi(r) = 0\) with respect to \(a_{\varkappa\lambda}\), we get
\[\varphi'(r) \frac{\partial r}{\partial a_{\varkappa\lambda}} = A_{\lambda\varkappa}(r).\]
Therefore the derivative is positive, and consequently \(r\) grows when one of the elements increases. With the help of this remark one can find, in various ways, bounds between which \(r\) lies.

\emph{If the elements \(a_{\varkappa\lambda}\) of a matrix of degree \(n\) are all positive, its greatest characteristic root lies between the greatest and the smallest of the \(n\) numbers}
\[a_\alpha = a_{\alpha 1} + a_{\alpha 2} + \cdots + a_{\alpha n} \qquad (\alpha = 1, 2, \cdots n).\]

In the determinant \(A(r) = 0\) add to the elements of the \(\alpha\)\textsuperscript{th} column those of the \((n-1)\) other columns, and then expand the determinant by the elements of that column. This gives
\[(r - a_1)\, A_{\alpha 1}(r) + (r - a_2)\, A_{\alpha 2}(r) + \cdots + (r - a_n)\, A_{\alpha n}(r) = 0.\]
Since the minors \(A_{\varkappa\lambda}(r)\) are all positive, the differences \(r - a_1\), \(r - a_2\), \(\cdots r - a_n\) therefore cannot all have the same sign, and consequently \(r\) must lie between the greatest and the smallest of the quantities \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\). If, in particular, these quantities are all equal to one another, then \(r\) too must be equal to them.

\UnitStart{F66}{1}{1909a. Matrices with Positive Elements. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1909, pp.~514–518}
\NFolio{F66}{514}\ChapTitle{On Matrices with Positive Elements. II}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
I call a matrix \(A\) \emph{positive}, \(A > 0\), if every element \(a_{\alpha\beta} > 0\), and \emph{nonnegative}, \(A \geq 0\), if \(a_{\alpha\beta} \geq 0\). The theorems developed in my paper \emph{\Go{en-F65}{Über Matrizen aus positiven Elementen}}, Sitzungsberichte 1908, can be generalized. For the theorem that the greatest positive root of \(A\) is greater in absolute value than every other root, a considerably simpler proof will emerge along the way.

\Head{\SecMark{F66-s5}{§ 5}§ 5.}
The characteristic equation \(\varphi(s) = 0\) of every positive matrix \(A\) has a positive root. The largest, \(r\), which I will call the \emph{maximal root} of \(A\), is a simple root, and for \(s \geq r\) the minors \(A_{\alpha\beta}(s)\) of the determinant \(|sE - A|\) are all positive. Therefore the \(n\) linear equations
\[\sum\limits_{\beta} a_{\alpha\beta} z_{\beta} = r z_{\alpha} \qquad (\alpha = 1, 2, \cdots n)\]
can be satisfied by values \(z_1,\penalty300  z_2,\penalty300  \cdots z_n\) that are all positive (\(> 0\)).

This theorem has a converse. Let \(q\) be any root of the equation \(\varphi(s) = 0\), and suppose that the \(n\) equations
\[\sum\limits_{\beta} a_{\alpha\beta} y_{\beta} = q y_{\alpha}\]
can be satisfied by nonnegative values \(y_1,\penalty300  y_2,\penalty300  \cdots y_n\) that are not all zero; then these equations show first of all that \(q\) is real and positive. Now if \(r\) is the maximal root of \(A\), the equations
\[\sum\limits_{\alpha} a_{\alpha\beta} x_{\alpha} = r x_{\beta}\]
can be satisfied by positive values \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\). Therefore
\[q \sum\limits_{\alpha} x_{\alpha} y_{\alpha} = \sum\limits_{\alpha, \beta} a_{\alpha\beta} x_{\alpha} y_{\beta} = r \sum\limits_{\beta} x_{\beta} y_{\beta},\]
and so \(q = r\), since \(\sum x_{\alpha} y_{\alpha}\) is different from zero.

\NFolio{F66}{515}The maximal root \(r\) is defined as the largest positive root of the equation \(\varphi(s) = 0\). I will now show that it is also larger in absolute value than every negative or complex root of this equation. For let \(p\) be such a root. Then \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) can be determined so that
\[\sum\limits_{\beta} a_{\alpha\beta} x_{\beta} = p x_{\alpha}.\]
If \(y_{\beta}\) is the absolute value of \(x_{\beta}\), then
\[\left| \sum\limits_{\beta} a_{\alpha\beta} x_{\beta} \right| < \sum\limits_{\beta} a_{\alpha\beta} y_{\beta}.\]
Equality is excluded. For it could occur only if \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) all differed from \(y_1,\penalty300  y_2,\penalty300  \cdots y_n\) by the same complex or negative factor. This factor would cancel in the equation above, we would have \(\sum a_{\alpha\beta} y_{\beta} = p y_{\alpha}\), and hence \(p\) would be a real positive quantity.

So if \(q\) is the absolute value of \(p\), then
\[\sum\limits_{\beta} a_{\alpha\beta} y_{\beta} > q y_{\alpha}.\]
Now since \(r\) is the maximal root of \(A\), \(n\) positive quantities \(z_1,\penalty300  z_2,\penalty300  \cdots z_n\) can be determined so that
\[\sum\limits_{\alpha} a_{\alpha\beta} z_{\alpha} = r z_{\beta}.\]
Thus
\[r \sum y_{\beta} z_{\beta} = \sum a_{\alpha\beta} z_{\alpha} y_{\beta} > q \sum y_{\alpha} z_{\alpha}\]
and hence \(r > q\). This exceedingly simple proof shows how very fruitful \textsc{Cauchy}'s method is.

But the same path can lead to a far more general result. Let the elements of the matrix \(A\) now be arbitrary complex quantities. If \(p\) is a root of \(A\), then \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) can be determined so that
\[\sum\limits_{\beta} a_{\alpha\beta} x_{\beta} = p x_{\alpha}.\]
Let \(y_{\beta}, q\) be the absolute values of \(x_{\beta}, p\), and let \(b_{\alpha\beta}\) be a positive (\(> 0\)) quantity that is not smaller than the absolute value of \(a_{\alpha\beta}\). Then
\[\sum\limits_{\beta} b_{\alpha\beta} y_{\beta} \geq q y_{\alpha}.\]

If \(r\) is the maximal root of the positive matrix \(B\), then positive quantities \(z_1,\penalty300  z_2,\penalty300  \cdots z_n\) can be determined so that
\[\sum\limits_{\alpha} b_{\alpha\beta} z_{\alpha} = r z_{\beta}.\]
\NFolio{F66}{516}From these relations it follows as above that \(q \leq r\). Since this inequality holds as long as \(b_{\alpha\beta} > 0\) and \(b_{\alpha\beta}\) is not smaller than the absolute value of \(a_{\alpha\beta}\), it remains true if for \(a_{\alpha\beta} = 0\) we also have \(b_{\alpha\beta} = 0\).

\emph{If \(b_{\alpha\beta}\) is the absolute value of the complex quantity \(a_{\alpha\beta}\), then no root of the matrix \(A\) is larger in absolute value than the maximal root of the nonnegative matrix \(B\).}

Only this theorem puts the significance of the maximal root of a nonnegative matrix in its true light. It is the upper bound of the absolute values of the roots of all equations \(|A - sE| = 0\) whose elements \(a_{\alpha\beta}\) are in absolute value \(\leq b_{\alpha\beta}\). From this it follows, without any use of the differential calculus, that \(r\) grows when any element of the nonnegative matrix \(B\) increases.

\Head{\SecMark{F66-s6}{§ 6}§ 6.}
If \(v\) is the largest root of the \emph{symmetric} positive matrix \(C\), and if \(s > v\), then the quadratic form
\[s \sum x_{\alpha}^2 - \sum c_{\alpha\beta} x_{\alpha} x_{\beta}\]
is a \emph{positive form}, because its principal minors are all positive. Therefore, for all values of the variables,
\[\sum c_{\alpha\beta} x_{\alpha} x_{\beta} \leq v \sum x_{\alpha}^2.\]

Now if \(r\) is the maximal root of the positive matrix \(A\), and if
\[\sum\limits_{\beta} a_{\alpha\beta} x_{\beta} = r x_{\alpha},\]
then
\[\sum\limits_{\alpha, \beta} a_{\alpha\beta} x_{\alpha} x_{\beta} = r \sum x_{\alpha}^2,\]
or, if we set
\[a_{\alpha\beta} + a_{\beta\alpha} = 2 c_{\alpha\beta} = 2 c_{\beta\alpha},\]
\[r \sum x_{\alpha}^2 = \sum c_{\alpha\beta} x_{\alpha} x_{\beta} < v \sum x_{\alpha}^2\]
and hence \(r < v\)\Rem{14}. The proof agrees with that of \textsc{Hirsch}, but does not use the theorems on the maxima and minima of functions of several variables.

Furthermore, if \(x_1, \cdots x_n\) and \(y_1, \cdots y_n\) are positive quantities, then
\[(a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n)(a_{1\alpha} y_1 + \cdots + a_{n\alpha} y_n) > (\sqrt{a_{\alpha 1} x_1} \sqrt{a_{1\alpha} y_1} + \cdots + \sqrt{a_{\alpha n} x_n} \sqrt{a_{n\alpha} y_n})^2.\]

\NFolio{F66}{517}Now let
\[a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n = r x_\alpha, \qquad a_{1\alpha} y_1 + \cdots + a_{n\alpha} y_n = r y_\alpha\]
and
\[\sqrt{a_{\alpha\beta}\, a_{\beta\alpha}} = b_{\alpha\beta} = b_{\beta\alpha}, \qquad \sqrt{x_\alpha y_\alpha} = z_\alpha.\]
Then\FA{q-F66-6-1}
\[b_{\alpha 1} z_1 + \cdots + b_{\alpha n} z_n < r z_\alpha. \tag{1.}\]

Now let \(u\) be the largest root of the symmetric positive matrix \(B\)\Rem{14} and\FA{q-F66-6-2}
\[b_{\alpha 1} t_1 + \cdots + b_{\alpha n} t_n = u t_\alpha, \tag{2.}\]
where \(t_1, \cdots t_n\) are positive. Then it follows from \Go{en-q-F66-6-1}{(1.)} and \Go{en-q-F66-6-2}{(2.)} that
\[u \sum t_\alpha z_\alpha = \sum b_{\alpha\beta} t_\alpha z_\beta < r \sum t_\alpha z_\alpha\]
and hence \(r > u\). Thus
\[u < r < v \tag{3.}\]
when \(r,\penalty300  u,\penalty300  v\) are the largest roots of the equations
\[|a_{\varkappa\lambda} - s e_{\varkappa\lambda}| = 0, \qquad |\sqrt{a_{\varkappa\lambda}\, a_{\lambda\varkappa}} - s e_{\varkappa\lambda}| = 0, \qquad \left| \frac{1}{2} (a_{\varkappa\lambda} + a_{\lambda\varkappa}) - s e_{\varkappa\lambda} \right| = 0.\]

\Head{\SecMark{F66-s7}{§ 7}§ 7.}
\emph{If \(\varphi(s)\) is the characteristic function of a positive matrix, then the equation \(\varphi^{(\mu)}(s) = 0\) has a real positive root. The largest, \(r_\mu\), is a simple root, and \(r_0 > r_1 > r_2 > \cdots > r_{n-1}\).}

\emph{If the elements of the matrix are real positive variables, then \(r_\mu\) grows when one of these elements increases.}

The last part of this theorem can be stated more sharply still:

\emph{If \(r\) is the largest positive root of the equation \(A^{(\mu)}(s) = 0\), and if \(s \geq r\), then \(A^{(\mu)}_{\alpha\beta}(s) > 0\). On the other hand, \(A^{(\mu-1)}(r) < 0\).}

For positive matrices \(B,\penalty300  C,\penalty300  \cdots\) whose degree is \(< n\), I take these assertions as already proved. If the degree of \(A\) is \(n\), the theorem is correct for \(\mu = 0\). I assume that it is also correct for all derivatives of \(\varphi(s) = A(s)\) whose order is \(< \mu\).

By \Go{en-F65-s1}{§ 1} we have
\[A(s) = (s - a_{\alpha\alpha})\, B(s) - \sum\limits_{\varkappa, \lambda} a_{\alpha\varkappa} a_{\lambda\alpha} B_{\varkappa\lambda}(s)\]
and
\[A_{\alpha\beta}(s) = a_{\alpha\beta}\, C(s) + \sum\limits_{\varkappa, \lambda} a_{\alpha\varkappa} a_{\lambda\beta} C_{\varkappa\lambda}(s).\]

If we differentiate the first equation \(\mu\) times, we get
\[A^{(\mu)}(s) = (s - a_{\alpha\alpha})\, B^{(\mu)}(s) + \mu\, B^{(\mu-1)}(s) - \sum\limits_{\varkappa, \lambda} a_{\alpha\varkappa} a_{\lambda\alpha} B^{(\mu)}_{\varkappa\lambda}(s).\]

\NFolio{F66}{518}Since \(B(s) = A_{\alpha\alpha}(s)\) is only of degree \((n-1)\), the equation \(B^{(\mu)}(s) = 0\) has a positive root \(q\) for which \(B^{(\mu)}_{\varkappa\lambda}(q) > 0\) and \(B^{(\mu-1)}(q) < 0\). Therefore \(A^{(\mu)}(q) < 0\). Consequently the equation \(A^{(\mu)}(s) = 0\) has a positive root that is \(> q\). If \(r\) is the largest, then \(r > q\) for every value of \(\alpha\). If \(s \geq r\), then \(s > q\) and hence \(A^{(\mu)}_{\alpha\alpha}(s) > 0\).

Accordingly, if \(p\) is the largest positive root of the equation \(C^{(\mu)}(s) = 0\), then \(p < q < r\). If \(s > p\), then \(C^{(\mu)}(s)\) and \(C^{(\mu)}_{\varkappa\lambda}(s)\) are positive, and so is
\[A^{(\mu)}_{\alpha\beta}(s) = a_{\alpha\beta}\, C^{(\mu)}(s) + \sum\limits_{\varkappa, \lambda} a_{\alpha\varkappa} a_{\lambda\beta} C^{(\mu)}_{\varkappa\lambda}(s).\]

If \(\mu = n - 2\), then
\[A^{(n-2)}_{\alpha\beta}(s) = (n-2)!\, a_{\alpha\beta}\]
is a positive constant. Finally,
\[A^{(\mu+1)}(s) = \sum\limits_{\alpha} A^{(\mu)}_{\alpha\alpha}(s).\]

Therefore \(A^{(\mu+1)}(r) > 0\), and so \(r\) is a simple root of the equation \(A^{(\mu)}(s) = 0\).

If \(r'\) is the largest positive root of the equation \(\psi(s) = A^{(\mu-1)}(s) = 0\), and if \(s \geq r'\), then \(A^{(\mu-1)}_{\alpha\alpha}(s) > 0\) and hence also \(\psi'(s) = A^{(\mu)}(s) > 0\). Now since \(A^{(\mu)}(r) = 0\), we must have \(r < r'\). Furthermore, \(r'\) is the only root of the equation \(\psi(s) = 0\) that is \(> r\). For if there were also a root \(r'' \geq r\), so that \(r' > r'' \geq r\), then by \textsc{Rolle}'s theorem a root of the equation \(\psi'(s) = 0\) would have to lie \emph{between} \(r'\) and \(r''\), and so \(r\) would not be the largest root of the equation \(\psi'(s) = 0\). Since \(r'\) is a simple root of the equation \(\psi(s) = 0\), it follows that \(A^{(\mu-1)}(r) < 0\).

From the relation
\[A^{(\mu)}_{\alpha\beta}(s) = - \frac{\partial A^{(\mu)}(s)}{\partial a_{\beta\alpha}}\]
it follows, as in \Go{en-F65-s4}{§ 4}, that \(r = r_\mu\) grows if any one of the quantities \(a_{\alpha\beta}\) increases.

If \(s \geq r\), then the \(\mu\)th derivatives of all principal minors of \(A(s)\) are positive too, for example of those of order \(\mu + 1\); that is, \(r\) is larger than the arithmetic mean of any \(\mu + 1\) of the principal elements \(a_{11},\penalty300  a_{22},\penalty300  \cdots a_{nn}\).

For \(\mu = n - 2\), for example,
\[n r_{n-2} = a_{11} + \cdots + a_{nn} + \sqrt{\frac{1}{n-1} \sum \left( (a_{\alpha\alpha} - a_{\beta\beta})^2 + 2 n a_{\alpha\beta}\, a_{\beta\alpha} \right)},\]
where \(\alpha, \beta\) run through the \(\frac{1}{2} n(n-1)\) pairs of the indices \(1, 2 \cdots n\).

\UnitStart{F67}{1}{1909b. Fermat's Theorem}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1909, pp.~1222–1224}
\NFolio{F67}{1222}\ChapTitle{On Fermat's Theorem}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
Let \(p\) be an odd prime number, and let \(x,\penalty300  y,\penalty300  z\) be three numbers not divisible by \(p\) that satisfy \textsc{Fermat}'s equation
\[x^p + y^p + z^p = 0.\]
Then\FA{q-F67-0-1}
\[x + y + z \equiv 0, \tag{1.}\]
namely mod. \(p\), as is always to be supplied in what follows, and hence
\[(x + y)^p \equiv -z^p = x^p + y^p \pmod{p^2}.\]
I now set
\[\varphi_n(t) = \sum\limits_{r} r^{n-1}(-t)^r, \tag{2.}\]
where \(r\) runs from \(0\) to \(p-1\), so that (departing from Mr. \textsc{Mirimanoff})\FA{q-F67-0-3}
\[\varphi_1(t) = \sum (-t)^r = \frac{1+t^p}{1+t} \tag{3.}\]
then, if \(n\) runs from \(1\) to \(p-1\),
\[\varphi_{p-1}(t) \equiv \sum\limits_{n} \frac{1}{n}(-t)^n \equiv -\frac{1}{p} \sum \binom{p}{n} t^n\]
and hence\FA{q-F67-0-4}
\[\varphi_{p-1}(t) \equiv \frac{1}{p}(1 + t^p - (1+t)^p). \tag{4.}\]
By the formula above, therefore, the 6 numbers
\[\frac{x}{y}, \frac{y}{x}, \frac{x}{z}, \frac{z}{x}, \frac{y}{z}, \frac{z}{y} \pmod{p}\]
satisfy the congruence\FA{q-F67-0-5}
\[\varphi_{p-1}(t) \equiv 0. \tag{5.}\]
None of these numbers is \(0\) and, by \Go{en-q-F67-0-1}{(1.)}, none is \(-1\) either.

Besides these, according to \textsc{Kummer}, they satisfy \(\frac{1}{2}(p-3)\) other congruences, which Mr. \textsc{Mirimanoff} has brought into the form\FA{q-F67-0-6}
\[B_{2k}\varphi_{p-2k}(t) \equiv 0 \qquad (k = 1, 2, \cdots \tfrac{1}{2}(p-3)).\tag{6.}\]
\NFolio{F67}{1223}Here \(B_2 = \frac{1}{6}\), \(B_4 = \frac{1}{30}\), \(\cdots\) are the \textsc{Bernoulli} numbers.

From the conditions \Go{en-q-F67-0-5}{(5.)} and \Go{en-q-F67-0-6}{(6.)} Mr. \textsc{Wieferich} has derived, in a most ingenious way, the congruence\FA{q-F67-0-7}
\[2^{p-1} \equiv 1 \pmod{p^2}\tag{7.}\]
in the paper \emph{Zum letzten \textsc{Fermat}schen Theorem \textup{[On Fermat's Last Theorem]}, \textsc{Crelle}'s Journal, vol. 136}, to which I refer for the literature. This result deserves special attention because it is so well suited to computation, and there is a very simple way to reach it, as follows.

By formula \Go{en-q-F67-0-4}{(4.)} the congruence \Go{en-q-F67-0-7}{(7.)} is equivalent to\FA{q-F67-0-8}
\[\varphi_{p-1}(1) \equiv 0. \tag{8.}\]
By \Go{en-q-F67-0-5}{(5.)}, however, this relation needs a proof only when \(t\) is different from \(1\). I therefore exclude the values \(1, 0\) and \(-1\) for \(t\).

The double sum\FA{q-F67-0-9}
\[L = \sum\limits_{r, s} (-1)^{r-s}(r-s)^{p-2} t^s, \tag{9.}\]
in which \(r\) and \(s\) range from \(0\) to \(p-1\), is equal to
\[L = \sum\limits_{n, r, s} (-1)^n \binom{p-2}{n-1} (-1)^r r^{n-1} (-1)^s s^{p-n-1} t^s,\]
where \(r^{n-1} = 1\) is to be taken if \(r = n-1 = 0\). Consequently
\[L = \sum\limits_{n} (-1)^n \binom{p-2}{n-1} \varphi_n(1) \varphi_{p-n}(t).\]
By \Go{en-q-F67-0-3}{(3.)} we have \(\varphi_1(t) \equiv 1\). Furthermore, if \(0 < k < \frac{1}{2}(p-1)\),
\[\begin{aligned} \varphi_{2k+1}(1) &= \sum (-1)^n n^{2k} \equiv 0, \\ \varphi_{2k}(1) &= \sum (-1)^n n^{2k-1} \equiv (-1)^k B_{2k} \frac{1}{k}(2^{2k}-1). \end{aligned}\]

The first formula follows when \(n\) is replaced by \(p-n\), the second from the congruence
\[S_n\left(\frac{1}{2}(p+1)\right) \equiv S_n\left(\frac{1}{2}\right), \text{ where } S_n(x) \equiv \frac{1}{n+1} x^{n+1} - \frac{1}{2} x^n + \cdots\]
is the \textsc{Bernoulli} function. By \Go{en-q-F67-0-5}{(5.)} and \Go{en-q-F67-0-6}{(6.)}, therefore,\FA{q-F67-0-10}
\[L \equiv \varphi_{p-1}(1). \tag{10.}\]

\NFolio{F67}{1224}Now I split the sum \Go{en-q-F67-0-9}{(9.)} into 2 partial sums \(M + N\), by distinguishing whether \(r-s\) is positive or negative.

If \(r-s = n > 0\), then
\[\begin{aligned} M &= \sum (-1)^n n^{p-2}(1 + t + \cdots + t^{p-1-n}) = \frac{1}{1-t} \sum (-1)^n n^{p-2}(1 - t^{p-n}) \\ &\equiv \frac{1}{1-t} \varphi_{p-1}(1) - \frac{1}{1-t} \sum (-1)^{p-n}(p-n)^{p-2} t^{p-n}, \end{aligned}\]
or, if we replace \(p-n\) by \(n\),
\[M \equiv \frac{1}{1-t} \varphi_{p-1}(1) - \frac{1}{1-t} \varphi_{p-1}(t) \equiv \frac{1}{1-t} \varphi_{p-1}(1).\]

But if \(r-s = -n < 0\), then
\[N = -\sum (-1)^n n^{p-2}(t^n + t^{n+1} + \cdots + t^{p-1}) = -\frac{1}{1-t} \sum (-1)^n n^{p-2}(t^n - t^p)\]
and hence
\[N \equiv -\frac{1}{1-t} \varphi_{p-1}(t) + \frac{t}{1-t} \varphi_{p-1}(1) \equiv \frac{t}{1-t} \varphi_{p-1}(1).\]

Thus
\[L = M + N \equiv \frac{1+t}{1-t} \varphi_{p-1}(1).\]

If we compare this result with formula \Go{en-q-F67-0-10}{(10.)}, we get the congruence \Go{en-q-F67-0-8}{(8.)} that was to be proved.

\UnitStart{F68}{1}{1910a. The Matrices That Commute with a Matrix}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1910, pp.~3–15}
\NFolio{F68}{3}\ChapTitle{On the Matrices That Commute with a Matrix}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
If \(C\) is a matrix of degree \(n\), then the number \(r\) of linearly independent matrices \(R\) that commute with \(C\) is
\[r = n + 2(n_1 + n_2 + n_3 + \cdots),\]
where \(n_k\) is the degree of the greatest common divisor of all determinants of order \((n-k)\) of the matrix
\[xE - C = B.\]
I stated this formula without proof at the end of \Go{en-F12-s7}{§ 7} of my paper \emph{\Go{en-F12}{Über lineare Substitutionen und bilineare Formen}, \textsc{Crelle}'s Journal, vol. 84}. Mr. \textsc{Maurer} in his dissertation \emph{Zur Theorie der linearen Substitutionen} \textup{[On the Theory of Linear Substitutions]}, 1887, Mr. \textsc{Voss}, Sitzungsber. d. Bayr. Akad. d. Wiss. 1889, and Mr. \textsc{Hensel}, \textsc{Crelle}'s Journal, vol. 127, derived this formula by transforming \(C\) into the normal form of \textsc{Weierstrass}. Another proof, which requires only rational operations, was developed by Mr. \textsc{Landsberg} in his paper \emph{Über Fundamentalsysteme und bilineare Formen \textup{[On Fundamental Systems and Bilinear Forms]}, \textsc{Crelle}'s Journal, vol. 116}, with the help of the normal form \(A\) to which I brought \(B\) by two transformations \(L\) and \(M\) whose coefficients are polynomials in \(x\), while their determinants are independent of \(x\). But this proof was made needlessly complicated by dragging in the concept of a fundamental system. Once the transformation of \(B\) into \(A\) is known, the following method of finding all matrices \(R\) that commute with \(C\), and of determining the number \(r\) of independent ones among them, is the most natural and the simplest.

\Head{\SecMark{F68-s1}{§ 1}§ 1.}
When the elements of a matrix are polynomials in one variable \(x\) (and only such matrices are used here), I call it an \emph{integral} matrix; when the elements are independent of \(x\), a \emph{constant} matrix. If the determinants of \(L\) and \(M\) are equal to \(1\), then the reciprocal matrices \(L^{-1}\) and \(M^{-1}\) are integral too.

\NFolio{F68}{4}Let the form \(B = xE - C\) go over into \(A\) by the substitutions \(L\) and \(M^{-1}\), so that
\[LB = AM, \qquad LBM^{-1} = A.\tag{1.}\]
Let \(P\) and \(Q\) be any two integral matrices that satisfy the condition\FA{q-F68-1-2}
\[PA = AQ,\tag{2.}\]
so that not only in \(P\), but also in \(A^{-1}PA = Q\), the elements are to be polynomials in \(x\). Then
\[P(LBM^{-1}) = (LBM^{-1})Q, \qquad (L^{-1}PL)B = B(M^{-1}QM).\]

In the form \(B\) the highest power of \(x\), the first, is multiplied by the form \(E\), whose determinant does not vanish. Therefore, by a procedure akin to division, an integral matrix \(U\) and a constant matrix \(R\) can be determined so that
\[L^{-1}PL = BU + R,\]
and the quotient \(U\) and the remainder \(R\) are completely determined matrices (\emph{Theorie der linearen Formen mit ganzen Koeffizienten}, \Go{en-F16-s13}{§ 13}; \emph{\textsc{Crelle}'s Journal, vol. 86}). In the same way we can set
\[M^{-1}QM = U_1B + R_1,\]
where \(R_1\) is a constant matrix. Then
\[(BU + R)B = B(U_1B + R_1), \qquad B(U - U_1)B = BR_1 - RB.\]

Now if \(U - U_1\) were different from zero, the left side would be at least of the second degree in \(x\), but the right side only of the first. Therefore \(U_1 = U\) and \((xE - C)R_1 = R(xE - C)\), and hence, since \(C\), \(R\) and \(R_1\) are independent of \(x\), \(R_1 = R\) and \(CR = RC\). So every pair of matrices \(P\), \(Q\) that satisfies the condition \Go{en-q-F68-1-2}{(2.)} yields, when \(L\) and \(M\) are known, one uniquely determined constant matrix \(R\) that commutes with \(C\).

Conversely, let \(R\) be any such matrix, so that
\[RB = BR. \tag{3.}\]
Let \(U\) be an integral matrix chosen arbitrarily, and
\[P = L(BU + R)L^{-1}, \qquad Q = M(UB + R)M^{-1}\]
or\FA{q-F68-1-4}
\[L^{-1}PL = BU + R, \qquad M^{-1}QM = UB + R. \tag{4.}\]
Then
\[(L^{-1}PL)B = B(M^{-1}QM), \qquad P(LBM^{-1}) = (LBM^{-1})Q,\]
and hence \(PA = AQ\).

\NFolio{F68}{5}So to the matrix \(R\) there correspond infinitely many pairs \(P\), \(Q\). Let \(P\), \(Q\) be a particular pair, found by means of the particular matrix \(U\), and let \(P - P_0\), \(Q - Q_0\) be any other, found by means of the matrix \(U - U_0\); then
\[L^{-1}P_0L = BU_0 = (L^{-1}AM)U_0, \qquad M^{-1}Q_0M = U_0B = U_0(L^{-1}AM),\]
or, if we set \(MU_0L^{-1} = T\), \(P_0 = AT\), \(Q_0 = TA\).

Accordingly, if \(T\) is an arbitrary integral matrix,
\[P - AT, \qquad Q - TA\tag{5.}\]
is the most general pair of matrices that corresponds to the constant matrix \(R\) commuting with \(B\).

Now let \(A\) be the normal form, that is, \(a_{\alpha\beta} = 0\) when \(\alpha\) is different from \(\beta\), \(a_{\alpha\alpha} = a_\alpha\), and \(a_\alpha\) divisible by \(a_{\alpha+1}\). If \(a_m\) is the last \emph{elementary divisor} of \(|B|\) that contains \(x\), we can set \(a_{m+1} = \cdots = a_n = 1\). The condition \(PA = AQ\) then gives
\[p_{\alpha\beta}a_\beta = a_\alpha q_{\alpha\beta}.\]
Therefore, if \(s_{\alpha\beta}\) are polynomials in \(x\), then for \(\alpha \leq \beta\)
\[\begin{aligned} p_{\alpha\beta} &= \frac{a_\alpha}{a_\beta}s_{\alpha\beta}, & p_{\beta\alpha} &= s_{\beta\alpha}, \\ q_{\alpha\beta} &= s_{\alpha\beta}, & q_{\beta\alpha} &= \frac{a_\alpha}{a_\beta}s_{\beta\alpha}. \end{aligned}\]
The elements of \(P - AT\) and \(Q - TA\) are accordingly
\[\begin{aligned} p_{\alpha\beta} - a_\alpha t_{\alpha\beta} &= \frac{a_\alpha}{a_\beta}(s_{\alpha\beta} - a_\beta t_{\alpha\beta}), & p_{\beta\alpha} - a_\beta t_{\beta\alpha} &= s_{\beta\alpha} - a_\beta t_{\beta\alpha}, \\ q_{\alpha\beta} - a_\beta t_{\alpha\beta} &= s_{\alpha\beta} - a_\beta t_{\alpha\beta}, & q_{\beta\alpha} - a_\alpha t_{\beta\alpha} &= \frac{a_\alpha}{a_\beta}(s_{\beta\alpha} - a_\beta t_{\beta\alpha}). \end{aligned}\]
If \(e_\beta\) is the degree of \(a_\beta\), then \(t_{\alpha\beta}\) can be chosen so that the degree of \(s_{\alpha\beta} - a_\beta t_{\alpha\beta}\) becomes smaller than \(e_\beta\), and by this condition the quotient \(t_{\alpha\beta}\) and the remainder \(s_{\alpha\beta} - a_\beta t_{\alpha\beta}\) are completely determined. So to the matrix \(R\) there corresponds only one pair of matrices\FA{q-F68-1-6}
\[P = \begin{array}{ccccc} s_{11} & \frac{a_1}{a_2}s_{12} & \frac{a_1}{a_3}s_{13} & \frac{a_1}{a_4}s_{14} & . \\ s_{21} & s_{22} & \frac{a_2}{a_3}s_{23} & \frac{a_2}{a_4}s_{24} & . \\ s_{31} & s_{32} & s_{33} & \frac{a_3}{a_4}s_{34} & . \\ s_{41} & s_{42} & s_{43} & s_{44} & . \\ . & . & . & . & . \end{array}, \quad Q = \begin{array}{ccccc} s_{11} & s_{12} & s_{13} & s_{14} & . \\ \frac{a_1}{a_2}s_{21} & s_{22} & s_{23} & s_{24} & . \\ \frac{a_1}{a_3}s_{31} & \frac{a_2}{a_3}s_{32} & s_{33} & s_{34} & . \\ \frac{a_1}{a_4}s_{41} & \frac{a_2}{a_4}s_{42} & \frac{a_3}{a_4}s_{43} & s_{44} & . \\ . & . & . & . & . \end{array}, \tag{6.}\]
\NFolio{F68}{6}in which the degree of \(s_{\alpha\beta}\) is smaller than the smaller of the two numbers \(e_\alpha\) and \(e_\beta\). I will then call the pair \(P\), \(Q\) a \emph{reduced} one. The number of linearly independent matrices \(R\) is therefore equal to the number of such matrices \(P\) (or \(Q\)). Now \(s_{11}\), as an arbitrary polynomial in \(x\) of degree \(e_1 - 1\), contains exactly \(e_1\) arbitrary constants. Each of the 3 functions \(s_{21}\), \(s_{22}\), \(s_{12}\) contains \(e_2\) constants, each of the 5 functions \(s_{31}\), \(s_{32}\), \(s_{33}\), \(s_{23}\), \(s_{13}\) contains \(e_3\) constants, each of the 7 functions \(s_{41}\), \(s_{42}\), \(s_{43}\), \(s_{44}\), \(s_{34}\), \(s_{24}\), \(s_{14}\), in which the larger of the two indices is equal to \(4\), contains \(e_4\) constants. The number of independent matrices \(P\) or \(Q\) or \(R\) is thus\FA{q-F68-1-7}
\[r = e_1 + 3e_2 + 5e_3 + 7e_4 + \cdots = \sum (2\mu - 1)e_\mu = \sum \mu^2(e_\mu - e_{\mu+1}). \tag{7.}\]
If
\[n_k = e_{k+1} + \cdots + e_m\]
is the degree of the greatest common divisor
\[a_{k+1} \cdots a_m\]
of all determinants of order \((n-k)\) of \(A\) or \(B\), then\FA{q-F68-1-8}
\[r = n + 2(n_1 + n_2 + \cdots + n_m). \tag{8.}\]

\Head{\SecMark{F68-s2}{§ 2}§ 2.}
When a polynomial \(p(x)\) is divided by a linear function \(x - c\), \(p(x) = (x - c)u(x) + r\), the constant remainder \(r\) can also be found by setting \(x = c\), \(r = p(c)\). In a similar way the constant matrix \(R\) can be determined from the condition
\[L^{-1}PL = (xE - C)U + R.\]
If, expanded in powers of \(x\),
\[\begin{aligned} L^{-1}PL &= P_0 + P_1x + P_2x^2 + \cdots, \\ U &= U_0 + U_1x + U_2x^2 + \cdots, \end{aligned}\]
then
\[\begin{aligned} P_0 &= R - CU_0, \\ P_1 &= U_0 - CU_1, \\ P_2 &= U_1 - CU_2, \\ \dots & \dots.\end{aligned}\]

Hence
\[R = P_0 + CP_1 + C^2P_2 + \cdots\tag{1.}\]
and
\[U = P_1 + (C + xE)P_2 + (C^2 + xC + x^2E)P_3 + \cdots. \tag{2.}\]

\NFolio{F68}{7}If in particular \(P = Q = g(x)E\), where \(g(x)\) is a polynomial in \(x\), then \(L^{-1}PL = g(x)E\) and
\[R = g(C). \tag{3.}\]

If by the relation \Go{en-q-F68-1-4}{(4.)}, \Go{en-F68-s1}{§ 1} the matrix \(R_1\) corresponds to a pair of matrices \(P_1, Q_1\), and the matrix \(R_2\) to the pair \(P_2, Q_2\), then, when \(g_1\) and \(g_2\) are constants, the matrix \(g_1R_1 + g_2R_2\) corresponds to the pair \(g_1P_1 + g_2P_2, g_1Q_1 + g_2Q_2\), and the matrix \(R_1R_2\) to the pair \(P_1P_2, Q_1Q_2\) (which also satisfies the condition \Go{en-q-F68-1-2}{(2.)}, \Go{en-F68-s1}{§ 1}). For from
\[L^{-1}P_1L = BU_1 + R_1, \qquad L^{-1}P_2L = BU_2 + R_2\]
it follows that
\[L^{-1}(P_1P_2)L = BU + R,\]
where
\[R = R_1R_2, \qquad U = U_1BU_2 + U_1R_2 + R_1U_2.\]
To the pair \(g(x)P, g(x)Q\) there corresponds therefore the matrix \(g(C)R = Rg(C)\). If the matrix \(R_\varkappa\) corresponds to the pair \(P_\varkappa, Q_\varkappa\), then to the pair
\[P = \sum g_\varkappa(x)P_\varkappa, \qquad Q = \sum g_\varkappa(x)Q_\varkappa\]
there corresponds the matrix
\[R = \sum g_\varkappa(C)R_\varkappa.\]
We have put together the most general matrix \(R\) that commutes with \(C\) from \(r\) linearly independent matrices \(R_\varrho\),
\[R = \sum g_\varrho R_\varrho,\]
with \(r\) arbitrary constants \(g_\varrho\). If we admit as the factors \(g\) polynomials \(g(C)\) in \(C\), then \(R\) can be put together from only \(m^2\) matrices \(R_\mu\), but not from fewer, in the form
\[R = \sum g_\mu(C)R_\mu.\]

For if in the \emph{reduced pair} (6) \Go{en-F68-s1}{§ 1} we set \(s_{\varkappa\lambda} = 1\), but all the other \(s_{\alpha\beta} = 0\), let the pair we get be \(P_{\varkappa\lambda}, Q_{\varkappa\lambda}\). In general \(s_{\varkappa\lambda} = g_{\varkappa\lambda}(x)\) is a polynomial whose degree is equal to the smaller of the two numbers \(e_\varkappa - 1\) and \(e_\lambda - 1\). Then that formula takes the form
\[P = \sum g_{\varkappa\lambda}(x)P_{\varkappa\lambda}, \qquad Q = \sum g_{\varkappa\lambda}(x)Q_{\varkappa\lambda},\]
\NFolio{F68}{8}where \(\varkappa\) and \(\lambda\) range from 1 to \(m\). Now if the matrix \(R_{\varkappa\lambda}\) corresponds to the pair \(P_{\varkappa\lambda}, Q_{\varkappa\lambda}\), then to the pair \(P, Q\) there corresponds the matrix
\[R = \sum g_{\varkappa\lambda}(C)R_{\varkappa\lambda}. \tag{4.}\]
In this way we can also find the structure of the group formed by the matrices \(R\). For if \(\beta\) is different from \(\gamma\), then \(P_{\alpha\beta}P_{\gamma\delta} = 0\). But if \(\alpha \leq \beta \leq \gamma\), then
\[\begin{aligned} P_{\alpha\beta}P_{\beta\gamma} &= P_{\alpha\gamma}, & P_{\gamma\beta}P_{\beta\alpha} &= P_{\gamma\alpha}, \\ P_{\alpha\gamma}P_{\gamma\beta} &= \frac{a_\beta}{a_\gamma}P_{\alpha\beta}, & P_{\beta\gamma}P_{\gamma\alpha} &= \frac{a_\beta}{a_\gamma}P_{\beta\alpha}, \\ P_{\beta\alpha}P_{\alpha\gamma} &= \frac{a_\alpha}{a_\beta}P_{\beta\gamma}, & P_{\gamma\alpha}P_{\alpha\beta} &= \frac{a_\alpha}{a_\beta}P_{\gamma\beta}. \end{aligned}\]

Therefore also \(R_{\alpha\beta}R_{\gamma\delta} = 0\), and if \(C_{\alpha\beta} = C_{\beta\alpha}\) is the matrix that we get from the polynomial \(\frac{a_\alpha}{a_\beta}\) when \(x\) is replaced by \(C\), then for \(\alpha \leq \beta \leq \gamma\)
\[\begin{aligned} R_{\alpha\beta}R_{\beta\gamma} &= R_{\alpha\gamma}, & R_{\gamma\beta}R_{\beta\alpha} &= R_{\gamma\alpha}, \\ R_{\alpha\gamma}R_{\gamma\beta} &= C_{\beta\gamma}R_{\alpha\beta}, & R_{\beta\gamma}R_{\gamma\alpha} &= C_{\beta\gamma}R_{\beta\alpha}, \\ R_{\beta\alpha}R_{\alpha\gamma} &= C_{\alpha\beta}R_{\beta\gamma}, & R_{\gamma\alpha}R_{\alpha\beta} &= C_{\alpha\beta}R_{\gamma\beta}. \end{aligned} \tag{5.}\]

Let \(N_{\varkappa\lambda}\) be the matrix in which \(n_{\varkappa\lambda} = 1\) and all the other \(n_{\alpha\beta} = 0\). Then if \(\alpha \leq \beta\), we have \(P_{\alpha\beta} = \frac{a_\alpha}{a_\beta}N_{\alpha\beta}\). Now let
\[L^{-1}N_{\alpha\beta}L = BV_{\alpha\beta} + S_{\alpha\beta}, \qquad M^{-1}N_{\beta\alpha}M = V_{\beta\alpha}B + S_{\beta\alpha},\]
where \(S\) is a constant matrix. Then
\[P_{\alpha\beta} = \frac{a_\alpha}{a_\beta}N_{\alpha\beta}, \qquad Q_{\beta\alpha} = \frac{a_\alpha}{a_\beta}N_{\beta\alpha},\]
and hence
\[L^{-1}P_{\alpha\beta}L = B\frac{a_\alpha}{a_\beta}V_{\alpha\beta} + \frac{a_\alpha}{a_\beta}S_{\alpha\beta}, \qquad M^{-1}Q_{\beta\alpha}M = \frac{a_\alpha}{a_\beta}V_{\beta\alpha}B + \frac{a_\alpha}{a_\beta}S_{\beta\alpha}.\]
If for a moment we leave off the indices \(\alpha\), \(\beta\) in the first formula, and set \(\frac{a_\alpha}{a_\beta} = g(x)\), then
\[L^{-1}PL = B\left(g(x)V + \frac{g(xE) - g(C)}{xE - C}S\right) + g(C)S,\]
and consequently \(R = g(C)S\), or
\[R_{\alpha\beta} = C_{\alpha\beta}S_{\alpha\beta}, \qquad R_{\beta\alpha} = S_{\beta\alpha}C_{\beta\alpha} \qquad (\alpha < \beta) \tag{6.}\]
\(C\) does not necessarily commute with \(S_{\alpha\beta}\); we have only \(C_{\alpha\beta}(S_{\alpha\beta}C - CS_{\alpha\beta}) = 0\).

\NFolio{F68}{9}\Head{\SecMark{F68-s3}{§ 3}§ 3.}
From the equation \(LB = AM\) it follows, since the normal form \(A\) is symmetric, by passing to the conjugate matrices, that \(B'L' = M'A\) and hence \(B'(L'M) = (M'L)B\), or, if we set \(L'M = H\),
\[B'H = H'B, \tag{1.}\]
where \(H\) is an integral matrix of determinant 1.

Now determine an integral matrix \(V\) and a constant matrix \(S\) so that
\[H = VB + S.\]
Then
\[B'(VB + S) = (B'V' + S')B, \qquad B'(V - V')B = S'B - B'S.\]
From this it follows, as above, that \(V' = V\) and \(S'(xE - C) = (xE - C')S\), so that \(S' = S\) and
\[SB = B'S, \qquad SC = C'S.\]

Since \(H_1 = H^{-1}\) is an integral matrix, an integral matrix \(V_1\) and a constant matrix \(S_1\) can be determined so that
\[H_1 = V_1B' + S_1.\]
Then
\[E = H_1(VB + S) = H_1VB + (V_1B' + S_1)S,\]
or, because \(B'S = SB\),
\[E - S_1S = (H_1V + V_1S)B.\]
Therefore \(H_1V + V_1S = 0\), because otherwise the right side would be at least of the first degree in \(x\), while the left side is constant. Consequently
\[S_1S = E,\]
and hence the determinant of \(S\) is not zero.

So not only are \(S\) and \(P = S_1 = S^{-1}\) symmetric matrices, but so is \(SC = C'S = Q\), and consequently
\[C = PQ, \qquad C' = QP. \tag{2.}\]
This gives the remarkable theorem:

\emph{Every matrix can be represented as a product of two symmetric matrices. These can always be chosen so that the determinant of one of them is different from zero.}

Or:

\emph{If \(C\) and \(C'\) are conjugate forms, then a symmetric substitution \(P\) of nonvanishing determinant can be determined that transforms \(C\) contragrediently into \(C'\), \(P^{-1}CP = C'\).}

\NFolio{F68}{10}A symmetric matrix \(P\) can always be brought into the form \(RR'\). Then the last equation takes the form
\[R^{-1}CR = R'C'R'^{-1}.\]

\emph{For every bilinear form \(C\) there is a similar form \(R^{-1}CR\) that is symmetric.}

If the elementary divisors of \(|xE-C|\) are all linear, then the normal form of \(C\) has this property.

If the elements of \(C\) are real, then the rational operations by which \(C\) was brought into the form \(PQ\) can all be carried out in the domain of the real quantities, so that the elements of the two symmetric matrices \(P\) and \(Q\) become real as well. Then \(P\) can be transformed by a real orthogonal substitution \(L\) into \(L'PL = R\), where \(r_{\alpha\beta} = 0\) if \(\alpha\) is different from \(\beta\), and \(r_{\alpha\alpha} = r_\alpha\) is real and different from zero. If we set \(L'QL = S\), then \(L'CL = RS\).

\emph{Every real bilinear form \(\sum c_{\alpha\beta} x_\alpha y_\beta\) can be transformed, by subjecting both sets of variables to the same real orthogonal substitution, into a form \(\sum r_\alpha s_{\alpha\beta} x_\alpha y_\beta\) in which \(s_{\alpha\beta} = s_{\beta\alpha}\). It can moreover be arranged that the \(n\) real quantities \(r_\alpha\) are all different from zero.}

I combine the results above with the following theorem (\emph{Wilson, Transactions of the Connecticut Acad. 1908, p. 41; Jackson, Transactions of the American Math. Soc. vol. 10, p. 479}):

\emph{Every matrix that is similar to its reciprocal matrix can be composed of two involutory matrices.}

\emph{If the form \(R\) is similar to the reciprocal form \(R^{-1}\), then \(R\) can be transformed into \(R^{-1}\) by an involutory substitution.}

I will first give a simple proof of this theorem.

A matrix \(P\) is called \emph{involutory} if it satisfies the equation
\[P^2 = E, \qquad P = P^{-1}.\]
If \(R = PQ\) is the product of two involutory matrices, then \(R^{-1} = QP\), and so
\[P^{-1}RP = R^{-1}, \qquad Q^{-1}RQ = R^{-1}.\]

Conversely, let the matrix \(R\) be similar to its reciprocal matrix. If \(A^{-1}RA = R^{-1}\), then \(R\) commutes with \(A^2\), and so also with every function \(B = f(A^2)\) of \(A^2\). If \(C\) is a matrix of nonvanishing determinant, then the function \(B = f(C)\) can be \NFolio{F68}{11}chosen so that \(B^2 = C\). Accordingly, if \(C = A^2\), then \(B^2 = A^2\), and \(B = f(A^2)\) commutes not only with \(R\), but also with \(A\). So if we set
\[P = AB^{-1} = B^{-1}A,\]
then
\[P^2 = A^2B^{-2} = E\]
and
\[P^{-1}RP = A^{-1}(BRB^{-1})A = A^{-1}RA = R^{-1}.\]

If, finally, we set
\[Q = PR = P^{-1}R, \qquad R = PQ,\]
then
\[Q^2 = (P^{-1}RP)R = R^{-1}R = E.\]

Now if \(R\) is an orthogonal matrix, then \(R\) can be transformed into \(R' = R^{-1}\) by a symmetric substitution \(A\). Then \(B = f(A^2)\) and \(P = AB^{-1}\) are also symmetric, as functions of \(A\), and consequently \(P = P^{-1} = P'\) is an orthogonal matrix, and so is
\[Q = PR = R^{-1}P = R'P' = Q'.\]

\emph{Every orthogonal substitution can be composed of two symmetric orthogonal (involutory) substitutions.}

If the orthogonal matrix \(R\) is real, then the symmetric matrix \(A\) that satisfies the system of linear equations \(RA = AR'\) can also be chosen real. Then \(A^2 = AA'\) is the matrix of a positive quadratic form, and hence its characteristic roots are all positive. Therefore the equation \(f(A^2)^2 = A^2\) can also be satisfied by a real function \(f\). A real orthogonal substitution can consequently be composed of two real symmetric orthogonal substitutions (reflections).

\Head{\SecMark{F68-s4}{§ 4}§ 4.}
In formula \Go{en-q-F68-1-8}{(8.)}, \Go{en-F68-s1}{§ 1} the number \(n\) occurs only once, but the numbers \(n_1\), \(n_2\), \(\cdots\) occur twice. This somewhat puzzling circumstance led me to the investigation to which I now turn.

I denote the \emph{trace} of a matrix \(P\) by
\[\chi(P) = \sum\limits_{\alpha} p_{\alpha\alpha}.\]
Then
\[\chi(PQ) = \chi(QP) = \sum\limits_{\alpha,\beta} p_{\alpha\beta}\, q_{\beta\alpha}\]
and hence
\[\chi(PQR) = \chi(QRP) = \chi(RPQ).\]

\NFolio{F68}{12}If \(A\) is a constant matrix, and \(R\) a variable one whose elements \(r_{\alpha\beta}\) are \(n^2\) independent variables, then \(\chi(AR)\) is a linear function of these variables. If the matrices \(A\), \(B\), \(C\), \(\cdots\) are linearly independent, then so are the functions \(\chi(AR)\), \(\chi(BR)\), \(\chi(CR)\), \(\cdots\).

If \(T\) is an \emph{alternating} matrix whose elements \(t_{\alpha\beta} = -t_{\beta\alpha}\) are independent variables, and if \(A\) is a constant alternating matrix, then \(\chi(AT)\) is a linear function of the \(\frac{1}{2}n(n-1)\) variables \(t_{\alpha\beta}\). Since \(t_{\alpha\alpha} = 0\) and \(a_{\alpha\beta}t_{\beta\alpha} = a_{\beta\alpha}t_{\alpha\beta}\), the coefficient of \(t_{\alpha\beta}\) is \(2a_{\beta\alpha}\). If the alternating matrices \(A\), \(B\), \(C\), \(\cdots\) are linearly independent, then so are the linear functions \(\chi(AT)\), \(\chi(BT)\), \(\chi(CT)\), \(\cdots\).

Similar considerations hold for a \emph{symmetric} matrix \(S\) whose elements \(s_{\alpha\beta} = s_{\beta\alpha}\) are \(\frac{1}{2}n(n+1)\) independent variables, if the constant matrices \(A\), \(B\), \(C\), \(\cdots\) are likewise symmetric.

If \(C\) is a given matrix, I now consider all matrices \(R\) that satisfy the equation\FA{q-F68-4-1}
\[CR = RC'.\tag{1.}\]

Since these \(n^2\) equations between the \(n^2\) unknowns \(r_{\alpha\beta}\) are linear, they have a number \(r\) of independent solutions \(R_1\), \(R_2\), \(\cdots\), from which every solution \(R = c_1R_1 + c_2R_2 + \cdots\) can be put together. Now it follows from \Go{en-q-F68-4-1}{(1.)}, by passing to the conjugate matrices, that
\[CR' = R'C'.\tag{2.}\]

If \(R + R' = 2S\) and \(R - R' = 2T\), so that \(R = S + T\), then we therefore also have\FA{q-F68-4-3}
\[CS = SC', \qquad CT = TC', \tag{3.}\]
where \(S\) is a symmetric and \(T\) an alternating matrix.

Let \(s\) be the number of independent symmetric matrices \(S_1\), \(S_2\), \(\cdots\), and \(t\) the number of independent alternating matrices \(T_1\), \(T_2\), \(\cdots\), that satisfy the condition \Go{en-q-F68-4-3}{(3.)}. Between the \(s + t\) matrices there can be no equation
\[a_1S_1 + a_2S_2 + \cdots + b_1T_1 + b_2T_2 + \cdots = 0,\]
because from it, by passing to the conjugate matrices, it would follow that
\[a_1S_1 + a_2S_2 + \cdots - b_1T_1 - b_2T_2 - \cdots = 0.\]
Since, furthermore, every solution \(R\) of the equation \Go{en-q-F68-4-1}{(1.)} can be put together from a symmetric and an alternating one, we have
\[r = s + t. \tag{4.}\]

\NFolio{F68}{13}If \(L\) is any matrix of nonvanishing determinant, it follows from \Go{en-q-F68-4-1}{(1.)} that
\[(LCL^{-1})(LRL') = (LRL')(L'^{-1}C'L'),\]
or, if we set
\[LCL^{-1} = C_0, \qquad LRL' = R_0,\]
\[C_0R_0 = R_0C'_0.\]
Therefore the numbers \(s\) and \(t\) have the same meaning for every form \(LCL^{-1}\) that is similar to the form \(C\) as they have for \(C\). Now \(L\) can be chosen so that \(LCL^{-1} = C'\). Hence \(s\) and \(t\) have the same meaning for \(C'\) too as for \(C\). So there are \(s\) independent symmetric forms \(P_1,\penalty300  P_2,\penalty300  \cdots\) that satisfy the condition\FA{q-F68-4-5}
\[C'P = PC.\tag{5.}\]

Let the \(\frac{1}{2}n(n-1)\) elements \(t_{\alpha\beta} = -t_{\beta\alpha}\) of the alternating matrix \(T\) be independent variables. Then
\[CT - TC' = S\]
is a symmetric matrix whose \(\frac{1}{2}n(n+1)\) elements \(s_{\alpha\beta} = s_{\beta\alpha}\) are linear functions of the variables \(t_{\alpha\beta}\). Now if \(P\) is a solution of the equation \Go{en-q-F68-4-5}{(5.)}, then
\[\chi(PS) = \chi(PCT) - \chi(PTC') = \chi(PCT) - \chi(C'PT) = \chi((PC - C'P)T) = 0.\]
Conversely, if \(P\) is any constant symmetric matrix such that the identical equation \(\chi(PS) = 0\) holds between the functions \(s_{\alpha\beta}\) of the independent variables \(t_{\alpha\beta}\), then \(\chi((PC - C'P)T) = 0\), and consequently all elements of the alternating matrix \(PC - C'P\) vanish.

Between the \(\frac{1}{2}n(n+1)\) functions \(s_{\alpha\beta}\) there are accordingly exactly \(s\) independent linear relations \(\chi(P_1S) = 0,\penalty300  \chi(P_2S) = 0,\penalty300  \cdots\). Consequently there are \(\frac{1}{2}n(n+1) - s\) independent functions among them. The linear equations \(CT - TC' = 0\) between the \(\frac{1}{2}n(n-1)\) unknowns \(t_{\alpha\beta}\) hence have
\[\frac{1}{2}n(n-1) - \left(\frac{1}{2}n(n+1) - s\right) = s - n\]
independent solutions. Since we have denoted the number of their solutions by \(t\), we have
\[s - t = n. \tag{6.}\]

\NFolio{F68}{14}If \(LCL^{-1} = C'\) and \(CR = RC'\), then
\[RLC = RC'L = CRL.\]
Therefore \(RL = U\) commutes with \(C\). Conversely, if \(U\) commutes with \(C\) and \(R = UL^{-1}\), then \(CR = RC'\). Since the determinant of \(L\) does not vanish, the number \(r\) of linearly independent matrices \(R\) is equal to the number of linearly independent matrices \(U\):
\[r = n + 2n_1 + 2n_2 + \cdots. \tag{7.}\]
Thus\FA{q-F68-4-8}
\[s = n + n_1 + n_2 + \cdots, \qquad t = n_1 + n_2 + \cdots. \tag{8.}\]

If \(n_1 = 0\), then also \(n_2 = 0,\penalty300  n_3 = 0,\penalty300  \cdots\), and hence \(r = s = n\) and \(t = 0\).

\emph{If the determinants of order \((n-1)\) of the matrix \(C - xE\) have no divisor in common, then every solution \(R\) of the equation \(CR = RC'\) is a symmetric matrix.}

But these formulas can also be reached by the path used before: Let \(\varepsilon = \pm 1\) and let \(P\) be determined so that
\[PA = \varepsilon AP'.\]
Then, since the normal form \(A\) is symmetric,
\[LB = AM, \qquad B'L' = M'A\]
and hence
\[PM'^{-1}B'L' = \varepsilon LBM^{-1}P', \qquad (L^{-1}PM'^{-1})B' = \varepsilon B(M^{-1}P'L'^{-1}).\]

Now let
\[L^{-1}PM'^{-1} = BU + R,\]
where \(R\) is a constant matrix. Then
\[M^{-1}P'L'^{-1} = U'B' + R'\]
and consequently
\[(BU + R)B' = \varepsilon B(U'B' + R'), \qquad B(U - \varepsilon U')B' = \varepsilon BR' - RB'.\]

From this it follows as above that
\[U = \varepsilon U', \qquad R = \varepsilon R', \qquad BR = RB'.\]

Conversely, if \(R = \varepsilon R'\) and \(BR = RB'\), let \(U\) be an arbitrary matrix that satisfies the condition \(U = \varepsilon U'\). If we then set \(P = L(BU + R)M'\), we have \(PA = \varepsilon AP'\). If \(P\) and \(P - P_0\) are two matrices satisfying this equation to which the same constant matrix \(R\) corresponds, then
\[L^{-1}P_0M'^{-1} = BU_0, \qquad P_0 = LBU_0M' = AMU_0M' = AT,\]
\NFolio{F68}{15}where \(T\), just like \(U_0\), satisfies the condition \(T' = \varepsilon T\). The matrix \(P - AT\) can be reduced in the same way as above. Then to every constant matrix \(R\) that satisfies the conditions
\[R = \varepsilon R', \qquad CR = RC'\]
there corresponds only one \emph{reduced} matrix \(P\) that satisfies the condition
\[PA = \varepsilon AP'.\]
Accordingly \(Q = \varepsilon P'\) and consequently also \(s_{\beta\alpha} = \varepsilon s_{\alpha\beta}\). Then \Go{en-q-F68-1-6}{(6.)}, \Go{en-F68-s1}{§ 1} gives the formulas
\[s = e_1 + 2e_2 + 3e_3 + 4e_4 + \cdots, \qquad t = e_2 + 2e_3 + 3e_4 + \cdots,\]
which agree with the relations \Go{en-q-F68-4-8}{(8.)}.

In conclusion I mention a generalization of the relation \Go{en-q-F68-1-7}{(7.)}, \Go{en-F68-s1}{§ 1}, which is found in the same way, and which brings out the meaning of that formula still more clearly: If \(A\) and \(B\) are two constant matrices, and if\FA{q-F68-4-9}
\[AR = RB, \tag{9.}\]
then, as is well known, the rank of \(R\) is not greater than the degree of the greatest common divisor of the two characteristic functions \(|xE - A|\) and \(|xE - B|\).

Now if \(a_1,\penalty300  a_2,\penalty300  a_3,\penalty300  \cdots\) and \(b_1,\penalty300  b_2,\penalty300  b_3,\penalty300  \cdots\) are the elementary divisors of these two determinants, then the number of linearly independent matrices \(R\) that satisfy the condition \Go{en-q-F68-4-9}{(9.)} is equal to
\[\sum e_{\alpha\beta}, \tag{10.}\]
where \(e_{\alpha\beta}\) denotes the degree of the greatest common divisor of \(a_\alpha\) and \(b_\beta\).

\UnitStart{F69}{1}{1910b. Fermat's Theorem. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1910, pp.~200–208}
\NFolio{F69}{200}\ChapTitle{On Fermat's Theorem. II}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
If for an odd prime number \(p\) there are three numbers not divisible by \(p\) that satisfy the equation
\[a^p + b^p + c^p = 0,\]
then \(p\), as Mr. \textsc{Wieferich} found, must satisfy the condition
\[2^{p-1} \equiv 1 \pmod{p^2}.\]
If then \(2^r - 1\) is divisible by \(p\) and \(r\) is a divisor of \(p - 1 = rs\), then \(2^r - 1\) is divisible by \(p^2\), because
\[\frac{2^{p-1} - 1}{2^r - 1} = 1 + 2^r + 2^{2r} + \cdots + 2^{r(s-1)} \equiv s\]
does not contain the factor \(p\), and the same holds for \(2^r + 1\).

By a most brilliant analysis Mr. \textsc{Mirimanoff} (\emph{Comptes Rendus} 1910) has succeeded in discovering the true source of that relation, and in deriving from it further relations, the most remarkable of which is the condition
\[3^{p-1} \equiv 1 \pmod{p^2}.\]
But since he uses roots of unity and infinite series in the proof, I have tried to derive his results by rational means, using only the most elementary theorems of algebra and number theory, and I have managed to do so with the help of the recursion formula by which the \textsc{Bernoulli} numbers are defined. I do not presuppose any other properties of these numbers, not even \textsc{Staudt}'s theorem. The results of Mr. \textsc{Mirimanoff}'s paper in volume 128 of \textsc{Crelle}'s Journal I will also derive afresh (\Go{en-F69-s3}{§ 3}), as far as I need them.

\Head{\SecMark{F69-s1}{§ 1}§ 1.}
To make computing with the \textsc{Bernoulli} numbers convenient, I follow \textsc{Lucas} and denote them as symbolic powers
\[b^0 = 1, \qquad b^1 = -\frac{1}{2}, \qquad b^{2n} = (-1)^{n-1} B_n, \qquad b^{2n+1} = 0.\]
\NFolio{F69}{201}Then they satisfy the recursion formula \((b+1)^n - b^n = 0\), by means of which \(nb^{n-1}\) is expressed through \(b^{n-2}, \cdots b^0\). Therefore the denominator of \(b^{n-1}\) is a divisor of \(n!\). For \(n = 1\), however, that formula is to be replaced by \((b+1) - b = 1\). If we multiply several such relations by constants and add them together, we get the generally valid formula\FA{q-F69-1-1}
\[f(b+1) - f(b) = f'(0), \tag{1.}\]
in which \(f(x)\) denotes any polynomial in \(x\).

If \(r\) ranges from \(0\) to \(p-1\), then
\[F(x, y) = \sum \binom{y}{r} (x-1)^r\tag{2.}\]
is a polynomial in the two \emph{indeterminates} \(x\) and \(y\), of degree \((p-1)\) in each. If it is expanded in powers of \(y\), the initial term \((r = 0)\) is equal to \(1\). If \(n\) is one of the numbers from \(1\) to \(p-1\), then
\[\text{the coefficient of } y \text{ in } \binom{y}{n} = \frac{y(y-1)\cdots(y-n+1)}{1 \ldotp 2 \ldotp \cdots n} \text{ is equal to } \frac{(-1)^{n-1}}{n}.\]
Therefore\FA{q-F69-1-3}
\[-F'_y(x, 0) = f(x) = \sum \frac{(1-x)^n}{n}. \tag{3.}\]
In general, for \(s = 0,\penalty300  1,\penalty300  \cdots p-1\) (but not for \(s \geq p\)),
\[F(x, s) = x^s \qquad (s < p).\]
The function \(F(0, y)\) of degree \((p-1)\) accordingly has the value \(1\) for \(y = 0\), and the value \(0\) for \(y = 1,\penalty300  2,\penalty300  \cdots p-1\), and hence\FA{q-F69-1-4}
\[F(0, y) = \frac{(y-1)\cdots(y-p+1)}{1 \ldotp 2 \ldotp \cdots p-1} = \binom{y-1}{p-1}. \tag{4.}\]

If \(m\) is a positive integer, then
\[\begin{aligned} F(x, s) x^m = x^{s+m} &= \sum\limits_{t} \binom{s+m}{t} (x-1)^t \\ &= \sum\limits_{r} \binom{s+m}{r} (x-1)^r + (x-1)^p H_s(x), \end{aligned}\]
where \(r\) ranges from \(0\) to \(p-1\) and
\[H_s(x) = \sum\limits_{k} \binom{s+m}{p+k} (x-1)^k.\tag{5.}\]
Now let \(G(x, y)\) be the polynomial of degree \((p-1)\) in the \emph{variable} \(y\) that for \(y = s\) \((= 0,\penalty300  1,\penalty300  \cdots p-1)\) is equal to \(H_s(x)\). Then the two polynomials of degree \((p-1)\) in \(y\)
\[F(x, y) x^m = \sum \binom{y+m}{r} (x-1)^r + (x-1)^p G(x, y)\]
\NFolio{F69}{202}agree for the \(p\) values \(y = s\), and so identically. Thus
\[F(x, y)(x^m - 1) = F(x, y+m) - F(x, y) + (x-1)^p G(x, y). \tag{6.}\]

In this equation I replace the powers of \(y\) by the symbolic powers of \(mb\). It then becomes
\[F(x, mb)(x^m - 1) = F(x, m(b+1)) - F(x, mb) + (x-1)^p G(x, mb).\]
But by \Go{en-q-F69-1-1}{(1)} and (3)
\[F(x, m(b+1)) - F(x, mb) = m F'_y(x, 0) = -mf(x),\]
and hence
\[F(x, mb)(x^m - 1) + mf(x) = (x-1)^p G(x, mb),\]
so that for \(x = 0\)\FA{q-F69-1-7}
\[F(0, mb) - mpq = G(0, mb). \tag{7.}\]
Here
\[f(0) = \sum \frac{1}{n} = pq,\]
and consequently \(q\) is \emph{integral (mod. \(p\))}. That is what I call a fraction whose denominator does not contain \(p\). So if we set\FA{q-F69-1-8}
\[F(x, mb) - (F(0, mb) - mpq)(x-1)^{p-1} = m F(x) = m F_m(x)\tag{8.}\]
and\FA{q-F69-1-9}
\[G(x, mb) - G(0, mb) \frac{x^m - 1}{x - 1} = m x G(x) = m x G_m(x), \tag{9.}\]
we get the equation\FA{q-F69-1-10}
\[F(x)(x^m - 1) + f(x) = (x-1)^p x G(x), \tag{10.}\]
on which the following development rests.

Of the \textsc{Bernoulli} numbers used here, only \(b^{p-1}\) contains the prime number \(p\) in its denominator. But this number does not occur in \(m F(x)\), because by \Go{en-q-F69-1-4}{(4)} the coefficient of \((x-1)^{p-1}\) is, up to \(mpq\), equal to
\[\binom{mb}{p-1} - \binom{mb-1}{p-1} = \binom{mb-1}{p-2} \equiv (mb)^{p-1} - (mb+1)^{p-1};\]
the last step, which is not needed any further here, follows from the congruence
\[(y-1)\cdots(y-p+2) \equiv (y-1)\cdots(y-p+1) - y(y-1)\cdots(y-p+2) \equiv (y^{p-1} - 1) - ((y+1)^{p-1} - 1).\]

\NFolio{F69}{203}Since the polynomial \(G(x)\) of degree \((m-2)\) is found by dividing the left side of the equation \Go{en-q-F69-1-10}{(10)} by \(x(x-1)^p\), the coefficients of this function too are integral \(\pmod{p}\). For \(m = 1\) we have
\[G_1 = 0, \qquad F_1(x) = \frac{f(x)}{1-x}.\]

\Head{\SecMark{F69-s2}{§ 2}§ 2.}
By (4), \Go{en-F69-s1}{§ 1} we have
\[(p-1)!\, F(0, y) = (y-1) \cdots (y-p+1) = y^{p-1} - 1 + p\psi(y),\]
where \(\psi(y)\) is a polynomial in \(y\) with integer coefficients whose degree is only \(p-2\). Therefore
\[(p-1)!\, F(0, mb) = (mb)^{p-1} - 1 + p\psi(mb),\]
and so, since \(\psi(mb)\) is integral \(\pmod{p}\),
\[(p-1)!\, F(0, mb) \equiv m^{p-1} b^{p-1} - 1. \tag{1.}\]
Such a congruence modulo \(p\) means that the difference of the two expressions is a fraction whose numerator is divisible by \(p\), but whose denominator is not. So if \(p\) occurs in the denominator in individual terms, these must cancel on the two sides. But in using such congruences one has to be especially careful, and may not, for example, replace \(m^{p-1}\) by \(1\) or \((p-1)!\) by \(-1\) above.

For \(y = s\) the function \(G(x, y)\) is equal to the sum (5), \Go{en-F69-s1}{§ 1}. So it is the remainder of degree \((p-1)\) that is left when the function
\[\sum\limits_{k} \binom{y+m}{p+k} (x-1)^k\]
of \(y\), of degree \((p+m-1)\), is divided by the function
\[g(y) = y(y-1) \cdots (y-p+1)\tag{2.}\]
of degree \(p\), or by \(\binom{y}{p}\). Therefore \(G(1, y)\) is the remainder that we get on dividing the function \(\binom{y+m}{p}\) of degree \(p\) by \(\binom{y}{p}\), and so is equal to
\[G(1, y) = \binom{y+m}{p} - \binom{y}{p}.\]

By (1), \Go{en-F69-s1}{§ 1}, therefore,
\[G(1, mb) = \frac{m}{p}.\]

\NFolio{F69}{204}Furthermore, by \Go{en-q-F69-1-7}{(7)}, \Go{en-F69-s1}{§ 1}, and (1),
\[(p-1)!\, G(0, mb) \equiv m^{p-1} b^{p-1} - 1\]
and hence by \Go{en-q-F69-1-9}{(9)}, \Go{en-F69-s1}{§ 1}
\[(p-1)!\, G(1) \equiv \frac{(p-1)!}{p} - m^{p-1} b^{p-1} + 1.\]

For \(m = 1\), \(G\) vanishes identically. Therefore (\textsc{Lerch}, Math. Ann. vol. 60, p. 488)
\[b^{p-1} \equiv \frac{(p-1)!}{p} + 1 \tag{3.}\]
and so, if \(m\) is not divisible by \(p\),
\[F(0, mb) \equiv G(0, mb) \equiv \frac{m^{p-1}}{p},\tag{4.}\]
and consequently by \Go{en-q-F69-1-9}{(9)}, \Go{en-F69-s1}{§ 1}\FA{q-F69-2-5}
\[G_m(1) \equiv \frac{1-m^{p-1}}{p}. \tag{5.}\]

Thus
\[G_2 \equiv \frac{1-2^{p-1}}{p}. \tag{6.}\]

\Head{\SecMark{F69-s3}{§ 3}§ 3.}
If, when \(n\) ranges from \(1\) to \(p-1\),\FA{q-F69-3-1}
\[(p-1)!\, F(x, y) + (x-1)^{p-1} = \sum f_{p-s}(x) y^s, \tag{1.}\]
then \(f_n(x)\) is a polynomial of degree \((p-1)\) in \(x\) with integer coefficients,
\[f_1(x) = (x-1)^{p-1}, \qquad f_p(x) = (x-1)^{p-1} + (p-1)!\tag{2.}\]
and by \Go{en-q-F69-1-3}{(3)}, \Go{en-F69-s1}{§ 1}
\[f_{p-1}(x) = -(p-1)!\, f(x). \tag{3.}\]

If in \textsc{Lagrange}'s formula
\[F(x, y) = g(y) \sum \frac{F(x, s)}{g'(s)} \frac{1}{y-s}\]
we put
\[F(x, s) = x^s, \qquad g(y) \equiv y^p - y, \qquad g'(y) \equiv -1,\]
and separate the first term from the \(p-1\) others, we get
\[-F(x, y) \equiv y^{p-1} - 1 + y \sum\limits_{n} \frac{y^{p-1} - n^{p-1}}{y-n} x^n.\]

Consequently by \Go{en-q-F69-3-1}{(1)}
\[f_s(x) \equiv \sum\limits_{n} n^{s-1} x^n,\tag{4.}\]
\NFolio{F69}{205}and in particular\Rem{15}\FA{q-F69-3-5}
\[f_{p-1}(x) \equiv f(x) = \sum \frac{(1-x)^n}{n} \equiv \sum \frac{x^n}{n} = f(1-x) \equiv \frac{x^p - 1 - (x-1)^p}{p}. \tag{5.}\]

Furthermore
\[f_1(x) \equiv \sum x^r = \frac{x^p-1}{x-1},\]
and, if we use the symbol of the logarithmic derivative,
\[f_s(x) \equiv D^{s-1}_{l(x)} \frac{x^p-1}{x-1} \equiv (x^p-1) D^{s-1}_{l(x)} \frac{1}{x-1} \equiv (x-1)^p D^{s-1}_{l(x)} \frac{1}{x-1},\]
because the derivatives of \(x^p-1\) are congruent to \(0\).

So if we set
\[D^{s-1}_{l(x)} \frac{1}{x-1} = \frac{g_s(x)}{(x-1)^s},\]
then
\[f_s(x) \equiv (x-1)^{p-s} g_s(x).\]

Now
\[\frac{g_s(e^u)}{(e^u-1)^s} = D^{s-1}_u \frac{1}{e^u-1} = D^{s-1}_u \frac{1}{e^{u+v}-1} = D^{s-1}_v \frac{1}{e^{u+v}-1}\]
for \(v = 0\), and hence\FA{q-F69-3-6}
\[\frac{g_s(x)}{(x-1)^s} = D^{s-1}_v \left( \frac{1}{xe^v-1} + 1 \right) = D^s_v l(xe^v-1)\tag{6.}\]
for \(v = 0\).

By (4), if \(s > 1\),
\[f_s(x) \equiv (-1)^{s-1} x^p f_s\left(\frac{1}{x}\right), \qquad f(x) \equiv -x^p f\left(\frac{1}{x}\right). \tag{7.}\]

Now by \Go{en-q-F69-1-8}{(8)}, \Go{en-F69-s1}{§ 1}\FA{q-F69-3-8}
\[m\left(\frac{1}{2} f(x) - F_m(x)\right) \equiv f_p(x) + m^2 b^2 f_{p-2}(x) + m^4 b^4 f_{p-4}(x) + \cdots + m^{p-3} b^{p-3} f_3(x), \tag{8.}\]
so that\FA{q-F69-3-9}
\[F(x) \equiv x^p F\left(\frac{1}{x}\right) + f(x),\tag{9.}\]
and hence by \Go{en-q-F69-1-10}{(10)}, \Go{en-F69-s1}{§ 1}
\[G(x) \equiv x^{m-2} G\left(\frac{1}{x}\right). \tag{10.}\]
Thus \(G_3(-1) \equiv 0\) and by (5), § 2\Rem{15}
\[G_3(x) \equiv \frac{1-3^{p-1}}{2p} (x+1), \qquad G_4(x) \equiv \frac{1-2^{p-1}}{4p} (x^2+6x+1). \tag{11.}\]

\NFolio{F69}{206}For \(m = 1\) the equation \Go{en-q-F69-3-8}{(8)} reads\FA{q-F69-3-12}
\[\frac{1}{2}\,\frac{x+1}{x-1} f(x) \equiv f_p(x) + b^2 f_{p-2}(x) + \cdots + b^{p-3} f_3(x). \tag{12.}\]

\Head{\SecMark{F69-s4}{§ 4}§ 4.}
\emph{If} the equation
\[a^p + b^p + c^p = 0\]
is satisfied by three numbers that are not divisible by \(p\), then, as \textsc{Kummer} has shown, the 6 numbers
\[-\frac{a}{b}, \quad -\frac{c}{b}, \quad -\frac{a}{c}, \quad -\frac{b}{a}, \quad -\frac{b}{c}, \quad -\frac{c}{a}\tag{1.}\]
satisfy the congruences
\[g_{p-1}(x) \equiv 0, \quad B_n g_{p-2n}(x) \equiv 0, \qquad (n = 1, 2, \ldots \tfrac{1}{2}(p-3)),\]
where \(g_s(x)\) is the polynomial of degree \((s-1)\) defined by \Go{en-q-F69-3-6}{(6)}, \Go{en-F69-s3}{§ 3}, or
\[b^s f_{p-s}(x) \equiv 0 \qquad (s = 0, 1, \ldots p-2). \tag{2.}\]
If \(x\) is one of these 6 numbers, then, since \(a+b+c \equiv 0\), they are congruent to
\[x, \quad 1-x, \quad \frac{x}{x-1}, \quad \frac{1}{x}, \quad \frac{1}{1-x}, \quad \frac{x-1}{x}.\]
None of them is congruent to \(0\) or \(1\). If they are not all different, then either they are congruent in pairs to \(-1,\penalty300  2,\penalty300  \frac{1}{2}\), or, if \(p = 6n+1\), in threes to the roots of the congruence \(x^2-x+1 \equiv 0\).

Those 6 numbers, of which at least 2 are different, satisfy by \Go{en-q-F69-3-5}{(5)} and (8), \Go{en-F69-s3}{§ 3} the congruences \(F(x) \equiv 0\) and \(f(x) \equiv 0\), and so by \Go{en-q-F69-1-10}{(10)}, \Go{en-F69-s1}{§ 1} also the congruence \(G(x) \equiv 0\) of degree \((m-2)\). For \(m = 2\) and \(3\), therefore, \(G\) vanishes identically, and consequently by \Go{en-q-F69-2-5}{(5)}, \Go{en-F69-s2}{§ 2}
\[2^{p-1} \equiv 1 \text{ and } 3^{p-1} \equiv 1 \pmod{p^2}. \tag{3.}\]
So if \(m = 2^\alpha 3^\beta\), then also \(m^{p-1} \equiv 1 \pmod{p^2}\), and hence by \Go{en-q-F69-2-5}{(5)}, \Go{en-F69-s2}{§ 2} \(G_m(x)\) is divisible by \(x-1\) for these values of \(m\).

For every \(m\), since by \Go{en-q-F69-3-5}{(5)}, \Go{en-F69-s3}{§ 3}
\[f(-1) \equiv \frac{2^p-2}{p} \equiv 0,\]
we have by \Go{en-q-F69-3-9}{(9)}, \Go{en-F69-s3}{§ 3} also \(F(-1) \equiv 0\) and consequently also \(G(-1) \equiv 0\). Since \(xf'(x) \equiv f_p(x)\), \(f(x) \pmod{p}\) is divisible by \((x+1)^2\) (but not by \((x+1)^3\)), and accordingly, because \NFolio{F69}{207}of the equation\FA{q-F69-4-4}
\[(x^m-1) F_m(x) + f(x) = (x-1)^p x G_m(x),\tag{4.}\]
so is \(G_{2n}(x)\). This can also be seen by differentiating the congruence (10), \Go{en-F69-s3}{§ 3} and then setting \(x = -1\). According to \textsc{Cauchy} the function
\[\frac{x^p-1-(x-1)^p}{p} \equiv f(x)\]
is divisible by \(x^2-x+1\), and so is \(G_{6n}(x)\). Because \(G_3 \equiv 0\), \(f(x) \equiv -(x^3-1) F_3(x)\) is divisible by \(x^2+x+1\), and hence so is \(G_{3n}(x)\). The function \(G_4(x)\) vanishes for \(x = 1,\penalty300  -1,\penalty300  -1\), and so identically. Therefore \(f(x)\) and \(G_{4n}(x)\) are divisible by \(x^2+1\). The function \(G_6(x)\) is divisible by \((x-1)(x+1)^2(x^2-x+1)\), and so is zero; likewise, if \(p > 5\), \(G_8(x)\), which is divisible by \((x-1)(x+1)^2(x^2+1)\) and besides vanishes for two more values (1). Thus \(f(x)\) and \(G_{8n}(x)\) are divisible by \(x^4+1\). So
\[(x-1) f(x) \text{ is divisible by } (x^6-1)(x^8-1) \pmod{p}.\]
For \(G_5(x)\), on the other hand, all that can be established in this way is that it is congruent to one of the two expressions
\[-\frac{5^{p-1}-1}{2p}(x^3+1) \text{ or } \frac{5^{p-1}-1}{2p}(x+1)(x-2)(2x-1),\]
to the first only if \(p = 6n+1\). So if it is not true that
\[5^{p-1} \equiv 1 \pmod{p^2},\]
then the congruences (2) can have in common only the roots \(-1,\penalty300  2,\penalty300  \frac{1}{2}\) or, if \(p = 6n+1\), the roots of the congruence \(x^3 \equiv -1\).

\Head{\SecMark{F69-s5}{§ 5}§ 5.}
Since the two functions
\[x(x-1)^{p-1} \text{ and } \frac{x^m-1}{x-1}\]
of degrees \(p\) and \(q = m-1\) are relatively prime, two polynomials
\[F(x) \text{ and } G(x)\]
of degrees \(p-1\) and \(q-1\) can be determined so that
\[x(x-1)^{p-1} G(x) - \frac{x^m-1}{x-1} F(x)\]
becomes equal to the given polynomial
\[\frac{f(x)}{x-1} = -\sum \frac{(1-x)^{n-1}}{n},\]
\NFolio{F69}{208}and because the degree of the latter is \(p-2 < p+q\), those functions are completely determined by this condition (\textsc{Jacobi}, \textsc{Crelle}'s Journal, vol. 15). Since these two functions are also completely determined \(\pmod{p}\) by the congruence
\[x(x-1)^p G(x) - (x^m-1)\left(F(x) - \frac{1}{2} f(x)\right) \equiv \frac{1}{2}(x^m+1) f(x),\]
we get the relations \Go{en-q-F69-3-9}{(9)} and (10), \Go{en-F69-s3}{§ 3} by replacing \(x\) by \(\frac{1}{x}\).

If \(\mu\) is an \(m\)th root of unity different from \(1\), then by \Go{en-q-F69-3-12}{(12)}, \Go{en-F69-s3}{§ 3}
\[(\mu-1)^p \mu G(\mu) = f(\mu),\tag{1.}\]
and hence by \textsc{Lagrange}'s formula
\[m G_m(x) = \frac{(x^m-1)}{x-1} \sum\limits_{\mu} \frac{f(\mu)}{(1-\mu)^{p-1}}\,\frac{1}{x-\mu}. \tag{2.}\]

Since
\[\prod (x-\mu) = \frac{x^m-1}{x-1}, \qquad \prod (1-\mu) = m,\]
the coefficients of \(G(x)\) are integral \(\pmod{p}\), and consequently by \Go{en-q-F69-4-4}{(4)}, \Go{en-F69-s4}{§ 4} so are those of \(F(x)\). The purpose of the investigation carried out here is therefore to prove, for the two functions defined in this simple way, that \(F(x)\) can be put together from the \(\frac{1}{2}(p+1)\) functions \(b^s f_{p-s}(x) \pmod{p}\) (formula \Go{en-q-F69-3-8}{(8)}, \Go{en-F69-s3}{§ 3}), and that
\[G(1) \equiv \sum \frac{f(\mu)}{(1-\mu)^p} \equiv \frac{1-m^{p-1}}{p}.\tag{3.}\]
Now if \(G_m \equiv 0\) for a prime number \(p\), then also \(f(\mu) \equiv 0\). This gives the conditions
\[1 + \frac{1}{2} + \cdots + \frac{1}{\left[\frac{p}{m}\right]} \equiv 0 \qquad (m = 2, 3, 4, 6, 8),\tag{4.}\]
or in another form
\[\sum \frac{1}{n} \equiv 0, \qquad n \equiv k \pmod{m}, \tag{5.}\]
where \(n\) runs only through those of the numbers \(1, 2 \cdots p-1\) that leave the same remainder \(k\) \(\pmod{m}\).

\UnitStart{F71}{1}{1910c. Bernoulli Numbers and Euler Polynomials}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1910, pp.~809–847}
\NFolio{F71}{809}\ChapTitle{On the Bernoulli Numbers and the Euler Polynomials}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
\Center{(Presented on July 14, 1910 [see p. 687 above].)}
\ShortRule
The theory of the \textsc{Bernoulli} numbers, neglected for a time after \textsc{Euler}'s fundamental discoveries, has again attracted more attention thanks to its connections with \textsc{Fermat}'s theorem and to the ingenious generalization by Mr. \textsc{Hurwitz}. The present account, which pays particular attention to the arithmetical part of the theory, contains, besides the known theorems, most of them with simplified proofs, a number of new results, chief among them the properties of these numbers for the modulus \(2^n\). To give the dry subject a certain charm, I have refrained from using transcendental functions, and I therefore start from the following definition of the \textsc{Bernoulli} numbers \(h^n\).

There is a polynomial of degree \((n+1)\) that for every positive integral value of the variable \(x\) is equal to
\[S_n(x) = 1^n + 2^n + \cdots + (x-1)^n.\]
Its derivative has the value \(h^n\) for \(x = 0\) and the value \((-h)^n\) for \(x = 1\).

Instead of the power sums one can also use the elementary symmetric functions. The sum of the products of any \(n\) distinct numbers among \(1,\penalty300  2,\penalty300  \cdots x-1\) is a polynomial of degree \(2n\) in \(x\) that vanishes for \(x = 1,\penalty300  2,\penalty300  \cdots n\) and is therefore divisible by \((x-1)(x-2)\cdots(x-n)\). If we replace \(x\) in it by \(-x\), then for every positive integral value of the new variable it becomes equal to the sum of the products of any \(n\) numbers, equal or distinct, among \(1, 2 \cdots x\), and, divided by \(\binom{x+n}{n}\), equal to (\textsc{Wronski})
\[T^n(x) = \frac{n!\,\Delta^x 0^{x+n}}{(x+n)!}.\]
\NFolio{F71}{810}This function has the value \(h^n\) for \(x = -1\), and its derivative has the value \(\frac{1}{n}(-h)^n\) for \(x = 0\). To \textsc{Lucas}, to whom this theory owes so much, the thought seems to have been foreign of taking \(T^n(x)\) as a polynomial, \emph{a function of one variable}, whose values can be given for all integral values of \(x\) with the exception of the values \(-1, -2 \cdots -n\), so that they can be regarded as known, and which for \(x = -1\) can be used to define the \textsc{Bernoulli} numbers. To call the values \(T^n(-2), \cdots T^n(-n)\) \textsc{Bernoulli} numbers of higher order, or even \emph{ultrabernoullian} numbers, seems to me not a very happy choice, and more apt to frighten people off.

These developments are connected with a representation of the \textsc{Bernoulli} numbers by determinants, new, I believe, whose elements are not binomial coefficients, as in the trivial representations, but the reciprocals of the natural numbers. I get it from a half-forgotten formula of \textsc{Euler},
\[f'(x) = \Delta f(x) - \frac{1}{2}\Delta^2 f(x) + \frac{1}{3}\Delta^3 f(x) - \frac{1}{4}\Delta^4 f(x) + \cdots.\]

The \textsc{Euler} numbers, which should not be put on the same level as the \textsc{Bernoulli} numbers, are treated here only as special values (for \(x = i\)) of the \textsc{Euler} polynomials, which play such an important part in \textsc{Kummer}'s developments on \textsc{Fermat}'s theorem. If in these we set \(x\) equal to a primitive \(m\)\textsuperscript{th} root of unity, we get (\textsc{Sylvester}, \emph{Comptes Rendus, tom. 52, p. 163}) the \textsc{Euler} numbers of order \(m\), which would deserve a closer investigation, especially for \(m = 3\). For \(m = 2\), that is, for \(x = -1\), we get the tangent coefficients, whose theory has not been separated sharply enough, in the accounts given so far, from that of the \textsc{Bernoulli} numbers proper.

The residues of the \textsc{Euler} numbers for the modulus \(2^n\) have especially remarkable properties, some of which \textsc{Stern} discovered but did not prove. I likewise prove everything that \textsc{Sylvester} states about their residues for the modulus \(p^n\).

The \textsc{Bernoulli} function \(S_n(x)\) does not play the great part here that it plays in other accounts. Working with the symbolic powers \(h^n\) makes it superfluous, and the purpose that this function mainly serves I achieve (\Go{en-F71-s9}{§ 9}) by a method of a special kind, which turns symbolic difference equations into actual ones.

I have not gone into the \textsc{Maclaurin} summation formula. At bottom it achieves too little, since it yields only for \NFolio{F71}{811}integral values of \(x\) formulas that are needed, in the theory of the gamma function and its logarithmic derivatives, for unrestricted values of the argument.

\Head{\SecMark{F71-s1}{§ 1}§ 1.}
Every polynomial in \(x\)
\[f(x) = c_0 + c_1 x + c_2 x^2 + \cdots + c_n x^n\]
can be brought, and in only one way, to the form
\[f(x) = a_0 + a_1 x + a_2\, x(x-1) + \cdots + a_n\, x(x-1) \cdots (x-n+1).\]
If, moreover, the coefficients \(c_0,\penalty300  c_1,\penalty300  \cdots c_n\) are integers, then so are \(a_0,\penalty300  a_1,\penalty300  \cdots a_n\). For comparing the coefficients of \(x^n\) gives \(a_n = c_n\). Furthermore,
\[f(x) - c_n\, x(x-1) \cdots (x-n+1)\]
is a polynomial of degree \((n-1)\) with integral coefficients. If the three assertions just made are assumed to be proved for such a polynomial, then their truth follows for the polynomial \(f(x)\) of degree \(n\). If we set
\[\binom{x}{n} = \frac{x(x-1) \cdots (x-n+1)}{1 \ldotp 2 \cdots n}, \qquad \binom{x}{0} = 1\]
then\FA{q-F71-1-1}
\[\Delta \binom{x}{n+1} = \binom{x+1}{n+1} - \binom{x}{n+1} = \binom{x}{n}. \tag{1.}\]
So if \(f(x)\) is brought to the form
\[f(x) = b_0 + b_1 \binom{x}{1} + b_2 \binom{x}{2} + \cdots + b_n \binom{x}{n} = \sum b_r \binom{x}{r}\]
and if we set
\[g(x) = b + \sum b_r \binom{x}{r+1}\]
then
\[\Delta g(x) = g(x+1) - g(x) = f(x).\]

When \(f(x)\) is given arbitrarily, the polynomial \(g(x)\) is completely determined by this condition up to an additive constant \(b\). For if \(g(x) + h(x)\) is another one, then \(h(x+1) = h(x)\), so \(k = h(0) = h(1) = h(2) = \cdots\), and consequently \(h(x) - k\) vanishes identically. The function \(g(x)\) is of degree \((n+1)\), and the coefficient of \(x^{n+1}\) is \(\frac{c_n}{n+1}\). If \(g(0) = 0\), I set \(g(x) = \Delta^{-1} f(x)\).

Let \(S_n(x) = \Delta^{-1} x^n\) be the polynomial that is determined by the conditions\FA{q-F71-1-2}
\[S_n(x+1) - S_n(x) = x^n, \qquad S_n(0) = 0\tag{2.}\]
\NFolio{F71}{812}(cf. \textsc{Sonin}, \emph{\textsc{Crelle}'s Journal, vol. 116, p. 133}). Then
\[S'_n(x+1) - S'_n(x) = nx^{n-1},\]
and hence
\[\frac{1}{n}\left(S'_n(x) - S'_n(0)\right) = S_{n-1}(x),\]
because this function satisfies the conditions that determine \(S_{n-1}(x)\). So if we set
\[S'_n(x) = h^0 x^n + nh^1 x^{n-1} + \binom{n}{2} h^2 x^{n-2} + \cdots + h^n,\]
then
\[S'_{n-1}(x) = h^0 x^{n-1} + (n-1)h^1 x^{n-2} + \binom{n-1}{2} h^2 x^{n-3} + \cdots + h^{n-1}.\]
Consequently the same constants \(h^0,\penalty300  h^1,\penalty300  \cdots h^{n-1}\) appear there as in \(S'_{n-1}(x)\). To these is added the new number
\[S'_n(0) = h^n. \tag{3.}\]
The \textsc{Bernoulli} numbers \(h^n\) defined in this way I take, following \textsc{Lucas} and \textsc{Cesàro}, as symbolic powers, and I write
\[S'_n(x) = (x+h)^n, \qquad S_n(x) = \frac{1}{n+1}\left((x+h)^{n+1} - h^{n+1}\right). \tag{4.}\]
If we then set \(x = 0\) in the equation
\[(x+1+h)^n - (x+h)^n = nx^{n-1}\]
we get\FA{q-F71-1-5}
\[(h+1)^n = h^n, \qquad (n > 1)\tag{5.}\]
except for \(n = 1\), where \((h+1) - h = 1\). This recursion formula, which expresses \(nh^{n-1}\) by \(h^{n-2}, \cdots h^1\) and \(h^0 = 1\), determines the \textsc{Bernoulli} numbers completely, and \((n+1)!\,h^n\) is an integer. If we multiply \Go{en-q-F71-1-5}{(5.)} by an arbitrary constant \(c_n\), set \(n = 0,\penalty300  1,\penalty300  2,\penalty300  \cdots\) and add the equations so obtained, we get\FA{q-F71-1-6}
\[f(h+1) - f(h) = f'(0), \tag{6.}\]
and if here we replace \(f(t)\) by \(f(x+t)\),
\[f(x+h+1) - f(x+h) = f'(x), \quad \Delta^{-1} D f(x) = f(x+h) - f(h), \quad D \Delta^{-1} f(x) = f(x+h).\]
So if \(x\) is a positive integer, then\FA{q-F71-1-7}
\[f'(0) + f'(1) + \cdots + f'(x-1) = f(x+h) - f(h)\tag{7.}\]
and in particular
\[0^n + 1^n + \cdots + (x-1)^n = \frac{1}{n+1}\left((x+h)^{n+1} - h^{n+1}\right) = S_n(x). \tag{8.}\]
For \(n = 0\) we have to set \(0^0 = 1\) here.

\NFolio{F71}{813}If we set \(f(x)=\binom{x}{n+1}\), then \Go{en-q-F71-1-1}{(1.)} and \Go{en-q-F71-1-6}{(6.)} give\FA{q-F71-1-9}
\[\binom{h}{n}=\frac{(-1)^n}{n+1},\qquad h(h-1)\cdots(h-n+1)=\frac{(-1)^n n!}{n+1}. \tag{9.}\]

\Head{\SecMark{F71-s2}{§ 2}§ 2.}
Let \(f(x)\) be a polynomial whose coefficients are integers. If we bring it to the form
\[f(x)=a_0+a_1x+a_2x(x-1)+\cdots+a_nx(x-1)\cdots(x-n+1),\]
then by \Go{en-q-F71-1-9}{(9.)} \Go{en-F71-s1}{§ 1}
\[f(h)=\sum(-1)^r\frac{a_r r!}{r+1}, \tag{1.}\]
where \(a_r\) is an integer. Now \(r!\) is divisible by \(r+1\), except when \(r+1=2, 4\) or an odd prime number \(p\). For such a prime
\[S_n(p)=0^n+1^n+\cdots+(p-1)^n\equiv 0 \pmod{p} \tag{2.}\]
also for \(n=0\), where \(0^0=1\), but not when \(n>0\) and is divisible by \(p-1\). For if \(g\) is not divisible by \(p\), then the numbers \(0g,\penalty300  1g,\penalty300  \cdots (p-1)g\) are congruent to the numbers \(0,\penalty300  1,\penalty300  \cdots p-1\), and hence \(S_n(p)\equiv g^nS_n(p)\). Now if \(g\) is a primitive root of \(p\), then \(g^n\equiv 1\) only when \(n\) is divisible by \(p-1\). In this case \(S_n(p)\equiv -1\).

Accordingly, if \(\varphi(x)\) is a polynomial of degree \((p-2)\), then also
\[\varphi(0)+\varphi(1)+\cdots+\varphi(p-1)\equiv 0.\]

If \(\varphi(x)\) is the sum of the first \(p-1\) terms of \(f(x)=\varphi(x)+\psi(x)\), then
\[\psi(x)=a_{p-1}x(x-1)\cdots(x-p+2)+a_px(x-1)\cdots(x-p+1)+\cdots,\]
so \(\psi(0)=\psi(1)=\ldots=\psi(p-2)=0\) and
\[\psi(p-1)=a_{p-1}(p-1)!.\]

Hence
\[f(0)+f(1)+\cdots+f(p-1)\equiv a_{p-1}(p-1)! \pmod{p}.\]

Furthermore,
\[f(0)+f(1)+f(2)+f(3)=4a_0+6a_1+8a_2+6a_3\equiv 2a_1+2a_3 \pmod{4},\]
and accordingly
\[f(h)=g+\sum\frac{f(0)+f(1)+\cdots+f(p-1)}{p}. \tag{3.}\]
Here \(g\) is an integer. The values that \(p\) runs through are the number 4 and the odd prime numbers that are \(\leq n+1\). The numerator that belongs to the denominator \(p=4\) is an even number. In \NFolio{F71}{814}particular,
\[h^n-\sum\frac{S_n(p)}{p}\]
is an integer, and so, when \(n\) is even, is\FA{q-F71-2-4}
\[h^n+\sum\frac{1}{p}, \tag{4.}\]
where \(p\) runs only through the prime numbers for which \(n\) is divisible by \(p-1\).

This is the way by which \textsc{Schläfli} (\emph{Quarterly Journ. vol. VI, 1864}; cited neither in the \emph{Enzyklopädie} nor by \textsc{Saalschütz}) first undertook to prove the v. \textsc{Staudt-Clausen} theorem. Many authors have taken pains to simplify the proof (\textsc{Kluyver}, \emph{Math. Ann. vol. 53}). The account above differs from the earlier ones especially in that the values of the integers \(a_0,\penalty300  a_1,\penalty300  \cdots a_n\) are not calculated at all.

Since the function \(S_n(x)\) of degree \((n+1)\) vanishes for \(x=0\), we have
\[S_n(x)=\sum a_r\, r!\binom{x}{r+1},\]
where \(r\) goes from 0 to \(n\). By \Go{en-q-F71-1-1}{(1.)} and \Go{en-q-F71-1-2}{(2.)} \Go{en-F71-s1}{§ 1}, therefore,
\[x^n=\sum a_r\, r!\binom{x}{r}.\]
Hence \(a_r\) is an integer and
\[0^n+1^n+\cdots+(p-1)^n\equiv a_{p-1}(p-1)! \pmod{p}.\]
If in the expression
\[\frac{S_n(x)}{x}=\sum\frac{a_r\, r!}{r+1}\binom{x-1}{r}\]
we set \(x\) equal to a positive integer, then every term in it becomes an integer, except when \(r+1=2, 4\) or \(p\). For \(r+1=p\), too, the corresponding term is integral, except when \(n\) is divisible by \(p-1\), and so \(n\) is even. But then
\[\binom{x-1}{p-1}=\frac{(x-1)(x-2)\cdots(x-p+1)}{1\ldotp 2\cdots p-1}\]
is divisible by \(p\), unless \(x\) itself is divisible by \(p\). Finally, \(a_1=1\) and, when \(n\) is even, \(2(a_1+a_3)\equiv 1^n+2^n+3^n\equiv 2 \pmod{4}\), so \(a_3\) is even. Therefore
\[\frac{S_n(x)}{x}+\sum\frac{1}{p}\tag{5.}\]
is an integer (v. \textsc{Staudt}). Here \(p\) runs only through the prime numbers dividing \(x\) for which \(n\) is divisible by \(p-1\).

\NFolio{F71}{815}But if \(n\) is odd and \(>1\), then \(\frac{S_n(x)}{x}\) is an integer, except when \(x\equiv 2 \pmod{4}\). In that case \(\frac{S_n(x)}{x}+\frac{1}{2}\) is one.

\Head{\SecMark{F71-s3}{§ 3}§ 3.}
If in the equation
\[f(h+1)=f(h)+f'(0)\]
we replace the function \(f(t)\) by \(f(-t)\), we get
\[f(-h-1)=f(-h)-f'(0)\]
and hence
\[f(h+1)+f(-h-1)=f(h)+f(-h),\]
or, if we replace \(f(t)\) by \(f(x+t)\),
\[g(x)=f(x+h+1)-f(x-h)=f(x+h)-f(x-h-1)=g(x-1).\]
Therefore \(g(x)\) is a constant, \(g'(x)=0\), and because this holds for every function \(f(x)\),\FA{q-F71-3-1}
\[f(-h)=f(h+1)=f(h)+f'(0), \tag{1.}\]
that is, \(h^{2n+1}=0\), except for \(h^1=-\frac{1}{2}\). For example,
\[\binom{h}{n}=\binom{-h-1}{n}=(-1)^n\binom{h+n}{n},\]
so
\[\binom{h+n}{n}=\frac{1}{n+1}. \tag{2.}\]
Furthermore, if \(n>1\), then \((-h)^n=h^n\), and hence\FA{q-F71-3-3}
\[S_n(x)=(-1)^{n+1}S_n(1-x)\qquad (n>0), \tag{3.}\]
which also follows from the fact that the expression on the right satisfies the conditions \Go{en-q-F71-1-2}{(2.)} \Go{en-F71-s1}{§ 1}.

I call a fraction \emph{integral} \(\pmod{m}\) if its denominator is relatively prime to \(m\), and \emph{divisible} by \(m\), or congruent to 0 \(\pmod{m}\), if in addition its numerator is divisible by \(m\). Two fractions, which need not be integral individually, are called \emph{congruent} \(\pmod{m}\) if their difference is congruent to 0. If a fraction is integral, then so is every fraction congruent to it.

If \(p\) is an odd prime number and \(x<p\) a positive integer, then
\[S_{p-1}(x+1)=1^{p-1}+2^{p-1}+\cdots+x^{p-1}\equiv x \pmod{p}.\]
So the function \(S_{p-1}(x+1)-x\) of the variable \(x\) is divisible by \(p\) for \(x=0,\penalty300  1,\penalty300  \cdots p-1\). If
\[\begin{aligned} S_{p-1}(x+1)-x=a_0+a_1x+a_2x(x-1)+\cdots+a_{p-1}x(x-1)\cdots(x-p+2)\\ +a_px(x-1)\cdots(x-p+1), \end{aligned}\]
\NFolio{F71}{816}then comparing coefficients gives \(a_p=\frac{1}{p}\). But if we set \(x=0,\penalty300  1,\penalty300  \cdots p-1\) in turn, we see that \(a_0,\penalty300  a_1,\penalty300  2a_2,\penalty300  \cdots (p-1)!\,a_{p-1}\) are integers divisible by \(p\). Therefore, identically,
\[\frac{(x+h+1)^p}{p}-x\equiv\frac{1}{p}x(x-1)\cdots(x-p+1) \pmod{p},\]
so by \Go{en-q-F71-3-1}{(1.)}
\[(x-h)^p-px\equiv x(x-1)\cdots(x-p+1) \pmod{p^2}\]
or
\[(x+h)^p-px\equiv x(x+1)\cdots(x+p-1) \pmod{p^2}. \tag{4.}\]
Accordingly
\[h^{p-1}\equiv\frac{(p-1)!}{p}+1 \pmod{p}, \tag{5.}\]
and if we set
\[x(x-1)\cdots(x-p+1)=x^p+f_1x^{p-1}+\cdots+f_{p-1}x\]
then (\textsc{Glaisher}, \emph{Quarterly Journ. tom. 31, p. 321})
\[nf_n\equiv -ph^n \pmod{p^2}. \tag{6.}\]

\Head{\SecMark{F71-s4}{§ 4}§ 4.}
The original proof of v. \textsc{Staudt} can be simplified considerably by proving the congruence\FA{q-F71-4-1}
\[S_n(p)\equiv ph^n \pmod{p}\tag{1.}\]
by induction. We have \(S_0(p)=p\), and \(S_1(p)=\frac{1}{2}p(p-1)\equiv ph^1 \pmod{p}\), and when \(p>2\), even \(\pmod{p^2}\). We can therefore assume that for every index \(m<n\) the assertion has already been proved. Since \(S_m(p)\) is an integer, \(ph^m\) is then integral \(\pmod{p}\); that is, the denominator of \(h^m\) contains \(p\) at most to the first power. Now\FA{q-F71-4-2}
\[\begin{aligned} S_n(p)=ph^n+p\frac{n}{2}(ph^{n-1})+p^2\frac{n(n-1)}{2\ldotp 3}(ph^{n-2})+p^3\frac{n(n-1)(n-2)}{2\ldotp 3\ldotp 4}(ph^{n-3})\\ +\cdots+p\frac{p^{r-1}}{r+1}\binom{n}{r}(ph^{n-r})+\cdots, \end{aligned} \tag{2.}\]
from which the truth of the assertion can be seen if \(p\) is odd.

If \(n\) is even, then \(h^{n-1}=h^{n-3}=\ldots=0\), so \(S_n(2)\equiv 2h^n \pmod{2}\), and if \(n>2\), even \(\pmod{4}\).

\NFolio{F71}{817}But if \(n\) is odd, then, since \(S_n(2) = 1\), formula \Go{en-q-F71-4-1}{(1.)} is not correct. On the other hand, \(2h^n \equiv \frac{1}{2} S_n(4) \pmod{2}\) always.

So if \(n\) is even, \(h^n - \frac{S_n(p)}{p}\) is a fraction whose denominator does not contain \(p\). If \(p\) runs through the prime numbers that are \(\leq n+1\), then accordingly
\[h^n - \sum \frac{S_n(p)}{p}\]
is an integer, since the denominator contains no prime number. Now
\[S_n(p) = 0^n + 1^n + \cdots + (p-1)^n\]
is divisible by \(p\), except when \(n\) is divisible by \(p-1\), and then it is \(\equiv -1 \pmod{p}\). With this v. \textsc{Staudt}'s theorem is proved.

With the help of formula \Go{en-q-F71-4-1}{(1.)} we see from equation \Go{en-q-F71-4-2}{(2.)} that, if \(p > 3\), we even have\FA{q-F71-4-3}
\[S_n(p) \equiv p h^n \pmod{p^2}\tag{3.}\]
except when \(n \equiv 1 \pmod{p-1}\), but then too when \(n = 1\) or is divisible by \(p\).

If \(n \equiv 1 \pmod{p-1}\), and so is odd, then \(h^n = 0\) and \(p h^{n-1} \equiv -1 \pmod{p}\) and hence (also for \(p = 3\))
\[S_n(p) \equiv -\frac{n}{2} p \pmod{p^2} \qquad (n \equiv 1 \;\mathrm{mod.}\; p-1).\tag{4.}\]
The congruence \Go{en-q-F71-4-3}{(3.)} therefore always holds (and also for \(p = 3\)) when \(n < 2p-1\). By \textsc{Newton}'s formulas
\[S_n + f_1 S_{n-1} + \cdots + f_{n-1} S_1 + n f_n = 0 \qquad (n < p-1).\]
Now since \(f_1,\penalty300  \cdots f_{n-1},\penalty300  S_1,\penalty300  \cdots S_{n-1}\) are divisible by \(p\), we have
\[-n f_n \equiv S_n \equiv p h^n \pmod{p^2}.\]

If \(n\) is odd, then in the product \(f_r S_{n-r}\) the factor with odd index is even divisible by \(p^2\), and hence
\[-n f_n \equiv S_n \equiv p^2 \frac{n}{2} h^{n-1} \pmod{p^3}\]
or
\[\frac{2 f_n}{p^2} \equiv -h^{n-1} \pmod{p} \qquad (n \text{ \emph{odd}}). \tag{5.}\]

\NFolio{F71}{818}In a similar way we find from the formula \(\frac{(2+h)^{2n+1}}{2n+1} = S_{2n}(2) = 1\),
\[(2n+1)(1-2h^{2n}) = 4 \binom{2n+1}{3} (2h^{2n-2}) + 16 \binom{2n+1}{5} (2h^{2n-4}) + \cdots\]
that\FA{q-F71-4-6}
\[2h^{2n} \equiv 4n+1 \pmod{16}\tag{6.}\]
except for \(n = 1\), where the congruence holds only \(\pmod{8}\)\Rem{16}. This congruence \(\pmod{8}\) was already stated by v. \textsc{Staudt}, who interpreted it as a relation between the sum \(\sum \frac{1}{p}\) that appears in formula \Go{en-q-F71-2-4}{(4.)} \Go{en-F71-s2}{§ 2} and the number of prime numbers \(p\) that occur in it (\textsc{Stern}, \emph{\textsc{Crelle}'s Journal, vol. 81}). But this is only an apparent relation, since for every system of \(n\) odd numbers \(q\) the sum \(\sum \frac{1}{q} \equiv n \pmod{2}\), and it is better suited to veil the true character of the relation than to make it clear. The real source of the congruence \Go{en-q-F71-4-6}{(6.)} and of more general ones of a similar kind,
\[2h^{2n} \equiv 1 - \frac{4}{3} n \pmod{32} \qquad (n > 2)\tag{7.}\]
\[2h^{2n} \equiv 1 - \frac{4}{3} n - 32 \binom{n}{2} \pmod{2^9} \qquad (n > 4)\tag{8.}\]
I will uncover in \Go{en-F71-s6}{§ 6}, and at the same time I will clear up the circumstance that they do not hold for the smallest values of \(n\).

\Head{\SecMark{F71-s5}{§ 5}§ 5.}
Because of the equations \Go{en-q-F71-1-2}{(2.)} \Go{en-F71-s1}{§ 1} and \Go{en-q-F71-3-3}{(3.)} \Go{en-F71-s3}{§ 3} it is enough to follow the course of the function \(S_n(x)\) in the interval from \(0\) to \(\frac{1}{2}\). By \Go{en-q-F71-3-1}{(1.)} \Go{en-F71-s3}{§ 3}
\[(2h+1)^{2n-1} = 0.\]

Now I assert that\FA{q-F71-5-1}
\[(-1)^n (x+h)^{2n-1} > 0 \qquad \left(0 < x < \frac{1}{2}\right).\tag{1.}\]
For suppose that this has already been proved for a value \(n\). Then also\FA{q-F71-5-2}
\[(-1)^n ((x+h)^{2n} - h^{2n}) > 0. \qquad \left(0 < x \leq \frac{1}{2}\right).\tag{2.}\]
For this function increases constantly while \(x\) goes from \(0\) to \(\frac{1}{2}\), because its derivative is positive; and since it vanishes for \(x = 0\), it is positive in the whole interval. But because \NFolio{F71}{819}the function \((x+h)^{2n+1}\) is zero for \(x = 0\) and \(\frac{1}{2}\), its derivative, and so \((x+h)^{2n}\), vanishes for a value \(a\) between \(0\) and \(\frac{1}{2}\). If we put this value into \Go{en-q-F71-5-2}{(2.)}, we see that\FA{q-F71-5-3}
\[(-1)^{n-1} h^{2n} = B_n > 0\tag{3.}\]
is positive and different from zero.

The function
\[(-1)^{n+1} (x+h)^{2n+1}\]
does not vanish for any value \(b\) between \(0\) and \(\frac{1}{2}\). For otherwise it would vanish for the three values \(0,\penalty300  b,\penalty300  \frac{1}{2}\), its first derivative for two values lying between them, and its second derivative \Go{en-q-F71-5-1}{(1.)} for yet another value between \(0\) and \(\frac{1}{2}\), contrary to the hypothesis. Therefore this function always has the same sign, and since for small values of \(x\) this agrees with the sign of \((-1)^{n+1} h^{2n}\), it is always positive. I take this simple proof by induction from the book of Mr. \textsc{Selivanov} on \emph{Differenzenrechnung} \textup{[Calculus of Differences]}, § 33.

\textsc{Euler}, on the other hand, established the fact \Go{en-q-F71-5-3}{(3.)} from a formula that \textsc{Lucas} generalized in the following way. Since \(F(x) = S_m(x) S_n(x)\) is divisible by \(x^2\), we have \(F'(0) = 0\). Furthermore, by \Go{en-q-F71-1-2}{(2.)}, \Go{en-F71-s1}{§ 1}
\[F(x+1) - F(x) = x^m S_n(x) + x^n S_m(x) + x^{m+n}.\]
Therefore
\[h^m S_n(h) + h^n S_m(h) + h^{m+n} = 0\]
or, if the symbol \(h'\) means the same as \(h\),
\[h^m \frac{(h+h')^{n+1} - h'^{n+1}}{n+1} + h^n \frac{(h+h')^{m+1} - h'^{m+1}}{m+1} = -h^{m+n}, \tag{4.}\]
accordingly for \(m = 0\)\FA{q-F71-5-5}
\[(h+h')^n + (n-1) h^n + n h^{n-1} = 0, \tag{5.}\]
so, because \((-h)^m = h^m\) except for \(m = 1\),
\[(h-h')^n = (h+h'+1)^n = -(n-1) h^n \qquad (n > 1). \tag{6.}\]
If we write \textsc{Euler}'s equation \Go{en-q-F71-5-5}{(5.)} in the form
\[(2n+1) B_n = \underset{r}{\sum}{}_{1}^{n-1} \binom{2n}{2r} B_r B_{n-r}, \tag{7.}\]
it shows that \(B_n\) is positive and increases constantly from \(n = 4\) on.

\NFolio{F71}{820}\Head{\SecMark{F71-s6}{§ 6}§ 6.}
By equation \Go{en-q-F71-1-7}{(7.)} \Go{en-F71-s1}{§ 1}
\[f'(x) + f'(x+1) + \cdots + f'(x+m-1) = f(x+m+h') - f(x+h'),\]
so if we replace the powers of \(x\) by those of the symbol \(mh\),
\[f'(mh) + f'(mh+1) + \cdots + f'(mh+m-1) = f(m(h+1)+h') - f(mh+h').\]
Now by \Go{en-q-F71-1-6}{(6.)} \Go{en-F71-s1}{§ 1}
\[f(m(h+1)+x) - f(mh+x) = m f'(x),\]
and accordingly the right side of that formula is equal to \(m f'(h)\). If we replace \(f'\) by \(f\), we get the relation\FA{q-F71-6-1}
\[f(mh) + f(mh+1) + \cdots + f(mh+m-1) = m f(h). \tag{1.}\]

I pass over the relations analogous to formula \Go{en-q-F71-5-5}{(5.)} \Go{en-F71-s5}{§ 5} to which one is led for small values of \(m\) by setting \(f(x) = S_n(x)\) here.

From the equations\FA{q-F71-6-2}
\[(2h)^n + (2h+1)^n = 2h^n\tag{2.}\]
and\FA{q-F71-6-3}
\[(4h)^n + (4h+1)^n + (4h+2)^n + (4h+3)^n = 4h^n\tag{3.}\]
together with the formula\FA{q-F71-6-4}
\[(4h+3)^n = (-1)^n (4h+1)^n\tag{4.}\]
which follows from \Go{en-q-F71-3-1}{(1.)} \Go{en-F71-s3}{§ 3}, we get
\[2h^n - 2^n h^n = (2h+1)^n = (4h+1)^n. \qquad (n \text{ \emph{even}}). \tag{5.}\]

If we denote this expression by \(k^n\), as a symbolic power, then for every even function \(f(x)\) we also have
\[f(k) = f(2h+1) = f(4h+1),\]
and accordingly
\[(k^2-1)^m = 2^{2m} (h+h^2)^m = 2^{3m} (h+2h^2)^m.\]

Now
\[2(h+2h^2)^m = (2h^m) + 2m(2h^{m+1}) + 4 \binom{m}{2} (2h^{m+2}) + \cdots,\]
which is odd when \(m\) is even, but exactly divisible by 2 when \(m > 1\) and odd. Therefore \((k^2-1)^m\) is exactly divisible by \(2^{3m-1}\) or \(2^{3m}\), according as \(m\) is even or odd. The number
\[\left(\frac{k^2-1}{8}\right)^m = \left(\frac{h+h^2}{2}\right)^m = (h+2h^2)^m\]
\NFolio{F71}{821}has for \(m = 1,\penalty300  2,\penalty300  \cdots 6\) the values
\[-\frac{1}{2\ldotp 3}, \frac{1}{2\ldotp 3\ldotp 5}, -\frac{1}{3\ldotp 5\ldotp 7}, \frac{1}{2\ldotp 3\ldotp 5\ldotp 7}, -\frac{1}{3\ldotp 7\ldotp 11}, \frac{191}{2\ldotp 3\ldotp 5\ldotp 7\ldotp 11\ldotp 13}.\]
Now identically
\[k^{2n} = (1 + (k^2 - 1))^n = 1 + n(k^2 - 1) + \binom{n}{2}(k^2 - 1)^2 + \binom{n}{3}(k^2 - 1)^3 + \cdots\]
and hence\FA{q-F71-6-6}
\[\begin{aligned} 2h^{2n} - 2^{2n}h^{2n} = 1 &- \frac{2^2}{3}n + \frac{2^5}{3\ldotp 5}\binom{n}{2} - \frac{2^9}{3\ldotp 5\ldotp 7}\binom{n}{3} + \frac{2^{11}}{3\ldotp 5\ldotp 7}\binom{n}{4} \\ &- \frac{2^{15}}{3\ldotp 7\ldotp 11}\binom{n}{5} + \frac{2^{17}\ldotp 191}{3\ldotp 5\ldotp 7\ldotp 11\ldotp 13}\binom{n}{6} - \cdots. \end{aligned} \tag{6.}\]
What is remarkable about this sum is that in each successive term the exponent of 2 is greater by 2 or 4 units than in the one before. Consequently one can make from it a congruence \(\pmod{2^m}\) valid for all values of \(n\), by breaking off the series at a suitable place. Thus the terms written out above give the residue of the left side \(\pmod{2^{21}}\). Two special cases of this formula I have already mentioned in \Go{en-F71-s4}{§ 4}. Analogously,
\[2h^{2n} \equiv 1 - \frac{4}{3}n + \frac{32}{15}\binom{n}{2} - 2^9\binom{n}{3} \pmod{2^{11}} \qquad (n > 5). \tag{7.}\]

In place of the fractional numbers on the left one can also put the integers \(2(1 - 2^{2n})h^{2n}\).

Formula \Go{en-q-F71-6-6}{(6.)} can also be put into words like this: If from the odd fractions
\[(2^{2n} - 2)B_n \qquad (n = 1, 2, 3, \cdots)\]
we form the sums of any two consecutive ones, they are all divisible by 4. The quotients are all odd. If from these we again form the sums of any two consecutive ones, they are (by way of exception) all divisible by 8. The quotients are odd, their sums all divisible by 16, the quotients odd, their sums divisible by 4, and so from here on they are divisible alternately by 16 and by 4. That these properties of the \textsc{Bernoulli} numbers have, as far as I know, escaped the attention of the arithmeticians until now is probably due mainly to the fact that they are hard to derive with the help of the exponential function.

In the account above it is the sums of any two consecutive terms of a sequence that appear, instead of the differences, because the numbers \(k^{2n}\) are alternately positive and negative. In general I will call a sequence \(u^0\), \(u^1\), \(u^2, \cdots\) a \textsc{Stern} sequence (\emph{\textsc{Crelle}'s Journal, vol. 79, p. 96}) if it satisfies the following \NFolio{F71}{822}condition: If \(p^{s_n}\) is the highest power of the prime number \(p\) contained in \(\Delta^n u^0\), then \(s_n > s_{n-1}\). From
\[(u - 1)^n u^r = (u - 1)^n u^0 + r(u - 1)^{n+1} u^0 + \binom{r}{2}(u - 1)^{n+2} u^0 + \cdots\]
it follows (cf. \emph{\textsc{Jacobis} Werke vol. 6, p. 174; \textsc{Crelle}'s Journal, vol. 36, p. 135}) that
\[\Delta^n u^r = \Delta^n u^0 + r\Delta^{n+1} u^0 + \binom{r}{2}\Delta^{n+2} u^0 + \cdots.\]
Hence in a \textsc{Stern} sequence the \(n\)\textsuperscript{th} differences
\[\Delta^n u^0, \Delta^n u^1, \Delta^n u^2, \cdots\]
are all exactly divisible by \(p^{s_n}\).

\Head{\SecMark{F71-s7}{§ 7}§ 7.}
The recursion formula
\[(1 - h)^{m+1} = (-h)^{m+1} + m + 1\]
has been compared with \textsc{Newton}'s formulas. If in the equation
\[\frac{1}{m!} + \underset{r}{\sum}{}_{0}^{m} \frac{(-1)^{r+1} h^r}{(m + 1 - r)!\, r!} = 0\]
we put
\[f_n = \frac{1}{(n + 1)!}, \quad s_n = \frac{(-1)^{n+1} h^n}{n!},\]
it reads
\[s_m + f_1 s_{m-1} + \cdots + f_{m-1} s_1 + m f_m = 0,\]
since
\[\frac{1}{m!} - \frac{1}{(m + 1)!} = m f_m.\]
So if \(z_1, \cdots z_{n-1}\) are the roots of the equation
\[z^{n-1} + f_1 z^{n-2} + \cdots + f_{n-1} = 0,\]
then, if \(m < n\), \(s_m\) is the sum of their \(m\)\textsuperscript{th} powers. If we set \(z = \frac{1}{x}\), it follows from this:

\emph{If \(0,\penalty300  x_1,\penalty300  \cdots x_{n-1}\) are the roots of the equation}\FA{q-F71-7-1}
\[x + \frac{x^2}{1\ldotp 2} + \cdots + \frac{x^n}{n!} = 0 \tag{1.}\]
\emph{and if \(0 < m < n\), then}\FA{q-F71-7-2}
\[\frac{(-h)^m}{m!} = -\underset{r}{\sum}{}_{1}^{n-1} \frac{1}{x_r^m}. \tag{2.}\]

\NFolio{F71}{823}By a theorem of \textsc{Hermite} these roots are all imaginary, with the exception of one when \(n\) is even. The formula also remains correct when \(n\) becomes infinitely large. Then \(\pm 2\pi i r\) are the roots of the equation \(e^x = 1\), and we have
\[\frac{(2\pi i h)^{2n}}{(2n)!} = -2 \underset{r}{\sum}{}_{1}^{\infty} \frac{1}{r^{2n}} = -2\zeta(2n), \tag{3.}\]
so, because
\[\zeta(1 - s) = \frac{2}{(2\pi)^s} \cos\left(\frac{\pi}{2}s\right)\Gamma(s)\zeta(s),\]
and \(\zeta(0) = -\frac{1}{2}\) (\textsc{Lipschitz}, \emph{\textsc{Crelle}'s Journal, vol. 96}),
\[n\zeta(1 - n) = (-1)^{n-1} h^n. \tag{4.}\]
This formula comprises all the representations of the \textsc{Bernoulli} numbers as definite integrals that have been developed since \textsc{Abel}.

With the help of the well-known representations of the power sums of the roots of an equation by its coefficients, one can derive from \Go{en-q-F71-7-2}{(2.)} representations of the \textsc{Bernoulli} numbers that are ready-made but of little use. More general formulas of this kind were found by \textsc{Kronecker}, who replaces equation \Go{en-q-F71-7-1}{(1.)} by another in which arbitrarily many indeterminate quantities occur. A connection with the power sums of the roots of two equations, essentially different from the one above, I will develop in \Go{en-F71-s11}{§ 11}.

The simplest expressions for the \textsc{Bernoulli} numbers come from the calculus of differences. From the symbolic formulas
\[\Delta u^r = (u - 1)u^r, \; \Delta^n u^r = (u - 1)^n u^r, \; f(\Delta)u^r = f(u - 1)u^r, \; (1 + \Delta)^n u^r = u^{r+n}\]
it follows, if we replace \(u^r\) by \(f(r)\), that
\[f(m) = (1 + \Delta)^m f(0) = \sum \binom{m}{r} \Delta^r f(0)\]
and hence identically (\textsc{Newton})\FA{q-F71-7-5}
\[f(x) = \sum\limits_{r} \binom{x}{r} \Delta^r f(0), \tag{5.}\]
because this equation of degree \(n\) holds for every positive number \(x = m\). By \Go{en-q-F71-1-9}{(9.)} \Go{en-F71-s1}{§ 1}, consequently,
\[f(h) = \sum (-1)^r \frac{1}{r + 1} \Delta^r f(0), \tag{6.}\]
and if we replace \(f(t)\) by \(f(x + t)\),
\[f(x + h) = \sum (-1)^r \frac{1}{r + 1} \Delta^r f(x),\]
\NFolio{F71}{824}so for \(x = 1\) by \Go{en-q-F71-3-1}{(1.)} \Go{en-F71-s3}{§ 3}
\[f(-h) = \sum (-1)^r \frac{1}{r + 1} \Delta^r f(1)\]
or, because
\[\Delta^r f(1) - \Delta^r f(0) = \Delta^{r+1} f(0)\]
we have
\[f(-h) - f(0) = \sum (-1)^{r+1} \frac{1}{r(r + 1)} \Delta^r f(0). \tag{7.}\]
In particular,\FA{q-F71-7-8}
\[h^n = \sum (-1)^r \frac{1}{r + 1} \Delta^r 0^n = (-1)^n \sum (-1)^{r+1} \frac{1}{r(r + 1)} \Delta^r 0^n. \tag{8.}\]

From the basic formula\FA{q-F71-7-9}
\[f(x + z) = \sum \binom{z}{r} \Delta^r f(x)\tag{9.}\]
it follows that
\[\begin{aligned} \sum \binom{z}{r} \Delta^r (x f(x)) = (x + z) f(x + z) &= \sum (x + z) \binom{z}{r} \Delta^r f(x) \\ &= \sum (x + r) \binom{z}{r} \Delta^r f(x) + \sum (r + 1) \binom{z}{r + 1} \Delta^r f(x)\end{aligned}\]
and from this, by comparing coefficients,
\[\Delta^r (x f(x)) = (x + r)\Delta^r f(x) + r\Delta^{r-1} f(x) = x\Delta^r f(x) + r\Delta^{r-1} f(x + 1), \tag{10.}\]
for example,\FA{q-F71-7-11}
\[\Delta^r 0^{n+1} = r(\Delta^r 0^n + \Delta^{r-1} 0^n) = r\Delta^{r-1} 1^n. \tag{11.}\]

But if we set \(x = 0\), \(z = h\), \(f(x) = x^n\), we get\FA{q-F71-7-12}
\[h^{n+1} = \sum (-1)^{r+1} \frac{1}{(r + 1)(r + 2)} \Delta^r 0^n, \qquad h^n + h^{n+1} = \sum (-1)^r \frac{1}{r + 2} \Delta^r 0^n. \tag{12.}\]
Special cases of equation \Go{en-q-F71-7-9}{(9.)} are
\[x^n = \sum \binom{x}{r} \Delta^r 0^n = (-1)^n \sum (-1)^r \binom{x + r}{r} \Delta^r 1^n. \tag{13.}\]
From this it follows, as in \Go{en-F71-s1}{§ 1}, that
\[S_n(x) = \sum \binom{x}{r + 1} \Delta^r 0^n = (-1)^n \sum (-1)^r \binom{x + r}{r + 1} \Delta^r 1^n. \tag{14.}\]

If we set
\[g_n(x) = \sum (-1)^r \Delta^r 0^n \frac{1}{x + r}, \qquad g_n(1) = h^n, \qquad g_n(2) = h^n + h^{n+1},\]
then by \Go{en-q-F71-7-11}{(11.)}
\[\begin{aligned} \Delta g_n(x) &= \sum (-1)^r \Delta^r 0^n \left(\frac{1}{x + r + 1} - \frac{1}{x + r}\right) = \sum (-1)^{r-1} (\Delta^{r-1} 0^n + \Delta^r 0^n) \frac{1}{x + r} \\ &= \sum (-1)^{r-1} \Delta^r 0^{n+1} \frac{1}{r(x + r)} = \frac{1}{x} \sum (-1)^r \Delta^r 0^{n+1} \left(\frac{1}{x + r} - \frac{1}{r}\right), \end{aligned}\]
\NFolio{F71}{825}and hence, because \(\sum (-1)^r \frac{1}{r} \Delta^r 0^n = 0\) by \Go{en-q-F71-7-5}{(5.)},
\[x \Delta g_n(x) = g_{n+1}(x), \qquad g_1(x) = -\frac{1}{x+1} = x \Delta \frac{1}{x}\]
and consequently (\textsc{Bauer}, \emph{\textsc{Crelle}'s Journal, vol. 58, p. 296})
\[\sum (-1)^r \Delta^r 0^n \frac{1}{x+r} = (x\Delta)^n \frac{1}{x}. \tag{15.}\]

Remarkable as this formula is, the function \(g_n(x)\) nevertheless seems to be of little importance.

The formula
\[z^n = \sum \frac{1}{r!} \Delta^r 0^n \, z(z-1) \cdots (z-r+1)\]
can also be written in the shape
\[\sum \frac{1}{r!} \Delta^r 0^n x^r D_x^r x^z = z^n e^{zl(x)} = D_{l(x)}^n x^z.\]
Consequently we also have, identically for every function \(y\) of \(x\),\FA{q-F71-7-16}
\[\sum \frac{1}{r!} \Delta^r 0^n x^r \frac{d^r y}{dx^r} = \frac{d^n y}{dl(x)^n}, \tag{16.}\]
because a linear differential equation of order \(n\) cannot have more than \(n\) linearly independent integrals \(x^0,\penalty300  x^1,\penalty300  x^2,\penalty300  \cdots x^z,\penalty300  \cdots\).

\Head{\SecMark{F71-s8}{§ 8}§ 8.}
The symbolic formulas developed here show an analogy with the properties of a periodic function \(\varphi(u)\), which is of course easily explained from the transcendental definition of the \textsc{Bernoulli} numbers
\[\frac{v}{e^v-1} = e^{hv}, \qquad \frac{e^v}{e^v-1} = \sum \frac{(-h)^n v^{n-1}}{n!}, \tag{1.}\]
the second of which agrees with \Go{en-q-F71-7-2}{(2.)} \Go{en-F71-s7}{§ 7}. The property \Go{en-q-F71-3-1}{(1.)} \Go{en-F71-s3}{§ 3} corresponds to the relation between \(\varphi(u)\) and \(\varphi(-u)\), formula \Go{en-q-F71-5-5}{(5.)} \Go{en-F71-s5}{§ 5} to the addition theorem, equation \Go{en-q-F71-6-1}{(1.)} \Go{en-F71-s6}{§ 6} to the multiplication theorem. It was this analogy that led me to carry over to the \textsc{Bernoulli} numbers also the method of the division of the periods, or of the \textsc{Lagrange} resolvent.

If \(\varrho\) is a root of the equation \(\varrho^m = 1\) different from 1, I set\FA{q-F71-8-2}
\[\begin{aligned} (mh)^n + \varrho^{-1}(mh+1)^n + \varrho^{-2}(mh+2)^n + \cdots &+ \varrho^{-m+1}(mh+m-1)^n \\ &= \frac{m\varrho}{1-\varrho} n H^{n-1}(\varrho), \end{aligned} \tag{2.}\]
\NFolio{F71}{826}and I call the new symbolic powers \(H^n = H^n(\varrho)\) that appear here \textsc{Euler} numbers, of order \(m\) if \(\varrho\) is a primitive \(m\)\textsuperscript{th} root of unity. The factor\FA{q-F71-8-3}
\[\frac{m\varrho}{1-\varrho} = \varrho^{-1} + 2\varrho^{-2} + \cdots + (m-1)\varrho^{-m+1}\tag{3.}\]
is chosen so that \(H^0 = 1\), which means a great simplification for the symbolic calculation. The quantity \(H^n\) depends on \(n\), \(\varrho\) and \(m\).

If \(f(t)\) is again a polynomial in \(t\), then
\[f(mh) + \varrho^{-1} f(mh+1) + \cdots + \varrho^{-m+1} f(mh+m-1) = \frac{m\varrho}{1-\varrho} f'(H), \tag{4.}\]
so if we replace \(f(t)\) by \(\varrho^{-1} f(t+1)\),
\[\varrho^{-1} f(mh+1) + \varrho^{-2} f(mh+2) + \cdots + \varrho^{-m} f(mh+m) = \frac{m}{1-\varrho} f'(H+1).\]

Now
\[f(m(h+1)) = f(mh) + mf'(0)\]
and hence, if we replace \(f'\) by \(f\),
\[f(H+1) = \varrho f(H) + (1-\varrho) f(0), \tag{5.}\]
and accordingly \((H+1)^n = \varrho H^n\). But the recursion formula
\[(H+1)^n = xH^n \qquad (n>0)\tag{6.}\]
determines a system of rational functions of the variable \(x\),
\[H^0 = 1, \quad H^1 = \frac{1}{x-1}, \quad H^2 = \frac{1+x}{(x-1)^2}, \quad H^3 = \frac{1+4x+x^2}{(x-1)^3}, \cdots,\]
in general
\[H^n(x) = \frac{R_n(x)}{(x-1)^n}, \tag{7.}\]
where \(R_n(x)\) is a polynomial of degree \((n-1)\) with integral coefficients. These functions \(R_n(x)\) I call the \emph{\textsc{Euler} polynomials}, even though \textsc{Euler}, \emph{Calc. diff. II, Cap. VII, Nr. 178}, warns against replacing the root of unity \(\varrho\) by a variable \(x\) \((p)\): \emph{Ex his perspicuum est, nisi \(p\) determinatum numerum significet, parum utilitatis hinc ad summas serierum proxime exhibendas redundare} [From this it is clear that, unless \(p\) denotes a definite number, little is gained from it for giving the sums of series approximately]. But then the approximate summation of series is also one of the least uses of these remarkable functions.

The result of the development above is that \(H^n(\varrho)\) is the value of a rational function \(H^n(x)\) for \(x = \varrho\), and that this function is entirely independent of \(m\). So if \(m = rs\) and \(\varrho\) is an \(r\)\textsuperscript{th} root of unity, then
\[\frac{1}{rs} ((rsh)^n + \varrho(rsh+1)^n + \cdots + \varrho^{rs-1}(rsh+rs-1)^n)\]
is independent of \(s\).

\NFolio{F71}{827}From the equation
\[(mh)^n + (mh+1)^n + (mh+2)^n + \cdots + (mh+m-1)^n = mh^n\tag{8.}\]
and equation \Go{en-q-F71-8-2}{(2.)} multiplied by \(\varrho^l\) it follows by addition that
\[(mh+l)^n = h^n - n \sum\limits_{\varrho} \frac{\varrho^{l+1} R_{n-1}(\varrho)}{(\varrho-1)^n},\]
where \(\varrho\) runs through the \(m-1\) \(m\)\textsuperscript{th} roots of unity different from 1. Accordingly
\[m^n \frac{(mh+l)^n - h^n}{n}\tag{9.}\]
is an \emph{integer}, because \Go{en-q-F71-8-3}{(3.)} is one. If we leave out the factor \(m^n\), we get a fraction whose denominator contains only such prime numbers \(p\) as divide \(m\). On the other hand, it contains only prime numbers that divide \(n\) or the denominators of the \textsc{Bernoulli} numbers that occur in the numerator. If \(p\) satisfies both conditions, and if \(r < n\), then \(h^r\) is multiplied by a power of \(m\), and \(mh^r\) does not contain \(p\) in the denominator. But if \(n\) is even, then \(h^n\) is multiplied by \(m^n - 1\). So if \(n'\) is the denominator of \(h^n\), but equal to 1 if \(n\) is odd, and if \(m'\) is the greatest common divisor of \(m^n\) and \(nn'\), then already\FA{q-F71-8-10}
\[m' \frac{(mh+l)^n - h^n}{n}\tag{10.}\]
is an integer, and so, since \(mn\) is divisible by \(m'\), always
\[m((mh+l)^n - h^n). \tag{11.}\]
Here it is assumed that \(l\) is one of the numbers \(0,\penalty300  1,\penalty300  \cdots m-1\). But the results hold for every \(l\), because
\[\frac{1}{n}(mh+m+l)^n = \frac{1}{n}(mh+l)^n + ml^{n-1}.\]
In particular, for \(l = 0\)\FA{q-F71-8-12}
\[m'(m^n-1)\frac{h^n}{n}, \qquad m^n(m^n-1)\frac{h^n}{n}, \qquad m(m^n-1)h^n\tag{12.}\]
is an integer. From this it follows:

\emph{The denominator of \(\frac{h^n}{n}\) contains no other prime number than the denominator of \(h^n\) itself.}

Or: if \(n\) is divisible by \(p^r\), and not by \(p-1\), then the numerator of \(h^n\) is divisible by \(p^r\).

Subtracting \Go{en-q-F71-8-12}{(12.)} from \Go{en-q-F71-8-10}{(10.)} shows that
\[m' \frac{(mh+l)^n - (mh)^n}{n} = m' m^n S_{n-1}\left(\frac{l}{m}\right)\tag{13.}\]
\NFolio{F71}{828}is an integer. The same consideration as above shows that it is enough here to take for \(m'\) the greatest common divisor of \(n\) and \(m^n\).

\Head{\SecMark{F71-s9}{§ 9}§ 9.}
Further progress in the theory of the \textsc{Bernoulli} numbers \(h^n\) depends on the investigation of the \textsc{Euler} polynomials
\[R_n(x) = (x-1)^n H^n(x)\tag{1.}\]
which are determined by the recursion formula\FA{q-F71-9-2}
\[f(H+1) = xf(H) + f(0)(1-x).\tag{2.}\]
If we replace \(x\) in it by \(\frac{1}{x}\), we get
\[xf(H'+1) = f(H') - f(0)(1-x),\]
where \(H'^n = H^n\left(\frac{1}{x}\right)\). If, on the other hand, we replace \(f(t)\) by \(f(-t)\), we find
\[f(-H-1) = xf(-H) + f(0)(1-x)\]
and hence, if we further replace \(f(t)\) by \(f(t+z)\),
\[g(z) = (f(H'+z) - f(-H+z-1)) = x(f(H'+z+1) - f(-H+z)) = xg(z+1),\]
and consequently \(g(z) = 0\). For if \(g(z) = kz^m + \cdots\) were of degree \(m\), then we would have \(k = xk\). Consequently
\[f(H') = f(-H-1) \qquad \left(H'(x) = H\left(\frac{1}{x}\right)\right), \tag{3.}\]
so
\[H^n\left(\frac{1}{x}\right) = (-1)^n x H^n(x), \quad x^{n-1} R_n\left(\frac{1}{x}\right) = R_n(x) \qquad (n>0). \tag{4.}\]
If we set\FA{q-F71-9-5}
\[R_n(x, y) = y^{n-1} R_n\left(\frac{x}{y}\right), \tag{5.}\]
then this homogeneous polynomial of degree \((n-1)\) is accordingly symmetric:\FA{q-F71-9-6}
\[R_n(y, x) = R_n(x, y). \tag{6.}\]

From equation \Go{en-q-F71-9-2}{(2.)} it follows that
\[f(H+z+1) = xf(H+z) + (1-x)f(z),\]
hence, if \(H'\) means the same as \(H\),
\[f(H+H'+1) = xf(H+H') + (1-x)f(H).\]
\NFolio{F71}{829}If in \Go{en-q-F71-9-2}{(2.)} we replace \(f(t)\) by \(tf(t)\), we get
\[(H+1)f(H+1) = xHf(H),\]
and consequently, if we further replace \(f(t)\) by \(f(t+z)\),
\[\begin{aligned} g(z+1) &= xf(H+H'+z+1)+(1-x)(H+1)f(H+z+1)\\ &= x(xf(H+H'+z)+(1-x)(H+1)f(H+z)) = xg(z), \end{aligned}\]
so \(g(z) = 0\), or\FA{q-F71-9-7}
\[f(H+H'+1) = -(1-x)Hf(H) \qquad (H' = H). \tag{7.}\]

Now let \(H'^n\) be what becomes of \(H^n\) when \(x\) is replaced by \(x'\); then
\[\begin{aligned} f(H+H'+1) &= xf(H+H')+(1-x)f(H'),\\ f(H+H'+1) &= x'f(H+H')+(1-x')f(H), \end{aligned}\]
hence
\[(x'-x)f(H+H'+1) = x'(1-x)f(H')-x(1-x')f(H)\]
and in particular
\[(H+H'+1)^n = (1-x)(1-x')\left(\frac{x'H'^n}{1-x'}-\frac{xH^n}{1-x}\right):(x'-x).\]
If we now set \(x' = x\), the left side becomes, by \Go{en-q-F71-9-7}{(7.)}, equal to \(-(1-x)H^{n+1}\). Accordingly
\[\frac{H^{n+1}}{1-x} = -D_x\frac{xH^n}{1-x}\]
or\FA{q-F71-9-8}
\[\frac{R_n}{(1-x)^{n+1}} = D_x\frac{xR_{n-1}}{(1-x)^n}, \tag{8.}\]
accordingly\FA{q-F71-9-9}
\[R_{n+1}(x) = (nx+1)R_n(x)+x(1-x)R'_n(x) = (n+1)xR_n(x)+(1-x)D(xR_n(x))\tag{9.}\]
and, more simply still, by \Go{en-q-F71-9-5}{(5.)}
\[R_{n+1}(x,y) = \frac{\partial(xyR_n)}{\partial x}+\frac{\partial(xyR_n)}{\partial y}. \tag{10.}\]
This gives formula \Go{en-q-F71-9-6}{(6.)} once more, and at the same time we see that the coefficients of \(R_n(x)\) are positive integers. Applying formula \Go{en-q-F71-9-8}{(8.)} repeatedly leads to the result\FA{q-F71-9-11}
\[\frac{xR_n(x)}{(1-x)^{n+1}} = D^n_{l(x)}\frac{1}{1-x}. \tag{11.}\]

From \Go{en-q-F71-9-9}{(9.)} one easily concludes that the \(n-1\) roots of the equation \(R_n(x) = 0\) are all real, negative and distinct, and reciprocal in pairs, except for the root \(-1\) for an even \(n\). If we add \NFolio{F71}{830}to them the two numbers \(0\) and \(-\infty\), then between any two consecutive ones of these \(n+1\) quantities there lies one and only one of the \(n\) roots of the equation \(R_{n+1}(x) = 0\).

\Head{\SecMark{F71-s10}{§ 10}§ 10.}
If in equation \Go{en-q-F71-9-2}{(2.)} \Go{en-F71-s9}{§ 9} we set
\[f(z) = \binom{z}{n}, \qquad f(z+1)-f(z) = \binom{z}{n-1},\]
we get
\[\binom{H}{n} = \frac{1}{x-1}\binom{H}{n-1}\]
and hence\FA{q-F71-10-1}
\[\binom{H}{n} = \left(\frac{1}{x-1}\right)^n, \qquad \binom{H+n}{n} = \left(\frac{x}{x-1}\right)^n, \tag{1.}\]
the latter by replacing \(x\) by \(\frac{1}{x}\). Now
\[f(z) = \sum \Delta^r f(0)\binom{z}{r}, \qquad f(-z) = \sum (-1)^r \Delta^r f(1)\binom{z+r}{r}\]
and consequently\FA{q-F71-10-2}
\[f(H) = \sum \Delta^r f(0)\frac{1}{(x-1)^r}, \qquad f(-H) = \sum \Delta^r f(1)\left(\frac{x}{1-x}\right)^r, \tag{2.}\]
so if in the second we set \(f(z) = (z-1)^n\) (\textsc{Cesàro}, \emph{Nouv. Ann. tom. V, 1886, p. 315}),
\[\frac{xR_n(x)}{(1-x)^n} = \sum \Delta^r 0^n\left(\frac{x}{1-x}\right)^r, \tag{3.}\]
or if in the first we set \(f(z) = z^n\),\FA{q-F71-10-4}
\[R_n(x) = \sum \Delta^r 0^n(x-1)^{n-r}, \tag{4.}\]
and if we put this expression into \Go{en-q-F71-9-9}{(9.)} \Go{en-F71-s9}{§ 9},\FA{q-F71-10-5}
\[xR_{n-1}(x) = \sum \frac{1}{r}\Delta^r 0^n(x-1)^{n-r}. \tag{5.}\]

These representations and the differential equation \Go{en-q-F71-9-9}{(9.)} \Go{en-F71-s9}{§ 9} are closely connected with the relation \Go{en-q-F71-7-11}{(11.)} \Go{en-F71-s7}{§ 7}. They yield the formula\FA{q-F71-10-6}
\[\frac{1}{(n-r)!}R_n^{n-r}(1) = \Delta^r 0^n, \qquad R_n(1) = n!, \tag{6.}\]
by means of which equation \Go{en-q-F71-7-16}{(16.)} \Go{en-F71-s7}{§ 7} can be brought to the shape
\[D^n_{l(x)}f(x) = \frac{1}{n!}D^n_z(f(xz)R_n(z)) \qquad (z = 1).\tag{7.}\]

\NFolio{F71}{831}The relations of the functions \(R_n\) and \(R_{n-1}\) to the \textsc{Bernoulli} number \(h^n\) will occupy us at length later on. By \Go{en-q-F71-7-8}{(8.)} \Go{en-F71-s7}{§ 7} they can, to begin with, be written in the form
\[h^n = \int\limits_{-\infty}^{0}\frac{R_n(x)\,dx}{(x-1)^{n+2}} = \int\limits_{-\infty}^{0}\frac{xR_n(x)\,dx}{(1-x)^{n+2}} = -\int\limits_{-\infty}^{0}\frac{xR_{n-1}(x)\,dx}{(x-1)^{n+2}}.\tag{8.}\]

If we set
\[R_n(x) = \sum_0^{n-1} a_r^{(n)}x^r,\]
then, as \textsc{Worpitzky} (\emph{\textsc{Crelle}'s Journal, vol. 94}) has shown,
\[x^n = \sum\limits_r a_r^{(n)}\binom{x+r}{n}, \qquad S_n(x) = \sum\limits_r a_r^{(n)}\binom{x+r}{n+1}.\tag{9.}\]
But one need only use for \(R_n\) the more convenient expansion in powers of \(x-1\) to see that these are the well-known relations
\[x^n = \sum \Delta^r 0^n\binom{x}{r}, \qquad S_n(x) = \sum \Delta^r 0^n\binom{x}{r+1}.\tag{10.}\]
For since
\[\Delta^{n-r}\binom{x}{n} = \binom{x}{r}, \qquad (1+\Delta)^r f(x) = f(x+r)\]
we have by \Go{en-q-F71-10-4}{(4.)}
\[x^n = \sum \Delta^r 0^n\Delta^{n-r}\binom{x}{n} = R_n(1+\Delta)\binom{x}{n} = \sum a_r^{(n)}(1+\Delta)^r\binom{x}{n} = \sum a_r^{(n)}\binom{x+r}{n}.\]

\Head{\SecMark{F71-s11}{§ 11}§ 11.}
If we set
\[f_n(z) = \binom{z}{n}, \qquad f'_n(0) = (-1)^{n-1}\frac{1}{n},\]
then
\[f'_n(z+1)-f'_n(z) = f'_{n-1}(z)\]
and hence
\[f'_n(H+1)-f'_n(H) = f'_{n-1}(H),\]
so by \Go{en-q-F71-9-2}{(2.)} \Go{en-F71-s9}{§ 9}
\[(x-1)f'_n(H)+(-1)^{n-1}\frac{1-x}{n} = f'_{n-1}(H),\]
or
\[(x-1)^n f'_n(H)-(x-1)^{n-1}f'_{n-1}(H) = -\frac{1}{n}(1-x)^n\]
and consequently
\[-(x-1)^n f'_n(H) = 1-x+\frac{1}{2}(1-x)^2+\cdots+\frac{1}{n}(1-x)^n = L_n(x)\tag{1.}\]
\NFolio{F71}{832}or by \Go{en-q-F71-10-1}{(1.)} \Go{en-F71-s10}{§ 10}
\[L_n(x)f_n(H)+f'_n(H) = 0. \tag{2.}\]
Therefore, if \(m<n\),
\[L_n(x)f_m(H)+f'_m(H)\]
is a polynomial in \(x\) divisible by \((1-x)\), and likewise
\[L_n(x)f(H)+f'(H)\tag{3.}\]
is such a polynomial, of degree \(n\), if \(f(z) = \sum a_m f_m(z)\) is any polynomial of degree \(n\).

If we replace \(x\) by \(\frac{1}{x}\), the same holds of the function
\[x^n\left(L_n\left(\frac{1}{x}\right)f(-H-1)+f'(-H-1)\right),\]
or, if we replace \(f(t)\) by \(f(-t-1)\), of
\[x^n\left(L_n\left(\frac{1}{x}\right)f(H)-f'(H)\right),\]
and so also of
\[x^n\left(L_n(x)+L_n\left(\frac{1}{x}\right)\right)f(H).\]
If we choose \(f = f_n\), we see that the polynomial of degree \(2n\)
\[x^n\left(L_n(x)+L_n\left(\frac{1}{x}\right)\right) \text{ \emph{is divisible by} } (1-x)^{n+1}.\tag{4.}\]
Now
\[L_{n+1} = L_n+\frac{1}{n+1}(1-x)^{n+1}, \qquad L_{n+1}f_n(H)+f'_n(H) = (-1)^n\frac{1-x}{n+1} = (1-x)f_n(h).\]

So if \(m<n\), then
\[L_{n+1}f_m(H)+f'_m(H)-(1-x)f_m(h)\]
and consequently also
\[L_{n+1}(x)f(H)+f'(H)-(1-x)f(h)\tag{5.}\]
is a polynomial divisible by \((1-x)^2\). A fractional function can be decomposed in only one way into a polynomial and a proper fraction. The latter, for the function
\[\frac{L_{n+1}R_n}{(1-x)^{n+1}} \text{ \emph{is equal to} } \frac{nR_{n-1}}{(1-x)^n},\]
or in the expansion of the expression\FA{q-F71-11-6}
\[\frac{L_{n+1}}{1-x}R_n = nR_{n-1}+0(1-x)^{n-1}+(-h)^n(1-x)^n+\cdots\tag{6.}\]
\NFolio{F71}{833}in powers of \(1-x\), \(nR_{n-1}\) represents the sum of the terms from the zeroth to the \((n-2)\)\textsuperscript{th} power. Now
\[-D_x L_{n+1} = 1+(1-x)+\cdots+(1-x)^n = \frac{1}{x}(1-(1-x)^{n+1})\]
and hence by \Go{en-q-F71-9-8}{(8.)} \Go{en-F71-s9}{§ 9}\FA{q-F71-11-7}
\[L_{n+1}D\frac{xR_{n-1}}{(x-1)^n}+\frac{nxR_{n-1}}{(x-1)^n}DL_{n+1} = h^n+k(1-x)+\cdots\tag{7.}\]
or
\[L^n_{n+1}D\frac{xR_{n-1}}{(x-1)^n}+\frac{xR_{n-1}}{(x-1)^n}DL^n_{n+1} = h^n(1-x)^{n-1}+k(1-x)^n+\cdots\]
and consequently by \Go{en-q-F71-10-6}{(6.)} \Go{en-F71-s10}{§ 10}\FA{q-F71-11-8}
\[\left(\frac{L_{n+1}(x)}{1-x}\right)^n xR_{n-1}(x) = (n-1)!-\frac{1}{n}(-h)^n(1-x)^n+\cdots. \tag{8.}\]
The condition that in the expansion of this expression the powers of \(1-x\) from the first to the \((n-1)\)\textsuperscript{th} are missing, or that\FA{q-F71-11-9}
\[\left(1+\frac{1}{2}x+\cdots+\frac{1}{n+1}x^n\right)^n(1-x)R_{n-1}(1-x)-(n-1)!\tag{9.}\]
is divisible by \(x^n\), determines the polynomial \(R_{n-1}(x)\) of degree \((n-2)\) completely. The coefficient of \(x^n\) in that expression is \(-\frac{1}{n}(-h)^n\).

If in \Go{en-q-F71-11-6}{(6.)} we first replace \(L_{n+1}\) by \(L_{n+2}\), and secondly replace \(n\) by \(n+1\) everywhere, we can eliminate \(L_{n+2}\), and so we see that
\[nR_{n+1}R_{n-1}-(n+1)R_n^2 \text{ \emph{is divisible by} } (x-1)^n\tag{10.}\]
and that in it the coefficient of
\[(x-1)^n \text{ \emph{is equal to} } -(n+1)!\,h^n.\]

Formula \Go{en-q-F71-11-7}{(7.)} can be interpreted in the following way. Let \(-s_n\) be the sum of the \(n\)\textsuperscript{th} powers of the roots of the equation\FA{q-F71-11-11}
\[x^n+\frac{1}{2}x^{n-1}+\frac{1}{3}x^{n-2}+\cdots+\frac{1}{n+1} = 0. \tag{11.}\]
Then (\textsc{Glaisher}, \emph{Messenger of Math. 1877, vol. VI, p. 50})
\[s_0 = 1,\quad s_1 = \frac{1}{2},\quad s_2 = \frac{5}{12},\quad s_3 = \frac{3}{8},\quad s_4 = \frac{251}{720},\quad s_5 = \frac{95}{288}\cdots,\]
\[s_n = \int\limits_0^1\binom{z+n-1}{n}\,dz\tag{12.}\]
\NFolio{F71}{834}are positive proper fractions, and moreover \(-s_1,\penalty300  -s_2,\penalty300  \cdots,\penalty300  -s_n\) are the sums of the first, second, \(\cdots\) \(n\)\textsuperscript{th} powers of the roots of the one equation \Go{en-q-F71-11-11}{(11)}. These numbers can be calculated from the recursion formula
\[s_n+\frac{1}{2}s_{n-1}+\frac{1}{3}s_{n-2}+\cdots+\frac{1}{n}s_1+\frac{1}{n+1}s_0 = 1.\tag{13.}\]
For the equation of degree \(n\)\FA{q-F71-11-14}
\[(z-1)\sum(-1)^r\Delta^r 0^{n-1}z^r \equiv \sum(-1)^r\frac{1}{r}\Delta^r 0^n z^r = 0, \tag{14.}\]
or \(z(z-1)R_{n-1}(z-1, z) = 0\), the power sums of the roots are then equal to
\[ns_1,\quad ns_2, \cdots\quad ns_{n-1}, \tag{15.}\]
whereas the sum of their \(n\)\textsuperscript{th} powers is equal to
\[n(s_n+\frac{1}{n!}h^n). \tag{16.}\]
While the roots of equation \Go{en-q-F71-11-11}{(11.)} are all complex, except for one when \(n\) is odd, those of equation \Go{en-q-F71-11-14}{(14.)} are all real, lie between \(0\) and \(1\), and are complementary in pairs (\(z' = 1-z\)).

\Head{\SecMark{F71-s12}{§ 12}§ 12.}
If we put the expansion \Go{en-q-F71-10-4}{(4.)} \Go{en-F71-s10}{§ 10} into equation \Go{en-q-F71-11-6}{(6.)} \Go{en-F71-s11}{§ 11}, we get
\[\begin{aligned} &\sum\frac{1}{s}(1-x)^s\sum(-1)^t\Delta^t 0^n(1-x)^{-t}\\ &\qquad = -n\sum(-1)^r\Delta^r 0^{n-1}(1-x)^{-r}+0(1-x)^0+h^n(1-x)+\cdots, \end{aligned}\]
and from this, by comparing coefficients,\FA{q-F71-12-1}
\[\sum\limits_{s}(-1)^s\frac{1}{s}\Delta^{r+s}0^n = -n\Delta^r 0^{n-1}, \tag{1.}\]
where \(s\) goes from \(1\) to \(n-r\). This formula, or the more general one
\[\sum(-1)^{s-1}\frac{1}{s}\Delta^{r+s}x^n = n\Delta^r x^{n-1}\]
is obtained directly by setting \(f(x) = \Delta^r x^n\) in the equation
\[f'(x) = \sum(-1)^{s-1}\frac{1}{s}\Delta^s f(x).\tag{2.}\]
This equation of \textsc{Euler}, or
\[Df(x) = l(1+\Delta)f(x)\]
\NFolio{F71}{835}is described by \textsc{Lacroix} (\emph{Traité, tom. III, § 937}) as the symbolic inversion of \textsc{Taylor}'s formula
\[f(x+1) = (1+\Delta)f(x) = e^D f(x).\]

The simplest way to get it is to differentiate equation \Go{en-q-F71-7-9}{(9.)} \Go{en-F71-s7}{§ 7} with respect to \(z\) and then set \(z = 0\), or else to form the difference with respect to \(x\) on both sides of the equation
\[f(x+h) = \sum(-1)^{s-1}\frac{1}{s}\Delta^{s-1}f(x).\]

If we replace \(r\) by \(r-1\) and \(s\) by \(s+1\), \Go{en-q-F71-12-1}{(1.)} gives
\[\Delta^r 0^n+\sum(-1)^s\frac{1}{s+1}\Delta^{r+s}0^n = n\Delta^{r-1}0^{n-1}\]
and hence by \Go{en-q-F71-7-11}{(11.)} \Go{en-F71-s7}{§ 7}\FA{q-F71-12-3}
\[\sum\limits_{s}(-1)^s\frac{1}{s(s+1)}\Delta^{r+s}0^n+\frac{n-r}{r}\Delta^r 0^n = 0 \qquad (r = 1, 2, \cdots n-1). \tag{3.}\]

With the help of these \(n-1\) relations one can eliminate the quantities \(\Delta^r 0^n\) from equation \Go{en-q-F71-10-4}{(4.)} \Go{en-F71-s10}{§ 10}, and so one finds the formula
\[\begin{aligned} &\begin{vmatrix} \frac{1}{1\ldotp 2} & \frac{1}{n-1} & 0 & \dots & 0 & 0\\ \frac{1}{2\ldotp 3} & \frac{1}{1\ldotp 2} & \frac{2}{n-2} & \dots & 0 & 0\\ \frac{1}{3\ldotp 4} & \frac{1}{2\ldotp 3} & \frac{1}{1\ldotp 2} & \dots & 0 & 0\\ \dots & \dots & \dots & \dots & \dots & \dots\\ \frac{1}{n-1\ldotp n} & \frac{1}{n-2\ldotp n-1} & \frac{1}{n-3\ldotp n-2} & \dots & \frac{1}{1\ldotp 2} & \frac{n-1}{1}\\ (1-x)^{-n} & (1-x)^{-n+1} & (1-x)^{-n+2} & \dots & (1-x)^{-2} & (1-x)^{-1} \end{vmatrix}\\ &\qquad = -\frac{1}{n!}\sum(-1)^r\Delta^r 0^n(1-x)^{-r} = -\frac{R_n(x)}{n!(x-1)^n}. \end{aligned} \tag{4.}\]

If we replace \((1-x)^{-r}\) here by \(\frac{1}{r\ldotp r+1}\), then by \Go{en-q-F71-7-8}{(8.)} \Go{en-F71-s7}{§ 7} we get\FA{q-F71-12-5}
\[\begin{vmatrix} \frac{1}{1\ldotp 2} & \frac{1}{n-1} & 0 & \dots & 0 & 0\\ \frac{1}{2\ldotp 3} & \frac{1}{1\ldotp 2} & \frac{2}{n-2} & \dots & 0 & 0\\ \frac{1}{3\ldotp 4} & \frac{1}{2\ldotp 3} & \frac{1}{1\ldotp 2} & \dots & 0 & 0\\ \dots & \dots & \dots & \dots & \dots & \dots\\ \frac{1}{n-1\ldotp n} & \frac{1}{n-2\ldotp n-1} & \frac{1}{n-3\ldotp n-2} & \dots & \frac{1}{1\ldotp 2} & \frac{n-1}{1}\\ \frac{1}{n\ldotp n+1} & \frac{1}{n-1\ldotp n} & \frac{1}{n-2\ldotp n-1} & \dots & \frac{1}{2\ldotp 3} & \frac{1}{1\ldotp 2} \end{vmatrix} = \frac{(-1)^n h^n}{n!}. \tag{5.}\]
\NFolio{F71}{836}Other determinants are obtained by replacing \((1-x)^{-r}\) by \(\frac{1}{r+1}\), or, by \Go{en-q-F71-7-12}{(12.)} \Go{en-F71-s7}{§ 7}, by \(\frac{1}{r+1\ldotp r+2}\). Since the recursion formulas for the \textsc{Bernoulli} numbers are linear equations, these numbers can be represented as determinants in many different ways, but no result obtained like this expresses more than those formulas themselves.

\Head{\SecMark{F71-s13}{§ 13}§ 13.}
From the linear equations \Go{en-q-F71-12-3}{(3.)} \Go{en-F71-s12}{§ 12} one can calculate the quantities \(\Delta^r 0^n\). If, with \(n\) a fixed and \(x\) an indeterminate positive integer, we set \(T_n(x)\) or
\[T^n(x) = \frac{n!\,\Delta^x 0^{x+n}}{(x+n)!}, \tag{1.}\]
we get\FA{q-F71-13-2}
\[\begin{vmatrix} \frac{1}{1\ldotp 2} & \frac{1}{x-1} & 0 & \dots & 0 & 0\\ \frac{1}{2\ldotp 3} & \frac{1}{1\ldotp 2} & \frac{2}{x-2} & \dots & 0 & 0\\ \frac{1}{3\ldotp 4} & \frac{1}{2\ldotp 3} & \frac{1}{1\ldotp 2} & \dots & 0 & 0\\ \dots & \dots & \dots & \dots & \dots & \dots\\ \frac{1}{n-1\ldotp n} & \frac{1}{n-2\ldotp n-1} & \frac{1}{n-3\ldotp n-2} & \dots & \frac{1}{1\ldotp 2} & \frac{n-1}{x-n+1}\\ \frac{1}{n\ldotp n+1} & \frac{1}{n-1\ldotp n} & \frac{1}{n-2\ldotp n-1} & \dots & \frac{1}{2\ldotp 3} & \frac{1}{1\ldotp 2} \end{vmatrix} = \frac{T^n(x-n)}{(x-1)(x-2)\cdots(x-n)}, \tag{2.}\]
and consequently \(T^n(x)\) is a polynomial of degree \(n\) in \(x\) divisible by \(x\), for example:
\[\begin{aligned} &T^0 = 1,\quad 2T^1 = x,\quad 4T^2 = x\left(x+\frac{1}{3}\right),\quad 8T^3 = x^2(x+1),\\ &16T^4 = x\left(\left(x^2+\frac{1}{3}\right)(x+2)-\frac{4}{5}\right),\quad 32T^5 = x^2(x+1)\left(x^2+\frac{7}{3}x-\frac{2}{3}\right), \cdots. \end{aligned}\]

By \Go{en-q-F71-7-11}{(11.)} \Go{en-F71-s7}{§ 7}\FA{q-F71-13-3}
\[(x+n)T^n(x)-xT^n(x-1) = nxT^{n-1}(x). \tag{3.}\]

From \Go{en-q-F71-12-5}{(5.)} \Go{en-F71-s12}{§ 12} and \Go{en-q-F71-13-2}{(2.)} we get the second of the two formulas
\[T^n(-1) = h^n,\qquad T'_n(0) = \frac{1}{n}(-h)^n. \tag{4.}\]
The first is obtained from it by dividing \Go{en-q-F71-13-3}{(3.)} by \(x\) and then setting \(x = 0\).

\NFolio{F71}{837}These formulas can also be reached in an entirely elementary way. If we set
\[F_n(x) = (-1)^n \binom{x-1}{n} T^n(-x), \qquad G_n(x) = F_n(-x) = \binom{x+n}{n} T^n(x),\]
then formula \Go{en-q-F71-13-3}{(3.)} turns into
\[F_n(x+1) = F_n(x) + x F_{n-1}(x), \qquad G_n(x) = G_n(x-1) + x G_{n-1}(x)\]
from which, incidentally\Rem{17},
\[\binom{x+n}{n} T^n(x) = \Delta^{-1}(x+1) \Delta^{-1}(x+2) \cdots \Delta^{-1}(x+n-1) \Delta^{-1}(x+n)\tag{5.}\]
follows. The second formula shows that \(G_n(x)\) is the sum of the products of any \(n\) numbers, equal or distinct, among \(1,\penalty300  2,\penalty300  \cdots x\); the first, that \(F_n(x)\) is the sum of the products of any \(n\) distinct ones among the numbers \(1,\penalty300  2,\penalty300  \cdots x-1,\penalty300  0,\penalty300  0,\penalty300  \cdots\). The latter sum is therefore a polynomial of degree \(2n\) in \(x\) that vanishes for \(x = 1,\penalty300  2,\penalty300  \cdots n\). But between these elementary symmetric functions of the numbers \(1,\penalty300  2,\penalty300  \cdots x-1\) and their power sums \(S_n(x)\) there hold \textsc{Newton}'s formulas
\[\sum\limits_{r}{}_{0}^{n-1} (-1)^{n-r} S_{n-r}(x) F_r(x) = -n F_n(x),\]
or, if we replace \(x\) by \(-x\), by \Go{en-q-F71-3-3}{(3.)} \Go{en-F71-s3}{§ 3}\FA{q-F71-13-6}
\[\sum\limits_{r}{}_{0}^{n-1} \binom{x+r}{r} S_{n-r}(x+1) T^r(x) = n \binom{x+n}{n} T^n(x). \tag{6.}\]
If we divide by \(x+1\) and then set \(x = -1\), we get
\[T^n(-1) = S'_n(0) = h^n.\]

If \(n\) is odd, then comparing the coefficients of \(x^2\) in \Go{en-q-F71-13-6}{(6.)} we find
\[T''_n(0) = \frac{n}{n-1} h^{n-1},\]
and comparing the coefficients of \((x+1)^2\),
\[T'_n(-1) = \frac{n(n-2)}{2(n-1)} h^{n-1}.\]

Into the equation
\[(H+1)^n = x H^n, \qquad \sum \binom{n}{s} \frac{R_s}{(x-1)^s} = \frac{x R_n}{(x-1)^n}\]
put the expansions \Go{en-q-F71-10-4}{(4.)} and \Go{en-q-F71-10-5}{(5.)} \Go{en-F71-s10}{§ 10}. Then we get
\[\sum \binom{n}{s} \Delta^r 0^s (x-1)^{-r} = \sum \frac{1}{r} \Delta^r 0^{n+1} (x-1)^{-r+1},\]
\NFolio{F71}{838}and from this, by comparing coefficients,
\[\sum\limits_{s} \binom{n}{s} \Delta^r 0^s = \frac{1}{r+1} \Delta^{r+1} 0^{n+1}\]
or, if we replace \(r\) by \(x\) and \(s\) by \(x+s\),
\[\sum\limits_{s} \binom{n}{s} T^s(x) = \frac{x+n+1}{x+1} T^n(x+1),\]
so by \Go{en-q-F71-13-3}{(3.)} in symbolic shape
\[(T+1)^n - T^n = n T^{n-1}(x+1). \tag{7.}\]
From this one can derive, as in \Go{en-F71-s9}{§ 9}, the relations
\[(x-T)^n = T^n, \qquad f(x-T) = f(T)\tag{8.}\]
and\FA{q-F71-13-9}
\[T^n(x+y) = (T(x)+T(y))^n, \qquad f(T(x+y)) = f(T(x)+T(y))\tag{9.}\]
from which the formulas \Go{en-q-F71-3-1}{(1.)} \Go{en-F71-s3}{§ 3} and \Go{en-q-F71-5-5}{(5.)} \Go{en-F71-s5}{§ 5} result for \(x = y = -1\). If we set only \(y = -1\), we get
\[(T-h)^n - T^n = \frac{n}{x} T^n. \tag{10.}\]

Now
\[\begin{aligned} (z-1)(z-2) \cdots (z-n+1) &= z^{n-1} - F_1(n) z^{n-2} + F_2(n) z^{n-3} - \cdots \\ &= z^{n-1} + (n-1) T^1(-n) z^{n-2} + \binom{n-1}{2} T^2(-n) z^{n-3} + \cdots\end{aligned}\]
or
\[(z-1)(z-2) \cdots (z-n+1) = (z+T(-n))^{n-1}\]
hence for \(z = T(x)\) by \Go{en-q-F71-13-9}{(9.)}
\[(T-1)(T-2) \cdots (T-n+1) = T^{n-1}(x-n). \tag{11.}\]
But since
\[(z-1) \cdots (z-n) + n(z-1) \cdots (z-n+1) = z(z-1) \cdots (z-n+1)\]
we have by \Go{en-q-F71-13-3}{(3.)}
\[T(T-1) \cdots (T-n+1) = \frac{x}{x-n} T^n(x-n). \tag{12.}\]
With the help of this relation the expansion \Go{en-q-F71-10-5}{(5.)} \Go{en-F71-s10}{§ 10} can be brought to the shape
\[\frac{x R_{n-1}(x)}{(n-1)!} = \sum\limits_{r}{}_{0}^{n-1} \binom{T(n)}{r} (x-1)^r \equiv x^{T(n)} \pmod{(x-1)^n}.\tag{13.}\]
Now
\[\binom{u+v}{n} = \sum \binom{u}{r} \binom{v}{s}, \qquad \binom{T(x+y)}{n} = \sum \binom{T(x)}{r} \binom{T(y)}{s}, \qquad (n = r+s).\]
\NFolio{F71}{839}Therefore by \Go{en-q-F71-11-8}{(8.)} \Go{en-F71-s11}{§ 11}\FA{q-F71-13-14}
\[\left(\frac{L_m(x)}{1-x}\right)^n \equiv \sum \binom{T(-n)}{r} (x-1)^r \pmod{(x-1)^m}, \tag{14.}\]
that is, the expansions of the two functions in powers of \(x-1\) agree in the first \(m\) terms.

The considerations above and formula \Go{en-q-F71-13-9}{(9.)} accordingly lead to the result:

\emph{There is a polynomial \(T^n(x)\) of degree \(n\), divisible by \(x\), that has the following values: The product \(\binom{x+n}{n} T^n(x)\) is, when \(x\) is a positive integer, equal to the sum of the products of any \(n\) numbers, equal or distinct, among \(1,\penalty300  2,\penalty300  \cdots x\); but when \(x < -n\) is a negative integer, equal to the sum of the products of any \(n\) distinct numbers among \(1,\penalty300  2,\penalty300  \cdots -x-1\). For the values \(x = -1,\penalty300  -2,\penalty300  \cdots -n\), where that product vanishes,}
\[T^n(-1) = h^n, \qquad T^n(-2) = (h+h')^n, \qquad T^n(-3) = (h+h'+h'')^n, \cdots.\]
These formulas can also be brought (cf. \textsc{Lucas}, \emph{Messenger of Math. tom. VII, 1877, p. 82; Bulletin de la Soc. Math. de France, tom. VI, 1876, p. 57}) to the shape
\[T^n(-x) = (-1)^{x-1} x \binom{n}{x} f(h) \qquad (x = 1, 2, \cdots n)\]
where
\[f(z) = \int\limits_{0}^{z} z^{n-x}(z+1)(z+2) \cdots (z+x-1) dz\]
or also to the form
\[T^n(-x) = (-1)^x x \binom{n}{x} \int\limits_{0}^{1} \Delta_z^{-1} (z^{n-x}(z+1)(z+2) \cdots (z+x-1)) dz.\]
Finally I remark that
\[T^n(1) = \frac{1}{n+1}, \qquad T^n(-n-1) = (-1)^n n!, \qquad T^n(-n) = (-1)^n n! \, s_n.\]

With the exponential function the derivation takes this shape: If \(x\) is a positive integer, then
\[\Delta_u e^{uv} = e^{uv}(e^v-1), \qquad e^{uv}(e^v-1)^x = \Delta_u^x e^{uv} = \sum \frac{v^n}{n!} \Delta_u^x u^n.\]
If we replace \(u\) by \(0\) and \(n\) by \(x+n\), we get
\[(e^v-1)^x = \sum \frac{\Delta^x 0^{x+n}}{(x+n)!} v^{x+n}\]
\NFolio{F71}{840}or
\[\left(\frac{e^v-1}{v}\right)^x = e^{vT}, \tag{15.}\]
from which the formulas above easily follow.

If we set \(e^v-1 = z\), we get (\textsc{Laurent}, \emph{Nouv. Ann. sér. II, tom. XIV, 1875, p. 354}) the formula
\[\left(\frac{l(1+z)}{z}\right)^{-x} = \sum\limits_{r} \binom{T(x)}{r} z^r = \sum\limits_{r} \frac{x}{x-r} T^r(x-r) \frac{z^r}{r!}\tag{16.}\]
which for \(x = -n\) is equivalent to equation \Go{en-q-F71-13-14}{(14.)}.

In the same way the expansion of the expression \(\frac{1}{1-uv}\) leads to the function \(G_n(x)\).

\Head{\SecMark{F71-s14}{§ 14}§ 14.}
I make an elementary number-theoretic application of the relation \Go{en-q-F71-11-9}{(9.)} \Go{en-F71-s11}{§ 11}. If we replace \(x\) in it by \(2x\), then in the expansion of the function
\[\left(1 + x + \frac{4x^2}{3} + 2x^3 + \cdots + \frac{2^n x^n}{n+1}\right)^{n+1} (1-2x) R_n(1-2x) - n!\]
the coefficients of \(x^1\) to \(x^n\) vanish. The coefficients of the factor standing before \(R_n\) are integral \(\pmod{2}\). Let its expansion be \(1 + a_1 x + a_2 x^2 + \cdots\). Then this formula shows:

\emph{The greatest common divisor of the coefficients of the function \(R_n(1-2x)\) is \(2^{n-n_0}\), where \(n_0\) is the sum of the digits of \(n\) in the dyadic number system.}

For in the function \(R_n(1-2x) = b_0 + b_1 x + \cdots + b_{n-1} x^{n-1}\) we have \(b_0 = n!\) and \(b_{n-1} = \pm 2^{n-1}\). The greatest common divisor of these two numbers is \(2^{n-n_0}\), and \(b_1,\penalty300  b_2,\penalty300  \cdots\) are also divisible by it, because \(b_1 + a_1 b_0 = 0\), \(b_2 + a_1 b_1 + a_2 b_0 = 0\), etc. Likewise the divisor of the function \(R_n(1-kx)\) is equal to the greatest common divisor of \(k^{n-1}\) and \(n!\).

The homogeneous function \(R_n(y-2z, y)\) also has the divisor \(2^{n-n_0}\), or, if we set \(y = t+i, z = i\), the function \(R_n(t-i, t+i)\). If in the equation
\[\frac{e^u R_n(e^u)}{(1-e^u)^{n+1}} = D_u^n \frac{1}{1-e^u}\]
we replace \(u\) by \(2iu + i\pi\), we get
\[\frac{-(2i)^n e^{2iu} R_n(-e^{2iu})}{(1+e^{2iu})^{n+1}} = D_u^n \frac{1}{1+e^{2iu}} = \frac{1}{2} D_u^n (1 - i \operatorname{tg} u),\]
so
\[D_u^n \operatorname{tg}(u) = (1 + \operatorname{tg}^2(u)) R_n(\operatorname{tg}(u) - i, \operatorname{tg}(u) + i). \tag{1.}\]
\NFolio{F71}{841}This gives the theorem:

\emph{In the polynomial of degree \((n+1)\) in \(\operatorname{tg}(u)\) that is equal to \(\frac{1}{n!}\,D^n \operatorname{tg}(u)\), all coefficients have odd denominators.}

\Head{\SecMark{F71-s15}{§ 15}§ 15.}
If in equation \Go{en-q-F71-10-2}{(2.)} \Go{en-F71-s10}{§ 10} we set
\[\Delta^r f(0) = \sum\limits_{s} (-1)^{r-s} \binom{r}{s} f(s),\]
we get
\[f(H) = \sum\limits_{r,s} (-1)^s \binom{r}{s} f(s)(1-x)^{-r}.\]
For example,
\[H^a(1-H^b)^c = \sum (-1)^s \binom{r}{s} s^a(1-s^b)^c(1-x)^{-r}.\]
Now let \(p\) be a prime number, and \(b\) divisible by \(p^{e-1}(p-1)\). Then if \(s\) is not divisible by \(p\), \(1-s^b\) is divisible by \(p^e\). But if \(s\) is divisible by \(p\), then \(s^a\) is divisible by \(p^a\). Therefore\FA{q-F71-15-1}
\[H^a(1-H^b)^c \equiv 0 \pmod{(p^a, p^{ec})}, \tag{1.}\]
where \((u, v)\) denotes the greatest common divisor of \(u\) and \(v\). Formulas of this kind, which until now have been derived only with the help of the exponential function, are called \textsc{Kummer} \emph{congruences} (\emph{\textsc{Crelle}'s Journal, vol. 41}). The left side is a fractional function of \(x\) whose denominator is a power of \(1-x\). If we multiply by this power, the expression becomes a polynomial in \(x\) whose coefficients are divisible by the smaller of the two numbers \(p^a\) and \(p^{ec}\). The left side is the \(c\)\textsuperscript{th} difference of the quantities
\[H^a, \qquad H^{a+b}, \qquad H^{a+2b}, \cdots.\]

In particular,
\[1-H^b = \sum (-1)^s \binom{r}{s} (1-s^b)(1-x)^{-r}.\]
If \(s\) is not divisible by \(p\), then \(1-s^b \equiv 0 \pmod{p^e}\), but if \(s\) is divisible by \(p\), then \(s^b \equiv 0\). Therefore
\[1-H^b \equiv \sum (-1)^s \binom{r}{s} (1-x)^{-r},\]
where \(r\) goes from \(0\) to \(b\), and \(s\) runs only through the numbers from \(0\) to \(r\) that are divisible by \(p\). The sum is therefore equal to
\[\frac{1}{p} \sum (-1)^s \binom{r}{s} \varrho^s(1-x)^{-r},\]
if we also sum with respect to \(\varrho\) over the roots of the equation \(\varrho^p = 1\). This is equal \NFolio{F71}{842}to
\[\frac{1}{p} \sum\limits_{r} \left(\frac{1-\varrho}{1-x}\right)^r = -\frac{1-x}{p} \sum \frac{1}{x-\varrho} \left(1-\left(\frac{1-\varrho}{1-x}\right)^{b+1}\right),\]
and \(\frac{1}{p}(1-\varrho)^b\) differs from \(p^{\frac{b}{p-1}-1}\) only by a unit, and so is divisible by \(p^e\)\Rem{18}; finally,
\[\sum \frac{1}{x-\varrho} = \frac{px^{p-1}}{x^p-1}.\]
Therefore\FA{q-F71-15-2}
\[H^b \equiv \frac{x^{p-1}-1}{x^p-1} \pmod{p^e}. \tag{2.}\]
If \(b\) is divisible by \(2^{e-1}\)\Rem{19}, then we even have
\[(x+1)\,R_b(x) \equiv (x-1)^b \pmod{2^{e+1}}. \tag{3.}\]

Similar considerations can be applied to the \textsc{Bernoulli} numbers. If into the formula from \Go{en-F71-s8}{§ 8}
\[k^n = \frac{(mh+l)^{n+1}-h^{n+1}}{n+1} = -\sum \frac{\varrho^{l+1} R_n(\varrho)}{(\varrho-1)^{n+1}}\]
we put
\[R_n(\varrho) = \sum \Delta^r 0^n (\varrho-1)^{n-r}, \qquad \Delta^r 0^n = \sum (-1)^{r-s} \binom{r}{s} s^n,\]
we get
\[k^n = \sum \frac{(-1)^s \varrho^{l+1}}{(1-\varrho)^{r+1}} \binom{r}{s} s^n.\]
If the prime number \(p\) does not divide \(m\), this gives, as above, the \textsc{Kummer} congruence\FA{q-F71-15-4}
\[k^a(1-k^b)^c \equiv 0 \pmod{(p^a, p^{ec})}. \tag{4.}\]

If from the expression \(k^n\) we subtract its value for \(l = 0\), we see that the symbolic powers
\[S^n = m^{n+1} S_n\left(\frac{l}{m}\right)\tag{5.}\]
also satisfy the \textsc{Kummer} congruences. For \(l = 0\) we get the quantities
\[k^n = \frac{(m^{n+1}-1)\,h^{n+1}}{n+1}.\]
But in the congruence \Go{en-q-F71-15-4}{(4.)} only such quantities \(k^n\) occur in which \(n \equiv a \pmod{b}\). Let \(m\) be a primitive root of \(p\), chosen so that \(m^b-1\) is divisible by a sufficiently high power \(p^t\). Then
\[m^{n+1}-1 \equiv m^{a+1}-1 \pmod{p^t}.\]
So if \(a+1\) is not divisible by \(p-1\), the numbers
\[k^n = \frac{h^{n+1}}{n+1}\]
\NFolio{F71}{843}themselves also satisfy the \textsc{Kummer} congruences. The condition stated by \textsc{Sylvester} (loc. cit. p. 307), that \(a+1\) must not be divisible by \(p\) either, is not necessary.

\Head{\SecMark{F71-s16}{§ 16}§ 16.}
By \Go{en-q-F71-15-1}{(1.)} \Go{en-F71-s15}{§ 15} \(H^m \equiv H^n \pmod{p}\), if \(m \equiv n \pmod{p-1}\) and both numbers are \(>0\). But if \(n<p\), then by \Go{en-q-F71-9-11}{(11.)} \Go{en-F71-s9}{§ 9}
\[(1-x)^{p-1-n} x R_n(x) \equiv D^n_{l(x)} \frac{1-x^p}{1-x},\]
because the derivatives of \((1-x)^p \equiv 1-x^p\) are congruent to \(0\). Consequently
\[(1-x)^{p-1-n} R_n(x) \equiv \sum\limits_{r}{}_{1}^{p-1} r^n x^{r-1} \pmod{p}, \qquad (0<n<p)\tag{1.}\]
and in particular
\[(1-x)\,R_{p-2}(x) \equiv 1+\frac{1}{2}x+\cdots+\frac{1}{p-1}x^{p-2}. \tag{2.}\]
Now if \(n>0\),
\[\left(1+\frac{1}{2}x+\cdots+\frac{1}{p-1}x^{p-2}\right)^{p-n}(1-x)\,R_{p-1-n}(1-x)-(p-1-n)!\]
is divisible by \(x^{p-n}\), and so also, mod. \(p\), is
\[((1-x)\,R_{p-2}(x))^p(1-x)\,R_{p-1-n}(1-x)-(p-1-n)!\,((1-x)\,R_{p-2}(x))^n.\]
But since
\[n!\,(p-1-n)! \equiv (-1)^{n-1}, \qquad f(x)^p \equiv f(x^p)\]
it follows that
\[R_{p-1-n}(1-x)-\frac{1}{n!}(x-1)^{n-1} R_{p-2}(x)^n \pmod{p}\tag{3.}\]
is divisible by \(x^{p-n}\), and the coefficient of \(x^{p-n}\) is, if \(n>1\), \(\frac{1}{n}(-h)^{p-n}\). (Cf. \textsc{Jacobi}, \emph{Werke, vol. 6, p. 258}; \emph{\textsc{Crelle}'s Journal, vol. 30.})

From this Mr. \textsc{Mirimanoff} (\emph{\textsc{Crelle}'s Journal, vol. 128, p. 59}) derived three remarkable formulas, which unfortunately no one has yet succeeded in continuing or generalizing. For \(n = 1\) we get
\[R_{p-2}(1-x) \equiv R_{p-2}(x). \tag{4.}\]

If for \(n = 2\) we also replace \(x\) by \(1-x\), then by combining the new formula with the original one we get
\[x^{p-1} R_{p-3}(x)+(1-x)^{p-1} R_{p-3}(1-x) \equiv -\frac{1}{2} R_{p-2}(x)^2, \tag{5.}\]
because the difference is divisible by \(x^{p-2}(1-x)^{p-2}\). The latter holds for \(n>2\) too. If then for \(n = 3\) we also replace \(x\) by \(1-\frac{1}{x}\), and use the remark made on formula \Go{en-q-F71-11-9}{(9.)} \Go{en-F71-s11}{§ 11}, \NFolio{F71}{844}we find
\[\begin{aligned} & x^{p-2} R_{p-4}(x)+(1-x)^{p-2} R_{p-4}(1-x)-x^{p-2}(1-x)^{p-2} x^{p-5} R_{p-4}\left(1-\frac{1}{x}\right) \\ & \qquad \equiv \frac{1}{6} R_{p-2}(x)^3+\frac{1}{3} h^{p-3} x^{p-3}(1-x)^{p-3}. \end{aligned} \tag{6.}\]

\Head{\SecMark{F71-s17}{§ 17}§ 17.}
I now return to formula \Go{en-q-F71-8-2}{(2.)} \Go{en-F71-s8}{§ 8}. It is in particular those of order 4 that are usually called \textsc{Euler} numbers; for them \(m = 4\) and \(\varrho = i\). If we combine the equation
\[(4h)^n-i(4h+1)^n-(4h+2)^n+i(4h+3)^n = -2(1-i)n\,H^{n-1}(i)\]
with the relations \Go{en-q-F71-6-2}{(2.)}, \Go{en-q-F71-6-3}{(3.)} and \Go{en-q-F71-6-4}{(4.)} \Go{en-F71-s6}{§ 6}, we get, if \(n\) is odd,
\[n(1+i)\,H^{n-1}(i) = -(4h+1)^n.\]
So if we set symbolically\FA{q-F71-17-1}
\[(4h+1)^n = -nk^{n-1} \qquad (n \text{ \emph{odd}}), \tag{1.}\]
then (\textsc{Scherk}; \textsc{Worpitzky})\FA{q-F71-17-2}
\[k^n = (1+i)\,H^n(i) = \frac{iR_n(i)}{(1-i)^{n-1}} \qquad (n>0 \text{ \emph{and even}}). \tag{2.}\]
In general the symbol \(k^n\) can be defined by the equation
\[2nk^{n-1} = (4h+3)^n-(4h+1)^n.\tag{3.}\]
Then \(k^0 = 1\) and \(k^{2n+1} = 0\). Accordingly
\[2f'(k) = f(4h+3)-f(4h+1), \qquad f'(k) = f(2h+1)-f(4h+1), \tag{4.}\]
and
\[2f'(k-1) = f(4h+2)-f(4h), \qquad f'(k-1) = f(2h)-f(4h), \tag{5.}\]
and consequently
\[(1+i)\,H^n(i) = k^n+i(k-1)^n. \tag{6.}\]

If \(n\) is even, then \((k-1)^n = 0\), and consequently \(k^n\) is an integer. By \Go{en-q-F71-5-1}{(1.)} \Go{en-F71-s5}{§ 5} and \Go{en-q-F71-17-1}{(1.)}, \((-1)^n k^{2n}\) is positive. But if \(n\) is odd, then
\[(1-i)\,H^n(i) = (k-1)^n = -\frac{1}{n+1} 2^{n+1}(2^{n+1}-1)h^{n+1} \qquad (n \text{ \emph{odd}}). \tag{7.}\]

But if we set \(m = 2\) in formula \Go{en-q-F71-8-2}{(2.)} \Go{en-F71-s8}{§ 8}, we get (\textsc{Laplace}, \textsc{Eytelwein})\FA{q-F71-17-8}
\[R_n(-1) = -\frac{1}{n+1} 2^{n+1}(2^{n+1}-1)\,h^{n+1} = (k-1)^n. \tag{8.}\]
Between these \textsc{Euler} numbers of the second order and the \textsc{Bernoulli} numbers proper no sharp enough distinction was made in earlier \NFolio{F71}{845}times; most of the developments that allegedly concern the \textsc{Bernoulli} numbers refer in fact to the former. The reason for this is easy to see if one compares the difficulty of the preceding developments with the simplicity of formula \Go{en-q-F71-17-8}{(8.)}.

With the help of the symbol \(k^n\) one can now give the formulas developed for \(h^n\) many different shapes, in which one hardly recognizes them, for example
\[f(2h+k) = f(4h+1). \tag{9.}\]

If \(p\) is an odd prime number, then the number \(b\) in the congruence \Go{en-q-F71-15-1}{(1.)} \Go{en-F71-s15}{§ 15}, which is divisible by \(p^{e-1}(p-1)\), is even. So if \(a\) too is even and \(> 0\), then multiplying by \(1+i\) we get by \Go{en-q-F71-17-2}{(2.)}
\[k^a(1-k^b)^c \equiv 0 \pmod{(p^a, p^{ec})}. \tag{10.}\]
On the other hand, it follows from \Go{en-q-F71-15-2}{(2.)} \Go{en-F71-s15}{§ 15} that
\[k^b \equiv \frac{(1+i)(1-i^{p-1})}{1-i^p} \pmod{p^e}\]
and hence (\textsc{Sylvester}, \emph{Comptes Rendus, tom. 52})
\[k^b \equiv 0 \text{ or } 2 \pmod{p^e} \tag{11.}\]
according as \(p \equiv 1\) or \(3 \pmod{4}\).

\Head{\SecMark{F71-s18}{§ 18}§ 18.}
Very interesting congruences for the modulus \(2^n\) were found by \textsc{Stern} (\emph{\textsc{Crelle}'s Journal, vol. 79, p. 94}) for the \textsc{Euler} numbers by induction, but not proved. For what he gives as a proof is not only, as \textsc{Bachmann} (\emph{Niedere Zahlentheorie \textup{[Elementary Number Theory]} Teil II, p. 37}) says, questionable, but inadmissible.

By \Go{en-q-F71-17-1}{(1.)} \Go{en-F71-s17}{§ 17} \(f'(k) = -f(4h+1)\) if \(f(x)\) is an odd function. Let
\[f(x) = x(x^2-1)^m, \qquad f'(x) = (2m+1)(x^2-1)^m + 2m(x^2-1)^{m-1},\]
then
\[\begin{aligned} (2m+1)(k^2-1)^m + 2m(k^2-1)^{m-1} &= -(4h+1)(8h+16h^2)^m \\ &= -2^{3m}(1+4h)(h+2h^2)^m. \end{aligned}\]
The right side is exactly divisible by \(2^{3m-1}\) or \(2^{3m}\), according as \(m\) is even or odd. If we write \(E\) for the symbol \(-k^2\), we get\FA{q-F71-18-1}
\[(2m+1)(E+1)^m \equiv 2m(E+1)^{m-1} \pmod{2^{3m-1}}. \tag{1.}\]
Let \(2^{r_n-1}\) be the highest power of 2 that divides \(m\). Then
\[r_1 + r_2 + \cdots + r_m = 2m - m_0,\]
\NFolio{F71}{846}and so \(< 3m-1\). By \Go{en-q-F71-18-1}{(1.)}, then, this is the exponent of the highest power of 2 contained in \((E+1)^m\), if we regard the corresponding assertion for \((E+1)^{m-1}\) as already proved. Now identically
\[(-1)^n E^n = 1 - n(E+1) + \binom{n}{2}(E+1)^2 - \cdots,\]
so
\[(-1)^n E^n = 1 - 2n + 8\binom{n}{2} - 5\ldotp 2^4\binom{n}{3} + 13\ldotp 2^7\binom{n}{4} - 227\ldotp 2^8\binom{n}{5} + 2957\ldotp 2^{10}\binom{n}{6} - \cdots.\tag{2.}\]
If we break off at the place indicated, this is a congruence \(\pmod{2^{11}}\) valid for every value of \(n\). So the numbers
\[E^0 = 1, \quad E^1 = 1, \quad E^2 = 5, \quad E^3 = 61, \quad E^4 = 1385, \quad E^5 = 50521, \cdots\]
taken with alternating signs, form a \textsc{Stern} sequence. The sum of any two consecutive ones is divisible by \(2^{r_1} = 2\). The quotients are all odd. The sum of any two consecutive ones of these numbers is divisible by \(2^{r_2} = 4\), the quotients are all odd, and so on.

More generally one can set \(f(x) = x^{2a+1}(x^2-1)^m\). Then for \(a = 1\), for example, we find
\[(-1)^n E^{n+1} \equiv 1 - 2\ldotp 3n + 2^3\ldotp 9\binom{n}{2} - 2^4\ldotp 99\binom{n}{3} + 2^7\ldotp 9\ldotp 49\binom{n}{4} \pmod{9\ldotp 2^8}. \tag{3.}\]

In particular (\textsc{Sylvester})
\[E^n \equiv 1 \pmod{4}, \qquad (-1)^n E^{n+1} \equiv 1 - 6n \pmod{72}. \tag{4.}\]

Finally, if we choose \(f(x) = x^{2a+1}(1-x^{2b})^c\), we see (\textsc{Stern}, \emph{\textsc{Crelle}'s Journal, vol. 79, p. 94}) that
\[k^{2a}(1-k^{2b})^c \quad \text{\emph{and}} \quad (2b)^c c!\tag{5.}\]
are divisible by the same power of 2.

If we again set \((-1)^n E^n = k^{2n}\), then
\[k^{2n} = \sum\limits_{s} \binom{n}{s}(k^2-1)^s = \sum\limits_{s} n(n-1)\cdots(n-s+1)\frac{(k^2-1)^s}{s!}.\]
But now
\[\frac{(k^2-1)^s}{s!} = 2^s c_s,\]
where \(c_s\) is odd (that is, a fraction whose numerator and denominator are odd). Hence
\[k^{2n} \equiv \sum\limits_{s}{}_{0}^{m-1} n(n-1)\cdots(n-s+1)c_s 2^s \pmod{2^m}\]
and consequently
\[k^{2a} - k^{2b} \equiv 2(a-b)\sum\limits_{s} \frac{a(a-1)\cdots(a-s+1) - b(b-1)\cdots(b-s+1)}{a-b} c_s 2^{s-1}.\]
\NFolio{F71}{847}Since the sum is odd, \(k^{2a} \equiv k^{2b} \pmod{2^m}\) if and only if \(a \equiv b \;\mathrm{mod.}\; 2^{m-1}\). Accordingly the numbers
\[k^0, k^2, k^4 \cdots k^{2^m-2},\]
which from there on repeat periodically \(\mathrm{mod.}\; 2^m\), form a complete residue system of odd numbers \(\mathrm{mod.}\; 2^m\). I owe this remark to a communication from Mr. J. \textsc{Schur}.

\Head{\SecMark{F71-s19}{§ 19}§ 19.}
The consideration of \Go{en-F71-s6}{§ 6} can also be carried over to the functions \(H^n\). If we set
\[H'^n = H^n(x^m),\]
then by \Go{en-q-F71-9-2}{(2.)} \Go{en-F71-s9}{§ 9}
\[f(t+H'+1) = x^m f(t+H') + (1-x^m)f(t).\]
In the equation
\[f(z+H+1) - xf(z+H) = (1-x)f(z)\]
replace \(z\) by \(z+1, z+2 \cdots z+m-1\). Then combining these relations we get
\[(1-x)(x^{m-1}f(z) + x^{m-2}f(z+1) + \cdots + f(z+m-1)) = f(z+m+H) - x^m f(z+H).\]
If we set \(z = mH'\) here, we have
\[f(m(H'+1)+H) - x^m f(mH'+H) = (1-x^m)f(H),\]
and hence
\[x^{m-1}f(mH') + x^{m-2}f(mH'+1) + \cdots + f(mH'+m-1) = \frac{1-x^m}{1-x}f(H). \tag{1.}\]
If we replace \(x\) here by \(\varrho x\), then \(x^m\) and \(H'\) remain unchanged. In this way we get, for example,
\[\frac{m^{n+1}x^{m-1}R_n(x^m)}{(x^m-1)^{n+1}} = \sum\limits_{\varrho} \frac{\varrho^n R_n(\varrho^{-1}x)}{(x-\varrho)^{n+1}}, \tag{2.}\]
where \(\varrho\) runs through the \(m\) roots of the equation \(\varrho^m = 1\). For \(m = 2\) we find
\[2^{n+1}xR_n(x^2) = (1+x)^{n+1}R_n(x) - (1-x)^{n+1}R_n(-x). \tag{3.}\]

\UnitStart{F72}{1}{1911a. The Rank of a Matrix}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1911, pp.~20–29}
\NFolio{F72}{20}\ChapTitle{On the Rank of a Matrix}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
The reduction of a pencil of bilinear forms to the normal form of \textsc{Weierstrass} was carried out with the help of the matrix calculus by \textsc{Eduard Weyr} in his memoir \emph{Zur Theorie der bilinearen Formen \textup{[On the Theory of Bilinear Forms]}, Monatshefte für Mathematik und Physik, 1st year.} The invariant numbers on which the normal form depends he defined directly, just as \textsc{Weierstrass} did, though by an entirely different route; he did not, like \textsc{Camille Jordan} or \textsc{Stickelberger}, read off their meaning from the normal form afterwards.

Besides \textsc{Sylvester}'s formula
\[\varrho_{AB} \leq \varrho_A, \qquad \varrho_{AB} \leq \varrho_B,\tag{1.}\]
his paper is based on the relation\FA{q-F72-0-2}
\[\varrho_A + \varrho_B \leq n + \varrho_{AB}, \tag{2.}\]
where \(\varrho_A\) denotes the rank of the matrix \(A\) of degree \(n\). Both formulas are contained in the inequality\FA{q-F72-0-3}
\[\varrho_{AB} + \varrho_{BC} \leq \varrho_B + \varrho_{ABC}, \tag{3.}\]
which, just like \Go{en-q-F72-0-2}{(2.)}, follows at once from the theorem of \textsc{Weyr} (p. 15):

\emph{I. When the column \(z\) runs through the solutions of the equation \(ABz = 0\), \(Bz\) represents exactly \(\varrho_B - \varrho_{AB}\) linearly independent columns.}

The new inequality \Go{en-q-F72-0-3}{(3.)} can be brought to the sharper form
\[\varrho_{ABC} - \varrho_{AB} - \varrho_{BC} + \varrho_B = \varrho_{LBN} \qquad (LBC = ABN = 0),\tag{4.}\]
where \(L\) and \(N\) are \emph{complete} solutions of the equations \(LBC = 0\) and \(ABN = 0\). If we set \(A = 0\), \(N = E\) in it, or \(C = 0\), \(L = E\), we get\FA{q-F72-0-5}
\[\varrho_B - \varrho_{BC} = \varrho_{LB}, \qquad \varrho_B - \varrho_{AB} = \varrho_{BN}. \tag{5.}\]

But if we replace \(A,\penalty300  B,\penalty300  C\) by \(A,\penalty300  E,\penalty300  B\), we find\FA{q-F72-0-6}
\[\varrho_A + \varrho_B - \varrho_{AB} = n - \varrho_{LM} \qquad (AM = LB = 0), \tag{6.}\]
\NFolio{F72}{21}where \(L\) and \(M\) are complete solutions of the equations \(AM = 0\) and \(LB = 0\), or in a more symmetric form
\[\varrho_A - \varrho_{AB} = \varrho_L - \varrho_{LM}, \qquad \varrho_B - \varrho_{AB} = \varrho_M - \varrho_{LM}. \tag{7.}\]

Let \(A\) be a matrix whose determinant vanishes, and \(\varrho_\varkappa\) the rank of \(A^\varkappa\). If we now replace \(A,\penalty300  B,\penalty300  C\) in \Go{en-q-F72-0-3}{(3.)} by \(A,\penalty300  A^{\varkappa-1},\penalty300  A\), we get the inequality\FA{q-F72-0-8}
\[\varrho_{\varkappa-1} - 2\varrho_\varkappa + \varrho_{\varkappa+1} \geq 0. \tag{8.}\]

So not only the first but also the second differences of the ranks \(\varrho_0 (= n),\penalty300  \varrho_1,\penalty300  \varrho_2,\penalty300  \cdots\) are positive. This relation gains a special interest from the fact that its left side is the number of elementary divisors of the determinant \(|sE - A|\) that are equal to \(s^\varkappa\) (cf. \textsc{Schlesinger}, \emph{Handbuch der Theorie der linearen Differentialgleichungen \textup{[Handbook of the Theory of Linear Differential Equations]} vol. I p. 127}). Hence the theorem:

II. \emph{The number of elementary divisors of the determinant \(|sE - A|\) that are equal to \(s^\varkappa\) is equal to the rank of the matrix \(PA^{\varkappa-1}Q\), if \(P\) and \(Q\) denote complete solutions of the equations \(PA^\varkappa = 0\) and \(A^\varkappa Q = 0\).}

In particular, the number of its linear elementary divisors that vanish for \(s = 0\) is equal to the rank of the matrix \(PQ\), where \(P\) and \(Q\) are complete solutions of the equations \(PA = 0\) and \(AQ = 0\). This theorem was already found by \textsc{Stickelberger}, and I have reproduced his proof in my paper \emph{Über die prinzipale Transformation der Thetafunktionen mehrerer Variabeln, \textsc{Crelle}'s Journal, vol. 95 p. 267}.

If we set
\[\varrho_{\varkappa-1} - \varrho_\varkappa = \lambda_\varkappa, \tag{9.}\]
then
\[\lambda_1 \geq \lambda_2 \geq \cdots \geq \lambda_\nu > 0,\]
and \(\lambda_\varkappa - \lambda_{\varkappa+1}\) is the number of elementary divisors of \(|sE - A|\) that are equal to \(s^\varkappa\), hence \(\lambda_\varkappa\) the number of those whose exponent is \(\geq \varkappa\). If the greatest common divisor of the minors of order \(n - \lambda\) of \(|sE - A|\) contains the factor \(s\) to the power \(\delta_\lambda\), and if we set\FA{q-F72-0-10}
\[\delta_{\lambda-1} - \delta_\lambda = \varkappa_\lambda,\tag{10.}\]
then the \emph{invariant exponents} of those elementary divisors are
\[\varkappa_1 \geq \varkappa_2 \geq \cdots \geq \varkappa_\mu > 0,\]
and
\[\delta = \varkappa_1 + \varkappa_2 + \cdots + \varkappa_\mu = \lambda_1 + \lambda_2 + \cdots + \lambda_\nu\]
is the exponent of the power of \(s\) contained in \(|sE - A|\). Then \(\varkappa_\lambda\) is also the number of the \emph{rank differences} \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_\nu\) that are \(\geq \lambda\), and so \(\varkappa_1 = \nu\).

\NFolio{F72}{22}Two such partitions of a number \(\delta\) into positive summands I have called \emph{associated}, \emph{\Go{en-F56}{Über die charakteristischen Einheiten der symmetrischen Gruppe}, Sitzungsberichte 1903 p. 342.} They determine each other completely by the conditions that \(\varkappa_1 = \nu\), \(\lambda_1 = \mu\), and that the numbers \(\varkappa_\alpha + \lambda_\beta - \alpha - \beta + 1\) are all different from zero. Between them there is the relation
\[\varkappa_1 + 3\varkappa_2 + 5\varkappa_3 + \cdots + (2\mu - 1)\varkappa_\mu = \lambda_1^2 + \lambda_2^2 + \cdots + \lambda_\nu^2, \tag{11.}\]
which plays a part in computing the number of linearly independent matrices that commute with \(A\) (cf. \textsc{Hensel}, \emph{Theorie der Körper von Matrizen \textup{[Theory of Fields of Matrices]}, \textsc{Crelle}'s Journal, vol. 127 p. 159}). It follows from the more general evident formula
\[\Shrink{0.930}{\begin{aligned} F(\lambda_1) + F(\lambda_2) + \cdots + F(\lambda_\nu) &= (\varkappa_1 - \varkappa_2) F(1) + (\varkappa_2 - \varkappa_3) F(2) + \cdots + (\varkappa_{\mu-1} - \varkappa_\mu) F(\mu - 1) + \varkappa_\mu F(\mu) \\ &= \varkappa_1 F(1) + \varkappa_2 (F(2) - F(1)) + \varkappa_3 (F(3) - F(2)) + \cdots + \varkappa_\mu (F(\mu) - F(\mu - 1)).\end{aligned}}\]

That \(\varrho_{\varkappa-1} - 2\varrho_\varkappa + \varrho_{\varkappa+1}\) is indeed the number of elementary divisors \(s^\varkappa\) of the determinant \(|sE - A|\) is easy to see if one takes as known the normal form of \textsc{Weierstrass}, into which \(A\) can be transformed by contragredient substitutions. But the proof becomes more transparent if one develops the normal form in \textsc{Weyr}'s way. I will therefore give this derivation here in as simple and clear a form as possible.

\Head{\SecMark{F72-s1}{§ 1}§ 1.}
If \(AB = 0\), if \(\varrho\) is the rank of \(A\), and \(\sigma\) that of \(B\), then \(\varrho + \sigma \leq n\). If \(A\) is given, \(B\) can be chosen so that \(\varrho + \sigma = n\). Then \(Y = B\) is called a \emph{complete solution} of the equation \(AY = 0\), and if \(V\) is an arbitrary matrix, \(Y = BV\) is its most general solution. At the same time \(X = A\) is a complete solution of the equation \(XB = 0\) and \(X = UA\) its most general solution.

I denote by \((x)\) or \(x\) a (not square) matrix of \(n\) rows and only one column, in which \(n\) quantities \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) stand one below the other; I call it a \emph{one-column matrix} or, for short, a \emph{column}. For example, \(y = Ax\) is the symbolic expression for the system of the \(n\) linear forms
\[\begin{array}{cccccccccc} y_1 & = & a_{11} x_1 & + & a_{12} x_2 & + & \cdots & + & a_{1n} x_n & , \\ y_2 & = & a_{21} x_1 & + & a_{22} x_2 & + & \cdots & + & a_{2n} x_n & , \\ \dots & & \dots & & \dots & & \dots & & \dots & , \\ y_n & = & a_{n1} x_1 & + & a_{n2} x_2 & + & \cdots & + & a_{nn} x_n &. \end{array}\]

If \(B\) is a complete solution of the equation \(AB = 0\), and \(x\) is an arbitrary column, then \(y = Bx\) is the most general solution of the equation \(Ay = 0\).

\NFolio{F72}{23}I. \emph{When the column \(z\) runs through the solutions of the equation \(ABz = 0\), \(Bz\) represents exactly \(\varrho_B - \varrho_{AB}\) linearly independent columns.}

For among the \(\tau = n - \varrho_{AB}\) independent solutions of the equation \(ABz = 0\) are the \(\sigma = n - \varrho_B\) solutions \(z',\penalty300  z'',\penalty300  \cdots z^{(\sigma)}\) of the equation \(Bz = 0\). If these are completed by \(z^{(\sigma+1)}, \cdots z^{(\tau)}\) to a complete system of \(\tau\) solutions, then the \(\tau - \sigma = \varrho_B - \varrho_{AB}\) columns \(Bz^{(\sigma+1)}, \cdots Bz^{(\tau)}\) are independent. For if
\[0 = c_{\sigma+1} Bz^{(\sigma+1)} + \cdots + c_\tau Bz^{(\tau)} = B(c_{\sigma+1} z^{(\sigma+1)} + \cdots + c_\tau z^{(\tau)}),\]
where \(c_1,\penalty300  c_2,\penalty300  \cdots\) are \emph{scalar} factors, then
\[c_{\sigma+1} z^{(\sigma+1)} + \cdots + c_\tau z^{(\tau)} = c_1 z' + \cdots + c_\sigma z^{(\sigma)},\]
and hence \(c_1 = 0, \cdots c_\tau = 0\).

If \(L\) is a complete solution of the equation \(LB = 0\), then \(y\) can be represented in the form \(y = Bz\) if and only if \(Ly = 0\). Hence \(\varrho_B - \varrho_{AB}\) is also the number of independent solutions of the \(2n\) equations \(Ay = 0\) and \(Ly = 0\). In this form \textsc{Weyr}'s theorem is found in the paper of \textsc{Karst}, \emph{Lineare Funktionen und Gleichungen \textup{[Linear Functions and Equations]}, Programm (No. 127) der Realschule zu Lichtenberg, Ostern 1909 (p. 43).} For the applications the following form is the most convenient:

III. \emph{If \(ABC = 0\), then \(\varrho_{AB} + \varrho_{BC} \leq \varrho_B\). If \(A\) is a complete solution of the equation \(A(BC) = 0\), or if \(C\) is one of the equation \((AB)C = 0\), then}
\[\varrho_{AB} + \varrho_{BC} = \varrho_B.\]

First let \(A,\penalty300  B,\penalty300  C\) be any three matrices. If in Theorem I we replace the matrix \(B\) by \(BC\), then \(\lambda = \varrho_{BC} - \varrho_{ABC}\) is the number of columns \(y',\penalty300  y'',\penalty300  \cdots\) for which \(ABCy = 0\) and the columns \(BCy',\penalty300  BCy'',\penalty300  \cdots\) are independent. Then \(z' = Cy',\penalty300  z'' = Cy'',\penalty300  \cdots\) satisfy the equation \(ABz = 0\), and the \(\lambda\) columns \(Bz' = BCy',\penalty300  Bz'' = BCy'',\penalty300  \cdots\) are independent. But since there are no more than \(\varrho_B - \varrho_{AB}\) such columns \(z',\penalty300  z'',\penalty300  \cdots\), we have \(\lambda \leq \varrho_B - \varrho_{AB}\) or\FA{q-F72-1-3}
\[\varrho_{AB} + \varrho_{BC} \leq \varrho_B + \varrho_{ABC}. \tag{3.}\]
This remarkable relation is thus an immediate consequence of \textsc{Weyr}'s theorem. If in particular \(ABC = 0\), then \(\varrho_{AB} + \varrho_{BC} \leq \varrho_B\).

If \(C\) is a complete solution of the equation \((AB)C = 0\), and \(x\) is an arbitrary column, then \(z = Cx\) is the most general solution of the equation \((AB)z = 0\). But among the columns \(Bz = BCx\), that is, among the \(n\) columns of the matrix \(BC\), there are \(\varrho_{BC}\) linearly independent ones. Hence, by Theorem I, \(\varrho_B - \varrho_{AB} = \varrho_{BC}\). (Cf. formula \Go{en-q-F72-0-5}{(5.)}). Each of the two conditions stated in Theorem III for this equation to hold \NFolio{F72}{24}is sufficient, but not necessary. For that reason, too, neither is a consequence of the other.

If \(A\) is a complete solution of the equation \(A(BC) = 0\), then
\[\varrho_A + \varrho_{BC} = n, \qquad \varrho_{AB} + \varrho_{BC} = \varrho_B\]
and hence
\[\varrho_A + \varrho_B = \varrho_{AB} + n.\]

Conversely, let \(A\) and \(B\) be any two given matrices that satisfy this condition. If \(C\) is then a complete solution of the equation \((AB)C = 0\), we have \(\varrho_{AB} + \varrho_{BC} = \varrho_B\), hence \(\varrho_A + \varrho_{BC} = n\), and consequently \(A\) is a complete solution of the equation \(A(BC) = 0\). So we arrive at a third form of \textsc{Weyr}'s theorem:

IV. \emph{We have \(\varrho_A + \varrho_B = \varrho_{AB} + n\) if and only if there is a matrix \(C\) such that \(A\) is a complete solution of the equation \(A(BC) = 0\), or a matrix \(D\) such that \(B\) is a complete solution of the equation \((DA)B = 0\). In general}
\[\varrho_A + \varrho_B \leq \varrho_{AB} + n, \qquad (n - \varrho_A) + (n - \varrho_B) \geq n - \varrho_{AB}.\]

Of those two conditions, then, each is a consequence of the other. The number \(n - \varrho_A\) is what \textsc{Weyr} calls the \emph{nullity} of the matrix \(A\). But it is preferable to work with the concept of \emph{rank}, which does not depend on \(n\).

Now let \(A\), \(B\), \(C\) again be any three matrices. An immediate consequence of the relation \Go{en-q-F72-1-3}{(3.)} is the theorem:

V. \emph{If the rank of \(B\) is equal to that of \(AB\), then the rank of \(BC\) is also equal to that of \(ABC\).}

The following argument leads to a sharper insight into the meaning of the inequality \Go{en-q-F72-1-3}{(3.)}. Let \(L\) and \(N\) be complete solutions of the equations \(LBC = 0\) and \(ABN = 0\).

If \(U\) is then a complete solution of the equation \(A(BC)U = 0\), we have \(\varrho_{ABC} + \varrho_{BCU} = \varrho_{BC}\). Since \(X = CU\) is a solution of the equation \(ABX = 0\), we have \(CU = NV\), so \(LB(NV) = LB(CU) = (LBC)U = 0\) or \(L(BN)V = 0\) and hence \(\varrho_{LBN} + \varrho_{BNV} \leq \varrho_{BN}\), and because \(\varrho_{BNV} = \varrho_{BCU} = \varrho_{BC} - \varrho_{ABC}\),
\[\varrho_{BC} - \varrho_{ABC} \leq \varrho_{BN} - \varrho_{LBN}.\]

If on the other hand \(V\) is a complete solution of the equation \(L(BN)V = 0\), then \(\varrho_{LBN} + \varrho_{BNV} = \varrho_{BN}\). Since \(Y = BNV\) satisfies the equation \(LY = 0\), and since \(Y = BC\) is a complete solution of this equation, we have \(BNV = BCU\) and hence \(A(BC)U = 0\), so \(\varrho_{ABC} + \varrho_{BCU} \leq \varrho_{BC}\), and because \(\varrho_{BCU} = \varrho_{BNV} = \varrho_{BN} - \varrho_{LBN}\),
\[\varrho_{BN} - \varrho_{LBN} \leq \varrho_{BC} - \varrho_{ABC}.\]

Consequently
\[\varrho_{BC} - \varrho_{ABC} = \varrho_{BN} - \varrho_{LBN}, \qquad \varrho_{AB} + \varrho_{BN} = \varrho_B,\]
\NFolio{F72}{25}and hence\FA{q-F72-1-4}
\[\varrho_{ABC} - \varrho_{AB} - \varrho_{BC} + \varrho_B = \varrho_{LBN}. \tag{4.}\]

This formula embraces all the results developed so far.

\Head{\SecMark{F72-s2}{§ 2}§ 2.}
From equation \Go{en-q-F72-1-4}{(4.)} follows the theorem of \textsc{Weyr} (p. 17):

VI. \emph{If the polynomials \(f(s)\) and \(g(s)\) are relatively prime, and if \(n - \alpha\) is the rank of \(f(A)\), and \(n - \beta\) that of \(g(A)\), then \(n - \alpha - \beta\) is the rank of \(f(A)g(A)\).}

Choose the polynomials \(f_1(s)\) and \(g_1(s)\) so that \(f(s)f_1(s) + g(s)g_1(s) = 1\), and set \(f(A) = P\), \(f_1(A) = P_1\), \(g(A) = Q\), \(g_1(A) = Q_1\). Then \(P_1P + QQ_1 = E\). Further, by \Go{en-q-F72-0-6}{(6.)},
\[\varrho_P + \varrho_Q - \varrho_{PQ} = n - \varrho_{LM},\]
where \(L\) and \(M\) are complete solutions of the equations \(LQ = 0\) and \(PM = 0\). Therefore
\[LM = L(P_1P + QQ_1)M = LP_1(PM) + (LQ)Q_1M = 0,\]
and hence
\[(n - \varrho_P) + (n - \varrho_Q) = n - \varrho_{PQ}.\]

If, more generally, every two of the functions \(f(s),\penalty300  g(s),\penalty300  h(s),\penalty300  \cdots\) are relatively prime, and if \(n - \gamma\) is the rank of \(h(A)\), then \(n - \alpha - \beta - \gamma - \cdots\) is the rank of \(f(A)g(A)h(A) \cdots\).

Since there are no more than \(n^2\) independent matrices of degree \(n\), there is a linear relation between the powers \(A^0,\penalty300  A^1,\penalty300  A^2,\penalty300  \cdots\). Let \(\psi(A) = 0\) be the equation of lowest degree that \(A\) satisfies, let \(\varphi(s) = |sE - A|\) be the characteristic determinant of \(A\), and let \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) be the roots of the two equations \(\varphi(s) = 0\) and \(\psi(s) = 0\) taken together. So if
\[\varphi(s) = (s - a)^\alpha (s - b)^\beta (s - c)^\gamma, \cdots, \qquad \psi(s) = (s - a)^\varkappa (s - b)^\lambda (s - c)^\mu \cdots,\]
then \(\alpha\) and \(\varkappa\) are not both zero. Hence \(\alpha > 0\). For otherwise we would have \(\varkappa > 0\) and \(|A - aE|\) different from zero, and from the equation
\[(A - aE)^\varkappa (A - bE)^\lambda (A - cE)^\mu \cdots = 0\]
the factor \((A - aE)^\varkappa\) could be canceled.

If \(n - \alpha'\) is the rank of \((A - aE)^\varkappa\), \(n - \beta'\) that of \((A - bE)^\lambda, \cdots\), then \(n - \alpha' - \beta' - \gamma' - \cdots\) is that of the product, and therefore
\[\alpha' + \beta' + \gamma' + \cdots = n, \qquad (\alpha - \alpha') + (\beta - \beta') + (\gamma - \gamma') + \cdots = 0.\]

If, say, \(\varkappa = 0\), then \(\alpha' = 0\), so \(\alpha' < \alpha\). But if \(\varkappa > 0\), then in the matrix \((A - aE)^\varkappa\) all determinants of orders \((n - 1)\), \((n - 2)\), \(\cdots\) \((n - \alpha' + 1)\) vanish. Consequently, for \(s = 0\) \NFolio{F72}{26}the function \(|(A - aE)^\varkappa - sE|\) of the variable \(s\) vanishes together with its first \(\alpha' - 1\) derivatives. Now \(0\) is an \(\alpha\)-fold characteristic root of the matrix \(A - aE\), and consequently also of the matrix \((A - aE)^\varkappa\). Therefore
\[\alpha \geq \alpha', \; \beta \geq \beta', \; \gamma \geq \gamma', \; \cdots\]
and hence
\[\alpha' = \alpha, \beta' = \beta, \gamma' = \gamma, \cdots,\]
so that always \(\alpha' > 0\), and therefore also \(\varkappa > 0\). If \(\varrho_\tau\) is the rank of \((A - aE)^\tau\), it follows as above that \(\varrho_\tau \geq n - \alpha\). But since \(\varrho_{\varkappa+1} \leq \varrho_\varkappa = n - \alpha\), we have \(\varrho_\varkappa = \varrho_{\varkappa+1} = \varrho_{\varkappa+2} = \cdots = n - \alpha\). On the other hand \(\varrho_{\varkappa-1} > n - \alpha\). For otherwise, by Theorem VI,
\[(A - aE)^{\varkappa-1} (A - bE)^\lambda (A - cE)^\mu \cdots\]
would have the rank \(n - \alpha - \beta - \gamma - \cdots = 0\), whereas \(\psi(A) = 0\) is the equation of lowest degree for \(A\). By \Go{en-q-F72-0-8}{(8.)}, then,
\[\varrho_0 > \varrho_1 > \cdots > \varrho_{\varkappa-1} > \varrho_\varkappa = \varrho_{\varkappa+1} = \varrho_{\varkappa+2} = \cdots = n - \alpha. \tag{12.}\]

For the reduction of \(A\) to the normal form the equation \(\varrho_\varkappa = n - \alpha\) is of the greatest importance. It is possible that \(\varrho_1 > n - \alpha\), so that the equation \((A - aE)x = 0\) has fewer than \(\alpha\) independent solutions. But then there is an exponent \(\tau\) such that the equation \((A - aE)^\tau x = 0\) has exactly \(\alpha\) solutions, and this happens if and only if \(\tau \geq \varkappa\).

\Head{\SecMark{F72-s3}{§ 3}§ 3.}
For the sake of simplicity I now assume that the matrix \(A\) has the characteristic root \(0\), that \(\varphi(s)\) is divisible exactly by \(s^\delta\), \(\psi(s)\) exactly by \(s^\nu\), and that \(A^\tau\) has the rank \(\varrho_\tau\). The equation \(A^\nu x = 0\) then has \(n - \varrho_\nu = \delta = \varrho_0 - \varrho_\nu\) independent solutions, and the equation \(A^{\nu+1}x = 0\) or \(A^{\nu+2}x = 0, \cdots\) has exactly the same ones, because \(\varrho_\nu = \varrho_{\nu+1} = \varrho_{\nu+2}, \cdots\). We will choose these solutions in the following way: let \(u,\penalty300  u',\penalty300  u'',\penalty300  \cdots\) be \(\lambda_\nu = \varrho_{\nu-1} - \varrho_\nu\) solutions of the equation \(A^\nu x = 0\) for which the columns \(A^{\nu-1}x\) are independent; let \(v,\penalty300  v',\penalty300  v'',\penalty300  \cdots\) be \(\lambda_{\nu-1} = \varrho_{\nu-2} - \varrho_{\nu-1}\) solutions of the equation \(A^{\nu-1}x = 0\) for which the columns \(A^{\nu-2}x\) are independent; let \(w,\penalty300  w',\penalty300  w'',\penalty300  \cdots\) be \(\lambda_{\nu-2} = \varrho_{\nu-3} - \varrho_{\nu-2}\) solutions of the equation \(A^{\nu-2}x = 0\) for which the columns \(A^{\nu-3}x\) are independent, and so on. This gives\FA{q-F72-3-13}
\[\lambda_\nu + \lambda_{\nu-1} + \cdots + \lambda_1 = \varrho_0 - \varrho_\nu = \delta\tag{13.}\]
columns, all of which satisfy the equation \(A^\nu x = 0\) and are independent, and which therefore form a complete system of its solutions. For if
\[x = au + a'u' + a''u'' + \cdots + bv + b'v' + \cdots + cw + c'w' + \cdots = 0,\]
then
\[A^{\nu-1}x = aA^{\nu-1}u + a'A^{\nu-1}u' + a''A^{\nu-1}u'' + \cdots = 0\]
\NFolio{F72}{27}and hence \(a = a' = a'' = \cdots = 0\); next
\[A^{\nu-2}x = bA^{\nu-2}v + b'A^{\nu-2}v' + \cdots = 0,\]
and hence \(b = b' = \cdots = 0\), and so on.

The \(\lambda_\nu\) solutions \(u,\penalty300  u',\penalty300  u'',\penalty300  \cdots\) are called \emph{primitive} solutions \emph{belonging} to the exponent \(\nu\). For \(\lambda_\nu\) of the \(\lambda_{\nu-1}\) solutions \(v,\penalty300  v',\penalty300  v'',\penalty300  \cdots\) we can and will choose the columns \(Au,\penalty300  Au',\penalty300  Au'',\penalty300  \cdots\), since \(A^{\nu-2}(Au),\penalty300  A^{\nu-2}(Au'),\penalty300  \cdots\) are independent. The remaining \(\lambda_{\nu-1} - \lambda_\nu\) of these solutions are called primitive solutions belonging to the exponent \(\nu-1\). For \(\lambda_{\nu-1}\) of the \(\lambda_{\nu-2}\) solutions \(w,\penalty300  w',\penalty300  w'',\penalty300  \cdots\) we can and will choose the columns \(Av,\penalty300  Av',\penalty300  Av'',\penalty300  \cdots\), of which the columns \(A^2u,\penalty300  A^2u',\penalty300  A^2u'',\penalty300  \cdots\) form a part. The remaining \(\lambda_{\nu-2} - \lambda_{\nu-1}\) of these solutions are called primitive solutions belonging to the exponent \(\nu-2\), and so on. The total number of primitive solutions is
\[\lambda_\nu + (\lambda_{\nu-1} - \lambda_\nu) + (\lambda_{\nu-2} - \lambda_{\nu-1}) + \cdots + (\lambda_1 - \lambda_2) = \lambda_1 = \mu.\]
Let the \(\mu\) exponents to which they belong be denoted by
\[\varkappa_1 \geq \varkappa_2 \geq \cdots \geq \varkappa_\mu > 0.\]
If \(\varkappa\) is one of them, and \(p\) a primitive solution belonging to it, then \(A^\varkappa p = 0\), and among the \(\delta\) solutions chosen above, which may be called \emph{normal solutions}, there are, beside \(p\), the \(\varkappa-1\) solutions \(Ap,\penalty300  A^2p,\penalty300  \cdots A^{\varkappa-1}p\) \emph{derived} from it. I call them a \emph{chain} of solutions.

The \(\delta\) solutions thus break up into \(\mu\) chains of \(\varkappa_1, \varkappa_2 \cdots \varkappa_\mu\) solutions each, and\FA{q-F72-3-14}
\[\varkappa_1 + \varkappa_2 + \cdots + \varkappa_\mu = \delta\tag{14.}\]
is the total number of solutions of the equation \(A^\nu x = 0\). Of the numbers \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_\mu\), \(\lambda_\nu\) are equal to \(\nu\), \(\lambda_{\nu-1} - \lambda_\nu\) equal to \(\nu-1\), \(\cdots\) \(\lambda_{\beta-1} - \lambda_\beta\) equal to \(\beta-1\). Therefore \Go{en-q-F72-3-13}{(13.)} and \Go{en-q-F72-3-14}{(14.)} are \emph{associated} partitions of \(\delta\); that is, among the numbers \(\varkappa_1, \varkappa_2 \cdots \varkappa_\mu\) there are \(\lambda_\beta\) that are \(\geq \beta\), and consequently among the numbers \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_\nu\) there are \(\varkappa_\alpha\) that are \(\geq \alpha\); in particular \(\varkappa_1 = \nu\) and \(\lambda_1 = \mu\). Or: if, of the numbers \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_\nu\),
\[\lambda_\varkappa \geq \alpha, \qquad \lambda_{\varkappa+1} < \alpha,\]
then \(\varkappa_\alpha = \varkappa\); and if, of the numbers \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_\mu\),
\[\varkappa_\lambda \geq \beta, \qquad \varkappa_{\lambda+1} < \beta,\]
then \(\lambda_\beta = \lambda\).

The simplest way to see this is graphically. For if, say, \(\mu = 3\) and
\[\begin{aligned} \varkappa_1 &= 5 = 1+1+1+1+1 \\ \varkappa_2 &= 3 = 1+1+1 \\ \varkappa_3 &= 2 = 1+1, \end{aligned}\]
\NFolio{F72}{28}then \(\nu = 5\), and \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_5\) are the sums of the elements of the columns of the scheme above. So the analogous scheme for \(\lambda_1,\penalty300  \lambda_2,\penalty300  \cdots \lambda_\nu\) comes from the one for \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_\mu\) when the horizontal and the vertical lines are interchanged.

By \Go{en-q-F72-3-13}{(13.)} \(\nu \leq \delta\), so, if we return to the notation of \Go{en-F72-s2}{§ 2},
\[0 < \varkappa \leq \alpha, \qquad 0 < \lambda \leq \beta, \qquad 0 < \mu \leq \gamma, \cdots.\]

Consequently \(\psi(s)\) is a divisor of \(\varphi(s)\), but one that is divisible by every linear factor of \(\varphi(s)\). Therefore \(\varphi(A) = 0\).

\Head{\SecMark{F72-s4}{§ 4}§ 4.}
Let the \(\alpha\) normal solutions of the equation \((A - aE)^\varkappa x = 0\) be \(p,\penalty300  p',\penalty300  p'',\penalty300  \cdots\), ordered so that each primitive solution is followed by those derived from it. Let the \(\beta\) normal solutions of the equation \((A - bE)^\lambda x = 0\) be \(q,\penalty300  q',\penalty300  q'',\penalty300  \cdots\), and the \(\gamma\) of the equation \((A - cE)^\mu x = 0\) be \(r,\penalty300  r',\penalty300  r'',\penalty300  \cdots\). The matrix of degree \(n\) formed from these \(\alpha + \beta + \gamma + \cdots = n\) columns,
\[L = (p, p' \cdots; q, q', \cdots; r, r', \cdots; \cdots),\]
has a determinant different from \(0\). For otherwise scalar factors \(k,\penalty300  k',\penalty300  \cdots\) could be chosen so that
\[kp + k'p' + \cdots + lq + l'q' + \cdots + mr + m'r' + \cdots = 0.\]
If we set \((s-b)^\lambda (s-c)^\mu \cdots = \chi(s)\), then from \((A - bE)^\lambda q = 0\) follows the equation \(\chi(A)q = 0\); likewise \(\chi(A)r = 0\). Hence we would also have
\[\chi(A)(kp + k'p' + \cdots) = 0, \qquad (A - aE)^\varkappa (kp + k'p' + \cdots) = 0.\]

If we choose \(f(s)\) and \(g(s)\) so that
\[\chi(s)f(s) + (s-a)^\varkappa g(s) = 1,\]
then also
\[(f(A)\chi(A) + g(A)(A - aE)^\varkappa)(kp + k'p' + \cdots) = 0, \qquad kp + k'p' + \cdots = 0,\]
and hence \(k = k' = \cdots = 0\).

If \(p\) is a primitive solution belonging to the exponent \(\varkappa\), and if
\[p' = (A - aE)p, \; p'' = (A - aE)p' = (A - aE)^2 p, \cdots p^{(\varkappa-1)} = (A - aE)p^{(\varkappa-2)} = (A - aE)^{\varkappa-1}p\]
are the solutions derived from it, then
\[(A - aE)p^{(\varkappa-1)} = (A - aE)^\varkappa p = 0\]
and hence
\[AL = (ap + p', \; ap' + p'', \cdots ap^{(\varkappa-2)} + p^{(\varkappa-1)}, \; ap^{(\varkappa-1)}; \cdots).\]

If \(B\) is the matrix of degree \(n\) of the bilinear form
\[B = a(x_1y_1 + x_2y_2 + \cdots + x_\varkappa y_\varkappa) + (x_2y_1 + x_3y_2 + \cdots + x_\varkappa y_{\varkappa-1}) + \cdots,\]
\NFolio{F72}{29}then
\[LB = (ap + p', ap' + p'', \cdots ap^{(\varkappa-2)} + p^{(\varkappa-1)}, ap^{(\varkappa-1)}; \cdots)\]
and hence
\[AL = LB, \qquad L^{-1}AL = B.\]

Conversely, two \emph{similar} matrices have the same characteristic roots, and for each such root \(a\) the same ranks \(\varrho_0,\penalty300  \varrho_1,\penalty300  \varrho_2,\penalty300  \cdots\), so also the same numbers \(\delta_0,\penalty300  \delta_1,\penalty300  \delta_2,\penalty300  \cdots\), whose differences by \Go{en-q-F72-0-10}{(10.)} are the numbers \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \varkappa_3,\penalty300  \cdots\), and therefore the same \emph{normal form} \(B\). But for \(B\), \((s-a)^{\delta_\lambda}\) is the greatest common divisor of the minors of order \((n-\lambda)\) of \(|sE - A|\), as \textsc{Stickelberger}, \emph{Über Scharen von bilinearen und quadratischen Formen \textup{[On Pencils of Bilinear and Quadratic Forms]}, \textsc{Crelle}'s Journal, vol. 86 p. 30} and \emph{\textsc{Netto}, Zur Theorie der linearen Substitutionen \textup{[On the Theory of Linear Substitutions]}, Acta math. vol. 17 p. 267} have shown. From the relation \(\varkappa_1 = \nu\) obtained at the end of \Go{en-F72-s3}{§ 3} it follows in particular that, if \(\varphi(s) = \psi(s)\vartheta(s)\), \(\vartheta(s)\) is the greatest common divisor of the minors of order \((n-1)\) of \(|sE - A| = \varphi(s)\).

VII. \emph{If the determinant of the matrix \(A - sE\) contains the factor \(s\) to the power \(s^\delta\), and if the greatest common divisor of its determinants of order \((n-\lambda)\) contains it to the power \(s^{\delta_\lambda}\), if further \(\varrho_\lambda\) is the rank of the power \(A^\lambda\), then the two partitions of \(\delta\)}
\[\delta = (\delta_0 - \delta_1) + (\delta_1 - \delta_2) + (\delta_2 - \delta_3) + \cdots = (\varrho_0 - \varrho_1) + (\varrho_1 - \varrho_2) + (\varrho_2 - \varrho_3) + \cdots\]
\emph{are associated partitions.}

\UnitStart{F73}{1}{1911b. The Rank of a Matrix. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1911, pp.~128–129}
\NFolio{F73}{128}\ChapTitle{On the Rank of a Matrix. II}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
\Head{\SecMark{F73-s5}{§ 5}§ 5.}
If one wants to investigate the normal form \(B\) of a bilinear form \(A\) without going back to \textsc{Weierstrass}'s definition of the elementary divisors, the earlier arguments must be supplemented by the following remarks.

When the matrix of degree \(n\)
\[A = \begin{pmatrix} A' & 0 \\ 0 & A''\end{pmatrix}\]
\emph{decomposes completely} into the two matrices \(A'\) and \(A''\) of degrees \(n'\) and \(n''\), then
\[A^{\varkappa} = \begin{pmatrix} A'^{\varkappa} & 0 \\ 0 & A''^{\varkappa} \end{pmatrix},\]
and hence, in a notation that is easily understood,
\[\varrho_{\varkappa} = \varrho'_{\varkappa} + \varrho''_{\varkappa}, \qquad \lambda_{\varkappa} = \lambda'_{\varkappa} + \lambda''_{\varkappa}, \qquad \delta = \delta' + \delta''.\]
Let the partitions associated with the partitions
\[\delta' = \lambda'_1 + \lambda'_2 + \cdots, \qquad \delta'' = \lambda''_1 + \lambda''_2 + \cdots\]
be
\[\delta' = \varkappa'_1 + \varkappa'_2 + \cdots, \qquad \delta'' = \varkappa''_1 + \varkappa''_2 + \cdots.\]
Then among the \(\mu'\) numbers \(\varkappa'_1,\penalty300  \varkappa'_2,\penalty300  \cdots\) there are \(\lambda'_{\varkappa}\) that are \(\geq \varkappa\), and among the \(\mu''\) numbers \(\varkappa''_1,\penalty300  \varkappa''_2,\penalty300  \cdots\) there are \(\lambda''_{\varkappa}\) such numbers. Consequently, among the \(\mu' + \mu''\) numbers \(\varkappa'_1,\penalty300  \varkappa'_2,\penalty300  \cdots \varkappa''_1,\penalty300  \varkappa''_2,\penalty300  \cdots\) there are \(\lambda'_{\varkappa} + \lambda''_{\varkappa} = \lambda_{\varkappa}\) that are \(\geq \varkappa\). The partition associated with the partition
\[\delta = \lambda_1 + \lambda_2 + \cdots + \lambda_{\nu}\]
is therefore
\[\delta = \varkappa'_1 + \varkappa'_2 + \cdots + \varkappa''_1 + \varkappa''_2 + \cdots,\]
where the summands are not yet arranged in order of size. The elementary divisors of \(|A - sE|\) that vanish for \(s = 0\) therefore have the exponents \(\varkappa'_1,\penalty300  \varkappa'_2,\penalty300  \cdots \varkappa''_1,\penalty300  \varkappa''_2,\penalty300  \cdots\), that is, they are the elementary divisors of \(|A' - sE'|\) and \(|A'' - sE''|\) taken together.

\NFolio{F73}{129}VIII. \emph{The elementary divisors of the characteristic determinant of a matrix that decomposes completely into several matrices are those of the individual parts taken together.}

If \(F\) is the matrix of the form \(x_2 y_1 + x_3 y_2 + \cdots + x_{\varkappa} y_{\varkappa-1}\), then \(F^2\) is that of the form \(x_3 y_1 + x_4 y_2 + \cdots + x_{\varkappa} y_{\varkappa-2}\), \(F^3\) that of the form \(x_4 y_1 + x_5 y_2 + \cdots + x_{\varkappa} y_{\varkappa-3}\), and so on. Hence \(\varrho_0 = \varkappa\), \(\varrho_1 = \varkappa - 1\), \(\varrho_2 = \varkappa - 2, \cdots\) and \(\lambda_1 = \lambda_2 = \cdots = \lambda_{\varkappa} = 1\). The characteristic determinant of the \emph{elementary form}
\[C = a(x_1 y_1 + x_2 y_2 + \cdots + x_{\varkappa} y_{\varkappa}) + (x_2 y_1 + x_3 y_2 + \cdots + x_{\varkappa} y_{\varkappa-1})\]
consequently has only the one elementary divisor \((s - a)^{\varkappa}\). With the help of the theorem above we then get the elementary divisors of the characteristic determinant of the normal form \(B\), which decomposes completely into a number of elementary forms of the shape \(C\).

\UnitStart{F74}{1}{1911c. Bieberbach's Proof of a Theorem of Jordan}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1911, pp.~241–248}
\NFolio{F74}{241}\ChapTitle{On the Proof Found by L. Bieberbach of a Theorem of C. Jordan}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
\emph{Every finite group of matrices of degree \(n\) has a commutative invariant subgroup whose index does not exceed a certain bound that depends only on \(n\).}

For this theorem Mr. \textsc{Bieberbach} has developed a proof here that far surpasses in simplicity the two proofs known until now, those of Messrs. \textsc{Jordan} and \textsc{Blichfeldt}, even if the latter does more for the actual determination of the groups of degree \(n\). This new proof can be simplified noticeably in form, without changing anything essential in its train of thought.

That the coefficients of a matrix \(R\) have small values I express by saying that the sum \(\vartheta\) of their \(n^2\) norms lies below a certain bound \(\mu\), whereas Mr. \textsc{Bieberbach} says this of the absolute value \(\eta\) of the largest coefficient. Now the quantity \(\vartheta\) remains unchanged when \(R\) is transformed by two \emph{unitary} substitutions \(U\), \(V\), that is, replaced by \(URV\), whereas \(\eta\) has no invariant property whatever. That quantity \(\vartheta\), first used by Mr. J. \textsc{Schur} in his paper \emph{Über die charakteristischen Wurzeln einer linearen Substitution mit einer Anwendung auf die Theorie der Integralgleichungen \textup{[On the Characteristic Roots of a Linear Substitution with an Application to the Theory of Integral Equations]}, Math. Annalen vol. 66}, is therefore far more convenient to use than \(\eta\), and at the same time the whole investigation becomes easier to picture. To make Mr. \textsc{Bieberbach}'s ingenious proof more easily accessible, I will briefly set out my simplification of his argument.

\Head{\SecMark{F74-s1}{§ 1}§ 1.}
The substitutions of a finite group \(\mathfrak{G}\) leave a positive \textsc{Hermitian} form unchanged. If this form is transformed by two complex conjugate substitutions into the principal form \(E\), the substitutions of the group become \emph{unitary}, and so satisfy the conditions
\[U\bar{U}' = E, \qquad \bar{U}'U = E, \qquad \bar{U}' = U^{-1}, \tag{1.}\]
\NFolio{F74}{242}where \(\bar{U}\) denotes the matrix that is the complex conjugate of \(U\). Each of these three equations is a consequence of each of the others.

If \(r_1,\penalty300  r_2,\penalty300  \cdots r_n\) are the characteristic roots of the matrix of the form \(R = \sum r_{\varkappa\lambda} x_\varkappa y_\lambda\), I denote by
\[\chi(R) = \sum r_{\lambda\lambda} = \sum r_\lambda\tag{2.}\]
the \emph{trace} of \(R\). Then
\[\chi(RS) = \chi(SR) = \sum\limits_{\varkappa, \lambda} r_{\varkappa\lambda} s_{\lambda\varkappa}. \tag{3.}\]

Further, I denote by
\[\vartheta(R) = \chi(R\bar{R}') = \chi(\bar{R}'R) = \sum\limits_{\varkappa, \lambda} r_{\varkappa\lambda} \bar{r}_{\varkappa\lambda}\tag{4.}\]
the sum of the norms of the \(n^2\) coefficients, the \emph{tension} of \(R\). If then \(U\) and \(V\) are unitary forms, we have
\[\vartheta(UR) = \chi(\bar{R}'\bar{U}'UR) = \chi(\bar{R}'R) = \vartheta(R)\]
and\FA{q-F74-1-5}
\[\vartheta(R) = \vartheta(UR) = \vartheta(RV) = \vartheta(URV). \tag{5.}\]

Now
\[A - B = (AB^{-1} - E)B = B(B^{-1}A - E).\]

So if \(B\) is unitary, then\FA{q-F74-1-6}
\[\vartheta(A - B) = \vartheta(E - AB^{-1}) = \vartheta(E - B^{-1}A). \tag{6.}\]

For any two forms, by \textsc{Schwarz}'s inequality,\FA{q-F74-1-7}
\[\sqrt{\vartheta(P - Q)} \leq \sqrt{\vartheta(P)} + \sqrt{\vartheta(Q)}. \tag{7.}\]

Every unitary form \(A\) can be transformed by a unitary substitution \(P\) into
\[L = P^{-1}AP = \bar{P}'AP = \sum a_\lambda x_\lambda y_\lambda,\]
where \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\), the characteristic roots of \(A\), have the absolute value \(1\).

For if \(a\) is a root of the equation \(|sE - A| = 0\), then the \(n\) quantities \(q_{11},\penalty300  q_{21},\penalty300  \cdots q_{n1}\) can be chosen so that they satisfy the conditions
\[\sum\limits_{\lambda} a_{\varkappa\lambda} q_{\lambda 1} = a q_{\varkappa 1} \qquad (\varkappa = 1, 2, \cdots n) \qquad \text{and} \qquad \sum\limits_{\varkappa} q_{\varkappa 1} \bar{q}_{\varkappa 1} = 1.\]
For the column \(q_{11},\penalty300  q_{21},\penalty300  \cdots q_{n1}\) one can then choose, one after the other, a second, third, \(\cdots\) \(n\)th column in such a way that the \(n^2\) \NFolio{F74}{243}equations \(Q'\bar{Q} = E\) are satisfied (\textsc{Schur}, \Go{en-F74-s1}{§ 1}). If \(\varrho\) and \(\sigma\) range from \(2\) to \(n\), then in the form \(\bar{Q}'AQ = C\) we have
\[c_{11} = \sum\limits_{\varkappa, \lambda} \bar{q}_{\varkappa 1} a_{\varkappa\lambda} q_{\lambda 1} = a \sum\limits_{\varkappa} \bar{q}_{\varkappa 1} q_{\varkappa 1} = a, \quad c_{\varrho 1} = \sum\limits_{\varkappa, \lambda} \bar{q}_{\varkappa\varrho} a_{\varkappa\lambda} q_{\lambda 1} = a \sum\limits_{\varkappa} \bar{q}_{\varkappa\varrho} q_{\varkappa 1} = 0.\]

Since, further, \(C\) is a unitary form, we have
\[1 = \sum\limits_{\varkappa} \bar{c}_{\varkappa 1} c_{\varkappa 1} = \bar{a}a, \qquad 0 = \sum\limits_{\varkappa} \bar{c}_{\varkappa 1} c_{\varkappa\sigma} = \bar{a}c_{1\sigma}.\]
Therefore the form
\[C = a x_1 y_1 + \sum\limits_{\varrho, \sigma} c_{\varrho\sigma} x_\varrho y_\sigma\]
decomposes completely into two forms, both of which are unitary. If we take the assertion as already proved for the second, which contains only \(n - 1\) pairs of variables, then it also holds for \(A\).

Here the characteristic roots \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) can be taken in such an order that \(L = aE_1 + bE_2 + cE_3 + \cdots\), where \(a,\penalty300  b,\penalty300  c,\penalty300  \cdots\) are distinct, and
\[E_1 = x_1 y_1 + \cdots + x_r y_r, \qquad E_2 = x_{r+1} y_{r+1} + \cdots + x_{r+s} y_{r+s}, \cdots.\]
Now if \(B\) is a unitary form that commutes with \(A\), then \(P^{-1}AP = L\) also commutes with \(P^{-1}BP = M\), and hence we have the form \(M = B_1 + B_2 + B_3 + \cdots\), where \(B_1\) depends only on the first \(r\) pairs of variables, \(B_2\) only on the following \(s\), and so on. Let \(Q_1\) be a unitary substitution for \(x_1, \cdots x_r\) that transforms \(B_1\) into the normal form, and so on. Then \(Q = Q_1 + Q_2 + Q_3 + \cdots\) transforms the form \(M\) into the normal form. Further, \(Q_1\) transforms the form \(aE_1\) into itself, \(Q_2\) the form \(bE_2, \cdots\), and hence \(Q\) the form \(L\). The unitary substitution \(PQ = U\) thus transforms the two commuting unitary forms \(A\) and \(B\) simultaneously into the normal forms
\[U^{-1}AU = \sum a_\lambda x_\lambda y_\lambda, \qquad U^{-1}BU = \sum b_\lambda x_\lambda y_\lambda.\]

\Head{\SecMark{F74-s2}{§ 2}§ 2.}
I. Let \(C = ABA^{-1}B^{-1}\) \emph{be the commutator of the two unitary forms \(A\) and \(B\), and let \(\vartheta(E - B) < 4\). If \(A\) then commutes with \(C\), \(A\) also commutes with \(B\), and so \(C = E\).}

If \(A\) commutes with \(C = A(BAB^{-1})^{-1}\), and so also with \(BAB^{-1}\), then \(A\) and \(B\) can be transformed by the same unitary substitution \(U\) in such a way that
\[A = \sum a_\lambda x_\lambda y_\lambda, \qquad BAB^{-1} = \sum b_\lambda x_\lambda y_\lambda.\]
\NFolio{F74}{244}The tension \(\vartheta(E - B)\) remains unchanged by this, according to \Go{en-q-F74-1-5}{(5.)}, because \(E - U^{-1}BU = U^{-1}(E - B)U\). Since those two forms are similar, \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) must agree with \(b_1,\penalty300  b_2,\penalty300  \cdots b_n\) except for the order, and hence \(BAB^{-1} = P^{-1}AP\), where \(P\) is a permutation, that is, a matrix of determinant \(|P| = \pm 1\) in which, in every row and in every column, one coefficient is equal to \(1\) and the \(n - 1\) others vanish. If, for example, \(P\) is the matrix of the substitution \(y_\alpha = v_1,\penalty300  y_\beta = v_2,\penalty300  y_\gamma = v_3,\penalty300  \cdots\), then \(P^{-1}AP = P'AP\) is that of the form \(a_\alpha u_1 v_1 + a_\beta u_2 v_2 + a_\gamma u_3 v_3 + \cdots\), which arises from \(A = \sum a_\lambda x_\lambda y_\lambda\) by this substitution and the cogredient one \(x_\alpha = u_1,\penalty300  x_\beta = u_2,\penalty300  x_\gamma = u_3,\penalty300  \cdots\).

Now if \(PB = Q\), then \(AQ = QA\). If we then set, as above, \(A = aE_1 + bE_2 + \cdots\), let \(Q\) be equal to
\[\begin{array}{ccc} Q_{11} & Q_{12} & . \\ Q_{21} & Q_{22} & . \\ . & . &, \end{array}\]
where \(Q_{\alpha\beta} = E_\alpha Q E_\beta\), so that the submatrix \(Q_{12}\) consists of those coefficients of \(Q\) that the rows \(1,\penalty300  2,\penalty300  \cdots r\) have in common with the columns \(r + 1,\penalty300  r + 2,\penalty300  \cdots r + s\). For \(Q\) to commute with \(A\) it is necessary and sufficient that \(Q_{\alpha\beta} = 0\) whenever \(\alpha\) is different from \(\beta\).

Now suppose that \(P\) does not commute with \(A\). If \(P\) is then divided in the same way into the submatrices \(P_{\alpha\beta}\), at least one of the matrices \(P_{\alpha\beta}\) in which \(\alpha\) is different from \(\beta\) must contain a coefficient \(p_{\varkappa\lambda} = 1\) different from zero, say one in which \(\alpha < \beta\), so that also \(\varkappa < \lambda\). Since \(Q_{\alpha\beta} = 0\), we have \(q_{\varkappa\lambda} = 0\). The other coefficients \(p_{\varkappa\sigma}\) of the \(\varkappa\)th row of \(P\) are then \(0\), and so are all coefficients of one row of \(P_{\alpha\alpha}\), so that the determinant \(|P_{\alpha\alpha}| = 0\). But at least one of the matrices \(P_{\gamma\delta}\) in which \(\gamma > \delta\) must also contain a coefficient \(p_{\mu\nu} = 1\) \((\mu > \nu)\). For otherwise we would have \(|P| = |P_{11}| |P_{22}| |P_{33}| \cdots = 0\).

Since \(P\) is a (real orthogonal) unitary matrix, we have by \Go{en-q-F74-1-6}{(6.)}
\[\begin{aligned} &\vartheta(E - B) = \vartheta(E - P^{-1}Q) = \vartheta(P - Q) \\ &\qquad \geq |p_{\varkappa\lambda} - q_{\varkappa\lambda}|^2 + |p_{\mu\nu} - q_{\mu\nu}|^2 + \sum\limits_{\varrho} |p_{\varrho\lambda} - q_{\varrho\lambda}|^2 + \sum\limits_{\sigma} |p_{\varkappa\sigma} - q_{\varkappa\sigma}|^2, \end{aligned}\]
where \(\varrho\) runs through the numbers \(1,\penalty300  2,\penalty300  \cdots n\) with the exception of \(\varkappa\), and \(\sigma\) through these numbers with the exception of \(\lambda\). For since \(p_{\varkappa\lambda} = 1\), we have \(p_{\varrho\lambda} = p_{\varkappa\sigma} = 0\), and since \(p_{\mu\nu} = 1\), the indices \(\mu, \nu\) can agree neither with \(\varrho, \lambda\) nor with \(\varkappa, \sigma\). Now \(Q\bar{Q}' = E\), hence
\[1 = |q_{\varkappa\lambda}|^2 + \sum\limits_{\sigma} |q_{\varkappa\sigma}|^2 = 0 + \sum\limits_{\sigma} |p_{\varkappa\sigma} - q_{\varkappa\sigma}|^2,\]
and consequently
\[\vartheta(E - B) \geq 4.\]

\NFolio{F74}{245}So if \(\vartheta(E-B)<4\), or more generally \(\vartheta(L-B)<4\), where \(L\) is any form that commutes with \(A\), then \(A\) commutes with \(B\).

II. \emph{If \(C\) is the commutator of the two unitary forms \(A\) and \(B\), then}\FA{q-F74-2-8}
\[\vartheta(E-C)\leq 2\vartheta(E-A)\vartheta(E-B).\tag{8.}\]

If \(A\) and \(B\) are transformed by a unitary substitution \(U\) into \(U^{-1}AU\) and \(U^{-1}BU\), then \(C\) also goes over into \(U^{-1}CU\). The tensions
\[\vartheta(E-A)=a,\qquad \vartheta(E-B)=b,\qquad \vartheta(E-C)=c\]
remain unchanged by this. We can therefore assume that \(A\) has the normal form. Then by \Go{en-q-F74-1-6}{(6.)}
\[\begin{aligned} c&=\vartheta(E-AB(BA)^{-1})=\vartheta(BA-AB)=\vartheta(A(E-B)-(E-B)A)\\ &=\sum|a_\varkappa(e_{\varkappa\lambda}-b_{\varkappa\lambda})-(e_{\varkappa\lambda}-b_{\varkappa\lambda})a_\lambda|^2, \end{aligned}\]
therefore\FA{q-F74-2-9}
\[\vartheta(E-ABA^{-1}B^{-1})=\sum\limits_{\varkappa,\lambda}|a_\varkappa-a_\lambda|^2|e_{\varkappa\lambda}-b_{\varkappa\lambda}|^2=\sum\limits_{\varkappa<\lambda}|a_\varkappa-a_\lambda|^2(|b_{\varkappa\lambda}|^2+|b_{\lambda\varkappa}|^2).\tag{9.}\]
Now \(|a_\varkappa-a_\lambda|\leq|1-a_\varkappa|+|1-a_\lambda|\). If we denote these two positive summands by \(p\) and \(q\), then
\[a=\sum|1-a_\mu|^2\geq p^2+q^2=\frac{1}{2}(p+q)^2+\frac{1}{2}(p-q)^2\geq\frac{1}{2}(p+q)^2,\]
so \(|a_\varkappa-a_\lambda|^2\leq 2a\) and hence
\[c\leq 2a\sum|e_{\varkappa\lambda}-b_{\varkappa\lambda}|^2=2ab.\]
If \(R\) is unitary, then
\[\vartheta(E-R)=\chi((E-R)(E-\bar{R}'))=\chi(2E-R-\bar{R}),\]
because \(\chi(S)=\chi(S')\), and if \(e^{i\varphi_1},\cdots e^{i\varphi_n}\) are the characteristic roots of \(R\), so that
\[\sum e^{i\varphi_\lambda}x_\lambda y_\lambda\]
is the normal form of \(R\), then\FA{q-F74-2-10}
\[\vartheta(E-R)=\sum(1-e^{i\varphi_\lambda})(1-e^{-i\varphi_\lambda})=4\sum\sin^2\left(\frac{1}{2}\varphi_\lambda\right)\leq 4n.\tag{10.}\]

If, for example,
\[A=\begin{pmatrix}e^{i\alpha}&0\\0&e^{-i\alpha}\end{pmatrix},\qquad B=\begin{pmatrix}\cos(\beta)&-\sin(\beta)\\\sin(\beta)&\cos(\beta)\end{pmatrix},\]
then
\[a=8\sin^2\left(\frac{\alpha}{2}\right),\qquad b=8\sin^2\left(\frac{\beta}{2}\right)\]
\NFolio{F74}{246}and by \Go{en-q-F74-2-9}{(9.)}
\[c=2|e^{i\alpha}-e^{-i\alpha}|^2\sin^2(\beta)=8\sin^2(\alpha)\sin^2(\beta)=2ab\cos^2\left(\frac{\alpha}{2}\right)\cos^2\left(\frac{\beta}{2}\right).\]
This example, which I owe to Mr. \textsc{Schur}, shows that in formula \Go{en-q-F74-2-8}{(8.)} the numerical factor 2 cannot be replaced by a smaller one, whether constant or dependent on \(n\). The following Theorem III is not applicable to these two matrices, because they do not generate a finite group. Incidentally, in \Go{en-q-F74-2-8}{(8.)} we always have \(c<2ab\), and \(c=2ab\) only when \(a\) or \(b=0\).

III. \emph{If \(A\) and \(B\) are two unitary forms of a finite group, and if}
\[\vartheta(E-A)<\frac{1}{2},\qquad \vartheta(E-B)<4\]
\emph{then \(A\) commutes with \(B\).}

Let \(C\) be the commutator of \(A\) and \(B\), \(D\) that of \(A\) and \(C,\cdots N\) that of \(A\) and \(M\). Then
\[\vartheta(E-C)<2a\vartheta(E-B)=2ab,\qquad \vartheta(E-D)<2a\vartheta(E-C)<(2a)^2b,\]
and in general
\[\vartheta(E-N)<(2a)^\nu b,\]
if \(N\) is the \(\nu\)th of the forms \(C,\penalty300 D,\penalty300 \cdots K,\penalty300 L,\penalty300 M,\penalty300 N\). Now if the quantity \(2a<1\) (not \(=1\)), its powers decrease without limit, and since the group \(\mathfrak{G}\) is \emph{finite}, we must at some point have \(\vartheta(E-N)=0\), that is, \(N=AMA^{-1}M^{-1}=E\). Therefore \(A\) commutes with \(M\), the commutator of \(A\) and \(L\). Since, moreover, \(\vartheta(E-L)\leq b<4\), \(A\) also commutes with \(L\), the commutator of \(A\) and \(K\), so also with \(K\) and every preceding form, and hence also with \(B\).

In particular, any two unitary forms of a finite group for which \(2\vartheta(E-S)<1\) commute.

If \(A\) and \(B\) are two commuting unitary matrices, so are \(e^{i\alpha}A\) and \(e^{i\beta}B\). Hence, by \Go{en-q-F74-2-10}{(10.)}, two matrices always commute if in each of them the sines of half the \emph{differences} of the phases \(\varphi_1,\penalty300 \varphi_2,\penalty300 \cdots\varphi_n\) are \(<\frac{1}{\sqrt{8n}}\) in absolute value.

\Head{\SecMark{F74-s3}{§ 3}§ 3.}
Let \(E,\penalty300 S,\penalty300 T,\penalty300 U,\penalty300 \cdots\) be all the forms of the group \(\mathfrak{G}\) that satisfy the condition \(2\vartheta(E-S)<1\). Along with \(S\), \(S^{-1}\) also satisfies it, because \(E-S^{-1}=-S^{-1}(E-S)\), and so does \(R^{-1}SR\), if \(R\) is any form of \(\mathfrak{G}\). Hence
\[\mathfrak{S}=E+S+T+U+\cdots=R^{-1}\mathfrak{S}R\]
\NFolio{F74}{247}is a complex that is invariant in \(\mathfrak{G}\). Any two of the forms of \(\mathfrak{S}\) commute with each other. The group \(\mathfrak{R}\) that they generate is therefore a commutative invariant subgroup of \(\mathfrak{G}\). It is for its index \(r=(\mathfrak{G}:\mathfrak{R})\) that \textsc{Jordan}'s theorem holds.

Let \(A\) be an element of \(\mathfrak{G}\) that is not contained in \(\mathfrak{S}\), \(B\) an element that is contained neither in \(\mathfrak{S}\) nor in \(\mathfrak{S} A=A\mathfrak{S}\), \(C\) an element that is contained neither in \(\mathfrak{S}\), nor in \(\mathfrak{S} A\), nor in \(\mathfrak{S} B\), until finally
\[\mathfrak{G}=\mathfrak{S}+\mathfrak{S}A+\mathfrak{S}B+\cdots+\mathfrak{S}P+\cdots+\mathfrak{S}Q+\cdots.\]
Let the number of these complexes be \(s\). Since \(\mathfrak{S}\) is contained in the group \(\mathfrak{R}\), we also have
\[\mathfrak{G}=\mathfrak{R}+\mathfrak{R}A+\mathfrak{R}B+\cdots+\mathfrak{R}P+\cdots+\mathfrak{R}Q+\cdots.\]

The number of distinct ones among these complexes is \(r=(\mathfrak{G}:\mathfrak{R})\). Hence \(r\leq s\).

Two complexes \(\mathfrak{S} P\) and \(\mathfrak{S} Q\) can have elements in common. But \(Q\) is not contained in \(\mathfrak{S} P\), nor \(P\) in \(\mathfrak{S} Q\). For if \(P=SQ\), then \(Q=S^{-1}P\), where \(S^{-1}\) is contained in \(\mathfrak{S}\). For every element \(SP\) of the complex \(\mathfrak{S} P\) we have
\[2\vartheta(P-SP)=2\vartheta(E-S)<1.\]

If, conversely, for any element \(R\) of \(\mathfrak{G}\)
\[2\vartheta(P-R)=2\vartheta(E-RP^{-1})<1,\]
then \(RP^{-1}=S\) is contained in \(\mathfrak{S}\), and so \(R=SP\) in \(\mathfrak{S} P\). Since \(Q\) is not contained in \(\mathfrak{S} P\), we therefore have
\[2\vartheta(P-Q)\geq 1.\]

If \(p_{\varkappa\lambda}=x_{\varkappa\lambda}+ix'_{\varkappa\lambda}\), then
\[1=\sum\limits_{\lambda}p_{\varkappa\lambda}\bar{p}_{\varkappa\lambda}=\sum\limits_{\lambda}(x^2_{\varkappa\lambda}+x'^2_{\varkappa\lambda}).\]

The \(m=2n^2\) real quantities \(x_{\varkappa\lambda},x'_{\varkappa\lambda}\), whose absolute values are therefore \(\leq 1\), I denote in a definite order by \(x_1,\penalty300 x_2,\penalty300 \cdots x_m\); I call them the coordinates of \(P\). If then \(y_1,\penalty300 y_2,\penalty300 \cdots y_m\) are the coordinates of \(Q\), we have\FA{q-F74-3-11}
\[2\sum(x_\mu-y_\mu)^2\geq 1.\tag{11.}\]

For every unitary matrix \(P\) we have\FA{q-F74-3-12}
\[-1\leq x_1\leq+1,\qquad -1\leq x_2\leq+1,\cdots,\qquad -1\leq x_m\leq+1.\tag{12.}\]

I now choose a positive quantity \(h\) and divide the interval \(-1\leq x\leq+1\) into the subintervals
\[-1\leq x<-1+h,\qquad -1+h\leq x<-1+2h,\cdots.\]
\NFolio{F74}{248}The whole interval has length 2, each subinterval length \(h\); only the last has a smaller length and may in some circumstances consist of the number \(+1\) alone. The number of subintervals is therefore \(\leq\frac{2}{h}+1\). If this division is carried out for each of the \(m\) coordinates, the region \Go{en-q-F74-3-12}{(12.)} breaks up into
\[s'\leq\left(\frac{2}{h}+1\right)^m\]
subregions. If two points \(x_1,\penalty300 x_2,\penalty300 \cdots x_m\) and \(y_1,\penalty300 y_2,\penalty300 \cdots y_m\) lie in the same subregion, then
\[|x_\mu-y_\mu|<h,\qquad 2\sum(x_\mu-y_\mu)^2< 2mh^2=1,\]
provided we set
\[\frac{1}{h}=\sqrt{2m}=2n.\]
By \Go{en-q-F74-3-11}{(11.)}, therefore, no more than one of the \(s\) points \(E,\penalty300 A,\penalty300 B,\penalty300 C,\penalty300 \cdots\) can lie in any of the \(s'\) subregions. Hence \(s'\geq s\geq r\) and consequently
\[r\leq(4n+1)^{2n^2}.\tag{13.}\]

This bound can easily be sharpened with the help of definite integrals. For the points \(E,\penalty300 A,\penalty300 B,\penalty300 \cdots\) lie on the sphere \(\vartheta(P)=\sum x_\mu^2=n\) described with radius \(\varrho=\sqrt{n}\) about the origin. Any two of them are more than \(2\sigma=\sqrt{\frac{1}{2}}\) apart. If we describe a sphere of radius \(\sigma\) about each one, then by \Go{en-q-F74-1-7}{(7.)} no two of these \(s\) spheres have a point in common. They all lie between the two spheres described with the radii \(\varrho+\sigma\) and \(\varrho-\sigma\) about the zero point.

But if the volume of a sphere of radius 1 is equal to \(\varkappa\), that of a sphere of radius \(\varrho\) is equal to \(\varkappa\varrho^m\). Therefore
\[s\sigma^m<(\varrho+\sigma)^m-(\varrho-\sigma)^m\]
and hence
\[r<(\sqrt{8n}+1)^{2n^2}-(\sqrt{8n}-1)^{2n^2}.\tag{14.}\]

\UnitStart{F75}{1}{1911d. Unitary Matrices}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1911, pp.~373–378}
\NFolio{F75}{373}\ChapTitle{On Unitary Matrices}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
The following investigation is a continuation of my paper \emph{\Go{en-F74}{Über den von L. \textsc{Bieberbach} gefundenen Beweis eines Satzes von C. \textsc{Jordan}},} here, p. 241. The (characteristic) roots of a unitary form lie on the circle described about the origin with radius \(r = 1\). It is this circle, and the line, not the area, that is always meant here when a circle is mentioned.

Mr. \textsc{Bieberbach}'s proof rests on a discovery that is no less remarkable than \textsc{Jordan}'s theorem, namely that in a finite group of unitary forms every form whose roots take up a sufficiently small part \(\sigma\) of the circle commutes with every other of the same kind. But since he has only the derivation of \textsc{Jordan}'s theorem in view, he makes no attempt to determine the arc \(\sigma\) more precisely. Even after the results of my paper, p. 246, it still looks as if \(\sigma\) depended on \(n\) and decreased as \(n\) grows. Against this I show here that for every \(n\) only \(\sigma < \frac{\pi}{3}\) is needed:

IV. \emph{In a \emph{finite} group of unitary forms every form whose roots take up \emph{not quite} the sixth part of the circle (in which the difference of any two roots is \emph{smaller} than \(1\) in absolute value) commutes with every form of the same kind.}

The new approach leads to a clear insight into the meaning of such conditions as \(2\,\vartheta(E-A) < 1\) or \(\vartheta(E-B) < 4\), which at first sight seem strange enough. They are replaced here by the wider conditions that the roots of \(A\) take up not quite the sixth part of the circle, those of \(B\) not quite half of it.

\Head{\SecMark{F75-s4}{§ 4}§ 4.}
V. \emph{Let \(C = ABA^{-1}B^{-1}\) be the commutator of the two unitary forms \(A\) and \(B\). Let the roots of \(B\) take up not quite a semicircle. If \(A\) then commutes with \(C\), \(A\) also commutes with \(B\), and so \(C = E\).}

\NFolio{F75}{374}Since \(A\) and \(B\) can be subjected to the same unitary substitution, I assume that
\[B = \sum b_\varkappa x_\varkappa y_\varkappa = \sum e^{i\varphi_\varkappa} x_\varkappa y_\varkappa\]
has the normal form. Because \(A\) commutes with \(BA^{-1}B^{-1}\), it follows that
\[C = A(BA^{-1}B^{-1}) = (BA^{-1}B^{-1})A = AB\bar{A}'\bar{B} = B\bar{A}'\bar{B}A,\]
therefore
\[c_{\alpha\alpha} = \sum\limits_{\varkappa} a_{\alpha\varkappa} b_\varkappa \bar{a}_{\alpha\varkappa} \bar{b}_\alpha = \sum\limits_{\varkappa} b_\alpha \bar{a}_{\varkappa\alpha} \bar{b}_\varkappa a_{\varkappa\alpha},\]
and hence, by comparing the imaginary parts,
\[\sum\limits_{\varkappa} (|a_{\alpha\varkappa}|^2 + |a_{\varkappa\alpha}|^2) \sin(\varphi_\varkappa - \varphi_\alpha) = 0.\]
Suppose that
\[\varphi_1 = \varphi_2 = \cdots = \varphi_\varrho < \varphi_{\varrho+1} \leq \varphi_{\varrho+2} \leq \cdots \leq \varphi_n < \varphi_1 + \pi\]
then for \(\alpha = 1, 2 \cdots \varrho\) all terms of the sum are positive, and therefore \(a_{\alpha\varkappa} = a_{\varkappa\alpha} = 0\) for \(\varkappa = \varrho+1,\penalty300  \varrho+2,\penalty300  \cdots n\). So the form \(A\) decomposes completely into two forms \(A_1 + A_0\), where \(A_1\) depends only on the first \(\varrho\) pairs of variables, \(A_0\) only on the last \(n-\varrho\). Similarly (cf. p. 243) \(B = b_1 E_1 + B_0\), where \(E_1 = x_1 y_1 + \cdots + x_\varrho y_\varrho\). For \(A_0\) and \(B_0\) the same hypotheses hold as for \(A\) and \(B\). So if \(b_1,\penalty300  b_{\varrho+1},\penalty300  b_{\varrho+\sigma+1},\penalty300  \cdots\) are the distinct ones among the roots of \(B\), then
\[A = A_1 + A_2 + A_3 + \cdots, \qquad B = b_1 E_1 + b_{\varrho+1} E_2 + b_{\varrho+\sigma+1} E_3 + \cdots,\]
and hence \(A\) commutes with \(B\).

\Head{\SecMark{F75-s5}{§ 5}§ 5.}
VI. \emph{If the roots of the unitary matrix \(A\) \emph{or} \(B\) lie on an arc of the circle of size \(\sigma\), then the phases of the roots of their commutator lie between \(-\sigma\) and \(+\sigma\).}

Let \(P = \sum p_{\varkappa\lambda} x_\varkappa \bar{x}_\lambda\) be a unitary form and
\[R = \sum p_\varkappa x_\varkappa \bar{x}_\varkappa = \sum (u_\varkappa + iv_\varkappa) x_\varkappa \bar{x}_\varkappa\]
its normal form. The quotient
\[\frac{\sum u_\varkappa x_\varkappa \bar{x}_\varkappa}{\sum x_\varkappa \bar{x}_\varkappa} = u\]
lies between the \(n\) real quantities \(u_1,\penalty300  u_2,\penalty300  \cdots u_n\), that is, between the greatest and the smallest of them. Hence
\[R = \sum (u_\varkappa + iv_\varkappa) x_\varkappa \bar{x}_\varkappa = (u + iv) \sum x_\varkappa \bar{x}_\varkappa = (u + iv) E,\]
\NFolio{F75}{375}where \(v\) lies between the \(n\) real quantities \(v_1,\penalty300  v_2,\penalty300  \cdots v_n\). By a unitary substitution \(S\), \(R\) and \(E\) go over into \(S'R\bar{S} = P\) and \(S'E\bar{S} = E\), and this equation into
\[P = \sum\limits_{\varkappa, \lambda} p_{\varkappa\lambda} x_\varkappa \bar{x}_\lambda = p \sum\limits_{\varkappa} x_\varkappa \bar{x}_\varkappa, \tag{15.}\]
where the abscissa of \(p = u + iv\) lies between the abscissas, the ordinate between the ordinates, of the roots of \(P\).

If \(Q\) is a second unitary form, then \(PQ^{-1}\) is one too, and hence every root \(r\) of the equation
\[|PQ^{-1} - sE| = 0 \qquad \text{or} \qquad |P - sQ| = 0\]
has the absolute value \(1\). Now \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) can be chosen so that
\[\sum\limits_{\varkappa} p_{\varkappa\lambda} x_\varkappa = r \sum\limits_{\varkappa} q_{\varkappa\lambda} x_\varkappa \qquad (\lambda = 1, 2, \cdots n) \qquad \text{and} \qquad \sum\limits_{\varkappa} x_\varkappa \bar{x}_\varkappa = 1.\]
Then
\[p = \sum\limits_{\varkappa, \lambda} p_{\varkappa\lambda} x_\varkappa \bar{x}_\lambda = r \sum\limits_{\varkappa, \lambda} q_{\varkappa\lambda} x_\varkappa \bar{x}_\lambda = rq.\]

Now if the phases of the roots of \(P\) and \(Q\) all lie between \(-\tau\) and \(+\tau\), where \(0 < \tau < \frac{\pi}{2}\), then the abscissas of \(p\) and \(q\) lie between \(1\) and \(\cos(\tau)\), so they are different from \(0\), and the ordinates lie between \(-\sin\tau\) and \(+\sin(\tau)\), and therefore the phases between \(-\tau\) and \(+\tau\). Consequently the phase of \(r = p : q\) lies between \(-2\tau\) and \(+2\tau\).

Now if the roots of \(A\) lie on an arc of the circle of size \(\sigma = 2\tau\), choose \(\varphi\) so that the phases of the roots of \(P = e^{i\varphi}A\) lie between \(-\tau\) and \(+\tau\). The form \(Q = BPB^{-1}\) has the same roots. Therefore the phases of the roots of
\[PQ^{-1} = ABA^{-1}B^{-1} = C\]
lie between \(-\sigma\) and \(+\sigma\). It is assumed here that \(\sigma < \pi\), for only then does the statement mean anything.

\Head{\SecMark{F75-s6}{§ 6}§ 6.}
VII. \emph{In a \emph{finite} group of unitary forms every form whose roots take up not quite the sixth part of the circle commutes with every form whose roots take up not quite half the circle.}

\NFolio{F75}{376}Let \(A = \sum a_\varkappa x_\varkappa \bar{x}_\varkappa\) be a unitary form whose roots \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) take up not quite the sixth part of the circle, and \(B\) any other. Then the phases of the roots of the forms
\[ABA^{-1}B^{-1} = C, \quad ACA^{-1}C^{-1} = D, \cdots ALA^{-1}L^{-1} = M, \quad AMA^{-1}M^{-1} = N, \cdots\]
all lie between \(-\frac{\pi}{3}\) and \(+\frac{\pi}{3}\). Now
\[\vartheta(E-C) = \sum\limits_{\varkappa, \lambda} |a_\varkappa - a_\lambda|^2 |e_{\varkappa\lambda} - b_{\varkappa\lambda}|^2. \tag{9.}\]
Here \(|a_\varkappa - a_\lambda|\) is smaller than the side of the regular hexagon. So if \(k\) is the greatest of the values \(|a_\varkappa - a_\lambda|^2\), then \(k < 1\). Further (p. 246)
\[\vartheta(E-C) < k\vartheta(E-B) = bk, \qquad \vartheta(E-D) < k\vartheta(E-C) < bk^2, \cdots\]
and in general
\[\vartheta(E-N) < bk^\nu.\]
Now if \(A\) and \(B\) generate a finite group, we must at some point have \(\vartheta(E-N) = 0\), therefore \(N = E\), \(AM = MA\). By Theorem V, then, \(A\) commutes with \(L,\penalty300  K,\penalty300  \cdots D,\penalty300  C\) and, if the roots of \(B\) take up not quite a semicircle, also with \(B\).

\Head{\SecMark{F75-s7}{§ 7}§ 7.}
I showed on p. 245 that the quantity \(k \leq 2a = 2\vartheta(E-A)\). So if \(2a < 1\), then also \(k < 1\), but not conversely. In a similar way the hypothesis \(\vartheta(E-B) < 4\) of Theorem I has the consequence that the roots of \(B\) all lie on one side of a diameter; but \(\vartheta(E-B) < 4\) need not necessarily hold when this assumption, made in Theorem V, is satisfied.

If the \(n\) root points of the unitary form \(R\) take up more than a semicircle, three of them, \(A,\penalty300  B,\penalty300  C\), can be selected so that they form an acute triangle. I exclude the case \(n = 2\), which is of no interest, and the limiting cases, easily settled, where two of the \(n\) roots of \(R\) are equal or opposite.

Choose \(A\) and \(B\) so that their distance is as large as possible. Let \(A'\) (\(B'\)) be the mirror image of \(A\) (\(B\)) in the diameter \(b\) (\(a\)) that passes through \(B\) (\(A\)). Then there is no root point \(P\) between \(A\) and \(A'\) (\(B\) and \(B'\)), because otherwise \(BP > BA = BA'\). Now \(A\) and \(B\) both lie on the same side of a diameter into which \(a\) passes by an infinitely small rotation. Consequently there must be a root point \(C\) on its other \NFolio{F75}{377}side; this must lie between \(A'\) and \(B'\), and therefore \(ABC\) is an acute triangle. If then \(2\alpha,\penalty300  2\beta,\penalty300  2\gamma\) are the phases of the points \(A,\penalty300  B,\penalty300  C\), we have\FA{q-F75-7-16}
\[\sin^2(\alpha) + \sin^2(\beta) + \sin^2(\gamma) > 1, \tag{16.}\]
so all the more (cf. (10.))
\[\vartheta(E-R) = 4 \sum \sin^2\left(\frac{1}{2}\varphi_\lambda\right) > 4.\]
In other words, it is enough to prove the assertion for \(n = 3\). More generally, as long as the four points \(A,\penalty300  B,\penalty300  C,\penalty300  D\) do not lie on a semicircle, we even have\FA{q-F75-7-17}
\[\sin^2(\alpha-\delta) + \sin^2(\beta-\delta) + \sin^2(\gamma-\delta) > 1, \tag{17.}\]
where \(2\delta\) is the phase of \(D\). For if they all lie on a semicircle, the four triangles \(ABC,\penalty300  ABD,\penalty300  \cdots\) are all obtuse. But if they lie otherwise, two of them are always acute, the two others obtuse. For if \(E\) is the point of intersection of the two inner diagonals of the quadrilateral, the center \(O\) of the circle lies in one of the four triangles \(EAB,\penalty300  EBC,\penalty300  \cdots\), and hence in exactly two of the four triangles \(ABC,\penalty300  ABD,\penalty300  \cdots\). So among the three triangles \(DAB,\penalty300  DAC,\penalty300  DBC\) at least one is acute.

But if \(\varkappa,\penalty300  \lambda,\penalty300  \mu\) are the angles of such a triangle, then
\[\mu < \frac{\pi}{2}, \qquad \varkappa + \lambda > \frac{\pi}{2}, \qquad \frac{\pi}{2} > \varkappa > \frac{\pi}{2} - \lambda > 0, \qquad \sin(\varkappa) > \cos(\lambda),\]
therefore
\[\sin^2(\varkappa) + \sin^2(\lambda) > 1.\]
Consequently, if the triangle \(DAB\) is acute,
\[\sin^2(\alpha-\delta) + \sin^2(\beta-\delta) > 1,\]
and therefore the inequality \Go{en-q-F75-7-17}{(17.)} holds in every case.

If the triangle \(ABC\) is acute, \(D\) can be chosen at will; the four points never lie on a semicircle. Consequently the inequality \Go{en-q-F75-7-17}{(17.)} holds for every value of \(\delta\), and for \(\delta = 0\) it becomes \Go{en-q-F75-7-16}{(16.)}.

When \(\delta\) varies, the minimum of the left side of \Go{en-q-F75-7-17}{(17.)} is
\[1 + \frac{1}{2}(1-\varepsilon) = \frac{3}{2r}GD,\]
where \(G\) is the center of gravity of the triangle \(ABC\). If
\[h = e^{2\alpha i} + e^{2\beta i} + e^{2\gamma i}\]
is the complex quantity that represents the orthocenter \(H\), then \(\varepsilon = \frac{1}{r}OH\) is the positive square \NFolio{F75}{378}root of
\[\varepsilon^2 = h\bar{h} = 1 + 8\cos(\alpha-\beta)\cos(\alpha-\gamma)\cos(\beta-\gamma). \tag{18.}\]
But according as the triangle is acute or obtuse, the product
\[\frac{\varrho'}{2r} = -\cos(\alpha-\beta)\cos(\alpha-\gamma)\cos(\beta-\gamma)\]
is positive \(\left(\text{and} \leq \frac{1}{8}\right)\) or negative, \(\varepsilon < 1\) or \(\varepsilon > 1\), and \(H\) lies inside the triangle or outside the circle circumscribed about it. According to \textsc{Feuerbach}, \(\varrho'\) is the radius of the circle about \(H\) inscribed in the triangle whose vertices are the feet of the altitudes of \(ABC\).

VIII. \emph{When a point runs through the circle circumscribed about a triangle, the minimum of the sum of the squares of its distances from the three vertices is greater or smaller than the square of the diameter, according as the triangle is acute or obtuse.}

Correspondingly, the maximum of the sum of squares is smaller or greater than twice the square of the diameter. The two points of the circle at which the minimum or the maximum is reached lie on the \textsc{Euler} line \(HGO\) of the triangle, on the side of \(G\) where \(H\) or \(O\) lies.

\UnitStart{F76}{1}{1911e. Indecomposable Discrete Groups of Motions}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1911, pp.~654–665}
\NFolio{F76}{654}\ChapTitle{On the Indecomposable Discrete Groups of Motions}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
The groups of motions of \(n\)-dimensional Euclidean space, in particular those with a finite fundamental region, were determined by Mr. L. \textsc{Bieberbach} in a note in the Göttinger Nachrichten 1910. The \emph{algebraic} part of the investigation he carried out in full in a memoir that appeared in volume 70 of the Mathematische Annalen. These developments can be simplified in much the same way as I showed here a short time ago for his proof of \textsc{Jordan}'s theorem, which is most closely connected with those investigations. I will cite my paper \emph{\Go{en-F74}{Über den von L. \textsc{Bieberbach} gefundenen Beweis eines Satzes von C. \textsc{Jordan}}} and its continuation \emph{\Go{en-F75}{Über unitäre Matrizen}} as J., and the two papers of Mr. \textsc{Bieberbach} as G. and H.

By a long chain of extremely penetrating arguments, which follow closely the considerations by which Mr. \textsc{Schoenflies} established the classification of crystals for \(n = 3\), Mr. \textsc{Bieberbach} arrives at the important result that for given \(n\) there is only a finite number of groups of motions with a finite fundamental region, and so (by G. XV) of indecomposable discrete groups of motions. Here two groups are not considered different if they are (simply) isomorphic (G. pp. 2 and 9). But since what matters in the theory of crystals is not the structure of the \emph{abstract} groups but their \emph{representation} by linear substitutions of \(n = 3\) variables, I consider two groups here to be equivalent only when they are \emph{similar}, and I prove Mr. \textsc{Bieberbach}'s theorem for this narrower definition of equality.

Now since the rotational parts of the motions of a group can, after all, be subjected to any transformation whatever, it is preferable to define a group of motions right from the start as a group of substitutions whose rotational parts leave some \emph{positive \textsc{Hermit}ian form} unchanged. It is precisely in the last, purely \NFolio{F76}{655}arithmetical section of the development, whose course Mr. \textsc{Bieberbach} (G. pp. 6--8) has indicated completely but not yet carried out, that this definition proves especially advantageous. Only for the part of the investigation in which estimates of the size of the coefficients of the individual substitutions play a role is it convenient to assume that this \textsc{Hermit}ian form is the principal form.

\Head{\SecMark{F76-s1}{§ 1}§ 1.}
If one composes two nonhomogeneous linear substitutions\FA{q-F76-1-1}
\[x_\varkappa = p_\varkappa + \sum\limits_{\lambda} a_{\varkappa\lambda} y_\lambda\tag{1.}\]
and
\[y_\lambda = q_\lambda + \sum\limits_{\mu} b_{\lambda\mu} z_\mu,\]
where each index runs from \(1\) to \(n\), one obtains a substitution
\[x_\varkappa = r_\varkappa + \sum\limits_{\mu} c_{\varkappa\mu} z_\mu,\]
whose coefficients can be found by composition of matrices in the following way. I denote the matrix formed from the \(n^2\) coefficients \(a_{\varkappa\lambda}\) by \(A\), the column (or one-column matrix) formed from the \(n\) quantities \(p_\varkappa\) by \(p\), and the matrix of degree \((n+1)\)
\[\begin{array}{cccc} a_{11} & \cdots & a_{1n} & p_1 \\ \dots & \dots & \dots & \dots \\ a_{n1} & \cdots & a_{nn} & p_n \\ 0 & \cdots & 0 & 1 \end{array} = \left(\begin{array}{cc} A & p \\ 0 & 1 \end{array}\right)\]
by \((A, p)\). Then (H. p. 327)\FA{q-F76-1-2}
\[(C, r) = (A, p)(B, q), \qquad C = AB, \qquad r = Aq + p, \tag{2.}\]
and in particular
\[(A, p)^{-1} = (A^{-1}, -A^{-1}p).\]

A group \(\mathfrak{H}\) formed from such substitutions \((A,\penalty300  p),\penalty300  (B,\penalty300  q),\penalty300  (C,\penalty300  r),\penalty300  \cdots\) I call a \emph{group of motions of dimension \(n\)} if there is a positive \textsc{Hermit}ian form \(H\) that is transformed into itself by the homogeneous substitutions \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\), \(\bar{A}'HA = H\). Each \emph{element} \((A, p)\) of the group \(\mathfrak{H}\) I call a motion, \(A\) its rotational part, \(p\) its translational part. If \(E\) is the principal matrix, I call \((E, t)\), or \(t\) for short, a translation. Since
\[(A, p)(E, t) = (E, At)(A, p), \qquad (E, s)(E, t) = (E, s + t),\tag{3.}\]
\NFolio{F76}{656}the translations of \(\mathfrak{H}\) form an invariant, commutative subgroup \(\mathfrak{T}\), and if \(t\) is a translation, so is \(At\). By \Go{en-q-F76-1-2}{(2.)} and
\[(A, p)(A, q)^{-1} = (E, p - q), \qquad (E, p)(A, q) = (A, p + q),\tag{4.}\]
the rotational parts of a group of motions \(\mathfrak{H}\) form a group \(\mathfrak{H}'\) that is homomorphic to \(\mathfrak{H}\) and isomorphic to \(\mathfrak{H} : \mathfrak{T}\). The motion \((A,\penalty300  p) = (E,\penalty300  p)(A,\penalty300  0)\) can be composed of the translation \(p\) and the rotation \(A\). But these need not individually belong to the group \(\mathfrak{H}\).

If \(U\) is any matrix of degree \(n\) with nonvanishing determinant, I call the group of motions\FA{q-F76-1-5}
\[(U, s)^{-1} \mathfrak{H} (U, s) = \mathfrak{G}\tag{5.}\]
\emph{equivalent} to the group \(\mathfrak{H}\). The substitutions of the associated group \(\mathfrak{G}'\) take the form \(\bar{U}'HU\) into itself. By the \emph{transformation} \((U, s)\), \(\mathfrak{H}\) goes over into \(\mathfrak{G}\) and the motion \((A, p)\) into
\[(U, s)^{-1}(A, p)(U, s) = \left(U^{-1}AU, U^{-1}(As - s + p)\right).\]
In particular\FA{q-F76-1-6}
\[U^{-1}(A, p)U = (U^{-1}AU, U^{-1}p), \qquad (E, -s)(A, p)(E, s) = \left(A, p - (E - A)s\right). \tag{6.}\]
On the left, as will always be done in such compositions, \(U\) is written for \((U, 0)\).

One can choose \(U\) so that \(\bar{U}'HU = E\). If this is the case, then \(A,\penalty300  B,\penalty300  C \cdots\) are \emph{unitary} substitutions. For the algebraic part of the investigation (but not for the arithmetical part) the assumption \(H = E\) proves especially convenient, and so it will always be made to begin with. But the theorems derived all hold independently of this assumption. If in equation \Go{en-q-F76-1-5}{(5.)} \(U\) is a unitary matrix, I call \(\mathfrak{G}\) and \(\mathfrak{H}\) \emph{congruent.}

I assume that the group \(\mathfrak{H}\) is infinite and discrete, so that it does not contain, for every given quantity \(\varepsilon\), a substitution \((A, p)\) different from \((E, 0)\) in which both \(\vartheta(E - A)\) and \(\vartheta(p) < \varepsilon\). Here \(\vartheta(p)\) denotes the sum of the norms of the \(n\) coefficients \(p_1,\penalty300  p_2,\penalty300  \cdots p_n\).

This rules out that the substitutions of \(\mathfrak{H}\) are homogeneous, that is, that the translational parts \(p,\penalty300  q,\penalty300  r \cdots\) in it all vanish. For since the coefficients of the unitary matrices \(A,\penalty300  B,\penalty300  C \cdots\) are all \(\leq 1\) in absolute value, infinitely many systems of \(n^2\) coefficients each must have a point of accumulation (H. p. 327). \NFolio{F76}{657}In its neighborhood there are, for every given \(\varepsilon\), two different matrices \(P\) and \(Q\) of \(\mathfrak{H}\) for which \(\vartheta(P - Q) < \varepsilon\). Now since (\emph{J}\Go{en-q-F76-1-6}{(6.)})\FA{q-F76-1-7}
\[\vartheta(P - Q) = \vartheta(E - PQ^{-1}),\tag{7.}\]
\(R = PQ^{-1}\) is different from \(E\) and \(\vartheta(E - R) < \varepsilon\).

\Head{\SecMark{F76-s2}{§ 2}§ 2.}
I. \emph{In a discrete group of motions, every matrix in which the difference of any two roots is \emph{less} than \(1\) in absolute value commutes with every other matrix of the same kind.}

The \(n + 1\) roots of the matrix \((A, p)\) are the number \(1\) and the \(n\) roots \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) of the unitary matrix \(A\), which lie on the unit circle. So the differences \(|a_\varkappa - a_\lambda|\) and \(|1 - a_\lambda|\) are all assumed to be \(\leq k < 1\). These conditions are all satisfied when \(2\vartheta(E - A) < 1\) (J. p. 245).

If \(U\) is a unitary matrix and \(P\) is a matrix with \(n\) rows and an arbitrary number of columns, then \(\vartheta(UP) = \vartheta(P)\) (J. \Go{en-q-F76-1-5}{(5.)}). If \(A\) is a unitary form, one can determine the unitary substitution \(U\) so that
\[UAU^{-1} = \sum a_\lambda x_\lambda y_\lambda\]
becomes the normal form. If \(t\) is a column, then \(Ut = s\) is also a column, whose coefficients we call \(s_1,\penalty300  s_2,\penalty300  \cdots s_n\). Then the tension is
\[\vartheta\left((E - A)t\right) = \vartheta\left(U(E - A)U^{-1}s\right) = \vartheta\left((E - UAU^{-1})s\right) = \sum |(1 - a_\lambda)s_\lambda|^2\]
and
\[\sum |s_\lambda|^2 = \vartheta(s) = \vartheta(t),\]
and so, if \(|1 - a_\lambda| \leq k\),
\[\vartheta\left((E - A)t\right) \leq k^2 \vartheta(t).\]

In general, if \(P\) and \(Q\) are two arbitrary matrices,
\[\vartheta(PQ) = \sum\limits_{\varkappa, \lambda} \left| \sum\limits_{\varrho} p_{\varkappa\varrho} q_{\varrho\lambda} \right|^2\]
and
\[\left| \sum\limits_{\varrho} p_{\varkappa\varrho} q_{\varrho\lambda} \right|^2 \leq \left( \sum\limits_{\varrho} |p_{\varkappa\varrho} q_{\varrho\lambda}| \right)^2 \leq \left( \sum\limits_{\varrho} |p_{\varkappa\varrho}|^2 \right) \left( \sum\limits_{\sigma} |q_{\sigma\lambda}|^2 \right)\]
and so
\[\vartheta(PQ) \leq \vartheta(P)\vartheta(Q). \tag{1.}\]

\NFolio{F76}{658}Let the commutator of \((A, p)\) and \((B, q)\) be \((C, r)\). Then \(C = ABA^{-1}B^{-1}\) and\FA{q-F76-2-2}
\[r = p - ABA^{-1}p + Aq - ABA^{-1}B^{-1}q. \tag{2.}\]

From the inequality (J. \Go{en-q-F76-1-7}{(7.)})
\[\sqrt{\vartheta(P-Q)} \leq \sqrt{\vartheta(P)} + \sqrt{\vartheta(Q)}\]
it therefore follows that
\[\sqrt{\vartheta(r)} \leq \sqrt{\vartheta\bigl((E-ABA^{-1})p\bigr)} + \sqrt{\vartheta\bigl(A(E-BA^{-1}B^{-1})q\bigr)}.\]
Now
\[\vartheta\bigl((E-ABA^{-1})p\bigr) \leq \vartheta(E-ABA^{-1})\vartheta(p) = \vartheta(E-B)\vartheta(p) = b\vartheta(p)\]
and
\[\vartheta\bigl(A(E-BA^{-1}B^{-1})q\bigr) = \vartheta\bigl((E-BA^{-1}B^{-1})q\bigr) \leq k^2\vartheta(q),\]
and consequently
\[\sqrt{\vartheta(r)} \leq k\sqrt{\vartheta(q)} + \sqrt{b\vartheta(p)}.\]

Now let \((D, s)\) be the commutator of \((A, p)\) and \((C, r)\), \(\cdots\) \((M, v)\) that of \((A, p)\) and \((L, u)\), \((N, w)\) that of \((A, p)\) and \((M, v)\). Then (J. p. 376), if \(|a_{\varkappa} - a_{\lambda}| \leq k\),
\[\vartheta(E-C) \leq bk^2, \qquad \vartheta(E-D) \leq bk^4, \cdots \qquad \vartheta(E-M) \leq bk^{2\nu-2}\]
and
\[\vartheta(E-N) \leq bk^{2\nu}.\]

Furthermore
\[\sqrt{\vartheta(s)} \leq k\sqrt{\vartheta(r)} + \sqrt{\vartheta(E-C)\vartheta(p)} \leq k^2\sqrt{\vartheta(q)} + 2k\sqrt{b\vartheta(p)}\]
and if
\[\sqrt{\vartheta(v)} \leq k^{\nu-1}\sqrt{\vartheta(q)} + (\nu-1)k^{\nu-2}\sqrt{b\vartheta(p)},\]
then also
\[\sqrt{\vartheta(w)} \leq k\sqrt{\vartheta(v)} + \sqrt{\vartheta(E-M)\vartheta(p)} \leq k^{\nu}\sqrt{\vartheta(q)} + \nu k^{\nu-1}\sqrt{b\vartheta(p)}.\]

So if \(k < 1\), the tensions \(\vartheta(E-N)\) and \(\vartheta(w)\) become infinitely small as \(\nu\) increases. Hence, if \(\mathfrak{H}\) is a discrete group, at some point we must have \(\vartheta(w) = 0\) and \(\vartheta(E-N) = 0\), and therefore \((N,\penalty300  w) = (E,\penalty300  0)\). Now if the roots of the matrix \((B, q)\) satisfy the same conditions as those of \((A, p)\), then by J. \Go{en-F75-s6}{§ 6} also \(M = E\), \(L = E\), \(\cdots\) \(C = E\), that is, \(AB = BA\). But then by \Go{en-q-F76-2-2}{(2.)}
\[r = (E-B)p - (E-A)q\tag{3.}\]
and
\[s = (A-E)r, \cdots \qquad w = (A-E)v = (A-E)^{\nu-1}r.\]
Since the forms \(A\) and \(B\) commute with each other, by J. \Go{en-F74-s1}{§ 1} they can be transformed simultaneously into their normal forms by a unitary substitution \(U\), and because
\[U(A, p)U^{-1} = (UAU^{-1}, Up),\]
\NFolio{F76}{659}\(\vartheta(p) = \vartheta(Up)\) remains unchanged in the process. Then \(w = 0\) represents the \(n\) equations
\[(1-a_{\lambda})^{\nu-1}\bigl((1-b_{\lambda})p_{\lambda} - (1-a_{\lambda})q_{\lambda}\bigr) = 0.\]
But now in this whole development one can interchange \(A\) and \(B\). For a sufficiently large \(\nu\) we therefore also have
\[(1-b_{\lambda})^{\nu-1}\bigl((1-b_{\lambda})p_{\lambda} - (1-a_{\lambda})q_{\lambda}\bigr) = 0,\]
and so
\[r_{\lambda} = (1-b_{\lambda})p_{\lambda} - (1-a_{\lambda})q_{\lambda} = 0\]
or symbolically
\[r = (Aq+p) - (Bp+q) = 0.\]
By \Go{en-q-F76-1-2}{(2.)} \Go{en-F76-s1}{§ 1}, therefore, \((A, p)\) commutes with \((B, q)\).

\Head{\SecMark{F76-s3}{§ 3}§ 3.}
Let the complex of all elements of the group \(\mathfrak{H}\) that satisfy the condition of Theorem I be
\[\mathfrak{S} = (A, p) + (B, q) + (C, r) + \cdots.\]
In particular, all translations \((E, t)\) that \(\mathfrak{H}\) may contain belong to it. Since
\[(L, u)(A, p)(L, u)^{-1} = (LAL^{-1}, v),\]
and \(LAL^{-1}\) has the same roots as \(A\), \(\mathfrak{S}\) is an invariant complex in \(\mathfrak{H}\). Any two of the motions of \(\mathfrak{S}\) commute with each other, and so do any two of the forms \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\). One can therefore transform the linearly independent ones among them, and consequently all of them, simultaneously into their normal forms by a unitary substitution. For any two motions of \(\mathfrak{S}\) we have \(Aq+p = Bp+q\), that is, \((1-b_{\lambda})p_{\lambda} = (1-a_{\lambda})q_{\lambda}\), and so
\[p_{\lambda} : q_{\lambda} : r_{\lambda} : \cdots = 1-a_{\lambda} : 1-b_{\lambda} : 1-c_{\lambda} : \cdots.\]

Now if for some index \(\lambda\) the differences on the right-hand side are not all \(0\), then
\[p_{\lambda} = (1-a_{\lambda})s_{\lambda}, \qquad q_{\lambda} = (1-b_{\lambda})s_{\lambda}, \qquad r_{\lambda} = (1-c_{\lambda})s_{\lambda}, \cdots.\]
In the substitution \((A, p)\) the \(\lambda\)th equation therefore reads
\[x_{\lambda} = a_{\lambda}y_{\lambda} + (1-a_{\lambda})s_{\lambda}, \qquad x_{\lambda} - s_{\lambda} = a_{\lambda}(y_{\lambda} - s_{\lambda}).\]

Consequently, by a translation \(s\) of the coordinate system one can make \(p_{\lambda},\penalty300  q_{\lambda},\penalty300  r_{\lambda},\penalty300  \cdots\) all vanish. Suppose this happens for the rows \(\lambda = 1,\penalty300  2,\penalty300  \cdots k\). Then every motion of \(\mathfrak{S}\) has the form (H. p. 326)\FA{q-F76-3-1}
\[(A, p) = \begin{pmatrix} A_1 & 0 & 0 \\ 0 & E_2 & p_2 \\ 0 & 0 & 1 \end{pmatrix}, \tag{1.}\]
\NFolio{F76}{660}where \(p_2\) now denotes a column of \(n-k\) coefficients. If \(\varkappa\) is one of the indices \(1,\penalty300  2,\penalty300  \cdots k\), the differences \(1-a_{\varkappa},\penalty300  1-b_{\varkappa},\penalty300  1-c_{\varkappa},\penalty300  \cdots\) are not all zero. So one can select from the motions of \(\mathfrak{S}\) a finite number such that in none of the \(k\) linear forms
\[(1-a_{\varkappa})\xi + (1-b_{\varkappa})\eta + (1-c_{\varkappa})\zeta + \cdots\]
in the variables \(\xi,\penalty300  \eta,\penalty300  \zeta,\penalty300  \ldots\) do all coefficients vanish. Hence the product of these \(k\) forms, that is, the determinant of the matrix of degree \(k\)
\[\xi(E_1-A_1) + \eta(E_1-B_1) + \zeta(E_1-C_1) + \cdots\tag{2.}\]
cannot vanish identically either.

If the group \(\mathfrak{H}\) is real, one can first use the complex normal form of the motions of \(\mathfrak{S}\) to select from them, as above, a finite number \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\). Then the matrix \(\xi A + \eta B + \zeta C + \cdots\) has the root \(\xi a_1 + \eta b_1 + \zeta c_1 + \cdots\), and so, if \(\xi,\penalty300  \eta,\penalty300  \zeta,\penalty300  \cdots\) are real variables and \(a_1,\penalty300  b_1,\penalty300  c_1 \cdots\) are not all real, it also has the complex conjugate root, say \(\xi a_2 + \eta b_2 + \zeta c_2 + \cdots\). We have
\[
.\]
Now let \(A_1,\penalty300  B_1,\penalty300  C_1,\penalty300  \cdots\) be the real orthogonal reduced forms that one obtains by this change of form. They then keep the property that the determinant of the matrix (2) does not vanish identically. Furthermore, one can determine the substitution \(U\) so that for every element of \(\mathfrak{S}\) simultaneously
\[U^{-1}AU = %
, \cdots.\]
But since the right-hand sides, just like \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\), are real orthogonal matrices, one can then also find a real orthogonal substitution \(U\) that satisfies these equations. The motion \((A, p)\) of \(\mathfrak{S}\) goes over, by the substitution \((U, 0)\), into
\[%
,\]
where \(p_1\) now means a column of \(k\) coefficients. From the complex normal form we conclude that there is a column \(s_1\) that simultaneously satisfies the conditions
\[(E_1-A_1)s_1 = p_1, \qquad (E_1-B_1)s_1 = q_1, \qquad (E_1-C_1)s_1 = r_1, \cdots.\]
Since the coefficients of these equations are real, they also have a real solution. By this translation \(s_1\), \((A_1, p_1)\), \((B_1, q_1)\), \(\cdots\) go over into \((A_1, 0)\), \((B_1, 0)\), \(\cdots\).

\NFolio{F76}{661}Let any motion of \(\mathfrak{H}\) be
\[(L, u) = %
\]
written so that the first \(k\) rows and columns are separated from the \(n-k\) that follow. For every matrix \((A, p)\) of the invariant complex \(\mathfrak{S}\) there is another one \((B, q)\) such that \((L,\penalty300  u)(A,\penalty300  p) = (B,\penalty300  q)(L,\penalty300  u)\), or
\[%
.\]
Hence
\[L_{21}(E_1-A_1) = 0, \quad (E_1-B_1)L_{12} = 0, \quad (E_1-B_1)u_1 + L_{12}p_2 = 0,\]
so also
\[L_{21}\bigl(\xi(E_1-A_1) + \eta(E_1-B_1) + \zeta(E_1-C_1) + \cdots\bigr) = 0\]
and therefore \(L_{21} = 0\). Likewise \(L_{12} = 0\), hence \((E_1-B_1)u_1 = 0\), and consequently \(u_1 = 0\). Every motion of \(\mathfrak{H}\) therefore has the form\FA{q-F76-3-3}
\[(L, u) = %
. \tag{3.}\]

Now \(k = n\) is impossible. For otherwise the translational part \(u\) would vanish in every motion \((L, u)\). If \(k < n\) but \(> 0\), a group of motions is called \emph{decomposable} if in a congruent group all motions have the form \Go{en-q-F76-3-3}{(3.)} (H. § 8). So if \(\mathfrak{H}\) is to be indecomposable, we must have \(k = 0\), and consequently in every motion \Go{en-q-F76-3-1}{(1.)} of the complex \(\mathfrak{S}\) the rotational part is \(A = E\), so that \((A,\penalty300  p) = (E,\penalty300  p)\) is a translation. Since conversely \(\mathfrak{S}\) contains all translations, \(\mathfrak{S} = \mathfrak{T}\).

II. \emph{Every motion of an infinite discrete indecomposable group of motions in which the difference of any two roots is less than \(1\) in absolute value is a translation.}

So if \((L, u)\) is a motion of such a group, and \(L\) is different from \(E\), then \(2\vartheta(E-L) \geq 1\).

\Head{\SecMark{F76-s4}{§ 4}§ 4.}
If \(P\) and \(Q\) are two different elements of \(\mathfrak{H}'\), then \(PQ^{-1} = L\) is different from \(E\), and so (J. \Go{en-q-F76-1-6}{(6.)})
\[\vartheta(P-Q) = \vartheta(E-L) \geq \frac{1}{2}.\]
\NFolio{F76}{662}But there is only a finite number of unitary matrices any two of which satisfy this inequality. This number lies below a definite bound that depends only on \(n\) (J. (14.)). Hence \(\mathfrak{H}'\) is a finite group. Now if \(\mathfrak{H}\) contained no translation, only one element \((L, u)\) of \(\mathfrak{H}\) would correspond to each element \(L\) of \(\mathfrak{H}'\), and consequently \(\mathfrak{H}\) too would be a finite group. Hence every indecomposable, infinite, discrete group of motions must contain translations.

The number of linearly independent translations of \(\mathfrak{H}\) can be at most \(n\). If it is equal to \(n-k>0\), the matrices of \(\mathfrak{T}\) can be transformed simultaneously by a unitary substitution into
\[(E, p) = \begin{pmatrix} E_1 & 0 & 0 \\ 0 & E_2 & p_2 \\ 0 & 0 & 1\end{pmatrix} \tag{1.}\]
where the column \(p_2\) has only \(n-k\) coefficients. For one can determine a \emph{unitary} matrix \(U\) so that each of its first \(k\) rows \(u_{\varkappa 1},\penalty300  u_{\varkappa 2},\penalty300  \cdots u_{\varkappa n}\) satisfies the equations
\[\sum\limits_{\lambda} p_\lambda u_{\varkappa\lambda} = 0, \qquad \sum\limits_{\lambda} q_\lambda u_{\varkappa\lambda} = 0, \qquad \sum\limits_{\lambda} r_\lambda u_{\varkappa\lambda} = 0, \cdots,\]
of which \(n-k\) are independent. (Cf., e.g., \textsc{Erhard Schmidt}, \emph{Dissertation} \Go{en-F76-s3}{§ 3}.) Then
\[U(E, p)U^{-1} = (E, Up)\]
and in \(Up\) the first \(k\) coefficients vanish.

Since \(\mathfrak{T}\) is an invariant subgroup of \(\mathfrak{H}\), we have
\[(L, u)(E, p) = (E, q)(L, u), \qquad Lp = q, \qquad L_{12}p_2 = 0,\]
and so \(L_{12} = 0\), for one can put \(n-k\) linearly independent columns for \(p_2\). Since \(L\) is unitary, \(L_{12} = 0\) implies that \(L_{21} = 0\) as well. Hence
\[(L, u) = \begin{pmatrix} L_1 & 0 & u_1 \\ 0 & L_2 & u_2 \\ 0 & 0 & 1 \end{pmatrix}.\]
To each of the \(h\) different elements \(L,\penalty300  M,\penalty300  N,\penalty300  \cdots\) of \(\mathfrak{H}'\) assign arbitrarily an element\FA{q-F76-4-2}
\[(L, u), \qquad (M, v), \qquad (N, w), \cdots\tag{2.}\]
of \(\mathfrak{H}\). Then one obtains all elements of \(\mathfrak{H}\) by putting in the matrix
\[(E, p)(L, u) = \begin{pmatrix} L_1 & 0 & u_1 \\ 0 & L_2 & u_2 + p_2 \\ 0 & 0 & 1\end{pmatrix}\]
\NFolio{F76}{663}for \((L, u)\) those \(h\) selected motions one after the other, and for \((E, p)\) all translations. In the substitution \Go{en-q-F76-1-1}{(1.)} \Go{en-F76-s1}{§ 1} that corresponds to this matrix, the \(k\) variables \(x_1, \cdots x_k\) depend only on \(y_1, \cdots y_k\). The matrices
\[\begin{pmatrix} L_1 & u_1 \\ 0 & 1\end{pmatrix}\]
formed from the coefficients of this part of the substitutions form a finite group. By moving the origin of coordinates (to the center of gravity of the \(h\) points \(u_1,\penalty300  v_1,\penalty300  w_1,\penalty300  \cdots\)) one can therefore, as I will show in \Go{en-F76-s5}{§ 5}, bring it about that \(u_1 = 0\) in each of these \(h\) motions. If then \(k>0\), \(\mathfrak{H}\) is decomposable.

III. \emph{In an infinite discrete indecomposable group of motions of dimension \(n\) there are \(n\) linearly independent translations. The rotational parts of the motions form a finite group whose order does not exceed a definite bound depending only on \(n\).}

\Head{\SecMark{F76-s5}{§ 5}§ 5.}
I denote the sum of the translational parts of the \(h\) selected motions \Go{en-q-F76-4-2}{(2.)} \Go{en-F76-s4}{§ 4} by
\[hs = u + v + w + \cdots.\]
As long as that selection has not yet been made, \(s\) is determined only up to one \(h\)th of an arbitrary translation. If one moves the origin of coordinates to \(s\), then \((L, u)\) goes over into
\[(E, -s)(L, u)(E, s) = (L, Ls - s + u).\]
Now if \(LM = N\), then
\[(L, u)(M, v) = (N, w + z),\]
where \(z\) is a translation of \(\mathfrak{H}\). If one keeps \((L, u)\) fixed here but lets \((M, v)\) run through the \(h\) motions \Go{en-q-F76-4-2}{(2.)} \Go{en-F76-s4}{§ 4}, then \((N, w)\) also runs through these \(h\) motions. Adding the \(h\) equations
\[Lv + u = w + z\]
gives
\[hLs + hu = hs + t, \qquad h(Ls - s + u) = t,\]
where \(t\), as a sum of translations in \(\mathfrak{H}\), is also one itself.

IV. \emph{In an infinite discrete indecomposable group of motions let \(L,\penalty300  M,\penalty300  N,\penalty300  \cdots\) be the \(h\) different rotational parts of the motions, and \((L,\penalty300  u),\penalty300  (M,\penalty300  v),\penalty300  (N,\penalty300  w),\penalty300  \cdots\) \(h\) arbitrarily selected motions whose rotational parts are different. Move the origin of coordinates to} \NFolio{F76}{664}\emph{the center of gravity of the points \(u,\penalty300  v,\penalty300  w,\penalty300  \cdots\). If then \((A, p)\) is any motion of the group, \((E, hp)\) is a translation of the group.}

The same argument can be used in the case where \(\mathfrak{H}\) is a finite group. If one then moves the origin of coordinates to the center of gravity of \(u,\penalty300  v,\penalty300  w,\penalty300  \cdots\), the translational parts vanish in all motions of the group, and one obtains a representation of the group by homogeneous substitutions \((L,\penalty300  0),\penalty300  (M,\penalty300  0),\penalty300  (N,\penalty300  0),\penalty300  \cdots\) that is congruent to the representation \Go{en-q-F76-4-2}{(2.)} \Go{en-F76-s4}{§ 4}. With this method of reduction Mr. J. \textsc{Schur}, in § 3 of his paper \emph{Neue Begründung der Theorie der Gruppencharaktere \textup{[A New Foundation for the Theory of Group Characters]}, Sitzungsber. 1905}, replaced \textsc{Maschke}'s method (H. p. 327) for finite groups.

The further developments of Mr. \textsc{Bieberbach} are of a purely arithmetical nature, concern only real groups and rest on theorems of \textsc{Minkowski}. His main result can be stated in a somewhat sharper version (with \emph{isomorphism} replaced by \emph{equivalence}) as follows:

V. \emph{The infinite discrete, indecomposable, real groups of motions of dimension \(n\) fall into a finite number of classes of equivalent groups.}

One can give a finite number of groups of motions \(\mathfrak{H}\) (not in orthogonal form) among which at least one from each class is found.

The substitutions of every finite group \(\mathfrak{H}\) of matrices of degree \(n\) whose coefficients are integers transform a positive quadratic form into itself. Two such groups \(\mathfrak{G}\) and \(\mathfrak{H}\) I call (G. p. 8) unimodularly equivalent, and I count them in the same class, if \(\mathfrak{G}\) can be transformed into \(\mathfrak{H}\) by an integral substitution of determinant \(\pm 1\). It then follows from a theorem of \textsc{Minkowski} that these groups fall into a finite number of classes. Let \(\mathfrak{H}' = A + B + C + \cdots\) be the representative of one of these classes, \(h\) the order of \(\mathfrak{H}'\). The groups of motions \(\mathfrak{H}\) to be defined all have the same group of translations \(\mathfrak{T}\). It consists of all translations \(t\) whose coefficients are integers. The group \(\mathfrak{H}\) consists of the substitutions
\[\left(A, \frac{1}{h}t_A\right), \qquad \left(B, \frac{1}{h}t_B\right), \qquad \left(C, \frac{1}{h}t_C\right), \cdots, \tag{1.}\]
in which one has to put for \(t_A,\penalty300  t_B,\penalty300  t_C,\penalty300  \cdots\) all columns of integers that are congruent to a certain column \(\pmod{h}\). The columns \(t_A,\penalty300  t_B,\penalty300  t_C\) form \(\pmod{h}\) \emph{one} solution of the congruences that one obtains from
\[At_B + t_A \equiv t_{AB} \pmod{h}\tag{2.}\]
by putting any two elements of \(\mathfrak{H}'\) for \(A\) and \(B\). To the group \(\mathfrak{H}'\) there correspond as many groups \(\mathfrak{H}\) as these congruences \NFolio{F76}{665}admit systems of incongruent solutions. If \(s\) is an arbitrary column of integers, the columns \(t_A = (E - A)s\) satisfy those congruences. Two solutions whose difference has this form lead to congruent groups. From one solution \(t_A,\penalty300  t_B,\penalty300  t_C,\penalty300  \cdots\) one can derive a new one \(Pt_A,\penalty300  Pt_B,\penalty300  Pt_C,\penalty300  \cdots\) if \(P\) is an integral matrix, such as \(pE\), that commutes with every element of the group \(\mathfrak{H}'\).

Every root \(r\) of the characteristic equation \(f(s) = 0\) of the substitution \(A\) is a root of unity. If it belongs to the exponent \(k\), then\FA{q-F76-5-3}
\[\varphi(k) \leq n. \tag{3.}\]
Since the coefficients of \(f(s)\) are integers, the \(\varphi(k)\) roots of unity conjugate to \(r\) also satisfy that equation. From this it follows easily that \(2\vartheta(E - A) \geq 1\), and in this way one can confirm that Theorem I holds for the substitutions of \(\mathfrak{H}\).

\UnitStart{F77}{1}{1911f. The 32 Crystal Classes}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1911, pp.~681–691}
\NFolio{F77}{681}\ChapTitle{Group-Theoretic Derivation of the 32 Crystal Classes}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
In a paper that appeared here recently I simplified the theory of indecomposable, infinite, discrete groups of motions developed by Mr. L. \textsc{Bieberbach}. The real groups of dimension 3 are most closely related to the symmetry properties of crystals. Two crystals are counted in the same \emph{class} if the two finite groups \(\mathfrak{H}'\) and \(\mathfrak{H}'_0\) assigned to their groups \(\mathfrak{H}\) and \(\mathfrak{H}_0\) are equivalent, \(\mathfrak{H}'_0 = U^{-1}\mathfrak{H}'U\). These finite groups are characterized by being equivalent to groups whose coefficients are integers. The problem, then, is to find all inequivalent finite ternary groups with integer coefficients.

The substitutions of such a group, which I will now denote by \(\mathfrak{H}\), leave a positive quadratic form with integer coefficients unchanged. The groups can therefore be derived from the theory of the reduction of positive ternary forms. Here, however, I will take a different path and develop them from the theory of \emph{group characters} alone. If one transforms that quadratic form into a sum of squares, one obtains a group of orthogonal substitutions equivalent to \(\mathfrak{H}\). It is in this form, which lends itself more easily to geometric interpretation, that these groups are usually considered. But a finite orthogonal group defines a crystal class only when it is equivalent to an integral group. Fortunately, 25 of the 32 groups \(\mathfrak{H}\) can be represented as integral orthogonal groups; only the 7 groups of the hexagonal system do not admit such a representation.

The expression \emph{group} is mostly used here in the sense of \emph{representation} of an abstract group. Two finite groups of matrices \(\mathfrak{H} = A + B + C + \cdots\) and \(\mathfrak{H}_0 = A_0 + B_0 + C_0 + \cdots\) are called \emph{equivalent} if there is a substitution \(U\) such that \(U^{-1}AU\), \NFolio{F77}{682}\(U^{-1}BU\), \(U^{-1}CU\), \(\cdots\) agree, \emph{apart from the order}, with \(A_0,\penalty300  B_0,\penalty300  C_0,\penalty300  \cdots\). Then, if \(\mathfrak{H}\) and \(\mathfrak{H}_0\) are integral, there is also always an integral substitution \(U\) that takes \(\mathfrak{H}\) into \(\mathfrak{H}_0\). For the coefficients of \(U\) are to be calculated from linear equations (e.g. \(AU = UC_0\)).

The definition of a crystal class just set up is not given everywhere with sufficient precision. The definition of the equivalence of two representations of the same abstract group \(\mathfrak{G}\) is somewhat sharper, and requires that \(U^{-1}AU = A_0\), \(U^{-1}BU = B_0 \cdots\). For this it is necessary and sufficient that \(\mathfrak{H} = A + B + C + \cdots\) and \(\mathfrak{H}_0 = A_0 + B_0 + C_0 + \cdots\), with the substitutions in this order, are \emph{isomorphic} to each other and \emph{homomorphic} to \(\mathfrak{G}\), and that corresponding substitutions have the same \emph{trace} \(\chi(A) = \chi(A_0)\), \(\chi(B) = \chi(B_0)\), \(\cdots\). This theorem allows us to recognize exactly which of the groups found are equivalent and which are really different.

\Head{\SecMark{F77-s1}{§ 1}§ 1.}
I will briefly put together here the theorems that I need from the theory of \emph{group characters}. If \(\chi(R)\) is the character of an irreducible or transitive group \(\mathfrak{H}\) of order \(h\), then\FA{q-F77-1-1}
\[\sum\limits_{R} \chi(R^{-1})\, \chi(R) = h. \tag{1.}\]
If \(\psi(R)\) is a character different from \(\chi(R)\), then\FA{q-F77-1-2}
\[\sum \psi(R^{-1})\, \chi(R) = 0, \tag{2.}\]
in particular, if \(\psi\) is the principal character,\FA{q-F77-1-3}
\[\sum \chi(R) = 0 \text{ or } h, \tag{3.}\]
the latter when \(\chi(R)\) is also the principal character. If \(f,\penalty300  f',\penalty300  f'',\penalty300  \cdots\) are the degrees of all the different transitive representations of \(\mathfrak{H}\), then\FA{q-F77-1-4}
\[f^2 + f'^2 + f''^2 + \cdots = h. \tag{4.}\]
Furthermore\FA{q-F77-1-5}
\[\sum \chi(R^2) = ch. \tag{5.}\]
Here \(c = 1\) if the representation is real (equivalent to a real one); otherwise \(c = -1\) or \(0\), according as it is equivalent to the complex conjugate representation or not. (\emph{\Go{en-F61}{Über die reellen Darstellungen der endlichen Gruppen}}, Sitzungsber. 1906.) A real representation that is indecomposable only in the reals decomposes into two complex conjugate representations, which may or may not be equivalent to each other.

\NFolio{F77}{683}The product of two characters is a linear combination of the characters whose coefficients are (positive or negative) integers. So if \(f(x)\) is a polynomial in the variable \(x\) whose coefficients are integers, then \(f(\chi(R))\) is also such a combination, and therefore by \Go{en-q-F77-1-3}{(3.)}
\[\sum f(\chi(R)) \equiv 0 \pmod{h}. \tag{6.}\]
In the following investigation the \(h\) values of \(\chi(R)\) are rational integers. If only \(m\) different ones occur among them, \(v_1,\penalty300  v_2,\penalty300  \cdots v_m\), the value \(v_\lambda\) occurring \(g_\lambda\) times, then accordingly (cf. J. \textsc{Schur}, \emph{Über eine Klasse von endlichen Gruppen linearer Substitutionen} \textup{[On a Class of Finite Groups of Linear Substitutions]}, Sitzungsber. 1905)
\[\sum\limits_{\lambda} g_\lambda f(v_\lambda) \equiv 0 \pmod{h}, \tag{7.}\]
and so for \(f(x) = (x - v_2)\,(x - v_3) \cdots (x - v_m)\)\FA{q-F77-1-8}
\[g_1(v_1 - v_2)\,(v_1 - v_3) \cdots (v_1 - v_m) \equiv 0 \pmod{h}. \tag{8.}\]
But this relation also holds when \(v_1, \cdots v_m\) are not rational numbers. One can even understand by \(\chi(R)\) a linear combination
\[v = u'\chi'(R) + u''\chi''(R) + u'''\chi'''(R) + \cdots\]
of the independent variables \(u',\penalty300  u'',\penalty300  u''',\penalty300  \cdots\) whose coefficients are several different characters, and by \(v_1,\penalty300  v_2,\penalty300  \cdots v_m\) the different ones among these linear functions.

\Head{\SecMark{F77-s2}{§ 2}§ 2.}
Among the 32 groups to be derived I distinguish 4 \emph{types}. The groups of the last type, the \emph{regular} one, are irreducible; those of the first, the \emph{elementary} one, decompose into 3 real components, and their substitutions all have order 2. Those of the second and third types decompose into 2 components of degrees 1 and 2. In the third type, the \emph{metacyclic} one, the binary component is irreducible altogether; in the second, the \emph{cyclic} one, it is indecomposable only in the reals. The first and the second type contain the commutative groups.

Besides this, I gain a special clarity by dividing the groups not into 2 \emph{kinds}, as is usual, but into 3. The substitutions of the groups considered have determinant \(+1\) or \(-1\). Accordingly they are called \emph{proper} substitutions (rotations) or \emph{improper} ones. There is only one substitution whose 3 characteristic roots are all equal to \(-1\), the \emph{inversion} \(J = -E\). The 11 groups \(\mathfrak{A}\) of the first kind contain only rotations, the 11 groups \(\mathfrak{C}\) of the third kind contain the inversion, the 10 groups \(\mathfrak{B}\) of the second kind do not contain the inversion and do not contain only rotations.

\NFolio{F77}{684}A substitution \(R\) of one of these ternary groups can only have order
\[k = 1, 2, 3, 4, 6\]
because by formula \Go{en-q-F76-5-3}{(3.)} \Go{en-F76-s5}{§ 5} of my paper \emph{\Go{en-F76}{Über die unzerlegbaren diskreten Bewegungsgruppen}} we must have \(\varphi(k) \leq 3\). The 3 roots of such a matrix \(R\) are completely determined by the \emph{trace} \(\chi(R)\) and the determinant \(\varepsilon\); they satisfy the equation
\[s^3 - \chi(R)s^2 + \chi(R)\varepsilon s - \varepsilon = 0.\]

If the matrix \(R\) belongs to a group \(\mathfrak{A}\) of the first kind, so that its determinant is equal to \(+1\), then only the following 5 combinations are admissible for its 3 characteristic roots, where \(\varrho\) denotes a primitive cube root of unity:
\[\begin{array}{ccccc} 1 & 1 & 1 & 1 & 1 \\ 1 & -1 & i & \varrho & -\varrho \\ 1 & -1 & -i & \varrho^2 & -\varrho^2 \end{array}.\]
The sum of the 3 roots, or the character \(\chi(R)\), is correspondingly
\[\begin{array}{cccccc} \chi: & 3 & -1 & 1 & 0 & 2 \end{array}.\]

By \Go{en-q-F77-1-8}{(8.)} \Go{en-F77-s1}{§ 1}, therefore, because \(g_3 = 1\), the order \(h\) of \(\mathfrak{A}\) divides \((3 + 1)\,(3 - 1)\,(3 - 0)\,(3 - 2) = 24\). Of the \(h\) values \(\chi(R)\) let \(g_\lambda\) be equal to \(\lambda\,(= 0,\penalty300  \pm 1,\penalty300  2,\penalty300  3)\).

If the group \(\mathfrak{A}\) decomposes into 3 real components, its substitutions have the form\FA{q-F77-2-1}
\[x = \pm x', \quad y = \pm y', \quad z = \pm z', \tag{1.}\]
because \(+1\) and \(-1\) are the only real roots of unity. The 4 proper ones among these 8 substitutions form the four-group \(\mathfrak{A}_{2 \cdot 2}\), which contains the groups \(\mathfrak{A}_1\) and \(\mathfrak{A}_2\) of orders 1 and 2.

If on the other hand \(\mathfrak{A}\) is irreducible, then by \Go{en-q-F77-1-1}{(1.)} \Go{en-F77-s1}{§ 1}, because the character \(\chi(R) = \chi(R^{-1})\) is real,
\[\sum g_\lambda \lambda^2 = h, \quad \sum g_\lambda = h, \quad \sum g_\lambda(\lambda^2 - 1) = 0,\]
and so
\[g_0 = 8 + 3g_2, \tag{2.}\]
where \(g_0\) and \(g_2\) denote the numbers of substitutions of orders 3 and 6. Therefore \(h \geq g_3 + g_0 \geq 9\) (which also follows from \Go{en-q-F77-1-4}{(4.)} \Go{en-F77-s1}{§ 1}), and hence \(h = 12\) or \(24\).

If \(h = 12\), then \(g_2 = 0\). Otherwise we would have \(h \geq g_3 + g_0 + g_2 \geq 9 + 4g_2 \geq 13\). Hence \(g_0 = 8\), and \(\mathfrak{A}\) contains 4 subgroups \(\mathfrak{G}\) of order 3. Consequently the group \(\mathfrak{A}\) is isomorphic to a group of permutations \NFolio{F77}{685}of \((\mathfrak{A}:\mathfrak{G}) = 12:3 = 4\) symbols, the tetrahedral group. And indeed this group can always be represented, and in only one way, as an irreducible ternary group \(\mathfrak{A}_{12}\) (\emph{\Go{en-F91}{Über Gruppencharaktere}}, \Go{en-F91-s8}{§ 8}; Sitzungsber. 1896).

If \(h = 24\), then by \Go{en-q-F77-1-8}{(8.)} \Go{en-F77-s1}{§ 1}
\[g_2(2-3)(2+1)(2-1)(2-0) \equiv 0 \pmod{24}.\]
So if \(g_2 > 0\), then \(g_2 \geq 4\) and \(h \geq g_3 + g_0 + g_2 \geq 9 + 4g_2 \geq 25\). Hence \(g_2 = 0\), and \(\mathfrak{A}\) contains 4 subgroups \(\mathfrak{G}\) of order 3. The substitutions of \(\mathfrak{A}\) that commute with \(\mathfrak{G}\) form a group \(\mathfrak{G}'\) of order \(24:4 = 6\). Consequently \(\mathfrak{A}\) is isomorphic to a group of permutations of \((\mathfrak{A}:\mathfrak{G}') = 4\) symbols, the octahedral group, provided that \(\mathfrak{G}'\) contains no invariant subgroup of \(\mathfrak{A}\) (\emph{\Go{en-F45}{Über endliche Gruppen}}, \Go{en-F45-s4}{§ 4}; Sitzungsber. 1895). Now \(\mathfrak{G} = E + L + L^2\) is indeed invariant in \(\mathfrak{G}'\), but not in \(\mathfrak{A}\); a subgroup \(\mathfrak{F} = E + M\) of order 2, however, is not even invariant in \(\mathfrak{G}'\), for otherwise \(L\) would commute with \(M\), and \(LM\) would have order 6, whereas \(g_2 = 0\). And indeed the octahedral group has two irreducible ternary representations and no more, \(\mathfrak{A}_{24}\) and \(\mathfrak{B}_{24}\) (\emph{\Go{en-F91}{Über Gruppencharaktere}}, \Go{en-F91-s8}{§ 8}). The latter arises when one splits off from the group of all permutations of 4 symbols the representation corresponding to the principal character, and it therefore contains 12 proper substitutions \((\mathfrak{A}_{12})\) and 12 improper ones. If one multiplies these 12 by \(-E\), one obtains the representation \(\mathfrak{A}_{24}\) \emph{associated} with \(\mathfrak{B}_{24}\) (cf. \Go{en-F77-s4}{§ 4}).

\Head{\SecMark{F77-s3}{§ 3}§ 3.}
If the group \(\mathfrak{A}\) has two real components, each of its substitutions \(R\) has the form
\[x = \alpha x' + \beta y', \qquad y = \gamma x' + \delta y', \qquad z = \varepsilon z'.\]

Here \(\varepsilon = \pm 1\), and therefore \(\alpha\delta - \beta\gamma = \varepsilon\). Consequently \(R\) is completely determined by its binary part; in this section, therefore, this part alone will be denoted by \(R\), and the binary group formed by these substitutions \(R\) by \(\mathfrak{A}\). For the roots of \(R\) only the following 6 combinations
\[\begin{array}{rrrrrr} 1 & -1 & i & \varrho & -\varrho & 1 \\ 1 & -1 & -i & \varrho^2 & -\varrho^2 & -1\end{array}\]
are admissible, to which correspond the values of the character
\[\begin{array}{lrrrrrr} \chi: & 2 & -2 & 0 & -1 & 1 & 0.\end{array}\]
We have \(g_2 = 1\), and \(g_{-2} = 1\) or \(0\), according as the substitution \(F = -E\) occurs in \(\mathfrak{A}\) or not.

\NFolio{F77}{686}If the group \(\mathfrak{A}\) is indecomposable only in the reals, its two components are complex conjugates (and not equivalent); consequently no substitution of \(\mathfrak{A}\) can have the roots \(1\), \(-1\).

If \(g_{-2} = 0\), then also \(g_0 = 0\) and \(g_1 = 0\). For if \(R\) has the roots \(i\), \(-i\), then \(R^2\) has the roots \(-1\), \(-1\). By \Go{en-q-F77-1-8}{(8.)} \Go{en-F77-s1}{§ 1}, therefore, \(h\) is a divisor of 3, and one obtains the cyclic group \(\mathfrak{A}_3\).

If \(g_{-2} = 1\), I conclude from \Go{en-q-F77-1-1}{(1.)} and \Go{en-q-F77-1-2}{(2.)} \Go{en-F77-s1}{§ 1}
\[\sum g_\lambda \lambda^2 = 2h, \qquad \sum g_\lambda(\lambda^2 - 1) = h, \qquad g_0 = 6 - h,\]
and hence \(h = 4\) or \(6\). If \(h = 4\), then \(g_0 = 2\); if \(h = 6\), then \(g_0 = 0\), \(g_1 + g_{-1} = 4\). But since \(-E\) occurs in \(\mathfrak{A}\), \(g_1 = g_{-1} = 2\), because to each substitution \(R\) of order 3 or 6 there corresponds a substitution \(-R\) of order 6 or 3. In this way one obtains the two cyclic groups \(\mathfrak{A}_4\) and \(\mathfrak{A}_6\).

But if \(\mathfrak{A}\) is irreducible in the domain of all quantities, then
\[\sum g_\lambda \lambda^2 = h, \qquad \sum g_\lambda(\lambda^2 - 1) = 0, \qquad g_0 = 3(g_2 + g_{-2}).\]

If \(g_{-2} = 0\), then \(g_0 = 3\), \(h \geq 4\), and by \Go{en-q-F77-1-8}{(8.)} \Go{en-F77-s1}{§ 1} \(h\) is a divisor of 6, hence \(h = 6\). Consequently \(\mathfrak{A}\) contains no substitution \(R\) of order 4 (with the roots \(i\), \(-i\)), but it does contain \(g_0 = 3\) substitutions \(M\) of order 2 (with the roots \(1\), \(-1\)), and so no element of order 6, but two elements \(L\) and \(L^{-1}\) of order 3. Hence \(M^{-1}LM = L^{-1}\), and we obtain a dihedral group or \emph{metacyclic} group. This has one binary representation \(\mathfrak{A}_{3\ldotp 2}\), and by \Go{en-q-F77-1-4}{(4.)} \Go{en-F77-s1}{§ 1} only one.

But if \(g_{-2} = 1\), then \(g_0 = 6\). In this case we must call on formula \Go{en-q-F77-1-5}{(5.)} \Go{en-F77-s1}{§ 1}
\[\sum \chi(R^2) = h\]
for help. Of those \(g_0 = 6\) substitutions let \(g'\) have the roots \(i\), \(-i\), and \(g''\) the roots \(1\), \(-1\). Then we find
\[g' - g'' = 6 - h, \qquad 2g' = 12 - h, \qquad 2g'' = h.\]

Hence \(h \leq 12\), \(h \geq g_2 + g_{-2} + g_0 \geq 8\). As a divisor of 24, therefore, \(h = 8\) or \(12\).

If \(h = 8\), then \(\mathfrak{A}\) contains exactly \(g' = 2\) substitutions \(L\) and \(L^{-1}\) of order 4, and so an invariant subgroup \(\mathfrak{L}\) of order 4, and besides \(E\) and \(L^2 = F\) only \(g'' = 4\) more substitutions \(M\) of order 2. Accordingly \(\mathfrak{A} = \mathfrak{L} + \mathfrak{L} M\), \((LM)^2 = E\), \(M^{-1}LM = L^{-1}\). From \Go{en-q-F77-1-4}{(4.)} \Go{en-F77-s1}{§ 1} it follows easily that this (noncommutative) dihedral group has one and only one binary representation \(\mathfrak{A}_{4\ldotp 2}\).

If \(h = 12\), then \(g' = 0\), \(g'' = 6\), \(g_1 + g_{-1} = 4\), and therefore \(g_1 = g_{-1} = 2\). The group contains exactly \(g_1 = 2\) substitutions \(L\) and \(L^{-1}\) \NFolio{F77}{687}of order 6, and besides \(F\) another \(g'' = 6\) substitutions \(M\) of order 2, and \(M^{-1}LM = L^{-1}\). Its commutator group \(E + L^2 + L^4\) has order 3. Hence the group has \(12:3 = 4\) representations of degree \(f = 1\). If \(\mathfrak{F} = E + F\), the group \(\mathfrak{A}:\mathfrak{F}\) is isomorphic to \(\mathfrak{A}_{3\ldotp 2}\) and therefore has a binary representation whose character \(\psi(R)\) has the value \(\psi(F) = +2\) for \(R = F\). Besides these representations, which are homomorphic to \(\mathfrak{A}\), it therefore has by \Go{en-q-F77-1-4}{(4.)} \Go{en-F77-s1}{§ 1} one and only one binary representation \(\mathfrak{A}_{6\ldotp 2}\) isomorphic to \(\mathfrak{A}\), in which \(\chi(F) = -2\).

Of the 6 binary groups derived, \(\mathfrak{A}_3\), \(\mathfrak{A}_4\) and \(\mathfrak{A}_6\) contain only proper binary substitutions, \(\mathfrak{A}_{3\ldotp 2}\), \(\mathfrak{A}_{4\ldotp 2}\) and \(\mathfrak{A}_{6\ldotp 2}\) also improper ones. With the help of the substitutions\FA{q-F77-3-1}
\[L_4 = \left(\begin{array}{rr} 0 & -1 \\ 1 & 0 \end{array}\right), \quad L_3 = \left(\begin{array}{rr} -1 & -1 \\ 1 & 0 \end{array}\right), \quad L_6 = \left(\begin{array}{rr} 0 & -1 \\ 1 & 1 \end{array}\right), \quad M = \left(\begin{array}{rr} 0 & 1 \\ 1 & 0 \end{array}\right),\tag{1.}\]
these groups can be represented with integer coefficients.

There are two irreducible binary groups \(\mathfrak{Q}\) and \(\mathfrak{Q}'\) of orders 8 and 12 that are completely determined by the conditions that they contain only one element of order 2 and yet are not commutative. \(\mathfrak{Q}\) is the well-known quaternion group. For the roots of their substitutions, too, only the above combinations are admissible, and their characters are real, but the groups cannot be represented in real form; instead they are equivalent to the complex conjugate group. Hence \(\sum \chi(R^2) = -h\) and \(g'' = 0\). To exclude these two groups, I had to make use of formula \Go{en-q-F77-1-5}{(5.)} \Go{en-F77-s1}{§ 1} above.

\Head{\SecMark{F77-s4}{§ 4}§ 4.}
In the development above I could, without changing the arguments, have found the groups \(\mathfrak{B}\) of the second kind right along with the groups \(\mathfrak{A}\) of the first kind. But one gets a clearer insight into the structure and the relations of these groups by reducing them to those of the first kind.

The proper substitutions of a group \(\mathfrak{B}\) form a group \(\mathfrak{A}'\) of the first kind whose order \(h\) is half the order \(2h\) of \(\mathfrak{B}\). Let the \(h\) matrices of the improper substitutions of \(\mathfrak{B}\), among which \(-E\) does not occur, be \(-P,\penalty300  -Q,\penalty300  -R,\penalty300  \cdots\). Of the proper substitutions \(P,\penalty300  Q,\penalty300  R,\penalty300  \cdots\), whose complex I denote by \(\mathfrak{L}'\), none is contained in \(\mathfrak{A}'\), for otherwise \(\mathfrak{B}\) would contain the substitutions \(P\) and \(-P\), and so also the inversion \(-E\). Together with the substitutions of \(\mathfrak{A}'\) they form a group \(\mathfrak{A}' + \mathfrak{L}' = \mathfrak{A}\) of the first kind of order \(2h\). Analogously I denote the complex \(-P,\penalty300  -Q,\penalty300  -R,\penalty300  \cdots\) by \(-\mathfrak{L}'\) and set \(\mathfrak{B} = \mathfrak{A}' + (-\mathfrak{L}')\) or, more briefly, \(\mathfrak{B} = \mathfrak{A}' - \mathfrak{L}'\). With \NFolio{F77}{688}the exception of \(\mathfrak{B}_4\), every group of the second kind contains a \emph{reflection} \(S\), so that one can set \(\mathfrak{L}' = -\mathfrak{A}'S = -S\mathfrak{A}'\).

Conversely, let \(\mathfrak{A}\) be a group of the first kind of even order \(2h\) that has invariant subgroups of index 2. If \(\mathfrak{A}'\) is any one of these, and \(\mathfrak{L}'\) the complex of the \(h\) other substitutions, then \(\mathfrak{A}' - \mathfrak{L}' = \mathfrak{B}\) is a group of the second kind. Two groups \(\mathfrak{A} = \mathfrak{A}' + \mathfrak{L}'\) and \(\mathfrak{B} = \mathfrak{A}' - \mathfrak{L}'\) are called \emph{associated}. \(\mathfrak{A}'\) is the greatest common divisor of \(\mathfrak{A}\) and \(\mathfrak{B}\).

The general principle of group theory used here is this: If a group has a character of the first degree \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots\), then from each of its representations by the matrices \(A,\penalty300  B,\penalty300  C,\penalty300  \cdots\) there arises another by the matrices \(\alpha A,\penalty300  \beta B,\penalty300  \gamma C,\penalty300  \cdots\). Two such representations are called \emph{associated}.

With every group \(\mathfrak{B}\), therefore, one and only one group \(\mathfrak{A}\) is associated; but with a group \(\mathfrak{A}\) that has invariant subgroups of index 2, several groups \(\mathfrak{B}\) may also be associated. Associated groups are given the same number in the table, which is equal to their order.

With the groups \(\mathfrak{A}_1\), \(\mathfrak{A}_3\) and \(\mathfrak{A}_{12}\), which have no invariant subgroups of index 2, no group \(\mathfrak{B}\) is associated; with the groups \(\mathfrak{A}_2\), \(\mathfrak{A}_4\), \(\mathfrak{A}_6\), \(\mathfrak{A}_{3\ldotp 2}\) and \(\mathfrak{A}_{24}\), one each. The substitutions of \(\mathfrak{A}_{4\ldotp 2}\) fall into the following 5 classes of conjugate elements
\[E, \qquad L^2, \qquad L + L^3, \qquad M + L^2M, \qquad LM + L^3M.\]
Each of these \emph{invariant complexes} generates a group. These groups and their products are all the invariant subgroups of \(\mathfrak{A}_{4\ldotp 2}\). Three of them have order 4. One of these, \(\mathfrak{A}_4\), is formed by the powers of \(L\) and leads to \(\mathfrak{B}_{4\ldotp 2} = \mathfrak{A}_4 - \mathfrak{M}_4\). The other two are four-groups and lead to the groups of the second kind
\[\begin{array}{cccccccc} E & L^2 & M & L^2M & -L & -L^3 & -LM & -L^3M \\ E & L^2 & LM & L^3M & -L & -L^3 & -L^2M & -M. \end{array}\]
These are isomorphic in the arrangement given, and the corresponding substitutions have the same character. Hence the groups are equivalent. The first goes over into the second by the transformation\FA{q-F77-4-1}
\[U = \frac{E + (1 + \sqrt{2})L}{L + (1 + \sqrt{2})E}.\tag{1.}\]
If \(L\) is orthogonal, so is \(U\), a rotation about the same axis as \(L\), but only by half the angle.

So we obtain only \emph{one} second group \(\mathfrak{B}'_{4\ldotp 2} = \mathfrak{A}_{2\ldotp 2} - \mathfrak{L}_{2\ldotp 2}\). It is the same with \(\mathfrak{A}_{6\ldotp 2}\) and \(\mathfrak{A}_{2\ldotp 2}\). The transformation corresponding to equation \Go{en-q-F77-4-1}{(1.)} is obtained for \(\mathfrak{B}'_{6\ldotp 2}\) by replacing \(\sqrt{2}\) by \(\sqrt{3}\).

\NFolio{F77}{689}The symbols \(\mathfrak{L}\) and \(\mathfrak{M}\) do not mean groups here, but complexes of as many proper substitutions as their subscript indicates. In particular, such a complex is denoted by \(\mathfrak{M}\) if and only if its substitutions all have order 2 (so that those of \(-\mathfrak{M}\) are reflections).

The dihedral groups \(\mathfrak{A}_{\lambda\ldotp 2}\), \(\mathfrak{B}_{\lambda\ldotp 2}\) and \(\mathfrak{B}'_{\lambda\ldotp 2}\) are generated by two substitutions \(L\) and \(M\) that satisfy the conditions
\[L^{\lambda} = E, \qquad M^2 = E, \qquad M^{-1}LM = L^{-1}.\tag{2.}\]
In \(\mathfrak{B}_{\lambda\ldotp 2}\), \(L\) is a proper and \(M\) an improper substitution; in \(\mathfrak{B}'_{\lambda\ldotp 2}\), \(L\) is an improper substitution, and for \(M\) one can choose a proper or an improper one.

\Head{\SecMark{F77-h6257}{Table of the 32 Crystal Classes}Table of the 32 Crystal Classes.}
\FitTab{\begin{tabular}{|lllll|}
\hline
& 1st kind & 2nd kind & & 3rd kind \\
\multicolumn{5}{|c|}{Elementary type.} \\
1. & \(\mathfrak{A}_1\) & --- & & \(\mathfrak{C}_1\) \\
2. & \(\mathfrak{A}_2 = \mathfrak{A}_1 + \mathfrak{M}_1\) & \(\mathfrak{B}_2 = \mathfrak{A}_1 - \mathfrak{M}_1\) & & \(\mathfrak{C}_2\) \\
3. & \(\mathfrak{A}_{2\ldotp 2} = \mathfrak{A}_2 + \mathfrak{M}_2\) & \(\mathfrak{B}_{2\ldotp 2} = \mathfrak{A}_2 - \mathfrak{M}_2\) & & \(\mathfrak{C}_{2\ldotp 2}\) \\
\multicolumn{5}{|c|}{Cyclic type.} \\
4. & \(\mathfrak{A}_3\) & --- & & \(\mathfrak{C}_3\) \\
5. & \(\mathfrak{A}_4 = \mathfrak{A}_2 + \mathfrak{L}_2\) & \(\mathfrak{B}_4 = \mathfrak{A}_2 - \mathfrak{L}_2\) & & \(\mathfrak{C}_4\) \\
6. & \(\mathfrak{A}_6 = \mathfrak{A}_3 + \mathfrak{L}_3\) & \(\mathfrak{B}_6 = \mathfrak{A}_3 - \mathfrak{L}_3\) & & \(\mathfrak{C}_6\) \\
\multicolumn{5}{|c|}{Metacyclic type.} \\
4. & \(\mathfrak{A}_{3\ldotp 2} = \mathfrak{A}_3 + \mathfrak{M}_3\) & \(\mathfrak{B}_{3\ldotp 2} = \mathfrak{A}_3 - \mathfrak{M}_3\) & & \(\mathfrak{C}_{3\ldotp 2}\) \\
5. & \(\mathfrak{A}_{4\ldotp 2} = \mathfrak{A}_4 + \mathfrak{M}_4 = \mathfrak{A}_{2\ldotp 2} + \mathfrak{L}_{2\ldotp 2}\) & \(\mathfrak{B}_{4\ldotp 2} = \mathfrak{A}_4 - \mathfrak{M}_4\) & \(\mathfrak{B}'_{4\ldotp 2} = \mathfrak{A}_{2\ldotp 2} - \mathfrak{L}_{2\ldotp 2}\) & \(\mathfrak{C}_{4\ldotp 2}\) \\
6. & \(\mathfrak{A}_{6\ldotp 2} = \mathfrak{A}_6 + \mathfrak{M}_6 = \mathfrak{A}_{3\ldotp 2} + \mathfrak{L}_{3\ldotp 2}\) & \(\mathfrak{B}_{6\ldotp 2} = \mathfrak{A}_6 - \mathfrak{M}_6\) & \(\mathfrak{B}'_{6\ldotp 2} = \mathfrak{A}_{3\ldotp 2} - \mathfrak{L}_{3\ldotp 2}\) & \(\mathfrak{C}_{6\ldotp 2}\) \\
\multicolumn{5}{|c|}{Regular type.} \\
7. & \(\mathfrak{A}_{12}\) & --- & & \(\mathfrak{C}_{12}\) \\
7. & \(\mathfrak{A}_{24} = \mathfrak{A}_{12} + \mathfrak{L}_{12}\) & \(\mathfrak{B}_{24} = \mathfrak{A}_{12} - \mathfrak{L}_{12}\) & & \(\mathfrak{C}_{24}\) \\
\hline
\end{tabular}}

\NFolio{F77}{690}The groups \(\mathfrak{C}\) of the third kind contain the inversion \(J = -E\), which commutes with every substitution. The proper substitutions of \(\mathfrak{C}\) form a group \(\mathfrak{A}\) of the first kind, the improper ones the complex \(\mathfrak{A} J\). So if \(\mathfrak{J} = E + J\), then
\[\mathfrak{C} = \mathfrak{A} \times \mathfrak{J}\tag{3.}\]
is the \emph{direct product} of the two groups \(\mathfrak{A}\) and \(\mathfrak{J}\). In this way 11 groups \(\mathfrak{C}\) correspond uniquely to the 11 groups \(\mathfrak{A}\). The order of \(\mathfrak{C}\) is twice as large as its subscript. If \(\mathfrak{B}\) is any group associated with \(\mathfrak{A}\), then also \(\mathfrak{C} = \mathfrak{B} \times \mathfrak{J}\). The group \(\mathfrak{C}\) is the least common multiple of \(\mathfrak{A}\) and \(\mathfrak{B}\) (and \(\mathfrak{B}'\)).

How extraordinarily well suited the notation introduced here for the 32 crystal classes is, drawn as it is from group theory without anything arbitrary, also shows when the 32 classes are arranged in the well-known 7 crystal systems. These are the 1. triclinic, 2. monoclinic, 3. rhombic, 4. rhombohedral, 5. tetragonal, 6. hexagonal, 7. regular system. The numerals in the first column of the table indicate to which system the groups of the row belong.

When \(\mathfrak{C}_{\lambda}\) for \(\lambda = 4, 6\) is assigned to the second type and \(\mathfrak{C}_{\lambda\ldotp 2}\) to the third, this does not mean that \(\mathfrak{C}_{\lambda}\) is a cyclic group and \(\mathfrak{C}_{\lambda\ldotp 2}\) a metacyclic one. This is true only for the groups of the first two kinds.

\Head{\SecMark{F77-s5}{§ 5}§ 5.}
A substitution that is both integral and orthogonal contains in each row and in each column one coefficient \(\pm 1\) and two coefficients \(0\). There are 48 such integral substitutions that leave \(x^2 + y^2 + z^2\) unchanged; from each of the 6 permutations, e.g. \(x = y'\), \(y = z'\), \(z = x'\), there arise 8, namely \(x = \pm y'\), \(y = \pm z'\), \(z = \pm x'\). The group formed by them must therefore be identical with \(\mathfrak{C}_{24}\). The 8 substitutions \Go{en-q-F77-2-1}{(1.)} \Go{en-F77-s2}{§ 2} form the group \(\mathfrak{C}_{2\ldotp 2}\), the 6 permutations form the group \(\mathfrak{B}_{3\ldotp 2}\), and accordingly
\[\mathfrak{C}_{24} = \mathfrak{B}_{3\ldotp 2}\, \mathfrak{C}_{2\ldotp 2}. \tag{1.}\]
With this simplest representation of \(\mathfrak{C}_{24}\) we have at the same time gained a \emph{normal representation} for most of the 32 groups, because they are almost all subgroups of \(\mathfrak{C}_{24}\). The only exceptions are the 7 groups of the hexagonal system \(\mathfrak{A}_6\), \(\mathfrak{B}_6\), \(\mathfrak{C}_6\), \(\mathfrak{A}_{6\ldotp 2}\), \(\mathfrak{B}_{6\ldotp 2}\), \(\mathfrak{B}'_{6\ldotp 2}\) and \(\mathfrak{C}_{6\ldotp 2}\). They are all contained in the group \(\mathfrak{C}_{6\ldotp 2}\), and this consists of all integral substitutions that leave the two forms \(x^2 + xy + y^2\) and \(z^2\) unchanged.

\NFolio{F77}{691}The ternary substitutions \(R\) of order 6 fall into 3 kinds, according as \(\chi(R) = +2\), \(-2\) or \(0\). In \(\mathfrak{C}_{24}\) only those occur for which \(\chi(R) = 0\), that is, \(-R\) has order 3; but in \(\mathfrak{C}_{6\ldotp 2}\) only those occur for which \(\chi(R) = \pm 2\)\Rem{20}, that is, \(R\) and \(-R\) both have order 6. The substitutions of \(\mathfrak{C}_{6\ldotp 2}\) can be represented with integer coefficients (cf. \Go{en-q-F77-3-1}{(1.)} \Go{en-F77-s3}{§ 3}), or orthogonally, but not, like those of \(\mathfrak{C}_{24}\), with integer coefficients and orthogonally at the same time.

One arrives at a normal form for the substitutions of \(\mathfrak{C}_{6\ldotp 2} = \mathfrak{B}_{6\ldotp 2} \times \mathfrak{J}\) in which they are both rational and orthogonal by letting the substitutions of \(\mathfrak{B}_{6\ldotp 2}\) arise from the 6 permutations of \(\mathfrak{B}_{3\ldotp 2}\) and the substitution
\[L^3 = \frac{1}{3} \begin{pmatrix} -1 & 2 & 2 \\ 2 & -1 & 2 \\ 2 & 2 & -1\end{pmatrix}.\]

\UnitStart{F107}{1}{1911g. Mutual Reduction of Algebraic Fields}{1}
\Source{\emph{Mathematische Annalen} 70 (1911), pp.~457–458}
\NFolio{F107}{457}\ChapTitle{Mutual Reduction of Algebraic Fields}
\Center{(Extract from a letter to H. Weber.)}
\Center{By}
\Center{G. \textsc{Frobenius} in Berlin.}
\ShortRule
On the occasion of a correction to H. Weber's paper on cyclic number fields in volume 67 of these Annalen, Frobenius wrote the following to the author in a letter of June 19, 1909:

“The theorem on the mutual reduction of two fields is found in the Traité des substitutions \textup{[Treatise on Substitutions]} p. 269, art. 378 Théorème XIII\Fn{C. Jordan, Traité des substitutions, Paris 1871.}, possibly even earlier. Perhaps it will interest you how I have treated this subject in my lectures since 1893, following a remark of Dedekind's:

Let \(\mathrm{A} = \Omega(\alpha)\) and \(\mathrm{B} = \Omega(\beta)\) be two algebraic fields over \(\Omega\). Several quantities \(\alpha_1,\penalty300  \alpha_2,\penalty300  \alpha_3,\penalty300  \cdots\) of \(\mathrm{A}\) I call dependent with respect to \(\mathrm{B}\) if there is an equation \(\alpha_1\beta_1 + \alpha_2\beta_2 + \alpha_3\beta_3 + \cdots = 0\) between them in which \(\beta_1,\penalty300  \beta_2,\penalty300  \beta_3,\penalty300  \cdots\) belong to the field \(\mathrm{B}\). By \((\mathrm{A} : \mathrm{B})\) I denote the number of quantities of the field \(\mathrm{A}\) that are independent with respect to \(\mathrm{B}\). Then
\[a = (\mathrm{A} : \Omega) \quad \text{and} \quad b = (\mathrm{B} : \Omega)\]
are the degrees of \(\mathrm{A}\) and \(\mathrm{B}\). If \(\mathrm{A}\) is divisible by \(\mathrm{B}\), then
\[(\mathrm{A} : \mathrm{B}) = \frac{a}{b}.\]
In the general case let \(\mathrm{M} = \Omega(\mu)\) be the least common multiple of \(\mathrm{A}\) and \(\mathrm{B}\), so that
\[\alpha = \varphi(\mu), \quad \beta = \psi(\mu), \quad \mu = \chi(\alpha, \beta),\]
and let \(m = (\mathrm{M} : \Omega)\) be the degree of \(\mathrm{M}\).

After \(\beta\) is adjoined, because
\[\alpha = \varphi(\mu), \quad \mu = \chi(\alpha, \beta),\]
\NFolio{F107}{458}\(\alpha\) and \(\mu\) can each be expressed rationally in terms of the other. Hence
\[(\mathrm{A} : \mathrm{B}) = (\mathrm{M} : \mathrm{B}) = \frac{m}{b}.\]
Consequently
\[\begin{gathered} a' = (\mathrm{A} : \mathrm{B}) = \frac{m}{b}, \qquad b' = (\mathrm{B} : \mathrm{A}) = \frac{m}{a}, \\ \frac{(\mathrm{A} : \mathrm{B})}{(\mathrm{B} : \mathrm{A})} = \frac{a'}{b'} = \frac{a}{b}, \quad m = a'b = b'a, \end{gathered}\]
but
\[\frac{a}{a'} = \frac{b}{b'}\]
is not always an integer.\Fn{In general
\[(\mathrm{A} : \mathrm{B})(\mathrm{B} : \Gamma)(\Gamma : \mathrm{A}) = (\mathrm{A} : \Gamma)(\Gamma : \mathrm{B})(\mathrm{B} : \mathrm{A})\]
}

Let \(\Delta\) be the greatest common divisor of \(\mathrm{A}\) and \(\mathrm{B}\), and \(d = (\Delta : \Omega)\) the degree of \(\Delta\). Then
\[(\mathrm{A} : \mathrm{B}) \leq (\mathrm{A} : \Delta)\]
or
\[dm \leq ab.\]

“If \emph{one} of the two fields \(\mathrm{A} : \Delta\) or \(\mathrm{B} : \Delta\) is normal, then \(dm = ab\).”

For let \(\alpha\) satisfy, when \(\Delta\) is the domain of rationality, the irreducible equation \(\Phi(\alpha) = 0\), and let this be a normal equation. If \(\beta\) is adjoined, let \(\Psi(\alpha, \beta) = 0\) be the irreducible equation for \(\alpha\). Then \(\Phi(x)\) is divisible by \(\Psi(x, \beta)\).

If \(\Psi(x, \beta) = (x - \alpha)(x - \alpha')(x - \alpha'') \cdots\), then \(\alpha',\penalty300  \alpha'',\penalty300  \cdots\) are rational functions (in \(\Delta\)) of \(\alpha\). Hence the coefficients of \(\Psi(x, \beta)\) belong to the field \(\mathrm{A}\). Moreover they belong to the field \(\mathrm{B}\) and consequently to the field \(\Delta\). But in \(\Delta\) the irreducible equation for \(\alpha\) is \(\Phi(x) = 0\). Hence \(\Psi(x, \beta)\) is divisible by \(\Phi(x)\). Consequently \(\Phi(x) = \Psi(x, \beta)\), and so the degree \(\frac{a}{d} = \frac{m}{b}\).

I can no longer remember how I came upon this theorem, or whether I had not found it somewhere in some other guise and translated it into Dedekind's language. It is somewhat more general than your theorem, because it assumes of only \emph{one} of the two fields that it is normal, whereas you assume it of \emph{both}.”

\UnitStart{F78}{1}{1912a. A Theorem of Carathéodory}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1912, pp.~16–31}
\NFolio{F78}{16}\ChapTitle{Derivation of a Theorem of Carathéodory from a Formula of Kronecker}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
If \(a_1,\penalty300  a_2,\penalty300  \cdots a_m\) are any \(m\) given quantities, then \(m\) real positive quantities \(r_1,\penalty300  r_2,\penalty300  \cdots r_m\) and \(m\) distinct quantities \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots \varepsilon_m\) of absolute value 1 can be determined so that
\[a_\lambda = r_1 \varepsilon_1^\lambda + r_2 \varepsilon_2^\lambda + \cdots + r_m \varepsilon_m^\lambda.\]
The \(m\) \emph{tensors} \(r_\mu\) are completely determined by these conditions, and if \(n\) of them are different from zero, say \(r_1, \cdots r_n\), then the corresponding \emph{versors} \(\varepsilon_1, \cdots \varepsilon_n\) are completely determined as well.

If \(a_{-\lambda}\) is the complex conjugate of \(a_\lambda\) and \(a_0\) is the largest root of the equation
\[A_m = |a_{\nu-\mu}| = 0 \qquad (\mu, \nu = 0, 1, \cdots m),\]
then \(n\) is the rank of this determinant and is also determined by the fact that
\[A_n = |a_{\lambda-\varkappa}| \qquad (\varkappa, \lambda = 0, 1, \cdots n)\]
vanishes while
\[A = A_{n-1} = |a_{\beta-\alpha}| \qquad (\alpha, \beta = 0, 1, \cdots n-1)\]
is nonzero. The \(n\) versors \(\varepsilon_1, \cdots \varepsilon_n\) are the roots of the equation
\[F(x) = |a_{\beta-\alpha} x - a_{\beta-\alpha+1}| = 0.\]
Thus, under these hypotheses, we must show, first, that these \(n\) roots are all distinct, second, that each has absolute value 1, and third, that the tensors \(r_1, \cdots r_n\), which are completely determined by the \(n\) equations
\[a_\lambda = r_1 \varepsilon_1^\lambda + \cdots + r_n \varepsilon_n^\lambda \qquad (\lambda = 1, 2, \cdots n),\]
are real, positive, and nonzero. I infer the last assertion from the solution formula
\[\frac{A}{r_\varkappa} = - \begin{vmatrix} a_0 & \cdots & a_{n-1} & 1 \\ \dots & \dots & \dots & \dots \\ a_{-n+1} & \cdots & a_0 & \varepsilon_\varkappa^{-n+1} \\ 1 & \cdots & \varepsilon_\varkappa^{n-1} & 0 \end{vmatrix}.\]

\NFolio{F78}{17}In the preceding paper, Mr. \textsc{Schur} gave a purely algebraic proof of the three assertions made in this theorem of Mr. \textsc{Carathéodory}, based on the properties of the linear substitutions that transform a positive \textsc{Hermitian} form \(\varphi\) into itself.

I noticed that the theorem can be read off almost at once from an identity that \textsc{Kronecker} derived at the end of his paper \emph{Zur Theorie der Elimination einer Variabeln aus zwei algebraischen Gleichungen \textup{[On the Theory of the Elimination of a Variable from Two Algebraic Equations]}, Sitzungsber. 1881},
\[F_n(x) F_{n-1}(y) - F_n(y) F_{n-1}(x) = C(x-y) H_n(x, y),\]
where
\[C = |a_{\alpha+\beta}|, \quad F_n(x) = |a_{\alpha+\beta} x - a_{\alpha+\beta+1}| \qquad (\alpha, \beta = 0, 1, \cdots n-1)\]
or
\[F_n(x) = \begin{vmatrix} a_0 & a_1 & \cdots & a_n \\ \dots & \dots & \dots & \dots \\ a_{n-1} & a_n & \cdots & a_{2n-1} \\ 1 & x & \cdots & x^n \end{vmatrix}, \quad H_n(x, y) = - \begin{vmatrix} a_0 & \cdots & a_{n-1} & 1 \\ \dots & \dots & \dots & \dots \\ a_{n-1} & \cdots & a_{2n-2} & y^{n-1} \\ 1 & \cdots & x^{n-1} & 0\end{vmatrix}.\]

Mr. \textsc{Schur} uses only the positive form \(\varphi\) into which the form
\[\psi = r_1 \bar{y}_1 y_1 + \cdots + r_n \bar{y}_n y_n\]
is transformed by the substitution
\[y_\nu = x_0 + \varepsilon_\nu x_1 + \cdots + \varepsilon_\nu^{n-1} x_{n-1},\]
and so keeps his argument remarkably unified and clear. I, on the other hand, make more use of the form \(\Phi : A\) (the conjugate of the reciprocal of \(\varphi\)), which the transposed substitution
\[x_\alpha = \varepsilon_1^\alpha y_1 + \cdots + \varepsilon_n^\alpha y_n\]
takes into the form
\[\Psi = \frac{1}{r_1} \bar{y}_1 y_1 + \cdots + \frac{1}{r_n} \bar{y}_n y_n\]
reciprocal to \(\psi\).

\Head{\SecMark{F78-s1}{§ 1}§ 1.}
If in \textsc{Kronecker}'s formula we replace each \(a_\lambda\) by \(a_{\lambda-n+1}\), it becomes
\[F(x) G(y) - F(y) G(x) = A(x-y) H(x, y). \tag{1.}\]
Here, if we write the first \(n\) rows in reverse order, we \NFolio{F78}{18}have
\[A = |a_{\beta-\alpha}|, \quad F(x) = |a_{\beta-\alpha} x - a_{\beta-\alpha+1}| \qquad (\alpha, \beta = 0, 1, \cdots n-1)\tag{2.}\]
or
\[F(x) = \begin{vmatrix} a_0 & a_1 & \cdots & a_{n-1} & a_n \\ a_{-1} & a_0 & \cdots & a_{n-2} & a_{n-1} \\ \dots & \dots & \dots & \dots & \dots \\ a_{-n+1} & a_{-n+2} & \cdots & a_0 & a_1 \\ 1 & x & \cdots & x^{n-1} & x^n\end{vmatrix} \tag{3.}\]
and
\[H(x, y) = - \begin{vmatrix} a_0 & \cdots & a_{n-1} & y^{n-1} \\ \dots & \dots & \dots & \dots \\ a_{-n+1} & \cdots & a_0 & 1 \\ 1 & \cdots & x^{n-1} & 0 \end{vmatrix}. \tag{4.}\]
In this function \(H(x, y)\), \(G(x)\) is the coefficient of \(y^{n-1}\), that is, of the last element of the first row.

To make the argument that follows easier to understand, I will repeat \textsc{Kronecker}'s proof for the identity written in this form. I take the quantities \(x,\penalty300  y,\penalty300  a_0,\penalty300  a_1,\penalty300  \cdots a_n,\penalty300  a_{-1},\penalty300  \cdots a_{-n+1}\) that occur in it to be independent variables. Then I choose \(a_{-n}\) so that the determinant of order \((n+1)\)
\[A_n = |a_{\lambda-\varkappa}| \qquad (\varkappa, \lambda = 0, 1, \cdots n)\tag{5.}\]
vanishes. Now if
\[F(x) = \sum b_\lambda x^\lambda,\]
then \(b_n = A\) and
\[\sum\limits_{\lambda} a_{\lambda-\varkappa} b_\lambda = 0 \qquad (\varkappa = 0, 1, \cdots n-1, n). \tag{6.}\]

In the determinant
\[A y H(x, y) = -
,\]
add to the elements of the first row those of the second multiplied by \(b_{n-1}\), \(\cdots\), and those of the \(n\)th multiplied by \(b_1\). This gives
\[- %
.\]
\NFolio{F78}{19}Here the last element of the first row is multiplied by \(G(x)\). Hence, if \(A_n = 0\),
\[A y H(x, y) = F(y) G(x) + (-1)^n b_0 H_{-1}(x, y),\]
where
\[H_{-1}(x, y) = - %
\]
is formed from \(H(x, y)\) by replacing each \(a_\lambda\) by \(a_{\lambda-1}\).

Now \(H(x,\penalty300  y) = H(y,\penalty300  x)\) is symmetric, and so is \(H_{-1}(x, y)\). To see this, one need only write the first \(n\) rows in reverse order or put \(H\) in the form\FA{q-F78-1-7}
\[H(x, y) = |a_{\beta-\alpha}(x+y) - a_{\beta-\alpha+1} - a_{\beta-\alpha-1} x y| \qquad (\alpha, \beta = 0, 1, \cdots n-2).\tag{7.}\]
Consequently
\[A y H(x, y) - F(y) G(x) = A x H(x, y) - F(x) G(y)\]
holds identically, since \(a_{-n}\) does not occur here.

A \emph{second} proof starts from the matrix
\[\begin{array}{ccccccc} (0) & & & & (1) & (2) & (3) \\ a_{-1} & a_0 & \cdots & a_{n-2} & a_{n-1} & y^{n-1} & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ a_{-n} & a_{-n+1} & \cdots & a_{-1} & a_0 & 1 & 0 \\ 1 & x & \cdots & x^{n-1} & x^n & 0 & 1\end{array}\]
with \(n+1\) rows and \(n+3\) columns. Four of the columns are labeled \(0,\penalty300  1,\penalty300  2,\penalty300  3\). If we add two of these, say \(0\) and \(1\), to the remaining \(n-1\) columns, let \(D_{01}\) denote the determinant of order \((n+1)\) formed from these \(n+1\) columns. Then
\[\begin{array}{lll} D_{01} = F_{-1}(x), & D_{02} = -H_{-1}(x, y), & D_{03} = A_{-1}, \\ D_{23} = G(y), & D_{13} = A, & D_{12} = -x H(x, y). \end{array}\]
Now, as is well known,
\[D_{01} D_{23} + D_{02} D_{31} + D_{03} D_{12} = 0,\]
so that identically
\[F_{-1}(x) G(y) + A H_{-1}(x, y) - A_{-1} x H(x, y) = 0.\]
In the vanishing determinant of order \((n+1)\)
\[A_n = %
,\]
\NFolio{F78}{20}the determinants of order \(n\) from the first \(n\) rows are proportional to the corresponding ones from the last \(n\) rows. Hence
\[F(x) : A_1 : A = F_{-1}(x) : A : A_{-1},\]
where \(A_1 = (-1)^n b_0\) is formed from \(A\) by replacing each \(a_\lambda\) by \(a_{\lambda+1}\). Thus
\[F(x)\, G(y) + A_1 H_{-1}(x, y) - A x H(x, y) = 0.\]
I gave a third proof, which does not use the auxiliary quantities \(a_{-n}\) and \(b_\lambda\), in my paper \emph{\Go{en-F42}{Über das Trägheitsgesetz der quadratischen Formen}, Sitzungsber.} 1894, \Go{en-F43-s11}{§ 11}; I will give a fourth in \Go{en-F78-s7}{§ 7}.

\Head{\SecMark{F78-s2}{§ 2}§ 2.}
Let \(a_1,\penalty300  a_2,\penalty300  \cdots a_n\) be given quantities, and let \(a_{-\lambda}\) be the complex conjugate of \(a_\lambda\). Then \(a_0\) can be chosen, and in only one way, so that the determinant of order \((n+1)\)
\[A_n = |a_{\lambda-\varkappa}| \qquad (\varkappa, \lambda = 0, 1, \cdots n)\tag{1.}\]
vanishes and the \textsc{Hermitian} form\FA{q-F78-2-2}
\[\sum a_{\lambda-\varkappa} \bar{x}_\varkappa x_\lambda\tag{2.}\]
takes no negative values. This quantity \(a_0\) is real and positive (\textsc{Schur} \Go{en-F78-s1}{§ 1}).

I now assume, to begin with, that the determinant of order \(n\)\FA{q-F78-2-3}
\[A = A_{n-1} = |a_{\beta-\alpha}| \qquad (\alpha, \beta = 0, 1, \cdots n-1)\tag{3.}\]
is nonzero. Then, with the notation above, we have the following theorem:

\emph{Every root of the equation \(F(x) = 0\) has absolute value \(1\).}

By \Go{en-q-F78-2-3}{(3.)}, the first \(n\) of the \(n+1\) linear equations
\[\sum\limits_{\lambda} a_{\lambda-\varkappa} b_\lambda = 0 \qquad (\varkappa = 0, 1, \cdots n)\tag{4.}\]
completely determine the ratios of the \(n+1\) quantities \(b_0,\penalty300  b_1,\penalty300  \cdots b_n\), and \(b_n\) is nonzero. Since \(A_n = 0\), these quantities also satisfy the last equation.

If \(c_{n-\lambda}\) is the complex conjugate of \(b_\lambda\), it follows that
\[\sum\limits_{\lambda} a_{\varkappa-\lambda} c_{n-\lambda} = 0,\]
or, on replacing \(\varkappa\) and \(\lambda\) by \(n-\varkappa\) and \(n-\lambda\),
\[\sum\limits_{\lambda} a_{\lambda-\varkappa} c_\lambda = 0.\]
\NFolio{F78}{21}Thus
\[b_0 : b_1 : \cdots : b_n = c_0 : c_1 : \cdots : c_n,\]
and since \(b_n\) is nonzero, so is \(c_0\), and hence so is \(b_0\). The \(n\) roots of the equation of degree \(n\), \(F(x) = 0\), or
\[\sum b_\lambda x^\lambda = 0,\]
are therefore all nonzero, and if \(\bar{x} = \frac{1}{y}\) is the complex conjugate of \(x\), then
\[\sum c_{n-\lambda} y^{-\lambda} = 0, \quad \sum b_{n-\lambda} y^{n-\lambda} = 0, \quad \sum b_\lambda y^\lambda = 0.\]
Since the \textsc{Hermitian} form\FA{q-F78-2-5}
\[\varphi = \sum a_{\beta-\alpha} \bar{x}_\alpha x_\beta \qquad (\alpha, \beta = 0, 1, \cdots n-1)\tag{5.}\]
is positive, so is the form (conjugate to its adjoint)
\[\Phi = - \begin{vmatrix} a_0 & \cdots & a_{n-1} & \bar{x}_0 \\ \dots & \dots & \dots & \dots \\ a_{-n+1} & \cdots & a_0 & \bar{x}_{n-1} \\ x_0 & \cdots & x_{n-1} & 0 \end{vmatrix}. \tag{6.}\]
Consequently the determinant
\[y^{-n+1} H(x, y) = - \begin{vmatrix} a_0 & \cdots & a_{n-1} & 1 \\ \dots & \dots & \dots & \dots \\ a_{-n+1} & \cdots & a_0 & y^{-n+1} \\ 1 & \cdots & x^{n-1} & 0\end{vmatrix}\]
has a positive value, and so \(H(x, y)\) is nonzero. Since, moreover, \(F(x) = F(y) = 0\), it follows from the equation\FA{q-F78-2-7}
\[F(x)\, G(y) - F(y)\, G(x) = A(x-y)\, H(x, y) \tag{7.}\]
that \(x = y\). Thus
\[\bar{x} = \frac{1}{y} = \frac{1}{x}, \quad x\bar{x} = 1.\]
So if \(\varepsilon\) is a root of the equation \(F(x) = 0\), then \(\varepsilon^{-1}\) is the complex conjugate of \(\varepsilon\), and consequently\FA{q-F78-2-8}
\[\varepsilon^{-n+1} H(\varepsilon, \varepsilon) = - \begin{vmatrix} a_0 & \cdots & a_{n-1} & 1 \\ \dots & \dots & \dots & \dots \\ a_{-n+1} & \cdots & a_0 & \varepsilon^{-n+1} \\ 1 & \cdots & \varepsilon^{n-1} & 0\end{vmatrix} \tag{8.}\]
is positive and nonzero.

If in equation \Go{en-q-F78-2-7}{(7.)}, where \(x\) and \(y\) stand for indeterminate quantities, we put \(y = \varepsilon\), we get
\[F(x)\, G(\varepsilon) = A(x-\varepsilon)\, H(x, \varepsilon). \tag{9.}\]
\NFolio{F78}{22}The function \(H(x, \varepsilon)\) does not vanish at \(x = \varepsilon\), so it is not divisible by \(x-\varepsilon\). Hence \(\varepsilon\) is a simple root of the equation \(F(x) = 0\).

\emph{The \(n\) roots of the equation \(F(x) = 0\) are all distinct.}

If we denote them by \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots \varepsilon_n\), the \(n\) quantities \(r_1,\penalty300  r_2,\penalty300  \cdots r_n\) are completely determined by the \(n\) linear equations\FA{q-F78-2-10}
\[a_\lambda = r_1 \varepsilon_1^\lambda + r_2 \varepsilon_2^\lambda + \cdots + r_n \varepsilon_n^\lambda \qquad (\lambda = 1, 2, \cdots n).\tag{10.}\]
Since
\[\sum\limits_{\lambda} b_\lambda \varepsilon_\varkappa^\lambda = 0, \quad \sum\limits_{\lambda} b_\lambda a_\lambda = 0\]
and \(b_0\) is nonzero, equation \Go{en-q-F78-2-10}{(10.)} also holds for \(\lambda = 0\). Thus if \(H(x, \varepsilon_\varkappa) = \sum h_\alpha x^\alpha\), then
\[\sum h_\alpha a_\alpha = r_1 H(\varepsilon_1, \varepsilon_\varkappa) + \cdots + r_n H(\varepsilon_n, \varepsilon_\varkappa) = r_\varkappa H(\varepsilon_\varkappa, \varepsilon_\varkappa),\]
because by \Go{en-q-F78-2-7}{(7.)}, if \(\varkappa\) differs from \(\lambda\), we have \(H(\varepsilon_\varkappa, \varepsilon_\lambda) = 0\).

But now
\[\sum h_\alpha a_\alpha = - \begin{vmatrix} a_0 & \cdots & a_{n-1} & \varepsilon_\varkappa^{n-1} \\ \dots & \dots & \dots & \dots \\ a_{-n+1} & \cdots & a_0 & 1 \\ a_0 & \cdots & a_{n-1} & 0 \end{vmatrix} = A \varepsilon_\varkappa^{n-1},\]
as we see by subtracting the elements of the first row from those of the last. Consequently
\[r_\varkappa = \frac{A \varepsilon_\varkappa^{n-1}}{H(\varepsilon_\varkappa, \varepsilon_\varkappa)}. \tag{11.}\]
By \Go{en-q-F78-2-8}{(8.)}, \(r_\varkappa\) is therefore real and positive, and so equation \Go{en-q-F78-2-10}{(10.)} also holds for \(\lambda = -1, \cdots -n\).

Above I made no use of the assumption that \Go{en-q-F78-2-2}{(2.)} is a nonnegative form. I used only that \Go{en-q-F78-2-5}{(5.)} is a positive form and that the determinant \(A_n\) of \Go{en-q-F78-2-2}{(2.)} vanishes. But that assumption follows from these two hypotheses. For if we choose the quantities \(b_\lambda\) so that \(b_n = -1\), a short calculation shows that
\[\sum\limits_{\varkappa, \lambda} a_{\lambda-\varkappa} \bar{x}_\varkappa x_\lambda = \sum\limits_{\alpha, \beta} a_{\beta-\alpha} (\bar{x}_\alpha + \bar{b}_\alpha \bar{x}_n)(x_\beta + b_\beta x_n).\]

\Head{\SecMark{F78-s3}{§ 3}§ 3.}
A nonnegative form whose determinant is nonzero is positive. Conversely, in a positive form not only the determinant but also each of its principal minors \NFolio{F78}{23}is positive \((> 0)\). So if a principal minor \(C\) of \(A_m\) vanishes, every principal minor \(B\) that contains \(C\) vanishes too. Otherwise \(B\) would be the determinant of a positive form, and we would have \(C > 0\) as a principal minor of \(B\). Thus if
\[A_k = \begin{vmatrix} a_0 & \cdots & a_k \\ \dots & \dots & \dots \\ a_{-k} & \cdots & a_0 \end{vmatrix},\]
then in the sequence of determinants \(A_0,\penalty300  A_1,\penalty300  \cdots A_m\), the last of which is zero, some number \(n\) of the first are nonzero, while all those that follow vanish. I exclude the case \(n = 0\), where the quantities \(a_\mu\) are all zero. In particular, \(A_n = 0\) and \(A_{n-1}\) is the determinant of a positive form.

I will now show, using only relations between determinants, that \(n\) is the \emph{rank} of the determinant \(A_m\). By a theorem of \textsc{Kronecker}, it is enough to show that the superdeterminants of order \((n+1)\) of \(A_{n-1}\)
\[D_{rs} =
\]
all vanish. I show this first for the determinants \(D_{rr} = D_r\). By hypothesis \(D_n = A_n = 0\). In proving that \(D_r = 0\), I can therefore take the equation \(D_{r-1} = 0\) as already proved. Now the determinant
\[%
\]
vanishes because it is a superdeterminant of \(D_n\). Let the determinants of order \((n+1)\) complementary to the four elements in the corners be
\[\begin{array}{cc} D_{r-1} & B \\ C & D_n \end{array}.\]
Then \(D_{r-1} = 0\), \(D_n = 0\), \(D_{r-1} D_n - BC = 0\), \(BC = 0\), and consequently, since \(B\) and \(C\) are complex conjugates, \(B = C = 0\). The determinant \(A_{n-1}\) of order \(n\) left after deleting the first and last rows and columns is nonzero, and its four superdeterminants of order \((n+1)\) vanish. Hence all minors of order \((n+1)\) vanish, and thus \(D_r = 0\).

\NFolio{F78}{24}The determinant of order \((n+2)\)
\[%
\]
vanishes because it is a superdeterminant of \(D_r\). The minors complementary to the last four elements
\[\begin{array}{cc} a_0 & a_{s-r} \\ a_{r-s} & a_0\end{array}\]
are
\[\begin{array}{cc} D_s & -D_{rs} \\ -D_{sr} & D_r. \end{array}\]
Hence \(D_s D_r - D_{r,s} D_{s,r} = 0\) and consequently \(D_{r,s} = 0\).

That \(n\) is the rank of \(A_m\) can also be seen as follows. From \(D_n = 0\) we infer, just as before, that \(D_{r,n} = 0\) too. Putting \(r = n+1,\penalty300  n+2,\penalty300  \cdots\) in turn, we find \(a_{n+1},\penalty300  a_{n+2},\penalty300  \cdots\) from this equation. For once these quantities are known through \(a_{r-1}\), the equation \(D_{rn} = 0\) is linear in \(a_r\), with a nonzero coefficient \(Q\) of \(a_r\). For if in the determinant \(A_n = 0\) the minors
\[\begin{array}{cc} A_{n-1} & Q \\ R & A_{n-1}\end{array}\]
are complementary to the four elements in the corners, then \(QR = A_{n-1}^2\), and so \(Q\) is nonzero.

Since \(A_{n-1}\) is the determinant of a positive form and \(A_n = 0\), by \Go{en-F78-s2}{§ 2} we can choose \(n\) positive tensors \(r_1,\penalty300  r_2,\penalty300  \cdots r_n\) and \(n\) distinct versors \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots \varepsilon_n\) so that for \(\lambda = 0,\penalty300  1,\penalty300  \cdots n\) we have
\[a_\lambda = r_1 \varepsilon_1^\lambda + \cdots + r_n \varepsilon_n^\lambda.\]
If we then put, for \(\lambda = 0,\penalty300  1,\penalty300  \cdots m,\penalty300  -1,\penalty300  \cdots -m\),
\[b_\lambda = r_1 \varepsilon_1^\lambda + \cdots + r_n \varepsilon_n^\lambda,\]
the matrix
\[b_{\lambda-\varkappa} \qquad (\varkappa, \lambda = 0, 1, \cdots m)\]
has rank \(n\), and so the determinants of order \((\mathrm{n}+1)\) corresponding to the determinants \(D_{rn}\) formed from the elements \(a_{\lambda-\varkappa}\) vanish. But since \(b_0 = a_0,\penalty300  b_1 = a_1,\penalty300  \cdots b_n = a_n\), we also have \(b_{n+1} = a_{n+1}, \cdots b_m = a_m\). Thus \(n\) is the rank of the matrix \(A_m\). This also proves \textsc{Carathéodory}'s theorem for the case \(m > n+1\).

\NFolio{F78}{25}Finally, following Mr. \textsc{Schur} (\Go{en-F78-s4}{§ 4}), we can also state the result as follows: If the largest root \(a_0\) of the equation \(A_m = 0\) is the same as that of the equation \(A_n = 0\), then relation \Go{en-q-F78-2-10}{(10.)} of \Go{en-F78-s2}{§ 2} also holds for \(\lambda = n+1,\penalty300  n+2,\penalty300  \cdots m\).

\Head{\SecMark{F78-s4}{§ 4}§ 4.}
In his paper \emph{Über das \textsc{Carathéodory}sche Problem, Potenzreihen mit positivem reellen Teil, betreffend \textup{[On Carathéodory's Problem Concerning Power Series with Positive Real Part]} Rend. del Circ. Mat. di Palermo, tom. 32}, Mr. \textsc{Ernst Fischer} gave a proof of the theorem treated here, starting from a real positive recurrent form that, when viewed as a \textsc{Hermitian} form, can be transformed into \(\varphi\). But he has suggested (p. 254) that it would be desirable to investigate the form \(\varphi\) itself in the same way. I will do this here by as elementary a method as possible, without using the results of the theory of pencils of forms.

In the determinant
\[F(x) = | a_{\beta-\alpha} x - a_{\beta-\alpha+1} | \qquad (\alpha, \beta = 0, 1 \cdots n-1),\tag{1.}\]
let \(F_{\alpha\beta}(x)\) be the minor complementary to the element \(a_{\beta-\alpha} x - a_{\beta-\alpha+1}\). Then
\[F'(x) = \sum\limits_{\alpha,\beta} a_{\beta-\alpha} F_{\alpha\beta}(x). \tag{2.}\]

Moreover,
\[\sum a_\beta F_{0\beta}(x) = \begin{vmatrix} a_0 & a_1 & \cdots & a_{n-1} \\ a_{-1} x - a_0 & a_0 x - a_1 & \cdots & a_{n-2} x - a_{n-1} \\ a_{-2} x - a_{-1} & a_{-1} x - a_0 & \cdots & a_{n-3} x - a_{n-2} \\ \cdot & \cdot & \cdots & \cdot \end{vmatrix}.\]

If here we add the elements of the first row to those of the second, then those of the second row, after factoring out \(x\), to those of the third, and so on, we get\FA{q-F78-4-3}
\[\sum a_\beta F_{0\beta}(x) = A x^{n-1}. \tag{3.}\]

Now if \(F(\varepsilon) = 0\), we can choose \(x_0,\penalty300  x_1,\penalty300  \cdots x_{n-1}\) so that\FA{q-F78-4-4}
\[\sum\limits_{\beta} (a_{\beta-\alpha} \varepsilon - a_{\beta-\alpha+1}) x_\beta = 0 \qquad (\alpha = 0, 1, \cdots n-1).\tag{4.}\]
Interchanging \(\alpha\) and \(\beta\) and interchanging \(i\) and \(-i\), we get\FA{q-F78-4-5}
\[\sum\limits_{\alpha} (a_{\beta-\alpha} \bar{\varepsilon} - a_{\beta-\alpha-1}) \bar{x}_\alpha = 0. \tag{5.}\]
Now let, as in \Go{en-F78-s1}{§ 1},
\[\sum\limits_{\beta} a_{\beta-\varkappa} b_\beta = -a_{n-\varkappa} b_n \qquad (\varkappa = 0, 1, \cdots n-1, n).\]

\NFolio{F78}{26}If we then multiply \Go{en-q-F78-4-5}{(5.)} by \(b_\beta\) and sum over \(\beta\) from \(0\) to \(n-1\), we see, since \(b_n = A\) does not vanish, that this relation also holds for \(\beta = n\). Replacing \(\beta\) by \(\beta+1\) thus gives\FA{q-F78-4-6}
\[\sum\limits_{\alpha} (a_{\beta-\alpha+1} \bar{\varepsilon} - a_{\beta-\alpha}) \bar{x}_\alpha = 0 \qquad (\beta = 0, 1, \cdots n-1). \tag{6.}\]

Multiply \Go{en-q-F78-4-6}{(6.)} by \(x_\beta\) and sum over \(\beta\), and multiply \Go{en-q-F78-4-4}{(4.)} by \(\bar{x}_\alpha\) and sum over \(\alpha\). This gives
\[\sum\limits_{\alpha,\beta} a_{\beta-\alpha} \bar{x}_\alpha x_\beta = \bar{\varepsilon} \sum a_{\beta-\alpha+1} \bar{x}_\alpha x_\beta = \bar{\varepsilon} \varepsilon \sum a_{\beta-\alpha} \bar{x}_\alpha x_\beta,\]
and hence \(\bar{\varepsilon} \varepsilon = 1\). By \Go{en-q-F78-4-6}{(6.)} we therefore have\FA{q-F78-4-7}
\[\sum\limits_{\alpha} (a_{\beta-\alpha} \varepsilon - a_{\beta-\alpha+1}) \bar{x}_\alpha = 0. \tag{7.}\]

By \Go{en-q-F78-4-3}{(3.)} the \(n^2\) quantities \(F_{\alpha\beta}(\varepsilon)\) cannot all be zero, and so by \Go{en-q-F78-4-4}{(4.)} and \Go{en-q-F78-4-7}{(7.)} they are proportional to the products \(\bar{x}_\alpha x_\beta\). Now since \(\sum\limits_{\alpha,\beta} a_{\beta-\alpha} \bar{x}_\alpha x_\beta\) is positive, \(\sum a_{\beta-\alpha} F_{\alpha\beta}(\varepsilon) = F'(\varepsilon)\) cannot vanish, and consequently the \(n\) roots \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots \varepsilon_n\) of the equation \(F(x) = 0\) are all distinct.

Under the invertible substitution
\[y_\lambda = \sum\limits_{\beta} \varepsilon_\lambda^\beta x_\beta\]
and its complex conjugate, \(\varphi\) becomes a uniquely determined positive \textsc{Hermitian} form \(\sum r_{\varkappa\lambda} \bar{y}_\varkappa y_\lambda\). Its coefficients \(r_{\varkappa\varkappa} = r_\varkappa\) are real and positive.

As in \Go{en-F78-s2}{§ 2}, we get the formula
\[\sum\limits_{\beta} b_\beta \varepsilon_\lambda^\beta = -b_n \varepsilon_\lambda^n.\]

Consequently the equation\FA{q-F78-4-8}
\[a_{\beta-\alpha} = \sum\limits_{\varkappa,\lambda} r_{\varkappa\lambda} \varepsilon_\varkappa^{-\alpha} \varepsilon_\lambda^\beta \qquad (\alpha, \beta = 0, 1, \cdots n-1)\tag{8.}\]
also holds for \(\beta = n\) (and \(\alpha = 0,\penalty300  1,\penalty300  \cdots n-1\)). From the complex conjugate equations it follows that it also holds for \(\alpha = n\) (and \(\beta = 0,\penalty300  1,\penalty300  \cdots n-1,\penalty300  n\)). Thus in each of the \(n^2\) equations \Go{en-q-F78-4-8}{(8.)}, even those in which \(\alpha\) or \(\beta\) equals \(n-1\), we can replace \(\alpha\) and \(\beta\) by \(\alpha+1\) and \(\beta+1\), and so get
\[a_{\beta-\alpha} = \sum\limits_{\varkappa,\lambda} s_{\varkappa\lambda} \varepsilon_\varkappa^{-\alpha} \varepsilon_\lambda^\beta,\]
where
\[s_{\varkappa\lambda} = \varepsilon_\varkappa^{-1} \varepsilon_\lambda r_{\varkappa\lambda}.\]
\NFolio{F78}{27}But since the \(n^2\) quantities \(r_{\varkappa\lambda}\) are completely determined by the \(n^2\) equations \Go{en-q-F78-4-8}{(8.)}, we have \(s_{\varkappa\lambda} = r_{\varkappa\lambda}\) and hence, if \(\varkappa\) differs from \(\lambda\), \(r_{\varkappa\lambda} = 0\). Thus
\[a_{\beta-\alpha} = \sum\limits_{\varkappa} r_\varkappa \varepsilon_\varkappa^{\beta-\alpha} \qquad (\alpha, \beta = 0, 1, \cdots n-1, n). \tag{9.}\]

\Head{\SecMark{F78-s5}{§ 5}§ 5.}
As Mr. \textsc{Fischer} found, the \textsc{Hermitian} form \(\varphi\) can be transformed into a real recurrent form by a substitution independent of the coefficients of \(\varphi\): Let \(p\) and \(q\) be two constants and \(\varepsilon\) a variable. Comparing coefficients in the formula\FA{q-F78-5-1}
\[\sum x_\alpha \varepsilon^\alpha = \sum (p + \bar{p} \varepsilon)^{n-1-\beta} (q + \bar{q} \varepsilon)^\beta y_\beta,\tag{1.}\]
we express \(x_0,\penalty300  x_1,\penalty300  \cdots x_{n-1}\) as linear functions of \(y_0,\penalty300  y_1,\penalty300  \cdots y_{n-1}\). If we put
\[\vartheta = \frac{q + \bar{q} \varepsilon}{p + \bar{p} \varepsilon}, \quad \varepsilon = \frac{p \vartheta - q}{\bar{q} - \bar{p} \vartheta}, \tag{2.}\]
the formula
\[(p \bar{q} - q \bar{p})^{n-1} \sum \vartheta^\beta y_\beta = \sum (\bar{q} - \bar{p} \vartheta)^{n-1-\alpha} (p \vartheta - q)^\alpha x_\alpha\tag{3.}\]
gives the inverse substitution, provided \(p \bar{q} - q \bar{p}\) does not vanish, that is, provided \(p : q\) is not real. Then
\[\begin{aligned} \varphi &= \sum a_{\beta-\alpha} \bar{x}_\alpha x_\beta = \sum\limits_{\varkappa} r_\varkappa (\sum\limits_{\alpha} \varepsilon_\varkappa^{-\alpha} \bar{x}_\alpha) (\sum\limits_{\beta} \varepsilon_\varkappa^\beta x_\beta) \\ &= \sum r_\varkappa (\bar{p} + p \bar{\varepsilon}_\varkappa)^{n-1-\alpha} (\bar{q} + q \bar{\varepsilon}_\varkappa)^\alpha \bar{y}_\alpha (p + \bar{p} \varepsilon_\varkappa)^{n-1-\beta} (q + \bar{q} \varepsilon_\varkappa)^\beta y_\beta \\ &= \sum r_\varkappa \bar{\varepsilon}_\varkappa^{n-1} (p + \bar{p} \varepsilon_\varkappa)^{2n-2-\alpha-\beta} (q + \bar{q} \varepsilon_\varkappa)^{\alpha+\beta} \bar{y}_\alpha y_\beta, \end{aligned}\]
or, if we put
\[c_\lambda = \sum\limits_{\varkappa} r_\varkappa \bar{\varepsilon}_\varkappa^{n-1} (p + \bar{p} \varepsilon_\varkappa)^{2n-2-\lambda} (q + \bar{q} \varepsilon_\varkappa)^\lambda \qquad (\lambda = 0, 1, \cdots 2n-2, 2n-1),\tag{4.}\]
\[\varphi = \sum a_{\beta-\alpha} \bar{x}_\alpha x_\beta = \sum c_{\alpha+\beta} \bar{y}_\alpha y_\beta. \tag{5.}\]

Here \(c_\lambda = \bar{c}_\lambda\) is real, and if none of the quantities \(p + \bar{p} \varepsilon_\varkappa\) vanishes,
\[c_\lambda x - c_{\lambda+1} = \sum\limits_{\varkappa} r_\varkappa \bar{\varepsilon}_\varkappa^{n-1} (p + \bar{p} \varepsilon_\varkappa)^{2n-2-\lambda} (q + \bar{q} \varepsilon_\varkappa)^\lambda \left( x - \frac{q + \bar{q} \varepsilon_\varkappa}{p + \bar{p} \varepsilon_\varkappa} \right).\]
Thus the roots of the equation
\[| c_{\alpha+\beta} x - c_{\alpha+\beta+1} | = 0\tag{6.}\]
\NFolio{F78}{28}are the real quantities
\[\vartheta_\varkappa = \frac{q+\bar{q}\varepsilon_\varkappa}{p+\bar{p}\varepsilon_\varkappa}. \tag{7.}\]
For \(n = 2\) the transformation \Go{en-q-F78-5-1}{(1.)} reads\FA{q-F78-5-8}
\[x_0 = py_0 + qy_1, \quad x_1 = \bar{p}y_0 + \bar{q}y_1\tag{8.}\]
and for \(n = 3\) it reads
\[\begin{array}{rcccccc} x_0 = & p^2 & y_0 + & pq & y_1 + & q^2 & y_2 \\ x_1 = & 2p\bar{p} & y_0 + & (p\bar{q}+q\bar{p}) & y_1 + & 2q\bar{q} & y_2 \\ x_2 = & \bar{p}^2 & y_0 + & \bar{p}\bar{q} & y_1 + & \bar{q}^2 & y_2.\end{array}\]
In general, in the terminology introduced by Mr. \textsc{Hurwitz}, it is the \((n-1)\)th power transformation of \Go{en-q-F78-5-8}{(8.)}. If \(y_0,\penalty300  y_1,\penalty300  \cdots y_{n-1}\) are real, then \(x_\alpha\) and \(x_{n-1-\alpha}\) are complex conjugates (\textsc{Fischer}, \Go{en-F78-s7}{§ 7}).

\Head{\SecMark{F78-s6}{§ 6}§ 6.}
The proof given in \Go{en-F78-s4}{§ 4} comes from the properties of the matrix \(Px-Q\), where
\[P = (a_{\beta-\alpha}), \qquad Q = (a_{\beta-\alpha+1}).\]
In its place Mr. \textsc{Schur} uses the equivalent matrix
\[P^{-1}(Px-Q) = Ex-L.\]
He discovered that the substitution \(L = P^{-1}Q\) transforms the positive form \(P\) (or \(\varphi\)) into itself,
\[\bar{L}'PL = P. \tag{1.}\]
For this relation, or
\[\bar{Q}'P^{-1}Q = P,\tag{2.}\]
I will give a proof based on a general theorem about the submatrices of a matrix.

In the matrix of degree \(m\)
\[M = (a_{\mu\nu}) \qquad (\mu, \nu = 1, 2, \cdots m),\]
I choose \(n(<m)\) rows with indices \(\varrho_1,\penalty300  \varrho_2,\penalty300  \cdots \varrho_n\) and \(n\) columns \(\sigma_1,\penalty300  \sigma_2,\penalty300  \cdots \sigma_n\). I denote the submatrix of degree \(n\) formed from the elements they have in common by
\[V = (v_{\varkappa\lambda}) = a\left(\begin{array}{ccc} \varrho_1 & \cdots & \varrho_n \\ \sigma_1 & \cdots & \sigma_n \end{array}\right),\]
so that
\[v_{\varkappa\lambda} = a_{\varrho_\varkappa, \sigma_\lambda} \qquad (\varkappa, \lambda = 1, 2, \cdots n).\]
Let
\[\begin{aligned} P &= (p_{\varkappa\lambda}) = a\left(\begin{array}{ccc} \alpha_1 & \cdots & \alpha_n \\ \gamma_1 & \cdots & \gamma_n \end{array}\right), & Q &= (q_{\varkappa\lambda}) = a\left(\begin{array}{ccc} \alpha_1 & \cdots & \alpha_n \\ \delta_1 & \cdots & \delta_n \end{array}\right), \\ R &= (r_{\varkappa\lambda}) = a\left(\begin{array}{ccc} \beta_1 & \cdots & \beta_n \\ \gamma_1 & \cdots & \gamma_n \end{array}\right), & S &= (s_{\varkappa\lambda}) = a\left(\begin{array}{ccc} \beta_1 & \cdots & \beta_n \\ \delta_1 & \cdots & \delta_n \end{array}\right). \end{aligned}\]
\NFolio{F78}{29}If \(n\) is the rank of the matrix \(M\), the determinants of these four matrices satisfy the familiar relation
\[|P|:|Q| = |R|:|S|.\]
Provided that one of them, say \(|P|\), is nonzero, there is an analogous relation between the matrices themselves.

The rank of a matrix is unchanged if we interchange rows or columns, or write a row or column more than once. Hence the matrix of degree \(2n\)
\[\begin{array}{cc} P & Q \\ R & S\end{array}\]
also has rank \(n\). Consequently, for the determinant of order \((n+1)\) we have
\[\begin{vmatrix} p_{11} & \cdots & p_{1n} & q_{1\beta} \\ \dots & \dots & \dots & \dots \\ p_{n1} & \cdots & p_{nn} & q_{n\beta} \\ r_{\alpha 1} & \cdots & r_{\alpha n} & s_{\alpha\beta} \end{vmatrix} = 0.\]

If we put \(P^{-1} = (t_{\varkappa\lambda})\) and expand this determinant by the elements of the last row and column, we get
\[s_{\alpha\beta} = \sum\limits_{\varkappa, \lambda} r_{\alpha\varkappa} t_{\varkappa\lambda} q_{\lambda\beta}\]
or\FA{q-F78-6-3}
\[RP^{-1}Q = S. \tag{3.}\]

We can also reach this result by using two linear substitutions
\[u_\lambda = \sum\limits_{\mu} g_{\mu\lambda} x_\mu, \quad v_\lambda = \sum\limits_{\nu} h_{\lambda\nu} y_\nu \qquad (\lambda = 1, 2 \cdots n)\]
to transform the bilinear form \(\sum a_{\mu\nu} x_\mu y_\nu\) into \(\sum u_\lambda v_\lambda\). If we put
\[\begin{aligned} g\left(\begin{array}{ccc} \alpha_1 & \cdots & \alpha_n \\ 1 & \cdots & n \end{array}\right) &= A, & g\left(\begin{array}{ccc} \beta_1 & \cdots & \beta_n \\ 1 & \cdots & n \end{array}\right) &= B, \\ h\left(\begin{array}{ccc} 1 & \cdots & n \\ \gamma_1 & \cdots & \gamma_n \end{array}\right) &= C, & h\left(\begin{array}{ccc} 1 & \cdots & n \\ \delta_1 & \cdots & \delta_n \end{array}\right) &= D, \end{aligned}\]
then
\[\begin{aligned} P &= AC, & Q &= AD, \\ R &= BC, & S &= BD. \end{aligned}\]

In the case considered here, \(m = n+1\) and
\[\begin{aligned} P &= (a_{\beta-\alpha}), & Q &= (a_{(\beta+1)-\alpha}), \\ R &= (a_{\beta-(\alpha+1)}) = \bar{Q}', & S &= (a_{(\beta+1)-(\alpha+1)}) = P,\end{aligned}\]
and hence
\[\bar{Q}'P^{-1}Q = P. \tag{2.}\]

\NFolio{F78}{30}If \(\varkappa\) is a positive or negative number, and \(P_\varkappa\) is formed from \(P\) by replacing each \(a_\lambda\) by \(a_{\lambda+\varkappa}\), then \(Q = P_1\), \(R = P_{-1}\), and \(P^{-1}P_{-1} = L^{-1}\) is the reciprocal matrix of \(P^{-1}P_1 = L\). More generally,
\[P^{-1}P_\varkappa = (P^{-1}P_1)^\varkappa. \tag{4.}\]

For \(n = 4\), for example, the matrices \(L\) and \(L^{-1}\) are
\[L = \left(\begin{array}{cccc} 0 & 0 & 0 & -b_0:b_4 \\ 1 & 0 & 0 & -b_1:b_4 \\ 0 & 1 & 0 & -b_2:b_4 \\ 0 & 0 & 1 & -b_3:b_4 \end{array}\right), \qquad L^{-1} = \left(\begin{array}{cccc} -b_1:b_0 & 1 & 0 & 0 \\ -b_2:b_0 & 0 & 1 & 0 \\ -b_3:b_0 & 0 & 0 & 1 \\ -b_4:b_0 & 0 & 0 & 0 \end{array}\right).\]

\Head{\SecMark{F78-s7}{§ 7}§ 7.}
Finally I want to show how to derive \textsc{Kronecker}'s identity from relation \Go{en-q-F78-6-3}{(3.)} of \Go{en-F78-s6}{§ 6},
\[RP^{-1}Q = S, \quad QS^{-1}R = P.\]
If, under the hypotheses of \Go{en-F78-s1}{§ 1},
\[P = (a_{\beta-\alpha}), \quad Q = (a_{\beta-\alpha+1}), \quad R = (a_{\beta-\alpha-1}),\]
then, since \(S = P\),
\[RP^{-1}Q = QP^{-1}R = P.\]
Now we have identically
\[(Ey-L)^{-1} - (Ex-L)^{-1} = (x-y)\left((Ex-L)(Ey-L)\right)^{-1}\]
or
\[(L^{-1}y-E)^{-1} - (L^{-1}x-E)^{-1} = (x-y)(L^{-1}xy - E(x+y) + L)^{-1},\]
and if we put
\[L = P^{-1}Q, \quad L^{-1} = P^{-1}R,\]
this becomes\FA{q-F78-7-1}
\[(Ry-P)^{-1} - (Rx-P)^{-1} = -(x-y)\left(P(x+y) - Q - Rxy\right)^{-1}. \tag{1.}\]
We get the matrix \(V^{-1}\) by dividing the adjoint matrix of \(V\) by the determinant of \(V\). Thus if
\[F(x) = |Px-Q| = |Rx-P|\,|L| = |P|\,|Ex-L|,\]
every element of \((Rx-P)^{-1}\) has the form \(G(x):F(x)\), where \(G\) is a polynomial of degree \((n-1)\). The determinant of
\[P(x+y) - Q - Rxy = -R(Ex-L)(Ey-L)\]
is equal to \(F(x)F(y)\) up to a constant factor.

\NFolio{F78}{31}In its adjoint matrix the last element of the last row is, by \Go{en-q-F78-1-7}{(7.)} of \Go{en-F78-s1}{§ 1}, \(H(x, y)\). If we determine the same element on the left-hand side of equation \Go{en-q-F78-7-1}{(1.)}, we get a relation of the form
\[\frac{G(y)}{F(y)} - \frac{G(x)}{F(x)} = \frac{A(x-y)H(x, y)}{F(x)F(y)}.\]
We get an expression for \(G(x)\) by comparing the coefficients of \(y^n\) on the two sides of the formula
\[F(x)G(y) - F(y)G(x) = A(x-y)H(x, y).\tag{2.}\]

\UnitStart{F79}{1}{1912b. Matrices with Nonnegative Elements}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1912, pp.~456–477}
\NFolio{F79}{456}\ChapTitle{On Matrices with Nonnegative Elements}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
In my papers \emph{\Go{en-F65}{Über Matrizen aus positiven Elementen}}, Sitzungsberichte 1908 and 1909, which I will cite here as \emph{P. M.}, I developed the properties of positive matrices and carried them over, by limit arguments and with the necessary modifications, to nonnegative ones. But the latter call for a far more thorough investigation, and I was led to it by the problem treated in \Go{en-F79-s11}{§ 11}.

A nonnegative matrix \(A\) that is \emph{indecomposable} has almost all its properties in common with positive matrices (\Go{en-F79-s5}{§ 5}). There is just this difference: if \(r\) is the largest positive root, or maximal root, of its characteristic equation \(\varphi(s) = 0\), the absolute value of another root can never be \(> r\), but it can be \(= r\). Each of the \(k\) roots \(r,\penalty300  r',\penalty300  r'',\penalty300  \cdots\) with absolute value \(r\) is simple, and their ratios, \(1,\penalty300  \frac{r'}{r},\penalty300  \frac{r''}{r},\penalty300  \cdots\), are the \(k\) roots of the equation \(\varrho^k = 1\).

If \(k = 1\), I call the matrix \(A\) \emph{primitive}; if \(k > 1\), \emph{imprimitive}. Every power of a primitive matrix is again primitive; some power, and every one after it, is positive.

If \(A\) is imprimitive, then \(A^m\) consists of \(d\) indecomposable \emph{parts}, where \(d\) is the greatest common divisor of \(m\) and \(k\), and \(A^m\) decomposes \emph{completely}. The characteristic functions of the submatrices differ from one another only by powers of \(s\).

The matrix \(A^k\) is the lowest power of \(A\) all of whose indecomposable parts are primitive. The number of these parts is equal to the exponent \(k\). If
\[\psi(s) = s^m + a_1 s^{m-1} + a_2 s^{m-2} + \cdots + a_m\]
is the characteristic function of one of these \(k\) parts, then
\[\varphi(s) = s^n + a_1 s^{n-k} + a_2 s^{n-2k} + \cdots + a_m s^{n-mk} = s^{n-mk} \psi(s^k)\]
is that of \(A\). The maximal root \(r^k\) of the equation \(\psi(s) = 0\) is greater in absolute value than every other root.

\NFolio{F79}{457}In \Go{en-F79-s11}{§ 11} I extend the investigation to decomposable matrices, and in \Go{en-F79-s12}{§ 12} I show that such a matrix can be decomposed into indecomposable parts in only one way. This leads to the remarkable theorem on determinants:

I. \emph{Let the elements of a determinant of order \(n\) be \(n^2\) independent variables. Set some of them equal to zero, but in such a way that the determinant does not vanish identically. It then remains an irreducible function, except when for some value \(m < n\) all the elements common to \(m\) rows and \(n - m\) columns vanish.}

\Head{\SecMark{F79-s1}{§ 1}§ 1.}
If the matrix of degree \(n\) satisfies \(A > 0\), and if \(q_m\) \((m \leq n)\) is the maximal root of the equation
\[A_m(s) = \begin{vmatrix} -a_{11} + s & \cdots & -a_{1m} \\ \cdot & \cdots & \cdot \\ -a_{m1} & \cdots & -a_{mm} + s \end{vmatrix} = 0,\]
then \(q_1 < q_2 < \cdots < q_n = r\) (\emph{P. M.} \Go{en-F65-s1}{§ 1}). If \(A\) is nonnegative, the same argument with a passage to the limit shows that
\[q_1 \leq q_2 \leq \cdots \leq q_n = r.\]
It follows, if \(A \geq 0\) and \(r\) is the maximal root of \(A\), that:

II. \emph{If a principal minor \(P(s)\) of \(A(s)\) vanishes at \(s = r\), then all principal minors of \(A(r)\) containing \(P(r)\) vanish too. But if \(P(r) > 0\), then all principal minors of \(P(r)\) of every order are positive as well.}

If \(A > 0\), the \(n\) linear equations\FA{q-F79-1-1}
\[a_{\varkappa 1} x_1 + \cdots + a_{\varkappa n} x_n = r x_\varkappa \qquad (\varkappa = 1, 2, \cdots n)\tag{1.}\]
have only one solution apart from a common factor, and this can be chosen so that the values of the unknowns are all positive. But even if \(A \geq 0\), these equations can always be satisfied by values that are all nonnegative and not all zero. For since their determinant \(A(r) = 0\), one of the equations, say the \(\alpha\)th, follows from the other \(n - 1\) and can therefore be dropped. Let the remaining ones be (cf. \emph{P. M.} \Go{en-F65-s1}{§ 1})
\[\begin{array}{cccc} -(a_{\beta\beta} - r) x_\beta - & \cdots & - a_{\beta\nu} x_\nu = & a_{\beta\alpha} x_\alpha, \\ \cdot & \cdots & \cdot & \cdot \\ -a_{\nu\beta} x_\beta - & \cdots & - (a_{\nu\nu} - r) x_\nu = & a_{\nu\alpha} x_\alpha. \end{array}\]

If \(B(r)\) is their determinant and \(q\) is the maximal root of the equation \(B(s) = 0\), then \(q \leq r\). If \(q = r\), so that \(B(r) = 0\), set \(x_\alpha = 0\). We then get \(n - 1\) homogeneous linear \NFolio{F79}{458}equations in the \(n - 1\) unknowns \(x_\beta, \cdots x_\nu\), of the same kind as the \(n\) equations \Go{en-q-F79-1-1}{(1.)}. Since there are only \(n - 1\) of them, we can take the assertion as already proved for them.

But if \(q < r\), we have not only \(B(r) > 0\) for the determinant but also, as a passage to the limit shows, \(B_{\varkappa\lambda}(r) \geq 0\) for its minors. If we now set \(x_\alpha = 1\), we get
\[B(r) x_\beta = \sum\limits_{\tau} B_{\beta\tau}(r) a_{\tau\alpha}, \cdots \qquad B(r) x_\nu = \sum\limits_{\tau} B_{\nu\tau}(r) a_{\tau\alpha}.\]
Thus \(x_\beta \geq 0, \cdots x_\nu \geq 0\) and \(x_\alpha > 0\).

\Head{\SecMark{F79-s2}{§ 2}§ 2.}
I call a matrix or determinant whose degree or order is \(p + q\) \emph{decomposing} or \emph{decomposable} if all the elements vanish that are common to \(p\) rows and the \(q\) columns whose indices are \emph{complementary} to the indices of the \(p\) rows (that is, complete them to \(1,\penalty300  2,\penalty300  \cdots p + q\)). Thus none of the \(pq\) elements whose vanishing makes the matrix decomposable is a principal element \(a_{\lambda\lambda}\). Let, for example,
\[A = \begin{pmatrix} P & V \\ U & Q \end{pmatrix},\]
with \(P\) and \(Q\) matrices of degrees \(p\) and \(q\), \(V\) a matrix with \(p\) rows and \(q\) columns, and \(U\) a matrix with \(q\) rows and \(p\) columns. Then \(A\) \emph{decomposes} into the \emph{complementary parts} \(P\) and \(Q\) if \(U = 0\) or \(V = 0\). If \(U = 0\) and \(V = 0\), then \(A\) is said to be \emph{completely decomposable.}

The same is true if \(A\) can be brought to that form only after rearranging the rows and making the \emph{corresponding} rearrangement of the columns. Such a \emph{cogredient permutation} of the rows and columns, in which principal elements are interchanged only with one another and conjugate elements remain conjugate, is always what is meant below by \emph{rearranging the rows and columns} of a matrix.

Either of the two \emph{parts} or \emph{submatrices} may be further decomposable. Thus the matrix of the determinant\FA{q-F79-2-1}
\[\begin{vmatrix} P & 0 & 0 \\ U & Q & V \\ W & 0 & R \end{vmatrix} = |P|\,|Q|\,|R|\tag{1.}\]
decomposes into the three parts \(P\), \(Q\), and \(R\); in each of the parts that can be decomposed further, the vanishing matrices may lie on either the left or the right of the diagonal. By rearranging the rows and columns we can bring the matrix to the forms
\[\begin{array}{ccc} P & 0 & 0 \\ W & R & 0 \\ U & V & Q \end{array} \qquad \begin{array}{ccc} Q & V & U \\ 0 & R & W \\ 0 & 0 & P.\end{array}\]
\NFolio{F79}{459}Without loss of generality, we can therefore include in the definition of decomposability the condition that the elements whose vanishing makes the matrix decompose all lie to the right of the diagonal, or all to the left.

\Head{\SecMark{F79-s3}{§ 3}§ 3.}
If \(A\) is a nonnegative matrix, as it always is below, and the determinant \(A(s)\) decomposes into the parts \(P(s),\penalty300  Q(s),\penalty300  R(s),\penalty300  \cdots\), then one of these factors, and hence a principal minor of \(A(s)\), must vanish at \(s = r\). Conversely, we have the theorem:

III. \emph{If a principal minor \(P\) of \(A(r)\) vanishes, then \(A(r)\) decomposes. If, in addition, no principal minor of \(P\) vanishes, then \(P\) is one of the indecomposable parts of \(A(r)\).}

Let \(P = A_m(r)\), let \(P_{\varkappa\lambda}\) \((\varkappa,\penalty300  \lambda = 1,\penalty300  2,\penalty300  \cdots m)\) be the minors of order \((m - 1)\) of \(P\), and let \(P_{\varkappa\varkappa} > 0\) in every case. If \(P = 0\), then \(P_{\varkappa\lambda} P_{\lambda\varkappa} = P_{\varkappa\varkappa} P_{\lambda\lambda}\), so we cannot have \(P_{\varkappa\lambda} = 0\), and hence \(P_{\varkappa\lambda} > 0\).

Hence the \(m\) linear equations
\[a_{1\varkappa} y_1 + \cdots + a_{m\varkappa} y_m = r y_\varkappa \qquad (\varkappa = 1, 2, \cdots m)\]
can be satisfied by values that are all positive. If \(Y\) is a matrix with just the one row \(y_1,\penalty300  y_2,\penalty300  \cdots y_m\), we can write these equations in the form \(YP = 0\), where \(P\) now denotes the matrix of the determinant \(A_m(r)\). Likewise we can write the \(n\) equations\FA{q-F79-3-1}
\[a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n = r x_\alpha \qquad (\alpha = 1, 2, \cdots n)\tag{1.}\]
in the form \(AX = rX\), if \(X\) is a matrix with just one column, in which the \(n\) nonnegative quantities \(x_1,\penalty300  x_2,\penalty300  \cdots x_n\) stand one below another. We split \(X\) into \(U\) and \(Z\), with \(U\) containing the quantities \(x_1, \cdots x_m\) and \(Z\) the quantities \(x_{m+1}, \cdots x_n\). If
\[rE - A = \begin{pmatrix} P & L \\ M & N \end{pmatrix},\]
equations \Go{en-q-F79-3-1}{(1.)} take the form
\[\begin{aligned} PU + LZ &= 0, \\ MU + NZ &= 0.\end{aligned}\]
Then \(Y(PU + LZ) = 0\), so since \(YP = 0\), we have \(Y(LZ) = 0\), and since \(Y > 0\) and \(LZ \leq 0\), we have \(LZ = 0\), and hence \(PU = 0\) as well.

If \(x_{m+1}, \cdots x_n\) are all positive, so that \(Z > 0\), then \(L = 0\), since the elements of \(L\) are all negative or zero. (The same holds for \(M\), but not for the matrices \(P\) and \(N\) on the diagonal.)

If, on the other hand, \(x_{m+1}, \cdots x_n\) are all zero, so that \(Z = 0\), then \(x_1, \cdots x_m\) are not all zero and satisfy the equation \(PU = 0\). But \NFolio{F79}{460}since this equation has only one solution, \(U > 0\) (because the quantities \(P_{\varkappa\lambda}\) are all \(> 0\)). Now \(MU + NZ = 0\), and since \(Z = 0\) and \(U > 0\), we have \(M = 0\).

But if \(L = 0\) or \(M = 0\), then \(A(r)\) decomposes into two parts, one of which is \(P\).

Finally, suppose some of the quantities \(x_{m+1}, \cdots x_n\) are zero and the others positive. Then \(Z\) consists of two parts \(V\) and \(W\), with \(V = 0\) and \(W > 0\). If we partition \(L,\penalty300  M,\penalty300  N\) to match, then after a suitable rearrangement of the rows and columns we have
\[rE - A = \begin{pmatrix} P & Q & R \\ P' & Q' & R' \\ P'' & Q'' & R'' \end{pmatrix},\]
and equations \Go{en-q-F79-3-1}{(1.)} take the form
\[\begin{aligned} P\ U + Q\ V + R\ W &= 0, \\ P'\,U + Q'\,V + R'\,W &= 0, \\ P''U + Q''V + R''W &= 0. \end{aligned}\]
As shown above, the first splits into \(PU = 0\) and \(QV + RW = 0\). But since \(V = 0\) and \(W > 0\), we have \(R = 0\).

Since \(V = 0\), the second equation reads \(P'U + R'W = 0\). Since \(P' \leq 0\), \(R' \leq 0\) and \(U \geq 0\), \(W > 0\), we must have \(P'U = 0\) and \(R'W = 0\) separately, and hence \(R' = 0\).

Thus \(R = 0\) and \(R' = 0\), and consequently \(A(r)\) decomposes into \(|R''|\) and
\[T(r) = \begin{vmatrix} P & Q \\ P' & Q' \end{vmatrix}.\]

Since the matrix of this determinant contains \(P\) and is contained in \(rE - A\), Theorem II in \Go{en-F79-s1}{§ 1} tells us that \(r\) is the maximal root of the equation \(T(s) = 0\). The principal minor \(P\) of order \(m\) vanishes in \(T(r)\). Finally, the order of \(T(r)\) is less than that of \(A(r)\). We can therefore take the theorem we are proving as already established for \(T(r)\). Thus \(T(r)\) decomposes into parts, one of which is \(P\), and consequently the same holds for \(A(r)\).

\Head{\SecMark{F79-s4}{§ 4}§ 4.}
If \(A\) is indecomposable, none of the quantities \(A_{\alpha\alpha}(r)\) vanishes, and so \(r\) is a simple root of the characteristic equation \(\varphi(s) = 0\). Conversely, if no principal minor of order \((n-1)\) of \(A(r)\) vanishes, then \(A\) is indecomposable. Since \(A_{\alpha\beta}(r) A_{\beta\alpha}(r) = A_{\alpha\alpha}(r) A_{\beta\beta}(r)\), we also have \(A_{\alpha\beta}(r) > 0\). (If \(A_{\alpha\alpha}(r) = 0\) but \(A_{\beta\beta}(r) > 0\), then \(A_{\alpha\beta}(s) A_{\beta\alpha}(s)\) vanishes identically.)

\NFolio{F79}{461}The adjoint matrix \(B\) of \(rE - A\) is therefore positive. This gives a theorem analogous to \textsc{Maschke}'s theorem in group theory. For if
\[\varphi(r, s) = \frac{\varphi(r) - \varphi(s)}{r - s},\]
then\FA{q-F79-4-1}
\[B = \varphi(r, A)\tag{1.}\]
is a polynomial in \(A\), a linear combination of \(A^0,\penalty300  A^1,\penalty300  \cdots A^{n-1}\). Let the elements of \(A^k\) be \(a^{(k)}_{\alpha\beta}\).

IV. \emph{In an indecomposable matrix there is no choice of indices for which the \(n\) quantities}
\[a^{(0)}_{\alpha\beta}, \quad a^{(1)}_{\alpha\beta}, \quad a^{(2)}_{\alpha\beta}, \cdots \quad a^{(n-1)}_{\alpha\beta}\]
\emph{all vanish (the identity \(A_{\alpha\beta}(s) = 0\) cannot hold).}

For otherwise we would also have \(b_{\alpha\beta} = 0\) for that element, whereas \(b_{\alpha\beta} = A_{\alpha\beta}(r) > 0\). But in a decomposable matrix we can choose \(\alpha\) and \(\beta\) so that \(a^{(k)}_{\alpha\beta}\) vanishes for every value of \(k\) (so that \(A_{\alpha\beta}(s)\) vanishes identically). For if
\[A = \begin{pmatrix} P & 0 \\ L & Q \end{pmatrix},\]
then
\[A^k = \begin{pmatrix} P^k & 0 \\ L_k & Q^k \end{pmatrix}.\]

Each of the indecomposable parts \(P(s),\penalty300  Q(s),\penalty300  R(s),\penalty300  \cdots\) of \(A(s)\) that becomes zero at \(s = r\) vanishes only to first order. It follows:

V. \emph{For the maximal root \(r\) of the equation \(A(s) = 0\) to have multiplicity \(k\), it is necessary and sufficient that exactly \(k\) of the indecomposable parts of \(A(s)\) vanish at \(s = r\).}

From this we readily conclude:

VI. \emph{If the maximal root \(r\) of the equation \(A(s) = 0\) is multiple, then either it is equal to the greatest of the principal elements \(a_{\alpha\alpha}\), or in every principal minor of order \((n-1)\) a principal minor of order \((n-2)\) vanishes at \(s = r\).}

In particular, if \(r = 0\), the principal minors of every order of \(A\) vanish, and hence \(A\) decomposes into \(n\) parts of degree one. If, for example, \(n = 4\), then any matrix of degree four can be brought to the form
\[\begin{array}{cccc} 0 & 0 & 0 & 0 \\ a_{21} & 0 & 0 & 0 \\ a_{31} & a_{32} & 0 & 0 \\ a_{41} & a_{42} & a_{43} & 0\end{array}\]
\NFolio{F79}{462}by rearranging the rows and columns, provided the cyclic products all vanish:
\[a_{\alpha\alpha} = 0, \quad a_{\alpha\beta} a_{\beta\alpha} = 0, \quad a_{\alpha\beta} a_{\beta\gamma} a_{\gamma\alpha} = 0, \quad a_{\alpha\beta} a_{\beta\gamma} a_{\gamma\delta} a_{\delta\alpha} = 0.\]

\Head{\SecMark{F79-s5}{§ 5}§ 5.}
If \(q\) is the maximal root of the equation \(A_{\alpha\alpha}(s) = 0\), then \(q \leq r\). Thus if \(s > r\), then \(s > q\) as well, and hence \(A_{\alpha\alpha}(s) > 0\). If \(p\) has the same meaning as in \emph{P. M.} \Go{en-F65-s1}{§ 1}, we have the following theorem:

VII. \emph{If \(A_{\alpha\beta}(s)\) \((\alpha \neq \beta)\) is zero for some value \(s > r\) (or even just \(s > p\)), then \(A_{\alpha\beta}(s)\) vanishes identically.}

For let \(s_0 > p\) be such a value. Since \(A_{\alpha\beta}(s) \geq 0\) for all nearby values, the derivative \(A'_{\alpha\beta}(s)\) also vanishes at \(s = s_0\). But now
\[-A_{\alpha\beta}(s) = \begin{vmatrix} -a_{\alpha\beta} & -a_{\alpha\gamma} & \cdots & -a_{\alpha\nu} \\ -a_{\gamma\beta} & -a_{\gamma\gamma} + s & \cdots & -a_{\gamma\nu} \\ . & . & \cdots & . \\ -a_{\nu\beta} & -a_{\nu\gamma} & \cdots & -a_{\nu\nu} + s \end{vmatrix}.\]
Hence \(A'_{\alpha\beta}(s)\) is a sum of \(n - 2\) determinants of order \((n-2)\), \(A_\gamma(s) + \cdots + A_\nu(s)\), which stand in the same relation to the principal minors \(A_{\gamma\gamma}(s), \cdots A_{\nu\nu}(s)\) as \(A_{\alpha\beta}(s)\) does to \(A(s)\). If \(p_\gamma\) has the same meaning for \(A_{\gamma\gamma}(s)\) as \(p\) has for \(A(s)\), then \(p_\gamma \leq p\). Thus if \(s > p\), then \(s > p_\gamma\) too. Consequently \(A_\gamma(s) \geq 0\), so at \(s = s_0\) each of the determinants \(A_\gamma(s), \cdots A_\nu(s)\) vanishes, and each together with its derivative. This shows that all derivatives of \(A_{\alpha\beta}(s)\) vanish at \(s = s_0\), and so the function vanishes identically.

But now
\[A(s)\,C(s) = A_{\alpha\alpha}(s) A_{\beta\beta}(s) - A_{\alpha\beta}(s) A_{\beta\alpha}(s).\]
Thus if the identity \(A_{\alpha\beta}(s) = 0\) holds, or even if merely \(A_{\alpha\beta}(r) = 0\), one of the two quantities \(A_{\alpha\alpha}(r)\) or \(A_{\beta\beta}(r)\) vanishes, and hence \(A\) is decomposable.

VIII. \emph{If \(A\) is indecomposable, then the minors \(A_{\alpha\beta}(s)\) are positive for every value \(s \geq r\).}

Thus a \emph{nonnegative indecomposable} matrix has most of the properties of a \emph{positive} matrix: The maximal root \(r\) of the equation \(A(s) = 0\) is simple, and the minors of order \((n-1)\) and the principal minors of every order of \(A(s)\) are positive, provided \(s \geq r\).

But if \(r'\) is any root other than \(r\), then \(r \geq |r'|\) always, but not necessarily \(r > |r'|\). I call an indecomposable \NFolio{F79}{463}nonnegative matrix \emph{primitive} if its maximal root is greater in absolute value than every other root, and \emph{imprimitive} if it is equal to the absolute value of some other root.

\Head{\SecMark{F79-s6}{§ 6}§ 6.}
IX. \emph{Some power of every primitive matrix is positive. If \(A^p\) is the lowest such power, then all those that follow, \(A^{p+1},\penalty300  A^{p+2},\penalty300  \cdots\), are positive too. Conversely, a matrix is primitive if one of its powers is positive.}

If \(A^p\) is positive, then \(A\) is indecomposable. Otherwise every power of \(A\) would be decomposable too and would contain vanishing elements. Moreover, \(r^p > |r'^p|\) always, and hence \(r > |r'|\). Consequently \(A\) is primitive. Mr. \textsc{Perron} already made this observation at the end of his paper.

If \(P\) is any positive matrix and \(A\) an indecomposable one, then \(PA = Q\) is also positive. For if \(q_{\alpha\beta} = \sum p_{\alpha\lambda} a_{\lambda\beta} = 0\), then \(a_{1\beta} = \cdots = a_{n\beta} = 0\), so \(A\) would be decomposable. Hence \(QA = PA^2\) is positive too, and so on.

Conversely, if \(A\) has a simple root \(r\) that is greater in absolute value than any other root \(r'\), then (\emph{P. M.} \Go{en-F65-s3}{§ 3})
\[\lim \frac{a^{(k)}_{\alpha\beta}}{r^k} = \frac{A_{\alpha\beta}(r)}{\varphi'(r)} \qquad (k = \infty).\]
If \(A\) is indecomposable, the limit is positive by Theorem VIII. Hence, once \(k\) exceeds a certain bound, we must have \(a^{(k)}_{\alpha\beta} > 0\) for any two indices, and thus \(A^k > 0\).

But since the argument here uses limits, I will not use this result until I have also proved it algebraically.

X. \emph{In an imprimitive matrix all the principal elements are zero.}

Each element \(a^{(k)}_{\alpha\beta}\) of \(A^k\) is a sum of products of nonnegative quantities, and is therefore positive as soon as one of those products is positive. If \(a_{11} > 0\), then \(a^{(k)}_{11} > 0\) too, since it contains the term \(a^k_{11}\). By Theorem IV there is a number \(k < n\) for which \(a^{(k)}_{\alpha 1} > 0\). In \(A^{k+1} = A^k A\) we then also have \(a^{(k+1)}_{\alpha 1} > 0\), since it contains the term \(a^{(k)}_{\alpha 1} a_{11}\). If \(a^{(l)}_{1\beta} > 0\), then \(a^{(l+1)}_{1\beta}\) is also positive in \(A^{l+1} = AA^l\). So by \(k = l = n-1\) at the latest, the \(2n-1\) quantities
\[a^{(k)}_{\alpha 1} \quad , \quad a^{(k)}_{1\beta} \qquad (\alpha, \beta = 1, 2, \cdots n)\]
are all nonzero. Consequently in \(A^{k+l} = A^k A^l\) every element satisfies \(a^{(k+l)}_{\alpha\beta} > 0\), since it contains the term \(a^{(k)}_{\alpha 1} a^{(l)}_{1\beta}\). But if \(A^p > 0\), then \(A\) is primitive.

\NFolio{F79}{464}Conversely, if \(A\) is imprimitive, then \(a_{11},\penalty300  a_{22},\penalty300  \cdots a_{nn}\) must all vanish, or, what amounts to the same thing, their sum must satisfy
\[a_{11} + a_{22} + \cdots + a_{nn} = r + r_1 + \cdots + r_{n-1} = 0\tag{1.}\]
if we put
\[\varphi(s) = (s-r)(s-r_1) \cdots (s-r_{n-1}).\tag{2.}\]
Hence every power of an imprimitive matrix has vanishing elements. This is obvious if the matrix \(A^m\) is decomposable. But if it is indecomposable, it is imprimitive, because \(|r'^m| = r^m\), and then all the principal elements vanish.

XI. \emph{Every power of a primitive matrix is primitive. Conversely, if \(A, A^2 \cdots A^n\) are indecomposable, then \(A\) is primitive.}

Since the matrix \Go{en-q-F79-4-1}{(1.)} of \Go{en-F79-s4}{§ 4} is positive, so is the matrix \(BA\), which is a linear combination of \(A, A^2 \cdots A^n\). Hence the \(n\) quantities
\[a_{11}, a^{(2)}_{11} \cdots a^{(n)}_{11}\]
cannot all vanish. If \(a^{(m)}_{11} > 0\) and \(A\) is imprimitive, then \(A^m\) is decomposable. For if \(A^m\) were indecomposable, this matrix would be imprimitive, and we would have \(a^{(m)}_{11} = 0\).

Thus, conversely, if \(A,\penalty300  A^2,\penalty300  \cdots A^n\) are indecomposable, then \(A\) must be primitive.

The proof of the first half of Theorem XI, and the proof of Theorem IX, from which the former follows at once, rest on the following considerations.

\Head{\SecMark{F79-s7}{§ 7}§ 7.}
If \(A\) is indecomposable, the quantities \(A_{\alpha\beta}(r)\) are all positive. Hence the \(n\) linear equations\FA{q-F79-7-1}
\[a_{\alpha 1} x_1 + \cdots + a_{\alpha n} x_n = r x_\alpha \qquad (\alpha = 1, 2, \cdots n) \tag{1.}\]
have only one solution apart from a common factor, and \(x_1, \cdots x_n\) can all be taken positive. The same holds for the equations\FA{q-F79-7-2}
\[a_{1\beta} y_1 + \cdots + a_{n\beta} y_n = r y_\beta \qquad (\beta = 1, 2, \cdots n). \tag{2.}\]
Let us regard the \(n\) quantities \(y_1, \cdots y_n\) as a matrix \(Y\) with just one row. Likewise let \(X\) be the matrix in which \(x_1, \cdots x_n\) stand one below another in a column. Then \(X > 0\) and \(Y > 0\), and equations \Go{en-q-F79-7-1}{(1.)} and \Go{en-q-F79-7-2}{(2.)} read
\[AX = rX \quad , \quad YA = rY. \tag{3.}\]
Conversely, let \(Z\) be a matrix in which \(n\) quantities \(z_1, \cdots z_n\) stand in one column, all nonnegative and not all \NFolio{F79}{465}zero. If the \(n\) equations \(AZ = sZ\) hold, then first of all we must have \(\varphi(s) = 0\). Moreover,
\[YAZ = (YA)Z = rYZ = Y(AZ) = sYZ.\]
The matrix \(YZ\) is of degree one and consists of the quantity \(y_1 z_1 + \cdots + y_n z_n > 0\). Hence \(s = r\). The linear equations \(AX = sX\) or \(YA = sY\) can therefore have a solution whose elements are all nonnegative and not all zero only when \(s = r\), and then the unknowns are all positive.

Now suppose \(A\) is indecomposable but \(A^m\) is decomposable. After a suitable rearrangement of the rows and columns of \(A\), we can therefore write
\[A^m = \begin{array}{ccccc} R_{11} & 0 & 0 & 0 & . \\ R_{21} & R_{22} & 0 & 0 & . \\ R_{31} & R_{32} & R_{33} & 0 & . \\ R_{41} & R_{42} & R_{43} & R_{44} & . \\ . & . & . & . & \end{array}\]
where the submatrices \(R_{11},\penalty300  R_{22},\penalty300  \cdots\) are indecomposable and \(R_{\alpha\beta} = 0\) if \(\beta > \alpha\).

If we choose \(X\) and \(Y\) as above, then also
\[A^m X = r^m X, \quad YA^m = r^m Y.\]
Let \(m_\lambda\) be the degree of \(R_{\lambda\lambda}\), let \(X_1\) be the system of the first \(m_1\) of the quantities \(x_1, \cdots x_n\), \(X_2\) the system of the next \(m_2\), and so on. Then\FA{q-F79-7-4}
\[\sum\limits_{\beta} R_{\alpha\beta} X_\beta = s X_\alpha, \quad \sum\limits_{\alpha} Y_\alpha R_{\alpha\beta} = s Y_\beta, \tag{4.}\]
where \(s = r^m\). The first of these equations read\FA{q-F79-7-5}
\[R_{11} X_1 = s X_1\tag{5.}\]
and
\[\sum Y_\alpha R_{\alpha 1} = s Y_1, \quad \sum Y_\alpha R_{\alpha 1} X_1 = s Y_1 X_1,\]
so, since the first term of this sum is \(Y_1(R_{11} X_1) = s Y_1 X_1\), we have
\[Y_2 R_{21} X_1 + Y_3 R_{31} X_1 + Y_4 R_{41} X_1 + \cdots = 0,\]
and, since every term is \(\geq 0\), \(Y_2 R_{21} X_1 = 0\). If the matrix \(R_{21}\) consists of the quantities \(c_{\varkappa\lambda}\), then \(Y_2 R_{21} X_1\) consists of the single quantity \(\sum y_\varkappa c_{\varkappa\lambda} x_\lambda\). Since \(x_\lambda\) and \(y_\varkappa\) are positive, \(c_{\varkappa\lambda} = 0\), so
\[R_{21} = 0, \quad R_{31} = 0, \quad R_{41} = 0, \cdots.\]
Thus the second equations in \Go{en-q-F79-7-4}{(4.)} read\FA{q-F79-7-6}
\[R_{22} X_2 = s X_2\tag{6.}\]
and
\[\sum Y_\alpha R_{\alpha 2} = s Y_2, \quad \sum Y_\alpha R_{\alpha 2} X_2 = s Y_2 X_2.\]
\NFolio{F79}{466}Since \(R_{12} = 0\), the first term of this sum is \(Y_2 R_{22} X_2 = s Y_2 X_2\), and hence
\[R_{32} = 0, \quad R_{42} = 0, \quad R_{52} = 0, \cdots,\]
and in general \(R_{\alpha\beta} = 0\) if \(\alpha > \beta\). Thus
\[A^m = \begin{array}{cccc} R_{11} & 0 & 0 & \dots \\ 0 & R_{22} & 0 & \dots \\ 0 & 0 & R_{33} & \dots \\ \dots & \dots & \dots & \dots\end{array}\]
decomposes completely.

XII. \emph{If a power of an indecomposable matrix decomposes, then it is completely decomposable.}

Furthermore, equations \Go{en-q-F79-7-5}{(5.)} and \Go{en-q-F79-7-6}{(6.)} show that each of the indecomposable parts \(R_{\lambda\lambda}\) has the root \(r^m\).

Since \(r\) is a simple root of \(A\), this is possible only if \(A\) has a root \(r'\) different from \(r\) whose \(m\)th power is \(r'^m = r^m\). Consequently \(|r'| = r\) and \(A\) is imprimitive.

If, then, \(A\) is primitive, every power of \(A\) is indecomposable and hence, since \(|r'^m| < r^m\) always, primitive. Furthermore, as was shown above, there is a power \(A^m\) in which \(a_{11}^{(m)} > 0\). Since \(A^m\) is also indecomposable, the argument in the proof of Theorem X shows that some power of \(A^m\) is positive. This completes the proofs of Theorems IX and XI. The argument above gives one more result:

XIII. \emph{If \(A\) is a matrix that decomposes, and both the equations \(AX = rX\) and the equations \(YA = rY\) have a positive solution, then \(A\) decomposes completely, and every indecomposable part of \(A\) has maximal root \(r\).}

\Head{\SecMark{F79-s8}{§ 8}§ 8.}
If \(A\) is indecomposable, then by Theorem III the maximal root of the equation \(A_{\alpha\alpha}(s) = 0\) satisfies \(q < r\). If \(q'\) is any other root of this equation, then \(|q'| \leq q < r\). Suppose \(A\) is imprimitive and let
\[r, \quad r', \quad r'', \cdots\tag{1.}\]
be all the roots of \(A\) whose absolute value equals \(r\). Since \(|r'| > q\), \(A_{\alpha\alpha}(r')\) is nonzero, and since
\[A_{\alpha\beta}(r') A_{\beta\alpha}(r') = A_{\alpha\alpha}(r') A_{\beta\beta}(r'),\]
so is \(A_{\alpha\beta}(r')\). Hence the \(n\) linear equations
\[AZ = r'Z\]
have only one solution, and its elements \(z_1, \cdots z_n\) are all nonzero. But then \NFolio{F79}{467}also
\[A^m Z = r'^m Z,\]
and so
\[R_{11} Z_1 = r'^m Z_1, \quad R_{22} Z_2 = r'^m Z_2, \cdots.\]
Consequently each of the indecomposable parts \(R_{\lambda\lambda}\) has the roots\FA{q-F79-8-2}
\[r^m, \quad r'^m, \quad r''^m, \cdots. \tag{2.}\]
If these are not all equal to \(r^m\), then every part \(R_{\lambda\lambda}\) is imprimitive, and so some power of \(A^m\) decomposes into more parts than \(A^m\). Since the number of parts cannot be \(> n\), there must be a power \(A^m\) that decomposes entirely into primitive parts. Then \(r^m = r'^m = r''^m = \cdots\), and consequently\FA{q-F79-8-3}
\[1, \quad \frac{r'}{r}, \quad \frac{r''}{r}, \cdots\tag{3.}\]
are roots of the equation \(\varrho^m = 1\).

In each indecomposable part \(R_{\lambda\lambda}\) of \(A^m\), \(r^m\) is the largest positive root, so it is simple. The number of these parts is therefore equal to the number of quantities in \Go{en-q-F79-8-2}{(2.)} that are equal to \(r^m\). If we choose \(m\) so that the roots of unity \Go{en-q-F79-8-3}{(3.)} all satisfy the equation \(\varrho^m = 1\), then the quantities \Go{en-q-F79-8-2}{(2.)} are all equal to \(r^m\), and \(R_{\lambda\lambda}\) has no root other than \(r^m\) with absolute value \(r^m\) and is therefore primitive.

Thus the least exponent \(k\) for which \(A^k\) decomposes into parts \(R_{\lambda\lambda}\) that are all primitive is equal to the least exponent \(k\) for which the quantities \Go{en-q-F79-8-3}{(3.)} all satisfy the equation \(\varrho^k = 1\). If \(m\) is then not divisible by \(k\), the quantities \Go{en-q-F79-8-3}{(3.)} do not all satisfy the equation \(\varrho^m = 1\), the quantities \Go{en-q-F79-8-2}{(2.)} are not all equal to \(r^m\), every part \(R_{\lambda\lambda}\) of \(A^m\) is imprimitive, and the principal elements of \(R_{\lambda\lambda}\) are all zero.

So if \(m\) is not divisible by \(k\), the sum of the principal elements of \(A^m\)
\[s_m = r^m + r_1^m + \cdots + r_{n-1}^m = 0\]
vanishes. Hence \(c_m = 0\) as well, if
\[\varphi(s) = s^n + c_1 s^{n-1} + \cdots + c_n.\]
This follows from \textsc{Newton}'s formulas
\[s_m + c_1 s_{m-1} + \cdots + c_{m-1} s_1 + m c_m = 0.\]
For if this has already been proved for \(c_1, \cdots c_{m-1}\), then in each of the first \(m\) terms \(c_\varkappa s_\lambda\) either \(c_\varkappa = 0\) or \(s_\lambda = 0\), since \(\varkappa + \lambda = m\), so that \(\varkappa\) and \(\lambda\) cannot both be divisible by \(k\). Consequently \(c_m = 0\) as well. Thus
\[\varphi(s) = s^n + a_1 s^{n-k} + a_2 s^{n-2k} + \cdots. \tag{4.}\]
\NFolio{F79}{468}Hence if \(\varrho\) is any root of the equation \(\varrho^k = 1\), then \(r' = \varrho r\) is a root of the equation \(\varphi(s) = 0\). Moreover,
\[\varphi'(r') = \varrho^{n-1} \varphi'(r),\]
and so \(r'\), like \(r\), is a simple root. Thus the quantities \Go{en-q-F79-8-3}{(3.)} coincide with the \(k\) distinct roots of the equation \(\varrho^k = 1\), and their number is equal to \(k\).

XIV. \emph{Let the characteristic function of an indecomposable matrix \(A\) be}
\[\varphi(s) = s^n + a' s^{n'} + a'' s^{n''} + \cdots\]
\emph{where \(n > n' > n'' > \cdots\) and \(a',\penalty300  a'',\penalty300  \cdots\) are nonzero. Let \(k\) be the greatest common divisor of the differences \(n - n',\penalty300  n' - n'',\penalty300  \cdots\). If \(k = 1\), then \(A\) is primitive. But if \(k > 1\), then \(A\) is imprimitive, \(A^k\) is the lowest power of \(A\) that decomposes (completely) into parts that are all primitive, and the number of these parts is also equal to \(k\). If we put}
\[\varphi(s) = s^n + a_1 s^{n-k} + a_2 s^{n-2k} + \cdots + a_m s^{n-mk}, \; \psi(s) = s^m + a_1 s^{m-1} + a_2 s^{m-2} + \cdots + a_m\]
\emph{then the equation \(\psi(s) = 0\) has a positive root that is simple and greater in absolute value than every other root.}

The last part of this theorem shows most clearly how little the properties of positive matrices have to be modified to carry over to imprimitive matrices, while they hold for primitive matrices quite unchanged.

The number \(n - n' = h\) is the least number for which

\Center{the principal elements of \(A^h\)}
or

\Center{the cyclic products \(a_{\alpha\beta} a_{\beta\gamma} a_{\gamma\delta} \cdots a_{\vartheta\alpha}\) of \(h\) factors}
or

\Center{the principal minors of order \(h\) of \(A\)}
do not all vanish.

For any nonnegative matrix, each of these three conditions is equivalent to \(c_h\) being the first nonzero coefficient in \(\varphi(s) = s^n + c_1 s^{n-1} + c_2 s^{n-2} + \cdots\).

Now if \(A\) is indecomposable, it is primitive or imprimitive according as \(A^h\) is indecomposable or decomposable.

To illustrate these investigations with an example, let \(\varphi(s) = s^n - a\), where \(a\) is nonzero. Then \(s_1 = 0,\penalty300  s_2 = 0,\penalty300  \cdots s_{n-1} = 0\), but \(s_n\) is nonzero. Now
\[s_1 = \sum a_{\alpha\alpha}, \quad s_2 = \sum a_{\alpha\beta} a_{\beta\alpha}, \quad s_3 = \sum a_{\alpha\beta} a_{\beta\gamma} a_{\gamma\alpha}, \cdots.\]
Thus every cyclic product of fewer than \(n\) factors vanishes,
\[a_{\alpha\beta} a_{\beta\gamma} a_{\gamma\delta} \cdots a_{\vartheta\alpha} = 0,\]
\NFolio{F79}{469}but not every one of \(n\) factors. By rearranging the rows and columns we can make\FA{q-F79-8-4b}
\[a_{12} a_{23} a_{34} \cdots a_{n-1,n} a_{n1} > 0\tag{4.}\]
hold. Since \(a_{12} > 0\), we have \(a_{21} = 0\); since \(a_{34} a_{45} > 0\), we have \(a_{53} = 0\); since \(a_{n-2,n-1} a_{n-1,n} a_{n1} a_{12} > 0\), we have \(a_{2,n-2} = 0\). In this way we see that all the elements of \(A\) vanish except the \(n\) elements of the product \Go{en-q-F79-8-4b}{(4.)}. Thus for \(n = 4\),\FA{q-F79-8-5}
\[A = \left(\begin{array}{cccc} 0 & a_{12} & 0 & 0 \\ 0 & 0 & a_{23} & 0 \\ 0 & 0 & 0 & a_{34} \\ a_{41} & 0 & 0 & 0 \end{array}\right). \tag{5.}\]

If \(A\) is any nonnegative matrix and \(c_h\) is, as above, the first nonzero coefficient of \(\varphi(s)\), then any nonzero principal minor of order \(h\) of \(A\) can be brought to the form \Go{en-q-F79-8-5}{(5.)} by rearranging its rows and columns.

\Head{\SecMark{F79-s9}{§ 9}§ 9.}
Each of the \(k\) indecomposable parts \(R_{\lambda\lambda}\) of \(A^k\) is primitive. Hence \(R_{\lambda\lambda}^l\) is positive as soon as \(l\) exceeds a certain bound. So in some power of \(A^k\), say in \(A^{kp} = P\), the parts \(R_{\lambda\lambda}^p = P_{\lambda\lambda}\) are all positive.

Partition the matrix \(A^m = M\) into corresponding submatrices
\[M = \left(\begin{array}{cccc} M_{11} & M_{12} & \cdots & M_{1k} \\ M_{21} & M_{22} & \cdots & M_{2k} \\ \dots & \dots & \dots & \dots \\ M_{k1} & M_{k2} & \cdots & M_{kk} \end{array}\right).\]
If \(m_\lambda\) is the degree of \(R_{\lambda\lambda}\), then, for example, \(M_{12}\) is the matrix of elements from rows \(1,\penalty300  2,\penalty300  \cdots m_1\) and columns \(m_1 + 1, \cdots m_1 + m_2\) of \(M\). Now if \(m\) is not divisible by \(k\), then neither is \(m + kp\). Consequently all the principal elements of the matrix \(MP\) vanish, and so do those of \(M_{\alpha\alpha} P_{\alpha\alpha}\). If \(M_{\alpha\alpha} = U\), \(P_{\alpha\alpha} = V\), then \(\sum\limits_{\lambda} u_{\varkappa\lambda} v_{\lambda\varkappa} = 0\), \(u_{\varkappa\lambda} v_{\lambda\varkappa} = 0\), and, since \(v_{\lambda\varkappa} > 0\), it follows that \(u_{\varkappa\lambda} = 0\), that is, \(M_{\alpha\alpha} = 0\).

Thus if
\[A = \left(\begin{array}{cccc} L_{11} & L_{12} & \cdots & L_{1k} \\ L_{21} & L_{22} & \cdots & L_{2k} \\ \dots & \dots & \dots & \dots \\ L_{k1} & L_{k2} & \cdots & L_{kk} \end{array}\right),\]
then to begin with \(L_{\alpha\alpha} = 0\).

\NFolio{F79}{470}If \(k > 2\), the submatrices of the matrix \(M = APA\) satisfy
\[M_{\alpha\alpha} = \sum\limits_{\beta} L_{\alpha\beta} P_{\beta\beta} L_{\beta\alpha} = 0.\]
Hence \(L_{\alpha\beta} P_{\beta\beta} L_{\beta\alpha} = 0\), or if we put \(L_{\alpha\beta} = U\), \(P_{\beta\beta} = V\), \(L_{\beta\alpha} = W\), then \(UVW = 0\),
\[\sum\limits_{\varrho, \sigma} u_{\varkappa\varrho} v_{\varrho\sigma} w_{\sigma\lambda} = 0, \quad u_{\varkappa\varrho} v_{\varrho\sigma} w_{\sigma\lambda} = 0, \quad u_{\varkappa\varrho} w_{\sigma\lambda} = 0,\]
so either \(U = 0\) or \(W = 0\). Hence either \(L_{\alpha\beta} = 0\) or \(L_{\beta\alpha} = 0\).

If \(k > 3\), the submatrices of the matrix \(M = APAPA\) satisfy
\[M_{\alpha\alpha} = \sum\limits_{\beta, \gamma} L_{\alpha\beta} P_{\beta\beta} L_{\beta\gamma} P_{\gamma\gamma} L_{\gamma\alpha} = 0.\]
Thus \((L_{\alpha\beta} P_{\beta\beta} L_{\beta\gamma}) P_{\gamma\gamma} L_{\gamma\alpha} = 0\), so either \(L_{\gamma\alpha} = 0\) or \(L_{\alpha\beta} P_{\beta\beta} L_{\beta\gamma} = 0\), and hence either \(L_{\beta\gamma} = 0\) or \(L_{\alpha\beta} = 0\).

In general, if \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta,\penalty300  \cdots \vartheta\) are \(m < k\) distinct indices, then one of the submatrices
\[L_{\alpha\beta}, L_{\beta\gamma}, L_{\gamma\delta}, \cdots L_{\vartheta\alpha}\]
vanishes. But this does not hold for every cycle of \(k\) matrices. Otherwise \(A^k = 0\), \(\varphi(s) = s^n\), \(r = 0\), and \(A\) decomposes into \(n\) parts. For each of the submatrices of \(A^k\) under consideration is a sum of products of \(k\) factors
\[L_{\alpha\beta} L_{\beta\gamma} L_{\gamma\delta} \cdots L_{\varkappa\lambda} L_{\lambda\mu} L_{\mu\nu}.\]
Since each index has one of the values \(1,\penalty300  2,\penalty300  \cdots k\), at least two of the \(k + 1\) indices \(\alpha,\penalty300  \beta,\penalty300  \cdots \mu,\penalty300  \nu\) must be equal. If, for example, \(\beta = \mu\), then one of the matrices in the cycle
\[L_{\beta\gamma}, L_{\gamma\delta}, \cdots L_{\varkappa\lambda}, L_{\lambda\beta} (= L_{\lambda\mu})\]
vanishes, and so does the product.

By rearranging the rows and columns we can arrange that none of the matrices
\[L_{12}, L_{23}, L_{34}, \cdots L_{k-1,k}, L_{k,1}\]
vanishes. Then, as at the end of \Go{en-F79-s8}{§ 8}, we see that all the other submatrices satisfy \(L_{\alpha\beta} = 0\). Thus for \(k = 4\), for example,
\[A = \left(\begin{array}{cccc} 0 & L_{12} & 0 & 0 \\ 0 & 0 & L_{23} & 0 \\ 0 & 0 & 0 & L_{34} \\ L_{41} & 0 & 0 & 0 \end{array}\right),\]
and from this it follows that
\[R_{\lambda\lambda} = L_{\lambda,\lambda+1} L_{\lambda+1,\lambda+2} \cdots L_{k-1,k} L_{k,1} L_{12} \cdots L_{\lambda-1,\lambda}. \tag{1.}\]

\NFolio{F79}{471}\Head{\SecMark{F79-s10}{§ 10}§ 10.}
If \(P\) and \(Q\) are two matrices of degree \(n\) and \(|P|\) is nonzero, then
\[P^{-1}(PQ)P = QP\]
and hence\FA{q-F79-10-1}
\[|sE - PQ| = |sE - QP|. \tag{1.}\]
If the elements of \(P\) are independent variables, this equation holds for all values of the variables for which \(|P|\) is nonzero, and therefore holds identically. (The two determinants \Go{en-q-F79-10-1}{(1.)} need not, however, agree in their elementary divisors.)

If \(P\) is a matrix with \(m\) rows and \(n\) columns and \(Q\) a matrix with \(n\) rows and \(m\) columns, then \(PQ\) has degree \(m\) and \(QP\) has degree \(n\). Let \(\varphi(s)\) and \(\psi(s)\) be their characteristic functions. If, say, \(m < n\), add to the \(m\) rows of \(P\) another \(n - m\) rows of \(n\) vanishing elements each, and to the \(m\) columns of \(Q\) another \(n - m\) such columns. If \(P\) and \(Q\) become \(P_0\) and \(Q_0\) in this way, then \(Q_0 P_0 = QP\), while \(P_0 Q_0\) is formed from \(PQ\) by adding \(n - m\) rows and columns of vanishing elements. Hence
\[\psi(s) = |sE - QP| = |sE - Q_0 P_0| = |sE - P_0 Q_0| = s^{n-m} \varphi(s).\]

If we put
\[L_{\varkappa,\varkappa+1} L_{\varkappa+1,\varkappa+2} \cdots L_{\lambda-1,\lambda} = P, \quad L_{\lambda,\lambda+1} L_{\lambda+1,\lambda+2} \cdots L_{\varkappa-1,\varkappa} = Q,\]
then
\[R_{\varkappa\varkappa} = PQ, \quad R_{\lambda\lambda} = QP.\]
If \(\varphi_\lambda(s)\) is the characteristic function of \(R_{\lambda\lambda}\) and \(m_\varkappa\) is the least of the numbers \(m_1,\penalty300  m_2,\penalty300  \cdots m_k\), then
\[\varphi_\lambda(s) = s^{m_\lambda - m_\varkappa} \varphi_\varkappa(s),\]
or, if we put \(m_\varkappa = m\) and \(\varphi_\varkappa(s) = \psi(s)\),
\[\varphi_\lambda(s) = s^{m_\lambda - m} \psi(s), \; (s - r^k)(s - r_1^k) \cdots (s - r_{n-1}^k) = \prod \varphi_\lambda(s) = s^{n-mk} \psi(s)^k.\]
So of the \(n\) roots \(r,\penalty300  r_1,\penalty300  \cdots r_{n-1}\) of the equation \(\varphi(s) = 0\), at least \(n - mk\) vanish. If
\[\varphi(s) = s^n + a_1 s^{n-k} + a_2 s^{n-2k} + \cdots + a_m s^{n-mk} = s^{n-mk}(s^k - r^k)(s^k - r_1^k) \cdots (s^k - r_{m-1}^k),\]
then the function whose roots are the \(k\)th powers of the roots of \(\varphi(s)\) is
\[s^{n-mk}(s - r^k)^k (s - r_1^k)^k \cdots (s - r_{m-1}^k)^k.\]
Consequently
\[\psi(s) = (s - r^k)(s - r_1^k) \cdots (s - r_{m-1}^k)\]
\NFolio{F79}{472}or
\[\psi(s) = s^m + a_1 s^{m-1} + a_2 s^{m-2} + \cdots + a_m, \tag{2.}\]
and in general
\[\varphi_\lambda(s) = s^{m_\lambda} + a_1 s^{m_\lambda - 1} + a_2 s^{m_\lambda - 2} + \cdots + a_m s^{m_\lambda - m}. \tag{3.}\]

\Head{\SecMark{F79-s11}{§ 11}§ 11.}
From the properties of indecomposable matrices we can derive analogous properties of decomposable ones. Thus we have the theorem:

XV. \emph{If \(r\) is the maximal root of a nonnegative matrix, then the roots of \(A\) with absolute value \(r\) are all the roots of an equation of the form}
\[(s^k - r^k)(s^l - r^l)(s^m - r^m) \cdots = 0.\]
So if a quantity \(\varrho r\) equal in absolute value to the maximal root \(r\) satisfies the characteristic equation \(\varphi(s) = 0\), then \(\varrho\) is a root of unity; the product of \(r\) and any power of \(\varrho\) then also satisfies the equation \(\varphi(s) = 0\).

Taking up the question from the beginning of \Go{en-F79-s7}{§ 7}, I will now investigate for a decomposable matrix \(A\) as well under what conditions the \(n\) linear equations \(AX = sX\) have a solution in which \(x_1, \cdots x_n\) are all \(\geq 0\), but not all \(= 0\). I write these equations in the form\FA{q-F79-11-1}
\[\begin{array}{llllll} L_{11} X_1 & & & & & = s X_1, \\ L_{21} X_1 & + L_{22} X_2 & & & & = s X_2, \\ L_{31} X_1 & + L_{32} X_2 & + L_{33} X_3 & & & = s X_3, \\ \dots & \dots & \dots & \dots & & \dots \\ L_{m1} X_1 & + L_{m2} X_2 & + L_{m3} X_3 & + \cdots & + L_{mm} X_m & = s X_m. \end{array} \tag{1.}\]
Let \(r_\varkappa\) be the maximal root of the indecomposable matrix \(L_{\varkappa\varkappa}\). If \(s\) is then equal to none of the quantities \(r_1,\penalty300  r_2,\penalty300  \cdots r_m\), the first equation gives \(X_1 = 0\), the second then gives \(X_2 = 0\), and so on.

Moreover, in a nonnegative solution \(X\) we always have either \(X_\varkappa = 0\) or \(X_\varkappa > 0\), that is, the unknowns that make up the subsystem \(X_\varkappa\) cannot be partly \(= 0\) and partly \(> 0\). For if \(s > r_\varkappa\), then
\[(sE_\varkappa - L_{\varkappa\varkappa})^{-1} = P\]
is a positive matrix and\FA{q-F79-11-2}
\[X_\varkappa = (sE_\varkappa - L_{\varkappa\varkappa})^{-1} (L_{\varkappa 1} X_1 + \cdots + L_{\varkappa,\varkappa-1} X_{\varkappa-1}) = PZ, \tag{2.}\]
where \(Z \geq 0\). Thus \(X_\varkappa\) consists of the quantities \(\sum\limits_{\beta} p_{\alpha\beta} z_\beta\). Since \(p_{\alpha\beta} > 0\) always, \(X_\varkappa > 0\) unless \(Z = 0\). In that case \(X_\varkappa = 0\).

If, on the other hand, \(s \leq r_\varkappa\), let \(Y_\varkappa\) be a positive solution of the equation
\[Y_\varkappa L_{\varkappa\varkappa} = r_\varkappa Y_\varkappa.\]
\NFolio{F79}{473}Then
\[Y_\varkappa (L_{\varkappa 1} X_1 + \cdots + L_{\varkappa,\varkappa-1} X_{\varkappa-1} + (r_\varkappa - s) X_\varkappa) = 0, \tag{3.}\]
so since \(Y_\varkappa > 0\) and every summand is \(\geq 0\),\FA{q-F79-11-4}
\[L_{\varkappa 1} X_1 = 0, \cdots L_{\varkappa,\varkappa-1} X_{\varkappa-1} = 0, \quad (r_\varkappa - s) X_\varkappa = 0, \tag{4.}\]
and hence\FA{q-F79-11-5}
\[X_\varkappa = 0, \text{ if } s < r_\varkappa.\tag{5.}\]
But if \(s = r_\varkappa\), it follows from \Go{en-q-F79-11-4}{(4.)} and the \(\varkappa\)th equation \Go{en-q-F79-11-1}{(1.)} that \(L_{\varkappa\varkappa} X_\varkappa = r_\varkappa X_\varkappa\), and so either \(X_\varkappa = 0\) or \(X_\varkappa > 0\).

For equations \Go{en-q-F79-11-1}{(1.)} to have a nonnegative solution, one of the roots \(r_1,\penalty300  r_2,\penalty300  \cdots r_m\) must equal \(s\). If there are several, I will always write \(r_\lambda\) for the one whose index \(\lambda\) is greatest. If then\FA{q-F79-11-6}
\[r_\lambda > r_{\lambda+1}, \quad r_\lambda > r_{\lambda+2}, \quad \cdots r_\lambda > r_m,\tag{6.}\]
equations \Go{en-q-F79-11-1}{(1.)} have a nonnegative solution. (If \(\lambda = m\), conditions \Go{en-q-F79-11-6}{(6.)} drop out.) For set \(X_1 = 0, \cdots X_{\lambda-1} = 0\) and choose for \(X_\lambda\) the positive solution of the equation \(L_{\lambda\lambda} X_\lambda = r_\lambda X_\lambda\). Then by \Go{en-q-F79-11-2}{(2.)}, since \(s > r_{\lambda+1}\), the \((\lambda + 1)\)th equation \Go{en-q-F79-11-1}{(1.)} gives a uniquely determined matrix \(X_{\lambda+1}\) that is \(> 0\) or \(= 0\); the \((\lambda + 2)\)th gives \(X_{\lambda+2}\), and so on.

It is possible for equations \Go{en-q-F79-11-1}{(1.)} to have the same form with a different ordering of the equations and the unknowns \(X_1,\penalty300  X_2,\penalty300  \cdots X_m\), if, that is, some of the matrices \(L_{\alpha\beta}\) \((\alpha > \beta)\) are zero. In that case it is enough for conditions \Go{en-q-F79-11-6}{(6.)} to hold for any one of the possible orderings.

But if they are not satisfied for any ordering, then, as I will now show, the equations \(AX = sX\) have no solution of the kind under consideration. For at least one of the matrices \(X_1,\penalty300  X_2,\penalty300  \cdots X_m\) must vanish. Otherwise the first equation \Go{en-q-F79-11-1}{(1.)} gives \(s = r_1\), and \Go{en-q-F79-11-5}{(5.)} gives \(s \geq r_2, \cdots s \geq r_m\), and so conditions \Go{en-q-F79-11-6}{(6.)} hold (at the latest for \(\lambda = m\)).

Suppose first that \(X_1 = 0\). Then equations \Go{en-q-F79-11-1}{(1.)} read\FA{q-F79-11-7}
\[\begin{array}{llll} L_{22} X_2 & & & = s X_2, \\ L_{32} X_2 & + L_{33} X_3 & & = s X_3, \\ \dots & \dots & \dots & \dots.\end{array} \tag{7.}\]

If \(\lambda = 1\), then none of the quantities \(r_2,\penalty300  r_3,\penalty300  \cdots r_m\) equals \(s\), and consequently \(X_2 = 0\), \(X_3 = 0\), \(\cdots X_m = 0\). But if \(\lambda > 1\), conditions \Go{en-q-F79-11-6}{(6.)} are not satisfied in any of the possible orderings of equations \Go{en-q-F79-11-7}{(7.)}. Since their matrix consists of only \(m - 1\) parts, we can take the converse we are asserting as already proved \NFolio{F79}{474}for these equations and conclude that we must have \(X_2 = X_3 = \cdots = X_m = 0\).

But if \(X_1 > 0, \cdots X_{\varkappa-1} > 0\) with \(X_\varkappa = 0\) as the first one that vanishes, we would have
\[L_{\varkappa 1} X_1 + L_{\varkappa 2} X_2 + \cdots + L_{\varkappa, \varkappa-1} X_{\varkappa-1} = 0,\]
so, since no summand is negative,
\[L_{\varkappa 1} X_1 = 0, \quad L_{\varkappa 2} X_2 = 0, \cdots \quad L_{\varkappa, \varkappa-1} X_{\varkappa-1} = 0,\]
and hence
\[L_{\varkappa 1} = 0, \quad L_{\varkappa 2} = 0, \cdots \quad L_{\varkappa, \varkappa-1} = 0.\]
Consequently, a cyclic permutation of the first \(\varkappa\) equations and unknowns brings the \(\varkappa\)th equation
\[L_{\varkappa\varkappa} X_\varkappa = s X_\varkappa\]
to the first place without changing the form of the equations. In this ordering \(X_\varkappa\) is then the first subsystem of \(X\), and \(X_\varkappa = 0\), so, as shown above, all the other subsystems vanish as well.

If \(s\) is the greatest of the roots \(r_1,\penalty300  r_2,\penalty300  \cdots r_m\), conditions \Go{en-q-F79-11-6}{(6.)} always hold. It was already shown in \Go{en-F79-s1}{§ 1} that equations \Go{en-q-F79-11-1}{(1.)} then have a nonnegative solution.

\Head{\SecMark{F79-s12}{§ 12}§ 12.}
Here is how we can see that a matrix \(A\) can be decomposed into indecomposable parts in only one way. Each part of \(A\) is completely determined by the principal elements it contains (not their values, but their indices). In two decompositions let \(Q\) and \(R\) be two indecomposable parts of \(A\) that share a principal element. Let \(B\) be called an immediate part of \(A\) if all elements of \(A\) common to the rows (or columns) of \(B\) and the complementary columns (or rows) vanish. (In the matrix \Go{en-q-F79-2-1}{(1.)} of \Go{en-F79-s2}{§ 2}, for example, \(P\) and \(Q\) are immediate parts, but not \(R\).) The part complementary to \(B\) is then also immediate.

Let \(B\) be such a part containing \(Q\), and \(C\) one containing \(R\). We may then assume that the rows (and columns) of \(B\) and \(C\) together are all \(n\) rows. Otherwise \(B\) and \(C\) are contained as immediate parts in a matrix whose degree is less than \(n\), and for which we can take it as already proved that the indecomposable parts \(Q\) and \(R\) are equal if they have a diagonal element in common.

There are now two (really four) cases to distinguish:

\NFolio{F79}{475}First,
\[A = \begin{array}{ccc} A_1 & B_1 & C_1 \\ A_2 & B_2 & C_2 \\ A_3 & B_3 & C_3 \end{array}, \quad B = \begin{array}{cc} A_1 & B_1 \\ A_2 & B_2 \end{array}, \quad C = \begin{array}{cc} A_1 & C_1 \\ A_3 & C_3 \end{array}.\]
\(A_1\) contains all the principal elements that \(B\) and \(C\) have in common. \(B\) is an immediate part of \(A\) because the elements of \(A_3\) and \(B_3\), which are common to the columns of \(B\) and the complementary rows, vanish; \(C\) is immediate because the elements of \(A_2\) and \(C_2\), which are common to the columns of \(C\) and the complementary rows, vanish. Since \(A_2 = 0\), \(A_1\) is a part of \(B\); since \(A_3 = 0\), \(A_1\) is a part of \(C\). The assertion has already been proved for the matrices \(B\) and \(C\). \(Q\) and \(R\) have a principal element in common, so \(B\) and \(C\) do as well. Thus this element occurs in \(A_1\). Consequently \(Q\) is a part of \(A_1\), so is \(R\), and hence \(Q = R\).

Second,
\[A = \begin{array}{ccc} A_1 & 0 & C_1 \\ A_2 & B_2 & C_2 \\ 0 & 0 & C_3 \end{array}, \quad B = \begin{array}{cc} A_1 & 0 \\ A_2 & B_2 \end{array}, \quad C = \begin{array}{cc} A_1 & C_1 \\ 0 & C_3 \end{array}.\]
Here the elements of \(A_3\) and \(B_3\), common to the columns of \(B\) and the complementary rows, vanish, as do the elements of \(B_1\) and \(B_3\), common to the rows of \(C\) and the complementary columns. The proof is the same.

Another proof of the same theorem is more algebraic in nature. The decomposability of a matrix depends on the vanishing of certain elements off the diagonal and thus remains unchanged when the nonzero elements and all the principal elements are replaced by independent variables \(x_{\alpha\beta}\). Let the determinant \(|A|\) become \(X\) in this way, a polynomial in the independent variables that does not vanish because it contains the term \(x_{11} x_{22} \cdots x_{nn}\). If \(X = PQ\) can be decomposed into two factors that are polynomials in the variables, I call \(X\) \emph{reducible.}

XVI. \emph{If the nonnegative matrix \(A\) is indecomposable, then the polynomial \(X\) is irreducible.}

In \(X = PQ\) the variable \(x_{\alpha\alpha}\) actually occurs, and \(X\) is a linear function of \(x_{\alpha\alpha}\). Hence \(x_{\alpha\alpha}\) can occur in only one of the two factors \(P\) or \(Q\). Suppose \(x_{11}, \cdots x_{mm}\) occur in \(P\), and \(x_{m+1,m+1} \cdots x_{nn}\) in \(Q\). In those of the quantities \(x_{\alpha 1},\penalty300  x_{\alpha 2},\penalty300  \cdots x_{\alpha n}\) that are nonzero, \(X\) is a homogeneous linear function. So they all occur in the same factor, which is determined by \(x_{\alpha\alpha}\): in \(P\) if \(\alpha \leq m\), and in \(Q\) if \(\alpha > m\). The same holds for \(x_{1\beta},\penalty300  x_{2\beta},\penalty300  \cdots x_{n\beta}\). I call the indices \(\alpha, \beta\) unlike \NFolio{F79}{476}if one is \(\leq m\) and the other \(> m\), but like if both are \(\leq m\) or both \(> m\). If \(\alpha\) and \(\beta\) are unlike, then \(x_{\alpha\beta}\) occurs in neither \(P\) nor \(Q\), and hence not in \(X = PQ\) either. It follows in passing that \(0 < m < n\).

Hence \(x_{\alpha\beta} x_{\beta\alpha} = 0\). For if \(\varrho,\penalty300  \sigma,\penalty300  \tau,\penalty300  \cdots\) are the other \(n - 2\) indices, then if \(x_{\alpha\beta}\) and \(x_{\beta\alpha}\) were both nonzero, \(X\) would contain the term \(x_{\alpha\beta} x_{\beta\alpha} x_{\varrho\varrho} x_{\sigma\sigma} x_{\tau\tau} \cdots\). More generally, if \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\) are not all alike, the cyclic product satisfies \(x_{\alpha\beta} x_{\beta\gamma} x_{\gamma\delta} \cdots x_{\vartheta\alpha} = 0\).

Such a product is unchanged by cyclic permutation of the indices. Under our hypothesis, two successive indices among \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \cdots \vartheta\) must be unlike. If the indices are not all distinct and \(\alpha = \beta\), then the product is equal to \(x_{\alpha\alpha}(x_{\beta\gamma} x_{\gamma\delta} \cdots x_{\vartheta\beta})\); if \(\alpha = \gamma\), it is equal to \((x_{\alpha\beta} x_{\beta\alpha})(x_{\gamma\delta} \cdots x_{\vartheta\gamma})\). In this case we would have only to prove the analogous assertion for a cyclic product with fewer factors, whose indices are all distinct and not all alike. We can therefore assume that all the indices are distinct and that \(\alpha\) and \(\beta\) are unlike.

Let \(\alpha,\penalty300  \beta,\penalty300  \cdots \vartheta,\penalty300  \varrho,\penalty300  \sigma,\penalty300  \tau,\penalty300  \cdots\) then be the \(n\) distinct indices. If \(x_{\alpha\beta},\penalty300  x_{\beta\gamma},\penalty300  \cdots x_{\vartheta\alpha}\) were all nonzero, \(X\) would contain the term \(x_{\alpha\beta} x_{\beta\gamma} \cdots x_{\vartheta\alpha} x_{\varrho\varrho} x_{\sigma\sigma} x_{\tau\tau} \cdots\), and hence the variable \(x_{\alpha\beta}\), whose indices are unlike.

If \(\alpha\) and \(\beta\) are unlike, then \(x_{\alpha\beta} x_{\beta\varkappa} x_{\varkappa\alpha} = 0\), so also \(x_{\alpha\beta} \sum\limits_{\varkappa} x_{\beta\varkappa} x_{\varkappa\alpha} = 0\), or \(x_{\alpha\beta} x^{(2)}_{\beta\alpha} = 0\); more generally, \(x_{\alpha\varkappa} x_{\varkappa\beta} x_{\beta\lambda} x_{\lambda\mu} x_{\mu\alpha} = 0\), so also \(\left(\sum\limits_{\varkappa} x_{\alpha\varkappa} x_{\varkappa\beta}\right)\left(\sum\limits_{\lambda, \mu} x_{\beta\lambda} x_{\lambda\mu} x_{\mu\alpha}\right) = 0\), or \(x^{(2)}_{\alpha\beta} x^{(3)}_{\beta\alpha} = 0\); and in general
\[x^{(k)}_{\alpha\beta} x^{(l)}_{\beta\alpha} = 0.\]
So either the quantities
\[x_{\alpha\beta}, \quad x^{(2)}_{\alpha\beta}, \quad x^{(3)}_{\alpha\beta}, \quad \cdots \quad x^{(n-1)}_{\alpha\beta}\]
are all zero or the quantities
\[x_{\beta\alpha}, \quad x^{(2)}_{\beta\alpha}, \quad x^{(3)}_{\beta\alpha}, \quad \cdots \quad x^{(n-1)}_{\beta\alpha}\]
are. If we give the variables positive values, it follows from Theorem IV that \(A\), and hence \(X\), is decomposable.

Now if \(A\) decomposes into the indecomposable matrices \(A_1,\penalty300  A_2,\penalty300  A_3,\penalty300  \cdots\), then \(X\) decomposes correspondingly into the determinants \(X_1,\penalty300  X_2,\penalty300  X_3,\penalty300  \cdots\), and these are irreducible, and each of them can be characterized \NFolio{F79}{477}by the principal elements that occur in it. Since these irreducible factors are completely determined by \(X\), the matrix \(A\) can also be decomposed into indecomposable parts in only one way.

In a determinant, an arbitrary rearrangement of the rows and columns (not necessarily cogredient) can bring the elements of any term onto the diagonal. Hence Theorem I follows from the foregoing.

\UnitStart{F80}{1}{1912c. Stridsberg's Proof of Waring's Theorem}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1912, pp.~666–670}
\NFolio{F80}{666}\ChapTitle{On Stridsberg's Proof of Waring's Theorem}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
\textsc{Hilbert}'s famous proof of \textsc{Waring}'s theorem was considerably simplified by \textsc{Hausdorff} in a most penetrating way (Math. Ann. vol. 67). \textsc{Stridsberg} had the happy idea of avoiding the integrals that \textsc{Hausdorff} still used by introducing a symbolic power \(h^n\), after the model of \textsc{Gordan} (Math. Ann. vol. 72 p. 145). At one place only does he still need an integral, to show that the \(m\) quantities \(\varrho_1, \cdots \varrho_m\) determined by the \(m\) linear equations\FA{q-F80-0-1}
\[\sum\limits_{\lambda}{}_1^m \varrho_\lambda \vartheta_\lambda^\mu = h^\mu \qquad (\mu = 0, 1, \cdots m-1)\tag{1.}\]
have \emph{positive} values. But \textsc{Remak} (ibid. p. 153) reaches this result too by an algebraic route: he proves that\FA{q-F80-0-2}
\[F = \sum h^{\alpha+\beta} x_\alpha x_\beta\tag{2.}\]
is a \emph{positive} quadratic form by calculating the principal minors of its determinant.

But as I noticed, only a slight modification of \textsc{Stridsberg}'s calculations is needed to see algebraically that the quantities \(\varrho_\varkappa\) are positive. To solve equations \Go{en-q-F80-0-1}{(1.)}, \textsc{Stridsberg} follows \textsc{Hausdorff} in using the function of degree \((2m-2)\), \(\left(\frac{H_m(x)}{x-\vartheta}\right)^2\). Instead I use the function of degree \((m-1)\), \(\frac{H_m(x)}{x-\vartheta}\), which is, after all, more natural, and thus spare myself having to show that equations \Go{en-q-F80-0-1}{(1.)} also hold for \(\mu = m,\penalty300  m+1,\penalty300  \cdots 2m-1\). Finally, I avoid \textsc{Remak}'s proof that \(F\) is a positive form by using the reciprocal form in place of \(F\).

\NFolio{F80}{667}\textsc{Stridsberg} defines the symbolic power \(h^n\) by the equations
\[h^{2n} = \frac{(2n)!}{n!}, \quad h^{2n+1} = 0, \tag{3.}\]
and hence by the recursion formula
\[h^{n+1} = 2nh^{n-1}, \quad h^0 = 1, \quad h^1 = 0.\]
Thus if \(f(z)\) is a polynomial in the variable \(z\), then\FA{q-F80-0-4}
\[hf(h) = 2f'(h). \tag{4.}\]
Consequently, if \(h = h_1 = h_2 = \cdots\), we have
\[h_1(h_1x_1 + x_2 + \cdots + x_r)^n = 2nx_1(h_1x_1 + x_2 + \cdots + x_r)^{n-1},\]
or, on replacing \(x_2, \cdots x_r\) by \(h_2x_2, \cdots h_rx_r\),
\[h_\varrho(h_1x_1 + h_2x_2 + \cdots + h_rx_r)^n = 2nx_\varrho(h_1x_1 + h_2x_2 + \cdots + h_rx_r)^{n-1}.\]
Multiplying by \(x_\varrho\) and adding the \(r\) equations, we find
\[(h_1x_1 + \cdots + h_rx_r)^{n+1} = 2n(x_1^2 + \cdots + x_r^2)(h_1x_1 + \cdots + h_rx_r)^{n-1}\]
and from this, by repeated application,
\[(h_1x_1 + \cdots + h_rx_r)^m = h^m(x_1^2 + \cdots + x_r^2)^{\frac{m}{2}}. \tag{5.}\]
If we put \(r = 2\), \(x_2 = ix_1\), we get, provided \(m > 0\),\FA{q-F80-0-6}
\[(h + h'i)^m = 0. \tag{6.}\]

So if\Fn{Other expressions for these functions are
\[\frac{H_{2m}(x)}{h^{2m}} = \left(\frac{x^2}{h^2} - 1\right)^m, \quad \frac{H_{2m-1}(x)}{h^{2m}} = \frac{x}{h^2}\left(\frac{x^2}{h^2} - 1\right)^{m-1}.\]
}
\[H_m(x) = (x + ih)^m, \quad H_0 = 1, \quad H_1 = x, \tag{7.}\]
then\FA{q-F80-0-8}
\[H_m(h) = 0 \qquad (m > 0). \tag{8.}\]

From \Go{en-q-F80-0-4}{(4.)} we get, for \(f(z) = (x + iz)^{m-1}\),
\[h(x + ih)^{m-1} = 2i(m-1)(x + ih)^{m-2}\]
or
\[(x + ih)^m - x(x + ih)^{m-1} + 2(m-1)(x + ih)^{m-2} = 0,\]
and hence\FA{q-F80-0-9}
\[H_m(x) - xH_{m-1}(x) + 2(m-1)H_{m-2}(x) = 0, \tag{9.}\]
or, since\FA{q-F80-0-10}
\[H'_m(x) = mH_{m-1}(x),\tag{10.}\]
\[mH_m(x) - xH'_m(x) + 2H''_m(x) = 0. \tag{11.}\]

\NFolio{F80}{668}Up to this point the argument agrees entirely with Mr. \textsc{Stridsberg}'s, apart from small changes in form. Now I put\FA{q-F80-0-12}
\[H_m(x)H_{m-1}(y) - H_m(y)H_{m-1}(x) = (x-y)G_m(x, y). \tag{12.}\]
Then from equation \Go{en-q-F80-0-9}{(9.)} and the equation
\[H_m(y) - yH_{m-1}(y) + 2(m-1)H_{m-2}(y) = 0\]
we get the recursion formula
\[G_m(x, y) = H_{m-1}(x)H_{m-1}(y) + 2(m-1)G_{m-1}(x, y),\]
and hence\FA{q-F80-0-13}
\[\begin{gathered} G_m(x, y) = H_{m-1}(x)H_{m-1}(y) + 2(m-1)H_{m-2}(x)H_{m-2}(y) \\ + 4(m-1)(m-2)H_{m-3}(x)H_{m-3}(y) + \cdots + 2^{m-2}(m-1)! \quad H_1(x)H_1(y) \\ + 2^{m-1}(m-1)! \quad H_0(x)H_0(y). \end{gathered} \tag{13.}\]

The coefficients of \(H_m(x)\) are real. So if \(\vartheta\) is a root of the equation \(H_m(x) = 0\) and \(\vartheta'\) is its complex conjugate root, then by this formula \(G_m(\vartheta, \vartheta')\) is nonzero, but by \Go{en-q-F80-0-12}{(12.)} \((\vartheta - \vartheta')G_m(\vartheta, \vartheta') = 0\), and consequently \(\vartheta\) is real\Fn{This variant of the proof, which can also be used for spherical functions, amounts to replacing \textsc{Sturm}'s method with the procedure based on calculating the \emph{signature} of a quadratic form.}.

Putting \(H_m(x) = H(x)\), we get from \Go{en-q-F80-0-13}{(13.)}, for a real \(y = x\),
\[H'(x)^2 - H(x)H''(x) \geq 2^{m-1}m!.\]
Consequently the equation \(H(x) = 0\) has no multiple root; its \(m\) roots \(\vartheta_1,\penalty300  \vartheta_2,\penalty300  \cdots \vartheta_m\) are all distinct.

Together with property \Go{en-q-F80-0-8}{(8.)}, \Go{en-q-F80-0-13}{(13.)} gives the further relation
\[G_m(h, y) = 2^{m-1}(m-1)!. \tag{14.}\]
Thus \(G_m(h, y)\) has a positive value independent of \(y\).

But now by \Go{en-q-F80-0-10}{(10.)} and \Go{en-q-F80-0-12}{(12.)}
\[H(x)H'(\vartheta_\varkappa) = m(x - \vartheta_\varkappa)G_m(x, \vartheta_\varkappa).\]

So if
\[H(x) = (x - \vartheta_\varkappa)F(x),\]
then\FA{q-F80-0-15}
\[H'(\vartheta_\varkappa)F(h) = 2^{m-1}m!.\tag{15.}\]

To solve the \(m\) linear equations
\[\sum\limits_{\lambda}{}_1^m \varrho_\lambda \vartheta_\lambda^\mu = h^\mu \qquad (\mu = 0, 1, \cdots m-1), \tag{1.}\]
\NFolio{F80}{669}whose determinant \(\Delta(\vartheta_1,\penalty300  \vartheta_2,\penalty300  \cdots \vartheta_m)\) does not vanish, for the unknowns \(\varrho_1,\penalty300  \varrho_2,\penalty300  \cdots \varrho_m\), we derive the equation
\[\sum \varrho_\lambda F(\vartheta_\lambda) = F(h)\]
from them, and so by \Go{en-q-F80-0-15}{(15.)} get
\[(H'(\vartheta_\varkappa))^2 \varrho_\varkappa = 2^{m-1} m!. \tag{16.}\]
Consequently \(\varrho_\varkappa\) is \emph{positive}.

I. \textsc{Schur} has drawn \textsc{Remak}'s attention and mine to the following theorem of \textsc{Ernst Fischer} (\emph{Über das \textsc{Carathéodory}sche Problem, Potenzreihen mit positivem reellen Teil betreffend \textup{[On Carathéodory's Problem Concerning Power Series with Positive Real Part]}; Rendiconti Palermo, tom. 32, p. 245}):

If
\[F = \sum\limits_{\alpha, \beta}{}_{0}^{m-1} a_{\alpha+\beta} x_\alpha x_\beta\]
is a \emph{positive recurrent} form, then we can choose \(m\) distinct real quantities \(\vartheta_1, \cdots \vartheta_m\) and \(m\) positive (\(> 0\)) quantities \(\varrho_1, \cdots \varrho_m\) so that
\[a_\mu = \sum\limits_{\lambda}{}_{1}^{m} \varrho_\lambda \vartheta_\lambda^\mu \qquad (\mu = 0, 1, \cdots 2m-2),\]
and hence\FA{q-F80-0-17}
\[F = \sum\limits_{\lambda}{}_{1}^{m} \varrho_\lambda (x_0 + \vartheta_\lambda x_1 + \cdots + \vartheta_\lambda^{m-1} x_{m-1})^2.\tag{17.}\]
These \(2m\) quantities depend on a parameter that we can choose so that, for a prescribed quantity \(a_{2m-1}\),
\[a_{2m-1} = \sum \varrho_\lambda \vartheta_\lambda^{2m-1}.\]
Then \(\vartheta_1, \cdots \vartheta_m\) are the roots of the equation \(H_m(x) = 0\), where
\[H_n(x) = |a_{\alpha+\beta} x - a_{\alpha+\beta+1}| \qquad (\alpha, \beta = 0, 1 \cdots n-1)\tag{18.}\]
or\FA{q-F80-0-19}
\[H_n(x) = \begin{vmatrix} a_0 & a_1 & \cdots & a_n \\ \cdot & \cdot & \cdots & \cdot \\ a_{n-1} & a_n & & a_{2n-1} \\ 1 & x & & x^n\end{vmatrix}. \tag{19.}\]

The first part of \textsc{Stridsberg}'s argument follows at once from \textsc{Remak}'s observation that \Go{en-q-F80-0-2}{(2.)} is a positive form and from this theorem of \textsc{Fischer}.

Incidentally, the argument above also leads very simply to this more general theorem. In my paper \emph{\Go{en-F42}{Über das Trägheitsgesetz der quadratischen Formen}, Sitzungsber. 1894, p. 414} I derived \textsc{Jacobi}'s recursion \NFolio{F80}{670}formula
\[A_n^2 H_{n+1} + (A_n A'_{n+1} - A_{n+1} A'_n - x A_n A_{n+1}) H_n + A_{n+1}^2 H_{n-1} = 0\tag{20.}\]
directly from relations between determinants. Here
\[A_n = \begin{vmatrix} a_0 & \cdots & a_{n-1} \\ \cdot & \cdots & \cdot \\ a_{n-1} & \cdots & a_{2n-2} \end{vmatrix}, \quad A'_n = \begin{vmatrix} a_0 & \cdots & a_{n-2} & a_n \\ \cdot & \cdots & \cdot & \cdot \\ a_{n-1} & & a_{2n-3} & a_{2n-1} \end{vmatrix}.\]
From this we get, as above, the equation\FA{q-F80-0-21}
\[\begin{aligned} &\frac{H_m(x) H_{m-1}(y) - H_m(y) H_{m-1}(x)}{A_m^2 (x-y)} = \frac{H_{m-1}(x) H_{m-1}(y)}{A_m A_{m-1}} \\ &+ \frac{H_{m-2}(x) H_{m-2}(y)}{A_{m-1} A_{m-2}} + \cdots + \frac{H_1(x) H_1(y)}{A_2 A_1} + \frac{H_0(x) H_0(y)}{A_1 A_0}, \end{aligned} \tag{21.}\]
which combines a formula of \textsc{Kronecker} (Sitzungsberichte 1912, p. 17) with \textsc{Jacobi}'s transformation of quadratic forms.

If \(F\) is positive, then \(A_1,\penalty300  A_2,\penalty300  \cdots A_m\) are positive, and we see as above that the \(m\) roots \(\vartheta_1, \cdots \vartheta_m\) of the equation \(H_m(x) = 0\) are all real and distinct. If, symbolically, \(h^n = a_n\), we can now compute \(\varrho_1, \cdots \varrho_m\) from the \(m\) equations\FA{q-F80-0-1c}
\[\sum \varrho_\lambda \vartheta_\lambda^\mu = h^\mu \qquad (\mu = 0, 1, \cdots m-1).\tag{1.}\]
From \Go{en-q-F80-0-19}{(19.)} it follows (cf. \textsc{Stridsberg} \Go{en-q-F80-0-4}{(4.)}) that
\[h^\nu H_n(h) = 0 \qquad (\nu = 0, 1 \cdots n-1)\]
and hence, if \(g_\lambda(z)\) is a polynomial of degree \(\lambda\),
\[g_{n-1}(h) H_n(h) = 0.\]
Now if (cf. \textsc{Stridsberg}, p. 149, \Go{en-q-F80-0-6}{(6.)})
\[f_{2m-1}(z) = g_{m-1}(z) H_m(z) + f_{m-1}(z),\]
then from
\[f_{m-1}(h) = \sum \varrho_\lambda f_{m-1}(\vartheta_\lambda),\]
it follows that
\[f_{2m-1}(h) = \sum \varrho_\lambda f_{2m-1}(\vartheta_\lambda),\]
so equation \Go{en-q-F80-0-1c}{(1.)} also holds for \(\mu = m,\penalty300  m+1,\penalty300  \cdots 2m-1\). From \Go{en-q-F80-0-17}{(17.)} or \Go{en-q-F80-0-21}{(21.)} we then see that \(\varrho_1, \cdots \varrho_m\) are positive.

\UnitStart{F81}{1}{1912d. Quadratic Forms Representing Many Primes}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1912, pp.~966–980}
\NFolio{F81}{966}\ChapTitle{On Quadratic Forms That Represent Many Prime Numbers}
\Center{Drawing on a communication from Dr. R. \textsc{Remak}.}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
\textsc{Euler} showed (\emph{Mémoires de l'Académie de Berlin, 1772, Histoire p. 36, Extrait d'une lettre à M. \textsc{Bernoulli}} \textup{[Extract from a Letter to Mr. Bernoulli]}) that \(x^2-x+p\) is a prime number for \(x<p\) if
\[p = 3 \quad 5 \quad 11 \quad 17 \quad 41,\]
and that \(2x^2+p\) is one if
\[p = 3 \quad 5 \quad 11 \quad 29.\]
Mr. \textsc{Remak} has submitted to me a paper in which he proves that \(x^2-x-q\) is a prime number for the numbers
\[q = 3 \quad 7 \quad 13 \quad 43 \quad 73 \qquad (4q-3=p^2),\]
as long as \(x<\frac{1}{2}(3p-1)\), and for
\[q = 1 \quad 5 \quad 19 \quad 109 \qquad (4q+5=(p+2)^2),\]
as long as \(x<\frac{1}{2}(3p+1)\).

I have found that the value of the \emph{homogeneous} positive form \(x^2+xy+py^2\) is a prime number as long as it is \(<p^2\), as is the value of \(2x^2+py^2\), where \(y\) is odd, as long as it is \(<p(2p+1)\), and the value of \(x^2+2py^2\), where \(x\) is odd, as long as it is \(<p(p+2)\). Likewise the absolute value of the indefinite form \(x^2+xy-qy^2\) is a prime number, in the first case as long as it is \(<(2p-3)^2\) and not divisible by \(p\), in the second as long as it is \(<(2p-1)^2\) and not divisible by either of the two prime numbers \(p\) or \(p+4\). This generalization also let me uncover the true source of these theorems and simplify their proofs so much that Mr. \textsc{Remak} has chosen not to present his proofs and has left it to me to begin my account with a report of his results (\Go{en-F81-s1}{§ 1} and 2).

On so elementary a subject it is almost impossible to tell whether it has already been treated in a similar \NFolio{F81}{967}way\Fn{I was unable to consult the paper by \textsc{Henry Stephen Smith}, \emph{Series of prime numbers, Proceedings of the Oxford Ashmolean Society, tom. 35} (1857).}. I have found no hint of the path that led \textsc{Euler} to his results (nor even the statement about \(2x^2+29\)). But there is no doubt that his \emph{Numeri idonei}\Fn{\textsc{Kummer} never forgot to mention that 1848 is the last known of these remarkable numbers. Mr. \textsc{Cunningham} and Mr. \textsc{Cullen}, at any rate, found no further one below 101200 (\emph{Report of the British Association 1901, p. 552}).} were his starting point. The peculiarity of these theorems is that they probably hold for only a few small numbers. So although the results are of little theoretical importance, I hope this contribution to \emph{Arithmétique amusante} will give some pleasure to anyone fond of elementary number theory.

In what follows I cite the \emph{Disquisitiones arithmeticae} as G.

\Head{\SecMark{F81-s1}{§ 1. Positive forms}§ 1.}
\Head{Positive forms.}
If \(2x-1=z\) and \(1-4p=D=-d\), then according to \textsc{Euler}, \(\frac{1}{4}(z^2-D)\) is a prime number if the odd number \(z<\frac{1}{2}(d-1)\). But if \(D=4q+1\), then according to Mr. \textsc{Remak}, \(\frac{1}{4}(D-z^2)\) is a prime number (or 1) if \(z<\sqrt{D}\). The first of the following two theorems makes it easier to find the admissible values of \(D\):

I. \emph{If \(z\) is odd and \(d\equiv 3 \pmod{4}\), and if \(\frac{1}{4}(z^2+d)\) is a prime number whenever \(z\leq\sqrt{\frac{1}{3}d}\), then it is also a prime number whenever \(z<\frac{1}{2}(d-1)\).}

II. \emph{If \(z\) is odd and \(D\equiv 1 \pmod{4}\), and if \(\frac{1}{4}(D-z^2)\) is a prime number whenever \(z\leq\sqrt{\frac{1}{5}D}\), then it is also a prime number whenever \(z<\sqrt{D}\).}

Here all the symbols stand for positive numbers. The second theorem is trivial for \(D=5\) and \(9\). So let \(D\geq 13\). Then \(\frac{1}{4}(D-1^2)>2\) is an odd prime number, so
\[D\equiv 5 \pmod{8}\tag{1.}\]
and \(\frac{1}{4}(D-z^2)\) is odd. Now if
\[\sqrt{\frac{1}{5}D}<z<\sqrt{D},\]
\NFolio{F81}{968}and the number \(\frac{1}{4}(D-z^2)\) is composite, let \(a\) be its least prime factor. Then
\[a^2\leq\frac{1}{4}(D-z^2)<\frac{1}{4}\left(D-\frac{1}{5}D\right)=\frac{1}{5}D.\]
Let \(b\equiv z \pmod{2a}\) and \(|b|\leq a\), so that also \(|b|<\sqrt{\frac{1}{5}D}<z\). Then, since \(a\) is odd, \(\frac{1}{4}(D-b^2)\equiv\frac{1}{4}(D-z^2)\equiv 0 \pmod{a}\), so, since the quantity on the left is a prime number, \(a=\frac{1}{4}(D-b^2)>\frac{1}{4}(D-z^2)\geq a^2\), which is impossible.

I omit the proof of Theorem I, which would be considerably more laborious along similar lines, because it will follow directly from my argument (\Go{en-F81-s3}{§ 3}).

We must now find the values \(d\equiv 3 \pmod{4}\) for which \textsc{Euler}'s theorem holds. First, \(d\) is itself a prime number. This is true for \(d=3,\penalty300  7,\penalty300  11\). But if \(d\geq 15\) is composite, and \(q\) is the least prime factor of \(d\), then \(q\leq\sqrt{d}<\frac{1}{2}(d-1)\), whereas \(\frac{1}{4}(q^2+d)\) is not a prime number.

By Theorem I it is enough to choose \(d\) so that \(m=\frac{1}{4}(z^2+d)\) is a prime number whenever \(z\leq\sqrt{\frac{1}{3}d}\). For this it is necessary and sufficient that \(m\) not be divisible by any prime number \(q\) for which
\[q^2\leq m\leq\frac{1}{4}\left(\frac{1}{3}d+d\right)=\frac{1}{3}d, \qquad d>3q^2,\]
that is, for
\[\begin{array}{cccccccc} q & = & 2 & 3 & 5 & 7 & 11 & \ldots \\ d & \geq & 12 & 27 & 75 & 147 & 363 & \ldots \end{array}.\]

Thus for \(d<12\) there is no condition to meet other than \(d\equiv 3 \pmod{4}\). But if \(d>12\), then \(\frac{1}{4}(z^2+d)\) must be odd, so that \(d\equiv 3 \pmod{8}\), and this is also sufficient as long as \(d<27\).

Let \(d>27\) and \(q<\sqrt{\frac{1}{3}d}\). The odd prime number \(q\) does not divide \(m=\frac{1}{4}(z^2-D)\) if \(D\) is a (quadratic) nonresidue modulo \(q\); but if \(D\) is a residue, then \(m>q\) and for some odd value \(z<\sqrt{\frac{1}{3}d}\) it is divisible by \(q\). For \(D\), being prime, \NFolio{F81}{969}is not divisible by \(q\), and of the two numbers (\(b\) and \(q-b\)) between \(0\) and \(q\) whose squares are \(\equiv D \pmod{q}\), one is odd and \(<q\leq\sqrt{\frac{1}{3}d}\). For this value of \(z\) we have \(m\geq\frac{1}{4}(1+d)>\sqrt{\frac{1}{3}d}>q\).

Thus \(D\) must be a nonresidue modulo \(3\), so \(d\equiv 1 \pmod{3}\), and this is sufficient as long as \(d<75\). But if \(d>75\), \(D\) must also be a nonresidue modulo \(5\), so \(d\equiv\pm 2 \pmod{5}\), and this is enough as long as \(d<147\). But if \(d>147\), \(D\) must also be a nonresidue modulo \(7\), and so on. In this way we find the values
\[d = 3 \quad 7 \quad 11 \qquad 19 \qquad 43 \quad 67 \qquad 163\]
and, at any rate up to 10 000, no others.

\Head{\SecMark{F81-s2}{§ 2. Indefinite forms}§ 2.}
\Head{Indefinite forms.}
Now we will carry out the same investigation for positive discriminants \(D\equiv 1 \pmod{4}\) that are \(>9\). We assume that \(m=\frac{1}{4}(D-z^2)\) is a prime number for every odd value \(z<\sqrt{D}\). If \(D\) were a square, then \(\frac{1}{4}(D-1^2)\) would be composite. If \(D=pqr\) were a product of three factors, the smallest of them \(p\) (\(\geq 3\)), then \(\frac{1}{4}(D-p^2)=\frac{1}{4}(qr-p)p>p\) would not be a prime number. Hence \(D\) is either a prime number (of the form \(4n+1\)) or a product of two distinct prime numbers.

The largest of the prime numbers \(m\) is the number \(q=\frac{1}{4}(D-1)\) used in the introduction. To get the smallest, let \(p\) be the largest odd number below \(\sqrt{D}\). Then the smallest number \(m\) is \(\frac{1}{4}(D-p^2)\), unless that number is equal to \(1\), in which case it is \(\frac{1}{4}(D-(p-2)^2)\).

In the \emph{first} case,\FA{q-F81-2-1}
\[D=p^2+4\tag{1.}\]
and \(\frac{1}{4}(D-(p-2)^2)=p\) is the smallest prime number \(m\). Now it can be shown that \(m\) is also a prime number as long as \(z<3p-2\), while for \(z=3p\mp 2\) we have \(m=p(2p\mp 3)\). The factors \(2p-3\) and \(2p+3\) that occur here are prime numbers, as is \(D\) itself. For each of these numbers separately, \textsc{Remak} shows that assuming it is composite leads to a contradiction.

\NFolio{F81}{970}In the \emph{second} case, \(\frac{1}{4}(D-p^2) = q > 1\) is the smallest of the prime numbers \(m\). By the definition of \(p\),
\[D < (p+2)^2 = p^2 + 4p + 4 = D - 4q + 4p + 4,\]
hence
\[p \geq q, \quad 2q - p \leq p, \quad p - 2q < p, \quad |2q - p| \leq p < \sqrt{D},\]
so \(\frac{1}{4}(D-(2q-p)^2)\) is a prime number. Since this is \(\equiv \frac{1}{4}(D-p^2) = q \equiv 0 \pmod{q}\), and thus divisible by \(q\), it is equal to \(q\), and hence \(4q = D - p^2 = D - (2q-p)^2\), so \(q = p\) and\FA{q-F81-2-2}
\[D = p(p+4)\tag{2.}\]
is a product of two prime numbers. Moreover, \(p\) is the smallest of the prime numbers \(m\), and \(2p-1\) (for \(z = p-2\)) is the next smallest. It can be shown that \(m\) is also a prime number as long as \(z < 3p\), while for \(z = 3p\) and \(3(p+4)\) we have \(m = p(2p-1)\) and \((p+4)(2p+9)\). The factors \(2p-1\) and \(2p+9\) (\(p > 3\)) that occur here are also prime numbers.

In each of the two expressions \Go{en-q-F81-2-1}{(1.)} and \Go{en-q-F81-2-2}{(2.)}, \(p\) is the largest odd number below \(\sqrt{D}\). Thus \(p(p+4) = r^2 + 4\) can hold only if \(p = r\), and hence \(p = 1\), \(D = 5 = 1(1+4) = 1^2 + 4\).

For \(D\) to be a suitable number, it must first of all have form \Go{en-q-F81-2-1}{(1.)} or \Go{en-q-F81-2-2}{(2.)}. In both cases \(p\) is, after 1, the least number of the form \(m = \frac{1}{4}(D-z^2)\) for \(z < \sqrt{D}\). It is also necessary and sufficient that \(m\) not be divisible by any prime number \(q\) for which
\[q^2 \leq \frac{1}{4}(D-z^2) < \frac{1}{4}D, \qquad D > 4q^2.\]
Thus we must have
\[\begin{array}{cccccccc} q & = & 2 & 3 & 5 & 7 & 11 & \ldots \\ D & > & 16 & 36 & 100 & 196 & 484 & \ldots.\end{array}\]
So if \(D < 16\), there is no condition to meet other than \(D \equiv 1 \pmod{4}\). But if \(D > 16\), then \(\frac{1}{4}(D-z^2)\) must be odd, so that \(D \equiv 5 \pmod{8}\), and this is sufficient as long as \(D < 36\).

Let \(D > 36\) and let \(q < \sqrt{\frac{1}{4}D} < p\) be an odd prime number. It cannot divide \(D\), since in neither case does \(D\) have a prime factor \(< p\). Such a prime number \(q\) does not divide \(m = \frac{1}{4}(D-z^2)\) if \(D\) is a nonresidue modulo \(q\); but if \(D\) is a residue, then \(m > q\) and for some odd value \(z < \sqrt{D}\) \NFolio{F81}{971}it is divisible by \(q\). For there is an odd value \(z < q < \sqrt{\frac{1}{4}D} < p\) for which \(m\) is divisible by \(q\), and unless \(m = 1\), we have \(m \geq p > q\).

Thus \(D\) must be a nonresidue modulo 3, so \(D \equiv -1 \pmod{3}\), and this is sufficient as long as \(D < 100\), and so on. In this way we find the values
\[\begin{array}{ccccccccccc} D & = & 5 & 13 & 21 & 29 & 53 & 77 & 173 & 293 & 437\end{array}\]
and no others up to 10000\Fn{The discriminant of the form \(-x^2 + 7x + 7\) mentioned by \textsc{Speckmann}, \emph{\textsc{Grunerts} Archiv, Reihe II, Teil 16, p. 335,} is 77.}. Even for 173 it is enough to consider the prime numbers \(q = 2, 3\) and 5 alone.

The condition \(4q^2 < D\) reads \(q < \frac{1}{2}(p+1)\) in case \Go{en-q-F81-2-1}{(1.)} and \(q < \frac{1}{2}(p+3)\) in case \Go{en-q-F81-2-2}{(2.)}. \textsc{Remak} missed the fact that in the second case \(\frac{1}{2}(p+1)\) is even [cf. \Go{en-q-F81-2-3}{(3.)}] and therefore not a prime number. In both cases it is therefore enough that \(q < \frac{1}{2}p\). So we have the result:

I. \emph{Let \(D = p^2 + 4\), where \(p\) and \(D\) are prime numbers; or let \(D = p(p+4)\), where \(p\) and \(p+4\) are prime numbers of the form \(4n+3\). If \(D\) is then a nonresidue modulo every odd prime number \(q < \frac{1}{2}p\), then \(\frac{1}{4}(z^2-D)\) is a prime number as long as the odd number \(z\) is \(< 3p-2\) in the first case and \(< 3p\) in the second.}

Comparing the values found for negative and positive discriminants \(-d\) and \(+D\),
\[\begin{array}{ccccccccccc} d & = & 3 & 7 & 11 & 19 & 43 & 67 & 163 & & \\ D & = & 13 & & 21 & 29 & 53 & 77 & 173 & 293 & 437, \end{array}\]
we see that, except for \(d = 7\), \(d + 10\) is always a value of \(D\). This curious fact can be explained as follows: Since \(d \equiv 3 \pmod{8}\) (except for \(d = 7\)), it follows that \(d + 10 \equiv 5 \pmod{8}\). Moreover, if \(d > 27\), then \(d \equiv 1 \pmod{3}\), so \(d + 10 \equiv -1 \pmod{3}\). If \(d > 75\), then \(d \equiv \pm 2 \pmod{5}\), and the same holds for \(d + 10\). Thus for the number \(d = 163\), which is a nonresidue modulo \(q = 7\), \(D = 173\) is also a suitable number, because it is \(< 196\) and therefore need not satisfy any condition \(\pmod{7}\).

I now turn to my own derivation of these and more general results, and will give here, at once, another proof of formulas \Go{en-q-F81-2-1}{(1.)} and \Go{en-q-F81-2-2}{(2.)}. We have seen that \(D\) is either a prime number or a product of two distinct prime numbers. In the first case \(D = p^2 + (2s)^2\) can be \NFolio{F81}{972}written as a sum of two squares. Then \(\frac{1}{4}(D-p^2) = s^2\) is a prime number, so \(s = 1\) and \(D = p^2 + 4\). But if \(D = pq\) is a product of two prime numbers and \(q > p\), then \(\frac{1}{4}(D-p^2) = \frac{1}{4}(q-p)p\) is a prime number only if \(\frac{1}{4}(q-p) = 1\), so \(q = p+4\). In fact,\FA{q-F81-2-3}
\[p \equiv 3 \pmod{4}. \tag{3.}\]
For if \(p \equiv q \equiv 1\), we could write \(pq = D = r^2 + 4s^2\) as a sum of two squares, and as above we would have \(s = 1\) and \(D = r^2 + 4 = p^2 + 4p\), which is possible only for \(D = 5\).

\Head{\SecMark{F81-s3}{§ 3. D = 1 – 4p}§ 3. \(D = 1 - 4p\).}
A positive form
\[\varphi(x, y) = ax^2 + bxy + cy^2 = (a, b, c)\]
of (negative) discriminant \(b^2 - 4ac = D = -d\) is called reduced if
\[|b| \leq a \leq c.\tag{1.}\]
Then\FA{q-F81-3-2}
\[|b| \leq a \leq \sqrt{\frac{1}{3}d}, \tag{2.}\]
and\FA{q-F81-3-3}
\[a, \quad c, \quad a - |b| + c\tag{3.}\]
are, in order, the three smallest numbers that can be represented by \(\varphi\) (what is always meant is \emph{properly represented}). Hence there is only one reduced form in each class, except when \(a = c\) or \(c = a - |b| + c\).

If \(D\) is odd, and hence \(\equiv 1 \pmod{4}\), then \(b\) is odd too, since \(b \equiv D \pmod{2}\). I now assume that \(\frac{1}{4}(z^2+d)\) is a prime number for every odd number \(z \leq \sqrt{\frac{1}{3}d}\). Then \(\frac{1}{4}(1^2+d) = p\), so \(d = 4p-1\). Now if \(\varphi\) is any reduced form of such a discriminant, then by \Go{en-q-F81-3-2}{(2.)} \(\frac{1}{4}(b^2+d) = ac\) is a prime number, and therefore \(a = 1\) and \(|b| \leq a = 1\). Thus there are only the reduced form
\[\varphi = x^2 + xy + py^2 = (1, 1, p)\]
and the form \((1,\penalty300  -1,\penalty300  p)\) equivalent to \(\varphi\), and hence only one class, the principal class.

\NFolio{F81}{973}Conversely, I now assume that \(p\) is any positive number and that the positive forms of discriminant \(D = 1 - 4p\) are all equivalent to one another, and hence to the principal form \(\varphi\). If \(D\) were divisible by a square, there would be a \emph{Forma derivata}. If \(p = ac\) \((1 < a \leq c)\) were a composite number, then \((a,\penalty300  1,\penalty300  c)\) would be a reduced form different from \(\varphi\). Apart from the case \(p = 2\), \(D = -7\), \(p\) is an odd prime number, so
\[D \equiv 5 \pmod{8}. \tag{4.}\]

The numbers \(m\) represented by \(\varphi\) are all odd. The necessary condition for representation is that \(D\) be a residue modulo every prime factor of \(m\) that does not divide \(D\), and since there is only one class, this condition is also sufficient. Thus whenever \(m\) is represented by \(\varphi\), so is every divisor of \(m\). Since 1 and \(p\) are the two smallest values of \(m\) by \Go{en-q-F81-3-3}{(3.)}, no number between 1 and \(p\) can be represented by \(\varphi\), as is also immediately clear here from the formula \(4\varphi = (2x+y)^2 + (4p-1)y^2\). This gives the theorem:

I. \emph{If the positive forms of discriminant \(D = 1 - 4p\) are all equivalent to one another, then every number \(< p^2\) represented by such a form is a prime number.}

For otherwise \(m\) would have a factor \(\leq \sqrt{m} < p\), and that factor would still have to be represented by \(\varphi\). Thus \(\varphi(1, -2) = d\) is a prime number, and we can see in the same way that the number \(\varphi(p+2, 1) = p^2 + 4p + 2\) is one. In particular, for \(y = -1\), if \(x < p\), then \(x^2 - x + p\) is a prime number; or, setting \(2x - 1 = z\), \(\frac{1}{4}(z^2+d)\) is a prime number for every odd number \(z < \frac{1}{2}(d-1)\). This also proves Theorem I, \Go{en-F81-s1}{§ 1}.

From the table of 65 \emph{Numeri idonei} computed by \textsc{Euler} (G. § 303), we find that the admissible values are
\[\begin{array}{ccccccccc} p & = & 1 & 2 & 3 & 5 & 11 & 17 & 41 \\ d & = & 3 & 7 & 11 & 19 & 43 & 67 & 163. \end{array}\]

\Head{\SecMark{F81-s4}{§ 4. D = –8p or –4p}§ 4. \(D = -8p\) or \(-4p\).}
I will use the same method to treat a couple of even discriminants as well. If \((a,\penalty300  \pm 2b,\penalty300  c)\) is any positive reduced form of discriminant \(D = -8p\), then \(b \leq \sqrt{\frac{2}{3}p}\). I now assume that \(x^2 + 2p\) is a prime number or twice \NFolio{F81}{974}a prime number (according as \(x\) is odd or even) for every \(x \leq \sqrt{\frac{2}{3}p}\). To begin with, \(p\) is then a prime number (\(x = 0\)), which I will assume to be \(> 2\). Since \(b^2 + 2p = ac\), our assumption implies that \(a\) can only be \(1\) or \(2\), and the left side of \(2b \leq a\) can only be \(0\) or \(2\). But since we cannot have \(a = 2\), \(b = 1\), the only reduced forms are
\[\varphi = (1, 0, 2p), \qquad \psi = (2, 0, p), \tag{1.}\]
so there are exactly two classes.

Conversely, I now assume that there are no more than two classes for the discriminant \(D = -8p\) (\(p\) odd), and take the ambiguous forms \(\varphi\) and \(\psi\) as their representatives. If \(p = ac\) were a composite number, then \((a,\penalty300  0,\penalty300  2c)\) would be a further reduced form.

It follows immediately from the existence of genera and their characters that \(\varphi\) represents the residues and \(\psi\) the nonresidues \(\pmod{p}\), so that \(2\) is a nonresidue and
\[p \equiv 3 \text{ or } 5 \pmod{8}.\tag{2.}\]
Here is an elementary way to see this.

A form \((a,\penalty300  b,\penalty300  c)\) in an ambiguous class can be transformed into itself by an improper substitution \(\begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix}\). If we multiply the first of the two equations\FA{q-F81-4-3}
\[\begin{aligned} a &= a\alpha^2 + b\alpha\gamma + c\gamma^2 \\ b &= 2a\alpha\beta + b(\alpha\delta + \beta\gamma) + 2c\gamma\delta\end{aligned} \tag{3.}\]
by \(2\beta\) and the second by \(\alpha\), then, since \(\alpha\delta - \beta\gamma = -1\), subtraction gives (G. § 164, [5])\FA{q-F81-4-4}
\[a\beta - b\alpha - c\gamma = 0. \tag{4.}\]

Now if \(2\) is a residue modulo \(p\), then \(p\) can be represented in the form
\[p = a^2 - 2b^2,\]
where \(a\) is odd, and hence \((2a,\penalty300  4b,\penalty300  a)\) is a form of discriminant \(D = -8p\) and so belongs to an ambiguous class. For this form, equations \Go{en-q-F81-4-3}{(3.)} and \Go{en-q-F81-4-4}{(4.)} read
\[2a = 2a\alpha^2 + 4b\alpha\gamma + a\gamma^2\]
and
\[2a\beta - 4b\alpha - a\gamma = 0.\]
Thus \(4b\alpha\) is divisible by \(a\), and so is \(\alpha\), since \(4b\) and \(a\) are relatively prime. If we set \(\alpha = ay\), \(\gamma + 2by = x\), the first \NFolio{F81}{975}equation becomes \(2 = x^2 + 2py^2\), yet no number between \(1\) and \(2p\) can be represented by \(\varphi\).

If \(m\) is an odd number represented by \(\varphi\) or \(\psi\), every divisor of \(m\) has the same property. If \(m = rs\) is the smallest composite number relatively prime to \(D\) and represented by \(\psi\), then it is a nonresidue modulo \(p\). Hence of its factors one, \(r\), is a residue and the other, \(s\), a nonresidue, so \(r\) can be represented by \(\varphi\) and \(s\) by \(\psi\). By \Go{en-q-F81-3-3}{(3.)}, \Go{en-F81-s3}{§ 3}, the smallest odd number (\(> 1\)) represented by \(\varphi\) is \(2p + 1\); the smallest number represented by \(\psi\) is \(p\). Thus \(p(2p + 1) = \psi(p, 1)\) is the number \(m\) we were looking for\Rem{21}. In the same way we find that, among the odd numbers represented by \(\varphi\), \(\varphi(p, 1) = p(p + 2)\) is the smallest composite one. If, then, we assume that \(x^2 + 2p\) is a prime number or twice a prime number for every \(x \leq \sqrt{\frac{2}{3}p}\), or if we assume that the class number for the discriminant \(D = -8p\) is \(2\), the following theorems hold:

I. \emph{If \(x\) is odd, then every number of the form \(\varphi = x^2 + 2py^2\) is a prime number provided \(\varphi < p(p + 2) = \varphi(p, 1)\).}

II. \emph{If \(y\) is odd, then every number of the form \(\psi = 2x^2 + py^2\) is a prime number provided \(\psi < p(2p + 1) = \psi(p, 1)\).}

III. \emph{If \(x < p\), then \(2x^2 + p\) is a prime number; if \(x < \frac{1}{2}(p + 1)\), then \(4x(x - 1) + 2p + 1\) is a prime number.}

IV. \emph{If \(x^2 + 2p\) is a prime number or twice a prime number when \(x \leq \sqrt{\frac{2}{3}p}\), then it is also one or the other when \(x < p\) or when \(x\) is even and \(< 2p\).}

According to \textsc{Euler}'s table,
\[p = 3 \quad 5 \quad 11 \quad 29\]
are suitable numbers.

We can treat the fundamental number \(D = -4p\) in the same way. Here I assume \(p \equiv 1 \pmod{4}\) so that no derived form exists. I assume that \(x^2 + p\) is a prime number or twice a prime number for every \(x < \sqrt{\frac{1}{3}p}\); or I assume that the class number for the discriminant \(D = -4p\) is \(2\). Then, if we set \(2q = p + 1\), the following theorems hold:

V. \emph{Every odd number of the form \(\varphi = x^2 + py^2 < q^2\), or of the form \(\psi = 2x^2 + 2xy + qy^2 < pq\), is a prime number.}

VI. \emph{If \(x\) and \(y\) are odd, then every number \(\frac{1}{2}(x^2 + py^2) < pq\) is a prime number.}

\NFolio{F81}{976}VII. \emph{If \(\varphi = x^2 + py^2\)} and \emph{\(\psi = 2x^2 + 2xy + qy^2\), then the smallest composite numbers that can be represented by \(\varphi\) or \(\psi\) are}
\[q^2 = \varphi\left(\frac{1}{2}(p - 1), 1\right), \qquad pq = \psi(q, -1).\]

VIII. \emph{If \(x < q\), then \(2x(x - 1) + q\) is a prime number.}

IX. \emph{If \(x^2 + p\) is a prime number or twice a prime number when \(x < \sqrt{\frac{1}{3}p}\), then it is also one or the other when \(x < \frac{1}{2}(p - 1)\) or when \(x\) is odd and \(< p\).}

If it were not true that
\[p \equiv 5 \pmod{8}, \tag{5.}\]
then \(p\) could be represented in the form \(p = 2a^2 - b^2\), and considering an improper transformation of the form \((2a,\penalty300  2b,\penalty300  a)\) into itself would lead to an equation \(2 = x^2 + py^2\). The suitable values
\[p = 5 \quad 13 \quad 37, \qquad q = 3 \quad 7 \quad 19\]
are unfortunately very small.

\Head{\SecMark{F81-s5}{§ 5. D = p2 + 4p or p2 + 4}§ 5. \(D = p^2 + 4p\) or \(p^2 + 4\).}
An indefinite form \(\varphi = (a,\penalty300  b,\penalty300  c)\) of (positive) discriminant \(D\) is called reduced if
\[b < \sqrt{D}, \qquad b > \sqrt{D} - 2|a|, \qquad b > \sqrt{D} - 2|c|.\tag{1.}\]
Hence \(b > 0\) and \(ac < 0\). If \(h\) is the greatest number that is \(\equiv D \pmod{2}\) and \(< \sqrt{D}\), and we set \(b = h - 2l\), we can write these conditions in the form
\[l \geq 0, \qquad l < |a|, \qquad l < |c|.\tag{2.}\]

I assume that \(m = \frac{1}{4}(D - z^2)\) is a prime number for every odd \(z < \sqrt{\frac{1}{5}D}\). Then it is also a prime number as long as \(z < \sqrt{D}\). For let \(z = b\) be the smallest odd value for which \(\frac{1}{4}(D - b^2) = ac\) is composite. If \(b < \sqrt{D}\), we still have \(b \geq \sqrt{\frac{1}{5}D}\), so \(5b^2 \geq D = b^2 + 4ac\), and hence \(b^2 \geq ac\). We can assume that \(b > a\) (\(> 1\)), except in the case \(b = a = c = \sqrt{\frac{1}{5}D}\), which is of no interest. \NFolio{F81}{977}Then
\[b - 2a < b, \quad 2a - b < b, \quad b' = |b - 2a| < b, \quad c' = c + b - a > 0,\]
and \(m = \frac{1}{4}(D - b'^2) = ac'\). But since \(m\) is a prime number for \(z = b' < b\), we have \(c' = 1\), so \(a + c < b + c = a + 1\), which is impossible.

In every \emph{reduced} form, \(0 < b < \sqrt{D}\), and hence \(\frac{1}{4}(D - b^2) = ac\) is a prime number, so either \(a\) or \(c = \pm 1\) and consequently \(l = 0\), \(b = h\). If \(p\) is an odd number and \(D = p^2 + 4\) or \(p(p + 4)\), then \(h = p\). In the second case
\[D = p(p + 4), \tag{3.}\]
there are therefore only the 4 reduced forms\FA{q-F81-5-4}
\[(1, p, -p)\ (-p, p, 1) \qquad (-1, p, p)\ (p, p, -1), \tag{4.}\]
which make up two different periods. Thus the ambiguous forms
\[\varphi = (1, p, -p), \qquad \varphi' = (-1, p, p)\tag{5.}\]
represent two different classes.

Conversely, if we now assume that there are no more than 2 classes for \(D = p(p + 4)\), then there is no reduced form different from the 4 forms \Go{en-q-F81-5-4}{(4.)}.

An ambiguous form \((a,\penalty300  b,\penalty300  c)\) is properly equivalent (\(\infty\)) to the opposite form \((a,\penalty300  -b,\penalty300  c)\). Hence \(-\varphi \infty \varphi'\) and can be used in place of \(\varphi'\) as a representative of the second class. If \(a\) can be represented by \(\varphi\), then \(-a\) can be represented by \(-\varphi \infty \varphi'\).

The form \(\varphi\) represents only odd numbers, for example\FA{q-F81-5-6}
\[\varphi(0, 1) = -p, \qquad \varphi(2, 1) = p + 4, \qquad \varphi(1, 2) = -(2p - 1), \qquad \varphi(3, 1) = 2p + 9. \tag{6.}\]
If the positive number \(m\) can be represented by \(|\varphi|\), that is, by \(+\varphi\) or \(-\varphi\), so can every divisor of \(m\).

If \(p = 3\), then \(1\), \(p = 3\), \(2p - 1 = 5\), \(p + 4 = 7\) are the smallest numbers represented by \(|\varphi|\). But if \(p > 3\), I will show that
\[1, \quad p, \quad p + 4, \quad 2p - 1\]
are these smallest numbers, in order.

Let \(a > 1\) be a number represented by \(|\varphi|\), and let \(\psi = (a,\penalty300  b,\penalty300  \varepsilon c)\), where \(\varepsilon = \pm 1\), \(c > 0\), be a form of discriminant \(D\) in which \(p \geq b > p - 2a\), or, if we set \(b = p - 2l\), \(l \geq 0\) and \(l < a\). If \(l\) \NFolio{F81}{978}were also \(< c\), then \(\psi\) would be a reduced form different from the 4 forms \Go{en-q-F81-5-4}{(4.)}, except when \(a = p\). Hence\FA{q-F81-5-7}
\[c \leq l < a. \tag{7.}\]
I first consider the case \(c = 1\) and show that \(a\) must be \(p\) or \(p + 4\) if \(1 < a < 2p - 1\). Then \(b^2 = p^2 + 4p + 4\varepsilon a\) lies between \(p^2 + 4p + 4\varepsilon\) and \(p^2 + 4p + 4\varepsilon(2p - 1)\), hence for \(\varepsilon = +1\) between \((p + 2)^2\) and \((p + 6)^2\), and for \(\varepsilon = -1\) between \((p + 2)^2\) and \((p - 2)^2\). But there is only one odd number \(|b|\) between \(p + 2\) and \(p + 6\). Thus for \(\varepsilon = +1\) we have \(|b| = p + 4\), \(a = p + 4\), and for \(\varepsilon = -1\) we have \(|b| = p\), \(a = p\).

Now let \(c \geq 1\), and let \(a\) be the smallest number after 1 that can be represented by \(|\varphi|\). Since \(c < a\) by \Go{en-q-F81-5-7}{(7.)}, and since \(c\) can be represented by \(|\varphi|\), we have \(c = 1\), and thus \(a = p\). Consequently every number \(m < p^2\) represented by \(|\varphi|\) is a prime number, for example the numbers \Go{en-q-F81-5-6}{(6.)}. The number \(p + 2\) would also be a prime number if it could be represented by \(|\varphi|\). But since \(p\), \(p + 2\), \(p + 4\) form a complete residue system \(\pmod{3}\), \(p + 2\) is divisible by 3. Hence \(p + 2\) cannot be represented by \(|\varphi|\); the next number after \(p\) is \(p + 4\).

If \(a\) is the smallest number after \(p + 4\) that can be represented by \(|\varphi|\), then by \Go{en-q-F81-5-7}{(7.)} \(c = 1\), \(p\) or \(p + 4\). If \(c = 1\), then \(a = 2p - 1\). If \(c = p\), then by the equation
\[(p - 2l)^2 - 4\varepsilon ac = p(p + 4),\]
\(l\) is divisible by \(p\), and by \Go{en-q-F81-5-7}{(7.)} \(p \leq l < a \leq 2p - 1\), so \(l = p\), \(a = 1\). If \(c = p + 4\), then \(l + 2\) is divisible by \(p + 4\), and \(p + 4 \leq l \leq 2p - 1\), so \(p + 4 < l + 2 < 2(p + 4)\), yet there is no number divisible by \(p + 4\) between these bounds. From these results it follows:

I. \emph{Every number of the form \(\varphi = x^2 + pxy - py^2\) that is \(< (2p - 1)^2\) in absolute value and is not divisible by \(p\) or \(p + 4\) is a prime number.}

If we set \(y = 1\), \(z = 2x + p\), then \(\frac{1}{4}(z^2 - D)\) is a prime number when \(z\) is odd and \(z^2 < p(p + 4) + 4(2p - 1)^2\), except for \(z = 3p\) and \(3(p + 4)\), when it is a product of two prime numbers, \(p(2p - 1)\) and \((p + 4)(2p + 9)\). Also, \((4p - 1)^2 \leq p(p + 4) + 4(2p - 1)^2\), with equality only for \(p = 3\).

II. \emph{If \(z\) is odd and \(p > 3\), then \(\frac{1}{4}(z^2 - D)\) is a prime number when \(z < 4p + 1\), except for \(z = 3p\) and \(3(p + 4)\).}

III. \emph{If \(x < 2p + 1\) \((p > 3)\), then \(x^2 - x - \frac{1}{4}(p^2 + 4p - 1)\) is a prime number, except for \(x = \frac{1}{2}(3p + 1)\)} and \(x = \frac{1}{2}(3p + 13)\).

\NFolio{F81}{979}Suitable values are
\[\begin{array}{lccccc} p & = & 1 & 3 & 7 & 19 \\ p + 4 & = & 5 & 7 & 11 & 23 \\ D & = & 5 & 21 & 77 & 437. \end{array}\]

It follows from the theory of genera that \(\varphi\) represents only residues and \(-\varphi\) only nonresidues modulo \(p\) or \(p + 4\). Hence \(-1\) is a nonresidue, and \(p = 4n + 3\). We can also see this as follows. If \(p = 4n + 1\), then \(D = b^2 + (2a)^2\) can be represented as a sum of two squares, and \(\psi = (a,\penalty300  b,\penalty300  -a)\) is a form of discriminant \(D\). Since \((a,\penalty300  b,\penalty300  c) \infty (c,\penalty300  -b,\penalty300  a)\), we have \(\psi \infty -\psi\). Now \(\psi\) is equivalent to one of the two forms \(\varphi\) or \(-\varphi\), so \(-\psi\) is equivalent to the other. Thus we would have \(\varphi \infty -\varphi \infty \varphi'\), although they belong to different periods.

Since \(2^2 \equiv -p \pmod{p + 4}\) and \(2^2 \equiv p + 4 \pmod{p}\), \(p + 4\) can be represented only by \(\varphi\), and \(p\) only by \(-\varphi\).

In the same way, only more simply, we can deal with the case
\[D = p^2 + 4.\tag{8.}\]
The form
\[\varphi = (1, p, -1)\tag{9.}\]
makes up a period of reduced forms with \(\varphi' = (-1,\penalty300  p,\penalty300  1)\). Thus if we assume that the class number is 1, \(\varphi\) and \(\varphi'\) are the only reduced forms. Since we must also have \(-\varphi \infty \varphi\), whenever \(m\) is represented by \(\varphi\), so are \(-m\) and every divisor of \(m\). Only odd numbers can be represented by \(\varphi\), for example\FA{q-F81-5-10}
\[\varphi(1, 1) = p, \quad \varphi(1, 2) = 2p - 3, \quad \varphi(2, 1) = 2p + 3, \quad \varphi(2, p) = D. \tag{10.}\]
Among the numbers represented by \(\varphi\), 1, \(p\) and \(2p - 3\) are the smallest. It follows:

IV. \emph{Every number of the form \(x^2 + pxy - y^2\) that is \(< (2p - 3)^2\) in absolute value and is not divisible by \(p\) is a prime number.}

This holds in particular for the numbers \Go{en-q-F81-5-10}{(10.)}.

If we set \(y = 1\), \(2x + p = z\), then \(4\varphi = z^2 - D\). So if \(z\) is odd and \(z^2 < p^2 + 4 + 4(2p - 3)^2\), then \(\varphi\) is a prime number or is divisible by \(p\). In the latter case \(z^2 \equiv D \equiv 4 \pmod{p}\), so \(z \equiv \pm 2\). For \(z = p \pm 2\), \(\varphi = \pm p\) is a prime number. For \(z = 3p \pm 2\), \(\varphi = p(2p \pm 3)\) is a product of two prime numbers. The value \(z = 5p - 2\) is already too large. I also note that \((4p - 5)^2 < p^2 + 4 + 4(2p - 3)^2\) if \(p > 5\).

\NFolio{F81}{980}V. \emph{If \(z\) is an odd number, then \(\frac{1}{4}(z^2 - D)\) is a prime number when \(z < 3p - 2\), or when (for \(p > 5\)) \(3p + 2 < z < 4p - 3\).}

VI. \emph{If \(x < 2p - 1\), but is not equal to \(\frac{1}{2}(3p - 1)\) or \(\frac{3}{2}(p + 1)\), then for \(p > 5\)}
\[x^2 - x - \frac{1}{4}(p^2 + 3)\]
\emph{is a prime number.}

Suitable values are
\[\begin{array}{lccccccc} p & = & 3 & 5 & 7 & 13 & 17 \\ D & = & 13 & 29 & 53 & 173 & 293. \end{array}\]

Similar theorems can be derived for any discriminant whose classes of forms are all ambiguous, so that each genus contains only one class.

\UnitStart{F82}{1}{1913a. Reduction of Indefinite Quadratic Forms}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1913, pp.~202–211}
\NFolio{F82}{202}\ChapTitle{On the Reduction of Indefinite Binary Quadratic Forms}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
As an introduction to investigations on indefinite binary quadratic forms that Mr. I. \textsc{Schur} will publish here, I would like to communicate the account that I have always given of their \emph{reduction}. In \textsc{Gauss}, and even in \textsc{Dirichlet}, this theory is still quite complicated. It took Mr. \textsc{Mertens} (\emph{\textsc{Crelle}'s Journal, vol. 89, p. 332}) to find the simplest derivation, and in essentials I follow his method. The variant of his deduction that Mr. H. \textsc{Weber} gave in his \emph{Lehrbuch der Algebra \textup{[Textbook of Algebra]}, vol. I,} § 132, can be applied only in the case where the coefficients of the form are integers, because it rests on the periodicity of the continued fraction expansion. The account of Mr. \textsc{Markoff}, \emph{Math. Ann. vol. 15, p. 381}, and the later one of \textsc{Minkowski}, \emph{Math. Ann. vol. 54, p. 91}, start from the theorem of \textsc{Lagrange}, which in my account (\Go{en-F82-s5}{§ 5}) appears as the final result of the development.

\Head{\SecMark{F82-s1}{§ 1}§ 1.}
In the binary quadratic form
\[\varphi(x, y) = ax^2 + bxy + cy^2 = (a, b, c)\]
of positive discriminant
\[b^2 - 4ac = D = R^2,\]
let the coefficients be arbitrary real quantities, while the variables are to take only integer values. The case \(D = 0\) is excluded, as is the case in which the equation \(a + bz + cz^2 = 0\) has rational roots. Of these roots
\[r = -\frac{R + b}{2c} = \frac{2a}{R - b}, \qquad s = \frac{R - b}{2c} = -\frac{2a}{R + b},\]
we call \(r\) the \emph{first} and \(s\) the \emph{second} (\(R > 0\)). Thus the form \(\varphi\) does not take the value \(0\), \(a\) and \(c\) are always different from \(0\), and neither \(r\) \NFolio{F82}{203}nor \(s\) is \(0\) or \(\infty\); we never have \(b = \pm R\) or, if \(\beta\) is an integer, \(\pm R = b' = b + 2a\beta\) (or \(b + 2c\beta\)), because \(b'\) is the second coefficient of an equivalent (parallel) form.

Two forms \(\varphi(x, y)\) and \(\varphi'(x', y')\) are called (properly) equivalent if \(\varphi\) is taken to \(\varphi'\) by a substitution\FA{q-F82-1-1}
\[P = \begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix}, \qquad \begin{aligned} x &= \alpha x' + \beta y' \\ y &= \gamma x' + \delta y'\end{aligned} \tag{1.}\]
whose coefficients are \emph{integers} and whose determinant is \(\alpha\delta - \beta\gamma = +1\). If \(r'\) is the first root of \(\varphi'\), then\FA{q-F82-1-2}
\[r = \frac{\gamma + \delta r'}{\alpha + \beta r'}. \tag{2.}\]
I denote by \((\delta)\) the special substitution
\[(\delta) = \begin{pmatrix} 0 & -1 \\ +1 & \delta \end{pmatrix}, \qquad r = -\delta - \frac{1}{r'}. \tag{3.}\]
It takes \(\varphi = (a,\penalty300  b,\penalty300  a_1)\) to the \emph{neighboring} form (on the right) \(\varphi_1 = (a_1,\penalty300  b_1,\penalty300  a_2)\), where\FA{q-F82-1-4}
\[b_1 + b = 2a_1\delta, \qquad a_2 = a - b\delta + a_1\delta^2 = a + \frac{1}{2}\delta(b_1 - b).\tag{4.}\]
I also express the fact that \(\delta\) is an integer in the first equation by the congruence \(b_1 \equiv -b \pmod{2a_1}\).

A form \((a,\penalty300  b,\penalty300  c)\) is called \emph{reduced} if\FA{q-F82-1-5}
\[b < R, \qquad b > R - 2|a|, \qquad b > R - 2|c|.\tag{5.}\]
Then
\[|R + b|(R - b) = 4|ac| > (R - b)^2, \qquad |R + b| > R - b, \qquad b > 0,\]
and
\[b^2 < R^2 = b^2 - 4ac, \qquad ac < 0,\]
hence
\[(b + 2|a|)^2 > R^2 = b^2 + 4|ac|, \qquad b > |c| - |a|.\]
Likewise, \(b > |a| - |c|\), so \(b > |a + c|\), and finally
\[R^2 = b^2 - 4ac > (a + c)^2 - 4ac = (a - c)^2.\]

Thus in every reduced form
\[b > 0, \qquad ac < 0, \qquad b > |a + c|, \qquad R > |a - c|. \tag{6.}\]

The most important consequences, however, follow from another form of the reduction conditions:

\NFolio{F82}{204}I. \emph{If \(\varphi\) is a reduced form, then \(b > |R - 2e|\) both when \(e = |a|\) and when \(e = |c|\). Conversely, if even for just one of the two outer coefficients}\FA{q-F82-1-7}
\[R > b > |R - 2e|,\tag{7.}\]
\emph{then \(\varphi\) is a reduced form.}

For since in a reduced form\FA{q-F82-1-8}
\[4|ac| = R^2 - b^2 = (R + b)(R - b),\tag{8.}\]
the first two of the 4 inequalities\FA{q-F82-1-9}
\[\begin{aligned} 2|a| &> R - b, & \qquad 2|c| &> R - b, \\ 2|a| &< R + b, & \qquad 2|c| &< R + b \end{aligned} \tag{9.}\]
imply the other two. Therefore
\[b > R - 2e, \qquad b > 2e - R, \qquad b > |R - 2e|.\]
Conversely, from \Go{en-q-F82-1-7}{(7.)} with, say, \(e = |a|\), we get the first and third inequalities \Go{en-q-F82-1-9}{(9.)}, and from these, by \Go{en-q-F82-1-8}{(8.)}, the other two.

I want to bring out the meaning of this theorem more clearly. If we know which of the two quantities \(|a|\) and \(|c|\) is smaller, say \(|a|\), then of the 3 conditions \Go{en-q-F82-1-5}{(5.)}, the third follows from the second. It follows from \(R^2 = b^2 + 4|ac|\) that \(R - 2|a| > 0\). But by Theorem I the condition \(b > R - 2|c|\) alone is also sufficient, provided that \(2|c| < R\), which, as I will show, is usually the case. If, however, \(2|c| > R\), the last two conditions \Go{en-q-F82-1-5}{(5.)} can be replaced by \(b > 2|c| - R\). If for one of the two outer coefficients\FA{q-F82-1-10}
\[R > b > R - 2e \geq 0, \tag{10.}\]
then \(\varphi\) is certainly a reduced form.

Of the two roots of the form \(\varphi\), the first, \(r\), has the same sign as \(a\), and the second, \(s\), the same sign as \(c\). From \Go{en-q-F82-1-9}{(9.)} we get
\[|r| > 1, \qquad |s| < 1, \qquad rs < 0\tag{11.}\]
as necessary and sufficient conditions for reduction. Thus if \(a > 0\), then \(r > 1 > 0 > s > -1\); but if \(a < 0\), then \(r < -1 < 0 < s < 1\). Of the three numbers \(1,\penalty300  0,\penalty300  -1\), exactly two always lie between \(r\) and \(s\). Hence \(a + bz + cz^2\) is positive for \(z = +1\) and negative for \(z = -1\). This gives the \emph{rational} form of the reduction conditions
\[\varphi(1, 1) > 0, \qquad \varphi(1, -1) < 0, \qquad \varphi(1, 0)\,\varphi(0, 1) < 0\tag{12.}\]
or
\[b > |a + c|, \qquad ac < 0. \tag{13.}\]

\NFolio{F82}{205}\Head{\SecMark{F82-s2}{§ 2}§ 2.}
Every reduced form \(\varphi_0 = (a_0,\penalty300  b_0,\penalty300  -a_1)\) with roots \(r\) and \(s\) has one and only one neighboring form \(\varphi_1 = (-a_1,\penalty300  b_1,\penalty300  a_2)\) on the right that is also reduced. If \(r'\) and \(s'\) are its roots, the formulas\FA{q-F82-2-1}
\[\begin{aligned} r &= -\delta - \frac{1}{r'}, & \qquad |r| &= |\delta| + \frac{1}{|r'|}, \\ \frac{1}{s'} &= -\delta - s, & \qquad \frac{1}{|s'|} &= |\delta| + |s| \end{aligned} \tag{1.}\]
show this. The sign of \(\delta\) is the same as that of \(-a_1\), and \(|\delta|\) is the greatest integer \(E(|r|) = E\left(\frac{1}{|s'|}\right)\) less than \(|r|\) or less than \(\frac{1}{|s'|}\). Likewise, \(\varphi_0\) has one and only one neighboring reduced form \(\varphi_{-1} = (-a_{-1},\penalty300  b_{-1},\penalty300  a_0)\) on the left. By continuing this procedure from \(\varphi_0\), we get a chain of reduced forms
\[\cdots \varphi_{-2}, \varphi_{-1}, \varphi_0, \varphi_1, \varphi_2, \cdots,\]
in which the form
\[\varphi_\lambda = ((-1)^\lambda a_\lambda, b_\lambda, (-1)^{\lambda+1} a_{\lambda+1})\tag{2.}\]
is a neighbor of \(\varphi_{\lambda-1}\), and \(\varphi_{\lambda-1}\) is taken to \(\varphi_\lambda\) by the substitution \(((-1)^\lambda k_\lambda)\). Any one of its members determines the whole chain; the chain of \(\varphi_0\) is also the chain of \(\varphi_\lambda\). We may therefore assume that \(a_0\) is positive. Then all the quantities \(a_\lambda\), \(b_\lambda\), \(k_\lambda\) are positive. The infinitely many members of the chain are all different from one another, except when \(a_0\), \(b_0\), \(a_1\) are in rational ratios. Then a finite (even) number of forms repeats periodically without end.

By \Go{en-q-F82-1-4}{(4.)} \Go{en-F82-s1}{§ 1},\FA{q-F82-2-3}
\[b_\lambda + b_{\lambda-1} = 2a_\lambda k_\lambda, \qquad a_{\lambda+1} = a_{\lambda-1} + \frac{1}{2}k_\lambda(b_{\lambda-1} - b_\lambda), \tag{3.}\]
and if \((-1)^\lambda r_\lambda\) and \(-(-1)^\lambda s_\lambda\) are the roots of \(\varphi_\lambda\), then
\[r_\lambda = \frac{R + b_\lambda}{2a_{\lambda+1}} = \frac{2a_\lambda}{R - b_\lambda}, \qquad s_\lambda = \frac{R - b_\lambda}{2a_{\lambda+1}} = \frac{2a_\lambda}{R + b_\lambda}\tag{4.}\]
and, by \Go{en-q-F82-2-1}{(1.)},
\[r_{\lambda-1} = k_\lambda + \frac{1}{r_\lambda}, \qquad \frac{1}{s_\lambda} = k_\lambda + s_{\lambda-1}, \qquad k_\lambda = E(r_{\lambda-1}) = E\left(\frac{1}{s_\lambda}\right).\tag{5.}\]
Hence, if \(\mu > \lambda\), so that \(\varphi_\mu\) stands to the right of \(\varphi_\lambda\),
\[r_\lambda = (k_{\lambda+1}, k_{\lambda+2}, \cdots k_\mu, r_\mu), \qquad \frac{1}{s_\mu} = \left(k_\mu, k_{\mu-1}, \cdots k_{\lambda+1}, \frac{1}{s_\lambda}\right). \tag{6.}\]

\NFolio{F82}{206}If we set \((-1)^\lambda r_\lambda = r\) and \((-1)^\mu r_\mu = r'\), then \(\varphi_\lambda\) is taken to \(\varphi_\mu\) by the substitution
\[(-1)^\lambda r = (k_{\lambda+1}, k_{\lambda+2}, \cdots k_\mu, (-1)^\mu r'),\tag{7.}\]
and conversely \(\varphi_\mu\) is taken to \(\varphi_\lambda\) by the substitution
\[(-1)^{\mu+1} \frac{1}{r'} = \left(k_\mu, k_{\mu-1}, \cdots k_{\lambda+1}, (-1)^{\lambda+1} \frac{1}{r}\right).\tag{8.}\]
Furthermore,
\[\begin{aligned} \frac{R + b_{\lambda-1}}{2a_\lambda} &= r_{\lambda-1} = (k_\lambda, k_{\lambda+1}, k_{\lambda+2}, \cdots), \\ \frac{R - b_{\lambda-1}}{2a_\lambda} &= s_{\lambda-1} = (0, k_{\lambda-1}, k_{\lambda-2}, \cdots), \end{aligned} \tag{9.}\]
\[\frac{R}{a_\lambda} = (k_\lambda, k_{\lambda+1}, k_{\lambda+2}, \cdots) + (0, k_{\lambda-1}, k_{\lambda-2}, \cdots), \tag{10.}\]
\[\frac{b_\lambda}{a_\lambda} = (k_\lambda, k_{\lambda-1}, k_{\lambda-2}, \cdots) - (0, k_{\lambda+1}, k_{\lambda+2}, \cdots). \tag{11.}\]

If we regard \(\varphi\) and \(\psi\) as equivalent in the wider sense when \(\varphi\) can be taken to \(\varkappa\psi\) by a substitution \Go{en-q-F82-1-1}{(1.)} \Go{en-F82-s1}{§ 1}, then each class of forms is determined by an infinite sequence of positive \((> 0)\) integers \(k_\lambda\).

Since \(b_\lambda < R\), \(b_\lambda > R - 2a_\lambda\), \(b_{\lambda-1} > R - 2a_\lambda\), it follows from \Go{en-q-F82-2-3}{(3.)} that
\[a_\lambda k_\lambda < R, \qquad a_\lambda (k_\lambda + 2) > R. \tag{12.}\]
Thus we always have \(a_\lambda < R\), and usually \(2a_\lambda < R\); the latter need not hold only when \(k_\lambda = 1\). If \(K\) is the maximum of the numbers \(k_\lambda\) and \(A\) the greatest lower bound of the numbers \(a_\lambda\), then
\[A k_\lambda < R, \qquad a_\lambda (K + 2) > R, \qquad AK < R < A(K + 2). \tag{13.}\]

Thus if \(A = 0\), then \(K = \infty\); but if \(A > 0\), then \(K\) is finite.

For the case in which the coefficients \(a\), \(b\), \(c\) of \(\varphi\) are integers, I will add one remark that is of practical importance in finding the chain (period) of the form \(\varphi\), but that, despite its elementary character, I have not found in \textsc{Euler} or in any other account I know. If \(h\) is the greatest integer that is \(< R\) and \(\equiv D \pmod{2}\), I set \(b = h - 2l\), where \(l\) is an integer. Then the reduction conditions \Go{en-q-F82-1-5}{(5.)} \Go{en-F82-s1}{§ 1} read
\[l \geq 0, \qquad l < |a|, \qquad l < |c|, \tag{14.}\]
and formulas \Go{en-q-F82-2-3}{(3.)}, if \(b_\lambda = h - 2l_\lambda\), read
\[h - l_{\lambda-1} = a_\lambda k_\lambda + l_\lambda, \qquad a_{\lambda+1} = a_{\lambda-1} + k_\lambda (l_\lambda - l_{\lambda-1}). \tag{15.}\]
\NFolio{F82}{207}Now if the values of \(a_{\lambda-1}\), \(a_\lambda\) and \(l_{\lambda-1}\) are known from the form \(\varphi_{\lambda-1}\), the first formula gives both positive numbers \(k_\lambda\) and \(l_\lambda\) at one stroke. For since \(l_\lambda < a_\lambda\), \(k_\lambda\) is the quotient and \(l_\lambda\) the remainder when \(h - l_{\lambda-1}\) is divided by \(a_\lambda\). The second formula then gives \(a_{\lambda+1}\).

\Head{\SecMark{F82-s3}{§ 3}§ 3.}
I will now show that two equivalent reduced forms \(\varphi\) and \(\varphi'\) belong to the same chain. Let \Go{en-q-F82-1-1}{(1.)} \Go{en-F82-s1}{§ 1} be the substitution that transforms \(\varphi\) into \(\varphi'\), or any one of them if there are several.

If \(\varphi_1\) and \(\varphi'_1\) follow \(\varphi\) and \(\varphi'\) in their chains, then any two of these four forms are equivalent. We can therefore assume from the outset that the first coefficients of \(\varphi\) and \(\varphi'\) are positive. Then their first roots \(r\) and \(r'\) are positive, and their second roots, which I will denote by \(-s\) and \(-s'\), are negative. Equation \Go{en-q-F82-1-2}{(2.)} \Go{en-F82-s1}{§ 1} then also holds if we replace \(r\) and \(r'\) by \(-s\) and \(-s'\). The coefficients of \(P\) have certain properties in this case:

\emph{We always have \(\beta\gamma \geq 0\), and \(\beta\gamma = 0\) only when \(\beta = \gamma = 0\).}

Since we can replace \(P\) by \(-P\), take \(\alpha > 0\), or take \(\gamma > 0\) if \(\alpha = 0\). But this last case cannot occur. Otherwise \(\beta\gamma = -1\), \(\beta = -1\), \(\gamma = 1\), \(r = -\delta - \frac{1}{r'}\), so that \(\delta = -r - \frac{1}{r'} < -1\), but at the same time \(\delta = +s + \frac{1}{s'} > 1\). Hence \(\alpha \geq 1\).

Equation \Go{en-q-F82-1-2}{(2.)} \Go{en-F82-s1}{§ 1} can be put in the form
\[(\alpha r - \gamma) \left(\frac{\alpha}{r'} + \beta\right) = 1, \qquad (\alpha s + \gamma) \left(\frac{\alpha}{s'} - \beta\right) = 1.\tag{1.}\]

If \(\beta = 0\), then \(\alpha = \delta = 1\), \(\gamma = s' - s\), \(|\gamma| < 1\), so \(\gamma = 0\). Conversely, if \(\gamma = 0\), then \(\beta = \frac{1}{r} - \frac{1}{r'}\), \(|\beta| < 1\), so \(\beta = 0\). Then \(P\) is the identity substitution, so \(\varphi = \varphi'\).

\emph{If \(\beta > 0\), then \(\gamma \geq \alpha\):}
\[\frac{\alpha}{r'} + \beta > 1, \qquad \alpha r - \gamma < 1, \qquad \gamma + 1 > \alpha r > \alpha.\]
\emph{If \(\gamma > 0\), then \(\beta \geq \alpha\):}
\[\alpha s + \gamma > 1, \qquad \frac{\alpha}{s'} - \beta < 1, \qquad \beta + 1 > \frac{\alpha}{s'} > \alpha.\]
Thus in every case \(\beta\gamma > 0\), \(\alpha\delta > 1\), so \(\delta\) is also positive. If \(\beta\) and \(\gamma\) are both negative, all the coefficients of the inverse \NFolio{F82}{208}substitution
\[P^{-1} = \begin{pmatrix} \delta & -\beta \\ -\gamma & \alpha\end{pmatrix}\]
are positive. By interchanging \(\varphi\) and \(\varphi'\) if necessary, we can make all the coefficients of \(P\) itself positive. Then, as shown above,
\[\begin{array}{lll} \gamma \geq \alpha, & \gamma\delta \geq \alpha\delta > \beta\gamma, & \delta > \beta, \\ \beta \geq \alpha, & \beta\delta \geq \alpha\delta > \beta\gamma, & \delta > \gamma, \end{array}\]
so
\[\beta \geq \alpha, \qquad \gamma \geq \alpha, \qquad \delta > \beta, \qquad \delta > \gamma. \tag{2.}\]

If \(\beta\) and \(\delta > \beta\) are two positive relatively prime numbers, we can always determine in just one way two positive numbers \(\xi = \alpha\) and \(\eta = \gamma\) such that \(\delta\xi - \beta\eta = 1\) and also \(\xi \leq \beta\), so that \(\eta < \delta\). Following \textsc{Bachet}, expand
\[\frac{\delta}{\beta} = (k_1, k_2, \cdots k_\mu)\]
as a continued fraction in which \(k_2, \cdots k_\mu\) are positive. We can choose \(\mu\) even, and then the continued fraction is completely determined. Since \(\delta > \beta\), we also have \(k_1 > 0\). The positive relatively prime numbers \(\alpha\) and \(\gamma\) are now determined by the equation
\[\frac{\gamma}{\alpha} = (k_1, k_2, \cdots k_{\mu-1}).\]
In \textsc{Euler}'s notation,
\[\begin{array}{ll} \alpha = [k_2, \cdots k_{\mu-1}], & \beta = [k_2, \cdots k_\mu], \\ \gamma = [k_1, \cdots k_{\mu-1}], & \delta = [k_1, \cdots k_\mu], \end{array}\]
and hence\FA{q-F82-3-3}
\[r = \frac{\gamma + \delta r'}{\alpha + \beta r'} = (k_1, k_2, \cdots k_{\mu-1}, k_\mu, r'). \tag{3.}\]

If, for example, \(\alpha = \gamma\), then \(\alpha = \gamma = 1\), \(\delta = \beta + 1\) and \(r = (1,\penalty300  \beta,\penalty300  r')\). If \(\alpha = \beta = 1\), then \(\delta = \gamma + 1\) and \(r = (\gamma,\penalty300  1,\penalty300  r')\). But since an irrational positive quantity \(r\) can be expanded as a continued fraction in only one way, and since \(r' > 1\), the positive integers \(k_1,\penalty300  k_2,\penalty300  \cdots k_\mu\) are the first \(\mu\) partial denominators of the continued fraction for \(r\). Consequently \Go{en-q-F82-3-3}{(3.)} is the substitution that takes \(\varphi\) to \(\varphi_\mu\), and therefore \(\varphi' = \varphi_\mu\). This form \(\varphi_\mu\) stands to the right of \(\varphi\) in the chain, since we assumed \(\beta\) and \(\gamma\) positive. Had we chosen them negative, \(\varphi'\) would stand to the left of \(\varphi\).

\Head{\SecMark{F82-s4}{§ 4}§ 4.}
It remains to prove that every form \((a_0,\penalty300  b_0,\penalty300  a_1)\) is equivalent to a reduced form. Let \((a_1,\penalty300  b_1,\penalty300  a_2)\) be a neighboring form in which \(|b_1| \leq |a_1|\), and \((a_2,\penalty300  b_2,\penalty300  a_3)\) a neighbor of that form in which \(|b_2| \leq |a_2|\), \NFolio{F82}{209}and so on. After finitely many steps we come to a form \((a_n,\penalty300  b_n,\penalty300  a_{n+1})\) in which \(a_n a_{n+1} < 0\).

For in a form \((a,\penalty300  b,\penalty300  c)\) in which \(ac > 0\) and \(|b| \leq |a|\), we have \(b^2 - 4|bc| \geq b^2 - 4|ac| > 0\), so \(|b| > 4|c|\).

Thus as long as \(a,\penalty300  a_1,\penalty300  a_2,\penalty300  \cdots\) have the same sign,
\[|a_1| \geq |b_1| > 4|a_2| \geq 4|b_2| > 16|a_3| \geq 16|b_3| > \cdots,\]
so \(|b_1| > 4^{m-1}|b_m|\) and \(0 < 4a_m a_{m+1} = b_m^2 - D < 4^{-2m+2} b_1^2 - D\). If we choose \(m\) large enough to make this number negative, then \(a_n a_{n+1}\) must become negative for some value \(n < m\).

In a form \(\varphi = (a,\penalty300  b,\penalty300  c)\) in which \(ac < 0\), however, we have \(R^2 = b^2 + 4|ac|\), so the smaller of the two quantities \(2|a|\) and \(2|c|\) is \(\leq R\). In the second case, let \((a',\penalty300  b',\penalty300  c)\) be a form equivalent to \(\varphi\) in which \(b' \equiv b \pmod{2c}\) and \(R > b' > R - 2|c|\). By (10) \Go{en-F82-s1}{§ 1} this form is reduced.

Following \textsc{Hermite}, we can reach the same result as follows. Let \(\varphi = \xi\eta = (px + qy)(rx + sy)\) be a form of discriminant \(D = (ps - qr)^2 = R^2\). The substitution \(\xi = px + qy\), \(\eta = rx + sy\) takes the positive form \(\xi^2 + \eta^2\) of discriminant \(-4\) to a form \(\psi(x, y)\) of discriminant \(-\Delta = -4R^2\). If the value of \(\psi\) is not to exceed a given bound, the integers \(x\) and \(y\) must lie below certain bounds. Consequently \(\psi\) has a minimum \(k\), and there is a form \((k,\penalty300  l,\penalty300  m)\) equivalent to \(\psi\) in which \(|l| \leq k\), and in which \(k \leq m\) since \(k\) is the minimum of \(\psi\). Hence \(\Delta = 4km - l^2 \geq 4k^2 - k^2 = 3k^2\). For the values of \(x\) and \(y\) for which \(\psi = k\), let \(\varphi = a\). Then
\[2|\xi\eta| \leq \xi^2 + \eta^2 \leq \sqrt{\frac{1}{3}\Delta}, \qquad |a| \leq \sqrt{\frac{1}{3}} R < R.\]
Hence there is a form \((a,\penalty300  b,\penalty300  c)\) equivalent to \(\varphi\) in which \(|b| \leq |a| < R\). But if \(b^2 < R^2 = b^2 - 4ac\), then \(ac\) is negative.

II. \emph{In every class there is a form \((a,\penalty300  b,\penalty300  c)\) in which \(|b| \leq |a| \leq |c|\) and hence \(ac < 0\).}

First, it follows from \(4ac < b^2 \leq |ac|\) that \(ac < 0\). Since \((a,\penalty300  b,\penalty300  c)\) and \((c,\penalty300  -b,\penalty300  a)\) are equivalent forms, it suffices to find a form in the class \(\mathfrak{K}\) in which \(|b| \leq |a|\) and \(|b| \leq |c|\). Now there is a form \((a,\penalty300  b,\penalty300  -a_1)\) in \(\mathfrak{K}\) in which \(a\) and \(a_1\) have the same sign \(\varepsilon\) and \(|b| \leq \varepsilon a\). If \(|b| \leq \varepsilon a_1\) does not also hold, then the neighboring form \((-a_1,\penalty300  b_1,\penalty300  a_2)\) in which \(|b_1| \leq \varepsilon a_1\) meets the requirement. For
\[|b_1| \leq \varepsilon a_1 < |b| \leq \varepsilon a < \varepsilon a_2.\]
\NFolio{F82}{210}The last inequality follows from the equation
\[b^2 - b_1^2 = 4\varepsilon a_1(\varepsilon a_2 - \varepsilon a).\]
Thus we can find a form \(\varphi = (a,\penalty300  b,\penalty300  -c)\) (properly or improperly) equivalent to \(+\psi\) or \(-\psi\) in which \(a,\penalty300  b,\penalty300  c\) are positive and \(b \leq a \leq c\). If \(\varphi(1, -1) = a - b - c = -a'\), then
\[D = b^2 + 4ac = (2a - b)^2 + 4aa' \geq a^2 + 4aa' \geq 5m^2,\]
where \(m\) is the smaller of the two positive quantities \(a\) and \(a'\). Therefore
\[m \leq \sqrt{\frac{1}{5}D}, \tag{1.}\]
and equality holds only when \(a = b = a' = c\), so that \(\varphi = a(1,\penalty300  1,\penalty300  -1)\).

\Head{\SecMark{F82-s5}{§ 5}§ 5.}
For the class \(\mathfrak{K}\) determined by \(\varphi\), let the forms
\[\varphi_\lambda = (a_\lambda, b_\lambda, a_{\lambda+1}), \tag{\(\mathfrak{K}\)}\]
with \(\lambda\) running from \(-\infty\) to \(+\infty\), make up the chain of reduced forms. If \(a\) is any number (properly) represented by \(\varphi\), then there is a form \((a,\penalty300  b',\penalty300  c')\) in \(\mathfrak{K}\) whose first coefficient is \(a\), and a form \(\psi = (a,\penalty300  b,\penalty300  c)\) parallel to it in which \(R > b > R - 2|a|\). Now if \(2|a| \leq R\), then by \Go{en-q-F82-1-10}{(10.)} \Go{en-F82-s1}{§ 1}, \(\psi\) is a reduced form, so \(a\) is one of the numbers \(a_\lambda\). This gives \textsc{Lagrange}'s theorem:

III. \emph{Among the numbers \(a_\lambda\) are all the numbers represented by \(\varphi\) that are \(\leq \frac{1}{2}R\) in absolute value.}

Since \(R^2 = b_\lambda^2 + 4|a_\lambda a_{\lambda+1}|\), at least one of any two successive quantities \(|a_\lambda|\) is \(< \frac{1}{2}R\). As shown in \Go{en-F82-s2}{§ 2}, we can have \(|a_\lambda| > \frac{1}{2}R\) only when \(k_\lambda = 1\). Thus the following theorem holds:

IV. \emph{In a reduced form \((a,\penalty300  b,\penalty300  c)\) in which \(|a| > \frac{1}{2}R\), we have \(-|a| + b + |c| < \frac{1}{2}R\); and in one in which \(|c| > \frac{1}{2}R\), we have \(|a| + b - |c| < \frac{1}{2}R\).}

The numbers \(a_\lambda\) that are \(< \frac{1}{2}R\) in absolute value are the numbers of smallest absolute value represented by \(\varphi\). This is not true of the numbers \(a_\lambda\) that are \(> \frac{1}{2}R\) in absolute value. For if, for example, \(\varphi = (1,\penalty300  9,\penalty300  -8)\) is \NFolio{F82}{211}the principal form of discriminant \(D = 113\), then the numbers \(\pm a_\lambda\) are \(1,\penalty300  2,\penalty300  4\) and \(8\). The number \(7 = 5^2 + 9 \ldotp 5 \ldotp 6 - 8 \ldotp 6^2\), which can be represented by \(\varphi\), does not occur among them.

Similar theorems hold for the middle coefficients \(b_\lambda\) of the forms in the chain \(\mathfrak{K}\).

V. \emph{If the middle coefficient \(b\) of any form \((a,\penalty300  b,\penalty300  c)\) in the class \(\mathfrak{K}\) lies between \(-R\) and \(+R\), then, provided \(|a| \leq |c|\), one of the numbers \(b_\lambda\) is \(\equiv b \;\mathrm{mod}\; (2a)\).}

Since \(b^2 < R^2 = b^2 - 4ac\), \(ac\) is negative, so \(2|a| < R\). Now if \(b' \equiv b \;\mathrm{mod}\; (2a)\) and \(R > b' > R - 2|a|\), then by \Go{en-q-F82-1-10}{(10.)} \Go{en-F82-s1}{§ 1} the form \((a,\penalty300  b',\penalty300  c')\) parallel to \((a,\penalty300  b,\penalty300  c)\) is a reduced form \(\varphi_\lambda\). Hence \(a = a_\lambda\) and \(b' = b_\lambda \equiv b \pmod{2a}\).

VI. \emph{If the middle coefficient \(b\) of a form in the class \(\mathfrak{K}\) lies between \(0\) and \(R\), then there is a quantity \(b_\lambda \geq b\).}

For between \(R\) and \(R - 2|a|\) there is only one quantity \(b_\lambda\) that is \(\equiv b \pmod{2a}\). Hence \(b\) cannot lie between \(b_\lambda\) and \(R\).

Finally, let \(b'_\lambda\) be the least absolute residue of \(b_\lambda \pmod{2a_\lambda}\), so \(|b'_\lambda| \leq |a_\lambda|\).

VII. \emph{If the middle coefficient \(b\) of a form in the class \(\mathfrak{K}\) lies between \(-R\) and \(+R\), then there is a quantity \(b'_\lambda\) whose absolute value is \(\leq |b|\).}

For between \(-a\) and \(+a\) there is only one quantity \(b'_\lambda\) that is \(\equiv b_\lambda \equiv b \pmod{2a}\). Hence \(b\) cannot lie between \(-b'_\lambda\) and \(+b'_\lambda\).

\UnitStart{F83}{1}{1913b. The Markoff Numbers}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1913, pp.~458–487}
\NFolio{F83}{458}\ChapTitle{On the Markoff Numbers}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
In the \emph{Math. Annalen, vols. 15 and 17,} Mr. \textsc{Andrej Markoff} has published two papers \emph{Sur les formes quadratiques binaires indéfinies} \textup{[On Indefinite Binary Quadratic Forms]}. In the indefinite form
\[\psi = (a, b, c) = ax^2 + bxy + cy^2\]
let the coefficients \(a,\penalty300  b,\penalty300  c\) be arbitrary real quantities, the variables \(x, y\) integers. Let the discriminant of \(\psi\) be \(D = b^2 - 4ac\), and let the lower bound of all values of the absolute value \(|\psi|\) of \(\psi\) be \(M\). For the form \(k\psi\) these quantities have the values \(k^2 D\) and \(kM\). Then Mr. \textsc{Markoff} proves:

\emph{Over the whole set of indefinite forms \(\psi\), we have}
\[\text{lim. inf. } \frac{\sqrt{D}}{M} = 3.\]

\emph{If \(\sqrt{D} < 3M\), then \(\psi\), multiplied by a suitable factor \(k\), is (properly or improperly) equivalent to a form}
\[\varphi = px^2 + (3p - 2q)xy + (r - 3q)y^2.\]
\emph{Here \(p,\penalty300  q,\penalty300  r\) are positive integers, \(p\) satisfies the indeterminate equation}
\[p^2 + p_1^2 + p_2^2 = 3pp_1p_2\]
\emph{together with two other integers, \(p_1\) and \(p_2\), \(\pm q\) is the least absolute residue of \(\frac{p_1}{p_2} \pmod{p}\), and \(r\) is determined by the equation \(pr - q^2 = 1\). For this form \(\varphi\),}
\[D = 9p^2 - 4, \qquad M = p, \qquad \frac{\sqrt{D}}{M} = 3\sqrt{1 - 4 : 9p^2} < 3.\]
\emph{The form \(\varphi\) is properly equivalent to the form \(-\varphi\), and indeed to each of the four forms}
\[\pm (px^2 - 2qxy + ry^2) \pm 3y(px - qy).\]
\emph{If the ratios of the coefficients of \(\psi\) are not rational, then we always have \(M \leq \frac{1}{3}\sqrt{D}\).}

\NFolio{F83}{459}Despite the extraordinarily remarkable and important results, these difficult investigations seem to be little known. Even \textsc{Minkowski} does not mention them when treating a related question (\emph{Math. Annalen vol. 54, p. 92}). As far as I know, Mr. \textsc{Hurwitz} (\emph{Über eine Aufgabe der unbestimmten Analysis \textup{[On a Problem of Indeterminate Analysis]}, Archiv der Math. u. Phys., series 3, vol. 11, p. 185}) is the only one who has written about the \textsc{Markoff} equation. The great but so far little-used theory of the reduction of indefinite binary quadratic forms, which \textsc{Lagrange} created and \textsc{Gauss} completed, is used extensively in what follows.

Mr. \textsc{Markoff} gives the proofs using continued fractions. I have succeeded (\Go{en-F83-s4}{§ 4}) in deriving the properties of the form \(\varphi\) without this aid, but not in proving that the forms equivalent to the forms \(\varphi\) are the only ones for which \(\sqrt{D} < 3M\). In the second part of my paper I develop the explicit representation of the \textsc{Markoff} numbers \(p\) and the corresponding numbers \(q\) and \(r\) by the partial denominators of a continued fraction. This brings out (\Go{en-F83-s11}{§ 11}) some remarkable connections with \textsc{Christoffel}'s notion of the characteristic of a rational number (\emph{Lehrsätze über arithmetische Eigenschaften der Irrationalzahlen \textup{[Theorems on Arithmetic Properties of Irrational Numbers]}, Annali di Mat., ser. II, tom. 15, p. 270}).

In what follows I cite this paper as C., Mr. \textsc{Markoff}'s second paper (\emph{Math. Annalen, vol. 17, p. 379}) as M., Mr. \textsc{Hurwitz}'s paper as H., and my paper (\emph{Über die Reduktion der indefiniten binären Formen, in these Sitzungsber. p. 202}) as F.

\Head{\SecMark{F83-s1}{§ 1}§ 1.}
I call the indeterminate equation\FA{q-F83-1-1}
\[a^2 + b^2 + c^2 = 3abc\tag{1.}\]
the \textsc{Markoff} equation, and every positive integer \(p\) that occurs in one of its solutions a \textsc{Markoff} number.

I. \emph{A positive integer \(p\) is called a \textsc{Markoff} number if \(-p^2\) can be represented by the principal form of discriminant \(9p^2 - 4\).}

Following Mr. \textsc{Hurwitz}, I first consider the more general equation\FA{q-F83-1-2}
\[a^2 + b^2 + c^2 = kabc, \tag{2.}\]
in which all the symbols stand for positive integers.

According as \(a\) is even or odd, \(a^2 \equiv 0\) or \(1 \pmod{4}\). So if \(k\) is even, \(a,\penalty300  b,\penalty300  c\) must all be even. Any other assumption about their residues \(\pmod{2}\) leads to a contradiction. But if \(a = 2^n x,\penalty300  b = 2^n y,\penalty300  c = 2^n z\), where \(x,\penalty300  y,\penalty300  z\) are not all \NFolio{F83}{460}even, then \(x^2 + y^2 + z^2 = 2^n kxyz\). Since this equation requires \(x,\penalty300  y,\penalty300  z\) to be all even, \(k\) cannot be even at all.

According as \(a\) is divisible by \(3\) or not, \(a^2 \equiv 0\) or \(1 \pmod{3}\). So if \(k\) is not divisible by \(3\), then \(a = 3x,\penalty300  b = 3y,\penalty300  c = 3z\) must all be divisible by \(3\). Every other assumption proves inadmissible. Then \(x^2 + y^2 + z^2 = 3kxyz\).

Now that the case \(k = 2\) has been disposed of and \(k = 1\) reduced to \(k = 3\), let \(k \geq 3\). If \(b = c\), then \(a = bd\) is divisible by \(b\), and \(d^2 + 2 = kbd\). Hence \(d = 1\) or \(2\), a divisor of \(2\). In both cases \(3 = kb\), so \(k = 3\), \(b = c = 1\), \(a = d\). Thus if \(k > 3\), no two of the numbers \(a,\penalty300  b,\penalty300  c\) can ever be equal. For \(k = 3\), I will call the two solutions \(1,\penalty300  1,\penalty300  1\) and \(2,\penalty300  1,\penalty300  1\) \emph{singular}. In every other solution \(a,\penalty300  b,\penalty300  c\) are distinct. Many of the results to be developed do not hold for these two solutions, and I will not always point this out.

If the equation \(f(x) = x^2 + b^2 + c^2 - kbcx = 0\) has the two roots \(a\) and \(a'\), then \(a + a' = kbc, aa' = b^2 + c^2\). Thus \(a'\) too is a positive integer, and \(a',\penalty300  b,\penalty300  c\) is a new solution of equation \Go{en-q-F83-1-2}{(2.)}. Mr. \textsc{Hurwitz} calls it a \emph{neighbor} of the solution \(a,\penalty300  b,\penalty300  c\). If \(a > b > c\), then \(f(b) < 3b^2 - kcb^2 \leq 0\). Hence \(b\) lies between the two roots \(a\) and \(a'\), so \(a > b > a'\). If we call the product \(abc\) the \emph{weight} of the solution \(a,\penalty300  b,\penalty300  c\), then the new solution has smaller weight than the original one. This procedure for forming new solutions of smaller weight can always be continued when the three numbers of the solution are distinct. Hence we cannot have \(k > 3\). But if \(k = 3\), it must eventually lead to a singular solution.

Thus equation \Go{en-q-F83-1-2}{(2.)} is solvable only for \(k = 3\) and \(k = 1\), and the second case can be reduced to the first by the substitution \(a = 3x,\penalty300  b = 3y,\penalty300  c = 3z\).

Three numbers satisfying equation \Go{en-q-F83-1-1}{(1.)} have no divisor in common (H. p. 194). For if \(a = dx,\penalty300  b = dy,\penalty300  c = dz\), then \(x^2 + y^2 + z^2 = 3dxyz\), and hence \(d = 1\). Consequently any two of the numbers \(a,\penalty300  b,\penalty300  c\) are relatively prime as well, and the representation mentioned in I. is always a proper one. In particular, at most one of them can be even. But \(a\) cannot be divisible by \(4\). Otherwise we would have \(0 \equiv 3abc = a^2 + b^2 + c^2 \equiv 0 + 1 + 1 \pmod{4}\). Since\FA{q-F83-1-3}
\[a + a' = 3bc, \qquad aa' = b^2 + c^2,\tag{3.}\]
every odd prime number that divides \(a\) must be of the form \(4n + 1\). It follows:

\NFolio{F83}{461}II. \emph{If \(p\) is a \textsc{Markoff} number, then either \(p \equiv 1 \pmod{4}\) or \(p \equiv 2 \pmod{8}\).}

From the equations
\[a^2 + (b - c)^2 = bc(3a - 2), \qquad a^2 + (b + c)^2 = bc(3a + 2)\]
it follows:

III. \emph{If \(p\) is a \textsc{Markoff} number, then every odd prime factor of \(p\), \(3p - 2\) and \(3p + 2\) is of the form \(4n + 1\).}

But this property is also shared by numbers such as \(37\) and \(61\) that are not \textsc{Markoff} numbers.

The singular solution \(1,\penalty300  1,\penalty300  1\) has only \emph{one} neighboring solution, \(2,\penalty300  1,\penalty300  1\). Besides the first, this one has a second neighbor, \(5,\penalty300  2,\penalty300  1\). Every other solution \(a,\penalty300  b,\penalty300  c\) has three distinct neighboring solutions (M. p. 397)
\[a', b, c \qquad a, b', c \qquad a, b, c',\]
where
\[a' = 3bc - a, \qquad b' = 3ac - b, \qquad c' = 3ab - c.\tag{4.}\]
If \(a\) is the largest of the three numbers \(a,\penalty300  b,\penalty300  c\), then
\[a' < a, \qquad b' > a, \qquad c' > a,\]
and \(a'\) is even smaller than the larger of the two numbers \(b\) and \(c\). Thus of the three solutions neighboring \(a,\penalty300  b,\penalty300  c\), one, \(a',\penalty300  b,\penalty300  c\), has smaller weight, and each of the other two has greater weight. For a solution \(L\) there is one and only one neighboring solution \(L_1\) of smaller weight, for this one there is again such a solution \(L_2\), and so on. By what we have just shown, the sequence of these solutions \(L,\penalty300  L_1,\penalty300  L_2,\penalty300  \cdots\) must end with \(5,\penalty300  2,\penalty300  1\), \(2,\penalty300  1,\penalty300  1\), \(1,\penalty300  1,\penalty300  1\). Going in the opposite direction, we can reach every solution from \(1,\penalty300  1,\penalty300  1\). But if we want to go up from a solution \(L\) to solutions of greater weight, there are two different ways to do so at each step.

In applying this procedure to a given solution \(p,\penalty300  a,\penalty300  b\), we may restrict ourselves to keeping the number \(p\) fixed throughout. I will call all the solutions we get this way a \emph{chain} of solutions (cf. \Go{en-F83-s9}{§ 9}). Any one of its members determines it completely. It contains one and only one solution in which \(p\) is the largest of the three numbers. The question whether two different chains can correspond to a \textsc{Markoff} number \(p\) is still open, that is, whether \(p\) can be the largest number in two solutions \(p,\penalty300  a,\penalty300  b\) and \(p,\penalty300  c,\penalty300  d\).

It follows from \Go{en-q-F83-1-3}{(3.)} that
\[(a - a')^2 = 9b^2c^2 - 4(b^2 + c^2) = 4b^2c^2 + (b^2c^2 - 4) + 4(b^2 - 1)(c^2 - 1).\]
If \(a\) is the largest of the numbers \(a,\penalty300  b,\penalty300  c\) and \(b\) and \(c\) are not both \(1\), then (cf. \Go{en-q-F83-1-3}{(3.)})\FA{q-F83-1-5}
\[a - a' > 2bc, \qquad 3bc > a > 2bc. \tag{5.}\]
\NFolio{F83}{462}If \(b > c\), then \(b\) is the largest number in the solution \(a',\penalty300  b,\penalty300  c\). Hence \(b > 2a'c\) and
\[a' < \frac{b}{2c}, \qquad a > 3bc - \frac{b}{2c} > \frac{5}{2}bc \qquad (b > c), \tag{6.}\]
so also
\[b > \frac{5}{2}a'c > \frac{5}{2}c. \tag{7.}\]
Apart from the singular solutions, the solution \(5,\penalty300  2,\penalty300  1\) neighboring them is also an exception.

\Head{\SecMark{F83-s2}{§ 2}§ 2.}
From the relation
\[p^2 + p_1^2 + p_2^2 = 3pp_1p_2\]
we concluded that any two of the three positive integers \(p_\varkappa\) are relatively prime. Hence
\[\frac{p_1}{p_2} \equiv -\frac{p_2}{p_1} \pmod{p}. \tag{1.}\]
Let \(\varepsilon = \pm 1\), and let
\[\begin{aligned} \varepsilon q &\equiv \frac{p_1}{p_2} \equiv -\frac{p_2}{p_1} \pmod{p}, \\ \varepsilon q_1 &\equiv \frac{p_2}{p} \equiv -\frac{p}{p_2} \pmod{p_1}, \\ \varepsilon q_2 &\equiv \frac{p}{p_1} \equiv -\frac{p_1}{p} \pmod{p_2}, \end{aligned} \tag{2.}\]
where \(q_\varkappa\) lies between \(1\) and \(p_\varkappa - 1\). Then
\[p_1^2(1 + q^2) \equiv p_1^2 + p_2^2 \equiv 0 \pmod{p}.\]
Hence the equations\FA{q-F83-2-3}
\[pr - q^2 = 1, \quad p_1r_1 - q_1^2 = 1, \quad p_2r_2 - q_2^2 = 1\tag{3.}\]
determine three integers \(r_\varkappa\). For example (cf. \Go{en-F83-s5}{§ 5}),
\[\begin{array}{lrrrrrrrrrrrrr} p = & 1 & 2 & 5 & 13 & 29 & 34 & 89 & 169 & 194 & 233 & 433 & 610 & 985 \\ q = & 0 & 1 & 2 & 5 & 12 & 13 & 34 & 70 & 75 & 89 & 179 & 233 & 408 \\ r = & 1 & 1 & 1 & 2 & 5 & 5 & 13 & 29 & 29 & 34 & 74 & 89 & 169. \end{array}\]

Now if \(p\) is the largest of the three numbers \(p_\varkappa\), then\FA{q-F83-2-4}
\[\begin{aligned} p_1q_2 - p_2q_1 &= \varepsilon(p - 3p_1p_2) = -\varepsilon p', \\ p_2q - pq_2 &= \varepsilon p_1, \\ pq_1 - p_1q &= \varepsilon p_2. \end{aligned} \tag{4.}\]
For \(p_1q_2 - p_2q_1 + \varepsilon p'\) is divisible by \(p_1\) and \(p_2\), hence by \(p_1p_2\), and is \(\leq p_1(p_2 - 1) - p_2 + p' < p_1p_2\), since \(p'\) is smaller than the larger \NFolio{F83}{463}of the two numbers \(p_1\) and \(p_2\). On the other hand, that number is \(\geq p_1 - p_2(p_1 - 1) - p' > -p_1p_2\).

Add equations \Go{en-q-F83-2-4}{(4.)} after multiplying them by \(p,\penalty300  p_1,\penalty300  p_2\) or by \(q,\penalty300  q_1,\penalty300  q_2\), or add their squares. This gives the relations:\FA{q-F83-2-5}
\[\begin{aligned} p^2 + p_1^2 + p_2^2 &= 3pp_1p_2, \\ pq + p_1q_1 + p_2q_2 &= 3qp_1p_2, \\ q^2 + q_1^2 + q_2^2 &= 3rp_1p_2 - 1, \\ pr + p_1r_1 + p_2r_2 &= 3rp_1p_2 + 2, \\ \frac{1}{3}(qr + q_1r_1 + q_2r_2) &= p_1q_2r + \varepsilon q_1^2 = p_2q_1r - \varepsilon q_2^2, \\ \frac{1}{3}(r^2 + r_1^2 + r_2^2) &= -pr_1r_2 + p_1rr_2 + p_2rr_1 + 3. \end{aligned} \tag{5.}\]
I have added the last two, which are not needed here, only for completeness.

If we set
\[U_\varkappa = p_\varkappa u + q_\varkappa v + r_\varkappa w,\]
we can combine the 6 relations into the identity\FA{q-F83-2-6}
\[U^2 + U_1^2 + U_2^2 + 3pU_1U_2 - 3p_1UU_2 - 3p_2UU_1 = 4uw - v^2 + 9w^2.\tag{6.}\]
If we set
\[P_\varkappa = p_\varkappa x^2 - 2q_\varkappa xy + r_\varkappa y^2, \tag{7.}\]
then
\[P^2 + P_1^2 + P_2^2 + 3pP_1P_2 - 3p_1PP_2 - 3p_2PP_1 = 9y^4. \tag{8.}\]

We can also write the first relations \Go{en-q-F83-2-5}{(5.)} in the form\FA{q-F83-2-9}
\[p_1^2 + p_2^2 = pp', \quad p_1q_1 + p_2q_2 = qp', \quad p_1r_1 + p_2r_2 = rp' + 2,\tag{9.}\]
or combine them as
\[p_1P_1 + p_2P_2 = p'P + 2y^2, \tag{10.}\]
where \(p' = 3p_1p_2 - p\). If \(p > p_1 > p_2\), the analogous formula for the neighboring solution \(p_1,\penalty300  p_2,\penalty300  p'\) of the \textsc{Markoff} equation reads
\[p_2P_2 + p'P' = (3p_2p' - p_1)P_1 + 2y^2.\]
From these two equations it follows that\FA{q-F83-2-11}
\[P' = 3p_2P_1 - P \qquad (p > p_1 > p_2),\tag{11.}\]
or\FA{q-F83-2-12}
\[p' = 3p_1p_2 - p, \quad q' = 3p_2q_1 - q, \quad r' = 3p_2r_1 - r. \tag{12.}\]

The third equation \Go{en-q-F83-2-9}{(9.)}, together with relations \Go{en-q-F83-2-4}{(4.)}, leads \NFolio{F83}{464}to the formula\FA{q-F83-2-13}
\[\begin{vmatrix} p & p_1 & p_2 \\ q & q_1 & q_2 \\ r & r_1 & r_2 \end{vmatrix} = 2\varepsilon. \tag{13.}\]

Squaring equations \Go{en-q-F83-2-4}{(4.)} and using formulas \Go{en-q-F83-2-3}{(3.)}, we get
\[\begin{aligned} p_1r_2 + p_2r_1 - 2q_1q_2 &= 3p', \\ p_2r + pr_2 - 2q_2q &= 3p_1, \\ pr_1 + p_1r - 2qq_1 &= 3p_2. \end{aligned} \tag{14.}\]
Hence the discriminant of the quadratic form \(uP + vP_1 + wP_2\) in the variables \(x\) and \(y\) is \(-4\) times
\[\begin{aligned} &(pu + p_1v + p_2w)(ru + r_1v + r_2w) - (qu + q_1v + q_2w)^2 \\ &\quad = u^2 + v^2 + w^2 + 3(p'vw + p_1wu + p_2uv). \end{aligned} \tag{15.}\]
This ternary form in \(u,\penalty300  v,\penalty300  w\) (cf. \Go{en-q-F83-2-6}{(6.)}) therefore has determinant \(1\) by \Go{en-q-F83-2-13}{(13.)}. Thus the \textsc{Markoff} equation
\[a^2 + b^2 + c^2 = 3abc\]
says that the ternary quadratic form
\[u^2 + v^2 + w^2 + 3(avw + bwu + cuv)\tag{16.}\]
has determinant \(1\).

If we write relations \Go{en-q-F83-2-4}{(4.)} as homogeneous linear equations in \(p,\penalty300  p_1,\penalty300  p_2\), we can determine the ratios of these unknowns from any two of them. For example,
\[\begin{aligned} \varepsilon p - q_2p_1 + (q_1 - 3\varepsilon p_1)p_2 &= 0, \\ q_2p + \varepsilon p_1 - \qquad\quad q\,p_2 &= 0, \end{aligned}\]
and hence
\[p : p_1 : p_2 = qq_2 - \varepsilon(q_1 - 3\varepsilon p_1) : q_2(q_1 - 3\varepsilon p_1) + \varepsilon q : p_2r_2.\]
This leads to the formulas
\[\begin{aligned} p_1r - qq_1 &= -\varepsilon q_2, & pr_1 - qq_1 &= \varepsilon q_2 + 3p_2, \\ p_2r - qq_2 &= +\varepsilon q_1, & pr_2 - qq_2 &= -\varepsilon q_1 + 3p_1, \\ p_1r_2 - q_1q_2 &= +\varepsilon(q - 3p_1q_2), & p_2r_1 - q_1q_2 &= -\varepsilon(q - 3p_2q_1). \end{aligned} \tag{17.}\]

We can now also calculate the minors of \Go{en-q-F83-2-13}{(13.)}. For example,
\[qr_1 - q_1r = \varepsilon r_2 + 3q_2, \quad q_2r - qr_2 = \varepsilon r_1 - 3q_1, \quad q_1r_2 - q_2r_1 = \varepsilon(r - 3q_1q_2). \tag{18.}\]

\Head{\SecMark{F83-s3}{§ 3}§ 3.}
The forms \(P_1\) and \(P_2\) have discriminant \(-4\). Their simultaneous invariant is positive:
\[p_1r_2 - 2q_1q_2 + r_1p_2 = -3\varepsilon(p_1q_2 - p_2q_1),\tag{1.}\]
or
\[p_1r_2 - 2q_1q_2 + r_1p_2 = 3|p_1q_2 - p_2q_1|. \tag{2.}\]
\NFolio{F83}{465}Conversely, those three relations imply
\[p_1^2 + p_2^2 + (p_1q_2 - p_2q_1)^2 = 3p_1p_2|p_1q_2 - p_2q_1|. \tag{3.}\]

The coefficients of \(P\) can be calculated from those of \(P_1\) and \(P_2\) by the formulas
\[\begin{aligned} \varepsilon(p - 3p_1p_2) &= p_1q_2 - p_2q_1, & \varepsilon(q - 3p_1q_2) &= p_1r_2 - q_1q_2, \\ -\varepsilon(q - 3p_2q_1) &= p_2r_1 - q_1q_2, & \varepsilon(r - 3q_1q_2) &= q_1r_2 - q_2r_1. \end{aligned} \tag{4.}\]
We can combine them into a relation between matrices. If we set
\[S_\varkappa = \begin{pmatrix} q_\varkappa & -r_\varkappa \\ p_\varkappa & -q_\varkappa \end{pmatrix}, \qquad T_\varepsilon = \begin{pmatrix} \varepsilon & 3 \\ 0 & \varepsilon \end{pmatrix}, \tag{5.}\]
then\FA{q-F83-3-6}
\[S = S_1T_\varepsilon S_2 = S_2T_{-\varepsilon}S_1. \tag{6.}\]
The second follows from the first by the equation \(S_\varkappa^{-1} = -S_\varkappa\). This formula is the most important one in the whole development. The substitution \(S^{-1} = -S\) reads
\[\begin{aligned} x &= -qt + rz, & t &= qx - ry \\ y &= -pt + qz, & z &= px - qy. \end{aligned}\]
Now since \(pP = (px - qy)^2 + y^2 = y^2 + z^2\), the substitution \(S\) takes \(P\) into itself. The substitution \(S_1\), on the other hand, takes this positive form of discriminant \(-4\) to \(-P + 3p_2P_1\), and \(S_2\) takes it to \(-P + 3p_1P_2\). For since \(p_1r_1 - q_1^2 = 1\), the first of these two transformed forms has the coefficients
\[\begin{aligned} pq_1^2 - 2qq_1p_1 + rp_1^2 &= -p + p_1(pr_1 - 2qq_1 + rp_1), \\ -2pq_1r_1 + 2q(q_1^2 + r_1p_1) - 2rp_1q_1 &= 2q - 2q_1(pr_1 - 2qq_1 + rp_1), \\ pr_1^2 - 2qr_1q_1 + rq_1^2 &= -r + r_1(pr_1 - 2qq_1 + rp_1). \end{aligned}\]

If we further set
\[z_\varkappa = p_\varkappa x - q_\varkappa y, \tag{7.}\]
the form \(yz = y(px - qy)\) is taken by the substitution \(S\) to \(-yz\), by \(S_1\) to \(-yz + \varepsilon p_2P_1\), and by \(S_2\) to \(-yz - \varepsilon p_1P_2\). Since the simultaneous invariant of \(P\) and \(yz\) vanishes, the discriminant \(D\) of the form\FA{q-F83-3-8}
\[\varphi = P + 3yz = px^2 + (3p - 2q)xy + (r - 3q)y^2\tag{8.}\]
is the sum of the discriminant \(-4\) of \(P\) and the discriminant \(9p^2\) of \(3yz\),
\[D = 9p^2 - 4. \tag{9.}\]
Thus \(S\) takes this indefinite form \(\varphi = P + 3yz\) to the form \(\psi = P - 3yz\), which is parallel to \(\varphi\) and hence also results \NFolio{F83}{466}from it by the substitution \(T_{-1}\). Consequently the substitution
\[ST_1 = \begin{pmatrix} q & 3q-r \\ p & 3p-q\end{pmatrix}\]
takes \(\varphi\) into itself (cf. \Go{en-F83-s7}{§ 7}, \Go{en-q-F83-7-3}{(3.)}). Furthermore the substitutions \(S_1\) and \(S_2\) take \(\varphi\) to
\[-\varphi + 3(1+\varepsilon)p_2P_1, \qquad -\varphi + 3(1-\varepsilon)p_1P_2.\]
Hence \(\varphi\) is (properly) equivalent to \(-\varphi\) and is taken to \(-\varphi\), if \(\varepsilon = +1\), by the substitution \(S_2\) or by \(T_{-1}S_1T_1\), but if \(\varepsilon = -1\), by \(S_1\) or by \(T_{-1}S_2T_1\). Thus all four forms \(\pm P \pm 3yz\) belong to the same class.

For the proper substitution
\[\begin{pmatrix} \alpha & \beta \\ \gamma & \delta\end{pmatrix}\]
to take the form \(\varphi = (a,\penalty300  b,\penalty300  c)\) to \(-\varphi\), the conditions \(\alpha + \delta = 0\) and \(a\beta - b\alpha - c\gamma = 0\) are necessary and sufficient. Here the latter reads
\[pr_1 + rp_1 - 2qq_1 = 3\varepsilon(pq_1 - qp_1).\]

The substitution \(S_2\) takes the form \(P_1\) to \(-P_1 + 3p'P_2\) and the form \(yz_1\) to \(-yz_1 - \varepsilon p'P_2\), hence the form \(\varphi_1 = P_1 + 3yz_1\) to \(-\varphi_1 + 3(1-\varepsilon)p'P_2\) and \(\psi_1 = P_1 - 3yz_1\) to \(-\psi_1 + 3(1+\varepsilon)p'P_2\). Thus the two forms \(\varphi\) and \(\varphi_1\) are taken simultaneously to \(-\varphi\) and \(-\varphi_1\), if \(\varepsilon = +1\), by \(S_2\), but if \(\varepsilon = -1\), by \(T_{-1}S_2T_1\). Every linear combination \(\chi\) of \(\varphi\) and \(\varphi_1\) is therefore equivalent to the form \(-\chi\).

If \(m\) can be represented by \(\varphi\), so can \(-m\). But the product of two numbers represented by \(\varphi\) can be represented by the principal form of discriminant \(D\). From I, \Go{en-F83-s1}{§ 1}, it therefore follows:

IV. \emph{For \(p\) to be a \textsc{Markoff} number, it is necessary and sufficient that \(p\) can be represented by a form \(\varphi\) of discriminant \(9p^2-4\) equivalent to \(-\varphi\).}

If, for example, \(\varepsilon = -1\), then the substitution \(\begin{pmatrix} r_1 & q_1 \\ q_1 & p_1 \end{pmatrix}\) takes \(\varphi = (a,\penalty300  b,\penalty300  c)\) to \(\varphi' = (-c,\penalty300  b,\penalty300  -a)\). If \(2q < p\), then, as we will see, \(\varphi\) and \(\varphi'\) are both reduced forms and hence belong to the same period. This is how \(p_1,\penalty300  q_1,\penalty300  r_1\) can be calculated from \(p,\penalty300  q,\penalty300  r\).

\Head{\SecMark{F83-s4}{§ 4}§ 4.}
If \(p\) is odd, then \(\varphi\) is a primitive form. But if \(p\) is even, \(\frac{1}{2}\varphi\) is a primitive form of discriminant \(\frac{1}{4}D\). In the first case \(U = 1\), \(T = 3p\) is the fundamental solution \NFolio{F83}{467}of \textsc{Pell}'s equation \(t^2 - Du^2 = 4\). In the second, \(U = 2\), \(T = 3p\) is the fundamental solution of \textsc{Pell}'s equation \(t^2 - \frac{1}{4}Du^2 = 4\). In both cases
\[\frac{1}{2}\left(3p + \sqrt{9p^2-4}\right) = \frac{1}{4}\left(\sqrt{3p-2} + \sqrt{3p+2}\right)^2\tag{1.}\]
is the fundamental unit.

Let \(\varphi = ax^2 + bxy + cy^2\) be a primitive form of positive discriminant \(D = b^2 - 4ac\). Let \(T, U\) be the fundamental solution of \textsc{Pell}'s equation \(t^2 - Du^2 = 4\). If \(a\) is positive and \(m\) is a positive number (properly) represented by \(\varphi\), then among the countless representations of \(m\) by \(\varphi\) there is one (the \emph{primary} representation) in which the numbers \(x, y\) that represent it satisfy the conditions
\[y \geq 0, \qquad Ty < U(2ax + by).\tag{2.}\]
For the form \Go{en-q-F83-3-8}{(8.)} \Go{en-F83-s3}{§ 3} this gives the conditions\FA{q-F83-4-3}
\[y \geq 0, \qquad z > 0. \tag{3.}\]
In particular, let \(m\) be the smallest positive number represented by \(\varphi\). Since \(\varphi\) and \(-\varphi\) are equivalent, we then always have \(|\varphi| \geq m\) for all integers \(x, y\). But since \(\varphi = P + 3yz\) is also equivalent to the form \(P - 3yz\), the number \(P - 3yz\) can also be represented by \(\varphi\). Now for the positive form we have \(P > 0\), and by \Go{en-q-F83-4-3}{(3.)} we also have \(yz \geq 0\), \(z > 0\). Therefore \(y = 0\) must hold, for otherwise \(|P - 3yz| < P + 3yz = m\). But if \(y = 0\), then \(x = 1\) and \(m = p\).

V. \emph{The form \(\varphi = px^2 + (3p-2q)xy + (r-3q)y^2\) is equivalent to the form \(-\varphi\). The smallest number represented by \(\varphi\) is \(p\). The ratio of the square root of the discriminant of \(\varphi\) to the smallest number represented by \(\varphi\) is}
\[\sqrt{9p^2-4} : p = 3\sqrt{1-4:9p^2} < 3.\]

If \(\varphi = (a,\penalty300  b,\penalty300  c)\) and \(\varphi' = (a',\penalty300  b',\penalty300  c')\) are two quadratic forms, their functional determinant satisfies the identity
\[\frac{1}{4}\left(\frac{\partial(\varphi, \varphi')}{\partial(x, y)}\right)^2 = (b'^2 - 4a'c')\varphi^2 + (b^2 - 4ac)\varphi'^2 - 2(bb' - 2ac' - 2ca')\varphi\varphi'. \tag{4.}\]

Now
\[\frac{1}{4}\frac{\partial(P, P_1)}{\partial(x, y)} = -\varepsilon P_2 + 3yz_2, \qquad \frac{1}{4}\frac{\partial(P, P_2)}{\partial(x, y)} = \varepsilon P_1 + 3yz_1. \tag{5.}\]
Since the first form is equivalent to the form \(\varphi_2\), its absolute value is \(\geq p_2\). Hence from the equation
\[P^2 + P_1^2 - 3p_2PP_1 = -(P_2 - 3\varepsilon yz_2)^2\tag{6.}\]
it follows \NFolio{F83}{468}that
\[\begin{aligned} P^2 + P_1^2 + p_2^2 &\leq 3p_2PP_1, \\ P^2 + P_2^2 + p_1^2 &\leq 3p_1PP_2, \\ P_1^2 + P_2^2 + p'^2 &\leq 3p'P_1P_2, \end{aligned} \tag{7.}\]
the last inequality coming from applying one of the first two formulas to the neighboring solution \(p_1,\penalty300  p_2,\penalty300  p'\).

\Head{\SecMark{F83-s5}{§ 5}§ 5.}
In formulas \Go{en-q-F83-2-4}{(4.)} \Go{en-F83-s2}{§ 2}, \(p\) is the largest of the three numbers \(p_\varkappa\). The order of \(p_1\) and \(p_2\) and the sign \(\varepsilon = \pm 1\) can be chosen at will. If we interchange \(p_1\) and \(p_2\) and at the same time replace \(\varepsilon\) by \(-\varepsilon\), the formulas remain unchanged. But if we make only one of these two changes, \(q\) goes to \(p-q\), \(r\) to \(r-2q+p\), and \(\varphi\) to the form \((p,\penalty300  p+2q,\penalty300  q+r-2p)\), which is improperly equivalent to \(\varphi\). Of the two numbers \(q\) and \(p-q\), one is \(<\) and the other \(> \frac{1}{2}p\). From now on I choose the order \(p_1, p_2\) and the sign \(\varepsilon\) so that \(q < \frac{1}{2}p\). We can still make either of those two choices at will, but this then determines the other.

The number \(q\) is positive, and \(\pm q\) is the least absolute residue of \(\frac{p_1}{p_2}\) or \(\frac{p_2}{p_1} \pmod{p}\). If we keep \(p\) fixed and go to a neighboring solution \(p,\penalty300  p_3,\penalty300  p_2\), then \(p_3 = 3pp_2 - p_1\). Hence \(\frac{p_1}{p_2} \pmod{p}\) is unchanged, apart from the sign, when we replace \(p_1\) by \(p_3\). If we repeat this procedure as often as we like, always keeping \(p\) fixed, and so arrive at the solution \(p,\penalty300  p_\varkappa,\penalty300  p_{\varkappa+1}\), then \(\pm q\) is also the least absolute residue of \(\frac{p_\varkappa}{p_{\varkappa+1}} \pmod{p}\). If there were several chains for a number \(p\), then several solutions \(q\) of the congruence \(q^2 \equiv -1 \pmod{p}\) would correspond to it as well.

Now \(pq_1 = qp_1 + \varepsilon p_2 < \frac{1}{2}pp_1 + p_2 < \frac{1}{2}pp_1 + \frac{p}{2p_1}\) (cf. \Go{en-q-F83-1-5}{(5.)} \Go{en-F83-s1}{§ 1}). Thus \(2q_1 < p_1 + \frac{1}{p_1}\), and hence also \(2q_1 < p_1\) (since \(p_1\) and \(q_1\) are relatively prime numbers). Likewise \(2q_2 < p_2\). If instead \(q > \frac{1}{2}p\), then \(pq_1 > \frac{1}{2}pp_1 - p_2 > \frac{1}{2}pp_1 - \frac{p}{2p_1}\), and hence \(2q_1 > p_1\), \(2q_2 > p_2\).

Since \(p\) is the minimum of the form \(\varphi(x,\penalty300  y) = (p,\penalty300  3p-2q,\penalty300  r-3q)\), we have \(-\varphi(0, 1) = 3q - r > p\), so
\[p < 3q - r, \tag{1.}\]
and all the more certainly \(p < 3q\), so that, since \(pr - q^2 = 1\),\NFolio{F83}{469}\FA{q-F83-5-2}
\[2q < p < 3q, \qquad 2r < q < 3r. \tag{2.}\]
Nor do we have \(\varphi(5, -2) > p\). For otherwise \(2(p-2q) + (p-2r) < 0\). Thus \(\varphi(5, -2) < -p\), or
\[p > 2q + r. \tag{3.}\]
We have \(p = 3q - r\) for the \textsc{Markoff} numbers \(p\) for which \(p_2 = 1\), which I will denote by \(p_{\varkappa 1}\) in \Go{en-F83-s8}{§ 8}, and only for these. Likewise \(p = 2q + r\) only for the numbers \(p = p_{1\lambda}\) for which \(p_2 = 2\). If we eliminate \(r\) from these inequalities using \(pr - q^2 = 1\), we get\FA{q-F83-5-4}
\[\frac{1}{2}(3 + \sqrt{5}) > \frac{p}{q} > 1 + \sqrt{2}. \tag{4.}\]
The same bounds hold for \(\frac{q}{r}\) except when \(p = p_{1\lambda}\), where we do have \(\frac{q}{r} < 1 + \sqrt{2}\), but \(\frac{q+1}{r} > 1 + \sqrt{2}\). More generally,
\[3q - p - r > 3q_1 - p_1 - r_1,\]
as induction from \Go{en-q-F83-2-12}{(12.)} \Go{en-F83-s2}{§ 2} shows. By \Go{en-q-F83-9-18}{(18.)} \Go{en-F83-s9}{§ 9} the bounds given in formula \Go{en-q-F83-5-4}{(4.)} cannot be replaced by narrower ones.

The form \(\varphi\) is equivalent (parallel) to the form\FA{q-F83-5-5}
\[(p, p - 2q, -(2p + q - r)).\tag{5.}\]
Mr. \textsc{Schur} (these Sitzungsber. p. 214) has called such a form \(\psi = (a,\penalty300  b,\penalty300  -c)\), in which \(a,\penalty300  b,\penalty300  c\) are positive, \(b \leq a\), and \(a\) is the smallest number represented by \(\psi\), a minimal form. In every such form\FA{q-F83-5-6}
\[c \geq 2a + b, \tag{6.}\]
and hence \(3q \geq p + r\).

\Head{\SecMark{F83-s6}{§ 6}§ 6.}
I will denote an \emph{ordered complex} \(a_1a_2 \cdots a_r\) of quantities or symbols by a letter \(A\) (\textsc{Joh. Bernoulli}, Recueil pour les astronomes, tome I, M. § 6, p. 386, C. p. 265). If \(B = b_1b_2 \cdots b_s\), I denote the complex \(a_1a_2 \cdots a_rb_1b_2 \cdots b_s\) by \(AB\). This way of stringing ordered complexes together obeys the \emph{associative} law \((AB)C = A(BC)\), but not necessarily the \emph{commutative} law \(AB = BA\). The associative law fixes the meaning of the notation \(A^4 = AAAA\) unambiguously, and likewise that of the notation \(A^\alpha B^\beta C^\gamma \cdots\). If \(a\) is a single quantity, I denote the complex \(aaaa\) by \((a)^4\), or by \(a^4\) when there is no risk of misunderstanding, to avoid a pileup of parentheses. I call the complex \(a_ra_{r-1} \cdots a_1\) \NFolio{F83}{470}the \emph{inverse} complex of \(A\) and denote it by \(A'\). Then \((ABC)' = C'B'A'\). If \(S' = S\), the complex \(S\) is called \emph{symmetric}; it can consist of an even or an odd number of symbols.

If \(R = k_1 k_2 \cdots k_n\), I denote the continued fraction
\[(k_1, k_2, \cdots k_n) = \frac{[k_1, k_2, \cdots k_n]}{[k_2, \cdots k_n]}\]
by \((R)\) and \textsc{Euler}'s function giving its numerator by \([R]\). In this symbolic notation, the formula
\[[k_1 k_2 \cdots k_{n-1} k_n] = [k_n k_{n-1} \cdots k_2 k_1]\tag{1.}\]
reads
\[[R] = [R'], \tag{1.}\]
the formula
\[[k_1 \cdots k_n][k_2 \cdots k_{n-1}] - [k_1 \cdots k_{n-1}][k_2 \cdots k_n] = (-1)^n\tag{2.}\]
reads
\[[pAq][A] - [pA][Aq] = (-1)^n, \tag{2.}\]
and the recursion formula\FA{q-F83-6-3}
\[[k_1 \cdots k_n] = [k_1 \cdots k_m][k_{m+1} \cdots k_n] + [k_1 \cdots k_{m-1}][k_{m+2} \cdots k_n]\tag{3.}\]
reads
\[[ApqB] = [Ap][qB] + [A][B]. \tag{3.}\]
In particular,
\[[Apq] = [Ap]q + [A]. \tag{4.}\]
We can therefore put the last equation, with a change of notation, in the form
\[\frac{[ApB]}{[B]} = \left[A, \frac{[pB]}{[B]}\right], \qquad \frac{[ApB]}{[A]} = \left[\frac{[Ap]}{[A]}, B\right].\tag{5.}\]
In particular,
\[\frac{1}{q}[Apq] = \left[A, \frac{pq+1}{q}\right], \qquad \frac{1}{p}[pqA] = \left[\frac{pq+1}{p}, A\right], \tag{6.}\]
which for \(q = 1\) gives the formulas
\[[A, p, 1] = [A, p+1], \qquad [1, p, A] = [p+1, A]\tag{7.}\]
that will often be used here.

VI. \emph{If \(pr - q^2 = 1\) and \(p > r\), then the continued fraction with an even number of terms into which \(\frac{p}{q}\) or \(\frac{p}{p-q}\) can be expanded is symmetric. Thus we can always determine in one and only one way positive integers \(k_1, \cdots k_n\) such \NFolio{F83}{471}that}
\[\begin{aligned} p &= [k_1 \cdots k_n k_n \cdots k_1], \qquad r = [k_2 \cdots k_n k_n \cdots k_2], \\ q &= [k_1 \cdots k_n k_n \cdots k_2] = [k_2 \cdots k_n k_n \cdots k_1].\end{aligned}\]

We can always expand \(\frac{p}{q}\) in one and only one way as a continued fraction with an even number of terms
\[\frac{p}{q} = (k_1 k_2 \cdots k_{2n}).\]
Then
\[p = [k_1 \cdots k_{2n}], \qquad q = [k_2 \cdots k_{2n}].\]
Now there are two positive integers \(p', q'\) that satisfy the equation \(pq' - qp' = 1\) and the inequalities \(p' < p\), \(q' < q\), and these conditions completely determine
\[p' = [k_1, \cdots k_{2n-1}], \qquad q' = [k_2, \cdots k_{2n-1}].\]
By hypothesis \(q' = r\), \(p' = q\), so\FA{q-F83-6-8}
\[[k_1 \cdots k_{2n-1}] = [k_2 \cdots k_{2n}],\tag{8.}\]
or
\[k_1[k_2 \cdots k_{2n-1}] + [k_3 \cdots k_{2n-1}] = [k_2 \cdots k_{2n-1}]k_{2n} + [k_2 \cdots k_{2n-2}].\]
Hence
\[[k_3 \cdots k_{2n-1}] \equiv [k_2 \cdots k_{2n-2}] \pmod{[k_2 \cdots k_{2n-1}]},\]
and since both numbers are smaller than the modulus,\FA{q-F83-6-9}
\[[k_2 \cdots k_{2n-2}] = [k_3 \cdots k_{2n-1}], \tag{9.}\]
and therefore \(k_1 = k_{2n}\). Equation \Go{en-q-F83-6-9}{(9.)} has the same form as \Go{en-q-F83-6-8}{(8.)}; in the same way we get \(k_2 = k_{2n-1}\) from it, and so on. The same holds for the fraction \(\frac{p}{p-q}\), since \(p(p-2q+r) - (p-q)^2 = 1\).

By \Go{en-q-F83-2-4}{(4.)} \Go{en-F83-s2}{§ 2}, \(pq_1 - qp_1 = \varepsilon p_2\), and by \Go{en-q-F83-1-5}{(5.)} \Go{en-F83-s1}{§ 1}, \(p > 2p_1p_2\). Hence
\[\left|\frac{q}{p} - \frac{q_1}{p_1}\right| = \frac{p_2}{pp_1} < \frac{1}{2p_1^2}.\]

Thus \(\frac{q_1}{p_1}\) is a convergent of the continued fraction for \(\frac{q}{p}\), and \(\frac{p_1}{q_1}\) is one for \(\frac{p}{q}\).

\Head{\SecMark{F83-s7}{§ 7}§ 7.}
Let \(\varphi = (a,\penalty300  b,\penalty300  -a_1)\) be an indefinite form of discriminant \(D\), and let \(h\) be the smallest integer that is \(> \sqrt{D}\) and \(\equiv D \pmod{2}\). If \(b = h - 2l\), then (F. § 2, (14.))
\[l > 0, \qquad l \leq |a|, \qquad l \leq |a_1|\tag{1.}\]
\NFolio{F83}{472}are the necessary and sufficient conditions for \(\varphi\) to be a reduced form. For the form
\[\varphi = \left(p, 3p-2q, -(3q-r)\right),\tag{2.}\]
we have \(D = 9p^2 - 4\), \(h = 3p\), \(l = q\). Hence \(\varphi\) is a reduced form. Let \(K = k_1 k_2 \cdots k_{2n}\) be the period of the continued fraction into which its first root can be expanded.

If \(p\) is odd, then \(\varphi\) is a primitive form, and \(T = 3p\), \(U = 1\) is the fundamental solution of \textsc{Pell}'s equation \(t^2 - Du^2 = 4\). Hence by familiar formulas,\FA{q-F83-7-3}
\[\begin{aligned} &\frac{1}{2}(T - bU) = [k_2 \cdots k_{2n-1}] = q, \quad a_1U = [k_2 \cdots k_{2n}] = 3q - r, \\ &aU = [k_1 \cdots k_{2n-1}] = p, \quad \frac{1}{2}(T + bU) = [k_1 \cdots k_{2n}] = 3p - q, \end{aligned} \tag{3.}\]
and consequently
\[\frac{p}{q} = (k_1 \cdots k_{2n-1}), \qquad \frac{3p-q}{p} = (k_{2n} \cdots k_1).\]
The same formulas hold when \(p\) is even and hence \(\frac{1}{2}\varphi\) is primitive. Thus by the inequalities \Go{en-q-F83-5-2}{(2.)} \Go{en-F83-s5}{§ 5}, \(k_1 = 2\), \(k_{2n} = 2\). Consequently
\[\frac{3p-q}{p} = 2 + \frac{1}{(k_{2n-1}, \cdots k_1)}, \qquad \frac{p}{p-q} = (k_{2n-1}, \cdots k_2, 1, 1).\]
But this last continued fraction, which has an even number of terms, must be symmetric by Theorem VI, \Go{en-F83-s6}{§ 6}. Hence \(k_{2n-1} = k_{2n-2} = 1\) and
\[S = k_2 k_3 \cdots k_{2n-4} k_{2n-3}\tag{4.}\]
is a symmetric complex with an even number of terms, and finally
\[K = 2\ S\ 1\ 1\ 2. \tag{5.}\]
We thus get the formulas\FA{q-F83-7-6}
\[\begin{aligned} p &= [2S2], & q &= [2S] = [S2], & r &= [S], \\ p - q &= [2S1], & p - 2q + r &= [1S1], & q - r &= [S1]. \end{aligned} \tag{6.}\]

Let the period of reduced forms that begins with \(\varphi = \varphi_0\) consist of the \(2n\) forms\FA{q-F83-7-7}
\[\varphi_\lambda = \left((-1)^\lambda a_\lambda, \quad 3p - 2l_\lambda, \quad (-1)^{\lambda+1} a_{\lambda+1}\right) \qquad (\lambda = 0, 1, \cdots 2n-1). \tag{7.}\]
Then formulas \Go{en-q-F83-7-3}{(3.)} give the expressions
\[\begin{gathered} a_\lambda = [k_{\lambda+1} \cdots k_{\lambda+2n-1}], \qquad l_\lambda = [k_{\lambda+2} \cdots k_{\lambda+2n-1}], \\ 3p - l_\lambda = [k_{\lambda+1} \cdots k_{\lambda+2n}]. \end{gathered} \tag{8.}\]
Since \(\varphi\) and \(-\varphi\) are equivalent, for some index \(m\) we have
\[k_\lambda = k_{2m-1-\lambda}, \qquad k_{m-1} = k_m, \qquad k_{m+n-1} = k_{m+n}. \tag{9.}\]

\NFolio{F83}{473}So if we set
\[\begin{aligned} \alpha &= [k_m \cdots k_{m+n-1}], & \beta &= [k_{m+1} \cdots k_{m+n-1}], \\ \gamma &= [k_m \cdots k_{m+n-2}], & \delta &= [k_{m+1} \cdots k_{m+n-2}], \end{aligned} \tag{10.}\]
then
\[\begin{gathered} \alpha\delta - \beta\gamma = \varepsilon = (-1)^n, \\ 3p - l_m = \alpha^2 + \gamma^2, \qquad a_m = \alpha\beta + \gamma\delta, \qquad l_m = \beta^2 + \delta^2, \\ 3p = \alpha^2 + \beta^2 + \gamma^2 + \delta^2, \\ 3p + 2\varepsilon = (\alpha + \delta)^2 + (\beta - \gamma)^2, \qquad 3p - 2\varepsilon = (\alpha - \delta)^2 + (\beta + \gamma)^2,\end{gathered}\]
in agreement with Theorem III, \Go{en-F83-s1}{§ 1}.

If, in the notation of \Go{en-F83-s8}{§ 8}, \(p = p_{\lambda\lambda'}\), then \(n = \lambda + \lambda'\) and \(m = \varkappa + \varkappa'\), where \(\varkappa\) and \(\varkappa'\) are the two smallest positive numbers satisfying the condition \(\varkappa\lambda' - \varkappa'\lambda = +1\).

\Head{\SecMark{F83-s8}{§ 8}§ 8.}
A suitable notation considerably simplifies the theory of the \textsc{Markoff} numbers \(p\), the corresponding triples of numbers \(p,\penalty300  q,\penalty300  r\), and the positive forms \(P\). A single-valued correspondence between these triples and the positive rational fractions \(\varrho = \frac{\alpha}{\beta}\), where \(\alpha\) and \(\beta\) are relatively prime integers, gives us such a notation. I denote the \textsc{Markoff} number corresponding to the fraction \(\varrho\) by \(p_{\varrho}\), but usually by \(p_{\alpha,\beta}\) or \(p_{\alpha\beta}\). As an exception I also use the notation \(p_{-\alpha,-\beta} = p_{\alpha,\beta}\). I set
\[p_{10} = 1, \qquad p_{01} = 2, \qquad p_{11} = 5\tag{1.}\]
and calculate \(p_{\alpha\alpha'}\) as follows. Suppose all the numbers \(p_{\varkappa\varkappa'}\) for which \((\varkappa,\penalty300  \varkappa') < (\alpha,\penalty300  \alpha')\) have already been determined. This notation means that \(\varkappa \leq \alpha\), \(\varkappa' \leq \alpha'\), but that \(\varkappa = \alpha\) and \(\varkappa' = \alpha'\) do not both hold. Let \(\beta, \beta'\) and \(\gamma, \gamma'\) be the two smallest positive solutions of the two equations \(\alpha\varkappa' - \alpha'\varkappa = \pm 1\), so that
\[\alpha = \beta + \gamma, \qquad \alpha' = \beta' + \gamma'. \tag{2.}\]

Further, let
\[\delta = |\beta - \gamma|, \qquad \delta' = |\beta' - \gamma'|. \tag{3.}\]
Then I set\FA{q-F83-8-4}
\[p_{\alpha\alpha'} = 3 p_{\beta\beta'} p_{\gamma\gamma'} - p_{\delta\delta'}. \tag{4.}\]
This gives
\[\begin{gathered} p_{52} = 1325, \quad p_{53} = 7561, \quad p_{72} = 9077, \quad p_{73} = 51641, \quad p_{92} = 62210, \\ p_{83} = 135137, \quad p_{74} = 294685, \quad p_{11,2} = 426389, \quad p_{75} = 1686049, \\ p_{25} = 14701, \quad p_{35} = 37666, \quad p_{27} = 499393, \quad p_{37} = 1278818. \end{gathered}\]
\NFolio{F83}{474}I call two \textsc{Markoff} numbers \(a = p_{\alpha\alpha'}\) and \(b = p_{\beta\beta'}\) \emph{conjugate} if \(\alpha\beta' - \alpha'\beta = \pm 1\). I call three numbers \emph{conjugate} if any two of them are. Then the following theorem holds:

VII. \emph{Three conjugate numbers satisfy the \textsc{Markoff} equation}\FA{q-F83-8-5}
\[p_{\alpha\alpha'}^2 + p_{\beta\beta'}^2 + p_{\gamma\gamma'}^2 = 3 p_{\alpha\alpha'} p_{\beta\beta'} p_{\gamma\gamma'}. \tag{5.}\]
\emph{If for two conjugate numbers \((\alpha,\penalty300  \alpha') > (\beta,\penalty300  \beta')\), then also \(p_{\alpha\alpha'} > p_{\beta\beta'}\).}

Suppose this theorem has already been proved for the numbers \(p_{\varkappa\varkappa'}\) where \((\varkappa,\penalty300  \varkappa') < (\alpha,\penalty300  \alpha')\). Since the numbers \(b = p_{\beta\beta'}\), \(c = p_{\gamma\gamma'}\) and \(d = p_{\delta\delta'}\) defined above are conjugate,
\[b^2 + c^2 + d^2 = 3bcd,\]
and \(d\) is not the largest of the three numbers. If by \Go{en-q-F83-8-4}{(4.)} we set \(d = 3bc - a\) here, we get\FA{q-F83-8-6}
\[a^2 + b^2 + c^2 = 3abc, \tag{6.}\]
and \(a\) is the largest of the three numbers by \Go{en-F83-s1}{§ 1}. Finally,\FA{q-F83-8-7}
\[p_{\beta\beta'}^2 + p_{\gamma\gamma'}^2 = p_{\alpha\alpha'} p_{\delta\delta'}. \tag{7.}\]
If we set \(\alpha = \beta + \gamma\), \(\delta = \beta - \gamma\) in formulas \Go{en-q-F83-8-4}{(4.)}, \Go{en-q-F83-8-5}{(5.)} and \Go{en-q-F83-8-7}{(7.)}, the \textsc{Markoff} equation appears as an \emph{addition theorem} for the (single-valued) function \(p_{\varkappa\lambda}\) of the indices \(\varkappa\) and \(\lambda\).

To each positive fraction \(\varrho = \frac{\varkappa}{\varkappa'}\) there corresponds a definite number \(p_{\varrho}\). But we cannot rule out the possibility that the same number \(p_{\varrho} = p_{\sigma}\) corresponds to two different fractions \(\varrho = \frac{\varkappa}{\varkappa'}\) and \(\sigma = \frac{\lambda}{\lambda'}\), although no example is known (cf. \Go{en-F83-s1}{§ 1}).

To a pair of numbers \((\alpha, \alpha')\) there correspond two definite pairs \((\beta, \beta')\) and \((\gamma, \gamma')\) conjugate to it that are \(< (\alpha, \alpha')\), and a definite number
\[\pm q_{\alpha\alpha'} \equiv \frac{p_{\beta\beta'}}{p_{\gamma\gamma'}} \pmod{p_{\alpha\alpha'}}. \tag{8.}\]
To a triple of numbers \(p,\penalty300  q,\penalty300  r\) there corresponds a definite \emph{chain} of solutions of equation \Go{en-q-F83-8-6}{(6.)} and a definite fraction \(\frac{\alpha}{\alpha'}\). For \(p,\penalty300  q,\penalty300  r\) to be a triple, it is necessary and sufficient that \(pr - q^2 = 1\) and that the two reduced forms
\[(p, \; 3p - 2q, \; -(3q - r)) \qquad (3q - r, \; 3p - 2q, \; -p)\]
be equivalent. Then there is a substitution with positive coefficients that takes the first to the second (F. § 3). \NFolio{F83}{475}It must have the form \(\begin{pmatrix} r_1 & q_1 \\ q_1 & p_1 \end{pmatrix}\), and by \Go{en-F83-s3}{§ 3} every such substitution gives a conjugate triple \(p_1,\penalty300  q_1,\penalty300  r_1\).

For the quadratic form \(\varphi = \varphi_{\varkappa\lambda}\), it matters whether \(p = p_{\varkappa\lambda}\) is even or odd. On this point we have the theorem:

VIII. \emph{The \textsc{Markoff} number \(p_{\varkappa\lambda}\) is even if and only if \(\varkappa\) is divisible by \(3\).}

Let \((\beta,\penalty300  \beta') > (\gamma,\penalty300  \gamma')\). If \(\alpha\beta' - \alpha'\beta = \varepsilon \; (= \pm 1)\), then \(\alpha\gamma' - \alpha'\gamma = -\varepsilon\), \(\alpha\delta' - \alpha'\delta = 2\varepsilon\). If \(\eta = |\gamma - \delta|\), \(\eta' = |\gamma' - \delta'|\), then further \(\alpha\eta' - \alpha'\eta = \pm 3\). If \(\alpha\) is divisible by \(3\), so is \(\eta\), but not \(\beta,\penalty300  \gamma,\penalty300  \delta\). We can therefore take it as already proved that \(b = p_{\beta\beta'}\), \(c = p_{\gamma\gamma'}\) and \(d = p_{\delta\delta'}\) are odd, but \(e = p_{\eta\eta'}\) is even. Then \(a = 3bc - d\) is even. Conversely, if \(a\) is even, then \(b, c\) and \(d = 3bc - a\) are odd, whereas \(e = 3cd - b\) is even. Hence \(\eta\) is divisible by \(3\), and therefore so is \(\alpha\).

If \(\alpha\beta' - \alpha'\beta = \pm 1\) and \(\alpha > \alpha'\), then \(\beta > \beta'\) as well. It follows that if we start with a \textsc{Markoff} number \(p_{\varkappa\lambda}\), take a conjugate number, then take a conjugate of that one, and continue until we come to \(p_{\mu\nu}\), then, provided we avoid the numbers \(p_{10}\), \(p_{01}\) and \(p_{11}\), if \(\varkappa > \lambda\) we must also have \(\mu > \nu\). Thus in the sequence of solutions \(L,\penalty300  L_1,\penalty300  L_2,\penalty300  \cdots\) constructed in \Go{en-F83-s1}{§ 1}, either the only \textsc{Markoff} numbers \(p_{\varkappa\lambda}\) that occur have \(\varkappa > \lambda\), or the only ones that occur have \(\varkappa < \lambda\).

\Head{\SecMark{F83-s9}{§ 9}§ 9.}
Let \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta\) be four positive numbers satisfying the condition \(\alpha\delta - \beta\gamma = \pm 1\). Let \(\varkappa\) be a positive or negative number, and let
\[p_{\varkappa} = p_{\alpha\varkappa+\beta, \gamma\varkappa+\delta},\]
so \(p_0 = p_{\beta\delta}\), \(p = p_{\infty} = p_{\alpha\gamma}\). Then \(p,\penalty300  p_{\varkappa},\penalty300  p_{\varkappa+1}\) are conjugate numbers, and \(p'_{\varkappa+1} = p_{\varkappa-1}\). Hence by \Go{en-q-F83-8-7}{(7.)} and \Go{en-q-F83-8-4}{(4.)}, \Go{en-F83-s8}{§ 8},
\[p_{\varkappa+1} \, p_{\varkappa-1} - p_{\varkappa}^2 = p^2\tag{1.}\]
and\FA{q-F83-9-2}
\[p_{\varkappa+1} = 3p \, p_{\varkappa} - p_{\varkappa-1}. \tag{2.}\]

Now if \(D = 9p^2 - 4\) and
\[\frac{1}{2} (t_{\varkappa} + u_{\varkappa} \sqrt{D}) = \left( \frac{1}{2} (3p + \sqrt{9p^2 - 4}) \right)^{\varkappa} = E^{\varkappa},\]
so that \(t_0 = 2\), \(u_0 = 0\), \(t_1 = 3p\), \(u_1 = 1\), then the numbers \(t_{\varkappa}\) and \(u_{\varkappa}\) satisfy the same recursion formula \Go{en-q-F83-9-2}{(2)} as \(p_{\varkappa}\). Hence the linear equation
\[2p_{\varkappa} = p_0 t_{\varkappa} + (2p_1 - 3pp_0) \, u_{\varkappa} \tag{3.}\]
\NFolio{F83}{476}holds between them. If \(\varkappa > 0\), then \(p_{\varkappa+1} > p_{\varkappa} > p\), and hence by \Go{en-q-F83-2-11}{(11.)} and \Go{en-q-F83-2-12}{(12.)}, \Go{en-F83-s2}{§ 2},
\[q_{\varkappa+1} = 3p q_{\varkappa} - q_{\varkappa-1}, \quad r_{\varkappa+1} = 3p r_{\varkappa} - r_{\varkappa-1}, \quad P_{\varkappa+1} = 3p P_{\varkappa} - P_{\varkappa-1} \qquad (\varkappa > 0). \tag{4.}\]

Thus \(q_{\varkappa}\) and \(r_{\varkappa}\) can be expressed in terms of \(t_{\varkappa}\) and \(u_{\varkappa}\) or in terms of \(p_{\varkappa}\) and \(p_{\varkappa-1}\), and put in the form \(ap_{\varkappa} + bp_{\varkappa-1}\), where \(a\) and \(b\) are independent of \(\varkappa\) and can be calculated by substituting particular values of \(\varkappa\).

I will illustrate these formulas with a few examples. First let
\[\begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix} = \begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix}.\]
Then \(p = p_{10} = 1\), \(p_{\varkappa} = p_{\varkappa 1}\),
\[E = \frac{3 + \sqrt{5}}{2} = \left( \frac{1 + \sqrt{5}}{2} \right)^2 = \vartheta^2.\]
With a change of notation I set
\[\frac{1}{2} (t_{\varkappa} + u_{\varkappa} \sqrt{5}) = \vartheta^{\varkappa}, \quad u_{\varkappa} = \frac{\vartheta^{\varkappa} - (-\vartheta)^{-\varkappa}}{\vartheta + \vartheta^{-1}}.\]
Then \(u_0 = 0\), \(u_1 = 1\), \(u_2 = 1\), \(u_3 = 2\), \(u_4 = 3, \cdots\) are the \textsc{Fibonacci} numbers, for which\FA{q-F83-9-5}
\[u_{\varkappa+1} = u_{\varkappa} + u_{\varkappa-1},\tag{5.}\]
and
\[p_{\varkappa,1} = u_{2\varkappa+3} = u_{\varkappa+1}^2 + u_{\varkappa+2}^2 = \frac{\vartheta^{2\varkappa+3} + \vartheta^{-2\varkappa-3}}{\vartheta + \vartheta^{-1}}, \tag{6.}\]
\[q_{\varkappa,1} = p_{\varkappa-1,1}, \qquad r_{\varkappa,1} = p_{\varkappa-2,1}. \tag{7.}\]

If \(\varkappa > 0\), then by \Go{en-q-F83-9-5}{(5.)} \(u_{\varkappa} = [(1)^{\varkappa-1}]\), so
\[p_{\varkappa 1} = [1^{2\varkappa+2}], \quad q_{\varkappa 1} = [1^{2\varkappa}], \quad r_{\varkappa 1} = [1^{2\varkappa-2}],\tag{8.}\]
or by \Go{en-q-F83-7-6}{(6.)} \Go{en-F83-s7}{§ 7},
\[p_{\varkappa 1} = [2 \; 1^{2\varkappa-2} 2], \qquad q_{\varkappa 1} = [2 \; 1^{2\varkappa-2}], \qquad S = (1)^{2\varkappa-2}. \tag{9.}\]

For example,
\[\begin{gathered} p_{21} = 13, \quad p_{31} = 34, \quad p_{41} = 89, \quad p_{51} = 233, \quad p_{61} = 610, \quad p_{71} = 1597, \\ p_{81} = 4181, \quad p_{91} = 10946, \quad p_{10,1} = 28657, \quad p_{11,1} = 75025, \quad p_{12,1} = 196418. \end{gathered}\]

As \(\varkappa\) increases, \(\frac{p_{\varkappa 1}}{p_{\varkappa-1,1}} = \frac{p_{\varkappa 1}}{q_{\varkappa 1}}\) increases steadily toward the limit \(E\),\FA{q-F83-9-10}
\[\frac{p_{\varkappa 1}}{q_{\varkappa 1}} < \frac{p_{\varkappa+1,1}}{q_{\varkappa+1,1}} < \frac{3 + \sqrt{5}}{2}. \tag{10.}\]

The formulas above are easily verified using the general relation
\[u_{\varkappa} \, u_{\lambda-1} - u_{\lambda} \, u_{\varkappa-1} = (-1)^{\lambda} u_{\varkappa-\lambda}.\tag{11.}\]

\NFolio{F83}{477}As a second example I choose
\[\begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix} = \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix},\]
so
\[p_\varkappa = p_{1\varkappa}, \qquad p = p_{01} = 2, \qquad E = 3 + 2\sqrt{2} = (1 + \sqrt{2})^2 = \eta^2.\]

If we set
\[\frac{1}{2}(t_\lambda + v_\lambda \sqrt{8}) = \eta^\lambda, \qquad v_\lambda = \frac{\eta^\lambda - (-\eta)^{-\lambda}}{\eta + \eta^{-1}}\]
here, then
\[v_0 = 0, \quad v_1 = 1, \quad v_2 = 2, \quad v_3 = 5, \quad v_4 = 12, \quad v_5 = 29, \cdots\]
are the numbers that \textsc{Lucas} calls the \textsc{Pell} numbers and \textsc{Bachmann} the \textsc{Dupré} numbers. For these,\FA{q-F83-9-12}
\[v_{\lambda+1} = 2v_\lambda + v_{\lambda-1}. \tag{12.}\]

Accordingly,
\[p_{1,\lambda} = v_{2\lambda+1} = \frac{\eta^{2\lambda+1} + \eta^{-2\lambda-1}}{\eta + \eta^{-1}}, \tag{13.}\]
\[q_{1,\lambda} = v_{2\lambda} = \frac{1}{2}(p_{1,\lambda} - p_{1,\lambda-1}), \qquad r_{1,\lambda} = v_{2\lambda-1} = p_{1,\lambda-1}. \tag{14.}\]

By \Go{en-q-F83-9-12}{(12.)}, \(v_\lambda = [2^{\lambda-1}]\), so
\[p_{1\lambda} = [2\; 2^{2\lambda-2} 2], \qquad q_{1\lambda} = [2\; 2^{2\lambda-2}], \qquad S_{1\lambda} = (2)^{2\lambda-2}. \tag{15.}\]

For example,
\[\begin{gathered} p_{12} = 29, \quad p_{13} = 169, \quad p_{14} = 985, \quad p_{15} = 5741, \quad p_{16} = 33461, \\ p_{17} = 195025, \quad p_{18} = 1136689, \quad p_{19} = 6625109. \end{gathered}\]

As \(\lambda\) increases, \(\frac{p_{1\lambda}}{q_{1\lambda}}\) decreases steadily toward the limit \(\eta\),\FA{q-F83-9-16}
\[\frac{p_{1,\lambda-1}}{q_{1,\lambda-1}} > \frac{p_{1\lambda}}{q_{1\lambda}} > 1 + \sqrt{2}. \tag{16.}\]

Hence\FA{q-F83-9-17}
\[\frac{3 + \sqrt{5}}{2} > \frac{p_{\varkappa 1}}{q_{\varkappa 1}} > \frac{p_{11}}{q_{11}} > \frac{p_{1\lambda}}{q_{1\lambda}} > 1 + \sqrt{2}, \tag{17.}\]
and consequently, in general (cf. \Go{en-q-F83-5-4}{(4.)} \Go{en-F83-s5}{§ 5}),\FA{q-F83-9-18}
\[\lim \frac{p_{\varkappa 1}}{q_{\varkappa 1}} = \frac{3 + \sqrt{5}}{2} > \frac{p_{\varkappa\lambda}}{q_{\varkappa\lambda}} > 1 + \sqrt{2} = \lim \frac{p_{1\lambda}}{q_{1\lambda}}. \tag{18.}\]

For by \Go{en-q-F83-2-9}{(9.)} \Go{en-F83-s2}{§ 2},
\[\begin{aligned} p_{\beta\beta'}^2 \qquad + p_{\gamma\gamma'}^2 \qquad &= p_{\alpha\alpha'} p_{\delta\delta'} \\ p_{\beta\beta'} q_{\beta\beta'} + p_{\gamma\gamma'} q_{\gamma\gamma'} &= q_{\alpha\alpha'} p_{\delta\delta'}. \end{aligned}\]

Thus if \(p_{\beta\beta'} > \eta\, q_{\beta\beta'}\) and \(p_{\gamma\gamma'} > \eta\, q_{\gamma\gamma'}\), then \(p_{\alpha\alpha'} > \eta\, q_{\alpha\alpha'}\) as well, and so formula \Go{en-q-F83-9-18}{(18.)} follows from \Go{en-q-F83-9-17}{(17.)} by induction.

\NFolio{F83}{478}The formulas above are easily verified using the general relation
\[v_\varkappa v_{\lambda-1} - v_\lambda v_{\varkappa-1} = (-1)^\lambda v_{\varkappa-\lambda}.\tag{19.}\]

As a third example I consider
\[\begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix} = \begin{pmatrix} 1 & 1 \\ 1 & 0 \end{pmatrix}.\]

Here \(p = p_{11} = 5\), \(D = 9p^2 - 4 = 221\), \(p_\varkappa = p_{\varkappa+1,\varkappa}\), \(p_{-\varkappa} = p_{\varkappa-1,\varkappa}\). If we set
\[\frac{t_\varkappa + u_\varkappa \sqrt{221}}{2} = \left(\frac{15 + \sqrt{221}}{2}\right)^\varkappa,\]
then
\[2p_{\varkappa+1,\varkappa} = t_\varkappa + 11u_\varkappa, \qquad 2p_{\varkappa-1,\varkappa} = t_\varkappa - 11u_\varkappa\]
and
\[\begin{aligned} 5q_{\varkappa+1,\varkappa} &= 2p_{\varkappa+1,\varkappa} - p_{\varkappa,\varkappa-1}, & r_{\varkappa+1,\varkappa} &= p_{\varkappa-1,\varkappa} \\ 5q_{\varkappa,\varkappa+1} &= 2p_{\varkappa,\varkappa+1} + p_{\varkappa-1,\varkappa}, & r_{\varkappa,\varkappa+1} &= 3p_{\varkappa-1,\varkappa} - p_{\varkappa,\varkappa-1}. \end{aligned} \tag{20.}\]

For example,
\[\begin{aligned} p_{32} &= 194, & p_{43} &= 2897, & p_{54} &= 43261, & p_{65} &= 646018, \\ p_{23} &= 433, & p_{34} &= 6466, & p_{45} &= 96557, & p_{56} &= 1441889. \end{aligned}\]

Using inequalities \Go{en-q-F83-9-10}{(10.)} and \Go{en-q-F83-9-16}{(16.)}, we can now give formulas \Go{en-q-F83-2-4}{(4.)} \Go{en-F83-s2}{§ 2} a more precise form:

IX. \emph{If \(\alpha\beta' - \alpha'\beta = \pm 1\), then}
\[p_{\alpha\alpha'} q_{\beta\beta'} - p_{\beta\beta'} q_{\alpha\alpha'} = (\alpha\beta' - \alpha'\beta)\, p_{\alpha-\beta,\alpha'-\beta'}. \tag{21.}\]

Both sides of this equation change sign when we interchange \(\alpha, \alpha'\) with \(\beta, \beta'\). So we can assume \((\alpha,\penalty300  \alpha') > (\beta,\penalty300  \beta')\). Then \(p = p_{\alpha\alpha'} > p_{\beta\beta'} = p_1\). If \(\gamma = \alpha - \beta\), \(\gamma' = \alpha' - \beta'\), then also \(p > p_{\gamma\gamma'} = p_2\).

By \Go{en-q-F83-2-4}{(4.)} \Go{en-F83-s2}{§ 2}, \(pq_1 - qp_1 = \varepsilon p_2\). Thus it remains only to show that the sign \(\varepsilon\) occurring here is equal to \(\alpha\beta' - \alpha'\beta\). If either of the two indices \(\alpha, \alpha'\) is \(1\), this follows from
\[\frac{p}{q} = \frac{p_{\varkappa+1,1}}{q_{\varkappa+1,1}} > \frac{p_{\varkappa 1}}{q_{\varkappa 1}} = \frac{p_1}{q_1}\]
or from
\[\frac{p}{q} = \frac{p_{1,\lambda+1}}{q_{1,\lambda+1}} < \frac{p_{1\lambda}}{q_{1\lambda}} = \frac{p_1}{q_1}.\]

Suppose it has already been proved that \(p_{\beta\beta'} q_{\gamma\gamma'} - p_{\gamma\gamma'} q_{\beta\beta'} = p_1 q_2 - p_2 q_1\) has the sign \(\beta\gamma' - \beta'\gamma\). Then by \Go{en-q-F83-2-4}{(4.)} \Go{en-F83-s2}{§ 2},
\[-\varepsilon = \beta\gamma' - \beta'\gamma = \beta(\alpha' - \beta') - \beta'(\alpha - \beta) = -(\alpha\beta' - \alpha'\beta).\]

\NFolio{F83}{479}\Head{\SecMark{F83-s10}{§ 10}§ 10.}
We can see more clearly how the \textsc{Markoff} numbers are built by breaking down the individual substitutions in formula \Go{en-q-F83-3-6}{(6.)} \Go{en-F83-s3}{§ 3} into elementary ones. For this purpose I set, in that formula, for \(\varkappa = 0,\penalty300  1,\penalty300  2\), by \Go{en-q-F83-7-6}{(6.)} \Go{en-F83-s7}{§ 7},
\[p_\varkappa = [2S_\varkappa 2], \qquad q_\varkappa = [2S_\varkappa] = [S_\varkappa 2], \qquad r_\varkappa = [S_\varkappa].\]
If \(\varepsilon = +1\), then
\[p = p_1(2p_2 + q_2) + (p_1 - q_1)p_2.\]
Here
\[\begin{aligned} 2p_2 + q_2 &= 2[2S_2 2] + [S_2 2] = [22S_2 2], \\ p_1 - q_1 &= [2S_1 11] - [2S_1] = [2S_1 1],\end{aligned}\]
and hence by \Go{en-q-F83-6-3}{(3.)} \Go{en-F83-s6}{§ 6},
\[p = [2S_1 11][22S_2 2] + [2S_1 1][2S_2 2] = [2S_1 1122S_2 2].\]

Likewise
\[\begin{gathered} q = q_1(2p_2 + q_2) + (q_1 - r_1)p_2 \\ = [S_1 11][22S_2 2] + [S_1 1][2S_2 2] = [S_1 1122S_2 2], \end{gathered}\]
and consequently
\[S = S_1 1122S_2 = S_2 2211S_1.\]
The second formula follows from the first because \(S\), \(S_1\) and \(S_2\) are symmetric complexes. If \(\varepsilon = -1\), we get, in the same way or by interchanging \(p_1\) and \(p_2\),
\[S = S_2 1122S_1 = S_1 2211S_2.\]
Set
\[T_1 = 1122, \qquad T_{-1} = 2211 = T'_1. \tag{1.}\]
If
\[S = S_{\alpha\alpha'}, \qquad S_1 = S_{\beta\beta'}, \qquad S_2 = S_{\gamma\gamma'},\]
then \(\varepsilon = \alpha\beta' - \alpha'\beta = \gamma\beta' - \gamma'\beta\). This gives the fundamental formula (cf. \Go{en-q-F83-3-6}{(6.)} \Go{en-F83-s3}{§ 3})\FA{q-F83-10-2}
\[S_{\alpha\alpha'} = S_{\beta\beta'} T_{\gamma\beta'-\gamma'\beta} S_{\gamma\gamma'} = S_{\gamma\gamma'} T_{\beta\gamma'-\beta'\gamma} S_{\beta\beta'}. \tag{2.}\]
Now in \Go{en-F83-s9}{§ 9} it was shown that\FA{q-F83-10-3}
\[S_{\varkappa 1} = 1^{2\varkappa-2}, \qquad S_{1\lambda} = 2^{2\lambda-2}.\tag{3.}\]
We can interpret the formula \(S_{01} = (1)^{-2}\) to mean that, in a composite expression in which the complex \(11\) stands before or after \(S_{01}\), it is to be canceled against \(S_{01}\).

\NFolio{F83}{480}I now return to the notation \(p_\varrho\) and \(S_\varrho\). If we replace the fraction \(\varrho = \frac{\alpha}{\alpha'}\) by the continued fraction \((\varkappa_1,\penalty300  \varkappa_2,\penalty300  \cdots \varkappa_\nu)\), I also write \(S(\varkappa_1, \varkappa_2 \cdots \varkappa_\nu)\) for \(S_\varrho\). Then
\[\frac{\beta}{\beta'} = (\varkappa_1, \cdots \varkappa_{\nu-1}, \varkappa_\nu - 1), \qquad \frac{\gamma}{\gamma'} = (\varkappa_1, \cdots \varkappa_{\nu-1})\]
and \(\alpha\beta' - \beta\alpha' = (-1)^{\nu-1}\). Formula \Go{en-q-F83-10-2}{(2.)} therefore reads
\[\begin{aligned} S(\varkappa_1, \cdots \varkappa_\nu) &= S(\varkappa_1, \cdots \varkappa_{\nu-1})\, T_{(-1)^\nu}\, S(\varkappa_1, \cdots \varkappa_{\nu-1}, \varkappa_\nu - 1) \\ &= S(\varkappa_1, \cdots \varkappa_{\nu-1}, \varkappa_\nu - 1)\, T_{(-1)^{\nu-1}}\, S(\varkappa_1, \cdots \varkappa_{\nu-1}). \end{aligned} \tag{4.}\]
Repeated application gives
\[\begin{aligned} S(\varkappa_1, \cdots \varkappa_\nu) &= \left(S(\varkappa_1, \cdots \varkappa_{\nu-1})\, T_{(-1)^\nu}\right)^{\varkappa_\nu} S(\varkappa_1, \cdots \varkappa_{\nu-2}) \\ &= S(\varkappa_1, \cdots \varkappa_{\nu-2}) \left(T_{(-1)^{\nu-1}}\, S(\varkappa_1, \cdots \varkappa_{\nu-1})\right)^{\varkappa_\nu}. \end{aligned} \tag{5.}\]
Hence\FA{q-F83-10-6}
\[\begin{gathered} S_{\varkappa\lambda+1,\lambda} = (1^{2\varkappa} 2^2)^{\lambda-1} 1^{2\varkappa}, \qquad S_{\lambda,\varkappa\lambda+1} = (2^{2\varkappa} 1^2)^{\lambda-1} 2^{2\varkappa}. \\ S(\varkappa, \lambda, \mu) = ((1^{2\varkappa} 2^2)^\lambda 1^2)^\mu 1^{2\varkappa-2}, \\ S(\varkappa, \lambda, \mu, \nu) = (((1^{2\varkappa} 2^2)^\lambda 1^2)^\mu 1^{2\varkappa} 2^2)^\nu (1^{2\varkappa} 2^2)^{\lambda-1} 1^{2\varkappa}. \end{gathered} \tag{6.}\]

The following results follow from formula \Go{en-q-F83-10-2}{(2.)} by induction and can be checked on examples \Go{en-q-F83-10-3}{(3.)} and \Go{en-q-F83-10-6}{(6.)}:

The complex \(S_{\lambda\mu}\) has the form \(h_1\, h_1\, h_2\, h_2 \ldots h_\sigma\, h_\sigma\), where \(\sigma = \lambda + \mu - 2\). Of the \(\sigma\) numbers \(h_\nu\), \(\lambda - 1\) are equal to \(1\) and \(\mu - 1\) are equal to \(2\). The complex \(S_{\mu\lambda}\) is obtained from \(S_{\lambda\mu}\) by interchanging \(1\) and \(2\) throughout, so we can restrict ourselves to the case \(\lambda > \mu\). Then the number \(2\) never occurs more than twice in succession in \(S_{\lambda\mu}\), and this symmetric complex begins and ends with \(1^{2\varkappa}\), where
\[\varkappa = \left[\frac{\lambda}{\mu}\right]\tag{7.}\]
is the integer part of \(\frac{\lambda}{\mu}\). The case \(\mu = 1\) is an exception (cf. \Go{en-q-F83-11-2}{(2.)} \Go{en-F83-s11}{§ 11}); here\FA{q-F83-10-8}
\[S_{\lambda 1} = 1^{2\lambda-2}.\tag{8.}\]
Otherwise \(S\) has the form\FA{q-F83-10-9}
\[S_{\lambda\mu} = 1^{2\varkappa_1}\, 2^2\, 1^{2\varkappa_2}\, 2^2\, 1^{2\varkappa_3} \cdots 2^2\, 1^{2\varkappa_\mu}, \tag{9.}\]
where \(\varkappa_1 = \varkappa_\mu = \varkappa\) and each of the exponents \(\varkappa_2,\penalty300  \varkappa_3,\penalty300  \cdots \varkappa_{\mu-1}\) is equal to \(\varkappa\) or \(\varkappa + 1\). Finally,\FA{q-F83-10-10}
\[\varkappa_1 + \varkappa_2 + \cdots \varkappa_\mu = \lambda - 1. \tag{10.}\]

\NFolio{F83}{481}All these assertions hold for \(S_{\alpha\alpha'}\) if they are true for \(S_{\beta\beta'}\) and \(S_{\gamma\gamma'}\). In the continued fraction period \(K_{\lambda\mu} = 2\,S_{\lambda\mu}\,112\), \(2\lambda\) of the \(2n\) denominators \(k_1,\penalty300  k_2,\penalty300  \ldots k_{2n}\) are equal to \(1\) and \(2\mu\) are equal to \(2\), where \(\lambda\) and \(\mu\) are relatively prime. Once we know how often \(1\) and how often \(2\) occur in \(K\), the distribution of these numbers is completely determined. All these results show how well the index notation introduced in \Go{en-F83-s8}{§ 8} serves its purpose.

By formula \Go{en-q-F83-10-9}{(9.)}, finding the complex \(S_{\lambda\mu}\) for \(\lambda > \mu\) reduces to finding the complex
\[R_{\lambda\mu} = \varkappa_1 \varkappa_2 \cdots \varkappa_\mu,\tag{11.}\]
which is also symmetric. By \Go{en-q-F83-10-2}{(2.)}, we find \(R_{\alpha\alpha'}\) recursively from
\[R_{\beta\beta'} = \varkappa_1 \cdots \varkappa_{\beta'}, \qquad R_{\gamma\gamma'} = \varkappa_{\beta'+1} \cdots \varkappa_{\beta'+\gamma'}\]
as follows. In the complex \(R_{\beta\beta'}\, R_{\gamma\gamma'}\), if \(\gamma\beta' - \gamma'\beta = +1\), replace \(\varkappa_{\beta'}\) by \(\varkappa_{\beta'} + 1\); but if \(\gamma\beta' - \gamma'\beta = -1\), replace \(\varkappa_{\beta'+1}\) by \(\varkappa_{\beta'+1} + 1\). Apart from the exceptional case \Go{en-q-F83-10-8}{(8.)}, these numbers \(\varkappa_{\beta'}\) and \(\varkappa_{\beta'+1}\), the last or the first in a complex \(R\), are equal to
\[\varkappa = \left[\frac{\alpha}{\alpha'}\right] = \left[\frac{\beta}{\beta'}\right] = \left[\frac{\gamma}{\gamma'}\right], \qquad (\beta' > 1, \gamma' > 1),\]
and the numbers that replace them are equal to \(\varkappa + 1\), in agreement with the fact that in \(R_{\lambda\mu}\) each of the numbers \(\varkappa_\nu\) equals \(\varkappa\) or \(\varkappa + 1\).

We can replace the rule just given for finding \(R_{\alpha\alpha'}\) by a simpler one if we bear in mind that \(R\) is symmetric. If \(\beta'\) is the larger of the two numbers \(\beta'\) and \(\gamma'\), then \(2\beta' \geq \alpha'\), since \(\alpha' = \beta' + \gamma'\). If \(\alpha' = 2\tau\) is even, and \(P = \varkappa_1 \ldots \varkappa_\tau\) is the complex of the first \(\tau\) numbers of \(R_{\beta\beta'}\), then \(R_{\alpha\alpha'} = PP'\). But if \(\alpha' = 2\tau + 1\) is odd, then\FA{q-F83-10-12}
\[R_{\alpha\alpha'} = P \varkappa_{\tau+1} P'. \tag{12.}\]

By what we have just shown, an exception occurs only if \(\beta' = \gamma' + 1\) and \(\gamma\beta' - \gamma'\beta = +1\). Then \(\varkappa_{\tau+1}\) \((= \varkappa_{\beta'})\) must be replaced here by \(\varkappa_{\tau+1} + 1\). The formula \(R_{\alpha\alpha'} = PP'\) has no exception. For if \(\beta' = \gamma'\), hence \(= 1\), then \(\pm 1 = \gamma\beta' - \gamma'\beta = \gamma - \beta = -1\), since \(\beta \geq \gamma\).

\Head{\SecMark{F83-s11}{§ 11}§ 11.}
But we can also give the numbers of the complex
\[R_\varrho = R_{\lambda\mu} = \varkappa_1 \varkappa_2 \cdots \varkappa_\mu,\]
where \(\varrho = \frac{\lambda}{\mu}\), \emph{independently}. Namely (cf. C., \NFolio{F83}{482}p. 258),\FA{q-F83-11-1}
\[\varkappa_\nu = [\nu\varrho] - [(\nu - 1)\varrho] \qquad (\nu = 1, 2, \cdots \mu - 1), \tag{1.}\]
whereas (cf. \Go{en-q-F83-10-8}{(8.)} \Go{en-F83-s10}{§ 10})\FA{q-F83-11-2}
\[\varkappa_\mu = [\mu\varrho] - [(\mu - 1)\varrho] - 1 = [\varrho] = \varkappa_1. \tag{2.}\]
Thus in every case \(\varkappa_\nu\) is the number of integers \emph{between} \((\nu - 1)\varrho\) and \(\nu\varrho\), excluding the endpoints. First of all, the complex formed from these numbers is symmetric. For if \(\varrho\) is not an integer, then
\[[\varrho] + [-\varrho] = -1,\]
and hence, since \(\mu\varrho\) is an integer \(\lambda\),
\[\begin{aligned} \varkappa_{\mu-\nu+1} &= [(\mu - \nu + 1)\varrho] - [(\mu - \nu)\varrho] = \lambda + [-(\nu - 1)\varrho] - \lambda - [-\nu\varrho] \\ &= [\nu\varrho] - [(\nu - 1)\varrho] = \varkappa_\nu \qquad (\nu = 2, 3, \cdots \mu - 1).\end{aligned}\]
Furthermore, as in equation \Go{en-q-F83-10-10}{(10.)} \Go{en-F83-s10}{§ 10},\FA{q-F83-11-3}
\[\sum\limits_{\nu}{}_{1}^{\mu-1} ([\nu\varrho] - [(\nu - 1)\varrho]) + [\mu\varrho] - [(\mu - 1)\varrho] - 1 = [\mu\varrho] - 1 = \lambda - 1. \tag{3.}\]
Now suppose it has already been proved for the complex \(R_{\beta\beta'} = \varkappa_1 \varkappa_2 \cdots \varkappa_{\beta'}\) that
\[\varkappa_\nu = \left[\frac{\nu\beta}{\beta'}\right] - \left[\frac{(\nu - 1)\beta}{\beta'}\right].\]
But
\[\frac{\alpha}{\alpha'} = \frac{\beta \pm \frac{1}{\alpha'}}{\beta'}.\]
So if \(\beta' > 1\) and \(\nu < \beta'\), then
\[\left[\frac{\nu\beta}{\beta'}\right] = \left[\frac{\nu\alpha}{\alpha'}\right].\]
Hence equations \Go{en-q-F83-11-1}{(1.)} hold for \(R_{\alpha\alpha'}\) too. Only in the exceptional case that can arise in formula \Go{en-q-F83-10-12}{(12.)} \Go{en-F83-s10}{§ 10} for \(\gamma' = \tau\), \(\beta' = \tau + 1\) does this argument not yet show that those equations also hold for \(\varkappa_{\tau+1}\). But since they are correct for all the other numbers of \(R_{\alpha\alpha'}\), comparison of formulas \Go{en-q-F83-10-10}{(10.)} \Go{en-F83-s10}{§ 10} and \Go{en-q-F83-11-3}{(3.)} shows that they hold for \(\varkappa_{\tau+1}\) too. Thus the \textsc{Markoff} number \(p\) with index \(\varrho = \frac{\lambda}{\mu}\) is equal to \textsc{Euler}'s expression\FA{q-F83-11-4}
\[p_\varrho = [1^{2\varrho_1+2}\, 2^2\, 1^{2\varrho_2-2\varrho_1}\, 2^2\, 1^{2\varrho_3-2\varrho_2}\, 2^2 \cdots 2^2\, 1^{2\varrho_\mu-2\varrho_{\mu-1}}], \tag{4.}\]
where \(\varrho_\nu\) means the integer part of \(\nu\varrho\), and \(p_{\mu\lambda}\) is obtained from \(p_{\lambda\mu} = p_\varrho = [2\, h_1 h_1 \cdots h_\sigma h_\sigma\, 2]\) by replacing each \(h\) (\(= 1\) or \(2\)) by \(3 - h\) (\(= 2\) or \(1\)). By \Go{en-q-F83-7-6}{(6.)} \Go{en-F83-s7}{§ 7}, we therefore have
\[q_{\lambda\mu} + q_{\mu\lambda} \equiv r_{\lambda\mu} \equiv r_{\mu\lambda}, \qquad q_{\lambda\mu} - q_{\mu\lambda} \equiv p_{\lambda\mu} - p_{\mu\lambda} \pmod{3}. \tag{5.}\]
\NFolio{F83}{483}The very remarkable formula \Go{en-q-F83-11-4}{(4.)}, which describes the dependence of the number \(p_\varrho\) on \(\varrho\) in the simplest way, also holds when \(\lambda < \mu\), but is then less practical.

Thus the \textsc{Markoff} numbers are a special case of the numbers
\[[1^{2\alpha}\, 2^2\, 1^{2\beta}\, 2^2\, 1^{2\gamma} \cdots 2^2\, 1^{2\mu}] = h_{\alpha, \beta, \gamma, \cdots \mu}.\]
Here \(h_\alpha = p_{\alpha-1}\), and by \Go{en-q-F83-6-3}{(3.)} \Go{en-F83-s6}{§ 6},
\[h_{\alpha, \beta} = [1^{2\alpha}\, 2][2\, 1^{2\beta}] + [1^{2\alpha}][1^{2\beta}] = [1^{2\alpha+2}][1^{2\beta+2}] + [1^{2\alpha}][1^{2\beta}],\]
and in general
\[h_{\alpha, \cdots \varkappa, \lambda, \mu, \nu, \cdots \omega} = h_{\alpha \cdots \varkappa, \lambda+1} h_{\mu+1, \nu, \cdots \omega} + h_{\alpha \cdots \varkappa, \lambda} h_{\mu, \nu, \cdots \omega},\]
and in particular
\[h_{\alpha, \cdots \varkappa, \lambda, \mu} = h_{\alpha, \cdots \varkappa, \lambda+1} p_\mu + h_{\alpha, \cdots \varkappa, \lambda} p_{\mu-1}.\]
Hence for \(\varrho > 1\) the numbers \(p_\varrho\) can be expressed in terms of \(p_\varkappa\) and \(p_{\varkappa+1}\). For example,
\[\begin{gathered} p_{2\varkappa+1, 2} = p_\varkappa^2 + p_{\varkappa+1}^2 = 3p_\varkappa p_{\varkappa+1} - 1, \\ \begin{aligned} p_{3\varkappa+1, 3} &= 3p_\varkappa^3 + p_{\varkappa+1} p_{2\varkappa+1, 2}, & \qquad p_{3\varkappa+2, 3} &= 3p_{\varkappa+1}^3 + p_\varkappa p_{2\varkappa+1, 2}, \\ p_{4\varkappa+1, 4} &= 9p_\varkappa^4 + p_{2\varkappa+1, 2}^2, & \qquad p_{4\varkappa+3, 4} &= 9p_{\varkappa+1}^4 + p_{2\varkappa+1, 2}^2. \end{aligned} \end{gathered}\]

With the help of \textsc{Christoffel}'s results we can put the result \Go{en-q-F83-11-4}{(4.)} in another exceedingly simple and curious form. If \(l\) is relatively prime to \(m\), I will mean by the \emph{characteristic} of \(l \pmod{m}\) what \textsc{Christoffel} calls its principal part (Observatio arithmetica, Annali di Mat. ser. II, tom. 6, p. 149). It is a \emph{symmetric} complex formed from the symbols \(c\) and \(d\) (which mean \emph{crescendo} and \emph{decrescendo}). Let \(r_1,\penalty300  r_2,\penalty300  \cdots r_{m-1}\) be the least positive residues of the numbers \(l,\penalty300  2l,\penalty300  3l,\penalty300  \cdots (m - 1)l \pmod{m}\). In this sequence I assign the symbol \(c\) or \(d\) to each of the first \(m - 2\) numbers \(r_1,\penalty300  r_2,\penalty300  \cdots r_{m-2}\), according as the next number is greater or smaller. This characteristic remains unchanged when a different representative of \(l \pmod{m}\) is used. I will therefore take \(l\) to mean a number between \(0\) and \(m\). Then among the \(m - 2\) symbols in the characteristic, \(d\) occurs \((l - 1)\) times and \(c\) occurs \((m - l - 1)\) times.

Now if \(\lambda > \mu\), we find \(S_{\lambda\mu}\) by replacing each \(c\) by \(1, 1\) and each \(d\) by \(2, 2\) in the characteristic of \(\mu \pmod{\lambda + \mu}\). Thus from the sequence \(r_1 r_2 \cdots r_{\varkappa-1} r_\varkappa = 1\,2 \cdots \varkappa - 1,\penalty300  \varkappa\) we get \(c^{\varkappa-1}\) as the characteristic of \(1 \pmod{\varkappa + 1}\), and hence \(S_{\varkappa 1} = 1^{2\varkappa-2}\). Or for \(S_{74}\) the calculation goes as follows:\FA{q-F83-11-6}
\[\begin{array}{cccccccccc} 4 & 8 & 1 & 5 & 9 & 2 & 6 & 10 & 3 & 7 \\ c & d & c & c & d & c & c & d & c &.\end{array} \tag{6.}\]
\NFolio{F83}{484}To get each number in the first row, we add \(\mu\) \((= 4)\) to the preceding number if it is \(< \lambda\) \((= 7)\), but subtract \(7\) if it is \(> 7\). Hence
\[S_{74} = 1^2\, 2^2\, 1^4\, 2^2\, 1^4\, 2^2\, 1^2,\]
and since \(p = [2\,S\,2]\),
\[p_{74} = [2\, 1^2\, 2^2\, 1^4\, 2]^2 + [2\, 1^2\, 2^2\, 1^4]^2 = 507^2 + 194^2 = 294685.\]
In general, scheme \Go{en-q-F83-11-6}{(6.)} reads:
\[\begin{gathered} \begin{array}{cccccccccc} \mu & 2\mu & \cdots & \varkappa\mu & (\varkappa + 1)\mu & (\varkappa + 1)\mu - \lambda & (\varkappa + 2)\mu - \lambda & \cdots & (\varkappa + \varkappa_1)\mu - \lambda \\ c & c & \cdots & c & d & c & c & \cdots & c \end{array} \\ \begin{array}{ccccc} (\varkappa + \varkappa_1 + 1)\mu - \lambda & (\varkappa + \varkappa_1 + 1)\mu - 2\lambda & (\varkappa + \varkappa_1 + 2)\mu - 2\lambda & \cdots & (\varkappa + \varkappa_1 + \varkappa_2)\mu - 2\lambda \\ d & c & c & \cdots & c \end{array} \\ \begin{array}{cccc} (\varkappa + \varkappa_1 + \varkappa_2 + 1)\mu - 2\lambda & (\varkappa + \varkappa_1 + \varkappa_2 + 1)\mu - 3\lambda & (\varkappa + \varkappa_1 + \varkappa_2 + 2)\mu - 3\lambda & \cdots \\ d & c & c & \cdots. \end{array} \end{gathered}\]
Thus \(\varkappa\mu < \lambda\), whereas \((\varkappa + 1)\mu > \lambda\), and consequently \(\varkappa = \left[\frac{\lambda}{\mu}\right]\). Likewise \((\varkappa + \varkappa_1)\mu - \lambda < \lambda\), whereas \((\varkappa + \varkappa_1 + 1)\mu - \lambda > \lambda\), and hence \(\varkappa + \varkappa_1 = \left[\frac{2\lambda}{\mu}\right]\), \(\varkappa + \varkappa_1 + \varkappa_2 = \left[\frac{3\lambda}{\mu}\right]\), and so on. By formula \Go{en-q-F83-11-1}{(1.)}, then, the new rule agrees with the earlier one.

\Head{\SecMark{F83-s12}{§ 12}§ 12.}
To give a still clearer idea of the nature of the relation
\[\text{lim inf. } \frac{\sqrt{D}}{M} = 3,\tag{1.}\]
I will conclude by considering two systems of quadratic forms for which that quotient is \(> 3\) by as little as we please.

Let \(p,\penalty300  q,\penalty300  1\) be a solution of the \textsc{Markoff} equation, as at the beginning of \Go{en-F83-s9}{§ 9}, so that
\[p^2 + q^2 + 1 = 3pq, \quad r = 3q - p, \quad p = p_{m-1}, \quad q = p_{m-2}, \quad r = p_{m-3}.\]
By \Go{en-q-F83-5-5}{(5.)} \Go{en-F83-s5}{§ 5}, the corresponding form
\[\varphi = (p, 3p - 2q, -p)\tag{2.}\]
of discriminant \(9p^2 - 4\) is equivalent to the minimal form\FA{q-F83-12-3}
\[(p, p - 2q, -(3p - 2q)).\tag{3.}\]
Likewise (using the notation of \Go{en-F83-s3}{§ 3}), the reduced form\FA{q-F83-12-4}
\[\varphi - \varphi_1 = \psi = (p - q, p + q, -(p - q))\tag{4.}\]
\NFolio{F83}{485}of discriminant \(9(p-q)^2+4\) is equivalent to the minimal form\FA{q-F83-12-5}
\[(p-q, r, -(p+q)). \tag{5.}\]
I have not managed to prove that \(p-q\) is the smallest number represented by \(\psi\) in as simple a way as I solved the corresponding problem for the form \(\varphi\) in \Go{en-F83-s4}{§ 4}. That \(\psi\) is equivalent to \(-\psi\) is immediately clear from \Go{en-q-F83-12-4}{(4.)}. The numbers \(t = 3(p-q)\), \(u = 1\) make up the smallest positive solution of the equation \(t^2-Du^2 = -4\).

If this equation has a solution for a discriminant \(D\), then the period \(K\) of the continued fraction denominators for every reduced form \(\psi = (a,\penalty300  b,\penalty300  -a_1)\) has the form \(K = k_1 \cdots k_n k_1 \cdots k_n\), where \(n = 2m-1\) is odd. Then (cf. \Go{en-q-F83-7-3}{(3.)} \Go{en-F83-s7}{§ 7})
\[\begin{aligned} \frac{1}{2}(t-bu) &= [k_2 \cdots k_{n-1}] = p-2q, & a_1u &= [k_2 \cdots k_n] = p-q, \\ au &= [k_1 \cdots k_{n-1}] = p-q, & \frac{1}{2}(t+bu) &= [k_1 \cdots k_n] = 2p-q. \end{aligned} \tag{6.}\]

Hence
\[1+\frac{p}{p-q} = \frac{2p-q}{p-q} = (k_1 \cdots k_n) = (k_n \cdots k_1),\]
so \(k_\lambda = k_{n+1-\lambda}\) and \(k_1 = k_n = 2\), and therefore
\[\frac{p}{p-q} = (1 k_2 \cdots k_{n-1} 1 1).\]
This continued fraction, whose number of terms \(n+1\) is even, must be symmetric by Theorem VI, \Go{en-F83-s6}{§ 6}. Hence \(k_2 = 1\), \(k_{\lambda+1} = k_{n+1-\lambda}\), so \(k_2 = k_3 = \cdots = k_{n-1} = 1\). Consequently
\[p = [1^{n+1}] = u_{n+2}, \quad p-q = [1^n] = u_{n+1}, \quad q = u_n.\]
Using notation \Go{en-q-F83-7-7}{(7.)} \Go{en-F83-s7}{§ 7}, we therefore have \(a = a_1 = [1^n]\) and
\[\begin{aligned} a_\lambda &= [1^{n-\lambda-1} 2 2 1^{\lambda-2}] > [1^{n-\lambda-1} 2][2 1^{\lambda-2}] \\ &= [1^{n-\lambda+1}][1^\lambda] = [1^{n-\lambda+1}]([1^{\lambda-1}]+[1^{\lambda-2}]) \\ &> [1^{n-\lambda+1}][1^{\lambda-1}]+[1^{n-\lambda}][1^{\lambda-2}] = [1^n] = a. \end{aligned}\]
But among the numbers \(a_\lambda\) are all the numbers represented by \(\psi\) that are \(< \frac{1}{2}\sqrt{D}\) (F. § 5, III). Hence \(a = p-q\) is the smallest number that can be represented by \(\psi\).

If the equation \(t^2-Du^2 = -4\) is solvable and \(\psi\) is equivalent to \(-\psi\), then the class of \(\psi\) is ambiguous; for of these three symmetries that a form \(\psi\) can have, each follows \NFolio{F83}{486}from the other two. Hence the period of \(\psi\) contains two ambiguous forms \(\psi_m\) and \(\psi_{m+n}\). As is easily shown, here
\[m = \frac{1}{2}(n+1), \quad a_m = b_m = 3u_m^2+2(-1)^m, \quad a_{m+1} = 3u_m^2,\]
and since
\[p-q = u_{2m} = u_m(u_{m+1}+u_{m-1}),\]
we have
\[D = (3u_m^2+2(-1)^m)(15u_m^2+2(-1)^m).\]
The value of \(b_m\) follows from the formula
\[ub_\lambda = [k_{\lambda+1} \cdots k_{\lambda+n}]-[k_{\lambda+2} \cdots k_{\lambda+n-1}].\]
In general, the expression\FA{q-F83-12-7}
\[\chi_n = (u_n, u_{n-3}, -(2u_n+u_{n-3}))\tag{7.}\]
represents minimal form \Go{en-q-F83-12-3}{(3.)} or \Go{en-q-F83-12-5}{(5.)}, according as \(n\) is odd or even. For \(n = \infty\) it becomes proportional to the minimal form\FA{q-F83-12-8}
\[\chi_\infty = a(1, \sqrt{5}-2, -\sqrt{5})\tag{8.}\]
of discriminant \(D = 9a^2\). (On this form, cf. \textsc{Markoff}, \emph{Math. Ann.} vol. 15, pp. 382 and 397.)

As Mr. \textsc{Remak} has found, \Go{en-q-F83-12-7}{(7.)} and \Go{en-q-F83-12-8}{(8.)} are the only minimal forms, \(\chi = (a,\penalty300  b,\penalty300  -c)\), for which
\[c = 2a+b\tag{9.}\]
(cf. \Go{en-q-F83-5-6}{(6.)} \Go{en-F83-s5}{§ 5}). As Mr. \textsc{Schur} has told me, this can be derived simply from the conditions \(|\chi(u_\lambda+u_{\lambda-2}, u_\lambda)| \geq a\).

If \(n\) is odd, then for \(\chi_n\) we have
\[\frac{\sqrt{D}}{M} = \frac{\sqrt{9u_n^2-4}}{u_n} < 3,\]
and the ratio increases steadily toward the lim inf. 3 as \(n\) increases. But if \(n\) is even, then
\[\frac{\sqrt{D}}{M} = \frac{\sqrt{9u_n^2+4}}{u_n} > 3,\]
and it decreases steadily toward the limit 3 as \(n\) increases.

Similar results hold for \(p = p_{1m}\). The reduced form
\[\frac{1}{2}(\varphi-\varphi_1) = \psi = (q, 7q-2p, -(5p-11q))\]
has discriminant \(9q^2+4\). The smallest number represented by \(\psi\) \NFolio{F83}{487}is \(q\), and the half period is \(k_1 k_2 \cdots k_n = 2^{n-3} 112\), where \(n = 2m+1\). For the ambiguous form \(\psi_{m-1}\),
\[a_{m-1} = 3v_m^2+(-1)^m, \quad b_{m-1} = 2a_{m-1}, \quad a_m = 3v_m^2,\]
which gives the expression
\[D = 4(3v_m^2+(-1)^m)(6v_m^2+(-1)^m)\]
for \(D\). The forms \(\varphi\) and \(\psi\) are equivalent to the minimal forms
\[(p, p-2q, -(p+3q)), \quad (q, 5q-2p, -(3p-5q))\]
or, according as \(n\) is odd or even,
\[(v_n, v_{n-2}, -(v_n+3v_{n-1})).\tag{10.}\]

\UnitStart{F84}{1}{1914a. The Law of Quadratic Reciprocity}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1914, pp.~335–349}
\NFolio{F84}{335}\ChapTitle{On the Law of Quadratic Reciprocity}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
The proofs of the law of reciprocity that start from \textsc{Gauss}'s lemma require a count of lattice points, which can be carried out by cutting up figures and putting them together, much as in the numerous proofs of the Pythagorean theorem. The greatest admiration has gone, and rightly, to the way \textsc{Zeller} (Monatsber. 1874, p. 846) carries out this count quite directly. But even his arguments can be simplified further by applying that procedure suitably and using his symmetry principle more consistently. For the assertion that
\[\varkappa = \frac{1}{4}(p-1)(q-1)+\lambda+\mu\]
is even, one gets in this way an exceedingly vivid proof, immediately open to geometric interpretation, which unites the merits of \textsc{Gauss}'s fifth proof with those of the third. Its transparency, clouded by no calculation, lets us see clearly that the inference which in most accounts appears as the nerve of the proof is entirely superfluous for deriving the law of reciprocity itself. Where it is necessary is in showing that \(\varkappa\) is divisible by 4, which seems not to have been noticed anywhere yet. I support that claim in more detail by comparing the proof with the fifth and third proofs of \textsc{Gauss}.

I will begin with a few remarks on the definition \textsc{Zolotareff} gave for the \textsc{Jacobi} symbol.

\Head{\SecMark{F84-s1}{§ 1. Zolotareff's symbol}§ 1.}
\Head{\emph{\textsc{Zolotareff}'s symbol.}}
If \(p\) is a positive odd number, I denote by \(\mathfrak{R}(x)\) the least positive residue of the integer \(x \pmod{p}\). If \(q\) is relatively prime to \(p\), the numbers\FA{q-F84-1-1}
\[\mathfrak{R}(q),\ \mathfrak{R}(2q),\ \cdots\ \mathfrak{R}((p-1)q)\tag{1.}\]
\NFolio{F84}{336}agree, apart from their order, with the numbers\FA{q-F84-1-2}
\[1,\ 2,\ \cdots\ p-1,\tag{2.}\]
so they form a permutation of them. According as this permutation is even or odd, the \textsc{Jacobi-Legendre} symbol \(\left(\frac{q}{p}\right)\) takes the value \(+1\) or \(-1\). For the case in which \(p\) is a prime number, \textsc{Zolotareff} gave this definition in a paper on the law of reciprocity, \emph{Nouv. Ann. (2) tom. XI, p. 354.} I reported on it in the Fortschritte der Mathematik, vol. 4 (1872), p. 75, and even then I extended the definition to the case in which \(p\) is any odd number. This extension, which I have presented repeatedly in my lectures, has since also been found by \textsc{Lerch} and others. This definition shows most clearly that the \textsc{Jacobi} symbol is a \emph{group character}. It makes use of the fact that every group can be represented as a group of permutations. If \(q \equiv r \pmod{p}\), then\FA{q-F84-1-3}
\[\left(\frac{q}{p}\right) = \left(\frac{r}{p}\right). \tag{3.}\]

The permutation \Go{en-q-F84-1-1}{(1.)} is even or odd according as the number \(\varkappa\) of inversions in it is even or odd. If \(x\) and \(y\) are two distinct numbers in the list \Go{en-q-F84-1-2}{(2.)}, they give an inversion when\FA{q-F84-1-4}
\[x < y, \qquad \mathfrak{R}(xq) > \mathfrak{R}(yq).\tag{4.}\]
If we replace \(q\) by \(-q\), the permutation
\[\begin{gathered} \mathfrak{R}(-q),\ \mathfrak{R}(-2q),\ \cdots\ \mathfrak{R}(-(p-1)q) \\ \frac{1}{2}(p-1)(p-2)-\varkappa\end{gathered}\]
has the number of inversions given in the second line, and hence, since \(p-2\) is odd,\FA{q-F84-1-5}
\[\left(\frac{-q}{p}\right) = (-1)^{\frac{1}{2}(p-1)}\left(\frac{q}{p}\right),\tag{5.}\]
and in particular for \(q = 1\),
\[\left(\frac{-1}{p}\right) = (-1)^{\frac{1}{2}(p-1)}. \tag{6.}\]
For \(q = 2\), the permutation
\[\begin{gathered} 2,\ 4,\ \cdots\ p-1,\ 1,\ 3,\ \cdots\ p-2 \\ 1+2+3+\cdots+\frac{1}{2}(p-1) = \frac{1}{8}(p^2-1)\end{gathered}\]
has the number of inversions given in the second line, and therefore
\[\left(\frac{2}{p}\right) = (-1)^{\frac{1}{8}(p^2-1)}. \tag{7.}\]
\NFolio{F84}{337}In general, if
\[x+y' = p, \qquad y+x' = p,\]
then also
\[\mathfrak{R}(xq)+\mathfrak{R}(y'q) = p, \qquad \mathfrak{R}(yq)+\mathfrak{R}(x'q) = p.\]

Under conditions \Go{en-q-F84-1-4}{(4.)} we also have
\[x' < y', \qquad \mathfrak{R}(x'q) > \mathfrak{R}(y'q).\]
Thus the inversions can be paired, and when the two inversions in a pair are distinct, we can disregard them, since all that matters is whether \(\varkappa\) is even or odd. We need only count the number \(\lambda\) of inversions for which \(x = x'\), and hence also \(y = y'\). For these we have
\[x+y = p, \qquad \mathfrak{R}(xq)+\mathfrak{R}(yq) = p,\]
and consequently by \Go{en-q-F84-1-4}{(4.)},
\[x < \frac{1}{2}p, \qquad \mathfrak{R}(xq) > \frac{1}{2}p.\]
Thus
\[\left(\frac{q}{p}\right) = (-1)^{\lambda}, \tag{8.}\]
where \(\lambda\) tells us how often, among the numbers
\[q,\ 2q,\ \cdots\ \frac{1}{2}(p-1)q \pmod{p},\]
the least positive residue is greater than \(\frac{1}{2}p\), or the least absolute residue is negative (\textsc{Gauss}, \textsc{Schering}).

From this property of \textsc{Zolotareff}'s symbol we get (\Go{en-F84-s2}{§ 2}) the law of reciprocity\FA{q-F84-1-9}
\[\left(\frac{q}{p}\right)\left(\frac{p}{q}\right) = (-1)^{\frac{1}{4}(p-1)(q-1)}. \tag{9.}\]
Together with \(\left(\frac{1}{p}\right) = 1\), formulas \Go{en-q-F84-1-3}{(3.)}, \Go{en-q-F84-1-5}{(5.)} and \Go{en-q-F84-1-9}{(9.)} are all we need to compute the symbol \(\left(\frac{q}{p}\right)\). By \Go{en-q-F84-1-3}{(3.)}, \(\left(\frac{q}{p}\right) = \left(\frac{\pm r}{p}\right)\), where \(\pm r\) is the least absolute residue of \(q \pmod{2p}\), so that \(r < p\) and is odd. If this residue is negative, \Go{en-q-F84-1-5}{(5.)} reduces the symbol to \(\left(\frac{+r}{p}\right)\), and then \Go{en-q-F84-1-9}{(9.)} reduces it to \(\left(\frac{p}{r}\right)\). As we continue, the numerator and denominator keep getting smaller until we reach \(\left(\frac{1}{p}\right) = 1\). (In this way we also find \(\left(\frac{2}{p}\right) = \left(\frac{2-p}{p}\right)\).) Now since the \textsc{Jacobi} symbol has the same properties, it must agree with \textsc{Zolotareff}'s symbol.

\NFolio{F84}{338}\Head{\SecMark{F84-s2}{§ 2. The law of reciprocity}§ 2.}
\Head{The law of reciprocity.}
Let \(x\) be a variable whose \emph{range} is restricted to the values
\[1,\ 2,\ \cdots\ \frac{1}{2}(p-1).\tag{\(x\)}\]
The least absolute residue of \(qx \pmod{p}\) is \(qx-py\) if \(y\) is chosen so that this difference lies between \(-\frac{1}{2}p\) and \(+\frac{1}{2}p\). This can always be done in exactly one way. Thus \(\lambda\) tells us how many pairs of values \(x, y\) satisfy
\[0 > qx-py > -\frac{1}{2}p.\tag{\(\lambda\)}\]
Here a value of \(y\) corresponds not to every one of the \(\frac{1}{2}(p-1)\) values of \(x\), but only to \(\lambda\) of them, and to each of these \(\lambda\) values there corresponds just one value \(y\). Since for this value we have
\[py > qx > 0, \quad py < qx+\frac{1}{2}p < \frac{1}{2}qp+\frac{1}{2}p,\]
we can restrict \(y\) to the values
\[1,\ 2,\ \cdots\ \frac{1}{2}(q-1),\tag{\(y\)}\]
whose range I denote by \((y)\).

Similarly, \(\mu\) tells us at how many points
\[0 > py-qx > -\frac{1}{2}q\tag{\(\mu\)}\]
holds when \(x\) runs through the values \(1,\penalty300  2,\penalty300  \cdots \frac{1}{2}(p-1)\) and \(y\) through the values \(1,\penalty300  2,\penalty300  \cdots \frac{1}{2}(q-1)\). There are
\[\varrho = \frac{1}{4}(p-1)(q-1)\]
such pairs of values \(x, y\), and I denote their range by \((x, y)\).

At each of these \(\varrho\) points we have either\FA{q-F84-2-1}
\[py-qx > \frac{1}{2}p \qquad (\delta),\tag{1.}\]
or\FA{q-F84-2-2}
\[\frac{1}{2}p > py-qx > 0 \qquad (\lambda),\tag{2.}\]
or\FA{q-F84-2-3}
\[0 > py-qx > -\frac{1}{2}q \qquad (\mu),\tag{3.}\]
or\FA{q-F84-2-4}
\[-\frac{1}{2}q > py-qx. \qquad (\delta'). \tag{4.}\]
\NFolio{F84}{339}There is no point\Fn{If \(p\) and \(q\) have greatest common divisor \(d\), we must also take into account the \(\frac{1}{2}(d-1)\) solutions of the equation \(py = qx\), \(x = p',\penalty300  2p',\penalty300  \cdots \frac{1}{2}(d-1)p'\), where \(p = dp'\) (cf. \textsc{Fields}, \emph{Amer. J. vol. 13, p. 189}).} at which \(py - qx = 0\). Let \(\delta\) points satisfy condition \Go{en-q-F84-2-1}{(1.)} and \(\delta'\) points satisfy condition \Go{en-q-F84-2-4}{(4.)}. Then
\[\varrho = \lambda + \mu + \delta + \delta'. \tag{5.}\]

But now\FA{q-F84-2-6}
\[\delta' = \delta. \tag{6.}\]
For inequality \Go{en-q-F84-2-1}{(1.)} becomes \Go{en-q-F84-2-4}{(4.)} under the substitutions\FA{q-F84-2-7}
\[x = \frac{1}{2}(p+1) - x', \quad y = \frac{1}{2}(q+1) - y',\tag{7.}\]
and as \(x\) runs through the values \(1,\penalty300  2,\penalty300  \cdots \frac{1}{2}(p-1)\), \(x'\) runs through the same values. Likewise the range \((y)\) agrees with \((y')\). Hence
\[\left(\frac{q}{p}\right)\left(\frac{p}{q}\right) = (-1)^{\frac{1}{4}(p-1)(q-1)}. \tag{8.}\]
We can see still more directly that \(p(2y-1) > q\,2x\) holds for just as many values as \(p\,2y < q(2x-1)\) by putting the substitutions \Go{en-q-F84-2-7}{(7.)} in the form\FA{q-F84-2-9}
\[\begin{array}{llll} 2x & = p - (2x'-1), & 2y & = q - (2y'-1) \\ 2x-1 & = p - 2x', & 2y-1 & = q - 2y'.\end{array} \tag{9.}\]
% the drawing on p. 339 of the paper of 1914: p=11, q=7, O at the origin, unit of the squares 1; LL' and MM' are py-qx=p/2 and qx-py=q/2, OO' is py=qx, LT has half its slope
\begin{tikzpicture}[x=15mm,y=15mm,line width=.4pt,font=\sffamily\small,color=Ink]
\draw[step=15mm] (0,0) grid (6,4);
\draw (0,.5) -- (5.5,4);
\draw (.5,0) -- (6,3.5);
\draw[dashed] (0,0) -- (6,42/11);
\draw[dash pattern=on 6pt off 2pt on 1pt off 2pt] (0,.5) -- (5.5,.5) -- (5.5,4);
\draw[dash pattern=on 6pt off 2pt on 1pt off 2pt] (0,.5) -- (5.5,2.25);
\node[below left] at (0,0) {O}; \node[below] at (.5,0) {M}; \node[below right] at (6,0) {P};
\node[left] at (0,.5) {L}; \node[above left] at (0,4) {Q}; \node[above] at (5.5,4) {L$'$}; \node[above right] at (6,4) {R};
\node[right] at (6,3.82) {O$'$}; \node[right] at (6,3.47) {M$'$}; \node[above left] at (3,2) {C};
\node[above left,inner sep=1.5pt] at (5.46,3.52) {R$'$}; \node[right] at (5.5,2.25) {T}; \node[below right,inner sep=2pt] at (5.5,.5) {S};
\end{tikzpicture}%

\NFolio{F84}{340}The geometrical meaning of these arguments is clear. In the figure \(p = 11\), \(q = 7\). The coordinates of \(R\) are \(\frac{1}{2}(p+1)\), \(\frac{1}{2}(q+1)\), and \(L,\penalty300  L',\penalty300  M,\penalty300  M'\) are the midpoints of the sides of the respective squares. The 3 parallel lines \(OO',\penalty300  LL',\penalty300  MM'\) have the equations
\[py = qx, \quad py = qx + \frac{1}{2}p, \quad py = qx - \frac{1}{2}q.\]

The substitution \Go{en-q-F84-2-7}{(7.)} pairs points that are symmetric about the center \(C\) of the rectangle, at
\[a = \frac{1}{4}(p+1), \quad b = \frac{1}{4}(q+1).\]
I will call them \emph{symmetric} points in the rectangle.

Inside the rectangle \(OPQR\) there are \(\varrho\) lattice points, \(\lambda\) between \(OO'\) and \(LL'\), and \(\mu\) between \(OO'\) and \(MM'\). If there are \(\delta\) points in the triangle \(LL'Q\), there are just as many in the congruent triangle \(MM'P\), and hence
\[\varrho = \lambda + \mu + 2\delta. \tag{10.}\]
This proof would have been clear from the figure long ago if \textsc{Eisenstein} (\emph{\textsc{Crelle}'s Journal, vol. 28, p. 246}) had not led his successors astray by drawing a rectangle \(OP'Q'R'\) in which \(R'\) has coordinates \(\frac{1}{2}p\), \(\frac{1}{2}q\) and so lies on \(OO'\). Moreover, contrary to what is often said, \textsc{Eisenstein} did not prove the law of reciprocity by geometrical considerations, but only formula \Go{en-q-F84-2-15}{(15.)}, not formula \Go{en-q-F84-2-6}{(6.)} or \Go{en-q-F84-2-16}{(16.)}.

To show more clearly how the proof above is related to other presentations, I will put it in the following form as well. If at \(\lambda'\) points in the range \((x, y)\) we have\FA{q-F84-2-11}
\[py - qx < 0 \qquad (\lambda'),\tag{11.}\]
then by \Go{en-q-F84-2-2}{(2.)} at \(\lambda + \lambda'\) points we have\FA{q-F84-2-12}
\[py - qx < \frac{1}{2}p \qquad (\lambda + \lambda'). \tag{12.}\]
This removes the boundary \(0\) (the boundary line \(OO'\)), the only thing that disturbs the full symmetry of the figure. If at \(\mu'\) points we have\FA{q-F84-2-13}
\[py - qx > 0 \qquad (\mu'),\tag{13.}\]
then by \Go{en-q-F84-2-3}{(3.)} at \(\mu + \mu'\) points we have\FA{q-F84-2-14}
\[qx - py < \frac{1}{2}q \qquad (\mu + \mu'). \tag{14.}\]
\NFolio{F84}{341}Since \(py - qx\) is either positive or negative at each of the \(\varrho\) points, it follows from \Go{en-q-F84-2-11}{(11.)} and \Go{en-q-F84-2-13}{(13.)} that\FA{q-F84-2-15}
\[\lambda' + \mu' = \varrho. \tag{15.}\]
Because the substitutions \Go{en-q-F84-2-7}{(7.)} take condition \Go{en-q-F84-2-12}{(12.)} into \Go{en-q-F84-2-14}{(14.)}, we have\FA{q-F84-2-16}
\[\lambda + \lambda' = \mu + \mu'. \tag{16.}\]
Hence
\[\lambda + \mu \equiv \lambda' + \mu' = \frac{1}{4}(p-1)(q-1) \pmod{2}.\]

If we make just one of the two substitutions \Go{en-q-F84-2-7}{(7.)} in inequality \Go{en-q-F84-2-12}{(12.)}, we see that \(\lambda + \lambda' = \mu + \mu'\) is the number of points satisfying the symmetric condition\FA{q-F84-2-17}
\[\frac{2x}{p} + \frac{2y}{q} > 1,\tag{17.}\]
or the condition
\[\frac{2x-1}{p} + \frac{2y-1}{q} < 1. \tag{18.}\]

We can now also give \textsc{Zeller}'s proof a form that remedies its lack of symmetry. By \Go{en-q-F84-2-2}{(2.)} and \Go{en-q-F84-2-3}{(3.)}, \(\lambda + \mu\) is the number of points \(x, y\) that satisfy the condition
\[\frac{1}{2}p > py - qx > -\frac{1}{2}q \qquad (\lambda + \mu)\]
\Fn{Only after completing this paper did I see \textsc{Dedekind}'s account of the original form of \textsc{Zeller}'s proof in the Festschrift for \textsc{Heinrich Weber}. Up to this point that proof agrees with the one above, except that it assumes \(p < q\). The reason is that the bounds for \(y\) set at the beginning of this section are derived not from inequality \Go{en-q-F84-2-2}{(2.)}, but from \(\frac{1}{2}p > py - qx > -\frac{1}{2}p\). But one can infer from this that \(y > 0\) only if \(p < 2q\).}. The substitution \Go{en-q-F84-2-7}{(7.)}, however, takes this condition into itself. If \(x, y\) is one of the \(\lambda + \mu\) points, so is \(x', y'\). Thus \(\lambda + \mu\) is even unless
\[x = x' = \frac{1}{4}(p+1), \quad y = y' = \frac{1}{4}(q+1)\]
are integers, that is, unless \(p\) and \(q\) are both of the form \(4n-1\). Then and only then is \(\lambda + \mu\) odd.

If the point \(x, y\) lies in the strip between \(LL'\) and \(MM'\) (the hexagon \(OLL'RM'M\), or the parallelogram \(LL'MM'\) whose diagonals meet at \(C\)), then the symmetric \NFolio{F84}{342}point \(x', y'\) lies in it too. A half turn about the center \(C\) of the rectangle brings this strip, with all its lattice points, into coincidence with itself. Hence the number \(\lambda + \mu\) of these lattice points is even unless the center of symmetry
\[a = \frac{1}{4}(p+1), \quad b = \frac{1}{4}(q+1)\]
is itself a lattice point. This proof avoids bringing in any outside lattice points at all.

\Head{\SecMark{F84-s3}{§ 3. The fifth proof by Gauss}§ 3.}
\Head{\emph{The fifth proof by} \textsc{Gauss}.}
In his \emph{third} proof, \textsc{Gauss} also uses the numbers \(\lambda + \lambda'\) and \(\mu + \mu'\), which he denotes by \(L\) and \(M\) in § 7. Unfortunately, the relation \(L = M\) escaped him; otherwise he would have spared us many proofs of the law of reciprocity. Instead he shows that \(L = \lambda + \lambda'\) is even. For the same reasons \(\mu + \mu'\) is even as well, and hence
\[\lambda + \mu \equiv \lambda' + \mu' = \varrho \pmod{2}.\]

Thus the proofs can be divided into two classes, according as they set out to show that \(L = M\) or that \(L\) is even. I regard the latter route as a detour. A similar division is made by \textsc{Schering} (\emph{Gött. Nachr. 1879, p. 217}), who has gone deeper into this subject than anyone since \textsc{Gauss}.

The only way I have managed to deduce from the principle of symmetry that \(\lambda + \lambda'\) is even is through the interpretation \textsc{Gauss} worked out for this number in his \emph{fifth} proof.

There he assigns to each point \(u, v\) a number \(z\), the number between \(-\frac{1}{2}pq\) and \(+\frac{1}{2}pq\) that satisfies the two congruences
\[z \equiv u \pmod{p}, \quad z \equiv v \pmod{q}.\]
Of the numbers \(z\) corresponding to the \(\varrho\) points \(x, y\), let \(\alpha\) be positive and \(\delta\) negative. Of the numbers \(z\) corresponding to the \(\varrho\) points \(-x, y\), let \(\beta\) be positive and \(\gamma\) negative. Then
\[\varrho = \alpha + \delta = \beta + \gamma.\]

If \(x\) is a \emph{particular} one of the numbers \(1,\penalty300  2,\penalty300  \cdots \frac{1}{2}(p-1)\), then \(\frac{1}{2}(q-1)\) of the numbers \(1,\penalty300  2,\penalty300  \cdots \frac{1}{2}(pq-1)\) are congruent to \(-x \pmod{p}\), namely
\[-x + p, \, -x + 2p, \, \cdots \, -x + \frac{1}{2}(q-1)p.\]
\NFolio{F84}{343}Hence \(\frac{1}{2}(p-1)\frac{1}{2}(q-1) = \varrho\) of those \(\frac{1}{2}(pq-1)\) numbers are congruent \(\pmod{p}\) to \emph{some} one of the \(\frac{1}{2}(p-1)\) values of \(-x\). Of these \(\varrho\) numbers, \(\beta\) are congruent to some value of \(y \pmod{q}\), \(\delta\) to some value of \(-y\), and \(\lambda\) are \(\equiv 0 \pmod{q}\). These are the \(\lambda\) numbers in the list
\[q, \quad 2q, \cdots \frac{1}{2}(p-1)q\]
that are congruent to a value \(-x \pmod{p}\). Thus
\[\varrho = \beta + \delta + \lambda = \gamma + \delta + \mu.\]
These four equations give the formulas
\[\begin{array}{lllll} 2\alpha = \varrho + \lambda + \mu, & \alpha = \lambda + \lambda' = \mu + \mu' & , & LL'P \cong MM'Q & , \\ 2\beta = \varrho - \lambda + \mu, & \beta = \lambda' & , & OO'P & , \\ 2\gamma = \varrho + \lambda - \mu, & \gamma = \mu' & , & OO'Q & , \\ 2\delta = \varrho - \lambda - \mu, & \delta = \lambda' - \mu = \mu' - \lambda & , & LL'Q \cong MM'P &. \end{array} \tag{1.}\]

The first column contains \textsc{Gauss}'s formulas; I explain what the other two columns mean below. Each of the four formulas proves the law of reciprocity. They show especially clearly how unnecessary it is, for the proof of this theorem, to know that \(\alpha\) is even.

\textsc{Gauss}'s fifth proof is as simple as the proof in \Go{en-F84-s2}{§ 2} (though not in \textsc{Kronecker}'s presentation), but not as transparent or as easy to visualize. It does have the advantage that the definition of \(\alpha\) used in it makes it easy to see that \(\alpha\) is even.

If the center of symmetry
\[a = \frac{1}{4}(p+1) \quad , \quad b = \frac{1}{4}(q+1)\]
is a lattice point, then \(p \equiv q \equiv -1\), so \(pq \equiv 1 \pmod{4}\), and consequently
\[c = -\frac{1}{4}(pq-1)\]
is the number \(z\) corresponding to it, and this number is negative.

But if a positive number \(z\) corresponds to the point \(x, y\), then by \Go{en-q-F84-2-7}{(7.)} \Go{en-F84-s2}{§ 2} the number corresponding to the symmetric point \(x', y'\) is
\[z' = \frac{1}{2}(pq+1) - z, \tag{2.}\]
which is likewise positive. Thus the \(\alpha\) \emph{positive} points \(x, y\) (those to which a positive value of \(z\) corresponds) break up into \(\frac{1}{2}\alpha\) pairs of symmetric \NFolio{F84}{344}points. (If \(z\) is negative, then \(z' = -\frac{1}{2}(pq-1) - z\) is likewise negative.)

We get the second column of the table above by comparing \textsc{Gauss}'s formulas with relations \Go{en-q-F84-2-15}{(15.)} and \Go{en-q-F84-2-16}{(16.)}, \Go{en-F84-s2}{§ 2}. In the third column I have used \(OO'P\) and \(OO'Q\) for the two figures into which the line \(OO'\) divides the rectangle. The point \(O'\) lies on the side \(PR\) or \(QR\) according as \(p > q\) or \(p < q\). (Thus if \(p > q\), then \(\lambda' \leq \mu'\) and \(\lambda \geq \mu\).) I use the same notation for the figures into which \(LL'\) or \(MM'\) divides the rectangle. Thus \(LL'P\) is the pentagon \(OLL'RP\) and contains \(\alpha\) lattice points.

I have quite deliberately avoided both the notation and the notion of the greatest integer below a given quantity, because it obscures the meaning of the proofs of the law of reciprocity more than it illuminates it. (Cf., for example, the proof by \textsc{Hacks}, \emph{Acta Math. vol. 12, p. 109}, which is closely related to the proof in \Go{en-F84-s2}{§ 2}.) \textsc{Dedekind} seems to share this view. In what follows, however, I will use a notation that simplifies the one \textsc{Schering} used. If the variables \(x\) and \(y\) are restricted as above, I denote the number of points in the range \((x, y)\) at which \(f(x,\penalty300  y) < g(x,\penalty300  y)\) by \([f(x,\penalty300  y) < g(x,\penalty300  y)]\). If \(f(x,\penalty300  y) = g(x,\penalty300  y)\) nowhere, then, as in formula \Go{en-q-F84-2-15}{(15.)} \Go{en-F84-s2}{§ 2},\FA{q-F84-3-3}
\[[f(x, y) < g(x, y)] + [f(x, y) > g(x, y)] = \varrho. \tag{3.}\]
The numbers \(\lambda',\penalty300  \mu',\penalty300  \lambda,\penalty300  \mu\) are then defined by the equations
\[\lambda' = [py < qx] \quad , \qquad \mu' = [py > qx], \tag{4.}\]
\[\lambda + \lambda' = [p(2y-1) < q2x] = \mu + \mu' = [p2y > q(2x-1)],\tag{5.}\]
and \textsc{Gauss}'s numbers by
\[\begin{array}{llllll} \alpha = & [p(2y-1) & < q2x] & = & [p2y & > q(2x-1)], \\ \beta = & [p2y & < q2x] & = & [p(2y-1) & > q(2x-1)], \\ \gamma = & [p(2y-1) & < q(2x-1)] & = & [p2y & > q2x], \\ \delta = & [p2y & < q(2x-1)] & = & [p(2y-1) & > q2x]. \end{array} \tag{6.}\]
In each case the second formula follows from the first by substitution \Go{en-q-F84-2-9}{(9.)} \Go{en-F84-s2}{§ 2}.

We can describe the distribution of the \(\delta\) \emph{negative} points in the rectangle more precisely. If \(\xi, \eta\) is such a point (inside the rectangle or on its boundary, with the 4 corners \(O,\penalty300  P,\penalty300  Q,\penalty300  R\) excluded), then the corresponding negative value is \(z = \xi - py = \eta - qx\). The number \(\delta\) is the number of solutions of the equation
\[py - qx = \xi - \eta \tag{7.}\]
\NFolio{F84}{345}when each of the two points \(x, y\) and \(\xi, \eta\) runs through the interior of the rectangle.

The condition depends only on \(\xi - \eta\). Thus if \(\xi', \eta'\) is a point of the rectangle for which \(\xi' - \eta' = \xi - \eta\), it too is a negative point (on the other hand, \(\xi = \frac{1}{2}(p-1)\), \(\eta = \frac{1}{2}(q-1)\), \(z = \frac{1}{2}(pq-1)\) is positive, and \(\xi' = \frac{1}{2}(p+1)\), \(\eta' = \frac{1}{2}(q+1)\), \(z' = -\frac{1}{2}(pq-1)\) is negative). So we need only look for the negative points on the boundary (excluding the corners). Let \(x\) again be restricted to the range \((x)\) and \(y\) to \((y)\), \Go{en-F84-s2}{§ 2}. Of the least absolute residues of the numbers \(-qx \pmod{p}\) [or \(-py \pmod{q}\)], let \(\lambda\) \([\mu]\) be positive, namely \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_\lambda\) \([\eta_1,\penalty300  \eta_2,\penalty300  \cdots \eta_\mu]\). On \(OP\) take the \(\lambda\) points with abscissas \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_\lambda\), and on \(OQ\) the \(\mu\) points with ordinates \(\eta_1,\penalty300  \eta_2,\penalty300  \cdots \eta_\mu\), and through each of these \(\lambda + \mu\) (negative) points draw a line parallel to the line \(y = x\), which bisects the angle \(POQ\). The points inside the rectangle that lie on these \(\lambda + \mu\) lines (symmetric about \(C\)) are the \(\delta\) negative points.

If \(p > q\), then \(\lambda \geq \mu\) and
\[\frac{1}{2}(q-1) \leq \lambda + \mu \leq \frac{1}{2}(p-1). \tag{8.}\]
Both bounds are attained, for example the lower when \(p - 2 = q = 4n+1\), and the upper when \(p - 2 = q = 4n-1\). For the \(\lambda + \mu\) positive numbers \(\xi_1,\penalty300  \cdots \xi_\lambda,\penalty300  \eta_1,\penalty300  \cdots \eta_\mu\) are all distinct, the numbers \(1,\penalty300  2,\penalty300  \cdots \frac{1}{2}(q-1)\) all occur among them, and of the numbers between \(\frac{1}{2}q\) and \(\frac{1}{2}p\), there are \(\nu = \frac{1}{2}(p-1) - \lambda - \mu\) missing. If these are \(\tau_1,\penalty300  \tau_2,\penalty300  \cdots \tau_\nu\), then\FA{q-F84-3-9}
\[\tau_1 + \tau_\nu = \tau_2 + \tau_{\nu-1} = \cdots = \frac{1}{2}(p+q), \tag{9.}\]
and the same relation holds among the values lying between \(\frac{1}{2}q\) and \(\frac{1}{2}p\) in the list \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_\lambda\). For if \(py - qx = \xi\), then \(qx < py \leq \frac{1}{2}(q-1)p < \frac{1}{2}(p-1)q\), so \(x \leq \frac{1}{2}(p-3)\). Hence\FA{q-F84-3-10}
\[\xi' = p\left(\frac{1}{2}(q+1) - y\right) - q\left(\frac{1}{2}(p-1) - x\right) = \frac{1}{2}(p+q) - \xi\tag{10.}\]
is also one of the numbers \(\xi_1, \cdots \xi_\lambda\). If \(\frac{1}{4}(p+q)\) is an integer, it is a \(\xi\) or a \(\tau\), that is, the equation \(py - qx = \frac{1}{4}(p+q)\) has a solution or not according as \(q \equiv -1\) or \(+1 \pmod{4}\); and the same holds for \(\frac{1}{4}(p-q)\). From these considerations we \NFolio{F84}{346}can conclude, following \textsc{Zeller}, that \(\lambda + \mu\) is odd only if \(p \equiv q \equiv -1 \pmod{4}\). But one always has to go through cumbersome arguments when, as in equation \Go{en-q-F84-3-10}{(10.)}, one uses a symmetry other than the one expressed by \Go{en-q-F84-2-7}{(7.)}, \Go{en-F84-s2}{§ 2}. It is easy enough, incidentally, to set up other symmetries of this kind if one assumes \(p > mq\).

If \(\xi_1 > \xi_2 > \cdots > \xi_\lambda\) and \(\eta_1 > \eta_2 > \cdots > \eta_\mu\), then with the help of \Go{en-q-F84-2-7}{(7.)}, \Go{en-F84-s2}{§ 2} we get the relations\FA{q-F84-3-11}
\[\xi_1 - \eta_1 = \cdots = \xi_\mu - \eta_\mu = \xi_{\mu+1} + \xi_\lambda = \xi_{\mu+2} + \xi_{\lambda-1} = \cdots = \frac{1}{2}(p-q), \tag{11.}\]
and thus \(\xi_\mu > \frac{1}{2}(p-q) > \xi_{\mu+1}\). Finally, \textsc{Dirichlet}'s method, discussed at the end of \Go{en-F84-s4}{§ 4} (cf. \textsc{Dedekind}, loc. cit., p. 33), leads to the equations\FA{q-F84-3-12}
\[4(\xi_1 + \xi_2 + \cdots + \xi_\lambda) = p(\lambda + \mu) - \varrho, \; 4(\eta_1 + \eta_2 + \cdots + \eta_\mu) = q(\lambda + \mu) - \varrho. \tag{12.}\]

Since there are \(\lambda - \mu\) distinct numbers \(\xi_\lambda, \cdots \xi_{\mu+1} < \frac{1}{2}(p-q)\), we have
\[\lambda - \mu < \frac{1}{2}(p-q), \qquad \frac{1}{2}(p-1) - \lambda > \frac{1}{2}(q-1) - \mu. \tag{13.}\]

In closing I will mention one more interpretation of formula \Go{en-q-F84-2-17}{(17.)}, \Go{en-F84-s2}{§ 2}, in conjunction with formulas \Go{en-q-F84-2-11}{(11.)} and \Go{en-q-F84-2-13}{(13.)}, \Go{en-F84-s2}{§ 2}. If we assign to each point \(u, v\) a number \(t\), the least absolute residue of \(-pv - qu \equiv -(p+q)z \pmod{pq}\), then of the numbers corresponding to the \(\varrho\) points \(x, y\), \(\alpha\) are positive and \(\delta\) negative; and of those corresponding to the \(\varrho\) points \(-x, y\), \(\beta\) are positive and \(\gamma\) negative.

\Head{\SecMark{F84-s4}{§ 4. Gauss's third proof}§ 4. \emph{\textsc{Gauss}'s third proof.}}
If \(x_0\) runs through the even values of \(x\) and \(x_1\) through the odd ones, then the range is \((x) = (x_0) + (x_1)\), and analogously \((y) = (y_0) + (y_1)\). If \(p = 4n \pm 1\), then \(x_1\) runs through the \(n\) values \(1,\penalty300  3,\penalty300  \cdots 2n-1\). Then in his \emph{third} proof, \Go{en-F84-s4}{§ 4}, VIII, \textsc{Gauss} gives the formula
\[\frac{1}{2}(\lambda + \lambda') = \frac{1}{2}(q-1)n - [py < qx_1].\]
Here, then, we have to distinguish whether \(p\) is of the form \(4n+1\) or \(4n-1\). But this blemish is easy to remedy. For \(\frac{1}{2}(q-1)n\) is the number of points in the rectangle \NFolio{F84}{347}whose abscissa is odd. Thus, by dividing the rectangle with \(OO'\), we get the relation
\[\frac{1}{2}(\lambda+\lambda') = [py > qx_1] = [py > q(2x-1)].\]
For if \(q(2x-1) < py < \frac{1}{2}pq\), then \(2x-1 < \frac{1}{2}p\), so it belongs to the range \((x_1)\).

If we add the equation \(\lambda+\lambda' = \mu+\mu'\), we get the following results (cf. \textsc{Schering}, Sitzungsber. 1885, pp. 116 and 117):\FA{q-F84-4-1}
\[\frac{1}{2}(\lambda'-\lambda) = [py_0 < qx] = [2py < qx]\tag{1.}\]
\emph{is the number of points in \(OO'P\) with even \(y\).}
\[\frac{1}{2}(\mu'-\mu) = [py > qx_0] = [py > 2qx]\tag{2.}\]
\emph{is the number of points in \(OO'Q\) with even \(x\).}
\[\begin{aligned} &\frac{1}{2}(\lambda+\lambda') = [py > qx_1] = [py > q(2x-1)] \\ = {}&\frac{1}{2}(\mu+\mu') = [py_1 < qx] = [p(2y-1) < qx]\end{aligned} \tag{3.}\]
\emph{is the number of points in \(OO'P\) with odd \(y\) and at the same time the number of points in \(OO'Q\) with odd \(x\).}

We can derive these results by the method of \Go{en-F84-s2}{§ 2} as follows. If \(v\) runs through the values \(1,\penalty300  2,\penalty300  \cdots q-1\), then its range is
\[(v) = (2y)+(2y-1) = (y)+(q-y),\]
and correspondingly \([pv < q2x]\) is equal to
\[[p2y < q2x]+[p(2y-1) < q2x] = [py < q2x]+[p(q-y) < q2x].\]
If we replace \(2x\) by \(p-(2x-1)\) in the last term, it becomes \([py > q(2x-1)]\). Applying formula \Go{en-q-F84-3-3}{(3.)} \Go{en-F84-s3}{§ 3} to two of these expressions gives
\[\varrho-[py > qx]+[p(2y-1) < q2x] = \varrho-[py > q2x]+[py > q(2x-1)],\]
or by \Go{en-q-F84-2-12}{(12.)} and \Go{en-q-F84-2-13}{(13.)}, \Go{en-F84-s2}{§ 2},
\[[py > q(2x-1)]-[py > q2x] = \lambda+\lambda'-\mu'.\]
If \(u\) runs through the values \(1,\penalty300  2,\penalty300  \cdots p-1\), then
\[[py > q(2x-1)]+[py > q2x] = [py > qu] = [py > qx] = \mu'.\]
\NFolio{F84}{348}For if \(qu < py < \frac{1}{2}pq\), then \(u < \frac{1}{2}p\), so it belongs to the range \((x)\). Hence
\[\frac{1}{2}(\lambda+\lambda') = [py > q(2x-1)].\]

The equations
\[(\lambda+\lambda') = [p(2y-1) < q2x], \quad \frac{1}{2}(\lambda+\lambda') = [p(2y-1) < qx]\tag{4.}\]
admit an interesting geometrical interpretation:

The right triangle \(LL'S\) with legs \(\frac{1}{2}p\) and \(\frac{1}{2}q\) is divided by its median \(LT\) (whose equation is \(p(2y-1) = qx\)) into two triangles containing equally many lattice points. If instead the ordinate \(P'R'\) of the point \(R'\) is bisected at \(V\), then by \Go{en-q-F84-4-1}{(1.)} the triangle \(OP'V\) contains only \(\frac{1}{2}(\lambda'-\lambda)\) lattice points, while the triangle \(OVR'\) contains \(\frac{1}{2}(\lambda'+\lambda)\), so that \(\lambda\) lattice points lie in the strip between the two parallel lines \(LT\) and \(OV\); that is, of the least absolute residues of the numbers
\[q, \qquad 2q, \qquad \cdots \frac{1}{2}(p-1)q \pmod{2p},\]
\(\lambda\) are negative.

The proof \textsc{Dirichlet} developed in his lectures leads to another interpretation of the number \(\frac{1}{2}(\lambda+\lambda')\):

\emph{Among the \(\lambda+\lambda'\) lattice points in the figure \(LL'P\), there are as many at which the number \(py-qx\) is even as there are at which it is odd.}

For if \(x, y\) runs through the points for which \(p(2y-1) < q2x\), then
\[\sum(-1)^{py-qx} = 0.\]
In fact, if \(g(x)\) is the number of values of \(y\) that correspond to a given value \(x\), then
\[pg(x)-qx = \pm x',\]
where \(x'\) runs through the values \(1,\penalty300  2,\penalty300  \cdots \frac{1}{2}(p-1)\) along with \(x\) (\textsc{Gauss}, proof of the lemma). Then the partial sum is
\[\sum(-1)^y = \frac{1}{2}((-1)^{g(x)}-1),\]
\NFolio{F84}{349}so, since (cf. \textsc{Kronecker}, Sitzungsber. 1884, p. 252)
\[g(x)+x \equiv x' \pmod{2},\]
we have
\[2\sum(-1)^{x+y} = \sum(-1)^x((-1)^{g(x)}-1) = \sum(-1)^{x'}-\sum(-1)^x = 0.\]
But, as I will say once more, none of these finer divisions is necessary for the proof of the law of reciprocity itself. For that we do not need to know that the number \(\varrho+\lambda+\mu\) is divisible by 4, only that it is even.

\UnitStart{F85}{1}{1914b. The Law of Quadratic Reciprocity. II}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1914, pp.~484–488}
\NFolio{F85}{484}\ChapTitle{On the Law of Quadratic Reciprocity. II}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
If a system of points lies symmetrically about a center \(C\), then their number is odd or even according as \(C\) belongs to the system or not. Now \(\lambda\) is the number of points between \(OO'\) and \(LL'\), and \(\mu\) the number of points between \(OO'\) and \(MM'\). Neither of these two sets of points is symmetric. But if they are united, the \(\lambda+\mu\) points between \(LL'\) and \(MM'\) form a symmetric set. Its midpoint \(C\) is at the same time the center of the \(\rho\) lattice points in the rectangle \(OPQR\). Hence \(\lambda+\mu\) is even or odd together with \(\rho\).

\textsc{Gauss} generally attaches great importance, in his third proof as well, to working out the \emph{equations} that lead to the \emph{congruences} to be derived. Proofs that work with congruences from the outset are usually hard to see through. After all, little is left of an equation once we turn it into a congruence \(\pmod{2}\). I have now noticed that by making scarcely perceptible changes to \textsc{Eisenstein}'s geometrical proof (\emph{\textsc{Crelle}'s Journal, vol. 28}) we can give it a form that meets this requirement. At bottom all these proofs rest on the same reasoning; they differ only in how clearly they bring out the decisive arguments. It seems to me that \textsc{Eisenstein}'s arrangement of the proof is preferable to \textsc{Gauss}'s, because it develops, independently of the definition of \(\lambda'\), the interpretation of the number \(\lambda\) that makes the congruence \(\lambda\equiv\lambda' \pmod{2}\) evident (Theorem I, \Go{en-F85-s5}{§ 5}).

After this proof I will discuss and compare the different arrangements of \textsc{Gauss}'s \emph{third} proof.

\Head{\SecMark{F85-s5}{§ 5. The least positive residues}§ 5.}
\Head{\emph{The least positive residues.}}
If \(p\) and \(q\) are positive odd relatively prime numbers, let \(x\) run through the values \(1,\penalty300  2,\penalty300  \cdots \frac{1}{2}(p-1)\), and let \(r_x\) be the least positive residue \(\pmod{p}\) \NFolio{F85}{485}in\FA{q-F85-5-1}
\[xq = p\left[\frac{xq}{p}\right]+r_x. \tag{1.}\]
Then \(\lambda\) tells us how many of the \(\frac{1}{2}(p-1)\) residues satisfy \(r_x>\frac{1}{2}p\). Similarly, let
\[2xq = p\left[\frac{2xq}{p}\right]+r'_x. \tag{2.}\]
If \(r_x<\frac{1}{2}p\), then \(\left[\frac{2xq}{p}\right]=2\left[\frac{xq}{p}\right]\) is even. But if \(r_x>\frac{1}{2}p\), then \(\left[\frac{2xq}{p}\right]=2\left[\frac{xq}{p}\right]+1\) is odd. Thus \(\lambda\) tells us how many of the \(\frac{1}{2}(p-1)\) quotients \(\left[\frac{2xq}{p}\right]\) are odd.

If \(x_0\) runs through the even values of \(x\) and \(x_1\) through the odd ones, then we have the range \((x)=(x_0)+(x_1)\), and the range \((2x)=(x_0)+(p-x_1)\). Thus the numbers \(\left[\frac{2xq}{p}\right]\) split into the numbers \(\left[\frac{x_0q}{p}\right]\) and
\[\left[\frac{(p-x_1)q}{p}\right]=q-1-\left[\frac{x_1q}{p}\right]\equiv\left[\frac{x_1q}{p}\right] \pmod{2},\]
because \(q\) is odd\Fn{Thus the numbers \(2x>\frac{1}{2}p\) are replaced by \(p-(2x'-1)\), where \(2x'-1=x_1<\frac{1}{2}p\). In view of \Go{en-q-F84-2-9}{(9.)}, \Go{en-F84-s2}{§ 2}, the nerve of the proof lies hidden just here.}. Consequently \(\lambda\) is also the number of odd numbers among \(\left[\frac{x_0q}{p}\right]\) and \(\left[\frac{x_1q}{p}\right]\) taken together, that is, among the numbers \(\left[\frac{xq}{p}\right]\).

I. \emph{If \(p\) and \(q\) are two positive odd relatively prime numbers, divide the numbers}
\[q, 2q, \cdots \frac{1}{2}(p-1)q\]
\emph{by \(p\),}
\[xq = p\left[\frac{xq}{p}\right]+r_x.\]
\emph{If \(\lambda\) of the least positive residues satisfy \(r_x>\frac{1}{2}p\), then exactly \(\lambda\) of the quotients \(\left[\frac{xq}{p}\right]\) are odd as well, just as many as among the quotients \(\left[\frac{2xq}{p}\right]\).}

\NFolio{F85}{486}This theorem makes the meaning of the congruence
\[\lambda\equiv\sum\left[\frac{xq}{p}\right]=\lambda' \pmod{2}\tag{3.}\]
completely clear. Here
\[\lambda'=[py<qx]\]
is the number of lattice points inside the triangle \(OP'R'\), where the point \(R'\) has coordinates \(OP'=\frac{1}{2}p\), \(P'R'=\frac{1}{2}q\). On the line \(OR'\), let the abscissa \(x=OG\) have ordinate \(y=\frac{xq}{p}=GH\), and let \(N\) be the midpoint of \(GH\). On \(GH\) lie \(\left[\frac{xq}{p}\right]=h\) lattice points. Their ordinates \(y=1,\penalty300  2,\penalty300  3,\penalty300  4,\penalty300  \cdots h\) are alternately odd and even. The number of odd ordinates is equal to the number of even ones if \(h\) is even, but greater by 1 if \(h\) is odd. Thus, if we consider all the lattice points inside the triangle \(OP'R'\), the number of points with odd ordinate exceeds the number with even ordinate by the number of odd \(h\), that is, by \(\lambda\).

II. \emph{In the triangle \(OP'R'\), the number of points with odd ordinate exceeds the number with even ordinate by \(\lambda\).}

Since the triangle contains \(\lambda'=[py<qx]\) points, it follows (\textsc{Gauss}) that
\[\begin{aligned}\lambda&=[py_1<qx]-[py_0<qx],\\ \lambda'&=[py_1<qx]+[py_0<qx].\end{aligned} \tag{4.}\]

What is remarkable about these results is that the lattice points inside the triangle \(OP'R'\) completely determine not only the number \(\lambda'\) but the number \(\lambda\) as well.

If \(V\) is the midpoint of \(P'R'\), let the line \(OV\) meet the ordinate \(GH\) at \(N\). If \(h\) is even, then \(\frac{1}{2}h\) points lie on each of \(GN\) and \(NH\). But if \(h\) is odd, then \(\frac{1}{2}(h-1)\) points lie on \(GN\) and \(\frac{1}{2}(h+1)\) on \(NH\), one more. Consequently the triangle \(OVR'\) contains \(\lambda\) more points than the triangle \(OP'V\), namely \(\frac{1}{2}(\lambda'+\lambda)\) points as against \(\frac{1}{2}(\lambda'-\lambda)\).

\Head{\SecMark{F85-s6}{§ 6. The least absolute residues}§ 6.}
\Head{\emph{The least absolute residues.}}
We passed from equation \Go{en-q-F85-5-1}{(1.)}, \Go{en-F85-s5}{§ 5} to equation \Go{en-q-F85-6-2}{(2.)} by replacing \(q\) by \(2q\) in the dividend. If instead we replace \(p\) by \(2p\) in the divisor, \NFolio{F85}{487}we get
\[xq = 2p\left[\frac{xq}{2p}\right] + s_x. \tag{1.}\]
If \(\left[\frac{xq}{p}\right]\) is even, then \(s_x = r_x < p\). But if \(\left[\frac{xq}{p}\right]\) is odd, then \(s_x = r_x + p > p\). It follows that:

I. \emph{Just as many of the least absolute residues of the numbers \(q,\penalty300  2q,\penalty300  \cdots \frac{1}{2}(p-1)q\) \(\pmod{p}\) are negative as of their least absolute residues \(\pmod{2p}\).}

Let us look at these least absolute residues. Let\FA{q-F85-6-2}
\[xq = p\left[\frac{xq}{p} + \frac{1}{2}\right] + \varepsilon_x\varrho_x, \tag{2.}\]
where \(0 < \varrho_x < \frac{1}{2}p\) and \(\varepsilon_x = \pm 1\), and similarly let
\[xq = 2p\left[\frac{xq}{2p} + \frac{1}{2}\right] + \eta_x\sigma_x. \tag{3.}\]
Then by the last theorem \(\sum \eta_x = \sum \varepsilon_x\). If \(\left[\frac{xq}{p} + \frac{1}{2}\right]\) is even, then
\[\left[\frac{xq}{p} + \frac{1}{2}\right] = 2\left[\frac{xq}{2p} + \frac{1}{2}\right], \qquad \eta_x = \varepsilon_x, \qquad \sigma_x = \varrho_x.\]
But if \(\left[\frac{xq}{p} + \frac{1}{2}\right] = 2m_x - \varepsilon_x\) is odd, then
\[xq = p(2m_x - \varepsilon_x) + \varepsilon_x\varrho_x = 2pm_x - \varepsilon_x(p - \varrho_x),\]
so
\[\left[\frac{xq}{p} + \frac{1}{2}\right] = 2\left[\frac{xq}{2p} + \frac{1}{2}\right] - \varepsilon_x, \qquad \eta_x = -\varepsilon_x, \qquad \sigma_x = p - \varrho_x.\]
Thus the equation \(\sum (\varepsilon_x - \eta_x) = 0\) reduces to
\[\sideset{}{'}\sum \varepsilon_x = \sideset{}{'}\sum \eta_x = 0, \tag{4.}\]
where \(x\) runs only through the values for which \(\left[\frac{xq}{p} + \frac{1}{2}\right]\) is odd. Adding the \(\frac{1}{2}(p-1)\) equations
\[\left[\frac{xq}{p} + \frac{1}{2}\right] = 2\left[\frac{xq}{2p} + \frac{1}{2}\right] - \frac{1}{2}(\varepsilon_x - \eta_x)\tag{5.}\]
gives (\textsc{Schering})\FA{q-F85-6-6}
\[\lambda + \lambda' = \sum \left[\frac{xq}{p} + \frac{1}{2}\right] = 2\sum \left[\frac{xq}{2p} + \frac{1}{2}\right],\tag{6.}\]
or
\[\lambda + \lambda' = [p(2y-1) < q\,2x] = 2[p(2y-1) < qx]; \tag{7.}\]
\NFolio{F85}{488}that is, the two triangles into which the median \(LT\) divides the right triangle \(LL'S\) contain equally many lattice points. With the help of the identity
\[[2z] = [z] + \left[z + \frac{1}{2}\right],\]
relation \Go{en-q-F85-6-6}{(6.)} becomes
\[\sum \left(\left[\frac{2xq}{p}\right] - 2\left[\frac{xq}{p}\right]\right) = \sum \left(\left[\frac{xq}{p}\right] - 2\left[\frac{xq}{2p}\right]\right),\tag{8.}\]
which says the same thing as Theorem I.

The \(\lambda\) numbers \(\varrho_x\) for which \(\varepsilon_x = -1\) were denoted in \Go{en-F84-s3}{§ 3} by \(\xi_1,\penalty300  \xi_2,\penalty300  \cdots \xi_\lambda\). By adding equations \Go{en-q-F85-5-1}{(1.)}, \Go{en-F85-s5}{§ 5}, \textsc{Dedekind} got the first of the two formulas \Go{en-q-F84-3-12}{(12.)}, \Go{en-F84-s3}{§ 3}. But both are already contained in relations \Go{en-q-F85-6-9}{(9.)} and (11.) worked out there. For the \(\frac{1}{2}(p-1)\) numbers \(\xi_1, \cdots \xi_\lambda\), \(\eta_1 \cdots \eta_\mu\), \(\tau_1, \cdots \tau_\nu\) agree with the numbers \(1,\penalty300  2,\penalty300  \cdots \frac{1}{2}(p-1)\). Since, in addition, by \Go{en-q-F84-3-9}{(9.)}, \Go{en-F84-s3}{§ 3},
\[4(\tau_1 + \cdots + \tau_\nu) = (p+q)\nu,\]
we have
\[4(\xi_1 + \cdots + \xi_\lambda + \eta_1 + \cdots + \eta_\mu) = \frac{1}{2}(p^2-1) - (p+q)\nu = (p+q)(\lambda+\mu) - 2\varrho.\]

On the other hand, adding equations \Go{en-q-F84-3-11}{(11.)}, \Go{en-F84-s3}{§ 3} gives
\[4(\xi_1 + \cdots + \xi_\lambda - \eta_1 - \cdots - \eta_\mu) = (p-q)(\lambda+\mu),\]
and hence\FA{q-F85-6-9}
\[4(\xi_1 + \cdots + \xi_\lambda) = p(\lambda+\mu) - \varrho, \quad 4(\eta_1 + \cdots + \eta_\mu) = q(\lambda+\mu) - \varrho. \tag{9.}\]
It follows that \(\lambda + \mu + \varrho\) is divisible by 4.

This fully clarifies the connection between the different arrangements of \textsc{Gauss}'s third proof.

\UnitStart{F86}{1}{1914c. Fermat's Theorem. III}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1914, pp.~653–681}
\NFolio{F86}{653}\ChapTitle{On Fermat's Theorem. III}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
By \(p\) I mean a prime number such that \textsc{Fermat}'s equation with this number as exponent,
\[a^p+b^p+c^p=0,\]
can be satisfied by three rational numbers \(a\), \(b\), \(c\), none of which is divisible by \(p\). Then the 6 numbers
\[t\equiv-\frac{b}{c},\quad-\frac{c}{b},\quad-\frac{c}{a},\quad-\frac{a}{c},\quad-\frac{a}{b},\quad-\frac{b}{a}\pmod{p}\tag{1.}\]
satisfy \textsc{Kummer}'s congruences
\[b_nf_{p-n}(t)\equiv0\qquad(n=1,2,\ldots p-3).\tag{2.}\]
Here
\[b_0=1,\quad b_1=-\frac{1}{2},\quad b_2=\frac{1}{6},\quad b_3=0,\quad b_4=-\frac{1}{30},\quad b_5=0,\cdots\]
are the \textsc{Bernoulli} numbers, and
\[f_n(x)=\sum\limits_{r}{}_{0}^{p-1}r^{n-1}x^r.\tag{3.}\]
From these conditions Mr. \textsc{Wieferich} deduced the congruence\FA{q-F86-0-4}
\[m^{p-1}\equiv1\pmod{p^2}\tag{4.}\]
for \(m=2\). In my paper \emph{\Go{en-F67}{Über den \textsc{Fermat}schen Satz}} (Sitzungsber. 1909) I gave a short derivation of it. Of all numbers below 2000, as Mr. \textsc{Meissner} (Sitzungsber. 1913) found, \(p=1093\) is the only one for which this congruence is satisfied.

According to Mr. \textsc{Mirimanoff}, congruence \Go{en-q-F86-0-4}{(4.)} must hold for \(m=3\) as well. Since \(p=1093\) then fails to satisfy it, we can assume \(p>2000\) in what follows. This makes the investigation easier, as the arguments we use are sometimes not valid for small values of \(p\).

\NFolio{F86}{654}Mr. \textsc{Mirimanoff}'s results follow from the identical congruence
\[(x^p-1)Q(x)-(x^m-1)P(x)\equiv mf(x).\pmod{p}.\]
Here \(P\), \(Q\) and \(f\) are polynomials in \(x\) whose coefficients are integral \(\pmod{p}\); \(m\) is not divisible by \(p\); \(P(t)\equiv0\) is a linear combination of \textsc{Kummer}'s congruences; \(\frac{1}{x}Q(x)\) is a symmetric function of degree \((m-2)\), and \(f=f_{p-1}\). In my paper \emph{\Go{en-F69}{Über den \textsc{Fermat}schen Satz. II}.} (Sitzungsber. 1910) I gave a derivation that assumes nothing from the theory of the \textsc{Bernoulli} numbers except the recursion formula \((h+1)^n=h^n\).

In the paper \emph{\Go{en-F71}{Über die \textsc{Bernoulli}schen Zahlen und die \textsc{Euler}schen Polynome}} (Sitzungsber. 1910), I worked out properties of the numbers \(h^n=b_n\) and the polynomials \(R_n(x)\) that allow a direct derivation of the results above. These results can then be derived along the lines used in the first paper.

With an unobtrusive generalization that has far-reaching consequences, Mr. \textsc{Vandiver} (\emph{\textsc{Crelle}'s Journal, vol. 144}) applies this method to derive congruence \Go{en-q-F86-0-4}{(4.)} for \(m=5\) as well. But for all the simplicity of his basic idea, the calculations by which he carried it out are complicated. Even as intrepid a calculator as Mr. \textsc{Dickson} was unwilling to vouch for their correctness.

Now I had long since managed to simplify the method of my first paper still further. Along the same lines I could readily derive the new results, for larger \(k\) as well, not just for \(k=2\) as Mr. \textsc{Vandiver} did.

I managed to show that congruence \Go{en-q-F86-0-4}{(4.)} holds for \(m=11\) and \(17\) as well, and, if \(p=6n-1\), also for \(m=7\), \(13\) and \(19\).

Condition \Go{en-q-F86-0-4}{(4.)} is only the most convenient of \(\frac{1}{2}(m-1)\) conditions, which in the simplest cases can be summed up by saying that \(f(x)\) is divisible \(\pmod{p}\) by \(x^m-1\), or that the function
\[Q_m(x)\equiv\sum\limits_{l}{}_{1}^{m-1}S_{p-2}\left(\frac{l}{m}\right)x^l\pmod{p}\tag{5.}\]
vanishes identically, where
\[S_n(x)=\frac{(x+h)^{n+1}-h^{n+1}}{n+1}\]
is the \textsc{Bernoulli} function. At \(x=1\) and at the \(m\)th roots of unity \(\varrho\) other than \(1\), that function has the values
\[Q_m(1)\equiv-\frac{m^p-m}{p},\qquad Q_m(\varrho)\equiv\frac{-mf(\varrho)}{1-\varrho^p}.\]
\NFolio{F86}{655}There are \(\frac{1}{2}\varphi(m)\) conditions of this kind for small composite \(m\) as well. I have worked them out for all the values \(m=2,\penalty300 3,\penalty300 \cdots22,\penalty300 24,\penalty300 26\).

The larger \(m\) becomes, the more tools we need to derive these conditions. I have not set them all out together in advance, but developed them as they were needed.

\Head{\SecMark{F86-s1}{§ 1. Lemmas}§ 1. Lemmas.}
From my paper on the \textsc{Bernoulli} numbers I need the following results: from \Go{en-F86-s8}{§ 8}, p. 827, the formula
\[(mh+l)^n-h^n=-n\sideset{}{'}\sum\frac{\varrho^{l+1}R_{n-1}(\varrho)}{(\varrho-1)^n}\qquad(l=0,1,\cdots m-1).\]
Expand the expression on the left in powers of the symbol \(h\), then replace \(h^\lambda\) by \(b_\lambda\). In the sum on the right, \(\varrho\) runs through the roots other than \(1\) of the equation\FA{q-F86-1-1}
\[\varrho^m=1.\tag{1.}\]
If the sum is to extend over all \(m\) roots of this equation, I write
\[\sum\limits_{\varrho}\varphi(\varrho)=\varphi(1)+\sideset{}{'}\sum\varphi(\varrho).\]
For \(l=0\) we have
\[\frac{m^n-1}{n}b_n=-\sideset{}{'}\sum\frac{\varrho R_{n-1}(\varrho)}{(\varrho-1)^n}.\]
From § 16 I need formula \Go{en-q-F86-1-1}{(1.)},
\[x(1-x)^{p-n}R_{n-1}(x)\equiv f_n(x)\pmod{p}.\]
We now have\FA{q-F86-1-2}
\[(mh+l)^n-h^n\equiv(-1)^{n+1}n\sideset{}{'}\sum\frac{\varrho^lf_n(\varrho)}{1-\varrho^p},\tag{2.}\]
and for \(l=0\), provided \(m\) is not divisible by \(p\),\FA{q-F86-1-3}
\[\frac{m^n-1}{n}b_n\equiv-\sideset{}{'}\sum\frac{f_n(\varrho)}{1-\varrho^p}\qquad(n=1,2,\cdots p-1),\tag{3.}\]
even for \(n=1\), in which case
\[f_1(x)=\sum\limits_{r}{}_{0}^{p-1}x^r=\frac{x^p-1}{x-1},\tag{4.}\]
\NFolio{F86}{656}because
\[\sideset{}{'}\sum\frac{f_1(\varrho)}{1-\varrho^p}=\sideset{}{'}\sum\frac{1}{1-\varrho}=\frac{1}{2}(m-1)=-(m-1)b_1.\]
For example, for \(m=2\), \(\varrho=-1\), we have\FA{q-F86-1-5}
\[\frac{2^{n+1}-2}{n}b_n\equiv-f_n(-1).\tag{5.}\]
Finally, by \Go{en-q-F86-3-5}{(5.)}, \Go{en-F86-s3}{§ 3},
\[b_{p-1}\equiv1+\frac{(p-1)!}{p}\pmod{p},\]
so\FA{q-F86-1-6}
\[(m^{p-1}-1)b_{p-1}\equiv-\frac{m^{p-1}-1}{p}\pmod{p},\tag{6.}\]
and consequently\FA{q-F86-1-7}
\[\frac{m^{p-1}-1}{p}\equiv-\sideset{}{'}\sum\frac{f(\varrho)}{1-\varrho^p}.\tag{7.}\]

\Head{\SecMark{F86-s2}{§ 2. The fundamental formula}§ 2. The fundamental formula.}
If \(x\) and \(y\) are indeterminates and \(k\) is a positive integer not divisible by \(p\), I set\FA{q-F86-2-1}
\[F(x,y)=\sum\limits_{n}{}_{1}^{p-2}\binom{p-2}{n-1}k^{p-n-1}f_{p-n}(x)f_n(y).\tag{1.}\]
Unless otherwise specified, the variables \(r\) and \(s\) run through the values from \(0\) to \(p-1\). Then
\[\begin{aligned}F(x,y)+f_1(x)f(y)&=\sum\limits_{n}{}_{1}^{p-1}\binom{p-2}{n-1}k^{p-n-1}f_{p-n}(x)f_n(y)\\&=\sum\limits_{n}\sum\limits_{r,s}\binom{p-2}{n-1}k^{p-n-1}r^{p-n-1}x^rs^{n-1}y^s,\end{aligned}\]
so
\[F(x,y)+f_1(x)f(y)=\sum\limits_{r,s}(kr+s)^{p-2}x^ry^s.\tag{2.}\]
Now, replacing \(r\) by \(r+1\) gives
\[\begin{aligned}\sum\limits_{r}{}_{0}^{p-1}(kr+s)^{p-2}x^r&=\sum\limits_{r}{}_{-1}^{p-2}(kr+k+s)^{p-2}x^{r+1}\\&\equiv\sum\limits_{r}{}_{0}^{p-1}(kr+k+s)^{p-2}x^{r+1}-(x^p-1)s^{p-2},\end{aligned}\]
\NFolio{F86}{657}and replacing \(s\) by \(s-k\) gives
\[\begin{aligned} &\sideset{}{_0^{p-1}}\sum\limits_{s} (kr+k+s)^{p-2} y^{s+k} = \sideset{}{_k^{k+p-1}}\sum\limits_{s} (kr+s)^{p-2} y^s \\ &\equiv \sideset{}{_0^{p-1}}\sum\limits_{s} (kr+s)^{p-2} y^s + (y^p-1) \sideset{}{_0^{k-1}}\sum\limits_{l} (kr+l)^{p-2} y^l; \end{aligned}\]
that is, the coefficients of the corresponding powers of the indeterminates are congruent \(\pmod{p}\).

Hence
\[\begin{aligned} &y^k \sum\limits_{r,s} (kr+s)^{p-2} x^r y^s \equiv \sum\limits_{r,s} (kr+k+s)^{p-2} x^{r+1} y^{s+k} - (x^p-1) \sum\limits_{s} s^{p-2} y^{s+k} \\ &\equiv x \sum\limits_{r,s} (kr+s)^{p-2} x^r y^s + x(y^p-1) \sum\limits_{r,l} (kr+l)^{p-2} x^r y^l - (x^p-1) y^k f(y). \end{aligned}\]
Thus if for \(l = 0,\penalty300  1,\penalty300  \cdots k-1\) we set\FA{q-F86-2-3}
\[h_l^{(k)}(x) = h_l(x) = \sum\limits_{r} (kr+l)^{p-2} x^r, \quad h_0(x) = k^{p-2} f(x), \tag{3.}\]
then
\[(y^k-x)\bigl(F(x,y)+f_1(x)f(y)\bigr) + (x-1) y^k f_1(x) f(y) \equiv x(y^p-1) \sum\limits_{l} h_l(x) y^l,\]
or\FA{q-F86-2-4}
\[(y^k-x) F(x,y) + (y^k-1) x f_1(x) f(y) = x(y^p-1) \sideset{}{_0^{k-1}}\sum\limits_{l} h_l(x) y^l. \tag{4.}\]

In this identical congruence I substitute for the indeterminate \(y\) an \(m\)th root of unity \(\varrho\) other than 1. If \(m\) is not divisible by \(p\), then \(1-\varrho^p\) is relatively prime to \(p\). Hence\FA{q-F86-2-5}
\[(x-\varrho^k) \frac{F(x,\varrho)}{1-\varrho^p} + \frac{1-\varrho^k}{1-\varrho^p} f(\varrho) x f_1(x) \equiv x \sideset{}{_0^{k-1}}\sum\limits_{l} h_l(x) \varrho^l. \tag{5.}\]
If we set\FA{q-F86-2-6}
\[F_{m,k}(x) = - \sideset{}{'}\sum \frac{F(x,\varrho)}{1-\varrho^p}, \tag{6.}\]
then by \Go{en-q-F86-1-3}{(3.)}, \Go{en-F86-s1}{§ 1},
\[F_{m,k}(x) \equiv \sideset{}{_1^{p-2}}\sum\limits_{n} \binom{p-2}{n-1} k^{p-n-1} \frac{1}{n} (m^n-1) b_n f_{p-n}(x),\]
so\FA{q-F86-2-7}
\[F_{m,k}(x) \equiv - \sideset{}{_1^{p-2}}\sum\limits_{n} k^{p-n-1} (m^n-1) (-1)^n b_n f_{p-n}(x). \tag{7.}\]
Further, let
\[G_m^{(k)}(x) = G(x) = x \frac{x^m-1}{x-1} \sideset{}{'}\sum \frac{f(\varrho)}{1-\varrho^p} \frac{1-\varrho^k}{x-\varrho^k}, \tag{8.}\]
so that \(\frac{1}{x} G(x)\) is a polynomial of degree \((m-2)\), and for \(k = 1\),
\[G_m^{(1)}(x) = Q_m(x) = Q(x) = x \frac{x^m-1}{x-1} \sideset{}{'}\sum \frac{f(\varrho)}{1-\varrho^p} \frac{1-\varrho}{x-\varrho}. \tag{9.}\]
\NFolio{F86}{658}Then\FA{q-F86-2-10}
\[Q_m(\varrho) = -m \frac{f(\varrho)}{1-\varrho^p}, \tag{10.}\]
and since
\[Q(1) + \sideset{}{'}\sum Q(\varrho) = \sum\limits_{\varrho} Q(\varrho) = 0,\]
we have by \Go{en-q-F86-1-7}{(7.)}, \Go{en-F86-s1}{§ 1},\FA{q-F86-2-11}
\[Q(1) = m \sideset{}{'}\sum \frac{f(\varrho)}{1-\varrho^p} \equiv - \frac{m^p-m}{p}. \tag{11.}\]
Further,
\[m G(x) = -x \frac{x^m-1}{x-1} \sum\limits_{\varrho} Q(\varrho) \left( \frac{1-\varrho^k}{x-\varrho^k} - 1 \right),\]
and consequently\FA{q-F86-2-12}
\[m G_m^{(k)}(x) = x(x^m-1) \sum\limits_{\varrho} \frac{Q_m(\varrho)}{x-\varrho^k}. \tag{12.}\]
Finally, if we set
\[H_{m,k}(x) = x(x^m-1) \sideset{}{_0^{k-1}}\sum\limits_{l} \sideset{}{'}\sum \frac{h_l(x) \varrho^l}{x-\varrho^k},\]
then formula \Go{en-q-F86-2-5}{(5.)} gives the congruence
\[(x^p-1) G_m^{(k)} - (x^m-1) F_{m,k} \equiv H_{m,k}.\]

If we set \(m = k\) in \Go{en-q-F86-2-5}{(5.)}, then \(\varrho^k = 1\) and we get
\[(x-1) \frac{F(x,\varrho)}{1-\varrho^p} = x \sideset{}{_0^{k-1}}\sum\limits_{l} h_l(x) \varrho^l,\]
and on summing over \(\varrho\) we get, by \Go{en-q-F86-2-6}{(6.)},\FA{q-F86-2-13}
\[F_{k,k}(x) \equiv - \frac{x f(x)}{x-1} + \frac{x}{x-1} \sideset{}{_0^{k-1}}\sum\limits_{l} h_l^{(k)}(x). \tag{13.}\]
If we now set\FA{q-F86-2-14}
\[H_m^{(k)}(x) = x(x^m-1) \sideset{}{_0^{k-1}}\sum\limits_{l} \sum\limits_{\varrho} \frac{h_l^{(k)}(x) \varrho^l}{x-\varrho^k}, \tag{14.}\]
then
\[H_m^{(k)} = H_{m,k} + \frac{x(x^m-1)}{x-1} \sum h_l \equiv H_{m,k} + (x^m-1) \left( \frac{xf}{x-1} + F_{k,k} \right).\]
Hence\FA{q-F86-2-15}
\[(x^p-1) G_m^{(k)}(x) - (x^m-1) F_{m:k}(x) \equiv H_m^{(k)}(x), \tag{15.}\]
provided we set
\[F_{m:k} = F_{m,k} - F_{k,k} - \frac{xf}{x-1}.\]
\NFolio{F86}{659}By \Go{en-q-F86-2-7}{(7.)}, then,\FA{q-F86-2-16}
\[-F_{m:k}(x) = \frac{x f(x)}{x-1} + \sideset{}{_1^{p-2}}\sum\limits_{n} \left( \left( \frac{m}{k} \right)^n - 1 \right) (-1)^n b_n f_{p-n}(x), \tag{16.}\]
so, as the choice of notation already suggests, it depends only on the ratio \(m:k\).

The fundamental formula \Go{en-q-F86-2-15}{(15.)} is the foundation of what follows. Its importance rests on three properties: 1. \(F(x)\) is a linear combination of the left-hand sides of \textsc{Kummer}'s congruences, \(f(x)\) and
\[b_n f_{p-n}(x). \qquad (n = 2, 4, \cdots p-3).\tag{17.}\]
2. \(\frac{1}{x} G(x)\) is a (symmetric) polynomial of degree \(m-2\). 3. The \(k\) functions \(h_l(x)\) that make up \(H\) are independent of \(m\). In all these functions the coefficients are \emph{integral} \(\pmod{p}\).

That the function \(\frac{f(x)}{x-1}\) used above is a polynomial follows from \(f(1) \equiv 0\). The quotient is also easy to express as a polynomial, because
\[f(x) \equiv \sideset{}{_1^{p-1}}\sum\limits_{n} \frac{x^n}{n} \equiv \frac{1-x^p-(1-x)^p}{p} \equiv \sum \frac{(1-x)^n}{n}.\tag{18.}\]
Another expression is given by the formula (\textsc{Fermat} II, \Go{en-q-F86-3-12}{(12.)}, \Go{en-F86-s3}{§ 3})\FA{q-F86-2-19}
\[\frac{x f(x)}{x-1} \equiv \sideset{}{_0^{p-2}}\sum\limits_{n} (-1)^n b_n f_{p-n}(x), \tag{19.}\]
where, in accordance with the general definition,
\[f_p(x) = (x-1)^{p-1} - 1 \equiv f_1(x) - 1.\]
For if we denote the sum by \(T\), then
\[T = \sideset{}{_0^{p-2}}\sum\limits_{n} \sideset{}{_0^{p-1}}\sum\limits_{r} \binom{p-1}{n} h^n r^{p-n-1} x^r = \sideset{}{_0^{p-1}}\sum\limits_{r} \bigl((h+r)^{p-1} - h^{p-1}\bigr) x^r.\]
The term corresponding to \(r = 0\) vanishes. For \(r = p\) we have
\[(h+p)^{p-1} - h^{p-1} \equiv 0,\]
because in the expansion \(h^{p-1}\) cancels and the remaining terms contain \(p\) in the numerator but not in the denominator. Hence
\[T \equiv \sideset{}{_1^{p}}\sum\limits_{r} \bigl((h+r)^{p-1} - h^{p-1}\bigr) x^r = \sideset{}{_0^{p-1}}\sum\limits_{r} \bigl((h+r+1)^{p-1} - h^{p-1}\bigr) x^{r+1}.\]
But now
\[\varphi(h+1) = \varphi(h) + \varphi'(0), \; (h+1+r)^{p-1} \equiv (h+r)^{p-1} - r^{p-2},\]
and consequently \(T \equiv xT - xf\).

\NFolio{F86}{660}With the help of \Go{en-q-F86-2-19}{(19.)}, we get from \Go{en-q-F86-2-7}{(7.)} and \Go{en-q-F86-2-13}{(13.)}
\[\frac{x f(x)}{x-1} + F_{k,k}(x) \equiv \frac{x}{x-1} \sideset{}{_0^{k-1}}\sum\limits_{l} h_l^{(k)}(x) \equiv \sideset{}{_0^{p-2}}\sum\limits_{n} (-k)^{-n} b_n f_{p-n}(x),\tag{20.}\]
and from \Go{en-q-F86-2-16}{(16.)}\FA{q-F86-2-21}
\[F_{m:k}(x) \equiv - \sideset{}{_0^{p-2}}\sum\limits_{n} \left( - \frac{m}{k} \right)^n b_n f_{p-n}(x). \tag{21.}\]

\emph{Note}: The formula
\[\sideset{}{_0^{m-1}}\sum\limits_{n} \binom{m}{n} b_n f_{m-n+1}(x) \equiv \frac{x m f_m(x)}{1-x},\tag{22.}\]
or
\[\sideset{}{_0^{m-1}}\sum\limits_{n} \binom{m}{n} (-h)^n f_{m-n+1}(x) \equiv \frac{m f_m(x)}{1-x},\]
follows in the same way. Mr. \textsc{Mirimanoff} (\emph{\textsc{Crelle}'s Journal, vol. 128, p. 66}) multiplies this by \(1-x^p = (1-x) f_1(x)\) and applies the operation \(D_{l(x)}^{p-m-1}\) to derive the relations
\[(1-x^p) \sideset{}{_0^{m-1}}\sum\limits_{n} \binom{m}{n} (-1)^n b_n f_{p-n}(x) \equiv m \sideset{}{_1^{p-m}}\sum\limits_{n} \binom{p-m-1}{n-1} f_n(x) f_{p-n}(x),\]
with which he transforms \textsc{Kummer}'s congruences into
\[f_n(t) f_{p-n}(t) \equiv 0 \qquad (n = 1, 2, \cdots p-1).\tag{23.}\]
Hence by \Go{en-q-F86-2-1}{(1.)} and \Go{en-q-F86-2-4}{(4.)} (cf. \Go{en-F86-s7}{§ 7}),\FA{q-F86-2-24}
\[\sideset{}{_0^{k-1}}\sum\limits_{l} t^l h_l^{(k)}(t) \equiv 0.\tag{24.}\]

\Head{\SecMark{F86-s3}{§ 3. k = 1, m = 2, 3}§ 3. \(k = 1,\penalty300  \quad m = 2,\penalty300  3\).}
For the numbers \Go{en-q-F86-3-1}{(1.)} of the introduction we have \(F(t) \equiv 0\). By hypothesis none of these 6 numbers\FA{q-F86-3-1}
\[t, \quad \frac{1}{t}, \quad 1-t, \quad \frac{1}{1-t}, \quad \frac{t-1}{t}, \quad \frac{t}{t-1}\tag{1.}\]
is \(\equiv 0\), and since \(a+b+c \equiv 0\), none is \(\equiv 1\) either. If they are all distinct, none is \(\equiv -1\) either. If they are not distinct, then they are either congruent in pairs,\FA{q-F86-3-2}
\[t \equiv 2, \quad \frac{1}{2}, \quad -1, \tag{2.}\]
\NFolio{F86}{661}or, if \(p = 6n+1\), congruent in threes to the two roots of the congruence\FA{q-F86-3-3}
\[z^2 - z + 1 \equiv 0, \tag{3.}\]
which I will always denote below by \(z\) and \(z^{-1} \equiv 1 - z\).

Now take \(k = 1\) first. Then
\[H(x) = x(x^m - 1) f(x) \sum\limits_{\varrho} \frac{1}{x - \varrho} = m x^m f(x).\]

Thus if we set
\[F_m(x) + m f(x) = P_m(x),\]
we get the formula mentioned in the introduction,\FA{q-F86-3-4}
\[(x^p - 1) Q_m(x) - (x^m - 1) P_m(x) \equiv m f(x), \tag{4.}\]
from which we get\FA{q-F86-3-5}
\[G^{(1)}_m(t) \equiv 0.\tag{5.}\]
The function \(\frac{1}{x} Q(x)\) therefore vanishes for at least two distinct values \(t\). Since it is only of degree \((m-2)\), it must vanish identically for \(m = 2\) and \(3\). (\textsc{Mirimanoff}.) Hence \(Q(1) \equiv 0\), or by \Go{en-q-F86-2-11}{(11.)}, \Go{en-F86-s2}{§ 2},\FA{q-F86-3-6}
\[2^{p-1} \equiv 1, \quad 3^{p-1} \equiv 1 \pmod{p^2}. \tag{6.}\]

By \Go{en-q-F86-3-4}{(4.)}, then, \(2f(x) \equiv -(x^2 - 1) P_2(x)\), so\FA{q-F86-3-7}
\[f(-1) = f_{p-1}(-1) \equiv 0. \tag{7.}\]

Moreover, since\FA{q-F86-3-8}
\[f_n(x) \equiv (-1)^{n-1} x^p f_n\left(\frac{1}{x}\right), \quad f(x) \equiv -x^p f\left(\frac{1}{x}\right),\tag{8.}\]
for even \(n\) we also have \(f_{p-n}(-1) \equiv 0\) (cf. \Go{en-q-F86-1-5}{(5.)}, \Go{en-F86-s1}{§ 1}). Thus \(t \equiv -1\) also satisfies \textsc{Kummer}'s congruences and all those derived from them, and, except in case \Go{en-q-F86-3-2}{(2.)}, is distinct from the other known roots.

\emph{Note:} Case \Go{en-q-F86-3-2}{(2.)} can occur only if\FA{q-F86-3-9}
\[2^{p-1} \equiv 1 \pmod{p^4}.\tag{9.}\]
As Mr. \textsc{Vandiver}, \emph{American Transactions}, vol. 15, p. 202, found, this follows directly from the congruences\FA{q-F86-3-10}
\[a^p \equiv a, \quad b^p \equiv b, \quad c^p \equiv c, \quad a + b + c \equiv 0 \pmod{p^3}. \tag{10.}\]

\NFolio{F86}{662}The same condition follows from the hypothesis \(t^2 + 1 \equiv 0\) (cf. \Go{en-q-F86-7-7}{(7.)}, \Go{en-F86-s7}{§ 7}). Nothing of this kind can be inferred from assumption \Go{en-q-F86-3-3}{(3.)}. But if \(t^2 + t + 1 \equiv 0\), then we must have
\[3^{p-1} \equiv 1 \pmod{p^4}.\tag{11.}\]
For if
\[a^2 + b^2 \equiv ab, \quad a^3 \equiv -b^3 \pmod{p},\]
then by \Go{en-q-F86-3-10}{(10.)}
\[\begin{gathered} a^{3p} \equiv -b^{3p} \pmod{p^2}, \quad a^3 \equiv -b^3 \pmod{p^2}, \quad a^{3p} \equiv -b^{3p} \pmod{p^3}, \\ a^3 + b^3 \equiv 0 \pmod{p^3}, \quad a^{3p} + b^{3p} \equiv 0 \pmod{p^4}, \end{gathered}\]
and dividing by \(a + b\) or \(a^p + b^p\), as the case may be, gives
\[a^2 + b^2 \equiv ab \pmod{p^3}, \quad a^{2p} + b^{2p} \equiv a^p b^p \pmod{p^4}.\]
Thus from
\[a + b \equiv -c \pmod{p^3}, \quad a^p + b^p = -c^p\]
we get
\[c^2 \equiv 3ab \pmod{p^3}, \quad c^{2p} \equiv 3a^p b^p \pmod{p^4},\]
and from the first of these two congruences we get
\[c^{2p} \equiv 3^p a^p b^p \pmod{p^4}.\]

Mr. \textsc{Vandiver} derives congruences \Go{en-q-F86-3-10}{(10.)} from Mr. \textsc{Furtwängler}'s theorem: For every divisor \(r\) of \(abc\),\FA{q-F86-3-12}
\[r^{p-1} \equiv 1 \pmod{p^2}. \tag{12.}\]
But we can also derive them by entirely elementary means, following \textsc{Sophie Germain}. By the formulas
\[a = -uu_1, \quad b = -vv_1, \quad c = -ww_1, \tag{13.}\]
\[\FA{q-F86-3-14}\mathopen{}b + c = u^p, \quad c + a = v^p, \quad a + b = w^p, \tag{14.}\]
\[\FA{q-F86-3-15}\mathopen{}\frac{b^p + c^p}{b + c} = u_1^p, \quad \frac{c^p + a^p}{c + a} = v_1^p, \quad \frac{a^p + b^p}{a + b} = w_1^p,\tag{15.}\]
for a prime factor \(r\) of \(w_1\) we have
\[a^p + b^p \equiv 0, \quad \text{but not} \quad a + b \equiv 0 \pmod{r},\]
since \(w\) and \(w_1\) are relatively prime. But since
\[a \equiv v^p, \quad b \equiv u^p \pmod{r},\]
we have
\[\left(-\frac{u}{v}\right)^{p^2} \equiv 1, \quad \text{but not} \quad \left(-\frac{u}{v}\right)^p \equiv 1 \pmod{r}.\]
Thus \(-\frac{u}{v} \pmod{r}\) belongs to the exponent \(p^2\), and consequently
\[r \equiv 1 \pmod{p^2}\tag{16.}\]
\NFolio{F86}{663}for every prime factor \(r\) of \(w_1\) or \(u_1\) or \(v_1\). Hence, since \(u_1,\penalty300  v_1,\penalty300  w_1\) are positive, we also have
\[u_1 \equiv v_1 \equiv w_1 \equiv 1 \pmod{p^2}, \tag{17.}\]
so
\[w_1^p \equiv 1 \pmod{p^3}, \quad a^p + b^p \equiv a + b \pmod{p^3}.\]
Combining this congruence with the analogous ones for \(a, c\) and \(b, c\) gives formulas \Go{en-q-F86-3-10}{(10.)}.

For prime factors \(r\) of \(uvw\), it does not seem possible to prove congruence \Go{en-q-F86-3-12}{(12.)} by elementary means. From \(a + (b + c) \equiv 0\), or
\[u_1 \equiv u^{p-1}, \quad v_1 \equiv v^{p-1}, \quad w_1 \equiv w^{p-1} \pmod{p^3},\tag{18.}\]
we get only
\[u^{p-1} \equiv v^{p-1} \equiv w^{p-1} \equiv 1 \pmod{p^2}. \tag{19.}\]

I will take this opportunity to give a simple derivation of Mr. \textsc{Wendt}'s main result as well (\emph{\textsc{Crelle}'s Journal, vol. 113, p. 346, VI}). If \(w\) is divisible by \(r\), then by \Go{en-q-F86-3-14}{(14.)} \(b \equiv -a \pmod{r}\), and by \Go{en-q-F86-3-15}{(15.)} \(v_1^p \equiv a^{p-1}\) and \(w_1^p = a^{p-1} - a^{p-2}b + \cdots + b^{p-1} \equiv pa^{p-1}\), so
\[w_1^p \equiv p v_1^p \pmod{r}. \tag{20.}\]
If the prime number \(r\) is of the form \(r = mp + 1\), then
\[w_1^{r-1} \equiv p^m v_1^{r-1},\]
and consequently\FA{q-F86-3-21}
\[p^m \equiv 1, \quad m^m \equiv 1 \pmod{r}. \tag{21.}\]
For the proof of \textsc{Legendre}'s theorem and its generalizations, congruences \Go{en-q-F86-3-12}{(12.)} and \Go{en-q-F86-3-21}{(21.)} serve the same purpose.

\Head{\SecMark{F86-s4}{§ 4. k = 2, m = 5}§ 4. \(k = 2, \quad m = 5\).}
The function \(G^{(k)}_m\) remains unchanged if \(k\) is replaced by \(k' \equiv k \pmod{m}\). By \Go{en-q-F86-2-10}{(10.)}, \Go{en-F86-s2}{§ 2} and \Go{en-q-F86-3-8}{(8.)}, \Go{en-F86-s3}{§ 3}, \(Q(\varrho) = Q(\varrho^{-1})\). Since \(\varrho^{-1}\) runs through the \(m\)th roots of unity along with \(\varrho\), it follows from \Go{en-q-F86-2-12}{(12)}, \Go{en-F86-s2}{§ 2} that\FA{q-F86-4-1}
\[G^{(m-k)}_m(x) = G^{(k)}_m(x). \tag{1.}\]
If we also replace \(x\) by \(x^{-1}\) in that formula, we get\FA{q-F86-4-2}
\[G(x) = x^m G\left(\frac{1}{x}\right). \tag{2.}\]
Thus if \(G(1) \equiv 0\), then \(G'(1) \equiv 0\) as well. If \(m\) is odd, then \(G(-1) \equiv 0\); and if, for an even \(m\), we have \(G(-1) \equiv 0\), then \(G'(-1) \equiv 0\) as well.

\NFolio{F86}{664}Thus in the function
\[Q(x) = a_1 x + a_2 x^2 + \cdots + a_{m-2} x^{m-2} + a_{m-1} x^{m-1} = \sum\limits_{\mu}{}_{1}^{m-1} a_\mu x^\mu\tag{3}\]
we have \(a_\mu = a_{m-\mu}\). So if we set \(a_0 = 0\) and \(a_\lambda = a_\mu\) whenever \(\lambda \equiv \mu \pmod{m}\), the same equality holds when \(\lambda \equiv -\mu\). Now by \Go{en-q-F86-2-12}{(12.)}, \Go{en-F86-s2}{§ 2},
\[m G^{(k)}(x) = \sum\limits_{\varrho} (a_1 \varrho + a_2 \varrho^2 + \cdots + a_{m-1} \varrho^{m-1})(\varrho^{-k} x + \varrho^{-2k} x^2 + \cdots + x^m).\]

Multiplying out gives
\[a_\lambda x^\mu \sum\limits_{\varrho} \varrho^\lambda \varrho^{-k\mu} = 0,\]
except when \(\lambda \equiv k\mu \pmod{m}\). Hence\FA{q-F86-4-4}
\[G^{(k)}(x) = a_k x + a_{2k} x^2 + \cdots + a_{(m-2)k} x^{m-2} + a_{(m-1)k} x^{m-1}. \tag{4.}\]
Thus if \(k\) and \(m\) are relatively prime, then\FA{q-F86-4-5}
\[G^{(k)}(1) = Q(1). \tag{5.}\]

If \(m = 2q + 1\) is a prime number, \Go{en-q-F86-4-4}{(4.)} gives
\[G^{(1)} + G^{(2)} + \cdots + G^{(m-1)} = (a_1 + \cdots + a_{m-1}) x \frac{x^{m-1} - 1}{x - 1},\]
or by \Go{en-q-F86-4-1}{(1.)},\FA{q-F86-4-6}
\[G^{(1)} + G^{(2)} + \cdots + G^{(q)} = \frac{1}{2} Q(1) x \frac{x^{m-1} - 1}{x - 1}. \tag{6.}\]
This important relation can also be derived directly from \Go{en-q-F86-2-12}{(12.)} \Go{en-F86-s2}{§ 2}.

By formula \Go{en-q-F86-2-13}{(13.)}, \Go{en-F86-s2}{§ 2}, for \(x = t\) we have, since \(h_0 \equiv 0\),\FA{q-F86-4-7}
\[h_1 + h_2 + \cdots + h_{k-1} \equiv 0. \tag{7.}\]

Now if \(k = 2\), then \(h_1 \equiv 0\), hence \(H(t) \equiv 0\), and by \Go{en-q-F86-2-15}{(15.)}, \Go{en-F86-s2}{§ 2},\FA{q-F86-4-8}
\[G^{(2)}_m(t) \equiv 0. \tag{8.}\]

If now \(m = 5\), then by \Go{en-q-F86-4-6}{(6.)} \(Q(1)(t^4 - 1) \equiv 0\), and consequently \(Q(1) \equiv 0\), that is,
\[5^{p-1} \equiv 1 \pmod{p^2}. \tag{9.}\]
For \(t^4 \equiv 1\) cannot hold for the 6 distinct values \Go{en-q-F86-3-1}{(1.)}, \Go{en-F86-s3}{§ 3}, nor for \(t = z\), since the two congruences \(x^4 \equiv 1\) and \(x^3 \equiv -1\) have only the root \(x \equiv -1\) in common; nor, finally, for \(t \equiv 2\), if \(p > 5\). Further, identically
\[Q_5(x) \equiv 0, \tag{10.}\]
\NFolio{F86}{665}since this function of degree four vanishes at \(x = 0,\penalty300  1,\penalty300  1,\penalty300  -1\) and at least two other values \(t\).

The congruence
\[h_1^{(2)}(t) = \sum\limits_{r}{}_{0}^{p-1} (2r+1)^{p-2} t^r \equiv 0\tag{11.}\]
is a new combination of \textsc{Kummer}'s congruences discovered by Mr. \textsc{Vandiver}, who derived it directly. If we pair the terms corresponding to the values \(r\) and \(p-1-r\), we get \(\sum\limits_{r}{}_{0}^{q-1} (2r+1)^{p-2}(t^r - t^{-r}) \equiv 0\), where \(p = 2q+1\), or \(\sum\limits_{r}{}_{1}^{q} (2r-1)^{p-2}(t^{r-1} - t^{-r+1}) \equiv 0\), and if we set \(2r-1 = p-2s\), we get \(\sum\limits_{s}{}_{1}^{q} s^{p-2} t^s \equiv \sum s^{p-2} t^{-s}\). But if in the congruence \(f(t) \equiv 0\) we pair the terms corresponding to the values \(r\) and \(p-r\), we find \(\sum s^{p-2} t^s \equiv t \sum s^{p-2} t^{-s}\). This gives the new congruence in the form in which Mr. \textsc{Vandiver} gave it,
\[\sum\limits_{r}{}_{1}^{q} \frac{t^r}{r} \equiv 0, \qquad \sum\limits_{r}{}_{1}^{q} \frac{t^r}{2r-1} \equiv 0. \tag{12.}\]

\Head{\SecMark{F86-s5}{§ 5. k = 3, m = 7}§ 5. \(k = 3, \quad m = 7.\)}
If we set \(m = 2\), \(\varrho = -1\) in formula \Go{en-q-F86-2-5}{(5.)}, \Go{en-F86-s2}{§ 2}, we get by \Go{en-q-F86-3-7}{(7.)}, \Go{en-F86-s3}{§ 3},
\[(x - (-1)^k)\, F_{2,k}(x) \equiv -x \sum (-1)^l h_l(x),\]
and consequently for \(x = t\),\FA{q-F86-5-1}
\[T_{0,2} = h_2 + h_4 + h_6 + \cdots \equiv 0, \quad T_{1,2} \equiv h_1 + h_3 + h_5 + \cdots \equiv 0. \tag{1.}\]
But unlike relation \Go{en-q-F86-4-7}{(7.)}, \Go{en-F86-s4}{§ 4}, these are not directly linear combinations of \textsc{Kummer}'s congruences; they follow from them only once \(f(-1) \equiv 0\). If \(k = 3\), then \(h_1 \equiv h_2 \equiv 0\), so \(H(t) \equiv 0\), and hence\FA{q-F86-5-2}
\[G_m^{(3)}(t) \equiv 0. \tag{2.}\]
Thus if \(m = 7\), then by \Go{en-q-F86-4-6}{(6.)}, \Go{en-F86-s4}{§ 4}, \(Q(1)(t^6 - 1) \equiv 0\). Now \(t^6 - 1\) vanishes for \(t = \pm 1\), so it cannot also be \(\equiv 0\) for 6 values distinct from one another and from \(t = \pm 1\), nor for \(t = 2\) if \(p > 7\). The case \(t = z\) can occur only if \(p = 6n+1\). Thus if \(p = 6n-1\), then \(G(1) \equiv 0\), or
\[7^{p-1} \equiv 1 \pmod{p^2} \qquad (p = 6n-1). \tag{3.}\]
\NFolio{F86}{666}If \(p = 6n+1\), it is still possible that \(Q(1) \equiv 0\). But whether this is necessary cannot be decided by the means developed here.

Conversely, if \(Q(1) \equiv 0\), then
\[Q(x) \equiv ax(x-1)^2(x+1)(x^2 - cx + 1).\]
Unless \(a \equiv 0\), \(c\) can only be \(1\) or \(\frac{5}{2}\). From
\[Q \equiv a(x - (c+1)x^2 + cx^3 + cx^4 - (c+1)x^5 + x^6)\]
we get by \Go{en-q-F86-4-4}{(4.)}, \Go{en-F86-s4}{§ 4},
\[\begin{aligned} G^{(2)} &= a(-(c+1)x + cx^2 + x^3 + x^4 + cx^5 - (c+1)x^6) \\ &= -ax(x-1)^2(x+1)((c+1)x^2 + x + c + 1). \end{aligned}\]
But since by \Go{en-q-F86-4-2}{(2.)}, \Go{en-q-F86-4-5}{(5.)} and \Go{en-q-F86-4-8}{(8.)}, \Go{en-F86-s4}{§ 4}, \(G\) vanishes at the same values as \(Q\), it can differ from \(Q\) only by a constant factor. Comparing coefficients gives \(c^2 + c + 1 \equiv 0\). But neither \(c = 1\) nor \(c = \frac{5}{2}\) satisfies this condition if \(p > 13\). Thus \(a \equiv 0\) and identically \(Q_7(x) \equiv 0\).

But if \(G(1)\) is nonzero, then we can only have \(t = z\); thus \(G^{(k)}(z) \equiv 0\). Since
\[G^{(k)}(z) = a_k(z + z^6) + a_{2k}(z^2 + z^5) + a_{3k}(z^3 + z^4)\]
and
\[z + z^6 \equiv z + 1, \quad z^2 + z^5 \equiv 0, \quad z^3 + z^4 \equiv -1 - z,\]
it follows that \(a_k \equiv a_{3k}\), so \(a_1 \equiv a_2 \equiv a_3\), and consequently\FA{q-F86-5-4}
\[G_7^{(k)}(x) = Q_7(x) = \frac{1}{6}\, Q(1)\, x\, \frac{x^6 - 1}{x - 1}. \tag{4.}\]
This formula also holds if \(Q(1) \equiv 0\).

\Head{\SecMark{F86-s6}{§ 6. m = 4, 6, 8, 9, 10, 12}§ 6. \(m = 4,\penalty300  6,\penalty300  8,\penalty300  9,\penalty300  10,\penalty300  12.\)}
The function \(Q_m(x)\) vanishes identically for \(m = 2,\penalty300  3,\penalty300  5\) and, as I will now show, for other values of \(m\) as well. When this is the case, \(mf(x) \equiv -(x^m - 1) P_m(x)\) is divisible by \(x^m - 1\), and since
\[(x-1)^p Q_{mn} - (x^{mn} - 1) P_{mn} \equiv mnf,\]
\(Q_{mn}(x)\) is divisible by \(\frac{x^m - 1}{x - 1}\).

\NFolio{F86}{667}Thus \(f(x)\) is divisible by \(x^2 - 1\), \(x^3 - 1\), \(x^5 - 1\), while \(Q_{3n}(x)\) is divisible by \(x^2 + x + 1\) and \(Q_{5n}(x)\) by \(\frac{x^5 - 1}{x - 1}\). By \Go{en-q-F86-2-11}{(11.)}, \Go{en-F86-s2}{§ 2}, \(Q_m(1) \equiv 0\) if \(m\) is divisible by no prime number other than \(2\), \(3\) and \(5\). The function \(Q_4(x)\) therefore vanishes identically, since it is divisible by \(x(x-1)^2(x+1)^2\), and hence \(f(x)\) and \(Q_{4n}(x)\) are divisible by \(x^2 + 1\). \(Q_6(x)\) vanishes identically, since it is divisible by \(x(x-1)^2(x+1)^2(x^2 + x + 1)\), and hence \(f(x)\) and \(Q_{6n}(x)\) are divisible by \(x^2 - x + 1\). \(Q_8(x)\) vanishes identically, since it is divisible by \(x(x-1)^2(x+1)^2(x^2 + 1)\) and by at least two more factors \(x - t\), and hence \(f(x)\) and \(Q_{8n}(x)\) are divisible by \(x^4 + 1\). \(Q_{10}(x)\) vanishes identically, since it is divisible by \(x(x+1)^2(x-1)(x^5 - 1)\) and by at least two more factors \(x - t\) (at least for \(p > 31\)), and hence \(f(x)\) and \(Q_{10n}(x)\) are divisible by \(x^5 + 1\). Since
\[Q_9(x) \equiv ax(x^3 - 1)(x^2 - 1)(x^2 - cx + 1) \equiv a\left(x + x^8 - c(x^2 + x^7) + (c-1)(x^4 + x^5)\right),\]
by \Go{en-q-F86-4-4}{(4.)}, \Go{en-F86-s4}{§ 4},
\[\begin{aligned} G_9^{(2)}(x) &\equiv a\left(-c(x + x^8) + (c-1)(x^2 + x^7) + x^4 + x^5\right) \\ &= -ax(x^3 - 1)(x^2 - 1)\left(c(x^2 - x + 1) + x\right). \end{aligned}\]

The function \((x^2 + x + 1)(x^2 - cx + 1)\) cannot vanish for 6 distinct values \(t\). Thus \(t = z\) or \(2\), and at \(x = t\) it is not \(x^2 + x + 1\) that vanishes, but \(x^2 - cx + 1\), and by \Go{en-q-F86-4-8}{(8.)}, \Go{en-F86-s4}{§ 4}, \(c(x^2 - x + 1) + x\) vanishes as well. Unless \(a \equiv 0\), then, \(c^2 - c + 1 \equiv 0\). But since \(c = 1\) or \(\frac{5}{2}\), this does not hold if \(p > 19\). So \(Q_9(x)\) too vanishes identically. Since
\[\begin{aligned} Q_{12}(x) &\equiv ax(x^2 - 1)^2(x^2 + 1)(x^2 + x + 1)(x^2 - x + 1) \\ &\equiv ax(x^6 - 1)(x^4 - 1) \equiv a(x - x^5 - x^7 + x^{11}),\end{aligned}\]
we have
\[G^{(1)} \equiv -G^{(5)} \equiv -G^{(7)} \equiv G^{(11)},\]
and for all other values of \(k\), \(G^{(k)}(x) \equiv 0\). Just as for \(m = 7\), it follows first that \(G_{12}^{(k)}(t) \equiv 0\) always holds. Unless \(a \equiv 0\), \(Q_{12}(t)\) does not vanish for \(t = 2\) if \(p > 7\), nor does it vanish for the 6 distinct values \Go{en-q-F86-3-1}{(1.)}, \Go{en-F86-s3}{§ 3}; for at these values \(x^2 - x + 1\) is nonzero, and \((x^2 + 1)(x^2 + x + 1)\) is only of degree four. Thus we must have \(t = z\); in every other case \(Q_{12}(x) \equiv 0\) identically, and so always for \(p = 6n-1\). The same holds for \(Q_7(x)\).

\NFolio{F86}{668}\Head{\SecMark{F86-s7}{§ 7. k = 4, 5, …9}§ 7. \(k = 4,\penalty300  5,\penalty300  \cdots 9.\)}
In the expression \Go{en-q-F86-2-14}{(14.)}, \Go{en-F86-s2}{§ 2} for \(H\), the \(k\) functions \(h_l\) occur only in certain combinations,
\[T_{l,m}^{(k)} = T_l = \sum\limits_{n} h_n^{(k)} \qquad (n \equiv l \pmod{m}), \tag{1.}\]
where \(n\) runs only through those among the values \(0,\penalty300  1,\penalty300  \cdots k-1\) that are \(\equiv l \pmod{m}\). Thus \(T_l = T_{l'}\) if \(l \equiv l' \pmod{m}\). In
\[H = x(x^m - 1) \sum\limits_{l}{}_{0}^{m-1} \sum\limits_{\varrho} \frac{T_l \varrho^l}{x - \varrho^k},\]
\(l\) then runs not from \(0\) to \(k-1\), but from \(0\) to \(m-1\). But from
\[H = \sum\limits_{\varrho} (T_0 + T_1 \varrho + \cdots + T_{m-1} \varrho^{m-1})(\varrho^{-k} x + \varrho^{-2k} x^2 + \cdots + x^m)\]
we get\FA{q-F86-7-2}
\[H_m^{(k)}(x) = m \sum\limits_{l}{}_{1}^{m} x^l T_{kl,m}^{(k)}(x). \tag{2.}\]
Now if for certain values of \(m\) and \(k\) we have\FA{q-F86-7-3}
\[G_m^{(k)}(t) \equiv 0, \tag{3.}\]
then by \Go{en-q-F86-2-15}{(15.)}, \Go{en-F86-s2}{§ 2} we also have \(H(t) \equiv 0\). Hence for every value of \(k\),\FA{q-F86-7-4}
\[\sum\limits_{l}{}_{1}^{m} t^{l-1} T_{kl,m}^{(k)} \equiv 0 \qquad (m = 2, 3, \cdots 10, 12), \tag{4.}\]
where \(T = T(t)\).

In \Go{en-q-F86-3-5}{(5.)}, \Go{en-F86-s3}{§ 3} and \Go{en-q-F86-4-8}{(8.)}, \Go{en-F86-s4}{§ 4} and \Go{en-q-F86-5-2}{(2.)}, \Go{en-F86-s5}{§ 5}, I showed that for every \(m\) we have
\[G^{(k)}(t) \equiv 0\]
if \(k = 1,\penalty300  2,\penalty300  3\). The formula we have just worked out offers a way to extend this congruence to the values \(k = 4,\penalty300  5,\penalty300  \cdots 11\).

If \(k = 4\), then by \Go{en-q-F86-5-1}{(1.)}, \Go{en-F86-s5}{§ 5}, \(h_1 + h_3 \equiv 0\) and \(h_2 \equiv 0\). For \(m = 3\) formula \Go{en-q-F86-7-4}{(4.)} reads
\[T_{4,3} + t\, T_{8,3} + t^2\, T_{0,3} \equiv 0, \quad h_1 + t h_2 + t^2 h_3 \equiv 0.\]
Thus \((t+1)\, h_l \equiv 0\), and \((t+1)\, H \equiv 0\), so \((t+1)\, G \equiv 0\), and hence \(G^{(4)}(t) \equiv 0\).

For all values of \(m\) and \(k\) we have
\[G(-1) \equiv 0. \tag{5.}\]
\NFolio{F86}{669}If \(m\) is odd, this follows from \Go{en-q-F86-4-2}{(2.)}, \Go{en-F86-s4}{§ 4}. But if \(m\) is even, first take \(k\) relatively prime to \(m\) and hence odd. Then \(\varrho^k = -1\) only if \(\varrho = -1\). In the sum \Go{en-q-F86-2-14}{(14.)}, \Go{en-F86-s2}{§ 2} the denominator \(x + 1\) therefore has the numerator (\Go{en-F86-s5}{§ 5})
\[x \sum (-1)^l h_l = -(x + 1) F_{2,k}(x).\]
Because of the factor \(x^m - 1\) we therefore have \(H(-1) \equiv 0\), and consequently by \Go{en-q-F86-2-15}{(15.)}, \Go{en-F86-s2}{§ 2}, \(G(-1) \equiv 0\) as well. The case in which \(m\) and \(k\) have a common divisor can be reduced to this one by formula \Go{en-q-F86-9-2}{(2.)}, \Go{en-F86-s9}{§ 9}.

If \(k = 5\), then \(h_1 + h_3 \equiv 0\) and \(h_2 + h_4 \equiv 0\). Formula \Go{en-q-F86-7-4}{(4.)} gives, for \(m = 3\),
\[T_{5,3} + t T_{10,3} + t^2 T_{0,3} \equiv 0, \quad h_2 + t(h_1 + h_4) + t^2 h_3 \equiv 0,\]
and for \(m = 4\) (cf. \Go{en-q-F86-2-24}{(24.)}, \Go{en-F86-s2}{§ 2}),
\[T_{5,4} + t T_{10,4} + t^2 T_{15,4} + t^3 T_{0,4} \equiv 0, \quad h_1 + t h_2 + t^2 h_3 + t^3 h_4 \equiv 0.\]
Thus \((t + 1) h_l \equiv 0\) and \(G^{(5)}(t) \equiv 0\).

If \(k\) is not a prime number, it is useful to apply the relation that follows from \Go{en-q-F86-2-3}{(3.)}, \Go{en-F86-s2}{§ 2},\FA{q-F86-7-6}
\[h_l^{(k)}(x) = d^{p-2} h_{l'}^{(k')}(x), \tag{6.}\]
where \(d\) is a common divisor of \(k = dk'\) and \(l = dl'\).

Consequently for \(k = 6\) we have
\[h_2^{(6)} = 2^{p-2} h_1^{(3)} \equiv 0, \quad h_4^{(6)} = 2^{p-2} h_2^{(3)} \equiv 0, \quad h_3^{(6)} = 3^{p-2} h_1^{(2)} \equiv 0.\]
To this we add the relation \(h_1 + h_3 + h_5 \equiv 0\) and
\[h_1 + t h_2 + t^2 h_3 + t^3 h_4 + t^4 h_5 \equiv 0.\]
Hence \((t + 1)(t^2 + 1) h_l \equiv 0\) and\FA{q-F86-7-7}
\[(t^2 + 1) G^{(6)}(t) \equiv 0. \tag{7.}\]
In the same way we find
\[(t^2 + t + 1) G^{(7)}(t) \equiv 0\tag{8.}\]
and
\[M_8 G^{(8)}(t) \equiv 0, \quad M_6 M_9 G^{(9)}(t) \equiv 0, \quad M_7 M_{10} G^{(10)}(t) \equiv 0, \tag{9.}\]
if we set
\[M_6 = t^2 + 1, \quad M_7 = t^2 + t + 1, \quad M_{10} = t^2 - t + 1\tag{10.}\]
and, with \(u = t + t^{-1}\),\FA{q-F86-7-11}
\[M_8 = t^6 + 1 + t^5 + t + 3(t^4 + t^2) + t^3 = t^3(u^3 + u^2 - 1), \tag{11.}\]
\[M_9 = t^8 + 1 + t^7 + t + 4(t^6 + t^2) + 3(t^5 + t^3) + 5t^4 = t^4(u^4 + u^3 - 1). \tag{12.}\]

\NFolio{F86}{670}With these results we can now show in turn, for larger values of \(m\), starting with \(m = 11\) and 13, that congruence \Go{en-q-F86-7-3}{(3.)} holds for all values of \(k\). The success of this alternating procedure, which takes us in turn to larger values of \(m\) and \(k\), rests on the fact that the expressions \(h_l^{(k)}\) are independent of \(m\), and that for a given \(m\), \(G_m^{(k)}\) represents only \(\left[\frac{m}{2}\right]\) distinct functions.

Unfortunately, the appearance of the factor \(t^2 - t + 1\) in \(M_{10}\) makes any further progress impossible, at least for prime numbers \(p = 6n + 1\), and in particular prevents us from treating the case \(m = 23\).

\Head{\SecMark{F86-s8}{§ 8. m = 11, 13}§ 8. \(m = 11, 13\).}
Formula \Go{en-q-F86-4-6}{(6.)}, \Go{en-F86-s4}{§ 4}, which has done much to advance our argument, can be generalized. Let \(m = 2q + 1\) be a prime number, \(g\) a primitive root of \(m\), and
\[\begin{gathered} k \equiv g^{\varkappa}, \quad l \equiv g^{\lambda} \pmod{m}, \\ G^{(k)} = Q^{(\varkappa)}, \quad a_l = c_{\lambda}, \quad x^l + x^{m-l} = x_{\lambda}, \quad t^l + t^{m-l} = t_{\lambda}. \end{gathered}\]
Then \(Q^{(\varkappa)},\penalty300  c_{\varkappa},\penalty300  x_{\varkappa}\) are unchanged when we make a congruent change of \(\varkappa \pmod{q}\) (not just \(\pmod{2q}\)). To compute \(x_{\lambda}\) for a given index \(\lambda\), note that \(l \equiv g^{\lambda}\) lies between 0 and \(m\) and cannot be changed \(\pmod{m}\) as it can in \(a_l\). Then
\[Q(x) = \sum\limits_{\lambda} c_{\lambda} x_{\lambda}, \quad Q^{(\varkappa)}(x) = \sum\limits_{\lambda} c_{\varkappa+\lambda} x_{\lambda}, \tag{1.}\]
where \(\lambda\) runs through an arbitrary complete residue system \(\pmod{q}\). Let \(\vartheta\) be any root of the equation
\[\vartheta^q = 1. \tag{2.}\]
Then
\[\sum\limits_{\varkappa} \vartheta^{-\varkappa} Q^{(\varkappa)} = \sum\limits_{\varkappa,\lambda} \vartheta^{-\varkappa} c_{\varkappa+\lambda} x_{\lambda} = \sum\limits_{\varkappa,\lambda} \vartheta^{\lambda-\varkappa} c_{\varkappa} x_{\lambda},\]
since in the second sum we can replace \(\varkappa\) by \(\varkappa - \lambda\). Thus\FA{q-F86-8-3}
\[\sum\limits_{\varkappa} \vartheta^{-\varkappa} Q^{(\varkappa)}(x) = \left(\sum\limits_{\varkappa} \vartheta^{-\varkappa} c_{\varkappa}\right) \left(\sum\limits_{\varkappa} \vartheta^{\varkappa} x_{\varkappa}\right). \tag{3.}\]
For \(\vartheta = 1\) this is formula \Go{en-q-F86-4-6}{(6.)}, \Go{en-F86-s4}{§ 4}. If \(q\) is even, so that \(m = 4n + 1\), and \(\vartheta = -1\), then
\[\sum (-1)^{\varkappa} Q^{(\varkappa)} = \left(\sum (-1)^{\varkappa} c_{\varkappa}\right) \left(\sum (-1)^{\varkappa} x_{\varkappa}\right).\]

\NFolio{F86}{671}Thus if \(G^{(k)}(t) \equiv 0\) for \(k = 1,\penalty300  2,\penalty300  \cdots q\), either
\[\sum (-1)^{\varkappa} c_{\varkappa} = \sum\limits_{l}{}_{1}^{m-1} \left(\frac{l}{m}\right) a_l\]
is divisible by \(p\), or \(\sum (-1)^{\varkappa} t_{\varkappa}\) is. But we can draw the analogous conclusion from equation \Go{en-q-F86-8-3}{(3.)} only if \(p\) is a prime number in the field \(P(\vartheta)\). If \(N\) denotes the norm in \(P(\vartheta)\), then either
\[N\left(\sum \vartheta^{\varkappa} t_{\varkappa}\right) \equiv 0 \text{ or } \sum \vartheta^{\varkappa} c_{\varkappa} \equiv 0.\]
If, for example, \(m = 7\), \(g = 3\), \(q = 3\), \(\vartheta^2 + \vartheta + 1 = 0\) and \(t = 2\), then
\[N \frac{1}{6} (t + t^6 + \vartheta(t^3 + t^4) + \vartheta^2(t^2 + t^5)) = 3 \ldotp 13.\]
The route taken in \Go{en-F86-s5}{§ 5} likewise showed that the value \(p = 13\) has to be ruled out.

Similarly, for \(m = 11\), \(g = 2\), \(q = 5\), \(\frac{\vartheta^5 - 1}{\vartheta - 1} = 0\), we have\FA{q-F86-8-4}
\[\begin{gathered} N \frac{1}{6} (2 + 2^{10} + \vartheta(2^2 + 2^9) + \vartheta^2(2^4 + 2^7) + \vartheta^3(2^3 + 2^8) + \vartheta^4(2^5 + 2^6)) \\ = N(20186 + 2047\sqrt{5}) = \\ 386523551 = 311 \ldotp 1242841,\end{gathered} \tag{4.}\]
and for \(m = 13\), \(g = 2\), \(q = 6\), \(t = 2\), \(\vartheta^2 + \vartheta + 1 = 0\),
\[\begin{gathered} \frac{1}{6} \sum (-1)^{\lambda} t_{\lambda} = 521 \\ N\left(\frac{1}{6} \sum \vartheta^{\lambda} t_{\lambda}\right) = 287823 = 3 \ldotp 37 \ldotp 2593, \\ N\left(\frac{1}{6} \sum (-\vartheta)^{\lambda} t_{\lambda}\right) = 517171 = 463 \ldotp 1117. \end{gathered}\]
For the prime number \(p = 2593 = 1 + 32 \ldotp 81\) we have
\[2^{81} \equiv 1 - 275p \pmod{p^2}.\]
For the prime number \(p = 1242841 = 1 + 8 \ldotp 3 \ldotp 5 \ldotp 10357\) we have\FA{q-F86-8-5}
\[2^{5 \ldotp 10357} \equiv -1 \pmod{p},\tag{5.}\]
but most probably not \(\pmod{p^4}\), as would have to be the case by \Go{en-q-F86-3-9}{(9.)}, \Go{en-F86-s3}{§ 3} if \(p\) were an exceptional prime. I owe congruence \Go{en-q-F86-8-5}{(5.)} and the factorization \Go{en-q-F86-8-4}{(4.)}, or
\[(20186 + 2047\sqrt{5}) = (34 + 13\sqrt{5})(1779 - 620\sqrt{5}),\]
to Mr. \textsc{Cunningham}.

\NFolio{F86}{672}If \(m = 11\), then congruence \(G^{(k)}(t) \equiv 0\) holds for \(k = 1,\penalty300  2,\penalty300  \cdots 5\). By \Go{en-q-F86-4-6}{(6.)}, \Go{en-F86-s4}{§ 4} it follows that \(Q(1)(t^{10} - 1) \equiv 0\), and hence \(Q(1) \equiv 0\) and
\[11^{p-1} \equiv 1 \pmod{p^2}. \tag{6.}\]
For the congruence \(t^{10} \equiv 1\) does not hold for every value of \(t\): not for \(t = z\), since the functions \(x^{10} - 1\) and \(x^3 + 1\) have only the factor \(x + 1\) in common; nor for \(t = 2\), if \(p > 31\). But if the 6 values \Go{en-q-F86-3-1}{(1.)}, \Go{en-F86-s3}{§ 3} are distinct, then each would have to satisfy one of the two congruences
\[\frac{x^5 - 1}{x - 1} \equiv 0 \quad \text{or} \quad \frac{x^5 + 1}{x + 1} \equiv 0.\]
They have no factor in common and are both symmetric, so whenever either has the root \(t\) it also has the root \(t^{-1}\). Neither can be satisfied by all 6 values. Hence \(t\) and \(t^{-1}\) satisfy one, and the other 4 values satisfy the other. The latter must therefore, on setting \(tw = (t - 1)^2\), agree with
\[\begin{aligned} \Psi(x) &= (x - (1 - t)) \left(x - \frac{1}{1 - t}\right) \left(x - \frac{t - 1}{t}\right) \left(x - \frac{t}{t - 1}\right) \\ &= x^4 + 1 + (w - 1)(x^3 + x) - \left(2w + \frac{1}{w}\right) x^2.\end{aligned} \tag{7.}\]
Since we cannot have \(w - 1 = -1\), we must have
\[\Psi(x) = x^4 + x^3 + x^2 + x + 1.\]
Comparing coefficients gives \(w \equiv 2\), \(2w^2 + w + 1 \equiv 0\), which are incompatible for \(p > 11\).

We can now show that \(Q(x) \equiv 0\) identically. If \(t = z\) were to satisfy the congruences \(G^{(k)}(t) \equiv 0\), we would have \(A_k = a_{2k} + a_{3k} - a_{5k} \equiv 0\), so since
\[A_k - 2A_{2k} + 3A_{3k} + 4A_{4k} + 5A_{5k} \equiv 11a_k,\]
we would also have \(a_k \equiv 0\). The case \(t = 2\) has already been dealt with above. Finally, suppose the 6 values \Go{en-q-F86-3-1}{(1.)}, \Go{en-F86-s3}{§ 3} are distinct. They are the roots of the equation \(\Phi = 0\), where
\[\begin{gathered} \Phi(x) = (x^2 - x + 1)^3 - v(x^2 - x)^2 = \left((x + 1)(x - 2)\left(x - \frac{1}{2}\right)\right)^2 \\ - \left(v - \frac{27}{4}\right)(x^2 - x)^2 = x^6 + 1 - 3(x^5 + x) - (v - 6)(x^4 + x^2) + (2v - 7)x^3,\end{gathered} \tag{8.}\]
provided we set \((t^2 - t)^2 v = (t^2 - t + 1)^3\). Then
\[Q(x) \equiv ax(x - 1)^2(x + 1)\Phi(x).\]
\NFolio{F86}{673}Thus unless \(a \equiv 0\), we have
\[\frac{1}{a} Q(x) \equiv x + x^{10} - 4(x^2 + x^9) - (v-8)(x^3 + x^8) + 3(v-3)(x^4 + x^7) - 2(v-2)(x^5 + x^6),\]
and hence
\[\begin{aligned} \frac{1}{a} G^{(2)}(x) &= -4(x + x^{10}) + 3(v-3)(x^2 + x^9) - 2(v-2)(x^3 + x^8) - (v-8)(x^4 + x^7) + x^5 + x^6 \\ &= x(x-1)^2(x+1)\left(-4(x^6+1) + (3v-13)(x^5+x) + (v-13)(x^4+x^2) + (3v-14)x^3\right). \end{aligned}\]
Since by \Go{en-q-F86-4-8}{(8.)}, \Go{en-F86-s4}{§ 4} this function vanishes at the same values as \(Q\), it would have to be proportional to \(Q\), but that is impossible. Hence \(Q_{11}(x) \equiv 0\).

If \(m = 13\), then by \Go{en-F86-s7}{§ 7} the congruence \((t^2+1)G^{(k)}(t) \equiv 0\) holds for \(k = 1,\penalty300  2,\penalty300  \cdots 6\), and consequently by \Go{en-q-F86-4-1}{(1.)}, \Go{en-F86-s4}{§ 4} also for \(k = 7,\penalty300  8,\penalty300  \cdots 12\). First suppose \(t = z\). Then it reduces to \(G^{(k)}(z) \equiv 0\), or \(A_k = a_k - a_{3k} - a_{4k} + a_{6k} \equiv 0\). Now
\[2(A_k - A_{3k}) - 3(A_{4k} - A_{5k}) + A_{6k} = 7(a_k - a_{2k}),\]
and consequently \(a_1 \equiv a_2 \equiv \cdots \equiv a_6\), so
\[G^{(k)}_{13}(x) = Q_{13}(x) = \frac{1}{12} Q_{13}(1)\, x\, \frac{x^{12}-1}{x-1}. \tag{9.}\]
If we rule out this case, then by \Go{en-q-F86-4-6}{(6.)}, \Go{en-F86-s4}{§ 4} we have \(Q(1)(t^2+1)(t^{12}-1) \equiv 0\), and hence \(Q(1) \equiv 0\) and\FA{q-F86-8-10}
\[13^{p-1} \equiv 1 \pmod{p^2}. \tag{10.}\]
For \(t^{12} \equiv 1\) cannot hold for every value of \(t\). Not for \(t = 2\), if \(p > 13\). But if the 6 values of \(t\) are all distinct, then (after canceling the factor \(t^2 - t + 1\)) they satisfy the congruence
\[(t^2+1)(t^2+t+1)(t^4-t^2+1) \equiv 0.\]
As above, we infer that \(\Psi(x)\) must agree with
\[x^4 - x^2 + 1 \quad \text{or} \quad (x^2+1)(x^2+x+1),\]
which is impossible.

But if congruence \Go{en-q-F86-8-10}{(10.)} holds, as it certainly must for \(p = 6n-1\), then \(G^{(1)} + \cdots + G^{(5)} + G^{(6)} \equiv 0\), and hence \(G^{(6)} \equiv 0\) as well, without the factor \(t^2+1\). Thus, as we find by comparing coefficients,
\[Q(x) = x(x-1)^2(x+1)\Phi(x)\left(c_0(x^2+4x+1) + c_1 x\right),\]
and if we set \(x(x-1)^2(x+1)\Phi(x) = L\), then more generally
\[Q^{(\varkappa)}(x) = \left(c_\varkappa(x^2+4x+1) + c_{\varkappa+1} x\right) L.\]
\NFolio{F86}{674}Setting \(C = \sum \vartheta^{-\varkappa} c_\varkappa\), we get from \Go{en-q-F86-8-3}{(3.)} that identically
\[C\left[(x^2 + (4+\vartheta)x + 1)L - \sum \vartheta^\varkappa x_\varkappa\right] \equiv 0.\]
By combining the congruences we get from this by comparing coefficients, we see that \(C \equiv 0\) must hold for every root of the equation \(\vartheta^6 = 1\). Thus \(c_0 \equiv c_1 \equiv \cdots \equiv c_5 \equiv 0\), and \(Q_{13}(x) \equiv 0\).

\Head{\SecMark{F86-s9}{§ 9. m = 14, 18, 22, 26}§ 9. \(m = 14,\penalty300  18,\penalty300  22,\penalty300  26\).}
From formula \Go{en-q-F86-7-6}{(6.)}, \Go{en-F86-s7}{§ 7} we get the following: if \(m = dm'\) and \(k = dk'\) have the common divisor \(d\), then
\[d\,T^{(k)}_{kl,m} \equiv T^{(k')}_{k'l,m'}.\]
Hence by \Go{en-q-F86-7-2}{(2.)}, \Go{en-F86-s7}{§ 7},
\[H^{(k)}_m \equiv m' \underset{l}{\sum\nolimits_{1}^{m}} x^l T^{(k')}_{k'l,m'}.\]
The sum of the first \(m'\) terms is \(H' = H^{(k')}_{m'}\), that of the next \(m'\) terms is \(x^{m'}H'\), that of the next is \(x^{2m'}H'\), and so on. Hence
\[H^{(k)}_m(x) = \frac{x^m-1}{x^{m'}-1} H^{(k')}_{m'}(x). \tag{1.}\]
Combining this formula with the fundamental formula \Go{en-q-F86-2-15}{(15.)}, \Go{en-F86-s2}{§ 2} and the analogous formula for \(m'\), \(k'\) gives\FA{q-F86-9-2}
\[G^{(k)}_m(x) = \frac{x^m-1}{x^{m'}-1} G^{(k')}_{m'}(x). \tag{2.}\]
The fractional functions
\[\frac{G^{(k)}_m(x)}{x^m-1} = G_{m:k}(x), \quad \frac{H^{(k)}_m(x)}{x^m-1} = H_{m:k}(x),\tag{3.}\]
like \(F_{m:k}\), therefore depend only on the ratio \(m:k\), but not, as \(F_{m:k}\) does, on \(m:k\) \((\mathrm{mod}\; p)\).

I will now denote the coefficient of \(x^l\) in \(Q_m\) by \(a_{l:m}\), to show its dependence on \(m\) as well. Comparing the coefficients of the initial terms in \Go{en-q-F86-9-2}{(2.)} gives \(a_{k:m} = a_{k':m'}\), that is, \(a_{k:m}\) depends only on the ratio \(k:m\). If, for example, \(Q_m(x) \equiv 0\) identically, then in \(Q_{mn}\) the coefficient of every power of \(x\) whose exponent is divisible by \(n\) vanishes. Because these results are important, I will derive them in another way.

\NFolio{F86}{675}By \Go{en-q-F86-1-2}{(2.)}, \Go{en-F86-s1}{§ 1} we have, but only for \(l = 0,\penalty300  1,\penalty300  \cdots m-1\),
\[(mh+l)^{p-1} - h^{p-1} = \sideset{}{'}\sum \frac{\varrho^l f(\varrho)}{1-\varrho^p} = -\frac{1}{m} \sum\limits_{\varrho} \varrho^l Q_m(\varrho) + \frac{1}{m} Q(1).\]
Since by \Go{en-q-F86-1-6}{(6.)}, \Go{en-F86-s1}{§ 1} and \Go{en-q-F86-2-11}{(11.)}, \Go{en-F86-s2}{§ 2} we have
\[\frac{1}{m} Q(1) \equiv -\frac{m^{p-1}-1}{p} \equiv (m^{p-1}-1)h^{p-1},\]
it follows that
\[(mh+l)^{p-1} - (mh)^{p-1} \equiv -\frac{1}{m} \sum\limits_{\varrho} \varrho^{-l} Q_m(\varrho),\]
so\FA{q-F86-9-4}
\[-a_{l:m} \equiv (mh+l)^{p-1} - (mh)^{p-1},\tag{4.}\]
or
\[-a_{l:m} \equiv \underset{n}{\sum\nolimits_{0}^{p-2}} \binom{p-1}{n} b_n m^n l^{p-1-n} \equiv \sum b_n \left(-\frac{m}{l}\right)^n.\]
The term with the factor \(b_{p-1}\), the only one with \(p\) in the denominator, cancels. Thus\FA{q-F86-9-5}
\[a_{l:m} = a_{kl:km}\tag{5.}\]
depends only on the ratio \(l:m\). Let
\[S_n(x) = \frac{(x+h)^{n+1} - h^{n+1}}{n+1}\tag{6.}\]
be the \textsc{Bernoulli} function of degree \((n+1)\), determined by the conditions
\[S_n(x+1) = S_n(x) + x^n, \quad S_n(0) = 0.\tag{7.}\]
Then by \Go{en-q-F86-9-4}{(4.)},\FA{q-F86-9-8}
\[a_{l:m} \equiv S_{p-2}\left(\frac{l}{m}\right)\tag{8.}\]
and\FA{q-F86-9-9}
\[Q_m(x) = \underset{l}{\sum\nolimits_{0}^{m-1}} S_{p-2}\left(\frac{l}{m}\right) x^l. \tag{9.}\]

This also follows from \Go{en-q-F86-2-21}{(21.)}, \Go{en-F86-s2}{§ 2},
\[\begin{aligned} -F_m(x) &\equiv \underset{n}{\sum\nolimits_{0}^{p-2}} (-1)^n m^n b_n f_{p-n}(x) \equiv \underset{r}{\sum\nolimits_{0}^{p-1}} \sum\limits_{n} \binom{p-1}{n} m^n h^n r^{p-n-1} x^r \\ &\equiv \sum\limits_{r} \left(\left(h+\frac{r}{m}\right)^{p-1} - h^{p-1}\right) x^r, \end{aligned}\]
\NFolio{F86}{676}so\FA{q-F86-9-10}
\[F_m(x) \equiv \sum\limits_{r}{}_{0}^{p-1} S_{p-2} \left(\frac{r}{m}\right) x^r. \tag{10.}\]
For by formula \Go{en-q-F86-3-4}{(4.)}, \Go{en-F86-s3}{§ 3}, \(Q_m\) is the sum of the first \(m\) terms in the expansion of \(F_m = P_m - mf\) in powers of \(x\). Conversely, that formula can be derived from the expressions \Go{en-q-F86-9-9}{(9.)} and \Go{en-q-F86-9-10}{(10.)}:

Let \(r\) run from \(0\) to \(p-1\), and \(l\) from \(0\) to \(m-1\). If \(S = S_{p-2}\), then \(S(x+1) = S(x) + x^{p-2}\) and
\[\begin{gathered} \sum\limits_{n}{}_{0}^{m+p-1} S\left(\frac{n}{m}\right) x^n = \\ \sum\limits_{r} S\left(\frac{r}{m}\right) x^r + \sum\limits_{l} S\left(\frac{p+l}{m}\right) x^{p+l} = \sum\limits_{l} S\left(\frac{l}{m}\right) x^l + \sum\limits_{r} S\left(\frac{m+r}{m}\right) x^{m+r}. \end{gathered}\]
Since
\[S\left(\frac{p+l}{m}\right) \equiv S\left(\frac{l}{m}\right), \qquad S\left(\frac{r}{m} + 1\right) = S\left(\frac{r}{m}\right) + \left(\frac{r}{m}\right)^{p-2},\]
we therefore get
\[F_m + x^p Q_m \equiv Q_m + x^m (F_m + mf),\]
or
\[(x^p - 1) Q_m - (x^m - 1) P_m = mf. \tag{11.}\]

If \(l'\) is the number between \(0\) and \(p\) that satisfies the congruence \(ml' \equiv l \pmod{p}\), then by \Go{en-q-F86-9-8}{(8.)},
\[a_{l:m} \equiv 1 + \frac{1}{2} + \frac{1}{3} + \cdots + \frac{1}{l'-1}. \tag{12.}\]
If \(kp + l = ml'\), then \(l' - 1 = \left[\frac{kp}{m}\right]\) and
\[a_{l:m} \equiv s_1 + s_2 + \cdots + s_k. \tag{13.}\]
Here
\[s_{k,m} = s_k = \sum \frac{1}{n}, \qquad \left(\frac{(k-1)p}{m} < n < \frac{kp}{m}\right), \tag{14.}\]
if the interval from \(0\) to \(p\) is divided into \(m\) equal parts and \(n\) runs through the integers in the \(k\)th interval.

Then \(s_{m-k+1} \equiv -s_k\), and if \(Q_m(x) \equiv 0\), then \(s_1 \equiv s_2 \equiv \cdots \equiv s_m \equiv 0\). But if, for example, \(m = 7\), then from \(a_1 \equiv a_2 \equiv a_3\) it follows that \(s_2 \equiv s_3 \equiv 0\), while \(s_1\) may be nonzero. If \(m = 12\), then \(s_3 \equiv s_4 \equiv 0\), \(s_1 + s_2 \equiv s_5 + s_6 \equiv 0\), and from \(a_1 \equiv -a_5\) it follows that \(s_1 \equiv -s_5\), so that \(s_1 \equiv -s_2 \equiv -s_5 \equiv s_6\).

\NFolio{F86}{677}If \(m = 14\), then by \Go{en-q-F86-2-11}{(11.)}, \Go{en-F86-s2}{§ 2} and \Go{en-q-F86-3-6}{(6.)}, \Go{en-F86-s3}{§ 3}, \(Q_{14} - 2Q_7\) is divisible by \(x - 1\) and hence by \Go{en-q-F86-3-4}{(4.)}, \Go{en-F86-s3}{§ 3} by \(x^7 - 1\). The same holds for
\[Q_{14} - 2Q_7 - (x^7 - 1) Q_7 = Q_{14} - (x^7 + 1) Q_7 = D.\]
By \Go{en-q-F86-5-4}{(4.)}, \Go{en-F86-s5}{§ 5}, all the terms of \(Q_7\) have the same coefficient \(a\). By \Go{en-q-F86-9-5}{(5.)}, the coefficients of the even powers of \(x\) in \(Q_{14}\) have this same value. Thus \(D\) is an odd function, so it is also divisible by \(x^7 + 1\), and therefore by \(x^{14} - 1\). Hence \(D = 0\), so
\[Q_{14}(x) = (x^7 + 1) Q_7(x), \quad Q_{26}(x) = (x^{13} + 1) Q_{13}(x). \tag{15.}\]
The same method, only simpler still, gives
\[Q_{18}(x) \equiv 0, \quad Q_{22}(x) \equiv 0. \tag{16.}\]

\Head{\SecMark{F86-s10}{§ 10. m = 15, 16, 20, 21, 24}§ 10. \(m = 15,\penalty300  16,\penalty300  20,\penalty300  21,\penalty300  24.\)}
For small values of \(m\), we have generally inferred that a function \(L(x)\), say \(Q_m(x)\), vanishes identically \(\pmod{p}\) from its being divisible by a function of higher degree. In \Go{en-F86-s9}{§ 9} we were still able to do this for \(m = 26\). For larger values of \(m\) there is less and less scope for this argument. We will replace it with the argument that \(L(x)\) and \(L(1-x)\) have no common divisor. The prime numbers that divide the resultant \(R\) of these two functions must then be excluded. We are always dealing here with symmetric functions,
\[L(x) = (x - x_1)(x - x_2) \cdots (x - x_{2m}) = x^m M(y),\]
where \(xy = (x-1)^2\). In the resultant
\[R = \prod (x_\alpha + x_\beta - 1),\tag{1.}\]
the factors for which \(x_\alpha = x_\beta\) give essentially \(L(2)\), and the factors for which \(x_\alpha = x_\beta^{-1}\) give \(M(-1)\). This number is divisible by the prime numbers \(p\) for which, taken as moduli, \(L(z)\) and \(z^2 - z + 1\) have a common divisor. The remaining factors can be grouped in fours,
\[\begin{gathered} (x_\alpha + x_\beta - 1)(x_\alpha + x_\beta^{-1} - 1)(x_\alpha^{-1} + x_\beta - 1)(x_\alpha^{-1} + x_\beta^{-1} - 1) \\ = 1 - y_\alpha y_\beta (y_\alpha + y_\beta + 3). \end{gathered} \tag{2.}\]

If, for example, \(L\) is the function \(M_8\) (\Go{en-q-F86-7-11}{(11.)}, \Go{en-F86-s7}{§ 7}), then this formula gives the prime number 103 as an exception, while \(L(2) = 167\).

\NFolio{F86}{678}In what follows I will not calculate the prime numbers \(p\) that divide \(R\) in every individual case, but will usually be content to establish that \(R\) is nonzero. For the particularly common case in which \(x_1,\penalty300  x_2,\penalty300  \cdots\) are roots of unity, I will add this: if \(\varrho\) is a root of unity, then \(1 - \varrho = \sigma\) can be a root of unity only if \(\varrho\) (and hence \(\sigma\) too) belongs to the exponent 6, since we must have \((1 - \varrho)(1 - \varrho^{-1}) = 1\). So only in this case can \(R = 0\).

If \(m = 15\), then in \(Q\) the coefficients of all powers of \(x\) whose exponent is divisible by 3 or 5 vanish. Hence
\[Q_{15} = a_1(x + x^{14}) + a_2(x^2 + x^{13}) + a_4(x^4 + x^{11}) + a_7(x^7 + x^8).\]
This expression is divisible by \(x^5 - 1\). For a function to be divisible by \(x^\mu - 1\) means that all the sums \(a_\lambda + a_{\lambda+\mu} + a_{\lambda+2\mu} + \cdots\) vanish. So here \(a_1 + a_6 + a_{11} \equiv 0\), or \(a_1 + a_4 \equiv 0\), and \(a_2 + a_7 \equiv 0\), giving
\[Q = a_1(x + x^{14} - x^4 - x^{11}) + a_2(x^2 + x^{13} - x^7 - x^8),\]
or, if we set
\[\varphi_1 = \frac{x^5 + 1}{x + 1}, \quad \varphi_2 = x(x^2 - x + 1),\]
\[Q = x(x^5 - 1)(x^3 - 1)(x + 1)(a_1\varphi_1 + a_2\varphi_2),\]
and likewise, since \(a_4 = -a_1\),
\[G^{(2)} = G = x(x^5 - 1)(x^3 - 1)(x + 1)(a_2\varphi_1 - a_1\varphi_2).\]
For \(t = z\) and \(t = 2\) it follows immediately from the congruences \(Q(t) \equiv 0\), \(G(t) \equiv 0\) that \(Q(x) \equiv 0\) (provided \(p > 157\)). Finally, if the 6 values \(t\) are distinct, then \(a_1\varphi_1 + a_2\varphi_2\) cannot vanish at more than 4 of them, nor can \(L(x) = (x^5 - 1)(x^3 - 1)\) vanish at more than one pair of reciprocal values, say \(t\) and \(t^{-1}\), since by the remarks above \(R\) is nonzero. Hence
\[a_1\varphi_1 + a_2\varphi_2 \equiv a_1\Psi \equiv a_1(x^4 + (w - 1)x^3 - \left(2w + \frac{1}{w}\right)x^2 + \cdots),\]
so, unless \(a_1 \equiv 0\), we have
\[w^2 + w + 1 \equiv 0, \quad t^4 - 3t^3 + 5t^2 - 3t + 1 \equiv 0.\]
Thus \(L(t) \equiv 0\) cannot hold if \(p > 13\). Consequently \(a_1 \equiv 0\), and since \(G(t) \equiv 0\), also \(a_2 \equiv 0\).

The cases \(m = 16\) (provided \(p > 457\)) and \(m = 20\) (provided \(p > 61\)) are settled in exactly the same way. We need only set \(G = G^{(3)}\). Thus
\[Q_{15}(x) \equiv 0, \quad Q_{16}(x) \equiv 0, \quad Q_{20}(x) \equiv 0. \tag{3.}\]

\NFolio{F86}{679}If \(m = 24\), I use the equation
\[Q_{12} = a_2 x (x^6 - 1) (x^4 - 1),\]
where \(a_2 = a_{2:24} = a_{1:12}\). Thus \(a_{10} = a_{5:12} = -a_2\). Except when \(t = z\), we have \(a_2 \equiv 0\). In the difference \(D = Q_{24}(x) - Q_{12}(x^2)\), the coefficients of all powers of \(x\) whose exponent is divisible by 2 or 3 vanish. Hence
\[D = a_1 (x + x^{23}) + a_5 (x^5 + x^{19}) + a_7 (x^7 + x^{17}) + a_{11} (x^{11} + x^{13}).\]
Because \(D\) is divisible by \(x^8 - 1\), we must have \(a_1 + a_7 \equiv 0\), \(a_5 + a_{11} \equiv 0\). Thus if we set
\[\varphi_2 = x (x^6 + 1), \quad \varphi_1 = x^8 + 1, \quad \varphi_5 = x^4,\]
then
\[Q = Q_{24} = x (x^8 - 1) (x^6 - 1) (a_2 \varphi_2 + a_1 \varphi_1 + a_5 \varphi_5)\]
and
\[G = G^{(5)}_{24} = x (x^8 - 1) (x^6 - 1) (-a_2 \varphi_2 + a_5 \varphi_1 + a_1 \varphi_5).\]

If \(t = z\), then the functions \(G^{(k)}\) all have the factor \(x^6 - 1\) and vanish for \(x = z\). If we rule out this case, then \(a_2 \equiv 0\). For \(t = 2\) we have
\[257 a_1 + 16 a_5 \equiv 0, \quad 16 a_1 + 257 a_5 \equiv 0,\]
so \(a_1 \equiv a_5 \equiv 0\) if \(p > 241\). But if the 6 values of \(t\) are all distinct, let
\[\begin{gathered} C = \frac{(x^8 - 1) (x^3 - 1)}{(x^2 - 1) (x - 1)}, \; A = \frac{\varphi_1 + \varphi_5}{x^2 - x + 1} = \frac{x^{12} - 1}{(x^4 - 1) (x^2 - x + 1)}, \\ B = \varphi_1 - \varphi_5 = \frac{x^{12} + 1}{x^4 + 1}. \end{gathered}\]
It then follows from \(Q \pm G \equiv 0\) that
\[(a_1 + a_5) AC \equiv 0, \quad (a_1 - a_5) BC \equiv 0.\]

Now both \(AC\) and \(BC\) vanish only at roots of unity, so they can be divisible by \(p\) for at most two values of \(t\). Hence \(a_1 \equiv a_5 \equiv 0\) and \(Q_{24}(x) \equiv 0\). In any case, for all values of \(k\),
\[G^{(k)}_{24}(t) \equiv 0. \tag{4.}\]

If \(m = 21\), then
\[Q_{21}(x) - (x^{14} + x^7 + 1) Q_7(x) = D\]
contains no power of \(x\) whose exponent is divisible by 3 or 7,
\[\begin{aligned} D = {} & d_1 (x + x^{20}) + d_2 (x^2 + x^{19}) + d_4 (x^4 + x^{17}) \\ & + d_5 (x^5 + x^{16}) + d_8 (x^8 + x^{13}) + d_{10} (x^{10} + x^{11}), \end{aligned}\]
\NFolio{F86}{680}and is divisible by \(x^7 - 1\). Hence
\[d_1 + d_8 \equiv 0, \quad d_2 + d_5 \equiv 0, \quad d_4 + d_{10} \equiv 0\]
and
\[D \equiv x (x^7 - 1) (x^3 - 1) (x + 1) (d_1 \varphi_1 + d_4 \varphi_4 + d_5 \varphi_5),\]
where
\[\varphi_1 = (x^6 + 1) (x^2 - x + 1), \quad \varphi_4 = x^3 (x^2 - x + 1), \quad \varphi_5 = -x \frac{x^7 + 1}{x + 1}.\]
The functions \(D^{(4)}\) and \(D^{(5)}\) differ from \(D\) only in the last factor, which in their case reads
\[d_4 \varphi_1 + d_5 \varphi_4 + d_1 \varphi_5 \quad \text{and} \quad d_5 \varphi_1 + d_1 \varphi_4 + d_4 \varphi_5.\]
For \(x = z\), we have \(\varphi_1 \equiv \varphi_4 \equiv 0\). Thus by \Go{en-F86-s7}{§ 7}, \(d_5 \equiv d_1 \equiv d_4 \equiv 0\). For \(x = 2\), we get three congruences whose determinant is \(7^2 \ldotp 13 \ldotp 19 \ldotp 661\). If the 6 values of \(t\) are distinct, then
\[(d_1 + d_4 \vartheta + d_5 \vartheta^2) (\varphi_1 + \varphi_4 \vartheta^2 + \varphi_5 \vartheta) \equiv 0,\]
where \(\vartheta^3 = 1\). Both for \(L(x) = \varphi_1 + \varphi_4 + \varphi_5\) and for \(L(x) = N(\varphi_1 + \varphi_4 \vartheta^2 + \varphi_5 \vartheta)\), \(R\) is nonzero. Thus for the three values of \(\vartheta\) we have \(d_1 + d_4 \vartheta + d_5 \vartheta^2 \equiv 0\) and hence \(d_1 \equiv d_4 \equiv d_5 \equiv 0\). Consequently
\[Q_{21}(x) \equiv (x^{14} + x^7 + 1) Q_7(x) = G^{(k)}_{21}(x), \tag{5.}\]
except for \(k = 7\) and \(14\). If \(t = z\) does not hold, then \(Q_{21}(x) \equiv 0\).

\Head{\SecMark{F86-s11}{§ 11. m = 17, 19}§ 11. \(m = 17, 19\).}
If \(m = 17\), then for \(k = 1,\penalty300  2,\penalty300  \cdots 8\) we have by \Go{en-F86-s7}{§ 7}, \(M_6 M_7 M_8 G^{(k)}_{17}(t) \equiv 0\), and hence by \Go{en-q-F86-4-6}{(6.)}, \Go{en-F86-s4}{§ 4}, \(M_7 M_8 Q(1) (t^{16} - 1) \equiv 0\) (since \(M_6 = t^2 + 1\) is a factor of \(t^{16} - 1\)). Thus \(Q(1) \equiv 0\) and
\[17^{p-1} \equiv 1 \pmod{p^2}. \tag{1.}\]
This is clear for \(t = z\) and \(t = 2\). But if the 6 values of \(t\) are distinct, each of the two factors \(M_8\) and \(M_7 (t^{16} - 1)\) can vanish only for two reciprocal values.

Consequently, identically
\[G^{(1)} + \cdots + G^{(6)} + G^{(7)} + G^{(8)} \equiv 0,\]
so for \(x = t\) we have by \Go{en-F86-s7}{§ 7}, \(M_6 M_7 G^{(8)} \equiv 0\), and \(M_8 G^{(8)} \equiv 0\), hence \(G^{(8)} \equiv 0\), and in the same way \(G^{(7)} \equiv 0\) and \(G^{(6)} \equiv 0\). For \(t = z\) we get the relations
\[A_k = a_{2k} + a_{3k} - a_{5k} - a_{6k} + a_{8k} \equiv 0.\]
\NFolio{F86}{681}Hence also
\[A_{1k} + A_{4k} - A_{3k} - A_{7k} + 4 (A_{2k} + A_{8k}) + 2 A_{5k} + 5 A_{6k} \equiv 15 a_k \equiv 0.\]
In general, the 8 congruences \(G^{(k)}(t) \equiv 0\) imply that the cyclic determinant of order eight
\[|t_{\varkappa+\lambda}| = \prod\limits_{\vartheta} \left(\sum\limits_{\varkappa} t_\varkappa \vartheta^\varkappa\right)\]
vanishes, where \(\vartheta\) runs through the 8 roots of the equation \(\vartheta^8 = 1\). If \(t = 2\), this gives the prime numbers to be excluded. In the general case we must show that the function
\[L(x) = |x_{\varkappa+\lambda}|,\]
which splits into 4 rational factors, is relatively prime to \(L(1 - x)\). Then we can conclude that for each of the 8 values of \(\vartheta\) we have \(\sum c_\varkappa \vartheta^\varkappa \equiv 0\), so \(c_\varkappa \equiv 0\) and
\[Q_{17}(x) \equiv 0.\tag{2.}\]

If \(m = 19\) and \(t = z\), we must have
\[A_k = a_k - a_{3k} - a_{4k} + a_{6k} + a_{7k} - a_{9k} \equiv 0.\]
If, with \(l_1, \cdots l_9\) indeterminates, we set
\[\sum l_k A_k = \sum L_k a_k, \quad \sum l_k = L_0,\]
then \(L_1 + \cdots + L_9 = 0\) and
\[\begin{aligned} 9 \ldotp 19 l_k = {} & 19 L_0 + 25 L_{1k} - 3 L_{2k} - 21 L_{3k} - 27 L_{4k} + 24 L_{5k} + 39 L_{6k} \\ & + 28 L_{7k} + 4 L_{8k} - 12 L_{9k}. \end{aligned}\]
If, for example, \(L_k = 171\), \(L_{2k} = -171\), and all other \(L_r = 0\), we get
\[\begin{gathered} 28 A_k - 37 A_{2k} + 11 A_{3k} + 36 A_{4k} - 31 A_{5k} - 60 A_{6k} + 25 A_{7k} + 4 A_{8k} + 24 A_{9k} \\ = 9 \ldotp 19 (a_k - a_{2k}), \end{gathered}\]
and consequently \(a_1 \equiv a_2 \equiv \cdots \equiv a_9\),
\[Q_{19}(x) = \frac{1}{18} Q_{19}(1) x \frac{x^{18} - 1}{x - 1}. \tag{3.}\]
But the same formula holds even if \(t = z\) does not hold; only then we have \(Q(1) \equiv 0\),
\[19^{p-1} \equiv 1 \pmod{p^2}, \tag{4.}\]
and thus \(Q_{19}(x) \equiv 0\). This therefore certainly occurs if \(p = 6n - 1\).

\UnitStart{F87}{1}{1915. The Mixed Area of Two Ovals}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1915, pp.~387–404}
\NFolio{F87}{387}\ChapTitle{On the Mixed Area of Two Ovals}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
If a plane moves parallel to itself through a convex body, the area of the cross section increases steadily up to a maximum and then steadily decreases again. The maximum may remain unchanged for some of the cross sections; together these then form a cylinder. Both of these theorems were found, for regions of more dimensions as well, by Mr. H. \textsc{Brunn}, who proved them in an entirely elementary way in his dissertation (\emph{Über Ovale und Eiflächen \textup{[On Ovals and Ovaloids]}, München 1887}; cited here as Br.). According to him (Br. III, 4--13) they are the geometric expression of the inequality, valid for positive quantities,
\[\sqrt[n]{(a_1 + b_1)(a_2 + b_2)\cdots(a_n + b_n)} \geq \sqrt[n]{a_1a_2\cdots a_n} + \sqrt[n]{b_1b_2\cdots b_n},\]
in which the equality sign holds only if \(a_1 : a_2 : \cdots : a_n = b_1 : b_2 : \cdots : b_n\) or \(a_\lambda = b_\lambda = 0\). The inequality follows when the formula of \textsc{Hölder} (\emph{Göttinger Nachr. 1889}) and \textsc{Jensen} (\emph{Acta math.} vol. 30) is applied to the convex function \(l(1 + e^x)\).

\textsc{Minkowski} (\emph{Volumen und Oberfläche \textup{[Volume and Surface Area]}, Math. Ann. vol. 57}; \emph{Werke, vol. II,} cited here as Mk.) extended the applicability of those two exceedingly fruitful theorems still further by introducing the notion of the \emph{mixed area} of two ovals (cf. Mk. p. 125). The first then reads \(M^2 \geq FF'\). Here \(F\) and \(F'\) are the areas of two ovals lying in one plane or in two parallel planes, and \(M\) is their mixed area. The second theorem, for which \textsc{Minkowski} gave a more rigorous proof, says that \(M^2 = FF'\) can hold only if the two regions are \emph{homothetic}.

Mr. \textsc{Blaschke} gives a new elementary proof of these theorems in \emph{Beweise zu Sätzen von \textsc{Brunn} und \textsc{Minkowski} über die Minimaleigenschaft des Kreises \textup{[Proofs of Theorems of Brunn and Minkowski on the Minimal Property of the Circle]}, Jahresbericht der deutschen Mathematiker-Vereinigung, vol. 23}; it rests on approximating curves by circumscribed polygons. He rightly observes there that \textsc{Minkowski}'s proof of the second theorem is \NFolio{F87}{388}hard to take in as a whole. The more rigorous proof that Mr. \textsc{Brunn} developed for the second theorem (\emph{Exakte Grundlagen für eine Theorie der Ovale \textup{[Exact Foundations for a Theory of Ovals]}, Sitzungsber. der Bayer. Akad. 1894, vol. 24}) is just as opaque. I have now succeeded in replacing these proofs by an exceedingly simple and visual argument. Its starting point is the initially odd-looking idea of calculating the area between the given oval and a triangle circumscribed about it. The point is that for this area \(F\) and the corresponding area \(F'\), we have \(M^2 \leq FF'\), whereas for the two corresponding tangent triangles \(M^2 = FF'\).

To prove \textsc{Minkowski}'s theorem for two \(n\)-gons with sides in the same directions, Mr. \textsc{Blaschke} uses the quadrilateral as his elementary figure, evidently guided by the thought that two triangles with sides in the same directions are always similar, so that for them \(M^2 = FF'\) always holds, and only with two quadrilaterals with sides in the same directions can we have \(M^2 > FF'\).

But I have noticed that one can manage with the triangle as the elementary figure after all: one need only work with the form \(Fx^2 + 2Mxy + F'y^2\), which is linear in \(F\), \(F'\), and \(M\), and not start out with its determinant, which is quadratic in these quantities. The derivation then becomes almost trivial. There is no need to start (by invoking a theorem of \textsc{Weierstrass}) from the existence of a maximum of \(F'\) for given \(F\) and \(M\), and one dispenses with the somewhat contrived construction on pp. 220 and 221. Moreover, putting the \(n\)-gon together out of triangles gives a complete view of the algebraic side of the derivation, and we see this: The area of a variable \(n\)-gon whose sides are parallel to those of a fixed \(n\)-gon is a quadratic function of rank \(n - 2\) of the distances of the sides from a fixed point. If the fixed \(n\)-gon is convex, this function has index of inertia 1.

\Head{\SecMark{F87-h6929}{I. Ovals}I. Ovals.}
\Head{\SecMark{F87-s1}{§ 1}§ 1.}
Let \(P\) and \(P'\) be two points and \(x\) and \(y\) two numbers with \(x + y = 1\). By \(xP + yP'\) I mean the point \(P''\) that divides the segment \(PP'\) in the ratio
\[\frac{PP''}{P''P'} = \frac{y}{x}.\]
If \(g\) and \(g'\) are two parallel lines (or planes), let \(xg + yg'\) be the line (or plane) \(g''\) lying in the plane \((g, g')\) and parallel to them, which divides the distance between them in the ratio \(y : x\) and is thus traced out by \(P''\) as \(P\) moves on \(g\) and \(P'\) on \(g'\). \NFolio{F87}{389}If \(\mathfrak{K}\) and \(\mathfrak{K}'\) are two regions lying in one plane or in two parallel planes, let \(x\mathfrak{K} + y\mathfrak{K}'\) be the region \(\mathfrak{K}''\) traced out by the point \(P''\) as \(P\) ranges over the points of \(\mathfrak{K}\) and \(P'\) over those of \(\mathfrak{K}'\). If \(\mathfrak{K}\) and \(\mathfrak{K}'\) are ovals, that is, bounded convex regions, then \(\mathfrak{K}''\) is also an oval.

The boundary \(\mathfrak{P}\) of a region \(\mathfrak{K}\) is traversed in the positive sense when the interior of \(\mathfrak{K}\) is on the left. If \(\mathfrak{K}\) is an oval and \(t\) a tangent to \(\mathfrak{P}\), then \(\mathfrak{P}\) lies wholly on one side of \(t\), and the tangent \(t\) is traversed in the positive sense when \(\mathfrak{P}\) lies to the left of \(t\), that is, in the half-plane bounded by \(t\) on that side. I specify the direction of \(t\) by the angle \(\varphi\) that \(t\) makes with a fixed direction.

An oval can have several tangents at a point \(E\). The supporting lines at such a \emph{vertex} (their positive rays) fill out an angle. Except for the sides of the angle, I call them improper tangents.

In a given direction \(\varphi\), however, an oval has only one tangent \(t = t_\varphi\). Thus the tangents \(t_\varphi\) and \(t'_\varphi\) in the same direction to two ovals \(\mathfrak{P}\) and \(\mathfrak{P}'\) in one plane or in two parallel planes can be put in one-to-one correspondence. Their points of contact \(P\) and \(P'\) can likewise be matched, though these are not always uniquely determined.

If \(t\) has an \emph{edge} \(XY\) in common with \(\mathfrak{P}\), and \(t'\) has the edge \(X'Y'\) in common with \(\mathfrak{P}'\), then any point of \(XY\) can be matched with any point of \(X'Y'\). Likewise, all the points of an arc of \(\mathfrak{P}'\) may correspond to a vertex \(E\) of \(\mathfrak{P}\). I call the points of an edge \(XY\) improper points, except for \(X\) and \(Y\) themselves.

For any two corresponding tangents \(t\) and \(t'\), take the line \(t'' = xt + yt'\). I denote the curve enveloped by \(t''\) by \(\mathfrak{P}'' = x\mathfrak{P} + y\mathfrak{P}'\). It is the boundary of the region \(x\mathfrak{K} + y\mathfrak{K}'\) if and only if \(x\) and \(y\) are positive. Under this assumption, which I make from now on, \(\mathfrak{P}''\) is therefore an oval. If we take \(t''\) to have the same direction as \(t\), then the region \(\mathfrak{K}''\) consists of the points common to the half-planes bounded by the lines \(t''\) so oriented. As is easy to see (Mk. p. 177), this region has \emph{every} one of the lines \(t''\) as a tangent (but cf. Mk. p. 107). From now on I will call \(\mathfrak{K}\) the region \(\mathfrak{P}\).

If \(\mathfrak{P}\) and \(\mathfrak{P}'\) lie in two different parallel planes \(\mathfrak{E}\) and \(\mathfrak{E}'\), then \(\mathfrak{P}'' = x\mathfrak{P} + y\mathfrak{P}'\) lies in the plane \(\mathfrak{E}'' = x\mathfrak{E} + y\mathfrak{E}'\), and is the intersection of \(\mathfrak{E}''\) with the surface enveloped by the planes \((t, t')\). Between \(\mathfrak{E}\) and \(\mathfrak{E}'\) this surface is the smallest convex surface (in surface area and volume) passing through \(\mathfrak{P}\) and \(\mathfrak{P}'\) (Br. III, 14, 15).

\NFolio{F87}{390}If \(u\), \(u'\), and \(u'' = xu + yu'\) are three other corresponding tangents of the ovals \(\mathfrak{P}\), \(\mathfrak{P}'\), and \(\mathfrak{P}''\), and \(V\) is the intersection of \(t\) and \(u\) and \(V'\) that of \(t'\) and \(u'\), then the point \(V'' = xV + yV'\) lies on both \(t''\) and \(u''\). If \(u = t_{(\varphi + d\varphi)}\), then \(P'' = xP + yP'\) is therefore the point of contact of \(t''\) when \(P\) and \(P'\) are the corresponding points of contact of \(t\) and \(t'\). Thus we get the points of \(\mathfrak{P}''\) by taking the point \(P'' = xP + yP'\) for any two corresponding points \(P\) and \(P'\) of \(\mathfrak{P}\) and \(\mathfrak{P}'\) (Mk. 25).

Three tangents to \(\mathfrak{P}\) form a triangle \(\mathfrak{Q}\) with vertices \(U\), \(V\), \(W\). The two regions \(\mathfrak{P}\) and \(\mathfrak{Q}\) either have no piece of area in common or \(\mathfrak{P}\) lies entirely inside \(\mathfrak{Q}\). I call \(\mathfrak{Q}\) an \emph{adjoining} or a \emph{circumscribed} triangle, according to the case, and in the latter case also a \emph{cap triangle}. Let the (positive) lengths of the sides of \(\mathfrak{Q}\) be \(u\), \(v\), \(w\). I use analogous notation for the corresponding triangles \(\mathfrak{Q}'\) and \(\mathfrak{Q}''\) in \(\mathfrak{E}'\) and \(\mathfrak{E}''\). Since the corresponding sides of these triangles are parallel, the triangles are homothetic, that is, one can be carried into the other by dilation or translation. The three lines \(UU'U''\), \(VV'V''\), \(WW'W''\) meet at a point, the center of similitude
\[S = \frac{uU' - u'U}{u - u'} = \frac{uV' - u'V}{u - u'} = \frac{vU' - v'U}{v - v'},\]
and \(u'' = xu + yu'\).

\Head{\SecMark{F87-s2}{§ 2}§ 2.}
If \(\mathfrak{Q}\) is a fixed cap triangle of \(\mathfrak{P}\), let the tangent to \(\mathfrak{P}\) at \(P\) (the positive ray) meet the boundary of \(\mathfrak{Q}\) at \(Q\). I then call the (positive) segment \(PQ = t = t(\varphi)\) the length of the tangent. If \(PR = t(\varphi + d\varphi)\), then \(\frac{1}{2}t^2d\varphi\) is the area of triangle \(PQR\). Consequently,
\[\frac{1}{2}\int t^2d\varphi = G - F,\]
where \(G\) and \(F\) are the areas of \(\mathfrak{Q}\) and \(\mathfrak{P}\). The integral runs from 0 to \(2\pi\).

To the tangent triangle \(PQR\) of \(\mathfrak{P}\) there correspond the triangles \(P'Q'R'\) and \(P''Q''R''\) for \(\mathfrak{P}'\) and \(\mathfrak{P}''\). If \(P\) lies between the points of contact \(A\) and \(C\) of \(VW\) and \(VU\), then \(t\) meets the side \(VW\). Then \(P'\) lies between \(A'\) and \(C'\), so \(t'\) meets the side \(V'W'\). Therefore \(t'' = xt + yt'\) and
\[G'' - F'' = \frac{1}{2}\int(xt + yt')^2d\varphi.\]
\NFolio{F87}{391}Now \(2G = uv\sin\gamma\) and \(2G'' = (ux + u'y)(vx + v'y)\sin\gamma\), so, since \(u : u' = v : v'\),
\[G'' = (cx + c'y)^2, \tag{1.}\]
where \(c\) and \(c'\) are positive and
\[G = c^2, \quad G' = c'^2.\tag{2.}\]
% the drawing on p. 391 of the paper of 1915, redrawn after the print
\begin{tikzpicture}[x=.0098cm,y=-.0098cm,line width=.45pt,font=\itshape\small,color=Ink]
\draw (232,60) -- (68,566) -- (1073,566) -- cycle;
\draw (470,566) .. controls (546,566) and (612,532) .. (628,458) .. controls (643,390) and (573,265) .. (470,203.2)
 .. controls (419,172) and (365,158) .. (305,158) .. controls (245,158) and (189,193) .. (172,245.2)
 .. controls (158,288) and (179,356) .. (212,418) .. controls (262,514) and (355,566) .. (470,566);
\draw (200.2,158) -- (305,158); \draw (660,317.5) -- (628,458);
\draw (212,418) -- (290,566); \draw (223,438) -- (310,566);
\draw[->] (115,283) -- (93,352); \draw[->] (207,462) -- (228,507); \draw[->] (313,484) -- (354,515); \draw[->] (474,240) .. controls (463,224) and (450,216) .. (433,209);
\node[above] at (235,58) {U}; \node[below left,inner sep=2pt] at (66,570) {V}; \node[right] at (1073,562) {W};
\node[below] at (276,568) {Q}; \node[below] at (322,568) {R}; \node[below] at (472,568) {A};
\node[above right,inner sep=1.5pt] at (472,200) {B}; \node[left] at (166,243) {C}; \node[above right,inner sep=1pt] at (217,418) {P};
\end{tikzpicture}%

The quadratic form\FA{q-F87-2-3}
\[F''(x, y) = (cx + c'y)^2 - \frac{1}{2}\int(xt + yt')^2d\varphi = Fx^2 + 2Mxy + F'y^2\tag{3.}\]
is equal to the area \(F''\) of the region \(\mathfrak{P}''\) when \(x\) and \(y\) are positive quantities whose sum is 1. This completely determines its coefficients\FA{q-F87-2-4}
\[F = c^2 - \frac{1}{2}\int t^2d\varphi, \quad F' = c'^2 - \frac{1}{2}\int t'^2d\varphi, \quad M = cc' - \frac{1}{2}\int tt'd\varphi.\tag{4.}\]
The form itself, however, is defined by equation \Go{en-q-F87-2-3}{(3.)} for arbitrary values of \(x\) and \(y\), but no longer has the same geometric meaning for those values.

The quantity \(M = M(\mathfrak{P}, \mathfrak{P}')\) defined in this way is called the \emph{mixed area} of \(\mathfrak{P}\) and \(\mathfrak{P}'\). Formula \Go{en-q-F87-2-4}{(4.)} for \(M\) shows that \(M\) remains unchanged under every translation of \(\mathfrak{P}\), even a translation to another plane, but does not necessarily remain unchanged under rotation, as \(F = M(\mathfrak{P}, \mathfrak{P})\) does.

Since \(F\) and \(F'\) are positive, \(F''(x, y)\) can take positive values. For\FA{q-F87-2-5}
\[-\frac{y}{x} = \frac{c}{c'} = \frac{u}{u'} = \frac{v}{v'} = \frac{w}{w'}\tag{5.}\]
\NFolio{F87}{392}the form \(F''\) is negative, except when the integral vanishes for this value, so that \(F''(c', -c) = 0\) as well. Thus \(F''(x, y)\) is an indefinite form, its determinant is negative, and
\[M^2 \geq FF'. \tag{6.}\]
If \(M^2 = FF'\), the expressions for \(G''\) and \(F''\) must both vanish at the value \Go{en-q-F87-2-5}{(5.)}; in fact the form \(F''\) vanishes to second order, since its determinant is zero. The ratio \(c : c' = \sqrt{F} : \sqrt{F'}\) therefore depends only on \(\mathfrak{P}\) and \(\mathfrak{P}'\), not on the choice of cap triangle.

Dilate \(\mathfrak{P}'\) to form the oval \(\mathfrak{R} = \frac{c}{c'}\mathfrak{P}'\), homothetic to \(\mathfrak{P}'\). Then any two corresponding circumscribed triangles of \(\mathfrak{P}\) and \(\mathfrak{R}\) are congruent. Each of two corresponding cap quadrilaterals contains two circumscribed triangles (formed by three of the sides) and two adjoining triangles. The congruence of the corresponding circumscribed triangles implies that of the adjoining triangles.

If we translate the triangle \(UVW\) to coincide with the corresponding triangle about \(\mathfrak{R}\), any two corresponding tangents coincide, and consequently \(\mathfrak{P}\) and \(\mathfrak{P}'\) are homothetic. The lines joining any two corresponding proper points \(P\) and \(P'\) all pass through the center of similitude
\[S = \frac{cP' - c'P}{c - c'},\]
and the curve
\[\frac{c\mathfrak{P}' - c'\mathfrak{P}}{c - c'}\]
reduces to a point. Conversely, if \(\mathfrak{P}\) and \(\mathfrak{P}'\) are homothetic, then \(M^2 = FF'\).

I. \emph{If \(F\) and \(F'\) are the areas of two ovals \(\mathfrak{P}\) and \(\mathfrak{P}'\), and \(M\) is their mixed area, then \(M^2 \geq FF'\), with \(M^2 = FF'\) if and only if \(\mathfrak{P}\) and \(\mathfrak{P}'\) are homothetic.}

By the inequality \(F''(c', -c) \leq 0\), or
\[2\sqrt{GG'}M \geq FG' + F'G\tag{7.}\]
we have \(M > 0\) and hence (Br.)
\[\sqrt{F''} \geq x\sqrt{F} + y\sqrt{F'}. \tag{8.}\]

The inequality\FA{q-F87-2-9}
\[2\sqrt{GG'}(M - \sqrt{FF'}) \geq (\sqrt{FG'} - \sqrt{F'G})^2\tag{9.}\]
further shows that \(M \geq \sqrt{FF'}\) and that \(M^2 = FF'\) only if \(G : G' = F : F'\) for any two corresponding cap \NFolio{F87}{393}triangles. But this, as shown above, is possible only if \(\mathfrak{P}\) and \(\mathfrak{P}'\) are homothetic. If they are not, we can apply the arguments in Mk. 23 and 26 (at the end) to inequality \Go{en-q-F87-2-9}{(9.)}, and so also dispose of the case in which \(\mathfrak{P}\) and \(\mathfrak{P}'\) are not made up of pieces of analytic curves. (Cf. also H. A. \textsc{Schwarz}, \emph{Math. Abh. II, p. 339.})

\Head{\SecMark{F87-s3}{§ 3}§ 3.}
If \(\mathfrak{P}_1\), \(\mathfrak{P}_2, \cdots \mathfrak{P}_n\) are \(n\) ovals in parallel planes, and \(x_1\), \(x_2, \cdots x_n\) are positive quantities whose sum is 1, then for the area \(F\) of the oval \(\mathfrak{P} = x_1\mathfrak{P}_1 + x_2\mathfrak{P}_2 + \cdots + x_n\mathfrak{P}_n\) we find in the same way as above that
\[F = (c_1x_1 + \cdots + c_nx_n)^2 - \frac{1}{2}\int(x_1t_1 + \cdots + x_nt_n)^2d\varphi = h^2 - G. \tag{1.}\]
If
\[F = \sum a_{\varkappa\lambda}x_\varkappa x_\lambda, \quad G = \sum b_{\varkappa\lambda}x_\varkappa x_\lambda, \quad h = \sum c_\lambda x_\lambda,\]
then the coefficients
\[a_{\varkappa\lambda} = M(\mathfrak{P}_\varkappa, \mathfrak{P}_\lambda)\]
of the quadratic form \(F\) are all positive, as are those of the linear form \(h\), in which
\[c_\varkappa c_\lambda = M(\mathfrak{Q}_\varkappa, \mathfrak{Q}_\lambda).\]
Finally, \(G\) is a nonnegative form whose coefficients
\[b_{\varkappa\lambda} = c_\varkappa c_\lambda - a_{\varkappa\lambda} = \frac{1}{2}\int t_\varkappa t_\lambda d\varphi\]
are likewise all positive. If \(s\) is the rank of the form \(G\), it can be transformed into \(y_1^2 + y_2^2 + \cdots + y_s^2\), where \(y_1,\penalty300  y_2,\penalty300  \cdots y_s\) are independent linear functions of \(x_1\), \(x_2, \cdots x_n\).

If \(y_0\) is a variable independent of these, then \(F\) is contained in the form \(y_0^2 - y_1^2 - \cdots - y_s^2\). Now the law of inertia of quadratic forms, in its most general form, reads:

\emph{Let a real quadratic form \(H\) be decomposable into \(p + q\) squares of independent real linear functions, of which \(p\) are positive and \(q\) negative. For another form \(H'\), let \(p'\) and \(q'\) have the same meaning. If \(H'\) is contained in \(H\), then \(p \geq p'\) and \(q \geq q'\). If \(H\) and \(H'\) are contained in one another, then \(p = p'\) and \(q = q'\).}

Thus the index of inertia \(p\) of \(F\) can only be 1 or 0. In the latter case \(F\) would take only negative values. But since the coefficients of \(F\) are all positive, \(p = 1\). \textsc{Minkowski} (Mk. § 39) derives this result from the theorem:

\emph{Let \(F(x_1, \cdots x_n) = \sum a_{\varkappa\lambda}x_\varkappa x_\lambda\) be a real quadratic form that takes the positive value \(F'\) at \(x_1 = c_1, \cdots x_n = c_n\), and let \(M = \sum a_{\varkappa\lambda}c_\varkappa x_\lambda\). If \(M^2 \geq FF'\) always holds, then \(F\) has index of inertia} 1.

\NFolio{F87}{394}If a real quadratic form \(H\) is carried by a real linear substitution of determinant \(\pm 1\) into \(s_1y_1^2 + \cdots + s_ny_n^2\), then the determinant of \(H\) is
\[D = s_1s_2\cdots s_n.\]
Of the quantities \(s_1\), \(s_2\), \(\cdots s_n\), \(p\) are positive, \(q\) are negative, and \(n - p - q\) are zero. If \(D\) is nonzero, then \(n = p + q\), and \(D\) has sign \((-1)^q = (-1)^{n-p}\). Consequently, in every case,\FA{q-F87-3-2}
\[(-1)^{n-p}D = (-1)^qD \geq 0. \tag{2.}\]
For the form \(F\) this gives the result (Mk. § 39):

II. \emph{The quadratic form \(F = \sum M(\mathfrak{P}_\varkappa, \mathfrak{P}_\lambda)x_\varkappa x_\lambda\) has index of inertia} 1. \emph{If \(A\) is its determinant, then}\FA{q-F87-3-3}
\[(-1)^{n-1}A \geq 0. \tag{3.}\]

\Head{\SecMark{F87-s4}{§ 4}§ 4.}
I will now show that \(A = 0\) only if the two equations \(G = 0\) and \(h = 0\) can be satisfied by real values \(x_1 = a_1, \cdots x_n = a_n\) that are not all zero. Since \(G\) is a nonnegative form, \(G = 0\) can hold only at points where all the derivatives of \(G\) vanish as well. The conditions \(G = h = 0\) are thus identical with the equations
\[\frac{\partial F}{\partial x_1} = 0, \cdots \frac{\partial F}{\partial x_n} = 0, \quad h = 0.\tag{1.}\]
If \(r\) is the rank of \(F\), exactly \(r\) of the \(n\) derivatives of \(F\) are independent. If \(A = 0\), then \(r < n\). If \(r < n - 1\), then the number of independent equations among those \(n + 1\) homogeneous linear equations in \(n\) unknowns is less than \(n\), so they always have a solution. If \(r = n - 1\), then the minors \(A_{\varkappa\lambda}\) of \(A\) are not all zero, and since \(A = 0\), we have \(A_{\varkappa\lambda} = \pm a_\varkappa a_\lambda\). Here \(a_1, \cdots a_n\) are real values at which the \(n\) derivatives of \(F\) vanish. By setting \(x_\lambda = 0\) we get from \(F\) a form in \(n - 1\) variables contained in \(F\), which by the law of inertia and because \(a_{\varkappa\varkappa} > 0\) has index of inertia 1. Hence by \Go{en-q-F87-3-2}{(2.)} of \Go{en-F87-s3}{§ 3},
\[(-1)^nA_{\lambda\lambda} \geq 0, \quad A_{\varkappa\lambda} = (-1)^na_\varkappa a_\lambda.\]

Now
\[(-1)^nB = |-b_{\varkappa\lambda}| = |a_{\varkappa\lambda} - c_\varkappa c_\lambda| = A - \sum A_{\varkappa\lambda}c_\varkappa c_\lambda = 0 - (-1)^n\sum a_\varkappa a_\lambda c_\varkappa c_\lambda.\]
\NFolio{F87}{395}But since \(G\) is a nonnegative form, its determinant \(B \geq 0\). The equation
\[B = -\left(\sum c_\lambda a_\lambda\right)^2\]
therefore requires that \(0 = B\) and \(0 = \sum c_\lambda a_\lambda = h(a_1, \cdots a_n)\).

In a second proof, which gives a sharper view, I will assume less, namely only that\FA{q-F87-4-2}
\[\sum b_{\lambda\lambda} < \sum c_\lambda^2 = c\tag{2.}\]
and that \(G\) is a nonnegative form; and I will prove more, namely that \emph{every} solution of the equations\FA{q-F87-4-3}
\[\frac{\partial F}{\partial x_1} = 0, \cdots \frac{\partial F}{\partial x_n} = 0\tag{3.}\]
also satisfies the equation \(h = 0\).

I first consider the case in which \(b_{\varkappa\lambda} = 0\) whenever \(\varkappa\) differs from \(\lambda\), so that \(G = \sum b_\lambda x_\lambda^2\), with \(b_\lambda \geq 0\). Then equations \Go{en-q-F87-4-3}{(3.)} read
\[b_\lambda x_\lambda = hc_\lambda.\]
Therefore
\[\sum b_\lambda x_\lambda^2 = h^2, \quad \sum b_\lambda^2x_\lambda^2 = ch^2, \quad \sum b_\lambda(c - b_\lambda)x_\lambda^2 = 0.\]
But in the last sum no term is negative, since \(c > \sum b_\lambda \geq b_\lambda\). Consequently,
\[b_\lambda x_\lambda = 0, \quad hc_\lambda = 0, \quad h = 0,\]
because by \Go{en-q-F87-4-2}{(2.)}, \(c > \sum b_\lambda \geq 0\).

The general case can be reduced to the special case \(b_{\varkappa\lambda} = 0\) by a real orthogonal substitution. Such a substitution transforms the nonnegative form \(G\) into \(\sum b_\lambda y_\lambda^2\). If \(h = \sum c_\lambda x_\lambda = \sum d_\lambda y_\lambda\) under this substitution, then \(\sum d_\lambda^2 = \sum c_\lambda^2 = c\). The quantities \(b_\lambda\) \((\geq 0)\) are the roots of the equation \(|b_{\varkappa\lambda} - se_{\varkappa\lambda}| = 0\). Therefore \(\sum b_\lambda = \sum b_{\lambda\lambda} < c\).

If \(\sum c_\lambda a_\lambda = 0\), the quantities \(a_\lambda\) cannot all have the same sign. Suppose, for example, that \(a_1, \cdots a_m\) are positive and \(a_{m+1}, \cdots a_n\) negative, and that
\[\begin{gathered} a_1 + \cdots + a_m = a, \quad a_{m+1} + \cdots + a_n = a' \\ \frac{1}{a}(a_1\mathfrak{P}_1 + \cdots + a_m\mathfrak{P}_m) = \mathfrak{P}, \quad \frac{1}{a'}(a_{m+1}\mathfrak{P}_{m+1} + \cdots + a_n\mathfrak{P}_n) = \mathfrak{P}'. \end{gathered}\]
If then \(x + y = 1\), \(x \geq 0\), \(y \geq 0\), the area of the region \(x\mathfrak{P} + y\mathfrak{P}'\) \NFolio{F87}{396}is
\[\begin{gathered} \left((a_1c_1 + \cdots + a_mc_m)\frac{x}{a} + (a_{m+1}c_{m+1} + \cdots + a_nc_n)\frac{y}{a'}\right)^2 \\ -\frac{1}{2}\int\left((a_1t_1 + \cdots + a_mt_m)\frac{x}{a} + (a_{m+1}t_{m+1} + \cdots + a_nt_n)\frac{y}{a'}\right)^2d\varphi \\ = h_0(x, y)^2 - G_0(x, y). \end{gathered}\]
The nonnegative forms \(h_0^2\) and \(G_0\) vanish for \(x = a\), \(y = a'\). Hence, as shown above, \(\mathfrak{P}\) and \(\mathfrak{P}'\) must be homothetic. Thus
\[(-1)^{n-1}|M(\mathfrak{P}_\varkappa, \mathfrak{P}_\lambda)| \geq 0, \tag{4.}\]
with equality if and only if among the curves \(x_1\mathfrak{P}_1 + \cdots + x_n\mathfrak{P}_n\) \((x_1 + \cdots + x_n = 1,\penalty300  x_1 \geq 0,\penalty300  \cdots x_n \geq 0)\) there are two homothetic (or identical) curves corresponding to different (positive) values of \(x_1, \cdots x_n\). If we allow negative values for \(x_1, \cdots x_n\) as well, we can also say that one of the curves \(x_1\mathfrak{P}_1 + \cdots + x_n\mathfrak{P}_n\) reduces to a point \(S\), the center of similitude of \(\mathfrak{P}\) and \(\mathfrak{P}'\), which may also lie at infinity.

\Head{\SecMark{F87-s5}{§ 5}§ 5.}
If \(\mathfrak{P}'\) is the unit circle, then \(2M(\mathfrak{P}, \mathfrak{P}') = l\) is the perimeter of \(\mathfrak{P}\) (Mk. § 28). For if \(\xi\), \(\eta\) are the rectangular coordinates of \(P\), and \(\xi'\), \(\eta'\) those of \(P'\), then \(x\xi + y\xi'\), \(x\eta + y\eta'\) are those of \(xP + yP'\). Now
\[2F = \int(\xi d\eta - \eta d\xi),\]
with the integral taken over \(\mathfrak{P}\). Take as the independent variable the angle \(\varphi\) of the tangent with the positive axis of ordinates. Applying this formula to \(x\mathfrak{P} + y\mathfrak{P}'\) gives\FA{q-F87-5-1}
\[2M = \int(\xi d\eta' - \eta d\xi') = \int(\xi'd\eta - \eta'd\xi). \tag{1.}\]
The two integrals are equal, since (Mk. § 18) their difference is
\[\int d(\xi\eta' - \eta\xi') = 0.\]
Now if \(\mathfrak{P}'\) is the circle of radius 1 centered at the origin, then
\[\xi' = \cos\varphi, \quad \eta' = \sin\varphi, \quad d\xi = -\sin\varphi ds, \quad d\eta = \cos\varphi ds\]
and hence by the second formula in \Go{en-q-F87-5-1}{(1.)},
\[2M = \int ds = l.\]

For \(n = 3\), \Go{en-q-F87-3-3}{(3.)} of \Go{en-F87-s3}{§ 3} gives\FA{q-F87-5-2}
\[a_{11}a_{23}^2 - 2a_{12}a_{23}a_{13} + a_{22}a_{13}^2 \leq a_{33}(a_{11}a_{22} - a_{12}^2) \leq 0. \tag{2.}\]

Hence the expression on the left vanishes if and only if \(\mathfrak{P}_1\) and \(\mathfrak{P}_2\) are homothetic. For if \(a_{12} = \sqrt{a_{11}a_{22}}\), it \NFolio{F87}{397}becomes equal to \((a_{23}\sqrt{a_{11}} - a_{13}\sqrt{a_{22}})^2 \geq 0\), hence \(= 0\), since it is always \(\leq 0\). Thus every oval \(\mathfrak{P}_3\) gives a system of values \(y : x = -a_{13} : a_{23}\) for which \(a_{11}x^2 + 2a_{12}xy + a_{22}y^2 \leq 0\).

If, for example, \(\mathfrak{Q}\) is a (straight) segment of length \(k\), then
\[M(\mathfrak{P}, \mathfrak{Q}) = \frac{1}{2}kl, \tag{3.}\]
where \(l\) is the distance between the two tangents to \(\mathfrak{P}\) parallel to \(k\). Therefore\FA{q-F87-5-4}
\[Fl'^2 - 2Ml'l + F'l^2 \leq 0, \tag{4.}\]
with equality only if \(\mathfrak{P}\) and \(\mathfrak{P}'\) are homothetic. By \Go{en-q-F87-2-5}{(5.)} of \Go{en-F87-s2}{§ 2} this inequality holds generally if \(l\) is a side of a circumscribed (but not an adjoining) tangent triangle of \(\mathfrak{P}\) (and \(l'\) the corresponding segment for \(\mathfrak{P}'\)). Also, \(l(= u + v + w)\) can be the perimeter of a tangent triangle \(\mathfrak{Q}\), or \(l = \sqrt{G}\).

If \(\mathfrak{P}_3\) is the unit circle, then \(2a_{13}\) and \(2a_{23}\) are the perimeters of \(\mathfrak{P}_1\) and \(\mathfrak{P}_2\). Thus \(l\) in \Go{en-q-F87-5-4}{(4.)} can also be the perimeter of \(\mathfrak{P}\). Mr. I. \textsc{Schur} communicated to me this simple derivation of an inequality that follows from Mr. \textsc{Blaschke}'s formulas (54.) and (55.).

Finally, \(l\) can also be the perimeter or the square root of the area of any \emph{cap} \(\mathfrak{Q}\) of \(\mathfrak{P}\). This is what \textsc{Minkowski} calls a bounded region enclosing \(\mathfrak{P}\) if every proper tangent of \(\mathfrak{Q}\) is also a tangent of \(\mathfrak{P}\).

For if \(F\) and \(G\) are the areas of \(\mathfrak{P}\) and \(\mathfrak{Q}\), and \(t\) is the segment of a tangent to \(\mathfrak{P}\) from its point of contact to its intersection \(Q\) with \(\mathfrak{Q}\), then
\[G - F = \frac{1}{2}\int t^2d\varphi.\]
If \(\mathfrak{P} = x_1\mathfrak{P}_1 + \cdots + x_n\mathfrak{P}_n\), then also \(\mathfrak{Q} = x_1\mathfrak{Q}_1 + \cdots + x_n\mathfrak{Q}_n\), and
\[F(x_1, \cdots x_n) = G(x_1, \cdots x_n) - \frac{1}{2}\int(t_1x_1 + \cdots + t_nx_n)^2d\varphi, \tag{5.}\]
and every solution of the equations \(\frac{\partial F}{\partial x_\lambda} = 0\) also satisfies the equations \(\frac{\partial G}{\partial x_\lambda} = 0\). If \(n = 2\) and \(l_1\) and \(l_2\) are the perimeters of \(\mathfrak{Q}_1\) and \(\mathfrak{Q}_2\), then by \Go{en-q-F87-5-4}{(4.)}, \(G(l_2, -l_1) \leq 0\), and consequently \(F(l_2, -l_1) \leq 0\) as well.

Formula \Go{en-q-F87-2-9}{(9.)} of \Go{en-F87-s2}{§ 2} makes both of Mr. \textsc{Brunn}'s theorems immediately evident. Of his arguments, only the proof of the first theorem can be called elementary and clear. It is therefore \NFolio{F87}{398}particularly interesting that, as Mr. I. \textsc{Schur} observes, that formula can be derived directly from the first theorem, so that the proof of the second theorem can be reduced to that of the first.

For if \(\mathfrak{Q}\) is a cap of \(\mathfrak{P}\) and \(\mathfrak{Q}'\) the corresponding cap of \(\mathfrak{P}'\), then, as is easy to see (Mk. p. 224; \textsc{Blaschke}, p. 221),
\[M(\mathfrak{P}, \mathfrak{Q}') = M(\mathfrak{Q}, \mathfrak{Q}').\]
If \(\mathfrak{Q}\) is a triangle and \(G\) and \(G'\) are the areas of \(\mathfrak{Q}\) and \(\mathfrak{Q}'\), then \(M(\mathfrak{Q}, \mathfrak{Q}') = \sqrt{GG'}\). Thus if in formula \Go{en-q-F87-5-2}{(2.)}, which can be derived by the method of Mk. p. 260, we choose the triangle \(\mathfrak{Q}\) for \(\mathfrak{P}_3\), then \(a_{13} = a_{33} = G\) and \(a_{23} = \sqrt{GG'}\), and the formula becomes inequality \Go{en-q-F87-2-9}{(9.)} of \Go{en-F87-s2}{§ 2}. In fact we get it in the stronger form
\[(2\sqrt{GG'} - \sqrt{FF'} - M)(M - \sqrt{FF'}) \geq (\sqrt{FG'} - \sqrt{F'G})^2. \tag{6.}\]

A similar observation can be made about \textsc{Steiner}'s ingenious but much contested proofs concerning the circle. By Mr. \textsc{Brunn}'s first theorem, \(l^2 \geq 4\pi F\) if \(l\) is the perimeter and \(F\) the area of a region \(\mathfrak{P}\). Now if \(\mathfrak{P}\) is not a circle, we cannot have \(l^2 = 4\pi F\). For otherwise, by \textsc{Steiner}, we could construct a region \(\mathfrak{P}'\) for which \(l = l'\) and \(F < F'\), and thus \(l'^2 < 4\pi F'\).

\Head{\SecMark{F87-h6977}{II. Polygons}II. Polygons.}
\Head{\SecMark{F87-s6}{§ 6}§ 6.}
The positive direction \(\varrho\) on an oriented line is defined by two distinct points \(AB\) in that order. The positive sense of rotation of an oriented plane is defined by three noncollinear points \(ABC\) in that order, or by two directions \(\varrho\sigma\) that are neither the same nor opposite. The sense of rotation is
\[ABC = AB, AC = BCA = BC, BA = CAB = CA, CB.\]

In an oriented plane let a point \(O\) and \(n\) oriented lines \(\varrho_1,\penalty300  \varrho_2,\penalty300  \cdots \varrho_n\) through \(O\) be given. I call such a figure a \emph{star of axes}. To specify it, we need its \emph{center} \(O\), the \(n\) directions, and the \emph{cyclic order}, chosen arbitrarily but fixed, in which they are labeled \(\varrho_1,\penalty300  \varrho_2,\penalty300  \cdots \varrho_n\). I assume that two consecutive directions \(\varrho_\varkappa\) and \(\varrho_{\varkappa+1}\) are neither the same nor opposite. Stars that differ only in the position of \(O\) are said to be \emph{oriented in the same direction}.

Now if \(n\) numbers (\emph{coordinates}) \(h_1\), \(h_2, \cdots h_n\) are given, they determine an \(n\)-gon \(ABCDE\cdots\) as follows. Lay off the segment \(|h_\varkappa|\) on the ray \(\varrho_\varkappa\) or on the opposite ray, according as \(h_\varkappa\) is positive or negative. Through the endpoint \(H_\varkappa\) draw \NFolio{F87}{399}a perpendicular to \(\varrho_\varkappa\), and give it a direction \(\sigma_\varkappa\) such that \(\varrho_\varkappa\sigma_\varkappa\) defines the positive sense of rotation of the plane. If \(\sigma_1\) and \(\sigma_2\) meet at \(B\), \(\sigma_2\) and \(\sigma_3\) at \(C\), \(\cdots\), and \(\sigma_n\) and \(\sigma_1\) at \(A\), then in the polygon \(ABCD\cdots\) I denote the side \(AB\) by \(s_1\), \(BC\) by \(s_2\), \(\cdots\), with \(s_1\) given a positive or negative sign according as the direction \(AB\) is the same as or opposite to the direction \(\sigma_1\). The \(n\) sides \(s_\varkappa\) are completely determined by the \(n\) coordinates \(h_\varkappa\), as is the area \(F_n = F\) of the polygon \(\mathfrak{P}_n = \mathfrak{P}\). The expression
\[2F = \sum h_\varkappa s_\varkappa\tag{1.}\]
is independent of the position of \(O\). Conversely, we can start with the sides \(s_\varkappa\) of a given \(n\)-gon \(\mathfrak{P}_n\), lying on \(n\) arbitrarily oriented lines \(\sigma_\varkappa\), and construct the corresponding star of axes using any center \(O\). If, as will usually be the case below, \(\mathfrak{P}\) is a convex polygon traversed in the positive sense with positive sides, and we choose \(O\) in the interior of \(\mathfrak{P}\), then the positive rays \(\varrho_1,\penalty300  \varrho_2,\penalty300  \cdots \varrho_n\) follow one another in their natural order, the angle \(\varrho_\varkappa\varrho_{\varkappa+1}\) lies between 0 and \(\pi\), and this angle contains no other ray.

Thus for a given star of axes, to each system of \(n\) coordinates \(h_\varkappa\) there corresponds a polygon \(\mathfrak{P}_n = \mathfrak{P}\), and to another system \(h'_\varkappa\) there corresponds a polygon \(\mathfrak{P}'_n = \mathfrak{P}'\) with sides \(s'_\varkappa\), \emph{oriented in the same direction} as \(\mathfrak{P}\). If \(x\) and \(y\) are two indeterminates, I denote the polygon corresponding to the coordinates \(xh_\varkappa + yh'_\varkappa\) by \(x\mathfrak{P} + y\mathfrak{P}'\). Its sides are \(xs_\varkappa + ys'_\varkappa\). If \(x + y = 1\), this polygon is independent of the position of \(O\). Otherwise the polygons \(x\mathfrak{P} + y\mathfrak{P}'\) corresponding to two different centers are congruent and can be carried into one another by translation. Their area is
\[2G_n(x, y) = \sum(h_\varkappa x + h'_\varkappa y)(s_\varkappa x + s'_\varkappa y) = 2(Fx^2 + 2Mxy + F'y^2). \tag{2.}\]
The quantity \(M = M(\mathfrak{P}, \mathfrak{P}')\) so defined, which is independent of \(O\), is called the \emph{mixed area of \(\mathfrak{P}\) and \(\mathfrak{P}'\)}.

\Head{\SecMark{F87-s7}{§ 7}§ 7.}
\textsc{Minkowski} calls the collection of all polygons \(x\mathfrak{P} + y\mathfrak{P}'\) a pencil of polygons; \(\mathfrak{P}\) and \(\mathfrak{P}'\) form a \emph{basis} of the pencil. Any two polygons \(\alpha\mathfrak{P} + \beta\mathfrak{P}'\) and \(\gamma\mathfrak{P} + \delta\mathfrak{P}'\) can also be taken as a basis, provided \(\alpha\delta - \beta\gamma\) is nonzero.

If \(\mathfrak{P}\) and \(\mathfrak{P}'\) are homothetic and congruent, then, provided \(x + y = 1\), \(x\mathfrak{P} + y\mathfrak{P}'\) is also congruent to them. Therefore
\[G(x, y) = Fx^2 + 2Mxy + F'y^2 = F = F(x + y)^2,\]
\NFolio{F87}{400}and hence \(M = F\). For convenience I set \(y = 1\) and denote \(G(x, y)\) by \(G_n(x) = G(x) = G_n = G\). If \(\mathfrak{P}\) and \(\mathfrak{P}'\) are homothetic but not congruent, they have a finite center of similitude. Choosing it for \(O\) gives \(h'_\varkappa = ch_\varkappa\), \(s'_\varkappa = cs_\varkappa\), and
\[2G = \sum h_\varkappa(x + c)s_\varkappa(x + c) = 2F(x + c)^2.\]
This also holds in the case of congruence, when \(c = 1\). I now prove the theorem:

\emph{If a pencil contains a convex polygon and its basis polygons are not homothetic, then \(G(x, y)\) is an indefinite form.}

We may assume that \(\mathfrak{P}\) is a convex polygon traversed in the positive sense, so that the area \(F\) of \(\mathfrak{P}\) is positive. It remains only to show that there are values of \(x\) for which
\[G_n(x) = F_nx^2 + 2M_nx + F'_n\]
is negative \((< 0)\). Since \(\mathfrak{P}\) and \(\mathfrak{P}'\) are not homothetic, \(n > 3\). If \(n = 4\) and \(\mathfrak{P}\) is a parallelogram, then
\[\begin{aligned} F &= c(h_1 + h_3)(h_2 + h_4), \\ G &= c(x(h_1 + h_3) + h'_1 + h'_3)(x(h_2 + h_4) + h'_2 + h'_4). \end{aligned}\]
Since \(h_1 + h_3 : h_2 + h_4 = h'_1 + h'_3 : h'_2 + h'_4\) does not hold, \(G\) is indefinite.

If we exclude the triangle and the parallelogram, there is always a side \(BC\) whose two adjacent interior angles have sum \(\beta + \gamma > \pi\). For if we always had \(\beta + \gamma \leq \pi\), we would have
\[2(n - 2)\pi = 2\sum\alpha = \sum(\beta + \gamma) \leq n\pi,\]
so that either \(n = 3\), or \(n = 4\) and then always \(\beta + \gamma = \pi\), making \(\mathfrak{P}\) a parallelogram.

Now if \(\beta + \gamma > \pi\), the extensions of \(AB\) and \(DC\) meet at a point \(L\) outside \(\mathfrak{P}_n\). The \((n - 1)\)-gon \(\mathfrak{P}_{n-1} = ALDE\cdots\) is convex and has coordinates \(h_1\), \(h_3, \cdots h_n\) with respect to the star \(\varrho_1\), \(\varrho_3, \cdots \varrho_n\). Its area \(F_{n-1}\) is positive. The same is true of the area \(F_3\) of the triangle \(\mathfrak{P}_3 = CBL\), whose coordinates with respect to the star \(\varrho_1\), \(\varrho_2\), \(\varrho_3\) are \(h_1\), \(h_2\), \(h_3\). If we make the same construction for \(\mathfrak{P}'_n\), then
\[F_n = F_{n-1} - F_3, \quad G_n = G_{n-1} - G_3.\]
Here \(G_3 = F_3(x + b)^2\) is a positive square.

If \(\mathfrak{P}_{n-1}\) and \(\mathfrak{P}'_{n-1}\) are homothetic, then \(G_{n-1} = F_{n-1}(x + a)^2\). But \(a = b\) does not hold, for otherwise \(\mathfrak{P}_n\) and \(\mathfrak{P}'_n\) would be homothetic as well. Hence
\[G_n(x) = F_{n-1}(x + a)^2 - F_3(x + b)^2\]
is negative for \(x = -a\). This settles the case \(n = 4\).

\NFolio{F87}{401}Let \(\mathfrak{P}_{n-1}\) and \(\mathfrak{P}'_{n-1}\) not be homothetic. We may assume that the assertion has already been proved for a pencil of \((n - 1)\)-gons. Then there are values of \(x\) for which \(G_{n-1}(x)\) is negative. For the same values,
\[G_n(x) = G_{n-1}(x) - F_3(x + b)^2\]
is also negative.

Any three sides of a polygon, no two of which are parallel, form a triangle \(\mathfrak{T}\). If \(\mathfrak{P}\) is convex, then either \(\mathfrak{P}\) lies entirely in \(\mathfrak{T}\), or \(\mathfrak{P}\) and \(\mathfrak{T}\) have no piece of area in common. Accordingly, I call \(\mathfrak{T}\) a circumscribed or an adjoining triangle. A convex polygon \(\mathfrak{P}\) can be represented in the form
\[\mathfrak{P} = \mathfrak{U} - \mathfrak{V}_1 - \mathfrak{V}_2 - \cdots - \mathfrak{V}_{n-3}\]
where \(\mathfrak{U}\) is a circumscribed triangle and \(\mathfrak{V}_1,\penalty300  \mathfrak{V}_2,\penalty300  \cdots \mathfrak{V}_{n-3}\) are adjoining triangles. The notation has nothing to do with that used in \Go{en-F87-s6}{§ 6}; it merely says that the areas of \(\mathfrak{V}_1\), \(\mathfrak{V}_2, \cdots \mathfrak{V}_{n-3}\) are taken away from the area of \(\mathfrak{U}\). Any circumscribed triangle can be chosen for \(\mathfrak{U}\). If \(s_1,\penalty300  s_2,\penalty300  \cdots s_n(s_{n+1} = s_1,\penalty300  \cdots)\) are the successive sides of \(\mathfrak{P}\), then the sides \(s_\varkappa,\penalty300  s_\lambda,\penalty300  s_\mu(\varkappa < \lambda < \mu)\) determine the triangle \(\mathfrak{T}_{\varkappa\lambda\mu}\). If this is a circumscribed triangle, then, as the figure shows at once,
\[\begin{aligned} \mathfrak{P} = \mathfrak{T}_{\varkappa,\lambda,\mu} &- \mathfrak{T}_{\varkappa,\varkappa+1,\lambda} - \mathfrak{T}_{\varkappa+1,\varkappa+2,\lambda} - \cdots - \mathfrak{T}_{\lambda-2,\lambda-1,\lambda} \\ &- \mathfrak{T}_{\lambda,\lambda+1,\mu} - \mathfrak{T}_{\lambda+1,\lambda+2,\mu} - \cdots - \mathfrak{T}_{\mu-2,\mu-1,\mu} \\ &- \mathfrak{T}_{\mu,\mu+1,\varkappa} - \mathfrak{T}_{\mu+1,\mu+2,\varkappa} - \cdots - \mathfrak{T}_{\varkappa-2,\varkappa-1,\varkappa}. \end{aligned}\]
This formula is identical with equation \Go{en-q-F87-2-3}{(3.)} of \Go{en-F87-s2}{§ 2}. If a side \(s_\varkappa\) can be chosen that is not parallel to any other, then there is a vertex \((\lambda, \lambda + 1)\) such that the parallel to \(s_\varkappa\) through it lies entirely outside \(\mathfrak{P}\). Then (\emph{\textsc{Moebius}, Bestimmung des Inhaltes eines Polyeders \textup{[Determination of the Volume of a Polyhedron]}, § 32, Werke, vol. II, p. 506})
\[\mathfrak{P} = \mathfrak{T}_{\varkappa,1,2} + \mathfrak{T}_{\varkappa,2,3} + \cdots + \mathfrak{T}_{\varkappa,n-1,n} + \mathfrak{T}_{\varkappa,n,1}.\]
Among these triangles \(\mathfrak{T}_{\varkappa,\lambda,\lambda+1}\) is the only one that circumscribes \(\mathfrak{P}\). For the polar figure, in which it is not the sides but the vertices that are labeled \(1,\penalty300  2,\penalty300  \cdots n\), this is a well-known formula.

\Head{\SecMark{F87-h6993}{§ 7}§ 7.}
On two ovals \(\mathfrak{P}\) and \(\mathfrak{P}'\) we match any two points \(P\) and \(P'\) at which the tangents have the same direction. If \(P,\penalty300  Q,\penalty300  R,\penalty300  S,\penalty300  \cdots\) are \(n\) consecutive points of \(\mathfrak{P}\), and \(P',\penalty300  Q',\penalty300  R',\penalty300  S',\penalty300  \cdots\) are corresponding points of \(\mathfrak{P}'\), then the tangents at these points form two convex circumscribed \(n\)-gons \(\mathfrak{P}_n\) and \(\mathfrak{P}'_n\) oriented in the same direction. For these, \(M_n^2 \geq F_nF'_n\). If we let \(n\) increase without \NFolio{F87}{402}bound and the points \(P,\penalty300  Q,\penalty300  R,\penalty300  \cdots\) come infinitely close to one another, then passing to the limit gives \(M^2 \geq FF'\). For brevity I will not go into the slight modifications these arguments require when \(\mathfrak{P}\) has vertices or edges.

For polygons equality holds only if \(\mathfrak{P}_n\) and \(\mathfrak{P}'_n\) are similar. To prove the same for \(\mathfrak{P}\) and \(\mathfrak{P}'\), I choose the \(n\) points of contact \(PQRST\cdots\) of \(\mathfrak{P}_n = ABCDE\cdots\) so that they include the \(n - 1\) points of contact \(PRST\cdots\) of \(\mathfrak{P}_{n-1} = ALDE\cdots\). Conversely, \(\mathfrak{P}_{n-1}\) then arises from \(\mathfrak{P}_n\) by extending the sides \(AB\) and \(DC\) until they meet at \(L\). If \(\mathfrak{P}\) and \(\mathfrak{P}'\) are not homothetic when corresponding points \(P\) and \(P'\) are matched, then \(\mathfrak{P}_m\) and \(\mathfrak{P}'_m\) cannot be homothetic for every \(m\) either. If \(\mathfrak{P}_{n-1}\) and \(\mathfrak{P}'_{n-1}\) are not homothetic, then \(G_{n-1}(x)\) is indefinite, and there is a value \(x = a\) for which \(G_{n-1}(a) = -k_{n-1}\) is negative. By \Go{en-F87-s6}{§ 6},
\[G_n(x) = G_{n-1}(x) - F_3(x + b)^2,\]
where \(F_3\) is positive. Thus if \(G_n(a) = -k_n\), then \(k_n \geq k_{n-1}\). If \(F_m\), \(F'_m\), and \(M_m\) approach the limits \(F\), \(F'\), and \(M\) as \(m\) increases, then \(-k_m = F_ma^2 + 2M_ma + F'_m\) approaches the limit \(-k = Fa^2 + 2Ma + F' = G(a)\). Since \(k_{n-1} \leq k_n \leq k_{n+1} \leq \cdots\), we also have \(k \geq k_{n-1} > 0\). Consequently, the form \(G(x)\) is indefinite, and its discriminant is \(M^2 - FF' > 0\) and not \(= 0\).

\Head{\SecMark{F87-s8}{§ 8}§ 8.}
To give a fuller understanding of the proof just developed, I add the following remarks. In the expression for \(F_n = F\), the quantities \(h_1\), \(h_2, \cdots h_n\) are \(n\) independent variables. Between \(s_1\), \(s_2, \cdots s_n\), on the other hand, there are two linear relations, found by projecting the closed curve \(\mathfrak{P}_n\) onto two different directions. The sides \(s_\varkappa\) are linear combinations
\[s_\varkappa = \sum\limits_\lambda a_{\varkappa\lambda}h_\lambda = \frac{\partial F}{\partial h_\varkappa}\]
of the \(n\) coordinates \(h_\varkappa\), with \(a_{\varkappa\lambda} = a_{\lambda\varkappa}\). For in the quadrilateral \(OH_1BH_2\) the angles at \(H_1\) and \(H_2\) are right angles, and \(OH_1 = h_1\), \(OH_2 = h_2\). Projecting the broken line \(OH_2B\) onto \(\varrho_1\) gives\FA{q-F87-8-1}
\[h_1 = h_2\cos(\varrho_1\varrho_2) + BH_2\sin(\varrho_1\varrho_2)\tag{1.}\]
and likewise from the quadrilateral \(OH_2CH_3\) we get
\[h_3 = h_2\cos(\varrho_2\varrho_3) + H_2C\sin(\varrho_2\varrho_3).\]
\NFolio{F87}{403}Hence\FA{q-F87-8-2}
\[h_1 \sin(\varrho_2\varrho_3) + h_3 \sin(\varrho_1\varrho_2) = h_2 \sin(\varrho_1\varrho_3) + s_2 \sin(\varrho_1\varrho_2) \sin(\varrho_2\varrho_3). \tag{2.}\]

If we set
\[c_{\varkappa\lambda} = \sin(\varrho_\varkappa\varrho_\lambda)\]
and
\[a_{\varkappa\varkappa} = -\frac{c_{\varkappa-1,\varkappa+1}}{c_{\varkappa-1,\varkappa}c_{\varkappa,\varkappa+1}}, \quad a_{\varkappa,\varkappa-1} = \frac{1}{c_{\varkappa-1,\varkappa}}, \quad a_{\varkappa,\varkappa+1} = \frac{1}{c_{\varkappa,\varkappa+1}},\]
and in all other cases \(a_{\varkappa\lambda} = 0\), then
\[s_\varkappa = a_{\varkappa,\varkappa-1}h_{\varkappa-1} + a_{\varkappa\varkappa}h_\varkappa + a_{\varkappa,\varkappa+1}h_{\varkappa+1} = \sum\limits_\lambda a_{\varkappa\lambda}h_\lambda. \tag{3.}\]
Thus
\[2F = \sum\limits_{\varkappa,\lambda} a_{\varkappa\lambda}h_\varkappa h_\lambda, \tag{4.}\]
and since \(a_{\varkappa\lambda} = a_{\lambda\varkappa}\),\FA{q-F87-8-5}
\[2M = \sum\limits_{\varkappa,\lambda} a_{\varkappa\lambda}h_\varkappa h'_\lambda = \sum a_{\varkappa\lambda}h'_\varkappa h_\lambda = \sum h_\varkappa s'_\varkappa = \sum h'_\varkappa s_\varkappa. \tag{5.}\]

The formula \(dF = \sum s_\varkappa dh_\varkappa\) is also geometrically evident.

Conversely, if we move \(O\) to \(A\), we get \(h_1 = h_n = 0\), and by projecting the broken line \(s_1s_2\cdots s_{\lambda-1}\) onto \(\varrho_\lambda\) we get
\[\begin{aligned} h_\lambda &= c_{1\lambda}s_1 + c_{2\lambda}s_2 + \cdots + c_{\lambda-1,\lambda}s_{\lambda-1} \\ &= c_{\lambda,\lambda+1}s_{\lambda+1} + c_{\lambda,\lambda+2}s_{\lambda+2} + \cdots + c_{\lambda n}s_n. \end{aligned} \tag{6.}\]
Hence (\textsc{L'Huilier}, \emph{polygonométrie, VIII})
\[2F = \sum\limits_{\varkappa<\lambda} c_{\varkappa\lambda}s_\varkappa s_\lambda \qquad (\lambda = 2, 3, \cdots n - 1), \tag{7.}\]
where \(\lambda\) runs from 2 to \(n - 1\), or also from 2 to \(n\), and by \Go{en-q-F87-8-5}{(5.)},
\[2M = \sum\limits_{\varkappa<\lambda} c_{\varkappa\lambda}s_\varkappa s'_\lambda = \sum\limits_{\varkappa<\lambda} c_{\varkappa\lambda}s'_\varkappa s_\lambda. \tag{8.}\]
These formulas show that \(M\) remains unchanged under a translation of \(\mathfrak{P}\). Finally,
\[c_{12}s_2 + c_{13}s_3 + \cdots + c_{1n}s_n = 0, \quad c_{1n}s_1 + c_{2n}s_2 + \cdots + c_{n-1,n}s_{n-1} = 0.\]
All these formulas were developed by Mr. \textsc{Blaschke}, pp. 217--219.

For a triangle with angles \(\alpha\), \(\beta\), \(\gamma\), we have by \Go{en-q-F87-8-2}{(2.)},
\[2\sin\alpha\sin\beta\sin\gamma F_3 = (h_1\sin\alpha + h_2\sin\beta + h_3\sin\gamma)^2. \tag{9.}\]
In the formula
\[F_n = F_{n-1} - F_3\]
the term \(F_3\) is therefore a positive square of a linear function of \(h_1\), \(h_2\), \(h_3\) in which \(h_2\) occurs, and \(F_{n-1}\) is a quadratic function of \(h_1\), \(h_3, \cdots h_n\) \NFolio{F87}{404}in which \(h_2\) does not occur (cf. the formulas above for \(a_{\varkappa\lambda}\)). In the same way we can decompose \(F_{n-1}\) into \(F_{n-2}\) and a negative square, and thus by repeatedly applying that formula we can express the area \(F_n = F\) of a convex \(n\)-gon by \(n - 2\) squares of independent real linear functions of \(h_1\), \(h_2, \cdots h_n\), one with a positive sign and the other \(n - 3\) with negative signs. Its rank is therefore \(n - 2\), and its index of inertia 1. A form \(G(x, y)\) of rank 2 with positive coefficients contained in \(F(h_1,\penalty300  h_2,\penalty300  \cdots h_n)\) therefore likewise has index of inertia 1 and is consequently indefinite.

If, for example, \(n = 4\), then \(F_4\) can be made up of a positive and a negative square. Let \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) be the angles of the convex quadrilateral \(\mathfrak{P}_4 = ABCD\). Let the opposite sides \(AB = a\) and \(CD = c\) meet at \(P\), the opposite sides \(BC = b\) and \(DA = d\) at \(Q\), and finally the bisectors of the angles \(P\) and \(Q\) at \(O\). Then \(O\) is at the same distance \(OH_1 = OH_3 = h_1 = h_3 = p\) from \(a\) and \(c\), and at the same distance \(OH_2 = OH_4 = h_2 = h_4 = q\) from \(b\) and \(d\). In the quadrilateral \(OH_1BH_2\) we have by \Go{en-q-F87-8-1}{(1.)},
\[\begin{aligned} p &= -q\cos\beta + BH_2\sin\beta, \\ q &= -p\cos\beta + H_1B\sin\beta, \end{aligned}\]
and hence
\[\begin{aligned} H_1B + BH_2 &= (p + q)\frac{1 + \cos\beta}{\sin\beta} = (p + q)\cot\frac{\beta}{2} \\ H_1B - BH_2 &= -(p - q)\frac{1 - \cos\beta}{\sin\beta} = -(p - q)\operatorname{tg}\frac{\beta}{2}. \end{aligned}\]
Corresponding formulas hold for the quadrilaterals adjoining \(A\), \(C\), and \(D\). If we set
\[f = \cot\frac{\alpha}{2} + \cot\frac{\beta}{2} + \cot\frac{\gamma}{2} + \cot\frac{\delta}{2}, \quad g = \operatorname{tg}\frac{\alpha}{2} + \operatorname{tg}\frac{\beta}{2} + \operatorname{tg}\frac{\gamma}{2} + \operatorname{tg}\frac{\delta}{2},\]
then by addition we get
\[a + b + c + d = (p + q)f, \quad a - b + c - d = -(p - q)g.\]

Now
\[2F = p(a + c) + q(b + d), \quad 4F = (p + q)(a + b + c + d) + (p - q)(a - b + c - d)\]
and hence
\[4F = \frac{(a + b + c + d)^2}{f} - \frac{(a - b + c - d)^2}{g}, \tag{10.}\]
which expresses \(F\) as a positive and a negative square. This remarkable formula is the basis of Mr. \textsc{Blaschke}'s derivations.

\UnitStart{F88}{1}{1916. The Composition Series of a Group}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1916, pp.~542–547}
\NFolio{F88}{542}\ChapTitle{On the Composition Series of a Group}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
If a group has two different composition series, then the composition factors of the group derived from them can be assigned to one another so that corresponding ones have the same order. \textsc{Hölder} generalized this theorem of \textsc{Camille Jordan} by showing that the corresponding composition factors are themselves isomorphic groups. (\emph{Zurückführung einer beliebigen algebraischen Gleichung auf eine Kette von Gleichungen \textup{[Reduction of an Arbitrary Algebraic Equation to a Chain of Equations]}; Math. Ann. vol. 34.}) In § 392 of the \emph{Traité des substitutions} \textup{[Treatise on Substitutions]} it is shown further that the order of every composition factor of a subgroup is contained in the order of a certain composition factor of the whole group (reproduced by \textsc{Burnside} in § 57 of his \emph{Theory of groups}). I generalize this theorem here in an analogous way, and likewise the theorems that \textsc{Jordan} developed in § 393--397, which have so far received little attention and are hard to get at.

\Head{\SecMark{F88-s1}{§ 1}§ 1.}
If \(\mathfrak{A}\) and \(\Beta\) are two groups that may consist of different kinds of elements, I call \(\Beta\) a \emph{part} or \emph{part group} of \(\mathfrak{A}\) if a subgroup of \(\mathfrak{A}\) is \emph{homomorphic} to \(\Beta\),
\[\Beta \sim \frac{\mathfrak{B}}{\mathfrak{C}},\]
where \(\mathfrak{B}\) is a subgroup of \(\mathfrak{A}\) and \(\mathfrak{C}\) is an invariant subgroup of \(\mathfrak{B}\), and where \(\sim\) means “\emph{isomorphic}.”

I. \emph{A part of a part of a group is also a part of the whole group.}

For if \(\Beta \sim \frac{\mathfrak{B}}{\mathfrak{B}'}\), then \(\frac{\mathfrak{B}}{\mathfrak{B}'}\) contains a subgroup \(\frac{\mathfrak{C}}{\mathfrak{B}'}\), which in turn contains an invariant subgroup \(\frac{\mathfrak{C}'}{\mathfrak{B}'}\), so that
\[\Gamma \sim \frac{\mathfrak{C}}{\mathfrak{B}'} : \frac{\mathfrak{C}'}{\mathfrak{B}'}\]
\NFolio{F88}{543}is a part of \(\Beta\). But then \(\mathfrak{C}'\) is an invariant subgroup of \(\mathfrak{C}\), and
\[\Gamma \sim \frac{\mathfrak{C}}{\mathfrak{C}'}.\]

II. \emph{A simple part group of a group is a part of one of its simple composition factors.}

If \(\mathfrak{A}'\) is an invariant subgroup of \(\mathfrak{A}\), then the simple factors of \(\mathfrak{A}\) are those of \(\mathfrak{A}'\) and those of \(\frac{\mathfrak{A}}{\mathfrak{A}'}\) taken together. Thus the theorem can also be stated as follows:

III. \emph{If \(\mathfrak{A}'\) is an invariant subgroup of \(\mathfrak{A}\), then a simple part group of \(\mathfrak{A}\) is a part of \(\mathfrak{A}'\) or of \(\frac{\mathfrak{A}}{\mathfrak{A}'}\).}

Let \(\Beta \sim \frac{\mathfrak{B}}{\mathfrak{B}'}\) be a simple part group of \(\mathfrak{A}\). If there are several subgroups \(\mathfrak{B}\) of \(\mathfrak{A}\) that are homomorphic to \(\Beta\), choose \(\mathfrak{B}\) as small as possible. If \(\mathfrak{A}'\) is divisible by \(\mathfrak{B}\), then \(\Beta\) is a part of \(\mathfrak{A}'\). If \(\mathfrak{A}'\) is not divisible by \(\mathfrak{B}\), let \(\mathfrak{D}\) be the greatest common divisor and \(\mathfrak{C}\) the least common multiple of the groups \(\mathfrak{A}'\) and \(\mathfrak{B}\), \(\mathfrak{D} = dv(\mathfrak{A}', \mathfrak{B})\) and \(\mathfrak{C} = mp(\mathfrak{A}', \mathfrak{B})\). Then \(\mathfrak{D}\) is an invariant subgroup of \(\mathfrak{B}\), and
\[\frac{\mathfrak{C}}{\mathfrak{A}'} \sim \frac{\mathfrak{B}}{\mathfrak{D}}.\]
(\emph{\Go{en-F45}{Über endliche Gruppen} \Go{en-F45-s1}{§ 1}, V}; Sitzungsber. 1895, p. 169.)

I will now show that \(\frac{\mathfrak{B}}{\mathfrak{D}}\) is homomorphic to \(\Beta\). Then \(\Beta\) is also a part of \(\frac{\mathfrak{C}}{\mathfrak{A}'}\), and hence of \(\frac{\mathfrak{A}}{\mathfrak{A}'}\) as well.

Since \(\mathfrak{D}\) is invariant in \(\mathfrak{B}\), there is a series \(\mathfrak{B},\penalty300  \mathfrak{B}_1,\penalty300  \mathfrak{B}_2,\penalty300  \cdots\) to which \(\mathfrak{D}\) belongs, \(\mathfrak{D} = \mathfrak{B}_\lambda\), where \(\lambda > 0\). Since \(\frac{\mathfrak{B}}{\mathfrak{B}'}\) is a simple group, there is a series \(\mathfrak{B},\penalty300  \mathfrak{B}',\penalty300  \mathfrak{B}'',\penalty300  \cdots\). Hence
\[\frac{\mathfrak{B}}{\mathfrak{B}'} \sim \frac{\mathfrak{B}_\varkappa}{\mathfrak{B}_{\varkappa+1}},\]
and in fact \(\varkappa = 0\), because \(\mathfrak{B}\) was chosen as small as possible. Now \(\mathfrak{D} = \mathfrak{B}_\lambda\) is invariant in \(\mathfrak{B}\), and hence in \(\mathfrak{B}_1\) as well. Thus
\[\Beta \sim \frac{\mathfrak{B}}{\mathfrak{B}'} \sim \frac{\mathfrak{B}}{\mathfrak{B}_1} \sim \frac{\mathfrak{B}}{\mathfrak{D}} : \frac{\mathfrak{B}_1}{\mathfrak{D}}\]
is homomorphic to \(\frac{\mathfrak{B}}{\mathfrak{D}}\), and consequently \(\Beta\) is a part of \(\frac{\mathfrak{A}}{\mathfrak{A}'}\).

\Head{\SecMark{F88-s2}{§ 2}§ 2.}
A group \(\Beta\) is called an \emph{essential part} of \(\mathfrak{A}\) if \(\Beta\) is a part of every group homomorphic to \(\mathfrak{A}\) \(\left(\text{except the principal group } \mathfrak{E} \sim \frac{\mathfrak{A}}{\mathfrak{A}}\right)\). \NFolio{F88}{544}For this it suffices that \(\Beta\) be a part of every group \(\frac{\mathfrak{A}}{\mathfrak{A}'}\) where \(\mathfrak{A}'\) is any \emph{maximal} proper invariant subgroup of \(\mathfrak{A}\). For if \(\mathfrak{A}''\) is invariant in \(\mathfrak{A}\) and \(\mathfrak{A} > \mathfrak{A}' > \mathfrak{A}''\), then
\[\frac{\mathfrak{A}}{\mathfrak{A}'} = \frac{\mathfrak{A}}{\mathfrak{A}''} : \frac{\mathfrak{A}'}{\mathfrak{A}''}\]
is a part of \(\frac{\mathfrak{A}}{\mathfrak{A}''}\).

IV. \emph{If \(\Alpha\) is a simple part group of \(\mathfrak{G}\), then there is a unique subgroup \(\mathfrak{A}\) of \(\mathfrak{G}\) determined by either of the following two conditions:}

1. \emph{\(\mathfrak{A}\) is the subgroup of highest order in \(\mathfrak{G}\) of which \(\Alpha\) is an essential part.}

2. \emph{\(\mathfrak{A}\) is the invariant subgroup of lowest order in \(\mathfrak{G}\) for which \(\Alpha\) is not a part of \(\frac{\mathfrak{G}}{\mathfrak{A}}\) (except when \(\Alpha\) is the principal group, in which case \(\mathfrak{A} = \mathfrak{G}\)).}

\emph{\(\mathfrak{A}\) is a characteristic subgroup of \(\mathfrak{G}\), called the subgroup \emph{corresponding} to the part \(\Alpha\).}

V. \emph{If \(\mathfrak{B}\) is a subgroup of \(\mathfrak{G}\) of which \(\Alpha\) is an essential part, then \(\mathfrak{A}\) is divisible by \(\mathfrak{B}\).}

\emph{If \(\mathfrak{B}\) is an invariant subgroup of \(\mathfrak{G}\) and \(\Alpha\) is not a part of \(\frac{\mathfrak{G}}{\mathfrak{B}}\), then \(\mathfrak{B}\) is divisible by \(\mathfrak{A}\).}

If \(\Alpha\) is not an essential part of \(\mathfrak{G}\) itself, there is a proper invariant subgroup \(\mathfrak{G}'\) such that \(\Alpha\) is not a part of \(\frac{\mathfrak{G}}{\mathfrak{G}'}\). But then by III the simple group \(\Alpha\) must be a part of \(\mathfrak{G}'\). If \(\Alpha\) is not an essential part of \(\mathfrak{G}'\), then \(\Alpha\) is again a part of a proper subgroup \(\mathfrak{G}''\) of \(\mathfrak{G}'\). Continuing in this way, we reach a subgroup of which \(\Alpha\) is an essential part.

Let \(\mathfrak{A}\) and \(\mathfrak{B}\) be two such subgroups, let \(\mathfrak{C} = mp(\mathfrak{A}, \mathfrak{B})\), and let \(\mathfrak{C}'\) be any proper invariant subgroup of \(\mathfrak{C}\). Since \(\mathfrak{C}' < \mathfrak{C}\), \(\mathfrak{A}\) and \(\mathfrak{B}\) cannot both be contained in \(\mathfrak{C}'\); say \(\mathfrak{A}\) is not. Then \(\mathfrak{A}' = dv(\mathfrak{A}, \mathfrak{C}')\) is smaller than \(\mathfrak{A}\). Further, \(\mathfrak{C}'\) commutes with every element of \(\mathfrak{A}\) (indeed of \(\mathfrak{C}\)), and consequently \(mp(\mathfrak{A}, \mathfrak{C}') = \mathfrak{A}\mathfrak{C}'\). Hence
\[\frac{\mathfrak{A}\mathfrak{C}'}{\mathfrak{C}'} \sim \frac{\mathfrak{A}}{\mathfrak{A}'}.\]
Now \(\Alpha\) is a part of \(\frac{\mathfrak{A}}{\mathfrak{A}'}\), so also of \(\frac{\mathfrak{A}\mathfrak{C}'}{\mathfrak{C}'}\), and hence, since \(\mathfrak{A}\mathfrak{C}' < \mathfrak{C}\) (that is, it is contained in \(\mathfrak{C}\)), also of \(\frac{\mathfrak{C}}{\mathfrak{C}'}\). Thus \(\Alpha\) is an essential part of \(\mathfrak{C}\).

\NFolio{F88}{545}If, then, \(\mathfrak{A}\) is the group of highest order of which \(\Alpha\) is an essential part, \(\mathfrak{A}\ (= \mathfrak{C})\) is divisible by \(\mathfrak{B}\), and if both have the same order, then \(\mathfrak{B} = \mathfrak{A}\). In particular, \(\mathfrak{B} = \mathfrak{A}\) if \(\mathfrak{B}\) is isomorphic to \(\mathfrak{A}\). Thus \(\mathfrak{A}\) is a characteristic subgroup of \(\mathfrak{G}\).

\(\Alpha\) is not a part of \(\frac{\mathfrak{G}}{\mathfrak{A}}\). For otherwise, let \(\frac{\mathfrak{C}}{\mathfrak{A}}\) be a subgroup of \(\frac{\mathfrak{G}}{\mathfrak{A}}\) of which \(\Alpha\) is an essential part, and let \(\mathfrak{C}'\) be any proper invariant subgroup of \(\mathfrak{C}\). If \(\mathfrak{C}'\) is divisible by \(\mathfrak{A}\), then \(\Alpha\) is a part of
\[\frac{\mathfrak{C}}{\mathfrak{C}'} = \frac{\mathfrak{C}}{\mathfrak{A}} : \frac{\mathfrak{C}'}{\mathfrak{A}}.\]
But if \(\mathfrak{C}'\) is not divisible by \(\mathfrak{A}\), then, as above, \(\Alpha\) is a part of
\[\frac{\mathfrak{A}\mathfrak{C}'}{\mathfrak{C}'} \sim \frac{\mathfrak{A}}{\mathfrak{A}'},\]
so also of \(\frac{\mathfrak{C}}{\mathfrak{C}'}\). Thus \(\Alpha\) would be an essential part of \(\mathfrak{C}\), although \(\mathfrak{C}\) is larger than \(\mathfrak{A}\).

Let \(\mathfrak{B}\) be any invariant subgroup of \(\mathfrak{G}\) such that \(\Alpha\) is not a part of \(\frac{\mathfrak{G}}{\mathfrak{B}}\). Let \(\mathfrak{C} = mp\,(\mathfrak{A},\penalty300  \mathfrak{B})\) and \(\mathfrak{D} = dv\,(\mathfrak{A},\penalty300  \mathfrak{B})\). Then
\[\frac{\mathfrak{C}}{\mathfrak{B}} \sim \frac{\mathfrak{A}}{\mathfrak{D}}.\]
If \(\mathfrak{D}\) were smaller than \(\mathfrak{A}\), then \(\Alpha\) would be a part of \(\frac{\mathfrak{A}}{\mathfrak{D}}\) and so also of \(\frac{\mathfrak{C}}{\mathfrak{B}}\), and hence of \(\frac{\mathfrak{G}}{\mathfrak{B}}\). Since this is not the case, \(\mathfrak{D} = \mathfrak{A}\), so \(\mathfrak{B}\) is divisible by \(\mathfrak{A}\), and if both have the same order, then \(\mathfrak{B} = \mathfrak{A}\).

\Head{\SecMark{F88-s3}{§ 3}§ 3.}
Let \(\mathfrak{G}\) be a \emph{primitive} group of permutations of \(n\) symbols \(0,\penalty300  1,\penalty300  \cdots n-1\). The substitutions that leave a symbol \(0\) unchanged form a group \(\mathfrak{G}_0\). If \(\mathfrak{G}\) is primitive, this is a maximal subgroup of \(\mathfrak{G}\): if \(\mathfrak{G} > \mathfrak{R} > \mathfrak{G}_0\), then we must have \(\mathfrak{R} = \mathfrak{G}\) or \(= \mathfrak{G}_0\).

VI. \emph{If \(\Alpha\) is a simple part group of \(\mathfrak{G}_0\), then the substitutions of the corresponding characteristic subgroup \(\mathfrak{A}\) of \(\mathfrak{G}_0\) move every one of the \(n-1\) symbols \(1,\penalty300  2,\penalty300  \cdots n-1\).}

If \(\mathfrak{G}\) is primitive, the substitutions of \(\mathfrak{G}_0\) move all the \(n-1\) symbols \(1,\penalty300  2,\penalty300  \cdots n-1\), except when the order of \(\mathfrak{G}\) is \NFolio{F88}{546}a prime number \((n)\), and thus \(\mathfrak{G}_0\) is the principal group. Hence the theorem holds when \(\Alpha\) is the principal group and consequently \(\mathfrak{A} = \mathfrak{G}_0\).

Let \(\Alpha\) not be the principal group. Suppose all the substitutions of \(\mathfrak{A}\) leave the symbol \(1\) unchanged. Let \(R\) be a substitution of the (transitive) group \(\mathfrak{G}\) that takes \(0\) to \(1\). Then \(R^{-1}\mathfrak{G}_0 R = \mathfrak{G}_1\) consists of all the substitutions of \(\mathfrak{G}\) that leave \(1\) unchanged, and \(R^{-1}\mathfrak{A} R = \mathfrak{A}_1\) is the characteristic subgroup of \(\mathfrak{G}_1\) corresponding to the part \(\Alpha\). But \(\mathfrak{A} < \mathfrak{G}_1\), so \(\mathfrak{A}\) is a subgroup of \(\mathfrak{G}_1\) of which \(\Alpha\) is an essential part. Hence \(\mathfrak{A} = \mathfrak{A}_1 = R^{-1}\mathfrak{A} R\).

The substitutions of \(\mathfrak{G}\) that commute with \(\mathfrak{A}\) form a group \(\mathfrak{A}'\). This is larger than \(\mathfrak{G}_0\), because it contains \(R\) in addition to \(\mathfrak{G}_0\). But it is smaller than \(\mathfrak{G}\): otherwise \(\mathfrak{A}\) would be an invariant subgroup of the primitive group \(\mathfrak{G}\) and would therefore have to be transitive, since it is not the principal group, whereas the substitutions of \(\mathfrak{A}\) leave the symbol \(0\) unchanged. Consequently \(\mathfrak{G}_0\) would not be a maximal subgroup of \(\mathfrak{G}\).

VII. \emph{If \(\mathfrak{G}_0\) is intransitive, then every simple part group of \(\mathfrak{G}_0\) is a part of every transitive component of \(\mathfrak{G}_0\), and consequently every simple part group of one of its components is a part of every other component as well.}

Divide the \(n-1\) symbols \(1,\penalty300  2,\penalty300  \cdots n-1\) into two systems so that no substitution of the intransitive group \(\mathfrak{G}_0\) takes a symbol \(1,\penalty300  2,\penalty300  \cdots\) of the first system to one of the second. Since \(\mathfrak{G}\) is primitive, each system consists of more than one symbol. The substitutions of \(\mathfrak{G}_0\) that leave the symbols \(1,\penalty300  2,\penalty300  \cdots\) of the first system unchanged form a group \(\mathfrak{L}\), an invariant subgroup of \(\mathfrak{G}_0\). If we keep from each substitution of \(\mathfrak{G}_0\) only the part that concerns the symbols \(1,\penalty300  2,\penalty300  \cdots\) of the first system, we get a component \(\Lambda\) of the intransitive group \(\mathfrak{G}_0\). Then
\[\Lambda \sim \frac{\mathfrak{G}_0}{\mathfrak{L}},\]
because \(\Lambda\) is homomorphic to \(\mathfrak{G}_0\), and the group \(\mathfrak{L}\) in \(\mathfrak{G}_0\) corresponds to the identity substitution of \(\Lambda\).

Let \(\Alpha\) be a simple part group of \(\mathfrak{G}_0\). Then \(\Alpha\) is always a part of \(\frac{\mathfrak{G}_0}{\mathfrak{L}}\). For otherwise by V, \(\mathfrak{L}\) would be divisible by \(\mathfrak{A}\), and hence the substitutions of \(\mathfrak{A}\) would leave the symbols \(1,\penalty300  2,\penalty300  \cdots\) unchanged. Thus \(\Alpha\) is a part of \(\Lambda\).

If \(\Alpha\) is a part of another component
\[\Mu \sim \frac{\mathfrak{G}_0}{\mathfrak{M}},\]
then \(\Alpha\) is also a part of \(\mathfrak{G}_0\), and hence of \(\Lambda\) as well.

\NFolio{F88}{547}If \(k\) is the order of a simple composition factor of the group \(\mathfrak{G}_0\) or of one of its components, then the order of every component of \(\mathfrak{G}_0\) must also be divisible by \(k\). In particular, every prime number that divides the order of \(\mathfrak{G}_0\) or that of a component of \(\mathfrak{G}_0\) must also be a factor of the order of every other (transitive or intransitive) component.

\UnitStart{F89}{1}{1917. Decomposable Determinants}{1}
\Source{\emph{Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin}, 1917, pp.~274–277}
\NFolio{F89}{274}\ChapTitle{On Decomposable Determinants}
\Center{By G. \textsc{Frobenius}.}
\ShortRule
At the end of my paper \emph{\Go{en-F79}{Über Matrizen aus nicht negativen Elementen}}, Sitzungsberichte 1912, I proved the theorem:

I. \emph{Let the elements of a determinant of order \(n\) be \(n^2\) independent variables. Set some of them equal to zero, but so that the determinant does not vanish identically. It then remains an irreducible function, unless for some value \(p < n\) all the elements common to \(p\) rows and \(n - p\) columns vanish.}

The proof I gave there for this theorem was a result I came upon in passing, arising from hidden properties of determinants with nonnegative elements. The elementary proof of the theorem that I will develop here follows from the lemma:

II. \emph{If in a determinant of order \(n\) all the elements common to \(p\) \((\leq n)\) rows and \(n - p + 1\) columns vanish, then all the terms of the expanded determinant vanish.}

\emph{If all the terms of a determinant of order \(n\) vanish, then for \(p = 1\) or \(2, \cdots\) or \(n\), all the elements common to \(p\) rows and \(n - p + 1\) columns vanish.}

\Head{\SecMark{F89-s1}{§ 1}§ 1.}
If in a matrix \(M\) of degree \(n\) all the elements \(x_{\alpha\beta}\) of a row or column vanish, every term of the determinant \(|M|\) vanishes, because each contains an element of that row or column as a factor. Since the theorems above are independent of the order of the rows and columns, I treat matrices that differ only in this order as equivalent here. In the matrix \(M\) I separate the first \(p\) rows from the last \(n - p\) and the first \(p\) columns from the last \(n - p\), and set
\[M = \begin{array}{cc} A & B \\ C & D \end{array} = \begin{array}{cc} A_{p,p} & B_{p,n-p} \\ C_{n-p,p} & D_{n-p,n-p} \end{array}. \tag{1.}\]
\NFolio{F89}{275}Here \(A = A_{p,p}\) denotes the submatrix of \(M\) made up of the elements in the first \(p\) rows and columns, \(B = B_{p,n-p}\) the submatrix made up of the elements in the first \(p\) rows and last \(n - p\) columns, and so on. Now if \(B = 0\), every term of \(|M|\) that does not vanish is the product of a term \(a\) of \(A\) and a term \(d\) of \(D\). If, then, the elements of the last column in \(A\) also vanish, we always have \(a = 0\), and so every term \(ad\) of \(|M|\) is zero too.

The converse of this result also holds. The second part of Theorem II holds (for \(p = 1\)) if all the elements of a row vanish. But if \(x_{n1}\) is nonzero, then all terms of \(|M|\) that contain the factor \(x_{n1}\) vanish, so all terms of the complementary minor of order \((n - 1)\) to \(x_{n1}\) vanish as well. Let \(N\) be its matrix.

Let me now assume that the assertion has already been proved for determinants of order \(< n\) (for determinants of order two the elements of a row or column must vanish). Then in \(N\) all the elements common, say, to the first \(p\) rows and the last \(n - 1 - p + 1\) columns vanish; that is, \(B = 0\). Hence every term of \(M\) is the product of a term \(a\) of \(|A|\) and a term \(d\) of \(|D|\). If these products \(ad,\penalty300  ad',\penalty300  \cdots,\penalty300  a'd,\penalty300  a'd',\penalty300  \cdots\) are all zero, then either the quantities \(a,\penalty300  a',\penalty300  \cdots\) or the quantities \(d,\penalty300  d',\penalty300  \cdots\) must all vanish. In the first case all the terms of the determinant \(|A|\) vanish. Since its order is \(p < n\), the assertion has already been proved for it, so
\[A_{p,p} = \begin{array}{cc} P_{q,q-1} & Q_{q,p-q+1} \\ R_{p-q,q-1} & S_{p-q,p-q+1} \end{array},\]
where \(Q_{q,p-q+1} = 0\). Thus
\[M = \begin{array}{ccc} P_{q,q-1} & Q_{q,p-q+1} & U_{q,n-p} \\ R_{p-q,q-1} & S_{p-q,p-q+1} & V_{p-q,n-p} \\ X_{n-p,q-1} & Y_{n-p,p-q+1} & D_{n-p,n-p} \end{array}.\]
Here all the elements of the matrix
\[B = \begin{array}{c} U_{q,n-p} \\ V_{p-q,n-p} \end{array}\]
vanish, and hence all the elements of the matrix
\[\begin{array}{cc} Q_{q,p-q+1} & U_{q,n-p} \end{array}\]
vanish as well. These are all the elements of \(M\) common to the first \(q\) rows and the last \(n - q + 1\) columns.

\NFolio{F89}{276}\Head{\SecMark{F89-s2}{§ 2}§ 2.}
Theorem I follows easily from Lemma II. Let the nonzero elements \(x_{\alpha\beta}\) of the determinant \(|M|\) of order \(n\) be independent variables. Unless \(|M| = 0\), some term of the determinant must be nonzero. By rearranging the columns we can make this the diagonal term \(x_{11} x_{22} \cdots x_{nn}\).

Suppose the determinant decomposes into two factors. Since it is a homogeneous linear function of the variables in any one row or column, those variables can occur in only one of the two factors. Suppose the variables in the first \(p\) rows occur in the first factor and not in the second, and those in the last \(n - p\) rows in the second and not in the first. Then along with \(x_{11},\penalty300  x_{22},\penalty300  \cdots x_{pp}\) the variables in the first \(p\) columns also occur in the first factor, and those in the last \(n - p\) columns occur in the second.

I now use notation (1) \Go{en-F89-s1}{§ 1}. If the variables of \(C\) are all zero, the theorem holds. If \(x_{n1}\) is not zero, this variable does not occur in the first factor because it belongs to the \(n\)th row, or in the second because it belongs to the first column. So \(|M|\) is independent of \(x_{n1}\), and consequently for the complementary minor to \(x_{n1}\) we have \(|N| = 0\). But since its elements are independent variables or zero, all its terms vanish. Hence by Theorem II, all the elements common to \(q\) rows and \(n - 1 - q + 1\) columns vanish in \(N\), and so also in \(M\).

\Head{\SecMark{F89-s3}{§ 3}§ 3.}
Theorem II also easily yields a result of Mr. \textsc{Dénes Kőnig}, \emph{Über Graphen und ihre Anwendung auf Determinantentheorie und Mengenlehre \textup{[On Graphs and Their Application to Determinant Theory and Set Theory]}, Math. Ann. vol. 77.}

\emph{If the quantities in every row and column of a determinant with nonnegative elements have the same nonzero sum, its terms cannot all vanish.}

For if all the terms of \(|M|\) vanish, then, say, the elements of \(B\) and those of the last column of \(A\) vanish. Now if the quantities in each row and column have sum \(s\), then the sum of the quantities in the first \(p\) rows, that is, of the elements of \(A\) and \(B\), is \(ps\), and so is the sum of the quantities in the first \(p\) columns, that is, of the elements of \(A\) and \(C\). Thus the sum of the elements of \(C\) equals that of the elements of \(B\), and since the latter are all zero \NFolio{F89}{277}and the former are nonnegative, all the elements of \(C\) vanish, and hence all the elements of the \(p\)th column. Thus \(s = 0\).

In my view, the theory of graphs by which Mr. \textsc{Kőnig} derived the theorem above is not well suited to developing the theory of determinants. In this case it leads to a very special theorem of little value. What is of value in it is stated in Theorem II.

\UnitStart{F90}{1}{Letters. Dedekind's Letters to Frobenius}{1}
\Source{Richard Dedekind, \emph{Gesammelte mathematische Werke}, volume~II (Braunschweig: Vieweg, 1931), pp.~414–442}
\NFolio{F90}{414}\ChapTitle{From Dedekind's Letters to Frobenius}
\Center{\emph{June 8, 1882}.}
\ldots{} As you know, there is a substitution \(F\) (in my work a permutation \(\psi_0\)) for which \(\omega^p \equiv F\omega \pmod{\mathfrak{p}}\), and its existence is the real basis for me too. You do write: “I am probably not mistaken in assuming that the path indicated by this theorem is one of those that you too once took, but then, I suppose, finally abandoned and replaced by a better one.” But I hardly believe that there is a better path. With the help of the theory of higher congruences, and with a great deal of patience and time, I have managed little by little to overcome the difficulties and to give the laws as simple a form as possible. Among them, as you suspect, is also the theorem for which you would like a proof, and which you state as follows:

If, for a rational prime number, \(\mathfrak{o}' p = \mathfrak{p}'_1 \mathfrak{p}'_2 \cdots \mathfrak{p}'_{e'}\), where \(\mathfrak{p}'_1, \mathfrak{p}'_2 \cdots \mathfrak{p}'_{e'}\) are different prime ideals in \(\mathfrak{o}'\) of degrees \(f'_1,\penalty300  f'_2,\penalty300  \cdots f'_{e'}\), then in the group \(\Phi\) of the field \(\Omega'\) there is a substitution \(\psi_0\) that consists of \(e'\) cycles of \(f'_1,\penalty300  f'_2,\penalty300  \cdots f'_{e'}\) elements.

Indeed, if all \(a_r = 1\), and hence all \(g_r = g\), then \(X\) is a common divisor of all the \(\varphi_r \Phi' \varphi_r^{-1}\), and in fact of all the groups \(\varphi \Phi' \varphi^{-1}\) conjugate to \(\Phi'\); but since these have no common divisor if \(\Phi\) \NFolio{F90}{415}really is the group of \(\Omega'\), that is, if \(\Omega\) is the norm of \(\Omega'\), we must have \(X = 1\), \(g = 1\), that is, \(p\) is not divisible by the square of any prime ideal in \(\Omega\). Then
\[\Psi'_r = 1 + \psi_r^{f'_r} + \psi_r^{2 f'_r} + \cdots + \psi_r^{(f_r - 1) f'_r},\]
where \(\psi_r = \varphi_r^{-1} \psi_0 \varphi_r\),
\[\Phi' \varphi_r^{-1} \Psi = \Phi' \varphi_r^{-1} + \Phi' \varphi_r^{-1} \psi_0 + \Phi' \varphi_r^{-1} \psi_0^2 + \cdots + \Phi' \varphi_r^{-1} \psi_0^{f'_r - 1}\]
if in the decomposition
\[\Phi = \Phi' \varphi_1^{-1} \Psi + \cdots + \Phi' \varphi_{e'}^{-1} \Psi\]
we replace every single complex \(\Phi' \varphi_r^{-1} \Psi\) by the above system of \(f'_r\) complexes, then \(\Phi\) is decomposed altogether into
\[n' = f'_1 + f'_2 + \cdots + f'_{e'}\]
complexes \(\Phi' \varphi\), to each of which, as is well known, there corresponds a permutation of \(\Omega'\) (a root of the irreducible equation of degree \(n'\)); the permutation \(\psi_0\) turns them into the complexes \(\Phi' \varphi \psi_0\), and so produces a permutation of these \(n'\) complexes (elements) \(\Phi' \varphi\) in which the \(f'_r\) complexes (elements, roots) contained in \(\Phi' \varphi_r^{-1} \Psi\) pass cyclically into one another.

\Center{\emph{June 14, 1882}.}
\ldots{} On the sheets (13--15), which I am returning to you with this letter, you have proved the existence of a permutation \(\psi_0\) (or substitution \(F\)) very briefly. In my work it follows, for example, from the existence, easy to prove, of an integer \(\Theta\) which satisfies \(\pmod{\mathfrak{p}}\) an irreducible congruence of degree \(f\) with rational coefficients, and which can at the same time (for our purpose) be chosen so that it is not divisible by \(\mathfrak{p}\), but is divisible by every other prime ideal that divides \(p\); now if \(f(t) = \Pi(t - \Theta \mid \varphi)\), then \(f(\Theta) = 0\), hence \(f(\Theta^p) \equiv 0 \pmod{\mathfrak{p}}\), and consequently \(\Theta^p \equiv \Theta \mid \psi_0 \pmod{\mathfrak{p}}\); further, if \(\mathfrak{p} \mid \psi_0^{-1}\) were different from \(\mathfrak{p}\), we would have \(\Theta \equiv 0 \pmod{\mathfrak{p} \mid \psi_0^{-1}}\), so \(\Theta \mid \psi_0 \equiv 0 \pmod{\mathfrak{p}}\), so \(\Theta^p \equiv 0 \pmod{\mathfrak{p}}\), and so also \(\Theta \equiv 0 \pmod{\mathfrak{p}}\), contrary to the hypothesis. So \(\mathfrak{p} \mid \psi_0^{-1} = \mathfrak{p}\); \(\mathfrak{p} \mid \psi_0 = \mathfrak{p}\). Now (by the def. of \(\Theta\)) \NFolio{F90}{416}\emph{every} integer \(\omega \equiv F(\Theta) \pmod{\mathfrak{p}}\), where \(F(t)\) is a polynomial with rational integer coefficients; hence \(\omega \mid \psi_0 \equiv F(\Theta) \mid \psi_0 = F(\Theta \mid \psi_0) \equiv F(\Theta^p) \equiv F(\Theta)^p \equiv \omega^p \pmod{\mathfrak{p} \mid \psi_0 = \mathfrak{p}}\).

\Center{\emph{February 5, 1883}.}
\ldots{} Your active interest in number theory gives me great pleasure, and the great shortening of the investigation of the discriminant that you and Mr. Stickelberger have found appeals to me especially because it does away again with the need to bring in the theory of higher congruences (with variables), something I have always disliked. Your rational \(R(\omega)\), I must say, has long been known to me, but I never thought of using it in so happy a way. All the same, for special, personal reasons I attach some value to the theorem that there is always a regular order whose conductor is not divisible by a given prime ideal; for me this is the last remnant and the real core of former conjectures that it took me a long time to clear up. True, I no longer know whether I ever believed that every system \(\mathfrak{o}\) of all the integers contained in a field \(\Omega\) is a regular order (the case that was so very favorable for Kummer's first investigations), but for a long time I thought it extremely probable, and hardly doubted, that there are always regular orders \(\mathfrak{n}\) for which \((\mathfrak{o}, \mathfrak{n})\) is not divisible by a given rational prime number; my old papers contain many attempts at a proof, which of course always ran into the sand, until at last I came to know better; and then it was again a long time before I was able (about two years ago, I believe) to secure the residuum mentioned above.

Your criterion for whether an ideal \(\mathfrak{k}\) can be the conductor of an order becomes, it seems to me, almost identical with mine even in outward form, as soon as one looks on the elementary divisors of your determinant as invariant divisors of the number of classes \((\mathfrak{b}, \mathfrak{a})\) for arbitrary modules \(\mathfrak{a}\), \(\mathfrak{b}\); these can be defined quite independently of determinants, and the first of them is the smallest \NFolio{F90}{417}multiplier that turns \(\mathfrak{b}\) into a multiple of \(\mathfrak{a}\). You write that you have not yet been able to get any use out of your form for answering the question about the orders that have such an ideal as their conductor; the same is true of my form. This problem calls for an attack of its own. It is clear that the least common multiple of arbitrarily many orders \(\mathfrak{n}_1, \mathfrak{n}_2 \cdots\) is always again an order \(\mathfrak{n}\), whose conductor \(\mathfrak{k}\) is at the same time the least common multiple of the conductors \(\mathfrak{k}_1, \mathfrak{k}_2 \cdots\) of those orders; and this theorem has at least the following converse, that every order \(\mathfrak{n}\) is the least common multiple of orders \(\mathfrak{n}_1, \mathfrak{n}_2 \cdots\) for which \((\mathfrak{o},\penalty300  \mathfrak{n}_1),\penalty300  (\mathfrak{o},\penalty300  \mathfrak{n}_2) \cdots\) are the different highest prime powers that divide \((\mathfrak{o}, \mathfrak{n})\); this reduces the investigation to the consideration of those conductors \(\mathfrak{k}\) of orders whose norms are prime powers. The closer investigation, which is more tiresome than difficult in principle, reveals a great richness; the foundation is the simplest case, where \(\mathfrak{k}\) is a prime ideal \(\mathfrak{p}\) of degree \(f\): the number of different orders \(\mathfrak{n}\) that have \(\mathfrak{p}\) as their conductor is one less than the number of divisors \(m\) of \(f\); to every proper divisor \(m\) there corresponds an order \(\mathfrak{n}\), which consists of all the roots \(\nu\) of the congruence
\[\nu^{p^m} \equiv \nu \pmod{\mathfrak{p}};\]
\((\mathfrak{n}, \mathfrak{p}) = p^m\); \(N(\mathfrak{p}) = p^f\).

This investigation is a chapter of the general theory of the \(n\)-term modules in a field of degree \(n\), which is by no means treated completely in my Gauss Festschrift (1877), as I expressly remarked there; but its most important foundations are contained in that work all the same. What matters here is the difference between invertible and noninvertible modules. I call a module \(\mathfrak{a}\) invertible (also in the most general sense of the word module) if there is a module \(\mathfrak{b}\) for which \(\mathfrak{a}\mathfrak{b} = \mathfrak{a}^0\), that is, equal to the order of \(\mathfrak{a}\); all such modules \(\mathfrak{b}\) give one and the same product \(\mathfrak{b}\mathfrak{a}^0\), which I denote by \(\mathfrak{a}^{-1}\), and whose order is always \(= \mathfrak{a}^0\); every product of invertible modules is again an invertible module, and its order is the product of the orders of the factors. Among the \(n\)-term modules of a field \(\Omega\) of degree \(n\), the simplest are the modules whose order \(= \mathfrak{o}\); they are all invertible, and identical \NFolio{F90}{418}with the ideal quotients; the rules for multiplying and dividing them agree exactly with those for rational fractions; the definition of the norm goes without saying. Something similar (with modification) holds for the modules of every regular order, and more generally of every order \(\mathfrak{n}\) whose complement \(\mathfrak{n}'\) is invertible (because for every such module \(\mathfrak{a}\) we always have \(\mathfrak{a}\mathfrak{a}' = \mathfrak{n}'\)). But as soon as \(n > 2\), by no means all orders have this property any more. Now if \(\mathfrak{m}\) is an arbitrary module and \(\mathfrak{n}\) its order, then \(\mathfrak{m}\mathfrak{o}\) is always a module of the order \(\mathfrak{o}\), and so an ideal quotient, and the conductor of \(\mathfrak{m}\), that is, the quotient \(\frac{\mathfrak{m}}{\mathfrak{o}}\), is \(= \mathfrak{k}\mathfrak{m}\), where \(\mathfrak{k}\) is the conductor of \(\mathfrak{n}\); \(N(\mathfrak{m})\) is defined as \(N(\mathfrak{m}\mathfrak{o})\). Conversely, if \(\mathfrak{a}\) is a module of the order \(\mathfrak{o}\), then the Festschrift (1877) yields the important fact that for every order \(\mathfrak{n}\) there exists at least one invertible module \(\mathfrak{m}\) of this order for which \(\mathfrak{m}\mathfrak{o} = \mathfrak{a}\); and all the modules \(\mathfrak{m}_1\) of the same order \(\mathfrak{n}\) that satisfy the same requirement \(\mathfrak{m}_1\mathfrak{o} = \mathfrak{a}\) are all the products \(\mathfrak{m}\mathfrak{e}\), where \(\mathfrak{e}\) runs through all those modules of the order \(\mathfrak{n}\) for which \(\mathfrak{e}\mathfrak{o} = \mathfrak{o}\). The wealth of such modules \(\mathfrak{e}\) is very great; they are of course all integral modules, that is, multiples of \(\mathfrak{o}\), and at the same time divisors of the conductor \(\mathfrak{k}\), since \(\frac{\mathfrak{e}}{\mathfrak{o}} = \frac{\mathfrak{n}}{\mathfrak{o}} = \mathfrak{k}\).

These, if I remember rightly, are the main ideas of that theory, which, by the way, I have never yet worked out completely; but I hope that I have not written you anything incorrect. This theory matters, and in particular it seems indispensable for setting up the most general laws, which include the so-called reciprocity theorems known up to now. For cubic fields \(\Omega\), for example, the decomposition into prime ideals of those rational prime numbers \(p\) for which the fundamental number \(D = \Delta(\Omega)\) is a quadratic residue (the other \(p\) cause no difficulty) comes down to considering the primitive quadratic forms \((a,\penalty300  \frac{1}{2} b,\penalty300  c)\) whose discriminant \(b^2 - 4ac = D\); the number of classes of these forms, or of the corresponding module classes, is always divisible by 3, and a certain third of these classes forms a group; depending on whether \(p\) can be represented by a form of this group or not, \(\mathfrak{o} p\) in \(\Omega\) is a product of three prime ideals of the first degree or a prime ideal of the third degree. For negative \(D\) this is connected with the complex \NFolio{F90}{419}multiplication of elliptic functions, which Kronecker too seems to have recognized completely. I found this theorem, which without any doubt holds quite generally, for positive \(D\) as well, 11 years ago by induction (Schlömilch's Zeitschrift, Jahrgang 18; 1873. Literaturzeitung p. 22 and p. 43, where you will find the addition that was left out through the fault of Mr. Schlömilch), but I gladly confess that I have not yet proved it for all cases; still, I hope to manage it yet. It even holds when \(D\) is a positive square, and hence \(\Omega\) is a normal field that arises from cyclotomy. I firmly believe that some day quite general laws will be found that make it possible to derive the prime ideals of a field directly from its discriminant and its other invariants (which may also be ideals of related fields); but we are probably still a good long way from this goal! In the last few years I have spent very little time on these questions, but I have a great desire to return to them, because they seem to me the most interesting of all. \ldots

\Center{\emph{February 8, 1895}.}
\ldots{} I am very eager to see your paper on groups, since the simplicity of your methods, among other things your proof that in a group whose degree is divisible by the prime number \(p\) there is always an element of order \(p\), has pleased me very much; in the first years of my group studies (1855--1858) I had got there by a much more roundabout path. Later, too, I pursued certain questions about groups only as far as occasions arising elsewhere led me to; so if by chance I should ever have worked on the subject of your paper, I would certainly still have been left far behind you. To try my luck with a guess, I ask: do hypercomplex quantities with noncommutative multiplication also force their way into your investigation? But I do not in the least want to trouble you with a request for an answer, \NFolio{F90}{420}which I will best get from your paper. Your extremely acute investigation of the elementary divisors of determinants I have studied with great interest; I do not deny that in the proof in § 1 I have the vague feeling that it might well succeed without equation \Go{en-q-F90-0-6}{(6)} on p. 4 too, but I am quite unable to put anything else in its place. \ldots

\Center{\emph{February 12, 1895}.}
\ldots{} I have no excuse for my rash remark about your paper on the elementary divisors --- the vague feeling springs from an aversion to sequences of powers, which in this case is no doubt very foolish --- and must ask you all the more to bear with me for having voiced it. My question about the use of hypercomplex quantities in group theory was very forward, too; it came out of an observation that I made in February 1886 but then did not pursue any further, although it seemed to me remarkable enough; perhaps I may take the liberty some time of laying it before you, at the risk that it will melt away completely under your criticism, and may possibly not even be new. \ldots

\Center{\emph{March 25, 1896}.}
\ldots{} Since I happen to be speaking of groups, I would like to mention one more consideration, which I came upon in February 1886. For every group \(G\) of degree \(n\) I construct a form \(H\) of degree \(n\) in \(n\) variables, which I call the determinant of \(G\): if \(1, 2 \cdots n\) are the elements of \(G\), written down in any order, I let a variable \(x_r\) correspond to every element \(r\) of the group \(G\), and form the determinant
\[H = \begin{vmatrix} x_{11'}, & x_{21'} & \cdots & x_{n1'} \\ x_{12'}, & x_{22'} & \cdots & x_{n2'} \\ \dots & \dots & \dots & \dots \\ x_{1n'}, & x_{2n'} & \cdots & x_{nn'} \end{vmatrix},\]
where \(r'\) denotes the element of \(G\) reciprocal to \(r\). If \(G\) is an Abelian group, and if \(\psi', \psi'' \cdots \psi^{(n)}\) are the characters corresponding to it (roots of unity), then the determinant \(H\) is a decomposable form, namely the product of the \(n\) linear factors
\[\sum\limits^{r} \psi^{(s)}(r) x_r = \psi^{(s)}(1) x_1 + \cdots + \psi^{(s)}(n) x_n,\]
\NFolio{F90}{421}which correspond to the \(n\) values of \(s\) (a theorem which in \emph{this} generality, I believe, has not yet been stated). But if \(G\) is not an Abelian group, then its determinant \(H\), as far as I have looked into it, has, besides linear factors (such as, always, \(x_1 + x_2 + \cdots + x_n\)), also factors of higher degree, which are indecomposable in the ordinary sense; but these in turn can be decomposed into linear factors if, besides the ordinary numbers, one also allows as coefficients \emph{hypercomplex} numbers (with noncommutative multiplication) that correspond to the laws of the group \(G\). With the quaternion group \(Q\) above, for example, when its determinant is forced to decompose into linear factors (four of which have ordinary coefficients), Hamilton's quaternion numbers do indeed appear in this way. In general one may well suspect that the properties of a group \(G\) with respect to its divisors will be mirrored in the decomposition of its determinant \(H\); but apart from one clue, which points to a connection between the number of ordinary linear factors of \(H\) and those normal divisors \(A\) of \(G\) that have the property \(Ars = Asr\), I have as yet found nothing at all, and it is altogether quite possible that for the time being little will come of the whole thing. \ldots

\Center{\emph{April 3, 1896}.}
\ldots{} There is one more thing I would like to mention. It is easy to see that \(Q\) passes isomorphically into itself under 24 transformations, in which only the six letters \(\alpha,\penalty300  \alpha^{-1},\penalty300  \beta,\penalty300  \beta^{-1},\penalty300  \gamma,\penalty300  \gamma^{-1}\) are interchanged with one another; so the group \(T\) of these transformations is a subgroup of the group \(V_6\) of all 720 permutations of 6 elements, and in fact I have found that this group \(T\) is isomorphic to the group \(V_4\) of all 24 permutations of 4 elements \(a,\penalty300  b,\penalty300  c,\penalty300  d\). For if we denote in general by \((a, d)\) the interchange (transposition) of only two different elements \(a, d\), then the group \(T\) is \emph{generated} by the three elements of the second degree
\[\begin{aligned} (\alpha, \alpha^{-1})(\beta, \gamma)(\beta^{-1}, \gamma^{-1}) &\equiv (a, d), \\ (\beta, \beta^{-1})(\gamma, \alpha)(\gamma^{-1}, \alpha^{-1}) &\equiv (b, d), \\ (\gamma, \gamma^{-1})(\alpha, \beta)(\alpha^{-1}, \beta^{-1}) &\equiv (c, d), \end{aligned}\]
\NFolio{F90}{422}where the sign \(\equiv\) is to denote the isomorphic correspondence. That the group \(V_6\) has such a transitive subgroup \(T \equiv V_4\) (of index 30) has no doubt been known for a long time; in any case this is to be kept out of my essay on the Hamiltonian groups.

Nor will I speak there of the \emph{general} significance of the commutators \(\psi^{-1} \varphi^{-1} \psi \varphi\), which I came upon many years ago in the problem of separating out of any normal field all the Abelian fields contained in it. One easily finds (--- as you too certainly know, I gather from your letter ---) the theorem: “The necessary and sufficient condition for \(A\) to be an invariant divisor of the group \(G\), and at the same time for \(G/A\) to be an Abelian group (\(Ars = Asr\)), is that all commutators of any two elements \(r, s\) of the group \(G\) are contained in the group \(A\); the \emph{smallest} such group \(A\) (namely the one that is \emph{generated} by all the commutators) is the common divisor of all the \(A\).” This too I mention only to come back once more to the determinant \(H\) of any group \(G\), which you received favorably, and which I investigated 10 years ago in some very special examples (\(V_3\) of degree 6, \(Q\) of degree 8) and some more general ones (complex multiplication). To your inquiry about the one point I confess that I \emph{know} nothing definite, but I do \emph{conjecture} that the number of linear factors of the determinant \(H\) is the index of the smallest group \(A\) just mentioned, and so the degree of the Abelian group \(G/A\), and that these factors correspond in a certain way to the characters of this latter group. I would be very glad if you cared to immerse yourself in these things, because I feel clearly that I will not accomplish anything here. That your determinant of the group of characteristics in the theta functions essentially agrees with my \(H\) (better, the other way round) seems to me quite beyond doubt after a look at your paper (Crelle 96, p. 100), and so the full priority for these group determinants also belongs to you. As for \NFolio{F90}{423}the case of the Abelian groups, I have indeed seen some articles relating to it in the Wiener Sitzungs-Berichte (by Gegenbauer?); but I do not believe that the theorem is stated there in its generality. \ldots

\Center{\emph{April 6, 1896}.}
\ldots{} In case you want to look more closely into the group determinants, I take the liberty of sending you with this letter at least two of the examples that I worked out in February 1886; but I pass over the hypercomplex decomposition of the nonlinear factors.

\Center{Example 1.}
\Center{Group \(V_3\) of the six permutations of three letters \(a,\penalty300  b,\penalty300  c\).}
\Center{Notation and composition of the substitutions:}
\FitTab{
\begin{tabular}{c||c|c|c} \hline & \(a\) & \(b\) & \(c\) \\ \hline\hline 1 & \(a\) & \(b\) & \(c\) \\ \hline 2 & \(b\) & \(c\) & \(a\) \\ \hline 3 & \(c\) & \(a\) & \(b\) \\ \hline 4 & \(a\) & \(c\) & \(b\) \\ \hline 5 & \(c\) & \(b\) & \(a\) \\ \hline 6 & \(b\) & \(a\) & \(c\) \end{tabular}}

\FitTab{\begin{tabular}{c||c|c|c|c|c|c} \hline & \(1^{-1}\) & \(2^{-1}\) & \(3^{-1}\) & \(4^{-1}\) & \(5^{-1}\) & \(6^{-1}\) \\ \hline\hline 1 & 1 & 3 & 2 & 4 & 5 & 6 \\ \hline 2 & 2 & 1 & 3 & 5 & 6 & 4 \\ \hline 3 & 3 & 2 & 1 & 6 & 4 & 5 \\ \hline 4 & 4 & 5 & 6 & 1 & 3 & 2 \\ \hline 5 & 5 & 6 & 4 & 2 & 1 & 3 \\ \hline 6 & 6 & 4 & 5 & 3 & 2 & 1 \end{tabular}}

\noindent If we put
\[1 + \varrho + \varrho^2 = 0\]
and
\[\begin{aligned} u &= x_1 + x_2 + x_3, & v &= x_4 + x_5 + x_6, \\ u_1 &= x_1 + \varrho x_2 + \varrho^2 x_3, & v_1 &= x_4 + \varrho x_5 + \varrho^2 x_6, \\ u_2 &= x_1 + \varrho^2 x_2 + \varrho x_3, & v_2 &= x_4 + \varrho^2 x_5 + \varrho x_6, \end{aligned}\]
then the group determinant becomes
\[\left|\begin{array}{ccc|ccc} x_1 & x_3 & x_2 & x_4 & x_5 & x_6 \\ x_2 & x_1 & x_3 & x_5 & x_6 & x_4 \\ x_3 & x_2 & x_1 & x_6 & x_4 & x_5 \\ \hline x_4 & x_5 & x_6 & x_1 & x_3 & x_2 \\ x_5 & x_6 & x_4 & x_2 & x_1 & x_3 \\ x_6 & x_4 & x_5 & x_3 & x_2 & x_1 \end{array}\right| = (u + v)(u - v)(u_1 u_2 - v_1 v_2)^2,\]
\NFolio{F90}{424}which is probably seen most quickly by multiplying by the determinant
\[\left|\begin{array}{ccc|ccc} 1 & 1 & 1 & 1 & 1 & 1 \\ 1 & \varrho & \varrho^2 & 1 & \varrho & \varrho^2 \\ 1 & \varrho^2 & \varrho & 1 & \varrho^2 & \varrho \\ \hline 1 & 1 & 1 & -1 & -1 & -1 \\ 1 & \varrho & \varrho^2 & -1 & -\varrho & -\varrho^2 \\ 1 & \varrho^2 & \varrho & -1 & -\varrho^2 & -\varrho \end{array}\right| = 6^3 = 216.\]

The group \(1 + 2 + 3\) of the commutators has index \emph{two}, equal to the number of linear factors.

\Center{Example 2.}
If we denote the elements \(1,\penalty300  \varepsilon,\penalty300  \alpha,\penalty300  \alpha^{-1},\penalty300  \beta,\penalty300  \beta^{-1},\penalty300  \gamma,\penalty300  \gamma^{-1}\) of the quaternion group \(Q\) by \(1,\penalty300  2,\penalty300  3,\penalty300  4,\penalty300  5,\penalty300  6,\penalty300  7,\penalty300  8\), then the corresponding group determinant is
\[\begin{aligned} & \left|%
\right\} = x_7 \pm x_8.\]

The number \emph{four} of the linear factors is at the same time the index of the commutator group \([2] = 1 + 2\). The sum of squares \(v_1^2 + v_2^2\) \NFolio{F90}{425}\(+ v_3^2 + v_4^2\) pleased me very much at the time, and led me to decompose other group determinants too into linear factors with hypercomplex coefficients; this does work, but nothing has come of it!

With the wish that these phenomena, which are after all remarkable, may tempt you to probe them more deeply, I remain \ldots

\Center{\emph{April 27, 1896}.}
\ldots{} But this much I can see even now, to my inexpressible joy: in a swift run of victories you have won truly admirable successes, and even if I am unable today to write about the matter itself, I do not want to wait any longer to send you my warmest congratulations on these successes, to which I attach very great importance for group theory. My admiration is all the greater, the more honestly I have to admit to myself that I could never in the world have arrived at such successes, because my all too one-sided education lacks the necessary equipment, which you command like no one else. For that reason I would also hesitate to submit the enclosed sheets to your inspection, but since you asked me in one of your letters to send you further examples of group determinants, I enclose an old Example 3 and an Example 4 that recently grew out of it by generalization, at the risk that you will smile at my unpracticed handling of the technique. About the decomposition into hypercomplex linear factors, which I have already mentioned several times and which, however weak it seems to me at the moment, may still perhaps contain the germ of something useful, I will take the liberty of writing another time, when my thinking has improved. \ldots

\Head{\SecMark{F90-h7097}{Group Determinants}Group Determinants.}
\Center{\emph{Example 3 (of February 17, 1886)}.}
Generalization of Example 1. --- Let \(\mathfrak{A}\) be an Abelian group of \(m\) elements
\[\alpha = 1, 2, 3 \cdots m,\]
and let
\[\psi = \psi_1, \psi_2, \psi_3 \cdots \psi_m\]
\NFolio{F90}{426}be the characters of \(\mathfrak{A}\) (Dirichlet, 3rd ed., p. 581; 4th ed., p. 612); they form a group (isomorphic to \(\mathfrak{A}\)) in such a way that any two such \(\psi', \psi''\) generate a character \(\psi'\psi''\), which is defined by \(\psi'\psi''(\alpha) = \psi'(\alpha)\psi''(\alpha)\) for all \(\alpha\); \(\psi^{-1}(\alpha) = \psi(\alpha^{-1})\); \(\psi\psi^{-1} = \psi^0\) is the principal character, \(\psi^0(\alpha) = 1\) for all \(\alpha\) and all \(\psi\). The determinant formed from the \(m^2\) roots of unity \(\psi(\alpha)\),
\[\Psi = \begin{vmatrix} \psi_1(1) & \cdots & \psi_1(m) \\ \dots & \dots & \dots \\ \psi_m(1) & \cdots & \psi_m(m) \end{vmatrix} = \pm \Psi' = \pm \begin{vmatrix} \psi_1^{-1}(1) & \cdots & \psi_1^{-1}(m) \\ \dots & \dots & \dots \\ \psi_m^{-1}(1) & \cdots & \psi_m^{-1}(m)\end{vmatrix},\]
is different from zero; \(\Psi\Psi' = m^m\).~---

Now from \(\mathfrak{A}\), by adding an element \(\beta\) of the \emph{second} order that combines with the \(\alpha\) according to the law
\[\beta\alpha = \alpha^{-1}\beta,\]
I form the system
\[\mathfrak{G} = \mathfrak{A} + \mathfrak{A}\beta,\]
which, as one easily sees (cf. the following Example 4), is a group (in Example 1 we had \(m = 3\)). We are to form the determinant \(D\) of this group \(\mathfrak{G}\), that is, a function of \(2m\) variables \(x_\alpha, y_\alpha\), which correspond to the elements \(\alpha, \alpha\beta\) respectively, namely
\[D = \left|\begin{array}{ccc|ccc} x_{11^{-1}} & \cdots & x_{m1^{-1}} & y_{11} & \cdots & y_{m1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ x_{1m^{-1}} & \cdots & x_{mm^{-1}} & y_{1m} & \cdots & y_{mm} \\ \hline y_{11} & \cdots & y_{m1} & x_{11^{-1}} & \cdots & x_{m1^{-1}} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ y_{1m} & \cdots & y_{mm} & x_{1m^{-1}} & \cdots & x_{mm^{-1}} \end{array}\right|.\]
To transform it, I multiply it \emph{row by row} by
\[\Psi\Psi' = \left|\begin{array}{ccc|ccc} \psi_1(1) & \cdots & \psi_1(m) & 0 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ \psi_m(1) & \cdots & \psi_m(m) & 0 & \cdots & 0 \\ \hline 0 & \cdots & 0 & \psi_1^{-1}(1) & \cdots & \psi_1^{-1}(m) \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \cdots & 0 & \psi_m^{-1}(1) & \cdots & \psi_m^{-1}(m) \end{array}\right|,\]
and I do so (\emph{as always in what follows}) in such a way that the column of the product is determined by the row of the multiplicand \(D\), and the row \NFolio{F90}{427}of the product by the row of the multiplier \(\Psi\Psi'\); if we also introduce the notation
\[\begin{aligned} u_\mu &= \sum\limits^{\alpha} x_\alpha \psi_\mu(\alpha), & v_\mu &= \sum\limits^{\alpha} y_\alpha \psi_\mu(\alpha), \\ u'_\mu &= \sum\limits^{\alpha} x_\alpha \psi_\mu^{-1}(\alpha), & v'_\mu &= \sum\limits^{\alpha} y_\alpha \psi_\mu^{-1}(\alpha),\end{aligned}\]
then the product becomes
\[D\Psi\Psi' = \left|\begin{array}{ccc|ccc} u_1\psi_1(1) & \cdots & u_1\psi_1(m) & v_1\psi_1^{-1}(1) & \cdots & v_1\psi_1^{-1}(m) \\ \dots & \dots & \dots & \dots & \dots & \dots \\ u_m\psi_m(1) & \cdots & u_m\psi_m(m) & v_m\psi_m^{-1}(1) & \cdots & v_m\psi_m^{-1}(m) \\ \hline v'_1\psi_1(1) & \cdots & v'_1\psi_1(m) & u'_1\psi_1^{-1}(1) & \cdots & u'_1\psi_1^{-1}(m) \\ \dots & \dots & \dots & \dots & \dots & \dots \\ v'_m\psi_m(1) & \cdots & v'_m\psi_m(m) & u'_m\psi_m^{-1}(1) & \cdots & u'_m\psi_m^{-1}(m) \end{array}\right|.\]
But this determinant is at the same time the product of the multiplicand
\[\Psi\Psi' = \left|\begin{array}{ccc|ccc} \psi_1(1) & \cdots & \psi_m(1) & 0 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ \psi_1(m) & \cdots & \psi_m(m) & 0 & \cdots & 0 \\ \hline 0 & \cdots & 0 & \psi_1^{-1}(1) & \cdots & \psi_m^{-1}(1) \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \cdots & 0 & \psi_1^{-1}(m) & \cdots & \psi_m^{-1}(m) \end{array}\right|\]
and the multiplier
\[\prod\limits^{\mu} (u_\mu u'_\mu - v_\mu v'_\mu) = \left|\begin{array}{ccc|ccc} u_1 & \cdots & 0 & v_1 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \cdots & u_m & 0 & \cdots & v_m \\ \hline v'_1 & \cdots & 0 & u'_1 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \cdots & v'_m & 0 & \cdots & u'_m \end{array}\right|.\]
Hence our group determinant
\[D = \prod\limits^{\mu} (u_\mu u'_\mu - v_\mu v'_\mu) = \prod\limits^{\mu} \begin{vmatrix} u_\mu, & v_\mu \\ v'_\mu, & u'_\mu\end{vmatrix}\]
is, to begin with, a product of \(m\) factors of the second degree. Now if \(a\) denotes the number of \emph{two-sided} (ambiguous) elements \(\alpha = \alpha^{-1}\) of the group \(\mathfrak{A}\), then \(m = aa'\), where \(a'\) denotes the number of all \NFolio{F90}{428}the different squares \(\alpha^2\). At the same time \(a\) is the number of all two-sided characters \(\psi = \psi^{-1}\); this follows directly from the isomorphism, mentioned above, of the group \(\mathfrak{A}\) with that of its characters, or else from considering the group \(\mathfrak{A}'\) of the \(a'\) squares \(\alpha^2\), because by a general theorem its index \((\mathfrak{A}', \mathfrak{A}) = a\) must at the same time be the number of those characters \(\psi\) of \(\mathfrak{A}\) that include the principal character (or any other particular character) of the subgroup \(\mathfrak{A}'\), and so have the property \(\psi(\alpha^2) = 1\), that is, \(\psi = \psi^{-1}\). For every two-sided character \(\psi_\mu\) we have \(u'_\mu = u_\mu\), \(v'_\mu = v_\mu\), and so \(u_\mu u'_\mu - v_\mu v'_\mu = (u_\mu + v_\mu)(u_\mu - v_\mu)\), which gives rise to \(2a\) different linear factors of \(D\). The other \(m - a\) characters fall into \(1/2(m - a)\) pairs \(\psi_\mu\) and \(\psi_{\mu'} = \psi_\mu^{-1}\), and since \(u_{\mu'} = u'_\mu\), \(v_{\mu'} = v'_\mu\), \(u'_{\mu'} = u_\mu\), \(v'_{\mu'} = v_\mu\), there corresponds to each pair the square \((u_\mu u'_\mu - v_\mu v'_\mu)^2\) of a quadratic function that is indecomposable (in the ordinary sense). The commutators of any two elements of the group \(\mathfrak{G}\) are, as one easily finds, the \(a'\) squares \(\alpha^2\); the group \(\mathfrak{A}'\) formed by them has in \(\mathfrak{G}\) the index \((\mathfrak{A}',\penalty300  \mathfrak{G}) = (\mathfrak{A}',\penalty300  \mathfrak{A})(\mathfrak{A},\penalty300  \mathfrak{G}) = 2a\), which agrees with the number of linear factors of \(D\).~---

\Head{\SecMark{F90-h7101}{Group Determinants}Group Determinants.}
\Center{\emph{Example 4 (of April 18, 1896)}.}
Generalization of Example 3. --- To the Abelian group \(\mathfrak{A}\) of \(m\) elements \(\alpha\) (and \(m\) characters \(\psi\)) I add an \emph{arbitrary} group \(\mathfrak{B}\) of \(n\) elements \(\beta\), which combine with the former by the law
\[\beta\alpha = \alpha^{\beta'}\beta,\tag{1}\]
on the assumption that the \(n\) exponents \(\beta'\) corresponding to the \(n\) elements \(\beta\) are relatively prime to \(m\) and satisfy the law
\[(\beta_1\beta_2)' \equiv \beta'_1\beta'_2 \pmod{m}.\tag{2}\]
I assume further that \(\mathfrak{A}\) and \(\mathfrak{B}\) have only the principal element \(\alpha^0 = \beta^0\) in common; then the complex
\[\mathfrak{G} = \mathfrak{A}\mathfrak{B},\tag{3}\]
which consists of \(mn\) different elements \(\alpha\beta\), forms a group. This comes out most clearly if one first considers the groups \(\mathfrak{A}\), \(\mathfrak{B}\) quite \emph{separately} and lets every \NFolio{F90}{429}combination of an element \(\alpha\) of \(\mathfrak{A}\) with an element \(\beta\) of \(\mathfrak{B}\) correspond to an element, to be denoted by \((\alpha, \beta)\), say, of a new system \(\mathfrak{G}\), with the condition that these \(mn\) elements \((\alpha, \beta)\) are all to be different from one another (for the sake of simplicity); define the composition of these elements by\FA{q-F90-0-4}
\[(\alpha_1, \beta_1)(\alpha_2, \beta_2) = (\alpha_1\alpha_2^{\beta'_1}, \beta_1\beta_2), \tag{4}\]
and \(\mathfrak{G}\) really is a group. For, \emph{first}, this composition (4) obeys the associative law because of (2); \emph{second},
\[(\alpha^0, \beta^0)(\alpha, \beta) = (\alpha, \beta)(\alpha^0, \beta^0) = (\alpha, \beta), \tag{5}\]
because \((\beta^0)' \equiv 1 \pmod{m}\); and if one further defines the \(n\) numbers \(\beta''\) by\FA{q-F90-0-6}
\[\beta'\beta'' \equiv 1 \pmod{m}, \tag{6}\]
from which
\[(\beta_1\beta_2)'' \equiv \beta''_1\beta''_2 \pmod{m}\tag{7}\]
also follows, then, \emph{third},
\[(\alpha, \beta)(\alpha^{-\beta''}, \beta^{-1}) = (\alpha^{-\beta''}, \beta^{-1})(\alpha, \beta) = (\alpha^0, \beta^0). \tag{8}\]
As is well known, this proves that \(\mathfrak{G}\) has the group property, and one can put
\[(\alpha, \beta)^0 = (\alpha^0, \beta^0), \quad (\alpha, \beta)^{-1} = (\alpha^{-\beta''}, \beta^{-1}).\tag{9}\]
Now by \Go{en-q-F90-0-4}{(4)} we have
\FA{q-F90-0-10}\begin{align} (\alpha, \beta) &= (\alpha, \beta^0)(\alpha^0, \beta), \tag{10} \\ (\alpha_1, \beta^0)(\alpha_2, \beta^0) &= (\alpha_1\alpha_2, \beta^0), \tag{11} \\ (\alpha^0, \beta_1)(\alpha^0, \beta_2) &= (\alpha^0, \beta_1\beta_2). \tag{12} .\end{align}
So there is in \(\mathfrak{G}\) an Abelian group of \(m\) elements \((\alpha, \beta^0)\) isomorphic to \(\mathfrak{A}\), and a group of \(n\) elements \((\alpha^0, \beta)\) isomorphic to \(\mathfrak{B}\), and by \Go{en-q-F90-0-10}{(10)} \(\mathfrak{G}\) is the product of these two groups, which have only the principal element \((\alpha^0, \beta^0)\) in common; this gives us the right to denote every element \((\alpha, \beta^0)\) in \(\mathfrak{G}\) for short by \(\alpha\) and every element \((\alpha^0, \beta)\) for short by \(\beta\), and from this it then follows that \(\alpha^0 = \beta^0\) and \((\alpha, \beta) = \alpha\beta\), \(\mathfrak{G} = \mathfrak{A}\mathfrak{B}\). The composition (4) reads
\[\alpha_1\beta_1\alpha_2\beta_2 = \alpha_1\alpha_2^{\beta'_1}\beta_1\beta_2,\]
and (1) is contained in it. (This winter I have been busy with much more general compositions of two groups \(\mathfrak{A}\), \(\mathfrak{B}\) into a product group \(\mathfrak{A}\mathfrak{B}\).)~---

\NFolio{F90}{430}If, for the sake of simplicity, one now denotes the variable of the group determinant \(D\) that corresponds to the element \(\alpha\beta\) by \(\alpha\beta\) itself (instead of \(x_{\alpha\beta}\)), and arranges the determinant in \(n^2\) blocks of \(m^2\) elements each, then
\[D = \left|\begin{array}{c|c|c} \cdots (\alpha\beta_1)(\alpha_1\beta_1)^{-1} \cdots & \cdots & \cdots (\alpha\beta_n)(\alpha_1\beta_1)^{-1} \cdots \\ \dots & \dots & \dots \\ \cdots (\alpha\beta_1)(\alpha_m\beta_1)^{-1} \cdots & \cdots & \cdots (\alpha\beta_n)(\alpha_m\beta_1)^{-1} \cdots \\ \hline \dots & \dots & \dots \\ \hline \cdots (\alpha\beta_1)(\alpha_1\beta_n)^{-1} \cdots & \cdots & \cdots (\alpha\beta_n)(\alpha_1\beta_n)^{-1} \cdots \\ \dots & \dots & \dots \\ \cdots (\alpha\beta_1)(\alpha_m\beta_n)^{-1} \cdots & \cdots & \cdots (\alpha\beta_n)(\alpha_m\beta_n)^{-1} \cdots \end{array}\right|,\]
where in every row of every block \(\alpha\) runs through all \(m\) elements \(\alpha_1, \alpha_2 \cdots \alpha_m\) of \(\mathfrak{A}\) in the same order. From every character \(\psi\) of \(\mathfrak{A}\) and every element \(\beta\) of \(\mathfrak{B}\) I now form the linear function of \(m\) variables
\[(\beta, \psi) = \sum\limits^{\alpha} (\alpha\beta)\psi(\alpha)\]
the powers \(\psi^{\beta''}\) of the characters are likewise characters \(\psi\), and one gets
\[\begin{aligned} \sum\limits^{\alpha} (\alpha\beta)(\alpha_\mu\beta_\nu)^{-1}\psi^{\beta''}(\alpha) &= \sum\limits^{\alpha} (\alpha\beta\beta_\nu^{-1}\alpha_\mu^{-1})\psi^{\beta''}(\alpha) \\ = \sum\limits^{\alpha} \left(\alpha\alpha_\mu^{-\beta'\beta''_\nu}\beta\beta_\nu^{-1}\right)\psi^{\beta''}(\alpha) &= \sum\limits^{\alpha} \left(\alpha\beta\beta_\nu^{-1}\right)\psi^{\beta''}\left(\alpha\alpha_\mu^{\beta'\beta''_\nu}\right) \\ &= \left(\beta\beta_\nu^{-1}, \psi^{\beta''}\right)\psi^{\beta''_\nu}(\alpha_\mu). \end{aligned}\]
If one therefore multiplies (as in Example 3) the multiplicand \(D\) by the multiplier
\[\pm \Psi^n = \left|
\begin{array}{ccc|ccc|ccc} \cdots & \psi_1^{\beta''_1}(\alpha) & \cdots & 0 & \cdot & 0 & 0 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ \cdots & \psi_m^{\beta''_1}(\alpha) & \cdots & 0 & \cdot & 0 & 0 & \cdots & 0 \\ \hline 0 & \cdots & 0 & & & & 0 & \cdots & 0 \\ \hline 0 & \cdots & 0 & 0 & \cdot & 0 & \cdots & \psi_1^{\beta''_n}(\alpha) & \cdots \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \cdots & 0 & 0 & \cdot & 0 & \cdots & \psi_m^{\beta''_n}(\alpha) & \cdots \end{array}\right|,\]
\NFolio{F90}{431}the result is
\[\pm D\Psi^n = \left|\begin{array}{c|c|c} \cdots \left(\beta_1\beta_1^{-1}, \psi_1^{\beta''_1}\right)\psi_1^{\beta''_1}(\alpha) \cdots & \cdots & \cdots \left(\beta_1\beta_n^{-1}, \psi_1^{\beta''_1}\right)\psi_1^{\beta''_n}(\alpha) \cdots \\ \dots & \dots & \dots \\ \cdots \left(\beta_1\beta_1^{-1}, \psi_m^{\beta''_1}\right)\psi_m^{\beta''_1}(\alpha) \cdots & \cdots & \cdots \left(\beta_1\beta_n^{-1}, \psi_m^{\beta''_1}\right)\psi_m^{\beta''_n}(\alpha) \cdots \\ \hline \dots & \dots & \dots \\ \hline \cdots \left(\beta_n\beta_1^{-1}, \psi_1^{\beta''_n}\right)\psi_1^{\beta''_1}(\alpha) \cdots & \cdots & \cdots \left(\beta_n\beta_n^{-1}, \psi_1^{\beta''_n}\right)\psi_1^{\beta''_n}(\alpha) \cdots \\ \dots & \dots & \dots \\ \cdots \left(\beta_n\beta_1^{-1}, \psi_m^{\beta''_n}\right)\psi_m^{\beta''_1}(\alpha) \cdots & \cdots & \cdots \left(\beta_n\beta_n^{-1}, \psi_m^{\beta''_n}\right)\psi_m^{\beta''_n}(\alpha) \cdots \end{array}\right|.\]
This is again the product of the multiplicand
\[\pm \Psi^n = \left|\begin{array}{ccc|ccc|ccc} \psi_1^{\beta''_1}(\alpha_1) & \cdots & \psi_m^{\beta''_1}(\alpha_1) & 0 & \cdot & 0 & 0 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ \psi_1^{\beta''_1}(\alpha_m) & \cdots & \psi_m^{\beta''_1}(\alpha_m) & 0 & \cdot & 0 & 0 & \cdots & 0 \\ \hline 0 & \cdots & 0 & \dots & \dots & \dots & 0 & \cdots & 0 \\ \hline 0 & \cdots & 0 & 0 & \cdot & 0 & \psi_1^{\beta''_n}(\alpha_1) & \cdots & \psi_m^{\beta''_n}(\alpha_1) \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \cdots & 0 & 0 & \cdot & 0 & \psi_1^{\beta''_n}(\alpha_m) & \cdots & \psi_m^{\beta''_n}(\alpha_m) \end{array}\right|\]
and the multiplier
\[\left|\begin{array}{ccc|c|ccc} \left(\beta_1\beta_1^{-1}, \psi_1^{\beta''_1}\right) & \cdots & 0 & \cdots & \left(\beta_1\beta_n^{-1}, \psi_1^{\beta''_1}\right) & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \cdots & \left(\beta_1\beta_1^{-1}, \psi_m^{\beta''_1}\right) & \cdots & 0 & \cdots & \left(\beta_1\beta_n^{-1}, \psi_m^{\beta''_1}\right) \\ \hline \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ \hline \left(\beta_n\beta_1^{-1}, \psi_1^{\beta''_n}\right) & \cdots & 0 & \cdots & \left(\beta_n\beta_n^{-1}, \psi_1^{\beta''_n}\right) & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ 0 & \cdots & \left(\beta_n\beta_1^{-1}, \psi_m^{\beta''_n}\right) & \cdots & 0 & \cdots & \left(\beta_n\beta_n^{-1}, \psi_m^{\beta''_n}\right) \end{array}\right|,\]
which is consequently \(= D\). Hence, if one puts
\[D_\psi = %
,\]
\NFolio{F90}{432}our group determinant
\[D = \prod\limits^{\psi} D_\psi\]
comes out as a product of \(m\) factors of the \(n\)\textsuperscript{th} degree.~---

Every commutator of the group \(\mathfrak{B}\), that is, every element of the form
\[\gamma = \beta_1^{-1}\beta_2^{-1}\beta_1\beta_2,\]
is permutable with every element \(\alpha\) of \(\mathfrak{A}\), because
\[\gamma' \equiv \beta''_1\beta''_2\beta'_1\beta'_2 \equiv 1 \pmod{m},\]
and so \(\gamma\alpha = \alpha^{\gamma'}\gamma = \alpha\gamma\). Let \(\mathfrak{C}\) be the group \emph{generated} by all these commutators \(\gamma\). Among the commutators of the product group \(\mathfrak{G} = \mathfrak{A}\mathfrak{B}\), the first to be noted are the following:
\[\beta^{-1}\alpha^{-1}\beta\alpha = \alpha^{1 - \beta''};\]
if \(e\) denotes the greatest common divisor of all \(n\) numbers \(1 - \beta''\) or \(1 - \beta'\) with \(m\) (or with the highest degree of an element in \(\mathfrak{A}\)), then these commutators form the group \(\mathfrak{A}'\) of all \(a'\) different powers \(\alpha^e\), and \(m = aa'\), where \(a = (\mathfrak{A}', \mathfrak{A})\) is the number of all \(e\)-sided elements, that is, of those elements \(\alpha\) which satisfy the condition \(\alpha^e = \alpha^0\); since to every character \(\chi\) of the group \(\mathfrak{A}'\), for example to its principal character, there correspond exactly \(a\) characters \(\psi\) of the group \(\mathfrak{A}\) which are multiples of \(\chi\) or \emph{include} \(\chi\), that is, which agree with \(\chi\) for all elements of \(\mathfrak{A}'\), it follows that \(a\) is also the number of all \(e\)-sided characters \(\psi = \psi^{\beta'} = \psi^{\beta''}\) of \(\mathfrak{A}\), which would also follow from the isomorphism of \(\mathfrak{A}\) with the character group. Since, further, any commutator whatever of the group \(\mathfrak{G}\) is of the form
\[\begin{gathered} (\alpha_1\beta_1)^{-1}(\alpha_2\beta_2)^{-1}(\alpha_1\beta_1)(\alpha_2\beta_2) \\ = \alpha_1^{\beta''_1(\beta''_2 - 1)}\alpha_2^{\beta''_2(1 - \beta''_1)} \cdot \beta_1^{-1}\beta_2^{-1}\beta_1\beta_2 = \alpha^e\gamma,\end{gathered}\]
all these commutators \emph{generate} the group \(\mathfrak{A}'\mathfrak{C}\), whose index is \((\mathfrak{A}'\mathfrak{C},\penalty300  \mathfrak{A}\mathfrak{B}) = (\mathfrak{A}'\mathfrak{C},\penalty300  \mathfrak{A}\mathfrak{C})(\mathfrak{A}\mathfrak{C},\penalty300  \mathfrak{A}\mathfrak{B}) = a(\mathfrak{C},\penalty300  \mathfrak{B})\). Now if \(\psi\) is an \(e\)-sided character, then the factor of \(D\) corresponding to it,
\[D_\psi = \begin{vmatrix} (\beta_1\beta_1^{-1}, \psi) & \cdots & (\beta_n\beta_1^{-1}, \psi) \\ \dots & \dots & \dots \\ (\beta_1\beta_n^{-1}, \psi) & \cdots & (\beta_n\beta_n^{-1}, \psi) \end{vmatrix},\]
evidently arises from the determinant
\[\begin{vmatrix} y_{\beta_1\beta_1^{-1}} & \cdots & y_{\beta_n\beta_1^{-1}} \\ \dots & \dots & \dots \\ y_{\beta_1\beta_n^{-1}} & \cdots & y_{\beta_n\beta_n^{-1}}\end{vmatrix}\]
\NFolio{F90}{433}of the group \(\mathfrak{B}\) by the linear transformation \(y_\beta = (\beta, \psi)\), and consequently contains the same number of linear factors. But more than this one can probably not conclude in this way.

\Center{\emph{July 8, 1896}.}
\ldots{} Once again I do beg your pardon for my tardiness, for which I could give only a few good reasons, but many bad ones; among the latter is my reprehensible weakness of often letting myself be taken so captive by side questions, quite worthless for the main point of an investigation, that I lose sight of the real goal. Among the good reasons I may perhaps count this one: that, prompted by you, I have been rummaging again through my papers of February 1886 on group determinants and their hypercomplex linear factors.

As to your question of \emph{when} I found the general theorem on the decomposition of the Abelian group determinants into linear character factors, these papers (12 folio pages, dated from February 2 to 17, with formulas and only a few words) tell me only that it must have happened at an \emph{earlier} time already. For by now (with a single exception) they deal only with examples of \emph{non}-Abelian groups, and among these the one of February 17, 1886, which I sent you in April of this year, concerns a group \(\mathfrak{G}\) in which the most general Abelian group \(\mathfrak{A}\) is contained as a divisor; Theorem A above, on the Abelian groups \(\mathfrak{A}\), is of course hidden in this too, and the whole treatment of the determinant of \(\mathfrak{G}\) is obviously modeled on the one that leads to the decomposition of the determinant of \(\mathfrak{A}\), and so to Theorem A; but this Theorem A is no longer mentioned \emph{anywhere}. I was first led to the concept of the general group determinant while studying the discriminant of an arbitrary normal field \(\Omega\), when I considered those (very useful) bases of \(\Omega\) that consist of the conjugates of a single number \(\omega\) (sometimes the system \(\mathfrak{o}\) of all \emph{integers} in \(\Omega\) also has such a basis, for example when \(\omega\) is an \(m\)\textsuperscript{th} root of unity and \(m\) is not divisible by any \NFolio{F90}{434}square, and the same then holds for all divisors of \(\Omega\) as well, for example for all quadratic fields with odd fundamental number); this study probably falls in the time around 1880 or even earlier, and it was then, I suppose, that I found Theorem A; but what prompted me to come back to the group determinants in February 1886, I no longer know.

I add a few remarks on the characters of the Abelian groups \(\mathfrak{A}\). The oldest example of their use can probably be seen in the resolvents of Lagrange (for cyclic \(\mathfrak{A}\)). Next to be named is Legendre's symbol (generalized by Jacobi). The signs \(R\), \(N\) used by Gauss (art. 131) are less fortunate than Legendre's definite introduction of the roots of unity \(\pm 1\), and so it comes about (art. 230) that by the character of a class of forms or of a genus, too, he understands a relation, not a number; the composition of the characters that corresponds to the composition of the genera does stand out clearly (arts. 246--248), but not as a multiplication of numbers. It was Dirichlet (Recherches sur diverses applications etc. \textup{[Investigations on Various Applications of Infinitesimal Analysis to the Theory of Numbers]} § 3) who turned Gauss's genus characters into numbers, by using Legendre's symbol. Further, in his paper on the arithmetic progression, Dirichlet used \emph{all} the characters \(\psi\) (--- without using this name ---) of the Abelian group \(G^{(m)}\) formed by the \(\varphi(m)\) classes of numbers relatively prime to \(m\), and likewise \emph{all} the characters of the group of classes of forms (in the sketch on the representation of infinitely many prime numbers by a quadratic form). After all this it was a natural step to introduce the concept and the name of characters for every Abelian group \(\mathfrak{A}\), as I did in the third edition of Dirichlet's Zahlentheorie. There (in the fourth edition, p. 612), to establish the existence of the characters, I pointed to § 149, that is, to the representation of the elements of \(\mathfrak{A}\) as products of powers of fundamental elements; but on principle I prefer the following way, which presupposes nothing of this representation. If \(\mathfrak{A}\) is a divisor of \(\mathfrak{B}\), then in every character \(\chi\) of \(\mathfrak{B}\) there is \emph{contained} a character \(\psi\) of \(\mathfrak{A}\) (which agrees with \(\chi\) for all elements of \(\mathfrak{A}\)); I call \(\psi\) \emph{the} divisor of \(\chi\) relating to \(\mathfrak{A}\), and conversely \(\chi\) \emph{a} multiple of \(\psi\). Then the theorem follows quite \NFolio{F90}{435}easily by induction: If \(\psi\) is a character of \(\mathfrak{A}\), then the index \((\mathfrak{A}, \mathfrak{B})\) [--- by \((\mathfrak{A}, \mathfrak{B})\) I denote in the \emph{general} theory of groups, too, the number of different complexes \(\mathfrak{A}\beta\) of which the complex \(\mathfrak{A}\mathfrak{B}\) consists ---] is at the same time the exact number of different characters \(\chi\) of \(\mathfrak{B}\) that are multiples of \(\psi\). This is clear for \((\mathfrak{A}, \mathfrak{B}) = 1\), that is, \(\mathfrak{A} = \mathfrak{B}\), and once it is proved for all cases \((\mathfrak{A}, \mathfrak{B}) < m\), it also holds for \((\mathfrak{A}, \mathfrak{B}) = m\); for either there is a group \(\mathfrak{C}\), different from \(\mathfrak{A}\) and \(\mathfrak{B}\), that is a divisor of \(\mathfrak{B}\) and a multiple of \(\mathfrak{A}\), or there is not; in both cases the conclusion follows easily, because in the first case \(m = (\mathfrak{A},\penalty300  \mathfrak{B}) = (\mathfrak{A},\penalty300  \mathfrak{C})(\mathfrak{C},\penalty300  \mathfrak{B})\), so that \((\mathfrak{A}, \mathfrak{C})\) and \((\mathfrak{C}, \mathfrak{B}) < m\), and because in the second case \(\mathfrak{B} = \mathfrak{A} + \mathfrak{A}\beta + \mathfrak{A}\beta^2 + \cdots\). But this contains everything about the existence and number of the characters, and the theorem is very useful besides.

The way in which Dirichlet (for the arithmetic progression) shows that his series \(L_2\) of the second kind have limits different from zero, because these limits occur as factors of the number of classes of quadratic forms, led me, since I knew the quadratic fields as cyclotomic fields, to the remark (3rd ed., p. 596 and 4th ed., p. 625) that a similar argument also holds for the series \(L_3\) of the third kind; for if one considers the cyclotomic field \(K_m\) formed from the \(m\)\textsuperscript{th} roots of unity, and applies Kummer's theorem on its prime ideals, then the product of all \(\varphi(m)\) of Dirichlet's series \(L\) is identical with the sum \(\sum N(\mathfrak{a})^{-s}\), where \(\mathfrak{a}\) runs through all \emph{ideals relatively prime} to \(m\). I do not know whether Kummer himself stated this application, but I hardly think so.

Since, in asking when Theorem A above was found, you mention the number of classes of ideals in an arbitrary cyclotomic field, I would like to write to you (as I did recently to Weber too) about a beautiful economy\Fn{[Cf. XLI.]}, at the risk that you, like me, have known it for a long time. For the identity
\[\sum\limits^{\mathfrak{a}} N(\mathfrak{a})^{-s} = \prod\limits^{\psi} \sum\limits^{n} \psi(n) n^{-s}\tag{1}\]
also holds when \(\mathfrak{a}\) runs through \emph{all} ideals in \(K_m\), and \(n\) through \emph{all natural} numbers, provided that each of the \(\varphi(m)\) characters \(\psi\) \NFolio{F90}{436}of the group \(G^{(m)}\) is given an extended meaning, so that \(\psi\) takes for \emph{every rational integer} \(x\) a definite value \(\psi(x)\), which agrees with the original \(\psi(x)\) when \(x\) is relatively prime to \(m\), and which also satisfies the laws \(\psi(x + m) = \psi(x)\) and \(\psi(xy) = \psi(x)\psi(y)\). Such an extension of a given character \(\psi\) of \(G^{(m)}\) can in general be made in several ways (their number is a power of 2); but of these only a \emph{single} one satisfies the ideal identity (1) above, and it is completely determined by the requirement that \(\psi(x)\) is to \emph{vanish} for \emph{the fewest possible} numbers \(x\). A character \(\psi\) extended in this way I call a \emph{natural} character of \(G^{(m)}\). Now the economy I praised above consists, to begin with, in this: that if \(a\) is a divisor of \(m\), all \(\varphi(a)\) natural characters of \(G^{(a)}\) are also natural characters of \(G^{(m)}\); if one therefore denotes by \(\varphi'(m)\) the number of all \emph{primitive} natural characters of \(G^{(m)}\), namely those that belong to no group \(G^{(a)}\) with smaller \(a\), then
\[\sum \varphi'(a) = \varphi(m) \tag{2}\]
hence \(\varphi'(ab) = \varphi'(a)\varphi'(b)\) when \(a\), \(b\) are relatively prime, and for a prime number \(p\) we have \(\varphi'(p) = p - 2\) and \(\varphi'(p^n) = (p - 1)^2 p^{n-2}\) if \(n > 1\); further, \(\varphi'(2m) = 0\) when \(m\) is odd (after all, we also have \(K_{2m} = K_m\)). But the economy reveals itself most beautifully in the fact that the identity (1) holds, in the following sense, for \emph{every} cyclotomic field \(\Omega\). If \(m\) has been chosen so that \(\Omega\) is a divisor of \(K_m\), and if \(H\) is the group of number classes \(h \pmod{m}\) to which \(\Omega\) belongs, so that \(H\) is a divisor of \(G^{(m)}\), then the identity (1) holds when \(\mathfrak{a}\) runs through all ideals in \(\Omega\), and \(\psi\) through all those natural characters of \(G^{(m)}\) that satisfy the condition \(\psi(h) = 1\) (all multiples of the principal character of \(H\)); this is, so to speak, the analytic expression of my general theorem on the prime ideals of \(\Omega\) (C. R. of the Paris Academy of May 24, 1880).~---

For the bad reasons mentioned above I have not yet got around to a thorough study of your paper “\Go{en-F49}{Über vertauschbare Matrizen}”; but I believe I can assure you that even in my attempts to derive the decomposition into linear factors in a simpler way, which I took up again now and then \emph{after} 1887, I did \emph{not} hit on your paths at all. Still, a number of things in it strike me \NFolio{F90}{437}as akin to my hypercomplex factors of the group determinants; but I can no longer go into those today. Perhaps tomorrow I will get around to letting the Armada of these strange ships put to sea; but then, I suppose, it will be: Frobenius afflavit et dissipavit! [Frobenius blew upon them and scattered them!] \ldots

\Center{\emph{July 13, 1896}.}
\ldots{} First let me mention that my example of February 17, 1886, is presented more completely and more prettily in the form \(AB = BC\), where \(A\), \(B\), \(C\) denote not determinants but the following systems, matrices, forms:
\[\begin{gathered} \left\{\begin{array}{ccc|ccc} x_{11^{-1}} & \cdots & x_{m1^{-1}} & y_{11} & \cdots & y_{m1} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ x_{1m^{-1}} & \cdots & x_{mm^{-1}} & y_{1m} & \cdots & y_{mm} \\ \hline y_{11} & \cdots & y_{m1} & x_{11^{-1}} & \cdots & x_{m1^{-1}} \\ \dots & \dots & \dots & \dots & \dots & \dots \\ y_{1m} & \cdots & y_{mm} & x_{1m^{-1}} & \cdots & x_{mm^{-1}} \end{array}\right\} = A. \\ \left\{\begin{array}{cc|c|cc} \psi_1(1), & 0 & \cdots & \psi_m(1), & 0 \\ \dots & \dots & \dots & \dots & \dots \\ \psi_1(m), & 0 & \cdots & \psi_m(m), & 0 \\ \hline 0, & \psi_1^{-1}(1) & \cdots & 0, & \psi_m^{-1}(1) \\ \dots & \dots & \dots & \dots & \dots \\ 0, & \psi_1^{-1}(m) & \cdots & 0, & \psi_m^{-1}(m) \end{array}\right\} = B, \\ \left\{\begin{array}{cc|ccc|cc} u_1, & v'_1 & 0 & \cdots & 0 & 0, & 0 \\ v_1, & u'_1 & 0 & \cdots & 0 & 0, & 0 \\ \hline 0, & 0 & \dots & \dots & \dots & 0, & 0 \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ 0, & 0 & \dots & \dots & \dots & 0, & 0 \\ \hline 0, & 0 & 0 & \cdots & 0 & u_m, & v'_m \\ 0, & 0 & 0 & \cdots & 0 & v_m, & u'_m \end{array}\right\} = C. \end{gathered}\]
From this there then follows the theorem on the decomposition of the group determinant \(D\) into the factors \(u_\mu u'_\mu - v_\mu v'_\mu\). But you must have seen through that long ago. In what follows I am concerned exclusively with the \emph{first} example (the case \(m = 3\)) of February 2 and 3, 1886; it was also on this example that I \emph{first} carried out the decomposition into hypercomplex linear \NFolio{F90}{438}factors at that time, and it was only this success that led me, somewhat \emph{later} (in any case before February 15), to take up the quaternion group; I believe I wrote to you that the order was the reverse; but that was a mistake. Well then! We had \(1 + \varrho + \varrho^2 = 0\) and
\[\begin{vmatrix} x_1 & x_2 & x_3 & x_4 & x_5 & x_6 \\ x_3 & x_1 & x_2 & x_5 & x_6 & x_4 \\ x_2 & x_3 & x_1 & x_6 & x_4 & x_5 \\ x_4 & x_5 & x_6 & x_1 & x_2 & x_3 \\ x_5 & x_6 & x_4 & x_3 & x_1 & x_2 \\ x_6 & x_4 & x_5 & x_2 & x_3 & x_1 \end{vmatrix} = (u + v)(u - v)(u_1 u_2 - v_1 v_2)^2.\]
\[\begin{aligned} u &= x_1 + x_2 + x_3, & u_1 &= x_1 + \varrho x_2 + \varrho^2 x_3, & u_2 &= x_1 + \varrho^2 x_2 + \varrho x_3, \\ v &= x_4 + x_5 + x_6, & v_1 &= x_4 + \varrho x_5 + \varrho^2 x_6, & v_2 &= x_4 + \varrho^2 x_5 + \varrho x_6 \end{aligned}\]
so that
\[\begin{aligned} u_1 u_2 &= x_1^2 + x_2^2 + x_3^2 - x_1 x_2 - x_1 x_3 - x_2 x_3, \\ v_1 v_2 &= x_4^2 + x_5^2 + x_6^2 - x_4 x_5 - x_4 x_6 - x_5 x_6. \end{aligned}\]
Now let
\[\begin{gathered} u_1 u_2 - v_1 v_2 = \alpha\beta, \\ \begin{aligned} \alpha &= \alpha_1 x_1 + \alpha_2 x_2 + \alpha_3 x_3 + \alpha_4 x_4 + \alpha_5 x_5 + \alpha_6 x_6, \\ \beta &= \beta_1 x_1 + \beta_2 x_2 + \beta_3 x_3 + \beta_4 x_4 + \beta_5 x_5 + \beta_6 x_6. \end{aligned} \end{gathered}\]
In addition, subtraction, multiplication I calculate with the 12 coefficients \(\alpha_r\), \(\beta_r\) as with ordinary numbers, and only when they are multiplied \emph{by one another} do I give up the commutative law, while it is to remain in force when they are multiplied by ordinary numbers and by the variables \(x_r\). The associative and distributive laws are likewise assumed throughout. The requirement that the coefficients \((rs)\) of \(x_r x_s\) in \(u_1 u_2 - v_1 v_2\) and in \(\alpha\beta\) be identical then gives 21 conditions; to be able to do something with them, I put (even if generality suffers by it)
\[\alpha_1 = 1, \quad \beta_1 = 1, \tag{A}\]
so that the requirement \((11) = \alpha_1\beta_1 = 1\) is satisfied. Then it follows that
\[\left\{ \begin{aligned} (12) &= \alpha_2 + \beta_2 = -1, & \beta_2 &= -1 - \alpha_2, \\ (13) &= \alpha_3 + \beta_3 = -1, & \beta_3 &= -1 - \alpha_3, \\ (14) &= \alpha_4 + \beta_4 = 0, & \beta_4 &= -\alpha_4, \\ (15) &= \alpha_5 + \beta_5 = 0, & \beta_5 &= -\alpha_5, \\ (16) &= \alpha_6 + \beta_6 = 0, & \beta_6 &= -\alpha_6, \end{aligned} \right. \tag{B}\]
\NFolio{F90}{439}next
\[\left\{ \begin{aligned} (22) &= \alpha_2\beta_2 = 1, & \alpha_2^2 &= -1 - \alpha_2, \\ (33) &= \alpha_3\beta_3 = 1, & \alpha_3^2 &= -1 - \alpha_3, \\ (23) &= \alpha_2\beta_3 + \alpha_3\beta_2 = -1, & \alpha_2\alpha_3 + \alpha_3\alpha_2 &= +1 - \alpha_2 - \alpha_3, \end{aligned} \right. \tag{C}\]
further
\[\left\{ \begin{aligned} (44) &= \alpha_4\beta_4 = -1, & \alpha_4^2 &= 1, \\ (55) &= \alpha_5\beta_5 = -1, & \alpha_5^2 &= 1, \\ (66) &= \alpha_6\beta_6 = -1, & \alpha_6^2 &= 1, \\ (45) &= \alpha_4\beta_5 + \alpha_5\beta_4 = 1, & \alpha_4\alpha_5 + \alpha_5\alpha_4 &= -1, \\ (46) &= \alpha_4\beta_6 + \alpha_6\beta_4 = 1, & \alpha_4\alpha_6 + \alpha_6\alpha_4 &= -1, \\ (56) &= \alpha_5\beta_6 + \alpha_6\beta_5 = 1, & \alpha_5\alpha_6 + \alpha_6\alpha_5 &= -1, \end{aligned} \right. \tag{D}\]
finally
\[\left\{ \begin{aligned} (24) &= \alpha_2\beta_4 + \alpha_4\beta_2 = 0, & \alpha_2\alpha_4 + \alpha_4\alpha_2 &= -\alpha_4, \\ (34) &= \alpha_3\beta_4 + \alpha_4\beta_3 = 0, & \alpha_3\alpha_4 + \alpha_4\alpha_3 &= -\alpha_4, \\ (25) &= \alpha_2\beta_5 + \alpha_5\beta_2 = 0, & \alpha_2\alpha_5 + \alpha_5\alpha_2 &= -\alpha_5, \\ (35) &= \alpha_3\beta_5 + \alpha_5\beta_3 = 0, & \alpha_3\alpha_5 + \alpha_5\alpha_3 &= -\alpha_5, \\ (26) &= \alpha_2\beta_6 + \alpha_6\beta_2 = 0, & \alpha_2\alpha_6 + \alpha_6\alpha_2 &= -\alpha_6, \\ (36) &= \alpha_3\beta_6 + \alpha_6\beta_3 = 0, & \alpha_3\alpha_6 + \alpha_6\alpha_3 &= -\alpha_6. \end{aligned} \right. \tag{E}\]
To begin with, (A) and (B) give us a ray of hope! For we get
\[\alpha + \beta = 2x_1 - x_2 - x_3, \quad \text{hence} \quad \beta\alpha = \alpha\beta, \tag{F}\]
that is, the linear factors of the group determinant are all \emph{permutable} with one another, which makes them considerably more useful.

If one now considers that from (C) it also follows that
\[\alpha_2^3 = \alpha_3^3 = 1,\]
further from (D), for example, that
\[(\alpha_4\alpha_5)^2 = -1 - \alpha_4\alpha_5 = \alpha_5\alpha_4, \quad (\alpha_4\alpha_5)^3 = (\alpha_5\alpha_4)^3 = 1,\]
and from (C) and (E), for example, that
\[\alpha_2\alpha_4 = \alpha_4\alpha_2^2, \quad \alpha_4\alpha_2 = \alpha_2^2\alpha_4, \quad (\alpha_2\alpha_4)^2 = (\alpha_4\alpha_2)^2 = 1,\]
then one is driven almost by force to the remark that the 15 conditions (C), (D), (E) are satisfied without contradiction \NFolio{F90}{440}if one \emph{assumes, for example}, that the six numbers \(\alpha_r\), when multiplied, obey the laws of our group
\[\begin{array}{c||c|c|c|c|c} \hline 1 & \alpha_2 & \alpha_3 & \alpha_4 & \alpha_5 & \alpha_6 \\ \hline\hline \alpha_2 & \alpha_3 & 1 & \alpha_5 & \alpha_6 & \alpha_4 \\ \hline \alpha_3 & 1 & \alpha_2 & \alpha_6 & \alpha_4 & \alpha_5 \\ \hline \alpha_4 & \alpha_6 & \alpha_5 & 1 & \alpha_3 & \alpha_2 \\ \hline \alpha_5 & \alpha_4 & \alpha_6 & \alpha_2 & 1 & \alpha_3 \\ \hline \alpha_6 & \alpha_5 & \alpha_4 & \alpha_3 & \alpha_2 & 1\end{array} \tag{G}\]
and that, besides, the two sums
\[\eta = 1 + \alpha_2 + \alpha_3, \quad \omega = \alpha_4 + \alpha_5 + \alpha_6\tag{H}\]
\emph{vanish}; at the same time the numbers \(\beta_r^{-1}\) then form an isomorphic group.

With this result I was entirely content at the time (on February 3, 1886), and because it seemed very remarkable to me, I went straight on to other examples, first to a group of degree ten, but then to the quaternion group (whose existence was close at hand, but had probably remained unknown to me until then), and here I was delighted by the appearance of the sum of four squares. It was also then that I first constructed examples of normal fields with quaternion group, in which I succeeded only after several vain attempts, when I recognized that the biquadratic Abelian field contained in them (a product of three quadratic fields) absolutely must be \emph{real}. But that this quaternion group plays so great a role in the non-Abelian (Hamiltonian) groups that have only normal divisors, I found only last year (though I have still not got around to finishing the paper).

I return to the example above, the permutations of three letters. Evidently the solution of the conditions (C), (D), (E) determined by (G) together with \(\eta = 0\), \(\omega = 0\) is only a particular one, as one sees already from the fact that these conditions are symmetric both with respect to \(\alpha_2\), \(\alpha_3\) and with respect to \(\alpha_4\), \(\alpha_5\), \(\alpha_6\). But besides these two solutions there are probably \NFolio{F90}{441}infinitely many other ways of expressing all the products of the numbers \(\alpha_r\) linearly in terms of these numbers so that the conditions (C), (D), (E) are satisfied and the associative and distributive laws preserved. For although one can easily prove that
\[\eta^2 = 0, \quad \omega^2 = 0, \quad \eta\omega + \omega\eta = 0\]
must hold, that \(\eta\) and \(\omega\) themselves must be \(= 0\) is something I have \emph{not} been able to establish. Of course, one might well say: since \(u_1\), \(u_2\) depend only on the differences \(x_2 - x_1\), \(x_3 - x_1\), and likewise \(v_1\), \(v_2\) only on the differences \(x_5 - x_4\), \(x_6 - x_4\), one can demand from the outset that \(\alpha\), \(\beta\) too depend only on these four differences, and that, after all, is what the conditions \(\eta = 0\), \(\omega = 0\) mean. Since, further, these differences can conversely be expressed in terms of the four independent variables \(u_1\), \(u_2\), \(v_1\), \(v_2\), the whole thing finally comes down to a decomposition of the bilinear form or determinant
\[u_1 u_2 - v_1 v_2 = \alpha\beta\]
into linear factors
\[\alpha = \varkappa_1 u_1 + \varkappa_2 u_2 + \lambda_1 v_1 + \lambda_2 v_2, \quad \beta = \mu_1 u_1 + \mu_2 u_2 + \nu_1 v_1 + \nu_2 v_2,\]
where, by the solution above, the coefficients \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\) become very cute \emph{divisors of zero}!

This past week I have spent a good deal of time on the conditions (C), (D), (E), and if you wish, I will gladly write out for you as well everything I found in doing so. But I think it very possible that after today's sample you will attach no value at all to the whole decomposition into hypercomplex factors; my own opinion of it sways back and forth. \ldots

\Center{\emph{December 5, 1896}.}
\ldots{} I set about the proof sheets at once, with the best intention of working thoroughly through the subject itself as I went, but I soon saw that this would take me much more time than you would like; so my run-up carried me only to about the tenth page, and then I contented myself with \NFolio{F90}{442}just reading through the rest, to take in the main content. It fills me with sincere admiration; difficult as the great task was, the fruit of your immense labor has turned out just as rewarding, and it adds a new leaf to your wreath of fame. What also pleases me quite particularly is that your preliminary work now appears in a new light too.

All this, as I have told you once before, I would never have brought off, but I am all the happier to have given you the first occasion for this beautiful work. \ldots

\Center{\emph{April 13, 1897}.}
\ldots{} That is also why I am not yet able to take in what you tell me about the groups with the complete clarity it requires; but you have given me great joy with it all the same; for as far as I understand it, I am left in no doubt that you have taken another great step on your path of victory, and if my castle in the air of phantom numbers is destroyed in the process, I am not at all sad about it, but glad that you are uncovering the real heart of the matter; nor do I doubt at all that you will overcome the last difficulties just as you did last year. \ldots

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Each entry leads to a page of the print on which the term stands, in both texts. The two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, the word stands in parentheses. Where no work is named, the word is ordinary mathematical English. ``Our own rendering'' means that we found no established term.\par\smallskip
\noindent The English books of the time do not have one common vocabulary for these subjects. Burnside writes self-conjugate subgroup, permutable, conjugate set, soluble and group-characteristic where Miller, Blichfeldt and Dickson write invariant subgroup, commutative, complete set of conjugates, solvable and characteristic; Bôcher calls invariant factors what Frobenius calls elementary divisors, and Baker and Salmon say deficiency for the genus. The translation mostly keeps the author’s own words, even where they have another meaning today, and the last column gives today’s word or says how he uses the old one.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
% \TermRow{number}{German}{English}{page of the print}{page, reference and remark}
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{de-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{de-f-#4}{\PageFor{de-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{Groups}
\TermRow{1}{Hauptelement}{principal element}{F17-219}{1879d, p.~219. \Go{ref-1}{[1] Burnside}, p.~54 (\emph{identical operation}); \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~21 (\emph{identity}). The identity element, written \(E\).}
\TermRow{2}{Hauptgruppe}{principal group}{F17-219}{1879d, p.~219. The group that consists of the principal element alone, today the trivial group.}
\TermRow{3}{Complex}{complex}{F45-163}{1895a, p.~163. Any system of elements of a group, whether or not it is a group itself. An element may be counted several times.}
\TermRow{4}{Divisor einer Gruppe}{divisor of a group}{F17-220}{1879d, p.~220. \Go{ref-1}{[1] Burnside}, p.~30 (\emph{sub-group}). A subgroup. The early papers say that a group is divisible by its subgroups.}
\TermRow{5}{grösster gemeinsamer Divisor von Gruppen}{greatest common divisor of groups}{F17-220}{1879d, p.~220. Their intersection. The least common multiple (\Go{en-f-F45-166}{1895a, p.~166}) is the group that they generate together.}
\TermRow{6}{vertauschbar}{commuting}{F12-3}{1878a, p.~3. \Go{ref-1}{[1] Burnside}, p.~12 (\emph{permutable}); \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~19 (\emph{commutative}). Said of elements, forms, matrices and complexes. An element commutes with a group when it transforms the group into itself; today it normalizes the group.}
\TermRow{7}{ähnliche Elemente}{similar elements}{F34-278}{1887b, p.~278. \Go{ref-1}{[1] Burnside}, p.~28 (\emph{conjugate operations}). An earlier word for conjugate elements.}
\TermRow{8}{Classe conjugirter Elemente}{class of conjugate elements}{F45-173}{1895a, p.~173. \Go{ref-1}{[1] Burnside}, p.~60 (\emph{conjugate set}); \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~59 (\emph{complete set of conjugates}). Today a conjugacy class.}
\TermRow{9}{inverse Classe; zweiseitige Classe}{inverse class; two-sided class}{F91-987}{1896d, p.~987. \Go{ref-1}{[1] Burnside}, p.~59 (\emph{inverse sets, self-inverse set}). A two-sided class contains the inverses of its elements. Today it is called a real class.}
\TermRow{10}{Abtheilung}{division}{F50-702}{1896c, p.~702. Our own rendering. The classes to which the powers \(F^r\) of an element belong, for all \(r\) relatively prime to its order. Today often called a rational class.}
\TermRow{11}{invariante Untergruppe}{invariant subgroup}{F45-168}{1895a, p.~168. \Go{ref-1}{[1] Burnside}, p.~30 (\emph{self-conjugate sub-group}); \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~67. Today a normal subgroup.}
\TermRow{12}{monotypische Untergruppe}{monotypic subgroup}{F34-285}{1887b, p.~285. \Go{ref-1}{[1] Burnside}, p.~30 (\emph{self-conjugate sub-group}). An earlier word for an invariant subgroup.}
\TermRow{13}{charakteristische Untergruppe}{characteristic subgroup}{F45-183}{1895a, p.~183. \Go{ref-1}{[1] Burnside}, p.~92; \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~71. A subgroup that every automorphism carries into itself.}
\TermRow{14}{invariantes Element}{invariant element}{F46-981}{1895b, p.~981. \Go{ref-1}{[1] Burnside}, p.~30 (\emph{self-conjugate operation}); \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~21 (\emph{invariant substitution}). An element of the center.}
\TermRow{15}{Commutator, Commutatorgruppe}{commutator, commutator group}{F92-1348}{1896e, p.~1348. \Go{ref-1}{[1] Burnside}, p.~55 (\emph{derived group}); \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~69 (\emph{commutator subgroup}). The word commutator is taken from Dedekind.}
\TermRow{16}{Factorgruppe}{factor group}{F45-168}{1895a, p.~168. \Go{ref-1}{[1] Burnside}, p.~39; \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~34 (\emph{quotient group})}
\TermRow{17}{holoedrisch isomorph}{holohedrically isomorphic}{F45-169}{1895a, p.~169. \Go{ref-1}{[1] Burnside}, p.~21 (\emph{simply isomorphic}); \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~34 (\emph{simply isomorphic}). Today simply isomorphic.}
\TermRow{18}{meroedrisch isomorph, homomorph}{merohedrically isomorphic, homomorphic}{F45-168}{1895a, p.~168. \Go{ref-1}{[1] Burnside}, p.~37 (\emph{multiply isomorphic}); \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~238 (\emph{multiply isomorphic}). There is a homomorphism of one group onto the other, for example of a group onto its factor group. The papers of the 1890s have the first word, the later ones the second (\Go{en-f-F62-209}{1906b, p.~209}).}
\TermRow{19}{Isomorphismus der Gruppe in sich}{isomorphism of the group with itself}{F45-184}{1895a, p.~184. \Go{ref-1}{[1] Burnside}, p.~82; \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~46 (\emph{automorphism}). Today an automorphism.}
\TermRow{20}{Hauptreihe}{principal series}{F46-981}{1895b, p.~981. \Go{ref-1}{[1] Burnside}, p.~69 (\emph{chief-series}); \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~178 (\emph{chief series}). A series of invariant subgroups that cannot be refined. Today a chief series.}
\TermRow{21}{lückenlose Reihe charakteristischer Untergruppen}{gapless series of characteristic subgroups}{F47-1027}{1895c, p.~1027. \Go{ref-1}{[1] Burnside}, p.~93 (\emph{characteristic series}). A series into which no further characteristic subgroup can be put.}
\TermRow{22}{Kompositionsreihe, Kompositionsfaktoren}{composition series, composition factors}{F88-542}{1916, p.~542. \Go{ref-1}{[1] Burnside}, p.~65 (\emph{composition-series}); \Go{ref-1}{[1] Burnside}, p.~74 (\emph{composition-factors}). In 1893 the composition factors are numbers, the orders of the factor groups. In 1916 they are the groups themselves.}
\TermRow{23}{Teil, Teilgruppe}{part, part group}{F88-542}{1916, p.~542. Our own rendering. Of a group: a factor group of one of its subgroups. Today a section or subquotient.}
\TermRow{24}{aequivalent \(\pmod{\mathfrak{G}}\)}{equivalent \(\pmod{\mathfrak{G}}\)}{F45-165}{1895a, p.~165. \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~67. Said of two elements in the same coset of \(\mathfrak{G}\), which need not be invariant. The older papers also say congruent.}
\TermRow{25}{Doppelmodul}{double modulus}{F34-273}{1887b, p.~273. \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~25 (\emph{double co-set}). The pair of groups \(\mathfrak{G}\), \(\mathfrak{H}\). Elements that are congruent with respect to it lie in the same double coset \(\mathfrak{G}A\mathfrak{H}\).}
\TermRow{26}{Geschlecht, Hauptgeschlecht}{genus, principal genus}{F17-222}{1879d, p.~222. The cosets of a subgroup in a commutative group, and the subgroup itself. The words come from the theory of quadratic forms.}
\TermRow{27}{primäre, elementare Gruppe}{primary, elementary group}{F17-219}{1879d, p.~219. A primary group has a power of a prime as its order. An elementary group is cyclic in 1879; in 1902 (\Go{en-f-F54-358}{1902a, p.~358}) it is a group without characteristic subgroups, that is, a direct product of isomorphic simple groups.}
\TermRow{28}{unzerlegbare, irreductible Gruppe}{indecomposable, irreducible group}{F17-221}{1879d, p.~221. In the paper of 1879 a commutative group that is not the product of two relatively prime factors.}
\TermRow{29}{Basis, Rang einer Gruppe}{basis, rank of a group}{F17-219}{1879d, p.~219. \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~92 (\emph{rank}); \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~89 (\emph{base}); \Go{ref-1}{[1] Burnside}, p.~101 (\emph{set of independent generating operations}). The rank is the smallest number of elements in a basis of a commutative group.}
\TermRow{30}{Substitution}{substitution}{F34-290}{1887b, p.~290. \Go{ref-1}{[1] Burnside}, p.~6 (\emph{permutation}); \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~17. In the papers on groups mostly a permutation of symbols, elsewhere a linear substitution.}
\TermRow{31}{eigentliche, uneigentliche Permutation}{even, odd permutation}{F32-282}{1886, p.~282. He also writes gerade, ungerade. Of substitutions of a form, proper and improper are kept.}
\TermRow{32}{Grad und Classe einer Gruppe}{degree and class of a group}{F55-455}{1902b, p.~455. \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~47. For a group of permutations, the class is the smallest number of symbols that a permutation other than the identity moves. A transitive group of degree \(n\) and class \(n-1\) is today a Frobenius group.}
\TermRow{33}{metacyklische Gruppe}{metacyclic group}{F51-852}{1901b, p.~852. \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~12. Mostly the group of order \(pq\) that belongs to a divisor \(q\) of \(p-1\). In the paper on the crystal classes (\Go{en-f-F77-686}{1911f, p.~686}) it is the dihedral group of order \(6\).}
\TermRow{34}{Vierergruppe}{four-group}{F77-684}{1911f, p.~684. \Go{ref-1}{[1] Burnside}, p.~445 (\emph{quadratic group}); \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~65. The noncyclic group of order \(4\).}
\TermRow{35}{Bewegungsgruppe}{group of motions}{F76-655}{1911e, p.~655. Our own rendering. A group of substitutions, not necessarily homogeneous, whose homogeneous parts leave a positive Hermitian form unchanged. In space these are the groups of crystallography.}
\Subhead{Characters and representations}
\TermRow{36}{Charakter einer Gruppe}{character of a group}{F91-992}{1896d, p.~992. \Go{ref-1}{[1] Burnside}, p.~282 (\emph{group-characteristic}); \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~262 (\emph{characteristic}). A system of numbers, one for each class. Without an adjective it is an irreducible character of today.}
\TermRow{37}{Hauptcharakter}{principal character}{F91-995}{1896d, p.~995. \Go{ref-1}{[1] Burnside}, p.~282 (\emph{characteristic of the identical representation}). The character that is everywhere \(1\), today also the trivial character.}
\TermRow{38}{linearer Charakter, Charakter ersten Grades}{linear character, character of the first degree}{F92-1350}{1896e, p.~1350. A homomorphism of the group into the roots of unity.}
\TermRow{39}{relativer Charakter}{relative character}{F91-1009}{1896d, p.~1009. Our own rendering. Belongs to an invariant subgroup \(\mathfrak{H}\) of \(\mathfrak{H}'\), with elements in one class when they are conjugate in \(\mathfrak{H}'\). It is, up to a factor, the restriction of a character of \(\mathfrak{H}'\).}
\TermRow{40}{zusammengesetzter Charakter}{composite character}{F56-330}{1903a, p.~330. A sum of characters with positive integral coefficients, that is, the character of any representation. In 1900 (\Go{en-f-F97-518}{1900, p.~518}) every integral combination has this name.}
\TermRow{41}{uneigentlicher Charakter}{improper character}{F64-428}{1907, p.~428. Our own rendering. An integral combination of characters in which negative coefficients may occur. Today a virtual or generalized character.}
\TermRow{42}{Composition der Charaktere}{composition of the characters}{F95-331}{1899a, p.~331. \Go{ref-1}{[1] Burnside}, p.~286 (\emph{compounding the representations}). The multiplication of characters, which belongs to the tensor product of representations.}
\TermRow{43}{Gruppendeterminante}{group determinant}{F92-1343}{1896e, p.~1343. \Go{ref-8}{[8] Curtis}; \Go{ref-9}{[9] Hawkins}. The determinant \(\lvert x_{PQ^{-1}}\rvert\), with a variable \(x_R\) for each element \(R\) of the group.}
\TermRow{44}{Gruppenmatrix}{group matrix}{F56-331}{1903a, p.~331. \Go{ref-8}{[8] Curtis}; \Go{ref-9}{[9] Hawkins}. The matrix \((x_{PQ^{-1}})\), today the general element of the group algebra in the regular representation.}
\TermRow{45}{Primfactor, Primfunction}{prime factor, prime function}{F92-1350}{1896e, p.~1350. \Go{ref-8}{[8] Curtis}; \Go{ref-9}{[9] Hawkins}. A prime function is an irreducible polynomial. Each prime factor of the group determinant belongs to an irreducible representation, and its degree is the exponent with which it occurs.}
\TermRow{46}{antistrophe Gruppenmatrix}{antistrophic group matrix}{F56-331}{1903a, p.~331. Our own rendering. The matrix \((x_{S^{-1}R})\). It belongs to multiplication on the other side and commutes with the group matrix.}
\TermRow{47}{Darstellung einer Gruppe}{representation of a group}{F93-998}{1897, p.~998. \Go{ref-1}{[1] Burnside}, p.~269. By linear substitutions or matrices. In older papers also by permutations.}
\TermRow{48}{primitive Darstellung}{primitive representation}{F93-1007}{1897, p.~1007. \Go{ref-1}{[1] Burnside}, p.~270 (\emph{irreducible representation}). Today an irreducible representation. It has nothing to do with primitive groups of substitutions.}
\TermRow{49}{Darstellungen erster, zweiter, dritter Art}{representations of the first, second, third kind}{F61-186}{1906a, p.~186. Real, quaternionic and complex representations of today. Those of the second kind have a real character but no real form.}
\TermRow{50}{Spur}{trace}{F95-330}{1899a, p.~330. \Go{ref-1}{[1] Burnside}, p.~282 (\emph{sum of the multipliers}). The word is taken from Dedekind.}
\TermRow{51}{charakteristische Einheit}{characteristic unit}{F56-330}{1903a, p.~330. Our own rendering. A solution of \(\sum a_R a_S = a_T\) \((RS=T)\) that is not zero. Today an idempotent of the group algebra.}
\TermRow{52}{associirte Charaktere, Zerlegungen}{associated characters, partitions}{F97-527}{1900, p.~527. Two characters of the symmetric group that differ by the sign character as a factor, and two conjugate partitions (\Go{en-f-F56-342}{1903a, p.~342}).}
\TermRow{53}{Charakteristik eines Charakters}{characteristic of a character}{F97-523}{1900, p.~523. Two rows of \(r\) numbers that describe a character of the symmetric group. Today the Frobenius coordinates of a partition; \(r\) is the rank.}
\TermRow{54}{Dimension eines Charakters}{dimension of a character}{F59-561}{1904, p.~561. Not the degree. For the symmetric group it is \(n\) minus the greatest part of the partition.}
\Subhead{Hypercomplex numbers}
\TermRow{55}{hyperkomplexe Größe}{hypercomplex quantity}{F99-506}{1903c, p.~506. An element of an associative algebra over the complex numbers.}
\TermRow{56}{Gruppe von hyperkomplexen Größen}{group of hypercomplex quantities}{F99-506}{1903c, p.~506. In the two papers of 1903 a group \((\varepsilon)\) is an algebra: a system closed under addition and multiplication.}
\TermRow{57}{Grundzahlen; Ordnung}{basic numbers; order}{F99-506}{1903c, p.~506. Our own rendering. The elements of a basis; the dimension of the algebra.}
\TermRow{58}{einfache Gruppe, ursprüngliches Zahlensystem}{simple group, original number system}{F99-525}{1903c, p.~525. Our own rendering. Today a simple algebra. The second name is Molien’s.}
\TermRow{59}{Haupteinheit}{principal unit}{F99-508}{1903c, p.~508. The identity element. In titles of Weierstrass and Dedekind the principal units are the elements of a basis.}
\TermRow{60}{Einheit}{unit}{F100-638}{1903d, p.~638. A quantity other than zero with \(x^2=x\). Today an idempotent, not an invertible element.}
\TermRow{61}{invariante Untergruppe, komplementäre Gruppe}{invariant subgroup, complementary group}{F99-523}{1903c, p.~523. In a group of hypercomplex quantities these are a two-sided ideal and the quotient algebra.}
\TermRow{62}{Dedekindsche Gruppe}{Dedekind group}{F99-519}{1903c, p.~519. Our own rendering. Today a semisimple algebra. It is not a group all of whose subgroups are normal.}
\TermRow{63}{Wurzel der Null, Wurzelgruppe}{root of zero, root group}{F100-635}{1903d, p.~635. Our own rendering. A nilpotent element, and an algebra that consists of nilpotent elements. A root group has nothing to do with the root subgroups of Lie theory.}
\TermRow{64}{Radikal}{radical}{F100-634}{1903d, p.~634. The greatest invariant subgroup that consists of roots of zero.}
\TermRow{65}{parastrophe Matrix}{parastrophic matrix}{F99-507}{1903c, p.~507. Our own rendering. The matrix \(R(\xi)\) of the bilinear form that a linear function \(\xi\) of the product defines. An algebra for which its determinant is not identically zero is today a Frobenius algebra.}
\TermRow{66}{reduzierte Gleichung}{reduced equation}{F99-511}{1903c, p.~511. Our own rendering. The equation of lowest degree that a matrix satisfies, today its minimal polynomial. Molien’s word for general numbers of a system is rank equation (\Go{en-f-F57-407}{1903b, p.~407}).}
\Subhead{Matrices, forms and determinants}
\TermRow{67}{Product von Formen}{product of forms}{F12-2}{1878a, p.~2. \Go{ref-3}{[3] Bôcher}, p.~63 (\emph{product of two matrices}). In the papers up to 1893 a bilinear form is calculated with as a matrix is today.}
\TermRow{68}{conjugirte Form}{conjugate form}{F12-4}{1878a, p.~4. \Go{ref-3}{[3] Bôcher}, p.~21 (\emph{conjugate matrices}). Rows and columns are interchanged: today the transpose. It has nothing to do with complex conjugation.}
\TermRow{69}{adjungirte Form}{adjoint form}{F12-7}{1878a, p.~7. \Go{ref-3}{[3] Bôcher}, p.~77 (\emph{adjoint of a matrix}). Today the adjugate. The word adjoint has other meanings in the parts on theta functions and on differential equations.}
\TermRow{70}{reciproke Form}{reciprocal form}{F12-7}{1878a, p.~7. \Go{ref-3}{[3] Bôcher}, p.~75 (\emph{inverse of a matrix}); \Go{ref-3}{[3] Bôcher}, p.~160}
\TermRow{71}{Hauptmatrix}{principal matrix}{F92-1346}{1896e, p.~1346. \Go{ref-3}{[3] Bôcher}, p.~74 (\emph{unit matrix}). The matrix \(E\). As a form it is also called principal form (\Go{en-f-F61-187}{1906a, p.~187}).}
\TermRow{72}{charakteristische Determinante, Function}{characteristic determinant, function}{F12-10}{1878a, p.~10. \Go{ref-3}{[3] Bôcher}, p.~282 (\emph{characteristic function}); \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~205 (\emph{characteristic equation}). The determinant of \(rE-A\), today the characteristic polynomial. Its roots are the eigenvalues of today.}
\TermRow{73}{Superdeterminante}{superdeterminant}{F41-35}{1894a, p.~35. Our own rendering. A determinant that contains a given one as a minor. It has nothing to do with the superdeterminant (Berezinian) of today.}
\TermRow{74}{alternirendes System; schiefe Determinante}{alternating system; skew determinant}{F10-242}{1877a, p.~242. \Go{ref-3}{[3] Bôcher}, p.~59 (\emph{skew-symmetric}); \Go{ref-5}{[5] Forsyth, \emph{Pfaff’s Problem}}, p.~95 (\emph{skew symmetrical}). Today a skew-symmetric or alternating matrix, and its determinant.}
\TermRow{75}{Elementartheiler}{elementary divisor}{F16-148}{1879c, p.~148. \Go{ref-3}{[3] Bôcher}, p.~269 (\emph{invariant factor}). The quotient \(d_\lambda/d_{\lambda-1}\) of the greatest common divisors of the minors of two successive orders. Today an invariant factor.}
\TermRow{76}{einfache Elementartheiler}{simple elementary divisors}{F16-162}{1879c, p.~162. \Go{ref-3}{[3] Bôcher}, p.~271 (\emph{elementary divisors}). The powers of primes or of irreducible polynomials into which the elementary divisors decompose. Today these are the elementary divisors.}
\TermRow{77}{Formenschaar}{pencil of forms}{F12-20}{1878a, p.~20. \Go{ref-3}{[3] Bôcher}, p.~284 (\emph{pencil})}
\TermRow{78}{ähnlich}{similar}{F12-21}{1878a, p.~21. \Go{ref-3}{[3] Bôcher}, p.~283. \(P^{-1}AP=B\).}
\TermRow{79}{congruent}{congruent}{F12-22}{1878a, p.~22. \(P'AP=B\).}
\TermRow{80}{cogredient, contragredient}{cogredient, contragredient}{F12-19}{1878a, p.~19. \Go{ref-3}{[3] Bôcher}, p.~90 (\emph{cogredient}); \Go{ref-3}{[3] Bôcher}, p.~108 (\emph{contragredient}). Two sets of variables are cogredient when they undergo the same substitution, contragredient when one undergoes the inverse transposed substitution of the other.}
\TermRow{81}{zerlegbare Form}{decomposable form}{F12-17}{1878a, p.~17. A direct sum. Its matrix consists of blocks along the diagonal.}
\TermRow{82}{eigentliche, uneigentliche Transformation}{proper, improper transformation}{F12-35}{1878a, p.~35. A transformation of a form into itself whose determinant is \(+1\) or \(-1\).}
\TermRow{83}{Modul}{module}{F16-174}{1879c, p.~174. Dedekind’s word: all values that a system of linear forms takes for integral values of the variables. Today a lattice.}
\TermRow{84}{positive Form}{positive form}{F26-266}{1883, p.~266. \Go{ref-1}{[1] Burnside}, p.~254 (\emph{non-zero definite form}); \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~207 (\emph{positive-definite form}). Today a positive definite form.}
\TermRow{85}{Spannung}{tension}{F74-242}{1911c, p.~242. Our own rendering. The sum of the squares of the absolute values of all coefficients. Today the square of the Frobenius norm.}
\TermRow{86}{recurrirendes System}{recurrent system}{F42-253}{1894b, p.~253. Our own rendering. A system in which \(a_{\alpha\beta}\) depends only on \(\alpha+\beta\). Today a Hankel matrix.}
\TermRow{87}{positive, nicht negative Matrix}{positive, nonnegative matrix}{F66-514}{1909a, p.~514. Every element is positive, or no element is negative. A positive form is something else.}
\TermRow{88}{Maximalwurzel}{maximal root}{F66-514}{1909a, p.~514. Our own rendering. The largest positive root of the characteristic equation of a positive or nonnegative matrix. Today the Perron or Perron–Frobenius eigenvalue.}
\TermRow{89}{unzerlegbare, primitive Matrix}{indecomposable, primitive matrix}{F79-456}{1912b, p.~456. A nonnegative matrix is indecomposable if no rearrangement of the indices brings it into a triangular form of blocks; today it is called irreducible. It is primitive if, moreover, one of its powers is positive.}
\TermRow{90}{Kette von Lösungen}{chain of solutions}{F72-27}{1911a, p.~27. Our own rendering. The solutions \(p, Ap, A^2p, \ldots\) of \(A^{\nu}x=0\). Today a Jordan chain.}
\Subhead{Theta functions, characteristics and curves}
\TermRow{91}{Jacobische Function}{Jacobian function}{F29-16}{1884c, p.~16. \Go{ref-4}{[4] Baker}, p.~591. A function that takes on an exponential factor when its variables increase by a period. Theta functions are a special case.}
\TermRow{92}{Periode erster, zweiter Gattung; Parameter}{period of the first, second kind; parameter}{F29-16}{1884c, p.~16. The first is the increase of the variables. The second gives the linear part, and the parameter the constant part, of the exponent that belongs to it.}
\TermRow{93}{Ordnung einer Jacobischen Function}{order of a Jacobian function}{F29-31}{1884c, p.~31. The absolute value of the determinant of the periods. It is equal to the number of linearly independent functions with the same periods and parameters (\Go{en-f-F29-41}{1884c, p.~41}).}
\TermRow{94}{gleichändrig}{like-changing}{F29-39}{1884c, p.~39. Our own rendering. Of two Jacobian functions with the same periods and parameters.}
\TermRow{95}{Thetafunction \(k\)ten Grades}{theta function of degree \(k\)}{F27-81}{1884a, p.~81. \Go{ref-4}{[4] Baker}, p.~448 (\emph{theta function of order \(r\)}). Some papers also say order.}
\TermRow{96}{Nullwerth einer Thetafunction}{value of a theta function at zero}{F36-49}{1889, p.~49. \Go{ref-4}{[4] Baker}, p.~269. Today also theta constant, theta null value.}
\TermRow{97}{Charakteristik}{characteristic}{F21-188}{1880d, p.~188. \Go{ref-4}{[4] Baker}, p.~249; \Go{ref-7}{[7] Salmon}, p.~388. A system of \(2\varrho\) integers that count only modulo \(2\) and give the half-periods. It is even or odd.}
\TermRow{98}{Charakter einer Charakteristik}{character of a characteristic}{F21-190}{1880d, p.~190. The number \(+1\) for an even and \(-1\) for an odd characteristic. It has nothing to do with the characters of groups.}
\TermRow{99}{Gruppencharakteristik}{group characteristic}{F35-169}{1888a, p.~169. \Go{ref-4}{[4] Baker}, p.~544 (\emph{period characteristic}). A characteristic that belongs to a group of pairs of bitangents. It is not Burnside’s group-characteristic, which is a character.}
\TermRow{100}{syzygetisch, azygetisch}{syzygetic, azygetic}{F27-82}{1884a, p.~82. \Go{ref-4}{[4] Baker}, p.~487; \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~357 (\emph{asyzygetic}). Of two characteristics: the alternating form \(\lvert A,B\rvert\) is \(0\) or \(1\) modulo \(2\). Of three bitangents (\Go{en-f-F32-278}{1886, p.~278}): the points of contact lie, or do not lie, on a conic.}
\TermRow{101}{syzygetische Gruppe}{syzygetic group}{F30-218}{1884d, p.~218. \Go{ref-4}{[4] Baker}, p.~490 (\emph{Göpel group}). A group that is its own adjoint group.}
\TermRow{102}{adjungirte Gruppe}{adjoint group}{F27-94}{1884a, p.~94. All characteristics that are syzygetic with every characteristic of a given group. Today its orthogonal complement for the alternating form.}
\TermRow{103}{wesentlich unabhängig}{essentially independent}{F21-189}{1880d, p.~189. Our own rendering. No sum of an even number of the characteristics is zero.}
\TermRow{104}{Göpelsches System}{Göpel system}{F21-194}{1880d, p.~194. \Go{ref-4}{[4] Baker}, p.~491}
\TermRow{105}{Fundamentalsystem von Charakteristiken}{fundamental system of characteristics}{F21-209}{1880d, p.~209. \Go{ref-4}{[4] Baker}, p.~500 (\emph{fundamental set}). A system of \(2\varrho+2\) characteristics of which every three are azygetic.}
\TermRow{106}{Complex, Schaar von Fundamentalsystemen}{complex, family of fundamental systems}{F36-44}{1889, p.~44. All systems that arise from one when the same characteristic is added to each of its members. The older papers say complex.}
\TermRow{107}{principale Transformation}{principal transformation}{F26-272}{1883, p.~272. \Go{ref-4}{[4] Baker}, p.~630 (\emph{special transformation}). A transformation that leaves the parameters of the theta functions unchanged for certain values of them. Today complex multiplication.}
\TermRow{108}{elliptische Function zweiter Art}{elliptic function of the second kind}{F25-53}{1882b, p.~53. \Go{ref-6}{[6] Forsyth, \emph{Linear Equations}}, p.~447 (\emph{doubly-periodic function of the second kind}). Hermite’s word. The function takes on a constant factor when a period is added.}
\TermRow{109}{Geschlecht}{genus}{F31-247}{1885, p.~247. \Go{ref-4}{[4] Baker}, p.~7 (\emph{deficiency}); \Go{ref-7}{[7] Salmon}, p.~30 (\emph{deficiency})}
\TermRow{110}{biquadratische Relation}{biquadratic relation}{F37-125}{1890, p.~125. An equation between two variables that is of the second degree in each. Today a relation of bidegree \((2,2)\).}
\TermRow{111}{Steinersche Gruppe}{Steiner group}{F35-151}{1888a, p.~151. \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~355 (\emph{Steiner set}); \Go{ref-7}{[7] Salmon}, p.~227 (\emph{group of six pairs}). Six pairs of bitangents of a curve of order four. It is not a group in the present sense.}
\TermRow{112}{Wurzelfunction}{root function}{F32-303}{1886, p.~303. \Go{ref-4}{[4] Baker}, p.~377 (\emph{radical function})}
\TermRow{113}{Flächengewebe}{net of surfaces}{F32-276}{1886, p.~276. Our own rendering. Here all surfaces of the second class that touch eight planes.}
\Subhead{Differential equations and Pfaff’s problem}
\TermRow{114}{Integral}{integral}{F03-217}{1873a, p.~217. \Go{ref-6}{[6] Forsyth, \emph{Linear Equations}}, p.~5. Any solution of a differential equation.}
\TermRow{115}{reguläres Integral}{regular integral}{F09-317}{1875c, p.~317. \Go{ref-6}{[6] Forsyth, \emph{Linear Equations}}, p.~74 (\emph{regular}). A solution with only finitely many negative powers of the variable, apart from a factor \(x^\varrho\) and logarithms.}
\TermRow{116}{ausserwesentlich singuläre Stelle}{apparent singular point}{F04-241}{1873b, p.~241. After Fuchs, literally “nonessentially singular”: the equation is singular there, its integrals are not.}
\TermRow{117}{determinirende Function, Gleichung}{indicial function, indicial equation}{F09-318}{1875c, p.~318. \Go{ref-6}{[6] Forsyth, \emph{Linear Equations}}, p.~227. Fuchs has the longer name determining fundamental equation (\Go{en-f-F04-245}{1873b, p.~245}).}
\TermRow{118}{Fundamentalgleichung}{fundamental equation}{F04-246}{1873b, p.~246. \Go{ref-6}{[6] Forsyth, \emph{Linear Equations}}, p.~40. Fuchs’s word for the characteristic equation of the substitution that the integrals undergo when the variable goes round a singular point.}
\TermRow{119}{charakteristische Function einer Differentialgleichung}{characteristic function of a differential equation}{F09-318}{1875c, p.~318. \Go{ref-6}{[6] Forsyth, \emph{Linear Equations}}, p.~226. The result \(P(x^\varrho)\) of putting \(x^\varrho\) into the differential expression. It has nothing to do with the characteristic function of a form.}
\TermRow{120}{Multiplicator}{multiplier}{F04-260}{1873b, p.~260. \Go{ref-5}{[5] Forsyth, \emph{Pfaff’s Problem}}, p.~18 (\emph{integrating factor})}
\TermRow{121}{vollständiges Differential}{exact differential}{F10-267}{1877a, p.~267. The differential of a function.}
\TermRow{122}{adjungirter Differentialausdruck}{adjoint differential expression}{F13-186}{1878b, p.~186. \Go{ref-6}{[6] Forsyth, \emph{Linear Equations}}, p.~252 (\emph{adjoint equation})}
\TermRow{123}{begleitender bilinearer Differentialausdruck}{bilinear concomitant}{F13-187}{1878b, p.~187. \Go{ref-6}{[6] Forsyth, \emph{Linear Equations}}, p.~254. The expression in Lagrange’s identity. Literally “accompanying bilinear differential expression”.}
\TermRow{124}{Nullentwicklung}{expansion of zero}{F01-8}{1871, p.~8. Our own rendering. A series that represents zero although not all its coefficients are zero.}
\TermRow{125}{bilineare Covariante}{bilinear covariant}{F10-235}{1877a, p.~235. \Go{ref-5}{[5] Forsyth, \emph{Pfaff’s Problem}}, p.~273. Today the exterior derivative of a differential form of the first degree.}
\TermRow{126}{Classe, Invariante \(p\)}{class, invariant \(p\)}{F10-248}{1877a, p.~248. \Go{ref-5}{[5] Forsyth, \emph{Pfaff’s Problem}}, p.~290. The smallest number of functions by which a differential expression of the first degree can be written.}
\TermRow{127}{reducirte Form}{reduced form}{F10-261}{1877a, p.~261. \Go{ref-5}{[5] Forsyth, \emph{Pfaff’s Problem}}, p.~78 (\emph{normal form})}
\TermRow{128}{vollständiges System}{complete system}{F10-267}{1877a, p.~267. \Go{ref-5}{[5] Forsyth, \emph{Pfaff’s Problem}}, p.~68. A system of \(m\) linear differential equations with \(m\) independent integrals.}
\TermRow{129}{Integrabilitätsbedingungen}{integrability conditions}{F10-270}{1877a, p.~270. \Go{ref-5}{[5] Forsyth, \emph{Pfaff’s Problem}}, p.~28 (\emph{conditions of integrability}). The subject of the theorem that is today called the Frobenius theorem.}
\TermRow{130}{zugeordnete, adjungirte Systeme}{associated, adjoint systems}{F10-238}{1877a, p.~238. Our own rendering. Two systems of linear equations, each of which has the solutions of the other as its coefficients.}
\TermRow{131}{Differentialparameter}{differential parameter}{F38-1}{1892, p.~1. Beltrami’s word. The differential parameters of a function on a surface are the squared length of the gradient and the Laplacian of today.}
\Subhead{Numbers}
\TermRow{132}{Körper}{field}{F50-699}{1896c, p.~699. \Go{ref-1}{[1] Burnside}, p.~506; \Go{ref-3}{[3] Bôcher}, p.~175 (\emph{domain of rationality}). A field of algebraic numbers.}
\TermRow{133}{endlicher Körper}{field of finite degree}{F17-257}{1879d, p.~257. In a title of Dedekind. It is not a finite field of today.}
\TermRow{134}{Art \(\mathfrak{o}\)}{species \(\mathfrak{o}\)}{F50-698}{1896c, p.~698. The system of all integers of a field, today its ring of integers.}
\TermRow{135}{Ordnung; Führer}{order; conductor}{F90-416}{Letters, p.~416. Dedekind’s words. An order is a subring of the integers of a field, and its conductor is the ideal that measures the difference.}
\TermRow{136}{Grundzahl des Körpers}{fundamental number of the field}{F50-699}{1896c, p.~699. Our own rendering. Dedekind’s word for the discriminant of the field.}
\TermRow{137}{Dichtigkeit}{density}{F50-689}{1896c, p.~689. Of a set of prime numbers, measured by Dirichlet series as \(s\) approaches \(1\).}
\TermRow{138}{Substitution, die einem Primideal entspricht}{substitution that corresponds to a prime ideal}{F50-700}{1896c, p.~700. Today the Frobenius element or Frobenius automorphism.}
\TermRow{139}{Normaltheiler}{normal divisor}{F90-421}{Letters, p.~421. \Go{ref-1}{[1] Burnside}, p.~30 (\emph{self-conjugate sub-group}); \Go{ref-2}{[2] Miller, Blichfeldt, Dickson}, p.~67 (\emph{invariant subgroup}). Dedekind’s word for a normal subgroup.}
\TermRow{140}{Markoffsche Zahl}{Markoff number}{F83-458}{1913b, p.~458. A number \(p\) in a solution of \(p^2+p_1^2+p_2^2=3pp_1p_2\). Now mostly spelled Markov.}
\TermRow{141}{Kette von Lösungen der Markoffschen Gleichung}{chain of solutions of Markoff’s equation}{F83-461}{1913b, p.~461. Our own rendering. All solutions that arise from one another while one of the three numbers stays fixed.}
\TermRow{142}{Eulersche Polynome}{Euler polynomials}{F71-826}{1910c, p.~826. The polynomials \(1\), \(1+x\), \(1+4x+x^2\), \ldots. Today they are called Eulerian polynomials; Euler polynomials are others.}
\TermRow{143}{Fermatscher Satz}{Fermat’s theorem}{F67-1222}{1909b, p.~1222. Here Fermat’s last theorem, on \(x^p+y^p+z^p=0\).}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the signs of the print. This page explains those that have gone out of use or have a meaning of their own in these papers, and gives today's form. Frobenius wrote over nearly fifty years, and the same letter can mean different things in different papers. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the left. The notes at the foot of the page are numbered through each paper. Names that the print sets in italics or small capitals keep that form. A small circle in the German text marks a \Go{misprints}{misprint of the print}.\par
\noindent In the translation tang, cotg and arctg are written tan, cot and arctan, and the decimal comma is a point. Where Frobenius cites his own papers, their titles stay in German and lead to the paper. The works of others have our English title in square brackets at their first mention in each paper.\par
\Subhead{How the papers refer to each other}
\noindent Frobenius cites his own papers and some works of others by short signs. Each is explained at the beginning of the paper that uses it, and is a link. The most frequent are T.\ for the addition theorem of the theta functions (\Go{en-f-F27-81}{1884a, p.~81}), L.\ or Fr.\ for \emph{Ueber lineare Substitutionen und bilineare Formen} (\Go{en-f-F26-266}{1883, p.~266}; \Go{en-f-F15-45}{1879b, p.~45}), Ch.\ for \emph{Über Gruppencharaktere} (\Go{en-f-F92-1344}{1896e, p.~1344}), Pr.\ or Gr.\ for the prime factors of the group determinant (\Go{en-f-F51-850}{1901b, p.~850}; \Go{en-f-F99-504}{1903c, p.~504}), D.\ or D.~I and D.~II for the representation of groups (\Go{en-f-F96-482}{1899b, p.~482}; \Go{en-f-F56-329}{1903a, p.~329}), U.\ or Rel.\ for the characters of a group and of its subgroups (\Go{en-f-F97-517}{1900, p.~517}; \Go{en-f-F52-1216}{1901c, p.~1216}), Sym.\ or S.\ for the characters of the symmetric group (\Go{en-f-F56-328}{1903a, p.~328}; \Go{en-f-F59-561}{1904, p.~561}), A.~I to A.~IV for the papers on solvable groups (\Go{en-f-F51-849}{1901b, p.~849}; \Go{en-f-F53-1324}{1901d, p.~1324}), and St.\ and Kr.\ for papers by Stickelberger and Kronecker (\Go{en-f-F15-45}{1879b, p.~45}).\par
\noindent A sign holds only for the paper in which it is explained. H.\ is Hurwitz on \Go{en-f-F83-459}{1913b, p.~459}, Bieberbach's paper on \Go{en-f-F76-654}{1911e, p.~654} and Frobenius's own paper on hypercomplex quantities on \Go{en-f-F100-634}{1903d, p.~634}; Gr.\ is on \Go{en-f-F36-96}{1889, p.~96} the paper on groups of theta characteristics.\par
\Subhead{Groups}
\KSym{F17-219}{1879d, p.~219}{\(E,\quad\mathfrak{E}\)}{The principal element and the principal group: the identity and the trivial group. German capitals are groups, Latin capitals their elements. Small letters are orders: \(g\) is the order of \(\mathfrak{G}\), \(h\) that of \(\mathfrak{H}\).}
\KSym{F45-163}{1895a, p.~163}{\(\mathfrak{A}=A+B+C+\cdots,\quad\mathfrak{A}+\mathfrak{B},\quad\mathfrak{A}\mathfrak{B}\)}{A complex, that is, a set of elements, the union of complexes, and the complex of all products \(AB\) (\Go{en-f-F45-164}{1895a, p.~164}). Plus is no operation of the group. As a rule a repeated element counts once; where multiplicity counts, the text says so. A complex is a group when \(\mathfrak{G}^2=\mathfrak{G}\).}
\KSym{F53-1325}{1901d, p.~1325}{\(\mathfrak{B}>\mathfrak{A}\)}{\(\mathfrak{B}\) contains \(\mathfrak{A}\), which can be a group or an element. In words, \(\mathfrak{B}\) is divisible by \(\mathfrak{A}\), and \(\mathfrak{A}\) is a divisor of \(\mathfrak{B}\) (\Go{en-f-F17-220}{1879d, p.~220}). The greatest common divisor of two groups is their intersection. Relatively prime groups have only \(E\) in common.}
\KSym{F34-273}{1887b, p.~273}{\(A\sim B\pmod{\mathfrak{G}},\quad A\sim B\ (\mathrm{modd.}\ \mathfrak{G},\mathfrak{H})\)}{The first means that \(AB^{-1}\) lies in \(\mathfrak{G}\), so that \(\mathfrak{G}A=\mathfrak{G}B\); today \(\mathfrak{G}A\) is mostly called a right coset. The second means that \(B=GAH\) with \(G\) in \(\mathfrak{G}\) and \(H\) in \(\mathfrak{H}\) (\Go{en-f-F34-274}{1887b, p.~274}). The pair of groups is called a double modulus, and the classes are today's double cosets \(\mathfrak{G}A\mathfrak{H}\). In the paper on the composition series \(\sim\) between groups means isomorphic (\Go{en-f-F88-542}{1916, p.~542}); in Dedekind's letters \(\equiv\) has this meaning (\Go{en-f-F90-422}{Letters, p.~422}).}
\KSym{F34-275}{1887b, p.~275}{\((\mathfrak{S}:\mathfrak{G}),\quad(\mathfrak{S}:\mathfrak{G},\mathfrak{H}),\quad(\mathfrak{H},\mathfrak{G})\)}{The number of elements of \(\mathfrak{S}\) that are incongruent \(\pmod{\mathfrak{G}}\), or for the double modulus. The first is the order of \(\mathfrak{S}\) divided by that of the intersection of \(\mathfrak{S}\) and \(\mathfrak{G}\); if \(\mathfrak{G}\) lies in \(\mathfrak{S}\), it is the index. In 1895 it is written \((\mathfrak{H},\mathfrak{G})\) (\Go{en-f-F45-181}{1895a, p.~181}). In Dedekind's letters (\Go{en-f-F90-435}{Letters, p.~435}) the order is reversed: his \((\mathfrak{A},\mathfrak{B})\) is the number of complexes \(\mathfrak{A}\beta\) in \(\mathfrak{A}\mathfrak{B}\). After the words “double modulus” \((\mathfrak{A},\mathfrak{B})\) means the pair of groups (\Go{en-f-F45-167}{1895a, p.~167}).}
\KSym{F45-168}{1895a, p.~168}{\(\dfrac{\mathfrak{H}}{\mathfrak{G}}\)}{The quotient group, today \(\mathfrak{H}/\mathfrak{G}\). The sign is also used when \(\mathfrak{A}\) does not lie in \(\mathfrak{B}\) but commutes with every element of \(\mathfrak{B}\): then \(\frac{\mathfrak{B}}{\mathfrak{A}}=\frac{\mathfrak{A}\mathfrak{B}}{\mathfrak{A}}=\frac{\mathfrak{B}}{\mathfrak{D}}\) with the intersection \(\mathfrak{D}\) of the two (\Go{en-f-F45-169}{1895a, p.~169}).}
\KSym{F17-225}{1879d, p.~225}{\(|k,\mathfrak{H}|,\quad(k,\mathfrak{H})\)}{For a commutative group \(\mathfrak{H}\) of order \(h\): the number of solutions of \(X^k=E\), and the order of the group of \(k\)th powers. Their product is \(h\) (\Go{en-f-F17-227}{1879d, p.~227}).}
\KSym{F92-1348}{1896e, p.~1348}{\(BA=ABF\)}{\(F=B^{-1}A^{-1}BA\) is the commutator of \(A\) and \(B\). In the paper on unitary matrices (\Go{en-f-F75-373}{1911d, p.~373}) it is \(C=ABA^{-1}B^{-1}\).}
\KSym{F47-1028}{1895c, p.~1028}{\(\vartheta(\mathfrak{P}),\quad\Theta(\mathfrak{P})\)}{Two numbers belonging to a group \(\mathfrak{P}\) of order \(p^\lambda\), both of the form \((p-1)(p^2-1)\cdots(p^m-1)\). In \(\vartheta\) a gapless series of characteristic subgroups is taken, one that cannot be refined, and \(p^m\) is the largest order of a quotient of two neighboring groups in it; in \(\Theta\), which is used only for commutative \(\mathfrak{P}\), \(m\) is the rank of \(\mathfrak{P}\) (\Go{en-f-F47-1030}{1895c, p.~1030}).}
\KSym{F50-691}{1896c, p.~691}{\(F,\quad\psi(x_1,\ldots,x_n)_F\)}{The substitution \(F\) of the roots that belongs to a prime number \(p\), and the function \(\psi\) after this substitution. For a prime ideal \(\mathfrak{p}\) dividing \(p\) one has \(\omega^p\equiv\omega_F\pmod{\mathfrak{p}}\) for the integers \(\omega\) of the field (\Go{en-f-F50-699}{1896c, p.~699}). This is today's Frobenius element.}
\KSym{F76-655}{1911e, p.~655}{\((A,p)\)}{The motion \(x\mapsto Ax+p\). The product is \((A,p)(B,q)=(AB,Aq+p)\).}
\Subhead{Characters and the group determinant}
\KSym{F91-987}{1896d, p.~987}{\(h,\quad k,\quad h_\alpha,\quad(\alpha'),\quad h_{\alpha\beta\gamma}\)}{The order of \(\mathfrak{H}\), the number of its classes \((0),(1),\ldots,(k-1)\) of conjugate elements, and the number of elements of the class \((\alpha)\). The class \((0)\) consists of \(E\). The inverse class \((\alpha')\) holds the inverses of the elements of \((\alpha)\); a class is two-sided when \((\alpha')=(\alpha)\). \(h_{\alpha\beta\gamma}\) is the number of solutions of \(ABC=E\) with \(A\), \(B\), \(C\) in the classes \((\alpha)\), \((\beta)\), \((\gamma)\), in any order of the indices. Today's class multiplication constant, the coefficient of the class \((\gamma)\) in the product of \((\alpha)\) and \((\beta)\), is \(\frac{1}{h_\gamma}h_{\alpha\beta\gamma'}\).}
\KSym{F91-992}{1896d, p.~992}{\(\chi_\alpha^{(\varkappa)},\quad\chi(R),\quad f\)}{The value of the \(\varkappa\)th character for the class \((\alpha)\), or for the element \(R\). The upper index is dropped where a formula holds for every character. The degree is \(f=\chi_0=\chi(E)\). In the tables of 1896 (\Go{en-f-F91-1011}{1896d, p.~1011}) the columns are the characters and the rows the classes; today it is the other way round.}
\KSym{F92-1343}{1896e, p.~1343}{\(\Theta=|x_{PQ^{-1}}|=\prod\Phi^f\)}{The group determinant. There is a variable \(x_R\) for every element \(R\); the row \(P\) and the column \(Q\) have the variable of \(PQ^{-1}\). \(\Phi\) is a prime factor of degree \(f\) (\Go{en-f-F92-1344}{1896e, p.~1344}). It belongs to an irreducible representation of degree \(f\) and is the determinant of \(\sum x_R(R)\), where \((R)\) is the matrix of \(R\). At first the exponent is an unknown number \(e\) (\Go{en-f-F92-1346}{1896e, p.~1346}), as in \(\sum_\alpha h_\alpha\chi_\alpha\chi_{\alpha'}=\frac{hf}{e}\) (\Go{en-f-F91-993}{1896d, p.~993}); Frobenius then proves that \(e=f\).}
\KSym{F92-1345}{1896e, p.~1345}{\((x),\quad\varepsilon\)}{\((x)\) is the matrix of the \(x_{PQ^{-1}}\). The letter \(x\) alone is an empty sign that has a meaning only with an index. In the same way \(\varepsilon_E=1\) and \(\varepsilon_R=0\) for every other \(R\) (\Go{en-f-F92-1346}{1896e, p.~1346}), so that \(\Phi(x+u\varepsilon)\) has \(x_E+u\) in place of \(x_E\) (\Go{en-f-F92-1350}{1896e, p.~1350}).}
\KSym{F56-330}{1903a, p.~330}{\(\chi(R^{-1})\)}{In 1896 \(\chi(R)\) is the coefficient of \(x_E^{f-1}x_R\) in \(\Phi\) (\Go{en-f-F92-1350}{1896e, p.~1350}). In 1903 Frobenius departs from this: the coefficient is \(\chi(R^{-1})\). The same \(\Phi\) then has the inverse, that is, the complex conjugate character.}
\KSym{F56-331}{1903a, p.~331}{\(X=(x_{RS^{-1}}),\quad\bar{X}=(x_{S^{-1}R}),\quad a_R\)}{The group matrix and the antistrophic group matrix, which commute with each other. The bar is not complex conjugation here. In today's words they belong to the multiplications from the left and from the right in the group algebra. A characteristic unit is a system of numbers \(a_R\), not all zero, with \(\sum a_Ra_S=a_T\), summed over \(RS=T\) (\Go{en-f-F56-330}{1903a, p.~330}); then \(\sum a_RR\) is an idempotent of the group algebra.}
\KSym{F94-502}{1898, p.~502}{\(r_{\varkappa\lambda},\quad f_{\varkappa\lambda\mu}\)}{Multiplicities. \(r_{\varkappa\lambda}\) says how often the \(\varkappa\)th character of the subgroup \(\mathfrak{G}\) occurs in the \(\lambda\)th character of \(\mathfrak{H}\). \(f_{\varkappa\lambda\mu}=\frac{1}{h}\sum_R\chi^{(\varkappa)}(R)\chi^{(\lambda)}(R)\chi^{(\mu)}(R)\) says how often the complex conjugate of \(\chi^{(\mu)}\) occurs in the product \(\chi^{(\varkappa)}\chi^{(\lambda)}\) (\Go{en-f-F95-331}{1899a, p.~331}). With one index \(f_\varkappa\) is a degree.}
\KSym{F97-516}{1900, p.~516}{\(\alpha,\ \beta,\ \gamma,\ \ldots\)}{In the papers on the symmetric group: the numbers of cycles of length \(1\), \(2\), \(3\), \ldots\ of a permutation. Characters are written as polynomials in these numbers; \(\alpha-1\) is the character of degree \(n-1\).}
\KSym{F97-518}{1900, p.~518}{\([k_1,k_2,\ldots,k_m]\)}{The sign of the product of differences \(\Delta(k_1,\ldots,k_m)=\prod_{i<j}(k_j-k_i)\): \(+1\), \(-1\), or \(0\) when two of the numbers are equal.}
\KSym{F97-523}{1900, p.~523}{\((\varkappa)=\varkappa_1,\varkappa_2,\ldots,\varkappa_n\)}{In 1900 the character \(\chi^{(\varkappa)}\) of the symmetric group is named by numbers \(0\leq\varkappa_1<\varkappa_2<\cdots<\varkappa_n\) with the sum \(\frac{1}{2}n(n+1)\). The parts of the partition of \(n\) are \(\varkappa_1,\ \varkappa_2-1,\ \varkappa_3-2,\ \ldots\) In 1903 (\Go{en-f-F56-328}{1903a, p.~328}) \(\varkappa_1\geq\varkappa_2\geq\cdots\) are these parts themselves.}
\KSym{F97-523}{1900, p.~523}{\(\begin{pmatrix}a_1&\cdots&a_r\\b_1&\cdots&b_r\end{pmatrix}\)}{The characteristic of a partition of \(n\), and \(r\) its rank. In the diagram of the partition \(b_i\) is the number of squares to the right of the \(i\)th diagonal square and \(a_i\) the number below it, so that \(\sum(a_i+b_i+1)=n\). Today's Frobenius symbol is \((b_1\cdots b_r\,|\,a_1\cdots a_r)\), with the \(b_i\) first. The principal character is \(\binom{0}{n-1}\). In 1903 (\Go{en-f-F56-339}{1903a, p.~339}) only the letters are interchanged: the \(b_i\) stand above and are the numbers below the diagonal.}
\KSym{F97-527}{1900, p.~527}{\((\varkappa),\ (\lambda)\) associated}{Two characters of the symmetric group are associated when one is the other multiplied by the sign of the permutation. The \(a_i\) and \(b_i\) are then interchanged (\Go{en-f-F97-529}{1900, p.~529}), and the partitions are conjugate in today's sense. In 1903 the associated character is \((\varkappa')\) (\Go{en-f-F56-328}{1903a, p.~328}); on \Go{en-f-F97-520}{1900, p.~520} \((\varkappa')\) is the complex conjugate character.}
\KSym{F59-561}{1904, p.~561}{\(\chi\begin{bmatrix}\alpha_1&\cdots&\alpha_\varrho\\\beta_1&\cdots&\beta_\varrho\end{bmatrix}\)}{A name for a character of the symmetric group that does not depend on \(n\). The brackets hold the characteristic of the partition without its largest part. The sum of the remaining parts is the dimension \(n'\) of the character. So \(\chi\begin{bmatrix}0\\0\end{bmatrix}=\alpha-1\) has the dimension \(1\). The passage to round brackets is on \Go{en-f-F59-566}{1904, p.~566}.}
\KSym{F59-567}{1904, p.~567}{\(55^{(1)},\quad\overline{16},\quad(6)(3)(2),\quad(11)_+\)}{In the tables of 1904 a character is named by its degree, with an upper number when several have the same degree. A bar says that only one of two inverse characters is given. A class is named by the lengths of its cycles, without those of length \(1\); \((11)_+\) and \((11)_-\) are inverse classes. The second column has \(\frac{h}{h_\varrho}\), the order of the centralizer, where earlier tables have \(h_\varrho\).}
\KSym{F61-186}{1906a, p.~186}{\(c=+1,\ -1,\ 0\)}{The kind of an irreducible representation: real; equivalent to its complex conjugate but to no real one; not equivalent to its complex conjugate. One has \(\sum\chi(R^2)=ch\). Today \(c\) is called the Frobenius--Schur indicator.}
\KSym{F99-506}{1903c, p.~506}{\((\varepsilon),\quad\varepsilon_1,\ldots,\varepsilon_n\)}{A “group” of hypercomplex quantities and its basic numbers: today an associative algebra and its basis. \(S(x)\) and \(T(x)\) are the matrices of the multiplications by \(x\) from the left and from the right (\Go{en-f-F99-507}{1903c, p.~507}). A Dedekind group is a semisimple algebra, a root of zero a nilpotent element (\Go{en-f-F100-634}{1903d, p.~634}).}
\Subhead{Matrices and forms}
\KSym{F12-2}{1878a, p.~2}{\(AB=\displaystyle\sum_\varkappa\frac{\partial A}{\partial y_\varkappa}\frac{\partial B}{\partial x_\varkappa}\)}{The product of two bilinear forms in the variables \(x_\alpha\), \(y_\beta\). One letter stands for the form \(\sum a_{\alpha\beta}x_\alpha y_\beta\) and for the system of its coefficients, and the product is today's product of matrices.}
\KSym{F12-7}{1878a, p.~7}{\(E,\quad A',\quad|A|\)}{\(E=\sum x_\alpha y_\alpha\) is the unit matrix, \(A'\) the conjugate form, today the transpose (\Go{en-f-F12-4}{1878a, p.~4}), \(|A|\) the determinant (\Go{en-f-F12-5}{1878a, p.~5}). The adjoint form is today's adjugate. For differential expressions \(A'\) is the adjoint expression (\Go{en-f-F13-186}{1878b, p.~186}).}
\KSym{F26-266}{1883, p.~266}{\(A_0,\quad m^{(0)}\)}{The index \(0\) marks the complex conjugate. The late papers write a bar (\Go{en-f-F74-242}{1911c, p.~242}).}
\KSym{F10-248}{1877a, p.~248}{\(\sum\pm a_{11}\ldots a_{mm},\quad[\varkappa\lambda\mu]\)}{The determinant with this diagonal. On \Go{en-f-F38-19}{1892, p.~19} the sign \(\sum\pm\) is a sum of six terms formed in the same way. \([\varkappa\lambda\mu]\) is \(+1\) or \(-1\) for an even or odd permutation of the three indices (\Go{en-f-F43-424}{1894c, p.~424}).}
\KSym{F10-243}{1877a, p.~243}{\((1,2,\ldots,m)\)}{The Pfaffian of an alternating system, after Jacobi. Its square is the determinant, and the term \(a_{12}a_{34}\ldots a_{m-1,m}\) has the coefficient \(+1\).}
\KSym{F35-143}{1888a, p.~143}{\(x\begin{pmatrix}\alpha'&\beta'&\gamma'&\delta'\\\alpha&\beta&\gamma&\delta\end{pmatrix}\)}{The minor of the system \(x_{\lambda\lambda'}\) in which \(\lambda\) runs through the lower line and \(\lambda'\) through the upper line.}
\KSym{F16-148}{1879c, p.~148}{\(l,\quad d_\lambda,\quad e_\lambda=\dfrac{d_\lambda}{d_{\lambda-1}}\)}{The rank \(l\) of a system, elsewhere \(r\), is the highest order of a determinant in it that is not zero; earlier papers describe it in these words. \(d_\lambda\) is the greatest common divisor of all minors of order \(\lambda\), and \(e_\lambda\) the \(\lambda\)th elementary divisor, today an invariant factor. On \Go{en-f-F41-33}{1894a, p.~33} the elementary divisors are, after Weierstrass, the powers \(p^{\varepsilon_\varrho}\) of one prime \(p\). A commutative group also has a rank, the least number of elements in a basis (\Go{en-f-F17-219}{1879d, p.~219}), and elementary divisors, the invariants of the group (\Go{en-f-F17-238}{1879d, p.~238}).}
\KSym{F16-175}{1879c, p.~175}{\((A,K),\quad|A,k|\)}{\((A,K)\) is the number of systems of values, incongruent \(\pmod{K}\), that the linear forms with the coefficients \(A\) represent. \(|A,k|\) is the number of solutions of \(A\equiv0\pmod{k}\) (\Go{en-f-F16-184}{1879c, p.~184}). In \(n\) variables \(|A,k|\,(A,k)=k^n\).}
\KSym{F20-40}{1880c, p.~40}{\(J,\quad[n,\varrho]\)}{\(J=\sum(x_\nu y_{\varrho+\nu}-x_{\varrho+\nu}y_\nu)\) is the alternating form in \(\varrho\) pairs of variables. An integral system \(A\) is of type \([n,\varrho]\) when \(A'JA=nJ\). For \(n=1\) these are the integral symplectic matrices.}
\KSym{F74-242}{1911c, p.~242}{\(\chi(R),\quad\vartheta(R)\)}{In the papers on matrices (also \Go{en-f-F68-11}{1910a, p.~11}) \(\chi(R)\) is the trace of the matrix \(R\) and has nothing to do with a group. \(\vartheta(R)=\chi(R\bar{R}')\) is the tension of \(R\), the sum of the squares of the absolute values of its elements; today the square of the Frobenius norm.}
\Subhead{Theta functions, characteristics and curves}
\KSym{F21-188}{1880d, p.~188}{\(A=\begin{bmatrix}\nu_1&\cdots&\nu_\varrho\\\mu_1&\cdots&\mu_\varrho\end{bmatrix},\quad AB\)}{A characteristic of \(2\varrho\) integers. \(AB\), also written \(A+B\), is the sum of two characteristics and not a product. A congruence without a modulus is taken mod.~\(2\). \(O\) is the characteristic of zeros.}
\KSym{F21-188}{1880d, p.~188}{\(|A|,\quad\begin{vmatrix}B\\A\end{vmatrix},\quad|A,B|\)}{Integers, not determinants: \(|A|=\sum\mu_\alpha\nu_\alpha\) is even or odd with the characteristic, \(\begin{vmatrix}B\\A\end{vmatrix}=\sum\mu_\alpha\nu'_\alpha\) with \(\mu\) from \(A\) and \(\nu'\) from \(B\), and \(|A,B|=\begin{vmatrix}B\\A\end{vmatrix}-\begin{vmatrix}A\\B\end{vmatrix}\). For three, \(|A,B,C|=|B,C|+|C,A|+|A,B|\) (\Go{en-f-F21-189}{1880d, p.~189}).}
\KSym{F21-190}{1880d, p.~190}{\((A),\quad(A,B),\quad\binom{B}{A}\)}{The signs \((-1)^{|A|}\), \((-1)^{|A,B|}\) and \((-1)^m\) with \(m=\begin{vmatrix}B\\A\end{vmatrix}\). \((A)\) is called the character of \(A\). \(\binom{B}{A}\) is no binomial coefficient. The paper of 1889 writes \((a,b)\) for \(\binom{b}{a}\) and \(((a,b))\) for the earlier \((a,b)\) (\Go{en-f-F36-43}{1889, p.~43}).}
\KSym{F27-82}{1884a, p.~82}{syzygetic, azygetic}{Two characteristics are syzygetic when \(|A,B|\equiv0\) and azygetic when \(|A,B|\equiv1\); three are so named in the same way by \(|A,B,C|\) (\Go{en-f-F27-85}{1884a, p.~85}). Three bitangents are azygetic when their six points of contact do not lie on a conic (\Go{en-f-F32-278}{1886, p.~278}).}
\KSym{F21-192}{1880d, p.~192}{\(\vartheta[A](v)\)}{The theta function with the characteristic \(A\), the sum over all integers \(n_1,\ldots,n_\varrho\) of \(e^w\) with \(w=2\pi i\sum(v_\alpha+\frac{1}{2}\mu_\alpha)(n_\alpha+\frac{1}{2}\nu_\alpha)+\pi i\sum\tau_{\alpha\beta}(n_\alpha+\frac{1}{2}\nu_\alpha)(n_\beta+\frac{1}{2}\nu_\beta)\). Many books today write the halves \(\frac{1}{2}\nu_\alpha\), \(\frac{1}{2}\mu_\alpha\) themselves in the characteristic. As an argument, \(A\) is the half-period that belongs to it.}
\KSym{F21-193}{1880d, p.~193}{\(\vartheta[A](u)(v)(w),\quad\vartheta[A](u,v)\)}{The product \(\vartheta[A](u)\,\vartheta[A](v)\,\vartheta[A](w)\). In the same way \(\vartheta[A](u+v)(u-v)\) is a product of two values, for which \Go{en-f-F27-92}{1884a, p.~92} has the shorter \(\vartheta[A](u,v)\).}
\KSym{F31-244}{1885, p.~244}{\(\vartheta_0,\quad\vartheta_1,\quad\vartheta_2,\quad\vartheta_3\)}{For one variable, after Weierstrass: the functions with the characteristics \(\begin{bmatrix}1\\-1\end{bmatrix}\), \(\begin{bmatrix}1\\0\end{bmatrix}\), \(\begin{bmatrix}0\\0\end{bmatrix}\), \(\begin{bmatrix}0\\1\end{bmatrix}\). They are today's \(\vartheta_1\), \(\vartheta_2\), \(\vartheta_3\), \(\vartheta_4\).}
\KSym{F21-198}{1880d, p.~198}{\(\sqrt{P_\alpha},\quad\mathrm{S},\quad\mathrm{P}\)}{\(\sqrt{P_\alpha}\) is a square root of the sign \((P_\alpha)\), so a fourth root of unity. The upright \(\mathrm{S}\) (\Go{en-f-F21-200}{1880d, p.~200}) and \(\mathrm{P}\) (\Go{en-f-F21-205}{1880d, p.~205}) are the sum and the product over the different choices of these roots.}
\KSym{F29-17}{1884c, p.~17}{\(E[z],\quad\mathop{\mathfrak{S}}\limits_{\alpha,\beta}\)}{\(E[z]=e^{2\pi iz}\). \(\mathfrak{S}\) is a sum in which every pair of different indices is taken once, not twice (\Go{en-f-F36-40}{1889, p.~40}).}
\KSym{F36-44}{1889, p.~44}{\([0],[1],\ldots,[7],\quad[k\alpha\beta]\)}{For three variables: the eight characteristics of a fundamental system, of which any three are azygetic. \(k\) is the sum of the odd ones among them. The \(28\) odd characteristics are the \([k\alpha\beta]\), the sums of \(k\), \([\alpha]\) and \([\beta]\).}
\KSym{F32-290}{1886, p.~290}{\(a_{\alpha\beta},\quad x_{\alpha\beta}=0\)}{The \(28\) bitangents of a curve of order four, numbered by the pairs of the indices \(0,1,\ldots,7\). Seven of them, any three of which are azygetic, are given and have the index \(0\): \(a_\alpha=a_{0\alpha}\). The other \(21\) are the \(a_{\alpha\beta}\) with \(\alpha\) and \(\beta\) from \(1\) to \(7\). \(x_{\alpha\beta}\) is the linear form of the line (\Go{en-f-F32-289}{1886, p.~289}). \((a,b,c)\) is the determinant of the coordinates of three lines, and \(f_{\alpha\beta\gamma}=(a_\alpha,a_\beta,a_\gamma)\) (\Go{en-f-F32-282}{1886, p.~282}).}
\Subhead{Analysis and numbers}
\KSym{F01-3}{1871, p.~3}{\(P_nx\sim x^n\)}{The quotient of the two functions stays, for all \(n\), between two bounds that are neither \(0\) nor \(\infty\). Today one writes \(\asymp\); that the quotient tends to \(1\) is not meant. In this paper \(P_nx\) is a function of \(x\) without parentheses, and \(<\) between complex numbers compares their absolute values (\Go{en-f-F01-2}{1871, p.~2}).}
\KSym{F12-54}{1878a, p.~54}{\(a\gtrless b\)}{\(a\) is different from \(b\), today \(a\neq b\).}
\KSym{F05-246}{1874a, p.~246}{\(D(y_1,y_2,\ldots,y_\lambda),\quad[P,Q,R]\)}{\(D\) is the determinant of the functions and their derivatives up to the order \(\lambda-1\), today the Wronskian. \([P,Q,R]\) is the functional determinant of three functions of \(x'\), \(x''\), \(x'''\), today the Jacobian (\Go{en-f-F35-181}{1888a, p.~181}).}
\KSym{F09-318}{1875c, p.~318}{\(Dy,\quad P(y),\quad AB,\quad A',\quad A(u,v)\)}{\(D\) is the derivative and \(P(y)\) a linear differential expression in \(y\); \(\equiv\) says that two such expressions are identical (\Go{en-f-F09-319}{1875c, p.~319}). \(AB\) is \(A\) applied to the result of \(B\), and \(A'\) the adjoint expression (\Go{en-f-F13-186}{1878b, p.~186}). \(A(u,v)\) is the bilinear concomitant, whose derivative is \(vA(u)-uA'(v)\) (\Go{en-f-F13-187}{1878b, p.~187}).}
\KSym{F23-6}{1881, p.~6}{\(\Pi(n)\)}{\(n!\), after Gauss; today also \(\Gamma(n+1)\). On \Go{en-f-F07-206}{1875a, p.~206} \(\Pi(a\pm b\pm c)\) is the product over all choices of the signs.}
\KSym{F34-278}{1887b, p.~278}{\(\sum\limits_\nu{}_1^n,\quad\sideset{}{'}\sum\)}{The letter of summation stands below the sign and the bounds beside it. The stroke says that a term is left out, on \Go{en-f-F24-311}{1882a, p.~311} that in which both indices are \(0\).}
\KSym{F71-812}{1910c, p.~812}{\((h+1)^n=h^n\)}{A symbolic equation for the Bernoulli numbers, valid for \(n>1\). Multiply out first and then read each power \(h^m\) as the \(m\)th Bernoulli number: \(h^0=1\), \(h^1=-\frac{1}{2}\), \(h^2=\frac{1}{6}\), \(h^3=0\). So also \(f(h+1)-f(h)=f'(0)\) for every polynomial \(f\). On \Go{en-f-F69-200}{1910b, p.~200} the letter is \(b\).}
\KSym{F71-826}{1910c, p.~826}{\(H^n(x),\quad R_n(x)\)}{Symbolic powers with \((H+1)^n=xH^n\) for \(n>0\). For a root of unity \(\varrho\) the \(H^n(\varrho)\) are called Euler numbers. \(R_n(x)=(x-1)^nH^n(x)\) are the Euler polynomials of this paper, today the Eulerian polynomials.}
\KSym{F82-202}{1913a, p.~202}{\((a,b,c),\quad(\delta)\)}{The form \(ax^2+bxy+cy^2\), without the factor \(2\) that Gauss has in the middle term, and with \(D=b^2-4ac\). \((\delta)\) is the substitution \(\begin{pmatrix}0&-1\\1&\delta\end{pmatrix}\) (\Go{en-f-F82-203}{1913a, p.~203}).}
\KSym{F83-470}{1913b, p.~470}{\((k_1,\ldots,k_n),\quad[k_1,\ldots,k_n]\)}{A continued fraction and its numerator, today called a continuant: \((k_1,\ldots,k_n)=\frac{[k_1,\ldots,k_n]}{[k_2,\ldots,k_n]}\). A capital stands for a sequence of numbers, \(A'\) for the same sequence backwards. \(p_{\varkappa\varkappa'}=p_\varrho\) are the Markoff numbers, numbered by the fractions \(\varrho=\frac{\varkappa}{\varkappa'}\) (\Go{en-f-F83-474}{1913b, p.~474}).}
\KSym{F84-335}{1914a, p.~335}{\(\mathfrak{R}(x),\quad\left(\dfrac{q}{p}\right)\)}{\(\mathfrak{R}(x)\) is the least positive residue of \(x\pmod{p}\). The Jacobi--Legendre symbol is defined here after Zolotareff, for every odd \(p>0\) prime to \(q\): it is \(+1\) or \(-1\) when the residues of \(q,2q,\ldots,(p-1)q\) are an even or odd permutation of \(1,2,\ldots,p-1\) (\Go{en-f-F84-336}{1914a, p.~336}).}

\clearpage\Drop{misprints}{0}{Misprints of the first printings}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints of the first printings}
\noindent The original text follows the first printings, misprints included. A small circle in the text marks a misprint and leads to this list. The translation gives the corrected reading. The list has the places where one certain reading takes the place of the printed one: wrong or missing letters, signs, indices, numbers, words, and references to formulas and sections. The spelling of the time is no misprint. Not listed are commas and full stops that are missing or superfluous. Places that are wrong but can be put right in more than one way are left as printed, without a mark, and so are statements that only lack an exception anybody will supply. Where a theorem or a formula does not hold as printed, a small diamond leads to the \Go{remarks}{remarks} behind this list. In the titles of the academy papers the italic type had no capital~\emph{Ü}, and the titles have \emph{Uber} there; the text has \emph{Über}.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.13\linewidth][l]{Page}\makebox[.29\linewidth][l]{Print}\makebox[.28\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{f001}{F01-3}{1871, p.~3}{\(\frac{p}{\sigma^m}\sigma^n\)}{\(\frac{p}{\varrho^m}\varrho^n\)}{all but \(m\) of the factors are smaller than \(\varrho\)}
\Mis{f002}{F01-3}{1871, p.~3}{\(\frac{pq}{\sigma^m}\)}{\(\frac{pq}{\varrho^m}\)}{from the two preceding estimates}
\Mis{f003}{F01-9}{1871, p.~9}{dass}{das}{}
\Mis{f004}{F01-12}{1871, p.~12}{\(a_\alpha\), \(a_\beta\)}{\(c_\alpha\), \(c_\beta\)}{the coefficients of \(P_\alpha x\), \(P_\beta x\), as in the following sentences}
\Mis{f005}{F01-13}{1871, p.~13}{\(P_{\nu+1}x\)}{\(P_{\nu+1}y\)}{limit of the preceding formula}
\Mis{f006}{F01-14}{1871, p.~14}{dass}{das}{}
\Mis{f007}{F01-16}{1871, p.~16}{\(R_{-1}=0\)}{\(R_{-1}=1\)}{since \(R_1x=a_0xR_0x-1\)}
\Mis{f008}{F01-19}{1871, p.~19}{unn}{und}{}
\Mis{f009}{F01-21}{1871, p.~21}{\(+\)}{\(-\)}{by the fifth formula on p. 17}
\Mis{f010}{F01-21}{1871, p.~21}{\(\sum_0^nc_\nu\)}{\(\sum_0^\infty c_\nu\)}{the infinite series, as for \(fx\) below}
\Mis{f011}{F01-21}{1871, p.~21}{\(+\)}{\(-\)}{by the fifth formula on p. 17}
\Mis{f012}{F01-23}{1871, p.~23}{Aussnahme}{Ausnahme}{}
\Mis{f013}{F01-29}{1871, p.~29}{nicht innerhalb}{ausserhalb}{\(v_\lambda\) itself lies on \(C\varrho\)}
\Mis{f014}{F02-264}{1872, p.~264}{\(f(x,y)\)}{\(g(x,y)\)}{a root of the divisor \(g\) cannot become a root of \(f/g\)}
\Mis{f015}{F03-215}{1873a, p.~215}{\(p^{\lambda}\)}{\(p_{\lambda}\)}{}
\Mis{f016}{F03-217}{1873a, p.~217}{\(1\)}{\(0\)}{by the first equation (5.)}
\Mis{f017}{F03-217}{1873a, p.~217}{\(\varphi\)}{\(C\)}{the arbitrary function in (8.)}
\Mis{f018}{F03-220}{1873a, p.~220}{\(\varrho+\nu-1\)}{\(\varrho+\nu+1\)}{as in the preceding inequalities}
\Mis{f019}{F03-221}{1873a, p.~221}{\(v_{\nu}\)}{\(c_{\nu}\)}{}
\Mis{f020}{F03-221}{1873a, p.~221}{so ist so ist}{so ist}{}
\Mis{f021}{F03-222}{1873a, p.~222}{und und}{und}{}
\Mis{f022}{F03-222}{1873a, p.~222}{\(g^{\varkappa}\)}{\(g^{(\varkappa)}\)}{the derivative defined in (10.)}
\Mis{f023}{F03-222}{1873a, p.~222}{\(g^{\varkappa}\)}{\(g^{(\varkappa)}\)}{the derivative defined in (10.)}
\Mis{f024}{F03-226}{1873a, p.~226}{\(\varrho+\nu+1\)}{\(\varrho+\nu-1\)}{as in (5.) on p. 216}
\Mis{f025}{F03-226}{1873a, p.~226}{\(15.\)}{\(14.\)}{cited as (14.) on p. 227}
\Mis{f026}{F03-228}{1873a, p.~228}{\(a_0\)}{\(a\)}{the first coefficient of \(P(y)\) is \(a\)}
\Mis{f027}{F03-229}{1873a, p.~229}{\(a+b(x)\)}{\(a+bx\)}{}
\Mis{f028}{F03-229}{1873a, p.~229}{\(+\)}{\(-\)}{by the elimination; the next formula is right}
\Mis{f029}{F03-230}{1873a, p.~230}{\(1-x^2\)}{\(1-x\)}{the hypergeometric equation, multiplied by \(x\)}
\Mis{f030}{F03-231}{1873a, p.~231}{\(noch\)}{\(nach\)}{}
\Mis{f031}{F03-232}{1873a, p.~232}{\((p_{\varkappa}(x, \varrho))\)}{\(p_{\varkappa}(x, \varrho)\)}{the outer brackets are superfluous}
\Mis{f032}{F04-245}{1873b, p.~245}{\(\mathrm{Q}\)}{\(Q\)}{wrong fount}
\Mis{f033}{F04-246}{1873b, p.~246}{\(y_\mu+2\pi i\mu y_{\mu-1}\)}{\(r(y_\mu+2\pi i\mu y_{\mu-1})\)}{the functions \(\varphi_{\mu,\nu}\) are multiplied by \(r\) on the circuit}
\Mis{f034}{F04-250}{1873b, p.~250}{\(y\)}{\(y'\)}{the hypergeometric equation}
\Mis{f035}{F04-254}{1873b, p.~254}{\(\alpha\)}{\(\alpha_0\)}{\(\alpha_0\) is the exponent at \(\infty\)}
\Mis{f036}{F04-256}{1873b, p.~256}{\(\beta'-\beta\)}{\(\beta-\beta'\)}{the exponent belonging to \(b'=\beta'-\beta-\nu\) is \(-b'\)}
\Mis{f037}{F04-260}{1873b, p.~260}{\(z\)}{\(z_\varkappa\)}{coefficient of \(y^{(\lambda-\varkappa)}\) in the identity above}
\Mis{f038}{F04-260}{1873b, p.~260}{\((-1)\)}{\((-1)^\lambda\)}{from (1.) with \(\varkappa=\lambda\)}
\Mis{f039}{F04-261}{1873b, p.~261}{\(z_\lambda y\)}{\(z_{\lambda-1}y\)}{the order of the derivative falls to \(0\) here}
\Mis{f040}{F04-264}{1873b, p.~264}{\(P(z)\)}{\(P(y)\)}{}
\Mis{f041}{F04-266}{1873b, p.~266}{\(y^{\lambda-1}y_1^{\lambda-2}\ldots y_{\varkappa-1}^{\lambda-\varkappa}y_{\varkappa+1}^{\lambda-\varkappa-1}\)}{\(y^{(\lambda-1)}y_1^{(\lambda-2)}\ldots y_{\varkappa-1}^{(\lambda-\varkappa)}y_{\varkappa+1}^{(\lambda-\varkappa-1)}\)}{orders of derivatives, not powers}
\Mis{f042}{F04-266}{1873b, p.~266}{\(y_1^{\lambda-2}\ldots y_{\varkappa-1}^{\lambda-\varkappa}y_{\varkappa+1}^{\lambda-\varkappa-1}\)}{\(y_1^{(\lambda-2)}\ldots y_{\varkappa-1}^{(\lambda-\varkappa)}y_{\varkappa+1}^{(\lambda-\varkappa-1)}\)}{orders of derivatives, not powers}
\Mis{f043}{F04-266}{1873b, p.~266}{\(q_1y^{\lambda-2}\)}{\(q_1y^{(\lambda-2)}\)}{order of a derivative, not a power}
\Mis{f044}{F04-270}{1873b, p.~270}{\(y\)}{\(y_0\)}{}
\Mis{f045}{F04-270}{1873b, p.~270}{\(y_{0-1}\)}{\(y_{\nu-1}\)}{}
\Mis{f046}{F05-246}{1874a, p.~246}{\(y^{\lambda(-1)}\)}{\(y^{(\lambda-1)}\)}{}
\Mis{f047}{F05-246}{1874a, p.~246}{\(y^{(\lambda-1)}\)}{\(y^{(\lambda-2)}\)}{by the product rule for the derivatives of \(y_\alpha y\)}
\Mis{f048}{F05-246}{1874a, p.~246}{\(y^{(\lambda-2)}\)}{\(y^{(\lambda-3)}\)}{by the product rule for the derivatives of \(y_\alpha y\)}
\Mis{f049}{F05-247}{1874a, p.~247}{\(y'\)}{\(y'_\lambda\)}{the index has dropped out}
\Mis{f050}{F05-248}{1874a, p.~248}{\(y_\lambda^\alpha z_\lambda^{(\beta)}\)}{\(y_\lambda^{(\alpha)}z_\lambda^{(\beta)}\)}{order of a derivative, not a power}
\Mis{f051}{F05-253}{1874a, p.~253}{\(z^{(\varkappa)}\)}{\(z_\lambda^{(\varkappa)}\)}{the index has dropped out}
\Mis{f052}{F05-253}{1874a, p.~253}{\(dz\)}{\(dx\)}{}
\Mis{f053}{F05-254}{1874a, p.~254}{\(s_{\varkappa,\lambda-1}\)}{\(s_{\varkappa,\lambda-1} = 0\)}{}
\Mis{f054}{F05-255}{1874a, p.~255}{\(P(z)\)}{\(P'(z)\)}{as in (24.)}
\Mis{f055}{F05-257}{1874a, p.~257}{(2.)}{(3.)}{as on p. 256 for \(\varkappa=\lambda\)}
\Mis{f056}{F06-93}{1874b, p.~93}{\(P_{x'}\)}{\(P'_{x'}\)}{the expression (2.)}
\Mis{f057}{F06-94}{1874b, p.~94}{\(x\)}{\(x'\)}{as in the following integral}
\Mis{f058}{F06-95}{1874b, p.~95}{\(=\)}{\(= -\)}{by (8.), where \(P'\) has the minus sign}
\Mis{f059}{F06-96}{1874b, p.~96}{\(\zeta'_\alpha\)}{\(\zeta'_\lambda\)}{}
\Mis{f060}{F06-96}{1874b, p.~96}{\(=\)}{\(= -\)}{as in (9.), by (8.)}
\Mis{f061}{F07-187}{1875a, p.~187}{\(r'_\varkappa\)}{\(r'_\lambda\)}{}
\Mis{f062}{F07-191}{1875a, p.~191}{\(= -\)}{\(=\)}{by (14.); the two signs are interchanged}
\Mis{f063}{F07-191}{1875a, p.~191}{\(=\)}{\(= -\)}{by (14.); the two signs are interchanged}
\Mis{f064}{F07-195}{1875a, p.~195}{\(\cos^2\)}{\(\sin^2\)}{by (34.) with \(\cos a=\sin r\cos\varphi\)}
\Mis{f065}{F07-195}{1875a, p.~195}{\(\cos^2\)}{\(\sin^2\)}{by (34.) with \(\cos a=\cos\varphi\)}
\Mis{f066}{F07-198}{1875a, p.~198}{\(m\)}{\(m_1\)}{}
\Mis{f067}{F07-198}{1875a, p.~198}{\(-mm'\)}{\(mm'\)}{by (49.); compare (31.)}
\Mis{f068}{F07-207}{1875a, p.~207}{complementären}{supplementären}{the cosines differ only in sign}
\Mis{f069}{F07-208}{1875a, p.~208}{\(r'\)}{\(r'_2\)}{}
\Mis{f070}{F07-210}{1875a, p.~210}{\(\cos r \cos r'\)}{\(\sin r \sin r'\)}{by (1.) on p. 186, divided by \(\sin r\sin r'\)}
\Mis{f071}{F07-211}{1875a, p.~211}{\(\cos r'_\varkappa\)}{\(\cos r_\varkappa\)}{from (87.) or (88.)}
\Mis{f072}{F07-212}{1875a, p.~212}{\(\cot r \cot s \sum a_{\varkappa\lambda} \sin r_\varkappa\)}{\(\sum a_{\varkappa\lambda} \sin r_\varkappa\)}{by (94.); the factor \(\cot r\cot s\) is superfluous}
\Mis{f073}{F07-213}{1875a, p.~213}{\(\cos r_\varkappa \sin \varphi_\varkappa \cos r_\lambda \sin \varphi_\lambda\)}{\(\sin r_\varkappa \cos \varphi_\varkappa \sin r_\lambda \cos \varphi_\lambda\)}{the last sum in (101.)}
\Mis{f074}{F07-216}{1875a, p.~216}{\(\cos r \cos r'\)}{\(\sin r \sin r'\)}{by the corrected formula (87.)}
\Mis{f075}{F07-218}{1875a, p.~218}{\(v_1 t_1+\cdots+v_5 t_5\)}{\(3(v_1 t_1+\cdots+v_5 t_5)\)}{hence the factor \(-36\) in (11.)}
\Mis{f076}{F07-220}{1875a, p.~220}{\(3\)}{\(\tfrac{1}{3}\)}{by (15.) and (17.); so on p. 238}
\Mis{f077}{F07-220}{1875a, p.~220}{\(3\)}{\(\tfrac{1}{3}\)}{by (15.) and (17.); so on p. 238}
\Mis{f078}{F07-223}{1875a, p.~223}{\(R^2\)}{\(R_5^2\)}{}
\Mis{f079}{F07-228}{1875a, p.~228}{\(x'^2\)}{\(x'^2_1\)}{}
\Mis{f080}{F07-229}{1875a, p.~229}{\(\varphi_\varkappa\)}{\(\varphi_{\varkappa 3}\)}{the sphere that varies under (46.) is \(r'_3\)}
\Mis{f081}{F07-230}{1875a, p.~230}{\(t_{\varkappa 3}\)}{\(t_{\varkappa 1}\)}{as in (47.); there are only two fixed spheres}
\Mis{f082}{F07-231}{1875a, p.~231}{den Schnittpunkt}{die Schnittcurve}{a sphere and a plane; compare p. 233}
\Mis{f083}{F07-232}{1875a, p.~232}{des Kreises}{der Kugel}{}
\Mis{f084}{F07-232}{1875a, p.~232}{\(r'^2_\varkappa\)}{\(r_\varkappa^2\)}{by (54.)}
\Mis{f085}{F07-233}{1875a, p.~233}{Aehnlichkeitsaxe}{Aehnlichkeitsebene}{as on p. 232 and p. 234}
\Mis{f086}{F07-236}{1875a, p.~236}{\(r\)}{\(R\)}{the letter in (59.)}
\Mis{f087}{F07-240}{1875a, p.~240}{(20.)}{(22*.)}{the same equation on p. 222}
\Mis{f088}{F07-242}{1875a, p.~242}{\(\beta_{00} \beta_{11} \ldots \beta_{55}\)}{\(b_{00} b_{11} \ldots b_{55}\)}{the elements were defined as \(b_{\varkappa\lambda}\)}
\Mis{f089}{F07-245}{1875a, p.~245}{67}{76}{digits interchanged; (76.) has the same coefficients \(a_{\varkappa\lambda}\)}
\Mis{f090}{F07-246}{1875a, p.~246}{\(c_{23}\)}{\(c_{22}\)}{}
\Mis{f091}{F07-246}{1875a, p.~246}{\(a_2 a_1 \cos(a_2 a_1)\)}{\(-a_2 a_1 \cos(a_2 a_1)\)}{\((a_2 a_1)\) is the exterior angle; (97.) needs the minus sign}
\Mis{f092}{F08-185}{1875b, p.~185}{\(y\)}{\(y_\nu\)}{the index has dropped out}
\Mis{f093}{F08-185}{1875b, p.~185}{\(c\)}{\(c_\nu\)}{the index has dropped out}
\Mis{f094}{F08-188}{1875b, p.~188}{\(r\)}{\(\nu\)}{as stated before: \(\nu=1\)}
\Mis{f095}{F08-190}{1875b, p.~190}{\(ky+r\)}{\(s+\frac{v}{y-u}\)}{\(ky+r\) belongs to the path \(B\)}
\Mis{f096}{F08-190}{1875b, p.~190}{\(k^{-2}\)}{\(k^{-3}\)}{}
\Mis{f097}{F09-319}{1875c, p.~319}{\(D^{\nu}y\)}{\(x^{\nu}D^{\nu}y\)}{\(x^{\nu}D^{\nu}y\) has the characteristic function \(x^{\varrho}\varrho(\varrho-1)\ldots(\varrho-\nu+1)\)}
\Mis{f098}{F09-319}{1875c, p.~319}{\(x^{-\varrho}\)}{\(x^{\varrho}\)}{the characteristic function of \(P\) is \(P_x(x^{\varrho})\)}
\Mis{f099}{F09-320}{1875c, p.~320}{anf}{auf}{}
\Mis{f100}{F09-322}{1875c, p.~322}{4}{1}{the form is given at the beginning of §. 1}
\Mis{f101}{F09-329}{1875c, p.~329}{\(A_0y\)}{\(A_{\alpha}y\)}{}
\Mis{f102}{F09-331}{1875c, p.~331}{\(f(\varrho)\)}{\(h(\varrho)\)}{since \(h(\varrho)=f(\varrho)g(\varrho)\)}
\Mis{f103}{F10-236}{1877a, p.~236}{\(A_1^{(k)}u_1+\cdots+A_n^{(k)}u_n\)}{\(A_1^{(\varkappa)}u_1+\cdots+A_n^{(\varkappa)}u_n\)}{\(\varkappa=1, \ldots k\)}
\Mis{f104}{F10-258}{1877a, p.~258}{\(U_1, \ldots U_r, U'_{r+1}, \ldots U'_n\)}{\(V_1, \ldots V_r, V'_{r+1}, \ldots V'_n\)}{the factor of \(U_\varrho\) contains the variables \(V\)}
\Mis{f105}{F10-258}{1877a, p.~258}{\(V_1, \ldots V_r, V'_{r+1}, \ldots V'_n\)}{\(U_1, \ldots U_r, U'_{r+1}, \ldots U'_n\)}{the factor of \(-V_\varrho\) contains the variables \(U\)}
\Mis{f106}{F10-260}{1877a, p.~260}{11.}{17.}{(11.) is no determinant; (17.) is the one used in §. 9}
\Mis{f107}{F10-263}{1877a, p.~263}{\(c_0\)}{\(a_\alpha^{(0)}\)}{the coefficient of \(u_\alpha\) in (18*.)}
\Mis{f108}{F10-273}{1877a, p.~273}{\(a_n^{(\mu)}x_n^{(\nu)}\)}{\(a_n^{(\mu)}x_n^{(\nu)}=0\)}{}
\Mis{f109}{F10-294}{1877a, p.~294}{\(\alpha = (1, \ldots n)\)}{\((\alpha = 1, \ldots n)\)}{}
\Mis{f110}{F10-295}{1877a, p.~295}{\(\frac{\partial z_k}{\partial x_\alpha}\)}{\(\frac{\partial z_k}{\partial x_\alpha} dx_\alpha\)}{}
\Mis{f111}{F10-295}{1877a, p.~295}{Grösseu}{Grössen}{}
\Mis{f112}{F10-295}{1877a, p.~295}{\(dx_\sigma\)}{\(dx_0\)}{from the term \(a_\alpha dx_0\) in (30.)}
\Mis{f113}{F10-304}{1877a, p.~304}{\(z_{r+1}\enspace z_{2r}\)}{\(z_{r+1}\enspace \ldots\enspace z_{2r}\)}{}
\Mis{f114}{F10-310}{1877a, p.~310}{\(f_n\)}{\(f_m\)}{\(m-k\) functions \(f\) and \(n-(m-k)\) functions \(u, v, \ldots\)}
\Mis{f115}{F10-312}{1877a, p.~312}{\(x_1, \ldots x_n\)}{\(x_1, \ldots x_m\)}{the differential expression contains only \(x_1, \ldots x_m\)}
\Mis{f116}{F10-313}{1877a, p.~313}{vorausgesetztem}{vorausgesetzten}{}
\Mis{f117}{F10-314}{1877a, p.~314}{kleiner}{nicht grösser}{\(\alpha=m\) and \(\beta=m\) occur in the determinant}
\Mis{f118}{F11-178}{1877b, p.~178}{(1.)}{(2.)}{the constant factor in (2.) is being determined}
\Mis{f745}{F101-132}{1877c, p.~132}{\(x_\beta\)}{\(y_\beta\)}{\(\mathrm{S}\) is a bilinear form in the variables \(x\) and \(y\)}
\Mis{f746}{F101-132}{1877c, p.~132}{\((r\mathrm{C} + 1)^m\)}{\((r + 1)^m\)}{the determinant is a number; the next line has r + 1}
\Mis{f119}{F12-4}{1878a, p.~4}{II.}{IV.}{Theorem IV gives the conjugate of a product}
\Mis{f120}{F12-13}{1878a, p.~13}{befriedrigen}{befriedigen}{}
\Mis{f121}{F12-19}{1878a, p.~19}{\(A_\varrho Y_\varrho=E_\varrho\)}{\(B_\varrho Y_\varrho=E_\varrho\)}{\(Y_\varrho\) is to be \(B_\varrho^{-1}\)}
\Mis{f122}{F12-26}{1878a, p.~26}{\(R' = -E\)}{\(R' = -R\)}{}
\Mis{f123}{F12-27}{1878a, p.~27}{von}{nicht von}{under these conditions the degree is the same; compare § 3, V}
\Mis{f124}{F12-35}{1878a, p.~35}{Anzahl}{doppelten Anzahl}{\(n-p-q\) counts the roots, not the pairs}
\Mis{f125}{F12-36}{1878a, p.~36}{\(0\)}{\(A_{12}\)}{by the preceding formula with \(\varrho=1\), \(\sigma=2\)}
\Mis{f126}{F12-36}{1878a, p.~36}{\(0\)}{\(A_{21}\)}{by the preceding formula with \(\varrho=2\), \(\sigma=1\)}
\Mis{f127}{F12-47}{1878a, p.~47}{\((S-h^{-1}T)^{-1}\)}{\((S-h^{-1}T)\)}{by (2.); the next expression has \(hS-T\) without exponent}
\Mis{f128}{F12-55}{1878a, p.~55}{\(q_{\ n}\)}{\(q_{\mu n}\)}{the index \(\mu\) is missing in the print}
\Mis{f129}{F12-58}{1878a, p.~58}{\(rE-U\)}{\(rE-S\)}{\(S\) is the form similar to \(R\)}
\Mis{f130}{F13-188}{1878b, p.~188}{\(C(u,v)=A'(u,v)\)}{\(C(u,v)=A(u,v)\)}{as the proof that follows shows}
\Mis{f131}{F13-189}{1878b, p.~189}{\(A(au)\)}{\(A'(au)\)}{by Theorem II}
\Mis{f132}{F13-189}{1878b, p.~189}{\(-AD(u)\)}{\(-A'D(u)\)}{by Theorem II}
\Mis{f133}{F13-191}{1878b, p.~191}{\(P(y)\)}{\(P(u)\)}{}
\Mis{f134}{F14-4}{1879a, p.~4}{congredienter}{cogredienter}{}
\Mis{f135}{F14-5}{1879a, p.~5}{\(p\)}{\(p'\)}{}
\Mis{f136}{F14-7}{1879a, p.~7}{3}{2}{Theorem II of §. 2, p. 5}
\Mis{f137}{F14-7}{1879a, p.~7}{\(\frac{\partial z}{\partial x_\alpha}x_n\)}{\(\frac{\partial z}{\partial x_n}x_n\)}{}
\Mis{f138}{F14-13}{1879a, p.~13}{(13.)}{(12.)}{(13.) is an algebraic equation; (12.) is the differential equation in question}
\Mis{f139}{F14-17}{1879a, p.~17}{\(n(n+1)\)}{\(n(n-1)\)}{with \(F(\lambda)\) as on p. 15; test \(n=1\)}
\Mis{f140}{F15-54}{1879b, p.~54}{\(\sum\limits_{\alpha,\beta}x_\alpha^{(\varkappa)}\,\mathrm{Y}_\beta^{(\lambda)}\)}{\(\sum\limits_{\alpha}x_\alpha^{(\varkappa)}\,\mathrm{Y}_\alpha^{(\lambda)}\)}{by the definition of \(\mathrm{Y}_\alpha^{(\varkappa)}\)}
\Mis{f141}{F15-59}{1879b, p.~59}{\(1, 2\)}{\(0, 1, 2\)}{\(\nu=0\) gives the first line, \(W/w\)}
\Mis{f142}{F15-59}{1879b, p.~59}{\(1, 2\)}{\(0, 1, 2\)}{\(\nu=0\) gives \(W/w\)}
\Mis{f143}{F15-61}{1879b, p.~61}{\(-\cdots\frac{Z_{e+e'}}{s-c'}\)}{\(-\cdots-\frac{Z_{e+e'}}{s-c'}\)}{}
\Mis{f144}{F15-68}{1879b, p.~68}{\(\frac{1}{4}\)}{\(\frac{1}{16}\)}{test with \(A=x^2\), \(B=y^2\)}
\Mis{f145}{F16-150}{1879c, p.~150}{\(0\) oder \(1\)}{\(1\) oder \(0\)}{as the use of (1.) on p. 151 shows}
\Mis{f146}{F16-150}{1879c, p.~150}{\(\sum\limits_{\varkappa}\)}{\(\sum\limits_{\alpha}\)}{the sum runs over the common index \(\alpha\)}
\Mis{f147}{F16-157}{1879c, p.~157}{\(q_{1\beta}\)}{\(q_{\beta 1}\)}{as in \(y_\beta = q_{\beta 1}\) just before}
\Mis{f148}{F16-161}{1879c, p.~161}{\(=\)}{\(= -\)}{the bordered determinant is the negative of the adjoint form}
\Mis{f149}{F16-173}{1879c, p.~173}{II}{VI}{cited as §. 8, VI on p. 201}
\Mis{f150}{F16-176}{1879c, p.~176}{\(A', K'\)}{\(D', K'\)}{\(D'\) is the system just defined; compare p. 177}
\Mis{f151}{F16-180}{1879c, p.~180}{\(\varepsilon_1 = 0\)}{\(\varepsilon_0 = 0\)}{needed for \(\nu = 0\), when \(\varkappa \leq \varepsilon_1\)}
\Mis{f152}{F16-188}{1879c, p.~188}{\(p^{n-1} p'^n\)}{\(p^{m-1} p'^m\)}{there are \(m\) variables \(x_\alpha\)}
\Mis{f153}{F16-188}{1879c, p.~188}{\(x_\alpha\)}{\(x_\gamma\)}{as in (3.)}
\Mis{f154}{F16-205}{1879c, p.~205}{\(E_1\)}{\(E\),}{the 1 stands in place of a comma; \(E\) is the unit form}
\Mis{f155}{F16-206}{1879c, p.~206}{\(a_{\alpha+1}x_{\alpha+1}+\cdots+x_{2\alpha}y_{2\alpha}\)}{\(a_1x_{\alpha+1}+\cdots+a_{\alpha}x_{2\alpha}\)}{each block has the coefficients of \(\varphi(r)\), as the determinant \((\varphi(r))^{\varepsilon}\) requires}
\Mis{f156}{F16-206}{1879c, p.~206}{\(a_{\nu-\alpha+1}x_{\nu-\alpha+1}+\cdots+x_{\nu}y_{\nu}\)}{\(a_1x_{\nu-\alpha+1}+\cdots+a_{\alpha}x_{\nu}\)}{each block has the coefficients of \(\varphi(r)\), as the determinant \((\varphi(r))^{\varepsilon}\) requires}
\Mis{f157}{F16-207}{1879c, p.~207}{Zahlen}{Functionen}{the \(e_{\lambda}\) are here functions of \(r\)}
\Mis{f158}{F17-218}{1879d, p.~218}{Cofficienten}{Coefficienten}{}
\Mis{f159}{F17-233}{1879d, p.~233}{\(\equiv\)}{\(=\)}{equality of elements, not a congruence of numbers}
\Mis{f160}{F17-240}{1879d, p.~240}{\((F_1 F_2 \ldots F_s) 2^{s-1}\)}{\((F_1 F_2 \ldots F_s)^{2^{s-1}}\)}{each \(F_\sigma\) occurs in \(2^{s-1}\) of the elements}
\Mis{f161}{F17-243}{1879d, p.~243}{\(\mathfrak{H}\)}{\(\mathfrak{H}_r\)}{}
\Mis{f162}{F17-245}{1879d, p.~245}{\((a^{\alpha}, \mathfrak{H})\)}{\(|a^{\alpha}, \mathfrak{H}|\)}{as in Theorem IX; round brackets denote the number of power residues}
\Mis{f163}{F17-245}{1879d, p.~245}{\(\psi(\alpha)\)}{\(a^{\psi(\alpha)}\)}{this number is \(g(\alpha)=a^{\psi(\alpha)}\), by (6.) and X}
\Mis{f164}{F17-247}{1879d, p.~247}{\(\alpha_1\)}{\(a^{\alpha_1}\)}{\(a^{\alpha_1}\) is the greatest order of an element}
\Mis{f165}{F17-247}{1879d, p.~247}{\(\mu_{\varrho}\)}{\(u_{\varrho}\)}{}
\Mis{f166}{F17-248}{1879d, p.~248}{\(A\)}{\(\mathfrak{A}\)}{}
\Mis{f167}{F17-249}{1879d, p.~249}{\(= \cdots \alpha_{\zeta}\)}{\(= \cdots = \alpha_{\zeta}\)}{}
\Mis{f168}{F17-250}{1879d, p.~250}{\(x_1, x_2 \ldots x_n\)}{\(x_1, x_2 \ldots x_m\)}{in (3.) \(\alpha\) runs from 1 to \(m\)}
\Mis{f169}{F17-256}{1879d, p.~256}{\(p-1\)}{\(p_\nu-1\)}{}
\Mis{f170}{F17-258}{1879d, p.~258}{\(p\)}{\(\mathfrak{p}\)}{}
\Mis{f171}{F17-258}{1879d, p.~258}{\(p^{\lambda+1}\)}{\(\mathfrak{p}^{\lambda+1}\)}{by Theorem II}
\Mis{f172}{F17-258}{1879d, p.~258}{\(p\)}{\(\mathfrak{p}\)}{}
\Mis{f173}{F17-260}{1879d, p.~260}{\(p\)}{\(\mathfrak{p}\)}{}
\Mis{f174}{F17-262}{1879d, p.~262}{\(x_1, x_2, \ldots x_f\)}{\(x, x_2, \ldots x_f\)}{the exponent of \(H\) is \(x\)}
\Mis{f175}{F18-98}{1880a, p.~98}{\(A = f\)}{\(A \equiv f\)}{}
\Mis{f176}{F18-99}{1880a, p.~99}{\(A_{r+1}\)}{\(A_r\)}{the form left after \(r\) steps, as \(f_1f_2A_2\) after two}
\Mis{f177}{F18-100}{1880a, p.~100}{\(\sum\limits_{\delta}\)}{\(\sum\limits_{\beta}\)}{as in the first half of the formula}
\Mis{f178}{F18-104}{1880a, p.~104}{verschiedener}{verschiedene}{}
\Mis{f179}{F18-106}{1880a, p.~106}{\(\frac{g'_\varrho}{g_\varrho}\)}{\(\frac{g'_\sigma}{g_\sigma}\)}{}
\Mis{f180}{F18-113}{1880a, p.~113}{dieselbe}{dieselben}{refers to the inverse substitutions}
\Mis{f181}{F18-116}{1880a, p.~116}{II.}{VI.}{Theorems I to V of this section precede}
\Mis{f182}{F19-155}{1880b, p.~155}{\(\frac{g(u_1)}{f'(u_1)}\)}{\(C\frac{g(u_1)}{f'(u_1)}\)}{the factor \(C\) of the preceding expression remains}
\Mis{f183}{F19-161}{1880b, p.~161}{\(\frac{\sigma(3u)}{\sigma(u)^3}\)}{\(\frac{\sigma(3u)}{\sigma(u)^9}\)}{by (17.) for \(n=1\)}
\Mis{f184}{F19-161}{1880b, p.~161}{\(\frac{\sigma(3u)}{\sigma(u)^3}\)}{\(\frac{\sigma(3u)}{\sigma(u)^9}\)}{by (19.) for \(n=1\)}
\Mis{f185}{F19-161}{1880b, p.~161}{\(\frac{\sigma(5u)}{\sigma(u)^5}\)}{\(\frac{\sigma(5u)}{\sigma(u)^{25}}\)}{by (19.) for \(n=2\)}
\Mis{f186}{F19-162}{1880b, p.~162}{\(m+\alpha-\beta\)}{\(m+n-1+\alpha-\beta\)}{\(m\) has been replaced by \(m+n-1\)}
\Mis{f187}{F19-163}{1880b, p.~163}{\(A\wp^{(\nu)}(v)\)}{\(A_0\wp^{(\nu)}(v)\)}{}
\Mis{f188}{F19-167}{1880b, p.~167}{\(W_{m-1}\)}{\(W_{m-2}\)}{by (29.) and (35.), §. 1, and as in (3.) here}
\Mis{f189}{F19-170}{1880b, p.~170}{\((u-2\mu\omega')\)}{\((u-2\mu\omega'))\)}{}
\Mis{f190}{F19-170}{1880b, p.~170}{\(\psi(u+2\omega'-2\mu\omega')\)}{\(\bar{\psi}(u+2\omega'-2\mu\omega')\)}{}
\Mis{f191}{F19-170}{1880b, p.~170}{\(\psi(u-2\mu\omega')\)}{\(\bar{\psi}(u-2\mu\omega')\)}{}
\Mis{f192}{F19-176}{1880b, p.~176}{\(W_{2n}\)}{\(W_{2n-1}\)}{\(V_{2n}:V_{2n-1}=-W_{2n-1}\); for \(n=1\) the paper has \(W_1\)}
\Mis{f193}{F19-176}{1880b, p.~176}{\(\left(\frac{k_{2n}y}{x-k_{2n}}-k_{2n}x+\frac{y_{2n}x}{x-k_{2n}}\right)\)}{\(\left(\frac{k_{2n-1}y}{x-k_{2n-1}}-k_{2n-1}x+\frac{y_{2n-1}x}{x-k_{2n-1}}\right)\)}{the bracket is \(2xW_{2n-1}\) by (12.), for \(n>1\)}
\Mis{f194}{F20-40}{1880c, p.~40}{\(3.\)}{\(3*.\)}{the number (3.) is already used; compare (5.) and (5*.)}
\Mis{f195}{F20-41}{1880c, p.~41}{\(n'\varepsilon\)}{\(n^{\varrho}\varepsilon\)}{the invariant is homogeneous of degree \(\varrho\)}
\Mis{f196}{F20-44}{1880c, p.~44}{\(b_{1\beta}\)}{\(b_{\nu\beta}\)}{}
\Mis{f197}{F20-44}{1880c, p.~44}{\(A_1\)}{\(f_1A_1\)}{the form transformed is \(f_1A_1\), with the divisor \(f_1f_2\)}
\Mis{f198}{F20-44}{1880c, p.~44}{\((n, 1)\)}{\([n, 1]\)}{}
\Mis{f199}{F21-186}{1880d, p.~186}{177}{117}{Stahl's paper has pp. 117--130 of that volume}
\Mis{f200}{F21-189}{1880d, p.~189}{\([A, B]\)}{\(|A, B|\)}{}
\Mis{f201}{F21-198}{1880d, p.~198}{\(\sqrt{P_{\alpha}P_{\beta}P_{\gamma}}\cdots\)}{\(\sqrt{P_{\alpha}P_{\beta}P_{\gamma}\cdots}\)}{the root extends over the whole product}
\Mis{f202}{F21-203}{1880d, p.~203}{(nothing)}{\(\sum\)}{the sum over \(\alpha, \beta\), as in (10.), §. 3}
\Mis{f203}{F21-207}{1880d, p.~207}{\(\vartheta^2[BP_\gamma](a)\)}{\(\vartheta[BP_\gamma](a)\vartheta[BP_\gamma P_\varkappa](a)\)}{by (14.) for \(b=0\)}
\Mis{f204}{F21-212}{1880d, p.~212}{\((1-i(A_1)\)}{\((1-i(A_1))\)}{}
\Mis{f205}{F21-212}{1880d, p.~212}{(nothing)}{\()\)}{}
\Mis{f206}{F21-215}{1880d, p.~215}{\(0, 1, \ldots\)}{\(1, 2, \ldots\)}{for \(\alpha=0\) the left side is \(+1\)}
\Mis{f207}{F21-216}{1880d, p.~216}{\((i\ +i^{\lambda-\varkappa})\)}{\((i^\varkappa+i^{\lambda-\varkappa})\)}{the exponent is missing; the two cases that follow require it}
\Mis{f208}{F21-217}{1880d, p.~217}{\(b_{\alpha\lambda}\)}{\(b_{\lambda\alpha}\)}{order of the indices as in the formulas that follow}
\Mis{f209}{F22-262}{1880e, p.~262}{ygl.}{vgl.}{}
\Mis{f210}{F22-263}{1880e, p.~263}{\((n+2)x^{n+2}\)}{\((n+2)x^{n+1}\)}{}
\Mis{f211}{F23-5}{1881, p.~5}{\(U_{\alpha,\beta-1}\)}{\(U_{\alpha,\beta+1}\)}{by the identity just before (10.)}
\Mis{f212}{F23-8}{1881, p.~8}{\(U_{-1,0}\)}{\(U_{-1,1}\)}{formula (14.) contains only the \(U_{n1}\)}
\Mis{f213}{F23-8}{1881, p.~8}{\(U_{n0}\)}{\(U_{n1}\)}{formula (14.) contains only the \(U_{n1}\)}
\Mis{f214}{F23-10}{1881, p.~10}{\(da_{\mu\nu}\)}{\(Da_{\mu\nu}\)}{}
\Mis{f215}{F23-10}{1881, p.~10}{\(x^{\alpha+1}\)}{\(x^{\alpha}\)}{by the formula for \(Da_{\varkappa0}\) just before}
\Mis{f216}{F23-12}{1881, p.~12}{(nothing)}{\(=0\)}{the right-hand side of the equations is missing}
\Mis{f217}{F23-15}{1881, p.~15}{\(a_3\)}{\(1\)}{by (1.) with \(n=1\)}
\Mis{f218}{F23-15}{1881, p.~15}{\(a_2\)}{\(a_1\)}{by \(V_2=yU_2-T_2\)}
\Mis{f219}{F24-317}{1882a, p.~317}{\(+\)}{\(-\)}{by the differential equation for \(\wp\); formula (29.) is right}
\Mis{f220}{F24-319}{1882a, p.~319}{\(\log\mathrm{q}\)}{\(\log q\)}{the quantity defined in (41.), not the function \(\mathrm{q}(u)\)}
\Mis{f221}{F25-57}{1882b, p.~57}{(nothing)}{\(+w\)}{from (11.); for \(n=1\) both sides then agree}
\Mis{f222}{F25-58}{1882b, p.~58}{(nothing)}{\(-\)}{from the preceding expression of \(R\); for \(n=1\) the determinant is \(-1\)}
\Mis{f223}{F25-59}{1882b, p.~59}{\(\varrho^{\varkappa\beta-\lambda\alpha}\)}{\(\varrho^{\alpha\lambda-\beta\varkappa}\)}{the factor stands so in (20.); (26.) agrees only with this sign}
\Mis{f224}{F25-61}{1882b, p.~61}{\(-n\)}{\(n^2\)}{the square of the value of \(\varphi'/\varphi\)}
\Mis{f225}{F25-62}{1882b, p.~62}{\((2\varepsilon+1)\frac{G'(\wp(u))}{G(\wp(u))}+\wp'(u)^2G''(\wp(u))\)}{\(12\varepsilon\wp(u)+(2\varepsilon+1)\wp''(u)\frac{G'(\wp(u))}{G(\wp(u))}+\wp'(u)^2\frac{G''(\wp(u))}{G(\wp(u))}\)}{by differentiating \(\varphi=\wp'^{\varepsilon}G(\wp)\) twice, with \(\wp'''=12\wp\wp'\)}
\Mis{f226}{F25-67}{1882b, p.~67}{\(r_{\alpha\beta}\)}{\(nr_{\alpha\beta}\)}{the sum over \(\lambda\) gives the factor \(n\)}
\Mis{f227}{F26-270}{1883, p.~270}{\(2\varrho\)}{\(2\varrho^2\)}{\(\alpha\) runs to \(\varrho\), \(\beta\) to \(2\varrho\)}
\Mis{f228}{F26-271}{1883, p.~271}{\(\Epsilon\)}{\(-\Epsilon\)}{by the definition of \(i_{\alpha\beta}\) and \(J^2=-E\)}
\Mis{f229}{F26-276}{1883, p.~276}{Dieselben}{ist. Dieselben}{the verb of the relative clause is missing}
\Mis{f230}{F26-278}{1883, p.~278}{\(x^0_\alpha\)}{\(x^{(0)}_\alpha\)}{}
\Mis{f231}{F26-279}{1883, p.~279}{\(a_{\alpha\lambda}\)}{\(a_{\lambda\alpha}\)}{conjugate to the equations for the solutions (1.)}
\Mis{f232}{F26-286}{1883, p.~286}{\(G = G'\)}{\(G_0 = G'\)}{\(G\) is a Hermitian form; see (9.)}
\Mis{f233}{F26-287}{1883, p.~287}{\(\Lambda\Phi\)}{\(\Lambda\bar{\Phi}\)}{by the relations just before}
\Mis{f234}{F26-290}{1883, p.~290}{\(y_\varrho\)}{\(-y_\varrho\)}{the lower rows have \(-y_1, \ldots -y_\varrho\)}
\Mis{f235}{F26-291}{1883, p.~291}{\(m_0\)}{\(m_0E\)}{}
\Mis{f236}{F27-82}{1884a, p.~82}{gewinnnen}{gewinnen}{}
\Mis{f237}{F27-86}{1884a, p.~86}{unabhängige}{verschiedene}{this is the number of all solutions}
\Mis{f238}{F27-86}{1884a, p.~86}{\(A_\alpha\)}{\(A_\lambda\)}{}
\Mis{f239}{F27-87}{1884a, p.~87}{\(\alpha\)}{\(R\)}{the sum runs over all characteristics \(R\)}
\Mis{f240}{F27-91}{1884a, p.~91}{(nothing)}{\(\varphi(u)\)}{the factor \(\varphi(u)\) is missing}
\Mis{f241}{F27-91}{1884a, p.~91}{\(u\)}{\(u_\alpha\)}{}
\Mis{f242}{F27-91}{1884a, p.~91}{\(u\)}{\(u_\alpha\)}{}
\Mis{f243}{F27-92}{1884a, p.~92}{von von}{von}{}
\Mis{f244}{F27-93}{1884a, p.~93}{(nothing)}{\(\sum\)}{the summation sign is missing}
\Mis{f245}{F28-101}{1884b, p.~101}{\(n\)}{\(r\)}{a Göpel group has \(r=2^\varrho\) elements}
\Mis{f246}{F28-101}{1884b, p.~101}{\(n-1\)}{\(r-1\)}{a Göpel group has \(r=2^\varrho\) elements}
\Mis{f247}{F28-109}{1884b, p.~109}{\(\vartheta x_R\)}{\(x_R\vartheta\)}{}
\Mis{f248}{F28-111}{1884b, p.~111}{(nothing)}{\(\sqrt{P_\lambda}\)}{the factor \(\sqrt{P_\lambda}\) is missing, compare \(X_{\alpha\beta}\)}
\Mis{f249}{F28-116}{1884b, p.~116}{\(P\)}{\(\mathrm{P}\)}{the product sign of § 1, formula (10.)}
\Mis{f250}{F28-118}{1884b, p.~118}{\(Z\)}{\(z\)}{the variables are \(z_V\); compare p. 119}
\Mis{f251}{F28-119}{1884b, p.~119}{\(\sqrt{P}\)}{\(\sqrt{P_\varkappa}\)}{}
\Mis{f252}{F29-18}{1884c, p.~18}{\(u\)}{\(u_\varrho\)}{}
\Mis{f253}{F29-20}{1884c, p.~20}{(nothing)}{\()\)}{the closing bracket is missing}
\Mis{f254}{F29-20}{1884c, p.~20}{\(pzz_0\)}{\(pzz^{(0)}\)}{}
\Mis{f255}{F29-23}{1884c, p.~23}{\(R_\lambda\)}{\(R_\beta\)}{the index runs from 1 to \(\sigma\)}
\Mis{f256}{F29-24}{1884c, p.~24}{Colonnen}{Zeilen}{the system has \(\varrho\) rows and \(\sigma\) columns, see p. 23}
\Mis{f257}{F29-30}{1884c, p.~30}{(8.)}{(6.)}{§ 1 ends with (7.); pp. 39, 42, 47 cite (6.)}
\Mis{f258}{F29-32}{1884c, p.~32}{\(a_{\lambda}\)}{\(a_{\lambda\alpha}\)}{}
\Mis{f259}{F29-34}{1884c, p.~34}{\(k\)}{\(l^2\)}{the determinant \(|k_{\alpha\beta}|\) is \(l^2\), by (2.)}
\Mis{f260}{F29-35}{1884c, p.~35}{(2.)}{(2.), § 6}{(2.) of the present § 7 is a different formula}
\Mis{f261}{F29-37}{1884c, p.~37}{\(X'_\beta\)}{\(x'_\beta\)}{}
\Mis{f262}{F29-44}{1884c, p.~44}{\(\alpha,\beta\)}{\(\lambda,\alpha,\beta\)}{the sum also runs over \(\lambda\)}
\Mis{f263}{F29-46}{1884c, p.~46}{\(ru+sv\)}{\(rs+uv\)}{a sum is even if both terms are even or both odd}
\Mis{f264}{F29-48}{1884c, p.~48}{Steffen}{Stephen}{Henry John Stephen Smith}
\Mis{f265}{F30-190}{1884d, p.~190}{\(r_\alpha\)}{\(r'_\alpha\)}{the conditions just stated are those for \(r'_\alpha\)}
\Mis{f266}{F30-192}{1884d, p.~192}{\(\alpha_{\varkappa\alpha}\)}{\(a_{\varkappa\alpha}\)}{}
\Mis{f267}{F30-200}{1884d, p.~200}{(nothing)}{\(]\)}{the closing bracket of \(E[\) is missing}
\Mis{f268}{F30-200}{1884d, p.~200}{(nothing)}{\(]\)}{the closing bracket of \(E[\) is missing}
\Mis{f269}{F30-204}{1884d, p.~204}{\(A'_{+\lambda}\)}{\(A'_{\varrho+\lambda}\)}{}
\Mis{f270}{F30-208}{1884d, p.~208}{Vermehrt}{Vermindert}{by (3.), § 6}
\Mis{f271}{F30-211}{1884d, p.~211}{(nothing)}{\([R, S]\)}{by (13.); needed for (16.)}
\Mis{f272}{F30-216}{1884d, p.~216}{\(\sum\limits_R\)}{\(\sum\limits_M\)}{the sum runs over the \(t\) solutions \(M\)}
\Mis{f273}{F30-217}{1884d, p.~217}{\(h\)}{\(t\)}{by (12.)}
\Mis{f274}{F31-251}{1885, p.~251}{\(A_{2\varrho-1}\)}{\(A_{2\varrho+1}\)}{the system has \(2\varrho+2\) characteristics}
\Mis{f275}{F31-252}{1885, p.~252}{(nothing)}{\(u+\)}{only then the factor \(\vartheta[G](0)(2u)\) arises}
\Mis{f276}{F31-252}{1885, p.~252}{(nothing)}{\(u+\)}{as before}
\Mis{f277}{F31-252}{1885, p.~252}{(nothing)}{\(u+\)}{as before}
\Mis{f278}{F31-252}{1885, p.~252}{(nothing)}{\(u+\)}{as before}
\Mis{f279}{F31-252}{1885, p.~252}{\(BB^{\lambda}\)}{\(BB_{\lambda}\)}{}
\Mis{f280}{F31-259}{1885, p.~259}{\())\)}{\()\)}{the last bracket has no counterpart}
\Mis{f281}{F32-285}{1886, p.~285}{\((x, z, t)M\)}{\(\frac{(x, z, t)M}{\prod(x_{\lambda})}\)}{by the definition of \(M\); so on p. 302}
\Mis{f282}{F32-286}{1886, p.~286}{\(a''u''' - a'''u''\)}{\(a'''u'' - a''u'''\)}{\(X' = u''V'''-u'''V''\) with \(V^{(\nu)} = a^{(\nu)}V\)}
\Mis{f283}{F32-299}{1886, p.~299}{\(u^0\)}{\(u^{(0)}\)}{}
\Mis{f284}{F32-301}{1886, p.~301}{\(x^{(1,2)}\)}{\(x^{1,2}\)}{}
\Mis{f285}{F32-304}{1886, p.~304}{\(q_{\lambda}\)}{\(p'_{\lambda}\)}{from (5.) with \(y=x\)}
\Mis{f286}{F32-306}{1886, p.~306}{\(y^0\)}{\(y^{(0)}\)}{}
\Mis{f287}{F32-308}{1886, p.~308}{\(t_{\alpha\beta}\)}{\(t_{\beta\alpha}\)}{interchanging \(\alpha\) and \(\beta\) changes the sign}
\Mis{f288}{F33-180}{1887a, p.~180}{Hanptelement}{Hauptelement}{}
\Mis{f289}{F34-284}{1887b, p.~284}{\(\frac{h}{g}\)}{\(\frac{s}{g}\)}{by (1.), p. 281}
\Mis{f290}{F34-291}{1887b, p.~291}{\(\mathfrak{H}\)}{\(H\)}{}
\Mis{f291}{F34-295}{1887b, p.~295}{\(h_h\)}{\(h_\lambda\)}{}
\Mis{f292}{F34-296}{1887b, p.~296}{(nothing)}{I.}{cited as Satz I on p. 297}
\Mis{f293}{F35-148}{1888a, p.~148}{\()\)}{\(]\)}{}
\Mis{f294}{F35-153}{1888a, p.~153}{(3.)}{(2.)}{the second relation (2.), with indices 4, 5, 6, 7}
\Mis{f295}{F35-155}{1888a, p.~155}{\(f_{023\lambda}\)}{\(f_{012\lambda}\)}{by (6.)}
\Mis{f296}{F35-158}{1888a, p.~158}{beiden}{vier}{ten bitangents, six of them on the cubic}
\Mis{f297}{F35-159}{1888a, p.~159}{\(f^3\)}{\(f^2\)}{by (10.) § 3; with (1.) this gives (2.)}
\Mis{f298}{F35-165}{1888a, p.~165}{\(a_\beta'\)}{\(a_{\beta'}\)}{}
\Mis{f299}{F35-165}{1888a, p.~165}{\(a_\gamma'\)}{\(a_{\gamma'}\)}{}
\Mis{f300}{F35-166}{1888a, p.~166}{\(f_{\alpha\beta\;\lambda}\)}{\(f_{\alpha\beta\gamma\lambda}\)}{by (12.) with \(z_\alpha = z_\beta = z_\gamma = 0\)}
\Mis{f301}{F35-168}{1888a, p.~168}{vier}{drei}{}
\Mis{f302}{F35-173}{1888a, p.~173}{\(p_\alpha q_\beta\)}{\(q_\alpha p_\beta\)}{}
\Mis{f303}{F35-176}{1888a, p.~176}{\(dx^{(\mu,\nu)}\)}{\(dx^{\mu,\nu}\)}{as in (10.)}
\Mis{f304}{F35-176}{1888a, p.~176}{\(\sum\limits_\mu\)}{\(\sum\limits_{\mu,\nu}\)}{}
\Mis{f305}{F35-177}{1888a, p.~177}{\(dx^{(\mu,\nu)}\)}{\(dx^{\mu,\nu}\)}{as in the formula for \(dF\)}
\Mis{f306}{F35-177}{1888a, p.~177}{\(\sum\limits_\lambda\)}{\(\sum\limits_\nu\)}{as in the next formula}
\Mis{f307}{F35-181}{1888a, p.~181}{(nothing)}{\()\)}{}
\Mis{f747}{F102-68}{1888b, p.~68}{\(\varphi\)}{\(\varphi_0\)}{the factor is the function chosen before, with zeros \(x, x_1, \ldots\)}
\Mis{f308}{F36-40}{1889, p.~40}{\(u_\alpha\)}{\(u_\lambda\)}{as in (2.)}
\Mis{f309}{F36-42}{1889, p.~42}{\(s\)}{\(s_\alpha\)}{}
\Mis{f310}{F36-46}{1889, p.~46}{\(k\)}{\(\varkappa\)}{by (4.) § 2}
\Mis{f311}{F36-48}{1889, p.~48}{\([j, k]\)}{\((j, k)\)}{by (17.), § 1}
\Mis{f312}{F36-62}{1889, p.~62}{\(a\)}{\(\alpha\)}{}
\Mis{f313}{F36-63}{1889, p.~63}{\(\vartheta_{k123\lambda}\)}{\(\vartheta_{k123\lambda}(u)\)}{}
\Mis{f314}{F36-68}{1889, p.~68}{\(\gamma\delta\varepsilon\beta\)}{\(\gamma\delta\varepsilon\alpha\)}{by (16.)}
\Mis{f315}{F36-71}{1889, p.~71}{\(A_{\beta}, A\ , A_{\delta}\)}{\(A_{\beta}, A_{\gamma}, A_{\delta}\)}{}
\Mis{f316}{F36-78}{1889, p.~78}{\(\sigma'_{5\lambda}\)}{\(\sigma'_{5\lambda} = 0\)}{}
\Mis{f317}{F36-80}{1889, p.~80}{\(\sqrt{f_{0} f_{1}}\)}{\(\sqrt{f_{\alpha} f_{\beta}}\)}{by the preceding formulas}
\Mis{f318}{F36-82}{1889, p.~82}{\(\varphi_{24,34}\)}{\(\psi_{24,34}\)}{as in (29.)}
\Mis{f319}{F36-82}{1889, p.~82}{\(f_{3557}^{2}\)}{\(f_{3567}^{2}\)}{}
\Mis{f320}{F36-82}{1889, p.~82}{\(4\varphi'\)}{\(4\)}{by (29.) § 8, and as (30.) requires}
\Mis{f321}{F36-83}{1889, p.~83}{\(k\)}{\(k'\)}{as in the formula that follows}
\Mis{f322}{F36-86}{1889, p.~86}{\(c_{1} c_{2}\)}{\(c_{1}^{2} c_{2}^{2}\)}{by the formula for \(p_{\varkappa\lambda}\)}
\Mis{f323}{F36-90}{1889, p.~90}{\(\sigma_{02\varkappa\lambda}\)}{\(\sigma_{02\varkappa\lambda}(2u)\)}{as in (4.)}
\Mis{f324}{F36-90}{1889, p.~90}{\(\sigma_{03\varkappa\lambda}\)}{\(\sigma_{03\varkappa\lambda}(2u)\)}{as in (4.)}
\Mis{f325}{F36-95}{1889, p.~95}{(nothing)}{\()\)}{}
\Mis{f326}{F36-96}{1889, p.~96}{(nothing)}{\()\)}{}
\Mis{f327}{F36-99}{1889, p.~99}{\(-\varphi(u)\)}{\(\varphi(u)\)}{the sign follows from (8.) and (3.)}
\Mis{f328}{F36-99}{1889, p.~99}{\(\sum\limits_{\lambda} \left( \frac{\vartheta_{\alpha\lambda}(u)}{\vartheta_{\alpha\lambda}(0)} - \frac{\vartheta_{\beta\lambda}(u)}{\vartheta_{\beta\lambda}(0)} \right)^{2}\)}{\(\left( \sum\limits_{\lambda} \left( \frac{\vartheta_{\alpha\lambda}(u)}{\vartheta_{\alpha\lambda}(0)} - \frac{\vartheta_{\beta\lambda}(u)}{\vartheta_{\beta\lambda}(0)} \right) \right)^{2}\)}{by (5.) and the first formula (14.)}
\Mis{f329}{F37-127}{1890, p.~127}{\(s'\eta'\eta_1'\)}{\(s'\xi_1'\eta_1'\)}{}
\Mis{f330}{F37-127}{1890, p.~127}{\(s\eta\eta_1\)}{\(s\xi_1\eta_1\)}{}
\Mis{f331}{F37-128}{1890, p.~128}{\(-B_0\)}{\(-B_0'\)}{by the third and fourth equations (9.)}
\Mis{f332}{F37-129}{1890, p.~129}{\(B+z\)}{\(B'+z\)}{the element in (4.) is \(B'+z\)}
\Mis{f333}{F37-129}{1890, p.~129}{\([B+z]\)}{\([B'+z]\)}{}
\Mis{f334}{F37-130}{1890, p.~130}{\(R(x)\)}{\(R_1(y)\)}{by (7.)}
\Mis{f335}{F37-139}{1890, p.~139}{\(R'(z)\)}{\(R'_2(z)\)}{as on p. 129}
\Mis{f336}{F37-142}{1890, p.~142}{keine}{jede}{the second sentence gives the opposite case}
\Mis{f337}{F37-152}{1890, p.~152}{\(-2t\)}{\(-\frac{1}{2}t\)}{by (10.) § 9}
\Mis{f338}{F37-153}{1890, p.~153}{\(-2\)}{\(+2\)}{by (14.); compare (16.) and (17.)}
\Mis{f339}{F37-160}{1890, p.~160}{\(e\)}{\(e_\alpha\)}{}
\Mis{f340}{F37-161}{1890, p.~161}{§ 7}{§ 9}{\(t=-2q_1q_2q_3\) with \(q_\alpha=\varepsilon_\alpha Z_\alpha\)}
\Mis{f341}{F37-171}{1890, p.~171}{\(-B\)}{\(-2B\)}{by (12.) with \(F = 2XY\)}
\Mis{f342}{F37-178}{1890, p.~178}{\(12pw-4q\)}{\(12pw^2-4qw\)}{by (11.), since \(\varrho(n) = 0\)}
\Mis{f343}{F37-178}{1890, p.~178}{\(Q_\alpha(x) Q_\alpha(y)\)}{\(m_\alpha Q_\alpha(x) Q_\alpha(y)\)}{by (3.), § 10}
\Mis{f344}{F37-187}{1890, p.~187}{\(\frac{-t}{s-x}\)}{\(\frac{t}{s-x}\)}{the sum of the roots of (30.)}
\Mis{f345}{F37-187}{1890, p.~187}{\(-v\)}{\(v\)}{(11.) needs \(y = \varphi(v)\), and here \(y = \varphi(u+w)\)}
\Mis{f748}{F103-323}{1891, p.~323}{uud}{und}{}
\Mis{f749}{F103-323}{1891, p.~323}{\(dr\)}{\(dr_\alpha\)}{the equation holds for \(\alpha = 1, 2, 3\)}
\Mis{f750}{F103-324}{1891, p.~324}{\(\sum\limits_{\beta, \alpha}\)}{\(\sum\limits_{\alpha}\)}{the equation is then differentiated with respect to \(x_\beta\)}
\Mis{f751}{F103-326}{1891, p.~326}{\(e_{\alpha\beta} = 0\) oder 1}{\(e_{\alpha\beta} = 1\) oder 0}{the determinant \(|s_{\alpha\beta}-\lambda e_{\alpha\beta}|\) needs the unit matrix}
\Mis{f752}{F103-328}{1891, p.~328}{\(u_3\)}{\(u_2\)}{the matrix is symmetric}
\Mis{f753}{F103-332}{1891, p.~332}{\(\tau_1\)}{\(r_1\)}{the element is \(r_2 r_1\); put right by hand in the copy that was photographed}
\Mis{f754}{F103-332}{1891, p.~332}{\(\tau_\alpha\)}{\(r_\alpha\)}{the determinant before has \(\sum u_\alpha r_\alpha\)}
\Mis{f755}{F103-334}{1891, p.~334}{\(\tau_2\)}{\(r_2\)}{the matrix has the elements \(r_\alpha r_\beta\)}
\Mis{f756}{F103-334}{1891, p.~334}{\(ST\)}{\(TS\)}{the next page has \(ST + TS\)}
\Mis{f757}{F103-335}{1891, p.~335}{Derminante}{Determinante}{}
\Mis{f758}{F103-337}{1891, p.~337}{\(ds_\alpha^2\)}{\(ds_\alpha^2 = 0\)}{called an equation; it follows from (21)}
\Mis{f346}{F38-15}{1892, p.~15}{\(t\)}{\(\tau\)}{}
\Mis{f347}{F38-18}{1892, p.~18}{\(\Delta\)}{\(\mathsf{\Lambda}\)}{}
\Mis{f348}{F38-29}{1892, p.~29}{\(\mathsf{A}\log(a)\)}{\(\mathsf{A}(\log a)\)}{as in (7.)}
\Mis{f349}{F38-29}{1892, p.~29}{\(K(\varphi A)\)}{\(\varphi K(\varphi A)\)}{as in (6.)}
\Mis{f350}{F38-31}{1892, p.~31}{\(-2K(B)\)}{\(2K(B)\)}{(16.) with \(\alpha = \gamma = 0\), \(\beta = 1\)}
\Mis{f351}{F38-33}{1892, p.~33}{\(\frac{1}{2}\)}{\(-\frac{1}{2}\)}{the direction \(X, Y, Z\) is opposite to the gradient of \(\psi\)}
\Mis{f352}{F38-36}{1892, p.~36}{\(\frac{\partial\varphi}{\partial q}\frac{\partial\psi}{\partial q}\)}{\(\frac{\partial\varphi}{\partial q}\frac{\partial\psi}{\partial p}\)}{}
\Mis{f353}{F39-340}{1893a, p.~340}{\(a'pb''\)}{\(a'pb'\)}{}
\Mis{f354}{F39-341}{1893a, p.~341}{\(=\)}{\(\equiv\)}{}
\Mis{f355}{F39-342}{1893a, p.~342}{Primenzahlen}{Primzahlen}{}
\Mis{f356}{F39-342}{1893a, p.~342}{die die}{die}{}
\Mis{f357}{F39-344}{1893a, p.~344}{\(r\)}{\(r^\gamma\)}{the order of \(\mathfrak{H}_{n+2}\)}
\Mis{f759}{F104-16}{1893c, p.~16}{zurückführen}{zurückzuführen}{}
\Mis{f760}{F104-20}{1893c, p.~20}{Boys-Reymond}{Bois-Reymond}{the name is Paul du Bois-Reymond}
\Mis{f358}{F41-34}{1894a, p.~34}{(nothing)}{\()\)}{}
\Mis{f359}{F41-36}{1894a, p.~36}{\(\alpha_{\varrho\varrho}\)}{\(a_{\varrho\varrho}\)}{}
\Mis{f360}{F41-37}{1894a, p.~37}{\(r\)}{\(\varrho\)}{\(r\) and \(\varrho\) are interchanged in the print}
\Mis{f361}{F41-37}{1894a, p.~37}{\(\varrho\)}{\(r\)}{\(r\) and \(\varrho\) are interchanged in the print}
\Mis{f362}{F41-38}{1894a, p.~38}{\(A_{2\varrho-2}\)}{\(A_{2\varrho+2}\)}{}
\Mis{f363}{F41-41}{1894a, p.~41}{\(r\)}{\(s\)}{as in the determinant that follows}
\Mis{f364}{F41-43}{1894a, p.~43}{Graden}{Grades}{}
\Mis{f365}{F41-44}{1894a, p.~44}{vor}{von}{}
\Mis{f366}{F42-242}{1894b, p.~242}{Philophical}{Philosophical}{}
\Mis{f367}{F42-244}{1894b, p.~244}{\(\psi\)}{\(\chi\)}{by (7.), since \(\psi\) vanishes}
\Mis{f368}{F42-244}{1894b, p.~244}{\(+\)}{\(\pm\)}{}
\Mis{f369}{F42-250}{1894b, p.~250}{\(A_\varrho\)}{\(A_r\)}{\(A_\varrho\) may vanish; \(A_r \neq 0\) is assumed in § 3}
\Mis{f370}{F42-253}{1894b, p.~253}{\((\varrho+2)\)}{\((\varrho+1)\)}{the rows are \(1, \ldots \varrho-1\) and two more}
\Mis{f371}{F42-254}{1894b, p.~254}{\(\varrho-2\)}{\(\varrho+2\)}{}
\Mis{f372}{F42-255}{1894b, p.~255}{\(B_{0,\sigma-1}\)}{\(B_{0,\sigma-2}\)}{as in (1.), § 7}
\Mis{f373}{F42-256}{1894b, p.~256}{\(A_{\varrho+3}\)}{\(A_{\varrho+4}\)}{}
\Mis{f374}{F43-409}{1894c, p.~409}{\(\xi^{(\varrho)}\)}{\(\zeta^{(\varrho)}\)}{by (6.)}
\Mis{f375}{F43-412}{1894c, p.~412}{7}{8}{}
\Mis{f376}{F43-412}{1894c, p.~412}{7}{8}{}
\Mis{f377}{F43-413}{1894c, p.~413}{\(n-1\)}{\(n\)}{for \(r=n\) the term with \(\lambda=n\) belongs to the sum}
\Mis{f378}{F43-413}{1894c, p.~413}{7}{8}{formula (17.)}
\Mis{f379}{F43-416}{1894c, p.~416}{\(\ldots C_0x^\sigma\)}{\(\ldots + C_0x^\sigma\)}{}
\Mis{f380}{F43-416}{1894c, p.~416}{7}{8}{}
\Mis{f381}{F43-417}{1894c, p.~417}{7}{8}{}
\Mis{f382}{F43-417}{1894c, p.~417}{7}{8}{}
\Mis{f383}{F43-417}{1894c, p.~417}{\(A_{\mu,\lambda}\)}{\(Q_{\mu,\lambda}\)}{by (8*.), multiplied by \(F_{\mu-1}\)}
\Mis{f384}{F43-419}{1894c, p.~419}{\(a_{2r-2}\)}{\(a_{2r-1}\)}{by (6.) § 9 and (7.)}
\Mis{f385}{F43-420}{1894c, p.~420}{urspüngliche}{ursprüngliche}{}
\Mis{f386}{F43-421}{1894c, p.~421}{\(G_1=a_0\)}{\(G_1=a_0^2\)}{by (12.) and (13.)}
\Mis{f387}{F43-424}{1894c, p.~424}{11.}{10.}{formula (11.) is the generalization that follows}
\Mis{f388}{F43-426}{1894c, p.~426}{7}{8}{}
\Mis{f389}{F43-428}{1894c, p.~428}{\(A_{\varrho,\varrho+\sigma}\)}{\(A_{\varrho,\varrho+\sigma}^{\sigma-1}\)}{by (9.) with \(\lambda=\sigma-1\); needed for (10.)}
\Mis{f390}{F43-430}{1894c, p.~430}{\(+ A_\mu^2 F_{\lambda-1} F_\lambda\)}{\(+ A_\mu^2 F_{\lambda-1} F_\lambda = 0\)}{as in (17.), § 10}
\Mis{f391}{F43-430}{1894c, p.~430}{\(F_\varkappa\)}{\(F_\lambda\)}{by (24.)}
\Mis{f392}{F45-165}{1895a, p.~165}{\(\cdots H_n\)}{\(\cdots + H_n\)}{}
\Mis{f393}{F45-167}{1895a, p.~167}{Elemente}{Elementen}{}
\Mis{f394}{F45-168}{1895a, p.~168}{\(n\)}{\(h\)}{\(\mathfrak{H}\) has \(h=gn\) elements}
\Mis{f395}{F45-169}{1895a, p.~169}{\(\mathfrak{B}\)}{\(B\)}{}
\Mis{f396}{F45-173}{1895a, p.~173}{\(\mathfrak{H}\)}{\(\mathfrak{A}\)}{the classes are those of \(\mathfrak{A}\), of order \(p^\alpha\)}
\Mis{f397}{F45-175}{1895a, p.~175}{\(\mathfrak{D}_\mu\)}{\(\mathfrak{D}_1\)}{}
\Mis{f398}{F45-175}{1895a, p.~175}{st}{ist}{}
\Mis{f399}{F45-175}{1895a, p.~175}{carre}{carré}{}
\Mis{f400}{F45-175}{1895a, p.~175}{VI.}{VII.}{}
\Mis{f401}{F45-176}{1895a, p.~176}{durch welche}{die durch}{\(\mathfrak{B}\) is contained in \(\mathfrak{A}\)}
\Mis{f402}{F45-179}{1895a, p.~179}{\(\mathfrak{H}\)}{\(\mathfrak{A}\)}{\(\mathfrak{A}\) consists of several of the complexes}
\Mis{f403}{F45-180}{1895a, p.~180}{\(\mathfrak{H}\)}{\(\mathfrak{h}\)}{}
\Mis{f404}{F45-182}{1895a, p.~182}{\(H_\alpha^{-1}\mathfrak{G}H\)}{\(H_\alpha^{-1}\mathfrak{G}H_\alpha\)}{}
\Mis{f405}{F45-183}{1895a, p.~183}{Permutation}{Permutationen}{}
\Mis{f406}{F45-191}{1895a, p.~191}{(nothing)}{invariante}{as in the sentence before and in the proof of Theorem IV}
\Mis{f407}{F45-193}{1895a, p.~193}{\(\mathfrak{H}\)}{\(\mathfrak{S}\)}{\(\mathfrak{H}\) contains all elements whose order divides \(p^\alpha q\)}
\Mis{f408}{F46-982}{1895b, p.~982}{\(\mathfrak{P}\)}{\(P\)}{}
\Mis{f409}{F46-983}{1895b, p.~983}{\(G\)}{\(\mathfrak{G}\)}{}
\Mis{f410}{F46-984}{1895b, p.~984}{\(h\)}{\(\mathfrak{H}\)}{\(h\) is the order of the group \(\mathfrak{H}\)}
\Mis{f411}{F46-985}{1895b, p.~985}{Potenz}{Potenz von}{}
\Mis{f412}{F46-986}{1895b, p.~986}{vor}{von}{}
\Mis{f413}{F46-992}{1895b, p.~992}{von \(\mathfrak{P}'(\mathfrak{Q}')\)}{\(\mathfrak{P}'(\mathfrak{Q}')\)}{}
\Mis{f414}{F47-1029}{1895c, p.~1029}{\(\mathfrak{P}_1\)}{\(\mathfrak{P}'\)}{\(\mathfrak{P}'_1, \mathfrak{P}'_2, \cdots\) are subgroups of \(\mathfrak{P}'\)}
\Mis{f415}{F47-1029}{1895c, p.~1029}{\(\mathfrak{P}_1\)}{\(\mathfrak{P}'\)}{}
\Mis{f416}{F47-1042}{1895c, p.~1042}{Dyk}{Dyck}{}
\Mis{f417}{F47-1044}{1895c, p.~1044}{S.}{§}{the theorem is in § 2 of the paper of 1895}
\Mis{f418}{F48-8}{1896a, p.~8}{dieser}{diesem}{the word refers to “Paare”}
\Mis{f419}{F48-10}{1896a, p.~10}{bezeiche}{bezeichne}{}
\Mis{f420}{F48-11}{1896a, p.~11}{unendlichen}{endlichen}{Friedrich Schur's paper, Math. Ann. 38 (1891), 263--286}
\Mis{f421}{F48-14}{1896a, p.~14}{\(u_3 A_3,\)}{\(u_3 A_3 +\)}{}
\Mis{f422}{F49-607}{1896b, p.~607}{\(\psi\)}{\(\varphi\)}{\(\varphi\) and \(\psi\) are interchanged: a power of \(\psi\) is to be divisible by \(\varphi\)}
\Mis{f423}{F49-607}{1896b, p.~607}{\(\varphi\)}{\(\psi\)}{\(\varphi\) and \(\psi\) are interchanged: a power of \(\psi\) is to be divisible by \(\varphi\)}
\Mis{f424}{F50-691}{1896c, p.~691}{\(\bar{\varphi}\)}{\(\varphi\)}{the function \(\varphi(x)\) of the paragraph; no bar is defined}
\Mis{f425}{F91-988}{1896d, p.~988}{Gruppe}{Classe}{}
\Mis{f426}{F91-988}{1896d, p.~988}{bebestimmtes}{bestimmtes}{}
\Mis{f427}{F91-1002}{1896d, p.~1002}{\(\varkappa\)}{\(\alpha\)}{the inner sum is over the classes, as in (15.)}
\Mis{f428}{F91-1003}{1896d, p.~1003}{\(r^h(\varepsilon) - r^{h-1}(x)\)}{\(r^k(\varepsilon) - r^{k-1}(x)\)}{the product has \(k\) factors}
\Mis{f429}{F91-1003}{1896d, p.~1003}{\(r^{h(h-1)}\)}{\(r^{h(k-1)}\)}{the product has \(k\) factors}
\Mis{f430}{F91-1008}{1896d, p.~1008}{(5)}{(4.)}{(4.) is the sum over one class, p. 999}
\Mis{f431}{F91-1010}{1896d, p.~1010}{(nothing)}{\(=\)}{}
\Mis{f432}{F91-1017}{1896d, p.~1017}{\(\eta\)}{\(\eta_0\)}{\(\eta_0\) as defined in (6.)}
\Mis{f433}{F91-1017}{1896d, p.~1017}{\(\eta\)}{\(\eta_0\)}{\(\eta_0\) as defined in (6.)}
\Mis{f434}{F91-1019}{1896d, p.~1019}{§ 9}{§ 10}{the formula for \(\eta_\alpha\) on p. 1017}
\Mis{f435}{F91-1020}{1896d, p.~1020}{4)}{2)}{the second equation is 2) with all characters equal to \(\chi_\beta\)}
\Mis{f436}{F92-1352}{1896e, p.~1352}{\((\vartheta A)^e\)}{\(\vartheta(A)^e\)}{as in § 12, (11.)}
\Mis{f437}{F92-1360}{1896e, p.~1360}{\(k\)}{\(h\)}{there are \(h\) variables \(x_R\)}
\Mis{f438}{F92-1360}{1896e, p.~1360}{\(w\)}{\(w\varepsilon\)}{as in (3.)}
\Mis{f439}{F92-1362}{1896e, p.~1362}{\(x_E^{h-1}\)}{\(u^{h-1}\)}{the coefficient \(hx_E\) just found is that of \(u^{h-1}\)}
\Mis{f440}{F92-1365}{1896e, p.~1365}{\(\chi_\gamma\)}{\(x_\gamma\)}{as in the next formula}
\Mis{f441}{F92-1369}{1896e, p.~1369}{noch}{nach}{}
\Mis{f442}{F92-1370}{1896e, p.~1370}{\(\big((-\chi(L \cdots N)\big)\)}{\(\big(-\chi(L \cdots N)\big)\)}{one bracket too many}
\Mis{f443}{F92-1373}{1896e, p.~1373}{\(\chi'\)}{\(\chi^{(\varkappa)\prime}\)}{the sum runs over the \(k\) characters}
\Mis{f444}{F92-1373}{1896e, p.~1373}{\((y)\)}{\((\bar{y})\)}{\((\bar{y}) = (y_{Q^{-1}P})\), as in (3.)}
\Mis{f445}{F92-1373}{1896e, p.~1373}{\((y)\)}{\((\bar{y})\)}{\((\bar{y}) = (y_{Q^{-1}P})\), as in (3.)}
\Mis{f446}{F92-1378}{1896e, p.~1378}{\(b_{\alpha\beta}\)}{\((b_{\alpha\beta})\)}{}
\Mis{f447}{F92-1378}{1896e, p.~1378}{\(r\)}{\(g\)}{coefficient of \(u^{h-g}\)}
\Mis{f448}{F92-1378}{1896e, p.~1378}{\(\varepsilon\)}{\(\xi\)}{by (9.)}
\Mis{f449}{F92-1378}{1896e, p.~1378}{\(r\)}{\(g\)}{}
\Mis{f450}{F92-1379}{1896e, p.~1379}{\(\lambda\)}{\(R\)}{}
\Mis{f451}{F92-1380}{1896e, p.~1380}{\(+\)}{\(-\)}{for \(m=2\) the factor is \(x_E^2-x_A^2\); agrees with (11.)}
\Mis{f452}{F92-1381}{1896e, p.~1381}{\(G\)}{\(\mathfrak{G}\)}{\(G\) is an element of the group \(\mathfrak{G}\)}
\Mis{f761}{F105-22}{1896f, p.~22}{\(\alpha =\)}{\(\alpha = 1\).}{the end of the line is empty; it follows from \(-2\alpha = -\alpha - 1\)}
\Mis{f453}{F93-999}{1897, p.~999}{\(x_R\)}{\(x_{R^{-1}}\)}{otherwise \(z_R\) does not come out as stated}
\Mis{f454}{F93-1000}{1897, p.~1000}{\(\varphi\)}{\(\chi\)}{}
\Mis{f455}{F93-1003}{1897, p.~1003}{\(Q\)}{\(P\)}{\(Q\) is the summation letter on the left; by (2.)}
\Mis{f456}{F93-1003}{1897, p.~1003}{\(Q\)}{\(P\)}{\(Q\) is the summation letter; by (2.)}
\Mis{f457}{F93-1003}{1897, p.~1003}{\(Q\)}{\(P\)}{\(Q\) is the summation letter; by (2.)}
\Mis{f458}{F93-1003}{1897, p.~1003}{\(\frac{h}{f}\)}{\(\frac{f}{h}\)}{otherwise \(\Phi(c)\) is not 1}
\Mis{f459}{F93-1005}{1897, p.~1005}{\(XZ\)}{\(XY\)}{}
\Mis{f460}{F93-1006}{1897, p.~1006}{\(u_{f+f'} v_{f+f'}\)}{\(u'_{f+f'} v'_{f+f'}\)}{}
\Mis{f461}{F93-1006}{1897, p.~1006}{\(x\)}{\(k\)}{\(\varrho\) and \(\varrho'\) are roots for the constants \(k_R\)}
\Mis{f462}{F93-1010}{1897, p.~1010}{\(h_\gamma\)}{\(f\)}{by (4.); agrees with (6.)}
\Mis{f463}{F93-1010}{1897, p.~1010}{\(e_0\)}{\(e_E\)}{by (4.) and (7.); \(e_0=f e_E\)}
\Mis{f464}{F94-504}{1898, p.~504}{(2.)}{(9.)}{(9.) gives the sums over \(\varrho\) and \(\sigma\)}
\Mis{f465}{F94-509}{1898, p.~509}{\(\Phi_\lambda^{f_{\lambda'}}\)}{\(\Phi_{\lambda'}^{f_{\lambda'}}\)}{}
\Mis{f466}{F94-513}{1898, p.~513}{\(\mathfrak{Q}\mathfrak{G}\)}{\(Q\mathfrak{G}\)}{an element, as on p. 514}
\Mis{f467}{F94-513}{1898, p.~513}{\(\mathfrak{Q}\mathfrak{G}\)}{\(Q\mathfrak{G}\)}{an element, as on p. 514}
\Mis{f468}{F94-515}{1898, p.~515}{des Grades}{der Ordnung}{}
\Mis{f469}{F95-332}{1899a, p.~332}{\(f'_\varkappa\)}{\(f_{\varkappa'}\)}{the degree of the inverse character}
\Mis{f470}{F95-334}{1899a, p.~334}{\(^{f_{\varkappa\lambda\mu'}}\)}{\(^{f_{\varkappa\lambda\mu'}} = 0\)}{an equation, as in the parallel statement on p. 335}
\Mis{f471}{F95-336}{1899a, p.~336}{des Grades}{der Ordnung}{}
\Mis{f472}{F96-485}{1899b, p.~485}{\(\cdots c_{g_1, g_1}\)}{\(\cdots = c_{g_1, g_1}\)}{}
\Mis{f473}{F96-487}{1899b, p.~487}{\(\Phi'(\varepsilon + \frac{f'}{h}\,\psi')\)}{\(\Phi'(\varepsilon + u\,\frac{f'}{h}\,\psi')\)}{by (2.)}
\Mis{f474}{F96-488}{1899b, p.~488}{\(X\)}{\(LXM\)}{the matrix whose elements have just been computed}
\Mis{f475}{F96-492}{1899b, p.~492}{\(P^{-1}BT\)}{\(P^{-1}BP\)}{}
\Mis{f476}{F96-493}{1899b, p.~493}{\(\varrho(e_{\alpha h} - k_{\alpha h})\)}{\((\varrho e_{\alpha h} - k_{\alpha h})\)}{}
\Mis{f477}{F96-497}{1899b, p.~497}{\(\frac{h}{f'}\)}{\(\frac{f'}{h}\)}{as in the definition of \(C\) on p. 496}
\Mis{f478}{F96-497}{1899b, p.~497}{\(AC = 0\)}{\(AC = A\)}{\(AD = (AC)D = A(CD) = 0\)}
\Mis{f479}{F96-498}{1899b, p.~498}{Unterdeterminanten}{Hauptunterdeterminanten}{coefficient of \(u^f\) in (1.)}
\Mis{f480}{F97-519}{1900, p.~519}{\(r\)}{\(n\)}{the numbers are \(\varkappa_1, \cdots \varkappa_n\)}
\Mis{f481}{F97-520}{1900, p.~520}{posisitive}{positive}{}
\Mis{f482}{F97-520}{1900, p.~520}{\((x_1^2 + \cdots + x_m^2)^\alpha\)}{\((x_1^2 + \cdots + x_m^2)^\beta\)}{as in the line before}
\Mis{f483}{F97-524}{1900, p.~524}{\(a_r! \cdots b_1!\)}{\(a_r!\, b_1!\)}{as in the first formula (9.)}
\Mis{f484}{F97-525}{1900, p.~525}{\(m - 1 - a_2, m - 1 - a_r\)}{\(m - 1 - a_2, \cdots m - 1 - a_r\)}{}
\Mis{f485}{F97-526}{1900, p.~526}{(nothing)}{\(-\)}{for \(n=1\) the left side is \(\frac{1}{u-x_1}-\frac{1}{u}\)}
\Mis{f486}{F97-526}{1900, p.~526}{Coefficient}{Coefficient von}{}
\Mis{f487}{F97-528}{1900, p.~528}{(nothing)}{\(\cdots\)}{the factors with the third and higher powers follow}
\Mis{f488}{F97-530}{1900, p.~530}{\(x_1^{c_s} \cdots + x_n^{c_s}\)}{\(x_1^{c_s} + \cdots + x_n^{c_s}\)}{as in (3.)}
\Mis{f489}{F97-531}{1900, p.~531}{\(a_1 + a_2 + \cdots a_s\)}{\(a_1 + a_2 + \cdots + a_s\)}{as in (9.)}
\Mis{f490}{F97-532}{1900, p.~532}{noch}{nach}{}
\Mis{f491}{F98-303}{1901a, p.~303}{\(\mathrm{P}_h\)}{\(P_h\)}{upright type for italic}
\Mis{f492}{F98-311}{1901a, p.~311}{\(A_2 B_1\)}{\(B_1 B_2\)}{\(A_2 B_1 = B_1 A_2\) already stands before it}
\Mis{f493}{F98-312}{1901a, p.~312}{\(\varphi_2 \psi_2\)}{\(\psi_1 \psi_2\)}{}
\Mis{f494}{F98-314}{1901a, p.~314}{\(2\varphi(Q)\)}{\(2\psi(Q)\)}{}
\Mis{f495}{F51-854}{1901b, p.~854}{\(\mathfrak{G}\)}{\(\mathfrak{F}\)}{\(\psi_A\) is defined on \(\mathfrak{F}\) only}
\Mis{f496}{F51-855}{1901b, p.~855}{\(\mathfrak{G}\)}{\(g\)}{}
\Mis{f497}{F52-1221}{1901c, p.~1221}{\(\mathfrak{P}'\)}{\(\mathfrak{Q}\)}{\(\mathfrak{Q}\) consists of the elements permutable with \(\mathfrak{P}\)}
\Mis{f498}{F52-1222}{1901c, p.~1222}{\(\mathfrak{P}'\)}{\(\mathfrak{Q}\)}{as on p. 1221}
\Mis{f499}{F52-1222}{1901c, p.~1222}{\(\mathfrak{R}\)}{\(R\)}{all elements of \(\mathfrak{R}'\) are permutable with \(\mathfrak{R}\)}
\Mis{f500}{F52-1227}{1901c, p.~1227}{\(\mathfrak{G}\)}{\(\mathfrak{N}\)}{}
\Mis{f501}{F52-1228}{1901c, p.~1228}{\(g s_\varkappa\)}{\(gn\)}{the sum over \(\mathfrak{N}\) equals \(h = gn\), as \(\chi^{(\lambda)}\) vanishes outside \(\mathfrak{N}\)}
\Mis{f502}{F52-1229}{1901c, p.~1229}{\(\alpha\)}{\(a\)}{}
\Mis{f503}{F52-1229}{1901c, p.~1229}{\(n\)}{\(g\)}{\(p^\lambda\) is the highest power of \(p\) dividing \(g\)}
\Mis{f504}{F52-1229}{1901c, p.~1229}{\(n\)}{\(g\)}{\(n\) is divisible by \(a\), but \(a^{\alpha'}-1\) is not}
\Mis{f505}{F52-1230}{1901c, p.~1230}{\(n\)}{\(g\)}{as on p. 1229}
\Mis{f506}{F53-1326}{1901d, p.~1326}{\(\mathfrak{B}\)}{\(\mathfrak{B}'\)}{\(\mathfrak{A}\) is transformed with the elements of \(\mathfrak{B}'\)}
\Mis{f507}{F54-353}{1902a, p.~353}{23}{33}{Burnside, \emph{On some properties of groups of odd order}}
\Mis{f508}{F54-354}{1902a, p.~354}{Unterguppe}{Untergruppe}{}
\Mis{f509}{F54-356}{1902a, p.~356}{\(1-\varrho\)}{\(1+\varrho\)}{by the congruence before it, with \(\sigma = \varrho-1\)}
\Mis{f510}{F54-360}{1902a, p.~360}{\((1, 4, 2)\)}{\((-1, -2, -4)\)}{from the given Q and R, multiplied as on p. 359}
\Mis{f511}{F54-361}{1902a, p.~361}{\(R\)}{\(S\)}{the cycle of order 3 belongs to \(S = RP\)}
\Mis{f512}{F54-366}{1902a, p.~366}{\(\varkappa\)}{\(n\)}{by (4.), § 1}
\Mis{f513}{F54-367}{1902a, p.~367}{\(t\)}{\(s\)}{see p. 366: \(R\) commutes with the powers of \(T = Q^s\)}
\Mis{f514}{F55-455}{1902b, p.~455}{\(\mathfrak{G}\)}{\(\mathfrak{H}\)}{\(\mathfrak{G}\) has order \(g\); compare the application on p. 456}
\Mis{f515}{F55-456}{1902b, p.~456}{\(g\)}{\(n\)}{there are \(n\) conjugate groups of order \(g\)}
\Mis{f516}{F55-459}{1902b, p.~459}{II}{VI}{the preceding theorem is V; Theorem II is on p. 455}
\Mis{f762}{F106-189}{1902c, p.~189}{algebraische}{algebraischen}{}
\Mis{f763}{F106-192}{1902c, p.~192}{aber möglich}{aber nur möglich}{the next sentence needs a necessary condition}
\Mis{f764}{F106-195}{1902c, p.~195}{Gruppe}{Gruppen}{}
\Mis{f765}{F106-195}{1902c, p.~195}{theibar}{theilbar}{}
\Mis{f766}{F106-196}{1902c, p.~196}{Gruppe}{Gruppen}{}
\Mis{f767}{F106-196}{1902c, p.~196}{\(\mathfrak{B}'\) und \(\mathfrak{D}\)}{\(\mathfrak{B}\) und \(\mathfrak{D}'\)}{the prime stands at the wrong letter}
\Mis{f768}{F106-196}{1902c, p.~196}{\(\mathfrak{B}'\mathfrak{D} = \mathfrak{D}\mathfrak{B}'\)}{\(\mathfrak{B}\mathfrak{D}' = \mathfrak{D}'\mathfrak{B}\)}{the prime stands at the wrong letter}
\Mis{f769}{F106-196}{1902c, p.~196}{\(\mathfrak{D}\) und \(\mathfrak{B}'\)}{\(\mathfrak{D}'\) und \(\mathfrak{B}\)}{the prime stands at the wrong letter}
\Mis{f770}{F106-197}{1902c, p.~197}{Gruppen}{Gruppe}{}
\Mis{f771}{F106-197}{1902c, p.~197}{\(\mathfrak{D}\)}{\(\mathfrak{D}'\)}{\(\mathfrak{T}\) was chosen as a common divisor of \(\mathfrak{D}'\) and \(\mathfrak{D}'_1\)}
\Mis{f772}{F106-197}{1902c, p.~197}{Ordnnng}{Ordnung}{}
\Mis{f773}{F106-198}{1902c, p.~198}{\(\mathfrak{T}\)}{\(\mathfrak{G}\)}{\(\mathfrak{G}\) has the order \(p^\varrho q^\sigma\) (p. 197)}
\Mis{f774}{F106-198}{1902c, p.~198}{vertauchbar}{vertauschbar}{}
\Mis{f775}{F106-198}{1902c, p.~198}{\(\mathfrak{G}\)}{\(\mathfrak{H}\)}{the theorem is about \(\mathfrak{H}\)}
\Mis{f776}{F106-198}{1902c, p.~198}{\(\mathfrak{G}\)}{\(\mathfrak{H}\)}{the theorem is about \(\mathfrak{H}\)}
\Mis{f517}{F56-331}{1903a, p.~331}{einen}{eine}{}
\Mis{f518}{F56-335}{1903a, p.~335}{\(x\)}{\(z\)}{by (1.), where \(z\) is the trace of \(AXB\)}
\Mis{f519}{F56-338}{1903a, p.~338}{\(\cdots\)}{\(\cdots +\)}{}
\Mis{f520}{F56-338}{1903a, p.~338}{\(gb_P\)}{\(ga_P\)}{the unit of \(\mathfrak{G}\) is \(a_P\); \(b_R\) belongs to \(\mathfrak{H}\)}
\Mis{f521}{F56-339}{1903a, p.~339}{\(\sum\limits_{P,S}\)}{\(\sum\limits_{P,R}\)}{}
\Mis{f522}{F56-339}{1903a, p.~339}{\(\cdots\)}{\(< \cdots\)}{}
\Mis{f523}{F56-341}{1903a, p.~341}{\(\cdots\)}{\(\cdots +\)}{}
\Mis{f524}{F56-341}{1903a, p.~341}{\(\quad\)}{\(\cdots\)}{}
\Mis{f525}{F56-341}{1903a, p.~341}{von}{vor}{the leading terms are compared}
\Mis{f526}{F56-342}{1903a, p.~342}{\(\varrho\)}{\(\alpha_\varrho\)}{by (1.), \(\beta_\sigma \geq \varrho\) means \(\sigma \leq \alpha_\varrho\)}
\Mis{f527}{F56-350}{1903a, p.~350}{10}{11}{the proof stands in § 11}
\Mis{f528}{F56-354}{1903a, p.~354}{7}{9}{the rule for \(\zeta(RQ)\) is (1.), § 9}
\Mis{f529}{F56-354}{1903a, p.~354}{7}{9}{the sum of \(\chi(P)\) is (11.), § 9}
\Mis{f530}{F56-358}{1903a, p.~358}{\(\varkappa_\mu\)}{\(\varkappa_{\mu-1}\)}{as in the numerator}
\Mis{f531}{F56-358}{1903a, p.~358}{\(\sum\binom{\alpha}{3}+\sum\binom{\beta}{3}\)}{\(2\sum\binom{\alpha}{3}+2\sum\binom{\beta}{3}\)}{as the second line of (11.) shows; for example \(n=3\), \(\alpha_1=3\)}
\Mis{f532}{F56-358}{1903a, p.~358}{\(\sum\binom{\alpha}{4}-\sum\binom{\beta}{4}\)}{\(6\sum\binom{\alpha}{4}-6\sum\binom{\beta}{4}\)}{by (14.); for example \(n=4\), \(\alpha_1=4\)}
\Mis{f533}{F57-401}{1903b, p.~401}{\(2k\)}{\(2h\)}{\(R\) runs through the \(h\) elements of \(\mathfrak{H}\)}
\Mis{f534}{F57-406}{1903b, p.~406}{\((rE-A)\)}{\(|rE-A|\)}{the determinant, as in the rest of the sentence}
\Mis{f535}{F57-408}{1903b, p.~408}{\(\sum\limits_{l}\)}{\(| \sum\limits_{l}\)}{the opening bar of the determinant is missing}
\Mis{f536}{F99-517}{1903c, p.~517}{\((txyz)\)}{\(\chi(txyz)\)}{}
\Mis{f537}{F99-518}{1903c, p.~518}{ihrer}{seiner}{the prime factors of the product are meant}
\Mis{f538}{F99-523}{1903c, p.~523}{\(n\)}{\(m\)}{one equation for each of the \(m\) cosets}
\Mis{f539}{F99-525}{1903c, p.~525}{\(r\)}{\(n\)}{as the end of the sentence shows}
\Mis{f540}{F99-529}{1903c, p.~529}{\(r_{\varkappa}\)}{\(r_{\varkappa} r_{\lambda}\)}{the product (2.) has \(r_{\varkappa}r_{\lambda}\) factors}
\Mis{f541}{F99-529}{1903c, p.~529}{\(r_{\lambda}\)}{\(r_{\varkappa} r_{\lambda}\)}{the product (2.) has \(r_{\varkappa}r_{\lambda}\) factors}
\Mis{f542}{F99-530}{1903c, p.~530}{\(r\)}{\(n\)}{the determinant has degree \(n\) in \(u\)}
\Mis{f543}{F99-531}{1903c, p.~531}{\(r\)}{\(x\)}{by (7.)}
\Mis{f544}{F99-534}{1903c, p.~534}{12}{11}{Theorem II (p. 528) follows Theorem I of § 11}
\Mis{f545}{F99-537}{1903c, p.~537}{\(v\)}{\(u\)}{the coefficient of \(u^{m-1}\) is taken}
\Mis{f546}{F100-635}{1903d, p.~635}{\(\varepsilon\)}{\((\varepsilon)\)}{}
\Mis{f547}{F100-636}{1903d, p.~636}{\((\varepsilon)\)}{\((\bar{\varepsilon})\)}{the group of order \(n-1\) is meant; \((\varepsilon)\) comes later}
\Mis{f548}{F100-641}{1903d, p.~641}{\(z\)}{\(z_0\)}{}
\Mis{f549}{F100-641}{1903d, p.~641}{\(z\)}{\(z_0\)}{\(z-z_0e\) is nilpotent}
\Mis{f550}{F100-642}{1903d, p.~642}{\((z)\)}{\(((z))\)}{as in (11*.) and (12*.)}
\Mis{f551}{F100-645}{1903d, p.~645}{\(r+r\)}{\(r+1\)}{the types combine the indices \(1, r+1, r+r'+1, \cdots\)}
\Mis{f552}{F59-564}{1904, p.~564}{\(b_1 \cdots + b_r\)}{\(b_1 + \cdots + b_r\)}{}
\Mis{f553}{F59-565}{1904, p.~565}{hinzugefügt}{hinzufügt}{}
\Mis{f554}{F59-566}{1904, p.~566}{7}{9}{(11.) is the inversion of (9.); (7.) is the condition on the indices}
\Mis{f555}{F59-567}{1904, p.~567}{Dimensionen}{Dimension}{}
\Mis{f556}{F60-175}{1905, p.~175}{\(\alpha = 1, 2, \ldots n;\ \beta = 1, 2, 3, \ldots\)}{\(\alpha = 1, 2, 3, \ldots;\ \beta = 1, 2, \ldots n\)}{in (1.) the first index numbers the functions, the second the variables}
\Mis{f557}{F60-176}{1905, p.~176}{\(\alpha = 1, 2, \ldots n;\ \beta = 1, 2, 3, \ldots\)}{\(\alpha = 1, 2, 3, \ldots;\ \beta = 1, 2, \ldots n\)}{in (6.) the first index numbers the solutions, the second the variables}
\Mis{f558}{F60-176}{1905, p.~176}{\(\alpha = 1, 2, \ldots n;\ \beta = 1, 2, \ldots r\)}{\(\alpha = 1, 2, \ldots r;\ \beta = 1, 2, \ldots n\)}{R has r rows and n columns (p. 177)}
\Mis{f559}{F60-176}{1905, p.~176}{\(\alpha = 1, 2, \ldots n;\ \beta = 1, 2, \ldots s\)}{\(\alpha = 1, 2, \ldots s;\ \beta = 1, 2, \ldots n\)}{S has s rows and n columns (p. 177)}
\Mis{f560}{F60-178}{1905, p.~178}{11.}{3.}{the solutions extended by zeros satisfy (3.), as with (13.)}
\Mis{f561}{F61-192}{1906a, p.~192}{\(-A_0\)}{\(A_0\)}{by \(JR = R_0J\); so also in the matrix that follows}
\Mis{f562}{F61-195}{1906a, p.~195}{Charaker}{Charakter}{}
\Mis{f563}{F61-195}{1906a, p.~195}{zweitten}{zweiten}{}
\Mis{f564}{F61-199}{1906a, p.~199}{quadratrisch}{quadratisch}{}
\Mis{f565}{F61-201}{1906a, p.~201}{imaginär}{imaginäre}{}
\Mis{f566}{F61-204}{1906a, p.~204}{\(X_{rt}\)}{\(X_{rs}\)}{\(X_1\) has the degree \(n = r+s\)}
\Mis{f567}{F61-204}{1906a, p.~204}{\(X_{st}\)}{\(X_{ss}\)}{\(X_1\) has the degree \(n = r+s\)}
\Mis{f568}{F61-204}{1906a, p.~204}{\(X'_{sr}\)}{\(X'_{tr}\)}{\(X'_1\) has the degree \(n' = r+t\)}
\Mis{f569}{F61-204}{1906a, p.~204}{\(X'_{st}\)}{\(X'_{tt}\)}{\(X'_1\) has the degree \(n' = r+t\)}
\Mis{f570}{F62-209}{1906b, p.~209}{reduzibel}{irreduzibel}{reducible are the systems for which such an equivalent system exists}
\Mis{f571}{F62-211}{1906b, p.~211}{\(K_\varrho\)}{\(K_\sigma\)}{the sum is over \(\sigma\); compare (4.)}
\Mis{f572}{F62-212}{1906b, p.~212}{\(K'_{\varrho\sigma}\)}{\(K'_\varrho\)}{}
\Mis{f573}{F62-212}{1906b, p.~212}{\(R\)}{\(\mathfrak{R}\)}{}
\Mis{f574}{F62-212}{1906b, p.~212}{Dann}{Denn}{}
\Mis{f575}{F63-658}{1906c, p.~658}{\(r\)}{\(n\)}{the sum (2.) runs from 1 to n}
\Mis{f576}{F63-658}{1906c, p.~658}{1904}{1894}{the first part appeared in 1894, pp. 241 and 407}
\Mis{f577}{F63-658}{1906c, p.~658}{(nothing)}{\(+\)}{}
\Mis{f578}{F63-659}{1906c, p.~659}{\(c_{\varrho+1}\)}{\(c_{\varrho-1}\)}{\(c_{\varrho+1}\) is zero by the lines above}
\Mis{f579}{F63-660}{1906c, p.~660}{\(S_\gamma\)}{\(A_\gamma\)}{the determinant gets a row and a column, not the signature}
\Mis{f580}{F63-660}{1906c, p.~660}{\(S_{\gamma-1}\)}{\(A_{\gamma-1}\)}{}
\Mis{f581}{F63-662}{1906c, p.~662}{\(s_\gamma - s_{\gamma-1}\)}{\(r_\gamma - r_{\gamma-1}\)}{the differences of the ranks, as on the lines above}
\Mis{f582}{F63-662}{1906c, p.~662}{\(s_\gamma - s_{\gamma-1}\)}{\(r_\gamma - r_{\gamma-1}\)}{}
\Mis{f583}{F63-662}{1906c, p.~662}{\(s_\alpha - s_{\alpha-1}\)}{\(r_\alpha - r_{\alpha-1}\)}{}
\Mis{f584}{F63-662}{1906c, p.~662}{\(s_\beta - s_{\beta-1}\)}{\(r_\beta - r_{\beta-1}\)}{}
\Mis{f585}{F63-662}{1906c, p.~662}{4}{3}{the section before it is § 2}
\Mis{f586}{F64-433}{1907, p.~433}{\(\frac{h}{r}\)}{\(\frac{h}{n}\)}{}
\Mis{f587}{F64-435}{1907, p.~435}{\(R\)}{\(B\)}{\(B\) is the invariant element}
\Mis{f588}{F64-435}{1907, p.~435}{\(R = A\)}{\(R^n = A\)}{}
\Mis{f589}{F66-515}{1909a, p.~515}{Gleicheit}{Gleichheit}{}
\Mis{f590}{F66-518}{1909a, p.~518}{\(\alpha\beta\)}{\(\beta\alpha\)}{as in § 4, where \(A_{\lambda\varkappa}\) belongs to \(a_{\varkappa\lambda}\)}
\Mis{f591}{F68-6}{1910a, p.~6}{\(7e_4 \cdots\)}{\(7e_4 + \cdots\)}{}
\Mis{f592}{F68-6}{1910a, p.~6}{\((C + rE)P_2 + (C^2 + rC + r^2E)P_3\)}{\((C + xE)P_2 + (C^2 + xC + x^2E)P_3\)}{\(x\) is the variable, as the equations for \(P_0, P_1, \ldots\) show}
\Mis{f593}{F68-7}{1910a, p.~7}{\(U_2R_1\)}{\(R_1U_2\)}{the product contains \(R_1BU_2\), and \(R_1B = BR_1\)}
\Mis{f594}{F68-8}{1910a, p.~8}{\(N_{\beta\alpha}\)}{\(Q_{\beta\alpha}\)}{by the formula for \(Q_{\beta\alpha}\) just before}
\Mis{f595}{F69-204}{1910b, p.~204}{\((p-1!\)}{\((p-1)!\)}{}
\Mis{f596}{F69-205}{1910b, p.~205}{\(=\)}{\(\equiv\)}{congruence modulo p: \((p-1)!\) has been replaced by -1}
\Mis{f597}{F69-206}{1910b, p.~206}{\(=\)}{\(\equiv\)}{congruence modulo p, as in (8.)}
\Mis{f598}{F69-206}{1910b, p.~206}{\(=\)}{\(\equiv\)}{}
\Mis{f599}{F69-207}{1910b, p.~207}{\(5^p-5\)}{\(5^{p-1}-1\)}{by (5.), § 2, for \(x=1\)}
\Mis{f600}{F69-207}{1910b, p.~207}{\(5^p-5\)}{\(5^{p-1}-1\)}{by (5.), § 2, for \(x=1\)}
\Mis{f601}{F69-207}{1910b, p.~207}{1}{2}{in § 4, (1.) are the six numbers, (2.) the congruences}
\Mis{f602}{F71-811}{1910c, p.~811}{\(b_r\)}{\(b_2\)}{}
\Mis{f603}{F71-812}{1910c, p.~812}{\(x^{n-2}\)}{\(x^{n-3}\)}{}
\Mis{f604}{F71-812}{1910c, p.~812}{einem}{einer}{}
\Mis{f605}{F71-818}{1910c, p.~818}{\(S^{2n}\)}{\(S_{2n}\)}{}
\Mis{f606}{F71-820}{1910c, p.~820}{\(\cdots\)}{\(\cdots +\)}{}
\Mis{f607}{F71-824}{1910c, p.~824}{\(x = h\), \(z = 0\)}{\(x = 0\), \(z = h\)}{only so do the formulas (12.) follow}
\Mis{f608}{F71-824}{1910c, p.~824}{\(\Delta^r 0^{n-1}\)}{\(\Delta^r 0^{n+1}\)}{by (11.)}
\Mis{f609}{F71-824}{1910c, p.~824}{\(\Delta^r 0^{n-1}\)}{\(\Delta^r 0^{n+1}\)}{by (11.)}
\Mis{f610}{F71-825}{1910c, p.~825}{\(\Delta^r 0^r\)}{\(\Delta^r 0^n\)}{}
\Mis{f611}{F71-825}{1910c, p.~825}{\(D_{l(x)}^x\)}{\(D_{l(x)}^n\)}{}
\Mis{f612}{F71-826}{1910c, p.~826}{\(\cdots\)}{\(\cdots +\)}{}
\Mis{f613}{F71-833}{1910c, p.~833}{\((n+1)!\)}{\(-(n+1)!\)}{by (6.); for \(n=2\) the expression (10.) is \(-(x-1)^2\)}
\Mis{f614}{F71-842}{1910c, p.~842}{der}{den}{}
\Mis{f615}{F71-842}{1910c, p.~842}{\(l\)}{\(b\)}{the exponents in (4.) are \(a, a+b, a+2b, \ldots\)}
\Mis{f616}{F71-842}{1910c, p.~842}{\(l\)}{\(b\)}{\(n \equiv a \pmod{b}\) is used in the next formula}
\Mis{f617}{F71-843}{1910c, p.~843}{Abteilungen}{Ableitungen}{}
\Mis{f618}{F71-843}{1910c, p.~843}{\(R_{p-2})\)}{\(R_{p-2}(x)\)}{}
\Mis{f619}{F71-843}{1910c, p.~843}{\(-\frac{1}{n}h^n\)}{\(\frac{1}{n}(-h)^{p-n}\)}{by (9.) § 11 with p-n in place of n}
\Mis{f620}{F71-844}{1910c, p.~844}{\(\frac{1}{18}\)}{\(\frac{1}{3}\)}{by the coefficient of \(x^{p-n}\) in (3.) for \(n=3\)}
\Mis{f621}{F71-846}{1910c, p.~846}{(nothing)}{\(\cdots\)}{}
\Mis{f622}{F71-846}{1910c, p.~846}{\(k^{2s}\)}{\(k^{2n}\)}{\(s\) is the index of summation}
\Mis{f623}{F71-847}{1910c, p.~847}{\(2m-2\)}{\(2^m-2\)}{there are \(2^{m-1}\) odd residues mod. \(2^m\)}
\Mis{f624}{F71-847}{1910c, p.~847}{\(z+m\)}{\(z+m-1\)}{the next formula contains f(z), ..., f(z+m-1)}
\Mis{f625}{F72-20}{1911a, p.~20}{Monatsberichte}{Monatshefte}{the name of the journal}
\Mis{f626}{F72-22}{1911a, p.~22}{\(\cdots\)}{\(\cdots +\)}{}
\Mis{f627}{F72-26}{1911a, p.~26}{\(<\)}{\(>\)}{as in (12.)}
\Mis{f628}{F72-26}{1911a, p.~26}{\(\cdots\)}{\(- \cdots\)}{}
\Mis{f629}{F72-26}{1911a, p.~26}{\(v\)}{\(0\)}{}
\Mis{f630}{F72-27}{1911a, p.~27}{\(\qquad\)}{\(\cdots\)}{}
\Mis{f631}{F72-27}{1911a, p.~27}{\(\beta\)}{\(\beta-1\)}{as for \(\lambda_{\nu-1} - \lambda_\nu\) just before}
\Mis{f632}{F72-28}{1911a, p.~28}{\(ap^{\varkappa-2}\)}{\(ap^{(\varkappa-2)}\)}{}
\Mis{f633}{F72-29}{1911a, p.~29}{\(\delta\lambda\)}{\(\delta_\lambda\)}{\(\lambda\) is an index: the exponents are \(\delta_0, \delta_1, \delta_2, \ldots\)}
\Mis{f634}{F72-29}{1911a, p.~29}{\(\psi(s)\)}{\(\varphi(s)\)}{\(\varphi(s)\) is the characteristic determinant}
\Mis{f635}{F72-29}{1911a, p.~29}{\(\delta\lambda\)}{\(\delta_\lambda\)}{\(\lambda\) is an index: the exponents are \(\delta_0, \delta_1, \delta_2, \ldots\)}
\Mis{f636}{F73-128}{1911b, p.~128}{\(+\)}{\(=\)}{}
\Mis{f637}{F74-242}{1911c, p.~242}{\(P - Q\)}{\(P - Q)\)}{}
\Mis{f638}{F74-243}{1911c, p.~243}{\(q_{\lambda 1}\)}{\(q_{\varkappa 1}\)}{the sum is over \(\varkappa\)}
\Mis{f639}{F74-248}{1911c, p.~248}{\(\leq\)}{\(<\)}{since \(|x_\mu-y_\mu|<h\); needed for the contradiction with (11.)}
\Mis{f640}{F75-378}{1911d, p.~378}{\(<\)}{\(\leq\)}{equal to 1/8 for the equilateral triangle}
\Mis{f641}{F76-655}{1911e, p.~655}{G.}{H.}{G. has pages 2 to 9; p. 327 is in H}
\Mis{f642}{F76-656}{1911e, p.~656}{\(n^2\)}{\(n\)}{}
\Mis{f643}{F76-656}{1911e, p.~656}{G.}{H.}{G. has pages 2 to 9; p. 327 is in H}
\Mis{f644}{F76-658}{1911e, p.~658}{\(\vartheta(v)\)}{\(\sqrt{\vartheta(v)}\)}{as in the inequality for \(\sqrt{\vartheta(s)}\)}
\Mis{f645}{F76-658}{1911e, p.~658}{\(\vartheta(w)\)}{\(\sqrt{\vartheta(w)}\)}{as in the inequality for \(\sqrt{\vartheta(s)}\)}
\Mis{f646}{F76-659}{1911e, p.~659}{\(\mathfrak{G}\)}{\(\mathfrak{H}\)}{\(\mathfrak{S}\) was taken from \(\mathfrak{H}\)}
\Mis{f647}{F76-660}{1911e, p.~660}{wo}{über, wo}{the verb of the sentence is "übergehen"}
\Mis{f648}{F76-663}{1911e, p.~663}{\(\mathfrak{G}\)}{\(\mathfrak{H}\)}{the motions belong to \(\mathfrak{H}\)}
\Mis{f649}{F76-664}{1911e, p.~664}{\(=\)}{\(\equiv\)}{}
\Mis{f650}{F77-682}{1911f, p.~682}{\(\equiv \text{ oder }\)}{\(= 0 \text{ oder }\)}{}
\Mis{f651}{F77-691}{1911f, p.~691}{\(6:2\)}{\(6\ldotp 2\)}{}
\Mis{f652}{F78-16}{1912a, p.~16}{Versoren}{Tensoren}{the \(r_\mu\) are the Tensoren, the \(\varepsilon_\mu\) the Versoren}
\Mis{f653}{F78-17}{1912a, p.~17}{\(2n-1\)}{\(2n-2\)}{the last element of the matrix \((a_{\alpha+\beta})\), \(\alpha, \beta = 0, \ldots, n-1\)}
\Mis{f654}{F78-20}{1912a, p.~20}{6}{7}{the identity of Kronecker is derived again in § 7}
\Mis{f655}{F78-26}{1912a, p.~26}{Multipliziert}{Multipliziert man}{}
\Mis{f656}{F78-27}{1912a, p.~27}{\(\bar{q} + q \varepsilon_\varkappa\)}{\(\bar{q} + q \bar{\varepsilon}_\varkappa\)}{conjugate of (1.)}
\Mis{f657}{F78-27}{1912a, p.~27}{\(\bar{\varepsilon}_\varkappa^n\)}{\(\bar{\varepsilon}_\varkappa^{n-1}\)}{by (4.)}
\Mis{f658}{F78-29}{1912a, p.~29}{verschieden}{verschieden ist}{}
\Mis{f659}{F78-29}{1912a, p.~29}{\(Q'\)}{\(\bar{Q}'\)}{\(a_{-\lambda}\) is conjugate to \(a_\lambda\); compare (2.)}
\Mis{f660}{F79-464}{1912b, p.~464}{\(\cdots a_{nn}\)}{\(\cdots + a_{nn}\)}{}
\Mis{f661}{F79-464}{1912b, p.~464}{\(z_2\)}{\(z_n\)}{}
\Mis{f662}{F79-466}{1912b, p.~466}{\(r'^m\)}{\(|r'^m|\)}{the root \(r'\) may be complex}
\Mis{f663}{F79-470}{1912b, p.~470}{den den}{den}{}
\Mis{f664}{F79-471}{1912b, p.~471}{\(m_\varkappa\)}{\(m_k\)}{\(k\) is the number of the matrices \(R_{\lambda\lambda}\)}
\Mis{f665}{F79-474}{1912b, p.~474}{um}{und}{}
\Mis{f666}{F79-475}{1912b, p.~475}{\(0\)}{\(C_2\)}{only \(A_3\), \(B_3\) and \(B_1\) need vanish}
\Mis{f667}{F79-475}{1912b, p.~475}{des}{der}{}
\Mis{f668}{F79-475}{1912b, p.~475}{XII.}{XVI.}{Theorem XV stands on p. 472}
\Mis{f669}{F80-668}{1912c, p.~668}{\(>\)}{\(\geq\)}{equality for \(m=1\), and for \(m=2\), \(x=0\)}
\Mis{f670}{F81-969}{1912d, p.~969}{\(\pm 1\)}{\(\pm 2\)}{\(\pm 1\) are the quadratic residues of 5}
\Mis{f671}{F81-969}{1912d, p.~969}{\((p-2^2)\)}{\((p-2)^2\)}{as in the next paragraph}
\Mis{f672}{F81-970}{1912d, p.~970}{\(z^2-D\)}{\(D-z^2\)}{\(m\) is positive for \(z<\sqrt{D}\), as defined above}
\Mis{f673}{F81-971}{1912d, p.~971}{\(\pm 1\)}{\(\pm 2\)}{\(-d\), hence also \(d\), is a non-residue of 5}
\Mis{f674}{F81-972}{1912d, p.~972}{\(<\)}{\(\leq\)}{as in Theorem I, § 1; \(d=27\) shows that equality is needed}
\Mis{f675}{F81-974}{1912d, p.~974}{\(+ b\alpha - c\beta\)}{\(- b\alpha - c\gamma\)}{by the subtraction described, with \(\alpha\delta-\beta\gamma=-1\)}
\Mis{f676}{F81-974}{1912d, p.~974}{\(+\)}{\(-\)}{by the corrected formula (4.)}
\Mis{f677}{F81-976}{1912d, p.~976}{Diskrimininante}{Diskriminante}{}
\Mis{f678}{F82-202}{1913a, p.~202}{\(ax_2\)}{\(ax^2\)}{}
\Mis{f679}{F82-203}{1913a, p.~203}{\(b - b_1\)}{\(b_1 - b\)}{by the first equation (4.)}
\Mis{f680}{F82-207}{1913a, p.~207}{(1.)}{(2.)}{the relation between \(r\) and \(r'\)}
\Mis{f681}{F82-207}{1913a, p.~207}{\(\psi\)}{\(\varphi'\)}{}
\Mis{f682}{F82-209}{1913a, p.~209}{\(_1\)}{(nothing)}{the index has no meaning here}
\Mis{f683}{F82-209}{1913a, p.~209}{Diskrimininate}{Diskriminante}{}
\Mis{f684}{F82-209}{1913a, p.~209}{\(<\)}{\(\leq\)}{equality for \((1,1,-1)\)}
\Mis{f685}{F82-209}{1913a, p.~209}{\(|b| < |a|\)}{\(|b| \leq |a|\)}{for \(D = 5\) there is no form with the strict signs}
\Mis{f686}{F82-209}{1913a, p.~209}{\(|b| < |c|\)}{\(|b| \leq |c|\)}{the form found below satisfies only this}
\Mis{f687}{F82-210}{1913a, p.~210}{\(a_\lambda\)}{\(|a_\lambda|\)}{the \(a_\lambda\) alternate in sign}
\Mis{f688}{F82-211}{1913a, p.~211}{\(b\)}{\(|b|\)}{\(b\) may be negative}
\Mis{f689}{F83-465}{1913b, p.~465}{\(pr - qy\)}{\(px - qy\)}{}
\Mis{f690}{F83-466}{1913b, p.~466}{\(+\)}{\(-\)}{as the resulting transformations of \(\varphi_1\) and \(\psi_1\) show}
\Mis{f691}{F83-468}{1913b, p.~468}{\(P_1^2\)}{\(P_2^2\)}{}
\Mis{f692}{F83-469}{1913b, p.~469}{\(>\)}{\(\geq\)}{by (6.); equality for \(p=p_{\varkappa 1}\)}
\Mis{f693}{F83-475}{1913b, p.~475}{\(p_{\alpha\beta}\)}{\(p_{\alpha\gamma}\)}{}
\Mis{f694}{F83-477}{1913b, p.~477}{\(\sqrt{2}\)}{\(\sqrt{8}\)}{for \(\lambda = 1\) one has \(\eta = 1+\sqrt{2}\) and \(v_1 = 1\)}
\Mis{f695}{F83-478}{1913b, p.~478}{\(0\enspace 1\)}{\(1\enspace 0\)}{since \(p=p_{11}\) and \(p_\varkappa=p_{\varkappa+1,\varkappa}\)}
\Mis{f696}{F83-478}{1913b, p.~478}{\(p_{\varkappa-1,\varkappa}\)}{\(p_{\varkappa,\varkappa-1}\)}{for \(\varkappa = 2\): \(5 \cdot 75 = 2 \cdot 194 - 13\)}
\Mis{f697}{F83-480}{1913b, p.~480}{\(\varkappa_2\)}{\(\varkappa_1\)}{}
\Mis{f698}{F83-481}{1913b, p.~481}{und und}{und}{}
\Mis{f699}{F83-482}{1913b, p.~482}{\([h_1 h_1 \cdots h_\sigma h_\sigma]\)}{\([2\, h_1 h_1 \cdots h_\sigma h_\sigma\, 2]\)}{\(p = [2S2]\), the outer 2s stay: \(13 = [2112]\)}
\Mis{f700}{F83-483}{1913b, p.~483}{\(h\)}{\(p\)}{as in (4.) and in the examples}
\Mis{f701}{F83-485}{1913b, p.~485}{\(\varphi\)}{\(\psi\)}{}
\Mis{f702}{F84-338}{1914a, p.~338}{\(\frac{1}{2}\)}{\(\frac{1}{4}\)}{as on p. 343}
\Mis{f703}{F84-342}{1914a, p.~342}{\(\delta\)}{\(\gamma\)}{by the next formula}
\Mis{f704}{F84-343}{1914a, p.~343}{Satzes}{Satzes ist,}{}
\Mis{f705}{F84-346}{1914a, p.~346}{\(\cdots \eta_\mu\)}{\(\cdots > \eta_\mu\)}{}
\Mis{f706}{F84-348}{1914a, p.~348}{\(\frac{1}{2}(p-1)q\)}{\(\cdots \frac{1}{2}(p-1)q\)}{}
\Mis{f707}{F86-657}{1914c, p.~657}{\((kr+k+s)\)}{\((kr+k+s)^{p-2}\)}{}
\Mis{f708}{F86-657}{1914c, p.~657}{\(y\)}{\(y^l\)}{as in (4.)}
\Mis{f709}{F86-657}{1914c, p.~657}{§ 2}{§ 1}{}
\Mis{f710}{F86-659}{1914c, p.~659}{\(\frac{x^p+(1-x)^p-1}{p}\)}{\(\frac{1-x^p-(1-x)^p}{p}\)}{\((1-x)^p \equiv 1-x^p-p\sum \frac{x^n}{n} \pmod{p^2}\)}
\Mis{f711}{F86-660}{1914c, p.~660}{\(m\)}{\(n\)}{}
\Mis{f712}{F86-665}{1914c, p.~665}{\(h_k\)}{\(h_l\)}{by (5.), § 2}
\Mis{f713}{F86-668}{1914c, p.~668}{\(\cdots T_{m-1} \varrho^{m-1}\)}{\(\cdots + T_{m-1} \varrho^{m-1}\)}{}
\Mis{f714}{F86-671}{1914c, p.~671}{\(=\)}{\(\equiv\)}{as on p. 672}
\Mis{f715}{F86-671}{1914c, p.~671}{\(9 \ldotp 7 \ldotp 13\)}{\(3 \ldotp 13\)}{for \(t=2\) it is \(N(11+4\vartheta+6\vartheta^2) = 39\)}
\Mis{f716}{F86-671}{1914c, p.~671}{\(1799 - 630\sqrt{5}\)}{\(1779 - 620\sqrt{5}\)}{the factor of norm 1242841 that gives this product}
\Mis{f717}{F86-672}{1914c, p.~672}{5}{6}{as on pp. 665 and 673}
\Mis{f718}{F86-673}{1914c, p.~673}{\(- 3(v-3)\)}{\(+ 3(v-3)\)}{by multiplying out; compare \(G^{(2)}\)}
\Mis{f719}{F86-673}{1914c, p.~673}{\(ax\)}{\(x\)}{}
\Mis{f720}{F86-673}{1914c, p.~673}{9}{4}{\(G^{(2)}_m(t)\equiv 0\) is (8.), § 4}
\Mis{f721}{F86-674}{1914c, p.~674}{\(S\)}{\(T\)}{by (2.), § 7 and the preceding formula}
\Mis{f722}{F86-677}{1914c, p.~677}{\(-\)}{\(+\)}{by multiplying out; for \(x_\alpha=x_\beta=2\) both sides vanish}
\Mis{f723}{F86-680}{1914c, p.~680}{\(7 \ldotp 13 \ldotp 661\)}{\(7^2 \ldotp 13 \ldotp 19 \ldotp 661\)}{values 195, 24, \(-86\); their sum 133 = 7·19 is missing}
\Mis{f724}{F86-680}{1914c, p.~680}{\(M_1\)}{\(M_7\)}{}
\Mis{f725}{F86-681}{1914c, p.~681}{\(A_9\)}{\(A_{9k}\)}{}
\Mis{f726}{F87-387}{1915, p.~387}{\(b_2 \cdots : b_n\)}{\(b_2 : \cdots : b_n\)}{}
\Mis{f727}{F87-387}{1915, p.~387}{ungeschriebene}{umgeschriebene}{}
\Mis{f728}{F87-389}{1915, p.~389}{und und}{und}{}
\Mis{f729}{F87-393}{1915, p.~393}{\(y_2^2 \cdots + y_s^2\)}{\(y_2^2 + \cdots + y_s^2\)}{}
\Mis{f730}{F87-395}{1915, p.~395}{\(0\)}{\(c\)}{by (2.)}
\Mis{f731}{F87-397}{1915, p.~397}{\(<\)}{\(\leq\)}{equality when \(\mathfrak{P}_1\) and \(\mathfrak{P}_2\) are homothetic}
\Mis{f732}{F87-399}{1915, p.~399}{Polypone}{Polygone}{}
\Mis{f733}{F87-399}{1915, p.~399}{\(Fx^2 + 2Mxy + F'y^2\)}{\(2(Fx^2 + 2Mxy + F'y^2)\)}{by (1.)}
\Mis{f734}{F87-402}{1915, p.~402}{so ist, so ist}{ist, so ist}{}
\Mis{f735}{F87-403}{1915, p.~403}{\(\varrho_\varkappa\)}{\(\varrho_\lambda\)}{}
\Mis{f736}{F87-404}{1915, p.~404}{negagativen}{negativen}{}
\Mis{f737}{F87-404}{1915, p.~404}{\(\sin\beta\)}{\(\cos\beta\)}{}
\Mis{f738}{F87-404}{1915, p.~404}{\(a - b + c + d\)}{\(a - b + c - d\)}{}
\Mis{f739}{F88-543}{1916, p.~543}{\(B\)}{\(\Beta\)}{the part \(\Beta\) of Theorem III}
\Mis{f740}{F88-543}{1916, p.~543}{\(B\)}{\(\Beta\)}{the part \(\Beta\) of Theorem III}
\Mis{f741}{F88-546}{1916, p.~546}{Teil}{Teil von}{}
\Mis{f742}{F88-546}{1916, p.~546}{Substitionen}{Substitutionen}{}
\Mis{f743}{F89-276}{1917, p.~276}{\(a\)}{\(\alpha\)}{}
\Mis{f744}{F89-276}{1917, p.~276}{linare}{lineare}{}
\clearpage\Drop{remarks}{0}{Remarks on some theorems}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Remarks on some theorems}
\noindent In the places collected here a theorem or a formula that the papers give as a result does not hold in the form in which it is printed, or a proof needs a repair. The texts are left as they are; a small diamond in the original and in the translation leads to the remark. Each remark gives its reason in full, so that it can be checked without us, and the statement that holds. We looked for later uses of these statements and found no result that depends on a form that fails; where Frobenius corrected something himself, the remark says so. The remarks were written and calculated by AI models, not by a mathematician. We are glad to hear of any mistake in them.\par\medskip
\RemItem{1}{F01-4}{1871, p.~4}{The estimate of \(Q_\nu\xi/Q_\nu\alpha\)}{For \(\xi<\alpha\) the quotient is greater than or equal to \((\xi/\alpha)^\nu\), not smaller (and strictly greater once some \(\alpha_k>0\) with \(k<\nu\)): \(\frac{\xi+r}{\alpha+r}>\frac{\xi}{\alpha}\) for \(r>0\), as the inequality just before says. The uniform convergence that is to be proved holds all the same. For \(0<\alpha'<\alpha\) and \(\xi\leqq\alpha'\) we have \(Q_\nu\xi\leqq Q_\nu\alpha'\leqq C\alpha'^\nu\) with \(C=e^{\sum\alpha_k/\alpha'}\), so \(\sum\gamma_\nu Q_\nu\xi\) has the convergent majorant \(C\sum\gamma_\nu\alpha'^\nu\), which does not depend on \(\xi\).}
\RemItem{2}{F07-245}{1875a, p.~245}{Formulas (93.) and (94.)}{They hold when \(a_{\varkappa\lambda}=a_{\lambda\varkappa}\), for example when the two tetrahedra coincide, but not for any two tetrahedra. All sums of rows and of columns of \((a_{\varkappa\lambda})\) are zero; so the sum of \(a_{\varkappa\lambda}(p_\varkappa-p_\lambda)(p'_\varkappa-p'_\lambda)\) over all ordered pairs is \(-\sum a_{\varkappa\lambda}p_\varkappa p'_\lambda-\sum a_{\varkappa\lambda}p_\lambda p'_\varkappa\). In the symmetric case the two parts are equal, and the sum over \(\varkappa<\lambda\) in (93.) is half of the ordered-pair sum; in general neither holds. For the tetrahedron with the vertices \((0,0,0)\), \((1,0,0)\), \((0,1,0)\), \((0,0,1)\) and its image \((0,0,0)\), \((0,1,0)\), \((-1,0,0)\), \((0,0,1)\) under a quarter turn the sum in (94.) is \(-1\), not \(-3\). For any two tetrahedra we have, summing over all sixteen pairs \(\varkappa,\lambda\),
\[\cos\varphi=-\tfrac12\sum a_{\varkappa\lambda}(p_\varkappa-p'_\lambda)^2,\qquad \sum a_{\varkappa\lambda}d_{\varkappa\lambda}=-6,\]
where \(d_{\varkappa\lambda}\) is the square of the distance from the vertex \(\varkappa\) of the first to the vertex \(\lambda\) of the second: the squares drop out, and (92.) gives what is left.}
\RemItem{3}{F15-69}{1879b, p.~69}{The determinant as a square}{A factor \((-1)^m\) is missing. For \(f=1\), \(\varphi=x^2\) we have \(c_0=0\), \(c_1=1\), \(c_2=0\), and the determinant is \(-1\). By (1.) with \(n=2m\) the product of the values \(f(r)\) is \((-1)^{m(2m-1)}a^{2m}|c_{\alpha+\beta-2}|\), and it is the square of a rational function; hence so is \((-1)^m|c_{\alpha+\beta-2}|\). The next paragraph uses the lemma in the right form, \(Z=(-1)^{\frac n2}H^2\).}
\RemItem{4}{F16-205}{1879c, p.~205}{Theorem II}{The proof supposes (p.~204) that the determinants of the coefficients of the parameter are not zero, and the theorem needs this. Let \(E_{\alpha\beta}\) be the matrix of degree \(3\) whose only nonzero element is a \(1\) in row \(\alpha\) and column \(\beta\). Then \(E+rE_{12}\) and \(E+r(E_{12}+E_{23})\) have the determinant \(1\), so they have the same elementary divisors; but substitutions free of \(r\) would carry \(E_{12}\), of rank \(1\), into \(E_{12}+E_{23}\), of rank \(2\). When only the determinants themselves are different from zero, the theorem holds for elementary divisors formed for the homogeneous pencils \(uA_0+vA_1\) and \(uB_0+vB_1\). The condition is also missing in the introduction (p.~146), for alternating pencils (p.~205) and modulo a prime number (p.~207). In \Go{en-F48}{1896a}, p.~7, Frobenius states the theorem in the homogeneous form.}
\RemItem{5}{F28-113}{1884b, p.~113}{The footnote on the choice of \(P_\lambda\) and \(Q_\gamma\)}{The variables that occur in one element belong to characteristics in one coset of the group of the \(2^\varrho\) characteristics \(P_\lambda\). For a full fundamental system of \(2\varrho+2\) characteristics the choice described is therefore impossible for \(\varrho=1\) and \(\varrho=2\), where there are only \(2\) and \(4\) cosets for \(4\) and \(6\) characteristics. In general it is possible exactly when there is a self-dual binary code of length \(2\varrho+2\) without words of weight \(2\); there is none of length \(10\) either (\(\varrho=4\)), and there is one for \(\varrho=3\) and for every \(\varrho\geqq5\). The proof in the text allows two terms in an element and does not use the footnote.}
\RemItem{6}{F32-308}{1886, p.~308}{Formula (8.)}{The right side has to be doubled. \(T(u,v)\) is the polar form with \(T(u,u)=T(u)\), and \(T(a_\alpha)=0\). Since \(f_{\alpha\beta\gamma}u=u_{\beta\gamma}a_\alpha+u_{\gamma\alpha}a_\beta+u_{\alpha\beta}a_\gamma\), each of the three products occurs twice in \(f_{\alpha\beta\gamma}^2T(u)\).}
\RemItem{7}{F34-299}{1887b, p.~299}{The theorem on \(m_n=2n\)}{Besides \(n=6\) the case \(n=5\) is an exception. The group of all substitutions that permute the symbols \(1,2,3\) among themselves and \(4,5\) among themselves has the order \(12\) and the index \(10=2n\), and it leaves no symbol unchanged; for it \(m_1,\ldots,m_5\) are \(2,4,7,10,10\).}
\RemItem{8}{F34-299}{1887b, p.~299}{The least number \(\lambda\) of symbols displaced}{The group has to be primitive; the word stands two paragraphs earlier and is missing here. The group of order \(2\) generated by a transposition of five symbols has \(\lambda=2\). For a primitive group the statement is right: a substitution that displaces the least possible number \(\lambda=p\) of symbols, \(p\) a prime number, is a cycle of \(p\) symbols, since otherwise one of its powers displaces fewer; and a primitive group that contains a cycle of prime length \(p\leqq n-3\) contains the alternating group (Jordan), so that \(m_n\leqq2\).}
\RemItem{9}{F39-338}{1893a, p.~338}{The insoluble groups whose order has five prime factors}{The direct products of the icosahedral group and a group of prime order \(p\) are missing, for every \(p\); their order is \(60p\), and for \(p=2\) this is a third group of order \(120\). Frobenius says so himself in \Go{en-F47}{1895c}, p.~1042: he had left these groups aside from the start and then forgot to mention them.}
\RemItem{10}{F48-13}{1896a, p.~13}{Hermitian forms}{For conjugate complex elements the statement needs a condition. For \(n=1\), \(A=1\), \(B=-1\) one would need a real number whose square is \(-1\). The same signature is not enough either. Let \(A\) have the diagonal \(1,-1\) and \(B\) the diagonal \(-1,2\), and let \(P\) have the rows \(a,c\) and \(\bar c,d\) with real \(a,d\). Then \(PAP=B\) requires \(c(a-d)=0\), \(a^2-|c|^2=-1\) and \(|c|^2-d^2=2\); for \(c=0\) the second equation is impossible, for \(a=d\) the last two contradict each other. The statement holds when \(BA\) has no negative characteristic root, for example when \(A\) and \(B\) are both positive. For then there is a polynomial \(\chi\) with real coefficients such that \(\chi(BA)^2=BA\), and \(P=\chi(BA)A^{-1}\) is Hermitian and satisfies \(PAP=B\).}
\RemItem{11}{F49-613}{1896b, p.~613}{The condition for the vanishing of the determinant}{The words “without the form itself being zero” have to be left out: the determinant vanishes if and only if there are values \(x_1,\cdots x_n\), not all zero, for which a power of \(\sum A_\gamma x_\gamma\) is zero. Example: \(n=2\), \(a_{111}=1\), all the other \(a_{\alpha\beta\gamma}\) zero. In every solution \(r_2=0\), so the determinant vanishes; but the forms of the pencil have the diagonal \(x_1,0\), and among them only the form zero has a power that is zero. When \(A_1,\cdots A_n\) are linearly independent, as in every system with a principal unit, the condition is right as printed.}
\RemItem{22}{F91-1003}{1896d, p.~1003}{Formulas (26.) and (27.)}{In (26.) \(\chi_\alpha\) has to be replaced by \(\chi_{\alpha'}\), the value for the inverse class, and in (27.) the matrix of the \(\chi(PQ^{-1})\) by that of the \(\chi(QP^{-1})\). For by the relations between the characters the printed right side is \(hx_{\alpha'}\). For the cyclic group of order \(3\) and \(x_0,x_1,x_2=1,2,5\) the left sides are \(3,6,15\) and the right sides \(3,15,6\). The decomposition of the group determinant and the rank \(g\), which are derived from these formulas, are not affected, since a matrix and its transpose have the same determinant and the same rank. In \Go{en-F92}{1896e}, p.~1366, (2.) and p.~1373, the relations have the right form.}
\RemItem{12}{F61-205}{1906a, p.~205}{When \(X\) and \(X'\) are reducible}{\(X\) is reducible when \(0<r<n\), and \(X'\) is reducible when \(0<r<n'\). For \(r=n<n'\) nothing follows for \(X\): let \(X\) be the principal representation, of degree \(1\), \(X'\) the sum of two principal representations, and \(P=(1\;\;0)\). If both are irreducible, then \(P=0\) or \(r=n=n'\). The use that is made of the sentence, that \(X\) and \(X'\) have a constituent in common when \(P\) is not zero, is right.}
\RemItem{13}{F65-476}{1908, p.~476}{The upper bound (1.) for the greatest root}{The greatest root \(r\) is at most as great as the other, not always smaller: for a symmetric matrix the two are the same. See the remark on \Go{en-F66}{1909a}, p.~517.}
\RemItem{14}{F66-517}{1909a, p.~517}{Formula (3.)}{It has to be \(u\leqq r\leqq v\). For a symmetric matrix \(u=r=v\). In general \(r=v\) if and only if \(A\) and its transpose have the same positive characteristic vector for the root \(r\); and \(u=r\) if and only if \(A=DSD^{-1}\), where \(S\) is symmetric and \(D\) is a diagonal matrix with positive elements. These are the cases of equality in the two estimates of the proof.}
\RemItem{15}{F69-205}{1910b, p.~205}{Formulas (5.) and (11.)}{The last expression in (5.) has the wrong sign. For odd \(p\) the coefficient of \(x^n\) in \(\frac{(x-1)^p-x^p+1}{p}\) is \((-1)^{n-1}\frac1p\binom pn\equiv\frac1n\). For \(p=3\) we have \(\sum\frac{x^n}{n}\equiv x-x^2\), but the printed expression is \(x^2-x\). So on p.~206 \(f(-1)\equiv-\frac{2^p-2}{p}\), and in (11.)
\[G_4(x)\equiv\frac{1-2^{p-1}}{4p}\,(3x^2+2x+3).\]
For by (10.) \(G_4(x)\equiv ax^2+bx+a\pmod p\); with \(w=\frac{1-2^{p-1}}{4p}\) formula (5.), §~2 gives \(G_4(1)\equiv8w\), and (10.), §~1 for \(m=4\), \(x=-1\) gives \(2G_4(-1)\equiv f(-1)\equiv8w\). What is proved about Fermat's equation is not affected, since it only uses that these expressions vanish. The same sign is wrong in (18.) of \Go{en-F86}{1914c}, p.~659.}
\RemItem{16}{F71-818}{1910c, p.~818}{Formula (6.)}{It holds modulo \(16\) from \(n=3\) on. For \(n=1\) the difference of the two sides is \(\frac13-5=-\frac{14}{3}\), divisible by \(2\) and not by \(4\); for \(n=2\) it is \(-\frac1{15}-9=-\frac{136}{15}\), divisible by \(8\) and not by \(16\). For \(n\geqq3\) formula (6.) of §~6 gives \(2h^{2n}\equiv1-\frac43n\) modulo \(32\), because \(2^{2n}h^{2n}\) is divisible by \(2^{2n-1}\); and \(\left(1-\frac43n\right)-(4n+1)=-\frac{16}{3}n\).}
\RemItem{17}{F71-837}{1910c, p.~837}{Formula (5.)}{On p.~811 \(\Delta^{-1}f(x)\) is the function with the difference \(f(x)\) that vanishes for \(x=0\). With this convention (5.) is not right: for \(n=2\) the right side vanishes for \(x=1\), while \(G_2(1)=1\). The recursion gives \(G_n(x)=\Delta^{-1}\bigl[(x+1)\,G_{n-1}(x+1)\bigr]\). Formula (5.) becomes right when the innermost sum is taken to vanish for \(x=-(n-1)\), the next for \(x=-(n-2)\), and so on, and the outermost for \(x=0\).}
\RemItem{18}{F71-842}{1910c, p.~842}{The proof of (2.)}{\(\frac1p(1-\varrho)^b\) need not be divisible by \(p^e\): for \(b=p-1\), \(e=1\) it is a unit. Formula (2.) is right. The term to be estimated is a sum over \(\varrho\) with the numerators \(\frac1p(1-\varrho)^{b+1}\); after multiplication by \(x^p-1\) its coefficients are traces, divided by \(p\), of numbers of the ideal \((1-\varrho)^{b+1}\). With \(b=(p-1)m\) such a trace is divisible by \(p^{m+1}\), because the different of the field of \(\varrho\) is \((1-\varrho)^{p-2}\). There remains the factor \(p^m\), and \(m\geqq p^{e-1}\geqq e\).}
\RemItem{19}{F71-842}{1910c, p.~842}{Formula (3.)}{\(b\) has to be even, and \(b=2\), \(e=2\) is an exception. For \(b=1\), \(e=1\) the difference of the two sides is \((x+1)-(x-1)=2\), not divisible by \(4\); for \(b=2\), \(e=2\) it is \((x+1)^2-(x-1)^2=4x\), not divisible by \(8\). For all other even \(b\) divisible by \(2^{e-1}\) the formula is right: in the expression for \(1-H^b\) on p.~841 \(s^b\equiv1\) modulo \(2^{e+1}\) for odd \(s\) and \(s^b\equiv0\) modulo \(2^b\) for even \(s\), and the sum over the even \(s\) alone is \(\frac{x}{1+x}+\frac{2^b}{(1+x)(1-x)^b}\), so that \(H^b\equiv\frac1{1+x}\) as soon as \(b\geqq e+1\).}
\RemItem{20}{F77-691}{1911f, p.~691}{The substitutions of order 6 in the hexagonal group}{\(\mathfrak{C}_{6\ldotp2}\) also contains two of trace \(0\): if \(L\) is the rotation of order \(6\), they are \(-L^2\) and \(-L^4\). The conclusion is right. A substitution that is integral and orthogonal at the same time belongs to \(\mathfrak{C}_{24}\), and there all substitutions of order \(6\) have trace \(0\), while \(L\) has trace \(2\).}
\RemItem{21}{F81-975}{1912d, p.~975}{The smallest composite numbers represented by \(\varphi\) and \(\psi\)}{\(p(2p+1)\) is not prime to \(D=-8p\), so the argument with residues and nonresidues does not lead to it. The result is right when \(m\) is taken odd instead of prime to \(D\), and the classes are used: \(\varphi\) is the unit of a group of order \(2\). The odd numbers greater than \(1\) properly represented by \(\varphi\) are at least \(2p+1\), those represented by \(\psi\) are \(p\), \(p+2\) and greater ones. If \(m=rs\) is represented by \(\psi\), one factor belongs to each class, and \(m\geqq p(2p+1)\). If it is represented by \(\varphi\), either both factors belong to \(\varphi\), or both to \(\psi\); in the second case \(m=p^2\) is excluded, because \(x\) and \(y\) are relatively prime, and \(m\geqq p(p+2)\). In Theorems I and II \(x\) and \(y\) are relatively prime.}
\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent The numbers after each reference lead back to the glossary entries that cite it.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{W.~Burnside, \emph{Theory of Groups of Finite Order}, second edition (Cambridge: University Press, 1911).\enspace\href{https://archive.org/details/bwb_P9-CCF-743}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-4}{4}, \Go{g-6}{6}, \Go{g-7}{7}, \Go{g-8}{8}, \Go{g-9}{9}, \Go{g-11}{11}, \Go{g-12}{12}, \Go{g-13}{13}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-17}{17}, \Go{g-18}{18}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-29}{29}, \Go{g-30}{30}, \Go{g-34}{34}, \Go{g-36}{36}, \Go{g-37}{37}, \Go{g-42}{42}, \Go{g-47}{47}, \Go{g-48}{48}, \Go{g-50}{50}, \Go{g-84}{84}, \Go{g-132}{132}, \Go{g-139}{139}}
\GRef{2}{G.~A.~Miller, H.~F.~Blichfeldt and L.~E.~Dickson, \emph{Theory and Applications of Finite Groups} (New York: John Wiley and Sons, 1916).\enspace\href{https://archive.org/details/theoryapplicatio00milluoft}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-6}{6}, \Go{g-8}{8}, \Go{g-11}{11}, \Go{g-13}{13}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-17}{17}, \Go{g-18}{18}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-29}{29}, \Go{g-30}{30}, \Go{g-32}{32}, \Go{g-33}{33}, \Go{g-34}{34}, \Go{g-36}{36}, \Go{g-72}{72}, \Go{g-84}{84}, \Go{g-100}{100}, \Go{g-111}{111}, \Go{g-139}{139}}
\GRef{3}{Maxime Bôcher, \emph{Introduction to Higher Algebra} (New York: Macmillan, 1907).\enspace\href{https://archive.org/details/cu31924002936536}{\sffamily\footnotesize [Online]}}{\Go{g-67}{67}, \Go{g-68}{68}, \Go{g-69}{69}, \Go{g-70}{70}, \Go{g-71}{71}, \Go{g-72}{72}, \Go{g-74}{74}, \Go{g-75}{75}, \Go{g-76}{76}, \Go{g-77}{77}, \Go{g-78}{78}, \Go{g-80}{80}, \Go{g-132}{132}}
\GRef{4}{H.~F.~Baker, \emph{Abel’s Theorem and the Allied Theory Including the Theory of the Theta Functions} (Cambridge: University Press, 1897).\enspace\href{https://archive.org/details/abelstheoremalli00bakeuoft}{\sffamily\footnotesize [Online]}}{\Go{g-91}{91}, \Go{g-95}{95}, \Go{g-96}{96}, \Go{g-97}{97}, \Go{g-99}{99}, \Go{g-100}{100}, \Go{g-101}{101}, \Go{g-104}{104}, \Go{g-105}{105}, \Go{g-107}{107}, \Go{g-109}{109}, \Go{g-112}{112}}
\GRef{5}{A.~R.~Forsyth, \emph{Theory of Differential Equations}, Part~I, \emph{Exact Equations and Pfaff’s Problem} (Cambridge: University Press, 1890).\enspace\href{https://archive.org/details/theoryofdifferen00forsuoft}{\sffamily\footnotesize [Online]}}{\Go{g-74}{74}, \Go{g-120}{120}, \Go{g-125}{125}, \Go{g-126}{126}, \Go{g-127}{127}, \Go{g-128}{128}, \Go{g-129}{129}}
\GRef{6}{A.~R.~Forsyth, \emph{Theory of Differential Equations}, Part~III (volume~IV), \emph{Ordinary Linear Equations} (Cambridge: University Press, 1902).\enspace\href{https://archive.org/details/theoryofdifferen04forsuoft}{\sffamily\footnotesize [Online]}}{\Go{g-108}{108}, \Go{g-114}{114}, \Go{g-115}{115}, \Go{g-117}{117}, \Go{g-118}{118}, \Go{g-119}{119}, \Go{g-122}{122}, \Go{g-123}{123}}
\GRef{7}{George Salmon, \emph{A Treatise on the Higher Plane Curves}, third edition (Dublin: Hodges, Foster, and Figgis, 1879).\enspace\href{https://archive.org/details/cu31924001536030}{\sffamily\footnotesize [Online]}}{\Go{g-97}{97}, \Go{g-109}{109}, \Go{g-111}{111}}
\GRef{8}{Charles W.~Curtis, \emph{Pioneers of Representation Theory: Frobenius, Burnside, Schur, and Brauer}, History of Mathematics~15 (Providence: American Mathematical Society; London Mathematical Society, 1999).}{\Go{g-43}{43}, \Go{g-44}{44}, \Go{g-45}{45}}
\GRef{9}{Thomas Hawkins, \emph{The Mathematics of Frobenius in Context: A Journey Through 18th to 20th Century Mathematics} (New York: Springer, 2013).}{\Go{g-43}{43}, \Go{g-44}{44}, \Go{g-45}{45}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent This volume holds the papers that Georg Frobenius published from 1871 to 1917, in the original and in English. There are 104 of them. Four he wrote with Ludwig Stickelberger and two with Issai Schur. One, a letter to Hermite that appeared in the \emph{Comptes rendus}, is in French. His inaugural address to the Berlin academy and his memorial address on Leopold Kronecker are among them. At the end stand the letters on groups and their characters that Richard Dedekind wrote to him from 1882 on.\par
\noindent Not in the volume are his dissertation of 1870, which is in Latin, the addresses to other scholars that he drew up for the academy, and a few pages of his in Max Lenz's history of the University of Berlin. His short paper of 1910 in the \emph{Journal für die reine und angewandte Mathematik} (volume~137, pp.~314--316) is a reprint of the \Go{en-F67}{first paper on Fermat's theorem} and is given once.\par

\Subhead{The author}
\noindent Georg Frobenius was born in Berlin on 26~October 1849 and died there on 3~August 1917. He studied under Kronecker, Kummer and Weierstrass and took his doctorate in 1870. From 1875 he was professor at the Polytechnic in Zurich. In 1892 he came back to Berlin as Kronecker's successor and was elected to the academy. Issai Schur was his student.\par

\Subhead{Earlier translations}
\noindent Two of the papers were put into English before: the \Go{en-F46}{generalization of Sylow's theorem} by \href{https://arxiv.org/abs/1608.08813}{R.~Andreev} (2016) and the first paper with Stickelberger, \Go{en-F11}{on the theory of elliptic functions}, by \href{https://arxiv.org/abs/2603.27466}{Kyrylo Khazanzheiev and Graham Hesketh} (2026). Our own earlier version of the ten papers on characters from 1896 to 1903 is replaced by this one; they were transcribed and translated anew. A complete English edition is not known to us. The translation in this volume was made without the two others.\par

\Subhead{Reading the text}
\noindent The papers are cited by the year, and where a year has more than one, letters tell them apart: \Go{en-F91}{1896d} is the paper on group characters. The \Go{list-1}{contents} name them in the order of the years, a \Go{list-2}{second list} by subject. The words at the head of a page open the same section in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words. Where Frobenius refers to a formula, a section or another of his papers, the reference is a link. The \Go{symbols}{guide to the notation} explains his signs and the short names by which he cites his papers.\par

\Subhead{The original text}
\noindent The original text is an AI transcription of 2,103 printed pages from photographs. Two AI models read every page independently of each other. After ways of writing that print the same had been made equal by program, the places where the two still differed were decided on enlarged photographs. As a last test other readers received 72 pages chosen at random, into which 144 errors had been put on purpose. They found all of them, and no error of ours. The character tables were tested by calculation: in every one the characters satisfy the orthogonality relations.\par
\noindent The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints} are listed with their corrections, 776 in all. Each correction was tested by a reader whose task was to refute it, on the photograph and, where it could be, by calculation. Places where something is wrong but can be put right in more than one way are not in the list; there the translation follows the print.\par
\noindent In some places a theorem, a formula or a proof does not hold as printed. They are left as they are, and a small diamond leads to a \Go{remarks}{remark} with the complete reason, a counterexample or the step that fails, and the statement that holds. Claude Opus 5.6 worked these remarks out at effort high and calculated them once more at effort max; Gemini 4 Neon at extra high effort checked every remark independently on the photographs and by calculation.\par
\noindent A few things are set differently from the print. The notes at the foot of the page are numbered through each paper. The large table of the characters of the group of order 244\,823\,040, a folded sheet in the \Go{en-F59}{paper of 1904}, stands at the end of that paper, in two parts. Drawings are drawn anew. The first section of five papers has no heading in the print (\Go{en-F97}{1900}, \Go{en-F98}{1901a}, \Go{en-F51}{1901b}, \Go{en-F57}{1903b}, \Go{en-F100}{1903d}), and in the \Go{en-F99}{first paper on hypercomplex quantities} the heading of §~12 is missing, whose formulas begin on p.~529. The only copy that we had of the \Go{en-F63}{paper of 1906 on the law of inertia} is small and blurred; a few of its indices were read by their sense.\par

\Subhead{The English text}
\noindent The English text is a new AI translation, made from the original text of this edition with the misprints put right. The formulas were not given to the model to write. A program carried them over from the original, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the original, paragraph by paragraph, and corrected. Titles of works stay in their own language; an English title in square brackets stands beside them at the first mention in each paper, and is ours. Quotations in French and Latin are followed by our English in square brackets. The \Go{glossary}{glossary} names works in English that use its terms.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken from 22 to 24~December 2026. Claude Opus 5.6 at effort low made the first reading of all pages. The second reading was made by Claude Haiku 5.5 at effort high for 60 papers and by Claude Sonnet 5.6 at effort low for the others; two pages were typed by Claude Opus 5.6 at effort max. Claude Opus 5.6 at effort low decided the differences on enlarged parts of the photographs, and Claude Opus 5.6 at effort max looked at the places that stayed in doubt. Claude Opus 5.6 at effort high, in six separate runs, read the 72 pages of the last test.
OpenAI GPT-6.2 Sol at reasoning effort max (Batch API) translated somewhat more than half of the text, Claude Opus 5.6 at effort high the rest, with the same instructions and the same glossary; Dedekind's letters were translated by Claude Opus 5.6 at effort extra high. Claude Opus 5.6 at effort medium, in 32 separate runs, then read the whole English beside the original. Changes had been put into the text on purpose to test these readers; they found 160 of the 163.
The possible misprints that readers and translators had noted were sorted and tested by Claude Opus 5.6 at effort high. The glossary and the guide to the notation were compiled by Claude Opus 5.6 at effort high. Claude Opus 5.6 at effort max wrote the programs for the comparisons, assembled the text, made the calculations, looked at every remark, made further corrections of its own, wrote the notes, and set the reader. Gemini 4 Neon at extra high effort checked every remark on theorems independently against the photographs and by calculation.\par\smallskip
\noindent The photographs come from the \href{https://archive.org}{Internet Archive} (\emph{Journal für die reine und angewandte Mathematik}, the \emph{Sitzungsberichte} of the Berlin academy, the \emph{Comptes rendus}, the \emph{Vierteljahrsschrift} of the Zurich society, \emph{Acta mathematica}, \emph{Mathematische Annalen}) and from offprints in the library of the ETH in Zurich (\href{https://www.e-rara.ch}{ETH-Bibliothek Zürich, e-rara}). Dedekind's letters follow the second volume of his \emph{Gesammelte mathematische Werke} (1931); the notes that Emmy Noether added to them there are left out, because they are not yet free in the United States. The photographs are not reproduced. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/frobenius}{on GitHub}.\par\smallskip
\noindent The writings are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, drawing, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}